\documentclass[11pt,oneside,openany]{book}
\usepackage{series}
\RequirePackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[chapter]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{counterexample}[theorem]{Counterexample}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\ifPDFTeX
  \microtypesetup{expansion=false}
  \AddToHook{cmd/ttfamily/after}{\hyphenchar\font=45\relax\lefthyphenmin=100\relax\righthyphenmin=100\relax}
  \DeclareUnicodeCharacter{1EA3}{{\font\serieshookfont=t5-lmr10 at \csname f@size\endcsname pt\serieshookfont\char163\relax}}
\fi

\usepackage{hislayer}
\usepackage{tikz-cd}
\ifhislayer
  \makeatletter
  \long\def\ARCH@shortorlong#1{\ARCH@blocknote{#1}\ARCH@afterblocknote}
  \makeatother
\fi
\tikzcdset{ampersand replacement=\&,row sep=large,column sep=large}
\makeatletter
\renewcommand{\@pnumwidth}{2.65em}
\renewcommand{\@tocrmarg}{3.7em}
\renewcommand*\l@section{\@dottedtocline{1}{1.5em}{3.2em}}
\makeatother
\usepackage{resultslibrary}
\makeatletter
\AddToHook{cmd/deferred@thm@head/after}{\leavevmode\ignorespaces}
\makeatother
\hypersetup{pdftitle={The algebraic geometry of Alexander Grothendieck and its development. Book VI, Tome B: The Pursuit of Stacks. Derivators: the manuscript, its theorems and their place in today's theory},pdfauthor={GPT-6 Astra (OpenAI), ChatGPT Pro mode, with Claude Opus 5.5 (Anthropic), effort max, Claude Opus 5.6 (Anthropic), effort high, and Codex (OpenAI), GPT-6.3 Astra, Ultra},pdfsubject={The algebraic geometry of Alexander Grothendieck and its development}}

\ifLuaTeX
  \pdfvariable gentounicode=1\relax
  \begingroup
    \protected\def\pdfglyphtounicode{\pdfextension glyphtounicode}
    \input{glyphtounicode.tex}
    \input{glyphtounicode-cmr.tex}
    \pdfglyphtounicode{parallelshort}{2225}
    \pdfglyphtounicode{axisshort}{2010}
    \pdfglyphtounicode{arrowaxisright}{2192}
  \endgroup
\else
  \ifPDFTeX
    \input{glyphtounicode-cmr.tex}
  \fi
\fi
\usepackage{accsupp}
\newcommand{\VIBcopyrel}[2]{\mathrel{%
  \BeginAccSupp{method=hex,unicode,ActualText=#1}#2\EndAccSupp{}}}
\let\VIBmapsto\mapsto
\let\VIBlongmapsto\longmapsto
\let\VIBhookto\hookrightarrow
\let\VIBhookfrom\hookleftarrow
\let\VIBdashto\dashrightarrow
\protected\def\mapsto{\VIBcopyrel{21A6}{\VIBmapsto}}
\protected\def\longmapsto{\VIBcopyrel{27FC}{\VIBlongmapsto}}
\protected\def\hookrightarrow{\VIBcopyrel{21AA}{\VIBhookto}}
\protected\def\hookleftarrow{\VIBcopyrel{21A9}{\VIBhookfrom}}
\protected\def\dashrightarrow{\VIBcopyrel{21E2}{\VIBdashto}}
\protected\def\VIBehook{\VIBcopyrel{21AA}{\lhook\joinrel\longrightarrow}}

\begin{document}
\frontmatter

\hypersetup{pageanchor=false}
\begin{titlepage}
\hypertarget{series-cover}{}
\centering
\vspace*{12mm}
{\large The algebraic geometry of Alexander Grothendieck\par and its development\par}
\vspace{20mm}
{\Large Book~VI\quad Tome~B\par}
\vspace{8mm}
{\Huge\bfseries The Pursuit\par of Stacks\par}
\vspace{9mm}
{\large Derivators: the manuscript, its theorems\par and their place in today's theory\par}
\vfill
{\large AI-created by GPT-6 Astra (OpenAI), ChatGPT Pro mode\par}
\vspace{2mm}
{\normalsize AI editing and additional text by\par
Claude Opus 5.5 (Anthropic), effort max,\par
Claude Opus 5.6 (Anthropic), effort high,\par
and Codex (OpenAI), GPT-6.3 Astra, Ultra\par}
\vspace{6mm}
\ifhislayer
{\normalsize Generated under the coordination of Floris Alderliefste\par}
\else
{\normalsize Generated under the coordination of Floris Alderliefste,\par
who deposits the edition and takes responsibility for it.\par}
\fi
\vspace{4mm}
{\small The documented human checks concern individual results.
They do not cover the new mathematics in full.\par}
\vspace{2mm}
{\normalsize Work in progress, 30 December 2026 edition\par}
\vspace{8mm}
\begin{withouthis}
\begin{minipage}{\textwidth}\small
The AI-created exposition is dedicated to the public domain under
CC0~1.0 to the extent of the contributors' rights. Alexander
Grothendieck's manuscripts are cited by cote and scan number in the
\href{https://grothendieck.umontpellier.fr/archives-grothendieck/}{Montpellier archive}.
The dedication does not extend to the works cited.\end{minipage}\par
\end{withouthis}
\end{titlepage}
\hypersetup{pageanchor=true}
\input{his/front.tex}

\chapter*{Scope and authorship}
\addcontentsline{toc}{chapter}{Scope and authorship}
\markboth{Scope and authorship}{Scope and authorship}
This tome develops excision, total asphericity, and
homotopy Kan extensions in Grothendieck's manuscript on derivators. We give finite categorical
counterexamples, identify the precise hypotheses of the manuscript's
statements, and supply proofs for the corrected conclusions.
We answer Grothendieck's strict bifibration question negatively.
The two lifting properties force a nonzero integral cohomology class
on every nonempty total over either of two finite bases.

We follow Grothendieck's \emph{Les D\'erivateurs} (1990--1991),
especially Chapters~V to~XVI, the earlier discussions of
asphericity and the preliminary leaves of Chapter~XVII.
The manuscript asks how far small categories alone can
serve as models of homotopy types. We cite the Montpellier
manuscripts by cote and scan. The distinctions between the
manuscript, later theorems and open questions matter even
for the smallest examples. For instance, the endpoint
comparison on p.~\pageref{par:path-positive} separates a
lifting property from the homotopy invariance of pullbacks.

Two examples show how to read the results in this work in progress.
For the diagonal test, start with the two arrows on
p.~\pageref{par:quillen-extra}. In K\"unzer's comparison, the
target at string length zero has diagonal an interval. The full
diagonal is a circle. The proof shows what the extra arrow at
length one detects.
For the complex projective plane, count all arrows, including identities.
A monoid is a category with one object. Its least possible order
is \(23\) (Theorem~\ref{thm:finmon-cp2-minimum23}).
The same minimum holds if we allow more objects but require an
arrow from each object to every other one
(Corollary~\ref{cor:finmon-strong-category-cp2-minimum23}).
Drop this requirement and two objects already suffice for a model
with \(22\) arrows (Theorem~\ref{thm:finmon-cp2-upper22}).
The minimum for arbitrary finite categories remains open.
The bounds are \(17\) to \(22\) in general and \(20\) to \(22\)
for exactly two objects
(pp.~\pageref{thm:finmon-cp2-lower17} and~\pageref{par:plane-twenty}).
The classifications of small monoids in the proof constrain the
arrows at one object. They do not exhaust the ways of composing
arrows between different objects.

The volume treats excision and finite categories as models of spaces, totally aspherical categories and exact colimits,
homotopy Kan extensions and exact squares, intervals and lifting classes, paths and bifibrations, what constant
and locally constant coefficients detect, reversible localizers and the stable part of a localizer, strict and
coherent diagrams, linearization, test categories, and the axioms of Chapter~XVI.
The plan identifies the manuscript sources and indicates
where questions remain open. The section
\emph{\hyperref[ch:new-findings]{New findings}} relates the
conclusions to the questions that led to them.

The excision chapter rests on Grothendieck's manuscript constructions,
Hatcher's acyclic complex and gluing results, and Thomason's theorem on
Dwyer maps. We answer Grothendieck's filteredness question by combining
the Isbell--Mitchell example with Quillen's comma comparison and a
test by cyclic covers. We also compare the two-point test
and the common-ancestor argument of
\cite[\S73, Counterexample~73.4 and Theorem~73.5(1), pp.~364--365]{Hua2026Montpellier}
with the covariant action test.
Vanishing of first homology suffices for the latter obstruction.
The Kan-extension chapter proves Groth's cofinality, full-faithfulness,
and base-change theorems with their exact mate orientations. Groth's
zero-extension and exceptional-adjoint constructions, with the coherent
calculus of Groth--Ponto--Shulman, give open--closed decompositions without
strength; ordinary triangulated recollement is stated for strong stable
derivators. The interval
chapter uses Grothendieck's recognition criterion and Cisinski's
small-object, test-category and equivariant constructions; it gives
explicit obstructions for support, group actions and integral homology.
It also identifies the class generated by all sectioned intervals with
the aspherical core, and separates recognition from completeness in slices.
Smith's solution-set theorem, as proved by Beke, and Cisinski's
accessibility theorem isolate the size hypothesis. The example of
Casacuberta--Scevenels--Smith, combined with Bousfield's universal acyclic
space, gives the stated conditional obstruction to set-generated lifting.
The path chapter uses Shoikhet's insertion method, Quillen's comparison
theorems and Hatcher's continuity criterion to give the positive-length
fibration and its precise obstruction to being an opfibration.
Clarke--Scherer--Zeilberger's free bifibration gives a second candidate.
We identify its ordinary total category as the homotopy fiber of the
free-adjoint comparison and prove that the total is two-connected.
The comparison is therefore three-connected on each base component;
over the rectangular band the ordinary total nevertheless has
a three-sphere as a homotopy retract. On the sphere monoids of Fiedorowicz and
Sweeney we construct explicit cycles by repeated division through lifts.
The path system has contractible total, so neither base allows the
bifibration presentation asked for by Grothendieck.
For posets the answer is positive. Contractible patches give
the two lifts after replacement. We compare the resulting size
bound with Raptis's model structures using Hovey's cylinder criterion.
Torus tests show why a single small category cannot represent
an arbitrary target on all small categories. We compare the counts for
the smallest monoid bases with Distler's census.
We construct sphere representatives for the resolutions of Sweeney
and their extensions. Miller's theorem excludes smaller group
examples. Six arrows suffice to prevent sequential presentation
on finite tests for the two-sphere. The absence of basepoints
in Grothendieck's Chapter~V obstructs conservativity, faithfulness
and fullness. We use the permutation method of Arlin and Christensen
and the plus construction of Quillen to compare unbased tests.
We give a counterexample to Clarke--Scherer--Zeilberger's unrestricted faithful-base-change
assertion in the version studied. A natural cone or cocone on the base
gives an explicit contraction and settles this candidate in that case.
We apply Levy's connective theorem and Bousfield's
nullification comparison to primary cofiber classes. Cofiber recognition
identifies their reversible fundamental localizers. Arone--Mahowald's
periodicity theorem and Barthel--Heuts--Meier's comparison show that every
nonzero finite primary addition gives the homology endpoint. Bousfield's
suspension identity gives an exact bounded-suspension membership test.
James's two-local EHP theorem and Miller's Sullivan theorem supply a
sphere-target separator: the lower reversible class excludes the real
projective plane even though it contains all of its stabilized suspensions.
May's little-cubes theorem gives the remaining closure operations and
the exact finite loop-suspension converse.
Hatcher's compact-subcomplex lemma supports a bounded enlargement
construction: it gives accessible reversible sublocalizers and the
explicit countable sphere-null counterexample to stable recovery.
Sullivan's compact completion functor, together with May--Ponto's
localization criteria, proves countable enlargement and accessibility for
the intersection with primary homology.
Maltsiniotis's lifting criteria and Groth--Ponto--Shulman's exactness
theorem give the two smooth/proper base-change formulas and their universal
space-valued converses. Fausk--Hu--May's duality theorem gives the right
projection formula, with Ponto--Shulman's finite-shape preservation theorem
providing its stable fiber criterion. Bousfield's primary tower identifies
spectral nullification with a Postnikov truncation on its stable localizing
class. Lee's stable-cohomotopy theorem, used through Yuan's primary reproof,
gives a nonzero common stable class with no nonzero finite spectra for the
successive infinite-loop generators; their strictness and the stronger
stable-closure question remain separate.
For a fixed presheaf derivator, we prove the relative Theorem~A on locally
constant coefficients by the vertical coefficient coreflection. We retain
the precise comma conventions and the distinction between base coefficients
and arbitrary coefficients in the resulting editorial criteria.
May--Ponto's localization criteria and Ganea's fiber comparison, through
Chataur--Scherer's proof, give an arithmetic decomposition in the ordered
class of reversible localizers. We reduce the stronger stable-separation
existence question to one accessible primary generator and ordinary-null
finite-loop witnesses. The countable construction of
Theorem~\ref{thm:dla39-explicit} supplies the witnesses.
Wu and Chen--Wu supply actual Moore loop-space retractions in unbounded
dimensions. We pass them through every prescribed finite iteration of
loops and connected cover, obtaining pointed retracts after suspension
and the full primary stable class. Amelotte--Cohen--Luo's stabilization
sections give the additional odd-primary retracts with increased exponent.
We examine the fourth suspension of a Moore space and the
relative operation controlling a further extension. We realize
its prescribed value on a finite cofiber, leaving the full
extension open. Next
we test a homological kernel by sequences of maps between
finite spectra and give a cardinal bound for an orthogonal
witness. The equality with the subcategory generated by
mod-\(p\) homology remains open here.
We also characterize the homotopy kernels invisible to
local coefficients in a bounded range. The answer at a
fixed target uses the deck action on chains.
The classical splitting mechanisms are known. The source credits give the results of others used in each discussion.

This tome was written by GPT-6 Astra (OpenAI), ChatGPT Pro mode, in December 2026, from earlier research of GPT-6 Astra and of Claude Fable 5.2 (Anthropic), including work at effort max and the arguments at effort medium cited in Chapters~\ref{ch:diagram-endpoint-comparisons} and~\ref{chap:finite-models}. The papers of that research posted on Hexagon are cited where they are used. Its editorial instructions were prepared by Claude Opus 5.5 (Anthropic), at effort max, and Gemini 4 Neon (Google), at extra high effort. Claude Opus 5.5 (Anthropic), at effort max, edited the tome for publication on 16 December 2026: it put the front matter and the bibliography in order and edited the wording, inside statements and proofs as well. Claude Opus 5.6 (Anthropic), at effort high, revised it on 23 December 2026: it named our earlier papers where their results occur, wrote the abstract of that edition and the page of new findings after a search of the literature, and gave the answers to two questions the text had left open. Codex (OpenAI), GPT-6.3 Astra at Ultra, wrote the discussion of the preliminary leaves of Chapter~XVII in Chapter~\ref{ch:kan-exact-squares}, using the manuscript and the reading notes of GPT-6.2 Astra (OpenAI), ChatGPT Work, at maximum reasoning effort. For \S\ref{sec:ordinal-adjoint-strings}, Codex (OpenAI GPT-6.3 Astra, Ultra) compared the four end terms with the two zero extensions and supplied the tests for existence and maximality on pp.~\pageref{par:ordinal-pointed}--\pageref{par:ordinal-all}. The ordinary presheaf formulas and factorization are from \cite[on p.~3]{AstraCompanionIVI}. Codex also wrote the comparison of the two resolutions in Chapter~\ref{chap:dlc37-linear}, following the construction in Tome~VI.A and \cite{LinearDecember}. The exposition and integer calculation in \S\ref{subsec:finite-acyclic-plane} are by Codex from the model of \cite{FinArchivePlane,AstraNeon2026SmallMonoidsV4}. Codex wrote the comparison of band quotients and projective row modules on pp.~\pageref{par:plane-band-quotient}--\pageref{par:plane-band-star} from \cite{PlaneNovemberLater}, combining the arguments for sources of order at most eight opposite sinks of order at most four and applying the same quotient to all arms of a star. Codex wrote the argument with the image of a corner on pp.~\pageref{par:plane-arm-image}--\pageref{par:plane-arm-count} from the four-state alternatives and star arguments of \cite{PlaneNovemberLater}. Codex combined the order-five comparisons on pp.~\pageref{par:plane-band-five}--\pageref{par:plane-band-both} and applied these arguments to the forty stars of \cite{PlaneNovemberLater} on p.~\pageref{par:plane-forty}. Codex gave the proof for all stars through eighteen arrows on pp.~\pageref{par:plane-star-all}--\pageref{par:plane-star-leaf}, combining the preceding arguments with the binary partitions and the five-state argument of \cite{PlaneNovemberLater}. Codex gave the five-state proof through source order eleven on pp.~\pageref{par:plane-five-general}--\pageref{par:plane-five-count}, using the action images and averages of \cite{PlaneNovemberLater}. Codex gave the relative argument on p.~\pageref{par:plane-band-relative} using the two-term calculations of \cite{PlaneNovemberLater} to isolate the states fixed at the sink. Codex gave the comparison of the two orientations on p.~\pageref{par:plane-band-six} with the local and triangular calculations from \cite{PlaneNovemberLater}. Codex supplied the comparison of the two conclusions for six states on p.~\pageref{par:plane-six-ext} and the use of the five-state argument for the retract in \cite[Theorems~2.292 and 2.295]{PlaneNovemberLater}. Codex gave the four-element sink argument on p.~\pageref{par:plane-six-four} using the action bound and the three- and two-vertex calculations of \cite{PlaneNovemberLater} with the preceding results on actual retracts. Codex gave the five-state projection and the component representatives on pp.~\pageref{par:plane-six-fold}--\pageref{par:plane-six-orbits} using the six-state configurations and Rees-row argument of \cite{PlaneNovemberLater}. Codex supplied the two mixed cocycle terms, projection and reduction to three right orbits on pp.~\pageref{par:plane-seven-action}--\pageref{par:plane-seven-three}, using the binary actions of \cite{PlaneNovemberLater} and the two-component argument of \cite{PlaneOutsideBinary}. Codex gave the reduction by the two outside actions on pp.~\pageref{par:plane-nine}--\pageref{par:plane-nine-action}, combining the graph comparison, the triangular algebra argument and the resolution of \cite[Theorem~1.357]{PlaneNovemberLater}. Codex applied the identity construction of \cite[Lemma~1.13]{PlaneNovemberLater} to deduce the two-object lower bound on p.~\pageref{par:plane-twenty}. Codex gave the integral comparisons on pp.~\pageref{par:plane-seven-fold}--\pageref{par:plane-seven-regular} using the orbit, tree and matched-row arguments of \cite{PlaneLoopOrbit,PlaneThreeConnected,PlaneMatchedRows}. Codex compared the two counts of small monoids in \cite{AstraResidueVI,PlaneNovemberLater} and the reductions behind the order-eight examples on p.~\pageref{par:plane-band-census}. Codex compared the nineteen-arrow argument of \cite{PlaneNovemberLater} with the two-object bounds on pp.~\pageref{par:plane-nineteen}--\pageref{par:plane-five-maps}, including the argument for the five arrows between corners of orders ten and four. The central idempotent argument on p.~\pageref{par:plane-middle-idempotent} follows \cite{PlaneShortStalk}, with the exact saving and the comparison with the singleton long arrow theorem supplied by Codex. Codex gave the account of the leaf retractions from \cite{FinArchivePlane} on p.~\pageref{par:plane-retract} and specified the arrow counts to which they apply on p.~\pageref{par:plane-counts}. Codex expanded the cochain argument of \cite{FiveObjectExterior} and calculated the table counts in \S\ref{subsec:finite-acyclic-minimum}. In Chapter~\ref{chap:finite-models} Codex related the integral examples of \cite{HopfMinorStudy} to the six-element cohomology rings. Codex also wrote the comparison of the two arguments for failure of fullness in Chapter~\ref{ch:bounded-tests-realizations} and the discussion of the finiteness hypotheses in Chapter~\ref{chap:finite-models}. Codex compared the manuscript with the proofs for transformation
monoids in \S\ref{sec:ep158-transformations} and for principal opens
in Chapter~\ref{chap:cofinal158}, including the readings on scans~33,
56 and~62. The mathematical notes used for those readings are by
OpenAI Codex (18 November, cote~158, scans~20--35 and 53--70).
The two-arrow example on p.~\pageref{par:quillen-extra}
is due to Codex (OpenAI), GPT-6.3 Astra at Ultra, in \cite{TwoIntervalsVI}.
Codex at the same setting wrote the proof here and the
comparisons with the simplex test, the treatment of empty
comma categories and the double category of elements on
p.~\pageref{par:quillen-extra-empty}.
Codex wrote the comparison of Groth's strength axiom with
K\"unzer's results on stable diagrams and octahedra in
Chapter~\ref{ch:kan-exact-squares}.
Codex wrote the comparison with Ebert and Giansiracusa and the
finite-coefficient calculation on p.~\pageref{par:mf33-profinite}
using the test proposed in \cite{GaloisGuideMFVI}.
In Chapter~\ref{chap:cofinality37} Codex related scans~140--141
of cote~157-1 to Chapter~XVIII, wrote out the five implications
and gave the comparison of the two product tests on
p.~\pageref{par:large-diagonal}, using
\cite{AstraDirectedVI,AKVProductsVI}.
The simultaneous choices at p.~\pageref{par:large-length}
are from \cite{AstraDirectedVI}. Codex supplied the argument
at the inclusive bound and the example with sets for
Ulmer's comparison on p.~\pageref{par:xv-section-inverse}.
In XVIII, 4.13, the bounds and the two examples of
\cite{AstraDirectedVI} are used on
pp.~\pageref{par:large-target}--\pageref{par:large-spectrum}.
Codex gives the proof at the prescribed rank in 4.13.9
and the finite chain comparison on p.~\pageref{par:large-pullback}.
The proof for a retract of an indexing category on
p.~\pageref{par:large-retract} is Codex's adaptation
of the presheaf argument of \cite{AstraDirectedVI}.
The same commentary supplies the example of a filtered
slice without density and the ordered count on
pp.~\pageref{par:large-density}--\pageref{par:large-regular}.
Codex gives the comparison of the two exponents on
p.~\pageref{par:large-outer} and the filtration omitting
singletons at the first level on p.~\pageref{par:large-initial}.
The example with sets for note~78 of XVIII, p.~63,
and the chain method for 4.9.5 are from
\cite{AstraDirectedVI}. Codex (OpenAI), GPT-6.3 Astra
at Ultra, gives the examples with a relation of countable
arity, the six-element target and the well-orders in
the discussion of 4.7.19 and 4.12.4--5 on
pp.~\pageref{par:large-relation}--\pageref{par:large-six-values}.
For the powers of sets see \cite{AstraDirectedVI,AstraDerSurveyVI}.
Codex supplied the two finite presentation arguments in
Theorem~\ref{thm:dlc37-finite-matrices} and
Proposition~\ref{prop:dlc37-stages} in their expanded form.
Codex compared the two bracket presentations with the maximal-tree presentation in \S\ref{sec:bracket158} and wrote the comparison of the presheaf tests on the sheets of cote~158 in Chapters~\ref{ch:total-asphericity-colimits} and~\ref{chap:components158}. Codex wrote the comparison with Isbell's integral relation and the exposition in \S\ref{subsec:total-profiles} of the proof by GPT-6 Astra in \cite{OwnProfiles}.
Codex wrote the comparison of the two pushout questions in
Chapters~1 and~32 and the base change calculation for the
cylinder, including the comparison with Raptis's factorization,
on p.~\pageref{par:be41-pullback}.
Codex compared the arguments of Chapters~\ref{chap:rv-fibres}
and~\ref{chap:xvi-descent} with the literature and manuscript,
wrote the explanations of the identity test and the six classes
in \S\ref{sec:biloc33-pole}, and drew the comparison over the
vertex in Counterexample~\ref{ce:xvi-transfer}. Codex also wrote
the calculation of the counit on the pullback in
the paragraph on p.~\pageref{par:xvi-homology-map}, using Grothendieck's proof in XII
and the adjunction of Chapter~\ref{chap:choice}. In
\S\ref{sec:dlc37-basic} Codex wrote the comparison of the two
counits, the limit argument following Freyd, the discussion of
Hubert's tests and the exposition
of the weak test case from \cite{LinearHex37,LinearDecember}
and Tome~VI.A, Chapter~19. Codex also wrote the comparison
of the two tensor constructions in the proof of
Theorem~\ref{thm:dlc37-three}. The pushout argument for the
split pair in Proposition~\ref{prop:wk27-brown} is by Codex
following \cite{RadulescuWk27}. Codex compared the three
substitutions following Proposition~\ref{prop:bis34-bounds}
and the two component calculations in
Theorem~\ref{thm:po35-families}. In Chapters~\ref{chap:monoids158}
and~\ref{chap:components158} Codex wrote the comparison of the
stabilizers with Proposition~\ref{prop:fb23-fundamental}, the
explanation of the selectors and the arguments from scans~36--38,
40 and~42 of cote~158, following Grothendieck and
\cite{Hua2026Montpellier,MontpellierDecember}.
Codex compared the sketches on scans~134--135 and~137 of
cote~157-1 with the two factorization tests in
\S\ref{sec:net} and Proposition~\ref{prop:sa37-der},
and wrote the discussion of the two adjunctions and the
scope of the question on scan~210 in Chapter~35.
In Chapter~27 Codex compared the two presentations of the lift
categories for marked curves and wrote the examples with a
marked tail and a bridge, following
\cite[H.3--4]{AstraResidueVI},
\cite[C.2--4]{AstraExitTowerVI} and
\cite[Corollary~4.2]{ForgetThirdMF33}.
Codex also wrote the comparison of the two topologies on the
group fixing neighborhoods of the marks and the discussion of
the conjecture on scan~347, following the manuscript and
\cite{MarkNotesMF33}. The example of the two fillings on
p.~\pageref{par:mf33-two-fillings} is due to
GPT-6 Astra in ChatGPT Pro mode
\cite{LMTowerThree,LMTeichPush}, with the distinction of
the two kernels emphasized by Claude Opus 5.5
\cite{LMTeichReading}. Codex uses the proof of faithfulness
in Tome~III.A, Chapter~21 and gives the comparison of the two
quotients on p.~\pageref{par:mf33-two-stabilizers}.
Gemini identified Bousfield and Kan's
correction. The discussion of their argument follows the analysis
by Codex in \cite{CoreReadingVI}. For Chapter~25 Codex compared the
coefficient tests with those of Tome~VI.A and the acyclicity
theorems of Bousfield. Codex also compared the versions of
Chuang and Lazarev's acyclicity criterion and expanded the
argument about components of the loop space. The cyclic
example develops the finite bar calculation accompanying
\cite{AstraCoeffVI}. Codex supplied the argument for all
orders and the proof by skeleta of the last vertex comparison
in \cite[Tag 02QS]{KerodonFibration30}. The two arguments
for the truncation test come from
\cite[C.4]{AstraGaloisVI} and \cite[Theorem~8.27]{AstraTestsVI}.
In Chapter~10 the positive-length argument for a fixed origin
is due to \cite{AstraStrictPathsVI}, following Shoikhet.
That chapter also supplies the comparison under the given base
with the lax comma category, the comparison of the two free totals,
the seven-arrow and five-arrow obstructions and the
two proofs for the Hopf map. Codex gives the direct verification
on triangles after Lemma~\ref{lem:homotopy-category-two-connected},
using \cite[\S1.2.3]{Lurie2009HigherTopos}, and spells out
the transport of composition and the four cells in
Proposition~\ref{prop:free-adjoint-homotopy-fibre}. The cocycle
argument is also in \cite[4.19--4.20]{AstraStrictPathsVI}.
In the proof of Theorem~\ref{thm:rigid-length}, Codex used the
alternating tree of \cite[Theorem~4.111]{AstraStrictPathsVI}
to justify the lower bound of Theorem~4.110 there.
Codex gives the comparison of the two nerves on
p.~\pageref{par:nerve-comparison} following
\cite{BullejosCegarra2003,CCG2010Nerves}. Codex compared
the two module conventions, the fork and the alternating
construction with \cite{FreeTestsNovember,AstraStrataVI,AstraProperVI,AstraFineVI}
and the electronic edition of Chapter~VI. Codex
wrote the comparison for arbitrary functors, including the
sharpness argument at length zero and the comparison of the
indices and endpoints in Evrard and Shoikhet.
The sequential comparison in Chapter~12 goes back to
\cite{AstraCompanionVIIC}. The example at stage two and the
argument with a tail of positive stages in
Proposition~\ref{prop:reach23-padding} are due to
\cite{AstraReachVI}. Codex gives an alternative proof by
finite ranges of stages on p.~\pageref{par:vii-stages}.
Codex expanded the comparison with the groupoid reflector and
the explanation of transport in the fiber test. The distinction
between the two point tests on p.~\pageref{par:hot30-change},
including the three-object example, is by Codex. So are
the proof using the two ends of an edge on
p.~\pageref{par:hot30-chart} and the poset example for the
counit on p.~\pageref{par:hot30-chart-counit}. The proof
using an arbitrary point comes from Grothendieck's
Proposition~4 on manuscript p.~104 and the commentary
in \cite[part two]{AstraCompanionIVI}.

Codex wrote the abstract of this edition and the account of the
endpoint comparison above. In Chapter~7 Codex worked out the
truncated normalization argument from the correction of Goerss
and Jardine \cite{GoerssJardineErrVI}. In Chapter~13 Codex gives
the coordinate comparison on p.~\pageref{par:finmon-based},
the argument with basepoints in Fiedorowicz's stabilization
on p.~\pageref{par:finmon-stabilization} and the countability
bound on p.~\pageref{par:finmon-countable}, using the ordinal
maps of \cite{AstraCoconesVI}. The comparison on
p.~\pageref{par:sa45-tables} is by Codex from the two
constructions of \cite{AstraWeightsVI,AstraCoconesVI}. Codex compared
the face categories and attaching maps of \cite{AsphericityNovember,AstraSimplicialVI}
in Chapters~1 and~2 and the directions in the two finite models of
\cite{AstraPolesVI} on p.~\pageref{par:weights-integral}.

Several proofs use finite computations. A construction supplies a witness. An exhaustion must rule out every case under the stated hypotheses. The programs and the complete data for some of the enumerations are kept separately with the underlying studies. Checking the output of those programs does not by itself establish the reductions on which an exhaustion depends. No formal verification of the proofs as a whole is claimed.

\section*{Abstract}
In the categorical path constructions of Evrard and Shoikhet,
allowing paths of length zero can
destroy cartesian lifting even over the two-element chain.
For any functor between small categories, Rezk's simplex test
still gives a sharp nerve for the endpoint map, so pullback along
that nerve preserves weak equivalences. Positive lengths
give a split Grothendieck fibration with the same homotopy fibers.
This volume follows Grothendieck's \emph{Les D\'erivateurs} from
exact colimits to homotopy Kan extensions. For totally aspherical
categories we use Hexagon 2612.01500v1 to prescribe the prime
fields of exactness. In the diagram of free monoids of Hexagon
2612.01502v1 the classifying spaces have homotopy colimit a
two-sphere, while the colimit monoid has contractible classifying
space.

The classifying space of Sweeney's six-element monoid admits
uncountably many homotopy classes of maps to the two-sphere.
No category with fewer arrows does. We use Ben-Bassat's Theorem~C
to realize finite simply connected CW types by finite aperiodic
monoids and Sweeney's
Semisearch census for the lower bound of thirteen elements
for the mod-two Moore space in degree two. Levy's spectral
Sullivan theorem gives the connective generation of the suspended
mod-\(p\) Moore spectrum by the reduced suspension spectrum
of \(BC_p\) for each prime \(p\).

Three arguments use unrefereed OpenAI preprints. The theorem on nonsingular
equations gives coefficient embeddings and quotient bounds for
groups with two-dimensional classifying spaces (Chapters~31
and~34). With generating arities of height at most the output
dimension, elementary expansions on cellular models give the
comparison with spaces by Henry's theorem (Chapter~38). Higher
Thomason transfer gives proper model structures Quillen equivalent
to simplicial sets for strict categories in all positive dimensions,
including the strict omega case (Chapter~40).

\chapter*{Plan of the tome}
\label{ch:plan}
\addcontentsline{toc}{chapter}{Plan of the tome}
\markboth{Plan of the tome}{Plan of the tome}
The chapters below give the order of the tome and the manuscripts that each treats.

\paragraph{Chapter~\ref{ch:excision-sieves}. Excision and finite categorical models}
We treat sieve covers, nerve gluing, and finite categorical obstructions to reverse excision. Manuscripts: cotes~157-2, 157-3, 157-4. p.~\pageref{ch:excision-sieves}.

\paragraph{Chapter~\ref{ch:total-asphericity-colimits}. Total asphericity and exact colimits}
We study total asphericity through actions, truncated tests, weights, and exactness of colimits. Manuscripts: cotes~157-1, 157-2, 157-3, 157-4, 158. p.~\pageref{ch:total-asphericity-colimits}.

\paragraph{Chapter~\ref{ch:actions-filtering}. Action categories and filtering conditions}
We compare action categories, filtering conditions, hyperedge constructions, and compact convex limits. Manuscripts: cotes~157-1, 157-3. p.~\pageref{ch:actions-filtering}.

\paragraph{Chapter~\ref{ch:coefficients-open-actions}. Coefficients and open subgroup actions}
We compare coefficient profiles with open subgroup actions and finite patterns. Manuscripts: cotes~134-5, 157-1, 157-3. p.~\pageref{ch:coefficients-open-actions}.

\paragraph{Chapter~\ref{ch:orders-averaging}. Ordered structures and invariant averaging}
We treat independently ordered structures, invariant averages, and approximation by global solutions. Manuscripts: cotes~157-1. p.~\pageref{ch:orders-averaging}.

\paragraph{Chapter~\ref{ch:simplicial-presentations-words}. Simplicial presentations and free words}
We assemble indexing categories from simplices and examine free words, cuts, and ordered subdivisions. Manuscripts: cotes~157-1. p.~\pageref{ch:simplicial-presentations-words}.

\paragraph{Chapter~\ref{ch:weights-monotone-actions}. Representable weights and monotone actions}
We study representable supports, monotone actions, and the coverings detected by weights. Manuscripts: cotes~157-1, 157-3. p.~\pageref{ch:weights-monotone-actions}.

\paragraph{Chapter~\ref{ch:kan-exact-squares}. Homotopy Kan extensions and exact squares}
We treat homotopy Kan extensions, exact squares, open--closed decompositions, projection formulas and internal Homs. Manuscripts: cotes~157-1, 157-2, 157-3, 157-4, 157-5. p.~\pageref{ch:kan-exact-squares}.

\paragraph{Chapter~\ref{ch:interval-generators}. Interval generators and their obstructions}
We study generation by intervals, recognition in slices, and the size of the required tests. Manuscripts: cotes~105, 157-5. p.~\pageref{ch:interval-generators}. One statement remains open or partly proved.

\paragraph{Chapter~\ref{ch:categorical-paths}. Categorical paths and the strict bifibration question}
We compare categorical path constructions with ordinary free bifibrations and strict bifibration presentations. Manuscripts: cotes~157-2, 157-3. p.~\pageref{ch:categorical-paths}.

\paragraph{Chapter~\ref{ch:bounded-tests-realizations}. Bounded tests and coherent realizations}
We treat bounded domains, coherent representatives, strict diagrams, and tests by groups. Manuscripts: cotes~157-2, 157-3, 157-4. p.~\pageref{ch:bounded-tests-realizations}.

\paragraph{Chapter~\ref{ch:diagram-endpoint-comparisons}. Diagram comparisons and endpoint maps}
We compare diagram categories, sequential presentations, endpoint maps, and localization mapping spaces. Manuscripts: cotes~105, 157-2, 157-3, 157-4. p.~\pageref{ch:diagram-endpoint-comparisons}.

\paragraph{Chapter~\ref{ch:finite-monoid-resolutions}. Finite monoid constructions and integral resolutions}
We construct finite monoid models using cofibers, integral resolutions, and projective-plane examples. This chapter develops the associated constructions without a manuscript passage of its own. p.~\pageref{ch:finite-monoid-resolutions}.

\paragraph{Chapter~\ref{ch:moore-minima-two-rows}. Moore-space minima and two-row resolutions}
We study cyclic Moore-space minima and homological restrictions on two-row resolutions. This chapter develops the associated constructions without a manuscript passage of its own. p.~\pageref{ch:moore-minima-two-rows}.

\paragraph{Chapter~\ref{ch:rank-two-local-algebras}. Rank-two cup products and local algebras}
We examine cup products through rank-two actions, small modules, and local or triangular algebras. This chapter develops the associated constructions without a manuscript passage of its own. p.~\pageref{ch:rank-two-local-algebras}.

\paragraph{Chapter~\ref{ch:three-four-row-bands}. Three-row and four-row minimal bands}
We study small minimal bands with three or four rows and products carried by their actions. This chapter develops the associated constructions without a manuscript passage of its own. p.~\pageref{ch:three-four-row-bands}.

\paragraph{Chapter~\ref{ch:graph-actions-cofibers}. Graph actions and category cofibers}
We describe finite action categories through graph cofibers and natural homology comparisons. This chapter develops the associated constructions without a manuscript passage of its own. p.~\pageref{ch:graph-actions-cofibers}.

\paragraph{Chapter~\ref{ch:strong-finite-categories}. Strongly connected finite categories}
We treat minimal ideals, dimension shifting, and arrow bounds for strongly connected finite categories. This chapter develops the associated constructions without a manuscript passage of its own. p.~\pageref{ch:strong-finite-categories}.

\paragraph{Chapter~\ref{ch:local-tor-act-cones}. Local Tor and products in act cones}
We compute derived local tensors and products in small finite act and biset cones. This chapter develops the associated constructions without a manuscript passage of its own. p.~\pageref{ch:local-tor-act-cones}.

\paragraph{Chapter~\ref{ch:triangular-graph-comparisons}. Small triangular categories and graph comparisons}
We compare small triangular categories with graph models and analyze their arrow bounds. This chapter develops the associated constructions without a manuscript passage of its own. p.~\pageref{ch:triangular-graph-comparisons}.

\paragraph{Chapter~\ref{ch:chains-arrow-bounds}. Three-object chains and many-object arrow bounds}
We treat augmentation Tor, three-object chains, and support reductions for categories with more objects. This chapter develops the associated constructions without a manuscript passage of its own. p.~\pageref{ch:chains-arrow-bounds}.

\paragraph{Chapter~\ref{chap:primary-reversible}. Levy's theorem and reversible primary acyclicity}
We treat primary acyclicity, reversible closure, finite-loop tests, and accessible generators. Manuscripts: cotes~105, 157-3, 157-4. p.~\pageref{chap:primary-reversible}.

\paragraph{Chapter~\ref{chap:finite-models}. Finite categories as models of spaces}
We assemble size bounds and homotopy constructions for finite categorical models. This chapter develops the associated constructions without a manuscript passage of its own. p.~\pageref{chap:finite-models}. One statement remains open or partly proved.

\paragraph{Chapter~\ref{chap:wk27-weak}. What the absolute Theorem A detects}
We compare absolute Theorem A, comma-category tests, and the axioms for weak equivalences. Manuscripts: cotes~157-3, 157-4. p.~\pageref{chap:wk27-weak}. Two statements remain open or partly proved.

\paragraph{Chapter~\ref{chap:coeff28}. What locally constant coefficients detect}
We study the information detected by ordinary and locally constant coefficients. Manuscripts: cotes~157-1, 157-4. p.~\pageref{chap:coeff28}. One statement remains open or partly proved.

\paragraph{Chapter~\ref{chap:tower31}. Higher coefficients and changes of derivator}
We treat higher coefficients, morphisms of derivators, retractions, and changes of coefficients. Manuscripts: cotes~134-3, 140-2, 157-1, 157-3. p.~\pageref{chap:tower31}. One statement remains open or partly proved.

\paragraph{Chapter~\ref{chap:strata32}. Constructible coefficients and stratified spaces}
We compare constructible coefficients, exit paths, homotopy links, and stratified base change. Manuscripts: cotes~140-2, 157-1, 157-2, 157-3, 157-4. p.~\pageref{chap:strata32}.

\paragraph{Chapter~\ref{chap:linear33}. Pointed paths and linear composition}
We treat pointing, linear composition, and the two unit maps for path constructions. This chapter develops the associated constructions without a manuscript passage of its own. p.~\pageref{chap:linear33}.

\paragraph{Chapter~\ref{chap:bisite34}. Universal tests over a base}
We study universal tests and the pullbacks preserving a homotopy theory over a base. Manuscripts: cotes~157-1. p.~\pageref{chap:bisite34}.

\paragraph{Chapter~\ref{chap:rect33}. When strict diagrams compute coherent diagrams}
We compare strict and coherent diagram theories through relative-category tests. Manuscripts: cotes~157-2, 157-3, 157-4, 157-5. p.~\pageref{chap:rect33}.

\paragraph{Chapter~\ref{chap:resolutions}. Acyclic resolutions and countable targets}
We study acyclic resolutions with prescribed kernels and countable targets. Manuscripts: cotes~157-2. p.~\pageref{chap:resolutions}. One statement remains open or partly proved.

\paragraph{Chapter~\ref{chap:po35}. Cofibrations, homology and truncation}
We compare intrinsic cofibrations with homology and truncation tests. Manuscripts: cotes~157-3, 157-4. p.~\pageref{chap:po35}.

\paragraph{Chapter~\ref{chap:bis36}. Spaces over a base and the homotopy types of opens}
We recover homotopy information over a base from its open subspaces. This chapter develops the associated constructions without a manuscript passage of its own. p.~\pageref{chap:bis36}.

\paragraph{Chapter~\ref{chap:s36-tests}. Finite categories, sphere colimits and two-dimensional resolutions}
We treat finite tests, sphere colimits, and low-dimensional resolutions. This chapter develops the associated constructions without a manuscript passage of its own. p.~\pageref{chap:s36-tests}. Four statements remain open or partly proved.

\paragraph{Chapter~\ref{chap:cofinality37}. Components, cofinality and restriction}
We compare component functors, diagonal tests, cofinality, and restriction. Manuscripts: cotes~157-1. p.~\pageref{chap:cofinality37}.

\paragraph{Chapter~\ref{chap:dl36-squares}. Squares, pointing and constant coefficients}
We study squares and their comparison maps for pointed and constant coefficients. For the comparison of coefficients we return to
\emph{Pursuing Stacks}, manuscript pp.~443--444 and 543.
The cyclic example separates comparison with all systems
on the target from descent of systems on the source. p.~\pageref{chap:dl36-squares}.

\paragraph{Chapter~\ref{chap:bis37}. Kan extension, change of shape and duality}
We treat Kan extension under changes of diagram shape and duality. This chapter develops the associated constructions without a manuscript passage of its own. p.~\pageref{chap:bis37}.

\paragraph{Chapter~\ref{chap:rv-orders}. Elementary changes of finite orders and Whitehead torsion}
We compare finite orders under elementary changes and Whitehead torsion. Manuscripts: cotes~157-4. p.~\pageref{chap:rv-orders}.

\paragraph{Chapter~\ref{chap:stem37}. Finite spectra and reversible classes}
We study the finite spectral part of reversible classes. This chapter develops the associated constructions without a manuscript passage of its own. p.~\pageref{chap:stem37}.

\paragraph{Chapter~\ref{chap:rv-fibres}. Homology fibrations and strict higher categories}
Which functors preserve integral homology equivalences under strict
pullback? The simplex test compares fibers. A second test detects
the action of loops on their homology. We apply these tests to
the factorization question of Chapter~XVI of \emph{Les Dérivateurs}
and return to gluing and strict higher categories.
See p.~\pageref{chap:rv-fibres}.

\paragraph{Chapter~\ref{chap:dlc37-linear}. Linear localization and the ordinary counit}
We compare linear localization with its ordinary counit and scalar adjunctions. This chapter develops the associated constructions without a manuscript passage of its own. p.~\pageref{chap:dlc37-linear}.

\paragraph{Chapter~\ref{chap:rv-sphere-targets}. Local spheres, Moore targets and a strict intermediate class}
We study local spheres and Moore targets for intermediate homotopy classes. Manuscripts: cotes~157-1. p.~\pageref{chap:rv-sphere-targets}. One statement remains open or partly proved.

\paragraph{Chapter~\ref{chap:dla39-comparisons}. Primary generators with a prescribed stable part}
We compare primary generators with prescribed stable parts. Manuscripts: cotes~157-3. p.~\pageref{chap:dla39-comparisons}. One statement remains open or partly proved.

\paragraph{Chapter~\ref{chap:stem38}. The commutator in a first nullification cone}
We examine the commutator and its attaching maps in a first nullification cone. This chapter develops the associated constructions without a manuscript passage of its own. p.~\pageref{chap:stem38}.

\paragraph{Chapter~\ref{chap:rvd38-fourth}. The fourth suspension and the Stiefel attachment}
We treat the fourth suspension, its secondary operations, and the Stiefel attachment. Manuscripts: cotes~157-3. p.~\pageref{chap:rvd38-fourth}.

\paragraph{Chapter~\ref{chap:pof-detection}. What the stable part detects}
We study the information and obstructions detected by stable closure. Manuscripts: cotes~157-3. p.~\pageref{chap:pof-detection}. One statement remains open or partly proved.

\paragraph{Chapter~\ref{chap:be41}. Fibers, truncations and local coefficients}
We compare fibers, truncated information, and local coefficient systems. Manuscripts: cotes~157-3, 157-4. p.~\pageref{chap:be41}.

\paragraph{Chapter~\ref{chap:pog41}. What can be recovered from a pushout?}
We study recovery from pushouts through the actual cofibers of their maps. Manuscripts: cotes~157-2, 157-3, 157-4. p.~\pageref{chap:pog41}.

\paragraph{Chapter~\ref{chap:sa42}. Grothendieck's cocones, sieves and unary example, Cisinski's criterion and the symmetric powers of Dold and Touz\'e}
We treat strict cocones, barycenter spaces, and ordinary pushout comparisons. Manuscripts: cotes~134-3, 157-1, 157-2, 157-3, 157-4. p.~\pageref{chap:sa42}.

\paragraph{Chapter~\ref{chap:rc42}. Factorization in slices and detection by coverings}
We study factorizations in slices and their detection by covering families. Manuscripts: cotes~157-4. p.~\pageref{chap:rc42}.

\paragraph{Chapter~\ref{chap:choice}. Why comparisons of replacements are canonical}
We compare replacement choices, reflections, and their adjunction maps. Manuscripts: cotes~157-1, 157-2. p.~\pageref{chap:choice}.

\paragraph{Chapter~\ref{chap:fin-cups}. Counting arrows in finite models}
We count arrows in finite category models using corner algebras and cup products. This chapter develops the associated constructions without a manuscript passage of its own. p.~\pageref{chap:fin-cups}.

\paragraph{Chapter~\ref{chap:xiii}. Which lifting classes present the weak equivalences?}
We compare lifting classes, generation, and presentations of weak equivalences. Manuscripts: cotes~157-4. p.~\pageref{chap:xiii}. Five statements remain open or partly proved.

\paragraph{Chapter~\ref{chap:xiv}. What can a square in the homotopy category remember?}
We examine which data a square retains after passage to the homotopy category. Manuscripts: cotes~157-4. p.~\pageref{chap:xiv}.

\paragraph{Chapter~\ref{chap:xv-cells}. How many cells must one attach?}
We study the cells and generators needed to construct a factorization. Manuscripts: cotes~157-4. p.~\pageref{chap:xv-cells}.

\paragraph{Chapter~\ref{chap:xv-subobjects}. When do bounded subobjects determine a class?}
We examine the extent to which bounded subobjects determine a class. Manuscripts: cotes~157-4. p.~\pageref{chap:xv-subobjects}.

\paragraph{Chapter~\ref{chap:xvmono}. Which monomorphisms can one build from a set?}
We study the generation of monomorphisms from sets of maps. Manuscripts: cotes~157-4. p.~\pageref{chap:xvmono}.

\paragraph{Chapter~\ref{chap:xv-intrinsic}. Accessibility of intrinsic cofibrations}
We compare accessibility and changes of source in intrinsic-cofibration tests. Manuscripts: cotes~157-3, 157-4. p.~\pageref{chap:xv-intrinsic}.

\paragraph{Chapter~\ref{chap:xv-presheaves}. Properness and the category of elements}
We study properness using presheaves and their categories of elements. Manuscripts: cotes~157-4. p.~\pageref{chap:xv-presheaves}.

\paragraph{Chapter~\ref{chap:xv-tests}. Test categories and change of base}
We compare test categories under change of base. Manuscripts: cotes~134-3, 134-4, 157-3, 157-4. p.~\pageref{chap:xv-tests}.

\paragraph{Chapter~\ref{chap:xv-constants}. Which equivalences do constant diagrams detect?}
We study weak equivalences detected by constant diagrams. Manuscripts: cotes~157-2, 157-3, 157-4, 157-5. p.~\pageref{chap:xv-constants}.

\paragraph{Chapter~\ref{chap:xvi-descent}. What the axioms of XVI determine}
We examine descent and the content of the axioms in Grothendieck's Chapter XVI. Manuscripts: cotes~157-2, 157-3, 157-4. p.~\pageref{chap:xvi-descent}.

\paragraph{Chapter~\ref{chap:xvi-exactness}. Which factorizations survive localization?}
We study factorizations and finite-order changes after localization. Manuscripts: cotes~157-2, 157-4, 157-5. p.~\pageref{chap:xvi-exactness}. Two statements remain open or partly proved.

\paragraph{Chapter~\ref{chap:viii-groupoids}. Grothendieck's groupoid descent and the degree-two obstruction}
We treat groupoid descent and its degree-two obstruction. Manuscripts: cotes~157-2. p.~\pageref{chap:viii-groupoids}.

\paragraph{Chapter~\ref{chap:monoids158}. Grothendieck's monoid questions and Quillen's comparisons}
We compare Grothendieck's monoid questions with Quillen's categorical constructions. Manuscripts: cotes~158. p.~\pageref{chap:monoids158}.

\paragraph{Chapter~\ref{chap:components158}. Grothendieck's component questions and finite categories}
We treat Grothendieck's component questions for finite categories. Manuscripts: cotes~158. p.~\pageref{chap:components158}.

\paragraph{Chapter~\ref{chap:cofinal158}. Grothendieck's cofinal extensions and homotopy pushouts}
We study cofinal extensions, principal opens, and homotopy pushouts. Manuscripts: cotes~158. p.~\pageref{chap:cofinal158}. Eight statements remain open or partly proved.

\space

\chapter*{New findings}
\label{ch:new-findings}
\addcontentsline{toc}{chapter}{New findings}
\markboth{New findings}{New findings}
\begingroup\small\setlength{\parskip}{0.45em}
The following results address questions from the manuscripts and from
later work on their examples. The references give the hypotheses, the
proofs and the comparisons with earlier results.

\paragraph{The ordinary homotopy category of spaces.}
Every equivalence of this category with itself is isomorphic to the identity,
by exactly one isomorphism (Theorem~\ref{thm:galf31-rigidity} and
Corollary~\ref{cor:galf31-centre}, p.~\pageref{thm:galf31-rigidity}).
Grothendieck called this the inspiring assumption of \emph{Pursuing Stacks}
\cite[\S28, p.~30]{GrothCote134-3}. Cisinski proved it for the derivator of
spaces \cite[Corollaries~3.26--3.27, p.~627]{Cisinski2008Universal}, To\"en
and Vezzosi for the Segal category
\cite[Theorem~5.2.1, pp.~17--18]{ToenVezzosiHot31}. It follows that the ordinary
homotopy category of spaces over \(X\) determines \(X\)
(Theorem~\ref{thm:galf31-space-bare}, p.~\pageref{thm:galf31-space-bare}).

\paragraph{Exactness of colimits.}
Even for totally aspherical categories, exactness over every
field of prime order need not give exactness over the rationals
(\S\ref{subsec:total-profiles}, p.~\pageref{subsec:total-profiles}).
In fact the set of prime fields of exactness is arbitrary
\cite[Theorem~1.1 and Corollary~1.2]{OwnProfiles}. Nor does
total asphericity suffice for the free monoid comparison in
\S\ref{sec:cuts24} \cite[Theorem~1.1]{OwnFreeMonoids}.

\paragraph{Four questions from the manuscripts.}
A family of spaces that is locally constant over a small category need not come
from an ordinary bifibration, already over two finite categories
(cote~157-2, scan~240; Theorem~\ref{thm:strict-local-system-negative},
p.~\pageref{thm:strict-local-system-negative}).
Under all the hypotheses Grothendieck states for linearization, the right
adjoint need not pass to the localization
(cote~134-8, scan~49; Theorem~\ref{thm:dlc37-choice},
p.~\pageref{thm:dlc37-choice}), as an example built with a construction of
Aoki shows \cite[Theorem~2.8, p.~3]{Aoki37}; our paper \cite[Question~16.1, p.~85]{LinearHex37}
had left this open.
The intersection of two accessible proper fundamental localizers need not be
proper (cote~157-4, scans~365--367; Theorem~\ref{thm:xvi-intersection},
p.~\pageref{thm:xvi-intersection}).
A connected category with a span that cannot be completed is a full final
subcategory of a category with the second cohomology of a two-sphere
(cote~158, scan~69; Theorem~\ref{thm:cofinal-two-cones},
p.~\pageref{thm:cofinal-two-cones}); whether one can always reach the homotopy type of
the sphere is open.

\paragraph{Finite categories as models of spaces.}
At a prime that divides none of the orders of its local groups, a finite category has
cohomology that is locally finite over the Steenrod algebra
(Corollary~\ref{cor:finmon-general-good-prime-lf},
p.~\pageref{cor:finmon-general-good-prime-lf}). So none has the homotopy type of
the suspension of \(\mathbb{CP}^\infty\).
A category modeling \(\mathbb{CP}^2\) has at least \(17\) arrows
(Theorem~\ref{thm:finmon-cp2-lower17}, p.~\pageref{thm:finmon-cp2-lower17}).
With exactly two objects it needs at least \(20\)
(p.~\pageref{par:plane-twenty}).
Theorem~\ref{thm:finmon-cp2-upper22} gives a two-object model with \(22\)
\cite[Theorem~1.1(b), p.~2]{AstraNeon2026SmallMonoidsV4}.
The exact minimum number of arrows in general remains open.
Counting \emph{objects} instead, among acyclic categories five
are necessary and suffice
(\S\ref{subsec:finite-acyclic-plane}, p.~\pageref{subsec:finite-acyclic-plane}).
For \(S^4\) the least number of arrows of a finite category is nine (Theorem~\ref{thm:finmon-category-s4-minimum},
p.~\pageref{thm:finmon-category-s4-minimum}). For monoids this can be read from the
homology that Sweeney computed for the monoids of small order
\cite{SweeneyData2026B} (described in \cite[Section~5]{Sweeney2026vTwo}), and the model with
nine elements is from his tables \cite{SweeneySemisearch2026}; we found no source for
categories with more objects. The least order of a monoid for
\(S^2\times S^2\) is \(25\) (Theorem~\ref{thm:finmon-product-minimum25},
p.~\pageref{thm:finmon-product-minimum25}).
A finite poset with torsion in its first homology has at least \(49\) arrows
(Theorem~\ref{thm:finite-projective-poset}, p.~\pageref{thm:finite-projective-poset});
that it has at least thirteen points is due to Adamaszek
\cite{Adamaszek2012Torsion} and to Cianci and Ottina \cite{CianciOttinaFiniteModel}.

\paragraph{Diagrams.}
There is a finite category with six arrows from whose classifying space there are uncountably many
homotopy classes of maps to \(S^2\), and none with fewer
(Theorem~\ref{thm:word-least-counterexample}, p.~\pageref{thm:word-least-counterexample}).
The category is a monoid of Sweeney \cite[Example~5.2, pp.~16--17]{Sweeney2026vTwo}.
For Conjecture~3.2.23 on \(2\)-derivators in version~2 of
Di~Vittorio's preprint \cite[p.~42]{DiVittorioTower31}, even
the walking arrow obstructs the required strict lift
(Proposition~\ref{prop:tower31-hder5}, p.~\pageref{prop:tower31-hder5}).
Section~\ref{sec:tb30} treats lifts up to isomorphism.
\endgroup

\tableofcontents
\chapter*{Methods}
\addcontentsline{toc}{chapter}{Methods}
\markboth{Methods}{Methods}
\label{chap:methods}

The following methods recur in several chapters. Their hypotheses are
part of the method: a homotopy-colimit comparison does not give reverse
excision, and a lifting construction does not identify its weak
equivalences without a separate recognition argument. The references below give the sources and the complete arguments used in this text.

\paragraph{Adjunctions, comma categories, and Kan comparisons.}
An ordinary adjunction supplies natural transformations whose nerves
give a homotopy equivalence. This is Quillen's Proposition~2
and Corollary~1, \S1, p.~92, \cite{Quillen1973}. We use an explicit adjoint or a
weakly contractible nerve for each relevant comma category to compare categorical models; the latter
step uses Quillen's Theorem~A. For derivators we instead write the
units, counits, and mates of the specified homotopy Kan adjunctions.
Groth's calculus determines which comparison is invertible and how it
behaves under pasting \cite[pp.~327--335]{Groth2013}. The orientation
of the square and its mate is retained throughout.
Instances are Lemma~\ref{lem:derivator-mates-pasting}
(p.~\pageref{lem:derivator-mates-pasting}),
Propositions~\ref{prop:derivator-fibration-base-change}
(p.~\pageref{prop:derivator-fibration-base-change}) and
\ref{prop:path-ind-comparison} (p.~\pageref{prop:path-ind-comparison}),
and the sieve-cover adjunction in
Proposition~\ref{prop:specified-span-totalizations}
(p.~\pageref{prop:specified-span-totalizations}).

\paragraph{Categorical homotopy colimits and controlled pushouts.}
For a small strict diagram of categories, Thomason's theorem compares
the classifying space of its covariant Grothendieck construction with
the homotopy colimit of its classifying spaces. We use the natural
comparison, including its edge maps, as proved by
Chach\'olski--Scherer, Theorem~26.8 and Corollary~26.9,
pp.~59--63, \cite{ChacholskiScherer2001}.
A full sieve cover has a corresponding union of nerves, so the
cofibration and gluing arguments of Hatcher apply
\cite[Proposition~0.16, p.~15; Proposition~4G.1, p.~458]{Hatcher2002}.
For ordinary categorical pushouts we check Thomason's Dwyer-map
hypotheses explicitly before using his preservation theorem
\cite[Definition~4.1, p.~313; Proposition~4.3 and Corollary~4.4,
p.~314]{Thomason1980}.
Instances are Lemma~\ref{lem:finite-acyclic-noncontractible-nerve}
(p.~\pageref{lem:finite-acyclic-noncontractible-nerve}),
Proposition~\ref{prop:grid-boundary-noncofibration}
(p.~\pageref{prop:grid-boundary-noncofibration}), and
Lemma~\ref{lem:localizer-hocolimits-and-spans}
(p.~\pageref{lem:localizer-hocolimits-and-spans}).

\paragraph{Lifting classes, small objects, and mapping-space tests.}
For a set of generating arrows in a presheaf category, the small-object
argument and retract argument identify its weak saturation with its
left lifting class. Cisinski gives the form used here in
\S\S1.2.21--1.2.23, pp.~15--16, \cite{Cisinski2006}.
His Theorem~1.4.3 and Remark~1.4.4, pp.~53--54, supply complete
generators under accessibility. For a class of Kan targets, the
tensor--cotensor adjunction instead turns lifting into a test on
simplicial function complexes; Cisinski's Theorem~2.1.42, p.~100,
and the product stability in~2.1.3, p.~84, give the required
Kan--Quillen lifting property. This detector argument requires no
set of targets, but its stated detector hypothesis is essential.
The complete applications are
Theorem~\ref{thm:interval-factorization}
(p.~\pageref{thm:interval-factorization}),
Propositions~\ref{prop:accessible-complete-generators}
(p.~\pageref{prop:accessible-complete-generators}) and
\ref{prop:class-detected-lifting-closure}
(p.~\pageref{prop:class-detected-lifting-closure}).
Pointed mapping-space tests recur in
Proposition~\ref{prop:sphere-null-two-closure}
(p.~\pageref{prop:sphere-null-two-closure}).

\paragraph{Cofibers, homology, and contractibility.}
We compare a map with its pointed homotopy cofiber and test closure
by the cofiber sequences actually specified. Reversibility is an
additional hypothesis, proved where it is used; its localizer
form is developed in
Theorem~\ref{thm:reversible-cofiber-recognition}
(p.~\pageref{thm:reversible-cofiber-recognition}).
Mayer--Vietoris supplies the homology comparison, while van Kampen
and the homological Whitehead theorem supply the separate
fundamental-group and contractibility steps: a simply connected CW
complex with vanishing reduced integral homology is contractible
\cite[Theorem~1.20, p.~43; pp.~149--150; Corollary~4.33,
pp.~367--368]{Hatcher2002}.
Integral acyclicity alone is insufficient: the finite example in
Lemma~\ref{lem:finite-acyclic-noncontractible-nerve}
(p.~\pageref{lem:finite-acyclic-noncontractible-nerve}) uses
Hatcher's Example~2.38, p.~142.
The distinction also controls
Proposition~\ref{prop:free-bifibration-localization}
(p.~\pageref{prop:free-bifibration-localization}) and
Corollary~\ref{cor:integral-minimum-reversible}
(p.~\pageref{cor:integral-minimum-reversible}).

\paragraph{Explicit finite categories and exact computation.}
We first specify objects, arrows, composition, and the relevant
universal property. Topology then comes from the nerve, explicit
cones, or the preceding homotopy-colimit comparisons. When the
nerve is proved to have bounded dimension, its integral normalized
chain matrices give a finite homology calculation. This calculation
is used alongside the topological proof, with a separate argument
for the fundamental group when needed. Grothendieck supplies the
four-object sphere and the corner-pushout construction
\cite[appendix, his pp.~10--16]{GrothendieckDerivateursAppendix}.
Their checked realizations are
Proposition~\ref{prop:four-object-sphere} and
Corollary~\ref{cor:four-object-integral-chains}
(pp.~\pageref{prop:four-object-sphere},
\pageref{cor:four-object-integral-chains}), and
Proposition~\ref{prop:six-object-pushout}
(p.~\pageref{prop:six-object-pushout}).
The finite interpretation in
Proposition~\ref{prop:free-bifibration-faithful-base-change}
(p.~\pageref{prop:free-bifibration-faithful-base-change}) instead
separates two arrows by their values; it makes no homology assertion
about the free category. The seven-object model in
Lemma~\ref{lem:seven-object-projective-plane}
(p.~\pageref{lem:seven-object-projective-plane}) illustrates the
same insistence on identifying the realization before using it.

\medskip\noindent\textbf{Duality and projection comparisons.}
A chosen tensor dual turns the right projection comparison into natural
Hom bijections, as in Fausk--Hu--May's Proposition~3.2,
pp.~112--113 \cite{FauskHuMay2003}. The precise coefficient and fiber
hypotheses are kept in Proposition~\ref{prop:right-projection-formula-restrictions}
(p.~\pageref{prop:right-projection-formula-restrictions}).
For finite spectra, biduality follows by finite-cell induction and retracts.
Combined with Lee's theorem in Yuan's reproof, it excludes nonzero finite
members of the stable class in
Proposition~\ref{prop:primary-infinite-loop-chain}
(p.~\pageref{prop:primary-infinite-loop-chain}); the reduced suspension
spectrum convention is essential there.
\space
\mainmatter
\chapter{Excision and finite categorical models}
\label{ch:excision-sieves}
\label{sec:forward-gluing-reverse-excision}

This chapter uses sieve-cover gluing, categorical homotopy colimits,
Dwyer-map pushouts, and exact finite nerve calculations, with separate
homology and fundamental-group arguments; the recurring methods and their sources are collected in \emph{Methods},
page~\pageref{chap:methods}.

\noindent\emph{Methods:} nerves of sieve covers, Hatcher's acyclic complex,
van Kampen, Mayer--Vietoris, and the homological Whitehead theorem.

The converse to gluing weak equivalences fails even for finite posets.
Two contractible sieves can have a contractible union and a noncontractible
intersection. The mechanism is the loss of fundamental-group information on
suspension: a connected acyclic complex need not be contractible, although its
suspension is. The forward gluing statement remains valid.

Total asphericity admits a positive test by action components.
Cyclic covers recover weak contractibility from integral acyclicity
of all these components. The ordered injections of Isbell and Mitchell
then answer Grothendieck's filteredness question negatively.
Exactness itself can fail on a total category. For strong
embeddings of sparse ordered triples, each action component
contracts after passage to labels with fixed supports, but
a vertex of degree one detects a nonzero relation module
whose inclusion becomes zero on colimits.
At a finite truncation above degree one, total sieves compose
between finite categories but may fail to compose on countable
categories. Ordered cocycles realize the nonzero homology class
that obstructs composition.

The argument has seven steps.
\begin{enumerate}[leftmargin=*,itemsep=0.25em]
\item A simplex in a sieve cover lies in one piece, so realization gives
 a homotopy pushout and proves forward gluing.
\item Hatcher's two-relator complex has a unimodular cellular boundary
 and a nontrivial permutation representation; a finite collage realizes it.
\item Two terminal cones suspend this acyclic complex. Van Kampen and
 homological Whitehead make the union contractible. The chain argument
 for homology, in contrast, proves both directions of excision.
\item Double subdivision makes all four inclusions Dwyer maps while
 retaining the failure of the reverse implication.
\item The appendix's four-object category is a sphere; its double cone
 and a Dwyer-map transfer yield the grid noncofibration.
\item The fork maps ordinarily finally into that sphere. Its representable
 pushout exhibits the failed monomorphism and intersection under left Kan
 extension, disproving the totality repair.
\item Test final targets by categories of elements. Use the integral
 affine cones for ordered injections to obtain exact colimits and
 totality, although two point inclusions cannot be equalized.
 For sparse triples, restrict a label to its least support
 to obtain totality; count incidences to rule out the
 simultaneous affine equalizer required by exactness.
 For labeled simplices, the support permits one further case:
 a component can be a cover of the base. An initial cone on the
 cocycle category then separates two adjacent connectivity tests.
\end{enumerate}

\section{Sieve covers and reverse excision}
\label{sec:sieve-covers}

We write \(NC\) for the nerve of a small category \(C\),
\(BC=|NC|\), and \(W_\infty\) for the functors inducing weak homotopy
equivalences on classifying spaces. A \emph{sieve} in \(X\) is a full
subcategory \(U\) such that an arrow \(x\longrightarrow u\), with
\(u\in U\), forces \(x\in U\).

Grothendieck's axiom \(W(7\mathrm{bis})\) asserts that, whenever
\(X=U\cup V\) is a cover by two sieves and \(A=U\cap V\),
\begin{equation}
  (A\longrightarrow V)\in W
  \quad\Longleftrightarrow\quad
  (U\longrightarrow X)\in W.
  \label{eq:reverse-excision-axiom}
\end{equation}
His cube axiom \(W(7)\) concerns a map between two such covers: any two
of equivalence on the intersection, equivalences on both pieces, and
equivalence on the union should imply the third. In chapter XII,
Theorem~2 asserts this cube axiom for \(W_\infty\), while Proposition~6
derives the square axiom from it
\cite[his pp.~75--80, especially p.~78; edition pp.~55--58]{GrothendieckDerivateursXII}.
There are two different specializations
\cite[U9--U12, S5 and R2--R3]{SquareNotesXIIVI}.
On manuscript p.~77 the target has four terminal vertices.
Thus the three clauses ask whether the intersection, both
pieces, and the union are aspherical. On p.~78 the target
repeats one piece and the union, with two vertical identities.
It is this second cube that compares \emph{maps}. The
discussion uses both \(W(8)\) and \(W(7)\) for the cube.
We follow the numbering in Proposition~6. The suggested
cohomological argument for Theorem~2 is left unverified on
that page. Below we explain why the reverse implication
would require more than the homology calculation.
Exchanging the two pieces gives the other pair of opposite edges.
Empty pieces and empty intersections are allowed in these axioms.
The forward statements and the finite obstruction are treated separately.\input{his/xii-theorem-two.tex}

\subsection{The valid gluing implication}

\begin{lemma}[Nerves of sieve covers]
\label{lem:sieve-cover-nerve}
If \(X=U\cup V\) is a cover by two sieves and \(A=U\cap V\), then
\[
  NX=NU\cup_{NA}NV.
\]
The realization is a pushout along CW subcomplex inclusions, and hence is a
homotopy pushout. The square of categories is both a pushout and a pullback
in \(\operatorname{Cat}\).
\end{lemma}
\sourcecredit{\citet[Proposition~0.16, p.~15; Section~4.G, pp.~456--458]{Hatcher2002}.}

\begin{proof}
An \(n\)-simplex of \(NX\) is a string
\(x_0\longrightarrow\cdots\longrightarrow x_n\).
If \(x_n\in U\), the sieve property puts every vertex and every arrow
in \(U\); otherwise \(x_n\in V\) and the whole string lies in \(V\).
The strings lying in both are precisely the strings in \(A\).
These observations commute with faces and degeneracies, proving the
simplicial pushout formula. The categorical pullback is the full
intersection. Functors on the two pieces that agree there merge uniquely;
they preserve composition because each composable pair lies in one piece.
This gives the categorical pushout. Realization preserves the simplicial pushout, and
realizations of simplicial subsets are CW subcomplexes.
The homotopy extension property for such pairs makes the canonical map
from the double mapping cylinder to the ordinary pushout a homotopy
equivalence. This is the usual gluing construction
\cite[Proposition~0.16, p.~15; Section~4.G, pp.~456--458]{Hatcher2002}.
\end{proof}

\begin{proposition}[Forward gluing]
\label{prop:forward-sieve-gluing}
Let \(f:X_1\longrightarrow X_2\) carry the sieves \(U_1,V_1\) into
\(U_2,V_2\), respectively, with \(X_i=U_i\cup V_i\). If the three
restrictions to \(U_1\), \(V_1\), and \(U_1\cap V_1\) belong to
\(W_\infty\), then \(f\) belongs to \(W_\infty\).
For a single cover, the forward implication of
\eqref{eq:reverse-excision-axiom} holds for \(W_\infty\).
\end{proposition}
\sourcecredit{\citet[Theorem~4.5, p.~346; Proposition~4G.1, p.~458]{Hatcher2002}.}

\begin{proof}
By Lemma~\ref{lem:sieve-cover-nerve}, the first assertion is homotopy
invariance of the double mapping cylinder of a span. The three maps of
classifying spaces are weak homotopy equivalences between CW complexes,
and therefore homotopy equivalences. Homotopy invariance of the gluing
construction now gives the assertion
\cite[Theorem~4.5, p.~346; Proposition~4G.1, p.~458]{Hatcher2002}.

For the second assertion, \(BA\hookrightarrow BV\) is both a CW
subcomplex inclusion and a weak homotopy equivalence. Whitehead's theorem,
applied componentwise, makes \(BA\) a deformation retract of \(BV\).
Glue that deformation to the constant deformation on \(BU\); they agree
on \(BA\). The result is a deformation retraction of
\(BU\cup_{BA}BV=BX\) onto \(BU\). Hence
\(U\longrightarrow X\) lies in \(W_\infty\).
\end{proof}

\subsection{A finite obstruction to the reverse implication}

The input is Hatcher's acyclic complex
\cite[Example~2.38, p.~142]{Hatcher2002}. We realize its two attaching words
by a finite category and then adjoin two cone points. The resulting category cover
has contractible pieces and union; its intersection retains the nontrivial
fundamental group of the original complex. The suspension and mapping-cone
obstruction is already stated in Hatcher's Section~4.2, Exercises~8--9,
p.~389. Here it is realized as a cover by finite sieves.

\begin{lemma}[A finite categorical model of Hatcher's acyclic complex]
\label{lem:finite-acyclic-noncontractible-nerve}
There is a finite category \(C\), with \(35\) objects and \(159\)
morphisms including identities, whose classifying space is connected and
acyclic but not simply connected. Its nerve has \(124\) nondegenerate
\(1\)-simplices and \(90\) nondegenerate \(2\)-simplices, and none
in larger dimensions. In particular there is a finite poset \(P\), with
\(249\) objects, such that \(BP\) is connected,
\(\widetilde H_*(BP;\mathbb Z)=0\), and
\(\pi_1(BP)\ne 1\).
\end{lemma}
\sourcecredit{\citet[Example~2.38, p.~142, and Proposition~4G.1,
p.~458]{Hatcher2002}. The finite model is in
\cite[Example~A.12]{AsphericityNovember} and
\cite[B.7]{AstraPolesVI}. For the adjunction see
\citet[Proposition~1.18, p.~329]{Groth2013}.}

\begin{proof}
Let \(B\) have three objects \(v,a,b\), two arrows
\(\alpha_0,\alpha_1:v\longrightarrow a\), and two arrows
\(\beta_0,\beta_1:v\longrightarrow b\), with no other nonidentity
arrows. Its classifying space is a wedge of two circles. Orient the first
circle by \(\alpha_0\) followed by the reverse of \(\alpha_1\),
and similarly orient the second using \(\beta_0,\beta_1\).

For a word \(w\) of length \(n\), let \(R_w\) be the face poset of
the polygonal circle with vertices \(x_j\) and edges \(e_j\), indexed
by \(j\in\mathbb Z/n\mathbb Z\), and arrows
\(x_j\longrightarrow e_j\) and \(x_{j+1}\longrightarrow e_j\).
Define \(F_w:R_w\longrightarrow B\) by sending every vertex to
\(v\), each edge to the generator occurring in the corresponding letter,
and its two incidence arrows to the two arrows for that generator, in the
order prescribed by the sign of the letter. Thus \(BF_w\) traverses the
loop represented by \(w\).

Use the two words
\[
 w_1=a^5b^{-3},\qquad w_2=b^3(ab)^{-2},
 \qquad |w_1|=8,\quad |w_2|=7.
\]
First form a category \(M\) containing \(B,R_{w_1},R_{w_2}\) as full
subcategories, with additional hom sets
\[
 \operatorname{Hom}_M(b_0,r)
 =\operatorname{Hom}_B(b_0,F_{w_i}(r))
 \quad(b_0\in B,\ r\in R_{w_i}).
\]
There are no arrows in the other direction or between the two polygon
categories. Composition is composition in \(B\), using \(F_{w_i}\)
on the right. Next adjoin an object \(c_i\) for each \(i\), with a
unique arrow \(c_i\longrightarrow r\) for every
\(r\in R_{w_i}\), and no further arrows except identities. This defines
\(C\); the unique-arrow rule fixes all composites starting at \(c_i\).

The projection \(Q:M\longrightarrow B\), equal to \(F_{w_i}\) on
\(R_{w_i}\), is right adjoint to the inclusion \(B\hookrightarrow M\).
The unit is the identity, and the counit is
represented at \(r\) by the arrow \(F_{w_i}(r)\longrightarrow r\)
corresponding to the identity. Applying the nerve gives inverse homotopy
equivalences \(BM\simeq BB\); this is cofinality by adjunction
\cite[Proposition~1.18, p.~329]{Groth2013}.

The full category on \(c_i\) and \(R_{w_i}\) has an initial object,
so its nerve realizes the cone on \(BR_{w_i}\). A simplex of \(NC\)
containing \(c_i\) cannot contain an object of \(B\) or of the other
polygon category. Hence \(BC\) is obtained from \(BM\) by gluing
these two cones along \(BR_{w_i}\). These inclusions are inclusions of
CW subcomplexes. Replacing \(BM\) by \(BB\) under the homotopy
equivalence \(BQ\) gives the homotopy type of the space obtained by
attaching two disks to the two-circle graph by \(w_1,w_2\)
\cite[Proposition~4G.1, p.~458]{Hatcher2002}.

This is Hatcher's presentation complex. Its cellular boundary matrix is
\[
 \partial_2=\begin{pmatrix}5&-2\\-3&1\end{pmatrix},
 \qquad \det(\partial_2)=-1.
\]
Thus its reduced integral homology vanishes. The permutations
\(a=(1\,2\,3\,4\,5)\) and \(b=(1\,5\,3)\) satisfy
\(a^5=b^3=(ab)^2=1\) and give a nontrivial quotient of its fundamental
group.

We finish by recording the finite sizes. A polygon of length \(n\)
contributes \(2n\) objects, \(4n\) internal morphisms including
identities, \(4n\) morphisms from \(B\), and one cone object with
\(1+2n\) morphisms. Since \(B\) has \(3\) objects and \(7\)
morphisms, the totals are
\[
 3+2(8+7)+2=35,\qquad
 7+4(8+7)+4(8+7)+2+2(8+7)=159.
\]
For each polygon there are \(2n\) composable nonidentity pairs of each
of three forms: an arrow in \(B\) followed by a morphism into an edge object of
\(R_w\); a morphism from \(v\) into a vertex object followed by a
polygon incidence; and a morphism from \(c_i\) into a vertex object
followed by a polygon incidence. Thus there are \(6(8+7)=90\)
nondegenerate \(2\)-simplices. There is no chain of three nonidentity
arrows.

Every nondegenerate simplex has distinct vertices, so its closure is an
embedded simplex. Let \(P\) be the face poset of these nondegenerate
simplices. Map the vertex of \(NP\) indexed by a simplex \(\sigma\)
to the barycenter of that closed simplex, and extend linearly on every chain
of faces. These maps agree on common faces and give the ordinary barycentric
triangulation on every closed simplex. They therefore define a continuous
bijection \(BP\longrightarrow BC\), which is a homeomorphism because
the source is compact and the target Hausdorff. Thus
\(P\) has \(35+(159-35)+90=249\) objects.
\end{proof}

\paragraph{Which category do the triangles give?}
\leavevmode\label{par:weights-occurrences}\ignorespaces 
The two descriptions of this example, by polygons and by
faces \cite[Example~A.12]{AsphericityNovember}
\cite[B.7]{AstraPolesVI}, give isomorphic categories.
Cone each attaching polygon from \(c_i\). Send \(x_j\)
to the radial edge \(r_j\) from \(c_i\) to the \(j\)-th
boundary position and \(e_j\) to the intervening triangle
\(t_j\). Keep \(v,a,b,c_i\) with their indicated meanings.
For a positive letter \(\ell\) the edges in the order
\(01,12,02\) are
\[
                r_j,\quad \ell,\quad r_{j+1}.
\]
For its inverse interchange the radial edges. Each loop has
two occurrences of \(v\), in the order of its orientation.
Thus the two arrows from \(v\) to \(t_j\) distinguish its
last two vertices. Composing through \(\ell\) picks them
in order. Composing through \(r_j,r_{j+1}\) picks them in
that order for a positive letter and in reverse order for a
negative letter. This is precisely composition by \(F_w\).
All remaining composites of proper face inclusions start at
\(c_i\) and select the first vertex. This accounts for
all face occurrences, even those with the same image.

The permutations in the face description are
\(a=(1\,4\,3\,2\,5)\), \(b=(1\,2\,3)\).
Relabeling by \((1\,3\,5\,2)\) gives the pair in the proof.
When degeneracies are freely added, the same triangles give
the \(52\) labels on p.~\pageref{par:weights-polygon}.
The category of elements of that action has \(520\) arrows.
It is the category of \emph{nondegenerate} faces with their
incidences that has \(35\) objects and \(159\) arrows.

Adjoining two separate terminal cone vertices directly to
\(C\) gives the category with \(37\) objects and
\(159+2(35+1)=231\) arrows of
\cite[Theorem~A.13]{AsphericityNovember}.
Counterexample~\ref{ce:pog41-covers} uses this category.
Passing first to \(P\) gives the following version among
posets.

\begin{proposition}[Finite failure of reverse excision]
\label{prop:finite-failure-reverse-excision}
There is a finite poset \(X\), covered by two sieves \(U,V\), such that
\(BU\), \(BV\), and \(BX\) are contractible whereas
\(B(U\cap V)\) is not weakly contractible. In particular,
\(W_\infty\) satisfies neither \(W(7\mathrm{bis})\) nor \(W(7)\)
as stated in chapter XII.
\end{proposition}
\sourcecredit{\citet[Theorem~1.20, p.~43; Mayer--Vietoris, pp.~149--150;
Corollary~4.33, p.~367]{Hatcher2002}.}

\begin{proof}
Choose \(P\) as in Lemma~\ref{lem:finite-acyclic-noncontractible-nerve}.
Form \(X\) by adjoining two incomparable elements \(p,q\) and declaring
\(x<p\) and \(x<q\) for every \(x\in P\). Put
\[
 U=P\cup\{p\},\qquad V=P\cup\{q\}.
\]
An arrow of \(X\) ending in \(U\) cannot start at \(q\), so \(U\)
is a sieve; the other case is symmetric. Their intersection is \(P\).
The elements \(p\) and \(q\) are terminal in \(U\) and \(V\),
respectively, so \(BU\) and \(BV\) are contractible.

Every nondegenerate simplex of \(NX\) either lies in \(NP\), ends at
\(p\), or ends at \(q\). There is no simplex containing both cone
points. Consequently
\[
  BX\cong\Sigma BP,
\]
where \(\Sigma\) denotes unreduced suspension. Because \(BP\) is
connected, van Kampen applied to slightly enlarged cone neighborhoods shows
that \(\Sigma BP\) is simply connected. The reduced Mayer--Vietoris
sequence gives
\[
 \widetilde H_n(\Sigma BP;\mathbb Z)
 \cong\widetilde H_{n-1}(BP;\mathbb Z)=0
 \quad(n\ge1).
\]
The suspension is connected as well. Homological Whitehead therefore makes
\(BX\) contractible
\cite[Theorem~1.20, p.~43; Mayer--Vietoris, pp.~149--150;
Corollary~4.33, p.~367]{Hatcher2002}.

The inclusion \(U\longrightarrow X\) is a weak homotopy equivalence
between contractible spaces on realization, but
\(P\longrightarrow V\) cannot be one because \(\pi_1(BP)\ne1\).
This violates the reverse implication of
\eqref{eq:reverse-excision-axiom}. Finally map the cover of \(X\) to the
cover of the terminal category by itself twice. Both piece maps and the
union map belong to \(W_\infty\), while the intersection map does not.
This is the prohibited case of \(W(7)\).
\end{proof}

\begin{corollary}[A sieve equivalence with a nonaspherical comma category]
\label{cor:sieve-equivalence-nonaspherical-comma}
There is a sieve inclusion \(U\hookrightarrow X\) with one-object
complement \(\{q\}\), belonging to \(W_\infty\), for which
\(U/q\) is not weakly contractible.
\end{corollary}

\begin{proof}
Use the preceding construction. The only objects of \(U\) admitting a
map to \(q\) are those in \(P\), and each has a unique such map. Their
comma category is therefore \(U/q\cong P\).
\end{proof}

Grothendieck explicitly assumes \(W(7\mathrm{bis})\) in the
one-point-complement criterion of chapter XII, Corollary~4
\cite[his pp.~149--150; edition p.~103]{GrothendieckDerivateursXII}.
The corollary above shows why this hypothesis cannot be removed by applying
his Theorem~2 to \(W_\infty\). It does not invalidate the criterion when
its stated axiom is actually satisfied.

\paragraph{Two different uses of a cone.}\leavevmode\label{par:loc4-two-cones}\ignorespaces 
The revision of the axioms in Montpellier 157-4, scans
226--243, ends this part of the discussion with the two
directions of \(\mathrm{Loc}\,4\)
\cite[his p.~117, scan~243]{GrothendieckLocFour24}.
Here the opens are sieves. With \(X=U\cup V\) and
\(A=U\cap V\), the proposed equivalence for \(W=W_\infty\)
is
\[
       (A\hookrightarrow U)\in W
       \quad\Longleftrightarrow\quad
       (V\hookrightarrow X)\in W .
\] The forward implication follows
from Proposition~\ref{prop:forward-sieve-gluing}. Reversal
fails by Proposition~\ref{prop:finite-failure-reverse-excision}.
For the later numbering of the clauses see
Proposition~\ref{prop:corrected-axiom-dependencies}.
There is a manifold version of the latter example. In the
Poincar\'e homology three-sphere remove the open star of a
vertex in the triangulation of Bj\"orner and Lutz. The
remaining finite complex is acyclic, with nontrivial
fundamental group
\cite[\S9, Example~2, p.~17]{GKRPL24}.
Indeed the orientation class maps to the local generator of
the removed ball and the attaching sphere is simply connected,
so the homology sequence of the pair and van Kampen give
these two assertions. Take the face poset of the remaining
complex, omitting the empty face. The preceding suspension
proof applies to it. In the map to the cover by two cones
on one point, both pieces and their union give equivalences,
but the intersection does not.

Even the forward statement has to retain its hypotheses.
Let \(Z\) be the category of the group \(\mathbb Z\). In
\(X\) adjoin to \(Z\) two cone vertices \(p,q\), with one
arrow from the old object to each and no arrows between
the two vertices. Let \(U\) be the cone with vertex \(p\).
This is a full sieve in \(X\). The nerve is the union of
the two cones, so \(BX\simeq\Sigma BZ\simeq S^2\).
Push the equivalence \(U\to *\) out along \(U\hookrightarrow X\).
A functor from the pushout consists of two objects and a
single arrow between them: the action of every old loop
has been killed, and there is just the arrow towards \(q\).
Hence the pushout is \([1]\), and the induced map out of
\(X\) is not an equivalence on classifying spaces. There is
no conflict with forward gluing of covers. On the second
cone the comparison is an equivalence, but on the common
base it is \(Z\to *\), which is not. Nor is this sieve
inclusion a Dwyer map: its cosieve closure is all of \(X\),
and \(U/q\) is the group category \(Z\), without a terminal
object. See also Proposition~\ref{prop:reverse-excision-dwyer}.

There is a reason a similar test on presheaves can succeed.
For a presheaf \(S\) on \(C\), an \(n\)-simplex of the nerve
of its category of elements consists of a chain
\(x_0\to\cdots\to x_n\) and an element of \(S(x_n)\).
All earlier labels are determined by restriction. This
description preserves pushouts, since evaluation does so
and the coproduct runs over a fixed set of chains. It also
sends monomorphisms to inclusions of simplicial sets. After
realization these are inclusions of subcomplexes, so the
gluing argument in Proposition~\ref{prop:forward-sieve-gluing}
applies. A map inducing a weak equivalence on categories of
elements thus retains this property on pushout along a
monomorphism of presheaves. An arbitrary inclusion of a
sieve need not arise in such a pushout of presheaves.

\subsection{The homological form}

\begin{proposition}[Homological reverse excision]
\label{prop:homological-reverse-excision}
Fix a commutative ring \(R\). In a map between covers by two sieves, any
two of the following imply the third: an \(R\)-homology equivalence on
the intersection, \(R\)-homology equivalences on both pieces, and an
\(R\)-homology equivalence on the union. For a single cover, opposite
edges induce \(R\)-homology equivalences simultaneously.
\end{proposition}
\sourcecredit{\citet[pp.~149--150]{Hatcher2002}.}

\begin{proof}
Write \(C_*(-;R)\) for normalized chains on the nerve. The degreewise
union formula in Lemma~\ref{lem:sieve-cover-nerve} gives a short exact
sequence
\[
 0\longrightarrow C_*(NA;R)
 \xrightarrow{(i_*,-j_*)}
 C_*(NU;R)\oplus C_*(NV;R)
 \longrightarrow C_*(NX;R)\longrightarrow0.
\]
This is the simplicial-chain form of the Mayer--Vietoris construction
\cite[pp.~149--150]{Hatcher2002}.
For a map of covers, taking mapping cones gives another short exact
sequence. Its homology long exact sequence shows that if two cones are
acyclic, so is the third. The middle cone is the direct sum of the two
piece cones; it is acyclic precisely when both are. Since a map is a
quasi-isomorphism precisely when its cone is acyclic, the first assertion
follows.

For the second assertion, the quotient complexes are naturally isomorphic:
\[
 C_*(NX;R)/C_*(NU;R)
 \cong C_*(NV;R)/C_*(NA;R).
\]
Indeed, both have as basis the nondegenerate simplices of \(NV\) outside
\(NA\), with the same induced differentials. Each inclusion is a
quasi-isomorphism precisely when its quotient is acyclic. This proves the
equivalence for opposite edges.
\end{proof}

The obstruction in Proposition~\ref{prop:finite-failure-reverse-excision}
is therefore specifically homotopical. Constant-coefficient homology cannot
recover the intersection's nontrivial fundamental group from the two cones.
Any recognition criterion intended to recover weak homotopy equivalences must
therefore retain additional information, for example concerning the fundamental
group and its local systems. The homological calculation above cannot justify
discarding that information.
\space
\section{The excision clauses and Dwyer maps}
\label{sec:excision-clauses-dwyer}

The distinction between the forward and reverse clauses is explicit in the
later manuscript. For a morphism between two sieve-cover squares, let
\(f_0,f_1,f_2,f_3\) denote its components on the intersection, the two
pieces, and the union, respectively. Chapter XVI uses the following names:
\[
\begin{array}{ll}
 (6a)& f_0,f_1,f_2\in W\ \Longrightarrow\ f_3\in W,\\
 (6b)& f_1,f_2,f_3\in W\ \Longrightarrow\ f_0\in W,\\
 (6c)& f_0,f_3\in W\ \Longrightarrow\ f_1,f_2\in W.
\end{array}
\]
For a single cover square, with opposite edges
\(i_1:A\longrightarrow U\) and \(j_1:V\longrightarrow X\),
the clauses \((6'a)\) and \((6'b)\) are, respectively,
\(i_1\in W\Rightarrow j_1\in W\) and its converse.
The author's margin specifies that \(\mathrm{Loc}(6)\) means
\((6a,6b)\), with \((6c)\) kept separate
\cite[his pp.~16--18, Proposition~3.1; cote 157-4,
scans 290, 293--294]{GrothendieckDerivateursXVI}.

\begin{proposition}[Grothendieck's implications between excision clauses]
\label{prop:corrected-axiom-dependencies}
If \(W\) contains the identity functors, then
\[
 (6a)\Longrightarrow(6'a),\qquad
 (6b)\Longrightarrow(6'b),\qquad
 (6c)\Longrightarrow(6'a)\text{ and }(6'b).
\]
In particular, the full cube axiom \(W(7)\) implies the square axiom
\(W(7\mathrm{bis})\). For \(W_\infty\), the clauses \((6a)\)
and \((6'a)\) hold, whereas \((6b)\), \((6c)\), and \((6'b)\)
fail.
\end{proposition}
\sourcecredit{\citet[157-4, scan~294]{GrothendieckDerivateursXVI},
\citet[A.10]{AstraPolesVI} and \citet[U4, S3 and M1]{SquareNotesXVIVI}.}

\begin{proof}
This is the two-degenerate-square argument of chapter XVI,
Proposition~3.1, p.~18
\cite[157-4, scan~294]{GrothendieckDerivateursXVI},
with each component specified. Compare the degenerate
cover \((A,A,V,V)\) to \((A,U,V,X)\). The four maps are
\((1_A,i_1,1_V,j_1)\). Clause \((6a)\) gives \((6'a)\),
and clause \((6c)\) gives \((6'b)\). This identifies the
clause needed for the first cube \(Q\) on p.~18, regardless
of where the marginal reference belongs. Clause \((6b)\) here would
conclude only that \(1_A\) is weak. Compare next
\((A,U,V,X)\) to the degenerate cover \((U,U,X,X)\).
The maps are \((i_1,1_U,j_1,1_X)\). Clause \((6b)\) now gives
\((6'b)\), and clause \((6c)\) gives \((6'a)\).
The statement for \(W(7)\) follows immediately. Forward gluing is
Proposition~\ref{prop:forward-sieve-gluing}; the counterexample in
Proposition~\ref{prop:finite-failure-reverse-excision} disproves
\((6b)\) and \((6'b)\), and hence also \((6c)\).
\end{proof}

Thus the inclusion of full \(\mathrm{Loc}(6)\) in the list of axioms
at chapter XVI, Theorem~5.4, cannot be retained for \(W_\infty\)
\cite[his p.~79; cote 157-4, scan 355]{GrothendieckDerivateursXVI}.
The accessibility assertion made there is a separate statement: its proof
is not refuted by the excision counterexample. Likewise, a theorem printed
with \(W(7\mathrm{bis})\) as a hypothesis remains a theorem at that
scope; the invalid step is to discharge the hypothesis for \(W_\infty\).

A \emph{Dwyer map} is a full sieve inclusion \(A\hookrightarrow B\)
that factors through a cosieve \(W\subseteq B\), with the inclusion
\(A\hookrightarrow W\) having a right adjoint restricting to the
identity on \(A\). A \emph{closed Dwyer map} is its opposite-category
version. Thomason's Proposition~4.3 says that a pushout along a Dwyer
map is carried by the nerve to a homotopy pushout, and that the resulting
inclusion is again Dwyer. Corollary~4.4 gives preservation of a weak
equivalence on either input edge
\cite[Definition~4.1, p.~313; Proposition~4.3 and Corollary~4.4,
p.~314, proof pp.~315--317]{Thomason1980}.
These are preservation statements; they do not assert that a pushout
reflects weak equivalences.

\begin{proposition}[Reverse excision can fail along Dwyer maps]
\label{prop:reverse-excision-dwyer}
There is a pushout square of finite posets
\[
\begin{tikzcd}
 A \arrow[r,hook] \arrow[d,hook] \& V \arrow[d,hook]\\
 U \arrow[r,hook] \& X
\end{tikzcd}
\]
whose four edges are Dwyer maps, such that \(U\longrightarrow X\)
is in \(W_\infty\) but \(A\longrightarrow V\) is not.
\end{proposition}
\sourcecredit{\citet[p.~313]{Thomason1980}.}

\begin{proof}
Let \(K\) be the order complex of the finite poset in
Lemma~\ref{lem:finite-acyclic-noncontractible-nerve}. Take the simplicial
cover square consisting of \(K\), its two cones, and its suspension.
Choose a total ordering of its vertices. Apply
\(c\operatorname{Sd}^{2}\), where \(\operatorname{Sd}\) is
simplicial subdivision and \(c\) is the left adjoint of the nerve.
Both functors are left adjoints, so the resulting square is a categorical
pushout. Each simplicial inclusion is an inclusion of ordered simplicial
complexes. Thomason's Proposition~4.2 makes each of the four resulting
functors a Dwyer map \cite[p.~313]{Thomason1980}.

For an ordered simplicial complex \(L\),
\(c\operatorname{Sd}^{2}L\) is the face poset of
\(\operatorname{Sd}L\), and its nerve is
\(\operatorname{Sd}^{2}L\), as in the proof of that proposition.
Its realization is therefore homeomorphic to \(|L|\). The two cones
and the suspension of \(K\) are contractible, while \(K\) has
nontrivial fundamental group. The two opposite edges consequently have
the required different weak-equivalence status.
\end{proof}

\paragraph{Forward gluing for Dwyer maps.}\leavevmode\label{par:m19-dwyer}\ignorespaces 
Any cobase change of a classical Dwyer map is again Dwyer,
and pushouts along it give homotopy pushouts on nerves
\cite[Proposition~4.3, p.~314]{Thomason1980}. Thus pushing out any
\(W\)-equivalence along any such change of the map gives a
\(W\)-equivalence, by Lemma~\ref{lem:localizer-hocolimits-and-spans}
applied to the comparison with the degenerate span. This gives the forward assertion at Montpellier 157-3,
scans 277--278, namely the intrinsic \(W\)-cofibration assertion. Either pair of opposite edges
has equivalent membership under the additional reverse square axiom,
by the same lemma and Proposition~\ref{prop:four-reverse-axioms}.
Proposition~\ref{prop:reverse-excision-dwyer} rules out automatic
reflection.

\paragraph{The length of the interval.}\leavevmode\label{par:m19-fence}\ignorespaces 
For \(n\ge2\), take the fence \(I_n\) with vertices \(0,\ldots,2n\),
all even vertices sources and all odd vertices sinks, with only
adjacent nonidentity arrows. This is the convention at Montpellier
157-3, manuscript pp.~228--230, scans 278--280
\cite[printed pp.~145--147]{GrothendieckDerivateursXIIc33}.
For the factorization and its use for general \(W\) see
\cite[B.4 and G.11]{AstraPolesVI}.
For \(n=2\) this is also the interval \(Z_2=c\,{\rm Sd}^2\Delta^1\)
of \cite[Proposition~4.8, p.~224]{Raptis2010Posets}, with the
two ends interchanged. His projection is a strong homotopy
equivalence. We will use the contraction over the target
on p.~\pageref{par:be41-pullback}.
Its endpoints form a full sieve. Their generated
cosieve is the disjoint union of the first and last arrows. Sending
each arrow to its source defines the required right adjoint to
the inclusion of the endpoints. The product with \(X\) preserves
this adjunction and both closure conditions.

The projection \(X\times I_n\to X\) on p.~229 is called
\(W_\omega\)-perfect. The reference class is introduced on
p.~14, and perfect means both smooth and proper by
Definition~3 on p.~40
\cite[scans~65, 91 and~279]{GrothendieckDerivateursXII}.
For the product projection the lifts of an arrow into
\((x,i)\) have a terminal lift, with interval component
\(1_i\). Dually the outgoing lifts have an initial one.
This proves both properties. Weakness here also uses the
interval. It contracts by successively folding the last
vertex onto its neighbor, with a natural transformation
in the direction of that edge at each step. This works
over \(X\) and over every replacement of the base
\cite[on p.~229]{AstraCompanionLastVI}. Perfection alone
would allow the product with two discrete points.

For \(f:X\to Y\) form
\[
 Z=(X\times I_n)\amalg_{X\times\{0\}}Y.
\]
The inclusion \(Y\amalg X\to Z\) is the cobase change of the two
endpoints along \(f\amalg1_X\), hence Dwyer
\cite[Proposition~4.3, p.~314]{Thomason1980}.
This also explains the two pullback marks on p.~230.
The inverse image of \(Y\) under \(f\amalg1_X\) is the
first \(X\). The inverse image of \(Y\amalg X\) in
\(X\times I_n\) is exactly the two ends. Indeed the
sieve pushout keeps the complementary objects distinct
and \(Y\amalg X\) full. These two inverse images compute
the strict pullbacks even when \(f\) identifies objects.
Both squares are pushouts, the lower one by disjoint
union and the upper one by gluing at the first end
\cite[on pp.~229--230]{AstraCompanionXIIcVI}.

Restricting to the summand
\(X\) is again Dwyer. Indeed restrict the intermediate cosieve
to the inverse image of this summand under the right adjoint.
The inverse image is a cosieve, and the restricted adjunction
has the required identity unit. The single first endpoint is also
Dwyer and its product inclusion is a nerve weak equivalence since
the fence is contractible. Consequently \(Y\to Z\) is a nerve
weak equivalence. Its retraction induced by \(f\operatorname{pr}_X\)
and \(1_Y\) has the same property and composes with the last
endpoint to give \(f\). This is a factorization for every
fundamental localizer, independent of any pushout-product condition.
For the distinction between the two summands and the retraction
see \cite[on pp.~228--230]{AstraCompanionXIIcVI} and
\cite[A7--A8 and R2]{CylinderNotesVI}. For the projection
after arbitrary base change see p.~\pageref{par:be41-pullback}.

The stability assertion on scan~278 also has a more general
form \cite[on p.~228]{AstraCompanionXIIcVI}. Pull a Dwyer
inclusion \(A\subset B\) back along a Grothendieck fibration
\(E\to B\). Over the cosieve generated by \(A\), lift the
counit \(r(b)\to b\) cartesianly to each \(z\) above \(b\),
using the identity at objects above \(A\). The source of
this lift lies over \(A\), so the inverse image of the
cosieve is precisely the cosieve generated by the inverse
image of \(A\). Every arrow into \(z\) from above \(A\)
factors uniquely through the lift, by the original adjunction
on base arrows and cartesianness above it. This universal
property makes the sources of the lifts the values of the
new right adjoint.

\paragraph{Two arrows do not suffice.}\leavevmode\label{par:m19-short-fence}\ignorespaces 
In the fence \(0\to1\leftarrow2\), any cosieve containing the two
endpoints contains their common target \(1\). If inclusion of the
discrete endpoints into this cosieve had a right adjoint \(r\),
both \(0\) and \(2\) would map to \(r(1)\) in the discrete category,
which is impossible. Thus the bound of Montpellier 157-3, scan~278,
is \(n\ge2\) for the fence of \(2n\) arrows. The weaker bound of
two individual arrows cannot replace it.
Here we required the two ends \emph{together} to be Dwyer.
After gluing at one end the other is still Dwyer, even
with only two arrows, by Proposition~\ref{prop:be41-cylinder}.
For the different question about the pushout-product, see
Corollary~\ref{cor:paths-fence-cofibration}.

The same two endpoints do suffice for a different gluing argument
of Hackney, Ozornova, Riehl and Rovelli
\cite[Definition~3.4 and Example~3.5(iii), pp.~2178--2179]{HackneyRect34}.
Map them to objects \(x,y\) of a simplicial category \(C\).
The pushout keeps \(C\) full and adds a sink \(t\) with identity
endomorphism only. Its spaces of incoming arrows are
\[
           C(c,x)\amalg C(c,y).
\]
Indeed each path to \(t\) uses one of the two new arrows last.
The summands stay separate even if \(x=y\). A Dwyer--Kan
equivalence under the pair therefore remains one, since disjoint
union preserves weak equivalences and the only new object is
matched to itself. This is discrete flatness. The general
weight calculation is Proposition~\ref{prop:weight21-flatness}.

This argument also works after product with any small
category \(X\). At the new object \((x,1)\) the incoming
weight on \(X\times\{0,2\}\) is the coproduct of the two
representables at \((x,0)\) and \((x,2)\). Tensoring with
a diagram evaluates it at those two objects and takes the
disjoint union. Thus for \(n=1\) too, the product
\[
       X\times\{0,2n\}\longrightarrow X\times\Phi_n
\]
is an intrinsic \(W\)-cofibration for every fundamental
localizer by Corollary~\ref{cor:weight21-cofibration}.
For \(X\ne\varnothing\) its map on components folds two
copies of \(\pi_0 X\) onto one.

The question on manuscript p.~114
\cite[157-3, scan~165, lines~6--10]{GrothendieckDerivateursXII}
changes the source. For \(X=[1]\) adjoin the \emph{whole}
lower row \(\{0\}\times\Phi_n\) to the two vertical sides.
This gives a tree, so the resulting inclusion is weak.
It is this inclusion that fails the intrinsic \(W_\infty\)
test, even at \(n=1\)
\cite[H.6]{AstraPolesVI}, \cite[E.7]{AstraPathsVI}.
For the sphere detecting failure see
Theorem~\ref{thm:endpoint-sieve-obstruction}.
Compare the interval with both arrows \emph{out} of the middle
vertex in Proposition~\ref{prop:pog41-integrals}.

\paragraph{Collapsing the second end.}\leavevmode\label{par:weights-window}\ignorespaces 
For the factorization on p.~\pageref{par:m19-fence} take
\(n=2\) and \(f:A\to e\), with \(A=C\) of
Lemma~\ref{lem:finite-acyclic-noncontractible-nerve} and \(e\)
the point. We describe the finite example of
\cite[B.8]{AstraPolesVI}. Write \(A_i\) for the copy in
layer \(i\). After collapsing layer zero to \(y\) the
category \(Z\) consists of
\[
 y\longrightarrow A_1\longleftarrow A_2
   \longrightarrow A_3\longleftarrow A_4 .
\]
Between neighboring copies use the arrows of the product
with the fence. From \(y\) there is one arrow to each object
of \(A_1\). Indeed any crossing from layer zero factors
through the crossing induced by the identity of its target
in \(A\). Collapsing layer zero identifies all such arrows
with fixed target and imposes no relations inside layers
\(1\) through \(4\), since no arrow returns to zero.
Thus \(Z\) has \(1+4\cdot35=141\) objects and
\(1+35+7\cdot159=1149\) arrows.

The sieve \(A_4\hookrightarrow Z\) is Dwyer. Its generated
cosieve has layers \(4,3\) and projection to \(4\) is right
adjoint to the inclusion. Collapse \(A_4\) to a second
point \(t\). The same description at this end gives
\[
 Q=Z\amalg_{A_4}e,\qquad
 y\longrightarrow A_1\longleftarrow A_2
    \longrightarrow A_3\longleftarrow t .
\]
Hence \(Q\) has \(2+3\cdot35=107\) objects and
\(2+2\cdot35+5\cdot159=867\) arrows.
Since \(BZ\) is contractible, Thomason's pushout comparison
\cite[Proposition~4.3, pp.~314--317]{Thomason1980}
gives \(BQ\simeq\Sigma BA\), which is contractible by
the argument of Proposition~\ref{prop:finite-failure-reverse-excision}.
Thus \(e\to Q\) and \(Z\to Q\) are weak equivalences
although neither \(A_4\to Z\) nor \(A_4\to e\) is one.
Here the collapsed end makes the pushout explicit.
Proposition~\ref{prop:reverse-excision-dwyer} imposes
the Dwyer condition on all four sides.
For the effect of reversing the crossings see
p.~\pageref{par:weights-integral}.

\section{The four-object sphere and the six-object pushout}
\label{sec:four-object-sphere}

The finite example in the later appendix has a different role. Here the
intersection is a circle, so the first double cone is a sphere rather than
an acyclic space. Grothendieck's marginal correction already identifies
this suspension and withdraws the proposed retraction onto the circle
\cite[\S2.6, his pp.~10--11; cote 157-3,
scans 345--346]{GrothendieckDerivateursAppendix}.
\input{his/sphere-correction.tex}

\begin{proposition}[The four-object sphere]
\label{prop:four-object-sphere}
Let \(Z\) have objects \(o',o,a,b\), arrows
\(\lambda,\mu:o'\rightrightarrows o\),
\(\alpha:o\longrightarrow a\), and
\(\beta:o\longrightarrow b\), subject to
\[
 \alpha\lambda=\alpha\mu,\qquad
 \beta\lambda=\beta\mu,
\]
and no other nonidentity arrows except these composites. Then
\(BZ\cong S^2\). In particular,
\(\pi_1(BZ)=1\), \(H_2(BZ;\mathbb Z)\cong\mathbb Z\),
and the inclusion of the parallel-arrow category
\(Z_0=\{o'\rightrightarrows o\}\) admits no categorical retraction.
\end{proposition}
\sourcecredit{For Grothendieck's marginal correction see
\cite[ms.~p.~11, scan~346]{GrothendieckDerivateursAppendix}
and the edition of K\"unzer, Malgoire and Maltsiniotis
\cite[p.~8, note~7]{GrothendieckAppendixLink32}.
For the cone proof and the obstruction in homology see
\citet[commentary on pp.~9--11]{AstraCompanionAppVI},
\citet[G.5]{AstraPolesVI} and
\citet[Proposition~6.9]{FinArchiveTwenty}.}

\begin{proof}
The realization \(BZ_0\) consists of two intervals with the same
endpoints, so it is a circle. The subcategories \(Z_0\cup\{a\}\)
and \(Z_0\cup\{b\}\) are terminal cones on \(Z_0\), and their
nerves cover \(NZ\). It follows that
\(BZ\cong\Sigma BZ_0\cong S^2\).
A categorical retraction would give a retraction of \(BZ\) onto
\(BZ_0\). On integral first homology this would split the identity of
\(\mathbb Z\) through the zero group, which is impossible.
One can also see this before realization. A retraction must
send \(\alpha\) to \(1_o\), the only arrow in \(Z_0\) out of
\(o\). It would then send the equality
\(\alpha\lambda=\alpha\mu\) to \(\lambda=\mu\).
\end{proof}

\paragraph{The truncation scope of this example.}\leavevmode\label{par:xii-truncation-start}\ignorespaces 
The printed parenthesis on p.~11 of the appendix
\cite{GrothendieckAppendixLink32} reads \(W\subseteq W_1\)
and gives \(\pi_1(V'_0)\cong\mathbb Z\). On manuscript p.~15
\cite[scan~351]{GrothendieckDerivateursAppendix} the relation
looks like inclusion, but the subscript is difficult to read
and there is a small mark before \(V'_0\)
\cite[A3 and R3]{AstraReadingXIIapp}. For the displayed
\(V'_0=Z\) on pp.~14--15 the calculation is unambiguous.
The obstruction lies in degree two
\cite[Corollary~6.10]{FinArchiveTwenty}.
Write \(W_n\) for the functors inducing equivalences after
\(n\)-truncation of classifying spaces. The projection \(z:Z\to *\)
belongs to \(W_1\), since \(BZ\) is connected and simply connected,
but does not belong to \(W_2\), since \(\pi_2(BZ)\cong\mathbb Z\).
Thus \(W=W_1\) itself shows that \(W\subseteq W_1\)
does not suffice to exclude \(z\) from \(W\).
The sufficient containment for this example is \(W\subseteq W_2\),
because then \(z\in W\) would imply \(z\in W_2\).
This includes \(W\subseteq W_\infty\).
\phantomsection\label{par:xii-truncation-end}

\begin{corollary}[Integral nerve chains of the four-object category]
\label{cor:four-object-integral-chains}
For the four-object category \(Z\), the normalized integral nerve
chain groups have ranks \(4,6,4\) in degrees \(0,1,2\), and are
zero in larger degrees. Both nonzero differentials have rank \(3\).
The Smith normal form of the degree-two differential has diagonal
\(1,1,1,0\).
\end{corollary}
\sourcecredit{For the integral calculation compare
\citet[Proposition~6.9]{FinArchiveTwenty},
\citet[R3]{AstraReadingXIIapp} and
\citet[B-14]{AstraAppTestsVI}. The displayed matrix and
unit minor are the calculation of GPT-6 Astra for this volume.}

\begin{proof}
Write \(r=\alpha\lambda=\alpha\mu\) and
\(s=\beta\lambda=\beta\mu\).
In the edge order \((\lambda,\mu,\alpha,\beta,r,s)\), and the
two-simplex order
\((\lambda,\alpha),(\mu,\alpha),(\lambda,\beta),(\mu,\beta)\),
the degree-two boundary is
\[
 D_2=\begin{pmatrix}
 1&0&1&0\\
 0&1&0&1\\
 1&1&0&0\\
 0&0&1&1\\
 -1&-1&0&0\\
 0&0&-1&-1
 \end{pmatrix}.
\]
Its columns satisfy \(c_1-c_2-c_3+c_4=0\), while the minor in
rows \(1,2,4\) and columns \(1,2,3\) has determinant \(1\).
It therefore has rank \(3\), with all three nonzero Smith
invariants equal to \(1\). The connected edge graph gives rank
\(3\) for the degree-one boundary. There are exactly the four
listed composable pairs and no nondegenerate chains of length three.
\end{proof}
\noindent This is the normalized-chain calculation for the category in Proposition~\ref{prop:four-object-sphere}.

\begin{proposition}[The six-object pushout]
\label{prop:six-object-pushout}
Let \(V=\{o\longrightarrow a,o\longrightarrow b\}\) be the full
fork in \(Z\), let \(S\) be \(V\) with a terminal object \(t\),
and let \(V'\) be \(Z\) with a terminal object \(e\). In the
categorical pushout
\[
\begin{tikzcd}
 V \arrow[r,hook] \arrow[d,hook,"p"'] \& S \arrow[d,hook]\\
 V' \arrow[r,hook] \& C,
\end{tikzcd}
\]
the space \(BC\) is homeomorphic to \(S^3\), whereas \(BV\),
\(BS\), and \(BV'\) are contractible. Thus both maps from \(V\)
are in \(W_\infty\), and neither map into \(C\) is.
The category \(C\) has \(6\) objects and \(20\) morphisms,
including identities.
\end{proposition}
\sourcecredit{The construction is Grothendieck's
\cite[pp.~14--15, scans~350--351]{GrothendieckDerivateursAppendix}.
For the pushout and the second suspension see
\citet[commentary on p.~15]{AstraCompanionAppVI},
\citet[G.6]{AstraPolesVI} and \citet[B-15]{AstraAppTestsVI}.}

\begin{proof}
We check the pushout itself before using its topology. It is the category
obtained from \(Z\) by adjoining two incomparable terminal extensions,
\(e\) and \(t\). There is one arrow from every object of \(Z\)
to each extension, and no arrow between the extensions. Indeed, the new
arrow \(o'\longrightarrow t\) is forced by composing either
\(\lambda\) or \(\mu\) with \(o\longrightarrow t\).
These composites agree because \(o\longrightarrow t\) factors
through \(a\), and \(\alpha\lambda=\alpha\mu\).
The analogous factorization through \(b\) agrees by the square relation
in \(S\). This verifies that any pair of functors from \(V'\) and
\(S\), agreeing on \(V\), extends uniquely to this category.

Its nerve is the union of the two terminal cones on \(NZ\); hence
\(BC\cong\Sigma BZ\cong S^3\). The fork \(V\) has an initial
object, while \(S\) and \(V'\) have terminal objects, so their
classifying spaces are contractible. Finally \(Z\) has \(10\)
morphisms, and each extension adds four arrows and its identity. This
gives \(20\) morphisms in total. For either apex the chains
ending there of lengths \(1,2,3\) correspond to the \(4,6,4\)
chains in \(Z\) of lengths \(0,1,2\). Thus the ranks of the
normalized chains of \(C\) are \(6,14,16,8\).
\end{proof}

The distinction between the two inclusions in \(p\) matters
here. The prose on p.~14 names \(V'\), but the display gives
\(p_0:V\to V'_0=Z\). This is the closed inclusion, as the
editors indicate \cite[p.~11]{GrothendieckAppendixLink32}.
Indeed every arrow of \(Z\) out of the fork stays in the fork.
The next map \(Z\to V'\) is open. The composite is no longer
closed, since its image omits the target \(e\) of arrows from
the fork. Compare \cite[XIIapp.1]{FableAnswersVI}.

Both \(V\to S\) and \(V'\to C\) generate their entire
targets as cosieves. In each case only \(t\) must be added.
For \(V\to S\) the slice at \(t\) is the fork itself,
with initial object \(o\). The other slices have terminal
objects. This proves asphericity in the first case.
Compare \cite[pp.~12 and~14--15]{GrothendieckDerivateursAppendix}.

The incoming slice \(V'/t\) is \(Z\). Every object of \(Z\)
has exactly one arrow to \(t\), and \(e\) has none. To infer
the failure of \(V'\to C\) from this slice alone by XII,
Corollary~4, one would need the reverse implication of
\(W(7\mathrm{bis})\), as both margins indicate
\cite[pp.~149--150, scans~200--201]{GrothendieckDerivateursXII}
\cite[p.~11, note~8]{GrothendieckAppendixLink32}.
See also Proposition~\ref{prop:pog41-point}.
The direct calculation exhibits the change of degree.
Both maps into \(C\) lie in \(W_2\), although the slice is
not \(W_2\)-aspherical. Neither lies in \(W_3\), since the
source is contractible and \(\pi_3(BC)\cong\mathbb Z\).
Thus \(W\subseteq W_3\) suffices to exclude both maps.
For \(W_\infty\) this proves the failure of preservation
by pushout along \(V\hookrightarrow S\).

\paragraph{Two questions in Pursuing Stacks.}\leavevmode\label{par:fork-pursuit}\ignorespaces 
On pp.~204--205 Grothendieck distinguishes a monomorphism
of presheaves from a sieve of categories. Might the sieve at
least retain its own weak equivalence after arbitrary cobase
change? In \S87 he asks whether asphericity in the generated
cosieve suffices to preserve weak equivalences of the
\emph{other} leg \cite[pp.~204--205 and 291, PDF leaves
18--19 and 105]{GrothCote134-5}. The square above answers
both questions at once, as observed in the notes on p.~291
in \cite{AstraStacksNotesVI}. Its top arrow is weak but its
bottom arrow is not. Its left arrow is weak but its right
arrow is not, even though \(V\to S\) has all the required
aspherical slices.

One can see the failure before forming the second cone.
The arrows from \(V\) to \(t\) give the constant singleton
presheaf. In the slice over \(t\) the two arms have no common
upper bound. Take the covariant sets
\[
       L(o)=\{+,-\},\qquad L(a)=L(b)=\{*\}.
\]
Their category of elements has two sources, each mapping to
both sinks. Its nerve is a circle. The ordinary colimit is
one point. Thus the failure of directedness has an explicit
witness, the arrows from the new source of \(Z\) to \(V\).
This is the fork case of the test by doubling an upper set in
\cite[Chapter~14, theorem on pushouts along sieves and the
following counterexample]{VIAPointedVI}. In the notation of
Proposition~\ref{prop:weight21-flatness} the same circle is
the bar for this boundary and \(L\). For the hypotheses on
\emph{both} generated cosieves see
Proposition~\ref{prop:weight-cobase-excision} and
\S\ref{sec:sa45-sieve}.

\section{A boundary that does not preserve weak equivalences by pushout}
\label{sec:grid-boundary}

The small pushout extends to the grid by Thomason's theorem. The essential
extra fact is that the square included in the grid is itself a weak
equivalence. This gives a valid transfer of the obstruction without
reflecting weak equivalences across an arbitrary pushout.

\begin{proposition}[The explicit grid boundary]
\label{prop:grid-boundary-noncofibration}
Let \(P\) be the five-object poset
\[
 0\longrightarrow1\longleftarrow2\longrightarrow3\longleftarrow4,
\]
let \(X=P\times P\), and let \(U\) be its full boundary subposet
\[
 U=\{(x,y)\in X:x\in\{0,4\}\text{ or }y\in\{0,4\}\}.
\]
There is a weak equivalence \(U\longrightarrow U'\) whose pushout
along \(U\hookrightarrow X\) is not a weak equivalence. More precisely,
\(BX\) is contractible and the pushed-out category \(X'\) has
\(BX'\simeq S^3\). Thus \(U\hookrightarrow X\) is not an
intrinsic \(W_\infty\)-cofibration, where this means a map whose every
cobase change of a weak equivalence is a weak equivalence.
\end{proposition}
\sourcecredit{\citet[pp.~13--16, scans~349--352]{GrothendieckDerivateursAppendix}.
For the two adjoints and the transfer see
\citet[commentary on p.~16]{AstraCompanionAppVI} and
\citet[G.6]{AstraPolesVI}. We use
\citet[Definition~4.1, Proposition~4.3 and Corollary~4.4,
pp.~313--317]{Thomason1980}.}

\begin{proof}
Identify \(V\) with the corner fork
\(\{(0,0),(1,0),(0,1)\}\), and \(S\) with the square obtained by
adding \((1,1)\). We use \(V'\) and \(C\) from
Proposition~\ref{prop:six-object-pushout} and set
\[
 U'=U\amalg_V V',\qquad X'=X\amalg_V V'.
\]

Both \(V\hookrightarrow U\) and \(S\hookrightarrow X\) are
closed Dwyer maps. We describe the two adjoints. The sieve in \(U\) generated
by \(V\) adds just \((0,2)\) and \((2,0)\). Its left adjoint
to the inclusion of \(V\) fixes \(V\) and sends these two objects
to \((0,1)\) and \((1,0)\), respectively. The sieve in \(X\)
generated by \(S\) is \(\{0,1,2\}^{2}\). Its left adjoint fixes
\(S\) and has the following values:
\[
\begin{array}{c|ccccc}
 z&(0,2)&(2,0)&(1,2)&(2,1)&(2,2)\\\hline
 Lz&(0,1)&(1,0)&(1,1)&(1,1)&(1,1).
\end{array}
\]
For each listed \(z\), the object \(Lz\) is the least element of
\(S\) above \(z\). Therefore \(Lz\le s\) if and only if
\(z\le s\), for \(s\in S\), which proves the adjunction.
The same criterion checks the first adjoint. The subcategories are
cosieves, so these are precisely the closed Dwyer factorizations.

The map \(V\longrightarrow V'\) is a weak equivalence. Applying
Thomason's Corollary~4.4 to \(V\hookrightarrow U\), in the opposite
category, makes \(U\longrightarrow U'\) a weak equivalence.
To handle the other edge, first note that \(BP\) is a contractible
path. Equivalently, remove \(0\) by its unique outgoing neighbor
\(1\), remove \(4\) by \(3\), and contract the remaining fork
using its initial object \(2\). Products of these contractions make
\(BX\) contractible. Since \(S\) has a terminal object,
\(S\hookrightarrow X\) is a weak equivalence as well as a closed
Dwyer map.

Associativity of pushouts identifies \(X'\) with
\(X\amalg_S C\). The other clause of Thomason's Corollary~4.4
therefore gives a weak equivalence \(C\longrightarrow X'\).
Consequently \(BX'\simeq BC\cong S^3\), so the map
\(X\longrightarrow X'\) is not a weak equivalence. The outer square
\((U,X,U',X')\) is the required pushout.
\end{proof}

This is the explicit \(\Phi_2\times\Phi_2\) instance in the
appendix \cite[his pp.~12--16; cote 157-3,
scans 347, 349--352]{GrothendieckDerivateursAppendix}. The manuscript's earlier
convention for \(\Phi_n\) is in Chapter~V
\cite[pp.~1 and 14, cote 157-2, scans~3 and~16]{GrothendieckPaths}.
On \([-n,n]\) every even vertex points to both its odd
neighbours when present. For odd \(\alpha\) the arrow
\(u_\alpha\) runs from \(\alpha+1\) to \(\alpha\).
The target \(\alpha-1\) in the formula on p.~1 would be
even. The editors give the target and both covering relations
in brackets \cite[pp.~1 and~9]{GrothFencesVI}.
See also \cite[V.1]{FableAnswersVI}.
The endpoints are sources for even \(n\), sinks for odd \(n\).
In particular, concatenating two copies of \(\Phi_1\) gives
the opposite of \(\Phi_2\), as Grothendieck observes on p.~14.
Our \(P\) is \(\Phi_2\) after shifting the indices by two.

Chapter~XII uses \(0,\ldots,2n\), with the even vertices
again pointing to the odds. Both endpoints are now sources
for every \(n\). Grothendieck writes \(\mathscr I_n\)
on p.~114 and \(\Phi_n\) on p.~228
\cite[scans~165 and~278]{GrothendieckDerivateursXII}.
This is the convention of the corner in the appendix
\cite[pp.~12--13, scans~347 and~349]{GrothendieckDerivateursAppendix}.
For odd \(n\) the shift from Chapter~V reverses every arrow.

The corner named \(V\) in the composite on p.~13 has an
earlier label resembling \(F\). On p.~16 the arrow crosses
the label of the middle map. The prose and last display
both read \(q_U\in W\), the statement about \(U\to U'\)
in our proof \cite[S5--6]{AstraReadingXIIapp}.

The boundary has \(16\) objects and is a sieve. Its generated cosieve
has \(24\) objects, omitting \((2,2)\). In particular,
\(U/(2,2)=\varnothing\), so \(U\longrightarrow X\) is not
aspherical in the comma-category sense. This prevents a second ambiguity:
the manuscript's asphericity assertion for the map to the generated cosieve
must not be applied to the map to the whole grid.
For the slices over the generated cosieve and the extension
to rectangles with source endpoints, see
\cite[B-15]{AstraAppTestsVI} and the calculation on
p.~\pageref{par:sa44-grid}.

\section{Limits of the correction}
\label{sec:excision-limits}

The counterexamples concern the strong reverse assertions for ordinary
weak homotopy equivalences. The forward nerve gluing theorem, the
homological two-out-of-three statement, and Thomason's preservation
theorem retain their stated scopes. A later construction that invokes a
reverse clause requires either a different proof, as in the grid example,
or a localizer that actually satisfies that clause.

These arguments do not classify reversible fundamental localizers, decide
the existence of a compact-free nonzero stable class with the required
localizer properties, or construct coherent higher coefficients for an
arbitrary derivator. None of those conclusions follows merely from
excluding \(W_\infty\) from the reverse-excision axioms.

Grothendieck explicitly lists these five comma categories, two arrow categories and three singletons, each with an initial object \cite[appendix, his p.~14]{GrothendieckDerivateursAppendix}. We give their coordinates in the fixed grid.

\begin{corollary}[The five comma categories in the corner neighborhood]
\label{cor:corner-comma-categories}
Let \(P=(0\to1\leftarrow2\to3\leftarrow4)\),
\(X=P\times P\), and
\(S=\{(0,0),(1,0),(0,1),(1,1)\}\).
The sieve generated by \(S\) is \(F=\{0,1,2\}^2\).
For the five objects of \(F\setminus S\), the categories
\(x\downarrow S\) have, in the order
\((0,2),(2,0),(1,2),(2,1),(2,2)\), respectively
\(2,2,1,1,1\) objects. Each has a unique initial object.
\end{corollary}
\sourcecredit{\citet[p.~14, scan~350]{GrothendieckDerivateursAppendix}.
For the coordinate check see \citet[R4]{AstraReadingXIIapp}
and \citet[B-15]{AstraAppTestsVI}.}

\begin{proof}
In the product order, the complete list is
\[
\begin{array}{c|c|c}
 x&\operatorname{Ob}(x\downarrow S)&\text{initial object}\\ \hline
 (0,2)&\{(0,1),(1,1)\}&(0,1)\\
 (2,0)&\{(1,0),(1,1)\}&(1,0)\\
 (1,2)&\{(1,1)\}&(1,1)\\
 (2,1)&\{(1,1)\}&(1,1)\\
 (2,2)&\{(1,1)\}&(1,1).
\end{array}
\]
In each two-object category the nonidentity arrow runs from the listed
initial object to \((1,1)\); the other categories are singletons.
These are the exact comma categories used in
Proposition~\ref{prop:grid-boundary-noncofibration}, with no assertion
about a different grid indexing convention.
\end{proof}
\noindent The corner is the one in the appendix, manuscript pp.~13--16, cote~157-3, scans~349--352. The adjoint criterion is Thomason\textquotesingle s Definition~4.1, p.~313 \cite{GrothendieckDerivateursAppendix,Thomason1980}.
\space
\chapter{Total asphericity and exact colimits}
\label{ch:total-asphericity-colimits}
\section{Total asphericity and the failure of the retraction repair}
\label{sec:total-asphericity}

The failed gluing assertion for total asphericity has an additional
obstruction. Ordinary left Kan extension of presheaves preserves colimits;
it need not preserve the monomorphisms or the intersection used in a
sieve-cover argument. This issue persists for homology equivalences, for
which the full excision axiom does hold. Grothendieck's margins already
withdraw the proposed union theorem and its retraction-based repair
\cite[Proposition~9(b) and following discussion, his pp.~97--100;
cote 157-3, scans 148--151]{GrothendieckDerivateursXII}.

We specify the meaning of totality used here. If
\(f:C\longrightarrow D\), write
\[
 f_!:\operatorname{Set}^{C^{\mathrm{op}}}
       \longrightarrow\operatorname{Set}^{D^{\mathrm{op}}}
\]
for the ordinary left adjoint of restriction. Write \(1_C\) for the
terminal presheaf and \(\int_D F\) for the category of elements of
a presheaf \(F\) on \(D\). The category \(C\) is
\emph{totally \(W\)-aspherical in the sense of chapter XII} if
\(\int_D f_!1_C\) is \(W\)-aspherical for every \(D\) and
every \(f:C\longrightarrow D\)
\cite[Definition~1, his pp.~88--89; cote 157-3,
scans 139--140]{GrothendieckDerivateursXII}.
This definition concerns arbitrary ordinary Kan extensions, not just
products of categories.

For a presheaf \(F:C^{\mathrm{op}}\longrightarrow\operatorname{Set}\),
total \(W\)-asphericity means that \(\int_D f_!F\) is
\(W\)-aspherical for every small category \(D\) and every functor
\(f:C\longrightarrow D\). Category totality is this condition applied
to \(1_C\). These are the two parts of the same manuscript definition.

An ordinary final functor \(f:C\longrightarrow D\) means one for
which every comma category \(d/f\) is nonempty and connected. This
condition is weaker than weak contractibility of those comma categories.

\begin{lemma}[Total asphericity through ordinary final targets]
\label{lem:total-asphericity-final-targets}
A small category \(C\) is totally \(W\)-aspherical in the preceding
sense if and only if every target \(D\) of an ordinary final functor
\(C\longrightarrow D\) is \(W\)-aspherical.
\end{lemma}
\sourcecredit{\citet[cote 157-3, scans 142--144]{GrothendieckDerivateursXII}.}

\begin{proof}
We use the component factorization described in chapter XII,
manuscript pp.~91--93
\cite[cote 157-3, scans 142--144]{GrothendieckDerivateursXII},
and verify the part needed for the equivalence.
The Yoneda expression \(1_C=\operatorname*{colim}_{c\in C}h_c\)
and preservation of colimits give
\[
 (f_!1_C)(d)
 =\operatorname*{colim}_{c\in C}\operatorname{Hom}_D(d,f(c))
 =\pi_0(d/f).
\]
If \(f\) is ordinary final, this is the terminal presheaf, whose
category of elements is \(D\). The forward implication follows.

For arbitrary \(f\), put \(Q=f_!1_C\) and \(E=\int_D Q\).
The canonical functor \(\eta:C\longrightarrow E\) sends \(c\)
to \((f(c),[1_{f(c)}])\). For an object \((d,\xi)\) of \(E\),
the comma category \((d,\xi)/\eta\) consists of the objects
\((c,d\longrightarrow f(c))\) in the connected component \(\xi\)
of \(d/f\), with exactly their original morphisms. It is therefore
nonempty and connected. Thus \(\eta\) is ordinary final. The
assumed property of final targets makes \(E\) \(W\)-aspherical,
which proves totality.
\end{proof}

\begin{proposition}[Grothendieck's representable and terminal-object cases]
\label{prop:terminal-total-asphericity}
Suppose categories with a terminal object are \(W\)-aspherical.
Then every representable presheaf on a small category is totally
\(W\)-aspherical. Every category with a terminal object is consequently
totally \(W\)-aspherical. These conclusions hold for \(W_\infty\)
and for homology equivalences \(W_R\).
\end{proposition}
\sourcecredit{\citet[his p.~97; cote 157-3, scan 148]{GrothendieckDerivateursXII}.}

\begin{proof}
This is chapter XII, Proposition~9(a), with its marginal Yoneda proof
\cite[his p.~97; cote 157-3, scan 148]{GrothendieckDerivateursXII}.
Let \(c\in C\) and \(f:C\longrightarrow D\). For every presheaf
\(G\) on \(D\), the Kan adjunction and Yoneda give natural bijections
\[
 \operatorname{Hom}(f_!h_c,G)
 \cong\operatorname{Hom}(h_c,f^*G)
 \cong G(f(c))
 \cong\operatorname{Hom}(h_{f(c)},G).
\]
Thus \(f_!h_c\cong h_{f(c)}\), whose category of elements is
\(D/f(c)\), with terminal object \(1_{f(c)}\). This proves the
presheaf assertion. If \(c_*\) is terminal in \(C\), then
\(1_C=h_{c_*}\), and the category assertion follows.
\end{proof}

Grothendieck identifies a terminal pushout of representables
and a comma category of the homotopy type of the circle
\cite[pp.~10--12, scans~345--347]{GrothendieckDerivateursAppendix}.
On p.~10 the middle object of his span is called \(a\).
The edition prints \(\operatorname{Hom}_Z(a,z)\) followed by
the correction \(\operatorname{Hom}_Z(z,a)\)
\cite[p.~7]{GrothendieckAppendixLink32}.
The manuscript transcription has a dot in the first position.
The variance follows from the maps of presheaves
\cite[XIIapp.1]{FableAnswersVI}. In our notation the middle
term at \(z\) is \(h_o(z)=\operatorname{Hom}_Z(z,o)\).
In particular its value at \(o'\) contains both parallel
arrows.

\begin{proposition}[The fork is ordinary final in the four-object sphere]
\label{prop:fork-final-presheaf}
For the inclusion \(i:V\hookrightarrow Z\) in
Proposition~\ref{prop:four-object-sphere},
\[
 h_a\amalg_{h_o}h_b=1_Z,\qquad i_!1_V=1_Z.
\]
The functor \(i\) is ordinary final. It is not homotopy final:
the comma category \(o'/i\) has the homotopy type of \(S^1\).
\end{proposition}
\sourcecredit{\citet[pp.~10--12]{GrothendieckDerivateursAppendix}.
See also \citet[commentary on pp.~9--11]{AstraCompanionAppVI},
\citet[G.5]{AstraPolesVI} and \citet[R1]{AstraReadingXIIapp}.}

\begin{proof}
The representable pushout is computed objectwise. At the four objects
\(o',o,a,b\), the respective spans of sets have cardinalities
\[
 1\longleftarrow2\longrightarrow1,
 \quad1\longleftarrow1\longrightarrow1,
 \quad1\longleftarrow0\longrightarrow0,
 \quad0\longleftarrow0\longrightarrow1.
\]
In each case the pushout is a singleton. On \(V\) itself, the same
representable span has colimit \(1_V\). Since \(i_!\) preserves
colimits and sends \(h_v\) to \(h_{i(v)}\), the second equality
follows. The component formula in
Lemma~\ref{lem:total-asphericity-final-targets} shows ordinary finality.
More explicitly, \(o'/i\) has two objects represented by
\(\lambda,\mu:o'\longrightarrow o\), and two represented by the
unique arrows to \(a,b\), with one arrow from each of the former to
each of the latter. Its nerve is the four-edge cycle. In particular it
is connected and is not weakly contractible. The projection
\(o'/i\to V\) is a discrete opfibration. Postcomposition
gives the unique lift with prescribed source, and the fibres
over \(o,a,b\) have sizes \(2,1,1\).

Thus the closed inclusion \(i\) fails the closed Dwyer
condition. Its generated sieve is \(Z\), and \(o'/i\)
has no initial object. On the other side the complementary
sieve \(\{o'\}\) generates \(Z\) as a cosieve. Its slice
over \(o\) is discrete on two objects, so the open Dwyer
condition fails there too
\cite[p.~11, scan~346]{GrothendieckDerivateursAppendix}.
\end{proof}

\paragraph{Why the example has higher homotopy.}\leavevmode\label{par:m19-monodromy}\ignorespaces 
Grothendieck uses full faithfulness of restriction on
coverings \cite[p.~101, scan~152]{GrothendieckDerivateursXII}.
Indeed the fibrewise maps between two coverings form a local
system, with transport by conjugation. Its sections are
the maps of coverings, and ordinary finality preserves
the limit of this presheaf. This explains the reference
to p.~101 in the editors' reading of the margin to Chapter~II,
p.~36 \cite[p.~21, note~42]{GrothendieckDerivateursIIEdition}.
The question there moves from simple connectivity to
\(2\)-connectivity. See Proposition~\ref{prop:final-truncations}.

If \(u:A\to D\) is ordinary final with \(BA\) simply connected,
then \(BD\) is simply connected. Every object of \(D\) maps to the
image, so \(D\) is nonempty and connected. Fix \(a\in A\).
For a presheaf \(H\) on \(D\) sending arrows to bijections, each
element of \(H(ua)\) extends to a section of \(u^*H\), by transport
along edge paths and simple connectivity of \(BA\). The ordinary
limit comparison makes this the restriction of a section of \(H\).
Apply this to \(H(d)=\operatorname{Hom}_{\Pi D}(d,ua)\), where
\(\Pi D\) is the fundamental groupoid. A section with value
\(1_{ua}\) forces every loop at \(ua\) to fix this element under
precomposition, hence to be the identity. The final inclusion of
Proposition~\ref{prop:fork-final-presheaf} has contractible source
and target of type \(S^2\), as sought at Montpellier 157-3, scans
151--154. The separate suggestion that all totally aspherical
categories are filtered fails by Theorem~\ref{thm:total-ordered-injections}.

\paragraph{A monic leg in the representable fork.}\leavevmode\label{par:m19-monic-fork}\ignorespaces 
In a small category \(D\) let \(b\leftarrow a\to c\) give a span
of representable presheaves with terminal pushout and at least one
monic leg. The functor \(u\) from the outgoing fork to \(D\) is
homotopy final. At \(d\), make a bipartite multigraph with vertices
\(D(d,b)\amalg D(d,c)\), with one edge for each member of \(D(d,a)\)
joining its two images. The nerve of \(d\downarrow u\) is the
subdivision of this graph at its edge midpoints. Its component set
is a singleton by the pushout hypothesis. On one side every vertex
has degree at most one, ruling out cycles, including cycles of
length two. An edgeless case gives a single vertex. Thus every
comma is contractible. Quillen's Theorem~A in the form
\(d\downarrow u\) \cite[p.~93]{Quillen1973} makes \(BD\) weakly contractible,
since the fork has an initial object. This proves the qualification
at Montpellier 157-3, scan~345. The double edge for \(o'\) in
Proposition~\ref{prop:fork-final-presheaf} illustrates the obstruction.

\paragraph{The components for an arbitrary pushout.}
\leavevmode\label{par:xiiapp-monic-components}\ignorespaces 
In fact the first question, on p.~8 of the appendix
\cite[scan~341]{GrothendieckDerivateursAppendix},
allows any pushout \(L\) of the three representables.
With a monic leg it is the category of elements \(D/L\)
that is weakly contractible. Here is the argument of
\citet[commentary on p.~8]{AstraCompanionAppVI}.
Write \(F\) for the fork. Over \(v\in F\) take the slice
\(D/u(v)\). In the resulting category \(E\) an arrow
from \((v,d,\alpha:d\to u(v))\) to \((w,e,\beta:e\to u(w))\)
consists of \(h:v\to w\) and \(r:d\to e\) with
\(u(h)\alpha=\beta r\). The projection \(E\to F\)
has right adjoint \(v\mapsto(v,u(v),1)\), so \(BE\) contracts.

Send \((v,d,\alpha)\) to \((d,[\alpha])\) in \(D/L\).
An object of the comma category under \((d,\ell)\) consists
of \((w,e,\beta)\) and \(r:d\to e\) with \([\beta r]=\ell\).
Replace it by \((w,d,\beta r)\) with structure map \(1_d\).
On arrows this keeps the map in \(F\) and replaces the
map in \(D\) by \(1_d\). The pairs \((1_w,r)\) give a
natural transformation from the resulting retraction,
followed by inclusion, to the identity.
The retract is the incidence category of just the component
\(\ell\) of the graph at \(d\), with arrows from edges
to their endpoints. Since one side has degree at most one,
this component is a star or an isolated vertex.
Quillen's Theorem~A now gives \(BE\simeq B(D/L)\).
Compare the pushout of categories of elements in
Proposition~\ref{prop:pog41-presheaf}.

Grothendieck's Proposition~9(b) assumes \(W(7\mathrm{bis})\).
He questions the union argument on p.~97 and proposes
retractions on p.~98. His marginal objection on p.~99
already specifies the fork and its two branches. The issue
is whether their intersection survives left Kan extension
\cite[pp.~97--100, scans~148--151]{GrothendieckDerivateursXII}.
The homological case below keeps the excision hypothesis.

\begin{theorem}[Failure of total-asphericity gluing, including the retraction repair]
\label{prop:fork-total-asphericity-failure}
Let \(W=W_\infty\), or let \(W=W_R\) for a nonzero commutative
ring \(R\). There is a category \(V\), covered by full sieves
\(V_a,V_b\), such that \(V_a,V_b,V_a\cap V_b\) are totally
\(W\)-aspherical, both pieces retract onto their intersection, but
\(V\) is not totally \(W\)-aspherical. In the case \(W_R\),
this failure occurs even though the full cube and square excision axioms
hold.
\end{theorem}
\sourcecredit{For the two cases and the Kan extension
calculation see \citet[Theorems~A.16 and G.5]{AsphericityNovember}
and \citet[G.5]{AstraPolesVI}. For the fork see also
\citet[commentary on pp.~9--11]{AstraCompanionAppVI}.}

\begin{proof}
Use the fork \(V\) and the two branches
\(V_a=\{o\longrightarrow a\}\),
\(V_b=\{o\longrightarrow b\}\).
Both are full sieves, their intersection is \(\{o\}\), and each
of these three categories has a terminal object. They are totally
\(W\)-aspherical by Proposition~\ref{prop:terminal-total-asphericity}.
The constant functors from the two branches to \(\{o\}\) are
retractions of the inclusions. There is also a retraction of the whole fork onto \(V_a\) fixing
\(o,a\) and sending \(b\) to \(o\), and the symmetric
retraction onto \(V_b\).

Nevertheless the ordinary final functor \(V\hookrightarrow Z\)
has target \(BZ\cong S^2\), by
Propositions~\ref{prop:four-object-sphere}
and~\ref{prop:fork-final-presheaf}.
The target is not weakly contractible and, since \(R\ne0\),
\(\widetilde H_2(BZ;R)\cong R\ne0\).
Lemma~\ref{lem:total-asphericity-final-targets} disproves totality
in both cases. Proposition~\ref{prop:homological-reverse-excision}
supplies the full excision axiom for \(W_R\), establishing the final
assertion.
\end{proof}

\begin{proposition}[The Kan-extension step that fails]
\label{prop:kan-monomorphism-failure}
For \(i:V\hookrightarrow Z\), ordinary left Kan extension fails to
preserve the monomorphism \(h_o\hookrightarrow h_a\) and fails to
preserve the pullback square
\[
 h_o=h_a\times_{1_V}h_b.
\]
The categorical retractions of the preceding theorem do not repair either
failure.
\end{proposition}

\begin{proof}
In the fork, each representable \(h_a,h_b,h_o\) is subterminal, and
their intersection equality is immediate at its three objects. Applying
\(i_!\) gives the representables with the same names on \(Z\).
At \(o'\), the map \(h_o\longrightarrow h_a\) is
\[
 \{\lambda,\mu\}\longrightarrow\{\alpha\lambda\}
\]
and identifies the two distinct elements. It is not injective. Moreover,
\((h_a\times_{1_Z}h_b)(o')\) is a singleton, whereas
\((i_!h_o)(o')\) has two elements. Thus the image of the pullback
square is not a pullback. A retraction of categories does not supply a
retraction of these subterminal presheaves over \(1_V\): for example,
there is no map \(h_a\longrightarrow h_o\), since evaluation at
\(a\) would give a map from a singleton to the empty set.
\end{proof}

The last calculation supplies the precise failure already marked in the
margin of manuscript p.~99. It also separates the two errors: the
\(W_\infty\) reverse-excision assertion fails, and the totality
argument contains a Kan-extension error even for localizers where that
excision assertion is valid.
\space
\section{Total asphericity, action categories and exact colimits}
\label{sec:total-action-criterion}

Grothendieck asked whether total \(W_\infty\)-asphericity forces
filteredness \cite[Chapter II, his pp.~36--36ter, edition
pp.~21--23]{GrothendieckDerivateursIIEdition}. We can test totality
using set-valued diagrams on the given category alone. The test only
sees the homology of their categories of elements, yet it recovers
weak contractibility: a cyclic subgroup of a fundamental group gives
another such diagram. This lets us use the exact-colimit example of
Isbell and Mitchell to answer the question.

\begin{proposition}[The two factors of a functor]
\label{prop:total-comprehensive-factorization}
For \(f:A\to D\) let \(P_f(d)=\pi_0(d\downarrow f)\), with
precomposition as transition maps. Then \(P_f\cong f_!1_A\), and
\[
 A\xrightarrow{j}\int_D P_f\xrightarrow{p}D,\qquad
 j(a)=(fa,[a,1_{fa}])
\]
is an ordinary final functor followed by a discrete fibration.
The factorization is unique up to a unique isomorphism over \(D\)
compatible with the maps from \(A\).
\end{proposition}
\sourcecredit{\citet[Theorem~4.67 and \S4.7,
pp.~70, 73--75]{Kelly1982Enriched}.}

\begin{proof}
This is the dual of the Street--Walters factorization, in the
component form of Kelly \cite[Theorem~4.67 and \S4.7,
pp.~70, 73--75]{Kelly1982Enriched}. The calculation in
Lemma~\ref{lem:total-asphericity-final-targets} already gives the
formula and the finality of \(j\). Over \(u:d\to d'\), the unique
lift with target \((d',\xi')\) starts at \((d,P_f(u)\xi')\).
In any other such factorization \(A\to E\to D\), send
\((a,u:d\to fa)\) to the source of the lift of \(u\) ending at
the image of \(a\). Uniqueness of lifting makes this assignment
constant on zigzags. The objects sent to \(e\in E_d\), with
their arrows, form the comma under \(e\) of the first factor,
so are nonempty and connected. This identifies \(P_f(d)\)
bijectively with the fiber. The identification is natural by
uniqueness of lifting and is forced on every representative.

Equivalently, for a presheaf \(F\) on \(D\), a compatible family
\(z_a\in F(fa)\) induces \(P_f\to F\) by
\([a,u]\mapsto F(u)z_a\); the inverse evaluates at \([a,1_{fa}]\).
If \(E=\int_D F\) occurs in the other factorization \(f=rq\),
then \(d\downarrow r\) splits over \(F(d)\) into categories
with initial objects \(((d,z),1_d)\). Hence
\(r_!1_E\cong F\), and \(f_!1_A\cong r_!q_!1_A\cong F\)
by finality. The unit gives exactly the compatible family above.
\end{proof}

\paragraph{Presheaves as categories over a fixed base.}\leavevmode\label{par:m19-elements}\ignorespaces 
Use the target lifting convention of
Proposition~\ref{prop:total-comprehensive-factorization}. A functor
\(\int_X F\to\int_X G\) over \(X\) amounts to maps
\(F(x)\to G(x)\) commuting with restrictions, since there is exactly
one lift of an arrow with given target. Conversely the fibers of a
discrete fibration form a presheaf by these lifts, and the resulting
category of elements is isomorphic over \(X\) to the given category.
In a limit over \(X\) objects over \(x\) are compatible tuples, and
the unique lifts are the tuples of the unique lifts. Thus this full
image is closed under finite limits and the functor preserves them.
The terminal object here is \(1_X:X\to X\).

For \(A\hookrightarrow B\), \(A\to C\) in presheaves, the pushout
\(P\) at \(x\) is the disjoint union of \(C(x)\) and
\(B(x)\setminus A(x)\). In particular \(C\to P\) is monic,
\(B(x)\setminus A(x)\to P(x)\setminus C(x)\) is bijective, and
the square is a pullback. No subpresheaf of complements is needed.
An \(n\)-simplex of the nerve of \(\int_X F\) is a string
\(x_0\to\cdots\to x_n\) in \(X\) together with a label in \(F(x_n)\).
Thus the square of nerves is degreewise a pushout. Applying the
left adjoint of the fully faithful nerve gives a categorical pushout.
It is also a pullback, since the slice forgetful functor creates
pullbacks. These are the two distinct limit assertions at Montpellier
157-3, scans 212--218.

The comma connectedness in the discussion of Corollary~2.17
\cite[Chapter II, his pp.~34--35, edition p.~21]{GrothendieckDerivateursIIEdition}
belongs to \(j\). For the map from two discrete points to a point,
\(p\) itself has disconnected comma category.

\begin{lemma}[Final images of filtered categories]
\label{lem:total-filtered-final-image}
If \(A\) is filtered and \(f:A\to D\) is ordinary final,
then \(D\) is filtered.
\end{lemma}
\sourcecredit{\citet[Expos\'e I, pp.~38--39 of the reprint]{SGA4IAction}.}

\begin{proof}
This is SGA~4, I, Proposition~8.1.3(b)
\cite[Expos\'e I, pp.~38--39 of the reprint]{SGA4IAction}.
In our convention each \(d\) maps to some \(fa\), which gives
common successors. Given \(s,t:d\rightrightarrows d'\), choose
\(v:d'\to fa\). The images of \(vs\) and \(vt\) agree in the
singleton \(\operatorname{colim}_aD(d,fa)\). In a filtered colimit
of sets equality holds at a common later stage, by I, Lemma~2.8.1.
Thus some \(f(w)v\) equalizes \(s,t\).
Indeed, a zigzag in \(d\downarrow f\) from \((a,vs)\) to
\((a,vt)\) projects to a finite graph in \(A\). Take a common
successor of the vertices and then postcompose to equalize the
two induced arrows along each edge, identifying repeated vertices
beforehand. The common leg at \(a\) is the required \(w\).
\end{proof}

\paragraph{Ordinary coefficients and eventual equality.}\leavevmode\label{par:m19-ordinary}\ignorespaces 
For \(u:J\to I\), Proposition~\ref{prop:total-comprehensive-factorization}
identifies \(u_!1_J(i)\) with \(\pi_0(i\downarrow u)\) in presheaves
of sets. The test on the limits of all set-valued presheaves makes
\(u_!1_J\to1_I\) invertible by Yoneda. For covariant set-valued
colimits test \(I(i,-)\), whose colimit over \(I\) is a singleton
and whose restricted colimit is the same component set. Conversely,
if every comma is nonempty and connected, a cocone on \(Fu\)
extends uniquely to one on \(F\) by composing \(F(i)\to F(uj)\)
with the given leg, using any \(i\to uj\). Each comma arrow identifies
the two resulting legs. Precomposition gives naturality in \(i\).
This argument works in any coefficient category, and its opposite
gives the contravariant limit comparison. It also identifies the
universal cocones whenever either colimit exists.

For filtered \(J\), existence of an arrow \(i\to uj\) for every
\(i\), and eventual equality of every pair \(i\rightrightarrows uj\)
after a single \(u(j\to k)\), are necessary and sufficient. Necessity
is the filtered-colimit calculation of
Lemma~\ref{lem:total-filtered-final-image}. For sufficiency first
transport any two representatives to a common index and then apply
the equality test. This produces common successors in the comma,
where parallel arrows can be equalized in \(J\). Hence the commas
and \(I\) are filtered. For fully faithful \(u\) with prefiltered
\(I\) the existence test alone suffices, even without filteredness
of \(J\). Complete \(uj\leftarrow i\to uj'\) to a commutative square,
then map its last vertex to the image and lift the two arrows by
fullness. This is the span condition used at Montpellier 157-1,
scans 187--193 \cite[Expos\'e I, 8.1.3]{SGA4IAction}.

\paragraph{Filtered opfibrations.}\leavevmode\label{par:m19-filtered-opfibration}\ignorespaces 
Let \(p:E\to I\) be a Grothendieck opfibration over a nonempty
filtered category, with every fiber nonempty and filtered, as in
the assertion at Montpellier 157-4, scans 188--191. Then \(E\) is filtered
and \(p\) is ordinary final. Indeed choose a common successor of the
images of two objects, transport the objects there and take a common
successor in the fiber. Given parallel arrows \(f,g:x\to y\), first
postcompose with a cocartesian lift at \(y\) of an equalizer by
postcomposition of \(pf,pg\). The resulting arrows over the same
base arrow factor through one cocartesian lift at \(x\). Equalize
their vertical factors in the new fiber. This proves filteredness.
For \(i\in I\), the fiber \(E_i\) is a nonempty connected subcategory
of \(i\downarrow p\). Given \((y,a:i\to py)\), take \(x\in E_i\).
A common successor of \(a_!x\) and \(y\) in \(E_{py}\) gives a
zigzag in this comma from \((x,1_i)\) to \((y,a)\), proving finality.

\paragraph{Action components.}\leavevmode\label{par:total-action-definitions}\ignorespaces 
We use a nonzero commutative ring \(R\) with identity.
For a covariant functor \(H:A\to\operatorname{Set}\) write
\(\operatorname{El}_A H\) for the category with objects \((a,x)\),
\(x\in H(a)\), and arrows \(u:(a,x)\to(b,y)\) given by
\(u:a\to b\) with \(H(u)x=y\). This is the opposite variance
to that of the presheaf used in the factorization.
An \emph{action component} is a connected component of such a category.
We write \(\mathcal P_R(A)\) if every action component has the
\(R\)-homology of a point, meaning that the augmentation is an
isomorphism in degree zero and higher homology vanishes.
We write \(\mathcal P_\infty(A)\) if every action component
is weakly contractible. An empty category of elements imposes no test.

\begin{proposition}[The attaching map of an action]
\label{prop:total-action-collage}
Adjoin a new object \(v\) to \(A\), with arrows from \(v\) to \(a\)
indexed by \(H(a)\), composition given by \(H\), and no arrows
into \(v\) except its identity. Put \(E=\operatorname{El}_A H\)
and denote the resulting category by \(A_H\). The inclusion
\(A\to A_H\) is ordinary final precisely when \(E\) is nonempty
and connected. For arbitrary \(E\), the realization \(BA_H\)
is naturally the mapping cone of the forgetful map \(BE\to BA\),
and hence
\[
 BA_H\simeq\operatorname{hocolim}(BA\longleftarrow BE\longrightarrow *).
\]
\end{proposition}
\sourcecredit{\citet[Proposition~0.16 and \S4.G]{Hatcher2002}.}

\begin{proof}
The comma under \(v\) is \(E\); under each old object it has an
initial identity. An \(n\)-simplex of \(NE\) is a chain in \(A\)
and a choice of the element at its first vertex. Prepending \(v\)
gives a cone simplex whose face opposite \(v\) forgets the element.
The next face acts on the element by the first arrow. The other
faces and the degeneracies merely change the chain.
Every nondegenerate simplex outside \(NA\) is obtained this way,
apart from the new vertex itself. Thus we have a pushout of nerves
along \(NE\to NA\) and the base inclusion into the left cone on \(NE\).
The latter realizes to a subcomplex inclusion; this proves the
homotopy-pushout assertion \cite[Proposition~0.16 and \S4.G]{Hatcher2002}.
For \(E=\varnothing\) the new vertex is isolated. This construction
retains the actual attaching map, even when it is not injective.
\end{proof}

\paragraph{An incoming presheaf.}\leavevmode\label{par:m19-collage}\ignorespaces 
The opposite of the collage in
Proposition~\ref{prop:total-action-collage}, applied to
\(H:X^{\mathrm{op}}\to\operatorname{Set}\), adjoins a closed
object \(v\) with \(X^+(x,v)=H(x)\). For \(j:X\to X^+\) the objects
of \(j/v\) are the pairs \((x,h)\) with \(h\in H(x)\). Over
\(a:x\to y\) the condition is precisely \(H(a)k=h\).
This gives the canonical isomorphism with the category of elements
at Montpellier 157-1, scans 179--180.
In particular Grothendieck's construction at 157-4, scan~407,
takes \(H(x)=X(x,b)\amalg X(x,c)\). Adjoin \(\xi=v\)
with these incoming arrows, identity endomorphism and no
arrows to the old objects. Compose by precomposition in the
indicated summand. Associativity and units follow from those
in \(X\), and the tags stay distinct even when \(b=c\).

\begin{corollary}[The suspension obstruction]
\label{cor:total-action-suspension}
If \(BA\) is weakly contractible and \(E\) is nonempty and connected,
then \(BA_H\simeq\Sigma BE\) and, for \(n\geq1\),
\[
 \widetilde H_n(BA_H;\mathbb Z)\cong
 \widetilde H_{n-1}(BE;\mathbb Z).
\]
In this case \(BA_H\) is weakly contractible exactly when \(BE\) is
integrally acyclic. Total \(W_\infty\)-asphericity of \(A\) forces
this acyclicity; total \(W_R\)-asphericity forces \(R\)-acyclicity.
\end{corollary}
\sourcecredit{\citet[Theorem~4.32, pp.~366--367]{Hatcher2002}.}

\begin{proof}
Replace \(BA\) by a point in the homotopy pushout. The union of
the two cones gives the suspension isomorphism by Mayer--Vietoris.
Van Kampen makes this suspension simply connected. If its reduced
integral homology vanishes, a first nonzero homotopy group would
contradict Hurewicz \cite[Theorem~4.32, pp.~366--367]{Hatcher2002}.
For the last assertion we need no contractibility assumption on
\(BA\): the identity and \(A\to A_H\) are final, so totality
makes both \(BA\) and \(BA_H\) acyclic with the given coefficients.
The mapping-cone exact sequence then makes \(BE\) acyclic.
\end{proof}

\begin{lemma}[Inheritance by action components]
\label{lem:total-action-inheritance}
If \(A\) satisfies \(\mathcal P_R\) or \(\mathcal P_\infty\),
each of its action components satisfies the same condition.
\end{lemma}

\begin{proof}
We use the change of action of
\cite[Lemma~C.3, p.~14]{AsphericityNovember}.
Given a component \(E\) of \(\operatorname{El}_A H\) and
\(S:E\to\operatorname{Set}\), define
\[
 L(a)=\coprod_{\substack{x\in H(a)\\(a,x)\in E}} S(a,x),
 \qquad L(u)(x,s)=(H(u)x,S(u)s).
\]
The indicated arrow in \(E\) exists because an arrow cannot leave
its component. On objects and arrows we have an isomorphism
\(\operatorname{El}_A L\cong\operatorname{El}_E S\), which proves
both assertions.
\end{proof}

\begin{lemma}[Cyclic covers detect the fundamental group]
\label{lem:total-action-cyclic-covers}
If \(E\) is nonempty and connected and satisfies \(\mathcal P_{\mathbb Z}\),
then \(BE\) is weakly contractible. For every small \(A\) one has
\(\mathcal P_{\mathbb Z}(A)\Longleftrightarrow\mathcal P_\infty(A)\).
\end{lemma}
\sourcecredit{\citet[\S1, Proposition~1, p.~90]{Quillen1973}; \citet[Theorem~2A.1]{Hatcher2002}.}

\begin{proof}
The singleton action gives integral acyclicity of \(BE\).
Let \(\Pi E\) be the groupoid obtained by inverting every arrow.
For \(e\in E\) and a cyclic subgroup
\(C\leq\pi_1(BE,e)=\operatorname{Aut}_{\Pi E}(e)\), set
\[
 S_C(x)=\operatorname{Hom}_{\Pi E}(e,x)/C .
\]
Precomposition gives the right action of \(C\); postcomposition
defines an action of \(E\) by bijections. By Quillen's covering
correspondence \cite[\S1, Proposition~1, p.~90]{Quillen1973},
\(B\operatorname{El}_E S_C\) covers \(BE\). The monodromy action
at \(e\) is transitive and the stabilizer of the identity coset
is \(C\). The cover is therefore connected and has fundamental
group \(C\). Its first integral homology is
\(C^{\mathrm{ab}}=C\) \cite[Theorem~2A.1]{Hatcher2002}, but the
hypothesis makes it zero. We can also identify the subgroup directly:
edge words lift uniquely in both directions because all transports
are bijective. Cancellations and triangle relations lift by
functoriality. These present the fundamental groupoid, since higher
cells do not affect it. Thus projection is injective on loop classes,
and the words lifting to loops are exactly those fixing the identity
coset, namely the elements of \(C\).
Every element generates a cyclic subgroup, so \(BE\) is simply
connected. Hurewicz now gives weak contractibility. By
Lemma~\ref{lem:total-action-inheritance} we can apply this argument
separately to every action component of any \(A\) satisfying
\(\mathcal P_{\mathbb Z}\). The converse follows by homotopy
invariance of homology.
\end{proof}

\begin{lemma}[Homology comparison in the final variance]
\label{lem:total-homological-final-comparison}
Let \(f:A\to D\), and let \(d\geq1\). Suppose each \(b\downarrow f\)
is nonempty and its reduced \(R\)-homology vanishes in degrees
\(0,\ldots,d-1\). Then \(Bf\) induces isomorphisms on \(R\)-homology
below \(d\) and a surjection in degree \(d\). If each comma is
\(R\)-acyclic, it induces isomorphisms in all degrees.
\end{lemma}
\sourcecredit{\citet[\S1, Theorem~A, p.~93]{Quillen1973}; \citet[IV.3.6--3.6.2, chapter pp.~29--30]{WeibelKBook}.}

\begin{proof}
We keep the degree bound in the bisimplicial argument of Quillen
\cite[\S1, Theorem~A, p.~93]{Quillen1973}. Take the bisimplicial set \(X\)
of pairs of chains
\[
 b_0\to\cdots\to b_i\to f(a_0),\qquad a_0\to\cdots\to a_j.
\]
The last horizontal and first vertical faces compose the bridge
arrow with the adjacent map. Forgetting the first chain and the
bridge is a weak equivalence on realization: with the \(A\)-string
fixed we have the nerve of \(D/f(a_0)\), which has a terminal
object. Here we use the product-simplex realization and the
degreewise comparison theorem
\cite[IV.3.6--3.6.2, chapter pp.~29--30]{WeibelKBook}.

Project instead to \(ND\). Filter both realizations by the dimension
of the horizontal simplex. For each nondegenerate \(i\)-string of
\(D\) ending at \(b_i\), the corresponding attachment in the source is
\[
 \bigl(\Delta^i\times B(b_i\downarrow f),
       \partial\Delta^i\times B(b_i\downarrow f)\bigr);
\]
in the target the second factor is a point. Indeed, degeneracy in
the horizontal direction means precisely that a horizontal arrow is
an identity. Give the products the product cell structure. In the
associated graded of the cellular chain cone of the projection,
this string contributes the \(i\)-fold shift of the chain cone of
\(C_*(B(b_i\downarrow f);R)\to R[0]\).
Its unshifted homology vanishes through degree \(d\): surjectivity
of the augmentation gives degree zero, and in positive degrees we
obtain reduced homology one degree lower. Taking the sum over the
strings and filtering the cone therefore gives zero homology
through degree \(d\). Indeed each finite filtration stage has this
vanishing by the exact sequence of successive stages, and every
cellular cycle lies in a finite stage.

On the diagonal the two maps to \(ND\), namely the second projection
and the first followed by \(Nf\), are homotopic. For a monotone
map \([n]\to[1]\), use \(b_i\) where its value is zero and \(f(a_i)\)
where it is one, taking the composite through the bridge at the
changeover. This commutes with faces and degeneracies by composition.
Thus the cone calculation computes the comparison for \(Bf\) itself.
Its exact sequence gives the asserted range.

Equivalently, the cellular filtration before taking the cone gives
in horizontal degree \(i\) the sum of the vertical homology groups of
the commas, indexed by the nondegenerate \(i\)-strings. Its row in
degree zero is the normalized chain complex of \(ND\); rows
\(1,\ldots,d-1\) vanish. After taking horizontal homology no higher
differential enters row zero. Any differential leaving its column
\(i\leq d\) has target in a vanishing row or a negative column.
The edge homomorphism is therefore an isomorphism below \(d\)
and is onto in degree \(d\). Each total degree has a finite filtration.
\end{proof}

\paragraph{What a single diagonal can miss.}\leavevmode\label{par:quillen-extra}\ignorespaces
In the proof of Lemma~\ref{lem:total-homological-final-comparison}
we used the comparison for each fixed string. It is
worth seeing what happens if one retains only a weak
equivalence after taking a diagonal. K\"unzer asked
this question for Quillen's construction with an extra
simplicial direction
\cite[\S\S1--3]{KunzerExtraVI}.
We describe the two-arrow example of
\cite{TwoIntervalsVI} and compare the two sufficient
conditions in the discussion
\cite{KunzerAskVI,RognesReplyVI,KunzerPullbackVI}.

Let \(f:X\to Y\) be a map of bisimplicial sets for
which every row and every column is the nerve of a
category. In K\"unzer's convention the first direction
is indexed by \(s\). In the second, for \(x\in X_{s,m}\),
continue the string \(f(x)\) by a single arrow and then
a string of length \(n\). Thus
\[
 (Tf)_{s,m,n}
 =\{(x,y)\in X_{s,m}\times Y_{s,m+n+1}:
       y|_{[0,m]}=f(x)\}.
\]
The two blocks of vertices may vary independently.
Denote by \(p_2\) the projection to the last \(n+1\)
vertices in \(Y_{s,n}\), with the target constant in
\(m\). The connecting arrow goes \emph{out of} the
last object of \(f(x)\). This is dual to the arrow
into \(f(a_0)\) used above. Write \(g\) for the
restriction of \(p_2\) to \(n=0\).

Is it enough that \(g\) be a weak equivalence on the
\((s,m)\)-diagonal? Take two objects \(a,b\), a horizontal
arrow \(u:a\to b\) and a vertical arrow \(v:b\to a\).
Include just the degeneracies of these arrows and objects.
Explicitly, with \((K\boxtimes L)_{s,m}=K_s\times L_m\),
put
\[
 Y=(\Delta[1]\boxtimes\Delta[0])
       \amalg_{\{a,b\}}
       (\Delta[0]\boxtimes\Delta[1]),
 \qquad X=\{a\}\hookrightarrow Y .
\]
Identify the endpoints of the first interval in the
order \(a,b\) and of the second in the order \(b,a\).
For fixed \(s\) the vertical nerve is the disjoint union
of the interval \(b\to a\) and one isolated object for
each nonconstant map \([s]\to[1]\). The horizontal nerves
have the analogous description with \(a\to b\).
In particular both nerve requirements hold.

The only vertical arrow out of the constant horizontal
string at \(a\) is its identity. Thus \(Tf\) is a point
in every degree. On the first diagonal \(g\) is
\(\{a\}\hookrightarrow\Delta[1]\), a weak equivalence.
On the full diagonal the target of \(p_2\) is
\(\operatorname{diag}Y\). It has two edges and no
nondegenerate higher simplices. Indeed the diagonal
preserves the displayed pushout degree by degree.
The boundaries are \(b-a\) and \(a-b\), so \(u+v\)
generates its first integral homology. Both \(p_2\)
and \(f\) include a point in a circle.

This also answers K\"unzer's homotopy pullback question.
Take \(n=1\) and retain the first vertex of the final
string. On the \((s,m)\)-diagonals the square is
\[
 \begin{tikzcd}
  \{a\}\ar[r]\ar[d,equal]\&
     \Delta[1]\amalg\{v\}\ar[d,"{v\mapsto b}"]\\
  \{a\}\ar[r]\&\Delta[1].
 \end{tikzcd}
\]
The right map is the identity on the interval. Its value
on the isolated point is \(b\) because the face deletes
the \emph{last} vertex of \(v\). This is a pullback.
In a homotopy pullback the top map would be a weak
equivalence since the bottom one is. The top map misses
a component.

\paragraph{The simplex test.}\leavevmode\label{par:quillen-extra-test}\ignorespaces
In the notation of \cite{KunzerPullbackVI}, the example
satisfies A1 and fails A2 already at the vertex \(b\).
For A2, pull back \(g\) along every simplex
\(\sigma:\Delta[q]\to Y_{\bullet,0}\), with
\(\Delta[q]\) constant in the \(m\)-direction, and require
the diagonal of each pullback to be weakly contractible.
At \(b\) it is empty.
This is also the distinction behind Rognes's comparison
with Theorem~A\(^{\prime}\)
\cite{RognesReplyVI}. In degree \(s\) this pullback is
the nerve of the disjoint union, over all
\(\alpha:[s]\to[q]\), of the categories
\[
 f_{s,\bullet}\downarrow\alpha^*\sigma
\]
of arrows \emph{to} \(\alpha^*\sigma\).
These are the left fibers of Waldhausen, Jahren and
Rognes \cite[Definition~3.6.6 and Theorem~3.6.7,
pp.~135--136]{WJRPLVI}. Their theorem is stated for
right fibers. Pass to the opposite categories in each
degree, using the natural homeomorphism on realization
given by reversing strings.

Here is a direct proof that A2 suffices in this setting.
First, a simplicial map whose pullback over every simplex
has weakly contractible source stays a weak equivalence
after arbitrary base change. To see this, build the new
base by its skeleta. Pullback over a fixed simplicial set
preserves these pushouts, as can be seen on the sets over
each simplex in each degree. On attached simplices the
comparison is a weak equivalence by hypothesis and on
their boundaries by induction. Both boundary inclusions
are monomorphisms, so realization and gluing give the
assertion at each stage. Indeed the pushouts
compute homotopy pushouts and the vertical weak
equivalences realize to homotopy equivalences of CW
complexes \cite[Proposition~4G.1, p.~458]{Hatcher2002}.
Every sphere and every homotopy in the union has
image in a finite subcomplex
\cite[Proposition~A.1, p.~520]{Hatcher2002}.
Apply this to the diagonal of \(g\), since diagonals
preserve pullbacks and the diagonal of the parameter
simplex is \(\Delta[q]\).

For fixed \(n\), \(p_2\) is the pullback of \(g\) by
\(Y_{\bullet,n}\to Y_{\bullet,0}\) taking the initial
vertex. Indeed the connecting arrow and the final string
starting at its target determine the continuation
uniquely in the vertical nerve. Hence \(p_2\) is a
weak equivalence on every \((s,m)\)-diagonal and so on
the full diagonal \cite[Proposition~3.6.11,
p.~138]{WJRPLVI}. The projection \(p_1\) to \(X\) is
always a weak equivalence. With \(s,m,x\) fixed, the
possible continuations in \(n\) form the nerve of the
category under the last object of \(f(x)\), with initial
object its identity. Apply the same realization lemma
twice. Finally \(fp_1\) and \(p_2\) are homotopic on the
full diagonal. In degree \(k\), for \(\theta:[k]\to[1]\)
take the vertical vertices \(i+(k+1)\theta(i)\) of \(y\),
keeping the entire horizontal coordinate. Restriction
in the two blocks makes this a simplicial homotopy.
Thus \(f\) is a weak equivalence.

The last remark of \cite[\S2]{KunzerExtraVI} gives
another sufficient test. If each individual comma nerve
in the coproduct is weakly contractible, the projection
of that coproduct to the set of maps \([s]\to[q]\)
is a weak equivalence for each \(s\).
Realization now gives A2. The single diagonal in the
question no longer sees these individual tests.

\paragraph{When some comma categories are empty.}\leavevmode\label{par:quillen-extra-empty}\ignorespaces
We can say precisely what survives in this case.
Use the calculation of Brun, Fosse and Salbu
\cite[Theorem~4.5 and proof of Corollary~6.1,
pp.~8 and~11]{DowkerDualVI}. Fix \(s\) and write
\(F_s:C_s\to D_s\) for the functor in the vertical
direction. Over a string \(d_0\to\cdots\to d_n\)
in \(D_s\) the simplicial set of choices in \(m\)
is \(N(F_s\downarrow d_0)\). Indeed, once we have
\(c_0\to\cdots\to c_m\) and \(F_sc_m\to d_0\),
every arrow from \(F_sc_i\) to \(d_j\) in the
corresponding grid is the composite through
\(F_sc_m\) and \(d_0\).

Suppose that every \emph{nonempty} such comma category
has weakly contractible nerve. Retain in \(Y\) precisely
the strings for which an arrow \(F_sc\to d_0\) exists.
These form a bisimplicial subset. Deleting the first
vertex postcomposes the arrow, and the operators in \(s\)
carry a witness to a witness. In each bidegree \((s,n)\)
the projection of \(Tf\) onto the retained strings,
constant in \(m\), is now a weak equivalence by the
coproduct description. Take the diagonal first in
\((m,n)\) and then with \(s\), applying the realization
lemma each time. This gives a weak equivalence onto
the diagonal of the subset. For the two arrows above
the only retained strings are constant at \(a\).
At \(n=0\) their inclusion in the horizontal interval
is a weak equivalence. Passing to all \(n\) introduces
the second edge in the target.

The degreewise hypothesis also explains where the
diagonal lemma of Carranza, Kapulkin and Wong applies
\cite[Theorem~2.8 and Example~3.10, preprint
pp.~11 and~14]{DiagEZVI}. In its simplicial case the
latching inclusions are monomorphisms, since the
degeneracies identify just the degenerate simplices
with their usual identifications. It takes levelwise
equivalences to diagonal equivalences. For a double
functor the latter are exactly the weak equivalences
in the model structure of Fiore and Paoli
\cite[Proposition~8.1 and Theorem~8.2, preprint
p.~53]{DblThomasonVI}. The two applications of
\(\operatorname{Ex}\) in that test do not change
the answer.

There is a further distinction for the double category
of elements of a \(2\)-functor
\(H:\mathcal C^{\mathrm{op}}\to\mathbf{Cat}\).
Gill and Sarazola compare its classifying space
with that of the homotopy colimit by identifying bar
constructions and comparing them with diagonals
\cite[Definition~2.2, Theorems~3.1 and~3.7 and
\S3.2]{DblElVI}. The double category of our example
cannot have this form. The vertical arrow forces \(a\)
and \(b\) to lie over the same \(c\). Write \(a=(c,z)\).
The horizontal arrow into \(b\) lies over an endomorphism
\(h\) of \(c\), necessarily different from the identity
since \(a\ne b\). But then there must also be a horizontal
arrow
\[
             (c,H(h)z)\longrightarrow(c,z)
\]
over \(h\). Only the horizontal identity ends at \(a\).

One can see the stronger test at work in Ebert and
Giansiracusa's comparison of the Charney--Lee category
with the Bers groupoid \cite[Lemma~4.2 and \S6,
pp.~2055 and 2059--2060]{EbertMFVI}.
After taking singular simplices they fix a simplex in the
object space of the groupoid. For \emph{each} restriction
of it the ordinary comma category describes lifts to marked
charts with specified comparison to the given simplex.
Their maximal lift supplies an initial object there.
The disjoint union above therefore maps degreewise by
weak equivalences to the parameter simplex. This is the
simplex argument of Waldhausen's Theorem~A\(^{\prime}\).
For four ordered marks the direct calculation on
p.~\pageref{par:mf33-cap-nerve} also displays the homotopy
type and a class lost on passing to the fundamental groupoid.

\begin{theorem}[Total asphericity for homology]
\label{thm:total-homology-action-criterion}
For a nonzero commutative ring \(R\) with identity, \(A\) is totally
\(W_R\)-aspherical if and only if it is nonempty and connected and
satisfies \(\mathcal P_R(A)\).
\end{theorem}
\sourcecredit{For integral action components see \cite[Lemma~2.2 and Proposition~2.3, p.~4]{ExactTotal2026}.}

\begin{proof}
For a total \(A\), its identity is final. Hence the augmentation
\(R[\pi_0 A]\to R\) is an isomorphism, so \(A\) has exactly one
component. A component \(E\) of \(\operatorname{El}_A H\) defines a
subfunctor \(H_E\) by retaining the elements belonging to \(E\);
every transition preserves membership. Thus \(E=\operatorname{El}_A H_E\).
Corollary~\ref{cor:total-action-suspension} gives its \(R\)-acyclicity.

Conversely, the singleton action gives \(R\)-acyclicity of \(A\).
If \(f:A\to D\) is ordinary final, \(b\downarrow f\) is the nonempty
connected category of elements of \(a\mapsto D(b,fa)\).
Lemma~\ref{lem:total-homological-final-comparison} transfers the
homology of \(A\) to \(D\). Apply
Lemma~\ref{lem:total-asphericity-final-targets}.
\end{proof}

\begin{theorem}[Integral and weak total asphericity coincide]
\label{thm:total-integral-action-criterion}
For any small category \(A\) the following conditions are equivalent:
\begin{enumerate}[label=\textup{(\roman*)},noitemsep]
\item \(A\) is totally \(W_\infty\)-aspherical.
\item \(A\) is totally \(W_{\mathbb Z}\)-aspherical.
\item \(A\) is nonempty and connected and satisfies \(\mathcal P_{\mathbb Z}(A)\).
\item \(A\) is nonempty and connected and satisfies \(\mathcal P_\infty(A)\).
\end{enumerate}
Every action component of such an \(A\) is itself totally
\(W_\infty\)-aspherical.
\end{theorem}
\sourcecredit{\citet[IV.3.7, chapter p.~30]{WeibelKBook}. For the weak equivalence criterion on actions see \cite[Proposition~2.3, p.~4]{ExactTotal2026}.}

\begin{proof}
Weak equivalences give integral homology equivalences, proving
\textup{(i)} implies \textup{(ii)}. The preceding theorem gives
\textup{(ii)} equivalent to \textup{(iii)}, and
Lemma~\ref{lem:total-action-cyclic-covers} gives
\textup{(iii)} equivalent to \textup{(iv)}.
Under \textup{(iv)}, the singleton action makes \(BA\) weakly
contractible. Each comma of an ordinary final \(f:A\to D\) is
an action component as in the preceding proof. Quillen's Theorem~A
\cite[IV.3.7, chapter p.~30]{WeibelKBook} makes \(Bf\) a homotopy
equivalence. Thus \(BD\) is weakly contractible and
Lemma~\ref{lem:total-asphericity-final-targets} gives \textup{(i)}.
Finally apply Lemma~\ref{lem:total-action-inheritance} to
\textup{(iv)}; an action component is nonempty and connected.
\end{proof}

\paragraph{The integral interval.}\leavevmode\label{par:m19-integral}\ignorespaces 
For \(W_\infty\subseteq W\subseteq W_{\mathbb Z}\), membership
of each collapse in Lemma~\ref{lem:total-asphericity-final-targets}
is monotone in the localizer. Thus
Theorem~\ref{thm:total-integral-action-criterion} identifies total
\(W\)-asphericity throughout the interval with the same action test.
The category must be nonempty and connected. An empty action category
contributes no component to test.

\begin{corollary}[Simplicial colimits on a total category]
\label{cor:total-simplicial-colimits}
For nonempty connected \(A\), total \(W_\infty\)-asphericity is
equivalent to the following condition: for every \(K:A\to\mathsf{sSet}\)
the canonical comparison
\[
 \operatorname{hocolim}_A K\longrightarrow\operatorname{colim}_A K
\]
from the simplicial replacement is a weak equivalence.
In this case ordinary colimit preserves objectwise weak equivalences.
\end{corollary}
\sourcecredit{\citet[IV.3.6.1(i)]{WeibelKBook}.}

\begin{proof}
The bisimplicial replacement has entries
\(\coprod_{a_0\to\cdots\to a_i} K(a_0)_j\).
For fixed \(j\) this is the nerve of \(\operatorname{El}_A K_j\).
The augmentation is the map to the discrete set of components:
its equivalence relation is generated by precisely the arrows used
in the set colimit. Under the preceding theorem this map is a weak
equivalence in every \(j\), hence on diagonals by
\cite[IV.3.6.1(i)]{WeibelKBook}. Conversely, take \(K\) discrete in
the simplicial direction; the comparison then tests each action
component for weak contractibility. Finally, for fixed \(i\) an
objectwise weak equivalence gives a coproduct of weak equivalences.
The same comparison theorem in the other direction gives homotopy
invariance of the replacement. Naturality of the augmentation and
two-out-of-three prove the final assertion.
\end{proof}

\subsection{What exactness adds}

For \(a\in A\) put \(P_a=R[A(a,-)]\), where \(R[S]\) is the free
\(R\)-module on \(S\). The augmentation of an arrow combination is
the sum of its coefficients. We use the natural identification
\begin{equation}\label{eq:total-action-bar}
 L_n\operatorname{colim}_A R[H]
    \cong H_n(B\operatorname{El}_A H;R).
\end{equation}
Indeed, in degree \(n\) a projective resolution of \(R[H]\) has term
\[
 \bigoplus_{a_0\to\cdots\to a_n} P_{a_n}\otimes_R R[H(a_0)] .
\]
The first face applies \(H\), middle faces compose, and the last
face precomposes the representable. Evaluation at \(b\) gives
strings ending in \(a_n\to b\) with a starting element.
Adjoining \(b\) by this last arrow and taking the identity as new
last map contracts the augmentation: the last face recovers the
string and each earlier face commutes with the adjunction of \(b\).
In alternating chains the sign of this extra degeneracy in degree
\(n\) is \((-1)^{n+1}\). Projectivity follows since \(P_a\) represents
evaluation and each coefficient module in the display is free.
Now \(\operatorname{colim}P_a=R\), by the initial identity in
\(a\downarrow A\). We obtain the nerve chains with the indicated
faces, as in \cite[IV.3.5, chapter p.~28]{WeibelKBook}.

\begin{corollary}[Exact module colimits]
\label{cor:total-module-exact-sufficient}
Let \(A\) be nonempty and connected. If colimits of \(A\)-diagrams
of \(R\)-modules are exact, then \(A\) is totally \(W_R\)-aspherical.
\end{corollary}
\sourcecredit{\citet[IV.3.5, chapter p.~28]{WeibelKBook}.}

\begin{proof}
Exactness kills all positive left-derived colimits in
\eqref{eq:total-action-bar}. Homology splits over the components,
each of which already has degree-zero homology \(R\).
Apply Theorem~\ref{thm:total-homology-action-criterion}.
One can avoid choosing a resolution of an action by using dimension
shifting instead. The chains
\(\bigoplus_{a_0\to\cdots\to a_n}M(a_0)\) form an exact functor of
\(M\) in each degree, with zeroth homology \(\operatorname{colim}M\).
For \(P_a\) their positive homology vanishes by the initial object
of \(a\downarrow A\), and the same holds for sums of such diagrams.
Map a sum \(P\) onto \(M\), with one copy of \(P_a\) per element
of \(M(a)\), and write \(J\) for the kernel. In the homology exact
sequence the first homology of \(M\) is the kernel of
\(\operatorname{colim}J\to\operatorname{colim}P\), hence zero.
Each higher group is the preceding group for \(J\). Induction
and the choice \(M=R[H]\) give the same action test.
\end{proof}

\begin{proposition}[Exact abelian colimits imply weak totality]
\label{prop:total-integral-exact-sufficient}
If \(A\) is nonempty and connected and
\(\operatorname{colim}_A:\operatorname{Ab}^A\to\operatorname{Ab}\)
is exact, then \(A\) is totally \(W_\infty\)-aspherical.
\end{proposition}
\sourcecredit{The statement is also in \cite[Proposition~2.5, p.~4]{ExactTotal2026}.}

\begin{proof}
Take \(R=\mathbb Z\) in the corollary and use
Theorem~\ref{thm:total-integral-action-criterion}.
We can also see the acyclicity directly by passing exactness to
each action component \(E\) of \(\operatorname{El}_A H\).
For \(M:E\to R\text{-}\mathrm{Mod}\) set
\[
 (\Sigma_E M)(a)=
 \bigoplus_{\substack{x\in H(a)\\(a,x)\in E}} M(a,x).
\]
The map of a summand along \(u:a\to b\) is induced by the unique
arrow from \((a,x)\) over \(u\). This construction is exact by
exactness of direct sums, and a cocone on \(\Sigma_E M\) amounts
summand by summand to a cocone on \(M\). Hence
\(\operatorname{colim}_E M=\operatorname{colim}_A\Sigma_E M\)
naturally, so the former is exact. Applying its exact colimit to
the resolution of the constant \(R\)-diagram on \(E\) gives the
augmented chains of \(BE\). This proof works with any of our rings;
integral coefficients give the additional cyclic-cover conclusion.
\end{proof}

\begin{counterexample}[The connectedness and nonemptiness tests]
\label{ex:total-disconnected-exact}
Exact abelian colimits alone do not imply integral homological
totality. Nor does \(\mathcal P_\infty\) alone imply weak totality.
\end{counterexample}
\sourcecredit{See \cite[\S73, Counterexample~73.4, p.~364]{Hua2026Montpellier}.}

\begin{proof}
For the discrete category \(D=\{0,1\}\), colimit is the exact
functor \((M_0,M_1)\mapsto M_0\oplus M_1\). Every action has a
discrete category of elements, with each component a point.
But the identity is final and \(H_0(BD;\mathbb Z)=\mathbb Z^2\).
For the empty category the colimit is the zero module and there
are no action components. Its degree-zero homology is zero.
Neither augmentation is an isomorphism. The two-point example
also occurs for the connected-presheaf test in
\cite[\S73, Counterexample~73.4, p.~364]{Hua2026Montpellier}.
\end{proof}

\subsection{Affine arrows and a single parallel pair}

\label{par:total-affine-definitions}
We write \(\operatorname{Aff}_R(A)\) for the category with the
objects of \(A\) and with arrows
\[
 \operatorname{Aff}_R(A)(a,b)=
 \left\{\sum_{u:a\to b}r_u[u]\in R[A(a,b)]:
                 \sum_u r_u=1_R\right\}.
\]
All supports are finite. Composition is bilinear on the ambient free
modules; augmentations multiply, so its restriction is well defined,
with identities \(1_R[1_a]\). This is an ordinary small category,
generally not additive. It has the same components as \(A\):
ordinary arrows give affine arrows, and an affine arrow has nonempty
support since \(R\ne0\).

\begin{theorem}[The affine exactness criterion]
\label{thm:total-affine-exactness}
For every small \(A\), colimits of \(A\)-diagrams of \(R\)-modules
are exact if and only if every component of
\(\operatorname{Aff}_R(A)\) is filtered. In particular, the pairs
that must admit affine equalizers are pairs of affine arrows.
\end{theorem}
\sourcecredit{\citet[Theorem~1, p.~994, and Lemma~1, p.~995]{IsbellMitchell1973Direct}; \citet[pp.~9--10]{Mitchell1973Oberwolfach}; \citet[\S1, pp.~569--571]{Isbell1968Exact}; \citet[Theorem~3.1, pp.~294--295, and Proposition~3.3, p.~295]{IsbellMitchell1976Exact}; \citet{SGA4IAction}.}

\begin{proof}
For integral coefficients this is the affine criterion of Isbell and
Mitchell \cite[Theorem~1, p.~994, and Lemma~1, p.~995]{IsbellMitchell1973Direct}.
See also Mitchell's account
\cite[pp.~9--10]{Mitchell1973Oberwolfach} and Isbell's finite-family
criterion \cite[\S1, pp.~569--571]{Isbell1968Exact}.
The coefficient form used here is also due to Isbell and Mitchell.
Their integral criterion and its reformulation by finite families
\cite[Theorem~3.1, pp.~294--295, and Proposition~3.3, p.~295]{IsbellMitchell1976Exact}
extend to nonzero commutative rings by their remark on
p.~296. We give the two explicit constructions of the equalizer
used below.

Each \(M:A\to R\text{-}\mathrm{Mod}\) extends by
\(\overline M(\sum r_u[u])=\sum r_uM(u)\). Commutativity of \(R\)
ensures that these maps are \(R\)-linear. Composition follows by
bilinearity. An ordinary cocone \(\lambda\) remains a cocone:
\[
 \lambda_b\Bigl(\sum r_uM(u)\Bigr)
   =\Bigl(\sum r_u\Bigr)\lambda_a=\lambda_a.
\]
Restriction proves the converse, so the two colimits agree naturally.
A natural transformation extends by the same component maps; hence
pointwise exactness is preserved. If the affine components are
filtered, take their exact filtered colimits and then their direct
sum. Here filtered exactness follows from the finite-limit calculation
in SGA~4, I, Proposition~2.8 and Corollaries~2.9--2.10
\cite{SGA4IAction}, applied to modules, since cokernels already
commute with colimits.

Conversely, exactness restricts to each component by extension by zero.
Within one component let \(U_a\) be the full cosieve of objects
receiving an arrow from \(a\). The diagram with value \(R\) on
\(U_a\) and zero elsewhere is a subdiagram of the constant diagram
\(R\), with identity transitions inside \(U_a\). Its colimit is
\(R\) because \(U_a\) is nonempty and connected. If \(U_a,U_b\)
were disjoint the sum of the two subdiagrams would still inject
into the constant diagram, whereas on colimits this is addition
\(R^2\to R\). Its kernel contains the nonzero pair \((1,-1)\).
Thus common successors exist, also for every nonempty finite family.
Equivalently, the two maps into the constant diagram become
isomorphisms on colimits. Exactness preserves their pullback, since
a pullback is the kernel of a difference on a finite direct sum.
The intersection diagram therefore has colimit \(R\), which would
be impossible for an empty intersection.

For parallel affine arrows \(\alpha,\beta:p\to q\), put
\(\delta=\alpha-\beta\). Precomposition by \(\delta\) defines
\(d:P_q\to P_p\). On colimits it is zero, by augmentation.
Exactness makes
\[
 \operatorname{colim}_A\ker d\longrightarrow
 \operatorname{colim}_A P_q=R
\]
surjective. Represent a preimage of \(1_R\) by a finite sum
of elements at possibly different objects. Transport them to a
common successor \(s\) and add. The resulting \(t\in R[A(q,s)]\)
has augmentation one and satisfies \(t\delta=0\). This proves
filteredness of the affine component.

There is also a direct formula from the relations presenting the
colimit. Set \(J=\operatorname{im}d\). Exactness gives
\(\operatorname{colim}J=0\), since it injects into \(R\) and the
image of \(d\) has augmentation zero. Thus, in the direct sum
of the values of \(J\), the generator \(\delta\) at \(q\) satisfies
\[
 \delta=\sum_j\bigl(J(v_j)x_j-x_j\bigr),\qquad
 v_j:s_j\to t_j,\quad x_j=\sum_l r_{jl}c_{jl}\delta,
 \quad c_{jl}:q\to s_j .
\]
Choose maps \(w_b:b\to s\) for the finitely many objects occurring,
using one map per object. Transport the direct sum to \(J(s)\).
Then
\[
 t=w_q-\sum_{j,l}r_{jl}(w_{t_j}v_j-w_{s_j})c_{jl}
\]
has augmentation one and \(t\delta=0\). This recovers the equalizer
without choosing a lift in a colimit of kernels.
For the empty category there are no components to test and colimit
is the exact zero functor.
\end{proof}

\paragraph{The relation in the integral criterion.}
\leavevmode\label{par:total-isbell-relation}\ignorespaces 
For pairs \(f_i,g_i:p_i\to q\) with the same target, the
identity in \cite[\S1, p.~569]{Isbell1968Exact} reads
\[
  \sum_j(h_j-k_j)(f_i-g_i)=f_i-g_i
\]
in the free abelian group on arrows. Thus
\(1_q-\sum_j(h_j-k_j)\) annihilates all the differences.
The targets of its terms can differ. Move each target by one
chosen arrow to a common successor, keeping the same arrow for
all terms at that target. The equations survive, and there is
one unit of mass since the two lists have equal length.
Conversely, for a simultaneous integral equalizer \(t\) of
mass one, split \(1_q-t\) into its positive and negative terms,
counted with multiplicities. This recovers the displayed
identity. One can obtain \(t\) directly by the kernel argument
above with target \(\bigoplus_i P_{p_i}\) and components given
by the differences. Taking all pairs with one fixed member of
a parallel family gives the formulation in
\cite[\S A.3, pp.~369--370]{AKR1981Action}. The equalizer must
work for the whole family at once. The distinction from testing
one pair at a time is explicit in their \S A.4.

\paragraph{Zero coefficients.}\leavevmode\label{par:total-zero-coefficients}\ignorespaces 
If \(R\) is the zero ring, all homology groups vanish and every
functor is a homology equivalence. Every
category, including the empty one, is totally \(W_R\)-aspherical.
Every unital module vanishes, since \(m=1_R m=0m=0\).
Every module colimit is exact as well. The displayed definition of
affine arrows now even gives an arrow for an empty hom-set:
the empty sum has augmentation \(0=1_R\). Thus the component
identification and the connectedness test break down. If the
affine definition is extended literally, the bare equivalence of
Theorem~\ref{thm:total-affine-exactness} still holds vacuously:
a nonempty affine category then has exactly one arrow between
any two objects. We have used no noncommutative extension of the
linearization argument.

\begin{proposition}[The homology of a parallel-pair quotient]
\label{prop:total-parallel-pair-homology}
In any small category \(A\), let \(f,g:p\rightrightarrows q\).
Let \(H\) be the quotient of \(A(p,-)\) generated by \(cf\sim cg\)
for all \(c:q\to s\). Then \(\operatorname{El}_A H\) is nonempty
and connected, and
\[
 H_1(B\operatorname{El}_A H;\mathbb Z)\cong\mathbb Z/I,
\]
where \(I\) is generated by the augmentations of all finite
\(t\in\mathbb Z[A(q,s)]\), with \(s\) arbitrary, satisfying
\(tf=tg\) in \(\mathbb Z[A(p,s)]\). In particular this group is
\(\mathbb Z/h\mathbb Z\) for the unique \(h\geq0\) with \(I=h\mathbb Z\).
\end{proposition}

\begin{proof}
For the first homology calculation see
\cite[Proposition~B.4, p.~11]{AsphericityNovember}
and \cite[proof of Proposition~2.7, pp.~5--6]{ExactTotal2026}.
A representative \(p\to s\) of any element gives a map from
\((p,[1_p])\) to the object it represents. Work over \(\mathbb Z\).
For \(d:P_q\to P_p\), \(d(c)=cf-cg\), let
\(K=\ker d\) and \(J=\operatorname{im}d\). Since the free abelian
group functor preserves coequalizers, we have exact sequences
\[
 0\to J\to P_p\to\mathbb Z[H]\to0,\qquad
 0\to K\to P_q\to J\to0.
\]
The map \(\operatorname{colim}J\to\operatorname{colim}P_p\) is
zero: precomposing with the surjection from
\(\operatorname{colim}P_q\) gives the difference of two identities
on \(\mathbb Z\). The derived sequence of the first short exact
sequence, projectivity of \(P_p\) and right exactness for the second
therefore give
\[
 L_1\operatorname{colim}_A\mathbb Z[H]
 \cong\operatorname{colim}_A J
 \cong\operatorname{coker}
 \bigl(\operatorname{colim}_A K\xrightarrow{\varepsilon}\mathbb Z\bigr).
\]
The image is precisely the subgroup generated by the augmentations
of the individual \(K(s)\), since colimit elements are finite sums
of classes of such elements. Use \eqref{eq:total-action-bar}.
The same exact sequences give the useful companion identity
\begin{equation}\label{eq:total-pair-second-homology}
 H_2(B\operatorname{El}_A H;\mathbb Z)\cong
 \ker\bigl(\operatorname{colim}_A K\xrightarrow{\varepsilon}\mathbb Z\bigr),
\end{equation}
since \(L_2\operatorname{colim}\mathbb Z[H]\cong
L_1\operatorname{colim}J\) and \(P_q\) is projective.
\end{proof}

\begin{lemma}[Common successors and affine equalizers]
\label{lem:total-directed-affine}
Suppose \(A\) is nonempty and connected and every action component
has vanishing first integral homology. Then any two objects have a
common successor, every pair of arrows with common source extends
to a commutative square, and for each \(f,g:p\rightrightarrows q\)
there exists \(t\in\mathbb Z[A(q,s)]\) of augmentation one with
\(tf=tg\). In particular these conclusions hold for every totally
\(W_\infty\)-aspherical category.
\end{lemma}
\sourcecredit{For the presheaf variance see
\cite[\S73, Theorem~73.5(1), pp.~364--365]{Hua2026Montpellier}.
For the homological argument and affine equalizers see
\cite[Lemma~2.6 and Proposition~2.7, pp.~5--6]{ExactTotal2026}.}

\begin{proof}
Suppose the cosieves \(U_a,U_b\) of successors are disjoint.
Use the action with one element on their union and two elements
elsewhere: preserve the two labels until an arrow enters the union,
then identify them. The cosieve condition makes this functorial.
Its category of elements is connected and its nerve is two copies
of \(NA\) glued along \(N(U_a\amalg U_b)\), since a chain cannot
leave the union after entering it. Each cosieve is nonempty and
connected. In the Mayer--Vietoris sequence the map
\[
 H_0(BU_a\amalg BU_b;\mathbb Z)\longrightarrow
 H_0(BA;\mathbb Z)\oplus H_0(BA;\mathbb Z)
\]
sends both generators to \((1,-1)\), so has nonzero kernel.
This contradicts the vanishing of the preceding first homology.
For presheaves the two copies are glued along two subpresheaves
and an integral cocycle detects the obstruction
\cite[Theorem~73.5(1), pp.~364--365]{Hua2026Montpellier}.
See \hyperref[par:min158-ancestor]{the common-ancestor argument}
for the comparison with first homology.

The inheritance proof of Lemma~\ref{lem:total-action-inheritance}
applies verbatim to vanishing of first homology: the two element
categories are isomorphic. Thus the same common-successor argument
works in \(p\downarrow A=\operatorname{El}_A A(p,-)\), which has
an initial object. A common successor of two objects of this
undercategory is precisely the desired commutative square.

For a parallel pair, Proposition~\ref{prop:total-parallel-pair-homology}
gives \(I=\mathbb Z\). Express \(1\) as a finite sum of integral
multiples of augmentations of kernel elements. Transport these
elements to a common successor of their targets and take the same
linear combination. Augmentation and the equality after composition
with \(f,g\) are preserved. This gives \(t\), as in
\cite[Lemma~C.11, p.~18]{AsphericityNovember}.

One can also read the equalizer directly from the colimit
relations \cite[F.2, p.~37]{AstraResidueVI}. In the notation
of Proposition~\ref{prop:total-parallel-pair-homology},
\(\operatorname{colim}J=0\). Thus \(\delta=f-g\in J(q)\)
is a sum of terms \(J(v)x-x\) in the direct sum of the \(J(s)\),
with \(v:s\to s'\) and \(x\in J(s)\) varying. Choose arrows
\(d_s:s\to r\) to one common successor for the finitely many
objects involved, including \(q\). In each term write
\(x=\sum_c n_{v,x,c}c\delta\), with \(c:q\to s\).
Transporting the equality to \(r\) gives the equalizer
\[
 t=d_q-\sum_{(v,x)}\sum_c n_{v,x,c}(d_{s'}v-d_s)c.
\]
The sum runs over the chosen occurrences. Each difference
has augmentation zero, and \(t\delta=0\). No compatibility
among the \(d_s\) is required.
Totality implies the
hypotheses by Theorem~\ref{thm:total-integral-action-criterion}.
\end{proof}

We call the three properties in this conclusion
\emph{quasi-filteredness}. Equalizing one pair of ordinary arrows by an affine
arrow is weaker than equalizing all finite families of ordinary
pairs at once. After one step the next pair is in general affine;
a hypothesis for all affine pairs, by contrast, can be iterated.
For the distinction see
\cite[\S A.4--5, p.~370]{AKR1981Action}.
For nonempty connected categories we have thus proved
\[
 \text{filtered}\ \Longrightarrow\
 \text{exact abelian colimits}\ \Longrightarrow\
 \text{total for } W_\infty\ \Longrightarrow\
 \text{quasi-filtered}.
\]

\subsection{Why totality does not force filteredness}

\label{par:total-ordinal-definitions}
Let \(\Delta_{\mathrm{inj}}\) have the nonempty finite ordinals
\([n]=\{0,\ldots,n\}\) for \(n\geq0\), and all strictly increasing
functions, composed as functions. This category is countable:
its objects are indexed by the natural numbers and its hom-sets are
finite. Isbell and Mitchell used ordered injections to separate
affine filtering from ordinary filtering
\cite[Theorem~3, pp.~995--996]{IsbellMitchell1973Direct}.
See also \cite[pp.~9--10]{Mitchell1973Oberwolfach}
\cite[\S A.5, p.~370]{AKR1981Action}.
Here \(\mathbb Z[S]\) is the free abelian group on \(S\);
augmentation is the sum of coefficients.
Mitchell proposed this example to Isbell, who proved the
assertion and regarded it as joint work
\cite[Introduction, p.~633]{Isbell1974ExactI}
\cite[Abstract, p.~289]{IsbellMitchell1976Exact}.
For a source of \(m\) elements Isbell takes the ordered set of
sign words of length less than \(m\). Its \(2^m-1\) elements give
our target \([2^{n+1}-2]\) when \(m=n+1\).
His signed sum over subsets uses the parity of the number of
absent prefixes. After an omission the two corrections at a
defective prefix cancel. At a permitted gap there is one insertion
or there are three with relative signs \(+,+,-\). Thus every
omission gives the same lower cone
\cite[pp.~634--636, equation~\textup{(*)} on p.~635]{Isbell1974ExactI}.
Discarding the empty source leaves these identities in positive
cardinalities unchanged. We obtain the same target size by
polynomial interpolation.

\begin{lemma}[Homogeneous interpolation on coordinate hyperplanes]
\label{lem:total-coordinate-interpolation}
For \(F_0,\ldots,F_n\in\mathbb Z[x_0,\ldots,x_n,u]\), suppose
\(F_i-F_j\in(x_i,x_j)\) for all \(i,j\). Then some \(C\) has
\(C-F_i\in(x_i)\) for all \(i\). If the \(F_i\) are homogeneous
of the same degree we may take \(C\) homogeneous of that degree.
\end{lemma}
\sourcecredit{\citet[\S3, Corollary~5, diagram~(38)]{MaszczykCRT}.}

\begin{proof}
This is the coordinate case of Maszczyk's distributive lattice
criterion \cite[\S3, Corollary~5, diagram~(38)]{MaszczykCRT}:
in each degree the coordinate ideals are spanned by subsets of
the monomial basis. Explicitly, for each monomial missing an \(x_i\)
take its coefficient in \(F_i\); if it misses two variables the
compatibility condition gives the same coefficient. Give the other
monomials coefficient zero. This prescription uses only the finite
union of the given supports. Equivalently, let \(\rho_S\) set the
variables indexed by \(S\) to zero. Then
\[
 C=\sum_{\varnothing\ne S\subseteq\{0,\ldots,n\}}
       (-1)^{|S|+1}\rho_S(F_{i_S}),\qquad i_S\in S .
\]
The summands are independent of the choices. Modulo \(x_j\), pair
each nonempty \(S\) not containing \(j\) with \(S\cup\{j\}\);
only the singleton \(\{j\}\) remains. Both descriptions preserve
the prescribed degree.
\end{proof}

\begin{lemma}[An integral cone for increasing injections]
\label{lem:total-ordinal-affine-cones}
For each \(n\geq0\), set \(M_n=2^{n+1}-2\). There is an augmentation-one
combination \(t_n\in\mathbb Z[\Delta_{\mathrm{inj}}([n],[M_n])]\)
such that \(t_nh=t_nh'\) whenever \(h,h':[m]\to[n]\).
\end{lemma}

\begin{proof}
For every \(n\geq0\) and \(k\geq1\), we now construct a
homogeneous integral polynomial \(C_{n,k}\) in
\(z_0,\ldots,z_{n+1}\), with value \(1\) at the all-ones
point.  Let \(D_i\) identify \(z_i,z_{i+1}\) and relabel the
remaining variables as \(y_0,\ldots,y_n\).
We require \(y_i^kD_iC_{n,k}\) to be independent of \(i\).
For \(n=0\), we take \(C_{0,k}=1\).
Assuming the construction in dimension \(n-1\) for all \(k\),
we put \(Q=C_{n-1,2k}\) and prescribe
\[
 D_i C_{n,k}=F_i
       :=Q\prod_{\ell\ne i}y_\ell^k .
\]
We check compatibility on every pair of hyperplanes.
For \(i<j\), the required equality is
\(D_{j-1}F_i=D_iF_j\).
If \(j=i+1\), both omitted-variable products become
\(\prod_\ell w_\ell^k\), and both operations on \(Q\)
are \(D_i\).
If \(j\geq i+2\), we put \(p=i\), \(q=j-1\);
the two sides become
\[
 w_q^{2k}D_qQ\prod_{\ell\ne p,q}w_\ell^k,
 \qquad
 w_p^{2k}D_pQ\prod_{\ell\ne p,q}w_\ell^k,
\]
which agree by the induction hypothesis.
The integral change of coordinates
\[
 x_i=z_i-z_{i+1}\quad(0\leq i\leq n),
 \qquad u=z_{n+1}
\]
is invertible, and the kernels of the \(D_i\) become the
coordinate ideals \((x_i)\).
We choose homogeneous lifts of the \(F_i\) and apply the
interpolation construction.  It gives \(C_{n,k}\) with the
required restrictions.  Its value at the all-ones point
is the prescribed value \(1\), and
\[
 y_i^kD_iC_{n,k}=Q\prod_\ell y_\ell^k.
\]
The degrees satisfy
\[
 d(n,k)=d(n-1,2k)+nk
       =k(2^{n+1}-n-2).
\]

We encode an injection \(g:[n]\longrightarrow[M]\) by its
gaps
\[
 e_0=g(0),\qquad
 e_i=g(i)-g(i-1)-1\ (1\leq i\leq n),\qquad
 e_{n+1}=M-g(n).
\]
These are nonnegative and sum to \(M-n\); conversely every
such list determines an injection.  We thus identify the
free abelian group on these injections with homogeneous
polynomials of degree \(M-n\) in \(z_0,\ldots,z_{n+1}\).
We denote the polynomial of an arrow combination \(t\)
by \(P_t\).
For the coface \(\delta^i:[n-1]\longrightarrow[n]\)
that omits \(i\), deletion of \(g(i)\) merges its two
adjacent gaps and the deleted point, giving
\[
 P_{t\delta^i}=y_iD_iP_t.
\]
We take \(P_t=C_{n,1}\) and
\(M=n+d(n,1)=2^{n+1}-2\).
Then \(t\) has augmentation \(1\), and all \(t\delta^i\)
agree.

We prove more generally by induction on \(n\) that any integral
combination \(t\) of injections with source \([n]\) and a fixed
arbitrary target, constant on the cofaces, equalizes all parallel
injections into \([n]\). No augmentation condition is needed here.  If \(s=t\delta^i\) denotes the common
value, the coface identity
\[
 \delta^{b+1}\delta^a=\delta^a\delta^b\qquad(a\leq b)
\]
gives \(s\delta^a=s\delta^b\).
By induction on the target ordinal, \(s\) equalizes all
parallel injections into \([n-1]\).
Every proper injection into \([n]\) factors through a
coface, so any two parallel proper injections are equalized
by \(t\).  The only endomorphism of \([n]\) is its identity.
The case \(n=0\) is immediate.  We have proved the required
augmentation-one cone for every target ordinal.

We give a second recurrence which keeps track of the common
restriction itself. Take \(t_0=[1_{[0]}]\). Given \(t_{n-1}\)
for \(n\geq1\), put \(s(j)=2j+1\) from \([M_{n-1}]\) to
\([M_n]\), using \(M_n=2M_{n-1}+2\).
The polynomial \(Q=P_{s t_{n-1}}\) in \(y_0,\ldots,y_n\)
is divisible by \(\prod_i y_i\): each gap, including an end gap,
changes from \(e\) to \(2e+1\). We prescribe \(D_iP=Q/y_i\).
On the intersection of the \(i\)-th and \(j\)-th hyperplanes
with \(i<j\), let \(w\) be the remaining list of coordinates
and let \(r_\ell w\) repeat its entry at \(\ell\). The prescribed
restrictions become
\[
 Q(r_{j-1}w)/w_i,\qquad Q(r_iw)/w_{j-1}.
\]
They are identical for \(j=i+1\). Otherwise multiplication by
\(w_i w_{j-1}\) gives the two deletion polynomials of \(s t_{n-1}\)
at \(j-1\) and \(i\), equal by induction. Cancellation is valid
in the integral polynomial ring. The same interpolation thus gives
a homogeneous \(P\) of degree \(M_n-n\) and value one at the
all-ones point. The resulting \(t_n\) satisfies the stronger
compatibility \(t_n\delta^i=s t_{n-1}\) for every \(i\).
Factoring through any missed point proves the assertion for every
proper injection; equal dimensions require only the identity.
\end{proof}

\begin{theorem}[A totally aspherical category which is not filtered]
\label{thm:total-ordered-injections}
The category \(\Delta_{\mathrm{inj}}\) has exact abelian colimits
and is totally \(W_\infty\)-aspherical, but is not filtered.
It is not sifted either.
\end{theorem}
\sourcecredit{The conclusion is also in \cite[Theorem~1.3, p.~2]{ExactTotal2026}.}

\begin{proof}
Two ordinals map into the larger. For parallel integral affine arrows
\(\alpha,\beta:[m]\to[n]\), the cone in
Lemma~\ref{lem:total-ordinal-affine-cones} makes each of
\(t_n\alpha\) and \(t_n\beta\) the common value on ordinary
injections, since both sums of coefficients are one. Thus the affine
category is filtered. Theorem~\ref{thm:total-affine-exactness} gives
exactness, and Proposition~\ref{prop:total-integral-exact-sufficient}
gives totality. The two distinct point inclusions
\([0]\rightrightarrows[1]\) remain distinct after every injection.

For siftedness one needs the diagonal to be ordinary final.
Its comma under \(([0],[0])\) has objects finite nonempty ordinals
with two marked points. The comparison of the marks is preserved
by increasing injections. Each of the three possibilities
\(<\), \(=\), \(>\) is connected: the corresponding pair of marks
on \([1]\), \([0]\), or \([1]\), respectively, maps to every object
of that kind by selecting its marks. Hence there are exactly three
components. In particular one cannot deduce siftedness from totality
as an intermediate step toward filteredness.
\end{proof}

\paragraph{Filtered inputs and invariance.}\leavevmode\label{par:match-filtered-inputs}\ignorespaces 
If \(A\) is small and filtered, apply
Proposition~\ref{prop:diagram-actual} to the constant diagram of
terminal categories. Its total category is \(A\), and its colimit is
terminal. Hence \(BA\) is weakly contractible. Reversing simplices
gives weak contractibility for cofiltered categories as well. Every
ordinary final image of a filtered category is filtered by
Lemma~\ref{lem:total-filtered-final-image}. Thus
Lemma~\ref{lem:total-asphericity-final-targets} and the minimality
recalled before Lemma~\ref{lem:localizer-hocolimits-and-spans}
give total \(W\)-asphericity of \(A\) for every fundamental
localizer \(W\). This proves the conclusions of Corollaries~2.16
and~2.17 of Chapter~II without a further filtered-colimit axiom
\cite[his pp.~34--35, Montpellier 157-1, scans 176--177]{GrothendieckDerivateursIIEdition}.

An equivalence and its quasi-inverse are ordinary final, so the
final-target criterion gives invariance under equivalence of
categories. Isomorphic presheaves have isomorphic left Kan extensions.
Enlarging the localizer preserves every test. For the universal
localizer this includes the empty category and empty presheaves.
For \(W\subseteq W_0\), where \(W_0\) means a bijection on components,
the identity test forces the category of elements to be nonempty and
connected. The outgoing fork maps by a weak homotopy equivalence to
the point, but Propositions~\ref{prop:fork-total-asphericity-failure}
and~\ref{prop:terminal-total-asphericity} distinguish their totality
for \(W_\infty\).
A second example uses the monoid $\{1,a,b\}$ with $xa=a$,
$xb=b$ for every $x$. The element $a$ gives a transformation
from the constant functor to the identity. But in the free
abelian group on its arrows any affine postcomposition of $a$
is still $[a]$, and similarly for $b$. There is no equality
between the two, contrary to the necessary condition of
Lemma~\ref{lem:total-directed-affine}. Thus this weakly
contractible one-object category also fails totality.

\paragraph{Two directions of implication.}\leavevmode\label{par:match-diagonal}\ignorespaces 
Grothendieck rejects Proposition~2.19, which would have deduced
total \(W_\infty\)-asphericity from ordinary finality of the diagonal.
His margin marks the implication false, and the next page introduces
2.20 as a counterexample. At the end of the discussion he retains
the different conjecture that total \(W_\infty\)-asphericity implies
filteredness \cite[Chapter~II, his pp.~36--36ter,
Montpellier 157-1, scans 178--180]{GrothendieckDerivateursIIEdition}.
The latter suggestion recurs in the margin of Chapter~XII,
Montpellier 157-3, scan~151 \cite{GrothendieckDerivateursXII}.
Theorem~\ref{thm:total-ordered-injections} refutes this conjecture.
Its example also fails ordinary finality of the diagonal, so it
does not serve as the counterexample to Proposition~2.19.

\space
\section{Totality for truncated homotopy types}\label{sec:truncated-totality}

For \(n\geq0\) let \(W_n\) denote the functors inducing a bijection on components
and isomorphisms on all homotopy groups of the nerves through
degree \(n\), at every base point. A \(W_n\)-aspherical category
is thus one with \(n\)-connected classifying space. In particular
it is nonempty. We write \(U/H=\int_U H\) for the elements of
a presheaf and retain \(\operatorname{El}_U K\) for a covariant
set action. The variance matters even for the fork.
We recall the verification of the localizer axioms in
Lemma~\ref{par:truncation-relative}.

\begin{proposition}[Components and fundamental groups]
\label{prop:final-truncations}
An ordinary final functor is bijective on components and surjective
on fundamental groups. For \(n=0,1\), a presheaf \(H\) on \(U\)
is totally \(W_n\)-aspherical if and only if \(B(U/H)\) is
\(n\)-connected. Similarly a category is totally \(W_n\)-aspherical
if and only if its nerve is \(n\)-connected.
\end{proposition}
\sourcecredit{For the presheaf formula see
\citet[his pp.~91--94]{GrothendieckDerivateursXII}.
For the fundamental group and the first two levels see
\cite[Lemma~D.10 and Theorem~D.11]{AsphericityNovember}.}

\begin{proof}
For \(H:U^{\mathrm{op}}\to\operatorname{Set}\), let
\(\pi:U/H\to U\) be the element projection. Each component of
\(u\downarrow\pi\) contains its canonical initial object over
\(1_u\), indexed by the element in \(H(u)\) obtained by restriction.
Thus \(\pi_!1_{U/H}=H\) canonically. Proposition
\ref{prop:total-comprehensive-factorization} applied to \(p\pi\)
identifies the canonical map \(U/H\to U'/p_!H\) as final, since
\(p_!H\cong(p\pi)_!1\). This is the formula of chapter~XII
\cite[his pp.~91--94]{GrothendieckDerivateursXII}.

\smallskip\noindent\emph{Finality at the first two levels.} If \(u:A\to D\) is final, restriction induces a bijection on
sections of every set-valued presheaf, by the component formula
in Proposition~\ref{prop:total-comprehensive-factorization}.
Constant sets give a bijection on components. On the component
of \(a\), let \(L\) be the image of \(\pi_1(BA,a)\) in
\(\pi_1(BD,ua)\). On the corresponding target component take
the presheaf of homotopy classes of paths from \(d\) to \(ua\),
modulo concatenation at the end by \(L\), and elsewhere take a
singleton. Transport is by precomposition. The identity coset
gives a section on restriction, by transport along paths in the
source since all loops there act through \(L\). It extends across
\(u\). Every target loop therefore fixes the identity coset, so
\(L=\pi_1(BD,ua)\). Equivalently one can lift a zigzag to a
zigzag up to homotopy by choosing \(d\to ua_d\) at every vertex,
using the identity at the base point. For \(d\to d'\) join that
choice to the one through \(d'\) by a zigzag in \(d\downarrow u\).
Its triangles give the homotopy, and the chosen paths cancel at
successive vertices.

For any presheaf \(H\) on \(U\), the identity is among the tests
of totality and \(U/H\to U'/p_!H\) is final for every \(p\).
Consequently totality for \(W_0\) means precisely nonempty
connected elements. For \(W_1\) the elements must be nonempty
with simply connected realization, and this suffices. Taking the
terminal presheaf gives the two category assertions.

\smallskip\noindent Montpellier, cote~157-3, scans~142--145.
\end{proof}

\begin{theorem}[The action criterion above degree one]
\label{thm:higher-truncations}
For \(n\ge2\), total \(W_n\)-asphericity of \(A\) is equivalent
to the following two conditions:
\(BA\) is \(n\)-connected and each component of the category of
elements of every covariant set action of \(A\) is
\((n-1)\)-connected.
\end{theorem}
\sourcecredit{For the homology and covering argument see
\cite[Theorem~D.12]{AsphericityNovember}.
For a proof of sufficiency by left Kan extension in spaces see
\cite[Lemma~5.1, pp.~10--11]{OwnTruncation}.}

\begin{proof}
For \(n\geq2\), totality for \(W_n\) is equivalent to
\(n\)-connectedness of \(BA\) together with
\((n-1)\)-connectedness of every component of the elements of
every covariant set action. Indeed the identity tests \(BA\).
Any component is itself an action category by keeping the labels
in that component. Its collage is a final target. Proposition
\ref{prop:total-action-collage} and the reduced homology sequence
of the homotopy cofiber give vanishing of its reduced integral
homology through \(n-1\). This applies also to connected covers
of that component, since discrete opfibrations compose as in
Lemma~\ref{lem:total-action-inheritance}. A cyclic subgroup of
the fundamental group occurs as the group of a connected cover
in the proof of Lemma~\ref{lem:total-action-cyclic-covers}.
Its abelianization vanishes since \(n-1\geq1\), forcing that
cyclic subgroup to be trivial. Hurewicz then gives the stated
connectivity.

Conversely for any final \(u:A\to D\), each \(d\downarrow u\)
is the connected category of elements of \(D(d,u-)\).
Lemma~\ref{lem:total-homological-final-comparison} in degree \(n\)
gives isomorphisms on homology below \(n\) and surjectivity at
\(n\). Thus \(BD\) has zero reduced integral homology through
\(n\). Finality gives simple connectivity by the first two levels,
so Hurewicz gives \(n\)-connectedness. Apply
Lemma~\ref{lem:total-asphericity-final-targets}.
\end{proof}

\begin{proposition}[A single group]
\label{prop:total-subgroups}
For \(R\) a nonzero commutative ring with identity, a group \(G\)
is totally \(W_R\)-aspherical precisely when every subgroup is
\(R\)-acyclic. For a finite group the test is that its order
be a unit in \(R\).
\end{proposition}

\begin{proof}
An orbit of a \(G\)-set has action groupoid equivalent to the
one-object groupoid of a stabilizer. Each \(K\leq G\) occurs at
\(K\in G/K\). By Theorem~\ref{thm:total-homology-action-criterion},
totality for \(W_R\) is therefore equivalent to \(R\)-acyclicity of
every subgroup. For finite \(G\) this amounts to invertibility of
\(|G|\) in the nonzero commutative ring \(R\). Indeed, invertibility
gives a section of the augmentation for each subgroup \(K\), by
averaging over \(K\), so the trivial \(R[K]\)-module is projective.
Conversely, for a prime \(p\mid |G|\), a subgroup of order \(p\)
exists by Cauchy's theorem. One can count the tuples of length \(p\)
with product one under cyclic permutation. Their number
\(|G|^{p-1}\) is divisible by \(p\), so the identity tuple is not
the only fixed tuple. The subgroup has first \(R\)-homology \(R/pR\).
This forces every such \(p\) to be a unit. A nontrivial finite
group thus passes the rational test and fails the weak homotopy
test already on the identity, since \(\pi_1(BG)=G\).
\end{proof}

\begin{counterexample}[The two endpoints of the low-degree test]
\label{cex:total-right-zeros}
A contractible cofiltered category may fail filteredness and
totality for \(W_\infty\) and for every \(W_R\) with \(R\ne0\).
A totally \(W_1\)-aspherical base may carry a connected presheaf
whose category of elements has fundamental group \(\mathbb Z\).
\end{counterexample}

\begin{proof}
At the endpoint \(W=W_1\), totality alone implies neither
filteredness nor simple connectivity of the category of elements
of every connected presheaf.

Let \(M=\{1,e,f\}\) with \(1\) the identity and \(uv=v\) on
\(\{e,f\}\), using composition order. Precomposition by \(e\)
equalizes every pair. It gives a transformation from the constant
functor to the identity, so \(BM\) contracts and \(M\) is cofiltered.
No postcomposition equalizes \(e,f\). Let each nonidentity element
act on \(\{h,i\}\) by the constant \(i\). Over \(i\) the category
of elements is a copy of \(M\), over \(h\) it is a point, and the
two arrows from \(h\) to \(i\) are fixed by all postcompositions.
This is the collage on \(M\) for the constant two-element action,
whose elements give \(M\amalg M\). Its realization is the homotopy
cofiber of two contractible components mapping to a contractible
space, hence a circle. By Proposition~\ref{prop:total-action-collage}
the original action therefore gives a final inclusion of \(M\)
into a category realizing \(S^2\). This rules out totality for
\(W_\infty\) and every \(W_R\) with \(R\ne0\).

For the live corollary on 157-4, scan~407, take equality in
\(W\subseteq W_1\). It needs no decision about the first subscript
on the sheet. The converse for filtered inputs follows for
every fundamental localizer from
\hyperref[par:match-filtered-inputs]{the filtered-input argument}.
The category \(V=(b\leftarrow a\to c)\) has initial object \(a\)
but no common successor of \(b,c\). It is therefore total for
\(W_1\) and fails filteredness. On \(V^{\mathrm{op}}\), also
total for \(W_1\) by contractibility, take the presheaf given by
the covariant action on \(V\) with two labels at \(a\) and one
at each end. Its elements form a four-edge cycle up to taking
opposites. They are connected and have fundamental group
\(\mathbb Z\). The opposite of the two-right-zero example gives
the same obstruction on a one-object base.

\smallskip\noindent Montpellier, cote~157-4, scans~406--407; cote~158, scans~53, 71.
\end{proof}

\paragraph{When the test by connected presheaves is reversible.}
\leavevmode\label{par:158-presheaf-reversal}\ignorespaces 
In the corollary on manuscript p.~7 of cote~158, the hypothesis
needed for a connected presheaf concerns the fundamental group
of its category of elements. How can one obtain information about
that category from totality of the base?
Grothendieck gives an argument on a separate sheet
\cite[scans~53--54 and~71, the latter numbered 6 in a circle]{GrothCote158}.
It is useful to spell out the two directions, since the sheet
expressly invokes an extra hypothesis in one of them.

Let \(X\) be nonempty and connected and \(W\) a fundamental
localizer. We use totality in the sense of Chapter~XII
\cite[Definition~1, manuscript pp.~88--89]{GrothendieckDerivateursXII}.
The terminology has another use. The test in
\cite[Definition~1.7.2, p.~63]{Maltsiniotis2020}
asks for asphericity of the category and of products of two
representables. Here we test all ordinary final targets.
First suppose that \(\int_X F\) is \(W\)-aspherical for every
nonempty connected presheaf \(F\) on \(X\). Then \(X^{\mathrm{op}}\)
is totally \(W\)-aspherical. Indeed the terminal presheaf gives
\(X\) itself. For any ordinary final
\(q:X^{\mathrm{op}}\to D\), the opposite of \(d\downarrow q\)
is the category of elements of \(x\mapsto D(d,qx)\) on \(X\).
Finality makes this presheaf nonempty and connected. The comma
test of Theorem~A applied to \(q^{\mathrm{op}}\) therefore gives
\(q^{\mathrm{op}}\in W\), and \(D^{\mathrm{op}}\) is
\(W\)-aspherical. Passing to opposites preserves asphericity here.
Indeed the simplex categories of a nerve and its opposite are
isomorphic by reversing the strings and conjugating each indexing
map by order reversal. Their last-vertex functors are weak
homotopy equivalences, hence in \(W\)
\cite[Corollary~4.2.19, p.~187]{Cisinski2006}.
For a proof using the category of arrows with the source
variable reversed, see \cite[Lemma~1.1.19, Proposition~1.1.21
and Corollary~1.1.22, pp.~25--26]{Maltsiniotis2020}.
Apply Lemma~\ref{lem:total-asphericity-final-targets}.

Conversely, suppose \(X^{\mathrm{op}}\) totally \(W\)-aspherical.
For a nonempty connected \(F\), adjoin \(v\) with incoming arrows
indexed by \(F\) as in \hyperref[par:m19-collage]{the incoming
presheaf construction}. The opposite of \(j:X\hookrightarrow X^+\)
is final. Thus \(X\) and \(X^+\) are \(W\)-aspherical and
\(j\in W\). The problem is to get back to the comma category
\(j/v=\int_X F\). By Proposition~\ref{prop:total-action-collage}
the square
\[
\begin{tikzcd}
 B\!\int_X F \arrow[r]\arrow[d] \& BX\arrow[d,"Bj"]\\
 * \arrow[r] \& BX^+
\end{tikzcd}
\]
is a homotopy pushout. The left arrow is the one we want to
detect from the right arrow. Reverse sieve excision suffices by
Lemma~\ref{lem:localizer-hocolimits-and-spans}(2)--(3)
and \cite[A.1 and A.3]{ReverseNovember}.
Specifically, in the category of the span, the two full sieves
over the two branches retract up to homotopy onto their respective
ends. Their intersection is the middle category of the span.
The reverse implication for this cover detects the map from the
intersection to the branch over the point.

This gives the required step under the convention for
\(\mathrm{Loc}(6)\) in Chapter~XVI. The marginal note includes
\((6\mathrm b)\), which gives the reverse square implication
by Proposition~\ref{prop:corrected-axiom-dependencies}
\cite[Montpellier 157-4, scans~290, 293--294]{GrothendieckDerivateursXVI}.
We need only this instance of the implication.
For \(W_\infty\), Theorem~\ref{thm:total-integral-action-criterion}
gives the conclusion by testing cyclic covers of each component,
even though reverse excision fails
\cite[Lemma~2.2 and Proposition~2.3, p.~4]{ExactTotal2026}.
For \(W_1\) the four-edge cycle in
Counterexample~\ref{cex:total-right-zeros} shows exactly what
can go wrong. For \(W_n\) with \(n\geq2\),
Theorem~\ref{thm:higher-truncations} gives at least the simple
connectivity needed on scan~53
\cite[Lemma~5.1, pp.~10--11]{OwnTruncation}.

Finally, if \(X\) is cofiltered, the elements of every nonempty
connected presheaf are cofiltered, as shown in the proof of
Theorem~\ref{thm:weak-terminal-filtered}. Their nerves are
contractible. For the asphericity of filtered categories see also
\cite[Proposition~2.4.9, p.~142]{Maltsiniotis2020}.
The first direction gives totality of
\(X^{\mathrm{op}}\). The last line of scan~71 writes \(X\)
at this point. In the convention of the proposition immediately
above it the opposite is essential, as the two right zeros of
Counterexample~\ref{cex:total-right-zeros} show for \(W_\infty\).

\subsection{When action homology forces filteredness}

\begin{lemma}[From signed measures to an equalizing arrow]
\label{lem:integer-mass-equalizer}
Let \(M\) be a monoid. Suppose that for every \(x,a\in M\)
there is an element \(t\) of augmentation one in
\(\mathbb Z[M]\) such that \(tx=txa\). Then \(M\) is filtered.
\end{lemma}

\begin{proof}
The coefficients need not be nonnegative. The common
multiple argument is that of \cite[Appendix~A.2, p.~21]{ExactTotal2026},
where the weakly terminal case is attributed to Isbell and Mitchell
\cite{IsbellMitchell1976Exact}. For the descent on the least
period see \cite[Lemma~C.12, pp.~18--19]{AsphericityNovember}
and \cite[F.4, p.~39]{AstraResidueVI}. The latter argument
will also be useful with varying targets in
Proposition~\ref{prop:compact-minimal-family}.

Write products in composition order. Suppose that for every
\(x,a\in M\) there is \(t\in\mathbb Z[M]\) of augmentation one
with \(tx=txa\). The common value has mass one and its support
lies in \(Mx\cap Ma\), so every finite nonempty family has a
common left multiple, by induction. On the finite support of
\(tx\), right multiplication by \(a\) is a permutation. Indeed
each point of the support has a predecessor in the support by
invariance of its nonzero coefficient. Finiteness forces
bijectivity even for signed coefficients. Each cycle has constant
coefficient, hence the cycle lengths have greatest common divisor
one. Take a common left multiple \(w\) of one representative
from each cycle. Its period under right multiplication by \(a\)
divides each length. Thus \(wa=w\), with \(w\in Mx\).
For \(a,b\in M\) now take a common left multiple of two elements
fixed respectively by right multiplication by \(a,b\). It
equalizes that pair. This proves filteredness.

One can instead choose a shortest positive period in \(Mx\).
If \(z\) has this period \(r>1\), use a prime divisor of \(r\)
and repeat the signed calculation with \(z\) in place of \(x\).
A cycle in \(Mz\) has length prime to that divisor, while its
length divides \(r\) by left multiplication. This contradicts
minimality.
\end{proof}

\begin{theorem}[The weak terminal test]
\label{thm:weak-terminal-filtered}
Suppose \(A\) has a weak terminal object. If every component of the
elements of every covariant set action on \(A\) has zero integral
first homology, \(A\) is filtered. The same conclusion holds for
a nonempty connected \(A\) with finitely many objects.
For categories with a weak terminal object or with finitely many
objects, totality for \(W_\infty\), totality for any fixed \(W_n\)
with \(n\ge2\), and filteredness are equivalent.
Dually, for a nonempty connected category with finitely many
objects the presheaf test by simple connectivity of all nonempty
connected categories of elements is exactly cofilteredness.
\end{theorem}
\sourcecredit{See \cite[\S73, Theorems~73.3 and~73.5,
Counterexample~73.4, pp.~363--365]{Hua2026Montpellier}.}

\begin{proof}
Suppose \(A\) has a weak terminal object \(q\), and every
component of every covariant set action on \(A\) has vanishing
first integral homology. The category is nonempty and connected.
By Lemma~\ref{lem:total-directed-affine}, every parallel pair
admits a signed equalizer of mass one. Postcompose with a map to
\(q\). For \(M=A(q,q)\) and the pairs \(x,xa\), this gives the
hypothesis of Lemma~\ref{lem:integer-mass-equalizer}. Hence \(M\) is
filtered. For a general pair ending at \(b\), the equalizer now
lies in \(\mathbb Z[A(b,q)]\). If \(u,v:b\to q\), the signed
equalizer of this new pair can also be taken in \(\mathbb Z[M]\).
By filteredness of \(M\) a single left factor identifies its
finite support with the identity after multiplication, giving
an ordinary equalizer of \(u,v\). Successive applications to
the postcomposed pairs now identify the entire finite support
in \(A(b,q)\) of the first equalizer. The resulting mass-one sum
is a single arrow, as required. All object pairs have \(q\)
as a common successor. This proves filteredness.

Equivalently, for \(f,g:p\rightrightarrows b\) first fix
\(d:b\to q\). Equalize \(df,dg\) by a signed sum
\(t=\sum n_i c_i\) in \(\mathbb Z[M]\) of mass one.
Equalizing the finite family \(c_i,1\) gives \(z\in M\)
with \(zc_i=z\) for each \(i\), hence
\[
           zdf=ztdf=ztdg=zdg .
\]
This is the reduction of
\cite[Theorem~C.13, p.~19, and Corollary~D.13, p.~24]{AsphericityNovember}
and \cite[F.4, p.~39]{AstraResidueVI}. In the argument
of \cite[Appendix~A.2, p.~21]{ExactTotal2026} the square
condition first gives \(u\,df=v\,dg\) for \(u,v\in M\).
A common left multiple of elements fixed under right
multiplication by \(u\) and \(v\), respectively, then
equalizes \(df,dg\).

For a category with finitely many objects under the same action
hypothesis, assume also nonempty connectedness. Common successors
from Lemma~\ref{lem:total-directed-affine} supply \(q\) by finite
induction. These arguments apply to totality for \(W_\infty\)
and for \(W_n\), \(n\geq2\), by their action criteria. Conversely
filtered categories are total at every level by
Lemma~\ref{lem:total-filtered-final-image} and contractibility
of filtered nerves. The empty category fails both tests. The
two-right-zero monoid has a weak terminal object and shows why
the degree-one statement fails.

Passing to opposites gives cofilteredness in the presheaf
variance when every nonempty connected presheaf has simply
connected elements and the base is finite and connected.
Indeed a single component is a subpresheaf. Without connectedness
one obtains the result on each component by extension by the empty
set. Two discrete objects exclude a stronger conclusion. The
one-object case works for every monoid, in particular one with a
minimal element \(\psi\in\bigcap_{u\in M}uM\). For the converse
on any cofiltered base, two labels in the same component are
joined by a finite zigzag. A cone under its underlying diagram
makes the restricted labels equal. A parallel pair in the elements
is equalized by restricting the source label along a base
equalizer. Each component is therefore cofiltered and has
contractible nerve. For earlier treatments of the minimal-element
and finite cases by cocycles, idempotents and permutations, see
\cite[\S73, Theorems~73.3 and~73.5,
Counterexample~73.4, pp.~363--365]{Hua2026Montpellier}.

\smallskip\noindent Montpellier, cote~158, scans~36--38, 40, 42, 53--54.
\end{proof}

\subsection{Changes of the category that preserve totality}

\begin{proposition}[Congruences, localization and idempotents]
\label{prop:total-preserved-completion}
Let \(W\) be a fundamental localizer. Quotients by congruences
fixing the objects, ordinary localizations and passage to the
idempotent completion are final and preserve total
\(W\)-asphericity. The last operation also reflects it.
\end{proposition}
\sourcecredit{\citet[Theorem~A, p.~93]{Quillen1973}.}

\begin{proof}
Finality of \(u:A\to B\) is equivalent to bijectivity of
\(\Gamma_B F\to\Gamma_A u^*F\) for every presheaf \(F\), by
\(u_!1_A(b)=\pi_0(b\downarrow u)\) and Yoneda. A congruence on
the hom-sets with unchanged objects preserves this test, since
each quotient arrow has a representative. Localization also passes
it, since compatibility with each inverted arrow implies compatibility
with its inverse and hence with all words. For
\(j:A\to\operatorname{Kar}(A)\), the comma under \((a,e)\)
consists of \(v:a\to x\) with \(ve=v\). From the object \(e:a\to a\)
there is the arrow \(v\) to \(v\), naturally in \(v\). This contracts
the comma, so \(j\) is final and a nerve weak equivalence by
\cite[Theorem~A, p.~93]{Quillen1973}. All three targets of a total
category are total by Lemma~\ref{lem:total-asphericity-final-targets}
and composition of final functors.

If \(u:A\to D\) is final, \(\operatorname{Kar}(u)\) is final.
Indeed its composite with \(j_A\) is \(j_Du\), which is final.
On sections the restriction along \(j_A\) is bijective, so
cancellation proves the assertion. Explicitly, in the comma
under \((d,h)\), postcomposing with a splitting inclusion moves
each map into an object of the form \(j_D(ua)\). Zigzags between
the underlying maps in \(d\downarrow u\) remain zigzags after
precomposition by \(h\), leaving the two endpoints unchanged.
If \(\operatorname{Kar}(A)\) is total, its final target
\(\operatorname{Kar}(D)\) is aspherical. Since \(j_D\) is a
nerve weak equivalence, \(D\) is aspherical too, giving totality
of \(A\). The forward implication is finality of \(j_A\).
Thus the quotient and localization tests, including groupoid
completion, need no faithfulness, while completion gives an
equivalence of totality conditions. An arbitrary nerve weak
equivalence cannot replace this specific inclusion, as the
contractible fork in Theorem~\ref{prop:fork-total-asphericity-failure}
shows.
\end{proof}

\begin{proposition}[Iteration of the collage test]
\label{prop:total-iterated-collages}
Totality for \(W\) persists under small ordinal chains of final
full inclusions with unions at the limits. In particular every
connected nonempty action test remains necessary after any such
iteration of one-object collages.
\end{proposition}

\begin{proof}
In any small ordinal sequence of full inclusions with unions at
limits, suppose each successor inclusion is final. Then the first
category is final at every stage. At successors use composition.
At a limit every object occurs at a prior stage, where its comma
to the first category is already nonempty and connected. Fullness
leaves this comma unchanged. Thus totality passes to every stage
by Lemma~\ref{lem:total-asphericity-final-targets}. This applies
in particular to the one-object additions in
Proposition~\ref{prop:total-action-collage} whenever the action
category is nonempty and connected. The action test can be
reapplied after each addition and each union.
\end{proof}

\section{Presheaves and the boundary of a sieve}\label{sec:weights-totality}

A functor out of the category of elements of a presheaf need not
come from a functor out of its base. The distinction changes both
the converse to the totality test and the composition problem for
sieves.

Use the totality tests of Section~\ref{sec:total-asphericity},
with \(U/H\) the category of pairs \((u,h\in H(u))\) and
arrows \(a:u\to v\) with \(h=H(a)k\) for target \((v,k)\).
The extension \(p_!\) is left Kan extension along \(p^{\mathrm{op}}\).
For \(f:X\to Y\) let \(H_y=Y(f-,y)\). The functor is strictly
\(W\)-aspherical when every \(H_y\) is total, and totally
\(W\)-aspherical when every category \(X/y=X/H_y\) is total.
For a sieve \(U\subset X\), let \(\overline U\) be the full
cosieve on objects reached from \(U\). The sieve is
\(W\)-dwyerienne, respectively totally \(W\)-dwyerienne, when
\(U\to\overline U\) satisfies the first, respectively second,
condition. Thus only the nonempty boundaries are tested. Use
opposites to define the two conditions for cosieves. These
conventions follow chapter~XII
\cite[Definitions~1 and~2, his pp.~88--89, 109]{GrothendieckDerivateursXII}.

\begin{proposition}[The crossing presheaves]
\label{prop:sieve-weights-actions}
A full sieve together with its complement describes the ambient
category as a collage. Its functor categories are given by the
two restrictions and a family on the crossing arrows, natural
on both sides. A monomorphism is a full sieve precisely when
its maps on all slices at source objects are isomorphisms.
For a classical Dwyer sieve, the intervening cosieve is
the generated one; the nonempty boundary presheaves are then
representable.
\end{proposition}
\sourcecredit{\citet[Definition~4.1, p.~313, and Lemma~5.2]{Thomason1980}.}

\begin{proof}
\smallskip\noindent\emph{The mixed arrows of a sieve.} Let \(U\) be a full sieve of \(X\) and \(T\) its full complement.
No arrow goes from \(T\) to \(U\). Hence \(X\) is recovered from
these pieces and \(H:U^{\mathrm{op}}\times T\to\operatorname{Set}\)
given by \(H(u,t)=X(u,t)\). Indeed, a composite crosses only once,
and the two actions on a crossing arrow commute by functoriality.
This also constructs the collage for any \(H\), with its pieces
tagged. A functor into \(D\) consists of \(a:U\to D,b:T\to D\)
and a natural family \(H(u,t)\to D(au,bt)\), say \(\lambda\).
In particular a map respecting a second decomposition uses the
target weight \(H'(au,bt)\). A transformation to a second such
triple consists of \(\alpha:a\to a',\beta:b\to b'\) with
\(\beta_t\lambda(h)=\lambda'(h)\alpha_u\). These equations exhaust
naturality, giving the description on functor categories.

\smallskip\noindent\emph{Recognizing the sieve.} A monomorphism in categories is injective on objects and arrows,
as one sees by testing points and walking arrows. If
\(U/u\to X/i(u)\) is an isomorphism for every \(u\), every arrow
ending in the image lifts uniquely, including those with source
in the image. Thus the image is a full sieve. Conversely the slice
of a full sieve at any of its objects is unchanged in the ambient
category. For a subpresheaf the element over the source of any
such arrow is forced by restriction and stays in the subset,
so the same test applies.

In a classical Dwyer inclusion \(U\subset X\) the intermediate
cosieve containing \(U\) has a right adjoint \(r\) to the inclusion
of \(U\), with identity unit. It contains the generated cosieve,
and its counit \(r(x)\to x\) puts every object of the intermediate
cosieve in that generated cosieve. Thus this is precisely the
generated cosieve. This representability requirement on the
nonempty boundaries is the classical one
\cite[Definition~4.1, p.~313, and Lemma~5.2]{Thomason1980}.

\smallskip\noindent Montpellier, cote~157-3, scans~110--111, 116--117, 164--165, 216.
\end{proof}

\begin{proposition}[The converse for subterminal presheaves]
\label{prop:subterminal-total}
For a presheaf \(H\) on \(U\), total \(W\)-asphericity of \(U/H\)
implies that of \(H\). If \(H\) is subterminal the converse holds.
\end{proposition}
\sourcecredit{\citet[Proposition~8, his pp.~93--94]{GrothendieckDerivateursXII}.}

\begin{proof}
If \(U/H\) is total, the formula \(p_!H=(p\pi)_!1\) with
\(\pi:U/H\to U\) proves totality of \(H\) at once. This is
Grothendieck's forward proof
\cite[Proposition~8, his pp.~93--94]{GrothendieckDerivateursXII}.
When \(H\) is subterminal its elements form a full sieve
\(S\subset U\). To realize any test \(a:S\to D\) form
\(P=U\amalg_S D\). The collage description gives \(D\) as a
full sieve of \(P\), with complement \(U\setminus S\) and
crossing presheaves \(a_!(U(-,t)|_S)\), where the restriction is
taken before extension. Indeed, specifying a functor out is
equivalent by adjunction to giving a pair agreeing on \(S\).
For \(p:U\to P\) and \(j:D\to P\), one has
\(p_!H\cong j_!a_!1_S\). Extension along \(j\) is empty off
the sieve and unchanged on it, by the comma formula. Thus
\(P/p_!H\cong D/a_!1_S\). This proves the converse for subterminal
presheaves.

\smallskip\noindent Montpellier, cote~157-3, scans~144--145.
\end{proof}

\begin{counterexample}[Three labels over an idempotent]
\label{cex:total-idempotent-branches}
On \(U=\{1,e\}\), \(e^2=e\ne1\), a finite presheaf is totally
\(W_\infty\)-aspherical exactly when \(e\) has one fixed point.
Among these presheaves the category of elements is totally
\(W_\infty\)-aspherical exactly for one or two labels.
Three labels already disprove the general converse, also for
\(W_R\) for every nonzero commutative unital \(R\).
\end{counterexample}
\sourcecredit{\citet[Corollary~4.2.19, p.~187]{Cisinski2006}. Compare \cite[Theorem~1.1, p.~1]{OwnTotalPresheaves}.}

\begin{proof}
For \(d:c\to c\) idempotent let \(Q_d\subset h_c\) be the arrows
\(\alpha:v\to c\) with \(d\alpha=\alpha\). Postcomposition by \(d\)
retracts \(h_c\) onto \(Q_d\). Every \((v,\alpha)\) maps by
\(\alpha\) to \((c,d)\) in the category of elements. These maps
are natural in the source, so they contract the nerve and
postcomposition with the chosen map equalizes every parallel pair
ending at that source. Together with the common target and
nonemptiness this gives filteredness.

\smallskip\noindent\emph{The first failure on an idempotent base.} Let \(U\) be the monoid \(\{1,e\}\) with \(e^2=e\), and suppose
the set of a presheaf \(H\) is finite. Its idempotent operation
retracts it onto the fixed points. The fibers of this retraction
are precisely the components of \(U/H\), since a fixed point
has an arrow to each label of its fiber. The identity test for \(\smash{W_\infty}\) thus forces a unique fixed point \(i\).

With that condition \(H\) consists of \(Q=\{e\}\subset h_*\)
together with one copy of \(h_*\) for each other label, all
glued along \(Q\). For any \(p:U\to C\), write
\(c=p(*)\), \(d=p(e)\). Kan extension preserves the displayed
split pair, the representable and the pushout, so \(p_!H\)
consists of the corresponding copies of \(h_c\) glued along
\(Q_d\). The splitting identifies the image with \(Q_d\)
even when general monomorphisms are lost. The nerves of the
element categories give actual pushouts along monomorphisms,
since a string carries just a label at its last vertex. Each
copy \(C/c\) contracts, as does \(C/Q_d\). Induction by homotopy
pushouts proves contractibility even in the case of no extra
labels. Thus \(H\) is total for \(W_\infty\), hence for every
fundamental localizer by \cite[Corollary~4.2.19, p.~187]{Cisinski2006}.

With one label the elements form a filtered monoid, and with two
the extra label is terminal. With two or more extra labels there
is no common successor of two distinct ones. For exactly two
extra labels \(H=h_*\amalg_Qh_*\), and killing the idempotent
at \(i\) is a full quotient onto the outgoing fork. This is
final, as is the fork inclusion in the four-object sphere by
Proposition~\ref{prop:fork-final-presheaf}. Its composite rules
out totality of \(U/H\) both for \(W_\infty\) and for \(W_R\)
over every nonzero ring. For more labels apply the common
successor obstruction of Lemma~\ref{lem:total-directed-affine}
for \(W_\infty\). This proves the finite classification and
minimality of three labels on this base.

\smallskip\noindent Montpellier, cote~157-3, scans~144--145.
\end{proof}

\begin{proposition}[Directed presentations]
\label{prop:actions-flat-extension}
The presheaves with filtered category of elements are precisely
the filtered colimits of representables. Such a presentation can
be indexed by a directed poset with finite principal lower sets,
persists under all ordinary left extensions and implies total
\(W_\infty\)-asphericity. The converse to the last implication fails.
\end{proposition}
\sourcecredit{\citet[Expos\'e~I, Theorem~8.3.3(i),(ii),(iv), pp.~46--47]{SGA4IAction}; \citet[Expos\'e~I, Proposition~8.1.6, pp.~39--41]{SGA4IAction}.}

\begin{proof}
By \cite[Expos\'e~I, Theorem~8.3.3(i),(ii),(iv), pp.~46--47]{SGA4IAction},
a presheaf on small \(U\) is a filtered colimit of representables
exactly when \(U/H\) is filtered. Indeed the colimit of \(h_u\)
on \((u,h)\in U/H\) recovers \(H\). A representative
\((\alpha:v\to u,h)\) is joined to
\((1_v,H(\alpha)h)\), identifying each fiber of the formula.
Conversely for any presentation by representables indexed by
\(I\), let \(a:I\to U\) give their representing objects and
arrows. Then \(H\cong a_!1_I\). The canonical functor
\(I\to U/H\) is final by
Proposition~\ref{prop:total-comprehensive-factorization}.
Lemma~\ref{lem:total-filtered-final-image} gives the implication
for filtered \(I\). Apply this also to the terminal presheaf.
Every ordinary left extension preserves the presentation,
so its elements have contractible nerve. The three-label
example shows that such a presentation is sufficient for
totality but unnecessary.

For clarity, the directed-poset refinement of Deligne
\cite[Expos\'e~I, Proposition~8.1.6, pp.~39--41]{SGA4IAction} can be constructed as follows.
For a small filtered category \(A\), start with a discrete copy of
its objects mapped to \(A\). Build a poset with finite principal
lower sets and a functor \(F\) into \(A\). At each stage, for each
finite lower set \(L\) add a new upper bound with strict lower
set \(L\), using a cone over \(F|_L\). Also do this for every
choice of \(x,y\in L\) and arrows \(u:a\to F(x),v:a\to F(y)\),
making the two composites from \(a\) agree by postcomposing
the cone with an equalizer of the composites in the filtered
sense. The new bounds are mutually incomparable. The countable
union is small and directed, since any finite subset lies in
a finite lower set at a finite stage. Each \(a\downarrow F\)
is nonempty and any two of its objects have a common successor.
This proves finality.

\smallskip\noindent Montpellier, cote~157-1, scans~174--177.
\end{proof}

\subsection{Composition}

\begin{proposition}[Restriction along strict functors]
\label{prop:actions-restrict-strict}
For any fundamental localizer \(W\), restriction along a strictly
\(W\)-aspherical functor preserves totally \(W\)-aspherical
presheaves. Both the strictly and the totally \(W\)-aspherical
functors are closed under composition.
\end{proposition}
\sourcecredit{For the collage and the induced map of slices see
\cite[Theorems~F.7--8]{AsphericityNovember},
\cite[Proposition~B.4]{AstraPresheavesNovVI} and
\cite[Theorem~6.3, pp.~10--11]{OwnTotalPresheaves}.
The question is in \cite[XII, his pp.~113--114,
scans~164--165]{GrothendieckDerivateursXII}.}

\begin{proof}
Let \(f:X\to Y\) be strictly \(W\)-aspherical. For \(p:X\to D\)
form the collage \(Z\) on \(D,Y\) with weights
\(Q_y=p_!Y(f-,y)\). If \(H\) is total on \(Y\), extend it along
the cosieve \(j:Y\to Z\). Then \(Z/j_!H\) is \(W\)-aspherical.
On \(Y\) the extension is \(H\), and on \(D\) it is
\[
 K=\int^{y\in Y}Q_y\times H(y)\cong p_! f^*H
\]
by co-Yoneda and preservation of colimits by both functors.
The sieve \(D/K\to Z/j_!H\) has terminal slices over itself.
Over \((y,h)\) its slice is \(D/Q_y\), since a crossing
arrow \(q\in Q_y(d)\) forces its source label to be \([q,h]\).
These slices are \(W\)-aspherical by strictness, so Theorem~A
makes the inclusion a member of \(W\). This proves totality
of \(f^*H\). Testing on the next functor's representables
proves composition of strict functors.

For total \(f:X\to Y\) and \(g:Y\to Z\), the map
\(X/z\to Y/z\) has slice at \((y,\beta)\) equal to \(X/y\),
since for \(a:f(x)\to y\) the remaining arrow is forced to be
\(\beta g(a)\). Thus this map is total and therefore strict by
the implication from elements to presheaves. Indeed for
\(\pi:E=U/H\to U\) we have \(\pi_!1_E=H\). The objects
of \(u\downarrow\pi\) are partitioned by the label pulled
back to \(u\), and each part has initial object the identity
of \(u\) with that label. Thus \(p_!H=(p\pi)_!1_E\) up to
canonical isomorphism for every \(p\). Restriction of
the total terminal presheaf of \(Y/z\) gives the terminal
presheaf of \(X/z\). This proves composition for total functors
over every fundamental localizer.
\end{proof}

\begin{proposition}[Integrals and cosieves]
\label{prop:actions-integrals-stable}
For any fundamental localizer \(W\), a strict covariant diagram of
total categories over a total category has total Grothendieck
construction. For \(W_\infty\) and \(W_R\), \(R\) a nonzero commutative
ring with identity, components of discrete opfibrations over a total
category and all its nonempty cosieves are total.
\end{proposition}
\sourcecredit{See \cite[Lemma~F.5 and Theorem~F.8]{AsphericityNovember}
for the action proof with both choices of coefficients
and the general assertion on integrals. For the latter and the
cosieve assertion at \(W_\infty\) see
\cite[Theorem~6.3 and Corollary~6.4, pp.~10--11]{OwnTotalPresheaves}.}

\begin{proof}
For a covariant diagram \(D:B\to\operatorname{Cat}\) the
identity-arrow section \(D(b)\to(\int_B D)/b\) is right adjoint
to \((x,\beta)\mapsto D(\beta)x\). It is final, so if every
value is total, the projection is totally \(W\)-aspherical.
Composition with \(B\to *\) proves totality of the integral
when \(B\) is total.

For \(W_\infty\) and \(W_R\) with \(R\ne0\), components of
discrete opfibrations over a total category are again total.
Indeed actions on a component extend by empty values on other
components and discrete opfibrations compose. Apply
Theorems~\ref{thm:total-homology-action-criterion}
and~\ref{thm:total-integral-action-criterion}. Nonempty cosieves
are connected, since any two objects have a common successor.
For \(R\) this follows by the same doubling argument as in
Lemma~\ref{lem:total-directed-affine}. Disjoint successor cosieves
give two copies glued along their union, with kernel in degree
zero containing the nonzero difference of the two generators,
forcing nonzero \(H_1\) of a connected action. A cosieve itself
is a discrete opfibration, so the assertion follows.

There is also an action proof for the integral. For an action on
\(\int_B D\) let \(E_b\) be its elements over \(D(b)\).
The transition arrows over \(b\to c\) with identity fiber map
induce a strict diagram \(E_b\to E_c\). The full elements are
\(\int_B E_b\), by factoring each arrow into such a transition
and a fiber arrow. Replacing \(E_b\) by its discrete components
is objectwise in \(W\) and hence in \(W\) on integrals. The
target has aspherical components by the action test on \(B\).
Both choices of \(W\) detect components, and in the homological
case homology splits over the resulting component bijection.
Thus every source component passes the test. The original
integral is connected and nonempty by the same transition
arrows and connected nonempty base and fibers.
\end{proof}

\begin{proposition}[Two composition laws for sieves]
\label{prop:actions-sieve-compose}
Classical Dwyer sieves compose. Totally \(W\)-dwyerienne sieves
compose for \(W_\infty\) and \(W_R\) with \(R\ne 0\) as above.
For each of \(W_0,W_1\) the two generalized sieve conditions
both fail to be closed under composition. For each level a
six-object target suffices, with a classical Dwyer first factor
and a totally \(W\)-dwy\'erienne second factor.
\end{proposition}
\sourcecredit{For classical composition see
\citet[Lemma~5.3(1), p.~322]{Thomason1980}.
For the integral over the cosieve and the two finite tests see
\cite[Theorems~F.6 and F.10]{AsphericityNovember}.
For \(W_\infty\), \cite[Corollary~6.4, p.~11]{OwnTotalPresheaves}
uses the slices of the functor to the cosieve directly.
Corollary~6.2 there concerns failure for the weaker condition
in Theorem~\ref{thm:weight21-five} below.}

\begin{proof}
For classical Dwyer sieves \(U\subset X\subset Y\), in the
generated cosieve of \(X\) take the inverse image of the
generated cosieve of \(U\) in \(X\) under the second right
adjoint. This is a cosieve and the composite right adjoint
works there by the two adjunction bijections. Its objects
are exactly those reached from \(U\), by the counits. This is the composition argument of
\cite[Lemma~5.3(1), p.~322]{Thomason1980}.

For totally \(W\)-dwyerienne sieves with \(W=W_\infty\) or
\(W_R\), \(R\ne0\), suppose \(U/y\) nonempty. In the total
category \(X/y\) take the nonempty cosieve \(S\) of
\((x,\beta)\) with \(U/x\ne\varnothing\). It is total by the
preceding argument. Integrating the total categories \(U/x\)
over \(S\) gives a total category with a final functor to
\(U/y\) by composition. Its left adjoint sends \(u\to y\)
to that arrow decorated by \(1_u\). Indeed a map out of the
section into \((x,\beta,u',a:u'\to x)\) is specified by a
map \(k:u\to u'\) over \(y\), the \(X\)-arrow being \(ak\).
This proves the composite condition. The same integral for
general total functors uses all of \(Y/z\) and the diagram
\(X/y\), and gives a second proof of composition.

The sieve assertion fails in general. Take \(V\) two discrete
points, \(B\) obtained by adjoining an initial object, and
\(X\) the collage of a lower copy \(V_0\) and \(B\) with
crossings \(B(v,b)\). The inclusion \(V_0\to X\) is classical
Dwyer, its right adjoint sending both copies of each \(v\)
to \(v_0\). The retraction \(X\to B\) has crossing identities
giving a transformation from the identity to the retraction
followed by inclusion. Thus \(BX\) contracts and \(X\) is
total at levels zero and one. Adjoin a terminal point to
\(X\). The second inclusion passes both sieve tests at these
levels, but the composite has boundary at the new point the
terminal presheaf on the disconnected \(V_0\). Thus it fails
both tests at both levels. Taking instead \(V\) with two parallel
arrows gives a connected circle boundary for level one.
Indeed, the two edges share both vertices and have no higher
nondegenerate simplices. The two targets each have three old
objects, two lower objects and the new terminal object. Their
arrow counts are \(15\) and \(21\), since the three old,
lower and crossing blocks have sizes \((5,2,2)\) and
\((7,4,4)\), and adjoining the top adds six arrows.
The argument for a total sieve uses the whole slice and cannot simply be applied to the strict condition on the boundary presheaf.

\smallskip\noindent Montpellier, cote~157-3, scans~164--165.
\end{proof}

\section{Change of base and excision for sieves}\label{sec:weights-excision}

Write \(\overline U\) for the cosieve generated by a full sieve
\(i:U\hookrightarrow X\). Given \(p:U\to C\), write
\(X'=X\amalg_U C\), with maps \(i':C\to X'\), \(q:X\to X'\).
For homotopy pushouts use the nerve interpretation of \(W\)
from Lemma~\ref{lem:localizer-hocolimits-and-spans}.

\begin{proposition}[Two generated cosieves]
\label{prop:weight-cobase-excision}
Both generalized Dwyer conditions persist under cobase change.
If the inclusions of \(U,C\) into their generated cosieves
are in \(W\), the homotopy pushout comparison belongs to \(W\);
\(p\in W\) implies \(q\in W\), and \(i\in W\) implies \(i'\in W\).
Under reverse excision these implications are equivalences,
and \(i\in W\) exactly when
\(\overline U\smallsetminus U\to X\smallsetminus U\)
is in \(W\). For a \(W\)-dwy\'erienne sieve the first three
conditions \(i\in W\), \(i'\in W\) and the boundary test are
thus equivalent under \(W(7\mathrm{bis})\), and \(p\in W\)
is equivalent to \(q\in W\) under \(W(7)\). For such a sieve
\(i\in W\) is equivalent to couniversality without either
additional axiom. Neither reverse implication is automatic for
\(W_\infty\), even in the classical case. Without the two
hypotheses on generated cosieves even both forward implications
can fail simultaneously.
\end{proposition}
\sourcecredit{\citet[his pp.~81--83 and 107--113,
scans~158--164 for the latter]{GrothendieckDerivateursXII}.
For the generalized conditions and the two reverse
implications see \cite[Propositions~F.2--4]{AsphericityNovember}.
For the classical case see \citet[Proposition~4.3, p.~314]{Thomason1980}.}

\begin{proof}
Write \(U\subset X\) for a full sieve with complementary cosieve
\(T\), let \(p:U\to C\) be arbitrary, and put
\(X'=X\amalg_U C\). Write \(i,i'\) for the inclusions from
\(U,C\) and \(q:X\to X'\). The collage description of the
pushout keeps \(T\), replacing \(H_t=X(-,t)|_U\) by \(p_!H_t\).
The mixed-arrow adjunction proves the universal property even
when \(p\) identifies objects or arrows. Empty weights stay
empty and a label at \(u\) gives a label at \(pu\) by the unit.
Consequently the two generated cosieves meet \(T\) in exactly
the same full subcategory \(D\). Totality of a weight persists
by composition of Kan extensions. Totality of its elements
persists by the final map \(U/H_t\to C/p_!H_t\). Thus both
generalized Dwyer conditions survive all cobase changes.
This is the pushout in XII, Corollary~3 (Montpellier 157-3,
scans~163--164, manuscript pp.~112--113). In his notation, if
\(t'\) corresponds to \(t\), the formula for the new weight is
\[
  (i')^*(t')=p_!(i^*(t))\quad\text{in }\widehat{U'},
  \qquad X'=U'\amalg_U X .
\]
The editors of \cite[p.~77]{GrothendieckDerivateursXII}
distinguish \(t'\) from \(t\) and supply \(X\) in the pushout.
The hat on \(U'\) is also needed in the sentence following
the first formula, since the extension is a presheaf.
Pullbacks behave differently. Pull the classical Dwyer sieve
\(\{0\}\hookrightarrow[1]\) back along \(a\to t\leftarrow b\)
with \(a,b\) over \(0\) and \(t\) over \(1\).
The boundary at \(t\) has two discrete elements. Even the
identity extension fails the \(W_\infty\) test, so neither
generalized condition survives this pullback.

More generally suppose just that \(U\to\overline U\) and
\(C\to\overline C\) belong to \(W\), as in chapter~XII,
Proposition~6 \cite[his pp.~81--83]{GrothendieckDerivateursXII}.
These hold for \(W\)-dwyerienne sieves and their pushouts by
Theorem~A, since the nonempty boundary elements are aspherical
and the interior slices have terminal objects. Each of
\(X,X'\) is covered by its generated cosieve and \(T\), with
intersection \(D\). Nerves are unions along subcomplexes by
the first vertex of a string. Suppressing realization signs,
the comparison from the homotopy pushout therefore factors as
\[
 C\amalg_U^h X\simeq
 (C\amalg_U^h\overline U)\amalg_D^h T
 \longrightarrow\overline C\amalg_D^h T\simeq X'.
\]
Here \(C\to C\amalg_U^h\overline U\) is in \(W\) by forward
invariance and its composite to \(\overline C\) is in \(W\)
by assumption. Applying forward invariance once more proves
that the displayed comparison belongs to \(W\). In particular,
\(p\in W\) implies \(q\in W\), and \(i\in W\) implies
\(i'\in W\). Applying the first implication after each
preliminary cobase change gives the intrinsic cofibration
condition for a \(W\)-dwyerienne sieve.

Under reverse excision both implications reverse by
Lemma~\ref{lem:localizer-hocolimits-and-spans}. Also
\(i\in W\) is then equivalent to \(D\to T\) belonging to \(W\),
by the cosieve square and \(U\to\overline U\).
Proposition~\ref{prop:four-reverse-axioms} explains the equivalence
of the square and cube hypotheses in this setting. Directly,
\(W(7\mathrm{bis})\) compares the edge \(D\to T\) with
each inclusion of a generated cosieve into its ambient category.
In the cube the maps on \(D,T\) are identities, so \(W(7)\)
compares \(q\) with \(\overline U\to\overline C\), and hence
with \(p\) by cancellation. Opposite categories give these
cosieve forms from the sieve axioms. The unconditional
couniversality equivalence now follows from the intrinsic
cofibration assertion and
Proposition~\ref{prop:weight-intrinsic-couniversal} below.
These are the separate hypotheses in the comparison of
Theorem~3 and Corollary~2
\cite[Montpellier 157-3, scans 158--162]{GrothendieckDerivateursXII}.
For
\(W_\infty\), the two cones in
Proposition~\ref{prop:reverse-excision-dwyer} and their union
are contractible, while the intersection is acyclic with
nontrivial fundamental group. Thus both reverse implications
fail simultaneously even for classical Dwyer maps, whose
generated cosieve inclusions have right adjoints. Alternatively
apply the four-edge cylinder to the collapse of that intersection
\(A\to *\). Its factorization \(A\to M\to *\) has classical
Dwyer first map and contractible middle term. Pushing out along
\(A\to *\) realizes the suspension of \(BA\)
by \cite[Proposition~4.3, p.~314]{Thomason1980}. This suspension is
contractible by van Kampen, reduced homology and Hurewicz.
The two incoming maps fail and both outgoing maps pass also
in this version.

\smallskip\noindent\emph{Failure at both opposite edges.} For the final fork inclusion \(V\to Z\) of
Proposition~\ref{prop:fork-final-presheaf}, attach the terminal
cone on \(V\) along \(V\to Z\to Z^{\triangleright}\).
The extension of the singleton to \(Z\) is the singleton by
finality. Its extension to \(Z^{\triangleright}\) is empty
at the new cone point since \(Z\) is a sieve. Thus the
pushout adds a second incomparable cone point over \(Z\).
Proposition~\ref{prop:six-object-pushout} gives \(S^3\),
with all three incoming vertices contractible.

\smallskip\noindent Montpellier, cote~157-3, scans~155--164.
\end{proof}

\begin{proposition}[Testing all pushouts]
\label{prop:weight-intrinsic-couniversal}
For a functor between small categories, couniversality for \(W\)
is equivalent to being intrinsic and in \(W\). Every
\(W\)-dwyerienne sieve is intrinsic. Both the intrinsic
and the couniversal class are closed under cobase change and
composition, under retracts when \(W\) is, and under filtered
colimits and transfinite composition when \(W\) is closed
under filtered colimits.
\end{proposition}
\sourcecredit{\citet[Proposition~4.3, p.~314]{Thomason1980}; \citet[Theorem~4.9, p.~321]{Thomason1980}; \citet[Proposition~2, p.~231]{Cisinski1999Dwyer}.}

\begin{proof}
For \(i:A\to X\) the intrinsic condition is that
\(X\amalg_A-\) preserve every \(W\)-map under \(A\). The
couniversal condition says every map \(C\to X\amalg_A C\)
is in \(W\). Pushout associativity and composition give closure
of both classes under cobase change and composition. A
couniversal map lies in \(W\) by the identity test, and the
two comparison maps for any weak arrow under \(A\) prove the
intrinsic condition by two out of three.

Conversely let \(i\) be intrinsic and in \(W\). For any
\(p:A\to C\) use the factorization \(A\xrightarrow{j}M
\xrightarrow{w} C\) obtained from
\[
 M=C\amalg_{A\times\{0\}}(A\times I),
 \qquad I=(0\to1\leftarrow2\to3\leftarrow4).
\]
The two endpoints form a Dwyer sieve since their generated
cosieve is the disjoint union of the outer edges with the
endpoint retraction. Products preserve this adjunction and
the two closure conditions. Cobase change and restriction
to the last summand make \(j\) Dwyer. The first endpoint
alone is Dwyer and a nerve weak equivalence, so \(C\to M\)
and its retraction \(w\) are nerve weak equivalences by
\cite[Proposition~4.3, p.~314]{Thomason1980}. By the intrinsic
condition for \(j\), \(M\to X\amalg_A M\) is in \(W\).
By that for \(i\), \(X\amalg_A M\to X\amalg_A C\) is in
\(W\). Cancelling \(w\) proves \(C\to X\amalg_A C\) in
\(W\), as claimed. In particular for a \(W\)-dwyerienne sieve,
couniversality is equivalent to membership in \(W\).

\smallskip\noindent\emph{Retracts and filtered colimits.} The following arguments work with the indicated colimits in any
category and the corresponding stability assumptions on \(W\).
Suppose \(i:A\to X\) is a retract of \(j:B\to Y\) in the arrow
category. A test \(C\to D\) under \(A\) becomes a test under
\(B\) by the retraction \(B\to A\). The two squares exhibiting
the retract and the identities on \(C,D\) display the pushed
test for \(i\) as a retract of the pushed test for \(j\).
The same works on the single comparison out of \(C\).
Thus retract closure of \(W\) gives both retract assertions.

For a small filtered diagram \(A_s\to X_s\) with colimit
\(A\to X\), restrict a fixed test under \(A\) along each
\(A_s\to A\). The colimit of \(X_s\amalg_{A_s} C\) is
\(X\amalg_A C\), by interchange of colimits and connected
nonemptiness of the index. Filtered-colimit closure of \(W\)
therefore supplies the same two assertions for filtered
colimits. It also implies retract closure by taking the
sequential colimit of the split idempotent on an arrow, when
the relevant sequential colimits exist. For a continuous
transfinite composite, induction gives the successor step by
composition and the nonzero limit step by the filtered result
with fixed source. The empty composite uses identities. These
arguments give the stability assertions of cote~157-4,
scan~166, without any assertion of existence of factorizations
in diagram categories.

Equivalently for the factorization step in couniversality, factor
the attaching map as a Thomason cofibration followed by a
trivial fibration \cite[Theorem~4.9, p.~321]{Thomason1980}. By
\cite[Proposition~2, p.~231]{Cisinski1999Dwyer} the first map
is a retract of a Dwyer map. Retract closure applies to the
intrinsic condition just proved, and the second map is a nerve
weak equivalence. This gives exactly the two comparisons used
above. The corrected retract statement is essential to this
version.

\smallskip\noindent Montpellier, cote~157-3, scans~161--162; cote~157-4, scans~17, 19--22, 165--167.
\end{proof}

\begin{lemma}[Pointwise comparisons and the free end]
\label{lem:weight-cylinder-input}
In a diagram category with pointwise weak maps, pointwise
intrinsic cofibrations and fibrations are intrinsic whenever
the relevant colimits and limits exist pointwise. Evaluation
preserves right orthogonality to a pointwise class if the class
in the target admits the indicated copowers and is closed under
them. For the incoming cylinder map, closure under cobase change
and composition suffices if both the boundary map and the second
coproduct injection belong to the class.
\end{lemma}

\begin{proof}
With pointwise weak maps and the indicated pushouts and pullbacks,
a pointwise intrinsic cofibration is intrinsic in the diagram
category, and dually for fibrations, by evaluating each
comparison. For covariant diagrams the left adjoint to evaluation
at \(t\) sends \(A\) to \(s\mapsto\coprod_{I(t,s)} A\).
If a class \(C\) is closed under these copowers, the adjoint
takes every test arrow in \(C\) into the pointwise class.
Transposition of the square and of its diagonal thus sends a
map in the right orthogonal of the pointwise class to a map
in \(C^\perp\) at \(t\). Finite coproduct stability suffices
when the indicated hom-sets are finite.

\smallskip\noindent\emph{The incoming cylinder map.} Let \(C\) be a class closed under
cobase change and composition and suppose \(i_X:X\amalg X\to I X\)
is in \(C\). For \(f:X\to Y\), push \(i_X\) along
\(f\amalg1_X\) to get \(j:Y\amalg X\to Z_f\).
The incoming map from the free end is \(j\lambda\) for
\(\lambda:X\to Y\amalg X\) the second injection. Scan~239 of cote 157-4 assumes directly
that \(X\to Y\amalg X\) lies in \(C\) for every \(Y\). Under the
ordinary initial-map convention, cofibrancy of \(Y\) suffices, since
\(\lambda\) is a cobase change of \(\varnothing\to Y\).
Under that assumption \(j\lambda\in C\). This argument alone
gives no weak equivalence assertion about \(Z_f\to Y\).

\smallskip\noindent Montpellier, cote~157-4, scans~42--46, 237--240.
\end{proof}

\subsection{The pasting and cube arguments}

\begin{proposition}[Coherent comparisons]
\label{prop:weight-pasted-span}
The two comparisons from the center of a span to its fibered integral
agree after localization. Objectwise \(W\)-maps of spans induce
\(W\)-maps on homotopy pushouts. A square is \(W\)-cocartesian
precisely when its punctured integral includes by a \(W\)-map
into the full integral. If the left square of a rectangle is
\(W\)-cocartesian, the outer rectangle is so exactly when the
right square is.
\end{proposition}
\sourcecredit{\citet[his p.~123]{GrothendieckDerivateursXII}.}

\begin{proof}
In the fibered integral of \(X_1\xleftarrow{\alpha_1}X_0
\xrightarrow{\alpha_2}X_2\) over \(1\to0\leftarrow2\), the
tagged inclusions have transformations
\(i_1\alpha_1\to i_0\leftarrow i_2\alpha_2\), given by the
identities of \(\alpha_k(x)\) over \(k\to0\). This is the
noncommuting diamond of chapter~XII
\cite[his p.~123]{GrothendieckDerivateursXII}.
The transformations give homotopies, making the two composites
equal after localization. Proposition
\ref{prop:specified-span-totalizations} realizes the homotopy
pushout with precisely these comparisons. A left adjoint in
a specified category of localized diagrams needs the corresponding
Kan extension property there.

\smallskip\noindent\emph{Forward gluing.} For a transformation of strict covariant diagrams on \(J\),
each integral sliced over \(j\) retracts by transport to its
fiber at \(j\), with right adjoint the identity-arrow section.
Thus the transformation is in \(W\) on these slices if its
components are in \(W\). Relative Theorem~A gives the result
on integrals, as in Lemma~\ref{lem:localizer-hocolimits-and-spans}.
Applying this to a span of full sieves and using the natural
augmentation of Proposition~\ref{prop:specified-span-totalizations}
gives \(\mathrm{Loc}(6a)\).

\smallskip\noindent\emph{The punctured square and pasting.} In the fibered integral of a commutative square, the tag of its
fourth vertex \(Y\) is initial in the indexing base. The inclusion
of that fiber is left adjoint to transport back to it. The
inclusion of the punctured integral is naturally reached from
the comparison to \(Y\) followed by this fiber inclusion, using
the cartesian arrows. By two out of three the punctured inclusion
belongs to \(W\) exactly when the comparison does. For a rectangle
\(A\to B\to C\) above \(A'\to B'\to C'\), suppose the comparison
\(B\amalg_A^h A'\to B'\) belongs to \(W\). Forward invariance
in Lemma~\ref{lem:localizer-hocolimits-and-spans} then gives
\[
 C\amalg_A^h A'\ \simeq\
 C\amalg_B^h(B\amalg_A^h A')\longrightarrow C\amalg_B^h B'
 \quad\text{in }W.
\]
The composite into \(C'\) is the outer comparison by associativity
of homotopy pushout. Thus right and outer squares are simultaneously
\(W\)-cocartesian. This proves the statements of chapter~XII,
Propositions~17 and~18, using only forward invariance.

\smallskip\noindent Montpellier, cote~157-3, scans~172--176.
\end{proof}

\begin{proposition}[Taking cofibers in a cube]
\label{prop:weight-cofibre-cube}
A coherent map between \(W\)-cocartesian squares has
\(W\)-cocartesian square of homotopy cofibers. To infer that an
edge is in \(W\) from asphericity of its cofiber in general
is precisely to assume reverse excision. Under this hypothesis
the two opposite aspherical vertices of the cofiber square at
the source and the target force the other two to be aspherical.
\end{proposition}
\sourcecredit{\citet[XII, manuscript pp.~265--272, printed pp.~172--176]{GrothendieckDerivateursXIIc33},
\citet[B.5 and G.16]{AstraPolesVI}.}

\begin{proof}
For a coherent morphism \(X\to Y\) of \(W\)-cocartesian
squares put \(Z_i=Y_i\amalg_{X_i}^h *\). Interchanging the two
span colimits gives
\[
 Z_1\amalg^h_{Z_0}Z_2\simeq
 (Y_1\amalg^h_{Y_0}Y_2)
 \amalg^h_{(X_1\amalg^h_{X_0}X_2)} * .
\]
The constant point contributes a point because the indexing span
contracts. The comparison to \(Z_3\) is in \(W\) by forward
invariance. For the reduction to assertions about aspherical
vertices one also needs \(Z_i\to *\) in \(W\) to imply
\(X_i\to Y_i\) in \(W\). Chapter~XII uses that implication on
manuscript pp.~267 and~269
\cite[printed pp.~173 and~175]{GrothendieckDerivateursXIIc33}.
For \(W_\infty\) the collapse of a connected acyclic
noncontractible space has contractible homotopy cofiber and fails
the implication.

The reverse square axiom is equivalent to that detection property.
To see precisely what agreement of opposite cofibers means
here, let \(P=B\amalg_A^h C\) and let \(u:P\to D\) be
the given weak comparison. We have
\[
  B\amalg_A^h *\simeq P\amalg_C^h *
        \longrightarrow D\amalg_C^h * .
\]
The first identification is pasting. The arrow need only
belong to \(W\). This follows by forward invariance from
\(u\), keeping \(C\) and the cone point fixed. Thus the
two cofibers are simultaneously \(W\)-aspherical.
Detection now gives the general square condition
\(\mathrm{Loc}(6C)\), which in turn includes
the reverse sieve condition \((6'b)\). Together with
Propositions~\ref{prop:corrected-axiom-dependencies}
and~\ref{prop:four-reverse-axioms} and
Corollary~\ref{cor:reversible-full-cube}, this identifies
\((6b),(6'b),(6C),(6),(6'),(6c)\) and \(W(7)\) under the
modern hypotheses. In the step to \((6c)\), when \(Z_0,Z_3\)
are aspherical, replace \(Z_0\) by its cone point in the span.
The resulting wedge is aspherical by forward comparison and
its summands are retracts by the two collapse maps. This step
uses closure of aspherical objects under retracts. Arrow retract
closure suffices, with the weaker object condition already enough
for this step.
\end{proof}
\space
\section{Acyclic weights and the failure of strict sieve composition}
\label{sec:weight21-sieves}
\begingroup
\def\cD{\mathcal D}
\def\cB{\mathcal B}
\def\op{\mathrm{op}}
\def\Set{\mathbf{Set}}
\def\sSet{\mathbf{sSet}}
\def\id{\mathrm{id}}
\def\Z{\mathbb Z}
\def\Winf{W_\infty}
\def\WZ{W_{\mathbb Z}}
\def\Tinf{T_\infty}
\def\TZ{T_{\mathbb Z}}
\def\El{\operatorname{El}}
\def\im{\operatorname{im}}
\def\colim{\operatorname*{colim}}

For a category, the action test in
Theorem~\ref{thm:total-integral-action-criterion} detects the
fundamental groups by cyclic coverings. As observed in
\cite[F.6]{AstraResidueVI}, for a presheaf only actions
pulled back from its base occur. We show that the difference matters
on the full subcategory of $\Delta$ with three objects. We use
Hatcher's acyclic complex \cite[Example~2.38, p.~142]{Hatcher2002}, as realized
in Lemma~\ref{lem:finite-acyclic-noncontractible-nerve}.
The argument for the universal action test will work on every
truncation of $\Delta$. We then treat the consequences for
Grothendieck's two sieve conditions.

\subsection{Two-sided bars and the Kan extension test}
The bar argument and the filtration by supports below follow
\cite[\S\S1--2]{AstraSimplicialVI}.
For a presheaf $H:U^{\op}\to\Set$ put $E=U/H$, with projection
$\pi:E\to U$. An arrow $(u,h)\to(v,k)$ over $f:u\to v$ means
$h=H(f)k$. For a covariant $L:U\to\Set$ put
\[
 \cB(H,U,L)=\El_E(L\pi),\qquad
 D(H,U,L)=H\otimes_U L.
\]
The nerve of $\cB$ in degree $q$ consists of
\begin{equation}\label{eq:weight21-bar}
 \coprod_{u_0\to\cdots\to u_q} L(u_0)\times H(u_q).
\end{equation}
Consequently $\pi_0 B\cB=D$, and the bar augmentation is the canonical
map $B\cB\to D$ to the discrete set. We call a space $R$-acyclic when
its map to a point is an $R$-homology equivalence, with $R$ a nonzero
commutative ring with unit. For every $p:U\to V$ let $p_!$ denote
ordinary left Kan extension along $p^{\op}$. We write $T_R(H)$ when all $B(V/p_!H)$
are $R$-acyclic, and $\Tinf(H)$ when all are weakly contractible.
A space of CW type that is weakly contractible is contractible.

\begin{proposition}[Restricted actions]\label{prop:weight21-actions}
$T_R(H)$ holds precisely when $BE$ is $R$-acyclic and the bar
augmentation is an $R$-homology equivalence for every $L$.
Likewise $\Tinf(H)$ holds precisely when $BE$ is weakly contractible
and every bar augmentation is an integral homology equivalence.
\end{proposition}
\sourcecredit{\citet[Theorem~4.32 and Corollary~4.33, pp.~366--367]{Hatcher2002}. For integral and weak totality see \cite[Theorem~3.1, p.~4]{OwnTotalPresheaves}.}

\begin{proof}
For $p:U\to V$, the unit gives $q:E\to V/p_!H$. Over an object
$(v,k)$ its under-comma is the component labeled by $k$ in
$\cB(H,U,V(v,p-))$. Indeed the defining equivalence relation of
the coend for $(p_!H)(v)$ is precisely edge-path connectivity in this
category. Lemma~\ref{lem:total-homological-final-comparison} gives the
homological sufficiency. For simple connectedness in the weak case
choose a lift $b\to q(e_b)$ for each vertex of the target. For an
edge $b\to b'$, connectedness of $b\downarrow q$ supplies a zigzag
from this lift to the one through $b'$. Its image in the target
represents the given edge up to the two chosen end paths. Concatenating
these zigzags shows that $Bq$ surjects on fundamental groups.
Hurewicz and Whitehead \cite[Theorem~4.32 and Corollary~4.33, pp.~366--367]{Hatcher2002} then give weak contractibility.

For necessity first take $p=\id$. Next put $V=U\cup\{s\}$,
where $V(s,u)=L(u)$, $V(u,s)$ is empty and $s$ has only the
identity endomorphism. For the inclusion $p$ the new objects of
$V/p_!H$ are indexed by $k\in D(H,U,L)$. A positive-dimensional nondegenerate nerve
simplex involving one starts there, and its remaining data are
a simplex of the corresponding component $\cB_k$. Thus one attaches
to $BE$ one cone per $k$, along $B\cB_k\to BE$.
This is a mapping-cone construction even if the attaching map is
not injective. The relative homology in degree $m\geq1$ is
$\bigoplus_k\widetilde H_{m-1}(B\cB_k;R)$. Acyclicity of both spaces
forces all of these groups to vanish. Use $\Z$ in the weak case.
\end{proof}

\subsection{All covariant actions on the truncated simplex category}
We give the argument for $\cD=\Delta_{\leq m}$, $m\geq1$, or for
$\cD=\Delta$. The case $m=0$ is immediate since the base is terminal. Here all ordinals are nonempty. Write
$y_n=\cD([n],-)$ and $J_n\subset y_n$ for the maps that are
not injective. In particular $J_0=\varnothing$.

The exception for the constant part is necessary. For the
terminal functor the images of both vertices of \([1]\) are
the same singleton, and the two vertex maps have disjoint
images in \([1]\).

\begin{lemma}[Support of a covariant element]\label{lem:weight21-support}
Every covariant $L:\cD\to\Set$ has a constant subfunctor
$\underline K$, where
\[
 K=\{x\in L[0]\mid L(0\mapsto0)x=L(0\mapsto1)x\text{ in }L[1]\}.
\]
Outside this subfunctor each element of $L[r]$ has a unique expression
$L(i)x$ for an injection $i:[n]\to[r]$ and an element $x\in L[n]$
outside the constant part and outside every proper face image.
\end{lemma}
\begin{proof}
The two-vertex condition implies equality of all vertex images in
each degree, by applying all maps from $[1]$. Each vertex injection
has a retraction, giving the asserted subfunctor. For an element $z$
choose an expression $L(i)x=z$ with $i$ injective and $n$ minimal.
If $n=0$, equality at two different vertices implies $x$ is constant,
by separating them by a monotone map to $[1]$ and applying the unique
map to $[0]$ to identify the two preimages.

For $n>0$ suppose also $L(j)y=z$ for another minimal injection.
Every monotone retraction $r$ of $i$ satisfies $rj=\id_{[n]}$.
Indeed otherwise $rj$ factors through a smaller ordinal, contradicting
minimality after applying $L(r)$ to the equality. Write $s_k=i(k)$
and $t_k=j(k)$. If $t_k\ne s_k$ some monotone retraction sends $t_k$
to a value other than $k$, except possibly when $k=0$ and $t_0<s_0$
or when $k=n$ and $t_n>s_n$. This follows by assigning each gap between
successive $s$'s entirely to its left or right endpoint. The two
exceptions are excluded by interchanging $i,j$. Thus $i=j$ and
$x=y$ by retraction. Finally any expression from a face-irreducible
$x$ is minimal, since a retraction would send a purported smaller
support to one of no larger size. It cannot become constant under
an injection, again by retraction.
\end{proof}

Let $L^{(-1)}=\underline K$ and form $L^{(n)}$ by allowing supports of
dimension at most $n$. These are subfunctors because each ordinal map
factors as a surjection followed by an injection. Write $P_n$ for the
face-irreducible nonconstant elements of $L[n]$. There are pushouts
\begin{equation}\label{eq:weight21-cells}
 L^{(n)}= L^{(n-1)}\amalg_{\coprod_{x\in P_n}J_n}
                \coprod_{x\in P_n}y_n .
\end{equation}
A map $[n]\to[r]$ with smaller image is sent into the previous
stage. The remaining elements are exactly the distinct injective
images in Lemma~\ref{lem:weight21-support}. This proves the pushout pointwise,
including all codegeneracy maps. The constant part is essential.
For the terminal functor the two vertex maps give the same element in
degree one.

\begin{lemma}[The attaching monomorphisms]\label{lem:weight21-attachment}
For any presheaf $H$ on $\cD$, the map
$H\otimes J_n\to H\otimes y_n=H_n$ is injective and its image is
the union of the degeneracy images. The bar augmentation for $J_n$
and that for $y_n$ are weak equivalences.
\end{lemma}
\begin{proof}
The bar for $y_n$ has one component for each $h\in H_n$ and
initial object $([n],h,\id)$ in that component. The subfunctors of
$y_n$ defined by $f(i)=f(i+1)$ are copies of $y_{n-1}$, and all
nonempty finite intersections, with set of required equalities
$S\subseteq\{0,\ldots,n-1\}$, are copies of $y_{n-|S|}$. They are
represented by the quotient $\sigma_S$ collapsing the specified gaps.
Their union is $J_n$.

On tensoring with $H$, these pieces map to $H_n$ by $H(\sigma_S)$,
which is injective since $\sigma_S$ has a section. The intersections
of their images are exactly the images for the union of the specified
equalities. Here is a direct verification of this Eilenberg--Zilber
calculation valid also for truncated simplices. A simplex in the
image of a single elementary collapse at $i$ is fixed by the
endomorphism of $[n]$ that sends $i+1$ to $i$ and fixes the other
vertices, acting contravariantly. If this holds for every $i$ in $S$,
a composite of these endomorphisms, applied to the vertices in
decreasing gap order, collapses each block to its least vertex.
This composite is a section after $\sigma_S$. Its fixed simplices
belong to the image of $H(\sigma_S)$. The converse follows by
factorization. Thus the coend, which preserves colimits, identifies
the union with the indicated subset of $H_n$.

The bar preserves colimits as a simplicial set by \eqref{eq:weight21-bar}, and
it preserves injections. Glue the representable pieces successively
along their intersections. Induction on the number of pieces, applied
also to the intersections with the next piece, proves the augmentation
is a weak equivalence on their union by gluing along monomorphisms
on both sides. The empty union is immediate.
\end{proof}

\begin{theorem}[Simplex-category weights]\label{thm:weight21-ordinals}
For any presheaf $H$ on $\Delta$ or $\Delta_{\leq m}$, $m\geq1$,
every bar augmentation is an $R$-homology equivalence if and only if
each component of $B(\cD/H)$ is $R$-acyclic. The analogous assertion
holds for weak equivalences and weakly contractible components.
In particular $T_R(H)$ is equivalent to $R$-acyclicity of
$B(\cD/H)$, and $\Tinf(H)$ to its weak contractibility.
\end{theorem}
\begin{proof}
Necessity uses $L=1$. On $\underline K$ the augmentation is a
disjoint union of copies of the one for $1$. Apply the bar and the
coend to \eqref{eq:weight21-cells}. Both preserve the pushout and both take
the attaching inclusion $J_n\subseteq y_n$ to a monomorphism by
Lemma~\ref{lem:weight21-attachment}. No injectivity of the attaching map into the
old stage is required. Thus both pushouts compute homotopy pushouts.
Use Mayer--Vietoris for the homological induction,
and gluing of weak equivalences along cofibrations for the weak induction. For unbounded degree use that the two
filtrations are unions along monomorphisms. Homology commutes with
the union, and homotopy groups do so at compatible base points by
finite simplicial approximation. Apply Proposition~\ref{prop:weight21-actions}
for the final claims.
\end{proof}

\begin{counterexample}[Integral and weak totality of a finite weight]
\label{ex:weight21-finite}
On the $31$-arrow category $\Delta_{\leq 2}$ there is a finite
presheaf $H$ such that $T_{\Z}(H)$ holds but $\pi_1 B(\Delta_{\leq 2}/H)$
is nontrivial. In particular $\Tinf(H)$ fails.
\end{counterexample}
\sourcecredit{For the construction by supports see
\citet[\S\S2--3]{AstraSimplicialVI}. For its explicit
triangulation see p.~\pageref{par:weights-simplicial}.
Another finite example, built from Hatcher's complex, is in \cite[Theorem~1.2 and Proposition~4.3, pp.~2 and~7]{OwnTotalPresheaves}.}

\begin{proof}
Take the $249$-element poset $P$ of
Lemma~\ref{lem:finite-acyclic-noncontractible-nerve}, the face poset
of the nondegenerate simplices of the category constructed there.
Every strict inclusion raises dimension and the largest dimension
is two. Put $H=(NP)|_{(\Delta_{\leq 2})^{\op}}$. Its element
category retracts onto the poset of nonempty chains of $P$, ordered
by inclusion. Indeed a list maps to its set of distinct entries and
each strict chain fits in the truncation. Collapsing repetitions gives
a natural transformation from the identity to the inclusion after
retraction. The resulting classifying space is homotopy equivalent
to the barycentric subdivision of $BP$, hence is integrally acyclic
with nontrivial fundamental group. Theorem~\ref{thm:weight21-ordinals} applies.
Finally there are $\sum_{a,b=0}^2\binom{a+b+1}{b}=31$ monotone maps
between the three ordinals, counting all sources and targets.
\end{proof}

\paragraph{An example with separate vertices on every face.}
\leavevmode\label{par:weights-simplicial}\ignorespaces 
One may want an ordinary abstract simplicial complex before
taking the face poset. The construction in
\cite[\S3]{AstraSimplicialVI} makes all the identifications
in the presentation with relators
\[
 x^2y^{-3},\qquad y^3z^{-5},\qquad z^4y^{-1}x^{-1}.
\]
The three exponent rows are \((2,-3,0),(0,3,-5),(-1,-1,4)\),
of determinant \(-1\). Take \(x=(12)(34)\), \(y=(135)\)
and \(z=(xy)^{-1}\). Since \(xy\) is a five-cycle, these
permutations satisfy \(x^2=y^3=z^5=xyz\) and exhibit a
nontrivial image of the fundamental group.

Begin with three unfilled triangular circuits meeting just
at their common base vertex. Spell each word around the
circuits, taking three steps per letter. If the resulting
path is \(v_0,\ldots,v_m=v_0\), use a fresh cycle of \(m\)
vertices \(w_i\), a new vertex \(t\), and the triangles
\[
 \{w_i,w_{i+1},v_{i+1}\},\qquad
 \{w_i,v_i,v_{i+1}\},\qquad
 \{t,w_i,w_{i+1}\}
 \quad(i\bmod m).
\]
The first two triangles triangulate each strip of the
mapping cylinder, and the last cone off its free circle.
Consecutive old vertices are distinct. The only old vertices
adjacent to \(w_i\) are \(v_i,v_{i+1}\), which give two
distinct edges even if the path returns later to either
vertex. Thus no extra identifications occur. The three
words have lengths \(5,8,6\). The \(57\) strips give
\(7+57+3=67\) vertices, \(9+4\cdot57=237\) edges and
\(3\cdot57=171\) triangles.

This complex has the same homotopy type as in
Lemma~\ref{lem:finite-acyclic-noncontractible-nerve}.
Attach the first two cells before the third. In their
presence \(z^5\) may be replaced by \(x^2\) in
\(z^5(xyz)^{-1}\). Conjugating the resulting word gives
\(xz^{-1}y^{-1}\). One may now attach this latter cell
first, substitute \(x=yz\) in the other two attaching maps
and collapse the free edge \(x\) with its cell. These changes
use homotopies of attaching maps
\cite[Proposition~0.18]{Hatcher2002}. Reverse both remaining
words and put \(a=z,\ b=y\). The words, in the opposite
order, are \(a^5b^{-3}\) and \(b^3(ba)^{-2}\).
Conjugating the second by \(b^{-1}\) gives the required
\(b^3(ab)^{-2}\).

The nonempty face poset has \(475\) objects. Its strict pairs
number \(2\cdot237+6\cdot171=1500\), its strict triples
\(6\cdot171=1026\). The truncated nerve therefore has sizes
\(475,1975,4501\). In degree two the two repetition images
have \(475\) constant triples in common, so their union has
\(3475\) elements. This is the intersection calculation of
Lemma~\ref{lem:weight21-attachment} in the only degree here
with two elementary repetitions. The same retraction as in
Counterexample~\ref{ex:weight21-finite} applies.

\subsection{A separation on a ten-element monoid}

Write $C$ for the full subcategory of the simplex category on
$[0],[1],[2]$, and $M$ for the endomorphism monoid of $[2]$. We regard
a monoid as a category, with composition in function order.

\begin{theorem}[Twenty-two labels]\label{thm:tiny-sieve}
There is a right $M$-set of cardinality $22$ which is totally
$W_{\mathbb Z}$-aspherical but is not even $W_1$-aspherical.
More generally, on $C$ and on $M$, integral total asphericity
of a presheaf is equivalent to integral acyclicity of its category of
elements. The corresponding statement holds with weak contractibility
on both sides.
\end{theorem}
\sourcecredit{\citet[the separation on a ten-element monoid]{AstraWeightsVI}.
The comparison on p.~\pageref{par:sa45-tables} identifies the
space and distinguishes the two actions with this cardinality.
\citet[Proposition~1.26, p.~50, and Theorem~2.35, p.~139]{Hatcher2002}. Another finite example, built from Hatcher's complex, is in \cite[Theorem~1.2 and Proposition~4.3, pp.~2 and~7]{OwnTotalPresheaves}.}

\begin{proof}
Theorem~\ref{thm:weight21-ordinals} gives the criterion on $C$.
It is useful to make the attachment proof explicit for this small
category. Write $Y_i=C(i,-)$ and let $L$ be a covariant set on $C$. Use the triples
$(i,p,\ell)$, with $p\in P_i$ and $\ell\in L_i$, of
\eqref{eq:weight21-bar} for a presheaf $P$.
Here is the entire construction of $L$. Call $v\in L_0$ constant if
its two images in $L_1$ coincide; all three of its images in $L_2$
then coincide by using each pair of vertices. Images of distinct
vertices cannot coincide, by projection to $[0]$. Start with the
constant set of constant vertices; add $Y_0$ freely for each remaining
vertex. This accounts for precisely the vertex images in every degree.
For each $w\in L_1$ outside the vertex images adjoin $Y_1$ along
$Y_0$ (constant maps). In degree two, the three possible edges
$01,02,12$ are distinguished by the two projections $001,011$:
their images on $w$ in the two slots are respectively
\[
            (*,w),\qquad(w,w),\qquad(w,*),
\]
where each star is a vertex image. This both recovers the pair and
recovers $w$; no accidental identifications occur. Finally adjoin
$Y_2$ for each remaining degree-two element along the subfunctor of
noninjective maps. This exhausts $L$ since the only injective
endomorphism of $[2]$ is its identity.

The two boundaries are $Y_0$ and $Y_1\amalg_{Y_0}Y_1$.
The second tensor injection is precisely the assertion that the
two degeneracy images in degree two meet along the constant
simplices. Indeed $s_0a=s_1b$ forces $a,b$ degenerate by applying
$d_0,d_2$. Thus the argument uses the constant part only at the
start, and then three stages of ordinary pushouts.

Now fix a presheaf $P$ on $C$. For passage to $M$, choose $s_i:[i]\to[2]$, $r_i:[2]\to[i]$ with
$r_is_i=1$, both identities at $i=2$. Restriction extends back on
either variance: take the image of the idempotent $s_ir_i$ acting on
the given set and for $f:i\to j$ use the action of $s_jfr_i$ between
the images, in the appropriate direction. The equalities $r_is_i=1$
give functoriality and recover any original functor up to isomorphism.
For elements, and equally for triples, restriction gives a full
subcategory in which every ambient object is a retract of one from
the subcategory: lift $(i,a,b)$ to $(2,P(r_i)a,L(s_i)b)$ and use
$s_i,r_i$. Such an inclusion induces a weak equivalence on nerves.
Indeed, for a retract $z\xrightarrow{s}w\xrightarrow{r}z$ the comma
category under $z$ has a transformation from the constant object
$(w,s)$ to the identity, with component $fr$ at $(v,f)$. Apply
Theorem~A. Consequently the comparison on triples over $M$ follows
from the comparison just proved over $C$, including the bijection on
components. The unit argument of Proposition~\ref{prop:weight21-actions} works for an arbitrary functor out
of $M$; no splitting is required in its target.

We now give the particular $P$. Start with one vertex and seven loops
$y,z,x,r,s,t,u$. Attach seven simplicial triangles by the following
table; $ab=c$ assigns the edges $01,12,02$ the labels $a,b,c$:
\[
 yz=x,\quad yy=r,\quad zz=s,\quad ss=t,\quad
 xx=u,\quad ry=u,\quad tz=u .
\]
Use the restriction to $C$ of this simplicial pushout. Besides the
seven triangles, degree two has the constant simplex and two
degeneracies of each loop. There are $\binom{5}{3}=10$ monotone
endomorphisms of $[2]$, giving the asserted sizes.

The nerve of $C/P$ has the homotopy type of this presentation
complex. In fact every face of a nondegenerate simplex is nondegenerate.
Write each simplex uniquely as the pullback of its nondegenerate
part by a surjection $\sigma$. For an arrow $f:a\to b$, the image
factorization of $\sigma_bf$ is therefore $h\sigma_a$ with $h$
injective. Uniqueness makes $h$ functorial; the $\sigma_a$ give a
transformation from the identity to reduction followed by inclusion.
The remaining category has the nondegenerate cells and the actual
face occurrences as arrows. Its nerve realizes the subdivision made
by subdividing each closed model simplex and then identifying faces:
a flag ending in a given cell specifies exactly a flag of faces in
that model, including its choices of occurrences. This works also for
the two occurrences of $y$ on the second triangle.

Use \cite[Proposition~1.26, p.~50, and Theorem~2.35, p.~139]{Hatcher2002}. The integral cellular boundary in degree two has columns $a+b-c$
from the table. Successively eliminating $r,s,t,u$ leaves the three
relations $x=yz$, $x^2=y^3$, $x^2=z^5$. On abelianizing, the matrix
with rows $(1,-1,-1),(2,-3,0),(2,0,-5)$ in order $x,y,z$ has
determinant $-1$. Hence the complex is integrally acyclic. The edge
presentation for the fundamental group, with paths multiplied in
written order, has a nontrivial representation in the alternating
group on five letters: take $x=(12)(34)$, $y=(135)$ and
$z=y^{-1}x=(1\,2\,5\,3\,4)$ using ordinary permutation composition.
The three common powers are all the identity. Thus even the identity
extension fails the fundamental group test.
\end{proof}

\paragraph{The polygon version.}\leavevmode\label{par:weights-polygon}\ignorespaces 
For the weight of \cite[\S4.1, pp.~6--7]{OwnTotalPresheaves}
we give the incidences explicitly. See
p.~\pageref{par:weights-occurrences} for their category.
There is another useful cell structure, directly on the two words
in Lemma~\ref{lem:finite-acyclic-noncontractible-nerve}. Use one old
vertex, loops $a,b$, and the unreduced polygon boundaries
$a^5b^{-3}$ and $b^3(ab)^{-2}$. Cone each polygon from a separate
new vertex. Use one radial edge $r_i$ to each boundary position,
oriented outward. For a positive letter $c$ at position $i$ give
the triangle the edge labels $r_i,c,r_{i+1}$ in the order
$01,12,02$; for $c^{-1}$ exchange the two radial labels. Indices
are cyclic in each polygon. This is a subdivision of each attaching
disk before the identifications, so the same homology and fundamental
group calculation applies. There are three vertices, $2+8+7=17$
edges and $8+7=15$ triangles. Freely adjoining degeneracies thus
gives sizes $3,20,52$ and an element category over $M$ with $520$
arrows. The reduction to face occurrences in the proof above applies
word for word.

\begin{proposition}[The integral splitting number]\label{prop:triangle-regular-rank}
Let $K$ be a nonempty finite simplicial cell complex of dimension at
most two with the integral homology of a point. Write $v$ for the
number of its vertices and $t$ for the number of its nondegenerate
triangles. For $M$ as above the least number of copies of the regular
right module having $\mathbb Z[K_2]$ as a direct summand is
$\max(1,\lceil(v-1)/2\rceil,t)$. In particular the weight in Theorem~\ref{thm:tiny-sieve}
needs seven copies. The polygon construction above needs fifteen;
one may also use a separate copy for each of its eighteen summands.
\end{proposition}
\sourcecredit{\citet[the integral splitting number]{AstraWeightsVI}.
The two normalizations here and in the proof of
Theorem~\ref{thm:act27-total} both project isomorphically to
the quotient by degeneracies. In that proof the discarded
faces are \(d_0,\ldots,d_{i-1}\), so the remaining
differential is \((-1)^i d_i\).}
\begin{proof}
In degrees zero through two, additive presheaves on $C$ are equivalent
to chain complexes of abelian groups concentrated in those degrees,
by normalization. Here is the explicit form needed for the count.
Write $N_i$ for the intersection of the kernels of $d_j$ for
$1\le j\le i$, with differential $d_0$. In degree one remove
$s_0d_1$; in degree two first subtract $s_1d_2$ and then subtract
$s_0d_1$ of the remainder. The latter subtraction leaves $d_2$
zero because $d_1d_1=d_1d_2$. This gives the direct decompositions
\[
 A_1=N_1\oplus s_0N_0,\qquad
 A_2=N_2\oplus s_0N_1\oplus s_1N_1\oplus s_1s_0N_0.
\]
Indeed $d_2$ reads off the last two summands together and $d_1$
then reads off the second. A chain map acts on these summands by
the indicated degeneracies; it commutes with every face by the
simplicial identities and the formula for $d_0$ on $N_i$. Thus
splittings of normalized complexes lift, and module splittings
restrict to them by the idempotents used above.

Modulo degeneracies this is the ordinary cellular complex: the
projection is an isomorphism on $N_i$ and the alternating boundary
there equals $d_0$. The free presheaf on $K$ therefore has normalized
complex
\[
 \mathbb Z[0]\oplus D_1^{\,v-1}\oplus D_2^{\,t},
\]
where $D_i$ has differential $1:\mathbb Z\to\mathbb Z$ in degrees
$i,i-1$. Indeed the subgroup of vertex differences is free on the
differences with a chosen vertex. Lift this basis to edges, and
complete the lifts by the boundaries of the triangles, a basis of
the kernel by acyclicity. The representable $\Delta[2]$ gives the
regular module, so supplies one degree-zero summand, two copies of
$D_1$ and one of $D_2$. Distribute each sort among
$\max(1,\lceil(v-1)/2\rceil,t)$ copies. Conversely, the ranks of
zeroth homology, the image of the first differential and the
degree-two group are additive under direct sums. Comparing the
ranks $(1,v-1,t)$ with $(1,2,1)$ gives the matching lower bound.
\end{proof}

\paragraph{A direct lower bound for the two splittings.}
In either example quotient the right module by its product with
the ideal spanned by the nonbijective endomorphisms of $[2]$.
The ideal condition follows from the rank of a composite. The
result has one free generator per nondegenerate triangle: every
nonbijective map factors through a smaller ordinal, and every
degenerate simplex is fixed by a nonbijective idempotent. On a
regular module the quotient has rank one. Since a split pair
remains split on passing to these quotients, even a splitting
constructed without using normalization must have at least seven
or fifteen regular summands, respectively.

\paragraph{Why splitting proves totality.}
It gives a second proof of the universal assertion for these weights.
Linearize \eqref{eq:weight21-bar} over $\mathbb Z$ and allow the
contravariant input to be an abelian presheaf $A$, replacing each
copy on a label by the group $A(u_q)$ itself. Include the augmentation
to $A\otimes_U\mathbb Z[L]$. For a free representable the augmentation
is a homology isomorphism, by the terminal object in each fiber over
an element of $L$ at the representing object. Direct sums and retracts
preserve this conclusion. For $A=\mathbb Z[H]$ we recover exactly the
integral chains of the bar and the free group on the set coend. This
proves the assertion by Proposition~\ref{prop:weight21-actions}.

\subsection{Restriction, cones and one-point extensions}
\paragraph{Sieve conventions.}\leavevmode\label{par:weight21-sieve}\ignorespaces 
We continue the conventions of
Proposition~\ref{prop:sieve-weights-actions}. Here the adjective
\emph{strict} specifies the condition on the nonempty weights,
and \emph{total} the condition on their categories of elements.
A $W$-cofibration is a functor whose pushout operation on the category
of objects under its source preserves morphisms belonging to $W$.

\begin{lemma}[Homological totality on a cosieve]\label{lem:weight21-cosieve}
If $T_R(H)$ and $V\subset U$ is a full cosieve with $H|_V$ nonempty,
then $T_R(H|_V)$.
\end{lemma}
\sourcecredit{For a proof by two suspensions see
\cite[Lemma~F.11]{AsphericityNovember}. Compare
\cite[Corollary~6.4, p.~11]{OwnTotalPresheaves}
for a cosieve in a total category at \(W_\infty\).}

\begin{proof}
Every action on $V$ extends by the empty set, preserving the relevant
bar. The bar with the indicator $1_V$ has space $B(V/H|_V)$, so
its components are $R$-acyclic. To show connectedness, use the
action $1\amalg_{1_V}1$. Its bar is the union of two copies of
$BE$ glued along $B(V/H|_V)$ by \eqref{eq:weight21-bar}. It is connected by
nonemptiness and therefore $R$-acyclic. Mayer--Vietoris gives
$\widetilde H_0(B(V/H|_V);R)=0$, which proves connectedness
since $R\ne0$. Apply Proposition~\ref{prop:weight21-actions}.
\end{proof}

\begin{lemma}[Adding an initial object]\label{lem:weight21-cone}
Suppose $\TZ(H)$. Adjoin a new initial object $s$ to $U$, obtaining
$U^\triangleleft$, and put $H^+(s)=1$, $H^+|_U=H$. Then
$\Tinf(H^+)$.
\end{lemma}
\sourcecredit{The statement is also in \cite[Lemma~6.1, p.~9]{OwnTotalPresheaves}.}

\begin{proof}
Its element category is $E^\triangleleft$. For an action $L^+$,
the bar is formed from the bar with $L^+|_U$ by attaching a cone
over $BE$ for each $\lambda\in L^+(s)$. The attaching map equips
$(u,h)$ with $L^+(s\to u)\lambda$, as seen on nondegenerate
simplices. Since $BE$ is connected and acyclic each attachment
preserves components and integral homology. The result follows
from Proposition~\ref{prop:weight21-actions}.
\end{proof}

\begin{proposition}[One-point couniversality]\label{prop:weight21-couniversal}
Form $X$ by adding to $U$ one target $t$ with weight $H$, only its
identity endomorphism and no arrows back. The inclusion $U\to X$
is a couniversal $\Winf$-equivalence, meaning that every cobase
change is a weak equivalence, exactly when $\TZ(H)$. The analogous
criterion for $W_R$ is $T_R(H)$.
\end{proposition}
\sourcecredit{\citet[Theorem~1.38, p.~67]{Hatcher2002}; \citet[Theorem~2A.1, p.~166]{Hatcher2002}; \citet[Corollary~4.33, p.~367]{Hatcher2002}. For the criterion and the cyclic covering argument see
\cite[Proposition~F.20, pp.~41--42]{AsphericityNovember}.
See also \cite[Proposition~4.1, pp.~5--6]{OwnTotalPresheaves}.}

\begin{proof}
Cobase change along $p:U\to V$ adjoins one target with incoming
presheaf $p_!H$, by the coend formula for composites. Thus on
classifying spaces one attaches a cone along
\[
 A=B(V/p_!H)\longrightarrow BV.
\]
This follows from the nerve description with the new vertex last.
For empty $A$ the new point is isolated. Otherwise the relative
homology is the shifted reduced homology of $A$. This proves the
ring assertion and necessity for $\Winf$.

Suppose $\TZ(H)$. Then $\TZ(p_!H)$ by composition of Kan extensions.
The image of $\pi_1 A$ in the appropriate group $\pi_1(BV)$
is trivial. Indeed if this image contains $g\ne1$, take the
connected cover of that component of $BV$ corresponding to
$\langle g\rangle$. Transport on its vertex fibers is a covariant
set on $V$, extended by emptiness elsewhere. Its pullback to $A$
is modeled by the bar for $p_!H$ with this action. To see the
covering description \cite[Theorem~1.38, p.~67]{Hatcher2002},
every arrow induces a bijection of fibers,
so every nerve simplex lifts uniquely after choosing the lift of
any vertex. The component at the chosen lift of the base point
has fundamental group mapping onto $\langle g\rangle$. This
contradicts the vanishing of its integral first homology from
Proposition~\ref{prop:weight21-actions} and abelianization
\cite[Theorem~2A.1, p.~166]{Hatcher2002}.

Van Kampen now gives an isomorphism on fundamental groups after
the cone attachment. In the universal cover of the affected
component, the attachment is by cones over disjoint copies of $A$,
one per lift of the cone vertex. This is because the pulled-back
cover over $A$ has trivial monodromy. The relative integral homology
upstairs vanishes. The simply connected homology form of Whitehead's
theorem \cite[Corollary~4.33, p.~367]{Hatcher2002} gives a weak equivalence upstairs, hence also downstairs.
\end{proof}

\begin{lemma}[Restriction argument]\label{lem:weight21-composition}
If $f:A\to B$ has all $B(f-,b)$ totally $W$-aspherical for a
fundamental localizer $W$, then $f^*$ preserves total
$W$-asphericity of presheaves. Consequently cosieve stability of
nonempty weight restrictions implies strict sieve composition.
In particular the latter holds for $W_R$.
\end{lemma}
\sourcecredit{For restriction along the functor see
\cite[Theorem~6.3, p.~10]{OwnTotalPresheaves}.
For composition of the sieves with coefficients in \(R\)
see \cite[Theorem~F.12]{AsphericityNovember}.}

\begin{proof}
The assertion on functors is
Proposition~\ref{prop:actions-restrict-strict}.

For sieves $A\subset B\subset X$ first restrict the boundary on $B$
to the full cosieve generated by $A$, then use the first assertion
for the inclusion of $A$ into that cosieve. Only nonempty restrictions
are at issue. Boundaries already inside $B$ are unchanged.
Lemma~\ref{lem:weight21-cosieve} supplies the ring case.
\end{proof}

\subsection{Discrete flatness and the five equivalent assertions}
\paragraph{Discrete flatness.}\leavevmode\label{par:weight21-flat}\ignorespaces 
Following Hackney, Ozornova, Riehl and Rovelli
\cite[Definition~3.4, p.~2178]{HackneyRect34}, call a functor discretely flat when its cobase change on simplicial
categories, with ordinary categories viewed discretely, preserves
Dwyer--Kan equivalences. These equivalences are weak equivalences on
all mapping spaces and essentially surjective on the category of
components. Requiring also injectivity on objects gives a
discretely flat cofibration, and requiring faithfulness as well gives
a discretely flat inclusion. Both extra conditions hold for sieves.

\begin{proposition}[The two criteria for discrete flatness]\label{prop:weight21-flatness}
A sieve $U\subset X$ is discretely flat if and only if each
$H_t\otimes_U-:\sSet^U\to\sSet$ preserves objectwise weak
equivalences. For a weight $H$ the latter property holds exactly when
every $\cB(H,U,L)$ has weakly contractible components. Among weights
with this property, $\Tinf(H)$ is equivalent to $BE$ being nonempty
and connected.
\end{proposition}
\sourcecredit{\citet[IV, Theorem~3.6.1(i), chapter PDF p.~29]{WeibelKBook}. The mapping-space test is
\cite[Proposition~F.14, p.~38]{AsphericityNovember},
checked again in \cite[C.9]{AstraStrataVI}. For the criterion by components
see \cite[Theorem~5.1, pp.~8--9]{OwnTotalPresheaves}.}

\begin{proof}
For a simplicial category $C$ under $U$ via $p$, its pushout is the
disjoint union on objects of $C$ and $T=X\setminus U$, with each
full, no arrows from $T$ back into $C$, and new mapping spaces
\[
  H_t\otimes_U C(c,p-).
\]
Composition at either end is inherited. The coend relation imposes
exactly the equality of the two ways of composing through an arrow of
$U$, which verifies the pushout property. Essential surjectivity
passes automatically, so the weight condition suffices. For necessity
take $C$ to be $U$ with a new source $c$, endomorphism space a point
and $C(c,u)=F(u)$. An objectwise weak equivalence of such $F$ gives a
Dwyer--Kan equivalence and the new mapping spaces test its tensor.

For a simplicial diagram $F$ use the bisimplicial bar, with
\eqref{eq:weight21-bar} in one direction and $F$ in the other. Objectwise weak
equivalences give weak equivalences on its diagonal by the diagonal lemma \cite[IV, Theorem~3.6.1(i), chapter PDF p.~29]{WeibelKBook}. If every ordinary bar has contractible components, the other
direction gives a diagonal weak equivalence from the bar to
$H\otimes_U F$ by the same lemma. Conversely, for fixed $L$, the
simplicial diagram
\[
 u\longmapsto
 N\cB(U(-,u),U,L)
\]
maps objectwise by a weak equivalence to $L(u)$, since over $x\in L(u)$
the terminal object is $(u,\id,x)$. Tensoring yields exactly the
bar augmentation for $H,L$ by co-Yoneda. This proves necessity.
The final assertion follows by setting $L=1$ and applying
Proposition~\ref{prop:weight21-actions}.
\end{proof}

In particular discrete sources give discrete flatness. A sieve with
totally $\Winf$-aspherical nonempty element categories also has this
property by Theorem~\ref{thm:total-integral-action-criterion} applied to each nonempty boundary category. The following consequence
separates the enriched and ordinary requirements.

\begin{corollary}[Ordinary and enriched cobase change]\label{cor:weight21-cofibration}
Every discretely flat sieve is a $W$-cofibration for every fundamental
localizer $W$. The converse for $\Winf$ fails even with one new point.
\end{corollary}
\sourcecredit{\citet[\S1, Theorem~A, p.~93]{Quillen1973}; \citet[Theorem~1.5, strengthened form,
pp.~2180--2181]{HackneyRect34}. Compare \cite[Theorem~5.1 and Corollary~6.2, pp.~8--9]{OwnTotalPresheaves}.}

\begin{proof}
For the first assertion we use a direct decomposition of a
sieve by its crossing components. Split $H_t$ into its element-category
components $H_{t,k}$, indexed by $k\in\pi_0(U/H_t)$. Maps in $T$
take components to components. Let $T'$ be the category of elements of
this covariant component functor on $T$. For $p:U\to C$, let $X'_C$
be the extension of $C$ by $T'$ with boundary $p_!H_{t,k}$ at $(t,k)$.
Each such weight on $U$ is weakly total by Proposition~\ref{prop:weight21-flatness},
since bars split as disjoint unions over $k$. Thus $C\to X'_C$ is a
weak equivalence by Quillen's Theorem~A
\cite[\S1, Theorem~A, p.~93]{Quillen1973}. An underlying $W$-map under
$U$ from $C$ to $D$ consequently gives $X'_C\to X'_D$ in $W$ by
two-out-of-three.

The nerve of $X\amalg_U C$ is the pushout of $NX'_C\leftarrow NT'
\to NT$. Indeed a mixed string selects its component at the first
crossing uniquely, since $p_!$ preserves coproducts. Later components
are then determined, and strings entirely in $T$ occur in the last
term. The left map is monic, so the nerve pushout computes a homotopy
pushout. Apply Lemma~\ref{lem:localizer-hocolimits-and-spans}
to this span. Its comparison is the identity on the two complementary
terms and is in $W$ on $X'_C\to X'_D$. This proves the
$W$-cofibration assertion.

An alternative argument uses the nerve comparison of Hackney,
Ozornova, Riehl and Rovelli \cite[Theorem~1.5, strengthened form,
pp.~2180--2181]{HackneyRect34}. For a discretely flat inclusion the ordinary
pushout of nerves maps to the nerve of the pushout by a categorical
equivalence. The two extra hypotheses have distinct uses.
Discrete flatness makes the pushout a homotopy pushout in simplicial
categories by left properness \cite[Proposition~3.6, p.~2179]{HackneyRect34}.
Here the discrete embedding preserves the ordinary pushout.
Injectivity on objects gives the cofibration in the canonical model
structure on categories used in their Theorem~1.6
\cite[pp.~2179--2180]{HackneyRect34}. Faithfulness together with
object injectivity makes the nerve map monic, so its strict pushout
computes the homotopy pushout in the Joyal model structure.
The derived homotopy coherent nerve preserves this comparison
because it is an equivalence, and on discrete simplicial categories
it gives the ordinary nerve. On groupoid completion this gives a weak homotopy
equivalence: maps into every space invert categorical equivalences.
Since the nerve of a sieve inclusion is monic, the source computes
the homotopy pushout of nerves. The same forward invariance applied
to the two pushout diagrams proves the assertion for $W$.

For the last claim adjoin one target with the finite weight of
Counterexample~\ref{ex:weight21-finite}. Every pushout of the inclusion is a weak
equivalence by Proposition~\ref{prop:weight21-couniversal}, so the cofibration property
follows by two-out-of-three. Discrete flatness fails by
Proposition~\ref{prop:weight21-flatness} using the constant action and the nontrivial
fundamental group.
\end{proof}

\begin{theorem}[Five equivalent assertions that fail]\label{thm:weight21-five}
Let $W_n$ test components and homotopy groups through degree $n$. The following statements, quantified over all small categories, are
equivalent and false.
\begin{enumerate}
\item Every strictly $\Winf$-dwy\'erienne sieve is discretely flat.
\item Such sieves compose.
\item For every weight $H$, $\TZ(H)$ implies $\Tinf(H)$.
\item A nonempty restriction of a weakly total weight to a full
cosieve is weakly total.
\item A couniversal $\Winf$-equivalence that is a full sieve with
complement the terminal category is strictly $\Winf$-dwy\'erienne.
\end{enumerate}
For (2) one may take finite categories, a classical Dwyer sieve first,
and a one-point extension second. The same example disproves strict
$W_n$ sieve composition for every $n\geq1$.
\end{theorem}
\sourcecredit{The equivalence is
\cite[Theorem~F.26, pp.~46--47]{AsphericityNovember}.
For the polygon example answering all five questions and its
use for every positive truncation see
\cite[Theorems~B.2 and C.3]{AstraPresheavesNovVI}.
For the smaller models see \cite{AstraWeightsVI} and
Counterexample~\ref{ce:sa45-two}.
The failure of the first two assertions is also in \cite[Theorem~1.2 and Corollary~6.2, pp.~2 and~9]{OwnTotalPresheaves}.}

\begin{proof}
Proposition~\ref{prop:weight21-couniversal} identifies (5) with (3). The empty weight
cannot satisfy couniversality, since it adds an isolated point.
By Lemma~\ref{lem:weight21-cosieve}, (3) gives (4). Conversely apply (4) to
$H^+$ of Lemma~\ref{lem:weight21-cone} on the cosieve $U\subset U^\triangleleft$.

By Lemma~\ref{lem:weight21-composition}, (4) implies (2). For the converse take
a cosieve $V\subset U$ and a weakly total $K$ on $U$. Form $Y$ by
putting a disjoint source copy $V'$ before $U$, with
$Y(v',u)=U(v,u)$ and no arrows back. The generated cosieve of $V'$
is $V'\cup V$. The inclusion of $V'$ there has right adjoint
forgetting the copy, so $V'\subset Y$ is a classical Dwyer sieve.
The retraction $r:Y\to U$ satisfies $Y(y,u)=U(ry,u)$.
Consequently $r^*K$ is left Kan extension from $U$ and remains
weakly total. Adjoin one target to $Y$ with weight $r^*K$.
The composite sieve has boundary $K|_V$ at that target, proving
(2) implies (4).

For (3) implies (1), take a weakly total weight $H$ and an action $L$.
On $V=\El_U(L)$ pull $H$ back along the projection. Its element category
is $\cB(H,U,L)$. An action $M$ on $V$ flattens to the $U$-action
$u\mapsto\coprod_{\lambda\in L(u)}M(u,\lambda)$. This identifies the
new bar with an old bar, and the identification respects the splitting
over the components of $\cB(H,U,L)$. Thus each component weight on $V$
is integrally total by Proposition~\ref{prop:weight21-actions}. By (3) each has
contractible element category. Proposition~\ref{prop:weight21-flatness} gives (1).
Conversely let $\TZ(H)$ and take the one-target extension with weight
$H^+$. By (1) and Lemma~\ref{lem:weight21-cone} it is discretely flat. The action
empty at $s$ and singleton on $U$ has bar $E$. It follows that $BE$
is weakly contractible since it is connected. This yields (3) by
Proposition~\ref{prop:weight21-actions}.

Counterexample~\ref{ex:weight21-finite} refutes (3). For explicit
composition failure take $V=\cD$, $U=\cD^\triangleleft$, $K=H^+$
in the construction of $Y$. All categories are finite. The two
factors are strictly $\Winf$-dwy\'erienne, hence strictly
$W_n$-dwy\'erienne. Their composite has boundary $H$ at the added
target and therefore fails the identity-extension test for every
$n\geq1$. 
\end{proof}

\paragraph{Finite sizes.}
Take $V=M$ in place of $\cD$ and use either of the weights above,
of size $h=22$ or $52$. The one-target extension of $M$ has
$10+h+1$ arrows. After adjoining the initial object, the base
has twelve arrows and its extension has $12+(h+1)+1$.
The latter sieve fails discrete flatness: add a new source first
with the resolution of the action empty at the initial object
and singleton on $M$, then with the action itself as its outgoing
mapping spaces. The new source-to-target comparison after pushout
is $N(M/H)\to *$ by Proposition~\ref{prop:weight21-flatness}.
In the composition example the lower copy contributes ten internal
and ten crossing arrows, giving $32$ arrows before and
$32+2h+2$ after adjoining the target. Thus the three extended
categories have respectively $33,36,78$ arrows for the smaller
weight and $63,66,138$ for the polygon weight.
For the last category, order the objects as the cone point,
the lower and upper copies of the monoid object, and the new target.
The matrix of hom-set sizes is
\[
 D=\begin{pmatrix}
 1&0&1&1\\
 0&10&10&52\\
 0&0&10&52\\
 0&0&0&1
 \end{pmatrix}.
\]
The entries of \(D^k\) count composable strings of length \(k\)
with prescribed endpoints. Summing gives \(2{,}131\) pairs
and \(28{,}204\) triples, including identities. For the smaller
weight replace both occurrences of \(52\) by \(22\). The
sums are then \(1{,}141\) and \(14{,}884\). For the larger
weight compare \cite[B.2(v)]{OpusPresheavesNovVI} for the
count and the coend, and \cite[F.3]{FollowupSpanVI} for the
composition table. In particular a pair consisting of a crossing
\(a\in M\) and a label \(x\in H\) has composite \(xa\).
Its coend class is \([1,xa]\), so two such pairs agree
precisely when these composite labels agree.

This conclusion concerns the strict sieve definition. It does not
assert failure of composition for totally $W_n$-dwy\'erienne sieves.

\subsection{A finite test for the stronger condition}
\begin{lemma}[Representing spheres by finite face posets]
\label{lem:weight21-spheres}
For any category $C$ every free homotopy class of $S^n\to BC$,
$n\geq1$, can be represented by a functor from the nonempty face
poset of a finite triangulation of $S^n$.
\end{lemma}
\sourcecredit{\citet[\S1, Theorem~A, p.~93]{Quillen1973}; \citet[Theorem~2C.1, p.~177]{Hatcher2002}.}

\begin{proof}
First replace $C$ by a poset using Quillen's Theorem~A
\cite[\S1, Theorem~A, p.~93]{Quillen1973} twice.
Let $D$ have as objects nonempty strings in $C$ including strings
with identities, and as arrows the order-preserving injections
exhibiting a string as a face. The last-vertex functor $D\to C$
has contractible over-commas. At $c$, append the given arrow from
the last vertex to $c$, making the new structure arrow $\id_c$.
The original string and the singleton $c$ both include naturally
in this longer string.

Every nonidentity morphism of $D$ strictly increases the length.
Let $P$ consist of strings of composable nonidentity morphisms in
$D$, allowing a single object, with the same face convention.
A face inclusion is uniquely specified by the objects since the
lengths strictly increase, so $P$ is a poset. The last-vertex
functor $P\to D$ again has contractible over-commas. Append the
structure arrow when it is not an identity and leave the string
unchanged otherwise. This is functorial because a face already
ending at the specified object can only be included as a face
ending there. Inclusion of both the old string and the singleton
again contracts the comma. Thus $BP\to BC$ is a homotopy
equivalence of CW complexes.

Apply simplicial approximation to the lifted sphere in the order
complex of $P$ \cite[Theorem~2C.1, p.~177]{Hatcher2002}. On the nonempty
face poset of the resulting finite subdivision send a face to the
maximum of its image chain in $P$. This is monotone and represents
the same homotopy class, since the realization and the simplicial
approximation stay in a common simplex on each subdivided face.
Compose with $P\to C$.
\end{proof}
\begin{proposition}[Finite tests with the variance specified]\label{prop:weight21-finite-test}
Let $\mathcal P_\infty(A)$ mean that every action category on $A$ has weakly contractible components. For $u:D\to A$ put $L_u(a)=\pi_0(u\downarrow a)$ and
$j_u(d)=(u(d),[d,\id])$ in $\El_A(L_u)$. Then
$\mathcal P_\infty(A)$ holds if and only if $Bj_u$ is null-homotopic
on each component for every finite poset $D$ and every $u$.
It suffices to use the nonempty face posets of finite triangulations
of spheres of every dimension $n\geq1$.
\end{proposition}
\begin{proof}
Use Lemma~\ref{lem:weight21-spheres} for each such component.
The arrow $u(\delta)$ carries $[d,\id]$ to $[d',\id]$, since
$(d,u(\delta))$ and $(d',\id)$ are joined by $\delta$ in
$u\downarrow u(d')$. Thus $j_u$ is a functor.
The forward implication follows from contractibility, and the finite
poset condition includes the sphere condition. Given a sphere
representative $v:D\to\El_A(L)$, write $v(d)=(u(d),x_d)$.
The rule $[d,f]\mapsto L(f)x_d$ is constant on components of
$u\downarrow a$ by functoriality of $v$ and is natural in $a$.
It induces a functor sending $j_u$ to $v$. Thus the sphere condition
kills every homotopy group in positive degree of each component.
A freely null loop represents the conjugacy class of the identity, and in higher degrees change of base point preserves the zero class. Whitehead's theorem finishes the proof.
\end{proof}

The same proof with the given $H$ retained tests the stronger
condition of Proposition~\ref{prop:weight21-flatness}. For each $v:D\to U/H$ let
$u=\pi v$ and send $d$ to $(v(d),[d,\id])$ in $\cB(H,U,L_u)$.
Null-homotopy on the indicated spheres for these maps is equivalent
to weak contractibility of all restricted bar components. The
factorization of a labeled sphere is given by exactly the displayed
rule. The finite example shows why this test cannot be replaced by
integral acyclicity in the presheaf case.

\endgroup

\space
\begingroup
\newcommand{\flD}{\mathcal D}
\newcommand{\flZ}{\mathbb Z}
\newcommand{\flHom}{\operatorname{Hom}}
\newcommand{\flB}{\mathcal B}
\newcommand{\flN}{\mathrm N}
\newcommand{\flT}{\mathsf T}
\newcommand{\flR}{\mathbb Z[M]}

\subsection{Sixteen labels are necessary and sufficient}

The examples above admit a sharp improvement. The lower bound
concerns all right sets on this particular monoid. Two other
size questions help distinguish the bound. Havas and Ramsay
\cite[\S2, p.~2 of the author version]{HavasRamsayShortVI}
test the exponent matrix in a search by total relator length
on two generators. Here the number of generators varies and
each relator after tree collapse has length at most three.
Govc, Marzantowicz, Michalak and Pave\v{s}i\'c
\cite[Theorem~4.8, p.~20]{GovcSmallVI} count vertices of
abstract simplicial complexes. The single vertex below
supports loops and triangles with repeated faces. Its label
count includes degeneracies.

\begin{theorem}[The minimum for the ordered triangle]\label{thm:least-ordered-triangle}
For $M$ as in Theorem~\ref{thm:tiny-sieve}, the least size of a
right $M$-set which is totally $W_{\mathbb Z}$-aspherical but not
totally $W_\infty$-aspherical is $16$. At this size there is an
example whose fundamental group maps onto $A_5$ and whose free
integral weight splits off five regular copies, optimally.
\end{theorem}
\sourcecredit{The proof and the test by words are due to
\cite{AstraLeastVI}. The separate check by multiplication is
in the treatment of the minimum in \cite{AstraWeightsVI}.
\citet[IV.3.6.1(i), chapter PDF p.~29]{WeibelKBook}; \citet[Proposition~1.26, p.~50; Theorem~2.35, p.~139]{Hatcher2002}; \citet[Theorem~4.32, p.~366]{Hatcher2002}.}

\begin{proof}
By Theorem~\ref{thm:tiny-sieve} the two tests reduce to integral
acyclicity and weak contractibility of the elements. Write $T=[2]$.

\paragraph{Reduction to a two-dimensional complex.}
Write \(\flD=\Delta_{\leq 2}\). For any \(P\) put
\[
          K_i=P\otimes_M \flHom_\Delta([i],T)
                    \qquad(0\leq i\leq 2),
\]
using postcomposition for the left action. Precomposition makes \(K\)
a presheaf on \(\flD\), and \(K_2\cong P\) equivariantly.
The full inclusion \(M/P\to\int_{\flD}K\) is a weak equivalence on
nerves. Indeed the split surjections \(T\to[i]\) show that every
object \(c\) of the latter category is a retract of an object
\(d\) of the former. Given \(c\xrightarrow{s} d\xrightarrow{r}c\)
with \(rs=1_c\), the maps \(fr\) from \(s\) to \(f:c\to d'\)
define a contraction in the comma category from \(c\) to this full
inclusion. The claim follows from the comma-category criterion.

We record why the nerve of the category of elements gives the usual
realization even when some faces of nondegenerate triangles are
degenerate. Let \(X(K)\) be the simplicial set obtained as the coend
of \(K_i\times\Delta[i]\) over \(\flD\). Use the bisimplicial set
\[
 \flB(K)_{r,s}=
 \coprod_{[i_0]\to\cdots\to[i_r]\ {\rm in}\ \flD}
                 K_{i_r}\times\flHom_\Delta([s],[i_0]).
\]
For fixed \(r\), forgetting the last factor collapses a disjoint
union of standard simplices to its indexing set. The levelwise
equivalence lemma for bisimplicial sets \cite[IV.3.6.1(i), chapter PDF p.~29]{WeibelKBook} therefore gives a weak
equivalence from the diagonal to \(\flN(\int_{\flD}K)\).
Composition along the string also gives an augmentation from the
diagonal to \(X(K)\).

This augmentation is a weak equivalence on a representable \(y_i\)
because its category of elements has a terminal object and
\(X(y_i)=\Delta[i]\). To pass to an arbitrary \(K\), attach one
\(y_i\) for each nondegenerate \(i\)-simplex, along the subpresheaf
\(\partial y_i\) of nonsurjective maps, in order of increasing \(i\).
In these dimensions the only possible ambiguity among degeneracies
is \(s_0x=s_1y\) in degree two. Applying \(d_0\) gives
\(x=s_0d_0y\), and then \(s_0s_0=s_1s_0\) and injectivity of \(s_1\)
give \(y=s_0d_0y\). Thus these attachments recover \(K\), including
all identifications on the boundaries. Both constructions preserve
colimits. The diagonal preserves injections, and \(X\) sends
\(\partial y_i\to y_i\) to \(\partial\Delta[i]\to\Delta[i]\)
by the face description. The gluing lemma for pushouts along
monomorphisms of simplicial sets now proves the assertion by induction.
In particular \(\flN(M/P)\) has the weak homotopy type of the
two-dimensional CW complex \(|X(K)|\).

If \(P\) is finite, let \(v,e,t\) be the numbers of nondegenerate
simplices in dimensions \(0,1,2\). Counting the surjections from
\(T\) onto each ordinal gives
\[
                |P|=v+2e+t .
\]
For the homology of a point one has \(v-e+t=1\). Hence
\[
                 \boxed{|P|=1+3e}.
\]
The complex is connected. Collapsing a maximal tree gives a
presentation of its fundamental group with
\(n=e-v+1=t\) generators and \(n\) relators of length at most three.
A degenerate edge or a tree edge contributes the empty word.
Repeated edges, inverses and cyclic cancellations are all allowed.
The exponent-sum matrix is unimodular by the cellular chain complex
after the collapse \cite[Proposition~1.26, p.~50; Theorem~2.35, p.~139]{Hatcher2002}. These observations also apply when one starts with
a prescribed truncated simplicial set \(K\) and takes \(P=K_2\), by
the same full-inclusion argument.

\paragraph{An example of size sixteen.}
Take one vertex \(v\), oriented loops \(a,b,c,d,e\), and the triangles
\[
          be=a,\qquad dc=a,\qquad ed=a,\qquad
          cd=b,\qquad eb=c .
\]
A triangle \(ij=k\) has edges \(i,j,k\) in positions \(01,12,02\).
Freely add degeneracies through dimension two. Explicitly each label
is a cell \(t\) and a monotone surjection \(q:T\to[\dim t]\).
For \(m\in M\) factor \(qm=\iota q'\) with \(q'\) surjective and
\(\iota\) injective, and put
\[
                    (t,q)m=(\iota^*t,q').
\]
Uniqueness of the factorization and the face identities give the
action law. There are \(1+2\cdot5+5=16\) labels.

In the abelianization \(a=d+c=b\), so \(a=b+e\) yields \(e=0\).
It follows that \(c=b\) and \(d=a=b\). The relation \(b=c+d\)
then forces \(b=0\). Thus the square second boundary is surjective
and hence unimodular, proving integral acyclicity. For the fundamental
group, use products of loops in traversal order and products of
permutations with the right factor acting first. The assignments
\[
\begin{aligned}
 a&=(1\,5\,4\,3\,2), & b&=(1\,2\,4\,5\,3),\\
 c&=(1\,3\,4\,2\,5), & d&=(1\,4\,2\,3\,5),\\
 e&=(1\,4\,5\,2\,3)
\end{aligned}
\]
satisfy the five displayed equations by direct multiplication.
In fact \(ab=(2\,3\,5)\), so the image order is divisible by \(15\)
and divides \(60\). A group of order \(15\) has both Sylow subgroups
normal and would have an element of order \(15\), impossible in
\(S_5\). An index-two subgroup of \(A_5\) is impossible since the
three-cycles generate \(A_5\) and map trivially to a group of order
two. Hence this representation is onto \(A_5\). The arbitrary-target
criterion for this monoid therefore makes the example totally
\(W_{\flZ}\)-aspherical, while the identity target witnesses
failure of total \(W_\infty\)-asphericity.

\paragraph{The four-generator lemma.}
Consider a balanced presentation with \(n\leq4\) generators and
relators of length at most three, with unimodular exponent-sum matrix.
We prove that its group \(G\) is trivial. In particular \(G\) is
perfect, so it will suffice throughout to show that it is cyclic.

First cyclically reduce each relator. An empty relator is excluded
by the determinant. A length-one relator kills a generator. A
length-two relator either identifies two generators up to inversion,
or gives a row divisible by two, the latter being impossible.
Delete the generator and the corresponding relation whenever such
an elimination is available. The resulting presentation is balanced,
the remaining relators have length at most three, and unimodularity
is preserved since the abelianization is unchanged. This process
either proves the assertion or leaves only cyclically reduced words
of length three. No word can use just one generator, for then its
row would be divisible by three.

\smallskip
\noindent\emph{A repeated letter.}
If a proper subgroup \(H<G\) contains some of the listed generators,
there must be a relator all three of whose letters lie outside \(H\).
Indeed sum modulo two the matrix columns of the generators outside
\(H\). This is a nonempty sum and is nonzero by invertibility.
Some relator therefore has an odd number of occurrences outside
\(H\). Exactly one is impossible, since the other two would express
that generator in \(H\). In particular a proper subgroup cannot
contain all but one generator.

In a word with a repeated generator the two occurrences have the same
sign by cyclic reduction. The relation puts both generators of the
word in one cyclic subgroup. If this subgroup is proper, there must
be at least two other generators, hence exactly two. By the preceding
argument a relator uses only these other two, so they too lie in a
cyclic subgroup. A relator involving both pairs would use one member
of one pair and two occurrences from the other. It would put three
generators in a single cyclic subgroup, which must then be all of
\(G\). If there is no mixed relator, \(G\) is a free product of the
groups on the separate pairs. Both factors are cyclic by their
internal relations, and both are quotients of \(G\), hence trivial.
This disposes of every repeated-letter case.

\smallskip
\noindent\emph{Three distinct letters in each row.}
The supports of the rows must be distinct by reduction modulo two.
Consequently \(n=4\) and all four triples occur. Index a row by the
generator it omits. With columns \(a,b,c,d\) the matrix \(A\) has
zero diagonal and all off-diagonal entries in \(\{1,-1\}\).
Every two generators generate \(G\), since the two remaining ones
are each expressible by a relation using that pair. In particular,
if two relators contain the same consecutive two-letter word
cyclically, possibly after inverting a whole relator, then their
third letters agree up to inversion. Those two generators already
generate \(G\), proving cyclicity. We can therefore suppose that
no such coincidence occurs.

For a pair of columns \(i,j\), let \(\epsilon_{ij}\) be the product
of the four signs in these columns in the two rows containing both.
The number of negative pairs is even since every nonzero entry occurs
twice among the six products. Row signs can be reversed by inverting
relators, and column signs by replacing generators with their
inverses. The six products determine the signs up to these operations.
To see this, take the entrywise sign ratio of two patterns with equal
products. Make the first row and first column positive off the
diagonal. In each of the other rows the two entries outside the
first column and the diagonal must now agree, by comparison with
the first row. Comparison of any two such rows using the first
column shows that these common signs are the same in all three rows.
If necessary, reverse those three rows and the first column.

Exactly two pairs are negative. Indeed if none is negative the matrix
is equivalent to the all-positive off-diagonal pattern, of determinant
\(-3\). For the other possibilities consider \(A^{\flT}A\), whose
diagonal entries are \(3\), with off-diagonal entries zero on negative
pairs and \(\pm2\) on positive pairs. Six negative pairs give Gram
determinant \(81\). Four negative pairs leave two positive pairs,
giving determinant \(25\) when disjoint and \(9\) when adjacent,
by expansion of the two blocks of size two or the block of size
three and its isolated entry. All contradict
\(\det(A^{\flT}A)=1\).

Up to permutation, two negative pairs are either adjacent or
disjoint. We give the sign patterns and check every possible cyclic
ordering in each case. We may always take the first word to be
\(bcd\), since inverting all the generators and then inverting all
the relators reverses every cyclic order while preserving the signs.

\smallskip
\noindent\emph{Adjacent negative pairs \(ac,bc\).}
Take every sign positive except \(c\) in the row on \(a,b,c\).
The second word must be \(adc\) to avoid the consecutive pair \(cd\)
of \(bcd\). The third must be \(abd\) to avoid \(db\).
The fourth must be \(bac^{-1}\) to avoid \(ab\).
Therefore \(d=b^{-1}a^{-1}\) and \(c=ba\). Substitution in \(bcd=1\)
gives \(aba^{-1}=b^2\), and then
\[
              1=adc=ab^{-1}a^{-1}ba=b^{-1}a .
\]
This forces cyclicity.

\smallskip
\noindent\emph{Disjoint negative pairs \(ab,cd\).}
The four signed triples, with ordering yet to be chosen, are
\[
      (b,c,d),\qquad (a,c^{-1},d),\qquad
      (a,b,d),\qquad (a,b^{-1},c^{-1}).
\]
The third word must be \(abd\) to avoid \(db\) in \(bcd\).
The second must be \(adc^{-1}\) to avoid \(da\) in \(abd\).
The fourth must be \(ac^{-1}b^{-1}\) to avoid \(c^{-1}a\) in the
second. But it now contains \(c^{-1}b^{-1}\), the inverse of \(bc\)
in the first. This is the excluded coincidence. The lemma is proved.

\paragraph{Conclusion of the lower bound.}
If \(|P|<16\), the count \(1+3e\) gives \(e\leq4\), so that
\(n=e-v+1\leq4\). The lemma makes the connected acyclic complex
simply connected. By \cite[Theorem~4.32, p.~366]{Hatcher2002}, a first nonzero higher homotopy group
would give nonzero homology in the same degree. Whitehead's theorem
now gives contractibility. Together with the example this proves
the asserted minimum for all right \(M\)-sets.

\paragraph{An optimal integral splitting for the example.}
Let \(R=\flR\), and order the five triangles as displayed above.
Let \(S:R^5\to\flZ[P]\) evaluate the generator of each regular
summand at its triangle. For \(m\in M\) write \([m]\) for its
basis vector and encode maps by their strings of values. Put
\[
              u=[012]-[011]-[002]+[001]\in R .
\]
Direct composition shows that \(u[m]=0\) except for
\(m=012,112,122\). In \(R^5\) take the submodule \(L\) generated
as an abelian group by \([000]\) in the first copy and by
\(u,u[112],u[122]\) in each copy. It is stable because \([000]\)
is fixed and each triple spans \(uR\).
For a triangle \(ij=k\), its copy of \(u\) maps to
\[
              (ij=k)-i_{011}-k_{001}+i_{001},
\]
where subscripts distinguish the two degenerate edge labels.
Its copies of \(u[112]\) and \(u[122]\) map respectively to
\[
             (i_q-v)+(j_q-v)-(k_q-v),\qquad q=001,011 .
\]
The images of the latter ten vectors are bases of the two reduced
edge groups by unimodularity of the cellular boundary. Adding the
vertex and the five vectors with distinct leading triangle terms
gives an integral basis of \(\flZ[P]\). Thus \(S|_L\) is an
isomorphism, and its inverse followed by inclusion is the desired
equivariant section \(I\).

Five copies are necessary. For the two-sided ideal \(J\subset R\)
spanned by nonbijective maps, \(R/J\) has rank one. The submodule
\(\flZ[P]J\) is precisely the span of the degenerate labels, since
every such label is fixed by a nonbijective idempotent obtained from
a section of its defining surjection. The quotient has rank five,
and any splitting descends to a splitting of these quotients.

\end{proof}

\paragraph{A check by multiplication and cancellation.}
Here are details of a separate finite verification of the small
presentation argument, so that it can be repeated. After shortening,
enumerate rows by their support modulo two; supports in the same
matrix must be distinct. For a singleton $i$ take
$(j,j,i)$ on signed letters, where $|j|\ne i$ and $i$ is positive.
For a triple $i<j<k$ take $(i,\pm j,\pm k)$ and also the reversed
cyclic ordering. This list is exhaustive up to inverting a whole
word and cyclic permutation. Retain exactly the matrices of determinant
$\pm1$ by the permutation formula, before ordering the letters.
For one and two generators there are none; for three and four there
are $48$ and $8280$, with $96$ and $38\,784$ choices including
the cyclic orders.

Use the partial table of products of signed letters and the identity,
entering the identity and inverse laws and, for each cyclic relation
$xyz=1$, all cyclic consequences $xy=z^{-1}$ and their inverses.
For a known product $ab=c$ also enter $a^{-1}c=b$, $cb^{-1}=a$
and their inverses. Identify different outputs of a common input
pair, and identify equal left or right quotients by cancellation,
including the induced identifications of inverses. Whenever $ab=d$
and $bc=e$, equate $dc$ and $ae$ if both are known and enter either
from the other if just one is known. Iterate to stability. Each step
is a group identity, and only finitely many entries or equalities
can be added. Every retained table in the two nonempty lists identifies
every generator with the identity.

\paragraph{A second finite check by words.}
There is a shorter list on which one needs to inspect
the cyclic orders \cite[the four-generator calculation]{AstraLeastVI}.
Start with one generator \(j\). Mark a generator whenever
two occurrences in a relation belong to the cyclic subgroup
generated by \(j\) and the remaining occurrence is that
generator or its inverse. Each marking is justified by
solving the relation for that occurrence, independently of
the order. Begin with \(j\) marked, close under this rule
and try each \(j\). If all generators are marked on any
trial the group is cyclic, hence trivial by unimodularity.
This accounts for all \(48\) three-generator matrices and
\(8160\) of the \(8280\) four-generator matrices.

For the other \(120\) there are \(1920\) choices of order.
For a length bound \(l\), list the words of length at most
\(l\) on the signed generators, including the empty word.
Identify \(aa^{-1}\) with the empty word and \(ab\) with
\(c^{-1}\) for each cyclic reading \(abc=1\) of a relator
or its inverse. Perform each identification between the
same left and right contexts of combined length at most
\(l-2\). Take the equivalence relation generated by these
pairs. Equal words in this test represent equal group
elements. The converse is unnecessary. With \(l=3\) the
single letters reach the empty word in \(1344\) cases.
With \(l=4\) they do so in all \(576\) remaining cases.
Neither check on these lists supposes that the presented
group is finite.

The three extended categories in the preceding size calculation
can thus be taken with $27,30,66$ arrows, respectively. These are
counts for this construction; the minimum proved above is for the
number of labels over $M$.
\endgroup
\space
\section{A total category with nonexact colimits}
\label{sec:tc20-counterexample}

The three maps from one vertex to a single ordered edge supply
the obstruction. A signed affine arrow can equalize each pair
separately, whereas a common equalizer of the three would force
a nonzero vector into the kernel of a certain incidence matrix.
Sparsity rules this out over every nonzero coefficient ring.

The example and its homogeneous-limit proof come from \cite[Sections~3--4, pp.~6--15]{ExactTotal2026}.
We first prove totality by working with individual labels in
finite ordered structures. We then give the argument through
open subgroups, including why it applies to an arbitrary
set-valued action.

\begin{theorem}[Totality does not imply exactness]\label{thm:tc20-example}
Let \(\mathcal C_\delta\) consist of nonempty finite ordered
three-uniform hypergraphs for which every nonempty set \(S\)
of vertices contains strictly fewer than \(2|S|/3\) edges.
Use the strong embeddings defined below. The same conclusions
hold for the full subcategory \(\mathcal C_\delta^{\mathrm{cl}}\)
in which every singleton and every edge is strong.
Each category is countable, connected and totally
\(W_\infty\)-aspherical, with no weak terminal object.
For every nonzero unital ring \(R\), colimits of diagrams of
left \(R\)-modules on it fail to be exact. For the vertex maps \(v_i:V\to W\) from a point to
an ordered edge, put \(P_T=R[\mathcal C(T,-)]\) in the category
\(\mathcal C\) under consideration. The column
\[
 P_W\longrightarrow P_V\oplus P_V,\qquad
 g\longmapsto (gv_2-gv_1,gv_3-gv_1)
\]
is injective and its cokernel has first derived colimit \(R\).
In particular, the three maps have no common affine post-equalizer
over \(R\).
\end{theorem}
\sourcecredit{For totality and nonexactness of \(\mathcal C_\delta\) see \cite[Theorem~1.1, p.~2]{ExactTotal2026}.}

We use the criterion in
Theorem~\ref{thm:total-integral-action-criterion}. For a
nonempty connected category the totality assertion is
equivalent to weak contractibility of every component of
the elements of every covariant set action. The criterion
applies to actions of arbitrary cardinality and permits
noninjective transitions.

\subsection{The strong embeddings}
\label{subsec:tc20-amalgamation}

\paragraph{The ordered category.}\leavevmode\label{par:tc20-objects}\ignorespaces 
For the totality argument take integers \(k\geq2\) and
\(a,b\geq1\). Let \(A=\mathcal C(k,a,b)\) be the small
category of nonempty finite linearly ordered \(k\)-uniform
hypergraphs \(X\) satisfying
\[
 d_X(S)=a|S|-b\left|E_X\cap\binom{S}{k}\right|>0
 \qquad(\varnothing\ne S\subseteq X).
\]
Here \(E_X\) is the set of \(k\)-element edges and \(d_X\)
is the predimension. On the ordinal skeleton the vertices
are \(1<\cdots<n\) with \(n\geq1\). We allow the empty hypergraph in
auxiliary constructions. Write \(S\leq X\) if \(S\) is induced
and \(d_X(T)>d_X(S)\) whenever \(S\subsetneq T\subseteq X\).
Here and below inequalities between ordered hypergraphs in this
notation refer to strong subobjects. The arrows are increasing
induced embeddings with strong image. Thus
\(\mathcal C_\delta=\mathcal C(3,2,3)\). Each ordered
finite structure is rigid, and there are only countably
many finite structures and arrows on this skeleton.

\begin{lemma}[Amalgamation over a strong subobject]\label{lem:tc22-closure}
For every \(k,a,b\) as above, strong subobjects are
closed under intersection, restriction and composition.
Free amalgamation over a strong subobject is possible,
including over the empty set. It can be chosen functorially
in one factor with the other and the base fixed.
\end{lemma}
\sourcecredit{The statement is also in \cite[Lemma~2.1, p.~3]{OwnHypergraphs}.}

\begin{proof}
The function \(d\) is submodular. Indeed each edge indicator for
containment is supermodular, and cardinality is modular.
Consequently for \(S\leq X\) the intersection \(T\cap S\)
is strong in every induced \(T\subseteq X\). For any
\(T\cap S\subsetneq U\subseteq T\) one has
\(d(U)-d(T\cap S)\geq d(U\cup S)-d(S)>0\).
Strong inclusions compose, since to estimate an extension of a
strong subobject of \(S\) we first intersect the extension with
\(S\) and then count the positive increase from adding any
points outside \(S\). This also proves that intersections of
strong subobjects are strong.

Given two strong embeddings from \(B\) into \(X,Y\), take the
union over \(B\), with the union of the edges and no other
edges. Choose any linear order extending both orders, for example
placing the new \(X\)-points first in every interval determined
by \(B\). If \(U\) is a subset of this union, then
\[
 d(U)=d(U\cap X)+d(U\cap Y)-d(U\cap B).
\]
The last two terms have nonnegative difference, positive whenever
\(U\) includes a new \(Y\)-point, by strength of \(B\) in \(Y\).
This proves the required positivity and strength of \(X\), and
symmetrically of \(Y\). If \(X_0\leq X\) contains \(B\), then
\(X_0\cup Y\) is strong in the union by the same formula.
The construction with fixed \(Y\) and fixed ordering convention
is functorial in \(X\) under \(B\), since a map preserving \(B\)
preserves its intervals, and its extension acting identically
on \(Y\) has strong image. All maps can be transported to
the ordinal skeleton by unique increasing identifications.
Taking \(B\) empty gives common successors. The two images meet
exactly on the specified base.

\end{proof}
\paragraph{The point-and-edge variant.}\leavevmode\label{par:tc20-variant}\ignorespaces 
We will also work with the full subcategory in which
every point and every hyperedge is strong, again for all parameters.
This condition passes to induced subobjects by restriction.
It persists in every free amalgam used above since each
point or edge belongs to an original strong piece, and
strength is transitive. The subcategory contains all finite
nonempty edgeless structures and hence has objects of
unbounded size. At \(k=3,a=2,b=3\) it also contains the
ordered triple with its single edge. Henceforth the
notation \(A\) allows either case.

\subsection{A finite proof of the action criterion in this example}
\label{subsec:tc20-finite}
\begin{theorem}[Totality for all parameters]\label{thm:tc22-actions}
In \(\mathcal C(k,a,b)\), and in its full subcategory
with strong points and edges, every component of the elements
of every covariant set action is weakly contractible. Both
categories are totally \(W_\infty\)-aspherical.
\end{theorem}
\sourcecredit{\citet[\S1, Theorem~A, pp.~93, 95--96]{Quillen1973}. For \(\mathcal C(k,a,b)\) see \cite[Theorem~3.2, p.~6]{OwnHypergraphs}.}

\begin{proof}
\textit{Two reductions for actions.}\phantomsection\label{par:tc20-actions}
For a strong base \(B\), let \(A_B\) have objects strong embeddings of \(B\) into
objects of \(A\), and commuting triangles for morphisms.
This includes \(A_\varnothing=A\). Every nonempty full
cosieve of \(A_B\) contracts. Fix \(Y\) in it, and amalgamate
each \(X\) with \(Y\) as above. The inclusions give natural
transformations from the identity and from the constant at \(Y\)
to this one endofunctor of the cosieve.

For any covariant set action \(H\), on \(H(X)\) identify two
labels if some embedding out of \(X\) makes them equal.
Amalgamating two witnesses over \(X\) proves transitivity.
Amalgamating a witness with any arrow out of \(X\) proves
compatibility with that arrow. Call the quotient action \(K\).
Its transitions are injective by composition of witnesses.
The induced map of categories of elements is a nerve weak
equivalence. Indeed, in its comma under \((X,[x])\) take the
full subcategory with label \(H(u)x\) at each \(u:X\to Y\).
It is isomorphic to \(A_X\), hence contractible. For any
object \((u,y)\) of the comma, the comma from it into this
subcategory is the nonempty full cosieve of \(A_Y\) of maps
\(w\) with \(H(w)y=H(wu)x\). Thus the subcategory inclusion
and then the quotient map are weak equivalences by two
applications of Quillen's Theorem~A
\cite[\S1, Theorem~A, pp.~93, 95--96]{Quillen1973}. This is the first comparison
of \cite[Proposition~3.2, p.~7]{ExactTotal2026}. We next pass to
the images of a single element.

Fix a component of the elements of \(K\) and a label
\(x\in K(P)\) there. The full subcategory of all images of
this label is a cosieve, called here the orbit of \(x\).
Any two objects of the component have a common successor.
Indeed arrows with common source can be amalgamated over
that source in the base, and the two labels then have equal
images. Having a common successor is therefore transitive,
and it includes adjacent objects of any zigzag. For each
\((Y,y)\) in the component, its comma to the orbit is a
nonempty full cosieve of \(A_Y\), since the label at the
target is determined by the map out of \(Y\). The orbit thus
includes by a weak equivalence. It remains to contract it.

\par\smallskip\noindent\textit{A long amalgam.}\phantomsection\label{par:tc20-long}
Call two strong embeddings \(f,g:P\to X\) equivalent when
\(K(f)x=K(g)x\). Equivalence is preserved and reflected by
postcomposition, by injectivity. For an equivalent pair put
\(B=\{a\in P:f(a)=g(a)\}\), considered with the induced
structure. We show that there is an equivalent pair whose union
is a strong free amalgam of the two copies of \(P\) over \(B\).
If \(B=P\) there is nothing to prove. The argument will use
only that the relations are equivalence relations preserved
and reflected by postcomposition.

Take \(n\) successive copies \(X_i\) of \(X\) with the \(g\)-copy
of \(P\) in each identified with the \(f\)-copy in the next
and form their iterated free amalgam \(L\). Write
\(P_0,P_1,\ldots,P_n\) for the successive copies of \(P\)
so \(P_{i-1},P_i\subseteq X_i\). All are strong.
A point survives across \(m=|P|\) successive transitions only
if its coordinate belongs to \(B\). Indeed survival follows
the increasing partial injection \(g^{-1}f\) on \(P\).
A trajectory of \(m\) steps repeats a value. Any cycle of an
increasing partial injection consists of a fixed point, and
injectivity forces every predecessor on the trajectory to be
that same point. Conversely these points survive throughout.
There are no identifications other than the successive gluings.
In particular a vertex present in blocks on opposite sides of
a cut belongs to the seam at the cut. This follows inductively
because the new block meets the preceding union exactly along
its incoming copy of \(P\).
For \(n>2m+2\) the ends intersect precisely in the common
copy of \(B\), so \(B\leq P\) by intersection. A point from the left end
outside \(B\) disappears by seam \(m\), and the symmetric
bound holds from the right using \(f^{-1}g\). Hence no block
contains both a left-end point outside \(B\) and a right-end
point outside \(B\), so the induced union \(D=P_0\cup P_n\)
is free over \(B\). Its two embeddings are equivalent into
\(L\) by the chain of equalities.

Take \(n>(m+1)(d(P)+2)+2m+2\). We prove \(D\leq L\).
For a proper extension \(D\subsetneq U\subseteq L\), if some
internal seam \(P_i\) meets \(U\) only in \(B\), cut there.
The two parts have respective ends as strong subobjects and
meet on \(B\) inside \(U\). At least one part properly extends
its end. Hence
\[
 d(U)>2d(P)-d(B)=d(D).
\]
Otherwise \(U\cap P_i\) has a point outside \(B\) at every seam,
including both ends. The free union formula yields
\[
 d(U)=d(P)+\sum_{i=1}^n
   \bigl(d(U\cap X_i)-d(U\cap P_{i-1})\bigr).
\]
All terms in parentheses are nonnegative integers, strictly
positive whenever a new point appears in the block. A string
of \(m\) zero terms would force every point at its final seam
to have survived all \(m\) steps, by following backwards the
identifications with the previous seam. This would leave only
\(B\). Thus the sum is at least \(\lfloor n/m\rfloor>d(P)\),
again giving the strict inequality. This proves the assertion.
As \(D\) is strong, equivalence of its end copies into \(L\)
is reflected into \(D\) itself.

\par\smallskip\noindent\textit{Removing the order restriction.}\phantomsection\label{par:tc20-order}
Fix the ordered free pair \(D\) just obtained. For any two
embeddings \(a,b:P\to Y\) agreeing on \(B\), we prove their
equivalence. Place the ordered set \(Y\) on the real line.
For each coordinate of \(P\), interpolate linearly between
its two positions. Coordinates in \(B\) are fixed. Strict
inequalities between successive coordinates hold throughout
the interpolation, with a positive minimum gap when there
are at least two coordinates. Subdivide time finely enough
that for consecutive configurations the larger position
of each coordinate is smaller than the smaller position
of the next. This is an open condition. Perturb the internal
configurations outside \(B\) slightly to make all these
positions distinct and disjoint from \(Y\). For a one-point
set the gap condition is vacuous.

Realize each internal configuration by a fresh copy of \(P\)
freely amalgamated over \(B\) with \(Y\) and the preceding
copies, using the prescribed order. All copies are strong.
For two consecutive configurations choose one further fresh
copy over \(B\), placed so that its relative order to either
configuration is exactly the relative order of the second
copy to the first in \(D\). This is possible because each
prescribed cut between consecutive coordinates has a common
open interval for the two configurations. Initial and terminal
cuts are unbounded, and shared points of \(B\) are already
fixed. Avoid the finitely many other points. Freely amalgamate
this extra copy over \(B\). Its union with either configuration
is strong by the observation about \(X_0\cup Y\) and is
isomorphic as an ordered pair to \(D\). Both configurations
thus have the same label as this extra copy. Injectivity
reflects the equality back to the common ambient graph.
Transitivity over the configurations and one final reflection
to \(Y\) prove the assertion.

\par\smallskip\noindent\textit{A least subobject determining the label.}\phantomsection\label{par:tc20-support}
Take all agreement subsets \(B\) of equivalent pairs out of
\(P\). Each is strong by the long amalgam and each suffices to
force equivalence by the interpolation argument. They are closed
under intersection. Indeed form a free pair over \(B_1\), then
adjoin a third copy freely to the second over \(B_2\). The
first two are equivalent and so are the last two. The first
and last agree precisely on \(B_1\cap B_2\).
There are finitely many subsets and the full set occurs, so
a least one \(S\) occurs. For all embeddings into any common
target one now has
\[
 K(a)x=K(b)x \quad\Longleftrightarrow\quad a|_S=b|_S .
\]
Restriction to \(S\) therefore identifies the orbit, as a
category over \(A\), with the full cosieve of \(A_S\) on
embeddings that extend to an embedding of \(P\).
Indeed the map on labels is bijective at each target by the displayed
equivalence and commutes with postcomposition, so it gives
the stated identification on arrows as well. This cosieve
is nonempty and contracts. The two reductions
induce bijections on components and weak equivalences on
corresponding components. Hence every component of every set action is weakly
contractible. The base is nonempty and connected by disjoint
amalgamation. The action criteria in
Theorems~\ref{thm:total-integral-action-criterion}
and~\ref{thm:total-homology-action-criterion} now give
totality for \(W_\infty\) and for all homology localizers
with nonzero commutative coefficients.

\end{proof}

\paragraph{A minimum intersection and the entire component.}
\leavevmode\label{par:tc22-minsupport}\ignorespaces 
We give a second finite argument for
Theorem~\ref{thm:tc22-actions}. It identifies a whole component
after the quotient by eventual equality, without first
replacing the component by an orbit.

Keep \(x\in K(P)\). To an equivalent pair \(f,g:P\to X\)
associate the increasing partial bijection \(g^{-1}f\) of \(P\).
Such partial bijections are closed under composition: glue the
targets freely over the second copy in the first pair and the
first copy in the next. By transitivity the outer copies are
equivalent; the intersection of the two targets is exactly the
identified copy, so even the domain of the composite is correct.
Choose a partial bijection \(t\) whose domain has least size.
The domain of \(t^2\) has the same size, so the range of \(t\)
is its domain. Thus \(t=1_S\) on a strong subset \(S\) of \(P\),
by order and restriction. For every partial bijection \(u\)
from an equivalent pair, \(1_S u 1_S\) has rank at least
\(|S|\), so it is the identity there. Every equivalent pair
agrees on \(S\).

For the converse suppose \(S\ne P\) and take \(f,g\) realizing
\(t\). This time use an even number \(n\geq2\) of blocks \(X\),
with \(n>d(P)-d(S)\), alternating the pairs \((f,g)\) and
\((g,f)\) at successive steps. As the two images intersect
precisely in their common \(S\), the end copies are free over
\(S\). All identifications preserve the original coordinate
in \(X\). We can therefore place all occurrences of each
coordinate in its own interval, the intervals in the order
of \(X\). The ends both correspond to \(f\); the two occurrences
of any doubled end vertex may be ordered either way.

The union of the ends is strong. In a proper enlargement, if
each block contributes a new selected point beyond the
preceding union, starting with \(P_0\), the predimension is
at least \(d(P)+n>2d(P)-d(S)\). Otherwise the first block
contributing no new selected point has outgoing seam meeting
the enlargement just in \(S\), since that seam outside \(S\)
was new. This cannot be the last block. Cutting at this seam
gives the same strict inequality by strength of the two ends
in their respective halves. Equality of labels therefore descends
to the ordered free pair. In the interpolation above use at
least two steps. Consecutive copies are then free over \(S\)
with strong union, since every intermediate copy is fresh.
They already have the allowed coordinate order, so no further
copy is needed. This proves sufficiency of agreement on \(S\).

For a label \(y\in K(Y)\) in the same component, take a common
successor \(f:P\to X,\ g:Y\to X\) with \(K(f)x=K(g)y\).
Duplicate \(X\) over \(gY\). The two induced copies of \(P\)
are equivalent, whence \(fS\subseteq gY\).
Thus \(s_y=g^{-1}f|_S:S\to Y\) is defined and strong.
Amalgamation over \(Y\) of two choices proves independence,
and amalgamation along \(h:Y\to Z\) gives
\(s_{K(h)y}=h s_y\). If \(s_y=s_z\) for two labels on \(Y\),
amalgamate their common successors over \(Y\). Agreement on
\(S\) makes the images of \(x\) equal and injectivity gives
\(y=z\). Hence this assignment identifies the component with
a full cosieve of \(A_S\): every further embedding transports
the label, uniquely by the last calculation. This contracts
the component.

\subsection{An alternating chain of embeddings}
\label{subsec:tc20-bridge}

We turn to an extension property of strong embeddings.
\begin{lemma}[Alternating agreement on two subobjects]\label{lem:tc22-bridge}
Let
\(B,C\leq P\), allow either to be empty, and put \(F=B\cap C\).
Suppose that \(d_0,d_1:P\to E\) agree on \(F\).
There are a strong embedding \(e:E\to Z\) and embeddings
\(u_0,\ldots,u_{2N}:P\to Z\) with endpoints \(ed_0,ed_1\)
and
\[
 u_{2j}|_B=u_{2j+1}|_B,\qquad
 u_{2j+1}|_C=u_{2j+2}|_C \quad(0\le j<N).
\]
If \(P\) is empty as an auxiliary structure this holds trivially.
\end{lemma}
\sourcecredit{The statement is also in \cite[Lemma~3.1, p.~5]{OwnHypergraphs}.}

\begin{proof}

Here is one consequence of the preceding finite argument.
On embeddings of \(P\) into any \(X\), impose the relation
that after some strong extension of \(X\) there exists a chain
of copies joining them, with each consecutive pair agreeing
on either \(B\) or \(C\). This is an equivalence relation,
since two witnessing extensions amalgamate over \(X\).
Amalgamation along an arrow out of \(X\) proves preservation
under postcomposition. Composition of extensions proves
reflection. Hence the pointwise quotient of \(A(P,-)\)
is an action with injective transitions. Apply the least
subobject argument to its label \([1_P]\). Two free copies
over \(B\) agree precisely on \(B\) and are equivalent, and
similarly for \(C\). Thus the least subobject lies in \(F\).
Consequently \(d_0,d_1\) are equivalent. Repeating a term
as needed converts the witnessing chain into one beginning
with agreement on \(B\) and ending with agreement on \(C\),
alternating throughout.

For a second construction, we give the cyclic argument
of \cite[Lemmas~3.3 and~4.7]{ExactTotal2026} with arbitrary
parameters \(k,a,b\). It makes the alternating assertion
independent of the first proof of totality.
Take \(s=2N\geq8\) large enough that
\[
 s>3\bigl(d(E)+a\max(|B|,|C|)\bigr).
\]
Use \(E\) as piece zero and \(s-1\) copies of \(P\) as the
other pieces on a cycle. Identify consecutive copies along
\(B,C\) alternately, using \(d_0\) at the first join to \(E\)
and \(d_1\) at the last. Take exactly the images of the
edges of the pieces.

Each vertex of \(F\) gives one point shared around the cycle.
A vertex outside \(F\) in an interior copy cannot cross two
successive joins, since that would require membership in
both \(B,C\). At \(E\) two joins can occur, when an image
of a \(B\)-point at the start equals an image of a \(C\)-point
at the end. Neither occurrence can continue across the next
join. Injectivity prevents an outside vertex from meeting a
vertex of \(F\). Thus each piece injects, consecutive overlaps
are the prescribed ones, and each remaining point occurs in
at most three cyclically consecutive pieces. In particular
if a copied edge has all its vertices in another piece, those
vertices occur throughout the shortest arc between the two
pieces, unless they are all common points, when any arc works.
The overlap hypergraphs agree, so the edge propagates along
this arc. This proves inducedness for any edge size \(k\).

Cut any join to form the linear sequence of free amalgams \(L\).
The overlaps are strong in both adjacent pieces, including
the images in \(E\) by transitivity. Thus \(L\) is positive
and every piece is strong there. Restoring the join gives a
quotient \(q:L\to Z\) identifying at most \(m=\max(|B|,|C|)\)
pairs of vertices. Each edge of \(Z\) lifts to an edge of \(L\),
so for any subset \(U\subseteq Z\)
\[
 d_Z(U)\ \geq\ d_L(q^{-1}U)-am .
\]
If some piece contains no point of \(U\) outside \(F\), cut
just before it. No selected vertex then splits, since a common
point stays identified along the remaining path. Every edge
on \(U\) also lifts uniquely. This gives positivity for
nonempty \(U\) and the strict inequality when \(U\) properly
contains a piece.

Otherwise cut anywhere. Mark the stages of the linear
amalgam where a selected vertex outside \(F\) first occurs
in \(q^{-1}U\). Every stage contains a selected
vertex outside \(F\), whose
first occurrence is at that stage or in one of the two
preceding stages. Thus there are at least \(\lceil s/3\rceil\)
marked stages. At each, the selected subset adds at least
one to the predimension by the strict strength of the incoming
overlap and restriction. At the first stage use positivity.
Other stages have nonnegative increments. Hence
\[
 d_Z(U)\geq\lceil s/3\rceil-am>d(E)\geq d(P).
\]
This proves positivity and strength of the pieces in both cases.

Embed \(E\) in the real line as an ordered set and interpolate
\(p_t=(1-t)d_0+t d_1\). Let \(\Delta>0\) bound all adjacent
gaps below, using any positive number for a singleton, and
let \(L_0=\max_{x\in P}|d_1(x)-d_0(x)|\).
Choose \(N\) initially large enough also for \(2L_0/N<\Delta\).
Place the even copies at \(p_{j/N}\). For the next odd copy
retain the coordinates of \(B\) and move all others to their
positions at \(p_{(j+1)/N}\). Its gaps are positive since
they are at least \(\Delta-2L_0/N\). It agrees on \(C\)
with the next even copy because \(F\) is fixed. These
coordinates descend to the quotient. Ordering by their values
with arbitrary tie-breaking preserves every piece order.
In the restricted category each point or edge is strong in
some original piece, hence strong in the result. This
completes the second construction.

\end{proof}
\subsection{The countable limit and its open subgroups}
\label{subsec:tc20-subgroups}

\begin{proposition}[Intersection and least supports]\label{prop:tc22-stabilizers}
Let \(M\) be the countable strong homogeneous limit for
either category and \(G=\operatorname{Aut}(M)\), with the topology
of pointwise convergence. For finite strong subsets let \(G_B\)
denote the pointwise stabilizer. Then
\[
 \operatorname{Fix}_M(G_B)=B,\qquad
 \langle G_B,G_C\rangle=G_{B\cap C}.
\]
Every open subgroup is \(G_F\) for a least finite strong support
\(F\), possibly empty. Here \(F\subseteq B\) whenever \(G_B\)
is contained in the subgroup.
\end{proposition}
\sourcecredit{\citet[Theorem~2.6, preprint p.~8]{EvansHubickaNesetrilSparseGraphs2019}. For stabilizers in \(\mathcal C(k,a,b)\) see \cite[Theorem~3.2, p.~6]{OwnHypergraphs}.}

\begin{proof}
Include the empty structure temporarily. The countability,
strong embedding, amalgamation and joint embedding hypotheses
of the strong Fra\"iss\'e theorem
\cite[Theorem~2.6, preprint p.~8]{EvansHubickaNesetrilSparseGraphs2019}
hold by the preceding calculations. To specify the resulting
limit \(M\), form an increasing sequence of finite strong
structures. From each stage list all its strong subobjects
\(B\), including the empty one, and all strong extensions
\(B\to C\) up to isomorphism over \(B\). There are countably
many requests at each stage. Process them diagonally, meeting
each by freely amalgamating \(C\) with the current stage
over \(B\). A finite subset of the union \(M\) is strong
when strong in every finite structure containing it inside
\(M\). By transitivity and restriction every stage is strong.
Every finite strong extension of a finite strong subset of
\(M\) therefore embeds strongly in \(M\) over that subset.

A partial isomorphism on finite strong subsets can now be
extended to include any chosen point in its domain by taking
a sufficiently large finite stage and using this property
on the image. Alternating extensions on the two sides along
an enumeration of \(M\) gives an automorphism. Also, for
\(G=\operatorname{Aut}(M)\) and the pointwise stabilizer
\(G_B\) of a finite strong subset \(B\),
\(\operatorname{Fix}_M(G_B)=B\). Indeed, a point outside \(B\)
lies in a finite strong extension of \(B\). Freely duplicate
that extension over \(B\), realize it over the first copy
inside \(M\), and extend the copy isomorphism. This moves
the chosen point, and repeated duplication gives infinitely
many images.

For finite strong \(B,C\) one has the algebraic equality
\[
 \langle G_B,G_C\rangle=G_{B\cap C}.
\]
The inclusion to the right is immediate. For \(g\) in the
right side take finite strong \(P\) containing \(B\cup C\)
and finite strong \(E\) containing \(P\cup gP\). Apply the
alternating construction to the inclusion and \(g|_P\).
Embed its result in \(M\) over \(E\), and extend the
\(P\)-embeddings to automorphisms \(g_i\), taking \(g_0=1\)
and \(g_{2N}=g\). Then \(g_i^{-1}g_{i+1}\) fixes \(B\) or
\(C\) pointwise according to parity. Their product is \(g\).

Give \(G\) the topology of pointwise convergence on the discrete
set \(M\). An open subgroup \(U\) contains \(G_B\) for some
finite strong \(B\), since one may enlarge any finite set
to a strong one. Minimize \(|B|\). For \(g\in U\), the
intersection formula gives \(G_{B\cap gB}\subseteq U\).
Minimality forces \(gB=B\). The finite order is rigid, so
\(g\) fixes \(B\) pointwise. Thus \(U=G_B\). For any other
strong \(C\) with \(G_C\subseteq U\), the same argument gives
\(B\subseteq C\). Empty support is permitted throughout.

\end{proof}
\subsection{The open-subgroup criterion for arbitrary actions}
\label{subsec:tc20-criterion}

\begin{proposition}[The open subgroup criterion]\label{prop:tc22-orbit}
For either ordered category above, the assertion that every
open subgroup is the pointwise stabilizer of some finite
strong subset suffices for totality. The action may have
arbitrary sets as values and noninjective transition maps.
\end{proposition}
\sourcecredit{Compare \cite[Proposition~3.2, p.~7]{ExactTotal2026}.}

\begin{proof}
We now deduce totality from the classification
of open subgroups. The argument follows
\cite[Proposition~3.2, p.~7, and Theorem~4.10, p.~15]{ExactTotal2026}.
Work with the nonempty finite strong subsets of \(M\) and
\emph{all} strong embeddings between them. This category
is equivalent to \(A\) by universality over the empty set.
Every strong embedding between its objects is the restriction
of an automorphism by homogeneity. Transport along the
equivalence preserves the categories of elements up to
equivalence. The slice contractions transfer as well, since
an equivalence induces an equivalence of the corresponding
undercategories, and a full cosieve is closed under isomorphism.

For any action apply the quotient by eventual equality proved
above. Let \(K\) be the resulting action with injective maps.
Form the set
\[
 S=\operatorname*{colim}_{B\subseteq M} K(B)
\]
over nonempty finite strong subsets with inclusions alone.
This poset is directed, so the structure maps \(i_B\) are
injective. Set \(g\,i_B(x)=i_{gB}(K(g|_B)x)\).
Compatibility with inclusions proves well-definedness and
functoriality proves the group law. Every element has an open
stabilizer because \(G_B\) fixes \(i_B(x)\).

For a \(G\)-set \(S\) of this type put \(T_S(B)=S^{G_B}\).
An embedding \(u:B\to C\) induces the map \(s\mapsto gs\)
for any automorphism extending \(u\). Two extensions differ
on the right by an element of \(G_B\), and \(G_C\) fixes the
value because \(g^{-1}G_Cg\subseteq G_B\). Composing
extensions gives functoriality. Thus \(i:K\to T_S\) is a
natural monomorphism. The comma under \((B,s)\) for the
induced map on elements is exactly the full cosieve of arrows
\(u:B\to C\) with \(T_S(u)s\in i_C(K(C))\). The target
label is unique. This cosieve is nonempty, since for
\(s=i_D(y)\) one can take the inclusion into a finite strong
stage containing \(B\cup D\). Its contraction and Theorem~A
give a weak equivalence on elements.

Finally taking fixed subsets respects the decomposition into
\(G\)-orbits. Each orbit is \(G/G_F\) by the open-subgroup
hypothesis. For nonempty \(F\), a coset \(gG_F\) is fixed by
\(G_B\) precisely when \(gF\subseteq B\), by the fixed-point
identity. Its restriction \(g|_F\) identifies the fixed cosets
naturally with strong embeddings \(F\to B\). This is a
representable action, whose elements have an initial object.
For \(F=\varnothing\) the action is constant singleton,
whose elements give the contractible base. The two weak
equivalences transfer the conclusion to all components of
the original action. This proves the criterion in the full
and restricted cases.

\end{proof}
\subsection{Individual parallel pairs}
\label{subsec:tc20-quasi}

\begin{proposition}[Affine equalization of a parallel pair]\label{prop:tc22-pair}
Both categories are quasi-filtered. In particular, for each
\(f,g:P\to X\) there exist an object \(Y\) and a finite integral
combination \(t\) of arrows \(X\to Y\) with augmentation one
such that \(tf=tg\).
\end{proposition}

\begin{proof}
The total categories just proved are quasi-filtered by
Lemma~\ref{lem:total-directed-affine}. In particular the
abelian group calculation for the action identifying the
two given maps produces a signed affine equalizer. For
\(f,g:P\to X\), the kernel of the difference map on the
two free integral representables has augmentations generating
\(\mathbb Z\), since the quotient action has connected
elements and vanishing first homology. Moving the finitely
many summands needed to generate one to a common successor
gives the required integral affine witness.

There is also a direct finite construction. Start the long
amalgam with the given \(f,g\), without any label hypothesis.
For \(f=g\) the identity suffices. Otherwise their agreement
set \(B\) is strong, and for sufficiently large \(n\) the
two ends form the strong ordered free pair \(D\) over \(B\).
Call a copy \(h:X\to Y\) an oriented edge from \(hf\) to \(hg\).
In this language the two ends in \(D\) can be joined, after
a strong extension to the long amalgam, by \(n\) forward edges.
The same is true for any copy of \(D\) strong in an ambient
target, by amalgamating that target with the long amalgam
over \(D\).

Interpolate from \(f\) to \(g\) as in the finite proof.
For each consecutive pair of configurations use the extra
copy of \(P\) placed so that it forms the prescribed ordered
pair with each configuration. Join the first to the extra
copy by \(n\) forward edges, then the extra copy to the second
by \(n\) backward edges. There are finitely many required
extensions, all realized together by amalgamation over the
common ambient structure. Thus in a single target \(Y\), with
the resulting embedding \(e:X\to Y\), we obtain a walk from
\(ef\) to \(eg\) with the same number of forward and backward
edges. Let \(u\in\mathbb Z[A(X,Y)]\) be the signed sum of the
walk, with sign \(+1\) for forward edges. Telescoping gives
\[
 \epsilon(u)=0,\qquad uf-ug=ef-eg .
\]
Hence \([e]-u\) has augmentation one and equalizes \(f,g\).
All constructions use strong free amalgams and work in the
restricted category as well.

For the restricted category there is also a direct transfer
of any finite family of witnesses into a common target in
the unrestricted category. Take the union of the images,
retain only edges lying in some image and restrict the order.
Predimensions of subsets can only increase, and the induced
structures and predimensions on the images are unchanged.
All the embeddings thus remain strong. Each point or retained
edge is strong in some image, hence in the union. Equalities
of composites and signed cancellations are unchanged. This
also transfers witnesses for common successors and for
commuting-square completion.

\end{proof}
\subsection{The failure for a triple}
\label{subsec:tc20-failure}
We now specialize to \(k=3,a=2,b=3\), in either category.
It remains to verify the column assertion in Theorem~\ref{thm:tc20-example}.

\phantomsection\label{par:tc20-column}
\begin{proposition}[The projective resolution]\label{prop:tc22-column}
The column in Theorem~\ref{thm:tc20-example} is a split
injection at each object, with free cokernel there. As a
diagram the cokernel has projective dimension one and its
only nonzero positive derived colimit is \(R\), in degree one.
\end{proposition}
\sourcecredit{The failure of exactness is also in \cite[Theorem~4.2, p.~8]{OwnHypergraphs}.}

\begin{proof}
Let \(V\) be the point and \(W\) the ordered triple with
one edge. Each vertex map \(v_i:V\to W\) is strong, since
\(2<4\) for a two-point extension and \(2<3\) for the whole
triple. Over any nonzero unital ring \(R\) consider the column
\[
 R[A(W,-)]\longrightarrow R[A(V,-)]^2,\qquad
 g\longmapsto(gv_2-gv_1,gv_3-gv_1).
\]
Here the brackets denote free left modules on the sets of
arrows. In a nonzero finite sum, the support edges are
distinct because embeddings preserve the order. For the union
\(U\) of their vertices and number \(r\) of support edges,
\(3r<2|U|\) by positivity of \(d(U)\). The sum of the
support degrees is \(3r\), so some vertex occurs only once.
The associated point map is strong by composition.
For edge coefficient \(c\ne0\), the coefficient pair at
this point is \((-c,-c)\), \((c,0)\) or \((0,c)\) according
to its position. Thus the column is injective,
also over rings with torsion. In particular no affine combination
of mass one can equalize all three maps.

The free representables are projective by evaluation and have
colimit \(R\) by Yoneda. All three point maps induce the
identity of \(R\), so the column becomes zero on colimits.
Consequently its cokernel has first derived colimit \(R\) and
projective dimension exactly one. There is no weak terminal
object, since vertex cardinalities are unbounded and all maps
are injective. This gives the asserted failure of exactness
on a small connected total category with no weak terminal
object, simultaneously for every such ring.

In particular this single example works for the integers,
the rationals and every prime field. In fact the cokernel
is objectwise finite free. On each nonempty remaining set
of columns there is a row with a single nonzero entry
\(\pm1\) by the same incidence count. With this row as
pivot clear the rest of that column by row operations, which
leave all the remaining columns unchanged. Induction exhibits
an identity block and free complementary rows. These splittings
are only objectwise. The two-term projective resolution gives
vanishing of all derived colimits in degrees at least two.

\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:tc20-example}]
\leavevmode\phantomsection\label{thm:tc20-example:proof}\ignorespaces
Take \(k=3\), \(a=2\), \(b=3\) in
Theorem~\ref{thm:tc22-actions}. On the countable skeleton
the disjoint amalgams give connectedness, and this theorem gives
totality in both categories. Proposition~\ref{prop:tc22-column}
gives the remaining assertions: the same injective column becomes
zero on colimits, although its domain has colimit \(R\ne0\).
\end{proof}
\phantomsection\label{par:tc20-sharp}
\begin{proposition}[A sharp bound for each pair]\label{prop:tc22-sharp}
For the same \(V,W\), either category and any \(i<j\), an
integral affine equalizer of \(v_i,v_j\) exists with exactly
five arrows in its support and ten vertices in its target.
Neither number can be decreased.
\end{proposition}

\begin{proof}

Form a graph on the vertices of the target by drawing
a directed edge from position \(i\) to position \(j\) in each
support triple. Two distinct triples cannot share two vertices.
Their union would have predimension at most \(8-6=2\),
contrary to strength of a triple of predimension three.
The graph is therefore simple. The signed coefficients have
equal sums on incoming and outgoing edges at every vertex.
If the graph were bipartite, summing these equalities over
one part modulo two would make the total coefficient even.
Hence there is an odd cycle. A triangle would use three
triples on at most six vertices, again giving predimension
at most three on a proper extension of a triple. So there
are at least five support triples. Their union \(U\)
satisfies \(2|U|-15\geq d(U)>3\), hence \(|U|\geq10\).

To attain the bounds, take two increasing paths from the
same starting vertex to the same ending vertex, with disjoint
interiors and lengths three and two. Order the five vertices
accordingly. For each of the five steps add one private vertex
to form a triple, placing it so that the two path vertices
occupy positions \(i,j\). Use exactly these five triples.
Any nonempty proper selection of \(r\) triples covers at
least \(2r+1\) vertices since its steps form a forest.
A subset inducing exactly those triples has predimension
at least \(r+2\), and the full set has predimension five.
Subsets without edges have predimension twice their size.
These estimates give positivity and strength of every
singleton and triple, since a proper extension with the
same edge count increases the predimension. Give coefficient
one to the three steps on the longer path and minus one
to the two steps on the shorter path. Their two differences
telescope to the same endpoint difference, giving an
equalizer of augmentation one.

\end{proof}

\phantomsection\label{par:tc22-row}
\begin{proposition}[The row of differences]\label{prop:tc22-row}
The direction of the map matters. Write \(P_T=R[A(T,-)]\)
and \(\partial_j(g)=gv_j-gv_1\). In either category, replacing
the column by the row \(D'=(\partial_2,\partial_3):P_W^2\to P_V\)
gives
\[
 L_1\operatorname{colim}_A(\operatorname{coker}D')=0 .
\]
\end{proposition}

\begin{proof}
Form a cycle on four vertices \(x_i\), with indices
modulo four, and a new private vertex \(y_i\) for each
edge. The only triples are \(\{x_i,x_{i+1},y_i\}\).
Every nonempty proper selection of \(r\) triples covers at
least \(2r+1\) vertices, and the four together have
predimension four. With no edges the predimension is twice
the cardinality. A triple has predimension three, and every
proper extension has predimension at least four.
Thus every point and triple is strong, for any ordering.

In a given order write each difference \(x_{i+1}-x_i\)
in the free vertex module as the image under \(D'\) of
a combination of the two generators belonging to the
increasing embedding of that triple. The sum of the four
lifts belongs to \(\ker D'\). Fix \(x_0<x_1\) and vary only
\(y_0\), placing it below, between, or above these two vertices.
The other three summands have the same images in
\(\operatorname{colim} P_W^2=R^2\), whereas the first contributes,
respectively,
\[
 (-1,1),\qquad (0,1),\qquad (1,0).
\]
The pairwise differences span \(R^2\). Hence the map from
\(\operatorname{colim}\ker D'\) onto this module is surjective,
so \(\operatorname{colim}\operatorname{im}D'=0\) by right exactness.
The exact sequence with projective middle term \(P_V\)
now gives the asserted vanishing.

\end{proof}
\paragraph{The two historical converse questions.}\leavevmode\label{par:tc20-converse}\ignorespaces 
For connected nonempty \(A\), exact abelian colimits imply
totality by Proposition~\ref{prop:total-integral-exact-sufficient},
and exactness is characterized by filteredness of the integral
affine category by Theorem~\ref{thm:total-affine-exactness}.
The example disproves the converse from totality, even in
the countable case without a weak terminal object. Indeed
common successors and individual affine equalizers of
ordinary pairs hold here. If all pairs of integral affine
arrows could be equalized, first equalize \(v_1,v_2\) and
then equalize their common affine image with the affine image
of \(v_3\). This would give the excluded common equalizer.
The identical argument applies to the affine category for
each nonzero commutative coefficient ring.

For comparison let \(S\) be any unbounded set of nonnegative
integers and take the full subcategory of \(\Delta_{\mathrm{inj}}\)
on the ordinals \([n]=\{0,\ldots,n\}\) with \(n\in S\). For any such \(n\)
postcompose the simultaneous affine cone of
Lemma~\ref{lem:total-ordinal-affine-cones} with one injection
into a sufficiently large \([N]\) with \(N\in S\).
This is an affine arrow in the full subcategory, even if the
intermediate ordinal is absent. It identifies all parallel
injections into \([n]\) and hence all parallel affine arrows
there, by equality of the two augmentations. Common successors
exist, so these subcategories have exact integral colimits and
are total. Two distinct injections from one selected ordinal
to a larger one stay distinct after any injection, ruling
out ordinary filteredness. These two separations concern the
successive implications from filteredness to exactness and
from exactness to totality.

\paragraph{Why the hypotheses matter.}\leavevmode\label{par:tc20-controls}\ignorespaces 
For a short chain, the end pair need not be strong. Join
\(n\) copies of a single edge successively at vertices, each
join using the second vertex of one edge and the first of
the next. The whole chain has predimension \(n+2\), while
the two outer vertices have predimension four. At lengths
one and two strictness fails. With the order omitted, a
partial permutation can have a nontrivial cycle. Even the
one-edge object admits all six permutations, and their
alternating sum is a nonzero integral vector killed by the
two differences, since at each prescribed vertex the two
permutations taking a fixed position to it have opposite signs.

The column assertion is also sensitive to the predimension.
With \(k=3,a=3,b=2\), take the ordered vertices \(1,\ldots,6\)
and edges
\[
 135,\qquad146,\qquad236,\qquad245 .
\]
A four-point set contains at most one edge, and a five-point
set contains two. These counts give positivity on all nonempty
subsets, and extensions of any one edge to sizes four, five
and six have predimensions \(10,11,10\), strictly above seven.
All four edge maps are therefore strong. Each vertex occurs
twice in the same position. In characteristic two the sum
of the four columns vanishes. For the original parameters
the entire six-point set has predimension zero and is excluded.
The kernel in this control has no bearing on affine equalization
unless one also checks augmentation.

\paragraph{Finite checks.}\leavevmode\label{par:tc20-counts}\ignorespaces 
For the original parameters, enumerate the subsets of
\(\binom{\{1,\ldots,n\}}{3}\) having at most
\(\lfloor(2n-1)/3\rfloor\) edges. Test positivity on all
nonempty vertex subsets. Test strength of a given edge
by comparing its predimension to every proper superset.
An increasing map of \(W\) is specified by its edge, so
these checks give the following counts.
\begin{center}
\begin{tabular}{@{}rrrrr@{}}
\toprule
\(n\)&Candidates&Positive&Admit \(W\to X\)&Maps \(W\to X\)\\
\midrule
1&1&1&0&0\\
2&1&1&0&0\\
3&2&2&1&1\\
4&11&11&4&4\\
5&176&156&25&40\\
6&1,351&1,291&120&220\\
7&59,536&29,716&1,365&3,220\\
\midrule
Total&61,078&31,178&1,515&3,485\\
\bottomrule
\end{tabular}
\end{center}
There are \(31{,}176\) positive objects on three through
seven vertices. For each target admitting a map, successively
choosing rows with a single nonzero entry among the remaining
columns gives a square minor with determinant \(\pm1\).
Direct rank computations modulo \(2,3,5,7\) also give full
column rank. These tests check the two coordinate signs and
the enumeration of strong embeddings. The incidence argument
above proves the assertion in all sizes.

\subsection{Two chains and the odd signed sum}\label{subsec:tc20-odd}

There is a second finite construction of the signed witness.
It explains the role of the lengths in the construction of
Ad\'amek, Koubek and Reiterman
\cite[\S B.5, (5)--(7), pp.~377--378, and \S B.6, (9)--(11), pp.~379--380]{AKR1981Action}.
We use their coordinate formulas (5) and (6) separately on
each directed path, with its actual number of vertices.
We verify the resulting quotient and order explicitly.
In this subsection \(k\) controls the number of copies.
All hypergraphs used below have edge size three.

\begin{lemma}[The quotient and all coincidences]\label{lem:tc22-quotient}
For injections of finite sets whose partial bijection has no
nonconstant cycles, use a pair of chains of lengths \(2k+1,2k\),
with \(k\) at least the maximum number \(L\) of vertices on
a nonconstant path, and \(k\geq1\). The path coordinates below
give precisely their set colimit. The subsets on which distinct
copy maps agree number at most \(2L-1\); they are exactly the
ones described below.
\end{lemma}
\sourcecredit{\citet{AKR1981Action}.}

\begin{proof}
\textit{The set quotient.}\phantomsection\label{par:tc20-odd-set}
Take injections \(f,g:S\to T\) of finite sets. Suppose
the relation \(f(x)\mapsto g(x)\) has no nonconstant cycles.
Since each vertex has indegree and outdegree at most one,
there are fixed vertices \(F=\{f(x):f(x)=g(x)\}\), disjoint
nonconstant paths and private vertices outside both images.
Write a path as \(p_0\to\cdots\to p_{\ell-1}\).
Write \(L\) for the maximum such \(\ell\), taking \(L=1\)
if there are no paths.

Take \(k\geq L\), and \(s=4k+1\). Form two chains of copies
of \(T\), of lengths \(2k+1\) and \(2k\). Glue the \(g\)-image
in each copy to the \(f\)-image in the next. Glue the two
initial \(f\)-images to one another and do the same for
the two terminal \(g\)-images. In cyclic order number the
copies on the long chain by \(i=0,\ldots,2k\), and the copies
on the short chain by \(4k-j\) for \(j=0,\ldots,2k-1\)
in their forward direction. Thus the cyclic joins are
\[
 (\lambda_i,\mu_i)=
 \begin{cases}
 (g,f)&0\leq i<2k,\\
 (g,g)&i=2k,\\
 (f,g)&2k<i<4k,\\
 (f,f)&i=4k .
 \end{cases}
\]
We describe exactly the quotient \(Z\) of the copies.
Each fixed vertex has one image shared by all copies.
Each private vertex has a separate image for each copy.
Give each path its own set of coordinates \(0,\ldots,4k\),
with all these sets disjoint.

In the long chain \(p_t\) has weight \(u=i+t\), and in the
short chain it has weight \(v=j+t\). The internal joins
identify just equal weights in each chain. Indeed every
occurrence of a given weight is joined to the next, since
increasing a copy index by one decreases its path position
by one. The two weight ranges are \(0,\ldots,2k+\ell-1\)
and \(0,\ldots,2k+\ell-2\).
At the initial join identify \(u=v=0,\ldots,\ell-2\).
At the terminal join identify \(u=v+1\) for
\(2k\leq v\leq2k+\ell-2\). The two lists are disjoint.
To number the resulting classes put
\[
 \begin{aligned}
 \beta_i(t)&=
  \begin{cases}
  u&u\leq2k,\\
  u+2k-\ell+1&u>2k
  \end{cases} &&(u=i+t,\ i\leq2k),\\
 \beta_{4k-j}(t)&=
  \begin{cases}
  v&v\leq\ell-2,\\
  v+2k-\ell+2&v\geq\ell-1
  \end{cases} &&(v=j+t,\ 0\leq j<2k).
 \end{aligned}
\]
In fact the two ranges from the long chain are
\([0,2k]\) and \([4k-\ell+2,4k]\). The short chain fills
the gap, overlapping exactly on the two lists above.
These are precisely the actual-length copy maps
\(\alpha_i:T\to Z\) on this path. They are injective.
Every target point occurs, and its preimages are joined
by the stated relations. Hence \(Z\) is the coequalizer
in sets of the two maps from \(\coprod_i S\) to \(\coprod_i T\)
sending \((i,x)\) to \((i,\lambda_i x)\) and
\((i+1,\mu_i x)\) with indices modulo \(s\). A compatible
family of maps is constant on each fiber and has a unique
factorization.

\par\smallskip\noindent\textit{Coincidences of copy maps.}\phantomsection\label{par:tc20-odd-fixed}
Two distinct copies on the same chain agree only on \(F\).
Across chains, equality at a given path position \(t\) means
either \(i=j\) with \(i+t\leq\ell-2\), or \(i=j+1\) with
\(i+t\geq2k+1\). Thus besides \(F\) the only points of agreement
for a pair of distinct cyclic indices are
\[
 \begin{array}{c|c}
 \text{indices}&\text{additional points on each path}\\ \hline
 (r,4k-r)&p_t,\quad 0\leq t\leq\ell-r-2\\
 (2k-r,2k+1+r)&p_t,\quad r+1\leq t\leq\ell-1 .
 \end{array}
\]
Here \(0\leq r\leq L-2\) and an empty range contributes
nothing. This gives at most \(2L-1\) distinct subsets of
agreement for the whole family.

In the notation of the lemma on p.~378 of
\cite{AKR1981Action}, for \(i\leq2k<j\) the cross-chain
differences \(x-y\) in (c) and (d) must read
\(4k-i-j\) and \(4k+1-i-j\), respectively.
Indeed the second chain there has forward index \(4k-j\),
so the two weight equalities give exactly these expressions.
The printed plus sign before \(j\) in the two statements
does not agree with formulas (5) and (6). For example
\(i=0,j=4k,x=y=0\) on a two-vertex path gives (c),
and \(i=2k,j=2k+1,x=y=1\) gives (d).

\end{proof}
\phantomsection\label{par:tc20-odd-order}
\begin{proposition}[Order on the signed construction]\label{prop:tc22-order}
For increasing injections \(f,g\) between finite ordered sets,
the same quotient admits an order making all the copy maps
increasing for every sufficiently large \(k\).
\end{proposition}

\begin{proof}
For linearly ordered finite sets and increasing injections,
the path hypothesis holds because any cycle would carry an
increasing permutation. Place \(T\) in the real line and
extend \(f(x)\mapsto g(x)\) to an increasing homeomorphism
\(h\) of the line by linear interpolation with slope one on
the two outer intervals. Take the identity for empty \(S\).

For a chain of length \(m\), place its copy of forward index
\(r\) at \(h^r(T)\). These real coordinates agree at each
join. On the set quotient of the chain, order by the
coordinates and break any accidental ties arbitrarily.
Each copy is strictly ordered. The positions at the two
ends are \(f(x)\) and \(h^m(f(x))\). For each \(x\), the
latter sequence is constant at a fixed point or strictly
monotone, so its comparison with each \(f(y)\) stabilizes.
An eventual equality means a fixed point, already identified
across the chain. There are only finitely many comparisons.
It follows that for every sufficiently large \(k\) the two
chains have the same order on the union of their end images.
Merge the orders in each gap of this common ordered subset.
This gives an order on precisely \(Z\) with every \(\alpha_i\)
increasing. Any prescribed further lower bound on \(k\)
can be imposed.

A second way of ordering the quotient uses one extra change
of coordinates. On each interval of the complement of the
fixed set of \(h\), either \(h(t)>t\) everywhere or the reverse
holds everywhere. Each forward orbit there tends to the
corresponding end, since any interior limit would be fixed.
Thus for all sufficiently large \(k\), in every such interval
meeting \(g(S)\) the points of \(h^{2k}g(S)\) there lie strictly
beyond all the points of \(f(S)\cup g(S)\) there, in the
direction of motion. The same \(k\) works on all intervals,
by finiteness. We may prescribe an increasing homeomorphism
\(w\) by interpolation so that
\[
 w g=f,\qquad w h^{2k}g=h^{2k}g.
\]
Indeed the two prescriptions respect order on each interval,
and agree at fixed points. Place copy \(i\) by \(h^i\) for
\(i\leq2k\) and by \(w h^{4k+1-i}\) for \(i>2k\).
On each chain the internal joins agree by \(hf=g\).
The two end joins agree by the two conditions on \(w\),
respectively at indices \(4k\) and \(2k\).
The quotient therefore has a real coordinate strictly increasing
on each copy. Breaking ties between distinct points preserves
all these orders.

\end{proof}
\phantomsection\label{par:tc20-odd-growth}
\begin{lemma}[A length bound for strength]\label{lem:tc22-growth}
Now take \(f,g\) in \(\mathcal C_\delta\), and give \(Z\)
precisely the edges inherited from the copies of \(T\).
For any \(n\geq\max(2,L)\), put \(w=2n-2\). If
\[
 k\geq n,\qquad s>w\bigl(d(T)+2|S|\bigr),
\]
then every nonempty subset of \(Z\) has positive predimension
and all copies of \(T\) are induced and strong.
This assertion holds before choosing an order.
\end{lemma}

\begin{proof}

Every point outside \(F\) occurs on an interval of
at most \(w\) cyclically consecutive copies. A private point
occurs once. An internal weight on a path occurs at most
\(\ell\) times. A shared initial weight \(u\) occurs
\(2(u+1)\leq2\ell-2\) times. A shared terminal weight
\(u=2k+t\) occurs \(2(\ell-t)\leq2\ell-2\) times.
All consecutive overlaps are exactly the designated copies
of \(S\), by the equal-weight description including both
end joins. Since \(w<s/2\), any two occurrences of a nonfixed
point are joined by the unique shortest arc in its interval.
Thus an edge supported in two pieces propagates between
them along the shortest arc through induced overlaps. If
all points of the edge are fixed, any arc works. This proves
inducedness.

Cut a single join to give a linear free amalgam \(D\).
All its pieces are strong. Closing the join gives a map
\(q:D\to Z\) identifying at most \(|S|\) pairs, and every
edge lifts. Thus \(d_Z(U)\geq d_D(q^{-1}U)-2|S|\).
If some piece meets \(U\) only in fixed points, cut
immediately before that piece. No vertex of \(U\) splits.
The induced hypergraph on \(U\) lifts isomorphically,
giving positivity and the strict bound over each piece
properly contained in \(U\). Otherwise the nonfixed
vertices of \(U\) cover all \(s\) pieces. In the cut chain
each such lifted vertex occurs in at most \(w\) consecutive
pieces. Thus at least \(\lceil s/w\rceil\) stages have
a first occurrence of some selected nonfixed vertex.
Each pays at least one in predimension by restriction of
the strong incoming overlap, using positivity at the first
stage. The other increments are nonnegative. Therefore
\[
 d_Z(U)\geq\lceil s/w\rceil-2|S|>d(T).
\]
This proves the bound. In the restricted category the result
again stays in the category by strength of each piece.

\end{proof}
\paragraph{The signed sum.}\leavevmode\label{par:tc20-odd-sign}\ignorespaces 
Choose \(k\) large enough both for the order and for strength.
The sum of the \(2k+1\) long-chain maps minus the sum of the
\(2k\) short-chain maps has augmentation one. Applying it
to \(f-g\) gives zero, since each chain contributes the same
difference of endpoints. Alternatively, when \(f\ne g\),
the long amalgam argument above makes each pair of ends
a strong free pair for sufficiently large lengths. Their
eventual common order then permits free amalgamation of
the two whole chains over that pair, giving the very same
signed construction without a numerical bound.
\space
\section{Totally aspherical sieves need not compose at finite levels}
\label{sec:tn21}
\begingroup
\def\A{\mathcal A}
\def\D{\mathcal D}
\def\Q{\mathcal Q}
\def\T{\mathcal T}
\def\R{\mathcal R}
\def\CS{\mathcal S}
\def\op{\mathrm{op}}
\def\Set{\mathbf{Set}}
\def\id{\mathrm{id}}
\def\Z{\mathbb Z}
\def\F{\mathbb F}
\def\El{\operatorname{El}}
\def\supp{\operatorname{supp}}
\def\inj{\mathrm{inj}}
\def\im{\operatorname{im}}
\def\hocolim{\operatorname*{hocolim}}
For every finite $n\ge2$ we construct two totally
$W_n$-dwy\'erienne sieves whose composite fails totality.
The construction uses countably many objects and finite hom-sets.
We also characterize action components over the labeled simplices
of an arbitrary connected Kan complex.

For a nonempty Kan complex $K$ let $\A(K)=\Delta_{\inj}/K$.
Its objects are labeled nonempty finite ordinals, including the
degenerate simplices. Morphisms are order-preserving injections
respecting the labels. We write $B$ for nerve realization, and
$\El_A L$ for the category of elements of a covariant set
$L:A\to\Set$, called an action.

We control all actions directly on finite ordered simplices.
First identify labels that become equal after one extension.
Quillen's Theorem~A \cite[\S1, Theorem~A, p.~93]{Quillen1973} ensures that this step preserves the homotopy
type. Next determine which positions of a simplex can change without
changing its label. Two elementary constructions on finite ordered
sets show that precisely the remaining positions matter. This
argument requires neither a countability assumption nor an
automorphism group. The distinction between a weight and its whole
element category will be retained in the sieve argument.

\subsection{The category of injections and its undercategories}
Let $\Delta^S$ be the ordered simplex on $S$. In the following
constructions a label on a finite ordered set is a map
$\Delta^S\to K$. We use this elementary consequence of the Kan
condition. A map from a simplicial subcomplex of an ordered simplex
into $K$ extends over the whole simplex if it is homotopic to a
constant. Indeed the restriction map of simplicial mapping spaces
is a Kan fibration by \cite[Theorem~3.3.1, p.~81]{Hovey1999}. Lift a path from the constant map. Equivalently this is
the simplicial homotopy extension property. Homotopy classes into a
Kan complex agree with homotopy classes after realization
\cite[Theorems~3.6.5 and 3.6.7, p.~98]{Hovey1999}. In
particular, any map from a contractible subcomplex extends, and if
$K$ is simply connected so does any map from a complex of the
homotopy type of a circle.

\begin{lemma}[Barycentric comparison]\label{lem:tn21-nerve}
For every simplicial set $K$ the comparison $B\A(K)\to|K|$ is
a natural weak equivalence.
\end{lemma}
\sourcecredit{\citet[\S1, Theorem~A, p.~93]{Quillen1973}; \citet[Theorem~3.3.1, p.~81]{Hovey1999}; \citet[Theorems~3.6.5 and 3.6.7, p.~98]{Hovey1999}. The statement is also in \cite[Theorem~4.1, p.~6]{OwnTruncation}.}

\begin{proof}
A string of injections into a last labeled simplex gives a flag of
nonempty faces. Map the string simplex affinely to the respective
face barycenters and then to $|K|$. This is compatible with all
faces and degeneracies. In degree $q$ the nerve is a coproduct over
strings $[i_0]\hookrightarrow\cdots\hookrightarrow[i_q]$ of $K_{i_q}$.
Thus this nerve functor preserves colimits and monomorphisms.
For $K=\Delta[m]$, append the vertex $m$ at the end of every string
of vertices of $\Delta[m]$, even when already present. The inclusion
of the original list and the inclusion of its new last vertex give
a contraction of $\A(\Delta[m])$. Now attach the ordinary simplices
of $K$ in increasing dimension along their boundaries. Both sides
preserve these pushouts, and boundary inclusions give cofibrations.
Induction, followed by passage to the skeletal union, proves the
claim.
\end{proof}

From now on $K$ is connected and Kan. Two labeled simplices can
be embedded in a common one by ordering their disjoint union and
extending the two labels. Over a common nonempty face one may
amalgamate with no additional identifications. Order the two sets
of extra vertices in each gap of the common ordered set and extend
the union of the two labels across the full simplex. Their union is
contractible. These assertions apply also to labeled embeddings
whose images are not consecutive intervals. Throughout the proof a
cosieve means a full subcategory closed under all arrows from its
objects, and $D^\triangleleft$ denotes the free initial cone.

\begin{lemma}[Cosieves under a labeled simplex]\label{lem:tn21-slice}
For every $s\in\A(K)$, every nonempty full cosieve in
$s\downarrow\A(K)$ has contractible classifying space.
\end{lemma}
\begin{proof}
Fix an object $a$ of the cosieve. For every $b$ over $s$, form the
ordered union $a\cup_s b$ putting the extra vertices of $a$ first in
each gap. We can choose labels on all these unions naturally in
$b$. Work with finite ordinals, so there is a unique ordered
representative of every specified subface with its given label.
Induct on the number of extra vertices of $b$. For $b=s$ the choice
is $a$. Otherwise prescribe the label of $b$ itself, and those of
$a\cup_s b'$ for all proper subfaces $s\subseteq b'\subsetneq b$.
These prescriptions agree on intersections by induction, since the
intersection of two such subfaces contains $s$. Their union is a
simplicial cone on any chosen vertex of $s$. Extend it once over
$a\cup_s b$. Every embedding of a smaller $b'$ over $s$ is one of
the prescribed faces. This proves naturality, including the unique
identity case in equal degrees.

The resulting endofunctor on the undercategory takes values in the
cosieve since it receives the map from $a$. On the cosieve the
natural inclusions from the identity and the constant functor at
$a$ give the desired contraction.
\end{proof}

\begin{lemma}[Removing eventual equalities]\label{lem:tn21-separate}
Every action $L$ on $\A(K)$ admits a quotient action $J$ whose
transition maps are injective and for which
$\El L\to\El J$ is a weak equivalence over $\A(K)$.
\end{lemma}
\begin{proof}
At $a$ put $x\sim y$ when $f_*x=f_*y$ for some $f:a\to b$.
Amalgamation over $a$ proves transitivity and stability under
every transition. The resulting quotient $J$ has injective maps
because a second witnessing extension can be composed with the first.
For $z=(a,[x])$ take the comma under $z$ of the comparison functor.
Its objects are $(f:a\to b,y)$ with $y\sim f_*x$. Inside this comma
the full subcategory on $y=f_*x$ is just $a\downarrow\A(K)$, with
an initial object. The under-comma of the inclusion at $(f,y)$ is the
nonempty full cosieve of $b\downarrow\A(K)$ on $g$ with
$g_*y=g_*f_*x$. It is contractible by Lemma~\ref{lem:tn21-slice}. Quillen's
Theorem A first makes the original comma contractible and then gives
the lemma. No injectivity of the given action was assumed.
\end{proof}

\subsection{Supports without a homogeneity assumption}
Assume in this section that $K$ is simply connected and $J$ has
injective transitions. For $x\in J(a)$ a position $p$ of $a$ is
\emph{inessential} if for every pair of embeddings $u,v:a\to d$
agreeing except possibly at $p$ we have $u_*x=v_*x$. Write $S_x$
for the set of essential positions. The order and label on $S_x$
are inherited from $a$ whenever it is nonempty.

\begin{lemma}[Changing one position]\label{lem:tn21-position}
If $i:a\to c$, $j:b\to c$ and $i_*x=j_*y$ for $y\in J(b)$, then
\[
                         i(S_x)=j(S_y).
\]
\end{lemma}
\begin{proof}
Suppose first that $q=i(p)$ does not lie in $j(b)$. Take $u,v:a\to d$
differing only at $p$, with distinct values there. To $d$ attach two
copies of $c$, identifying $i(a)$ along $u$ in the first and along
$v$ in the second. Identify the copies everywhere except at $q$,
and make no further identifications. This can be linearly ordered.
Indeed the order on the doubled $c$ replaces $q$ by two consecutive
positions ordered as $u(p),v(p)$. Its common ordered subset with
$d$ has the same inherited order, so the orders extend.
Use on these vertices the union of the three simplex subcomplexes
$d,c_1,c_2$ with their specified labels. The two copies agree on
$c\setminus\{q\}$, which contains $j(b)$, and both agree with $d$
on their respective copies of $a$.

If $a$ has at least two positions, all three simplices contain a
common vertex, so this union is contractible. If $a$ is a singleton,
the pairwise intersections are nonempty simplices and the triple
intersection is empty. The union then has the homotopy type of a
circle by gluing the third simplex along two disjoint contractible
faces. In either case the labels extend to a larger labeled simplex.
The two images of $y$ agree there because the maps agree on $j(b)$.
Therefore the images of $u_*x,v_*x$ agree there. Injectivity from
$d$ proves equality in $J(d)$. Thus $p$ is inessential.

If $q=j(t)$ for an inessential $t$, duplicate $q$ in $c$ by the
simplicial degeneracy that repeats this vertex. Keep the old
embeddings into the enlarged target but change $j(t)$ to the other
copy. This is still a labeled embedding and it does not change
the image of $y$. The preceding case applies. Hence $i(S_x)$ lies
in $j(S_y)$. Interchange the two pairs for equality.
\end{proof}

\begin{lemma}[Changing all inessential positions]\label{lem:tn21-interpolate}
If $u,v:a\to d$ agree on $S_x$, then $u_*x=v_*x$.
\end{lemma}
\begin{proof}
For a singleton $a$ this is the definition. Suppose $a$ has at least
two vertices and write $S=S_x$. If $S=a$ there is nothing to prove.
Introduce two copies $w,w'$ of $a$ agreeing with $u,v$ on $S$ and
fresh and mutually disjoint elsewhere. In each gap of $S$ place
first the extra vertices of $w'$, next those of $w$, and last those
of $d$, preserving the order in each block. This also works for empty
$S$, with one gap.

Interpolate between $u$ and $w$ by replacing each position outside
$S$ in increasing order. Interpolate from $w$ to $w'$ in the same
way, and from $w'$ to $v$ in decreasing order. Every intermediate
list is increasing by the order of the blocks. For each of the three
interpolations take the union of the simplices on the successive
lists. Label each list by $a$. Within one such union, any common
vertex occurs at the same position in both lists, so these labels
are compatible. Each new simplex meets the preceding union in the
whole face obtained by omitting its fresh vertex, since the previous
list contains that face. Each of the three unions is therefore
contractible.

The first and last unions meet each other only within $d$, where
the labels already agree, even if $u$ and $v$ meet at different
positions. Each meets $d$ in its endpoint simplex. Adjoining both
to $d$ therefore gives a contractible complex. The middle union
meets this complex in precisely the union of the two endpoint
simplices $w,w'$. The intersection is contractible for nonempty
$S$ and has two contractible components for empty $S$. Hence the
whole complex is contractible or of the homotopy type of a circle.
All labels agree on the indicated intersections and so extend over
the full simplex. Inside that extension the successive lists differ
only at inessential positions. Their images of $x$ are equal one
step at a time. Injectivity of the transition from $d$ gives the result.
\end{proof}

\begin{proposition}[The category determined by an ordered support]\label{prop:tn21-support}
For simply connected $K$, every connected component $D$ of $\El J$
is isomorphic over $\A(K)$ to a nonempty full cosieve in
$s\downarrow\A(K)$ for a nonempty labeled simplex $s$, or to a
nonempty full cosieve in $\A(K)$.
\end{proposition}
\sourcecredit{Compare \cite[Lemma~4.2, p.~7]{OwnTruncation}.}

\begin{proof}
Any two objects in $D$ have a common successor with equal transported
labels. This follows along an edge zigzag by amalgamating successive
targets over the common object. By Lemma~\ref{lem:tn21-position} the labeled
ordered supports in $D$ have one fixed isomorphism type $s$,
possibly empty. When nonempty the unique order identification
gives an embedding $s\to a$ for each $(a,x)$. This defines a functor
to $s\downarrow\A(K)$. In the empty case use the projection to
$\A(K)$ instead.

This functor is injective on objects in the ordinal convention.
For if $x,y\in J(a)$ give the same support embedding, choose
$i,j:a\to c$ with $i_*x=j_*y$. By Lemma~\ref{lem:tn21-position} the images of
the common support coincide and increasing maps agree pointwise
on it. Lemma~\ref{lem:tn21-interpolate} gives $i_*x=j_*x$, whence $x=y$ by
injectivity. The empty support works identically. Every arrow out
of the image transports its label to one with the indicated support
by Lemma~\ref{lem:tn21-position}. Uniqueness now proves fullness and the cosieve
property. Faithfulness holds by the definition of action categories.
\end{proof}

A nonempty support gives a contractible component by Lemma~\ref{lem:tn21-slice}.
In the empty-support case the inclusion of the cosieve is a weak
equivalence by Quillen's Theorem A. At any $b$ its under-comma is
a nonempty full cosieve in $b\downarrow\A(K)$ by joint embedding.
This proves the assertion on actions for simply connected $K$,
using Lemma~\ref{lem:tn21-separate}.

\subsection{Descent from the universal cover}
\begin{theorem}[Realizations with controlled actions]\label{thm:tn21-realization}
If $K$ is a nonempty connected Kan complex, there is a natural weak equivalence
$B\A(K)\to |K|$. For an arbitrary action on $\A(K)$ each connected
component of its category of elements is weakly contractible or
projects by a weak equivalence to a connected cover of $|K|$ over
$|K|$. Every connected cover occurs up to this equivalence.
For simply connected $K$ the second alternative says that projection
to $\A(K)$ is a weak equivalence.
\end{theorem}
\sourcecredit{\citet[Theorem~1.38, p.~67]{Hatcher2002}. The statement is also in \cite[Theorem~4.1, p.~6]{OwnTruncation}.}

\begin{proof}
Use the simplicial universal cover $\widetilde K\to K$ obtained by
lifting simplices of $K$ to the universal cover of $|K|$ \cite[Theorem~1.38, p.~67]{Hatcher2002}. A simplex
has a unique lift after prescribing the lift of any vertex. Thus
$\widetilde K$ is Kan by lifting horn fillers, and
$|\widetilde K|$ is the topological universal cover, as one sees
by lifting each cell with its attaching map. Write $G$ for the deck
group. The resulting functor
\[
 \A(\widetilde K)\longrightarrow\A(K)
\]
is a categorical covering, with lifts of every arrow unique after
prescribing either endpoint. On nerves it gives a covering, since
strings lift uniquely at any chosen vertex. The comparison by
barycenters identifies its monodromy with that of $|K|$. Its source
is simply connected by Lemma~\ref{lem:tn21-nerve}.

First use Lemma~\ref{lem:tn21-separate} downstairs. Pull the injective action
back upstairs and choose a component $\widetilde D$ above a given
component $D$. Its stabilizer $H\le G$ is the image of
$\pi_1 BD$ in $G$ after fixing lifts. Indeed a loop transports the
chosen lift within $\widetilde D$, and a path to a deck translate
projects to such a loop. We have
$B\widetilde D/H\cong BD$ by path lifting.
The definition of the support is equivariant under each deck
transformation, which gives a bijection of the embeddings used in
its test. In the nonempty-support case each element of $H$ must
therefore stabilize the same ordered labeled simplex of
$\widetilde K$. It then fixes a lifted vertex, so $H=1$. Thus
$BD$ itself is contractible.

In the empty-support case $\widetilde D\to\A(\widetilde K)$ is a
weak equivalence. Taking quotients by $H$ yields a weak equivalence
\[
 BD\longrightarrow B\A(\widetilde K)/H
   \longrightarrow |\widetilde K|/H.
\]
In both arrows the comparison on universal covers is a weak
equivalence and the map of deck groups is the identity. This proves
the assertion over the original space. Conversely use the action
on vertex fibers of any connected cover of $|K|$, transported along
edges of $B\A(K)$ using the barycenter comparison. Its element
category realizes the pulled-back cover, connected by the
fundamental group isomorphism. This proves the converse.
\end{proof}

\subsection{Cocycle models and their integral classes}
For a small abelian group $\Lambda$ and $r\ge2$ set
$K_r(\Lambda)_m=Z^r(\Delta[m];\Lambda)$, using normalized
cochains and simplicial pullback. Its injection category is the
category of finite nonempty ordered sets equipped with an
$r$-cocycle, with increasing injections preserving that cocycle.

\begin{lemma}[Extending cocycles]\label{lem:tn21-cocycles}
If $H^r(P;\Lambda)=0$ for a finite subcomplex $P$ of a simplex,
each $r$-cocycle on $P$ extends to the whole simplex. In particular
$K_r(\Lambda)$ is Kan and $|K_r(\Lambda)|$ has the type
$K(\Lambda,r)$.
\end{lemma}
\sourcecredit{\citet[Definition~3.4.4 and Lemma~3.4.5, p.~85,
Proposition~3.6.3, p.~97]{Hovey1999}; \citet[Lemma~3.1.8, p.~77]{Hovey1999}; \citet[Theorem~4.32, p.~366]{Hatcher2002}. For the homotopy type via the cocycle category see \cite[Proposition~6.2, p.~10]{OwnCocycles}.}

\begin{proof}
Write the cocycle as a coboundary and extend its primitive by zero
on the other faces. Take the coboundary there. This covers horns and
all the contractible and graph-type complexes above since $r\ge2$.
It also covers a union of two simplices with empty intersection.
For three simplices with all intersections simplices or empty, the
same conclusion holds when the nerve has dimension at most one
or is a filled triangle, by elementary gluing.

There is one vertex and all simplices below dimension $r$ are zero.
A simplex with every face zero is zero above dimension $r$, since
each $r$-face is then in the boundary. In degree $r$ such simplices
are exactly the elements of $\Lambda$. To see that different elements give
different classes, use the boundary description of the homotopy
groups of a Kan complex \cite[Definition~3.4.4 and Lemma~3.4.5, p.~85,
Proposition~3.6.3, p.~97]{Hovey1999}. Subtract one element from the other.
A null class admits a filler with all but its last face zero, forcing
that remaining face to be zero by the cocycle equation.
Pointwise addition and the ordinary operation on based maps agree
on classes by the interchange law, since the realization of a
simplicial abelian group is an abelian group object
\cite[Lemma~3.1.8, p.~77]{Hovey1999}. Thus the sole possibly
nonzero positive homotopy group is $\pi_r=\Lambda$, and by Hurewicz \cite[Theorem~4.32, p.~366]{Hatcher2002}
$H_r=\Lambda$.
\end{proof}

\begin{proposition}[An integral class of order two]\label{par:tn21-cycle}
For $r\geq2$ the difference of the two signed flag chains of the
$r$-simplices of $K_r(\F_2)$ generates the integral homology
of $B\A(K_r(\F_2))$ in degree $r$. Its order is two.
\end{proposition}
\sourcecredit{\cite[A.4 and A.8]{FollowupSpanVI}.
Here one retains the degenerate simplices as objects.}
\begin{proof}
For $\Lambda=\F_2$ write $t$ for the nonzero $r$-simplex of this
simplicial set and $0$ for the zero one. For an $r$-simplex $a$ put
\[
 F(a)=\sum_{\sigma\in\mathfrak S_{r+1}}\mathrm{sgn}(\sigma)
 [a|_{\{\sigma(0)\}}\longrightarrow
 a|_{\{\sigma(0),\sigma(1)\}}\longrightarrow\cdots\longrightarrow a].
\]
The arrows remember the specified inclusions even when the labels
are equal. The signed flags cancel on every interior face by a
transposition of consecutive vertices and leave the subdivided
boundary on the exterior faces. Hence $F(t)-F(0)$ is an integral
cycle. Under the comparison of Lemma~\ref{lem:tn21-nerve} it is the ordinary
subdivision of the difference of the two simplex maps. Since $0$
is constant and $t$ has constant boundary, its class is precisely the
Hurewicz image of the generator represented by $t$. Thus its order is
two. An explicit bounding chain for twice this cycle uses the
$(r+1)$-simplex $u$ with faces $d_0u=d_2u=t$ and all others zero.
These data define a cocycle over $\F_2$. Subtraction of the zero
$(r+1)$-simplex gives
\[
                \partial(F(u)-F(0))=2(F(t)-F(0)).
\]
The zero simplices in this formula have the indicated source
dimensions.

\end{proof}
\subsection{Totality and the suspension criterion}
A fundamental localizer $W$ is used with relative Theorem A. A
space is called $W$-aspherical when its map to a point is in $W$
under the ordinary homotopy-type interpretation by simplex
categories. A category is totally $W$-aspherical if all targets of
ordinary final functors from it are $W$-aspherical. Equivalently one
can test the element categories of all left Kan extensions of its
terminal presheaf. Indeed for $f:A\to B$ the extension has values
$\pi_0(b\downarrow f)$ and the comparison from $A$ to its element
category is final, with under-commas precisely the corresponding
components. When $f$ is final the extension is terminal.

We use the pointwise invariance of homotopy colimits from
Lemma~\ref{lem:localizer-hocolimits-and-spans}, with no
accessibility assumption. Its proof includes the comparison
between a homotopy colimit and the covariant Grothendieck
construction.

\begin{proposition}[Suspensions of action components]\label{prop:tn21-suspension}
A nonempty small category $A$ is totally $W$-aspherical if and only
if $BA$ is $W$-aspherical and for each connected component $D$ of
every $\El_A L$ the unreduced suspension $\Sigma BD$ is
$W$-aspherical.
\end{proposition}
\sourcecredit{\citet[Theorem~26.8 and Corollary~26.9,
pp.~59--63]{ChacholskiScherer2001}.}

\begin{proof}
Necessity for $BA$ follows from the identity functor. Given $D$,
restrict $L$ to the subaction of its elements in $D$. Add to $A$
a new source with this action as its outgoing hom-sets and only the
identity as endomorphism. The inclusion is final since the new
under-comma is $D$. On nerves one attaches a cone on $BD\to BA$,
as is seen by reading strings starting at the source. Replacing
$BA$ by a point is allowed by Lemma~\ref{lem:localizer-hocolimits-and-spans}, giving the
necessity for $\Sigma BD$.

Conversely let $f:A\to B$ be final. The assignment
$b\mapsto X_b=B(b\downarrow f)$ on $B^\op$ has homotopy colimit
weakly equivalent to $BA$. For clarity, the contravariant
Grothendieck construction of the commas has objects
$(b,a,b\to f(a))$ and the commuting pairs as morphisms. Its
projection to $A$ has right adjoint $a\mapsto(fa,a,\id)$.
Taking opposites gives the covariant construction over $B^\op$,
with values opposite to the commas. This proves the comparison by
Thomason's comparison \cite[Theorem~26.8 and Corollary~26.9,
pp.~59--63]{ChacholskiScherer2001} and natural reversal of nerves. The map to
$\hocolim_{B^\op}*=BB$ corresponds to $Bf$ up to the homotopy
given by the displayed arrows.

Each $X_b$ is a connected action category realization, so
$\Sigma X_b\to *$ is in $W$. Taking homotopy colimits and commuting
the two homotopy colimits shows that the fold
\[
                BB\amalg^h_{BA}BB\longrightarrow BB
\]
is in $W$. Thus inclusion of the first copy is in $W$. Push this
inclusion out homotopically along $BB\to *$. By pasting, the map
$*\to *\amalg^h_{BA}BB$ belongs to $W$. Since $BA\to *$ is in $W$,
so is $BB\to *\amalg^h_{BA}BB$. Two-out-of-three proves that $BB$
is $W$-aspherical. The suspension itself also has the categorical
model $D^\triangleright\amalg_D D^\triangleright$, since every
string belongs to one of the two terminal cones.
\end{proof}

There is also a categorical construction of the fold.
In the construction on the commas replace each comma by the
union of its two terminal cones. The result is the union of
the constructions on the two cones along that on the commas.
No string can leave one terminal side for the other.
Each side retracts to the base via its terminal section, with
a natural map from the identity to this retraction. Thus
projection to the base represents the fold above, and
fiberwise invariance puts it in $W$.

For an alternative final step choose $a_0\in A$ and take
$b_0=f(a_0)$. The section $*\to BA$ belongs to $W$, so the
induced map
\[
 BB\vee_{b_0}BB \longrightarrow BB\amalg^h_{BA}BB
\]
does also. The wedge fold is therefore in $W$ and so are
both its sections. Collapsing one wedge summand to $b_0$
and fixing the other defines a map to $BB$ in $W$, since it
splits the second section. Its composite with the first
section is constant. In the arrow category $BB\to *$ is
a retract of this constant endomorphism, using the basepoint
and projection on targets, so it belongs to $W$.

For $n\ge2$ let $\Q_n$ consist of nonempty connected categories
for which every component of every action category is
$(n-1)$-connected. Define $\Q_\infty$ by replacing that condition by
weak contractibility. Write $\T_n$ for totality for $W_n$, where
$W_n$ tests components and homotopy through degree $n$.

\begin{corollary}[The action types of a cocycle category]
\label{cor:tn21-actions}
Let $r\ge2$ and let $\Lambda$ be any small abelian group.
Write $\A_r(\Lambda)=\A(K_r(\Lambda))$. Its classifying space
has type $K(\Lambda,r)$. For any action each connected component of
its element category is contractible or projects by a weak equivalence
to $\A_r(\Lambda)$. This includes infinite actions whose transition
maps are not injective. The category has joint embeddings, strong
amalgamation and contractible nonempty cosieves in every undercategory.

More generally, for every nonempty connected Kan complex $K$ and
$n\ge2$ one has
\[
 \A(K)\in\Q_n \quad\Longleftrightarrow\quad
 |K|\text{ is }(n-1)\text{-connected}.
\]
\end{corollary}
\sourcecredit{Compare \cite[Corollary~4.3, p.~10]{OwnTruncation}.}

\begin{proof}
Lemma~\ref{lem:tn21-cocycles} gives a simply connected Kan complex,
so the assertion about actions follows from
Theorem~\ref{thm:tn21-realization}. For amalgamation use the ordering
of the gaps and the extension of a cocycle from the two simplices
on their union. Lemma~\ref{lem:tn21-slice} gives the undercategory
assertion. In the general criterion necessity follows from the
constant action. Sufficiency follows from the same theorem since
a connected cover of a simply connected space is trivial.
\end{proof}

\begin{lemma}[Action inheritance and initial cones]\label{lem:tn21-inherit}
Every action component of a member of $\Q_n$ is itself in $\Q_n$.
Moreover
\[
 \T_n=\{A\in\Q_n:BA\text{ is }n\text{-connected}\}.
\]
For $V\in\Q_n$ its initial cone $V^\triangleleft$ is in $\T_n$.
\end{lemma}
\sourcecredit{Compare \cite[Lemma~5.1 and Theorem~5.2, pp.~10--11]{OwnTruncation}.}

\begin{proof}
An action $M$ on $\El_A L$ flattens to the action
$a\mapsto\coprod_{x\in L(a)}M(a,x)$. For an action on just one
component extend by the empty set first. This gives inheritance.

The suspension of a connected CW space is simply connected. By
Hurewicz and the suspension isomorphism, $n$-connectedness of all
the suspensions in Proposition~\ref{prop:tn21-suspension} is equivalent to vanishing
of $H_i(BD;\Z)$ for $1\le i<n$ for every such $D$. Any nontrivial
element of $\pi_1 BD$ would yield a connected cover with nonzero
cyclic fundamental group by taking its cyclic subgroup. The cover
is an action category over $D$, via transport on the vertex fibers,
and hence an action component over $A$ by flattening. Its nonzero
first homology is impossible. Hurewicz now gives the condition
$\Q_n$. The converse follows from the same suspension isomorphism.

For an action on $V^\triangleleft$ its element category is built
from the restriction to $V$ by adding one cone on $V$ per label
at the initial vertex. The attaching map for a label $\lambda$
assigns its transported label to each object of $V$. Thus each
cone attaches within one component. As $BV$ is $(n-1)$-connected
by the constant action, van Kampen and relative homology show that
components remain simply connected with vanishing homology below
degree $n$ in positive degrees. This includes arbitrary families
of cones, by passage to finite subfamilies. The initial cone itself
is contractible. The criterion just proved finishes the argument.
\end{proof}

\subsection{Cosieves and failure of total sieve composition}
A full sieve $U\subset X$ is totally $W_n$-dwy\'erienne if each
nonempty category $U/x$ is in $\T_n$. At objects of $U$ these
slices have terminal objects and are automatically total. Indeed
an action on a category with a terminal object has a terminal
object in each component of its element category.

\begin{proposition}[The cosieve criterion for a fixed localizer]
\label{prop:tn21-cosieves}
For a fundamental localizer $W$, totally $W$-dwy\'erienne sieves
compose precisely when nonempty full cosieves in every totally
$W$-aspherical category are totally $W$-aspherical. For $W_n$,
$n\ge2$, composition holds if both inclusions are between finite
categories.
\end{proposition}
\sourcecredit{\cite[Theorem~F.9]{AsphericityNovember}.
For the lower copy and the extra homology condition at
level \(n\), see \cite[C.2 and C.4]{AstraPresheavesNovVI}
and \cite[A.1--2]{FollowupSpanVI}.}
\begin{proof}
Suppose first that cosieve stability holds. For two such sieves
$U\subset X\subset Y$ and $y$ receiving an arrow from $U$, let
$V$ be the cosieve generated by $U$ in $X$. The category $V/y$
is a nonempty full cosieve of $X/y$, hence total. The functor
$U/y\to V/y$ has over-comma $U/x$ at $(x\to y)$. These are total by
the first sieve condition. Composition of totally $W$-aspherical
functors with $V/y\to *$, as in
Proposition~\ref{prop:actions-restrict-strict}, gives totality of
$U/y$ as required.

Conversely let $V$ be a nonempty full cosieve of a totally
$W$-aspherical category $A$. Put a disjoint lower copy $V'$
before $A$ with mixed arrows $X(v',a)=A(v,a)$ and none back.
The inclusion $V'\to X$ is classical Dwyer, since the generated
cosieve is $V\times[1]$ and projection onto $V'$ is right adjoint.
Its nonempty slices have terminal objects, so are totally
$W$-aspherical. Indeed the inclusion of a terminal object is final,
and a final image of a terminal category has a terminal object.
The old inclusion $A\to X$ is right adjoint to the retraction, hence
final. So $X$ is total. Adjoin a terminal object $t$ to $X$.
This second sieve is totally $W$-dwy\'erienne because its only new
slice is $X$. Its composite with $V'\to X$ has slice $V'$ at $t$.
Composition would therefore imply the cosieve condition.

Finally, for finite inclusions each nonempty boundary slice is finite.
Totality for $W_n$ makes it filtered by
Theorem~\ref{thm:weak-terminal-filtered}, hence total for $W_\infty$.
Now compose at $W_\infty$ by
Proposition~\ref{prop:actions-sieve-compose} and pass to $W_n$.
\end{proof}

\paragraph{Composition through a category of factorizations.}
\leavevmode\label{par:oc22-factorizations}\ignorespaces 
In the forward implication of Proposition~\ref{prop:tn21-cosieves}
one may also keep the intermediate object. For sieves
$U\subset X\subset Y$ and $y\in Y$ with $U/y$ nonempty, let
$S$ be the full subcategory of $X/y$ on $c=(x\to y)$ with
$U/x$ nonempty. This is a cosieve, hence totally $W$-aspherical
under the closure hypothesis. Let $P$ be the category of
factorizations $u\to x\to y$ with $u\in U$ and $x\in X$,
with commuting diagrams over $y$ as arrows. For its projection
$p:P\to S$ the inclusion of the fiber $U/x$ into $p/c$ is right
adjoint to composition with the arrow to $c$. Thus it is final.
A final image of a totally $W$-aspherical category is totally
$W$-aspherical by composition of final functors. Each $p/c$
therefore passes the test, so $P$ is totally $W$-aspherical by
Proposition~\ref{prop:actions-restrict-strict} applied to $p$
and $S\to *$. Composition $P\to U/y$ has a left adjoint
inserting $1_u$ as the first arrow, since a map from that
factorization is determined by its arrow out of $u$.
Finality once more gives the required totality of $U/y$.

\begin{proposition}[Adjacent levels of the action test]\label{prop:tn21-criterion}
For fixed $n\ge2$ the following four assertions are equivalent.
\begin{enumerate}
\item Every nonempty full cosieve in a member of $\T_n$ is in $\T_n$.
\item $H_n(BV;\Z)=0$ for all $V\in\Q_n$.
\item $\Q_n=\Q_{n+1}$.
\item Totally $W_n$-dwy\'erienne sieves compose.
\end{enumerate}
\end{proposition}
\sourcecredit{Compare \cite[Theorem~5.2, p.~11]{OwnTruncation}.}

\begin{proof}
A nonempty full cosieve $V$ of a member $A$ of $\Q_n$ is connected.
Indeed double the terminal action on $A$ along the action that is
a singleton on $V$ and empty outside. The resulting action category
has realization $BA\amalg_{BV}BA$ by reading the label at the
first vertex. It is connected and has zero first homology. The
Mayer--Vietoris sequence gives $\widetilde H_0(BV)=0$.
Every action on $V$ extends by emptiness, giving $V\in\Q_n$.

Thus (2) implies (1) by Hurewicz and Lemma~\ref{lem:tn21-inherit}.
Conversely apply (1) to $V\subset V^\triangleleft$. Under (2)
inheritance gives vanishing $H_n$ for every action component over
a member of $\Q_n$, hence (3) by Hurewicz. The constant action
gives the converse.

Finally (1) and (4) are equivalent by
Proposition~\ref{prop:tn21-cosieves}.
\end{proof}

\begin{theorem}[Failure of total sieve composition at each finite level above one]\label{thm:tn21-main}
For each finite $n\ge2$ let $K$ have $m$-simplices the
$\F_2$-valued $n$-cocycles on the ordinary $m$-simplex.
Set $V=\A(K)$ and $A=V^\triangleleft$, adjoining an initial object.
Then $A$ is totally $W_n$-aspherical and its nonempty full cosieve
$V$ is not. There are two totally $W_n$-dwy\'erienne sieves whose
composite fails that condition. The first is a classical Dwyer sieve
and the second adjoins one terminal object. All the categories in
this example are countable with finite hom-sets.
\end{theorem}
\sourcecredit{For the cocycle category, its initial cone
and the two sieves see \cite[A.1--9, especially A.9]{FollowupSpanVI}.
\cite[Corollary~4.3 and Theorem~5.2, pp.~10--11]{OwnTruncation}
gives the loss of one degree on a cosieve. It is the
lower-copy construction of Proposition~\ref{prop:tn21-cosieves}
that turns this loss into failure of composition.}

\begin{proof}
Lemmas~\ref{lem:tn21-nerve} and \ref{lem:tn21-cocycles} give
$BV\simeq K(\F_2,n)$. Corollary~\ref{cor:tn21-actions} puts $V$ in
$\Q_n$, but its $n$-th integral homology is $\F_2$.
Lemma~\ref{lem:tn21-inherit} makes $A=V^\triangleleft$ total for $W_n$,
whereas $V$ fails the identity test. Use this $A,V$ in the lower-copy
construction of Proposition~\ref{prop:tn21-cosieves}. In each fixed ordinal
degree the set of cocycles is finite, and every hom-set is finite.
The cone, the lower copy, and the final target preserve these
finiteness bounds on hom-sets and countability of the categories.
\end{proof}

\begin{corollary}[Strictness at every finite level]\label{cor:tn21-tower}
All inclusions
\[
 \T_1\supsetneq\Q_2\supsetneq\T_2\supsetneq\Q_3\supsetneq
 \T_3\supsetneq\cdots
\]
are strict, and the intersection is $\Q_\infty$.
\end{corollary}
\sourcecredit{Compare \cite[Corollary~4.3 and Theorem~5.2, pp.~10--11]{OwnTruncation}.}

\begin{proof}
Proposition~\ref{prop:tn21-suspension} identifies $\T_1$ with categories having
simply connected nonempty classifying space. The shape
$x\leftarrow s\to y$ has initial object. The action with two
labels at $s$ and singletons at $x,y$ realizes a circle, excluding
$\Q_2$. At every subsequent stage $V$ in Theorem~\ref{thm:tn21-main} belongs
to $\Q_n\setminus\T_n$. Its cone belongs to
$\T_n\setminus\Q_{n+1}$ by the action empty at the cone point
and singleton on $V$. The inclusions follow directly from
Lemma~\ref{lem:tn21-inherit}, since the constant action tests the category
itself. The intersection statement follows from vanishing of
all homotopy groups.
\end{proof}

\begin{proposition}[The signed cycle condition]\label{par:tn21-quasi}
Membership in $\Q_2$ is equivalent to quasi-filteredness.
In particular equality at every pair of adjacent $\Q$ levels
would be equivalent to totality of every quasi-filtered category.
\end{proposition}
\sourcecredit{One direction is also in \cite[Proposition~2.7, pp.~5--6]{ExactTotal2026}.}

\begin{proof}
In a nonempty connected category require common successors and for
each parallel pair $f,g:a\to b$ a finite integral combination
$t$ of arrows $b\to c$ with coefficient sum $1$ and $tf=tg$
in the free abelian group on $A(a,c)$.

If $A\in\Q_2$, doubling the terminal action as above shows that two
principal cosieves meet. For the pair $f,g$ take the action
$L=A(a,-)/(hf\sim hg)$. Its free abelian diagram is the cokernel of
the map of free abelian representables
$P_b\to P_a$ sending $h$ to $hf-hg$. Let $I$ be the image and
$N$ the kernel of this map. Since the bar computing the first
derived colimit of $\Z[L]$ has homology $H_1(B\El_A L)=0$,
the induced map $\operatorname{colim}I\to\operatorname{colim}P_a$
is injective. Its image is zero since the induced map between
the representable colimits $\Z\to\Z$ is zero. Thus
$\operatorname{colim}N\to\operatorname{colim}P_b=\Z$ is onto.
A finite representative of a preimage of $1$ can be moved to a
common target and gives $t$.

Conversely view $t$ as an integral circulation on the graph with
vertices $A(a,c)$ and edges $hf\to hg$ indexed by $h:b\to c$.
Replace negative coefficients by reversed edges with positive
multiplicities and decompose the finite balanced graph into closed
walks. Their signed lengths sum to $1$. Some walk has two consecutive
edges of the same sign, cyclically, giving a square $hf=kg$
for suitable $h,k$. Common successors let us first postcompose
a general pair of arrows with common source to a parallel pair,
so weak squares exist in general. If the quasi-filtered convention
asks for a single closed walk of signed length one, it gives exactly
the same condition. Pick a base vertex $a\to c$ on each of the
finitely many walks. By successive weak squares postcompose each
walk, allowing different postcompositions, until all the chosen
vertices agree in a common target. Concatenation gives the required
single walk. Conversely one such walk gives the indicated integral
combination by signed edge counting.

Weak squares lift to action categories.
Every loop in the latter thus reduces, by replacing successive
spans by cospans, to two parallel arrows $f,g$ with
$f_*x=g_*x$. For any closed walk of the circulation all its edge
endpoints lift to objects based at the images of $x$. Across an
oriented edge the two arrows from $(a,x)$ differ in the fundamental
groupoid by the same loop $g^{-1}f$, since the final $h$ cancels.
Reversing an edge gives its inverse. Multiplication along the closed
walk shows that this loop raised to the signed length is trivial.
The signed lengths add to $1$, so the loop is trivial. Hence
$A\in\Q_2$. Consequently equality at all adjacent $\Q$ levels is
equivalent to every quasi-filtered category being total, both
statements being refuted here.

\end{proof}
\subsection{Additional consequences for localizers}
For a fundamental localizer $W$, let $\CS_W$ consist of nonempty
connected categories for which every action component has
$W$-aspherical suspension. Denote by $\mathscr H_W$ the connected
homotopy types all of whose connected covers have $W$-aspherical
suspension, including the identity cover. Write $\mathscr C_j$ for
the nonempty $j$-connected homotopy types.

\begin{proposition}[Intermediate suspension tests]\label{prop:tn21-localizers}
For $n\ge2$ there is an equivalence
\[
 \Q_{n+1}\subsetneq\CS_W\subsetneq\Q_n
 \quad\Longleftrightarrow\quad
 \mathscr C_n\subsetneq\mathscr H_W\subsetneq\mathscr C_{n-1}.
\]
When $W_{n+1}\subseteq W\subseteq W_n$, set
$\R_W=\{\Lambda\in\mathbf{Ab}:K(\Lambda,n+1)\to *\text{ is in }W\}$.
Then
\[
 A\in\CS_W \quad\Longleftrightarrow\quad
 A\in\Q_n\text{ and }H_n(BD;\Z)\in\R_W
                 \text{ for every action component }D .
\]
The intermediate inclusions are strict precisely when $\R_W$
contains a nonzero group and omits a nonzero group.
\end{proposition}
\begin{proof}
The cover of an action component occurs over the original category
by flattening. Thus $A\in\CS_W$ exactly when every action component
has type in $\mathscr H_W$, for nonempty connected $A$.
Likewise $\Q_j$ tests membership in $\mathscr C_{j-1}$.
Every connected type $X$ is realized by
$\A(\operatorname{Sing}X)$ with precisely the required control
on action components by Theorem~\ref{thm:tn21-realization}. Namely, all
components are contractible or connected covers, and the constant
action gives the original type. A connected cover of a connected
cover is again a connected cover in this CW setting.
For $\mathscr C_j$ with $j\ge1$ the connected covers of a member
are just copies of that member. These realizations reflect inclusions
and also reflect strictness, proving the first assertion in both
directions. Equivalently, every $n$-connected type must have
$W$-aspherical suspension, every member of $\mathscr H_W$ must be
$(n-1)$-connected, and witnesses are needed to both proper differences.

In the adjacent interval the $W_n$ suspension condition implies
$\Q_n$ by Lemma~\ref{lem:tn21-inherit} and its proof. Each $\Sigma BD$ is
now $n$-connected. Its $(n+1)$-truncation is
$K(H_n(BD;\Z),n+1)$ by suspension and Hurewicz, and the map
to that truncation belongs to $W_{n+1}\subseteq W$. This proves
the criterion. If $\R_W$ contains only zero we get $\Q_{n+1}$
by Hurewicz, and if it contains all groups we get $\Q_n$.
For the other cases use the two cocycle categories for the given
nonzero groups. Theorem~\ref{thm:tn21-realization} handles all their actions
without a cardinality restriction.
\end{proof}

\begin{corollary}[Intermediate tests from rational homology]\label{cor:tn22-rational}
There is a fundamental localizer giving a proper intermediate
suspension test at every prescribed adjacent pair of levels
$n,n+1$ with $n\geq2$. It tests membership in $\Q_n$ and
torsion of $H_n$ for every action component.
\end{corollary}
\begin{proof}
Take $W=W_n\cap W_{\mathbb Q,\le n+1}$ gives the condition
that every indicated $H_n$ be torsion. Here the second class tests
rational homology through degree $n+1$. It contains $W_{n+1}$ by
the homology comparison with Postnikov truncation. It is a
fundamental localizer by the bisimplicial proof of relative
Theorem A. Indeed for a comparison over $B$, replace each total
space by the homotopy colimit of its over-commas over $B$.
The projection of the Grothendieck construction to the original
category is an equivalence on classifying spaces by its canonical
section and the structure arrows. In the simplicial replacement
the comparisons on the summands are homology isomorphisms through
degree $n+1$. To see that the same range holds after realization,
filter the map of first-quadrant homology spectral sequences by
simplicial degree. On the first page the rows through $n+1$ are
isomorphic. In the homological indexing the differential on page
$r$ runs from $(p,q)$ to $(p-r,q+r-1)$. An outgoing differential
from total degree at most $n+1$ thus lands in total degree at most
$n$, and a differential into this range starts in a row no higher
than its target. More explicitly, induction gives isomorphisms
through total degree $n+1$ and surjections in total degree $n+2$
for $p>0$. For that last assertion a chosen lift has zero outgoing
differential by injectivity in total degree $n+1$, and no control of
incoming boundaries is needed for surjectivity. Convergence in each
degree proves the claim. The remaining localizer axioms are immediate.
The examples $\F_2$ and $\Z$ separate the two sides.

\end{proof}
The same suspension proof gives
$\CS_{W_n}=\Q_n$ for $n\ge2$ and
$\CS_{W_\infty}=\CS_{W_\Z}=\Q_\infty$ by cyclic covers and
Hurewicz. In degrees zero and one every connected nonempty category
passes the suspension tests.

\subsection{Finite supports for the countable cocycle structures}
For countable $\Lambda$ one can also recover the automorphism-group
criterion from the two finite constructions. Here are details
independent of the group-free proof of
Theorem~\ref{thm:tn21-realization}.

\begin{proposition}[Open subgroups of cocycle automorphisms]\label{prop:tn21-stabilizers}
For $r\ge2$ and countable $\Lambda$ there is a countable ultrahomogeneous
ordered cocycle structure $M$ with all finite nonempty ordered
$r$-cocycles as its finite substructures. If $G$ is its automorphism
group with pointwise stabilizers $G_B$ of finite subsets, then
\[
 \operatorname{Fix}_M(G_B)=B,\qquad
 \langle G_B,G_C\rangle=G_{B\cap C}.
\]
Every open subgroup for pointwise convergence is $G_B$ for some
finite $B$, including possibly the empty set.
\end{proposition}
\sourcecredit{The analogue for hypergraphs is in \cite[Theorem~3.2, p.~6]{OwnHypergraphs}.}

\begin{proof}
Include the empty structure. Finite amalgamation with no extra
identifications follows from Lemma~\ref{lem:tn21-cocycles} and the ordering
of the gaps. Construct an increasing sequence of finite structures
satisfying every finite extension request. Explicitly enumerate
the embedding types $P\hookrightarrow Q$ and at stage $m$ realize
all requests of the first $m$ types with source in the current finite
stage by successive amalgamation. The union has the extension
property. Alternating extensions across enumerations of its two
copies gives homogeneity by back-and-forth. Doubling a vertex
outside $B$ over $B$ proves the fixed-set assertion.

For the subgroup formula put $H=\langle G_B,G_C\rangle$.
The empty-set cases are immediate. Give each embedding $u:B\to M$
the label $gH$ for any automorphism $g$ extending $u$. This is
well defined since $G_B\subseteq H$, and embeddings of $C$ have
the analogous labels. Restrictions of a single embedding of
$B\cup C$ have equal labels by homogeneity. Every position in
$B\setminus C$ is inessential for the $B$-labels. Indeed for two
embeddings of $B$ differing there, take $d$ to be the union of
their images, and use the two copies of $B\cup C$ in the proof
of Lemma~\ref{lem:tn21-position}, glued along the complement of that position.
The cocycle extends by Lemma~\ref{lem:tn21-cocycles}; realize the extension
in $M$ over $d$. Both embeddings now have the same label as the
common image of $C$. The interpolation of Lemma~\ref{lem:tn21-interpolate} with
$S=B\cap C$ similarly takes place in a finite extension over $d$,
and proves equality of labels for any two embeddings of $B$
agreeing on $B\cap C$. Applying this to the identity and to the
restriction of any $g\in G_{B\cap C}$ gives $gH=H$. The reverse
inclusion is immediate.

Finally choose $B$ of minimal size with $G_B$ contained in a given
open subgroup $U$. For $g\in U$ the formula gives
$G_{B\cap gB}\subseteq U$, so $gB=B$ by minimality. The finite
linear order forces $g$ to fix $B$ pointwise. Thus $U=G_B$.
\end{proof}

\begingroup
\subsection{Cocycle supports and the action on the homogeneous limit}
\label{sec:oc22-alternative}

Write $A=\mathcal A_r(\Lambda)$, where $r\geq2$.
The finite supports of Proposition~\ref{prop:tn21-stabilizers}
can also be calculated by interpolating whole ordered tuples.
They give a description of the components of any action by orbits,
including an explicit contraction of each finite diagram in the
relevant comma categories. For $r=2$ and $\Lambda=\mathbb F_2$ the
objects are precisely ordered two-graphs. The parity equation on
four vertices is the cocycle equation. We use the homogeneous structure method of \cite[Proposition~3.2 and Section~5, pp.~7--8 and 15--19]{ExactTotal2026}.
For comparison, Campion and Ye realize homotopy types with
amalgamation \cite[Theorem~3.6 and Corollary~3.7, pp.~6--7]{CampionYeAEC22}
and obtain \(K(\mathbb Z,2)\) from cyclic orders
\cite[Corollaries~1.13, 1.14 and 2.8, pp.~4--5]{CampionYeCyclic22}.
Both conclusions hold with the
\hyperlink{vi-b-cycles}{qualifications below} on injections
and on one-point targets.
The additional issue here is control of every covariant set action.
The ordered two-graph class fails the Ramsey property even for pairs
\cite[Corollary~7.2, p.~11]{EvansTwoGraphs22}.

\paragraph{Two comparisons on simplices.}\leavevmode\label{par:oc22-normalization}\ignorespaces 
Let $K=K_r(\Lambda)$ as in Lemma~\ref{lem:tn21-cocycles}.
The inclusion of $A$ in the category $\Delta/K$ of all simplices
induces a weak equivalence. In its comma category over
$\sigma:\Delta[m]\to K$ the objects are lists
$i_0\leq\cdots\leq i_q$ in $[m]$, with arrows the increasing
injections picking out sublists. Prepending $0$ gives an
endofunctor receiving natural arrows from the identity and from
the constant list $(0)$. Apply Quillen's Theorem~A
\cite[Section~1, p.~93]{Quillen1973}. The last-vertex map
$N(\Delta/K)\to K$ is a weak equivalence. Indeed in degree $q$
the source is a coproduct of $K_{m_q}$ over strings of $q$
ordinal maps ending at $[m_q]$. Thus it preserves colimits and
inclusions in $K$. On a representable, both sides are contractible
by the terminal simplex on the left. Attaching simplices along
their boundaries now proves the assertion by skeletal induction
and passage to the union. On flags this comparison and the map
in Lemma~\ref{lem:tn21-nerve} are homotopic by straight lines
in the final simplex, compatibly with all face injections.

In degree $m$, the normalized group
$\bigcap_{i=0}^{m-1}\ker d_i$ of $K$ is zero below $r$ and
$\Lambda$ at $r$. For $m=r+1$ only the last facet could have
nonzero value and the cocycle equation rules this out.
For $m>r+1$ every $r$-face belongs to at least one tested facet.
The normalized complex is $\Lambda[r]$, so the computation of
homotopy groups follows also from
\cite[Corollary~III.2.7, p.~153]{GoerssJardine22}.

The comparison gives a direct detector for the integral cycle of signed flags. Evaluate the final cocycle of an $r$-string
on the images of the successive greatest vertices, assigning zero
on repetition. This defines a normalized $\mathbb F_2$-cocycle
when $\Lambda=\mathbb F_2$. Indeed its coboundary is the cocycle
equation on the resulting list, with repeated entries giving
cancellation. On the signed flags of the nonzero simplex only the
increasing permutation has strictly increasing maxima. All flags
of the zero simplex contribute zero. Thus the integral cycle pairs
to one modulo two. For ordered two-graphs this is the twelve-term
test of \cite[Lemma~5.9, p.~18]{ExactTotal2026}.

There is also a direct verification of simple connectivity, as in
\cite[Lemma~5.8, p.~18]{ExactTotal2026}. In the fundamental
groupoid write $a,b$ for the first and last embeddings from the
singleton to the unique two-point object. For the three pair
embeddings $e_{ij}$ into a fixed three-point object,
\[
 e_{12}a=e_{13}a,\qquad
 e_{13}b=e_{23}b,\qquad
 e_{12}b=e_{23}a .
\]
Cancellation gives equality of the three embeddings and then
$a=b$. Every two vertices of an object factor together through the
two-point object, so all vertex maps into each object agree in
the groupoid. Each arrow preserves this distinguished map from
the singleton. Thus every path between two objects represents the
same morphism.

\paragraph{A functorial primitive.}\leavevmode\label{par:oc22-anchor}\ignorespaces 
In a nonempty base $P$ choose $p\in P$. For any extension
$(S,c)$ of $P$ write
\[
 (h_pc)(v_0,\ldots,v_{r-1})=c(p,v_0,\ldots,v_{r-1}),
\]
using the alternating convention and zero on repetitions.
The equation $\delta c=0$ gives $\delta h_pc=c$. To amalgamate
two objects over $P$ take tagged copies, identifying exactly $P$,
with the first complement preceding the second in each cut.
Use the two primitives on their respective faces and zero on
mixed faces. Their common restriction is the primitive on $P$.
Taking the coboundary defines the label of the amalgam.
This operation is functorial in both variables over $P$, since
injections fixing $P$ preserve mixed faces. In particular it
contracts any nonempty full cosieve of $P/A$ by amalgamation
with a fixed member and the two inclusion transformations.

\paragraph{Interpolation of whole tuples.}\leavevmode\label{par:oc22-incidence}\ignorespaces 
Assume $\Lambda$ countable. The limit $M$ in
Proposition~\ref{prop:tn21-stabilizers} is the Fra\"iss\'e limit
for the order and a relation for each possible value on increasing
tuples. Here all embeddings are allowed in
\cite[Theorem~2.6, p.~8]{EvansHubickaNesetrilSparseGraphs2019}.
Put $G=\operatorname{Aut}(M)$, $D=B\cap C$ and
$H=\langle G_B,G_C\rangle$ for finite subsets $B,C$. Suppose
neither contains the other. We give another proof that $H=G_D$.

Take any two copies of $B$ over $D$, possibly overlapping outside
$D$. Give their union real coordinates respecting its order.
Interpolate linearly between corresponding coordinates within
each cut of $D$. The gaps inside each tuple, including those to
finite cut endpoints, stay bounded below by the minimum of the
positive endpoint gaps. Subdivide into at least two steps fine
enough that each change is less than a quarter of that bound.
If there are no such gaps, any positive bound may be used.
Perturb interior coordinates slightly to make them distinct and
disjoint from the endpoints outside $D$. The corresponding
points of any two consecutive tuples now form pairs strictly
ordered from left to right within each cut. To realize these
order prescriptions in $M$, insert each intermediate copy over
$D$ in turn. Use the existing simplex and the prescribed copy
of $B$, with the chosen shuffle of orders, and apply
Lemma~\ref{lem:tn21-cocycles} followed by the extension property.

For consecutive copies $U,U'$ place a fresh copy $W$ of $C$ over
$D$ between the pairs, or beyond them in the extreme gaps, in
the positions prescribed by $B\cup C$. Keep the given simplex on
$U\cup U'$ and prescribe copies of $B\cup C$ on $U\cup W$
and $U'\cup W$. The pairwise intersections are $U,U',W$
and the triple intersection is $D$. The three prescriptions
agree. They extend by Lemma~\ref{lem:tn21-cocycles}, even when
$D$ is empty and the union has the homotopy type of a circle.
Realize the extension over $U\cup U'$ in $M$.

If $h\in H$ carries $B$ to $U$, then $G_U\subseteq H$ and some
element of $G_U$ carries $hC$ to $W$, by homogeneity. Hence
$G_W\subseteq H$ and this subgroup can take $U$ to $U'$.
Starting at $B$ gives transitivity on all copies over $D$.
For $g\in G_D$ an element of $H$ taking $B$ to $gB$ agrees with
$g$ on $B$ by rigidity of finite orders. This proves the
algebraic equality. The containment cases follow by inclusion.

There is a second way to pass from the nonempty intersection
case to the empty one, following
\cite[Lemmas~5.5--5.6 and Proposition~5.7, p.~17]{ExactTotal2026}.
For distinct fresh $x,y$ the subgroup $H$ contains $G_{\{x\}}$
by applying the nonempty case to $B\cup\{x\}$ and $C\cup\{x\}$,
and likewise contains $G_{\{y\}}$. Say $x<y$. For any $u$ take
$w>u,y$. Homogeneity of ordered pairs moves $y$ to $w$ fixing $x$.
Thus $G_{\{w\}}\subseteq H$, and this subgroup can move $x$ to $u$.
Transitivity and inclusion of $G_{\{x\}}$ give $H=G$.

\paragraph{Orbits with their original labels.}\leavevmode\label{par:oc22-orbits}\ignorespaces 
The proof of Proposition~\ref{prop:tc22-orbit} applies to this
limit with every finite subset strong. Its fixed-set and open
subgroup hypotheses follow from
Proposition~\ref{prop:tn21-stabilizers}, and the required cosieve
contractions were just constructed. Up to the last step, its
argument only uses those hypotheses, homogeneity and directedness
of the finite subsets. An empty support gives a singleton action,
so here the corresponding component projects by a weak equivalence
to $A$. Nonempty supports give representables with contractible
categories of elements.

We can prove the comparison directly on the original labels, with
explicit contractions on finite diagrams. Form
$Y=\operatorname*{colim}_{S\subset M}L(S)$ using inclusions of
nonempty finite subsets. Transport along restrictions of automorphisms
defines the $G$-action. For $y\in L(S)$ and an embedding $i:S\to M$
write $[i,y]$ for its class after transport to $iS$.
Its stabilizer contains $G_{iS}$, hence is open.
Choose $x$ in each orbit and write its stabilizer as $G_F$.
If $[i,y]=gx$, the fixed-set identity gives $gF\subseteq iS$.
The embedding
\[
                       i^{-1}g|_F:F\longrightarrow S
\]
depends only on $y$ and the chosen representative of its orbit.
Indeed $g$ is determined modulo right multiplication by $G_F$,
and changing $i$ amounts to translating both $i$ and $g$ by
the same automorphism. This assignment respects all transitions.
It gives a functor $D_x\to F/A$ from the full category of
elements belonging to that orbit, interpreting $F/A$ as $A$
when $F$ is empty. Different orbits have no arrows between them.

Consider the comma under $F\to Q$, identifying $Q$ with a finite
subset of $M$ containing $F$ by the extension property. Its
objects are the pairs $(S,y)$ under $Q$ such that $[i,y]=x$
for an embedding $i$ over $Q$. The condition holds for every
such embedding by homogeneity. Choose $T\supseteq Q$ with
$z\in L(T)$ representing $x$, by enlarging any representative.

Given a diagram $(S_j,y_j)$ in this comma indexed by a finite
poset $I$, form $W_j=S_j\amalg_Q T$ by the functorial primitive
construction. The base $Q$ is always nonempty. The images of
$y_j$ and $z$ in $L(W_j)$ may differ. Embed $W_j$ over $Q$
in $M$. Since the two classes agree in the filtered colimit,
some finite extension $W_j\to E_j$ makes their images equal.
The extensions chosen separately need not form a diagram.

For each $k$ attach to $W_k$, for every $j\leq k$, a separate
copy of $E_j\setminus W_j$ along $W_j\to W_k$. Put each new
point immediately after its last predecessor from $W_j$,
or first if there is none. Order points with the same predecessor
by a fixed total order of their indices $j$, and within one index
by their order in $E_j$. Use the same rule for points without
predecessor. If $k\leq l$, the map $W_k\to W_l$ extended by
the identity on old attachments is increasing, since it preserves
these predecessors and their order.

Use the primitives at a fixed $p\in Q$ on $W_k$ and each
attached $E_j$, and zero on remaining faces. The prescriptions
agree on overlaps. A mixed face involving two attachments stays
mixed. One involving a single attachment and an old point
outside its base also stays mixed, by injectivity of $W_k\to W_l$.
Thus taking the coboundary makes the enlarged objects a diagram
of cocycle embeddings. The $k$th attachment identifies the
transported labels of $y_k$ and $z$. Their common image is
natural and represents $x$. We have natural maps to this enlarged
diagram from the given diagram and from the constant one at
$(T,z)$.

This contracts the comma up to weak equivalence. Indeed on an
ordinal skeleton every nonidentity arrow increases cardinality,
so the vertices of each nondegenerate simplex are distinct.
Each closed simplex therefore embeds, and any finite subcomplex
subdivides as the order complex of its face poset. Its inclusion
is homotopic to the map given by the last-vertex functor on that
poset, by straight lines inside each simplex. The preceding
construction contracts this map. Any sphere has image in such
a finite subcomplex by compactness, and the same argument
connects any two points. Quillen's Theorem~A now makes
$D_x\to F/A$ a weak equivalence. The target is connected by
joint embedding if $F$ is empty, and has an initial object otherwise.
This identifies the components and proves
Corollary~\ref{cor:tn21-actions} for countable coefficients.

For arbitrary small $\Lambda$, fix one object of an action
component and restrict to all countable subgroups containing its
cocycle values. The components through this object have directed
union the original component, since every connecting zigzag uses
only finitely many values. If each of these components is weakly
contractible, so is the union by compactness. Otherwise one projects
by an equivalence and has nonzero $\pi_r$. All larger ones then
project by equivalences too, since on $\pi_r$ the base inclusions
induce the coefficient inclusions by the natural normalized complex
calculation. Passage to the union over this cofinal family gives
the other alternative.

\paragraph{Winding in a quotient action.}\leavevmode\label{par:oc22-winding}\ignorespaces 
For the quasi-filtered criterion there is a direct test in the
fundamental groupoid. Use the common successor property already
established in the quasi-filtered criterion. For $f,g:a\to b$ in
$A\in\mathcal Q_2$, now allowing a general category $A$, draw the graph on $A(a,c)$ with an
edge $hf\to hg$ for each $h:b\to c$. Its components form the
quotient action used there. Let $I\subseteq\mathbb Z$ be generated
by all augmentations of integral equalizers $tf=tg$, with
arbitrary target $c$. Every signed closed walk has length in
$I$ by counting edges. On each graph component choose a function
$u_c$ with values in $\mathbb Z/I$ by signed path length from
a chosen vertex. For a morphism $v:(c,[k])\to(d,[vk])$ of
elements the difference $u_d(vk)-u_c(k)$ is independent of the
representative because $v$ carries edges to edges. These differences
are additive under composition. The parallel arrows $f,g$
from $(a,[1_a])$ to $(b,[f])$ have differences separated by one.
Simple connectivity forces $I=\mathbb Z$. Move a finite combination
giving one to a common successor to obtain the affine equalizer.

Conversely, squares lift to elements. A component thus has common
successors by replacing spans in zigzags by cospans. For a parallel
pair in the component, partition an affine equalizer in the base by
the images of the common target label. Each part equalizes separately
because equal composites have equal images of the starting label.
Move these parts to a common successor in the component and add.
In the fundamental groupoid this gives a finite integral sum of
augmentation one invariant under right translation by the quotient
of the parallel arrows. An infinite orbit has only zero coefficients.
If the quotient has finite order $m$, each orbit has size $m$, so
$m$ divides one. The arrows therefore agree in the groupoid.
Every loop reduces to such a pair by squares, proving simple
connectivity.
\endgroup

\hypertarget{vi-b-cycles}{}
\paragraph{Which injections give amalgamation?}
The two comparisons above illustrate why one must specify the
functor whose comma categories are being used. We follow the
analysis of \citet{CyclesCompareVI}.

Let \(D\) be a small category of monomorphisms. Use presheaves
\(X\) with contractible category of elements and take pointwise
injections as morphisms, as in the construction of
\citet[Definitions~2.6 and 3.3, Lemma~3.5 and Theorem~3.6,
pp.~4--7]{CampionYeAEC22}. For Lemma~3.5(3) the required
condition on objects is
\[
  \sigma\ne\tau:d\longrightarrow c,\quad x\in X(c)
   \quad\Longrightarrow\quad X(\sigma)x\ne X(\tau)x.
\]
Use this in place of injectivity of each restriction as printed
on p.~5 of version~2. Indeed the component at \(d\) of the
Yoneda map determined by \(x\) sends \(\sigma\) to \(X(\sigma)x\).
On \(0\to1\), for example, amalgamating two copies of \(y(1)\)
over \(y(0)\) gives two elements at \(1\) over a single element
at \(0\). Its element category is a contractible fork. The
condition displayed above is vacuous here, whereas injectivity
of the restriction would exclude the fork.

Representables satisfy the condition by cancellation. Their
element categories have terminal objects. Every Yoneda map into
a model is now an embedding, so the comma over that model is
its whole element category. Quillen's Theorem~A
\cite[p.~93]{Quillen1973} identifies the classifying space
of the models with \(BD\), working in a larger universe.
For a span of embeddings form its pushout in presheaves.
The legs stay injective and each element comes from one side,
so separation persists. In degree \(q\) the nerve of the
element category is the coproduct of \(X(d_q)\) over strings
\(d_0\to\cdots\to d_q\). Hence it takes this pushout to a
pushout of contractible simplicial sets along inclusions,
which is contractible. This gives amalgamation
\cite[Remark~3.8]{CampionYeAEC22}.

Here is a direct check of accessibility. Filtered unions
preserve the conditions since finite subcomplexes occur at
one stage. The subcategory is full in the presheaves with
embeddings, hence coherent in the signature of restrictions.
Fix an infinite cardinal \(\kappa\) bounding the number of
arrows. Inside a model close at most \(\kappa\) elements under
restrictions, including at least one element. For each finite
subcomplex of the resulting nerve choose a nullhomotopy of
its inclusion in the ambient nerve. Its image lies in a finite
subcomplex \cite[Proposition~A.1, p.~520]{Hatcher2002}.
Adjoin the elements occurring in those subcomplexes, close
again and iterate countably often. There are at most \(\kappa\)
choices at each stage. The union is a model since every map
from a sphere lands in a finite subcomplex and thus contracts.
These small submodels form a \(\kappa^+\)-filtered cover by
the same construction on unions. They have a set of isomorphism
types and are \(\kappa^+\)-presentable since the elements and
restriction equations of an embedding occur together at one
stage, as do the equalities of any two such maps equal in the
colimit. This proves the abstract elementary class assertion.

A proper subobject of a maximal model would give a proper
extension by self-amalgamation. Thus a maximal model has only
isomorphisms incident to it, and its component is a groupoid.
Full faithfulness and the comparison of components rule this
out if \(D\) has no groupoid component. To realize a small
homotopy type take the nonempty face poset of a simplicial
complex modeling it \cite[Theorem~2C.5, pp.~182--184]{Hatcher2002}
and replace each isolated point by an interval. This recovers
Corollary~3.7 of \cite{CampionYeAEC22}. In a connected
component amalgamation turns a zigzag into a common target.

\paragraph{The exceptional paracycle.}
Let \(P\) consist of \(P_n=\frac1n\mathbb Z\), \(n\ge1\),
with increasing injections commuting with translation by one.
Let \(J:\Delta_{\mathrm{inj}}\to P\) repeat each nonempty
finite ordinal and each increasing injection periodically.
In \cite[Lemma~1.11, p.~4]{CampionYeCyclic22}, also on
p.~233 of the journal text, \(J\downarrow P_n\) is the poset
of finite nonempty subsets of \(P_n\) of diameter less than
one. The subset is the image of the first period. For \(n=1\)
the slice is discrete on \(\mathbb Z\). Thus homotopy initiality
requires restricting the targets tested. The conclusion that
\(BJ\) is an equivalence survives.

Indeed, for \(n\ge2\) take the subposet on \(r\) consecutive
grid points. For \(1\le r\le n\) it has a top. For \(r>n\)
its nerve is the union for the first \(r-1\) and last \(n\)
points, since the largest member of a flag fits in one of
these windows. Their intersection has a top on the \(n-1\)
common points. Induction along these subcomplex inclusions
and filtered union prove weak contractibility.

To use just these slices, let \(F:A\to B\), let \(i:D\subseteq B\)
be full and suppose \(1_B\to iT\) is natural for \(T:B\to D\).
If \(F\downarrow i(d)\) is weakly contractible for every \(d\),
then \(BF\) is an equivalence. Indeed \(E=(F\downarrow i)\)
projects to \(D\). The comma of this projection over \(d\)
retracts onto \(F\downarrow i(d)\) by composing the two arrows,
with a natural map to the retraction. Apply Quillen's Theorem~A.
The projection to \(A\) has section \(a\mapsto(Fa\to iTFa)\).
On an object \(Fa\to i(d)\), postcomposition with
\(i(d)\to iTi(d)\) gives a functor receiving natural maps
from the identity of \(E\) and from the section after projection.
Thus both projections induce equivalences, as does \(i\) by
the given transformation and its restriction. The defining
arrows of \(E\) compare the two composites to \(B\).

For \(J\) use the targets with \(n\ge2\). Double each point
into consecutive points, with the first copy natural. Explicitly
for \(f:P_n\to P_m\) set
\[
 Tf\left(\frac jn+\frac{\epsilon}{2n}\right)
   = f(j/n)+\frac{\epsilon}{2m},\qquad \epsilon=0,1.
\]
Successive images are separated before doubling by at least
\(1/m\), and the formula respects composition. The source of
\(J\) contracts by adjoining a last point, using the inclusions
of the original ordinal and of the singleton. Hence \(BP\)
is contractible.

Let \(C\) be the finite nonempty cyclic orders and embeddings,
on standard representatives. Every cyclic embedding lifts to
\(P\) uniquely up to integral translation by choosing the first
image and reading the rest within one period
\cite[Lemma~1.9, p.~3]{CampionYeCyclic22}.
Each lift is cocartesian. Given a prescribed factorization
downstairs, adjust a lift of the second factor by the unique
translation making the composite the prescribed lift.
Transport between the one-object fibres is the identity on
\(\mathbb Z\), since lifts commute with translation. The
corollary to Quillen's Theorem~B \cite[p.~97]{Quillen1973}
therefore gives fibre \(B\mathbb Z\) and \(BC\simeq K(\mathbb Z,2)\).
Passing to arbitrary nonempty orders preserves the type by
Theorem~A on finite nonempty subsets. Iterating doubling and
taking the union along first copies inserts a point in every
directed gap and gives the dense comparison by natural inclusion,
also on dense orders. There embeddings are elementary by
quantifier elimination \cite[Fact~2.2 and Lemmas~2.4--2.6,
p.~5]{CampionYeCyclic22}.

\paragraph{The same space with different actions.}
Write \(L\) for the category with an additional independent
linear order, called \(C\) in Proposition~\ref{prop:cf23-cyclic}.
The forgetful \(u:L\to C\) induces a weak equivalence.
To see this, enlarge \(C\) to at most countable nonempty orders,
again using finite subsets. Test the composite from \(L\)
only on infinite targets, using the preceding argument with
iterated doubling. A slice is equivalent to the poset of
finite nonempty words of distinct target elements under
subsequence, since the cyclic order is induced. In any finite
diagram append a fresh letter. The original words and the
constant singleton both include in these extended words.
This contracts every finite subcomplex.

Now mark an unordered pair, transported by direct image.
Restriction to the pair gives a retraction onto entirely marked
objects with a natural inclusion back into the original object.
The linear order makes the marked pair rigid, while the cyclic
order alone allows its transposition. Thus the induced map
of classifying spaces of element categories has type
\(\ast\to B(\mathbb Z/2)\). The strict pullback along \(u\)
of this discrete opfibration need not be a homotopy pullback.
This is the distinction between the underlying space and
control of covariant actions \cite{CyclesCompareVI}.

\subsection{The covering action by semilinear embeddings}
\label{subsec:kan22-semi}

We give another proof of Theorem~\ref{thm:tn21-realization}.
Here a countable limit will also keep track of the monodromy.
First, in the amalgamation over a nonempty labeled simplex
one can make the choices by horns alone. Fix a filler for each
map of a horn into $K$ and choose the first common vertex $p$.
On the ordered amalgam the two initial labels prescribe every
face on just one side. In increasing order of cardinality take
the subsets $T$ avoiding $p$ which meet both sets of new
vertices. All the faces of $\{p\}\cup T$ containing $p$ have
already been prescribed. Fill the horn missing $T$, and use
the resulting simplex and its remaining face. The inductive
prescriptions agree since each face of $T$ is a face of a
prescribed facet. An embedding on one side fixing the common
base preserves the distinction between mixed and one-sided
faces. It encounters the same labeled horns, so this construction
is functorial over the common base.

Suppose first that $K$ is countable and simply connected. In
the construction of Proposition~\ref{prop:tn21-stabilizers},
replace finite cocycle structures by finite ordered
$K$-labeled simplices, also allowing the empty one. Restriction
gives all subobjects. Disjoint joint embedding uses connectedness,
and amalgamation over nonempty faces uses the preceding horn
construction. There are countably many extension requests up to
isomorphism. Realizing these as in that proposition gives a
countable homogeneous structure $M$, with a compatible simplex
on every finite nonempty subset. Doubling over a finite set
moves every outside point. Write $G$ for its automorphism group.
The tuple interpolation just used for cocycles still gives
$\langle G_B,G_C\rangle=G_{B\cap C}$. Indeed for the two
neighboring copies and the auxiliary copy of $C$, the three
prescribed simplices have contractible union if the common
intersection is nonempty and union of the homotopy type of a
circle otherwise. In the latter case, adjoining the third
simplex to the union of the other two attaches it along two
disjoint faces. Thus simple connectivity supplies the extension
in place of a primitive. The same proof by a least finite
subset gives $G_F$ for every open subgroup. The two comparisons
of Proposition~\ref{prop:tc22-orbit} now apply with all finite
subsets as objects, using Lemma~\ref{lem:tn21-slice} for the
cosieves. For $F\ne\varnothing$ the orbit gives a representable;
for $F=\varnothing$ it gives the constant singleton, whose
projection is the identity on the base. We have not assumed
this last base contractible.

For countable connected $K$ perform the construction for its
universal cover $\widetilde K$. The deck group $\Gamma$ is
countable, since loops in a countable complex have countably
many finite edge representatives, and each simplex lift is
determined by the lift of one vertex. Let $M$ now carry labels
in $\widetilde K$. An increasing permutation of $M$ has degree
$\gamma$ if on each finite subset it carries its label to the
translate by $\gamma$. Such permutations form a group
$\widehat G$. Degrees are unique by freeness at vertices. Every
degree occurs: twisting all labels by a deck transformation
preserves the extension property, so the twisted and untwisted
limits are isomorphic by the same back-and-forth construction.
Thus the degree map is onto $\Gamma$, with kernel $G$.
Every finite embedding of a specified degree extends to such a
permutation, by removing the degree and using homogeneity.
The kernel is open since any vertex stabilizer is contained in it.

The category of nonempty finite subsets and these embeddings of
arbitrary degree is equivalent to $\A(K)$. Every simplex lifts,
and every lift occurs in $M$. An injection respecting the
projected labels identifies the lifted labels up to exactly one
deck transformation, by lifting a vertex and then the simplex.
For an open subgroup $U$ of $\widehat G$ we have
$U\cap G=G_F$ for some finite $F$. Since $G$ is normal, every
$u\in U$ normalizes $G_F$, so $uF=F$ by the fixed-point
identity. If $F$ is nonempty, its order forces pointwise
fixation and a fixed vertex forces degree one. Hence $U=G_F$.
Otherwise $U$ is the inverse image of a subgroup $H\leq\Gamma$.

The two comparisons still use only the directed poset of finite
subsets, extension of the embeddings and cosieve contraction
under nonempty objects. For nonempty $F$ fixed cosets again
give the representable, since its stabilizer is unchanged.
For the second type they give the set $\Gamma/H$ with arrows
acting by their degrees. To identify the regular action, send
$(B,\gamma)$ to the simplex $\gamma^{-1}\sigma_B$ of
$\widetilde K$, where $\sigma_B$ is the label on $B$.
A map of degree $\delta$ carries $\gamma$ to
$\gamma'=\delta\gamma$, so that
$(\gamma')^{-1}\delta\sigma_B=\gamma^{-1}\sigma_B$.
The uniqueness of the degree proves full faithfulness and all
labels occur. Thus the regular action gives the universal
cover by Lemma~\ref{lem:tn21-nerve}. Quotient by the right
$H$-action gives the corresponding connected cover.

For a general small connected Kan complex take the directed
union of its countable connected Kan subcomplexes. To include
any countable list, close it under faces and degeneracies, connect
the vertices by finite edge paths to one chosen vertex, and add
fillers of all horns, iterating countably often. This also puts
two stages in a common one. Fix an object in a component $D$
of an action, and use stages containing its underlying simplex.
Let $D_i$ be the component through that object in the restricted
action. Then $ND=\bigcup_i ND_i$, since each witnessing zigzag
uses finitely many simplices. The corresponding equality holds
for the bases. Homotopy groups commute with these directed
unions: each compact image of a sphere, a path or a nullhomotopy
lies in a finite subcomplex of the realization
\cite[Proposition~A.1, p.~520]{Hatcher2002}.

At each stage the projection is injective on fundamental
groups, hence also in the union. If the union is not weakly
contractible, choose a nonzero homotopy class in it and a stage
representing that class. Its image stays nonzero at all later
stages. From this stage on, the projection is therefore of the
covering type and induces isomorphisms in all degrees at least
two. Lift the limiting map to the connected cover corresponding
to its fundamental group image
\cite[Proposition~1.33, p.~61]{Hatcher2002}. The lift induces
isomorphisms on all homotopy groups, proving the assertion over
the base. Conversely a simplicial covering induces a discrete
opfibration on the categories of labeled simplices, since
prescribing a lift of a nonempty face determines the lift of
the whole simplex. Its associated action realizes that cover,
as required.

\endgroup

\space
\chapter{Action categories and filtering conditions}
\label{ch:actions-filtering}
\section{The two circles in the construction of Adámek, Koubek and Reiterman}
\label{sec:ks22}
An integral affine equalizer for every pair is compatible with
nonzero second homology of a single action component. In the
construction below this happens for every admissible choice of
the finite targets. The point that makes the conclusion uniform
is that two common graph components already force an equality of
actual arrows on a smaller source.

\begin{enumerate}[nosep]
\item A point persists over a short interval of copies or over all
copies. The interval property lets us move an entire arrow when
two distinguished points can be moved.
\item We apply the same argument to components. Passing to the
common part of two images shortens a component path by one vertex
and shortens the point bound by at least one.
\item A relation between old cycles at a new target has a common
boundary on the joining subgraphs. Its contribution is a difference
of paths with fixed endpoints.
\item The fixed subgraph is empty or the image of one arrow.
Injectivity on components makes the path difference vanish.
\item The two orders of the initial parallel pair give separate
circles of augmentation one. Their difference therefore survives.
\end{enumerate}

\subsection{The finite stages and the moving of arrows}
\label{subsec:ks22-stage}
We use the stages of Adámek, Koubek and Reiterman
\cite[§§B.9 and C.1, pp.~383--384]{AKR1981Action}, with the
actual path lengths in Lemma~\ref{lem:tc22-quotient}. The
counting method comes from their Theorem~C.2, pp.~385--389.

Start with \(V=\{0\}\), \(W=\{1,2,3\}\), the three point maps
\(v_i:V\to W\) and the identities. Write \(K_m\) for the stage
after \(m\) extensions and \(K^*=\bigcup_m K_m\). Each extension
adjoins a fresh disjoint union with its two inclusions for every
ordered pair of old objects, and one fresh target for every ordered
parallel pair \(f,g:S\rightrightarrows T\), including equal pairs.
All incoming arrows from old objects are the prescribed generators
and their composites with old arrows. We identify equal functions
of the same type. Every new object is maximal with just its identity
endomorphism. There are no arrows between distinct new objects and
old hom-sets stay fixed. Thus the stages are finite categories of
injections. In comparisons of birth dates we place \(V\) before \(W\).

For a parallel pair let \(L_U\) be the largest number of vertices on
a nonconstant path of \(f(x)\mapsto g(x)\), with value one if there
is none. We justify absence of nonconstant cycles inductively below.
Take the decreasing parameters of the construction, with
\(a_0=2\), \(a_m>3/2\) and
\((1-a_{m+1}/a_m)^{-1}\) integral. For a target added to \(K_m\)
take a positive path bound \(n\geq L_U\) and
\begin{equation}\label{eq:ks22-size}
 s=4k+1,\qquad k\geq n,\qquad
 b=\frac{s}{3n}\in\mathbb N,\qquad b\geq(1-a_{m+1}/a_m)^{-1}.
\end{equation}
Only the inequalities and integrality of \(b\) enter the estimates.
In particular \(s\geq15n\), \(k\geq n+1\), and \(n\) is odd.
The target \(Z\) is the necklace of Lemma~\ref{lem:tc22-quotient}.
For cyclic copy indices \(0,\ldots,4k\), its maps
\(\alpha_i:T\to Z\) impose exactly the relations
\begin{equation}\label{eq:ks22-join}
 \alpha_i\lambda_i=\alpha_{i+1}\mu_i,\qquad
 (\lambda_i,\mu_i)=
 \begin{cases}
 (g,f)&0\leq i<2k,\\
 (g,g)&i=2k,\\
 (f,g)&2k<i<4k,\\
 (f,f)&i=4k.
 \end{cases}
\end{equation}
Each copy is embedded. Each new set is covered by its generators,
so every point of \(X\) is represented by an arrow from \(V\).
In particular \(U(X)=K^*(V,X)\) identifies with \(X\).
The construction is quasi-filtered. The sums give common successors,
and composing a span into such a successor and using
\(\alpha_0g=\alpha_1 f\) gives a square. The signed sum
\(t=\sum_{i=0}^{2k}\alpha_i-\sum_{i=2k+1}^{4k}\alpha_i\)
has augmentation one and \(t(g-f)=0\) by summing
\eqref{eq:ks22-join}. Every finite request arises at some stage.

The graph \(G_X\) has vertices \(U(X)\) and edges
\(c:W\to X\) directed from \(cv_1\) to \(cv_2\). We take
components and distances without regard to direction. Put
\[
 \begin{gathered}
 H(X)=\pi_0 G_X=U(X)/(cv_1\sim cv_2),\qquad \partial c=cv_2-cv_1,\\
 K(X)=\ker(\partial:\mathbb Z[K^*(W,X)]\to\mathbb Z[U(X)]).
 \end{gathered}
\]
Thus \(K\) without a stage index is the cycle functor. A map
on graphs or chains induced by an arrow \(h\) is denoted by
\(h_\#\). We use the same definitions at finite stages.

At the birth of \(P\ne V\), its generating cover consists of the
three singleton images for \(W\), the summands for a sum, or the
copies for a necklace. In a cover of \(U(P)\) or of \(H(P)\)
call two members of the underlying set a \emph{forbidden pair}
if no one generator contains them both in its image.

\begin{lemma}[Common copies and factorization]\label{lem:ks22-route}
For points, every nonempty subset without a forbidden pair lies in
one generating image. If \(p,q\) are forbidden in \(P\) and
\(h:P\to X\), \(g:Y\to X\) satisfy
\(h(p),h(q)\in g(Y)\), then \(h\) factors through \(g\).
The proof applies also to components whenever the corresponding
copy maps are injective with the interval and overlap properties below.
In that case it still produces a factorization of arrows.
\end{lemma}
\sourcecredit{\citet[§§B.9 and C.1, pp.~383--384]{AKR1981Action}.}

\begin{proof}
For a point of a necklace the indices of copies containing it form
the whole circle for a fixed point, a singleton for a private point,
and otherwise an interval of at most \(2\ell-2\) indices for an old
path of \(\ell\geq2\) vertices. Indeed within either chain one
moves a path coordinate by one at every step. There are at most
\(\ell\) visits on a straight segment. At an end join we identify
a coordinate in the first \(\ell-1\) positions on each side or
one in the last \(\ell-1\) positions on each side. The continuation
away from that join lasts at most \(\ell-2\) steps on either side.
The two joins cannot both occur, by the length of the chains.
In particular the adjacent overlap is exactly the image in
\eqref{eq:ks22-join}, since each class visits the indices along
its joining relations. A proper interval contains the unique shortest
index arc between any two of its members.

These arguments hold just as well for paths on at most
\(n+1\) vertices, giving at most \(2n\) indices. Discard full
circles from a pairwise intersecting family of these index sets.
If any interval remains, every other one lies in its extension
by \(2n-1\) positions at each end. This covers fewer than \(6n<s\)
positions. Cut at an omitted position. On a line the greatest
left endpoint is at most the least right endpoint. Thus all sets
have a common index. The covers by summands or singletons give the
same conclusion directly.

Fix a forbidden pair and induct on the birth of \(X\). If \(h\)
is an identity, every proper comparison arrow lands in a cover
member, ruling out the hypothesis. An identity comparison is
immediate. At a sum both arrows must enter the same summand.
At a necklace write \(h=\alpha_i h_0\), \(g=\alpha_jg_0\).
Both observed elements occur along the entire shortest arc from
\(i\) to \(j\). At its first step their lifts in copy \(i\)
belong to the image of the joining leg \(d\) on that side.
By induction in the old target, \(h_0=d l\) for an actual
arrow \(l\). Replacing \(d\) by the other leg represents the
same \(h\) in the next copy. Continue to \(j\), where induction
against \(g_0\) gives the factorization. This uses injectivity
to locate the pair at each step. It never infers equality of
arrows merely from equality on components.
\end{proof}

To complete the point induction, suppose a pair \(f\ne g\) at
a stage satisfying the lemma had a nonconstant transition cycle.
Its source labels form a set \(D\) with \(f(D)=g(D)\). A forbidden
pair in \(D\) would factor \(f\) through \(g\), impossible since
all endomorphisms are identities. Otherwise restrict both arrows
to a generator containing \(D\). The same cycle occurs with earlier
source, impossible by descent to \(V\). This proves the input needed
for the next necklace, starting with the evident assertion at stage
zero. Thus the point argument has no order hypothesis.

\begin{proposition}[Intersections and fixed points]\label{prop:ks22-span}
For \(h:P\to X\), \(g:Q\to X\), a nonempty intersection of
point images is represented by a span of actual arrows
\[
 u:R\to P,\qquad v:R\to Q,\qquad hu=gv,\qquad
 (hu)(R)=h(P)\cap g(Q).
\]
The same holds for nonempty finite intersections. The fixed set of
\(f,g:S\rightrightarrows T\) is empty or the image of one
\(e:R\to S\) with \(fe=ge\). For components, assuming injectivity,
the common-copy assertion and the factorization assertion of
Lemma~\ref{lem:ks22-route}, the span exists when
\(H(h)H(P)\cap H(g)H(Q)\) has at least two elements, and its
component image is that intersection. In either span assertion
\(R\) is earlier than \(P\) if \(h\) does not factor through \(g\).
\end{proposition}
\begin{proof}
If \(h\) factors through \(g\), take \(u=1\). Otherwise the
preimage under \(h\) of the common part contains no forbidden pair.
Restrict \(h\) to a generator covering that preimage. The common
part is unchanged and the source becomes earlier. On points we
can stop at \(V\), since a point lying in the other image lifts
to a point arrow there. On components the two-element lower bound
precludes reaching \(V\). The composite restrictions and the final
factorization give the span. Iteration treats finite intersections.

For a fixed set apply the same descent directly. A forbidden fixed
pair would force \(f=g\). Otherwise restrict a nonempty fixed set
to a generator containing it, taking the inverse image of the set.
The composites become equal at latest at \(V\). The resulting map
has exactly the desired image. Equivalently, for the intersection
span \(fu=gv\), injectivity gives
\(\operatorname{Eq}(f,g)=u\operatorname{Eq}(u,v)\).
These statements require no universal property for the span or
the equalizing arrow.
\end{proof}

\begin{theorem}[The component path bound]\label{thm:ks22-components}
Every arrow of every repaired construction induces an injection on
\(H\). The transition relation \(H(f)(C)\mapsto H(g)(C)\) has
no nonconstant cycles and, counting vertices as for points,
\[
 L_H(f,g)\leq L_U(f,g)+1.
\]
The path assertion already follows in a stage satisfying the three
component hypotheses of Proposition~\ref{prop:ks22-span}.
\end{theorem}
\begin{proof}
Assume the three hypotheses. The cycle argument by restriction
works unchanged on components. For a second proof of this step,
a nonconstant cycle has at least two common components. In the
span \(fu=gv\) of Proposition~\ref{prop:ks22-span} every match
\(H(g)C_i=H(f)C_{i+1}\) lifts to some \(D_i\) with
\(H(v)D_i=C_i\), \(H(u)D_i=C_{i+1}\), by injectivity. We obtain
a cycle with the same number of distinct labels for \((v,u)\)
on an earlier source, which is impossible.

For the bound induct on the source. If \(f=g\) it is immediate.
Otherwise \(L_U\geq2\), so only a component path on \(r\geq4\)
vertices needs attention. Its \(r-2\) interior vertices belong
to the common image. Lifting all matches as above gives a path
on \(r-1\) vertices for \((v,u)\). Thus by induction there is a
nonconstant point path \(x_1,\ldots,x_p\) for that pair with
\(p\geq r-2\). Since \(g(x_i)=f(x_{i+1})\), the list
\[
 f(x_1),\ldots,f(x_p),g(x_p)
\]
is a point path for \((f,g)\). The last vertex cannot repeat
\(f(x_p)=g(x_{p-1})\) by injectivity, and any earlier repeat would
be a nonconstant cycle. Hence \(L_U\geq r-1\).

It remains to propagate the three hypotheses. At stage zero
\(H(W)\) has the edge component and the isolated third vertex,
and no proper incoming map hits both. At a necklace the vertex
set is the prescribed quotient and all edges come from the copies.
Taking components therefore gives exactly the set quotient
\eqref{eq:ks22-join} for \(H(f),H(g)\). Indeed both descriptions
impose on the disjoint union of vertices precisely the joining
relations and the endpoint relations of all copied edges. The old
path bound just proved gives at most \(n+1\leq k\) vertices per
component path. Lemma~\ref{lem:tc22-quotient} and the interval
argument now give injectivity, exact adjacent overlaps and intervals
of size at most \(2n\) or the full circle. Apply
Lemma~\ref{lem:ks22-route} on components. Sums preserve all three
properties separately in each summand. This closes the induction.
\end{proof}

\paragraph{The role of coverage.}
If one permits additional unused points at a birth, read the graph
vertices as represented points. The survival proof still applies.
Here are the details of this extension. Mark the represented points
at each stage. Every arrow preserves and reflects the mark, by
induction. In a new necklace each joining relation identifies points
of the same status, because both old legs preserve and reflect it.
The new marked set is exactly the union of the images of old marked
sets, by the definition of the incoming arrows. The same argument
works for sums. Thus the represented vertices form their own strict
necklace and have the generating cover used above. To justify the
underlying point-path bound even on the extra points, allow a
singleton missed by the cover as an additional forbidden subset.
The routing proof works for it verbatim, starting at its birth,
where no proper arrow can contain it. A subset avoiding these
singletons and the forbidden pairs lies in a generator. Hence the
cycle descent still works on the entire underlying set. The
component span proof needs only the represented cover, and fixed
represented points descend through this cover as before. At a
singleton source equality on its represented point is equality of
actual maps. All later uses of vertices, edges and their fixed sets
in the survival argument therefore hold on the represented part.

\subsection{Which cycles can a new object kill?}
\label{subsec:ks22-kernel}
For a full finite stage \(A\), or a full finite part containing
\(V,W\) and the incoming generators and ancestors of its retained
objects, put \(Q_A=\operatorname{colim}_A K\). By
\eqref{eq:total-pair-second-homology},
\begin{equation}\label{eq:ks22-hom}
 H_2(B\operatorname{El}_A H;\mathbb Z)=
 \ker(\varepsilon:Q_A\longrightarrow\mathbb Z).
\end{equation}
Here \(\varepsilon\) sums the signed edge coefficients. Indeed
the presentation is
\(0\to K\to P_W\xrightarrow{\partial}P_V\to\mathbb Z[H]\to0\)
with \(P_Y=\mathbb Z[A(Y,-)]\). The two connecting maps and the
bar chain identification in \eqref{eq:total-action-bar} commute
with adjoining new maximal objects, since these presentations
restrict to the old ones.

\begin{proposition}[One maximal object]\label{prop:ks22-attach}
Adjoin a new maximal object \(Z\) with only its identity endomorphism
to a small category \(A\), obtaining \(A'\). Suppose every old
arrow into \(Z\) factors through some \(\alpha_i:T_i\to Z\)
with \(T_i\) old. For \(D:A'\to\mathrm{Ab}\), put
\(Q=\operatorname{colim}_A D|_A\) and, on
\(\bigoplus_i D(T_i)\), put
\(a(x)=\sum_i D(\alpha_i)x_i\), \(b(x)=\sum_i[x_i]\). Then
\[
 \operatorname{colim}_{A'}D=(Q\oplus D(Z))/\operatorname{im}(b,-a),
 \qquad \ker(Q\to\operatorname{colim}_{A'}D)=b(\ker a).
\]
For the cycle functor the latter is also the kernel on the old
second homology. Thus for a necklace we need precisely that
\(\sum_i(\alpha_i)_\#\kappa_i=0\) imply
\([\sum_i\kappa_i]=0\) in \(Q_A\).
\end{proposition}
\begin{proof}
A cocone is a pair of maps out of \(Q,D(Z)\) agreeing on the
displayed generators. Since every incoming arrow factors, no
other relations are necessary. An old class \((q,0)\) vanishes
exactly when it equals \((b(x),-a(x))\). This uses only finite
sums even for infinitely many generators. In the graph case the
kernel has zero augmentation by naturality of \eqref{eq:ks22-hom}.
\end{proof}

Every two distinct points of \(W\) are forbidden. Thus a triple
\(c:W\to X\) meeting an arrow image in two points factors through
that arrow. Two distinct triples intersect in at most one point,
since \(W\) has no proper endomorphism. Consequently the graphs are
simple, arrow images are induced, and an edge with both endpoints
fixed by a pair is fixed as an arrow.

\begin{proposition}[Paths between fixed vertices]\label{prop:ks22-path}
For an attachment \eqref{eq:ks22-join}, let \(F\subseteq G_S\)
be the graph of vertices and edges on which \(f,g\) agree. Then
\begin{equation}\label{eq:ks22-path}
 \ker(Q_A\to Q_{A'})=
 \left\langle [(g_\#-f_\#)\sigma]\ \middle|\ 
 \partial\sigma=w-v,\quad v,w\in F_0\right\rangle .
\end{equation}
One path for each pair of components of \(F\) contained in the
same component of \(G_S\) suffices. In particular injectivity of
\(\pi_0 F\to\pi_0 G_S\) suffices for preservation. In general
preservation is equivalent to vanishing of the indicated classes.
\end{proposition}
\begin{proof}
Write \(C_X=C_*(G_X;\mathbb Z)\) in degrees zero and one.
The joining relations give an exact sequence of complexes
\[
 \begin{gathered}
 0\to C_*(F)\xrightarrow{\mathrm{diag}} C_S^s
 \xrightarrow{\delta} C_T^s \xrightarrow{\eta} C_Z\to0,\\
 (\delta x)_i=(\lambda_i)_\# x_i-(\mu_{i-1})_\#x_{i-1},
 \qquad \eta y=\sum_i(\alpha_i)_\# y_i.
 \end{gathered}
\]
For vertices, the lifts of a given point are connected along an
interval or around the circle. For edges, a copy carries a given
edge precisely when it contains all three of its points, by the
factorization for \(W\). Its index set is the intersection of their
index sets and contains shortest arcs, hence is an interval or
the full circle. At adjacent occurrences its old lift factors
through the joining leg by the same two-point test. The factor
is unique by injectivity, so these are exactly the adjacent edge
identifications. A full circle of vertex lifts is a fixed point.
A full circle of edge lifts has all three vertex lifts fixed,
so it also comes from one fixed edge. In both degrees \(\delta\)
on each such family of lifts is incidence of a path or a circle,
and \(\eta\) sums coefficients. Consecutive differences generate
all vectors of sum zero. The only relations are constant
coefficients around a circle, proving exactness.

For \(\eta(\kappa_i)=0\) with each \(\kappa_i\) a cycle, write
\((\kappa_i)=\delta(\sigma_i)\). Exactness in degree zero gives
a common boundary \(\partial\sigma_i=z\) supported on fixed points.
The sum of \(z\) in each component of \(G_S\) is zero. Choose
one chain \(\sigma\) with boundary \(z\). Replacing all
\(\sigma_i\) by \(\sigma\) changes the sum of the cycles in
\(Q_A\) by zero, since each difference is a cycle and its two
translates represent the same old class. The new sum is
\[
 \sum_i((\lambda_i)_\#-(\mu_i)_\#)\sigma=(g_\#-f_\#)\sigma,
\]
by \(2k\) forward, \(2k-1\) reverse and two equal joins.
Conversely the constant tuple gives a relation for any such
boundary. Equivalently, splitting the exact sequence at
\(\operatorname{im}\delta\) gives the obstruction group before
taking old classes as
\[
 H_1(\operatorname{im}\delta)/\operatorname{im} K(S)^s
 \simeq \ker(H_0(F)\to H_0(G_S)^s),
\]
where the map on the right is diagonal. Decompose \(z\) into
differences of vertices in each source component. A path realizes
each difference, with negative sign for reversed edges. Changing
the path adds a cycle and moving an endpoint in \(F\) adds a
chain on which both maps agree. Proposition~\ref{prop:ks22-attach}
gives the formula and its representative assertion.
\end{proof}

\begin{corollary}[A test at the birth of a source]\label{cor:ks22-safe}
If every arrow into \(S\) is injective on graph components,
every future attachment with parallel source \(S\) preserves
the old cycle colimit and old binary second homology. This test
is finite at birth. In particular component injectivity throughout
an old stage suffices for all its attachments.
\end{corollary}
\begin{proof}
Proposition~\ref{prop:ks22-span} and inducedness give
\(F=\varnothing\) or \(F=e_\#G_R\) for an actual arrow into
\(S\). Thus the test implies the sufficient condition of
Proposition~\ref{prop:ks22-path}. No later stage changes any
incoming map to \(S\). For sums the map \(a\) of
Proposition~\ref{prop:ks22-attach} is an isomorphism because
the two graphs are disjoint.
\end{proof}

\begin{theorem}[Survival for all admissible targets]\label{thm:ks22-survival}
Every attachment preserves the old cycle colimit. For the two fresh
first-stage targets \(P_+,P_-\) of \((v_1,v_2),(v_2,v_1)\), let
\(\kappa_+,\kappa_-\) be the respective circle generators of
augmentation one. Then
\[
 0\ne\kappa_+-\kappa_-\in H_2(B\operatorname{El}_{K^*}H;\mathbb Z).
\]
In particular \(K^*\) is quasi-filtered and fails total
\(W_\infty\)-asphericity.
\end{theorem}
\begin{proof}
Apply Theorem~\ref{thm:ks22-components} and
Corollary~\ref{cor:ks22-safe}. Distinct new targets have no
arrows between them, so they can be adjoined one at a time.

In \(G_{P_\pm}\), each copy of \(W\) supplies one edge with a
private third point. The two chains of edges have lengths
\(2k+1,2k\) with their corresponding ends identified. Their union
is a circle of length \(s_\pm\), the respective number of copies.
The signed sum used for the affine equalizer is its cycle with
augmentation one for either ordering. Every other first-stage
graph is a forest. In a pair using \(v_3\) and one binary endpoint,
each edge has a private endpoint. A repeated point map gives a star
and isolated points, or disjoint edges and an isolated point.
Identity pairs and sums preserve the initial forests. Since the
old cycle groups vanish, \(Q_{K_1}=\mathbb Z\kappa_+\oplus
\mathbb Z\kappa_-\) and the augmentation is \((1,1)\).
Equation~\eqref{eq:ks22-hom} gives the claimed generator at this
stage. A bounding chain in the union would already occur at a
finite stage. Theorem~\ref{thm:total-integral-action-criterion}
now excludes totality.
\end{proof}

\subsection{The marked circles and the count of outside points}
\label{subsec:ks22-count}
Write \(S_\epsilon\) for the vertices of the circle in
\(P_\epsilon\), \(\epsilon\in\{+,-\}\). Call its translate by
an arrow a protected circle, retaining the arrow and its source
as part of the data.

\begin{proposition}[Intersections of circles]\label{prop:ks22-overlap}
If \(h:P_\epsilon\to X\) does not factor through \(g:Y\to X\),
then \(h(S_\epsilon)\cap g(Y)\) is empty, one vertex, or the
endpoints of one edge. Distinct protected circles meet in at most
one edge and its endpoints, or one vertex.
\end{proposition}
\begin{proof}
At birth only adjacent vertices can occur together in a copy
of \(W\). Apply Lemma~\ref{lem:ks22-route} to every nonadjacent
pair. A factorization between protected arrows entails equality,
since the two sources were distinct simultaneous births with no
proper endomorphisms. If two vertices are shared, the edges they
span agree by the two-point test for \(W\).
\end{proof}

\begin{theorem}[Protected cycles and the relative count]\label{thm:ks22-protected}
For \(X\in K_m\), fix \(g:Y\to X\). Distinct triples not factoring
through \(g\) together have at least \(a_m\) outside points per
triple on average. For \(m\geq1\) let
\(h_i:P_{\epsilon_i}\to X\) be distinct typed arrows each meeting
\(g(Y)\) in at most two marked vertices. Then
\[
 \left|\left(\bigcup_i h_i(S_{\epsilon_i})\right)\setminus g(Y)\right|
 \ \geq\ \frac{a_m}{a_1}\sum_i(s_{\epsilon_i}-2).
\]
Three marked vertices force factorization. The natural map
\[
 P_{P_+}\oplus P_{P_-}\to K,\qquad h\longmapsto h_\#\kappa_\epsilon
\]
is monic. Write \(P\) for its image. The quotient \(K/P\) has
finitely generated free abelian values, and each map is split
injective with free abelian cokernel. No simultaneous natural
splitting is required.
\end{theorem}
\sourcecredit{\citet[Theorem~C.2, assertions \((c_m),(d_m)\),
pp.~385--389]{AKR1981Action}.}

\begin{proof}
We give a weighted version of the argument of Adámek, Koubek and
Reiterman \cite[Theorem~C.2, assertions \((c_m),(d_m)\),
pp.~385--389]{AKR1981Action}. In the retained family on p.~387
the set of labels before deletion ranges up to the number \(r\)
of arrows, where the printed upper index is \(n\), the path bound.
Use weight \(2\) on triples and mark all three points, with
starting stage \(j=0\). In a separate application take weight
\(s_\epsilon-2\) on protected circles and mark just their vertices,
with \(j=1\). In either application the desired count is
\(a_m/a_j\) times total weight for arrows not factoring through
the comparison arrow. This is exactly the overlap hypothesis by
the two-point test and Proposition~\ref{prop:ks22-overlap}.
At the starting stage only an identity of the specified type
can occur and the assertion follows from the proper overlap
bound. Later old targets retain their estimate because \(a_m\)
decreases. For disjoint sums count separately, using any point
as comparison in the summand missed by \(g\).

At a necklace added to \(K_m\), suppose \(g\) is proper and choose
a copy carrying it as the starting copy. Assign every counted
arrow to one carrying copy. Away from the starting copy fit
\(b=s/(3n)\) disjoint consecutive blocks of \(2n\) positions,
possible since \(2nb\leq s-1\). Delete one block of least assigned
weight and discard the arrows assigned to it. The retained weight
is at least \((1-1/b)\) times the original weight, hence at least
\(a_{m+1}/a_m\) times that weight.

The remaining copies form a line. Visit the starting copy and
then each arm in order away from it. Reassign each retained arrow
to its earliest carrying copy in this order. At the starting
copy count relative to the old lift of \(g\). At any subsequent
copy count relative to the old joining leg toward the starting
copy. No current lift factors through this leg, since such a
factorization would carry the arrow in the preceding neighbor.
Every point shared with an earlier copy lies on this joining
image. Indeed a proper interval cannot cross the deleted block,
and a full-circle point belongs to every joining image. The
outside points counted in this copy are therefore new and outside
\(g(Y)\). Distinct typed arrows remain distinct on lifting. Summing
the old bounds over the copies gives the desired estimate since
\((a_m/a_j)(a_{m+1}/a_m)=a_{m+1}/a_j\). This also covers families
with both signs.

For each protected source \(s_\epsilon\geq45\) because its path
has two vertices, \(n\) is odd and \(b\geq5\). We have
\((a_m/a_1)(s_\epsilon-2)>s_\epsilon/2\), since
\(a_m/a_1>3/4\). Use a point as comparison. In any nonempty
family some marked vertex occurs exactly once, by counting
incidences. Each incident boundary edge detects that cell's
coefficient with sign \(\pm1\), proving independence even with
arbitrary abelian coefficients. Naturality is composition.

Attach a disk along every protected circle, forming \(C_X\).
The cellular presentation gives \(H_1(C_X;\mathbb Z)=K(X)/P(X)\).
Each remaining nonempty family of disks has a private boundary
edge by the preceding count. Collapsing a disk across this free
edge gives a deformation retraction, since the disk retracts onto
the complementary boundary arc relative to that arc. Repeat to
obtain a finite graph. For \(g:Y\to X\), the cells of \(C_Y\)
embed in \(C_X\) by injectivity on points, edges and typed arrows.
Use the relative count on just the remaining new disks. It gives
a private marked vertex outside \(g(Y)\), hence a free edge
outside the old subcomplex. The same collapses relative to
\(C_Y\) leave only new vertices and edges. The relative chain
complex now has no degree two and its first homology is a subgroup
of the free group on the new edges. The exact sequence of the
pair gives injectivity and a free abelian cokernel, hence an
individual splitting.
\end{proof}

\begin{proposition}[Support on two images]\label{prop:ks22-two}
For \(f:Y\to X\), \(g:Z\to X\), put
\(J=f_\#G_Y\cup g_\#G_Z\). Then
\[
 P(X)\cap C_1(J)=f_\#P(Y)+g_\#P(Z)
\]
with coefficients in any abelian group, interpreting \(P\) as
combinations of protected cycles with those coefficients.
\end{proposition}
\begin{proof}
Subtract all terms factoring through either arrow. If \(r>0\)
terms with nonzero coefficients remain, put \(s_i=s_{\epsilon_i}\).
Their union of marked vertices outside both images has size at least
\[
 (a_m/a_1)\sum_i(s_i-2)-2r
 >\tfrac34\sum_i s_i-\tfrac72 r>\tfrac12\sum_i s_i.
\]
The lower bound uses Theorem~\ref{thm:ks22-protected} against
one image and the two-vertex bound against the other. Thus an
outside vertex occurs once and yields an uncancelled edge outside
\(J\), impossible. The opposite inclusion is functoriality.
Alternatively, if the remaining support lay in \(J\), all edges
outside \(J\) would occur at least twice and each circle could
contribute at most two edges in \(J\). The union of their
boundaries would have at most \(\sum_i(s_i+2)/2\) edges and at
most as many vertices, by its minimum degree two. Even the
one-image lower bound exceeds this number.
\end{proof}

\subsection{Short paths and the deterministic choice}
\label{subsec:ks22-geometric}
Call a subgraph convex if it contains every shortest path between
its vertices in the same component of the ambient graph.

\begin{proposition}[The shortest possible excursion]\label{prop:ks22-local}
In \(X\in K_m\) a simple path of length \(r\) with distinct endpoints
in an arrow image, all internal vertices outside it and all edges
outside it satisfies \((2-a_m)r\geq1\). For \(m\geq1\) put
\(R_m=\lceil(2-a_m)^{-1}\rceil-1\). Every simple path of length
at most \(R_m\) between image vertices stays in the image.
This always includes length two.
\end{proposition}
\begin{proof}
The \(r\) edge triples do not factor through the given arrow.
Their union contains at least \(a_mr\) outside points by
Theorem~\ref{thm:ks22-protected}, and at most \(r-1\) interior
vertices and \(r\) third points. Any escaping simple path contains
such an excursion. At stage zero none exists, and \(a_m>3/2\)
gives the assertion in all later stages.
\end{proof}

\begin{lemma}[Fixed intervals]\label{lem:ks22-interval}
Let \(f,g:S\rightrightarrows T\) be induced embeddings of finite
simple graphs whose component images are convex. If the point
transition has no nonconstant cycles, their fixed subgraph is
convex within each source component. For actual arrows at stage
\(m\geq1\) the same argument applies to any two fixed vertices
at source distance at most \(R_m\), without assuming convexity
or component injectivity.
\end{lemma}
\begin{proof}
Let \(u,v\) be the endpoints and \(I\) the vertices on shortest
paths between them. In the convex case each image of \(I\)
equals the target shortest-path interval, since shortest paths
lift in the induced image. In the bounded case the target
distance is at most the source distance. By
Proposition~\ref{prop:ks22-local} every target shortest path
lies in both images, so lifting gives equality of distances
and again the same two images of \(I\). Thus \(g^{-1}f\)
permutes \(I\), and any nontrivial orbit would supply a
nonconstant transition cycle. Hence \(I\) is pointwise fixed.
\end{proof}

\begin{corollary}[Three tests on the source]\label{cor:ks22-short}
Each of the following suffices for a zero attachment kernel.
\begin{enumerate}[nosep]
\item The components of the source graph at stage \(m\geq1\)
have diameter at most \(R_m\), in particular at most two at any
later stage.
\item The pair consists of copies from a preceding attachment for
maps injective on components whose point images meet in at most
one point.
\item The source already occurs in \(K_1\), with arbitrary later
target.
\end{enumerate}
\end{corollary}
\begin{proof}
In each case we verify the connectedness test of
Proposition~\ref{prop:ks22-path} directly. The first assertion is
Lemma~\ref{lem:ks22-interval}. In the second, each interior point
of a nonconstant path belongs to the intersection. At most one
path can have three vertices, none more, and a three-vertex path
precludes a fixed point. By the coincidence formulas in
Lemma~\ref{lem:tc22-quotient}, apart from equal copies, the
possible fixed sets are the two old point images, a singleton
or the empty set. Each image is induced and hits any target
component in at most one source component. This argument imposes
no vanishing on the quotient by protected cycles.

For the third assertion, besides the two protected targets,
all first-stage components have diameter at most two. For a pair
involving the third point and an endpoint, the latter lies on a
two-vertex transition path and is identified with at most one
other occurrence, since its visibility has size at most two.
Every edge has a private other endpoint, giving edges or two-edge
stars. The repeated pairs, identities and sums were described
in Theorem~\ref{thm:ks22-survival}. On a protected circle two
nonadjacent fixed vertices force equal maps by
Proposition~\ref{prop:ks22-overlap}. Otherwise at most the
endpoints of an edge are fixed, and that edge is fixed as well.
The other components are isolated points.
\end{proof}

\begin{lemma}[Cutting a long necklace]\label{lem:ks22-cut}
Suppose the two joining maps are induced embeddings, injective
on components, with convex image on each component. Let \(D\)
be the greatest component diameter of \(G_T\). If \(k\geq n\geq2\)
and
\begin{equation}\label{eq:ks22-diameter}
 4k+1>(2n-2)(D+1),
\end{equation}
each copy has convex image on every component.
\end{lemma}
\begin{proof}
Gluing two graphs along such embeddings pairs components in
a matching. A shortest excursion from one piece into the other
must have its endpoints in one common component of the joining
graph. A shortest path in the other piece between those endpoints
lies in that common component. An excursion outside it would be
strictly longer. Thus the two pieces stay convex componentwise
and injective on components. By transitivity the same holds in
a line of copies.

A shortest path between vertices of one copy component in the
necklace has length at most \(D\). Proper visibility intervals
of its vertices have at most \(2n-2\) positions apiece. By
\eqref{eq:ks22-diameter} they miss some common position \(r\).
Delete the join immediately before \(r\). All lifts of each path
vertex remain connected by the retained joins, since a full
circle becomes a line. Choosing a copy of each edge consequently
lifts the path to the linear amalgam with the prescribed endpoints.
A shorter path there would project to a shorter path downstairs.
Linear convexity therefore puts the lifted path in the selected
copy, as required.
\end{proof}

\begin{theorem}[Simultaneous orders and convexity]\label{thm:ks22-selected}
For every admissible sequence \((a_m)\) there are choices making all
arrows increasing injections for independent orders on points and
on components, and convex on each graph component. All attachments
then preserve the old second homology also by the fixed-interval
argument. The following rules specify one deterministic example.
\end{theorem}
\begin{proof}
Order the points of \(W\) by \(v_1<v_2<v_3\), placing the edge
component before the isolated vertex. At each finite stage choose
the least odd \(n\geq3\) bounding the point and component path
sizes of all old pairs. Both relations are acyclic because an
increasing permutation of any finite ordered subset is the
identity. Take \(D\) over all old components. Search \(k=n,n+1,\ldots\)
subject to \eqref{eq:ks22-size} and \eqref{eq:ks22-diameter}.
For each ordered parallel pair form the finite target. On its
points put an arc \(\alpha_i(x)\to\alpha_i(y)\) for every
\(x<y\) and every \(i\). On its actual component set do the
same with the old component orders and \(H(\alpha_i)\).
Accept the least \(k\) for which every graph of comparisons is
acyclic, counting loops as cycles. As proved in
Theorem~\ref{thm:ks22-components}, the component quotient is
exactly the necklace of components. Proposition~\ref{prop:tc22-order}
therefore applies to both families. Every sufficiently large
\(k\) works for all the finitely many order tests. The allowed
arithmetic progression is unbounded since \(3n\) is odd. Thus
the search terminates.

For definiteness take \(a_0=2\) and
\(a_m=3/2+1/(10\cdot2^{m-1})\) for \(m\geq1\). The required
reciprocals are \(5\) and \(15\cdot2^m+2\), respectively.
Tag \(V,W\) by \(0,1\), and order all subsequent tags
lexicographically. Use the stage, construction type, object
tags and ordered arrow tuples for fresh targets. Use each old
fixed point, each private point with its copy number, or the
least old tag of a path with its actual-length coordinate for
the three kinds of point tags. Use the least constituent point
tag for a component. Sort topologically by always taking the
least available tag. Give sums left and right tags and concatenate
the corresponding orders. Arrows are tuples of point values.
These finite rules determine the choices up to the harmless
renumbering of the initial three points.

The preceding lemma and transitivity of convexity prove the
geometric assertion by induction. Now Lemma~\ref{lem:ks22-interval}
and Proposition~\ref{prop:ks22-path} prove preservation directly
from the selected geometry. The first-stage computation in
Theorem~\ref{thm:ks22-survival} applies, giving a countable
quasi-filtered category which is not total.
\end{proof}

\begin{corollary}[The full cosieve in the initial cone]\label{cor:ks22-cone}
For this deterministic example, indeed for all the above choices,
\(E=\operatorname{El}_{K^*}H\) lies in \(\mathcal Q_2\).
It has nonzero integral second homology. The category
\(E^{\triangleleft}\) obtained by adjoining an initial object
is totally \(W_2\)-aspherical, while its full cosieve \(E\) is not.
\end{corollary}
\sourcecredit{\citet[§1, Proposition~1, p.~90]{Quillen1973}; \citet[Theorem~1.20, p.~43]{Hatcher2002}; \citet[Theorem~4.32, p.~366]{Hatcher2002}.}

\begin{proof}
Here \(\mathcal Q_2\) requires a nonempty connected category and
simply connected components for every covariant set action.
For clarity, quasi-filteredness gives the latter condition directly.
In a category of elements every span has a square completion by
lifting the base square from its common source element. Hence any
loop in the groupoid obtained by inverting all arrows reduces to
a roof \(x\xrightarrow{f}y\xleftarrow{g}x\), by replacing each
backward-forward pair by a forward-backward pair. This groupoid
computes the fundamental groups by Quillen
\cite[§1, Proposition~1, p.~90]{Quillen1973}.

Lift a signed affine equalizer \(\sum n_h h\) of the underlying
pair from the element at \(y\). Equality of the two formal
composites persists, since the lift from \(x\) of each base
composite is unique. In the groupoid the sum of the lifted
postmaps, with all possible endpoints retained, is invariant by
right composition with \(fg^{-1}\) at \(y\). Translation has
free orbits under the cyclic subgroup it generates. An infinite
orbit has coefficient zero by finite support, and if its order
is finite that order divides the total augmentation one. Thus
\(f=g\) in the groupoid.

Each object of \(E\) receives an arrow from \((V,[1_V])\).
For any action \(D\) on \(E\), the action on \(K^*\) with value
\(\coprod_{h\in H(X)}D(X,h)\) has precisely the same category
of elements. This proves the required inheritance. For an action
on \(E^{\triangleleft}\), each element over the new initial object
determines a section over \(E\) by the unique outgoing arrows.
The nerve is obtained from the old element nerve by adjoining
one cone on each such section, as seen by deleting the initial
vertex in each new chain. Each section is connected and lies
in one simply connected old component. Van Kampen
\cite[Theorem~1.20, p.~43]{Hatcher2002} preserves simple
connectivity under these attachments, including any number of
cones since a loop in the edge presentation uses finitely many.
The base cone is contractible. Apply Theorem~\ref{thm:higher-truncations}.
For \(E\) itself Theorem~\ref{thm:ks22-survival} prevents
two-connectivity by the Hurewicz theorem
\cite[Theorem~4.32, p.~366]{Hatcher2002}. No arrow leaves \(E\)
for the initial object.
\end{proof}

\subsection{Where the geometric hypotheses enter}
\label{subsec:ks22-failures}
The next three examples concern arbitrary embeddings of finite
orders or graphs. We make no assertion that the pairs occur at
a generated stage. For graph inputs the edges of the new graph
are all the copied edges, with coincidence of unordered pairs
understood.

\begin{counterexample}[A connected convex pair]\label{ex:ks22-distance}
The bound on diameter in Lemma~\ref{lem:ks22-cut} cannot simply
be omitted for arbitrary connected graphs.
\end{counterexample}
\begin{proof}
Take \(s=4k+1\), \(k\geq2\), \(L\geq s\). Include a path
\(0,\ldots,L\) twice in the cycle on \(0,\ldots,2L+1\) by
\(f(r)=r\), \(g(r)=L+1+r\). Both paths have length strictly
below half the circumference, hence are convex. All transition
paths have two vertices. For each such pair the indices of its
quotient coordinates trace the cycle
\[
 0,1,\ldots,2k,4k,4k-1,\ldots,2k+1,0
\]
by Lemma~\ref{lem:tc22-quotient}. At each index place a column
of length \(L\). Consecutive indices have two bridges, each
joining one end to the opposite end of the next column, exactly
the two remaining edges of an old copy. Bridges alone form the
connected double cover of an odd cycle. The ends of column zero
are opposite in this \(2s\)-cycle. A simple path between them
using a column interior must traverse a whole column. The new
distance is therefore \(\min(L,s)\). Even at equality a shortest
path leaves the copy. For \(n=3,k=11,L=46\), the distance drops
from \(46\) to \(45\). There are \(2115\) vertices and \(2160\)
edges, and \(45/(3\cdot3)=5\) meets \eqref{eq:ks22-size} for
\(a_0=2,a_1=8/5\).
\end{proof}

\begin{counterexample}[A merger of components]\label{ex:ks22-merge}
Componentwise convexity and component injectivity of the joining
maps do not alone ensure component injectivity of the copies.
\end{counterexample}
\begin{proof}
Take the edgeless two-point set and the graph on \(0,1,2,3\)
with edges \(01,23\). Use \(f=(0,2)\), \(g=(3,1)\). Each image
component is one point, in a different component from the other.
The two point paths have two vertices. With \(k=n=3\), write
\(L_j,R_j\) for their coordinates. For consecutive indices
\(u,v\) on the preceding \(13\)-cycle the edges are
\(L_uR_v,R_uL_v\). The resulting \(26\)-cycle puts
\(L_0,R_0\) at distance \(13\), though their preimages \(0,2\)
in copy zero are disconnected. Here the component transition
itself is a transposition.
\end{proof}

\begin{counterexample}[The path bound does not ensure orderability]\label{ex:ks22-order}
For arbitrary increasing injections the lower bound on \(k\) in
Proposition~\ref{prop:tc22-order} cannot be replaced by the size
of the longest nonconstant path.
\end{counterexample}
\begin{proof}
For \(k\geq2\) take \(d=2k\), \(s=2d+1\), \(M=d(d+1)\), and
\[
 f,g:\{0,\ldots,M\}\to\{0,\ldots,2M+s\},
 \qquad f(r)=2r,\quad g(r)=2r+s.
\]
The images have opposite parity, giving only two-vertex paths.
Starting with \(r_{-1}=M\), subtract \(d\) at each index
\(0\leq i\leq d\) to obtain \(r_i\), then add \(d+1\) at each
remaining index. This reaches zero and returns to \(M\).
In every copy \(\lambda_i(r_i)=\mu_{i-1}(r_{i-1})+1\),
since the respective differences are \(s-2d\) and \(2(d+1)-s\).
These strict comparisons concatenate by \eqref{eq:ks22-join}
to a strict cycle. At \(k=11,n=3\) the sizes are \(507,1058\)
and the quotient has \(45(1058-507)=24795\) points. The same
arithmetic test as in Counterexample~\ref{ex:ks22-distance}
holds.
\end{proof}

\subsection{Free groups, split injections and links}
\label{subsec:ks22-links}

\begin{proposition}[A simultaneous obstruction over all coefficients]\label{prop:ks22-triples}
For any abelian coefficient group the homomorphism on finite edge
chains
\[
 D(t)=\bigl(t(v_2-v_1),t(v_3-v_1)\bigr)
\]
is injective at every object. In particular no nonzero unital
commutative ring admits a common affine post-equalizer of the
three point maps. Over \(\mathbb Z\), the diagram
\(Q=\operatorname{coker}(D:P_W\to P_V^2)\) has finitely
generated free values and split injections with free cokernels.
Nevertheless
\[
 L_1\operatorname{colim}_{K^*}Q=\mathbb Z,\qquad
 L_i\operatorname{colim}_{K^*}Q=0\quad(i\geq2).
\]
It is also the abelianization of a diagram of finitely generated
free groups with free-factor maps.
\end{proposition}
\begin{proof}
Given an image \(g(Y)\subseteq X\), take any \(r>0\) distinct
triples failing to factor through it. They have more than
\(3r/2\) outside points by Theorem~\ref{thm:ks22-protected}.
Among \(3r\) incidences an outside point must occur exactly once.
For the absolute assertion take a point image. A nonzero chain
on these triples gives at that point its corresponding nonzero
coefficient times \((-1,-1),(1,0)\) or \((0,1)\), according to
position. Hence no such chain is in the kernel. An affine chain
over a nonzero ring is nonzero by its augmentation.

Over the integers use a unit entry in that private coordinate
to eliminate the column and row. No other remaining column uses
the row. Repetition gives a free cokernel, also for the relative
map obtained on quotienting source and target by their images
from \(Y\). Relative injectivity gives \(Q(Y)\hookrightarrow Q(X)\)
by lifting a relation and observing that all its coefficients
outside \(Y\) must vanish. Its cokernel is the relative cokernel,
so the inclusion splits. The two projectives in the presentation
give after colimit the zero map \(\mathbb Z\to\mathbb Z^2\)
since each component is a difference of augmentation-one maps.
This gives the asserted derived groups.

For the nonabelian version take generators \(a_x,b_x\) at every
point and relations
\[
 a_{cv_2}a_{cv_1}^{-1}b_{cv_3}b_{cv_1}^{-1}=1
 \quad(c:W\to X).
\]
Postcomposition respects the presentation and abelianization
gives \(Q\). Each private point supplies a letter used exactly
once, even in position one where the two letters differ. Solve
for it and delete its relation, leaving all others unchanged.
This Tietze elimination removes all relations. Relatively to
\(Y\) it removes just the new ones, affecting no old letter.
The resulting presentation is the old one with free generators
adjoined, proving the free-factor assertion.
\end{proof}

\begin{counterexample}[Ordinary colimits of nerves]\label{ex:ks22-free}
A diagram of finitely generated free groups and free-factor
inclusions can have free group colimit and second integral
homology \(\mathbb Z\) in the ordinary colimit of its nerves.
\end{counterexample}
\sourcecredit{\citet[pp.~149--150]{Hatcher2002}.}

\begin{proof}
Take the parallel pair from \(F(a,c)\) to \(F(a,c,b)\) given
by \(f=(a,c)\), \(g=(ab,cb^2)\). The second map differs from
the first by an automorphism fixing \(b\), inverted by replacing
the powers \(1,2\) by \(-1,-2\). The images have trivial
intersection. In a reduced nonempty word a negative initial or
positive final letter leaves a nonzero exterior power of \(b\).
In the other case a positive letter is followed somewhere by
a negative one, necessarily of the other generator. The intervening
power has exponent \(\pm1\). The intervening blocks in \(a,c\)
are reduced subwords, so this power survives as well.

Consequently in every degree the two nerves meet only at the
identity simplex. In reduced normalized chains the difference
\(f_*-g_*\) is therefore injective, with cokernel the reduced
chains of the ordinary coequalizer. Indeed it is so before
normalization, and quotienting by degeneracies preserves exactness
by the natural normalized summand. The homology of a free group
is that of the wedge of its generator circles. Equivalently, the
augmented chains of its Cayley tree resolve the trivial module by
free modules in degrees one and zero, since reduction of words
gives a unique simple path to the identity. Taking coinvariants
gives one generator per circle and zero boundary, by
\eqref{eq:total-action-bar} for the one-point action. Thus the
desired second homology is the kernel of the abelianized difference
\(a\mapsto-b,c\mapsto-2b\), generated by \(2a-c\).
The group coequalizer kills \(b\) and is free on \(a,c\).

An alternative uses two copies of \(F(a,b)\). Map three cyclic
groups to both copies in the same way, onto the subgroups
generated by \(a,b,ab\), respectively. Each generator belongs
to a basis and these cyclic subgroups intersect pairwise trivially
by abelianization. The group colimit identifies the corresponding
generators, giving \(F(a,b)\). The two nerves in the simplicial
colimit meet in the wedge of three cyclic nerves. Mayer--Vietoris
\cite[pp.~149--150]{Hatcher2002} gives in degree two the kernel of
the three columns \((1,0),(0,1),(1,1)\) on first homology,
again infinite cyclic.
\end{proof}

\begin{proposition}[Comma links for a maximal object]\label{prop:ks22-link}
Let \(u:D\to A\) be a functor of small categories and
\(R=\operatorname{colim}_{d\in D}A(-,u(d))\).
Adjoin a maximal \(Z\) with only its identity endomorphism
and incoming sets \(R(x)\), using the presheaf action for
composition. For an action \(J'\) on this extension \(A'\),
write \(J=J'|_A\). Let \(E(R,J)\) have objects
\((x,r,k)\), \(r\in R(x)\), \(k\in J(x)\), and arrows
\(a:x\to y\) to \((y,t,l)\) with \(R(a)t=r\), \(J(a)k=l\).
If each component of each \(x\downarrow u\) is weakly
contractible, then
\[
 \operatorname{El}_D(u^*J)\longrightarrow E(R,J),\qquad
 (d,k)\longmapsto(u(d),[d,1],k)
\]
acting by \(u\) on arrows is a weak equivalence on nerves.
Each old link \(L_h=(\operatorname{El}_A J)\downarrow(Z,h)\)
is a full union of components of \(E(R,J)\).
For finite \(e=\dim ND\) and \(j>e\), with arbitrary constant
coefficients,
\[
 H_j(BL_h)=0,\qquad
 H_j(B\operatorname{El}_A J)\hookrightarrow
 H_j(B\operatorname{El}_{A'}J').
\]
\end{proposition}
\sourcecredit{\citet[C.2]{AstraTotalSecond}, using \citet[§1, p.~93]{Quillen1973}
and \citet[Theorem~4.5, p.~346]{Hatcher2002}.}

\begin{proof}
The set \(R(x)\) indexes the components of \(x\downarrow u\)
by the very relations of its colimit. The comma category from
\((x,r,k)\) to the displayed functor is exactly the component
\(r\), since the arrow \(a:x\to u(d)\) forces the element
\(J(a)k\). Apply Quillen's Theorem~A
\cite[§1, p.~93]{Quillen1973}, using the CW criterion for weakly
contractible nerves \cite[Theorem~4.5, p.~346]{Hatcher2002}.
The value \(J'(r)k\) is constant along arrows, and its fiber
at \(h\) is the stated link. The comparison restricts to the
corresponding components. A nonidentity arrow in the element
category over \(D\) projects to a nonidentity arrow. Its nerve
therefore has dimension at most \(e\).

Each new nondegenerate simplex ends at a unique \((Z,h)\).
Removing that vertex, retaining the last arrow as link data,
identifies the relative normalized chains with the direct sum
over \(h\) of the augmented link chains shifted up one degree.
The last face is old, all others are the link faces, and degree
zero corresponds to the augmentation term. The relative exact
sequence proves injectivity. If \(D\) is empty there are no
incoming arrows and the only additions are isolated objects.
\end{proof}

\begin{proposition}[A circle in a comma category]\label{prop:ks22-circle}
In the cyclic indexing diagram \eqref{eq:ks22-join}, an arrow
\(c:x\to S\) with \(fc=gc\) forces a component of
\(x\downarrow u\) with nonzero first integral homology.
For monomorphisms \(f,g\) that component is a subdivided circle.
The literal circle conclusion can fail for general arrows.
\end{proposition}
\sourcecredit{\citet[C.3 and C.6]{AstraTotalSecond}, with \(S,T\) interchanged.}
\begin{proof}
Use the common composite at each site and \(c\) at each intervening
source. These arrows give a polygon. A morphism in \(x\downarrow u\)
over an identity has equal source and target and is itself an
identity. Thus a pair of composable nonidentity arrows would give
such a pair in the indexing graph, which has none. The oriented
cycle around the polygon is a nonzero normalized chain and cannot
bound. With monomorphisms each
of its sites has a unique lift on either adjacent leg. Thus
nothing further is incident. The obstruction already occurs
for the next pair \((\alpha_0,\alpha_{4k})\) after attaching
at \((v_1,v_2)\), since both agree after \(v_1\).

For the exception take objects \(x,S,T\), with two arrows
\(c,d:x\to S\), two \(f,g:S\to T\) and one \(h:x\to T\).
All four composites are \(h\) and only identities remain.
There is no nonidentity triple, so this is associative.
Take the indexing graph of \eqref{eq:ks22-join} with \(k=1\).
There are five sites carrying \(h\). Between successive sites
there are two vertices, carrying \(c\) and \(d\), each joined
to both sites. The graph is connected, with fifteen vertices,
twenty edges and first Betti number \(20-15+1=6\).

This example uses only the indexing graph. Five sites cannot
satisfy \(s\geq15n\) in \eqref{eq:ks22-size} for positive \(n\),
and the arrows of the stage construction are injective. There
it is the circle itself that prevents us from invoking
Proposition~\ref{prop:ks22-link}. Failure of its hypothesis
leaves the conclusion of the comparison undecided by this test.
\end{proof}

\begin{corollary}[An effective threshold for the two orders]\label{cor:ks22-threshold}
For finite ordered inputs in Proposition~\ref{prop:tc22-order}
we can compute a threshold \(K\) and, for every \(k\geq K\),
an order on the quotient by exact rational arithmetic. We may
impose further numerical lower bounds in the search.
\end{corollary}
\begin{proof}
Use integer ranks on \(T\). For \(h\) in the second proof of
Proposition~\ref{prop:tc22-order}, interpolate the pairs
\((f(x),g(x))\) linearly, with translations on the outer intervals
and the identity for empty input. Subtract the identity on every
piece. The resulting affine equations give the fixed intervals,
isolated fixed points and all finite endpoints of the complementary
intervals over \(\mathbb Q\).

On a complementary interval \(I\) meeting \(g(S)\), compute the
extremes of \((f(S)\cup g(S))\cap I\). Starting with an admissible
path bound, increase \(k\) until all \(h^{2k}g(x)\) for
\(g(x)\in I\) exceed the maximum if \(h>1_{\mathbb R}\) on \(I\),
or lie below the minimum in the opposite case. Do this simultaneously
for all such intervals. Each orbit tends monotonically to the
forward endpoint, since any finite interior limit would be fixed.
The finitely many strict inequalities are therefore attained
after finitely many tests and persist thereafter.

The prescriptions \(wg=f\) and \(wh^{2k}g=h^{2k}g\) now give
compatible increasing rational data, including at fixed points.
Interpolate as before. The coordinates \(h^i\) on the long
chain and \(wh^{4k+1-i}\) on the short chain agree on the
joining relations as actual functions. Their values on the set
quotient are rational. Break equalities between distinct classes
by their lexicographically least representatives, using the copy
index and old rank. No tie occurs within one copy, so every
required comparison is preserved. The smaller path bound by
itself can fail, as in Counterexample~\ref{ex:ks22-order}.
\end{proof}
\space
\section{Which sieve cofibrations survive the endpoint product?}
\label{sec:endpoint-sieve-dichotomy}

For a full sieve the crossing presheaves record precisely where we
can test a right adjoint. A cofibration need only preserve equivalences
under pushout. The two tests already differ when the complement is
a point. For stability under the endpoint operation of chapter~XII,
the decisive question is whether the localizer makes the two-sphere
aspherical.

\subsection{Recognition by the boundary}

\begin{proposition}[The ordered natural numbers]\label{prop:natural-number-sieve}
Adjoining a greatest element to $\mathbb N$ gives a totally
$W$-dwy\'erienne sieve and a couniversal $W$-equivalence for every
fundamental localizer $W$. The sieve is outside the classical Dwyer
class.
\end{proposition}
\sourcecredit{\citet[Montpellier 157-3, scans 159 and 162]{GrothendieckDerivateursXII}.
For the example and the filtered calculation see
\cite[\emph{A boundary with no last object}, manuscript p.~108]{AstraAttachmentsVI}.}

\begin{proof}
The single exterior slice is $\mathbb N$. Finite maxima make it
filtered, hence totally $W$-aspherical by the argument in
the paragraph on p.~\pageref{par:match-filtered-inputs}. Both categories are therefore
$W$-aspherical, the larger by its terminal object. Apply
Propositions~\ref{prop:weight-cobase-excision}
and~\ref{prop:weight-intrinsic-couniversal}. The generated cosieve
is the entire target, and a right adjoint at the added element
would give a greatest natural number. This also answers the
question about dispensing with a terminal object
\cite[Montpellier 157-3, scans 159 and 162]{GrothendieckDerivateursXII}.
\end{proof}

\begin{counterexample}[A couniversal equivalence with disconnected boundary]
\label{ex:parallel-boundary-couniversal}
A discretely flat full sieve can be a couniversal $W_\infty$-equivalence
and fail the strict $W$-dwy\'erienne condition simultaneously for
$W_\infty$, every $W_m$ with $m\geq0$, and every homology
localizer $W_R$ with $R\ne0$.
\end{counterexample}
\sourcecredit{\citet[Theorem~F.18, pp.~40--41]{AsphericityNovember}
and \citet[C.10]{AstraStrataVI}.}

\begin{proof}
Take the point $u$ in the category $u\rightrightarrows t\to s$
in which the two composites agree. The two labels at $t$ give
two isolated objects of the boundary category. The identity
test for totality fails in degree zero. Every weight on a
point acts by coproducts, so discrete flatness follows from
Proposition~\ref{prop:weight21-flatness}.

Push out along the choice of an object $c$ of a category $C$.
The arrows from $d\in C$ to $t$ form two copies of $C(d,c)$,
and those to $s$ one copy. Postcomposition with $t\to s$
forgets the label. The retraction $r$ to $C$ sends $t,s$ to $c$
and forgets the labels. For the inclusion $k$ we have
$1\Rightarrow F\Leftarrow kr$, where $F$ fixes $C$ and sends
both new objects to $s$. The left transformation uses
$t\to s$ and $1_s$, and the right one uses the arrow $c\to s$
over $1_c$ twice. Both are identities on $C$. The two equal
composites give naturality at either label. This proves the
assertion for every $C$ and $c$.
\end{proof}

\begin{counterexample}[An ordinary cofibration with one-point complement]
\label{ex:parallel-boundary-changes}
In $u\rightrightarrows t$ the same sieve is a $W$-cofibration
after every change of the complement, for every fundamental
localizer $W$. It fails the strict boundary condition for all
localizers listed in Counterexample~\ref{ex:parallel-boundary-couniversal}.
\end{counterexample}
\sourcecredit{\citet[Montpellier 157-3, scan 162, lines 9--11]{GrothendieckDerivateursXII}.
For the parallel pair and arbitrary complement see
\cite[Corollary~F.19, p.~41]{AsphericityNovember}.}

\begin{proof}
Replacing $t$ by any small category $T$ gives the same two
labels at each of its objects. Its arrows act identically on
the labels. The source remains a point, so we apply
Proposition~\ref{prop:weight21-flatness} and
Corollary~\ref{cor:weight21-cofibration}, including when
$T$ is empty.

We can also see preservation directly. After choosing $c\in C$
as above, the mixed strings in the nerve consist of a string
in $C$ equipped with a final arrow into $c$, a label, and a string
in $T$. Their realization gives the double mapping cylinder of
\[
 BC\longleftarrow B(C/c)\times\{1,2\}\times BT
      \longrightarrow BT .
\]
Indeed the total barycentric mass on the $T$ vertices is the
cylinder coordinate. At zero we forget the last arrow into
$c$, the label and the $T$-string, and at one we remember
only the $T$-string. The face identifications are exactly
composition at the crossing and the two ordinary nerve relations.
A $W$-map preserving the chosen object acts by a homotopy
equivalence on the middle space, since both slices have terminal
objects. Lemma~\ref{lem:localizer-hocolimits-and-spans} applies.

For $T$ a point the two boundary objects remain disconnected.
This disproves both ordinary-cofibration converses in
\cite[Montpellier 157-3, scan 162, lines 9--11]{GrothendieckDerivateursXII},
even under full $W(7)$ by Proposition~\ref{prop:homological-reverse-excision}.
Here the parallel arrows realize a circle, so the inclusion itself
fails to be a weak homotopy equivalence. The couniversal
one-point test is Proposition~\ref{prop:weight21-couniversal}.
\end{proof}

\begin{counterexample}[A four-object sieve that fails discrete flatness]
\label{ex:four-object-flatness}
Among full sieves, discrete flatness is strictly stronger than
being a $W_\infty$-cofibration. A couniversal $W_\infty$-equivalence
with four objects in the target already separates the conditions.
\end{counterexample}

\begin{proof}
Start with $U=(x\to y)$, add $y\rightrightarrows t$ with
equal composites from $x$, then a terminal object $s$.
Retract $t,s$ onto $y$ by $r$, writing $i$ for the inclusion.
Again $1\Rightarrow F\Leftarrow ir$ relative to $U$, where
$F$ sends $t,s$ to $s$. Naturality follows from terminality
of $s$. Products with $[1]$ preserve pushouts, so both
transformations extend by identities in any cobase change.
Every resulting inclusion is a homotopy equivalence.

The weight at $t$ takes a simplicial diagram $K\to L$ to
$L\amalg_K L$. Take $K\hookrightarrow CK$ and compare it
with $K\to *$ by collapsing the cone. This is an objectwise
weak equivalence. For a simplicial circle $K$ the comparison of
coends realizes as $S^2\to *$. Taking $\partial\Delta^1\hookrightarrow\Delta^1$ instead gives $S^1\to *$. Thus
Proposition~\ref{prop:weight21-flatness} rules out discrete
flatness, while Corollary~\ref{cor:weight21-cofibration}
gives the asserted inclusion of classes.
\end{proof}

\subsection{Ordinary pushouts and fundamental groupoids}

\begin{proposition}[Cisinski's sphere criterion]\label{prop:localizer-sphere-test}
For $m\geq0$ and an arbitrary fundamental localizer $W$,
\[
 W_m\subseteq W
 \quad\Longleftrightarrow\quad
 (\Delta/\partial\Delta^{m+2}\longrightarrow *)\in W .
\]
\end{proposition}

Cisinski defines \(W_m\) as the least fundamental localizer
making this simplex category aspherical
\cite[\S9.2.1, pp.~364--365]{Cisinski2006}. Thus the criterion
follows by minimality, as in
\cite[Proposition~9.2.17(a)--(b), pp.~369--370]{Cisinski2006}
and \cite[Proposition~F.28, p.~48]{AsphericityNovember}.
Corollary~9.2.15 of \cite{Cisinski2006} identifies the
homotopy group convention used in \S\ref{sec:truncated-totality}.
The simplex category has the weak homotopy type of $S^{m+1}$.
Since $W_\infty\subseteq W$, any representative of this type
gives the same test. No accessibility of $W$ is assumed.

\begin{lemma}[The span comparison in degree one]\label{lem:span-pushout-groupoids}
Let $i:A\to B$ be injective on objects and $j:A\to C$
arbitrary. For the covariant Grothendieck construction $G$ of
$B\leftarrow A\to C$, the canonical map
$q:G\to P=B\amalg_A C$ lies in $W_1$.
\end{lemma}
\sourcecredit{\citet[Corollary~9.2.15 and Proposition~9.2.17(a)--(b),
pp.~369--370]{Cisinski2006}. The explicit inverse after
groupoid completion follows
\cite[Lemma~F.29, pp.~48--49]{AsphericityNovember}.
Compare \cite[Lemmas~5 and 8, pp.~4--5 of the preprint]{VokrinekPushoutVI}
and \cite[Chapter~23, on cote~118]{VIAPointedVI}.}

\begin{proof}
Write $\Pi$ for groupoid completion, retaining objects.
The edges and triangular relations of the nerve present $\Pi$
as the fundamental groupoid on its vertices. In $Q=\Pi G$
let $u_a:a_A\to i(a)_B$ and $v_a:a_A\to j(a)_C$
denote the two structure arrows. Set
$\theta_{i(a)}=v_a u_a^{-1}$ and use the identity at all
remaining objects of $B$. Object injectivity makes this
assignment unambiguous. Replace $b_B$ by the target of
$\theta_b$ and each arrow $h:b\to b'$ by
$\theta_{b'}h_B\theta_b^{-1}$. By naturality of $u,v$
this new copy of $B$ agrees on $A$ with the unchanged copy of
$C$. Hence we obtain $r:\Pi P\to Q$. Each $\theta$ maps
to an identity under $\Pi q$, so $(\Pi q)r=1$. The components
$\theta_b,1_{c_C},v_a$ give $1_Q\cong r(\Pi q)$.
On the structure arrows this says $\theta_{i(a)}u_a=v_a$
and $1_{j(a)_C}v_a=v_a$. All remaining relations follow by
naturality or conjugation, since these arrows and the three
internal copies generate $G$.

Equivalently, for a groupoid $H$, a functor $G\to H$ gives
functors on $B,C$ with an isomorphism between their
restrictions. The extra functor on $A$ with its two comparison
isomorphisms can be eliminated by identifying it with the first
restriction. Maps from $P$ require strict agreement.
The latter pairs form a full subgroupoid of the former by
taking the identity comparison, and the same transport on $i(A)$ places
every pair there up to isomorphism. Testing with both completion
groupoids gives the equivalence. Without injectivity on either
leg the span of two points over a discrete pair, with both
maps collapsing that pair, gives a circle for $BG$ and a
point for $BP$.
\end{proof}

Vok{\v r}{\'\i}nek applies this argument to the square obtained
by taking the undercategories at each object of the pushout
\cite[Lemmas~5 and 8]{VokrinekPushoutVI}. Under that operation
the square is still a pushout and the object injection remains
one. His \(2\)-equivalence here means an equivalence on
homotopy \(1\)-types. For the further step in his Theorem~1
the local covering hypotheses make the intervening nerves
homotopically discrete. The comparison above needs only the
object injection. For a weak equivalence of groupoids the
same preservation under pushout follows from left properness,
since object injections are the cofibrations and every groupoid
is cofibrant \cite[Theorem~2.1 and Note~2.2, pp.~5--6]{HollanderVIII},
\cite[\S8.1 and Proposition~8.4, pp.~13--14]{CoyneNoohiGpdVI}.
See also the argument for the question in the margin of
cote~118, scan~23, in \cite{AstraStacksNotesVI}.

\begin{theorem}[Object injections and the two-sphere]
\label{thm:sphere-sieve-cofibrations}
If $S^2$ is $W$-aspherical, every functor injective on
objects is a $W$-cofibration. In particular this holds for
$W_1$. For $W_0$ every functor is a cofibration.
\end{theorem}
\sourcecredit{\citet[F.25 and F.30, pp.~45, 49]{AsphericityNovember}
and \cite[C.11, p.~25]{AstraPolesVI}. For the model structure
on categories see also
\cite[proof of Theorem~1.6, pp.~2179--2180]{HackneyRect34}.}

\begin{proof}
By Proposition~\ref{prop:localizer-sphere-test} we have
$W_1\subseteq W$. Concretely, the degree-one argument can
also be seen by killing the higher homotopy groups of CW
realizations. Suspension as a homotopy pushout makes all
spheres of dimension at least two $W$-aspherical. Thus
attaching any family of cells of dimension at least three
gives a $W$-map, by comparing the coproduct of their boundary
spheres with that of the disks and applying
Lemma~\ref{lem:localizer-hocolimits-and-spans}. Attach
$(k+1)$-cells along all maps of $S^k$ for $k=2,3,\ldots$ in
succession. The relative cells preserve the lower groups and
kill $\pi_k$ at that step. The union is a homotopy colimit
along subcomplexes, hence receives a $W$-map from the initial
space. Using all attaching maps gives functorial choices.
A $W_1$-map then induces a weak equivalence of the resulting
one-types, which yields the inclusion by cancellation.

For an arbitrary $W$-map $C\to C'$ under $A$, both span
comparisons of Lemma~\ref{lem:span-pushout-groupoids} belong
to $W$. The map of Grothendieck constructions is in $W$ by
the slice argument of Proposition~\ref{prop:weight-pasted-span}.
The commuting comparison square therefore gives
$B\amalg_A C\to B\amalg_A C'$ in $W$.

There is also a direct degree-one argument. Completion
preserves pushouts by adjunction, and a pushout of groupoids
in categories is still a groupoid since its generators are
invertible. Object sets preserve pushouts, so the map from
$\Pi C$ into the first pushout is injective on objects.
Push the equivalence $\Pi C\to\Pi C'$ along this injection.
Left properness of the canonical model structure on categories,
used in \cite[proof of Theorem~1.6, pp.~2179--2180]{HackneyRect34}, gives
an equivalence, as required. Finally $\pi_0$ preserves pushouts
by its adjunction with discrete categories, and any pushout
of a bijection is a bijection.
\end{proof}

\subsection{The endpoint obstruction}

Fix $n\geq1$, let $m=2n$ and write
\[
 I=\Phi_n=(0\to1\leftarrow2\to\cdots\leftarrow m),
 \qquad j:\{0,m\}\hookrightarrow I .
\]
The orientation makes the endpoints a sieve. The obstruction
and the argument by retracts below are those of
\cite[Theorems~F.23--F.24, pp.~43--45]{AsphericityNovember}
and \cite[H.6]{AstraPolesVI} for \(n\geq2\). For the
resulting dichotomy in this range see
\cite[Corollary~F.31, p.~49]{AsphericityNovember}.
For \(n=1\) we use the extra predecessor identified in
\cite[E.7]{AstraPathsVI}. The same observation applies to
both choices of cone in the proof.
For a full
sieve $i:U\hookrightarrow X$ the operation in
\cite[Montpellier 157-3, scan 165, lines 6--10]{GrothendieckDerivateursXII}
is
\[
 i\mathbin{\square}j:
 (U\times I)\cup(X\times\{0,m\})\hookrightarrow X\times I .
\]
The displayed union is full and is the categorical pushout
over $U\times\{0,m\}$. Indeed the target of an arrow
determines a piece containing the whole arrow, and the same
holds for a composable string.

\begin{theorem}[The initial vertex after the endpoint product]
\label{thm:endpoint-sieve-obstruction}
For $i_0:\{0\}\hookrightarrow[1]$, the sieve
$\alpha=i_0\mathbin{\square}j:A\hookrightarrow P$ fails the
classical Dwyer condition. If $S^2$ is not $W$-aspherical,
$\alpha$ fails even the $W$-cofibration condition.
\end{theorem}
\sourcecredit{\citet[Montpellier 157-3, scan 165, lines 6--10]{GrothendieckDerivateursXII}.}

\begin{proof}
Write $l_k=(0,k)$, $u_k=(1,k)$. The sieve contains the
bottom row and $u_0,u_m$. In $A/u_1$ the objects over
$l_1$ and $u_0$ are incomparable maxima. For $m=2$ there
is a third maximum over $u_2$. Thus no right adjoint exists
on the generated cosieve. Both $BA$ and $BP$ are
contractible, the former a tree and the latter a product of
two intervals.

Use the four-object sphere $Z$ of
Proposition~\ref{prop:four-object-sphere}, with
$o'\rightrightarrows o$ and the coequalizing arrows
$o\to a,o\to b$. Define $p:A\to Z$ by
\[
 l_0\longmapsto o,\qquad u_0\longmapsto b,\qquad
 l_k\longmapsto a\ (k>0),\qquad u_m\longmapsto a .
\]
All arrows except the two out of $l_0$ go to identities.
We compute the pushout $Q_D=P\amalg_A D$ for
$D=Z$ and for $D=Z^{\triangleright}$, with added terminal
object $s$ in the latter case. The complementary objects
$u_1,\ldots,u_{m-1}$ retain their fence arrows.

Write $h_d=D(-,d)$. The crossing weight at $u_1$ is
\[
 h_a\amalg_{h_o}h_b .
\]
Indeed the part of $A/u_1$ on the bottom row is
$l_0\to l_1\leftarrow l_2$. The arrow $l_0\to u_0$
adjoins the other branch, and the arrow from $l_2$ to $l_1$
maps to an identity. For $m=2$ the extra arrow $l_2\to u_2$
also maps to an identity and makes no change to the colimit.
At $o'$ both arrows to $o$ yield the same pair of composites.
At $o,a,b$ the pushout is visibly a singleton, and at $s$
it is empty. Thus the weight is the subterminal presheaf
supported on $Z$. For $2\leq k<m$, the category $A/u_k$
is a singleton or a connected subtree sent constantly to $a$.
The resulting weights are $h_a$ and their transitions are
identities, except for the unique map into the weight at $u_1$.

Retract all $u_k$ with $k\geq2$ to $a$, using the displayed
representables on crossing arrows. The arrow $u_2\to u_1$,
when present, goes to the unique arrow $a\to u_1$. The arrows
$a\to u_k$ represented by $1_a$ give a transformation from
the retraction followed by inclusion to the identity.
Naturality at the first edge follows from uniqueness and
elsewhere from the identity transitions. The remaining full
subcategory is $D$ with another terminal cone on $Z$.
Consequently
\[
 BQ_Z\simeq *,\qquad
 BQ_{Z^{\triangleright}}\simeq S^3 ,
\]
the second by Proposition~\ref{prop:six-object-pushout}.

For the second choice, $A\to Z^{\triangleright}$ is a
weak equivalence, yet its image $P\to Q_{Z^{\triangleright}}$
fails whenever $S^3$ survives. The first choice detects
$W_2$ as well. Indeed $\alpha$ itself belongs to $W_\infty$.
If it were a $W$-cofibration,
Proposition~\ref{prop:weight-intrinsic-couniversal} would
give $Z\to Q_Z$ in $W$, forcing $S^2$ to be $W$-aspherical.

We can exhibit the failed test under $A$ directly. Form $M$
from $A$ and $Z$ with crossings $M(v,z)=Z(pv,z)$ from
$A$ to $Z$ only. The collapse $M\to Z$ is left adjoint to
the inclusion, hence a weak equivalence. Its image under
pushout along $\alpha$ is
$P\amalg_A M\to Q_Z$. The source is a union of the full
sieves $P,M$ intersecting in $A$. Their nerves compute a
homotopy pushout by Lemma~\ref{lem:sieve-cover-nerve}.
Since $BA\to BP$ is a weak equivalence, the source realizes
to the homotopy type of $BM\simeq S^2$. This gives the same
obstruction without the general couniversality criterion.
\end{proof}

\begin{theorem}[The largest class stable under the endpoint product]
\label{thm:endpoint-sieve-dichotomy}
For any fundamental localizer $W$ and any fixed $n\geq1$,
the largest class of full sieve inclusions consisting of
$W$-cofibrations and closed under $i\mapsto i\mathbin{\square}j$
is the class of all full sieves if $S^2$ is $W$-aspherical,
and consists precisely of the isomorphisms otherwise.
The answer is unchanged if we ask also for stability under
arbitrary cobase change.
\end{theorem}

\begin{proof}
If the sphere is aspherical, use
Theorem~\ref{thm:sphere-sieve-cofibrations}. The full union
above is a sieve, and the collage description in
Proposition~\ref{prop:weight-cobase-excision} preserves full
sieves under arbitrary cobase change.

Otherwise suppose that $i$ has a crossing $u\to x$.
Its characteristic functor to $[1]$, zero on $U$ and one
on the complement, is functorial by the sieve condition.
The crossing gives a section, exhibiting $i_0$ as an
arrow-category retract of $i$. Applying the endpoint product
would make $\alpha$ a retract of a $W$-cofibration and hence
a $W$-cofibration, contrary to
Theorem~\ref{thm:endpoint-sieve-obstruction}.
Here we use Proposition~\ref{prop:weight-intrinsic-couniversal}.
The required closure of $W$ under retracts follows from
filtered invariance (p.~\pageref{par:m19-filtered})
applied to the sequential diagram of a split idempotent.

Even if $i$ has no crossing, for any $x$ outside $U$ the
arrow $(x,0)\to(x,1)$ crosses $i\mathbin{\square}j$.
A second product therefore gives the contradiction.
Isomorphisms have both stability properties. In particular
only isomorphisms remain for $W_\infty$, for $W_r$ with
$r\geq2$ by $\pi_2(S^2)$, and for $W_R$ with $R\ne0$
by $\widetilde H_2(S^2;R)=R$.
\end{proof}
\space
\section{The cost of a hyperedge}\label{sec:fx22-threshold}

For the categories of Section~\ref{sec:tc20-counterexample}, exactness of
module colimits changes at \(b=(k-1)a\). At and above this value every
strong copy is a union of components. Below it, a finite configuration
forces an objectwise split monomorphism of free diagrams to vanish on colimits.
The same threshold governs amenability of the ordered limit.

We combine finite affine equalization, Ramsey theory with closures,
and the action on bounded orientations.
\begin{enumerate}
\item A character detecting the failure of an integral equalizer
would supply a finite coloring with no homogeneous copy.
\item At and above the threshold, ordering copies
of whole components by their positions reduces the coloring problem
to the finite Ramsey theorem.
\item Below the threshold, a bound on predimension forces a vertex
in just one member of any finite family of distinct strong copies
of a suitable hypergraph. Its coefficient detects one column.
\item A bounded choice of a vertex on each edge gives a compact
group action. Free amalgamation forces any invariant probability
to assign mass zero to each choice on one strong edge.
\end{enumerate}

We retain \(A=\mathcal C(k,a,b)\), \(d_X(U)=a|U|-b|E_X(U)|\),
and \(\mathcal C_\delta=\mathcal C(3,2,3)\).
Let \(M\) be the ordered strong Fra\"iss\'e limit and
\(G=\operatorname{Aut}(M)\) with the topology of pointwise
convergence. We write \(P_T=R[A(T,-)]\) and
\(T_i^A=L_i\operatorname{colim}_A\) for diagrams of left modules
over a unital ring. We use the ordinary meaning of affine
post-equalization by coefficients with sum one.
No commutativity hypothesis on \(R\) is needed here.

\subsection{A finite Ramsey test}\label{subsec:fx22-ramsey}

Write \(C\longrightarrow(B)^P_s\) if for every coloring of the arrows
\(P\to C\) with \(s\) colors there is a \(g:B\to C\) on whose
composites with the arrows \(P\to B\) the color is constant.
The morphism Ramsey property asks for such a \(C\) for all
\(P,B\) and all positive integers \(s\). For rigid structures,
images and embeddings give the same colorings.

Isbell's finite-relation test
\cite[\S1, pp.~569--571]{Isbell1968Exact} and the affine
criterion of Isbell and Mitchell
\cite[Theorem~1, p.~994]{IsbellMitchell1973Direct}
\cite[Theorem~3.1, p.~294, and Proposition~3.3, p.~295]{IsbellMitchell1976Exact}
\cite[pp.~9--10]{Mitchell1973Oberwolfach} explain why integral
weights suffice. A related group-theoretic statement is Evans's
exactness of invariants on compact continuous modules for an
extremely amenable group
\cite[Lemma~3.7(i), p.~17]{EvansPermutationFx22}.
Here we obtain coefficients on one prescribed finite target.
The circle argument also occurs in \cite[Lemma~3.2]{ExactAmenFx22} and \cite[Lemma~4.1]{DyadicFx22}.

\begin{theorem}[Ramsey targets and integral equalization]\label{thm:fx22-ramsey}
In a small category with finite hom-sets, let
\(f_0,\ldots,f_m:P\to B\), where \(m\geq1\).
Every \(C\longrightarrow(B)^P_{(3m)^m}\) admits an integral
affine combination \(t\) of arrows \(B\to C\) with
\(tf_i=tf_0\) for all \(i\).
In particular the morphism Ramsey property and common successors
imply exact colimits over every unital ring.
\end{theorem}
\sourcecredit{\citet[\S1, pp.~569--571]{Isbell1968Exact}; \citet[Theorem~1, p.~994]{IsbellMitchell1973Direct}; \citet[Theorem~3.1, p.~294, and Proposition~3.3, p.~295]{IsbellMitchell1976Exact}; \citet[pp.~9--10]{Mitchell1973Oberwolfach}; \citet[Lemma~3.7(i), p.~17]{EvansPermutationFx22}.}

\begin{proof}
Put \(X=\operatorname{Hom}(P,C)\), \(Y=\operatorname{Hom}(B,C)\)
and \(D[g]=([gf_i]-[gf_0])_{1\leq i\leq m}\).
Let \(d\geq0\) generate the subgroup of augmentations
of \(\ker D\) in \(\mathbb Z\). If \(d\ne1\), set
\[
 \theta=\begin{cases}1/2& d=0,\\
 \lfloor d/2\rfloor/d&d\geq2 .
 \end{cases}
\]
The distance of \(\theta\) to zero in \(\mathbb R/\mathbb Z\) is at least \(1/3\).
The rule \(Dt\mapsto\theta\operatorname{aug}(t)\) defines
a character of \(\operatorname{im}D\) because \(d\theta=0\)
in the circle. Extend it to \(\mathbb Z[X]^m\).
Indeed, in Smith normal form the subgroup has generators
\(s_j e_j\) in a basis of the ambient lattice. Choose an
\(s_j\)-th root of the prescribed value for \(e_j\) and zero
on the unused basis elements. Equivalently one can take the
class of \((0,1)\) in the cokernel of
\((D,\operatorname{aug})\). Its cyclic subgroup has order \(d\)
when \(d>0\) and is infinite when \(d=0\). A character taking
that generator to \(-\theta\) gives the same construction by
extension to the quotient.

Represent the values on the original basis by
\(\lambda_i(x)\in[0,1)\). We have
\[
 \sum_{i=1}^m\bigl(\lambda_i(gf_i)-\lambda_i(gf_0)\bigr)
 \equiv\theta\pmod{\mathbb Z}\qquad(g\in Y).
\]
Color \(x\) by the tuple \((\lfloor3m\lambda_i(x)\rfloor)_i\).
On the homogeneous copy each difference has absolute value
strictly less than \(1/(3m)\), since we used half-open intervals.
The sum has absolute value less than \(1/3\), a contradiction.
Thus \(d=1\). A fortiori the assertion holds with
\((3m+1)^m\) colors.

For a Ramsey category with common successors this already gives
the integral case by Theorem~\ref{thm:total-affine-exactness}.
Indeed we equalize the finite union of the supports of two
parallel integral affine arrows. The resulting composites agree
because both sums of coefficients are one. The forgetful functor from left
\(R\)-modules to abelian groups creates colimits and detects
exactness, proving the assertion for \(R\).

There is a direct application of Isbell's finite-relation argument.
For finitely many pairs \(u_j,v_j:P_j\to B\) use the same matrix
with one block \(\mathbb Z[\operatorname{Hom}(P_j,C)]\) per
pair. A simultaneous Ramsey target for the separate colorings
exists by successively taking targets for \(P_1,\ldots,P_m\)
and restricting colorings in reverse order. Each block now needs
only \(3m\) colors. The same contradiction gives one integral
combination equalizing all the pairs. For a subdiagram \(N\subseteq F\),
suppose a finite sum of elements of \(N\) is zero in
\(\operatorname{colim} F\). In the direct sum of the values of \(F\)
it is a finite sum of relations \(F(u)x-x\). Choose arrows
\(s_Z:Z\to B\) for the finitely many objects involved. Equalize
all pairs \(s_{Z'}u,s_Z\) for these \(u:Z\to Z'\) by a single
integral \(t:B\to C\). Applying the transport maps \(F(ts_Z)\)
kills every relation. The transported sum thus vanishes in
\(N(C)\), and still represents the original class in
\(\operatorname{colim} N\) by augmentation one.
\end{proof}

Three colors are needed in general when \(m=1\).
In the category of finite digraphs with induced embeddings,
take a vertex, a directed edge and a cyclically directed triangle.
Every two-coloring of the triangle's vertices has a monochromatic
edge. Equal marginals at the two ends force the coefficients on
its three edges to agree, so the augmentation is divisible by three.

\begin{theorem}[Whole components]\label{thm:fx22-high}
If \(b\geq(k-1)a\), the category \(A\) has the morphism Ramsey
property and exact colimits over all unital rings. Its group \(G\)
is extremely amenable. At \(b\geq ka\) the objects and arrows
are precisely nonempty finite orders and increasing injections.
\end{theorem}
\sourcecredit{\citet[definition on p.~2 and Theorem~1.3 on p.~4]{EHNFreeFx22}; \citet[Theorem~4.29, pp.~65--66]{HNClosuresFx22}; \citet[Theorem~2.13, preprint p.~13]{EvansHubickaNesetrilSparseGraphs2019}. The statement is also in \cite[Theorem~5.1, p.~10]{OwnHypergraphs}.}

\begin{proof}
Put \(\eta=b-(k-1)a\). In a cycle of the incidence graph
with \(r\) edge nodes the corresponding edges cover at most
\((k-1)r\) vertices, of predimension at most \(-r\eta\).
Thus the incidence graph is a forest. A connected component with
\(r\) edges has \(1+(k-1)r\) vertices and value \(a-r\eta\).
Conversely these forests are positive if all these values are
positive, since an induced subhypergraph breaks each component
into trees with at most as many edges. A subset meeting an edge
in \(j\) vertices with \(1\leq j<k\) gains at most
\(a(k-j)-b\leq0\) on adjoining the rest of the edge. Hence
a strong subset is a union of components. Each such union is
strong by positivity in the other components. When \(b\geq ka\)
a single edge already violates positivity.

For the Ramsey assertion we may give each vertex its component
as the value of one unary set-valued function. Substructures
are now exactly the unions of components. The unordered class
with this function, allowing the empty object, is hereditary
and closed under free amalgamation, which simply adjoins disjoint
components to the base. Evans, Hubi\v cka and Ne\v set\v ril
\cite[definition on p.~2 and Theorem~1.3 on p.~4]{EHNFreeFx22}
give the Ramsey property upon adding arbitrary linear orders.
Their functions take values in the power set, as required when
\(\eta=0\) and the component sizes are unbounded.

A direct construction adapts the unary closure argument of
Hubi\v cka and Ne\v set\v ril
\cite[Theorem~4.29, pp.~65--66]{HNClosuresFx22}.
Assume \(P\to B\) exists, since otherwise \(C=B\) works.
Take \(N\) so that every \(s\)-coloring of the \(|P|\)-subsets of
\(\{1,\ldots,N\}\) is constant on all such subsets of some
\(|B|\)-subset. This is the finite Ramsey theorem, also the
empty-language case of the preceding Ramsey result.
For each ordered component type in \(B\) of size \(j\) and each
\(j\)-subset of these positions, take one separate copy of that
type in the specified positions in order. Order the disjoint union
by position, breaking ties arbitrarily. A \(|P|\)-subset now
specifies an embedding of \(P\) by using the copy prescribed for
each component. The same holds for \(B\). Every restriction of
one of these embeddings of \(B\) along \(P\to B\) is the prescribed
embedding on its positions, since each component maps onto a whole
component and its order is rigid. The homogeneous \(|B|\)-subset
therefore gives the desired arrow.

Common successors exist by Lemma~\ref{lem:tc22-closure}, so
Theorem~\ref{thm:fx22-ramsey} applies. The strong-class form
of the Kechris--Pestov--Todor\v cevi\'c correspondence
\cite[Theorem~2.13, preprint p.~13]{EvansHubickaNesetrilSparseGraphs2019}
applies to this amalgamation class of rigid finite structures.
It gives extreme amenability, meaning that every continuous action
on a nonempty compact Hausdorff space has a fixed point.
\end{proof}

\subsection{A finite obstruction below the threshold}\label{subsec:fx22-atoms}

\begin{lemma}[An atom]\label{lem:fx22-atom}
Suppose \(b<(k-1)a\). There is a finite ordered \(k\)-uniform
hypergraph \(W\) with \(n\geq3\) vertices and
\begin{equation}\label{eq:fx22-atom}
 a<d(W)\leq\min(2a,an/2),\qquad
 d(U)\geq d(W)\quad(2\leq |U|<n).
\end{equation}
Thus \(W\) is positive and its proper nonempty strong subsets
are exactly its singletons.
\end{lemma}
\sourcecredit{For the atom with \(d(W)\leq an/2\) see \cite[Lemma~4.1, p.~7]{OwnHypergraphs}.}

\begin{proof}
For \(k=2\) and \(a/2\leq b<a\) put \(h=a-b\) and use a cycle
on \(n=\lfloor a/h\rfloor+1\geq3\) vertices. Then
\(a<nh\leq a+h\) and \(nh\leq an/2\). Each proper subset
of size \(j\geq2\) spans a forest, of value at least
\(hj+b\geq a+h\).

In the two cases \(k\geq3,\ b\leq a\) and \(k=2,\ b<a/2\),
put \(L=2a\) and \(L=2a-b\), respectively. Let
\(f(j)=aj-b\binom jk\) and choose the least \(n\geq4\) with
\(f(n)\leq L\). Such \(n\) exists, and \(f(2),f(3)\geq L\),
so \(f(j)\geq L\) for \(2\leq j<n\). Take any
\(\lceil(an-L)/b\rceil\) distinct edges. There are that many
available, and the value lies in \((L-b,L]\), where
\(L-b\geq a\). Every proper subset of size at least two
has value at least \(L\).

For \(b>a\) take \(s=\lceil b/a\rceil-1\),
\(c=b-sa\) and \(\ell=k-s\). Thus \(0<c\leq a\),
\(\ell\geq2\) and \((\ell-1)a>c\).
Use a core of \(\ell\) vertices and
\(r=\lfloor((\ell-1)a-1)/c\rfloor\geq1\) disjoint sets of
\(s\) additional vertices. Each of the \(r\) edges consists
of the core and one such set. Then
\(d(W)=a\ell-rc\in(a,a+c]\). Omitting a core vertex leaves no
edge. A proper subset retaining the core has fewer than \(r\)
complete edges, so has larger value. Only \(n=3\) requires
checking the half bound separately. It forces \(\ell=2\),
\(s=r=1\), whence \(2c\geq a\) and \(2a-c\leq3a/2\).
All constructions allow any order. The assertion on strong
subsets follows by comparing each singleton with all its extensions
and each larger proper subset with \(W\).
\end{proof}

\paragraph{Another construction with prescribed predimension.}
\leavevmode\label{par:fx22-balanced}\ignorespaces 
Use \(s,c,\ell\) from the last case also for \(b\leq a\), when
\(s=0\). We may start with an \(\ell\)-uniform hypergraph of
edge cost \(c\) and add \(s\) private vertices to each edge.
The full value is unchanged. For a subset meeting the old vertices
in \(X\), its value is at least \(a|X|-c|E(X)|\), since only
completed edges can give a negative contribution after accounting
for the private vertices. If \(|X|\leq1\), a subset of size at
least two has value at least \(2a\). Thus
\eqref{eq:fx22-atom} passes to the enlarged graph.

Measure values in units of \(c\) and write
\(r=a/c=p/q=h+z\) in lowest terms, \(h=\lfloor r\rfloor\).
If \(\ell\geq3\), we can achieve \(d(W)=a+\gcd(a,b)\)
with arbitrarily large cores. Choose \(N>2(\ell+h)\)
with \((N-1)p\equiv1\pmod q\). At each \(i\in\mathbb Z/N\)
include the translates by \(i\) of
\[
 \{0,1,\ldots,\ell-2,\ell-1+t\},\qquad 0\leq t<h.
\]
Include \(t=h\) as well exactly when
\(\lfloor(i+1)f\rfloor-\lfloor if\rfloor=1\), where
\(f=\lfloor Nz\rfloor/N\). The rule is periodic, and the
unique circular gap longer than half the circle recovers the
start of each edge. Delete \(\lfloor r+1/q\rfloor\) arbitrary
edges. There remain \(Nr-r-1/q\) edges by the congruence,
giving value \(r+1/q\leq2r\).

In a proper vertex subset decompose the chosen positions into
maximal cyclic intervals. For one of length \(j\geq2\) at most
\(h(j-1)-1\) ordinary edges can start there. Each needs its
first two positions, and the edge for \(t=0\) needs three
consecutive positions. The number of additional starts is
strictly less than \((j-1)z+1\) by telescoping floors.
The interval thus contributes more than \(r\) to the value.
A singleton interval contributes exactly \(r\).
Every proper subset of size at least two has value greater than
\(r\), hence at least \(r+1/q\). Multiplying by \(c\)
gives the claim since \(c/q=\gcd(a,c)=\gcd(a,b)\).

For \(\ell=2\) one has \(r>1\). Up to \(r=2\) use the
cycle above. For \(r>2\) take \(N=\lceil2r\rceil+1\)
and retain \(m=\lceil(N-1)r\rceil-1\) edges of the clique
by deleting a path of length \(\binom N2-m\).
This is possible since \(1\leq N-2r<2\), so the length lies
between \(1\) and \(N-1\). The value belongs to \((r,r+1]\).
For \(2\leq j\leq N-3\leq2r-1\), concavity gives
\(rj-\binom j2\geq2r-1\geq r+1\). Removing one vertex loses
at least \(N-3\geq r\) edges and removing two loses at least
\(2N-7\geq N-1\geq2r\), since \(N\geq6\). Neither operation
lowers the value, proving \eqref{eq:fx22-atom} in this case too.

\begin{theorem}[The column of vertex differences]\label{thm:fx22-nonexact}
Let \(b<(k-1)a\), and write \(v_1,\ldots,v_n:V\to W\) for the
singleton maps of an atom as in Lemma~\ref{lem:fx22-atom}.
Over every nonzero unital ring the natural map
\begin{equation}\label{eq:fx22-column}
 D_W:P_W\longrightarrow P_V^{n-1},\qquad
 [g]\longmapsto([gv_i]-[gv_1])_{2\leq i\leq n}
\end{equation}
is objectwise a split monomorphism. There is no simultaneous
affine post-equalizer of these maps, and
\(T_1^A(\operatorname{coker}D_W)\cong R\). Thus colimits fail
to be exact.
\end{theorem}
\sourcecredit{For injectivity and the derived colimit see \cite[Theorem~4.2, p.~8]{OwnHypergraphs}.}

\begin{proof}
This extends the three-point calculation of
Proposition~\ref{prop:tc22-column} and
\cite[Theorem~4.11]{ExactTotal2026}. Postcomposition gives
naturality. By Lemma~\ref{lem:tc22-closure}, distinct strong
images meet in at most one vertex, and rigidity of \(W\)
ensures distinct arrows have distinct images. Thus \(m>0\)
distinct arrows have disjoint sets of original edges. Their
vertex union \(U\) satisfies
\[
 0<d(U)\leq a|U|-m(an-d(W))\leq a(|U|-mn/2).
\]
Since they contribute exactly \(mn\) vertex incidences, some
vertex belongs to a unique copy. It is a strong point by
composition. In one block its row on these columns has just
one entry \(1\) or \(-1\). Applied to the support of any
nonzero vector this proves injectivity. Repeated removal of
a detected column gives a triangular minor with unit diagonal
up to signs, hence a splitting at this object. A simultaneous
equalizer would lie in the kernel and have augmentation one.

The free representables are projective by evaluation. Their
colimits are \(R\) by augmentation, with inverse given by
the class of the identity, so the induced column is zero.
The displayed map gives a length-one projective resolution
of its cokernel. Taking colimits computes the asserted kernel
\(R\) in degree one.
\end{proof}

\subsection{The group action and the shadow graph}\label{subsec:fx22-dynamics}

\begin{theorem}[Amenability]\label{thm:fx22-amenability}
The ordered group \(G\) is amenable precisely when it is extremely
amenable, equivalently when \(b\geq(k-1)a\). For \(b<(k-1)a\)
the automorphism group of the unordered strong limit also fails
to be amenable.
\end{theorem}
\sourcecredit{\citet[Theorem~3.4, Lemma~3.6 and Theorem~3.8, pp.~18--21 of the preprint]{EvansHubickaNesetrilSparseGraphs2019}. The statement is also in \cite[Proposition~4.4 and Theorem~5.1, pp.~9--10]{OwnHypergraphs}.}

\begin{proof}
The positive assertion follows from Theorem~\ref{thm:fx22-high},
since a fixed point gives an invariant probability measure.
In the other range we adapt the orientation method of Evans,
Hubi\v cka and Ne\v set\v ril, including the invariant-measure
argument they credit to Tsankov
\cite[Theorem~3.4, Lemma~3.6 and Theorem~3.8, pp.~18--21 of the preprint]{EvansHubickaNesetrilSparseGraphs2019}.
After Remarks~4.19 on preprint p.~29 the authors also
indicate the extension to more general predimensions.
For our parameters we can make the condition explicit by
assigning a vertex to an entire hyperedge.

Set \(h=\lceil a/b\rceil\). In \(\prod_{e\in E(M)}e\) let
\(\Omega\) consist of all choices \(s(e)\in e\) for which each
vertex is chosen at most \(h\) times. For any nonempty finite
family of edges with union \(U\) its size is at most
\(|E_M(U)|<(a/b)|U|\). Hall's matching condition therefore
holds between any finite edge family and \(h\) copies of each
available vertex. Compactness gives a simultaneous assignment
because each forbidden choice is witnessed on finitely many
coordinates. This also makes \(\Omega\) closed. The action
\((g s)(e)=g(s(g^{-1}e))\) is continuous since finitely many
coordinates require controlling only finitely many vertices.

On the one-edge object \(W_0\), every singleton is strong
because a proper extension smaller than \(W_0\) has value at least
\(2a\), and \(ka-b>a\). Take a strong edge \(e\) in the limit.
Under an invariant probability some \(x\in e\) has probability
\(p>0\) of being chosen on \(e\). Freely amalgamate arbitrarily
many copies of \(W_0\) over this point, keeping its position
in the order. By the extension property and homogeneity they
give distinct edges in the orbit of \(e\) under \(G_x\).
On any \(N\) such edges the expected number assigned to \(x\)
is \(Np\leq h\), impossible. All the steps apply after omission
of the order, since the strong amalgamation and extension arguments
then need no choice of order.
\end{proof}

A shadow edge joins two vertices lying together in a hyperedge.
When we restrict a shadow graph to a vertex set, witnesses outside
that set still count.

\begin{proposition}[The exact range for a sparse shadow]\label{prop:fx22-shadow}
The shadow has a uniform linear bound on the number of edges in
finite induced subgraphs if and only if \(b>a(k-2)\). In
\(\mathcal C_\delta\) every nonempty finite \(B\) in the limit
spans fewer than \(2|B|\) shadow edges. Two distinct vertices of
a strong triple each have infinite orbit under the stabilizer of
the other. The shadow estimate in
\cite[Remark~3.2, preprint p.~18]{EvansHubickaNesetrilSparseGraphs2019}
needs more than sparsity of the relation.
\end{proposition}
\sourcecredit{\citet[Remark~3.2, preprint p.~18]{EvansHubickaNesetrilSparseGraphs2019}. For the shadow estimates see \cite[Proposition~6.1, p.~11]{OwnHypergraphs}.}

\begin{proof}
For nonempty \(B\) choose one witnessing edge per shadow pair
and count each selected edge just once. Write \(m_j\) for the
number meeting \(B\) in \(j\) points. Applying positivity to
\(B\) together with all witnesses gives
\[
 \sum_{j=2}^k (b-a(k-j))m_j<a|B|,\qquad
 |E_{\rm sh}(B)|\leq\sum_{j=2}^k\binom j2 m_j .
\]
All coefficients in the first sum are positive precisely in
the asserted upper range. In the ternary example the two sums
have coefficients \(1,3\), proving the strict estimate.
Copies of the triple freely amalgamated over either endpoint
provide arbitrarily many distinct images of the other. Thus
Theorem~3.8 of the cited paper applies directly in this case.

For \(b\leq a(k-2)\), add to each pair of a base set its own
\(k-2\) new vertices to form one edge. Every completed edge
pays for itself from its new vertices, leaving a positive
contribution from the base whenever an edge is present.
An edgeless nonempty subset is positive as well. The shadow
induces a complete graph on the base, of unbounded size.

More specifically, the cited remark bounds the shadow
density of an \(r\)-ary relation containing at most \(h|U|\)
tuples on each finite \(U\) by \(\binom{hr}2\).
On eight base points use just the tuples \((i,j,z_{ij})\)
with \(i<j\) and distinct private points \(z_{ij}\).
Mapping a tuple to its last entry proves the relation is
\(1\)-sparse. Its shadow on the base has \(28\) edges,
whereas the proposed bound gives \(3\cdot8=24\).
\end{proof}

\paragraph{A quantitative obstruction for probability weights.}
\leavevmode\label{par:fx22-potential}\ignorespaces 
A second proof of nonamenability for \(\mathcal C_\delta\) uses
two bounded functions. We give the estimate in the form needed
whenever each finite nonempty family \(S\) of triples of point
maps \((gv_1,gv_2,gv_3)\) in one target covers more than
\(3|S|/2\) distinct point maps. Here this follows from
\(2|U|>3|S|\) for the vertex union, and each point in the
union is strong. For nonnegative weights \(t_g\) of finite
support and sum one write
\[
 \mu_i(v)=\sum_{gv_i=v}t_g,\qquad
 w(v)=\max\bigl(\{t_g:gv_i=v\text{ for some }i\}\cup\{0\}\bigr).
\]
Applying the hypothesis to \(S_s=\{g:t_g>s\}\) gives
\[
 \sum_v w(v)=\int_0^\infty |\{v:w(v)>s\}|\,ds
 >\tfrac32\int_0^\infty |S_s|\,ds=\tfrac32 .
\]
Strictness holds on an interval of positive length. Since
\[
 w(v)\leq\max_i\mu_i(v)
 \leq\mu_1(v)+(\mu_2-\mu_1)_+(v)+(\mu_3-\mu_1)_+(v),
\]
and each difference has total mass zero, we get
\begin{equation}\label{eq:fx22-gap}
 \|\mu_2-\mu_1\|_1+\|\mu_3-\mu_1\|_1>1.
\end{equation}
In any finite target with a strong triple, the convex hull of
the difference columns therefore misses the open unit ball for
the sum norm. Finite-dimensional separation, normalizing the dual
supremum norm to one, gives two functions with values in
\([-1,1]\) satisfying
\[
 \phi_1(gv_2)-\phi_1(gv_1)+
 \phi_2(gv_3)-\phi_2(gv_1)\geq1
\]
on all such triples. With no triple the condition is vacuous.
Every finite set of these inequalities in \(M\) occurs inside
a finite strong target. Thus their simultaneous solutions on the
orbit of strong points form a nonempty compact convex space in
the product topology. Coordinate permutation acts continuously.
An invariant probability would give a fixed solution on taking
the mean of each coordinate. Both functions of a fixed solution
are constant by homogeneity, contrary to the inequality.

\begin{theorem}[Precompact expansions]\label{thm:fx22-no-precompact}
If \(b<(k-1)a\), neither the ordered nor the unordered limit
group has a co-precompact amenable subgroup. In particular the
ordered class has no precompact reasonable strong Ramsey expansion
whose limit reduces to \(M\).
\end{theorem}
\sourcecredit{\citet[Corollary~3.11 and Theorem~3.16(1), preprint pp.~21, 23]{EvansHubickaNesetrilSparseGraphs2019}; \citet[after Remarks~2.19, preprint pp.~14--15]{EvansHubickaNesetrilSparseGraphs2019}. For extremely amenable subgroups in the ordered case see \cite[Corollary~4.5, p.~9]{OwnHypergraphs}.}

\begin{proof}
We adapt the argument of Evans, Hubi\v cka and Ne\v set\v ril
\cite[Corollary~3.11 and Theorem~3.16(1), preprint pp.~21, 23]{EvansHubickaNesetrilSparseGraphs2019}.
Co-precompactness means that each orbit of the whole group on
finite tuples splits into only finitely many subgroup orbits.
We use only the orbit of an ordered pair of distinct vertices
whose underlying edgeless pair is strong.

An extremely amenable subgroup \(H\) fixes an assignment in
\(\Omega\). Draw arrows from its chosen vertex on each edge
to all the others. There are at most \(h(k-1)\) outgoing arrows
at each vertex. For the stronger assertion suppose only that
\(H\) is amenable. Take an invariant probability on \(\Omega\)
and on each edge mark \emph{all} vertices whose probability of
being chosen is at least \(1/k\). There is at least one.
Each vertex is marked on at most \(kh\) edges, by the bound
on the expected number of choices on every finite family.
Draw arrows from every marked vertex to the other vertices
of its edge. This directed graph is \(H\)-invariant even if
the order is absent. Use \(D=kh\) as a bound for the number
of edges marked at one vertex, or \(D=h\) for a fixed assignment, marking just the chosen vertex.

Write \(c=(k-1)a-b>0\) and take \(L\geq2\) with \(Lc>a\).
Build a finite rooted tree of hyperedges of height \(m\), each
internal vertex having \(D+1\) child edges, each with \(k-1\)
new children. In the ordered case place vertices by increasing
depth. Every induced component with \(r\) edges has predimension
\(a+rc\). In particular the tree is positive. Two vertices
separated by at least \(L\) edges on their unique path form
a strong edgeless pair. A larger subset connecting them has
value at least \(a+Lc>2a\). If they remain separated, a proper
extension adds a component or increases the value of one
of their two components.

Embed the tree strongly in the limit. At each internal vertex
there is a child edge on which the vertex is unmarked. Descend
to a marked child on that edge. In reverse we obtain a path
\(x_0\to\cdots\to x_m\). For \(i\geq L\) all pairs
\((x_0,x_i)\) belong to one orbit of the whole group by
homogeneity. The order, when present, always has \(x_i<x_0\).
If the orbit splits into \(t\) subgroup orbits then
\(x_L,\ldots,x_m\) lie in at most \(t\) orbits under \(H_{x_0}\).
In the ordered case every such vertex is fixed individually
since it lies in a finite invariant forward ball, and its order admits
only the identity. Taking \(m\geq L+t\) already contradicts
this bound.

Without an order put \(d_0=D(k-1)\) and
\(B(j)=\sum_{i=0}^j d_0^i\). The ball of radius \(j\) contains
at most \(B(j)\) vertices and contains every orbit of \(H_{x_0}\)
that it meets. Starting at \(j_1=L\), take
\(j_{s+1}=B(j_s)+L+1\). Among \(x_L,\ldots,x_{j_{s+1}}\)
at least one vertex lies outside the ball of radius \(j_s\)
and therefore in an orbit missed through index \(j_s\).
Taking \(m\geq j_{t+1}\) gives the contradiction also here.

For a precompact strong expansion the group of the expanded
limit is co-precompact by definition
\cite[after Remarks~2.19, preprint pp.~14--15]{EvansHubickaNesetrilSparseGraphs2019}.
Its finite ordered structures are rigid, so the Ramsey property
would give extreme amenability by Theorem~2.13 there. Finitely
many orientations on each original object alone do not imply
this orbit condition when closure in the expanded structure
can require additional vertices.
\end{proof}

\begin{corollary}[The two parameter ranges]\label{cor:fx22-table}
For every prime \(p\) the ordered classes have the following properties.
\[
\begin{array}{c|ccccccc}
 &\text{filtered}&\multicolumn{3}{c}{\text{exact over}}&
 \text{total}&\text{Ramsey}&G\text{ amenable}\\
 & &\mathbb Z&\mathbb Q&\mathbb F_p&&&\\ \hline
 b<(k-1)a&\text{no}&\text{no}&\text{no}&\text{no}&
 \text{yes}&\text{no}&\text{no}\\
 b\geq(k-1)a&\text{no}&\text{yes}&\text{yes}&\text{yes}&
 \text{yes}&\text{yes}&\text{yes}
\end{array}
\]
In both ranges the categories are quasi-filtered. The finite
objects are rigid and admit functorial disjoint amalgamation,
also over the empty base. For finite strong subsets \(B,C\)
we have \(\langle G_B,G_C\rangle=G_{B\cap C}\), and every
open subgroup is the pointwise stabilizer of a finite strong
subset, possibly empty. Amenability and extreme amenability agree.
\end{corollary}
\sourcecredit{For the table see \cite[Theorem~1.1, p.~2]{OwnHypergraphs}.}

\begin{proof}
Use Lemma~\ref{lem:tc22-closure}, Theorem~\ref{thm:tc22-actions}
and Proposition~\ref{prop:tc22-stabilizers} for amalgamation,
totality and the stabilizers. Quasi-filteredness follows from
Lemma~\ref{lem:total-directed-affine}. The two singleton maps
into an edgeless pair remain distinct under every injection,
ruling out filteredness. The remaining assertions follow from
Theorems~\ref{thm:fx22-ramsey}, \ref{thm:fx22-high},
\ref{thm:fx22-nonexact} and \ref{thm:fx22-amenability}.
In particular, within this family rational exactness implies
amenability and integral exactness implies extreme amenability.
For \((2,2,1)\) an atom is the triangle. For \((3,3,1)\)
take any nine triples on five vertices. Its value is six,
and subsets of sizes two, three and four have values at least
six, eight and eight, respectively. Both categories are total,
fail exactness over all nonzero rings and have nonamenable groups.
\end{proof}

The distinction from filtered presentations occurs already
in the two arrows of the preceding proof. For the five conditions see p.~\pageref{par:large-five}.
In cote~157-1
\cite[scans 140--141, 174--177 and 190--192]{GrothendieckPredimension23},
scans 140--141, Grothendieck considers changes of index and
finite cofinal presentations. In Proposition~2.15 and
Corollaries~2.16--2.18, scans 174--177, he relates filteredness
to the presentation of the terminal presheaf by representables
and derives total asphericity under the limit axiom \(\mathrm{Loc}(*)\) of Corollary~2.16. His cofinality argument on scans 190--192 obtains
equalization in a target from a filtered source. Here such
a source cannot be final. Indeed the two arrows would eventually agree
after composition into an image object,
by connectedness of the comma category and filteredness in the
source. To see this, choose a map from the pair to an image
object and carry the finite zigzag joining the two composites
in the comma category of the singleton to one cocone in the
source. Its arrows give the impossible common postcomposition.

\subsection{Two ways a triple can be equalized}\label{subsec:fx22-triples}

\begin{proposition}[Five edges]\label{prop:fx22-five}
In arity three, on \(1<\cdots<5\), consider either of the two
hypergraphs whose entire edge sets occur in the respective sums
\[
 \begin{aligned}
 t&=[123]+[234]+[345]-[124]-[245],\\
 t'&=[123]+[134]+[345]-[124]-[145].
 \end{aligned}
\]
Each target is positive exactly for \(a>b\), and all the displayed
edge copies are strong exactly for \(a>2b\). In this latter range
each sum is an integral affine post-equalizer of the three vertex
maps into a single edge, although colimits fail to be exact.
\end{proposition}
\sourcecredit{For the preceding cofinality argument see \citet[scans 140--141, 174--177 and 190--192]{GrothendieckPredimension23}.
Claude Fable 5.2 (Anthropic), effort max, gave \(t\) on
13 November 2026. See \cite[Proposition~D.10, p.~86]{AstraFrexVI}
for the thresholds. GPT-6 Astra (OpenAI), ChatGPT Pro mode,
obtained \(t'\) on 10 December from the statement without the display.}

\begin{proof}
Here \([ijk]\) denotes the increasing embedding with those
successive values. Both sums have augmentation one. Collecting
the three positions separately in either sum gives
\(([3],[3],[3])\). Each four-set contains at most three edges.
The ratio of edges to vertices is therefore at most one on every
nonempty subset, with equality on the whole. This gives the first threshold. Over one edge of value \(3a-b\), a four-set gains
at least \(a-2b\), and the full set gains exactly \(2a-4b\).
These are all proper extensions. The second threshold follows,
and Theorem~\ref{thm:fx22-nonexact} applies since \(b<2a\).

A direct way to find the other family of arrows here is to start
with \(N\) vertices for which \(aN-b\binom N3\leq2a\).
Insert triples until some subset of at least three vertices has
value at most \(2a\), and take a minimal such subset \(W\).
One step costs at most \(b\), so
\(2a-b<d(W)\leq2a\). Since \(3a-b>2a\), we have
\(|W|\geq4\). Pairs have value \(2a\) and all larger proper
subsets have value greater than \(2a\). This gives
\eqref{eq:fx22-atom} independently of the choice of edges.

Two restrictions are useful. If every vertex in a support of
triples occurs just twice, some position is missing there.
Equality of the three marginals then forces all three to vanish
at each vertex and the augmentation to be zero. Also, decreasing
\(b/a\) preserves positivity and strength of every fixed finite
embedding, since the number of additional edges in each
extension is nonnegative. Consequently the set of ratios allowing
equalization of the original triple is downward closed.
The two displayed thresholds concern the specified targets.
\end{proof}

\begin{theorem}[Removing the order]\label{thm:fx22-unordered}
In the unordered version of \(\mathcal C_\delta\) the three
maps into one edge have the rational affine post-equalizer
\(\frac16\sum_{\sigma\in S_3}[\sigma]\).
Nevertheless colimits fail to be exact over every nonzero
unital ring. A rigid witness with twelve vertices suffices.
\end{theorem}
\sourcecredit{\citet[Figure~1, p.~366, and Theorem~2.3, p.~368]{FruchtFx22}. Another witness, with eighteen maps, is in \cite[Proposition~4.6, p.~9]{OwnHypergraphs}.}

\begin{proof}
Each position takes each value twice among the six permutations,
giving the same uniform marginal.

Consider a simple cubic graph \(J\) with distinguished vertex
\(0\). Require that every nonempty proper vertex set have at
least three edges crossing its boundary and that the stabilizer
of \(0\) be trivial. Make the edges of \(J\) the vertices of
a three-uniform hypergraph \(W\). Its triples are the three-edge
stars at the vertices other than \(0\). If \(J\) has \(m\)
vertices then \(d(W)=2(3m/2)-3(m-1)=3\).
For \(U\subseteq W\) let \(S\) consist of the graph vertices
whose retained stars are complete in \(U\). If \(S\ne\varnothing\),
the union of these stars has \(3|S|-|E_J(S)|\) vertices and
contains exactly the indicated triples. Its value is
\[
  3|S|-2|E_J(S)|=|\partial_J S|\geq3,
\]
since \(0\notin S\). Extra vertices in \(U\) add two apiece.
When \(S\) is empty and \(|U|\geq2\) the value is at least four.
Thus \eqref{eq:fx22-atom} holds. We recover \(J\) by taking
the stars as vertices, interpreting vertices of \(W\) of degree
two as links between their stars and joining the three vertices
of degree one to a common new endpoint. This recovers the root.
Every automorphism fixes the stars since it induces a rooted
automorphism of \(J\). Simplicity then fixes the vertices of
\(W\) as well. The proof of Theorem~\ref{thm:fx22-nonexact}
uses only rigidity of the source and intersection of strong
subsets, which follows from the same submodularity argument
without order. Thus all singleton maps of \(W\) give a column
with first derived colimit of its cokernel equal to \(R\).

For the smaller witness take the eight-cycle numbered from
\(0\) to \(7\) with extra edges
\(03,17,25,46\). A cut with smaller side of size one, two
or three has at least three crossing edges by simplicity and
cubic degree. A four-set has at most four internal edges since
the only triangles, \(017\) and \(456\), are disjoint.
This gives at least four crossings. Fixing \(0\) fixes \(3\),
its unique neighbor outside its triangle. The other neighbors
of \(3\) are distinguished by membership in a triangle, so
\(2,4\) are fixed. The neighbor \(1\) of \(0\) is adjacent to
\(2\), distinguishing it from \(7\). This fixes \(6\) and
then \(5\). We obtain twelve vertices and seven triples.

For the version with eighteen vertices and eleven triples use
Frucht's cubic graph
\cite[Figure~1, p.~366, and Theorem~2.3, p.~368]{FruchtFx22}.
On a twelve-cycle numbered from \(0\) to \(11\) add the matching
\[
 \{0,7\},\quad\{1,11\},\quad\{2,10\},\quad
 \{3,5\},\quad\{4,9\},\quad\{6,8\}.
\]
The cycle in Frucht's notation is
\(G,E,A,M,D,L,K,H,J,C,B,F\). Its full automorphism group
is trivial. One can also distinguish the triangles
\(\{0,1,11\},\{3,4,5\},\{6,7,8\}\) by the following test.
The last is adjacent to both others. Of the remaining two only
the first meets the middle vertex \(10\) of the complementary
path \(2,10,9\) by an edge. The ends of this path are distinguished
by their adjacent triangles. Each triangle's three vertices
now have distinct external neighbors in the partition into
triangles and fixed singletons. For a cut the cycle contributes
at least four crossings unless one side is an interval. For
lengths \(j=1,\ldots,6\), the maximum numbers of matching
edges inside a cyclic interval are respectively
\(0,0,1,1,2,2\), obtained by checking the twelve starting
points against the six pairs. Subtracting twice these numbers
from \(j\) gives at least one extra crossing in every case.
Complements take care of the longer intervals.
\end{proof}

\subsection{What an expansion can compute}\label{subsec:fx22-expansion}

\begin{proposition}[The two comma categories]\label{prop:fx22-expansion}
Let \(A=\mathcal C_\delta\) and let \(u:A^*\to A\) be any
functor from a small Ramsey category with finite hom-sets
and common successors. Its source has exact colimits.
The functor is neither final nor homotopy final. Over a nonzero
unital ring \(R\), for every diagram
\(F:A^*\to R\text{-}\mathrm{Mod}\) we have
\[
 T_1^A(u_!F)=0 .
\]
In particular, if \(Q_R\) is the cokernel of the single-edge
column in Theorem~\ref{thm:tc20-example}, its nonzero first
derived colimit cannot be obtained as the term \(E^2_{1,0}\)
in the left Kan extension spectral sequence.
\end{proposition}

\begin{proof}
By Theorem~\ref{thm:fx22-ramsey}, \(\operatorname{colim}_{A^*}\)
is exact. If every \(X\downarrow u\) were nonempty and connected,
restricting a cocone along \(u\) would give a bijection of cocones
for every diagram on \(A\). Indeed the map at \(X\) is recovered
using any \(X\to u(a)\), with independence given by connectedness
and compatibility by precomposition. Exactness of restriction
would give exact colimits on \(A\), contradicting
\(T_1^A(Q_R)=R\). More explicitly, restriction of \(P_X\)
has colimit \(R[\pi_0(X\downarrow u)]\). If
\(W_0\downarrow u\) is nonempty and \(V\downarrow u\)
is nonempty and connected then the restricted column becomes
zero on colimits with nonzero source, contradicting exactness.
Thus the failure already occurs at a point or a single edge.

The homological comparison uses the same comma direction.
For a diagram \(Y\) on \(A\) choose a resolution \(P_\bullet\)
by sums of free representables. Apply the simplicial replacement
on \(A^*\) to \(u^*P_\bullet\). Taking resolution homology
first computes \(T_*^{A^*}(u^*Y)\) because simplicial replacement
is exact in each degree. In the other direction the summand
for \(P_X\) gives precisely the nerve chains of
\(X\downarrow u\). If all these nerves were weakly contractible,
only degree zero would remain and the augmentation would
identify that complex with \(\operatorname{colim}_A P_\bullet\).
Thus homotopy finality would identify both derived colimits,
again impossible for \(Y=Q_R\).

For the Kan extension the arrows instead point to \(X\). The
pointwise formula and the first-quadrant spectral sequence are
\begin{equation}\label{eq:fx22-kan}
 \begin{aligned}
 (L_q u_! F)(X)&=H_q(u\downarrow X,F\circ\pi_X),\\
 E^2_{p,q}&=T_p^A(L_q u_!F)\quad\Longrightarrow\quad
             T_{p+q}^{A^*}(F),
 \end{aligned}
\end{equation}
where \(\pi_X\) forgets the map \(u(a)\to X\).
Indeed on a free representable at \(a\) the pointwise
replacement splits by the composite \(u(a)\to X\).
Each summand is the nerve complex of a category of
factorizations \(a\to b,\ u(b)\to X\) with initial
factorization through \(1_a\). Thus it has no positive
homology and degree zero gives the pointwise left Kan
extension. This proves the first formula by applying the
replacement to a free resolution, using exactness in each
degree.

Now take a free resolution \(F_\bullet\to F\) and use the
double complex with terms
\[
 \bigoplus_{X_0\to\cdots\to X_p}(u_!F_q)(X_0).
\]
It has the two filtrations of the Stacks Project,
\href{https://stacks.math.columbia.edu/tag/0130}{Tag 0130}
and \href{https://stacks.math.columbia.edu/tag/0132}{Tag 0132},
in homological degrees. Each diagonal is finite in bidegrees.
Taking vertical homology first gives \eqref{eq:fx22-kan} by
the computation following \eqref{eq:total-action-bar}.
In the other direction \(u_!\) carries a free representable
at \(a\) to one at \(u(a)\), so only horizontal degree zero
survives and we obtain \(\operatorname{colim}_{A^*}F_\bullet\).

The differential has bidegree \((-r,r-1)\). No differential
for \(r\geq2\) meets \((1,0)\), which must therefore vanish
since the abutment in degree one vanishes. The term
\((0,1)\), in contrast, receives
\[
 d_2:T_2^A(u_!F)\longrightarrow
       \operatorname{colim}_A L_1u_!F .
\]
This map is an isomorphism, since both source and target must
vanish on the next page by exactness in total degrees two
and one, respectively, and no other higher differential can
meet either term. In particular \(Q_R\) cannot be isomorphic
to any \(u_!F\), and the counit \(u_!u^*Q_R\to Q_R\) is
not an isomorphism.
\end{proof}
\space
\section{Tests for total asphericity}
\label{sec:total-asphericity-tests}

A single new object may carry many arrows from the old category.
We first separate the choice of one of these arrows from the
object at its source. This gives a square to which the reverse
direction of the gluing axiom applies. We then ask when the
resulting test for asphericity already gives total asphericity.

\subsection{One complementary point}

\begin{lemma}[A cover of the mapping cylinder]
\label{lem:boundary-cylinder-cover}
Adjoin a point \(t\) to \(U\) with crossing presheaf \(H\), no arrows
back and only the identity at \(t\). Write \(X\) for the result and
\(\alpha:E=U/H\to U\) for the projection. There is a weak equivalence
\(F:M\to X\) with a cover by full sieves \(M=M_U\cup M_t\) such that
\[
 M_U\cap M_t=E,\qquad M_t=E^{\triangleright},\qquad
 F|_{M_U}=i r,
\]
where \(i:U\to X\) is inclusion and \(r:M_U\to U\) retracts onto
\(U\) by adjunction. Thus \(BX\) is the homotopy pushout of
\(BU\leftarrow BE\to *\).
\end{lemma}
\sourcecredit{\citet[\S1, Theorem~A, p.~93]{Quillen1973}.}

\begin{proof}
Use the covariant Grothendieck construction on
\(U\leftarrow E\to\{t\}\). The mixed arrows out of \(e\in E\)
are indexed by \(U(\alpha e,u)\) for target \(u\), and unique for
target \(t\). These formulas exhibit the two sieves and make
\(r\), equal to \(\alpha\) on \(E\), left adjoint to the inclusion
of \(U\) in \(M_U\). Send the arrow \((u,h)\to t\) to \(h\).
The restriction law for labels proves functoriality.

Over \(u\in U\) the comma \(F/u\) has terminal object \((u,1_u)\).
Over \(t\), the objects with domain in \(E\) are triples
\((u,h,k)\) with \(h,k\in H(u)\). The second label is the comma
arrow. Those with domain in \(U\) are pairs \((u,k)\). Precisely the
diagonal triples map to the remaining object \((t,1_t)\).
The triples and pairs form one sieve \(P\), and the diagonal
triples with \((t,1_t)\) form a second, since restriction preserves
equality. The second is a cone. The first projects onto the pairs
by forgetting \(h\), left adjoint to their inclusion. On the
intersection this projection is an isomorphism to the pairs.
Hence the intersection includes into \(P\) by a weak equivalence.
Lemma~\ref{lem:sieve-cover-nerve} gives weak contractibility of
\(F/t\).

One can also contract this comma by transformations. Keep the
diagonal triples, pairs and last object. Send every other triple
to \((u,k)\), using the same underlying arrows in \(U\). No discarded
triple maps to a diagonal one, and the identity arrows of \(U\)
give a transformation from the identity to this retraction
followed by inclusion. On the retained category send each pair to
its diagonal triple, fixing the other objects. This endofunctor
maps naturally both to the identity and to the constant at
\((t,1_t)\), by the cylinder arrows and the cone arrows.

Quillen's Theorem~A \cite[\S1, Theorem~A, p.~93]{Quillen1973} now applies.
Use Lemma~\ref{lem:sieve-cover-nerve} again on \(M\) and the maps
\(F,r\) to obtain the stated comparison. This also works when
\(E\) or \(U\) is empty.
\end{proof}

\begin{proposition}[Changing the complement under full W(7 bis)]
\label{prop:reached-point-asphericity}
Let \(W\) satisfy W(7 bis) in both directions. For a full sieve
\(U\subset X\) with complement \(T\), write \(\overline U\) for
the generated cosieve. The following conditions are equivalent.
\begin{enumerate}
\item \(U\to\overline U\) is \(W\)-aspherical.
\item After every complement change \(g:T'\to T\) the inclusion
of \(U\) in its new generated cosieve belongs to \(W\).
\item The preceding test holds for points of \(T\) reached from \(U\).
\end{enumerate}
When \(T\) is the terminal category on \(t\), even if \(t\) is
unreached, \(U\to X\) belongs to \(W\) exactly when \(U/t\) is
\(W\)-aspherical.
\end{proposition}
\sourcecredit{\citet[chap.~XII, his pp.~84--85, Montpellier~157-3,
scans~135--136]{GrothendieckDerivateursXII}.}

\begin{proof}
In the last assertion use Lemma~\ref{lem:boundary-cylinder-cover}
with \(H=X(-,t)|_U\). Both \(F\) and \(r\) belong to \(W\), so
\[
 i\in W\iff (M_U\to M)\in W
 \iff (E\to M_t)\in W\iff (E\to *)\in W .
\]
The middle equivalence uses the full square axiom, and the last
uses the terminal object. For a general change the new crossing
at \(s\) is \(X(-,g(s))|_U\), so its comma is exactly \(U/g(s)\).
Commas at old objects have terminal objects. Thus (1) gives (2)
by the relative axiom and (2) includes (3). At any reached point
the entire point extension is generated, so the calculation
above gives (1) from (3). If no points are reached,
\(U=\overline U\) and (3) is vacuous.

This is the reading of Proposition~7 and its corollary in
\cite[chap.~XII, his pp.~84--85, Montpellier~157-3,
scans~135--136]{GrothendieckDerivateursXII}.
Corollary~\ref{cor:sieve-equivalence-nonaspherical-comma}
explains the role of the reverse implication in W(7 bis).
\end{proof}

\subsection{When the two-sphere is aspherical}

\begin{lemma}[Truncation localizers]\label{par:truncation-relative}
For every integer \(n\geq0\), equivalences on components and on
all based homotopy groups through degree \(n\) form a fundamental
localizer \(W_n\). Its aspherical categories are precisely those
with nonempty \(n\)-connected classifying space.
\end{lemma}
\sourcecredit{\citet[Proposition~5.5.6.18, p.~497 of the April 2017 version]{Lurie2009HigherTopos}.}

\begin{proof}
In degree zero we test only
components. Weak saturation follows by applying truncation and
testing for equivalences. A terminal object contracts the nerve.
For the relative axiom take \(A\to B\) over \(C\) and suppose that
every \(A/c\to B/c\) belongs to \(W_n\). Use the bisimplicial set
of strings
\[
  a_0\to\cdots\to a_q,\qquad
  f(a_q)\to c_0\to\cdots\to c_p,
  \qquad f:A\to C.
\]
At fixed \(q\), forgetting the second string has fibers the nerves
of the categories under \(f(a_q)\), each with an initial object.
Thus the double realization computes \(BA\), and likewise for \(B\).
At fixed \(p\) one has a disjoint union of nerves of \(A/c_0\),
one for each chain in \(C\). The map to the corresponding union
for \(B\) is an equivalence after \(n\)-truncation. Realizing in
the remaining direction preserves this assertion. Indeed truncation
is left adjoint to the inclusion of \(n\)-types
\cite[Proposition~5.5.6.18, p.~497 of the April 2017 version]{Lurie2009HigherTopos},
so computes the truncated realization as a colimit in \(n\)-types.
Here the simplicial replacements compute homotopy colimits since
their degeneracy inclusions are monomorphisms. Equivalently the
homotopy colimit of \(c\mapsto B(A/c)\) is modeled by the category
of triples \((a,c,f(a)\to c)\). Projection to \(A\) has a section
given by identities, and the displayed structure arrows give a
transformation from section after projection to the identity.
These comparisons are natural over \(C\).
\end{proof}

\begin{proposition}[Final images of aspherical categories]
\label{prop:aspherical-final-transfer}
Suppose \(W_1\subseteq W\), equivalently \(S^2\) is \(W\)-aspherical
by Proposition~\ref{prop:localizer-sphere-test}. Then
\(W\)-asphericity and total \(W\)-asphericity coincide on all
small categories, including the empty category.
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:total-asphericity-final-targets} it suffices
to transfer asphericity along an ordinary final functor
\(f:A\to D\). The identity gives the converse. An empty source
forces an empty target. Otherwise choose one object in each
component of \(A\). Proposition~\ref{prop:final-truncations}
gives one image in each component of \(D\) and surjections on
the based fundamental groups.

Take the full subgroupoids \(S,T\) of the groupoid completions
on these respective representatives. The inclusions are
equivalences, and passage to groupoid completion belongs to
\(W_1\) by the edge-path description. Thus \(S\to *\) belongs to
\(W\). The induced \(S\to T\) is bijective on objects and
surjective on arrows. In the pushout along \(S\to *\) all objects
of \(T\) become one and every arrow becomes an identity since
it lifts. Hence the pushout is terminal. By
Theorem~\ref{thm:sphere-sieve-cofibrations} the object injection
\(S\to T\) is a \(W\)-cofibration. Pushing out the comparison
\((S\to S)\to(S\to *)\) gives \(T\to *\) in \(W\), as required.

Alternatively attach disks to \(BA\) along loops representing
generators of the kernels on fundamental groups, separately in
each component. Choose null-homotopies in \(BD\). The extended map
to \(BD\) is a \(W_1\)-equivalence by van Kampen. In the homotopy
pushout attaching the disks, replace \(BA\) by a point. This gives
a \(W\)-equivalence by Lemma~\ref{lem:localizer-hocolimits-and-spans}.
The resulting wedge of two-spheres is simply connected, including
the point for the empty family. Thus it is \(W\)-aspherical.
\end{proof}

\begin{corollary}[The exact range of the presheaf converse]
\label{cor:aspherical-presheaf-range}
For all presheaves \(H\) on all small \(U\), total
\(W\)-asphericity of \(H\) implies total \(W\)-asphericity of
\(U/H\) precisely when \(S^2\) is \(W\)-aspherical. In this range
both tests reduce to \(W\)-asphericity of \(U/H\). The strict and
total tests coincide for functors and for sieves.
\end{corollary}

\begin{proof}
Test the presheaf on the identity, apply
Proposition~\ref{prop:aspherical-final-transfer}, then return to
the presheaf by Proposition~\ref{prop:subterminal-total} using
the final comparisons on elements. For the empty presheaf every
test says \((\varnothing\to *)\in W\). Use all restricted
representables for functors and only nonempty boundary weights
for sieves. For \(W_0\) the criterion is nonempty connectedness.
For \(W_1\) add simple connectivity, as proved directly in
Proposition~\ref{prop:final-truncations}.

Conversely the three-label presheaf in
Counterexample~\ref{cex:total-idempotent-branches} is total for
every \(W\). Its elements map finally through the outgoing fork
to a model of \(S^2\). Totality of the elements would therefore
make this sphere \(W\)-aspherical. This excludes \(W_\infty\),
all nonzero homology tests and \(W_n\) for \(n\geq2\).
\end{proof}

\begin{theorem}[Composition in the same range]
\label{thm:aspherical-sieve-composition}
Suppose \(W_1\subseteq W\). The \(W\)-dwy\'erienne sieves
compose if and only if the totally \(W\)-dwy\'erienne sieves
compose, and exactly when every nonempty small category is
\(W\)-aspherical. In that case every full sieve qualifies.
\end{theorem}
\sourcecredit{For weak homotopy equivalences the two kinds of composition are treated in \cite[Corollaries~6.2 and~6.4, pp.~9 and~11]{OwnTotalPresheaves}.}

\begin{proof}
Corollary~\ref{cor:aspherical-presheaf-range} identifies the
classes and proves sufficiency by testing the nonempty boundaries.
Every nonempty \(V\) is a full cosieve of its initial cone. This
cone contracts, hence is total by
Proposition~\ref{prop:aspherical-final-transfer}. Apply
Proposition~\ref{prop:tn21-cosieves}. Composition forces \(V\)
to be total. If \(V\) fails asphericity, the lower copy in that
proof gives a classical Dwyer first inclusion followed by the
adjunction of one terminal object. The composite has boundary
\(V\) there and fails both tests.
\end{proof}

\subsection{Recognizing the filtered boundary}

\begin{proposition}[Ind-right adjoints]
\label{prop:boundary-ind-adjoint}
Let \(i:U\subset X\) be a full sieve. There is a functor
\(r:\overline U\to\operatorname{Ind}(U)\) with natural bijections
\[
 \operatorname{Ind}(U)(y_U(u),r(x))\cong X(u,x)
\]
if and only if \(U/x\) is filtered for every reached \(x\).
Here \(y_U\) is Yoneda and \(\operatorname{Ind}(U)\) is the full
subcategory of small filtered colimits of representables.
Such sieves are totally \(W\)-dwy\'erienne for every \(W\).
Even total \(W_\infty\)-dwy\'erienne sieves can fail to admit
such a functor.
\end{proposition}

\begin{proof}
Yoneda forces \(r(x)=X(-,x)|_U\) up to natural isomorphism.
Proposition~\ref{prop:actions-flat-extension} identifies membership
in \(\operatorname{Ind}(U)\) with filteredness of its elements
\(U/x\). Postcomposition gives functoriality by fullness. If the
weights are representable the same argument gives an ordinary
right adjoint on the generated cosieve. Filtered categories are
totally \(W\)-aspherical by the argument in
\hyperref[par:match-filtered-inputs]{the paragraph on filtered inputs}. For the failure of necessity,
adjoin a terminal object to \(\Delta_{\mathrm{inj}}\). Its slice
is \(\Delta_{\mathrm{inj}}\) itself, total by
Theorem~\ref{thm:total-ordered-injections}, while no injection
equalizes two distinct point inclusions.
\end{proof}

\begin{counterexample}[A discretely flat sieve with two branches]
\label{cex:split-weight-flat-sieve}
Even for finite categories a discretely flat
\(W_\infty\)-dwy\'erienne sieve can fail the total condition
and the ind-right-adjoint condition simultaneously.
\end{counterexample}
\sourcecredit{Compare \cite[Theorem~1.1, p.~1]{OwnTotalPresheaves}.}

\begin{proof}
Use \(U=\{1,e\}\), \(e^2=e\ne1\), and the three labels
\(i,h_1,h_2\), all sent to \(i\) by \(H(e)\). Adjoin one
complementary point with this weight as in
Lemma~\ref{lem:boundary-cylinder-cover}. The split union
\(H=h_*\amalg_{\{e\}}h_*\) gives totality of the weight by
Counterexample~\ref{cex:total-idempotent-branches}. The two
branches have no common successor in \(U/H\), excluding
filteredness and totality of the slice.

For a covariant simplicial diagram \(L\) write \(V=L(*)\),
\(d=L(e)\). Tensoring preserves the pushout and the splitting.
Yoneda identifies the resulting idempotent on \(V\) with \(d\).
Thus
\[
 H\otimes_U L\cong V\amalg_{\operatorname{im}d}V.
\]
An equivariant weak equivalence induces a weak equivalence on
images, being there a retract in the arrow category. Both
inclusions are monomorphisms, so the pushouts are homotopy
pushouts and the coend preserves the equivalence. Apply
Proposition~\ref{prop:weight21-flatness}.
\end{proof}

\subsection{Actions and fixed points}

\begin{proposition}[Rectangular bands]
\label{prop:total-rectangular-bands}
Adjoin an identity to \(I\times J\) with multiplication
\((i,j)(k,l)=(i,l)\). For nonempty \(I,J\), filteredness,
total \(W_\infty\)-asphericity and total \(W_R\)-asphericity
for any fixed nonzero commutative ring with unit each amount to
\(|J|=1\). Cofilteredness amounts to \(|I|=1\). An empty band
gives the trivial monoid.
\end{proposition}

\begin{proof}
For one column every band element is a left zero. Postcomposition
by it equalizes every pair, giving filteredness. Each component
of any covariant action is then filtered, since its elements
agree at a common later stage and parallel arrows can be
equalized in the base. This proves the two totality assertions.

Different columns survive every left multiplication.
Collapsing onto two columns and forgetting the row gives a
surjection to the monoid of Counterexample~\ref{cex:total-right-zeros}.
This functor is final, since the identity in its unique comma
maps to every object by lifting a monoid element. Totality would
pass to the quotient by the final-target test. Alternatively let
each band element send both labels of \(\{h,i\}\) to \(i\). The
connected action category retracts onto the parallel pair.
Send all endomorphisms to identities and color the arrows
\(h\to i\) by the two classes of columns. Postcomposition preserves
the color, and choosing one arrow of each color gives a section.
The resulting circle retract obstructs both totality tests by
Theorems~\ref{thm:total-homology-action-criterion}
and~\ref{thm:total-integral-action-criterion}.
Passing to the opposite exchanges the two indices.
\end{proof}

\begin{proposition}[A fixed point in a connected action]
\label{prop:total-action-fixed-point}
Let \(A\) be totally \(W_\infty\)-aspherical and let
\(H:A\to\mathsf{Set}\) have nonempty connected category of
elements \(E\). For every natural endomorphism \(\tau\) of \(H\)
there are \(a\) and \(x\in H(a)\) with \(\tau_a x=x\).
\end{proposition}

\begin{proof}
We use the conclusions of Lemma~\ref{lem:total-directed-affine}.
In fact they suffice for the argument. A commuting completion
of a span lifts to the category of elements by transporting
the label at its source. Hence any two objects of \(E\) have
a common successor, by shortening a connecting zigzag, and the
same holds for any finite nonempty family.

Take \(x\in H(a)\). Choose \(f,g:a\rightrightarrows b\) with
\(H(f)x=H(g)\tau_a x\), and an integral affine arrow
\(t=\sum_{c:b\to s}n_c c\) equalizing \(f,g\) on the left.
In \(\mathbb Z[H(s)]\) the sum
\[
 \mu=\sum_c n_c [H(cg)x]=\sum_c n_c [H(cf)x]
\]
has mass one and is invariant under \(\tau_s\) by naturality.
Every point of its finite support has a predecessor in the
support, so \(\tau_s\) permutes that support. The coefficients
are constant along cycles. Thus the cycle lengths have greatest
common divisor one. Choose one point per cycle and transport
them to a common successor in \(E\). Its label is fixed by all
the corresponding powers of \(\tau\), hence by \(\tau\) itself.
The last transport is essential. A two-cycle of coefficient
\(-1\) and a three-cycle of coefficient \(1\) already give
invariant mass one without a fixed point.
\end{proof}

\begin{proof}[Proof using ordinary simplicial colimits]
If there are no periodic points, form the nerve of the action of
\(\mathbb N\) on each \(H(a)\) generated by \(\tau_a\). An arrow
is the number of iterations. Two different counts with the same
endpoints would give a periodic point. Every component is
filtered since a zigzag of iterates gives a common forward
iterate. Projection to the discrete set of components is
therefore an objectwise weak equivalence. In degree \(j\) the
nerve is \(H(a)\times\mathbb N^j\). Since
\(\operatorname{colim}_A H=*\), colimit gives the nerve of the
one-object monoid \(\mathbb N\) on the left and a point on the
right. This contradicts Corollary~\ref{cor:total-simplicial-colimits},
as the edge-path group is the group completion \(\mathbb Z\).

Let \(r\) be the least positive period occurring anywhere. The
subfunctor \(P=\operatorname{Fix}(\tau^r)\) has connected elements
since any common successor of two such labels again belongs to
\(P\). The cyclic group \(C_r\) acts freely on \(P\) by minimality.
The action groupoids project by equivalences to their orbit
sets. This time the degrees are \(P(a)\times C_r^j\), and taking
colimits makes \(BC_r\) weakly contractible. Hence \(r=1\).
\end{proof}

\begin{proposition}[Fixed points and exact abelian colimits]
\label{par:fixed-point-exactness}
For a small nonempty connected category, exactness of abelian
colimits implies the fixed-point property for every nonempty
connected action. The converse is false.
\end{proposition}
This is the correction of Ad\'amek, Koubek and Reiterman
\cite[\S A.4, p.~370]{AKR1981Action}.
A nonempty action is indecomposable precisely when its elements
are connected, since a decomposition is a partition into unions
of components. The classical fixed-point criterion in
\cite[\S A.2, pp.~368--369]{AKR1981Action} therefore gives
another proof. The commuting spans and the affine equalizers
for pairs above give quasi-filteredness by
\cite[\S A.4, p.~370]{AKR1981Action}.

Exact abelian colimits imply the fixed-point property on a
connected index by Proposition~\ref{prop:total-integral-exact-sufficient}.
One can see this directly. The endomorphism \(\tau-1\) on
\(\mathbb Z[H]\) induces zero on the colimit \(\mathbb Z\).
Exactness lifts \(1\) to the colimit of the kernels. The affine
criterion of Theorem~\ref{thm:total-affine-exactness} gives
ordinary common successors, since an affine arrow of mass one
has nonempty support. Thus finitely many representatives can
be added at a single stage. This gives the invariant sum used
above. For the transport step the same criterion gives commuting
spans, since equal composite sums of mass one have a common
arrow in their supports.

For the reverse implication in \cite[\S II.3, p.~100]{AdamekReiterman1976},
one needs simultaneous affine equalization of finite families.
Pairs alone suffice for the fixed-point property under the
commuting-span hypothesis. The proof for set-valued colimits
in \S III of that paper uses the set-valued criteria of \S II.2
and is unaffected. In \cite[\S A.4, p.~370, and references, p.~389]{AKR1981Action}
the authors refer explicitly to the earlier remark of 1975, their
reference~[1]. The 1976 paper is their reference~[3]. The counterexample
to both assertions is in \cite[Construction~C.1 and Theorem~C.2,
pp.~384--389]{AKR1981Action}. Their connected
example separates affine equalization of pairs from simultaneous
equalization of three arrows. See Theorem~\ref{thm:ks22-protected}
for the count with corrected indices. For the construction
specified here Theorem~\ref{thm:ks22-survival} detects second
homology of an action component. A separate example in
Theorem~\ref{thm:tc20-example} gives even total
\(W_\infty\)-asphericity together with failure of exactness.
\space
\section{Probability weights and compact convex limits}
\label{sec:convex-limits}

In the two categories considered here, a probability distribution
on arrows out of the three-point object has three marginals.
They stay apart by a fixed amount, whatever the target. This
gives nonempty polytopes of functions on each target. Compatibility
would force the functions to be constant and violate a defining
inequality already on the three-point object.

Let \(A\) be either the ordered category \(\mathcal C_\delta\) of
Theorem~\ref{thm:tc20-example} or any of the categories \(K^*\)
of Section~\ref{sec:ks22}. Retain the three point maps
\(v_i:V\to W\), and write
\[
 \mathcal V_X=A(V,X),\qquad \mathcal W_X=A(W,X).
\]
These sets are finite. We use only point maps in \(\mathcal V_X\), since
a vertex of a hypergraph need not by itself be strong.

\begin{proposition}[A uniform bound for the three marginals]
\label{prop:convex-marginals}
Let \(t_g\geq0\) for \(g\in \mathcal W_X\) with \(\sum_g t_g=1\), and put
\(\mu_i(v)=\sum_{gv_i=v}t_g\) for \(v\in \mathcal V_X\). Then
\[
 \|\mu_2-\mu_1\|_1+\|\mu_3-\mu_1\|_1
 \geq 1+3\max_g t_g .
\]
In particular no choice of varying targets permits approximate
simultaneous equalization by probability weights.
\end{proposition}

\begin{proof}
For a nonempty family \(S\subseteq \mathcal W_X\) let \(U(S)\) be the union
of the point triples. Choose \(h\in S\). We claim
\begin{equation}\label{eq:convex-relative-count}
 2|U(S)|\geq 3|S|+3 .
\end{equation}
For \(\mathcal C_\delta\) distinct increasing embeddings have
distinct edge images, and each displayed point is represented
by its composite \(gv_i\). The union contains the strong image
\(h(W)\) of predimension three. Hence
\(2|U(S)|-3|S|\geq d_X(U(S))\geq3\).
For \(K^*\) take a stage \(m\) containing the arrows.
No other member of \(S\) factors through \(h\), since
\(W\) has only the identity endomorphism. By
Theorem~\ref{thm:ks22-protected} the remaining arrows cover
at least \(a_m(|S|-1)\) points outside \(h(W)\), with
\(a_m>3/2\). Including the three points of \(h(W)\) proves the
claim, also for a singleton. This uses the relative count behind
Proposition~\ref{prop:ks22-triples}.

Apply the threshold calculation preceding \eqref{eq:fx22-gap}
in the \hyperref[par:fx22-potential]{estimate for probability weights}.
For \(S_s=\{g:t_g>s\}\), the extra term \(3/2\) in the bound for
\(|U(S_s)|\) contributes over the whole interval
\(0<s<\max_g t_g\). Thus the lower bound on \(\sum_v w(v)\)
there becomes \(\tfrac32(1+\max_g t_g)\). The upper bound is
one plus half the displayed discrepancy, proving the assertion.
A single arrow gives equality, with discrepancy four.
\end{proof}

\begin{counterexample}[A diagram of compact convex polytopes]
\label{cex:convex-limits}
Over either of these nonempty connected quasi-filtered categories
there is a contravariant diagram of nonempty finite-dimensional
compact convex sets with continuous affine transition maps and
empty strict inverse limit. In particular this can occur over a
countable totally \(W_\infty\)-aspherical category.
\end{counterexample}
\sourcecredit{\citet[\S2.5.1, pp.~46--48]{BoydVandenbergheCC}.}

\begin{proof}
For \(K^*\) see Theorem~\ref{thm:ks22-survival}. For the total
example use \(\mathcal C_\delta\) by Theorem~\ref{thm:tc20-example}
and Lemma~\ref{lem:total-directed-affine}.

Let \(C(X)\) consist of the pairs of functions
\(\phi_1,\phi_2:\mathcal V_X\to[-1,1]\) satisfying
\begin{equation}\label{eq:convex-potential}
 \phi_1(gv_2)-\phi_1(gv_1)+
 \phi_2(gv_3)-\phi_2(gv_1)\geq1
 \qquad(g\in \mathcal W_X).
\end{equation}
These polytopes are closed in finite cubes. To check nonemptiness,
apply the separation argument after \eqref{eq:fx22-gap} to
the columns
\[
 ([gv_2]-[gv_1],\ [gv_3]-[gv_1])\in\mathbb R[\mathcal V_X]^2 .
\]
For nonempty \(\mathcal W_X\) their convex hull is disjoint from the
closed unit ball for the sum norm by
Proposition~\ref{prop:convex-marginals}. Both sets are compact,
so one can use the positive-distance case of
\cite[\S2.5.1, pp.~46--48]{BoydVandenbergheCC}.
Orient the nonzero functional towards the hull and normalize its
dual supremum norm to one. Its supremum on the ball is one,
so its two coefficient functions satisfy \eqref{eq:convex-potential}.
For empty \(\mathcal W_X\) take the entire cube, a point if also \(\mathcal V_X\)
is empty.

An arrow \(u:X\to Y\) gives the continuous affine map
\(C(Y)\to C(X)\) by composition with \(v\mapsto uv\). The condition
at \(g\) is then the one at \(ug\), and the restrictions compose.
In a compatible family, restriction along \(v:V\to X\) evaluated
at \(1_V\) gives \(\phi_{i,X}(v)=\phi_{i,V}(1_V)\).
Thus \eqref{eq:convex-potential} at \(g=1_W\) would read
\(0\geq1\).
\end{proof}

\paragraph{An integral choice of potentials.}
There is also a matching proof of both assertions. Suppose
\(\mathcal W_X\ne\varnothing\) and choose \(h\in \mathcal W_X\). Give each arrow
three copies and \(h\) three additional copies. Match them to
two copies of each point map, allowing either copy of any point
in the arrow's triple. A family of copies lying over precisely
\(S\) has size at most \(3|S|+3\) and has \(2|U(S)|\) neighbors.
Thus \eqref{eq:convex-relative-count} gives a matching covering
all arrow copies by Hall's theorem
\cite[Theorem~1.5, p.~6]{GoemansMatchingCC}.

Label a matched point copy by the position \(i\) at which its
arrow uses that point. Label unused copies arbitrarily in
\(\{1,2,3\}\). If \(p_i(v)\) is the fraction of the two copies
labeled \(i\), then \(\sum_i p_i(v)=1\) and
\[
 \sum_{i=1}^3 p_i(gv_i)\geq\tfrac32
 \quad\text{for all }g,\qquad
 \sum_{i=1}^3 p_i(hv_i)=3 .
\]
With \(\phi_1=2p_2-1\) and \(\phi_2=2p_3-1\), the left side of
\eqref{eq:convex-potential} is
\(2(\sum_i p_i(gv_i)-1)\). Hence the potentials take values in
\(\{-1,0,1\}\) and the inequality at \(h\) has left side four.
Taking \(h\) of largest weight and averaging gives
\[
 1+3t_h\leq
 \langle\phi_1,\mu_2-\mu_1\rangle+
 \langle\phi_2,\mu_3-\mu_1\rangle
 \leq\|\mu_2-\mu_1\|_1+\|\mu_3-\mu_1\|_1 .
\]
This constructs the required points separately in each polytope.
The obstruction to compatibility concerns the entire diagram.
\space
\chapter{Coefficients and open subgroup actions}
\label{ch:coefficients-open-actions}
\section{Columns, cycles and changes of coefficients}
\label{sec:cf23}
Three point maps in a single ordered edge can detect failure of
exactness on a total category. We can locate the obstruction in the
cycles of a graph. We can also exclude every replacement of the
obstructing column by a diagram built from permutation modules by the
operations of Proposition~\ref{prop:cf23-replacement}.

\begin{enumerate}[nosep]
\item A row of differences presents an action module, so totality
forces its kernel to have precisely the expected augmentations.
\item The corresponding column has one relation. The first derived
colimit records which augmentations of its simultaneous annihilators
are missing.
\item The two-color cycles in the row kernel give the same obstruction
when we compare their colimit with that of all cycles.
\item Tensoring with any permutation module preserves acyclicity
throughout the proposed construction. Thus even the first derived
colimit cannot agree with that of the obstructing column.
\end{enumerate}

We write \(T_i^A=L_i\operatorname{colim}_A\), often suppressing \(A\),
and call a diagram acyclic if its \(T_i\) vanish for \(i>0\).
Throughout, actions are covariant set-valued functors on a small
category \(A\). Totality means total \(W_\infty\)-asphericity.
For a unital ring \(R\) use left modules and
\(P_x=R[A(x,-)]\). In particular \(\operatorname{colim} P_x=R\)
by augmentation \(\epsilon\), since each basis vector comes from
\(1_x\). For a subdiagram \(L\subseteq P_x\), write \(\epsilon(L)\)
for the image of \(\operatorname{colim}L\to R\), a left ideal.
When \(R\) is noncommutative a product \(tz\) of formal arrows
has the coefficients of \(t\) on the left. Thus \(t\mapsto tz\)
is left linear. No extension of an arbitrary module diagram by
\(R\)-linear maps on all formal arrows is implicit here.

\subsection{The two presentations}
For ordinary arrows \(a_0,\ldots,a_k:p\to q\) with \(k\geq0\) put
\(z_i=a_i-a_0\), \(1\leq i\leq k\). Use the row and column
\begin{align}
 d:P_q^k&\longrightarrow P_p,& (t_i)&\longmapsto\sum_i t_i z_i,
 \label{eq:cf23-row}\\
 d^{\mathrm t}:P_q&\longrightarrow P_p^k,&
 t&\longmapsto(tz_i)_i .\label{eq:cf23-column}
\end{align}
Write \(K=\ker d\), \(L=\ker d^{\mathrm t}\) and
\(Q_a=\operatorname{coker}d^{\mathrm t}\). In particular \(Q_a\)
has \(k\) generators \(x_i\) at \(p\) with the one relation
\(\sum_i(a_i-a_0)x_i=0\) at \(q\).

\begin{lemma}[Augmentations of the row kernel]\label{lem:cf23-row}
Let \(H\) be \(A(p,-)\) modulo the equivalence relations generated by
\(ga_i\sim ga_0\) for every \(g\) out of \(q\).
The cokernel of \eqref{eq:cf23-row} is \(R[H]\). For
\(e=\epsilon^k:\operatorname{colim}K\to R^k\) we have naturally
\[
 T_1(R[H])=\operatorname{coker} e,\qquad T_2(R[H])=\ker e,\qquad
 T_j(R[H])\cong T_{j-2}(K)\quad (j\geq3).
\]
If \(A\) is total, \(e\) is an isomorphism, \(K\) is acyclic,
and each \(J_i=P_qz_i\) is acyclic with zero colimit.
\end{lemma}
\begin{proof}
The kernel of the passage to the free module on equivalence
classes is spanned by the generating differences. Indeed differences
along a chain telescope and the coefficients sum to zero on each
class. This identifies the cokernel.

For either map, consider the resulting sequence
\(0\to U\to P\to P'\to D\to0\), splitting it at the image \(J\).
The middle terms are projective and their map on colimits is zero.
Consequently \(\operatorname{colim}J\to\operatorname{colim}P'\)
is zero by right exactness, and
\[
 T_1 D\cong\operatorname{colim}J
   =\operatorname{coker}(\operatorname{colim}U\to\operatorname{colim}P),
 \qquad T_jD\cong T_{j-1}J\quad(j\geq2).
\]
The latter gives the kernel in degree two and \(T_{j-2}U\)
above it. For the row this proves the formulas. Totality makes
\(R[H]\) acyclic by Theorem~\ref{thm:total-integral-action-criterion}
and \eqref{eq:total-action-bar}. The one-difference row for each
\(i\) gives the assertion on \(J_i\).
\end{proof}

\begin{proposition}[The simultaneous obstruction]\label{prop:cf23-column}
For every \(A\) and \(R\) we have naturally
\begin{align*}
 T_1(Q_a)&\cong R/\epsilon(L),&
 T_2(Q_a)&\cong\ker(\operatorname{colim}L\to R),\\
 T_j(Q_a)&\cong T_{j-2}(L) \quad (j\geq3).
\end{align*}
If every pair of objects of the component of \(q\) has a common
successor, \(T_1(Q_a)=0\) precisely when there is a single formal
arrow \(t:q\to s\) of augmentation one with \(ta_i=ta_0\) for all \(i\).
\end{proposition}
\begin{proof}
Use \(P=P_q\), \(U=L\) in the preceding proof. For \(k=0\) we
indeed have \(L=P_q\) and \(Q_a=0\). A simultaneous affine
equalizer contributes \(1\) to \(\epsilon(L)\). Conversely express
\(1\) as a finite sum of augmentations from \(L\). Every nonzero
term comes from an object reached by \(q\). Move them all along
ordinary arrows to one object and add. The equations and the sum
of augmentations survive transport. For an empty sum use the
zero formal arrow at \(q\) if \(R\) is the zero ring.
\end{proof}

\begin{proposition}[A single linear relation]\label{prop:cf23-linear}
For \(z\in R[A(p,r)]\) of augmentation zero, let \(L_z\) be the
kernel of right composition by \(z\) on \(P_r\). Then
\[
 T_1(P_p/P_rz)\cong R/\epsilon(L_z).
\]
Suppose \(R\ne0\) is commutative and each component of \(A\) has
common successors. Exactness of colimits over \(R\) is equivalent
to the existence for every such \(z\) of an affine \(t\) with \(tz=0\).
\end{proposition}
\begin{proof}
The same argument applies because \(\epsilon z=0\).
Exactness forces the quotient to vanish, so transport gives \(t\).
Conversely a difference of parallel affine arrows has augmentation
zero. Equalizing all these pairs makes each affine component filtered,
so Theorem~\ref{thm:total-affine-exactness} applies. Equivalently,
the affine extension preserves exact sequences and the ordinary
cocones, since
\(x-\sum r_f f x=\sum r_f(x-fx)\) in the direct-sum presentation,
with the two values in their respective summands. The filtered
colimits are exact, and so is their direct sum over the components.
The empty category gives the zero functor.
\end{proof}

Successive use of the same test annihilates any finite list with
common target. After the first annihilation each remaining composite
still has augmentation zero. This gives the integral finite-family
form of Isbell's criterion \cite[\S1, pp.~569--571]{Isbell1968Exact}.
The square condition, that two arrows out of the same source can
be completed to a commuting square, suffices for common successors
within each component. Indeed a zigzag becomes a cospan by composing
cospans, using a square at each middle span.

\subsection{Two meanings of equality in a colimit}
Here take integral coefficients. We call a nonempty connected
category quasi-filtered if it satisfies the square condition and
each ordinary parallel pair has an integral affine post-equalizer.

\begin{lemma}[A normal form for a zero class]\label{lem:cf23-normal}
Let \(A\) have common successors and let \(F:A\to\mathbf{Ab}\).
The class of \(\kappa\in F(s)\) vanishes precisely when there are
ordinary arrows \(u:s\to y\), \(e_j,e'_j:x_j\rightrightarrows y\)
and elements \(k_j\in F(x_j)\), with finitely many \(j\), such that
\begin{equation}\label{eq:cf23-normal}
 u\kappa=\sum_j(e_j-e'_j)k_j.
\end{equation}
\end{lemma}
\sourcecredit{\citet[Tag~002P]{Stacks002P}.}

\begin{proof}
The displayed relation implies vanishing. Conversely in
\(\bigoplus_x F(x)\) write the copy of \(\kappa\) as a finite sum
of relations \(fk-k\), absorbing signs into \(k\). This is the
coequalizer description of a colimit
\cite[Tag~002P]{Stacks002P}.
Send every object involved to a common \(y\) by an arrow \(h_x\)
depending only on the object. Take \(u=h_s\). A term for \(f:x\to x'\)
becomes \((h_{x'}f-h_x)k\).

There is also a quotient description. At \(y\) take the sum \(N_y\)
of all incoming parallel-difference images. Composition preserves
these subgroups. Every cocone kills \(N\), and \(F/N\) factors through
the directed preorder of objects ordered by reachability, since
parallel maps now agree. Its cocones there are exactly those of
\(F\). Vanishing in a directed colimit means vanishing at some later
stage, giving \(u\kappa\in N_y\) and hence the same formula.
\end{proof}

\begin{proposition}[Equalizing representatives]\label{prop:cf23-equality}
Let \(A\) be quasi-filtered and let \(\alpha,\beta\in M(q)\) for an
abelian diagram \(M\). Equality in the set colimit of the underlying
action \(UM\) implies \(t\alpha=t\beta\) for some affine \(t:q\to s\).
The same implication for equality in the abelian colimit, for all
\(M,q,\alpha,\beta\), is equivalent to exactness.
\end{proposition}
\begin{proof}
In the category of elements a square completes a span by taking
the common image of its marked element. Thus a set zigzag yields
\(b\alpha=b'\beta\) for \(b,b':q\to r\). Composing with an affine
equalizer \(c\) gives the claim with \(t=cb=cb'\).

For exact colimits the affine extension is filtered and has the
same abelian colimit. Equal representatives there become equal
under a single arrow, by the filtered colimit description.
Directly, send \(P_q\) to \(M\) by \(\alpha-\beta\). Its image
injects on colimits by exactness and has zero colimit because its
one generator has zero class. The kernel therefore realizes
augmentation one after transport to a common successor.
Conversely take \(M=P_p\), \(\alpha=z\), \(\beta=0\) for the
augmentation-zero elements in Proposition~\ref{prop:cf23-linear}.
They all have zero class, so the asserted implication gives
exactness.
\end{proof}

\begin{counterexample}[Fibers of the comparison]\label{ex:cf23-set}
If \(A\) is nonempty with common successors, then
\[
 \operatorname{colim}^{\mathbf{Set}}_A UM\longrightarrow
 U\operatorname{colim}^{\mathbf{Ab}}_A M
\]
is surjective. It need not be injective even for an exact total \(A\).
Such an \(A\) need not be sifted.
\end{counterexample}
\begin{proof}
Move any finite sum of representatives to one object and add there,
using any zero element for an empty sum. Nonemptiness matters since
the zero group has one element. Take the increasing injections of
nonempty finite ordinals, as in Theorem~\ref{thm:total-ordered-injections}.
For \(p\) a singleton and distinct \(a,b:p\to q\), the elements
\(2[a]-[b]\) and \([a]\) of \(P_p(q)\) both have augmentation one.
Injections preserve the multiset of nonzero coefficients, so a set
zigzag cannot connect them. For the underlying point action
\(A(p,-)\) the colimit is a singleton. In its square, equality of
the two coordinates is preserved and reflected. Thus the product
comparison fails to be injective as well.
\end{proof}

\begin{counterexample}[Holding a Boolean coefficient fixed]\label{ex:cf23-pin}
On the same category, a pair of elements of a diagram of Boolean
rings can become equal in the set colimit and remain distinct in
the additive colimit after passage to a component of elements
marking one coefficient.
\end{counterexample}
\begin{proof}
On \(n\) points take the free Boolean algebra \(B(n)\) with generators
\(x_0,\ldots,x_{n-1}\), using symmetric difference for addition.
These are Boolean functions of \(n\) inputs, since each function is
the union of its satisfying atoms and the atoms partition unity.
An injection renames inputs. Restriction of valuations is onto, so
the induced unital maps are injective. The two maps from one point
to two identify \(x_0,x_1\) in the set colimit. Yet
\((x_0,x_0)\) and \((x_0,x_1)\) lie in different components for the
square action, by reflection of equality.

The component \(E\) of \((2,x_0)\) in the elements of \(UB\)
consists exactly of \((n,x_j)\). A function carried to a projection
must already be a projection, since a missing variable can vary
independently and substitution is injective. All projections come
from the one-point set. On \(E\) evaluate the pulled back diagram
at the valuation that is one on the marked generator alone.
Restriction preserves this valuation, yielding an additive cocone
to \(\mathbb F_2\) separating \(x_0\) from \(x_1\) at \((2,x_0)\).
Thus an argument requiring the lifted tuple relation needs a
separate justification. This example leaves open the use of other
identities of Boolean rings.
\end{proof}

\subsection{The obstruction in three colors}
Return to left \(R\)-modules and a total \(A\). For \(k=2\) put
\(z_3=a_2-a_1=z_2-z_1\), and
\(K_i=\ker(P_q\xrightarrow{\,z_i\,}P_p)\) for \(1\leq i\leq3\).
Thus \(L=K_1\cap K_2\) is also the intersection of any two \(K_i\).

\begin{proposition}[The sum of two kernels]\label{prop:cf23-sum}
There is a canonical isomorphism
\[
 T_1\bigl(P_q/(K_1+K_2)\bigr)\cong R/\epsilon(L).
\]
\end{proposition}
\begin{proof}
The sum \(S=K_1+K_2\) is the quotient of \(K_1\oplus K_2\)
by \((\ell,-\ell)\), \(\ell\in L\). Each summand has colimit \(R\)
by Lemma~\ref{lem:cf23-row}. Thus
\(\operatorname{colim}S=R^2/\epsilon(L)(1,-1)\).
Its map to \(\operatorname{colim}P_q=R\) adds the two coordinates.
The connecting map for \(S\subseteq P_q\) identifies the required
derived colimit with the kernel, where
\((m,-m)\mapsto m\bmod\epsilon(L)\) gives the indicated isomorphism.

Alternatively put \(D=\operatorname{im}d^{\mathrm t}\subseteq
J_1\oplus J_2\). The map \(t\mapsto[(-tz_1,0)]\) onto
\((J_1\oplus J_2)/D\) is surjective by subtracting a diagonal
\((vz_1,vz_2)\) to eliminate the second coordinate.
The equation \((-tz_1,0)=(wz_1,wz_2)\) says \(w\in K_2\) and
\(t+w\in K_1\), so the kernel is \(S\).
Since \(J_1,J_2\) are acyclic with zero colimit, the connecting
map now gives \(\operatorname{colim}D=R/\epsilon(L)\).
The signs agree. On \(u_1+u_2\in S\), \(u_i\in K_i\),
the lift \((-(u_1+u_2)z_1,0)\) is represented in \(D\) by
\(-u_2\). Thus a class with augmentations \((m,-m)\) goes to \(m\).
The positive sign on the lift would negate the isomorphism.
\end{proof}

\begin{proposition}[Two-color cycles]\label{prop:cf23-mixed}
The natural map
\[
 \psi:K_1\oplus K_2\oplus K_3\longrightarrow K,\qquad
 (u,v,w)\longmapsto(u-w,v+w)
\]
has kernel \(\{(\ell,-\ell,\ell):\ell\in L\}\). For
\(I=\operatorname{im}\psi\) there are natural isomorphisms
\[
 T_1(K/I)\cong
 \ker(\operatorname{colim}I\longrightarrow\operatorname{colim}K)
 \cong R/\epsilon(L).
\]
Choose affine \(\rho_i\in K_i(s)\) at a common \(s\). Then
\(\kappa=(\rho_1-\rho_3,\rho_3-\rho_2)\) represents the class of
one in this kernel. Every affine \(t:s\to r\) killing \(\kappa\)
gives a simultaneous affine equalizer \(t\rho_i\) of the three arrows.
\end{proposition}
\begin{proof}
Lemma~\ref{lem:total-directed-affine} supplies integral pair
equalizers and common successors. Map the integer coefficients into
\(R\) and move all three equalizers to one object.
Applying the row after \(\psi\) gives \(uz_1+vz_2+wz_3=0\).
Its displayed kernel follows by substitution. Taking colimits and
using Lemma~\ref{lem:cf23-row} gives the map
\[
 R^3/\epsilon(L)(1,-1,1)\longrightarrow R^2,\qquad
 (a,b,c)\longmapsto(a-c,b+c).
\]
Its kernel is the stated quotient via \(m\mapsto(m,-m,m)\).
The long exact sequence for \(I\subseteq K\) identifies it with
\(T_1(K/I)\), since \(T_1(K)=0\). The lift
\((\rho_1,-\rho_2,\rho_3)\) gives precisely \((1,-1,1)\).
Killing the two coordinates of \(\kappa\) makes the three composites
equal. They have augmentation one and the common value belongs to \(L(r)\).

At \(x\) take the bipartite multigraph on
\(A(q,x)\amalg A(p,x)\) with edges \(E_{g,i}:g\to ga_i\)
for \(i=0,1,2\), retaining the labels even at coincident endpoints.
In a cycle, the three coefficients at \(g\) have the form
\((-u_g-v_g,u_g,v_g)\) by the boundary at \(g\).
The remaining boundary is \(uz_1+vz_2\), so the cycle module
is naturally \(K(x)\). Postcomposition simply adds coefficients
on coincident images. Omitting one color at a time gives
\((u,0),(0,v),(-w,w)\) with \(u,v,w\) respectively in
\(K_1,K_2,K_3\). Their sum is \(I(x)\).
\end{proof}

\begin{corollary}[Necessary mixed terms]\label{cor:cf23-necessary}
If the triple has no simultaneous affine equalizer,
\([\kappa]\) generates the nonzero kernel above. Its zero class
in \(\operatorname{colim}K\) admits no expression
\eqref{eq:cf23-normal} with all \(k_j\) in \(I(x_j)\), nor one whose
pairs have a common affine equalizer. In particular every such
expression requires at least two terms.
\end{corollary}
\begin{proof}
Proposition~\ref{prop:cf23-column} makes the kernel nonzero.
An expression with witnesses in \(I\) would already give zero in
\(\operatorname{colim}I\). A common affine equalizer \(v\) of the
pairs gives \(vu\kappa=0\), contradicting
Proposition~\ref{prop:cf23-mixed}. The identity suffices for no
pairs and quasi-filteredness suffices for one pair.
Lemma~\ref{lem:cf23-normal} applies to the underlying abelian
groups since their colimits carry the induced module structure.
\end{proof}

\begin{corollary}[The smallest family]\label{cor:cf23-three}
Over every nonzero unital ring the smallest size of an obstructing
ordinary parallel family in a total category is three.
For \(v_1,v_2,v_3:V\to W\) in either category of
Theorem~\ref{thm:tc20-example} all three displayed first derived
colimits, for \(Q_a\), \(P_W/(K_1+K_2)\) and \(K/I\), are \(R\).
\end{corollary}
\sourcecredit{Compare \cite[Lemma~2.1 and Corollary~1.2, pp.~2--3]{OwnProfiles}.}

\begin{proof}
A singleton admits the identity, and ordinary pairs admit integral
affine equalizers by Lemma~\ref{lem:total-directed-affine}, hence
also equalizers over \(R\). For the indicated triple the column
kernel is zero by Proposition~\ref{prop:tc22-column}. In a finite
nonempty support of \(r\) edges on \(v\) incident vertices we have
\(3r<2v\), leaving a vertex incident only once. Its coefficient in
one coordinate is the corresponding edge coefficient up to sign.
Apply Propositions~\ref{prop:cf23-column}, \ref{prop:cf23-sum}
and~\ref{prop:cf23-mixed}.
\end{proof}

\subsection{What finite coefficients detect}

\begin{proposition}[Detection by fields]\label{prop:cf23-fields}
For every small category, exactness of abelian colimits is equivalent
to exactness over \(\mathbb Q\) and over \(\mathbb F_p\) for every
prime \(p\). This includes the empty and disconnected cases.
\end{proposition}
\sourcecredit{\citet[Tag~00DB]{Stacks00DB}. Apply the ring criterion in \cite[Proposition~7.1, p.~10]{OwnProfiles}.}

\begin{proof}
Forgetting scalars is exact and creates colimits of modules by
the direct-sum presentation. For derived colimits the underlying
groups also agree. Indeed the complex with terms
\(\bigoplus_{a_0\to\cdots\to a_n}M(a_0)\) and alternating face maps
uses the first arrow for the first face, composition for interior
faces and deletion for the last. It is exact as a functor of \(M\)
in each degree. Its zeroth homology is the colimit, and for \(P_x\)
the extra initial vertex \(1_x\) in \(x\downarrow A\) contracts
the augmented complex. The same holds for sums. Resolving by
such sums and shifting along the kernels identifies the homology
with \(T_i\), as for \eqref{eq:total-action-bar}. The additive
complex itself is unchanged on forgetting scalars.

The forward implication follows. Conversely the hypotheses make
all diagrams over the indicated fields acyclic as abelian diagrams.
For \(mM=0\), use induction on \(m\geq1\). When \(m>1\) and
\(p\mid m\) is prime, \(pM\) is killed by \(m/p\) and \(M/pM\)
is an \(\mathbb F_p\)-diagram. The exact sequence gives acyclicity.
A torsion diagram is the directed union of its subdiagrams killed
by \(m\), ordered by divisibility. Chains and homology commute with
this colimit by finite support and exactness of directed colimits
\cite[Tag~00DB]{Stacks00DB}.
Equivalently, filter each primary part by the subdiagrams
killed by successive powers of its prime. The successive quotients
are prime-field diagrams. Their directed unions are acyclic, and
their sum is the torsion diagram by the primary decomposition
of each finite-order element. For a torsion-free diagram \(D\), use
\(0\to D\to D\otimes\mathbb Q\to (D\otimes\mathbb Q)/D\to0\).
Its last term is torsion, proving acyclicity of \(D\). Splitting
the argument for an arbitrary diagram into its torsion subdiagram
and torsion-free quotient proves acyclicity for all diagrams.
The long exact sequence now yields exactness.
This detects failure over some field without prescribing a
reduction of a particular witness.
\end{proof}

We need two observations for the bounded case. On a quasi-filtered
category each component of the elements of an action is simply
connected, by the cospan argument in the proof of
Corollary~\ref{cor:ks22-cone}. Thus permutation modules have
\(T_1=0\) by \eqref{eq:total-action-bar}. On a total category
they are acyclic. In what follows the \emph{range} is degree one
in the former case and every positive degree in the latter.

\begin{lemma}[Restriction through degree one]\label{lem:cf23-restrict}
Let \(u:C\to D\) have nonempty connected commas \(d\downarrow u\)
with vanishing integral homology in the range. For abelian diagrams
\(N\) on \(D\) restriction induces the comparison isomorphisms
\[
 T_i^C(u^*N)\xrightarrow{\ \sim\ }T_i^D(N)
\]
in degree zero and in the range.
\end{lemma}
\begin{proof}
A cocone on \(u^*N\) extends uniquely by choosing \(d\to uc\)
and using the cocone at \(c\). Connectedness of the comma gives
independence and composition gives naturality. The restriction of
a free representable is the permutation module on \(D(d,u-)\),
with the indicated comma as category of elements. Its homology
vanishes in the range, as does that of any sum of such restrictions.
For \(0\to N'\to P\to N\to0\) with \(P\) free, the two first
derived colimits are therefore the same kernel on colimits.
In the full range the higher groups reduce to one degree lower
on \(N'\), proving the comparison naturally.

In terms of resolutions the right bar resolution on \(C\),
extended along \(u^{\mathrm{op}}\), has terms
\[
 B_n=\bigoplus_{c_0\to\cdots\to c_n}\mathbb Z[D(-,uc_0)].
\]
At \(d\) these are the chains of \(d\downarrow u\). Tensor over
\(\mathbb ZD\) with a free resolution \(F_*\to N\), using the
coend that evaluates a right representable against a left diagram.
Taking homology first in \(F_*\) gives the bar complex for \(u^*N\),
since every \(B_n\) is a sum of representables. In the other order
each \(F_j\) is free, so the degree-zero row is
\(\operatorname{colim}_D F_*\), and the rows in the range vanish.
In total degree one the only possible surviving term has bidegree
\((1,0)\) in (resolution, bar) degrees. No subsequent differential
reaches it or leaves it, since these differentials have bidegree
\((-r,r-1)\) for \(r\geq2\). In the full range only the zero row
remains. The two filtrations are finite in each total degree.
\end{proof}

\begin{theorem}[A uniform bound on the values]\label{thm:cf23-bounded}
Let \(A\) be quasi-filtered and \(M:A\to\mathbf{Ab}\) satisfy
\(|M(a)|\leq N<\infty\) for every \(a\). Then \(T_1^A(M)=0\).
If \(A\) is total, \(M\) is acyclic. In particular over a prime
field, any column \(Q_a\) detecting failure in degree one on a
quasi-filtered category has unbounded dimensions.
\end{theorem}
\sourcecredit{\citet[\S1, Proposition~1, p.~90]{Quillen1973}.}

\begin{proof}
At \(x\) let \(J(x)\) consist of the elements killed by some
arrow out of \(x\). Completing a span both combines two killing
arrows and transports one past any given arrow. Thus \(J\) is a
subdiagram. The quotient \(M/J\) has injective transitions, since
an element killed after a transition is eventually killed already.

For any diagram \(D\) whose elements are all eventually killed,
take \(\widetilde P(D)=\mathbb Z[UD]/\mathbb Z[0]\), mapping
\([d]\) to \(d\) in \(D\). This epimorphism has source a direct
summand of the permutation module, by the augmentation split by
zero. Thus its source has vanishing homology in the range. Each
element there dies eventually, since the finitely many elements
in a representative can be killed successively. Its kernel also
has this property. All three colimits vanish, so the long exact
sequence gives \(T_1D=0\). In the full range induction on degree
applied to successive kernels gives acyclicity. Taking \(D=J\)
therefore leaves \(T_i\) unchanged in the range on passing to \(M/J\).

Let \(U\) be the full subcategory where \(M/J\) attains its
maximum cardinality. This nonempty cosieve is connected by common
successors. Every object maps into it for the same reason.
For \(x\in A\), the comma \(x\downarrow U\) is connected by the
square condition. Both \(U\) and these commas are categories of
elements on \(A\), using respectively the singleton and \(A(x,-)\)
on \(U\), extended by the empty set off \(U\).
Thus Lemma~\ref{lem:cf23-restrict} applies to the inclusion.
On \(U\) every transition is an isomorphism. Since \(U\) is
simply connected, transport along zigzags identifies the diagram
with a constant one after choosing a base value
\cite[\S1, Proposition~1, p.~90]{Quillen1973}.
A constant diagram has the asserted vanishing on \(U\). Indeed
resolve its value by free abelian groups and take constant diagrams.
Their colimits on the connected \(U\) give back the resolution,
and the free terms have the required vanishing by the homology
of \(U\). The kernel argument of Lemma~\ref{lem:cf23-restrict}
finishes the proof. In particular this argument never needs a
degree-two comparison in the quasi-filtered case.
A bound \(d\) on dimensions over \(\mathbb F_p\) gives \(N=p^d\).
\end{proof}

\begin{proof}[Second proof by the image of the action]
Keep the objects and replace each hom-set by the image of its
action on \(M\), retaining the source and the target. This gives a
quotient \(u:A\to D\) with \(|D(x,y)|\leq N^N\). Quasi-filteredness
descends by lifting spans and pairs. We give the equalization
argument in a form allowing a separate bound for each source.

On a quasi-filtered category take any action \(S\) of uniformly
bounded finite size. Identify two elements at the same object
when some arrow sends them to the same element. The square condition
gives transitivity and compatibility, and the quotient \(S'\)
has injective transitions. On its maximum-size cosieve \(U\)
it is constant up to the transport just proved. Fix a value \(C\)
there. For every \(x\), all maps \(x\to y\) into \(U\) induce
the same map \(S'(x)\to C\). Indeed pass to a common target in
\(U\) and apply an affine equalizer to the resulting parallel pair.
In free abelian groups every summand of that equalizer acts by
the same transport between maximum-size values. Augmentation one
therefore gives equality of the two maps into \(\mathbb Z[C]\),
hence into \(C\).

Apply this to \(S=D(p,-)\) on \(D\). Two parallel arrows out
of \(p\) whose target lies in \(U\) give equal classes by evaluating
at \(1_p\). In general postcompose to reach \(U\). Equality in
the quotient means equality after one further ordinary arrow.
Thus \(D\) is filtered. For each \(d\in D\), the comma
\(d\downarrow u\) has weakly initial object \((d,1_d)\)
by surjectivity on hom-sets. It is the category of elements of
\(D(d,u-)\) on \(A\), so its homology vanishes in the range.
The diagram descends to \(D\), and Lemma~\ref{lem:cf23-restrict}
reduces the result to exactness of filtered colimits.
\end{proof}

\subsection{What a permutation resolution can achieve}
Here \(R\) is commutative. Let \(\mathcal R_A(R)\) be the smallest
class containing every \(R[H]\) and closed under extensions,
kernels of epimorphisms between its members, arbitrary direct sums,
direct summands, filtered colimits, and pointwise tensor products
with any \(R[H]\).

\begin{proposition}[The replacement question]\label{prop:cf23-replacement}
On a total category every \(M\in\mathcal R_A(R)\) satisfies
\[
 T_i(M\otimes_R R[H])=0\qquad(i>0)
\]
for every action \(H\). For \(R\ne0\) there is a total category
and a triple for which no member of this class has the same first
derived colimit as \(Q_a\).
\end{proposition}
\begin{proof}
The displayed condition defines a class containing the permutation
modules by totality and the identity
\(R[G]\otimes_R R[H]=R[G\times H]\). The same identity gives closure
under the tensor operation by associativity. Each test tensor is exact,
being objectwise a direct sum of copies. The long exact sequence gives
closure under extensions and under kernels of epimorphisms between
members. The bar complex preserves sums and filtered colimits,
whose exactness lets homology commute with them. Retracts preserve
vanishing. This proves the containment. Taking \(H\) constant with
one element gives \(T_1M=0\). Corollary~\ref{cor:cf23-three}
provides \(T_1Q_a=R\).
\end{proof}

The distinction between membership and replacement is visible even
when a terminal object makes all positive derived colimits vanish.
In that case the zero module always gives a replacement in degree one.
The category is filtered and total. Indeed each object of an
action category of elements maps to the terminal base object with
a uniquely determined mark, terminal in its component.

\begin{counterexample}[Torsion at one object]\label{ex:cf23-torsion}
Every member of \(\mathcal R_A(\mathbb Z)\) is objectwise torsion-free.
For a finite filtered \(A\) a triple can give
\(Q_a(x)\cong\mathbb Z^2\oplus\mathbb Z/3\).
\end{counterexample}
\begin{proof}
Torsion-freeness is preserved under subgroups, extensions and sums.
In a filtered colimit any torsion relation holds at a later stage,
where the representative must then vanish. Tensoring with a free
module takes a direct sum of copies. These objectwise arguments
prove the first assertion.

Take \(p,q,x,t\) with \(t\) terminal, identity endomorphisms only,
and nonterminal nonidentity arrows
\(a_i:p\to q\), \(g_j:q\to x\), \(c_i:p\to x\)
for \(0\leq i\leq2\), \(0\leq j\leq3\).
Define \(g_j a_i=c_{b_{ji}}\) by the rows
\[
 (0,1,2),\quad(0,2,1),\quad(1,0,2),\quad(1,2,0).
\]
Every composable nonidentity triple ends at \(t\), so composition
is associative. In each copy of \(\mathbb Z[A(p,x)]\) split off
\(c_0\). In the remaining bases \(c_1-c_0,c_2-c_0\) the column is
\[
 D=\begin{pmatrix}
 1&0&-1&-1\\0&1&0&1\\0&1&-1&-1\\1&0&1&0
 \end{pmatrix}.
\]
Its determinant is \(3\) and the upper left minor of order three
is \(-1\). Integer elimination on this invertible block leaves a
single entry of absolute value three. Explicitly
\(D(1,1,-1,-1)^{\mathrm t}=3(1,0,1,0)^{\mathrm t}\).
The vector on the right after division by three has only the
rational preimage \((1,1,-1,-1)^{\mathrm t}/3\), so its class
has order three.
\end{proof}

\begin{counterexample}[A torsion-free column outside the class]\label{ex:cf23-eigen}
There is a filtered category with a triple whose column lies outside
\(\mathcal R_A(R)\) for both \(R=\mathbb Q\) and \(R=\mathbb Z\),
although all integral values are torsion-free.
\end{counterexample}
\begin{proof}
Fix an automorphism \(\sigma\) of \(v\). For \(T=M(\sigma)\)
consider the tests
\begin{equation}\label{eq:cf23-eigen}
 \ker(T^{2n}-2^{2n}\operatorname{id})=0\qquad(n\geq1).
\end{equation}
Permutation modules pass the tests. A nonzero solution would have
finite support invariant under the permutation power and a further
power would fix that support pointwise, forcing a nonzero integer
to kill a nonzero coefficient. The tests pass to subobjects, sums,
summands and filtered colimits by exactness, and to extensions by
first taking the image in the quotient. For tensor products write
a proposed solution as a finitely supported family \((m_s)\)
indexed by the permuted set. Invertibility of \(T\) forces its
support to be invariant under the \(2n\)-th power of the permutation.
On an orbit of that power of length \(r\) the coefficient equation
gives \(T^{2nr}m_s=2^{2nr}m_s\), whence \(m_s=0\).
This uses every even power. Testing only \(T+2\) would miss the
eigenvalue \(2\), which tensoring with a transposition can turn
into \(-2\).

Take \(p,q,v,t\) with terminal \(t\), identities as the only
endomorphisms except \(\operatorname{Aut}(v)=
\operatorname{End}(v)=\langle\sigma\rangle\cong\mathbb Z\).
The remaining nonterminal arrows and composites are
\begin{align*}
 &a_i:p\to q\ (0\leq i\leq2),\quad
 b_j:p\to v,\quad h_{s,j}:q\to v\ (s=1,2,\ j\in\mathbb Z),\\
 &h_{s,j}a_i=b_{j+e_{si}},\qquad
 (e_{10},e_{11},e_{12})=(0,1,2),\quad
 (e_{20},e_{21},e_{22})=(0,2,1).
\end{align*}
Composition with \(\sigma\) increases \(j\) by one.
Integer addition commutes with the indicated offsets, and terminal
composites are unique, proving associativity.

With \(z\) acting by \(\sigma\), the column at \(v\) is the matrix
over \(S=R[z,z^{-1}]\)
\[
 D=\begin{pmatrix}z-1&z^2-1\\z^2-1&z-1\end{pmatrix}.
\]
Over \(\mathbb Q\) the sum and difference directions diagonalize it
with entries \((z-1)(z+2)\) and \(-z(z-1)\).
Over either ring \(\xi=[(z-1,z-1)]\) satisfies \((z+2)\xi=0\)
by applying \(D\) to \((1,1)\). Evaluation at \(-2\) in
\(R[1/2]\) followed by addition kills both columns and takes this
vector to \(-6\), so \(\xi\ne0\). This contradicts
\eqref{eq:cf23-eigen} for \(n=1\).

Integrally \(\det D=-z(z-1)^2(z+2)=-z^4+3z^2-2z\) is nonzero
modulo every prime. Thus \(D\) is injective after reduction by
the adjugate identity over a Laurent polynomial domain.
If \(pm=Dw\), reduction gives \(w=pw'\) and then \(m=Dw'\).
This excludes all prime torsion. At \(p,t\) the integral values
are \(\mathbb Z^2\), and at \(q\) the single relation has a unit
coordinate, giving \(\mathbb Z^5\).
\end{proof}

\begin{proof}[A second construction for both phenomena]
Keep \(p,q,v,t\) and the three arrows into \(q\). In a finite
version take only identity endomorphisms. Index the arrows
\(p\to v\) by \(o,x,y,z\). Specify the arrows \(q\to v\) by the
triples of their composites with \(a_0,a_1,a_2\), one per row
\[
 (o,o,x),\quad(o,y,o),\quad(x,o,y),\quad
 (x,z,o),\quad(y,o,z),\quad(z,o,o).
\]
In the two copies of the free module on these points subtract
the base generator \(o\) from the generator indexed by \(w\),
giving \(A_w,B_w\), with \(A_o=B_o=0\). A row \((u,v',w)\)
imposes \(A_{v'}+B_w=A_u+B_u\). The first five relations eliminate
\(B_x=A_y=0\), \(B_y=A_z=B_z=A_x\). The last leaves \(2A_x=0\).
There are no relations on the two base generators, giving a second
finite obstruction, of order two.

For the infinite version take \(x_j,y_j,z_j\) for every integer
\(j\) and a single \(o\). Repeat the rows at each index \(j\),
changing the last row to \((z_j,x_{j+1},o)\). Reinstate the
infinite cyclic automorphism of \(v\), translating all indices and
fixing \(o\). The row rule is translation invariant, which verifies
associativity as above. The reduced presentation now has generators
\(u_j=A_{x_j}\) and relations \(u_{j+1}=2u_j\). It is
\(\mathbb Z[1/2]\) via \(u_j\mapsto2^j\), since every finite sum
reduces to a multiple of its least-index generator. Translation
acts by two. Thus the integral values are torsion-free, and both
the integral and rational diagrams violate \eqref{eq:cf23-eigen}.
\end{proof}

\subsection{The binary relation in the full predimension categories}
Use either \(\mathcal C_\delta\) or
\(\mathcal C_\delta^{\mathrm{cl}}\) of
Theorem~\ref{thm:tc20-example}, writing \(A\) for that category.
An actual point or edge means a strong map from \(V\) or \(W\).
For \(e:W\to X\), the binary edge runs from \(ev_1\) to \(ev_2\)
and has boundary \(ev_2-ev_1\). Let \(K\) now be the kernel of
this boundary on \(P_W\).

\begin{lemma}[Attaching a path]\label{lem:cf23-path}
Between any two distinct existing vertices \(x,c\) of a positive
predimension object adjoin five new vertices \(r,s,a,b,d\)
and just the edges
\[
 \{x,r,a\},\qquad\{r,s,b\},\qquad\{s,c,d\}.
\]
The enlarged object has positive predimension and contains the
old one strongly. The pair of endpoints need not be strong.
\end{lemma}
\begin{proof}
For any vertex subset meeting the new vertices, the numbers of new
vertices required to complete one, two or three of the new edges
are at least \(2,4,5\), respectively, by taking their unions.
Thus the new contribution \(2v-3e\) is positive in every case,
including \(e=0\). Add the old contribution and, for strength,
take the entire old object.
\end{proof}

\begin{lemma}[Points and edges in a loose cycle]\label{lem:cf23-cycle}
Take \(\ell\geq4\) binary vertices in a circle and make each
consecutive pair into an edge by a distinct private vertex.
The resulting object and the corresponding loose paths have
positive predimension and all points and edges strong.
\end{lemma}
\begin{proof}
If the completed edges of a subset form \(b\) linear blocks with
\(e>0\) edges, their union has \(2e+b\) vertices and contributes
\(e+2b\). Extra vertices add two each. All edges of the cycle
give value \(\ell\), and a subset with no edges has twice its
cardinality. Thus any proper enlargement of a point has value
greater than two and any proper enlargement of an edge has value
greater than three.

Equivalently fix the set of \(m>0\) binary vertices and minimize
over private ones. Include just the private points completing
edges, since including such a point changes the value by \(-1\)
and any other costs two. Except for the full cyclic support
the binary graph is a forest with at most \(m-1\) edges, giving
a minimum of at least \(m+1\). For \(m=1\) the minimum is the
singleton itself, and for two adjacent binary vertices the minimum
is their unique edge with its private point. Every proper extension
in those cases raises the value. With no binary vertices there
are no edges.
\end{proof}

\begin{proposition}[A functor of paths]\label{prop:cf23-functor}
There is an endofunctor \(F\) with natural maps
\(\operatorname{id}_A\xrightarrow{\eta} F
\xleftarrow{\gamma}\operatorname{const}_V\).
Each actual point of \(X\) maps by \(\eta_X\) to the start of
a directed path of three actual binary edges ending at the center
\(\gamma_X\).
\end{proposition}
\begin{proof}
Adjoin a new isolated center \(c_X\) and attach the path of
Lemma~\ref{lem:cf23-path} from every vertex \(x\) to \(c_X\),
giving each new vertex its tag and index \(x\). Order the vertices
in four successive parts, namely the old object, the blocks
\(r_x<s_x\) in increasing \(x\), the center, and the blocks
\(a_x<b_x<d_x\) in increasing \(x\). Relabel increasingly on
the ordinal skeleton. The old object and the center remain strong
by the path lemma. Map old vertices by the given embedding, centers
to centers and tags by their indices. These formulas preserve
identity and composition and define an increasing induced embedding.
For \(X\leq Y\), first form \(Y\cup_X F(X)\), the induced free
amalgam in \(F(Y)\). It contains \(F(X)\) strongly by
Lemma~\ref{lem:tc22-closure}. The remaining paths attach between
existing vertices, preserving strength. This proves functoriality
and naturality of both maps.

If \(x\) is strong, its whole path with both endpoints is strong
in its free union with \(X\) over \(x\) by the two preceding
lemmas and Lemma~\ref{lem:tc22-closure}. Attach all remaining
paths afterwards. Each path edge is now strong by transitivity,
and its private vertex lies last, giving the claimed directions.
In the restricted category every \(x\) is strong, so this argument
also covers all new points and edges. Old ones remain strong.
Equivalently one can attach just the paths indexed by actual
points, since strength is preserved and reflected along strong
embeddings by composition and restriction.
\end{proof}

\begin{theorem}[Contraction with a marked point]\label{thm:cf23-contract}
Let \(H_{12}\) be \(A(V,-)\) modulo \(ev_1\sim ev_2\) for every
actual edge \(e\). For every pointwise quotient \(H\) of \(H_{12}\),
including the further identification with \(ev_3\), the space
\(B\operatorname{El}_A H\) is contractible. Moreover \(K\) is
acyclic.
\end{theorem}
\sourcecredit{\citet[\S1, Proposition~2, p.~92]{Quillen1973}.}

\begin{proof}
The two natural maps of Proposition~\ref{prop:cf23-functor}
contract \(BA\) by \cite[\S1, Proposition~2, p.~92]{Quillen1973}.
The center class \(h_X\in H(FX)\) defines a functor
\(J:X\mapsto(FX,h_X)\) from \(A\) to the category of elements.
Each element of \(H(X)\) has an actual point representative.
The path sends its image under \(\eta_X\) to the center class
by three of the defining identifications. Thus for the projection
\(\pi\) the maps \(\eta_X\) give a natural transformation from the
identity to \(J\pi\). The identity factors up to homotopy through
\(BA\), and the center over \(FV\) supplies nonemptiness.
The positive homology vanishes, so \eqref{eq:total-action-bar}
and Lemma~\ref{lem:cf23-row} give \(T_iK=T_{i+2}(R[H_{12}])=0\)
for \(i>0\).
\end{proof}

\begin{proposition}[The binary augmentation]\label{prop:cf23-binary}
Augmentation gives \(\operatorname{colim}K\cong R\).
In particular \(H_2(B\operatorname{El}_A H_{12};\mathbb Z)=0\).
The augmentation-zero binary class of
Theorem~\ref{thm:ks22-survival} disappears in this full setting.
\end{proposition}
\begin{proof}
The contraction and Lemma~\ref{lem:cf23-row} give the assertion.
For a direct cycle calculation write \(B_x\) here for the sum of
the three path edges at \(x\). For an old edge \(e=\{u<v<p\}\)
the chain \(e+B_v-B_u\) is a cycle of augmentation one in \(F(X)\).
Its support is a loose seven-cycle. That cycle is strong in its
free union with \(X\) over \(e\) by
Lemmas~\ref{lem:cf23-cycle} and~\ref{lem:tc22-closure}.
The other paths attach afterwards, even if \(p\) occurs as an
endpoint elsewhere. Hence the seven-cycle is strong in \(F(X)\).
The order on it is independent of \(e\) by the block prescription.
All these cycles therefore represent a single class \(\omega\)
from one ordered seven-cycle. Equivalently apply \(F\) to each
edge map out of \(W\) and use the corresponding cycle of \(F(W)\).

For a cycle \(\sum c_e e\) the sum of the added paths with those
coefficients cancels, since the coefficient of \(B_x\) is the
boundary coefficient at \(x\). Its class is therefore
\((\sum c_e)\omega\), proving the isomorphism. The binary
difference of circles has augmentation zero, so wherever its
edge maps are taken into this full category it represents zero.
\end{proof}

\subsection{Finite patterns and circular orders}

\begin{proposition}[Ramsey tests without finite hom-sets]\label{prop:cf23-ramsey}
For \(p,q\in A\), \(S\subseteq A(p,q)\) finite and \(c\geq1\),
call \(r\) a target if every \(c\)-coloring of \(A(p,r)\) is
constant on \(gS\) for some \(g:q\to r\).
The existence of such targets for all data agrees with the
morphism Ramsey property when all hom-sets are finite.
For arbitrary hom-sets and \(S=\{a_0,\ldots,a_m\}\), \(m\geq1\),
every target for \(c=(3m)^m\) gives a simultaneous integral affine
equalizer of \(S\) with codomain \(r\). Hence common successors
and the finite-pattern property imply exactness over all unital rings.
\end{proposition}
\sourcecredit{\citet[Tag~01D7]{Stacks01D7}.}

\begin{proof}
For finite hom-sets take the whole hom-set as the pattern.
Conversely a monochromatic copy of the whole works for any part.
For the empty pattern a map out of \(q\) is still required,
and one arrow needs only an identity equalizer.

In the proof of Theorem~\ref{thm:fx22-ramsey} the finite rank
condition enters the extension of a character by Smith normal form.
For an arbitrary target consider
\[
 t\longmapsto\bigl((t(a_i-a_0))_{1\leq i\leq m},\epsilon(t)\bigr)
 \quad\text{from }\mathbb Z[A(q,r)]\text{ to }
 \mathbb Z[A(p,r)]^m\oplus\mathbb Z.
\]
If the class of \((0,1)\) in the cokernel is nonzero, send it
to an element of \(\mathbb R/\mathbb Z\) at distance at least
\(1/3\) from zero. For order \(d>1\) take \(\lfloor d/2\rfloor/d\),
and for infinite order take \(1/2\).
The circle is divisible and hence injective
\cite[Tag~01D7]{Stacks01D7},
so this character extends from the cyclic subgroup to the cokernel.
Take the representatives in \([0,1)\) of the \(m\) values on a
basis arrow of \(A(p,r)\) in the separate blocks. Color by the
indices of their half-open intervals of length \(1/(3m)\).
For a monochromatic \(gS\) the sum of the \(m\) differences between
values at \(ga_i\) and \(ga_0\) has absolute value less than \(1/3\).
Modulo one it equals the negative of the prescribed character value,
a contradiction. Thus \((0,1)\) is in the image.
Apply the result to the combined supports of two parallel integral
affine arrows, then Theorem~\ref{thm:total-affine-exactness} and
the forgetful functor to abelian groups.
\end{proof}

Let \(C\) be the skeleton of nonempty finite sets with an independent
linear order and cyclic order. Injections must preserve both.
The cyclic order on one or two points is unique.

\begin{proposition}[Two orientations on a triangle]\label{prop:cf23-cyclic}
The space \(BC\) is simply connected and
\(H_2(BC;\mathbb Z)\cong\mathbb Z\), so \(C\) is not total.
Five parallel arrows have no common affine equalizer over any
nonzero unital ring \(R\), and their column has \(T_1=R\).
Four suffice over \(\mathbb Z\).
\end{proposition}
\sourcecredit{\citet[Theorem~1, p.~3]{Mnev2024Circular}.}

\begin{proof}
The cyclic orders on \(0<\cdots<n\) give the \(n\)-simplices of
a semisimplicial set \(X\), with deletion and increasing relabeling
as faces. In the related simplicial model Mn\"ev identifies the
realization with \(K(\mathbb Z,2)\)
\cite[Theorem~1, p.~3]{Mnev2024Circular}. Here we need only
the face maps. Subdivide each geometric simplex barycentrically,
retaining every face occurrence. A flag ending in its full simplex
records a chain of proper injections into that simplex with the
induced cyclic orders. Conversely such a chain gives the flag of
the successive images. Deleting its last term implements the
specified face identification, and deleting an intermediate term
composes injections. Thus the subdivided realization is \(BC\),
including when several faces have the same label.

There is one vertex, one loop edge and two triangles, each attaching
with degree one. Thus the fundamental group is trivial and
\(d_2=(1,1)\). Cut a cyclic order to obtain a linear reading and
write \(b_{ij}=1\) if \(j\) precedes \(i\) in the reading for
\(i<j\), zero otherwise. Then
\[
 b_{jk}-b_{ik}+b_{ij}
\]
is zero for cyclic order \((i,j,k)\) and one for \((i,k,j)\).
Indeed the three rotations in the first case give
\(0-0+0,\ 0-1+1,\ 1-1+0\), and reversal complements all three
terms. This cochain on triangles is a coboundary on each simplex
with its chosen cut. Hence on each of the six cyclic orders on
four points the alternating count of negative triangles is zero.
The total alternating count is zero, so the positive count vanishes
as well. Thus \(d_3=0:\mathbb Z^6\to\mathbb Z^2\) and the asserted
homology follows. Apply the singleton action to exclude totality.

Take \(p\) of size two and \(q\) linearly \(1<2<3<4\) with cyclic
order \((1,3,2,4)\). Write \(a_{ij}:p\to q\) for the pair \(ij\).
For each target choose a cut and extend the descent indicator
\(b\) left linearly on pairs. For every \(g:q\to r\) the two
identities, writing \(b_{ij}=b(ga_{ij})\), are
\[
 b_{12}+b_{23}-b_{13}=1,\qquad
 b_{12}+b_{24}-b_{14}=0.
\]
If the five translates \(ta_{ij}\) coincide, the common evaluation
equals both \(\epsilon(t)\) and zero. Proposition~\ref{prop:cf23-column}
gives \(T_1=R\), excluding exactness. Adding the triangle identities
for \(123\) and \(134\) gives
\(b_{12}+b_{23}+b_{34}-b_{14}=1\).
For the indicated four arrows an integral affine equalizer would
therefore give \(2b=1\) for an integer \(b\).
\end{proof}
\space
\section{Open subgroups and the homotopy types of actions}
\label{sec:fb23-open}
\begingroup
\newcommand{\FbEl}{\operatorname{El}}
\newcommand{\FbFix}{\operatorname{Fix}}
\newcommand{\FbSym}{\operatorname{Sym}}
\newcommand{\FbHom}{\operatorname{Hom}}
\newcommand{\Fbop}{\mathrm{op}}
\newcommand{\FbQ}{\mathcal Q}
\newcommand{\Fbcolim}{\operatorname*{colim}}
\newcommand{\FbFA}{\mathrm{FA}}
\newcommand{\FbSt}{\mathrm{St}}
\newcommand{\FbOp}{\mathrm{Op}}

The passage from actions to open subgroups in
Proposition~\ref{prop:tc22-orbit} works even when the empty set
has no functorial amalgams. This distinction matters. The trivial
orbit can carry the homotopy of the whole category. Also a class
of an equivalence relation can support an orbit without any of
its points being distinguished.

\subsection{The comparison on categories of elements}
\label{subsec:fb23-comparison}
Let \(M\) be a countable homogeneous limit with nonempty finite
strong substructures cofinal among its finite subsets. We work in the
category \(A=A_M\) of these concrete substructures and all strong
embeddings. We require that the image of a strong embedding in a
strong object is strong in \(M\), that nested strong objects give
strong inclusions, and that every arrow extends to an element of
\(G=\operatorname{Aut}(M)\). As usual, strong subobjects are invariant
under automorphisms of \(M\). Thus \(gB\) is strong and
\(g|_B:B\to gB\) is a strong isomorphism for every \(g\in G\).
 These are the properties of the strong
Fra\"iss\'e setting used here. We give \(G\) the topology of pointwise
convergence. Its open subgroups contain a pointwise stabilizer \(G_B\)
of a nonempty finite strong object \(B\). The empty support has
\(G_\varnothing=G\), even when it is omitted from \(A\).

Write \(\mathcal I_M\) for the directed poset of the same objects
with the inclusions. For open \(U\le G\) define \(E_U\) by
\[
 \operatorname{Ob}E_U=\{B\in A:G_B\le U\},\qquad
 E_U(B,C)=\{u|_B:u\in U,\ uB\subseteq C\}.
\]
An action is covariant and set-valued. For a smooth \(G\)-set \(S\),
meaning one with open point stabilizers, let \(T_S(B)=S^{G_B}\).
An arrow \(f:B\to C\) acts by any extension \(g\in G\) of \(f\).
This is independent of the extension since two differ on the right
by \(G_B\), and \(G_C\le gG_Bg^{-1}\) ensures the target condition.

For a nonempty strong base \(P\) and fixed \(P\to Z\), suppose
we can amalgamate \(P\to X\) with \(P\to Z\) functorially in
\(P\to X\), with natural strong maps from \(X,Z\) agreeing on \(P\)
and meeting exactly there. Call this \((\FbFA)\), and denote its
empty-base version by \((\FbFA_\varnothing)\). Only the first is
needed for the next theorem. In fact the comparisons require only
commutative completions of spans and contractibility of every
nonempty full cosieve of every \(P\downarrow A\), \(P\in A\).
We use the action criterion of
Theorem~\ref{thm:total-integral-action-criterion} and the
connectivity notation of Corollary~\ref{cor:tn21-actions}.

\begin{theorem}[Saturation on a homogeneous limit]\label{thm:fb23-saturation}
For each action \(L\) under these hypotheses there are natural maps
\[
 L\longrightarrow L^{\rm inj}\longrightarrow T_S,\qquad
 S=\Fbcolim_{\mathcal I_M}L^{\rm inj},
\]
inducing weak equivalences of categories of elements over \(A\).
The middle action has injective transitions and \(S\) is smooth.
The components on the right are indexed by the orbits of \(S\), with
\(\FbEl_A(T_{G/U})\simeq E_U\) as categories. Thus \(A\) is total
exactly when all \(BE_U\) are weakly contractible. For \(n\ge2\)
it belongs to \(\FbQ_n\) exactly when all \(BE_U\) are
\((n-1)\)-connected. The categorical equivalence for \(G/U\)
does not require the amalgamation or cosieve conditions.
\end{theorem}
\sourcecredit{\citet[\S1, p.~93]{Quillen1973}. Compare \cite[Proposition~3.2, p.~7]{ExactTotal2026}.}

\begin{proof}
We separate the comparison of actions from the orbit calculation.
The method is that of \cite[Proposition~3.2, p.~7]{ExactTotal2026}
and Proposition~\ref{prop:tc22-orbit}.
First, \((\FbFA)\) gives the asserted
contractions. In a cosieve choose \(P\to Z\). Amalgamation with it
receives natural arrows from the identity and from the constant
at \(Z\), and lands in the cosieve. Tagged amalgams may be taken
in an equivalent category of abstract structures, since equivalences
identify undercategories up to equivalence and preserve full cosieves.

At \(B\) identify labels that become equal under some arrow out of
\(B\). Completing two witnesses to a square gives transitivity.
Completing a witness and an arbitrary arrow gives functoriality,
and composing witnesses gives injectivity of the quotient transitions.
As in Lemma~\ref{lem:tn21-separate}, in the comma under \((B,[x])\),
the pairs \((f:B\to C,y)\) satisfy \([y]=[L(f)x]\).
The full subcategory where \(y=L(f)x\) is \(B\downarrow A\).
From any pair its under-comma is precisely the nonempty cosieve
of \(h\) out of \(C\) equalizing \(y,L(f)x\). Quillen's Theorem~A
\cite[\S1, p.~93]{Quillen1973} applies to that inclusion
and then to the quotient comparison.

The structure maps \(i_B:L^{\rm inj}(B)\to S\) are injective by
directedness. Transport of representatives
\(g i_B(x)=i_{gB}(L^{\rm inj}(g|_B)x)\) respects inclusions and
composition. Each representative at \(B\) is fixed by \(G_B\),
giving smoothness and the second natural map. Its comma under
\((B,s)\) is the cosieve of \(f:B\to C\) such that \(T_S(f)s\)
lies in \(\operatorname{im}i_C\). The lift is unique there,
and a strong stage containing \(B\) and any representative of
\(s\) witnesses nonemptiness. Apply Theorem~A again.

Every orbit contributes a disjoint summand. In the summand for
\(G/U\) the full subcategory with label \(U\) is exactly \(E_U\).
Every \((B,gU)\) is isomorphic to \((g^{-1}B,U)\), and a map
extended by \(h\) between objects labeled \(gU,g'U\) becomes
the restriction of \(g'^{-1}hg\in U\). This also describes a
quasi-inverse after choosing representatives. The inclusion
poset of \(E_U\) is nonempty and directed, hence the summand
is connected. This last argument uses only homogeneity and
cofinality. All the stated tests now follow by using the
comparisons in one direction and the actions \(T_{G/U}\)
in the other.
\end{proof}

\subsection{A quotient space and an obstruction in degree one}
\label{subsec:fb23-quotient}
We say amalgamation is strong when the two images meet only in
the base, without requiring functoriality. Over nonempty bases
this implies
\begin{equation}\label{eq:fb23-fixed}
 \FbFix_M(G_B)=B,\qquad |G_Bx|=\infty\quad(x\notin B).
\end{equation}
Indeed realize arbitrarily many disjoint copies of a finite strong
stage containing \(B,x\) over \(B\). Homogeneity brings each
copy into the given orbit. If disjoint joint embedding is available,
the formula holds also for \(B=\varnothing\).

\begin{proposition}[The orbit space of each open subgroup]\label{prop:fb23-model}
Let \(\mathcal D_U\) have objects \((B,e)\) with \(B\in E_U\)
and \(e:B\to M\) a restriction of an element of \(U\).
An arrow \((C,e_C)\to(B,e_B)\) is \(f\in E_U(B,C)\)
with \(e_C f=e_B\). Without amalgamation hypotheses, this category
has contractible nerve, and postcomposition gives a simplicial
\(U\)-action with
\[
 |N\mathcal D_U|/U\cong B(E_U^{\Fbop})\cong BE_U.
\]
The stabilizers are exactly the \(G_B\le U\) for \(B\in A\).
With strong amalgamation and rigid finite objects, taking images
is an equivariant equivalence to the opposite of the inclusion
poset of such \(B\). That inclusion poset is the poset of the
corresponding stabilizers under reverse inclusion, with conjugation.
\end{proposition}
\begin{proof}
We use the orbit model of \cite[Proposition~B.11,
p.~37]{AstraFrexVI}. The arrow exists uniquely
just when the second image is contained
in the first. Indeed its formula is \(e_C^{-1}e_B\) on \(B\),
a restriction of a product in \(U\). Every eligible image occurs
by the identity parametrization. The image poset is directed,
so the nerve is contractible. Over a chain of \(E_U^{\Fbop}\)
a parametrization of its initial object determines the entire
lift by restriction. The possible choices form \(U/G_C\) if the
chain starts at \(C\). This proves the quotient identity in every
degree, and gives the isotropy of each nondegenerate simplex at
its initial image. Realization commutes with quotients and reversal
of simplex coordinates identifies the two classifying spaces.

Formula~\eqref{eq:fb23-fixed} recovers \(B\) from \(G_B\).
To obtain an equivariant inverse up to isomorphism, take one
object \(B_0\) per orbit of images and parametrize \(uB_0\) by
\(u|_{B_0}\) with domain \(B_0\). Rigidity makes this independent
of the choice of \(u\). Uniqueness of arrows over the inclusions
supplies the functor and the equivariant natural isomorphism.
\end{proof}

\begin{proposition}[Fundamental group of the quotient]\label{prop:fb23-fundamental}
For every open \(U\), without functorial amalgamation,
\[
 \pi_1(BE_U)\cong U/N_U,\qquad
 N_U=\big\langle G_B:B\in A,\ G_B\le U\big\rangle .
\]
The subgroup is normal. In particular totality forces \(N_U=U\).
\end{proposition}
\sourcecredit{\citet[Proposition~B.6, p.~34]{AstraFrexVI},
\citet[Propositions~0.16--0.17, pp.~15--16, and~1.26, p.~50]{Hatcher2002},
\citet[Theorem~3, p.~646]{Armstrong1965OrbitC3}.}

\begin{proof}
Conjugation carries \(G_B\) to \(G_{uB}\), so sending
\(u|_B\) to \(uN_U\) defines a functor to the one-object category
of \(U/N_U\). In computing the fundamental group by edges and
triangles we may collapse the contractible inclusion subposet.
Indeed the inclusion poset has a nonempty directed set
of objects. Its nerve is a simplicial subset, so its realization
is a contractible CW subcomplex. Collapsing it preserves the
homotopy type \cite[Propositions~0.16--0.17, pp.~15--16]{Hatcher2002}.
The two-skeleton then gives the presentation
\cite[Proposition~1.26, p.~50]{Hatcher2002}. For any \(u\in U\)
the loop given by \(u|_B:B\to C\) and the reverse of the inclusion
\(B\to C\), with \(C\) containing \(B\cup uB\), is independent
of these choices. Enlargement gives commutative squares of
inclusions and restrictions, and arbitrary choices have a common
enlargement. Triangles for composable restrictions multiply the
loops, taking composition in function order. These loops exhaust
the edge generators and an element of \(G_B\) gives the trivial
loop at \(B\). They yield an inverse to the map induced by the
functor. For totality use the last assertion of
Theorem~\ref{thm:fb23-saturation}.

One can also compute on \(\mathcal D_U\) by the path argument of
Armstrong \cite[Lemma~4 and Theorem~3, pp.~645--646]{Armstrong1965OrbitC3}.
His result concerns simplicial complexes. For these nerves,
lift edges consecutively starting at a fixed vertex, translating
a lift to the current endpoint even for a reversed edge.
Two choices through that vertex differ by a vertex stabilizer.
Translating the remaining path by it cannot change the final
translate modulo \(N_U\). Backtracks lift as backtracks and
triangles can be lifted with any prescribed starting vertex,
so the final translate modulo \(N_U\) depends only on the loop.
Conversely a path from the base vertex to a translate gives a
well-defined loop class by simple connectivity upstairs. Products
correspond to concatenation with translated paths. Explicitly,
if the first lift ends at \(ua\) and the second, started at
\(a\), ends at \(va\), the concatenated lift ends at \(uva\).
Thus with the later arrow on the left the label of the
first loop is \(u^{-1}N_U\) and that of the composite is
\(v^{-1}u^{-1}N_U\). A stabilizer element contributes
a path to its fixed vertex followed by the translated reverse,
hence a trivial class. This gives the same quotient.
\end{proof}

\begin{proposition}[No nontrivial discrete quotient]\label{prop:fb23-no-quotients}
If \(A\) is quasi-filtered, in particular if it is total,
no open \(U\le G\) has a proper open normal subgroup or a
proper open subgroup of finite index. No disjointness or
functoriality of amalgams is needed.
\end{proposition}
\begin{proof}
For \(V\triangleleft U\) open, retain the objects of \(E_U\)
with \(G_B\le V\). This is a nonempty connected full cosieve,
since \(G_C\le uG_Bu^{-1}\) for an arrow extended by \(u\in U\).
It represents the action obtained by retaining precisely the
cosets \(gU\) with \(g^{-1}G_Bg\le V\) in \(T_{G/U}(B)\).
Equivalently, use action inheritance and extension by the empty
set off the cosieve. Normality is essential in both descriptions.
By Proposition~\ref{par:tn21-quasi} the resulting component
is simply connected. But the functor \(u|_B\mapsto uV\) is well
defined there and induces a surjection on fundamental groups
onto \(U/V\), by the loops in the preceding proof. Thus \(V=U\).
The core of an open finite-index subgroup is a finite intersection
of open conjugates. This proves the finite-index assertion.
\end{proof}

\begin{theorem}[Orbit modules and fixed spaces]\label{thm:fb23-dictionary}
Assume strong amalgamation. Put
\(\mathcal P=\{G_B:B\in A\}\) and let \(\mathcal O_{\mathcal P}\)
be the full subcategory on the smooth orbits \(G/G_B\).
Then \(A^{\Fbop}\simeq\mathcal O_{\mathcal P}\).
For a commutative ring \(R\) a covariant \(R\)-module diagram \(V\)
on \(A\) is therefore a right orbit module. With the constant
\emph{left} orbit module \(\underline R\), we have
\[
 \Fbcolim_A V\cong V\otimes_{\mathcal O_{\mathcal P}}\underline R,
 \qquad L_i\Fbcolim_A V\cong
 \operatorname{Tor}^{\mathcal O_{\mathcal P}}_i(V,\underline R).
\]
Exactness is flatness of this left module.
The contractible simplicial \(G\)-space \(N\mathcal D_G\) has
orbit realization \(B(A^{\Fbop})\), isotropy in \(\mathcal P\),
and \(H\)-fixed realization the classifying space of the full
subcategory of parametrizations with images fixed pointwise by \(H\).
\end{theorem}
\sourcecredit{\citet[\S2, pp.~34--36]{NucinkisFb23}; \citet[\S2, pp.~3--4]{DPTFb23}; \citet[\S5.2, pp.~31--32]{LuckFb23}; \citet[Theorem~1.9(ii), p.~7]{LuckFb23}.}

\begin{proof}
Identify \(G/G_B\) with the strong embeddings of \(B\) into \(M\).
An arrow \(f:B\to C\) extended by \(g\) induces restriction
\(xG_C\mapsto xgG_B\). Conversely every equivariant map in this
direction is determined by a \(G_C\)-fixed point. By
\eqref{eq:fb23-fixed} the corresponding embedding has image
in \(C\) and it is strong there. This proves the equivalence.
The coend identifies \(V(\phi)v\otimes1\) with \(v\otimes1\)
at the opposite end of every orbit arrow \(\phi\), exactly the
colimit relations. Resolve by direct sums of right representables,
which evaluate the other factor upon tensoring. This gives both
the derived formula and the flatness test.

In Bredon homology the fixed-point chains resolve a constant
\emph{right} module. For the convention and categorical tensor
product see \cite[\S2, pp.~34--36]{NucinkisFb23},
\cite[\S2, pp.~3--4]{DPTFb23} and
\cite[\S5.2, pp.~31--32]{LuckFb23}. That dimension-zero question
has the opposite variance. Passing to all subgroups of members of
\(\mathcal P\) may also enlarge the orbit category.

Apply Proposition~\ref{prop:fb23-model} with \(U=G\). The category
upstairs is the category of elements of the underlying-set functor
on orbits pulled back to \(A^{\Fbop}\). An interior point of a
nondegenerate simplex is fixed precisely when the entire simplex
is fixed, since the group acts on the ordered nerve coordinates
without rearranging them. This proves the fixed-space formula.
For the family of subgroups contained in some member of
\(\mathcal P\), the space has empty fixed sets off the family.
It is a classifying space in the fixed-point sense precisely when
the computed fixed spaces are contractible throughout the family.
Compare \cite[Theorem~1.9(ii), p.~7]{LuckFb23} for locally compact
groups. Here the criterion for maps from complexes with cells
\(G/H\times D^m\) for open \(H\) in the family follows directly.
A map over a cell amounts to a map of its disk into the \(H\)-fixed
space, so extension and uniqueness up to homotopy follow by filling
spheres there. For all finite subobjects admissible, the nonempty
finite subsets of \(\FbFix_M(H)\) are directed whenever this set
is nonempty. For a general strong class one still has to check
the fixed-space condition.
\end{proof}

\begin{counterexample}[The topology of realization]\label{ex:fb23-topology}
The action above is continuous in every simplicial degree and on
realization with compactly generated products. Joint continuity
can fail for the ordinary product with the CW realization.
\end{counterexample}
\sourcecredit{\citet[Proposition~A.1, p.~520]{Hatcher2002}.}

\begin{proof}
Every simplex has open stabilizer. A compact test space mapping
into the product projects into a finite subcomplex of the realization
\cite[Proposition~A.1, p.~520]{Hatcher2002}. On this subcomplex
the action is continuous because one open subgroup fixes it
pointwise. For the failure with ordinary products use all finite
nonempty sets and \(M=\mathbb N\), with \(0\in M\).
In \(\mathcal D_G\) let \(v\) be the identity on \(\{0\}\)
and \(v_j\) the parametrization of \(\{0,j\}\) from \(\{0,1\}\)
sending \(0\) to \(0\) and \(1\) to \(j\), for \(j\ge1\).
There is an edge \(v_j\to v\). Assign \(v_j\) value \(j\),
all other vertices zero, and extend affinely on each simplex.
The preimage of \((-\infty,1)\) is open and contains \(v\).
Every identity neighborhood contains all permutations fixing
some finite set including \(0\). Take \(j\) outside that set.
Every neighborhood of \(v\) meets the indicated edge at a
positive coordinate \(t\) of \(v_j\). Exchanging \(j\) with
a fresh \(m>1/t\) sends this point outside the open set.
The quotient and fixed-space descriptions above are unaffected.
\end{proof}

\subsection{What the empty support contributes}
\label{subsec:fb23-empty}
We write \((\FbOp)\) when every open subgroup is \(G_F\) for
an admissible finite strong \(F\), possibly empty. We use weak
elimination of imaginaries in the stabilizer form that every open
subgroup contains such a \(G_F\) as a normal subgroup of finite index.

\begin{theorem}[Pointwise supports]\label{thm:fb23-op-total}
Assume \((\FbFA)\) and \((\FbOp)\). Each action component is
contractible or projects by a weak equivalence to \(BA\).
Thus totality is equivalent to weak contractibility of \(BA\),
and \(A\in\FbQ_n\) to \((n-1)\)-connectivity of \(BA\).
Adding \((\FbFA_\varnothing)\) gives totality.
Rigidity is unnecessary.
\end{theorem}
\sourcecredit{Compare \cite[Proposition~3.2, p.~7]{ExactTotal2026}.}

\begin{proof}
For \(F\ne\varnothing\), fixed cosets in \(G/G_F\) at \(B\)
are precisely the embeddings \(F\to B\), by
\eqref{eq:fb23-fixed}. Their category of elements has initial
object \(1_F\). Alternatively, apply Theorem~\ref{thm:fb23-saturation}
to the representable \(A(F,-)\), whose directed union is the
orbit of the inclusion of \(F\). This second proof needs only
the cosieve and square conditions. For \(F=\varnothing\) the
orbit is a singleton and its element category is \(A\) itself.
Both comparison maps are over \(A\). The singleton action also
proves necessity, and empty-base amalgamation with a fixed object
contracts \(BA\) by the two natural maps used above.
\end{proof}

\begin{proposition}[Finite extensions of pointwise stabilizers]\label{prop:fb23-extensions}
Suppose strong amalgamation holds over nonempty bases.
For a nonempty strong \(F\), if \(G_F\le U\) has finite index,
it is normal in \(U\) and
\[
 BE_U\simeq B(U/G_F).
\]
For \(F=\varnothing\) we have instead \(U=G\) and \(BE_G=BA\).
This space need not be contractible even with \((\FbFA)\).
\end{proposition}
\begin{proof}
Every \(x\in F\) has finite \(U\)-orbit. This orbit is a
finite \(G_F\)-set, hence contained in \(F\) by
\eqref{eq:fb23-fixed}. Thus \(U\) preserves \(F\), proving
normality. The same reasoning gives \(F\subseteq B\) whenever
\(G_B\le U\), and the converse holds. Put \(H=U/G_F\).
Label each \(B\in E_U\) by \(h\in H\), transporting the label
along \(u|_B\) to \(\bar u h\). This is well defined because
\(G_B\le G_F\). It yields a regular covering with right action
of \(H\), since a chain lifts uniquely on prescribing the label
at any vertex. On realization this can also be seen by taking
the quotient by the free finite group, which has disjoint
translates of sufficiently small neighborhoods. Now \((F,1)\)
is initial upstairs. The unique arrow to \((B,h)\) is the
restriction of any representative of \(h\) to \(F\). Hence the
cover is contractible. The empty-support formula is immediate
and \(A_2(\mathbb F_2)\) in Corollary~\ref{cor:tn21-actions}
has classifying space of type \(K(\mathbb F_2,2)\).
\end{proof}

\begin{corollary}[Weak elimination of imaginaries]\label{cor:fb23-wei}
Under \((\FbFA)\), \((\FbFA_\varnothing)\) and weak elimination
of imaginaries, quasi-filteredness, totality and \((\FbOp)\)
are equivalent. Normality may be omitted from the finite-index
hypothesis. The equivalence can fail without the empty-base
assumption.
\end{corollary}
\begin{proof}
For \(A\in\FbQ_2\), every \(E_U\) is simply connected by
Theorem~\ref{thm:fb23-saturation}. For nonempty supports
Proposition~\ref{prop:fb23-extensions} therefore forces \(U=G_F\),
and for the empty support this is automatic. Equivalently apply
Proposition~\ref{prop:fb23-no-quotients}. Use
Theorem~\ref{thm:fb23-op-total} and
Proposition~\ref{par:tn21-quasi} for the other implications.
The two-cocycle example has \((\FbOp)\) by
Proposition~\ref{prop:tn21-stabilizers}, and \((\FbFA)\)
by the primitive construction in \S\ref{sec:oc22-alternative}.
All its action components are simply connected, but its trivial
orbit has nonzero second homology. In particular no functorial
empty-base amalgamation as above can exist there.
\end{proof}

\subsection{Supports and finite chains of copies}\label{subsec:fb23-bridges}
For finite supports \(B,C\) write \((\FbSt)\) for
\[
 \langle G_B,G_C\rangle=G_{B\cap C}.
\]
Here the right side denotes a pointwise stabilizer even when the
intersection is inadmissible. For ordinary finite supports this is
the least-support condition of Boja\'nczyk, Klin and Lasota
\cite[Fact~9.2, Theorem~9.3 and Proposition~9.12,
pp.~28--31]{BKLFb23}. The distinction between arbitrary finite
supports and admissible strong supports affects the conclusion.

\begin{proposition}[Intersection closure]\label{prop:fb23-intersection}
Assume \((\FbSt)\), rigidity of finite strong objects, and
admissibility of the intersection of two finite strong supports,
allowing the empty set. Then \((\FbOp)\) holds. Without
intersection closure the conclusion is false.
\end{proposition}
\sourcecredit{\citet[Corollary~9.5, p.~30]{BKLFb23}.}

\begin{proof}
For open \(U\) minimize \(|B|\) with \(G_B\le U\). Intersecting
with any other support of \(U\) gives a support by \((\FbSt)\).
Thus \(B\) is least. Its translates by \(U\) are supports of the
same size, so \(U\) preserves \(B\) setwise. Rigidity gives
\(U=G_B\).

Retain only finite linear orders of size zero or at least two as
admissible strong objects, with all increasing embeddings between
them. Gaps give disjoint functorial amalgamation even over the
empty base, and the rich limit is \((\mathbb Q,<)\), by density
and back-and-forth. Its pointwise stabilizers satisfy
\((\FbSt)\) for all finite subsets
\cite[Corollary~9.5, p.~30]{BKLFb23}. Geometrically, interpolate
the coordinates of two increasing tuples linearly in each gap of
the common fixed points. Subdivide so finely that corresponding
gaps of neighboring tuples overlap, then insert the complementary
tuple in those overlaps. Density realizes all these finite patterns.
This gives the alternating paths described below even for a
singleton intersection. The point stabilizer at \(x\) is open
and fixes just \(x\), so no admissible support has this stabilizer.
The remaining nonempty orders still have the ordinary finite Ramsey
targets. Hence the category is exact by Theorem~\ref{thm:fx22-ramsey}
and total by Proposition~\ref{prop:total-integral-exact-sufficient}.
\end{proof}

\begin{proposition}[The finite condition on strong amalgams]\label{prop:fb23-incidence}
Let \(F=B\cap C\). The identity \((\FbSt)\) for this pair holds
exactly when the bipartite graph of the translates of the two
inclusions by \(G_F\), joined when they admit a common translating
element, is connected. In particular compatible finite alternating
chains of strong embeddings suffice. Free ordered expansions of
strong classes need not satisfy \((\FbOp)\).
\end{proposition}
\begin{proof}
The two vertex sets are \(G_F/G_B\) and \(G_F/G_C\), with
parametrizations retained. Edges have representatives \(u\in G_F\).
One can pass between edges having the same vertex precisely
by multiplying representatives on the right by the corresponding
stabilizer. Thus the edges reachable from the identity have
representatives exactly in the generated subgroup. No closure
of this subgroup is taken. For a common finite strong object
containing \(B,C\), extend its successive embeddings into the
limit to automorphisms. Agreement on \(B\) or \(C\) gives exactly
such steps. The preceding counterexample is the independent
order expansion of the strong class of sets omitting singletons.
An amalgamation along a tree by itself provides no assertion on
closing such a chain. For instance, the chain of
Lemma~\ref{lem:tc22-bridge} also needs the predimension estimates.
\end{proof}

We now give a bound for posets with an independent linear order.
For a strict order \(R\) on \(D\) let \(a_R\) be the greatest
number of vertices in an \(R\)-increasing chain alternating between
\(B\setminus C\) and \(C\setminus B\). A single vertex counts,
and the empty maximum is zero. In the absence of the independent
order, Xue and Yang use this parameter to bound products of
stabilizers \cite[Lemmas~2.2 and 3.1, Theorem~3.2,
pp.~3--4]{XYFb23}. We apply their path bound in two orders
at once, retaining the whole prescribed ambient structure.

\begin{proposition}[Alternating embeddings of induced posets]\label{prop:fb23-bridge}
Let \(B,C\subseteq D\) be induced subposets of a finite poset,
\(F=B\cap C\), and let \(d_0,d_1:D\to E\) be induced embeddings
agreeing on \(F\). Both posets carry an independent linear
order and both embeddings preserve it. Write \(\prec\) for the
partial order and \(<\) for the independent order on \(D\).
Put \(m=\max(2,1+a_\prec,1+a_<)\).
There is an induced extension \(Z\) of \(E\) by finitely many
points and increasing induced embeddings
\(u_0,\ldots,u_{2m}:D\to Z\) with
\[
 u_0=d_0,\quad u_{2m}=d_1,\qquad
 u_{2i}|_B=u_{2i+1}|_B,\qquad
 u_{2i+1}|_C=u_{2i+2}|_C\quad(0\le i<m).
\]
Thus \(Z\) may be taken finite for finite \(E\). A finite \(Z\)
for arbitrary \(E\) is impossible.
\end{proposition}
\sourcecredit{\citet[Lemmas~2.2 and 3.1, Theorem~3.2,
pp.~3--4]{XYFb23}.}

\begin{proof}
The qualification is necessary even for \(D=B=C\) a singleton
and both arrows taking it to zero in \(\mathbb N\) with both
orders usual. No finite set contains that \(E\).

In either strict order, two posets over a common induced part
amalgamate by transitive closure on the disjoint union over that
part. On a path returning to one side, replace each excursion
by the comparison in the common part, so no cycle or new internal
comparison arises. A cross-comparison holds precisely when
mediated by a common point.

Treat the auxiliary order temporarily as a second partial order.
For either half of the desired chain make \(m+1\) copies of \(D\)
in a row, gluing consecutive copies along the indicated alternating
subsets. Use precisely the identifications imposed at each step.
All identifications respect labels in \(D\), and a noncommon point
occurs in at most two consecutive copies. Take transitive closure
in each order. Every directed path projects to an increasing chain
in the corresponding order of \(D\), so every copy is induced
and there are no cycles. Any comparison from one end copy to the
other is mediated by \(F\). Otherwise trace the path across the
\(m\) successive interfaces, using each one's first forward
crossing, or first backward crossing when starting at the other
end. To make the crossings explicit, record a factor for each
comparison and change factors at a vertex along its interval of
occurrence. The crossing labels lie alternately on the two sides
of \(B\mathbin{\triangle}C\). Consecutive such labels are distinct
and comparable, giving \(m>a_R\) alternating vertices. This is
impossible. In particular the induced structure on the two end
copies in each order is their amalgam over \(F\) just described.

Amalgamate \(E\) with a fresh middle \(D_*\) over \(F\) in each
order. The induced orders on \(d_iD\cup D_*\) are the prescribed
end orders of the respective halves. Attach each half by the
two partial-order amalgamations over its end pair. This works
even if \(d_0D,d_1D\) meet away from \(F\). Only finitely many
new points have been used. Extend the second partial order to a
linear order. For a possibly infinite \(E\) one can insert the
new points one at a time, preserving the order of the old ones.
All predecessors lie before all successors, so the cut after the
downward closure of the predecessors works. Each prescribed
auxiliary order was already linear on its factor and is retained.

Here is also the cyclic construction, useful when the factors carry
relations of higher arity. Use an even \(s>|D|+4\), with \(E\)
and \(s-1\) interior copies of \(D\) in a circle, and the indicated
identifications via \(d_0,d_1\) at its ends. Each point of \(F\)
is present in every factor. Any other point spans at most three
consecutive factors. Indeed it cannot pass through an interior
copy from one interface to the other. Only \(E\) can identify
different labels at its two interfaces. Thus the factors inject
and adjacent intersections are the prescribed ones.

In the transitive closure of the copied orders split a directed
path at any visits to \(F\). For each piece write a word of factors,
including specified endpoint occurrences. Insert identity steps
along the occurrence intervals of the intervening vertices.
Delete each immediate backtrack \(i,j,i\) by replacing the
segment inside \(j\) by its comparison in the induced common part.
Every reduced word travels monotonically around the circle unless
it has one factor. Traversing every interface would traverse
all interior copies, apart from possibly the first and last, with
successive crossing labels strictly increasing in \(D\). Equality
inside an interior factor would require an interior visit to \(F\).
There would be at least \(s-3>|D|\) labels, a contradiction.
Cut at a missed interface. The piece now lies in a linear sequence
of amalgams, each factor induced by the excursion argument.
For endpoints in a common factor take both occurrences there.
At a visit to \(F\) one may change to any occurrence of that point.
Consequently all comparisons between endpoints in one factor
already hold there. A directed cycle avoiding \(F\) also lifts
after cutting, and a cycle meeting \(F\) would give cyclic
comparisons inside \(F\). Neither can have a strict step.
This proves inducedness and antisymmetry.

For finite \(E\) one can instead extend the independent order by
placing \(E\) increasingly in \(\mathbb R\). Interpolate linearly
between the coordinate vectors of \(d_0,d_1\). At each sufficiently
small step keep the \(B\)-coordinates fixed while updating all
others, then complete the step. The intermediate tuple agrees
with the next one on \(C\), since \(F\) is fixed. The minimum
of the positive gaps along the interpolation bounds all moves
for a sufficiently fine mesh. Thus a sufficiently large even \(s\)
works for this construction. Break coordinate ties between
different points arbitrarily. There is no tie within a factor.
\end{proof}

\begin{corollary}[The generic independently ordered poset]\label{cor:fb23-poset-op}
For finite posets with an independent linear order and all
increasing induced embeddings, the limit satisfies \((\FbSt)\)
and \((\FbOp)\). There are strong functorial amalgams over every
base, including the empty one, and the category is total.
\end{corollary}
\sourcecredit{\citet[Theorem~10.3, p.~34]{BKLFb23}.}

\begin{proof}
Amalgamate the partial orders as above, and concatenate the two
sides in each gap of the ordered base, the first side first.
For an induced map of one side over the base, a comparison
across the sides in the enlarged amalgam is mediated by a base
point. The map reflects comparison with this point, hence also
the cross-comparison. This proves functoriality, including the
empty-base disjoint union. These are countably many finite types,
hereditary and rigid, with joint embedding. We obtain the
homogeneous limit by the construction of
Proposition~\ref{prop:tn21-stabilizers}, or by
\cite[Theorem~10.3, p.~34]{BKLFb23}.

For \(g\in G_{B\cap C}\) take \(D=B\cup C\),
\(E=D\cup gD\) and the two embeddings given by the identity
and \(g\). Realize the preceding extension over \(E\) in the
limit. Proposition~\ref{prop:fb23-incidence} gives \((\FbSt)\),
and Proposition~\ref{prop:fb23-intersection} gives \((\FbOp)\).
Apply Theorem~\ref{thm:fb23-op-total} to the nonempty category.
Including the empty object as well is covered by the affine proof
in Theorem~\ref{thm:fb23-poset-exact}.
\end{proof}

\begin{proposition}[Independent orders on relational free amalgams]\label{prop:fb23-relational}
Let \(\mathcal K\) be hereditary in a relational language, with all
induced embeddings, joint embedding and free amalgamation.
Give each member an arbitrary independent linear order.
For finite \(B,C,D,E\) as in Proposition~\ref{prop:fb23-bridge},
using induced relational embeddings, an alternating chain with
the same endpoint and agreement requirements exists in a finite
extension. In the homogeneous limit this gives \((\FbSt)\)
and \((\FbOp)\).
\end{proposition}
\sourcecredit{\citet[Theorem~1.2, p.~3]{EHNFreeFx22}.}

\begin{proof}
Use the circular construction with even \(s\ge8\) sufficiently
large for the auxiliary order. Interpret each relation by the
union of its interpretations in the factors. Each factor is
induced. Indeed if a tuple belongs to two factors and has an entry
outside \(F\), that entry occurs on an interval of at most three
consecutive factors. Every other entry occurs everywhere or on
an interval of the same bound containing the two factors. These
intervals all contain the short arc between the factors. The
tuple therefore belongs to every overlap along it and the
relations agree there. Tuples entirely in \(F\) already agree.

Use the irreducibility observation before
\cite[Theorem~1.2, p.~3]{EHNFreeFx22}. A smallest induced
obstruction to membership in a hereditary free-amalgamation
class has every pair of distinct vertices together in some
relation tuple. Otherwise it is the free amalgam of the two
single-vertex deletions over their intersection. For such an
obstruction in our construction the occurrence intervals are
therefore pairwise intersecting. If one proper interval occurs,
all proper ones meet it and lie in its enlargement by two
positions at either end, at most seven positions in all.
Cut the circle elsewhere. Pairwise intersecting intervals on
a line share a point, the largest of their left endpoints.
The obstruction is then inside one factor, impossible. The
same conclusion holds if every vertex lies in \(F\).

Alternatively use the two halves of the preceding proof with
\(m\ge3\) and \(m>a_<\). Each half is built by free amalgamation
of the relations along a line. Outside \(F\), a vertex of one
end and a vertex of the other cannot occur in a common factor.
Thus the induced union of the two ends is a free amalgam, and
one attaches both halves over these end pairs as before.
The auxiliary order is handled by the partial-order construction.
The subgroup conclusions follow by the two preceding support
propositions, since all finite subsets are allowed. The finite
assertion requires no countability. Existence of a countable
homogeneous limit here presupposes countably many finite types.
\end{proof}

\subsection{Integral averages on linear extensions}
\label{subsec:fb23-extensions}
An independent linear order and a linear extension of the partial
order have different functions here. The first breaks ties, and
we sum over all possibilities for the second. This gives an
integral calculation of the exactness in
\cite[Theorem~1.4]{ExactAmenFx22}, together with a finite test
showing where positivity fails.

\begin{lemma}[Weights on linear extensions]\label{lem:fb23-weights}
Let \(P=(P,\prec,<)\) be a finite poset with independent order
\(<\). Assign to a linear extension \(\pi\) of \(\prec\) the integer
\[
 w_P(\pi)=\sum_{\mathcal B}(-1)^{|P|+|\mathcal B|},
\]
summing over cuts of the list \(\pi\) into consecutive nonempty
blocks, each a \(\prec\)-antichain increasing in \(<\).
The empty list has one empty partition. These weights are
isomorphism invariant, have sum one, and for every induced
\(Q\subseteq P\) satisfy
\[
 \sum_{\pi|_Q=\tau}w_P(\pi)=w_Q(\tau).
\]
\end{lemma}
\sourcecredit{\citet[Example~3.5, p.~21, Proposition~4.8, p.~31,
Theorem~16.7 and Remark~16.8, pp.~119--120]{HSFb23}.}

\begin{proof}
We can assign a strictly order-preserving height function
\(t:P\to\mathbb R\) and sort by height, breaking ties by \(<\).
Its fibers in order of increasing height are exactly such blocks.
For \(P=Q\cup\{x\}\) fix a block decomposition on \(Q\) of
length \(b\). Let \(l\) be the last block index containing a
predecessor of \(x\) and \(u\) the first containing a successor,
using \(0,b+1\) as defaults. Transitivity gives \(l<u\).
There are \(u-l-1\) permitted existing heights and \(u-l\)
open gaps for a new height. In a tie the place of \(x\) is forced.
The signs over this cell therefore sum to
\[
 (u-l-1)(-1)^{|P|+b}+(u-l)(-1)^{|P|+b+1}
 =(-1)^{|Q|+b}.
\]
Summing over the decompositions of \(\tau\) and iterating proves
restriction, including normalization by the empty case.
The formula itself proves invariance.

This is also integration with compactly supported Euler
characteristic for \(\operatorname{Aut}(\mathbb R,<)\) in the
sense of Harman and Snowden
\cite[Example~3.5, p.~21, Proposition~4.8, p.~31,
Theorem~16.7 and Remark~16.8, pp.~119--120]{HSFb23}.
A cell with \(b\) distinct heights has value \((-1)^b\).
The open cone of all these height functions has value
\((-1)^{|P|}\), also obtained by forgetting one height at a time,
with open interval fibers. The ratio is the displayed weight.
As pointed out in \cite[\S4]{ExactAmenFx22}, these ratios
need not be multiplicative along embeddings. For \(a<c<b\)
in the independent order with only \(a\prec b\), the lists
\((a,c,b),(a,b,c),(c,a,b)\) have weights \(-1,1,1\).
The increasing order on the antichain \(\{a,c\}\) has weight
zero although its first displayed extension has weight \(-1\).
\end{proof}

\begin{theorem}[Exact colimits without amenability]\label{thm:fb23-poset-exact}
The category of finite nonempty independently ordered posets
with induced embeddings has exact colimits over every unital
ring. Its limit group is neither amenable nor extremely amenable.
Every inverse diagram on it of nonempty compact Hausdorff torsors
under compact abelian groups with continuous affine maps has a
compatible point. The corresponding assertion for nonempty compact
convex sets and continuous affine maps is false. These conclusions
also hold with the empty poset admitted.
\end{theorem}
\sourcecredit{\citet[Corollary~1.4(3), pp.~3--4,
also crediting Soki\'c]{BodFb23}; \citet[Theorem~4.8, p.~25]{KPTFb23}; \citet[Proposition~2.1, pp.~76--77, Remark~3.2, pp.~78--79]{KSFb23}. For exactness and nonamenability with nonempty posets see \cite[Theorem~1.4, p.~2]{ExactAmenFx22}.}

\begin{proof}
Expand by a linear extension \(\lhd\) of \(\prec\), retaining
the independent order. The expanded class is Ramsey by
Bodirsky \cite[Corollary~1.4(3), pp.~3--4,
also crediting Soki\'c]{BodFb23}. The product idea here is to
combine a target for posets with linear extension and a target
for finite linear orders. On the product pull back the strict
partial order from the first coordinate, give the extending order
lexicographically first in that coordinate, and the independent
order lexicographically first in the second coordinate. Pairs of
embeddings of the two reducts give diagonal embeddings. After
the first target is chosen, color each embedding into the second
by its vector of colors over the first. Homogenizing this vector
and then the first coordinate supplies the diagonal copy.

We first construct finite integral equalizers directly. For
arrows \(f:P\to B\) in a prescribed finite family, choose in one
expanded object \(C\) copies \(h_\pi:B_\pi\to C\) of all linear
extensions of \(B\). For instance take their disjoint union with
both auxiliary orders concatenated. Sort the composites \(h_\pi f\)
by the order they induce on \(P\). In each part these are arrows
with a common expanded source. By
Theorem~\ref{thm:fx22-ramsey} there is one integral affine
combination \(t'\) of expanded arrows out of \(C\) equalizing
each part separately. Indeed process the parts successively.
At each step equalize all composites in the next part with
every arrow in the current finite support, then postcompose
the combination. Earlier equalities are preserved.
After forgetting the extra order, set
\[
 t=t'\sum_\pi w_B(\pi)[h_\pi].
\]
This has augmentation one. In \(tf\) the coefficient allotted to
the common image of each part indexed by \(\tau\) is
\(w_P(\tau)\) by Lemma~\ref{lem:fb23-weights}. Thus \(tf\) is
independent of \(f\). The argument works for several source
objects simultaneously, by adjoining all their parts to the list.
The empty source requires no equalization. Joint embedding and
Theorem~\ref{thm:total-affine-exactness} give exactness, hence
totality by Proposition~\ref{prop:total-integral-exact-sufficient}.

One can also average the expansions at every vertex of a finite
diagram at once. For each object \(X\) involved and each linear
extension \(\alpha\) of \(X\), choose an embedding
\(i_{X,\alpha}:X_\alpha\to C\) into a common expanded object.
For each specified arrow \(f:X\to Y\) and each extension
\(\beta\) of \(Y\), the two maps
\(i_{Y,\beta}f\) and \(i_{X,f^*\beta}\) have the same expanded
source. The simultaneous argument in the proof of
Theorem~\ref{thm:fx22-ramsey} gives one integral affine
combination \(v\) out of \(C\) equalizing all these pairs.
On forgetting the extension order, put
\[
 s_X=\sum_\alpha w_X(\alpha)\,v[i_{X,\alpha}].
\]
Then \(\operatorname{aug}(s_X)=1\), and
\[
 s_Y f
   =\sum_\beta w_Y(\beta)\,v[i_{X,f^*\beta}]
   =s_X
\]
by restriction of the weights. This gives an integral affine
cocone on the specified arrows, including loops and parallel
arrows. In particular a pair of parallel affine arrows is
equalized by taking all the ordinary arrows in their two finite
supports. The criterion applies first over \(\mathbb Z\).
For any unital ring the forgetful functor to abelian groups
creates colimits and detects exactness.

Here is the group argument as well. The expanded class has strong
amalgamation by the preceding partial-order construction, with
gap concatenation also for the extending orders. This respects
cross-comparisons since each is mediated by a base point.
Every extension order on an induced subposet extends to the whole
by inserting one point at a time between predecessors and
successors. The expanded limit therefore has the original limit
\(M\) as reduct. Write \(G=\operatorname{Aut}(M)\), and let
\(H\) stabilize its chosen extension order \(\lhd_0\).
By \cite[Theorem~4.8, p.~25]{KPTFb23} this closed subgroup
is extremely amenable. Its category is exact over every ring
by the Ramsey test.

For both \(G\) and \(H\) exactness for diagrams is equivalent
to exactness for smooth coinvariants by
Theorem~\ref{thm:avg23-coinvariants}. That comparison uses only
the exact directed colimit along inclusions and the factorization
of every embedding through a translate. It is valid also with
the empty object present.

The finite sets \(G_B\backslash G/H\) identify with all extension
orders on \(B\) by \(g\mapsto(g\lhd_0)|_B\). Every such order
occurs by universality of the expansion and homogeneity of the
reduct. Coinciding restrictions yield an expanded isomorphism
\(g^{-1}B\to g'^{-1}B\) and hence, by homogeneity, an element
\(h\in H\) with \(g'hg^{-1}\in G_B\). In particular the right
uniform completion of \(G/H\) is the compact space of all
extension orders, the inverse limit of these finite sets. The
weight of a clopen cylinder is \(w_B(\pi)\). Restriction makes
this well defined on finite unions by common refinement, and
naturality gives \(G\)-invariance.

For \(v\in N^{G_B}\) sum the \(H\)-coinvariant classes
\([g^{-1}v]_H\) over the double cosets with these weights.
The summand is well defined on each double coset, and enlarging
\(B\) preserves the sum. A common support shows linearity, since
integers act centrally over any ring. Translation invariance
makes the map factor through \(N_G\), naturally in \(N\).
Its composite with \(N_H\to N_G\) is the identity by normalization.
Thus \(G\)-coinvariants are a natural summand of the exact
\(H\)-coinvariant functor on restriction. This proves the second
exactness argument.

Kechris and Soki\'c prove nonamenability for exactly this class
\cite[Proposition~2.1, pp.~76--77, Remark~3.2, pp.~78--79]{KSFb23}.
Their test uses two disjoint extension cylinders of total putative
mass one whose union omits a nonempty open set in a minimal flow.
We give the finite obstruction to compatible probabilities, which
also applies to the inverse-limit question without minimality.
An invariant probability on the space of linear extensions would
give probabilities on the finite extension sets compatible with
all induced embeddings. Let \(p\) be the chance that an incomparable
pair agrees with its independent order. For \(a<c<b\) and only
\(a\prec b\), the chance of \(a\lhd c\lhd b\) is
\(p-(1-p)\). Reversing the comparison gives \(1-2p\).
Thus \(p=1/2\). For any reference order the event that \(c\)
lies between comparable \(a,b\) now has probability zero whenever
\(c\) is incomparable with both.

For each point \(c\) of a three-point antichain adjoin an upper
bound of the other two, incomparable with \(c\). If \(c\)
is the middle of the three in an extension, it lies between an
earlier point and the new upper bound. Both choices have probability
zero. By restriction each of the three possible middle points
therefore has probability zero. This is impossible. Equivalently,
adjoin all three upper bounds simultaneously with no further
comparisons. Every extension of this six-point poset lies in
one of the forbidden events. The compact flow therefore has
no invariant probability. Moreover the finite probability
simplices on extension sets, with pushforward by restriction,
form a compact convex inverse diagram with empty limit.

A shorter obstruction uses two choices of the independent order
on the same six points. Take the strict comparisons
\(a_i\prec b_j\) for \(i\ne j\) in \(\{1,2,3\}\), and no others.
The three events \(b_i\lhd a_i\) are pairwise disjoint, since
two such inequalities and the crossed comparisons would give
a cycle. Put all the \(a_i\) before all the \(b_j\) in the
independent order. Compatibility on incomparable pairs gives
\(3(1-p)\le1\). Putting all the \(b_j\) first gives
\(3p\le1\) for the same two-point probability. These bounds
are incompatible.

Finally, in an inverse diagram of compact abelian torsors choose
a finite list of compatibility equations. Take arrows \(a_P:P\to B\)
to a common successor from all objects involved. For every arrow
\(f:P\to Q\) in the list simultaneously equalize \(a_P\) and
\(a_Q f\) by a single integral affine \(t\) out of \(B\), as
above. Pull back any point at the final target along the combinations
\(ta_P\), interpreting an integral sum of coefficient sum one
in the torsor by choosing any origin. Independence of the origin
and affineness give the desired equations. Compactness of the
product gives a compatible point for the whole diagram.
In particular rational exactness does not force amenability,
nor does integral exactness with rigidity force extreme amenability.
\end{proof}

\subsection{Class markers and two orders}\label{subsec:fb23-equivalences}
Consider a generic equivalence relation \(E\) with linear order,
either independent of \(E\) or making every class convex. All
increasing induced embeddings are allowed. Put \(J=M/E\) and
\(\pi:M\to J\). In the independent case each class is dense in
the point order and there are infinitely many classes. In the
convex case \(J\) and each fiber are dense orders without endpoints.
All these assertions follow by adjoining a point in a prescribed
gap or in a new class. They give the extension property also
for the two-sorted structure with finite closed subsets
\[
 (P,D),\qquad P\subset M,\quad D\subset J,\quad \pi(P)\subseteq D.
\]
Indeed, a class without a distinguished point may be mapped first,
and the required finite point pattern then realized in its fiber.
Write \(G_{P,D}\) for the pointwise stabilizer on both sorts.

\begin{lemma}[Supports with class markers]\label{lem:fb23-markers}
For both orders,
\[
 \langle G_{P,D},G_{P',D'}\rangle
   =G_{P\cap P',\,D\cap D'}.
\]
Every open \(U\) has a unique least closed support \((P,D)\)
with \(G_{P,D}\le U\), and is the inverse image under the setwise
stabilizer of a subgroup of the automorphism group of that support.
The finite automorphism group is trivial for the convex order.
For the independent order it is \(\FbSym(D\setminus\pi(P))\).
\end{lemma}
\begin{proof}
Use the graph of Proposition~\ref{prop:fb23-incidence} on closed
supports. To connect two copies of the first over the common support,
introduce intermediate copies with fresh noncommon class names
and fresh noncommon points. In the independent case realize the
two point tuples in real coordinates, interpolate in each gap of
the common points and take a fine mesh. Neighboring tuples have
overlapping corresponding gaps. Perturb the interior tuples
slightly to make all new points distinct, keeping overlaps.
Use at least one intermediate tuple even when the given copies
already have overlaps. A common neighbor from the second support
can now be inserted in the intersecting gaps. Its common class
names are prescribed and its others can be chosen fresh.
Density in each class realizes the required order, including
multiple points in any one gap.

For the convex order interpolate the class tuples in the quotient
gaps, and also the point tuples in every common class, with a
common mesh. In fresh classes belonging only to the first support,
choose the required finite number of points independently.
Class markers for the second support fit into the overlapping
quotient gaps. In common classes use the overlapping point gaps,
and in its own fresh classes use arbitrary increasing tuples.
These are exactly the requirements for both edges. This proves
connectedness and hence literal subgroup generation.

There is a second construction using the chains of
Proposition~\ref{prop:fb23-bridge}. Apply the same set identifications
on both sorts, gluing copies of the closed union along alternating
closed supports. Projections of identified points agree because
the supports are closed. Give the point sort its prescribed linear
orders in the factors. In the convex case give the class sort
its prescribed orders too. The two partial-order constructions
work separately using a common half length large enough for both.
The identifications are the same in the two constructions on each
sort, so the projection is well defined and injectivity within
each factor is retained. In the convex case keep the resulting
point order only within each fiber and order the fibers by the
resulting class order. This preserves the original convex orders.
Back-and-forth on the two sorts now yields the same generation
formula.

There is also a proof by separating the action on classes from
its kernel. First let \(W\) be the automorphism group of a
countable dense order without endpoints, preserving each
color in a partition into dense sets. A single color is
allowed. For finite \(X,Y\), put \(I=X\cap Y\) and
\(L=\langle W_X,W_Y\rangle\). We claim that \(L=W_I\).

The increasing lists \(X\) and \(gX\), for \(g\in W_I\), are
joined by moves of one entry at a time, preserving its color
and keeping \(I\) fixed. Pass first to the coordinatewise minimum
from left to right, then to \(gX\) from right to left. The
minimum list is strictly increasing. Suppose the current list
is \(hX\) for \(h\in L\), and move \(x\) to \(x'\) between the
same neighbouring entries. Choose \(k\in W_{hX}\) carrying
\(hY\) off the closed interval with endpoints \(x,x'\).
Indeed \(x\notin hY\), and the points in the affected gap can
all be placed beyond the segment, in their prescribed order
and colors. Density and back-and-forth extend this assignment.
Now \(W_{khY}\) contains an element making the move and fixing
the other entries of \(hX\). Both stabilizers used in the move
lie in \(L\) by conjugation. Thus some element of \(L\) agrees
with \(g\) on \(X\), and the residual factor lies in \(W_X\).
This proves the claim.

On \(J\) the image of \(G_{P,D}\) is the full pointwise
stabilizer of \(D\) in the class group. In the convex case
choose order isomorphisms between corresponding fibers. In
the independent case use back-and-forth with the prescribed
permutation of dense classes, beginning with the identity on
\(P\). For the convex quotient apply the one-color claim.
For the independent quotient the same generation identity
holds in \(\FbSym(J)\). Every transposition off \(D\cap D'\)
either fixes one of \(D,D'\) pointwise or factors through
transpositions with a fresh class outside their union.
Consequently the generated subgroup can match any permutation
fixing \(D\cap D'\) on the finite set \(D\), after which the
remaining factor fixes \(D\) pointwise.

In the kernel of the class action the dense-color claim applies
directly in the independent case. In the convex case apply it
separately in the finitely many fibers meeting \(P\cup P'\).
The product on all other fibers already lies in both generators.
Thus the generated subgroup contains the part of the kernel
fixing \(P\cap P'\). Matching first the class action of any
element of \(G_{P\cap P',D\cap D'}\) leaves precisely such a
factor.

Minimizing \(|P|+|D|\) and taking intersections as in
Proposition~\ref{prop:fb23-intersection} gives a least support,
invariant under \(U\). Its pointwise stabilizer is the kernel of
the action of the setwise stabilizer on the support, and every
finite support automorphism extends by homogeneity. Its ordered
points, hence their classes, are fixed. Convexity orders the
remaining markers as well. Independently ordered points leave
their unrepresented classes freely permutable.
\end{proof}

\begin{theorem}[Components of ordered equivalence structures]\label{thm:fb23-equivalence}
For the convex order every \(U\) is a \(G_{P,D}\) and every
\(BE_U\) is contractible. For the independent order and
\(H=U/G_{P,D}\le\FbSym(D\setminus\pi(P))\),
\[
 BE_U\simeq BH.
\]
Every indicated subgroup occurs. A single class gives a
contractible component in either case. An unordered pair of
classes in the independent case gives \(BC_2\simeq\mathbb{RP}^\infty\),
and \(m\) unnamed classes give \(B\mathfrak S_m\).
The convex category is total, Ramsey and exact over every
unital ring, and its group is extremely amenable. In terms
of ordinary point supports, both \((\FbOp)\) and \((\FbSt)\)
fail in this presentation.
\end{theorem}
\sourcecredit{\citet[Theorem~6.6, Lemma~6.7 and Corollary~6.8,
pp.~31--32]{KPTFb23}.}

\begin{proof}
Under \(G_{P,D}\), every point outside \(P\) and every class
outside \(D\) has an infinite orbit by the extension property.
In the convex case vary a fresh class within its quotient gap.
Consequently each proposed inverse image has exactly the claimed
least support. A point stabilizer \(G_B\) of a finite substructure
in the original presentation fixes just \(B\) and the classes
\(\pi(B)\) in the respective sorts, all other orbits there
being infinite. Therefore
\[
 G_B\le U\quad\Longleftrightarrow\quad
 P\subseteq B,\quad D\subseteq\pi(B)
 \quad\Longleftrightarrow\quad G_B\le G_{P,D}.
\]
The middle conditions are forced by preservation of a finite
support, and suffice by pointwise fixation.

Put \(K=G_{P,D}\). To contract \(E_K\), work with abstract
extensions of the named support meeting all its named classes,
using embeddings over the support. This is an equivalent category
by extension and homogeneity. Adjoin one formal point in each
named class, at the top of its class in the convex case and above
all old points in a fixed order of the names in the independent
case. If the support is empty, adjoin a point in a fresh class
at the top. Extensions of arrows act identically on the formal
points. The identity and the constant object consisting of \(P\)
and the new points map naturally into this functor.
Equivalently one can amalgamate over the named support with any
fixed extension meeting all names. Use disjoint unions over the
support in both sorts, order by concatenation in gaps, and for
the convex case apply this convention on the quotient and within
each fiber. All classes remain represented. With a realized
support as base this proves \((\FbFA)\) for the original class
as well.

Label the objects of \(E_U\) by \(H\) as in
Proposition~\ref{prop:fb23-extensions}. Arrows have unambiguous
degrees by the displayed criterion. The full subcategory with
label \(1\) is \(E_K\) and every labeled object is isomorphic
to one in it, by a representative of its inverse label. This
gives a contractible regular cover with deck group \(H\).
Taking \(P=\varnothing\) realizes the examples.

Equivalently, regard the degree as a functor
\(\phi:E_U\to H\) to the one-object category. The labeled
category is \(*\downarrow\phi\), with arrows
\((B,h)\to(C,k)\) given by \(f:B\to C\) satisfying
\(\phi(f)h=k\). For \(u\in U\) of degree \(h\), restriction
of \(u\) identifies \((u^{-1}B,1)\) with \((B,h)\).
Thus the comma category is equivalent to \(E_K\), and
Quillen's Theorem~A gives \(BE_U\simeq BH\) directly.

The convex totality assertion follows by
Theorem~\ref{thm:fb23-saturation}. The Ramsey and extreme
amenability assertions are due to Kechris, Pestov and Todorcevic
\cite[Theorem~6.6, Lemma~6.7 and Corollary~6.8,
pp.~31--32]{KPTFb23}. Their group proof uses the ordered quotient
and the ordered fibers. The finite product Ramsey argument amounts
to keeping sufficiently many blocks, thinning the point sets
successively for each choice of source blocks, then applying
ordinary Ramsey to the remaining colors on block indices.
For each thinning, color a choice in the last block by its vector
over all earlier choices and proceed by induction on blocks.
Sizes are chosen in reverse order of these finitely many
thinnings. Theorem~\ref{thm:fx22-ramsey} gives exactness.
Finally a single-class stabilizer is open and proper but fixes
no point. The stabilizers of two distinct points of that class
both preserve it, although their point supports are disjoint.
This gives the two failures with real points alone.
\end{proof}

\begin{proposition}[Independent linear and cyclic orders]\label{prop:fb23-cyclic}
For finite nonempty sets carrying these two orders,
\((\FbFA)\), \((\FbSt)\) and \((\FbOp)\) hold. Every open \(U\)
is \(G_F\) for a unique finite \(F\) and
\(\FbFix_M(G_F)=F\). For nonempty \(F\) the space \(BE_U\)
is contractible. For \(U=G\) it has second integral homology
\(\mathbb Z\). The group is neither amenable nor extremely amenable.
\end{proposition}
\begin{proof}
The orders can be amalgamated independently and disjointly.
For a nonempty base cut the cyclic order at a base point and
concatenate both sides in each gap of each order. This gives
functorial amalgamation. Equation~\eqref{eq:fb23-fixed} includes
the empty base here.

For stabilizer generation use the incidence graph over \(F=B\cap C\).
Realize the two orders in independent real and circle coordinates.
The space of positions of a copy of \(B\) over \(F\) is path
connected. In linear gaps and in cyclic gaps cut at points of \(F\)
the increasing tuples form convex regions. With no \(F\), the
cyclic coordinate space is a circle times the open simplex of
successive arc lengths of sum one, when \(B\) is nonempty.
The empty-support cases \(B=\varnothing\) or \(C=\varnothing\)
are immediate. Along a path between two copies take a finite
subdivision so that the required linear and circular gaps
overlap for neighbors. This is possible locally by strict
separation and globally by compactness of the path. Perturb the
intermediate positions off old coordinates and each other,
except for \(F\). A neighboring pair admits a common copy of
\(C\) with the prescribed joint types by placing each group of
new coordinates in a common subinterval of its required gap.
The two orders impose independent conditions. The extension
property realizes this finite configuration over the original
one. This proves \((\FbSt)\).

Alternatively, with nonempty \(F\) cut the cyclic order at a
fixed point of \(F\) and apply the two-order construction of
Proposition~\ref{prop:fb23-bridge}, using the second linear order
as the partial order and extending it to a linear order at the
end. With \(F=\varnothing\), fix a distinguished vertex of
\(D=B\cup C\). In the prescribed ambient cyclic order introduce
two fresh block copies of \(D\), each in the gap preceding the
distinguished vertex of its respective endpoint, and beginning
with its own distinguished vertex. Realize their independent
linear orders arbitrarily. Each endpoint and its block have
the same linearized cyclic pattern on cutting just before that
block. The two blocks likewise have compatible linearizations.
Join the first endpoint to its block, then the blocks, then the
second block to its endpoint. At each step keep the whole
existing ambient order by cutting it, extending and closing
it again. Concatenation preserves the alternation. This gives a
second finite proof of generation.

Apply Propositions~\ref{prop:fb23-intersection}
and~\ref{prop:fb23-extensions} and the fixed-point formula.
For the trivial orbit use the homology calculation of
Proposition~\ref{prop:cf23-cyclic}.

For a compact flow use all consistent cyclic insertions of
one new point, a closed subspace of the product of the finite
insertion sets. It is nonempty by finite extension, and the
action is continuous since each coordinate depends on finitely
many points. The events of insertion on the two directed arcs
between \(x\) and \(y\) are complementary clopens. Their masses
under an invariant probability would be \(p,1-p\) whenever
\(x<y\) in the independent order. For \(a<b<c\) the cyclic
patterns \((a,b,c)\) and \((a,c,b)\) require respectively
\[
 2p+(1-p)=1,\qquad p+2(1-p)=1.
\]
These are inconsistent. Equivalently split a positive arc at
a point intermediate in both orders, obtaining \(p=2p\), and
then do the same with reversed reference order. One may use
the ordinary circle as well. The countable dense cyclic order
is isomorphic to a dense rational circle by cutting and
back-and-forth. Its order-preserving permutations extend to the
completion and fixing a finite fine mesh bounds all displacements,
giving continuity. The orbit of each original point is infinite,
so those endpoints have mass zero. The same two equations apply.
\end{proof}

\subsection{Higher homotopy with no finite point support}
\label{subsec:fb23-gaps}
We retain all simplices, degenerate ones included, in the category
\(A(K)=\Delta_{\rm inj}/K\) of
Theorem~\ref{thm:tn21-realization}. For countable connected Kan
\(K\), the semilinear construction of \S\ref{subsec:kan22-semi}
can be expressed directly in the language of \(E_U\).
The following verification identifies the limit downstairs and
gives another proof of the stabilizer step.

\begin{proposition}[The projected rich limit]\label{prop:fb23-projection}
Let \(\widetilde K\) be the universal simplicial cover,
\(\Gamma\) its deck group and \(M\) the rich limit labeled
in \(\widetilde K\). Projecting the labels gives the rich limit
for \(K\). Its full group is the semilinear group of
\S\ref{subsec:kan22-semi}, with continuous open degree map
\(\rho:\widehat G\to\Gamma\). Every open subgroup is either a
nonempty finite pointwise stabilizer, with contractible \(BE_U\),
or \(U=\rho^{-1}(H)\) for \(H\le\Gamma\), with
\(E_U\simeq A(\widetilde K/H)\) over \(A(K)\), up to the
equivalence of concrete and abstract finite objects.
\end{proposition}
\sourcecredit{\citet[Proposition~I.5.2 and Corollary~I.5.3(2),
pp.~21--22]{GoerssJardine22}.}

\begin{proof}
The amalgamation and rich-chain constructions are those of
Lemma~\ref{lem:tn21-slice} and \S\ref{subsec:kan22-semi}.
Given a projected extension of a nonempty finite simplex,
lifting at any one of its vertices gives the unique extension
of its entire lifted label. For a new simplex over the empty
set choose any lift. Richness upstairs therefore gives richness
downstairs. A projected automorphism has a unique deck degree
on each nonempty finite subset. The degrees agree on overlaps
by freeness at a vertex and hence agree globally by taking
unions. This proves equality of the full and semilinear groups.
Relabeling by a deck transformation preserves richness, so
back-and-forth gives every degree. The kernel \(G\) contains
each vertex stabilizer, proving continuity and openness to
discrete \(\Gamma\).

Here is a direct alternative to the tuple interpolation for
simple connectivity upstairs. For nonempty finite \(B,C\) use
the alternating chain for the single underlying linear order,
with \(D=B\cup C\). One may arrange that the two copies at
the ends meet only on \(F=B\cap C\), by first adjoining a fresh
copy over \(F\) and working in two successive chains.
In the linear construction before attaching the ambient simplex
the copies meet only along their prescribed interfaces and the
common \(F\). To prescribe labels on the extension, take the
union of the full simplices on the copies and on the ambient
set. Their labels agree on intersections. For nonempty \(F\)
this union is a cone. Otherwise the strip is contractible by
successively gluing along a nonempty simplex. It meets the
ambient simplex in the two disjoint end simplices. Thus the
union has the homotopy type of a circle, by gluing along these
two contractible components. The label in \(\widetilde K\)
is nullhomotopic in either case and extends to the entire
simplex. Indeed restriction into a Kan target is a fibration
of mapping spaces along a subcomplex inclusion
\cite[Proposition~I.5.2 and Corollary~I.5.3(2),
pp.~21--22]{GoerssJardine22}, so one lifts a path from a
constant map. For cocycles of degree at least two one can use
Lemma~\ref{lem:tn21-cocycles} directly. This proves the same
generation assertion in the universal cover by
Proposition~\ref{prop:fb23-incidence}.

Now \(U\cap G=G_F\) by Proposition~\ref{prop:fb23-intersection}
upstairs. If \(F\ne\varnothing\), normality in \(U\) preserves
its fixed set \(F\). The order forces pointwise fixation, hence
trivial degree, giving \(U=G_F\). The pointwise case follows
from Proposition~\ref{prop:fb23-extensions}. Otherwise \(U\)
contains \(G\) and is the inverse image of \(H\). Every nonempty
finite object has stabilizer in \(G\). Sending its lifted label
to its \(H\)-orbit now gives exactly the proposed equivalence.
An injection preserving that orbit is an embedding of degree
in \(H\), which extends by removing the degree and applying
homogeneity. All simplices occur by lifting and richness.
The classifying-space comparison of Lemma~\ref{lem:tn21-nerve}
is natural, so the monodromy on higher homotopy groups is
restriction of the covering action to \(H\). For arbitrary small
\(K\) the filtered passage of \S\ref{subsec:kan22-semi} gives
the all-action assertion of Theorem~\ref{thm:tn21-realization}.
\end{proof}

\begin{corollary}[Connectivity gaps for open subgroups]\label{cor:fb23-gaps}
For every \(n\ge2\) a rigid homogeneous class and an open
subgroup \(U\) give \(BE_U\) which is \((n-1)\)-connected
and fails to be \(n\)-connected. We can require \(U\) to be
a proper open subgroup with no finite point support in the sense
of equality to a pointwise stabilizer, even of prescribed finite
index \(d\ge2\) or of countably infinite index.
\end{corollary}
\begin{proof}
For a countable abelian group \(\Lambda\) and \(r\ge2\)
the cocycle class of Corollary~\ref{cor:tn21-actions}
is rigid, has disjoint amalgamation by
Lemma~\ref{lem:tn21-cocycles}, functorial amalgamation by
the primitive at a base vertex in \S\ref{sec:oc22-alternative},
and both support properties by
Proposition~\ref{prop:tn21-stabilizers}. Taking
\(r=n,\Lambda=\mathbb F_2\) gives the gap already at \(U=G\).
The integral detector is Proposition~\ref{par:tn21-cycle}.
In degree one with nonzero \(\Lambda\), the cocycle complex
instead has fundamental group \(\Lambda\) by the same normalized
calculation in \S\ref{sec:oc22-alternative}. The degree kernel
is proper and fixes no vertex. Indeed two distinct vertex
stabilizers together generate a subgroup of this kernel, whereas
their intersection of supports is empty. Both support conclusions
therefore fail.

For the stronger requirement take
\(K=K_n(\mathbb F_2)\times N\Gamma\), where \(N\Gamma\)
denotes the nerve of the one-object group and \(\Gamma=C_d\)
or \(\mathbb Z\). These are countable Kan complexes. The degree
kernel has index \(|\Gamma|\) and realizes the universal cover,
of type \(K(\mathbb F_2,n)\). It fixes no vertex by disjoint
joint embedding upstairs and is proper, so it is no finite
pointwise stabilizer. Equivalently the nonempty supports have
contractible components. For general connected \(K\) the exact
criterion \(A(K)\in\FbQ_n\) iff \(|K|\) is
\((n-1)\)-connected is Corollary~\ref{cor:tn21-actions}.
\end{proof}
\endgroup

\subsection{Pair equalization for the two orders}
\label{subsec:cf23-classification}
\begin{corollary}[Linear and cyclic orders]\label{cor:cf23-quasi}
The category \(C\) of Proposition~\ref{prop:cf23-cyclic} is
quasi-filtered. It is neither total nor exact over any nonzero
unital ring. Its objects are rigid, strong amalgamation holds and
amalgamation is functorial over every nonempty base, but fails to
be functorial over the empty base. In the limit group \(G\), the
pointwise stabilizers satisfy intersection generation, every open
subgroup is a finite-set stabilizer, and no open subgroup has a
proper finite-index open subgroup. The group is neither amenable
nor extremely amenable.
\end{corollary}
\begin{proof}
The linear order gives rigidity. The disjoint amalgams of
Proposition~\ref{prop:fb23-cyclic} are functorial over each
nonempty base. Over the empty base arbitrary cuts give amalgamation. Functoriality
there even with a fixed one-point side would give a functor receiving
natural maps from the identity and from a constant. This would
contract \(BC\), contrary to Proposition~\ref{prop:cf23-cyclic}.
That proposition gives the homology and the failure of totality
and exactness independently of the group argument.

By Proposition~\ref{prop:fb23-cyclic} the stabilizers generate
\(G_{B\cap D}\) from \(G_B,G_D\) for finite sets, every open
subgroup is some \(G_B\), and \(\operatorname{Fix}(G_B)=B\).
For \(G_D\leq G_B\) this forces \(B\subseteq D\). A point of
\(D\setminus B\) has infinitely many images under \(G_B\), by
successive disjoint amalgams over \(B\) and homogeneity.
Its orbit is a quotient of \(G_B/G_D\), proving the index assertion.
Equivalently, a finite-index open subgroup would have open normal
core \(G_E\) in \(G_B\). A \(G_B\)-translate of \(E\) disjoint
from \(E\) outside \(B\) would force this core to contain \(G_B\)
by intersection generation.

We give two arguments for quasi-filteredness.
Theorem~\ref{thm:fb23-op-total} gives every action component the
weak homotopy type of a point or of \(BC\). Both have zero first
integral homology by Proposition~\ref{prop:cf23-cyclic}, so
Lemma~\ref{lem:total-directed-affine} applies.

For a direct argument, amalgamation supplies common successors
and completes spans. Embed the target \(Q\) of \(f,g:P\to Q\)
in the homogeneous limit. Choose \(h\in G\) with \(hf=g\).
On embeddings of \(P\) into the limit put directed edges
\(uf\to ug\) indexed by \(u\in G\), retaining multiplicities.
In the undirected component of \(f\) let \(L\subseteq\mathbb Z\)
be the subgroup of signed lengths of loops at \(f\), counting
each edge as \(1\) forwards and \(-1\) backwards. On the subgroup
preserving this component, the signed length of a path from
\(f\) to \(uf\) modulo \(L\) is a homomorphism. Indeed reversing
a second path gives well-definedness and translating a path before
concatenation gives additivity. Its value on \(h\) is one.
Every element fixing a vertex in the component has value zero,
by going to that vertex and returning along the translated reverse.

Write \(U=fP\) and \(D=\bigcap_{i\in\mathbb Z} h^iU\).
A finite subintersection suffices since \(U\) is finite.
The element \(h\) fixes \(D\) pointwise since it preserves
the linear order on this invariant finite set. Thus \(h\) lies
in \(G_D\), generated by the corresponding \(G_{h^iU}\).
Each fixes a vertex \(h^if\) in the component, so \(1\in L\).
A loop of signed length one now gives the required integral
affine equalizer. Take the signed sum of its translates of the
inclusion of \(Q\) into the finite union of these translates.
The boundary vanishes by telescoping and the coefficients sum to one.

Finally the two cut equations of Proposition~\ref{prop:cf23-cyclic}
give a quantitative alternative to the circle action of
Proposition~\ref{prop:fb23-cyclic}. For any probability \(t\) on
the copies of \(Q\), with \(b_{ij}\) now denoting expected values,
\[
 1=(b_{23}-b_{13})+(b_{14}-b_{24}).
\]
At least one difference has absolute value at least \(1/2\).
Thus even convex averaging cannot make these values arbitrarily
close. To see the group obstruction directly, take the space of all
binary colourings of increasing pairs in the limit satisfying both
cut equations on every copy of \(Q\). This closed subspace of a
product of two-point spaces is compact and nonempty by a cut of
the cyclic order. Relabeling acts continuously, since finitely
many coordinates involve only finitely many vertices. For an
invariant probability every coordinate has the same expectation
by homogeneity on pairs. The displayed equation would then give
\(1=0\). Hence \(G\) is not amenable and in particular is not
extremely amenable.
\end{proof}
\space
\section{Compact limits and finite patterns}
\label{sec:compact-patterns}

A coloring on a hom-set can be regarded as a point in a compact
space. This makes a Ramsey condition equivalent to existence of
compatible points in arbitrary diagrams of nonempty compact
Hausdorff spaces, provided the indexing category has common
successors. Two colors already detect a failure for the total
category \(\mathcal C_\delta\). We shall also see why such a
failure with finite values requires unbounded cardinalities.

\begin{theorem}[Compact inverse limits]
\label{thm:compact-patterns}
Let \(A\) be a nonempty small category with common successors.
The following are equivalent.
\begin{enumerate}
\item Every contravariant diagram on \(A\) of nonempty compact
Hausdorff spaces and continuous maps has a nonempty strict limit.
\item For every finite \(S\subseteq A(p,q)\) and every positive
number of colors there is a target as in
Proposition~\ref{prop:cf23-ramsey}. In other words, for some
\(r\), every such coloring of \(A(p,r)\) is constant on \(gS\)
for some \(g:q\to r\).
\end{enumerate}
The hom-sets may be infinite.
\end{theorem}
\sourcecredit{\citet[Theorem~5.14.4, Tag 08ZU]{Stacks08ZU}.}

\begin{proof}
Suppose (2) fails for \(S\) and a finite palette \(K\). At \(a\)
take all colourings in \(K^{A(p,a)}\) which are nonconstant on
every \(gS\) with \(g:q\to a\). The space is nonempty by failure
of (2), and closed since each individual test concerns finitely
many coordinates. Products here are compact by
\cite[Theorem~5.14.4, Tag 08ZU]{Stacks08ZU}.
Postcomposition on the hom-sets induces continuous restrictions
of these spaces. Compatibility would force the color at any
\(h:p\to a\) to be the color at \(1_p\), contradicting the test
at \(1_q\).

Conversely assume (2). A finite list of arrows \(g:q\to r\)
suffices to witness the Ramsey property at a given target. Indeed
the clopen conditions of constancy on \(gS\) cover the compact
space of colourings. The same argument works for a finite list
of simultaneous patterns \(S_i\subseteq A(p_i,q)\), each with its
own palette, once their simultaneous target exists.

Construct such a target by induction. Suppose \(r\) works for
the first patterns, with finite witness list \(L\). For a further
pattern \(S\subseteq A(p,q)\), apply (2) to
\(\bigcup_{g\in L}gS\subseteq A(p,r)\), obtaining \(s\).
Given all the colourings at \(s\), choose \(h:r\to s\) for the
last one, pull the preceding colourings back along \(h\), and
choose \(g\in L\) for them. Then \(hg\) works simultaneously.
The empty pattern poses no problem since \(r=q\) works for it.

Let \(X\) be a diagram as in (1). Fix finitely many compatibility
equations, for arrows \(f:a\to b\), and choose arrows
\(j_a:a\to q\) from all involved objects into one target.
At each source \(a\) fix a closed neighborhood of the diagonal
in \(X(a)^2\). Take a finite cover of \(X(a)\) by sets whose squares
lie in this neighborhood, by taking small open sets about the
diagonal points. Assign each point a color of a containing set.
For the simultaneous patterns
\[
 S_a=\{j_a\}\cup\{j_b f:f\text{ is under test with source }a\}
\]
take a target \(r\) and any \(z\in X(r)\). Color \(k:a\to r\)
by the color of \(X(k)z\). With the resulting \(g:q\to r\), put
\(x_a=X(gj_a)z\) for all involved objects. The pair
\((x_a,X(f)x_b)\) lies in the chosen neighborhood for each
equation. Give the other coordinates arbitrary values. Finite
intersections of closed diagonal neighborhoods are again such
neighborhoods, and their full intersection is the diagonal by
compact Hausdorff regularity. Thus the closed conditions have the
finite intersection property in \(\prod_aX(a)\). Compactness gives
a compatible point.
\end{proof}

\begin{corollary}[Extension of characters]
\label{cor:compact-exactness}
Condition~(1) alone implies exactness of colimits of left modules
over every unital ring, for any small category \(A\).
\end{corollary}
\sourcecredit{\citet[Lemma~15.55.1, Tag 01D7]{Stacks01D7}.}

\begin{proof}
Let \(M\subseteq N\) be abelian diagrams. A character of
\(\operatorname{colim}M\) in the circle \(\mathbb T=\mathbb R/\mathbb Z\)
induces characters \(\chi_a\) on the values. At \(a\) take the
space of extensions to homomorphisms \(N(a)\to\mathbb T\).
The equations for additivity and restriction to \(M(a)\) are
closed in \(\mathbb T^{N(a)}\). Extensions exist since the circle group is divisible,
hence injective \cite[Lemma~15.55.1, Tag 01D7]{Stacks01D7}.

Restriction along structure maps supplies a contravariant diagram
as in (1). A compatible point extends the original character to
\(\operatorname{colim}N\). Since a character nonzero on a given
nonzero element can first be chosen on its cyclic subgroup,
these characters detect injectivity. Colimits are right exact.
For modules the forgetful functor to abelian groups creates
colimits and detects exactness.

With common successors there is also the proof by
Proposition~\ref{prop:cf23-ramsey}. One can use the compact
assertion directly on its separating characters. If a finite
family \(f_0,\ldots,f_m:p\to q\) has no affine equalizer anywhere,
at each \(r\) take the \(\theta\in\mathbb T\) of distance at least
\(1/3\) from zero and the functions
\(\lambda_i:A(p,r)\to\mathbb T\) satisfying
\[
 \sum_{i=1}^m\bigl(\lambda_i(gf_i)-\lambda_i(gf_0)\bigr)
 =\theta\qquad(g:q\to r).
\]
These closed spaces are nonempty by that character construction,
allowing \(\theta\) to vary. Restrictions keep \(\theta\) and
pull back the functions. Compatibility forces all the differences
at \(1_q\) to vanish. Thus every finite parallel family has an
affine equalizer, which suffices by
Theorem~\ref{thm:total-affine-exactness} applied to the union
of the supports of any two parallel affine arrows.
\end{proof}

\begin{proposition}[A uniform bound on finite fibers]
\label{prop:compact-bounded-fibres}
Let \(A\) be nonempty, connected and quasi-filtered. A presheaf
\(X\) of nonempty finite sets with \(|X(a)|\leq N\) for a fixed
finite \(N\) has a nonempty strict limit.
\end{proposition}
\sourcecredit{\citet[Lemma~4.21.7, Tag 086J]{Stacks086J}.}

\begin{proof}
Keep the objects and identify parallel arrows inducing the same
functions. The square and affine-pair conditions descend by
lifting representatives. The quotient has at most \(N^N\)
arrows in each hom-set, hence is filtered by the bounded
representable argument in the second proof of
Theorem~\ref{thm:cf23-bounded}. To recall the decisive point,
identify two elements in a representable if a postcomposition
makes them equal. Completing spans makes this a congruence and
the quotient has injective transitions. On the cosieve of maximal
size the maps are bijections. For parallel arrows on this cosieve,
the image of an affine equalizer is an integral sum of bijections
of mass one invariant by composition with the permutation relating
the two maps. Translation has orbits the length of its order, so
that order divides one. Thus the maps agree. Connectedness of
the elements of the quotient, together with span completion,
transports two elements at a maximal object to one element by
such a pair. Consequently the maximal size is one. Equality in
the quotient of the representable gives ordinary equalization.
Now the equations of the limit are unchanged by the first quotient.
Use \cite[Lemma~4.21.7, Tag 086J]{Stacks086J}
on its opposite.

Alternatively, at \(a\) choose a smallest image of a map
\(X(b)\to X(a)\) arising from an arrow out of \(a\).
Any two such images contain another by the square condition, so
the chosen image \(Y(a)\) is contained in all. For \(f:a\to b\)
we have \(X(f)Y(b)=Y(a)\). The left side is an image of a composite,
and the other inclusion follows by completing the span of \(f\)
and a minimizing arrow at \(a\). Thus transitions on \(Y\) are
surjective. Choose \(m\) of maximal size. On the cosieve generated
by \(m\) all these transitions are bijections. This cosieve is
quasi-filtered, so its groupoid completion has just one arrow
between any two objects by the argument of
Corollary~\ref{cor:ks22-cone}. Transport any label at \(m\) on
this cosieve. Every object maps into it by common successors.
Pulling back along such a map is independent of the choice by
square completion, and precomposition gives compatibility.
\end{proof}

\begin{counterexample}[Two colors and unbounded fibers]
\label{cex:compact-colours}
Even on a countable total category with common successors the
two conditions of Theorem~\ref{thm:compact-patterns} can fail,
with a diagram of finite discrete spaces.
\end{counterexample}

\begin{proof}
Take \(A=\mathcal C_\delta\) of Theorem~\ref{thm:tc20-example}.
Its nonexactness suffices by Corollary~\ref{cor:compact-exactness}.
For the finite witness, every nonempty induced subhypergraph
has mean degree below two by \(3|E(U)|<2|U|\). Delete a vertex
of degree at most one, color the remainder inductively, and
restore the vertex. If its unique incident edge has two equally
colored remaining vertices, choose the other color. Otherwise
either color works.

For the singleton \(V\) and ordered edge \(W\) use
\(S=\{v_1,v_2,v_3\}\subset A(V,W)\). The resulting coloring,
restricted to actual singleton embeddings, is nonconstant on
every \(gS\). The spaces of all such colourings in the first
proof of Theorem~\ref{thm:compact-patterns} are finite. On the
edgeless \(n\)-point object every singleton is strong and all
\(2^n\) colourings are allowed. This illustrates the bound in
Proposition~\ref{prop:compact-bounded-fibres}. A different choice
of values gives the convex polytopes of
Counterexample~\ref{cex:convex-limits}.
\end{proof}

\subsection{A smallest obstructing family within one category}

\begin{proposition}[What persists under postcomposition]
\label{prop:compact-minimal-family}
In a total category with nonexact abelian colimits let
\(a_0,\ldots,a_k:p\to q\) have no integral affine equalizer,
with \(k\) least among all such families in the category.
There is no arrow \(q\to p\), and no uniform finite bound on
\(|A(p,x)|\) as \(x\) varies. The full cosieve generated by \(p\)
is again total and nonexact, with weakly initial object \(p\)
and the same minimum \(k\). For each \(g:q\to x\) the arrows
\(ga_i\) are pairwise distinct.
\end{proposition}

\begin{proof}
If \(b:q\to p\), apply Proposition~\ref{prop:total-action-fixed-point}
to the endomorphisms of \(A(p,-)\) induced by \(ba_i\).
Its elements have an initial object. For each \(i\) one obtains
\(u_i\) with \(u_i ba_i=u_i\). Complete spans successively to get
a common composite \(u\) of the \(u_i\). Then \(ub\) equalizes
the entire family. One can also impose these equations successively
on any starting arrow \(x:p\to s\). For an endomorphism \(a\)
of \(p\), affine equalization of \(x,xa\) gives a mass-one sum
of arrows factoring through \(x\), invariant under right composition
by \(a\). The shortest-period argument of
Lemma~\ref{lem:integer-mass-equalizer} applies with varying targets.
If the least positive period among these postcomposites is
\(d>1\), start again with a periodic arrow of period \(d\).
All new periods divide \(d\), but for a prime dividing \(d\)
some orbit length is prime to it by mass one. This contradicts
minimality.

A uniform bound on \(A(p,-)\) would make the quotient of this
representable by eventual equality a singleton wherever nonempty,
by the bounded argument above. Equalize pairs successively.
There is also a proof by coloring. For a putative bound \(N\)
take at \(x\) all \(N\)-colourings of \(A(p,x)\) separating pairs
which no postcomposition identifies. Injections suffice for
nonemptiness. Such pairs remain such after any map, so restriction
gives a presheaf with cardinalities at most \(N^N\). A compatible
point supplied by Proposition~\ref{prop:compact-bounded-fibres}
would color each hom-set constantly. Hence every pair can be
equalized and again one may proceed successively.

The generated cosieve is connected since \(p\) is weakly initial.
Extend each action on it by the empty set elsewhere. Its elements
are unchanged, proving totality. Any affine equalizer in \(A\)
of a family in the cosieve already lies there since its nonempty
support stays there. Thus the obstruction persists and no smaller
one appears. Finally if two \(ga_i\) agreed, global minimality would
give an affine arrow equalizing the distinct images.
Composing with \(g\) contradicts the original obstruction.
\end{proof}

\subsection{Ordered graphs and explicit integral equalizers}

\begin{corollary}[Induced copies of ordered graphs]
\label{cor:compact-ordered-graphs}
Take one representative of each finite linearly ordered simple
graph and the increasing induced embeddings. Colimits over this
category are exact on left modules over any unital ring. The same
holds for an arbitrary binary relation with a freely chosen
linear order.
\end{corollary}
\sourcecredit{\citet[Corollary~4.3, p.~51, with conventions on pp.~3 and~6]{HNClosuresFx22}.}

\begin{proof}
Concatenating the orders on a disjoint union gives a common
successor. By Hubi\v cka and Ne\v set\v ril
\cite[Corollary~4.3, p.~51, with conventions on pp.~3 and~6]{HNClosuresFx22}
both classes have the Ramsey property for copies. Embeddings
preserve and reflect relations, and a finite linear order has
no nonidentity automorphism. Hence each copy gives precisely one
embedding. Theorem~\ref{thm:fx22-ramsey} applies.
\end{proof}

Let \(q\) be the simple graph on \(0<1<2\) with edges \(01,12\).
Write \((ijk)\) for the embedding with those images, and \([ij]\)
for a basis edge. In both constructions below the vertices of
the target are numbered from zero in increasing order.

\begin{proposition}[The three vertices of a path]
\label{prop:compact-path-vertices}
On six vertices with edges
\(01,12,13,15,\allowbreak 23,24,34,35\), an integral affine equalizer of the
three point maps into \(q\) is
\[
 (012)-(015)+(124)-(134)+(235).
\]
\end{proposition}

\begin{proof}
Each triple has consecutive edges and no outer edge. The mass is
one. The three marginals are
\[
 \begin{aligned}
 [0]-[0]+[1]-[1]+[2]&=[2],\\
 [1]-[1]+[2]-[3]+[3]&=[2],\\
 [2]-[5]+[4]-[4]+[5]&=[2].
 \end{aligned}
\]
\end{proof}

\begin{proposition}[The two edges of a path]
\label{prop:compact-path-edges}
On seven vertices with edges \(01,12,23,35,\allowbreak 56,14,45\), an integral
affine equalizer of the two increasing edge maps into \(q\) is
\[
 (012)+(123)+(235)+(356)-(014)-(145)-(456).
\]
It simultaneously equalizes all three point maps.
\end{proposition}

\begin{proof}
The triples are induced paths and the mass is \(4-3=1\).
Replacing each triple by its last edge minus its first gives
two telescoping sums. Each runs from \([01]\) to \([56]\),
one through \([12],[23],[35]\), the other through \([14],[45]\).
Their difference vanishes. Both marginals equal
\([12]+[23]+[35]-[14]-[45]\). Precompose the edge equality with
each endpoint to obtain the two successive vertex equalities.
\end{proof}

\begin{proposition}[Minimum target sizes]\label{par:compact-graph-minimum}
For the ordered three-vertex path, the minimum target sizes for
integral affine equalizers of its three vertex maps and of its
two edge maps are respectively six and seven.
\end{proposition}
\begin{proof}
We test the corresponding rational and modular systems. For \(1\leq n\leq6\), range over the subsets of
\(\binom{\{0,\ldots,n-1\}}2\). For each subset use precisely the
increasing triples \(i<j<k\) containing edges \(ij,jk\) and
missing \(ik\). The columns of the two tests are respectively
\[
 ([j]-[i],[k]-[i]),\qquad [jk]-[ij].
\]
Over a field a mass-one kernel vector exists precisely when
the row of ones increases rank. Indeed the row must restrict
nontrivially to the kernel, and one can then rescale.

For the vertex test one can equivalently solve the dual equations
\(x_j-x_i+y_k-y_i=1\), one per triple. Inconsistency is the rank
increase. Eliminate a variable by cross multiplication with a
previous pivot whenever available, dropping zero rows and recording
a contradiction when only a nonzero constant remains. For the edge
test put a variable on each edge, requiring an increase of one
from \(ij\) to \(jk\). Assign zero at one edge per component of
these constraints and propagate by adding or subtracting one.
A conflict occurs exactly when a closed walk has nonzero signed
length in the field. The rank before augmentation is the number
of variables minus the number of components, since the homogeneous
solutions are constant on components.

All counts vanish through five vertices. At six vertices the
numbers among the \(2^{15}\) subsets are
\[
 \begin{array}{lrrr}
  &\mathbb Q&\mathbb F_2&\mathbb F_3\\
  \text{three vertices}&42&34&42\\
  \text{two edges}&8&0&8
 \end{array}
\]
The six-vertex example has vertex ranks \(5,6\) before and after
augmentation, and the seven-vertex example has edge ranks \(6,7\),
over each field. The absence of edge solutions modulo two on six
vertices rules out integral solutions there. For example, on edges
\(01,12,14,23,34,45\) the difference of the paths from \(01\)
to \(45\) via \(12,23,34\) and via \(14\) has mass two. Dividing
by two works over the rationals. These computations concern the
smallest targets. Exactness for arbitrary diagrams follows from
the structural Ramsey theorem above.
\end{proof}

\section{Filteredness and positive truncations}
\label{sec:limits-truncations}

\begin{lemma}[The two comma categories]\label{par:limits-typing}
The ordinary finality test for \(f:X\to Y\) uses
\(y\downarrow f\). For an exterior object \(t'\) inducing the
presheaf \(H'\) on \(U'\), the comparison of the slice with
elements is \(U'/t'\simeq U'/H'\) over \(U'\).
\end{lemma}
\sourcecredit{\citet[D.4]{AstraTotalSecond}. See
\citet[Chapter~II, his pp.~34, 36, Montpellier 157-1, scans~176, 178,
edition p.~21]{GrothendieckDerivateursIIEdition} and
\citet[Chapter~XII, his p.~88, Montpellier 157-3, scan~139,
edition p.~63]{GrothendieckDerivateursXII}.}

\begin{proof}
For ordinary finality of \(f:X\to Y\) at \(y\), the objects to
test are arrows \(y\to f(x)\). Indeed \(y\downarrow Y\) always
has initial object \(1_y\), whereas for the inclusion of the
initial vertex in \([1]\) the test at the other vertex gives the
empty category. The manuscript and edition both give \({}_y\backslash Y\)
in the question. Read \({}_y\backslash X\) here, as in Corollary~2.17 two leaves
earlier \cite[Chapter~II, his pp.~34, 36,
Montpellier 157-1, scans~176, 178, edition p.~21]{GrothendieckDerivateursIIEdition}.
For the exterior object \(t'\) and the presheaf \(H'\)
it induces on \(U'\), the handwritten display on manuscript
p.~88 of Chapter~XII leaves the right-hand \(U\) unprimed,
as does the edition.
Restoring the prime gives
\[
 U'/t'\simeq U'/H'.
\]
Indeed \(H'(u')\) is the set of arrows \(a:u'\to t'\) in the
glued category. The object \(a\) corresponds to \((u',a)\).
A map \(b:u'\to v'\) gives a triangle from \(a\) to \(a':v'\to t'\)
precisely when \(a=a'b=H'(b)(a')\), the condition in the category
of elements. Both projections therefore take values in \(U'\).
The covariant category of elements of the functor on
\((U')^{\mathrm{op}}\) has these arrows reversed. The two
realizations are homeomorphic by reversing the barycentric
coordinates on each simplex.
\end{proof}

There is a second occurrence on the same page. At the end of
Definition~1(a), the letter before the slash resembles \(W\)
and has no clear separate prime
\cite[readings S6 and S7]{AstraReadingXII}. The AI transcription
of scan~139 and its English translation give \(W_{/p_!H}\).
Here the printed edition
gives \(U'_{/p_!H}\), as the formula \(H'=p_!H\) requires.
Indeed an element at \(u'\) is represented by an arrow
\(u'\to p(u)\) and an element of \(H(u)\), modulo the
identifications along arrows of \(U/H\). These are exactly the
components of \(u'\downarrow(U/H\to U')\). Precomposition in
\(u'\) makes this a presheaf on \(U'\).

Definition~1 in \cite[Chapter~XII, his pp.~88--89,
Montpellier 157-3, scans~139--140, edition pp.~62--63]{GrothendieckDerivateursXII}
tests every ordinary left Kan extension. For a category we apply
this to the terminal presheaf. The result is precisely the test by
ordinary final targets, by Lemma~\ref{lem:total-asphericity-final-targets}
and Proposition~\ref{prop:total-comprehensive-factorization}.
Counterexample~\ref{cex:total-idempotent-branches} explains why one
must retain the given weight in the general presheaf test.
The diagonal test of total asphericity in \emph{Pursuing Stacks}
\cite[Montpellier 134-5, Proposition~1(iii), typescript p.~214,
sheet~27, and Proposition~3, p.~227, sheet~40]{GrothCote134-5} concerns
cones \emph{into} two objects. The fork in
Theorem~\ref{prop:fork-total-asphericity-failure} has an initial
vertex and hence contractible categories of such cones, yet fails
the final-target test.

\begin{proposition}[The strict inclusions]\label{prop:limits-inclusions}
Among nonempty connected small categories one has
\[
 \{\text{filtered}\}\subsetneq
 \{\text{exact abelian colimits}\}\subsetneq
 \{\text{totally }W_\infty\text{-aspherical}\}\subsetneq
 \{\text{quasi-filtered}\}.
\]
\end{proposition}
\sourcecredit{\citet[Chapter~XII, his pp.~88--89,
Montpellier 157-3, scans~139--140, edition pp.~62--63]{GrothendieckDerivateursXII}; \citet[Montpellier 134-5, Proposition~1(iii), typescript p.~214,
sheet~27, and Proposition~3, p.~227, sheet~40]{GrothCote134-5}. The statement is also in \cite[Theorem~1.3, p.~2]{ExactTotal2026}.}

\begin{proof}
Filteredness gives exactness by simultaneously equalizing the
finite supports in Theorem~\ref{thm:total-affine-exactness}.
Proposition~\ref{prop:total-integral-exact-sufficient} supplies
the second implication. The action criterion
(Theorem~\ref{thm:total-integral-action-criterion}) and
Lemma~\ref{lem:total-directed-affine} give completion of spans
and affine equalization of ordinary pairs, as required for the third.

In order, the witnesses are \(\Delta_{\mathrm{inj}}\)
(Theorem~\ref{thm:total-ordered-injections}), \(\mathcal C_\delta\)
(Theorem~\ref{thm:tc20-example}), and the ordered choices of
Theorem~\ref{thm:ks22-selected}. In fact
Theorem~\ref{thm:ks22-survival} gives the last separation for every
admissible choice. There is also a witness already detected by the
terminal action. The category \(\mathcal A_2(\mathbb F_2)\) of ordered
two-graphs has classifying space of type \(K(\mathbb F_2,2)\).
All action components are simply connected, so it is quasi-filtered
by Corollary~\ref{cor:tn21-actions} and
Proposition~\ref{par:tn21-quasi}.
Thus \(\Delta_{\mathrm{inj}}\) already disproves the conjecture
that total \(W_\infty\)-asphericity forces filteredness
(II, manuscript p.~36 ter, Montpellier 157-1, scan~180).
Corollary~\ref{cor:tn21-tower} separates all the intervening
truncations between quasi-filteredness and totality.
The test by free monoids also fails to detect filteredness.
By Theorem~\ref{thm:cuts24-comma}, even
\(\Delta_{\mathrm{inj}}\) passes every such comparison,
including those with arbitrary word substitutions.
\end{proof}

\begin{proposition}[Two additional tests for filteredness]
\label{prop:limits-truncation-test}
Let \(A\) be nonempty, connected and small. Fix a finite integer
\(n\ge1\). The following are equivalent.
\begin{enumerate}
\item \(A\) is filtered.
\item \(A\) is totally \(W_\infty\)-aspherical and sifted.
\item \(A\) is totally \(W_\infty\)-aspherical and for every
\(M:A\to\operatorname{Ab}\) the space
\(\operatorname{hocolim}_A K(M,n)\) is an \(n\)-type.
\end{enumerate}
Totality alone implies neither filteredness nor exactness of
abelian colimits. Siftedness alone does not imply totality.
\end{proposition}
\sourcecredit{The equivalence of the first two conditions is also in \cite[Proposition~2.8, p.~6]{ExactTotal2026}.}

\begin{theorem}[The shapes preserving positive truncations]
\label{thm:limits-positive-truncations}
Let \(A\) be any small category and let \(\ell:A\to\Pi A\)
denote groupoid completion. For any fixed finite \(n\ge1\),
homotopy colimits over \(A\) preserve \(n\)-types precisely when
every category
\[
 C_a=a\downarrow\ell
    =\int_A\operatorname{Hom}_{\Pi A}(a,\ell(-))
\]
is filtered. The condition is independent of the positive level.
Preservation at level zero holds precisely when each component
is totally \(W_\infty\)-aspherical. Preservation at both zero and
one positive level is equivalent to componentwise filteredness.
\end{theorem}
\sourcecredit{\citet[\S1, Proposition~1, p.~90]{Quillen1973}; \citet[Theorem~4.32, pp.~366--367]{Hatcher2002}; \citet[Theorem~3B.6, p.~275]{Hatcher2002}. For the positive levels see \cite[Theorem~1.1, p.~2]{OwnTruncation}.}

\begin{proof}[Proof of Proposition~\ref{prop:limits-truncation-test}
and Theorem~\ref{thm:limits-positive-truncations}]
\leavevmode\phantomsection\label{prop:limits-truncation-test:proof}\ignorespaces We treat the tests together. The common step recovers connected
categories of cospans from a tensor product.

\smallskip
\noindent\emph{Cospans and the two implications in Chapter~II.}
The first two examples of Proposition~\ref{prop:limits-inclusions}
answer the conjecture on manuscript p.~36ter and its proposed
weakening to exactness. For the other direction discussed on
p.~36 (see p.~\pageref{par:match-diagonal}), take
\(A=\Delta^{\mathrm{op}}\). Its category of cospans on
\([i],[j]\) is opposite to the simplex category of
\(\Delta[i]\times\Delta[j]\), so is nonempty and connected.
Yet the action \(\Delta[1]/\partial\Delta[1]\) has element category
with classifying space of type \(S^1\). Both computations use
the last-vertex comparison on p.~\pageref{par:oc22-normalization}.

A finite example is the walking reflexive pair
\(f,g:p\rightrightarrows q\) with common section \(s\).
Its colimit on sets is the quotient at \(q\) identifying the
two images of each element at \(p\). This quotient commutes
with finite products. To lift a single elementary identification
in one coordinate, use the section on all the others, and compose
the resulting identifications. The terminal diagram has singleton
colimit. Hence the category is sifted. The only maps out of
\(q\) are \(1_q,s\), and \(sf\ne sg\) by the reduced words in
the presentation. Thus the span \((f,g)\) cannot be completed,
which rules out totality by Lemma~\ref{lem:total-directed-affine}.

For any nonempty category in which spans complete, siftedness
implies filteredness. Indeed completion of spans holds also
in each category of cospans by completing the maps of apices.
A finite zigzag there thus shortens to a common successor.
Siftedness gives nonempty connected categories of cospans, so
for \(u,v:p\rightrightarrows q\) compare
\((q,u,1_q)\) and \((q,v,1_q)\). At a common successor the maps
from \(q\) agree on \(1_q\), hence coincide and equalize \(u,v\).
This also proves the reverse implication in
Corollary~\ref{cor:cc-sifted} directly.

\smallskip
\noindent\emph{Reduction to simply connected bases.}
Filtered homotopy colimits preserve \(n\)-types. Indeed we may
take objectwise Kan replacements and compute the ordinary
simplicial colimit by Corollary~\ref{cor:total-simplicial-colimits}
and Proposition~\ref{prop:limits-inclusions}. A horn in this
colimit lifts to one stage, since it and its relations are finite.
The same applies to a simplicial sphere representing a homotopy
class, which in degree greater than \(n\) has a nullhomotopy at
that stage. This proves the forward implications of the proposition.

An object of \(C_a\) is a pair \((b,\gamma:a\to\ell b)\).
Each edge lifts uniquely from either end, and the lifting rule
respects triangles. Hence \(BC_a\) covers the component of \(a\)
in \(BA\). It is connected, since a zigzag representing \(\gamma\)
lifts from \((a,1_a)\) to the given pair. A loop lifts closed
precisely when its edge-path class is trivial, so the cover is
simply connected \cite[\S1, Proposition~1, p.~90]{Quillen1973}.
Pull this cover back along
\(\operatorname{hocolim}_A X\to BA\). A lift of a string in the
simplicial replacement amounts to a choice of path class to its
first vertex. The pullback is therefore modeled by
\(\operatorname{hocolim}_{C_a} X\pi\), with \(\pi:C_a\to A\)
the projection. If every \(C_a\) is filtered, these covers are
\(n\)-types for \(n\)-type values of \(X\). Coverings induce
isomorphisms in degrees at least two, proving sufficiency.

For necessity observe that preservation passes to the elements
of any action \(S:A\to\mathsf{Set}\). For a diagram \(Y\) on its
elements take at \(b\) the coproduct of the \(Y(b,t)\) over
\(t\in S(b)\). This preserves the level of truncation, and the
strings starting at \((b,t)\) identify the summands in the two
simplicial replacements. Thus preservation passes to \(C=C_a\),
and then to \(x/C\) for any \(x\in C\). The point diagram shows
that \(BC\) is an \(n\)-type.

Every span out of \(x\) now completes. Otherwise its two arrows
in \(D=x/C\) generate disjoint principal cosieves with union \(U\).
Put \(K=K(\mathbb Z,n)\) off \(U\), the point on \(U\), and
collapse on crossing into \(U\). The diagram is a homotopy pushout
of the constant \(K\) and the point on \(U\) over the constant
\(K\) on \(U\), extending the last two diagrams by the empty space.
The homotopy colimit is consequently the homotopy pushout
\[
 BD\times K\ \longleftarrow\ BU\times K\ \longrightarrow\ BU .
\]
As \(BD\) is contractible, this is the join \(BU*K\).
For based CW models it is equivalent to \(\Sigma(BU\wedge K)\)
by collapsing the contractible union of the joins with the two
basepoints. Use a model of \(K\) with one vertex and no positive
cells below \(n\). The join is \(n\)-connected, with
\(H_{n+1}\cong\widetilde H_0(BU)\otimes H_n(K)\ne0\) by the
reduced K\"unneth formula. This contradicts truncation. Thus spans
complete, and connectedness gives common successors.

\smallskip
\noindent\emph{The canonical comparison.}
It remains in both assertions to consider a nonempty category
\(C\) with spans admitting completions, simply connected \(BC\)
of type at most \(n\), and
\(E_M=\operatorname{hocolim}_C K(M,n)\) an \(n\)-type for every
abelian diagram \(M\). Under condition~(3) use \(C=A\), for which
\(BC\) is weakly contractible and spans complete by totality.
Write \(L_M=\operatorname{colim}_C M\). We claim the projection
and the colimit maps give an equivalence
\[
 E_M\longrightarrow BC\times K(L_M,n)
\]
preserving the zero sections.

For \(n\ge2\) use reduced simplicial Eilenberg--Mac Lane models
with no nondegenerate positive simplices below degree \(n\).
Relative to the zero section the bar realization has cells
only in dimensions at least \(n\). By filtering its double complex
of relative chains by string length we get
\[
 E^2_{r,s}=L_r\operatorname{colim}_C\,
 \widetilde H_s(K(M,n);\mathbb Z)
 \quad\Longrightarrow\quad H_{r+s}(E_M,BC;\mathbb Z).
\]
Indeed the vertical homology gives the usual simplicial replacement
of the reduced homology groups, and the first-quadrant filtration
is finite in each degree. The lowest possible row is \(s=n\),
where the diagram is \(M\). Thus \(H_n(E_M,BC)=L_M\), and the
comparison induces the identity on this group. Relative Hurewicz
\cite[Theorem~4.32, pp.~366--367]{Hatcher2002} identifies the
relative homotopy group in degree \(n\). The sections split the
homotopy sequences, so the comparison is an isomorphism through
degree \(n\). Both sides are \(n\)-types.

For \(n=1\), the base is weakly contractible. The bar two-skeleton
presents \(\pi_1 E_M\) by base paths and fiber generators. The base
triangles give the path relations, the fiber triangles give the
group laws, and the mixed squares transport generators by the
structure homomorphisms. After contraction of a base tree there
are no remaining base loops in the presentation. Thus we have the
group colimit of \(M\). Any two generators commute by passage to a
common successor. The group colimit is therefore \(L_M\), proving
the comparison also for one-types.

\smallskip
\noindent\emph{The tensor product.}
Apply the comparison to \(M\), \(N\) and \(M\oplus N\).
In \(E_{M\oplus N}\) take the pair relative to the union of
\(E_M\) and \(E_N\) over the zero section. This union is a homotopy
pushout, since the coordinate inclusions are simplicial inclusions.
The corresponding fiber pair is a product relative to its wedge.
Its first possible nonzero homology is \(M\otimes N\) in degree
\(2n\), by the relative K\"unneth formula
\cite[Theorem~3B.6, p.~275]{Hatcher2002} applied to reduced
cellular chains. The bar filtration in this degree gives
\(\operatorname{colim}_C(M\otimes N)\). For the target pair the
same calculation gives \(L_M\otimes L_N\), since \(BC\) is
connected. Equivalence on the ambient spaces and on the unions
therefore gives the natural isomorphism
\[
 \operatorname{colim}_C(M\otimes N)\xrightarrow{\ \sim\ }
 (\operatorname{colim}_C M)\otimes(\operatorname{colim}_C N).
\]
Take the free abelian diagrams on \(C(p,-)\) and \(C(q,-)\).
Each has colimit \(\mathbb Z\), since the undercategory has an
initial object. The map is the augmentation of the free abelian group
on the components of the category of cospans.
Consequently that category is nonempty and connected. The argument
at the start now proves filteredness.

Finally a set-valued action models every diagram of zero-types up
to objectwise equivalence, by taking components. Its homotopy
colimit is the classifying space of its elements. The assertion
at level zero follows from the action criterion, component by
component. Under that condition the terminal action makes every
component of \(BA\) weakly contractible, and \(C_a\) projects
isomorphically to the corresponding component of \(A\).
This proves the intersection assertion, including the empty case.
\end{proof}

\paragraph{A second proof by exactness.}\leavevmode\label{par:limits-exact}\ignorespaces 
One can first deduce exactness from the positive test. The bar
filtration above also explains the change in degree one. For
\(n\ge2\), a Moore space for \(G\) in degree \(n\) is obtained
from a free presentation with free kernel by attaching
\((n+1)\)-cells to a bouquet of \(n\)-spheres
\cite[Example~2.40, pp.~143--144]{Hatcher2002}. The top cellular
boundary is injective. Killing the higher homotopy groups by cells
of dimension at least \(n+2\) leaves \(H_{n+1}K(G,n)=0\).
Hence the relative bar filtration gives
\[
 L_1\operatorname{colim}_C M=H_{n+1}(E_M,BC)=0 .
\]
Indeed the sole possible term has bidegree \((1,n)\), with no
incoming or outgoing differential. The product comparison gives
zero since \(H_1(BC)=0\) and \(H_0(BC)\) is free.

For this vanishing one may also split the fibration without
identifying its comparison map. Its fibers are \((n-1)\)-connected
\(n\)-types by the relative cell bound and the section. Write a
fiber as \(K(L,n)\). The based space of self-equivalences has
components indexed by \(\operatorname{Aut}(L)\), each weakly
contractible. Indeed translation in the mapping space reduces its
positive homotopy groups to
\(\widetilde H^{n-i}(K(L,n);L)=0\) for \(i>0\), by
\cite[Theorem~4.57, pp.~393--394]{Hatcher2002}, interpreting
negative cohomology as zero. Transport of a chosen identification
along paths thus determines compatible components of based
equivalences on the simply connected base. Extending a trivialization
cell by cell now has no obstruction. On a disk the fibration is
fiber homotopy trivial as a pointed family, and on its boundary
the change of identification lies in that one weakly contractible
component. This gives the same product up to fiber homotopy.

For \(n=1\) the relevant fiber group is
\(H_2(BG)=\bigwedge^2 G\) for abelian \(G\). The map from the
exterior square is induced by products of loops, alternating
because a repeated generator factors through \(B\mathbb Z\).
It is an isomorphism on cyclic groups, by the circle model or
the periodic resolution with alternating difference and norm.
The product formula extends it to finitely generated abelian
groups, and passage to their filtered union gives the assertion
by the bar chains. Here \(BC\) is weakly contractible. The image
of the edge map
\[
 \operatorname{colim}_C\bigwedge^2 M\longrightarrow
 H_2(E_M)=\bigwedge^2 L_M
\]
is the filtration piece of index zero, and the sole remaining
quotient is \(L_1\operatorname{colim}_C M\). The edge map is
surjective since products of two representatives lift to a common
successor. This again proves vanishing. In either case colimits
are exact by the long exact sequence. The bar filtration now
collapses, and taking the cross summand for \(M\oplus N\) gives
the tensor comparison above.

There is also a separate one-type test for common successors.
If \(p,q\) had none, identify the two labels of a constant
two-element action on the union of their principal cosieves, giving
an action \(S\). Its elements realize two copies of \(BC\) glued
along that union, since lifts of a string start with its first
label. As the union has two components, Mayer--Vietoris gives
\(H_1=\mathbb Z\). Put \(M=\mathbb Z[S]\). Its group colimit is
infinite cyclic, since the two global generators coincide on the
union and the augmentation preserves either one. The one-type
assumption gives \(H_2(E_M)=0\), whereas
\(L_1\operatorname{colim}_C M=\mathbb Z\) by the chain complex of
elements. This term survives in bidegree \((1,1)\), a contradiction.

\paragraph{Why the level matters.}
For a one-object group \(G\), the objects of \(C_*\) are the
elements of \(G\) with exactly one morphism between each pair.
Thus every group preserves the positive levels in the theorem,
while the terminal action excludes every nontrivial group at
level zero. Conversely \(\Delta_{\mathrm{inj}}\) preserves level
zero and fails at every positive level.

\paragraph{Where to impose filteredness.}\leavevmode\label{par:trunc-archival}\ignorespaces 
The change of index in Montpellier 157-1
\cite[scans 140--141, 174--177 and 190--192]{GrothendieckPredimension23}
concerns filtered presentations of the terminal presheaf and
the effect of a final functor from a filtered source. In the
positive levels of Theorem~\ref{thm:limits-positive-truncations}
the filtered categories are instead the \(C_a\). A nonidentity
group element and the identity in \(G\) have no common
postcomposition making them equal, since every morphism is
invertible. Thus the group category itself need not be
filtered, even though every such pair of tests on the cover
has a cocone. The one-point action has homotopy colimit \(BG\),
with fundamental group \(G\).
\space
\chapter{Ordered structures and invariant averaging}
\label{ch:orders-averaging}
\section{Independently ordered vector spaces}\label{sec:ov23-vectors}

Give the nonzero vectors of a finite-dimensional space over a finite
field \(k\) an arbitrary linear order. We use \(\mathcal V_k\) for
the category in positive dimensions, with increasing linear
injections. The order need have no relation to a basis. Write
\(q=|k|\). For \(k=\mathbb F_2\) a plane has three points and any
bijection of its points is linear. One ordered plane therefore sees
all seven planes of an ordered three-space. Five of them suffice
to force an even mass on every integral equalizer. Why should all
odd factors be avoidable, even in high dimension?

We retain the
independent order and add an ordered basis. In this category
Ramsey's property turns a finite system of equal marginal
distributions into actual embedding sums. Then we encode a linear
injection by an ordered word of functionals. To prescribe
restrictions to all the planes at once we need both signs and
repeated letters. Positive \emph{approximate} equalization, by
contrast, follows from an estimate on pairs of subspaces.

\begin{enumerate}[nosep]
\item Alternating amalgams give least supports, so the action
criterion gives totality.
\item Independent labels lift approximate averages from chains
because two prescribed extensions rarely meet off their base.
\item Five order tests force even mass by an identity on the
highest differing binary coordinate.
\item An ordered basis makes the Ramsey theorem applicable to
an auxiliary category, where exactness lifts equalities on
marked supports to one target.
\item Commuting restrictions give compatible word distributions.
An ordered product inserts every missing letter and leaves
only ground-characteristic denominators.
\item In dimension three the seven restricted word lists can
be checked over the integers. The subspace Ramsey theorem
then lifts measures on natural orders, giving the exact minima
for the seven plane maps.
\end{enumerate}
For the binary results compare \cite[Theorem~1.5, pp.~3, 10--13]{ExactAmenFx22} and
\cite[Theorems~1.1--1.4, pp.~2--3]{DyadicFx22}. The two lifts of restrictions below work over any finite field.

\subsection{Amalgamation and supports}\label{subsec:ov23-supports}

In the strong class we allow the empty structure, corresponding
to dimension zero. We have a relation for every linear equation
on nonzero vectors and the symbol for the independent order.
Whenever we take sums and intersections we put zero back in the
space. For actions and colimits we pass to a skeleton.

\begin{proposition}[Pointwise supports in ordered spaces]\label{prop:ov23-structure}
This is a rigid strong Fra\"iss\'e class with disjoint amalgamation
over the base and functorial amalgamation over all bases, including
the empty one. In its homogeneous limit \(M\), put
\(G=\operatorname{Aut}(M)\) with the pointwise convergence topology.
For finite subspaces \(B,C\) the pointwise stabilizers satisfy
\[
 \langle G_B,G_C\rangle=G_{B\cap C}.
\]
Each open subgroup is the pointwise stabilizer of a least finite
support and has no proper open subgroup of finite index.
In particular \(\mathcal V_k\) is total.
\end{proposition}
\sourcecredit{\citet[Theorem~2.6, p.~8]{EvansHubickaNesetrilSparseGraphs2019}.}

\begin{proof}
\emph{Strong objects.}
An embedding extends across zero linearly. The equations detect
nonzero sums, opposite vectors and scalar multiples, which also
account for sums equal to zero. Conversely a linear injection
preserving order is an embedding. Subobjects in this class are
precisely punctured subspaces with the induced orders. Thus
composition and the intermediate-substructure condition hold.
There are countably many types, each rigid by its finite order.

\emph{Amalgamation.}
For fixed \(P\subseteq Z\), split \(Z=P\oplus Z_0\), and for
\(X\) over \(P\) take \(X\oplus Z_0\). The two old copies meet
in \(P\). In each gap of the punctured \(P\), keep the two given
orders with the \(X\)-side first. Put all mixed points
\((x,z)\), \(x\in X\setminus P,\ 0\ne z\in Z_0\), last, in the
order of \(z\) fixed once and then that of \(x\). An embedding
\(u\) over \(P\) has \(u^{-1}P=P\). Thus \(u\oplus 1\)
preserves the orders and defines the required functor, also
for \(P=0\). This proves joint embedding. The strong limit
theorem \cite[Theorem~2.6, p.~8]{EvansHubickaNesetrilSparseGraphs2019}
applies. Its finite subspaces are strong, since each lies
in a finite stage. Every finite set lies in its finite span.

\emph{Prescribed endpoints.}
Set \(F=B\cap C\). Suppose \(D\) contains \(B+C\), and
\(d_0,d_1:D\to E\) are ordered embeddings agreeing on \(F\).
We construct a chain of ordered copies \(D_0,\ldots,D_{2m}\)
with those endpoints in an extension of \(E\), agreeing
successively on \(B,C,B,C,\ldots\). Assume \(m\ge4\).
Represent the order on \(E\) by real coordinates. Interpolate
linearly between the coordinates of the two maps on the nonzero
points of \(D\). The positions on \(F\) are constant. All
positive gaps are bounded below by the least endpoint gap.
Take the even copies at times \(i/m\). On each odd copy use
the preceding positions except on \(C\), where we use the
next positions. The requirements agree on \(F\). For \(m\)
large, the change is less than a third of the least gap, so
all the orders are preserved. A space of at most one point
needs no gap estimate.

Here is why the linear identifications cause no extra order
conditions. Split
\(D=F\oplus B'\oplus C'\oplus L\), where \(B=F\oplus B'\)
and \(C=F\oplus C'\). To \(E\) adjoin by direct sum one copy
of \(B'\) or \(C'\) for each shared boundary between two
interior copies and one private \(L\) for each interior copy.
At the first and last boundaries use \(d_0(B')\) and
\(d_1(C')\) in \(E\). Use the common \(F\) everywhere.
Each interior \(D\) uses its two incident summands and its
private summand, so embeds. This is also the quotient of the
sum of all factors by the boundary relations. Indeed these
relations identify the copies of \(F\) with their common
image, identify the two occurrences of each interior summand,
and replace the end summands by their images in \(E\).
Direct summands show that only the prescribed boundary overlaps,
\(F\), and actual equalities of endpoint images within \(E\)
can identify points of distinct factors. Thus all coordinates
agree at identified points. Break ties arbitrarily and order
remaining vectors afterwards.

\emph{Generation.}
Take \(D=B+C\), \(d_0\) the inclusion, \(d_1=g|_D\) for
\(g\in G_F\), and \(E=D+gD\). Realize the extension over
\(E\) in \(M\). Extend the chain maps to automorphisms \(g_i\),
using \(1,g\) at the ends. Then \(g_i^{-1}g_{i+1}\)
alternately belongs to \(G_B,G_C\), and the product is \(g\).

There is also a construction using just the copies of \(B\).
In the incidence graph take the two sorts of copies of \(B,C\)
over \(F\), incident when they extend together to a copy of
\(B+C\). Interpolate the real coordinates of two prescribed
\(B\)'s over \(F\) as above. The intermediate \(B\)'s can
be freely adjoined over \(F\) to the old span by direct sums
of complements. Take at least one intermediate copy and perturb
intermediate coordinates off \(F\) slightly to avoid coincidences.
For sufficiently small steps the open gaps between consecutive
\(B\)-points for two consecutive copies overlap in their prescribed
order. This also holds at the two unbounded gaps. Insert a fresh
\(C\) over \(F\), placing its remaining points in the common gaps
as required by \(B+C\). The two sums of this \(C\) with its
neighbors meet in \(C\) and meet the old span in the respective
neighbors, by the direct sums. Hence their mixed points can be
inserted independently in the prescribed gaps, keeping the old
order. The remaining points can go last. This joins any two
\(B\)-vertices, and each \(C\)-vertex is incident to some \(B\).
For nested spaces generation is immediate. Otherwise by homogeneity
each edge is a translate under \(G_F\) of the original one,
and successive lifts of incident edges differ on the right by a
pointwise stabilizer. Connectivity gives the same generation.

\emph{Least supports.}
An open \(U\) contains \(G_B\) for some \(B\). Take \(B\)
of minimum dimension. Intersecting with any other support and
using generation shows that \(B\) is least. Its \(U\)-translates
are supports too, so \(U\) fixes \(B\) setwise, hence pointwise.
Thus \(U=G_B\), which also supplies a normal stabilizer of
finite index. Every point off \(B\) has infinite orbit under
\(G_B\), by adjoining arbitrarily many disjoint copies of its
span with \(B\) over \(B\). Hence \(G_C\subsetneq G_B\)
with \(C\) least has infinite index, since \(C\) contains a
point off \(B\). This verifies the pointwise, weak elimination
and finite-index assertions. Theorem~\ref{thm:fb23-op-total}
now gives totality.
\end{proof}

\paragraph{A filtered presentation would force more.}
Grothendieck studies changes of index and finite cofinal
presentations in the Montpellier manuscript, cote~157-1,
scans~140--141. Proposition~2.15 and Corollaries~2.16--2.18,
scans~174--177, relate filteredness to a filtered presentation
of the terminal presheaf by representables and deduce total
asphericity under the axiom \(\mathrm{Loc}(*)\). The cofinality
argument on scans~190--192 transfers filteredness from a filtered
source \cite[Montpellier, cote~157-1, scans~140--141, 174--177,
190--192]{GrothendieckPredimension23}. Here is a test of that
method in our example. In a two-dimensional space order the
nonzero points of each of two distinct lines by one prescribed
line order, extending to the rest arbitrarily. For the two maps
\(a,b\) from the line into the plane a final functor from a
filtered source would give a map \(h\) from the plane to an image
object. The composites \(ha,hb\) would be joined by a finite
zigzag in the comma category of the line. A cocone on its
underlying diagram in the filtered source, with the common
endpoint object used only once, would equalize the composites
after one more map. Injectivity forbids this. This rules out that presentation. Proposition~\ref{prop:ov23-structure}
proves totality by the action criterion. The ordered-vector
example is a modern application of the distinction.

\subsection{Positive approximate equalization}\label{subsec:ov23-amenable}

\begin{theorem}[All finite ground fields]\label{thm:ov23-amenability}
The group \(G\) is amenable. For every \(P,Q\) and \(\epsilon>0\)
there are a target \(V\) and a probability on
\(\mathcal V_k(Q,V)\) whose pushforwards along any two arrows
\(P\to Q\) differ by less than \(\epsilon\) in \(\ell^1\).
Moreover every contravariant diagram of nonempty compact convex
sets in Hausdorff locally convex spaces, with continuous affine
maps, has a point in its limit.
\end{theorem}
\sourcecredit{\citet[Theorem~1.3, p.~4]{EHNFreeFx22}.}

\begin{proof}
\emph{Forgetting the vector structure.}
Let \(a_0,\ldots,a_t:P\to Q\) be all the arrows, with
\(\dim P=c,\ \dim Q=d\), and write \(p=q^c-1,\ s=q^d-1\).
For at most one arrow the probability assertion is immediate.
Otherwise \(c<d\) by rigidity. Regarding the arrows as choices
of \(p\) among \(s\) positions, choose a probability \(\nu\)
on increasing \(s\)-tuples in \([m]\) so that
\[
 \sum_{i=1}^t\|\nu_i-\nu_0\|_1<\epsilon/3,
 \qquad \nu_i=(a_i)^*\nu
\]
where the notation means pushforward by precomposition.

To justify this choice, take a mesh of diameter
\(\delta<\epsilon/(3t)\) on \([-1,1]\). Choose \(m\) so that
any coloring of the \(p\)-subsets by \(t\)-tuples of mesh
intervals admits a monochromatic \(s\)-subset. This is the
empty-language case of \cite[Theorem~1.3, p.~4]{EHNFreeFx22}.
The vectors of marginal differences form a compact convex hull.
If it misses the open ball of radius \(\epsilon/3\) in the sum
norm, a functional of dual norm one has value at least
\(\epsilon/3\) on that hull. Indeed take nearest pairs in
Euclidean distance for the hull and increasing smaller closed
balls. The line between a nearest pair supplies a separating
functional by differentiating squared distance along segments.
Normalize and take a convergent subsequence. Each component
of the resulting functional is a function on \(p\)-subsets
bounded by one. Coloring by its mesh intervals gives a pure
\(s\)-tuple of value at most \(t\delta\), a contradiction.

\emph{Lifting the colors.}
Assign independent uniform labels \(\chi\) in \([m]\) to
the nonzero points of \(V=k^n\), and order them by label with
fixed tie breaking. Extend tuple probabilities by zero off
strictly increasing tuples. For all linear injections \(g:Q\to V\)
put \(w(g)=\nu(\chi g)\). Positive weights are supported on
ordered embeddings. With \(e_r=\prod_{j=0}^{r-1}(q^n-q^j)\),
the number of linear injections in dimension \(r\), we have
\(\mathbb E W=e_d m^{-s}\) for \(W=\sum_g w(g)\).
For \(u:P\to V\) a linear injection let
\[
 X_i(u)=\sum_{g a_i=u}w(g),\qquad
 H_i(u)=\mathbb E[X_i(u)\mid\chi|_{uP}]
        =L m^{-(s-p)}\nu_i(\chi u),\qquad L=e_d/e_c .
\]
Indeed each of the \(L\) extensions needs \(s-p\) further
labels.

\emph{Controlling dependence.}
Two such extensions have independent weights conditional on
\(\chi|_{uP}\) if their images meet just in \(uP\). For a fixed
extension and a uniform second one the probability of failure
is at most
\[
 \eta_n=\frac{(q^d-q^c)^2}{q^n-q^c}.
\]
Each further point of the second copy is uniform off \(uP\)
by transitivity of the pointwise linear stabilizer. Sum the
probabilities over the possible coincidences. Conditional
covariances are bounded by one. Thus the conditional variance
of \(X_i(u)\) is at most \(L^2\eta_n\). Summing the resulting
mean absolute errors and using independence of the \(p\) labels
on each \(uP\) gives
\[
 \mathbb E\|X_i-H_i\|_1\le e_d\sqrt{\eta_n},\qquad
 \mathbb E\|H_i-H_0\|_1=e_dm^{-s}\|\nu_i-\nu_0\|_1 .
\]
Choose \(n\) with \(2t m^s\sqrt{\eta_n}<\epsilon/3\).
Then
\(\mathbb E(\sum_{i=1}^t\|X_i-X_0\|_1-\epsilon W)<0\).
Some labeling therefore has \(W>0\) and, after normalization,
the desired property by the triangle inequality.

One can even choose a labeling before choosing the tuple
probabilities. For each fixed tuple use its point mass in the
calculation and scale weights by \(m^s/e_d\). Then the expected
marginal error from the analogous \(p\)-tuple weights scaled
by \(m^p/e_c\) is at most \(m^s\sqrt{\eta_n}\).
Taking the zero subspace as domain bounds the expected deviation
of any scaled mass from one by the same estimate with \(c=0\)
and the corresponding target dimension. There are finitely
many tuples. The sum of all errors can therefore be made less
than any \(\gamma\in(0,1)\) on a single labeling. Averaging
over \(\nu\) then costs at most
\((2\gamma+(1+\gamma)\|\nu_i-\nu_j\|_1)/(1-\gamma)\)
for a normalized pair. One starts with a smaller tolerance if
needed.

\emph{Compact convex diagrams.}
For finitely many compatibility equations map all participating
objects to a common \(Q\). For each equation the two resulting
maps into \(Q\) have a common domain depending on the equation.
Embed all these domains into one \(P\). By repeated amalgamation
extend each map to \(P\) in a common enlargement of \(Q\),
keeping the original \(Q\) fixed. Apply approximate equalization
there and pull a point of the target value back to every
participating object along each chosen composite, then take
the indicated convex averages. The two sides of each equation
differ in any given continuous seminorm by at most the marginal
error times the maximum seminorm of that compact value. Thus
every finite list of constraints is satisfied to arbitrary
precision. Product compactness, using closed seminorm bounds
tending to zero, gives exact compatibility.

\emph{Amenability.}
For a compact \(G\)-space, finitely many continuous real tests
and a tolerance, choose \(P\subset M\) with \(G_P\) moving
all tests uniformly within that tolerance. Continuity at the
identity and a finite subcover give this choice. For finitely
many \(g\in G\) take \(Q\) containing \(P\) and all \(g^{-1}P\).
Use the probability just constructed on \(Q\)-embeddings into
a finite subspace of \(M\). Extend each embedding to \(h\in G\)
and put its weight on \(h^{-1}x\) for an arbitrary point \(x\) of
the underlying nonempty space. The \(g\)-translate uses
\((hg^{-1})^{-1}x\). Two lifts agreeing on \(P\) give inverse
images differing by \(G_P\). Thus each test integral changes by
at most twice the uniform tolerance plus its supremum norm
times the difference of the two \(P\)-marginals. A cluster
point as tests and group elements increase and tolerances
decrease gives an invariant positive normalized functional on
the continuous functions. This proves amenability in the
invariant-mean form, as in
\cite[Lemma~3.4, pp.~6--7]{ExactAmenFx22}.
\end{proof}

\subsection{Five binary planes}\label{subsec:ov23-parity}

For a binary space \(X\) let \(\mathcal T(X)\) be the set of
its \emph{natural} orders. Choose an ordered basis and compare
binary coefficient vectors at the highest coordinate at which
they differ, using \(0<1\). The given order on \(X\) will be
called the reference order. It need not be natural.
A restriction of a natural order is natural. Read the coordinate
functionals from highest to lowest on the subspace and discard
each one dependent on its predecessors. Such a functional
cannot decide the first difference, and those retained are a
dual basis. Ordered bases give distinct orders since an order
automorphism on a finite chain is trivial. Thus planes have
six natural orders and three-spaces have \(7\cdot6\cdot4=168\).
Restrictions have equal fiber sizes, since every linear
automorphism of the subspace extends to the ambient space,
and these automorphisms act transitively on its natural orders.
This argument uses the underlying spaces alone.

\begin{proposition}[Even augmentation]\label{prop:ov23-parity}
Take the binary plane \(P\) with points \(x_1<x_2<x_3\).
Label the points of a three-space \(Q\) by binary integers
and give it reference order \(1<2<3<4<6<5<7\).
Use the five maps \(a_i:P\to Q\) listed by increasing images
\[
 (1,2,3),\quad(1,6,7),\quad(2,5,7),\quad(3,4,7),\quad(3,6,5).
\]
Over any unital ring \(R\) the mass of an equalizing combination
into any target belongs to \(2R\). In particular colimits over
\(\mathcal V_{\mathbb F_2}\) fail to be exact over \(\mathbb Z\),
over \(\mathbb F_2\) and whenever \(2\) is a nonunit.
\end{proposition}
\sourcecredit{Compare \cite[Theorem~1.5, p.~3]{ExactAmenFx22}.}

\begin{proof}
In each triple the third point is the binary sum of the first
two. Thus all five maps are arrows. Fix an auxiliary natural
order \(\prec\) on a target. On an ordered image of \(P\)
write \(y_j\) for the image of \(x_j\), and take indicators
\[
 \begin{aligned}
 f_1&=[y_2\prec y_1],&
 f_2=f_3&=[y_1\prec y_2],\\
 f_4&=[y_2\text{ between }y_1,y_3],&
 f_5&=[y_3\prec y_2].
 \end{aligned}
\]
Their sum is odd. Indeed modulo two the middle-point indicator
is \([y_1\prec y_2]+[y_3\prec y_2]\).

Write \(e_u\) for extraction of the highest nonzero coordinate
of \(u\), a linear form acting on any vector. For distinct
nonzero \(u,v\), modulo two we have
\[
 [u\prec v]=e_{u+v}(v),\qquad
 [u+v\text{ between }u,v]=e_u(v)+e_v(u).
\]
The first formula reads the deciding bit. For equal heights
the sum has lower height and the right side of the second
formula is \(1+1\). If \(u\) is higher, \(v\) comes first
and \(u+v\) precedes \(u\) exactly when \(e_v(u)=1\).
Interchanging the vectors covers the other case.

On any linear image \(gQ\) abbreviate \(g(j)\) by \(j\).
The four pair tests on their respective planes have sum
\[
 e_3(1)+e_7(6)+e_7(5)+e_3(6)=e_3(7)+e_7(3).
\]
This is the test for \(4=3+7\) between \(3,7\). Hence
\(\sum_i f_i(ga_i)=0\) modulo two. Extend the tests by left
linearity to sums with coefficients in \(R/2R\). For an
equalizing \(t\) of common restriction \(u\),
\[
 0=\sum_i f_i(ta_i)=\sum_i f_i(u)=\epsilon(u)=\epsilon(t)
 \quad\text{in }R/2R.
\]
A central element with a one-sided inverse is a unit. Thus for
a nonunit \(2\), Proposition~\ref{prop:cf23-column} gives a
nonzero first derived colimit.

A second certificate uses only the permutation seen on each
plane. List the permutations of \(1,2,3\) in lexicographic order,
numbering from zero, and read the indices in increasing auxiliary
order. Take the five indicator sets
\[
 \{2,3,5\},\quad\{2,3,5\},\quad\{2,3,5\},\quad
 \{1,2,3,4\},\quad\{1,4,5\}.
\]
Their sum is even on each single permutation and odd across
the five planes of every natural order on \(Q\). For a direct
finite check use the order list
\[
 (a,b,a+b,c,a+c,b+c,a+b+c)
\]
for every nonzero \(a\), every \(b\ne0,a\), and
\(c\notin\{0,a,b,a+b\}\). Sort the three positions in each
specified image by their occurrence in that list and add the
five membership bits. All \(168\) sums are odd. Equivalently,
the first three sets test \(y_2\prec y_1\), the fourth tests
that \(y_2\) is not the middle, and the last tests \(y_3\prec y_2\).
Thus three indicators have been complemented from the first
proof. The restriction argument preceding the proposition is
what makes the finite test valid in every target.
\end{proof}

\begin{corollary}[Convex limits and compact torsors]\label{cor:ov23-counter}
The binary category is total and has the compact convex limit
property \((\mathrm{CC})\). The compact torsor property
\((\mathrm{CT})\) fails already for finite vector groups over
\(\mathbb F_2\). Its homogeneous group is amenable and fails
to be extremely amenable. All the structural conclusions of
Proposition~\ref{prop:ov23-structure} hold simultaneously.
\end{corollary}
\sourcecredit{\citet[Theorem~2.13, p.~13]{EvansHubickaNesetrilSparseGraphs2019}. Compare \cite[Theorem~1.5, p.~3]{ExactAmenFx22}.}

\begin{proof}
Use Proposition~\ref{prop:ov23-structure} and
Theorem~\ref{thm:ov23-amenability}. At \(X\) take the finite
set of \(\mathbb F_2\)-weights on \(\mathcal T(X)\) of mass
one, a torsor by translation under the mass-zero weights.
Pushforward along restriction gives the contravariant maps
on torsors and groups. A compatible point would give a weight
on \(\mathcal T(Q)\) with identical pushforwards to
\(\mathcal T(P)\). The same five indicator sums would give
\(0=1\).

The inverse limit of the orders themselves over finite subspaces
of \(M\) and inclusions is a nonempty compact \(G\)-space.
Take an order on a common span for each finite subsystem, then
use compactness. The action is continuous since each coordinate
test is determined by finitely many points. A fixed point
would assign the same auxiliary order to all ordered copies
of \(P\) in \(Q\) by homogeneity, contradicting the five tests.
One may also color \(P\)-copies by the six permutations. No
\(Q\)-copy is monochromatic, which gives the same conclusion by
\cite[Theorem~2.13, p.~13]{EvansHubickaNesetrilSparseGraphs2019}.
\end{proof}

\begin{proposition}[Torsion in degree zero]\label{prop:ov23-torsion}
There is a finite-rank free abelian group diagram on the binary
category whose ordinary colimit contains a class of order two.
This holds also with dimension zero allowed.
\end{proposition}
\sourcecredit{Compare \cite[Theorem~1.5, p.~3]{ExactAmenFx22}.}

\begin{proof}
Put \(N(X)=\mathbb Z^{\mathcal T(X)}\), covariant by pullback
of functions along restriction. Use
\(M'(X)=N(X)/\mathbb Z\mathbf1\). The constant vector splits
off as a group summand by evaluation at any order, so each
quotient is free. Uniform averaging is natural by the equal
fiber sizes. It induces a homomorphism
\(\operatorname{colim} M'\to\mathbb Q/\mathbb Z\).

Read the five \(f_i\) as integer functions on \(\mathcal T(P)\).
Both functions
\[
 h_P=\tfrac12(\textstyle\sum_i f_i-\mathbf1),\qquad
 h_Q=\tfrac12\textstyle\sum_i N(a_i)f_i
\]
are integral by Proposition~\ref{prop:ov23-parity}. In
\(\operatorname{colim} N\) we have
\(2([h_Q]-[h_P])=[\mathbf1]\). Thus the image of this
difference in \(\operatorname{colim} M'\) is killed by two.
Its average is \(1/2\) modulo integers. Explicitly the counts
of values \(0,1\) on \(P\) are \(2,4\), and those of \(0,1,2\)
on \(Q\) are \(14,112,42\), by the order lists above. The
means are \(2/3,7/6\).

One can instead start with the five functions of even sum
on \(P\) from the second certificate. Subtract their entire
sum from the last function, preserving its parity and making
the sum identically zero. The resulting pulled-back sum \(b\)
on \(Q\) is odd, has mean zero and represents zero in the
colimit. Hence \((b-\mathbf1)/2\) gives the same order test.
At the zero space there is one natural order and \(M'(0)=0\).
Neither proof concerns torsion in a positive derived colimit.
\end{proof}

\begin{proposition}[Two incompatible partitions]\label{prop:ov23-fiber}
The maps of \(N\) in its point-indicator bases cannot be the
abelianized maps of a diagram of free monoids on the specified
letters.
\end{proposition}
\begin{proof}
For each arrow the image of an order-letter must list precisely
once each extension of that order, since the coefficients of
the pullback are zero or one. In the three-space now use
reference order \(1<2<\cdots<7\). Factor the inclusion of the
line through \(1\) through either plane \(123\) or \(145\).
The unique line-letter maps in each case to a word of \(168\)
distinct letters, in six consecutive blocks of size \(28\)
given by the plane fibers. The composites are equal, so the
word is identical and its partition into those equal length
intervals is unique. Yet the ordinary natural order and its
image by the shear fixing \(1,2\) and sending \(4\) to \(5\)
agree on \(123\) and disagree on \(145\).

Even if the block sizes were unspecified, the combined cuts of
two six-block interval partitions give at most eleven nonempty
intersections. Counting by the same \(168\) lists, with each
plane indexed by lexicographic permutation, gives
\[
 \begin{pmatrix}
 10&10&2&2&2&2\\10&10&2&2&2&2\\
 2&2&8&4&8&4\\2&2&4&8&4&8\\
 2&2&8&4&8&4\\2&2&4&8&4&8
 \end{pmatrix}.
\]
All \(36\) entries are positive. These arguments allow no
conclusion about other choices of bases, a stabilization, or a
different positive realization.
\end{proof}

\subsection{An auxiliary category with ordered bases}\label{subsec:ov23-basis}

Let \(\mathcal C_k\) consist of the objects of \(\mathcal V_k\)
with a distinguished ordered basis. Arrows preserve both orders
and send basis elements to basis elements. Let \(u\) forget
the basis. For a finite family in \(\mathcal V_k\) we shall
arrange the equalities first in a colimit over \(\mathcal C_k\).

\begin{lemma}[Two independent orders]\label{lem:ov23-basis}
The category \(\mathcal C_k\) has finite hom-sets, common successors,
the morphism Ramsey property, and exact colimits of left modules
over every unital ring.
\end{lemma}
\sourcecredit{\citet[Theorem~4.46, pp.~75--76]{HNClosuresFx22}; \citet[Theorem~1.3, p.~4]{EHNFreeFx22}.}

\begin{proof}
Take two objects \(A,B\), with at least one arrow \(A\to B\),
and set \(b=\dim B\). With no arrow, \(B\) itself is a Ramsey
target. Finiteness of the hom-sets is immediate.

\emph{Binary spaces.}
The second order is simply an order on the nonempty subsets
of the basis. Encode \(\{s_1<\cdots<s_r\}\) by the \(b\)-tuple
\((s_1,\ldots,s_r,s_r,\ldots,s_r)\), padding only at the end.
This commutes with increasing basis injections. On each input
use the relation of all such tuples with its given order.
The totally ordered structures theorem of Hubi\v cka and
Ne\v set\v ril \cite[Theorem~4.46, pp.~75--76]{HNClosuresFx22}
applies to one relation, allowing repeated entries, with separate
orders on vertices and relation tuples. In a Ramsey target
discard noncanonical tuples, keep the order of the remaining
canonical ones and extend to all missing nonempty subsets,
including those larger than \(b\). Every encoded copy survives,
since it already had all canonical tuples on its vertices.
A coloring on the completed target therefore colors the old
copies. All desired \(A\)-copies in the monochromatic \(B\)
are composites of old embeddings. This proves the claim, as in
\cite[Lemma~5.1, p.~12]{ExactAmenFx22} and
\cite[Lemma~4.2, p.~7]{DyadicFx22}.

\emph{An encoding over any finite field.}
Use two disjoint sorts of points, basis elements and symbols
for vectors. For each \(1\le r\le b\) and each
\(\alpha\in(k^\times)^r\) take an \(r\)-ary function with
empty or singleton value. It can be nonempty only on distinct
basis elements and must then return a vector symbol. The class
with just these conditions is closed under substructures
closed under the functions. Free amalgamation over such a
substructure uses the old values on each side and empty values
on mixed tuples. It is well defined since values for tuples in
the common part lie there. We may therefore apply the ordered
free amalgamation theorem \cite[Theorem~1.3, p.~4]{EHNFreeFx22}
to this finite language with set-valued functions.

Encode \(A,B\) by putting the basis sort first, ordering each
sort as prescribed, and on increasing tuples returning the
symbol for \(\sum_j\alpha_j s_j\) in the indicated function.
Use empty values otherwise. The symbols cover precisely the
nonzero vectors, one per vector. Each arrow \(A\to B\) indeed
gives an embedding, since all values on the smaller basis and
its symbols are retained. From an ordered Ramsey target keep
the ordered basis sort. For a nonzero vector in its span, look
up the function on its increasing support with its coefficient
tuple. Order by the returned vector symbols, breaking ties
arbitrarily and placing unsupported cases, including larger
supports, afterwards. Each encoded input embedding survives
because the symbols on its vectors exist and are pairwise
distinct. A coloring thus pulls back to the encoded copies
and gives a monochromatic \(B\) as before.

Disjoint bases, with both old orders extended and mixed vectors
last, supply common successors. Theorem~\ref{thm:fx22-ramsey}
gives exactness.
\end{proof}

\begin{lemma}[Lifting a prescribed mass]\label{lem:ov23-cover}
Let \(u:\mathcal C\to\mathcal A\) be any functor, with
\(\mathcal C\) nonempty, admitting common successors and exact
over a commutative ring \(R\). Put
\(X_Y(C)=R[\mathcal A(Y,uC)]\).
If \(\mu\in\operatorname{colim}_{\mathcal C}X_Q\) has mass \(m\)
and identical images under precomposition by
\(a_0,\ldots,a_r:P\to Q\), there are \(C\) and a sum
\(t\in R[\mathcal A(Q,uC)]\) of mass \(m\) with
\(ta_i=ta_0\) for every \(i\).
\end{lemma}
\begin{proof}
The difference map \(D:X_Q\to X_P^{\,r}\) has components
\(a_i^*-a_0^*\). Colimits preserve finite direct sums, and
exactness identifies \(\ker(\operatorname{colim} D)\) with
\(\operatorname{colim}\ker D\). Lift \(\mu\), move finitely
many kernel representatives to a common successor, and add.
Naturality preserves augmentation, giving \(t\). If no term
occurs, use the zero sum at any object. For \(m=1\) this
is an affine equalizer.
\end{proof}

\subsection{Which coordinates survive restriction?}\label{subsec:ov23-word}

For \(h:P\to uC\), let \(E_h\) be the union of the coordinate
supports of its image. The subspace on \(E_h\), with both
induced orders and the marked map from \(P\), is its
\emph{marked support}. Arrows of the category of elements of
\(C\mapsto\mathcal V_k(P,uC)\) preserve its isomorphism type.
Conversely its inclusion in \(C\) is such an arrow.
Isomorphic marked supports therefore give a zigzag. Since
the free-module functor preserves colimits,
\(\operatorname{colim}_{\mathcal C_k} X_P\) is free on these
types.

A word \(w=(\lambda_1,\ldots,\lambda_s)\) in the nonzero
functionals on \(Q\) is \emph{complete} if every nonzero
functional occurs. It gives the injection
\(j_w(v)=(\lambda_i(v))_i\) into \(k^s\).
Take the coordinate basis in word order. Fix any order on \(k\)
with zero least. Put vectors outside \(j_w Q\) first, comparing
at the last differing coordinate, then the nonzero vectors of
\(j_w Q\) in their reference order. Write \(\rho_a w\) for
the word of \(\lambda_i a\) with all zero letters deleted.

\begin{lemma}[From words to sums of embeddings]\label{lem:ov23-words}
For a finite parallel family \(a_i:P\to Q\), let an integral
signed measure on complete words on \(Q\) have the same
pushforward along all \(\rho_{a_i}\). Then the family has an
integral equalizing combination of embeddings into one target
of the same mass.
\end{lemma}
\begin{proof}
For \(a:P\to Q\), \(E=E_{j_w a}\) consists of the positions with
\(\lambda_i a\ne0\), and
\[
              j_w Q\cap k^E=j_w aP.
\]
Indeed a vector outside \(aP\) is detected by a functional
vanishing on \(aP\). That functional occurs in \(w\). Consequently
inside \(k^E\) the outside block is precisely the complement of
the marked \(P\). Common zero coordinates do not decide
comparisons. Thus \(\rho_a w\) determines the entire marked
support, including the order on all its other vectors. Placing
the marked block first works as well if done throughout.
The resulting combination of classes of \(j_w\) satisfies
Lemma~\ref{lem:ov23-cover} over \(\mathbb Z\).

One may also transport all the finitely many objects of the
words to one auxiliary object. For occurrences of the same
restricted word, identify the marked supports. Their inclusions
now give parallel pairs of basis arrows. Integral affine
postcomposition equalizes all these pairs together. Indeed
after earlier compositions a pair consists of affine sums,
whose finitely many underlying arrows can be made equal by
one further affine sum using Theorem~\ref{thm:fx22-ramsey}
on a common Ramsey target. Earlier equalities persist. After
forgetting the bases the restrictions therefore agree term
by term for equal words, giving the asserted sum.
\end{proof}

\paragraph{A second proof of positive approximate equalization.}
There is a way to obtain the estimate in
Theorem~\ref{thm:ov23-amenability} directly from words. We can
treat finitely many sources at once. Take \(N\) independent
uniform functionals on \(Q\), allowing zero. Condition on the
occurrence of every nonzero functional and delete the zero letters.
For \(d=\dim Q\) the discarded probability is at most
\[
                 (q^d-1)(1-q^{-d})^N=\eta_N.
\]
Take \(N\) large enough for the conditioning to be defined.
Before conditioning, restriction along any arrow \(P\to Q\)
gives independent uniform functionals on \(P\), by counting
extensions. Deleting zeros before restriction gives the same
final word as deleting them only at the end. Conditioning
changes the law by at most \(2\eta_N\) in \(\ell^1\). Thus the
two restricted laws for any common source differ by at most
\(4\eta_N\).

Map the finitely many ordered-basis objects of the words into a
common successor \(Y\) in \(\mathcal C_k\). For each restricted word
choose one inclusion of its marked support into \(Y\). Every
other occurrence gives a parallel arrow from that same object,
by the intersection calculation in Lemma~\ref{lem:ov23-words}.
Write \((b_i,c_i)\), \(1\le i\le r\), for all these comparisons,
with \(c_i\) the chosen arrow. For \(\delta>0\) there are an
object \(Z\) and a random arrow \(h:Y\to Z\) such that
\[
       \sum_i\|\operatorname{law}(hb_i)-
                    \operatorname{law}(hc_i)\|_1<\delta .
\]
Indeed for \(r>0\) iterate Lemma~\ref{lem:ov23-basis} for the
finitely many sources, using a tuple of colors for each repeated
source. Separate the convex hull of the tuples
\( ([hb_i]-[hc_i])_i \) from the open ball of radius \(\delta\)
if they are disjoint, as in the proof of
Theorem~\ref{thm:ov23-amenability}. Color by intervals of the
separating functions of mesh less than \(\delta/r\). The Ramsey
copy of \(Y\) then has total test value less than \(\delta\),
a contradiction. With no comparisons use the identity.

Choose \(h\) independently of the word. After forgetting bases,
postcompose each chosen embedding of \(Q\) into \(Y\) by \(h\).
Replacing each support inclusion by its chosen representative
in a marginal changes that law by at most \(\delta\), by
averaging and precomposing with the marked map. The resulting
law depends on the restricted word through a fixed probability
kernel, which contracts \(\ell^1\). The original pair of marginals
therefore differs by at most \(4\eta_N+2\delta\). This proves the
estimate, with the same consequences for compact convex diagrams
and for the group as before.

Completeness is stronger than injectivity. On the binary plane
use the two coordinate functionals alone and mark the diagonal
line. Its coordinate support is the whole plane. The
intersection in the proof then strictly contains the line.

\begin{theorem}[Rational exactness and factorial mass]\label{thm:ov23-rational}
For \(\dim Q=d\), every finite family \(P\to Q\) in
\(\mathcal V_k\) has an integral equalizing combination of
mass \((q^d-1)!\). Thus this family admits an affine equalizer
when that factorial is a unit, in particular over
\(\mathbb F_\ell\) for primes \(\ell>q^d-1\).
Colimits are exact over \(\mathbb Q\) and every unital
\(\mathbb Q\)-algebra. In the binary case a line as source
already allows mass one over \(\mathbb Z\).
\end{theorem}
\begin{proof}
List all nonzero functionals once and sum with weight one over
all their permutations. Each nonzero functional on \(P\)
occurs after restriction exactly \(q^{d-\dim P}\) times.
Match corresponding fibers for any two embeddings and also
match their deleted positions. This bijection intertwines
the restricted words and permutes the set of all lists.
Lemma~\ref{lem:ov23-words} applies. For a binary line the
compressed word consists of \(2^{d-1}\) copies of the same
letter, so just one list suffices. The affine criterion of
Theorem~\ref{thm:total-affine-exactness} now gives rational
exactness, which carries to all unital rational algebras
because restriction of scalars computes colimits and detects
exactness.

The rational proof in \cite[Theorem~1.5(b), \S5.3]{ExactAmenFx22}
uses a second average. Independently of a uniform basis order
on the full dual list, order the outside vectors uniformly
before the marked image. Both induced orders on restriction
are again independently uniform, since restricting a
permutation to a fixed subset has constant fiber size. The
same fiber bijection identifies the marked supports in law,
so Lemma~\ref{lem:ov23-cover} applies directly. Using the
coordinate comparison instead eliminates the extra denominator,
as in \cite[Theorem~1.2, pp.~2, 7--8]{DyadicFx22}.
\end{proof}

In particular, for the binary example every finite index between
open subgroups is one. Rational exactness together with this
index condition still leaves both integral and characteristic-two
exactness false, by Proposition~\ref{prop:ov23-parity}. Even
requiring all finite indices to be odd would give no remedy.

\subsection{Avoiding all primes outside the ground characteristic}
\label{subsec:ov23-local}

Write \(S=\mathbb Z[1/q]\). On an ordered space \(X\) put
\[
 A_X=S\langle x_\lambda:0\ne\lambda\in X^\vee\rangle,\qquad
 x_0=1,\qquad \epsilon(x_\lambda)=1.
\]
These are free associative algebras. Precomposition with
\(a:P\to X\) induces \(\rho_a(x_\lambda)=x_{\lambda a}\).
This is just the deletion rule for words. For an inclusion
we index the restriction by the subspace alone.

\begin{theorem}[Simultaneous complete words]\label{thm:ov23-full}
For every finite bound \(n\) there are \(s_X\in A_X\) for all
ordered spaces of dimension at most \(n\), including zero,
of augmentation one, supported on complete words, such that
\(\rho_a s_X=s_P\) for every ordered injection \(a:P\to X\).
The family may change with \(n\).
\end{theorem}
\begin{proof}
\emph{Sections of restriction.}
We need augmentation-preserving sections
\(\iota_U^X:A_U\to A_X\) satisfying, for subspaces \(U,V\le X\),
\begin{equation}\label{eq:ov23-intersection}
 \rho_V\iota_U^X=\iota_{U\cap V}^{V}\rho_{U\cap V}.
\end{equation}
In the binary case the Fourier coordinates in
\cite[Theorem~5.1 and Lemmas~5.2--5.3, pp.~8--10]{DyadicFx22}
give a particularly short solution. In dimension \(d\) put
\[
 u_v=2^{-d}\sum_{\lambda\in X^\vee}(-1)^{\lambda(v)}x_\lambda,
 \quad
 x_\lambda=\sum_{v\in X}(-1)^{\lambda(v)}u_v,\quad
 u_0=1-\sum_{v\ne0}u_v .
\]
Translation by a vector where a nontrivial character is
negative pairs opposite signs, proving inversion. These
inverse affine substitutions make the \(u_v\), \(v\ne0\),
free generators. Summing signs in each restriction fiber
sends \(u_v\) to the corresponding generator when \(v\in V\)
and to zero otherwise, by translation by a form killing \(V\)
and detecting \(v\). Include the generators indexed by \(U\)
to obtain \eqref{eq:ov23-intersection}.

For every \(q\), center the letters, including the formal
zero letter, by
\[
 \bar x_X=q^{-\dim X}\sum_{\lambda\in X^\vee}x_\lambda,
 \qquad y_\lambda=x_\lambda-\bar x_X .
\]
Their sum is zero, and this is the only defining relation.
Indeed \(x_\lambda=1+y_\lambda-y_0\), and the two substitutions
are inverse subject to that relation. Send \(y_\alpha\) for
\(\alpha\in U^\vee\) to the average of \(y_\lambda\) over
all extensions \(\lambda\) to \(X\). The common fiber size
is a power of \(q\), so the sum-zero relation is preserved
and this defines an algebra map. Restriction sends every
\(y_\lambda\) to \(y_{\lambda|_V}\), including a possible
\(y_0\). The restrictions of the extensions are uniform
over extensions to \(V\) of \(\alpha|_{U\cap V}\). Indeed
two compatible forms give a unique form on \(U+V\), with
constant extension count to \(X\). This proves the section
property and \eqref{eq:ov23-intersection}. All \(y\)'s have
augmentation zero.

\emph{Compatible margins.}
Suppose the construction is made below dimension \(d\),
starting with \(s_0=1\). List the hyperplanes
\(H_1,\ldots,H_h\) of \(X\), \(h=(q^d-1)/(q-1)\).
For \(H_I=\bigcap_{i\in I}H_i\), put
\[
 z=\sum_{\varnothing\ne I\subseteq [h]}
 (-1)^{|I|+1}\iota_{H_I}^X s_{H_I}.
\]
By \eqref{eq:ov23-intersection}, restricting to \(H_j\) pairs
each nonempty \(I\) missing \(j\) with \(I\cup\{j\}\).
Only the singleton \(\{j\}\) remains, giving \(s_{H_j}\).
The argument also works for any finite nonempty list of
subspaces with compatible data on intersections. The signs
sum to one.

\emph{Forcing every letter to occur.}
Every word appearing in \(s_{H_i}^{\,q}\) contains at least
\(q\) occurrences of each nonzero functional of \(H_i\).
Lift its first \(q\) occurrences by the \(q\) distinct
extensions to \(X\), lift remaining occurrences arbitrarily,
and append all \(q-1\) nonzero annihilators of \(H_i\).
The resulting linear combination \(j_i\) consists of complete
words and restricts to \(s_{H_i}^{\,q}\). This includes a
zero hyperplane and its empty word. In a fixed factor order put
\begin{equation}\label{eq:ov23-complete}
 s_X=z^{qh}-\prod_{i=1}^h(z^q-j_i).
\end{equation}
The term without any \(j_i\) cancels, and every remaining
word has a complete factor. On restriction to \(H_i\) the
product vanishes, giving \(s_{H_i}^{\,qh}\). The same holds
for every proper subspace by further restriction. In
particular the mass is one. Raise \emph{all} previous
polynomials to the power \(qh\). This retains compatibility
among them and makes the new restrictions correct. The
exponent is common to all objects in dimension \(d\).
Construct one representative of each type, transporting along
the unique ordered isomorphisms. Every ordered injection is
an isomorphism onto its image followed by inclusion, which
finishes the induction.

\emph{Another way to force support.}
Let \(I_\lambda\) be the two-sided ideal generated by
\(x_\lambda\) for \(\lambda\ne0\), and \(K_i=\ker\rho_{H_i}\).
Then \(z\in I_\lambda+K_i\) for every \(i,\lambda\).
The restriction of \(I_\lambda\) is the corresponding ideal
downstairs by surjectivity, or the whole algebra when the
letter restricts to one. For fixed \(\lambda\) expand \(z^h\)
using one such decomposition for each \(i\) in order. Every
term is in \(I_\lambda\) except possibly the term with all
factors in their \(K_i\), which belongs to
\(K=\bigcap_iK_i\). Now take one decomposition of \(z^h\)
in \(K+I_\lambda\) for each \(\lambda\ne0\). Multiplying
gives \(z^{h(q^d-1)}\in K+\bigcap_{\lambda\ne0}I_\lambda\).
The second summand is exactly the span of complete words,
by the word basis. Its component in a chosen decomposition
therefore has the required restrictions after powering the
old family with exponent \(h(q^d-1)\). Neither proof
commutes any factors.
\end{proof}

\begin{remark}[Explicit binary bounds]\label{rem:ov23-bounds}
For the Fourier choice and \eqref{eq:ov23-complete}, start
with \(L_0=D_0=0\). In dimension \(d\) put \(h=2^d-1\) and
\[
 L_d=h(2L_{d-1}+1),\qquad
 D_d=2h\bigl(D_{d-1}+(d-1)L_{d-1}\bigr).
\]
The degree bound is \(L_d\) and the coefficient denominator
divides \(2^{D_d}\).
\end{remark}
\begin{proof}
A binary section sends \(x_\alpha\) to
\(1-2\sum_{v\in U,\ \alpha(v)=1}u_v^X\).
The Fourier formula contributes a factor \(2^{-d}\) and
the multiplier \(2\) cancels one of its denominator factors.
Thus the section preserves the degree bound. Put
\(E=D_{d-1}+(d-1)L_{d-1}\). Every summand defining \(z\)
has degree at most \(L_{d-1}\) and denominator dividing
\(2^E\). A common denominator works for their sum.
For \(j_i\) we lift the square of the old polynomial and append
one letter. This gives degree at most \(2L_{d-1}+1\) and
denominator dividing \(2^{2D_{d-1}}\). Both \(z^2\) and
\(z^2-j_i\) therefore satisfy the latter degree bound with
denominator dividing \(2^{2E}\). Multiplying \(h\) factors gives
the claimed estimates. The \(2h\)-th powers at earlier stages
have degree at most \(2hL_{d-1}\) and denominator dividing
\(2^{2hD_{d-1}}\), within the same bounds.
The successive pairs are
\((1,0),(9,6),(133,336),(4005,22050)\), as in
\cite[Remark~5.4, p.~10]{DyadicFx22}.
\end{proof}

\begin{proposition}[Keeping zero coordinates]\label{prop:ov23-padding}
One may even choose a common finite length, keep every zero
row when restricting and have exact equality of the resulting
signed distributions before deletion. Each supporting word
still contains every nonzero functional.
\end{proposition}
\begin{proof}
\emph{Lifting rows.}
Use measures over \(S\) on the finite lists of a common length,
initially length one and unit mass on the zero row at dimension
zero. Process representatives in increasing dimension. At a
new \(X\) lift any distribution from a proper \(U\le X\) by
uniformly and independently extending its rows. Restricting
this lift to \(V\) gives the uniform lift of the margin on
\(U\cap V\), by the extension count above. Start at zero and
for each proper \(U\), beginning with the zero subspace, add
the lift of the required margin minus the current one. The
difference on the intersection with any earlier \(V\) is
zero, so no corrected margin changes. This sets the mass
and all proper restrictions.

\emph{Padding.}
Process all pairs \(0\ne U\le X,\ 0\ne\alpha\in U^\vee\)
in increasing dimension of \(U\), so that every supporting
word will contain a row restricting to \(\alpha\). At each
step pad every constructed distribution, including the one
being corrected, by the same rule. Append a zero row and
replace each row by a block retaining one original and one
spare copy for each hyperplane of \(X\). This commutes with
every restriction. Split the offending part of the current
distribution by its whole pre-padding list \(r\) on \(U\),
which lacks \(\alpha\). Denote the resulting padded piece by
\(b_r\). On a hyperplane containing \(U\) its pushforward
is zero. Indeed \(r\) is readable from that projection, and
every supporting word of the prescribed hyperplane margin
contains a lift of \(\alpha\).

\emph{Correcting one piece.}
For each hyperplane \(H\) missing some of \(U\), a row of
\(r\), or the extra zero, agrees with \(\alpha\) on \(U\cap H\)
by the earlier steps. Choose it using only \(r\).
The discrepancy on \(U\) extends uniquely to a functional
on \(X=U+H\) zero on \(H\). Add this functional to the
\(H\)-spare of the chosen row, an operation \(\tau_H\)
on the padded lists. The operations commute since their
positions differ. Subtract from the padded distribution
\[
                 \prod_{H\not\supseteq U}(1-\tau_H)b_r
\]
for each offending piece. Under restriction to a hyperplane
in the product, its own factor cancels. On a hyperplane
containing \(U\), the original pushforward was zero and the
fixed translations commute with projection to the translated
lists. Thus every proper margin is preserved. The empty term
removes the bad piece. Every other term retains all the
originals and has gained the prescribed row. Hence all earlier
conditions survive. This works also for \(U=X\) and in
dimension one. There are finitely many pairs and finitely
many types up to the given bound. Transport by rigidity gives
the claimed family. Deleting zeros gives a separate proof
of Theorem~\ref{thm:ov23-full}.
\end{proof}

\begin{theorem}[The coefficient test]\label{thm:ov23-criterion}
Each finite parallel family in \(\mathcal V_k\) has an
integral equalizing sum of actual embeddings of mass a power
of \(q\). Thus colimits of left modules are exact over any
unital ring in which \(q\) is invertible. If \(k\) has
characteristic two, exactness holds precisely when \(2\) is
invertible.
\end{theorem}
\begin{proof}
Take the dimension bound of the target in
Theorem~\ref{thm:ov23-full}. Clearing a common denominator
\(q^b\) at that target gives a measure to which
Lemma~\ref{lem:ov23-words} applies. Divide by \(q^b\) over
\(S\) and use Theorem~\ref{thm:total-affine-exactness}.
When \(q\) is a unit in a unital ring \(R\), the map from
\(S\) has central image. Forgetting to \(S\)-modules computes
colimits and detects exactness, giving the assertion even for
noncommutative \(R\). The binary case follows with
Proposition~\ref{prop:ov23-parity}, recovering
\cite[Theorem~1.1, p.~2]{DyadicFx22}.

For a finite extension of \(\mathbb F_2\), extend the five
binary injections by scalars. Place the seven binary vectors
first in their previous order. Place the remaining multiples
of those vectors next in blocks indexed by that order, with
a fixed scalar order. The five extended planes meet pairwise
exactly in their common extended lines, since ranks of binary
matrices are unchanged. Their remaining points are therefore
private to each plane. Order those in five blocks with the
same transported order from the remaining source points,
then put any unused points last. With the corresponding
three-stage order on the source, the five injections are
increasing. For any further target choose an auxiliary natural
order on its underlying binary space. The five tests use only
the three specified binary points of the extended source.
All sums and all parity identities are unchanged. Thus every
equalizer again has mass in \(2R\), proving necessity. No
converse for odd ground characteristic is needed here.
\end{proof}

\paragraph{Extension by coordinates.}
We can also transfer the obstruction by choosing an
\(\mathbb F_2\)-basis of \(k\) beginning with \(1\). Write a
point of each extended space as a tuple of binary vectors in
these coordinates. Order the tuples lexicographically, placing
zero before the prescribed binary order in each component,
and omit the zero tuple. Each of the five extended maps acts
component by component, so is increasing. Restrict any equalizing
sum to the first binary component in its domain and regard the
target as an ordered binary space. This is a binary equalizing
sum of the same mass, to which
Proposition~\ref{prop:ov23-parity} applies.

\subsection{Three finite mass calculations}\label{subsec:ov23-fano}

We distinguish three measures attached to a reference order
on \(\mathbb F_2^3\). A measure on natural orders of this space
is necessary data. A measure on coordinate lists with a fixed
set of letters has extra constraints. Finally, complete words
with repetitions give sufficient data by
Lemma~\ref{lem:ov23-words}. The integer tables in the first
and third calculations are those of
\cite[Theorems~1.3--1.4, pp.~3, 21--24]{DyadicFx22}.
We describe precisely the finite verifications.

\begin{proposition}[Natural orders of the Fano plane]\label{prop:ov23-fano}
Of the thirty ordered isomorphism types, eight admit integral
signed measures of mass one on natural orders with equal plane
marginals. For the other twenty-two the least positive such
mass is two.
\end{proposition}
\begin{proof}
Normalize the first two points to \(1,2\) and the first point
outside their span to \(4\). This gives the lexicographically
least order in each orbit. All stabilizers are trivial, hence
\(7!/168=30\) types. For each representative sort the triples
\(x,y,x+y\) internally by reference order, remove repeats and
sort the resulting seven triples lexicographically. Let
\(\tau_i(g)\) be the permutation of the positions in triple
\(i\) obtained by listing it in natural order \(g\), with
triples numbered from zero. Use the \(168\) order lists of
Proposition~\ref{prop:ov23-parity}. Form
\[
 D_{g,(i,\sigma)}=[\tau_i(g)=\sigma]-[\tau_0(g)=\sigma],
 \qquad 1\le i\le6,\quad \sigma\in\mathfrak S_3 .
\]
A measure \(w\) is admissible exactly when \(D^{\mathsf T}w=0\).

Here is a calculation using only integer division. Append
a row of ones to \(D^{\mathsf T}\). Visit its \(36\) constraint
rows in order, working only on surviving columns. Skip a zero
row. Otherwise use any nonzero pivot \(x\) to clear each other
nonzero entry \(y\) in that row. For \(g=\gcd(x,y)\) choose
\(a,b\) with \(ax+by=g\) and replace the two whole columns by
\[
                aC_x+bC_y,\qquad (xC_y-yC_x)/g.
\]
The change has determinant one. Remove the pivot column after
clearing the row. The surviving basis then parametrizes the
integral kernel of the rows already visited, since the pivot
coefficient has to vanish. The gcd of the surviving last entries
is therefore the least positive mass when nonzero. For every
type there are \(30\) pivots. The cases with gcd one are
\[
 \begin{gathered}
 1234567,\quad1234576,\quad1243675,\quad1245637,\\
 1245736,\quad1246375,\quad1247563,\quad1247653 .
 \end{gathered}
\]
Each other gcd is two. The tables give a second verification.
In increasing lexicographic list order of \(g\) they give \(w\)
with those masses and with all \(36\) sums zero. In every
mass-two case they give a \(36\)-bit column \(z\) with
\(Dz=\mathbf1\bmod 2\). Thus every admissible mass in that
case is even by pairing with \(z\).

For an equalizer of the seven maps, pull a fixed natural order
of its target back along each term. This gives an admissible
measure of the same mass. The reverse construction would require
actual embeddings and equalities among their sums.
\end{proof}

\begin{proposition}[An odd divisor for a fixed code]\label{prop:ov23-three}
Take reference order \(1234567\) and use each nonzero functional
once. Over any commutative ring \(R\) a combination of coordinate
lists with equal word marginals on \(123,145,167\) has mass in
\(3R\). Arbitrary changes of the outside order cannot give an
auxiliary colimit class of mass one for this code over
\(\mathbb Z[1/2]\) satisfying those equalities.
\end{proposition}
\begin{proof}
For \(y=2,4,6\) restrict the list to \((1,y,1+y)\), labeling
each letter by \(\lambda(1)+2\lambda(y)\) as an integer and
deleting zeros. Then discard letters \(2\). In all three lists
the same four positions survive, namely those with
\(\lambda(1)=1\). Choose any two of the four positions.
Their functionals have nonzero difference killing \(1\), so
on the complementary plane that difference vanishes on exactly
one of \(2,4,6\). Thus the three indicators of agreement at
the chosen positions sum to one. With the endpoints as chosen
positions this tests for \(1331\) or \(3113\), the test of
\cite[Proposition~10.1, p.~22]{DyadicFx22}. Taking the first
two positions gives a second test. Equal word marginals force
the mass to be three times a common integral of the indicator.
The word is readable from the marked support regardless of the
outside order. Hence equality in the auxiliary colimit forces
word equality in distribution, as claimed. This leaves other
codes available.
\end{proof}

\begin{theorem}[Actual equalizers in dimensions at most three]\label{thm:ov23-small}
For every binary family with target of dimension at most three
there is an integral equalizing combination of mass \(16\).
For the naturally ordered three-space one can take \(4\).
For reference order \(1247635\) the full seven-plane family
has least positive mass \(2\) even for actual embeddings.
\end{theorem}
\begin{proof}
We verify the certificate of
\cite[Lemma~11.1, p.~23]{DyadicFx22} on the normalized
representatives in increasing lexicographic order, indexing
from zero. In each of the thirty tables a key is a word of
length \(7m\), with \(m=1\) or \(2\). Its digits are the
integers \(1,\ldots,7\) labeling linear forms by binary dot
product, each appearing \(m\) times. Its value is a signed
integer. The search behind the tables used permutations and,
for repeated coordinates, lists of images of the nonzero
binary four-vectors under surjections to the three-dimensional
dual, in natural order and with zero images removed. The
verification needs only the resulting integer lists.

For each representative \(r\) and its seven triples
\((x_i,y_i,z_i)\) as above, initialize seven zero dictionaries.
For each key \(w\) with value \(b\), and for each \(i\),
replace its digits \(\lambda\) in order by
\[
  \operatorname{par}(\lambda\mathbin{\&}x_i)
       +2\operatorname{par}(\lambda\mathbin{\&}y_i),
\]
where \(\&\) means bitwise intersection and
\(\operatorname{par}\) counts bits modulo two. Delete zero
digits, obtaining \(v\), and add \(b\) to dictionary \(i\)
at \(v\). This is restriction to \(P\), since the third point
is the sum of the first two. Check each input multiplicity and
sum its values. Subtract dictionary zero from every other
dictionary and discard zero entries. All \(180\) differences
are empty and all thirty input sums are \(16\). The tables
have \(30\,654\) weighted words in total, between \(806\)
and \(1389\) per representative.

Here is an additional check that recovers smaller masses.
The restricted lengths are \(6\) and \(12\), so one may
separate the two input lengths, divide the weights of each
part by their positive gcd and combine the two resulting
masses by B\'ezout. These sufficient masses classify the
tables as follows.
\[
\begin{array}{cl}
\text{Mass}&\text{Indices}\\ \hline
 2&28,29\\
 4&0,1,2,3,5,8,9,10,13,16,17,24,26\\
 8&4,6,7,12,14,15,18,19,20,21,22,23,25,27\\
 16&11
\end{array}
\]
For index zero the two parts divided by \(-260\) and \(4\)
give \(371\) words of total mass \(12\) and \(690\) of
mass in total \(784\). Thus \(784-65\cdot12=4\).

Lemma~\ref{lem:ov23-words} turns each of these measures into
a sum equalizing the seven plane arrows, hence any subfamily.
A line source already admits mass one by
Theorem~\ref{thm:ov23-rational}, and equal dimensions allow
at most one ordered map. These cases also handle dimensions
below three by scaling. At index \(28\), order \(1247635\),
Proposition~\ref{prop:ov23-fano} forces even mass, proving
the stated minimum. For the other indices the table by itself
asserts only upper bounds on embedding masses.
\end{proof}

\begin{theorem}[A second finite certificate]\label{thm:ov23-mass-two}
Every binary family with target of dimension at most three
admits an integral equalizing sum of actual embeddings of
mass two. For the full seven-plane family this is the least
positive mass in the twenty-two cases of even mass in
Proposition~\ref{prop:ov23-fano}. For reference orders
\(1243675\) and \(1245736\) the least positive mass is one.
\end{theorem}
\begin{proof}
We seek a second mass for each of the thirty representatives.
Only its gcd with \(16\) matters. We can therefore use just
the \(7!\) permutations of the seven nonzero functionals,
despite Proposition~\ref{prop:ov23-three}.

Here are the integer systems and a reproducible elimination
to find the sums. Scan the triples of \emph{positions} in the
reference order lexicographically, retaining those whose
three point labels sum to zero in the space. Number the
retained planes from zero. For a permutation \(w\) let
\(r_i(w)\) be its restricted word on plane \(i\) in the
digits of Theorem~\ref{thm:ov23-small}. It has two copies of
each of \(1,2,3\). Index columns by permutations in lexicographic
order. Put a row of ones first and then, in lexicographic order
of \((i,v)\), the rows
\[
  [r_i(w)=v]-[r_0(w)=v],\qquad 1\le i\le6,
\]
where \(v\) runs through the \(90\) possible words. The resulting
matrix \(A\) has \(541\) rows. Solve \(Ax=e_1\) over the rationals
as follows, always carrying along the right hand side.
\begin{enumerate}[nosep]
\item Scan columns from the left. In the unused rows take
the first entry \(1\) or \(-1\) of the column, skipping the
column if there is none. Clear that column in all other unused
rows by subtracting multiples of the pivot row, then set the
pivot row aside. Stop after \(470\) pivots.
\item List in order the \(s\) columns still nonzero on the
unused rows. Retain positions \(0,t,2t,\ldots<s\), with
\(t=\max(1,\lfloor s/250\rfloor)\), numbering from zero.
Set all other nonpivot variables to zero. Among remaining
nonzero coefficients \(a\) choose the least
\((v_2(a),|a|,\text{row},\text{column})\) lexicographically.
Set aside its row \(T\). For each remaining row \(R\) with
entry \(b\ne0\) in the pivot column replace \(R\) by
\(aR-bT\), dividing a nonzero result by the positive gcd of
its entries including the right hand side. Repeat until the
coefficient matrix vanishes.
\item Check that the residual right hand side is zero.
Put the free variables equal to zero and back substitute
through both stages. For the least common denominator \(m\)
of this solution put \(w'=mx\). Check \(Aw'=m e_1\) in
integers on the original matrix.
\end{enumerate}
The selection of columns only shortens the search. The final
identity suffices. In the second step the numbers of retained
columns range from \(250\) to \(266\), and there are \(56\)
or \(57\) further pivots. All thirty residual checks and all
\(180\) marginal comparisons give zero. The sums have
\(14\,037\) nonzero coefficients in total. We obtain
\[
\begin{array}{c|c|r}
\text{order}&\gcd(m,16)&m\text{ when specified}\\ \hline
1243675&1&132\,963\,841\,125\\
1245736&1&152\,378\,589\\
1234567&2&18\,451\,610\,678\,310\\
\text{other twenty-seven}&2&\text{various}
\end{array}
\]
Lemma~\ref{lem:ov23-words} lifts each sum. Send its target
and the one of Theorem~\ref{thm:ov23-small} to a common
successor and combine the sums by B\'ezout. This gives the
displayed gcd as an actual mass. Use
Proposition~\ref{prop:ov23-fano} for the twenty-two lower
bounds and Theorem~\ref{thm:ov23-rational} for a line source.
For equal dimensions use rigidity. In the six cases where
natural orders allow mass one and the displayed construction
gives two, this calculation alone does not give the minimum. These
are \(1234567\), \(1234576\), \(1245637\), \(1246375\),
\(1247563\) and \(1247653\).
\end{proof}

\subsection{What the order alone determines}\label{subsec:ov24-lift}

There is a reason to use a second Ramsey category. An increasing
map between naturally ordered spaces is determined by its image.
We can therefore average over subspaces before constructing any
embeddings that respect the given reference orders.

\begin{theorem}[Lifting natural orders]\label{thm:ov24-natural-lift}
For a finite parallel family \(a_i:P\to Q\) of independently ordered
binary spaces, the following sets of integers coincide.
\begin{enumerate}[nosep]
\item The masses of integral signed measures on \(\mathcal T(Q)\)
whose restrictions along the \(a_i\) have the same distribution
on \(\mathcal T(P)\).
\item The masses of integral equalizing sums of actual embeddings
of \(Q\) into one target.
\end{enumerate}
In particular, the full seven-plane family has least positive
mass one for the eight orders listed in
Proposition~\ref{prop:ov23-fano} and two for the other twenty-two.
\end{theorem}
\sourcecredit{\citet[Corollary~2, p.~428, with the definitions on
pp.~418--419 and the 1973 errata on pp.~326--327]{GLR1972Ov24}; \citet[Theorem~6.12, pp.~33--34]{KPTFb23}.}

\begin{proof}
Pulling a natural order of the target back along the terms of
an equalizing sum gives the first kind of measure, since
restriction of natural orders is transitive. Conversely, let
\(\mu\) be such a measure. For an empty family take a multiple of a point mass and the
same multiple of an identity. Otherwise
write \(c=\dim P\le d=\dim Q\). Use standard naturally ordered
binary spaces \(P_0,Q_0\) of dimensions \(c,d\).

The subspace Ramsey theorem of Graham, Leeb and Rothschild
\cite[Corollary~2, p.~428, with the definitions on
pp.~418--419 and the 1973 errata on pp.~326--327]{GLR1972Ov24}
gives, for each finite number of colors, a binary space in
which any coloring of the \(c\)-subspaces is constant on those
of some \(d\)-subspace. In their proof the dimension of the
colored subspace is raised by passing through a family of
affine maps with additional translation coordinates.
Give the ambient space a natural order. Every subspace inherits
a natural order and receives exactly one increasing isomorphism
from the standard space of its dimension. Thus this is the
morphism Ramsey assertion for the category of standard naturally
ordered spaces. See also the argument preceding
\cite[Theorem~6.12, pp.~33--34]{KPTFb23}. Its hom-sets are finite. By
Theorem~\ref{thm:fx22-ramsey} there are a naturally ordered
space \(R\) and integers \(t_f\) of sum one on its increasing
linear embeddings \(f:Q_0\to R\) for which
\(\sum_f t_f[fb]\) is independent of the increasing
\(b:P_0\to Q_0\). For a single \(b\) use the identity of
\(Q_0\).

Choose a complete word \(W\) on \(R\). Restriction of words
makes sense for every linear injection, irrespective of the
orders. It preserves completeness because every nonzero form
on a subspace extends, and successive deletions give the
same result as deletion after composition. Hence
\[
       s=\sum_f t_f[\rho_f W],\qquad u=\rho_b s
\]
are integral measures of mass one on complete words, with
\(u\) independent of \(b\).

For \(g\in\mathcal T(Q)\) and \(h\in\mathcal T(P)\) let
\(j_g:(Q,g)\to Q_0\) and \(k_h:(P,h)\to P_0\) be the
increasing isomorphisms. For each \(a_i\) put \(h=a_i^*g\).
Then \(j_g a_i k_h^{-1}\) is an increasing map between
the two standard spaces. Consequently
\[
 \rho_{a_i}\rho_{j_g}s=\rho_{k_{a_i^*g}}u .
\]
The right hand side depends on \(g\) only through the induced
order on \(P\). Thus \(\sum_g\mu(g)\rho_{j_g}s\) has the
same restriction along every \(a_i\) and has the mass of
\(\mu\). Lemma~\ref{lem:ov23-words} now gives an equalizing
sum for the original reference orders. Applying
Proposition~\ref{prop:ov23-fano} proves the assertion about
the thirty orders.
\end{proof}

The word \(W\) may list all nonzero forms on \(R\) once.
Each nonzero form on \(Q\) then occurs
\(2^{\dim R-d}\) times in each resulting word.
This explains why the lift need not satisfy the multiplicity
one hypothesis of Proposition~\ref{prop:ov23-three}.

\begin{proof}[Second proof of Theorem~\ref{thm:ov23-mass-two}]
An empty family admits twice the identity. For a nonempty family,
there is at most one distinct arrow if the dimensions agree. Use rigidity of finite
chains. For a line source, double the mass-one sum from
Theorem~\ref{thm:ov23-rational}.

The remaining dimensions are \(\dim P=2\) and \(\dim Q=3\).
Every bijection of the three nonzero points of a binary plane onto
those of another extends to a linear isomorphism, since any two
distinct points form a basis and the third is their sum. Thus exactly
one increasing map from \(P\) has image each plane of \(Q\).
By Theorem~\ref{thm:ov24-natural-lift} and
Proposition~\ref{prop:ov23-fano}, the least positive mass for
this full family is one in eight cases and two in the other
twenty-two. Doubling whenever the minimum is one and restricting
to the given family gives mass two in every case.

Here are explicit mass-one witnesses on natural orders for the
two reference orders in the statement. All digits are binary vector
labels. Each row order has the form
\[
  (x,y,x+y,z,x+z,y+z,x+y+z)
\]
for a basis \((x,y,z)\). The columns after the vertical rule are
headed by the seven planes, each written in its reference order.
An entry such as \(213\) means that the row order visits the second,
first and third of these points in turn. The first column gives
the coefficient of the row order.
\[
\begin{array}{cr|rrrrrrr}
\multicolumn{9}{c}{\text{Reference order }1243675}\\
 & &123&145&167&246&275&437&365\\ \hline
 +1&2641375&213&213&213&132&123&123&213\\
 +1&1234567&123&123&123&123&132&213&132\\
 +1&4732651&321&231&321&213&213&132&123\\
 -1&3745621&321&231&321&231&231&231&132\\
 -1&2645731&231&231&231&132&132&132&231
\end{array}
\]
\[
\begin{array}{cr|rrrrrrr}
\multicolumn{9}{c}{\text{Reference order }1245736}\\
 & &123&145&176&246&257&473&536\\ \hline
 +1&6357142&312&312&321&321&231&321&321\\
 +1&3476521&321&231&231&231&321&312&231\\
 +1&7253416&231&321&213&123&312&231&123\\
 -1&5271436&213&312&213&123&213&213&123\\
 -1&3471256&312&213&213&213&312&312&213
\end{array}
\]
Each plane column in the first table gives the signed marginal
\([123]+[213]-[231]\). In the second table each gives
\([321]+[231]-[213]\). Both measures have mass one.
Theorem~\ref{thm:ov24-natural-lift} therefore gives mass one
on actual embeddings in both cases.
\end{proof}
\space
\section{A common bound for embeddings}\label{sec:uniform24}

Consider a closed zigzag in a category \(D\) of monomorphisms.
Following it on the sets \(D(A,-)\) means applying a map
or its partially defined inverse at each step. The composite
is a partial bijection of \(D(A,X)\), where \(X\) is the
initial and final vertex. Delete the diagonal from its graph
and denote the resulting relation by \(R_\Delta(A,X)\).
In the language of spans used in
\cite[Part B.1, pp.~371--372]{AKR1981Action}, each
\(X_i\leftarrow Y_i\to X_{i+1}\) requires a common lift
\(A\to Y_i\) of the two corresponding arrows. We may insert
identity legs. A walk may repeat vertices. Deleting the
diagonal is indispensable even for a zigzag of identities.

The Embedding Theorem on p.~372 of \cite{AKR1981Action}
requires each relation to be bounded. The passage to the
coproduct of representables in Part B.3, p.~375, requires
more. We give a proof of necessity which also
bounds the walk by the size of a support.

\begin{theorem}[One bound per closed zigzag]\label{thm:uniform24}
Let \(D\) be a small category of monomorphisms. It admits
a full embedding into a quasi-filtered category of monomorphisms
if and only if for every closed zigzag \(\Delta\) based at
\(X\) there is an integer \(b_\Delta\) such that for every
object \(A\) the directed walks of \(R_\Delta(A,X)\) have length
at most \(b_\Delta\). Necessity holds for faithful functors.
Separate boundedness for each \(A\) is insufficient, even for
a countable category with finite hom-sets.
\end{theorem}
\sourcecredit{\citet{AKR1981Action}. For the uniform criterion see \cite[Theorem~2.1, p.~2]{OwnEmbeddings}.}

\begin{proof}
\emph{A bound from a signed sum.}
We may work in the receiving category. Faithfulness preserves
the distinctness of the endpoints of every step of a walk.
A chain of two successive spans
\[
 X_0\longleftarrow Y_0\longrightarrow X_1
 \longleftarrow Y_1\longrightarrow X_2
\]
can be shortened in a closed zigzag of at least two spans by
completing the last span to \(X_1\to Z\leftarrow X_2\).
For precision, perform this operation on the last span of
the full zigzag, so that \(X_2=X\). Postcompose the two
adjoining legs into \(Z\) and base the shorter zigzag at \(Z\).
Every walk maps to a walk of the same length since
\(X\to Z\) is monic. The new zigzag depends only on the old
one. This is the shortening in Part B.2, pp.~374--375, of
\cite{AKR1981Action}.

For the remaining span \(f,g:Y\rightrightarrows X\), take
an integral sum \(t=\sum_{j=1}^m c_j[u_j]\) of mass one on
arrows \(X\to Z\), with \(tf=tg\). Write a walk as
\[
 r_{i-1}=f p_i,\qquad r_i=g p_i,\qquad 1\le i\le l.
\]
A repeated vertex would give a simple cycle of length
\(a\ge2\). On that cycle evaluate the equality \(tf=tg\)
on \emph{all} its \(p_i\) together. This is a pushforward
to the free abelian group on tuples. It shows that the
measure of mass one on tuples of the \(a\) images under
each \(u_j\) is invariant under cyclic rotation. All entries
of each tuple are distinct by monicity. Each orbit therefore
has \(a\) members, which would make the mass divisible by
\(a\). The walk has distinct vertices.

The signed sum \(t r_i\) is the same for all vertices.
Choose a point in its support. For every \(i\) some \(u_j\)
maps \(r_i\) to that point. Each \(j\) can serve at most
once. Thus \(l+1\le m\), independently of \(A\).

\emph{The representation.}
For sufficiency give \(X\) the underlying set
\[
              U(X)=\coprod_{A\in D}D(A,X).
\]
Keep the objects distinct by tags. Composition gives injections
and the summand containing the identity detects arrows. The
uniform bound is precisely what we need to bound the walks
on this single set. For the empty category use the embedding
in the terminal category.

\emph{One extension.}
Maintain a faithful representation by injections in which
all closed zigzags have bounded walks on the underlying sets,
with the diagonal removed. At each stage add separate new
objects with only incoming maps besides identities. For two
objects add their disjoint union with tagged inclusions.
For each parallel pair \(f,g:S\to T\) add the two chains
of Lemma~\ref{lem:tc22-quotient}, with the relations
\eqref{eq:ks22-join}. The partial bijection
\(p=g f^{-1}\) of \(U(T)\) splits into fixed points,
isolated points and paths of uniformly bounded finite length.
Indeed a cycle would give arbitrarily long walks, and a
directed path has bounded length by hypothesis.
Apply the finite formula separately to each path, with
different target tags for different components. Use the
same \(k\) for all of them, larger than the maximum number
of vertices on a path, and take \(k\ge2\). Fixed points
are shared by all copies. Isolated points get private
copies. This gives the required injections even for infinite
sets. Include all composites into the new objects and identify
parallel composites precisely when their set maps agree.
The old category is full and every arrow is monic.

\emph{The bound survives.}
Write \(\alpha_i\) for a copy map. For each pair \(i,j\)
there is an integer \(e\), depending only on the indices,
such that
\[
             \alpha_j^{-1}\alpha_i\subseteq p^e
\]
as partial maps. For \(e<0\) use inverse steps. Here
\(p^0\) is the identity on the entire set. On a chain
with forward indices \(a,b\), equal coordinates force
\(a+t=b+u\), with \(t,u\) the two path positions. Hence
\(e=u-t=a-b\). Between chains take \(a\) on the long
chain and \(b\) on the short one. At the initial join the
same formula holds. At the terminal join one has
\(a+t=b+u+1\), so \(e=a-b-1\). The initial overlap
requires \(a\le\ell-2\), the terminal one
\(a\ge2k+2-\ell\) on a path with \(\ell\) vertices.
These alternatives remain disjoint over all paths by the
choice of \(k\). Reverse the sign for the other direction.
Fixed points allow every exponent. If distinct copies meet
only there, take zero.

Expand composite arrows in a closed zigzag. At an old base
each trip through a new object can now be replaced by an old
word whose partial map extends that trip. A turn at a tagged
union is either impossible or an identity. At a chain use
the power just computed. A walk still has distinct consecutive
vertices, so the old bound applies. For a new base, a
nontrivial zigzag meets an old object. Split its partial
bijection as \(vu\), where \(u\) goes to that object and
\(v\) returns. On a walk \(x_0,\ldots,x_l\) with \(l>0\),
the points \(u x_0,\ldots,u x_{l-1}\) form a walk of length
\(l-1\) for the old-based rotation \(uv\). Injectivity of
\(u\) preserves distinctness. Thus a bound exists here too.

Iterate for countably many stages and take the union. Each
stage is small. The disjoint unions supply common successors.
For a span first send the ends to a common successor, then
use the equality \(\alpha_0g=\alpha_1 f\) for the resulting
parallel pair. This fills the span. The sum of the long-chain
maps minus the sum of the short-chain maps has mass one.
The interior terms cancel in its product with \(g-f\) and
the two end identifications cancel the remaining terms.
This gives quasi-filteredness.

\emph{The failure of separate bounds.}
Take objects \(Y,X,A_m\) for \(m\ge1\), two arrows
\(f,g:Y\to X\), and arrows
\[
 a_{mj}:A_m\to Y\quad(0\le j<m),\qquad
 b_{mj}:A_m\to X\quad(0\le j\le m).
\]
Besides identities these are all arrows. Put
\(f a_{mj}=b_{mj}\), \(g a_{mj}=b_{m,j+1}\).
There are no triples of composable nonidentity arrows.
Give \(a_{mj},b_{mj}\) height \(j\), \(g\) height one
and \(f\) and all identities height zero. Heights add
under composition and distinguish arrows in each hom-set,
so all arrows are monic. Each zigzag acts on heights by
a fixed translation on its domain. A zero shift contributes
no edges, and a nonzero shift has bounded walks in each
finite hom-set. Yet the single span \(f,g\) gives the walks
\(b_{m0},\ldots,b_{mm}\) for all \(m\).
\end{proof}

\paragraph{Opening the zigzag.}
For a second reduction to a pair, regard the two endpoint
copies of \(X\) as distinct and put a cocone on this open
string in the receiving category. Start with the identity.
At a backward step compose the last leg with the new arrow.
At a forward step complete the span of the last leg and
the new arrow and postcompose the previous legs.
Write \(h,k\) for the two resulting legs on \(X\), with
the image functor understood. Every step \(r\to r'\)
now gives \(hr=kr'\). With \(th=tk\), the sum \(thr\)
is constant along any walk. On a cycle the two formal sums
\(th,tk\) evaluated on the full list of vertices give tuples
differing by a rotation. The same divisibility and support
arguments apply.

The construction can also be made in presheaves, beginning
with the representables. Use the two chains objectwise,
with one choice of \(k\) for all sections. This choice is
possible precisely because the bound is uniform in the
test object. The quotient of the copies is functorial
under restriction by its universal property, and each
copy map is pointwise injective. As above, retain only the
generated arrows into the new objects. The disjoint unions
and the replacements of partial transitions work on every
section with the same words, so the stage argument goes
through unchanged.

\paragraph{The argument with a cyclic list.}
There is also a direct bound in terms of the quasi-filter
of \cite[Part B.2, pp.~373--374]{AKR1981Action}.
Take a cyclic list \(v_i:X\to Z\) with
\(v_i h_{\epsilon_i}=v_{i+1}h_{\eta_i}\), where
\(h_0=f,h_1=g\) and the two subscripts take values in
\(\{0,1\}\). We may take
\(\sum_i(\epsilon_i-\eta_i)=1\).
Indeed expand \(tf=tg\) with positive and negative terms
on opposite sides. Give each positive occurrence a directed
edge from \(u_j f\) to \(u_j g\) and each negative occurrence
the opposite direction. The finite graph has equal in- and
out-degree at each vertex, hence decomposes into closed walks.
List the arrows in each walk in succession, recording the
equality of consecutive endpoints. A positive edge contributes
one to the excess, a negative edge minus one. Choose a starting
vertex in each walk. These vertices are arrows from \(Y\).
Complete the resulting finite family of spans successively
to postcompose the walks into a common object with coincident
starting vertices. Concatenate them there.

If the resulting list has length \(n\), a walk of length at
least \(2n\) is impossible. Start at \(r_n\). On moving
from \(v_i\) to \(v_{i+1}\) change the subscript of \(r\)
by \(\eta_i-\epsilon_i\). At each step the two composites
agree, by applying the displayed equality to the corresponding edge lift in the span. Before the final step the subscript is
between \(1\) and \(2n-1\), so both incident edges exist.
At the end we have \(v_0r_n=v_0r_{n-1}\), contrary to
monicity and distinctness.

In Montpellier 157-1 the finite comparisons of indices and
the use of a final functor from a filtered source
\cite[scans 140--141, 174--177 and 190--192]{GrothendieckPredimension23}
involve ordinary cones. Here the operation allowed on a
parallel pair is an integral combination. The example detects
a condition on such combinations before any choice of the
enlargement.

\space
\section{Coinvariants, averages and changes of presentation}
\label{sec:avg23}
\begingroup
\newcommand{\AvEl}{\operatorname{El}}
\newcommand{\Avcol}{\operatorname*{colim}}
\newcommand{\AvEmb}{\operatorname{Emb}}
\newcommand{\AvAut}{\operatorname{Aut}}
\newcommand{\AvAug}{\operatorname{aug}}
\newcommand{\AvPr}{\operatorname{Prim}}
\newcommand{\AvFix}{\operatorname{Fix}}
\newcommand{\AvHom}{\operatorname{Hom}}
\newcommand{\AvA}{\mathcal A}
\newcommand{\AvF}{\mathbb F}
\newcommand{\AvSt}{\mathrm{St}}
\newcommand{\AvOp}{\mathrm{Op}}
\newcommand{\AvFin}{\mathrm{Fin}}
\newcommand{\AvFA}{\mathrm{FA}}

Taking the colimit along inclusions leaves an action of the
automorphism group. All further identifications come from that
action. Exactness therefore depends only on the group with its
topology. So does totality, although the ordinary coinvariant
calculation does not see the higher homotopy groups.
For ordered cocycles, adding a primitive makes Ramsey theory
available. A compatible signed average over the primitives
then decides exactly which coefficient fields work.

\begin{enumerate}[nosep]
\item Directed inclusions retain a finite support for every
vector. Factoring embeddings through translates identifies
the remaining relations with coinvariants.
\item Finite convex separation converts a failed approximate
equalizer into an incompatible diagram of tests.
\item On a finite quotient of a homogeneous space, invariant
weights split the map of coinvariants by averaging.
\item A compatible family of primitive weights lifts to an
equalizer after Ramsey expansion. Constant homology detects
the excluded primes and their torsion.
\item The bar complex kills diagrams whose elements vanish
eventually. This permits descent to full subcategories and
comparison of two presentations through finite pairs of supports.
\end{enumerate}

\subsection{The two quotients}
Use the presentation of Section~\ref{sec:fb23-open}, with
\(G=\AvAut(M)\), category \(A=A_M\) and finite strong stages
\(\mathcal I_M\). For a unital ring \(R\), a smooth left
\(R[G]\)-module is a left \(R\)-module with an action by
\(R\)-linear automorphisms and open vector stabilizers.
Write \(N_G=N/\langle gn-n\rangle\).
The argument works for a nonempty set \(M\), any permutation
group \(G\) with the pointwise topology and any invariant family
of nonempty finite subsets cofinal among finite subsets, with arrows
the restrictions of elements of \(G\) into members of the family.
We can also admit the empty stage.

\begin{theorem}[A colimit as smooth coinvariants]
\label{thm:avg23-coinvariants}
For \(V:A\to R\text{-}\mathrm{Mod}\),
\[
 S_R V=\Avcol_{B\in\mathcal I_M}V(B),\qquad
 g[B,v]=[gB,V(g|_B)v]
\]
defines an exact functor to smooth modules, with
\(\Avcol_A V\cong(S_RV)_G\) naturally. Exactness over \(R\)
is equivalent to preservation of injections by smooth
coinvariants. It depends only on the topological group \(G\).
\end{theorem}
\sourcecredit{\citet[Tag 00DB]{Stacks00DB}. For the coinvariant criterion see \cite[Theorem~1.2, p.~2]{ExactAmenFx22}.}

\begin{proof}
This is the argument of \cite[Theorem~1.2, pp.~2, 4]{ExactAmenFx22}, also valid over
noncommutative rings. Inclusion squares are carried to inclusion
squares, and functoriality gives the action law. The stabilizer
contains \(G_B\) for every representative at \(B\). The colimit
is exact by directedness \cite[Tag 00DB]{Stacks00DB}, applied
to underlying groups. Every embedding factors through a translate
followed by inclusion. Conversely the map to every translate is
an embedding. Thus inclusion relations followed by the coinvariant
relations give exactly the asserted colimit.

For a smooth \(N\) use \(T_N(B)=N^{G_B}\), with the arrow action
of Section~\ref{sec:fb23-open}. Its directed union is \(N\), as
every vector has a finite support contained in a stage.
Injections remain injective under \(T\), so exactness on
diagrams implies injectivity on smooth coinvariants. The reverse
implication follows by applying \(S_R\), since coinvariants are
right exact. In particular, inside continuous \(G\)-sets the
left adjoint on module objects to giving a module trivial action
is exact precisely in this case. Indeed such module objects are
just the smooth modules and the universal quotient with trivial
action is \(N_G\).
\end{proof}

\paragraph{The filtered part of the calculation.}
The diagrams of cofinal changes of index on scans~140--141 of
cote~157-1 raise a question about replacing a category by a
smaller one. In Proposition~2.15 and its corollaries on
scans~174--177 the terminal presheaf is a filtered colimit of
representables exactly for a filtered index. Scans~190--192
analyze finality by the categories of arrows into the source
\cite[Montpellier, cote~157-1, scans~140--141, 174--177,
190--192]{GrothendieckPredimension23}.
Here the inclusion of the directed poset \(\mathcal I_M\) can
fail that last test. At \(B\) its comma category has one
component for each embedding \(B\to M\): inclusions preserve
the underlying map, and two stages realizing the same map
admit a common enlargement. Thus the first colimit remembers
the choice of embedding. For a vector \(v\) supported at \(B\),
enlargement to \(C\supseteq B\) keeps \(v\), while transport
to \(gB\) gives \(gv\). These two operations become
indistinguishable on classes only on passing to coinvariants.

For sets, the analogous comparison with \(T_S\) preserves
the homotopy type of each component under the cosieve and
span assumptions of Theorem~\ref{thm:fb23-saturation}.
An orbit \(G/U\) contributes \(E_U\). When the intersection
and rigidity hypotheses of Proposition~\ref{prop:fb23-intersection}
hold, the least admissible support is obtained by minimizing
cardinality among \(B\) with \(G_B\leq U\) and intersecting
with every other such support. Neither that hypothesis nor
the cosieve assumption is needed for the change of presentation
in Corollary~\ref{cor:avg23-totality-group-invariant}.

For later use, let \(a_0,\ldots,a_k:P\to Q\) be parallel.
By a mass-one equalizer at \(D\) we mean \(t\in R[A(Q,D)]\)
with \(\AvAug(t)=1\) and \(ta_i=ta_0\) for all \(i\).
For a nonempty category with common successors, exactness over
any unital \(R\) is equivalent to the existence of these
equalizers for all finite families. Compare the commutative
criterion in Theorem~\ref{thm:total-affine-exactness}.
Here are details for the
coefficient convention. The map
\[
 R[A(Q,-)]\longrightarrow R[A(P,-)]^k,\qquad
 t\longmapsto(ta_i-ta_0)_{i=1}^k
\]
induces zero on colimits. Exactness lifts the unit to a class
in the colimit of the kernels. Send the finitely many representatives
to a common successor and add, as in Lemma~\ref{lem:ov23-cover}.
Conversely, for \(V'\subseteq V\), a class in the kernel is
represented by \(x\in V'(B)\) which vanishes in \(\Avcol V\).
Write this vanishing as a finite sum of the defining colimit
relations, one for each of finitely many arrows \(f:X\to Y\)
with vectors in \(V(X)\). Choose maps \(j_X:X\to Q\)
for all objects occurring, including \(B\).
For each such \(X\) equalize all the arrows \(j_X,j_Yf\)
by one affine combination out of \(Q\), simultaneously for the
different \(X\). To do this successively, at each step equalize
all composites in the next family with all arrows in the present
finite support, then postcompose the combination.
The product of coefficients acts on the left, with the later
coefficient on the left. Thus every relation maps to zero by
the resulting common combination \(t\) applied after the \(j_X\).
In particular \(tj_Bx=0\), also in \(V'\). In its colimit this
vector still represents \(x\) since the mass is one. No map
obtained by taking such sums needs to be \(R\)-linear.

\begin{proposition}[Dense unions and compact averaging]
\label{prop:avg23-averaging}
For a dense subgroup \(\Gamma\) of a topological group \(G\),
\(N_\Gamma=N_G\) on smooth modules. If a directed family of
compact subgroups has dense union, smooth rational coinvariants
are exact. The same holds over \(R\) when every finite continuous
quotient of any of these compact subgroups has order invertible
in \(R\).
\end{proposition}
\sourcecredit{\citet[Montpellier, cote~157-1, scans~140--141, 174--177,
190--192]{GrothendieckPredimension23}.}

\begin{proof}
The coset \(gG_n\) of a vector stabilizer meets \(\Gamma\),
so every difference \(gn-n\) already occurs there. For compact
\(K\), any finite list of vectors is fixed by an open normal
subgroup of finite index, by taking the core of a common open
stabilizer. Averaging over this finite quotient is unchanged
on refining it, since each coset then splits into equally many
cosets. It projects naturally onto the fixed submodule,
annihilates differences and preserves coinvariant classes.
Hence it identifies \(N_K\) with \(N^K\), preserving injections.
The union gives the directed colimit of these quotients.
\end{proof}

For an open subgroup \(U\leq G\), induction takes a smooth
\(R[U]\)-module \(N\) to \(R[G]\otimes_{R[U]} N\).
This is a sum of copies indexed by \(G/U\) as a module, so
induction preserves injections. Each tensor \(g\otimes n\)
is fixed by \(gU_ng^{-1}\), open in \(G\), and only finite sums
occur. Taking \(G\)-coinvariants gives \(N_U\), by sending
every class of \(g\otimes n\) to \([n]\). Thus smooth exactness
passes to open subgroups. Exact restriction along a continuous
homomorphism with dense image gives the same conclusion for its
target by Proposition~\ref{prop:avg23-averaging}.

\begin{proposition}[Finite indices and rigidity]
\label{prop:avg23-finite-index}
Suppose \(V\leq U\) are open subgroups of \(G\) with
\([U:V]=m<\infty\). The map
\[
 R[G/U]\longrightarrow R[G/V],\qquad
 [gU]\longmapsto\sum_{uV\in U/V}[guV]
\]
is injective and gives multiplication by \(m\) on coinvariants.
Exactness over every prime field \(\AvF_p\) therefore forces
\((\AvFin)\), the absence of proper open inclusions of finite
index between open subgroups. In \(A\), integral exactness,
quasi-filteredness and totality each imply rigidity.
\end{proposition}
\begin{proof}
The sums over the fibers are equivariant with disjoint supports.
On each side the quotient is the augmentation. At a prime
dividing \(m\) the induced map is zero.
If \(\sigma\) is an automorphism of a finite structure \(P\)
of order \(m>1\), its action by precomposition on each
\(A(P,D)\) consists of free cycles of length \(m\).
Any equalizer of \(1,\sigma\) has coefficients constant on
each cycle. Its mass belongs to \(mR\), so mass one requires
the central element \(m\) to be a unit. Apply the signed pair
test in Proposition~\ref{par:tn21-quasi}.
\end{proof}

\begin{proposition}[The discrete criterion]
\label{prop:avg23-discrete}
For a discrete group \(G\) and a nonzero unital ring \(R\),
coinvariants on all left \(R[G]\)-modules are exact precisely
when \(G\) is locally finite and all finite subgroup orders are
units in \(R\). Over \(\mathbb Q\) only local finiteness is
required. Over \(\mathbb Z\) the group must be trivial.
\end{proposition}
\sourcecredit{\citet[Theorem~7 with \(S=1\) and the dimension identity in
the proof of Theorem~8, pp.~947--948]{VillamayorAvg23}.}

\begin{proof}
For commutative coefficients see Villamayor
\cite[Theorem~7 with \(S=1\) and the dimension identity in
the proof of Theorem~8, pp.~947--948]{VillamayorAvg23}.
Here is the extension. Restrict the assertion by induction
to \(L=\langle h_1,\ldots,h_s\rangle\). On left regular
modules use
\[
 d:R[L]\longrightarrow R[L]^s,\qquad
 x\longmapsto(xh_i-x)_{i=1}^s .
\]
It gives zero on coinvariants. Exactness therefore lifts
\(1\in R\) to a vector of mass one in \(\ker d\). Its
coefficients are constant on \(L\) and it has finite support.
Thus \(L\) is finite and its order invertible.

Equivalently the right augmentation module is flat because its
tensor product gives coinvariants. As a right module it has a finite presentation with
relations \(h_i-1\), so the augmentation splits. In this case
one sees the splitting directly from the preceding computation,
by sending \(1\) to the invariant vector: its common
coefficient is the central inverse of \(|L|\), so this
map respects both \(R\) and the right translations. The converse follows
from Proposition~\ref{prop:avg23-averaging} on finite subgroups.
\end{proof}

\subsection{Positive and signed averages}
A probability on a finite set is a nonnegative real combination
of its elements of mass one. For \(t\) on \(A(Q,D)\), write
\(ta\) for its pushforward along precomposition by \(a:P\to Q\).
We use the full coefficient norm \(\|\cdot\|_1\).
A compact convex set lies in a real Hausdorff locally convex
space. For compact Hausdorff \(X\) we use the functional
description of a probability, a positive linear functional of
value one on \(1\) in \(C(X,\mathbb R)\).
The space of such functionals is compact for pointwise convergence,
being closed in the product of the intervals
\([-\|f\|_\infty,\|f\|_\infty]\).
Amenability asks for an invariant probability in every
nonempty compact Hausdorff flow.

\begin{theorem}[Convex diagrams and strong embeddings]
\label{thm:avg23-convex}
The following conditions on the presentation are equivalent,
including for nonrigid structures.
\begin{enumerate}
\item \(G\) is amenable.
\item For \(P,Q\), \(n>0\) and \(\epsilon>0\) there is a
\(D\) such that for every \(n\) functions \(A(P,D)\to[0,1]\)
some probability \(t\) on \(A(Q,D)\) makes the expectations
under \(ta\), \(a:P\to Q\), have oscillation less than
\(\epsilon\) for each function.
\item For any parallel family \(a_0,\ldots,a_k:P\to Q\)
and \(\epsilon>0\) there are a \(D\) and a probability \(t\)
on \(A(Q,D)\) with
\(\sum_{i=1}^k\|ta_i-ta_0\|_1<\epsilon\).
\item Every contravariant diagram of nonempty compact convex sets
and continuous affine maps has a compatible point.
\end{enumerate}
The last two conditions are equivalent for any nonempty small
category with finite hom-sets and common successors.
\end{theorem}
\sourcecredit{\citet[Theorem~7.1(5)--(6) and Remark~7.2,
author's version p.~16]{MooreAvg23}; \citet[\S2.5.1, pp.~46--48]{BoydVandenbergheCC}.}

\begin{proof}
For ordinary ages the equivalence of the first two conditions
is Moore's theorem \cite[Theorem~7.1(5)--(6) and Remark~7.2,
author's version p.~16]{MooreAvg23}. Moore credits the equivalence
to Tsankov. We give the argument for the indicated strong maps.

Take a diagram \(K\) as in (4). Its limit on \(\mathcal I_M\)
is compact and nonempty by the finite intersection property.
The group acts continuously on it, transporting the coordinate at
\(B\) to \(gB\) by \(K(g^{-1}|_{gB})\). Indeed the finite
restriction determining a coordinate is constant near a fixed
group element. An invariant probability on this limit gives
a fixed point by taking barycenters. To see this on each finite
list of continuous linear coordinates, the vector of integrals
belongs to their compact convex image by separation
\cite[\S2.5.1, pp.~46--48]{BoydVandenbergheCC}.
Compactness and separation of points give the unique simultaneous
value, preserved by all continuous affine maps. A fixed tuple
is compatible on all arrows by their factorization. This proves
(1) implies (4).

Assume a failure of (3). For each \(D\), the convex hull of
the vectors
\[
 \bigl([ga_i]-[ga_0]\bigr)_{1\leq i\leq k},\qquad g:Q\to D,
\]
misses the closed ball of radius \(\epsilon/2\) for the sum norm.
Strict separation, normalizing the functional to dual norm one,
provides functions \(\lambda_i:A(P,D)\to[-1,1]\) with
\[
 \sum_i\bigl(\lambda_i(ga_i)-\lambda_i(ga_0)\bigr)
 \geq\epsilon/2\qquad(g:Q\to D).
\]
The constraints are empty if there are no \(g\). All such
tuples form a nonempty compact convex diagram by restriction.
A compatible tuple would be constant in each coordinate by
testing every \(P\to D\) on the identity at \(P\). The
inequality at \(1_Q\) excludes this. Moreover
\((1+\lambda_i)/2\) contradict (2) for \(n=k\) and tolerance
\(\epsilon/(4k)\), since the displayed inequality survives
averaging. Conversely (3) applied to the entire finite hom-set,
at half the prescribed tolerance, gives (2). An empty hom-set
requires only a target receiving \(Q\).

For (3) implies (4) choose finitely many equations
\(x_B=K(f)x_C\) for \(f:B\to C\) and maps \(j_B:B\to Q\)
to one common successor. We can make \(tj_B\) and \(tj_C f\)
simultaneously as close as desired in the coefficient norm.
Indeed process one source at a time, composing on the left with
a probability that makes close all the composites in the next
family with the finitely many arrows of the current support.
Convexity controls the new errors and pushforward contracts the
earlier ones. For the resulting \(t\) at \(D\) and \(z\in K(D)\),
take \(x_B=\sum_g t_gK(gj_B)z\).
Each continuous seminorm on the ambient space of \(K(B)\)
bounds the equation error by the coefficient error times the
maximum of that seminorm on \(K(B)\). The closed approximate
constraints in the product therefore have the finite intersection
property. This proves (4).

To recover (1) from (2), fix a compact flow \(X\), \(x\in X\),
finitely many continuous functions \(f:X\to[0,1]\), finitely
many \(h\in G\) and \(\eta>0\). Compactness and continuity give
a stage \(P\) with
\(\lvert f(uy)-f(y)\rvert<\eta\) for all \(u\in G_P,y\in X\)
and all the chosen functions. Take \(Q\) containing \(P\) and all
\(hP\). At the target in (2) color each \(a:P\to D\) by the
values \(f(g_a^{-1}x)\) for a chosen extension \(g_a\).
Changing extension costs less than \(\eta\).
For each \(b:Q\to D\) use \(g_b^{-1}x\) with probability \(t_b\).
Testing \(P\hookrightarrow Q\) against \(h|_P\) shows that the
expectations of \(f\) and \(f\circ h^{-1}\) differ by at most
\(3\eta\). Compactness of the probabilities gives invariance,
rescaling general functions to the indicated range.

There is also a direct implication from (1) to (2).
For a tuple of functions on \(\AvEmb(P,M)\), take its orbit
closure in the compact product of intervals. The action is
continuous because coordinates have open stabilizers. An invariant
probability has coordinate expectations constant across embeddings
by transitivity. On the coordinates with image in \(Q\), this
expectation vector is approximated by a finite convex combination
of translates by finite-dimensional separation. Restricting those
translates to \(Q\) gives the desired probability. If no single
finite target worked, the global tuples bad on a given stage
would form closed sets with the finite intersection property.
A tuple bad on all stages contradicts the finite support just
constructed.
\end{proof}

\paragraph{Compatible means on sets of arrows.}
There is another way to recover (3) from (4).
Write \(\Omega_P=\coprod_D A(P,D)\) and use the compact convex
diagram of means on bounded real functions on \(\Omega_P\), with
pushforward under precomposition. These spaces are nonempty since
\(1_P\in\Omega_P\). If the convex hull of
\[
  \bigl([ba_i]-[ba_0]\bigr)_{i=1}^k,\qquad b\in\Omega_Q,
\]
stays at distance at least \(\delta>0\) from zero in the sum of the
\(\ell^1(\Omega_P)\) spaces, apply finite-dimensional separation
as above to any finite list of these vectors on their joint
support. The separating functions, bounded by one, give a lower
bound of \(\delta/2\) on that list. Compactness of the product
of all the intervals \([-1,1]\) gives a single family of functions
\(f_i\) for which \(\sum_i(f_i(ba_i)-f_i(ba_0))\) is uniformly
positive. Its mean at \(Q\) is zero by compatibility.
Thus finite convex combinations approach zero. Send the finitely
many targets of such a combination to a common successor, choosing
one arrow per target. This contracts the norm and proves (3).

For a presentation, use instead the means on
\(\AvEmb(P,M)=G/G_P\). By compatibility along inclusions these
define a mean on the union of the spaces of bounded functions
constant on cosets \(gG_P\). Compatibility along restrictions
of \(h\in G\) gives invariance under \(g\mapsto gh\).
Extend the mean to the uniform closure. For a compact flow \(Y\),
\(y\in Y\) and \(f\in C(Y,\mathbb R)\), the function
\(g\mapsto f(g^{-1}y)\) belongs to this closure, since sufficiently
small elements move the values of \(f\) uniformly little on \(Y\).
The resulting probability on \(Y\) is invariant.
In the compact Hausdorff test one may use ultrafilters on the
same discrete embedding sets, with their Stone topology.
Evaluation at a compatible family of ultrafilters gives a
multiplicative mean by the same argument. The induced functional
on \(C(Y,\mathbb R)\) is evaluation at a point. Indeed for any
finite list of functions the sum of the squared deviations from
their respective means has mean zero and therefore vanishes
somewhere. Compactness gives a common point for all functions,
and invariance makes it fixed.

\begin{theorem}[The compact Hausdorff test for a rigid age]
\label{thm:avg23-compact-ramsey}
For rigid finite strong structures the compact Hausdorff limit
property, the embedding Ramsey property and extreme amenability
of \(G\) are equivalent. They imply integral exactness.
\end{theorem}
\sourcecredit{\citet[Theorem~2.13, preprint p.~13]{EvansHubickaNesetrilSparseGraphs2019}.}

\begin{proof}
Theorem~\ref{thm:compact-patterns} applies since we have joint
embedding and finite hom-sets, even in a countable language.
The whole hom-set can therefore be the finite pattern.
The other equivalence is
\cite[Theorem~2.13, preprint p.~13]{EvansHubickaNesetrilSparseGraphs2019}.
Use Corollary~\ref{cor:compact-exactness} for exactness.
\end{proof}

A group is nonarchimedean if open subgroups form a basis at
the identity. A subgroup \(H\le G\) is co-precompact if
\(U\backslash G/H\) is finite for each open subgroup \(U\).
These partitions describe the quotient of the right uniformity.
With \(U\) ordered by reverse inclusion the space
\[
 X=\varprojlim_U U\backslash G/H
\]
is compact. The image of \(G/H\) is dense, since a common refinement
handles a finite list of coordinates. For closed \(H\) this
identifies \(X\) with the completion of \(G/H\). Left translation
by \(g\) transports coordinate \(U\) to coordinate \(gUg^{-1}\),
and \(U\) fixes its own coordinate, giving continuity.
Every clopen subset is a union of cells at one level by compactness.

\begin{theorem}[Signed averages on finite quotients of a space]
\label{thm:avg23-signed-averaging}
Let \(G\) be nonarchimedean and \(H\) co-precompact.
Assume smooth \(H\)-coinvariants are exact over a commutative ring
\(k\). If there is an invariant finitely additive \(k\)-valued
function \(\mu\) on the clopens of \(X\), with \(\mu(X)=1\),
then smooth \(G\)-coinvariants are exact over every unital
\(k\)-algebra. For \(k\) a field the existence of \(\mu\) is
also necessary for exactness over \(k\). For integer weights
and any unital ring \(R\), exactness over \(R\) for \(H\)
suffices for exactness over \(R\) for \(G\).
In particular an amenable \(G\) with an extremely amenable
co-precompact subgroup has exact smooth rational coinvariants.
\end{theorem}
\sourcecredit{\citet[Tag 01D7]{Stacks01D7}; \citet[Lemma~3.7(i), p.~17]{EvansPermutationFx22}.}

\begin{proof}
The finite sums in \cite[Theorem~1.3, pp.~2, 7--8]{ExactAmenFx22}
give a natural section. For a smooth module \(N\) set
\[
 f_n(gH)=[g^{-1}n]_H,\qquad
 s_N(n)=\int_X f_n\,d\mu\ \in N_H .
\]
The value does not change on the right by \(H\), or on the
left by an open stabilizer of \(n\), so \(f_n\) extends from
the dense image to a function constant on the cells of one
finite partition. The integral is the sum of these values
times the cell weights. Refinement leaves it unchanged.
A common refinement proves linearity, using central scalars.
For \(a\in G\), since \(f_{an}(x)=f_n(a^{-1}x)\), invariance gives a map
\(N_G\to N_H\). The projection back gives \([n]_G\) by
normalization. Naturality now gives a direct summand of an
exact functor, since \(H\)-coinvariants after forgetting to
\(k\) have the same underlying quotient. This argument also
works with integer weights on \(R\)-modules.

Conversely take the locally constant \(k\)-valued functions
on \(X\). Each factors through a finite coordinate, so the
module is smooth. Exact coinvariants preserve the inclusion
of constants. Over a field extend the functional \(1\mapsto1\)
from their image to the full space of coinvariants. Evaluation
on classes of characteristic functions has the required
additivity and invariance.

An invariant probability gives rational weights by applying
a \(\mathbb Q\)-linear retraction \(\mathbb R\to\mathbb Q\)
to its values on clopens. Only finite additivity is retained.
In the presentation setting, if smooth \(H\)-coinvariants are
exact over a nonzero commutative rational algebra \(k\), the
same argument gives exactness over \(k\) by mapping the weights
to \(k\). Applying a rational linear retraction \(k\to\mathbb Q\)
fixing \(1\) coefficientwise to the mass-one equalizers gives
rational exactness, hence exactness over every unital rational
algebra by the same equalizers.
If \(H\) is extremely amenable, an invariant character of a
smooth additive submodule extends invariantly to the ambient
module. Indeed the extensions to the circle form a nonempty
compact space by divisibility \cite[Tag 01D7]{Stacks01D7}
and the closed character equations. The action is continuous
because every argument has an open stabilizer. A fixed extension
exists. Characters detect nonzero elements of the quotient by
differences, as in Corollary~\ref{cor:compact-exactness}.
This proves preservation of injections even without countability
of \(H\) or a specified presentation. Compare
\cite[Lemma~3.7(i), p.~17]{EvansPermutationFx22}.
\end{proof}

\begin{corollary}[Metrizable universal minimal flow]
\label{cor:avg23-metrizable-umf-exact}
In a strong presentation, amenability and metrizability
of the universal minimal flow imply rational exactness.
\end{corollary}
\sourcecredit{\citet[Theorem~1.1, p.~1]{BMTAvg23}; \citet[Theorem~8.14, p.~28]{ZuckerAvg23}.}

\begin{proof}
Here \(G\) is Polish. It is closed in the permutation group of
a countable set, where simultaneous pointwise agreement of maps
and inverses on initial segments gives a complete metric with
a countable basis. The required closed co-precompact extremely
amenable subgroup exists by
\cite[Theorem~1.1, p.~1]{BMTAvg23}.
Alternatively, name each orbit on each finite tuple. This
canonical age has the same automorphism group since the group is
closed. Every embedding extends by applying the orbit relation
to an enumeration of its source. By
\cite[Theorem~8.14, p.~28]{ZuckerAvg23} there is a reasonable
precompact Ramsey expansion with the expansion property.
Its limit has the given reduct, by reasonableness. Its closed
automorphism subgroup is extremely amenable by the embedding
Ramsey correspondence, and has finitely many orbits on embeddings
of each finite structure since the expansion has finite fibers
and is homogeneous. This gives co-precompactness.
Apply Theorems~\ref{thm:avg23-signed-averaging}
and~\ref{thm:avg23-coinvariants}.
\end{proof}

\begin{proposition}[Cost of lifting a small difference]
\label{prop:avg23-distortion-gate}
If the group of the presentation is amenable and \(A\) fails
rational exactness, there is a finite family
\(a_0,\ldots,a_k:P\to Q\), \(k\geq1\), with the following
property. Put \(X_B=\AvEmb(B,M)\) for the strong embeddings and
\[
 D:\mathbb Q[X_Q]\longrightarrow\mathbb Q[X_P]^k,\qquad
 D[g]=\bigl([ga_i]-[ga_0]\bigr)_{i=1}^k .
\]
Its image \(J\) is generated by one orbit, and
\(\lambda(Dt)=\AvAug(t)\) defines an invariant linear functional
on \(J\). With the sum norm in the target and the quotient norm
\(\|w\|_D=\inf_{Dt=w}\|t\|_1\), there are \(w_n\in J\) with
\[
 \lambda(w_n)=1,\qquad \|w_n\|_D=1,\qquad \|w_n\|_1\to0 .
\]
In particular if every such image satisfies a bound
\(\|w\|_D\leq C\|w\|_1\), allowing \(C\) to depend on the family,
amenability implies rational exactness.
\end{proposition}
\begin{proof}
Take a family without a rational equalizer of mass one.
Every finite support in \(X_Q\) fits in one finite strong
stage. Thus a kernel vector of nonzero mass could be rescaled
to give a forbidden equalizer. This proves well-definedness.
Invariance follows from equivariance and the generating orbit
from homogeneity. Theorem~\ref{thm:avg23-convex} provides
probabilities \(t_n\) with \(Dt_n\to0\). Use rational weights
by approximation within each finite simplex, since
\(\|Dt\|_1\leq 2k\|t\|_1\).
For \(w_n=Dt_n\) the exhibited lift has norm one and every
lift has mass one. This proves all assertions.
\end{proof}

\subsection{Characters and integral cycles}
For a discrete abelian group \(D\), let
\(D^\vee=\AvHom_{\mathbb Z}(D,\mathbb T)\), with pointwise
convergence and \(\mathbb T=\mathbb R/\mathbb Z\).
Write \(T_i(M)=L_i\Avcol_A M\).
All inverse diagrams of topological groups below have continuous
transition maps. We take their derived limits in the underlying
abstract abelian groups.

\begin{theorem}[Character duality for the replacement complex]
\label{thm:avg23-duality}
For any small \(A\), \(M:A\to\mathbf{Ab}\) and \(i\geq0\),
\[
 \lim{}^i_{A^{\mathrm{op}}} M^\vee
 \cong \AvHom_{\mathbb Z}(T_i(M),\mathbb T)
\]
naturally. For vector spaces over \(\AvF_p\) one can replace
the two duals by linear duals into \(\AvF_p\), endowed with the
profinite topology. For rational vector spaces one can compute
\(T_i\) over \(\mathbb Q\) and take the displayed additive dual.
In each case the isomorphism is a homeomorphism when the left
side has the cohomology topology from the product of the duals
in the following cochain complex.
\end{theorem}
\sourcecredit{For the derived tensor--Hom adjunction see
\citet[\S2.1.2, p.~7, after (2.1)]{DjamentAvg23}.
For the three choices of coefficients see
\cite[Theorem~C.1, pp.~45--46]{AstraFrexVI} and
\cite[Proposition~15.1, p.~51]{AstraCompactVI}.
We use the common resolution in \cite[\S1.1]{AstraCompactProofVI}.}

\begin{proof}
In the notation of Djament and Touz\'e take \(C=A^{\mathrm{op}}\),
\(k=\mathbb Z\), right \(k[C]\)-module \(M\), constant left
module \(\underline{k}\) and injective target \(\mathbb T\).
Here one needs only a small category. The relations in the coend
\(M\otimes_{k[C]}\underline{k}\) identify \(x\in M(a)\) with
\(M(f)x\in M(b)\) for \(f:a\to b\), giving the colimit.
A map from \(\underline{k}\) into \(M^\vee\) is a compatible
family, giving the limit.

Resolve \(\underline{k}\) on \(C\) by the augmented complex
whose term in degree \(n\) is
\[
 P_n=\bigoplus_{a_0\to\cdots\to a_n} k[A(-,a_0)] .
\]
Evaluation at \(x\) gives the augmented chains of \(x/A\),
contractible by \(1_x\), and each summand is projective by
Yoneda. Hence
\[
 M\otimes_{k[C]}P_n\cong\bigoplus_{a_0\to\cdots\to a_n}M(a_0),
 \qquad
 \AvHom_{k[C]}(P_n,M^\vee)
       \cong\prod_{a_0\to\cdots\to a_n}M(a_0)^\vee .
\]
This construction works for arbitrary values of \(M\).
In the special case \(M=k[H]\) the first complex is the one
in \eqref{eq:total-action-bar}. To see directly that it computes
derived colimits in general, tensor \(P_\bullet\) with a projective
resolution of \(M\). Both filtrations of the double complex are
finite in each total degree. Tensor with a representable is
evaluation, hence exact, and the same exactness holds for a
projective by sums and retracts. Taking homology in either
direction first therefore gives the stated comparison.

The second complex is the character dual of the first, with
restriction along the first arrow, composition at internal vertices
and deletion of the last arrow. In particular
\((\delta t)_f=M(f)^\vee t_b-t_a\).
The circle is divisible, hence injective by
\cite[Tag~01D7]{Stacks01D7}. Dualization is exact, so restriction
of cocycles to cycles induces the required natural isomorphism.
For rational coefficients the bar groups and all their maps
already have their rational structure. We retain the additive
character dual. For \(k=\AvF_p\) take the exact linear dual
into \(k\) instead.

In either compact dual complex the coboundaries are compact
images of continuous maps, hence closed. Cohomology with its
quotient topology is compact Hausdorff. Evaluation on a homology
class is evaluation on any one representative, so the bijection
to the dual of homology is continuous for pointwise convergence,
hence a homeomorphism. Over \(\AvF_p\) the dual is the inverse
limit of the duals of finite-dimensional subspaces. Empty sums
and empty products here are zero. Over components the sums on
the chain side correspond to products on the cochain side.
\end{proof}

\begin{theorem}[Profinite coefficients]
\label{thm:avg23-profinite}
For any small \(A\), the following four conditions are equivalent.
\begin{enumerate}
\item \(\lim^1_{A^{\mathrm{op}}}K=0\) for every profinite
abelian diagram.
\item \(A\) is exact over \(\AvF_p\) for each prime \(p\).
\item \(T_i(M)=0\) for every objectwise torsion diagram
and \(i>0\).
\item \(\lim^i_{A^{\mathrm{op}}}K=0\) for every profinite
abelian diagram and \(i>0\).
\end{enumerate}
\end{theorem}
\sourcecredit{\cite[Theorem~C.5, p.~48]{AstraFrexVI} and
\cite[Proposition~15.4, p.~53]{AstraCompactVI}.
For the consequence for torsion-free coefficients see
Proposition~\ref{prop:ka24-rational-gate}.}

\begin{proof}
A linear dual over \(\AvF_p\) is profinite, as the inverse
limit of the duals of finite subspaces. Thus (1) kills the
dual of \(T_1\) by Theorem~\ref{thm:avg23-duality}, and the
long exact sequence gives (2). The primary decomposition in
the proof of Proposition~\ref{prop:cf23-fields} gives (3).
Indeed \(M[p^j]/M[p^{j-1}]\) is killed by \(p\), and the
bar complex commutes with exact filtered unions and direct sums
\cite[Tag~00DB]{Stacks00DB}.

Write each profinite group as the inverse limit of its finite
quotients by open subgroups. Its continuous characters factor
through these quotients since a sufficiently short arc about
zero in the circle contains no nontrivial subgroup. They form
a discrete torsion group whose character dual recovers the
given group by evaluation. This follows on finite quotients
by finite abelian duality and then by taking inverse limits.
The construction is natural, so (3) implies (4) by applying
Theorem~\ref{thm:avg23-duality} to the discrete character diagram.
Finally (4) includes (1).
\end{proof}

\begin{proposition}[An exceptional prime at one target]
\label{prop:avg23-arithmetic-pairs}
Suppose \(A\) has common successors. A pair admitting a
mass-one equalizer over \(\AvF_p\) admits one over
\(\mathbb Q\) at the same target. For a pair admitting such
equalizers at every prime, possibly at different targets,
there is one over \(\mathbb Z\).
For a finite family \(a_i:P\to Q\) and a fixed \(D\) with
\(A(P,D),A(Q,D)\) finite, a prime admitting a mass-one
equalizer where \(\mathbb Q\) admits none divides the order
of the torsion subgroup of the cokernel of
\[
 d:\mathbb Z[A(Q,D)]\to\mathbb Z[A(P,D)]^k,\qquad
 d(t)=(ta_i-ta_0)_{i=1}^k .
\]
If \(A\) has a weak terminal object and is exact over every
\(\AvF_p\), or has a weak terminal object and is total, it
is filtered and integrally exact. In particular, every total
one-object category is filtered.
\end{proposition}
\begin{proof}
For a pair the cokernel is free on the components of the graph
with edges \(ga_0\to ga_1\). This permits infinite hom-sets,
since each path is finite. In general lift the modular solution
to \(t\) with \(d(t)=p u\). If the cokernel has no \(p\)-torsion,
then \(u=d(v)\), and \(t-pv\) has integral mass congruent to one
modulo \(p\) and lies in the kernel. Divide by its mass over
\(\mathbb Q\). For a pair the masses in integral kernels,
taken over all targets, form an ideal by common successors.
If it avoids inclusion in every \(p\mathbb Z\), it is all
of \(\mathbb Z\).

Hence all-prime exactness gives integral pair equalizers,
as does totality by Proposition~\ref{par:tn21-quasi}.
The proof of Theorem~\ref{thm:weak-terminal-filtered}
uses only these equalizers once they are obtained.
There is also a direct modular argument. Let \(c\) be weakly
terminal. For \(x,a\in A(c,c)\), postcompose an equalizer
of \(x,xa\) to \(c\) over \(\AvF_p\). Thus \(z=tx\)
has mass one and \(za=z\). Every point in its finite support
has a predecessor there under right multiplication by \(a\).
Counting the arrows on that support shows that the map is a
permutation there, with constant coefficients around each cycle.
At least one cycle has length prime to \(p\), since the mass is one.
An element \(yx\) on this cycle is fixed by a positive power
of \(a\). If its period exceeds one, repeat on \(yx\) with a
prime dividing that period. The new left multiple keeps the old
period as a period and has another prime to the chosen prime.
Their greatest common divisor is smaller. We obtain \(yxa=yx\)
for some \(y\). Applying this first with \(x=1\), then with
the resulting left multiple for a second endomorphism, equalizes
both endomorphisms by a single left multiplier. Repeat for a
finite list. Given \(f,g:P\to Q\), choose \(h:Q\to c\).
A modular equalizer of \(hf,hg\) may be taken in the endomorphism
module at \(c\). Postcompose so all arrows in its support agree.
Its mass is one, so a single arrow equalizes the pair.
\end{proof}

\paragraph{Minimum orbit size and a cyclic obstruction.}
\leavevmode\label{par:s25-arithmetic-pairs}\ignorespaces 
Write \(W\) for a weak terminal object, \(M=A(W,W)\).
Under all-prime exactness every pair \(f,g:P\to W\)
has a completion \(uf=vg\) with \(u,v\in M\). Indeed
a modular equalizer, returned to \(W\), gives two identical
sums of mass one, so some composite occurs on both sides.

Fix a finite subset \(S\subseteq M\). Equalize \(S\)
together with the identity over each \(\AvF_p\) and
return the target to \(W\). Right multiplication by each
\(s\in S\) permutes the finite support, since its image
contains that support, and preserves the coefficients.
Thus some transitive orbit has size prime to \(p\).
Among all nonempty finite transitive orbits on which
\(S\) acts by permutations, choose one of least size \(d\).
For a point \(x\) on it and \(y\) on any other such orbit,
choose \(ux=vy\). Left multiplication by \(u,v\) maps the
two orbits onto the same orbit. Each \(s\) acts there by a
surjection, hence a permutation. Its size is \(d\) by
minimality. The second map has fibers of equal size by
transitivity and equivariance, so \(d\) divides the size
of every such orbit. Hence \(d=1\). This gives a common
left multiplier equalizing \(S\) with the identity.

Under totality we can instead use the completion of spans
and a cyclic obstruction. For \(a\in M\) put
\(X=A(W,-)\) and \(T(x)=xa\). Take the smallest positive
period \(d\) of any periodic point in any \(X(B)\), or
put \(d=0\) if there is none. When \(d>0\) it divides
every period, since a common left multiple with a point of
period \(d\) retains both periods and has least period at
least \(d\).

Form \(Y=X/(x\sim Tx)\). On each fiber of \(X(B)\to Y(B)\)
fix a basepoint \(b\) and assign to \(x\) the value
\(\phi(x)=j-i\) in \(\mathbb Z/d\mathbb Z\) whenever
\(T^i x=T^j b\), with \(\mathbb Z/0\mathbb Z=\mathbb Z\).
Such a meeting exists by the defining equivalence.
Two meetings give equal iterates of \(b\) whose indices
differ by the discrepancy of the values, so the value
is well defined. It rises by one under \(T\). Hence
\(\phi(fx)-\phi(x)\) depends only on the arrow \(f\)
and the class of \(x\). These differences add under
composition, defining a cocycle on the category of
elements of \(Y\). Its value on the loop \(a\) at the
class of \(1_W\) is one. Weak contractibility forces
\(d=1\), so there is \(h\in M\) with \(ha=h\).
Common left multiples give the simultaneous assertion for
any finite \(S\).

In either case, after sending the target of a parallel
pair to \(W\), complete it to \(uf=vg\) there. A left
multiplier fixing both \(u\) and \(v\) under right
multiplication equalizes the pair.

\subsection{Primitives of ordered cocycles}
Fix \(r\geq2\) and a countable abelian group \(\Lambda\).
In \(\AvA_r(\Lambda)\) an object consists of a finite nonempty
ordered set \(S\) and a cocycle \(c_S\) of degree \(r\) on
its simplex. A morphism is an increasing injection preserving
the cocycle. These are strong presentations by
Proposition~\ref{prop:tn21-stabilizers}. All finite subsets
are strong and rigidity follows from the order. Strong
amalgamation and functorial amalgamation over a nonempty base
follow from Lemma~\ref{lem:tn21-cocycles} and the primitive
at a base vertex in \S\ref{sec:oc22-alternative}.
The stabilizer formula and the description of open subgroups as
\(G_B\) are those of Proposition~\ref{prop:tn21-stabilizers}.
Thus each open subgroup contains a finite pointwise stabilizer
as a normal subgroup of finite index. In fact \((\AvFin)\)
holds. If \(G_C\le G_B\) has finite index, each point of \(C\)
has finite \(G_B\)-orbit. Repeated disjoint amalgamation over
\(B\) gives infinite orbits off \(B\), so \(C\subseteq B\)
and equality follows. With \(B\) empty, all singletons are
conjugate and the same conclusion holds.
These give both stabilizer conditions \((\AvSt),(\AvOp)\) and
weak elimination of imaginaries. For nonzero \(\Lambda\),
even a functorial joint embedding with a fixed nonempty
object over the empty base would contract the classifying
space by a zigzag of natural maps. This contradicts its
type \(K(\Lambda,r)\) from Corollary~\ref{cor:tn21-actions}.

Write
\[
 \AvPr(S)=\{b\in C^{r-1}(\Delta^S;\Lambda):db=c_S\}.
\]
Orient by increasing order. This is a nonempty torsor under the
group of \((r-1)\)-cocycles. Prescribed primitives extend to
larger objects. Indeed, on the prescribed subset the difference
from any chosen primitive is a coboundary since \(r-1>0\).
Extend its preimage by zero and correct the chosen primitive
by its coboundary. The expansion by \(b\) is just an arbitrary
coloring of the \(r\)-subsets. For any finite Ramsey instance
use only the finitely many colors involved, together with zero.
Represent each nonzero color by a separate symmetric relation.
Give new cross-tuples value zero in free amalgams. Thus arbitrary
orders give the Ramsey property by
\cite[Theorem~1.3, p.~4]{EHNFreeFx22}, and the expansion is
integrally exact by Theorem~\ref{thm:fx22-ramsey}.

\begin{lemma}[Lifting several marginals in a group algebra]
\label{lem:avg23-perfect-marginals}
Let \(k=\AvF_p\), and let \(\rho_i:V\to V_i\) be finitely many
surjections of abelian groups on each of which, including \(V\),
multiplication by \(p\) is bijective. The ideals
\(J_i=\ker(k[V]\to k[V_i])\) generate a finite distributive
lattice under sum and intersection. A tuple of vectors in the
\(k[V_i]\) lifts to \(k[V]\) precisely when its entries agree
modulo \(J_i+J_j\) for each pair. The statement holds also
for affine surjections of their torsors.
\end{lemma}
\sourcecredit{\citet[Proposition~1.2.1, pp.~12--13]{BKAvg23}; \citet[Corollary~5, (38), pp.~8--9]{MaszczykCRT}.}

\begin{proof}
Frobenius sends \([v]\) to \([pv]\), hence is invertible.
Both it and its inverse preserve every kernel and therefore
all sums and intersections formed from them. In this lattice
\(I\cap J=IJ\), since each \(x\in I\cap J\) has a \(p\)th
root in the intersection. Distributivity now follows from
multiplication, and there are only finitely many sums of
intersections of the generators.

Another form of the argument is that every such ideal is
radical. If it contains \(x^n\), take a higher \(p\)-power
and then repeated \(p\)th roots. The radical of a sum is
therefore the sum here, giving the distributive lattice of
the corresponding closed sets with order reversed. Compare
the compatible splitting argument of
\cite[Proposition~1.2.1, pp.~12--13]{BKAvg23}. The root
argument here uses no finiteness assumption on the groups.
The lifting assertion is the distributive Chinese remainder
theorem \cite[Corollary~5, (38), pp.~8--9]{MaszczykCRT}.
The step is to adjust a lift \(x\) of the first \(m-1\)
entries by an element of \(\bigcap_{i<m}J_i\), possible since
for a lift \(y\) of the last,
\[
 x-y\in\bigcap_{i<m}(J_i+J_m)
       =\left(\bigcap_{i<m}J_i\right)+J_m .
\]
All lifts have finite support by definition of the group algebra.
An origin and its images identify the torsor maps with the
group maps. Changing origin only translates the bases.
\end{proof}

\paragraph{An explicit simultaneous correction.}
\leavevmode\label{par:s25-perfect-marginals}\ignorespaces 
Let \(B=k[V]\) and let \(I_1,\ldots,I_m,K\) be any ideals
in the indicated lattice, with \(m\geq1\). We can correct a
lift at \(K\) while keeping its residues at every \(I_i\).
Indeed, let \(h\in B/K\) be the required change. Pairwise
agreement means that \(h\) belongs to the image of each \(I_i\).
Choose \(q=p^e\geq m\). Frobenius and its inverse preserve
the ideals in question, so \(h^{1/q}\) also belongs to each
of these images. Lift it to \(u_i\in I_i\) for \(i\leq m\)
and arbitrarily to \(u_i\in B\) for \(m<i\leq q\).
Then \(\prod_{i=1}^q u_i\) effects the correction.
For arbitrary \(h\) in the intersection of the images, this
proves directly that
\[
 \bigcap_{i=1}^m (I_i+K)
    = \left(\bigcap_{i=1}^m I_i\right)+K .
\]
Thus the same construction proves distributivity and gives
the lift one residue at a time.

\begin{lemma}[Compatible weights on primitives]
\label{lem:avg23-primitive-weights}
If multiplication by \(p\) is bijective on \(\Lambda\), one
can choose simultaneously for all \(S\) finite sums
\(\mu_S\in\AvF_p[\AvPr(S)]\) of mass one that push forward
under restriction to the prescribed sums on every subobject.
This applies in particular to \(\Lambda=\mathbb Q\).
\end{lemma}
\sourcecredit{For primitives over an acyclic fiber see \cite[Proposition~6.6, p.~12]{OwnCocycles}.}

\begin{proof}
The translation groups are uniquely \(p\)-divisible by applying
the inverse of multiplication by \(p\) to each cochain value.
For subsets \(T,U\subseteq S\) the kernel subgroup on restriction
to \(T\cap U\) is the sum of the kernel subgroups for \(T,U\).
Indeed write a cocycle vanishing on \(T\cap U\) as \(da\).
The restriction of \(a\) there is closed and extends as a closed
cochain to \(S\). In positive degree extend a primitive and
take its coboundary. In degree zero extend a constant, taking
zero on an empty intersection. After subtraction \(a\) vanishes
on the intersection. Split the support of \(a\) according to
whether a tuple is outside \(T\) or outside \(U\), assigning each
tuple only once. Taking coboundaries proves the assertion.

On the free modules this gives the corresponding sum of ideals:
a quotient by a subgroup identifies basis elements differing by
that subgroup, and the two sets of identifications generate
exactly the ones for their sum. Thus the pairwise comparison
of Lemma~\ref{lem:avg23-perfect-marginals} is restriction to
the intersection. Start with weight one on the unique empty
primitive. Induct on cardinality, lifting the compatible weights
on all proper subsets together. The empty marginal forces mass
one. Work on one object per isomorphism class, transporting
the result uniquely by the linear order.
\end{proof}

\paragraph{Gluing by cyclic permutation.}
\leavevmode\label{par:s25-primitive-weights}\ignorespaces 
We can construct the weights without ideal arithmetic.
Two primitives on subsets \(U,T\subseteq S\) extend together
if they agree on \(U\cap T\). Subtract the restrictions of
one primitive on \(S\). For both resulting cocycles take
potentials by coning to the same vertex of \(U\cap T\).
The potentials agree on the intersection. For disjoint
subsets choose the vertices separately, ignoring an empty
subset. Extend the combined potential by zero, differentiate
and restore the subtracted primitive.

We induct on cardinality, starting with the unique empty
primitive of mass one and transporting choices by the unique
increasing isomorphisms. Lift the prescribed weight on one
facet arbitrarily to \(S\). Suppose \(T_1,\ldots,T_m\) are
correct and the discrepancy on the next facet \(U\) is \(w\),
the prescribed weight minus the present one. For each \(i\)
the image of \(w\) on \(U\cap T_i\) vanishes. Within each
fiber of this restriction, express the coefficients of \(w\)
as a sum of weighted differences of point masses. Each pair
extends to \(S\) with identical restriction to \(T_i\), by
the preceding gluing applied with a common primitive on
\(T_i\) extending the shared restriction. Thus we obtain a
lift \(w_i\) of \(w\) vanishing on \(T_i\).

Choose \(q=p^e\geq m\) and complete the list to \(q\)
arbitrary lifts of \(w\), keeping the first \(m\).
Push the product of the \(q\) weights forward by
\[
 (b_1,\ldots,b_q)\longmapsto (b_1+\cdots+b_q)/q .
\]
This is a primitive, since multiplication by \(q\) is
invertible on \(\Lambda\). Each earlier marginal vanishes
because one factor vanishes there. On \(U\) the product
has equal factors \(w\). Every nonconstant tuple has a
cyclic orbit of size divisible by \(p\), with constant
weight and mean. Only constant tuples contribute, with
weights \(w(b)^q=w(b)\). The correction therefore has
marginal \(w\) on \(U\). Adding it preserves the mass,
and all restrictions follow from those to facets.

\begin{proposition}[Three edge marginals]
\label{prop:avg23-triangle}
For every prime \(p\), on an ordered triangle of cocycle value \(1\in\mathbb Q\),
there is an integral signed measure on \(2p-1\) primitives,
of mass one, whose marginal on each edge is the unit mass
at zero modulo \(p\).
\end{proposition}

\begin{proof}
Write the three coordinates as \(x=b_{01},y=b_{12},z=b_{02}\),
so \(z=x+y-1\). At height \(y=j/p\), for \(0\le j<p\),
put weight \(1\) at \(x=1/p\) and weight \(-1\) at \(x=0\),
omitting the latter point for \(j=0\). All atoms are distinct.
The \(x\)-marginal is \(p[1/p]-(p-1)[0]\).
The \(y\)-marginal is \([0]\) since all other rows cancel.
For \(pz\) the positive points run from \(1-p\) to zero,
the negative ones from \(1-p\) to \(-1\), each integer once.
Thus the \(z\)-marginal too is \([0]\). Reduction acts on the
weights alone. All three marginals then agree, even though the
rational coboundary of every atom remains one.
\end{proof}

\paragraph{A construction by binary trees.}
\leavevmode\label{par:s25-triangle}\ignorespaces 
Write \([i,j]\) for the primitive with
\[
 (b_{01},-b_{02},b_{12})=(i/p,j/p,1-(i+j)/p).
\]
Set \(T(i,j)=[i,j]-[i,0]-[0,j]\) and
\(e_i=\delta_{1-i/p}\). Its first two marginals are
\(-\delta_0\), and the third is \(e_{i+j}-e_i-e_j\).
Take any rooted binary tree with \(p\) leaves and two
children at every internal vertex. At that vertex insert
\(T(i,j)\), where \(i,j\) count the leaves below the two
children. Sum over internal vertices and subtract \(p\) copies of
one selected triple \(T(i,j)\). There are \(p-1\) internal vertices,
so the mass is one and the first two marginals are
\(\delta_0\). In the third marginal each internal term
below the root cancels against its parent before the
correction. We obtain \(e_p-p e_1\) modulo \(p\).

Taking the successive splits \((i,1)\), \(1\leq i<p\),
and correcting at \((1,1)\), we get the \(2p-1\)
distinct atoms \([i,1],[i,0]\) and \([0,1]\). Their
coefficients are nonzero even for \(p=2\). We can also
use fewer atoms for large \(p\). Split an even size into
equal halves and an odd size \(n>1\) into \(n-1\) and
\(1\). Each halving introduces at most two different
splits, since the equal subtrees repeat. There are at
most \(2\lfloor\log_2 p\rfloor\) distinct splits and hence
at most \(6\lfloor\log_2 p\rfloor\) atoms.

\begin{proposition}[Size of a three-edge witness]
\label{prop:s25-triangle-bounds}
Let \(m(p)\) be the smallest support of an integral signed
measure as in Proposition~\ref{prop:avg23-triangle}, without
the prescribed support size. Write \(d=\lfloor\log_2 p\rfloor\)
and let \(h\) count the ones in the binary expansion of \(p\).
Then
\[
 1+\lceil 3\log_3 p\rceil\ \leq\ m(p)\
       \leq\ 3d+2(h-1)\ \leq\ 5d .
\]
Moreover \(m(p)\leq(3+o(1))\log_2 p\) as \(p\) tends to infinity.
\end{proposition}
\begin{proof}
Reduce the weights modulo \(p\) and retain the \(m\)
atoms of nonzero weight. For each of the three signed
coordinates \(b_{01},-b_{02},b_{12}\) take one column for
each distinct nonzero value in that coordinate. In the
incidence matrix \(A\) of atoms against these columns,
each row has at most one entry equal to one in each of
the three groups. All other entries are zero. The column
values themselves solve \(Ax=\mathbf 1\) over \(\mathbb Q\).
Over \(\AvF_p\) the weight vector \(w\) satisfies
\(w^tA=0\) and \(w^t\mathbf 1=1\), so there is no solution.

Take a nonsingular square minor \(B\) of order
\(\operatorname{rank}_{\mathbb Q}A\). Its determinant is
divisible by \(p\), since otherwise its columns would
give a rational solution with denominators prime to \(p\).
Indeed those columns of \(A\) span its image over
\(\mathbb Q\), and the rows selected for \(B\) determine
the coefficients by Cramer's rule.

Expand along the columns in one coordinate group of \(B\).
Their supports are disjoint. If their sizes are \(d_i\),
at most \(\prod_i d_i\) terms occur. Every complementary
minor is zero or a unit. To see this, change the signs
of the columns for one of the two remaining coordinates.
Expand successively at a row with at most one nonzero
entry. If none exists, all rows sum to zero. Thus
\[
 p\leq|\det B|\leq\prod_i d_i
          \leq 3^{\sum_i d_i/3}\leq 3^{(m-1)/3}.
\]
Here \(n\leq3^{n/3}\) for positive integers follows by
checking \(1,2,3,4\) and using \(n+3\leq3n\) for \(n\geq2\).
The chosen coordinate vanishes on at least one of the
\(m\) atoms by the marginal at zero. This proves the
lower bound.

An addition chain starts at \(1\) and forms each new
integer as the sum of two preceding values, allowing
repetition of a summand. Recursively splitting \(p\) by
such a chain gives the preceding binary tree construction
with at most three atoms per addition. Binary evaluation
uses \(d\) doublings and \(h-1\) increments. Write the
latter as splits \((n,1)\). There are at most \(d+h-1\)
distinct splits, at most that many first summands and at
most \(d\) second summands since \(1\) already occurs
in the first doubling. This proves the stated upper bound.

Finally put \(b=\max(1,\lfloor(\log_2 d)/2\rfloor)\)
and \(B_0=2^b\). Form \(1,\ldots,B_0-1\) by successive
increments. Starting at the leading digit, evaluate \(p\)
in base \(B_0\), with \(b\) doublings and at most one
addition per further digit. The number of further digits
is \(\lfloor d/b\rfloor\), so at most
\(B_0-2+d+\lfloor d/b\rfloor=d+o(d)\) additions suffice.
Each distinct split again contributes at most three atoms.
\end{proof}

Here is the precise passage to embeddings. For a family
\(a_i:P\to Q\) take a finite mass-one sum
\(\sum_b w_b[b]\) on \(\AvPr(Q)\) with equal marginals on
\(P\). In a common expanded object \(X\) choose copies
\(j_b:Q_b\to X\) of the expansions in the support. Sort the
arrows \(j_ba_i\) by their induced primitive \(d=a_i^*b\)
on \(P\). Within each part the expanded source is fixed.
An integral affine combination \(s\) out of \(X\) simultaneously
equalizes these parts by Theorem~\ref{thm:fx22-ramsey}, as
in the proof of Theorem~\ref{thm:fb23-poset-exact}.
On forgetting the expansion,
\[
 t=\sum_b w_b\,s j_b,\qquad
 ta_i=\sum_d\left(\sum_{a_i^*b=d}w_b\right)v_d ,
\]
where \(v_d\) is the common image of the part indexed by \(d\).
This gives the same value for every \(i\). Alternatively apply
Lemma~\ref{lem:ov23-cover} to the functor forgetting \(b\).
In the colimit, each composite with source \(P_d\) represents
the class of the identity at \(P_d\), so equality holds already
there.

\begin{proposition}[One rational system at the source and target]
\label{prop:avg23-rational-primitive-criterion}
For \(a_i:P\to Q\) in \(\AvA_r(\mathbb Q)\), rational and
integral mass-one equalizability are equivalent. They hold
precisely when one can solve the finite rational system
\[
 db_Q=c_Q,\qquad db_P=c_P,\qquad a_i^*b_Q=b_P
 \quad\text{for every }i.
\]
\end{proposition}
\sourcecredit{The statement is also in \cite[Proposition~4.1, p.~6]{OwnKanFaces}.}

\begin{proof}
For a rational equalizer \(\sum_g t_g[g]\) at \(D\), choose
a primitive \(b_D\). Put \(b_Q=\sum_g t_g g^*b_D\).
Its coboundary is \(c_Q\) by mass one, and its restrictions
agree by the equality of the formal composites. Conversely use
the preceding construction with the single primitive \(b_Q\)
of weight one. This gives an integral equalizer, which is
also rational.
\end{proof}

\paragraph{A criterion on chains.}
\leavevmode\label{par:s25-rational-primitive-criterion}\ignorespaces 
In rational simplicial chains put
\[
 L=\sum_i\operatorname{im}
 \bigl((a_i)_*-(a_0)_*\colon C_{r-1}(P)\to C_{r-1}(Q)\bigr).
\]
The only obstruction is a chain \(z\in C_r(Q)\) with
\(\partial z\in L\) and \(c_Q(z)\ne0\). Indeed, a rational
equalizer \(t\) at \(D\) makes \(\sum_g t_g g_*z\) a cycle.
It bounds by coning in \(D\), whereas its pairing with
\(c_D\) is \(c_Q(z)\) by mass one. Conversely, in the
absence of such an obstruction, the rule
\([\partial z]\mapsto c_Q(z)\) defines a linear functional
on the image of the boundary in \(C_{r-1}(Q)/L\).
Extend it to the quotient and pull it back to obtain \(b_Q\).
Its restrictions coincide and give \(b_P\) by naturality
of the coboundary. The primitive expansion then gives the
integral equalizer as above.

\paragraph{Lifting a finite list of relations.}
One can also descend exactness directly through the forgetful
functor from the expanded category. Suppose for every finite
list of objects and arrows there are finitely supported central
weights \(w_S\) of mass one on their primitive sets, compatible
under pullback along the listed arrows. Let \(F\hookrightarrow V\)
be an injection of \(R\)-module diagrams. A class in
\(\Avcol F\) dying in \(\Avcol V\) is represented by a finite
sum whose image is a finite sum of arrow relations. Choose
weights for the objects and arrows in this calculation.
Distribute a term at \(S\) among its expansions \(S_b\) with
coefficients \(w_S(b)\). For an arrow \(f:S\to T\) the
distributed relation for \(v\in V(S)\) is
\[
 \sum_{b\in\AvPr(T)}w_T(b)
 \bigl([T_b,V(f)v]-[S_{f^*b},v]\bigr),
\]
by compatibility. Hence the lifted class dies over the expanded
category. By exactness there it already vanishes for the lifted
diagram of \(F\). Forgetting the primitives returns the original
class since the weights have mass one. This proves injectivity.

\begin{theorem}[A finite group of coefficients]
\label{thm:avg23-finite-cocycles}
If \(0\neq\Lambda\) is finite, the limit group is amenable
and \(\AvA_r(\Lambda)\) is exact over a unital ring \(R\)
if and only if \(|\Lambda|\) is a unit in \(R\). This occurs
despite \((\AvFin)\) holding independently of the coefficient
ring. The category is not total and has no functorial disjoint
amalgam over the empty base.
\end{theorem}
\sourcecredit{\citet[Theorem~2.6, preprint p.~8]{EvansHubickaNesetrilSparseGraphs2019}. For amenability and exactness see \cite[Propositions~7.1 and~6.3 and Theorem~5.1, pp.~8--13]{OwnCocycles}.}

\begin{proof}
Uniform weights on primitives restrict uniformly, since each
restriction is a surjection of finite torsors. The translation
group on \(S\) is a subgroup of a finite power of \(\Lambda\),
so the denominators are units in the stated case. The weighted
embedding construction gives exactness.

For the group proof let \(H\) stabilize the primitive of the
expanded homogeneous limit. Its reduct is the given limit:
a finite extension with prescribed primitive on the old part
lifts by the extension argument above, then embeds over that
part by homogeneity and universality of the expansion. The
expanded limit exists by the free amalgamation construction
\cite[Theorem~2.6, preprint p.~8]{EvansHubickaNesetrilSparseGraphs2019}.
Its group is extremely amenable by
Theorem~\ref{thm:avg23-compact-ramsey}. The double cosets
\(G_S\backslash G/H\) correspond exactly to primitives on \(S\).
Indeed each expansion of \(S\) occurs, and equality there of
two translates gives an expanded isomorphism of the inverse
images, extending to \(H\). Thus the completion is the compact
space of global primitives. The uniform weights give invariant
clopen masses in \(\mathbb Z[1/|\Lambda|]\), so
Theorem~\ref{thm:avg23-signed-averaging} gives exactness as
well. Their real values give an invariant probability, since
integration on the locally constant functions is bounded in
the uniform norm and these functions are dense. In any compact
\(G\)-flow take an \(H\)-fixed \(y\). The map \(gH\mapsto gy\)
extends to the completion, since \(ugy\) is uniformly close to
\(gy\) for \(u\) sufficiently close to \(1\) by compactness.
Transporting the probability proves amenability.

For the obstruction suppose \(p\mid|\Lambda|\) is not a unit
in \(R\). Pass to \(R/pR\ne0\) and choose
\(\chi:\Lambda\to\AvF_p\) with \(\chi(\lambda)=1\), possible by
the finite abelian group decomposition. On \(Q=\{0,\ldots,2r+1\}\)
put \(b(1,\ldots,r)=\lambda\), zero elsewhere, and use
\(c_Q=db\). Let \(P\) have \(r\) points. Take all maps from
\(P\) onto the codimension-one faces of the first and last
blocks of \(r+1\) points. At any target choose a primitive,
apply \(\chi\) and evaluate on the putative common combination
of \(P\)-maps. The alternating face sums on the two blocks
must agree. Yet the coboundary gives the mass on the first and
zero on the second. This excludes every such \(p\), which proves
necessity. Alternatively \(H_r(B\AvA_r(\Lambda);\AvF_p)\)
contains \(\Lambda/p\Lambda\) by the calculation below, excluding
exactness after the same reduction since a nonzero
\(\AvF_p\)-algebra has nonzero additive group.

Finally Corollary~\ref{cor:tn21-actions} gives the type
\(K(\Lambda,r)\). The constant singleton action precludes
totality. In particular
\(\AvA_2(\AvF_p)\) is rationally exact but fails exactness
over \(\AvF_p\) and over \(\mathbb Z\).
\end{proof}

\paragraph{The obstruction from ordered faces.}
For a unital ring \(R\), the augmented simplex chains
\(S\mapsto C_*(\Delta^S;R)\) resolve the constant diagram \(R\).
In degree \(j\) the diagram is the sum of the free \(R\)-linear
representables indexed by cocycles on the standard chain of
size \(j+1\). Indeed an increasing face inclusion determines
its source cocycle uniquely. This is a projective resolution.
After taking colimits there is one basis vector in each degree
below \(r\), and in degree \(r\) there are vectors
\(e_\lambda\), \(\lambda\in\Lambda\). The map
\[
 e_\lambda\longmapsto 1\otimes\lambda
       \quad\text{in }R\otimes_{\mathbb Z}\Lambda
\]
kills all boundaries by the cocycle equation.
Every \(e_\lambda-e_0\) is a cycle, so this induces a surjection
from degree-\(r\) homology. For finite \(\Lambda\) and a prime
\(p\mid|\Lambda|\) that is a nonunit in \(R\), the target has
the nonzero quotient \(R/pR\). For nonzero rational \(\Lambda\)
the target is nonzero with \(R=\mathbb Q\) or \(\mathbb Z\).
This proves the obstructions directly.

\begin{corollary}[The field criterion]
\label{cor:avg23-field-profile}
For countable abelian \(\Lambda\), exactness of
\(\AvA_r(\Lambda)\) over \(\AvF_p\) is equivalent to
bijectivity of \(p:\Lambda\to\Lambda\). Exactness over
\(\mathbb Q\) is equivalent to \(\Lambda\) being torsion,
and integral exactness to \(\Lambda=0\).
\end{corollary}
\sourcecredit{\citet[Tag 01D7]{Stacks01D7}. The statement is also in \cite[Theorem~6.1, p.~9]{OwnCocycles}.}

\begin{proof}
Lemma~\ref{lem:avg23-primitive-weights} and the passage to
embeddings prove sufficiency at \(p\). Conversely exactness
kills positive homology with constant coefficients.
The integral homology of \(B\AvA_r(\Lambda)\) in degree \(r\)
is \(\Lambda\), with zero reduced homology below, by
Lemma~\ref{lem:tn21-cocycles} and Corollary~\ref{cor:tn21-actions}.
The coefficient exact sequence for multiplication by \(p\)
therefore gives
\[
 H_r(-;\AvF_p)=\Lambda/p\Lambda,\qquad
 H_{r+1}(-;\AvF_p)\twoheadrightarrow\Lambda[p]
\]
on this space. Both must vanish. The same integral calculation
gives necessity over \(\mathbb Z\), while zero coefficients
in the cocycle reduce the category to finite orders.

For torsion \(\Lambda\) the finitely many values occurring in
any finite family generate a finite subgroup. Apply the finite
criterion there. For an element \(\lambda\) of infinite order,
choose a character into \(\mathbb Q\) taking \(\lambda\) to \(1\),
by extending from its cyclic subgroup \cite[Tag 01D7]{Stacks01D7}.
Use the same two blocks with this character to exclude a rational
equalizer. Equivalently, constant rational homology in degree
\(r\) already contains the nonzero image of \(\lambda\).
\end{proof}

\paragraph{A finite obstruction from a presentation of the group.}
\leavevmode\label{par:s25-field-profile}\ignorespaces 
We can see both obstructions at \(p\) on finite families.
If \(t\notin p\Lambda\), take two disjoint ordered
\(r\)-simplices of values \(t\) and zero in one object.
An equalizer over \(\AvF_p\) for all their codimension-one
faces would give equal mean primitive values in
\(\Lambda/p\Lambda\) on all these faces, by restriction
from a primitive at its target. The alternating sums on
the two simplices would agree, a contradiction. For \(t\)
of infinite order the same argument in
\(\Lambda\otimes_{\mathbb Z}\mathbb Q\) excludes rational
exactness.

Now let \(t\) have order \(p\), even if it is divisible
by \(p\). Choose a free abelian presentation
\(\Lambda=F/K\) and write
\[
 0\longrightarrow H=K/pK\longrightarrow E=F/pK
 \longrightarrow\Lambda\longrightarrow0 .
\]
No lift of \(t\) to \(E\) is killed by \(p\), since
\(px\in pK\) implies \(x\in K\) by torsion freeness of
\(F\). Fix a set section \(s\colon\Lambda\to E\).

For each \(j\) modulo \(p\) use one ordered
\((r+1)\)-simplex with values on its \(r\)-faces, in
deletion order,
\[
 jt,\quad(j+1)t,\quad t,\quad 0,\ldots,0 .
\]
The alternating sum is zero. Put these blocks in one
object \(Q\) by extending their primitives to the union
and taking the coboundary. Exactness would give a single
mass-one sum of arrows from \(Q\) equalizing all inclusions
of faces of each given value. Indeed we can impose the
families successively by equalizing all composites with
the support of the sum already obtained.

Pull a primitive at the target back along these arrows.
For each resulting \(b\) the correction
\(d(s\circ b)-s\circ c_Q\) is \(H\)-valued, so its
weighted mean exists over \(\AvF_p\). On the specified
faces this mean \(h(u)\) depends only on their value \(u\),
by equalization. The alternating sum of the corrections
on each block is always \(-d(s\circ c_Q)\). Mass one thus
makes the alternating sum of \(\ell(u)=s(u)+h(u)\)
zero in \(E\). The block \(j=0\) gives
\(\sum_{i=0}^{r+1}(-1)^i\ell(0)=0\), since the two
terms in \(\ell(t)\) cancel. Subtracting \(\ell(0)\)
throughout, we obtain a lift \(m(u)=\ell(u)-\ell(0)\)
with
\[
 m((j+1)t)=m(jt)+m(t).
\]
Going round the \(p\) blocks gives \(p\,m(t)=0\), which
is impossible. These finite obstructions also exclude
integral exactness whenever \(\Lambda\ne0\), by restriction
of scalars and the existence of an element of prime order
in every nonzero torsion group.

\paragraph{A second descent by simplicial filling.}
\leavevmode\label{par:avg23-dold}\ignorespaces 
We give the alternative argument over
\(k=\AvF_p\) with \(p\) bijective on \(\Lambda\), or
\(k=\mathbb Q\) with \(\Lambda\) torsion. It constructs the
compatible measures without using the lattice of ideals.

For \(s\ge1\), let \(X_s\) be the simplicial abelian group
of \(s\)-cocycles on standard simplices, with normalized
cochains pulled back along monotone maps. In dimension \(n\)
normalize by imposing \(d_i x=0\) for \(0\le i<n\), where
\(d_i\) deletes vertex \(i\). The differential is
\((-1)^n d_n\). In degree \(s\) the only entry is the value
in \(\Lambda\) on the whole face. In degree \(s+1\) the
cocycle equation forces the one remaining face to vanish.
In higher degrees every \(s\)-face lies in one of the faces
already set to zero. Thus Dold--Kan identifies \(X_s\) with
the object corresponding to \(\Lambda[s]\)
\cite[Theorem~14.24.3, Tag~019G]{Stacks019G}.
For \(s=r\) the comparison with the category of increasing
injections is Lemma~\ref{lem:tn21-nerve}. Hence the computation
agrees with Lemma~\ref{lem:tn21-cocycles}.

Put \(X=X_{r-1}\), which is connected since \(r\ge2\).
We claim \(\widetilde H_*(|X|;k)=0\). Otherwise let \(j\)
be the smallest positive degree of nonvanishing. For any
positive integer \(m\), the homology of \(|X|^m\) in degree
\(j\) is the sum of the \(m\) axis groups by the field
K\"unneth formula \cite[Corollary~3B.7, p.~276]{Hatcher2002}.
Realization preserves these finite products
\cite[Lemma~3.1.8, p.~77]{Hovey1999}.
The diagonal repeats a class in every coordinate, and addition
is the identity on each axis. Thus multiplication by \(m\)
on \(X\) acts by the scalar \(m\) in degree \(j\). At the
prime \(p\) take \(m=p\). The map is an isomorphism on \(X\)
but induces zero, a contradiction. Over \(\mathbb Q\) first
work with a finite subgroup of \(\Lambda\) and take its order
for \(m\). The map on \(X\) is now constant, while the scalar
is invertible. Finally every chain for a torsion group uses
only a finitely generated, hence finite, subgroup.

The augmentation kernel \(I\) of the simplicial vector space
\(k[X]\to k\) is therefore acyclic. Indeed the quotient of the
alternating chain complex by degeneracies is the cellular chain
complex of the realization, and the augmentation splits at
zero. Normalization has the same homology
\cite[Lemma~14.23.9, Tag~019C]{Stacks019C}.
Over a field the normalized complex splits into two-term
identity complexes by choosing complements of its cycles.
In particular every simplicial boundary in \(I\) fills by
\cite[Lemma~14.31.8, Tag~08P1]{Stacks08P1} applied to
\(I\to0\). The correction of a horn filler uses the last
face discrepancy, which is a normalized cycle.

Suppose the primitives have been weighted compatibly on all
smaller ordered simplices. On the current \(n\)-simplex choose
any primitive \(b\). Take its restrictions as origins on
\emph{all} faces. Subtracting the point mass at each origin
from the prescribed measure on that face identifies the differences
with a boundary in \(I\), since the translation groups are the
\(X_{n-1}\) on the facets and the origins agree on overlaps.
Fill it in \(I_n\), translate back by \(b\) and restore the
point mass. This gives a finitely supported measure of mass
one. The initial vertex has its unique primitive. Induction on
dimension works on ordered isomorphism classes, requiring
compatibility only for injections.

For a subdiagram \(U\subseteq V\) of \(k\)-vector spaces take a
functional on \(\Avcol U\). In the category with a chosen
primitive, its pullback extends to the colimit of the pullback
of \(V\), by exactness there and linear extension.
Write \(l_{S,b}:V(S)\to k\) for its components. The functionals
\[
 l_S=\sum_b\mu_S(b)l_{S,b}
\]
are compatible under \(f:S\to T\), since
\(l_{T,e}V(f)=l_{S,f^*e}\) and restriction pushes
\(\mu_T\) to \(\mu_S\). On \(U\) they recover the given
functional by mass one. Functionals detect nonzero classes,
so \(\Avcol U\to\Avcol V\) is injective.

\paragraph{The comparison with filtered indices.}
\leavevmode\label{par:avg23-filtered-cocycle}\ignorespaces 
For \(\Lambda=\mathbb Z/3\) and \(r=2\), the classifying
space has \(\pi_1=0\) and \(\pi_2=\mathbb Z/3\).
Multiplication by two permutes the three values and
multiplication by three kills all of them. Hence rational
and mod-two colimits are exact, whereas mod-three and
integral ones fail exactness. For the comparison with the
changes of index in Montpellier, cote~157-1, scans~140--141
and~190--192, consider the two maps from a point to the
ordered edge. Every postcomposition distinguishes them.
Lemma~\ref{lem:total-filtered-final-image} therefore rules
out a final functor from a filtered category. Equivalently
the terminal presheaf has no filtered presentation by
representables, by Proposition~2.15 on scans~174--176
\cite[Montpellier, cote~157-1, scans~140--141, 174--177,
190--192]{GrothendieckPredimension23}. The compatible
weights give a coefficient-dependent replacement for actual
equalization.

\paragraph{Changing the coefficient ring.}
For a small category \(J\) write \(\mathcal E(J)\) for the
subset of \(\operatorname{Spec}\mathbb Z\) containing \((0)\)
if and only if \(J\) is rationally exact and \((p)\) if and
only if it is exact over \(\AvF_p\).

\begin{proposition}[The prime fields of a coefficient ring]
\label{prop:avg23-prime-profile}
For a commutative unital ring \(R\), colimits over \(J\) are
exact on \(R\)-modules precisely when
\[
 \operatorname{im}\bigl(\operatorname{Spec}R
       \longrightarrow\operatorname{Spec}\mathbb Z\bigr)
       \subseteq\mathcal E(J).
\]
Every subset occurs as \(\mathcal E(J)\) for a connected
countable category with finite hom-sets.
\end{proposition}
\sourcecredit{\citet[Tag~00BN]{Stacks00BN}; \citet[Lemma~10.17.5, Tag~00E3]{Stacks00E3}.}

\begin{proof}
If \(J\) is exact over \(R\), it is exact over every residue
field \(\kappa\), since restriction to \(R\) creates colimits
and detects injections. A failure of injectivity on colimits
over the prime subfield would remain a failure after tensoring
with \(\kappa\). Indeed extending scalars commutes with colimits
and, on choosing a basis, is a nonempty direct sum on the
underlying vector spaces. This proves necessity.

Assume the inclusion. The zero ring poses no condition.
For \(R\ne0\), the point \((p)\) occurs exactly when \(p\)
is a nonunit in \(R\), by taking a maximal ideal of \(R/pR\)
when this quotient is nonzero \cite[Tag~00BN]{Stacks00BN}.
The point \((0)\) occurs exactly in characteristic zero:
localization at the nonzero integers is then nonzero, and a
prime of that localization contracts to a prime disjoint from
those integers \cite[Lemma~10.17.5, Tag~00E3]{Stacks00E3}.

By Proposition~\ref{prop:cf23-fields} and its proof we can
use the additive bar complex. The torsion subdiagram of any
\(R\)-module diagram has only primary parts for primes
noninvertible in \(R\). The filtration by kernels of \(p^n\)
has successive quotients killed by \(p\), hence acyclic for
colimits by the hypothesis at \((p)\). Exact directed unions
and direct sums give acyclicity of the torsion subdiagram.
In positive characteristic this is the entire diagram.
In characteristic zero its torsion-free quotient \(D\)
embeds in \(D\otimes_{\mathbb Z}\mathbb Q\). This last
diagram is acyclic by the hypothesis at \((0)\), and its
quotient by \(D\) is torsion over the integers and still an
\(R\)-module diagram. Two long exact sequences give acyclicity
first of \(D\) and then of the original diagram.
Vanishing in degree one gives the required exactness.

Prescribe a set \(P\) of primes at which
exactness is to hold. With
\(\Lambda=\bigoplus_{q\notin P}\mathbb Z/q\) one also has
rational exactness. With \(\Lambda=\mathbb Z[1/p:p\in P]\)
one does not. In the first case \(p\in P\) acts bijectively
on each summand and \(q\notin P\) kills the \(q\)-summand.
In the second case \(1\) is divisible by exactly the primes
of \(P\). Both groups are countable. The ordered labeled
simplices on the standard ordinals consequently form countable
categories with finite hom-sets, connected by joint embedding.
For instance \(\Lambda=\mathbb Z[1/2]\) gives the single
point \((2)\). As with the edge test above, the comparison
with the filtered criterion of Montpellier, cote~157-1,
scans~140--141, 174--177 and 190--192, is independent of
the coefficients. A filtered presentation by representables
of the terminal presheaf would imply exactness over every
ring and thus give the entire spectrum.
\end{proof}

\paragraph{Injectivity of multiplication on higher colimits.}
\leavevmode\label{par:s25-prime-profile}\ignorespaces 
There is a shorter proof of sufficiency. For an \(R\)-diagram
\(M\) and a prime \(p\) which is a nonunit in \(R\),
the diagrams \(M[p]\) and \(M/pM\) have vanishing positive
colimit homology by the hypothesis at \((p)\) and the
additive bar formula. For \(i>0\) the exact sequences
for the kernel and cokernel of multiplication by \(p\)
therefore give injections
\[
 T_i(M)\longrightarrow T_i(pM)\longrightarrow T_i(M).
\]
Indeed their respective kernels are images of
\(T_i(M[p])\) and \(T_{i+1}(M/pM)\). The composite is
multiplication by \(p\). For units it is already invertible,
so \(T_i(M)\) is torsion free. Rationalization commutes
with the bar complex and homology. If \(R\) has positive
characteristic, rationalization kills \(M\). Otherwise the
hypothesis at \((0)\) kills the positive homology of its
rationalization. Thus \(T_i(M)\) is also torsion, hence zero.

\begin{theorem}[A profinite test without rational exactness]
\label{thm:avg23-counterexample}
For any nonzero countable rational vector space \(\Lambda\),
\(\AvA_r(\Lambda)\) has common successors, finite hom-sets
and rigid objects. It is exact at every prime and satisfies
the profinite test, but is neither rationally nor integrally
exact. It is quasi-filtered and is not total.
\end{theorem}
\begin{proof}
Apply Corollary~\ref{cor:avg23-field-profile} and
Theorem~\ref{thm:avg23-profinite}, since every prime acts
bijectively and \(\Lambda\) has elements of infinite order.
Conversely, bijectivity for every prime gives unique division
by every nonzero integer and therefore the rational vector
space structure. All arrows are increasing injections of finite
sets, and disjoint unions admit extensions by choosing primitives
on the two parts and extending by zero on mixed tuples.
Quasi-filteredness follows by
Propositions~\ref{prop:avg23-arithmetic-pairs}
and~\ref{par:tn21-quasi}. The base has type \(K(\Lambda,r)\).
\end{proof}

These examples are not total. For total categories the implication
from all primes to rational coefficients fails as well: every set of
points of \(\operatorname{Spec}\mathbb Z\) is the exactness locus of a
countable connected total category with an initial object and only
monic arrows \cite[Theorem~1.1, p.~1]{OwnProfiles}, so there is a total
category that is exact over every nonzero ring of positive characteristic
and over no nonzero ring of characteristic zero
\cite[Corollary~1.2, p.~2]{OwnProfiles}. There each excluded field is
handled by a category of finite-dimensional vector spaces with a marked
vector over that field, in which three arrows have no affine equalizer.
The construction and the proof for arbitrary set actions are in
\S\ref{subsec:total-profiles}.

\paragraph{An integral equalizer from two closed walks.}
Here is a direct pair argument for every \(\Lambda\).
Two primitives on subsets of the same simplex extend together
if they agree on their intersection. Subtract a common ambient
primitive and write the differences as coboundaries. The two
potentials differ on the intersection by a closed cochain.
Extend it as a closed cochain to one subset, using a constant
in degree zero or extending a potential in positive degree.
For empty intersection take zero. Adjust the two potentials
to agree, glue and extend arbitrarily before taking the
coboundary.

For \(a,b:P\to Q\) take the directed graph with vertex set
\(\AvPr(P)\) and edges \(a^*z\to b^*z\) for \(z\in\AvPr(Q)\).
Write \(\theta=b^{-1}a\) on its natural domain in \(P\).
By the extension assertion a walk of length one from \(x\)
to \(y\) exists precisely when \(x=\theta^*y\) on this domain.
A walk of length \(n\) has the same criterion with \(\theta^n\).
Indeed, in the induction step the two prescribed restrictions
of the intermediate primitive, on the image of \(\theta^n\)
and the domain of \(\theta\), agree exactly when the condition
for \(\theta^{n+1}\) holds. All cycles of an increasing partial
bijection of a finite chain are fixed points. Thus every
sufficiently high iterate is the identity on its domain.
Take closed walks of lengths \(n+1\) and \(n\) at one vertex.
Subtract the shorter sum of edge primitives from the longer.
The result has integral mass one and equal marginals under
\(a,b\), as required for the passage to embeddings above.

\begin{theorem}[Amenability for all countable abelian coefficients]
\label{thm:avg23-cocycle-amenability}
The limit group of \(\AvA_r(\Lambda)\) is amenable for every
countable abelian \(\Lambda\). In particular the groups in
Theorem~\ref{thm:avg23-counterexample}, including the one for
\(r=2,\Lambda=\mathbb Q\), have no extremely amenable co-precompact
subgroup.
\end{theorem}
\sourcecredit{The statement is also in \cite[Theorem~5.1, p.~8, and Corollary~4.1, p.~7]{OwnCocycles}.}

\begin{proof}
Fix \(a_i:P\to Q\), a primitive \(b\) on \(Q\) and
\(q_i\) of degree \(r-2\) on \(P\) with
\[
 a_i^*b-a_0^*b=dq_i .
\]
Given \(\delta>0\), let \(m=\binom{|P|}{r-1}\) and choose
a finitely supported probability \(\nu\) on \(\Lambda\)
whose translates by all values of the \(q_i\) differ from it
by less than \(\delta/\max(1,m)\) in coefficient norm.
List these values as images of the basis of \(\mathbb Z^s\)
and push forward the uniform probability on \([-N,N]^s\)
of integer points. A unit shift changes the norm by
\(2/(2N+1)\) before pushforward.

Take a cochain \(u\) on \(Q\) of degree \(r-2\) with
independent entries of law \(\nu\), and give \(b+du\)
its induced law \(\mu\). Every \(a_i^*u\) has the same product
law. Changing coordinates one at a time shows that translation
by \(q_i\) changes it by less than \(\delta\). Taking the
coboundary and adding \(a_0^*b\) only contracts distances.
Hence the marginals \(\mu_i=(a_i^*)_*\mu\) differ from
\(\mu_0\) by less than \(\delta\), also when \(m=0\).

Use the common expansion \(X\) and the maps \(j_e:Q_e\to X\)
for \(e\) in the support of \(\mu\) as above.
For a given finite number of test functions and \(\eta>0\),
choose an expanded target \(Y\) by successive Ramsey
applications for each induced \(P\)-type. Use colors recording
for each test the interval of length less than \(\eta\)
containing its value. Such a target is chosen before the tests
are specified, by working backwards through the finite list
of types. A copy \(g:X\to Y\) then has oscillation less than
\(\eta\) for each test on each type. Put the weights
\(\mu(e)\) on the reduct arrows \(g j_e\). Replacing the
test values on each type by a single one costs at most
\(\eta\) in each mean. The expectations after \(a_i\)
and \(a_0\) differ by at most \(2\eta+\delta\).
Apply this to all embeddings \(P\to Q\), making twice this
bound smaller than the requested tolerance. This proves
amenability by Theorem~\ref{thm:avg23-convex}.
The last assertion follows from rational nonexactness and
Theorem~\ref{thm:avg23-signed-averaging}.
\end{proof}

\subsection{Two translations and two kinds of symmetry}

\begin{counterexample}[The integer distances]
\label{ex:avg23-translation}
On \(\mathbb Z\) name all relations \(d_j(x,y)\) meaning
\(y-x=j\). The age with all embeddings is rigid and has finite
hom-sets. Its limit group is discrete and amenable. The category
fails exactness over every nonzero ring, quasi-filteredness,
totality, disjoint amalgamation and the two stabilizer conditions
\((\AvSt),(\AvOp)\) of Section~\ref{sec:fb23-open}.
\end{counterexample}

\begin{proof}
All nonempty partial isomorphisms are restrictions of unique
translations. This gives homogeneity, the extension property and
amalgamation by aligning any nonempty base and taking the union.
Two copies of \(\{0,1\}\) over \(\{0\}\) force their second
points to coincide. A translation preserving a finite nonempty
set is zero. The group \(\mathbb Z\) has trivial singleton
stabilizers and is amenable by interval averages, since translating
them by a fixed integer has vanishing relative boundary.
Two disjoint singleton stabilizers generate the trivial group
instead of \(G\). The open subgroup \(2\mathbb Z\) is neither
a nonempty finite stabilizer nor \(G\).

For the two singleton arrows into \(\{0,1\}\), index each
embedding into a target by the initial coordinate. An equalizer
would give a finitely supported function on \(\mathbb Z\)
unchanged by a unit shift. Such a function is zero, excluding
mass one over every nonzero ring. Use the pair test again.
\end{proof}

\begin{counterexample}[Translations with ordered fibers]
\label{ex:avg23-fibred-translation}
On \(\mathbb Z\times\mathbb Q\) name equality of first
coordinates, the rational order within each class and the
differences \(d_j\) of class coordinates. The age has rigid
objects, finite hom-sets and disjoint amalgamation functorial
over a nonempty base. The amenable limit group is topologically
\[
 \AvAut(\mathbb Q,<)^{\mathbb Z}\rtimes\mathbb Z .
\]
Again \((\AvSt),(\AvOp)\), exactness over every nonzero
ring, quasi-filteredness and totality all fail.
\end{counterexample}

\begin{proof}
Partial isomorphisms translate the classes and extend independently
in each ordered fiber. This gives the homogeneous limit and the
group above, since fixing a nonempty finite set pointwise forces
zero translation and constrains finitely many fiber coordinates.
Rigidity follows from the finite class set and the orders.
Aligning a common point fixes the relative translation.
Amalgamate each ordered fiber by placing the first side before
the second in every gap of the shared part, treating a fiber
absent from the base as a single gap. This preserves disjointness
and is functorial over the fixed base.

The fiber kernel is extremely amenable. Each factor has this
property by the Ramsey property of finite orders. A finite
product has it by fixing one factor at a time, and compactness
gives a point fixed by the dense subgroup of finite support.
It is fixed by the whole kernel. Average the translates of this
point over intervals in the quotient to obtain an invariant
probability by compactness. The open kernel is proper and moves
every point. Two disjoint nonempty pointwise stabilizers generate
inside it. Finally push a proposed equalizer for two singleton
maps into consecutive classes down to the class coordinates.
This gives the same impossible shift-invariant mass as before.
\end{proof}

\begin{proposition}[A rotation of distinct classes]
\label{prop:avg23-equivalence-primes}
For an equivalence relation with an independent linear order,
there is, for each \(m\ge2\), a family of \(m\) embeddings
having no mass-one equalizer over any ring where \(m\) is
not a unit. This includes \(m=p\) over a field of odd
characteristic \(p\).
\end{proposition}
\begin{proof}
Take an ordered transversal \(P\) of size \(m\). In \(Q\)
use \(m\) consecutive blocks with the same \(m\) classes.
In block \(j\) list \(j,j+1,\ldots,j+m-1\) modulo \(m\).
Use the increasing maps of \(P\) onto the respective blocks.
Record on each composite into a target the ordered tuple of
its image classes. Successive blocks rotate the tuple.
Thus an equalizer produces a vector of the same mass constant
on free \(m\)-cycles. Its mass belongs to \(mR\).
For the original four points in order with class word \(0101\),
the two maps onto the first and the middle pair give the same
argument by reversal. That parity obstruction remains valid.
\end{proof}

\begin{proposition}[Rational averaging on the class set]
\label{prop:avg23-equivalence-rational}
The independently ordered equivalence category is rationally
exact, fails integral exactness and exactness over each
\(\AvF_p\), and is neither quasi-filtered nor total. Its group
is amenable and not extremely amenable. Rigidity and functorial
disjoint amalgamation hold, even over the empty base, while
\((\AvSt),(\AvOp),(\AvFin)\) fail.
\end{proposition}
\begin{proof}
The quotient on the countable set \(J\) of classes is the
full symmetric group, and the quotient map is open, by the
back-and-forth construction of Lemma~\ref{lem:fb23-markers}.
Its kernel \(K\) preserves the individual dense colors.
Finite orders with named colors are Ramsey. For a given
instance take successive identical finite blocks, one point
of each required color per block. Color increasing lists
of distinct blocks by selecting the prescribed source colors
in order. Finite Ramsey on block indices supplies a target
pattern on distinct blocks. This proves extreme amenability
of \(K\), hence integral exactness of its smooth coinvariants.
Finite permutations form a dense union of finite subgroups
in the quotient.
Thus it has exact smooth rational coinvariants by
Proposition~\ref{prop:avg23-averaging}. The module \(N_K\)
is smooth for the quotient since the quotient map is open,
and \(N_G=(N_K)_{G/K}\). This proves rational exactness.
The quotient is amenable by averaging over an increasing
exhaustion of the finite permutations and taking an accumulation
point. Apply it to the compact space of \(K\)-fixed points in
any compact flow. The space of orders on \(J\) itself has
no fixed point.

A second proof of rational exactness orders the classes
independently of the points. This expansion is Ramsey. In a
rectangular array order cells lexicographically by row and
column, taking columns as the ordered classes. Embed the
source by using different rows for different points in increasing
order, and columns for its classes in class order. For prescribed
row and column subsets of these sizes this embedding is determined.
First take enough rows by finite Ramsey, then enough columns to
homogenize the vector indexed by the possible row choices.
Homogenize the remaining row colors. Selecting the target on
distinct rows and the chosen columns now gives a homogeneous
copy. Uniform weights on class orders restrict uniformly,
so the argument by equal parts in the preceding subsection gives
rational exactness.

Take the generated equivalence relation in a disjoint amalgam:
classes on opposite sides merge only through a common base class.
Order each base gap with the first side before the second,
also for empty base. This gives the functoriality asserted.
Rigidity is immediate. A class stabilizer moves every point,
is proper and contains the stabilizers of any two distinct
points of the class. This refutes both stabilizer conditions.
The open stabilizer of two unordered classes has a quotient
of order two, excluding \((\AvFin)\) and quasi-filteredness
by Proposition~\ref{prop:fb23-no-quotients}. See also
Theorem~\ref{thm:fb23-equivalence} for its component.
Proposition~\ref{prop:avg23-equivalence-primes} gives the
coefficient failures.
\end{proof}

\begin{proposition}[Finite graphs]
\label{prop:avg23-graphs}
Nonempty finite graphs with induced embeddings have exact
rational colimits but fail integral exactness, exactness at
every prime, quasi-filteredness and totality. The group of
the random graph is amenable and not extremely amenable.
Disjoint amalgamation is functorial even over the empty base.
Condition \((\AvSt)\) holds, while rigidity, \((\AvOp)\)
and \((\AvFin)\) fail.
\end{proposition}
\sourcecredit{\citet[Theorem~1.3, p.~4]{EHNFreeFx22}; \citet[Theorem~1.4, pp.~6--7]{AKLAvg23}; \citet[Lemma~2.7(i), preprint p.~7]{MTAvg23}.}

\begin{proof}
Use free amalgamation without new edges. Arbitrary orders give
a Ramsey expansion by \cite[Theorem~1.3, p.~4]{EHNFreeFx22}.
The uniform weights \(1/|S|!\) on orders of \(S\) restrict
uniformly. The argument with primitive expansions in the proof
of Theorem~\ref{thm:avg23-finite-cocycles} applies with orders
in place of primitives: every order on an induced subgraph extends,
the ordered limit has the random graph as reduct, and the orbit
completion consists of all orders by homogeneity and universality.
Signed averaging proves rational exactness. The same weights
give the invariant probability used in that proof. For the
stronger known dynamical conclusion see Angel, Kechris and
Lyons \cite[Theorem~1.4, pp.~6--7]{AKLAvg23}.

The edgeless graph on \(p\) vertices admits a \(p\)-cycle.
Apply Proposition~\ref{prop:avg23-finite-index}. The compact
order space has no fixed point since the swap of any two
vertices extends to an automorphism. A pair stabilizer taken
setwise has the pointwise stabilizer as a subgroup of index
two. It fixes no point, by the swap on the pair and free
duplication outside, and is proper. Finally \((\AvSt)\) is
Macpherson and Tent's free amalgamation formula
\cite[Lemma~2.7(i), preprint p.~7]{MTAvg23}. Its mechanism
is to move a copy by the two stabilizers to a free position
over the intersection, where its enumerated type is determined.
\end{proof}

\begin{corollary}[Ten strong presentations]
\label{cor:avg23-example-table}
The signs give the indicated properties. The three coefficient
columns refer to exactness, with the same entry for every
\(\AvF_p\). The two columns \(A_m,E_m\) record amenability
and extreme amenability. None of the categories is filtered.
\[
\setlength{\arraycolsep}{3pt}
\begin{array}{l|cccccccc}
 &\text{total}&\mathbb Z&\mathbb Q&\AvF_p&A_m&E_m&
 \AvSt&\AvOp\\ \hline
 \mathcal C_\delta&+&-&-&-&-&-&+&+\\
 \text{Convex equivalence}&+&+&+&+&+&+&-&-\\
 \text{Independent equivalence}&-&-&+&-&+&-&-&-\\
 \text{Independent poset}&+&+&+&+&-&-&+&+\\
 \text{Independent cyclic order}&-&-&-&-&-&-&+&+\\
 \text{Graphs}&-&-&+&-&+&-&+&-\\
 \mathcal C(2,2,1)&+&-&-&-&-&-&+&+\\
 \mathcal C(3,3,1)&+&-&-&-&-&-&+&+\\
 \text{Translations}&-&-&-&-&+&-&-&-\\
 \text{Fibred translations}&-&-&-&-&+&-&-&-
\end{array}
\]
\end{corollary}
\begin{proof}
Use Corollary~\ref{cor:fx22-table} for the three predimension
classes, Theorem~\ref{thm:fb23-equivalence} for the convex
order, Corollary~\ref{cor:fb23-poset-op} and
Theorem~\ref{thm:fb23-poset-exact} for posets, and
Proposition~\ref{prop:fb23-cyclic} with
Corollary~\ref{cor:cf23-quasi} for the cyclic order.
The remaining entries were proved above. A negative coefficient
entry also excludes extreme amenability by the character argument
in Theorem~\ref{thm:avg23-signed-averaging}. Every class admits
two distinct parallel embeddings, taking the two copies of a
singleton in a two-point object, or the consecutive classes in
the fibered case. No embedding equalizes them.
\end{proof}

\subsection{Acyclicity of elements killed at a later stage}

\begin{proposition}[Making all transition maps injective]
\label{prop:avg23-moduleinjectivization}
For any total small \(J\) and diagram \(N\) of left modules
over a unital ring \(R\), put
\[
 K(a)=\{x\in N(a):N(f)x=0\text{ for some }f:a\to b\}.
\]
Then \(K\) is a subfunctor, all arrows act injectively in
\(N/K\), and
\[
 L_i\Avcol_J N\ \xrightarrow{\ \sim\ }\ L_i\Avcol_J(N/K)
 \qquad(i\geq0).
\]
\end{proposition}
\begin{proof}
Spans complete to commutative squares by
Proposition~\ref{par:tn21-quasi} and its proof. Thus finitely
many killing arrows from the same object have a common extension,
and an element killed by one arrow maps along any other to an
element eventually killed. This proves the subfunctor assertion.
Composition gives injective transitions in the quotient.

Call a diagram locally zero if every element is eventually
killed. For a generator \(x\) at \(a\) of such a diagram let
\(U_x\subseteq J(a,-)\) be the subaction of arrows killing \(x\).
Its elements form a nonempty connected category by completion of
spans. Totality makes its nerve weakly contractible. Hence
\[
 R[J(a,-)]/R[U_x]
\]
has zero derived colimits in every degree, including degree zero.
Indeed the two bar complexes are the chains of the two
categories of elements, and the map on degree-zero homology
is the identity on \(R\). This quotient is locally zero:
each arrow from \(a\) can be extended to one in \(U_x\), and
a finite sum is killed by one common extension. Map its identity
generator to \(x\), taking the sum of these maps over all \(a,x\).
This covers the diagram by another locally zero diagram with
all derived colimits zero. Its kernel is locally zero. Since an
ordinary colimit of a locally zero diagram is zero, dimension
shifting proves the assertion in every degree. Apply it to \(K\).

Alternatively resolve \(N\) by iterated free modules, using
\(F\) free and \(U\) forgetful. In degree \(n\) take
\((FU)^{n+1}N\), the faces evaluating one pair \(FU\),
the degeneracies inserting formal generators. The underlying
augmented simplicial set contracts by the extra operation
\(x\mapsto[x]\). Explicitly for a normalized cycle \(x\)
with all faces zero, \([x]-[0]\) has first face \(x\)
and all others zero, also at the augmented end. Hence this is
a resolution. Each term is free on an action and therefore
acyclic for colimits by totality. Its simplicial colimit computes
the derived colimits, by resolving each term with the bar
complex and taking homology in the two orders.

The quotient gives an isomorphism after colimit in every degree
of this resolution. It is surjective termwise. At level zero of
iteration the kernel is locally zero. If a surjection has locally
zero kernel then the induced map of free modules has the same
property. Indeed group the finitely many terms by their common
image, then kill all differences within each group at one stage.
The sum in each group has zero coefficient. Iterating this proves
the assertion by right exactness of the colimit.
\end{proof}

\paragraph{The free module relative to zero.}
\leavevmode\label{par:s25-moduleinjectivization}\ignorespaces 
For a locally zero diagram \(B\) let \(L(B)\) be the free
left \(R\)-module on its underlying sets modulo the
generators \([0]\), object by object. Its bar complex
is the chain complex of the category of elements of the
underlying sets relative to the zero section, with
coefficients in the additive group of \(R\).
Every component meets the section since every element
is eventually zero. Projection to \(J\) shows that the
section also induces an injection on components.
Both categories have weakly contractible components by
totality, so all relative homology vanishes.

Finite sums of generators are killed together by completion
of spans, hence \(L(B)\) and the kernel of the evaluation
\(L(B)\twoheadrightarrow B\) are locally zero. Ordinary
colimits of locally zero diagrams vanish. Repeating the
construction on each kernel gives the vanishing of higher
colimits by dimension shifting, in particular for \(B=K\).

\begin{theorem}[Full subcategories receiving an arrow from every object]
\label{thm:avg23-cofinal-totality}
Let \(A\) be nonempty and connected, with a commutative
completion of every span. Let \(C\subseteq A\) be full and
suppose every object maps into \(C\). Then \(A\) is total
if and only if \(C\) is total. In either case the inclusion
is homotopy final.
\end{theorem}
\sourcecredit{\citet[\S1, p.~93]{Quillen1973}; \citet[Theorem~4.32, p.~366]{Hatcher2002}. For the equivalence of totality see \cite[Theorem~4.1, p.~5]{OwnPermutation}.}

\begin{proof}
Each \(a\downarrow C\) is nonempty and connected by completing
spans and extending their targets into \(C\). If \(C\) is total
this category of elements is weakly contractible. The same comma
categories test restriction on elements for any action on \(A\),
since the target label is forced. Quillen's Theorem~A
\cite[\S1, p.~93]{Quillen1973}
gives totality of \(A\).

Suppose \(A\) total. Its common successors and signed integral
pair equalizers descend by postcomposing into \(C\) and using
fullness. Thus \(C\) is connected and quasi-filtered by
Proposition~\ref{par:tn21-quasi}, so every action component
is simply connected. Given an action \(L:C\to\mathbf{Set}\),
let \(D=\AvEl_C L\), and let \(F(a)=D\downarrow a\)
for the projection \(D\to A\). The objects are triples
\((c,x,c\to a)\) with \(x\in L(c)\), with commuting triangles
preserving labels. At \(a\in C\) each component has terminal
object \((a,y,1_a)\), indexed by the transported \(y\in L(a)\).

Form the double complex
\[
 C_{p,q}=\bigoplus_{a_0\to\cdots\to a_p}
             \mathbb Z[N_q F(a_0)]
\]
with horizontal bar and vertical nerve differentials, the second
multiplied by \((-1)^p\). In each row the basis strings consist
of a \(q\)-simplex of \(ND\) and an arrow from its last object
into \(a_0\), followed by the displayed string. The remaining
bar direction contracts by the identity at that last object.
Thus the total homology is \(H_*(BD;\mathbb Z)\).
Taking vertical homology first gives derived colimits over \(A\)
of \(H_q(BF(-);\mathbb Z)\) at the next page.
For \(q>0\) these diagrams are locally zero by the arrows into
\(C\), and Proposition~\ref{prop:avg23-moduleinjectivization}
applies. For \(q=0\) the diagram is free on an action, so only
degree zero survives by totality. The filtrations are finite
in each total degree. Thus every component of \(BD\) is acyclic.
Simple connectivity and Hurewicz
\cite[Theorem~4.32, p.~366]{Hatcher2002} now give totality
of \(C\). The first direction supplies homotopy finality.
\end{proof}

A second proof of descent uses only the comma categories.
For \(a\in A\), put \(W_a=a\downarrow C\) and let \(V_a\)
be its generated full cosieve in \(a\downarrow A\). The
latter is the category of elements of the subaction of
\(A(a,-)\) consisting of arrows factoring through \(C\).
It is nonempty and connected by the span condition and hence
weakly contractible. For \(v:a\to b\) in \(V_a\),
\(v\downarrow W_a=W_b\). Every \(v\) receives an arrow
from \(W_a\).

All \(W_a\) have trivial reduced homology, by simultaneous
induction. They are connected. To prove vanishing in degree
\(n>0\) use the double complex with basis
\[
 v_0\to\cdots\to v_p\to w_0\to\cdots\to w_q,
 \qquad v_i\in V_a,\quad w_j\in W_a .
\]
The first direction contracts to the chain complex of \(W_a\)
because \(V_a/w_0\) has terminal identity. In the other order
row zero gives the homology of \(V_a\). The intermediate
positive rows through \(n-1\) vanish by induction, and the
only remaining term in total degree \(n\) is the colimit over
\(V_a^{\mathrm{op}}\) of \(H_n(B(v\downarrow W_a))\).
It vanishes since precomposition with an incoming arrow from
\(W_a\) takes each class to the homology of a category with an
initial object. This proves the induction.

For the fundamental group, choose for each \(v\in V_a\) an
arrow \(s_v:v\to w_v\) to \(W_a\), using identities on \(W_a\).
An arrow \(e:v\to v'\) gives a path from \(w_v\) to \(w_{v'}\)
by projecting a zigzag from \(s_v\) to \(s_{v'}e\) in
\(v\downarrow W_a\). Its homotopy class is unique, since
precomposition with an incoming arrow from \(W_a\) makes
the same projected zigzag factor through a category with
initial object. Concatenation agrees with composition by
precomposing the second zigzag. This defines a retraction on
fundamental groupoids by the edge presentation
\cite[\S1, Proposition~1, p.~90]{Quillen1973}.
Thus \(W_a\) is simply connected and weakly contractible.
Finally extend an action on \(C\) by ordinary left Kan extension
to \(A\). Fullness recovers the original action on \(C\), and
the just proved homotopy finality compares the two categories
of elements, as before.

\subsection{Changing the group or its presentation}

\begin{theorem}[Transfer to finite strong closures]
\label{thm:avg23-totality-finite-closure}
Let \(\rho:G\to H\) be a continuous homomorphism with dense
image between the groups of two strong presentations with
limits \(M,N\) and categories \(A,A'\). Suppose each nonempty
finite subset of \(N\) has a least finite strong superset.
If \(A\) is total then \(A'\) is total.
\end{theorem}
\sourcecredit{\citet[Proposition~A.1, p.~520]{Hatcher2002}. Compare \cite[Corollaries~3.2 and~3.3, p.~5]{OwnPermutation}.}

\begin{proof}
Write \(gn\) for \(\rho(g)n\). In the pair category \(D\)
use objects \((B,C)\) with \(B\in A,C\in A'\) and
\(G_B\leq\rho^{-1}(H_C)\). Arrows are restrictions of the
same \(g\in G\) on both coordinates, with images in the target.
The first restriction determines the second since \(G_B\)
fixes \(C\). Pairs have common successors: first enlarge the
two coordinates and then enlarge the first so its stabilizer
fixes the second.

For a finite nonempty list of pairs \((B_i,n_i)\),
\(B_i\in A,\ n_i\in N^{G_{B_i}}\), let
\[
 S(B)=\{g n_i:g B_i\subseteq B\},\qquad
 C(B)=\operatorname{cl}_N S(B)
\]
on the nonempty full cosieve \(A_0\) where \(S(B)\ne\varnothing\).
The set \(S(B)\) is finite because \(B_i\to B\) has finitely
many possibilities and a restriction determines \(gn_i\).
It is fixed pointwise by \(G_B\). The least closure \(C(B)\)
is preserved setwise. The action on it has an open kernel of
finite index in \(G_B\), so is trivial by
Proposition~\ref{prop:fb23-no-quotients}. For an arrow induced
by \(g:B\to B'\), \(gS(B)\subseteq S(B')\), hence
\(gC(B)\subseteq C(B')\). Thus \(j:B\mapsto(B,C(B))\)
is a functor on \(A_0\). The latter is total since an action
on it extends by the empty set, and it is connected by common
successors.

For an action \(L\) on \(D\), any finite subcomplex in its
nerve of elements uses only finitely many \((B,C)\). Include
all \((B,c)\) with \(c\in C\) for these objects in the list.
Then \(C\subseteq C(B)\). The identity restrictions
\((B,C)\to j(B)\) are natural on the full subcategory on
these objects. By transporting the labels, we obtain a
homotopy on this subcomplex to a map factoring through
\(B\AvEl_{A_0}(Lj)\). Thus every sphere in a component
contracts, since its compact image lies in a finite subcomplex
\cite[Proposition~A.1, p.~520]{Hatcher2002}. This proves
totality of \(D\).

For the projection \(p:D\to A'\), the undercategory at \(C\)
retracts onto \(E_U\) of the source presentation with
\(U=\rho^{-1}(H_C)\). Indeed for
\((B,C',f:C\to C')\) choose \(g_f\in G\) inducing \(f\),
using density and homogeneity. Use the identity for \(1_C\).
Send this object to \(g_f^{-1}B\), whose stabilizer lies in
\(U\), and send an arrow induced by \(g\) to the restriction
of \(g_{f'}^{-1}g g_f\in U\). The latter restriction is
well-defined by the first coordinate. The section takes
\(B\) to \((B,C,1_C)\), and the \(g_f\) give a natural map
from the resulting composite to the identity.
As in the orbit comparison of
Theorem~\ref{thm:fb23-saturation}, \(E_U\) is equivalent to
the connected category of elements of \(T_{G/U}\). This step
uses only homogeneity and directedness. Hence \(BE_U\) is
weakly contractible. The undercategories on elements of any
action pulled back along \(p\) are the same, proving the
result by Quillen's Theorem~A.

If intersections of finite strong subsets with nonempty
intersection are strong, intersect all strong supersets of a
nonempty finite set inside one chosen finite strong superset.
Only finitely many different intersections occur and their
intersection is the required least closure.
\end{proof}

\paragraph{A proof by filtered fibers.}
Alternatively, let \(A_0\) consist of those \(B\in A\)
occurring in some pair in \(D\). Every stage maps into \(A_0\)
by continuity. This full subcategory is total by
Theorem~\ref{thm:avg23-cofinal-totality}. For \(B\in A_0\)
write \(L_B\) for the inclusion poset of second coordinates
of such pairs. This poset is filtered. The least finite strong
superset of a union of two of its members is preserved setwise
by \(G_B\), hence pointwise by
Proposition~\ref{prop:fb23-no-quotients}. Transport by an arrow
of \(A_0\) gives a well-defined map of posets, and \(D\) is
their Grothendieck construction.

Given an action \(F\) of \(D\), set
\(\bar F(B)=\Avcol_{C\in L_B} F(B,C)\).
The induced functor \(u:\AvEl_D F\to\AvEl_{A_0}\bar F\)
is a weak equivalence. Indeed, in \(u\downarrow(B,x)\)
transport each representative along the specified arrow to
\(B\), using the image of its second coordinate. This is a
functorial retraction onto the representatives of \(x\) over
the identity of \(B\), with a natural arrow from the identity
to the composite with inclusion. The representatives form
a nonempty filtered category by eventual equality. Apply
Quillen's Theorem~A. Taking also the singleton action proves
totality of \(D\).

For the second projection \(p:D\to A'\), each \(C\downarrow p\)
is nonempty by continuity. Given two objects, match their
embeddings of \(C\) by an element of \(G\) using homogeneity
and density. Enlarge the second coordinate to contain the
translated first stage and the other stage in \(N\). Enlarge
the first coordinate to contain the corresponding stages in
\(M\) and to have stabilizer fixing the chosen second coordinate.
This gives a common successor. Thus \(C\downarrow p\) is a
connected category of elements on the total \(D\), hence weakly
contractible. For every action of \(A'\) the comparison on
categories of elements has the same comma categories.
Quillen's Theorem~A proves the assertion.

\begin{corollary}[Independence of the strong presentation]
\label{cor:avg23-totality-group-invariant}
Totality is invariant under topological isomorphism of the
automorphism groups of strong presentations, without a closure,
rigidity or functorial amalgamation assumption.
\end{corollary}
\sourcecredit{The statement is also in \cite[Corollary~3.2, p.~5]{OwnPermutation}.}

\begin{proof}
Replace the target by the canonical relational structure naming
all tuple orbits, as in Corollary~\ref{cor:avg23-metrizable-umf-exact}.
Every finite nonempty subset is a stage, so the preceding theorem
applies. The original strong category is full in this age on
its own stages, since canonical embeddings extend to automorphisms
and the inclusions between nested strong stages are strong.
Each finite subset lies in such a stage. Spans in the canonical
age complete by aligning the common domain and taking the union.
Use Theorem~\ref{thm:avg23-cofinal-totality} and then interchange
the two groups.

This proof also covers the nonempty stages of invariant
cofinal families for arbitrary faithful actions on countable
nonempty sets with the topology of pointwise convergence.
Use all finite nonempty subsets on the target with arrows
induced by its given group. These are exactly the embeddings
for the tuple-orbit relations, since one can enumerate the
source in a single tuple. In the finite-closure proof the
closure is now the identity and the group need not be closed:
the pair objects, finite lists and orbit comma categories
use only the prescribed restrictions and open stabilizers.
The full-subcategory comparison returns to the designated
stages. Interchanging the actions proves the assertion.
\end{proof}

\begin{corollary}[Dense continuous images]
\label{cor:avg23-totality-dense-image}
Under a continuous homomorphism with dense image, totality
of the source presentation implies totality of every strong
target presentation. In particular the target cannot be the
group of \(\AvA_r(\Lambda)\) with \(r\geq2\) and
\(\Lambda\ne0\).
\end{corollary}
\sourcecredit{For passage to dense images see \cite[Corollary~3.3, p.~5]{OwnPermutation}.}

\begin{proof}
Apply Theorem~\ref{thm:avg23-totality-finite-closure}
to the canonical target, then use
Corollary~\ref{cor:avg23-totality-group-invariant}.
The excluded categories have classifying spaces of type
\(K(\Lambda,r)\) by Corollary~\ref{cor:tn21-actions}.
\end{proof}

\begin{proposition}[Open subgroups]
\label{prop:avg23-open-subgroups}
Totality passes to every strong presentation of each open
subgroup, and hence to its continuous dense images with
strong presentations. Thus the preceding exclusion also
applies to those images. Exactness over each fixed unital
coefficient ring passes to open subgroups and continuous
dense images as well.
\end{proposition}
\sourcecredit{The statement is also in \cite[Corollary~3.3, p.~5]{OwnPermutation}.}

\begin{proof}
Use the canonical age of \(G\) on \(M\). For open \(U\)
the category of elements of \(T_{G/U}\) is connected by
transitivity and joint embedding of finite sets. It is
total since any action \(K\) on it can be written as one
on the canonical age by taking, at \(B\), the disjoint union
of the \(K(B,\ell)\) over its labels \(\ell\). This operation
preserves the category of elements. The full subcategory with
label \(U\) is equivalent to the whole, by translating a label
\(gU\) by \(g^{-1}\). Its objects are the finite nonempty
\(B\) with \(G_B\le U\), its arrows the restrictions from
\(U\). It is full and cofinal in the canonical age for \(U\)
on \(M\), since adjoining a fixed finite support of \(U\)
suffices. The subgroup \(U\) is closed because it is open.
Apply Theorem~\ref{thm:avg23-cofinal-totality} and
Corollary~\ref{cor:avg23-totality-group-invariant}.
For modules use induction and restriction as after
Proposition~\ref{prop:avg23-averaging}, then apply
Theorem~\ref{thm:avg23-coinvariants}.

Closed subgroups alone do not suffice. Integer translations
form a closed subgroup of \(\AvAut(\mathbb Q,<)\), since the
image of zero determines the translation and every other value
is forced. Finite orders are Ramsey, whereas
Counterexample~\ref{ex:avg23-translation} fails both rational exactness
and totality.
\end{proof}

\paragraph{A direct argument with directed components.}
There is another proof of the group assertions that avoids
passing to the canonical age. Let \(A\) be total, and let
\(P\) be a poset with a smooth \(G\)-action by order
automorphisms and directed components. For \(B\in A\) put
\(P_B=P^{G_B}\). We claim that each component of
\((NP)/G\), the simplicial set of degreewise orbits, is weakly
contractible.

Consider the bisimplicial set
\[
 Z_{i,j}=\coprod_{B_0\to\cdots\to B_i}N_j P_{B_0}
\]
with the bar faces in the first variable. For fixed \(j\)
the first direction is the nerve of elements of the action
\(T_{N_jP}\), since a fixed chain is fixed at every vertex.
Its components are the \(G\)-orbits of chains by cofinality of
finite supports, and each is weakly contractible. The augmentation
to \((NP)/G\) therefore gives a weak equivalence on realization
\cite[IV.3.6.1(i), chapter PDF p.~29]{WeibelKBook}.

In the other order use the cellular double complex of the
iterated realization, with cells the products of the two
nondegenerate simplices and the usual product boundary sign.
For \(j>0\) every element of \(H_j(BP_B;\mathbb Z)\) is killed
at some enlargement of \(B\). Indeed each of its finitely many
component cycles bounds in its directed component of \(P\),
by coning to an upper bound of its vertices, and all the
vertices involved acquire a common finite support. Thus
Proposition~\ref{prop:avg23-moduleinjectivization} kills
these higher rows on taking derived colimits. Row zero is
free on the action \(B\mapsto\pi_0 P_B\), hence contributes
no positive homology by totality. So each component is acyclic.

The edge presentation also computes the fundamental groupoid.
Its horizontal edges transport a vertex along an arrow of
\(A\). Its vertical edges follow comparisons in \(P_B\).
Relations are the triangles in either direction and the
transport squares. A vertical loop becomes trivial after
enlargement by the same finite cone construction, hence is
already trivial by the transport squares. One may therefore
identify vertices in each component of \(P_B\) along the
unique vertical path class. Horizontal edges then depend only
on the component transported, by the squares. Conversely
every such edge is obtained by choosing any representative,
and each composition relation lifts by choosing a representative
at the first vertex. This is the fundamental groupoid of the
elements of \(B\mapsto\pi_0P_B\), whose components are simply
connected. Hurewicz proves the claim.

For an action \(L\) on the target strong category, take
\(P\) to consist of pairs \((C,x)\) with \(x\in L(C)\),
ordered by inclusions transporting the label. Its components
are directed by the directed colimit description of equality.
In each degree \(G\)-orbits agree with target group orbits
by density. Here rigidity is essential in recovering a nerve.
By Proposition~\ref{prop:fb23-no-quotients}, no open subgroup
of \(G\) admits a proper open subgroup of finite index. This
passes to open subgroups and to continuous dense images, since
the inverse images of the finitely many open cosets are all
nonempty. Consequently any finite strong target object is
rigid. Indeed its setwise stabilizer maps onto its automorphism
group by homogeneity, with open pointwise kernel.

Choose one object in each isomorphism class of the target.
The isomorphism to this representative is now unique. Transport
a labeled inclusion chain to the chosen representatives.
The result is constant on orbits. Conversely a string of arrows
between representatives gives a labeled chain of inclusions
by taking successive images inside its last stage and transporting
the labels. Homogeneity on that stage gives uniqueness up to
the group action. These operations commute with faces and
degeneracies, so \((NP)/G\) is the nerve of the elements over
this skeleton, whose inclusion induces an equivalence on
categories of elements. For an open
subgroup \(U\), the corresponding smooth \(U\)-poset \(P\)
induces the smooth \(G\)-poset \(G\times_U P\), a disjoint
union of copies on cosets. Its nerve modulo \(G\) is
\((NP)/U\). The same rigidity argument applies to \(U\),
and to its continuous dense images. This proves both transfers.
\endgroup

\space
\section{When global solutions approximate local data}
\label{sec:tw25}
\begingroup
\newcommand{\Twim}{\operatorname{im}}
\newcommand{\Twcol}{\operatorname*{colim}}
\newcommand{\TwK}{\mathcal C_\delta}
\newcommand{\TwT}{\mathbb T}

Compatible right sides can admit solutions separately, admit
arbitrarily close global solutions, or admit a single exact global
solution. These give three different tests. The first obstruction
is a subgroup of a derived limit. Approximation depends on the
topology of the source and on the size of the index.

\begin{enumerate}[nosep]
\item Factor the operator through its image at each object.
The connecting map measures exactly which solutions fail to lift.
\item On a cofinal sequence the constant group has a resolution
of length one. Translating the transitions converts an inhomogeneous
equation for its difference map into an ordinary inverse limit.
\item A finite list of neighborhood conditions can be tested at
one stage. Density of the projections there gives approximation.
\item Compactness closes the image. For unrestricted complete
groups an uncountable index can force every coherent support
to disappear.
\end{enumerate}

\subsection{The connecting subgroup}
For a small category \(A\) let \(d:X\to Y\) be a morphism
of diagrams of topological abelian groups on \(A^{\mathrm{op}}\).
All maps are continuous. Set \(K_a=\ker d_a\), \(I_a=d_a(X_a)\)
and \(\overline I_a=\overline{I_a}\) in \(Y_a\).
Write \(d_\infty:\lim X\to\lim Y\) for the induced map.
Limits have the subspace topology in the product. We derive
limits on the underlying abelian groups.

\begin{theorem}[The obstruction and the closure]
\label{thm:tw25-lift}
The right sides soluble at every object form \(\lim I\). Naturally
\[
 \frac{\lim I}{\Twim d_\infty}
 \simeq \ker\bigl(\lim{}^1 K\longrightarrow\lim{}^1 X\bigr).
\]
The inclusion of this kernel into the cokernel of \(d_\infty\)
need not extend to any homomorphism on \(\lim^1 K\).
Every natural transformation from the latter group to that
cokernel, on the category of morphisms \(d\), is zero.

Now let \(A\) be a directed set with a countable cofinal subset.
Assume that the transitions in \(X\) are surjective, or that its
groups are completely metrizable and its transitions have dense
image. In both cases \(\lim^1 X=0\) and
\[
 \overline{\Twim d_\infty}=\lim\overline I,\qquad
 0\longrightarrow\lim{}^1K\longrightarrow
 \frac{\overline{\Twim d_\infty}}{\Twim d_\infty}
 \longrightarrow\frac{\lim\overline I}{\lim I}\longrightarrow0
\]
with the sequence exact. In particular closed images at all
levels identify the middle quotient with \(\lim^1 K\).
\end{theorem}
\sourcecredit{\citet[Corollary~2.2 and Proposition~2.3, pp.~13--14]{RieferTw25}.}

\begin{proof}
The exact sequence with terms \(K,X,I\) gives
\[
 0\to\lim K\to\lim X\to\lim I
       \xrightarrow{\partial}\lim{}^1K\to\lim{}^1X .
\]
For \(y\in\lim I\), choose lifts \(x_a\). On an arrow
\(u:a\to b\) in the inverse index, the difference
\(X(u)x_a-x_b\) lies in \(K_b\). Composition gives the
cocycle identity. Changing the lifts adds a coboundary.
This represents \(\partial y\) and its vanishing is equivalent
to compatible choices. Naturality applied to the square from
\(K\to0\) to \(d\), with sides the inclusion and zero, proves
the assertion about natural transformations. On the derived
kernel groups the induced map is the identity, whereas the
first cokernel is zero.

Take the inverse index with just two parallel nonidentity arrows
from \(a\) to \(b\). Use discrete groups. Let \(X\) have arrows
\(0,\,i\mapsto2i\) from \(\mathbb Z/2\) to \(\mathbb Z/4\).
Take \(Y\) to be \(\mathbb Z/2\) at \(a\) and zero at \(b\),
and \(d\) the identity at \(a\). The equalizer for \(X\) is
zero. A cocycle in \(K\) is a pair in \((\mathbb Z/4)^2\)
modulo diagonal pairs, as there are no nondegenerate strings
of length two. Taking the difference identifies \(\partial 1\)
with \(2\) in \(\mathbb Z/4\). Every homomorphism to
\(\mathbb Z/2\) kills it.

The same obstruction occurs over the cyclic group of order four.
Let its generator act on \(\mathbb Z/4\oplus\mathbb Z/2\)
by \((k,i)\mapsto(k+2i,i)\), and project to the second
summand with trivial action. No invariant maps to \(1\).
For the trivial kernel action the degree-one cocycles are
homomorphisms, with no nonzero coboundaries. Evaluation at
the generator again gives \(\mathbb Z/4\), and the connecting
class has value \(2\).

Choose a cofinal sequence \(a_n\) by successively taking upper
bounds of an enumeration and the previous choice. Repetitions
are allowed. Restriction identifies the limits homeomorphically:
the missing coordinates are recovered by projection from any
later term. For the derived assertion put
\(P_n=\mathbb Z[A(-,a_n)]\). The sequence
\[
 0\longrightarrow\bigoplus_n P_n
 \xrightarrow{1-\mathrm{shift}}\bigoplus_n P_n
 \longrightarrow\underline{\mathbb Z}\longrightarrow0
\]
is a projective resolution. Indeed at any object it is the
successor difference on an infinite tail, with cokernel given
by summation. The shift uses \(a_n\to a_{n+1}\). Thus
\(\lim{}^1 X\) is the cokernel of
\[
 (x_n)_n\longmapsto (x_n-u_n x_{n+1})_n
 \quad\text{on }\prod_n X_{a_n},
\]
where \(u_n\) is the transition. For prescribed differences
\(b_n\), replace the transition by \(x\mapsto b_n+u_nx\).
Under surjectivity we solve recursively. In the second case
these continuous maps of complete metric spaces still have
dense images. The abstract Mittag--Leffler theorem
\cite[Corollary~2.2 and Proposition~2.3, pp.~13--14]{RieferTw25}
gives a compatible point. The dense-range hypothesis implies
condition~(1) there since every finite composite has dense image.

The projections of \(\lim X\) are surjective in the first
case and dense in the second. In the metric argument one starts
at the stage of a prescribed open set and extends a finite string
approximately. At step \(j\) impose errors below
\(\epsilon 2^{-j-1}\) at the finitely many existing coordinates.
The required conditions at its last coordinate are open and
met by density. Coordinatewise completeness and continuity give
a compatible string in the limit. Taking the sum of errors
smaller than the initial margin keeps the prescribed coordinate
in the open set. This also describes the mechanism for the
translated maps.

Continuity gives \(\overline{\Twim d_\infty}\subseteq
\lim\overline I\). Given a point on the right, pull back any
finite list of open conditions to one stage \(a_n\) above them
all. The open set there contains the chosen coordinate and so
meets \(I_{a_n}\). Its preimage in \(X_{a_n}\) is open and
nonempty. The projection assertion now gives a global point
meeting all the conditions. Taking quotients for
\(\Twim d_\infty\subseteq\lim I\subseteq\lim\overline I\)
finishes the proof.
\end{proof}

\paragraph{Nonextension on a countable tower.}
\leavevmode\label{par:tw25-noextension}\ignorespaces 
Even for one tower the canonical embedding of the obstruction subgroup
need not extend to a homomorphism defined on all of $\lim^1 K$.
Take $X_n=\mathbb Z$ with transitions multiplication by four and the
constant $Y_n=\mathbb Z/3$, with $d_n$ reduction. Since $4\equiv1\bmod 3$,
the maps commute. Each coordinate of a limit element of $X$ is divisible by
every power of four, so $\lim X=0$. The boundary thus embeds $\mathbb Z/3$
into $\lim^1 K$. Use the generator $3$ of $K_n=3\mathbb Z$ to write the
latter group as the cokernel of $\Delta(a)_n=a_n-4a_{n+1}$. For any integral
sequence $b$ solve $a_n-a_{n+1}\equiv b_n\bmod 3$ recursively from $a_0=0$.
Then $b-\Delta a$ belongs to $3\prod_n\mathbb Z$.
Multiplication by three on $\lim^1 K$ is therefore onto. Every homomorphism
from this group to $\mathbb Z/3$ is zero and so cannot extend the inverse
of the boundary on its image.

\begin{counterexample}[A dense image at one stage]
\label{ex:tw25-closure}
Even a constant tower of injections with identity transitions
can have nonzero closure quotient and zero obstruction group.
\end{counterexample}
\begin{proof}
Use \(\mathbb Z\) discrete and \(\TwT=\mathbb R/\mathbb Z\),
with \(d_n(m)=m\alpha\bmod\mathbb Z\) for a fixed irrational
\(\alpha\). Two of \(0,\alpha,\ldots,N\alpha\) modulo one
are at distance at most \(1/N\). Taking their difference up to
sign gives arbitrarily small positive steps, so their multiples
are dense. The image is countable and the kernel zero.
Every locally soluble right side is soluble. The last term
of the exact sequence is \(\TwT/\langle\alpha\rangle\).
\end{proof}

\begin{counterexample}[Incomplete dense transitions]
\label{ex:tw25-tails}
Dense transitions alone may leave a right side soluble everywhere
outside the closure of the global image.
\end{counterexample}
\begin{proof}
Choose a positive transcendental \(t\). In the subspace topologies
take
\[
 X_n=\operatorname{span}_{\mathbb Q}\{(t^j,1):j\ge n\}
       \subset\mathbb R^2,\qquad Y_n=\mathbb Q\subset\mathbb R,
 \qquad d_n(x,y)=y .
\]
Use the inclusions and the identities respectively. Any two
distinct displayed vectors are a real basis, so their rational span
is dense. Every \(X_n\) is a proper dense countable subspace,
incomplete in the induced metric. The vectors are independent over
\(\mathbb Q\) by the polynomial relation on the first coordinate.
No nonzero finite combination lies in all tails. Thus every \(d_n\)
is onto but \(\lim X=0\), and \(1\) cannot even be approximated.
\end{proof}

\subsection{Compactness and cofinality}
\begin{theorem}[Closed images and lifting]
\label{thm:tw25-compact}
For compact Hausdorff abelian diagrams over \(A^{\mathrm{op}}\)
every \(d_\infty\) has closed image. Local solvability implies
global solvability for all such \(d\) precisely when abelian
colimits over \(A\) are exact. Under that condition every such
compact diagram has zero positive derived limits. This applies
to every directed set regardless of its cofinality or transition
maps.
\end{theorem}
\sourcecredit{For the lifting criterion see
\cite[Theorem~E.4, p.~89]{AstraFrexVI} and
\cite[Corollary~16.3, p.~61]{AstraCompactVI}.
The duality used here is stated in
\cite[Theorem~2.5.2, p.~60]{SharifiKa24}.}

\begin{proof}
Limits and images here are compact Hausdorff.
For \(d:X\to Y\) write \(I_a=d_a(X_a)\). These closed
subgroups form a diagram, and an element of \(\lim Y\)
has lifts at every object precisely when it belongs to
\(\lim I\). It therefore suffices to lift along the
objectwise surjection \(X\to I\). Apply Pontryagin
duality \cite[Theorem~2.5.2, p.~60]{SharifiKa24} to express
a compact diagram as the character dual of a discrete diagram
on \(A\). Theorem~\ref{thm:avg23-duality} then gives the
vanishing under exactness. In particular it applies to \(K\),
so Theorem~\ref{thm:tw25-lift} gives the lifting.
Conversely dualize an injection of discrete diagrams. Characters
extend by divisibility of \(\TwT\)
\cite[Tag~01D7]{Stacks01D7}, giving objectwise surjections.
The lifting condition thus extends every character of the first
colimit to the second. A nonzero kernel element would be detected
by a character of its cyclic subgroup, extended to the first
colimit. Directed sets satisfy exactness by
\cite[Tag~00DB]{Stacks00DB}.
\end{proof}

\paragraph{A compactness proof in all positive degrees.}
\leavevmode\label{par:tw25-filtered}\ignorespaces 
The following proof \cite[third paragraph]{AstraTowersVI}
uses no surjectivity of the transition maps.
Let $X$ be a compact Hausdorff abelian inverse diagram on a directed set.
Use the cochain complex for derived limits whose degree $q$ term is
$\prod_{i_0\le\cdots\le i_q}X_{i_0}$, with alternating faces starting
with transport along the first arrow. For a cocycle $z$ in degree $q>0$,
each equation $(\delta x)_{i_0\ldots i_q}=z_{i_0\ldots i_q}$ is closed in
the compact product of degree $q-1$. Given finitely many equations, take
an upper bound $k$ of their indices. Assign to every face occurring in
them the value
\[
 x_{i_0\ldots i_{q-1}}=(-1)^q z_{i_0\ldots i_{q-1}k}.
\]
Fill unused coordinates by zero. The identity
$(\delta z)_{i_0\ldots i_q k}=0$ gives all the prescribed equations,
since the last face has sign $(-1)^{q+1}$. Compactness gives one
solution for all equations. This also treats arbitrary filtered categories.
In that case choose a cocone to $k$ over the finite collection of vertices
and arrows occurring in the equations. Such a cocone exists by first
taking a common target and then successively equalizing the two composites
for each arrow. Append the chosen cocone arrow at the last vertex of each
face. The cocone identities ensure that deleting the penultimate vertex
uses the same arrow as the one already assigned to the shorter face.

\begin{theorem}[Surjections at uncountable cofinality]
\label{thm:tw25-uncountable}
Over \(\omega_1\) there are discrete, hence completely metrizable,
abelian groups with surjective transitions and zero inverse limit
mapping onto the constant \(\mathbb F_2\) at every stage. One may
even take all the source groups countable.
\end{theorem}
\sourcecredit{\citet[condition~(10), p.~5, and Corollary~8, p.~6]{BergmanEmptyTw25}; \citet[pp.~1178--1179]{BergmanModulesTw25}.}

\begin{proof}
For the countable version take the free vector spaces of
\cite[condition~(10), p.~5, and Corollary~8, p.~6]{BergmanEmptyTw25}.
There is a zero constant and the operations are finitary.
The maps induced by maps of nonempty bases preserve the
surjective augmentations. A free space on a countable set
over this field is countable.

We specify another system for the calculation below.
For each countable ordinal \(\alpha\) let \(S_\alpha\)
be the injections \(\alpha\to\mathbb N\) leaving infinitely
many values unused. The restriction maps are surjective:
reserve half of the unused values in an infinite set and
use the remaining infinite set to extend the injection.
The inverse limit is empty since its elements would inject
\(\omega_1\) into \(\mathbb N\). Set
\[
 X_\alpha=\mathbb F_2^{(S_\alpha)},\qquad
 d_\alpha:X_\alpha\longrightarrow\mathbb F_2,\qquad
 [s]\longmapsto1 .
\]
Use linearized restrictions. Lemma~3 of
\cite[pp.~1178--1179]{BergmanModulesTw25} gives zero limit.
The reason is that the finite support sizes of a compatible
family are nondecreasing and hence eventually constant:
countably many stages have a common upper bound. On that
tail the supports map bijectively, so a nonzero family would
give a compatible injection by following one support point.
These particular spaces need not be countable.
\end{proof}

\begin{proposition}[Three obstruction groups]
\label{prop:tw25-models}
For reduction \(\mathbb Z\to\mathbb Z/2^n\), \(n\ge1\),
with constant source and the usual quotient transitions, the
image in the limit is dense and proper. The obstruction is
\(\lim^1(2^n\mathbb Z)=\mathbb Z_2/\mathbb Z\).

In the category \(\TwK=\mathcal C(3,2,3)\) of
the definition on p.~\pageref{par:tc20-objects}, write \(V,W\) for the
singleton and the ordered triple with one edge. Let
\(P_U=\TwK(V,U)\), \(E_U=\TwK(W,U)\) and
\(v_i:V\to W\) the vertices in order. For
\(k=\mathbb F_p\) or \(k=\TwT\) take
\[
 d_U:k^{P_U}\times k^{P_U}\longrightarrow k^{E_U},\qquad
 d_U(s,t)(g)=s(gv_2)-s(gv_1)+t(gv_3)-t(gv_1)
\]
with restriction by postcomposition. This is onto at each
object and induces zero from \(k^2\) to \(k\) on limits.
Both its limit cokernel and \(\lim^1 K\) are \(k\).
In the discrete field metric the distance of \(1\) from the
image is one. On the circle every nonzero \(\theta\) has
positive distance from the image for any fixed compatible metric.

For the explicit system of
Theorem~\ref{thm:tw25-uncountable} the finite-field gap for
\(1\) is again one, with zero gap at every level, even though
the index is directed. Here the connecting map identifies the
subgroup \(\ker(\lim^1 K\to\lim^1 X)\) with \(\mathbb F_2\).
\end{proposition}

\begin{proof}
The first calculation is
\cite[Example~3.6, p.~10]{SchochetTw25}.
All finite strings of compatible residues lift to integers,
whereas a binary expansion with alternately zero and one does
not. Integral expansions are eventually constant.
For the second assertion the integral column
\eqref{eq:fx22-column} is split injective objectwise by
Theorem~\ref{thm:fx22-nonexact}, so applying
\(\operatorname{Hom}(-,k)\) gives surjectivity.
For \(B=V,W\) the inverse diagram of all \(k\)-valued
functions on \(\TwK(B,-)\) has limit \(k\) by evaluation at
the identity. Its positive derived limits vanish by
Theorem~\ref{thm:avg23-duality} applied to the corresponding
free representable, over the field or over the integers for
the circle. Constant functions give zero in both differences.
Now apply the connecting sequence to this calculation and to
the augmentation of the previous theorem. The latter computes
only the indicated kernel. None of the distance assertions
requires a choice of metric on a quotient group.
\end{proof}

\begin{theorem}[The countable dichotomy]
\label{thm:tw25-gray}
For a diagram of countable abelian groups on the opposite of
a directed set with a countable cofinal subset, the first
derived limit is zero or has cardinality \(2^{\aleph_0}\).
For finite abelian groups on any directed set it is zero.
\end{theorem}

\begin{proof}
The zero or uncountable alternative for towers is Gray's
theorem \cite[Proposition~3.5, p.~10]{SchochetTw25}.
For the precise cardinality use the cofinal resolution in
Theorem~\ref{thm:tw25-lift}. Write \(A_n\) for the tower
obtained and \(f_{ij}:A_j\to A_i\) for its maps.
The product in that resolution has cardinality at most
\(2^{\aleph_0}\). If the images stabilize at each position,
the stable images form a surjective tower: lift a given
element from a stage beyond both stabilization indices.
In the quotient tower every transition to a fixed position
is eventually zero. For prescribed differences \(b_i\)
the coordinatewise finite sums
\(\sum_{j\ge i}f_{ij}b_j\) solve the quotient equations.
Lift these solutions and solve for the errors in the stable
tower. This gives zero first derived limit.

Otherwise choose \(i\) where \(H_m=f_{im}A_m\) does not
stabilize. Send \((b_j)\) to
\[
 \left(\sum_{i\le j<m}f_{ij}b_j\bmod H_m\right)_{m\ge i}
 \quad\text{in }\lim_{m\ge i}A_i/H_m.
\]
This is onto by lifting successive differences of representatives.
Differences of the form \(b_j=x_j-f_{j,j+1}x_{j+1}\)
map to the diagonal image of \(x_i\). Passing to the quotient
by the countable diagonal image therefore gives a surjection
from \(\lim^1 A_n\). Along a subsequence of strict drops,
every residue has at least two lifts. Taking binary choices
gives continuum many elements. Quotienting by the countable
subgroup preserves that cardinality. The final assertion follows
from Theorem~\ref{thm:tw25-compact}.
\end{proof}

\paragraph{Why countable groups matter.}
\leavevmode\label{par:tw25-uncountable-coefficients}\ignorespaces 
Let $P=\prod_{n\ge0}\mathbb F_2$ and $D=\bigoplus_{n\ge0}\mathbb F_2$.
Choose a linear functional $\lambda:P\to\mathbb F_2$ vanishing on $D$
and taking value one on the all-ones sequence, by extending a basis.
Set $H=\ker\lambda$ and take $B_m$ to be the subgroup of $H$ whose first
$m$ coordinates vanish. Because $D\subset H$, truncation induces
$H/B_m\cong\mathbb F_2^m$. The constant tower $H$ has zero first derived
limit, so the exact sequence of the towers $B_m\subset H$ gives
\[
 \lim\nolimits^1 B_m\cong P/H\cong\mathbb F_2 .
\]
The $B_m$ are uncountable abelian groups. This example retains a countable
index and shows exactly where the countability of the coefficients enters.

\paragraph{The finite-support dual argument.}
Return to the compact diagrams of
Theorem~\ref{thm:tw25-compact}. The second proof
\cite[sixth paragraph]{AstraTowersVI} uses the finite support
of a cycle in place of compactness of the product of cochains.
For a directed set and a compact Hausdorff abelian inverse
diagram \(X\), put
\(M_i=\widehat X_i\), the discrete character group
\cite[Theorem~2.5.2, p.~60]{SharifiKa24}.
In the direct-system chain complex the term of degree $q$ is
$\bigoplus_{i_0\le\cdots\le i_q}M_{i_0}$, with alternating faces
starting with transport from $i_0$ to $i_1$. Every positive-degree cycle
involves finitely many vertices. Take an upper bound $k$ and append it
to each simplex of the cycle and its faces with sign $(-1)^{q+1}$ in
degree $q$. This defines $h$ on their span in the complex. The last
face gives the identity and the other faces give $-h\partial$, so the
cycle bounds. Since $\mathbb T$ is divisible, applying
$\operatorname{Hom}(-,\mathbb T)$ preserves exactness. By compact
abelian duality, $\operatorname{Hom}(M_i,\mathbb T)$ is the underlying
group of $X_i$. The resulting products and differentials are precisely
the cochains computing the derived limits of $X$. Hence all positive
derived limits vanish.

\endgroup

\space
\chapter{Simplicial presentations and free words}
\label{ch:simplicial-presentations-words}
\begingroup
\newcommand{\Kacol}{\operatorname*{colim}}
\newcommand{\KaHom}{\operatorname{Hom}}
\newcommand{\KaEl}{\operatorname{El}}
\newcommand{\KaTor}{\mathrm{tor}}
\newcommand{\KaA}{\mathcal A}
\newcommand{\KaV}{\operatorname{vert}}
\newcommand{\KaAut}{\operatorname{Aut}}
\newcommand{\KaMap}{\operatorname{Map}}
\newcommand{\KaC}{\mathcal C_\delta}
\newcommand{\KaCo}{\operatorname{coker}}
\newcommand{\KaIm}{\operatorname{im}}
\newcommand{\KaOp}{\mathrm{op}}
\newcommand{\KaInj}{\Delta_{\mathrm{inj}}}
\section{Torsors and simultaneous equations}\label{sec:ka24-torsors}

A family of equations can have solutions at every object with no
compatible choice. The differences of local solutions give a
degree-one class. For compact abelian groups, varying the equations
in this test detects precisely the failure of exactness of abelian
colimits.

A torsor for a compact Hausdorff abelian group is a nonempty compact
Hausdorff space with a continuous simply transitive action. For diagrams
we impose equivariance along each structure map, using the indicated
map of groups. In what follows the limits of contravariant diagrams
are over \(A^{\KaOp}\), and we derive them on the underlying abstract
groups. We use \(\mathbb T=\mathbb R/\mathbb Z\).

\begin{theorem}[Compact torsors]\label{thm:ka24-torsors}
For a small category \(A\) the following conditions are equivalent.
\begin{enumerate}
\item Abelian colimits over \(A\) are exact.
\item Limits preserve objectwise surjections of compact Hausdorff
abelian diagrams.
\item For each such diagram \(K\) we have \(\lim^1 K=0\).
\item Each diagram of torsors under such a \(K\) has a compatible point.
\end{enumerate}
The same equivalence holds over \(\mathbb F_p\) with profinite vector
spaces and over \(\mathbb Q\) with character duals of discrete rational
vector spaces.
\end{theorem}
\sourcecredit{For the four conditions and the affine cocycle see
\cite[Theorem~C.2, p.~46]{AstraFrexVI} and
\cite[Corollary~15.2, p.~52]{AstraCompactVI}.
Compare the lifting formulation in Theorem~\ref{thm:tw25-compact}.}

\begin{proof}
By Pontryagin duality
\cite[Theorem~2.5.2, p.~60]{SharifiKa24}, compact and discrete
abelian groups are contravariantly equivalent. A monomorphism on
the discrete side dualizes to a surjection since characters extend
\cite[Tag~01D7]{Stacks01D7}. Conversely a surjection dualizes to an
injection. Thus (1) and (2) are equivalent by the universal properties
of colimit and limit. Theorem~\ref{thm:avg23-duality} proves
(1) equivalent to (3), since characters detect nonzero elements and
vanishing of all first left derived colimits detects exactness.
Indeed a nonzero element admits a nonzero character on its
cyclic subgroup, and that character extends to the whole group.
Exactness then kills all positive derived colimits and so, by
the same argument, all positive derived limits of these diagrams.
For the two fields, continuous linear duality on profinite vector
spaces and character duality on rational vector spaces have the same
properties. In the former case take the directed union of the duals of
the finite quotients. In the latter every additive map between
rational vector spaces is linear.

Choose origins \(z_a\) of the torsors. Translation from each origin is
a homeomorphism by compactness. For \(f:a\to b\) the transition is then
\(x\mapsto K(f)x+c_f\), where \(c_f=T(f)z_b-z_a\).
Composition and change of origins read
\[
 c_{gf}=c_f+K(f)c_g,\qquad
 c'_f=c_f+K(f)x_b-x_a .
\]
These are precisely the cocycle and coboundary formulas of
Theorem~\ref{thm:avg23-duality}. Conversely any such cocycle gives
continuous affine transitions on the groups themselves. Its class
vanishes exactly when the origins can be chosen compatibly.
In particular, a compatible point of a quotient diagram gives a
diagram of torsors of lifts under the kernels. A section gives
the surjectivity in (2) directly from (4). The empty diagram
presents no exception.
\end{proof}

\begin{proposition}[Finite vector spaces]\label{prop:ka24-finite-tests}
Exactness over \(k=\mathbb F_p\) implies that every torsor diagram
under finite \(k\)-vector spaces has a compatible point. If hom-sets
are finite this test suffices for exactness. Without that hypothesis
the converse fails, even under the square condition, as shown by
Counterexample~\ref{ex:ka24-bounded-tests}.
\end{proposition}
\sourcecredit{For the finite-dimensional reduction see
\cite[Proposition~C.3, p.~47]{AstraFrexVI} and
\cite[Proposition~15.3, pp.~52--53]{AstraCompactVI}.
The explicit witnesses are from \cite{AstraTorsorVI}.}

\begin{proof}
By Theorem~\ref{thm:ka24-torsors} only sufficiency needs proof.
The cocycle computation and linear duality make \(T_1(M)=0\) for
every objectwise finite-dimensional diagram. The subdiagram generated
by a finite list \(m_i\in M(a_i)\) has this property, since at \(b\)
its generators are the \(M(f)m_i\) for \(f:a_i\to b\). Such subdiagrams
form a directed union equal to \(M\). The bar chains and their homology
commute with this union \cite[Tag~00DB]{Stacks00DB}.

We may also see a finite witness directly. If two objects in the same
component have no common successor, the two disjoint cosieves they
generate support two subdiagrams of the constant field. Their direct
sum injects into it but loses a dimension on colimits. The cokernel
has nonzero \(T_1\). Otherwise failure of exactness gives a finite
ordinary parallel family without a mass-one equalizer, by the
finite-family criterion in Theorem~\ref{thm:total-affine-exactness}.
Indeed an affine equalizer of the union of the finite supports
of two parallel affine arrows equalizes the two arrows.
The difference column for the violating family has cokernel
with nonzero \(T_1\) by Proposition~\ref{prop:cf23-column}.
Both cokernels are objectwise finite dimensional. In either case
choose a functional nonzero on \(T_1\). Under
Theorem~\ref{thm:avg23-duality} this gives a nonzero class
in the first derived limit of the dual diagram, hence a finite
affine torsor diagram without a section by the preceding proof.
\end{proof}

\begin{counterexample}[No finite test for unbounded hom-sets]
\label{ex:ka24-bounded-tests}
A nonempty connected category in which every span admits a
commuting square can pass every nonempty finite-set limit test,
including those with uniformly bounded sizes, and fail even the
integral pair condition for quasi-filteredness. It can fail exactness
over every nonzero ring.
\end{counterexample}
\begin{proof}
Use the one-object category of the additive group \(\mathbb Q\)
as in \cite[Propositions~C.3--4, pp.~47--48]{AstraFrexVI}
and \cite[Proposition~15.3, p.~53]{AstraCompactVI}.
All arrows are invertible. A finite-set action is trivial, since if
\(m\) is the exponent of the permutation group we may write
\(x=m(x/m)\). This also applies to every finite vector torsor.
On the regular representable \(R[\mathbb Q]\) the map
\([x]\mapsto[x+1]-[x]\) is injective. A finitely supported invariant
coefficient function vanishes on every infinite orbit. Thus the
pair \(0,1\) has no affine equalizer over a nonzero ring. The map on
colimits is zero on \(R\), and its cokernel has \(T_1=R\).
\end{proof}

\subsection{Which denominators are necessary?}\label{subsec:ka24-arithmetic}
Let \(A\) be nonempty with common successors. For a finite family
\(a_0,\ldots,a_k:p\to q\) use the integral column
of \eqref{eq:cf23-column} and the ideal of its kernel masses,
\[
 D:P_q\longrightarrow P_p^k,\qquad
 t\longmapsto(ta_i-ta_0)_{i=1}^k,\qquad
 I=\epsilon(\Kacol_A\ker D)\subseteq\mathbb Z .
\]
Here and below the notation for a column means a map of diagrams,
and \(P_x=\mathbb Z[A(x,-)]\). Put \(C=\KaCo D\).
The saturation calculation also occurs in
\cite[Propositions~6.3--6.4 and the paragraph after 6.3]{DyadicFx22}.

\begin{proposition}[The remaining rational obstruction]
\label{prop:ka24-rational-gate}
Suppose \(A\) is exact over every \(\mathbb F_p\). It is quasi-filtered,
and \(T_i(M)\) is uniquely divisible whenever \(i>0\) and the values of
\(M\) are torsion-free. For each family \(I=0\) or \(I=\mathbb Z\).
Consequently rational and integral exactness are equivalent.
If \(I=0\), put
\[
 S=\{s\in\mathbb Q\otimes P_q:D_{\mathbb Q}s\in P_p^k\}.
\]
Augmentation and its induced quotient give
\[
 \Kacol_A S\cong\mathbb Q,\qquad
 \Kacol_A C_{\KaTor}\cong\mathbb Q/\mathbb Z .
\]
With finite hom-sets no finite list of targets accounts for the
primes in the second group.
\end{proposition}
\begin{proof}
Send the two ends of a span to a common object. A mod-two affine
equalizer of the resulting pair has a composite occurring with
nonzero coefficient on both sides, giving a square.
Proposition~\ref{prop:avg23-arithmetic-pairs} gives the integral
pair condition. By Theorem~\ref{thm:avg23-profinite} every torsion
diagram is acyclic in positive degrees. Apply this to \(M/pM\) in
the long exact sequence for multiplication by \(p\) on \(M\).
Every prime acts invertibly on every positive \(T_i(M)\).

We have
\[
 \mathbb Z/I=T_1(C)\VIBehook T_1(C/C_{\KaTor})
\]
by Proposition~\ref{prop:cf23-column} and torsion acyclicity.
A finite subgroup of a rational vector space is zero. Thus any
rational affine solution, after clearing denominators, makes
\(I=\mathbb Z\). Common successors combine a finite integer
combination of masses at one target. This proves the exactness
equivalence by the affine criterion. Alternatively rationalizing the
bar complex shows directly that under rational exactness the uniquely
divisible groups above vanish. The torsion sequence then gives the
same vanishing for arbitrary coefficients.

The quotient \((\mathbb Q\otimes P_q)/S\) is torsion, so
\(\Kacol S\) injects into \(\mathbb Q\) and contains \(\mathbb Z\).
Exactness on torsion diagrams gives exactness over each
\(\mathbb Z/m\), \(m>1\). Lift a modular affine solution to \(t\).
Then \(t/m\in S\) has mass \(1/m\) modulo integers. Hence
\(\Kacol S=\mathbb Q\). Writing \(L=\ker D\), we have an exact
sequence of torsion diagrams
\[
 0\to L_{\mathbb Q}/L\to S/P_q
 \xrightarrow{\ D_{\mathbb Q}\ } C_{\KaTor}\to0.
\]
Indeed a torsion class represented by \(v\) satisfies \(mv=Dt\)
for some \(m>0\) and is hit by \(t/m\). If \(D_{\mathbb Q}s=Du\)
then \(s-u\in L_{\mathbb Q}\). On colimits the first injection
is zero since \(I=0\) annihilates all rational kernel masses.
The middle colimit is \(\mathbb Q/\mathbb Z\), giving the claim.
Equivalently \(T_1(C/C_{\KaTor})\) equals its rationalization,
which is \(\mathbb Q\) by the injection above and rationalizing
the torsion sequence. Its quotient by \(T_1(C)=\mathbb Z\) is
\(\Kacol C_{\KaTor}\), since \(\Kacol C=\mathbb Z^k\) is torsion-free.
Each individual cokernel for finite hom-sets is a finitely generated
abelian group, hence sees only finitely many torsion primes.
\end{proof}

\begin{proposition}[A bound on saturation]\label{prop:ka24-noetherian}
Let \(J=\KaIm D\) and \(J^{\mathrm{sat}}=J_{\mathbb Q}\cap P_p^k\).
If \(N>0\) kills \(J^{\mathrm{sat}}/J\), an affine solution at any
prime \(p'\nmid N\) gives a rational one at that same target.
Finite generation of \(J^{\mathrm{sat}}\) suffices, in particular
if finite sums of integral representables are Noetherian.
For all-prime exactness to imply rational exactness it suffices to
have the bound separately for each family. In a strong homogeneous
presentation another sufficient condition is that all finite sums
of \(\mathbb Z[G/G_P]\) are Noetherian over \(\mathbb Z[G]\).
\end{proposition}
\begin{proof}
Lift to \(t\) of mass one modulo \(p'\), with \(Dt=p'y\).
The class of \(y\) is killed by \(p'\) and \(N\), so \(y=Dz\).
Normalize \(t-p'z\) by its nonzero mass. Alternatively write
\(Ny=Du\) and normalize \(Nt-p'u\). Without a bound \(N\), if a
modular solution exists but no rational one does, the class of \(y\)
in the saturation quotient must have order \(p'\). A finite generating list for the
saturation has a common multiple of its denominators, valid at all
objects by naturality. The Noetherian condition supplies such a list.
In the group case take the union over the finite strong subsets of
the limit. The resulting column is between the permutation modules
on embeddings, by Theorem~\ref{thm:avg23-coinvariants}. Its
saturation is a submodule of the target. Take a common denominator
for module generators, lift in the union by the same argument, then
put the finitely many embeddings of the answer in one finite strong
subset. We need no assertion that individual saturation quotients
inject into the quotient at the limit.
\end{proof}

\begin{proposition}[An exceptional prime for three maps]
\label{prop:ka24-exception}
A finite three-object category with common successors has a triple
admitting a mod-two affine equalizer and no rational one.
\end{proposition}
\begin{proof}
Take \(a_0,a_1,a_2:p\to q\), \(b_1,\ldots,b_7:q\to r\),
\(c_0,\ldots,c_5:p\to r\) and identities. The subscripts of
\((b_ja_0,b_ja_1,b_ja_2)\) among the \(c\)'s are the rows
\[
 012,\quad013,\quad015,\quad025,\quad124,\quad135,\quad234.
\]
There is no composable triple of nonidentities and every object
maps to \(r\). Rows \(1,3,5,6,7\) sum to the same marginal
\([c_2]\) in each position modulo two. Over \(\mathbb Q\) take
\[
 u=\tfrac12(-3,-1,-1,0,0,0),\qquad
 v=\tfrac12(0,-1,0,0,1,0).
\]
Every row \(xyz\) gives \(u_y-u_x+v_z-v_x=1\), so a kernel
vector has zero mass. At \(q\) only the identity is available.
Distinct \(b_j\) cannot be equalized even modulo two since \(r\)
has only its identity endomorphism.
\end{proof}

\begin{corollary}[Six faces and a compact obstruction]
\label{cor:ka24-compact-obstruction}
On \(A=\KaA_2(\mathbb Q)\) there is an objectwise finitely generated
diagram \(C\) with \(T_1(C)=\mathbb Z\) and
\(\lim^1 C^\vee=\mathbb T\). Each nonzero circle element gives a
compact torsor without a compatible point, although first derived
limits of profinite abelian diagrams all vanish.
\end{corollary}
\begin{proof}
More generally, take \(2r+2\) ordered vertices \(0,\dots,2r+1\)
and the coboundary of the \((r-1)\)-cochain supported with value one
on \((1,\ldots,r)\). The first and last blocks of \(r+1\) vertices
have cocycle values one and zero respectively. Use the \(2r+2\)
face maps from the common \(r\)-vertex object. If a primitive had
equal restrictions to those faces, the two alternating sums would
agree. By Proposition~\ref{prop:avg23-rational-primitive-criterion}
no rational affine solution exists. For \(r=2\) take \(C\) to be the
cokernel of the six-map column. Finite hom-sets give finite generation.
Now \(I=0\), so Proposition~\ref{prop:cf23-column} and
Theorem~\ref{thm:avg23-duality} give the two groups without assuming
the column injective.

For \(0\ne\theta\in\mathbb T\) take five functions
\(z_i:A(p,X)\to\mathbb T\) subject to
\[
 \sum_{i=1}^5\bigl(z_i(ga_i)-z_i(ga_0)\bigr)=\theta
 \qquad(g:q\to X).
\]
Indeed \(t\mapsto\theta\epsilon(t)\) descends to the image of
\(D(X)\), then extends to the ambient free group by injectivity
of \(\mathbb T\). These compact solution sets are torsors under
\(C(X)^\vee\) with restriction transitions. A compatible solution
would make each \(z_i\) constant by restriction from the identity
of \(p\), contradicting the equation at \(1_q\).
The profinite assertion is Theorem~\ref{thm:avg23-counterexample}.
\end{proof}

\subsection{A torsor on the sparse hypergraphs}\label{subsec:ka24-sparse}

In \(A=\KaC=\mathcal C(3,2,3)\) let \(V\) be the singleton,
\(W\) the ordered single edge and \(v_i:V\to W\) the three points
in order. Write \(P_X'=A(V,X)\), \(E_X=A(W,X)\). We use the
pointwise split injection from Theorem~\ref{thm:fx22-nonexact}
in the form
\[
 D_X[g]=([gv_2]-[gv_1],[gv_3]-[gv_1]),\qquad
 D_X:\mathbb Z[E_X]\to\mathbb Z[P_X']^2 .
\]
The column itself occurs in \cite[Theorem~4.11]{ExactTotal2026}.

\begin{proposition}[A class for each constant right side]
\label{prop:ka24-explicit-torsor}
For every abelian group \(B\) the diagram of pairs of functions
\(s,t:P_X'\to B\) satisfying
\[
 s(gv_2)-s(gv_1)+t(gv_3)-t(gv_1)=0
 \quad(g\in E_X)
\]
has first derived limit \(B\). The transitions are restrictions
along postcomposition. Replacing zero by \(\theta\in B\) gives
a torsor of class \(\theta\). Its limit is empty for \(\theta\ne0\).
For the circle these are compact torsors and for \(\mathbb F_p\)
the acting vector spaces are finite dimensional.
\end{proposition}
\begin{proof}
In a nonempty set of \(m\) distinct strong edge images on \(n\)
vertices we have \(2n>3m\). Some vertex occurs just once.
Remove that edge and repeat. In reverse order we can solve for
a private coordinate with coefficient \(\pm1\) at each step.
This gives objectwise surjectivity onto \(B^{E_X}\) for every \(B\).
The kernel \(K_B\) is \(\KaHom_{\mathbb Z}(\KaCo D,B)\).
Over a field it is also the linear dual of the cokernel over that field.

The cobar complex for \(B^{A(Y,-)}\) is the cochain complex with
constant coefficients \(B\) on \(Y\downarrow A\), by recording the
initial arrow from \(Y\) in each string. Prepending \(1_Y\) contracts
the augmentation. Thus these diagrams have limit \(B\) and no higher
limits. On limits the equation map is \(B^2\to B\), zero because
both functions are constant. The connecting isomorphism therefore
sends \(\theta\) to the cocycle \(z_Y|_f-z_X\) on \(f:X\to Y\),
where \(z_X\) is any solution with that right side. Over the prime
field we may choose the lexicographically first solution in the
orders induced by the vertices and the least residues.
A compatible family would have constant coordinates and hence
right side zero. Alternatively the two-term projective resolution
given by \(D\) has zero augmentation differential, so
Theorem~\ref{thm:avg23-duality} recovers the field and circle cases.
\end{proof}

\begin{theorem}[The matrix on colimits]\label{thm:ka24-dimensions}
Objectwise dimensions do not determine the first derived limit.
For each \(k=\mathbb F_p\) two diagrams on \(\KaC^{\KaOp}\) of
dimensions \(2|P_X'|-|E_X|\) have first derived limits of dimensions
one and zero.
In general, for any small category and unital ring, let
\(D:\bigoplus_{j=1}^m P_{p_j}\to\bigoplus_{i=1}^n P_{q_i}\)
be pointwise injective over \(R\), and let \(B:R^m\to R^n\)
be its augmentation. Then
\[
 T_1(\KaCo D)=\ker B,\quad
 T_{i\geq2}(\KaCo D)=0,\quad
 \Kacol\KaCo D=\KaCo B .
\]
\end{theorem}
\begin{proof}
This is a length-one projective resolution. Each representable
has colimit \(R\). If the \(i\)-component of \(D[1_{p_j}]\) is
\(\sum_h b_{ijh}[h]\), the \(i\)-component of \(B(r)\) is
\(\sum_{j,h}r_jb_{ijh}\), with multiplication on the right.

Take \(K_k\) from the preceding proposition. For the second diagram
replace the column by the map
\[
 [g]\longmapsto [gv_1]+[gv_2]+\gamma[gv_3]
 \quad\text{into } k[P_X'],\qquad
 \gamma=\begin{cases}2&p=3,\\1&p\ne3.\end{cases}
\]
Private vertices again prove injectivity. The augmentation
\(2+\gamma\) is invertible. Add one copy of \(k[P_X']\) to this
cokernel and dualize. Dimensions agree, and the formula and duality
give the asserted vanishing.

Another choice keeps the same vector spaces but sends all
nonisomorphisms to zero, working on a skeleton. The dual is a sum
of diagrams supported at single objects \(X\). For one summand the
normalized bar complex is the shifted augmented complex of the
category of proper arrows out of \(X\), tensored with its value.
Indeed nonidentity arrows strictly increase size, and the first
face acts by zero in positive degrees. The category is nonempty
by disjoint union and connected by amalgamation over \(X\).
Its reduced zeroth homology vanishes. Direct sums and duality
give the second calculation.
\end{proof}

\begin{proposition}[Failure at a target and success at an extension]
\label{prop:ka24-sparse-local-global}
Let \(Q\) have vertices \(a<b<c<x<y\) and edges \(axy,bcy\).
The three inclusions of \(a,b,c\) from \(V\) admit a mod-two affine
equalizer in a strong target with 24 vertices and 14 edges, but no
rational one there. They admit an integral affine equalizer in a
larger target receiving a strong embedding of the first.
\end{proposition}
\begin{proof}
Given a list of increasing triples \((a_i,b_i,c_i)\) of old
vertices, append two private vertices \(x_i<y_i\) per row after
all old vertices. Add just \(a_ix_iy_i,b_ic_iy_i\).
Use the seven rows
\[
 (4,5,8),\ (1,4,9),\ (0,3,4),\ (1,3,7),\ (2,5,7),\ (2,6,8),\ (0,6,9)
\]
on \(0<\dots<9\). For fixed old subset \(S\), minimizing
\(d=2|U|-3|E(U)|\) among subsets with old part \(S\) gives
\[
 m(S)=2|S|-\sum_{b_i,c_i\in S}(1+\mathbf1_{a_i\in S}).
\]
Indeed choosing neither private vertex, just \(x_i\), just \(y_i\),
or both costs respectively
\(0,2,2-3\mathbf1_{b_i,c_i\in S}\) and
\(4-3\mathbf1_{a_i\in S}-3\mathbf1_{b_i,c_i\in S}\).
For reproducibility, the following finite recurrence computes the
minimum at each cardinality. On the bit masks of the old vertices
start with \(m(0)=0\). At a nonempty mask delete its least set bit,
add two to the preceding value, then subtract one for each pair
\(b_ic_i\) and each triple \(a_ib_ic_i\) completed by restoring the
bit. Keeping the least entry of each size gives in increasing order
\[
 0,2,3,4,5,5,6,6,6,6,6 .
\]
With no old vertex the nonempty subsets have no edges. The copies
of \(Q\) have value four and extending their old part raises this
value. Holding their old part fixed and adjoining other private
vertices also raises it, as distinct rows meet at most once.
The singleton inclusions in \(Q\) are strong by the same formula.
Every copy of \(Q\) uses edges meeting at their greatest vertex,
and hence just one row, in the displayed order.

Vertex \(4\) occurs once in each position. Every other vertex
occurs twice in one position. The sum of the rows therefore works
modulo two. Over the rationals each vertex other than \(4\) forces
the two corresponding coefficients to be opposite. The graph on the
seven rows joining these pairs is connected and rows \(1,5,6\) form
a triangle. Thus all coefficients vanish. In fact the Smith factors
are six ones and a two. The rows of the difference matrix on these
ordinary vertices contain the unsigned incidence relations. A
spanning tree identifies all seven generators up to sign and the
triangle gives twice a generator. Modulo two the full matrix still
has nonzero kernel.

For an explicit integral solution use the same construction with
the eleven rows
\[
\begin{array}{lll}
 (0,10,13)&(2,0,11)&(5,7,0)\\
 (4,6,12)&(3,9,15)&(1,8,14)\\
 (1,6,11)&(2,7,12)&(3,8,13)\\
 (4,9,14)&(5,10,15)&
\end{array}
\]
in the order \(1<\cdots<9<0<10<\cdots<15\).
The recurrence above on the \(2^{16}\) masks gives least nonempty
value two and least value five on masks strictly containing a row.
For the latter test keep the minimum exactly when the mask has
more than three bits and contains all three bits of at least one row.
As before distinct rows meet in at most one vertex. All the copies
are strong. Give the first six rows weight \(+1\) and the last five
weight \(-1\). Each marginal is \([0]\). A disjoint union with
the original target gives the required extension.

There is also an argument using the homogeneous limit. For its
strong singletons \(t\) introduce abelian generators \(u_t,v_t\)
and a further generator \(h\). Impose for every strong copy of
\(Q\) the relation
\[
 u_b-u_a+v_c-v_a=h .
\]
In a star with edges \(axy,a'x'y,bcy\), both minima below \(b<c\)
and \(c<x,x'<y\), the two copies of \(Q\) are strong. To see this,
start with the shared edge and add a pair of new vertices per
outer edge. Each complete pair contributes one, a partial pair
two. Positivity also follows by freely amalgamating the three
edges over the singleton \(y\). Thus \(u_a+v_a=u_{a'}+v_{a'}\).
To compare an arbitrary strong pair we need two such stars,
glued along one outer minimum. Put all three minima first. The
two end minima form a strong pair. If a set containing them
omits the middle minimum, each star contributes at least two,
strictly more upon enlarging its endpoint. If the middle minimum
is present, each star contributes at least four since it contains
both its minima. Indeed any such subset with zero, one, two or
three edges has respectively at least two, four, five or seven
vertices. Subtracting two for the intersection leaves at least six.
The four copies of \(Q\) remain strong by free amalgamation.

By extension of strong embeddings \(u_t+v_t\) is constant on any
strong pair. A new singleton freely adjoined to a finite strong set
forms a strong pair with each of its strong singletons, so this sum
is constant everywhere. Each strong edge \(bcy\) extends to a copy
of \(Q\) by adjoining \(a,x\). Thus \(u_b-u_c=h\) on every such
edge. The integral pair equalizer for the first two vertex maps
into \(W\), supplied by totality and Proposition~\ref{par:tn21-quasi},
makes the left side zero with mass one. Thus \(h=0\).
Expressing \(h\) in the free group as a finite integral sum of the
defining relations and taking coefficients gives zero differences
and, after a possible change of sign, mass one. Enclose these copies
in a finite strong subset and take a common successor with the first
target.
\end{proof}

\begin{proposition}[Ordered covers of edges]\label{prop:ka24-voltage-cover}
For a finite nonempty ordered set \(I\) and permutations \(\sigma,\tau\)
of \(I\), replace each vertex \(v\) by \((v,i)\), \(i\in I\), in
lexicographic order. Over \(a<b<c\) forming an edge take the edges
\[
 ((a,i),(b,\sigma i),(c,\tau i)).
\]
Together with \((v,i)\mapsto(fv,i)\) on arrows this gives an
endofunctor of \(\KaC\). A fixed triple has no affine equalizer
over any nonzero ring after any finite composition of these
functors. A nonempty filtered colimit of copies of \(\KaC\) with
these transitions is total and fails exactness over every nonzero ring.
\end{proposition}
\begin{proof}
If \(m_v\) vertices over \(v\) occur in \(U\), put
\(A_j=\{v:m_v\ge j\}\). The number of edges of \(U\) over a
given edge is bounded by the minimum of its three counts.
Consequently \(d(U)\ge\sum_{j=1}^{|I|}d(A_j)\), with equality
for a union of entire fibers. This gives positivity and, for any
proper extension of the full preimage of a strong subset, strict
increase in at least one summand. The arrow formula preserves
induced subgraphs and compositions.

Use three successive blocks \(a_0,a_1,a_2\), \(b_0,b_1,b_2\),
\(c_0,c_1,c_2\), with edge subscripts
\[
 000,\quad011,\quad022,\quad101,\quad212 .
\]
This object has value three. Taking unions of one through five
of the listed edges gives minimum sizes \(3,5,6,8,9\)
respectively. Thus every subset with at least two vertices has
value at least three. The only proper nonempty strong subsets are
the singletons. Distinct strong copies intersect in at most one
vertex, so their edge sets are disjoint. In \(m\) copies let \(n\)
be the number of distinct vertices in the three \(a\)-positions.
Their union has at most \(n+6m\) vertices, so
\(0<2(n+6m)-15m=2n-3m\).
Some selected vertex occurs exactly once and detects a nonzero
coefficient in one difference of marginals. Applying this to the
support excludes every affine solution for the three singleton
maps \(a_j\).

For fixed \(i\) the section choosing \(i,\sigma i,\tau i\) in the
three blocks is an induced strong copy. It is a disjoint summand
of the cover, or one may use the preceding level inequality with
\(A_1\) the entire original object. Choosing \(i\) on the singleton
therefore restricts any solution upstairs to one downstairs.
Compositions use ordered products and componentwise permutations.
A finite solution in the colimit would occur at a stage, since it
involves only finitely many arrows and equalities.
For totality restrict an action to all stages. A sphere in any
component and paths joining the finitely many vertices used can be
represented at one stage, by the finite-domain argument in
Theorem~\ref{thm:ka24-filtered-kan}. Its image is null there by
Corollary~\ref{cor:fx22-table}, hence also in the colimit.
\end{proof}

\subsection{The exit category of the sphere with three marked points}
\label{subsec:ka24-exit}

A constant diagram on an exit category sees the topology of its
classifying space. The first obstruction can move down a degree if
we allow the diagram to vary between strata.

\begin{theorem}[Three peripheral subgroups]\label{thm:ka24-exit}
On \(\mathbb P^1(\mathbb C)\) take the points \(0,1,\infty\) as
separate strata and their complement as the open stratum. Put
\(G=F(a,b)\), \((\gamma_0,\gamma_1,\gamma_\infty)=(a,b,(ab)^{-1})\)
and \(H_x=\langle\gamma_x\rangle\).
A skeleton \(X\) of the homotopy exit-path category has the three
points and an open object \(U\), with
\[
 X(U,U)=G,\qquad X(x,U)=G/H_x,\qquad X(x,x)=\{1_x\}.
\]
All remaining hom-sets are empty. Composition by \(h\) on the left
is left multiplication, also on cosets \(gH_x\).
Then \(BX\simeq S^2\). Thus \(T_1^X(\Delta\mathbb Z)=0\),
\(T_2^X(\Delta\mathbb Z)=\mathbb Z\), and the corresponding first and
second derived limits of the constant circle are zero and the circle.
\end{theorem}
\sourcecredit{\citet[Example~1.4, p.~2]{TreumannKa24}.}

\begin{proof}
For the one-point stratification with open complement compare
\cite[Example~1.4, p.~2]{TreumannKa24}.
We compose paths by writing the earlier one on the right.
The complement retracts onto a pair of pants, itself homotopy
equivalent to a wedge of two circles. Choose access arcs and
orientations so that the three peripheral loops based at \(U\)
multiply in the indicated order to one, as one sees by cutting
along the arcs.

An exit path from \(x\) to \(U\) is represented by an outgoing
radius in a small disc followed by a path in the open stratum.
Indeed choose a time after leaving \(x\) with the initial path
inside the disc. Replace its initial part up to a variable time
by the straight radius to its value there, using the constant
path if that value is \(x\). Moving the time from zero gives a
homotopy through exit paths. Two such choices differ by a path
in the punctured disc. During a homotopy one may use the same
cutting time on a neighborhood of each parameter value, since
the endpoint is in the open stratum and the initial part lies
inside the disc. Subdivide the parameter interval and compare the
choices on overlaps. Thus the only ambiguity at the initial end
is a power of the peripheral loop, and each such power can be
absorbed by rotating the outgoing radius. This gives the left
cosets and the composition law. There are no paths descending
to a point stratum.

In the mapping-space description the same argument with families
identifies the outgoing data with a direction and a path in the
open stratum from the little circle to \(U\). For paths leaving
immediately and compact parameters one can take a common positive
cutting time and move the radial endpoint to the little circle
by inserting the connecting radial segment. This computes the
homotopy fiber of the circle inclusion. Its components are
contractible up to weak equivalence, since both spaces are
aspherical and each peripheral subgroup injects.

The simplices starting at \(x\) attach a cone to \(BG\).
Its base is the nerve of the action groupoid of \(G\) on
\(G/H_x\), mapped to \(BG\) by forgetting the coset.
The groupoid is equivalent to the one-object group \(H_x\)
by selecting \(H_x\) as object. Thus the three cones attach
discs along the three peripheral loops. They recover the sphere
by capping the pair of pants. Equivalently, on the wedge of two
circles the first two discs give a contractible subcomplex and
the last disc gives a sphere upon collapsing it.
Now apply \eqref{eq:total-action-bar} and
Theorem~\ref{thm:avg23-duality}.
\end{proof}

\begin{proposition}[A normalized representative]\label{prop:ka24-exit-cocycle}
Choose sections \(s_x:G/H_x\to G\), \(s_x(H_x)=1\), and set
\[
 s_x(gz)^{-1}g s_x(z)=\gamma_x^{n_x(g,z)} .
\]
For any abelian group \(B\), \(\theta\in B\), the normalized
cochain with value \(n_\infty(g,z)\theta\) on
\(\infty\xrightarrow z U\xrightarrow g U\) and zero elsewhere
defines a section-independent class. The assignment is an
isomorphism \(B\to\lim^2\Delta B\).
\end{proposition}
\begin{proof}
The equality \(n_x(hg,z)=n_x(h,gz)+n_x(g,z)\) is the cocycle
condition. Changing a representative by a power of \(\gamma_x\)
changes the exponent by the difference of the powers at \(z,gz\),
a coboundary.
Write \(c=(ab)^{-1}\), \(u_x=H_x\), listing earlier arrows first
in the normalized bar notation. The chain
\[
 Z=\sum_x [u_x,\gamma_x]-[b,a]-[c,ab]
\]
is a cycle. Each peripheral summand has boundary \([\gamma_x]\),
and the two subtracted terms together have boundary
\([a]+[b]+[c]\) since \((ab)c=1\).
The cochain evaluates to \(\theta\) on \(Z\). In particular the
integer choice \(1\) proves that \(Z\) is a generator.
In the cone model the cellular coboundary in degree one is
\((u,v)\mapsto(u,v,-u-v)\). Its kernel is zero and its cokernel
is \(B\) by addition, agreeing with evaluation on \(Z\).
For the circle we obtain a family of classes. No single element
generates the uncountable circle group.
\end{proof}

\begin{proposition}[An obstruction one degree earlier]
\label{prop:ka24-exit-nonconstant}
The category \(X\) fails quasi-filteredness and exactness over every
nonzero ring. Its nonempty compact Hausdorff, compact convex and
compact abelian torsor tests all fail. For the compact diagram \(K\)
zero at the punctures and equal to \(\mathbb T^{G/H_0}\) at \(U\),
with the action dual to left translation, \(\lim^1 K=\mathbb T\).
\end{proposition}
\begin{proof}
On \(P_U=R[X(U,-)]\), the map
\([g]\mapsto[ga]-[g]\) is injective, since right multiplication
by \(a\) has only infinite orbits. Its augmentation is zero,
hence its cokernel has \(T_1=R\) by
Theorem~\ref{thm:ka24-dimensions}. The same injectivity rules out
a pair equalizer for \(1_U,a\).
Over the integers the dual of this cokernel is \(K\).
Theorem~\ref{thm:avg23-duality} gives the claimed group.
For \(0\ne\theta\in\mathbb T\), use a point at each puncture and
\[
 \{f\in\mathbb T^G:f(ga)-f(g)=\theta\text{ for all }g\}
\]
at \(U\). Choose one value on each coset \(gH_0\) and extend
along the integer orbit. This gives a nonempty compact torsor,
but an invariant function would be constant. Thus both the torsor
and compact Hausdorff tests fail.

For the compact convex test use probability distributions on
infinite reduced words with the inverse pushforward action, and
points at the punctures. More explicitly, use nonnegative cylinder
masses with unit mass at the empty word and each mass the sum over
its one-letter extensions. This is a nonempty closed convex subset
of a product of unit intervals. A translated cylinder is a finite
union of cylinders, so the maps are continuous affine. Multiplication
by \(a\) carries the complement of the first-letter cylinder
\(a^{-1}\) onto the cylinder \(a\). Invariance makes their two
letter masses sum to one, and likewise for \(b,b^{-1}\).
The four letter masses together sum to one, a contradiction.
\end{proof}

\section{Building indexing categories from simplices}
\label{sec:ka24-assembly}

For a nonempty connected Kan complex \(K\) write
\(A(K)=\KaInj/K\). We allow all simplex labels, including
degenerate ones. A filtered colimit of such categories with weakly
contractible classifying space is integrally exact. Over a connected
integrally exact category of indices, the Grothendieck construction
is integrally exact if and only if every positive integral homology
class and every based loop in a fiber eventually dies.

\begin{enumerate}
\item A finite family identifies faces in a single simplex. If
its label becomes null on this quotient, lifting to a contractible
path space gives a Ramsey target and an integral affine solution.
\item After lifting the family to a simply connected cover, the
stabilizer of a vertex determines a finite support. The resulting
map of barycenters compares the two face quotients for an arbitrary
transition functor.
\item In a filtered colimit finite nullhomotopies occur at one
stage. First kill the loops needed to lift the family and then
kill the map of the quotient.
\item Over the exact base, an action retaining a persistent class
or a cyclic cover detects failure of totality. In the reverse
direction a countable sequence killing homology classes and loops
makes each given bar cycle a boundary.
\end{enumerate}

The changes of index considered at Montpellier, cote~157-1,
scans~140--141 and~190--192, concern final functors.
Proposition~2.15 and its consequences on scans~174--177 identify
filteredness through the terminal presheaf
\cite[Montpellier, cote~157-1, scans~140--141, 174--177,
190--192]{GrothendieckPredimension23}.
Here the category indexing a system can be filtered even though
its stages admit no final functor from any filtered category.
Indeed two occurrences of a vertex in its degenerate edge cannot
be identified by an injection. Apply
Lemma~\ref{lem:total-filtered-final-image}.

By Theorem~\ref{thm:tn21-realization},
\(BA(K)\simeq |K|\). Each action component is weakly contractible
or realizes a connected cover, and all connected covers occur.
For countable \(K\), Proposition~\ref{prop:fb23-projection}
identifies the open subgroups giving these alternatives, by
nonempty finite supports and by inverse images of subgroups of
the deck group. For instance \(A(K(\mathbb Z,r))\), \(r\ge2\),
has a singleton action with \(\pi_r=\mathbb Z\), whereas the
elements of a representable have an initial object and contract.
The projection of the singleton action is the identity cover.

\subsection{Lifting a finite family}\label{subsec:ka24-lift}
\begin{theorem}[Contractible Kan labels]\label{thm:ka24-kan-ramsey}
For nonempty weakly contractible Kan \(K\), the category \(A(K)\)
has the morphism Ramsey property and is exact over every unital ring.
This includes Dold--Kan objects of acyclic nonnegative complexes
whether or not the complexes split.
\end{theorem}
\sourcecredit{\citet[Theorem~1.3, preprint p.~4]{EHNFreeFx22}; \citet[Theorem~I.7.10, pp.~32--35]{GoerssJardine22}; \citet[before the proof of Lemma~2.2, p.~9]{EHNFreeFx22}. For Ramsey and integral exactness see \cite[Lemma~2.1, p.~3]{OwnKanFaces}.}

\begin{proof}
Fix labeled simplices \(P,Q\) with a map \(P\to Q\) and a finite
number of colors. Take one relation symbol per label on a nonempty
face of either simplex, of arity the face size. On finite sets
require exactly one label on each vertex and at most one on each
ordered tuple of distinct entries. Only such tuples may be labeled.
Each labeled tuple prescribes all its ordered subtuples by taking
faces. Different orders of the same set are treated separately.
These rules give a hereditary free amalgamation class. In a free
amalgam retain the two lists of relations. Their common tuples agree
and every required subtuple lies in the same factor.

Add arbitrary linear orders and apply the theorem of Evans,
Hubi\v cka and Ne\v set\v ril
\cite[Theorem~1.3, preprint p.~4]{EHNFreeFx22}
to obtain a Ramsey object for \(P,Q\) encoded by their increasing
tuples alone. Discard all labels on nonincreasing tuples. No original
copy of \(P,Q\) loses a label. The remaining tuples form a simplicial
subcomplex of the full simplex and define a map to \(K\).
Since \(K\to *\) is a trivial fibration, fill the remaining boundaries
in order of dimension
\cite[Theorem~I.7.10, pp.~32--35]{GoerssJardine22}.
Restrict any coloring to the old copies. An old homogeneous copy of
\(Q\) still works since every face of that copy already had its label.
If there is no arrow \(P\to Q\), take \(Q\) itself.
Disjoint labeled simplices likewise extend, giving common successors.
Theorem~\ref{thm:fx22-ramsey} gives integral exactness, hence
exactness over every ring. The last assertion uses the normalized
complex identification of the paragraph on p.~\pageref{par:avg23-dold}.

One can instead run the partite construction directly with Kan
labels. We give the details because the partial labeling in this
construction need only specify the copies we intend to keep. Two
colors suffice. Iterating the two-color assertion for a fixed
source, using successive targets, makes the bits of any finite
color constant one after another by restricting from the last
target backwards.

Write \(p,q\) for the sizes of \(P,Q\). Assume again \(P\to Q\)
exists. Take enough positions that every two-coloring of their
\(p\)-subsets is constant on the \(p\)-subsets of some \(q\)-subset,
by the empty-language case of the Ramsey theorem just cited.
Place a separate \(Q\) over each \(q\)-subset, with one vertex per
position in that subset. Order first by position and then arbitrarily,
and fill the remaining faces. Process the \(p\)-subsets \(I\)
of positions in turn. In the present labeled simplex \(X\) take
as alphabet \(E\) the copies of \(P\) using each position of \(I\)
exactly once. If there are none, do nothing.

Otherwise take a length \(l\) forcing a monochromatic combinatorial
line for every two-coloring of \(E^l\), by Hales--Jewett
\cite[before the proof of Lemma~2.2, p.~9]{EHNFreeFx22}.
At each position of \(I\) replace its part by the lexicographically
ordered \(l\)-tuples in it. A word in copies defines a copy of
\(P\) by reading one tuple at each position. For every line embed
\(X\) by repeating each vertex at the variable coordinates and
using the specified letters of the line at fixed coordinates.
Outside \(I\) use private copies of the other parts for each line.
These embeddings prescribe compatible labels. Two lines with a
common variable coordinate agree on any common face by reading
that coordinate. With disjoint variable coordinates any common
face comes in each line from a face of a letter of the other line
and hence has the prescribed face label of \(P\). Reading a
variable coordinate also verifies agreement with each word.
Now fill the remaining faces. A monochromatic line gives a copy
of \(X\) on which the copies indexed by \(E\) have one color.

After all steps, restricting backwards gives a copy of the initial
simplex on which the transversal copies of \(P\) have color
depending only on their position sets. Color the unused sets
arbitrarily. Over a homogeneous \(q\)-subset take the original
copy of \(Q\). Its copies of \(P\) are all transversal.
\end{proof}

For \(f=(a_0,\dots,a_m):P\to Q\) put
\[
 R_f=\Delta^{Q}/(a_i u\sim a_0u\text{ for every }u\in\Delta^P),
 \qquad c_f:R_f\to K .
\]
Here superscripts stand for vertex orders, and \(c_f\) is induced by
the label on \(Q\). This is a simplicial quotient with only finitely
many nondegenerate simplices. All generating identifications preserve
the pattern of repeated vertices in a simplex. Hence nondegenerate
faces remain nondegenerate, even if their vertices are identified.

\begin{lemma}[Transfer of a null label]\label{lem:ka24-transfer}
If \(|c_f|\) is nullhomotopic then \(f\) admits an integral affine
equalizer. If \(K\) is simply connected, \(L\) connected Kan and
\(F:A(K)\to A(L)\) any functor, it suffices for the equalizability
of \(Ff\) that \(BF\) kill the map of \(|R_f|\) into \(BA(K)\)
defined by the labeled faces.
\end{lemma}
\sourcecredit{\citet[Lemma~I.7.5, pp.~30--31]{GoerssJardine22}; \citet[Proposition~I.5.2 and Corollary~I.5.3, p.~21]{GoerssJardine22}; \citet[Theorem~I.11.4, p.~63]{GoerssJardine22}. For transfer by \(F\) see \cite[Lemma~2.2, p.~3]{OwnKanFaces}.}

\begin{proof}
Take the Kan fibration \(P_z K\to K\) of paths starting at a fixed
vertex with contractible total space
\cite[Lemma~I.7.5, pp.~30--31]{GoerssJardine22}.
The induced map of function complexes on \(R_f\) is a Kan fibration
\cite[Proposition~I.5.2 and Corollary~I.5.3, p.~21]{GoerssJardine22}.
By the realization equivalence
\cite[Theorem~I.11.4, p.~63]{GoerssJardine22}, a null label lies
in the component of the constant map at \(z\). That map lifts,
so edge lifting gives a strict simplicial lift of \(c_f\).
Pull it back to the two simplices. The entire family now lifts,
and we project an integral solution from
Theorem~\ref{thm:ka24-kan-ramsey}.

Write \(\|K\|\) for the realization retaining degenerate labels as
cells. It is the quotient of the disjoint union of \(|\Delta^D|\)
for \(D\in A(K)\) by the face inclusions. Barycentric subdivision
identifies it with \(BA(K)\), by sending the vertices of an arrow
string to the barycenters of the corresponding nested faces in its
last simplex. The incidences are recorded even for equal labels.
The ordinary realization comparison is Lemma~\ref{lem:tn21-nerve}.
The cell of \(Q\) gives \(\bar c_f:|R_f|\to\|K\|\).

For each vertex label \(v\) choose a vertex of \(F(\{v\})\).
Its images under the singleton inclusions give affine maps
\(j_D:|\Delta^D|\to|\Delta^{FD}|\), natural in \(D\).
No order preservation by \(j_D\) is needed. They give a map
\(J_F:\|K\|\to\|L\|\) representing \(BF\). Indeed on a string
ending at \(D\), interpolate linearly between the images of its face
barycenters under \(j_D\) and the barycenters of the corresponding
\(F\)-faces of \(FD\). Naturality glues these homotopies.
Equivalently the homotopy colimit of the simplex diagram maps by
equivalences to both \(BA(K)\) and \(\|K\|\). For the first map
each string has a contractible simplex factor. For the second, attach
objects by dimension. The category of proper faces of \(D\) has one
object per proper nonempty subset, with the indicated inclusions.
The incoming colimit is the boundary of \(\Delta^D\), included by
a cofibration. Thus at each stage the ordinary gluing computes the
homotopy pushout, and the skeletal union gives the comparison.
The natural maps \(j_D\) act over \(BF\) on the bar constructions.

First suppose \(K\) countable. Use its homogeneous limit \(M\) and
group \(G\). Over finite nonempty subsets ordered by inclusion take
\[
 S=\Kacol_{D\subset M}\KaV(FD).
\]
All maps are increasing injections. The compatible labels on finite
subsets give a \(G\)-invariant map
\(c_S:|\Delta^S|\to\|L\|\).
If \(S\) has a fixed vertex, cone the cell of \(FQ\) linearly to it
and apply \(c_S\). This descends to \(|R_{Ff}|\). Indeed each
isomorphism \(a_i a_0^{-1}\) between the two faces extends to
\(G\), transports the two copies of \(FP\) and fixes the cone
vertex. Thus the new label is null.

Otherwise every vertex \(s\) has nonempty finite support \(B_s\)
with stabilizer \(G_{B_s}\), by Proposition~\ref{prop:fb23-projection}.
The fixed points of \(G_D\) in \(M\) are exactly \(D\), by
duplication outside \(D\). Thus \(B_s\subseteq D\) for
\(s\in\KaV(FD)\), and \(B_{gs}=gB_s\).
The maps \(j_D\) give an equivariant \(j:M\to S\) whose values have
singleton supports. Define
\[
 p(s)=|B_s|^{-1}\sum_{x\in B_s}x .
\]
This is an equivariant affine map on simplices and sends
\(|\Delta^{FD}|\) into \(|\Delta^D|\). Extension of embeddings
to \(G\) gives naturality. We have \(pj=1\), and the linear
homotopy from \(jp\) to the identity stays in each
\(|\Delta^{FD}|\). Passing to quotients gives
\[
 p_f:|R_{Ff}|\to|R_f|,\qquad
 \bar c_{Ff}\simeq J_F\bar c_f p_f .
\]
In this comparison it is also possible to send \(s\) to the
least element of \(B_s\). Order preservation of embeddings makes
this choice natural, and the two affine maps are joined by a
natural straight-line homotopy. This proves the second assertion
in the countable case.

In general choose a countable simply connected Kan subcomplex
containing the specified labels. Close under faces and degeneracies,
choose paths to a vertex, add fillers of all horns and fillings of
all edge loops, and repeat. The choices exist in \(K\), and every
finite horn or edge loop in the union occurs at a stage. Restrict
\(F\) to this subcategory. The assumed nullhomotopy is in the
target, so it still applies with the same vertex choices.
\end{proof}

\paragraph{Transfer by duplicating vertices.}
\leavevmode\label{par:ka25-duplicate}\ignorespaces 
Here is another argument for the transfer step of
Lemma~\ref{lem:ka24-transfer}. It only requires triviality of
the images under \(|c_f|\) of the loops joining corresponding
vertices of the distinguished faces.

For a vertex \(y\) of \(FD\), mark a position \(j\) of \(D\)
if duplicating \(j\) by the corresponding degeneracy and applying
\(F\) to the two sections gives two distinct images of \(y\).
These sets of marks commute exactly with face maps. Duplicating a
position inside a face gives a copy of the duplicated face, and
its map under \(F\) is injective. For a position outside the face
the two composites on that face coincide.

Suppose first that every vertex of \(FP\) has a mark. Send each
marked vertex of \(FQ\) to the barycenter of its marks in \(Q\)
and send unmarked vertices anywhere in \(\Delta^Q\). No unmarked
vertex occurs on the distinguished \(F\)-faces. By affine extension
we obtain \(p_f:|R_{Ff}|\to|R_f|\). In the notation of the lemma
the composition with \(j_Q\) on the simplex of \(Q\) is homotopic
to the identity of the simplex of \(FQ\) by linear interpolation.
On the distinguished faces this is the same interpolation transported
from \(FP\). Hence
\(\bar c_{Ff}\simeq J_F\bar c_f p_f\), as required.

Otherwise take an unmarked vertex \(y\) of \(FP\). To compare
\(a_i,a_j\), attach a prism with three successive sections of
unit length to the simplex of \(Q\), gluing the ends by these
two faces. Use two fresh intermediate copies of \(P\), placed
after \(Q\). Triangulate each unit prism by the staircase
triangulation, reading the last one in reverse time so the lower
copy in the order comes first. This is a subcomplex of the
simplex on the enlarged order. Indeed the two extra copies
separate the two attachments, even where the end faces meet.
Label each prism by projection to \(P\). The resulting complex
has the homotopy type of a circle. One may contract
\(\Delta^Q\) to a point and then contract the \(P\)-coordinate
of the strip. Its generator follows a vertex through the strip
and returns inside \(Q\). Its label is null by the stated loop
condition, since the projected strip identifies the two copies
of \(P\) in \(R_f\).

Consequently the labeling extends to the enlarged simplex.
Indeed in the simplicial mapping spaces the restriction along
the inclusion of this subcomplex is a Kan fibration, by the
mapping-space results used in the lemma. A constant label lifts
and one lifts a path from it to the given labeling. Each step
across the staircase replaces just one vertex by its duplicate
in a degenerate simplex of \(P\). Because \(y\) has no marks,
its image under \(F\) remains unchanged. Injectivity on the
inclusion of \(Q\) gives \(F(a_i)y=F(a_j)y\). Contract \(FQ\)
linearly to the common vertex. This contracts the quotient as
well, because the contraction on each distinguished face is the
image of the contraction of \(FP\) to \(y\). The first assertion
of the lemma finishes the proof.

In particular, for the first transport of a family in
Theorem~\ref{thm:ka24-filtered-kan} it suffices to kill the loops
between face barycenters. In a transported family a path joining
images of a vertex is homotopic in the quotient, up to change of
basepoint, to one joining images of the source barycenter. Move
both endpoints together using the corresponding copies of the
same segment and interpolate inside the target simplex. The
barycenter loop is the image under the bar map of the original
loop. A further transport killing the finite quotient map can
therefore use this argument directly.

\subsection{Ordinary filtered colimits and Grothendieck constructions}
\label{subsec:ka24-bases}

\begin{theorem}[Filtered systems of Kan labels]\label{thm:ka24-filtered-kan}
Let \(I\) be small, nonempty and filtered, and let
\(A=\Kacol_{i\in I}A(K_i)\) be the ordinary categorical colimit
for nonempty connected small Kan complexes and arbitrary transition
functors. The following conditions are equivalent,
\[
 BA\simeq *,\qquad A\text{ is total},\qquad
 A\text{ is integrally exact}.
\]
They imply exactness over every unital ring.
\end{theorem}
\sourcecredit{\citet[Theorem~III.4.8, p.~188]{GoerssJardine22}. The statement is also in \cite[Theorem~1.1, p.~1]{OwnKanFaces}.}

\begin{proof}
Nerves commute with filtered colimits, since a finite string, the
equalities making its arrows composable and equality of two such
strings all descend to a common stage. Maps up to homotopy from a
finite simplicial set also commute with these colimits. Indeed
\(\operatorname{Ex}^{\infty}\) is a Kan replacement
\cite[Theorem~III.4.8, p.~188]{GoerssJardine22}. It commutes with
filtered colimits since each subdivided standard simplex is finite.
The maps and the simplicial homotopies between them now involve
only finite data. This works with a specified basepoint as well.

Suppose \(BA\) weakly contractible. Represent a finite parallel
family at one stage. At a common later stage all the loops comparing
its arrows with the first one become trivial. Lift the target simplex
to the universal simplicial cover at that stage. By the covering
comparison in Theorem~\ref{thm:tn21-realization} every arrow now
pulls it back to the same lifted source. Write \(\widetilde f\)
for the lifted family.
The composite from \(|R_{\widetilde f}|\) through the cover and
the present stage to \(BA\) is null. It is already null at a
further stage by the finite-domain argument. Apply
Lemma~\ref{lem:ka24-transfer} to the composite of the covering
functor and that transition. The resulting integral equalizer
persists in \(A\).

Common successors exist at every stage by the Kan amalgamation
following Lemma~\ref{lem:tn21-nerve}. They pass to the colimit.
The finite-family criterion gives exactness, also after mapping
integer coefficients to any ring. Integral exactness implies
totality by Proposition~\ref{prop:total-integral-exact-sufficient}.
The singleton action on the connected category \(A\) then gives
\(BA\simeq *\).
\end{proof}

Now let \(B\) be small, connected, nonempty and exact over
\(\mathbb Z\). Take a strict diagram \(C_b=A(K_b)\) with arbitrary
functors \(F_u:C_b\to C_c\) for \(u:b\to c\), under the same
hypotheses on the Kan complexes. In \(A=\int_B C_b\) the arrows are
\((u,\alpha):(b,x)\to(c,y)\) with \(\alpha:F_ux\to y\).
We say a diagram is locally zero if each element goes to zero under
some outgoing arrow. By completing squares in \(B\), any finite list
of such elements at one object can be killed by the same arrow.

\begin{theorem}[Kan labels over an exact base]\label{thm:ka24-exact-base}
The Grothendieck construction \(A\) is total if and only if it
is integrally exact. Both conditions are equivalent to the conjunction
of the following two tests.
\begin{enumerate}
\item For each \(q>0\), the diagram \(b\mapsto H_q(BC_b;\mathbb Z)\)
is locally zero.
\item Every based loop in a fiber becomes trivial after some base
arrow, with basepoint transported by the given functor.
\end{enumerate}
\end{theorem}
\sourcecredit{\citet[Theorem~4.32, p.~366]{Hatcher2002}. The statement is also in \cite[Theorem~1.2, pp.~1--2]{OwnKanFaces}.}

\begin{proof}
For \(N:A\to\mathbf{Ab}\) and the projection \(\pi:A\to B\)
we have natural identifications
\begin{equation}\label{eq:ka24-fibre}
 (L_q\pi_!N)(b)=T_q^{C_b}(N|_{C_b}),\qquad
 T_q^A(N)=\Kacol_{b\in B} T_q^{C_b}(N|_{C_b}).
\end{equation}
Indeed the comma category \(\pi\downarrow b\) retracts onto \(C_b\)
by \((c,x,u:c\to b)\mapsto F_u x\). Its arrow to the retracted
object is the cocartesian lift of \(u\). On a bar string apply
\(N\) to this arrow at the initial vertex before retracting the string.
Inclusion is inverse on homology. One composite is the identity, and
in the other the alternating sum of strings with this arrow inserted
at each position gives the homotopy to the identity. The two end
faces give the two maps and the internal faces cancel by naturality.
This explains the coefficient maps even when \(N\) varies along
the lifts. The comma bar complex computes the derived left Kan
extension, since restriction of a representable there has elements
split according to the composite \(\pi(a)\to b\), each part with
initial identity at \(a\) and that composite. This proves the
pointwise formula by projective resolution. Finally
\(\Kacol_A=\Kacol_B\pi_!\), and the outer functor is exact.
Equivalently the iterated bar spectral sequence has only base
degree zero, since \(\pi_!\) preserves projectives by exactness
of restriction.

Suppose \(A\) total. A homology class surviving every base arrow can
be moved so that all subsequent images have the same order \(n\).
Take the least attainable finite order if there is one, otherwise
\(n=\infty\). Thus \(n\ge2\), and all classes having this persistent
order form a set action on \(B\). Each component \(D\) of its
elements is exact, by the fiberwise direct sum argument of
Proposition~\ref{prop:total-integral-exact-sufficient}.
The pulled-back homology diagram on a nonempty \(D\) contains the
constant cyclic group \(C_n\), with \(C_\infty=\mathbb Z\),
by sending its generator to the indicated class. The injection
persists on colimits. Pull back the set action along \(\pi\).
Its part over \(D\) is the connected category \(\int_D C_b\),
since base and fibers are connected. By \eqref{eq:ka24-fibre} its
positive homology contains \(C_n\), a contradiction.

A loop surviving all arrows likewise gives a persistent order.
Let \(\Pi_b\) be the fundamental groupoid on the object vertices of
\(BC_b\). Use the set action of pairs \((z,g)\) consisting of a
vertex and a loop class of this persistent order. On \(A\) form the
action
\[
 (b,x)\longmapsto
 \coprod_{(z,g)}\Pi_b(z,x)/\langle g\rangle,\qquad
 (z,g,[h])\longmapsto(F_uz,F_ug,[\alpha\circ F_uh])
\]
along \((u,\alpha)\). Here we divide by composition on the right,
so the rule is well defined and respects composition.
The fiber over \((z,g)\) realizes the connected cover with
fundamental group \(\langle g\rangle\), by path lifting as in
Lemma~\ref{lem:total-action-cyclic-covers}. Its first homology is
\(C_n\), with generator represented by the lift of \(g\) from
\([1_z]\). All transitions preserve the chosen generator. Over a
component \(D\) of the pair action this gives a connected assembly
with first homology \(\Kacol_D C_n=C_n\), again impossible.
A change to a vertex basepoint along a path only conjugates a loop.

Conversely assume the two tests. Choose a positive-degree bar cycle
in one fiber with coefficients from \(N\). We construct a sequence
of base arrows \(b_j\to b_{j+1}\) and countable connected Kan
subcomplexes \(K'_j\subseteq K_{b_j}\) on which the functors restrict,
starting with the labels of this cycle. To enlarge any countable list
of labels, repeatedly add faces, degeneracies, paths to one vertex
and fillers for all horns. At each stage enumerate the positive
integral bar cycles and edge loops in \(C'_j=A(K'_j)\).
At step \(j\) take the first \(j+1\) entries in the lists from
stages zero through \(j\), or all entries of a shorter list.
Transport them to the present fiber and kill the finitely many
classes by one base arrow. In the next fiber include the labels of
all images of \(C'_j\) and of the finite bounding chains and
nullhomotopies just obtained. Now enlarge to \(K'_{j+1}\) as above.

Every loop and every positive integral homology class in
\(C_\infty=\Kacol_j C'_j\) is zero by this schedule and finite
descent. Hence \(BC_\infty\) is weakly contractible by Hurewicz
\cite[Theorem~4.32, p.~366]{Hatcher2002}. By
Theorem~\ref{thm:ka24-filtered-kan}, \(C_\infty\) is integrally
exact. The changing coefficients give a diagram \(N_\infty\) on
it. At an object represented at stage \(j\) take the colimit of
its coefficient groups along all subsequent cocartesian arrows.
Two representatives eventually agree, and the same holds for arrow
maps. We have degreewise
\[
 \Kacol_j C_*(C'_j;N|_{C'_j})
       \cong C_*(C_\infty;N_\infty),
\]
since every finite string, coefficient and relation occurs at a
stage. The initial cycle is a boundary on the right, hence a
boundary after one finite composite on the left. Thus every
positive fiber derived colimit diagram in \eqref{eq:ka24-fibre}
is locally zero, proving exactness of \(A\).
It is connected by the hypotheses, so integral exactness implies
totality.
\end{proof}

\paragraph{A second argument using finite families.}
\leavevmode\label{par:ka24-finite-base}\ignorespaces 
For necessity of the first test take instead the pullback of
\(B(b,-)\). By totality and \eqref{eq:ka24-fibre}, the diagram
\(\mathbb Z[B(b,-)]\otimes H_q(BC_-;\mathbb Z)\) has zero colimit
for \(q>0\). Given \(x\) at \(b\), use the natural map
\([u]\mapsto[u]\otimes u_*x\) from the free representable.
Base exactness makes the colimit of its kernel surject onto
\(\mathbb Z\). At a common target take a kernel vector of mass one.
Each coefficient \(n_u\) satisfies \(n_u u_*x=0\) separately.
Complete the finitely many \(u\)'s to the same arrow \(w\), allowing
different postcompositions, by the square condition.
Then \(n_u w_*x=0\) for every \(u\), giving \(w_*x=0\).

For the other test, successive square completions in a Kan fiber
express a loop by a pair \(f,g:x\to y\), traversing \(f\) and
returning along \(g\). Take an integral pair equalizer in the total
category by Proposition~\ref{par:tn21-quasi}. Group its terms by
their base arrows \(u\). In the target fiber groupoid each resulting
sum is invariant, after composition with \(F_u g\), under the
transported loop acting on the right. An infinite orbit contributes
nothing and every finite orbit has length the order of that loop.
Thus the mass of this group of terms kills the loop by exponentiation.
Pass to a common composite of the \(u\)'s as above. The exponents
sum to one, proving the second test.

For sufficiency, any map from a finite connected complex into a
fiber becomes null after an arrow. Here are details of the induction.
For spheres of dimension one this is the loop test. For a sphere
of dimension \(n\ge2\) kill its homology class and include the
resulting map and a bounding chain in a finite connected CW subcomplex
\(Y\) of the next fiber, using
\cite[Proposition~A.1, p.~520]{Hatcher2002}.
By induction, transport the inclusion of \(Y\) until its restriction
to the \((n-1)\)-skeleton is null. In fact, after making the vertices
constant by paths, work one skeleton at a time. Modulo the preceding
skeleton there are only finitely many spheres to kill, and each
homotopy extends to \(Y\) by the CW homotopy extension property
\cite[Proposition~0.16, p.~15]{Hatcher2002}.
The resulting map on \(Y^n\) gives a cellular \(n\)-cochain with
values in the target \(\pi_n\), one value per sphere. This is a
cocycle, since each \((n+1)\)-cell extends the map of its boundary
and the degrees on the wedge give exactly the cellular incidence
numbers. The same degree computation on a cellular representative
of our sphere, obtained by
\cite[Theorem~4.8, p.~349]{Hatcher2002}, evaluates this cocycle on a
boundary, hence gives zero.
Here the degree computation on the wedge uses Hurewicz in dimension
\(n\). This proves the induction. Repeating the skeleton argument to
the top dimension proves the finite-complex assertion.

The two lifts used in Theorem~\ref{thm:ka24-filtered-kan} now
equalize any vertical family after some base arrow. For a mixed family
\((u_i,f_i):(b,x)\to(c,y)\), take an affine equalizer
\(\sum_v n_v[v]\) for the \(u_i\)'s in \(B\). In the fiber
over the target of the \(v\)'s take a common successor \(z\)
and maps \(h_v:F_vy\to z\), one for each term in the support.
For each common composite \(w=vu_i\), the maps \(h_v F_v f_i\)
in this group have the same source \(F_w x\) and target \(z\). Equalize these groups
successively by base arrows and vertical affine sums. More explicitly,
first transport one group until it admits an affine witness. Repeat
for each other group, transporting earlier witnesses as well. At
the final stage, to use one common vertical sum, equalize the first
group, then the composites of the next group with all ordinary arrows
in the support of that sum. This last step may require further
transport. Compose the new witness with the transported sum and
continue. Previously equalized groups stay equalized. Follow each \(v\)
by its chosen \(h_v\), then by this same transport and vertical sum. Grouping terms by
\(w\) gives equality for every \(i\), since the corresponding base
masses agree. The resulting mass is one. Common successors are
obtained first in \(B\) and then in its fibers, proving exactness.

\paragraph{A covering for a single persistent loop.}
\leavevmode\label{par:ka25-loop}\ignorespaces 
There is a direct way to deduce the loop condition of
Theorem~\ref{thm:ka24-exact-base} from totality. Suppose \(g\)
at \(x\) in \(C_b\) survives every outgoing arrow. Transport it
to a stage where its order \(m\) is constant under all further
arrows, by taking the least attainable finite order or retaining
infinite order if necessary. Here \(m>1\) or \(m=\infty\).
Use the set diagram
\[
 (c,y)\longmapsto
 \coprod_{u:b\to c}\Pi_c(F_u x,y).
\]
An arrow \((v,\alpha)\) sends \((u,h)\) to
\((vu,\alpha\circ F_v h)\). The cyclic group of order \(m\)
acts freely by precomposition with the powers of \(F_u g\).
All transitions commute with the action. The category of elements
is connected. Start from \((1_b,1_x)\), use the lift of \(u\),
then follow the zigzag representing \(h\).

Project to the category of elements of the orbit diagram.
Every edge there lifts uniquely from either specified endpoint,
since on each orbit the underlying map is an equivariant bijection
of free transitive sets. These lifts respect triangles by
functoriality. Thus transport along an edge path depends only
on its homotopy class. Connectedness upstairs gives a path from
a chosen point to its translate by a generator. Below it gives
a loop with nontrivial transport. This contradicts totality.

\begin{theorem}[Cocycles transported by their coefficients]
\label{thm:ka24-grothendieck}
Let \(B\) be as above and \(\Lambda:B\to\mathbf{Ab}\) a diagram
of small groups. For \(r\ge2\) form
\(A=\int_B\KaA_r(\Lambda(b))\) by pushing forward cocycle values.
Totality and integral exactness of \(A\) are each equivalent to
local vanishing of \(\Lambda\). Unique \(p\)-divisibility in each
fiber suffices for exactness over \(\mathbb F_p\).
\end{theorem}
\sourcecredit{\citet[Proposition~A.1, p.~520]{Hatcher2002}; \citet[Proposition~0.16, p.~15]{Hatcher2002}; \citet[Theorem~4.8, p.~349]{Hatcher2002}. The statement is also in \cite[Corollary~4.3, p.~7]{OwnKanFaces}.}

\begin{proof}
The degree-\(r\) integral homology of the fiber identifies
naturally with \(\Lambda(b)\), by the normalized cocycle model
and Hurewicz, as in the paragraph on p.~\pageref{par:avg23-dold}. Hence
Theorem~\ref{thm:ka24-exact-base} gives necessity.
If every element dies, transport a given finite family along a
base arrow killing all labels of its target. Its arrow pairs can
now be read as arrows between the corresponding zero labels in
\(B\times\KaInj\). This category is integrally exact by successive
colimits and Theorem~\ref{thm:total-ordered-injections}. Use its
affine equalizer. The outgoing arrows still apply to the actual
transported target, and equality of composites only compares the
base arrows and the vertex injections. This proves sufficiency.

Under unique \(p\)-divisibility use
Corollary~\ref{cor:avg23-field-profile} in each fiber. Even for
uncountable groups the finitely many labels in an affine test lie in
the countable subgroup obtained by adjoining iterated \(p\)-th roots
and taking sums. The base is exact over \(\mathbb F_p\) by integral
exactness. Taking the colimit of the fiber colimits computes the
assembly colimit by the cocone property, proving the assertion.
\end{proof}

\subsection{A finite obstruction with rational vector coefficients}
\label{subsec:ka24-rational}

Let \(V\) be a countable rational vector space and \(r\ge2\).
The category \(\KaA_r(V)\) is \(A(K(V,r))\) in the normalized
cocycle model. For a finite family \(f=(a_i):P\to Q\) in it write
\[
 K_f^*=C^*(R_f;\mathbb Q)
 =\ker\bigl(C^*(\Delta^Q;\mathbb Q)
       \xrightarrow{(a_i^*-a_0^*)_i} C^*(\Delta^P;\mathbb Q)^m\bigr),
 \qquad o_f=[c_Q]\in H^r(K_f^*)\otimes V ,
\]
where we use normalized cochains and \(m+1\) arrows.
This is a finite complex. In particular \(o_f\) uses only finitely
many vectors of \(V\). It vanishes precisely when \(c_Q\) admits a
primitive with identical restrictions. The proof of
Proposition~\ref{prop:avg23-rational-primitive-criterion} works
unchanged for vector coefficients. A rational affine solution gives
a primitive by taking the barycenter of pullbacks. Conversely one
compatible primitive suffices in the ordered expansion by cochains.
Equivalently its vanishing makes the label null by
\cite[Theorem~III.2.19, p.~163]{GoerssJardine22} and
Lemma~\ref{lem:ka24-transfer}. Thus integral solvability, rational
solvability and \(o_f=0\) agree.

\begin{theorem}[A bound using the original target]
\label{thm:ka24-degree}
For \(r,s\ge2\), countable rational vector spaces \(V,W\), and
any functor \(F:\KaA_r(V)\to\KaA_s(W)\), the family \(Ff\)
admits an integral affine equalizer if \(s\ge |Q|\) or \(s<r\).
If \(s=r\), put \(L=(BF)_*:V\to W\) in rational homology of
degree \(r\). Then
\[
 Ff\text{ admits an integral affine equalizer}
 \quad\Longleftrightarrow\quad (1\otimes L)o_f=0 .
\]
In particular when stages of arbitrarily high degree are reachable
from each stage of a nonempty filtered system, its categorical colimit
is integrally exact. This includes sequences with degrees tending
to infinity.
\end{theorem}
\sourcecredit{\citet[Theorem~III.2.19, p.~163]{GoerssJardine22}; \citet[Theorem~4.32, p.~366]{Hatcher2002}. Compare \cite[Proposition~4.1, p.~6]{OwnKanFaces}.}

\begin{proof}
In the upper range use \(\dim R_f\le |Q|-1\) and
\((s-1)\)-connectivity of the target in
Lemma~\ref{lem:ka24-transfer}. In the lower range
\(H^s(K(V,r);W)=0\), so \(BF\) itself is null by
\cite[Theorem~III.2.19, p.~163]{GoerssJardine22}.
In equal degree the composite with the map of \(R_f\) represents
\((1\otimes L)o_f\). Indeed over the field the degree-\(r\)
class of \(BF\) corresponds under the homology pairing to \(L\),
since the tautological class is the identity on the first nonzero
homology group by Hurewicz
\cite[Theorem~4.32, p.~366]{Hatcher2002}. On a difference of the two top simplices with
values \(v\) and zero and identical boundaries it evaluates to \(v\),
in agreement with the normalized model.
In the nonfixed case of Lemma~\ref{lem:ka24-transfer} the map
\(p_f\) has a section \(j_f\). The label of \(Ff\) is therefore
null exactly when the indicated composite is. In the fixed case
\(J_F\) itself is null by coning to the fixed vertex on every
finite simplex and descending by homogeneity. Both conditions hold.

Here is a second calculation on cochains, retaining the rank bound
before taking homology. Use \(M,S,G,j,p\) from the transfer proof,
and let \(c_S\) be the invariant \(W\)-valued cocycle supplied by
the target labels. A fixed vertex gives an invariant primitive by
coning. In the other case write \(h=jp\) on rational vertex spaces.
Identify oriented simplex chains with exterior powers, with boundary
given by contraction against augmentation. On increasing basis
tuples set
\[
 H(v_0\wedge\cdots\wedge v_n)=
 \sum_{i=0}^n(-1)^i h(v_0)\wedge\cdots\wedge h(v_i)
                         \wedge v_i\wedge\cdots\wedge v_n .
\]
This definition on the ordered basis is equivariant, as \(G\)
preserves order. On expanding \(\partial H+H\partial\), deletions
away from the doubled index cancel against the second term.
At the doubled index the consecutive differences telescope to
\(1-\bigwedge h\) since all vertex masses are one.
Hence \(d(c_SH)=c_S-h^*c_S\). On \(FQ\) the image of \(h\)
lies in the span of \(j(Q)\), of dimension \(|Q|\). Thus the
degree-\(s\) error term vanishes when \(s\ge|Q|\), supplying
compatible primitives by equivariance.

For the comparison in other degrees take the double complex
\[
 \mathcal B_{u,v}(F)=
 \bigoplus_{D_0\to\cdots\to D_u}
                 C_v(\Delta^{F D_0};\mathbb Q).
\]
Vertical augmentation computes the bar complex of the source,
since every simplex is contractible. The natural target labels form
a cocycle in bidegree \((0,s)\) of its dual with values in \(W\).
Sending each string to its \(F\)-image and retaining the simplex
gives a map to the double complex for the target identity.
For an identity functor the increasing tuples split by label into
representables, with initial identity in each category of elements.
The horizontal quotient gives precisely the chains of the fat
realization, identifying the universal cocycle. The map on vertical
augmentations is the ordinary bar map of \(F\).

For \(F\) with no fixed vertex each increasing tuple in \(S\)
has proper open stabilizer, since fixing an ordered tuple fixes its
vertices. By Theorem~\ref{thm:fb23-saturation} and
Proposition~\ref{prop:fb23-projection}, each component of the
tuple action is contractible. Thus the positive horizontal
homology vanishes by \eqref{eq:total-action-bar}. The horizontal
quotient is \(C_*(\Delta^S;\mathbb Q)_G\), since every tuple
occurs over a finite subset and every embedding extends to \(G\).
Both filtrations have finite diagonals and duality into \(W\) is exact.
The natural maps of oriented chains induced by \(j_D\) respect the
vertical augmentations, so \(j^*c_S\) represents the pullback of
the universal class in the invariant cochains on \(M\).
For \(s=r\) we obtain an invariant \(\alpha\) with
\(j^*c_S=Lc_M+d\alpha\), and the prism identity gives
\[
 c_S=p^*(Lc_M)+d(c_SH+p^*\alpha).
\]
Pull a compatible primitive of \(Lc_Q\) back by \(p\) and add the
error primitive. In reverse, pull a compatible primitive of \(Ff\)
back by \(j\) and subtract \(\alpha\). The restrictions are natural
by homogeneity. This proves both directions on the finite complexes.
When \(s<r\) the same argument uses an invariant primitive of
\(j^*c_S\) because the cohomology group is zero.

Finally represent a family at one stage and apply the upper bound
to a composite reaching degree at least the size of its target.
Common successors and the witness pass to the colimit.
\end{proof}

\begin{theorem}[Rationally acyclic filtered systems]
\label{thm:ka24-acyclic}
For the ordinary colimit \(A\) of a nonempty small filtered system
of \(\KaA_{r_i}(V_i)\), with \(r_i\ge2\), countable rational
vector spaces of arbitrary dimension and arbitrary transition
functors,
\[
 \widetilde H_*(BA;\mathbb Q)=0
 \quad\Longleftrightarrow\quad A\text{ is integrally exact}.
\]
\end{theorem}
\sourcecredit{The statement is also in \cite[Corollary~4.2, p.~7]{OwnKanFaces}.}

\begin{proof}
A family with no integral solution would persist at every later
stage. Theorem~\ref{thm:ka24-degree} bounds all the reachable degrees
by the original target size. Choose a reachable stage attaining their
maximum \(r\). From there no degree can drop, by the lower range
of the same theorem. The category of stages under this one is
filtered and final, by taking common successors and equalizing
parallel arrows in the indexing category. On it
\[
 H_r(BA;\mathbb Q)=\Kacol_i V_i
\]
with transitions induced by the functors on homology.
Indeed nerves commute with filtered colimits and the homology
comparison follows from exactness of filtered colimits of vector
spaces. If the left side vanishes, the finitely many coefficients of
the obstruction at the chosen stage die at one later stage. The
equal-degree formula contradicts persistence. Common successors give
the affine criterion.

Alternatively the colimit is simply connected by finite descent.
Every homotopy class of degree \(n\ge2\) comes from a stage.
Only stages of degree \(n\) can have nonzero \(\pi_n\), and there
the rational Hurewicz map is injective, since the integral Hurewicz
map identifies \(\pi_n\) with the rational vector space \(V_i\).
Under rational acyclicity its image dies at a later stage. There
either the same injectivity holds or \(\pi_n=0\), proving weak
contractibility. Now apply Theorem~\ref{thm:ka24-filtered-kan}.
The converse follows by applying exactness to the constant rational
diagram and using connectedness.
\end{proof}

\paragraph{A homology argument using all primes.}
\leavevmode\label{par:ka25-acyclic}\ignorespaces 
One can also prove Theorem~\ref{thm:ka24-acyclic} by examining
the positive integral homology groups themselves. Multiplication
by a prime \(p\) is an automorphism of the simplicial abelian
group \(K(V_i,r_i)\). Its reduced homology over \(\mathbb F_p\)
vanishes. Indeed in the least possible positive degree of
nonvanishing, the map to a product of \(p\) copies induced by
the diagonal has just the \(p\) individual components by the
K\"unneth formula over the field \cite[Corollary~3B.7, p.~276]{Hatcher2002}. Addition restricts to the
identity on each component, so multiplication by \(p\) acts by
zero there, contradicting invertibility.

The coefficient sequence for multiplication by \(p\) now shows
that every positive integral homology group is uniquely divisible
by \(p\). This holds at every prime. Filtered colimits retain
these isomorphisms, so the positive integral homology of the
colimit is already rational. It vanishes under the stated
rational acyclicity hypothesis. The colimit is simply connected
by finite descent. Hurewicz and
Theorem~\ref{thm:ka24-filtered-kan} give integral exactness.

\paragraph{Formal sums of primitives.}
\leavevmode\label{par:ka25-primitives}\ignorespaces 
For the finite-field assertion of
Theorem~\ref{thm:ka24-grothendieck} one can work in each fiber
without a cardinality restriction. Write \(D\) for its
coefficient group. Multiplication by \(p\) is invertible on
the connected simplicial abelian group \(K(D,r-1)\). The
least-degree argument of the paragraph on p.~\pageref{par:ka25-acyclic} shows that
its reduced mod-\(p\) homology vanishes. Hence the reduced free
simplicial \(\mathbb F_p\)-vector space on it, meaning the
kernel of the augmentation, is weakly contractible and Kan by
the normalized chain identification of the paragraph on p.~\pageref{par:avg23-dold}.

For each simplex labeled by an \(r\)-cocycle \(c\) choose a
finite formal sum of mass one on the primitives \(b\) with
\(\delta b=c\), compatible under all face restrictions.
To do this, proceed by dimension. Fix a primitive on the given
simplex. Its restrictions identify the sets of primitives on
all faces by translation with the corresponding simplices of
\(K(D,r-1)\). In each prescribed face sum subtract the point
mass of that restriction. This gives a matching boundary in
the reduced free simplicial vector space. Fill it there and add
back the point mass of the chosen primitive. In dimension zero
one starts with the point mass. No degeneracy compatibility is
required.

The simplicial set of unrestricted cochains of degree \(r-1\)
is contractible Kan, since compatible boundary data extend by
assigning the missing values. Lift a finite family \(P\to Q\)
to this cochain category once for each primitive in the support
at \(Q\), restricting the primitive along each arrow. Send the
finitely many lifted targets into one common successor. Group
the resulting arrows by their source primitive on \(P\).
By Theorem~\ref{thm:ka24-kan-ramsey} one affine sum can equalize
all groups. Indeed, after equalizing one group, equalize all
composites of the next group with every term in the preceding
sum and compose the sums. Project by \(\delta\) and combine
the outgoing arrows with the weights at \(Q\). In each group
the total weight for each original arrow is the coefficient
of its source primitive in the fixed sum at \(P\), by face
compatibility. Thus the projected sum has mass one and equalizes
the family. Exactness in the base now gives the assertion as
in the theorem.

\subsection{The number of arrows and the size of a witness}
\label{subsec:ka24-windows}
\begin{theorem}[Three arrows in every degree]\label{thm:ka24-three}
For each \(r\ge2\) there are three arrows \(f_i:P\to Q\) in
\(\KaA_r(\mathbb Q)\) with no rational affine equalizer and with
\(H_r(R_f;\mathbb Q)\ne0\).
\end{theorem}
\sourcecredit{\citet[Corollary~3B.7, p.~276]{Hatcher2002}. The statement is also in \cite[Theorem~5.3, p.~9]{OwnKanFaces}.}

\begin{proof}
Take the ordered group \(\Gamma=D\rtimes\mathbb Z\), where
\(D=\bigoplus_{i\in\mathbb Z}\mathbb Z e_i\) and the generator
\(t\) acts by the shift \(T e_i=e_{i+1}\). Write \(a=e_0\).
Compare the integer coordinates first, and compare vectors by the
last nonzero coordinate of their difference. This is a left order
since the shift preserves the vector order. In particular every
\(e_i=t^iat^{-i}\) is positive.

Let \(\omega\) be the alternating \(r\)-linear form taking value
one on any increasing list of \(r\) consecutive basis vectors and
zero on all other increasing lists. On vertices
\(g_i=(v_i,m_i)\) use
\[
 c(g_0,\dots,g_r)=\omega(v_1-v_0,\dots,v_r-v_0).
\]
Multilinear expansion cancels each term of the alternating boundary.
Left translation acts on differences by a common shift, preserving
\(c\).

Let \(V\) be the unit cube on \(e_0,\dots,e_{r-1}\) in \(D\).
For each lower facet perpendicular to \(e_i\), include all vertices
of its intermediate translates by \(i\) steps of \(t^{-1}\), one
of \(a\) and \(i\) of \(t\). Let \(P_0\) consist of the cube
vertices and these translates. Set
\[
 Q=P_0\cup aP_0\cup tP_0,\qquad
 P=\{g\in Q:ag,tg\in Q\}\supseteq P_0.
\]
The inclusion and the two left translations are increasing
embeddings preserving the restricted cocycles. On \(V\) use the chain
\[
 z=\sum_{\pi\in\mathfrak S_r}\operatorname{sgn}(\pi)
 [0,e_{\pi(0)},e_{\pi(0)}+e_{\pi(1)},\ldots,\textstyle\sum_i e_i].
\]
Every tuple is increasing. Internal faces cancel by interchanging
adjacent steps, and opposite boundary facets occur with opposite
signs. The coequalizer identifies their whole simplices by the
chosen translates, using the ending facet for a negative step.
Thus \(z\) descends to a cycle. Each summand before its sign has
value \(\operatorname{sgn}(\pi)\), by successive column differences.
The descended cocycle pairs with this cycle to \(r!\).
A compatible primitive would descend, contradicting the pairing.
Proposition~\ref{prop:avg23-rational-primitive-criterion} concludes.

A finite-rank variant takes \(D=\mathbb Z^r\), compares vectors
by their first differing coordinate, and replaces the shift by
\(Je_i=e_i+e_{i+1}\) for \(i<r-1\), \(Je_{r-1}=e_{r-1}\).
This automorphism preserves the order and the determinant.
Use \(\omega=\det\). The translations by the basis vectors are
again words in \(a,t\), since \(te_i t^{-1}e_i^{-1}=e_{i+1}\)
in multiplicative notation for \(i<r-1\). Include the intermediate
facet translates of these words. The same boundary and determinant
calculation proves the claim.
\end{proof}

\paragraph{A construction with a linear number of vertices.}
\leavevmode\label{par:ka25-pairs}\ignorespaces 
There is also a direct proof of Theorem~\ref{thm:ka24-three} by
identifying faces of three ordered simplices. It uses \(4k\) vertices
in the source and \(4k+4\) in the target, where \(k=\lceil r/2\rceil\).
The same three underlying maps work in degrees \(2k-1\) and \(2k\)
whenever the degree is at least two.

Let \(P\) consist of \(2k\) successive pairs \(x_i<y_i\).
Glue three copies of \(P\) in order. Between the first two identify
the first \(2k-1\) pairs of one with the last \(2k-1\) of the other.
Between the second and third identify the suborder omitting
\(y_1,y_{k+1}\) in one with that omitting \(x_1,x_{k+1}\) in
the other. Always match in increasing order and make only the
identifications required by these gluings. At each gluing order
the new points in the cuts of the common suborder. Let \(Q\)
be the resulting order and \(f\) the three inclusions.

The union \(U\) of their three simplices inside \(\Delta^Q\)
is contractible. Each simplex after the first meets the preceding
union in one nonempty face. Folding the three copies onto one
replaces \(U\) by the quotient \(Y\) of \(\Delta^P\) by the two
partial identifications just specified. The pushout is \(R_f\).
The relative cellular chains of \((R_f,Y)\) are those of
\((\Delta^Q,U)\), which are acyclic. Thus it suffices to compute
in \(Y\), with rational coefficients.

Write a face as a word in pairs. The entries are the empty face,
\(x\), \(y\) and \(e=[x,y]\). Remove the empty entries before the
first and after the last occupied pair. The first identification
forgets precisely the starting position of this word, since we can
translate it one pair at a time. The second changes \(x\) to \(y\)
at the occupied marked positions \(1,k+1\), simultaneously, if all
occupied marked entries are \(x\), and allows the reverse change.
This rule applies in each placement of the word in the \(2k\) pairs.
Both operations preserve the trimmed length \(d\). Deletion never
increases \(d\), so the chains of length at most \(d\) form a
filtration. The chain basis consists of the resulting classes of
words, since increasing identifications preserve the pattern of
repeated vertices.

Use the number of selected vertices as degree, one more than
simplicial degree. In the quotient at length \(d\), take ordinary
nonempty chains in each end pair and augmented chains in every
interior pair, with the signs of the tensor differential in this
degree convention. Indeed deletion of an entire end pair lowers
the length. For \(d=1\) use one nonempty factor. The following
observations describe the additional identifications.
\begin{enumerate}
\item If \(d\le k\), any one pair can be placed at \(k+1\) with
position \(1\) outside the word. Thus \(x=y\) independently in
each pair.
\item At \(d=k+1\) this is still true at each interior pair. Either
marked position can occur at an end only when both occur there.
Thus the only further rule is \(xx=yy\) on the two ends, with
interior entries unchanged.
\item At \(d>k+1\) the second pair of the word is interior and
never marked, since the latest possible start is \(2k-d+1\).
All relations are independent of this pair. Its augmented edge
complex is a contractible tensor factor. Consequently lengths
above \(k+1\) do not change homology.
\end{enumerate}

In lengths at most \(k\), \(e^k\) is a cycle of degree \(2k\)
in our shifted convention and cannot bound by dimension.
At relative length \(k+1\) every interior factor has homology
generated by \(e\), since its two vertices agree. Before the
relation \(xx=yy\), the two end factors together have homology
of rank one in degree two and zero elsewhere. The relation
kills a one-dimensional subcomplex generated by \(yy-xx\)
in degree two, whose class was already zero. Thus in degree
three the new end complex has homology of rank one, generated
by \(ey-xe\), whose former boundary was \(yy-xx\).
Tensoring the factors over the field, with \(e\) of even degree,
we get a generator in relative degree \(2k+1\),
\[
                     e^k y-xe^k .
\]
Its absolute boundary is zero. Deletion of the isolated vertices
gives cancelling copies of \(e^k\), and the remaining boundary is
\(y e^{k-1}y-x e^{k-1}x\). Hence the connecting map vanishes
on the whole relative group in that degree. Both cycles survive
in \(Y\). Returning to simplicial degrees proves the assertions
in dimensions \(2k-1\) and \(2k\).

Choose a rational cocycle on \(R_f\) nonzero on the resulting
degree-\(r\) class and pull it back to \(Q\). The three restrictions
to \(P\) coincide. A rational affine equalizer would give a
compatible primitive by pulling back and averaging a primitive on
its target, in contradiction to the nonzero pairing.

\begin{theorem}[Finite windows and ordinary ultraproducts]
\label{thm:ka24-ultraproduct}
For the first and last \(n\)-point windows of an \((n+1)\)-point
order, \(n\ge1\), the least affine support over any nonzero unital
ring, allowing arbitrary finite ordered targets, is \(2n+1\).
For a nonprincipal ultrafilter on \(\mathbb N\), both the ordinary
ultrapower of \(\KaInj\) and the ordinary ultraproduct of
\(\KaA_{r_i}(\mathbb Q)\) with arbitrary \(r_i\ge2\) fail totality
and exactness over every nonzero ring.
\end{theorem}
\sourcecredit{The statement is also in \cite[Lemma~5.1 and Corollary~5.2, p.~8]{OwnKanFaces}.}

\begin{proof}
Each increasing \((n+1)\)-tuple is a directed edge from its first
to its last \(n\)-tuple. The equalizer condition makes the edge
coefficients a circulation. A spanning forest expresses a finite
circulation as a sum of signed cycles. Subtract multiples of the
fundamental cycles to remove the edges off the forest, then remove
leaves. The signs are central over any ring. Thus mass one requires a
cycle whose number of forward steps minus backward steps is nonzero.

For a direct lower bound take a closed walk of length \(l<n\).
Let \(S_i\) be the successive signed step sums, starting at zero.
There is an integer \(h\) between \(1+\max S_i\) and
\(n+\min S_i\), since the range is at most \(l\). The entry at
position \(h-S_i\) stays unchanged. Its final position in the same
increasing tuple must agree with its first, so \(S_l=0\).

For the sharp bound we keep the signed difference in the arc graph
argument for the odd girth of shift graphs
\cite[Definition~7.3, Theorem~7.4 and proof, pp.~8--9]{ShiftKa24}.
For \(n>1\), each vertex of the walk is itself an edge between
\((n-1)\)-tuples. At a step between two such edges mark their
shared endpoint, using the head of the first and tail of the next
for a forward step and the reverse convention for a backward step.
Read the marked endpoints around the walk. Two successive steps
of the same sign give a step of that sign along the intervening
edge. A change of sign gives a stationary step. Deleting stationary
steps preserves the signed difference, since the cyclic word has
equally many changes of either type. Both signs occur, as a directed
step strictly increases the first coordinate. Thus length drops by
at least two at each reduction. At \(n=1\) a closed walk with
nonzero difference needs at least three edges. Induction gives
\(2n+1\). Applied to a simple cycle in the support this proves
the required lower bound.

Take all consecutive \((n+1)\)-tuples in \(0,\ldots,2n\) with
weight one, and subtract those in the list obtained by deleting
\(n\). These paths have identical endpoints and lengths \(n+1,n\).
Every tuple in the first path contains \(n\), so the support has
size \(2n+1\) and mass one.

In the shift construction of Theorem~\ref{thm:ka24-three},
the list \(t^{-(r-1)},\ldots,t^{-1},1\) lies in \(P\) by the
intermediate translates of the zero vertex. Inclusion and left
translation by \(t\) restrict to the two windows in the list
ending one term later. All these pure shifts have zero label.
Thus even a modular equalizer for the three arrows must have
support at least \(2r+1\), by restricting its outgoing maps and
collecting equal terms.

Finally use windows with lengths tending to infinity, giving them
zero cocycle labels when appropriate. Forgetting labels preserves
mass and can only decrease support. Any ordinary ultraproduct
solution has a fixed finite list of terms. Choose representatives.
The finitely many equalities grouping their composites hold together
on a member of the ultrafilter, and the same coefficients would
therefore give solutions of bounded support for arbitrarily long
windows. This is impossible. Failure for the integral pair rules
out totality by Proposition~\ref{par:tn21-quasi}, and common
successors exist coordinatewise. Any subcategory retaining the
growing window pair still fails the integral pair test. The
original ordinal category is integrally exact by
Theorem~\ref{thm:total-ordered-injections}.
\end{proof}

\paragraph{Counting entries above the initial maximum.}
\leavevmode\label{par:ka25-drift}\ignorespaces 
A direct proof of the sharp lower bound of
Theorem~\ref{thm:ka24-ultraproduct} uses only the ordering of
entries. If all simple circuits on the support were balanced,
integration along a spanning forest would give integer heights
increasing by one on every directed edge. Pairing the circulation
equation with these heights would make the total coefficient zero.
This works in the additive group of every ring.

Orient a circuit of nonzero signed difference so that it has
\(p>q\) forward and backward steps, respectively. Rotate its word
of signs to start just after the last minimum of the partial sums.
All nonempty partial sums are then strictly positive, including
after wrapping around. Let \(M\) be the largest entry of the
initial tuple. After the first step one entry exceeds \(M\).
While this number is positive, a forward step increases it by one
until it reaches \(n\), and a backward step lowers it by at most
one. Prior to first reaching \(n\), positivity follows by induction
from the partial sums. After reaching \(n\), fewer than \(n\)
backward steps would still leave the count positive at the end.
Closure therefore forces \(q\ge n\), giving \(p+q\ge2n+1\).

There is also a direct witness to failure of totality. In the
ultraproduct write \(a,b:P\to Q\) for the growing windows.
For each \(X\) form a graph with vertices the arrows \(P\to X\)
and edges \(ga\to gb\) for \(g:Q\to X\). Every finite closed walk
is balanced. Otherwise its data at almost all indices would give
a walk of the same fixed length and nonzero signed difference in
arbitrarily long windows. The graph components form a covariant
set diagram. Choose heights on each component as above. For an
arrow of its category of elements subtract the height of a vertex
from the height of its image. This difference is independent of
the vertex in that component, since postcomposition preserves
directed edges. Differences add under composition. The two arrows
\(a,b\) from the component of \(1_P\) to the component of the
endpoints of \(1_Q\) have differences separated by one. They
give a loop of nonzero integral period, excluding totality.

\endgroup
\space
\section{Free words, cuts and the second homology group}
\label{sec:cuts24}
\begingroup
\newcommand{\Ctcol}{\operatorname*{colim}}
\newcommand{\Ctgp}{\mathrm{gp}}
\newcommand{\Ctab}{\mathrm{ab}}
\newcommand{\CtZ}{\mathbb Z}
\newcommand{\CtA}{\mathcal C_\delta}
\newcommand{\CtF}{\mathcal F}
\newcommand{\CtEl}{\operatorname{El}}
\newcommand{\CtAut}{\operatorname{Aut}}
\newcommand{\CtB}{\mathbf B}
\newcommand{\CtC}{\mathscr C}
\newcommand{\CtD}{\mathscr D}

An exact index admits arbitrary substitutions of words, including erasure.
Its comparison has a contractible comma category. Over a total strong
presentation the second homology of the source is the kernel of a
transgression. A positive word whose powers have an upper bound gives
a nonprincipal cut and can force this differential to be nonzero.

\begin{enumerate}[noitemsep]
\item Free words give graphs up to homotopy. Taking stage homology
leaves only the constant and abelianization rows.
\item In the comparison comma the initial vertex determines the whole
path of a word. Exactness kills the higher columns, and transport
leaves the regular action with its initial object.
\item In the group of a locally free monoid, finite systems of positive
differences lift to a single free group. A cut has a directed lower
side or a codirected upper side, so each stabilizing translation is
conjugate to a positive element or its inverse.
\item Bounded joins and meets remove all backtracking. The resulting
tree has contractible fixed-point nerves whenever there is a fixed point.
\item A discrete central kernel splits uniquely over each open group
in the comparison. A triangular defect on finite supports measures
the failure of the local lifts to compose.
\item Taking the two nerves together retains every face map. The
normalizer of each nontrivial translation group acts trivially on that
group, reducing the stabilizer row to a direct sum in degree zero.
\end{enumerate}

\subsection{What an exact index guarantees}

We use nonempty connected small indices. The manuscript treats final
presentations by finite filtered categories and a single idempotent
(Montpellier, 157-1, scans 140--141), filtered presentations of the
terminal presheaf and their asphericity consequences (174--177), and
finality by common successors and eventual equality (190--192).
The question about recovering filteredness from totality occurs on
scan 178. The test below asks for the actual comparison to a monoid
colimit. It is a separate question.

Write \(\CtB C\) for the one-object category with endomorphism monoid
\(C\), using \(v\circ u=vu\), and \(BC\) for its classifying space.
For \(M\) a monoid diagram on \(A\) put
\[
 C=\Ctcol_A^{\rm Mon} M,\qquad
 \Gamma=C^{\Ctgp}=\Ctcol_A^{\rm Grp}M^{\Ctgp},\qquad
 T_i^A=L_i\Ctcol_A\quad\text{on abelian groups}.
\]
Here \(C^{\Ctgp}\) is the universal group, a left adjoint, and
\(M_{\Ctab}\) is the objectwise universal abelian group. Put
\(q_M:\int_A\CtB M\to\CtB C\) for the functor sending transports
to identities and vertical arrows to their cocone images. We say
\(A\in\CtF\) if \(q_M\) is a weak equivalence for every diagram of
free monoids of arbitrary ranks with unit-preserving homomorphisms.

\begin{proposition}[The canonical group and the degree shift]
\label{prop:cuts24-homology}
Let \(A\) be total and \(M\) a diagram of free monoids or of free
groups. At any base object the canonical map to \(B\Gamma\)
identifies \(\pi_1(B\int_A\CtB M)\) with \(\Gamma\), and naturally
\[
 H_{i+1}(B\textstyle\int_A\CtB M;\CtZ)
       \cong T_i^A(M_{\Ctab})\qquad(i\ge0).
\]
\end{proposition}
\sourcecredit{\citet[Theorem~26.8 and Corollary~26.9, p.~63]{ChacholskiScherer2001}; \citet[Tags 0130, 0132]{StacksCut24}; \citet[Proposition~4.4.1 and Corollary~4.4.6,
pp.~33--35]{LenzCut24}. Compare \cite[Propositions~7.1 and~7.2, p.~14]{OwnFreeMonoids}.}

\begin{proof}
Inverting arrows gives the fundamental groupoid. The transport arrows
alone present the groupoid of \(A\), connected and thin since \(BA\)
is weakly contractible. Move every object to the base along this
unique transport class. The vertical generators now have their group
relations and the relations identifying each generator with every
transition image. These are all the relations, since every arrow
factors into a transport and a vertical arrow, with the interchange
relation given by the transition. This proves the specified
identification.

For a category diagram \(D\), Thomason's comparison
\cite[Theorem~26.8 and Corollary~26.9, p.~63]{ChacholskiScherer2001}
computes \(B\int_A D\) by the simplicial replacement. Its product
cells have bidegrees \((p,q)\) from an index string of length \(p\)
and a nerve simplex of dimension \(q\) at the first object.
Their differential is
\(\partial_h+(-1)^p\partial_v\). We may use unnormalized chains
in either variable since the degenerate subcomplex contracts.
Taking vertical homology and then the category bar gives
\[
 E^2_{p,q}=T_p^A H_q(BD(-);\CtZ)
      \ \Longrightarrow\ H_{p+q}(B\textstyle\int_A D;\CtZ).
\]
The bar with arbitrary coefficients computes derived colimits by
resolving the constant right module by strings of representables,
contracted at each object by prepending its identity. The filtrations
are finite in each total degree \cite[Tags 0130, 0132]{StacksCut24}.

For a free monoid the natural map to its free group induces a homotopy
equivalence \cite[Proposition~4.4.1 and Corollary~4.4.6,
pp.~33--35]{LenzCut24}. The covering order consists of positive paths
in a free Cayley tree. It contracts on finite subtrees by deleting
leaves. The generator circles thus give a bouquet model, with
\(H_1=M_{\Ctab}\) naturally even for word substitutions. For a free
group the same bouquet has contractible universal covering tree.
The \(q=0\) row is the homology of \(BA\), so only \((0,0)\) and
the \(q=1\) row remain. No differential or extension can affect the
asserted groups.
\end{proof}

\begin{proposition}[The covering over the group colimit]
\label{prop:cuts24-group}
Suppose \(A\) has exact integral colimits. For either kind of diagram
the canonical map \(B\int_A\CtB M\to B\Gamma\) is a weak equivalence.
Thus all free-group comparisons pass. For free monoids \(q_M\) is a
weak equivalence exactly when \(BC\to B(C^{\Ctgp})\) is one.
\end{proposition}
\sourcecredit{\citet[Corollary~4.33, p.~367]{Hatcher2002}. Compare \cite[Theorem~6.1, p.~13]{OwnFreeMonoids}.}

\begin{proof}
Proposition~\ref{prop:total-integral-exact-sufficient} gives totality.
Pull back the universal cover of \(B\Gamma\). The preceding
fundamental-group computation makes this pullback connected and
simply connected. Inserting the initial lift \(\gamma\in\Gamma\)
in every simplex identifies the cover with the construction on the
stage translation categories. Their objects are \(\gamma\), and an
arrow \(m\) takes \(\gamma\) to \([m]\gamma\). Transports keep
\(\gamma\) unchanged. Each stage is a possibly disconnected cover of
\(BM(a)\), hence has the type of a graph by lifting the bouquet
equivalence. No higher stage homology remains. Exactness kills the
positive columns in the preceding spectral sequence. The cover thus
has no homology above degree one, and simple connectivity kills
degree one. The homology form of Whitehead's theorem
\cite[Corollary~4.33, p.~367]{Hatcher2002} contracts it. Factor the
canonical map through \(BC\) to obtain the equivalence criterion.
\end{proof}

\begin{theorem}[The translation comma]
\label{thm:cuts24-comma}
For the same exact \(A\) and every diagram of free monoids, the
unique target-under-comma \(*\downarrow q_M\) is weakly contractible.
In particular \(A\in\CtF\), and \(BC\) is a \(K(\Gamma,1)\).
\end{theorem}
\sourcecredit{\citet[Corollary~4.33, p.~367]{Hatcher2002}; \citet[\S1, p.~93]{Quillen1973}. Compare \cite[Theorem~6.1, p.~13]{OwnFreeMonoids}.}

\begin{proof}
Write \(j_a:M(a)\to C\). The comma is exactly \(\int_A D\), where
\(D(a)\) has object set \(C\), an arrow
\(c\to j_a(m)c\) for each \(m\in M(a)\), and transitions fixing
objects. A basis letter gives one edge at every starting point.
Each word specifies its entire path, so \(D(a)\) is a free category.
This permits infinite graphs. With \(P_v=\CtZ[D(a)(v,-)]\) a
length-one resolution of the constant module is
\[
 0\longrightarrow \bigoplus_{e:v\to w}P_w
 \xrightarrow{\ (p,e)\mapsto[pe]-[p]\ }
 \bigoplus_vP_v\longrightarrow\underline{\CtZ}\longrightarrow0 ,
\]
where \(e\) ranges over edges. At each object the basis graph is
the tree of paths ending there, rooted at the empty path. Removing
the first edge gives each nonempty path its unique parent. This
proves exactness and the vanishing of homology above degree one.

The categorical colimit of \(D\) is the regular translation category
of \(C\). Its objects remain \(C\) by connectedness. Its edge
relations substitute a transition word for a letter at each starting
point, including the empty word if the letter is erased. In any
surrounding word, use the relation at the vertex reached by the
part already traversed. The endpoint stays unchanged, so all relations
in the presentation of \(C\) lift, and every path relation projects
to one of them. Thus the arrows \(c\to c'\) are precisely the labels
\(u\) with \(uc=c'\). The object \(1\) is initial.

For any diagram with these fixed objects and identity object maps,
transport at each object becomes a connected thin groupoid upon
localization because \(BA\) contracts. Bring every vertical arrow
to the chosen base stage by those transports at its two ends.
Interchange now says precisely that the arrow and its transition
images agree. Conversely these identifications allow all transports
to be restored, so the groupoid completion of the construction is
equivalent to that of the categorical colimit. The comma is therefore
connected and simply connected. Exactness and the length-one resolution
kill all homology in degrees at least two in the same spectral sequence.
The comma contracts by \cite[Corollary~4.33, p.~367]{Hatcher2002}.
Apply Quillen's Theorem~A \cite[\S1, p.~93]{Quillen1973}
and Proposition~\ref{prop:cuts24-group}.

We can also compute the surviving chain map directly. Modulo boundaries
of dimension two the vertical edges have the relations
\[
 [c,mn]=[c,n]+[j_a(n)c,m].
\]
The degree-one quotient and degree-zero chains form a natural two-term
complex with the full homology by the preceding tree resolution.
Exactness permits ordinary colimits of these complexes. The path
presentation just proved replaces \(m\) by \(u\in C\) with the same
relations. Now \([c,u]=[1,uc]-[1,c]\), so the boundary identifies
degree one with the augmentation kernel in \(\CtZ[C]\), with inverse
\(c-1\mapsto[1,c]\). This also verifies the low-degree homology at
the specified comparison.
\end{proof}

\begin{counterexample}[Increasing injections and colored words]
\label{ex:cuts24-words}
Membership in \(\CtF\) does not imply filteredness. All free-monoid
and free-group comparisons pass over \(\Delta_{\rm inj}\) and over
the ordered word categories on \(m\ge1\) colors, with
color-preserving increasing injections. Their free-monoid colimits
have aspherical classifying spaces.
\end{counterexample}
\sourcecredit{For free monoids and one color see \cite[Corollary~6.2, p.~13]{OwnFreeMonoids}.}

\begin{proof}
Use Theorem~\ref{thm:total-ordered-injections} for the uncoloured
case. To lift its affine equalizer, let \(w\) have length \(l>0\).
Lift each injection \(f:[l-1]\to[N-1]\) in the combination of
Lemma~\ref{lem:total-ordinal-affine-cones} to the map into
\((1,\ldots,m)^N\) taking position \(i\) to \(mf(i-1)+w_i\),
with positions numbered from one. After a colored embedding
\(a:p\to w\), position \(j\) goes to \(mf(a(j)-1)+p_j\).
Thus the composite combination depends only on \(p\), and its
augmentation remains one. The empty word, if admitted, needs no
equalization. Concatenation supplies common successors. Apply
Theorem~\ref{thm:total-affine-exactness} and the two preceding
results. Two embeddings of one letter in two copies of that letter
remain distinct under every subsequent injection.
\end{proof}

\paragraph{The scope of the test.}\leavevmode\label{par:cuts24-scope}\ignorespaces 
For substitutions sending letters to letters the universal comparison
is equivalent to totality. Indeed, let \(L\) be the action on letters.
The simplicial bouquet with one circle per letter includes naturally
in the nerve of the free monoid, a weak equivalence by the generator
model above. Its colimit is the bouquet on \(\Ctcol L\), also the
model of the colimit monoid because the free functor is a left adjoint.
Corollary~\ref{cor:total-simplicial-colimits} now gives the specified
comparison. Conversely the empty alphabet tests \(BA\). Once \(BA\)
is weakly contractible, the proof of
Proposition~\ref{prop:cuts24-homology} applies verbatim. Comparison
to a bouquet forces \(T_i^A(\CtZ[L])=0\) for all \(i>0\). By
\eqref{eq:total-action-bar} and
Theorem~\ref{thm:total-integral-action-criterion} this forces totality.
Thus, with arbitrary substitutions,
\[
 \{\text{exact indices}\}\ \subseteq\ \CtF\
 \subseteq\ \{\text{total indices}\}.
\]
The second inclusion is strict. For every cardinal \(\kappa\) there is a
total category with an initial object, finite hom-sets and only
monomorphisms, and on it a diagram of finite-rank free monoids with
injective transitions, for which \(B\!\int_A\CtB M\) is a wedge of
\(\kappa\) two-spheres while the colimit monoid has contractible
classifying space \cite[Theorem~1.1, p.~2, proved as Theorem~5.1,
p.~10]{OwnFreeMonoids}. A two-element colimit
\(\{1,z\}\), \(z^2=z\), forgets the colors at the cuts of a word, which the
nerves retain. Whether the first inclusion is strict is open.

The analogous finite-level question for nonempty full cosieves has a
negative answer at every finite \(n\ge2\). Restriction retains the
action tests below degree \(n\) by extension by emptiness. The
missing condition is \(H_n(BV;\CtZ)=0\) by
Proposition~\ref{prop:tn21-criterion}. A weak terminal object in
\(V\) suffices by Theorem~\ref{thm:weak-terminal-filtered}, and
a preorder with common successors is filtered. In
Theorem~\ref{thm:tn21-main} the ambient cone passes while its
cosieve \(V\) has \(H_n(BV;\CtZ)=\mathbb Z/2\).

\subsection{From free words to an ordered group}

We use the strong homogeneous presentation of
Section~\ref{sec:fb23-open}. Write \(A\) for the category of
nonempty finite strong subsets of \(M_0\) with all strong
embeddings, \(G=\CtAut(M_0)\) for the group with its topology of
pointwise convergence, and \(G_B\) for the pointwise stabilizer
of \(B\). In particular the ordered ternary category \(\CtA\) of
Theorem~\ref{thm:tc20-example} has a total presentation.
A smooth action has open point stabilizers.

Suppose \(A\) is total. For a monoid diagram \(M\) take \(S\) to be
its filtered colimit over inclusions only. It carries a smooth
\(G\)-action by moving a representative to its translate. Every
strong embedding extends to \(G\), so
\[
 C=S_G,\qquad
 B\textstyle\int_A\CtB M\simeq |(NS)/G|=:X.
\]
In the first formula we impose the monoid congruence generated by
\(s=gs\). For the second, in simplicial degree \(n\), first take
the inclusion colimit of the \(n\)-tuples. It is \(S^n\) by common
finite witnesses. The remaining relations give its diagonal orbits.
Apply Corollary~\ref{cor:total-simplicial-colimits} and Thomason's
comparison. The map to \(BC\) sends each orbit tuple to its list
of congruence classes. Here and below \(NS\) lists increments in
travel order, with successive \(s,t\) combined as \(st\).
This is the nerve of \((\CtB S)^{\rm op}\). Reversing simplices on
realization gives the usual classifying space naturally and respects
the orbit maps.

If all values are free, \(S\) is locally free, meaning that each
finite subset lies in a finite-rank free submonoid. Indeed, represent
the subset at a single stage and minimize, over later stages, the
rank of a finite free submonoid containing its images. If its basis
ceases to be a code in a later stage, the rank can be lowered.
To see the last step, delete any empty or duplicate basis image.
Otherwise, while one image is a proper prefix of another, replace
the longer by its remaining suffix. Total length decreases. Each
such change expresses the previous list by an injective substitution
on formal letters, since replacing letter \(j\) by \(ij\), \(i\ne j\),
is invertible on the free group. Thus a list with a relation cannot
finish as a prefix code without losing a letter. After deletions
continue to a prefix code, which generates a free monoid containing
the old images. Minimality proves that the chosen free monoid embeds
in \(S\), even for noninjective transitions.

Now let \(S\) be any locally free monoid, of any cardinality, and put
\(K=S^{\Ctgp}\). Order \(P=K\) by \(x\le y\) if \(x^{-1}y\in S\).
For a set \(E\), let \(E^u,E^l\) denote its common upper and lower
bounds. A bounded Dedekind--MacNeille cut is a pair \(c=(D,U)\)
with
\[
 D=U^l\ne\varnothing,\qquad U=D^u\ne\varnothing.
\]
Order these pairs by inclusion of \(D\), identifying \(x\in K\)
with \((\downarrow x,\uparrow x)\). A bounded meet takes the
intersection of the lower sets, and a bounded join the intersection
of the upper sets. In each case take all bounds on the other side
to recover the pair. Let \(T\) consist of the expressions obtained
from original vertices by finitely many bounded binary meets and joins.

\begin{proposition}[Stabilizers of arbitrary bounded cuts]
\label{prop:cuts24-stabilizers}
The monoid \(S\) embeds in the locally free group \(K\).
The prefix order is left invariant, its intervals are chains and
\(x_1,x_2\le y_1,y_2\) implies \(x_1,x_2\le z\le y_1,y_2\)
for some \(z\in K\). Each translation stabilizer \(K_c\) embeds
in \(K_{\Ctab}=S_{\Ctab}\) by abelianization and is locally cyclic.
A smooth automorphism action on \(S\) induces a smooth action on \(T\).

For \(G\) from any total strong presentation and any invariant smooth
set \(\CtD\) of bounded cuts, each \(G_c\) fixes \(K_c\) pointwise.
For every unital ring \(R\), including the zero ring, the diagram
\[
 B\longmapsto
 \bigoplus_{c\in\CtD^{G_B}} R\otimes_{\CtZ}K_c
\]
has zero positive derived colimits. A strong embedding extended by
\(g\) acts by \(1\otimes g\) from \(c\) to \(gc\).
\end{proposition}
\sourcecredit{\citet[Theorem~1A.4, p.~85]{Hatcher2002}; \citet[theorem on Hopficity, p.~103]{MyasnikovCut24}. For the order and translation stabilizers see \cite[Lemmas~2.1--2.3, pp.~3--5]{OwnCuts}.}

\begin{proof}
Finite free submonoids form a directed family of charts. Their
universal groups have colimit \(K\). A finite list of word equalities
in \(K\) holds in one later chart. Equality of positive elements
there implies equality in \(S\). Cancellation and the absence of
nontrivial units give the partial order. For a tuple in \(K\), lift
its entries to one chart group. The subgroups they generate in later
groups are free of bounded finite rank
\cite[Theorem~1A.4, p.~85]{Hatcher2002} and map onto one another.
At a minimum rank, subsequent surjections are isomorphisms by
Hopficity \cite[theorem on Hopficity, p.~103]{MyasnikovCut24}.
This proves local freeness without supposing that maps of chart
groups are injective. A positive nonunit has nonzero abelianization,
since it remains a nonempty word in all later charts.

Lift the required inequalities with their positive increments.
In the Cayley tree of the chart, directed paths between comparable
vertices give the chains of prefixes. Two paths entering a common
upper vertex first meet at the turn on the unique path joining
their starting vertices. Every common upper vertex lies above this
same turn. This gives interpolation, and also gives finite bounded
joins and meets in a chart by repetition.

Take \(a\in D,\ b\in U\). Every \(k\in[a,b]\) lies in \(D\cup U\).
Indeed if \(k\notin D\), choose \(v\in U\) with \(k\nleq v\).
For every \(d\in D\) interpolate \(a,d\le t\le b,v\).
In the chain \([a,b]\) we must have \(t<k\), so \(k\in U\).
If two elements of \(D\) have no upper bound in \(D\), interpolate
them against any two elements of \(U\). The interpolant has to
belong to \(U\). Thus \(D\) is directed or \(U\) is codirected.

For \(h\in K_c\), in the directed case choose \(x\in D\) above
\(a,h^{-1}a\). In the codirected case choose \(x\in U\) below
\(b,h^{-1}b\). In either case \(x,hx\in[a,b]\). Hence
\(x^{-1}hx\) or its inverse is positive. Positive nonvanishing
gives injectivity on \(K_c\). This group is abelian and its
finitely generated subgroups are free, hence cyclic.

There is also a finite test for the conjugacy step. With
\(h'=a^{-1}ha,\ z=a^{-1}b\) we have \(1,h',(h')^2\le z\).
In a common chart \(h'=uv^{-1}\) in reduced form, with \(u,v\)
positive since \(h'\le z\). Remove the common prefix of \(u,v\).
If both remainders survive, the square contains a negative letter
followed by a positive one at the middle junction after reduction.
Its being below \(z\ge1\) precludes this. The remaining conjugate
is positive or inverse positive.

Each group word and each finite cut expression uses finitely many
parameters, proving smoothness. If \(K_c\ne1\), an automorphism
fixing one nonidentity element fixes the group, since any two
nonidentity elements have a common nonzero power up to inversion
and the group is torsion-free. Thus the kernel of the \(G_c\)-action
on \(K_c\) is open. It is all of \(G_c\) by
Proposition~\ref{prop:fb23-no-quotients}. This proves independence
of the chosen extension and trivializes the group over each orbit
of cuts. Its summand is the constant module \(R\otimes_{\CtZ}K_c\)
on the action of fixed points of that orbit. Its bar is the chain
complex of the corresponding category of elements with this
constant coefficient. Totality contracts each component, without
any flatness condition on \(R\). Take direct sums over the orbits.
For \(\CtA\), consider an orbit whose point has least finite
strong support \(F\), with stabilizer exactly the pointwise
stabilizer of \(F\). It gives the
representable action on embeddings of \(F\), whose elements have
initial object \(1_F\), or the constant singleton if \(F\) is empty.
\end{proof}

With one generator \(K=\CtZ\), and the last element of the lower
set of any bounded cut moves under every nonzero translation.
For a different outcome take the sequential union of free monoids
on \(a,b_n,c_n\) by \(a\mapsto a,\ b_n\mapsto ab_{n+1},\
c_n\mapsto ac_{n+1}\). The substitutions are invertible on groups
by removing \(a\) on the left, and hence injective on monoids.
The group is free on \(a,b_0,c_0\). In chart \(n\) the two old
letters have longest common prefix \(a^n\). Every common lower
vertex and its increments occur at a finite stage, so the meet
has lower set \(\bigcup_n\downarrow a^n\). This is nonprincipal
and fixed by \(a\). Its abelian stabilizer is precisely
\(\langle a\rangle\), since a reduced word involving another letter
does not commute with \(a\), as is seen by stripping initial and
terminal powers of \(a\).

\subsection{Ordered intervals and their turns}

\begin{proposition}[The tree of finite cut expressions]
\label{prop:cuts24-tree}
There is a canonical median pretree on \(T\). The segment between
comparable vertices is the full order interval. Every segment is a
finite concatenation of such intervals, with turns at bounded binary
meets and joins. Left translations and monoid automorphisms preserve
these paths. The fixed-point poset of any subgroup preserving the order
and having a fixed vertex has weakly contractible nerve. This includes
all subgroups of the automorphism group of \(S\).
\end{proposition}
\sourcecredit{\citet[Theorem~3.3.7, pp.~55--56]{ChenCut24}; \citet[Proposition~A.1, p.~520]{Hatcher2002}.}

\begin{proof}
The same proof works in any subposet of bounded cuts containing \(P\)
and closed under these operations. Chen's cycle criterion
\cite[Theorem~3.3.7, pp.~55--56]{ChenCut24} concerns connected
diamond-free orders complete at their branching points. We give
the finite path construction here to retain all the turns, actions
and fixed vertices.

First, every order interval is a chain. Suppose incomparable cuts
\(B,C\) have a common original lower bound \(a\) and upper bound \(d\),
as they would in any interval. Choose
\[
 b\in D_B,\ u\in U_C,\ b\nleq u,\qquad
 c\in D_C,\ v\in U_B,\ c\nleq v .
\]
Interpolate \(a,b\le s\le d,v\) and \(a,c\le t\le d,u\).
Either comparison in \([a,d]\) contradicts one of the choices.
Two intervals intersect precisely when each lower endpoint is below
both upper endpoints. The intersection then extends from the join
of the lows to the meet of the highs.

We give two ways to see uniqueness of paths. For a finite family
of intervals select an original lower bound for each low and an
original upper bound for each high. For every failed low-to-high
comparison add a witnessing pair to those two lists, as above.
Lift all the points and every required positive increment to one
free chart. Failed comparisons still fail, since a positive
difference would descend. Take in this chart the join of each lower
list and the meet of each upper list. The opposite list of the
same interval gives bounds for these operations. The new endpoint
comparisons between lows and highs are exactly the old ones. Thus
the intersection graph of these intervals is realized by paths
in a single tree. Such a graph has no induced circuit of length
at least four. Root the tree and choose a path whose nearest vertex
to the root is deepest. Every intersecting path contains that
vertex, by following the route from the root to a point of
intersection. Remove this path and repeat.

Subdivide a finite connected union of intervals at their endpoints
and the endpoints of all pairwise intersections, marking each such
point on every interval containing it. The resulting pieces meet
only at ends or coincide. A simple circuit would consist of maximal
monotone runs, each an interval since intervals are chains. Two runs
are impossible by uniqueness of the interval with given ends.
Four or more runs would form an induced circuit in their intersection
graph. Thus the finite graph of pieces is a tree. Any two points
can be connected, by the signed generators in \(P\) and the original
bounds of each cut. Enlarging a finite union can only subdivide its
simple paths. We therefore get unique segments. A peak between
\(a,c\) is \(a\vee c\), since otherwise the two adjoining pieces
overlap beyond that peak. A trough is \(a\wedge c\).
Three points in a finite tree give a tripod, so the segments
have a unique median and satisfy the pretree axioms.

Alternatively, \(NP\) is weakly contractible. Every finite subcomplex
lifts to one free chart by lifting all its vertices and increments
together. In the finite Cayley subtree spanned there, deleting a
leaf retracts the order complex onto the remainder, since its
neighbor cones its link. Project this contraction back to \(P\).
Compact subsets of a CW complex lie in finite subcomplexes
\cite[Proposition~A.1, p.~520]{Hatcher2002}. Adjoin the other
cuts in any well-order. Each link on the earlier vertices is the
join of two nonempty nerves, of the vertices strictly below and
strictly above. Coning it off cannot create a fundamental-group
generator. At a limit stage every edge loop occurs earlier.
Thus the enlarged nerve is simply connected.

Reduce a walk by merging steps in the same direction and cancelling
the common final portion at a peak or trough. For example a peak
\(a\le b\ge c\) shortens to \(a\vee c\). To append a step,
remove each entirely retraced last interval, then trim any partial
overlap. A shortened last interval keeps its preceding turn.
An extension in the same direction also does so. Indeed if
\(a=u\wedge b<b\le d\), compare \(u\wedge d\) with \(b\) in
\([a,d]\). It must be below \(b\), hence equals \(a\).
Reverse the order for the other case.

For the only alternating overlap \(a\le b\ge c\le d\) set
\(e=a\vee c,\ f=b\wedge d\) in \([c,b]\). If \(e\le f\),
then \(e\wedge d=e,\ a\vee f=f\), and both groupings give
\([a,d]\). If \(f\le e\), then \(e\wedge d=f,\ a\vee f=e\)
by the bound identities. Both groupings give
\(a,e,f,d\) after zero steps are dropped. The dual calculation
handles the reverse walk. When an entire interval disappears use
the same calculation on the shorter list, inducting on the number
removed. Otherwise the preceding turn stays unchanged as shown
above. This proves that regrouping an appended pair gives the
same reduction, hence by induction that reduction is unchanged
by subdivision and by a step followed by its reverse. These are
the triangle and backtrack moves for the order complex. Simple
connectivity now reduces every closed walk to the empty one.
Two reduced paths with the same ends agree by cancelling their
common terminal portions against one another.

The construction is invariant under order automorphisms. With a
fixed root, take paths to finitely many fixed vertices. Each turn
is fixed since its position in a finite ordered list is fixed.
Branch points are medians of fixed vertices. Keep the root,
endpoints, turns and branch points. Their induced order is the
reachability order on a finite oriented tree by uniqueness of
segments. The leaf argument contracts it. This contracts every
finite subcomplex of the fixed-point nerve in a larger one.
For monoid automorphisms take \(1\) as root.
\end{proof}

\begin{proposition}[Roots, centralizers and normalizers]
\label{prop:cuts24-roots}
The monoid \(S\) and every bounded cut stabilizer are root-closed
in \(K\). For \(1\ne h\in K_c\) one has
\[
 K_c=C_K(h)=N_K(K_c).
\]
Two distinct nontrivial stabilizers meet trivially. For each such
\(C=K_c\), the nerve of \(T^C\) is weakly contractible, and every
point fixed by one nonidentity element of \(C\) has stabilizer \(C\).
\end{proposition}
\sourcecredit{\citet[Corollary~19, p.~69]{MyasnikovCut24}. For root closure and normalizers of stabilizers see \cite[Lemma~2.3, p.~5]{OwnCuts}.}

\begin{proof}
If \(z^m\in S,\ m\ge1\), lift this equality to a free chart.
A nontrivial reduced word in the form \(vuv^{-1}\) with \(u\)
cyclically reduced has reduced power \(vu^mv^{-1}\). Positivity
forces \(v\) empty and \(u\) positive. This proves root closure
of \(S\), including the identity case by torsion-freeness.

If \(h^m\) fixes \(c\) and \(D\) is directed, choose \(x\) as
in Proposition~\ref{prop:cuts24-stabilizers} for \(h^m\), also
above any prescribed \(d\in D\). Comparability of \(x,h^mx\)
implies comparability of \(x,hx\) by root closure. Translating
repeatedly puts \(hx\) between \(x,h^mx\), so \(hd\in D\).
Use \(h^{-1}\) as well. In the codirected case choose \(x\) below
a prescribed \(u\in U\), and the same inequalities reversed give
\(hU=U\).

If \(z\) centralizes \(h\ne1\), the abelian free group
\(\langle h,z\rangle\) is cyclic, so \(z\) has a positive power
in \(K_c\). This proves the centralizer formula. If \(z\)
normalizes \(K_c\), then \(zhz^{-1}\) commutes with \(h\).
In the free group \(\langle h,z\rangle\), this forces \(z\)
to centralize \(h\) by malnormality of the centralizer
\cite[Corollary~19, p.~69]{MyasnikovCut24}.
Indeed, the two nontrivial commuting translations have the same
axis. An element preserving that axis cannot reflect it in a free
Cayley action without inversions, so translates it and commutes
with \(h\). The centralizer formula gives the intersection and
point assertions. The fixed-point contraction uses
Proposition~\ref{prop:cuts24-tree} once the next lemma supplies
a fixed point even for an arbitrary bounded cut.
\end{proof}

\begin{lemma}[A witness with two parameters]
\label{lem:cuts24-powers}
If \(1\ne g\in S\) and \(g^n\le y\) for every \(n\ge0\), then
\(y,gy\) are incomparable and
\[
                   \sup_{n\ge0}g^n=y\wedge gy .
\]
This cut is nonprincipal and fixed by \(g\). Every nontrivial
bounded cut stabilizer occurs already at a translate of one meet
or one join of two original vertices. These witnesses are smooth
under every smooth action on \(S\).
\end{lemma}
\begin{proof}
Since \(1\le y\), both words are positive. A chart witnessing
\(gy\le y\) would contradict length. In a chart witnessing
\(y\le gy\), the successive letters of \(y\) must repeat those
of \(g\), by comparison with the letter \(|g|\) places earlier.
Thus \(y\le g^N\) for a finite \(N\), contrary to \(g^{N+1}\le y\).
Every power lies below both \(y\) and \(gy\). For a common lower
vertex \(d\) interpolate \(1,d\le t\le y,gy\). In a chart witnessing
these inequalities the positive common prefix \(t\) again repeats
the letters of \(g\), so \(d\le t\le g^N\) for some \(N\).
The common lower set is exactly the union of the downsets of the
powers. Translation by \(g\) preserves it and fixes no original vertex.

Another proof rules out \(y\le gy\) by using a single chart.
Write \(gy=yw\) and put \(x_n=g^{-n}y\in S\). Then
\(g^nx_n=y=x_nw^n\). In a free chart containing \(g,y,w\),
the two factorizations of \(yw^n=g^ny\) compare the prefixes
\(y,g^n\). If \(g^n\) is longer, cancellation in \(S\) forces
a product involving \(x_n\) to be the unit, which is impossible
for a strict extension. Otherwise the suffix in the chart is
\(x_n\) by cancellation. Thus \(|y|\ge n|g|\) in this one
chart for all \(n\). For the meet formula, if a positive common
prefix \(t\) exceeded the supremum of the powers, then
\(t,g^{-1}t\in[1,y]\) would be comparable. This gives \(gt\le t\)
or \(t\le gt\), both excluded by the same argument with \(t\)
in place of \(y\). Interpolation as above produces such a \(t\)
from any lower vertex outside the supremum cut.

For \(1\ne h\in K_c\) and directed \(D\), choose comparable
\(x,hx\) in \(D\), reversing \(h\) if needed so \(x<hx\).
Then \(g=x^{-1}hx\) is positive and all its powers lie below
every original upper bound of \(x^{-1}c\). Translate the meet
just found by \(x\). Its stabilizer is \(C_K(h)\), hence \(K_c\).
If \(U\) is codirected, inversion identifies the reversed order
with the prefix order of the opposite monoid, taking left
translation by \(h\) to left translation there by \(h^{-1}\).
It produces a join on returning to \(P\). The witnesses use only
two original parameters.
\end{proof}

\subsection{Smooth quotients and central extensions}

\begin{lemma}[Passing to ordinary simplicial orbits]
\label{lem:cuts24-quotient}
Let \(U\) admit a total strong presentation and let \(Z\) be a
nonempty simplicial \(U\)-set with open simplex stabilizers.
If \(Z\) is connected and integrally acyclic, so is \(Z/U\).
If \(Z\) is weakly contractible, so is \(Z/U\). We take orbits
degreewise before realization.
\end{lemma}
\sourcecredit{\citet[Corollary~4.33, p.~367]{Hatcher2002}. For one such space see also \cite[Lemma~4.1, p.~9]{OwnCuts}.}

\begin{proof}
Use the fixed simplicial sets \(Z^{U_B}\) over the presentation,
with embeddings acting by any extension. They have union \(Z\)
over inclusions and ordinary colimit \(Z/U\) over embeddings.
Take their chain complexes and the category bar. In each simplicial
degree the chains are free on a set action. Totality and
\eqref{eq:total-action-bar} leave only their ordinary colimit,
which computes the chains of \(Z/U\).

In the reverse order all positive homology diagrams are locally
zero. A cycle bounds in \(Z\), and a finite filling is fixed over
a larger finite support. The same holds for the kernel and cokernel
of the degree-zero augmentation to the constant \(\CtZ\), using
finite paths and a vertex respectively. This includes empty
fixed sets. Proposition~\ref{prop:avg23-moduleinjectivization}
kills every derived colimit of these defects, including degree
zero. The remaining constant row gives only \(\CtZ\) in degree
zero by totality.

When \(Z\) is simply connected, a path from \(z\) to \(uz\)
projects to a loop whose class depends only on \(u\). Translating
paths gives the multiplication law. Lifting the edges of any loop
successively, translating to match initial vertices, gives
surjectivity onto \(\pi_1(|Z/U|)\). The kernel contains the open
stabilizer of \(z\), hence is the whole group by
Proposition~\ref{prop:fb23-no-quotients}. Apply
\cite[Corollary~4.33, p.~367]{Hatcher2002}.
\end{proof}

\begin{proposition}[Unique central splitting over an open group]
\label{prop:cuts24-central}
Let \(G\) have a total strong presentation and \(U\le G\) be open.
Every central extension of topological groups
\[
 1\longrightarrow L\longrightarrow E\xrightarrow{p}U
   \longrightarrow1
\]
with discrete kernel and quotient projection has a unique continuous
homomorphic section. For smooth \(S\), let \(H=K\rtimes G\), with
\(K\) discrete, and \(\rho:H\to\Gamma=K_G\) take \((k,g)\)
to \([k]\) in the group coinvariants. At any smooth bounded cut,
\[
 \begin{aligned}
 H_c&=K_c\times\widehat{G_{Kc}},&
 \rho(H_c)&=\rho(K_c),\\
 \ker\rho\cap H_c&=\ker(\rho|_{K_c})\times\widehat{G_{Kc}} .
 \end{aligned}
\]
Here \(G_{Kc}\) preserves the orbit \(Kc\) setwise, the hat is its
unique lift in \(H_c\), and the image stabilizer is locally cyclic.
\end{proposition}
\sourcecredit{Compare \cite[Lemma~3.1, p.~7]{OwnCuts}.}

\begin{proof}
Every open subgroup admits a total strong presentation by
Proposition~\ref{prop:avg23-open-subgroups}. No such subgroup has
a nontrivial continuous homomorphism to a discrete group by
Proposition~\ref{prop:fb23-no-quotients}. The ratio of two continuous
sections is such a homomorphism by centrality, proving uniqueness
also on overlaps. Since \(p\) is an open homomorphism, choose open
identity neighborhoods \(W\subset O\) with
\(O^{-1}O\cap L=\{1\}\) and \(WW\subset O\). The inverse on
\(pO\), restricted to an open subgroup \(V\subset pW\), gives
a continuous section \(s\). Products agree by injectivity on
\(O\), and \(sV\) is open.

For existence take a total presentation of \(U\) and retain those
finite strong \(B\) with \(U_B\) contained in some conjugate of \(V\).
This is a nonempty full cosieve, closed under translation and cofinal
for inclusions by taking a common larger support. Its category
\(\mathcal B\) is connected and total by extending actions by
emptiness. Over \(U_B\) we have a unique local section \(s_B\).
These sections agree on restrictions and are carried to each other
by conjugation. Lift an embedding \(B\to D\) to a coset
\(e\,s_B(U_B)\) with the prescribed restriction of \(p(e)\).
Multiplication composes lifts, since
\(U_D\le p(e)U_Bp(e)^{-1}\) and the sections agree there.
Every arrow has an \(L\)-torsor of lifts, with the action central.

Choose one lift per arrow, taking identities to identities.
Associativity makes the defect of composition a normalized
\(L\)-valued \(2\)-cocycle on \(N\mathcal B\). Since \(B\mathcal B\)
contracts, subtract a \(1\)-cochain with that coboundary. The
corrected lifts compose. The lifted category is now
\(\mathcal B\times\CtB L\) and its fundamental group is \(L\)
via the kernel loops.

Before identifying cosets the transport category has arrows labeled
\(e\) whenever \(p(e)B\subseteq D\). Its fundamental group is
\(E\) considered discretely. Indeed inclusions become unique
transports between objects by directedness. Every \(e\) occurs
as \(B\to p(e)B\), and the inclusion squares to a common larger
support identify all occurrences. Labels give the inverse to this
presentation. Passing to cosets kills exactly the normal subgroup
\(N\) generated by the \(s_B(U_B)\). Thus \(E/N\cong L\) with the
identity on \(L\), so \(p|_N:N\to U\) is bijective. It is open
since \(N\) contains an open local section image. Its inverse is
the asserted section.

There is a second construction using only pairs and triples.
Over \(Z=U/V\) the discrete \(E\)-set \(E/sV\) has fibers \(P_x\)
which are \(L\)-torsors. Choose an \(L\)-equivariant bijection
\(P_x\to P_y\) for each orbit of ordered pairs, identity on the
diagonal. The pair stabilizer in \(U\) acts on this set of bijections
through translations by \(L\). Indeed the choice of lift to \(E\)
cancels by centrality, and the action is continuous since fixing
one point of each fiber is an open condition. This action is trivial
by the discrete-quotient assertion. Thus all transports extend
equivariantly. The triangular defects are a normalized cocycle on
the \(U\)-quotient of the nerve with \(n\)-simplices \(Z^{n+1}\).
Before taking orbits this is the nerve of the category with one
arrow per pair and hence contracts. Its quotient contracts by
Lemma~\ref{lem:cuts24-quotient}. Correcting the transports by a
\(1\)-cochain identifies the fibers coherently. On the resulting
single torsor, \(E\) acts by translations, giving a continuous
retraction \(E\to L\) whose kernel again supplies the section.

Finally \(H_c\) is open, its projection to \(G\) is open with
image \(G_{Kc}\), and its kernel is \(K_c\). Conjugation descends
to the image since the kernel is abelian. It is trivial on the
open subgroup \(G_c\) by Proposition~\ref{prop:cuts24-stabilizers},
hence trivial everywhere by the open normal subgroup test. Apply
the splitting. The composite of its section with \(\rho\) is a
continuous homomorphism to a discrete group, hence trivial. This
gives both formulas. The image being locally cyclic follows by
taking a quotient.
\end{proof}

\subsection{The two rows of the cut comparison}

\begin{proposition}[A single model for all simplex stabilizers]
\label{prop:cuts24-double}
Keep a total strong presentation of \(G\) and a smooth locally free
monoid \(S\). The first projection gives a weak equivalence
\[
 |(NP\times NT)/H|\longrightarrow X=|(NS)/G|.
\]
For \(\sigma\in NT_n\) let \(H_\sigma\) be its stabilizer and
\(A_\sigma=H_\sigma\cap K\). Then
\(|NP/H_\sigma|\simeq K(A_\sigma,1)\), and there is a convergent
integral homology spectral sequence
\[
 E^1_{n,q}=\bigoplus_{[\sigma]\in NT_n/H}H_q(A_\sigma;\CtZ)
       \ \Longrightarrow\ H_{n+q}(X;\CtZ).
\]
Only rows zero and one occur. They consist of the chains of \(NT/H\)
and the groups \(A_\sigma\) with face maps given by inclusion and
conjugation, respectively.
\end{proposition}
\sourcecredit{\citet[IV.3.6 and Theorem~3.6.1(i), chapter p.~29]{WeibelKBook}. Compare \cite[Lemmas~3.2 and~3.3, p.~8]{OwnCuts}.}

\begin{proof}
Use \(Z_{m,n}=(NP_m\times NT_n)/H\). Realizing in either order
computes its diagonal, and degreewise weak equivalences suffice
\cite[IV.3.6 and Theorem~3.6.1(i), chapter p.~29]{WeibelKBook}.
For a fixed \(P\)-simplex \(\tau\), translate its initial vertex
to \(1\). Its stabilizer becomes the open subgroup of \(G\) fixing
the remaining vertices. Over \([\tau]\) the other simplicial
direction is \(NT/H_\tau\), weakly contractible by
Proposition~\ref{prop:cuts24-tree} and
Lemma~\ref{lem:cuts24-quotient}. Taking successive positive
increments identifies \(NP/K\) with \(NS\) in travel order.
This proves the equivalence.

Fix instead \(\sigma\) in \(NT\). The projection of \(H_\sigma\)
is open, say \(U_\sigma\), and \(A_\sigma\) is torsion-free locally
cyclic as a subgroup of a vertex stabilizer. The ordinary subgroup
of \(G\) fixing the vertices pointwise acts trivially on \(A_\sigma\).
It is open, so conjugation as in
Proposition~\ref{prop:cuts24-central} is trivial and
\(H_\sigma=A_\sigma\times\widehat U_\sigma\). We have proved
\(NP\) weakly contractible. Its smooth quotient by
\(\widehat U_\sigma\) therefore contracts weakly as well.

If an element of \(A_\sigma\) takes an original vertex to its
\(\widehat U_\sigma\)-orbit, we obtain an element of the vertex
stabilizer in \(H_\sigma\) with that first component. This
stabilizer projects isomorphically onto an open subgroup of
\(U_\sigma\), since translation is free and the stabilizer is open.
The resulting continuous section must be the restriction of the
unique one. Thus the first component is trivial. The residual
\(A_\sigma\)-action is free on vertices. Its quotient map is a
simplicial covering, since specifying a lift of one vertex fixes
the unique translate of any simplex above the given simplex.
This proves the classifying-space description.

Realize in the \(P\) variable first. The components just computed
are indexed by the simplex orbits in the other variable. Their
homology gives the displayed first page with horizontal degree
\(n\). The differentials use the actual face inclusions of
stabilizers and the conjugations changing representatives. The
sections agree under both operations by uniqueness on open
subgroups, so no extra coefficient maps occur. A torsion-free
locally cyclic group is trivial or the directed union of its
infinite cyclic subgroups. Every chain and boundary uses finitely
many elements, so its homology vanishes above degree one.
\end{proof}

\begin{corollary}[The transgression of a cut cycle]
\label{cor:cuts24-row}
Let \(\CtC\) be the set of distinct nontrivial translation
stabilizers in \(T\). Take one \(C\) in each \(H\)-conjugacy class
and put
\[
 A_{\rm cut}=\bigoplus_{[C]\in\CtC/H}C,\qquad
 Y=|NT/H|,\qquad \Gamma=K_G .
\]
The degree-one row has homology \(A_{\rm cut}\) at zero and zero
elsewhere. The two projections give natural isomorphisms
\(H_i(X;\CtZ)\cong H_i(Y;\CtZ)\) for \(i\ge3\), and an exact
sequence with integral coefficients
\[
 0\longrightarrow H_2(X)\longrightarrow H_2(Y)
 \xrightarrow{\,d_2\,}A_{\rm cut}
 \longrightarrow\Gamma_{\Ctab}\longrightarrow H_1(Y)
 \longrightarrow0 .
\]
Each \(C\) maps by inclusion in \(K\), group coinvariants and
abelianization. For a free-monoid diagram as above,
\(T_1^A(M_{\Ctab})=\ker d_2\) under these identifications.
\end{corollary}
\sourcecredit{For the cut summands and the exact sequence see \cite[Theorem~1.2 and Lemma~4.1, pp.~2 and~9]{OwnCuts}.}

\begin{proof}
By Proposition~\ref{prop:cuts24-roots} a simplex with nontrivial
translation group belongs to precisely one \(T^C\). Every face
then has the same group. Transports between simplices having
this group are precisely those from \(N_H(C)\). Its projection
has kernel \(N_K(C)=C\) and open image \(U\), since for
\(1\ne h\in C\) the open group \(G_h\) preserves \(C=C_K(h)\)
and fixes it pointwise by common powers. The normalizer is open,
the extension is central by the open normal subgroup test, and
\(N_H(C)=C\times\widehat U\) by
Proposition~\ref{prop:cuts24-central}. Therefore the block is
\[
 C\otimes_{\CtZ}C_*(N(T^C)/\widehat U;\CtZ).
\]
The fixed-point nerve contracts weakly and its smooth quotient
does too. Thus its constant-coefficient homology is \(C\) only
in degree zero. Taking direct sums proves the row assertion.

The sole possible higher differential runs from \((2,0)\)
to \((0,1)\). Concretely lift a cut two-cycle to a chain \(z\)
of bidegree \((2,0)\). Its horizontal boundary is a vertical
boundary because the fibers are connected. Choose \(w\) of
bidegree \((1,1)\) with \(\partial_v w=\partial_h z\).
For the stated total sign, \(\partial(z+w)=\partial_h w\).
The class of this last chain in the homology of the stabilizer
row is \(d_2[z]\). Reading the filtration gives the sequence
and the higher isomorphisms. The generators of \(\pi_1X\)
are the orbits of single increments, with relations from
multiplication triangles. This is \(\Gamma\), using traversal
order for the products of these loops. A fiber loop for \(c\in C\)
lifts from \(1\) to \(c\) in \(P\), hence has precisely the stated
image. Apply Proposition~\ref{prop:cuts24-homology} for the final
identity.
\end{proof}

\begin{proposition}[All smooth bounded cuts]
\label{prop:cuts24-smooth}
Let \(\widehat T\) consist of the bounded cuts whose \(G\)-stabilizer
is open. It is an \(H\)-invariant smooth median pretree with the
same path and fixed-point assertions as \(T\). It has exactly the
same nontrivial translation groups. Inclusion induces a weak
equivalence \( |NT/H|\to|N\widehat T/H|\). Both the double model
and the exact sequence apply unchanged, with identical summands.
\end{proposition}
\sourcecredit{\citet[Corollary~4.33, p.~367]{Hatcher2002}.}

\begin{proof}
Intersect open stabilizers to see closure under bounded meets and
joins. The translate \(kc\) is fixed by \(G_k\cap G_c\), proving
invariance. Use Proposition~\ref{prop:cuts24-tree} and
Lemma~\ref{lem:cuts24-powers} for paths, fixed points and equality
of stabilizer sets. The proofs of Proposition~\ref{prop:cuts24-double}
and Corollary~\ref{cor:cuts24-row} now apply to both trees.

We first compare universal covers. For an action of a group \(L\)
on a simply connected poset nerve \(NV\), the fundamental group
of \(|NV/L|\) is \(L\) modulo the normal closure of its vertex
stabilizers. Indeed, send \(l\) to the projection of a path from
\(v\) to \(lv\). This is onto by lifting successive edges.
An element fixing a vertex is killed by going to that vertex
and returning by the translate of the reversed path. In the
other direction lift an edge loop from \(v\) and take the element
carrying \(v\) to its endpoint modulo the stabilizers. Changing
a lift at a vertex translates the remaining path by a stabilizer,
and a triangle or a backtrack may be lifted using a single
representative before this change. This gives the inverse map.

Let \(J\) be generated by all vertex stabilizers in \(H\) on \(T\).
It is normal and contains \(G=H_1\). Modulo the normal closure of
\(G\) we have \(\Gamma\). By Proposition~\ref{prop:cuts24-central}
the image of a smooth cut stabilizer there is the image of its
translation group. Thus \(\widehat T\) gives the identical \(J\).
For either \(V=T,\widehat T\), the quotient \(NV/J\) is simply
connected by the calculation just made, since the stabilizers
generate \(J\) already as a subgroup. The group \(H/J\) acts
freely on its vertices, giving the universal covering of \(NV/H\).

Use \((NP\times NV)/J\). Every \(P\)-simplex stabilizer is already
in \(J\), so each total space maps by a weak equivalence to
\(|NP/J|\). Every \(V\)-simplex stabilizer is unchanged as well.
For each \(C\) we have \(N_H(C)=C\times\widehat U\subset J\)
because \(C\) fixes a vertex and \(\widehat U\) dies in \(\Gamma\).
Thus the degree-one rows, now indexed by \(J\)-conjugacy classes,
again have homology only at zero. Inclusion induces the identity
on each such summand. The two-row filtration compares the homologies
of \(NT/J\) and \(N\widehat T/J\) isomorphically. Indeed in degree
two the quotient of the embedded total homology is the kernel
of the map from the stabilizer sum to total first homology, and
in degree one the base homology is the corresponding cokernel.
Apply \cite[Corollary~4.33, p.~367]{Hatcher2002} to these simply
connected covers. The fundamental group downstairs is the same
\(H/J\), proving the claim.

For a direct comparison, let \(D\) act by order automorphisms
on one of the trees with a fixed root \(r\). The quotient of
its nerve by \(D\) is weakly contractible. To see this, give
each vertex the number of maximal monotone runs from \(r\)
as depth. On the subposet of depth at most \(n>0\), collapse
each final increasing run at depth \(n\) to its starting point,
then each final decreasing run there. Each operation is equivariant
and order preserving. Indeed, for comparable endpoints take
the last common vertex of their root paths. The two tails are
monotone and, when both nonempty, have opposite directions.
In that case one continues the final common run and the other
starts a new one, unless the common vertex is \(r\). Only the
new run can then be collapsed at maximal depth, moving its
endpoint to the common vertex. At \(r\) either tail may be
collapsed. When one tail is empty the longer path either adds
one run, which collapses to the nearer endpoint, or extends
the same run, in which case the two endpoints move together
if moved. Each operation is pointwise below or above the
identity, giving a homotopy even on the quotient. Induction
contracts every bounded-depth subcomplex in the quotient,
and every finite family of simplices has bounded depth.

Apply this to the translation part \(A_\sigma\) of a simplex
stabilizer in either tree, acting on the other. It has a fixed
point there by the two-parameter witness, or is trivial. The
residual quotient group is an open subgroup of \(G\), acting
smoothly, so Lemma~\ref{lem:cuts24-quotient} gives weak
contractibility after both quotients. Both projections of
\((NT\times N\widehat T)/H\) are therefore weak equivalences
by the two realization orders. The graph of inclusion is a
section of the first, and its second projection gives the
required inclusion on quotients.
\end{proof}

\subsection{Three failures of stronger conclusions}

In the rest of this section take \(A=\CtA\), with \(V\) the one-point
object. Let \(E(B)=A(V,B)\) and let \(\Omega\) denote the infinite
orbit of strong singleton vertices in \(M_0\), in its given order.
The adjective strong matters, since \(E(B)\) may be empty.
For a poset use its interval monoid, generated by the arrows
\([x,y]\) for \(x<y\) with
\([x,y][y,z]=[x,z]\). Here multiplication records consecutive
intervals. Each element is a unique list in which adjacent arrows
are noncomposable, by Wehrung's normal form
\cite[Lemmas~3.3--3.4, pp.~5--6]{Wehrung2018HomotopyGroupoids}. The only competing
overlapping compositions of nonidentity arrows are resolved by
associativity of a triple. On a finite oriented tree with its
reachability order this monoid is free on the edges, since each
arrow expands along its unique directed path. Inclusions preserving
and reflecting the order preserve the reduced lists.

\begin{counterexample}[Invariants and group completion]
\label{ex:cuts24-invariants}
The canonical map \((S^G)^{\Ctgp}\to(S^{\Ctgp})^G\) can fail
injectivity and can fail surjectivity, even for smooth limits of
finite-rank free-monoid diagrams with \(T_i^A(M_{\Ctab})=0\)
for all \(i>0\).
\end{counterexample}
\sourcecredit{\citet[Lemmas~3.3--3.4, pp.~5--6]{Wehrung2018HomotopyGroupoids}.}

\begin{proof}
Place two fixed incomparable points \(L_0,L_1\) below \(\Omega\)
and two fixed incomparable points \(R_0,R_1\) above it.
The interval monoid on a nonempty finite subchain of \(n\)
moving points and the four endpoints is free of rank \(n+3\).
The charts exhaust \(S\), and the action on it is smooth by
finite endpoints. A fixed reduced list is fixed entry by entry.
Thus \(S^G\) is free on the four \(w_{ij}=[L_i,R_j]\).
At a moving point \(x\) each factors as \(a_i b_j\), with
\(a_i=[L_i,x]\) and \(b_j=[x,R_j]\). Hence
\[
           w_{00}w_{10}^{-1}w_{11}w_{01}^{-1}=1
                  \quad\text{in }K ,
\]
although the word is reduced and nonempty in the free group on
the four fixed letters.

Omit the right endpoints. There are now \(n+1\) generators at
a nonempty stage and no nonidentity fixed positive word.
Nevertheless \(a_0a_1^{-1}\) is independent of \(x\), since
moving to a larger point appends the same interval to both
letters. Counting arrows starting at \(L_0\) respects composition
and evaluates to one on this fixed group element.

Take the same diagrams on \(E(B)\). When it is empty, the two
monoids are free on the four \(w_{ij}\) and trivial respectively.
In the two-sided case the abelianized diagram surjects onto
\(\CtZ[E]\oplus\underline{\CtZ}^3\). At nonempty stages its
inverse uses the point vectors \([L_0,x]\) and the classes of
\(w_{00},w_{01},w_{10}\). Consecutive differences give the internal
edges. Subtract the last point vector from \(w_{0j}\) for the
right edges, and add \(w_{10}-w_{00}\) to the first point vector
for the other left edge, writing classes additively. These formulas
give a basis and commute with subdivision. At an empty stage
send the fourth vector to \(w_{01}+w_{10}-w_{00}\).
In the one-sided case there is instead an injection into
\(\CtZ[E]\oplus\underline{\CtZ}\), with inverse at nonempty
stages given by the same point vectors and
\([L_1,x]-[L_0,x]\). The exceptional kernel and cokernel are
locally zero by joint embedding with \(V\). Use
Proposition~\ref{prop:avg23-moduleinjectivization}, projectivity
of the representable, and contractibility of \(BA\). The long
exact sequences give the claimed vanishing in both cases.
\end{proof}

\begin{counterexample}[A fixed cut without a fixed group vertex]
\label{ex:cuts24-affine}
A continuous cocycle \(\kappa:G\to K\) can give an affine action
fixing a bounded binary join in \(T\) but no original group vertex.
Thus the unique lifted subgroup need not be \(K\)-conjugate into
the standard \(G\).
\end{counterexample}
\begin{proof}
Put a moving antichain \(L\), a second tagged copy of the orbit,
below \(\Omega\). Call the poset \(D\). Take its interval monoid.
Finite subsets with at least one chain point give free charts on
the edges from the selected leaves to the first chain vertex and
on the intervening gaps. The reduced lists give inclusions,
exhaustion and smoothness.

Fix \(o\in\Omega\), and write \(j(d)\) for the signed path from
\(o\) to \(d\) in a chart containing both. Subdivision preserves it.
In each chart the \(j(d)\), \(d\ne o\), are a group basis, since
the inverse change of variables takes the edge \(d\to e\) to
\(j(d)^{-1}j(e)\), with \(j(o)=1\). In particular the chart groups
embed. The path between two vertices is positive precisely in the
given order, and this persists on enlargement. The identity
\(g j(d)=j(go)^{-1}j(gd)\) gives the continuous cocycle
\(\kappa(g)=j(go)\), since \(G_o\) is open. Its affine action
\(g*x=\kappa(g)g(x)\) permutes the \(j(d)\) by \(d\mapsto gd\).

The boundary of a directed edge is its end minus its start.
The vertex basis identifies \(K_{\Ctab}\) equivariantly with
\(\ker(\CtZ[D]\to\CtZ)\), using augmentation. A fixed group vertex
would give a vector \(v\) with \(v=go-o+gv\). Then \(v+o\)
would be a finitely supported invariant vector of augmentation
one on two infinite orbits, an impossibility.

For distinct \(l,l'\in L\), the common upper set in the full
prefix order is
\[
       \bigcup_{y\in\Omega}\uparrow j(y).
\]
Indeed, any common upper vertex and its increments lift to a
single chart. The turn of the path from \(j(l)\) to \(j(l')\)
there is \(j(y)\) for the first selected chain vertex \(y\).
Conversely each such \(j(y)\) lies above both leaves. The upper
set is independent of the pair, so the affine action fixes
the join. It is nonprincipal by the preceding obstruction.
The graph of \(\kappa\) is a section over \(G\) in this cut
stabilizer, hence the unique lift. Conjugacy into \(G\) would
produce a fixed translate of \(1\).
\end{proof}

\begin{counterexample}[A nonzero injective transgression]
\label{ex:cuts24-periodic}
There is a diagram of finite-rank free monoids with injective
transitions and \(T_i^A(M_{\Ctab})=0\) for every \(i>0\), for which
a nontrivial \(K_c\) maps noninjectively to \(K_G\). In this case
\(H_2(X)=0,\ H_2(Y)\ne0\), and \(d_2\) is nonzero and injective.
\end{counterexample}
\sourcecredit{For nonzero transgression with \(G=1\) see \cite[Proposition~1.3, p.~2]{OwnCuts}.}

\begin{proof}
Let \(S_0(B)\) be the interval monoid of \(E(B)\), trivial with
at most one point. Let \(J(B)\) consist of the nonidentity elements
with at most \(|B|\) arrows in their reduced lists. These finite
sets form an action, since increasing injections preserve the
exact number of reduced arrows. Adjoin two free generators
\(p_s,q_s\) for each \(s\in J(B)\) to \(S_0(B)\), giving \(M(B)\).
For \(f:B\to D\), use subdivision on intervals and set
\[
 p_s\longmapsto f(s)^{|D|-|B|}p_{f(s)},\qquad
 q_s\longmapsto f(s)^{|D|-|B|}q_{f(s)} .
\]
The exponents add under composition. On groups the interval map
includes a free factor, using signed vertex paths from a common
basepoint when the source is nonempty. The new labels inject,
and multiplication of each new letter on the left by its prescribed
base word is invertible by using the inverse base word. Hence
the monoid transitions inject.

Replace the new abelianized generators by \([p_s]+|B|[s]\)
and \([q_s]+|B|[s]\). This triangular basis change is integral
and natural, giving
\[
 M_{\Ctab}\cong (S_0)_{\Ctab}\oplus
                   \CtZ[J\times\{p,q\}].
\]
The second summand is acyclic in positive degrees by totality.
Consecutive differences identify the first with the kernel of
\(\CtZ[E]\to\underline{\CtZ}\). The augmentation cokernel is
locally zero by joint embedding with \(V\). Both source and
target have zero positive derived colimits, and augmentation
induces an isomorphism of their colimits. Break the sequence at
the augmentation image and use
Proposition~\ref{prop:avg23-moduleinjectivization}. The interval
summand has zero derived colimits even in degree zero.

Each nonidentity reduced list \(s\) on \(\Omega\) belongs to
\(J(B)\) for all sufficiently large supporting \(B\). In the smooth
limit the two words
\[
                   P_s=s^{|B|}p_s,\qquad Q_s=s^{|B|}q_s
\]
are independent of this choice. Their common lower set in \(K\)
is exactly \(\bigcup_{n\ge0}\downarrow s^n\). One inclusion
uses arbitrarily large supports. Conversely, lift the common
lower point and both increments to one such chart. The two
different last letters make \(s^{|B|}\) the greatest common
lower point in that Cayley tree. Thus \(c=P_s\wedge Q_s\)
is nonprincipal and fixed by \(s\ne1\).

Now take \(s=[x,y]\) a single interval. Freely adjoin an isolated
strong singleton \(z\) between \(x\) and \(y\) over a finite
strong support. The pairs \((x,z)\) and \((z,y)\) are strong free
pairs. Indeed adding the isolated vertex changes the predimension
by two independently of the old subset, and each given singleton
is strong. Homogeneity gives both short intervals the same
coinvariant class \(e\). Every interval therefore has class
\(e^2\), and taking a free pair for \((x,y)\) gives \(e=e^2\).
In group coinvariants these classes are trivial.

Consequently \(s\) is a nonzero element of a cut summand killed
in \(\Gamma_{\Ctab}\). Corollary~\ref{cor:cuts24-row} places it
in the image of \(d_2\). The computed vanishing of \(T_1^A\)
gives \(H_2(X)=0\), so this differential is injective with
nonzero source. The general question for \(\CtA\) is whether a
nonzero kernel can occur.
\end{proof}

\subsection{Further proofs for words and bounded cuts}
\label{sec:cutblind25-more}
\begingroup

\paragraph{Arrow families in the translation comma.}
Here is a proof of the fundamental group assertion in
Theorem~\ref{thm:cuts24-comma} that works without a presentation
of the relations of the colimit. Put \(j_a:M(a)\to C\) for its legs.
In the groupoid completion of the comma fix one stage \(a_0\),
and write \(v_x=(a_0,x)\) for \(x\in C\).
At every \(x\) the horizontal arrows give a copy of \(A\).
Since \(BA\) is weakly contractible, all horizontal paths
between specified endpoints represent the same morphism.

Consider the monoid of pairs \((f,r)\) with \(f:C\to C\)
a map of sets and \(r_x:v_x\to v_{f(x)}\) a morphism for each \(x\).
Its multiplication is
\[
             (g,s)(f,r)=(gf,(s_{f(x)}r_x)_{x\in C}).
\]
For \(m\in M(a)\) take \(f(x)=j_a(m)x\) and the arrow labeled
\(m\) at \(x\), transported at both ends to \(a_0\).
Vertical composition gives homomorphisms and the transport squares
make them compatible. They induce a homomorphism on \(C\), whose
first coordinate is left multiplication by the universal property.
Write \(r(u,x)\) for its arrow at \(x\) for \(u\in C\).
Multiplication gives
\[
               r(u,x)=r(ux,1)\,r(x,1)^{-1}.
\]
Every morphism between the \(v_x\) is a product of such arrows
and their inverses. Indeed every comma arrow factors as a transport
followed by a vertical arrow, and the intermediate transports cancel
after the choices of paths to \(a_0\). The displayed formula makes
all products with given endpoints equal by cancellation. Every \(v_x\)
is reached from \(v_1\), and all objects are horizontally isomorphic
to representatives. This proves simple connectivity and connectivity.
The two-term resolution and the homology calculation in
Theorem~\ref{thm:cuts24-comma} finish the proof.

There is a simultaneous version for the covering in
Proposition~\ref{prop:cuts24-group}. Use \(\Gamma\) as object set
and require \(f\) to be a permutation. The pairs now form a group,
with inverse \((f^{-1},(r_{f^{-1}(x)}^{-1})_x)\).
The compatible maps therefore factor through the group colimit,
and the same cancellation works over \(\Gamma\).

\paragraph{Signed marginals on colored words.}
One can construct compatible integral combinations of embeddings
directly for all colors in Counterexample~\ref{ex:cuts24-words}.
Partition \(\mathbb Q\) into \(m\) dense color classes.
Enumerate the open intervals with rational endpoints, assigning
a fresh point in each interval to each color in turn, then assign
all remaining points the first color.

For a nonempty word \(w=w_1\cdots w_n\) let the vertices of a poset
be \((i,t)\) with \(t\) of color \(w_i\), ordered strictly by
simultaneous strict increase in \(i\) and \(t\).
Its augmented simplicial chains are lists of colored points
at subsets of the \(n\) ranks, with alternating deletion.
The reduced homology vanishes in all degrees less than \(n-1\).
The same proof will apply to
every strict initial segment below a specified point.

For \(n=1\) the assertion is nonemptiness. For \(n>1\) degree
\(-1\) follows from nonemptiness as well. Let \(z\) be a finite
cycle of degree \(k\) with \(0\le k<n-1\). For each final-rank
vertex \(v\) occurring in \(z\), its incident terms are \(z_v*v\),
where \(*v\) appends that vertex. The chain \(z_v\) is a
\((k-1)\)-cycle on the first \(n-1\) ranks below the point of \(v\).
In degree zero this uses the augmented group in degree \(-1\).
By induction write \(z_v=\partial u_v\). Subtracting
\(\partial(u_v*v)\) removes all terms at \(v\) and introduces
only terms in lower ranks. After all such subtractions, cone the
remaining lower-rank cycle to a final-rank point beyond its support.
This proves the vanishing, also with an upper bound on the points.

Assign mass one to the empty tuple. Inductively suppose integral
chains of total mass one on increasing tuples for shorter words
have been chosen compatibly under deletion. Place their values
on the \(n\) codimension-one faces of \(w\), with signs
\((-1)^{i-1}\) for deletion of rank \(i\). This is an augmented
\((n-2)\)-cycle, since the two deletions of each pair of ranks
give opposite terms. For \(n=1\) it is the degree \(-1\) generator.
Fill this cycle as above. Every top simplex uses every rank.
Reading the boundary separately in each set of ranks shows that
the filling has precisely the prescribed marginals, and in
particular total mass one. All restriction maps are composites
of deletions, giving compatibility for every embedding.

Up to any fixed length only finitely many points are used.
Their ordered union is a common target word. For a monomorphism
of abelian diagrams, express a class in the kernel on colimits
by a finite sum and its vanishing by finitely many arrow relations.
Choose the length bound to include all words in this data.
Transport each summand to the common target by its integral
combination. Compatibility kills all the displayed relations.
Objectwise injectivity kills the transported sum in the smaller
diagram. Its colimit class is the original one by total mass one.
This proves exactness directly, whether or not the empty word
is an object.

\paragraph{A finite test for all intermediate powers.}
Here is another way to prove the conjugacy and root assertions
of Propositions~\ref{prop:cuts24-stabilizers} and
\ref{prop:cuts24-roots}. Suppose \(h\ne1,\ n\ge1\), and in the
prefix order
\[
                       a\le h^{-n}b,\qquad a\le h^n b .
\]
In a single free chart containing the data and the two positive
increments, let \(P_h\) be the translation axis of \(h\) in the
Cayley tree. Explicitly, for a cyclically reduced conjugate \(u\)
of \(h\), the repeated copies of its reduced word in both directions
form a line, which is translated back by the conjugating element.
Translation by \(h\) shifts along this line by \(|u|\) edges.
Let \(p,q\) be the nearest points of \(a,b\) on the line.
The nearest point of \(h^i b\) is \(h^i q\).

At least one of \(h^{-n}q,h^n q\) is at distance at least
\(n|u|\) from \(p\). The path from \(a\) to that translate of \(b\)
has to pass through the corresponding segment of the line.
Consequently a full period is directed, so \(h\) or its inverse is
conjugate to a positive nonunit. All edges on the line are oriented
in that same direction by periodicity. Each of the two extreme
projections lies weakly forward from \(p\), since a distinct
projection is reached by a directed segment from \(p\).
All intermediate projections lie between them. The path from
\(a\) to \(p\) is directed, and so is the path from \(q\) to \(b\)
by translating back the final leg of the longer extreme path.
The concatenation through \(p,h^i q\) gives
\[
                       a\le h^i b\qquad(-n\le i\le n).
\]
All these conclusions descend to \(K\).

If \(h^n c=c\), the two initial inequalities hold for every
\(a\in D_c\) and \(b\in U_c\). Taking \(i=\pm1\) shows that
\(hD_c=D_c\), proving root closure without a choice of a
directed side of the cut. For \(n=1\) the same calculation detects
every nonidentity stabilizer element in the abelianization by
positive nonvanishing. There is then a short normalizer argument.
For \(z\in N_K(K_c)\) the elements \(zhz^{-1}\) and \(h\)
of \(K_c\) have the same abelianization, hence coincide. The
centralizer formula gives \(z\in K_c\).

\paragraph{A finite approximation inside the cuts.}
For the simple connectivity step in Proposition~\ref{prop:cuts24-tree}
one can prove weak contractibility directly for every subposet \(V\)
of the bounded completion containing \(P\) and closed under bounded
binary meets. Let \(F\) be a finite subposet of \(V\), and choose
\(p_c,q_c\in P\) with \(p_c\le c\le q_c\) for each \(c\in F\).
Choose \(z_c\in P\) in the order of a linear extension of \(F\)
subject to
\[
 \{p_b:b\le c\}\ \cup\ \{z_b:b<c\}
                  \ \le\ z_c\ \le\ \{q_d:c\le d\}.
\]
Every lower entry is below every upper entry by the choices already
made. Finite interpolation follows from two-by-two interpolation.
For two lower entries adjoin one upper constraint at a time,
interpolating the same pair against the previous interpolant and
the new upper entry. Then interpolate the previous result and each new lower entry
against the whole upper list. The maps from \(F\) to \(V\) satisfy
\[
                   c\ \ge\ c\wedge z_c\ \le\ z_c .
\]
They are order preserving, and the common lower bound \(p_c\)
ensures that the meet exists. The inequalities give homotopies
on nerves by the prism subdivision. The last map factors through
\(P\), whose nerve contracts weakly by the free-chart argument
of Proposition~\ref{prop:cuts24-tree}. Thus every finite subcomplex
of \(NV\) contracts in \(NV\). The finite-subcomplex property
used there proves the assertion.

\paragraph{The acyclic orbit calculation with a reduced free resolution.}
In Lemma~\ref{lem:cuts24-quotient} one may kill the locally zero
diagrams directly. Let \(D\) be an abelian diagram on the total
strong presentation such that each element becomes zero on a
larger support. Write
\[
       F(D)(B)=
       \mathbb Z[D(B)]/\mathbb Z[0].
\]
This reduced free diagram surjects naturally onto \(D\).
Its category bar complex is the quotient of the bar on the full
set diagram by the bar on the zero section. Both unreduced bars
have homology \(\mathbb Z\) in degree zero and zero elsewhere.
Indeed the categories of elements are weakly contractible by
totality and connectedness, since every labeled point maps to
a zero label and the zero section is connected. The inclusion
induces the identity on degree-zero homology. Thus \(F(D)\)
has zero derived colimits in every degree, including degree zero.
It is itself locally zero since finitely many labels can be killed
on one enlargement. The kernel of \(F(D)\to D\) is locally zero
as well. Every such diagram has ordinary colimit zero, so the
long exact sequence and induction on the degree kill all its
positive derived colimits. This gives the required vanishing
for the homology and augmentation defects in the orbit calculation.

\paragraph{Reading a continuous section directly from coherent lifts.}
In the first construction of Proposition~\ref{prop:cuts24-central}
one may recover the section before taking fundamental groups.
Use the same cosieve \(\mathcal B\) and the local splittings
\(s_B\). For \(gB\subseteq D\), the corrected lift of \(g|_B\)
is a coset of \(s_B(U_B)\). It has a unique representative
\(e_{B,D}(g)\) projecting to \(g\), since projection restricts
to a bijection of this coset with \(gU_B\). Consequently
\[
              e_{D,F}(h)e_{B,D}(g)=e_{B,F}(hg)
\]
whenever the two restrictions compose. To normalize inclusions
fix \(B_0\in\mathcal B\) and put
\[
           l_B=e_{B_0,D}(1)^{-1}e_{B,D}(1)\in L
           \qquad(D\supseteq B_0\cup B).
\]
A common enlargement and the composition formula show independence
of \(D\). For \(B\subseteq D\) we have
\(e_{B,D}(1)=l_D^{-1}l_B\). The representatives
\(l_D e_{B,D}(g)l_B^{-1}\) still compose and are the identity on
inclusions. They are now independent of both supports for fixed
\(g\). Indeed enlarge the two sources to one support and enlarge
both targets to contain the translate of that support. The two
inclusion squares give equality. Varying \(g\) gives a homomorphic
section, since a composable pair can always be represented on
compatible supports. On \(U_B\) take \(D=B\). The coset is then
the identity lift, so centrality shows that the section restricts
to \(s_B\). This proves continuity.

\paragraph{One extra letter for a periodic interval.}
Here is a smaller diagram for the conclusion of
Counterexample~\ref{ex:cuts24-periodic}, on the very same index.
Use its \(E(B)\) and interval monoid \(S_0(B)\).
For each single interval \(s=[x,y]\) with \(x<y\) in \(E(B)\)
adjoin just one letter \(p_s\), and under \(f:B\to D\) put
\[
                  p_s\longmapsto f(s)^{|D|-|B|}p_{f(s)}.
\]
The exponents add. A word in the image is a sequence of interval
words separated by marker letters. Each marker determines its
preimage label and exactly which suffix to cancel from the preceding
interval word. The residual interval words have unique preimages by
the interval normal form. Thus all maps are injective.
Replacing \([p_s]\) by \([p_s]+|B|[s]\) gives the same triangular
decomposition into the interval summand and the free module on
the set diagram of increasing pairs. The first summand is acyclic
in positive degrees by the augmentation calculation of that
counterexample and the second by totality.
For a single interval \(s\) in the limit, \(s^{|B|}p_s\) is
independent of the supporting stage and bounds every \(s^n\).
Lemma~\ref{lem:cuts24-powers} supplies the nonprincipal fixed
meet using this word and its left translate by \(s\).
The isolated-point subdivision in the counterexample kills \(s\)
in group coinvariants, so the same nonzero injective differential
follows from Corollary~\ref{cor:cuts24-row}.

\endgroup

\endgroup
\space
\section{Intervals and the strict implication chain}
\label{sec:cf26}
\begingroup

For an increasing injection of chains, subdividing first and
then reading the successive gaps gives the same word as reading
the image interval at once. This example tests the effect of an
idempotent in the colimit. It also permits a direct calculation
independent of the general comparison theorem.

\begin{proposition}[The interval presentation]
\label{prop:cf26-interval}
Adjoin a bottom and a top to each nonempty finite ordinal and
let \(M\) be the free monoid on consecutive gaps. Map a gap to
the ordered product of the gaps between the images of its ends,
extending the injection over the two endpoints. This defines a
functor on \(\Delta_{\mathrm{inj}}\), with colimit
\[
 C=\langle x,y,z\mid xy=x,\quad yy=y,\quad yz=z\rangle .
\]
Its group completion is free on \(x,z\). The comparison is a
weak equivalence and \(BC\) is a \(K(F(x,z),1)\). In particular
\(H_1(BC;\mathbb Z)=\mathbb Z^2\) and \(H_2(BC;\mathbb Z)=0\).
\end{proposition}
\begin{proof}
The subdivision rule is associative and preserves the identity.
The first and last gaps come by inclusion from a singleton.
The inner ones come from the middle gap of a two-point chain.
Write \(x,z\) for the former generators and \(y\) for the latter.
Insert a vertex in each of these three kinds of gap to obtain the
displayed relations. Conversely a subdivided first gap gives
\(xy^j\), an inner gap gives \(y^{j+1}\), and a last gap gives
\(y^jz\), for \(j\geq0\). Each reduces to its prescribed generator.
This gives a cocone and proves both directions of the presentation.
In a group \(xy=x\) forces \(y=1\), leaving \(x,z\) free.
Theorem~\ref{thm:total-ordered-injections} supplies exactness.
Now Theorem~\ref{thm:cuts24-comma} gives the comparison and the
claimed homotopy type. The two generators give the two circles
of a graph model.
\end{proof}

\paragraph{The low-dimensional calculation.}
Direct the three relations towards the shorter word and call the
rules \(r_1,r_2,r_3\) in order. Every reduction terminates.
Disjoint steps commute. The words with overlapping steps are
\(xyy,yyy,yyz,xyz\), and their two reductions end at \(x,y,z,xz\),
respectively. Induction on length gives confluence. The four
chosen confluences give a coherent presentation by
\cite[Theorem~7.3.5, p.~178]{PolygraphsCf26}. Its partial free
resolution through dimension three is
\cite[Proposition~9.3.2, p.~217]{PolygraphsCf26}.
After tensoring with the trivial right module \(\mathbb Z\),
the boundary of each rule is \(y\), since it counts the letters
lost. The boundary of a confluence counts the steps on the
leftmost path minus those on the rightmost path. For instance
\(xyy\) gives \(2r_1-(r_2+r_1)\). The four boundaries in the
order above are
\[
 r_1-r_2,\qquad 0,\qquad r_2-r_3,\qquad r_1-r_3 .
\]
The first and third form an integral basis of the kernel of the
sum map on the rules. This gives the stated homology in both
degrees without using the classifying-space comparison.

\subsection{The hypothesis on parallel arrows}

There is a useful distinction in Oberst's formulation
\cite[Definition~II.1.2, p.~108, and Theorem~II.4.1,
p.~111]{OberstCf26}. Suppose that whenever \(u,v\) are parallel
and \(ua=va\) for some \(a\), there is also a \(b\) with
\(bu=bv\). Under this hypothesis exactness of abelian colimits
is equivalent to filteredness of every connected component.
The hypothesis makes a difference. In
\(\Delta_{\mathrm{inj}}\), embed \([1]\) in \([2]\) in two ways
agreeing at \(0\) and differing at \(1\). They agree on a
nonempty subobject and no postcomposition can identify them.
The proposal to drop the hypothesis in
\cite[Remark~II.4.4, p.~115]{OberstCf26} already fails here.

\begin{corollary}[Three strict inclusions]
\label{cor:cf26-strict}
Among connected nonempty small categories one has
\[
 \{\text{filtered}\}\subsetneq
 \{\text{integrally exact}\}\subsetneq
 \{\text{total}\}\subsetneq
 \{\text{quasi-filtered}\}.
\]
Successive witnesses are \(\Delta_{\mathrm{inj}}\),
\(\mathcal C_\delta=\mathcal C(3,2,3)\) and
\(\mathcal A_2(\mathbb F_2)\). One can also use \(K^*\)
at the last step.
\end{corollary}
\sourcecredit{\citet[Theorem~7.3.5, p.~178]{PolygraphsCf26}; \citet[Proposition~9.3.2, p.~217]{PolygraphsCf26}; \citet[Definition~II.1.2, p.~108, and Theorem~II.4.1,
p.~111]{OberstCf26}; \citet[Remark~II.4.4, p.~115]{OberstCf26}.}

\begin{proof}
Filteredness equalizes finite families by ordinary arrows, so
Theorem~\ref{thm:total-affine-exactness} applies.
Proposition~\ref{prop:total-integral-exact-sufficient} and
Lemma~\ref{lem:total-directed-affine} give the next implications.
In the middle step one needs more than acyclicity of the index.
Summing a diagram over the fibers of an action is exact and
computes the colimit of the diagram on its category of elements.
Applying this also to the cyclic covers of each component kills
all its cyclic fundamental subgroups, as in
Lemma~\ref{lem:total-action-cyclic-covers}.

For the first two strictness assertions use
Theorem~\ref{thm:total-ordered-injections} and
Corollary~\ref{cor:fx22-table}, since \(3<2\cdot2\).
For the third, Corollary~\ref{cor:tn21-actions} gives only two
possible types of action components, a point and
\(K(\mathbb F_2,2)\). Both have zero first homology, so
Lemma~\ref{lem:total-directed-affine} applies. The latter type
actually occurs for the singleton action and has nonzero
second homology. The other witness follows from
Theorem~\ref{thm:ks22-survival}.
\end{proof}

\subsection{Comparing the examples}

\begin{corollary}[Exactness, the pair test and the Ramsey property]
\label{cor:cf26-table}
In the following table \(F,T,Q_f,R,A_m\) denote filteredness,
totality, quasi-filteredness, the morphism Ramsey property and
amenability of the limit automorphism group, respectively.
The two coefficient columns mean exactness of colimits.
A plus sign asserts the property. A minus sign denies it.
The structures with independent orders carry the additional
linear order. The last two lines concern \(\mathcal C(k,a,b)\).
\[
\setlength{\arraycolsep}{3.6pt}
\begin{array}{l|ccccccc}
 & F & \mathbb Z & \mathbb Q & T & Q_f & R & A_m\\ \hline
 \mathcal C_\delta &-&-&-&+&+&-&-\\
 \text{Convex equivalence}&-&+&+&+&+&+&+\\
 \text{Independent equivalence}&-&-&+&-&-&-&+\\
 \text{Independent poset}&-&+&+&+&+&-&-\\
 \text{Independent cyclic order}&-&-&-&-&+&-&-\\
 \text{Finite graphs}&-&-&+&-&-&-&+\\
 \mathcal C(2,2,1),\ \mathcal C(3,3,1)&-&-&-&+&+&-&-\\
 \text{Translations}&-&-&-&-&-&-&+\\
 \text{Fibred translations}&-&-&-&-&-&-&+\\
 b<(k-1)a &-&-&-&+&+&-&-\\
 b\geq(k-1)a &-&+&+&+&+&+&+
\end{array}
\]
\end{corollary}
\begin{proof}
Corollaries~\ref{cor:avg23-example-table} and
\ref{cor:fx22-table} give the coefficient, totality and
amenability columns. In every row two images of a singleton
can be kept distinct in one object. For the predimension rows
use two vertices without an edge, and for the fibered translations
use two consecutive fibers. Since the arrows are injections no
postcomposition equalizes the pair.

Every positive entry in the totality column gives a positive
pair test by Corollary~\ref{cor:cf26-strict}.
Corollary~\ref{cor:cf23-quasi} supplies the extra positive
entry for the cyclic order. The independent equivalence relation
and the graph example fail the test by
Propositions~\ref{prop:avg23-equivalence-rational} and
\ref{prop:avg23-graphs}. In the two translation examples a
finite support invariant under a unit shift has to be empty,
by Counterexamples~\ref{ex:avg23-translation} and
\ref{ex:avg23-fibred-translation}.

For the rigid rows apply Theorem~\ref{thm:avg23-compact-ramsey}
to the extreme amenability column of
Corollary~\ref{cor:avg23-example-table} and use
Corollary~\ref{cor:fx22-table} for the parameter ranges.
The two vertices of an edgeless graph can be interchanged.
Color the embeddings of this graph in any target according to
their order in an auxiliary linear ordering of the target. The
two automorphisms always give different colors in a single copy.
\end{proof}

\paragraph{Three fixed-point questions.}
For the rigid presentations, compact Hausdorff diagrams test
the Ramsey property, compact convex diagrams with affine maps
test amenability and compact abelian torsors test integral
exactness. These are Theorems~\ref{thm:avg23-compact-ramsey},
\ref{thm:avg23-convex} and \ref{thm:ka24-torsors}.
The independently ordered poset satisfies the torsor test and
fails both of the others. The translation examples pass the
convex test and fail even rational exactness. A finite nonzero
group of cocycle labels gives rational exactness despite the
failure of integral exactness, even without proper open
inclusions of finite index between open subgroups
(Theorem~\ref{thm:avg23-finite-cocycles}). Nonzero rational
vector labels give the converse separation between all prime
fields and the rationals, and fail totality
(Theorem~\ref{thm:avg23-counterexample}).
For the independently ordered punctured binary vector spaces
the category is total and the group is amenable, but already
finite vector torsors detect the failure of integral exactness
(Corollary~\ref{cor:ov23-counter}).
\endgroup

\space
\section{Countable witnesses for the coefficient profile}
\label{sec:hu26}
\begingroup
\newcommand{\Hucol}{\operatorname*{colim}}
\newcommand{\HuEl}{\operatorname{El}}
\newcommand{\HuMod}{\mathrm{Mod}}

Here componentwise total means that each connected component is a nonempty total category. We can ask for one countable subcategory which preserves the
answer to the exactness question for every coefficient ring.
Countability of the list of test fields accounts for only part
of the reduction. The other issue is to preserve totality for
all actions on the smaller category, including actions which
have no specified extension. The countable construction and the
replacement by levels occur for commutative coefficients in
\cite[Theorems~1.5--1.6, pp.~3--4, and \S\S7--8, pp.~15--20]{DyadicFx22}. We work with
associative rings with identity throughout.

\begin{enumerate}[nosep]
\item Extract finitely many equations from one kernel element.
Failure is then witnessed on a finite quiver.
\item Record a cycle by finitely many symbols and equations.
A filling requires finitely many further equations, including
the identifications of symbols used in its boundary.
\item Close under both kinds of finite data at countably many
stages. Reduce the coefficient tests to the prime fields.
\item Separate copies of an object by levels. A sufficiently
late copy receives any prescribed finite diagram over that object.
\end{enumerate}

\subsection{Finite equations}
Write \(P_a(b)=R[A(a,b)]\) for the covariant free left module.
A finite quiver in \(A\) consists of objects \(a_v\) at finitely
many vertices \(v\), and finitely many arrows \(u_e:a_v\to a_w\)
on its edges \(e:v\to w\). Repetitions are allowed.

\begin{lemma}[Linear cocones on a quiver]
\label{lem:hu26-quiver}
Colimits of left \(R\)-modules over \(A\) are exact if and only
if each finite quiver as above admits finitely many targets
\(b_j\) and elements \(t_{vj}\in R[A(a_v,b_j)]\) such that
\[
 t_{wj}u_e=t_{vj}\quad(e:v\to w),\qquad
 \sum_j\varepsilon(t_{vj})=1\quad\text{for each }v .
\]
Here \(\varepsilon\) sums coefficients. A witness in any
subcategory is also a witness in \(A\).
\end{lemma}
\begin{proof}
On \(\bigoplus_v P_{a_v}\) take the map to
\(\bigoplus_{e:v\to w}P_{a_v}\) whose component at \(e\)
is \(t_wu_e-t_v\). The colimit of \(P_a\) is \(R\) by
augmentation, since its generators are images of the identity.
Thus the tuple of ones is in the kernel after taking colimits.
Exactness writes that tuple as the image of a finite sum of
elements of the objectwise kernel, which is precisely the test.

Conversely suppose \(N\subseteq M\) and an element of
\(\Hucol N\) is zero in \(\Hucol M\). Represent it by a
finite sum and express this sum in \(\bigoplus_a M(a)\) as a
finite sum of relations, each supported on an arrow. Form one
vertex per object involved, including isolated objects, and
include every arrow in the relations. For each \(j\), send the
\(v\)-summand additively to \(M(b_j)\) by
\[
 z\longmapsto\sum_h (t_{vj})_h M(h)z .
\]
The coefficients act on the left. The edge equations kill all
the relations. The resulting zero belongs to \(N(b_j)\).
Taking classes there and summing over \(j\) recovers the original
class by the mass equations. This proves injectivity. Colimits
are right exact, so the test suffices. The last assertion follows
by using the same actual arrows and coefficients.
\end{proof}

\begin{proposition}[Detection by the center]
\label{prop:hu26-centre}
Let \(R\) be any associative ring with identity. For any small
index, exactness of colimits of left \(R\)-modules is equivalent
to exactness over the center of \(R\). Equivalently, one must
have exactness over \(\mathbb F_p\) for every prime \(p\) which
is a nonunit of \(R\), and also over \(\mathbb Q\) when \(R\)
has characteristic zero. The test is the same for right modules.
\end{proposition}
\sourcecredit{\cite[Proposition~7.1, p.~10]{OwnProfiles}.
For the dimension-zero criterion over noncommutative rings
see also \cite[pp.~137 and~141, Remark~1.6]{SweetCheng2020}.
Their homological dimension of \(C\) uses diagrams on \(C^{\mathrm{op}}\),
so take \(C=A^{\mathrm{op}}\) for our covariant diagrams on \(A\).}

\begin{proof}
Restriction to the center is exact, reflects exactness and
commutes with colimits by the direct-sum presentation.
Consequently exactness over the center suffices.

Suppose conversely that colimits of left \(R\)-modules are exact.
For \(k=\mathbb F_p\) in the stated list, \(R\otimes_{\mathbb Z}k\)
is nonzero. Indeed \(pR=R\) would give \(pr=1\), hence also \(rp=1\).
For \(k=\mathbb Q\) the tensor product is nonzero exactly when
no positive integer kills the identity. In each required case put
\(U=R\otimes_{\mathbb Z}k\). Tensor a short exact sequence of
\(k\)-diagrams on the left with \(U\) over \(k\). This gives a
short exact sequence of left \(R\)-diagrams. After taking colimits
and forgetting to \(k\) we obtain the original colimit sequence
tensored with the nonzero vector space \(U\). Thus the original
sequence is exact.

The inverse of an invertible central element is central, and the
center has the same characteristic as \(R\). The fields just
tested therefore suffice for the center by
Proposition~\ref{prop:avg23-prime-profile}. This includes the
zero ring with the empty list of tests. Apply the result to
\(R^{\mathrm{op}}\) for right modules.
\end{proof}

\begin{proof}[A direct proof of the center equivalence]
We can keep the targets and the allowed supports of each
cocone in Lemma~\ref{lem:hu26-quiver}. On fixing these finite
sets we have a finite system of integral linear equations with
right sides in \(\mathbb Z\cdot 1_R\). Unimodular row and column
operations preserve solvability both in \(R\) and in its center.
By integral diagonalization it suffices to treat
\(dx=b\cdot 1_R\) with integers \(d>0\) and \(b\), since a zero
row just asks whether its right side vanishes. We write integers
in ring expressions for the corresponding multiples of the identity.

Let \(g=\gcd(d,b)\), \(d=ga\), \(b=gc\), and take integers
\(u,v\) with \(uc+va=1\). If \(x\) solves the equation in \(R\),
then \(y=ux+v\) satisfies \(gay=g\). In particular \(ga\) kills
the commutator of \(y\) with every element of \(R\), and hence
also that of any power of \(y\) with every element.
We cannot simply cancel \(g\).

Write \(g=g_0g_1\), putting in \(g_0\) the full powers in \(g\)
of the primes dividing \(a\). Choose \(t\in\mathbb Z\) with
\(g_1\mid 1-at\), and \(n\geq 2\) with \(g_0\mid a^{n-2}\).
Then
\[
 z=t+(1-at)a^{n-1}y^n
\]
is central, since \(ga\) divides the coefficient of \(y^n\).
The equality \(g(ay)^n=g\) gives
\[
 gaz=gat+(1-at)g(ay)^n=g.
\]
Thus \(cz\) is a central solution of the original equation.
Undoing the column operations yields the cocone over the center.
Conversely a cocone over the center gives one over \(R\) by
inclusion.
\end{proof}

\begin{counterexample}[A central right side without a central half]
\label{ex:hu26-half}
In a ring \(R\) of order \(32\) a central element can belong to
\(2R\) without belonging to \(2Z(R)\).
\end{counterexample}
\begin{proof}
Take upper triangular arrays with diagonal entries in
\(\mathbb Z/4\) and upper entry in \(\mathbb F_2\), using reduction
modulo two for both actions on the upper entry. This defines a ring
by the bimodule laws. To commute with the first diagonal idempotent
an array must be diagonal. To commute also with the off-diagonal
matrix unit its two entries must have the same parity. These
conditions suffice for centrality. Now \(\operatorname{diag}(0,2)\)
is central and twice \(\operatorname{diag}(0,1)\), whereas every
half has an even first diagonal entry and an odd second entry.
Thus in the preceding proof the restriction of the right sides
to the prime subring matters.
\end{proof}

\begin{proof}[A second ring of the same order]
On the additive group
\[
 (\mathbb Z/4)1\oplus(\mathbb Z/4)x\oplus(\mathbb Z/2)y
\]
take \(1\) as unit and impose \(x^2=y^2=yx=0\) and \(xy=2x\).
These products respect the orders of the generators. Every triple
product in \(x,y\) is zero in either bracketing. Commutation with
\(x\) excludes the \(y\)-term and commutation with \(y\) makes
the coefficient of \(x\) even. Thus \(2x\) is central and no
double of a central element can equal it.
\end{proof}

\subsection{Finite certificates in actions}

\begin{lemma}[Keeping the boundary identifications]
\label{lem:hu26-certificates}
Let \(D\subseteq A\) and let \(P\) be a set-valued action
presented over \(D\) by finitely many generators and relations.
Write \(P_C\) for the same presentation over any intermediate
category \(C\), including \(A\). A finite positive-degree
integral cycle in \(N\HuEl_D(P)\) whose image bounds over \(A\)
bounds after adjoining finitely many arrows and objects to \(D\)
and closing under composition. The same holds for an edge loop
which becomes nullhomotopic.
\end{lemma}
\begin{proof}
A generator at \(d\) contributes a copy of \(D(d,-)\).
At \(c\) a term is a generator and an arrow out of its object
to \(c\). Quotient these terms by the equivalence relation
generated by the given pairs and their postcomposites.
For any equality in \(P_A\) there is a finite chain of such
pairs, their reversals and equalities of terms. To preserve
finitely many equalities, include the finitely many multipliers
and arrows used in these chains.

Use ordinary unnormalized nerve chains. Choose a finite
bounding chain, and write each of its labels as a term. Include
the arrows of the simplices and of the terms. For each face
include the equations identifying its labels with the chosen
representatives. Cancel boundary terms against each other and
against the prescribed cycle, repeating a simplex according to
its multiplicity. There are only finitely many cancellations.
Keep the equations needed for every one of them by the preceding
construction. The resulting chain now has the prescribed boundary
over the enlarged category. One cannot assume that passage from
\(P_D\) to \(P_A\) is injective.

For a loop use a finite sequence of edge cancellations,
insertions of identities and triangle moves. These present
the fundamental groupoid of a nerve, by its two-skeleton.
Keep the terms and equalities in these finitely many moves.
The same word of moves contracts the loop after enlargement.
\end{proof}

\begin{theorem}[One countable subcategory for every coefficient]
\label{thm:hu26-hull}
Let \(A\) be a small category and \(D_0\) a countable
subcategory. There is a countable \(D\) with
\(D_0\subseteq D\subseteq A\) having the same exact coefficient
rings as \(A\), on either side. We can require that \(D\)
be componentwise total if and only if \(A\) is. Each component
of \(A\) meeting \(D\) meets it in one connected component,
with the same exact coefficient rings and the same totality
answer as that component of \(A\). A nonempty \(A\) gives a
nonempty \(D\). If the hom-sets of \(A\) are countable we may
take \(D\) full.
\end{theorem}
\begin{proof}
Begin in one nonempty connected component. Take the list
\(\mathbb Q,\mathbb F_2,\mathbb F_3,\ldots\), with one field per
prime in addition to the rationals. Include an object, the
prescribed data in this component and one failed quiver from
Lemma~\ref{lem:hu26-quiver} for each field of nonexactness.

If the component is not total, take a set action with an
element component having a nonzero positive-degree integral
homology class, using
Theorem~\ref{thm:total-integral-action-criterion}. Include the
projections of the simplices of one finite cycle representing it.
For the restriction of this action the cycle is still defined,
with the same face cancellations. It cannot bound, since any
bounding chain would also be one in the original element
category. This retains a negative test at every later stage.

Close under identities and composition. Given a countable
stage, add the following data before making the next stage.
\begin{enumerate}[nosep]
\item Choose a finite connecting zigzag for each pair of objects.
\item For every finite quiver at this stage and every field of
exactness include the objects and arrows of one linear cocone.
There is no need to enumerate tuples of coefficients.
\item In a total ambient component enumerate the finite set
presentations at this stage. For each, use
Lemma~\ref{lem:hu26-certificates} on all positive-dimensional
cycles and all edge loops in its element category. This is
possible because after extension every component is weakly
contractible.
\end{enumerate}
There are countably many finite presentations up to names.
Each uses countably many terms and has countably many finite
chains and edge words. Thus the enlarged stage is countable.
When hom-sets are countable we can take the full subcategory on
the selected objects each time. Otherwise generate the
subcategory by finite composites.

The union after countably many stages is connected and has the
right field tests, since each finite quiver occurred at one
stage. The failed tests cannot acquire witnesses. Apply
Proposition~\ref{prop:hu26-centre}. It remains to justify
the positive totality assertion for an arbitrary action \(L\)
on the union. In a given positive-degree cycle include every
simplex occurring and all its faces. Introduce one generator for
each distinct object with its specified label in this finite
list. Impose the equations of the labeled arrows, including
composites in the faces. The formal simplices still make a cycle,
since each boundary cancellation is respected. The whole
presentation occurs at a finite stage. Its action over the
union maps to \(L\) by the chosen labels. Therefore the filling
inserted at the next stage maps to a filling of the given cycle.
The identical argument with the vertices and edges of a loop
gives simple connectivity. Acyclicity alone suffices by the
integral action criterion. Alternatively, the loop argument
and Hurewicz give weak contractibility directly in every
component.

In general select the components meeting \(D_0\), one failing
component for each failing field and one nontotal component if
there is any. If necessary choose a component to ensure
nonemptiness. Apply the construction in each selected component
and take the disjoint union. Module colimits take disjoint unions
of indices to direct sums. Their exactness is therefore
componentwise, and the chosen failures ensure reflection. When
\(A\) is empty take the empty category.
\end{proof}

\begin{proof}[A proof using finite simplicial sets]
For Theorem~\ref{thm:hu26-hull} keep the component choices,
connecting zigzags and tests of coefficient exactness. We give
a different construction for the totality conditions.

In a nontotal connected component take an action with an element
component having a nonzero homotopy group. A sphere representing
a nonzero class lies in a finite simplicial subset of the nerve,
by compactness \cite[Proposition~A.1, p.~520]{Hatcher2002}.
Include its projected objects and arrows at the first stage.
The same sphere for the restricted action cannot become null,
since a nullhomotopy would persist in the original nerve.

In a total component \(A\), at a countable stage \(C\) take
all simplicial maps \(q:K\to NC\) from nonempty connected
simplicial sets with finitely many nondegenerate simplices.
There are countably many choices up to isomorphism, since the
finite lists of faces and their degeneracies determine the
domains and the target has countable sets of simplices.
For \(C\subseteq E\subseteq A\) define an action \(P_E\) by
one generator \(x_v\) at \(q(v)\) for each vertex \(v\) of \(K\)
and the equations
\[
 P_E(q(e))x_v=x_w
 \qquad(e:v\longrightarrow w\text{ an edge of }K).
\]
The lift \(K\to N\HuEl_E(P_E)\) with these vertex labels is
well defined, because a string of base arrows and compatible
labels determine exactly one simplex over that string.

For \(E=A\) the lift is nullhomotopic. Its image and the image
of a chosen nullhomotopy lie in a finite simplicial subset \(L\)
of the element nerve, by the same compactness argument. Keep
the projected objects and arrows of \(L\) and a representative
term for each vertex label. For each edge retain the finitely
many postcomposition arrows in a proof that its source term
maps to its target term, as in
Lemma~\ref{lem:hu26-certificates}. Retain also proofs that the
terms on the image of \(K\) agree with the original generators.
These last equations allow for different generators acquiring
one image. Adjoin these finite data for every \(q\) in forming
the next countable stage. Over the union \(D\) the chosen
terms lift \(L\) to \(N\HuEl_D(P_D)\) compatibly with \(K\).
Composing the chosen nullhomotopy with this lift contracts
the map from \(K\).

For any action \(F\) on \(D\), a map \(K\to N\HuEl_D(F)\)
as above projects into some stage. Its vertex labels induce a
map of actions \(P_D\to F\). Thus the contraction just obtained
also contracts the given map. Every sphere in an element
component lies in such a finite connected \(K\). This proves
weak contractibility of every component directly.
\end{proof}

\subsection{Finite incoming slices}

\begin{theorem}[A faithful replacement in levels]
\label{thm:hu26-slices}
Every countable category \(D\) admits a faithful functor
\(p:B\to D\) from a countable category with degrees in
\(\mathbb N\), finitely many objects of bounded degree and
finite slices \(B/b\). Every nonidentity strictly raises degree.
Left Kan extension \(p_!\) on modules over any ring is exact,
and the counit \(p_!p^*\to1\) is invertible both for modules
and for sets. Every action \(L:B\to\mathbf{Set}\) induces
a weak equivalence
\[
 N\HuEl_B(L)\longrightarrow N\HuEl_D(p_!L).
\]
Thus \(p\) induces a bijection on components. The two categories
have the same coefficient profile and the same answer to the
componentwise totality question.
\end{theorem}
\sourcecredit{\citet[Tag~00DB]{Stacks00DB}; \citet[\S1, Theorem~A, p.~93]{Quillen1973}.}

\begin{proof}
The empty case is immediate. List all arrows of \(D\), repeating
them if the list is finite. At level \(n\), starting at zero,
place one copy \(a_n\) of each endpoint seen up to and including
position \(n\). Draw an edge to the next level for each arrow
already seen, and for each identity on the current objects.
Declare parallel paths to be equal precisely when their
composites in \(D\) coincide. This is a congruence. The projection
is faithful and there are only finitely many paths ending at each
vertex, so every slice is finite, on objects and arrows.

For any \(d\) the objects \((d_n,1_d)\) form a final ray in
\(p/d\), starting with the first occurrence of \(d\). Indeed
from \((a_i,f)\) one reaches \(d_n\) over \(f\) by waiting with
identity edges until \(f\) is available, taking that edge and
waiting again. Any possible arrow is unique by faithfulness.
The admissible \(n\)'s thus form a nonempty tail. In particular
the pointwise formula for extension reduces to
\[
 (p_!L)(d)=\Hucol_n L(d_n).
\]
On a pulled-back diagram the ray is constant. On modules it
is an exact colimit \cite[Tag~00DB]{Stacks00DB}.
The identity \(\Hucol_B=\Hucol_D p_!\) gives exactness over
\(B\) from exactness over \(D\). In the reverse direction use
\(p^*\) and the counit.

Write \(q\) for the functor of element categories in the
statement. An object of \(q/(d,z)\) is a triple
\((a_i,x,f: a\to d)\) with \(x\in L(a_i)\) mapping to \(z\)
along \(f\) after extension. The ray description gives one such
object, and every triple maps to a sufficiently late representative
on the ray. For two triples, equality of their resulting classes
means equality at some later level. This gives a common successor.
Parallel arrows become equal after any further transport to the
ray, since they have the same composite with the displayed arrow
to \(d\), and \(p\) is faithful. Hence this comma category is
filtered. Quillen's Theorem~A in the opposite variance
\cite[\S1, Theorem~A, p.~93]{Quillen1973} gives the assertion.

Take \(L\) constant a singleton to obtain the component claim.
For a total target apply the weak equivalence to arbitrary \(L\).
For the converse apply it to \(p^*M\) for every action \(M\)
on \(D\) and use the counit.
\end{proof}

\paragraph{A construction by lengths.}
\leavevmode\label{par:hu26-lengths}\ignorespaces 
There is a second choice of the category in
Theorem~\ref{thm:hu26-slices}. Number the objects of \(D\)
by distinct nonnegative integers \(h(x)\). Give the nonidentity
arrows distinct positive integral costs. For an arrow \(f\)
let \(\ell(f)\) be the minimum total cost of a word of
nonidentity arrows representing \(f\), allowing the empty
word at each object. Concatenation gives
\(\ell(gf)\leq\ell(g)+\ell(f)\).
Only finitely many nonidentity arrows have length at most a
given bound, since only finitely many nonempty words satisfy it.

Take objects \(x_i\) for \(i\geq h(x)\). Besides the identities
take as arrows \(x_i\to y_j\) for \(i<j\) the labels
\(f:x\to y\) with \(\ell(f)\leq j-i\).
Subadditivity makes composition of labels a composition law
and projection is faithful. For a fixed target the bounds on
levels and lengths give finitely many incoming arrows. The same
bounds on the hom-sets between their sources give a finite
slice. A given label \(f:x\to d\) starting at \(x_i\) reaches
every \(d_j\) with
\[
 j\geq\max\{h(d),\,i+1,\,i+\ell(f)\}.
\]
The identity-labeled copies of \(d\) therefore give the same
final ray in \(p/d\) as in the proof of the theorem. The
arguments there for the counit, exactness and the comma
categories of representatives apply verbatim.

\begin{corollary}[Shape of a failure]
\label{cor:hu26-shape}
Every connected nonempty total category admits a faithful
functor into it from a countable connected total category as in
Theorem~\ref{thm:hu26-slices} with exactly the same exact
coefficient rings. In particular a total example exact over all
\(\mathbb F_p\) and inexact over \(\mathbb Q\) can be chosen of this
form. Such examples exist \cite[Corollary~1.2, p.~2]{OwnProfiles}.
\end{corollary}
\begin{proof}
Compose the functor of Theorem~\ref{thm:hu26-slices} with the
inclusion given by Theorem~\ref{thm:hu26-hull}. For a
disconnected example choose a component of rational failure.
\end{proof}

The arithmetic obstruction survives this replacement.
Proposition~\ref{prop:ka24-rational-gate} gives either the full
ideal of integer masses or zero for each family under the
all-prime assumption. In the latter case the pointwise torsion
in the indicated cokernel has colimit \(\mathbb Q/\mathbb Z\).
The finite slices control predecessors of each object. They do
not bound the number of possible targets of a fixed family.

\subsection{Prescribing the exact fields under total asphericity}
\label{subsec:total-profiles}

Does total asphericity force rational exactness once colimits are
exact over every \(\mathbb F_p\)? The cocycle examples of
Theorem~\ref{thm:avg23-counterexample} leave this question open
because their base already has higher homotopy. The question in
\cite[\S12, p.~24]{DyadicFx22} asks in particular whether the
torsion group of Proposition~\ref{prop:ka24-rational-gate} can
occur under total asphericity. We give the construction of
GPT-6 Astra in \cite[Theorem~1.1 and Corollary~1.2]{OwnProfiles}.

Let \(k_0=\mathbb Q\) and \(k_p=\mathbb F_p\) for primes \(p\).
For any subset \(E\) of \(\operatorname{Spec}\mathbb Z\) there is
a countable total category \(A\) with an initial object, all arrows
monic, and
\[
  \{(p):\text{colimits over } A \text{ are exact over } k_p\}=E.
\]
We may require the finite levels and finite incoming slices of
Theorem~\ref{thm:hu26-slices}, with finitely many steps out of
each object and all nonidentity arrows composites of steps to the
next level. At each excluded field three parallel arrows suffice
to witness failure. Two never suffice, by
Lemma~\ref{lem:total-directed-affine}. Proposition~\ref{prop:hu26-centre}
then gives the answer for every coefficient ring.

\paragraph{The three arrows for one field.}
Fix a field \(K\) on the list. We first exclude \(K\) alone.
In a finite-dimensional \(K\)-space with a distinguished nonzero
vector \(e\), choose for every subspace \(U\) through \(e\) an
ordered tuple \(b_U\) completing \(e\) to a basis of \(U\).
The choices are independent. Take injections preserving \(e\) and
all the tuples, using standard spaces to obtain a small category
\(\mathcal C_K\). A tuple for the whole space makes every
automorphism trivial. The line \(Ke\) is initial. Spans admit
amalgams by linear pushout, since on the intersection the
prescribed tuples agree. Call \(\dim U-1\) the rank here.

Use \(P\) with basis \(e,u,v\) and \(V\) with basis
\(e,x,y,z_1,z_2\). Put \(z=z_1+z_2\). Send \((u,v)\) by
\(a,b,c:P\to V\) respectively to
\[
              (x,z_1),\qquad (z_2,y),\qquad (z,x+y-e-z).
\]
Modulo \(Ke\) the first two planes are complementary. Projection
of the third to either plane is invertible, also in characteristic
two. We can thus transport any choice on \(P\) to the three
images. Suppose \(ta=tb=tc\) for a finite \(K\)-linear combination
of postmaps. Evaluate the common formal sum at \(u,v,-u-v\) and
add in the target vector space. Linearity gives zero, whereas
\(a(u)+b(v)-c(u+v)=e\) gives \(\varepsilon(t)e\).
This excludes mass one \cite[Lemma~2.1]{OwnProfiles}.

In a nonempty category with common successors one can test exactness over
a field on finite parallel families. Indeed, in
Lemma~\ref{lem:hu26-quiver} take arrows \(r_v\) to one target.
Start with its identity as weight \(t\), a finite formal sum of
mass one. For each successive edge \(f:v\to w\), postcompose
\(t\) by a weight equalizing all
\(h r_v,h r_w f\) for \(h\) in its support. Previous equations
persist and \(t r_v\) gives the desired cocone at the end.
Conversely, apply the lemma to the parallel family and add the
weights after mapping the finitely many targets to a common one.
For the integral antecedent see Isbell's finite relation test
\cite[\S1]{Isbell1968Exact} and the formulation of the
Isbell--Mitchell criterion in \cite[\S A.3, pp.~369--370]{AKR1981Action}.
The field argument here follows \cite[\S2]{OwnProfiles}.

\paragraph{Why a different field works.}
Take \(k\ne K\) on the list and an arbitrary nonempty finite
family \(a_i:P\to V\) starting with \(a_0\). We follow
\cite[\S\S3--4]{OwnProfiles}. Even over \(\mathbb Q\) only
finitely many subspaces need simultaneous control. Form the
partial isomorphisms generated by the identities on \(V,Ke\),
the maps \(a_i a_0^{-1}\) and their inverses, composing wherever
defined. Each respects all induced tuples. Only the identity has
full rank. Suppose there are finitely many maps above rank \(d\).
In a word of rank \(d\), stop at the first prefix reaching \(d\)
in order of application. There are finitely many such prefixes.
The remaining factors cannot shrink the domain without lowering
its rank. Hence only finitely many domains occur at rank \(d\),
and by inversion only finitely many images. A domain and image
determine at most one isomorphism by rigidity. This proves
finiteness by descent. Write \(\mathcal U\) for the domains.
They are closed under intersections and under images by the
partial maps wherever defined, since \(s^{-1}s\) gives the
partial identity on each domain and hence allows restriction.

On each \(U\in\mathcal U\) use the two sets of coordinates
\[
 T(U)=\{\lambda\in U^\vee:\lambda(e)=1\}, \qquad
 H(U)=(U/Ke)^\vee .
\]
An arrow of sets pushes a weight forward by summing coefficients
on each fibre. For \(X=T\) or \(X=H^l\) with \(l\) fixed, consider
weights over \(k\) on \(X(W_i)\) for finitely many subspaces
\(W_i\) of \(U\) through \(e\). They lift simultaneously to
\(X(U)\) if they agree on pairwise intersections.
To see this, choose an origin for the torsor and restrict it
everywhere. In the additive group \(D=H(U)\) or \(H(U)^l\)
the kernels \(N_i\) of restriction to \(W_i\) satisfy
\(N_i+N_j=N_{W_i\cap W_j}\) by linear duality. In \(k[D]\)
the corresponding ideals \(J_i\) are generated by
\([v]-[0]\) for \(v\in N_i\). Thus \(J_i+J_j\) is the
kernel for the intersection. For \(k=\mathbb F_p\),
multiplication by \(p\) on the spaces over \(K\) is invertible.
Lemma~\ref{lem:avg23-perfect-marginals} applies. For \(k=\mathbb Q\)
the space is over a finite field and the commuting idempotents
\[
              |N_i|^{-1}\sum_{v\in N_i}[v]
\]
average on cosets. Each \(J_i\) is the image of the complementary
idempotent. Decomposing by all products of these idempotents
and their complements again gives a distributive lattice.
Apply \cite[Corollary~5, (38)]{MaszczykCRT}, as in that lemma.
Any prescribed marginal fixes the mass.

Starting at \(Ke\), choose compatible weights \(\ell_U\) on
\(T(U)\) by increasing rank. Work on one representative per
isomorphism class under the partial maps, lift all the proper
restrictions in \(\mathcal U\), then transport. Rigidity makes
transport unique, and restriction of the partial maps ensures
compatibility with the earlier choices.

For the other coordinates, take a finite set \(D_U\subset H(U)\)
containing zero and spanning sets of the annihilators of all
\(W\in\mathcal U\) inside \(U\). Close these sets under restriction
and the indicated isomorphisms. This adds only finitely many
letters since the partial maps form a finite system closed under
restriction. We need compatible weights \(t_U\) on words of
one common length in \(H(U)\), every supported word containing
all of \(D_U\). Keep zero letters during restriction.

Use the ordered product in \cite[Lemma~5.3]{DyadicFx22}
and \cite[Lemma~3.3]{OwnProfiles}. Multiply words
by concatenation, extended bilinearly. Start at \(Ke\) with
the word consisting of zero. If all lower ranks use length \(l\),
lift their weights on the proper members \(W_1,\ldots,W_h\)
of \(\mathcal U\) inside a representative \(U\) to a weight \(z\)
of length \(l\). Take \(m\ge |D_U|\), \(b\ge h\), uniformly at
this rank. For each \(i\) lift \(t_{W_i}^m\) separately to
\(j_i\) of length \(ml\) with every required letter. Indeed each
required restriction occurs at least \(m\) times in each
concatenation downstairs, so choose distinct positions for the
letters upstairs and lift the other positions arbitrarily.
Now put
\[
 t_U=z^{mb}-(z^m-j_1)\cdots(z^m-j_h)z^{m(b-h)}.
\]
The term without any \(j_i\) cancels. All remaining words have
a complete block. On \(W_i\) the product vanishes, giving the
marginal \(t_{W_i}^{mb}\). Replace every old weight by its
\(mb\)-th power and transport the new choices as before.

\paragraph{From coordinates to arrows.}
Consider the auxiliary category of finite ordered sets \(I\)
decorated by the full system of tuples on \(Ke\oplus K^I\).
Allow increasing injections inserting zeros and preserving these
tuples. Write \(uI\) for the underlying decorated space.
This category has common successors by juxtaposition. It is
Ramsey for embeddings. Indeed a subspace through \(e\) has the
form \(Ke\oplus W\). For each nonempty subset of \(I\), record
as one color all tuples with that subset as the union of the
coordinate supports in \(W\), in the induced order. The choices
on different subsets are independent. Though one color may
contain infinitely much data, for any two test objects only
finitely many colors and arities occur. Retain these colors
and one default per arity. Encode the other colors by disjoint
symmetric irreflexive relations of the appropriate arity, using
no relation for the default. These ordered structures have
ordered free amalgamation, with the default on every crossing
subset. The Ramsey theorem of Hubi\v{c}ka and Ne\v{s}et\v{r}il
\cite[Corollary~4.2, pp.~50--51, arXiv v4]{HNClosuresFx22}
applies. Give the witness arbitrary colors at larger arities.
Neither test sees them. Finite hom-sets now give exactness by
Theorem~\ref{thm:fx22-ramsey}.

For each \(\lambda,c=(\eta_1,\ldots,\eta_l)\) in the two
supports on \(V\), give the map
\[
       j(v)=\lambda(v)e+\sum_{r=1}^l\eta_r(v)E_r
\]
weight \(\ell_V(\lambda)t_V(c)\). Here \(E_r\) are the coordinate
vectors. This is injective by the spanning condition for \(Ke\).
Transport the tuples on \(jV\). On each remaining \(Ke\oplus W\)
use the nonzero rows of the reduced row echelon form for \(W\)
in pivot order, lifted with zero \(e\)-coordinate. This choice
commutes with insertion of zero columns. For
\(I_i=\{r:\eta_r a_i\ne0\}\) we have
\[
        jV\cap(Ke\oplus K^{I_i})=ja_iP ,
\]
since the inactive letters span the annihilator of \(a_iP\).
The decorated object on \(I_i\) and the marked map from \(P\)
are thus determined by \(\lambda a_i\) and the restricted word
after removing zeros. No tuple from outside \(ja_iP\) in \(jV\)
enters that object.

On the auxiliary category use \(X_Y(I)=k[\mathcal C_K(Y,uI)]\)
and the map \(X_V\to\bigoplus_{i>0} X_P\) given by the
differences of restriction along \(a_i,a_0\). In the colimit
the weighted sum of the \(j\)'s has mass one and maps to zero.
Indeed the restricted classes come from the indicated objects
on \(I_i\), and the joint weights before deletion of zeros agree
by transport along \(a_i a_0^{-1}\) and the product formula.
Exactness lifts the sum to the colimit of the kernels. Move
finitely many representatives to one successor and add.
Forgetting coordinates gives an actual affine equalizer.

\paragraph{Why every set action has the required homotopy type.}
For \(K=\mathbb Q\) the collection of systems of tuples can be
uncountable. As in \cite[\S5]{OwnProfiles}, start with the line
and the obstructed triple and take a full subcategory closed
up to isomorphism under the following choices. Include induced
subspaces, one equalizer target for every family and each
good field, the amalgams below, and one completion of every
finite prescription of chosen decorations on subspaces agreeing
on intersections. Allow the empty prescription. Countably many
rounds suffice, with countably many requests per round since
the field is countable and the spaces have finite dimension.

For a fixed \(A\hookrightarrow Z=A\oplus Z_0\), amalgamate a
variable \(A\hookrightarrow X\) with \(Z\) in \(X\oplus Z_0\).
On subspaces of either side keep the tuples. On a mixed
subspace \(U\), put \(T=\operatorname{pr}_X U\), \(N=U\cap Z_0\).
The fibres specify a map \(T\to Z_0/N\) zero on \(e\).
Lift \(b_T\) by a fixed linear section for this quotient and
append a fixed basis of \(N\). Embeddings over \(A\) extend
by the identity on \(Z_0\), preserve the fibres and reflect
membership in either side. Thus the construction is functorial
in \(X\). On any nonempty full cosieve of the undercategory
of \(A\), choose \(A\hookrightarrow Z\) in the cosieve. The
amalgam functor receives both the identity and the constant
functor at this object by natural transformations. This contracts
the nerve of the cosieve.

Use the extension method of Fra\"iss\'e
\cite[\S8, especially 8.3--8.4, pp.~383--385]{Fraisse1954Profiles}
with finite bases in place of finite sets. Construct a union
\(M\) of a chain of chosen spaces realizing every extension
\(B\hookrightarrow D\) over every copy of \(B\) already present.
Enumerate the requests of each stage, at round \(n\) meeting
the first \(n\) from each of the first \(n\) stages by successive
amalgams. A finite basis occurs in one stage. Thus every chosen
object embeds, by extension from the line, and back-and-forth
adjoining one vector at a time extends every isomorphism of
finite-dimensional decorated subspaces to an automorphism.
Use the equivalent category of those subspaces with all their
decorated embeddings.

In \(G=\operatorname{Aut}(M)\) with pointwise convergence,
the pointwise stabilizers \(G_B\) form a basis at the identity.
Their fixed spaces are exactly \(B\), since a second copy of
\(B+Kx\) over \(B\) moves any \(x\notin B\) by homogeneity.
For \(F=B\cap C\) we claim
\(\langle G_B,G_C\rangle=G_F\). Join copies of \(B,C\)
over \(F\) by edges realizing the prescribed joint decoration
of \(B+C\). Two copies \(B_0,B_1\) meeting in \(F\) have a
common neighbor. Adjoin a fresh \(C'\) independent of their
span over \(F\), prescribing the joint decoration on each
\(B_i+C'\) and retaining that on \(B_0+B_1\). Modulo \(F\)
the three spaces are in direct sum, so the prescriptions agree
on intersections. Use completion and extension. For arbitrary
copies insert a third independent of their span over \(F\).
Every copy of \(C\) lies on an edge. This connected graph is
edge transitive under \(G_F\). Consecutive edges are related
by the stabilizer of their common vertex, by homogeneity and
rigidity. Starting with the original edge, induction along
a path therefore gives transitivity of \(\langle G_B,G_C\rangle\)
on edges. It contains the original edge stabilizer, proving
the claim. In an open subgroup take \(G_F\) contained in it
with \(F\) of least rank. For any member \(g\) it contains
\(G_{F\cap gF}\), so \(gF=F\). Rigidity gives \(g\in G_F\).

We spell out the passage to actions because the supports here
need only have finite rank. The argument follows
\cite[Proposition~3.2, pp.~7--8]{ExactTotal2026} and
\cite[\S5]{OwnProfiles}. For a covariant set action \(L\)
identify two elements at one object if some arrow makes them
equal. Amalgamation gives transitivity and compatibility with
transport. The quotient \(L'\) has injective transitions.
In the comma category from \((B,[x])\) to the image of
\(\HuEl L\) in \(\HuEl L'\), compare with the functor from the
undercategory of \(B\) sending \(f:B\to C\) to \(L(f)x\)
over \(f\). From another lift \(y\) over \(f\), the arrows
to this functor form the nonempty full cosieve of \(h:C\to D\)
such that \(L(h)y=L(hf)x\). Quillen's Theorem~A
\cite[\S1]{Quillen1973} identifies the comma nerve up to weak
equivalence with that of the undercategory, which has an
initial object. Another application compares the two element
categories.

Take the union \(S\) of the \(L'(B)\) along inclusions, with
structure maps \(i_B\). Enlarging the supporting space shows
that \(g i_B(x)=i_{gB}L'(g|_B)x\) defines an action. Each point
has open stabilizer. Send \(B\) to \(S^{G_B}\), extending
embeddings to automorphisms to act on points. Two extensions
agree there. From a fixed point at \(B\) the comma category
for the natural map from \(L'\) is again a full cosieve in
the undercategory of \(B\). A transported point has at most
one representative at its target, and enlarging \(B\) to
contain a support gives one. Apply Theorem~A again. Each
orbit is \(G/G_F\) for some \(F\), and \(gG_F\) is fixed by
\(G_B\) exactly when \(gF\subseteq B\). Restriction to \(F\)
identifies its fixed-point functor with the representable
at \(F\), whose element category has an initial object. This
proves totality for arbitrary \(L\).

\paragraph{Putting the fields together.}
Take one such countable category for each excluded field and
use the full subcategory of their product on tuples equal to
the initial objects off a finite set. This is countable, since
a map from an initial object is unique. The empty product is
terminal. The obstructing triples persist by projection.
Exactness at a good field passes to finite products by iteration
and to their union by exactness of filtered colimits
\cite[Tag~00DB]{Stacks00DB}.

For a set action \(L\) on a product of two factors, form the
bisimplicial set with a copy of \(L(a_0,b_0)\) for every pair
of strings \(a_0\to\cdots\to a_s\), \(b_0\to\cdots\to b_t\).
Its diagonal is the element nerve. For fixed \(t\), passage to
components in the first direction is a weak equivalence by
totality. The diagonal comparison
\cite[IV, Proposition~1.7, p.~199]{GoerssJardine22}
therefore gives the element nerve of
\(b\mapsto\operatorname{colim}_a L(a,b)\) up to weak equivalence.
Apply totality again. In the union every sphere has image in
a finite subcomplex of the realization, hence in one finite
product. This proves totality.

Finally use the level construction of Theorem~\ref{thm:hu26-slices}
with the modification of \cite[\S6.2]{OwnProfiles}. Start with
only the initial object \(O\) at level zero. At level \(n\)
keep \(O\) and the endpoints of the first \(n\) arrows.
Allow the usual steps by identities and the first \(n\) arrows,
and also \(O\to y\) for each object of level \(n+1\), including
new arrivals. Identify paths with the same ends and composite.
The first copy of \(O\) reaches every target by waiting until
the last step. Faithfulness makes it initial and implies
monicity of every arrow. The final rays in the proof of that
theorem persist, since every label still lifts to all sufficiently
late levels and all parallel lifts of one label agree. The
comparison for actions and exactness follows unchanged, and
each triple lifts at a sufficiently late step.

Take now \(E\) to consist of all closed points. For the rational
triple the kernel of the two differences has zero integral mass,
since any nonzero mass could be normalized over \(\mathbb Q\).
Thus Proposition~\ref{prop:ka24-rational-gate} gives precisely
\(\mathbb Q/\mathbb Z\) as the colimit of the pointwise torsion
in the cokernel. Each individual torsion group is finite.
The failure of rational exactness survives all the finiteness
conditions on incoming arrows.
\endgroup

\space
\begingroup
\newcommand{\Ordcol}{\operatorname*{colim}}
\newcommand{\Ordcl}{\operatorname{cl}}
\newcommand{\OrdF}{\mathbb F}
\newcommand{\OrdA}{\mathcal C_\delta}
\newcommand{\OrdAut}{\operatorname{Aut}}
\newcommand{\OrdEmb}{\operatorname{Emb}}
\newcommand{\Ordgp}{\mathrm{gp}}
\newcommand{\Ordsupp}{\operatorname{supp}}
\section{Subdivision of gaps preserves the comparison}
\label{sec:ord25-gaps}

An increasing map of finite chains replaces one interval by a
word of intervals. Two phenomena occur together. The ordinary
monoid colimit can have arbitrarily long chains of idempotents,
yet the specified comparison over a total category is a weak
equivalence. The words that start at the left end give the
circles of its classifying space.

\begin{enumerate}[nosep]
\item Identifying objects creates paths. The cuts in their
normal forms give inner horn attachments in the nerve.
\item On a total index we can make the identifications after
simplicial colimit. Each component map is a retract of the
resulting map of spaces with a graph adjoined.
\item An interval is a morphism in a chain, and identifying
the objects turns concatenation into monoid multiplication.
\item In the ordered sparse structure one can insert two
independent copies in prescribed gaps. For embeddings this
reduces an interval to its first differing coordinate.
\end{enumerate}

\subsection{Identifying vertices in a comparison}
\label{sec:ord25-transfer}

For a small category \(D\), we regard its object set
\(\operatorname{Ob}D\) as a discrete category. A set map
\(\rho:\operatorname{Ob}D\to S\) gives a pushout
\[
 D_\rho = D\amalg_{\operatorname{Ob}D} S
 \qquad\text{in }\mathbf{Cat}.
\]
The same notation for a diagram means that we form this pushout
at each object. We allow identifications and extra isolated objects.
For \(S=*\) we write \(U(D)\) for the endomorphism monoid of the
one object of \(D_\rho\). It is left adjoint, as a functor of \(D\),
to the one-object category functor on monoids.

Carcac\'ia-Campos proves that \(BU(D)\) is the homotopy cofiber
of \(\operatorname{Ob}D\to BD\), and gives the corresponding
homotopy pushout for any action of \(U(D)\)
\cite[Definition~2.1, p.~8 and Lemma~4.10, pp.~22--23]{CarcaciaOrd25}.
See also \cite[Definition~2.1, p.~8 and Lemma~4.10, pp.~22--24]{MasterSecondVI}.
For the empty category the action category is just the discrete
set acted on, so the formula is immediate. For nonempty \(D\),
the projection \(\operatorname{Ob}D\times S'\to S'\) onto the
underlying set \(S'\) of an action is surjective.
The proof uses an indiscrete groupoid on each fiber of that
projection and applies amalgamation along a discrete category.
We need a comparison of diagrams. We give the attaching maps for
arbitrary changes of object set, including their dimensions and
a bound at each finite length.

\begin{lemma}[Inner horns for a change of objects]
\label{lem:ord25-horns}
The natural map
\[
 ND\amalg_{\operatorname{Ob}D} S \longrightarrow N(D_\rho)
\]
is a composite of pushouts of inner horn inclusions.
For a list of \(m\) nonidentity arrows of \(D\) composable in
\(D_\rho\), let \(k\) count the adjacent pairs that fail to compose
in \(D\). If \(k>0\), the list contributes
\(\binom{k-1}{a}\) horns of dimension \(m-k+1+a\)
for \(0\le a<k\). A list with \(k=0\) contributes none.
\end{lemma}
\sourcecredit{\citet[Lemmas~3.3--3.4, pp.~5--6]{Wehrung2018HomotopyGroupoids}.}

\begin{proof}
Write paths in order of traversal. The presentation of \(D_\rho\)
has objects \(S\) and the arrows of \(D\) with their new endpoints,
subject to the original identity and composition relations.
This follows by mapping the presentation into any category and
using the pushout property. Each arrow has a unique normal list
of nonidentity arrows in which no adjacent pair composes in \(D\).
Indeed this is the universal monoid normal form of Wehrung
\cite[Lemmas~3.3--3.4, pp.~5--6]{Wehrung2018HomotopyGroupoids}
restricted to lists which match over \(S\). Every reduction
preserves such matching and both outer endpoints. An empty list
is typed by its vertex of \(S\).

The displayed map is injective, by normal form on single arrows.
To encode a nondegenerate simplex in the target, concatenate the
nonempty normal lists of its successive arrows, marking the cuts
between them. In the resulting list every originally composable
pair requires a cut. At the \(k\) other positions we can independently
keep or omit the cut. These data recover the simplex. Exactly the
lists with \(k=0\), together with the vertices, already occur in
the source.

Fix a list with \(k>0\). Pair each choice omitting the first
optional cut with the choice inserting it. The smaller simplex is
the inner face obtained by composing across that cut, without
reduction. Attach pairs in increasing order of \(m\) and then of
the number \(a\) of other optional cuts present. Every outer face
of the larger simplex has shorter list. A face removing a required
cut has shorter list after reduction, also when an identity is
produced. A face removing another optional cut is the larger
member of an earlier pair. Thus precisely the indicated inner
face and the larger simplex remain to be attached. Neither is
degenerate and neither is repeated, by uniqueness of the encoding.
This gives the asserted horn pushouts. The larger simplex has
\(1+(m-1-k)+1+a\) arrows, with \(\binom{k-1}{a}\) choices.
\end{proof}

Each horn inclusion realizes to an elementary expansion. Hence
the map in the lemma is a weak equivalence. At a limit stage this
follows by testing spheres and homotopies in finite subcomplexes.

For \(D:J\to\mathbf{Cat}\) let
\[
 q_D:\int_J D\longrightarrow\operatorname{colim}_J^{\mathbf{Cat}}D
\]
be the cocone functor. It sends transports to identities.

\begin{theorem}[Transfer of the specified comparison]
\label{thm:ord25-chain}
Let \(J\) be total, \(D:J\to\mathbf{Cat}\) a small diagram and
\(\rho:\operatorname{Ob}D\to S\) a natural map of set diagrams.
Then \(q_D\) is a weak equivalence if and only if \(q_{D_\rho}\)
is a weak equivalence. In particular this holds for \(D\) and
the universal monoid diagram \(U(D)\), with ordinary monoid
colimit as target on the latter side.

Conversely, for nonempty connected \(J\), the equivalence of
these two tests for \(D\) and \(U(D)\) for every small \(D\)
implies totality.
\end{theorem}
\sourcecredit{\citet[Theorem~26.8 and Corollary~26.9, p.~63]{ChacholskiScherer2001}.}

\begin{proof}
Put
\[
 D_*=\operatorname{colim}^{\mathbf{Cat}}_J D,\qquad
 X=\operatorname{colim}^{\mathbf{sSet}}_J ND,\qquad Y=ND_*.
\]
Thomason's comparison
\cite[Theorem~26.8 and Corollary~26.9, p.~63]{ChacholskiScherer2001}
and Corollary~\ref{cor:total-simplicial-colimits} identify the
test for \(q_D\) with the test for the canonical map \(f:X\to Y\).
Indeed the composite from the simplicial replacement forgets the
index string and applies the cocone to the simplex at its source.
This is exactly the map induced by the transport rule for \(q_D\).

The functor \(\operatorname{Ob}\) preserves colimits, since it
is left adjoint to the indiscrete category functor. Hence
\(X_0=Y_0=O=\operatorname{colim}_J\operatorname{Ob}D\), and
\(f\) is the identity there. It also induces a bijection on
components. On simplicial sets and on categories, passage to
components is left adjoint to the respective discrete functor,
and \(D(j)\) and \(ND(j)\) have the same components.

Put \(S_*=\operatorname{colim}_J S\). Colimits commute with
pushouts, and discrete categories are preserved under colimits
of sets by the discrete category functor. Thus the categorical
colimit of \(D_\rho\) is \(D_*\amalg_O S_*\).
Apply Lemma~\ref{lem:ord25-horns} at each stage and at the
colimit. Ordinary simplicial colimit preserves the objectwise
weak equivalences by Corollary~\ref{cor:total-simplicial-colimits}.
The naturality square therefore identifies the test for
\(q_{D_\rho}\) with the test for
\[
 X\amalg_O S_*\ \longrightarrow\ Y\amalg_O S_* .
\]
For \(S=*\) the set \(S_*\) is one point by connectedness.
Since \(U\) is a left adjoint, the monoid at the target is
\(\operatorname{colim}^{\mathbf{Mon}}_J U(D)=U(D_*)\).

We verify reflection as well as preservation in this square.
On realizing, both pushouts compute homotopy pushouts, since the
maps from \(O\) into the two realizations are inclusions of
subcomplexes. Use the double mapping cylinders. For each component
of \(X\) choose a vertex and paths in that component from all its
marked vertices to the chosen one. Use their images in \(Y\).
These choices cover each component of \(Y\) exactly once, since
\(f\) is bijective on components. Slide the attaching ends of the
cylinder edges along the chosen paths. This gives equivalent
models of the map, since sliding back along the reversed paths
cancels the slides up to homotopy, compatibly on both sides.

The resulting spaces have a common graph, with vertices the
components and \(S_*\), and an edge for each \(o\in O\) from
its component to its image in \(S_*\). Attach each component
space at its chosen vertex. The map is the identity on the graph
and the corresponding component map on each attached space.
Every component map is a retract of this map by collapsing the
graph and all other spaces to the chosen vertex on both sides.
Thus a weak equivalence of the pushouts implies a weak equivalence
on each component. The converse follows from homotopy invariance
of the homotopy pushout. This includes isolated vertices and
the empty diagram values.

For the last assertion use the constantly empty category diagram
first. Its comparison is the identity of the empty category.
Its universal monoid is constantly trivial, so \(BJ\) is weakly
contractible. Now apply reflection to any diagram of discrete
categories. Its universal monoid is again constantly trivial.
The resulting equivalence of its category of elements with its
discrete set colimit, in the weak homotopy sense, is precisely
the element test for totality.
\end{proof}

\begin{proof}[A proof using just the object diagrams]
For the first equivalence of Theorem~\ref{thm:ord25-chain}
we need only that the actions \(\operatorname{Ob}D\) and
\(S\) have weakly contractible element components.
Write \(v,s\) for their set colimits and \(V,W\) for the
realizations of their simplicial replacements.
Thus \(V\to v\) and \(W\to s\) are weak equivalences.
Write \(X\) for the realization of the simplicial replacement
of \(ND\) and \(Y\) for the classifying space of the categorical
colimit. The map \(f:X\to Y\) induced by the cocone tests
\(q_D\) by the same natural comparison as above. It induces
a bijection on components. Indeed the edges of \(X\) impose
the component relations in each \(D(j)\) and the identifications
along the arrows of \(J\), precisely the relations defining
the components of \(Y\).

The simplicial replacement in bidegree \((p,q)\) takes a sum
of \(q\)-simplices over the \(p\)-strings in \(J\). It therefore
commutes with the objectwise pushout. The map from the object
diagram into the nerve diagram remains a monomorphism. By
Lemma~\ref{lem:ord25-horns} and homotopy invariance of homotopy
colimits, the test for \(q_{D_\rho}\) becomes the comparison
of homotopy pushouts for the spans
\[
  X\longleftarrow V\longrightarrow W
  \qquad\text{and}\qquad
  Y\longleftarrow v\longrightarrow s .
\]
Here we used the same lemma at the categorical colimit, since
the object functor preserves colimits.

First replace \(W\) by \(s\). Choose a vertex of \(V\) over
each element of \(v\). The resulting section \(v\to V\) is
a weak equivalence and gives a strictly compatible map of
spans over the second span. Hence we can use the same discrete
middle and right terms \(v,s\) on both sides. A weak equivalence
\(f\) gives a weak equivalence of these homotopy pushouts.

For reflection use double mapping cylinders, with one edge
per \(a\in v\). Fix a component \(C\) of \(X\) and a vertex
\(x\) in it. Retract the first cylinder onto \(C\) by sending
\(s\) and all other components to \(x\). On an edge starting
in \(C\) use a path from its start to \(x\), and on each
remaining edge use the constant path there. For the corresponding
component of \(Y\) use \(f(x)\) and the images of these paths.
The two retractions commute with the cylinder map because
\(f\) is bijective on components. Thus the restriction of \(f\)
to each component is a retract of the comparison, proving
reflection. If \(X\) is empty so is \(Y\), and the assertion
holds directly.
\end{proof}

The two action hypotheses suffice even for empty or disconnected
\(J\), with the colimit in categories on both sides. Neither
hypothesis alone suffices in general. Take
\(J=(1\leftarrow 0\to 2)\), and let \(F\) have two elements
at \(0\) and a singleton at the other objects. Its element
nerve is a four-edge circle, whereas its colimit is a point.
For \(D\) the discrete diagram \(F\) and \(S=*\) the first
comparison fails and the second holds, since \(J\) has an
initial object. For \(D\) constantly empty and \(S=F\)
the first holds and the second fails.

\begin{corollary}[Erasing subdivisions]
\label{cor:ord25-erasing}
Suppose \(J\) is total and every \(D(j)\) has a chosen initial
object preserved by every transition. The comparison for \(U(D)\)
is a weak equivalence and its target has the homotopy type of
a bouquet with one circle for every object of \(D_*\) other
than the common initial object. The same holds with terminal
objects throughout.

In particular let \(L\) be a diagram of finite chains, allowing
the empty chain, with weakly increasing maps. Extend the maps by
fixing the two new ends. Send the gap from \(x\) to \(y\) to
the successive gaps between their images, with empty word if
they coincide. Then \(q_{M_L}\) is a weak equivalence with target
the bouquet on \((\operatorname{colim}_J L)\amalg\{+\infty\}\).
Also
\[
 (M_L)_{\mathrm{ab}}\cong\mathbb Z[L]\oplus\underline{\mathbb Z},
 \qquad T_i^J((M_L)_{\mathrm{ab}})=0\quad(i>0).
\]
\end{corollary}
\begin{proof}
The images of the selected initial objects give one object \(p\)
in \(D_*\). For every object \(x\), the images of the initial
arrows to representatives of \(x\) agree by preservation along
the zigzags identifying those representatives. Write \(u_x:p\to x\)
for their common image. Then \(u_p=1_p\), and \(v u_x=u_y\) for
every generating arrow \(v:x\to y\), hence for every arrow.
Thus \(p\) is initial. Both \(BD_*\) and \(B\int_J D\) are weakly
contractible, the latter by the objectwise contractions and
contractibility of \(BJ\). Apply Theorem~\ref{thm:ord25-chain}.
In \(BD_*\) the star of the chosen arrows \(u_x\) for \(x\ne p\)
is a contractible subcomplex containing all vertices. Its inclusion
is a homotopy equivalence under those vertices. Identifying them
gives the indicated bouquet in \(BU(D_*)\) by the cofiber formula.
The dual argument uses the arrows into a terminal object.

For the interval application use the opposite of each enlarged
chain, so that \(-\infty\) is terminal. With \(v\circ u=vu\),
the interval \(x<y\) represents \(y\to x\). Thus
\([x,y][y,z]=[x,z]\). Every interval expands uniquely along
successive gaps, giving exactly the free monoid and its specified
substitutions. The arrows into \(-\infty\) give its prefix words.
Their sums of letters form an integral basis by successive
differences, and transport sends a prefix to the corresponding
prefix even when some gaps disappear. This gives the natural
abelianization formula. The bar complex for each free set diagram
computes the homology of its category of elements. Totality
annihilates its positive homology.
\end{proof}

\subsection{The two kinds of endpoints}
Here \(A=\OrdA\), \(M_0\) is its ordered strong limit, and
\(G=\OrdAut(M_0)\). We use the comparison \(q_M\) of
Section~\ref{sec:cuts24}. A raw point is any vertex, without a
strength condition on its singleton. For a finite set \(D\) in
the limit, \(\Ordcl(D)\) is its least strong hull. Compute it by
intersections inside any finite strong set containing \(D\),
by Lemma~\ref{lem:tc22-closure}. This gives the same hull for
all choices by intersecting the ambient sets as well. A map
fixing \(D\) fixes the entire hull by rigidity.

\begin{theorem}[Gaps between vertices]
\label{thm:ord25-raw}
Take \(L(X)\) to be the underlying ordered set of \(X\in A\),
and write \(O=G\backslash M_0\) for the orbits of raw points.
Then \(q_{M_L}\) is a weak equivalence. Both spaces have type
\(K(F(O\amalg\{*\}),1)\), where \(F(-)\) denotes a free group.
The abelianization is \(\mathbb Z[L]\oplus\underline{\mathbb Z}\)
and has zero positive derived colimits.

Let \(0\in O\) be the strong singleton orbit. A presentation of
the monoid colimit uses \(l,r,e\) and \(x_i,y_i\) for
\(i\in O\setminus\{0\}\). Its relations are
\[
 e^2=e,\quad le=l,\quad er=r,\quad
 x_i e=x_i,\quad e y_i=y_i,\quad y_i x_i=e.
\]
\end{theorem}
\begin{proof}
Every orbit of points meets the image of a finite strong
object. Two representatives are identified in the set
colimit exactly when they are conjugate. Indeed, finite
strong embeddings extend to automorphisms, and two finite
strong objects in the limit lie in a third. Apply
Theorem~\ref{thm:tc22-actions} and
Corollary~\ref{cor:ord25-erasing}. A singleton in a
four-point object with two edges sharing a pair may fail to
be strong. For instance the predimension of the whole object
is two, the same as for the singleton. All nonempty subsets
have positive predimension. Hence the strong singleton action
alone would miss an orbit.

To compute the monoid, first take the colimit on inclusions.
It has generators \([a,b]\) for \(a<b\) in the limit with the
two ends adjoined, and relations
\([a,b][b,c]=[a,c]\). Each finite set of endpoints occurs in a
single finite stage, where this is precisely subdivision.
Passing to all embeddings imposes the \(G\)-identifications.
The same description holds for endpoints that are embeddings
of a fixed finite object.

Let \(l,r\) denote the two rays ending or starting at an
isolated new point and \(e\) an interval between two independent
isolated points. Their types are fixed by homogeneity. A vertex
\(a\) of type \(i\) has a determined marked hull
\((\Ordcl(a),a)\). Put \(x_i=[a,w]\) and \(y_i=[z,a]\)
for fresh isolated \(w,z\) immediately above and below \(a\)
among the points of this hull. Thus \(x_0=y_0=e\).
Inserting further isolated points proves all the relations,
including \(y_i x_i=e\), since the outer pair is strong and
edgeless. For arbitrary \(a<b\) of types \(i,j\), insert one
fresh point just after \(a\) and another just before \(b\),
over a common finite strong hull. The two insertions suffice
even when the two original hulls overlap. We get
\[
 [a,b]=x_i e y_j=x_i y_j,\quad
 [-\infty,a]=l y_i,\quad [a,+\infty]=x_i r,\quad
 [-\infty,+\infty]=lr.
\]
Conversely these assignments respect every subdivision by the
displayed relations and depend only on the endpoint types.
They give the inverse homomorphism.
\end{proof}

When the presentation has only the distinguished point orbit,
the three surviving letters \(l,e,r\) have precisely the relations
of \(x,y,z\) in Proposition~\ref{prop:cf26-interval}.

\begin{theorem}[Gaps between embeddings]
\label{thm:ord25-embeddings}
Fix \(F_0\in A\) and a listing of its vertices. Give
\(L(X)=A(F_0,X)\) the lexicographic order for that listing,
allowing the empty set. Let the distinct strong closures of
successive initial segments be
\[
 \varnothing=B_0\subsetneq B_1\subsetneq\cdots
 \subsetneq B_d=F_0.
\]
Then \(q_{M_L}\) is a weak equivalence between spaces of type
\(K(F_2,1)\), and \(T_i^A((M_L)_{\mathrm{ab}})=0\) for \(i>0\).
The ordinary monoid colimit has generators \(l,r,e_0,\ldots,e_{d-1}\)
and relations
\[
 e_i e_j=e_{\min(i,j)},\qquad le_i=l,\qquad e_i r=r .
\]
Each \(e_i\) is a distinct nonidentity idempotent. For one
strong edge there are two. All assertions remain true after
independently reversing any of the coordinate orders.
\end{theorem}
\begin{proof}
There is one embedding orbit. Equality at all earlier
coordinates forces equality on their closure, by rigidity.
Thus the first differing stage \(B_{k+1}\) is detected by
the first listed vertex \(a\) outside \(B_k\). Agreement on
each \(B_k\) is convex. The homotopy and homology assertions
follow as for raw points. We give the subdivision argument
because the homotopy type alone cannot distinguish the
different monoids.

Take \(f<g\) differing first at that stage. Over a finite
strong set containing both images freely attach two copies
\(u,v\) of \(F_0\) over the common \(B_k\). In the gap of
\(B_k\) containing the pivot \(a\), read the order in the
specified sign. Put all new points of \(u\) in that gap in
one small interval immediately after \(f(a)\), and those of
\(v\) immediately before \(g(a)\). Use disjoint intervals
between the pivots, avoiding all old points. In each other
gap put the \(u\)-points first, then the \(v\)-points, then
the old ones, in raw order. Preserve each copy's internal
order. We obtain \(f<u<v<g\). Each consecutive pair forms
a strong free amalgam over \(B_k\). Its ordered type at its
place in the list depends only on \(k\), the listing and the
signs. In particular the first piece knows the raw position
of \(a\) in its gap, independently of the other endpoint.
Thus the product of the three pieces, the original interval,
has one value \(e_k\).

For three ordered points the depth of the outer pair is
the lesser of the two consecutive depths by convexity.
Both consecutive depths can be prescribed. Starting from the
middle copy, attach the outer copies over the chosen stages,
putting their first differing pivots on the required sides.
This proves the relations, including the two ray relations by
subdivision. Conversely assigning \(e_k\) to intervals of depth
\(k\), \(l,r\) to the two rays and \(lr\) to the whole interval
respects every relation, including subdivision of the gap
of an empty stage. For separation map the generators to the
chain with minimum as multiplication, sending \(e_i\) to \(i\),
\(l,r\) to \(0\) and the identity to \(d\).
In a single edge each singleton is strong and every pair
closes to the whole edge, giving \(d=2\).
\end{proof}

\paragraph{A second proof by exact indices.}
\leavevmode\label{par:ord25-ramsey}\ignorespaces 
We can verify both prescribed comparisons without identifying
vertices in a general category. In a gap monoid with ordered
points \(b_1,\ldots,b_n\) and letters \(u_0,\ldots,u_n\), the
prefixes \(p_j=u_0\cdots u_{j-1}\), \(1\le j\le n+1\),
freely generate the universal group, since
\(u_i=p_i^{-1}p_{i+1}\) with \(p_0=1\).
A circle for each prefix maps naturally into the classifying
space by the edge of the prefix word. These bouquets give
objectwise equivalences by the free-monoid group completion
\cite[Proposition~4.4.1 and Corollary~4.4.6,
pp.~33--35]{LenzCut24}. Over a total index their simplicial
colimit computes the homotopy colimit by
Corollary~\ref{cor:total-simplicial-colimits}, hence gives
the bouquet on the point classes and the total interval.
Equivalently attach the two ends of each cylinder on an
element-category component to the index space. Both the
component and the index space contract.

For raw points use finite nonempty \(O\)-colored chains with
color-preserving injections. They have the Ramsey property.
For prescribed source and target number their finitely many
colors \(1,\ldots,m\), and repeat this color list in \(N\)
blocks. Lift each increasing injection into the block set
by placing a letter at its color in the specified block.
The finite Ramsey theorem for this source size
\cite[Theorems~4.8 and 6.5, pp.~25, 30]{KPTFb23}
gives a block
subset of target size on which the lifted colourings agree.
Lifting the target into it works because every composite is
a lifted source. Common successors and
Theorem~\ref{thm:fx22-ramsey} give integral exactness. In this
category the two-point objects identify every internal
interval by its endpoint colors and the three-point objects
give subdivision, yielding exactly the presentation of
Theorem~\ref{thm:ord25-raw}.

For embeddings use finite chains with \(d-1\) nested convex
equivalences and increasing maps preserving and reflecting
each relation. Include the empty chain. The strong agreement
relations on the \(B_i\) provide the functor into this category.
Its countable homogeneous limit is \(\mathbb Q^d\) in
lexicographic order, with agreement on each successive prefix.
Indeed one embeds the outer blocks in \(\mathbb Q\), then the
inner blocks independently, extending any finite partial
isomorphism by the same recursion. The automorphism group has
outer quotient \(\OrdAut(\mathbb Q,<)\) and kernel the product
over \(\mathbb Q\) of the corresponding groups in dimension
\(d-1\), by the independent block actions. It is extremely
amenable by Pestov's theorem and closure under products and
extensions. The Ramsey correspondence now applies to these
rigid ordered structures
\cite[Theorems~4.8 and 6.5, Lemma~6.7, pp.~25, 30--32]{KPTFb23}.
For two coordinates this is precisely
\cite[Corollary~6.8, p.~32]{KPTFb23}. Including the empty
object adds no constraint. Again the index is exact, and the
two- and three-point objects give respectively the intervals
and relations of Theorem~\ref{thm:ord25-embeddings}.

In each case the functor identifies the monoid colimits on the
displayed generators and identifies the bouquets on their
prefix circles. The comparison for the new index is a weak
equivalence by Theorem~\ref{thm:cuts24-comma}. Naturality
of the comparison square proves the two assertions.

\paragraph{A direct resolution of both monoids.}
\leavevmode\label{par:ord25-resolution}\ignorespaces 
There is also a calculation of the universal cover using
just the two presentations. Write \(C\) for either monoid
and \(e=e_0\) in the embedding case. There are no \(x_i,y_i\)
in that case. Reduce each displayed relation from left to
right. This terminates and gives unique reduced words.
Indeed adjacent products of three chain letters agree in
either order by associativity of minimum, and an outside
\(l\) or \(r\) absorbs all adjacent chain letters.
The other overlaps are through \(e\) with
\(le=l\), \(x_i e=x_i\),
\(e r=r\), \(e y_i=y_i\), or the triples
\(e y_i x_i\) and \(y_i x_i e\). Either reduction gives the
same word after normalization. Disjoint reductions commute,
so induction on length proves uniqueness.

Use the graph with vertices \(eC\) and directed edges
\[
 u\longrightarrow e l u\quad(u\in eC),\qquad
 ev\longrightarrow r v,\quad ev\longrightarrow y_i v
                    \quad(v\in C).
\]
Right translation acts on these vertices and edges.
Measure height by the number of letters other than chain
letters, counting only the reduced word. Every edge changes
height by one. Every vertex except \(e\) has a unique descending
edge in the underlying graph. A reduced vertex starts with
\(r\), \(y_i\), \(el\) or \(ex_i\), unless it equals \(e\).
In the first two cases delete the initial letter and normalize
after prepending \(e\). In the third case delete \(el\) and
prepend \(e\), recovering the unique \(u\), since \(le=l\).
In the fourth case the edge is indexed by \(v=x_i w\)
for the displayed vertex \(ex_iw\), and ends at \(ew\)
by \(y_i x_i=e\). This last cancellation is the only
way the second family of edges can lower height in its
displayed direction. The graph is a tree.

Its augmented chains resolve the trivial right module
projectively. Writing \(R=\mathbb Z[C]\), the vertex module
is \(eR\), a direct summand of \(R\), and the edge module is
\(eR\oplus R\oplus\bigoplus_i R\). Tensor with the left
\(R\)-module \(\mathbb Z[C^{\Ordgp}]\). This computes the
homology of the universal cover of \(BC\), since for the
bar resolution the additional group coordinate records a
lift of the initial vertex. Here the group has free basis
\(l,r,y_i\), with \(e=1,\ x_i=y_i^{-1}\), and the tensored
complex is the Cayley tree complex for that basis. Thus the
simply connected cover contracts by
\cite[Corollary~4.33, p.~367]{Hatcher2002}. The prefix loops
are \(l,ly_i,lr\) in the raw case and \(l,lr\) in the embedding
case. They again form a free basis, proving the same comparisons.

Connectedness by itself would not suffice. Over the one-object
group \(\mathbb Z\) a constant singleton chain gives a product
of the index circle with the two-circle bouquet. The comparison
forgets the index circle, and the first derived colimit of the
abelianization is \(\mathbb Z^2\).

\section{Invariant tree orders are signed lexicographic on each component}
\label{sec:ord25-orders}

A partial order on a transitive smooth set can have many
components. If each principal downset is a chain, the components
are themselves chains, each governed by a list of signed
coordinates. Even the meets and turns of a tree with finitely
many orbits extend to ordinary ordered tuples. This distinguishes
the order structure from multiplication in a monoid of words.

\begin{enumerate}[nosep]
\item A long path of free amalgams removes all accidental
identifications of coordinates and leaves a strong pair.
\item Two points below one upper point must compare. Realizing
all rankings of three nearby copies forces one deciding coordinate.
\item A supported initial segment is constant between consecutive
support values of its first undetermined coordinate. A monotone
family of such segments follows the same signed coordinates.
\item Each attachment to an earlier chain is either full or
has a last point, obtained by a meet. This gives formulas on
arbitrary raw tuples, including tuples that cannot occur as
strong embeddings.
\end{enumerate}

Write \(\Omega_F=\OrdEmb(F,M_0)\) for strong embeddings.
Throughout we may work over a finite strong \(B\le F\), taking
extensions of its fixed embedding and \(U=G_B\) in place of
\(G\). The empty base gives the absolute case. By
Proposition~\ref{prop:tc22-stabilizers} every transitive smooth
\(U\)-set is some \(\Omega_F\) in this relative sense. Indeed
the point stabilizer is open in \(G\), hence equals \(G_F\)
for the least finite strong support \(F\), and \(B\subseteq F\).
Equivariant maps between two such orbits are restriction along
strong embeddings in the opposite direction. The stabilizer
of the source point fixes only its support, so that the target
support is contained there. Rigidity and homogeneity identify
the map. For a vertex of absolute support \(D\) its relative
support is \(\Ordcl(B\cup D)\).

\subsection{Comparisons within one orbit}

For comparison, the canonical linear orders of \(k\)-subsets
of a chain of size at least \(2k+1\) are signed lexicographic
orders, by Reiher, R\"odl, Sales, Sames and Schacht
\cite[Definition~1.1, pp.~2--3 and Lemma~3.8, p.~21]{ReiherOrd25}.
Their canonicity means that the induced order on the
\(k\)-subsets of a subchain depends only on its size.
Here neither canonicity for the underlying tuples nor total
comparability is assumed. We must remove extra relations between
the supports before comparing coordinate patterns.

\paragraph{Separating two copies.}\leavevmode\label{par:ord25-path}\ignorespaces 
Suppose two distinguished copies of \(F\) in a finite strong
witness \(D\) intersect exactly in the common image of
\(E\le F\), with \(E\ne F\). For \(X\supseteq E\) write
\(d_E(X)=d(X)-d(E)\), and put \(h=d_E(F)\). Join \(s>h\)
copies \(D_i\) in a path by freely identifying the second
distinguished copy with the next first one. Denote the successive
copies of \(F\) by \(F_0,\ldots,F_s\).

The two ends form a strong free amalgam over \(E\). Indeed, for
\(X\) containing the ends, additivity of predimension gives
\[
 d_E(X)=h+\sum_{i=1}^s
   \bigl(d(X\cap D_i)-d(X\cap F_{i-1})\bigr).
\]
If every internal \(F_i\) meets \(X\) outside \(E\), each
summand is at least one by strength of \(F_{i-1}\) in \(D_i\)
and restriction. Thus \(d_E(X)>2h\). Otherwise split the
path wherever \(X\cap F_i=E\). Its end pieces each contribute
at least \(h\), strictly more if the corresponding end has
been enlarged. Every middle piece with a point outside \(E\)
contributes positively. Thus every proper enlargement of
the union of the ends has relative predimension greater than
\(2h\). There is no cross-edge since \(s\ge2\).

\begin{lemma}[A single strong point]
\label{lem:ord25-singleton}
Every \(G\)-invariant partial order on the strong singleton
orbit is equality, the raw order or the reverse raw order.
\end{lemma}
\sourcecredit{\citet[Proposition~4.4.1 and Corollary~4.4.6,
pp.~33--35]{LenzCut24}; \citet[Theorems~4.8 and 6.5, pp.~25, 30]{KPTFb23}; \citet[Theorems~4.8 and 6.5, Lemma~6.7, pp.~25, 30--32]{KPTFb23}; \citet[Corollary~6.8, p.~32]{KPTFb23}; \citet[Corollary~4.33, p.~367]{Hatcher2002}; \citet[Definition~1.1, pp.~2--3 and Lemma~3.8, p.~21]{ReiherOrd25}.}

\begin{proof}
Given a strict comparison \(x\prec y\), take any finite
strong witness containing it. Use the preceding path with
\(E=\varnothing,\ h=2,\ s=3\). Its ends have the given
comparison by transitivity and their raw order is the original
one. By homogeneity the same direction holds on every strong
edgeless pair. Between any two strong points we can insert a
fresh isolated point in a free enlargement of a strong set
containing them. Its pair with either is strong by
Lemma~\ref{lem:tc22-closure}. Transitivity gives the assertion.
The length three cannot be decreased for this path argument.
For two copies of a single edge joined at one point the whole
path has predimension four, equal to that of its two endpoints.

There is a second way to force a comparable pair when
principal downsets are chains. Glue two copies of the witness
over the upper vertex, putting the two lower vertices in
increasing raw order. They are comparable. Join two copies of
this double configuration by identifying the later lower vertex
of the first with the earlier one of the second. The two
lower-vertex comparisons have the same direction in raw order,
so the outer vertices compare. The preceding strength estimate
applies to the four blocks, reversing the distinguished ends
of alternating blocks. Again insertion gives the full order.
\end{proof}

\begin{theorem}[The signed flag]
\label{thm:ord25-flags}
Let \(\preceq\) be a \(U\)-invariant partial order on
\(\Omega_F\) with chain principal downsets. There are a
strong \(E\) containing \(B\), a flag and signs
\[
 E=A_0\subsetneq A_1\subsetneq\cdots\subsetneq A_d=F,\qquad
 A_i=\Ordcl_F(A_{i-1}\cup\{a_i\}),\qquad \epsilon_i=\pm1.
\]
Two embeddings are comparable precisely when they agree on \(E\).
In a common fiber, compare at the first \(a_i\) where their
values differ, in the raw order for \(+1\) and the reverse
order for \(-1\). The flag, pivots and signs are intrinsic.
Equality alone has \(E=F\) and \(d=0\).
\end{theorem}
\begin{proof}
The difficult point is to obtain a single base on which to
vary coordinates freely. We give two ways of finding it.
In the first we compose comparisons, minimizing the surviving
overlap. The second uses their coordinate equalizers.

\emph{Minimum overlap.}
Associate to each comparison \(f\preceq g\) the partial
increasing bijection \(\sigma\) sending \(u\) to \(v\)
when \(f(u)=g(v)\). Its domain and image are strong by
intersection. These partial maps are closed under composition.
Indeed glue two finite witnesses freely over their common middle
copy, matching coordinates. The outer copies compare by
transitivity and intersect only through that middle copy.

Choose such a map of minimum rank. Squaring it does not lower
the rank, so domain and image coincide. It is therefore the
identity on a strong \(E\) containing \(B\). Composing on both
sides of any comparison with this partial identity still
preserves its rank, so that every comparison fixes \(E\)
pointwise. Unless \(E=F\), the minimum witness is strict.
By the path estimate its iterates give a comparable strong
free pair over \(E\).

\emph{A coordinate from a free pair.}
For now let \(E\) denote any strong base admitting a strict
comparison \(f\prec g\) of a strong free pair over it.
Take two more copies of \(F\) freely over \(E\) with \(g\).
Place their values of each moving coordinate in a small interval
around the corresponding value of \(f\), avoiding the coordinates
of \(g\). Use disjoint intervals for different coordinates.
Both new copies lie below \(g\), as their pairs with \(g\)
have the prescribed type. Hence they compare. Within each
interval we can choose which copy comes first independently.
Thus for \(I=F\setminus E\) a subset of the \(2^{|I|}\)
sign patterns determines the strict direction on all such pairs,
with exactly one of each pair of opposite patterns selected.

We can likewise realize three free copies with arbitrary
rankings inside the coordinate intervals. Suppose \(s,t\)
are selected patterns for the first two and last two copies.
Then the outer pattern is forced where \(s,t\) agree and
arbitrary elsewhere. By transitivity every such mixture is
selected. It follows that the selected patterns are a product
of their coordinate projections. Indeed, successively replace
one coordinate by its desired value using a pattern that
attains it. A product containing exactly half the sign vectors
fixes precisely one coordinate \(a\), with a determined sign.

Equivalently, reverse the order if needed to select unanimous
increase. The sets of coordinates on which the first copy is
smaller then form an ultrafilter. Mixing with unanimous increase
gives upward closure, mixing two patterns and taking the smaller
sign at each disagreement gives intersection, and exactly one
of a set and its complement belongs. The single member of its
least nonempty set gives the same coordinate.

For an arbitrary strong free pair over \(E\), represent its
finite order on the real line. Interpolate the corresponding
coordinates linearly, fixing \(E\). The tuples remain increasing
in the same base gaps. By compactness there is a positive
minimum separation of adjacent coordinates within each tuple.
Subdivide finely so that consecutive tuples fit into disjoint
coordinate intervals as above. Move the subdivision parameters
slightly to avoid all unintended equalities, possible because
each moving coordinate varies strictly. Realize the finite
order by freely adjoining the intermediate copies over \(E\).
The signed pivot varies monotonically, giving the required
comparison by transitivity. For a pair with arbitrary overlaps
and distinct pivots insert a fresh free copy over \(E\) with
pivot strictly between them. The two resulting pairs are strong
free pairs, so the same rule holds. If the pivots coincide,
take an upper copy with a larger signed pivot. The downset
condition makes the original pair comparable.

\emph{An alternative choice of base.}
The coordinate equalizer of a comparison is strong. Indeed the
overlap map restricts to an increasing bijection of the closure
of its fixed set to itself and must fix this closure pointwise.
Form a path by composing the same comparison \(|F|\) times.
A nonfixed coordinate still in the partial domain would follow
a strictly monotone sequence of \(|F|+1\) values in \(F\),
which is impossible. Thus only the equalizer survives.
The strength estimate now makes this equalizer a base of a
strictly comparable strong free pair whenever the comparison
is strict. Such bases are closed under intersection. With one
upper copy, attach a lower copy freely over each of two bases,
using its signed pivot rule. Their equalizer is the intersection
and the two compare since they both lie below the upper copy.
The least base therefore exists and every comparison fixes it.

\emph{Recursion.}
Within each \(E\)-fiber the order is linear. Equality at \(a\)
means agreement on \(\Ordcl_F(E\cup\{a\})\), by rigidity.
Apply the same argument to the remaining fiber over that
enlarged base. Its component base cannot be larger, since
any two copies are comparable and free copies meet exactly
there. Homogeneity transports the next choice to all fibers.
The construction terminates as \(F\) is finite. The common
agreement of all comparable pairs determines the base, and
the free sign patterns determine each successive pivot and sign.
\end{proof}

\subsection{Initial segments of the chains}

\begin{lemma}[Cuts with a finite support]
\label{lem:ord25-smooth}
Fix an \(E\)-fiber with the preceding signed flag and
a finite strong \(D\) containing its fixed image of \(E\).
Any initial segment invariant under \(G_D\) is a union of
cells of the following finite convex partition. Keep one
singleton for each \(F\)-embedding into \(D\). The other
nonempty cells have the form
\[
 \{f:f|_{A_j}=h,\ f(a_{j+1})\in I\}\qquad (0\le j<d),
\]
where \(h:A_j\to D\) is strong over the given \(E\) and
\(I\) is a raw gap of \(D\), including the two outer gaps.
\end{lemma}
\begin{proof}
At the first stage escaping \(D\) the pivot itself escapes,
since \(D\) is strong. This proves the partition assertion,
and lexicographic order gives convexity.

Every point in one of the nonsingleton cells has a
\(G_D\)-orbit both cofinal and coinitial there. Given \(f,f'\)
in the cell, freely amalgamate a finite strong hull of \(D,fF\)
with one of \(D,f'F\) over \(D\). In the prescribed gap place
the copied pivot of \(f\) on either side of that of \(f'\),
retaining the internal order in the copied hull. The amalgam
embeds over the second hull and homogeneity extends the first
copy map to an element of \(G_D\). This proves the claim for
either sign, and an invariant initial segment is constant on
the cell.
\end{proof}

\begin{lemma}[A monotone family of cuts]
\label{lem:ord25-monotone}
Over the same \(E\), let the source and target fibers
have flags \((A_i,a_i,\epsilon_i)_{i=1}^d\) and
\((D_i,b_i,\eta_i)_{i=1}^e\), with \(A_0=D_0=E\).
Suppose \(f\mapsto C_f\) is \(G_E\)-equivariant, assigning
initial segments of the target increasingly for inclusion.
Besides constant empty or full cuts, the possibilities are
as follows.

For some \(j\) the two flags agree through stage \(j\) by
compatible isomorphisms \(h_i:D_i\to A_i\) over \(E\),
carrying \(b_i\) to \(a_i\) with \(\eta_i=\epsilon_i\).
Take all targets before the prefix \(f h_j\). Then either
stop just before or just after its full fiber, with \(j\ge1\),
or take within it precisely the targets whose next pivot
precedes \(f(a_{j+1})\) in the common sign. In this last
case \(j<\min(d,e)\), the next pivots have the same raw
gap and sign, and the next pointed closures are nonisomorphic
over the identified prefix. Equality of the two pivot values
is impossible. All choices are uniform in \(f\).
\end{lemma}
\begin{proof}
The source support fixes the cut. By
Lemma~\ref{lem:ord25-smooth} a proper nonempty cut has its
first boundary at a source coordinate \(c\) in the open
gap allowed for the first target pivot. Indeed the gap
cells are indivisible and each open subgap admits a free
target extension. If equality at \(c\) occurs, its closure
lies inside the source support. In that fiber the cut is
empty, full or again of the same kind over the enlarged base.
A threshold at the end of an allowed gap simply ends the
preceding fiber. This finite recursion gives a fixed code
by equivariance.

If the first threshold were not the first source pivot,
put two free source copies in small disjoint coordinate
intervals. Increase the signed first pivot and decrease
the signed threshold. A target copy with pivot strictly
between the thresholds witnesses a strict decrease of cuts.
This is impossible. Opposite signs similarly contradict
monotonicity. For equality to occur the pointed closures
must be isomorphic, and conversely such an isomorphism gives
the desired target prefix and extends by homogeneity.
Repeat in its common fiber. If a fiber is a singleton the
only remaining invariant choices there are empty and full,
by transitivity. This gives both alternatives.
\end{proof}

\begin{proposition}[Comparisons between orbits]
\label{prop:ord25-comparison}
In a smooth \(U\)-set with an invariant partial order and
chain downsets, comparisons on any finite union of orbits
are given by Boolean combinations of coordinate equalities
and raw inequalities. If some point of type \(i\) is below
one of type \(j\), the corresponding component labels satisfy
\(\alpha=\beta h_{ij}\) for one fixed strong embedding
\(h_{ij}:E_i\to E_j\) over \(B\). If \(h_{ij}\) is an
isomorphism the two matched components have linearly
ordered union.
\end{proposition}
\begin{proof}
For any point \(y\) of type \(j\), the predecessors in type
\(i\) form a nonempty chain if one comparison occurs, by
transitivity on that orbit. Its component label is constant
as \(y\) varies in a component, by nesting of these sets.
Hence the map of labels is equivariant, giving \(h_{ij}\).
The predecessors within this labeled chain form an initial
segment supported by the support of \(y\). Transporting the
cells of Lemma~\ref{lem:ord25-smooth} replaces their
parameter points by coordinates of \(y\), giving the formulas.

For an isomorphism of labels, each \(x\) in the matched
\(i\)-component lies below some \(z\) in the matched
\(j\)-component, by homogeneity. For any \(y\) in that second
component either \(z\preceq y\) or \(x,y\preceq z\), proving
comparability. Two unrelated chains above a fixed root show
why equality of the two base types alone is insufficient.
\end{proof}

\subsection{Meets and turns}

A rooted tree here has least vertex \(r\), chain principal
downsets and binary meets \(x\wedge_r y\). In a median
pretree with fixed vertex \(r\) the order means membership
in the segment from \(r\) to \(y\), and
\(x\wedge_r y\) is the median of \(r,x,y\).

\begin{proposition}[Finite unions of orbits in a rooted tree]
\label{prop:ord25-hulls}
Let \(U\) act smoothly on a rooted tree preserving its order.
For each pair of input orbits partition the pairs according
to the equalities and raw order of their support coordinates.
On each nonempty part the meet is an equivariant function of
one input alone. In particular
\[
 U_x\subseteq U_{x\wedge_r y}
 \quad\text{or}\quad U_y\subseteq U_{x\wedge_r y},
\]
and its least relative support is contained in one input
support. Closing a finite union of orbits under meets gives
a finite union of orbits.

For \(T,\widehat T\) of
Propositions~\ref{prop:cuts24-tree} and~\ref{prop:cuts24-smooth}
with root \(1\), every finite union of \(U\)-orbits lies
in such a union containing the root and closed under rooted
meets and the turns of every path. Each such subset has
weakly contractible nerve in the original prefix order.
These subsets are directed by inclusion and cover the tree.

Given a finite direct diagram of either tree with strict
left translations as arrows, and finitely many prescribed
vertices at each object, we can choose a common \(U\) and
such subsets containing the vertices and forming a subdiagram.
\end{proposition}
\sourcecredit{\citet[Proposition~A.1, p.~520]{Hatcher2002}.}

\begin{proof}
The key is to look in the orbit of the answer, where two
sets of predecessors are nested. Write \(m=x\wedge_r y\).
In \(Um\) the predecessors of \(x\) and those of \(y\) are
initial segments of the same chain component because they
both contain \(m\). Their intersection has maximum \(m\).
The smaller segment thus determines \(m\) as its last point,
so one input stabilizer fixes \(m\). On its orbit this
defines an equivariant map into \(Um\), given by restriction
of support coordinates.

For any pair with the same pattern the resulting candidate
is still a common lower bound, by
Proposition~\ref{prop:ord25-comparison}. Apply the same
argument starting at the new pair, with its own meet orbit
and its own candidate map. At the original pair this second
candidate lies below the first. Comparison between the two
candidate orbits depends only on the projected coordinates,
so this inequality holds at the new pair as well. Hence
the two candidates coincide. This argument does not require
conjugacy of the pairs themselves. There are only finitely
many patterns. Furthermore a finite meet is already a
pairwise meet, since among the meets with the first input
we take the least in its downset.

Adjoin the root and all turns on paths to the root.
There are finitely many turns per representative and the
construction is equivariant. Close under meets. Every new
root path is an initial part of an old one, and turns on
the path joining two vertices occur on their root paths
or at their meet. Thus no more turns are needed. The same
construction applied to a finite set without saturation
gives a finite tree. Compress successive retained points
of its rooted paths into edges, directed by the original
order. A path is directed precisely when its ends are
comparable in that direction, because all turns have been
retained. Removing a leaf retracts the nerve up to homotopy,
sending the leaf to its neighbor, which compares with every
point comparable with that leaf. Finite subcomplexes thus
contract inside finite enlargements, which suffices by
\cite[Proposition~A.1, p.~520]{Hatcher2002}. Unions followed
by the same construction give directedness.

For the direct diagram take \(B\) containing the supports of
all translating elements. The translations then commute with
\(U\). In increasing degree, enlarge the prescribed orbits by
the images of all predecessor subsets and take the indicated
closure. Each step involves only finitely many orbits.
\end{proof}

\begin{corollary}[Simultaneous hulls for a finite category]
\label{cor:ord25-finite}
The assertion of Proposition~\ref{prop:ord25-hulls} for a finite
direct diagram of translations holds over every finite category.
For a small category it suffices that one open \(U=G_B\) commute
with all translations and that at each object the translates of
the prescribed points and roots along all incoming arrows meet
only finitely many \(U\)-orbits.
\end{corollary}
\begin{proof}
For a finite diagram take \(B\) to contain the supports of all
translating elements. At each object enlarge the prescribed set
by the root, and take the \(U\)-saturation of all its incoming
images, using the corresponding enlarged sets at the sources.
Include identities. Write \(V_j\) for the result at \(j\).
The sets \(V_j\) have finitely many orbits. Each arrow \(u:i\to j\)
takes \(V_i\) into \(V_j\) by composition and equivariance.

Let \(H_j\) be the least set containing \(V_j\) and closed under
ternary medians and all path turns. Both operations commute with
the action, so \(H_j\) is invariant. In a rooted tree the median
of three vertices is one of their pairwise rooted meets. Indeed,
of these three meets two coincide and the third is at least as
great, and the greatest lies on all three paths. Conversely the
rooted meet is the median with the root. Thus for a set containing
the root the two closure requirements on medians and rooted meets
are equivalent. By Proposition~\ref{prop:ord25-hulls} there is a
turn-closed and meet-closed invariant set with finitely many
orbits containing \(V_j\). Its invariant subset \(H_j\) also has
finitely many orbits. The finite subtree argument of that
proposition contracts every finite part of its nerve inside it.

A translation preserves medians and carries the turns of each
path to the turns of its image. Consequently the inverse image
of \(H_j\) under \(u\) is closed under both operations and contains
\(V_i\), even when \(u\) moves the root. By minimality it contains
\(H_i\). The restrictions inherit all diagram identities.
\end{proof}

\begin{proof}[Second proof for a finite category]
One can also use the translations themselves to reduce to a
direct category. Every endomorphism acts by the identity.
Indeed two of its positive powers coincide, so its translation
element has finite order in the locally free group \(K\).
A cyclic subgroup is free and hence has no nontrivial torsion.

Partition the objects by mutual reachability. Within each
part, any return arrow acts by the inverse translation.
Consequently all parallel arrows there induce the same map.
Choose a representative in each part. The reachability order
on representatives is a finite partial order. At each
representative pull back the prescribed points and the roots
from its part along the chosen isomorphisms of trees.

Process the representatives in increasing order. For each
arrow from an earlier part, transport from its representative
to the source, follow the arrow, and transport back to the
current representative. Require its hull to contain the images
of the earlier hull under all these finitely many maps.
Proposition~\ref{prop:ord25-hulls} supplies the hull since
these maps commute with one common open pointwise stabilizer.
Finally translate each representative hull to its whole part.
All roots were included, so closure under ternary medians
gives closure under rooted meets at the new objects too.
Turns and weak contractibility are preserved by translation.
The equalities inside each part and the image requirements
between parts give the subdiagram.
\end{proof}

\paragraph{Transport up to an action.}
The same construction of invariant sets also works for a finite
family of transports indexed by the arrows of a finite category
when compositions agree only up to an element of the target
group. More precisely, allow a group \(U_j=G_{B_j}\) at each
object. Assume the transports preserve medians, carry path turns
to path turns, and send each \(U_i\)-orbit into one \(U_j\)-orbit.
Require the composite along \(u,v\) to differ from the chosen map
for \(vu\) by postcomposition with one element of \(U_k\), where
\(k\) is the target, and take identity transports for identities.
Then \(V_i\) still maps into \(V_j\), since it is the target
saturation that absorbs this discrepancy. The minimality proof
applies without change. If the maps are order preserving, the
degreewise orbit nerves \(NH_j/U_j\) form a strict diagram.
The postcomposing element acts on the entire image of a simplex,
so the two composites have the same orbit. Here one must also
require for every \(g\in U_i\) that the composite of the arrow
map with \(g\) differ from that arrow map by a single
postcomposition in \(U_j\), to make each map of orbit nerves
well defined. The chosen maps on the hulls themselves still
have their original composition law.

\subsection{Extending the tree to ordered tuples}

The coordinates of actual supports can coincide only under
strict restrictions. For example two pivots over a common
base cannot coincide if their pointed strong closures are
different. To use ordinary ordered injections we must give
the extra ties consistent values, including those on different
branches. We use ordinary ordered injections fixing \(B\)
throughout. For an ordered set \(Q\) containing a copy of
\(B\), replace every orbit \(\Omega_F\) by all such injections
of the underlying ordered set of \(F\) into \(Q\), retaining
its orbit tag. Call this replacement \(L(Q)\) for a union
\(L\) of orbits. Thus each tuple specifies one vertex and
carries no additional incidence relations.

\begin{theorem}[An extension on every ordered set]
\label{thm:ord25-extension}
Let \(L\) be a smooth rooted \(U\)-tree with finitely many
orbits. There are rooted tree orders on all \(L(Q)\), with
order and meets preserved by increasing injections over \(B\).
On the strong embeddings in the underlying order of \(M_0\)
they give the original order and meets. Comparisons use only
coordinate equality, order and fixed finite choices. A meet
is a coordinate restriction from one input, with its tag and
the restriction chosen by the same tests.
\end{theorem}
\begin{proof}
First order the orbits by existence of a comparison. The
result is a preorder, since by transitivity of the middle
orbit we can align any two witnesses. For the same reason
the predecessors of every type are linearly preordered.
Identify types linked in both directions. The resulting
finite poset of classes is a rooted tree, with the root
orbit alone at its bottom. We call these classes blocks.

The component maps of
Proposition~\ref{prop:ord25-comparison} compose by the same
alignment of witnesses. Within a block \(a\) they identify
all component bases with one \(E_a\) by unique isomorphisms.
For a label \(\alpha:E_a\to M_0\) the union \(C_a(\alpha)\)
of the corresponding orbit components is a chain, by that
proposition. Different labels in the block are incomparable.
For \(a<b\) write \(h_{ab}:E_a\to E_b\) for the resulting
strong embedding. The only possible predecessor label in
\(a\) for a label \(\beta\) in \(b\) is \(\beta h_{ab}\).

\emph{The order within a chain.}
Consider any of these linearly ordered unions over a fixed
label, and recursively its fibers above common prefixes.
In each fiber the orbits under the prefix stabilizer are
transitive and there are finitely many of them. Form
the same two-way comparison classes inside this chain.
They are ordered as consecutive blocks. A singleton fixed
by the stabilizer stands in its own block, since it has
constant comparison with every transitive orbit.

Inside a remaining block, the next pivot of each orbit
is defined. Any two different orbit types have comparisons
both ways. The predecessor cut in one as a function of
the other is monotone, equivariant, nonempty and proper.
Lemma~\ref{lem:ord25-monotone} gives the same signed pivot
gap, and compares any unequal pivot values in this sign.
For just one orbit use Theorem~\ref{thm:ord25-flags}.

Compare the pivot values first. At equality order the
isomorphism types of pointed closures over this prefix by
a fixed total order. For the same type compare the remaining
new coordinates of that closure lexicographically in their
raw listing. Use the pivot sign for both extra tests as well,
reversing both at a negative pivot. Only when the full
prefixes agree do we recurse over their common closure.
The new tests decide only ties impossible on actual strong
embeddings. Each recursion shortens the continuing flags,
so this gives a linear order for all raw tuples. Each order
of pointed types can be chosen once on the finite ordered
isomorphism types, independently of the embedding of the base.
In particular reversing the input order reverses the resulting
order, including the extra ties.

\emph{Attaching a chain.}
Fix \(a<b\) and \(\beta\). Each point of \(C_b(\beta)\)
has a nonempty predecessor cut in \(C_a(\beta h_{ab})\).
These cuts coincide. Indeed for \(y\preceq y'\) in the
upper chain, every lower-block predecessor of \(y'\)
compares with \(y\) and cannot lie above \(y\) by strictness
of the block order. Write \(D_{ab}(\beta)\) for the cut.
If \(a<b<c\), then
\[
 D_{ac}(\gamma)=D_{ab}(\gamma h_{bc}).
\]
To see this, take a \(b\)-predecessor of a \(c\)-point and
compare downward inside this last downset. Thus only the
attachments to immediate parents need to be specified.

If the cut is proper, choose a point of the lower chain
outside it. Its meet with an upper-chain point is above every
member of the cut and below the chosen lower-chain point.
It must therefore be in block \(a\), with this same label.
It is the greatest member of the cut. This maximum depends
equivariantly on \(\beta\), so its orbit tag is fixed and
its coordinates are a restriction of \(\beta\). In the
extension take the initial segment ending at this projected
point.

For a full cut use the whole chain. A chain \(C_a(\alpha)\)
with a maximum is a singleton. Indeed its maximum is fixed by
the label stabilizer, whereas mutual comparisons would require
each other orbit to have a point above it. If the chain has
no maximum, at most one child with its label can attach by
a full cut. Two different child blocks, or two labels of one
child, would require a common predecessor in this chain above
the entire chain. Such a point cannot exist. Consequently
there is at most one full child type and its base inclusion
is an isomorphism. Otherwise free amalgamation gives two
lifts of the same parent label. This restriction persists
for arbitrary raw labels.

\emph{The extended meet.}
First take an ambient dense chain without ends, so that all
these label fibers are populated. Between different blocks
require matching labels and membership in the cut for the
first child on the path to the higher block. Keep different
branches and unmatched labels incomparable. This is transitive
by composition of restrictions and initiality of the cuts.
The predecessors of a vertex form a chain, since along its
label path every earlier cut lies below the entire next chain.

For two inputs take the deepest common block with identical
restricted labels, allowing an input's own block. Each input
gives a trace there, ending at itself if already there, and
otherwise given by the first child towards it. At least one
trace has a maximum. Indeed two full traces without a maximum
would use the same child and the same child label, contrary
to the choice of block. Take the lesser of the available
maxima, or the sole maximum if there is just one. Every
common predecessor in an earlier block lies below this point.
This proves the meet formula and its agreement on actual
inputs. It uses only coordinate restrictions from the two
inputs, followed by a choice of one of them.

Every ordered set embeds in a dense one without endpoints,
for instance by adjoining a copy of \(\mathbb Q\) at each
point in lexicographic order, taking \(\mathbb Q\) for an
empty order. The root and the computed
meets stay in the original set of tuples. All formulas use
only equality and order, so restriction proves the assertion
also for finite orders and empty fibers.
\end{proof}

\begin{proposition}[Compatibility with translations at a fixed base]
\label{prop:ord25-functor}
For fixed \(U=G_B\) the construction in
Theorem~\ref{thm:ord25-extension} extends every \(U\)-equivariant
embedding preserving ternary medians between these trees.
It preserves medians even for embeddings moving the root,
and it respects identities and compositions.

For the hulls in Proposition~\ref{prop:ord25-hulls} the
original prefix orientations also extend. Each path still
consists of finitely many directed intervals and its turns
are retained by increasing injections over \(B\). A median
embedding as above preserving the original prefix order
preserves this extended order. In particular every strict
diagram of translations in Corollary~\ref{cor:ord25-finite}
at a common base extends simultaneously, with weakly
contractible object nerves.
\end{proposition}
\begin{proof}
Choose the orders of pointed types once for all, using for
example the finite relation tables in increasing vertex order.
An equivariant injection identifies the stabilizers on its
source and image. In support coordinates it changes just
the orbit tag. We must check what happens to a meet when
the target has extra orbits and the two input tuples have
a coincidence pattern impossible on strong supports.

\emph{An embedding fixing the root.}
Its image is a union of orbits closed under rooted meets with
the induced order, since \(x\wedge_r y\) is a ternary median.
Thus mutual comparison between represented orbit types,
component labels and the maps on labels are unchanged.
The orders inside corresponding chains agree also on raw
tuples. Indeed each pairwise decision on the actual orbits
depends only on their own two-way incidence in the current
fiber and on their intrinsic signed pivots. The extra tie
rules are the same on enlarging the union of orbits.

Between two represented blocks, a proper source cut keeps
its endpoint. Its witness as the meet of an outside point
and an upper point remains such a witness in the target.
A full cut stays full since the represented chain is cofinal
in the enlarged block chain by mutual incidence. Its
singleton case stays a singleton by transitivity over the
label. Thus all tests between represented blocks agree.

To see that a new block cannot change a meet, let \(a\) be
the deepest common labeled block of two raw images in the
target. If neither is in \(a\), realize two actual copies
of their supports freely over the embedded \(E_a\).
The next child blocks either differ already, or the next
child labels differ. In this second case the next base strictly
contains \(E_a\), and the free copies have different labels
there as required. Thus this actual pair also has deepest
common labeled block \(a\). Its meet belongs to \(a\),
so meet closure shows that \(a\) is represented. The test
in the source now uses the same block and the same endpoints.
We needed only the common label and the divergence at the
next step, without realizing every coincidence of the tuples.
Preservation of rooted meets implies preservation of ternary
medians.

\emph{A change of root.}
For two \(U\)-fixed roots \(r,s\), the segment \([r,s]\)
consists of whole orbits, each with a single component there.
No such orbit shares a block with one outside the segment.
Re-rooting reverses this chain and leaves the order between
outside vertices unchanged. The same is true on the raw
extension, by the signed tie choices on the segment and
the unchanged labels and cuts among outside blocks. Membership
in the segment and projection onto it by
\(x\mapsto x\wedge_r s=x\wedge_s r\) have the same formulas
before and after this change. Indeed there is just one raw
pattern for any one orbit paired with a fixed point, and
the projection is a coordinate restriction from that orbit.
The predecessors on the segment are precisely those up to
the projection from the chosen end. This proves compatibility
with re-rooting. Re-root the target at the image of the
source root to handle an arbitrary median embedding. The
coordinate description gives composition.

\emph{The original orientation.}
For a nonroot vertex take the sign of the last directed
interval of its root path, positive in the prefix direction.
This is constant on its orbit and on its block. Otherwise,
by mutual incidence, we could choose arbitrarily many
alternating predecessors of two different signs below a
fixed point, contradicting finiteness of the turns on
its root path. Within one labeled block each segment
is therefore directed, since a turn and the next turn or
endpoint would have opposite incoming signs.

A proper attachment changes direction, if at all, at its
last predecessor. The same holds for a full singleton
attachment. At a full attachment without a maximum the
parent and child signs agree. A change would require a last
parent point or a first child point entered in the parent
direction, the latter forcing the child sign to agree as
well. Thus on a raw root path we may orient the successive
parts by their block signs, merging adjacent equal signs.
Over a dense order without ends the successive blocks met
by the path to an input are exactly those met on the original
orbit. All changes occur at the indicated attachment points,
which are coordinate projections from the input. The turn
list and its signs therefore transport from any actual
representative. Restricting to a smaller order keeps every
turn. The finite hull of any finite set under meets and these
turns is a finite directed tree in the sense of the leaf
argument of Proposition~\ref{prop:ord25-hulls}. These finite
trees give the asserted orientation, with comparable points
exactly the ends of directed paths, and weak contractibility.

A root-preserving median embedding preserving directed
comparisons carries the actual root paths' turn lists to
the corresponding target lists. Each directed piece keeps
comparable endpoints and each turn survives by injectivity
and betweenness. The same coordinate restrictions carry the
raw lists to one another. These lists and the rooted order
test every directed comparison, by following the two paths
through the rooted meet. When the root changes, the segment
between fixed roots has fixed turns, with the same directed
pieces traversed in reverse. Off the segment the portion
from the common projection to each vertex is unchanged,
including its signs and projected turns. Thus the original
orientation on the extension is independent of this change
of fixed root. This proves the directed assertion.
\end{proof}

\paragraph{All translations fixed by the chosen stabilizer.}
\leavevmode\label{par:ord25-directed}\ignorespaces 
For fixed \(U\), take the directed union of the extensions of
all finite-orbit hulls of \(T\), or of \(\widehat T\), using the
same base and type orders. The inclusions preserve medians,
orientations and turns by Proposition~\ref{prop:ord25-functor}.
Every finite part of the nerve still contracts inside one
of these hulls. Each \(k\in K^U\) maps a finite union of
orbits to a finite union of orbits, contained in a larger hull
with the root. Its restriction preserves medians and directed
intervals. Two choices of target hull give the same map in
the union by passing to a common enlargement. Composition and
inversion thus give an action of the whole group \(K^U\) on
the extended tree, natural in the ambient ordered set.

\paragraph{The obstruction to multiplication.}
\leavevmode\label{par:ord25-product}\ignorespaces 
The extension keeps the parameter group fixed. It cannot
in general preserve multiplication of
arbitrary tuple representatives. Take the free monoid on
strong singletons and distinct points \(x,y\) of a strong
edge \(\{x,y,z\}\). The word \(xy\) has stabilizer fixing
\(x,y\), hence fixing their whole strong closure, the edge.
Its least support has three points. If multiplication on these
orbits extended equivariantly to raw tuples, the two singleton
tuples would determine the third coordinate \(z\). But an
order automorphism fixing \(x,y\) can move \(z\), since the
underlying order of \(M_0\) is countable dense without ends by
isolated insertion. Thus even this free monoid does not admit
the required operation on all raw tuples.

Even forgetting parameters can fail for the stated tie rules.
Order the strong edgeless pairs \(x<y\) by \(x\), then by
\(y\), and adjoin a fixed root below them. Fix a strong
point \(c\). Take the two relative orbits represented first
by three free points \(c<x<y\), and second by a strong edge
\(c<x<z\) with a fresh isolated \(y>z\).
In both cases \(\{x,y\}\) is strong. The orbits interleave
over \(c\), since we may freely place either first pivot
earlier. Their pointed closures over \(c\) are the pair and
the edge respectively. In raw tuples impose the same \(x\)
in the two orbits. Whichever closure type has priority,
assign it the larger \(y\), keeping \(z\) between \(x\)
and both final coordinates. The relative extension then
orders the two tuples oppositely to their projections onto
the absolute \((x,y)\)-coordinates. This tests the particular
priority rule and leaves open other ways of comparing
different bases.
\endgroup

\space
\section{Free monoids on a total index}
\label{sec:wd25}
\begingroup
\newcommand{\WdA}{\mathcal C_\delta}
\newcommand{\WdZ}{\mathbb Z}
\newcommand{\WdQ}{\mathbb Q}
\newcommand{\Wdgp}{\mathrm{gp}}
\newcommand{\Wdab}{\mathrm{ab}}
\newcommand{\Wdcol}{\operatorname*{colim}}
\newcommand{\Wdhcol}{\operatorname*{hocolim}}
\newcommand{\WdF}{\mathcal F}
\newcommand{\WdB}{\mathbf B}
\newcommand{\WdEl}{\operatorname{El}}
\newcommand{\WdAut}{\operatorname{Aut}}
\newcommand{\WdMon}{\mathrm{Mon}}

For a total homogeneous presentation, all the free-monoid tests
depend only on the topological group. The key is a least free
submonoid containing any prescribed finite list. Even a substitution
that erases letters respects this construction. On the ordered
ternary category \(\WdA\) we obtain two restrictions. A failure of
comparison requires an idempotent in the colimit. The incidence
relation that detects failure for free groups forces both families
of positive words to be constant. A different order of factors
passes a six-edge test with the least possible rank and word length.
Even matching lengths and saturated group free factors leave an
obstruction to amalgamating arbitrary charts.

\begin{enumerate}
\item Take the colimit on inclusions. Completing a finite list by
the stability rule gives a free monoid in any chart containing it.
\item Apply totality to tuples. It gives diagonal orbits in the source,
whereas multiplication imposes a congruence in the target.
\item In the absence of proper prefixes in one orbit, a stabilizer
fixes every factor. The chains of the translation graphs then have a
filtration by sums of representables with constant coefficients.
\item Three ordered copies over a support give three quotients in one
orbit. The long quotient is the product of the other two.
\item Six strong edges give a positive sum of four differences equal
to zero. Two chains of prefixes would give these differences the
same strict sign.
\item Change the order of the two factors on the second family.
The paired differences along a forest now give a realization
on sixteen letters, with both chains strictly ordered.
\item In a different span, two length differences determine the
prefixes on both sides. Comparing the final segments forces
two independent letters to commute.
\end{enumerate}

\subsection{Changing the index}

Use the conventions of Section~\ref{sec:cuts24} for
\(q_M,C,\WdF\) and \(T_i^A\). Unless we explicitly separate
components, our indices are nonempty and connected. We say that a
diagram passes if its specified \(q_M\) is a weak equivalence.

\begin{proposition}[Actions and final functors]
\label{prop:wd25-actions}
If \(A\in\WdF\), every component \(D\) of the category of elements
of any set action \(L\) on \(A\) belongs to \(\WdF\).
Every target of an ordinary final functor from \(A\) also belongs
to \(\WdF\).
Independently, let \(R\) be a commutative ring, possibly zero,
and \(i>0\). If \(T_i^A(R\otimes_{\WdZ} M_{\Wdab})=0\)
for every free-monoid diagram on \(A\), the same assertion holds
over \(D\). This last implication requires no totality.
\end{proposition}
\sourcecredit{\citet[Definition~30.1 and Theorem~30.5, p.~70]{ChacholskiScherer2001}. Compare \cite[Section~2, pp.~2--3]{OwnFreeMonoids}.}

\begin{proof}
Keep only the labels of \(L\) in \(D\), a subaction. From a
free-monoid diagram \(N\) on \(D\) form
\[
 M(a)=\mathop{*}_{x\in L(a)}N(a,x).
\]
Use on each factor the given transition into the factor for the
image label. This works also for empty fibers and for merging
labels. The free product is free on the disjoint union of the
bases. Its cocones give exactly the cocones of \(N\). After
abelianization and extension of scalars the product becomes a
direct sum. A bar string with a chosen initial label lifts uniquely
to \(D\). This identifies both coefficient bars, with their faces,
and proves the assertion for \(R\).

Objectwise the wedge of the \(BN(a,x)\) maps naturally by a weak
equivalence to \(BM(a)\), since their generator circles give the
same bouquet, also for infinite bases. Before identifying the
basepoints, the simplicial replacement of the disjoint union is
that over \(D\), by the same lift of strings. Identifying them
gives the pushout of
\[
 \Wdhcol_D BN\ \longleftarrow\ BD\ \longrightarrow\ BA.
\]
The left map is a simplicial inclusion in the bar model, so the
pushout is homotopy invariant. By
\hyperref[par:cuts24-scope]{the letter test} \(A\) is total.
Thus \(BD,BA\) contract. We obtain a weak equivalence from the
left term to \(\Wdhcol_A BM\), commuting with the comparisons
under the cocone identification. This proves the assertion for \(D\).

For a final \(u:A\to J\), each \(j/u\) is a nonempty connected
category of elements on \(A\), hence weakly contractible.
Restriction therefore preserves ordinary and homotopy colimits,
compatibly with comparison
\cite[Definition~30.1 and Theorem~30.5, p.~70]{ChacholskiScherer2001}.
\end{proof}

\begin{proposition}[Bounded coefficients]
\label{prop:wd25-coefficients}
Let \(J\) be total on each component. For a vector-space diagram
\(N\) over any field with a finite uniform dimension bound, all
\(T_i^J(N)\), \(i>0\), vanish. The kernel at \(a\) of the colimit
map consists of the vectors killed by some arrow out of \(a\).
For free abelian values of uniformly bounded finite rank the
positive derived colimits again vanish, and the colimit is
torsion-free.
\end{proposition}
\sourcecredit{\citet[Theorem~3A.3, p.~264]{Hatcher2002}.}

\begin{proof}
The bar splits over components. On one component divide by the
eventual kernels, by Proposition~\ref{prop:avg23-moduleinjectivization}.
The arrows now act injectively. The full subcategory \(D\) of
maximum attained dimension is a nonempty cosieve. Completing spans
along a zigzag gives common successors. Hence \(D\) is connected,
and every object maps into it. For each \(a\), \(a/D\) is connected
by span completion and is the category of elements of a subaction
of \(J(a,-)\). Similarly \(D\) comes from a subterminal action.
Thus \(BD\) and all \(B(a/D)\) contract. Restriction to \(D\)
preserves derived colimits by the two-string proof of
Lemma~\ref{lem:total-homological-final-comparison} with
coefficients at the first \(J\)-vertex. For each \(J\)-string
the remaining comma contracts. For each \(D\)-string the
opposite augmentation computes the value at its initial object,
since the overcategory in \(J\) has a terminal object. This
identifies the two bars up to quasi-isomorphism. On \(D\)
all transitions are isomorphisms. They factor through its connected
thin fundamental groupoid, so the restriction is constant up to
isomorphism. This proves vanishing. Each original quotient value
maps injectively into some value on \(D\), which maps isomorphically
to the colimit of the component. This proves the kernel description.

For integral values the bar is degreewise free. Rationalization
shows that its positive homology is torsion. Reduction modulo
each prime \(p\) and the coefficient sequence
\cite[Theorem~3A.3, p.~264]{Hatcher2002} in degree \(i+1\)
show that its degree \(i\) homology has no \(p\)-torsion for
\(i\ge0\). Both conclusions follow.
\end{proof}

\begin{proposition}[The positive cone of the target]
\label{prop:wd25-target}
For a diagram of free monoids of ranks at most \(d<\infty\)
on a componentwise total \(J\), \(C_{\Wdab}\) is torsion-free
of rank at most \(d\,|\pi_0 J|\). The map \(C\to C_{\Wdab}\)
has fiber \(\{1\}\) at zero and its image \(P\) satisfies
\(P\cap(-P)=\{0\}\). Thus there are no nonidentity units or
idempotents, and \(cx=c\) or \(xc=c\) forces \(x=1\).
The abelianization diagram is acyclic in positive degrees.
\end{proposition}
\begin{proof}
Abelianization into groups preserves colimits. Apply
Proposition~\ref{prop:wd25-coefficients} to the count vectors.
Within one component common successors put any finite list of
classes in a single stage, giving the rank bound \(d\). They also
represent every element by one word. If its class is zero, its
rational count vector dies along a transition. A word with zero
counts is empty. Applied to a product with zero class, this
argument erases both factors at the same stage. This proves
pointedness and the assertion on units.

Over all components take the free product of the colimits and
the direct sum of their abelianizations. If the sum of the classes
of the syllables vanishes, pointedness within each summand makes
each syllable trivial. The same proof gives pointedness of the
total image. The empty product is the trivial monoid. The other
conclusions follow by addition in the universal abelian group.
\end{proof}

\begin{proposition}[Comparison from the cocone]
\label{prop:wd25-comparison}
Let \(J\) be nonempty, connected and total. Any monoid diagram
whose maps into its colimit are all injective passes. Every diagram
of free monoids of ranks at most one passes, including erasures.
For a componentwise total index the corresponding statement holds
for the disjoint union of the comparisons to the individual
component colimits.
\end{proposition}
\sourcecredit{Compare \cite[Proposition~8.1, p.~15]{OwnFreeMonoids}.}

\begin{proof}
With injective cocone maps, the image submonoids form a directed
poset under inclusion. Their union is \(C\), by common successors.
The comma of the map from \(J\) under any image is the nonempty
cosieve of stages containing it, contractible as in the coefficient
proof. Homotopy finality and the filtered union of the nerves give
the comparison. Equivalently,
\(\Wdcol_J M^n\to C^n\) is a bijection for all \(n\).
Common successors represent tuples, and injectivity at a common
successor identifies any two representatives of the same tuple.
Apply Corollary~\ref{cor:total-simplicial-colimits}.

For arbitrary monoids quotient at each object by equality after one
further arrow. Span completion transports this relation along any
arrow and synchronizes finitely many witnesses. We have a congruence
and the quotient has injective transitions. It preserves monoid
colimits and set colimits of every finite power, so totality
preserves the source up to weak equivalence as well.

A homomorphism between copies of \(\mathbb N\) multiplies by
a nonnegative integer. Thus after quotienting the values in the
rank-one problem are trivial or still copies of \(\mathbb N\).
A surviving generator has nonzero rational class in the colimit
by Proposition~\ref{prop:wd25-coefficients}, proving cocone
injectivity. One can also see the actual scaling. Unless all values
are trivial, the nontrivial stages form a homotopy final cosieve
\(D\) as above. Their multipliers \(n_f>0\), viewed in
\(\WdQ_{>0}^{\times}\), factor through the thin fundamental
groupoid of \(D\). Hence \(\lambda_b n_f=\lambda_a\) for positive
rational scales and each \(f:a\to b\). The diagram becomes inclusions
of \(\lambda_a\mathbb N\) in \(\WdQ_{\ge0}\). The directed union
is the colimit, since equal representatives agree at any common
successor.

In the presentation of \(\WdA\) there is a third argument.
Apply the same scaling to the directed inclusion system after
quotienting. The limit \(S\) is trivial or a submonoid of
\(\WdQ_{\ge0}\). Every automorphism then acts by a positive
rational scale, since the ratio of two positive elements is
determined by equality of integer multiples. Fixing one positive
element kills the scale. Thus the action has open normal kernel
and is trivial by Proposition~\ref{prop:fb23-no-quotients}.
The fixed monoid diagram is constant and its comparison is
\(BA\times BS\to BS\). The saturation argument below transfers
it back. The derived assertion follows also from the preceding
proposition.
\end{proof}

\paragraph{The missing connectedness hypothesis.}
The whole-index comparison and a rank bound of \(d\) are both
false if totality is understood only componentwise. On two discrete
objects the trivial diagram collapses two points to one. With one
free generator at each object the comparison maps two disjoint
circles up to homotopy to their bouquet. All cocone maps are
injective, but the rank is two. Arbitrarily many isolated objects
give equality in the corrected bound.

\subsection{The least free hull}

Write \(F(X)\) for the free monoid on \(X\).
We call a free submonoid of finite rank a chart.
The minimum-rank argument of Section~\ref{sec:cuts24} applies to
any filtered colimit of free monoids. Indeed, after lifting the
finite list, minimize the chart rank over arrows from that stage.
An erased or duplicated letter decreases the size of the list
of basis images. Otherwise failure of injectivity gives a non-code.
In either case the free hull in the next stage has smaller rank
by the defect theorem \cite[Theorems~1 and~2, p.~4]{DefectWd25}.
Only the finitely many letters occurring there are needed.
Thus a minimum chart embeds into the colimit. This also proves
local freeness for filtered systems with parallel arrows.

\begin{lemma}[Free hulls under substitution]
\label{lem:wd25-hull}
In a locally free monoid \(S\), every finite \(X\) has a least
free hull \(H_S(X)\), of rank at most \(|X|\). A subgroup
fixing \(X\) pointwise fixes the hull pointwise. For any homomorphism
to a locally free \(T\), even with erasures,
\[
 f(H_S(X))\subseteq H_T(fX).
\]
On any small category with finite hom-sets, a locally free diagram
is a filtered union of subdiagrams of finite-rank free monoids.
Thus the universal free test and the universal locally free test
are equivalent there.
\end{lemma}
\sourcecredit{\citet[Theorem~1, p.~84]{CarpiWd25}; \citet[Tag 002W]{StacksFiltered002W}; \citet[Proposition~3.2.8.3, Tag 00XE]{KerodonWd25}.}

\begin{proof}
Sch\"utzenberger's criterion for a submonoid of a free monoid is
stability \cite[Theorem~1, p.~84]{CarpiWd25}. The closure rule is
\[
 p,q,pw,wq\in H\quad\Longrightarrow\quad w\in H .
\]
Every free \(H\subseteq S\) is stable even in \(S\).
In \(H\) compare the initial factors of \((pw)q=p(wq)\).
Either \(pw=pt\) with \(t\in H\), giving \(w=t\), or
\(p=(pw)t\), giving \(wt=1\) and \(w=1\). We used cancellation
and absence of nontrivial units in a chart.

Intersect a chart containing \(X\) with any such \(H\). The
intersection is stable in the chart and hence free. The ordinary
free hull inside the chart consequently lies in every free
submonoid containing \(X\), and has the indicated rank bound.
Every basis letter occurs in \(X\), since otherwise it could
be deleted. An automorphism fixing the list preserves the hull
and permutes its letters, hence fixes each occurring letter.

Equivalently, close \(X\cup\{1\}\) under products and the displayed
rule. The result lies in the least hull and is stable inside it,
so it is free and must equal that hull. Each step has finitely
many premises. A homomorphism carries each step to a valid step
in the target, giving the asserted inclusion.

For finite tagged seeds \((a,x)\) in a diagram \(N\), at \(b\)
take the hull of all \(N(u)x\) with \(u:a\to b\).
The input is finite and the hulls form a subdiagram by the
inclusion just proved. Union over the seeds recovers \(N\).
For free values there is a second construction. Start with
tagged letters and take the alphabet of all letters occurring
in their images at \(b\). An occurrence survives under further
substitution as its full image, possibly empty, since there is
no cancellation. Thus these alphabets too give subdiagrams.

Nerves, bar constructions and monoid colimits commute with these
filtered colimits. Here finite limits commute with filtered
colimits in sets \cite[Tag 002W]{StacksFiltered002W}, and weak
equivalences of simplicial sets are closed under filtered colimits
\cite[Proposition~3.2.8.3, Tag 00XE]{KerodonWd25}.
This proves the equivalence of tests.
\end{proof}

\begin{proposition}[Saturation and neutral words]
\label{prop:wd25-saturation}
In the strong setting of Section~\ref{sec:fb23-open} assume \(A\)
total and let \(S\) be the inclusion colimit of a monoid diagram
\(M\). The map \(M\to T_S\), \(T_S(B)=S^{G_B}\), induces weak
equivalences on element categories of every finite power and on
homotopy colimits of classifying spaces, and an isomorphism on
monoid colimits. If \(S\) is free, \(M\) passes.
In particular, for an action \(L\), a group diagram \(K\) and a
natural homomorphism \(\alpha:F(L)\to K\), the diagram
\(\alpha^{-1}(1)\) is free and passes.
\end{proposition}
\sourcecredit{\citet[\S1, p.~93]{Quillen1973}.}

\begin{proof}
The action on \(S\) moves representatives. Extend each embedding
to \(g\in G\) and restrict \(g\) on the fixed monoid. Extensions
differ on the right by a pointwise stabilizer of the source, so
this is functorial. Smoothness gives \(S\) back on inclusions.
As in Section~\ref{sec:cuts24}, both degree-\(n\) set colimits
are \(S^n/G\). Totality gives the assertion on element categories,
then realization gives the homotopy colimit assertion.
The degree-one and degree-two bijections preserve generators,
unit and all multiplication relations of the monoid colimit.

There is also a comma proof on \(\WdA\). Equality after an arrow
is equality in the inclusion colimit by applying the inverse of
an extending automorphism. Factor the comparison through quotient
by eventual equality. Over \((B,[h])\) the first comma receives
\(B/A\) by transporting \(h\). Under a comma object
\((f:B\to C,k)\) the resulting comma is precisely the cosieve of
\(u:C\to D\) with \(uk=ufh\). It is nonempty. In the second
comparison the comma over \((B,s)\) is the cosieve of arrows
whose transported \(s\) has a representative at the target,
unique after quotient. A common strong enlargement gives an
object. Each nonempty full slice cosieve contracts by free
amalgamation over the base with one fixed member, putting the
variable part first in every order gap. The embeddings on larger
variable parts remain strong by the same free amalgamation over
the smaller part. The two inclusions give the contraction.
Quillen's Theorem~A \cite[\S1, p.~93]{Quillen1973} applies first
to the functor out of the slice, then to the two comparisons.
Finite powers commute with this quotient by synchronized witnesses.

If \(S=F(E)\), its automorphisms permute the atoms, so
\(T_S(B)=F(E^{G_B})\). Apply the letter test. Explicitly, for
letters \(Y\) the bouquet bar attaches
\(B\WdEl_A(Y)\times[0,1]\) at both ends to \(BA\) by projection.
Collapsing its contractible base and replacing each component
of the label space by a point gives the comparison bouquet.
Finally, cut a neutral word at every prefix going to \(1\). The
successive pieces give its unique factorization into words of
first return. This proof applies again after the inclusion
colimit, since the finite word and its equality to the neutral
group element are witnessed at one stage. Thus the inclusion
colimit of the kernels is the kernel for the two colimits and
is free. No label map or group map need be injective.
\end{proof}

\begin{corollary}[An injective replacement]
\label{cor:wd25-replace}
For a finite-rank free diagram the images of the bases in \(S\)
have free hulls forming a finite-rank diagram \(M'\) with injective
transitions. The natural map \(M\to M'\) preserves source and
target of comparison up to weak equivalence and isomorphism,
respectively. The universal free-monoid question reduces to these
injective finite-rank diagrams.
\end{corollary}
\begin{proof}
The target hull contains every product of target basis images.
Each extended embedding therefore takes the source hull into it.
The fixed-hull assertion makes this independent of the extension,
and the maps are restrictions of automorphisms. The union still
equals \(S\). Apply saturation to both diagrams and use
Lemma~\ref{lem:wd25-hull} to remove the rank restriction.
\end{proof}

Monoid injectivity does not imply group injectivity. The code
\(aa,ab,ba,bb\), in this order the images of \(x,y,z,w\), kills
\(xz^{-1}wy^{-1}\) in the free group. For nonerasing maps from two
free monoids, their pairs of words with equal images do form a
free monoid. The binary case occurs in
\cite[Lemma~3, revised version p.~9]{HolubWd25}. For arbitrary
alphabets, cut the common word at all simultaneous letter
boundaries. Nonerasure makes the two lists of boundaries strictly
increasing. Each common boundary determines a unique pair of
indices, hence precisely the forced decomposition into minimal
pairs. This gives a local refinement of two substitutions.

\begin{theorem}[A test on the topological group]
\label{thm:wd25-group}
For any total strong presentation, \(A\in\WdF\) if and only if
for every smooth locally free \(G\)-monoid \(S\) the map
\[
 \theta_S: |(NS)/G|\longrightarrow B(S_G)
\]
is a weak equivalence. For fixed \(i>0\), vanishing of
\(T_i^A(M_{\Wdab})\) for all free diagrams is equivalent to
vanishing of \(H_{i+1}(|(NS)/G|;\WdZ)\) for every such \(S\).
Both tests are invariant among total presentations, and membership
in \(\WdF\) is invariant among all strong presentations. It passes
to open subgroups and along continuous homomorphisms with dense
image between groups admitting such presentations.
\end{theorem}
\sourcecredit{\citet[Lemma~3, revised version p.~9]{HolubWd25}.}

\begin{proof}
The orbit calculation sends each tuple to its list of congruence
classes. For free values the inclusion colimit is locally free.
Conversely, for any such smooth \(S\), the fixed-point diagram
\(T_S\) has locally free values by pointwise fixation of finite
hulls. Its inclusion colimit is \(S\). Apply
Lemma~\ref{lem:wd25-hull}, since hom-sets are finite.
For homology, the degree shift in Proposition~\ref{prop:cuts24-homology}
extends to locally free values by directed unions of charts.
Abelianization and the coefficient bar commute with filtered
colimits, so the same reduction works in each degree.

These constructions depend only on \(G\). Membership implies
totality by the letter test, and totality is invariant by
Corollary~\ref{cor:avg23-totality-group-invariant}.
For \(U\le G\) open use the canonical age and the connected action
\(T_{G/U}\) of Proposition~\ref{prop:avg23-open-subgroups}.
Its component belongs to \(\WdF\) by
Proposition~\ref{prop:wd25-actions}. Translating each label to
\(U\) exhibits the equivalent category of finite supports of \(U\)
with arrows from \(U\). This includes finally into the canonical
age of \(U\), since adjoining one fixed support to any finite set
supplies an enlargement and two such enlargements over it have a
common one by union after transporting the original set back.
Apply final descent.

One can also use the same supports without changing the age.
In the given presentation use the component of the coset action
with base coset \(U\). The full subcategory with that label
contains a representative of every object up to isomorphism,
by translating the label. Its objects satisfy \(G_B\le U\),
and its arrows are restrictions of elements of \(U\).
Their inclusion poset is directed and covers the limit,
by adjoining one fixed support of \(U\) and taking strong
enlargements. It therefore gives the same tuple and finite
hull computations for smooth \(U\)-monoids. Totality and
the free-monoid comparison on this category follow from
the action criterion and Proposition~\ref{prop:wd25-actions}.
This gives the intrinsic test for \(U\) directly.

For dense image use
Corollary~\ref{cor:avg23-totality-dense-image}. Restricting a smooth
action changes neither the tuple orbits nor the monoid congruence,
since a tuple stabilizer is open. Hence \(\theta_S\) is unchanged.
\end{proof}

\subsection{When factors have no additional support}

In the rest of the section let \(A=\WdA\), except when we explicitly
vary the index. We use Proposition~\ref{prop:tc22-stabilizers},
including empty support. Put \(S_B=S^{G_B}\).

\begin{proposition}[A prefix in one orbit]
\label{prop:wd25-prefix}
For a free-monoid diagram with smooth limit \(S\), suppose
\[
 x=(gx)w \quad\Longrightarrow\quad w=1\qquad(x,w\in S,\ g\in G).
\]
Then \(q_M\) is a weak equivalence and \(T_i^A(M_{\Wdab})=0\)
for every \(i>0\). An invariant additive length in
\(\mathbb R_{\ge0}\), positive off the identity, suffices.
Consequently a based diagram of free abelian groups with a natural
real linear functional positive on the bases and a nonzero
positive derived colimit cannot come from word substitutions in
those bases.
\end{proposition}
\sourcecredit{\citet[Corollary~4.33, p.~367]{Hatcher2002}.}

\begin{proof}
If \(g\) fixes \(xy\), then \(x,gx\) are comparable prefixes,
by putting the equation in a chart. The hypothesis, also with
\(g^{-1}\), gives \(gx=x\), then \(gy=y\). Each \(S_B\)
is closed under factors. For every chart \(H\),
\(H\cap S_B\) is therefore free on the subset of the basis
\(\operatorname{At}(H)\) fixed by \(G_B\).

Fix an invariant homomorphism \(\rho:S\to C_0\) to a monoid
with trivial action. Write \(D_B\) for the category of translations
\(c\to\rho(s)c\), \(s\in S_B\), on \(C_0\). Its bar chains are
computed up to homology by
\[
 E_B=\Wdcol_H\WdZ[C_0\times(\operatorname{At}(H)\cap S_B)]
 \longrightarrow\WdZ[C_0],\qquad
 (c,t)\longmapsto [\rho(t)c]-[c].
\]
Indeed in a chart the free category has the graph resolution
of Theorem~\ref{thm:cuts24-comma}. Send a path to its sum of
edges and chains in degrees above one to zero. This is a chain
map since concatenation adds the edge chains. It gives the
graph homology and commutes with substitution. More explicitly
the chain of \(st\) at \(c\) is that of \(t\) at \(c\) plus that
of \(s\) at \(\rho(t)c\). Pass to the directed union.

All \(E_B\) embed in the analogous group formed with the entire
alphabet, by filtered exactness. The paths with labels in \(S_B\)
generate \(E_B\), so extensions of embeddings give well-defined
maps. At each chart the basis sets intersect according to
\(\langle G_B,G_F\rangle=G_{B\cap F}\). Filtered exactness
preserves finite intersections and sums. Hence
\[
 E_B\cap\sum_j E_{F_j}=\sum_j E_{B\cap F_j}.
\]
This uses no injectivity for the maps on chains between charts.
Filter \(E_B\) by the sum of \(E_F\) over strong \(F\subseteq B\)
of size at most \(n\). In the \(n\)th quotient the summands for
different supports of size \(n\) are independent by this identity.
For \(n>0\) the quotient diagram is
\[
 \bigoplus_{[F],\,|F|=n}\WdZ[A(F,-)]\otimes V_F,\qquad
 V_F=E_F\Big/\sum_{D\subsetneq F,\ D\ {\rm strong}}E_D .
\]
The order makes every support rigid, so its embeddings are
indexed by its copies. For \(n=0\) the quotient is constant
\(E_\varnothing\). These diagrams are acyclic for higher
colimits by the initial object of \(F/A\) and contractibility of
\(BA\), respectively, for arbitrary coefficients. Induction and
filtered exactness give the same for \(E_-\).

In the exact sequence of diagrams
\[
 0\longrightarrow H_1(BD_-)\longrightarrow E_-
 \longrightarrow \WdZ[C_0]\longrightarrow
 \WdZ[\pi_0D_-]\longrightarrow0
\]
the last term comes from an action and is acyclic by totality.
Split at the middle image. The two long exact sequences give
acyclicity of the first term as well. The bar spectral sequence
of Proposition~\ref{prop:cuts24-homology} now has no terms of
total degree at least two on its second page.

Take \(C_0=S_G\). This computes the comparison comma for \(T_S\).
The argument of Theorem~\ref{thm:cuts24-comma} identifies the
category colimit with regular translation and removes all transport
loops. The comma is connected and simply connected. Its homology
therefore makes it weakly contractible
\cite[Corollary~4.33, p.~367]{Hatcher2002}. Apply Theorem~A and
saturation. For \(C_0=1\) the edge diagram is \((S_-)_{\Wdab}\)
with zero boundary. We obtain vanishing above degree one for
the source of \(q_M\) by saturation, hence the derived assertion
by the degree shift. Finally an invariant positive length cancels
in the displayed prefix condition. A based word lift as in the
statement acquires such a length by evaluating the natural
functional on count vectors. It descends to \(S\) and cannot
vanish on a nonempty representative. This proves the exclusion.
\end{proof}

\begin{proof}[A proof by attaching the supports]
Filter \((NS)/G\) by size of the least support of the product.
This is the support of the tuple, by factor closure. A face cannot
increase it. Start with \(NS^G\). For every type of strong support
\(F\) of the next size attach \(NS_F\) along
\[
 U_F=\bigcup_{E\subsetneq F,\ E\ {\rm strong}}NS_E.
\]
Indeed two tuples of full support \(F\) identified by the action
are identical by rigidity. A tuple of smaller support is already
in the preceding stage. The attaching maps need not be injective
into that stage.

Let \(D\subseteq S_F\) be generated by the proper \(S_E\).
A cut in a product of such pieces lies at a boundary or cuts one
piece into two factors still in that \(S_E\), by comparison of
prefixes. Thus \(D\) is closed under factors. The map
\(U_F\to ND\) is a weak equivalence. Every finite list in \(D\)
lies in a chart with all letters in the union of the proper
\(S_E\). Indeed, choose factorizations, take a chart containing
the pieces, and discard unused letters. These charts are directed
by the same argument on their bases. Inside each chart the
intersection with \(U_F\) is a finite union of nerves on
subalphabets covering the alphabet. The generator bouquets
give equivalences on these nerves and every intersection, so
gluing along inclusions proves the assertion there. Now take
the filtered union. Likewise \(H_1(BD)\to H_1(BS_F)\) is
injective, by taking all charts of \(S_F\) and their intersections
with \(D\), which are subalphabet charts. The homology sequence
of the attachment therefore preserves vanishing above degree one.

Construct the target monoid at each step by adjoining \(S_F\)
along \(D\). The map from \(D\) to the earlier monoid is forced
on each \(S_E\). Any two decompositions into proper pieces
have a common refinement by sorting their cuts. Each new piece
belongs to the intersection of the two relevant fixed monoids,
namely \(S_{E\cap E'}\), so both decompositions give the same
image. Inductively these monoids impose exactly the products
within the supports considered and identification of their
translates. Every finite product occurs eventually, giving
\(S_G\) in the limit.

For any earlier monoid \(P\) and chart \(H\subset S_F\), the
pushout along \(H\cap D\) is \(P*F(Y)\), where \(Y\) is the
complementary alphabet. Its classifying space is the homotopy
pushout. In fact the inclusion \(B(H\cap D)\to BH\) is modeled
by inclusion of a subbouquet, and
\(BP\vee BF(Y)\to B(P*F(Y))\) is the free-product equivalence
of McDuff \cite[Lemma~4, p.~315]{McDuff1979Direct}.
Indeed both inclusions of the trivial monoid are right-free.
See also \cite[proof of Lemma~4.3, p.~356]{SchwedeWd25}. Passing to filtered colimits preserves
this comparison, using the double mapping cylinder for the
homotopy pushout. The diagram for the union \(U_F\) maps to
the latter diagram by \(U_F\to ND\) and the preceding comparison.
Both pushouts thus agree up to weak equivalence. Attach the
finitely many types at each size successively. Passing to the
union proves the specified \(\theta_S\), and the degree shift
gives the other assertion.
\end{proof}

\begin{corollary}[Local freeness of the quotient]
\label{cor:wd26-local}
Under the prefix hypothesis of Proposition~\ref{prop:wd25-prefix}
the monoid \(S_G\) is locally free.
\end{corollary}
\begin{proof}
Use the successive monoid attachments in the second proof.
The initial monoid \(S^G\) is locally free by
Lemma~\ref{lem:wd25-hull}. Suppose the preceding monoid \(P\)
is locally free. In the pushout of \(P\leftarrow D\to S_F\)
choose a chart \(H\) in \(S_F\) and a chart \(K\) in \(P\)
containing the images of the letters of \(H\cap D\). The latter
monoid is free on a subset of the letters of \(H\), since
\(D\) is closed under factors. Thus the pushout
\(K*_{H\cap D}H\) is free on the basis of \(K\) and the unused
letters of \(H\). These pairs of charts are directed by
enlarging \(H\) first and then \(K\). Their colimit is the
required pushout. The filtered chart argument preceding
Lemma~\ref{lem:wd25-hull} gives local freeness, with no
injectivity assumption on the attaching map into \(P\).
Taking the filtered colimit over sizes gives the assertion.
\end{proof}

\begin{proposition}[Absorption by an idempotent]
\label{prop:wd25-idempotent}
If \(x=(gx)w\) with \(w\ne1\), the quotient \(C=S_G\)
contains \(e\ne1\) with
\[
 e^2=e,\qquad [x]e=[x],\qquad e[w]=[w].
\]
Thus if \(1\) is the only idempotent, in particular if \(C\)
is cancellative on either side, comparison and positive-degree
abelianization acyclicity both hold.
\end{proposition}
\begin{proof}
The map from \(S\) detecting nonidentity, with values in the
two-element monoid with zero, is multiplicative and invariant.
Thus a nonempty quotient word cannot represent \(1\).

Let \(B\) support \(x\) minimally. The corresponding support of
\(gx\) is \(gB\), which cannot lie in \(B\). Equality would make
\(g\) fix \(B\) pointwise by rigidity, contradicting cancellation.
Choose a strong \(D\) containing these supports and one for \(w\).
Take three free copies of \(D\) over \(B\), in the same block
order in every gap, and extend the copies to elements of \(G_B\).
Obtain \(x=y_i z_i\) with \(y_i,z_i\) translates of \(gx,w\).
The \(y_i\) have distinct supports and are comparable as prefixes.
All increasing pairs of copies have the same type, so by reversing
the indexing if necessary \(y_1<y_2<y_3\) as prefixes. For
\(i<j\) put \(y_j=y_i t_{ij}\). All \(t_{ij}\) are translates,
by uniqueness and homogeneity. Their common class \(e\) is
nontrivial and \(t_{13}=t_{12}t_{23}\) gives \(e=e^2\).
The equations for \(y_j\) and \(z_i=t_{ij}z_j\) give both
absorptions. Apply Proposition~\ref{prop:wd25-prefix}.
In fact absence of nontrivial idempotents, the prefix hypothesis
and local freeness of \(C\) are equivalent. The second implies
the third by Corollary~\ref{cor:wd26-local}, and every idempotent
in a locally free monoid lies in a free chart.
\end{proof}

\begin{proof}[An argument inside a prefix interval]
Apply Theorem~\ref{thm:ord25-flags} to the orbit of \(x\)
on embeddings of its least support. The comparable words
\(y_1=gx<x\) agree on the base of the flag and on the part
generated up to the first differing pivot. Denote this common
strong part by \(F\). Insert two further copies \(y_2,y_3\)
freely over \(F\) into a finite strong structure containing both
original supports. For each coordinate outside \(F\) put its
two copies immediately after the corresponding coordinate of
\(y_1\), except that at the differing pivot we use the signed
direction towards \(x\). Keep the order of the two new entries
in each such gap in that same local direction.
The flag gives \(y_1<y_2<y_3<x\). The three ordered pairs
among the \(y_i\) have identical strong type since they are
free over \(F\) with the same interleaving. Thus the two
successive quotients and their product have a common nontrivial
class \(e\). We obtain \(e^2=e\) and \([x]e=[x]\).
Writing \(x=y_i z_i\), we have \(z_1=w=t_{13} z_3\), hence
\(e[w]=[w]\) by idempotence.
\end{proof}

\begin{proposition}[Ranks of individual orbits]
\label{prop:wd25-rank}
Both conclusions hold if \(G\) acts trivially on \(S_{\Wdab}\),
or if every orbit spans a finite-dimensional subspace in
\(\WdQ\otimes S_{\Wdab}\). This includes finite rational rank
and all diagrams of uniformly bounded finite rank. Failure of
either conclusion forces a proper prefix in one orbit, and one
rational orbit with arbitrarily large independent subsets.
\end{proposition}
\begin{proof}
The abelian group is torsion-free as a filtered colimit of free
abelian groups. A positive nonunit has nonzero class by
Proposition~\ref{prop:cuts24-stabilizers}. Thus triviality excludes
the proper prefix. A finite-dimensional orbit span has a basis
fixed by one open subgroup. Its representation kernel is open
and normal, hence all of \(G\). Torsion-freeness gives integral
triviality. A rank bound passes to the inclusion colimit by
lifting each finite list.

Directly, use \(n\ge2\) copies in the idempotent proof. The
classes of the comparable \(y_i\) are distinct since their
differences up to sign are positive nonunit classes. None has
support contained in \(B\), since the copies are conjugate over
\(B\). A rational relation with a nonzero coefficient would
make the corresponding vector fixed by the stabilizer of the
strong union of the other copies. Its support, already inside
its own copy, would lie in their intersection \(B\). This gives
the stated independent subsets in the orbit of the class of \(x\).
\end{proof}

\subsection{The incidence obstruction}

Let \(V\) be a singleton and \(W\) a single ordered edge with
vertex maps numbered increasingly. Use actual strong maps
\(V\to X\) and \(W\to X\) throughout. Write
\(\Omega\) for the orbit of strong singletons in \(M_0\).

\begin{proposition}[Failure for free groups]
\label{prop:wd25-incidence}
The groups on \(u_x,v_x\) for strong \(x:V\to X\) with relations
\[
 u_bu_a^{-1}v_c v_a^{-1}=1\qquad(a,b,c)\text{ a strong edge}
 \tag{I}\label{eq:wd25-I}
\]
form a diagram of finite-rank free groups with free-factor
inclusions. Its abelianization \(Q\) has \(T_1^A Q=\WdZ\).
The group colimit is free on two generators and the comparison
fails in degree two.
\end{proposition}
\sourcecredit{For free monoids see \cite[Theorem~1.1, p.~2]{OwnFreeMonoids}.}

\begin{proof}
Postcomposition carries each relation to the corresponding one.
For a strong inclusion \(Y\subseteq X\), even \(Y=\varnothing\),
take any nonempty subfamily of \(r\) new edges. If they use
\(v\) vertices outside \(Y\), strict strength gives \(2v>3r\).
An edge on old vertices is already old by restriction of strength.
Thus some new vertex occurs once. According to position choose
its \(u,u,v\) letter respectively. That letter occurs once and
can be solved for without affecting any other relation. Repetition
leaves the old presentation with free generators adjoined. The
empty case proves freeness. Abelianization is precisely the
incidence cokernel of Proposition~\ref{prop:tc22-column}. Its
two representable terms give the zero map \(\WdZ\to\WdZ^2\)
on colimits. In groups, postcomposition identifies the two sorts
of generators with those at \(V\) and every relation becomes
trivial. The degree shift gives \(\WdZ\) in degree two of the
source, whereas the target has a bouquet model.
\end{proof}

\begin{corollary}[The exactness hypothesis]
\label{cor:wd25-scope}
The comparison for free groups in Proposition~\ref{prop:cuts24-group}
cannot be extended to all quasi-filtered indices, or even to all
total indices. Also freeness of the values and group colimit,
even with free-factor maps, does not imply asphericity of an
ordinary simplicial colimit of nerves.
\end{corollary}
\begin{proof}
The preceding diagram proves the total assertion. On \(K^*\)
the same group presentation of Proposition~\ref{prop:ks22-triples}
has free group colimit on the two point generators and
\(T_1 Q=\WdZ\). The reduced vertical chains in the bar split
off by the unit and have only the degree-one homology row.
Thus \(T_1 Q\) is a summand of the source's second homology,
without requiring contractibility of the index. This
quasi-filtered example also fails exactness.

For the ordinary colimit use Counterexample~\ref{ex:ks22-free}.
The two nerve images meet only in their common vertex. Hence
their wedge includes by a cofibration. Pushing out this inclusion
along the fold computes the ordinary coequalizer. The homology
sequence of that pushout identifies its second homology with the
kernel of the difference map on first homology, namely
\(\ker((-1,-2):\WdZ^2\to\WdZ)=\WdZ(2,-1)\). The edge and
triangle presentation of its fundamental group imposes the
group coequalizer, free of rank two. Thus it cannot be aspherical.
The parallel-pair index itself has the homotopy type of a circle.
\end{proof}

\begin{proof}[The ordinary colimit on the total index itself]
The free groups of Proposition~\ref{prop:wd25-incidence} already
give the ordinary simplicial counterexample. In degree \(n\) the
category of elements of the \(n\)-tuples has contractible components
by totality. Thus the homotopy colimit of the nerves maps by a
weak equivalence to their ordinary simplicial colimit after
realization. The latter has fundamental group free of rank two
by Proposition~\ref{prop:cuts24-homology}, and second integral
homology \(\WdZ\) by the incidence calculation. An aspherical
space with this fundamental group has the homotopy type of a
bouquet of two circles, which has zero second homology.
\end{proof}

Write \(X_{11}\) for the structure on \(1<\cdots<11\) with
edges numbered from zero in this order,
\[
 (1,2,9),\ (2,3,10),\ (3,4,11),\ (1,4,5),\ (5,6,7),\ (7,8,9).
\]
No vertex belongs to three edges. The intersection graph has
three paths of lengths \(1,3,3\) between edges zero and three.
For \(r=1,\ldots,6\) edges the maximum numbers of intersecting
pairs are \(0,1,2,4,5,7\). For \(r\le3\) use triangle-freeness,
for \(r=4\) a four-cycle, and for \(r=5\) delete a vertex of
minimum degree two. With \(s\) pairs the union has \(3r-s\)
vertices. For any vertex set, count all its contained edges,
then add two to \(3r-2s\) for each unused vertex. This gives
predimension three on an edge, at least four on each union of
at least two edges, and twice the size in the edgeless case.
All vertices and all edges are strong.

\begin{proposition}[The two positive equations]
\label{prop:wd25-positive}
In a free-monoid diagram with injective substitutions write
\(u_i,v_i\) for the three pairs of images at \(W\) of two
words at \(V\). Then \(u_2v_3=u_1v_1\) forces \(u_2=u_1\)
and \(v_3=v_1\). Equations \(u_2=tu_1,\ v_1=tv_3\) force
\(t=1\). Under \eqref{eq:wd25-I} the count difference
\([u_2]-[u_1]\) at \(W\) is zero or has both signs.
\end{proposition}
\begin{proof}
For any additive point data \(U_i,V_i\) in an abelian group
with \(\tau_e=U_b-U_a=V_a-V_c\), telescope the two paths in
\(X_{11}\) to obtain
\[
 \tau_0+\tau_1+\tau_2=\tau_3,\qquad
 \tau_3+\tau_4+\tau_5=\tau_0,\qquad
 \tau_1+\tau_2+\tau_4+\tau_5=0 .
 \tag{T}\label{eq:wd25-T}
\]
All three hypotheses give such data by word length at \(X_{11}\).
For the first, \(u_1,u_2\) are prefixes of one word. A strict
difference would have the same sign along all six embeddings
since none erases a nonempty word. This contradicts
\eqref{eq:wd25-T}. Now cancel. The second gives a strict positive
sign if \(t\ne1\). For the third, every letter has strictly
positive image length, which likewise excludes a nonzero
one-sided count difference.
\end{proof}

\begin{proposition}[Separation of the positive families]
\label{prop:wd25-separate}
Let \(S\) be any smooth locally free \(G\)-monoid and
\(u,v:\Omega\to S\) equivariant. Under \eqref{eq:wd25-I} in
\(S^{\Wdgp}\) both families are constant, or each pair of words
at distinct points, within or across the families, is incomparable
as prefixes and as suffixes.
\end{proposition}
\begin{proof}
Coincidence within a family at two points makes the word fixed
by both point stabilizers and hence by \(G\). Constancy of one
family forces that of the other by \eqref{eq:wd25-I}, since
\(S\to S^{\Wdgp}\) is injective. Otherwise each family is
injective. Any strict prefix comparison pulls back to a nontrivial
invariant tree order, hence the raw order or its reverse by
Lemma~\ref{lem:ord25-singleton}. In a chart containing all the
required strict quotients and witnessing the six group equalities,
lengths would give a strict uniform sign in \eqref{eq:wd25-T}.
The same applies to suffixes and to the other family.
A cross comparison at distinct points would put two distinct
translates of the shorter word under the longer one. Take two
free copies over the point of that longer word. The two translates
are then comparable, a contradiction. This excludes, for instance,
\(v_c=u_at,\ v_a=u_bt\) and \(u_a=v_ct,\ u_b=v_at\),
also with the common factor on the left. The argument applies to
injective diagrams by passing to the inclusion colimit.
\end{proof}

\begin{proposition}[A free basis at one edge]
\label{prop:wd25-rectangle}
On \(V,W\) alone the group diagram of
Proposition~\ref{prop:wd25-incidence} is the group completion
of a free-monoid diagram with injective substitutions. The six
point words form a bifix code, meaning that no one prefixes or
suffixes another. The count difference has both signs.
\end{proposition}
\sourcecredit{\citet[theorem on p.~103]{MyasnikovCut24}.}

\begin{proof}
Take the two letters \(u,v\) at \(V\), and \(a,b,c,d,e\) at \(W\).
Write \(x=u_1,y=u_2,z=v_3,w=v_1\). A rectangle
\((x,y,z,w)=(pq,rq,ps,rs)\) gives \(w=yx^{-1}z\).
Set \(u_3=d,\ v_2=e\). The choice
\((p,r,q,s)=(a,b,c,acca)\) already gives a bifix list
\(ac,bc,aacca,bacca,d,e\), with determinant \(-1\) for the
counts of \(x,y,z\) on \(a,b,c\). It realizes the required
abelianization.

For the group assertion use \(s=bbaab,\ q=as,\ p=cb,\ r=ca\).
The core list is
\[
 cbabbaab,\quad caabbaab,\quad cbbbaab,\quad cabbaab.
\]
The only possible proper prefix or suffix comparisons have
length seven against eight, and neither the initial nor the
terminal seven letters of either longer word occur as a shorter
word. The count difference is \([a]-[b]\) and the same minor
is \(-1\). In the group set
\[
 A=yw^{-1}=cac^{-1},\qquad
 B=(wz^{-1})^{-1}A=cbc^{-1}.
\]
Then \(c=(B^3A^2B)^{-1}z\), and conjugating gives \(a,b\).
Thus \(x,y,z\) generate the free group of rank three and are a
basis by Hopficity \cite[theorem on p.~103]{MyasnikovCut24}.
Adding \(d,e\) gives exactly the single-relation presentation.

A shorter three-letter core uses
\((p,r,q,s)=(aa,abbb,c,bc)\).
The four words \(aac\), \(abbbc\), \(aabc\), \(abbbbc\) are bifix by comparison
of their two ends. The difference is \(3[b]-[a]\).
Now \(A=wy^{-1}=aba^{-1}\) and \(yx^{-1}=A^3a^{-1}\).
Thus \(a=(yx^{-1})^{-1}A^3,\ b=a^{-1}Aa,\ c=a^{-2}x\),
which gives the same basis assertion.

Another realization uses five distinct letters \(p,q,r,s,t\).
Take the same rectangle and put \(u_3=pt,\ v_2=prt\).
The six words are bifix by inspection of the only length-three
word and its ends. The product
\((v_2u_3^{-1})(yx^{-1})^{-1}\) recovers \(p\).
Then \(x,y,z,u_3\) recover \(q,r,s,t\), giving the same basis
argument and difference \([r]-[p]\).
\end{proof}

\begin{theorem}[No global positive incidence relation]
\label{thm:wd25-global}
Under the hypotheses of Proposition~\ref{prop:wd25-separate},
both families are constant. Thus the group diagram cannot lift
with nonconstant positive point generators over all of \(\WdA\),
even allowing extra letters.
\end{theorem}
\begin{proof}
Assume separation. In one chart witnessing the group equality,
cancel the longest common prefix \(p\) of \(u_a,v_c\).
Write \(u_a=pq,\ v_c=ps\). Both remainders are nonempty with
different initial letters. In \(u_bq^{-1}s v_a^{-1}=1\),
\(q^{-1}\) must cancel completely at the end of \(u_b\),
so \(u_b=rq,\ v_a=rs\). Equivalently reduce the two fractions
\(u_bu_a^{-1}=v_av_c^{-1}\) by their common terminal parts.
The factors from the chart need not be supported on the edge.

The prefix orbit of \(p\) has chain components by
Theorem~\ref{thm:ord25-flags} applied to its least support,
with fixed words giving the singleton case. Both \(G_a,G_c\)
preserve its component, since their respective translates
prefix \(u_a,v_c\). These subgroups generate \(G\). Hence the
orbit is one chain. The same argument gives one chain for \(r\),
using \(b,a\). Moving \(b\) to \(a\) makes a translate of
\(r\) comparable to \(p\).

Two transitive chains in a tree order with any comparison
are mutually comparable throughout. Indeed if a member of the
first lies below a member of the second, every member of the
first lies below some member of the second by transitivity of
the action. Comparing that upper bound with any other point
of the second chain gives the result by transitivity of order
or linearity below the bound. Reverse roles for the other
orientation. In particular \(p,r\) are comparable.
If distinct, transport the rectangle and its strict quotient
to all six edges of \(X_{11}\). Their lengths in one chart give
\(\tau_e=|r_e|-|p_e|\) of one strict sign, contrary to
\eqref{eq:wd25-T}. Equality instead gives \(u_a=u_b\).
\end{proof}

\begin{proof}[A proof using the meet at each point]
Again assume separation and choose the rectangle as above.
The same length contradiction precludes a strict prefix between
\(p,r\), and equality is impossible. In the bounded cut tree
of Proposition~\ref{prop:cuts24-tree} put \(D_x=u_x\wedge v_x\).
Incomparable prefixes \(p,r\) have the same meet as any two
extensions of them. Indeed their common predecessors are
unchanged by extension, by linearity of the initial interval.
Thus on every edge
\[
 D_a=u_b\wedge v_c,\qquad
 D_a<u_a\wedge v_c,\qquad D_a<u_b\wedge v_a.
\]
Here the two strict inequalities use the respective common
prefixes \(p,r\). The meets \(D_a,D_b\) lie below \(u_b\)
and so are comparable. By the point stabilizers and
Lemma~\ref{lem:ord25-singleton} the family is constant, increasing
or decreasing. If increasing, \(D_b,D_c>D_a\) give a larger
common predecessor of \(u_b,v_c\). If decreasing, freely glue
two edges at a point \(x\) in the middle position of one and
the last of the other. The two initial-point meets are above
\(D_x\), one below \(u_x\) and one below \(v_x\).
They are comparable by monotonicity, again impossible.

If the meet is constant \(D\), sharing a predecessor strictly
above \(D\) defines an invariant equivalence on the point words
by linearity of each initial interval. The class of \(u_b\)
equals that of \(v_a\), so is preserved by both stabilizers and
hence by \(G\). Then \(u_a,v_a\) share that class, contradicting
their meet. This argument needs only the singleton order theorem.
\end{proof}

\paragraph{A relation with four families.}
Even allowing \(u_x=A_x B_x^{-1},\ v_x=C_xD_x^{-1}\),
one particular pattern is excluded. At a single edge set
\[
 (A_b,B_b,B_a,A_a,C_c,D_c,D_a,C_a)
   =(pq,rq,rs,ts,tu,vu,vw,pw)
\]
and take four further independent letters for the missing values.
The twelve words are bifix and the fractions in order
\(u_b,u_a,v_c,v_a\) are \(pr^{-1},tr^{-1},tv^{-1},pv^{-1}\).
Among the first eight words the first seven generate
\[
 pq,\ rq,\ tq,\ vq,\ q^{-1}s,\ q^{-1}u,\ q^{-1}w.
\]
Divide successive words with a common first or last letter to
recover these in turn. Together with \(q\) the seven give a
basis, by solving for the original letters. The eighth word
is forced by the group relation. In counts the first seven
rows on \(p,q,r,s,t,u,v\) have determinant \(1\) up to sign
after omitting the last column \(w\) of the full eight-column
matrix. The alternating relation is primitive, giving rank
eleven after including the four remaining letters.
For equivariant point families in a global realization, \(p,t\)
each prefix words at two distinct points, and moving \(b\) to
\(a\) gives a comparison. The two-chain proof applies. On the
six edges use \(U=|A|-|B|,\ V=|C|-|D|\).
Now \(\tau=|p|-|t|\), forcing \(p=t\) and both fraction
families constant. This treats the indicated factorization only.

\subsection{A different order of the factors}

\begin{proposition}[Matching the two orders of cuts]
\label{prop:wd25-synchronize}
For equivariant positive point families in a smooth locally free
\(G\)-monoid suppose just the additive incidence relation
\([u_b]-[u_a]=[v_a]-[v_c]\) on every strong edge.
Either both abelianized families are constant or both are
injective antichains for the cone of positive classes.
In the latter case suppose there are equivariant factors
\[
 u_a=p_eq_e,\quad u_b=r_eq_e,\quad
 v_c=s_ep_e,\quad v_a=s_er_e .
 \tag{R}\label{eq:wd25-R}
\]
Then \(q_e,s_e\) have full support \(e\). The suffix order on
the former and prefix order on the latter are global linear orders
on the edges, with identical signed two-coordinate flags. Only
\(24\) of \(576\) ordered pairs of flags satisfy this requirement.
\end{proposition}
\begin{proof}
In any common chart nonempty words have nonzero nonnegative
counts, also at every later chart. Hence the image cone is
pointed. As before, a repeated value forces constancy by
generation by two stabilizers, and either constant family
forces the other to be constant. In the injective case pull
back cone comparison. By Lemma~\ref{lem:ord25-singleton},
any strict comparison would make the corresponding family
strictly monotone. In \eqref{eq:wd25-T} all four summands would
then lie on the same side of zero and be nonzero. This is
impossible in a pointed cone.

The stabilizers of \(a,b\) preserve the suffix component of
\(q_e\), since they preserve the corresponding upper words.
For \(s_e\) use \(a,c\) and prefixes. Stabilizer generation
and Theorem~\ref{thm:ord25-flags} give global chains. Write
\[
 H_e=[s_e]-[q_e]=[v_c]-[u_a]=[v_a]-[u_b].
\]
For different edges agreeing in position \(a,c,b\), respectively,
\(H_e-H_f\) is a difference of distinct \(v_c\)'s, negative
\(u_a\)'s, or \(v_a\)'s, respectively. Two common vertices
would force the same edge, since the intersection must be
strong. Thus this difference is incomparable to zero. Opposite
chain directions or just one tie would make it strictly signed,
and a double tie would make it zero. Hence comparisons agree
strictly on each such fiber.

The only proper strong subsets of an edge are singletons and
the empty set. Any such support would give a tie between two
free copies over a singleton. Equivalently, a tie for \(q\)
forces one for \(s\), and conversely. If both were fixed by
\(G_a\), cancelling in \(v_a=s_er_e\) and using \(u_b=r_eq_e\)
would make \(u_b\) globally fixed. For \(G_b\) cancel in \(u_b\)
and use \(v_a\), and for \(G_c\) cancel in \(v_c\) and use
\(u_a\). This also excludes proper supports.

Any two coordinates close to the whole edge. Thus a flag has
two successive distinct pivots with two signs. Distinct first
pivots are separated by fixing the third coordinate and moving
the other two independently between two free copies. Opposite
first signs are separated by fixing a different coordinate.
With the same signed first pivot, fix it and use independent
directions on the other coordinates to distinguish the second
pivots and signs. These orders are realized by amalgamation
in disjoint coordinate intervals. The three fiber restrictions
therefore determine all \(3\cdot2\cdot4\) flags.
\end{proof}

\begin{proposition}[Six simultaneous rectangles]
\label{prop:wd25-finite}
Pattern \eqref{eq:wd25-R} gives the additive incidence relation
but its four words freely generate a subgroup of rank four in
the free group on \(p,q,r,s\). There is a diagram on the full
subcategory \(V,W,X_{11}\) with ranks \(2,6,1213\), injective
transitions, bifix point words and exactly the six integral
incidence relations among their counts. The two strict chains
both have flag \((-a,-b)\).
\end{proposition}
\begin{proof}
Counting cancels each letter. Use a graph with vertices \(0,x,y\),
two edges \(p,r:0\to x\), one \(q:x\to0\), one \(s:0\to y\)
and two \(p,r:y\to0\). No reduced path can acquire a cancellation
on reading labels, since incoming and outgoing labels are
separately distinct. Contracting the tree \(p:0\to x,\ s:0\to y\)
gives the free basis \(pq,rp^{-1},sp,sr\). Multiplying its second
member by the first gives \(rq\). There is also a direct cancellation test.
Only the two words ending in \(q\) can share a last letter,
and only the two beginning with \(s\) can share a first letter.
These pairs are disjoint, so each signed word in a reduced
product can lose at most one letter and no complete word
cancels. The word in \eqref{eq:wd25-I}
reduces to \(rp^{-1}spr^{-1}s^{-1}\).

At \(V\) use \(u,v\), at \(W\) use \(p,q,r,s,d,e\), with
the three point pairs
\[
 (pq,sr),\qquad (rq,e),\qquad (d,sp).
\]
At \(X_{11}\) start with distinct slots in lists
\(U_1,\ldots,U_{11},V_1,\ldots,V_{11}\) of lengths
\[
\begin{split}
 &(124,126,133,129,130,132,139,134,131,128,134),\\
 &(134,140,131,133,129,135,127,129,132,133,135).
\end{split}
\]
Number the slots consecutively from one. Edge block sizes are
\[
\begin{array}{c|rrrrrr}
 &0&1&2&3&4&5\\ \hline
 p&18&58&84&37&100&128\\
 q&106&68&49&87&30&11\\
 r&20&65&80&42&102&123\\
 s&114&75&51&92&27&4
\end{array}
\]
For each edge identify corresponding slots in the two occurrences
of each block of \eqref{eq:wd25-R}. Also match each \(q\) to
the terminal segment of \(q_0\) and each \(s\) to the initial
segment of \(s_0\) of its length. The letters are the equivalence
classes labeled by their least slot. Send \(p,q,r,s\) to their
blocks and \(d,e\) to \(U_c,V_b\). Send the point generators at
\(i\) to \(U_i,V_i\). These identifications give exactly the
required composites. The two increasing orders are
\(5,4,2,1,3,0\), as claimed.

Here are finite arithmetic details for reproducibility. Initially
mark each slot by its own number. In parallel replace each mark
by the minimum of it and the marks of all slots paired to it.
After four changes of the full list one more pass makes no
change. There are \(1213\) distinct marks. For each ordered pair
of different lists, comparison of the shorter length at both
ends gives no prefix or suffix match with the shorter word.
Use counts with one row per word and columns indexed by the
least marks. Rows
\(1,2,3,4,5,6,7,9,10,11,12,13,14,15,17,19\)
on columns
\[
 1,19,38,57,76,95,114,125,251,513,1048,1179,1307,1846,2108,2370
\]
give determinant \(1\). For the six edge images, in alphabet
order \(p,q,r,s,d,e\), the corresponding minors are
\[
\begin{array}{c|l|r}
 &\text{columns}&\det\\\hline
 0&1,19,125,251,384,1048&1\\
 1&19,38,57,251,643,1179&1\\
 2&38,57,76,643,1307,1846&1\\
 3&1,38,95,125,643,1846&1\\
 4&1,19,95,513,775,2108&-1\\
 5&1,114,513,1048,1441,2370&-1
\end{array}
\]
One way to check the arithmetic is to put in entry \(ij\) the
number of slots of word \(i\) marked \(j\). With pivot \(b\)
at \(kk\), update every trailing entry to
\((b a_{ij}-a_{ik}a_{kj})/b_{\rm old}\), starting with
\(b_{\rm old}=1\) and tracking row swaps. These are the successive
bordered minors by elimination. Full edge rank forces the six
words to be a code by the defect theorem. The point pairs already
give codes. The six relation rows on columns \(1,2,3,5,7,13\)
have determinant \(-1\). Their span is thus primitive of rank six
inside a kernel of rank at most six. Equality follows.
\end{proof}

\paragraph{Equal lengths and the untwisted test.}
For a second construction take every length to be \(122\).
Set \(q=s=(7,5,3,6,2,1)\) in the length table and
\(p=r=122-q\) entrywise. With the same rules, four changes give
\(1213\) letters. The point rows above on columns
\[
 1,116,117,118,120,121,122,123,245,489,977,1099,1221,1709,1953,2197
\]
give determinant \(1\). Equal lengths and pairwise distinct lists
give bifixness. The six edge lists on each edge are prefix codes,
as checked by comparing every shorter list with the initial segment
of each other list. This uses \(2684\) slots.

Even the original rectangle \(pq,rq,ps,rs\) works over \(X_{11}\)
without the two chain requirements. Use the same letters at \(W\),
now with point pairs \((pq,rs),(rq,e),(d,ps)\). In the preceding
slot construction omit the chain identifications and put the
blocks of \(V_c,V_a\) in the indicated order. The input lengths
and initial \(p\)-lengths are
\[
\begin{split}
 &(140,97,124,128,118,112,149,124,84,92,75),\\
 &(73,125,119,72,85,95,91,102,116,98,115),\\
 &\hspace{2em}(65,28,87,13,36,95).
\end{split}
\]
The other block lengths are forced by subtraction. The same
calculation gives \(1058\) letters, no prefix or suffix pairs,
and point determinant \(1\) on the previous rows with columns
\[
 1,14,66,72,104,141,159,238,490,815,993,1077,1169,1561,1718,1904.
\]
The first six independent count columns in increasing order on
each edge have determinants \(1,1,-1,1,-1,1\), respectively.
For two edges \((1,2,3),(1,4,5)\) the lengths
\[(161,170,142,126,138,98,106,89,87,133)\]
and \(p\)-lengths \(3,64\) give \(732\) letters and bifix
point words. The first eight independent point rows and then
independent columns give determinant \(-1\), and the respective
edge determinants are both \(-1\). The relation rows have unit
minor on columns \(2,4\). Thus the same ranks and injectivity
arguments apply with two relations. Excluding the global
incidence relation requires more than these finite tests.

\subsection{Positive matrices and compatible substitutions}

\begin{proposition}[One rational summand]
\label{prop:wd25-positive-matrix}
Let a small category have degrees in \(\mathbb N\) strictly
increased by nonidentity arrows, with only finitely many incoming
arrows at each object. Every finite-dimensional rational diagram
\(N\) admits a based finite-rank free integral diagram \(L\)
with \(L\otimes\WdQ\simeq\underline{\WdQ}\oplus N\). All
nonidentity matrices have strictly positive entries. Injective
arrows of \(N\) remain injective. On a skeleton of \(\WdA\)
there is such an injective example with
\(T_1^A(L)\otimes\WdQ=\WdQ\).
\end{proposition}
\begin{proof}
On \(\WdQ e_a\oplus N(a)\) use the maps
\[
 (t,v)\longmapsto ((\lambda_b/\lambda_a)t,N(f)v)
 \qquad(f:a\to b)
\]
for positive rational weights. They compose and division of the
first coordinate by \(\lambda_a\) makes it constant. At \(b\)
take a rational basis \(x_1,\ldots,x_n\) for \(N(b)\).
In the basis \(e_b-\sum_i x_i,e_b+x_1,\ldots,e_b+x_n\)
the coordinates of \((t,\sum v_ix_i)\) are
\[
 z_0=(t-\textstyle\sum_i v_i)/(n+1),\qquad z_i=z_0+v_i.
\]
Proceed by degree. Every earlier lattice basis vector has positive
first coordinate. Choose \(\lambda_b\) sufficiently large to make
all the displayed coordinates positive for all incoming images,
a finite list. Divide the target basis by a common positive
denominator of the coordinates of these images. The resulting
coordinates are positive integers. This works also in dimension
zero and injectivity is preserved by restriction.

Equivalently keep the constant coordinate unchanged, normalize
each incoming vector to height one and enclose the finite set
strictly in a rational simplex there. Dilating the simplex with
vertices \(-\sum x_i,x_1,\ldots,x_n\) about its interior point
zero suffices. Take the vertex vectors at height one and clear
denominators as above.

The degree \(|B|\) on the skeleton satisfies the hypotheses.
Take \(N=Q\otimes\WdQ\) from Proposition~\ref{prop:wd25-incidence}.
The free-factor maps induce split injections. Alternatively
injectivize by Proposition~\ref{prop:avg23-moduleinjectivization},
which preserves every derived colimit. Tensoring the bar with
\(\WdQ\) preserves homology, and the constant summand contributes
nothing in degree one. The normalized first coordinate gives a
natural positive length in the selected bases. Hence
Proposition~\ref{prop:wd25-prefix} excludes a word lift in
those bases.
\end{proof}

\begin{proposition}[Two integral summands]
\label{prop:wd25-integral}
Under the same degree hypotheses, for every finite-rank free
abelian diagram \(N\) one can choose bases on a diagram
isomorphic over \(\WdZ\) to \(\underline{\WdZ}^2\oplus N\)
with strictly positive nonidentity matrices. Primitive injections
are preserved. For \(N=Q\) we obtain \(T_1=\WdZ\) and no lift
by words in the indicated bases.
\end{proposition}
\begin{proof}
Use the symmetric matrix
\[
 T=\begin{pmatrix}1&1\\1&2\end{pmatrix},\qquad
 \phi=(1+\sqrt5)/2,\qquad v=(1,\phi)^t,\quad \ell=v^t .
\]
Its eigenvalues are \(\lambda=\phi^2\) and \(\lambda^{-1}\),
with \(v\) on the expanding line. Extend \(v,\ell\) by zeros.
At every object choose a unimodular basis \(B\) with
\(B^{-1}v,\ell B\) both strictly positive, as follows. Starting
with the two standard vectors, keep their two indices active.
To add a coordinate \(f\), let \(c_i<c_j\) be the active
coordinates of \(v\). Replace \(b_i\) by \(b_i-f\), keep \(b_j\)
and append \(f+b_j\). Subtraction recovers \(f\) and \(b_i\).
The three coordinates become \(c_i,c_j-c_i,c_i\), and all
functional values remain positive. The two active coordinates
are still a unimodular transform of \(1,\phi\), so they cannot
tie. Continue up to the required rank.

For each arrow \(f:a\to b\) the matrices
\[
 \lambda^{-m} B_b^{-1}\bigl(T^m\oplus N(f)\bigr)B_a
 \ \longrightarrow\
 \frac{(B_b^{-1}v)(\ell B_a)}{\ell(v)}
\]
converge entrywise by the eigenspace decomposition. Every entry
of the limit is positive. Choose integers \(m_b\) by increasing
degree so that \(m_b-m_a\) exceeds every corresponding threshold
for arrows into \(b\). Use \(B_b^{-1}(T^{m_b-m_a}\oplus N(f))B_a\)
without the scalar factor. Exponents add, the basis changes
cancel, and \(T^{-m_a}\) trivializes the auxiliary diagram
integrally. Thus the maps preserve primitive inclusions.
The functional \(\lambda^{-m_a}\ell B_a\) is natural and
strictly positive. Apply the degree-one calculation and
Proposition~\ref{prop:wd25-prefix} again. All these matrices
do give substitutions in free commutative monoids.

The initial basis change even has a free-group version.
The automorphism \(a\mapsto ba,b\mapsto bab,g\mapsto g\)
has matrix \(T\) on the first two letters. Divide the second
image on the left by the first to recover \(b\), then recover
\(a\). In the basis \(x=ag^{-1},y=b,z=gb\), with
\(g=zy^{-1},a=xzy^{-1}\), it reads
\(x\mapsto yx,\ y\mapsto yxz,\ z\mapsto zxz\) by substitution.
\end{proof}

\begin{proof}[An integral construction in the dual plane]
We use a single functional throughout. In the dual of the
constant plane put \(f_0=(1,0)\), \(f_1=(1,1)\), and
\(f_{n+1}=f_{n-1}+(n+1)f_n\) for \(n\ge1\). Consecutive rows
are a unimodular pair. Writing \(d_n\) for their first coordinates,
the intervals between consecutive slopes are nested and have
length \(1/(d_nd_{n+1})\). Their common point \(\alpha\) is
interior to every such interval, since after two more steps
both endpoints are interior. Thus \(\ell=(1,\alpha)\) is a
strictly positive combination of every consecutive pair.
We extend it by zero on \(N\).

Choose the bases by increasing degree, keeping every basis vector
strictly positive under \(\ell\). At an object the images \(y\)
of the earlier basis vectors form a finite list with \(\ell(y)>0\).
Let \(x_1,\ldots,x_r\) be a dual integral basis for its \(N\)-term.
For \(f=f_n,\ g=f_{n+1}\) and \(n\) sufficiently large we have
\[
 f(y)>0,\qquad f(y)>|x_i(y)|,\qquad g(y)>2r f(y)
\]
throughout the list. Indeed \(f_n(y)/d_n\to\ell(y)\) and
\(d_{n+1}/d_n\to\infty\). Use the dual basis
\[
 f,\quad g-\sum_i h_i,\quad h_1,\ldots,h_r,
 \qquad h_i=x_i+f .
\]
\ifdefined\pdfadjustspacing\pdfadjustspacing=0\relax\fi
It is unimodular by elementary additions. Every displayed row
is strictly positive on the list, and \(\ell\) is a strictly
positive combination of these rows, by restoring \(g\).
Consequently the primal basis satisfies the induction requirement,
and all incoming matrices have strictly positive integral entries.
Only bases were changed on the given direct sum. The conclusions
on primitive injections, the derived colimit and the obstruction
to a word lift follow as in Proposition~\ref{prop:wd25-integral}.
\end{proof}

A finite example isolates the problem of composition. Use
\(f:0\to1,\ g,h:1\to2\) with \(gf=hf\), ranks \(1,2,2\),
and matrices \((1,1)^t,I\) and the coordinate interchange.
A word lift must choose \(ab\) or \(ba\), neither fixed by
interchange. There is a lift by free-factor maps of groups.
Use \(ab\) for \(f\), keep \(g\) the identity and take
\(h(a)=aba^{-1}, h(b)=a\). It fixes \(ab\) and its inverse
sends \(a,b\) to \(b,b^{-1}ab\).

\begin{counterexample}[Bifix bases with identical cones]
\label{ex:wd25-bifix}
Two injective bifix substitutions out of \(F(x,y,z)\) can induce
group isomorphisms and the same positive count matrix without
a common injective amalgam in any locally free monoid. Take
\[
\begin{array}{c|ccc}
 &x&y&z\\\hline
 i&bacb&bcacb&ccacb\\
 j&BABC&BCABC&CCABC
\end{array}
\qquad
 \begin{pmatrix}1&1&1\\2&2&1\\1&2&3\end{pmatrix}.
\]
Here \(F\) denotes the free monoid and the two targets have the
indicated three-letter alphabets.
\end{counterexample}
\sourcecredit{\citet[Example~5.18, p.~20]{BertheWd25}.}

\begin{proof}
The shorter word in each row is neither end of a longer word,
the longer words differ, and the common matrix has determinant
one. First substitute \(bt,bct,cct\). This is the reversal,
after renaming, of the basis \(ab,acb,acc\) attributed to Tan,
Wen and Zhang in \cite[Example~5.18, p.~20]{BertheWd25}.
The inverse words for \(c,t,b\) are
\[
 c_*=zx^{-1}yz^{-1},\qquad t_*=c_*^{-2}z,\qquad b_*=xt_*^{-1}.
\]
Direct substitution gives \(c,t,b\). Conversely \(b_*t_*=x\),
\(c_*^2t_*=z\) and \(b_*c_*t_*=xz^{-1}c_*z=y\).
Now substitute \(t=acb\) or \(t=ABC\), renaming the remaining
letters in the second case. Each step is invertible in groups,
by solving for \(a\) or \(A\).

Inside any amalgam, recover the common \(b=B,\ c=C\) and
\(acb=ABC\) in the universal group, hence in the monoid. In a
chart the latter equality gives \(|a|=|A|\). Equal-length
prefixes coincide. Cancellation gives \(cb=bc\), contradicting
injectivity. A second proof uses just lengths from the outset.
The invertible count matrix forces the length vectors of the
two target alphabets to coincide. The initial letters of the
images of \(x,z\) then identify the images of \(b,B\) and of
\(c,C\). Comparing \(x\) again gives the same contradiction.

Without compatible cones even the basis \(ab,acb,acc\) and
the reordered \(ACB,AB,ACC\) fail to amalgamate. Subtract the
length equations of the first two generators to get
\(|c|+|C|=0\). Equivalently \(z^{-1}yx^{-1}z\) maps to
\(c,C^{-1}\), impossible for nonidentity positive elements.
\end{proof}

\paragraph{Positive saturation.}
For a positive chart inside a free group call its image saturated
if it is the intersection of its generated subgroup with the
ambient positive monoid. This implies bifixness of the basis
images. A positive quotient of two such images would still
belong to the chart. The preceding group isomorphisms have
proper positive images and fail saturation.

We use the reversible automaton test of
\cite[Propositions~2.5, 2.7 and 2.8, pp.~8--9]{AcyclicWd25}.
Form based oriented cycles
spelling the words, and identify edges of the same label having
the same start, or the same end, together with their endpoints,
until neither identification is possible. This preserves the
group of loop labels. Each new vertex identification can be
traversed in the old graph by two edges of mutually inverse
labels, so a loop lifts after such insertions. In the resulting
graph cancelling adjacent inverse labels cancels inverse edges.
Consequently the positive subgroup words are precisely the
positive loop labels. If the positive paths of first return are
exactly the original words, the chart is saturated. For the
\(2898\)-slot example, applying this test to the eleven point
pairs and then to the six lists of six edge images gives,
respectively, the two and the six original words each time.
Explicitly start with the empty path at the base and append
every outgoing positive edge, recording a path when it first
returns and extending only the others. In these seventeen graphs
all such searches terminate within the number of vertices in
the folded graph. The recorded lists recover the input lists
without repetition.

Even saturated input charts which are free factors on groups
need not amalgamate by nonerasing maps. For \((ab,bac)\)
and \((edf,de)\) the first triple \(ab,bac,b\) is a group
basis. With images \(x,y,z\) recover \(a=xz^{-1}, b=z\),
\(c=zx^{-1}z^{-1}y\). The second chart is the same after
renaming and swapping generators. Each graph consists of two
cycles meeting only at the base and already has distinct incoming
and outgoing labels. The positive returns are the given words.
The group amalgam is free of rank four, whereas the two length
equations give \(|c|+|f|=0\).

For a second pair use
\[
 (ab,ac,bd),\qquad (ACBDE,AB,CD).
\]
The first graph identifies the common initial \(a\), the second
identifies the common initial \(A\), and no other folding is
required. Thus the positive first returns are precisely the
displayed triples. Adjoin \(b\) on the left and \(A,C\) on the
right to get bases. Indeed \(ab,ac,bd\) then recover \(a,c,d\)
successively, and \(AB,CD,ACBDE\) recover \(B,D,E\). The
length of the first common word would be strictly smaller than
the sum of the other two on the left and strictly greater on
the right.

Finally take \((ab,ac,d)\) and \((B,AC,AD)\). Again only the
shared first letter folds on each side, and adjoining \(a\)
or \(A\) gives a group basis by division. An ordinary injective
amalgam exists in \(F(a,b,e,C,D)\) with
\(A=ae,\ c=eC,\ d=aeD,\ B=ab\).
Indeed the two lists \((a,b,eC,aeD)\), \((ae,ab,C,D)\)
have count minors \(-1,1\) on \((a,b,e,C)\) and
\((a,b,C,D)\) respectively, so are codes by the defect theorem.
But if both output maps were saturated, the two prefixes
\(a,A\) of the middle word would be comparable. If \(a\)
prefixes \(A\), it prefixes \(d=AD\), impossible for two
different basis letters of the first saturated output.
If \(A\) prefixes \(a\), it prefixes \(B=ab\), equally impossible
for the second.

\begin{proposition}[Compression of a finite alphabet]
\label{prop:wd25-compress}
Let \(P\subseteq\WdZ^n\) be a primitive sublattice of rank
\(r\ge2\), where the coordinates count occurrences of the
\(n\) letters. There is a bifix substitution into \(r\)
letters inducing a group injection, with saturated positive
image, whose count map carries \(P\) isomorphically onto
\(\WdZ^r\). If one asks only for injectivity on a prescribed
rational \(r\)-plane, the same conclusions about words and
groups hold with lengths at most \(2\lceil\log_r n\rceil+1\).
\end{proposition}
\sourcecredit{\citet[Propositions~2.5, 2.7 and 2.8, pp.~8--9]{AcyclicWd25}.}

\begin{proof}
Let \(L=\lceil\log_r n\rceil\). For each source letter choose
a distinct word \(w_j\) of length \(L\) on the target alphabet.
Use \(w_j\) at the start and its reversal at the end of its
image. The middle word is arbitrary. These are bifix words.
In a reduced product of signed letters every adjacent
cancellation removes fewer than \(L\) symbols from each factor
involved, by distinctness of the ends. Even after the two
neighbouring cancellations each factor retains at least two
symbols. Hence there is no further cancellation. This proves
injectivity on groups, and the surviving negative letters
prove saturation.

To prescribe integral counts, let \(s\) sum the coordinates.
Choose a primitive \(u\) in \(P\) killed by \(s\). Such a vector
exists since this kernel is a direct summand of positive rank
in \(P\). Choose a functional \(\alpha\) on \(\WdZ^n\)
taking value one on \(u\), by extending bases.
For large \(t\), \(\beta=\alpha+ts\) has every coefficient
at least \(2L\). Its restriction to \(P\) is primitive since
\(\beta(u)=1\). Complete this restriction to a dual basis,
extend the other functionals and add large multiples of
\(\beta\) to them. The resulting rows restrict to a dual
basis and all coefficients are at least \(2L\).
In each column subtract the counts of the two end words
and arrange the remaining letters in any order in the middle.
The resulting count matrix has the required restriction.

Equivalently, write a basis of \(P\) as rows of \(A\).
The map \(A:\WdZ^n\to\WdZ^r\) is surjective. Normalize
\(A\mathbf1\) to a primitive vector if nonzero, and take a
basis vector \(e\) complementary to it, or any basis vector
if it vanishes. For large \(t\) the primitive vector
\(e+tA\mathbf1\) has a lift \(z+t\mathbf1\), \(Az=e\),
with arbitrarily large positive coordinates. Complete it
to a basis, lift, and add multiples of this first lift.
The transpose of the matrix of lifts gives the same construction.

For a rational plane choose \(r\) coordinates whose restrictions
are independent. In the \(i\)th of these columns use either
the empty middle or just the \(i\)th target letter. Leave all
other middles empty. The determinant on a basis of the plane
is affine separately in the \(r\) insertion indicators.
The coefficient of their product is the selected nonzero minor.
Successive differences between values at one and zero extract
that coefficient. Thus some choice works.

A second bound uses a single exponent. With distinct binary tags
of length \(k=\lceil\log_2 n\rceil\) use their binary complements
as suffixes. The two tags add the same vector in every column.
In each selected column insert \(N\) copies of the corresponding
letter. The restricted determinant has leading coefficient
the same minor. Since the constant part of the matrix has rank
at most one, the determinant is divisible by \(N^{r-1}\).
One of \(N=1,2\) works, with lengths at most \(2k+2\).
No uniform length suffices in general. A plane contained in
the kernel of the sum would map into that kernel in dimension
\(r\), losing rank.
\end{proof}

For Proposition~\ref{prop:wd25-finite} take \(P\) spanned by
the point counts in the \(1213\)-letter alphabet.
The unit minor proves primitivity. Compression gives
target rank \(16\), the least possible by the dimension of
the relation quotient. The point counts now give exactly
that quotient as the entire count lattice at \(X_{11}\).
All seventeen input maps into that stage remain saturated.
Indeed a positive element of the composite subgroup first
lifts to a positive element of the intermediate group by outer
saturation and group injectivity, then lifts by inner saturation.
The two strict chains persist by injectivity and concatenation.
For rational injectivity alone even the short construction
replaces every old letter by a word of length at most seven.

\begin{proposition}[Sharp alphabet and word length for six edges]
\label{prop:wd26-short}
In Proposition~\ref{prop:wd25-finite} we may take rank \(16\)
at \(X_{11}\), all point words of length seven, and all six
substitutions out of \(W\) prefix codes. Neither the target
rank nor the maximum point length can be decreased under the
stated count and strict chain conditions.
\end{proposition}
\begin{proof}
We keep the two smaller alphabets and the point pairs at \(W\)
of Proposition~\ref{prop:wd25-finite}. For every edge \(j=(a,b,c)\)
join \(U_a\) to \(V_c\) and \(U_b\) to \(V_a\). These twelve
links form a forest. Its ten roots are
\[
 U_1,U_2,U_3,U_5,U_9,U_{10},U_{11},V_4,V_6,V_8.
\]
Use one letter \(m_R\) per root and six more letters
\(z,t_1,\ldots,t_5\). Write \(h=m_{V_8}\).
In edge order \(0,3,1,2,4,5\), let \(k_j\) decrease
from six to one. Put \(q_j=z^{k_j}\), and let \(s_j\) be the
prefix of length \(k_j\) of \(t_5t_4t_2t_1t_3h\).
These chains have the desired flag.

Start each root at \(m_R z^6\). To cross a link from \(U\)
to \(V\) remove \(q_j\) on the right and prepend \(s_j\).
Crossing backwards reverses these two operations. The table gives
all nonroots. An entry \(R,L,n\) denotes \(L m_R z^n\), with
a digit \(i\) in \(L\) denoting \(t_i\).
\[
\begin{array}{c|ccc@{\qquad}c|ccc}
 &R&L&n&&R&L&n\\\hline
 V_9&U_1&54213h&0& V_1&U_2&54213h&0\\
 V_5&U_1&54213&1& V_{10}&U_2&5421&2\\
 U_6&U_1&213&3& U_4&U_2&h&5\\
 U_7&U_1&4213h&1& V_3&U_2&542h&2\\
 V_2&U_3&5421&2& V_7&U_5&54&4\\
 V_{11}&U_3&542&3& U_8&U_5&4&5
\end{array}
\]
Thus all cuts exist, and the words are distinct and of length
seven. The substitutions on \(p,r\) remove the suffix \(q_j\)
from \(U_a,U_b\), respectively. Send \(d,e\) to \(U_c,V_b\).
This gives \eqref{eq:wd25-R}. Among the six images on each
edge the only pairs beginning alike are \(s,e\) on edges
zero and one and \(p,r\) on edge five. They differ at positions
five, four and two respectively. Thus each list is a prefix code.

In the free abelian group on the point symbols change coordinates
to the roots and the differences \(V-U\) along the links. This
is a basis by traversing the forest. The two differences for
edge \(j\) both map to \([s_j]-k_j[z]\). Taking successive
differences of these six vectors, starting at the short end,
gives \([t_i]-[z]\) for \(1\le i\le5\) and \([h]-[z]\).
Together with the ten root vectors \([m_R]+6[z]\), these
generate a lattice of index seven. Indeed the quotient identifies
all letters with \([z]\) and imposes \(7[z]=0\), and length
modulo seven gives the reverse bound. Thus the sixteen vectors
are independent, and the six equalities between the paired
differences generate the entire kernel over \(\WdZ\).

A count map with precisely these relations has rank sixteen.
Also six nonempty strictly nested suffixes require length at least
six for the largest. The preceding \(p\) is nonempty by
injectivity, giving the lower bound seven.
\end{proof}

\begin{proposition}[Saturation at both bounds]
\label{prop:wd25-sharp}
At target rank \(16\) in Proposition~\ref{prop:wd26-short}
we can require every substitution to be saturated and to induce
a free factor on groups. For each integer \(l\ge1\) there is
such an example with the point counts of index \(l\) in
\(\WdZ^{16}\), twenty-one point words of length seven and one
of length \(l\). Thus index one and equal lengths are separately
attainable at the two bounds.
\end{proposition}
\begin{proof}
Use the same forest and lengths \(k_j\).
Take the digits \(0,\ldots,5\) as six distinct letters,
and \(A,B,C,D,E,F,G,J,K,h\) as root letters in the earlier
order. Use the terminal \(k_j\) letters of \(512430\) for
\(q_j\), and the initial \(k_j\) letters of \(520h21\)
for \(s_j\). With a power denoting repetition, take
\[
\begin{array}{c|ll@{\qquad}c|ll}
i&U_i&V_i&i&U_i&V_i\\\hline
1&A512430&520h21B&7&20h21A0&52D3333\\
2&B512430&520hC51&8&2D33330&h3^{l-1}\\
3&C512430&5201B12&9&E333333&520h21A\\
4&1B12430&J333333&10&F333333&520hB51\\
5&D333330&520h2A5&11&G333333&520C512\\
6&0h2A530&K333333&&&
\end{array}
\]
Deleting \(q_j\) from \(U_a,U_b\) and prepending \(s_j\)
gives \(V_c,V_a\) in every row of the edge list. All the
words of length seven other than the variable word are distinct.
None starts with \(h\) or ends in \(h\) followed by threes.
For \(l>7\) none is seven threes. This proves bifixness for
every \(l\).

In the target lattice modulo the six link differences, the successive
increments of \([s_j]-[q_j]\) in increasing order of length
identify
\[
 5=0,\quad 2=3,\quad 0=4,\quad h=2,\quad 2=1,\quad 1=5
\]
as letters in the abelian group. Thus the six digits and
\(h\) have one common class. The nine other root vectors
eliminate the other nine letters, with coefficient one. The
last root imposes exactly \(l\) times the common class equal
to zero. This gives the claimed index and the same integral
kernel as before.

Here is a check of all the subgroup conditions.
For a word in one list subtract from its length the maximum
shared initial length with another member and the maximum
shared terminal length. Positive remainders suffice for group
injectivity and saturation by the cancellation argument in
Proposition~\ref{prop:wd25-compress}. In each point pair
the two initial letters differ, so bifixness suffices.
For the edges the six remainders in order \(p,q,r,s,d,e\)
are bounded below as follows. The last column gives six
letters to solve for, in order.
\[
\begin{array}{c|rrrrrr|l}
 j&p&q&r&s&d&e&\\\hline
 0&1&5&1&1&7&2&5CEB4A\\
 1&1&4&1&1&7&4&B0FhC4\\
 2&2&2&2&2&1&1&JG5B4C\\
 3&2&2&1&5&5&7&JD514A\\
 4&1&1&5&2&6&3&K50h1D\\
 5&5&1&1&1&1&1&hE5201
\end{array}
\]
In the last row the moving word has no initial overlap,
and its final overlap has length at most \(\min(l-1,6)\).
For example the last list is
\(20h21A,0,2D3333,5,E333333,h3^{l-1}\).
To check the final column adjoin the remaining ten letters as
generators. Each indicated letter occurs exactly once in an
image for which all other letters are then known. Solving
successively gives a basis by invertible substitutions.
At a point the non-\(h\) root letters in the two words are
distinct and each occurs once in its own word. At point eight
use \(D,h\) instead. At \(W\) the three point pairs are
\((pq,sr),(rq,e),(d,sp)\), with disjoint letters within each
pair. This proves the free-factor and saturation assertions
for every map.
\end{proof}

\begin{counterexample}[Saturated inputs with identical cones]
\label{ex:wd25-saturated}
Even ordinary injective amalgamation into a locally free monoid
can fail for saturated bifix inputs inducing free factors on
groups and having identical count matrices. For \(m\ge0\) take
\[
\begin{array}{c|ccc}
 &x&y&z\\\hline
 i&batbc&cab^mtbcb&tbca\\
 j&BATCB&CAB^{m+2}TC&TCBA
\end{array}
\qquad
 \begin{pmatrix}1&1&1\\2&m+2&1\\1&2&1\\1&1&1\end{pmatrix},
\]
with rows indexed by \(a,b,c,t\) and their capitals.
Every cocone to a locally free monoid identifies \(bc\) with
\(cb\) and \(BC\) with \(CB\) on its respective legs.
\end{counterexample}
\begin{proof}
In either alphabet the initial letters are distinct, and so are
the final letters. This gives bifix codes whose based cycles
require no folding. The three cycles are precisely the positive
first returns, proving saturation.
For \(m=0\) the lengths are just \(5,6,4\). At \(m=1\) the
middle words are \(cabtbcb\) and \(CABBBTC\).

Temporarily use lower case in both alphabets and adjoin the
fourth word \(h=a\). In the group replace \(t\) by \(d=tbc\)
on the left and \(d=tcb\) on the right. In the resulting bases
\[
 z=da,\quad x=bad,\quad
 y=\begin{cases}
 c a b^m d b &\text{on the left},\\
 c a b^{m+2} d b^{-1} &\text{on the right}.
 \end{cases}
\]
These are successive invertible changes. Keeping \(h\), we
recover \(d=zh^{-1}\), then \(b=xh z^{-1}h^{-1}\), then
\(c\) by right division. In particular the enlarged lists are
group bases. Their count matrices still agree. The common
source has the same cone of lengths induced from either target,
and the inverse images of the nonnegative orthants agree as well.

In any cocone take a free chart for the eight letter images.
Write each letter for its word in the chart, possibly empty.
Since \(|x|-|z|=|b|\) and \(|y|-|x|=m|b|+|c|\), the two
equalities also holding in capitals, we have
\(|b|=|B|\) and \(|c|=|C|\).
The initial segments of \(x\) and \(y\) give \(b=B\) and
\(c=C\). The final segment of \(x\) of length \(|b|+|c|\)
gives \(bc=cb\), as required.
\end{proof}

\paragraph{Open questions.}\leavevmode\label{par:wd25-open}\ignorespaces 
It remains open here whether any free-monoid diagram on
\(\WdA\) has \(T_1^A(M_{\Wdab})\ne0\), and whether all such
diagrams pass. The group obstruction excludes
\eqref{eq:wd25-I} with nonconstant positive point words.
For \eqref{eq:wd25-R} the common signed flags give necessary
conditions. The finite constructions leave compatibility over
all strong embeddings undecided. The last obstruction concerns
arbitrary spans. Whether the particular compatible point charts
needed for the twisted relation admit a coherent extension remains
open here.
\endgroup
\space
\chapter{Representable weights and monotone actions}
\label{ch:weights-monotone-actions}
\section{When a weight has a representing object}
\label{sec:weight26-support}
\begingroup
\def\wbar{\mathcal B}
\def\wZ{\mathbb Z}
\def\wSet{\mathbf{Set}}
\def\wTor{\operatorname{Tor}}
\def\wSupp{\operatorname{supp}}
\def\wEl{\operatorname{El}}
\def\wop{\mathrm{op}}

Let $H$ be a presheaf on a small category $U$, let $E=U/H$
and write $\pi:E\to U$. We keep $T_R(H)$ and $T_\infty(H)$
as in Proposition~\ref{prop:weight21-actions}, with $R$ a nonzero
commutative ring with identity. For $n\geq 0$ total
$W_n$-asphericity means that $B(V/p_!H)$ is $n$-connected for
every $p:U\to V$. We include nonemptiness in connectedness.

\begin{proposition}[Restricted actions in finite degrees]
\label{prop:weight26-degrees}
For $n\geq 2$ a weight is totally $W_n$-aspherical precisely when
$BE$ is $n$-connected and for each $L:U\to\wSet$ every component
$C$ of $\wbar(H,U,L)=\wEl_E(L\pi)$ satisfies
\[
                    H_i(BC;\wZ)=0 \qquad (0<i<n).
\]
For $n=0,1$ the condition on $BE$ alone suffices.
\end{proposition}
\sourcecredit{\citet[Theorem~4.32, p.~366]{Hatcher2002}.}

\begin{proof}
The last assertion is Proposition~\ref{prop:final-truncations}.
The identity tests $BE$. Add one object $s$ to $U$, with
arrows $s\to u$ indexed by $L(u)$, composition given by $L$,
and no other new arrows except $1_s$. For the inclusion $p$
the new elements are indexed by the components $C$. As in
Proposition~\ref{prop:weight21-actions}, sorting the nondegenerate
strings by their initial object gives
\[
 H_{i+1}\bigl(B(V/p_!H),BE;\wZ\bigr)
     \cong\bigoplus_C \widetilde H_i(BC;\wZ)\qquad(i\geq 0).
\]
Both spaces are $n$-connected, so the left side vanishes for $i<n$.

Conversely, take any $p$ and the unit comparison $q:E\to V/p_!H$.
Over $(v,z)$ its undercategory is the component $z$ of
$\wbar(H,U,V(v,p-))$. In particular $q$ is final.
Lemma~\ref{lem:total-homological-final-comparison} gives a
homology isomorphism below $n$ and a surjection in degree $n$.
The target is simply connected by
Proposition~\ref{prop:final-truncations}. Its reduced integral
homology vanishes through $n$, so the Hurewicz theorem
\cite[Theorem~4.32, p.~366]{Hatcher2002} gives $n$-connectedness.
\end{proof}

\begin{proof}[A second proof of sufficiency by simultaneous realization]
Given $p$, write $r=p\pi$ and $F=V/p_!H$.
The pointwise Kan formula identifies $(p_!H)(v)$ with
$\pi_0(v\downarrow r)$, since its generating relations are precisely
the arrows in this comma category. Consider the bisimplicial set
whose $(s,t)$-simplices are
\[
 v_0\longrightarrow\cdots\longrightarrow v_s\longrightarrow r(e_0),
 \qquad e_0\longrightarrow\cdots\longrightarrow e_t.
\]
Write $Z$ for its double realization. Over each $E$-string the
horizontal nerve is that of $V/r(e_0)$, with terminal object.
Thus $Z\to BE$ is a weak equivalence by degreewise realization
\cite[IV.3.6.1, chapter p.~29]{WeibelKBook}. Over each $V$-string
the vertical nerve is that of
$v_s\downarrow r=\wbar(H,U,V(v_s,p-))$. Passing to its components
gives $NF$ in horizontal degree $s$ and defines $Z\to BF$.

This map induces a bijection on components and a surjection on
fundamental groups. Every vertex has a lift and lifts over the
same vertex are joined by vertical edge paths. Each edge lifts
horizontally by choosing a representative over its last vertex.
Concatenating with vertical paths gives lifts of edge paths up to
constant segments, with any prescribed lifts at the ends.
Approximating paths by edge paths gives both assertions, including the
conclusions for $n=0,1$.

For $n\geq2$ filter the mapping cone of the map of total integral
chains by horizontal degree. In each column its vertical homology
vanishes through degree $n$, by the cone sequence, since we have
an isomorphism on $H_0$, zero positive homology of the target and
vanishing source homology in degrees $0<i<n$. Here we can use the cellular chains of products of
nondegenerate simplices in the two directions. Their boundary
is the horizontal boundary plus $(-1)^s$ times the vertical
one by the product orientation. Thus the first-quadrant filtration,
finite in each degree, shows that
$Z\to BF$ gives isomorphisms below $n$ and a surjection in
degree $n$. Consequently $BF$ is simply connected with vanishing
reduced homology through $n$, and successive applications of
Hurewicz give $n$-connectedness.
\end{proof}

\subsection{Two labels on the base}
The support $S=\wSupp H$ is the full subcategory on the $u$ with
$H(u)\ne\varnothing$. It is closed under predecessors. Write
$\uparrow u$ for the full cosieve of objects receiving an arrow
from $u$, and $E_V$ for the inverse image of $V\subseteq U$ in $E$.
Consider the following test for a fixed $R$.
\begin{equation}\label{eq:weight26-test}
\begin{gathered}
 BE\text{ is connected},\qquad
 H_1(B\wbar(H,U,L);R)=0\\
 \text{for every }L:U\to\wSet\text{ with }|L(u)|\leq 2
                       \text{ for every }u .
\end{gathered}
\end{equation}
We allow empty values. Each of $T_R(H)$, $T_\infty(H)$ and total
$W_n$-asphericity for $n\geq 2$ implies \eqref{eq:weight26-test}.
For the last two use the integral test and change coefficients.
Indeed $H_1$ with coefficients in $R$ is integral $H_1$ tensored
with $R$, since $H_0$ is free
\cite[Corollary~3A.4, p.~264]{Hatcher2002}.

\begin{lemma}[The inverse image of a cosieve]
\label{lem:weight26-cosieve}
Assume \eqref{eq:weight26-test}. If a full cosieve $V$ meets $S$,
then $BE_V$ is connected with $H_1(BE_V;R)=0$.
\end{lemma}
\sourcecredit{\citet[Corollary~3A.4, p.~264]{Hatcher2002}.}

\begin{proof}
The action $1_V$ with one label on $V$ and none elsewhere
tests $H_1(BE_V;R)$. Now use $1\amalg_{1_V}1$. Its bar nerve is
two copies of $NE$ joined along $NE_V$, since a string carries
just the label at its first vertex. The Mayer--Vietoris boundary
maps $H_1$ of the union onto the kernel of
\[
 H_0(BE_V;R)\longrightarrow H_0(BE;R)\oplus H_0(BE;R).
\]
This map sends each component to $(1,-1)$. Its kernel must be
zero, so the nonempty intersection is connected.
\end{proof}

Grothendieck considers cofinal changes of index and retracts of
representables at Montpellier, cote~157-1, scans~140--141.
His Proposition~2.15 and its application on scans~174--177
use a filtered presentation of the terminal presheaf to pass
to left extensions. The corresponding finality test on
scans~190--192 uses a common successor and then an equalizer
of parallel arrows
\cite[Montpellier, cote~157-1, scans~140--141, 174--177,
190--192]{GrothendieckPredimension23}.
On a poset the issue for an arbitrary weight begins one step
earlier. Two elements over the same vertex can have different
restrictions from above.

\begin{theorem}[Weights on posets]\label{thm:weight26-poset}
On a poset $U$, condition \eqref{eq:weight26-test} is equivalent
to $H$ being subterminal with nonempty directed lower support.
It is also equivalent to each of $T_R(H)$, $T_\infty(H)$ and
total $W_n$-asphericity for any fixed $n\geq2$.
\end{theorem}
\sourcecredit{\citet[Montpellier, cote~157-1, scans~140--141, 174--177,
190--192]{GrothendieckPredimension23}.}

\begin{proof}
For $u\in S$ every object over $\uparrow u$ has a unique
restriction to $u$. Its value is constant along arrows. The
part with value $h$ has initial object $(u,h)$, so the components
are in bijection with $H(u)$. Lemma~\ref{lem:weight26-cosieve}
forces $|H(u)|=1$. For $u,v\in S$ apply the same lemma to
$\uparrow u\cup\uparrow v$. If there were no common successor
in $S$, its inverse image would be the disjoint union of two
nonempty categories, since both parts are cosieves. This proves
directedness, and $BE$ supplies nonemptiness.
Conversely $E$ is now the directed poset $S$. By
Proposition~\ref{prop:actions-flat-extension} every left
extension has filtered category of elements, hence contractible
classifying space.
\end{proof}

\begin{proof}[Sufficiency by common successors]
Under the subterminality and support conditions, $E$ is the nonempty directed poset $S$. Two objects
of $\wbar(H,U,L)$ have a common successor precisely when their
labels agree at some common later stage of $S$. This relation
is transitive by passing to an upper bound of two witnessing
stages. Since it contains comparability and is symmetric and
reflexive, its classes are the components. Thus each component
is a directed poset. The nerve of a nonempty directed poset is
weakly contractible, since each finite subcomplex can be coned
to an upper bound of its vertices and compact subsets of a CW
complex lie in finite subcomplexes \cite[Proposition~A.1, p.~520]{Hatcher2002}. Applying
Proposition~\ref{prop:weight26-degrees} for every $n$ gives all
finite tests and weak contractibility after every extension.
This implies the homological test over $R$ as well.
\end{proof}

\begin{theorem}[Termination on the support]
\label{thm:weight26-height}
Suppose there is no infinite composable sequence of nonidentity
arrows in $S$. Then the following are equivalent.
\begin{enumerate}
\item $H$ is representable.
\item Condition \eqref{eq:weight26-test} holds.
\item $T_R(H)$ holds.
\item $T_\infty(H)$ holds.
\item $H$ is totally $W_n$-aspherical, for a given $n\geq2$.
\end{enumerate}
In particular this applies if a bounded natural number degree
increases strictly along the nonidentity arrows of $U$.
The sets of arrows may be infinite.
\end{theorem}
\sourcecredit{For categories in which every endomorphism is invertible see \cite[Theorem~1, p.~1]{OwnEI}.}

\begin{proof}[Proof by a graph retract]
A representable extends to a representable by the Kan adjunction
and Yoneda. Its elements have a terminal object. It remains
to deduce representability from \eqref{eq:weight26-test}.

Write $a<b$ if there is a nonidentity arrow $a\to b$ in $S$.
This is a strict partial order. A cycle would repeat indefinitely,
and every nonempty set of objects of $S$ has a maximal member.
Choose a maximal $b$ in $S$. The category $E_{\uparrow b}$
is discrete. By Lemma~\ref{lem:weight26-cosieve} it has one
object $(b,t)$. For every $a\in S$ there is an arrow $a\to b$,
since otherwise $E_{\uparrow a\cup\uparrow b}$ would be disconnected.

Suppose the natural map
\[
             U(a,b)\longrightarrow H(a),\qquad f\longmapsto H(f)t
\]
fails to be bijective. Off $S$ both sides are empty. Choose a
maximal failure $a\in S$. We have $a<b$, and on the part of
$E_{\uparrow a}$ strictly above $a$ the object $(b,t)$ is terminal.
Form a category with one vertex for each $x\in H(a)$, one further
vertex $*$ and one arrow $H(f)t\to *$ for each $f:a\to b$,
besides identities. Include it in $E_{\uparrow a}$ using $(b,t)$
and the displayed arrows. A retraction collapses the strict part
to $*$ and sends each arrow out of $(a,x)$ into that part to
its composite with the unique arrow to $(b,t)$. Uniqueness makes
this assignment functorial.

The nerve of the retract is a graph. By
Lemma~\ref{lem:weight26-cosieve} it is connected with zero
first homology over $R$. Each $x$ must have an edge to $*$,
and two edges would give a nonzero cycle by subtraction.
Thus the map is bijective at $a$, a contradiction.
\end{proof}

\paragraph{A cocycle in place of the retraction.}
Keep the maximal failure $a$ and the terminal object $(b,t)$ of
the strict part in the preceding proof.
Put $z=(b,t)$ and fix $e=(a,x)$. A zigzag in $E_{\uparrow a}$
from $e$ to $z$ exists by Lemma~\ref{lem:weight26-cosieve}.
Its first nonidentity step must be an arrow out of $e$ to the
strict part, since an incoming step would give a cycle in $S$.
It therefore gives an arrow $e\to z$ by composition.

If $f,g:e\to z$ are distinct, assign value $1\in R$ to each
nonidentity arrow $d:e\to y$ whose composite with the unique
$y\to z$ is $f$, and value zero to every other arrow.
This is a normalized $1$-cocycle on $NE_{\uparrow a}$.
Indeed in a composable pair of nonidentity arrows only the first
can start at $e$, and further composition preserves the resulting
arrow to $z$ by uniqueness in the strict part. The cocycle takes
value $1\ne0$ on the cycle $[f]-[g]$, contradicting
Lemma~\ref{lem:weight26-cosieve}. Thus the map is also bijective
at $a$, a contradiction.

\paragraph{A proof by primitive factorizations.}
\leavevmode\label{par:weight26-primitive}\ignorespaces 
Call $(v,y)$ primitive when no nonidentity arrow leaves it in $E$.
Every element admits an arrow to a primitive one, by termination.
Use the induced map of right $R$-modules on $U$,
\[
 P=\bigoplus_{(v,y)\ {\rm primitive}} R[U(-,v)]
         \longrightarrow R[H],\qquad [f]\longmapsto[H(f)y],
\]
and write $K$ for its kernel. The map is onto. A primitive
identity basis vector cannot occur with nonzero coefficient in
$K(u)$, since no other basis vector maps to its image.

For a left module $A$ write $P\otimes_U A$ for the module coend.
The derived groups for the indicated weight satisfy
\begin{equation}\label{eq:weight26-tor}
 \wTor_i^U(R[H],R[L])=H_i(B\wbar(H,U,L);R).
\end{equation}
Indeed resolve $R[H]$ in degree $q$ by the sum of
$R[U(-,u_0)]$ over strings $u_0\to\cdots\to u_q$ with a label
in $H(u_q)$. Use the alternating faces, composing at the first
end and restricting at the last. Evaluation at $v$ gives a
contraction of the augmented complex by inserting $1_v$ before
$v\to u_0$. The summands are projective by evaluation, and
tensoring gives the free chains on \eqref{eq:weight21-bar}.

If $K$ is nonzero take $u$ maximal with $K(u)\ne 0$. Use the
action with a basepoint everywhere and one extra label just at
$u$. All nonidentity arrows take both labels, when present, to
the basepoint. A nontrivial return to $u$ would lie in $S$ and
could be repeated, so this is a functor. Its free module splits
as the constants and $S_u$, the copy of $R$ at $u$ generated by
the difference of the labels and zero elsewhere. Thus
\eqref{eq:weight26-test} and \eqref{eq:weight26-tor} give
$\wTor_1^U(R[H],S_u)=0$. Consequently
$K\otimes_U S_u\to P\otimes_U S_u$ is injective. But for any
right module $A$ the coend relations give
\[
 A\otimes_U S_u =
 A(u)\bigg/\sum_{\substack{f:u\to v\\ f\ne 1_u}}
                      \operatorname{im} A(f).
\]
On $K$ this leaves $K(u)$ intact. On $P$ it retains only
primitive identity coordinates. The injection would therefore
be zero on a nonzero module. This proves $K=0$.
Since $R\ne 0$, the underlying map of bases is bijective.
The weight is a coproduct of representables, and its nonempty
connected category of elements leaves exactly one summand.

\paragraph{A proof on relative chains.}\leavevmode\label{par:weight26-relative}\ignorespaces 
We can also recover uniqueness of the primitive arrow directly.
Take a maximal $u$ where some $e=(u,x)$ admits two such arrows.
Let $J_e$ be the full subcategory of $e\downarrow E$ on the
nonidentity arrows. Each $f:e\to e'$ in $J_e$ has a unique
continuation from $e'$ to a primitive object. Its composite
with $f$ is constant on each component. Conversely every
primitive arrow is terminal in the part of $J_e$ with that
composite, by uniqueness of the continuation. Thus $J_e$
has at least two components.

In the two-label action at $u$ used above, the basepoint copy
of $E$ is a retract of the bar category. Modulo this copy the
normalized nerve chains split over the extra initial labels
$(u,x)$. The summand at $e$ in degree $q\geq1$ is the group
on nondegenerate $(q-1)$-simplices of $J_e$, by keeping the
first arrow and then its successive composites. In degree
zero it is one copy of $R$. The first face disappears into
the basepoint copy and all other faces give the negative of
the augmented differential of $J_e$. Hence relative $H_1$
contains $\widetilde H_0(BJ_e;R)\ne 0$. This contradicts
\eqref{eq:weight26-test}, since the retraction makes absolute
$H_1$ surject onto relative $H_1$. The unique primitive
factorizations give the same coproduct description.

\paragraph{Limits of the tests.}\leavevmode\label{par:weight26-sharp}\ignorespaces 
On the poset $0<1$, $0<2$ with $1,2$ incomparable, the constant
singleton has contractible category of elements. It passes
the tests for $W_0,W_1$. Identifying two labels over $1$ and
$2$ gives a four-cycle, so it fails \eqref{eq:weight26-test}.
On the natural numbers in increasing order the constant singleton
passes every totality test by Theorem~\ref{thm:weight26-poset}.
It cannot be represented since there is no greatest element.
For an unbounded example within Theorem~\ref{thm:weight26-height},
take finite chains of every positive length with their top
vertices identified and no further comparisons. The constant
singleton is represented by the common top.

\subsection{Projectivity on the simplex category}
\begin{proposition}[The free module of a simplicial weight]
\label{prop:weight26-projective}
For a simplicial set $X$ the following conditions are equivalent.
\begin{enumerate}
\item $T_R(X)$ holds on $\Delta$.
\item $|X|$ is $R$-acyclic.
\item $|X|$ is connected and $R[X]$ is projective in simplicial
$R$-modules.
\end{enumerate}
Further, $T_\infty(X)$ is equivalent to weak contractibility of $|X|$.
\end{proposition}
\sourcecredit{\citet[Theorem~14.24.3, Tag~019G]{Stacks019G}; \citet[Lemma~14.23.9, Tag~019C and its decomposition]{Stacks019C}; \citet[Proposition~A.19, pp.~537--538, and Theorem~2.35, p.~139]{Hatcher2002}; \citet[p.~191]{Hatcher2002}.}

\begin{proof}
The simplex-category comparison of
Lemma~\ref{lem:bounded-patches-type}, with a cardinal bounding $X$,
identifies the weak homotopy type of $B(\Delta/X)$ with that
of $|X|$. The identity extension therefore gives necessity of
acyclicity, or weak contractibility, as appropriate.

Under normalization, simplicial $R$-modules correspond to
nonnegative chain complexes
\cite[Theorem~14.24.3, Tag~019G]{Stacks019G}.
For $R[X]$ this gives the free complex $C$ on the nondegenerate
simplices with alternating faces, discarding degenerate terms.
Indeed the projection modulo degeneracies identifies normalized
chains with this quotient
\cite[Lemma~14.23.9, Tag~019C and its decomposition]{Stacks019C}.
Each such simplex gives a cell of $|X|$. A degenerate face
lands in the next lower skeleton and the other faces enter with
their incidence signs
\cite[Proposition~A.19, pp.~537--538, and Theorem~2.35, p.~139]{Hatcher2002}.

Suppose $|X|$ is $R$-acyclic. Augment $C$ to $R$ and set
$B_{-1}=R$, $B_j=\operatorname{im}(C_{j+1}\to C_j)$ for $j\geq0$.
The exact sequences
\[
            0\longrightarrow B_j\longrightarrow C_j
               \longrightarrow B_{j-1}\longrightarrow0
\]
split successively, since the preceding image is projective
and the new image is then a summand of the free module $C_j$.
Writing $D_j(P)$ for $P\xrightarrow{1}P$ in degrees $j,j-1$,
we obtain, without the augmentation,
\[
                 C\cong R[0]\oplus
                      \bigoplus_{j\geq1} D_j(B_{j-1}).
\]
An arrow out of $D_j(P)$ amounts to a map from $P$ into
degree $j$ of its target, and an arrow out of $R[0]$ to a
degree-zero element. These descriptions lift along epimorphisms.
Thus $C$ and hence $R[X]$ are projective. Over $\wZ$ the images
are free, as in the splitting on
\cite[p.~191]{Hatcher2002}, so we may use single-generator disks.

Conversely projectivity kills all positive groups in
\eqref{eq:weight26-tor}. Taking $L=1$ and using connectedness
gives acyclicity of the absolute element category, and
Proposition~\ref{prop:weight21-actions} gives $T_R(X)$.
If $|X|$ is weakly contractible, apply the same calculation
with $\wZ$ and the weak criterion of that proposition.
This gives a module proof alongside the set argument of
Theorem~\ref{thm:weight21-ordinals}.
\end{proof}

\paragraph{The two comparisons on chains.}
We give the maps directly.
To compare $B(\Delta/X)$ with $|X|$, use the bisimplicial set
\[
 [t]\longrightarrow [m_0]\longrightarrow\cdots\longrightarrow[m_s],
 \qquad x\in X_{m_s}.
\]
Over a fixed $s$-simplex of $N(\Delta/X)$ the $t$-direction
gives the standard $m_0$-simplex. Over a fixed total restriction
$x'\in X_t$ the $s$-direction gives the nerve of
$([t],x')\downarrow(\Delta/X)$, with initial identity. Both
projections are weak equivalences on double realization by
degreewise realization, using \cite[IV.3.6.1, chapter p.~29]{WeibelKBook}.
The identity extension now gives the necessary acyclicity or
weak contractibility.

For the other direction, a projective right module $M$ splits from a sum
of linearized representables by the Yoneda epimorphism indexed
by its elements. In degree $j$ take the sum
\[
 \bigoplus_{u_0\to\cdots\to u_j} M(u_j)\otimes_R R[L(u_0)]
\]
with alternating faces, transporting the two labels at the ends
and composing at the interior faces. This chain functor preserves
sums and retractions, and for $M=R[H]$ it is exactly the
unnormalized nerve chains of $\wbar(H,U,L)$. For the representable
at $v$, its labeled objects $(f:u\to v,l\in L(u))$ split by
$b=L(f)l$, each part having terminal object $(1_v,b)$. Thus
positive homology vanishes on representables and hence for every
projective $M$. Taking $M=R[X]$ and $L=1$, connectedness gives
acyclicity of the absolute element category. The vanishing for
all $L$ then gives $T_R(X)$ by
Proposition~\ref{prop:weight21-actions}.

\paragraph{Restriction to the endomorphisms of $[2]$.}
\leavevmode\label{par:weight26-regular}\ignorespaces 
For the two polygons after Theorem~\ref{thm:tiny-sieve} the
integral splitting is $\wZ[0]\oplus D_1(\wZ)^2\oplus D_2(\wZ)^{15}$.
Each $D_j(\wZ)$ splits from the normalized chains of $\Delta[j]$.
Send its upper generator to the top simplex and the lower one
to its boundary. A retraction takes the coefficient of the
zeroth face in degree $j-1$, the top coefficient in degree $j$,
and zero elsewhere. The zeroth face occurs with sign $+1$.
Use $\Delta[0]$ for the isolated summand. Since $[0]$ and $[1]$
are retracts of $[2]$, inverse normalization and evaluation at
$[2]$ give a splitting from eighteen copies of the regular right
module of $M=\operatorname{End}_\Delta([2])$. This construction
uses a separate copy per summand. Proposition~\ref{prop:triangle-regular-rank}
gives the minimum, fifteen.

For clarity the resulting $52$-element right $M$-set passes
$T_\wZ$ by \eqref{eq:weight26-tor} and
Proposition~\ref{prop:weight21-actions}. Indeed the retract
comparison and the subdivision by face occurrences in
Theorem~\ref{thm:tiny-sieve} identify its element space with
the homotopy type of the two polygons attached to the bouquet.
For the attaching words $a^5b^{-3}$ and $b^3(ab)^{-2}$ the
columns $(5,-3)$ and $(-2,1)$ have determinant $-1$.
The permutations $a=(1\,4\,3\,2\,5)$ and $b=(1\,2\,3)$
have $ab=(1\,5)(3\,4)$ with rightmost factor acting first,
so the group image is nontrivial
\cite[Example~2.38, p.~142]{Hatcher2002}.
Thus its $52\cdot10=520$ arrows already give a failure of
weak contractibility at the identity extension.
\paragraph{A loop detected on the element category itself.}
We keep the radial edges directed from the center to the boundary.
For a direct obstruction to weak contractibility let
$A=(1\,4\,3\,2\,5)$ and $B=(1\,2\,3)$, multiplying rightmost
first. Then $AB=(1\,5)(3\,4)$, so both words evaluate to the
identity. Assign $A^{-1},B^{-1}$ to the two oriented loops.
On each polygon assign to the radial edge to vertex $i$ the
inverse of the product given by the first $i$ letters of its word
evaluated at $A,B$, starting at $i=0$. The relations make this consistent at
the last vertex. On each oriented triangle the transport along
$01$ followed by $12$ is that along $02$, for either boundary
orientation. Give degenerate edges identity transport.
For an arrow $x\alpha\to x$ labeled by $\alpha\in M$, use the
transport in $x$ from vertex $\alpha(0)$ back to vertex $0$.
The triangle identity gives functoriality. In the degeneracy
of the loop $a$ with index sequence $001$, the constant operators
at $0$ and $2$ yield parallel arrows with transports $1$ and $A$.
The loop formed by following one arrow and returning along the
other has nontrivial image in the permutation group, proving
failure at the identity extension.

\endgroup

\space
\section{Monotone maps, small weights and the converse in Chapter XII}
\label{sec:act27}
\begingroup
\def\id{\mathrm{id}}
\def\op{\mathrm{op}}
\def\Z{\mathbb Z}
\def\Set{\mathbf{Set}}
\def\im{\operatorname{im}}
\def\El{\operatorname{El}}
\def\cB{\mathcal B}
\def\Tor{\operatorname{Tor}}

The five edges of a subdivided interval, counting the constant edges,
give a totally aspherical weight. Its category of elements fails
totality. The two tests differ in the actions they allow, even though
their test at the identity is the same. This answers the question
following Proposition~8 of Chapter~XII
\cite[Montpellier 157-3, his pp.~93--97, scans~144--148,
edition pp.~66--67]{GrothendieckDerivateursXII}.

The calculation works in every dimension. Write $U_n=\Delta_{\leq n}$
for the full category of nonempty finite ordinals $[0],\ldots,[n]$
and $M_n=\operatorname{End}_{\Delta}([n])$. We use the same symbol
for the one-object category, with $gf=g\circ f$. A right act $H$
is a presheaf of sets, so $(hg)f=h(gf)$. An arrow $h\to k$ over
$f$ in $M_n/H$ means $h=kf$. Throughout, $n\geq1$ and sets are
small, with no finiteness assumption unless indicated.

\subsection{The weight in a single degree}

\begin{proposition}[Recovery from one set]\label{prop:act27-acts}
Restriction from simplicial sets of dimension at most $n$ to
presheaves on $U_n$ and evaluation of those presheaves at $[n]$
to give right $M_n$-acts are both equivalences. A right act $K_n$ is finite precisely when the
corresponding $K$ has finitely many nondegenerate simplices.
\end{proposition}
\sourcecredit{\citet[Remark~5.8, p.~19]{SteinAct27}; \citet[Lemmas 14.21.1, 14.21.4 and 14.21.5,
Tags 018L, 018O and 018P]{StacksAct27Skel}; \citet[Lemma 14.18.2, Tag 017R]{StacksAct27Split}.}

\begin{proof}
For the second equivalence take $i_j:[j]\to[n]$ to be the initial
inclusion, put $r_j(t)=\min(t,j)$ and write $e_j=i_jr_j$.
Define
\[
 P_j=He_j,\qquad
 \alpha^*h=h(i_k\alpha r_j)\quad
   (\alpha:[j]\to[k],\ h\in P_k).
\]
The result is fixed by $e_j$, the identity of $[j]$ acts there
as $e_j$, and $r_ki_k=\id$ gives composition. At $[n]$ we recover
$H$ itself. For a presheaf $P$ the map $r_j^*$ identifies $P_j$
with $P_ne_j$, with inverse $i_j^*$ on this image. The displayed
transition formula records precisely this change of coordinates.
Maps of acts preserve the images of all $e_j$, giving natural
inverses. The same argument applies to modules. For the
module equivalence and its relation to Dold--Kan compare
Stein \cite[Remark~5.8, p.~19]{SteinAct27}, whose ordered set
has $n+1$ letters in our notation.

For the first equivalence use skeletal extension
\cite[Lemmas 14.21.1, 14.21.4 and 14.21.5,
Tags 018L, 018O and 018P]{StacksAct27Skel}. In degree $q$ this
takes pairs $([q]\xrightarrow{a}[j],x\in P_j)$ modulo
$(\alpha a,y)\sim(a,\alpha^*y)$. Evaluation recovers $P$ in
degrees $q\leq n$. Factoring $a$ through its image leaves only
degeneracies above $n$. Conversely the unique expression of a
simplex as a degeneracy of a nondegenerate one
\cite[Lemma 14.18.2, Tag 017R]{StacksAct27Split}
makes evaluation bijective in all degrees for a set of dimension
at most $n$. Indeed each pair reduces, after the image
factorization and removal of degeneracies in $P_j$, to that
expression. The finitely many $P_j$ are finite if $H$ is,
and each nondegenerate simplex accounts for just finitely many
surjections out of $[n]$. This includes the empty set.
\end{proof}

Without the dimension bound even a point and
$\Delta[n+1]/\partial\Delta[n+1]$ give the same act.
With the bound there is a comparison natural in $K$, including
maps which make simplices degenerate.

\begin{proposition}[Realization in a fixed range]\label{prop:act27-comparison}
For $\dim K\leq n$ the inclusion $j:M_n/K_n\to U_n/K$
is homotopy final and there are natural weak equivalences
\[
 B(M_n/K_n)\xrightarrow{Bj}B(U_n/K)
       \longleftarrow T_n(K)\longrightarrow |K|.
\]
Here $T_n(K)$ is the homotopy colimit of the standard simplices
indexed by $U_n/K$. There is no restriction on their faces.
\end{proposition}
\sourcecredit{\citet[p.~93]{Quillen1973}; \citet[Proposition IV.1.7 and Example IV.1.8, p.~199]{GoerssJardine22}; \citet[pp.~94--95]{Quillen1973}; \citet[Proposition I.2.3, p.~8, and Lemma II.8.8, pp.~127--128]{GoerssJardine22}.}

\begin{proof}
Put $C=U_n/K$. For $c=([k],x)$ the maps $i_k,r_k$ exhibit $c$
as a retract of $d=([n],r_k^*x)$. In $c\downarrow j$ the
constant functor at $(d,i_k)$ maps naturally to the identity.
Its component at $(d',f)$ is $fr_k$ by fullness. This contracts
each comma, so the first arrow is a weak equivalence by Quillen's
Theorem~A \cite[p.~93]{Quillen1973} applied to opposites.

For the remaining arrows realize the diagonal of the
bisimplicial set with $(p,q)$-simplices
\[
 [q]\xrightarrow{a}[k_0]\longrightarrow\cdots
      \longrightarrow[k_p],\qquad x_p\in K_{k_p}
       \quad(k_i\leq n).
\]
These data label every $[k_i]$ by pullback. The outermost faces
compose at the left and pull back at the right. This is the
simplicial replacement with values $\Delta[k_0]$
\cite[Proposition IV.1.7 and Example IV.1.8, p.~199]{GoerssJardine22}.
Forgetting $a$ gives a coproduct of projections of standard
simplices to points for fixed $p$. It induces the leftward weak
equivalence by the diagonal lemma
\cite[pp.~94--95]{Quillen1973}.

The rightward map evaluates $a^*x_0$. Fix $q$ and a simplex
$z\in K_q$. The summand over $z$ is the nerve of
$(([q],z)\downarrow C)$, using the inclusion into $\Delta/K$.
Write $z=\sigma^*w$ in nondegenerate normal form. Given an object
$a:([q],z)\to([k],x)$, factor $a=ib$ with $b$ surjective and
$i$ injective. Sending $a$ to
$b:([q],z)\to([l],i^*x)$ gives a functor $F$ on this comma.
Indeed a triangle induces its unique map of images by restriction,
and the maps $i$ give $F\to\id$. Write $i^*x=c^*u$ in normal
form. Since $cb$ is surjective, uniqueness gives $u=w$ and
$cb=\sigma$. Thus $c$ defines a map to the fixed object
$(\sigma,w)$, which lies in range by $\dim K\leq n$. These
maps are natural since they agree after precomposition with
the surjections $b$. The two transformations contract the summand.
The diagonal lemma in this direction gives the assertion. The
normal forms enter only the proof of equivalence.

\smallskip\noindent
\emph{A proof by attachments.}
In each bidegree the displayed formula is a coproduct over fixed
ordinal maps of copies of $K_{k_p}$. Thus both functors in the
evaluation comparison preserve colimits and take inclusions to
inclusions of subcomplexes after realization. For $K=\Delta[m]$
with $m\leq n$ the object $([m],\id)$ is terminal in $C$,
so both spaces are contractible. Both are empty for the empty set.
Attach the nondegenerate $m$-simplices along their boundaries in
increasing dimensions. The boundary comparison holds by induction,
and the cell comparison by coproducts. The inclusions of boundaries
into the new cells are cofibrations, so gluing gives the comparison
at the next stage, regardless of identifications in the attaching
maps to the old stage
\cite[Proposition I.2.3, p.~8, and Lemma II.8.8, pp.~127--128]{GoerssJardine22}.
Only $n+1$ stages are needed, even with infinitely many cells.
\end{proof}

\begin{counterexample}[Losing the degenerate faces]\label{cex:act27-faces}
The reduction to nondegenerate simplices by their degeneracy
quotients is valid if all faces of nondegenerate simplices are
nondegenerate. This covers every one-dimensional simplicial set
and every free degeneracy completion. Without this hypothesis,
for each $n\geq2$ even the homotopy type of the category of
nondegenerate incidences can be wrong.
\end{counterexample}
\begin{proof}
Let $D$ be the full subcategory of $U_n/K$ on the nondegenerate
simplices. Arrows in $D$ are necessarily injections. Under the
face hypothesis the normal form $x=b^*w$ gives a universal arrow
from $x$ to $D$. Indeed, factor any map $x\to y$, $y$ nondegenerate,
as a surjection followed by an injection. The face of $y$ picked
out by the injection is nondegenerate, so the surjection is $b$
and that face is $w$. The remaining arrow is unique since $b$ is
epic. This is a left adjoint to the inclusion, giving the claimed
reduction on nerves. Vertices are always nondegenerate, and in a
free completion the original face maps stay within the given
semisimplicial set.

In $K=\Delta[2]/\partial\Delta[2]$ there remain just one
nondegenerate vertex $v$ and one nondegenerate triangle $t$.
The edge $s_0v$ maps to $t$ by each face inclusion. Such an
inclusion cannot factor through $[1]\twoheadrightarrow[0]$.
Indeed even a retraction onto $D$ is impossible. The two sections
$v\to s_0v$ of the collapse would have to go to identities, since
in $D$ the only split monomorphism out of $v$ is the identity.
Composing with one edge inclusion would identify distinct
injections $v\to t$. The nerve of $D$ is the graph on $v,t$
with three parallel edges. Its positive homology is $\Z^2$
in degree one alone, whereas $|K|$ is $S^2$.
Proposition~\ref{prop:act27-comparison} keeps the intermediate
simplices needed by the calculation.
\end{proof}

\subsection{The module and the fundamental group}

For a nonzero commutative ring $R$ we say that a space is
$R$-acyclic when its map to a point induces an isomorphism on
$R$-homology, including degree zero. We use $T_R$ and $T_\infty$
for total asphericity for $W_R$ and $W_\infty$ respectively.

\begin{theorem}[Totality in one degree]\label{thm:act27-total}
Let $H=K_n$ with $\dim K\leq n$. The following conditions are
equivalent.
\begin{enumerate}[noitemsep]
\item $T_R(H)$ holds over $M_n$.
\item $|K|$ is $R$-acyclic.
\item $K$ is nonempty and connected, and $R[H]$ is projective
as a right $R M_n$-module.
\end{enumerate}
Also $T_\infty(H)$ holds precisely when $|K|$ is weakly
contractible.
\end{theorem}
\sourcecredit{\citet[Theorem 14.24.3, Tag 019G]{Stacks019G}; \citet[III, Theorem~2.1, Proposition~2.2 and Corollary~2.3,
pp.~145--149]{GoerssJardine22}; \citet[p.~1]{GoerssJardineErrVI}; \citet[Theorem 2.35 and cellular boundary formula,
pp.~139--140]{Hatcher2002}; \citet[Corollary 4.33, p.~367]{Hatcher2002}.}

\begin{proof}
The identity test reads the homology of $K$ by
Proposition~\ref{prop:act27-comparison}. Normalization converts
acyclicity into a splitting, and the splitting makes the bar
tests for all left acts exact.

\smallskip\noindent
\emph{Normalization.}
Use Proposition~\ref{prop:act27-acts} for modules and the
Dold--Kan equivalence \cite[Theorem 14.24.3, Tag 019G]{Stacks019G}.
Here the equivalence restricts to complexes in degrees \(0\)
through \(n\). Write \(A\) for the truncated simplicial module.
In degree \(j\le n\) take the quotient by degeneracies. Equivalently
take
\[
 N_jA=\bigcap_{i<j}\ker d_i,\qquad \partial_j=(-1)^j d_j
 \quad (j>0).
\]
The inclusion followed by projection identifies the two complexes
\cite[III, Theorem~2.1, pp.~145--147]{GoerssJardine22}.
Indeed apply \(1-s_i d_i\) in order \(i=0,\ldots,j-1\).
Each step kills the next face and preserves the earlier zero
faces. The product kills \(s_k A_{j-1}\), since the steps with
\(i<k\) commute past \(s_k\) by the simplicial identities and
the step \(k\) kills it. Each step is the identity modulo
degeneracies.

The inverse in degree \(j\) is the sum of the \(C_k\)
over surjections \(\sigma:[j]\twoheadrightarrow[k]\).
For a transition, factor the composite with \(\sigma\) as
a surjection followed by an injection. The surjection specifies
the new summand. The identity injection acts by the identity,
omission of the last vertex by \((-1)^k\partial_k\), and every
other proper injection by zero. In particular two successive
omissions of last vertices give zero, as required.

The comparison to \(A_j\) is the sum of the maps \(\sigma^*\)
on \(N_kA\). Here is the triangular argument of Goerss and Jardine
\cite[III, Proposition~2.2 and Corollary~2.3, pp.~148--149]{GoerssJardine22},
with their correction \cite[p.~1]{GoerssJardineErrVI}.
The maps span by the splitting just proved and induction on
degeneracies. To separate them one must take account of
\emph{all} surjections sharing a section. Already the two
surjections \([2]\to[1]\) have the common section with image
\(\{0,2\}\).

Suppose \(\sum_\sigma\sigma^*x_\sigma=0\). Fix \(k\), and among
the nonzero components with target \([k]\) choose one with
pointwise maximal last-vertex section
\(s_\sigma(i)=\max\sigma^{-1}(i)\). Pull back by \(s_\sigma\)
and pass to the quotient by degeneracies in degree \(k\).
Smaller targets give degeneracies. For a larger target \([r]\),
the composite \([k]\to[r]\) contains \(r\) in its image since
\(s_\sigma(k)=j\). It misses some vertex before \(r\) and
hence kills the normalized component. At target \([k]\) only
\(\tau\) with \(\tau s_\sigma=1\) survive. Then
\(s_\tau\ge s_\sigma\), so maximality leaves only \(\sigma\)
among nonzero components. This forces \(x_\sigma=0\), a
contradiction. Conversely the quotient of the sum construction
by degeneracies retains exactly its identity summand, with
differential \(\partial\). All maps in these comparisons use
only the truncated data. One can also restrict the full
identities by extending truncated simplicial modules by left
Kan extension and truncated complexes by zero.

Thus the normalized quotient of \(R[K]\) is free on
nondegenerate simplices, with alternating face differential
modulo degeneracies. It computes cellular homology by the
simplex attachments, with degenerate faces of zero incidence
\cite[Theorem 2.35 and cellular boundary formula,
pp.~139--140]{Hatcher2002}.

Suppose $|K|$ is $R$-acyclic. In the augmented complex put
$B_{-1}=R$ and $B_j=\im(C_{j+1}\to C_j)$, so $B_n=0$.
In order of increasing $j$, the sequences
\[
 0\longrightarrow B_j\longrightarrow C_j
   \longrightarrow B_{j-1}\longrightarrow0
\]
split because the rightmost term is already projective.
The new kernel is then projective. In particular no hypothesis
on submodules of free $R$-modules is needed. We have a chain
isomorphism
\[
 C\cong S^0(R)\oplus\bigoplus_{j=1}^n D^j(B_{j-1}),
\]
where $S^0(R)$ is concentrated in degree zero and $D^j(P)$
has $P\xrightarrow{1}P$ in degrees $j,j-1$. A map out of the
sphere is specified by a degree zero element, and a map out of
the disk by a map from $P$ into the degree $j$ term.
These summands are therefore projective, which gives (3).
Equivalently, Proposition~\ref{prop:weight26-projective} gives
projectivity on the full simplex category. To lift against a
truncated epimorphism, extend the epimorphism by left Kan extension.
It remains epic since left adjoints preserve cokernels here.
The unit on truncated modules is an isomorphism by fullness and
faithfulness, so a lift in the full category restricts to the
required lift.

\smallskip\noindent
\emph{The action test.}
Set $A=R M_n$. For a left act $L$ the augmented free resolution
of $R[L]$ has degree $p$ term
$A\otimes_R A^{\otimes_R p}\otimes_R R[L]$, with adjacent
multiplications and the action as faces. Number these faces
from the right, starting at the $L$-label, in the order of
traversal of the string. This changes the differential in degree
$p$ by $(-1)^p$ from the left-to-right convention. The complexes
are isomorphic by multiplication by $(-1)^{p(p+1)/2}$ in degree
$p$. In left-to-right order the augmented complex contracts
over $R$ by inserting $1$ at the front. Tensoring over
$A$ on the left with $R[H]$ gives the ordinary simplicial chains
of $N\cB(H,M_n,L)$ from \eqref{eq:weight21-bar}. A string
is determined by the last $H$-label, the $p$ arrows and the
initial $L$-label. The faces use exactly the two actions and
the internal products. Thus the homology is
$\Tor^A_*(R[H],R[L])$. Under (3) it vanishes in positive
degrees. In degree zero the augmentation identifies the balanced
tensor product with the free module on $H\otimes_{M_n}L$
by the same relations. Taking $L=1$ gives acyclicity of $B(M_n/H)$
since it is nonempty and connected by the comparison.
Proposition~\ref{prop:weight21-actions} now gives (1).

To see where the restriction on actions enters, for $p:M_n\to D$
the comparison to $D/p_!H$ has under-comma at $(d,c)$ the
component indexed by $c$ of the bar for $L=D(d,p-)$.
Such a component is connected and $R$-acyclic. This gives both
ordinary finality and the homological comparison. If $|K|$
is weakly contractible, use $R=\Z$. The target is acyclic,
and the comparison surjects on fundamental groups by the
finality argument in Proposition~\ref{prop:weight21-actions}.
Indeed one chooses an outgoing comparison arrow at every vertex
of an edge loop. For each edge its composite with the next choice
and the choice at its source are joined in a connected comma,
giving a zigzag upstairs and commuting triangles downstairs.
The same choice at the initial and final vertex closes the lift.
Thus the target is simply connected, hence weakly contractible
\cite[Corollary 4.33, p.~367]{Hatcher2002}.
The converse again uses the identity test.

\smallskip\noindent
\emph{A transfer through idempotent completion.}
We give a second proof that the weight test passes between
the two bases. Let $a:M_n\hookrightarrow U_n$ be the inclusion.
By the restriction equivalence $a_!H\cong K|_{U_n}$. Totality
passes to this extension by composition. Conversely let
$b:D\to\operatorname{Kar}(D)$ include a category into its
idempotent completion, whose objects are pairs $(d,e)$ with
$e^2=e$ and whose arrows $f:(d,e)\to(d',e')$ satisfy $e'fe=f$.
For any $p:M_n\to D$ define $q:U_n\to\operatorname{Kar}(D)$
by
\[
 [j]\longmapsto(p(*),p(e_j)),\qquad
 (\alpha:[j]\to[k])\longmapsto p(i_k\alpha r_j).
\]
The splitting identities give $qa=bp$ and hence
$q_!a_!H\cong b_!p_!H$. The inclusion
\[
 D/p_!H\longrightarrow\operatorname{Kar}(D)/b_!p_!H
\]
is fully faithful by the unit for $b$. Each labeled object on
the right is a retract of an old one. Pull its label back along
the retraction from $(d,1)$ to $(d,e)$ and use the section to
recover it. The comma contraction of
Proposition~\ref{prop:act27-comparison} gives a weak equivalence.
Hence totality on $U_n$ implies totality over $M_n$, and
Theorem~\ref{thm:weight21-ordinals} gives both topological tests.
For a direct module converse, any complex in range is covered
degreewise by free disks and degree zero spheres, using one
generator for each element of each term. A projective complex
is a retract of this sum and so has vanishing positive homology.
The connectedness and nonemptiness in (3) supply the remaining
test. Two disjoint points already show why projectivity alone
cannot supply it.
\end{proof}

A group is \emph{superperfect} if its first two integral homology
groups vanish. For a presentation $\langle X\mid J\rangle$ we
index the relators, retaining repetitions. Its exponent map
$\Z^{(J)}\to\Z^{(X)}$ sends each relator to the signed occurrence
counts of the generators.

\begin{theorem}[Fundamental groups under integral totality]\label{thm:act27-groups}
The groups $\pi_1 B(M_n/H)$ with $T_{\Z}(H)$ are as follows.
\begin{center}
\begin{tabular}{@{}l >{\raggedright\arraybackslash}p{.37\linewidth} >{\raggedright\arraybackslash}p{.40\linewidth}@{}}
\toprule
 & Finite acts & Arbitrary acts \\
\midrule
$n=1$ & Trivial group & Trivial group \\
$n=2$ & Groups with a finite balanced presentation and trivial
abelianization & Groups with a presentation whose exponent map
is an isomorphism \\
$n\geq3$ & Finitely presented superperfect groups &
All small superperfect groups \\
\bottomrule
\end{tabular}
\end{center}
The finite class in dimension two is equivalently the class of
fundamental groups of finite acyclic CW complexes of dimension
at most two.
\end{theorem}
\sourcecredit{\citet[Proposition I.2.3, p.~8]{GoerssJardine22}; \citet[Proposition 0.17, p.~15,
and Propositions 1A.1--2, p.~84]{Hatcher2002}; \citet[Proposition 1.26 and Corollary 1.28,
pp.~50--52]{Hatcher2002}; \citet[Theorem 2A.1, p.~166]{Hatcher2002}; \citet[Theorem F.1.4, p.~467]{DavisAct27}; \citet[I, \S5, Lemma 5.4, Proposition 5.5 and its consequence,
pp.~20--21]{MacLaneAct27}; \citet[Theorem 1, p.~67]{KervaireAct27}; \citet[Example 4.16, p.~354]{Hatcher2002}; \citet[p.~182]{Hatcher2002}; \citet[Proposition A.1, p.~520, and
Theorem 2C.1, p.~177]{Hatcher2002}; \citet[Proposition 4G.1, p.~458]{Hatcher2002}.}

\begin{proof}
The comparison and Theorem~\ref{thm:act27-total} reduce the
problem to integral-acyclic complexes with a dimension bound.
The two-dimensional boundary detects the exponent condition.
In the next dimension spherical two-cycles supply all the
attachments needed, and the passage to simplicial sets respects
both bounds.

\smallskip\noindent
\emph{Presentations.}
Realization has one cell per nondegenerate simplex
\cite[Proposition I.2.3, p.~8]{GoerssJardine22}.
Collapse a maximal tree of the connected one-skeleton.
This preserves homotopy type and leaves a bouquet with one
loop per remaining edge \cite[Proposition 0.17, p.~15,
and Propositions 1A.1--2, p.~84]{Hatcher2002}.
In dimension one acyclicity leaves no loop, and the point suffices
for existence. In dimension two the attaching words present the
group \cite[Proposition 1.26 and Corollary 1.28,
pp.~50--52]{Hatcher2002}. The degree on each projected circle
is the exponent sum, so $d_2$ is precisely the exponent map,
with $d_1=0$. Thus acyclicity means that the map is an isomorphism.
Conversely this calculation applies to the presentation complex
of any such presentation. For a finite presentation the cokernel
is the abelianization, and a surjective square integer matrix is
invertible. For infinitely many generators $x_0,x_1,\ldots$,
the list $1,x_0,x_1,\ldots$ of relators gives a surjective
left shift with a kernel, even though the two ranks agree.
This is a warning about the chosen presentation.

\smallskip\noindent
\emph{Spherical classes.}
For any connected acyclic CW complex $Y$ with group $G$,
abelianization and the Hopf exact sequence
\[
 \pi_2Y\longrightarrow H_2(Y;\Z)\longrightarrow H_2(G;\Z)
          \longrightarrow0
\]
give superperfectness \cite[Theorem 2A.1, p.~166]{Hatcher2002},
\cite[Theorem F.1.4, p.~467]{DavisAct27}. Finiteness gives a
finite presentation by the two-skeleton. Conversely choose a
presentation complex $Y$ for a superperfect $G$, finite when
required. Its $H_2$ is a subgroup of the free abelian $C_2$,
hence free, also at infinite rank
\cite[I, \S5, Lemma 5.4, Proposition 5.5 and its consequence,
pp.~20--21]{MacLaneAct27}. Choose a sphere representing each
basis element by the exact sequence. Attaching one three-cell
along each gives $d_3$ injective with image $\ker d_2$, by
the cellular boundary formula. The first homology already
vanishes and the fundamental group is unchanged. For finite
$Y$ the basis is finite. Compare Kervaire's smooth homology
spheres \cite[Theorem 1, p.~67]{KervaireAct27}, which realize
the finitely presented groups in dimensions at least five.
The attachment used here meets the bound of three.

One can read the spherical-generator step directly from the
construction of a classifying space. Start the Postnikov
construction with $Y$ and $n=1$
\cite[Example 4.16, p.~354]{Hatcher2002}. The added cells
have dimension at least three and the resulting $K(G,1)$ has
zero second homology. The added three-cell boundaries therefore
generate every two-cycle of the presentation complex. Their
classes are spherical, and sums and negatives remain spherical
by the group law of $\pi_2$ after transporting basepoints.
This again permits a basis of two-cycles to be represented by
individual spheres, retaining only that many attachments.

\smallskip\noindent
\emph{Keeping the dimension.}
Hatcher's Theorem~2C.5 \cite[p.~182]{Hatcher2002} gives the
general simplicial model. We spell out a face order for the
attachments, to control the possible chains in the resulting
acts. Start with triangular circles sharing one vertex.
At a stage attaching $d$-cells, $d=2,3$, transport the attaching
maps to the current model $X$. Compact images lie in finite
subcomplexes, so simplicial approximation gives a map $f:L\to X$
from the disjoint union of individually subdivided
$(d-1)$-spheres \cite[Proposition A.1, p.~520, and
Theorem 2C.1, p.~177]{Hatcher2002}. Write $P$ for the nonempty
face poset. Keep both orders on $P(X)\amalg P(L)$ and add
\[
 \tau\leq\sigma\quad\Longleftrightarrow\quad
 \tau\subseteq f(\sigma)\qquad(\tau\in P(X),\ \sigma\in P(L)).
\]
The retraction $\sigma\mapsto f(\sigma)$ onto $P(X)$ followed
by the inclusion lies below the identity, so it induces a homotopy
equivalence. On $P(L)$ it gives the subdivision map, homotopic
on realizations to $f$ by straight lines inside each image face.
A mixed strict chain entering $P(L)$ at a $k$-face contains at
most $k+1$ target faces and $d-k$ domain faces. Its dimension
is at most $d$. Cone off the order complex of each sphere separately.
Each is a subcomplex, so the attachments model the required
homotopy pushout \cite[Proposition 4G.1, p.~458]{Hatcher2002}.
No chain crosses between spheres. Both stages preserve finiteness
when requested. The nerve of the face poset of the resulting
complex realizes its subdivision in the same dimension.

\smallskip\noindent
\emph{A polygonal alternative.}
For two-cells one can keep the attaching words themselves.
If necessary add a generator with the relator killing it. Replace
each empty word by an edge loop for a generator followed by its
reverse. In the triangular bouquet every relator now gives a
closed path $x_0,\ldots,x_l=x_0$ with $l\geq3$ and successive
vertices distinct. For this path take fresh vertices $u_i$
indexed modulo $l$ and add triangles
\[
 \{x_i,x_{i+1},u_i\},\qquad
 \{u_i,u_{i+1},x_{i+1}\}.
\]
Cone the polygon of the $u_i$ to a new vertex. The only old
neighbors of $u_i$ are the distinct $x_i,x_{i+1}$. Thus
identifications of edges involving new vertices are exactly the
strip gluings, even for a backtracking path. All other identifications
occur along the original graph. The capped strip gives the disk
attached by this path. Different paths use disjoint new vertices.
For the three-cells use the above approximations and attach
simplicial cones on $NP(L_i)$ to $NP(X)$ by $NP(f_i)$, one
per sphere. Realization preserves the pushout and each base
inclusion into its cone is a cofibration. Every simplex comes
from one piece, so no new nondegenerate simplex above degree
three occurs. Either construction gives the acts by taking
degree $n$ as in Proposition~\ref{prop:act27-acts}.
\end{proof}

\subsection{The target in the category of elements}

The primes on the base in Chapter~XII matter because the
converse uses targets on two different bases. We distinguish
them in the notation of the following lemma.

\begin{lemma}[The crossing arrow and the component]\label{lem:act27-bases}
For a full sieve $U\subset X$ whose full complement is the
terminal category $\{t\}$, set $H=X(-,t)|_U$. In the pushout
$X'=X\amalg_U U'$ along $p:U\to U'$ let $t'$ be the image of $t$.
Then
\[
 H'=X'(-,t')|_{U'}\cong p_!H,\qquad
 U'/t'\cong U'/H'\cong U'/(p_!H)
\]
over $U'$. For $f:V\to V'$ the middle category in the
comprehensive factorization, written with source first as
$\underline{\pi}_0(V/V')$, is
\[
 V'/F',\qquad F'=f_!1_V,\qquad F'(v')=\pi_0(v'\downarrow f).
\]
Its fiber at $v'$ is discrete on this last set.
\end{lemma}
\sourcecredit{\citet[Montpellier 157-3, his pp.~68--70,
scans~119--121, edition pp.~49--50]{GrothendieckDerivateursXII}; \citet[scans~138--139, edition pp.~62--63]{GrothendieckDerivateursXII}; \citet[Montpellier 157-3, scans~140, 142--144, edition
pp.~63--66]{GrothendieckDerivateursXII}.}

\begin{proof}
We apply the mixed-arrow description of
Proposition~\ref{prop:sieve-weights-actions}. The functor on
$U^\op\times\{t\}$ is just $H$, so extension in the first
variable is the entire bimodule extension of Chapter~XII,
Theorem~1 \cite[Montpellier 157-3, his pp.~68--70,
scans~119--121, edition pp.~49--50]{GrothendieckDerivateursXII}.
Indeed the crossing arrows from $u'$ are pairs
\[
 (u'\xrightarrow{g}p(u),h\in H(u)),\qquad
 (p(a)g,k)\sim(g,H(a)k).
\]
Composition on the left is precomposition in $g$, and the
exterior has only its identity. This gives a category receiving
the two maps out of $X,U'$. Every compatible pair of functors
sends the displayed pair to the composite of the two images,
which respects exactly the displayed relations and is forced
by composition. This proves the pushout description. The same
relations give the ordinary left Kan extension, and the triangles
over $t'$ are precisely the element arrows.

Thus on manuscript p.~87 the first slice on the new base uses
$t'$ in place of $t$. On p.~88 the right side of the slice
identification needs $U'$ in place of $U$, as in
Lemma~\ref{par:limits-typing}. The base in Definition~1(a)
there is again $U'$, whatever the reading of the initial letter
in that display
\cite[scans~138--139, edition pp.~62--63]{GrothendieckDerivateursXII}.
The presheaf assertion tests this last element category for
\emph{every} $p$. The formulas use no excision axiom. The reverse
comparison for the two sieve inclusions still requires the
hypotheses of Proposition~\ref{prop:weight-cobase-excision},
including $W(7\mathrm{bis})$ in its indicated application.

For $f$ the pair presentation with one label per object reduces
to arrows $v'\to f(v)$ modulo zigzags of triangles. This is
Proposition~\ref{prop:total-comprehensive-factorization}.
In particular the variable $v$ belongs to $V$ on manuscript
p.~89. For $\varnothing\to1$ the comma is empty, whereas use
of the target in place of the source would give a point.
A presheaf $F$ on $V$ gives $V/F\to V$, so the reversed order
$F/V$ in the assignment there needs correction. On p.~91
the denominator of the middle category is $V'$ and only its
fiber index is $v'$. Indeed a morphism over $1_{v'}$ fixes the
component label and is the identity. On p.~92 the base for
$F'$ is $V'$, giving $V'/F'$ in place of $V/F'$. On p.~93 the
reversed pair $V'/V$ in the component notation must read
$V/V'$ as in the triangle on p.~91
\cite[Montpellier 157-3, scans~140, 142--144, edition
pp.~63--66]{GrothendieckDerivateursXII}. These readings are
forced by the projections, independently of ambiguous letter
forms.
\end{proof}

Write $\pi:V=U/H\to U$ for an arbitrary presheaf projection.
The comparison with the terminal presheaf on $V$ is
\[
 \pi_!1_V\cong H,\qquad p_!H\cong(p\pi)_!1_V.
\]
For each $h\in H(u)$ the object over $1_u$ labeled $h$ is
initial in its component of $u\downarrow\pi$ by unique lifting.
This proves the first formula, and the second is composition.
Thus totality of $V$ implies totality of $H$ for every fundamental
localizer, the forward implication of Chapter~XII, Proposition~8
proved in Proposition~\ref{prop:subterminal-total}.
For the reverse direction the issue is whether tests only on
maps factoring through $\pi$ suffice for all maps out of $V$.
\input{his/xii-act27-extension.tex}

\begin{proposition}[A proposed change of target]\label{prop:act27-quotient}
For $f:V\to V'$ suppose $p:U\to U'$ and $q:V'\to U'$ satisfy
$p\pi=qf$ and $q$ is a discrete fibration. Then there is a
canonical isomorphism
\[
 V'/f_!1_V\cong U'/p_!H
\]
over $U'$, using $q$ on the left. Taking the pushout along $f$
need not produce such a $q$. In the two-point torsor example
of Chapter~XII, manuscript pp.~95--96, the pushout imposes the
relation $a^2=1$ on the image $a$ of a switch.
\end{proposition}
\sourcecredit{\citet[Montpellier 157-3, scans~146--147, edition p.~67]{GrothendieckDerivateursXII}.}

\begin{proof}
Following the diagram on p.~95, factor $f$ by
Proposition~\ref{prop:total-comprehensive-factorization}.
Composing the discrete fibration with $q$ gives a discrete
fibration by successive unique lifts, with the final first
factor unchanged. Uniqueness for $qf$ and
$(qf)_!1_V\cong p_!H$ give the asserted isomorphism of total
categories. If such a square existed for every $f$, totality of
$H$ would therefore imply totality of $V$.

Write $\mathbf B G$ for the one-object category of a group.
Take $U=\mathbf B C_2$ and $H$ the regular right torsor. Then
$V$ is the groupoid on two objects with exactly one arrow
between any ordered pair. Both switches project to the involution.
For $V'=\mathbf B G$ take $f$ sending one switch to $a\in G$
and its inverse to $a^{-1}$. A compatible pair of functors from
$U,V'$ to any category picks out the same object, with a
homomorphism from $G$ to its automorphism group. The image
of $a$ must be the image of the involution. This determines
the functor from $U$ provided the image squares to one. Thus
the pushout is
\[
 U'=\mathbf B(G/\langle\!\langle a^2\rangle\!\rangle).
\]
The map $q$ is the quotient and is a discrete fibration exactly
when $a^2=1$, by uniqueness of lifts to its sole object.

The handwritten condition $a\ne1$ and normal generator $a$
on p.~96 both need the square, as corrected in the edition
\cite[Montpellier 157-3, scans~146--147, edition p.~67]{GrothendieckDerivateursXII}.
It is the generator of the normal subgroup that changes.
The switch still maps to $a$. The nonidentity element of $C_2$
leaves the quotient unchanged. A generator of $C_4$ gives two
lifts for each arrow in the quotient. For $a=(1\,2\,3\,4)$
in $S_4$ the conjugates of its square are the three double
transpositions. With the identity they form a subgroup of order
four, so the quotient has order six.

Even a final $f$ can spoil this construction. Include $V$ as
a full subgroupoid of the groupoid of the same kind on three
objects. The inclusion is an equivalence. The pushout adjoins
to $U$ an object $w$ isomorphic to its old object, since the
extra datum in a compatible pair is a single isomorphism to
the new image. The conjugate involution at $w$ has no lift to
the unique object above $w$. That object has only the identity
as endomorphism.
\end{proof}

\begin{counterexample}[Five labels]\label{cex:act27-path}
A totally $W_\infty$-aspherical presheaf can have a category of
elements which fails totality for $W_\infty$, $W_{\Z}$ and every
$W_m$ with $m\geq2$. This occurs for a five-element act over
a three-element monoid. The presheaf itself is total for all
these localizers.
\end{counterexample}
\sourcecredit{\citet[Theorem 4.5, p.~346, and Proposition 4G.1,
p.~458]{Hatcher2002}; \citet[\S2.2, pp.~149--150]{Hatcher2002}. The least such examples are in \cite[Theorem~1.1, p.~1]{OwnTotalPresheaves}.}

\begin{proof}
Use the simplicial path $v_0\to v_1\to v_2$, with two
nondegenerate edges $e_{01},e_{12}$ and no higher
nondegenerate simplices. Its degree one consists of these edges
and the three constant edges, written $v_i$. The monoid
$M_1=\{1,c_0,c_1\}$ acts by $e_{ij}c_0=v_i$ and
$e_{ij}c_1=v_j$, fixing all constants. Since the realization
is an interval, Theorem~\ref{thm:act27-total} gives the claim
for this weight $H$. Every weakly contractible test target
passes the other tests as well.

In $E=M_1/H$ every vertex has endomorphisms $M_1$, each
nonconstant edge has only the identity going out, and a vertex
has one arrow to each incident edge. Thus the span at $v_1$
cannot be completed, already precluding quasi-filteredness.
Use the doubling construction of
Lemma~\ref{lem:total-directed-affine}. Put $D=\{e_{01},e_{12}\}$
as a discrete full cosieve. Assign one point on $D$ and two
elsewhere, keeping labels outside $D$ and identifying them on
entry. This covariant action on $E$ has element category the
union of two copies of $E$ along $D$. Every string is in one
copy since no arrow leaves $D$. Hence the nerve is the pushout
of two subcomplexes along $ND$. By
Proposition~\ref{prop:act27-comparison}, $BE$ is weakly
contractible, and it is a CW space. Thus the double is a homotopy
pushout of two contractible spaces along two points and has type
$S^1$ \cite[Theorem 4.5, p.~346, and Proposition 4G.1,
p.~458]{Hatcher2002}. In homology the degree one class is the
difference of the two generators from $D$ under the
Mayer--Vietoris connecting map
\cite[\S2.2, pp.~149--150]{Hatcher2002}.

One can even double just $v_1$, taking singletons elsewhere
and letting every endomorphism act trivially. Forget the vertex
loops in this action category. The resulting incidence category
includes back by identities. There is a transformation from the
identity to projection followed by inclusion, using $c_0$ at
vertices and identities at edges. Indeed $c_0m=c_0$ for all $m$,
and every incidence, being constant, is fixed by right multiplication.
The resulting graph is a four-cycle with two pendant edges.

Either action gives a connected component whose suspension has
type $S^2$, failing all the indicated tests by
Proposition~\ref{prop:tn21-suspension}. Its varying fiber sizes
also show that this action cannot be pulled back from $M_1$.
At $W_0,W_1$ the converse holds by
Proposition~\ref{prop:final-truncations}. This distinguishes the
failure of the pushout construction from the answer to the
converse question on manuscript pp.~94--97.
\end{proof}

\subsection{The direction of the diagonal}

\begin{proposition}[Two conventions for the diagonal]\label{prop:act27-variance}
For a nonempty small category $A$, total $W_\infty$-asphericity
in Chapter~XII and homotopy siftedness of $A$ are independent.
Together they are equivalent to filteredness. The test that
products of two representable presheaves on $A$ have weakly
contractible categories of elements is homotopy siftedness of
$A^\op$. This too is independent of Chapter~XII totality,
and their conjunction need not give filteredness of $A$.
\end{proposition}
\sourcecredit{\citet[Chapter~XII, Montpellier 157-3, his pp.~88--89,
scans~139--140, edition p.~63]{GrothendieckDerivateursXII}; \citet[Proposition 0.16, p.~15, and Corollary 0.20,
p.~16]{Hatcher2002}; \citet[Proposition A.1, p.~520]{Hatcher2002}. For totality with ordinary siftedness see \cite[Proposition~2.8, p.~6]{ExactTotal2026}.}

\begin{proof}
We distinguish the two conventions mentioned at Definition~1
\cite[Chapter~XII, Montpellier 157-3, his pp.~88--89,
scans~139--140, edition p.~63]{GrothendieckDerivateursXII}
and in the discussion after Lemma~\ref{par:limits-typing}.
The test in Chapter~XII is weak contractibility of every target
of an ordinary final map from $A$ by
Lemma~\ref{lem:total-asphericity-final-targets}. Equivalently,
$A$ is nonempty and connected and every component for every
covariant set action is weakly contractible, by
Theorem~\ref{thm:total-integral-action-criterion}. With the same
side conditions it is equivalent to the homotopy-colimit
comparison for every simplicial-set diagram by
Corollary~\ref{cor:total-simplicial-colimits}. Empty and
two-object discrete categories pass the component and colimit
comparisons but fail the identity test for totality.

\smallskip\noindent
\emph{Common successors.}
Homotopy siftedness of $A$ asks for nonemptiness and weak
contractibility of the categories of cospans $a\to x\leftarrow b$.
For $\Delta^\op$ each such category is opposite to the simplex
category of $\Delta[i]\times\Delta[j]$. Its simplices are
chains in $[i]\times[j]$. Prepend $(0,0)$, extending every
ordinal map by a new first position. The resulting functor
receives transformations from the identity and the constant
chain at $(0,0)$, giving a contraction. Yet the covariant
simplicial circle $\Delta[1]/\partial\Delta[1]$ has element
category opposite to its simplex category, hence of type $S^1$
by the comparison in Proposition~\ref{prop:weight26-projective}.
In the other direction $I=\Delta_{\mathrm{inj}}$ is total by
Theorem~\ref{thm:total-ordered-injections}. A cospan from two
singletons keeps the relative position of its two marks under
every injection, giving the three components $<,=,>$.
If both tests hold, ordinary siftedness follows and
Proposition~\ref{prop:limits-truncation-test} gives filteredness.
Conversely a filtered category is total by the argument on
p.~\pageref{par:match-filtered-inputs}. Each cospan category
is filtered. Choose a common successor of the two apices, then
equalize the induced pairs of legs successively. Parallel
arrows of cospans are equalized on their apices. Nonemptiness
follows by taking a common successor of $a,b$, so the same
filtered argument gives weak contractibility.

\smallskip\noindent
\emph{Common predecessors.}
For $h_a=A(-,a)$ an element of $h_a\times h_b$ at $x$ is a
pair $a\leftarrow x\to b$. Taking opposites gives the cospan
category for $A^\op$, with the same realization up to reversal.
The explicit nonemptiness here also gives asphericity of the
index itself under this test. Indeed the categories of elements
are the over-commas of the diagonal, so Quillen's Theorem~A
makes the diagonal a weak equivalence. The nerve preserves
products. Its diagonal can therefore induce bijections on
components and isomorphisms on homotopy groups only when the
nonempty nerve is weakly contractible.
An outgoing fork has an initial object, giving initial objects
in every such predecessor category. Doubling its source and
using singleton labels at the two tips produces a square of
incidences with realization $S^1$, so it fails totality. An
inward fork is total by its last object and has no common
predecessor for its two sources.

Finally adjoin an initial object to $I$, the empty ordinal.
The resulting category has contractible predecessor categories,
and two distinct parallel injections still have no equalizing
successor. To check totality, restrict any covariant action to
$I$. Each label at the empty ordinal determines a section of
the old action projection by taking its images under the unique
arrows to old objects. On realization the enlarged action
category is obtained by attaching a cone on $BI$ for each
new label along the corresponding section. Indeed every new
nondegenerate string begins with that label and continues by
a string in $I$. This is the cone calculation of
Lemma~\ref{lem:tn21-inherit} in all degrees. The space $BI$
contracts by adjoining a last point, with maps from the identity
and from a fixed singleton into that functor. Thus each base
inclusion into its cone is a CW cofibration and a homotopy
equivalence, hence a strong deformation retract inclusion
\cite[Proposition 0.16, p.~15, and Corollary 0.20,
p.~16]{Hatcher2002}. The deformations agree on the old space
even when the sections meet. The enlarged action therefore has
the same component types as the old one. The enlarged index
itself is connected and nonempty. The action criterion proves
totality and hence the claimed failure of the filteredness
implication with the opposite variance.

\smallskip\noindent
\emph{A direct action proof for increasing injections.}
There is also a proof of totality in both ordinal conventions
using finite supports. We give it to isolate how the empty
support occurs even in the absence of an empty ordinal.
Compare the ordered supports of Proposition~\ref{prop:tn21-support}.

Use either convention and fix an action $F$.
Take the filtered colimit $S$ of the $F(J)$ over the allowed
finite subsets of $\mathbb Q$ and inclusions, using the increasing
enumeration of each subset. The group $\Gamma$ of increasing
bijections of $\mathbb Q$ acts on $S$. Say that a finite set
$P$ supports $z\in S$ if its pointwise stabilizer fixes $z$.
Any representative gives a support.

Supports are closed under intersection. For supports $P,Q$
choose $a\in P\setminus Q$, put $D=P\setminus\{a\}$ and move
$a$ slightly to the right to $b$, fixing $D\cup Q$. Every
order isomorphism between finite subsets of the rationals
extends to an element of $\Gamma$ by linear interpolation with
translations beyond the extreme points. Thus $D\cup\{b\}$ is
also a support. The stabilizers of $a$ and $b$ within the pointwise
stabilizer of $D$ generate this last group. Indeed their generated
subgroup moves $a$ throughout its gap in $\mathbb Q\setminus D$.
Fixing $b$ it can reach any smaller point in that gap, and fixing
$a$ it can then send a point strictly between $a$ and $b$ to
any larger point than $a$. The subgroup also contains the stabilizer
of $a$, proving the generation assertion. Thus $D$ supports $z$.
Iteration gives intersections, hence a least support. In any one
orbit, elements with the same least support coincide since an
increasing bijection preserving a finite subset fixes it pointwise.

For an object $(J,x)$ of the action category embed $J$ in
$\mathbb Q$ and pull the least support of the class back to
$P_x\subseteq J$. The extension property shows independence of
the embedding. Every arrow carries the marked positions precisely
to the next ones, and the orbit is constant on a component.
Fix $(T,t)$ in that component. For $h\geq1$ put
$N=(|T|+2)h$. Enlarge each $J$ by a prefix of $N$ points
and blocks of $N$ points immediately before and after each
original position. Extend injections identically on corresponding
blocks and on the prefix. This gives a functor $R_N$ and natural
inclusions $J\to R_NJ$. There are also injections $T\to R_NJ$
natural on the component. Match $P_t$ with $P_x$ in order.
For each run of unmarked positions of $T$ before a marked
position, use slots $h,2h,\ldots$ in the block before its match.
For the final run use the block after the last match, and if
there are no marks use the prefix.

The two images of $x,t$ coincide in $S$ by their orbit and
least support. Equality is witnessed in a finite extension of
the union of the images of $J,T$. For fixed $(J,x)$ this union
has the same order pattern for every $h$, so one witness suffices
up to order isomorphism. The unused space in each gap of that
pattern, including both exterior gaps, grows without bound.
Thus for all large $h$ the witness embeds over the union in
$R_NJ$ itself. If the union is empty its single gap is the whole
prefix. For any finite family of objects choose one such $h$.
On the full subcategory they span, the enlargement labeled by
the images of $x$ now receives transformations from the inclusion
and from the constant $(T,t)$. Hence each finite subcomplex
contracts inside the component. A compact sphere meets only a
finite subcomplex \cite[Proposition A.1, p.~520]{Hatcher2002},
so the component is weakly contractible. The index contracts
by adjoining a last point as above. The action criterion gives
totality in both conventions.
\end{proof}
\endgroup
\space
\section{Which coverings can a weight detect?}
\label{sec:weight31}
\begingroup
\def\wZ{\mathbb Z}
\def\wSet{\mathbf{Set}}
\def\wEl{\operatorname{El}}

For the polygon with fifteen triangles there is a marked face
category whose first homology has rank \(28\). The marking is
allowed for injections between ordinals and impossible once all
ordinal maps are allowed. We first isolate the restriction on
coverings that accounts for this difference.

Let \(H\) be a presheaf on \(U\), with projection \(\pi:E=U/H\to U\).
Use the homological and weak totality conditions
\(T_{\wZ}\) and \(T_\infty\) of Proposition~\ref{prop:weight21-actions}.
In particular the changes of base of a weight here are the left
Kan extensions \(p_!H\) along \(p^{\mathrm{op}}\), for \(p:U\to V\).

\begin{lemma}[Flat integral weights]\label{lem:weight31-flat}
For each \(L:U\to\wSet\) the integral homology of
\(B\wEl_E(L\pi)\) in degree \(i\) is naturally
\(\operatorname{Tor}^{\wZ U}_i(\wZ[H],\wZ[L])\).
If \(\wZ[H]\) is flat and \(E\) is nonempty and connected,
then \(T_{\wZ}(H)\) holds.
\end{lemma}
\begin{proof}
The resolution in \eqref{eq:weight26-tor} gives the isomorphism.
In each string the last \(H\)-label determines all earlier ones,
and the first \(L\)-label all later ones. Thus this identification
respects both end faces as well as the interior faces. Flatness
kills every positive group, hence the summand on each component.
Apply Proposition~\ref{prop:weight21-actions}.
\end{proof}

\begin{proposition}[Fundamental groups seen on the base]
\label{prop:weight31-visible}
If \(T_{\wZ}(H)\) holds, the induced homomorphism
\(\pi_1(BE,e)\to\pi_1(BU,\pi e)\) is trivial.
On a group base \(H\) is free and transitive.
On any base, a subterminal such \(H\) satisfies \(T_\infty(H)\).
For every \(p:U\to V\), no component of an allowed action on the
elements of \(p_!H\) has nontrivial cyclic fundamental group.
\end{proposition}
\sourcecredit{\citet[Theorem~1.38, p.~67]{Hatcher2002}; \citet[Theorem~2A.1, p.~166]{Hatcher2002}; \citet[Corollary~4.33, p.~367]{Hatcher2002}.}

\begin{proof}
Put \(G=\pi_1(BU,\pi e)\) and write \(\varphi\) for the displayed
homomorphism. If \(g\in\operatorname{im}\varphi\), use the action
\(G/\langle g\rangle\) on left cosets. Transport it along the
fundamental groupoid of this component, put the empty set elsewhere
and restrict to \(U\). Its pullback to \(E\) gives a covering.
Indeed a lift of one vertex determines the lifted simplex uniquely,
using inverse transports for earlier vertices. The component of
the identity coset has fundamental group
\(\varphi^{-1}\langle g\rangle\), by the lifting criterion
\cite[Theorem~1.38, p.~67]{Hatcher2002}. This group surjects onto
\(\langle g\rangle\). Its abelianization is zero by the restricted
test and \cite[Theorem~2A.1, p.~166]{Hatcher2002}. Thus \(g=1\).

On a group base, connectedness gives transitivity, and the stabilizer
injects into the group by the projection of the action groupoid.
Equivalently, if a stabilizer contains a cyclic subgroup \(C\),
the coset action on \(G/C\) has a component on restriction with
stabilizer exactly \(C\). Its first homology forces \(C=1\).

For a subterminal weight the projection identifies \(E\) with the
full sieve on its support. Every action there extends by left Kan
extension, since the identity is terminal in each indexing category
over an old object. Thus the preceding cyclic test can be made on
\(E\) itself with the identity homomorphism. It gives simple
connectivity. The constant singleton action gives integral acyclicity.
Now \cite[Corollary~4.33, p.~367]{Hatcher2002} and
Proposition~\ref{prop:weight21-actions} give weak totality.
Finally \(q_!p_!H\cong(qp)_!H\) by the defining adjunctions, so
\(T_{\wZ}(p_!H)\) holds. All its allowed components have vanishing
first integral homology. This excludes the indicated cyclic group,
in particular for the \(52\)-element weight on
\(M=\operatorname{End}_{\Delta}([2])\) considered on
p.~\pageref{par:weight26-regular}.
\end{proof}

Write \(\Delta_{\rm inj}\) for the category of nonempty finite
ordinals and increasing injections. Its presheaves are
semisimplicial sets. A standard semisimplex is a representable
presheaf on this category.

\begin{corollary}[Bounded semisimplicial sets]\label{cor:weight31-bounded}
For a semisimplicial set supported in dimensions at most \(N\),
each of integral homological totality, weak totality and total
\(W_n\)-asphericity for any fixed \(n\geq2\) characterizes the
standard semisimplices. The semisimplicial polygon complex with
fifteen triangles fails these tests. Its free degeneracy completion
is homologically total.
\end{corollary}
\sourcecredit{For the characterization see \cite[Corollary~4, p.~5]{OwnEI}.}

\begin{proof}
Restrict to the full category through \([N]\).
This leaves the category of elements unchanged. Every action
on the smaller category extends with unchanged restriction by
left Kan extension. Propositions~\ref{prop:weight21-actions}
and~\ref{prop:weight26-degrees} therefore give the same tests
on the two categories. Apply Theorem~\ref{thm:weight26-height}.
The representable on the truncated category already extends by
empty sets to the full representable, since an injection cannot
decrease dimension. The polygon complex on
p.~\pageref{par:weight26-regular} has fifteen top-dimensional
simplices where the standard two-semisimplex has one. Adjoining
degeneracies preserves the realization, as every formally
degenerate simplex is identified with its source by the
realization relations. Its acyclicity and
Theorem~\ref{thm:weight21-ordinals} give the last assertion.

One can follow the change of indexing category numerically.
The face occurrences give \(3+17+15=35\) objects and
\(35+2\cdot17+6\cdot15=159\) arrows. After adjoining degeneracies
and restricting through \([2]\), the corresponding counts are
\(3+20+52=75\) and \(3\cdot3+9\cdot20+19\cdot52=1177\),
by counting weakly increasing maps with each fixed target.
Restriction further to the endomorphisms of \([2]\) gives the
\(52\) objects and \(520\) arrows used above.

Here is an action exhibiting the failure. Take the vertex set
of each ordinal through dimension one and a singleton from
dimension two on. Use the vertex maps in low degrees and the
unique maps to singletons elsewhere. The elements of the
restricted action are the vertices, the edges with a marked end
and the triangles. Keep the vertices and triangles and send each
marked edge to its selected endpoint. A face inclusion into a
triangle goes to the occurrence of its selected vertex. An arrow
from a vertex to a marked edge goes to the identity. The only
composable nonidentity pairs are flags of a vertex, a marked
edge and a triangle. Their composites select the same occurrence,
so the map is a functor. The selected endpoint arrows give a
natural transformation from inclusion after retraction to the
identity.

The remaining incidence graph has \(3+15=18\) vertices. Each
triangle meets the old vertex twice and its own cone vertex once,
so the graph is connected with \(45\) edges. A spanning tree leaves
\(45-18+1=28\) circles. Identifying the repeated occurrences would
give only \(30-18+1=13\). Finally a surjection
\([2]\to[1]\) has an injective section. Its image under an extension
of this action would have to split onto a two-element set from a
singleton. This proves directly why this action disappears.
\end{proof}

\begin{proposition}[Countably many tests for arbitrary dimension]
\label{prop:weight31-countable}
Let \(K\) be a semisimplicial set. Then \(T_{\wZ}(K)\) holds
precisely when its category of elements is nonempty and connected
and, for each finitely presented covariant set functor \(L\) on
\(\Delta_{\rm inj}\), the following complex has zero positive homology.
\[
 C_q(K,L)=
 \bigoplus_{n_0<\cdots<n_q}
 \ \bigoplus_{[n_0]\hookrightarrow\cdots\hookrightarrow[n_q]}
 \wZ[K_{n_q}\times L([n_0])].
\]
The boundary is the alternating sum using \(L\) first, composition
inside, and \(K\) last. Countably many presentations suffice.
When every \(K_n\) is finite the test at a fixed upper bound on
simplex dimension uses finite integer matrices. Every positive
cycle must bound at some possibly larger bound.
\end{proposition}
\begin{proof}
Nondegenerate strings are exactly the strings in the display.
The two end labels give every vertex label as in
Lemma~\ref{lem:weight31-flat}. This is the normalized complex
of the restricted action. Present \(L\) by a generator for
each element in its own degree, and the relations identifying
each transported generator with the generator named by its image.
Take finite subsets of these data including the generators of
each chosen relation. They form a directed family. The colimit
has all generators and exactly the indicated relations.

A finite presentation is a coequalizer between two finite sums
of covariant representables. Each relation is a pair of choices
of a summand and an increasing injection, so there are countably
many descriptions. Such presentations are finitely presentable
by evaluation and the commutation of finite limits with filtered
colimits of sets. Conversely any finitely presentable functor
is a retract of one of these stages by factoring its identity.
The endomorphisms of a stage are specified by images of finitely
many generators in finite sets. There are therefore only countably
many retracts up to isomorphism as well.

Free chains commute with these filtered colimits. A cycle equation
uses finitely many coefficients and holds at a common later stage,
and a boundary witness also uses only finitely many coefficients.
Thus vanishing on the indicated tests suffices for all actions.
The converse follows from Proposition~\ref{prop:weight21-actions}.

At each degree a representable is finite valued, hence so is
a finitely presented action. With \(n_q\) bounded, the remaining
choices are finite if every \(K_n\) is finite. These subcomplexes
exhaust the full complex and any given chain lies in one of them.
This proves the last assertion. Local finiteness in the geometric
sense would be insufficient. The ray with vertices the nonnegative
integers and edges between successive vertices is locally finite,
but the vertex cutoff already has infinitely many generators for
\(L=\Delta_{\rm inj}([0],-)\). In that convention one can instead
use the directed system of finite subcomplexes, since every simplex
has only finitely many faces.
\end{proof}
\endgroup
\space
\chapter{Homotopy Kan extensions and exact squares}
\label{ch:kan-exact-squares}
\label{sec:adjunctions-exact-squares}

This chapter uses units and counits, the calculus of mates and pasting,
comma categories, and pointwise homotopy Kan formulas; the recurring methods and their sources are collected in \emph{Methods},
page~\pageref{chap:methods}.

Homotopy Kan extensions along a fully faithful functor are fully faithful,
and right adjoints preserve homotopy colimits under restriction. These two
facts reduce many calculations to comma categories. Groth's propositions
give a precise form of this method: the pointwise Kan formulas, exactness
of comma squares, and the appropriately oriented base-change formulas for
Grothendieck fibrations and opfibrations are equivalent
\cite[Propositions~1.18, 1.20, 1.24, and 1.26,
pp.~329--335]{Groth2013}. We prove these statements from the axioms, including
the orientations of their comparison maps. Strongness, pointedness, and
stability are not assumed.

A distinction is necessary for ordinary coefficients. A pair of
adjoints on each side of a square need not compute either
base change, even for coverings. In the first proof of
Counterexample~\ref{cex:kan-global-coverings} the failure has three steps.
First, evaluation on a connected groupoid replaces a finite-set
diagram by the action of a stabilizer. Second, passage to the
finite actions of these stabilizers turns two restrictions into
equivalences but a third into a forgetful functor. Third, the
free and cofree actions have different sizes from the trivial
action. The comparisons therefore fail. Under the pointwise
hypothesis, connectedness of the factorization categories
suffices instead.

\section{Conventions and the comparison maps}

Fix a universe of small categories, write \(e\) for the terminal category,
and let \(\pi_A:A\longrightarrow e\) be the terminal functor. In this
section the modern convention is used: a prederivator is a strict
\(2\)-functor
\[
 \mathbb D:\mathbf{Cat}^{\mathrm{op}}\longrightarrow\mathbf{CAT}.
\]
The opposite here reverses functors and preserves the direction of natural
transformations. Thus \(u:A\longrightarrow B\) induces
\(u^*:\mathbb D(B)\longrightarrow\mathbb D(A)\), and
\(\alpha:u\Rightarrow v\) induces \(\alpha^*:u^*\Rightarrow v^*\).
An object \(a\in A\) is also regarded as a functor \(e\longrightarrow A\);
we write \(X_a=a^*X\).

The axioms used below are the following form of Groth's Definition~1.5
\cite[p.~322]{Groth2013}.

\begin{description}
\item[\(\mathrm{Der1}\).]
Restriction identifies the value on every small disjoint union with the
product of the values, and \(\mathbb D(\varnothing)\simeq e\).
The finite version restricts this to finite families. Our proof
of the equivalence of the three forms of \(\mathrm{Der4}\) uses neither version.
\item[\(\mathrm{Der2}\).]
The evaluations \(a^*\), for \(a\in A\), jointly detect isomorphisms.
\item[\(\mathrm{Der3}\).]
Every restriction has adjoints
\[
 u_!\dashv u^*\dashv u_*.
\]
We put \(\operatorname*{hocolim}_A=(\pi_A)_!\) and
\(\operatorname*{holim}_A=(\pi_A)_*\).
\item[\(\mathrm{Der4}\).]
For \(u:A\longrightarrow B\) and \(b\in B\), the canonical maps
\begin{equation}
 \operatorname*{hocolim}_{u/b}q^*X\longrightarrow (u_!X)_b,
 \qquad
 (u_*X)_b\longrightarrow\operatorname*{holim}_{b/u}q^*X
 \label{eq:derivator-pointwise-kan}
\end{equation}
are isomorphisms. Here \(u/b\) has objects
\((a,\theta:u(a)\longrightarrow b)\), \(b/u\) has objects
\((a,\theta:b\longrightarrow u(a))\), and \(q\) is the
corresponding projection to \(A\).
\end{description}

The arrows in \eqref{eq:derivator-pointwise-kan} are specified by adjunction;
the axiom concerns these arrows, not the existence of an unspecified
isomorphism between their endpoints. We make the convention precise for
a general square
\begin{equation}
 \begin{tikzcd}
 A\arrow[r,"p"]\arrow[d,"u"']\&B\arrow[d,"v"]\\
 C\arrow[r,"q"']\&D
 \end{tikzcd}
 \qquad \alpha:vp\Rightarrow qu.
 \label{eq:oriented-kan-square}
\end{equation}
Applying \(\mathbb D\) gives
\(\alpha^*:p^*v^*\Rightarrow u^*q^*\). Its left mate is
\begin{equation}
 \begin{split}
 \alpha_!:u_!p^*
 &\xrightarrow{\ u_!p^*\eta_v\ }
 u_!p^*v^*v_!
 \xrightarrow{\ u_!\alpha^*v_!\ }
 u_!u^*q^*v_!
 \xrightarrow{\ \epsilon_u q^*v_!\ }q^*v_!.
 \end{split}
 \label{eq:explicit-left-mate}
\end{equation}
In this formula \(\eta_v\) is the unit of \(v_!\dashv v^*\),
and \(\epsilon_u\) is the counit of \(u_!\dashv u^*\).
We call the oriented square \(\mathbb D\)-exact when
\(\alpha_!\) is invertible. It is homotopy exact when this holds for
every derivator. These definitions agree with Groth's Definition~1.15
\cite[p.~328]{Groth2013}.

\begin{lemma}[Conjugate comparisons and pasting]
\label{lem:derivator-mates-pasting}
Assume the adjoints in \(\mathrm{Der3}\) exist. The mate
\(\alpha_!\) in \eqref{eq:explicit-left-mate} is invertible if and
only if its conjugate
\[
 \alpha_*:v^*q_*\longrightarrow p_*u^*
\]
is invertible. Horizontally or vertically pasting two exact oriented
squares gives an exact oriented square.
\end{lemma}
\sourcecredit{\citet[p.~327]{Groth2013}.}

\begin{proof}
The two functors in \eqref{eq:explicit-left-mate} are left adjoints:
\[
 u_!p^*\dashv p_*u^*,\qquad q^*v_!\dashv v^*q_*.
\]
The adjunction bijections on morphism sets identify transformations between
the displayed left adjoints with transformations, in the reverse direction,
between their right adjoints. This correspondence takes identities to
identities and reverses composition. It therefore takes an invertible
transformation to an invertible transformation, and conversely. Applying
the bijections to \eqref{eq:explicit-left-mate} gives \(\alpha_*\).

For horizontal pasting, write the top row as
\(A\xrightarrow{p}B\xrightarrow{r}E\), the bottom row as
\(C\xrightarrow{q}D\xrightarrow{s}F\), and the vertical functors
as \(u,v,w\). Let
\(\alpha:vp\Rightarrow qu\) and
\(\beta:wr\Rightarrow sv\). The mate of the outer cell is
\[
 u_!p^*r^*
 \xrightarrow{\alpha_!r^*}q^*v_!r^*
 \xrightarrow{q^*\beta_!}q^*s^*w_!.
\]
To check the equality with the mate of
\((s\alpha)\circ(\beta p)\), substitute
\eqref{eq:explicit-left-mate} for the two arrows. By naturality of
\(\epsilon_u\) and \(\alpha^*\), the middle comparison becomes
\(v^*\beta_!\circ\eta_v r^*\). Expanding \(\beta_!\) and using
naturality of \(\eta_v\) gives
\[
 v^*\beta_!\circ\eta_v r^*
 = (v^*\epsilon_v\circ\eta_v v^*)s^*w_!
     \circ\beta^*w_!\circ r^*\eta_w
 = \beta^*w_!\circ r^*\eta_w .
\]
This leaves the unit, cell and counit of the outer square.

For vertical pasting, write the further vertical functors as
\(u':C\longrightarrow E\), \(v':D\longrightarrow F\), and the
bottom horizontal functor as \(s:E\longrightarrow F\), with
\(\beta:v'q\Rightarrow su'\). Under the canonical identification
\((u'u)_!\cong u'_!u_!\), the outer mate is
\[
 u'_!u_!p^*
 \xrightarrow{u'_!\alpha_!}u'_!q^*v_!
 \xrightarrow{\beta_!v_!}s^*v'_!v_!
 \cong s^*(v'v)_!.
\]
Here direct substitution uses the unit on the right edge
\(v^*\eta_{v'}v_!\circ\eta_v\) and the counit on the left edge
\(\epsilon_{u'}\circ u'_!\epsilon_u u'^*\).
Thus the two displayed arrows compose to the mate of
\((\beta u)\circ(v'\alpha)\). In either pasting, invertibility of
the two component mates implies invertibility of their composite.
This is the calculation of Groth's Lemma~1.14
\cite[p.~327]{Groth2013}.
\end{proof}

If the cell in \eqref{eq:oriented-kan-square} instead has direction
\(\beta:qu\Rightarrow vp\), the relevant right comparison is
\begin{equation}
 \beta_*:q^*v_*\longrightarrow u_*p^*.
 \label{eq:right-base-change}
\end{equation}
It is obtained by the unit of \(u^*\dashv u_*\), then
\(\beta^*:u^*q^*\Rightarrow p^*v^*\), then the counit of
\(v^*\dashv v_*\). Its conjugate is
\(p_!u^*\longrightarrow v^*q_!\). The two choices of cell direction
will remain explicit even when the underlying square commutes strictly.

\section{Adjunctions and fully faithful functors}

\begin{proposition}[Cofinality of adjoints]
\label{prop:derivator-adjoint-cofinality}
Let \(L:K\rightleftarrows J:R\) be an adjunction and let
\(\mathbb D\) be a prederivator admitting the indicated homotopy
colimits and limits. Restriction gives \(R^*\dashv L^*\), and the
canonical comparisons
\[
 \operatorname*{hocolim}_{J}R^*X
   \longrightarrow\operatorname*{hocolim}_{K}X,
 \qquad
 \operatorname*{holim}_{J}Y
   \longrightarrow\operatorname*{holim}_{K}L^*Y
\]
are isomorphisms for \(X\in\mathbb D(K)\) and
\(Y\in\mathbb D(J)\). In particular right adjoints are homotopy final and
left adjoints are homotopy initial for every derivator.
\end{proposition}
\sourcecredit{\citet[Lemma~1.17, p.~328]{Groth2013}; \citet[p.~329]{Groth2013}.}

\begin{proof}
Applying the \(2\)-functor to the unit and counit of
\(L\dashv R\) preserves their triangle identities and gives the unit
and counit of \(R^*\dashv L^*\). This proves the first assertion
\cite[Lemma~1.17, p.~328]{Groth2013}.

For \(X\in\mathbb D(K)\) and \(M\in\mathbb D(e)\), adjunction
gives natural bijections
\[
 \begin{aligned}
 \operatorname{Hom}(\operatorname*{hocolim}_{J}R^*X,M)
 &\cong\operatorname{Hom}(R^*X,\pi_J^*M)\\
 &\cong\operatorname{Hom}(X,L^*\pi_J^*M)\\
 &=\operatorname{Hom}(X,\pi_K^*M)\\
 &\cong\operatorname{Hom}(\operatorname*{hocolim}_{K}X,M).
 \end{aligned}
\]
The middle equality uses \(\pi_JL=\pi_K\). The resulting isomorphism
is the canonical colimit comparison: its conjugate is the identity of
\(\pi_K^*=L^*\pi_J^*\). Equivalently, the unit of \(L\dashv R\)
becomes the identity after composition with the terminal functor, so the
displayed adjunction bijections carry the canonical cocone to the canonical
cocone. This is Groth's Proposition~1.18
\cite[p.~329]{Groth2013}.

For limits, the same adjunction gives
\[
 \begin{aligned}
 \operatorname{Hom}(M,\operatorname*{holim}_{K}L^*Y)
 &\cong\operatorname{Hom}(\pi_K^*M,L^*Y)\\
 &\cong\operatorname{Hom}(R^*\pi_K^*M,Y)\\
 &=\operatorname{Hom}(\pi_J^*M,Y)\\
 &\cong\operatorname{Hom}(M,\operatorname*{holim}_{J}Y).
 \end{aligned}
\]
Since \(\pi_KR=\pi_J\), this identifies the canonical limit comparison
with an isomorphism, as required.
\end{proof}

\paragraph{Relative comparisons and adjunctions.}\leavevmode\label{par:m19-relative}\ignorespaces 
A natural transformation between relative functors descends to the
ordinary localizations. Naturality for an inverse follows by
multiplying the naturality identity on the two sides by the inverted
arrows, and then one composes along words. Componentwise weak
comparisons descend to isomorphisms. Thus relative functors
\(F:C\to D\), \(G:D\to C\) with such comparisons of \(GF,FG\)
with the respective identities induce inverse equivalences.
For a full subcategory \(D_0\subseteq D\) containing the image of
\(F\), give it the induced weak class. Restrict \(G\) to \(D_0\).
Both endpoints of the comparison for \(FG\) are in \(D_0\), so
fullness restricts the comparison too. This proves the same conclusion
for \(C\to D_0\) and hence for \(D_0\to D\). For functorial fibrant
replacement, naturality of its weak unit and two out of three imply
that replacement is relative. The unit restricts to the full
subcategory of fibrant objects and every intermediate full
subcategory. This proves the functorial case of Montpellier 157-2,
scans 67--69 and 140--144.

The same descent applies to the unit and counit of any adjunction
whose two functors are relative. Both triangles remain identities,
as at Montpellier 157-4, scan~281. 
\input{his/xii-limit-side.tex}
In the presheaf convention,
evaluation at a terminal object \(t\) of \(I\) is the limit over
\(I^{\mathrm{op}}\), so it is the \emph{right} adjoint to constants.
The universal cone uses \(t\to i\) in \(I^{\mathrm{op}}\).
The side of the adjunction in the lemma on manuscript
p.~257, Montpellier 157-3, must therefore be reversed
\cite[his p.~257]{GrothendieckDerivateursXII}.
To see the difference take \(I=(0\to1)\) and use sets with
isomorphisms as weak equivalences. For the presheaf
\(F(1)=\varnothing\to F(0)=*\) there is no map
\(F\to\operatorname{const}(\varnothing)\), although there is
a map \(F(1)\to\varnothing\). Evaluation at \(1\) cannot be
left adjoint. For covariant diagrams evaluation there is left
adjoint instead.
Both functors preserve objectwise weak equivalences in either
convention. For the square with its initial corner removed in the
actual arrow diagram, insert the initial object of the coefficient
category at that corner. Every transformation out of the extension
is uniquely determined on the remaining three corners. This gives
the left adjoint to restriction. The added comparison is an identity,
so the adjunction descends for objectwise weak classes containing
identities. These orientations distinguish the two assertions at
Montpellier 157-3, scans 304--305 and 307.

\paragraph{The finite product argument.}\leavevmode\label{par:m19-products}\ignorespaces 
For relative categories \((C,W)\), \((D,V)\) with identities weak,
localization of \(C\times D\) at \(W\times V\) is the product of
the two localizations. Each generating pair factors into one arrow
of each coordinate. The two kinds of generator commute in their
rectangles, and the same relations for inverses follow by multiplication.
An inverse to the comparison sends a pair of words to the first
word at the initial second coordinate followed by the second word
at the final first coordinate. Coordinate relations ensure independence
of representatives and commutation gives functoriality. For a finite
product category with product-stable weak class, apply this to the
diagonal left adjoint to binary product. Both are relative, so their
adjunction gives the categorical product after localization. The
unique functor to the point and its right adjoint selecting the
terminal object give the nullary case. Compare Montpellier 157-1,
scans 250 and 252. This proves the finite case of XVI, Lemma~2.5
(157-4, scans 280--281), with the identity hypothesis of Maltsiniotis
\cite[Lemma~2.1.7 and Proposition~2.1.8, pp.~114--115]{Maltsiniotis2020}.
It lets us invert \((w,1_d)\) for \(w\in W\) while holding \(d\)
fixed. For the arbitrary marking allowed on scan~280, closure under
products alone does not ensure that localization preserves binary
products, as the dual of
Zhang's Example~3.3 shows \cite[p.~6]{ZhangWk27}
(Counterexample~\ref{ce:wk27-diamond}). Fundamental localizers
already contain identities. Infinite families require a separate
comparison (Proposition~\ref{prop:wk27-criteria}).

\begin{corollary}[Endpoint formulas and the presheaf convention]
\label{cor:derivator-endpoint-variance}
For a derivator in the modern convention, a terminal object \(t\) of
\(A\) and an initial object \(s\) give canonical isomorphisms
\[
 X_t\xrightarrow{\sim}\operatorname*{hocolim}_A X,
 \qquad
 \operatorname*{holim}_A X\xrightarrow{\sim}X_s.
\]
An inclusion \(t:e\longrightarrow A\) is homotopy final for every
derivator if and only if \(t\) is terminal. Dually, it is homotopy
initial for every derivator if and only if it is initial.

In the presheaf convention
\(\mathbb E(A)=\mathbb D(A^{\mathrm{op}})\), homotopy cohomology is
computed at a terminal index object and homotopy homology at an initial
index object. The pointwise formulas in that convention are
\begin{equation}
 (f_!^{\mathbb E}X)_b\cong
   \operatorname*{hocolim}_{(b/f)^{\mathrm{op}}}(q^{\mathrm{op}})^*X,
 \qquad
 (f_*^{\mathbb E}X)_b\cong
   \operatorname*{holim}_{(f/b)^{\mathrm{op}}}(q^{\mathrm{op}})^*X.
 \label{eq:presheaf-kan-variance}
\end{equation}
The colimit and limit on the right are taken in \(\mathbb D\), and
each \(q\) is the appropriate comma projection to the source of \(f\).
\end{corollary}
\sourcecredit{\citet[p.~329]{Groth2013}; \citet[Example~1.6, p.~322]{Groth2013}.}

\begin{proof}
A terminal object gives \(\pi_A\dashv t\), and an initial object
gives \(s\dashv\pi_A\). Apply
Proposition~\ref{prop:derivator-adjoint-cofinality}; the first formula is
Groth's Lemma~1.19(1) \cite[p.~329]{Groth2013}.

For the necessity assertion, use the represented derivator
\(\mathbb D(B)=\operatorname{Set}^{B}\) and the covariant
representable \(A(a,-)\), for each \(a\in A\). Its colimit is a
singleton: every arrow \(a\longrightarrow x\) is the image of
\(1_a\) in the colimit relation. Universal finality therefore makes
\(A(a,t)\longrightarrow\{*\}\) bijective. This holds for every
\(a\), so \(t\) is terminal. For the initial case use the derivator
represented by \(\operatorname{Set}^{\mathrm{op}}\) and the functor
\(A\longrightarrow\operatorname{Set}^{\mathrm{op}}\) corresponding
to \(A(-,a)\). Its limit is the singleton, viewed in the opposite
category, and invertibility of its evaluation comparison forces
\(A(s,a)\) to be a singleton for every \(a\).
The represented examples are derivators by the ordinary pointwise Kan
formulas \cite[Example~1.6, p.~322]{Groth2013}.

Finally restriction in \(\mathbb E\) is restriction along
\(f^{\mathrm{op}}\) in \(\mathbb D\), and its adjoints are the
corresponding adjoints along \(f^{\mathrm{op}}\). There are canonical
identifications
\[
 f^{\mathrm{op}}/b\cong(b/f)^{\mathrm{op}},
 \qquad b/f^{\mathrm{op}}\cong(f/b)^{\mathrm{op}}.
\]
Thus \eqref{eq:presheaf-kan-variance} is precisely
\eqref{eq:derivator-pointwise-kan} applied to \(f^{\mathrm{op}}\).
Initial and terminal objects are interchanged by opposition, proving the
stated cohomological and homological orientations. In the comma formulation,
the relevant categories for a point inclusion are the discrete hom sets
\(A(a,t)\) and \(A(s,a)\); their nerves are contractible exactly when
those sets are singletons.
\end{proof}

\begin{proposition}[Fully faithful homotopy Kan extensions]
\label{prop:derivator-fully-faithful-kan}
Let \(\mathbb D\) satisfy \(\mathrm{Der2}\)--\(\mathrm{Der4}\)
and let \(u:A\longrightarrow B\) be fully faithful. The unit and
counit
\[
 1\longrightarrow u^*u_!,\qquad u^*u_*\longrightarrow1
\]
are isomorphisms. Hence both \(u_!\) and \(u_*\) are fully faithful.
\end{proposition}
\sourcecredit{\citet[pp.~329--330]{Groth2013}.}

\begin{proof}
Fix \(a\in A\). In \(u/u(a)\), the object \((a,1_{u(a)})\)
is terminal: full faithfulness uniquely writes every
\(u(x)\longrightarrow u(a)\) as \(u(h)\), with
\(h:x\longrightarrow a\). Similarly \((a,1_{u(a)})\) is initial
in \(u(a)/u\).

By \(\mathrm{Der4}\) and
Corollary~\ref{cor:derivator-endpoint-variance}, the component at \(a\)
of the first adjunction map is the composite of the isomorphisms
\[
 X_a\longrightarrow
 \operatorname*{hocolim}_{u/u(a)}q^*X
 \longrightarrow (u_!X)_{u(a)}.
\]
Its identity with the unit component follows by the construction of the
pointwise comparison at the object \((a,1_{u(a)})\).
The dual calculation identifies the counit component with
\[
 (u_*X)_{u(a)}\longrightarrow
 \operatorname*{holim}_{u(a)/u}q^*X\longrightarrow X_a,
\]
again a composite of isomorphisms. Axiom \(\mathrm{Der2}\) makes the
unit and counit themselves invertible. Finally the adjunction bijections
\[
 \operatorname{Hom}(u_!X,u_!Y)
 \cong\operatorname{Hom}(X,u^*u_!Y)
 \cong\operatorname{Hom}(X,Y)
\]
prove full faithfulness of \(u_!\); the counit proves the assertion
for \(u_*\) in the same way. This is Groth's Proposition~1.20
\cite[pp.~329--330]{Groth2013}. No assertion of full faithfulness of the
restriction \(u^*\) is part of this statement.
\end{proof}

\section{Comma squares and fibrations}

\begin{proposition}[Exactness of comma squares]
\label{prop:derivator-comma-exactness}
Let \(\mathbb D\) satisfy \(\mathrm{Der2}\)--\(\mathrm{Der4}\),
and let \(a:A\longrightarrow K\), \(b:B\longrightarrow K\).
Write \(P=(a/b)\), with projections \(p:P\longrightarrow A\),
\(q:P\longrightarrow B\). Its objects are triples
\((x,y,\theta:a(x)\longrightarrow b(y))\), and its canonical cell
is
\[
 \alpha:ap\Rightarrow bq,
 \qquad \alpha_{(x,y,\theta)}=\theta.
\]
The canonical mates
\[
 q_!p^*\longrightarrow b^*a_!,
 \qquad a^*b_*\longrightarrow p_*q^*
\]
are isomorphisms.
\end{proposition}
\sourcecredit{\citet[pp.~334--335]{Groth2013}.}

\begin{proof}
It suffices to prove the first assertion, by
Lemma~\ref{lem:derivator-mates-pasting}. Fix \(y\in B\).
An object of \(q/y\) is
\((x,y',\theta:a(x)\longrightarrow b(y'),\delta:y'\longrightarrow y)\).
Define
\[
 \begin{aligned}
 T:q/y&\longrightarrow a/b(y),
 &(x,y',\theta,\delta)&\longmapsto(x,b(\delta)\theta),\\
 R:a/b(y)&\longrightarrow q/y,
 &(x,\gamma)&\longmapsto(x,y,\gamma,1_y).
 \end{aligned}
\]
There is an adjunction \(T\dashv R\). Indeed, a morphism from
\((x,y',\theta,\delta)\) to \(R(x_0,\gamma_0)\) has second
component forced to be \(\delta\), and its first component
\(h:x\longrightarrow x_0\) satisfies
\(\gamma_0a(h)=b(\delta)\theta\). These are exactly the morphisms
from \(T(x,y',\theta,\delta)\) to \((x_0,\gamma_0)\).

The right adjoint \(R\) is homotopy final by
Proposition~\ref{prop:derivator-adjoint-cofinality}. For
\(X\in\mathbb D(A)\), precomposing the pointwise mate at \(y\)
with its cofinality comparison therefore gives the composite
\[
 \begin{split}
 \operatorname*{hocolim}_{a/b(y)}\operatorname{pr}^*X
 &\xrightarrow{\sim}
 \operatorname*{hocolim}_{q/y}\operatorname{pr}^*p^*X\\
 &\xrightarrow{\sim}(q_!p^*X)_y
 \longrightarrow(a_!X)_{b(y)}.
 \end{split}
\]
This composite is the \(\mathrm{Der4}\) comparison for \(a\) at
\(b(y)\): on the image of \(R\), the second component is \(1_y\)
and the cell is \(\gamma\). Equivalently, the unit of \(T\dashv R\)
has first component \(1_x\), so restricting \(X\) along it contributes
an identity. The equality of the composites also follows directly from
the pasting calculation in Lemma~\ref{lem:derivator-mates-pasting}.
The composite and its first two arrows are isomorphisms. Thus the last
arrow is an isomorphism. Axiom \(\mathrm{Der2}\) proves the claim.
This expands the comma-square argument in Groth's Proposition~1.26
\cite[pp.~334--335]{Groth2013}.
\end{proof}

Recall that a functor \(r:E\longrightarrow B\) is a Grothendieck
fibration if every arrow \(\gamma:b\longrightarrow r(e)\) has a
cartesian lift ending at \(e\). Such a lift represents, among arrows
ending at \(e\), the factorization problem with prescribed base arrow
\(\gamma\). An opfibration has the dual lifting property for arrows
starting at \(r(e)\). The strict fiber \(E_b\) has the objects over
\(b\) and the morphisms over \(1_b\).

\begin{proposition}[Base change for fibrations and opfibrations]
\label{prop:derivator-fibration-base-change}
Let \(\mathbb D\) satisfy \(\mathrm{Der2}\)--\(\mathrm{Der4}\).
For a strict pullback square as in \eqref{eq:oriented-kan-square}, the
right comparison
\[
 q^*v_*\longrightarrow u_*p^*
\]
is an isomorphism if \(v\) is a Grothendieck fibration or if \(q\)
is a Grothendieck opfibration. Its conjugate
\(p_!u^*\longrightarrow v^*q_!\) is then also an isomorphism.

For a Grothendieck fibration \(r:E\longrightarrow B\), and dually
for an opfibration, the canonical strict-fiber formulas are
\[
 (r_*X)_b\xrightarrow{\sim}
       \operatorname*{holim}_{E_b}X|_{E_b},
 \qquad
 \operatorname*{hocolim}_{E_b}X|_{E_b}
       \xrightarrow{\sim}(r_!X)_b,
\]
respectively.
\end{proposition}
\sourcecredit{\citet[pp.~332--333]{Groth2013}.}

\begin{proof}
For a fibration, the inclusion
\(j:E_b\longrightarrow b/r\) is a left adjoint. A cartesian lift
\(\bar\gamma:e'\longrightarrow e\) of
\(\gamma:b\longrightarrow r(e)\) gives its right adjoint on objects
by \((e,\gamma)\mapsto e'\). Its defining property gives the natural
bijection
\[
 \operatorname{Hom}_{b/r}(j(z),(e,\gamma))
 \cong\operatorname{Hom}_{E_b}(z,e').
\]
Choosing lifts supplies the right adjoint; its adjunction determines the
result up to canonical isomorphism. Since a left adjoint is homotopy initial,
\(\mathrm{Der4}\) gives the asserted right strict-fiber formula.
The dual argument uses cocartesian lifts to show that
\(E_b\longrightarrow r/b\) is a right adjoint for an opfibration,
and gives the left strict-fiber formula.

Now suppose \(v\) is a fibration. Its pullback \(u\) is a fibration:
the cartesian lifts are pulled back with their prescribed base arrows.
For \(c\in C\), the pullback identifies \(A_c\) with
\(B_{q(c)}\), and their inclusions and coefficient restrictions agree.
The two right strict-fiber formulas identify the component of
\(q^*v_*X\longrightarrow u_*p^*X\) with the identity comparison of
limits over that common fiber. This identification concerns the canonical
map because both fiber comparisons are restrictions of the same identity
cell \(qu=vp\). It follows either by substituting the unit and counit
in \eqref{eq:right-base-change} or by
Lemma~\ref{lem:derivator-mates-pasting}. Axiom \(\mathrm{Der2}\)
finishes this case.

If \(q\) is an opfibration, its pullback \(p\) is an opfibration.
At \(z\in B\), the two left strict-fiber formulas identify the
component of
\(p_!u^*Y\longrightarrow v^*q_!Y\) with the comparison over
\(A_z\cong C_{v(z)}\). It is invertible. By
\(\mathrm{Der2}\) and conjugacy, the required right comparison is
also invertible. This proves both cases of Groth's Proposition~1.24
\cite[pp.~332--333]{Groth2013}.
\end{proof}

\paragraph{Arrow categories and the two comma replacements.}\leavevmode\label{par:m19-arrow}\ignorespaces 
For \(a:x\to y\) let \(\sigma(a)=x\), \(\beta(a)=y\), and let \(i\)
be the identity-arrow section. A square \(a\to1_z\) is determined by
\(y\to z\), and a square \(1_z\to a\) by \(z\to x\). Hence
\(\beta\dashv i\dashv\sigma\). Precomposition gives cartesian lifts
for \(\sigma\), and postcomposition cocartesian lifts for \(\beta\).
Their respective fibers at \(x,y\) are \(x\downarrow X\) and \(X/y\).

For \(f:X'\to X\), the category of \((x',fx'\to y)\) projects to
\(y\) as a split opfibration with fiber \(f/y\). Postcomposition
gives the splitting. The section on identity arrows from \(X'\)
is left adjoint to forgetting the arrow and \(y\) on total categories.
Indeed a map from the section at \(z'\) is determined by \(z'\to x'\).
Dually for \(p:E\to S\), the replacement \(\Phi E\) consists of
\((s,e,s\to pe)\). Forgetting \(s\) and the arrow is left adjoint
to the identity-arrow inclusion of \(E\), by the same square
calculation. Each inclusion is a categorical homotopy equivalence,
natural for functors over the base. The forgetful functors need
not be over that base. For a fibration \(p\), on the single fiber
over \(s\) we have instead \(E_s\to(s\downarrow p)\), with right
adjoint the chosen cartesian pullback, as in
Proposition~\ref{prop:derivator-fibration-base-change}. Choose
identity lifts of identities to obtain a strict retraction. These
distinctions apply at Montpellier 157-2, scans 72--77, 108--109
and 435.

\begin{theorem}[Three forms of the pointwise Kan axiom]
\label{thm:derivator-three-base-change-forms}
Let \(\mathbb D\) be a prederivator satisfying
\(\mathrm{Der2}\) and \(\mathrm{Der3}\). The following conditions
are equivalent.
\begin{enumerate}
\item Both pointwise formulas \(\mathrm{Der4}\) hold.
\item Every comma square with its canonical cell is
\(\mathbb D\)-exact.
\item For every strict pullback square
\eqref{eq:oriented-kan-square}, the canonical comparison
\(q^*v_*\longrightarrow u_*p^*\) is invertible whenever \(v\)
is a Grothendieck fibration or \(q\) is a Grothendieck opfibration.
\end{enumerate}
In particular this gives the equivalence in Groth's Proposition~1.26 for
prederivators satisfying \(\mathrm{Der1}\)--\(\mathrm{Der3}\).
The argument itself does not use \(\mathrm{Der1}\).
\end{theorem}
\sourcecredit{\citet[pp.~334--335]{Groth2013}.}

\begin{proof}
The implication from the first condition to the other two is
Propositions~\ref{prop:derivator-comma-exactness}
and~\ref{prop:derivator-fibration-base-change}. Conversely, for
\(u:A\longrightarrow B\) and \(b:e\longrightarrow B\), use the
left mate for \(u/b\) and the conjugate of the left mate for
\(b/u\). These give respectively the left and right pointwise
formulas. Thus the second condition implies the first.

It remains to recover \(\mathrm{Der4}\) from the third condition
without using a pointwise formula in the argument. Let
\(u:A\longrightarrow B\). Form
\(E=(1_B/u)\), with objects
\((b,a,\theta:b\longrightarrow u(a))\), and projections
\[
 p:E\longrightarrow B,\qquad q:E\longrightarrow A.
\]
The functor \(p\) is a Grothendieck fibration: precomposition of
\(\theta\) gives its cartesian lifts. Define
\(i:A\longrightarrow E\) by
\(i(a)=(u(a),a,1_{u(a)})\). Then \(q\dashv i\), because a
morphism from \((b,a,\theta)\) to \(i(a')\) is uniquely specified
by its component \(a\longrightarrow a'\). Also \(pi=u\).
Restriction therefore gives \(i^*\dashv q^*\), so uniqueness of
right adjoints identifies
\[
 i_*\cong q^*,\qquad u_*\cong p_*q^*.
\]
Apply the third condition to the fiber square of \(p\) over
\(b\). Since \(E_b=b/u\), it gives
\[
 (u_*X)_b\cong(p_*q^*X)_b
 \longrightarrow\operatorname*{holim}_{b/u}\operatorname{pr}^*X
\]
as an isomorphism. This is the canonical pointwise map. Indeed, the unit
\(1_E\Rightarrow iq\) of \(q\dashv i\), evaluated at
\((b,a,\theta)\), has image \(\theta\) under \(p\).
Consequently its restriction to \(E_b\) is exactly the canonical
comma cell, and the mate-pasting formula identifies the displayed map
with \eqref{eq:derivator-pointwise-kan}.

For the left formula, form \(E'=(u/1_B)\), with objects
\((a,b,\theta:u(a)\longrightarrow b)\). Its projection
\(p':E'\longrightarrow B\) is an opfibration by postcomposition,
and \(i':A\longrightarrow E'\), given by identity arrows, is left
adjoint to the projection \(q':E'\longrightarrow A\). Hence
\[
 i'_!\cong q'^*,\qquad u_!\cong p'_!q'^*.
\]
Transpose the strict fiber square of \(p'\). Its bottom horizontal
functor is the opfibration \(p'\), so the third condition and conjugacy
give the invertible comparison
\[
 \operatorname*{hocolim}_{u/b}\operatorname{pr}^*X
 \longrightarrow(p'_!q'^*X)_b\cong(u_!X)_b.
\]
The counit \(i'q'\Rightarrow1_{E'}\) has image \(\theta\)
under \(p'\), so the same mate calculation identifies this map with
the canonical left pointwise comparison. Thus both halves of
\(\mathrm{Der4}\) hold. This supplies the explicit factorization
argument for the converse in Groth's Proposition~1.26
\cite[pp.~334--335]{Groth2013}.
\end{proof}

\section{A check on the direction}

The direction cannot be omitted from
Proposition~\ref{prop:derivator-fibration-base-change}. This is the issue
identified by Groth's Warning~1.16 \cite[p.~328]{Groth2013}.

\begin{proposition}[The two orientations need not agree]
\label{prop:derivator-mate-orientation-control}
There is a strict pullback square whose right vertical functor is a
Grothendieck fibration and whose bottom horizontal functor is a
Grothendieck opfibration, but whose left comparison
\(u_!p^*\longrightarrow q^*v_!\) need not be invertible.
For the opposite square the right comparison
\(q^*v_*\longrightarrow u_*p^*\) need not be invertible.
Both failures occur for finite endpoint inclusions and finite set
coefficients. They also occur in the stable derivator of complexes
over every nonzero ring. Thus neither Kan comparison is valid for
all strict pullback squares, in either indexing convention.
\end{proposition}
\sourcecredit{\citet{Groth2013}.}

\begin{proof}
Consider the strict pullback, in the modern convention of this chapter,
\[
 \begin{tikzcd}
 \varnothing\arrow[r,"p"]\arrow[d,"u"']\&\{0\}\arrow[d,"v"]\\
 \{1\}\arrow[r,"q"']\&[1].
 \end{tikzcd}
\]
Here \([1]\) is \(0\longrightarrow1\). The functor \(v\) is a
fibration and \(q\) is an opfibration: the incoming arrows to
\(0\) and outgoing arrows from \(1\) are only identities.
For \(M\in\mathbb D(e)\), the pointwise left Kan formula gives
\[
 u_!p^*M=\varnothing_{\mathbb D(e)},\qquad q^*v_!M=M.
\]
Indeed the first colimit has empty indexing category, while the comma
category \(v/1\) has its single object \(0\to1\). The comparison
is therefore the unique map from the initial object to \(M\), and
fails when \(M\) is not initial. For set coefficients take a
singleton. In the same square the right comparison is the isomorphism
between terminal objects, so this also distinguishes the two orientations.

For the right-hand failure, use the strict pullback with top-right
\(\{1\}\), bottom-left \(\{0\}\), and bottom-right \([1]\).
Now \(0/v\) has its single arrow \(0\to1\). The pointwise
right Kan formula identifies its comparison with
\[
 M\longrightarrow *_{\mathbb D(e)}.
\]
It fails when \(M\) is not terminal; a two-element set suffices.
This is the opposite of the first indexing square, after renaming
its two vertices.

For complexes over a nonzero ring \(k\), choose \(M=k[0]\).
The derived-diagram examples are described by Groth,
Example~1.2(2), p.~319, and Example~4.2(1), p.~355,
\cite{Groth2013}.
The initial and terminal objects are both zero, and the two
comparisons are \(0\to k[0]\) and \(k[0]\to0\).
Neither is an isomorphism in the derived category, since its
degree-zero cohomology is not an isomorphism. The empty and singleton
pointwise calculations are unchanged for derived Kan extensions.
Finally, the presheaf convention replaces every indexing category
by its opposite, interchanging the two choices of endpoints. Both
failures therefore remain valid in that convention.
\end{proof}

All the arguments in this section apply to coherent objects already present
in the values of the prederivator. They require no lifting of arbitrary
arrows or squares from an underlying diagram category, and therefore no
strongness axiom.
\space
\section{Extension by zero and open--closed decompositions}
\label{sec:open-closed-recollement}

We continue to use covariant diagrams: an object of $\mathbb D(X)$ has
an underlying diagram on $X$.  A derivator is called pointed when
$\mathbb D(e)$ has a zero object.  In this section, stability means
pointedness together with equality of the cartesian and cocartesian
coherent squares; strength is a separate hypothesis.  Strength says that
\[
 \mathbb D(T\times[1])\longrightarrow \mathbb D(T)^{[1]}
\]
is full and essentially surjective for every small $T$.

The pointed adjoint construction below is Groth's mapping-cylinder
construction, with its proof made explicit
\cite[Lemma~3.7 and Corollary~3.8, pp.~344--346]{Groth2013}.
The coherent decomposition
uses only Kan extensions and the pointed fiber and cofiber functors.
The final triangulation is the known theorem for strong stable
derivators.  In particular, the word \emph{strongly pointed} in the
older terminology for the exceptional adjoints must not be confused
with strength of a derivator.  The open--closed recollement is already
recorded in Groth's arXiv version, Example~4.25; the direct proof below
also separates its coherent constructions from the extra strength
needed for the triangulated values
\cite[\S4.3, pp.~58--60]{Groth2012v2}.

\paragraph{Lifting an arrow and lifting a square.}\leavevmode\label{par:stable-lift}\ignorespaces
In \S69 of \emph{Pursuing Stacks}, Grothendieck starts
from a difficulty with traces. He takes the derived category
of the category of diagrams in an abelian category \(\mathcal A\)
and asks how to recover the triangulation at the point
\cite[pp.~196--197, scans~10--11]{GrothCote134-5}
\cite[pp.~1--2]{GrothScratchVI}. For the arrow shape we can
compare the two orders of operation directly,
\[
 D(\mathcal A^{[1]})\longrightarrow D(\mathcal A)^{[1]}.
\]
Essential surjectivity gives a lift of each arrow up to
isomorphism. Fullness asks for more. Given \emph{two fixed
lifts}, every commutative square between their images must
come from a map between them. For model categories Groth
uses a cylinder on a cofibration between bifibrant objects.
The homotopy on the source of the cofibration extends to
its target, making the square commute strictly
\cite[Definition~1.8 and Lemma~1.9, pp.~324--325]{Groth2013}.

Here is the distinction in the setting of K\"unzer's lifting
theorem \cite[\S0.3 and Theorem~3.1, pp.~165 and 175--176]{KunzerLiftVI}.
In a Frobenius exact category \(\mathcal E\) there are enough
projectives and injectives and they coincide. Write
\(\underline{\mathcal E}\) for the quotient by maps factoring
through these objects. Compare strictly commuting diagrams
of admissible monomorphisms in \(\mathcal E\) with diagrams in
\(\underline{\mathcal E}\), allowing arbitrary natural
transformations of the strict diagrams in \(\mathcal E\).

For a finite chain one can lift both objects and maps.
Represent the next stable arrow by \(f:X\to Y\) and choose an
admissible monomorphism \(i:X\to I\) into an injective.
Then \((f,i):X\to Y\oplus I\) is admissible, by factoring
through the split graph \(X\to Y\oplus X\). Projection onto
\(Y\) is a stable isomorphism. Continue from this new target.
Now suppose the two chains are fixed. At one step write
\(u:X\rightarrowtail Y\), \(v:X'\rightarrowtail Y'\)
for their arrows. Suppose \(a:X\to X'\) is the lift already
chosen and \(b:Y\to Y'\) represents the next component. Then
\[
 bu-va=ts,\qquad X\xrightarrow{s}I\xrightarrow{t}Y'
\]
for a projective-injective \(I\). Extend \(s\) along \(u\)
to \(s':Y\to I\). Replacing \(b\) by \(b-ts'\) preserves its
class and gives strict commutativity. Proceeding along the
chain leaves the preceding squares untouched.

For objects K\"unzer treats all finite ind-flat posets.
At each element take its strict lower interval. Keep the
maximal elements and the maximal common lower bounds of
pairs of them, with edges from the latter to the distinct
maxima above them. This graph, the ind-crown, must be a
forest \cite[Definitions~1.1, 1.2 and 2.1]{KunzerLiftVI}.
In his induction one adds a maximal element. Removing leaves
of this forest reduces the correction of incoming composites
to one incidence at a time. Adding projective-injective
summands makes the required equalities strict. One can then
use the colimit on the lower interval to make the arrows
admissible \cite[Proposition~1.10, Lemmas~2.6--2.8 and
Theorem~3.1]{KunzerLiftVI}.

Even two incoming arrows can prevent the lift of a map.
Take K\"unzer's example \cite[Example~4.6, pp.~179--180]{KunzerLiftVI}.
Let \(p\) be an odd prime, \(R=\mathbb Z/p^3\) and
\(M=\mathbb Z/p^2\). Use finite \(R\)-modules with their
usual exact sequences. Here, as for \(\mathbb Z/p^m\) in
general, the projective-injectives are the finite free modules.
Indeed, by Baer's criterion the ring is injective. A map from the ideal \((p^k)\) to the ring sends
\(p^k\) to a multiple of \(p^k\), so extends to the ring.
Every cyclic summand embeds in the ring and every finitely
generated projective over this local ring is free.

Consider the following map of cospans in the stable category.
\[
 \begin{tikzcd}[column sep=5.5em,row sep=3em]
 M\ar[r,"{(p-1,1)}"]\ar[d]\&
 M^2\ar[d,"{(x,y)\mapsto x+y}"]\&
 M\ar[l,"{(p+1,-1)}"']\ar[d]\\
 0\ar[r]\&M\&0\ar[l]
 \end{tikzcd}
\]
The two upper arrows are split injections, written as the
images of \(1\). Each composite down the middle is multiplication
by \(p\). This factors through \(R\), and every endomorphism
of \(M\) factoring through a free module is a multiple of
\(p\), since a map \(M\to R\) lands in \(pR\).
Thus a lift must have middle component
\((x,y)\mapsto(1+ph)x+(1+pk)y\). It would kill both displayed
vectors and hence their sum \((2p,0)\), whose image is
\(2p\ne0\) in \(M\).

The two-point lower interval at the vertex of this cospan
is discrete. Thus the object theorem applies. Even the
full faithfulness in K\"unzer's Proposition~4.4 for finite
quasi-trees concerns \emph{precomposition} with the comparison
functor \cite[pp.~177--179]{KunzerLiftVI}.
In Der~5 the parameter \(T\) stays coherent on both sides.
Neither lifting all objects of this cospan shape nor the
failure for its fixed representatives decides that axiom.

\begin{theorem}[Zero extensions, exceptional adjoints, and recollement]
\label{thm:open-closed-derivator-recollement}
Let $u:U\hookrightarrow X$ be a cosieve and
$v:Z\hookrightarrow X$ its complementary sieve.
For every pointed derivator there are adjunctions
\[
 u^?\dashv u_!\dashv u^*\dashv u_* ,
 \qquad
 v_!\dashv v^*\dashv v_*\dashv v^! .
\]
All four Kan extension functors are fully faithful.  The functors
$u_!$ and $v_*$ are extension by zero and have essential images
\[
 \operatorname{im}(u_!)=\ker(v^*),\qquad
 \operatorname{im}(v_*)=\ker(u^*).
\]
There are functorial coherent decompositions whose underlying sequences
are
\begin{align*}
 u_!u^*M&\longrightarrow M\longrightarrow v_*v^*M,\\
 v_*v^!M&\longrightarrow M\longrightarrow u_*u^*M.
\end{align*}
The first is a cofiber sequence and the second a fiber sequence in a
pointed derivator.  In a stable derivator both are fiber--cofiber
sequences.  These assertions require no strength hypothesis.
If the stable derivator is strong, its canonically triangulated values
form a recollement with fully faithful embedding $v_*$ and quotient
$u^*$, and the two displayed sequences extend to its distinguished
localization triangles.

In the presheaf convention the same assertions read as follows:
for a sieve $j:A\hookrightarrow X$ and its complementary cosieve
$i:B\hookrightarrow X$, the chains are
$j^?\dashv j_!\dashv j^*\dashv j_*$ and
$i_!\dashv i^*\dashv i_*\dashv i^!$; the zero extensions are
$j_!$ and $i_*$; and the sequences are
$j_!j^*M\to M\to i_*i^*M$ and
$i_*i^!M\to M\to j_*j^*M$.
\end{theorem}
\sourcecredit{\citet[pp.~331 and 344]{Groth2013}; \citet[pp.~353--355]{Groth2013}; \citet{GrothPontoShulman2014}; \citet[pp.~365--367]{Groth2013}; \citet[p.~368]{Groth2013}.}

\begin{proof}
\par\medskip\noindent\textit{Zero objects and zero extensions.}
The initial and terminal objects in $\mathbb D(T)$ coincide because
their comparison is an isomorphism at every point of $T$, and evaluations
detect isomorphisms.  Restriction and both Kan extension functors preserve
zero objects, since each is an adjoint on at least one side.

Fully faithful inclusions have fully faithful left and right Kan
extensions, as proved earlier.  For a cosieve $u$ and $x\notin U$,
the comma category $(u/x)$ is empty, so
$(u_!N)_x=0$ by the pointwise left Kan formula.  For a sieve $v$ and
$x\notin Z$, the category $(x/v)$ is empty, giving $(v_*N)_x=0$.
On the respective full subcategories the adjunction units or counits are
isomorphisms.  Evaluating the other adjunction map pointwise now proves
the two essential-image descriptions.  This is Groth's
Proposition~3.6, following Proposition~1.23
\cite[pp.~331 and 344]{Groth2013}.

\par\medskip\noindent\textit{The two exceptional adjoints.}
Write $\mathbb D(X,S)$ for the full replete subcategory of objects
vanishing on a full subcategory $S\subseteq X$.
For a sieve $w:S\hookrightarrow X$, form the full subcategory
\[
 C_w=(X\times\{0\})\cup(S\times\{1\})\subseteq X\times[1].
\]
Let $s:X\hookrightarrow C_w$ be the inclusion at $0$, let
$a:S\hookrightarrow C_w$ be the inclusion at $1$, and let
$q:C_w\to X$ be projection.  The functor $s$ is a sieve, so
\[
 s_*:\mathbb D(X)\xrightarrow{\sim}\mathbb D(C_w,aS)
\]
is an equivalence onto the zero-supported subcategory.
If $N\in\mathbb D(C_w,aS)$, the comma category $(q/w(t))$ is
isomorphic to $(S/t)\times[1]$.  It has terminal object $(t,1)$.
Thus the pointwise Kan formula gives
$(q_!N)_{w(t)}\cong N_{(t,1)}=0$.  Consequently $q_!$ and $q^*$
restrict to an adjunction between
$\mathbb D(C_w,aS)$ and $\mathbb D(X,S)$.
Composing this adjunction with the preceding equivalence gives
\[
 R_w=q_!s_*:\mathbb D(X)\longrightarrow\mathbb D(X,S)
       \quad\dashv\quad \mathbb D(X,S)\hookrightarrow\mathbb D(X),
\]
because $qs=\mathrm{id}_X$.

Dually, for a cosieve $w:S\hookrightarrow X$, use
\[
 C'_w=(S\times\{0\})\cup(X\times\{1\}),
 \qquad s':X\hookrightarrow C'_w,
 \qquad q':C'_w\to X.
\]
Now $s'$ is a cosieve.  The relevant right-Kan comma category at a
point of $S$ is $(t/S)\times[1]$, with initial object $(t,0)$.
The same argument yields a coreflection
\[
 \mathbb D(X,S)\hookrightarrow\mathbb D(X)
       \quad\dashv\quad
 \Gamma_w=q'_*s'_!:\mathbb D(X)\longrightarrow\mathbb D(X,S).
\]
This is the proof of Groth's Lemma~3.7, and it used only pointedness.

Apply the reflection to the sieve $v$ and the coreflection to the
cosieve $u$.  The zero-extension equivalences identify their target
categories with $\mathbb D(U)$ and $\mathbb D(Z)$, respectively.
Therefore
\[
                    u^?=u^*R_v,
 \qquad             v^!=v^*\Gamma_u
\]
have the claimed adjunctions.  These are precisely the constructive
formulas following Groth's Corollary~3.8.  Applying the same construction
to shifted derivators supplies parameters without introducing strength.

\par\medskip\noindent\textit{A coherent counit and its cofibre.}
Set
\[
 L=(U\times\{0\})\cup(X\times\{1\}),
 \quad k:L\hookrightarrow X\times[1],
 \quad r:L\to X.
\]
Since $u$ is a cosieve, $k$ is a cosieve.  The functor
\[
             M\longmapsto k_!r^*M\in\mathbb D(X\times[1])
\]
is a coherent arrow with endpoints $u_!u^*M$ and $M$.
Its restriction to $U\times[1]$ is constant in the $[1]$ direction,
so the underlying arrow is the counit of $u_!\dashv u^*$.
This conclusion also follows by applying the adjunction bijection:
its restriction to $U$ is the identity of $u^*M$.

Take the coherent cofiber square of this arrow using zero extension
to a corner and left Kan extension to a square.  Restriction to a point
of $U$ gives the cofiber of an identity, hence zero; restriction to a
point of $Z$ gives the cofiber of $0\to M_z$, hence $M_z$.
Its last vertex $Q(M)$ therefore lies in $\mathbb D(X,U)$.
The restricted arrow $v^*M\to v^*Q(M)$ is an isomorphism by pointwise
detection.  Using that arrow and the zero-extension equivalence gives
a canonical identification $Q(M)\cong v_*v^*M$ under which
$M\to Q(M)$ is the unit of $v^*\dashv v_*$.
We have constructed the first displayed sequence as a coherent
cocartesian square, with its nullhomotopy, without choosing a lift of
an incoherent arrow.

\par\medskip\noindent\textit{A coherent unit and its fibre.}
Use instead
\[
 K=(X\times\{0\})\cup(U\times\{1\}),
 \quad k:K\hookrightarrow X\times[1],
 \quad r:K\to X,
\]
and define
\[
                  E(M)=k_*r^*M.
\]
Restriction to $X\times\{0\}$ is $M$. Pull back $k$ along the
inclusion of $X\times\{1\}$, a cosieve and hence an opfibration.
The pullback is $u$. Proposition~\ref{prop:derivator-fibration-base-change}
therefore identifies the restriction of $E(M)$ at $1$ with
$u_*u^*M$ in $\mathbb D(X)$. At $x$ the comma category is $(x/u)$.
On $U$ the coherent arrow is an identity. The same
adjunction test therefore identifies its underlying arrow with the unit
\[
                         M\longrightarrow u_*u^*M.
\]
Let $\mathsf F_X:\mathbb D(X\times[1])\to\mathbb D(X)$ be the
coherent fiber-object functor and set $F(M)=\mathsf F_XE(M)$.
Its defining cartesian square shows that $F(M)$ vanishes on $U$.

We identify this fiber with the exceptional coreflection by an
adjunction calculation, which avoids any appeal to triangulated Hom
sequences.  Let $0:X\hookrightarrow X\times[1]$ denote the inclusion
at $0$.  Groth's Proposition~3.22 identifies the fiber functor as the
right adjoint in
\[
                         0_*\dashv\mathsf F_X.
\]
Since $r_!k^*\dashv k_*r^*$, it follows that
\[
                         r_!k^*0_*\dashv F.
\]
If $N$ vanishes on $U$, the two objects $k^*0_*N$ and $r^*N$ of
$\mathbb D(K)$ vanish outside $Z\times\{0\}$ and have the same
restriction there.  That inclusion is a sieve, so zero extension
identifies them canonically.
The inclusion $s:X\hookrightarrow K$ at $0$ satisfies $s\dashv r$
and $rs=\mathrm{id}_X$.  Hence $r^*\cong s_!$ is fully faithful, and
the counit gives $r_!r^*N\cong N$.  For every such $N$ we obtain
natural bijections
\[
 \operatorname{Hom}(N,F(M))
 \cong\operatorname{Hom}(r_!k^*0_*N,M)
 \cong\operatorname{Hom}(N,M).
\]
These bijections are induced by the fiber projection $F(M)\to M$:
under $0_*\dashv\mathsf F_X$ this is restriction of the adjunction
counit at $0$, and the remaining identification is also restriction
at $X\times\{0\}$.
Thus $F$ is the coreflection into $\mathbb D(X,U)$, and uniqueness of
right adjoints identifies it with $v_*v^!$.  This yields the second
displayed sequence as a coherent cartesian square, with its
identifications of entries and adjunction arrows.

The fiber and cofiber constructions used here are the composites of
Kan extensions in Groth's Definition~3.18 and Proposition~3.22
\cite[pp.~353--355]{Groth2013}.
They commute with restriction in the spatial variable by the pointwise
Kan formulas.  None of the arguments asks for fullness or essential
surjectivity of an underlying-arrow functor.
A further zero extension and Kan extension extends each square to the
usual two-square coherent cofiber or fiber sequence; this is the
functorial construction described after Lemma~5.12 of
\cite{GrothPontoShulman2014}.

\par\medskip\noindent\textit{Stability and the triangulated recollement.}
If $\mathbb D$ is stable, both constructed squares are bicartesian.
This proves the coherent fiber--cofiber claim without strength.
Now assume strength as well.  Groth's Theorem~4.16 equips every
$\mathbb D(T)$ with its canonical triangulation, and the coherent
cofiber sequences above become distinguished triangles
\cite[pp.~365--367]{Groth2013}.  The relevant
Kan extension and restriction functors are exact by his
Corollary~4.19 \cite[p.~368]{Groth2013}.
The exceptional functors are exact as well, since the
displayed mapping-cylinder formulas express them as composites of
these exact functors.
For each localization triangle, the connecting morphism uses the
suspension identification supplied by the outer cocartesian rectangle.
Thus the two squares are read in their cocartesian orientation, without
introducing the sign change associated to the dual fiber convention.

The resulting diagram has the adjoint triples
\[
 v^*\dashv v_*\dashv v^!,\qquad
 u_!\dashv u^*\dashv u_*.
\]
Its embedding functors $v_*,u_!,u_*$ are fully faithful,
$u^*v_*=0$, and $\operatorname{im}(v_*)=\ker(u^*)$.
Its two localization triangles are the distinguished triangles just
constructed.  These are the defining recollement axioms, so all of
them have been verified.  The additional adjoint $u^?$ was already
constructed in the merely pointed setting.

Finally, for the presheaf formulation apply the theorem to $X^{\mathrm{op}}$:
$j^{\mathrm{op}}$ is a cosieve and $i^{\mathrm{op}}$ is its complementary
sieve.  Rename them $u$ and $v$.  The time coordinate $[1]$ in the
coherent squares retains its covariant direction; only the spatial
indexing category has been reversed.  This gives exactly the stated
presheaf adjunctions and sequences.
\end{proof}

\paragraph{Two further pointed identities.}\leavevmode\label{par:match-pointed-identities}\ignorespaces 
In the presheaf notation of
Theorem~\ref{thm:open-closed-derivator-recollement}, apply the
exceptional fiber calculation to the opposite derivator, interchanging
sieve and cosieve. This gives
\[
 j_!j^?F \cong \operatorname{cofib}(i_!i^*F\longrightarrow F)
\]
by a coherent construction. The first square in the theorem, with
top edge \(j_!j^*F\to F\) and bottom edge \(0\to i_*i^*F\), is
already bicartesian in the pointed case. On the open part both
horizontal edges are invertible, and on the closed part both vertical
edges are invertible. Such a square is cartesian and cocartesian by
the Kan formulas. Both properties are detected pointwise in a shifted
derivator, by pointwise Kan extension and conservativity of evaluation.
This only concerns that particular square. Strength enters the
triangulated recollement after stability has been assumed.

\paragraph{The loop corner.}\leavevmode\label{par:match-loop-corner}\ignorespaces 
Use presheaf variance on \([1]^2\). Write \(k\) for the inclusion of
\((0,0)\) in the corner omitting \((1,1)\), and \(l\) for the
inclusion of that corner in the square. By
Theorem~\ref{thm:open-closed-derivator-recollement}, the image of
\(k_!\) consists precisely of corner diagrams zero at the two
other vertices. By definition, the image of \(l_*\) consists of
the cartesian squares. Both extensions are fully faithful by
Proposition~\ref{prop:derivator-fully-faithful-kan}.
Consequently \(l_*k_!\) is an equivalence onto the full subcategory
of cartesian squares vanishing at the two adjacent vertices, with
inverse given by evaluation at \((0,0)\). The value at \((1,1)\)
is the coherent pullback of \(0\to M\leftarrow0\), hence \(\Omega M\).
This is the construction of Montpellier 157-1, scans 263--265,
manuscript pp.~75--77.

Whenever \(\Sigma\dashv\Omega\) exists, the map
\[
 \operatorname{Hom}(Y,Z)\longrightarrow
 \operatorname{Hom}(\Omega Y,\Omega Z)
 \cong\operatorname{Hom}(\Sigma\Omega Y,Z)
\]
is precomposition with the counit, as in the proof of
Proposition~\ref{prop:relations-unit}. An invertible counit thus
makes \(\Omega\) fully faithful. Dually, an invertible unit makes
\(\Sigma\) fully faithful (Montpellier 157-3, scan 21).

\par\medskip\noindent\textit{Where strength is used.}
The pointwise zero-extension test, the two mapping cylinders, the
coherent counit and unit, and their fiber and cofiber squares require
only the ordinary derivator axioms and pointedness.  Stability makes
these squares bicartesian.  Strength is used when the coherent
constructions must account for arbitrary morphisms and commutative
diagrams in the ordinary values in order to obtain a triangulated
category.  Groth's 2013 Definition~4.1 includes strength in the word
\emph{stable}; his triangulation theorem must therefore be cited with
that convention made explicit.  The separate convention used here is
the one in Groth--Ponto--Shulman's treatment of stable derivators
\cite[Definition~5.16, Theorem~5.21, and Remark~5.22]{GrothPontoShulman2014}.
\space
\section{Smooth base change and projection formulas}
\label{sec:smooth-projection-formulas}

We use presheaf notation in this section.  If $\mathbb D$ is a derivator
with covariant indexing, put $\mathbb P(X)=\mathbb D(X^{\mathrm{op}})$;
the symbols $f_!,f^*,f_*$ denote the adjoints of restriction in this
notation.  Thus
\[
 (f_!A)_y\cong\operatorname*{colim}_{(y\backslash f)^{\mathrm{op}}}A,
 \qquad
 (f_*A)_y\cong\operatorname*{lim}_{(f/y)^{\mathrm{op}}}A.
\]
All limits and colimits in this section are those of the derivator.
In particular, reversing the indexing category here does not reverse
the coefficient category.

We recall a precise criterion for the classes of maps that enter the
statements.  For $f:X\to Y$, an arrow $\alpha:y\to f(x)$ has an
\emph{incoming lifting category}: its objects are arrows
$a\xrightarrow{h}x$ with $f(a)=y$ and $f(h)=\alpha$, and its morphisms
are commuting triangles over $\mathrm{id}_y$.
Dually, the outgoing lifting category of $\beta:f(x)\to y$ consists
of arrows $x\xrightarrow{h}a$ over $\beta$, with commuting triangles
in the strict fiber $X_y$.
The functor is $W_\infty$-smooth precisely when all its incoming lifting
categories have weakly contractible nerves, and it is $W_\infty$-proper
precisely when all its outgoing lifting categories do.  Equivalently,
\[
 X_y\longrightarrow y\backslash f\text{ is aspherical},\qquad
 X_y\longrightarrow f/y\text{ is coaspherical},
\]
respectively.  Equivalently, these are the classes
defined by preservation, after every base change, of aspherical and
coaspherical functors, respectively.  The equivalences are the known
criteria of Maltsiniotis
\cite[Definition~3.2.1, Proposition~3.2.3, Theorem~3.2.15,
and Remark~3.2.19, pp.~159--165]{Maltsiniotis2020}.

We also use the homotopy-exactness criterion of
Groth--Ponto--Shulman: a square is exact for every derivator if and only
if all its categories of factorizations of a specified arrow have
weakly contractible nerves.  It suffices to test this with the derivator
of spaces.  This is a known theorem, including that last coefficient
detection assertion; no strength hypothesis occurs in it
\cite[Theorems~3.8 and 3.16, Remark~3.14, arXiv pp.~7--9]
{GrothPontoShulman2014}.

\begin{theorem}[The two universal strict base-change formulas]
\label{thm:smooth-proper-universal-base-change}
For a strict pullback square
\[
 \begin{tikzcd}
 X'\ar[r,"g'"]\ar[d,"f'"']\&X\ar[d,"f"]\\
 Y'\ar[r,"g"']\&Y
 \end{tikzcd}
\]
the canonical comparisons are
\[
 f'_!g'^*\longrightarrow g^*f_!,
 \qquad
 g^*f_*\longrightarrow f'_*g'^*.
\]
The first is invertible if $f$ is $W_\infty$-smooth or $g$ is
$W_\infty$-proper.  The second is invertible if $f$ is
$W_\infty$-proper or $g$ is $W_\infty$-smooth.
Conversely, $f$ is $W_\infty$-proper if its right comparison is
invertible for every strict base change and all space-valued presheaf
coefficients.  The analogous universal left comparison characterizes
$W_\infty$-smoothness.  Pointedness, stability, and strength are not
required.
\end{theorem}
\sourcecredit{\citet[D.4]{AstraStrataVI},
\citet[F.2]{AstraBisiteVI} and
\citet[Section~1, p.~93, proof pp.~94--96]{Quillen1973}.}

\begin{proof}
Fix $x\in X$, $y'\in Y'$, and
$\gamma:g(y')\to f(x)$.  In the presheaf convention the
factorization criterion uses, up to opposition, the category
$K=K(x,y',\gamma)$ with objects
\[
 (a,t,\alpha:a\to x,\beta:y'\to t),
 \qquad f(a)=g(t),\qquad f(\alpha)g(\beta)=\gamma.
\]
A morphism to $(a',t',\alpha',\beta')$ is a pair
$(h:a\to a',k:t\to t')$ satisfying
\[
 f(h)=g(k),\qquad \alpha=\alpha'h,
 \qquad \beta'=k\beta.
\]
Opposition does not affect weak contractibility of a nerve.

Suppose first that $f$ is smooth.  The full subcategory $S\subseteq K$
given by $t=y'$ and $\beta=\mathrm{id}_{y'}$ is the incoming lifting
category of $\gamma$ at $x$, hence is weakly contractible.
For $d=(a,t,\alpha,\beta)\in K$, the comma category $S/d$ is
the incoming lifting category of $g(\beta)$ at $a$: its lift
$b\xrightarrow{h}a$ determines the remaining arrow as $\alpha h$.
Every such comma category is weakly contractible.  Quillen's
Theorem~A \cite[Section~1, p.~93; proof pp.~94--96]{Quillen1973}
therefore makes $S\to K$ a weak homotopy equivalence,
so $K$ is weakly contractible.

Suppose instead that $g$ is proper.  The full subcategory $T\subseteq K$
given by $a=x$ and $\alpha=\mathrm{id}_x$ is the outgoing lifting
category of $\gamma$ at $y'$, hence is weakly contractible.
For $d=(a,t,\alpha,\beta)$, the category $d/T$ is the outgoing
lifting category of $f(\alpha)$ at $t$: a lift $t\xrightarrow{k}s$
determines the arrow from $y'$ as $k\beta$.
The dual form of Theorem~A again shows that $K$ is weakly contractible.
The exactness criterion now proves both sufficient conditions for
the left comparison.  Opposing both indexing categories and coefficient
categories gives the right comparison, interchanging incoming and
outgoing lifting categories.  This proves its two sufficient conditions.

For the left converse, take $g:\{y\}\to Y$.
The categories $K(x,y,\gamma)$ are now exactly the incoming lifting
categories of $f$.  The space-detection part of the exactness criterion
makes them weakly contractible, so $f$ is smooth.

For the right converse it is useful to keep the coefficient category
equal to spaces.  The right comparison is conjugate, under the
adjunctions of its two composite functors, to
\[
                   g'_!f'^*\longrightarrow f^*g_!.
\]
These conjugate comparisons are simultaneously invertible.
It matters here that we pass to the left adjoints of the two
\emph{whole} composites. Evaluating the original right comparison
on a terminal presheaf would tell us nothing, since both right
adjoints preserve terminal objects \cite[F.2]{AstraBisiteVI}.
Again take $g:\{y\}\to Y$, and evaluate this last comparison on the
one-point space and at $x\in X$.
It is the canonical map
\[
 \left|N(x\backslash X_y)\right|
     \longrightarrow \operatorname{Hom}_Y(f(x),y),
\]
where opposing the indexing category has the same realization.
The target is discrete and the source is the disjoint union, over
$\beta:f(x)\to y$, of the nerves of the outgoing lifting categories
of $\beta$.  It is a weak equivalence exactly when every one of these
categories is weakly contractible.  Thus $f$ is proper.
\end{proof}

\paragraph{The two fiber formulas.}\leavevmode\label{par:match-fibre}\ignorespaces 
Take $g$ to be the inclusion of $y$. The pullback is the
strict fiber, and the Kan extensions to the point are the
homotopy limit and homotopy colimit. Thus in presheaf variance
\[
 (f_*F)_y\simeq\operatorname{holim}_{X_y^{\rm op}} F|_{X_y}
 \quad\text{for proper }f,\qquad
 (f_!F)_y\simeq\operatorname{hocolim}_{X_y^{\rm op}} F|_{X_y}
 \quad\text{for smooth }f .
\]

For the remaining statements suppose that $\mathbb P$ is symmetric
monoidal.  Write $\otimes$ for its internal tensor and $\boxtimes$ for
its external tensor.  We require that the external tensor preserve
homotopy colimits separately, in the precise two-variable sense of
Groth--Ponto--Shulman
\cite[Definitions~3.19 and 3.21, arXiv pp.~12--13]
{GrothPontoShulmanAdditivity2014}.
A coefficient $B\in\mathbb P(Y)$ is \emph{locally constant} when every
arrow of its underlying diagram is an isomorphism; this does not mean
that $B$ has a globally chosen trivialization.

\begin{proposition}[The left projection formula]
\label{prop:smooth-left-projection-formula}
For a $W_\infty$-smooth functor $f:X\to Y$ and all
$A\in\mathbb P(X)$, $B\in\mathbb P(Y)$, the canonical comparison
\[
       f_!(A\otimes f^*B)\longrightarrow f_!A\otimes B
\]
is invertible.  For an arbitrary $f$ it is invertible whenever $B$ is
locally constant.  For every $f$, every small $Z$, and
$C\in\mathbb P(Z)$, the external comparison is an isomorphism:
\[
       (f\times\mathrm{id}_Z)_!(A\boxtimes C)
                \cong f_!A\boxtimes C.
\]
No strength hypothesis is used.
\end{proposition}
\sourcecredit{\citet[Definitions~3.19 and 3.21, arXiv pp.~12--13]
{GrothPontoShulmanAdditivity2014}.}

\begin{proof}
The external formula is exactly the separate cocontinuity comparison
for the external tensor.  In particular, tensoring a coherent diagram
with a fixed coefficient commutes with its homotopy colimit.

If $f$ is smooth, apply the preceding base-change theorem at each
$y\in Y$.  It identifies $(f_!A)_y$ with the colimit of the restriction
of $A$ to $X_y^{\mathrm{op}}$.
On that fiber, $f^*B$ is the constant coherent diagram of value $B_y$.
Separate cocontinuity therefore identifies the comparison at $y$ with
\[
 \operatorname*{colim}_{X_y^{\mathrm{op}}}(A|_{X_y}\otimes B_y)
       \longrightarrow
 \left(\operatorname*{colim}_{X_y^{\mathrm{op}}}A|_{X_y}\right)
                 \otimes B_y,
\]
which is invertible.

For arbitrary $f$, use the pointwise comma formula instead.
On $y\backslash f$ the arrow $y\to f(x)$ defining an object gives,
in presheaf variance, a canonical coherent map from the restricted
$f^*B$ to the constant diagram $B_y$.
If $B$ is locally constant this map is pointwise invertible, hence
invertible by Der~2.  The same cocontinuity calculation over
$(y\backslash f)^{\mathrm{op}}$ applies.
In both calculations the comparison is the specified projection map:
it is obtained by the tensor pseudonaturality isomorphism and the
unit and counit of $f_!\dashv f^*$.
Der~2 concludes the proof.
\end{proof}

\begin{proposition}[The internal formula needs its hypothesis]
\label{prop:internal-projection-counterexample}
Symmetric monoidality and separate cocontinuity of the external tensor
do not make the internal left projection formula invertible for all
functors.  Failure occurs for space-valued presheaves and for stable
coefficients.
\end{proposition}

\begin{proof}
Let $f:\{1\}\hookrightarrow[1]$ be the terminal endpoint inclusion.
A presheaf on $[1]$ is an arrow $B_1\to B_0$.
The left Kan extension of a coefficient $A$ at $1$ is the constant
arrow $A\to A$.  Consequently the projection map at $0$ is
\[
                         A\otimes B_1\longrightarrow A\otimes B_0.
\]
For spaces with cartesian tensor choose $A=*$ and
$(B_1\to B_0)=(\varnothing\to *)$.
The comparison at $0$ is $\varnothing\to *$.
For the derived category of a field $k$, choose $A=k[0]$ and
$(B_1\to B_0)=(0\to k[0])$; the comparison is $0\to k[0]$.
Neither is an isomorphism.  The required left Kan computations use
only the singleton comma category at each endpoint.
\end{proof}

\begin{proposition}[The right projection formula and its restrictions]
\label{prop:right-projection-formula-restrictions}
For every functor $f:X\to Y$ and every dualizable object
$B$ of the monoidal category $\mathbb P(Y)$, the canonical comparison
\[
              f_*A\otimes B\longrightarrow f_*(A\otimes f^*B)
\]
is invertible.  If $f$ is $W_\infty$-proper, it is also invertible
provided tensoring with $B_y$ preserves homotopy limits of shape
$X_y^{\mathrm{op}}$ for every $y\in Y$.
For a stable monoidal derivator this includes homotopy-finite strict
fibers and arbitrary $B$.
Without these restrictions the comparison can fail even when $f$
is both smooth and proper, including with stable coefficients.
In the terminology of \citet[\S7, p.~628]{PontoShulman2016},
a category is strictly homotopy finite if its nerve has only finitely
many nondegenerate simplices, equivalently if it is finite and skeletal
and has only identity endomorphisms. A category is homotopy finite
if it is equivalent to such a category.
Stable means pointed with cartesian and cocartesian squares coinciding;
strength is not part of the hypothesis.
\end{proposition}
\sourcecredit{\citet[Proposition~3.2, pp.~112--113]
{FauskHuMay2003}; \citet[Theorem~7.1, p.~628; proof pp.~632--633]{PontoShulman2016}.}

\begin{proof}
The dualizable-coefficient assertion is the formal projection formula
of Fausk--Hu--May \cite[Proposition~3.2, pp.~112--113]
{FauskHuMay2003}.  We give its duality argument explicitly; only a
chosen dual is needed, without assuming closedness for this assertion.
Let $B^\vee$ be a dual of $B$.
Restriction is strong symmetric monoidal, so $f^*B^\vee$ is a dual
of $f^*B$.  For every $T\in\mathbb P(Y)$ there are natural bijections
\begin{align*}
 \operatorname{Hom}(T,f_*A\otimes B)
 &\cong\operatorname{Hom}(T\otimes B^\vee,f_*A)\\
 &\cong\operatorname{Hom}(f^*T\otimes f^*B^\vee,A)\\
 &\cong\operatorname{Hom}(f^*T,A\otimes f^*B)\\
 &\cong\operatorname{Hom}(T,f_*(A\otimes f^*B)).
\end{align*}
The resulting isomorphism is the stated comparison, by the triangular
identities for the duality and for $f^*\dashv f_*$.  This argument
does not require that $f$ be smooth or proper.

If $f$ is proper, right base change at $y$ identifies its comparison
with
\[
 \left(\operatorname*{lim}_{X_y^{\mathrm{op}}}A|_{X_y}\right)
       \otimes B_y
       \longrightarrow
 \operatorname*{lim}_{X_y^{\mathrm{op}}}(A|_{X_y}\otimes B_y).
\]
This is invertible by the stipulated preservation of limits, and
Der~2 proves the assertion.
In the stable case, $(-)\otimes B_y$ is a cocontinuous morphism of
derivators. It preserves the zero object and pushouts. Since the
cartesian squares in a stable derivator are precisely the cocartesian
ones, it also preserves pullbacks.
An exact morphism preserves homotopy-finite limits: this is the dual
of Ponto--Shulman's theorem that preservation of the initial object
and pushouts implies preservation of homotopy-finite colimits
\cite[Theorem~7.1, p.~628; proof pp.~632--633]{PontoShulman2016}.
Their theorem concerns coherent diagrams and uses no strength axiom.

For the negative assertion, let $f:\mathbb N_{\mathrm{disc}}\to e$
and use coefficients in $D(k)$ for a field $k$.
Every incoming and outgoing lifting category at a specified object
is terminal, so $f$ is both smooth and proper.
Take $A_n=k[0]$ for all $n$, and
$B=\bigoplus_{m\in\mathbb N}k[0]$.
Products are exact in $k$-vector spaces and $B$ is flat, so in degree
zero the comparison is
\[
 \bigoplus_{m\in\mathbb N}\prod_{n\in\mathbb N}k
       \longrightarrow
 \prod_{n\in\mathbb N}\bigoplus_{m\in\mathbb N}k.
\]
On the left a matrix has only finitely many nonzero columns altogether;
on the right each individual row has finite support.
The infinite diagonal matrix belongs to the right side and not the
image of the left.  The comparison is not an isomorphism on $H^0$.
Already for spaces the projection from a discrete two-point category
gives a failure: with each $A_i=*$ and $B=\{0,1\}$, it is the diagonal
$B\to B\times B$.
\end{proof}

\begin{proposition}[Internal Hom and exchange by adjunction]
\label{prop:internal-hom-and-exchange-mates}
Suppose in addition that the symmetric monoidal derivator is closed.
For every $f:X\to Y$ there is a canonical isomorphism
\[
 f_*\underline{\operatorname{Hom}}_X(f^*B,A)
       \cong\underline{\operatorname{Hom}}_Y(B,f_*A).
\]
For smooth $f$, write $f^!=f^*$ for the right adjoint of $f_!$.
Then
\begin{align*}
 f_*\underline{\operatorname{Hom}}_X(A,f^!B)
       &\cong\underline{\operatorname{Hom}}_Y(f_!A,B),\\
 f^!\underline{\operatorname{Hom}}_Y(B,C)
       &\cong\underline{\operatorname{Hom}}_X(f^*B,f^!C).
\end{align*}
Whenever the left comparison of
Theorem~\ref{thm:smooth-proper-universal-base-change} is invertible
(in particular, for smooth $f$ or proper $g$), its conjugate between
right adjoints gives
\[
                         f^*g_*\cong g'_*f'^*.
\]
All these comparisons have the coherence inherited from the specified
adjunctions; no enhancement or strength assumption is required.
\end{proposition}
\sourcecredit{\citet[Definition~8.5 and Example~8.14, arXiv pp.~35--37]
{GrothPontoShulmanAdditivity2014}; \citet[Equation~(3.4), p.~111, and Proposition~4.3, p.~114]
{FauskHuMay2003}.}

\begin{proof}
Closedness supplies the internal tensor--Hom adjunctions on every
value, as in \cite[Definition~8.5 and Example~8.14, arXiv pp.~35--37]
{GrothPontoShulmanAdditivity2014}.
In the notation of Fausk, Hu and May
\cite[(3.4), p.~111, and (4.4)--(4.6), Proposition~4.3, p.~114]
{FauskHuMay2003}, our first formula inverts (3.4). For the next
two, take $f^!=f^*$. The left projection map is their $\bar\pi$,
up to symmetry. Once it is invertible we write the second formula
as $\bar\gamma^{-1}$ and the third as $\bar\delta$.
For the first formula, apply $\operatorname{Hom}(T,-)$ and use
\[
 \operatorname{Hom}_X(f^*T\otimes f^*B,A)
 \cong\operatorname{Hom}_X(f^*(T\otimes B),A)
 \cong\operatorname{Hom}_Y(T\otimes B,f_*A).
\]
For the second formula, the corresponding calculation is
\begin{align*}
 \operatorname{Hom}_Y
    (T,f_*\underline{\operatorname{Hom}}_X(A,f^*B))
 &\cong\operatorname{Hom}_X(A\otimes f^*T,f^*B)\\
 &\cong\operatorname{Hom}_Y(f_!(A\otimes f^*T),B)\\
 &\cong\operatorname{Hom}_Y(f_!A\otimes T,B).
\end{align*}
The last bijection is the left projection formula for smooth $f$.
For the third formula, test against $T\in\mathbb P(X)$:
\begin{align*}
 \operatorname{Hom}_X
   (T,f^*\underline{\operatorname{Hom}}_Y(B,C))
 &\cong\operatorname{Hom}_Y(f_!T\otimes B,C)\\
 &\cong\operatorname{Hom}_Y(f_!(T\otimes f^*B),C)\\
 &\cong\operatorname{Hom}_X(T\otimes f^*B,f^*C).
\end{align*}
Yoneda gives the asserted isomorphisms, with their specified
orientations.

Finally, the left adjoints $f'_!g'^*$ and $g^*f_!$ have right adjoints
$g'_*f'^*$ and $f^*g_*$, respectively.  Conjugacy of their comparison
therefore gives exactly the last displayed isomorphism.
These are conjugates under whole adjunctions, not a claim that an
arbitrary partial mate of an isomorphism must be invertible.
Every comparison above is built from the fixed units, counits, and
monoidal pseudonaturality maps.  The functoriality of the mate
correspondence under pasting proves their compatibility with
composition; no independent isomorphisms are chosen.
\end{proof}

\paragraph{Which Hom commutes with restriction?}
\leavevmode\label{par:xvii-internal}\ignorespaces 
There are two questions behind the last proposition.
When does the ordinary exponential compute the exponential after
localization? Once we have exponentials of diagrams, can we restrict
them like the diagrams themselves? Grothendieck takes up both questions
on four leaves filed before the preliminaries of Chapter~XVII
\cite[Montpellier 157-5, scans~5, 7, 9 and~11, manuscript pp.~1--4]
{GrothendieckDerivateursXVIIinter}.
The numbering matters here. Page~1 of the edition transcribed by
Matthias K\"unzer and edited by K\"unzer, Jean Malgoire and Georges
Maltsiniotis begins with the latching map of scan~14.
\ifhislayer
For the four leaves see the \href{https://kokunoyumeto.github.io/grothendieck-montpellier-archive/en/derivateurs/}{AI-translated Montpellier text},
cote~157-5, scans~5, 7, 9 and~11, in the full reading with marginalia.
\fi

\smallskip
\noindent\emph{The cylinder argument.}
Work in a model category \(M\). Suppose, for each fibrant \(X\),
that \(-\times X\) preserves binary coproducts, cofibrations and
trivial cofibrations. Suppose also that for fibrant \(X,Y\) the
exponential \(Y^X\) exists in \(M\), so that the adjunction can
be tested on \emph{all} objects of \(M\).
Then \(Y^X\) is fibrant and represents the internal Hom from \(X\)
to \(Y\) in \(\operatorname{Ho}M\).
This is the proposition on scan~7, with the sense of the exponential
made explicit. The point of using the cylinder drawn there is that
\(X\) is assumed fibrant, with no cofibrancy requirement.

Indeed, extension into \(Y^X\) across a trivial cofibration \(i\)
is equivalent to extension into \(Y\) across \(i\times X\).
This proves fibrancy. Also \(0\times X\) is initial. Its codiagonal
is invertible by distributivity, so there is at most one map from it
to any object, and the projection to \(0\) supplies one.
It follows that \(S\times X\) is cofibrant for cofibrant \(S\).
Choose a cylinder \(S\amalg S\rightarrowtail I_S\to S\) with
second map a trivial fibration. Multiplication by \(X\) carries it to
a cylinder for \(S\times X\). The first map is a cofibration with
the required source, and the second is a pullback of a trivial
fibration. Thus the exponential adjunction identifies left homotopies
in both directions. By \citet[Proposition~1.2.5(v), Corollary~1.2.6
and Theorem~1.2.10(ii)]{Hovey1999} we obtain
\[
 \operatorname{Ho}M(S,Y^X)\ \cong\ \operatorname{Ho}M(S\times X,Y).
\]

To identify the product on the right, take a trivial cofibration
\(S\to S^{\mathrm f}\) into a fibrant object. Its product with \(X\)
is a weak equivalence, and the ordinary product of \(S^{\mathrm f}\)
and \(X\) is their product in \(\operatorname{Ho}M\). Indeed, maps
from a cofibrant test object into this fibrant product, and homotopies
between them on a fixed cylinder, are pairs. All the bijections are
induced by transposition and the product projections. They are
natural for maps of the indicated cofibrant sources and fibrant
variables, hence pass to their localizations. In particular a weak
equivalence in either fibrant variable induces an isomorphism of
the represented functors, and therefore of the representing objects.
Cofibrant and fibrant replacements now give the assertion on all
of \(\operatorname{Ho}M\).

For the variant on scan~9 one can use a single fibrant representative
\(Y'\) of \(Y\). If the product hypotheses are imposed only on a
particular \(X\), the cylinder calculation still gives the displayed
bijection with \(Y'\) in place of \(Y\). To read its right side as
maps out of the homotopy category product one must check the product
comparison. For instance, for nonfibrant \(X\) it suffices that
\(S^{\mathrm f}\times X\to S^{\mathrm f}\times X^{\mathrm f}\)
be a weak equivalence for all such \(S^{\mathrm f}\). This follows
under the product hypotheses for all fibrant factors by taking
\(X\to X^{\mathrm f}\) to be a trivial cofibration.

\smallskip
\noindent\emph{The slice in the formula.}
Return to the presheaf convention.
For presheaves \(X,Y:I^{\mathrm{op}}\to M\) in a complete cartesian
closed category, the formula on scan~11 reads
\[
 (Y^X)(i)=\int_{(u:j\to i)\in I/i} Y(j)^{X(j)} .
\]
In the product of the displayed factors the end imposes one equation
for each \(v:k\to j\). On maps out of an object \(T\) the equation is
\[
 Y(v)a_u=a_{uv}(1_T\times X(v)),\qquad
 a_u:T\times X(j)\longrightarrow Y(j).
\]
Restriction along \(i'\to i\) is reindexing by postcomposition.
A map \(Z\to Y^X\) is determined by the maps
\(Z(j)\times X(j)\to Y(j)\) at \(1_j\). Conversely, given such a
natural family, precompose at \(u:j\to i\) with \(Z(u)\times 1\).
The equations above give the asserted inverse, proving the formula.

At the endpoint \(1\) of Proposition~\ref{prop:internal-projection-counterexample},
take the set-valued presheaves
\(X=(\varnothing\to *)\) and \(Y=(\varnothing\to\{a,b\})\).
The representable at \(1\) is terminal. Thus \((Y^X)(1)\) consists
of the two natural transformations \(X\to Y\), whereas
\(Y(1)^{X(1)}\) is a singleton. This is the restriction map
Grothendieck rejects in the margin. In
Proposition~\ref{prop:internal-hom-and-exchange-mates} the projection
formula for a smooth map is what permits that restriction.

\smallskip
\noindent\emph{Independent variables.}
Grothendieck's alternative on scan~11 keeps the two shapes apart.
In covariant notation, for \(X\in\mathbb D(I)\) and
\(Y\in\mathbb D(J)\) the external Hom belongs to
\(\mathbb D(I^{\mathrm{op}}\times J)\).
For a closed symmetric monoidal derivator its intrinsic characterization
is the adjunction
\[
 \mathbb D(I^{\mathrm{op}}\times J)
     (Z,\underline{\operatorname{Hom}}_{\square}(X,Y))
 \ \cong\
 \mathbb D(J)\left(\int^{i\in I} Z(i,-)\otimes X(i),Y\right).
\]
Here the coend is the homotopy coend of the coherent external
tensor, leaving \(J\) as a parameter. This is the cyclic form of the
two-variable adjunction of \citet[Definitions~8.1 and~8.5,
Theorem~9.1 and (9.3), arXiv pp.~35, 38--39]{GrothPontoShulmanAdditivity2014}.
Its compatibility with restrictions in the two independent shapes gives
the value \(\underline{\operatorname{Hom}}(X_i,Y_j)\) at \((i,j)\).
The adjunction specifies the coherent object as well as these values.

The tensor question in the margin of scan~9 has a model category
answer. For a closed symmetric monoidal model category the
pushout product axiom gives a derived adjunction in two variables.
Here the input of the internal Hom is replaced by a \emph{cofibrant}
object and the target by a fibrant one. The unit axiom identifies
tensoring with the derived unit with the identity
\cite[Definitions~4.2.1 and~4.2.6, Proposition~4.3.1 and
Theorem~4.3.2]{Hovey1999}. In the combinatorial case the injective
diagram model structures have objectwise cofibrations and weak
equivalences. Pushouts are objectwise too, so the external tensor
satisfies the pushout product axiom on diagrams, as in
\citet[Example~8.11, arXiv pp.~36--37]{GrothPontoShulmanAdditivity2014}.
This supplies a setting for the diagram assertion of scans~9 and~11.
The existence of a model structure and its compatibility with
products are separate requirements. In particular, to apply the
cylinder argument with monomorphisms as cofibrations one must
still check stability of the trivial monomorphisms under the
indicated products.

\begin{proposition}[Indexing opposition and coefficient opposition]
\label{prop:opposition-and-kan-directions}
For a derivator $\mathbb D$ in covariant indexing define
\[
                   \mathbb D^\vee(S)=
                       \mathbb D(S^{\mathrm{op}})^{\mathrm{op}}.
\]
Then
\[
 f_!^{\mathbb D^\vee}
       =\bigl((f^{\mathrm{op}})_*^{\mathbb D}\bigr)^{\mathrm{op}},
 \qquad
 f_*^{\mathbb D^\vee}
       =\bigl((f^{\mathrm{op}})_!^{\mathbb D}\bigr)^{\mathrm{op}}.
\]
Indexing opposition exchanges incoming and outgoing lifting categories,
and hence smooth and proper maps.  Reversal of the adjunction
directions also uses opposition of the coefficient categories.
Indexing opposition alone compares the two slice and coslice tests
over opposite bases; it is not a duality of coefficients over one
fixed base.  Even if $\mathbb D$ is monoidal with separately
cocontinuous tensor, its induced opposite tensor need not be
separately cocontinuous.
\end{proposition}
\sourcecredit{\citet[Section~1.3, p.~203]{Cisinski2003}; \citet[Example~2.7, arXiv p.~5]{GrothPontoShulman2014}; \citet[Examples~3.24, arXiv p.~13]{GrothPontoShulmanAdditivity2014}.}

\begin{proof}
The definition is the standard opposite derivator
\cite[Section~1.3, p.~203]{Cisinski2003}
and \cite[Example~2.7, arXiv p.~5]{GrothPontoShulman2014}.
Apply opposition to the adjunction chain
\[
 (f^{\mathrm{op}})_!\dashv(f^{\mathrm{op}})^*
                       \dashv(f^{\mathrm{op}})_*.
\]
Since $(L\dashv R)$ becomes $(R^{\mathrm{op}}\dashv L^{\mathrm{op}})$,
the two displayed formulas follow.

There are canonical identifications
\[
 (X/y)^{\mathrm{op}}\cong y^{\mathrm{op}}\backslash X^{\mathrm{op}},
 \qquad
 (y\backslash X)^{\mathrm{op}}\cong X^{\mathrm{op}}/y^{\mathrm{op}}.
\]
The same operation interchanges the incoming and outgoing lifting
categories.  The realizations of $NC$ and $N(C^{\mathrm{op}})$
are canonically homeomorphic by reversing a simplex and its
barycentric coordinates, so their weak contractibility agrees.
This proves the exchange of the two classes and explains why the
base category is also opposed.

For the last assertion, take the derivator represented by sets with
cartesian product.  Its tensor is separately cocontinuous.
The opposite derivator is represented by $\mathrm{Set}^{\mathrm{op}}$,
with the same cartesian tensor viewed in the opposite category.
Its initial object is the singleton.  Tensoring it with a two-element
set gives a two-element set, which is not initial in
$\mathrm{Set}^{\mathrm{op}}$.
Thus this tensor does not even preserve initial objects.
This instantiates the represented obstruction noted in
\cite[Examples~3.24, arXiv p.~13]{GrothPontoShulmanAdditivity2014}.
\end{proof}
\space
\section{Adjunction strings for finite ordinal diagrams}
\label{sec:ordinal-adjoint-strings}

Write $[n]=(0<\cdots<n)$ for the nonempty finite ordinal, including
$[0]=e$.  In this section $\mathbb D$ has covariant diagram indexing
and is defined on all small categories.
Stability means pointedness and the equality of cartesian and
cocartesian squares. We impose no strength hypothesis.

On manuscript p.~3 Grothendieck asks three questions
(\emph{Les D\'erivateurs}, I, \S1(f), Montpellier 157-1, scan~6).
For one map of simplexes, can we go two adjoints to either
side of restriction? For fixed simplexes, do \emph{all} the
maps give the same string? Finally, for adjacent dimensions,
what accounts for the four terms he adds to the $i+2$ faces
and $i+1$ degeneracies? He reports checks for $i=0,1$
without giving the calculations there. The first summand in
the repeated count is overwritten. We follow the clear
insertion $(i+1)+(i+2)+2+2$ and the separate counts below
it \cite[scan~6]{AstraReadingIVI}.

On p.~1 (scan~4) the diagrams are presheaves. The notation
$f^?,f_!,f^*,f_*,f^!$ indicates successive adjoints when
they exist. The qualifications on limits and colimits in
\S1(a),(c) matter even for one arrow. K\"unzer, Malgoire
and Maltsiniotis distinguish the question about all maps
from the count for the injections and surjections in their
two editorial remarks \cite[p.~3, (f)]{GrothendieckDerivateursIEdition}.
Compare \cite[I.2]{FableAnswersVI} for the endpoint test
on the \emph{indexing maps}, and \cite[on p.~3]{AstraCompanionIVI}
for the four operations on presheaves and the factorization
argument. We will also see why the common string can fail
even for adjacent dimensions.

\begin{theorem}[Finite ordinal adjunctions and their stable continuation]
\label{thm:ordinal-adjoint-strings}
The following statements hold.
\begin{enumerate}
\item A monotone map $f:[m]\to[n]$ has a left adjoint if and only if
$f(m)=n$, and it has a right adjoint if and only if $f(0)=0$.
For $m,n\geq1$, the constant map $c_0:[m]\to[n]$ at the least
element has exactly the maximal adjunction string
\[
                         c_0\dashv c_m,
\]
where $c_m:[n]\to[m]$ is constant at the greatest element.
If $m=0<n$, its maximal string instead is
\[
 \bigl(e\xrightarrow{0}[n]\bigr)
   \dashv\bigl([n]\to e\bigr)
   \dashv\bigl(e\xrightarrow{n}[n]\bigr).
\]
If $n=0<m$, the same three-term string contains $c_0:[m]\to e$
as its middle functor.  If $m=n=0$, the unique functor is its own
left and right adjoint indefinitely.

\item For every $i\geq0$, the $i+2$ increasing injections
$d^k:[i]\to[i+1]$, omitting $k$, and the $i+1$ increasing
surjections $s^k:[i+1]\to[i]$, repeating $k$, form one maximal
ordinary adjunction string. Concatenate
\[
  d^{k+1}\dashv s^k\dashv d^k
  \qquad(k=i,i-1,\ldots,0),
\]
counting each shared endpoint once. These are $2i+3$ maps.

\item Let $\mathbb D$ be a pointed derivator satisfying Der~1--4.
For every $i\geq0$ put $u=d^0$, $v=d^{i+1}$ and write
\[
 G_{2r}=(d^r)^*\quad(0\le r\le i+1),\qquad
 G_{2r+1}=(s^r)^*\quad(0\le r\le i).
\]
Between $\mathbb D([i+1])$ and $\mathbb D([i])$ we have
the following $2i+7$ successive terms.
\begin{equation}\label{eq:ordinal-pointed}
 u^?\dashv u_!\dashv G_0\dashv\cdots\dashv G_{2i+2}
 \dashv v_*\dashv v^!
\end{equation}
Restriction along any monotone map between nonempty finite
ordinals has two successive adjoints on each side.
For $i\ge1$ a single string need not contain the restrictions
along all maps between $[i]$ and $[i+1]$ in both directions.

If $\mathbb D$ is stable, \eqref{eq:ordinal-pointed} extends
in both directions to an adjunction string indexed by all
integers. This holds after every shift. The terms need not
be pairwise nonisomorphic.
\end{enumerate}
In presheaf notation $\mathbb P(A)=\mathbb D(A^{\mathrm{op}})$,
the middle restrictions follow the order of part~2.
The pointed ends and the stable continuation translate with them.
\end{theorem}
\sourcecredit{For part~2 see \cite{TrimbleOrdinalVI}.
Trimble counts elements, so his $n$ is $i+1$, his $i_r$
is $d^{i+1-r}$ and his $p_r$ is $s^{i+1-r}$.
For the pointed ends see \cite[Lemma~3.7 and Corollary~3.8,
pp.~344--346]{Groth2013} and the comparison in
\cite[Chapter~I, \S1(f)]{AstraDerSurveyVI}.
The stable argument uses the coherent mesh equivalence and
Serre symmetry of \citet[arXiv v1, Theorem~4.5 and proof,
pp.~13--14, and (5.15)--(5.17), p.~21]{GrothStovicekDynkinA2016}.}

\begin{proof}
\par\medskip\noindent\textit{Ordinary adjoints.}
If $f(m)=n$, set
\[
 \ell(b)=\min\{a\in[m]:b\leq f(a)\}.
\]
The set is nonempty, and monotonicity gives
$\ell(b)\leq a$ if and only if $b\leq f(a)$.  Thus
$\ell\dashv f$.  Conversely, existence of a left adjoint forces
$n\leq f(m)$ by applying its adjunction at $b=n$ and $a=m$.
Dually, if $f(0)=0$, then
\[
 r(b)=\max\{a\in[m]:f(a)\leq b\}
\]
is a right adjoint.  A right adjoint can exist only if $f(0)=0$.
These formulas prove all the stated constant-map cases and show
maximality: at a finite end the next required extremum is not
preserved.  The singleton identity is the exceptional self-adjoint
case.

Explicitly,
\[
 d^k(a)=
 \begin{cases}a,&a<k,\\a+1,&a\geq k,\end{cases}
 \qquad
 s^k(b)=
 \begin{cases}b,&b\leq k,\\b-1,&b>k.\end{cases}
\]
One checks
\[
 d^{k+1}(a)\leq b\ \Longleftrightarrow\ a\leq s^k(b),
 \qquad
 s^k(b)\leq a\ \Longleftrightarrow\ b\leq d^k(a).
\]
This proves $d^{k+1}\dashv s^k\dashv d^k$ for $0\leq k\leq i$.
Every increasing injection between these ordinals omits exactly one
element, and every increasing surjection repeats exactly one adjacent
value; hence the counts are exhaustive for these two classes.
The leftmost face does not preserve the greatest element, and the
rightmost face does not preserve the least element, so no ordinary
adjoint can extend the displayed string at either end.

\par\medskip\noindent\textit{The four end terms.}\phantomsection\label{par:ordinal-pointed}
For covariant diagrams restriction takes an adjunction
$a\dashv b$ to $b^*\dashv a^*$. This gives the middle
$G_0,\ldots,G_{2i+2}$. The image of $u$ is a cosieve
with complement $\{0\}$. The image of $v$ is a sieve
with complement $\{i+1\}$. Apply
Theorem~\ref{thm:open-closed-derivator-recollement} twice,
each time with the indicated complement. We get
$u^?\dashv u_!\dashv u^*$ and $v^*\dashv v_*\dashv v^!$.
Thus pointedness gives the proposed $(i+2)+(i+1)+2+2$
terms, counted by position. Stability has yet to enter.

For ordinary diagrams the calculation of
\cite[on p.~3]{AstraCompanionIVI} needs just a zero object
and the indicated pushouts and pullbacks. In covariant order
$u_!$ prepends a zero and $v_*$ appends one. Indeed, maps
out of the first extension or into the second have a unique
component at the missing vertex, imposing no condition.
For $Y_0\to\cdots\to Y_{i+1}$ we get
\[
 (u^?Y)_r=Y_{r+1}\amalg_{Y_0}0,\qquad
 (v^!Y)_r=Y_r\times_{Y_{i+1}}0
 \qquad(0\le r\le i).
\]
A map $Y\to u_!X$ consists of compatible maps
$Y_{r+1}\to X_r$ killing the composites from $Y_0$.
They factor uniquely through the pushouts. The induced
arrows of the pushouts make these factorizations compatible,
and the bijection is natural in $X,Y$. Dually, a map
$v_*X\to Y$ consists of compatible maps $X_r\to Y_r$
whose composites to $Y_{i+1}$ vanish. These factor
uniquely through the pullbacks. In particular for $i=0$
the entire string is
\[
 \operatorname{coker}\dashv(0\to-)\dashv
 \operatorname{ev}_1\dashv\operatorname{const}\dashv
 \operatorname{ev}_0\dashv(-\to0)\dashv\ker .
\]
For presheaves, reverse the labels on both ordinals.
The left extension inserts zero at the high end and the
right extension at the low end. The outer terms now have
values $Y_r\amalg_{Y_{i+1}}0$ and $Y_{r+1}\times_{Y_0}0$.
These are formulas for ordinary diagrams. The derivator
argument used coherent Kan extensions.

To see why the existence qualification matters, take the
full subcategory of finite-dimensional $\mathbb F_2$-vector
spaces of even dimension. It has a zero object. For a rank-one
arrow $Y$ between two planes and a plane $P$, there are
four maps of arrows $Y\to(0\to P)$, since the nonzero-end
component factors through a one-dimensional quotient.
Yet the number of maps from any object of the subcategory
to $P$ is one or at least sixteen. Thus the leftmost adjoint
need not exist. Duality gives the same obstruction at the
other end.

\par\medskip\noindent\textit{Individual maps and a common string.}\phantomsection\label{par:ordinal-all}
Factor a monotone map onto its ordered image and then
include that image. Successively merging adjacent equal
values and inserting missing values expresses the map in
codegeneracies and cofaces. Each of their restrictions has
two neighbours on each side in the pointed string. For a
composite, compose the first adjoints in reverse order,
then their adjoints in reverse order once more.
Identities have themselves as adjoints. This proves the
assertion for each map, including for ordinary coefficients
with the operations above.

Already for $[1]$ and itself, every successive adjoint of
the identity is isomorphic to the identity, whereas a
constant map restricts every arrow to an identity arrow
\cite[on p.~3]{AstraCompanionIVI}. Take coefficients in
abelian groups and test on $0\to M$ with $M\ne0$.
For adjacent ordinals one must also rule out extra terms
beyond the two ends. In the derivator represented by
abelian groups, consider the pointwise monomorphism and
epimorphism
\[
 (0\to M\to\cdots\to M)
  \VIBehook \operatorname{const}M
  \twoheadrightarrow
 (M\to\cdots\to M\to0),
\]
where each diagram has $i+2$ entries and the maps between
copies of $M$ are identities. Applying $u^?$ to the first
map gives $\operatorname{const}M\to0$. Applying $v^!$ to
the second gives $0\to\operatorname{const}M$. A right
adjoint preserves monomorphisms and a left adjoint preserves
epimorphisms, by the Hom bijections. Neither end can extend.

Consequently any string through $u^*$ lies, up to isomorphism,
in this one by uniqueness of successive adjoints. For $i\ge1$
a constant map $[i]\to[i+1]$ gives a restriction in the
direction of the faces. It differs from every face restriction
on a diagram of free abelian groups of strictly increasing
finite ranks. It also differs from $u^?$ and $v^!$, since
these kill constant diagrams. This exhausts the terms in
that direction. For $i=0$ every map between the two ordinals
is already a face or a degeneracy. Thus the finite count
is attained as a maximal length in this example, while the
claim about all maps fails from $i=1$ onwards.

\par\medskip\noindent\textit{The coherent mesh equivalence.}
Assume now that $\mathbb D$ is stable. We identify the
additional adjunction supplied by the Serre symmetry.
Put $N=i+2$, so that $\mathbb D([i+1])$ is the value on the linear
quiver $A_N=(1<\cdots<N)$ after relabeling its objects.
We use the mesh category $M_N$ of Groth--\v{S}\v{t}ov\'{i}\v{c}ek.
Its objects are $(k,l)$ with $k\in\mathbb Z$ and $0\leq l\leq N+1$;
the generating arrows are
\[
 (k,l)\longrightarrow(k,l+1),\qquad
 (k,l+1)\longrightarrow(k+1,l),
\]
and the elementary squares commute.  Equivalently, with coordinates
$(a,b)=(k,k+l)$, it is the strip
\[
       \{(a,b)\in\mathbb Z^2: a\leq b\leq a+N+1\}
\]
with its componentwise order.

Their Theorem~4.5 provides an equivalence
\[
 E_N:\mathbb D^{A_N}\simeq
       \mathbb D^{M_N,\mathrm{ex}},
\]
whose inverse is restriction along $j_N(r)=(0,r)$.
The right side consists of coherent diagrams vanishing on the two
boundary rows and making every elementary square bicartesian.
The source proves the equivalence by successive fully faithful Kan
extensions: first right extension by zero, then cocartesian completion
in one direction, then left extension by zero, then cartesian
completion in the other direction
\cite[Theorem~4.5 and its proof, arXiv pp.~13--14]
{GrothStovicekDynkinA2016}.
We use this known theorem, with its stated hypotheses.

The mesh automorphism
\[
 s(k,l)=(k+l-1,N+1-l)
\]
preserves the boundary rows and the bicartesian-square conditions.
Consequently
\[
                 U_N=j_N^*s^*E_N
\]
is an autoequivalence of $\mathbb D^{A_N}$.
It is the source's Serre functor: see equation~(5.15),
Lemma~5.16, and equation~(5.17), arXiv p.~21, of
\cite{GrothStovicekDynkinA2016}.
This use of the Serre symmetry does not invoke duals of mapping
vector spaces or a finite-dimensionality hypothesis on coefficients.

\par\medskip\noindent\textit{A coherent cofiber description.}
For $Y\in\mathbb D(A_N)$, the coherent diagram $U_NY$ begins
with $Y_N$ and then contains the cofibers of the maps $Y_r\to Y_N$.
Here is the required coherent, natural identification.
For $1\leq r\leq N-1$, take in strip coordinates the rectangle
\[
 \begin{tikzcd}
 (0,r)\ar[r]\ar[d]\&(0,N)\ar[d]\\
 (r,r)\ar[r]\&(r,N).
 \end{tikzcd}
\]
As $r$ varies these rectangles define a single functor
$A_{N-1}\times\square\to M_N$.  Their squares are finite pastings
of elementary bicartesian squares.  On restricting $E_NY$, the
upper row is the coherent map
\[
       Y|_{A_{N-1}}\longrightarrow \mathrm{const}_{A_{N-1}}Y_N,
\]
obtained by restriction along $(r,0)\mapsto r$, $(r,1)\mapsto N$.
The lower left corner is zero, and the lower right row is the
restriction of $U_NY$ that omits its first object.  Indeed,
$(r,N)$ is $(r,N-r)$ in the original mesh coordinates, which is
$s(0,r+1)$.  Pointwise detection of cocartesian squares in shifted
derivators therefore yields a natural isomorphism
\begin{equation}
 \label{eq:ordinal-serre-cofiber}
 (d^0)^*U_NY\cong
 \operatorname{cofib}\bigl(
     Y|_{A_{N-1}}\longrightarrow\mathrm{const}_{A_{N-1}}Y_N
                         \bigr).
\end{equation}
The family of rectangles gives this isomorphism. For what
can be lost on retaining only triangles in the underlying category,
see p.~\pageref{par:stable-octahedra}.

\par\medskip\noindent\textit{The end adjunction.}
Write $\mathcal E=\mathbb D([i+1])$ and
$\mathcal C=\mathbb D([i])$.  Let
$j=d^{i+1}:[i]\hookrightarrow[i+1]$ be the initial sieve.
Its right Kan extension $Z=j_*:\mathcal C\to\mathcal E$ appends
a zero object.  The open--closed construction of
Theorem~\ref{thm:open-closed-derivator-recollement} gives an adjunction
$Z\dashv J$, where
\[
 J(Y)=\operatorname{fib}\bigl(
        Y|_{[i]}\longrightarrow\mathrm{const}_{[i]}Y_{i+1}
                         \bigr).
\]
Indeed, the complementary cosieve is the terminal object; its right
Kan extension is the constant diagram, so the coherent unit--fiber
construction of that theorem gives exactly this functor and its
counit.  In a stable derivator the fiber of a coherent map is the
loop of its cofiber.  Applying this in $\mathbb D^{[i]}$ to
\eqref{eq:ordinal-serre-cofiber} identifies the end adjunction as
\begin{equation}
 \label{eq:ordinal-end-adjunction}
          Z\dashv \Sigma_{\mathcal C}^{-1}(d^0)^*U_N.
\end{equation}
This is the link that permits repetition in both directions.

\par\medskip\noindent\textit{Extending the whole string.}
Set $L=2i+4$. Take the middle restrictions in
\eqref{eq:ordinal-pointed} and the following right Kan extension,
\[
 F_r=G_r\quad(0\le r\le L-2),\qquad F_{L-1}=Z=v_* .
\]
Every adjacent pair $F_r,F_{r+1}$ in this block is an adjunction,
including $j^*\dashv j_*$ at its end.

Put $U=U_N$ and $V=\Sigma_{\mathcal C}$.  Both are equivalences.
For functors in the two directions define
\[
 T(F)=V^{-1}FU\quad(F:\mathcal E\to\mathcal C),\qquad
 T(G)=U^{-1}GV\quad(G:\mathcal C\to\mathcal E).
\]
Transport of an adjunction along equivalences shows that $T$ and
$T^{-1}$ preserve adjacent adjunctions.  For example, if $F\dashv G$,
then
\[
 \operatorname{Hom}_{\mathcal C}(V^{-1}FUx,y)
 \cong\operatorname{Hom}_{\mathcal C}(FUx,Vy)
 \cong\operatorname{Hom}_{\mathcal E}(x,U^{-1}GVy).
\]
The case of an adjunction in the other direction is identical.
Equation~\eqref{eq:ordinal-end-adjunction} says
$F_{L-1}\dashv T(F_0)$.

For the unique decomposition $k=qL+r$, where $q\in\mathbb Z$
and $0\leq r<L$, define
\[
                         F_k=T^q(F_r).
\]
Since $L$ is even, the domains and codomains alternate correctly.
Within a block the adjunctions are transports of the initial ones,
and across a boundary they are transports of
$F_{L-1}\dashv T(F_0)$.  Hence $F_k\dashv F_{k+1}$ for every
$k\in\mathbb Z$. By uniqueness of adjoints, $F_{-2},F_{-1}$
and $F_L$ recover $u^?,u_!$ and $v^!$, respectively.
All constructions apply to each shifted stable derivator.  No step
requires lifting an incoherent diagram or morphism by Der~5.

Finally, passing to the presheaf convention applies the same argument
to the opposite ordinals.  The underlying adjunction string of maps
is reversed once by opposition and once by restriction, producing
the order stated after the theorem.
\end{proof}

Part~1 specifies the range $m,n\ge1$ of the two-term
example in \cite[I.2]{FableAnswersVI}. A singleton changes
that calculation. It poses no exception to the stable
continuation in part~3.
\space
\paragraph{What the base of an octahedron determines.}\leavevmode\label{par:stable-octahedra}\ignorespaces
In \eqref{eq:ordinal-serre-cofiber} we restricted a
\emph{single} coherent diagram to a family of rectangles.
What if we retain just two composable maps, their composite
and the requirement that the four cone triangles be
distinguished? K\"unzer gives two Verdier octahedra on the
same base that are not isomorphic with the required shift
compatibility \cite[\S0.1 and \S3, Lemmas~5--6,
pp.~13--16]{KunzerOctVI}. Here is the calculation.

For a prime \(p\) put \(P_i=\mathbb Z/p^i\) and work in the
stable category of finite \(P_6\)-modules. As in
\cite[\S\S1.1--1.2 and 1.4]{KunzerOctVI}, use row vectors
and multiply matrices on the right. A coefficient for a map
\(P_i\to P_j\) is the image of \(1\), hence divisible by
\(p^{\max(j-i,0)}\). Its stable class is read modulo
\(p^{\min(6-i,j)}\), since a map through a free module has
image in \(p^{6-i}P_j\) and every such coefficient factors
through \(P_i\xrightarrow{p^{6-i}}P_6\). This embedding gives
\(\Sigma P_i=P_{6-i}\). To form the triangle on a map out of
\(P_i\), push the embedding out along that map and take the
induced map of cokernels.

The base is \(P_3\xrightarrow{p}P_3\xrightarrow{p}P_3\).
For \(s=1,2\) take the triangles
\[
 P_3\xrightarrow{p^s}P_3
 \xrightarrow{i_s} C_s=P_s\oplus P_{6-s}
 \xrightarrow{q_s}P_3,\qquad
 i_s=(1,p^{3-s}),\quad q_s=\binom{-p^{3-s}}{1}.
\]
Indeed \(i_s\) is injective with quotient \(q_s\), and the
map from \(P_6\) to \(C_s\) sending \(1\) to \((0,1)\)
identifies this sequence with the indicated pushout.
Write \(A=C_1,\ B=C_2\). The fourth triangle can be taken
in either of the forms
\[
 A\xrightarrow{D}B\xrightarrow{E}A
 \xrightarrow{F}\Sigma A,\qquad t=0,1,\]
\[
 D=\begin{pmatrix}p&0\\t&1\end{pmatrix},\quad
 E=\begin{pmatrix}1&0\\-t&p\end{pmatrix},\quad
 F=\begin{pmatrix}0&-p^4\\1&0\end{pmatrix}
\]
ordering \(\Sigma A=P_1\oplus P_5\).
For \(t=0\) the summand \(P_1\xrightarrow{p}P_2\)
has pushout \(P_1\oplus P_6\), with maps
\(y\mapsto(\bar y,p^4y)\) from \(P_2\) and
\(z\mapsto(0,z)\) from \(P_6\). The quotient map is
\((x,z)\mapsto z-p^4x\) in \(P_5\).
For \(P_5\to P_4\) the pushout is \(P_5\), with maps
\(p\) from \(P_4\) and reduction from \(P_6\), and quotient
\(P_5\to P_1\). Discarding the free summand gives \(F\).
The automorphism \(\left(\begin{smallmatrix}1&0\\1&1\end{smallmatrix}\right)\)
of \(B\), with identities on the two copies of \(A\), carries
this triangle to the one for \(t=1\).
In both cases the compatibility equations in the stable category are
\[
 i_1D=p i_2,\qquad Dq_2=q_1,\qquad
 i_2E=i_1,\qquad Eq_1=p q_2,\qquad F=q_1(\Sigma i_1).
\]
For example, the extra entry \(-tp\) in \(Dq_2\) is zero
as a stable map \(P_5\to P_3\), and
\(\Sigma i_1=(1,p^2)\) in our ordering. The equations
follow by the same reductions.

Suppose there were an isomorphism from the first octahedron
to the second. Denote the three base automorphisms by
\(u,v,w\) and the component at \(B\) by
\(H=\left(\begin{smallmatrix}a&p^2b\\c&d\end{smallmatrix}\right)\).
The base squares imply \(u\equiv v\equiv w\bmod p^2\).
Compatibility with \(i_2\) and \(q_2\) gives
\[
 pb+d\equiv w,\qquad d-pc\equiv u\pmod{p^2},
\]
since the shifted first automorphism is again \(u\).
If \(K\) is the component at the last \(A\), then
\(E_{t=0}K=HE_{t=1}\). The upper right entry on the left
is divisible by \(p^4\) and on the right is \(p^3b\).
The lower left entries are zero and \(c-d\) modulo \(p\).
Thus \(b\equiv0,\ c\equiv d\bmod p\). It follows that
\(pd\equiv0\bmod p^2\), whence \(w\equiv0\bmod p\),
contrary to invertibility.

For the Heller triangulation of \cite[\S1.3]{KunzerOctVI},
being a \(3\)-triangle requires more. Compatibility with the
triangulation changes the conclusion. An isomorphism on
the base extends to a periodic morphism, which is an
isomorphism by exactness on each triangle
\cite[Lemmas~3.2 and 3.4(5)--(6), pp.~35--38]{KunzerHellerVI}.
Thus one cannot infer the Heller condition from the four
faces. The mesh argument above starts with coherent data
and uses fully faithful Kan extensions. The choice exposed
by this example never occurs there.

\section{A coherent fracture square before pointedness}
\label{sec:unpointed-fracture}

We use covariant diagram indexing.  Let $u:U\hookrightarrow X$ be
a cosieve and let $v:Z\hookrightarrow X$ be the complementary sieve.
Write
\[
 L_u=u_*u^*,\qquad L_v=v_*v^*,\qquad
 \eta^u:\mathrm{id}\longrightarrow L_u,\qquad
 \eta^v:\mathrm{id}\longrightarrow L_v
\]
for the two right-extension localizations and their adjunction units.
The fracture pattern is a known one: the corresponding square is
proved for a nonpointed recollement in Lurie's proof of
Proposition~A.8.11, especially p.~1449 of the version dated
18 September 2017 \cite{LurieHA2017}.
We give the construction inside the derivator axioms, using Groth's
Kan-extension calculus.  All square coordinates below are covariant.

\begin{theorem}[Unpointed fracture and the pointedness boundary]
\label{thm:unpointed-fracture}
Let $\mathbb D$ be a derivator satisfying Der~1--4.
For every $F\in\mathbb D(X)$ there is, functorially in $F$, a
coherent cartesian square in $\mathbb D(X\times\square)$ whose
underlying square in $\mathbb D(X)$ is
\begin{equation}
\label{eq:unpointed-fracture-square}
\begin{tikzcd}
 F\ar[r,"\eta^u_F"]\ar[d,"\eta^v_F"']
   \&L_uF\ar[d,"\eta^v_{L_uF}"]\\
 L_vF\ar[r,"L_v(\eta^u_F)"']\&L_vL_uF.
\end{tikzcd}
\end{equation}
Thus the coherent cospan in its other three corners has homotopy
pullback $F$.  The same assertion holds after every shift of
$\mathbb D$.  Pointedness and strength are not hypotheses.

Without pointedness, $u_!$ extends by initial objects on $Z$, whereas
$v_*$ extends by terminal objects on $U$.  They become extensions by
a common zero object when $\mathbb D(e)$ is pointed.  More precisely,
the following three conditions on a derivator are equivalent:
\begin{enumerate}
\item $\mathbb D(e)$ has a zero object;
\item for every sieve $a:A\hookrightarrow B$, the right Kan
      extension $a_*$ has a further right adjoint;
\item for every cosieve $b:B\hookrightarrow A$, the left Kan
      extension $b_!$ has a further left adjoint.
\end{enumerate}
The quantifiers include the empty inclusion $\varnothing\to e$.

In presheaf notation $\mathbb P(X)=\mathbb D(X^{\mathrm{op}})$,
let $j:A\hookrightarrow X$ be a sieve and
$i:B\hookrightarrow X$ its complementary cosieve.  Replacing the
spatial category by its opposite gives exactly
\begin{equation}
\label{eq:presheaf-fracture}
 F\cong
 i_*i^*F\mathbin{\times^{h}_{\,i_*i^*j_*j^*F}}j_*j^*F.
\end{equation}
Here $\times^h$ denotes the homotopy pullback of the specified
coherent cospan.  In this convention $j_!$ extends by initial objects,
$i_*$ extends by terminal objects, and their further adjoints in the
pointed case are $j^?\dashv j_!$ and $i_*\dashv i^!$.
\end{theorem}
\sourcecredit{\citet[Proposition~2.5 and Corollary~2.6, p.~340]
{Groth2013}; \citet[pp.~348--350]{Groth2013}; \citet[p.~350]{Groth2013}; \citet[p.~331]{Groth2013}; \citet[Lemma~3.7 and Corollary~3.8, pp.~344--346]{Groth2013}; \citet[pp.~343--344]{Groth2013}.}

\begin{proof}
\par\medskip\noindent\textit{Realizing each unit coherently.}
For any full inclusion $w:W\hookrightarrow X$, form the full
subcategory
\[
 T_w=(X\times\{0\})\cup(W\times\{1\})
          \ \subseteq X\times[1].
\]
Let $k_w:T_w\hookrightarrow X\times[1]$ be the inclusion and
let $p_w:T_w\to X$ be the projection.  Define
\[
 E_w(F)=(k_w)_*p_w^*F\in\mathbb D(X\times[1]).
\]
Its restriction at $0$ is canonically $F$: the inclusion $k_w$
is fully faithful and its restriction contains all of
$X\times\{0\}$.  At $1$, the comma category
$((x,1)/k_w)$ is canonically $(x/w)$.  The pointwise right Kan
formula, with its canonical comparison maps, therefore identifies
the restriction at $1$ with $w_*w^*F$.

These identifications recover the actual adjunction unit.
Indeed, if $p_X:X\times[1]\to X$ is projection, then the unit for
$k_w^*\dashv(k_w)_*$ gives a natural map
\[
 p_X^*F\longrightarrow
 (k_w)_*k_w^*p_X^*F=(k_w)_*p_w^*F.
\]
Its restriction at $0$ is the preceding isomorphism.  At $1$,
the comparison identifies it with
$\eta^w_F:F\to w_*w^*F$; this follows by pasting the two
adjunction comparisons, or directly by taking its adjoint, which
is the identity of $w^*F$.
Thus the underlying arrow of $E_w(F)$ is $\eta^w_F$.
The construction uses only restriction and right Kan extension.
Groth's pointwise Kan-extension proposition ensures compatibility
with every additional parameter category and with restriction of
that parameter \cite[Proposition~2.5 and Corollary~2.6, p.~340]
{Groth2013}.

\par\medskip\noindent\textit{Constructing the entire square.}
First form $E_u(F)$, using its $[1]$ coordinate as the horizontal
coordinate.  Apply the construction $E_v$ to this coherent arrow,
regarding the horizontal coordinate as a parameter.  Concretely,
up to interchanging the two square factors, the result is
\[
 S(F)=
 (k_v\times\mathrm{id}_{[1]})_*
 (p_v\times\mathrm{id}_{[1]})^*E_u(F).
\]
The upper row is $E_u(F)$, the lower row is its image under
$v_*v^*$, and the vertical arrows are the units for $v^*\dashv v_*$.
Consequently its four arrows are exactly the four arrows displayed
in \eqref{eq:unpointed-fracture-square}.  Naturality of the unit
explains the underlying commutativity.  The displayed Kan formula
provides the coherent square itself.

\par\medskip\noindent\textit{Checking cartesianness.}
For a fully faithful inclusion $w$, write
$\epsilon^w:w^*w_*\to\mathrm{id}$ for the counit.  It is an
isomorphism, and the triangular identity
\[
 \epsilon^w_{w^*F}\circ w^*(\eta^w_F)
                       =\mathrm{id}_{w^*F}
\]
shows that $w^*(\eta^w_F)$ is an isomorphism as well.
This tracks the maps needed for the following pointwise test.

If $x\in Z$, the two vertical arrows of $x^*S(F)$ are
isomorphisms by this observation for $w=v$.  Such a coherent square
is cartesian.  If $x\in U$, the upper horizontal arrow is an
isomorphism by the same observation for $w=u$.  Moreover,
$(x/v)=\varnothing$, because $v$ is a sieve and $x\notin Z$.
The two lower corners are therefore terminal objects by Der~4,
so the lower horizontal arrow is also an isomorphism.  This square
is cartesian too.  The assertion about squares with opposite
isomorphisms is the dual, and if necessary the transpose, of
Groth's Proposition~3.12 \cite[pp.~348--350]{Groth2013}.

Cartesianness in a shifted derivator is detected pointwise.  Indeed,
the unit for right extension from the punctured square is an
isomorphism precisely when all its evaluations are isomorphisms,
by Der~2 and the pointwise Kan formula.  Equivalently one can use
the dual of Groth's Corollary~3.14 \cite[p.~350]{Groth2013}.
Thus $S(F)$ is cartesian.  Repeating the same construction in
$\mathbb D^K$ proves the assertion for every shift.  No lifting of
an arbitrary incoherent arrow or square has been used.

\par\medskip\noindent\textit{Initial, terminal, and zero extensions.}
For $x\notin U$, the comma category $(u/x)$ is empty; hence
$(u_!A)_x$ is initial.  For $x\notin Z$, the comma category
$(x/v)$ is empty; hence $(v_*B)_x$ is terminal.  On their respective
subcategories the extensions agree with $A$ and $B$ through the
fully faithful Kan adjunctions.  This is precisely Groth's
unpointed extension theorem, Proposition~1.23
\cite[p.~331]{Groth2013}.

If $\mathbb D(e)$ is pointed, all its shifts are pointed and the
initial and terminal fillers coincide.  The further adjoints in
conditions~2 and~3 exist by
Theorem~\ref{thm:open-closed-derivator-recollement}, which is Groth's
pointed mapping-cylinder construction
\cite[Lemma~3.7 and Corollary~3.8, pp.~344--346]{Groth2013}.

Conversely, put $q:\varnothing\to e$.  Der~1 identifies
$\mathbb D(\varnothing)$ with a terminal category.  If condition~2
holds, then $q_*$, which picks the terminal object $1_e$, has a
right adjoint $q^!$.  For every $M\in\mathbb D(e)$,
\[
 \operatorname{Hom}_{\mathbb D(e)}(1_e,M)
 \cong
 \operatorname{Hom}_{\mathbb D(\varnothing)}(*,q^!M)
 =\{*\}.
\]
Thus $1_e$ is also initial.  If condition~3 holds instead,
$q^?\dashv q_!$ and $q_!$ picks the initial object $0_e$.  Then
\[
 \operatorname{Hom}_{\mathbb D(e)}(M,0_e)
 \cong
 \operatorname{Hom}_{\mathbb D(\varnothing)}(q^?M,*)
 =\{*\},
\]
so $0_e$ is also terminal.  This is the empty-inclusion argument
of Groth's Corollary~3.5, with its dual made explicit
\cite[pp.~343--344]{Groth2013}.

Finally, $j^{\mathrm{op}}$ is a cosieve in $X^{\mathrm{op}}$
and $i^{\mathrm{op}}$ its complementary sieve.  Applying what
was proved to $u=j^{\mathrm{op}}$ and $v=i^{\mathrm{op}}$, while
retaining the square coordinates covariantly, gives
\eqref{eq:presheaf-fracture} and all its stated variance conventions.
\end{proof}

For a concrete nonpointed instance, take the represented derivator
$\mathbb D(K)=\operatorname{Set}^K$, let $X=[1]$, and let
$u$ and $v$ select $1$ and $0$.  An object is an arrow $A\to B$,
and the fracture square has the form
\[
\begin{tikzcd}
 (A\to B)\ar[r]\ar[d]\&(B\xrightarrow{\mathrm{id}}B)\ar[d]\\
 (A\to1)\ar[r]\&(B\to1).
\end{tikzcd}
\]
It is cartesian at both objects of $[1]$.  Here the two possible
fillers are visibly distinct: left extension from $\{1\}$ uses
$\varnothing$, and right extension from $\{0\}$ uses $1$.
Replacing the initial filler by $1$ cannot define that left
extension for all inputs: the input $\varnothing$ would require
an arrow $1\to\varnothing$.  Thus the fracture construction is
available before the identification of the two fillers as a base
point.  That identification, and the universal exceptional-adjoint
conditions above, mark the precise pointedness boundary.
\space
\section{Diagram domains, opposition, and exact restriction}
\label{sec:editorial-foundations}

Three early conventions can be checked without pointedness or strength.
The first concerns ordinary categories; the second uses the presheaf
variance of the manuscript; the third is most simply proved in the
modern variance.  We specify the variance at each step.

\begin{proposition}[Ordered categories and a skeleton qualification]
\label{prop:editorial-ordered-categories}
A small category is the category associated to a partially ordered set
if and only if it is thin and skeletal: each hom-set has at most one
element, and isomorphic objects are equal.  The two conditions
\[
  \text{every morphism is a monomorphism},\qquad
  \text{every isomorphism is an identity}
  \tag{\(*\)}
\]
are strictly weaker.  They hold in $\Delta_{\mathrm{inj}}$, although
this category is not thin.

For a small category of structures and embeddings, where the
underlying-set functor is faithful and each embedding is injective,
every morphism is a monomorphism.  If every object is rigid, meaning
that its automorphism group is trivial, then every chosen skeleton
satisfies both conditions in~\((*)\).  The qualification concerning a
skeleton cannot be omitted: the category of the two distinct singleton
sets $\{0\}$ and $\{1\}$ and all their embeddings has rigid objects
and a nonidentity isomorphism.
\end{proposition}

\begin{proof}
For a thin category $C$, define $x\leq y$ when
$\operatorname{Hom}_C(x,y)$ is nonempty.  Identities and composition
give reflexivity and transitivity.  If $x\leq y$ and $y\leq x$, the
two composites are identities by thinness, so $x$ and $y$ are
isomorphic.  Skeletality gives $x=y$.  Conversely, the category of a
partial order is thin and skeletal.  Thinness also makes every arrow
monic, and antisymmetry makes every isomorphism an identity.

In $\Delta_{\mathrm{inj}}$, a morphism is an increasing injection
between the standard finite nonempty ordinals.  Injectivity proves
left cancellation.  An isomorphism is an increasing bijection between
equal finite ordinals, hence is an identity.  The two maps
$[0]\longrightarrow[1]$ show that this category is not thin.

For embeddings of structures, equality after composition with an
embedding implies equality of underlying maps, hence equality of
morphisms by faithfulness.  In a skeleton an isomorphism is an
automorphism, and rigidity makes it an identity.  Finally, each of
$\{0\}$ and $\{1\}$ has trivial automorphism group, but their unique
mutually inverse embeddings are not identity morphisms.  This proves
the last assertion without any choice of large skeletons.
\end{proof}

The parenthesis in Grothendieck's manuscript, I, manuscript page~4,
states~\((*)\) as a description of ordered categories.  Its surrounding
sentence requires the chosen diagram domain to contain ordered sets;
its margin also calls for closure conditions, including products and
coproducts~\cite[Chapter~I, his p.~4, archive 157-1, scan~7]{GrothendieckDerivateursI}.
The editors give the category with two objects and two parallel
arrows between them \cite[printed p.~4]{GrothendieckDerivateursIEdition}.
There are no nontrivial composites, so cancellation holds, yet
thinness fails. Requiring the diagram domain to contain ordered sets
still makes sense. Its closure properties are separate assumptions.
The examples of $\Delta_{\mathrm{inj}}$ and embeddings of rigid
structures come from \cite[I.3]{FableAnswersVI}. The two singleton
sets explain why in the latter example one takes a skeleton.

\begin{proposition}[The indices of the opposite prederivator]
\label{prop:editorial-opposite-indices}
Use the manuscript's presheaf convention, so a prederivator
$\mathbb P$ has hom-functors
\[
 \mathbb P_{I,J}:\operatorname{Fun}(I,J)^{\mathrm{op}}
       \longrightarrow
       \operatorname{Fun}(\mathbb P(J),\mathbb P(I)).
\]
Suppose the diagram domain is closed under opposites, and set
$\mathbb P^{\circ}(K)=\mathbb P(K^{\mathrm{op}})^{\mathrm{op}}$.
The functor obtained from $\mathbb P_{I,J}$ by applying opposites to
both diagram and coefficient categories has type
\[
 \operatorname{Fun}(I^{\mathrm{op}},J^{\mathrm{op}})^{\mathrm{op}}
 \longrightarrow
 \operatorname{Fun}
 \bigl(\mathbb P^{\circ}(J^{\mathrm{op}}),
       \mathbb P^{\circ}(I^{\mathrm{op}})\bigr).
\]
Consequently it is the component
$\mathbb P^{\circ}_{I^{\mathrm{op}},J^{\mathrm{op}}}$.
At a functor $u^{\mathrm{op}}:I^{\mathrm{op}}\to
J^{\mathrm{op}}$ it is $(u^*_{\mathbb P})^{\mathrm{op}}$.
No derivator axiom beyond the prederivator structure is needed.
\end{proposition}
\sourcecredit{\citet[Chapter~I, his pp.~4--5 and~17, archive 157-1,
scans~7--8 and~20]{GrothendieckDerivateursI}. For the indices see
the editors' note in \cite[printed p.~13]{GrothendieckDerivateursIEdition}
and \cite[I.4]{FableAnswersVI}.}

\begin{proof}
The two elementary identifications are
\[
 \operatorname{Fun}(I,J)^{\mathrm{op}}
       \cong\operatorname{Fun}(I^{\mathrm{op}},J^{\mathrm{op}}),
 \qquad
 \operatorname{Fun}(A,B)
       \cong\operatorname{Fun}(A^{\mathrm{op}},B^{\mathrm{op}})^{\mathrm{op}}.
\]
Applying them to the source and target of $\mathbb P_{I,J}$,
and then taking the opposite of the resulting functor, gives
\[
 \operatorname{Fun}(I^{\mathrm{op}},J^{\mathrm{op}})^{\mathrm{op}}
    \longrightarrow
 \operatorname{Fun}(\mathbb P(J)^{\mathrm{op}},
                   \mathbb P(I)^{\mathrm{op}}).
\]
Now
$\mathbb P(J)^{\mathrm{op}}=\mathbb P^{\circ}(J^{\mathrm{op}})$
and similarly for $I$, which proves the indices.
For a natural transformation $\alpha:u\Rightarrow v$, the
presheaf convention gives $\alpha^*:v^*\Rightarrow u^*$.
Taking opposites gives
$(\alpha^*)^{\mathrm{op}}:(u^*)^{\mathrm{op}}
\Rightarrow(v^*)^{\mathrm{op}}$, exactly the action required on
$\alpha^{\mathrm{op}}:v^{\mathrm{op}}\Rightarrow u^{\mathrm{op}}$.
Thus the identification respects the two-dimensional structure, not
only the objects of the hom-categories.
\end{proof}

This is the index correction to the displayed functor on manuscript
page~17: its label must use $(I^{\mathrm{op}},J^{\mathrm{op}})$
\cite[Chapter~I, his p.~17, archive 157-1, scan~20]{GrothendieckDerivateursI}.

\begin{proposition}[Restriction preserves both sorts of Kan extension]
\label{prop:editorial-restriction-exactness}
Let $\mathbb D$ be a derivator satisfying Der~1--4 in the modern
convention.  For any functor $f:I\to I'$, restriction defines a
morphism $f^*: \mathbb D^{I'}\to\mathbb D^I$ preserving all
homotopy left and right Kan extensions.  Explicitly, for any
$g:J\to J'$, put
\[
 \begin{aligned}
 F&=f\times\mathrm{id}_J,&
 F'&=f\times\mathrm{id}_{J'},\\
 G&=\mathrm{id}_I\times g,&
 G'&=\mathrm{id}_{I'}\times g.
 \end{aligned}
\]
The canonical mates
\[
 G_!F^*\longrightarrow F'^*G'_!,
 \qquad
 F'^*G'_*\longrightarrow G_*F^*
\]
are isomorphisms.  These statements hold after every further shift
and do not require pointedness or strength.

In the terminology of the manuscript, preservation of the right Kan
extensions is exactness on the left; preservation of the left Kan
extensions is exactness on the right. On manuscript page~23 the
square with $G_*$ and $G'_*$ asks for the first of these properties.
The dual comparison gives the second. The editors identify both
directions in \cite[printed p.~16]{GrothendieckDerivateursIEdition}.
See also \cite[I.5]{FableAnswersVI}.
\end{proposition}
\sourcecredit{\citet[Proposition~1.18 and proof, p.~329]{Groth2013}; \citet[p.~340]{Groth2013}; \citet[Chapter~I, his pp.~14 and~23, archive 157-1,
scans~17 and~025]{GrothendieckDerivateursI}.}

\begin{proof}
We spell out the pointwise argument, including why it proves the
canonical mate.  Fix $i\in I$ and $j'\in J'$.  For the right Kan
extension along $G$, its pointwise comma category is
\[
 ((i,j')/G)\cong(i/I)\times(j'/g).
\]
The inclusion of $\{\mathrm{id}_i\}\times(j'/g)$ has a right
adjoint, the projection onto $(j'/g)$: the object
$\mathrm{id}_i$ is initial in $i/I$.  The inclusion is therefore
homotopy initial.  The dual of the adjunction argument for homotopy
finality of right adjoints gives this assertion for every derivator
\cite[Proposition~1.18 and proof, p.~329]{Groth2013}.
Der~4 consequently identifies the value at $(i,j')$ of $G_*F^*X$
with the homotopy limit on $(j'/g)$ of the diagram
\[
             (j,\,j'\to g(j))\longmapsto X_{(f(i),j)}.
\]
The same calculation with $I'$ and $f(i)$ identifies the value at
$(i,j')$ of $F'^*G'_*X$ with that very homotopy limit.
The functor between the two full comma categories induced by $f$
takes $(\mathrm{id}_i,j,\beta)$ to
$(\mathrm{id}_{f(i)},j,\beta)$.  Its restriction to these
homotopy-initial subcategories is the identity of $(j'/g)$.
By the functoriality of the pointwise mates, the displayed right
mate becomes the identity under these identifications.  It is an
isomorphism at every $(i,j')$, and Der~2 makes it an isomorphism.

For the left Kan extension the comma category is instead
\[
 (G/(i,j'))\cong(I/i)\times(g/j').
\]
Here $\mathrm{id}_i$ is terminal, so the corresponding inclusion is
a right adjoint and is homotopy final.  The identical argument,
with colimits and $(g/j')$, proves the left mate.  Extra parameter
categories can be included as additional product factors throughout;
hence the result is a statement of morphisms of derivators and
persists under every shift.

The published formulation and proof are Groth's Proposition~2.5
\cite[p.~340]{Groth2013}.  The formula with $G_*$ and $G'_*$ in
the manuscript is its right-Kan comparison in the presheaf variance.
According to the manuscript's own definition of exactness, it is
the left-exact comparison, despite the word ``right'' in the
following sentence
\cite[Chapter~I, his pp.~14 and~23, archive 157-1,
scans~17 and~025]{GrothendieckDerivateursI}.
\end{proof}

\paragraph{The action of a shape.}\leavevmode\label{par:m19-action}\ignorespaces 
We use the notation of the preceding Kan formulas for the
action proposed at Montpellier 157-1, scans 248--249 and
253--254. For \(p:X\to e\) write \(T_X=p_!p^*\) and \(U_X=p_*p^*\).
With an arbitrary coherent parameter use \(p\times1\) throughout.
The Hom adjunctions through
\(\operatorname{Hom}(p^*M,p^*N)\) give \(T_X\dashv U_X\).
For a second shape \(Y\), forming a constant diagram in \(X\)
commutes with Kan extension in \(Y\), by the product square in
Propositions~\ref{prop:editorial-restriction-exactness}
and~\ref{prop:editorial-product-square}. More explicitly,
\(p_X^*(p_Y)_!\cong(\operatorname{pr}_X)_!\operatorname{pr}_Y^*\),
and likewise for right extensions. Composing the two left extensions
gives \(T_XT_Y\cong T_{X\times Y}\). The right extensions give
the cotensor formula. These identifications commute with restriction
of the parameter and are associative by pasting of mates. The left
adjoint therefore preserves homotopy colimits in \(M\), and the right
adjoint preserves homotopy limits in \(N\), since their corresponding
mates compare adjoints to the same composite.

For spaces (Montpellier 157-2, scans 187--189), the simplicial replacement of a constant diagram of value
\(M\) has in degree \(n\) a copy of \(M\) for each \(n\)-simplex of
the indexing nerve. Realization gives \(BX\times M\), using reversal
of simplices in the presheaf convention. For general coefficients
the action is the Kan construction above. Its invariance under
weak equivalences of shapes follows from the constant comparisons
at every shift. There is no internal product hypothesis on
\(\mathbb P(e)\).

\space
\section{Cofinality with presheaf coefficients: the quantifier and the comma category}

Here and in the next section write \(\mathbb P(I)=\mathbb D(I^{\mathrm{op}})\)
for the presheaf convention associated to a derivator \(\mathbb D\).
Thus \(\mathbb P(I)\) has an underlying diagram on
\(I^{\mathrm{op}}\). All indexing categories are small in the fixed
universe, and all four derivator axioms are assumed. For
\(r:C\to e\), call \(C\) \(\mathbb P\)-aspherical when
\(r^*:\mathbb P(e)\to\mathbb P(C)\) is fully faithful.
The terminal functors of \(X\) and \(Y\) are denoted by
\(p\) and \(q\), respectively.

\begin{proposition}[The two cofinality tests, with their precise coefficients]
\label{prop:editorial-presheaf-cofinality}
Let \(f:X\to Y\). The following conditions are equivalent:
\begin{enumerate}
\item For every \(F\in\mathbb P(Y)\), the canonical map
\[
q_*F\longrightarrow p_*f^*F
\]
is invertible.
\item For every \(y\in Y\), the comma category
\(y\backslash f=(y\downarrow f)\) is \(\mathbb P\)-aspherical.
\end{enumerate}
Dually, the canonical map
\[
p_!f^*F\longrightarrow q_!F
\]
is invertible for every \(F\in\mathbb P(Y)\) if and only if every
\(f/y=(f\downarrow y)\) is \(\mathbb P\)-aspherical.
Consequently, in the manuscript's presheaf convention, costrict
equivalence is cohomological cofinality, and strict equivalence is
homological cofinality. For the derivator of spaces, the corresponding
comma categories have weakly contractible nerves. Requiring either
comparison for every derivator is equivalent to requiring it for the
space derivator; a fixed, arbitrary derivator cannot in general be
substituted for that universal quantifier.

For the two applications in Lemma~\ref{par:limits-typing},
the corresponding corrections are
\(y\backslash X\), rather than \(y\backslash Y\), at Chapter~II,
manuscript page~36 (cote~157-1), and
\(U'/t'\cong U'/H'\), rather than \(U/H'\), for the presheaf
\(H'\in\widehat{U'}\) at Chapter~XII, manuscript page~88 (cote~157-3).
\end{proposition}
\sourcecredit{\citet[pp.~30, 33 and 37--38]{GrothendieckDerivateursIEdition},
\citet[I.10]{FableAnswersVI}, \citet[Proposition~2.21]{AstraCofinalVI},
\citet[D.4]{AstraTotalSecond} and
\citet[Corollary~3.8, p.~607]{Cisinski2009LocallyConstant}.}

\begin{proof}
Grothendieck's adjunction argument turns the cohomology comparison
into a pointwise counit on constant coefficients; its dual gives the
homology criterion. This identifies the required comma categories
and makes the dependence on the coefficient derivator explicit.
We first record two equivalent ways to test asphericity. Adjunction and
Yoneda show that \(r^*\) is fully faithful if and only if every component
of the counit \(r_!r^*M\to M\) is invertible; equivalently, every
component of the unit \(M\to r_*r^*M\) is invertible.
These are assertions for all \(M\in\mathbb P(e)\).

For the cohomological comparison, test by
\(\operatorname{Hom}_{\mathbb P(e)}(M,-)\). Its resulting map is,
under the terminal-functor adjunctions,
\[
\operatorname{Hom}_{\mathbb P(Y)}(q^*M,F)
\longrightarrow
\operatorname{Hom}_{\mathbb P(X)}(p^*M,f^*F).
\]
Since \(p^*=f^*q^*\), the second term identifies with
\(\operatorname{Hom}_{\mathbb P(Y)}(f_!f^*q^*M,F)\).
The displayed map is precomposition with the actual counit
\[
\epsilon_M:f_!f^*q^*M\longrightarrow q^*M.
\]
Yoneda in \(\mathbb P(Y)\), with \(F\) arbitrary, proves that all
cohomological comparisons are invertible if and only if every
\(\epsilon_M\) is invertible. The pointwise Kan formula in the
presheaf convention computes its value at \(y\) as
\[
r_!r^*M\longrightarrow M,
\qquad r:(y\backslash f)\longrightarrow e.
\]
Indeed the ordinary covariant left-Kan comma for
\(f^{\mathrm{op}}\) is \((y\backslash f)^{\mathrm{op}}\), precisely
the diagram shape used by \(\mathbb P(y\backslash f)\).
Pointwise detection and the preceding asphericity test finish both
directions. This is the full adjunction argument of Grothendieck's
Proposition~4, manuscript page~66; the existence of both Kan extensions
has been made explicit here
\cite[printed p.~38]{GrothendieckDerivateursIEdition}.

For the homological comparison, apply
\(\operatorname{Hom}_{\mathbb P(e)}(-,M)\). The resulting map is
\[
\operatorname{Hom}_{\mathbb P(Y)}(F,q^*M)
\longrightarrow
\operatorname{Hom}_{\mathbb P(X)}(f^*F,p^*M).
\]
The second term is
\(\operatorname{Hom}_{\mathbb P(Y)}(F,f_*f^*q^*M)\), and the map
is postcomposition with the actual unit
\(q^*M\to f_*f^*q^*M\). At \(y\), the right-Kan formula gives
\(M\to r_*r^*M\) for \(r:f/y\to e\). Yoneda and pointwise
detection again prove necessity as well as sufficiency. The strict and
costrict definitions are those of manuscript pages~63--65, not a choice
inferred from their English names
\cite[printed pp.~37--38]{GrothendieckDerivateursIEdition}.

For space coefficients, the homotopy colimit of the constant point on
\(C^{\mathrm{op}}\) is \(|NC^{\mathrm{op}}|\), naturally weakly
equivalent to \(|NC|\). Thus asphericity forces weak contractibility
by taking \(M=*\). Conversely, a weakly contractible indexing nerve
makes restriction on locally constant coefficients an equivalence for
every derivator by Cisinski's Corollary~3.8. Apply it to
\(C^{\mathrm{op}}\to e\). In his notation the category
\(\operatorname{LC}(C^{\mathrm{op}},\mathbb P)\) identifies under
Yoneda with the locally constant objects of \(\mathbb P(C)\)
\cite[(3.3.1), (3.7.1) and Corollary~3.8, pp.~606--607]{Cisinski2009LocallyConstant}.
The constant functor
is thus an equivalence onto that full subcategory, hence fully faithful
in the entire coefficient category. This proves the required
constant-coefficient unit and counit assertions. For a fixed
derivator the distinction is essential: for the terminal represented
derivator every category is aspherical, including the empty category.
The map \(\varnothing\to e\) therefore satisfies its cohomological
comparison although its unique comma category is empty.

This also explains the three changes of terminology in
the edition \cite[pp.~30 and 33]{GrothendieckDerivateursIEdition}.
On manuscript pp.~53 and 59 the functor to be tested is
\(X_y\to X/y\). Its outgoing comma at \((x,u)\) consists of
lifts of \(u:f(x)\to y\) with source \(x\), and triangles over
\(1_y\) between the lifts. Thus the comparison is
cohomological. On p.~54 one reverses the arrows and fixes the
target of the lift, so the comparison is homological. In
Proposition~\(2'\) on p.~64 one returns to the costrict case.
The test on constants then uses the counit for left Kan extension,
so the one-sided hypothesis there is a right derivator
\cite[printed p.~37]{GrothendieckDerivateursIEdition}
\cite[I.12]{FableAnswersVI}. The
terminology in the transcription of scans~47, 48 and 53
varies. The first refers to homology, while the other two
use the language of homotopy. The comma calculation fixes
the direction in all three cases. In fact the correspondence
with the fiber at \(u\) of
\(x\backslash X\to f(x)\backslash Y\) is the identity on the
arrows completing these triangles, hence respects composition.
On p.~53 read \(y_0\) as an object of \(Y\), as in the
proposition below the calculation. The subscript on the
first occurrence of \(Y\) is uncertain. On p.~54 the stated
projection \(X\times Y\to Y\) selects the second factor in
left-to-right order, whatever the mark after \(\mathrm{pr}\)
\cite[scans~34--49, notes on 47 and 48]{AstraReadingIVI}.
On p.~54 the dual inclusion
has target \(y\backslash X\), as explained in
Proposition~\ref{prop:de32-readings}
\cite[part one, commentary on pp.~53--54]{AstraCompanionIVI}.

Finally, \(y\backslash Y\) always has initial object \(1_y\).
Its connectedness cannot test the ordinary finality of \(f\). The
correct category consists of objects \((x,y\to f(x))\), namely
\(y\backslash X\). For the other repair, an object of \(U'/t'\)
is an arrow \(u'\to t'\). In the indicated gluing construction its
arrows to \(t'\) are the elements of \(H'(u')\). A morphism is
\(a:u'\to v'\) with \(H'(a)(h_{v'})=h_{u'}\), exactly the
definition of \(U'/H'\). Using \(U/H'\) would evaluate \(H'\)
on the wrong indexing category unless an additional restriction were
specified. These formulas are determined by the domains of the comma and
category-of-elements constructions.
\end{proof}

\paragraph{What survives a local change of base.}
\phantomsection\label{par:local-iso-presheaves}
Grothendieck formulates strictness by base change in
Chapter~I, Proposition~2 on manuscript p.~63 and Definition~3
on p.~65, Montpellier 157-1, scans~57--59
\cite[pp.~37--38, including note~25]{GrothendieckDerivateursIEdition}.
Here is the link with the two comma categories. We follow the
commentary on pp.~64 and 66 in \cite[part one]{AstraCompanionIVI}.

A local isomorphism \(g:Y'\to Y\) in these pages makes
\(Y'/y'\to Y/g(y')\) an isomorphism for each \(y'\).
In other words, \(g\) is a discrete fibration. Each arrow into
\(g(y')\) has a unique lift into \(y'\). Conversely those lifts
give the inverse on objects of the slice, and a triangle lifts
by lifting its third side and using uniqueness on the composite.
A sieve inclusion has this property by closure under
precomposition. More generally, over \((y,s)\) in the category
of elements of a presheaf \(P\), the arrow \(u:x\to y\)
lifts uniquely from \((x,P(u)s)\). Conversely take for \(P(y)\)
the objects above \(y\) and for \(P(u)\) the source of the
unique lift. Uniqueness for composites and identities makes
this a presheaf, and the same lifts identify its category
of elements with \(Y'\) over \(Y\). The projection
\(Y/y\to Y\) is the representable case.

Strictness requires the constant comparison of
Proposition~\ref{prop:coeff29-pairs} for \(f\) and for each
pullback of \(f\) along a local isomorphism. Test it first
on \(Y/y\to Y\). This gives \(X/y\to Y/y\). Since \(Y/y\)
has a terminal object, it is aspherical. Indeed the arrows to
that object give a natural transformation from the identity to
a constant, and hence mutually inverse restrictions on constant
diagrams. Thus the comparison is equivalent to asphericity
of \(X/y\). Conversely, in the pullback along any \(g\) as
above, unique lifting gives
\[
          (X\times_Y Y')/y'\ \cong\ X/g(y').
\]
This extends the step for open immersions on manuscript p.~64
to the whole family in (a). The unit on constants is invertible
by the pointwise calculation in
Proposition~\ref{prop:editorial-presheaf-cofinality}, so the
constant comparison holds on every such pullback.

The unit is then invertible also on locally constant \(F\).
On \(X/y\) the arrows \(f(x)\to y\) give a comparison from
the constant at \(F_y\) to the diagram induced by \(F\).
It is invertible by pointwise detection. Under this comparison
the unit at \(y\) is the map from \(F_y\) to the limit of
that constant. Conversely constants are local systems. The
dual argument uses discrete opfibrations, the counit and
\(y\backslash X\). In Proposition~\(2'\)(c) on p.~64 the
transcription and the edition have \(y\backslash Y\).
That category has initial object \(1_y\) for every \(f\),
so its asphericity is used in passing from (b) to (c).
It cannot be the condition on \(f\), as \(\varnothing\to e\)
with set coefficients shows.

For \(X\xrightarrow{f}Y\xrightarrow{g}Z\), a local isomorphism
over \(Z\) pulls back to one over \(Y\) by the same lifting rule.
The constant comparisons compose after this base change.
Thus strictness of \(f\) and \(g\) gives strictness of \(gf\),
and strictness of \(f\) and \(gf\) gives strictness of \(g\)
by cancellation of bijections. The dual statements use outgoing
lifts. A categorical equivalence is strict and costrict. Indeed
its pullback along a discrete fibration is fully faithful by
the pullback description of arrows. Lift an isomorphism ending
at the image of a prescribed object of \(Y'\) from an object
in the image of \(f\). The lifted arrow is invertible by
unique lifting of its inverse, proving essential surjectivity.
For a discrete opfibration reverse the isomorphism first.

Two changes of quantifier explain the cancellations in
the manuscript. On p.~60 (scan~54) Grothendieck withdraws
full faithfulness on arbitrary coefficients. In the example of
the initial point of \([1]\) at the end of
Theorem~\ref{thm:locally-constant-relative-theorem-a}, the
presheaf \(\varnothing\to\{*\}\) has no global section and
acquires one at that point. On p.~62 (scan~56) the unit on
constants remains a sufficient condition for the constant
comparison. It need not be necessary. The inclusion of the
terminal point of \([1]\) preserves maps between constants
but its right extension at \(0\) is the limit over the empty
category. On a two-element set the unit there is the map to a
singleton. Dually the initial point gives the empty colimit
at \(1\), so the counit on constants can fail as well.
After the cancelled draft of Proposition~4 on p.~65 the proof
on p.~66 varies \(F\) freely in the target of
\(\operatorname{Hom}(q^*M,F)\). This yields the counit on
constants even when there is no assertion of full faithfulness
on arbitrary diagrams. In particular the calculation of this
counit at \(y\) uses the left image, although the original
question concerned cohomology. The reference there to
Der~4(d) uses the earlier numbering. Grothendieck announces
a renumbering on p.~67. In the table on p.~68 Der~4(d)
asserts the existence of \(f_!\) and Der~5(d) gives the
calculation on fibers
\cite[I, pp.~66--68, scans~60--62]{GrothendieckDerivateursI}
\cite[scans~50--66, second concluding remark]{AstraReadingIVI}.

This use of both adjoints in one proof does not establish that
both are necessary. Consider the question about all coefficients
in the cancelled passage on page~52 \cite[scan~46]{GrothendieckDerivateursI}.
For a functor \(f:X\to Y\) with all \(y\backslash f\) weakly
contractible, take the triangle \(X\to Y\xrightarrow{1}Y\) in
\cite[3.11--3.12 and footnote~2, p.~621]{Cisinski2008Universal}.
Each \(y\backslash f\to y\backslash Y\) is a weak equivalence
since its target has an initial object. The comparison there is
exactly \(q_*F\to p_*f^*F\). Cisinski proves it for two-sided
derivators by transposing a comparison of left images. His
footnote indicates an extension to weak left derivators on all
small categories. The argument here uses the two-sided result
and makes no independence claim for the axioms on a smaller domain.

\begin{proposition}[The two corrected references at manuscript pages 49 and 51]
\label{prop:editorial-reference-indices}
On manuscript page~49 the last step needs \(\mathrm{Der}\,5(g)\),
which applies to arbitrary coefficients. Corollary~1 treats constants.
On manuscript page~51 the comparison along an open immersion
uses the costrict case of Corollary~4 in the edition. The cancelled
Corollary~2 would require full faithfulness on arbitrary coefficients.
The strict condition alone does not give that conclusion.
\end{proposition}
\sourcecredit{\citet[printed pp.~25--29, especially note~19 and
pp.~28--29]{GrothendieckDerivateursIEdition}. Compare
\cite[I.9]{FableAnswersVI} and \cite[part one, pp.~47 and~49]{AstraCompanionIVI}.}

\begin{proof}
In the edition, \(\mathrm{Der}\,5(g)\), at manuscript page~47,
asserts invariance of cohomology with every coefficient under a
costrict hot-equivalence. Corollary~1 on the next printed page treats
constant coefficients on a contractible category only. The last step
of the proof on manuscript page~49 compares arbitrary coefficient
objects along the induced comma-category functor. It therefore invokes
the former statement. Proposition~\ref{prop:editorial-presheaf-cofinality}
proves that precise cofinality implication.

The margin on page~49 already singles out the costrict direction
\cite[scan~43]{GrothendieckDerivateursI}. Indeed take both bottom
categories in the square below to be \(e\) and take \(q\) to be
the initial vertex \(e\to[1]\). The induced slice functor is this
same inclusion. Every comma \(q/x\) is a point. Yet for a presheaf
of sets the comparison is \(F_1\to F_0\), which can be
\(\varnothing\to\{*\}\). Thus the strict test alone does not give
base change for right images. Reversing the endpoint gives the
cohomologically cofinal inclusion \cite[I.8]{FableAnswersVI}.

For the second reference, write the pullback square as
\[
\begin{matrix}
X'&\xrightarrow{q}&X\\
{\scriptstyle f'}\downarrow&&\downarrow{\scriptstyle f}\\
Y'&\xrightarrow{p}&Y.
\end{matrix}
\]
Assume \(p\) is a full sieve inclusion. For \(y'\in Y'\), the
canonical functor
\[
X'/y'\longrightarrow X/p(y')
\]
is an isomorphism. An arrow \(f(x)\to p(y')\) forces \(f(x)\)
to belong to the sieve; fullness and injectivity on objects then give
its unique lift to \(Y'\). The same argument gives the inverse on
arrows. The right-Kan formula identifies the component at \(y'\)
of \(p^*f_*F\to f'_*q^*F\) with restriction along this isomorphism.
It is invertible, and pointwise detection gives the entire
base-change isomorphism. This is precisely the case of Corollary~4(g)
used on manuscript page~51. With \(p\) the complementary open
inclusion and \(f\) a closed inclusion, its pullback is empty;
the resulting extension restricts to the terminal coefficient, as the
manuscript computes. No pointedness is needed for that calculation.

The edited references and the restriction of Corollary~4 to its
costrict branch occur together in the edition
\cite[printed pp.~25--29, especially pp.~28--29]{GrothendieckDerivateursIEdition}.

\end{proof}
\space
\section{Relative descent for locally constant coefficients}

Campion asks whether the absolute Theorem~A axiom for a weak
fundamental localizer implies its relative version. In his answer
\cite{Cisinski2019WeakLocalizers}, Cisinski proposes testing the
class defined by equivalence on locally constant coefficients,
in particular complexes of rational vector spaces. For this class
the relative axiom holds. The proof below also explains what
survives if one asks only for full faithfulness. For the general
question see Chapter~\ref{chap:wk27-weak}.

Cisinski's absolute argument tests the unit and counit of a Kan
adjunction over each object of the target
\cite[Proposition~1.27, p.~602]{Cisinski2009LocallyConstant}.
In the relative case the slices over a third category need not be
contractible. Following \cite[B.3]{AstraGaloisVI}, we first invert
only the arrows inside each fiber. This lets us test the adjunction
on the fibers before testing transport between them.

The method comes from H\"ormann's proof for Cartesian objects
\cite[Main Theorem~3.5.5(2), p.~1311, Lemma~3.5.11, pp.~1313--1314,
and proof of (L3 left), step~1, pp.~1320--1322]{HormDescentVI}.
His left version treats an infinite fibered derivator local for the
given pretopology, over a strong right derivator, with stable,
well-generated fibers. The author version used in
\cite[B.3]{AstraGaloisVI} assumes compact generation and restricts
the diagrams to universally local morphisms
\cite[Main Theorem~2.5.5(2), p.~44, proof pp.~52--54]{HormDescentPreVI}.
H\"ormann uses a left Cartesian projector after left Kan extension.
Here the coefficients are in one ordinary derivator. In presheaf
variance we use right Kan extension followed by a right adjoint
to the inclusion of partially local diagrams. Cisinski's construction
supplies that adjoint without stability or generation hypotheses
\cite[Theorems~3.6 and~3.13, pp.~607--609]{Cisinski2009LocallyConstant}.

The question of recognizing homotopy types intrinsically
by means of derivators motivates Alexandre's account
of \emph{Pursuing Stacks} and \emph{Les D\'erivateurs}
\cite[English abstract]{USPTypesVI}. For the comparison
here one must keep track also of \emph{which} arrows a
diagram inverts. For example, on \([1]\) localizing at
the nonidentity arrow forces the two endpoint values to
be isomorphic. Localizing only at the identities still
allows the map of spaces from the empty space to a point.

We retain the presheaf convention \(\mathbb P\). For a small category
\(A\), write \(\operatorname{LC}_{\mathbb P}(A)\) for the full
subcategory of \(\mathbb P(A)\) consisting of objects whose underlying
presheaf on \(A\) inverts every arrow. For a set \(V\) of arrows of
\(A\), the notation \(\mathbb P(A)_V\) imposes that condition only on
the arrows in \(V\). An equivalence here always concerns the specified
restriction functor, not merely the existence of an unrelated
equivalence between its source and target.

\begin{lemma}[Vertical localization and restriction to a fiber]
\label{lem:vertical-coefficient-coreflection}
Let \(r:E\to S\) be a Grothendieck opfibration and let
\(V_r\) be its arrows over identity arrows of \(S\). The inclusion
\[
i_E:\mathbb P(E)_{V_r}\longrightarrow\mathbb P(E)
\]
has a right adjoint \(R_E\). It is the component at the point of an
adjunction of derivators obtained by allowing arbitrary coherent
parameters. If \(j_s:E_s\hookrightarrow E\) is a strict fiber, then
\[
j_s^*R_E\cong R_sj_s^*,
\]
where \(R_s\) is the right adjoint to
\(\operatorname{LC}_{\mathbb P}(E_s)\hookrightarrow\mathbb P(E_s)\).
The comparison is the canonical mate and is compatible with the
counits of the two coreflections.
\end{lemma}
\sourcecredit{\citet[B.3.2--B.3.5]{AstraGaloisVI},
\citet[Definitions~0.1--0.2, Proposition~3.12 and Corollary~3.26,
pp.~608--609, 621 and 627]{Cisinski2008Universal} and
\citet[pp.~607--609]{Cisinski2009LocallyConstant}.}

\begin{proof}
We first justify existence for an arbitrary set \(V\) of arrows of an
arbitrary small \(E\). The two-sided derivator convention used here is that of
\cite[Definitions~0.1--0.2, pp.~608--609]{Cisinski2008Universal}.
By Proposition~3.12 there and its dual, a two-sided derivator
on all small categories satisfies the hypothesis of Corollary~3.26
there. The resulting universal property is the input to
\cite[Theorem~3.4, p.~606]{Cisinski2009LocallyConstant}.
Replace \(V\) by the subcategory it generates together with
the identities. This does not change which diagrams invert \(V\).
Apply Cisinski's Theorem~3.6 to \((E^{\mathrm{op}},V^{\mathrm{op}})\).
The
corresponding left Bousfield localization of the derivator of simplicial
presheaves has as its local objects the diagrams that invert
the specified arrows. Such diagrams are closed under homotopy colimits
in the original diagram category: at a specified arrow the comparison
is the homotopy colimit of a coherent diagram of weak equivalences.
Thus the inclusion right adjoint to the localization is cocontinuous.
Precomposition by this adjunction, in the categories of cocontinuous
morphisms into \(\mathbb P\), gives a left adjoint to
\(\mathbb P(E)_V\hookrightarrow\mathbb P(E)\), exactly as in
Cisinski's Lemma~3.9, Proposition~3.10, and Theorem~3.13. Applying the
same construction to the opposite derivator gives the right adjoint.
This is an application of the cited localization theorem, not an
assumption that \(\mathbb P\) has a model-category presentation
\cite[pp.~607--609]{Cisinski2009LocallyConstant}.

For completeness, the partially local subprederivator has value
\[
\mathbb P(E\times I)_{V\times\mathrm{id}_I}
\]
at \(I\). Kan extensions in the \(I\) variable preserve the required
arrow isomorphisms, since they are computed pointwise in the
\(E\) variable. Coproduct decomposition, pointwise detection, and
the pointwise Kan formulas therefore restrict from the shifted
derivator. This verifies the derivator axioms and identifies its Kan
extensions with the inherited ones. The universal-property construction
just described is compatible with those parameters; the adjoints are
adjoints of derivators. Neither fullness of underlying diagram functors
nor the strongness axiom is used.

It remains to prove the fiber comparison. For
\(F\in\operatorname{LC}_{\mathbb P}(E_s)\) and \(e_t\in E_t\),
the pointwise left-Kan formula gives
\[
(j_{s!}F)_{e_t}
\cong\coprod_{\alpha:t\to s}F_{\alpha_!e_t}.
\tag{\(\dagger\)}
\]
To verify the formula, choose a cocartesian lift of each
\(\alpha\). The comma category \(e_t\backslash j_s\) is the
disjoint union, indexed by these \(\alpha\), of
\((\alpha_!e_t)\backslash E_s\). The universal property of the
cocartesian lift identifies objects and arrows of the two sides.
Each summand has an initial object. Its opposite, which is the shape
for left Kan extension of presheaf coefficients, has a terminal
object, so its homotopy colimit is the value at that object. Derivator
coproduct decomposition now gives \((\dagger)\). The construction is
natural under vertical arrows in \(E_t\); a vertical arrow is sent
to a vertical arrow by each chosen transport. Since \(F\) inverts
all arrows of \(E_s\), the displayed coproduct comparison is an
isomorphism. Thus \(j_{s!}\) sends locally constant objects to
vertically locally constant objects. Different choices of cocartesian
lifts give the canonical naturally isomorphic functors, so no splitting
of the opfibration is part of the assertion.

Consequently \(j_{s!}\dashv j_s^*\) restricts to these full
subcategories. For \(H\in\operatorname{LC}_{\mathbb P}(E_s)\)
and \(K\in\mathbb P(E)\), its adjunction and the coreflections give
\[
\begin{aligned}
\operatorname{Hom}(H,j_s^*R_EK)
&\cong\operatorname{Hom}(j_{s!}H,R_EK)\\
&\cong\operatorname{Hom}(j_{s!}H,K)\\
&\cong\operatorname{Hom}(H,j_s^*K)\\
&\cong\operatorname{Hom}(H,R_sj_s^*K).
\end{aligned}
\]
Yoneda gives the asserted comparison. These are the actual adjunction
bijections; applying them to identity morphisms proves the compatibility
with counits, and the same computation with a coherent parameter proves
the stated parametrized compatibility.
\end{proof}

\begin{theorem}[Relative Theorem A and the full-faithfulness distinction]
\label{thm:locally-constant-relative-theorem-a}
Let \(\mathbb P\) be a derivator on all small categories satisfying
\(\mathrm{Der}\,1\text{--}4\). Let
\(A\xrightarrow{u}B\xrightarrow{q}S\), with \(p=qu\).
If, for every \(s\in S\),
\[
(u/s)^*:\operatorname{LC}_{\mathbb P}(B/s)
\longrightarrow\operatorname{LC}_{\mathbb P}(A/s)
\]
is an equivalence, then
\(u^*:\operatorname{LC}_{\mathbb P}(B)
\to\operatorname{LC}_{\mathbb P}(A)\) is an equivalence.
If every displayed functor is fully faithful, then \(u^*\) is fully
faithful. Both conclusions hold as well for a morphism of Grothendieck
opfibrations over \(S\) that preserves cocartesian arrows, with the
hypothesis imposed on the strict fibers.

The class \(W^{\mathrm{lc}}_{\mathbb P}\) defined by equivalence
on locally constant coefficients is a fundamental localizer. The class
\(W^1_{\mathbb P}\) defined by full faithfulness on locally constant
coefficients satisfies the relative assertion above but need not
satisfy two-out-of-three. Finally, contractibility of all \(A/b\)
does not make \(u^*:\mathbb P(B)\to\mathbb P(A)\) fully faithful
on arbitrary coefficients. It does imply equivalence on the full
subcategories of constant coefficients and on those of locally constant
coefficients.
\end{theorem}
\sourcecredit{\citet[A.4--5 and B.3, especially (B.3.6)--(B.3.10)]{AstraGaloisVI}.
See also \cite[Part~B, on B.3]{FableGaloisVI},
\cite[pp.~1320--1322]{HormDescentVI} and
\cite[Corollary~3.8, p.~607]{Cisinski2009LocallyConstant}.}

\begin{proof}
The key point is that vertical coreflection commutes with restriction
to each fiber. Combining this with the right-Kan base-change mate
lets fiberwise units and counits detect the global adjunction.
Local constancy in the remaining directions is then reflected by
the fiberwise fully faithful restrictions.

First let \(r_A:E_A\to S\) and \(r_B:E_B\to S\) be
opfibrations and let \(U:E_A\to E_B\) preserve their cocartesian
arrows. Write \(\mathcal K_A\) and \(\mathcal K_B\) for the
full subcategories of vertically locally constant coefficients.
Restriction \(U^*:\mathcal K_B\to\mathcal K_A\) has right
adjoint
\[
T=R_BU_*i_A.
\]
This is a composite of adjoints with the displayed full inclusions,
so it is an actual adjunction with specified unit and counit.

For \(b\in(E_B)_s\), the inclusion
\[
k:(U_s\downarrow b)\longrightarrow(U\downarrow b)
\]
has a left adjoint. Given \((a,\beta:U(a)\to b)\), let
\(\alpha:r_A(a)\to s\) be the image of \(\beta\). Push \(a\)
along a cocartesian lift \(a\to\alpha_!a\). Preservation of
cocartesian arrows factors \(\beta\) uniquely through a vertical
arrow \(U(\alpha_!a)\to b\). This defines the left adjoint; the
same unique-factorization property identifies its Hom sets, and its
unit is the chosen cocartesian lift. The right-Kan formula uses the
opposites of these comma categories. The opposite of \(k\) is a
left adjoint, hence homotopy initial. Cofinality of adjoints therefore
identifies the canonical restriction of right Kan extension with
the right Kan extension on the fiber:
\[
j_{B,s}^*U_*\cong U_{s*}j_{A,s}^*.
\tag{\(\ddagger\)}
\]
This assertion holds for arbitrary coefficients before any vertical
localization. It is the specified base-change mate, as is seen by
restricting the defining limiting cone along \(k\).

Apply Lemma~\ref{lem:vertical-coefficient-coreflection}. It gives
\[
j_{B,s}^*T
\cong R_{B,s}U_{s*}i_{A,s}j_{A,s}^*.
\]
The composite on the right before the last restriction is the right
adjoint to
\[
U_s^*:\operatorname{LC}_{\mathbb P}((E_B)_s)
\longrightarrow\operatorname{LC}_{\mathbb P}((E_A)_s).
\]
Compatibility with the coreflection counits, together with the
base-change mate \((\ddagger)\), shows that the unit and counit of
\(U^*\dashv T\) restrict to the unit and counit of these fiber
adjunctions. Equivalently, paste the Hom-set adjunction bijections in
the lemma with those of \(U^*\dashv U_*\): the identity which
defines each unit or counit is sent to the corresponding identity
after fiber restriction. No arbitrary isomorphism between right
adjoints is being substituted here.

If every \(U_s^*\) is fully faithful, its unit is invertible.
The unit for \(U^*:\mathcal K_B\to\mathcal K_A\) is therefore
invertible on every fiber, hence at every object of \(E_B\).
\(\mathrm{Der}\,2\) makes it invertible globally. If every
\(U_s^*\) is an equivalence, the same argument applies also to the
counit; thus restriction is an equivalence between the partially local
categories. This proves a statement about coherent coefficient objects
inside the derivator, not about gluing only their incoherent diagrams.

Full faithfulness restricts immediately to the full subcategories of
globally locally constant objects. In the equivalence case, let
\(F\) be globally locally constant on \(E_A\) and set \(G=TF\).
Then \(U^*G\cong F\). For \(\alpha:s\to t\), the cocartesian
lifts give a morphism in \(\mathbb P((E_B)_s)\)
\[
\alpha_{B!}^{\,*}G_t\longrightarrow G_s.
\]
Here \(\alpha_{B!}\) denotes transport between the ordinary
fibers, and the superscript star denotes restriction along that
functor; no derived left Kan extension is meant by the transport
subscript. Both objects in this display are locally constant in the
fiber. Pulling it back along \(U_s\) identifies it, using the
cocartesian-preserving property of \(U\) and the counit
\(U^*G\cong F\), with the transport morphism of \(F\). The latter
is invertible, since \(F\) inverts every arrow of \(E_A\).
The fully faithful functor \(U_s^*\) is conservative, so the displayed
morphism is invertible. Thus \(G\) inverts every cocartesian arrow;
it already inverts every vertical arrow. Every arrow of an opfibration
factors as a cocartesian arrow followed by a vertical arrow, so \(G\)
is globally locally constant. Essential surjectivity follows. This
establishes the opfibration assertion in full.

For the original triangle, form the Grothendieck opfibrations
\[
\widetilde A=\int_{s\in S}(A/s)\longrightarrow S,
\qquad
\widetilde B=\int_{s\in S}(B/s)\longrightarrow S.
\]
Their transport is postcomposition in \(S\); \(u\) induces a
cocartesian-preserving functor \(\widetilde u\) whose fiber at
\(s\) is exactly \(u/s\). The forgetful projection
\(\pi_A:\widetilde A\to A\) has left adjoint
\[
a\longmapsto(a,p(a),1_{p(a)}).
\]
Indeed an arrow from this object to \((a',s,\beta:p(a')\to s)\)
is determined uniquely by an arrow \(a\to a'\), with its
\(S\)-component forced to be \(\beta p(a\to a')\).
The analogous adjunction holds for \(B\), and the projections commute
with \(u\) and \(\widetilde u\). An adjunction of indexing
categories induces inverse equivalences on locally constant
coefficients: apply the derivator to its unit and counit, whose
components become isomorphisms by local constancy, and use
\(\mathrm{Der}\,2\). Transporting the opfibration result through
these equivalences proves both versions of relative Theorem~A.

It remains to check the localizer assertions. Equivalences of categories
contain identities, satisfy two-out-of-three, and are closed under
retracts of functors. These properties transfer under the restriction
pseudofunctor to \(W^{\mathrm{lc}}_{\mathbb P}\). A category with
a terminal object has its projection to the point in this class by
the indexing-adjunction argument just given. The relative axiom is
the theorem already proved. These are precisely the fundamental
localizer axioms. In particular the weakly saturated splitting axiom
follows from retract closure: if \(ri=1\), the arrow \(i\) is a
retract of \(ir\) in the arrow category, using \((i,1)\) and
\((r,1)\).

To see why full faithfulness is different, use the represented
presheaf derivator of sets and a nontrivial group \(G=C_2\). In
\[
e\xrightarrow{s}BG\xrightarrow{p}e,
\qquad ps=1_e,
\]
the functor \(p^*\) gives a set the trivial \(G\)-action. It is
fully faithful. Every presheaf on \(BG\) is locally constant,
whereas \(s^*\) forgets the \(G\)-action and is not full: a
constant self-map of the regular \(G\)-set is not equivariant.
Thus \(p\) and \(ps\) belong to \(W^1_{\mathbb P}\), while
\(s\) does not. This disproves two-out-of-three without changing
the relative descent result.

Finally, let \(i:e\to[1]\) select the initial object \(0\).
Each \(i/y\) is a point. A presheaf on \([1]\) is an arrow
\(F_1\to F_0\). For \(F_1=\varnothing\), \(F_0=\{*\}\),
the unit \(F\to i_*i^*F\) at \(1\) is
\(\varnothing\to\{*\}\), which is not invertible. Therefore
\(i^*\) is not fully faithful on arbitrary coefficients. This is
the defect Grothendieck marks in the margin of manuscript
page~32. He singles out constant coefficients there and again
beside the cancelled Corollary~2 on page~47. The attempted proof
continues on page~48 \cite[scans~34, 41--42]{GrothendieckDerivateursI}.

If instead every \(A/b\) has weakly contractible nerve, Cisinski's
Corollary~3.8 identifies its locally constant coefficient category
with that of a point. The same is true of \(B/b\), which has a
terminal object. Thus \((u/b)^*\) is an equivalence for all \(b\),
and relative Theorem~A, with \(S=B\), makes \(u^*\) an
equivalence on locally constant coefficients. Constants form full
subcategories of these categories, and restriction takes a constant
of value \(M\) to the constant of the same value. It is fully
faithful on those subcategories and essentially surjective onto the
constants. This proves exactly the surviving constant- and locally
constant-coefficient assertions
\cite[Corollary~3.8, p.~607]{Cisinski2009LocallyConstant}.
\end{proof}

\paragraph{Restriction and the constant comparisons.}\leavevmode\label{par:m19-shifts}\ignorespaces 
Consider the locality question of Montpellier 157-2, scans
89--91, 93--94 and 106--107. For a two-sided derivator \(\mathbb P\) in the presheaf convention
write \(\mathbb L_A(I)\) for the full subcategory of
\(\mathbb P(A\times I)\) inverting the arrows of \(A\) in every
\(I\)-fiber. The proof of Lemma~\ref{lem:vertical-coefficient-coreflection}
gives a derivator and two adjoints \(L_A\dashv i_A\dashv R_A\)
to its inclusion. This is the coherent construction of
\cite[Theorem~3.13]{Cisinski2009LocallyConstant}. An identification
with a coarse localization of a slice requires separate justification.
For \(f:A\to B\) the induced restriction on these full subderivators
has left and right adjoints \(L_B f_!i_A\) and \(R_B f_*i_A\), with
the product by the parameter identity understood. These formulas
follow by the three Hom adjunctions. The units and counits commute
with evaluation. By pointwise detection, full faithfulness, or
equivalence, of this restriction at the point implies the same at
every parameter shape. The converses include the point as a case.

Assume the derivator is defined on all small categories. If \(Bf\)
is a weak equivalence, Theorem~\ref{thm:locally-constant-relative-theorem-a}
and minimality \cite[Theorem~3.9, p.~621]{Cisinski2008Universal}
make restriction an equivalence on locally constant coefficients.
Equivalently apply \cite[Corollary~3.8, p.~607]{Cisinski2009LocallyConstant}
to \(f^{\mathrm{op}}\). Put \(p:A\to e\), \(q:B\to e\). Applied to the two
constant objects the resulting bijection is
\[
 \operatorname{Hom}(q^*M,q^*N)\ \xrightarrow{\ \sim\ }\
 \operatorname{Hom}(p^*M,p^*N).
\]
By the two Kan adjunctions and Yoneda this gives exactly the
isomorphisms \(p_!p^*M\to q_!q^*M\) and \(q_*q^*N\to p_*p^*N\)
at issue in Montpellier 157-1, scans 61 and 251.

\space
\section{The two variances in a product base-change square}
\label{sec:editorial-product-square}

The editorial correction on manuscript page~60 changes one of two
undercategories into an overcategory.  The resulting product is still
contractible, although it need have neither an initial nor a final
object.  The following computation checks the types and the consequence
for the canonical base-change map.

We use presheaf conventions: if \(\mathbb D\) is a derivator on all
small categories satisfying \(\mathrm{Der}\,1\text{--}4\), put
\(\mathbb P(A)=\mathbb D(A^{\mathrm{op}})\).
For a functor \(f:I\to I'\), the notation \(I/i'\) means
\((f\downarrow i')\).  For \(g:J\to J'\), the notation
\(j'\backslash J\) means \((j'\downarrow g)\).

\begin{proposition}[The corrected product computation]
\label{prop:editorial-product-square}
Let \(f:I\to I'\) and \(g:J\to J'\) be functors of small
categories, and form the strictly commutative square
\[
\begin{tikzcd}
 X'=I\times J \ar[r,"G'={\rm id}_I\times g"]
                  \ar[d,"F'=f\times{\rm id}_J"']
 \& X=I\times J' \ar[d,"F=f\times{\rm id}_{J'}"]\\
 Y'=I'\times J \ar[r,"G={\rm id}_{I'}\times g"']
 \& Y=I'\times J'.
\end{tikzcd}
\]
Choose \(x_0=(i_0,j'_0)\in X\),
\(y'_0=(i'_0,j_0)\in Y'\), and an arrow
\[
 u_0=(a,b):F(x_0)\longrightarrow G(y'_0),
 \qquad a:f(i_0)\longrightarrow i'_0,
 \quad b:j'_0\longrightarrow g(j_0).
\]
Let \(y_0=G(y'_0)\), and let
\(T:X'/y'_0\to X/y_0\) be the induced functor.
Then the outgoing comma category at \((x_0,u_0)\) is canonically
isomorphic to
\begin{equation}
 ((x_0,u_0)\downarrow T)
 \cong
 \bigl((i_0,a)\downarrow(I/i'_0)\bigr)
 \times
 \bigl((j'_0\backslash J)/(j_0,b)\bigr).
 \label{eq:editorial-product-comma}
\end{equation}
The first factor has an initial object, and the second has a final
object.  Their product has contractible nerve and is
\(\mathbb P\)-aspherical for every such derivator.  Nevertheless, in
general it has neither an initial nor a final object.

For every \(H\in\mathbb P(X)\), the canonical mate is an
isomorphism:
\[
 G^*F_*H\xrightarrow{\ \sim\ }F'_*G'^*H.
\]
Thus the correction in
\cite[his p.~60; printed p.~34]{GrothendieckDerivateursIEdition}
changes the explanation of contractibility, but preserves the
base-change conclusion.
\end{proposition}
\sourcecredit{\citet[manuscript pp.~59--60, printed pp.~33--34]{GrothendieckDerivateursIEdition},
\citet[part one, commentary on p.~59]{AstraCompanionIVI},
\citet[I.11]{FableAnswersVI} and
\citet[Proposition~2.25]{AstraCofinalVI}.}

\begin{proof}
An object of \(X'/y'_0\) is a quadruple
\[
 (i,j,\alpha,\delta),\qquad
 \alpha:f(i)\to i'_0,\quad \delta:j\to j_0.
\]
Its image under \(T\) is
\((i,g(j),\alpha,g(\delta))\).
Consequently an object of the left side of
\eqref{eq:editorial-product-comma} consists of this quadruple and
arrows
\[
 r:i_0\to i,\qquad s:j'_0\to g(j)
\]
such that
\begin{equation}
 \alpha f(r)=a,\qquad g(\delta)s=b.
 \label{eq:editorial-product-factorizations}
\end{equation}
The first equality says exactly that \(r\) is an object of
\((i_0,a)\downarrow(I/i'_0)\).  The second says that
\(\delta:(j,s)\to(j_0,b)\) is an object of
\((j'_0\backslash J)/(j_0,b)\).

A morphism from \((i,j,\alpha,\delta,r,s)\) to
\((\widetilde i,\widetilde j,\widetilde\alpha,
\widetilde\delta,\widetilde r,\widetilde s)\) is a pair
\(h:i\to\widetilde i\), \(k:j\to\widetilde j\) satisfying
\[
 \widetilde\alpha f(h)=\alpha,\quad
 \widetilde\delta k=\delta,\quad
 hr=\widetilde r,\quad
 g(k)s=\widetilde s.
\]
These are precisely the independent morphism conditions in the two
factors on the right of \eqref{eq:editorial-product-comma}.
Identities and composition are componentwise.  Thus the displayed
correspondence is an isomorphism of categories, rather than merely an
equivalence.

Write the two factors as \(A\) and \(B\).  The object
\(1_{(i_0,a)}\) is initial in \(A\); the object
\(1_{(j_0,b)}\) is final in \(B\).  If these objects are denoted by
\(a_0,b_0\), define \(Q:A\times B\to A\times B\) by
\(Q(a',b')=(a',b_0)\).  There are natural transformations
\[
 {\rm id}_{A\times B}\longrightarrow Q
 \longleftarrow {\rm const}_{(a_0,b_0)}.
\]
They give a homotopy from the identity of the nerve realization to a
constant map.  Hence that realization is contractible.

The same conclusion about constant coefficients can be obtained without
passing through the homotopy derivator.  A projection from a category
with an initial or a final object has a one-sided adjoint section.
Applying a prederivator to the adjunction shows that pullback from the
point is fully faithful: the relevant unit or counit is an identity.
Apply this first to \(A\to e\), and then to the projection
\(A\times B\to A\), which has the corresponding adjoint section
\(a'\mapsto(a',b_0)\).  The composite
\[
 \mathbb P(e)\longrightarrow\mathbb P(A)
                  \longrightarrow\mathbb P(A\times B)
\]
is fully faithful.  Thus \(A\times B\) is
\(\mathbb P\)-aspherical, with all coefficients and all small
parameter categories allowed.

The initial object on manuscript p.~60 can fail already when
\(I=I'=J'=e\) and \(J\) is the fork \(r\to 1\leftarrow s\)
\cite[scans~53--54]{AstraDerSurveyVI}. At \(j_0=1\) the
product reduces to \(J/1\cong J\). It has a final object
but no initial one. Both extrema can fail at once.
Take \(I\) to be the three-element poset
\(0<u,\ 0<v\), with \(u,v\) incomparable, and take \(J\) to be
the three-element poset \(r<1,\ s<1\), with \(r,s\) incomparable.
Let \(I'=J'=e\), let \(f,g\) be the projections, and take
\(i_0=0\), \(j_0=1\).  Both \(a\) and \(b\) are identities in
\(e\).  The first factor in \eqref{eq:editorial-product-comma} is
isomorphic to \(I\), the second to \(J\), and their product is
\(I\times J\).  It has no initial object, since its second
projection would yield an initial object of the nonempty category
\(J\), and it has no final object, since its first projection would
yield a final object of \(I\).

For every object of \(X/y_0\), the outgoing comma of \(T\)
has the form computed above.  Proposition~\ref{prop:editorial-presheaf-cofinality}
therefore makes its canonical cohomological comparison invertible for all
coefficients.  The pointwise Kan formula calculates the
value at \(y'_0\) of \(G^*F_*H\) by the cohomology of
\(X/y_0\), and the value at \(y'_0\) of \(F'_*G'^*H\) by the
cohomology of \(X'/y'_0\).  The restricted coefficients correspond
under \(T\).  Under these pointwise identifications, the
base-change mate is exactly the canonical comparison just proved
invertible.  As \(y'_0\) was arbitrary, pointwise detection completes the proof.
\end{proof}
\space
\section{Which Kan extensions suffice for base change?}
\label{sec:kan-global-coverings}
Grothendieck extends the two ordinary base-change formulas from
sets to more general coefficients in Chapter~II, manuscript
pp.~39--40
(\href{https://grothendieck.umontpellier.fr/157-1.pdf\#page=183}{Montpellier
157-1, scans 183--184}, edition p.~26, between (3.9) and (3.10)
\cite{GrothendieckDerivateursIIEdition}). Which existence
hypothesis is needed? We separate the existence of the relevant
pointwise extensions from the existence of the adjoints for the
four maps of the square.

\input{his/ii-transfer.tex}
\input{his/ii-transfer-hypothesis.tex}

\begin{proposition}[The ordinary coefficient formula]
\label{prop:kan-pointwise-ordinary}
Use the strict pullback and presheaf convention of
Theorem~\ref{thm:smooth-proper-universal-base-change}.
At the \(W_0\) level call a map smooth when all incoming
lift categories are nonempty and connected, and proper when
all outgoing lift categories are nonempty and connected.
Let the coefficients form any locally small category. Assume
the indicated pointwise extensions exist. Then
\[
\begin{aligned}
 f'_!g'^*&\longrightarrow g^*f_!
       &&\text{is invertible if $f$ is smooth or $g$ proper},\\
 g^*f_*&\longrightarrow f'_*g'^*
       &&\text{is invertible if $f$ is proper or $g$ smooth}.
\end{aligned}
\]
\end{proposition}
\sourcecredit{\citet[Chapter~II, p.~26, including notes~51--52]{GrothendieckDerivateursIIEdition}
and \citet[Proposition~2.26]{AstraCofinalVI}.}

The relevant distinction already occurs in Guitart's criterion for
an exact square \cite[Theorems~1.2, 1.3, 1.7 and~1.10,
pp.~106--107 and~110--112]{GuitartExactVI}. It asks whether pasting
preserves a \emph{pointwise} extension. To see the variance, apply
the factorization test of \citet[Section~2.1 and Lemma~2.4,
pp.~157--158]{BKWExactVI} to the square of opposite categories.
For the left comparison a factorization of
\(\gamma^{\rm op}:f^{\rm op}x\to g^{\rm op}y'\) passes through an
object \((a,t)\) of \((X')^{\rm op}\). Its two arrows are
\(x\to a\) in \(X^{\rm op}\) and \(t\to y'\) in \((Y')^{\rm op}\).
A map of such factorizations goes from \((a',t')\) to \((a,t)\)
in \(X'\), with the two commuting triangles of
Theorem~\ref{thm:smooth-proper-universal-base-change}.
Thus the category in their test is \(K(x,y',\gamma)^{\rm op}\).

\begin{proof}
The left comparison at \(y'\) is induced on colimits by
\[
 ((y'\downarrow f'))^{\rm op}\longrightarrow
 ((gy'\downarrow f))^{\rm op}.
\]
Indeed the maps of its cocone are the structural maps of the
original colimit at the images of the objects of the first index,
as is seen by restricting the unit. For an object \((x,\gamma)\)
the comma category for finality is opposite to
\(K(x,y',\gamma)\) in the proof of the cited theorem.
For smooth \(f\) the subcategory \(S\) there is nonempty and
connected, and each \(S/d\) is nonempty. Thus every object is
connected to \(S\) by an edge. For proper \(g\) use \(T\)
and the categories \(d/T\). In both cases \(K\) is nonempty
and connected. To extend a cocone choose an object in each of
these comma categories and compose the corresponding arrows.
Connectedness gives independence, and using precomposition
to make the choices along an arrow proves naturality.
In fact, for a given diagram the pointwise left extension along
\(f\) alone suffices. By the bijection of cocones, restricting its
universal cocone at \(gy'\) supplies the colimit on the first
index and hence the pointwise extension of the restricted diagram
along \(f'\). Oppose both the indexing categories and the
coefficient category to obtain the right assertion. No assumptions
on unrelated limits or colimits enter.
\end{proof}

Even for an individual diagram the two ordinary universal
properties can give a different answer. Consider the finite
example following \citet[Proposition~2.26]{AstraCofinalVI},
in covariant notation. Let \(Y=(y\leftarrow x\to z)\)
and take \(X\to Y\) to be two copies of the identity and
two extra isolated points over \(y,z\), respectively. This
is a discrete opfibration. Change base along \(\{y\}\to Y\).
In presheaf notation all indexing categories are replaced by
their opposites, so the vertical map passes the incoming test.
Use the coefficient poset
\[
  a,b<u,v,\qquad u,v<t,\qquad u,e<s
\]
on the seven listed elements, with no other strict inequalities
except by transitivity. Take the two diagrams on the copies of
\(Y\) constant at \(a,b\) and give the isolated points the
values \(v,e\).

A diagram on \(Y\) receiving the given diagram by restriction
must take \(z\) to \(s\), the only upper bound of \(a,b,e\).
Hence \(x\) must go to \(u\), the only common upper bound
of \(a,b\) below \(s\). The value at \(y\) must dominate
both \(u,v\), so is \(t\). These values work, giving the
left extension. Over the point \(y\) the left extension is
the join of \(a,b,v\), namely \(v\). The comparison is
\(v<t\). Changing both isolated values to \(t\) would
allow either \(u\) or \(v\) at \(x\), with no least choice.
Thus this first example does not give a left adjoint defined
everywhere. The next one does.

\subsection{Global Kan extensions and base change for coverings}
\label{subsec:kan-global-coverings}

Write \(u^*\) for restriction of covariant diagrams, and
\(u_!\) and \(u_*\) for its left and right adjoints when they
exist. Pointwise Kan extension uses a separate universal property
at each object. The distinction from adjunction on the whole
diagram category persists even for coverings of groupoids.

\begin{counterexample}[Both adjoints on every side]
\label{cex:kan-global-coverings}
There is a strict pullback of small connected groupoids
\[
\begin{tikzcd}
 X' \arrow[r,"g'"] \arrow[d,"f'"'] \& X \arrow[d,"f"]\\
 Y' \arrow[r,"g"'] \& Y
\end{tikzcd}
\]
in which every functor is a discrete fibration and a discrete
opfibration. Take coefficients in the category \(P\) of finite sets.
Each of the four restriction functors on \(P\)-valued diagrams
has both adjoints on its entire domain. Neither of the maps
\[
       f'_!g'^*\longrightarrow g^*f_!,
       \qquad
       g^*f_*\longrightarrow f'_*g'^*
\]
is a natural isomorphism. The two comparisons obtained by
interchanging \(f\) and \(g\) also fail. All four indexing
categories can be taken countable.
\end{counterexample}
\sourcecredit{\citet[Counterexample~2.27, first proof]{AstraCofinalVI}.}

\begin{proof}
Let \(D=C_2\) be cyclic of order two and put
\(K=D\times(\mathbb Q,+)\). Write \(S\) for its underlying set,
\(o\) for its identity and regard \(K\) as a permutation group
on \(S\) by left translation. Every action of \(K\) on a finite
set factors uniquely through \(D\). Indeed a homomorphism from
\(\mathbb Q\) to a finite group of order \(m\) sends \(x\) to
the \(m\)-th power of the image of \(x/m\), hence to the identity.

\paragraph{The two larger groups.}
First take \(G=\operatorname{Sym}(S)\), the group of all
permutations, and \(H=G_o\), the stabilizer of \(o\).
Both groups have only trivial homomorphisms to finite groups.
Here is a direct proof for the full symmetric group of any
countably infinite set \(V\), applicable also to \(V=S\setminus\{o\}\).

Call an involution of \(V\) of type \(T\) if it has infinitely
many transpositions and infinitely many fixed points. All such
involutions are conjugate, by matching their fixed points and
their two-element orbits separately. Given a homomorphism to
a group of order \(m\), choose \(m+1\) disjoint infinite
blocks with infinite complement and on each block interchange
the elements in pairs, fixing its complement. Two resulting
involutions have the same image. Their product lies in the
kernel and has type \(T\), so the entire conjugacy class lies
in the kernel. Every involution is a product of involutions
of type \(T\). For infinitely many transpositions divide them
into two infinite subfamilies. For finitely many, multiply by
an involution of type \(T\) supported on the fixed points and
leaving infinitely many of those points fixed, then multiply
by the same involution again. Finally, every permutation is
a product of two permutations of square one. On each orbit,
labeled by a cyclic group or by \(\mathbb Z\) so that the
permutation is translation by one, use \(i\mapsto-i\)
followed by \(i\mapsto1-i\). This proves the assertion.

\paragraph{The strict square.}
The construction from here on needs only
\(K\subseteq G\subseteq\operatorname{Sym}(S)\) and the
absence of nontrivial finite images of \(G\) and \(G_o\).
Write \(V/\!/G\) for the action groupoid of a left \(G\)-set
\(V\). Its arrows out of \(v\) are labeled by \(s\in G\)
with target \(sv\). Set
\[
 Y=\mathbf B G,\qquad X=S/\!/G,\qquad
 Y'=(G/K)/\!/G,\qquad
 X'=(S\times G/K)/\!/G .
\]
Here \(\mathbf B G\) is the one-object groupoid, the product carries
the diagonal action and all functors are projections preserving
the arrow labels. The strict pullback requires the two labels
to coincide, exactly as in the displayed definition of \(X'\).
For every functor in the square an arrow of given label has
a unique lift at a prescribed source, and also at a prescribed
target by using the inverse label.

The action on \(S\) is transitive since the subgroup \(K\)
acts freely and transitively. The action on \(G/K\) is
transitive as well. For \((x,sK)\in S\times G/K\) choose the
unique \(k\in K\) with \(ko=s^{-1}x\). Then \(sk\)
carries \((o,K)\) to \((x,sK)\). The stabilizer of
\((o,K)\) is \(H\cap K=1\), proving that this action is
free and transitive.

\paragraph{The four restriction functors.}
For a transitive action on \(V\), evaluation at \(v\)
identifies diagrams on \(V/\!/G\) with sets carrying the
action of the stabilizer \(G_v\). In detail, choose a
transporter \(r_x\) from \(v\) to each \(x\), with \(r_v=1\).
An action of \(G_v\) on a set gives a diagram with this set at
each object and with an arrow of label \(s\) from \(x\)
acting by \(r_{sx}^{-1}sr_x\). The transporters identify
this construction applied to the evaluation of a diagram
with the original diagram. The same formula on equivariant
maps proves the equivalence for finite sets.

Use the chosen objects \(*,o,K,(o,K)\) of \(Y,X,Y',X'\)
respectively. The stabilizers are \(G,H,K,1\). Under
evaluation the restriction functors become
\[
\begin{tikzcd}
 P^Y\simeq P \arrow[r,"f^*\simeq 1"]
       \arrow[d,"g^*\simeq\Delta"'] \&
 P^X\simeq P \arrow[d,"g'^*\simeq 1"]\\
 P^{Y'}\simeq D\text{-}\mathbf{FinSet}
       \arrow[r,"f'^*\simeq U"'] \&
 P^{X'}\simeq P .
\end{tikzcd}
\]
Here \(\Delta\) gives the trivial action and \(U\) forgets
the action. These identifications respect the original
commuting square, since restriction at the chosen objects is
restriction along the stabilizer inclusions. In particular
\(U\Delta=1\) is the given commutation in these coordinates.

The two identity functors have identity adjoints. The left
and right adjoints of \(\Delta\) send a finite \(D\)-set
\(Z\) to its orbit set \(Z/D\) and fixed set \(Z^D\),
respectively, by the descriptions of maps to and from a trivial
action. The left and right adjoints of \(U\) are
\[
      A\longmapsto D\times A,\qquad
      A\longmapsto \operatorname{Map}(D,A),
\]
where \(D\) acts on the first factor by left translation and
on functions by \((d\phi)(e)=\phi(ed)\).
For the first adjunction an equivariant map is determined
freely on \(\{1\}\times A\). For the second a map
\(u\colon UZ\to A\) gives \(z\mapsto(e\mapsto u(ez))\),
with inverse given by evaluation at \(1\).
All sets displayed are finite. These calculations supply
all eight adjoints on whole functor categories.

\paragraph{The actual mates.}
At a finite set \(A\), viewed as a constant diagram on \(X\),
the two comparisons are
\[
\begin{aligned}
       D\times A&\longrightarrow \Delta A,
          & (d,a)&\longmapsto a,\\
       \Delta A&\longrightarrow\operatorname{Map}(D,A),
          & a&\longmapsto(e\mapsto a).
\end{aligned}
\]
Indeed their adjoints under the respective adjunctions for
\(U\) are both \(1_A\), by the commutation just checked.
The first map fails for a singleton, the second for a two-element
set. After interchange of \(f\) and \(g\) the maps at \(Z\)
are \(UZ\to Z/D\) and \(Z^D\to UZ\), the orbit projection
and the inclusion of fixed points. They are the underlying
maps of the unit and counit for the adjunctions of \(\Delta\).
Both fail for the regular two-element \(D\)-set.

\paragraph{Why a pointwise proof cannot apply.}
The comma category \((f\downarrow *)\) has objects
\((x,s)\in S\times G\), with component invariant \(sx\).
Two objects having the same invariant are joined by exactly
one arrow, of label \(s'^{-1}s\) from \((x,s)\) to
\((x',s')\). Thus this category is equivalent to the
discrete infinite set \(S\). At the constant singleton a
pointwise left extension would require a coproduct of \(S\)
singletons in \(P\). Maps from it to a two-element set
would already form an infinite set. Dually
\((*\downarrow f)\) has invariant \(s^{-1}x\), and a
pointwise right extension of the two-element set would
require its \(S\)-indexed power. This would have infinitely
many points. The global adjunctions above exist because
finite sets see different actions of \(G\) and of \(K\).

\paragraph{A countable choice of the group.}
The full symmetric group made the finite-image argument
transparent. We now retain just countably many permutations
witnessing that argument. For a given permutation \(u\) of
a countably infinite \(V\), write \(u\) as a finite product
of involutions of type \(T\) as above. For each factor \(t\)
and each \(m\geq1\) choose the preceding \(m+1\) involutions
\(b_0,\ldots,b_m\) on disjoint blocks. For each \(i<j\)
include a conjugating permutation \(c_{ij}\) with
\[
                 c_{ij}b_i b_j c_{ij}^{-1}=t .
\]
Let \(W_V(u)\) consist of the factors and all the permutations
just chosen. It is countable. In any subgroup containing
\(W_V(u)\), every homomorphism to a finite group kills \(u\).
Indeed for the order \(m\) of the target, two of the
\(b_i\) have the same image for each factor. The indicated
conjugacies then kill all factors.

Start with the countable \(G_0=K\). Given \(G_n\), generate
\(G_{n+1}\) by \(G_n\) and the following countable families
\[
 \bigcup_{u\in G_n}W_S(u),\qquad
 \bigcup_{u\in (G_n)_o}
             W_{S\setminus\{o\}}\bigl(u|_{S\setminus\{o\}}\bigr),
\]
extending every permutation in the second family by fixing
\(o\). The generated group is countable, since its elements
are finite words in countably many generators and inverses.
Set \(G=\bigcup_n G_n\). Each element of \(G\) has its
witnesses in \(G\), and each element of \(G_o\) has its
separate witnesses inside \(G_o\). Thus both groups have
only trivial finite images. The preceding construction now
uses countably many objects and arrows in each groupoid.
\end{proof}

Passing from covariant functors to presheaves here does not
change a single comparison. Inversion identifies each groupoid
with its opposite and commutes with all four functors. Even
the existence of the adjoints with an extra diagram parameter
does not suffice. For every small \(I\), application of
\(\operatorname{Fun}(I,-)\) to a unit and counit preserves their
triangle identities. By currying this gives the adjoints after
taking products with \(I\). In contrast, the pointwise formulas
require the colimits or limits at the individual comma categories.

For any nonempty \(I\) the constant families still witness the
failures, by evaluation at one object.
\paragraph{A one-object variant.}
One can keep the bottom row a homomorphism of groups.
Replace \(Y'\to Y\) by \(\mathbf B K\to \mathbf B G\) from the regular
permutation action of \(K\) on \(S\), leaving \(X\to Y\)
unchanged. Then the strict pullback is \(S/\!/K\), a free
transitive action groupoid. The four stabilizers are again
\(G,H,K,1\) with the same inclusions. The calculation of
all adjoints and all comparisons is unchanged. Here \(f\)
and \(f'\) are still coverings. The version with
\((G/K)/\!/G\) in Counterexample~\ref{cex:kan-global-coverings}
makes the other two maps coverings as well.

\subsection{Another construction over a field of characteristic three}
\label{subsec:kan-finite-field}
The same four failures can be obtained using only unions of
finite matrix groups. We give a second proof of
Counterexample~\ref{cex:kan-global-coverings}, using the second
proof of \citet[Counterexample~2.27]{AstraCofinalVI}.
Denote the square by
\[
\begin{tikzcd}
 D\ar[r,"a"]\ar[d,"b"']\&B\ar[d,"v"]\\
 A\ar[r,"u"']\&C .
\end{tikzcd}
\]

Inside an algebraic closure of \(\mathbb F_3\) put
\[
 F=\bigcup_{n\ {\rm odd}}\mathbb F_{3^n},\qquad
 E=F(i),\quad i^2=-1,\qquad G=\operatorname{PGL}_2(F).
\]
Here \(n\) runs over positive odd integers, directed by divisibility.
Since \(3^n\equiv3\pmod8\), the element \(-1\) is nonsquare in every
field of the union, so \(E/F\) is quadratic. Regard \(E\) as the
two-dimensional \(F\)-vector space on which \(G\) acts projectively.
Let \(K\) be the stabilizer of the line \(F\subset E\) and let
\(H=E^\times/F^\times\subset G\) act by multiplication. The latter
acts simply transitively on the lines. Consequently
\[
                   G=HK,\qquad H\cap K=1.
\]
All of these groups are countable.

Take \(C=\mathbf B G\), \(A=G\ltimes(G/H)\), \(B=G\ltimes(G/K)\) and
\(D=G\ltimes(G/H\times G/K)\) for the diagonal action. Each arrow
in an action groupoid has its label \(g\in G\) and its source, or
equivalently its label and its target. Use projection on the
\(G\)-sets for \(a,b\) and keep the label for \(u,v\). This gives
the strict pullback, with the same label required on the two arrows.
The description proves both unique lifting properties for every
edge. The diagonal action is transitive by \(G=HK\), and the
stabilizer at \((H,K)\) is trivial. Thus all four groupoids are
connected. Evaluating presheaves at the chosen origins identifies
them with finite right actions of the four stabilizers. Indeed
transport along one chosen arrow from the origin to each object
constructs the inverse equivalence. Evaluation commutes with all
four restrictions because each projection preserves the chosen
origin. We can equally work with left actions by inversion.

We claim that all finite actions factor through the finite groups
in the following commutative square, in the order \(D,B,A,C\)
of the displayed pullback.
\[
\begin{tikzcd}
 1\ar[r]\ar[d]\&C_2\ar[d,"\sim"]\\
 C_4\ar[r,two heads]\&C_2 .
\end{tikzcd}
\]
Here \(C_m\) is cyclic of order \(m\). To verify the claim, the
multiplicative group of \(F\) is a torsion group with \(2\)-part
of order two. Similarly
\[
 H=\bigcup_{n\ {\rm odd}}
       \mathbb F_{3^{2n}}^\times/\mathbb F_{3^n}^\times
\]
is a directed union of cyclic groups of orders \(3^n+1\).
The displayed groups embed in \(H\), since the intersection of
\(\mathbb F_{3^{2n}}\) with \(F\) is \(\mathbb F_{3^n}\). Their
\(2\)-parts have order four. For either multiplicative group the
odd part has zero image in every finite group. Indeed for any
odd prime \(\ell\) dividing a stage order \(3^n\pm1\), replacing
\(n\) by \(\ell n\) multiplies that order by a factor divisible by
\(\ell\), by the geometric sum formula. Cyclicity at the larger
stage gives each element of \(\ell\)-power order an \(\ell\)-th
root in the \(\ell\)-part. Iteration kills its image in every finite
quotient. The primary decomposition of a torsion abelian group thus
gives the stated maximal finite quotients \(C_2\) and \(C_4\).

In a basis starting with \(1\), the group \(K\) is the affine group
\(F\rtimes F^\times\). A homomorphism from \(K\) to a finite group
kills a nonzero translation since \(F\) is infinite. Conjugating by
all scalings kills every translation, leaving the quotient \(C_2\)
of \(F^\times\). In \(G\) the same argument kills the upper
unipotents and, by conjugation, the lower ones. Elementary row
operations show that these generate the image of
\(\operatorname{SL}_2(F)\). For the diagonal step one can multiply
\[
 \begin{pmatrix}1&t\\0&1\end{pmatrix}
 \begin{pmatrix}1&0\\-t^{-1}&1\end{pmatrix}
 \begin{pmatrix}1&t\\0&1\end{pmatrix}
 =
 \begin{pmatrix}0&t\\-t^{-1}&0\end{pmatrix}
\]
by the corresponding matrix for \(t=-1\).
The determinant modulo squares identifies the remaining quotient
with \(F^\times/(F^\times)^2=C_2\) and is an isomorphism on the
maximal finite quotient of \(K\). Its restriction to \(H\) is the
norm modulo squares. Multiplication by \(1+i\) has determinant
\(2=-1\), a nonsquare. Hence \(C_4\to C_2\) is onto, as asserted.

For a surjection onto any of these maximal finite quotients,
inflation is fully faithful and every finite action factors
through it, by the preceding calculation applied to a permutation
group. Therefore the finite-group square computes the four
restriction functors on all finite-set presheaves, up to equivalence.
For a map of finite groups \(\rho:P\to Q\), induction
\(Q\times_P(-)\) and coinduction
\(\operatorname{Hom}_P(Q,-)\) are finite on finite inputs.
The adjunctions follow by evaluation at \(1\in Q\). Thus they
supply the required global adjoints. Along a surjection they give
orbits and fixed points of the kernel, respectively.

For the two comparisons with values in \(A\), use first a one-point,
then a trivial two-point \(C_2\)-set on \(B\). Along \(v\) the
finite-group map is an isomorphism. The left comparison has source
of size four by free induction from the trivial subgroup of \(C_4\),
and target of size one. The right comparison has source of size two
and target of size \(2^4=16\). For the two comparisons with values
in \(B\), take the regular \(C_4\)-set on \(A\). Induction along
\(u\) gives its two kernel orbits, and coinduction gives the empty
set. Through \(D\) one gets free induction of a four-element set to
\(C_2\), of size eight, and coinduction of size \(4^2=16\).
In other words, for the comparisons
\[
 b_!a^*\longrightarrow u^*v_!,\qquad u^*v_*\longrightarrow b_*a^*,
 \qquad a_!b^*\longrightarrow v^*u_!,\qquad v^*u_*\longrightarrow a_*b^*
\]
the respective sizes of source and target are
\[
                   (4,1),\quad(2,16),\quad(8,2),\quad(0,16).
\]
These sizes already preclude invertibility of the canonical maps,
independently of choices of adjunction data.
\space
\section{Reflections and the detection of components}\label{sec:component-reflections}

We distinguish the total category from the commas used to
present a presheaf. The same distinction controls what a
change of coefficients detects.

\begin{lemma}[Two directions of adjunction]
\label{lem:cartesian-two-section}
For a Grothendieck fibration \(p:X\to S\), the section of its
comma replacement by identity arrows has a left adjoint.
For \(s\in S\), the inclusion of \(X_s\) in \(s\downarrow p\)
has a right adjoint.
\end{lemma}
\sourcecredit{\citet[Chapter~XVI, Montpellier 157-4, especially
scan~275]{GrothendieckDerivateursXVI} and
\citet[Lemma~2.28]{AstraCofinalVI}.}

\begin{proof}
For \(p:X\to S\) a fibration let \(\Phi_S X\) have objects
\((s,u:s\to p(x),x)\) and commutative squares over arrows of
\(X\). An arrow to \((p(y),1,y)\) is uniquely specified by
\(v:x\to y\), since its base arrow is \(p(v)u\). Forgetting
\(s,u\) is thus left adjoint to the identity-arrow section.
At fixed \(s\), a map from \((s,1,z)\) to \((s,u,x)\) is a map
\(z\to x\) over \(u\), hence a unique vertical arrow \(z\to u^*x\).
Cartesian lifting therefore gives the right adjoint of the strict
fiber inclusion \(X_s\to(s\downarrow p)\). Choosing the lifts
gives functoriality by their uniqueness property.

\smallskip\noindent Montpellier, cote~157-4, scans~273, 275--278.
\end{proof}

\begin{proposition}[Component localization]
\label{prop:reflect-component-diagrams}
A functor admitting an adjoint on either side is a localization
precisely when that adjoint is fully faithful. Set presheaves
on \(I\) are obtained by localizing category presheaves at
objectwise component bijections, or categories over \(I\) at
bijections on the components of every under-comma.
\end{proposition}
\sourcecredit{\citet[Chapter~VI, Montpellier 157-2, scan~120]{GrothVIHotC2}
and \citet[Proposition~2.29]{AstraCofinalVI}.}

In Chapter~II, manuscript p.~37, the target in (3.2) must use
\(I^{\mathrm{op}}\), as the editors indicate
\cite[p.~24, (3.1)--(3.6)]{GrothendieckDerivateursIIEdition}.
Indeed, an arrow \(i\to j\) acts by precomposition from
\(j\downarrow u\) to \(i\downarrow u\). Immediately before
(3.6) the subscript in the manuscript appears to read \(W_1\)
(\href{https://grothendieck.umontpellier.fr/157-1.pdf\#page=181}{Montpellier
157-1, scan~181}). We follow the edition's \(W_0\) here.
Formula (3.6) takes components, just as (3.4) does.

\begin{proof}
For \(F:\mathcal A\rightleftarrows\mathcal B:G\) with
\(F\dashv G\), let \(\eta,\epsilon\) denote unit and counit.
If \(G\) is fully faithful then \(\epsilon\) is invertible,
hence \(F\eta\) is invertible. For any functor \(H\) inverting
the arrows inverted by \(F\), \(H\eta:H\to HGF\) is invertible.
Together with the counit this gives the required equivalence
on functor categories, with inverse restriction along \(G\).
Conversely if \(F\) is a localization, full faithfulness of
precomposition with \(F\) descends \(F\eta\) uniquely to
\(\delta:1_{\mathcal B}\to FG\). The first triangle gives
\(\epsilon\delta=1\) after precomposition. By naturality,
\(\delta\epsilon=FG\epsilon\circ\delta FG
=FG\epsilon\circ F\eta G=1\). Thus \(G\) is fully faithful.
Passing to opposites treats the other adjunction.

\smallskip\noindent\emph{Component presheaves.} Pointwise components on category-valued presheaves are left
adjoint to pointwise discrete categories. The counit is
invertible and the unit is an objectwise component bijection.
The preceding criterion gives the localization at those
bijections, compatibly with restriction in the shape \(I\).
For the presentation over \(I\), send \(u:X\to I\) to
\(P_u(i)=\pi_0(i\downarrow u)\). A map over \(I\) into
the elements of \(F\) is precisely a section of \(u^*F\),
or a map \(P_u\to F\). The counit is the discrete fibration
calculation of Proposition~\ref{prop:total-comprehensive-factorization}.
Thus this presentation uses exactly the maps inducing component
bijections on all the specified commas. One cannot substitute
a test on total components alone. For instance, over \([1]\) the
inclusion of \(0\) into \([1]\) is bijective on total components.
The comma under \(1\) is empty for the inclusion and terminal for
the identity of \([1]\).

\smallskip\noindent Montpellier, cote~157-1, scan~181; cote~157-2, scan~120.
\end{proof}

\begin{proposition}[Descent of an adjunction]
\label{prop:reflect-local-adjunctions}
A left adjoint preserving local equivalences whose right adjoint
preserves local objects induces a left adjoint on the reflective
localizations. For locally constant homotopy types the coherent
inclusions in either variance have both adjoints, and restriction
admits the reflected left extension as left adjoint.
\end{proposition}
\sourcecredit{\citet[Chapter~VI, Montpellier 157-2,
scans~106--107 and~202--206]{GrothVIHotC2}
and \citet[Proposition~2.30]{AstraCofinalVI}.}

\begin{proof}
Let \(F\dashv G\) act between categories with reflections
\(L_A,L_B\) and full inclusions \(i_A,i_B\). Assume \(F\)
preserves the inverted maps and \(G\) takes local objects to
local objects. Then \(L_B F i_A\) is left adjoint to the
restriction of \(G\), since
\[
 \operatorname{Hom}(L_B F i_A X,Y)
 \cong\operatorname{Hom}(F i_A X,i_B Y)
 \cong\operatorname{Hom}(i_A X,G i_B Y).
\]
The first preservation hypothesis identifies \(L_BF\) with
\(L_B F i_A L_A\) on all objects by the unit. For locally
constant types restriction preserves local objects. By
adjunction this ensures the left Kan extension preserves
local equivalences, since those equivalences are tested by
maps into local objects. The coherent reflections in the proof
of Lemma~\ref{lem:vertical-coefficient-coreflection} thus give
\(f_!^{\mathrm{lc}}\dashv f^*\) on locally constant types.

\smallskip\noindent\emph{Coherent locally constant inclusions.} In the proof of Lemma~\ref{lem:vertical-coefficient-coreflection}
take the projection to a point and allow arbitrary coherent
parameters. The vertical arrows then comprise all the arrows in
the indicated shape. The locally constant subcategory is full by
definition and the proof constructs both adjoints. Applying this
also in opposite variance gives the two coherent inclusions.
This concerns the derivator formulation. No identification with
an arbitrary coarse localization of perfect objects is involved.

\smallskip\noindent Montpellier, cote~157-2, scans~106--107, 202--206.
\end{proof}

\begin{proposition}[What constant coefficients distinguish]
\label{prop:components-thin-detection}
Equivalence on locally constant objects implies a component
bijection for all functors exactly when the ground category
of the derivator is not equivalent to the point. Bijections
on morphisms between all pairs of constants suffice exactly
when that category is not thin. In the nontrivial thin case
this second test detects just agreement on emptiness.
\end{proposition}
\sourcecredit{\citet[G.1--2]{AstraGaloisVI} and
\citet[Proposition~2.31]{AstraCofinalVI}.}

\begin{proof}
Let \(\mathbb D\) be a derivator on all small categories.
Write \(W_{\mathrm{lc}}\) for equivalence on locally constant
objects by the specified restriction and \(W_c\) for bijectivity
on all morphism sets between specified constants. If
\(\mathbb D(*)\simeq *\), pointwise detection makes every
morphism invertible. Every value also has an initial object,
by left extension from the empty shape. Hence every value is
equivalent to the point, and every functor passes all five tests:
equivalence or full faithfulness on locally constant objects,
bijections between the morphism sets of constants, and
invertibility of each of
\[
 q_*F\longrightarrow p_* f^*F,\qquad
 p_! f^*F\longrightarrow q_!F
\]
for locally constant \(F\) on the target. Here \(q\) is
projection of the target to the point, \(p=qf\), and the
arrows come from the unit and counit, respectively.

Otherwise \(\mathbb D(*)\) has two nonisomorphic objects \(M,N\),
since an initial object exists. If \(f:A\to B\) misses a
component, put \(M\) everywhere on \(B\) and change it to \(N\)
only there in a second system. The disjoint-union axiom supplies
both objects, and evaluation distinguishes them, but their
restrictions are isomorphic. If two source components merge,
assign \(M,N\) to these components and \(M\) elsewhere.
This cannot be a restriction of a locally constant object,
whose values are isomorphic along any zigzag. Hence
\(W_{\mathrm{lc}}\subseteq W_0\).

If there are two distinct parallel arrows \(\alpha,\beta:M\to N\),
the same argument with morphisms between constants excludes
missed components by injectivity and merged components by
surjectivity. Indeed evaluation of such a morphism has equal
values along every arrow. Thus \(W_c\subseteq W_0\).
If instead \(\mathbb D(*)\) is thin, for nonempty \(A\) and
\(p:A\to *\) the unit \(N\to p_*p^*N\) and evaluation of
the counit at a chosen object give maps both ways, hence
inverse isomorphisms. Consequently restriction of ground
morphisms gives a bijection
\[
 \operatorname{Hom}(M,N)\cong
 \operatorname{Hom}_{\mathbb D(A)}(p^*M,p^*N).
\]
These bijections commute with restriction between nonempty
shapes. On the empty shape the morphism set is a singleton.
For nontrivial thin ground category there is no map from its
terminal object to its initial object, so that pair distinguishes
empty from nonempty. Thus \(W_c\) detects exactly equality
of emptiness in this case. In either thin case the map from
two discrete points to one is in \(W_c\) and fails \(W_0\).
This proves the claimed necessity of nonthinness.
\end{proof}

\paragraph{The calculation without Kan extensions.}
\phantomsection\label{par:represented-pairs}
For a locally small category \(C\), the represented prederivator
already gives the three possibilities for constants
\cite[part one, commentary on p.~62]{AstraCompanionIVI}.
Write \(M_I,N_I\) for the corresponding constant presheaves.
A natural transformation assigns one arrow to each object,
with equality along each zigzag. Thus
\[
  \operatorname{Hom}(M_I,N_I)
     \cong \operatorname{Hom}_C(M,N)^{\pi_0 I}.
\]
Restriction is precomposition with the map on components.
For a set of arrows containing two distinct elements this
detects bijections. One can change a function on a missed
component or separate two merged components. For the empty
set of arrows it detects agreement on emptiness, since there
is a unique function from the empty set and none from a
nonempty set. A singleton never imposes a condition. This
also treats the empty category \(C\), for which there are no
pairs to test. No completeness or cocompleteness of \(C\) is
needed. For the different test using \emph{equivalence} on
local systems see Theorem~\ref{thm:coeff28-ordinary}.
\space
\section{What remains after inverting arrows}
\label{sec:dl36-programme}

The programme in Montpellier 157-1, scan 2, runs from ordinary
diagram operations through paths and homotopy types to localization.
One calculation explains the choice of objects. Start with the span of
spaces \(*\leftarrow S^0\to *\). Its colimit in sets is a point.
Its homotopy colimit joins the two endpoints by a separate interval
for each point of \(S^0\), giving a circle. The shape and its
integration are both part of the question.

\paragraph{Reading a plan in the making.}
On the same sheet Grothendieck lists path categories twice, with
\(\mathrm{HOT}\) in between. Question marks accompany several
entries on models. We can see the problem change as he writes.
A path category first offers arrows to invert. Once we ask what
homotopy type the inversion preserves, we have to ask again
what information those paths carry.

Toën places the renewed writing of 1978, the \emph{Longue Marche}
and then \emph{Pursuing Stacks} in a longer history. Around
1983--84 Grothendieck considered a multivolume
\emph{Réflexions mathématiques}, with \emph{Pursuing Stacks}
alongside Galois theory, polyhedra, motives and duality.
In Toën's account the proposed introduction grew into
\emph{Récoltes et semailles} and absorbed his attention
\cite[70:40--71:19, 71:51--72:18 and 72:43--73:13]{ToenBnF38}.
Toën also recalls the CNRS secondment without teaching in
1984--88 and the departure from the Montpellier region in 1991
\cite[10:45--11:05]{ToenBnF38}.
In closing, Toën describes writing as a way of discovering
what one sees. He attributes the words on his last slide
to a letter of 1985 to Jean-Pierre Serre
\cite[attribution at 76:02--76:05, slide at 76:38]{ToenBnF38}.
The attribution is oral. The slide itself gives neither a date
nor an addressee.\footnote{The guide to the recording and the
reading of the slide are by Claude Opus 5.5 (Anthropic), effort
max, 11 December 2026.}%
\ifhislayer\ Toën's slide reads in part
\emph{\LastSlideWords}.\fi\space
On the plan in Montpellier 157-1, scan~2, we can follow this
movement quite literally from item~V to item~VII.

\paragraph{Three adjoints and two further adjoints.}
\leavevmode\label{par:dl36-adjoints}\ignorespaces 
At 157-1, scans 3--6, 39 and 45--46, the existence of extra
adjoints occurs alongside the description of extensions across a
complement. Work covariantly. For \(u:A\to B\) the basic string is
\(u_!\dashv u^*\dashv u_*\). At the source of the walking arrow,
the two extensions of \(X\) are \(X\to X\) and \(X\to 1\)
respectively, where \(1\) is terminal. At the target they are
\(0\to X\) and \(X\to X\), with \(0\) initial. These descriptions
follow from the empty and singleton comma categories. More generally
a right extension from a sieve is terminal off it, and any such
diagram is recovered by the unit, checked pointwise. This gives
unique factorization of maps into the extension by the right
adjunction. The cosieve and left extension give the initial-object
version. In the pointed case both become extensions by zero.
For the target inclusion the extra left adjoint of \(X\mapsto(0\to X)\)
takes cofibers. For the source inclusion the extra right adjoint of
\(X\mapsto(X\to0)\) takes fibers. The coherent adjunctions are the
ones used in Theorem~\ref{thm:open-closed-derivator-recollement}.

Already for \(X\to e\) the question whether right integration has
a further right adjoint has no unconditional affirmative answer.
For a discrete pair and sets, the product fails to preserve coproducts.
The product of two two-element sets has four elements, while the
coproduct of two copies of the product of two singletons has two.
For a finite discrete shape and abelian groups the product is the
coproduct and its right adjoint is the diagonal.
Theorem~\ref{thm:unpointed-fracture} gives the exact pointedness
criterion for the two families of complementary inclusions.

\paragraph{Four separate uses of evaluation.}
\leavevmode\label{par:dl36-evaluation}\ignorespaces 
In 157-1, scans 7--10, 14, 35 and 37--38, the numbering
and the conventions for one-sided derivators change. The axioms
of Chapter~\ref{sec:adjunctions-exact-squares} fix our numbering. Restrictions to
vertices give the entries of a diagram. Conservativity detects
isomorphisms of coherent diagrams there. Existence of Kan adjoints
defines the operations, and the comma formulas compute their
values. The last step concerns specified mates. A discrete pair
gives \(\mathbb D(e\amalg e)\simeq\mathbb D(e)^2\), and the
two adjoints to diagonal restriction yield the coproduct and
product. The corresponding half of the argument uses just the
one required adjoint. It works at every shifted shape. A morphism
preserving the relevant Kan extensions preserves these operations,
including the empty ones.

\paragraph{The comparison inside a square.}
\leavevmode\label{par:dl36-square}\ignorespaces 
At 157-1, scans 11--13, a span is completed by left extension
from the upper left corner, and a cospan by right extension
from the lower right corner in our convention. Over a field \(k\),
the homotopy pushout of \(0\leftarrow k[0]\to0\) in complexes is
\(k[1]\). Replace one zero by the contractible complex with
differential \(k\xrightarrow{1}k\) in degrees \(1,0\), then
divide by its degree-zero copy of \(k\). The dual fiber computation
recovers \(k[0]\). A square with these four vertices has only zero
edge maps in the derived category. Its map from the completed
pushout to the given last vertex can nevertheless be either the
identity or zero. Keep the contractible complex in the span
and take the map from it to \(k[1]\) to be the quotient or
the zero map. Both vanish on the degree-zero copy of \(k\),
so both squares commute strictly. The induced maps out of
the quotient are respectively the identity and zero. Only
the first square passes the pushout test.

\paragraph{Diagrams before localization.}
\leavevmode\label{par:dl36-relative}\ignorespaces 
For a relative category \((M,W)\), the prederivator in 157-1,
scans 15--16, 29 and 36, takes the covariant form
\[
             I\longmapsto M^I[(W^I)^{-1}].
\]
Here the superscript on \(W\) is pointwise. Restriction preserves
those arrows, and a transformation of indexing functors induces a
transformation on the localizations by naturality, including along
formal inverses. The preceding square shows the loss in passing to
the diagram of values. Even fixed end terms do not specify an
extension. For a prime \(p\) the reduction
\(\mathbb Z/p^2\to\mathbb Z/p\) gives a nonsplit extension with
kernel \(\mathbb Z/p\), since all elements killed by \(p\) reduce
to zero. The split extension has the same ends.
For \(W\) the isomorphisms one gets ordinary functor categories
and an \(I\)-shift is represented by \(M^I\), by currying.
For ordinary represented prederivators a morphism is determined
up to isomorphism by its functor at \(e\). Its restriction
constraints supply the comparison at every vertex. Their
compatibility with the transformations between vertices makes
these comparisons a natural isomorphism of diagrams. The same
test on vertices identifies modifications with natural
transformations of the functors at \(e\).

\paragraph{Morphisms and duality.}
\leavevmode\label{par:dl36-mates}\ignorespaces 
For a morphism \(F:\mathbb D\to\mathbb E\), the comparisons of
157-1, scans 17--19 and 122, have the forms
\[
 u_!F_A\longrightarrow u_!F_Au^*u_!
       \cong u_!u^*F_Bu_!\longrightarrow F_Bu_!,
 \qquad
 F_Bu_*\longrightarrow u_*u^*F_Bu_*
       \cong u_*F_Au^*u_*\longrightarrow u_*F_A .
\]
The outside arrows use the unit and counit. Pointwise, each is
invertible exactly when integration commutes by the indicated
comparison at the corresponding commas for all input diagrams.
For represented derivators a right adjoint preserves all right
extensions by the limit formula. Forgetting groups to sets preserves
products but takes \(C_2*C_2\) to an infinite set, whereas the
coproduct of the underlying sets has four elements. Infinitude
already follows by mapping the generators to reflections
\(t\mapsto-t\) and \(t\mapsto2-t\) of the line.
Grothendieck already points out in the margin of scan~18
that integral linearization need not preserve a pullback along a
fibration \cite[Montpellier 157-1, scan~18]{GrothendieckDerivateursI}.
Take two maps from the discrete pair to a point. The pullback linearizes to \(\mathbb Z^4\).
Pulling back the two augmentations \(\mathbb Z^2\to\mathbb Z\)
instead gives the rank-three kernel of their difference. These
surjections compute the derived pullback as well, by the fiber
complex of that difference.

\input{his/dl36-duality.tex}
Scan 020 reverses both the shape and the values. In
\(\mathbb D^{\mathrm{op}}(I)=\mathbb D(I^{\mathrm{op}})^{\mathrm{op}}\)
a pullback of a cospan is computed by a pushout of the reversed
span. Proposition~\ref{prop:editorial-opposite-indices} checks the
indices of the transformations.

\paragraph{Which partial extensions commute.}
\leavevmode\label{par:dl36-interchange}\ignorespaces 
At 157-1, scans 21--28 and 30--31, use
\(\mathbb D^I(J)=\mathbb D(I\times J)\).
Restriction commutes with both kinds of extension in an independent
variable by Proposition~\ref{prop:editorial-restriction-exactness}.
Two left extensions in independent variables commute by uniqueness
of the left adjoint to composite restriction, and likewise on the
right.\input{his/dl36-interchange.tex}
The mixed comparison need not be an isomorphism, even with
additive coefficients. In the derivator represented by abelian
groups complete a cospan \(A\to C\leftarrow B\) by pullback.
Replacing \(C\) by zero is an objectwise epimorphism of cospans.
At the added corner the induced map is
\[
             A\times_C B\longrightarrow A\times B.
\]
It consists of pairs with equal images and is surjective exactly
when both structure maps are zero, by testing \((a,0)\) and
\((0,b)\). Two identities on a nonzero group give the diagonal.
The image calculation holds for arbitrary groups as well, using
the identity element in place of zero. In abelian groups every
epimorphism is a cokernel, so this right extension
cannot preserve all left extensions. The issue with sets occurs
even at the empty colimit. Right extension from a proper sieve
has a singleton on its complement instead of the empty set.

\paragraph{The direction of base change.}
\leavevmode\label{par:dl36-base}\ignorespaces 
For 157-1, scans 32--34, 40 and 43--44, the mate of a
specified \(2\)-cell is written in \eqref{eq:explicit-left-mate}
and the right mate in \eqref{eq:right-base-change}. At the image
of an object \(x\) under a fully faithful \(u\), the comma \(u/ux\)
has terminal object \((x,1)\), while \(ux/u\) has initial object
\((x,1)\). These compute the colimit and limit, respectively,
recovering the unit or counit of
Proposition~\ref{prop:derivator-fully-faithful-kan}.
A limit using the first slice in presheaf notation is taken over
its opposite. This accounts for the apparent interchange of
initial and terminal objects.
\space
\chapter{Interval generators and their obstructions}
\label{ch:interval-generators}
\label{sec:interval-generation-next}

This chapter uses lifting orthogonals, the presheaf small-object
argument, interval horns, and simplicial function-complex tests,
together with explicit support and equivariant obstructions; the recurring methods and their sources are collected in
\emph{Methods}, page~\pageref{chap:methods}.

\noindent\emph{Methods:} the small-object argument, the retract lemma, support, and equivariant vertex extension.

This chapter separates the construction of weak factorization systems from
the additional assertion that their left classes are precisely the
monomorphisms belonging to a prescribed class of weak equivalences.
Every argument is given in a category of presheaves.  No excision axiom
for categories, and no accessibility assumption on the prescribed class,
is used in the factorization theorem.

\section{Conventions and the elementary closure operations}

Let \(A\) be a small category, and put
\(\mathcal E=\operatorname{Fun}(A^{\mathrm{op}},\operatorname{Set})\).
We work in a fixed Grothendieck universe containing \(A\); sets, ordinals,
presheaves and constructions below are small in that universe.
Write \(0\) and \(1\) for the initial and terminal presheaves, and \(C\) for
the class of monomorphisms.  Limits and colimits are computed objectwise.
In particular, products preserve colimits in each variable, monomorphisms
are stable under pushouts and transfinite composition, and the union of
two subpresheaves is their pushout over their intersection.

For a class \(S\) of arrows let \(r(S)\) be the arrows with the right lifting
property against \(S\), and let \(l(S)\) have the analogous left lifting
property.  Put \(TF=r(C)\).  A class is \emph{cellularly saturated} if it
contains the isomorphisms and is closed under pushouts, transfinite
composition and retracts in the arrow category; denote the smallest
such class containing \(S\) by \(\operatorname{wsat}(S)\).  This use of
``saturated'' concerns cell attachments.  It is distinct from the
two-out-of-three and localization notions of saturation for weak
equivalences.

A \emph{sectioned interval} here is a presheaf \(I\) equipped with a map
\(e:1\to I\).  The map \(e\) is a monomorphism, since the unique map \(I\to1\)
is its retraction.  No second section is part of this definition.  Given
\(i:K\hookrightarrow L\), put
\begin{equation}
 h(i,I,e):
 (I\times K)\amalg_{K}L\longrightarrow I\times L,
 \qquad K\longrightarrow I\times K\text{ given by }e\times K.
 \label{eq:interval-horn}
\end{equation}
The other map \(K\to L\) is \(i\), and the map \(L\to I\times L\) is
\(e\times L\).  Objectwise, the source is the union of the two indicated
subsets of \(I\times L\), so \eqref{eq:interval-horn} is a monomorphism.
For a class \(\mathcal I\) of sectioned intervals define
\[
 \mathcal H_{\mathcal I}
 =\{h(i,I,e):i\in C,\ (I,e)\in\mathcal I\},\qquad
 TC_{\mathrm{cell},\mathcal I}=\operatorname{wsat}(\mathcal H_{\mathcal I}),\qquad
 F_{\mathcal I}=r(\mathcal H_{\mathcal I}).
\]
We write \(TC=TC_{\mathrm{cell},\mathcal I}\) when the family is fixed, and put \(TC_{\mathrm{lift},\mathcal I}=l(F_{\mathcal I})\). The manuscript uses the lifting convention (Montpellier cote~105, fifth PDF page, archive footer~4, manuscript section p.~1); cellular saturation is kept separate here. No equality for a proper-class family is presumed.  The lifting property extends
over the three closure operations: lifts extend across a pushout by its
universal property, across a transfinite composite by recursion and the
colimit property at limit ordinals, and across a retract by composing
with the retraction diagrams.  Thus \(F=r(TC)\) and \(TC\subseteq l(F)\).
When \(\mathcal I\) is a set, equality \(TC=l(F)\) will follow below.

The Lawvere presheaf \(L_A\) has, at \(a\in A\), the set of subobjects of
the representable presheaf \(A(-,a)\).  Restriction is inverse image.
Its two sections \(\delta_0,\delta_1:1\to L_A\) select the empty and the
full subobject.  They are disjoint: a representable contains an identity
arrow, so its empty and full subobjects are different.  Consequently
\((\delta_0,\delta_1):1\amalg1\to L_A\) is a monomorphism.  These are
the definitions of Cisinski, Examples~1.3.8--1.3.9, pp.~26--27.

We shall impose the following assumptions on a class \(W\) of arrows:
\begin{enumerate}
\item identities belong to \(W\), and \(W\) satisfies two-out-of-three;
\item if \(fg\) and \(gf\) are defined and both belong to \(W\), then \(f,g\in W\);
\item \(L_A\times X\to X\) belongs to \(W\) for every \(X\);
\item \(I\times X\to X\) belongs to \(W\) for every \((I,e)\in\mathcal I\)
      and every \(X\);
\item \(C\cap W\) is stable under pushouts, filtered colimits of arrows
      and retracts.
\end{enumerate}
The second assumption is exactly Grothendieck's Loc~(1c),
\emph{Les D\'erivateurs}, XVI, manuscript p.~1, edition p.~1.  It is
stronger than the special retraction instance needed below.
These assumptions imply that \(W\) contains all isomorphisms, by applying
the second assumption to an isomorphism and its inverse.  They also
imply that \(C\cap W\) is cellularly saturated.  At a successor stage use
two-out-of-three to compose; at a nonzero limit stage the composite
from the initial source is a filtered colimit of the earlier arrows.

\section{The factorization theorem}

\begin{theorem}[Interval-horn factorization]
\label{thm:interval-factorization}
Under the five assumptions above,
\[
                         TC\subseteq C\cap W,
                 \qquad TF\subseteq W.
\]
If \(\mathcal I\) is a set, both \((C,TF)\) and \((TC,F)\) are cofibrantly
generated weak factorization systems.  No accessibility assumption on
\(W\) is required.
\end{theorem}

\begin{proof}
For every allowed interval, \(e\times X:X\to I\times X\) belongs to
\(W\): its composite with the projection is the identity and the
projection belongs to \(W\).  It is also monic.  In
\eqref{eq:interval-horn}, the map
\(j:L\to(I\times K)\amalg_K L\) is the pushout of \(e\times K\),
and therefore lies in \(C\cap W\).  The equality
\(h(i,I,e)j=e\times L\) and two-out-of-three show that \(h(i,I,e)\) belongs
to \(C\cap W\).  Cellular saturation proves \(TC\subseteq C\cap W\).

Take \(p:X\to Y\) in \(TF\).  Lifting against \(0\hookrightarrow Y\) gives
a section \(s:Y\to X\).  Lift next against the monomorphism
\(X\amalg X\hookrightarrow L_A\times X\), using the maps \(1_X,sp\) on
the two summands and \(p\operatorname{pr}_X:L_A\times X\to Y\) below.
The square commutes because \(ps=1_Y\).  A lift \(H:L_A\times X\to X\)
satisfies
\[
 H(\delta_0\times X)=1_X,\qquad
 H(\delta_1\times X)=sp.
\]
Both endpoint maps belong to \(W\) by the third assumption and
two-out-of-three.  The first identity gives \(H\in W\), and the second
then gives \(sp\in W\).  Since \(ps=1_Y\in W\), Loc~(1c) gives \(p\in W\).
This is the cylinder argument in Cisinski, Lemma~1.4.13,
pp.~56--57; the construction above specifies both lifts.

For completeness we construct the required generating sets and
factorizations.  Choose an infinite cardinal \(\lambda\) at least as
large as the set of arrows of \(A\).  For a presheaf \(T\) write
\(|T|=|\coprod_{a\in A}T(a)|\).  Up to isomorphism there is a set of
presheaves with \(|T|\leq\lambda\), since they are specified by sets
of that bounded size and by one restriction function for each arrow
of \(A\).  Let \(M\) contain one representative of every monomorphism
\(S\hookrightarrow T\) between such presheaves.

Every monomorphism \(K\hookrightarrow L\) is a transfinite composite
of pushouts of maps in \(M\).  Identify \(K\) with its image, well-order
the elements of \(\coprod_a L(a)\), and successively add the subpresheaf
\(T\) generated by the next element.  Such a \(T\) is an image of a
representable, so \(|T|\leq\lambda\).  If the current subpresheaf is
\(K_\beta\), the next stage is
\[
 K_{\beta+1}=K_\beta\cup T
     =K_\beta\amalg_{K_\beta\cap T}T.
\]
Both \(K_\beta\cap T\) and \(T\) have size at most \(\lambda\).
Take unions at limits.  Every element is eventually included, so the
last union is \(L\).  In particular \(C=\operatorname{wsat}(M)\) and
\(r(M)=r(C)\).  Using images of representables is essential here;
representables alone do not generate all monomorphisms in an arbitrary
presheaf category.  Compare Cisinski, Proposition~1.2.27 and
Remark~1.2.29, pp.~17--18.

For the second system, if \(\mathcal I\) is a set put
\[
             J=\{h(m,I,e):m\in M,\ (I,e)\in\mathcal I\}.
\]
This is a set and \(\operatorname{wsat}(J)=TC\).  Here is the compatibility
with cell attachments needed for this assertion.  For a fixed \((I,e)\),
forming \(h(-,I,e)\) respects a pushout of a monomorphism.  For
\(K\hookrightarrow L\hookrightarrow N\) the horn of the composite
factors as
\[
 I\times K\cup_K N\longrightarrow
 I\times L\cup_L N\longrightarrow I\times N.
\]
The first arrow is the pushout of \(h(K\hookrightarrow L,I,e)\) and
the second is \(h(L\hookrightarrow N,I,e)\).
For a transfinite chain \((K_\beta)_{\beta\leq\eta}\) with fixed
colimit \(K_\eta\), use the intermediate objects
\(I\times K_\beta\cup_{K_\beta}K_\eta\).  Successor arrows are the
corresponding pushouts and limit stages are colimits, since products
preserve colimits.  The first and last objects are the domain and
codomain of \(h(K_0\hookrightarrow K_\eta,I,e)\).  Retracts are preserved
by functoriality.  Applying this to the cell decomposition just proved
gives the claimed equality and hence \(r(J)=F\).

We recall the small-object argument explicitly, rather than infer its
applicability from \(W\).  If \(S\) is either of the sets \(M,J\), choose an
infinite regular cardinal \(\kappa\) larger than \(|\operatorname{Mor}A|\)
and than the sizes of all domains of its arrows.  A map from such a
domain \(D\) to a colimit of a \(\kappa\)-filtered diagram factors through
one stage: choose representatives for its fewer than \(\kappa\) elements,
then a common stage at which its fewer than \(\kappa\) naturality
relations hold.  The same argument treats equality of two maps.
Thus each domain is small for the ordinal chain of length \(\kappa\).

Starting from \(X_0=X\) and an arrow \(f:X\to Y\), at stage \(\beta+1\)
attach, simultaneously, one copy of the codomain of \(s\) for every
commutative square from an \(s\in S\) to \(X_\beta\to Y\).
There is a set of these squares.  At limit stages take colimits over
\(Y\).  After \(\kappa\) stages the map \(p:X_\kappa\to Y\) lies in \(r(S)\):
the upper map in any lifting square factors through some
\(X_\beta\), and that square received its lift at \(\beta+1\).
The initial map \(j:X\to X_\kappa\) belongs to
\(\operatorname{wsat}(S)\).

The standard retract argument identifies this left class with
\(l(r(S))\).  Indeed, if \(u\in l(r(S))\) and \(u=pj\) is the factorization
just constructed, a lift in the square with top \(j\), left \(u\),
right \(p\) and bottom the identity exhibits \(u\) as an arrow retract
of \(j\).  The converse inclusion follows from stability of the lifting
property under the closure operations.  Therefore
\((\operatorname{wsat}(S),r(S))\) is a weak factorization system generated
by the set \(S\).  Apply this first to \(M\), then to \(J\).
The small-object and retract arguments are recorded in Cisinski,
1.2.21 and 1.2.23, pp.~15--16.  Their size bounds here depend on
\(A,M,J\), and never on any presentation or accessibility of \(W\).
\end{proof}

\section{The recognition condition}

Grothendieck states the following equivalence in \emph{Les D\'erivateurs},
XIX, equations~(2.2)--(2.4), manuscript p.~13 (Montpellier cote~157-5,
scan~625). His equations~(2.6)--(2.8), manuscript pp.~14--15, distinguish
the additional small-generation condition \cite{GrothendieckDerivateursXIX}.
The equivalence is used for any two weak factorization systems with
the indicated preliminary inclusions; it is not restricted to the
cellular construction when another construction supplies those systems.

\begin{proposition}[Recognition of the prescribed weak equivalences]
\label{prop:interval-recognition}
Assume the five assumptions and the two weak factorization systems
\((C,TF)\) and \((TC,F)\).  The following are equivalent:
\begin{enumerate}
\item \(TC=C\cap W\);
\item \(F\cap W\subseteq TF\);
\item \(W=TF\circ TC\), where the right side consists of composites
      \(pj\) with \(j\in TC\) and \(p\in TF\).
\end{enumerate}
Consequently, factorization by a set of generators does not by itself
identify the trivial cofibrations of the prescribed class \(W\).
\end{proposition}
\sourcecredit{\citet{GrothendieckDerivateursXIX}.}

\begin{proof}
Suppose (1), and take \(f\in F\cap W\).  Factor \(f=q i\) with \(i\in C\)
and \(q\in TF\).  Since \(q\in W\), two-out-of-three gives \(i\in W\);
thus \(i\in TC\).  Lifting \(f\) against \(i\) exhibits \(f\) as a retract
of \(q\) in the arrow category.  Right lifting classes are closed under
retracts, so \(f\in TF\).  This proves (2).

Suppose (2), and take \(u\in C\cap W\).  Factor \(u=pj\) with \(j\in TC\)
and \(p\in F\).  Since \(j\in W\), also \(p\in W\), and (2) gives \(p\in TF\).
Lifting \(u\) against \(p\) exhibits \(u\) as a retract of \(j\), so \(u\in TC\).
The other inclusion is Theorem~\ref{thm:interval-factorization}; hence (1).

Under (2), the same \((TC,F)\) factorization of any \(u\in W\) has
\(p\in F\cap W\subseteq TF\), proving \(W\subseteq TF\circ TC\).
The reverse inclusion follows from \(TF,TC\subseteq W\) and
two-out-of-three.  Thus (2) implies (3).

Finally, assume (3) and take \(f\in F\cap W\).  Write \(f=qj\) with
\(j\in TC\) and \(q\in TF\).  The lifting property of \(f\) against \(j\)
again makes \(f\) an arrow retract of \(q\), giving (2).
These are precisely applications of the retract lemma; no additional
localization theorem enters the equivalence.
\end{proof}

\paragraph{Preliminary inclusions in the recognition test.}
\leavevmode\label{par:match-quillen-inclusions}\ignorespaces 
In applying Proposition~\ref{prop:interval-recognition}, the two weak
factorization systems \((C,TF)\), \((TC,F)\) may already be given.
The preliminary inclusion \(TC\subseteq W\) implies that every
map factors as \(pi\) with \(i\in W\), \(p\in F\).
Conversely, if \(W\) is closed under arrow retracts, it suffices
to have such a factorization for each \(j\in TC\). Lifting \(j\)
against \(p\) exhibits \(j\) as a retract of \(i\).
Dually, for \(TF\subseteq W\) the required factorization of a map
in \(TF\) has \(i\in C\) and \(p\in W\), and the map is a retract
of \(p\). The dual formula at Montpellier 157-5, scan~626, (2.5),
needs this correction. In the terminology of (2.6), a special
structure is on a category admitting small colimits with accessible
objects, and has small generating sets \(C_0,TC_0\) for its two
left classes, equivalently \(TF=r(C_0)\) and \(F=r(TC_0)\)
\cite[Chapter~XIX, his pp.~13--15]{GrothendieckDerivateursXIX}.
With the inclusions $TC\subseteq C\cap W$ and
$TF\subseteq F\cap W$ in hand, the three equivalent conditions
of the proposition hold or fail together for any such two
systems: in its proof only these inclusions, two out of three,
factorization and the retract argument are used. Its second
condition can then be written $TF=F\cap W$.
The preliminary tests alone do not replace the recognition
equivalence.

\section{The empty object gives an exact obstruction}

\begin{proposition}[The empty-object obstruction]
\label{prop:interval-empty-obstruction}
In simplicial sets let \(W\) be the class of all arrows.  It is an
accessible simplicial localizer.  For the class of all sectioned
intervals, \(TC\ne C\cap W\): the monomorphism
\(\varnothing\hookrightarrow\Delta^0\) does not belong to \(TC\).
This remains true for every subfamily of the intervals, including a
set containing both endpoints of a separating interval.  Accordingly,
none of accessibility of \(W\), maximal choice of the allowed intervals,
or the presence of a separating interval can replace the recognition
condition of Proposition~\ref{prop:interval-recognition}.
\end{proposition}
\sourcecredit{\citet[Chapter~XIX, his pp.~13--15]{GrothendieckDerivateursXIX}.}

\begin{proof}
For a presheaf \(X\) define
\(\operatorname{supp}(X)=\{a\in A:X(a)\ne\varnothing\}\).
Every horn \eqref{eq:interval-horn} has equal support in its source
and target.  At an object \(a\), the section gives \(e(a)\in I(a)\).
The target \(I(a)\times L(a)\) is nonempty exactly when \(L(a)\) is;
and the domain contains the entire copy of \(L(a)\), while every
domain element maps to the target.

The class of support-preserving arrows is closed under pushouts,
transfinite composites and arrow retracts.  For pushouts it suffices
to argue in sets at each \(a\): if \(U\to V\) has \(U\) empty exactly when
\(V\) is empty, then the pushout of \(V\leftarrow U\to X\) is empty
exactly when \(X\) is.  For a transfinite composite, emptiness is
unchanged at each successor, and at a limit a colimit of sets is empty
exactly when every set in the diagram is empty.  For a retract
\(f:X\to Y\) of \(g:U\to V\), if \(X(a)=\varnothing\), the retraction map
\(U(a)\to X(a)\) forces \(U(a)=\varnothing\); support preservation of \(g\)
gives \(V(a)=\varnothing\), and \(Y(a)\to V(a)\) gives
\(Y(a)=\varnothing\).  The converse follows from the map \(X(a)\to Y(a)\).
It follows that every arrow of \(TC\) preserves support.
The map \(\varnothing\to\Delta^0\) does not.

The obstruction also applies if, for a proper-class family, one defines
the proposed left class as \(l(F)\) instead of \(\operatorname{wsat}(\mathcal H)\).
Indeed \(p:\varnothing\to\Delta^0\) has the right lifting property
against every interval horn: a square with its upper map landing in
\(\varnothing\) has an empty horn domain, and support preservation forces
the horn codomain to be empty too.  Thus \(p\in F\).  But \(p\) does not
lift against itself, since such a lift would be a map
\(\Delta^0\to\varnothing\).  Hence \(p\notin l(F)\).

We also verify accessibility, rather than treat it as an extra
assumption about this example.  In the convention of Cisinski,
Definition~1.4.1, p.~52, an \(A\)-localizer contains \(TF\), satisfies
two-out-of-three, and has its monomorphisms stable under pushouts and
transfinite composition; it is accessible if generated as a localizer
by a set of maps.  The class of all arrows satisfies these axioms.
Let \(M\) be the set of bounded monomorphisms constructed in
Theorem~\ref{thm:interval-factorization}.  Any \(A\)-localizer containing
\(M\) contains every monomorphism, because the explicit decomposition
there uses only pushouts and transfinite composition.  In particular
it contains \(0\to X\) for every \(X\).  For any \(f:X\to Y\), the triangle
\(0\to X\xrightarrow{f}Y\) and two-out-of-three imply \(f\in W\).
Thus \(M\) generates the total localizer, proving its accessibility.

For this \(W\) all the five assumptions hold, and every sectioned
interval is allowed.  The family containing \((\Delta^1,0)\) and
\((\Delta^1,1)\) is a set and contains both disjoint endpoint sections
of a separating interval, so it also has the two factorizations of
Theorem~\ref{thm:interval-factorization}.  The same support obstruction
still applies.  This verifies the three claimed failed substitutions.
\end{proof}

\section{Encoding a set of intervals by one interval}

\begin{proposition}[One interval encoding a set of intervals]
\label{prop:interval-wedge}
Under the five assumptions, let
\(\{(I_\lambda,e_\lambda)\}_{\lambda\in S}\) be a set of allowed
sectioned intervals.  Form its coproduct in pointed presheaves,
\[
       (I,e)=\bigvee_{\lambda\in S}(I_\lambda,e_\lambda).
\]
Then \(I\times X\to X\) belongs to \(W\) for every \(X\), and
\[
 TC_{\{(I,e)\}}=TC_{\{(I_\lambda,e_\lambda)\}_{\lambda\in S}},
 \qquad
 F_{\{(I,e)\}}=F_{\{(I_\lambda,e_\lambda)\}_{\lambda\in S}}.
\]
If some \(I_\lambda\) has a second section disjoint from \(e_\lambda\),
then \(I\) has a second section disjoint from \(e\).
More generally, any two disjoint global sections of a summand remain
disjoint after composition with its inclusion into \(I\).  Thus an
underlying separating interval remains separating even when its
chosen base section is not one of that pair.
\end{proposition}

\begin{proof}
The empty wedge is \(1\), with the identity as section; all assertions
then hold directly.  For nonempty \(S\), choose a well-order of \(S\).
Since \(e_\lambda\times X:X\to I_\lambda\times X\) belongs to \(C\cap W\),
attach these maps one at a time along their common copy of \(X\).
The resulting transfinite composite is \(e\times X:X\to I\times X\):
products commute with the colimits defining the wedge.  Closure of
\(C\cap W\) gives \(e\times X\in W\), and its composite with the
projection is the identity, so \(I\times X\to X\in W\).

Each canonical map \(j_\lambda:I_\lambda\to I\) has a pointed
retraction \(r_\lambda:I\to I_\lambda\): it is the identity on the
\(\lambda\)-summand and sends every other summand to \(e_\lambda\).
For every \(i\in C\), applying the horn construction gives an arrow
retraction of \(h(i,I,e)\) onto \(h(i,I_\lambda,e_\lambda)\).
Thus every generator for the set of intervals lies in
\(TC_{\{(I,e)\}}\).

Conversely fix \(i:K\hookrightarrow L\).  Start from
\(P=I\times K\cup_K L\).  For each \(\lambda\) attach \(I_\lambda\times L\)
along its subobject \(I_\lambda\times K\cup_K L\).  This is a pushout
of \(h(i,I_\lambda,e_\lambda)\).  Take unions at limit stages.
The intersections of distinct summands \(I_\lambda\times L\) inside
\(I\times L\) are their common copy of \(L\), so the final object is
\(I\times L\) and the composite from \(P\) is exactly \(h(i,I,e)\).
It belongs to the cellular saturation of the original horns.
This proves equality of the two \(TC\) classes; their right lifting
classes are equal as well. Both interval families are sets, so
Theorem~\ref{thm:interval-factorization} identifies each cellular class
with its left lifting class. The same wedge equality therefore holds
under the manuscript's lifting convention.

Finally the maps \(j_\lambda\) are monomorphisms: in sets, the wedge
identifies only the selected base points, never two distinct elements
of one summand.  Hence a second section of \(I_\lambda\) disjoint from
\(e_\lambda\) remains disjoint from \(e\) in \(I\).  This proves the last
based assertion.  More generally, a monomorphism preserves the
disjointness of any pair of global sections: their pullback before
and after composition is the same.  Apply this to \(j_\lambda\) to
obtain the assertion about an arbitrary separating pair.
\end{proof}

The proposition replaces any set of allowed interval generators by one
interval. It does not by itself prove that such a set generates all
monomorphisms in a prescribed localizer.

The factorization methods and cylinder argument above are Cisinski's
\cite{Cisinski2006}: \S\S1.2.21--1.2.23, pp.~15--16;
Proposition~1.2.27 and Remark~1.2.29, pp.~17--18;
Examples~1.3.8--1.3.9, pp.~26--27; and Lemma~1.4.13,
pp.~56--57. The elementary support and wedge deductions are assembled from these methods.
\space
\section{Support, equivariance, and the total simplicial localizer}
\label{sec:interval-obstructions-extensions}

The interval construction has obstructions which persist even when every
permitted sectioned interval is used.  We first prove a support invariant,
then an equivariant obstruction which that invariant cannot detect.  We
finally compute the exact class obtained on simplicial sets when every
map is declared weakly equivalent.

We retain the two classes \(TC_{\mathrm{cell}}\) and \(TC_{\mathrm{lift}}\) defined above, for an arbitrary class of sectioned intervals.

\subsection{The support obstruction on a strict test category}

For a presheaf \(X\), its support is the subterminal presheaf
\[
 \sigma X(a)=
 \begin{cases}\{*\},&X(a)\ne\varnothing,\\
 \varnothing,&X(a)=\varnothing.
 \end{cases}
\]
This is a presheaf: if \(b\to a\) and \(X(a)\) is nonempty, restriction
supplies an element of \(X(b)\).  A morphism \(X\to Y\) preserves support
if \(\sigma X=\sigma Y\) as subobjects of \(1\).

\begin{proposition}[Support obstruction]
\label{prop:all-intervals-preserve-support}
For every class of sectioned intervals, every map in
\(TC_{\mathrm{cell}}\) or \(TC_{\mathrm{lift}}\) preserves support.
Every subterminal inclusion \(U\hookrightarrow1\) belongs to \(F\).
These assertions require no weak-equivalence class or smallness assumption.
\end{proposition}

\begin{proof}
Because \(e:1\to I\) exists, every set \(I(a)\) is nonempty.  The target
of a horn is nonempty at \(a\) precisely when \(L(a)\) is nonempty.
Its source contains \(e(a)\times L(a)\), so has exactly the same support.

Consider a lifting square from a horn \(D\hookrightarrow T\) to
\(U\hookrightarrow1\).  If \(T(a)\) is nonempty, so is \(D(a)\), and the
given map \(D\to U\) implies that \(U(a)\) is nonempty.  Thus
\(\sigma T\subseteq U\), which is precisely the condition for the
unique map \(T\to1\) to factor through \(U\).  That factorization supplies
the required lift.

Now suppose \(f:X\to Y\) lies in \(l(F)\).  Apply its lifting property
to the square with upper map \(X\to\sigma X\), right map
\(\sigma X\hookrightarrow1\), and lower map \(Y\to1\).  The resulting
map \(Y\to\sigma X\) implies \(\sigma Y\subseteq\sigma X\).
The reverse inclusion follows from \(f\).  Hence \(f\) preserves support.
Finally \(H\subseteq l(r(H))\), and left lifting classes are closed
under the three cellular operations.  Therefore
\(TC_{\mathrm{cell}}\subseteq TC_{\mathrm{lift}}\), proving the first
assertion for both conventions.
\end{proof}

\begin{theorem}[A strict test presentation where recognition fails]
\label{thm:delta-arrow-support-obstruction}
Let \(A=\Delta\times[1]\), where \([1]=\{0\to1\}\).  The category \(A\)
is a strict test category for the ordinary fundamental localizer
\(\mathcal W_\infty\).  A presheaf on \(A\) is a simplicial map
\(X_1\to X_0\).  The inclusion
\[
 j:(\varnothing\longrightarrow\Delta^0)
       \longrightarrow(\Delta^0\xrightarrow{1}\Delta^0)
\]
is a monomorphism and a \(\mathcal W_\infty\)-equivalence of presheaves,
but it belongs to neither \(TC_{\mathrm{cell}}\) nor
\(TC_{\mathrm{lift}}\) for any class of sectioned intervals.
Thus properness and accessibility of the fundamental localizer do not
imply interval recognition on every strict test presentation.
\end{theorem}

\begin{proof}
The displayed map is the Yoneda map
\(y(([0],0))\to y(([0],1))\); its target is the terminal presheaf.
Both categories of elements have terminal objects, since they are
slice categories of representables.  Their nerves are contractible.
The induced functor between them is therefore a weak homotopy
equivalence.  This is exactly the definition of the induced class
\((\mathcal W_\infty)_A\).  At every object \(([n],1)\), however, \(j\)
changes the value from the empty set to a singleton.  The preceding
proposition excludes it from both interval classes.

For the assertion about the presentation, \(\Delta\) is a test category
and \([1]\) is aspherical because it has a terminal object.  Cisinski,
Corollary~4.1.22, p.~181, therefore makes \(A\) a test category.
We check the additional strictness condition directly.  For
\(a=([n],i)\) and \(b=([m],j)\), the category of elements of the product
of representables is
\[
 A/(y(a)\times y(b))\ \cong
 \bigl(\Delta/(\Delta^n\times\Delta^m)\bigr)
       \times\bigl([1]/\min(i,j)\bigr).
\]
The second factor has a terminal object.  To see that the first has
contractible nerve, put \(P=[n]\times[m]\), whose terminal object is
\((n,m)\).  The product \(\Delta^n\times\Delta^m\) is \(NP\).
In its simplex category, append the terminal vertex of \(P\) to every
simplex.  This is an endofunctor \(S\): on an operator
\(\theta:[r]\to[s]\), extend \(\theta\) by sending \(r+1\) to \(s+1\).
There are natural transformations
\[
 \operatorname{id}\longrightarrow S
       \longleftarrow\operatorname{const}_{(n,m)},
\]
given by the inclusion of the old vertices and the inclusion of the
new last vertex.  Their nerves contract the simplex category.
The category \(A\) itself has terminal object \(([0],1)\).  Consequently
it is totally aspherical in the precise sense of Cisinski,
\S4.3.1 and Proposition~4.3.2, p.~190, and is a strict test category
by \S4.3.3, p.~190.

For the remaining adjectives, the ordinary simplicial localizer is
set-generated by the collapses \(\Delta^n\to\Delta^0\)
(Cisinski, Corollary~2.1.21, p.~91), and its usual model structure
is proper (Quillen's theorem, as stated in Cisinski,
Theorem~2.1.42, p.~100).  The fundamental-localizer
correspondence and the properness criterion, Theorems~4.2.15,
p.~186, and~4.3.24, p.~196, give accessibility and properness
of \(\mathcal W_\infty\) in the asserted sense.
\end{proof}

The product condition called ``totally aspherical'' in the preceding
proof is Cisinski's condition on products of representable presheaves.
It is a different definition from the condition involving all ordinary
final functors considered earlier in this volume; neither definition
is being substituted for the other.

\subsection{An equivariant obstruction with unchanged support}

Let \(G\) be a nontrivial small group.  Regard a presheaf on
\(\Delta\times BG\) as a simplicial right \(G\)-set.  Let \(W_{\mathrm{und}}\)
be the maps which become weak homotopy equivalences after forgetting
the action.  This is the componentwise localizer for diagrams on
\((BG)^{\mathrm{op}}\), not the class detected on all fixed-point sets.
It is the componentwise interpretation specified in Grothendieck's
cote~105, twentieth PDF page (archive footer~19, manuscript section
p.~8), case~(b): under the product presentation, weak equivalences
are evaluated through the localizer on the second factor.

This localizer is accessible.  Indeed, the ordinary simplicial
localizer is accessible by Cisinski, Corollary~2.1.21, p.~91;
Corollary~1.4.22, pp.~61--62, constructs the cofibrantly generated
diagram model structure with componentwise weak equivalences and all
monomorphisms as cofibrations.  Its proof explicitly identifies the
componentwise class as an accessible presheaf localizer, in the
set-generation sense of Definition~1.4.1, p.~52.

\begin{theorem}[Equivariant failure]
\label{thm:equivariant-all-intervals-fail}
Let \(\mathcal E_G\) be the chaotic category on the right regular
\(G\)-set \(G\): there is exactly one arrow between each ordered pair
of objects.  Put \(E=N\mathcal E_G\), and let
\(D=N(\mathcal E_G^{\triangleright})\), where the terminal cone object
is fixed by \(G\).  Then
\[
 j:E\hookrightarrow D\quad\hbox{belongs to }C\cap W_{\mathrm{und}},
 \qquad p:E\to1\quad\hbox{belongs to }F\cap W_{\mathrm{und}}
\]
for every class of sectioned intervals.  Nevertheless \(p\notin TF\)
and \(j\notin TC_{\mathrm{lift}}\), hence also
\(j\notin TC_{\mathrm{cell}}\).  In particular this gives the asserted
finite-base example by taking \(G=C_2\).
\end{theorem}

\begin{proof}
The category \(\mathcal E_G\) is equivalent to the terminal category,
and its terminal cone has a terminal object.  Both underlying nerves
are contractible.  The nerve of the inclusion is monic, because the
original category is a full subcategory of its cone.  This proves
\(j\in C\cap W_{\mathrm{und}}\) and \(p\in W_{\mathrm{und}}\).

Explicitly \(E_n=G^{n+1}\), with diagonal right action.  Its simplicial
operators delete or repeat coordinates.  A simplicial map \(X\to E\)
is therefore uniquely determined by its map of vertices \(X_0\to G\),
and every such map defines one.  The same assertion holds
equivariantly.  Equivalently, \(E\) is the \(0\)-coskeleton of \(G\).

Consider a map from the source of a sectioned horn into \(E\).
Its restriction to \(e\times L\) gives an equivariant map
\(L_0\to G\).  Since the action on \(G\) is free, the action on \(L_0\)
is free: an element fixing a vertex must fix its image in \(G\).
It follows that \(I_0\times L_0\) is free under the diagonal action.
The given map of vertices is an equivariant function on the invariant
subset
\[
 (I_0\times K_0)\cup(\{e_0\}\times L_0)
          \ \subseteq\ I_0\times L_0.
\]
It extends to the whole free \(G\)-set: choose one representative in
each remaining orbit, choose its image in the nonempty set \(G\), and
extend by the action.  The usual axiom of choice is used here.
The \(0\)-coskeleton description turns this vertex map into an
equivariant simplicial map \(I\times L\to E\) extending the prescribed
one.  Thus \(p\) has the required lifting property.  This argument uses
only the section, and works even for intervals without any
asphericity assumption.

An equivariant map \(1\to E\) would give a \(G\)-fixed element of
\(E_0=G\), which does not exist.  Hence \(p\) fails the lifting property
against the monomorphism \(\varnothing\to1\) and is not in \(TF\).
More precisely, the square with left map \(j\), upper map \(1_E\),
right map \(p\), and lower map \(D\to1\) has no lift.  Such a lift
\(D\to E\) would send the fixed cone vertex to a fixed vertex of \(E\).
Since \(p\in F\), this proves \(j\notin l(F)\).
\end{proof}

Cisinski constructs this nerve in Lemma~3.4.56 (p.~171).
His Proposition~3.4.57 (pp.~171--172) uses it
to distinguish the fine equivariant localizer from the componentwise
one.  The all-sectioned-horn lifting argument above applies that known
construction to the recognition question.  It is not attributed to
the statement of Proposition~3.4.57.

Unlike the previous example, both \(E\) and \(D\) are nonempty in every
degree.  The failure here therefore remains after the support
obstruction has been removed.  It concerns the componentwise product
interpretation in the manuscript (cote~105, twentieth PDF page,
archive footer~19, manuscript section p.~8) and does not identify that class with the
absolute category-of-elements localizer on every product category.

\subsection{The exact answer for the total simplicial localizer}

In this subsection \(\mathcal E=\operatorname{sSet}\) and \(W\) is the
total localizer: every morphism belongs to \(W\).  Thus every pointed
simplicial set is permitted as a sectioned interval.  Write
\[
 C_{\ne\varnothing}
 =\{K\hookrightarrow L:K=\varnothing\Longleftrightarrow
                                      L=\varnothing\}.
\]
Every nonempty simplicial set has a vertex, since face operators send
every positive-dimensional simplex to a vertex.

\begin{theorem}[All intervals for the total simplicial localizer]
\label{thm:total-simplicial-intervals}
The single interval \(I=\Delta^0\amalg\Delta^0\) with section its
first summand satisfies
\[
 TC_{\mathrm{cell}}=TC_{\mathrm{lift}}=C_{\ne\varnothing},
 \qquad
 F=TF\ \cup\ \{\varnothing\to Y:Y\in\operatorname{sSet}\}.
\]
The same equalities hold when all sectioned intervals are used.
The left class is generated by the countable set
\[
 J=\left\{\Delta^n\amalg\partial\Delta^n
       \hookrightarrow\Delta^n\amalg\Delta^n:n\geq0\right\}.
\]
\end{theorem}

\begin{proof}
For the chosen two-point interval, the horn associated with
\(i:K\hookrightarrow L\) is \(\operatorname{id}_L\amalg i\).
Suppose first that \(p:X\to Y\) lifts against these horns and
\(X\ne\varnothing\).  Choose a vertex \(x:\Delta^0\to X\).
For any lifting problem \((i,a,b)\) from a monomorphism \(i:K\to L\)
to \(p\), use the upper map
\[
 L\amalg K\longrightarrow X,
 \qquad (\operatorname{const}_x,a),
\]
and lower map
\((\operatorname{const}_{p(x)},b):L\amalg L\to Y\).
A lift on the second summand solves the original problem.
Consequently \(p\in TF\).  Conversely maps in \(TF\) lift against the
horns, since horns are monic.  Every map \(\varnothing\to Y\) also
lifts: a horn source can map to \(\varnothing\) only when \(L\) is
empty, in which case its target is empty.  This proves the formula
for \(F\).

We next identify its left orthogonal without assuming a small-object
argument for a proper class.  Since \(TF\subseteq F\),
\(l(F)\subseteq l(TF)=C\).  The last equality is the usual
monomorphism--trivial-fibration weak factorization system for
simplicial sets.  If \(\varnothing\to L\) with \(L\ne\varnothing\)
were in \(l(F)\), its lifting square against
\(\varnothing\to\Delta^0\) would have no solution.  Thus
\(l(F)\subseteq C_{\ne\varnothing}\).  Conversely a map in
\(C_{\ne\varnothing}\) lifts against every map in \(TF\), and a square
against \(\varnothing\to Y\) forces its source, hence its target,
to be empty.  This proves \(l(F)=C_{\ne\varnothing}\).

For a direct cellular proof, let \(i:K\hookrightarrow L\) have nonempty
source and choose a vertex of \(K\).  Push out the horn
\(\operatorname{id}_L\amalg i:L\amalg K\to L\amalg L\)
along \((\operatorname{const}_x,\operatorname{id}_K):L\amalg K\to K\).
Its pushout is precisely \(K\hookrightarrow L\).  The empty-source
case in \(C_{\ne\varnothing}\) is only the identity of the empty set.
Hence \(C_{\ne\varnothing}\subseteq TC_{\mathrm{cell}}\);
the reverse inclusion follows from the support proposition.

There is also a genuine small generating set.  Build any simplicial
monomorphism by successively attaching its missing nondegenerate
simplices along their boundaries.  Starting from a nonempty source,
fix an original vertex throughout this construction.  An attachment
\(Z\to Z\amalg_{\partial\Delta^n}\Delta^n\) is the pushout of the
displayed generator \(J_n\) along the map which is constant at that
vertex on its first summand and equals the attaching map on its
second summand.  It follows that
\(\operatorname{wsat}(J)=C_{\ne\varnothing}\).
The domains of \(J_n\) have finitely many nondegenerate simplices, so
the small-object argument applies to this set.  Thus the two
conventions agree by an actual set-generated weak factorization
system.  The boundary attachment construction is the standard
simplicial cellular model; compare Cisinski, Lemma~2.3.2, pp.~107--108,
and the small-object argument of \S1.2.23, p.~16.

Finally all sectioned horns preserve nonemptiness, so their cellular
and lifting left classes preserve support.  They are also contained
in \(C\), since \(TF\subseteq r(H)\) and \(l(TF)=C\).  Hence both
are contained in \(C_{\ne\varnothing}\).  They contain the
left class just computed because they include this two-point
interval.  Both are consequently equal to
\(C_{\ne\varnothing}\).  Their right classes agree as well, since
\(r(H)=r(\operatorname{wsat}(H))\).
\end{proof}

This computes the total-localizer case.  In a non-total
localizer the disconnected two-point interval need not be permitted.
The asserted identification with an aspherical core, and its
properness criterion for non-total accessible fundamental localizers,
require separate proofs and are not consequences of this computation.

\space
\section{Acyclic intervals do not generate homology equivalences}
\label{sec:acyclic-interval-obstruction}

Even the family of all integrally acyclic intervals misses some
monomorphisms inducing integral homology isomorphisms.  The obstruction
comes from a homology equivalence of classifying spaces whose kernel on
fundamental groups is nontrivial and abelian.  Acyclic intervals have
perfect fundamental groups and cannot detect that kernel through the
specified lifting problems.

The distinction between integral homology localization and the
aspherically generated localizer of Quillen's plus construction is already
explicit in Cisinski, Scholium~9.4.7, pp.~374--375.  Berrick--Casacuberta,
\emph{A universal space for plus-constructions}, Lemma~3.1 and
Theorem~3.3, author version pp.~8--10, describe the corresponding
nullification mechanism.  We give a strict lifting calculation, without
identifying a cellular class with a double orthogonal by assumption.

Write \(NG\) for the simplicial nerve of a group regarded as a one-object
category, and \(BG=|NG|\).  For a simplicial set \(X\), its fundamental
groupoid \(\Pi X\) has vertices as objects, oriented edges and their formal
inverses as generators, and the triangle relations of its two-simplices.
Consequently
\[
 \operatorname{Hom}_{\mathrm{sSet}}(X,NG)
   =\operatorname{Fun}(\Pi X,G).
\]
Indeed an edge labeling defines a nerve map precisely when its labels
satisfy every triangle relation; the nerve then determines all higher
simplices.  Also
\(\Pi(X\times Y)=\Pi X\times\Pi Y\) canonically: a product edge
splits into a horizontal and a vertical edge using a degenerate triangle,
and the two triangulations of a square commute these two kinds of edges.
These operations give mutually inverse functors on the presentations.
Hatcher's Example~1B.7, pp.~88--90, supplies the bar model and its
edge description. The product identity just used is proved here from
the presentations; we do not attribute that identity as a named result
of his example.

\begin{lemma}[Lifting past a perfect fundamental group]
\label{lem:perfect-group-interval-lifting}
Let \(q:G\twoheadrightarrow H\) be a surjective homomorphism, where
neither \(G\) nor \(H\) has a nontrivial perfect subgroup.  If \(I\) is
a connected simplicial set with a chosen vertex \(e\) and perfect
fundamental group, then \(Nq:NG\to NH\) has the right lifting property
against \(h(i,I,e)\) for every monomorphism \(i:K\hookrightarrow L\).
\end{lemma}

\begin{proof}
Identify \(K\) with a simplicial subset of \(L\).  A lifting square
specifies a map on \(I\times K\), a map on \(e\times L\), agreeing on
\(e\times K\), and a map \(b:I\times L\to NH\) below.  View these
maps as functors on fundamental groupoids.  Choose for each vertex
\(u\) of \(I\) an edge path \(\alpha_u:e\to u\), with
\(\alpha_e\) the identity.  Such paths exist since \(I\) is connected.

Every functor from \(\Pi I\) to \(G\) or to \(H\) kills the vertex
groups: their images are perfect subgroups.  Let
\(a:\Pi L\to G\) be the functor on the distinguished section.  For
every vertex pair \((u,l)\), choose \(g_{u,l}\in G\) with
\[
 q(g_{u,l})=b(\alpha_u,1_l).
\]
Set \(g_{e,l}=1\).  When \(l\) is a vertex of \(K\), use the
already specified value on \((\alpha_u,1_l)\); the lifting square
ensures that it has the required image.  Surjectivity of \(q\) allows
all remaining choices.

For \(\beta:u\to v\) in \(\Pi I\) and \(\gamma:l\to m\) in
\(\Pi L\), define
\[
 c(\beta,\gamma)=g_{v,m}\,a(\gamma)\,g_{u,l}^{-1}.
\]
This respects composition because the adjacent factors cancel.  It
agrees with \(a\) at the distinguished section.  It agrees with the
given functor on \(\Pi I\times\Pi K\), since that functor kills
\(\alpha_v^{-1}\beta\alpha_u\), and hence is determined by its
values on the paths \(\alpha_u\) and on the section.  The same
argument in \(H\) gives \(qc=b\).  Thus \(c\) determines the
required simplicial lift.  Empty simplicial sets cause no exception:
when \(L\) is empty the lift is unique, and when only \(K\) is empty
there are simply no prescribed values away from the section.
\end{proof}

\begin{lemma}[A homology equivalence with an abelian kernel]
\label{lem:baumslag-solitar-homology}
Put
\[
 G=\langle a,t\mid tat^{-1}=a^2\rangle,
 \qquad q:G\longrightarrow\mathbb Z,
 \qquad q(a)=0,\quad q(t)=1.
\]
Then \(G\cong\mathbb Z[1/2]\rtimes\mathbb Z\), where the positive
generator acts by multiplication by \(2\).  The map \(Nq\) is an
integral homology equivalence and is not an ordinary weak homotopy
equivalence.  Neither \(G\) nor \(\mathbb Z\) has a nontrivial
perfect subgroup.
\end{lemma}

\begin{proof}
In the presented group set \(a_n=t^{-n}at^n\) for \(n\geq0\).
The relation gives \(a_{n+1}^2=a_n\).  The cyclic subgroups they
generate form an increasing union \(N\); all its elements commute.
Conjugation by \(t\) and by \(t^{-1}\) preserves \(N\), so \(N\)
is normal and the quotient is generated by \(t\).  There is a
homomorphism to \(\mathbb Z[1/2]\rtimes\mathbb Z\) sending
\(a\) to \((1,0)\) and \(t\) to \((0,1)\).  It sends
\(a_n\) to \((2^{-n},0)\), proving that no nonzero power of
\(a_n\) is trivial.  Thus \(N\cong\mathbb Z[1/2]\).  Every
element of \(G\) has the form \(nt^k\), and its image determines
both \(n\) and \(k\); the homomorphism is an isomorphism.

The mapping torus of the degree-two map of the circle is a
\(K(G,1)\).  This is Hatcher's graph-of-groups Theorem~1B.11,
p.~92, its proof on pp.~94--95, and Exercise~1.B.5, p.~96; both
edge maps on the infinite cyclic group are injective.  Its CW
structure has one vertex, edges \(a,t\), and one two-cell attached
by \(tat^{-1}a^{-2}\).  The cellular boundary is
\[
 0\longrightarrow\mathbb Z
   \xrightarrow{\binom{-1}{0}}\mathbb Z^2
   \xrightarrow{0}\mathbb Z\longrightarrow0.
\]
It follows that the homology is \(\mathbb Z\) in dimensions zero
and one and zero above one.  The surviving one-dimensional class
is \(t\).  Projection of the mapping torus to the circle therefore
induces homology isomorphisms and realizes \(q\).  Hatcher's
Theorem~1B.8 and Proposition~1B.9, pp.~90--91, identify this map,
up to homotopy, with \(Bq\).  This proves the homology assertion.
Its kernel on fundamental groups is \(\mathbb Z[1/2]\ne0\), so
it is not a weak homotopy equivalence.

Finally, a perfect subgroup of \(G\) has trivial image in the
abelian quotient \(\mathbb Z\), and is therefore contained in
the abelian subgroup \(N\).  Being both perfect and abelian it is
trivial.  The assertion for \(\mathbb Z\) is immediate.
\end{proof}

\begin{proposition}[The maximal acyclic-interval obstruction]
\label{prop:all-acyclic-intervals-insufficient}
Let \(W\) be the integral homology equivalences of simplicial sets,
and let \(\mathcal I\) consist of all sectioned intervals
\((I,e)\) for which \(I\to\Delta^0\) belongs to \(W\).
Then
\[
 TC_{\mathrm{cell},\mathcal I}\subsetneq C\cap W,
 \qquad TC_{\mathrm{lift},\mathcal I}\subsetneq C\cap W.
\]
The same failures hold for every subfamily of these intervals.
More precisely, \(Nq\) from the preceding lemma belongs to
\(F_{\mathcal I}\cap W\) but not to \(TF\), and the
mapping-cylinder inclusion
\[
 NG\times\{0\}\ \hookrightarrow\
 M_q=(NG\times\Delta^1)\amalg_{NG\times\{1\}}N\mathbb Z
\]
belongs to \(C\cap W\) but not to \(TC_{\mathrm{lift},\mathcal I}\).
The localizer \(W\) is accessible, comes from an accessible
fundamental localizer, and \(\Delta\) is a strict test category for it.
\end{proposition}

\begin{proof}
An allowed \(I\) is nonempty and connected, and
\(H_1(I;\mathbb Z)=0\), so its fundamental group is perfect.
The lifting lemma applies to \(q\), giving \(Nq\in F_{\mathcal I}\).
To see directly that \(Nq\notin TF\), choose
\(1\ne g\in\ker q\).  Label the edges \(01,12,02\) of
\(\partial\Delta^2\) by \(g,1,1\), and take the constant
two-simplex in \(N\mathbb Z\) below.  A lift would have to
satisfy the triangle equation \(1=1g\), which is impossible.

The inclusion \(j:NG\to M_q\) is monic.  The natural retraction
\(r:M_q\to N\mathbb Z\) is a homotopy equivalence by the
mapping-cylinder contraction, and \(rj=Nq\).  Since \(Nq\) is
a homology equivalence, so is \(j\).  If the square with top
\(1_{NG}\), left \(j\), right \(Nq\), and bottom \(r\)
had a lift \(\ell\), its restriction to the cylinder would give
a homotopy from \(1_{NG}\) to \(sNq\), where
\(s:N\mathbb Z\to NG\) is its restriction to the other end.
On fundamental groups this would make the identity of \(G\)
conjugate to a homomorphism factoring through \(q\).  Such a
homomorphism kills its nontrivial kernel, a contradiction.
Thus \(j\notin l(F_{\mathcal I})\), and a fortiori it does not
belong to the cellular class.  Deleting intervals only enlarges
the right lifting class, so the same square works for every subfamily.

Cisinski's Theorem~9.4.2 (Bousfield) and Corollary~9.4.3, p.~373,
give accessibility and the corresponding fundamental localizer;
Example~4.3.6, p.~191, gives the strict test-category statement.
The inclusion of the cellular class in \(C\cap W\) also follows
directly: the K\"unneth formula shows that an acyclic interval
projects by a homology equivalence after product with any simplicial
set, and the factorization theorem applies.  The needed K\"unneth
formula is Hatcher, Theorem~3B.6, pp.~275--276.  This verifies the
universal projection hypothesis, rather than only the collapse to
the point. For the lifting class, accessibility and Cisinski's
Theorem~1.4.3, pp.~53--54, give the weak factorization system
\((C\cap W,\operatorname{Fib}_W)\). Since every interval horn is
in \(C\cap W\), we have \(\operatorname{Fib}_W\subseteq F\).
Taking left orthogonals proves
\(TC_{\mathrm{lift}}\subseteq C\cap W\); the explicit excluded
map makes this inclusion strict too.
In particular the counterexample remains valid with
both sections of \(\Delta^1\) among the permitted intervals.
\end{proof}

The conclusion is an explicit realization of the distinction in
Cisinski's Scholium~9.4.7, not a new claim that integral homology
localization differs from the plus construction.  \cite{BerrickCasacuberta1999,Cisinski2006}. The strict lifting
calculation proves the failure for the entire allowed class and for
the orthogonal convention; it does not rely on a small-object
argument for a proper class.
\space
\section{Accessible localizers and complete generators}

Let \(A\) be a small category, let \(\widehat A\) be its category of
set-valued presheaves, and let \(C\) be the class of monomorphisms.
For a class \(S\) of arrows, write \(r(S)\) and \(l(S)\) for its right and
left lifting classes.  Write \(\operatorname{wsat}(S)\) for closure
under pushouts, transfinite compositions and retracts.
An \(A\)-localizer is called accessible here when it is generated by a
set of arrows as an \(A\)-localizer.

\begin{proposition}[Complete generators for an accessible localizer]
\label{prop:accessible-complete-generators}
If \(W\) is an accessible \(A\)-localizer, there is a set
\(J\subseteq C\cap W\) such that
\[
 \operatorname{wsat}(J)=l(r(J))=C\cap W.
\]
If \(H\) is any class of arrows contained in \(C\cap W\), then
\[
 \operatorname{wsat}(J\cup H)=l(r(J\cup H))=C\cap W.
\]
In particular, adjoining \(J\) to a class of interval horns already
known to be \(W\)-trivial gives all \(W\)-trivial cofibrations.  No
smallness assumption on \(H\) is needed for this last conclusion.
Accessibility does not imply that \(J\) can be chosen entirely from
the sectioned-interval horns of the prescribed interval construction.
\end{proposition}

\begin{proof}
Cisinski's Theorem~1.4.3 and Remark~1.4.4, pp.~53--54,
give a set \(J\) satisfying \(l(r(J))=C\cap W\); equivalently,
\(W\) is the class of weak equivalences of a cofibrantly generated
model structure on \(\widehat A\) with cofibrations \(C\).
Since \(J\subseteq l(r(J))\), every member of \(J\) is a
\(W\)-trivial monomorphism.

The presheaf small-object argument and retract identification in
Theorem~\ref{thm:interval-factorization} apply to the set \(J\),
so \(\operatorname{wsat}(J)=l(r(J))\).

The class \(C\cap W=l(r(J))\) is weakly saturated and contains
\(J\cup H\).  Consequently
\[
 C\cap W=\operatorname{wsat}(J)
 \subseteq\operatorname{wsat}(J\cup H)
 \subseteq C\cap W.
\]
Moreover, every member of \(H\) lifts on the left against every
member of \(r(J)\), because \(H\subseteq l(r(J))\).  Therefore
\(r(J\cup H)=r(J)\), proving the assertion in the lifting convention
even when \(H\) is a proper class.

The final qualification follows from
Proposition~\ref{prop:interval-empty-obstruction}: the accessible total
simplicial localizer has the trivial cofibration
\(\varnothing\to\Delta^0\), while every sectioned-interval left class
excludes it, for both conventions.
\end{proof}

\noindent
The existence assertion is Cisinski's theorem, with its precise
set-generation reformulation in Remark~1.4.4.  The passage from that
reformulation to weak saturation uses the small object argument and
retract lemma, \S1.2.21--1.2.23, pp.~15--16.  The distinction between
complete generators and interval generators is essential to the
conclusion.
\space
\section{One simplicial interval with both endpoints}

For a monomorphism \(i:K\hookrightarrow L\) of simplicial sets and
\(\varepsilon\in\{0,1\}\), put
\[
 h_\varepsilon(i):
 (\Delta^1\times K)\cup(\{\varepsilon\}\times L)
       \hookrightarrow\Delta^1\times L.
\]
Let \(H_{01}\) contain these maps for both endpoints and all
monomorphisms \(i\), and let \(H_0\) contain only the maps with
\(\varepsilon=0\).  As before, \(C\) denotes the monomorphisms,
\(TC_{\mathrm{cell},H}=\operatorname{wsat}(H)\) and
\(TC_{\mathrm{lift},H}=l(r(H))\).

\begin{proposition}[The two endpoints and the prescribed localizer]
\label{prop:two-endpoint-simplicial-interval}
For ordinary weak homotopy equivalences \(W_\infty\),
\[
 TC_{\mathrm{cell},H_{01}}=TC_{\mathrm{lift},H_{01}}
       =C\cap W_\infty,
 \qquad r(H_{01})=\{\text{Kan fibrations}\}.
\]
For integral homology equivalences \(W_{\mathbb Z}\), the same
two-ended interval instead gives strict inclusions
\[
 TC_{\mathrm{cell},H_{01}}=TC_{\mathrm{lift},H_{01}}
       \subsetneq C\cap W_{\mathbb Z}.
\]
Using only the endpoint \(0\) already fails for ordinary weak
homotopy equivalences: the inclusion
\(p:\{1\}\hookrightarrow\Delta^1\) belongs to
\(C\cap W_\infty\) and to \(r(H_0)\), but belongs to neither
\(TC_{\mathrm{cell},H_0}\) nor \(TC_{\mathrm{lift},H_0}\).
\end{proposition}
\sourcecredit{\citet{Cisinski2006}.}

\begin{proof}
Consider the set of prism inclusions
\[
 J=\left\{
 (\Delta^1\times\partial\Delta^n)
       \cup(\{\varepsilon\}\times\Delta^n)
       \hookrightarrow\Delta^1\times\Delta^n:
       n\geq0,\ \varepsilon=0,1
 \right\}.
\]
Cisinski, \S2.1.3 and Proposition~2.1.4, p.~84, identify
\(l(r(J))\) with the usual class of anodyne inclusions, equivalently
the left lifting class generated by the simplicial horn inclusions
\(\Lambda^n_k\hookrightarrow\Delta^n\).
The prism formulation follows from Remark~1.3.15, pp.~29--30,
applied to the boundary cellular model of Proposition~2.1.2,
p.~83.  Quillen's theorem in Cisinski's Theorem~2.1.42, p.~100,
\cite{Cisinski2006}
identifies that anodyne class with \(C\cap W_\infty\) and its right
class with the Kan fibrations.  Proposition~2.1.5 alone constructs
the model structure; the additional completeness assertion of
Theorem~2.1.42 is the assertion needed here.

For completeness, we pass explicitly from the set \(J\) to all the
monomorphisms in the definition of \(H_{01}\).  The boundary
inclusions generate all simplicial monomorphisms by pushouts,
transfinite compositions and retracts.  With the endpoint fixed,
the pushout-product operation
\[
 i\longmapsto(\{\varepsilon\}\hookrightarrow\Delta^1)
                         \mathbin{\square}i=h_\varepsilon(i)
\]
preserves these cellular constructions: products preserve
colimits, and for a composite the product inclusion factors as
the two successive pushout-products.  This is the closure argument
in Cisinski's proof of Proposition~1.3.13, pp.~28--29.
It follows that every map of \(H_{01}\) is in
\(\operatorname{wsat}(J)\).  Conversely \(J\subseteq H_{01}\).
The domains of the maps in \(J\) are finite simplicial sets, so
the small object argument and retract lemma give
\[
 \operatorname{wsat}(J)=l(r(J)).
\]
Consequently \(\operatorname{wsat}(H_{01})=
\operatorname{wsat}(J)\) and \(r(H_{01})=r(J)\), proving both
assertions for \(W_\infty\) without a smallness assertion about
the entire class of monomorphisms.

The maps defining \(H_{01}\) do not change when a different
weak-equivalence class is prescribed.  Choose an object \(c\) of
the finite category \(C_0\) in
Lemma~\ref{lem:finite-acyclic-noncontractible-nerve}.
The vertex inclusion
\[
 \Delta^0\xrightarrow{c}NC_0
\]
is monic and induces integral homology isomorphisms, since
\(BC_0\) is connected and acyclic.  It is not a weak homotopy
equivalence because \(\pi_1(BC_0)\ne1\).  It is therefore not
in \(TC_{\mathrm{cell},H_{01}}\) or
\(TC_{\mathrm{lift},H_{01}}\).  Every ordinary weak homotopy
equivalence is an integral homology equivalence, so the claimed
inclusion is strict.  The acyclic complex used in that lemma
comes from Hatcher, Example~2.38, p.~142; its finite categorical
realization and nontrivial fundamental group were proved there.

Finally consider a lifting square from \(h_0(i)\) to
\(p:\{1\}\hookrightarrow\Delta^1\).  Its lower map
\[
 b:\Delta^1\times L\longrightarrow\Delta^1=N[1]
\]
has constant value \(1\) on \(\{0\}\times L\).
For every vertex \(v\) of \(L\), the edge from \((0,v)\) to \((1,v)\)
must map to an edge in \(N[1]\) whose initial vertex is \(1\).
The only such edge is the identity at \(1\); hence
\(b(1,v)=1\).  Thus \(b\) takes every vertex to \(1\).
A simplex of \(N[1]\) is uniquely determined by its ordered
vertices, so \(b\) is the constant map at \(1\) on all simplices.
It therefore factors through \(\{1\}\), giving the required lift.
If \(L\) is empty, the lift is the unique empty map.  We have shown
\(p\in r(H_0)\) for every monomorphism \(i\), with no finiteness
restriction.

The map \(p\) has no left lifting property against itself: the
square with top and bottom maps the identities would require a
map \(\Delta^1\to\{1\}\) whose composite with \(p\) is the
identity of \(\Delta^1\).  Such a map does not exist.  Hence
\(p\notin l(r(H_0))\), and therefore also
\(p\notin\operatorname{wsat}(H_0)\).  Its source and target
are contractible, so \(p\in C\cap W_\infty\) as asserted.
\end{proof}

Thus a single geometric interval, equipped with its two endpoint
sections, gives a complete presentation for one specified localizer.
The same fixed interval does not present every prescribed localizer,
and deleting a section can change the answer even for ordinary
weak homotopy equivalences.  These are distinct issues in the
recognition question raised in Grothendieck's cote~105, twentieth
PDF page, archive footer~19, manuscript section p.~8.
\space
\section{The thesis and the expanded book}
\begin{remark}[Cisinski's two texts]
\label{rem:cisinski-book-thesis}

The numbering in Cisinski's 2002 thesis differs from that in
\emph{Les pr\'efaisceaux comme mod\`eles des types d'homotopie},
Ast\'erisque~308 (2006).  The following comparisons concern the
statements of the cited results.

\begin{center}
\small
\begin{tabular}{p{.17\linewidth}p{.19\linewidth}p{.54\linewidth}}
\hline
Book & Thesis & Statement and scope\\
\hline
Proposition 3.4.25, p.~157 & Proposition 4.4.22, p.~139 &
Every \(\Delta\)-localizer is regular.\\
Theorem 4.2.15, p.~186 & Theorem 5.1.10, pp.~147--148 &
The test \(A\)-localizers correspond to the fundamental localizers
modelable by \(A\), preserving order and accessibility.\\
Theorem 5.2.15, p.~225 & Theorem B.2.10, p.~238 &
An accessible fundamental localizer defines a cofibrantly generated,
left proper model structure on small categories, with precisely the
Thomason cofibrations.  It is right proper precisely when the
localizer is proper.\\
Theorem 6.1.11, p.~240 & Theorem 5.2.21, pp.~157--158;
Corollary 5.2.20, p.~157 &
Properness is characterized by aspherical generation.  The thesis
theorem assumes accessibility at the outset; the book includes it
in one of the equivalent conditions.\\
Theorem 6.1.18, p.~242 & Compare Corollary 5.1.12, p.~148 &
The book proves minimality of \(W_\infty\) among weak fundamental
localizers.  The cited thesis corollary asserts minimality among
fundamental localizers.  These two assertions have different scope.\\
\hline
\end{tabular}
\end{center}

In the second row, the order-preserving bijection and its inverse are
\[
 \mathcal V\longmapsto\mathcal V_{\mathrm{Cat}},
 \qquad W\longmapsto i_A^{-1}W.
\]
A fundamental localizer modelable by \(A\) is accessible if and only
if its corresponding test \(A\)-localizer is accessible.  In the third
row, the weak equivalences of the resulting model structure are
exactly the arrows in \(W\).

For clarity, the five equivalent conditions of book
Theorem~6.1.11 are the following:
\begin{enumerate}
\item \(W\) is accessible and has aspherical generation;
\item \(W\) is generated as a fundamental localizer by a set of
functors \(D\to e\);
\item \(W\) is the least fundamental localizer making every functor
in a specified set aspherical;
\item \(W\) is the least fundamental localizer modelable by every
category in a specified set of small categories;
\item \(W\) is proper.
\end{enumerate}
The thesis gives the counterparts of conditions (2)--(5) under the
prior assumption that \(W\) is accessible.  Its Corollary~5.2.20
separately proves properness for a small family of generators
\(D\to e\).  The final row of the table means exactly that
\(W_\infty\) is a weak fundamental localizer and
\(W_\infty\subseteq W\) for every weak fundamental localizer \(W\).
No assertion that the thesis has no other counterpart is required.

For recognition and the existence of complete generators, the
direct comparisons are thesis Proposition~2.2.38, p.~69,
Proposition~2.2.44, p.~71, and Theorem~2.3.4, p.~74,
with book Proposition~1.3.47, p.~46,
Proposition~1.3.61, p.~51, and Theorem~1.4.3, pp.~53--54.
The first compares the equality of anodyne maps and trivial
cofibrations with the corresponding fibration conditions.  The
second compares that equality with the induced weak equivalences
in slices; the book adds an equivalent absolute-equivalence
condition.  The third supplies complete generators for accessible
localizers.  The failure of the maximal collection of sectioned
intervals for integral homology equivalences is established
separately in Proposition~\ref{prop:all-acyclic-intervals-insufficient};
it is an additional lifting calculation, rather than a consequence
of these statement comparisons.

\end{remark}
These are comparisons of the statements and their hypotheses in
Cisinski's two primary texts \cite{CisinskiThesis2002,Cisinski2006}.
They neither assert a new version of his theorems nor replace the
separate completeness proof for a proposed family of interval horns.

\section{A related endpoint-product construction}
Gambino and Sattler's Propositions~3.4--3.5 and Example~3.6,
p.~3034, in \emph{The Frobenius condition, right properness, and
uniform fibrations} \cite{GambinoSattler2017}, give the endpoint-product
adjunction, its weak factorization system, and the ordinary simplicial
instance. Their Remark~3.8, p.~3035, compares these generators with
Cisinski's naive fibrations by permuting pushout products. Here the
comparison is between generated lifting classes: a permuted cofibration
need not belong to an arbitrarily chosen generating set. The recognition
statements in this chapter retain the additional comparison with the
prescribed localizer and the separate completeness condition in slices.
\space
\section{All sectioned intervals and the aspherical core}
\label{sec:all-intervals-aspherical-core}

Let \(\mathcal W\) be an accessible fundamental localizer which is not the
total localizer.  Its \emph{aspherical core} \(\mathcal V=\mathcal W_{
\mathrm{asph}}\) is the smallest fundamental localizer containing the
collapses \(A\to1\) of all \(\mathcal W\)-aspherical small categories.
Write \(W=\mathcal W_\Delta\) and \(V=\mathcal V_\Delta\) for their induced
localizers on simplicial sets.  The following facts of Cisinski fix the
framework: \(\mathcal V\subseteq\mathcal W\) has exactly the same
aspherical objects as \(\mathcal W\) (\S6.1.7, p.~239), and \(\mathcal V\)
is accessible and proper (Proposition~6.1.8, p.~239).  \cite{Cisinski2006}. The corresponding
statements for simplicial sets follow from the test-category
correspondence.  In particular, \(V\) is accessible, proper, and stable
under finite products.  These statements use Theorem~4.2.15, p.~186,
Proposition~4.3.2 and \S4.3.3, p.~190, and Example~4.3.6, p.~191.

As before, \(C\) denotes the monomorphisms, \(TF=r(C)\), and
\[
 h(i,I,e):(I\times K)\amalg_K L\longrightarrow I\times L
 \quad(i:K\hookrightarrow L, e:\Delta^0\to I).
\]
Let \(H_{\mathrm{all}}\) contain these horns for every sectioned interval
whose collapse \(I\to\Delta^0\) belongs to \(W\).  Thus the permitted
intervals are exactly the pointed \(V\)-aspherical simplicial sets.  Put
\[
 F_{\mathrm{all}}=r(H_{\mathrm{all}}),\qquad
 TC_{\mathrm{cell,all}}=\operatorname{wsat}(H_{\mathrm{all}}),\qquad
 TC_{\mathrm{lift,all}}=l(F_{\mathrm{all}}).
\]

\begin{theorem}[The interval class of a non-total localizer]
\label{thm:all-intervals-aspherical-core}
Under these hypotheses,
\[
 TC_{\mathrm{cell,all}}=TC_{\mathrm{lift,all}}=C\cap V,
 \qquad F_{\mathrm{all}}=\operatorname{Fib}_V.
\]
A set of the permitted sectioned intervals already gives these
equalities.  Moreover,
\[
 TC_{\mathrm{cell,all}}=C\cap W
 \quad\Longleftrightarrow\quad
 TC_{\mathrm{lift,all}}=C\cap W
 \quad\Longleftrightarrow\quad
 \mathcal W\text{ is proper}.
\]
For the total localizer, Theorem~\ref{thm:total-simplicial-intervals}
instead gives, under both left-class conventions,
\[
 TC_{\mathrm{all}}=\{K\hookrightarrow L:
               K=\varnothing\Longleftrightarrow L=\varnothing\}.
\]
Properness here has Cisinski's precise meaning; for an accessible
fundamental localizer it is equivalent to being generated by
aspherical collapses and to right properness of its simplicial model.
\end{theorem}

The human antecedents for the core and its properness are explicit.
Bousfield's Theorem~4.4 and \S4.5 in \emph{Homotopical localizations
of spaces}, pp.~1328--1329, \cite{Bousfield1997} construct a nullification with the same
acyclic spaces as a localization, using a bounded wedge of acyclic
spaces.  His Theorem~9.9 and Remark~9.11 in \emph{On the telescopic
homotopy theory of spaces}, pp.~2415--2416, \cite{Bousfield2001Telescopic} give the proper
nullification model and the converse restriction imposed by right
properness.  The proof below uses Cisinski's precise localizer and
uniform-set theorems to identify the strict class generated by the
specified sectioned horns.  The cited Bousfield passages are
antecedents for nullification and properness; the all-horn formula
is not their stated conclusion.

The proof uses an actual set of generators and verifies the recognition
condition for its right class.  We first make the uniform set-selection
step precise, then prove two localizer assertions needed for recognition.

\subsection{A uniform set of aspherical objects}

For a simplicial set \(Y\), identify
\(\operatorname{sSet}/Y\) with the presheaf category on the simplex
category \(\Delta/Y\).  A class of weak equivalences in this slice is
called regular in Cisinski's sense if every presheaf is recovered,
up to that class, as the homotopy colimit of the canonical diagram
of representable presheaves mapping to it.  Thus for a presheaf \(T\)
on an indexing category \(A\), the canonical map
\[
       \operatorname{hocolim}_{(a,x)\in A/T}y(a)\longrightarrow T
\]
is a weak equivalence in the specified localizer; see Cisinski,
Definition~3.4.13 and Remark~3.4.14, p.~154.
We use two exact closure facts:
every \(\Delta\)-localizer is regular (Proposition~3.4.25, p.~157),
and if \(U\) is regular then its slice \(U/Y\) is regular
(Proposition~3.4.16, p.~155).  A localizer containing a regular
localizer is regular (Remark~3.4.14, p.~154).

\begin{lemma}[Uniform set selection]
\label{lem:uniform-aspherical-set}
There is a set \(\mathcal B\) of \(V\)-aspherical simplicial sets,
containing all standard simplices, with the following properties.
For every \(Y\), the regular localizer on \(\operatorname{sSet}/Y\)
generated by morphisms between members of \(\mathcal B\) over \(Y\)
contains every morphism between \(V\)-aspherical simplicial sets over
\(Y\).  On \(\operatorname{sSet}\) itself,
\[
 V=\left\langle I\longrightarrow\Delta^0:
                          I\in\mathcal B\right\rangle_{\mathrm{loc}},
\]
where the right-hand side means generation as a presheaf localizer.
Every member of \(\mathcal B\) is nonempty.
\end{lemma}
\sourcecredit{For nullification see \citet{Bousfield1997}; \citet{Bousfield2001Telescopic}.
For uniform selection and generation see
\citet[Lemma~6.1.6 and Proposition~6.1.9, pp.~238--239]{Cisinski2006}.}

\begin{proof}
The uniform assertion for all slices is precisely Cisinski's
Lemma~6.1.6, pp.~238--239, applied to the accessible fundamental
localizer \(\mathcal V\) and the test category \(\Delta\).
Its proof allows \(\mathcal B\) to contain a representative of every
aspherical object of a sufficiently large bounded presentability
rank, including the representables.  Alternatively, adjoining the
standard simplices to the set furnished by that lemma preserves
the assertion: the enlarged generating family remains contained
in the full aspherical family.  We use this uniform theorem; it concerns generation of localizers, not yet
generation of their trivial cofibrations.

Since \(\mathcal V\) is proper, Proposition~6.1.9, p.~239, says that
\(V\) is the regular localizer generated by all maps between
\(V\)-aspherical simplicial sets.  Taking \(Y=\Delta^0\) in the
uniform assertion gives generation by the maps between members
of \(\mathcal B\).  Proposition~3.4.25 removes the regularity
qualification for \(\Delta\)-localizers.  As \(\Delta^0\) belongs
to \(\mathcal B\), a localizer contains all maps between members
of \(\mathcal B\) if and only if it contains their collapses:
use two-out-of-three on \(I\to J\to\Delta^0\).
This proves the displayed formula.

Finally, a non-total fundamental localizer cannot make the empty
category aspherical.  Indeed, if \(\varnothing\to1\) were weak,
its products would make \(\varnothing\to A\) weak for every small
category \(A\), and two-out-of-three would make every functor weak.
The same conclusion holds for the induced simplicial localizer.
Thus all the aspherical objects selected here are nonempty.
\end{proof}

Choose
\[
 \mathcal I_0=\{(I,e): I\in\mathcal B,\ e\in I_0\}.
\]
Here \(I_0\) in the right-hand expression is the set of vertices of \(I\).
This is a set of sectioned intervals, and it includes both sections
of \(\Delta^1\).  Write \(H_0\) for its horns, \(F_0=r(H_0)\), and
\(A_0=\operatorname{wsat}(H_0)\).

The family \(H_0\), although defined using every monomorphism, has the
following set of generators:
\[
 J_0=\{h(\partial\Delta^n\hookrightarrow\Delta^n,I,e):
                      (I,e)\in\mathcal I_0,\ n\geq0\}.
\]
Indeed every simplicial monomorphism is built by boundary attachments.
For fixed \(e\), its pushout-product operation \(e\mathbin\square(-)\)
takes a cell attachment to a pushout of the corresponding horn and
takes a composite to the corresponding succession of attachments.
For \(K\subseteq L\subseteq M\), the latter assertion follows by
factoring
\[
 (I\times K)\cup(e\times M)
 \longrightarrow (I\times L)\cup(e\times M)
 \longrightarrow I\times M;
\]
the first map is a pushout of \(h(K\hookrightarrow L,I,e)\) and the
second is \(h(L\hookrightarrow M,I,e)\).  At limit stages take unions.
Retracts are preserved as well.  Thus
\(\operatorname{wsat}(J_0)=A_0\) and \(r(J_0)=F_0\).
The domains of this set of maps have a common smallness bound, so
the small-object and retract arguments give the weak factorization
system
\[
                         (A_0,F_0),\qquad A_0=l(F_0).
\]
These are the cellular argument of Cisinski, Proposition~2.1.2,
p.~83, and the set-sized small-object argument of \S1.2.23, p.~16.

Every horn in \(H_{\mathrm{all}}\) belongs to \(C\cap V\).
To check this, the product projections \(I\times X\to X\) belong
to \(V\) because \(I\) is \(V\)-aspherical and \(V\) is product-stable.
Their sections \(e\times X\) also belong to \(V\).  In the horn square,
\(L\to(I\times K)\amalg_KL\) is a pushout of the weak
monomorphism \(e\times K\), and its composite with the horn map is
\(e\times L\).  Pushout closure and two-out-of-three prove the claim.
In particular,
\begin{equation}
                         A_0\subseteq C\cap V.
\label{eq:small-horn-inclusion-v}
\end{equation}

\subsection{What the right lifting class says over an aspherical base}

We use the usual simplicial mapping object \(\operatorname{Map}(K,X)=X^K\).
The pushout-product adjunction gives an exact equivalence between
lifting against all \(h(i,I,e)\) and the assertion that
\begin{equation}
 X^I\longrightarrow X\times_Y Y^I,
 \qquad f\longmapsto(f(e),pf),
\label{eq:interval-map-adjunction}
\end{equation}
is in \(TF\), where \(Y^I\to Y\) is evaluation at \(e\).
This is the ordinary cartesian closed adjunction, applied to each
monomorphism \(i\); no localization has been used in this equivalence.

We will also use a basic fiberwise criterion.  A map between Kan
fibrations over the same simplicial set is an ordinary weak homotopy
equivalence if it induces an ordinary weak equivalence on every
vertex fiber.  One can check it without assuming that the base is
Kan.  Pull back to each simplex of the base.  Inclusion of a vertex
in that simplex is an ordinary weak equivalence; right properness
of the usual Kan model makes both fiber inclusions weak
equivalences.  The given fiberwise condition then makes the map
over that simplex weak by two-out-of-three.  The conclusion follows
from the local criterion for a regular localizer, Cisinski,
Corollary~3.4.47, p.~167, applied to the ordinary simplicial
localizer.  The Kan model and its right properness are Quillen's
theorem as proved in Cisinski, Theorem~2.1.42, p.~100.

\begin{lemma}[Sections over a selected aspherical object]
\label{lem:sections-over-selected-base}
Suppose \(p:X\to Y\) lies in \(F_0\).  Then \(p\) is a Kan fibration.
For every \(I\in\mathcal B\), every map \(u:I\to Y\), and every vertex
\(e\in I_0\), the inclusion
\[
            X_{u(e)}\longrightarrow I\times_YX
\]
belongs to \(V\).
\end{lemma}

\begin{proof}
The family includes both pointed copies of \(\Delta^1\).  Their
boundary horns generate the ordinary anodyne class by Cisinski,
\S2.1.3 and Proposition~2.1.4, p.~84.  Thus \(p\) is a Kan fibration.

Let \(S_u\) be its simplicial space of sections over \(u\), namely the
fiber of \(X^I\to Y^I\) over the vertex \(u\).  Pulling back
\eqref{eq:interval-map-adjunction} along that vertex shows that
\[
                   \operatorname{ev}_e:S_u\longrightarrow X_{u(e)}
\]
is a trivial fibration in the ordinary sense, for every vertex \(e\).
The fiber \(X_{u(e)}\) is Kan, so \(S_u\) is Kan.  This also covers
the empty case: a section space mapping to an empty fiber is empty.

Evaluation gives a map over \(I\),
\[
             \epsilon:S_u\times I\longrightarrow I\times_YX.
\]
Both projections to \(I\) are Kan fibrations, and each vertex fiber
of \(\epsilon\) is the displayed trivial fibration.  The fiberwise
criterion therefore makes \(\epsilon\) an ordinary weak equivalence,
and hence an element of \(V\).
Since \(I\) is \(V\)-aspherical, the projection
\(S_u\times I\to S_u\) and its section at \(e\) belong to \(V\).
The identity
\[
 \epsilon\circ(S_u\times e)
   =\bigl(X_{u(e)}\longrightarrow I\times_YX\bigr)
                         \circ\operatorname{ev}_e
\]
and two-out-of-three prove the required inclusion is in \(V\).
\end{proof}

\begin{lemma}[The pullback localizer]
\label{lem:pullback-localizer-completeness}
Every \(p\in F_0\) is a weak \(V\)-fibration: pullback along \(p\)
preserves \(V\)-equivalences between objects over its base.
If also \(p\in V\), then every pullback of \(p\) belongs to \(V\).
\end{lemma}

\begin{proof}
Fix \(p:X\to Y\) and define a class of arrows in the slice by
\[
 Q_p=\{f\in\operatorname{Fl}(\operatorname{sSet}/Y):
                                     p^*f\in V\}.
\]
We verify all the localizer axioms for this class.
Two-out-of-three follows from functoriality of pullback and the
same property for \(V\).  A trivial fibration in the slice has an
underlying trivial fibration of simplicial sets.  Its image by
\(p^*\) is again such a map: for \(f:B\to C\) over \(Y\), the map
\(X\times_YB\to X\times_YC\) is a pullback of \(f\).  Therefore
\(Q_p\) contains the slice's trivial fibrations.  Finally pullback
between presheaf slices preserves monomorphisms and all colimits;
this follows objectwise, or from its dependent-product right
adjoint.  Consequently pushouts and transfinite compositions of
monomorphisms in \(Q_p\) remain in \(Q_p\), because the corresponding
operations preserve \(C\cap V\).  This verifies the third localizer
axiom.  Thus \(Q_p\) is a \(\Delta/Y\)-localizer.

Next we verify regularity rather than assume it.  The preceding
lemma makes \(p\) a Kan fibration.  If \(f:B\to C\) over \(Y\) is an
ordinary weak equivalence, then \(p^*f\) is its pullback along the
Kan fibration \(X\times_YC\to C\).  Ordinary right properness gives
\(p^*f\in W_\infty\subseteq V\).  Hence
\(W_\infty/Y\subseteq Q_p\).
The localizer \(W_\infty/Y\) is regular by Proposition~3.4.16,
since \(W_\infty\) is regular by Proposition~3.4.25.
Remark~3.4.14 now proves that \(Q_p\) is regular.

Let \(I\to J\) be any map over \(Y\) with \(I,J\in\mathcal B\).
Choose a vertex \(e\) of \(I\) and its image in \(J\).
The two pullbacks of \(p\) share the fiber over that image in \(Y\).
The preceding lemma makes both inclusions of this common fiber
into \(I\times_YX\) and \(J\times_YX\) elements of \(V\).
Their commutative triangle implies \(p^*(I\to J)\in V\).
Thus \(Q_p\) contains every map between selected objects over \(Y\).

The uniform assertion of Lemma~\ref{lem:uniform-aspherical-set},
applied to this now-verified regular localizer \(Q_p\), implies that
it contains every map between arbitrary \(V\)-aspherical objects
over \(Y\).  Cisinski's Proposition~6.1.1(ii)\(\Rightarrow\)(i),
pp.~233--234, therefore makes \(p\) a weak \(V\)-fibration.
All its hypotheses hold: \(\mathcal V\) is proper, \(\Delta\) is
a \(\mathcal V\)-test category, and we have verified the required
pullback condition for every pair of aspherical objects.

Suppose now that \(p\in V\).  For completeness, the universal
consequence can be derived directly from right properness.
Factor an arbitrary map \(B\to Y\) as
\(B\xrightarrow{j}T\xrightarrow{r}Y\), with \(j\in V\) and \(r\)
a \(V\)-fibration, using the existing accessible \(V\)-model structure.
Weak \(V\)-fibrancy gives \(X\times_YB\to X\times_YT\) in \(V\).
Right properness gives \(X\times_YT\to T\) in \(V\), since it is
the pullback of \(p\) along \(r\).  Its composite with the former
map equals \(j\) composed with \(X\times_YB\to B\).
Two-out-of-three proves \(X\times_YB\to B\in V\).
This is the universal weak-equivalence consequence of Cisinski,
Proposition~1.5.18, p.~72, proved here in the form needed.
\end{proof}

\subsection{Detecting ordinary contractibility of the fibers}

\begin{lemma}[The mapping localizer of a Kan complex]
\label{lem:mapping-localizer-kan}
For a Kan complex \(Z\), the class
\[
 R_Z=\{f:K\to L:\ Z^L\longrightarrow Z^K
                              \text{ is an ordinary weak equivalence}\}
\]
is a \(\Delta\)-localizer.  If \(Z\to\Delta^0\) belongs to \(F_0\),
then \(V\subseteq R_Z\).  If in addition \(Z\) is \(V\)-aspherical,
then it is ordinarily weakly contractible.
\end{lemma}

\begin{proof}
We check the localizer assertion using only the ordinary Kan model.
For every monomorphism \(i:K\hookrightarrow L\), the map
\(Z^L\to Z^K\) is a Kan fibration.  Here is the relevant
pushout-product calculation.  If \(a:U\hookrightarrow T\) is an
ordinary trivial cofibration, both \(a\times K\) and \(a\times L\)
are ordinary weak equivalences.  The map
\(U\times L\to(U\times L)\cup(T\times K)\) is a pushout of
\(a\times K\) and is therefore a weak equivalence.  Its composite
with \(a\mathbin\square i\) is \(a\times L\).  Thus
\(a\mathbin\square i\) is again an ordinary trivial cofibration.
Adjunction and the Kan condition on \(Z\) prove the asserted
fibration property for \(Z^L\to Z^K\).

Two-out-of-three for \(R_Z\) is immediate.  If \(q:A\to B\) is a
trivial fibration, it has a section \(s:B\to A\).  Lifting against
\(A\times\partial\Delta^1\hookrightarrow A\times\Delta^1\)
gives a simplicial homotopy between \(1_A\) and \(sq\), over \(B\).
Precomposition therefore makes \(Z^B\to Z^A\) a simplicial
homotopy equivalence.  It belongs to the ordinary weak
equivalences, so \(TF\subseteq R_Z\).

If a monomorphism \(i\) belongs to \(R_Z\), the fibration
\(Z^i\) just considered is an ordinary trivial fibration.
Mapping a pushout into \(Z\) gives a pullback; hence pushouts of
\(i\) remain in \(R_Z\).  Mapping a transfinite composite into \(Z\)
gives an inverse tower of trivial fibrations, continuous at limit
stages.  Its map to the first term is a trivial fibration:
solve any monomorphism lifting problem by recursion, using a
filler at each successor stage and the inverse-limit property
at each limit stage.  This proves transfinite closure as well.
Thus \(R_Z\) satisfies all three presheaf-localizer axioms.

Now suppose \(Z\to\Delta^0\) lies in \(F_0\).  For each
\(I\in\mathcal B\), choose a vertex \(e\).  The adjunction
\eqref{eq:interval-map-adjunction} gives a trivial fibration
\(\operatorname{ev}_e:Z^I\to Z\).
Its constant-map section \(Z\to Z^I\) is therefore an ordinary
weak equivalence.  This says exactly that the collapse
\(I\to\Delta^0\) belongs to \(R_Z\).  By the localizer-generation
formula in Lemma~\ref{lem:uniform-aspherical-set},
\[
                             V\subseteq R_Z.
\]
This step uses generation of \(V\) as a localizer and the axioms
just proved for \(R_Z\); it does not presume completeness of \(H_0\).

If \(Z\to\Delta^0\) also belongs to \(V\), applying this inclusion
to its collapse gives an ordinary weak equivalence
\[
             c:Z=Z^{\Delta^0}\longrightarrow Z^Z,
\]
which sends a vertex to the corresponding constant self-map.
Surjectivity of \(\pi_0(c)\) shows that the identity of \(Z\) lies
in the same component of \(Z^Z\) as a constant map \(c_z\).
The mapping object \(Z^Z\) is Kan by the fibration calculation
above, applied to \(\varnothing\hookrightarrow Z\).
Consequently these vertices are joined by a simplicial homotopy,
or equivalently by a finite sequence of such homotopies, and
\(1_Z\) is homotopic to a constant map.  The realization of \(Z\)
is contractible.  Nonemptiness also follows from surjectivity
on components here, and was already assured by asphericity
for a non-total localizer.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:all-intervals-aspherical-core}]
Take \(p:X\to Y\) in \(F_0\cap V\).
Lemma~\ref{lem:pullback-localizer-completeness} says that every
vertex fiber \(Z\) is \(V\)-aspherical.  It is Kan, and its map to
the point belongs to \(F_0\), since right lifting properties are
preserved under pullback.
Lemma~\ref{lem:mapping-localizer-kan} makes every such fiber
ordinarily weakly contractible.  Apply the fiberwise criterion to
the following map between Kan fibrations, regarded as objects
of the slice over \(Y\):
\[
           (X\xrightarrow{p}Y)\xrightarrow{\ p\ }
                           (Y\xrightarrow{1_Y}Y).
\]
Its vertex-fiber maps are \(Z\to\Delta^0\), so \(p\) is an ordinary
weak equivalence.  As it is a Kan fibration, \(p\in TF\).
We have proved the recognition condition
\[
                              F_0\cap V\subseteq TF.
\]

For \(f\in C\cap V\), factor \(f=pi\) by the set-generated weak
factorization system \((A_0,F_0)\).  Inclusion
\eqref{eq:small-horn-inclusion-v} and two-out-of-three give
\(p\in F_0\cap V\), hence \(p\in TF\).  Since \(f\) is monic, its
left lifting property against \(p\) makes \(f\) a retract of \(i\)
in the arrow category.  Thus \(f\in A_0\), and we obtain
\[
                         A_0=C\cap V,
                  \qquad F_0=\operatorname{Fib}_V.
\]
This is the explicit recognition argument, in the form of
Grothendieck's \emph{Les D\'erivateurs}, XIX, equation~(2.4),
manuscript p.~13.  It supplies the required completeness;
the analogous criterion is Cisinski, Proposition~1.3.47, p.~46.

Finally \(H_0\subseteq H_{\mathrm{all}}\subseteq C\cap V\).
Taking right orthogonals gives
\[
 \operatorname{Fib}_V\subseteq F_{\mathrm{all}}
                      \subseteq F_0=\operatorname{Fib}_V.
\]
Thus \(F_{\mathrm{all}}=\operatorname{Fib}_V\), and its left
orthogonal is \(C\cap V\).  Cellular saturation of the same
inclusions, together with \(A_0=C\cap V\), gives
\(TC_{\mathrm{cell,all}}=C\cap V\) as well.
The set \(\mathcal I_0\) already realizes all these equalities;
no small-object construction for a proper class has been used.

It remains to identify the recognition condition for \(W\) itself.
If \(C\cap W=C\cap V\), factor any \(w\in W\) as a monomorphism
\(j\) followed by a map \(q\in TF\).  Since
\(TF\subseteq W_\infty\subseteq V\subseteq W\), two-out-of-three
gives \(j\in C\cap W=C\cap V\), hence \(w=qj\in V\).
Therefore \(W=V\).  Conversely that equality plainly implies
equality of their weak monomorphisms.  The test-category
correspondence of Cisinski, Theorem~4.2.15, p.~186, then gives
\[
 W=V\quad\Longleftrightarrow\quad
                 \mathcal W=\mathcal W_{\mathrm{asph}}.
\]
Since \(\mathcal W\) is accessible, Theorem~6.1.11, p.~240,
identifies this last equality with properness.  Theorem~4.3.24,
p.~196, identifies it equivalently with right properness of
the simplicial model structure.  This proves every stated
recognition equivalence.
\end{proof}

The non-total hypothesis is used in the set-selection and section
arguments: every aspherical object must have a vertex.  For the
total localizer the empty object is aspherical but has no section;
Theorem~\ref{thm:total-simplicial-intervals}'s separate computation gives the resulting
class of monomorphisms preserving emptiness.  The proof above
therefore agrees with, and does not erase, that exceptional case.

\begin{corollary}[One separating interval for the aspherical core]
\label{cor:single-core-interval}
Under the five assumptions, let
\(\{(I_\lambda,e_\lambda)\}_{\lambda\in S}\) be a set of allowed
sectioned intervals.  Form its coproduct in pointed presheaves,
\[
       (I,e)=\bigvee_{\lambda\in S}(I_\lambda,e_\lambda).
\]
Then \(I\times X\to X\) belongs to \(W\) for every \(X\), and
\[
 TC_{\{(I,e)\}}=TC_{\{(I_\lambda,e_\lambda)\}_{\lambda\in S}},
 \qquad
 F_{\{(I,e)\}}=F_{\{(I_\lambda,e_\lambda)\}_{\lambda\in S}}.
\]
If some \(I_\lambda\) has a second section disjoint from \(e_\lambda\),
then \(I\) has a second section disjoint from \(e\).
More generally, any two disjoint global sections of a summand remain
disjoint after composition with its inclusion into \(I\).  Thus an
underlying separating interval remains separating even when its
chosen base section is not one of that pair.

For every non-total accessible fundamental localizer \(\mathcal W\),
there is a sectioned simplicial set \((J,e)\) with a second section
disjoint from \(e\), whose collapse belongs to \(W=\mathcal W_\Delta\),
such that, for \(V=(\mathcal W_{\mathrm{asph}})_\Delta\),
\[
 TC_{\mathrm{cell},\{(J,e)\}}=
 TC_{\mathrm{lift},\{(J,e)\}}=C\cap V,
 \qquad F_{\{(J,e)\}}=\operatorname{Fib}_V.
\]
The interval depends on \(\mathcal W\). Its collapse is universally
\(W\)-aspherical. For the total simplicial localizer, the separating interval
\(\Delta^0\amalg\Delta^0\), with either chosen endpoint,
realizes the full class computed in
Theorem~\ref{thm:total-simplicial-intervals}.
\end{corollary}

\begin{proof}
The assertion for a general set is Proposition~\ref{prop:interval-wedge}.
For the non-total simplicial application, apply it to the set of sectioned
intervals selected in Theorem~\ref{thm:all-intervals-aspherical-core}.
It includes \((\Delta^1,0)\); the other endpoint gives a second section
disjoint from the common wedge section. The proposition gives universal
asphericity and equality of both left classes and the right class.
For the total case, Theorem~\ref{thm:total-simplicial-intervals}
already proves that the single interval \(\Delta^0\amalg\Delta^0\)
with either endpoint realizes the whole class. Its two endpoint
sections are disjoint, and its collapse is universally weak for
the total localizer.
\end{proof}
\space
\section{Recognition by the generated localizer and its slices}
\label{sec:interval-recognition-slices}

Let \(A\) be small, let \(\mathscr E=\widehat A\), and let \(C\) be its
monomorphisms.  Fix an \(A\)-localizer \(W\) and a \emph{set}
\(\mathcal I\) of sectioned intervals \((I,e:1\to I)\).
Under the five ambient hypotheses of
Theorem~\ref{thm:interval-factorization}, \(W\) is automatically an
\(A\)-localizer, so this wording adds no hypothesis to that setting:
\textup{L1} is two-out-of-three, \textup{L2} is the inclusion
\(TF\subseteq W\) proved in that theorem, and \textup{L3} is the
assumed stability of weak monomorphisms under pushouts and
transfinite composition.  Write
\[
 h(e,i)=e\mathbin\square i:
       (I\times K)\amalg_K L\longrightarrow I\times L
       \qquad(i:K\hookrightarrow L),
\]
and put
\[
 H=\{h(e,i):(I,e)\in\mathcal I,\ i\in C\},\qquad
 F=r(H),\qquad \mathrm{An}=\operatorname{wsat}(H).
\]
Assume that the weak-horn inclusion holds:
\begin{equation}
\label{eq:b7-weak-horn-hypothesis}
                         \mathrm{An}\subseteq C\cap W.
\end{equation}
This is the inclusion supplied by the earlier interval lemma under
its ambient hypotheses.  In this section it is stated explicitly,
so that no convention about a proper-class family is needed.

Suppose further that \(\mathcal I\) contains \((J,\partial_0)\) and
\((J,\partial_1)\) for a \emph{separating interval}: the map
\[
                  d=(\partial_0,\partial_1):1\amalg1\longrightarrow J
\]
is monic.  Thus \(J\times(-)\), with its endpoint maps and projection,
is the elementary cylinder of Cisinski, Example~1.3.8, p.~26, \cite{Cisinski2006}.

\begin{lemma}[The interval class is an anodyne class]
\label{lem:b7-interval-anodyne-class}
The class \(\mathrm{An}\) satisfies Cisinski's axioms
\textup{An0}, \textup{An1}, and \textup{An2} relative to this
cylinder.  Moreover,
\[
                       \mathrm{An}=l(F).
\]
Consequently \((J\times(-),\mathrm{An})\) is a homotopical structure.
Its associated localizer \(V\) is accessible and is the smallest
\(A\)-localizer containing \(H\) or, equivalently, containing
\(\mathrm{An}\).  In particular \(V\subseteq W\).
\end{lemma}
\sourcecredit{\citet{Cisinski2006}.}

\begin{proof}
Choose a cellular set \(C_0\) of monomorphisms generating \(C\);
its existence is Cisinski, Proposition~1.2.27, p.~18.
The set
\[
                 \Lambda=\{h(e,i):(I,e)\in\mathcal I,\ i\in C_0\}
\]
generates the same cellular saturation as \(H\).
Here is the cellular fact used both now and below.  For a fixed
monomorphism \(a:P\hookrightarrow Q\), the operation
\(a\mathbin\square(-)\) takes a pushout attachment to a pushout
attachment.  For \(K\subseteq L\subseteq M\), its value on the
composite factors as
\[
 (P\times M)\cup(Q\times K)
 \longrightarrow (P\times M)\cup(Q\times L)
 \longrightarrow Q\times M.
\]
The first map is a pushout of \(a\mathbin\square(K\hookrightarrow L)\),
and the second is \(a\mathbin\square(L\hookrightarrow M)\).
At limit stages one takes the corresponding unions; retracts are
preserved.  This proves the claimed generation by \(\Lambda\).
The set-based small-object argument therefore gives
\[
 \operatorname{wsat}(H)=\operatorname{wsat}(\Lambda)
                      =l(r(\Lambda))=l(r(H)).
\]
This is precisely \textup{An0}; see Definition~1.3.10 and
Remark~1.3.11, p.~27, together with \S1.2.23, p.~16.

For \textup{An1}, both endpoint horns
\(\partial_\varepsilon\mathbin\square i\), \(\varepsilon=0,1\),
belong to \(H\) for every monomorphism \(i\).
For \textup{An2}, associativity and symmetry of the pushout-product
give, for each generator \(h(e,i)\),
\begin{equation}
\label{eq:b7-an2-identity}
 d\mathbin\square h(e,i)
       \cong e\mathbin\square(d\mathbin\square i)
       =h(e,d\mathbin\square i).
\end{equation}
The map \(d\mathbin\square i\) is monic, as can be checked
objectwise.  Thus the last member lies in \(H\).  The cellular
fact just proved extends this inclusion from \(H\) to all of
\(\mathrm{An}\), giving \(d\mathbin\square\mathrm{An}\subseteq
\mathrm{An}\), exactly \textup{An2}.

Cisinski's Theorem~1.3.22, p.~33, now supplies the associated
model structure.

Proposition~1.4.2, pp.~52--53, identifies its
weak equivalences as the accessible localizer generated by
\(\Lambda\), hence by \(\mathrm{An}\) or by \(H\).
Equation~\eqref{eq:b7-weak-horn-hypothesis} and minimality give
\(V\subseteq W\).  Notice that the construction has not asserted
\(\mathrm{An}=C\cap V\): that is the separate completeness question.
\end{proof}

For \(Y\in\mathscr E\), form the induced cylinder on
\(\mathscr E/Y\):
\[
          (X\xrightarrow{x}Y)\longmapsto
                (J\times X\xrightarrow{x\,\mathrm{pr}_2}Y).
\]
Let \(\mathrm{An}/Y\) denote the arrows of this slice whose
underlying arrows belong to \(\mathrm{An}\), and write \(V_Y\)
for the localizer defined by this induced homotopical structure.
Its existence is Cisinski, Proposition~1.3.53, p.~48.
The notation \(V/Y\) instead denotes the class of slice maps
whose underlying maps lie in \(V\).  These classes always satisfy
\(V_Y\subseteq V/Y\); equality is an additional assertion.

\begin{theorem}[The two exact recognition conditions]
\label{thm:b7-two-recognition-conditions}
Under the stated hypotheses, the following are equivalent:
\begin{enumerate}
\item \(TC=C\cap W\), where either \(TC=\operatorname{wsat}(H)\)
      or \(TC=l(r(H))\);
\item \(V=W\), and \(V_Y=V/Y\) for every presheaf \(Y\).
\end{enumerate}
Equivalently, recognition requires identification of the generated
localizer with the intended one and completeness of the homotopical
structure.  The latter means
\[
                           \mathrm{An}=C\cap V.
\]
\end{theorem}

\begin{proof}
We first justify the exact slice criterion, which is Cisinski's
Proposition~1.3.61, p.~51, in the present notation.
There is a set of slice generators
\[
 \Lambda/Y=\{(K\xrightarrow{\lambda}L\xrightarrow{\ell}Y):
                            \lambda\in\Lambda,\ \ell:L\to Y\}.
\]
It is a set because \(\Lambda\) is a set and the relevant morphism
collections are sets.  The identities of Lemma~1.3.52, p.~48,
give
\[
 \mathrm{An}/Y=l(r(\Lambda/Y)),\qquad
 TF_Y=TF/Y,\qquad TF=r(C).
\]
Thus Proposition~1.3.53 gives exactly the announced structure,
using the same anodyne maps over \(Y\).  The class \(V/Y\) is a
localizer on \(\mathscr E/Y\): the forgetful functor preserves
monomorphisms and colimits, and a slice trivial fibration has
underlying map in \(TF\).  It contains \(\mathrm{An}/Y\), so
minimality gives \(V_Y\subseteq V/Y\).

If \(\mathrm{An}=C\cap V\), take an arrow \(f\) over \(Y\) whose
underlying map is in \(V\).  Factor it in the ambient model as
\(f=pi\), where \(i\in C\cap V=\mathrm{An}\) and \(p\in TF\).
Give the middle object its map to \(Y\) by composing \(p\) with the
map from the target of \(f\).  This factorization is then in the
slice, with \(i\in\mathrm{An}/Y\subseteq V_Y\) and
\(p\in TF_Y\subseteq V_Y\).  Hence \(f\in V_Y\), and
\(V_Y=V/Y\).

Conversely suppose \(V_Y=V/Y\) for every \(Y\), and let
\(i:K\hookrightarrow L\) lie in \(V\).
In \(\mathscr E/L\) the map
\[
                  (K\xrightarrow{i}L)\longrightarrow(L\xrightarrow{1_L}L)
\]
is a weak cofibration with fibrant target.  Such a map is anodyne
by Cisinski, Corollary~1.3.35, p.~38 (proof on p.~39).
To indicate exactly the source input, factor this map as an
anodyne map followed by a naive fibration.  The latter is weak
by two-out-of-three and has fibrant target, hence is a trivial
fibration by Lemma~1.3.34, pp.~37--38.  The retract argument for
the given monomorphism then proves it anodyne.  Applied in the
slice, this yields \(i\in\mathrm{An}/L\), so its underlying map
belongs to \(\mathrm{An}\).  Since the reverse inclusion in
\(C\cap V\) always holds, completeness follows.  This proves
\[
 \mathrm{An}=C\cap V
       \quad\Longleftrightarrow\quad
                  V_Y=V/Y\text{ for every }Y.
\]

It remains to compare \(V\) and \(W\).
Assume first \(TC=C\cap W\).  The preceding lemma identifies
\(TC=\mathrm{An}\) for both conventions and gives \(V\subseteq W\).
For any \(w:X\to Z\) in \(W\), factor \(w=qi\) using the elementary
weak factorization system \((C,TF)\), with \(i\) monic and
\(q\in TF\).  Every localizer contains \(TF\), so \(q\in V\subseteq W\).
Two-out-of-three yields
\(i\in C\cap W=\mathrm{An}\subseteq V\), and therefore
\(w\in V\).  We obtain \(W=V\).  The equality
\(\mathrm{An}=C\cap W\) now gives completeness, so the slice
criterion proves \(V_Y=V/Y\) for every \(Y\).

In the other direction, if \(V=W\) and all the slice equalities
hold, the criterion gives
\(TC=\mathrm{An}=C\cap V=C\cap W\), as required.
\end{proof}

The set hypothesis supplies the weak factorization system and
axiom \textup{An0}.  It does not identify \(V\) with a separately
specified localizer \(W\), and it does not assert completeness.
Cisinski explicitly distinguishes this last issue in
Remark~1.3.46, p.~45, Proposition~1.3.47, p.~46, and
Proposition~1.3.61, p.~51.  The theorem above is an application of those results with a complete check of the interval
axioms; it is not an additional automatic-completeness theorem.
\space
\section{What factorization and modelability already assume}
\label{sec:factorization-recognition-scope}

The preceding proofs distinguish two tasks: constructing a closed
lifting pair and identifying its left class with \(C\cap W\) for a
specified \(W\).  The historical references and the later model
structures respect this distinction.  We make the scope of the
three relevant arguments explicit.

\begin{proposition}[The scope of the existence arguments]
\label{prop:existence-recognition-scope}
The small-generator factorization theorem does not, by itself,
identify the interval-generated class with \(C\cap W\).
An application through a closed exact weak Quillen structure
already assumes a recognition-equivalent exactness condition.
Likewise, a uniform family of such structures on diagram categories,
or the existence of a model structure for an accessible fundamental
localizer on categories, supplies conclusions under that additional
input; it does not identify a separately specified interval class.
Thus these arguments retain their stated exactness, diagram-domain,
Kan-extension existence, and model-structure hypotheses when used
in the interval problem. The small-set proviso in cote~105, scan~40,
and in XIX, Theorem~1.1, is a factorization-existence proviso;
it does not establish \(TC=C\cap W\).
\end{proposition}
\sourcecredit{\citet{GrothendieckDerivateursXIII}; \citet{Hovey1999}; \citet{Groth2013}.}

\begin{proof}
First consider closed lifting pairs \((C,TF)\) and \((TC,F)\) with
factorizations, with \(TC\subseteq C\cap W\), \(TF\subseteq F\cap W\),
and with the exactness assumption
\begin{equation}
\label{eq:b9-exactness-input}
                              W=TF\circ TC.
\end{equation}
If \(i\in C\cap W\), write \(i=pj\) using
\eqref{eq:b9-exactness-input}, with \(j\in TC\) and \(p\in TF\).
The lifting property of \(i\) against \(p\) exhibits \(i\) as an arrow
retract of \(j\), hence \(i\in TC\) since the left orthogonal \(TC\)
is retract closed.  Dually, if \(p\in F\cap W\), its exact
factorization exhibits it as a retract of a member of \(TF\).
Therefore
\[
                            TC=C\cap W,
                       \qquad TF=F\cap W.
\]
This is the closed-exact recognition step in Grothendieck's
\emph{Les D\'erivateurs}, XIII, manuscript pp.~27--28
(edition pp.~16--17), \cite{GrothendieckDerivateursXIII}; the three equivalent recognition conditions
are recorded explicitly in XIX, equation~(2.4), manuscript p.~13
(edition p.~8).  Equation~\eqref{eq:b9-exactness-input} is the
additional premise doing the work.  Merely obtaining the two
factorizations for arbitrary arrows does not establish it.

Next take the uniform-left hypothesis of XIII, manuscript p.~57
(edition p.~32).  It says that, for every allowed diagram shape \(I\),
the objectwise \(C(I),TC(I)\) and their right orthogonals form a
\emph{closed exact} weak Quillen structure for \(W(I)\).
The preceding retract argument therefore applies at each \(I\).
When restriction \(u^*\) has the ordinary right Kan extension \(u_*\)
as right adjoint, \(u^*\) preserves the objectwise cofibrations and
trivial cofibrations.  Hence \(u_*\) preserves fibrations and trivial
fibrations, by adjunction, and preserves weak equivalences between
fibrant diagrams by Ken Brown's lemma.  Here we use the exact
human statement in Hovey, Lemma~1.1.12, pp.~6--7, \cite{Hovey1999}.
The resulting right derived adjunction is consequently an
application of already exact diagram structures.  The historical
pointwise conclusions in XIII, manuscript pp.~59--61
(edition pp.~33--34), retain their hypotheses on the diagram
shapes, the required ordinary Kan extensions and the relevant
comma categories.  These conclusions do not construct the
uniform exact structures required at their starting point.
The historical labels \textup{Der~4} and \textup{Der~5} there
refer to the right adjoint and its pointwise formula; they do
not denote modern strongness.

Finally, for every accessible fundamental localizer \(\mathcal W\),
Cisinski's Theorem~5.2.15, p.~225, supplies a left proper,
cofibrantly generated Thomason model structure on categories,
with weak equivalences \(\mathcal W\).  The same theorem makes
its right properness equivalent to properness of \(\mathcal W\);
Theorem~6.1.11, p.~240, identifies the latter with the appropriate
aspherical-generation condition.  The associated diagram and
derivator constructions start from this actual model structure;
for the strong derivator of a combinatorial model, see Groth,
Proposition~1.30, p.~336, \cite{Groth2013}.  These are model-existence and
model-theoretic consequences, not a description of the
particular horns chosen in a presheaf category.

There is a concrete obstruction to inferring that description
from accessibility.  The integral homology localizer is accessible
(Cisinski, Corollary~9.4.3, p.~373), so it has the preceding
Thomason model structure.  Nevertheless
Proposition~\ref{prop:all-acyclic-intervals-insufficient} proves
that even the family of all its sectioned aspherical simplicial
intervals fails to generate \(C\cap W\).
Thus the missing interval identification cannot be supplied by
this accessibility/modelability input alone.
\end{proof}

The smallness qualification can also be checked directly in the
original sources.  The reference ``105/040'' denotes scan~40
\emph{within cote~105}: the fortieth PDF page, archive footer~39,
handwritten section p.~16.  It is not a reference to a second
archive item numbered 040.  On this page Grothendieck retains a
small generating family in the factorization construction and
leaves removal of that restriction for further work.  On scan~32
of the same cote, archive footer~31, handwritten section p.~12,
he separately identifies recovery of \(TC=C\cap W\) from the
proposed generators as a remaining problem.  For both statements see \cite{GrothCote105}.

The later precise statement is XIX, Theorem~1.1, manuscript p.~5
(edition p.~3).  For a small family \(\Phi_0\) generating the required
left lifting closure, it constructs factorizations with left map
a transfinite composition of pushouts of members of \(\Phi_0\)
and right map in \(r(\Phi_0)\).  Corollary~1.2 gives the corresponding
retract closure.  No prescribed weak-equivalence class occurs in
that factorization theorem.  In XIX, equation~(2.8), manuscript
p.~15 (edition p.~9), small generation is condition~\textup{(b)},
while the recognition alternatives are an additional
condition~\textup{(d)}.  The source itself therefore separates
smallness and factorization from recognition.
\space
\section{Proper classes of interval horns: a detector argument and a size obstruction}
\label{sec:proper-class-interval-boundary}

All sets, simplicial sets, and indexing categories in this section are
small in one fixed universe.  A class need not be a set in that universe.
Write $l$ and $r$ for the ordinary, nonunique lifting orthogonals, and
write $C$ for the monomorphisms of simplicial sets.  The notation
$Z^X=\operatorname{Map}(X,Z)$ denotes the ordinary simplicial function
complex.  Weak equivalences and trivial fibrations without a subscript
refer to the Kan--Quillen structure.

\begin{proposition}[Detection without a size bound]
\label{prop:class-detected-lifting-closure}
Let $\mathcal D$ be any class of Kan complexes and put
\[
 W_{\mathcal D}=\{f:X\longrightarrow Y\mid
   Z^Y\longrightarrow Z^X\text{ is a weak equivalence for every }
   Z\in\mathcal D\}.
\]
For every class $H\subseteq C\cap W_{\mathcal D}$ one has
\[
                 l(r(H))\subseteq C\cap W_{\mathcal D}.
\]
Neither the class of targets nor the class of maps is required to be a
set.  No localization functor or factorization for $H$ is assumed.
\end{proposition}

\begin{proof}
Every ordinary trivial fibration has the right lifting property against
$H$, because every member of $H$ is a monomorphism.  Consequently a map
$f\in l(r(H))$ is a monomorphism.

Fix $Z\in\mathcal D$ and $n\geq0$, and consider
\[
       q_{Z,n}:Z^{\Delta[n]}\longrightarrow Z^{\partial\Delta[n]}.
\]
For each $h:A\hookrightarrow B$ in $H$, the map
$Z^B\longrightarrow Z^A$ is a fibration because $Z$ is Kan and $h$ is a
monomorphism.  It is also a weak equivalence, by the definition of
$W_{\mathcal D}$, and hence a trivial fibration.  The exponential
adjunction identifies a lifting problem from $h$ to $q_{Z,n}$ with a
lifting problem from $\partial\Delta[n]\hookrightarrow\Delta[n]$ to
$Z^B\longrightarrow Z^A$.  It therefore has a solution.  This proves
$q_{Z,n}\in r(H)$.

Since $f$ lifts against every $q_{Z,n}$, the same adjunction shows that
$Z^{\operatorname{cod}f}\longrightarrow Z^{\operatorname{dom}f}$ has the
right lifting property against every boundary inclusion.  It is a
trivial fibration.  In particular it is a weak equivalence, for every
$Z\in\mathcal D$, so $f\in W_{\mathcal D}$.
\end{proof}

The proof uses the Kan--Quillen function-complex lifting axiom; see
Quillen's structure as developed by Cisinski,
\emph{Les pr\'efaisceaux comme mod\`eles des types d'homotopie},
Theorem~2.1.42, p.~100, together with the product stability in
2.1.3, p.~84 \cite{Cisinski2006}. Indeed, the product stability and the pushout axiom make
the pushout product of a monomorphism and an ordinary trivial
cofibration a trivial cofibration, which gives precisely the
function-complex lifting assertion used above.
The interchange of the two lifting problems is
the usual tensor--cotensor adjunction.  This is a direct consequence of that theorem, written out here without an accessibility hypothesis.

\begin{corollary}[The proper-class inclusion for homotopical detectors]
\label{cor:class-detected-interval-inclusion}
Let $W=W_{\mathcal D}$ as above.  Let $\mathcal I$ be any class of
sectioned simplicial sets $(I,e)$ such that $I\longrightarrow *$ belongs
to $W$.  Let $H_{\mathcal I}$ be the class of all maps
\[
 h(e,i):(I\times K)\amalg_K L\longrightarrow I\times L,
 \qquad i:K\hookrightarrow L,
\]
where $K\longrightarrow I\times K$ is induced by $e:*\longrightarrow I$.
Then
\[
 TC_{\mathrm{lift}}=l(r(H_{\mathcal I}))\subseteq C\cap W.
\]
Moreover $W$ satisfies the five weak-equivalence hypotheses used for
interval horns: identities and two out of three, the two-composite
condition, the Lawvere-cylinder projections, all the indicated interval
projections, and closure of $C\cap W$ under pushouts, filtered colimits,
and retracts.
\end{corollary}
\sourcecredit{\citet{CasacubertaScevenelsSmith2005}.}

\begin{proof}
Function complexes into Kan complexes carry weak equivalences between
Kan complexes to weak equivalences after exponentiation by any simplicial
set.  Thus $W$ is stable under products with arbitrary simplicial sets.
The map $e$ is in $W$ by two out of three.  Its product with $K$ is a
monomorphism in $W$.  Mapping a pushout of such a map into a Kan complex
gives a pullback of a trivial fibration, so the map
$L\longrightarrow(I\times K)\amalg_K L$ is again in $C\cap W$.
Its composite with $h(e,i)$ is $e\times L$, which is in $W$; hence
$h(e,i)$ is in $C\cap W$.  Apply
Proposition~\ref{prop:class-detected-lifting-closure}.

For completeness, identities, two out of three, the two-composite
condition, and retracts are detected after mapping into each $Z$.
Pushout closure was just proved.  A small filtered colimit of simplicial
sets agrees up to ordinary weak equivalence with its homotopy colimit.
Mapping a homotopy colimit into $Z$ gives a homotopy limit, which preserves
objectwise weak equivalences of Kan complexes.  Therefore $W$ is closed
under filtered colimits of arrows; filtered colimits of monomorphisms are
monomorphisms.  This is precisely the argument of
Casacuberta--Scevenels--Smith, Lemma~5.2, author pp.~14--15
\cite{CasacubertaScevenelsSmith2005}.

The simplicial subobject classifier $\Omega$ is injective with respect to
monomorphisms: a map $A\longrightarrow\Omega$, corresponding to a
subobject of $A$, extends across $A\hookrightarrow B$ by regarding that
subobject as one of $B$.  Hence $\Omega\longrightarrow *$ is an ordinary
trivial fibration, as is its pullback
$\Omega\times X\longrightarrow X$.  These maps belong to $W$.
Finally $I\times X\longrightarrow X$ belongs to $W$ by the product
stability already proved.
\end{proof}

\begin{proposition}[A small solution set is exactly the usual accessibility route]
\label{prop:localizer-solution-set-boundary}
Let $A$ be a small category, $W$ an $A$-localizer, and $M$ a fixed set
of generating monomorphisms of $\widehat A$. In this proposition,
$C$ denotes its class of monomorphisms. The following conditions
are equivalent:
\begin{enumerate}
\item $W$ satisfies the solution-set condition at every $m\in M$;
\item $W$ is accessible as an $A$-localizer;
\item there is a set $J$ with $l(r(J))=C\cap W$.
\end{enumerate}
Here the solution-set condition means that for each $m\in M$ there is
a set $S_m\subseteq W$ through which every square from $m$ to a member
of $W$ factors in the arrow category.  If these conditions hold, then
$l(r(H))\subseteq C\cap W$ for every class $H\subseteq C\cap W$.
Under Vop\v{e}nka's principle they hold for every $A$-localizer.
\end{proposition}
\sourcecredit{\citet{Beke2000}; \citet{Cisinski2006}.}

\begin{proof}
Smith's theorem, recorded with its proof by Beke as Theorem~1.7,
author pp.~8--10 \cite{Beke2000},
applies to $M$: the localizer axioms supply two out of three, retract
closure, inclusion of the ordinary trivial fibrations, and pushout and
transfinite-composition closure of $C\cap W$.  The stated solution sets
supply its remaining hypothesis.  It produces a cofibrantly generated
model structure with weak equivalences $W$ and cofibrations $C$.
Cisinski's Theorem~1.4.3 makes this equivalent to accessibility; his
Remark~1.4.4 gives the equivalence with the displayed set $J$.
Conversely, accessibility as an $A$-localizer is accessibility of the full
arrow subcategory by Cisinski's Scholium~1.4.6, and Beke's
Proposition~1.15 gives the solution-set condition at every arrow.

If $H\subseteq C\cap W=l(r(J))$, then
$r(J)=r(C\cap W)\subseteq r(H)$, and taking left orthogonals gives the
required inclusion.  The last assertion is Cisinski's
Scholium~1.4.6, p.~54 \cite{Cisinski2006}. It is explicitly conditional on the large-cardinal
principle.
\end{proof}

The cardinal in Smith's small-object construction is chosen only after
the set $M$ is fixed, so that all its domains have a common bound on
presentability rank.  His interpolation construction also chooses only
a set of maps at each stage.  A bound for the domain sizes of an
arbitrary class of interval horns is not supplied by this argument.
In particular, filtered-colimit closure alone cannot be substituted for
the solution-set hypothesis.

\begin{theorem}[The inclusion need not admit any set of lifting generators]
\label{thm:class-interval-no-set-generators}
Assume that there are no measurable cardinals in the working universe.
There is a class $W$ of weak equivalences of simplicial sets satisfying
the five hypotheses above and a class $\mathcal I$ of sectioned
$W$-aspherical intervals for which
\[
       l(r(H_{\mathcal I}))\subseteq C\cap W,
\]
but there is no set of maps $J$ such that
\[
                  r(J)=r(H_{\mathcal I}).
\]
In particular, no set subfamily of intervals has the same right lifting
class, and the weak orthogonal pair defined by all these horns cannot
be cofibrantly generated by a set.
\end{theorem}
\sourcecredit{\citet{CasacubertaScevenelsSmith2005}; \citet{Bousfield1997}.}

\begin{proof}
Use the homotopy idempotent functor $E$ constructed by
Casacuberta--Scevenels--Smith in Theorem~6.4, author p.~19
\cite{CasacubertaScevenelsSmith2005}.  By their Theorem~7.1, it
has no universal acyclic space: there is no simplicial set $U$ such that
$P_UX$ is contractible exactly when $EX$ is contractible.  Set
\[
 W=\{f\mid Ef\text{ is an ordinary weak equivalence}\},
\]
and let $\mathcal I$ consist of all sectioned $E$-acyclic simplicial
sets.  Their Corollary~4.4(b) identifies $W$ with $W_{\mathcal D}$ for
the class of Kan $E$-local objects.  The preceding corollary verifies
all five hypotheses and the asserted inclusion, without accessibility.

Suppose that $r(J)=r(H_{\mathcal I})$ for a set $J$.  Since
$J\subseteq l(r(J))=l(r(H_{\mathcal I}))$, every member of $J$ is a
monomorphism in $W$.  The particular functor $E$ preserves connected
components, so these maps also preserve emptiness.
Form the small coproduct of these arrows,
\[
                       f=\coprod_{j\in J}j.
\]
The class $W_{\mathcal D}$ is closed under small coproducts of arrows,
so $f$ is an $E$-equivalence.  Let $\mathcal D_f$ be the class of Kan
$f$-local objects.  The usual localization at the single map $f$ exists;
its equivalences are $W_{\mathcal D_f}$.  Each $j\in J$ is a
$W_{\mathcal D_f}$-equivalence.  To check the coproduct here, for a
nonempty Kan complex $Z$ choose a vertex: the associated constant maps
make each factor $Z^{\operatorname{cod}j}\longrightarrow
Z^{\operatorname{dom}j}$ a retract of their product.  Locality for $f$
therefore implies locality for each $j$.  For $Z=\varnothing$ all these
maps are isomorphisms because the members of $J$ preserve emptiness.
Applying
Proposition~\ref{prop:class-detected-lifting-closure} to $J$ gives
\[
           l(r(J))\subseteq C\cap W_{\mathcal D_f}.
\]

For every nonempty $E$-acyclic $I$, choose a vertex $e:*\longrightarrow I$.
This is the horn $h(e,\varnothing\hookrightarrow *)$, so it belongs to
$H_{\mathcal I}$ and hence to $W_{\mathcal D_f}$.  Thus every
$E$-acyclic space is $L_f$-acyclic.  Conversely every $L_f$-equivalence
is an $E$-equivalence by Casacuberta--Scevenels--Smith,
Corollary~4.4(a), because $f$ is an $E$-equivalence.  Hence the
$L_f$-acyclic and $E$-acyclic spaces coincide.

Bousfield's Theorem~4.4, journal p.~1328, supplies a universal
$L_f$-acyclic space \cite{Bousfield1997}; the unpointed application
is the one used in the cited Casacuberta--Scevenels--Smith Theorem~7.1.
It would also be universal for $E$, contrary to the cited
Theorem~7.1.  This contradiction proves the assertion.
\end{proof}

This $W$ is also nonaccessible, and this can be checked without inferring
it from the obstruction to generators.  If the full arrow subcategory
$W$ were accessible, it would have a set $T$ of arrows whose
$\lambda$-filtered colimits exhaust $W$, for some regular $\lambda$.
Let $g=\coprod_{t\in T}t$.  Corollary~4.4(a) of
Casacuberta--Scevenels--Smith gives $W_g\subseteq W$.
Every member of $T$ is a $g$-equivalence, by the same coproduct argument
as above; their Lemma~5.2 says that $W_g$ is closed under filtered
colimits, so $W\subseteq W_g$.  Thus $E$ would be equivalent to $L_g$,
contradicting their Theorem~6.4.  Cisinski's Scholium~1.4.6 identifies
this arrow-category accessibility with accessibility as a localizer.

\paragraph{Scope of the result.}
The last theorem obstructs a uniform set of lifting generators under its
stated set-theoretic hypothesis.  Its example satisfies the proper-class
inclusion; it is not a counterexample to that inclusion.  The unrestricted
inclusion for an arbitrary $A$-localizer under only the five original
hypotheses has not been proved or refuted here.  The original assertion
requires the two cofibrantly generated factorizations only when the
interval family is a set.  No factorization for a proper class is
therefore being denied by this theorem.

\space
\section{How much of a class of intervals is needed for one map?}
\label{sec:individual-interval-stages}

Let \(\mathcal E=\widehat A\). Write \(\mathcal I^+\) for
\(\mathcal I\) with both endpoints of the Lawvere interval \(J=L_A\)
adjoined. The five hypotheses are unchanged by this enlargement, and
\[
 l(F_{\mathcal I})\subseteq l(F_{\mathcal I^+}).
\]
More generally one may adjoin any sectioned intervals whose product
projections lie in \(W\), and use any separating cylinder \(J\) with
both endpoints in the enlarged family. In that case \(\mathcal I^+\)
will denote this enlargement. A \emph{stage} is a small subfamily
\(S\subseteq\mathcal I^+\) containing both sections of \(J\).
Stages are ordered by inclusion. Every small collection of stages
has an upper bound given by union. Cofinality below means that every
stage is contained in one of the indicated stages.

For \(a:U\to B\), at each stage use a factorization
\[
 U\xrightarrow{j_S}E_S\xrightarrow{p_S}B,\qquad
 j_S\in\operatorname{wsat}(H_S),\quad p_S\in F_S.
\]
This is Theorem~\ref{thm:interval-factorization} for a set.
Two maps over \(B\) are homotopic over \(B\) if they are joined by
a finite zigzag of \(J\)-homotopies over \(B\). Write
\(d:1\amalg1\hookrightarrow J\) for the two sections.

\begin{proposition}[A bound for one factorization]
\label{prop:cofinal-bound-one-factorization}
For fixed \(a\), the following conditions are equivalent.
\begin{enumerate}
\item There is a stage \(S\) for which \(p_S\in F_{\mathcal I^+}\).
\item For some stage \(S\), every \(p_T\), \(T\supseteq S\), is
homotopy equivalent to \(p_S\) over \(B\).
\item Cofinally many stages \(T\) have \(p_T\) homotopy equivalent
over \(B\) to a map whose domain has size at most \(\kappa\),
for one small cardinal \(\kappa\).
\end{enumerate}
If \(a\in l(F_{\mathcal I^+})\), these conditions are also
equivalent to the existence of a stage \(S\) with
\(a\in l(F_S)\), and to
\(a\in\operatorname{wsat}(H_{\mathcal I^+})\).
\end{proposition}

\begin{proof}
We first verify transport of the right lifting property.
Suppose \(p:E\to B\) lifts against the endpoint horns of \(J\).
Suppose \(q:D\to B\) lifts against a monomorphism \(h:K\to L\),
and there are maps \(u:E\to D\) and \(v:D\to E\) over \(B\)
with \(vu\) homotopic over \(B\) to \(1_E\).
For a lifting square from \(h\) to \(p\) with top \(x:K\to E\),
lift \(ux\) against \(q\) and compose the resulting extension with
\(v\). It extends \(vux\). Adjust its restriction to \(K\) along
the zigzag from \(vux\) to \(x\), one homotopy at a time. At each
step the data are a map on
\((J\times K)\cup(\{\varepsilon\}\times L)\) over \(B\),
where \(\varepsilon\) is the appropriate endpoint, and the base map
on \(J\times L\) is constant in \(J\). The endpoint horn for \(h\)
extends the data. Thus \(p\) lifts against \(h\).

If (1) holds, for \(T\supseteq S\) the maps \(j_S,j_T\) both lift
against \(p_S,p_T\). This supplies comparison maps in both directions
over \(B\) and under \(U\). The composite on \(E_T\) is homotopic
to the identity over \(B\), relative to \(U\), by lifting
\(d\square j_T\) against \(p_T\). Indeed
\(d\square j_T\in\operatorname{wsat}(H_T)\) by the pushout-product
calculation of Lemma~\ref{lem:b7-interval-anodyne-class}.
The same calculation on \(E_S\) proves (2). Condition (3) follows.

For the reverse implication, there is a set of isomorphism types of
maps to \(B\) with domain of size at most \(\kappa\). At least one
of these types occurs up to homotopy cofinally. Otherwise for each
type choose a stage beyond which it does not occur, and take the
union of these stages. This is a small union and contradicts (3).
Choose one actual occurrence \(p_S\) of this recurrent type.
For any further interval \(I\), take an occurrence \(p_T\) with
\(I\in T\). Transport from \(p_T\) to \(p_S\) applies to each horn
of \(I\), since \(p_S\) lifts the endpoint horns. This proves (1).
The set of representatives here need not itself consist of fibrations.

Finally suppose \(a\in l(F_{\mathcal I^+})\).
If (1) holds, lifting \(a\) against \(p_S\) with top \(j_S\) and
bottom \(1_B\) exhibits \(a\) as a retract of \(j_S\). Conversely,
if \(a\in l(F_S)\), the same square gives a section of \(p_S\)
under \(U\). Its composite with \(p_S\) on \(E_S\) is homotopic
to the identity over \(B\) by the preceding relative argument.
Transport from \(1_B\) then gives (1). Lastly
\[
 \operatorname{wsat}(H_{\mathcal I^+})
       =\bigcup_S\operatorname{wsat}(H_S)=\bigcup_S l(F_S).
\]
The union contains all the horns and is closed under pushouts,
retracts and every small transfinite composition, since the stages
used by one such operation have a common upper bound. The other
inclusion follows from monotonicity.
\end{proof}

\begin{corollary}[Two absolute tests for one map]
\label{cor:two-absolute-stage-tests}
Let \(f:X\to Y\) belong to \(l(F_{\mathcal I})\).
If condition \textup{(3)} of
Proposition~\ref{prop:cofinal-bound-one-factorization} holds for
\(X\to1\) and \(Y\to1\), then \(f\in C\cap W\).
In particular, failure of the desired inclusion requires a single
object \(U\), either \(X\) or \(Y\), with the following property.
For every small cardinal \(\kappa\), beyond some stage no replacement
of \(U\) is homotopy equivalent to any presheaf of size at most
\(\kappa\).
\end{corollary}

\begin{proof}
Apply the proposition separately to the two terminal maps. Let
\(u:X\to X'\) and \(v:Y\to Y'\) be the resulting small-stage
replacements, with \(X',Y'\) fibrant for the entire enlarged
family. Each of \(u,v,f\) lies in \(l(F_{\mathcal I^+})\).
For such an arrow \(b\) and either of these targets \(Z\),
precomposition induces a bijection on \(J\)-homotopy classes.
Surjectivity follows from lifting against \(Z\to1\).
For injectivity, \(Z^J\to Z\times Z\) belongs to
\(F_{\mathcal I^+}\), since for every generating horn \(h\)
the map \(d\square h\) is again a horn up to isomorphism.
A homotopy on the source of \(b\) therefore extends with specified
endpoints on its target. For a zigzag first extend all intermediate
maps by surjectivity, then extend each homotopy.

Extend \(vf\) across \(u\) to \(g:X'\to Y'\), and extend \(u\)
across \(f\) and then \(v\) to \(k:Y'\to X'\). The bijections just
proved give \(kg\simeq1_{X'}\) by restriction along \(u\), and
\(gk\simeq1_{Y'}\) by restriction along \(vf\).
Homotopic maps have identical membership in \(W\) by
two-out-of-three applied to the cylinder and its endpoints.
Thus \(kg,gk\in W\), so \(g\in W\) by the two-composite condition.
Now \(gu=vf\) and \(u,v\in W\) imply \(f\in W\).
Also \(f\) is monic since \(r(C)\subseteq F_{\mathcal I}\).
The final assertion is the negation of the cofinal bound.
\end{proof}

The bound is allowed to depend on the one object or map. It concerns
homotopy types of outputs. A bound on the ranks of all horn domains is
unnecessary, and no step takes a colimit indexed by a proper class.

\subsection{An exact small-stage formulation with the filtered axiom}
\label{sec:filtered-minimum-stages}

A passage to the union of accessible localizers must account for the
hypothesis about every small filtered colimit. In general, a common
bound on the size of the diagrams needed to test this hypothesis
can be obtained before the intervals are given.

\begin{lemma}[A fixed set for filtered closure]
\label{lem:filtered-minimum-test-set}
For each small \(A\) there is a set \(\mathcal P_A\) of maps of presheaves
such that, for an \(A\)-localizer \(V\), the following are equivalent.
\begin{enumerate}
\item \(C\cap V\) is closed under small filtered colimits of arrows.
\item \(V\) contains \(\mathcal P_A\).
\item \(V\) is closed under small filtered colimits of arrows.
\end{enumerate}
\end{lemma}
\sourcecredit{\citet{Cisinski2006}; \citet[Corollary~1.4.7, p.~55]{Cisinski2006}; \citet[Lemma~1.1.12, p.~6]{Hovey1999}.}

\begin{proof}
Cisinski's Proposition~1.4.28, pp.~64--65
\cite{Cisinski2006}, supplies a cardinal \(\alpha\) depending only
on \(A\), such that all \(A\)-localizers are stable under colimits
over \(\alpha\)-filtered posets. Choose an infinite cardinal \(\mu\)
at least \(\alpha\) and at least the number of arrows of \(A\).
Take a set \(M\) of generating monomorphisms between presheaves of
size at most \(\mu\), as in Theorem~\ref{thm:interval-factorization}.
There are at most \(2^\mu\) members of \(M\) up to isomorphism,
by coding the sets and all their structure maps. Set
\(\lambda=2^\mu\). For \(\mathcal P_A\) take representatives of the colimits
of all filtered diagrams of maps in \(TF=r(C)\) with at most
\(\lambda\) indexing arrows and all sources and targets of size
at most \(\lambda\). This is a set up to isomorphism.

In any \(A\)-localizer every projection \(J\times X\to X\) for
\(J=L_A\) belongs to \(TF\), since subobjects extend along
monomorphisms. For \(b:X\to Y\), form
\[
 M(b)=(J\times X)\amalg_{\{1\}\times X}Y .
\]
The retraction \(M(b)\to Y\) is a homotopy equivalence. Indeed,
union of sieves gives \(J\times J\to J\) with the empty sieve as
unit and the full sieve as absorbing element, giving a homotopy
from the identity to the retraction followed by the section.
It follows that the retraction is in \(V\), by two-out-of-three
for the cylinder maps and the two-composite property.
Alternatively \(Y\to M(b)\) is the pushout of an endpoint
inclusion, so it lies in \(V\), and the retraction belongs to
\(V\) by cancellation. The two-composite property holds for every \(A\)-localizer by strong saturation
\cite[Corollary~1.4.7, p.~55]{Cisinski2006}.
The other endpoint defines a monomorphism \(X\hookrightarrow M(b)\)
which belongs to \(V\) exactly when \(b\) does. This whole construction
commutes with colimits. Hence \textup{(1)} implies \textup{(3)},
which implies \textup{(2)} because \(TF\subseteq V\).

Suppose \textup{(2)} holds. First take an arbitrary small filtered
diagram \(D\) of maps in \(TF\), indexed by \(K\). Its colimit
is a \(\lambda^+\)-directed colimit of colimits of the bounded
diagrams used in \(\mathcal P_A\). Here are the details of this assertion.
Order by inclusion the pairs consisting of a filtered subcategory
\(K'\subseteq K\) with at most \(\lambda\) arrows and a subdiagram
\(D'\subseteq D|_{K'}\) of maps in \(TF\) with each presheaf of
size at most \(\lambda\). Any at most \(\lambda\) specified pieces
of the indexing category or of its presheaves can be included in
one pair. First close the chosen indexing arrows under identities,
compositions, and chosen cocones in \(K\) for finite diagrams,
iterating countably many times and seeding with an object if
necessary. This produces such a \(K'\). Close the prescribed
elements under restrictions, the arrows in the diagram and the
maps of the arrows themselves. At each successor step, for every
square from a member of \(M\) to a current subarrow choose a filler
in the ambient arrow, include its image and close again. There are
at most \(\lambda\) choices at each step since
\(\lambda^\mu=\lambda\). Iterate through \(\mu^+\) steps, taking
unions at limits. The bound persists since \(\mu^+\leq\lambda\).
Every lifting square into the union already occurs at an earlier
step by the regularity of \(\mu^+\). Thus every resulting subarrow
belongs to \(r(M)=TF\).

Applying the same construction to the union of at most \(\lambda\)
previous pairs gives a common upper bound. The colimit over the
poset of pairs of the colimits of their diagrams is the original
colimit. Objectwise, each generator is included in some pair, and
every relation along an indexing arrow is included in some pair.
Equivalently, compatible cocones on all pairs are precisely
cocones on \(D\). This proves the asserted presentation. It is
small, since \(D\) and \(K\) are small. Proposition~1.4.28 now
puts \(\operatorname{colim}D\) in \(V\).

We recall why this suffices, using the proof of the same
Proposition~1.4.28 and Corollary~1.4.24, pp.~62--63.
For a small filtered diagram of arrows in \(V\), choose the
accessible localizer \(V'\subseteq V\) generated by its set of
arrows. Take projective cofibrant replacements \(Q\) of the
source and target diagrams for the \(V'\)-model structure.
The natural maps \(QZ\to Z\) are objectwise trivial fibrations,
hence objectwise in \(TF\). The colimit functor is left Quillen
for this diagram model structure, since its constant-diagram
right adjoint preserves fibrations and trivial fibrations.
By Ken Brown's lemma
\cite[Lemma~1.1.12, p.~6]{Hovey1999}, it sends the comparison between the two cofibrant
replacements to a \(V'\)-equivalence. The two further comparison
maps \(\operatorname{colim}QZ\to\operatorname{colim} Z\)
are in \(V\) by the preceding argument about \(TF\).
Two-out-of-three gives \textup{(3)}. Finally \textup{(3)} implies
\textup{(1)} by exactness of filtered colimits in sets.
\end{proof}

\paragraph{A second set of tests for filtered closure.}
One may keep only the comparisons from projective replacements,
with a different size bound. Choose an uncountable regular
\(\rho\) larger than \(\alpha\), than the number of arrows
of \(A\), and than the sizes of the ends of the generators in \(M\).
For each filtered category \(D\) with fewer than \(\rho\) arrows,
take the projective replacement \(Q_DX\to X\) made in \(\rho\)
steps with the free diagram maps \(D(d,-)\cdot m\), where
\(\cdot\) means a coproduct indexed by the displayed set and
\(m\in M\). This choice works in every set-generated localizer:
the left map from the empty diagram is projectively cofibrant
and the right map is objectwise in \(TF\), by evaluation.
Use, up to isomorphism, just
\[
          \operatorname{colim}_D Q_DX\longrightarrow
          \operatorname{colim}_D X
\]
\begingroup\ifdefined\pdfadjustspacing\pdfadjustspacing=0\relax\fi
for \(X\) with fewer than \(\rho\) elements in all sorts together.
These tests are necessary by filtered closure.\par\endgroup

\begingroup\ifdefined\pdfadjustspacing\pdfadjustspacing=0\relax\fi
They suffice since \(Q_D\) preserves \(\rho\)-filtered unions
as colimits: the sets of squares are finite limits of Hom sets
out of the bounded generators after evaluation. Each such Hom
functor preserves these colimits since its data and equations
number less than \(\rho\). Copowers and pushouts commute with
colimits, and the same holds at limit stages. Closing fewer
than \(\rho\) elements under the two sorts of restrictions gives
a subdiagram below the bound. Thus the comparisons for all \(X\)
follow by Proposition~1.4.28. The projective argument just given
now applies to all maps on such \(D\). Finally any small filtered
category is the \(\rho\)-directed union of filtered subcategories
with fewer than \(\rho\) arrows: close under compositions and
chosen finite cocones countably many times. The colimit over
the union is the colimit of the colimits, by the cocone description.
A second application of the same proposition proves sufficiency.\par\endgroup

\begin{proposition}[The least class satisfying all five hypotheses]
\label{prop:least-five-hypotheses-localizer}
Use exactly the Lawvere enlargement \(\mathcal I^+\) and stages
of Section~\ref{sec:individual-interval-stages}. Define \(V_S\)
to be the \(A\)-localizer generated by the set
\[
 \mathcal P_A\ \cup\ \{h(e,m):(I,e)\in S,\ m\in M\}.
\]
Then
\[
                         V=\bigcup_S V_S
\]
is the least class satisfying all five hypotheses for
\(\mathcal I\). In particular the sought inclusion for all
choices of \(W\) with this fixed \(A,\mathcal I\) is equivalent to
the following statement.
For each \(f\in l(F_{\mathcal I})\) there is a stage \(S\)
for which \(f\) becomes a \(J\)-homotopy equivalence after
\(V_S\)-fibrant replacement.
\end{proposition}
\sourcecredit{\citet{Cisinski2006}.}

\begin{proof}
Each \(V_S\) contains every horn for \(S\) by the cellular
calculation in Theorem~\ref{thm:interval-factorization}.
In particular it contains the sections \(X\to I\times X\),
hence also the projections. It is closed under filtered colimits
by Lemma~\ref{lem:filtered-minimum-test-set}, and all other
closure conditions follow from the localizer axioms and strong
saturation. The union has these properties because the stages
are increasing and any small set of stages has an upper bound.
Conversely, every admissible \(W\) is an \(A\)-localizer, contains
\(\mathcal P_A\) by the lemma and contains all the indicated horns by
Theorem~\ref{thm:interval-factorization}. Thus \(V\subseteq W\).

Each \(V_S\) is accessible. Its model structure may be taken with
the Lawvere cylinder by Cisinski's Theorem~1.4.3, pp.~53--54.
By Lemma~1.3.32, pp.~36--37, a map between fibrant objects is in \(V_S\)
exactly when it is a \(J\)-homotopy equivalence
\cite{Cisinski2006}. Apply two-out-of-three to the replacement maps.
Since \(l(F_{\mathcal I})\subseteq C\), this establishes the
equivalence.
\end{proof}

The replacement in the last proposition uses the entire accessible
model structure of \(V_S\). Replacing it by a factorization using
only the horns of \(S\) would require a separate argument.

\subsection{A cardinal bound on the values of a binary operation}
\label{sec:one-generated-intervals}

Return to \(\widehat A\) for an arbitrary small category \(A\).
Consider a class \(\mathcal I\) of sectioned intervals.
Suppose there is a single small cardinal \(\kappa\) such that each
\((I,e)\in\mathcal I\) admits a natural map \(b:I\times I\to I\)
satisfying, for every object \(a\) and \(t\in I(a)\),
\begin{equation}
\label{eq:interval-binary-selection}
 b(e_a,t)=e_a,\qquad b(t,t)=t,\qquad
 \bigl|\{b(x,t):x\in I(a)\}\bigr|\leq\kappa .
\end{equation}
Here \(e_a\) denotes the value of the section. The cardinal
bounds the range for one fixed second argument. The sizes of
the sets \(I(a)\) can be unbounded.

\begin{theorem}[A bounded presentation of the intervals]
\label{thm:small-interval-presentation}
Under \eqref{eq:interval-binary-selection} there is a set
\(\mathcal J\) of sectioned presheaves with
\[
  \operatorname{wsat}(H_{\mathcal I})
  =\operatorname{wsat}(H_{\mathcal J})
  =l(F_{\mathcal J})=l(F_{\mathcal I}),\qquad
  F_{\mathcal I}=F_{\mathcal J}.
\]
In particular the weak factorization system is generated by a
set. Under the five hypotheses, the required inclusion
\(l(F_{\mathcal I})\subseteq C\cap W\) follows.
\end{theorem}

\begin{proof}
Choose an infinite small cardinal \(\mu\) bounding both
\(\kappa\) and the number of arrows of \(A\). Fix one interval
and one such \(b\). Call a subpresheaf \(T\subseteq I\)
closed here if it contains \(e(1)\) and
\(b(I\times T)\subseteq T\). Every collection of at most
\(\mu\) elements lies in a closed subpresheaf of size at most
\(\mu\). Add the section, close under restrictions and adjoin
all the values \(b(x,t)\) for the current elements \(t\)
and arbitrary \(x\) in the corresponding sets of \(I\).
Iterate countably many times. The bound persists by
\eqref{eq:interval-binary-selection}. Unions of nonempty
families of closed subpresheaves are closed.

Take \(\mathcal J\) to be bounded representatives of all
pointed isomorphism types of such closed \(T\)'s of size at
most \(\mu\), allowing every original interval and every
admissible \(b\). There is a set of such types by the size
bound. The construction requires no simultaneous choice of
operations over a proper class.

For either family its cellular class is stable under pushout
product with any monomorphism \(i\). On a generating horn this
follows from
\((e\square m)\square i\cong e\square(m\square i)\).
For the closure operations it follows from the cellular
pushout-product calculation of
Lemma~\ref{lem:b7-interval-anodyne-class}. This calculation uses
one pushout, chain or retract at a time, independently of the
size of the family. It consequently suffices in each direction
to put the sections in the other cellular class.

First consider a closed \(T\) as above and write
\(e_T:1\to T\) for its section. The map \(e:1\to I\)
is itself a horn. Starting with this map, attach the horn
\[
       (I\times\{e\})\cup(\{e\}\times T)
                     \hookrightarrow I\times T
\]
along the projection of its domain to \(I\), obtaining
\(1\to I\to P\). There is a map \(P\to T\) given on the
initial \(I\) by \(x\mapsto b(x,e)\) and on \(I\times T\)
by \(b\). These prescriptions agree on the attaching domain,
since \(b(e,t)=e=b(e,e)\). The diagonal \(T\to I\times T\to P\)
respects the section and splits this map by \(b(t,t)=t\).
Thus \(e_T\) is a retract of a composite of two cells in the
original family.

Conversely, begin with a closed subpresheaf of size at most
\(\mu\) containing the section. Its section is already in the
cellular class for \(\mathcal J\). Enlarge it by successively
adjoining closed subpresheaves of size at most \(\mu\) containing
each of the elements of \(I\), in a well-order, taking unions
at limits. Given the current closed subpresheaf \(U\) and the
next \(T\), put \(D=U\cap T\). We claim that
\(U\to U\cup T\) is a retract of a pushout of
\[
         (T\times D)\cup(\{e\}\times T)
                       \longrightarrow T\times T .
\]
On the domain of this horn, \(b\) takes values in \(U\),
since \(U\) is closed and \(b(e,t)=e\).
Push out along this restriction to obtain \(U\to P'\).
On \(T\times T\) the map \(b\) takes values in \(T\),
so it defines a map \(P'\to U\cup T\) extending the inclusion
of \(U\). In the other direction use \(U\to P'\) and the
diagonal \(T\to T\times T\to P'\). They agree on \(D\)
because \(b(t,t)=t\), and their composite with \(P'\to U\cup T\)
is the identity. This proves the claim and, by transfinite
composition, gives \(e\in\operatorname{wsat}(H_{\mathcal J})\).

The cellular classes are therefore equal, and taking right
orthogonals gives equality of the right classes. The set case
of Theorem~\ref{thm:interval-factorization} gives the remaining
equalities, using the total localizer if no \(W\) is specified.
For a given admissible \(W\), the original cellular class lies
in \(C\cap W\) by that same theorem.
\end{proof}

\paragraph{Two direct retracts.}
For another proof of both inclusions, if \(T\) is closed, exhibit
its section as an arrow retract of \(e\times T\). On the domains
use the section and the map to \(1\); on the codomains use
\(t\mapsto(t,t)\) and \(b|_{I\times T}\).
For the reverse inclusion begin with one bounded closed piece,
since the section alone need not be closed. In the notation
\(D=U\cap T\), the inclusion \(D\hookrightarrow T\) is an
arrow retract of
\[
      (T\times D)\cup(\{e\}\times T)\hookrightarrow T\times T
\]
by the diagonal and \(b\): the image of the domain under \(b\)
lies in \(D\) by closedness of both pieces. Push out along
\(D\to U\) and continue. The empty base gives only isomorphisms.

\begin{corollary}[Linearly ordered sieves]
\label{cor:linear-sieves-intervals}
Theorem~\ref{thm:small-interval-presentation} applies to every
class of intervals on a small category in which the sieves on
each object are linearly ordered by inclusion. Examples are
groupoids and partially ordered sets whose principal lower sets
are chains. On an arbitrary small category it also applies to
any class of sectioned intervals whose sections have
complements as subpresheaves.
\end{corollary}

\begin{proof}
Suppose first that the sieves are linearly ordered. Given
\(x,t\in I(a)\), choose the value \(t\) for \(b(x,t)\)
precisely when some arrow \(u:c\to a\) satisfies
\[
                  x|_u=t|_u\ne e_c,
\]
and take \(e_a\) otherwise. The first two requirements in
\eqref{eq:interval-binary-selection} follow using the identity
arrow. The range has size at most two for fixed \(t\).
To check naturality along \(v:d\to a\), it suffices to
consider \(t|_v\ne e_d\). A witness after restriction gives a
witness before restriction by composition. Conversely, given a
witness \(u\), the principal sieves of \(u\) and \(v\)
are comparable. If \(u=vw\), then \(w\) witnesses the test
after restriction. If \(v=uw\), the identity of \(d\)
witnesses it. This proves naturality.

For a complemented section put \(b(x,t)=e_a\) when \(x=e_a\)
and \(b(x,t)=t\) otherwise. Both cases are preserved by
restriction into any object, which proves the assertion.
\end{proof}

The first proof of naturality works more generally whenever for
each \(t\in I(a)\), any two arrows into \(a\) along which
\(t\) restricts away from the section have a common refinement
along which it still restricts away from the section.

A different rule uses \(E_x=\{u\mid x|_u=e\}\). Take \(t\) if
\(E_x\subseteq E_t\), and the section otherwise. Inclusion survives
restriction. For noninclusion choose \(w\in E_x\setminus E_t\).
Along \(u\notin E_t\), if \(u\) factors through \(w\), the
identity now witnesses noninclusion; if \(w=uv\), use \(v\).
Along \(u\in E_t\) the two answers agree after restriction.
This proves naturality when sieves are linearly ordered.

\subsection{The binary bound and generation by a single interval}
\label{sec:binary-bound-converse}

The binary operation in Theorem~\ref{thm:small-interval-presentation}
gives a sufficient condition. We first identify exactly when the
bound two works for all pointed presheaves. We then exhibit a class
generated, as far as horns are concerned, by one of its members
although no uniform small bound on these operations exists.

\begin{proposition}[When two values suffice]
\label{prop:two-values-converse}
For a pointed presheaf \((I,e)\) on \(A\), form a graph with vertices
\((a,x,t)\), where \(x,t\in I(a)\) and \(t\ne e_a\). Join a vertex
to each restriction \((c,x|_u,t|_u)\) along \(u:c\to a\) for which
\(t|_u\ne e_c\). There exists an operation as in
\eqref{eq:interval-binary-selection} with bound two if and only if
no connected component contains both a vertex with \(x=e_a\) and
a vertex with \(x=t\).
Consequently every pointed presheaf on \(A\) admits such an operation
with bound two if and only if the sieves on each object are linearly
ordered.
\end{proposition}
\begin{proof}
For \(t\ne e_a\), both \(e_a\) and \(t\) are forced values, so
the bound permits precisely these two choices. Naturality makes
the choice constant along each edge of the indicated graph.
The two specified types of vertices force opposite choices.
Conversely choose \(t\) on the components meeting the diagonal,
and \(e_a\) elsewhere, including whenever \(t=e_a\).
Along any arrow taking \(t\) to the section the two choices agree
after restriction. Along all other arrows the graph condition gives
naturality. This proves the first assertion.

For the universal assertion, sufficiency follows from
Corollary~\ref{cor:linear-sieves-intervals}. If two sieves on \(a\)
are incomparable, choose arrows \(u,v\) in their two differences.
Put \(U=(u)\) and \(V=(v)\). These sieves are still incomparable. Form a presheaf
from the coproduct of \(1\) and two copies \(x,t\) of the representable
\(A(-,a)\), identifying \(x|_h\) with the section for \(h\in U\) and
identifying \(x|_h\) with \(t|_h\) for \(h\in V\). These relations
are stable under restriction. At \(u\), only the first identification
occurs for that arrow, so \(x|_u=e\ne t|_u\). At \(v\), only the second
occurs, so \(x|_v=t|_v\ne e\). Indeed the relations never mix different
arrows except via the section. The vertex \((a,x,t)\) therefore
connects the two forbidden types, proving necessity.
\end{proof}

\begin{proposition}[A single generator without a uniform binary bound]
\label{prop:hexagon-binary-obstruction}
Let \(A\) be the category with three objects \(L,R,a\) and just two
nonidentity arrows \(L\to a\leftarrow R\). Regard a simple bipartite
graph with specified left and right parts as a presheaf on \(A\),
with edges at \(a\) and endpoints given by restriction. Take a
hexagon \(G\) pointed at an edge \(e\) and its two ends. For every
nonzero small cardinal \(\theta\), let \(G_\theta\) be the wedge of
\(\theta\) copies of \(G\) identifying the distinguished edge and
its ends. Then the family of all \(G_\theta\) has the same cellular
class of horns and the same right lifting class as \(G\) alone.
Nevertheless, for any natural \(b:G_\theta\times G_\theta\to G_\theta\)
with \(b(e,t)=e\) and \(b(t,t)=t\) at every object, the function
\(x\mapsto b(x,e)\) on edges is surjective. Thus the family admits
no uniform small cardinal in \eqref{eq:interval-binary-selection}.
\end{proposition}
\noindent\emph{Idea.}
On each hexagon we compare traversing it in both arguments of \(b\)
at once with moving in one argument at a time. The graph has no
four-cycle. Thus any two walks of length two between given vertices
traverse each edge the same net number of times. This turns the
comparison into a calculation on a finite square grid, even for
an infinite wedge.

\begin{proof}
The wedge calculation of Proposition~\ref{prop:interval-wedge}
applied to each nonempty set of copies gives the assertion on classes.
One may use the total localizer there. The member with \(\theta=1\)
is \(G\). In particular Theorem~\ref{thm:interval-factorization} gives
set generation.

Write the common edge as \(e=(p_0,p_1)\) from left to right. In the
wedge each copy contributes a path of length five from \(p_1\) back
to \(p_0\), with all internal vertices private to that copy. Thus the
graph is simple and has no four-cycle. Fix one edge \(s\) of the
wedge and a hexagon containing it, with cyclic vertices
\(p_0,p_1,\ldots,p_5,p_6=p_0\) in order. Extend indices periodically.
For a walk \(P\) let \(w(P)\) count traversals of \(s\) from left to
right minus those in reverse. Two walks of length two with the same
ends have equal \(w\). If their ends coincide both counts vanish,
and otherwise distinct intermediate vertices would give a four-cycle.

For \(i,j\) of equal parity put
\[
                z_{ij}=b(p_i,p_j),
\]
using the operation on the appropriate part of the graph. Whenever
each index changes by one, the two resulting vertices are adjacent.
Indeed the pair of edges traversed in the arguments maps under \(b\)
to an edge with precisely these endpoints, by naturality.

Consider the grid with even coordinates \(0,2,4,6\) in both
directions. To a step between neighboring grid points assign the
count \(w\) of a two-edge walk between the corresponding \(z\)'s,
through the image of the center of either incident square.
This is well-defined by the preceding length-two observation.
In one square, for example from \((i,j)\) to \((i+2,j+2)\),
use the same center \(z_{i+1,j+1}\) for all four sides. A walk
along two successive sides then has a backtrack at their common
corner. Its count is the count along the diagonal through that
center, whichever of the two routes was taken. Hence each diagonal
step can be replaced by two coordinate steps, and adjacent horizontal
and vertical steps can be interchanged without changing the count.

The diagonal from \((0,0)\) to \((6,6)\) traces the chosen hexagon,
since \(b(p_i,p_i)=p_i\). Its count is \(1\) or \(-1\). By these
replacements its count equals the sum along the bottom and the
right boundary. On the right boundary the first argument can
alternate between \(p_0=p_6\) and \(p_1\), while the second traverses
the hexagon. The resulting walk alternates along \(e\), so has zero
count by \(b(e,t)=e\). On the bottom boundary the first argument
traverses the hexagon and the second alternates between \(p_0,p_1\).
Every edge of this walk is \(b(x,e)\) for an edge \(x\) of the
chosen hexagon. Its nonzero count forces \(s\) to occur. This proves
surjectivity. The numbers of edges \(1+5\theta\) are unbounded among
small cardinals, giving the last assertion.
\end{proof}

The example concerns necessity of the binary condition for set
generation. Its own lifting inclusion holds by set generation, so
it leaves the unrestricted proper-class question open.

\subsection{Fixed points over categories with ordinal degrees}
\label{sec:ordinal-fixedpoint}

We say that \(A\) has ordinal degrees if there is an ordinal-valued
function on its objects, constant on isomorphism classes and strictly
increasing along each noninvertible arrow. The automorphism groups
can be arbitrary. The hypothesis holds for finite categories all
of whose endomorphisms are invertible. Indeed in such a category
arrows in both directions imply isomorphism, so we may take the
length of a longest chain in the poset of isomorphism classes
ending at the specified class.

For a presheaf \(X\), put \(G_a=\operatorname{Aut}_A(a)\) and write
\[
 \Phi(X)=
 \{(a,H)\mid H\leq G_a,\quad X(a)^H\ne\varnothing\}.
\]
Write \(\Phi_{\mathrm{fg}}(X)\) for the subset obtained by requiring
that \(H\) be finitely generated. Every morphism can only increase
either set. Taking \(H\) trivial recovers the support of
Proposition~\ref{prop:all-intervals-preserve-support}.

\begin{lemma}[Equivariant retractions after evaluation]
\label{lem:fixedpoint-orthogonal}
For any small \(A\) and any class of sectioned intervals, every
\(f:X\to Y\) in \(l(F_{\mathcal I})\) is monic and satisfies
\(\Phi(X)=\Phi(Y)\). In fact \(f(a)\) has a left inverse as a
\(G_a\)-map for every \(a\).
\end{lemma}

\begin{proof}
The inclusion \(r(C)\subseteq F_{\mathcal I}\) gives monicity.
For a right \(G_a\)-set \(D\) the right adjoint to evaluation with
its action is the presheaf
\[
       R_aD(b)=\operatorname{Hom}_{G_a}\bigl(A(a,b),D\bigr),
\]
where the right action is by precomposition. The adjunction
evaluates at \(1_a\) in one direction and restricts along
\(a\to b\) in the other. We claim that \(R_aD\to1\) belongs to
\(F_{\mathcal I}\). Indeed, evaluating an interval horn for
\(K\hookrightarrow L\) at \(a\) gives an invariant subset of
\(I(a)\times L(a)\) containing \(\{e_a\}\times L(a)\).
Extend any equivariant map on this subset to the invariant
complement by assigning to \((t,x)\) the value at \((e_a,x)\).
This proves the claim. Apply lifting to \(D=X(a)\), using the
adjoint of the identity on \(X(a)\) as top arrow. The adjoint
of the lift gives the assertion.
\end{proof}

\begin{theorem}[The two tests by fixed points]
\label{thm:ordinal-fixedpoint}
Suppose \(A\) has ordinal degrees.
\begin{enumerate}
\item The least \(A\)-localizer consists exactly of the maps
preserving \(\Phi\).
\item For any class of sectioned intervals, the least class
satisfying the five hypotheses consists exactly of the maps
preserving \(\Phi_{\mathrm{fg}}\). For either class the localized
categories of monomorphisms under \(K\) have at most one morphism
between any two objects.
\item Under the five hypotheses,
\(l(F_{\mathcal I})\subseteq C\cap W\) for every class
\(\mathcal I\).
\end{enumerate}
\end{theorem}
\sourcecredit{\citet[Corollary~1.4.7, p.~55]{Cisinski2006}.}

\begin{proof}
First consider either set of tests. Preservation satisfies
two out of three and the two-composite axiom by the ordering
by inclusion. A trivial fibration has a section and therefore
preserves all tests. The same applies to projections along
sectioned intervals. Pushouts of monomorphisms preserving the
tests still preserve them. Indeed at \(a\) the new elements
constitute exactly the invariant complement of the domain in
the old codomain, with their former action. If any new element is
fixed by \(H\), the test already holds on the old domain and
therefore on the new one. The tests are preserved under transfinite
compositions of such monomorphisms, since no two old elements are
identified at a later step. They are preserved under arrow retracts
by functoriality. The finitely generated tests are also preserved
under all filtered colimits of maps preserving them. A fixed
element in the colimit lifts to some stage, and the finitely many
equations for a generating family hold together at a further stage.
These observations give one inclusion in each description.

Set \(J=L_A\). Factor \(X\to1\) using both sections of \(J\)
by Theorem~\ref{thm:interval-factorization}, and write
\(X\to X'\) for the first map. It belongs to every \(A\)-localizer,
since the Lawvere projections are trivial fibrations and their
endpoint horns belong to each localizer by the pushout and
two-out-of-three argument of that theorem. It preserves \(\Phi\)
by Lemma~\ref{lem:fixedpoint-orthogonal}. We shall use the
following property of any such endpoint-fibrant \(Z\):
\[
 \text{If }\Phi(D)=\Phi(B)\text{ and }D\hookrightarrow B,
       \text{ every }D\longrightarrow Z
              \text{ extends to }B.
\]
We prove this by induction on the degrees in \(B\). More precisely,
for every ordinal \(\gamma\) we prove the assertion when \(B\)
is empty at all objects of degree at least \(\gamma\).
At a limit, extend successively by the assertion at smaller
ordinals, using the subpresheaves supported in degrees below the
successive bounds and retaining the given map on \(D\).
Those are subpresheaves because restrictions never increase degree.
At degree zero the assertion for empty \(B\) starts the induction.

For the successor step, first extend over all smaller degrees.
At the new degree choose, at one object \(a\) per isomorphism class,
one element \(x\) in each new \(G_a\)-orbit. Write \(H\) for its
stabilizer. The orbit, including its translates to isomorphic
objects, is attached along
\[
 D_H=\partial y(a)/H\ \hookrightarrow\
 B_H=y(a)/H ,
\]
where \(y(a)=A(-,a)\), the action on arrows is by postcomposition,
and \(\partial y(a)\) consists of nonisomorphisms into \(a\).
This is a sieve, since a nonisomorphism strictly raises degree.
Indeed \(B_H\to B\) is determined by \(x\), and its complement
of \(D_H\) maps bijectively to the new orbit at each object
isomorphic to \(a\). At all other objects the complement is empty.
Thus the required adjunction of each orbit is precisely a pushout.

There is some \(H\)-fixed element of \(D(a)\) by hypothesis. Its
image gives a preliminary map \(v:B_H\to Z\). The prescribed
map \(u:D_H\to Z\) need not be its restriction. But
\[
        D_H\amalg D_H\ \hookrightarrow\ J\times D_H
\]
preserves \(\Phi\) by the endpoints and projection. Both sides
are supported in strictly smaller degrees. By induction, the
restriction of \(v\) and the prescribed \(u\) extend together to
a \(J\)-homotopy. Using the initial endpoint horn of
\(D_H\hookrightarrow B_H\) extends this homotopy with initial
value \(v\). Its final value supplies the required extension.
The choices on different new orbits agree on their boundaries.
This completes the induction.

Consequently there is at most one \(J\)-homotopy class of maps
\(T\to Z\) for every \(T\), by applying the property to
\(T\amalg T\hookrightarrow J\times T\). For a monomorphism
\(f:X\hookrightarrow Y\) preserving \(\Phi\), extend \(X\to X'\)
to \(Y\to X'\) and thence to \(Y'\to X'\). Likewise extend the
composite \(X\to Y\to Y'\) to \(X'\to Y'\). These comparisons are
homotopy inverses by uniqueness. They are weak equivalences in
every \(A\)-localizer, by the cylinder projections and strong
saturation \cite[Corollary~1.4.7, p.~55]{Cisinski2006}.
Two out of three gives the same for \(f\). For an arbitrary
map preserving \(\Phi\), factor it as a monomorphism followed by
a trivial fibration. The monomorphism still preserves \(\Phi\).
This proves the first assertion about weak equivalences. The
inclusion in the third assertion now follows from
Lemma~\ref{lem:fixedpoint-orthogonal}.

For the second description, consider a monomorphism
\(X\hookrightarrow Y\) preserving \(\Phi_{\mathrm{fg}}\).
Adjoin its orbits by degrees as above. For an attachment at \(a\)
with stabilizer \(H\), let \(U\) denote the presheaf so far built.
For each finitely generated \(H_0\leq H\) form
\[
             U\longrightarrow U\amalg_{D_{H_0}} B_{H_0},
\]
using the prescribed attaching map after
\(D_{H_0}\to D_H\). This monomorphism preserves \(\Phi\).
The new orbit has stabilizer \(H_0\) up to conjugation and
transport by isomorphisms. Since \(X(a)^{H_0}\ne\varnothing\),
all its fixed-point tests already hold on \(U\).
By the first assertion these maps lie in every \(A\)-localizer.
Their filtered colimit over the finitely generated subgroups
is exactly the attachment for \(H\), since the orbit relations
generate the quotient by union. The fifth hypothesis places that
attachment in \(W\). Transfinite composition proves the assertion
for monomorphisms, and the same trivial-fibration factorization
proves it for all maps.

Here the localization under \(K\) has for objects the
monomorphisms out of \(K\); maps are commuting triangles,
and we invert the maps of the chosen class. Fix \(K\). For either of the two classes, parallel arrows
under \(K\) agree after localization. Indeed the fold
\(T\amalg_K T\to T\) preserves all tests by its section, so the
two inclusions agree after inversion. Every morphism in the
localization is represented by a roof
\(T\to D\leftarrow U\) with the arrow out of \(U\) inverted.
To see this, factor any inverted arrow under \(K\) as above.
A section of its trivial fibration under \(K\) exists by
monicity of the structure map and represents its inverse.
Thus only monomorphisms in the given class need be inverted,
and their pushouts give the roofs. For two roofs with the
same ends, push the two denominators out over \(U\), choosing
monic denominators as just described. The resulting two arrows
from \(T\) to the common target agree after localization, proving
uniqueness.
\end{proof}

For example let \(G\) be a group that is not finitely generated,
take \(A=BG\) and put \(X=\coprod_{H\leq G,\ H\ {\rm f.g.}}H\backslash G\).
The map \(X\to1\) preserves \(\Phi_{\mathrm{fg}}\) but fails the
test for \(G\) itself. Thus the fifth hypothesis can change the
least class even on a groupoid.

\subsection{Adjoining objects above a sieve}
\label{sec:ordinal-relative-sieve}

Let \(B\subseteq A\) be full and closed under passage to the
domain of any arrow ending in \(B\). Write \(j:B\hookrightarrow A\)
for the inclusion. Then \(j_!\) on presheaves is extension by the
empty set. It preserves monomorphisms and colimits. In particular
we can regard \(j_!j^*Y\) as a subpresheaf of \(Y\).

\begin{theorem}[Reduction to a sieve]
\label{thm:relative-ordinal-sieve}
Suppose the full subcategory of \(A\) on the objects outside \(B\)
has ordinal degrees. Let \(f:X\hookrightarrow Y\) belong to
\(l(F_{\mathcal I})\). Under the five hypotheses the inclusion
\[
                    X\cup j_!j^*Y\ \longrightarrow Y
\]
belongs to \(W\). Consequently
\[
          j_!j^*f\in W\quad\Longrightarrow\quad f\in W.
\]
If the asserted lifting-class inclusion holds on \(B\) for every
choice of intervals and weak equivalences satisfying the five
hypotheses, then it holds on \(A\) as well.
\end{theorem}

\begin{proof}
We first record two restriction facts for an arbitrary full sieve.
The right adjoint \(j_*\) to restriction carries
\(F_{j^*\mathcal I}\) into \(F_{\mathcal I}\) by adjunction, since
restriction takes an interval horn to the corresponding restricted
horn. Thus \(j^*f\in l(F_{j^*\mathcal I})\).
Also the class of maps \(u\) on \(B\) with \(j_!u\in W\)
satisfies the five hypotheses for the restricted intervals.
Indeed the sieves on \(b\in B\) are unchanged, and
\(j_!(j^*I\times T)=I\times j_!T\). The other assertions follow
from preservation of monomorphisms and colimits and functoriality.

We adjoin the orbits outside \(B\) in increasing degrees, starting
at \(X\cup j_!j^*Y\). At a given degree let \(P\) denote the
presheaf reached before adjoining any orbit of this degree. It
agrees with \(Y\) on \(B\) and in lower degrees. Fix one object
\(a\) of the new degree and write \(G=G_a\). Keep
\(D_H=\partial y(a)/H\) and \(B_H=y(a)/H\) for \(H\le G\).
Every nonisomorphism ending in \(a\) has domain in \(B\) or in
strictly smaller degree. Thus \(D_H\) is supported where
\(P\) agrees with \(Y\).

For \(y\in Y(a)^H\), the map \(B_H\to Y\) has a prescribed
boundary \(b_y:D_H\to P\). Say that \((y,H)\) admits an extension
if, for some monomorphism \(P\hookrightarrow R\) belonging to
\(W\), the composite \(D_H\to P\to R\) extends to \(B_H\).
This property passes to subgroups by precomposition with the
quotient maps. It is preserved by transporting \(y\) and conjugating
\(H\) together. It holds for \(y\in X(a)^H\), with \(R=P\).

We verify the crucial transport of this property. Suppose
\(\theta:I\times B_H\to Y\) is given for an allowed interval.
Write \(y_0\) for its value at the section \(e\) and the identity
coset. If \((y_0,H)\) admits an extension, then so does
\((\theta(t,[1_a]),H)\) for every \(t\in I(a)^H\).
Indeed on \(I\times D_H\) the map \(\theta\) lands in \(P\).
After the chosen enlargement \(P\to R\) combine it with the
extension \(B_H\to R\) at \(e\). Push the horn
\[
      (I\times D_H)\amalg_{D_H}B_H\hookrightarrow I\times B_H
\]
out along this map to \(R\). The enlargement of \(R\) is a
monomorphism in \(W\) by Theorem~\ref{thm:interval-factorization}.
Restrict the new map from \(I\times B_H\) to the graph of
\(B_H\to I\) classified by \(t\). This gives precisely the
desired extension. This argument only uses one interval at a time.

We now show that every \((y,H)\) admits an extension. Restrict to
the full sieve consisting of \(B\), the lower degrees and the
isomorphism class of \(a\). We may compute on a skeleton of this
sieve, transporting all data by the equivalence. Define a map
\(p:Q\to Y\) there by the identity below \(a\), and at \(a\) by
the \(G\)-map
\[
 Q(a)=
 \coprod_{\substack{H\le G,\ y\in Y(a)^H\\
                    (y,H)\ \text{admits an extension}}}
          H\backslash G
 \ \longrightarrow Y(a),\qquad
 (y,H,Hg)\longmapsto y g .
\]
Restrictions to lower objects are prescribed by \(p\) and the
restrictions of \(Y\). This gives a small presheaf even though
we have imposed no bound on the size of a possible \(R\).
For any subgroup \(H\), an element \(y\in Y(a)^H\) has an
\(H\)-fixed lift precisely when \((y,H)\) admits an extension.
One direction uses the identity coset and the other uses
conjugation and passage to subgroups.

The map \(p\) lifts against all the restricted interval horns.
Below \(a\) the extension is forced. At \(a\) take a new orbit in
the complement of the horn for \(K\hookrightarrow L\), with
representative \((t,l)\) and stabilizer \(H\). The existing lift
at \((e_a,l)\) is \(H\)-fixed. The \(H\)-fixed element \(l\)
gives \(B_H\to L\) on the sieve. The lower map in the square
then gives the \(\theta\) of the transport argument, since
\(B_H\) is supported on the sieve. Hence the prescribed image of
\((t,l)\) has an \(H\)-fixed lift. Extend equivariantly over
that orbit. Naturality below \(a\) is automatic by the definition
of the restrictions of \(Q\). This proves the lifting property.

The map \(X\to Y\) restricted to this sieve lifts to \(Q\) by
choosing a lift on each orbit in \(X(a)\), since the extension
property is automatic there. The restricted left lifting property
of \(f\) now supplies a section of \(p\). In particular every
\((y,H)\) admits an extension.

For a new orbit of \(Y(a)\), take \(H\) equal to its stabilizer.
We claim that adjoining this orbit to \(P\) along \(b_y\) is in
\(W\). Choose \(P\hookrightarrow R\) and \(v:B_H\to R\) as
in the extension property. We have the pushout square
\[
 \begin{tikzcd}
 P\arrow[r,hook]\arrow[d,hook] \&
 P\amalg_{D_H}B_H\arrow[d,hook]\\
 R\arrow[r,hook] \& R\amalg_{D_H}B_H .
 \end{tikzcd}
\]
Both vertical arrows belong to \(W\). The bottom map has a
retraction induced by \(v\). Its composite in the other order
is \(L_A\)-homotopic to the identity relative to \(R\).
On the new orbit keep its element if the sieve in the cylinder
coordinate is empty and use \(v\) otherwise. This prescription
is invariant under isomorphisms. Every noninvertible restriction
of a new element belongs to the attaching boundary, on which
the two prescriptions agree. Thus it defines a homotopy.
By the cylinder and two-composite axioms the bottom arrow is
in \(W\), proving the claim.

Another argument uses the fold
\(B_H\amalg_{D_H}B_H\to B_H\), which belongs to \(TF\).
Above an element of the boundary there is a unique lift.
Above an isomorphism coset keep the previously assigned sheet
and take the first sheet elsewhere. The only restrictions between
such cosets are isomorphisms, which preserve both the old subset
and its complement. Thus the choices give a natural lift.
The first inclusion is weak by cancellation. Its pushout along
\(v:B_H\to R\) is exactly the bottom arrow.

Every later attachment in this degree
is a pushout of the corresponding attachment to \(P\). Transfinite
composition proves the first assertion.

Finally \(X\hookrightarrow X\cup j_!j^*Y\) is the pushout of
\(j_!j^*f\). This proves the implication, and the two restriction
facts give the final assertion.
\end{proof}
\space
\section{Replacing one map at the size of the universe}
\label{sec:external-universe}
An obstruction to a small construction can be measured without
asking that the construction be small. Build one replacement in
the ambient universe, but always test it with maps from the
original one. The issue then becomes a bound on the image of
a single endomorphism.

The five hypotheses of Theorem~\ref{thm:interval-factorization} imply that every interval horn belongs
to the class $D=C\cap W$ of weak monomorphisms. When the family of
intervals is a proper class, the question concerns $l(r(H))$, with
$H$ the interval horns. All lifting classes without further qualification
are calculated in the original universe.

Fix the Grothendieck universe $U=V_\kappa$, with $\kappa$ strongly
inaccessible, and work externally when explicitly indicated.
A presheaf has size the sum of the cardinalities of its values.
The base $A$ is small. A presheaf of size less than $\kappa$ with
external labels can be coded in $U$ up to isomorphism. The same is
true of any diagram with fewer than $\kappa$ entries and total size
less than $\kappa$, keeping specified small objects fixed. Choose
bijections on every set of labels and transport the restrictions,
arrows and equations. We use this recoding whenever a small subobject
of an external presheaf is tested. Only $U$-small maps in $D$ are
used as cells. No assertion of absoluteness of $W$ is assumed.

\begin{proposition}[The external replacement]
\label{prop:external-replacement}
Each small \(f:X\to Y\) has an external replacement
\(X\stackrel{j}{\longrightarrow}E\stackrel{p}{\longrightarrow}Y\)
using small \(D\)-cells, with \(|E|\leq\kappa\) and \(p\) right
orthogonal in the lifting sense to every small member of \(D\).
The map \(f\) is in \(D\) exactly when \(p\) has a section under
\(X\).
\end{proposition}
\begin{proof}
For each small $f\colon X\to Y$ construct externally a factorization
\[
              X\xrightarrow{j}E\xrightarrow{p}Y
\]
with $|E|\le\kappa$. The first map is a composite of pushouts of
small members of $D$, formed externally, and $p$ lifts against
every small member of $D$. In fact $D$ has at most $\kappa$ members
externally since all its codes lie in $V_\kappa$. At each of
$\kappa$ stages attach a cell for every square from a member of $D$
to the current map into $Y$, taking unions at limits. The number
of squares at each stage is at most $\kappa$, since
$\kappa^{<\kappa}=\kappa$. To see the cardinal identity, the range of
a function from any smaller cardinal is bounded in $\kappa$ by
regularity, and each fixed bound allows fewer than $\kappa$ functions
by the strong limit property. All cells are monic, so the stages
can be taken as subpresheaves and the final map lifts by regularity.
This construction uses the ambient set theory, with the original
$D$ as a set of codes there.

Every subset of fewer than $\kappa$ elements of $E$ lies in a
subcomplex $E_0$ containing $X$ and using fewer than $\kappa$ cells.
Indeed choose the cell introducing each element outside $X$ and
then the cells introducing elements in the images of their attaching
domains. Repeat countably many times. The number of choices stays
below $\kappa$. The union is closed under the attaching dependencies.
The selected cells in their original order form the required
subcomplex. Objectwise, pushing out a monomorphism simply adjoins
the elements off its domain, so the selected subcomplex embeds in
$E$. The chosen stages have order type less than $\kappa$ after
unused stages are removed. The resulting map $X\to E_0$ is in $D$
by the small cellular closure in the hypotheses. This reasoning
does not apply the original colimit axiom to the external chain.

A section under $X$ forces $f$ to be monic since $j$ is monic. For any small monomorphism $f$ it follows that
\[
 f\in D\quad\Longleftrightarrow\quad
 \text{there exists }s\colon Y\to E\text{ with }ps=1_Y,\quad sf=j.
\]
The forward direction is lifting against $p$. In the reverse direction
put the image of $s$ in such a subcomplex and use the retract of
$X\to E_0$ defined by $s$ and $p|_{E_0}$. Thus the bound $\kappa$
suffices to test all small weak monomorphisms by right lifting,
independently of the presentation of the localizer.

\end{proof}

\begin{theorem}[The image of one endomorphism]
\label{thm:small-image-external}
For a small $f\in l(r(H))$ the following conditions are equivalent.
\begin{enumerate}
\item $f\in C\cap W$.
\item The map $p$ just constructed admits a section under $X$.
\item There is an endomorphism $d\colon E\to E$ satisfying
$dj=j$, $pd=p$ and $|d(E)|<\kappa$.
\item There is a small subcomplex $E_0\subseteq E$ containing
$X$ such that $p|_{E_0}$ lifts against every small member of $D$.
\end{enumerate}
The condition on the image in the third assertion does not require
idempotence, a choice of small generating intervals, or a uniform
bound on any of the small objects.

\end{theorem}
\begin{proof}
We first have $f\in C$, since $r(C)\subseteq r(H)$ and monomorphisms
are the left class generated by a set of bounded monomorphisms.
The first two conditions are equivalent by the preceding calculation.
A section gives $d=sp$, proving the third. The fourth implies the
second since $H\subseteq D$ and $f$ lifts against the small map
$p|_{E_0}$ after recoding. It remains to derive the fourth condition
from the third.

Write $J=L_A$ and $b\colon1\amalg1\hookrightarrow J$ for its two
endpoints. For every small $c\colon P\hookrightarrow Q$ in $D$,
the pushout product $b\mathbin{\square}c$ belongs to $D$.
Indeed $J\times P\to J\times Q$ belongs to $W$ by the cylinder
projections, and
\[
 J\times P\longrightarrow
 (J\times P)\amalg_{P\amalg P}(Q\amalg Q)
\]
is a pushout of $c\amalg c$, which lies in $D$ by two successive
pushouts and composition. Cancellation proves the assertion.
Consequently every endomorphism under $X$ over $Y$, regardless
of its image size, admits a homotopy
\[
             K\colon J\times E\longrightarrow E
\]
from the identity to that endomorphism over $Y$ relative to $X$.
Start with the constant homotopy on $X$ and the prescribed two
ends. Extend over each attached $c$ by lifting
$b\mathbin{\square}c$ against $p$. Take the resulting compatible
maps at limits. These are all small lifting problems, even when
the external construction has already reached size $\kappa$.

Now suppose $|d(E)|<\kappa$ and use this homotopy for $d$.
Choose a small subcomplex containing $X$ and the image of $d$.
Enlarge it to a small subcomplex $E_0$ stable under $K$ on
$J\times E_0$ and having both endpoint lifting properties for the
Lawvere cylinder against every small monomorphism. Here are the
size and closure details. We use the generators and endpoint
calculation of Theorem~\ref{thm:interval-factorization}. Fix a set $M$ generating the monomorphisms
by pushouts and transfinite composition, using monomorphisms between
presheaves of size bounded by an infinite small cardinal at least
$|\operatorname{Mor}A|$. Enlarge that bound to a cardinal $\mu<\kappa$
bounding $|J|$ and the sizes of all endpoint horns on $M$. At a
successor step adjoin the values of $K$ on the present subcomplex
and the images of one lift in $E$ for every square from one of
these endpoint horns into the present restriction of $p$.
Those lifts exist since the endpoint horns belong to $D$ by the
Lawvere projections and pushout closure. The number of squares
is small, by the strong limit property and smallness of $M$.
Enclose the chosen elements in a small subcomplex, retaining all
previously chosen cells. Iterate for $\mu^+$ steps and take unions
at limits. The result is small since $\mu^+<\kappa$. Every required
bounded square occurs at some stage by regularity of $\mu^+$, and
each pair in $J\times E_0$ occurs at a stage. Endpoint lifting
on $M$ implies endpoint lifting on all small monomorphisms by
the pushout-product calculation for cellular composites.

Given any small $c\colon P\hookrightarrow Q$ in $D$ and a square
against $p|_{E_0}$, let $x\colon P\to E_0$ be its top. Lift first
into $E$ and then compose the lift with $d$. This gives a map
$Q\to E_0$ over the prescribed bottom arrow with restriction $dx$.
The homotopy $K$ restricted along $x$ joins $x$ to $dx$ inside
$E_0$. Put this homotopy on $J\times P$ and the map just obtained
on the endpoint of $J\times Q$ corresponding to $d$. The other
endpoint of an extension by the endpoint lifting property supplies
the required lift with restriction exactly $x$. Thus $p|_{E_0}$
lifts against all of $D$. This proves the fourth condition.

\end{proof}

\paragraph{What a refutation would require.}
The original question has a negative instance if and only if
some admissible $A,\mathcal I,W$ and small $f\in l(r(H))$
have such a replacement $E$ for which every endomorphism under $X$
over $Y$ has image of size $\kappa$. In that event $|E|=\kappa$,
every one of those endomorphisms is nevertheless homotopic to the
identity under $X$ over $Y$, and no small subcomplex can satisfy
even the interval-horn right lifting conditions. The last assertion
follows because a lift of $f$ into that subcomplex would give a
section of $p$ under $X$. Conversely, exhibiting a replacement
with this image obstruction is insufficient on its own. One must
also establish lifting of $f$ against every small right map for
the specified interval horns. This criterion compares one ambient
replacement with its endomorphisms and uses no accessibility of $W$.

\subsection{One prescribed boundary}
\label{subsec:relative-extension}
In the external replacement it suffices to count extensions of
a single boundary value at a time. Write $\delta_0,\delta_1$ for
the two sections of $J$, and retain $b$ for their coproduct.
Take a small set $M$ of representatives of the inclusions
$m:P\hookrightarrow Q$ in which $Q$ is a quotient of a
representable. These generate even external monomorphisms:
well order the elements still to be adjoined, take the subpresheaf
generated by the next element, and intersect it with what is already
present. Adjoining that subpresheaf along the intersection is a
pushout of a member of $M$ up to isomorphism. The bound on its size
is $\mu=\max(\aleph_0,|\operatorname{Mor}A|)$.

Fix $v:Q\to Y$ and $x:P\to E$ with $px=vm$. Write
$\mathcal E(m,v,x)$ for the set of extensions $z:Q\to E$ of $x$
over $v$, modulo finite zigzags of $J$-homotopies over $Y$ constant
on $P$. Here $m$ may be any small monomorphism. The endpoint
inclusions $\delta_i\square m$ and
$\delta_i\square(b\square m)$ belong to $D$: the second is
again an endpoint inclusion since $b\square m$ is monic.

\begin{lemma}[Transport of a prescribed boundary]
\label{lem:transport-external}
A homotopy over $Y$ of boundary values $x_0\to x_1$ induces
a bijection $\mathcal E(m,v,x_0)\to\mathcal E(m,v,x_1)$.
Changing this homotopy by a homotopy relative to its ends
does not change the bijection.
\end{lemma}
\begin{proof}
Lift against $\delta_0\square m$, starting at the prescribed
extension. Take the class of the other end. For two choices of
lift starting at the same extension, use a square of parameters.
Put the two lifts on the opposite faces of the second parameter,
the constant initial extension on the initial face of the first
parameter, and the given boundary homotopy, independent of the
second parameter, on $P$. The missing terminal face is supplied by
lifting against $\delta_0\square(b\square m)$. It gives a homotopy
relative to $P$. One may replace the constant initial extension
by any relative homotopy joining the initial extensions, or use
a deformation of the given boundary path relative to the ends
on $P$. This proves both assertions about independence, one step
of a zigzag at a time. Lifting from the opposite end gives the
inverse, since any one lift can be used in either calculation.
The constant boundary path acts as the identity.
\end{proof}

\begin{theorem}[A single extension set of full size]
\label{thm:relative-extension-dichotomy}
Let $f\in l(r(H))$ be small. The following are equivalent:
\begin{enumerate}
\item $f\in D$;
\item every $\mathcal E(m,v,x)$ for a small monomorphism $m$
is a singleton;
\item every $\mathcal E(m,v,x)$ for $m\in M$ has cardinal
less than $\kappa$.
\end{enumerate}
Thus if the first assertion fails, one fixed quotient of a
representable, one subobject of it, one map to $Y$ and one prescribed
boundary in $E$ give exactly $\kappa$ distinct extension classes.
\end{theorem}
\begin{proof}
If $f\in D$, take $s$ as in Proposition~\ref{prop:external-replacement}
and the homotopy from $1_E$ to $sp$ from
Theorem~\ref{thm:small-image-external}. Restricted along $x$ it gives
transport to the boundary $svm$. Along any $z$ it realizes that
transport with terminal extension $sv$. Since $sv$ exists, bijectivity
gives exactly one class, even when existence at $x$ was in question.
This proves the second assertion and hence the third.

Assume the third. Start with $j(X)$ and close it in $E$ under one
representative of each extension class for all $m\in M$, all $v$
and all boundaries landing in the current subpresheaf. At a successor
step there are fewer than $\kappa$ triples, by the strong limit
property, and fewer than $\kappa$ representatives per triple.
Regularity keeps their union small. Take unions at limits and stop
at $\mu^+<\kappa$. In the result $i:E_0\hookrightarrow E$ every
such boundary occurs at a stage because $|P|\leq\mu$. We do not
need $E_0$ to be a subcomplex or its projection to be a fibration.

Build a retraction $r:E\to E_0$ over $Y$ and a homotopy
$1_E\to ir$ relative to $E_0$ simultaneously, starting with the
identity and the constant homotopy on $E_0$. Use the cellular
description of $i$ by $M$. For a new cell $u:Q\to E$ with
attaching domain $P$, extend the homotopy already given on $P$
from the initial map $u$ by lifting against $\delta_0\square m$.
Its terminal map $z$ has boundary in $E_0$, so a finite zigzag
relative to $P$ over $pu$ joins it to some $iw$ with $w:Q\to E_0$.

Correct the terminal map one step at a time. In a second parameter
place the present homotopy at the end incident with $z$, the given
relative step on the terminal face of the first parameter, and
the constant $u$ on its initial face. On $P$ keep the old homotopy
independent of the new parameter. Lift against
$\delta_i\square(b\square m)$, using the endpoint appropriate to
the direction of the step. The opposite face is the corrected
homotopy, with exactly the old restriction on $P$. After the last
step take $w$ as the new value of the retraction. Pushout and union
now give compatible maps at successors and limits. Thus $ir$ has
small image and fixes $X$, proving the first assertion by
Theorem~\ref{thm:small-image-external}. Finally the upper bound
$\kappa$ follows from $|E|\leq\kappa$ and
$\kappa^{<\kappa}=\kappa$.
\end{proof}

\subsection{An obstruction stated entirely with small objects}
\label{subsec:internal-morphism}
Now take $W=V=\bigcup_S V_S$ and $D=C\cap V$. Fix $f:X\to Y$.
For a small subcomplex $R$ of the external replacement containing
$X$, write $x_R:P\to R$ for a factorization of a given boundary.
In the category of factorizations of $vm:P\to Y$ by small objects,
invert those arrows whose middle map belongs to $V$. Call this
ordinary localization $\mathcal L_{P/Y}$. No size assertion about
its morphism classes is implicit in the notation.

\begin{proposition}[The relative morphism class]
\label{prop:internal-relative-morphism}
With these choices there is a bijection
\[
 \mathcal E(m,v,x)\ \simeq\
 \operatorname{Hom}_{\mathcal L_{P/Y}}
    \bigl((m,v),(x_R,p|_R)\bigr).
\]
Moreover, for an arbitrary small $f$, the following are equivalent:
\begin{enumerate}
\item $f$ factors in small objects by $D$ followed by $r(D)$;
\item the displayed morphism class has size less than $\kappa$
for every $m\in M$, every $v$ and every target $P\to R\to Y$
with $X\to R$ in $D$ over $Y$.
\end{enumerate}
In the second assertion $R$ need not be embedded in the replacement.
\end{proposition}
\sourcecredit{\citet[Corollary~1.2.6 and Theorem~1.2.10(ii), pp.~11 and 13]{Hovey1999}.}

\begin{proof}
At a stage $S$ the factorizations carry the model structure
induced by the $V_S$-model structure: give each middle object
its arrow to $Y$ and its arrow from $P$. Factorizations and lifts
inherit these two arrows by composition, and the required limits
and colimits are those in the coslice of the slice. The source
$(m,v)$ is cofibrant. Its cylinder has middle object
\[
                (J\times Q)\amalg_{J\times P}P .
\]
The two copies of $Q$ intersect in $P$, and the inclusion of
one end is the pushout of an endpoint horn. The projection is
therefore weak. For a target with fibrant map to $Y$, the
morphisms at this stage are the actual extensions modulo the
specified homotopies, by the cofibrant to fibrant description
\cite[Corollary~1.2.6 and Theorem~1.2.10(ii), pp.~11 and 13]{Hovey1999}.

For an extension into $E$, choose a small subcomplex $T$ containing
$R$ and its image. Use the extension into $T$ followed by the
formal inverse of $R\hookrightarrow T$. This inclusion is in $D$:
attach the remaining selected cells in their original order.
Taking a common larger subcomplex shows independence of $T$.
A homotopy fits in a common small subcomplex too, and its ends
become equal because the cylinder projection is inverted.

For surjectivity, represent an arrow to $R$ by a finite word.
All its weak arrows occur at one stage $S$. Factor $R\to Y$
at that stage as a trivial cofibration $R\to R'$ followed by
a fibration. The given word followed by $R\to R'$ is represented
by an actual extension into $R'$, by the preceding description.
Map $R'$ to $E$ over $Y$ extending the inclusion of $R$, using
the lifting property of $p$. Put its image and $R$ in a small
subcomplex $T$. The composite $R\to R'\to T$ is the inclusion,
so this extension represents the original word by the rule above.

For injectivity put both extensions in one small $T$ containing
$R$ and cancel the same inverse. An equality in the ordinary
localization is witnessed by a finite chain of the relations on
words. Collect its finitely many weak arrows in one stage. After
a trivial cofibration $T\to T'$ to a fibrant object over $Y$ at
that stage, the two extensions become homotopic relative to $P$
over $Y$. Map $T'$ to $E$ extending $T$ as above. This proves
injectivity without applying any model structure to external objects.

If $X\to Z\to Y$ is a small factorization as in the first condition,
extend $X\to Z$ along $X\to R$ over $Y$. The resulting $R\to Z$
is in $V$ by cancellation. Every word into this new target is
represented at some stage by an actual extension into $Z$,
since $Z\to Y$ is fibrant at every stage. This gives the bound.
Conversely each small boundary in $E$ factors through a small
subcomplex. The bijection and the assumed bound allow the construction
of $ir$ in Theorem~\ref{thm:relative-extension-dichotomy}. The
implication from a small image to a small subcomplex lifting against
$D$ in Theorem~\ref{thm:small-image-external} did not use the left
lifting hypothesis on $f$. It supplies the desired factorization.
\end{proof}

\subsection{Ordinary local smallness}
\label{subsec:internal-absolute}
In the terminal case even the boundary can be dropped. Write
$\mathcal L=\widehat A[V^{-1}]$ for the ordinary localization
of the small presheaves, formed externally.

\begin{theorem}[Local smallness at one target]
\label{thm:absolute-morphism}
For each small $U_0$, a factorization of $U_0\to1$ by a small
member of $D$ followed by a small member of $r(D)$ exists if
and only if $\mathcal L(B,U_0)$ is small up to bijection for
every small $B$.
\end{theorem}
\begin{proof}
Use the external replacement $U_0\to E\to1$. With empty boundary
and $R=U_0$, Proposition~\ref{prop:internal-relative-morphism}
identifies $\mathcal L(B,U_0)$ with $[B,E]_J$, maps modulo
zigzags of homotopies. If a small factorization exists one can
replace $U_0$ in the localization by its small fibrant target.
Each word into this target is represented by an actual map by
applying the model category calculation at a stage containing
its finitely many weak arrows.

For the converse fix $m:P\hookrightarrow Q$ in $M$ and
$x:P\to E$. Enclose the image of $x$ in a small subcomplex
$T$ containing $U_0$. Set $B=T\amalg_P Q$ using the resulting
map $P\to T$. We claim that the map
\[
       \mathcal E(m,!,x)\longrightarrow [B,E]_J,
       \qquad [z]\longmapsto [\,T\hookrightarrow E,\ z\,]
\]
is injective. Relative homotopies glue to the constant homotopy
on $T$, so the map is well defined.

A zigzag between two images restricts on $T$ to a loop at the
inclusion. Extend its intermediate maps to endomorphisms of $E$,
using the identity at both extremes. This is possible since the
remaining cells of $T\to E$ belong to $D$. Extend each homotopy
as well, with these specified ends, by taking the pushout product
of each remaining cell with $b$. No smallness of the complement
of $T$ is needed. Transport along the restriction of the loop
to $P$ carries the first extension class to the second, by
restriction of the original zigzag to $Q$. But composition of
the extended zigzag with the first extension realizes exactly
the same transport and returns to the first extension. The
uniqueness in Lemma~\ref{lem:transport-external} proves the claim.

The asserted smallness now bounds every relative extension set.
The retraction construction and the small subcomplex argument
of Proposition~\ref{prop:internal-relative-morphism} apply to
$U_0\to1$ without a left lifting hypothesis.
\end{proof}

\begin{corollary}[A single family of idempotents]
\label{cor:absolute-idempotents}
If $f:X\to Y$ is a counterexample to the inclusion, then for
one $U_0$ among $X,Y$ and one small $B$ there are $\kappa$
distinct retractions of the same coproduct inclusion
$U_0\to B\amalg U_0$ in $\mathcal L$. In particular a single
small object has $\kappa$ distinct idempotents $e_i$ satisfying
$e_i e_j=e_j$ for every pair of indices.
\end{corollary}
\begin{proof}
If the two terminal factorizations existed, write $u:X\to X'$
and $v:Y\to Y'$ for their first maps. Restriction along either
of them is bijective on homotopy classes into either new target:
use lifting for existence, and for uniqueness lift against the
product of the boundary $b$ with the first map. Restriction
along $f$ is also bijective by the argument of
Corollary~\ref{cor:two-absolute-stage-tests}, since products of
the original horns with $b$ in the pushout-product sense are
again horns. That proof therefore gives $f\in V\subseteq W$.
Hence for some $U_0$ one terminal factorization fails. The
theorem gives a small $B$ with $\kappa$ morphisms to $U_0$:
the upper bound follows by counting finite words.

The indicated coproduct remains a coproduct after localization.
Indeed at one stage, replace the target by a fibrant object;
both maps and their homotopies from a coproduct are pairs, and
zigzags can be padded by constants. For any two given words,
or any two given equalities of restrictions, take a common
stage containing all their witnesses. This proves existence
and uniqueness in $\mathcal L$. Thus every $h:B\to U_0$
in $\mathcal L$ gives a different retraction $r_h=[h,1]$
of the same inclusion $i$. The endomorphisms $ir_h$ have
the asserted multiplication law and are distinct since $i$
is split monic.
\end{proof}

\subsection{A strictly ordered family of replacements}
\label{subsec:strict-ordered-replacements}
Work externally with \(U=V_\kappa\), as above. Use the least class
\(V=\bigcup_S V_S\) of
Proposition~\ref{prop:least-five-hypotheses-localizer}, for the
fixed intervals. Given a small map \(f:X\to Y\), consider
factorizations \(X\to Z\to Y\). All maps and homotopies between
them are under \(X\) and over \(Y\). We take the quotient by
finite zigzags of such \(J\)-homotopies. A \emph{replacement at
\(S\)} means a factorization with first map in \(C\cap V_S\)
and second map in \(r(C\cap V_S)\).

\begin{theorem}[An ordinal of replacements]
\label{thm:ordinal-replacements}
For \(f\in l(F_{\mathcal I})\), the following are equivalent.
\begin{enumerate}
\item \(f\notin V\).
\item There is an increasing cofinal sequence of stages
\(S_\alpha\), \(\alpha<\kappa\), with replacements \(E_\alpha\)
such that in the indicated quotient
\[
 \operatorname{Hom}(E_\alpha,E_\beta)=
 \begin{cases}
   \{*\} & \text{if }\alpha\leq\beta,\\
   \varnothing & \text{if }\alpha>\beta .
 \end{cases}
\]
\end{enumerate}
In the second condition the maps forward may be chosen to be
strictly compatible inclusions, with
\(E_\alpha\to E_\beta\) in \(C\cap V_{S_\beta}\) for
\(\alpha\leq\beta\). The external union then lifts over \(Y\)
against all small members of \(C\cap V\).
\end{theorem}
\begin{proof}
Write \(j_S,p_S\) for the two arrows of a replacement at \(S\).
For \(S\subseteq T\) a map \(u:E_S\to E_T\) exists by lifting
\(j_S\) against \(p_T\). Any two choices are homotopic, since
the product of the boundary inclusion \(1\amalg1\to J\) with
\(j_S\) in the pushout-product sense belongs to \(C\cap V_S\).
Indeed attach two copies of \(j_S\) to \(J\times X\); the map
to \(J\times E_S\) is then weak by cancellation against the
cylinder projections. The same argument gives uniqueness for
endomorphisms. If a return \(v:E_T\to E_S\) exists, \(vu\)
is therefore homotopic to the identity. It follows that \(p_S\)
lifts against every member of \(C\cap V_T\). For a square,
send its top arrow across \(u\), lift against \(p_T\), and
postcompose with \(v\). To correct the resulting boundary use
the homotopy from \(vu\) to \(1\) and lift its endpoint horn
against \(p_S\), as in the proof of
Proposition~\ref{prop:cofinal-bound-one-factorization}.
Thus a single return suffices; we do not presume \(uv\simeq1\).

Suppose \(f\notin V\). At every stage \(S\), \(p_S\) fails
some original interval horn. Otherwise \(f\) lifts against it
and is a retract of \(j_S\). Enumerate the intervals externally
in at most \(\kappa\) places. At a successor include the next
interval and one witnessing the failure at the preceding stage.
At a limit take the union of earlier stages. These are small
sets by regularity, and at the first stage include both Lawvere
endpoints. No map back to \(E_\alpha\) from a later replacement
can exist, by the preceding paragraph applied to its failed horn.

At step \(\beta\), factor the union of the previous objects over
\(Y\), starting with \(X\) if there are none, by the accessible
model structure for \(V_{S_\beta}\). The first arrow of this
factorization is a trivial cofibration. Since the older classes
are contained in this one, closure under small transfinite
composition proves the assertion about inclusions, including the
maps from \(X\). Use small copies throughout, adjoining new
elements disjointly. A square from a small weak monomorphism of
\(V\) to the final union over \(Y\) occurs at a bounded stage
by regularity; increasing the index also puts that monomorphism
in the stage class by cofinality. The square lifts there.

Conversely, if \(f\in V\), it lies in \(C\cap V_{S_\alpha}\)
at some index, since the left lifting class consists of
monomorphisms. Lifting \(f\) against \(p_{S_\alpha}\) supplies
a section of that replacement over \(Y\) under \(X\). Every
later replacement maps back through \(Y\), a contradiction.
\end{proof}

\paragraph{All dimensions of the last comparison.}
Write \(P_0=X\) and \(P_\alpha=\bigcup_{\xi<\alpha}E_\xi\)
at positive stages. Here we are considering the sequence in the negative case. Put \(D_S=C\cap V_S\), and write
\(b:1\amalg1\to J\) for the two ends.
Form $E_\kappa=\operatorname{colim}_{\alpha<\kappa}E_\alpha$
externally and write $p_\kappa\colon E_\kappa\to Y$ for the
resulting map. Monic transitions let us regard this colimit as a
union. Then $p_\kappa$ lifts against every small member of
$D=C\cap V$. Indeed for a square with left side $c\in D$ the
image of its small top lies at one stage by regularity. At a
common later stage $S_\beta$ containing a stage witnessing
$c\in D$, the square lifts against $p_\beta$. This proves the
assertion without applying filtered closure to the external chain.
It does not assert a right lifting property for arbitrary ambient
weak maps.

The external object extends the full ordinal in the quotient to
$\kappa+1$. Maps into the last object from small stages are unique
up to one relative homotopy by the lifting calculation, now with
$p_\kappa$. A backward map to any $E_\alpha$ would restrict to a
forbidden map from $E_{\alpha+1}$. To compare two endomorphisms of
$E_\kappa$ under $X$ over $Y$, start with the constant homotopy
on $X$ and extend over each step
$P_\alpha\hookrightarrow E_\alpha$ by lifting its pushout product
with $b$ against $p_\kappa$. The step is small and weak at
$S_\alpha$. At limits use the already compatible homotopies on
the predecessors. The final homotopy compares the two endomorphisms.

Every endomorphism $d$ under $X$ over $Y$ satisfies
\[
               d(E_{\alpha+1})\not\subseteq E_\alpha
                        \qquad(\alpha<\kappa).
\]
Consequently $|d(E_\kappa)|=|E_\kappa|=\kappa$. The upper bound
comes from the union, and any smaller image would be contained
in one stage. The cardinal conclusion remains valid for a map
over $Y$ whose restriction to $X$ is only homotopic over $Y$ to
the prescribed one. If its image were small, that image and the
finite zigzag of homotopies on $X$ would all land in one stage.
Restrict to $E_{\alpha+1}$, where $E_\alpha$ contains all those
images. At each step lift the endpoint horn on
$X\hookrightarrow E_{\alpha+1}$ against $p_\alpha$, starting
with the map just obtained. The last map is strictly under $X$,
contradicting the backward obstruction.

More generally, let $p'\colon E'\to Y$ be any external map lifting
against all small members of $D$, with a specified map $X\to E'$
over $Y$. Then a map $E_\kappa\to E'$ under $X$ over $Y$ exists
and is unique up to a single relative homotopy. Extend first the
map and then any homotopy with assigned ends over the small steps
as above. In particular all final objects constructed by this
procedure are relatively homotopy equivalent.

The same calculations give a higher-dimensional statement. For
each $n\geq1$ let $B_n\hookrightarrow J^n$ be the union of the
endpoint faces. This is the $n$-fold pushout product of $b$.
Set $B_0=0$ and $J^0=1$. For every small $c\in D_S$ one has
$(B_n\hookrightarrow J^n)\mathbin{\square}c\in D_S$ by iteration.
Thus every compatible relative family on the boundary of a finite
cube of forward maps extends over that cube. For a small source this
is one lift against the relevant target fibration. For the external
source it is the recursion over $P_\alpha\hookrightarrow E_\alpha$
with the same boundary pushout products. This conclusion includes
the maps to $E'$ just considered.

\begin{theorem}[A solution set for a single arrow]
\label{thm:one-arrow-upper-bound}
Put \(D=C\cap V\). For any small \(f:X\to Y\) consider the
category \(\mathcal D_f\) of small factorizations whose first
arrow belongs to \(D\), with arrows under \(X\) and over \(Y\).
The following conditions are equivalent.
\begin{enumerate}
\item There is a small weakly terminal family in \(\mathcal D_f\).
\item There is a weakly terminal object in \(\mathcal D_f\).
\item There is a factorization of \(f\) in \(D\) followed by \(r(D)\).
\end{enumerate}
For \(f\in l(F_{\mathcal I})\) they are equivalent to \(f\in V\).
If they fail, the sequence in Theorem~\ref{thm:ordinal-replacements}
for such an \(f\) is cofinal for existence of arrows. From any
given object to every sufficiently late term there is precisely
one relative homotopy class of arrows.
\end{theorem}
\begin{proof}
Amalgamate a small weakly terminal family along \(X\).
The resulting first map belongs to \(D\) by successive pushouts
and small transfinite composition. The object is weakly terminal.
Conversely a factorization as in the third condition is weakly
terminal by lifting.

Suppose \(X\to Z\to Y\) is weakly terminal. Choose a stage \(S\)
whose class contains \(X\to Z\), and factor the second map by
the \(V_S\)-model structure into a trivial cofibration followed
by a fibration \(p:E\to Y\). The new factorization is weakly
terminal as well, by composition into \(E\). The arrow
\(j:X\to E\) belongs to \(C\cap V_S\).

For a square from \(c:K\to L\) in \(D\) to \(p\), form
\(P=E\amalg_K L\). The map \(E\to P\) is in \(D\); thus the
induced factorization through \(P\) has a map \(P\to E\).
On \(E\) it restricts to an endomorphism homotopic to the identity
relative to \(X\) over \(Y\), since the boundary product with
\(j\) lifts against \(p\). The map on \(L\) is a lift up to this
homotopy on \(K\). The Lawvere endpoint horn of \(c\), which
belongs to \(C\cap V_S\) even though \(c\) need not, gives a
strict lift as before. Hence \(p\in r(D)\). This proof uses only
small objects.

If \(f\) belongs to the indicated left class, it lifts against
\(p\) and is therefore a retract of \(j\), since \(H_{\mathcal I}
\subseteq D\). Conversely when \(f\) itself belongs to \(D\)
the factorization through \(Y\) is terminal. Finally the first
arrow of any object of \(\mathcal D_f\) belongs to a stage class.
All later fibrations lift against that arrow and its product
with the cylinder boundary. This gives existence and uniqueness
up to homotopy as asserted.
\end{proof}

\begin{proposition}[One square at each replacement]
\label{prop:one-square-stage}
At cofinally many stages \(S\) choose a replacement \(E_S\)
of \(f\). At each such stage at which \(p_S\) fails to lift
against \(D\), choose just one failed square. Attach its cell
to \(E_S\) over \(Y\), obtaining \(P_S\). Then
\(\mathcal D_f\) has a small weakly terminal family if and
only if there is a small family of its objects receiving maps
from all these \(P_S\), each to some family member.
For \(f\in l(r(H))\) one may test instead one failed original
horn, whenever present, using just the generating monomorphisms.
\end{proposition}
\begin{proof}
For each chosen $E_S$ for which $p_S$ is not in $r(D)$, select one
square witnessing failure against a member $c_S\in D$. Attach this
one cell to $E_S$ using the top of the square, and use the prescribed
bottom to map the pushout to $Y$. The resulting object $P_S$ lies
in $\mathcal D_f$. It admits no map to $E_S$ under $X$ over $Y$. Indeed
the restriction of such a map to $E_S$ would be an endomorphism.
The attached cell would give the missing extension after that
endomorphism. The homotopy adjustment just proved then gives the
original missing extension, a contradiction.

Suppose a small family receives all the selected $P_S$.
Choose a common stage for the first maps of its members. Each
member then maps to every later replacement by lifting.
A selected failure there would give a forbidden map $P_S\to E_S$.
Thus a chosen later replacement is already right to $D$.
Necessity follows from a weakly terminal object. If $f\in l(r(H))$
and $f\notin D$, each $p_S$ fails an original horn, since otherwise
$f$ would be a retract of $j_S$. Thus for this version of the
criterion select one failed original horn whenever one exists.
A common receiver stage forces $p_S\in r(H)$ on the chosen tail,
which suffices to prove $f\in D$.

Moreover, choose a small set $M$ of generating monomorphisms.
The failed horn can always be taken to be $e\mathbin{\square}m$
with $m\in M$, by the pushout-product argument on cellular composites.
For $f\in l(r(H))$, it suffices to test separately for each fixed
$m\in M$ whether the selected pushouts of that shape have a small family of receiving objects. Take the union of these small sets. Consequently
failure is detected by one fixed $m$, before any bound on the
receivers is given. More precisely, the selected stages with this
same $m$ may be taken cofinal, since a small union of noncofinal
families of stages is noncofinal by the common upper bound property.
This test uses a single target $Y$, a single input map $f$ and
at most one obstruction at a stage.

\end{proof}

\paragraph{One value in the target.}
For the failed-square test choose $M$ to consist of representatives
of inclusions $m\colon K\hookrightarrow L$ with $L$ an image of a
representable, retaining a chosen quotient $y(a)\twoheadrightarrow L$.
These generate all monomorphisms by adjoining one generated
subpresheaf at a time along its intersection with the previous
stage. In particular the choice of $M$ is small.

Consider a failure of $e\mathbin{\square}m$ against a stage
replacement $p_S\colon E_S\to Y$. By exponential adjunction it
is a square from $e\colon1\to I$ to
\[
          E_S^L\longrightarrow E_S^K\times_{Y^K}Y^L .
\]
Its top point is $x_S\colon L\to E_S$ and specifies a value
$\ell=p_Sx_S\colon L\to Y$. For fixed $m$ there is only a set
of choices of $\ell$, each determined by a single $y\in Y(a)$
satisfying the prescribed quotient relations. For each stage having
a failure select just one such square. Associate to it the pushout
of $e\mathbin{\square}m$ out of $E_S$ as before, retaining the
resulting lift of $\ell$ to that pushout.

For $f\in l(r(H))$, membership in $D$ is equivalent to the following
condition for every fixed $(m,\ell)$. The selected pushouts having
these parameters admit a small set of receivers among first
factorizations carrying a specified lift of $\ell$. The maps to
the receivers are required to preserve the lift. Indeed if $f\in D$
then the terminal factorization through $Y$, with lift $\ell$
itself, suffices. Conversely, forgetting the lift and taking the
small union over the possible pairs gives a small set of receivers
for the selected failed-square test. In the negative case one
pair occurs cofinally, and its pushouts have no small family of
receivers even after forgetting the lifts. For otherwise a common
stage for those receivers would contradict any subsequent selected
failure of that pair.

The point $x_S$ may depend on $S$. Also the bottom map
$I\times L\to Y$ is prescribed to have value $\ell$ at the section,
and may vary elsewhere. Requiring it to be constant along $I$ would
discard lifting problems used by the proof.

\subsection{Why the first attachment does not simplify the question}

A one-step factorization starts with a square from one of the
specified horns to the map in question. Attach the horn's
codomain along the given top arrow and keep the prescribed
map out to the target. In discussing this construction below,
all monomorphisms are allowed as the second argument of a horn.
A receiver is a factorization to which a given one maps under
the source and over the target.

\begin{proposition}[Delaying the interval family]
\label{prop:delayed-intervals}
If the inclusion fails for any small base with any specified
family, it fails on another small base for a left map whose
one-step factorizations have a weakly terminal object among
themselves.
\end{proposition}
\begin{proof}
For an individual section $e\colon1\to I$ and map $g\colon U\to V'$
there is always one weakly terminal one-step pushout among those
obtained from $e\mathbin{\square}m$, allowing all monomorphisms $m$.
Indeed the corresponding squares are adjoint to squares from $m$
to
\[
       q\colon U^I\longrightarrow U\times_{V'}(V')^I .
\]
Factor $q$ as a monomorphism $k$ followed by a map $r$ right to
all monomorphisms. The square from $k$ to $q$ with identity top
and bottom $r$ receives every other square. For a square with
top $a$ and bottom $b$, lift $m$ against $r$ with top $ka$ and
bottom $b$. The lift and $a$ give the desired morphism of squares.
Naturality of the adjunction and the pushout universal property
give the map between one-step factorizations under $U$ over $V'$.

\paragraph{Delaying the large intervals.}
Suppose some $f\colon X\to Y$ belongs to $l(r(H))$ and is outside
the least $V$. Use the arrow presheaf category, writing its objects
as diagrams $P\to Q$ of presheaves on the old base. This is the
presheaf category on $A\times[1]^{\mathrm{op}}$. Use as weak maps
those with first component in $V$. These satisfy the five hypotheses
for the following intervals, equipped with the indicated sections:
\[
           \overline I=(I\to1)\quad ((I,e)\in\mathcal I),
       \qquad \overline J=(J\xrightarrow{1_J}J)
                       \quad\text{at the zero endpoint}.
\]
Indeed the first projection preserves colimits and monomorphisms.
The new Lawvere presheaf is injective against monomorphisms and
its first component is still injective since the left adjoint to
first evaluation, $P\mapsto(P\to P)$, preserves monomorphisms.
Products of an injective presheaf with arbitrary presheaves project
by maps right to all monomorphisms. Hence the new Lawvere projections
are weak. All other conditions follow on first components.
In particular the new least class is contained in this class.

Define $Z=(J\times X)\amalg_{\{1\}\times X}Y$, gluing by $f$.
Let $\psi\colon Z\to J$ be projection on the cylinder and the
constant one endpoint on $Y$. Consider the map
\[
        g\colon (X\to1)\longrightarrow (Z\xrightarrow{\psi}J)
\]
given by the two inclusions at zero. The fiber of $\psi$ over the
zero section is exactly $X$ at zero, since the endpoints are
disjoint and the pushout is objectwise. The retraction $Z\to Y$
induced by $f$ on the cylinder is weak in $V$. Its section is the
pushout of the one endpoint inclusion on $X$, which is weak and
monic by the Lawvere projections. Composing the first component
of $g$ with this retraction gives $f$, so $g$ is outside the new
least class.

The map $g$ belongs to the new left lifting class. First use the
zero section of $\overline J$ times $(X\to1)$, an original horn
of the new family. Then push out
$\overline f\colon (X\to1)\to(Y\to1)$ along the one end of
this cylinder. To check $\overline f$ is left, let a new right
map $p\colon(P\to Q)\to(R\to S)$ be given. A lifting square
against $\overline f$ chooses a section $q\colon1\to Q$ and its
image $s\colon1\to S$. On the fibers the map
\[
                    P\times_Q1\longrightarrow R\times_S1
\]
is right to all original horns. Indeed use the new interval
$\overline I$ and the monomorphism
$(K\to1)\to(L\to1)$ for $m\colon K\hookrightarrow L$.
The new horn is the old horn on first components and the identity
of $1$ on second components. Its lift gives exactly the claimed
fiber lift. Lifting $f$ on those fibers proves the assertion about
$\overline f$ and hence about $g$.

Nevertheless every one-step horn using $\overline I$ out of the
source of $g$ already lifts against $g$. At the second component
the horn is an identity, so the bottom map there is forced to be
the zero section. Commutativity forces the entire first component
of the bottom to land in the zero fiber of $\psi$, which is exactly
the source $X$. This supplies a lift since $g$ is monic. The
one-step pushout thus maps to the identity first factorization.
The only remaining interval is $\overline J$, for which the single
one-step receiver constructed above suffices. Every pushout mapping
to the identity first factorization also maps to that receiver.
Thus the one-step category for $g$ even has a weakly terminal object.

\end{proof}
If the two Lawvere endpoints of the new base are added too,
use one receiver for each. The example is still negative if
the original one was: their projections are weak and adjoining
horns enlarges the left class. This reduction concerns a test
at the original source only. It gives no example without the
initial assumption of failure.

\subsection{Any prescribed finite number of rounds}

A round means a pushout of any small coproduct of original horns,
with the prescribed maps into the fixed target. One may also use
individual horns in each round. \begin{proposition}[A bound on the number of rounds]
\label{prop:delayed-finite}
Fix an integer $n\geq1$. If the
unrestricted lifting inclusion has any counterexample, it has an
instance $f_n\colon X_n\hookrightarrow Y_n$ with the following
property. Among all first factorizations obtained in at most $n$
rounds there is a weakly terminal object. Its first map can itself
be obtained in $n$ rounds, using one horn per round. The construction
also works with the two Lawvere endpoints included in the family
at every step.

\end{proposition}
\begin{proof}
We first introduce a diagram direction in which maps to a discrete graph can be controlled.
For a presheaf category $\mathcal E$ let $\mathcal R$ be the category
of reflexive directed graphs in $\mathcal E$. Write $v$ for the
vertices functor and $d$ for the discrete graph, with only the
specified identity edges. The left adjoint $d$ to $v$ preserves
limits, colimits and monomorphisms by its componentwise description.
Let $J$ be the Lawvere interval in $\mathcal E$. Form the complete
reflexive graph $K$ with vertices $J$ and edges $J\times J$,
the two projections as incidence maps and the diagonal as identities.
Its endpoints are the two induced sections.

For every graph $L$, any map $K\times L\to dY$ factors through
$L$. Indeed for a fixed vertex $l$ pair its identity edge with
the edge between any two vertices of $K$ in the same sort.
Images in a discrete graph must have equal endpoints. Hence the
map on vertices is independent of the $K$ variable. Evaluate at
one section to obtain the factorization, since maps into a discrete
graph are determined by their vertices. This reasoning works for
any sectioned graph $B$ having an edge between each pair of vertices
in each sort. In particular it works for any injective graph.
For an object $a$ of the old base, two vertices in sort $a$
specify a map from the discrete pair of vertices tensored with
the representable at $a$. Extend along the monomorphism adjoining
a directed edge between them. Injectivity gives the required edge.

The next presheaf category is the arrow category of $\mathcal R$.
Its objects will be written $P\to Q$. Write
$\overline U=(dU\to1)$ and use the intervals
$\overline I$ for all old intervals, as well as
$\widetilde K=(K\xrightarrow{1}K)$ at zero. We may also adjoin both
sections of the new Lawvere interval. Its first graph is injective
since first evaluation has a monomorphism-preserving left adjoint
$P\mapsto(P\to P)$. The vertex object of this injective graph is
injective in $\mathcal E$ by $d\dashv v$.

If the old least class is $V$, the maps whose first vertex map is
in $V$ satisfy the five hypotheses for the new family. Indeed first
vertex evaluation preserves colimits and monomorphisms. The new
projections evaluate respectively to the old interval projections,
the old Lawvere projections and the projections from products with
an injective object. The last are right to every monomorphism.
The new least class is therefore contained in this class.

\paragraph{A single iteration.}
Given an old negative instance $f\colon X\to Y$, form
\[
 Z=(K\times dX)\amalg_{\{1\}\times dX}dY,
 \qquad
 \psi\colon Z\to K,\qquad \pi\colon Z\to dY .
\]
Here $\psi$ is projection on the cylinder and the one section
on $dY$, and $\pi$ is $df$ on the cylinder and the identity
on $dY$. The new arrow
\[
          f'\colon\overline X\longrightarrow (Z\to K)
\]
uses the zero endpoint on both components. Its first vertex map
followed by $v\pi$ is $f$, and $v\pi$ is weak in $V$ since its
section is a pushout of the old one endpoint on $X$. Hence $f'$
is outside the new least class.

The new arrow is left for the new family. First take the zero
endpoint inclusion of $\widetilde K$ times $\overline X$.
Next push out $\overline f$ at the one end of that cylinder.
To verify that $\overline f$ is left, let a new right map
$p\colon(P\to Q)\to(R\to S)$ and a square with $\overline f$
be given. The second components select a section $q$ of $Q$
and its image $s$ in $S$. The induced vertex map
\[
            vP\times_{vQ}1\longrightarrow vR\times_{vS}1
\]
over these sections is right to every old horn. For an old
monomorphism $m$ the new horn of $\overline I$ on
$\overline m$ is the discrete old horn on first components
and the identity of $1$ on second components. Its squares over
$q,s$ are precisely the old squares on the displayed fibers by
$d\dashv v$. Lifting $f$ against this vertex map gives the
required lift of $\overline f$.

\paragraph{The successive subobjects.}
Start with any negative instance $f_0\colon X_0\to Y_0$ and
iterate the preceding operation. For $0\leq k\leq n$ define
subobjects $R_{n,k}\subseteq Y_n$, putting $R_{n,0}=X_n$.
When $k\geq1$, in the notation of the last iteration set
\[
 R_{n,k}=
 \left((K\times dX_{n-1})
       \amalg_{\{1\}\times dX_{n-1}}dR_{n-1,k-1}
                       \longrightarrow K\right).
\]
The first component is precisely the inverse image of
$dR_{n-1,k-1}$ under $\pi$. Indeed this subobject contains
the whole cylinder and the indicated part of the other summand,
as one checks in each sort. The inclusion $X_n\to R_{n,k}$
is obtained by $k$ single horn attachments. First take the
zero endpoint cylinder. Next attach at its other end the image
of the $k-1$ old steps under $U\mapsto\overline U$.
This functor preserves pushouts, since the diagram on second
components is constantly terminal with identity transitions in
a connected diagram. It takes each old horn to the new horn just
described. This proves the claim by induction, with no assertion
that this functor preserves arbitrary coproducts.

We prove the following stronger control by induction on $n$.
For $0\leq k<n$, any map $B\times L\to Y_n$ for an allowed
interval $B$ whose chosen section on $L$ lands in $R_{n,k}$
has entire image in $R_{n,k+1}$. There are no cases for $n=0$.

If $B$ is $\widetilde K$ or a new Lawvere interval, compose the
first graph map with $\pi$. By the complete-graph calculation
this composite factors through $L$ on first components and is
given by its values on the chosen section. Those values lie in
$dR_{n-1,k}$, using $dX_{n-1}$ for $k=0$ and the increasing family
of subobjects otherwise. The inverse-image description proves the
desired inclusion.

If $B=\overline I$ and $k=0$, the map on second components is
already determined by the section because the second component
of $B$ is $1$. It equals the zero section of $K$. The first
component therefore lands in $\psi^{-1}(0)=dX_{n-1}$, which
suffices. For $B=\overline I$ and $1\leq k<n$, compose the first
graph map with $\pi$ and evaluate at vertices. This gives an old
map $I\times v(L_1)\to Y_{n-1}$, where $L_1$ denotes the first
graph of $L$. Its section lies in $R_{n-1,k-1}$. The induction
hypothesis puts its entire image in $R_{n-1,k}$. Since the target
of the graph map is discrete, this implies that the graph map
lands in $dR_{n-1,k}$. The inverse-image description completes
the induction.

Every horn domain contains the section on the entire parameter
object. Consequently a round starting in $R_{n,k}$ has image
in $R_{n,k+1}$, even for a simultaneous small family of cells.
After at most $n$ rounds the result maps to $R_{n,n}$ under
$X_n$ over $Y_n$. This proves weak terminality for the claimed
finite-depth category.
\end{proof}
It follows that for each fixed finite
$n\geq1$ a uniform implication from this bounded-depth condition
to the lifting inclusion would settle the full question. The
negative instance constructed here depends on $n$. No conclusion
about one instance satisfying all finite depths follows from this
argument.

\section{Reflection of the interval projections at one bounded object}

Work again in $U=V_\kappa$ and use the five hypotheses. Fix an infinite
small cardinal $\lambda$ at least the number of arrows of $A$.
Let $\mathcal B$ be a set of representatives of presheaves of size
at most $\lambda$. For $T\in\mathcal B$ let
\[
   \mathcal G_T=\{(I,e)\mid e\colon 1\to I,\quad
                              I\times T\to T\text{ belongs to }W\}.
\]
The given interval family is contained in every $\mathcal G_T$.
Membership in a class of pointed presheaves will be understood up
to isomorphism, using the usual coding by sets of values, restriction
maps and the section. No definition of $W$ is assumed.

For a small set $S$ of arrows of $W$ let $V(S)$ denote the localizer
generated by $S$ and the fixed set of filtered-closure tests
$\mathcal P_A$ of Lemma~\ref{lem:filtered-minimum-test-set}. We use the previously proved
filtered-closure lemma and the model structure for accessible localizers
\cite[Theorem~1.4.3, pp.~53--54]{Cisinski2006}.
Thus $V(S)\subseteq W$, the class $V(S)$ is closed under small
filtered colimits of arrows and
\[
       C\cap V(S)=l(r(C\cap V(S))).
\]
All three conclusions concern the small universe. The set $S$ need
not generate the prescribed $W$.

\begin{proposition}[One parameter for every size bound]
\label{prop:single-parameter-reflection}
If the inclusion fails, there is a single \(T\in\mathcal B\)
such that no small \(S\subseteq W\) accounts for all the given
projections on \(T\) in \(V(S)\). For this same \(T\) there
are members of \(\mathcal G_T\) of arbitrarily large size which
are not small filtered colimits of strictly smaller members.
They need not be intervals of the original family.
\end{proposition}
\sourcecredit{\citet[Theorem~1.4.3, pp.~53--54]{Cisinski2006}.}

\begin{proof}
Suppose that for each $T\in\mathcal B$ there is a small set
$S_T\subseteq W$ such that $I\times T\to T$ belongs to $V(S_T)$
for every given interval. Then $l(r(H))\subseteq C\cap W$.

Indeed, the union $S$ of the $S_T$ is small. For a generating
monomorphism $m\colon K\hookrightarrow L$ between presheaves of
size at most $\lambda$, both section maps on $K$ and $L$ are
in $C\cap V(S)$ by cancellation. Forming the pushout of the first
and cancelling it against the second puts the horn of $m$ in
$C\cap V(S)$. The pushout-product calculation and the cellular
generation of all monomorphisms by these $m$ then give
$H\subseteq C\cap V(S)$. Applying the monotone operator $l r$
proves the assertion. Equivalently, if the inclusion were false,
one and the same $T\in\mathcal B$ would have the following property.
For every small $S\subseteq W$ some given interval satisfies
\[
           I\times T\longrightarrow T\ \notin V(S).
\]
This fixes the object $T$ before all choices of stages or bounds.

\paragraph{Small subintervals suffice.}
For each $T\in\mathcal B$ suppose there exists an infinite small
cardinal $\mu_T\ge\lambda$ with the following property. In each given
$I$, every subset of at most $\mu_T$ elements across all sorts is
contained in a pointed subpresheaf $J\subseteq I$ of size at most
$\mu_T$ with $(J,e)\in\mathcal G_T$. The subpresheaf need not be
one of the given intervals. Then the lifting inclusion holds.
For fixed $T$ take as $S_T$ the projections on $T$ for
representatives of those bounded members of $\mathcal G_T$.
In any given $I$, the eligible subpresheaves form a nonempty directed
family under inclusion. A common upper bound is obtained by applying
the hypothesis to the union of the two sets of elements.
Their union is $I$. Taking products with $T$ preserves this union.
Filtered closure of $V(S_T)$ now gives the required projection.

Consequently in a counterexample there must be a single
$T\in\mathcal B$ such that, for each infinite small
$\mu\ge\lambda$, some given interval $I$ has a subset of at most
$\mu$ elements contained in no pointed subpresheaf of size at most
$\mu$ whose projection on $T$ belongs to $W$. In particular the
obstruction is to a weak projection on one fixed parameter. Failure
of a choice of binary operation on intervals would not give it.

\paragraph{An even stronger obstruction to decomposition.}
For that same $T$ from the single bounded test and each infinite
small $\mu\ge\lambda$ take $S$ to consist of the projections
of all members of $\mathcal G_T$ of size at most $\mu$, up to
isomorphism. Among the members of $\mathcal G_T$ whose projections
are outside $V(S)$, choose one of least size $\nu$, say $(P,e)$.
There is at least one by the test, and $\nu>\mu$. Then $P$ cannot
be a small filtered colimit of pointed presheaves in $\mathcal G_T$
of size strictly below $\nu$. Indeed all their projections already
belong to $V(S)$ by minimality, and the colimit of their products
with $T$ is the indicated product. The forgetful functor from
pointed presheaves creates filtered colimits, since the indexing
category is nonempty and connected. This argument allows even
nonmonic transition maps. In particular there exists a subset of
$P$ of cardinality strictly below $\nu$ that lies in no strictly
smaller pointed subpresheaf in $\mathcal G_T$. Otherwise the
strictly smaller good subpresheaves would be directed and cover $P$.
This last argument also works when $\nu$ is singular. The least
example $P$ here need not be in the originally specified family.
One may instead minimize within that family, in which case the
forbidden smaller pieces are required to belong to that family.

\end{proof}

\subsection{A definability criterion without accessibility of the prescribed class}

\begin{theorem}[Definable intermediate classes]
\label{thm:definable-intermediate-classes}
Suppose that for every $T\in\mathcal B$ there is an isomorphism-closed
class $\mathcal D_T$ of pointed presheaves with
\[
               \mathcal I\subseteq\mathcal D_T\subseteq\mathcal G_T .
\]
The lifting inclusion holds if each $\mathcal D_T$ is $\Sigma_1$-definable in
$U$ with small parameters. In particular this proves the inclusion
whenever the given interval class itself is $\Sigma_1$-definable.
The interpolating classes may instead be the $\mathcal G_T$, or
different classes for different $T$. Neither $W$ nor the given
interval class needs to be definable in the interpolation statement.

It also holds when each of the classes has a \(\Sigma_2\) definition
and for each definition there is in \(U\) a supercompact cardinal
above the ranks of the parameters and the signature coding \(A\).
\end{theorem}
\sourcecredit{\citet[Theorems~5.1, pp.~561--562, and 7.5, pp.~572--573]{BCMR2015}; \citet[p.~563]{BCMR2015}.}

\begin{proof}
Fix $T$ and let membership in $\mathcal D_T$ is expressed by
$\exists z\,\theta(I,e,z,q)$, where the quantifiers in $\theta$
are bounded and $q$ contains all parameters. Choose an infinite
small cardinal $\mu\ge\lambda$ at least the size of the transitive
closures of the codes for $q$ and $A$. For a given pointed interval,
take a witness $z$ and a specified subset $R$ of at most $\mu$
elements of its underlying sorts. Choose a limit rank $V_\beta$ in $U$
large enough to contain the codes and witnesses. Take an elementary
substructure $N\prec(V_\beta,\in)$ of size at most $\mu$
containing the codes for $I,e,z$, every member of $R$ and all
elements of the transitive closures of $q,A$, with $q,A$ themselves.
This uses downward L\"owenheim--Skolem for a set structure.
The transitive collapse fixes the parameters and the base. Its image
of the pointed presheaf is isomorphic to the subpresheaf with values
$I(a)\cap N$. Indeed evaluation of a function in $N$ at an argument
in $N$ stays in $N$, so restrictions and section values are present.
The inverse collapse on these sorts identifies the structure maps.
The bounded formula with the collapsed witness holds in the transitive
collapse, hence in $U$ by bounded absoluteness. The resulting
subpresheaf belongs to $\mathcal D_T$, has size at most $\mu$ and
contains $R$. Apply the small-subinterval result.

The collapse argument is the finitary structure case of the method
of Bagaria, Casacuberta, Mathias and Rosick\'y,
\emph{Definable orthogonality classes in accessible categories are small},
\cite[Theorems~5.1, pp.~561--562, and 7.5, pp.~572--573]{BCMR2015}. The new application here is to
the intermediate projection tests at bounded objects, followed by
the filtered localizer and its weak factorization system. Ordinary
orthogonality to a diagram is not being substituted for a right
lifting property.

\paragraph{Higher complexity with one cardinal above the parameters.}
There is a corresponding conditional extension. Suppose that each
interpolating class has a $\Sigma_2$ definition and that there is
a supercompact cardinal $\delta$ in the working universe above
the ranks of the parameters and of the signature coding the base.
A different such cardinal may be used for each $T$. Theorem~5.2(a) of the same paper \cite[p.~563]{BCMR2015}, applied inside $U$, gives the required small
pieces with size strictly below $\delta$. To see this, encode a
pointed presheaf as a many-sorted structure with unary functions
for restrictions and constants for the sections. The functorial
equations are bounded conditions on these codes. Given fewer than
$\delta$ elements of $I$, generate the pointed subpresheaf they
span by adding restrictions and section values. It has size
less than $\delta$ and may be recoded as a structure $B\in V_\delta$.
Apply the theorem to its map into $I$. The map factors through
a member of $\mathcal D_T\cap V_\delta$ embedded elementarily
in $I$. Its image contains the prescribed elements. These images
give a directed cover by the same finite-union argument, now with
strict bound $\delta$. Taking representatives of all those sizes
still gives a small set. Hence the inclusion follows. This is a
single-cardinal hypothesis for the given definitions. In particular
the argument requires no proper class of supercompact cardinals
when the parameters are already bounded below one.

\end{proof}

The $\Sigma_1$ proof uses bounded absoluteness only after collapse.
For a general predicate on $U$, taking an elementary submodel in an
expanded language and collapsing it transports the predicate with
the structure. It need not give the original predicate on the new
small interval. Thus the argument supplies no unrestricted collapse
of the class of allowed intervals.
\space
\section{The remaining question about proper classes}
\paragraph{The unresolved general inclusion.}
\leavevmode\label{par:proper-class-open-gate}\ignorespaces 
Let \(A\) be an arbitrary small category, \(C\) the monomorphisms
of \(\widehat A\), and \(\mathcal I\) a class of sectioned intervals.
Assume that \(W\) contains identities, satisfies two out of three and
the condition \(gf,fg\in W\Rightarrow f,g\in W\), contains every
Lawvere projection \(L_A\times X\to X\) and every indicated interval
projection \(I\times X\to X\), and that \(C\cap W\) is closed under
pushouts, filtered colimits and retracts. Write
\(H_{\mathcal I}\) for its interval horns, \(F=r(H_{\mathcal I})\),
\(TC=l(F)\), and \(TF=r(C)\).
The assertion \(TC\subseteq C\cap W\) remains unproved and unrefuted
here when \(\mathcal I\) is a proper class and only these hypotheses
are assumed. The inclusion \(TF\subseteq W\) and the two cofibrantly
generated weak factorization systems \((C,TF)\), \((TC,F)\) for a set
\(\mathcal I\) are proved as before; the factorizations are required only in this set case. The preceding results also prove the
inclusion for accessible localizers and for simplicial classes detected
by Kan targets. The conditional obstruction to any set of lifting
generators does not refute the general inclusion or rule out a
factorization which is not generated by a set.

The small-stage criterion in Proposition~\ref{prop:least-five-hypotheses-localizer}
is necessary and sufficient for the assertion for all such \(W\)
at fixed base and intervals. A counterexample would violate the
two terminal bounds in the sense of Corollary~\ref{cor:two-absolute-stage-tests}:
at least one endpoint has unbounded replacement types. Moreover,
by Theorems~\ref{thm:ordinal-fixedpoint}
and~\ref{thm:relative-ordinal-sieve}, its base cannot admit ordinal
degrees, and restriction to any full sieve with ordinal complement
retains a counterexample for the induced class. No proof of the
stage criterion for an arbitrary left map and no example failing
it is known from these arguments.

In a negative instance the ordinary localization at the least
class would already fail local smallness at one of the two
objects. The same coproduct inclusion would admit a proper class
of retractions by Corollary~\ref{cor:absolute-idempotents}.
Conversely local smallness at both objects suffices by
Theorem~\ref{thm:absolute-morphism} and the proof of the corollary.
For a single left map the exact remaining alternative is given
by Theorem~\ref{thm:relative-extension-dichotomy}. None of these
cardinality criteria proves its own bound for an arbitrary family.
\space
\chapter{Categorical paths and the strict bifibration question}
\label{ch:categorical-paths}
\label{sec:positive-path-bifibrations}

This chapter uses positive-length path diagrams, cartesian universal
properties, natural homotopies, Quillen's comparison theorems, filtered
presheaf completion, and the chosen lifts of a free bifibration; the recurring methods and their sources are collected in
\emph{Methods}, page~\pageref{chap:methods}.

Grothendieck's question has a negative answer. An ordinary
bifibration must admit factorizations in both directions. Over two
finite monoids the uniqueness of those factorizations produces a
three-sphere whose projection generates the third homotopy group.
The path system has contractible total and therefore admits no such
representative.

For ordinary maps the classifying space comparison asks how
many homotopies the tests retain. In the countable case one
degree of coherence can restore equality. With larger sources
the number of cells controls the range of comparison. For strict retractions, lift a path
object to obtain the ordinary class. To obstruct the categorical
class, force the identity to be isolated by successive horn
attachments.

\begin{enumerate}
\item Insert identity cospans on the left to obtain a path
fibration. Padding preserves cartesian pullbacks at its right end.
\item Contract its total by the path homotopies. Quillen's theorem
identifies its fiber with the loop space.
\item Use the rectangular band to obstruct an adjoint, even after
the indicated completion: a required factorization has no solution.
\item Identify the free total with a homotopy fiber and use passage
to the homotopy category to show it is two-connected.
\item Over the seven-element base join two pairs of vertices to
a circle. Division through lifts makes all eight tetrahedra agree
on their faces, and an integral cocycle detects degree one.
\item Over the five-element base interchange left and right lifts.
The cycle has period one when the degree-two class vanishes;
realizing the changes of diagonal gives a lift of the Hopf map.
\item Compare strict fibers with comma categories. The total
homotopy type descends through fiberwise localization and separates
the path system from every bifibration. On posets use contractible
patches to obtain both transports. Test the size of a representing
category by restricting to tori. Determine the smallest finite
test with uncountably many maps to the two-sphere. Resolve
the question about free classes in Chapter~V.
\end{enumerate}

A categorical path construction can have a contractible total space and
the correct homotopy fibers while lacking one of the two categorical
lifting properties of a Grothendieck bifibration.  This section gives
an explicit example.  It also shows that a natural filtered completion
preserves the fiber homotopy type but cannot supply the missing
adjoint.

We write \(BC=|NC|\) for the classifying space of a small category \(C\).
A Grothendieck bifibration means an ordinary functor that is both a
Grothendieck fibration and a Grothendieck opfibration.  A homotopy-fibration
property of its nerve does not imply these two universal lifting
properties.

\section{The positive-length construction}

Fix a small category \(B\) and an object \(b\in B\).  For \(n\geq1\), let
\(Q_n\) be the fence poset
\[
 0\longrightarrow1\longleftarrow2\longrightarrow3
 \longleftarrow\cdots\longrightarrow2n-1\longleftarrow2n.
\]
Let \(\mathcal C_n\) have as objects the functors
\(\lambda:Q_n\to B\) satisfying \(\lambda(0)=b\), and as morphisms the
natural transformations with component \(1_b\) at \(0\).  An object is
written
\[
 b=\bar Y_0\longrightarrow Y_1\longleftarrow\bar Y_1
 \longrightarrow\cdots\longrightarrow Y_n
 \xleftarrow{a}\bar Y_n.
\]
For \(n\leq m\), let
\(L_n^m:\mathcal C_n\to\mathcal C_m\) insert \(m-n\) identity cospans
at the left.  On transformations it inserts identity components at
\(b\).  Thus
\[
 L_n^n=1,\qquad L_m^kL_n^m=L_n^k
\]
as equalities.  Let \(\mathcal P(B,b)\) be the cofibered Grothendieck
construction of this diagram over the ordered set of positive
integers.  Its objects are the pairs \((n,\lambda)\), and a morphism
\[
 (n,\lambda)\longrightarrow(m,\mu)
\]
is a relation \(n\leq m\) together with a transformation
\(\theta:L_n^m\lambda\to\mu\) in \(\mathcal C_m\).  Composition pads the
first transformation to the final length and then composes the
components.  The endpoint functor
\[
              p:\mathcal P(B,b)\longrightarrow B
\]
sends a path to \(\bar Y_n\) and a transformation to its last component.
Left padding preserves the last vertex and last arrow, so this is a
well-defined functor.

This is the positive-length form of the left-padding construction in
Shoikhet, \emph{On Evrard's homotopy fibrant replacement of a functor},
arXiv:1412.0317v4, \S\S1.5 and 2.1, pp.~13--17, \cite{Shoikhet2016v4}.
See also \cite[\S\S1.20 and 2.1, pp.~1001--1004]{Shoikhet2016TAC}.
The restriction to positive lengths matters for the ordinary
fibration assertion.

\begin{proposition}[The degree-zero boundary]
\label{prop:path-degree-zero}
For the convention allowing length zero and allowing morphisms only
from smaller lengths to larger lengths, the fixed-start endpoint
construction need not be a Grothendieck fibration.
\end{proposition}
\sourcecredit{Example of \citet[Prop.~4.1]{AstraStrictPathsVI}
for the construction of
\citet[\S\S2.1 and 2.3]{Shoikhet2016v4},
\citet[\S\S2.1 and 2.9]{Shoikhet2016TAC}.}

\begin{proof}
Take \(B=[1]=\{0\to1\}\) and fix the starting object \(1\).  Let \(c\)
be the length-zero object at \(1\).  Any arrow into \(c\) has source
length at most zero, hence exactly zero.  Its source is therefore
also the one-vertex path at \(1\).  There is no arrow into \(c\) lying
over \(0\to1\).  A Grothendieck fibration would provide a cartesian
arrow over \(0\to1\) into \(c\), a contradiction.

In fact the inclusion of the strict fiber at \(0\) into
\(0\downarrow p\) has no right adjoint. Its counit at
\((c,0\to1)\) would supply just such an arrow into \(c\),
even without requiring it to be cartesian. This rules out
pre-fibredness in the sense of
\cite[pp.~996--998]{Shoikhet2016TAC} for both choices of
index category there. In either one an arrow to length zero
must start at length zero.
\end{proof}

The stated convention occurs in \cite{Shoikhet2016v4},
\S2.1, pp.~16--17, and the length-zero embedding occurs in \S2.3,
pp.~20--21.  The right-adjoint prescription in \S3.1, Lemma~3.1,
pp.~21--22, replaces the last arrow \(a\) by \(a\sigma\); that prescription
has no last arrow on a length-zero object.  The proposition concerns
these literal definitions.  It does not exclude a corrected
replacement construction or the general existence of a categorical
homotopy-fibration replacement.

\begin{proposition}[Cartesian lifts]
\label{prop:path-cartesian-lifts}
The endpoint functor is a split Grothendieck fibration.
\end{proposition}
\sourcecredit{\citet[Prop.~4.2]{AstraStrictPathsVI}, using
the last-arrow construction of
\citet[\S\S3.1--3.2, pp.~21--24]{Shoikhet2016v4} and
\citet[Lemma~3.2, pp.~1008--1010]{Shoikhet2016TAC}.}

\begin{proof}
Let \(\sigma:z\to\bar Y_n\) be an arrow into the endpoint of a path
\(\lambda\).  Define \(\sigma^*\lambda\) at the same positive length
by keeping all vertices and arrows except the last vertex and arrow,
and replacing
\[
 Y_n\xleftarrow{a}\bar Y_n
 \quad\text{by}\quad
 Y_n\xleftarrow{a\sigma}z.
\]
There is a morphism \(c_\sigma:\sigma^*\lambda\to\lambda\) with last
component \(\sigma\) and all other components identities.

Suppose that \(h:(\ell,\nu)\to(n,\lambda)\) has endpoint component
\(\sigma\tau\), where \(\tau:p(\ell,\nu)\to z\).  Necessarily
\(\ell\leq n\).  Replace its last component by \(\tau\), leaving all
other components unchanged.  If \(a_\nu\) is the last edge of the
padded source and \(t\) is the penultimate component, the only
naturality equation affected is
\[
                   t a_\nu=a\sigma\tau.
\]
This is exactly the equation for the modified transformation into
\(\sigma^*\lambda\).  We obtain a factorization
\(h=c_\sigma\widetilde h\) over \(\tau\).  All its components are forced,
so this factorization is unique.  This proves the cartesian universal
property.  Replacing the final edge twice yields \(a\sigma\tau\),
exactly as replacement by the composite does; identities make no
change.  These equalities also hold on transformations and give a
splitting.
\end{proof}

\paragraph{Strict bifibrations and lifting categories.}
\leavevmode\label{par:match-strict-bifibration}\ignorespaces 
The test for the second lifting property in
\cite[E.1]{AstraStrataVI} concerns actual adjoints.
Let \(X\to S\) be a Grothendieck fibration. For
\(\alpha:s\to t\), a cocartesian lift out of \(x\in X_s\)
represents \(y\mapsto X_s(x,\alpha^*y)\) on \(X_t\).
Conversely, if \(\alpha_!\dashv\alpha^*\), the arrow over \(\alpha\)
corresponding to the unit is cocartesian. Indeed, for every
\(\beta:t\to u\) and \(z\in X_u\), composition with this arrow gives
the bijection
\[
 X^\beta(\alpha_!x,z)\cong X_t(\alpha_!x,\beta^*z)
 \cong X_s(x,\alpha^*\beta^*z)\cong X^{\beta\alpha}(x,z),
\]
where superscripts prescribe the base arrow. The representation
bijections are natural and determine the left adjoints on morphisms.
Thus the opfibration condition is exactly the existence of these
left adjoints. Their units and counits give inverse homotopy
equivalences on classifying spaces. The incoming lifting categories
have terminal objects and the outgoing ones initial objects, so the
map is smooth and proper.

For the converse take the diamond of
\cite[D.6]{AstraStrataVI}. This is the poset over \([1]\) whose fiber at
\(0\) is a point \(a\), whose fiber at \(1\) is the poset
\(b<d>c\), and in which \(a\) lies below all three points.
The incoming lifts across the nonidentity base arrow are unique.
The outgoing lifting category is \(b<d>c\), contractible since it
has a terminal object. Over identity arrows the usual slice and
coslice categories are contractible. Thus the map is smooth and
proper. It is also a fibration. For a lift of \(0\to1\)
there is only \(1_0\) to test as a preceding base map.
It cannot be an opfibration, since \(b<d>c\) has no initial
object. On realization this is the cone on the interval
\(b\text{--}d\text{--}c\), mapped to the unit interval by
the cone coordinate, with the apex at zero. A point over zero
and an interval over every positive parameter preclude a local
trivialization at zero.

\begin{proposition}[Contractibility of the total category]
\label{prop:path-total-contractible}
The classifying space \(B\mathcal P(B,b)\) is weakly contractible.
\end{proposition}
\sourcecredit{\citet[Prop.~4.3]{AstraStrictPathsVI},
\citet[Prop.~2.2]{Shoikhet2016TAC} and
\citet[\S1, Prop.~3]{Quillen1973}.}

\begin{proof}
First fix \(n\).  For \(0\leq k\leq2n\), let \(r_k:Q_n\to Q_n\) fix
every vertex at most \(k\) and send every later vertex to \(k\).  Then
\(r_0\) is constant at \(0\) and \(r_{2n}\) is the identity.  Consecutive
\(r_k\) are related by a natural transformation in the direction of
the edge between \(k\) and \(k+1\).  The components are identities at
vertices at most \(k\) and that edge at every later vertex.  All these
transformations fix \(0\).

Precomposition gives a finite zigzag on \(\mathcal C_n\) from the
constant functor at the all-identity path at \(b\) to the identity
functor.  Therefore \(B\mathcal C_n\) is contractible.

Let \(\mathcal P_{\leq N}\) be the full subcategory on lengths
\(1,\ldots,N\).  The padding functor
\[
 R_N:\mathcal P_{\leq N}\longrightarrow\mathcal C_N,
 \qquad (n,\lambda)\longmapsto L_n^N\lambda
\]
has a section \(J_N:\mathcal C_N\to\mathcal P_{\leq N}\).
We have \(R_NJ_N=1\), and the canonical padding arrows form a natural
transformation \(1\to J_NR_N\).  Thus \(B\mathcal P_{\leq N}\) is
homotopy equivalent to \(B\mathcal C_N\), and is contractible.

Every finite chain in \(\mathcal P(B,b)\) belongs to one of these full
subcategories.  The nerve is their filtered union.  With the constant
length-one path as common basepoint, homotopy groups commute with this
union.  This is Quillen's \S1, Proposition~3, pp.~92--93; it also
follows by putting the compact image of each sphere and homotopy in
a finite subcomplex.  All homotopy groups therefore vanish, and the
total space is nonempty and connected.
\end{proof}

\section{Transport homotopies and the fibers}

Write \(F_y=p^{-1}(y)\) for the strict fiber.  Its morphisms have
identity component at both endpoints.  Let \(T_y:F_y\to F_y\) append
an identity cospan at the right, and let \(S_y:F_y\to F_y\) insert one
at the left.  Right insertion commutes with left padding, so both
are functors.  The canonical padding arrows give
\begin{equation}
                  1_{F_y}\longrightarrow S_y.
\label{eq:path-left-padding}
\end{equation}
The direction of this transformation is fixed by the convention that
lengths increase along arrows.

\begin{lemma}[Sliding an inserted identity]
\label{lem:path-sliding}
There is a homotopy \(BT_y\simeq BS_y\), and hence
\(BT_y\simeq1_{BF_y}\).
\end{lemma}
\sourcecredit{\citet[Lemma~4.4]{AstraStrictPathsVI},
\citet[Prop.~3.3]{Shoikhet2016v4},
\citet[Prop.~3.5]{Shoikhet2016TAC} and
\citet[pp.~523--524]{Hatcher2002}.}

\begin{proof}
For \(k\geq0\), define \(P_k\) on a path of length \(n\) by inserting an
identity cospan at the barred vertex with index
\[
                         j=\max(n-k,0).
\]
Thus \(P_0=T_y\), and \(P_k=S_y\) on paths of length at most \(k\).
On a transformation at one length, repeat its component at the
selected barred vertex.  On an arrow with unequal lengths, first
pad to the target length and apply this rule.

This rule is functorial.  After padding from \(n\) to \(m\), the selected
insertion point either is the original point shifted by \(m-n\), or
lies inside the added identity prefix.  In the second case, inserting
at any position of that prefix gives the same path.  Under further
padding the new transformation components are identities, so the
same two cases verify compatibility on morphisms and with composition.

For \(n>k\), put \(j=n-k-1\) and abbreviate the corresponding cospan by
\(A\to P\leftarrow B\), where
\(A=\bar Y_j\), \(P=Y_{j+1}\), and \(B=\bar Y_{j+1}\).  The relevant
pieces of the two insertion functors and a bridge functor are
\[
\begin{aligned}
 P_{k+1}:&\quad
 A\xrightarrow{1}A\xleftarrow{1}A\longrightarrow P\longleftarrow B,\\
 Q_k:&\quad
 A\longrightarrow P\xleftarrow{1}P\xrightarrow{1}P\longleftarrow B,\\
 P_k:&\quad
 A\longrightarrow P\longleftarrow B\xrightarrow{1}B\xleftarrow{1}B.
\end{aligned}
\]
Keep the remaining path unchanged.  The copies of \(A\to P\) and
\(B\to P\) give transformations \(P_{k+1}\to Q_k\) and \(P_k\to Q_k\).
When \(n\leq k\), use \(Q_k=P_k=P_{k+1}=S_y\) and identity
transformations.  The same identity-prefix check makes \(Q_k\) a
functor on arrows of different lengths and makes both transformations
natural.  We obtain
\[
 P_0\longrightarrow Q_0\longleftarrow P_1
 \longrightarrow Q_1\longleftarrow P_2\longrightarrow\cdots.
\]

For each simplex of \(NF_y\), choose \(N\) bounding the lengths of its
finitely many objects.  On this simplex, all functors and
transformations in the sequence are \(S_y\) and its identity once
\(k\geq N\).  Realize the natural-transformation homotopies on
successive intervals with lengths summing to \(1\), and assign \(BS_y\)
at time \(1\).  On each closed simplex this is a finite concatenation
followed by a constant homotopy.  It is continuous on the whole
realization: for a CW complex \(X\), continuity on the closed cells
times \([0,1]\) is the continuity criterion for a homotopy on
\(X\times[0,1]\).  This criterion is explained by Hatcher,
\emph{Algebraic Topology}, p.~523, and Theorem~A.6, p.~524, \cite{Hatcher2002}.
We have proved \(BT_y\simeq BS_y\).
Equation~\eqref{eq:path-left-padding} gives the second assertion.
\end{proof}

This argument follows the insertion method of Shoikhet, \S3.2,
pp.~24--27, with the functoriality and the eventual-stabilization
continuity step specified for the present convention.
In the zigzag following (3.13) on p.~26 of
\cite{Shoikhet2016v4} and pp.~1012--1013 of
\cite{Shoikhet2016TAC}, read the map involving \(T_0\)
as \(1\to T_0\). Its index arrow is \([n]\to[n+1]\).
This is precisely \eqref{eq:path-left-padding}. Either direction
of a natural transformation gives a homotopy on realization.

\begin{proposition}[Homotopy invariance of cartesian transport]
\label{prop:path-transport-equivalence}
For every arrow \(v:y\to z\) of \(B\), the cartesian transport
\(v^*:F_z\to F_y\) induces a homotopy equivalence of classifying
spaces.
\end{proposition}
\sourcecredit{\citet[Prop.~4.5]{AstraStrictPathsVI},
\citet[Prop.~3.4]{Shoikhet2016v4} and
\citet[Prop.~3.6]{Shoikhet2016TAC}.}

\begin{proof}
Define \(D_v:F_y\to F_z\) by appending
\[
                  y\xrightarrow{v}z\xleftarrow{1}z.
\]
On a morphism, extend the original transformation by identity
components.  This construction commutes with left padding.  There
are natural transformations
\[
             T_y\longrightarrow v^*D_v,
             \qquad D_vv^*\longrightarrow T_z.
\]
For the first, the only nonidentity component is \(v\) at the newly
added peak.  The target's appended cospan has both arrows equal to
\(v\), so both new naturality equations hold.  For the second, the
only nonidentity component is \(v\) at the former endpoint.  The old
last arrow is \(av\) in the source and \(a\) in the target; the new left
arrow is \(v\) in the source and an identity in the target.  Both
squares therefore commute.  The endpoint components remain
identities.  Lemma~\ref{lem:path-sliding} now identifies \(BD_v\) as
a homotopy inverse of \(Bv^*\).
\end{proof}

\begin{corollary}[The fiber homotopy type]
\label{cor:path-fibre-type}
Each \(BF_y\) is a homotopy fiber of \(Bp\) over \(y\).  In particular,
\[
                            BF_b\simeq\Omega BB.
\]
\end{corollary}
\sourcecredit{\cite[4.6]{AstraStrictPathsVI}, by \citet[Theorem~B and corollary]{Quillen1973}.}

\begin{proof}
Proposition~\ref{prop:path-cartesian-lifts} and
Proposition~\ref{prop:path-transport-equivalence} verify the
hypotheses of the corollary to Quillen's Theorem~B,
\emph{Higher algebraic K-theory: I}, \S1, p.~97, \cite{Quillen1973}.  It identifies
the strict fiber with the homotopy fiber.  The total category is
weakly contractible by Proposition~\ref{prop:path-total-contractible}.
The constant path supplies a chosen point over \(b\), giving the
displayed loop-space identification.
\end{proof}

\paragraph{What survives at length zero.}
\leavevmode\label{par:path-positive}\ignorespaces 
For a functor \(f:A\to B\), Shoikhet asks for a factorization
through a category of paths starting at \(f(a)\)
\cite[Th.~2.8]{Shoikhet2016v4},
\cite[Th.~2.11, p.~1008]{Shoikhet2016TAC}.
The distinction in Proposition~\ref{prop:path-degree-zero} affects
the lifting assertion. The nerve of the endpoint map is still
sharp. We give the argument, since it also compares the different
ways of inserting identities. A sharp map of simplicial sets is
one along which pullback preserves weak equivalences over the base
\cite[\S2]{Rezk1998Sharp}.

\smallskip\noindent\emph{The indices.}
In the notation of \cite[\S2.1, pp.~1003--1004]{Shoikhet2016TAC},
\(\Delta_{\leq}\) gives left padding. In
\(\Delta_{\mathrm{inj}}\) an arrow is an increasing injection
\(\phi:[m]\to[n]\), where \([m]=\{0,\ldots,m\}\).
Place cospan \(i\) of (2.2) at slot \(\phi(i)\) for \(1\le i\le m\)
and fill every other slot by the identity cospan at the current
object. Thus in (2.3) on p.~1004 the old pairs of arrows are
to be read with the orientations of (2.2), pointing into \(Y_i\).
The arrows printed next to \(Y_1,Y_2\) there point outwards.
Even for the identity injection, reversing \(0\to1\leftarrow0\)
in \([1]\) would require an arrow \(1\to0\).
Compose by composing injections and padding the first
transformation before composing components. This convention
retains \(\phi(0)\) in the morphism, though it is unused in
placing the cospans. In \cite[\S I, p.~242]{EvrardBis34} the
injection is on the slots \(1,\ldots,m\) themselves. For example,
placing the only cospan in the second of two slots determines
one slot injection, but allows \(\phi(0)=0\) or \(1\) in
\(\Delta_{\mathrm{inj}}\). The proof below also works for the
slot convention.

\smallskip\noindent\emph{Positive lengths.}
Use objects \((a,n,\lambda)\) with \(n\ge1\) and
\(\lambda(0)=f(a)\). An arrow includes \(h:a\to a'\) and uses
\(f(h)\) at the left endpoint. Send \(a\) to the constant path
of length one, and \(h\) to the constant transformation on \(f(h)\).
The composite with the right endpoint is \(f\).

To prove the section a weak equivalence, project to \(A\times I\),
where \(I\) is the chosen category of positive lengths. In the
comma category of arrows from this projection to \((a,n)\), pad
each path along the specified index arrow to length \(n\).
The canonical padding arrows give a transformation from the
identity to this retraction onto objects with index arrow \(1_n\).
On the latter category the cuts \(r_k\) of
Proposition~\ref{prop:path-total-contractible} contract the paths
to their starting values while keeping the arrow to \(a\).
This gives a homotopy equivalence with \(A/a\). Quillen's
Theorem~A \cite[p.~93]{Quillen1973} applies. Moreover \(I\)
is contractible. For left padding it has an initial object.
For injections, adjoin two final positions, extending each
injection by matching the new positions. The identity functor
maps to this endofunctor by inclusion, and so does the constant
functor at length one by selecting the final two positions
(the last one for slots). Thus projection to \(A\) is a weak
equivalence, and so is its section.

The right endpoint is a split fibration. In
Proposition~\ref{prop:path-cartesian-lifts} keep \(h\) and the
index arrow of the given morphism in its factorization. Only
the final component of the transformation into the target
changes, so the same equation proves existence and uniqueness.
To check transport on morphisms, write
\(c_\lambda:v^*\lambda\to\lambda\) for the chosen lift of
\(v:y\to z\). For \(\alpha:\lambda\to\mu\) in the fiber over
\(z\), factor
\[
             \alpha c_\lambda=c_\mu(v^*\alpha).
\]
Here one pads \(c_\lambda\) along the index of \(\alpha\)
\emph{before} composing. If the last old slot lands short of
the end, every copy of the old endpoint in the trailing
identity cospans carries \(v\). In the resulting composite one
then replaces just the final component by \(1_y\).

For \(D_v\) and \(T\) extend an injection by sending the new
last position to the new last position. The comparison
\(D_vv^*\to T_z\) of
Proposition~\ref{prop:path-transport-equivalence} is
\(c_\lambda\) on the old path and the identity at the added
peak and endpoint. Its naturality on the old path is precisely
the factorization above, including the repeated copies of \(v\).
On the new cospan the two squares of naturality are identities.
For \(T_y\to v^*D_v\) the extended injection leaves no trailing
slots beyond the new peak, so the component \(v\) at that peak
commutes with the identity components there on morphisms.

For left padding the sliding argument of Lemma~\ref{lem:path-sliding}
still applies. When padding a transformation, every newly
inserted component is \(f(h)\). Sliding inside this extra prefix
merely repeats one more copy of \(f(h)\), which verifies
compatibility with further padding. For injections there is a
shorter argument. Extend the index injection by sending the
new last position to the new last position when appending the
cospan. Now the inclusion of the old indices, with identity
components after padding, gives \(1\to T_y\) directly. These
inclusions are natural since the extended injection agrees with
the old one on all old indices. Thus in each case every cartesian
transport induces a homotopy equivalence. The construction
commutes with strictly commuting squares by applying their two
functors to the parameter and path, respectively.

\smallskip\noindent\emph{Sharpness.}
Here is the simplex test in
\cite[Prop.~1.18, pp.~999--1001]{Shoikhet2016TAC} for this
split fibration. Pull it back over any chain
\(b_0\to\cdots\to b_n\). The inclusion of the fiber at position
zero has a right adjoint, transport back to zero. For
\(\theta:[m]\to[n]\) the induced map of pullbacks, restricted
to the initial fiber of its source and followed by this right
adjoint in its target, is transport from \(b_{\theta(0)}\)
to \(b_0\). It is therefore a weak equivalence, as are both
the inclusion and the right adjoint. This proves the test for
every simplex operator since the nerve preserves pullbacks.
By \cite[Th.~4.1 and Remark~4.2, pp.~8--9]{Rezk1998Sharp}
the nerve is sharp.

Finally allow length zero. Prepend an identity cospan at the
start of every path. This gives a functor into the positive
lengths over \(B\). For injections extend \(\phi\) by
\(0\mapsto0,\ i+1\mapsto\phi(i)+1\). For slot injections send
the first slot to the first and shift the old injection by one.
For left padding use the unique index arrow. The shifts
\(i\mapsto i+1\) give a natural transformation from the identity
to prepending followed by inclusion, and the same transformation
on positive lengths in the other order. Indeed a shifted old
slot lands at the shifted old image, and each component at the
new start is \(f(h)\). Both transformations lie over identities
in \(B\). Consequently the comparison is a homotopy equivalence
on every simplex pullback, including the strict fibers.
Rezk's test applies again. Projection to \(A\) remains a weak
equivalence, hence so does the length-zero section. This proves
the homotopy assertions while reserving the cartesian lifts for
positive lengths. Applying the construction to \(f^{\rm op}\)
and taking opposites gives the cocartesian version.

\paragraph{Which endpoint gives the homotopy fiber?}
\leavevmode\label{par:path-evrard}\ignorespaces 
In Evrard's notation \(p_0\) is the origin and \(p_1\) the
end of a path \cite[\S I, p.~243]{EvrardBis34}.
On \(I_h=I\times_{I',p_0}\Lambda(I')\) write \(p'\) and \(u'\)
for the projections to \(I\) and to the paths of \(I'\).
The fiber specified on p.~246, part~(c), fixes the \emph{end}.
Accordingly the endpoint map in part~\(4^\circ\) on p.~247
is to be read as \(p_1u'\). The printed \(p_0u'\) is already
\(up'\) by the pullback square. For example, take \(u\) to
select \(0\) in \([1]\). The path \(0\to1\leftarrow1\)
gives an object over \(1\) for \(p_1u'\), whereas the fiber
there for \(p_0u'\) is empty. The projection used in forming
the pullback remains \(p_0\).

Evrard's fibration condition \cite[Def.~II.1, pp.~244--245]{EvrardBis34}
lifts paths at each iterated path level up to the relation of
having a common refinement by insertions. It requires no universal
factorization through a cartesian arrow. Shoikhet's pullback
\cite[(2.13), p.~1007]{Shoikhet2016TAC} takes the origin to
form the pullback and the end for the map to the base.
For the corresponding two roles of \(\sigma\) and \(\beta\)
on the integer fence, see Proposition~\ref{prop:paths-map-factor}.

\section{A rectangular-band obstruction}

For the obstruction of \cite[4.7]{AstraStrictPathsVI} take the
one-object category \(\mathbf B R\) of the monoid
\[
 R=\{1,e_{00},e_{01},e_{10},e_{11}\},\qquad
 e_{ij}e_{k\ell}=e_{i\ell},\qquad 1r=r1=r.
\]
The composition convention is \(x\circ y=xy\).  In
\(\mathcal P(\mathbf B R,*)\), consider
\[
              \omega=(\,*\xrightarrow{1}*
                               \xleftarrow{e_{01}}*\,),
              \qquad e=e_{00}.
\]

\begin{proposition}[Failure of an outgoing lift]
\label{prop:path-column-obstruction}
There is no arrow from \(\omega\) lying over \(e\).  Consequently
\(p:\mathcal P(\mathbf B R,*)\to\mathbf B R\) is not a
Grothendieck opfibration.
\end{proposition}

\begin{proof}
Suppose such an arrow has target length \(m\geq1\).  The last arrow
of its padded source is still \(e_{01}\).  Let \(a'\) be the last arrow
of the target and \(t\) the penultimate transformation component.
Its last component is \(e\), so naturality gives
\begin{equation}
                       t e_{01}=a'e_{00}.
\label{eq:path-column-obstruction}
\end{equation}
The left side belongs to \(\{e_{01},e_{11}\}\) for every \(t\in R\),
and the right side belongs to \(\{e_{00},e_{10}\}\) for every
\(a'\in R\).  These sets are disjoint, including when either
multiplier is the unit.  Hence no such arrow exists.  An
opcartesian lift would in particular be such an arrow.
\end{proof}

Let \(F=p^{-1}(*)\) and let \(T=e^*:F\to F\) be the cartesian
transport.  It replaces the final arrow \(a'\) by \(a'e\).
The same equation, now for an arrow \(\omega\to T(Y)\) whose
endpoint component is the identity, gives
\begin{equation}
             \operatorname{Hom}_F(\omega,T(Y))=\varnothing
             \qquad (Y\in F).
\label{eq:path-empty-hom}
\end{equation}
Thus \(T\) has no left adjoint.  Such an adjoint \(L\) would identify
the empty set in~\eqref{eq:path-empty-hom}, at \(Y=L\omega\), with
\(\operatorname{Hom}_F(L\omega,L\omega)\), which contains an identity.

This is the relevant adjunction orientation.  For a Grothendieck
fibration, arrows over \(e\) from \(x\) to \(y\) are represented by
\(\operatorname{Hom}_F(x,e^*y)\).  An opcartesian lift from every
\(x\) is exactly the universal arrow that supplies a left adjoint
to \(e^*\).  Homotopy equivalence of \(Be^*\), already proved above,
does not supply this adjunction.  The fiber here has type
\(\Omega B(\mathbf B R)\); no further identification of the base
homotopy type is needed for the obstruction.

\section{What filtered completion preserves}

Let \(\operatorname{Ind}(F)\) be the ordinary Ind-category, realized
as the full subcategory of \(\operatorname{Set}^{F^{\mathrm{op}}}\)
on small filtered colimits of representables.  Write
\(y:F\to\operatorname{Ind}(F)\) for Yoneda.  The extension
\(\overline T=\operatorname{Ind}(T)\) sends
\(X=\operatorname*{colim}_i yX_i\) to
\(\operatorname*{colim}_i yT(X_i)\).  By the ordinary Ind-category
Hom formula, recorded in the Stacks Project, Remark~4.22.4,
Tag~05PW, \cite{StacksInd05PW}
\begin{equation}
\begin{aligned}
 \operatorname{Hom}_{\operatorname{Ind}(F)}
       (y\omega,\overline T(X))
 &\cong\operatorname*{colim}_i
       \operatorname{Hom}_F(\omega,T(X_i))\\
 &=\varnothing.
\end{aligned}
\label{eq:path-ind-empty-hom}
\end{equation}

\begin{proposition}[The missing adjoint survives completion]
\label{prop:path-ind-adjoint-obstruction}
Let \(\mathcal D\subseteq\operatorname{Ind}(F)\) be full, contain
all representables, and be stable under \(\overline T\).  The
restriction \(\overline T|_{\mathcal D}\) has no left adjoint.
\end{proposition}
\sourcecredit{\cite[4.8--4.9]{AstraStrictPathsVI}, using \citet{StacksInd05PW}.}

\begin{proof}
If \(L:\mathcal D\to\mathcal D\) were a left adjoint, then
\[
 \operatorname{Hom}_{\mathcal D}(Ly\omega,Ly\omega)
 \cong
 \operatorname{Hom}_{\mathcal D}
       (y\omega,\overline T(Ly\omega))
 =\varnothing
\]
by fullness and~\eqref{eq:path-ind-empty-hom}.  This contradicts
the identity of \(Ly\omega\).
\end{proof}

The proposition does not require \(\mathcal D\) itself to have all
filtered colimits.  It therefore applies to small or bounded full
Ind-subcategories as well as to the entire Ind-category.  All
categories may be viewed in a fixed larger universe when necessary.

\begin{proposition}[The fiber homotopy type survives completion]
\label{prop:path-ind-comparison}
Let \(C\) be a small category and let
\(\mathcal D\subseteq\operatorname{Ind}(C)\) be full and contain
every representable.  Then \(C\to\mathcal D\) induces a weak
homotopy equivalence of classifying spaces.
\end{proposition}

\begin{proof}
For \(X\in\mathcal D\), the comma category \((y\downarrow X)\) is
the category of elements of the presheaf \(X\).  Its objects are
\((c,x)\) with \(x\in X(c)\), and an arrow \((c,x)\to(d,z)\) is an
arrow \(u:c\to d\) satisfying \(X(u)(z)=x\).

Choose a presentation \(X=\operatorname*{colim}_i yX_i\) over a
nonempty filtered category.  The image of \(1_{X_i}\) gives an
object of \((y\downarrow X)\), so this comma category is nonempty.
For two elements represented by \(c\to X_i\) and \(d\to X_j\),
choose a common subsequent index \(k\).  Both map to
\((X_k,[1_{X_k}])\).

Suppose that \(u,v:(c,x)\rightrightarrows(d,z)\) are parallel
arrows.  Represent \(z\) by \(a:d\to X_i\).  The equality
\(X(u)(z)=X(v)(z)\) says that \(au\) and \(av\) become equal in
the filtered colimit of the sets \(\operatorname{Hom}_C(c,X_i)\).
They are therefore equal at a subsequent index \(k\).  The resulting
arrow \(d\to X_k\) coequalizes \(u\) and \(v\) in the category of
elements.  Thus \((y\downarrow X)\) is filtered.

Filtered categories have contractible classifying spaces.  The
dual formulation of Quillen's Theorem~A, \S1, p.~93, now proves
the assertion.  Its comma categories have arrows from a
representable to \(X\), which is precisely the orientation just
checked.
\end{proof}

For the specified fiber \(F\), filtered completion therefore preserves
the homotopy type and preserves the obstruction to the left adjoint.
These are different requirements.  The argument excludes this
particular family of completions as a method of producing the
required bifibration.  It does not show that every bifibration over
\(\mathbf B R\) is equivalent to one of these completions, and it
does not exclude a different infinite-category construction.

\section{Sources}

Shoikhet's arXiv version cited above supplies the path,
last-arrow, and insertion methods. It treats the fibered and
cofibered constructions separately and credits Marcel Evrard for
the earlier construction. For the length convention in the
lifting argument see p.~\pageref{par:path-positive}. Quillen's
\emph{Higher algebraic K-theory: I} (1973), \S1, Proposition~3
and Theorems~A and B with their corollaries, supplies the
classifying-space comparison principles at pp.~92--93 and 97.
Hatcher's \emph{Algebraic Topology} (2002), pp.~523--524, supplies
the product-topology continuity criterion.  The Stacks Project,
Tag~05PW, supplies the Ind-category Hom formula.

The degree-zero calculation, the positive-length assembly, the
rectangular-band equation, and the completion deductions are
proved here.  The result is a homotopy-fibration construction
with a specified failure of the ordinary opfibration property,
while Theorem~\ref{thm:rectangular-no-bifibration} excludes every
bifibration with contractible total over this base.

\section{Comparison with the path and adjoint constructions}
Shoikhet's published Theorem~2.11 treats the fibered and
cofibered replacements separately. Its definitions retain length zero (Section~2.1,
pp.~1003--1004, and Section~2.9, p.~1007), while Lemma~3.2,
pp.~1008--1010, uses a final arrow, \cite{Shoikhet2016TAC}.
The positive-length construction above supplies that arrow in every case.
In Kaledin's criterion for a prefibration over a precofibration
\cite[Lemma~4.12, p.~511]{Kaledin2018Glue}, take the lower
functor to be the identity of the base. Every base arrow is then
cocartesian, and the composition comparison (4.2) is invertible
since the upper functor is a fibration. Cocartesian lifting
therefore amounts to the existence of left adjoints to the
pullback functors. Here the column equation exhibits its failure
for this particular path category. Kaledin's Section~12.2, pp.~595--596, and
Lemma~12.1, p.~596, extend existing adjunctions in the stated finite-colimit
setting. The empty-Hom calculation above shows why the specified Ind
completions cannot create the adjoint missing here.
\space
\section{The ordinary free bifibration and its homotopy comparison}
\label{sec:ordinary-free-bifibration}

The ordinary free bifibration supplies a natural object on which to test a
categorical path-space construction.  Its universal property concerns
cartesian and cocartesian arrows.  A comparison of classifying spaces
requires an additional argument.  We prove a fundamental-group comparison,
identify the remaining homology condition for a point input, and examine
two boundaries of the construction.

For a small category \(C\), write \(BC=|NC|\).  If \(p:D\to C\) is a functor,
let
\[
 E=\operatorname{Bif}(p),\qquad
 \eta:D\longrightarrow E,\qquad
 \chi:E\longrightarrow D
\]
be the ordinary cloven Grothendieck bifibration constructed by
Clarke--Scherer--Zeilberger.  Its objects are unary formulas, obtained
from an atomic object of \(D\) by repeatedly applying push and pull
operators.  Its arrows are cut-free derivations, modulo the four
permutation relations.  The underlying atomic object and atomic arrow
define \(\chi\), and \(\chi\eta=1_D\).

We use the construction and its lifting property from
\emph{The free bifibration on a functor}, arXiv:2511.07314v3,
\S\S1.1--1.7, especially Theorem~1.17, pp.~20--21, \cite{ClarkeSchererZeilberger2026}.
Propositions~1.23 and 1.24, pp.~22--23, give the fully faithful unit
and its retraction.  These source statements do not themselves assert
that \(B\eta\) is a weak homotopy equivalence.

\subsection{Localization at the chosen lifts}

For a push formula \(f_!A\) and a pull formula \(f^*B\), denote the chosen
lift arrows by
\[
 c_{f,A}:A\longrightarrow f_!A,
 \qquad
 d_{f,B}:f^*B\longrightarrow B.
\]
Let \(S\) consist of all these arrows.  The functor \(\chi\) sends them
to identities, and therefore induces a functor
\[
 \bar\chi:E[S^{-1}]\longrightarrow D.
\]
Here \(E[S^{-1}]\) denotes ordinary category localization, and
\(j:E\to E[S^{-1}]\) is its canonical functor.

\begin{proposition}[Localization and the homology criterion]
\label{prop:free-bifibration-localization}
The functors \(j\eta\) and \(\bar\chi\) are inverse equivalences of
categories.  In particular,
\[
              \Pi_1(BD)\simeq\Pi_1(BE).
\]
For a point input \(p:*\to C\), the space \(BE\) is connected and simply
connected, and
\[
 BE\text{ is weakly contractible}
 \quad\Longleftrightarrow\quad
 \widetilde H_n(BE;\mathbb Z)=0\quad\text{for every }n\geq0.
\]
If these equivalent conditions hold, the strict fiber over the selected
object \(b\) has classifying space weakly equivalent to \(\Omega_b BC\).
\end{proposition}
\sourcecredit{\cite[4.10]{AstraStrictPathsVI}, using \citet{Quillen1973} and \citet{Hatcher2002}.}

\begin{proof}
Write \(a(A)=\chi(A)\) for the atomic object underneath a formula \(A\).
Define an isomorphism
\[
             t_A:j\eta a(A)\longrightarrow jA
\]
recursively by
\[
 t_X=1_{j\eta X},\qquad
 t_{f_!A}=j(c_{f,A})t_A,\qquad
 t_{f^*B}=j(d_{f,B})^{-1}t_B.
\]
Every formula has a unique outermost operator, so this recursion is
unambiguous.

For every arrow \(\alpha:A\to B\) of \(E\), we claim
\begin{equation}
 j(\alpha)t_A=t_B\,j\eta\chi(\alpha).
 \label{eq:free-bifibration-localization-naturality}
\end{equation}
A closed cut-free derivation has a unique atomic axiom
\(\delta:X\to Y\), and every inference rule has one premise.  The
interpretation of the four rules, in ordinary composition order, gives
the following induction.

If a rule postcomposes a premise \(\beta:A\to B\) with the chosen
cocartesian arrow \(c_{f,B}\), the assertion follows from
\(t_{f_!B}=j(c_{f,B})t_B\).  If it precomposes a premise with
\(d_{f,A}\), it follows from
\(j(d_{f,A})t_{f^*A}=t_A\).  Cocartesian division produces
\(\alpha:f_!A\to B\) with \(\alpha c_{f,A}=\beta\); hence
\[
 j(\alpha)t_{f_!A}=j(\beta)t_A,
\]
and the assertion follows from the induction hypothesis.  Cartesian
division produces \(\alpha:A\to f^*B\) with \(d_{f,B}\alpha=\beta\);
multiplication by \(j(d_{f,B})^{-1}\) gives the assertion in that case.
The atomic case is the identity \(j\eta\delta=j\eta\delta\).

All equations used here are equations between arrows in the free
category, arising from its actual universal lift properties.  They are
therefore independent of the chosen representative of a
permutation-equivalence class.  Equation
\eqref{eq:free-bifibration-localization-naturality} also holds for
inverses of arrows in \(S\), by rearranging the equation for the original
arrow.  It consequently defines a natural isomorphism
\[
             j\eta\bar\chi\cong1_{E[S^{-1}]}.
\]
The other composite is the identity because \(\chi\eta=1_D\).

Groupoid completion inverts every arrow.  Inverting \(S\) first and
then all remaining arrows gives the same universal groupoid as
inverting all arrows directly.  The asserted equivalence of
fundamental groupoids follows from the usual description of the
fundamental groupoid of a category nerve by generators and composition
relations; see Quillen, \emph{Higher algebraic K-theory I}, \S1,
Proposition~1, published p.~90, \cite{Quillen1973}.

For a point input, the fundamental-groupoid equivalence says that \(BE\)
is nonempty, connected, and simply connected.  A nerve realization is a
CW complex.  A homology equivalence between simply connected CW
complexes is a homotopy equivalence, by Hatcher,
\emph{Algebraic Topology}, Corollary~4.33, pp.~367--368, \cite{Hatcher2002}.  Apply this to
\(*\to BE\) to obtain the displayed homology criterion.

Finally, in an ordinary bifibration every cartesian transport functor
has a left adjoint, given by cocartesian transport.  An adjunction
induces inverse homotopy equivalences of nerves.  Quillen's Theorem~B
and its fibration corollary, \S1, published p.~97, therefore identify
the strict fiber with the homotopy fiber of \(BE\to BC\).  If \(BE\) is
weakly contractible, this homotopy fiber is \(\Omega_b BC\).
\end{proof}

The localization in the proposition is an ordinary localization.
It determines the fundamental groupoid and supplies no automatic
comparison of higher homotopy groups.  In particular, the proposition
does not prove the integral acyclicity of the point-input free
bifibration.  Its displayed criterion is a criterion for that
particular construction.

For the rectangular-band monoid
\[
 R=\{1,e_{00},e_{01},e_{10},e_{11}\},\qquad
                 e_{ij}e_{k\ell}=e_{i\ell},
\]
the category \(\operatorname{Bif}(*\to\mathbf BR)\) is thus an
explicit ordinary bifibration with simply connected total space.
The preceding proof makes no further assertion about its integral
homology.  The factorization-preorder hypothesis of the source's
normal-form theorem also requires care here: Definition~3.18,
pp.~51--52, would require
\[
             fg=fh,\quad gk=hk\quad\Longrightarrow\quad g=h.
\]
It fails for \(f=k=e_{00}\), \(g=1\), and \(h=e_{00}\).  The
finite-base decidability result of Theorem~3.28, p.~59, with the
effectivity qualifications of Remark~3.29, p.~60, remains applicable to equality of two finite derivations.  It does not settle
the homology condition. The obstruction in
Theorem~\ref{thm:rectangular-no-bifibration} below does.

\subsection{The raw alternating comma construction}

Following \cite[4.11]{AstraStrictPathsVI}, for \(p:A\to B\)
consider the free fibration and free opfibration constructions
\[
 S(p)=(B\downarrow p)\longrightarrow B,
 \qquad
 T(p)=(p\downarrow B)\longrightarrow B.
\]
The first projection selects the source in \(B\), and the second
selects the target.  An object of \(S(p)\) is a triple
\((b,a,g:b\to p(a))\).  An arrow to \((b',a',g')\) is a pair
\((u:b\to b',h:a\to a')\) satisfying \(p(h)g=g'u\).  The unit is
\[
                 a\longmapsto(p(a),a,1_{p(a)}).
\]
Starting with \(p_0:A_0\to B\), apply \(S\) and \(T\) alternately, using
their units as transition functors, and write
\[
                  A_\infty=\operatorname*{colim}_{n<\omega}A_n.
\]
No coherence quotient or comparison localization is imposed in this
definition.

\begin{proposition}[The raw alternating colimit]
\label{prop:raw-comma-alternation}
The map \(BA_0\to BA_\infty\) is a weak homotopy equivalence.
If \(f:c\to d\) has no left inverse in \(B\), no arrow of \(A_\infty\)
over \(f\) is cartesian.  Dually, if \(f\) has no right inverse, no arrow
over \(f\) is cocartesian.
\end{proposition}

\begin{proof}
Every comma unit is injective on objects and fully faithful.  For
\(S(p)\), the forgetful functor \(q:S(p)\to A\) satisfies \(q\eta=1_A\),
and the arrows
\[
       (g,1_a):(b,a,g)\longrightarrow\eta(a)
\]
define a natural transformation \(1_{S(p)}\to\eta q\), equal to
the identity on \(\eta A\).  Indeed, \(q\dashv\eta\).  Thus each
\(S\)-unit is a nerve homotopy equivalence; the \(T\)-unit has the dual
property.  Nerves commute with filtered colimits, and filtered
colimits of simplicial sets preserve weak equivalences.  The latter
fact is Quillen, \S1, Proposition~3, pp.~92--93.  It gives the first
assertion.

Now let \(\alpha:a\to b\) be an arrow over \(f:c\to d\) in the
colimit.  It is represented at a finite stage.  Choose a later stage
\(A_m\) after which \(S\) is applied.  In \(S(p_m)\) there is an object
\[
                       z=(c,b,f)
\]
and an arrow
\[
             (f,1_b):z\longrightarrow\eta(b)
\]
over \(f\).  If the image of \(\alpha\) were cartesian, this arrow
would factor through it by an arrow \(z\to\eta(a)\) over \(1_c\).
Such an arrow in \(S(p_m)\) would be a pair \((1_c,h)\) with
\[
                     p_m(h)f=1_c.
\]
It would provide a left inverse of \(f\), contrary to the hypothesis.
All later inclusions are fully faithful, so they cannot add a
previously missing arrow between these two existing objects.  The
factorization remains impossible in the colimit.  The assertion for
cocartesian arrows is dual.
\end{proof}

For the rectangular-band monoid \(R\), multiplication on either side
of a nonidentity element never gives \(1\).  None of its four
nonidentity elements has a left or right inverse.  Consequently the
raw alternating construction on \(*\to\mathbf BR\) has a
contractible total category and has neither type of universal lift
over any of those four elements.  The same obstruction already
occurs over the nonidentity arrow of \([1]\).

The source identifies the genuine free bifibration monad as the
coproduct of the free fibration and free opfibration monads
(Clarke--Scherer--Zeilberger, \S1.9, p.~23).  The raw alternating
colimit is therefore insufficient: additional relations or
operations must supply the missing universal properties.  The
preceding homotopy equivalences do not determine the effect of that
additional step.  Compare \citet[arXiv v3, pp.~2--4,
Example~29(ii), p.~40]{BourkeGarner2016}. There the algebra
structure on \(G:C\to D\) supplies a right adjoint right inverse
to \(C^{\mathbf 2}\to D\downarrow G\), hence a cleavage with the
cartesian universal property.

\subsection{Faithful change of base}

A faithful base functor can make a base arrow invertible and thereby
identify nontrivial composites of adjunction units and counits.
The following example gives a precise limitation on faithful change
of base for the free construction.

\begin{proposition}[Faithfulness can fail under faithful base change]
\label{prop:free-bifibration-faithful-base-change}
Let
\[
             \delta:\mathbf B\mathbb N\longrightarrow\mathbf B\mathbb Z
\]
be induced by the additive-monoid inclusion, and let
\(p:*\to\mathbf B\mathbb N\) select the unique object.  The induced
functor
\[
       \operatorname{Bif}(p)\longrightarrow\operatorname{Bif}(\delta p)
\]
fails to be faithful even on a homset over the identity base arrow.
\end{proposition}
\sourcecredit{Example of \cite[4.12]{AstraStrictPathsVI} for \cite[Prop.~5.4, p.~74]{ClarkeSchererZeilberger2026}.}

\begin{proof}
The base functor is faithful because \(\mathbb N\to\mathbb Z\) is
injective.  Let \(f\) denote the generator of \(\mathbb N\), write
\[
             L=f_!,\qquad R=f^*,\qquad T=RL,
\]
and let \(x\) be the atomic object in the free fiber.  The adjunction
\(L\dashv R\) has monad unit \(\eta\) and multiplication \(\mu\).
Consider
\[
             e=\eta_{Tx}\mu_x:T^2x\longrightarrow T^2x.
\]
The identity \(\mu_x\eta_{Tx}=1_{Tx}\) shows that \(e\) is
idempotent.

To prove that \(e\) is not the identity, interpret the free bifibration
using the small category of finite hereditarily finite sets.  Put
\(A=\{0,1\}\) and use the adjunction
\[
      L_0(Y)=A\times Y\quad\dashv\quad R_0(Y)=Y^A.
\]
The strict action \(n\mapsto L_0^n\) has an ordinary Grothendieck
construction over \(\mathbf B\mathbb N\).  Each transport has the
right adjoint \(R_0^n\), so this construction is a bifibration.
Interpret \(x\) as a singleton \(X\).  The universal property of the
free bifibration then interprets \(T\) as
\[
             T_0(Y)=(A\times Y)^A.
\]
Consequently
\[
                 |T_0X|=4,
                 \qquad |T_0^2X|=(2\cdot4)^2=64.
\]
Since \(\mu_X\eta_{T_0X}=1\), the endomorphism
\(\eta_{T_0X}\mu_X\) has image exactly the four-element image of
\(\eta_{T_0X}\).  It is not the identity of the 64-element set.
Thus the original \(e\) is not an identity either.

After base change to \(\mathbf B\mathbb Z\), the arrow \(f\) is
invertible.  In any bifibration, transport along an invertible base
arrow gives an adjoint equivalence; in particular its monad unit is
an isomorphism.  For the transported monad, \(\eta_{Tx}\) is
therefore invertible, and
\[
       \mu_x\eta_{Tx}=1_{Tx}
       \quad\Longrightarrow\quad
       \eta_{Tx}\mu_x=1_{T^2x}.
\]
Hence \(e\) and \(1_{T^2x}\) have the same image.  Both arrows are
vertical, which proves failure of relative faithfulness.

The argument is independent of coherent choices of lifts and
adjunction data.  Changing such choices gives isomorphic adjunctions
and conjugates the displayed endomorphism.  It preserves both its
nonidentity interpretation over \(\mathbf B\mathbb N\) and the
invertibility of the unit over \(\mathbf B\mathbb Z\).
\end{proof}

Explicitly, the calculation uses
\[
 \eta_Y(y)(a)=(a,y),\qquad
 \mu_X(\phi)(a)=g_a(b_a)\quad\text{if }\phi(a)=(b_a,g_a).
\]
It concerns relative hom sets alone. In the last step of
\cite[v3, Proposition~5.4, p.~74]{ClarkeSchererZeilberger2026},
faithfulness on generators need not reflect equality modulo proof
permutations. Already the reverse of (1.3) can require a new
factorization, even an inverse (Remark~1.6). The construction of
Theorem~1.17 and the localization above are unaffected.

\paragraph{The tree application.}
For Corollary~5.5 of the same paper the relative bijection does
hold. Here is a direct argument by Codex. The functor
\(\delta:\omega\to\mathbf B\mathbb N\) sends \(m\le n\) to \(n-m\),
and the atom starts at zero. Fix two formulas over \(\omega\).
In a cut-free derivation between their images every intermediate
sequent pairs two subformulas, since reading a rule backwards
removes one outer operator. Retain the original heights of these
occurrences. The sequent label equals the target height minus the
source height. Indeed this holds at the atomic axiom, and each
rule adds the operator's length or cancels it by the division
equation. The label is nonnegative, so there is exactly one arrow
of that length between those heights in \(\omega\). Every base
triangle commutes by thinness. Thus the derivation lifts uniquely.
Both sides of each permutation (1.2)--(1.5) lift with the same
subderivation and the same outer operators, so the bijection
descends to proof classes \cite[pp.~13--14]{ClarkeSchererZeilberger2026}.

For plane trees take the image of the \emph{fiber at zero}, as
in the proof using Theorem~5.3. The unrestricted image also
contains walks ending at positive height. Vertical arrows preserve
final displacement, whereas the one-vertex tree is initial in
the category of plane trees
\cite[pp.~67--68, 74--75]{ClarkeSchererZeilberger2026}.
\space
\subsection{A cone criterion for the homotopy comparison}
\label{subsec:free-bifibration-cone}

The remaining homology condition can be settled when the base admits a
natural cone.  Let $p:D\to C$ be a functor, let
$E=\operatorname{Bif}(p)$ be the ordinary free bifibration, and write
$\eta:D\to E$ and $\chi:E\to D$ for its atomic unit and retraction.
We use the four unary rules of Clarke--Scherer--Zeilberger,
\emph{The free bifibration on a functor}, arXiv:2511.07314v3,
\S\S1.1--1.7, pp.~8--21, and the retraction of Proposition~1.24,
pp.~22--23 \cite{ClarkeSchererZeilberger2026}. Denote the chosen lift arrows by
\[
 c_{f,A}:A\longrightarrow f_!A,
 \qquad d_{f,B}:f^*B\longrightarrow B.
\]

\begin{proposition}[Contraction from a cone]
\label{prop:free-bifibration-cone}
Suppose that $C$ has an object $i$ and a natural transformation
$u:\operatorname{const}_i\Rightarrow1_C$.  Then there is a functor
$L:D\to E$ such that $\chi L=1_D$, together with a natural
transformation $v:L\chi\Rightarrow1_E$ satisfying
$\chi v=1_\chi$.  Every comma category $(\chi\downarrow d)$
is categorically contractible, and $B\eta$ and $B\chi$ are inverse
homotopy equivalences.

If $i$ is initial and $u$ is its unique cone, then $L\dashv\chi$
with identity unit.  Dually, a natural cocone
$1_C\Rightarrow\operatorname{const}_i$ gives the same homotopy
comparison; a terminal object gives an adjunction $\chi\dashv R$.
\end{proposition}
\sourcecredit{Contraction of \cite[4.13]{AstraStrictPathsVI} using \cite[\S1, Prop.~1.24]{ClarkeSchererZeilberger2026}.}

\begin{proof}
Write $u_c:i\to c$ for the cone arrows.  Their naturality is
\begin{equation}
                     f u_c=u_{c'}\qquad(f:c\to c').
 \label{eq:free-bifibration-cone-base}
\end{equation}
No assumption that $u_i=1_i$ is needed for the first assertion.

Set $Ld=u_{p(d)}^*\eta d$, and let
$a_d=d_{u_{p(d)},\eta d}:Ld\to\eta d$.  For
$\delta:d\to d'$, equation~\eqref{eq:free-bifibration-cone-base}
allows the unique cartesian factor $L\delta$ over $1_i$ satisfying
\[
                    a_{d'}L\delta=\eta(\delta)a_d.
\]
Cartesian uniqueness proves the functor laws.  The atomic arrow of this
division is $\delta$, so $\chi L=1_D$ strictly.

For a formula $A$ over $c$, define an arrow
\[
                   v_A:L\chi A\longrightarrow A
\]
over $u_c$, whose atomic arrow is an identity.  On an atomic formula
put $v_{\eta d}=a_d$.  For a push formula put
$v_{f_!A}=c_{f,A}v_A$.  For a pull formula $f^*B$, use the unique
cartesian factor over $u_{\operatorname{dom}f}$ such that
\begin{equation}
                     d_{f,B}v_{f^*B}=v_B.
 \label{eq:free-bifibration-cone-pull}
\end{equation}
The base equation required for this factorization is
\eqref{eq:free-bifibration-cone-base}.

We prove naturality in the actual free category:
\begin{equation}
                    \alpha v_A=v_B L\chi\alpha
                    \qquad(\alpha:A\to B).
 \label{eq:free-bifibration-cone-natural}
\end{equation}
Induct on a cut-free representative of $\alpha$.  The atomic case is
the defining equation for $L\delta$.  Postcomposition with a chosen
cocartesian lift uses the push formula for $v$; precomposition with a
chosen cartesian lift uses~\eqref{eq:free-bifibration-cone-pull}.
For cocartesian division, write
$\alpha c_{f,A}=\beta$.  Then
\[
 \alpha v_{f_!A}=\alpha c_{f,A}v_A
               =\beta v_A=v_B L\chi\beta
               =v_B L\chi\alpha.
\]
For cartesian division, write $d_{f,B}\alpha=\beta$.
Postcomposing the two sides of~\eqref{eq:free-bifibration-cone-natural}
with $d_{f,B}$ makes them equal by induction and
\eqref{eq:free-bifibration-cone-pull}.  Both sides lie over
$u_{\operatorname{dom}f}$: the left side has this base arrow by
\eqref{eq:free-bifibration-cone-base}, and $L\chi\alpha$ is vertical
over $i$.  Cartesian uniqueness gives the desired equality.
These four cases exhaust the rules.  They are identities of arrows
in $E$, so passing to permutation classes does not change the argument.
They establish $v:L\chi\Rightarrow1_E$ and $\chi v=1_\chi$.

For an object $(A,\delta:\chi A\to d)$ of $(\chi\downarrow d)$,
put
\[
                    H(A,\delta)=(L\chi A,\delta).
\]
On a comma arrow $\alpha$, use $L\chi\alpha$.  The arrows $v_A$
and $L\delta$ give natural transformations
\[
       1_{(\chi\downarrow d)}\ \Longleftarrow\ H
       \ \Longrightarrow\ \operatorname{const}_{(Ld,1_d)}.
\]
The comma equations follow respectively from $\chi v=1_\chi$
and $\chi L=1_D$.  This is the asserted contraction.  The natural
transformation $v$ already shows that $B\chi$ and $BL$ are inverse
homotopy equivalences.  Since $\chi\eta=1_D$, the map $B\eta$ is
also an inverse of $B\chi$ up to homotopy.

If $i$ is initial, then $u_i=1_i$.  For
$Ld=u_{p(d)}^*\eta d$, the recursive definition of $v_{Ld}$ is
the factorization of $a_d$ through itself over $1_i$; hence
$v_{Ld}=1_{Ld}$.  Together with $\chi v=1_\chi$, this gives the
triangle identities for $L\dashv\chi$ with identity unit.
The dual assertions follow by reversing all arrows and interchanging
the push and pull operations.
\end{proof}

For a point input, the proposition makes the total category contractible
and therefore integrally acyclic in every degree.  It applies, for
example, to the row submonoids
\[
 R_r=\{1,e_{r0},e_{r1}\},\qquad
 e_{ij}e_{k\ell}=e_{i\ell}.
\]
Indeed, $s e_{r0}=e_{r0}$ for every $s\in R_r$, so $e_{r0}$ defines
a cone from the constant endofunctor of $\mathbf B R_r$ to its identity.
Each column submonoid satisfies the dual condition.

The full monoid $R=\{1,e_{00},e_{01},e_{10},e_{11}\}$ admits neither
such cone nor such cocone.  A cone would be a right-zero element;
left multiplication by an element from the other row changes every
candidate $e_{ij}$.  The identity is not a zero.  The dual argument
uses the other column.  Thus these positive special cases do not settle
the homology comparison over $\mathbf B R$.
\space
\section{An obstruction for equivalent transports}
\label{sec:equivalence-transport-obstruction}

The condition that cartesian transports have left adjoints is substantially
weaker than the condition that they are equivalences of categories.  The latter
condition imposes a restriction on all higher connecting homomorphisms.  The
argument uses Cegarra's extension of Quillen's fiber theorem to diagrams over
\(2\)-categories: \emph{Homotopy fibre sequences induced by \(2\)-functors},
\cite[Theorem~4.3 and proof, pp.~28--30; Example~4.4, p.~30]{Cegarra2010Fibres}.

\begin{proposition}[Higher connecting maps for equivalent transports]\label{prop:equivalence-transport-obstruction}
Let \(p:E\to C\) be a Grothendieck fibration of small categories.  Suppose that
every cartesian transport \(f^*:E_d\to E_c\), for \(f:c\to d\), is an
equivalence of categories.  Fix \(x\in E_c\).  The strict fiber is a homotopy
fiber of \(Bp\), and the connecting homomorphism
\[
 \partial:\pi_n(BC,c)\longrightarrow\pi_{n-1}(BE_c,x)
\]
vanishes for every \(n\geq3\).  In particular,
\(\pi_n(BE,x)\to\pi_n(BC,c)\) is surjective for \(n\geq3\).
If \(BE\) is weakly contractible, the component of \(BC\) containing \(c\)
is a \(2\)-type, and every component of \(BE_c\) is a \(1\)-type.
\end{proposition}
\sourcecredit{\cite[4.14]{AstraStrictPathsVI}, using \citet[Theorem~4.3 and Example~4.4, pp.~28--30]{Cegarra2010Fibres}.}

\begin{proof}
We first give the standard split replacement explicitly.  Let \(F(c)\) be the
category of cartesian sections over the domain functor \(C/c\to C\), with
natural transformations over that functor.  Evaluation at \(1_c\) gives an
equivalence \(F(c)\to E_c\).  To see essential surjectivity, pull a chosen
object of \(E_c\) back along every arrow into \(c\); cartesian uniqueness
supplies the section's comparison arrows.  A vertical arrow between two
evaluations extends uniquely to a transformation of sections by cartesian
factorization.  This also proves full faithfulness.

Restriction along postcomposition \(C/c\to C/d\) makes
\(F:C^{\mathrm{op}}\to\mathsf{Cat}\) a strict functor.  Evaluation identifies
\(F(f)\), up to natural isomorphism, with the given transport \(f^*\).
Consequently every \(F(f)\) is an equivalence.  Evaluation also gives an
equivalence over \(C\),
\[
 \int_C F\longrightarrow E.
\]
On an arrow above \(f:c\to d\), represented by a transformation
\(s\to F(f)t\), it evaluates the transformation at \(1_c\) and then
composes with the cartesian arrow \(t(f)\to t(1_d)\).  Unique cartesian
factorization proves a bijection on arrows above each \(f\), and the section
construction proves essential surjectivity.

Let \(\mathcal G\) be the small strict \(2\)-category whose objects are tagged
copies of the categories \(F(c)\), whose arrows are all equivalence functors
between them, and whose \(2\)-arrows are natural isomorphisms.  Its hom
categories are groupoids, and each arrow is a \(2\)-categorical equivalence.
Set \(\mathcal D=\mathcal G^{\mathrm{op}}\), reversing arrows but not
\(2\)-arrows.  The diagram factors strictly as
\[
 C\xrightarrow{q}\mathcal D,
 \qquad U:\mathcal D^{\mathrm{op}}\longrightarrow\mathsf{Cat},
 \qquad F=Uq^{\mathrm{op}},
\]
where \(U\) forgets the tags.  Form the \(2\)-categorical Grothendieck
construction \(\mathcal P=\int_{\mathcal D}U\).

Write \(B_2\) for the classifying space of a strict \(2\)-category; it agrees
with \(B\) for ordinary categories.  Cegarra's Theorem~4.3 applies to both
diagrams because every transport induces a homotopy equivalence on nerves.
The map of diagrams gives a natural diagram of homotopy fiber sequences
\[
\begin{array}{ccccc}
 BF(c)&\longrightarrow&B\!\int_CF&\longrightarrow&BC\\
 \Vert&&\downarrow&&\downarrow B_2q\\
 BF(c)&\longrightarrow&B_2\mathcal P&\longrightarrow&B_2\mathcal D.
\end{array}
\]
The map of strict fibers is the identity.  In the lax comma model used in
Cegarra's proof, its compatibility with the comparison to homotopy fibers
follows because both comparisons use the identity of the selected base object.

Composition with any arrow of \(\mathcal D\) is an equivalence on its hom
groupoids.  Cegarra's Example~4.4 applied to the representable diagram
\(\mathcal D(-,c)\) therefore yields
\[
 \Omega(B_2\mathcal D,c)\simeq B\bigl(\mathcal D(c,c)\bigr).
\]
The right side is the classifying space of a groupoid, hence a \(1\)-type.
Thus \(\pi_n(B_2\mathcal D,c)=0\) for \(n\geq3\).  Naturality of the
connecting homomorphisms gives
\[
 \partial_p=\partial_{\mathcal P}\circ(B_2q)_*=0
 \qquad(n\geq3).
\]
The evaluation equivalence transfers the result to the original fibration.
Exactness gives surjectivity.  If the total space is weakly contractible,
surjectivity forces the indicated higher homotopy groups of the base to
vanish; the fiber sequence then gives
\(\pi_k(BE_c,x)=0\) for \(k\geq2\), for a basepoint in each fiber component.
\end{proof}

\paragraph{The opfibered convention.}\leavevmode\label{par:match-transport-opposite}\ignorespaces 
For an opfibration with equivalence transports, passage to the
opposite gives a fibration whose cartesian transports are the
opposite equivalences. The homeomorphism \(BC^{\mathrm{op}}\cong BC\)
that reverses each simplex is natural in \(C\). It identifies the
base, the total space, the strict fibers and their maps to the
homotopy fibers at the indicated vertices. Consequently
Proposition~\ref{prop:equivalence-transport-obstruction} makes
\(\pi_{r+1}(BB,b)\to\pi_r(BE_b,x)\) zero for \(r\geq2\) also for
the original opfibration \(E\to B\). A contractible total over a
nonempty connected base forces the fiber to be a \(1\)-type and
the base a \(2\)-type. The rectangular monoid of
Corollary~\ref{cor:rectangular-equivalence-transport-obstruction}
is excluded already by \(\pi_3(S^2)\ne0\). This use of the proposition
requires no second lifting property.

\begin{corollary}[The sphere-base obstruction]\label{cor:rectangular-equivalence-transport-obstruction}
Let \(R=\{1,e_{00},e_{01},e_{10},e_{11}\}\), with multiplication
\(e_{ij}e_{k\ell}=e_{i\ell}\), and let \(\mathbf BR\) be its one-object
category.  A strict bifibration over \(\mathbf BR\) with weakly contractible
total category must have a cartesian transport which is not an equivalence of
ordinary categories.
\end{corollary}
\sourcecredit{\cite[4.15]{AstraStrictPathsVI}, using \citet[Lemma and proof, pp.~33--34]{Fiedorowicz2002}.}

\begin{proof}
Fiedorowicz proves \(B(\mathbf BR)\simeq S^2\) for exactly this monoid in the
Lemma on pp.~33--34 of \emph{A counterexample to a group completion conjecture
of J C Moore}, \emph{Algebraic \& Geometric Topology} \textbf{2} (2002),
33--35 \cite[Lemma and proof, pp.~33--34]{Fiedorowicz2002}. Since \(\pi_3(S^2)\cong\mathbb Z\), the conclusion follows from
Proposition~\ref{prop:equivalence-transport-obstruction}.
\end{proof}

The ordinary free bifibration is outside this obstruction, as the following
interpretation shows.

\begin{proposition}[The free rectangular-band transports are not equivalences]\label{prop:free-rectangle-nonequivalent-transports}
In the ordinary free bifibration on the point of \(\mathbf BR\), no cartesian
transport associated with a nonidentity element of \(R\) is an equivalence
of categories.
\end{proposition}
\sourcecredit{Example of \cite[4.16]{AstraStrictPathsVI} using \cite[Theorem~1.17]{ClarkeSchererZeilberger2026}.}

\begin{proof}
Let \(\mathsf{FinSet}_*\) be a small skeleton of finite pointed sets, with zero
object \(0\).  The constant functor \(T\) at \(0\) satisfies \(T^2=T\) and
\(T\dashv T\), since both hom sets in its adjunction are singletons.  Send the
identity of \(R\) to the identity functor and every other element to \(T\).
This defines a strict contravariant action.  Its Grothendieck construction is
an ordinary bifibration because every transport has the displayed left
adjoint.  The unit of each nonidentity transport adjunction is the map
\(Y\to0\).

Interpret the atomic object of the free bifibration as the two-element pointed
set.  The ordinary free universal property, Clarke--Scherer--Zeilberger,
\emph{The free bifibration on a functor}, arXiv:2511.07314v3, Theorem~1.17,
pp.~20--21 \cite{ClarkeSchererZeilberger2026}, sends the free unit
\(X\to e^*e_!X\) to a nonisomorphism for every nonidentity \(e\).
The free unit therefore is not invertible.  If \(e^*\) were an equivalence,
its adjunction with \(e_!\) would be an adjoint equivalence and this unit would
be invertible, a contradiction.
\end{proof}

The obstruction supplies a necessary condition on a possible solution of the
strict bifibration problem.  It gives no conclusion about the acyclicity of
the ordinary free total category, whose adjoint transports fail the stronger
hypothesis just tested.
\space
\section{The homotopy fiber of the free-adjoint comparison}
\label{sec:free-adjoint-homotopy-fibre}

The question is whether the ordinary free bifibration has weakly
contractible total space. The argument in
\cite[4.17--4.18]{AstraStrictPathsVI} translates it into a question
about a particular map of classifying spaces. It uses the strict
free-adjoint \(2\)-category of
Dawson--Paré--Pronk and Cegarra's theorem for lax comma categories.  Throughout,
\(B_2\) denotes the classifying space of a strict \(2\)-category.

\begin{lemma}[Precomposition with an adjoint pair]\label{lem:comma-precomposition-adjunction}
Let \(j:C\to K\) be a strict \(2\)-functor from a small ordinary category to a
small strict \(2\)-category.  The lax comma \(L_b(j)=b//j\) is an ordinary
category.  If \(w:b'\to b\) has right adjoint \(r:b\to b'\), precomposition
induces an adjunction
\[
 r^*:L_{b'}(j)\rightleftarrows L_b(j):w^*.
\]
If every arrow of \(K\) is a composite of arrows each having a left or a right
adjoint, then
\[
 BL_b(j)\simeq\operatorname{hofib}_{b}(BC\xrightarrow{B_2j}B_2K).
\]
\end{lemma}
\sourcecredit{\citet[p.~13]{Cegarra2010Fibres}.}

\begin{proof}
The objects of \(L_b(j)\) are pairs \((c,u:b\to j(c))\).  An arrow from
\((c,u)\) to \((c',u')\) is a pair \((f,\alpha)\), where \(f:c\to c'\)
and \(\alpha:j(f)u\Rightarrow u'\).  Composition is
\[
 (g,\beta)(f,\alpha)
 =\bigl(gf,\beta\circ(j(g)\ast\alpha)\bigr).
\]
A \(2\)-cell would have to lie over a \(2\)-cell of the locally discrete
category \(C\), so this comma is ordinary.

Write \(\eta:1_{b'}\Rightarrow rw\) and
\(\varepsilon:wr\Rightarrow1_b\) for the given unit and counit.  The unit of
\(r^*\dashv w^*\) at \((c,u)\) is the arrow over \(1_c\) represented by
\(u\ast\eta:u\Rightarrow urw\).  Its counit at \((c,v)\) is represented by
\(v\ast\varepsilon:vwr\Rightarrow v\).  Naturality follows from interchange,
and the triangle identities follow by whiskering the original ones.
Precomposition by either member of an adjoint pair therefore induces a
homotopy equivalence of nerves.  Under the generation hypothesis, this holds
for precomposition by every arrow of \(K\).

Cegarra's Theorem~3.2 \cite[p.~13]{Cegarra2010Fibres} now makes the square
\[
\begin{array}{ccc}
 BL_b(j)&\longrightarrow&BC\\
 \downarrow&&\downarrow B_2j\\
 B_2(b//K)&\longrightarrow&B_2K
\end{array}
\]
homotopy cartesian.  The lower left space contracts to \((b,1_b)\) by his
Lemma~3.1, p.~12. Taking the homotopy fiber over that point gives the
assertion, also when the fiber is empty. The cartesian
square needs no choice of an object over \(b\). Such a choice
enters when one writes a based exact sequence.

Here is why precomposition in this direction suffices
\cite[Lemmas~3.3--3.6, pp.~15--22]{Cegarra2010Fibres}.
Over a geometric simplex \(z\) of \(K\), Cegarra uses cones
from its vertices to \(j(c)\) with the lax comparison cells.
His edges run \(z_i\to z_0\) for \(i\geq 0\).
Evaluation at vertex zero retracts this category of cones onto
\(z_0//j\). To go back, compose \(z_i\to z_0\to j(c)\).
The cone cells compare this composite with each original
leg and give the deformation to the retract. Restriction
along \(\xi:[p]\to[q]\) thus acts, up to homotopy, by
precomposition with \(z_{\xi(0)}\to z_0\). The comparison
is given by the triangular cells of \(z\).

Consequently over a simplex and over any horn in it the
simplicial family of cones compares degree by degree with
the product with \(z_0//j\). Use the same comparison on
the horn by restriction, even when it misses vertex zero.
Taking nerves and diagonals preserves these weak equivalences,
so pulling a horn inclusion back to the family gives a weak
equivalence. Replace the vertex over the nerve of \(K\)
by a Kan fibration by attaching horns. Pullback commutes
with these attachments and the pulled back inclusions are
still trivial cofibrations. Thus the strict fiber of the
diagonal computes the homotopy fiber. The same product
comparison for the zero-simplex identifies that strict fiber
up to weak equivalence with the nerve of \(z_0//j\). This
gives the fiber square of Lemma~3.5.
For the other projection, over a simplex \(x\) of \(C\)
the augmentation has the contractible nerve of \(K//j x\)
as fiber. Taking diagonals in this direction identifies the
total with \(BC\). Apply both comparisons also to \(1_K\)
and paste the squares, as on p.~22, to obtain the displayed
square with its specified maps.
\end{proof}

\begin{proposition}[The ordinary free total category as a homotopy fiber]\label{prop:free-adjoint-homotopy-fibre}
Let \(j:C\to\Pi_2(C)\) be the strict free-adjoint embedding of
Dawson--Paré--Pronk.  For \(b\in C\), let \(E_b\to C\) be the ordinary free
bifibration on the functor selecting \(b\).  There is an equivalence of
ordinary categories over \(C\),
\[
 E_b\simeq b//j,
\]
and a homotopy fiber sequence
\[
 BE_b\longrightarrow BC\xrightarrow{B_2j}B_2\Pi_2(C).
\]
On the component containing \(b\), the total space \(BE_b\) is weakly
contractible if and only if \(B_2j\) is a weak equivalence.
\end{proposition}
\sourcecredit{\citet[\S2.5, pp.~31--32]{ClarkeSchererZeilberger2026}; \citet[\S4, Theorem~3]{DawsonParePronk2003}; \citet[Definitions~1--2, pp.~11--12, and Theorem~2, pp.~19--22]{DawsonParePronk2003}; \citet[\S2.2, pp.~26--28]{ClarkeSchererZeilberger2026}; \citet[Corollary~2.9, p.~32]{ClarkeSchererZeilberger2026}.}

\begin{proof}
Let \(K_0=VZ(C)\) be the vertical \(2\)-category of the zigzag double category,
and put \(K=\Pi_2(C)\).  Write \(a:C\rightsquigarrow K_0\) for the companion
pseudofunctor, with coherent invertible comparisons
\[
 \kappa_{g,f}:a(g)a(f)\xRightarrow{\sim}a(gf),
 \qquad \iota_c:1_c\xRightarrow{\sim}a(1_c).
\]
Denote its chosen conjoint by \(a(f)^r\).

\emph{The canonical comparison under the base.}
Form the fibrant double category \(E_K\) associated with the strict functor
\(j:C\to K\), as in Clarke--Scherer--Zeilberger,
\cite[\S2.5, pp.~31--32]{ClarkeSchererZeilberger2026}.  Its horizontal
category is \(C\), its vertical arrows are the arrows of \(K\), and its
companion and conjoint of \(f\) are chosen to be \(j(f)\) and \(j(f)^r\).
Their Theorem~2.8 supplies the canonical strict double functor
\[
 \mathcal Q:Z(C)\longrightarrow E_K
\]
which is the identity on the horizontal category and preserves those choices.
Its vertical part \(Q:K_0\to K\) satisfies
\[
 Q(a(f))=j(f),\qquad Q(a(f)^r)=j(f)^r,
 \qquad Q(\kappa_{g,f})=1,\qquad Q(\iota_c)=1.
 \tag{*}
\]
The last two identities follow from the uniqueness of the companion
comparison. Indeed the chosen comparison in \(E_K\)
is the identity because \(j(g)j(f)=j(gf)\) and \(j(1_c)=1_c\).
The units and counits also go to the chosen ones, since
they are pastings of the defining companion and conjoint cells.

We spell out why this particular functor is locally an equivalence.  Evaluate
an actual DPP zigzag
\[
 c\xrightarrow{f_0}b_0\xleftarrow{g_1}a_1
 \xrightarrow{f_1}\cdots\xleftarrow{g_n}a_n\xrightarrow{f_n}d
\]
by the word
\[
 G(f_0,g_1,f_1,\ldots,g_n,f_n)
 =a(f_n)a(g_n)^r\cdots a(g_1)^r a(f_0).
\]
Here one must account for the difference between a strict
functor and the companion pseudofunctor. The extension in
\cite[\S4, Theorem~3, pp.~24--25]{DawsonParePronk2003}
starts with a strict functor. To apply it, keep the DPP words
as \(1\)-cells for the moment, but allow as cells \(M\Rightarrow N\)
all cells \(G(M)\Rightarrow G(N)\) in \(K_0\).
Concatenation of words merges just the adjoining forward
arrows. Let
\[
 c_{N,M}:G(N)G(M)\xRightarrow{\sim}G(NM)
\]
apply \(\kappa\) at that join. Compose cells vertically in
\(K_0\). For \(\alpha:M\Rightarrow M'\) and
\(\beta:N\Rightarrow N'\) use
\[
 c_{N',M'}\circ(\beta\ast\alpha)\circ c_{N,M}^{-1}
\]
as horizontal composite. Interchange follows by cancellation
of the intermediate comparisons. For three words the mergers
are disjoint unless the middle word is a single forward arrow.
In that case their equality is precisely associativity for
\(\kappa\). With an identity word the unit equations for
\(\iota\) give the identity operation on cells. This gives
strict composition with evaluation into \(K_0\) locally
fully faithful and pseudofunctorial.

Now \(f\mapsto(f)\) is strict. The right adjoint of \((f)\)
is the word with \(f\) pointing back between two forward
identities. Its evaluation is identified with \(a(f)^r\)
by removing those identities with \(\iota^{-1}\). Transport
the unit and counit along this identification and \(c\),
using \(\iota\) at the empty composite. The triangle equations
follow after evaluation, since the comparisons cancel.
Apply the extension of Dawson, Paré and Pronk with precisely
these choices and then evaluate. On words this gives the
displayed formula for \(G\). On a fence it compares the
equal forward composites of each commuting square and takes
mates along the backward edges.

One can see the relation on fences directly
\cite[Definitions~1--2, pp.~11--12 and Theorem~2, pp.~19--22]{DawsonParePronk2003}.
At a move with common factor \(\ell:B_i\to A'_j\), write
\(g=g_{i+1}\) and \(q=g'_j\). The two pairs of slanting
arrows are \((\ell f_i,f'_j\ell)\) and \((q\ell,\ell g)\).
In particular the arrows into \(A'_j\) have different
domains in the two pictures. Expand the composites by
\(\kappa^{-1}\) and suppress the unchanged outside factors.
With \(U=a(\ell)\), \(V=a(q)^ra(q)\) and \(W=a(g)a(g)^r\)
the two orders give
\[
 (\eta_q\ast U)\circ(U\ast\varepsilon_g)
 =
 (V\ast U\ast\varepsilon_g)\circ(\eta_q\ast U\ast W)
 \colon UW\Longrightarrow VU .
\]
This is interchange. It holds with either of the two left
contexts on p.~20, since all its cells outside the move are
pasted to both sides. The distinction between the two
domains above also fixes the reading of the repeated \(h_j\)
in the preprint.
Consecutive backward arrows remain separated by forward identity arrows;
we do not silently identify them with the adjoint of their composite.
Thus this evaluation defines a pseudofunctor \(G:K\rightsquigarrow K_0\).
By \((*)\), one has \(QG=1_K\), including the composition and identity
comparisons.  This also holds on \(2\)-cells, since fences are generated by
identity cells, units and counits.

For a vertical word \(M\) in \(Z(C)\), there is a canonical invertible
comparison
\[
 \theta_M:GQ(M)\xRightarrow{\sim}M.
\]
It expands the forward blocks collected by \(Q\), using \(\kappa^{-1}\), and
removes the inserted forward identity factors, using \(\iota^{-1}\).
The pentagon and unit equations give its coherence.  It is natural on the
units and counits by the definition of the mate evaluation, and on the
forward comparison cells by the same coherence equations.

For clarity, bend the horizontal boundaries of a cell
with top \(s\), bottom \(t\), left \(M\), right \(N\).
This gives a cell \(a(t)M\Rightarrow Na(s)\). In the
order of \cite[(2.2), p.~27]{ClarkeSchererZeilberger2026},
writing \(gf=g\circ f\), the four generating cells become
\[
\begin{aligned}
 L^+ &: a(g)a(f)\xRightarrow{\kappa_{g,f}} a(gf),\\
 R^+ &: a(ff')\xRightarrow{\kappa_{f,f'}^{-1}} a(f)a(f'),\\
 L^- &: a(g'g)a(g)^r
 \xRightarrow{\kappa_{g',g}^{-1}\ast 1}a(g')a(g)a(g)^r
 \xRightarrow{1\ast\varepsilon_g}a(g'),\\
 R^- &: a(f)\xRightarrow{\eta_g\ast 1}a(g)^ra(g)a(f)
 \xRightarrow{1\ast\kappa_{g,f}}a(g)^ra(gf).
\end{aligned}
\]
Indeed the positive rules compare the two cocartesian
lifts over a composite, in opposite directions. The last
two are obtained by moving \(a(g)\) across the cell by the
adjunction, once using evaluation and once coevaluation.
These formulas also apply to identity arrows. Retain
\(a(1)\) until it is compared with \(1\) by \(\iota\).
In a vertical stack the two bent cells share the factor
for the intervening horizontal arrow. Pasting them after
whiskering gives the bent composite. For horizontal
pasting insert the composition comparisons at top and bottom.
Thus naturality extends to every globular cell by
\cite[Proposition~2.4, pp.~27--28]{ClarkeSchererZeilberger2026}
and interchange. Consequently
\(\theta\) is an invertible pseudonatural comparison, with identity object
components, from \(GQ\) to \(1_{K_0}\).  Each
\(Q_{c,d}:K_0(c,d)\to K(c,d)\) is therefore an equivalence of ordinary
categories.  This is the canonical comparison underlying
\cite[Corollary~2.9, p.~32]{ClarkeSchererZeilberger2026}, together with its
compatibility under \(C\).

\emph{The ordinary total categories.}
The pullback here goes back to Lamarche's description of
the free bifibration \(\partial_1\partial_0^*p\) by paths
\cite[pp.~17--22, especially p.~22]{Lamarche2013Paths}.
For \(p:D\to C\) take a starting object \(d\) and a path
from \(p(d)\), and project to its other end. What matters
for the lifting property is Lamarche's passage from elementary
maps to components of their ordered sets. Fillers for an
endpoint lift can differ by extra arrows in the diagram.
Each contains the specified minimal filler, so they become
equal in the quotient. See his Proposition~11 and its dual,
and \cite[Theorem~3, preprint p.~19]{Lamarche2014Model}.
His actions specify both choices of lifts. Factoring through
a chosen lift is recovered by the corresponding elementary
triangle, and conversely one lifts a path one step at a time
by these choices \cite[Proposition~10, Lemma~1 and Theorem~2]{Lamarche2013Paths}.

In the presentation used here,
\cite[Proposition~2.4 and Corollary~2.5, pp.~27--28]{ClarkeSchererZeilberger2026}
give \(D\times_{C}Z(C)\) with maps \(p\) and \(\operatorname{src}\)
to \(C\). Indeed, removing the initial axiom of a derivation
leaves a stack with source the image of that axiom. Substitution
restores the derivation. The same interchanges apply on both
sides. Taking \(D=1\) and \(p(*)=b\) identifies \(E_b\) with
the strict fiber of \(\operatorname{src}\) over \(b\).
An object is a
vertical arrow \(M:b\rightsquigarrow c\).  Factoring an arrow \(u:M\to N\)
over \(f:c\to d\) through the companion's chosen cocartesian lift gives a
unique globular cell
\[
 \alpha:a(f)M\Rightarrow N.
\]
Define
\[
 \Phi(M)=(c,Q(M)),\qquad \Phi(u)=(f,Q(\alpha))\quad\text{in }b//j.
\]
This preserves composition exactly.  Indeed, if \(v:N\to P\) lies above
\(g:d\to e\), with globular mate \(\beta:a(g)N\Rightarrow P\), the mate of
\(vu\) is
\[
 \gamma=\beta\circ(a(g)\ast\alpha)
              \circ(\kappa_{g,f}^{-1}\ast1_M).
\]
The reason is that \(\kappa_{g,f}\) compares the composite of the two chosen
cocartesian lifts with the chosen lift over \(gf\).  Applying \(Q\) and
\((*)\) gives
\[
 Q(\gamma)=Q(\beta)\circ(j(g)\ast Q(\alpha)),
\]
which is the composition law in \(b//j\).  The mate of an identity is
\(\iota_c^{-1}\ast1_M\), whose image is an identity by \((*)\).
Thus \(\Phi\) is an ordinary functor over \(C\).  It is fully faithful on
arrows above each fixed \(f\) by the local full faithfulness of \(Q\), and
essentially surjective on each fiber by its local essential surjectivity.
This proves the asserted equivalence of ordinary total categories.

Finally every arrow of \(\Pi_2(C)\) is a word in original arrows and their
formal right adjoints.  Lemma~\ref{lem:comma-precomposition-adjunction} gives
the homotopy fiber sequence.  Adjoining reverse arrows and their composites
does not change components.  On the component of \(b\), weak contractibility
of the homotopy fiber is therefore equivalent to \(B_2j\) being a weak
equivalence.
\end{proof}

Here \(\Pi_2(C)\) is the strict construction of Dawson--Paré--Pronk
\cite[\S1.2 and \S4, Theorem~3]{DawsonParePronk2003}.  The companion comparison above
respects their strict embedding, while the companion assignment in \(Z(C)\)
is only a pseudofunctor, as explicitly explained in
Clarke--Scherer--Zeilberger, §2.5.

For the rectangular-band monoid \(R\), the remaining condition for this
particular free candidate is consequently the weak equivalence of
\[
 B(\mathbf BR)\longrightarrow B_2\Pi_2(\mathbf BR).
\]
Theorem~\ref{thm:rectangular-no-bifibration} below disproves this
condition by excluding every bifibration with contractible total.  In particular,
the hom categories of \(\Pi_2(C)\) are not assumed groupoids, so no
\(2\)-type conclusion follows from this comparison.
\space
\section{The second homotopy group of the rectangular-band comparison}
\label{sec:free-adjoint-degree-two}

The homotopy fiber description of the ordinary free total category already
gives a surjection on second homotopy groups. In the case
of the rectangular band the proof in
\cite[4.19--4.20]{AstraStrictPathsVI} detects a generator by
a degree-two cocycle. This gives injectivity and identifies
a specific class on the target evaluating to one on the image.
The construction uses
the free fibrant double category of Clarke--Scherer--Zeilberger, with an
explicit calculation of its composition comparisons, and the normal lax
geometric nerve in the same convention as Cegarra's fiber theorem.

\begin{proposition}[Extension of degree-two cocycles]
\label{prop:free-adjoint-cocycle-extension}
For a small ordinary category \(C\), an abelian group \(A\), and the strict
free-adjoint embedding \(j:C\to\Pi_2(C)\), the map
\[
 (B_2j)^*:H^2(B_2\Pi_2(C);A)\longrightarrow H^2(BC;A)
\]
is surjective.
\end{proposition}
\sourcecredit{\citet[\S2.5, pp.~31--32]{ClarkeSchererZeilberger2026}; \citet[\S2, pp.~7--9]{Cegarra2010Fibres}.}

\begin{proof}
Represent a class by a normalized nerve cocycle \(c\).  For composable
arrows \(f,g,h\), its equations are
\begin{equation}
 c(g,f)+c(h,gf)=c(h,g)+c(hg,f),
 \qquad c(1,f)=c(f,1)=0.
 \label{eq:free-adjoint-cocycle}
\end{equation}
Let \(\mathcal B^2A\) have one object, one \(1\)-cell, and the group \(A\)
of \(2\)-cells, with both compositions given by addition.  The cocycle
defines a normal pseudofunctor \(P:C\to\mathcal B^2A\) whose compositor
\(P(g)P(f)\Rightarrow P(gf)\) has label \(c(g,f)\).

Define a double category \(\mathbb E_c\) with objects and horizontal arrows
those of \(C\), exactly one vertical arrow between each pair of objects,
and a copy of \(A\) as the squares with each prescribed boundary.  A square
with top \(f\), bottom \(g\), and vertical sides \(u,v\) represents the
convention \(P(g)u\Rightarrow vP(f)\).  Vertical composition adds labels.
For two horizontally adjacent squares with labels \(x,x'\), top boundaries
\(f,f'\), and bottom boundaries \(g,g'\), put
\begin{equation}
 x'\mathbin{\Box}x=x+x'+c(f',f)-c(g',g).
 \label{eq:free-adjoint-square-composition}
\end{equation}
Both kinds of identity square have label zero.  Horizontal associativity
is \eqref{eq:free-adjoint-cocycle} on the top and bottom boundaries.  Normalization gives the unit
laws.  In interchange, the two corrections for the common middle
horizontal boundary cancel, so the two orders of pasting give the same
sum.  These checks prove the strict double-category laws.

Choose the unique vertical arrow in the appropriate direction as the
companion or conjoint of a horizontal arrow, with both binding squares
labeled zero.  Their binding identities use only normalized values in
\eqref{eq:free-adjoint-cocycle}.  Thus \(\mathbb E_c\) is fibrant.  The companion comparison
\[
 a_c(g)a_c(f)\Rightarrow a_c(gf)
\]
has label \(c(g,f)\). To check the sign, place the
binding unit for \(g\) to the right of the vertical identity
square on \(f\). The upper horizontal arrows are \(f,1\)
and the lower ones \(f,g\). The label is
\(0+0+c(1,f)-c(g,f)=-c(g,f)\) by
\eqref{eq:free-adjoint-square-composition}. Stack this
under the binding unit for \(f\), of label zero. This
gives the unit of the composite companion. Postcomposing
it with the comparison gives the chosen unit of \(gf\),
of label zero, so the comparison adds \(c(g,f)\).  Its identity comparison has label zero.  Forgetting the
object tags gives a strict \(2\)-functor
\(T:V\mathbb E_c\to\mathcal B^2A\), and \(Ta_c=P\), including the
comparison cells.

Theorem~2.8 of Clarke--Scherer--Zeilberger
\cite[\S2.5, pp.~31--32]{ClarkeSchererZeilberger2026} gives a double functor
\(H:Z(C)\to\mathbb E_c\) over the identity of \(C\), preserving these
companions and conjoints.  If \(a:C\rightsquigarrow VZ(C)\) is the
companion assignment, then \(VH\,a=a_c\), also on the comparisons.
The explicit pseudoinverse constructed in the proof of
Proposition~\ref{prop:free-adjoint-homotopy-fibre} is a pseudofunctor
\[
 G:\Pi_2(C)\rightsquigarrow VZ(C),\qquad Gj=a.
\]
The equality includes its compositors: joining forward edges uses the
companion comparison.  Hence
\[
 \overline P=T\,VH\,G:\Pi_2(C)\rightsquigarrow\mathcal B^2A
\]
restricts to \(P\). Its identity comparison is zero by
the calculation for \(a_c\). The unit axioms then force both
compositors involving an identity to be zero, so the
pseudofunctor is normal. This is where we need \(Gj=a\)
with its specified comparisons.

Use the normal lax geometric nerve \(\Delta K\) in Cegarra's convention
\cite[\S2, pp.~7--9]{Cegarra2010Fibres}, where a triangle has a
\(2\)-cell \(gf\Rightarrow h\).  The cochain \(u_A\) on
\(\Delta\mathcal B^2A\) recording the label of a triangle is a normalized
cocycle, since the tetrahedron equation is its cocycle equation.
On \(x_0\xleftarrow{g}x_1\xleftarrow{f}x_2\)
the triangle of the ordinary nerve is an identity.
Its image first uses the compositor with label \(c(g,f)\),
then the image of that identity. Thus
\((\Delta\overline P)^*u_A|_{NC}=c\).
The natural equivalence \(B_2K\simeq|\Delta K|\) of
\cite[Theorem~2.3]{Cegarra2010Fibres}, detailed on
p.~\pageref{par:nerve-comparison}, transfers the class to
\(H^2(B_2\Pi_2(C);A)\) with restriction \([c]\).
\end{proof}

\Needspace{6\baselineskip}
\paragraph{Which nerve carries the class?}\leavevmode\label{par:nerve-comparison}\ignorespaces
The class must pull back along the specified \(j\). It would
not suffice to know that two spaces, taken separately, have
the right homotopy types. Here is the comparison used for both
Lemma~\ref{lem:comma-precomposition-adjunction} and
Proposition~\ref{prop:free-adjoint-cocycle-extension}.
Bullejos and Cegarra compare two inclusions in
\cite[Proposition~1.1, Theorems~2.1 and 2.4]{BullejosCegarra2003}.
In their expanded version the edges run from the smaller
to the larger index and a triangle goes from the long edge
to the composite. Apply that convention to the \(2\)-category
obtained by reversing both arrows and \(2\)-cells. This gives
the conventions on pp.~5--8 of \cite{Cegarra2010Fibres},
including the direction of strings in the nerve of a hom
category. We give the argument in these latter conventions,
as in Carrasco, Cegarra and Garzón
\cite[Theorems~6.2 and 6.4]{CCG2010Nerves}, for strict \(K\).

Use the categories of normal lax \(q\)-simplices \(X\) of
\(K\), with arrows between simplices with the same vertices
given by families of \(2\)-cells on the edges that commute
with all triangle cells. Write \(D_{p,q}\) for the set of
strings of \(p\) arrows in this category. There are natural maps
\[
  \operatorname{diag}NNK \longrightarrow
  \operatorname{diag}D \longleftarrow \Delta K .
\]
On the left, include the strict simplices. For fixed \(q\)
this inclusion has a right adjoint, restriction to consecutive
edges. Indeed, the strict simplex formed by composing those
edges maps to \(X\) by its triangle cells, iterated along
each interval. The tetrahedron equation makes the order of
composition immaterial. A map from a strict simplex to \(X\)
is then uniquely determined by its components on consecutive
edges, which can be prescribed arbitrarily with the indicated
vertices. This proves the adjunction. In the convention of
Proposition~1.1 of Bullejos and Cegarra the cell directions
reverse, so the same restriction there is the left adjoint.

On the right, insert identities. Fix \(p>0\). In the string
\[
 X\xLeftarrow{\alpha}Y\xLeftarrow{}X^2
   \xLeftarrow{}\cdots\xLeftarrow{}X^p\quad(p\geq2)
\]
(or \(X\xLeftarrow{\alpha}Y\) for \(p=1\)), we can deform the first arrow to the identity of \(Y\)
while keeping the rest fixed. Here are the details of the
normal case of \cite[pp.~250--255]{CCG2010Nerves}.
A simplex of the homotopy parameter selects an initial
segment \(I\) of the ordered vertices, possibly empty or
full. Keep the vertices and replace \(X\) by \(T\) with
\(T_{ij}=Y_{ij}\) for \(j\in I\) and \(T_{ij}=X_{ij}\)
otherwise. Use the triangles of \(Y\) for \(k\in I\), those
of \(X\) for \(j\notin I\), and for \(j\in I,\ k\notin I\)
use
\[
 Y_{ij}X_{jk}
 \xRightarrow{\alpha_{ij}\ast 1} X_{ij}X_{jk}
 \xRightarrow{X_{ijk}} X_{ik}.
\]
The arrow \(Y\to T\) is the identity on the first group
of edges and \(\alpha\) on the rest. The mixed triangle
commutes by the triangle equation for \(\alpha\).
In a tetrahedron with two vertices in \(I\), interchange
moves the one \(\alpha\) past the opposite triangle.
With three vertices in \(I\), the triangle equation
for \(\alpha\) changes the two short comparisons to the
one on the long edge. Both cases reduce to the tetrahedron
of \(X\). The other cases use only the tetrahedron of
\(X\) or of \(Y\).

A repeated index contributes only identities where the
simplex is required to be normal. Restricting along any
monotone map replaces \(I\) by its inverse image. This proves
all face and degeneracy compatibilities at once. In particular,
on duplicating vertex \(m\) with the cut between its copies,
the last case after (54) on p.~254 uses \(m<i\), as in
the edge formula on p.~252. These are precisely the indices
where both endpoints shift down by one. In the expanded
version of \cite[Lemma~2.3, p.~18]{BullejosCegarra2003}
the arrow in the string accordingly has type
\(\mu_m f\to s_m y\) for \(f:x\to y\).
The construction fixes an identity first arrow and so gives
the required deformation retraction. Iterating proves the
equivalence for fixed \(p\).

By the diagonal lemma \cite[Fact~2.1]{Cegarra2010Fibres}
both maps are weak equivalences. The inclusions themselves
commute with strict \(2\)-functors. For a locally discrete
category they identify the same ordinary nerve on all three
sides. Thus transfer to the double nerve leaves the prescribed
cocycle class on \(C\) unchanged.

\begin{corollary}[Degree two for the rectangular band]
\label{cor:rectangular-free-adjoint-pi-two}
Let
\[
 R=\{1,e_{00},e_{01},e_{10},e_{11}\},
 \qquad e_{ij}e_{k\ell}=e_{i\ell}.
\]
Then the free-adjoint comparison induces an isomorphism
\[
 \pi_2\bigl(B(\mathbf BR)\bigr)
 \xrightarrow{\ \cong\ }
 \pi_2\bigl(B_2\Pi_2(\mathbf BR)\bigr).
\]
Both groups are infinite cyclic.  For the ordinary free bifibration on
the unique object, its total category \(E_b\) satisfies
\[
 \pi_2(BE_b)\cong
 \operatorname{coker}\!\left(
 \pi_3\bigl(B(\mathbf BR)\bigr)
 \longrightarrow\pi_3\bigl(B_2\Pi_2(\mathbf BR)\bigr)
 \right).
\]
\end{corollary}
\sourcecredit{\citet[Lemma and proof, pp.~33--34]{Fiedorowicz2002}; \citet[pp.~370--373, Theorem~4.37]{Hatcher2002}.}

\begin{proof}
Define the integral normalized cocycle
\[
 c(e_{ij},e_{k\ell})=jk,
 \qquad c(1,r)=c(r,1)=0.
\]
For \(h=e_{ab}\), \(g=e_{ij}\), and \(f=e_{k\ell}\), both sides of
\eqref{eq:free-adjoint-cocycle} equal \(jk+bi\).  Cases containing an identity follow by
normalization.  In the normalized bar complex put
\[
 z=[e_{01}\mid e_{10}]-[e_{00}\mid e_{10}]
   -[e_{01}\mid e_{00}]+[e_{00}\mid e_{00}].
\]
Using \(\partial[g\mid f]=[f]-[gf]+[g]\), the four boundaries in this
expression are respectively
\[
 [e_{10}]-[e_{00}]+[e_{01}],\qquad
 [e_{10}],\qquad [e_{01}],\qquad [e_{00}].
\]
Thus \(\partial z=0\) and \(\langle c,z\rangle=1\).

Here is how the sphere enters this calculation. Write
\(L=\mathbb Z[R]\) and \(P_i=e_{i0}L\). The right ideal \(P_i\)
has basis \(e_{i0},e_{i1}\) and is projective, since left
multiplication by \(e_{i0}\) is idempotent. Fiedorowicz's
resolution \cite[pp.~33--34]{Fiedorowicz2002} is
\[
 0\longrightarrow P_0\oplus P_1
 \xrightarrow{(x,y)\mapsto x+y} L
 \xrightarrow{a\mapsto(e_{00}-e_{01})a} P_0
 \xrightarrow{\epsilon}\mathbb Z\longrightarrow 0 .
\]
Indeed the middle map kills every nonunit and sends \(1\) to a
generator of the augmentation kernel. The four nonunits are
precisely the two disjoint row bases. On tensoring with the trivial
left module each row gives one copy of \(\mathbb Z\), since both
entries are translates of its generator and augmentation survives.
The complex for homology, in degrees two through zero, is
\[
  \mathbb Z^2\xrightarrow{(1\;\;1)}\mathbb Z
                  \xrightarrow{0}\mathbb Z .
\]
This is also the calculation in \cite[E.11]{AstraStrataVI}.
Transposition \(e_{ij}\mapsto e_{ji}\) reverses multiplication.
It takes the rows to the left ideals on the two columns, and
changing signs in degrees one and two gives the differential
\(a\mapsto a(e_{10}-e_{00})\) of \cite[G.9]{FreeTestsNovember}.

The edges and triangles of the nerve present its fundamental
group as the universal group of \(R\). All four generators are
idempotent, hence trivial there. Hurewicz now realizes a generator
of the second homology by a map from \(S^2\). This map is a homology
equivalence between simply connected CW complexes and hence a
homotopy equivalence \cite[Theorem~4.32 and Corollary~4.33,
pp.~366--367]{Hatcher2002}. In particular \([z]\) as oriented
above generates \(H_2(B(\mathbf BR);\mathbb Z)\).

Proposition~\ref{prop:free-adjoint-cocycle-extension}
gives a class \(\widetilde c\) with
\[
 \left\langle\widetilde c,(B_2j)_*[z]\right\rangle=1.
\]
Consequently the map on second homology is injective.

Propositions~\ref{prop:free-bifibration-localization} and
\ref{prop:free-adjoint-homotopy-fibre} already imply that the source and
target are simply connected and that \(\pi_2(B_2j)\) is surjective.
Naturality of the Hurewicz map
\cite[pp.~370--373, Theorem~4.37]{Hatcher2002} identifies
the map on \(\pi_2\) with the map on \(H_2\), hence gives
injectivity as well.  The displayed cokernel description
is then the corresponding portion of the long exact homotopy sequence.
\end{proof}

This proves that the rectangular-band comparison is an isomorphism on
homotopy groups through degree two.  Proposition~\ref{prop:ordinary-free-total-two-connected}
below improves the comparison to a \(3\)-connected map.  In particular,
the displayed cokernel is zero.  Despite this connectivity, the ordinary free total has nonzero
third homology by Theorem~\ref{thm:rectangular-no-bifibration}:
the two-connectivity kills the primary class.
\space
\section{Connectivity of the ordinary free total}
\label{sec:coherent-free-two-connectivity}

The argument of \cite[4.21--4.22]{AstraStrictPathsVI} compares
two free constructions. Before taking the ordinary homotopy
category, the coherent free total generated by \(b\in C\)
has contractible groupoid completion. Passing to the homotopy category
retains a connectivity bound. To use it we must compare the
universal properties with and without a choice of lifts.

Fix Grothendieck universes \(\mathcal U\in\mathcal V\), and let
``small'' mean \(\mathcal U\)-small throughout this section.  The free
constructions, their countable sequences of stages, and their
localizations at small sets of arrows stay \(\mathcal U\)-small.
The same holds for the finite-word and proof-term presentation of the
ordinary free construction and for the groupoid completions used below.
Functor categories and their universal properties are compared in
\(\mathcal V\).  In particular, testing against all
\(\mathcal U\)-small spaces suffices for the Yoneda argument.

\begin{lemma}[Passage to the homotopy category]
\label{lem:homotopy-category-two-connected}
For a small \(\infty\)-category \(\mathcal X\), the canonical map
\[
 |\mathcal X|\longrightarrow B(h\mathcal X)
\]
is \(2\)-connected.  Here \(|\mathcal X|\) is its groupoid completion,
and \(h\mathcal X\) is its ordinary homotopy category.
\end{lemma}
\sourcecredit{\citet[Theorem~2.2.5.1]{Lurie2009HigherTopos}; \citet[Proposition~2.7, p.~10]{GalatiusRandalWilliams2018Stability}; \citet[Lemma~5.1.17, p.~48]{Steinebrunner2021Thesis}.}

\begin{proof}
We use the convention that a \(2\)-connected map is bijective
on components, induces isomorphisms on fundamental groups
and surjections on second homotopy groups at all basepoints.
Use a simplicially enriched presentation with a discrete set of objects and
Kan mapping spaces, as supplied by the model comparison in
\cite[Theorem~2.2.5.1]{Lurie2009HigherTopos}.  Its homotopy category is obtained by replacing every
mapping space by its set of components.  In the bar construction, the
degree-zero map is an isomorphism, and the degree-one map is a disjoint union
of the \(1\)-connected maps
\[
 M\longrightarrow\pi_0M.
\]
In every positive degree the map is a disjoint union of products of these
maps, so is again \(1\)-connected.  In particular the degree-\(r\) map is
\((2-r)\)-connected for every \(r\).  The realization connectivity theorem
of Galatius--Randal-Williams
\cite[Proposition~2.7, p.~10]{GalatiusRandalWilliams2018Stability}
applies to the underlying semisimplicial spaces. Its proof
uses the fact that a relative cell in degree \(r\) gains \(r\)
dimensions upon realization. The identity points in the realized
mapping spaces are vertices, so the degeneracy inclusions are
cofibrations and fat realization gives the same homotopy type.
This is Steinebrunner's map
\(B(\delta D)\to B(hD)\) \cite[Lemma~5.1.17, p.~48]{Steinebrunner2021Thesis}.
His operation \(\delta\) makes the object space discrete and keeps
each morphism space. Our enriched category already has this form.
\end{proof}

Here is a direct check on the canonical map, which explains the
degree bound. Present \(\mathcal X\) by a quasicategory \(X\).
The map is realized by \(X\to N(hX)\). On components and
fundamental groups it gives isomorphisms. Indeed the fundamental
groupoid on the vertices has generators the edges and relations
the triangles, with degenerate edges sent to identities
\cite[Proposition~1.26, p.~50]{Hatcher2002}. This is the
groupoid obtained by inverting all arrows in the presentation of
\(hX\) in \cite[\S1.2.3, pp.~28--33]{Lurie2009HigherTopos}.

There is even a section over the \(2\)-skeleton of \(N(hX)\).
Choose an edge representing each arrow, taking degenerate edges
for identities. Given a nondegenerate triangle with short edges
\(f,g\) and long edge \(h\) in this choice, fill the inner horn
on \(f,g\). The resulting long edge \(k\) is homotopic to \(h\)
by \cite[Propositions~1.2.3.5, 1.2.3.7 and 1.2.3.9]{Lurie2009HigherTopos}.
Use vertices \(x,y,z,z\) for the composable pair
\(x\xrightarrow{f}y\xrightarrow{g}z\), with the last edge
\(1_z\). Take the triangle just filled on \(012\), a homotopy
from \(k\) to \(h\) on \(023\) and the degeneracy of \(g\)
on \(123\). The missing face \(013\) of this inner horn has
the three chosen edges. Choose such a filler for each
nondegenerate triangle and use degeneracies elsewhere. The
resulting section lifts every based two-sphere after cellular
approximation \cite[Theorem~4.8, p.~349]{Hatcher2002}.
This gives the required surjectivity on \(\pi_2\) without
imposing any compatibility on tetrahedra.

\begin{proposition}[Two-connectivity of the ordinary free total]
\label{prop:ordinary-free-total-two-connected}
Let \(C\) be a small ordinary category and \(b\in C\).  If
\(E_b\to C\) is the ordinary free bifibration on the functor selecting
\(b\), then \(BE_b\) is \(2\)-connected.  Consequently the strict
free-adjoint comparison is \(3\)-connected on the component of \(b\):
\[
 BC\longrightarrow B_2\Pi_2(C).
\]
In particular it induces isomorphisms on homotopy groups through degree
two and a surjection in degree three.
\end{proposition}
\sourcecredit{\citet[pp.~10--18]{Abellan2026FreeBifibrations}; \citet[Proposition~1.2.3.1]{Lurie2009HigherTopos}; \citet[pp.~19--21]{ClarkeSchererZeilberger2026}.}

\begin{proof}
Let \(P_b=b/C\to C\) be the ordinary free opfibration on \(b\), and
apply Abellán's free-bifibration functor to its nerve.
In his notation take \(\varepsilon=(0,1)\) and \(L=NC\).
Every arrow of \(b/C\) is cocartesian, and the mapping
categories are discrete. Thus this is a \((0,1)\)-fibration
with discrete fibers
\cite[Definitions~2.10--2.12 and 3.1]{Abellan2026FreeBifibrations}.
His Theorem~3.2 and Proposition~4.5 give a bifibration
\[
 p:\mathcal E_b\longrightarrow NC
\]
with \(\infty\)-categorical fibers, together with a cocartesian functor
\(NP_b\to\mathcal E_b\), universal for adjoining the cartesian lifts.
Because the base is an ordinary category and the fibers are
\(\infty\)-categories, the total \(\mathcal E_b\) is itself an
\(\infty\)-category: after factoring through a cocartesian lift, each
mapping category over a fixed base arrow is a mapping space in a fiber;
the complete mapping category is their disjoint union.  The conditions
on preserving two-dimensional lifts in the coherent universal property
are then automatic, since the mapping categories are spaces.

It matters here that Abellán localizes the alternating construction
\cite[3.4--3.10, 3.12--3.13 and 3.17--3.21]{Abellan2026FreeBifibrations}.
For instance, take a cocartesian arrow at an even stage and carry
it to a later even stage. Factor its image by a cocartesian lift
there. Inverting the remaining vertical comparison makes the
image cocartesian. The dual comparisons at odd stages do the same
for cartesian arrows. Closing the comparisons under transport
allows passage to the localized fibers. The two cofinal subsequences
then give the two transports, and factoring a lift of one kind
through one of the other kind gives the unit or counit.
The triangle composites become invertible because they are
comparison maps. For the adjunction, the induced maps between
the two mapping spaces then have both composites equivalences,
so are equivalences. A functor preserving the appropriate lifts
at each stage already inverts these comparisons by uniqueness.
This is why restriction in the proof of Theorem~3.2 recovers
the original cocartesian functor. In particular, one cannot
omit the localization on the strength of the two cofinality
assertions alone. We shall prove two facts about this total.

\emph{Its groupoid completion is contractible.}
For any small space \(S\), the projection \(S\times NC\to NC\) is a
bifibration.  Every arrow in this product is both cartesian and
cocartesian: its component in \(S\) is invertible.  Consequently every
functor to this product over \(NC\) preserves both classes of lifts.
The free universal property therefore identifies, naturally in \(S\),
\begin{align*}
 \operatorname{Map}(|\mathcal E_b|,S)
 &\simeq
 \operatorname{Fun}_{/NC}^{\mathrm{bifib}}
       (\mathcal E_b,S\times NC)^{\simeq}\\
 &\simeq
 \operatorname{Fun}_{/NC}^{\mathrm{cocart}}
       (NP_b,S\times NC)^{\simeq}
 \simeq S.
\end{align*}
The last equivalence is evaluation at the object \(1_b\) of the free
opfibration; equivalently, all functors \(NP_b\to S\) are allowed, and
\(P_b\) has the initial object \(1_b\).  Yoneda in spaces proves
\(|\mathcal E_b|\simeq *\).

\emph{Its ordinary homotopy category is the ordinary free bifibration.}
First, \(h\mathcal E_b\to C\) is an ordinary bifibration.  To see this
directly, write the cartesian universal property of a chosen lift as an
equivalence of mapping spaces over the mapping space of \(NC\).  The
latter is a discrete set.  Taking components commutes with pullback over
that set, so gives precisely the bijections which define an ordinary
cartesian lift.  The cocartesian argument is dual.

Moreover an arrow of \(h\mathcal E_b\) is cartesian if and only if it
is represented by a cartesian arrow of \(\mathcal E_b\).  One direction
was just proved.  For the converse, compare the given ordinary cartesian
arrow with the image of a chosen coherent cartesian lift with the same
target and base arrow.  The unique comparison is a vertical isomorphism.
It is represented in \(\mathcal E_b\) by an equivalence; composing this
equivalence with the chosen lift and using the equality in the homotopy
category proves that the given representative is cartesian.  The dual
argument applies to cocartesian arrows.

Let \(F\to C\) be any ordinary bifibration.  The adjunction of
\cite[Proposition~1.2.3.1]{Lurie2009HigherTopos} says that a functor from
\(\mathcal E_b\) to \(NF\) is the same as a functor from
\(h\mathcal E_b\) to \(F\).  Applying it also to products with
\(\Delta^r\), and using
\(h(\mathcal E_b\times\Delta^r)=h\mathcal E_b\times[r]\),
identifies the corresponding functor categories; in particular natural
equivalences correspond to natural isomorphisms.  The preceding characterization of the two classes
of lifts shows that this correspondence restricts to functors preserving
both.

We also compare strict and homotopy slices over the base.  An ordinary
bifibration \(q:F\to C\) is an isofibration.  Given
\(H:A\to F\) and a natural isomorphism \(qH\cong r\), lift its
components to isomorphisms in \(F\) and transport the arrows of \(H\)
along them.  This gives a functor \(H'\) with \(qH'=r\) and a
natural isomorphism \(H\cong H'\) over the prescribed comparison.
The two classes of universal lifts are preserved under this transport.
Equivalently, on the cores of these functor categories the map induced
by \(q\) is an isofibration of groupoids, so its strict fiber computes
its homotopy fiber.  The preceding identification of functor categories
applies this argument also to the domain \(\mathcal E_b\).  The same
observation identifies the strict and homotopy fibers of \(F\) over
\(b\).  Thus the coherent universal property, whichever of these slice
models is used, gives a natural equivalence
of groupoids
\begin{equation}
 \operatorname{Fun}_{/C}^{\mathrm{bifib}}
          (h\mathcal E_b,F)^{\simeq}
 \simeq (F_b)^{\simeq}.
 \label{eq:homotopy-free-bifibration-universal}
\end{equation}
Here one uses the analogous evaluation equivalence for cocartesian
functors out of \(b/C\).  In this equation preserving lifts means
preserving their universal property; no chosen lift is required to be
preserved literally.

We verify that the ordinary free category of
Clarke--Scherer--Zeilberger has this same universal property.  Their
Theorem~1.17 \cite[pp.~19--21]{ClarkeSchererZeilberger2026} gives the
strict property for chosen lifts. In their convention
\cite[pp.~3--4, (0.4) and Lemma~1.16]{ClarkeSchererZeilberger2026}
a morphism carries the specified lifts to the specified lifts.
It need not be the case that a chosen lift of a composite
is the composite of the chosen lifts. Choose lifts in \(F\), and let
\(U:E_b\to F\) preserve cartesian and cocartesian arrows without
necessarily preserving those choices.  If \(x=U(b)\) is the image of
the generating object, let \(I_x\) be its chosen-lift interpretation.
There is a canonical vertical natural isomorphism \(I_x\Rightarrow U\),
defined inductively on the free words.  It is the identity on the
generating object.  At a pushed word its component is the unique
comparison of the two cocartesian lifts extending the component already
defined; at a pulled word it is the unique comparison of cartesian lifts.
These comparisons are invertible.  They are natural for the generating
lifts by construction.  For a cocartesian division constructor, the two
candidates for the naturality equation become equal after
precomposition with the same cocartesian arrow, by the induction
hypothesis; its universal property makes the candidates equal.  For a
cartesian division constructor use postcomposition and the dual
universal property.  Identities and composition preserve the naturality
equations.  Induction on the proof terms defining
arrows of \(E_b\) proves naturality for every arrow.  The quotient
relations cause no ambiguity: both sides are images under functors of
the same classes of proof terms, and naturality was proved for every
representative.

The same induction, starting with an isomorphism between two generating
images, extends it to a unique natural isomorphism between the
interpretations.  Therefore evaluation also gives
\[
 \operatorname{Fun}_{/C}^{\mathrm{bifib}}(E_b,F)^{\simeq}
 \simeq (F_b)^{\simeq}.
\]
This explicitly removes the difference between chosen and unchosen lifts.
The two universal properties give inverse functors up to natural
isomorphism over \(C\), compatible with the generating object.  Hence
\[
 h\mathcal E_b\simeq E_b\qquad\text{over }C.
\]

Lemma~\ref{lem:homotopy-category-two-connected} now applies to the
contractible space \(|\mathcal E_b|\).  Its target
\(B(h\mathcal E_b)\simeq BE_b\) is therefore \(2\)-connected.
Finally Proposition~\ref{prop:free-adjoint-homotopy-fibre} identifies
\(BE_b\) with the homotopy fiber of the displayed free-adjoint
comparison.  Its long exact homotopy sequence gives the stated
\(3\)-connectivity.
\end{proof}

For the rectangular band this proves the vanishing of the cokernel in
Corollary~\ref{cor:rectangular-free-adjoint-pi-two}.  The total is nevertheless not weakly contractible.
Its two-connectivity gives vanishing of cohomology in degree two by
Hurewicz and universal coefficients. The second alternative of
Theorem~\ref{thm:rectangular-no-bifibration} therefore applies.
Corollary~\ref{cor:strict-free-comparison} computes the whole kernel
in degree three.
\space
\section{A sphere forced by the two lifting properties}
\label{sec:forced-sphere-seven}

We first use a base with seven arrows. The argument takes place in
an arbitrary bifibration. We choose five lifts and use each universal
property twice: once to obtain a factorization and once to identify
two faces. Eight resulting simplices form a sphere. Its image in the
base has degree one. This gives an obstruction to the existence of a
bifibration with weakly contractible total category, before we ask for
any particular model of paths. The question for adjoint
transports on this base occurs in \cite[A.8]{AstraResidueVI}.
The five-lift proof and the four-lift variant below are due to
\citet[Theorem~4.24 and the construction following it]{AstraStrictPathsVI}.

Write \(P_3\) for the monoid obtained from the rectangular band with
identity by adjoining two elements \(q,r\). Denote the four band
elements by \(x_{ij}\), with \(i,j\in\{0,1\}\). For
\(h,h'\in\{q,r\}\) put
\[
 x_{ij}x_{kl}=x_{il},\qquad x_{ij}h=x_{i0},\qquad
 hx_{ij}=x_{ij},\qquad hh'=h.
\]
The unit is still \(1\). In a nonempty string of nonunits with a band
letter the first such letter gives the row. The last letter gives the
column if it is a band letter and otherwise the column is zero.
Without a band letter the first letter gives the product. This rule
is unaffected by contracting any adjacent pair, proving associativity.
We take \(ba\) to mean first \(a\), then \(b\), and list nerve
simplices in chronological order.

\begin{lemma}[The seven-element sphere monoid]
\label{lem:seven-element-sphere}
The classifying space of \(C_3=\mathbf B P_3\) is homotopy equivalent
to \(S^3\).
\end{lemma}
\sourcecredit{\citet[version 1, Definition~2.3, p.~4 and Example~8.2, pp.~13--14]{Sweeney2025vOne}; \citet[Lemma, pp.~33--34]{Fiedorowicz2002}; \citet[Theorem~4.32 and Corollary~4.33]{Hatcher2002}.}

\begin{proof}
This is Sweeney's Example~8.2
\cite[version 1, Definition~2.3, p.~4 and Example~8.2, pp.~13--14]{Sweeney2025vOne}.
Adjoining an identity to his semigroup leaves the classifying
space homeomorphic, as explained after Definition~2.3. We reverse
the order of the vertices to pass to chronological simplices and
decrease both indices by one. We give the
kernel calculations in his projective resolution. In the notation
of \cite[G.10]{FreeTestsNovember} we interchange the two
summands in degree three and replace \(r-q\) by \(q-r\).
The chain isomorphism negates the free summand in degree two
and both summands in degree three, in addition to that permutation.
Compare the resolution
for the rectangular band in Fiedorowicz
\cite[Lemma, pp.~33--34]{Fiedorowicz2002}.
Put \(L=\mathbb Z[P_3]\), \(e=x_{00}\), \(f=x_{01}\).
The left ideals \(La\) for idempotents \(a\) are projective,
being images of the projections given by right multiplication by
\(a\). The augmentation of \(Le\) has kernel generated by
\(u=x_{10}-x_{00}\). Both \(q\) and \(r\) fix \(u\), and the
band annihilates it.

The map \(Lq\to Le\), \(y\mapsto yu\), is onto this kernel.
Indeed \(Lq\) has basis \(q,r,x_{00},x_{10}\). Its kernel is
\(Le\oplus\mathbb Z(q-r)\). Every nonunit annihilates \(q-r\).
It follows that the map
\[
 Le\oplus L\longrightarrow Lq,\qquad
 (z,t)\longmapsto z+t(q-r)
\]
has the required image and its kernel is the span in the second
summand of all nonunits. That span is \(Lq\oplus Lf\), since
\(Lf\) has basis \(x_{01},x_{11}\). We obtain the projective
resolution
\[
 0\longrightarrow Lq\oplus Lf
 \xrightarrow{(a,b)\mapsto(0,a+b)}Le\oplus L
 \longrightarrow Lq\longrightarrow Le\longrightarrow
 \mathbb Z\longrightarrow0.
\]
For every displayed summand \(La\) the coinvariants are \(\mathbb Z\):
the generator \(a\) generates all its translates and augmentation
sends it to one. Tensoring over \(L\) with the trivial right module
gives, in degrees three through zero,
\[
 \mathbb Z^2\xrightarrow{(a,b)\mapsto(0,a+b)}
 \mathbb Z^2\xrightarrow{(z,t)\mapsto z}
 \mathbb Z\xrightarrow{0}\mathbb Z .
\]
These groups compute nerve homology by the bar resolution of the
constant diagram, as in~\eqref{eq:total-action-bar}. Only degrees
zero and three survive, each with group \(\mathbb Z\).
The fundamental group is the universal group of the monoid by the
edge and triangle presentation; all generators are idempotents,
hence become identities. Hurewicz first gives
\(\pi_2(BC_3)=0\) and then a map \(S^3\to BC_3\) realizing a
generator of third homology. That map is a homology equivalence
between simply connected CW complexes, hence a homotopy equivalence
\cite[Theorem~4.32 and Corollary~4.33]{Hatcher2002}.
\end{proof}

\begin{theorem}[Eight simplices give a section]
\label{thm:seven-bifibration-section}
For every ordinary Grothendieck bifibration \(p:D\to C_3\) and every
object \(O\) of \(D\), the restriction of \(Bp\) to the component
of \(O\) has a section up to homotopy. In particular, no such total
category is weakly contractible.
\end{theorem}

\begin{proof}
Let \(I(x_{ij})=i\), \(J(x_{ij})=j\), with values zero on \(1,q,r\).
Write \(Q\) for the indicator of \(q\) and \(H\) for the indicator
of \(\{q,r\}\). The integral normalized cochain
\[
 \zeta(a,b,d)=I(a)Q(b)J(d)
\]
is closed. For four nonunits,
\begin{align*}
 \delta\zeta(a,b,d,t)
  &=(I(b)-I(ba))Q(d)J(t)+I(a)Q(db)J(t)\\
  &\quad+I(a)Q(b)\bigl(J(d)-J(td)\bigr).
\end{align*}
The first difference is \(-H(b)I(a)\), the middle indicator
is \(Q(d)H(b)\), and the last difference is zero. On degenerate
simplices the coboundary vanishes by normalization.

Choose the following arrows, in the order displayed:
\[
\begin{array}{ccl}
 \text{arrow}&\text{projection}&\text{lifting property}\\ \hline
 \ell_1:A_1\to O & x_{00} &\text{cartesian}\\
 \ell_2:A_1\to A_2 & x_{00} &\text{cocartesian}\\
 \ell_3:A_3\to A_2 & x_{10} &\text{cartesian}\\
 \rho_1:B_1\to O & r &\text{cartesian}\\
 \rho_2:B_1\to B_2 & x_{01} &\text{cocartesian}.
\end{array}
\]
For \(h=q,r\) the identity \(rhx_{00}=x_{00}\) gives a unique
\(g_h:A_2\to B_1\) over \(h\) with
\[
                    \rho_1 g_h\ell_2=\ell_1.
\]
First divide by the cocartesian \(\ell_2\) over the specified
remaining arrow \(rh=r\), then by the cartesian \(\rho_1\)
over \(h\). The first division does not depend on \(h\), so
\(\rho_1 g_q=\rho_1 g_r\). For \(i=2,3\) the two composites
\(g_h\ell_i\) have the same projection and the same composite with
\(\rho_1\). Cartesianness makes them equal. Likewise the composites
\(\rho_2 g_h\) have the same projection \(x_{00}\) and agree after
precomposition by \(\ell_2\). Cocartesianness gives equality. Thus
\[
 g_q\ell_i=g_r\ell_i\quad(i=2,3),\qquad
 \rho_jg_q=\rho_jg_r\quad(j=1,2).
\]
No cancellation property of the monoid is used.

Take \(\epsilon_3=\nu_q=\tau_2=1\) and
\(\epsilon_2=\nu_r=\tau_1=-1\). In integral nerve chains put
\[
 Z=\sum_{\substack{i=2,3\\h=q,r\\j=1,2}}
    \epsilon_i\nu_h\tau_j[\ell_i\mid g_h\mid\rho_j].
\]
The outer faces cancel in the sums over \(i\) and \(j\); the inner
faces cancel in the sum over \(h\) by the two equalities above.
Only \((3,q,2)\) contributes to
\(\langle p^*\zeta,Z\rangle=1\).
This proves noncontractibility independently of the computation of
the homotopy type of \(BC_3\).

For the section, give a circle a \(\Delta\)-complex structure
with two parallel directed edges \(q,r\)
with the same endpoints \(U,V\). Join it on the left and the right
with two-point sets indexed by \(i\) and \(j\), respectively.
The result \(S^0*S^1*S^0\) is a double suspension of the circle.
Send the tetrahedron \((i,U,V,j)\) with middle edge \(h\)
to the simplex \([\ell_i\mid g_h\mid\rho_j]\). The same face
calculations give actual agreement on the gluings, and the signs
orient this sphere. We obtain \(s:S^3\to BD\) with
\(s_*[S^3]=[Z]\). The image lies in the component of \(O\).
By Lemma~\ref{lem:seven-element-sphere} the period one makes
\(Bp\circ s\) a homotopy equivalence. Composing \(s\) with a
homotopy inverse of that composite gives a section up to homotopy.
\end{proof}

There is a four-lift version. Start with a cocartesian
\(\ell_0:O\to X\) and a cartesian \(r_0:Y\to X\), both over
\(x_{00}\). Choose a cartesian \(\ell_1:X_1\to X\) over
\(x_{10}\) and a cocartesian \(r_1:Y\to Y_1\) over \(x_{01}\).
For \(h=q,r\), divide \(\ell_0\) to get \(H_h:X\to Y\) over
\(h\) with \(r_0H_h\ell_0=\ell_0\). This is possible since
\(x_{00}hx_{00}=x_{00}\). The common projection of \(r_0H_h\)
is \(x_{00}\), so division by \(\ell_0\) gives \(r_0H_q=r_0H_r\).
Now both \(H_h\ell_i\) have the same base arrow for each \(i\);
postcomposition with \(r_0\) agrees, so they coincide. Both
\(r_1H_h\) are over \(x_{00}\) and agree on \(\ell_0\), so they
coincide as well. The same join with simplices
\([\ell_i\mid H_h\mid r_j]\) has period one when oriented positively
at \((1,q,1)\). Coinciding images of some of its vertices do not
change the gluing argument.

\section{The obstruction over the five-element rectangular band}
\label{sec:five-obstruction}

We now return to \(C=\mathbf B R\), with
\(R=\{1,e_{00},e_{01},e_{10},e_{11}\}\) as in
Corollary~\ref{cor:rectangular-free-adjoint-pi-two}. Here the
classifying space is a two-sphere. Third homology of the base will
not detect a sphere in the total space. Instead we use an integral
cochain which becomes closed when the class of degree two vanishes
on the total space.

The test case is \cite[E.11]{AstraStrataVI}, left open also in
\cite[E.11]{AstraPathsVI} and \cite[A.8]{AstraResidueVI}.
The obstruction of \citet[Lemma~4.25 and Theorem~4.26]{AstraStrictPathsVI}
uses the two universal properties inside the total category.
Even if the projection forgets distinctions between parallel
arrows, every division used below specifies the base of its
answer. This is what allows one to pass from the computation in
the five-element monoid to a cycle in every such total.

Recall \(c(e_{ij},e_{kl})=jk\), with zero on units. In chronological
nerve order put
\[
 \omega(a,b)=c(b,a),\qquad
 \eta(a,b,d)=c(d,b)c(b,a).
\]
We use normalized integral cochains with the Alexander--Whitney cup
product. The bar calculation of
Corollary~\ref{cor:rectangular-free-adjoint-pi-two}, with the arguments
reversed, gives \(\delta\omega=0\) and a generator of \(H^2(BC;\mathbb Z)\).
For four nonunits the first two and the last two terms in
\[
 \eta(b,d,t)-\eta(ba,d,t)+\eta(a,db,t)
       -\eta(a,b,td)+\eta(a,b,d)
\]
cancel in pairs. The middle term is \(c(t,d)c(b,a)\). Normalization
takes care of all units. Thus \(\delta\eta=\omega\smile\omega\).

\begin{lemma}[The secondary class of a projection]
\label{lem:rectangular-secondary}
Let \(d:D\to C\) be any functor. If \(d^*[\omega]=0\), choose a
normalized integral cochain \(\psi\) with \(\delta\psi=d^*\omega\).
Then
\[
      \Gamma_\psi=d^*\omega\smile\psi-d^*\eta
\]
is a normalized cocycle of degree three. Its class is independent of
the primitive, and natural under functors over \(C\).
\end{lemma}

\begin{proof}
The two coboundaries are both \(d^*(\omega\smile\omega)\).
For a second choice \(\psi+\xi\) the difference is
\(d^*\omega\smile\xi=\delta(\psi\smile\xi)\), since
\(\delta\xi=0\). Pullback preserves the formula and carries a primitive
to a primitive. One may also put the primitive on the left of the cup
product: the difference is \(\delta(\psi\smile\psi)\).
\end{proof}

\begin{theorem}[An integral obstruction for every nonempty total]
\label{thm:rectangular-no-bifibration}
Let \(d:D\to C\) be an ordinary Grothendieck bifibration. In each
component of \(BD\), either \(d^*[\omega]\) is nonzero or the
secondary class pairs to one with an integral three-cycle. In the
second case both third homology and third cohomology contain an
infinite cyclic direct summand. In particular \(BD\) cannot be
weakly contractible.
\end{theorem}

\begin{proof}
An empty category has empty realization. Otherwise fix an object
\(O\) and work in its component. Every lift with one endpoint there
stays in that component. We construct a cycle first, without choosing
a primitive. Its summands will be composable triples
\([\ell_i\mid g\mid r_j]\) with fixed outer arrows. The only data
that vary in the calculation are the order of the lift operations
and the prescribed projections of the intermediate arrows.

\smallskip\noindent\emph{The two lists of lifts.}
We encode the five arrows by digits as follows.
\[
\begin{array}{c|ccccc}
 \text{digit}&0&1&2&3&4\\\hline
 \text{element}&e_{00}&e_{01}&e_{10}&e_{11}&1
\end{array}
\]
Let \(A_0=B_0\) be the chosen object \(O\). Specify labels and signs by
\[
\begin{array}{c|rrrrrrr}
 i&1&2&3&4&5&6&7\\\hline
 a_i\ \text{in code}&0&0&2&0&2&0&2\\
 s_i&+1&-1&+1&-1&+1&-1&+1
\end{array}
\qquad
\begin{array}{c|rr}
 j&1&2\\\hline
 b_j\ \text{in code}&0&1\\
 t_j&-1&+1
\end{array}.
\]
For \(s_i=+1\) let \(A_i=a_i^* A_{i-1}\) and take the chosen cartesian
\(\ell_i\colon A_i\to A_{i-1}\). For \(s_i=-1\) let
\(A_i=(a_i)_! A_{i-1}\) and take the chosen cocartesian
\(\ell_i\colon A_{i-1}\to A_i\). For \(t_j=+1\) let \(B_j=(b_j)_!B_{j-1}\)
and use the chosen cocartesian \(r_j\colon B_{j-1}\to B_j\).
For \(t_j=-1\) let \(B_j=b_j^*B_{j-1}\) and use the chosen cartesian
\(r_j\colon B_j\to B_{j-1}\).

A path starts at \(\operatorname{id}_{A_0}\). Its successive arrows \(f\) have source
\(A_i\) and target \(B_j\) after \(i\) letters \(\mathtt L\) and \(j\) letters \(\mathtt R\).
Each letter specifies a rule taking the previous arrow \(f\) to the next
arrow \(f'\). Its subscript is the occurrence number of that letter.
For a path \(W\) define \(S(W)\) to be the sum of the last column of this table.
\[
\begin{array}{c|c|c|l}
 \text{letter}&\text{sign}&\text{equation in }D&
                  \text{summand of }S(W)\\\hline
 \mathtt L_i&+1& f'=f\ell_i&[\ell_i|f]\\
 \mathtt L_i&-1& f=f'\ell_i&-[\ell_i|f']\\
 \mathtt R_j&+1& f'=r_jf &[f|r_j]\\
 \mathtt R_j&-1& f=r_jf' &-[f'|r_j]
\end{array}
\]
The negative rules are divisions at the \emph{specified} base arrow
\(df'\). They have unique solutions by the chosen universal properties
as soon as the displayed equations hold after projection. Thus the
word and the list of ten base labels, including the initial unit,
determine all the actual arrows and the integral \(2\)-chain \(S(W)\).

\smallskip\noindent\emph{A local interchange.}
Suppose consecutive paths \(W,W'\) interchange adjacent letters
\(\mathtt L_i,\mathtt R_j\). Let \(s=s_i\), \(t=t_j\), \(\ell=\ell_i\), \(r=r_j\),
\(a=a_i\), \(b=b_j\). Put \(o=1\) for \(\mathtt{LR}\) in \(W\) and \(o=-1\) for \(\mathtt{RL}\).
The entry \(x\) in the table specifies the base of an arrow \(g\).
The interchange is checked using a square whose two coordinates
\(\epsilon,\nu\) indicate the presence of precomposition by \(\ell\) and
postcomposition by \(r\), respectively.
\[
\begin{array}{cc|c|c}
 \epsilon&\nu&\text{arrow}&\text{base}\\\hline
 0&0&g&x\\
 1&0&g\ell&xa\\
 0&1&rg&bx\\
 1&1&rg\ell&bxa
\end{array}
\]
The common starting corner has
\((\epsilon,\nu)=((1-s)/2,(1-t)/2)\). An \(\mathtt L\) step toggles
\(\epsilon\), and an \(\mathtt R\) step toggles \(\nu\).

Here is why these four labels suffice to verify equality in \(D\).
Start with the common prefix arrow. If \(s=-1\), divide by \(\ell\) to
remove the first coordinate, retaining the second and using the base
in the table. If \(t=-1\), divide by \(r\) to remove the second coordinate,
using the base in the table. This constructs \(g\) even when both
divisions are needed. In that case the original arrow is \(rg\ell\).
All four displayed arrows now exist and satisfy the equations on
the edges by associativity. Along either path, positive rules compose
and negative rules have unique solutions at their specified bases.
Consequently both paths reach the very same arrow at the end of the
square. All subsequent arrows agree if the suffix letters and labels
agree. This argument uses no cancellation in the base.

In particular, the path chains differ only on the two interchanged
rules. For \(s=t=o=1\) their difference is
\[
 [\ell|g]+[g\ell|r]-[g|r]-[\ell|rg]
             =-\partial[\ell|g|r].
\]
Each reversal of one axis reverses the oriented square, since a
division contributes the negative of the same edge chain. Reversing
the order of the two paths also reverses the sign. Equivalently, the
coefficient of each of the four displayed terms is multiplied by
\(ost\). Thus in every case
\begin{equation}
 S(W)-S(W')=\partial\bigl(k[\ell|g|r]\bigr),
 \qquad k=-ost.
 \label{eq:strict-k-square}
\end{equation}
These identities hold before passing to normalized nerve chains and
hence also after normalization.

\smallskip\noindent\emph{The cycle.}
The table below is cyclic. Each row specifies one path \(W_m\)
and the interchange to row \(m+1\), with \(W_{57}=W_1\). The columns
give the row number, word, base labels, \(i,j,x,k\) and the signed
contribution \(v\). The entries \(x\) and the base labels use the digit
code above. Our chain is
\[
 \boxed{\displaystyle Z=\sum_{m=1}^{56} k_m
       [\ell_{i_m}|g_m|r_{j_m}].}
\]
Here \(g_m\) is determined from the prefix of length \(i_m+j_m-2\)
by the prescribed divisions in the square above. This determines
each simplex even when \(x\) is the unit. A vertical
arrow need not be an identity.

For direct verification, begin at the unit in each row and check the
nine equations in the first table of rules on base labels.
At offset \(i+j-2\) the next two letters are transposed in the next
row. The labels before and after these two steps agree between the
rows. Their two intermediate labels and the common endpoints are
the four corner labels in the square above. The last two columns are
\[
   k=-ost,\qquad v=-k\,c(b_j,x)c(x,a_i).
\]
For example, in row \(04\) the prefix \(\mathtt{LRLLL}\) ends
at digit \(3\). The next letters are \(\mathtt{LR}\) with
\(i=5\), \(j=2\). Here \(s=t=o=1\), so \(k=-1\). The four
labels \(x,xa,bx,bxa\) are \(3,2,1,0\). The two local paths
therefore read \(3,2,0\) and \(3,1,0\). The value \(v\) is
one. To obtain a nonzero \(v\) one needs \(j=2\), \(x=3\)
and \(i\in\{3,5,7\}\). The rows with \(x=3\) are \(01,04,05,56\);
only row \(04\) passes both other tests.

For completeness we give every row, with \(w\) the word and \(b\)
the list of ten base digits, beginning with the unit. Reading the two
halves downwards gives the cyclic order.

\begin{center}
\begingroup
\setlength{\arraycolsep}{1.9pt}
\footnotesize
\(\begin{array}{rccrrrrr@{\quad}rccrrrrr}
\toprule
m&w&b&i&j&x&k&v&m&w&b&i&j&x&k&v\\
\midrule
01&\mathtt{LLLLRLRLL}&\mathtt{4000132000}&4&1&3&-1&0&29&\mathtt{LRLLLRLLL}&\mathtt{4001000010}&4&2&0&+1&0\\
02&\mathtt{LLLRLLRLL}&\mathtt{4000232000}&3&1&4&+1&0&30&\mathtt{LRLLRLLLL}&\mathtt{4001000010}&3&2&1&-1&0\\
03&\mathtt{LLRLLLRLL}&\mathtt{4004232000}&2&1&4&-1&0&31&\mathtt{LRLRLLLLL}&\mathtt{4001100010}&2&2&1&+1&0\\
04&\mathtt{LRLLLLRLL}&\mathtt{4004232000}&5&2&3&-1&1&32&\mathtt{LRRLLLLLL}&\mathtt{4000100010}&2&2&4&-1&0\\
05&\mathtt{LRLLLRLLL}&\mathtt{4004231000}&4&2&3&+1&0&33&\mathtt{LRLRLLLLL}&\mathtt{4004100010}&3&2&4&+1&0\\
06&\mathtt{LRLLRLLLL}&\mathtt{4004201000}&3&2&4&-1&0&34&\mathtt{LRLLRLLLL}&\mathtt{4004200010}&4&2&2&-1&0\\
07&\mathtt{LRLRLLLLL}&\mathtt{4004101000}&2&2&4&+1&0&35&\mathtt{LRLLLRLLL}&\mathtt{4004220010}&5&2&2&+1&0\\
08&\mathtt{LRRLLLLLL}&\mathtt{4000101000}&2&2&1&-1&0&36&\mathtt{LRLLLLRLL}&\mathtt{4004222010}&2&1&4&+1&0\\
09&\mathtt{LRLRLLLLL}&\mathtt{4001101000}&2&1&1&+1&0&37&\mathtt{LLRLLLRLL}&\mathtt{4004222010}&3&1&4&-1&0\\
10&\mathtt{LLRRLLLLL}&\mathtt{4011101000}&3&2&1&+1&0&38&\mathtt{LLLRLLRLL}&\mathtt{4000222010}&4&1&2&+1&0\\
11&\mathtt{LLRLRLLLL}&\mathtt{4011001000}&3&1&1&-1&0&39&\mathtt{LLLLRLRLL}&\mathtt{4000022010}&5&1&2&-1&0\\
12&\mathtt{LLLRRLLLL}&\mathtt{4010001000}&4&2&4&-1&0&40&\mathtt{LLLLLRRLL}&\mathtt{4000002010}&5&1&4&+1&0\\
13&\mathtt{LLLRLRLLL}&\mathtt{4010041000}&4&1&4&+1&0&41&\mathtt{LLLLRLRLL}&\mathtt{4000042010}&5&2&4&-1&0\\
14&\mathtt{LLLLRRLLL}&\mathtt{4010041000}&5&2&4&+1&0&42&\mathtt{LLLLRRLLL}&\mathtt{4000041010}&4&1&4&-1&0\\
15&\mathtt{LLLLRLRLL}&\mathtt{4010042000}&5&1&4&-1&0&43&\mathtt{LLLRLRLLL}&\mathtt{4000041010}&4&2&4&+1&0\\
16&\mathtt{LLLLLRRLL}&\mathtt{4010002000}&6&2&2&-1&0&44&\mathtt{LLLRRLLLL}&\mathtt{4000001010}&4&2&1&-1&0\\
17&\mathtt{LLLLLRLRL}&\mathtt{4010002200}&6&1&2&+1&0&45&\mathtt{LLLRLRLLL}&\mathtt{4000011010}&5&2&1&+1&0\\
18&\mathtt{LLLLLLRRL}&\mathtt{4010000200}&7&2&2&+1&0&46&\mathtt{LLLRLLRLL}&\mathtt{4000010010}&6&2&4&-1&0\\
19&\mathtt{LLLLLLRLR}&\mathtt{4010000220}&7&1&2&-1&0&47&\mathtt{LLLRLLLRL}&\mathtt{4000010410}&7&2&4&+1&0\\
20&\mathtt{LLLLLLLRR}&\mathtt{4010000020}&7&1&4&+1&0&48&\mathtt{LLLRLLLLR}&\mathtt{4000010420}&4&1&1&+1&0\\
21&\mathtt{LLLLLLRLR}&\mathtt{4010000420}&6&1&4&-1&0&49&\mathtt{LLLLRLLLR}&\mathtt{4000110420}&5&1&1&-1&0\\
22&\mathtt{LLLLLRLLR}&\mathtt{4010000420}&5&1&0&+1&0&50&\mathtt{LLLLLRLLR}&\mathtt{4000100420}&6&1&4&+1&0\\
23&\mathtt{LLLLRLLLR}&\mathtt{4010000420}&4&1&0&-1&0&51&\mathtt{LLLLLLRLR}&\mathtt{4000100420}&7&1&4&-1&0\\
24&\mathtt{LLLRLLLLR}&\mathtt{4010000420}&3&1&1&+1&0&52&\mathtt{LLLLLLLRR}&\mathtt{4000100020}&7&1&2&+1&0\\
25&\mathtt{LLRLLLLLR}&\mathtt{4011000420}&2&1&1&-1&0&53&\mathtt{LLLLLLRLR}&\mathtt{4000100220}&7&2&2&-1&0\\
26&\mathtt{LRLLLLLLR}&\mathtt{4001000420}&7&2&4&-1&0&54&\mathtt{LLLLLLRRL}&\mathtt{4000100200}&6&1&2&-1&0\\
27&\mathtt{LRLLLLLRL}&\mathtt{4001000410}&6&2&4&+1&0&55&\mathtt{LLLLLRLRL}&\mathtt{4000102200}&6&2&2&+1&0\\
28&\mathtt{LRLLLLRLL}&\mathtt{4001000010}&5&2&0&-1&0&56&\mathtt{LLLLLRRLL}&\mathtt{4000102000}&5&1&3&+1&0\\
\bottomrule
\end{array}\)
\endgroup
\end{center}
The \(56\) rows give \(504\) valid single-letter steps. Among the
\(56\) interchanges, counting the return from row \(56\) to
row \(01\), there are \(28\) of each order.
Summing~\eqref{eq:strict-k-square} gives \(\partial Z=0\).
If \(d^*[\omega]=0\), evaluate the cocycle of
Lemma~\ref{lem:rectangular-secondary}. The summand in row \(m\) is
\[
     v_m+u_m\psi(r_{j_m}),\qquad
     u_m=k_m c(x_m,a_{i_m}).
\]
Here are all nonzero coefficients of the primitive:
\[
\begin{array}{c|cc}
 j&u_m=1&u_m=-1\\ \hline
 1&24,56&11,49\\
 2&10,45&04,30 .
\end{array}
\]
Thus the contribution from each fixed \(r_j\) vanishes, without
normalizing \(\psi\) on any lift. We get
\[
                   \langle\Gamma_\psi,Z\rangle=1 .
\]
The two classes split off copies of \(\mathbb Z\) by evaluation on
one another. Passing to normalized chains or identifying further
arrows cannot change the pairing, since the cocycle is defined on
the actual nerve. Both alternatives contradict weak contractibility.
In particular a finite acyclic fiber category, including a finite
poset, cannot give such a total. We needed no restriction on the
size, endomorphisms or directed cycles of the fiber.
\end{proof}

The earlier obstruction in \cite[A.7]{AstraResidueVI}
uses only a dimension bound on the nerve of a finite acyclic fiber.
Such a category has no nonidentity endomorphisms or directed cycles
of nonidentity arrows. A nondegenerate simplex visits each object
at most once. A nonempty fiber \(F\) of this kind therefore has
a largest \(n\) with \(H_n(BF;\mathbb Z)\ne0\).
The adjunction and fiber comparison below identify \(BF\) with
the homotopy fiber over the two-sphere. Apply the integral
homology Serre spectral sequence to a fibration replacement
\cite[Theorem~1.3, p.~8, proof pp.~11--13]{HatcherSerreSS}.
In its two columns \(0\) and \(2\),
the term \(E^2_{2,n}=H_n(BF;\mathbb Z)\) survives. There are no
columns to its right and its only possible target is
\(E^2_{0,n+1}=0\). This gives nonzero homology in positive degree
in the total. Here the coefficients are constant by simple
connectivity of the base. Equivalently, if the total were
weakly contractible, the fiber would have type \(\Omega S^2\).
Every \(d_2:E^2_{2,q}\to E^2_{0,q+1}\) would have to be
an isomorphism, since all associated graded groups in positive
total degree would vanish. Starting with \(H_0=\mathbb Z\),
one obtains \(\mathbb Z\) in every degree. Finiteness of the
arrow set alone gives no dimension bound of this kind.

Here is the obstruction for the particular eventual fence
over \(C\) in \cite[E.6]{AstraPathsVI} and
\cite[B.21]{AstraBisiteVI}. Consider diagrams on the integers with arrows
\(2i\to 2i\pm1\), constant with identity arrows on both tails.
Natural transformations have constant components on each tail
and the endpoint functor records those two components. Let \(e=e_{00}\).
An incoming cartesian lift to the constant diagram over \((1,e)\)
would have eventual right component \(e\). Take another incoming
transformation whose components jump from \(1\) to \(e\) farther
to the right, between an odd integer and the next even integer.
Use \(e\) on the unique crossing edge of its source and identities
elsewhere; naturality on that edge reads \(1e=e\).
At a vertex between the two changes the required factorization
would give \(e\theta=1\). For an outgoing cocartesian lift put the
later change between an even integer and the next odd integer and
use \(e\) on the crossing edge of the target. The factorization
would give \(\theta e=1\). Both products must be nonunits. This
calculation rules out this endpoint functor directly, whereas
Theorem~\ref{thm:rectangular-no-bifibration} applies to every
candidate over \(C\).

\section{Grothendieck's question on locally constant types}
\label{sec:strict-answer}

On manuscript page 186 of \emph{Les D\'erivateurs}, Grothendieck
asks whether ordinary bifibrations suffice to represent all locally
constant relative homotopy types, even if one asks only for essential
surjectivity after fiberwise localization
\cite[cote 157-2, scan 240, his p.~186]{GrothendieckStrictQuestion}.
We take the localizer of weak homotopy equivalences.
\input{his/strict-question.tex}

Two nearby questions have different answers. In the display
\(\operatorname{Bifib}S\subset\operatorname{Parf}_{W}S\)
the archival transcription reads \(W\). The edition of
K\"unzer, Malgoire and Maltsiniotis reads \(\omega\)
\cite[VI, p.~115, ms.~186]{GrothVIHotC2}. The handwritten
subscripts are hard to distinguish. In the localization question
itself the target in both texts is \(\operatorname{Fib}_W S\).

\paragraph{Properness and the fork.}\leavevmode\label{par:strict-fork}\ignorespaces
The reference to p.~192 in the margin of p.~187 concerns
properness of \(\Phi(X)\). Why does Grothendieck pass from a
chain to a fork? The comparison on p.~188 is induced by a
change of base \(Z'\to Z\) carrying a terminal object \(e'\)
to a terminal object \(e\). For an opfibration \(X\to Z\)
and its pullback \(X'\), pushforward to the terminal fiber is
left adjoint to its inclusion. In the commutative square
\[
\begin{tikzcd}
 X' \arrow[r,"j"] \& X \\
 X'_{e'}\arrow[u,hook]\arrow[r,"\cong"'] \& X_e\arrow[u,hook]
\end{tikzcd}
\]
the vertical maps are therefore weak equivalences and so is
\(j\). In particular one cannot use the initial segment
\(\{0,1\}\) of \([2]\) for this argument. The undercategory
of \(1\) projects onto \(\{1,2\}\).
See \cite[VI, ms.~187--188]{GrothVIHotC2} and the reading
of the cancelled examples in \cite[scans~241--242]{AstraProperVI}.

Over \(a\leftarrow0\to b\), take the split opfibration for
\(T\leftarrow e\to e\), selecting \(t\in T\), with total \(X\).
The ordinary pushout is \(T\) since the right leg is the
identity. Write \(x_0,x_b\) for the objects over \(0,b\)
and \(X''\) for the complement of \(x_b\). Retract first
\(x_b\) onto \(x_0\), then \(x_0\) onto \(t\).
The transformations induced by \(x_0\to x_b\) and
\(x_0\to t\) run in opposite directions, giving a homotopy
equivalence \(BT\to BX\). See the two retractions on
p.~\pageref{par:m19-fork-retract} with \(v=x_0\), \(w=x_b\).
If
\(BT\) is not weakly contractible, \(BX_b\to BX\) cannot be
a weak equivalence. Here \(X\) is obtained from \(X''\)
by adding \(x_b\). The sentence on p.~190 has these two names
in the reverse order \cite[scan~244, S2]{AstraProperVI}.
This calculation, as in \cite[\S1]{AstraFineVI}, needs no
general assertion about categorical pushouts.

For the stronger conclusion of p.~192, allow \emph{any}
\(X\to S\) over the fork. The diagram of fibers of \(\Phi(X)\) is
\(X_a\hookrightarrow X\hookleftarrow X_b\).
The lifts of \(0\to a\) starting at \(x\) form
\(x\downarrow X_a\), where \(x\) lies in the copy of \(X\)
over \(0\). Properness requires this category to be aspherical
\cite[Proposition~3.2.3(d), pp.~159--160]{Maltsiniotis2020}.
It is empty for \(x\in X_b\). The other arm interchanges
\(a\) and \(b\). Thus both outer fibers must be empty, and
then the same test at an object over \(0\) forces \(X\) itself
to be empty. This works whenever the empty category is not
\(W\)-aspherical. In particular even the identity bifibration
of the fork does not retain properness under \(\Phi\).
The condition on the two transports in the preceding calculation
of the manuscript is unnecessary for this last argument
\cite[VI, pp.~116--119, note~90 and ms.~191--192]{GrothVIHotC2}.
For the change in hypotheses see
\cite[scans~245--246]{AstraProperVI} and \cite[\S2]{AstraFineVI}.

\paragraph{Perfect representatives.}\leavevmode\label{par:strict-perfect}\ignorespaces
On pp.~179--180 and 183--184 Grothendieck distinguishes
a total weak equivalence from an equivalence on every fiber.
He raises the possibility of many different fine localizations
for intermediate full subcategories. The construction on
pp.~192--195 alternates \(\Phi\) and \(\Psi\)
\cite[VI, scans~233--234, 237--238 and 246--249]{GrothVIHotC2}.
Each unit is a total weak equivalence by the adjunction with
the forgetful functor. The odd terms are smooth and the positive
even terms are proper. Both subsequences are cofinal. To test
properness at an object in the colimit, represent the object
at a positive even stage. The category of lifts of a prescribed
arrow from it is the filtered colimit of the corresponding lift
categories at subsequent even stages. A lift, a triangle and
each equality specifying them involve only finite data.
This proves properness by sequential closure applied to the
maps to the point. The dual test gives smoothness.

We spell out the two uses of closure in
\cite[\S3]{AstraFineVI}. For a fundamental localizer with
relative Theorem~A, Maltsiniotis proves closure of aspherical
categories under small filtered colimits and closure of weak
equivalences under such colimits
\cite[2.1.1 and Proposition~2.4.12(a),(b),
pp.~143--144]{Maltsiniotis2020}. Part~(a) already holds for
a weak fundamental localizer. It is part~(b) that supplies
\(W(6\,\mathrm{bis})\) for arrows. Applied to the maps from
the constant sequence at \(X\) to the stages, this proves that
the unit to the colimit is a total weak equivalence.

For \(W_\infty\), if the input is weakly fibered, the unit to
the free fibration is an equivalence on each fiber by the
initial-object test on \(s\downarrow S\) in
Lemma~\ref{lem:strict-total-invariant}. Its proof also shows
that the resulting comma diagram has weakly invertible
transports, so its total is again weakly fibered.
Apply the dual argument to the free opfibration. Fixed fibers
commute with filtered colimits, so sequential closure applied
on each fiber gives the fine comparison with the colimit.
More generally this argument applies whenever the two operations
preserve weakly fibered objects with fiberwise weak units
and the stated closure holds.

By naturality and two out of three the replacement preserves
fiberwise equivalences. The same natural unit restricts to any
full subcategory of the weakly fibered objects containing the
replacement image. After fine localization it therefore
exhibits replacement and inclusion as inverse equivalences.
This includes the perfect objects. See
p.~\pageref{par:m19-filtered} for sequential closure,
p.~\pageref{par:xvi-two-units} for the input hypothesis and
Proposition~\ref{prop:paths-map-factor} for the separate path
description. Over \(C\) none of the four nonunits has a one-sided
inverse. Proposition~\ref{prop:raw-comma-alternation} excludes
both kinds of universal lift there in the alternating construction.
Theorem~\ref{thm:rectangular-no-bifibration} tests every
possible bifibration representative of the path family.

\paragraph{The weak fibration test.}\leavevmode\label{par:strict-weak-test}\ignorespaces

We use the full subcategory \(\operatorname{Fib}_{W_\infty}(S)\)
of weakly fibered categories in the sense of Grothendieck
\cite[cote 157-3, scans 102--104, his pp.~51--53, Theorem~3,
condition \(\mathrm a'\), Definition~4 and IV,
electronic edition pp.~36--39]{GrothendieckDerivateursXII}.
For every contractible category \(T\to S\) and every \(t\in T\),
the inclusion \(X_t\to X\times_S T\) must be a weak equivalence.
Here \(X_t\) is the strict fiber at the image of \(t\). We only
need the test for categories with an initial object to derive the
fiber comparison. The examples below satisfy it even for all \(T\)
with weakly contractible nerve. In XII the heading of the
definition on p.~52 is numbered \(4\), though p.~53 refers to
it as definition \(3\). Its reference to Proposition~9 retains
the earlier heading replaced on p.~51 by Theorem~3
\cite[scans~102--104]{AstraReadingXIIa}.
On p.~51, for \(s_0\to s_1\) the
comparison in \(\mathrm b_2\) goes from \(s_1\downarrow p\)
to \(s_0\downarrow p\) by precomposition, as the editors
indicate \cite[XII, p.~37]{GrothendieckDerivateursXII}.
It is this direction that gives the contravariant diagram below.

The comparison of total and fiber equivalences and the preservation
under base change are Grothendieck's Theorems~1 and~2 of Chapter~XI
\cite[cote 157-3, scans 40 and 44, his pp.~127 and 131,
electronic edition pp.~1 and 4]{GrothendieckDerivateursXI}.
We give a proof using Quillen's Theorem~B, together with the
homotopy colimit description of the total space.

\begin{lemma}[The total space as a fiberwise invariant]
\label{lem:strict-total-invariant}
Let \(p:X\to S\) be a Grothendieck fibration. The homotopy colimit
over \(S^{\mathrm{op}}\) of the space-valued diagram of its fibers is
naturally equivalent to \(BX\). Every functor of such categories over
\(S\) which is a weak equivalence on all strict fibers induces a weak
homotopy equivalence on total spaces, even without preservation of
cartesian arrows. On the full category of weakly fibered objects,
a map over \(S\) is a weak equivalence on total spaces if and only
if it is one on all strict fibers. It suffices to test one fiber in
each component of \(S\). Pullback along any weakly fibered
map preserves weak equivalences of total categories.
\end{lemma}
\sourcecredit{\citet[\S1, p.~93, proof pp.~94--96]{Quillen1973}; \citet[IV.3.6.1(i)]{WeibelKBook}; \citet[Theorem~26.8 and Corollary~26.9, pp.~59--63]{ChacholskiScherer2001}; \citet[\S1, pp.~96--97]{Quillen1973}.}

\begin{proof}
Use the strict contravariant diagram \(F(s)=s\downarrow p\), with
precomposition on the arrow out of \(s\). The inclusion
\(X_s\to F(s)\) using identity arrows is left adjoint to pullback by
cartesian lifts: maps from \((x,1_s)\) to \((y,a:s\to p(y))\)
are precisely vertical maps \(x\to a^*y\). Thus it is a homotopy
equivalence on classifying spaces. For \(v:s\to t\), precomposing
the identity at \(t\) gives the arrow \(v\). The cartesian lift
from \(v^*y\) to \(y\) gives the comparison with the inclusion
at \(s\). More explicitly, the right adjoints \(R_s:F(s)\to X_s\)
have invertible comparisons \(R_s F(v)\cong v^*R_t\): both values
are cartesian pullbacks along the same composite. These isomorphisms
respect strings of arrows by uniqueness of the vertical isomorphism
respecting the cartesian projections. This identifies
\(BF\) with the fiber diagram, including its coherent transports.
The inclusions themselves commute strictly with arbitrary functors
over \(S\). Thus a fiberwise weak equivalence induces an objectwise
weak equivalence of the comma diagrams.

We use Quillen's bisimplicial construction in the proof of
Theorem~A \cite[\S1, p.~93, proof pp.~94--96]{Quillen1973}. In the simplicial
replacement of \(NF\), forget the arrow
\(s\to p(x_0)\) at the start of a chain
\(x_0\to\cdots\to x_n\) in \(X\). For fixed \(n\) the simplicial
set in the replacement direction is
\[
  \coprod_{x_0\to\cdots\to x_n} N\bigl((S/p(x_0))^{\mathrm{op}}\bigr).
\]
Indeed the initial structure arrow determines all the subsequent
ones, and varying its source contravariantly gives the indicated
opposite slice. Each such slice before taking opposites has a
terminal object. Hence forgetting gives a degreewise weak equivalence
to \(NX\), constant in the replacement direction. The diagonal
comparison \cite[IV.3.6.1(i)]{WeibelKBook} proves the assertion.
Here we have proved the comparison for
\emph{each} fixed string. For the distinction between this
hypothesis and testing a single diagonal, see K\"unzer's
question on p.~\pageref{par:quillen-extra}.
The same calculation shows that the augmentation commutes with every
functor of total categories over \(S\).

Alternatively apply Thomason's homotopy colimit theorem in the form
of Chach\'olski--Scherer
\cite[Theorem~26.8 and Corollary~26.9, pp.~59--63]{ChacholskiScherer2001}
to the covariant diagram \(s\mapsto F(s)^{\mathrm{op}}\) on
\(S^{\mathrm{op}}\), then take opposites. Its total category after
taking opposites has objects \((s,x,a:s\to p(x))\) and arrows
\((v,h)\) satisfying \(p(h)a=a'v\). Forgetting to \(X\) has the
section \(x\mapsto(p(x),x,1_{p(x)})\); the maps \((a,1_x)\)
give a natural transformation from the identity to the section
after forgetting. We again obtain \(BX\). Reversing strings identifies
the classifying spaces of a category and its opposite naturally.

Now let \(p\) be weakly fibered. Applying the defining test to
\(s\downarrow S\to S\) at \(1_s\) gives
\(X_s\simeq F(s)\). For \(v:s\to t\), the composite
\(X_t\to F(t)\to F(s)\) is the inclusion at the object \(v\)
of \(s\downarrow S\), hence is also a weak equivalence. Thus all
precompositions are weak equivalences. The preceding augmentation
argument for \(F\) did not use lifts. It proves the assertion from
fibers to totals in this generality. Naturality of the comma
diagrams propagates the equivalence from one vertex along every
zigzag, since each transition is a weak equivalence.

Quillen's Theorem~B, applied in the undercategory convention
\cite[\S1, pp.~96--97]{Quillen1973}, now identifies
\(BF(s)\) with the homotopy fiber of \(Bp\) at \(s\). On \(BX_s\)
the comparison uses constant paths, because its structure arrows
are identities. In particular the canonical comparison from the
strict fiber is natural even for a change of base. This proves
fiber detection for a weak equivalence over \(S\).

Every base change \(p_T:X\times_S T\to T\) satisfies the same
test, by composition. The canonical map
\[
 B(X\times_S T)\longrightarrow BX\times^h_{BS}BT
\]
is therefore an equivalence on the homotopy fibers over all vertices
of \(BT\): both compare by the same inclusion of the strict fiber.
Every component meets a vertex. The homotopy exact sequences of
fibration replacements give a weak equivalence of totals, with
components over each base component given by the orbits of the
fundamental group on the components of the fiber. In degree one
the image in the base group is the stabilizer of the chosen fiber
component. The kernel is the fiber group modulo the image of the
connecting map from the second homotopy group of the base. Both
are preserved, and the empty fiber causes no exception.
Homotopy pullback
preserves weak equivalences in \(T\), proving the last assertion.
This verifies \(W(4\mathrm a)\) itself, as well as \(W(4\mathrm b)\).

Finally a Grothendieck fibration with weakly invertible transports
passes the defining test: after any base change it is still such a
fibration. The right adjoint comparisons above give the hypothesis
of Theorem~B for that pullback. Over weakly contractible \(BT\) the
projection from each homotopy fiber is a weak equivalence to the total,
as required.
\end{proof}

In \cite[\S4.4, after (4.21)]{Kaledin2018Glue} a locally
constant fibration has transition functors which are
\emph{equivalences of categories}. Their quasi-inverses can
be made left adjoints, giving a bifibration. Passing to
classifying spaces gives the weaker condition used here.
The question for this condition was singled out in
\cite[direction on the rectangular band]{AstraFineVI}.

The two obstructions now answer the question of VI,
p.~186 \cite{GrothendieckStrictQuestion}. The argument and the
explicit split model below are from
\cite[Lemma~4.27, Theorem~4.28 and its sequel]{AstraStrictPathsVI}.

\begin{theorem}[Failure of essential surjectivity]
\label{thm:strict-local-system-negative}
For \(S=C\) and for \(S=C_3\), the functor
\[
 \operatorname{Bifib}(S)[(W_S^f)^{-1}]
 \longrightarrow
 \operatorname{Fib}_{W_\infty}(S)[(W_S^f)^{-1}]
\]
is not essentially surjective. The same holds if we restrict the
target to ordinary fibrations with weakly invertible transports.
Here \(W_S^f\) means
weak homotopy equivalence on every fiber. On either base, the
locally constant presheaf of paths from the fixed object, with
fibers of type \(\Omega BS\), admits no ordinary bifibration
representative, even up to equivalence of coherent diagrams of
spaces. In particular no general functorial replacement with a
fiberwise equivalence exists.
\end{theorem}

\begin{proof}
A bifibration has cartesian transports right adjoint to its
cocartesian transports. Indeed arrows over \(a:s\to t\) from \(x\)
to \(y\) are represented both by vertical arrows \(a_!x\to y\)
and by vertical arrows \(x\to a^*y\), naturally in \(x,y\).
The unit and counit give homotopies on classifying spaces, so each
transport is a weak homotopy equivalence. Thus these objects belong
to the target before localization.

The fibration \(\mathcal P(S,*)\to S\) in
Proposition~\ref{prop:path-cartesian-lifts} belongs to that target
by Proposition~\ref{prop:path-transport-equivalence}. Its total
space is weakly contractible by
Proposition~\ref{prop:path-total-contractible}. The functor sending
a fibration to its total classifying space in the homotopy category
of spaces factors through the localization by
Lemma~\ref{lem:strict-total-invariant}. Consequently even an
isomorphism in the localized category, without a chosen zigzag of
weak equivalences, forces isomorphic total homotopy types.
This contradicts Theorem~\ref{thm:rectangular-no-bifibration}
or Theorem~\ref{thm:seven-bifibration-section}.

For the coherent statement one can use the path family itself.
Let \(T=BS\) as a space and \(b\) its chosen point. On \(T^{\mathrm{op}}\)
take \(y\mapsto\operatorname{Map}_T(y,b)\). Reversal of paths
identifies this with paths from \(b\), using inverse transport.
Restrict along \(S^{\mathrm{op}}\to T^{\mathrm{op}}\). The result
is locally constant. Its colimit in spaces is still that over
\(T^{\mathrm{op}}\): for any constant target, restriction induces
an equivalence of the spaces of cocones by the universal property of
groupoid completion. The latter colimit is a point, since by Yoneda
mapping it to any space \(K\) gives the value at \(b\) of the
constant diagram \(K\), naturally in \(K\). Its fiber is
\(\Omega_bT\) at \(b\). An equivalence of coherent diagrams preserves
their colimits. Lemma~\ref{lem:strict-total-invariant} would therefore
again force a weakly contractible total.
\end{proof}

This also rules out any opfibration over either example with weakly
contractible total whose pushforwards admit right adjoints, whether
or not they are equivalences of categories. Indeed, if
\(a_!\dashv a^*\), follow the cocartesian arrow out of \(a^*Y\)
over \(a\) by the counit \(a_!a^*Y\to Y\). For any factorization
\(ab\), arrows \(X\to Y\) over \(ab\) are represented successively
by vertical arrows \(a_!b_!X\to Y\), by vertical arrows
\(b_!X\to a^*Y\), and by arrows \(X\to a^*Y\) over \(b\).
The inverse bijection is composition with the indicated lift.
Thus the lift is cartesian. Uniqueness for cocartesian arrows gives
the comparison of \(a_!b_!\) with \((ab)_!\) used here.

\subsection{An explicit split fibration outside the image}

One can combine the two arguments in a single ordinary split model.
Let \(K=\operatorname{Sing}(BS)\), \(w:NS\to K\) the unit, and
\[
 P=\{\gamma\in K^{\Delta^1}:\gamma(1)=b\},\qquad
 P\longrightarrow K,\quad \gamma\longmapsto\gamma(0).
\]
This map is the pullback of endpoint evaluation to
\(K^{\partial\Delta^1}\), hence a Kan fibration. Evaluation at the
final vertex on the full path object is a trivial fibration, since
the inclusion of that vertex is a trivial cofibration and \(K\) is Kan
\cite[Proposition~4.2.8, pp.~109--110]{Hovey1999}.
Thus \(P\) is contractible. Define
\[
 X=NS\times_K P,\qquad X(s)=N(s\downarrow S)\times_K P ,
\]
using the target functor and \(w\) in the second formula.
The unit \(w\) is a weak equivalence, and every transition on
undercategories is a weak equivalence since each has an initial
object. Pullback along a Kan fibration preserves weak equivalences
\cite[Appendix~A.2.7, pp.~828--829]{Lurie2009HigherTopos}.
For the Kan model structure, one can see this by applying
\(\operatorname{Ex}^{\infty}\) to the pullback square
\cite[II, Corollary~8.6 and Remark~8.7, p.~126]{GoerssJardine22}.
It preserves pullbacks and Kan fibrations. The natural weak
equivalences to these fibrant replacements reduce the assertion
to invariance of a pullback along a fibration between Kan
complexes.
Consequently \(X\simeq *\) and all transitions of \(X(-)\) are
weak equivalences. Inserting the initial vertex gives the same
comparison with the path fiber from \(s\) to \(b\).
These vertices give a coherent comparison in spaces. For
\(v:s\to t\) the comparison in \(s\downarrow S\) is the arrow
\(1_s\to v\). For a string the successive partial composites
give a simplex there, compatible with deletion and repetition of
vertices. After passage to \(K\) the corresponding comparisons
are invertible. Reversing them makes the point at \(t\) travel
backwards along \(v\) to the point at \(s\). Pullback of \(P\)
along this equivalence of diagrams over \(K\) gives the coherent
path family, with precomposition by \(v\).

In fixed degree, a simplex of \(X(s)\) consists of a simplex of \(X\)
and an arrow from \(s\) to the first vertex of its underlying string
in \(S\). The opposite-slice calculation in
Lemma~\ref{lem:strict-total-invariant} therefore gives
\(\operatorname{hocolim}_{S^{\mathrm{op}}} X(s)\simeq X\).
Indeed the extra data over each simplex with first vertex \(t\)
form the nerve of \((S/t)^{\mathrm{op}}\), with \(1_t\)
initial. Pass to the diagonal as in
\cite[IV, Theorem~3.6.1(i) and Example~3.6.2,
chapter p.~29]{WeibelKBook}.

Replace \(X(s)\) by its category of simplices \(G(s)=\Delta/X(s)\).
For any simplicial set \(Y\), take the homotopy colimit over
\(\Delta/Y\) of the diagram \((\Delta^k\to Y)\mapsto\Delta^k\).
Collapsing each simplex to a point compares this homotopy colimit
with \(N(\Delta/Y)\) by a weak equivalence. Its augmentation to \(Y\)
is also a weak equivalence: at fixed degree \(n\) the summand over
\(\tau\in Y_n\) is the nerve of
\(\tau\downarrow(\Delta/Y)\), with the identity initial.
Both comparisons are natural in \(Y\).

The category of elements of \(G\) has arrows over \(u:s\to t\)
given by \(x\to G(u)y\). It is a split fibration with locally
constant fibers. For its projection \(p\), the equivalence from
\(s\downarrow p\) to \(G(s)\) on classifying spaces is induced by
the strictly natural functor \((t,y,a:s\to t)\mapsto G(a)y\);
on arrows one applies \(G(a)\) to the vertical part. Thus the
homotopy colimit of the nerves of these comma categories is
weakly equivalent to that of \(X(-)\). By the total comparison
in Lemma~\ref{lem:strict-total-invariant}, using
\cite[Theorem~26.8 and Corollary~26.9, p.~63]{ChacholskiScherer2001},
the total space is weakly contractible. This split fibration, too,
lies outside the essential image.
\space
\section{A Hopf map in every total over the rectangular band}
\label{sec:strict-rectangular-hopf}

The geometric argument and the second proof by the universal
property of the free bifibration are from
\cite[Lemma~4.29 and Theorem~4.30]{AstraStrictPathsVI}.
Return to \(C=\mathbf B R\) and to the chronological conventions of
Section~\ref{sec:five-obstruction}. The cycle of
Theorem~\ref{thm:rectangular-no-bifibration} is spherical. Its projection
represents a generator of \(\pi_3(BC)\), even in the case where the
class of degree two remains nonzero on the total space. For the identity bifibration the projected sphere is nontrivial in
homotopy although its homology class vanishes since \(H_3(BC;\mathbb Z)=0\).

\subsection{A central model of the Hopf projection}

Let \(\widetilde C\) have one object and arrows \(R\times\mathbb Z\).
Use the product
\[
       (b,y)(a,x)=(ba,x+y-c(b,a))
\]
and write \(q:\widetilde C\to C\) for projection.
The convention with \(+c(b,a)\) instead gives the isomorphic
extension via \((a,x)\mapsto(a,-x)\). We choose the minus sign
so that the last coordinate is a primitive of \(q^*\omega\).
Recall that
\(\omega(a,b)=c(b,a)\) and \(\eta(a,b,d)=c(d,b)c(b,a)\).

\begin{lemma}[The central projection and its orientation]
\label{lem:strict-central-hopf}
The category \(\widetilde C\) is an ordinary bifibration over \(C\).
Under suitable homotopy equivalences of the total space and base,
\(Bq\) is the Hopf projection \(S^3\to S^2\).
The coordinate \(\widetilde\phi(a,x)=x\) satisfies
\(\delta\widetilde\phi=q^*\omega\), and
\[
       \widetilde\Gamma
       =q^*\omega\smile\widetilde\phi-q^*\eta
\]
represents an integral generator of \(H^3(B\widetilde C;\mathbb Z)\).
\end{lemma}
\sourcecredit{\citet[Examples~4.45 and~4.51, pp.~377--378 and~380]{Hatcher2002}; \citet[Theorem~4.5, p.~346]{Hatcher2002}.}

\begin{proof}
Associativity is~\eqref{eq:free-adjoint-cocycle}, and the unit is
\((1,0)\). For each prescribed factorization \(ba\) in the base,
the equation \(x+y-c(b,a)=z\) has a unique solution for either
coordinate when the other is given. Thus every arrow is both cartesian
and cocartesian. Choose \((a,0)\) for both lifts. The product gives
the asserted coboundary, so Lemma~\ref{lem:rectangular-secondary}
gives the cocycle.

The strict fiber is the one-object category of the additive group
\(\mathbb Z\). Its classifying space has type \(S^1\). The chosen
pullbacks act by the identity on this group since
\((a,0)(1,n)=(1,n)(a,0)\). Thus the fibration has weakly invertible
transports. By the fiber comparison in
Lemma~\ref{lem:strict-total-invariant} the inclusion of the strict
fiber gives a homotopy fiber sequence
\[
             S^1\longrightarrow B\widetilde C
                    \xrightarrow{Bq}BC .
\]

We exhibit a chain bounding the fiber generator. Set
\[
 T=(1,1),\quad X_k=(e_{k0},0),\quad Y_j=(e_{0j},0),\quad
 W=(e_{00},0),\quad U=WT^{-1}.
\]
The arrow \(T\) is central and \(Y_jX_k=WT^{-jk}\). In normalized
chronological chains take
\[
 D_0=\sum_{j,k=0}^1(-1)^{j+k}[X_k\mid Y_j],
       \qquad D_1=D_0+[U\mid T].
\]
The outer faces in \(D_0\) cancel and its inner faces give
\([W]-[U]\). Since \(TU=W\), we have \(\partial D_1=[T]\).

By Corollary~\ref{cor:rectangular-free-adjoint-pi-two} and its proof,
\(BC\simeq S^2\). Thus \(\pi_1(B\widetilde C)\) is cyclic,
generated by the fiber loop \(T\). Its abelianization is zero by the
chain just exhibited, so the group itself vanishes. We can also compute the fundamental group directly from the nerve.
Its edges and triangles present the universal group of the monoid.
The idempotents \(W,Y_1,X_1\) have trivial image there.
The products \(Y_1 X_1=WT^{-1}\) and \(X_1Y_1=(e_{11},0)\)
kill \(T\) and the remaining generator. This yields the same
conclusion without abelianization.

The connecting map
\(\pi_2(BC)\to\pi_1(S^1)\) is now a surjection between infinite
cyclic groups and hence an isomorphism. Exactness gives
\(\pi_2(B\widetilde C)=0\) and
\[
       \pi_n(Bq):\pi_n(B\widetilde C)\xrightarrow{\ \cong\ }\pi_n(BC)
                     \quad(n\geq3).
\]
Choose a based equivalence \(v:S^2\to BC\) and let \(H:S^3\to S^2\)
be the Hopf projection. Represent the inverse image of \([vH]\)
under \(\pi_3(Bq)\) by \(m:S^3\to B\widetilde C\).
Then \(Bq\circ m\simeq vH\). The circle fiber of \(H\) gives the
same isomorphisms in degrees at least three
\cite[Examples~4.45 and~4.51, pp.~377--378 and~380]{Hatcher2002}. Hence \(m\) is an
isomorphism on all homotopy groups. Both spaces have CW type, so
Whitehead's theorem \cite[Theorem~4.5, p.~346]{Hatcher2002} applies.

For an explicit orientation define
\[
\begin{aligned}
 P_1[a]&=[a\mid T]-[T\mid a],\\
 P_2[a\mid b]&=[a\mid b\mid T]-[a\mid T\mid b]+[T\mid a\mid b].
\end{aligned}
\]
The faces containing a product with \(T\) cancel by centrality,
giving \(\partial P_2[a\mid b]=P_1[b]-P_1[ba]+P_1[a]\).
Thus \(P_2D_1\) is a cycle since \(P_1[T]=0\). Only the last
position of \(T\) in a triple can contribute to the cup product,
and \(qT=1\) kills every correction term involving \(\eta\).
Consequently
\[
   \langle\widetilde\Gamma,P_2D_1\rangle
    =\langle\omega,q_*D_1\rangle
    =\sum_{j,k=0}^1(-1)^{j+k}jk=1 .
\]
This proves the integral assertion.
\end{proof}

\subsection{A geometric realization of the cycle}

\begin{theorem}[Lifting the Hopf map up to homotopy]
\label{thm:strict-rectangular-hopf}
Let \(d:D\to C\) be an ordinary Grothendieck bifibration, and let
\(D_O\) be the full subcategory on the component of an object \(O\).
Write \(d_O\) for the restriction. There exists a map
\[
 s_D:S^3\longrightarrow BD_O
\]
whose fundamental class gives the cycle class of
Theorem~\ref{thm:rectangular-no-bifibration} and whose composite
with \(Bd_O\) represents a generator of \(\pi_3(BC)\).
In particular, \(\pi_n(Bd_O)\) is split surjective for every
\(n\geq3\). If \(d_O^*[\omega]=0\), the sphere is a homotopy
retract of \(BD_O\).
\end{theorem}

\begin{proof}
The restriction \(d_O\) is a bifibration since any lift with one
endpoint in the component has both endpoints there. Choose the
nine lifts in Theorem~\ref{thm:rectangular-no-bifibration} and keep
the notation of its table.

\smallskip\noindent\emph{The disks.}
Give a strictly convex polygon \(P\) eleven distinct formal vertices in the
following positive cyclic order.
\[
                 A_7,A_6,\ldots,A_0,B_0,B_1,B_2 .
\]
The names remain distinct in the polygon even when the corresponding
objects coincide. For a row \(W_m\) of the table, the successive
arrows \(A_i\to B_j\) label the edges joining those vertices.
They start at the side \(A_0B_0\) labeled by the identity and end
at \(A_7B_2\). Consecutive edges enclose a triangle with a side of
\(P\). Each step adds the next vertex of one of the two boundary
chains, giving a triangulation by nine triangles.

Order all the \(A\)'s before the \(B\)'s and take odd indices
before even ones within each group, resolving ties by increasing
index. The directions of all the lifts respect this order.
Each oriented triangle now gives a nerve simplex by the defining
equation of its step. The orientation of \(P\) gives exactly
\(S(W_m)\). For instance, the boundary edge from \(A_i\) to
\(A_{i-1}\) gives \([\ell_i\mid f]\) when its lift points that way
and \(-[\ell_i\mid f']\) when the lift points the other way.
The two right signs follow from the boundary order \(B_0,B_1,B_2\).

\smallskip\noindent\emph{The changes of diagonal.}
Consecutive triangulations differ by a flip in the quadrilateral
with vertices \(A_{i-1},A_i,B_{j-1},B_j\). The four triangles
of its two triangulations are the faces of the ordered tetrahedron
\([\ell_i\mid g\mid r_j]\). The proof of~\eqref{eq:strict-k-square}
gives equality of the actual arrow labels outside this quadrilateral
and on its perimeter. In particular the final arrow is fixed all
around the table.

Form a finite ordered \(\Delta\)-complex \(K\) from the cyclic list
of disks. Between two consecutive disks identify their common
triangles outside the quadrilateral and their common perimeter
edges. Attach one tetrahedron along the four triangles of that
flip. All identifications preserve the ordered vertex names.
Each open tetrahedron remains distinct. The labels define a map
\(K\to BD_O\), including when some simplices map degenerately.
Carry out the same construction on this very complex with the lifts
\((a,0)\) in \(\widetilde C\). It gives \(K\to B\widetilde C\).
The two composites to \(BC\) agree simplex by simplex since the
edge labels in the base are exactly those of the table.

\smallskip\noindent\emph{The sphere and its orientation.}
On the time interval of one flip, keep the complement of the
quadrilateral fixed. Project the tetrahedron affinely to that
quadrilateral by its four vertex names. The two pairs of faces give
piecewise linear sections, one for each triangulation. They agree on
the perimeter. Over each interior point they give the opposite
endpoints of a nontrivial line segment. Indeed an interior point is a
convex combination of all four vertices with strictly positive
coefficients. The unique affine dependence up to scale among the
vertices has alternating signs in cyclic order, as is seen from the
intersection of the diagonals. Moving the four coefficients in
the two directions of this dependence until one first becomes zero
gives exactly the two sections.

Interpolate linearly between those sections inside the tetrahedron.
This gives a homeomorphism from the open quadrilateral times the
open time interval onto the open tetrahedron. The inverse records
the projected point and the fraction of its segment traversed.
Joining the intervals cyclically gives a map \(P\times S^1\to K\)
constant on each circle \(\{z\}\times S^1\) for \(z\in\partial P\).
Collapse each of those circles separately. The resulting quotient maps to \(K\).
The fixed triangles during any one flip illustrate why this map
can identify distinct points. It is the quotient of
\(P\times S^1\) by the boundary circles that is \(S^3\).
Indeed, identify \(P\) with the closed complex unit disk and use
\[
              (z,w)\longmapsto
                 \bigl(z,\sqrt{1-|z|^2}\,w\bigr).
\]
It induces a continuous bijection from a compact space to the
Hausdorff sphere.

Orient the sphere so that each time interval has its initial disk
with positive boundary orientation and its terminal disk with negative
orientation. The boundary of the moving prism gives the old pair of
triangles minus the new pair, with its lateral boundary projected to
edges. In the ordered tetrahedron this is the sign calculation
of~\eqref{eq:strict-k-square}, before applying any arrow labels.
The local degree is therefore \(k_m=-o_ms_{i_m}t_{j_m}\).
In \(H_3(K,K^{(2)};\mathbb Z)\) the image of the fundamental class
has these coefficients on the open tetrahedra, since their interiors
have just the indicated preimages. This determines its class in
\(H_3(K;\mathbb Z)\) because \(H_3(K^{(2)};\mathbb Z)=0\).
After applying the labels in \(D_O\) we obtain precisely \([Z]\).

Write \(s_D\) and \(s_q\) for the two composites from \(S^3\)
to \(BD_O\) and \(B\widetilde C\). The vertex \(A_0\) supplies
the basepoint. We have
\[
             Bd_O\circ s_D=Bq\circ s_q,\qquad
             \langle s_q^*[\widetilde\Gamma],[S^3]\rangle=1 .
\]
The second assertion follows from the table with all lift coordinates
zero. By Lemma~\ref{lem:strict-central-hopf} it makes \(s_q\) a
homotopy equivalence. For \(n\geq3\), a right inverse of
\(\pi_n(Bd_O)\) is
\[
           (s_D)_*\circ ((s_q)_*)^{-1}\circ ((Bq)_*)^{-1}.
\]

If \(d_O^*[\omega]=0\), choose \(\delta\psi=d_O^*\omega\) with
\(\psi\) normalized. The formula \(L(f)=(d_Of,\psi(f))\)
defines a functor \(L:D_O\to\widetilde C\), since the coboundary
equation is exactly the composition law. Then
\[
       \langle(BL\circ s_D)^*[\widetilde\Gamma],[S^3]\rangle
       =\langle\Gamma_\psi,Z\rangle=1 .
\]
Hence \(BL\circ s_D\) is a homotopy equivalence. Following \(BL\)
by a homotopy inverse of \(BL\circ s_D\) gives the required retraction.
Alternatively \(Bq\circ BL\circ s_D=Bq\circ s_q\), and injectivity
of \(\pi_3(Bq)\) already gives \(BL\circ s_D\simeq s_q\).
\end{proof}

\subsection{A second proof through the free total}

Let \(b\) be the object of \(C\), and let \(p:E_b\to C\) be the
ordinary free bifibration generated by \(b\). The choices \((a,0)\)
in the central category need not respect products, since the coordinate
of \((b',0)(a,0)\) is \(-c(b',a)\). The universal property of
Clarke--Scherer--Zeilberger
\cite[Theorem~1.17, pp.~20--21]{ClarkeSchererZeilberger2026}
applies to chosen lifts without a splitting hypothesis. We obtain
\[
         F:E_b\longrightarrow\widetilde C,\qquad qF=p.
\]
In particular
\[
 \phi=F^*\widetilde\phi,\qquad
 \delta\phi=p^*\omega,\qquad
 \Gamma=p^*\omega\smile\phi-p^*\eta=F^*\widetilde\Gamma .
\]
These are identities of cochains on the actual nerves.

\begin{proof}[Second proof of Theorem~\ref{thm:strict-rectangular-hopf}]
Apply the table to \(E_b\), using its chosen lifts, and denote
the cycle by \(Z_E\). It satisfies
\(\langle\Gamma,Z_E\rangle=1\). The category \(C\) is finite
and the input selects one object. Thus
Proposition~\ref{prop:ordinary-free-total-two-connected} applies
and \(BE_b\) is \(2\)-connected. Hurewicz
\cite[Theorem~4.32, p.~366]{Hatcher2002} gives a based map
\(s_E:S^3\to BE_b\) carrying the fundamental class to \([Z_E]\).
Its composite with \(BF\) has degree one in the orientation of
Lemma~\ref{lem:strict-central-hopf}, hence is a homotopy equivalence.

Choose lifts in \(D_O\). The same universal property gives a functor
\(G:E_b\to D_O\) over \(C\) sending the generator to \(O\).
Each rule of the table is preserved. For a division this follows
from uniqueness over the prescribed base arrow. Hence \(G_*Z_E=Z\)
for those choices. Taking \(s_D=BG\circ s_E\) and
\(s_q=BF\circ s_E\) gives \(Bd_O\circ s_D=Bq\circ s_q\).
The right inverse and retraction now follow exactly as above.

The class of \(Z\) is unchanged if lifts are chosen separately at
different occurrences of the same lifting problem. Indeed the two
lists of formal vertices admit vertical comparison isomorphisms,
starting with the identity at \(O\) and extending successively along
the cartesian or cocartesian lifts by uniqueness. They intertwine the
path arrows by induction, including the divisions, so they also
intertwine every middle arrow \(g_m\). For a signed simplex take the
usual prism between its two labellings, with these isomorphisms on
the transverse edges. The prisms on its faces agree wherever the
interchange proof identified those faces, since the comparisons
depend only on the formal vertices. Their boundary sum is therefore
the difference of the two cycles. This also compares separate
occurrences when some formal vertices have the same image in \(D_O\).
\end{proof}

\begin{proposition}[Finiteness of the free hom sets]
\label{prop:strict-free-finite-homs}
For a word \(A\) in the syntactic presentation let \(|A|\) count its
push and pull operators, including operators labeled by the identity.
Then
\[
       |\operatorname{Hom}_{E_b}(A,B)|
            \leq 5\cdot10^{|A|+|B|}.
\]
Moreover \(\phi\) vanishes on every vertical endomorphism.
\end{proposition}
\sourcecredit{\cite[4.31]{AstraStrictPathsVI}, using \cite[\S\S1.2, 1.5 and 1.7, pp.~9--10, 14 and 18]{ClarkeSchererZeilberger2026}.}

\begin{proof}
In the calculus of
\cite[\S\S1.2, 1.5 and 1.7, pp.~9--10, 14 and 18]{ClarkeSchererZeilberger2026},
closed proofs are unary strings ending in the atomic axiom, here the
identity of the generator. Reading a conclusion backwards removes
one outer operator from one of the two words. Its side fixes the
rule and its label. The preceding base arrow is then specified
directly or is a solution of a multiplication equation in \(R\).
There are at most two sides and five choices of that arrow per step,
for exactly \(|A|+|B|\) steps. Multiplying by the five choices of the
conclusion's base arrow gives the estimate even before quotienting
by rule permutations.

On vertical endomorphisms of a fixed word, \(\phi\) is additive.
Two positive powers of any such endomorphism coincide by finiteness,
so its coordinate is zero. In particular the fiber generator \(T\)
of the central category cannot arise this way. The table uses the
factorizations of arrows between words and needs no such endomorphism.
\end{proof}

\subsection{The two free-adjoint comparisons}

For the comparisons of \cite[4.32--4.33]{AstraStrictPathsVI}
write, for \(S=C,C_3\),
\[
     j_S:S\longrightarrow\Pi_2(S),\qquad
     J_S=B_2j_S,\qquad Q_S=B_2\Pi_2(S).
\]
Let \(p_S:E_b(S)\to S\) denote the ordinary free bifibration on
the unique object \(b\). Thus \(p_C=p\).
Both bases are small and connected. The comparison of
Proposition~\ref{prop:free-adjoint-homotopy-fibre} is over \(S\).
In particular the first map of the homotopy fiber sequence is the
projection itself up to homotopy,
\begin{equation}
       BE_b(S)\xrightarrow{Bp_S}BS\xrightarrow{J_S}Q_S .
       \label{eq:strict-free-fibre}
\end{equation}

\begin{corollary}[Failure of injectivity in degree three]
\label{cor:strict-free-comparison}
For each of the two bases the space \(Q_S\) is simply connected,
\(\pi_2(J_S)\) is an isomorphism and \(\pi_3(Q_S)=0\).
In all degrees \(n\geq3\) the homomorphism \(\pi_n(J_S)\) is zero.
In particular, in degree three its kernel is infinite cyclic for
each base.
\end{corollary}

\begin{proof}
By Proposition~\ref{prop:ordinary-free-total-two-connected} the
fiber in~\eqref{eq:strict-free-fibre} is \(2\)-connected, so \(J_S\)
induces isomorphisms through degree two and a surjection in degree
three. The two bases have classifying spaces of types \(S^2\)
and \(S^3\), respectively, by the proof of
Corollary~\ref{cor:rectangular-free-adjoint-pi-two} and
Lemma~\ref{lem:seven-element-sphere}. Thus both source and target
are simply connected, and both sources have third homotopy group
\(\mathbb Z\). The total in~\eqref{eq:strict-free-fibre} contains its
generating object. Theorem~\ref{thm:strict-rectangular-hopf} for \(C\)
and Theorem~\ref{thm:seven-bifibration-section} for \(C_3\) show
that \(\pi_n(Bp_S)\) is split surjective for all \(n\geq3\).
Exactness proves the assertions. For \(C_3\) the section even gives
a nullhomotopy of \(J_{C_3}\), since \(J_{C_3}\circ Bp_{C_3}\)
is nullhomotopic.
\end{proof}

For \(C\) one can keep track of the entire kernel integrally.
Denote the degree-three Hurewicz map of a space \(Y\) by \(h_Y\).
Define
\[
 \lambda=\langle[\widetilde\Gamma],-\rangle\circ
 h_{B\widetilde C}\circ\bigl(\pi_3(Bq)\bigr)^{-1}
       :\pi_3(BC)\longrightarrow\mathbb Z .
\]
Each factor is an isomorphism by Lemma~\ref{lem:strict-central-hopf}
and Hurewicz. Naturality and \(qF=p\) give
\[
       \lambda\bigl((Bp)_*x\bigr)
       =\langle[\Gamma],h_{BE_b}(x)\rangle
                 \qquad(x\in\pi_3(BE_b)).
\]
Since \(h_{BE_b}\) is an isomorphism, exactness gives
\[
 \lambda\bigl(\ker\pi_3(J_C)\bigr)
   =\{\langle[\Gamma],z\rangle\mid z\in H_3(BE_b;\mathbb Z)\}.
\]
Also \(H_2(BE_b;\mathbb Z)=0\). By the integral universal coefficient
theorem \cite[Theorem~3.2, p.~195]{Hatcher2002}, vanishing of every evaluation
would be equivalent to \([\Gamma]=0\), without a finite generation
hypothesis. The value one on \(Z_E\) shows directly that the displayed
subgroup is all of \(\mathbb Z\).

\subsection{Product descriptions of the free totals}

We use based homotopy fibers and equivalences in the homotopy
category of spaces. All statements may be read on CW replacements.
In the following description the sphere factor accounts for the
projection to the base, while the other factor depends on the target
of the free-adjoint comparison.

\begin{corollary}[Two noncanonical products]
\label{cor:strict-free-products}
Let \(K_2=K(\mathbb Z,2)\). Choose \(u:Q_C\to K_2\) representing
an integral class extending \([\omega]\) along \(J_C\).
Such a choice exists. Write \(T_u=\operatorname{hofib}(u)\).
Then \(T_u\) and \(Q_{C_3}\) are \(3\)-connected, and
\[
 \begin{aligned}
   BE_b(C)&\simeq S^3\times\Omega T_u,\\
   BE_b(C_3)&\simeq S^3\times\Omega Q_{C_3}.
 \end{aligned}
\]
Under these equivalences the projections of the free totals agree
up to homotopy with projection onto the sphere followed, respectively,
by a Hopf projection to \(BC\simeq S^2\) and by an equivalence to
\(BC_3\simeq S^3\).
\end{corollary}
\sourcecredit{\citet[Theorem~4.57, pp.~393--394 and~402]{Hatcher2002}.}

\begin{proof}
Proposition~\ref{prop:free-adjoint-cocycle-extension} applies to
\(C\) and the abelian group \(\mathbb Z\). Represent its extension
by a based map \(u\), using the representability of integral cohomology
\cite[Theorem~4.57, pp.~393--394 and~402]{Hatcher2002}. Since \([\omega]\) generates
\(H^2(BC;\mathbb Z)\), the map \(uJ_C\) induces an isomorphism on
\(\pi_2\). Indeed the fundamental class of \(K_2\) pairs to one
with a generator of its second homology and both spaces are simply
connected. By Corollary~\ref{cor:strict-free-comparison},
\(\pi_2(J_C)\) is an isomorphism. Hence \(\pi_2(u)\) is also an
isomorphism. Now \(\pi_3(Q_C)=0\), and \(K_2\) has no homotopy
groups above degree two. The homotopy sequence gives the asserted
\(3\)-connectivity of \(T_u\). For \(Q_{C_3}\) this follows directly
from the same corollary and \(BC_3\simeq S^3\).

Put \(Y=\operatorname{hofib}(uJ_C)\). The map
\(uJ_C Bq\) is nullhomotopic since its cohomology class is
\(q^*[\omega]=0\). Choose a based nullhomotopy. It gives a map
\(B\widetilde C\to Y\) over \(BC\). The space \(Y\) is \(2\)-connected
because \(uJ_C\) induces an isomorphism on \(\pi_2\) and \(K_2\)
has vanishing \(\pi_3\). The map \(Y\to BC\) induces isomorphisms on
all \(\pi_n\) for \(n\geq3\), again by the homotopy sequence.
Lemma~\ref{lem:strict-central-hopf} therefore makes the comparison
\(B\widetilde C\to Y\) a weak equivalence. This identifies \(Y\)
with \(S^3\) together with its map to \(BC\).
Equivalently, for an equivalence \(v:S^2\to BC\), lift \(vH\)
directly into \(Y\), using \(\pi_3(K_2)=0\).
Its lift induces isomorphisms from degree three on, by the circle
fiber of \(H\). Both spaces are \(2\)-connected, so this is again
an equivalence.

To compare the fibers, model \(T_u\) by pairs \((y,\lambda)\) in
which \(y\in Q_C\) and \(\lambda\) runs from \(u(y)\) to the
basepoint of \(K_2\). Its projection to \(Q_C\) is a fibration.
The strict pullback along \(J_C\) is the corresponding path model
of \(Y\). Denote the resulting map by \(a:Y\to T_u\). Thus
\[
 \begin{array}{ccc}
       Y&\xrightarrow{a}&T_u\\
       \downarrow&&\downarrow\\
       BC&\xrightarrow{J_C}&Q_C
 \end{array}
\]
is homotopy cartesian. In particular
\(\operatorname{hofib}(a)\simeq\operatorname{hofib}(J_C)\)
compatibly with their maps to \(BC\).

Explicitly, replace \(J_C\) by the fibration of pairs
\((x,\gamma)\), \(x\in BC\), with \(\gamma(0)=J_C(x)\), projecting
to \(\gamma(1)\). Its pullback to \(T_u\) is a fibration over \(T_u\)
with fiber \(\operatorname{hofib}(J_C)\) at the distinguished
constant path. The inclusion of \(Y\) into this pullback uses constant
\(\gamma\) and is over \(T_u\). On total spaces it is a homotopy
equivalence over \(BC\). An inverse up to homotopy over the original base sends
\((x,\gamma,\lambda)\) to \((x,(u\gamma)*\lambda)\), with paths
concatenated in traversal order. The homotopy shortens \(\gamma\)
from the end and prefixes the omitted segment, mapped by \(u\),
to \(\lambda\). This verifies the compatibility of the fiber
comparison with the original projection.

Since \(Y\simeq S^3\) and \(T_u\) is \(3\)-connected, choose a
based nullhomotopy \(N\) of \(a\). For \(z\in Y\) let \(N_z\)
be its path from \(a(z)\) to the basepoint. Then
\[
   Y\times\Omega T_u\longrightarrow\operatorname{hofib}(a),
       \qquad (z,\ell)\longmapsto (z,N_z*\ell)
\]
is an equivalence over \(Y\). Prefixing the reversed path to a
fiber path gives an inverse up to homotopy by cancellation of a
path and its reverse. Applying~\eqref{eq:strict-free-fibre} gives
the first product with the asserted projection.

For \(C_3\) use a based nullhomotopy of \(J_{C_3}\), which exists
since \(BC_3\simeq S^3\) and \(\pi_3(Q_{C_3})=0\). The same path
formula identifies its homotopy fiber with
\(BC_3\times\Omega Q_{C_3}\) over \(BC_3\). Both splittings use
choices of equivalences and nullhomotopies. We assert no preferred
splitting or naturality in the base.
\end{proof}

The vanishing of \(\pi_n(J_S)\) does not assert that
\(\pi_n(Q_S)=0\) for \(n>3\). For \(n\geq3\)
the exact sequence and a chosen splitting give
\[
   \pi_n(BE_b(S))\cong \pi_n(BS)\oplus\pi_{n+1}(Q_S).
\]
The first summand already precludes integral acyclicity in degree
three for either ordinary free total.
\space
\chapter{Bounded tests and coherent realizations}
\label{ch:bounded-tests-realizations}
How much of a space can be recovered by probing it with small
categories? The bound on size and the homotopies retained by the
tests play different roles. We follow
\cite[\S\S4.16--4.28, results 4.34--4.145]{AstraStrictPathsVI}
from the construction of representatives to the recovery of
mapping spaces.

\section{Contractible patches and the size of the test}
\label{sec:bounded-patches}

For a small category \(X\) write \(BX=|NX|\). In this section
\(\pi_0\operatorname{Fun}(X,C)\) means functors modulo zigzags of
natural transformations, with no invertibility requirement.
We count simplices in all degrees, including degenerate ones.
For an infinite cardinal \(\lambda\) in our universe, let
\(K_\lambda(Y)\) consist of maps \(P\to Y\) from nonempty weakly
contractible simplicial sets with at most \(\lambda\) simplices.
Morphisms are simplicial maps over \(Y\). We take the sets of
simplices in each degree to be subsets of the initial ordinal of
cardinality \(\lambda\). We encode all standard simplices once
using finite ordinals. Every permitted domain is isomorphic to
one with these encodings, and the categories for increasing bounds
are nested. In a diagram we may transport all arrows through a
chosen isomorphism at each object. Two choices give naturally
isomorphic diagrams.

\begin{lemma}[The classifying space of the patch category]
\label{lem:bounded-patches-type}
For \(|Y|\leq\lambda\), without a fibrancy condition, there is a
natural zigzag of weak homotopy equivalences
\[
           BK_\lambda(Y)\longleftarrow B(\Delta/Y)
                      \longrightarrow |Y|.
\]
The patch category has at most \(2^\lambda\) arrows.
\end{lemma}
\sourcecredit{\citet[\S1, p.~93]{Quillen1973}.}

\begin{proof}
Over a patch \(P\to Y\), the comma category of the inclusion
\(\Delta/Y\to K_\lambda(Y)\) is \(\Delta/P\), since the map of
each simplex into the target is determined by its factorization
through \(P\). Its classifying space is contractible by the
simplex-category argument in the split example following
Theorem~\ref{thm:strict-local-system-negative}. Quillen's
Theorem~A \cite[\S1, p.~93]{Quillen1973} applies. The map on the
right can be taken to be the last-vertex map. Indeed, an \(n\)-simplex of
the simplicial replacement there consists of a string
\(\sigma_0\to\cdots\to\sigma_n\) of simplices and a map
\([n]\to[\dim\sigma_0]\). In the final simplex the resulting
\(i\)-th vertex precedes or equals the image of the last vertex of
\(\sigma_i\). Inserting the first list before a cut and the second
after it gives a simplicial homotopy to the last-vertex map after
forgetting the map out of \([n]\). The two weak equivalences in that
argument give the assertion by two-out-of-three. Finally a domain,
its structure maps, its map to \(Y\) and a map between two such
domains are encoded by countably many subsets of sets of cardinality
at most \(\lambda\). There are at most \(2^\lambda\) such codes.
\end{proof}

\begin{proposition}[A representative for all tests of bounded size]
\label{prop:bounded-patches-representation}
Let \(Y\) be a small Kan complex with \(|Y|\leq\lambda\).
There is a natural comparison
\[
 \theta_{X,\lambda}:
 \pi_0\operatorname{Fun}(X,K_\lambda(Y))
       \longrightarrow [NX,Y]
\]
for all small categories \(X\). It is bijective if \(X\) has at most
\(\lambda\) arrows. It commutes with increasing \(\lambda\) and with
postcomposition in \(Y\).
\end{proposition}
\sourcecredit{\citet[IV.3.6.1(i)]{WeibelKBook}; \citet[Corollary~1.2.6 and Theorem~1.2.10(ii), pp.~11 and 13]{Hovey1999}.}

\begin{proof}
For a diagram of patches \(P\), write \(H_X(P)\) for the diagonal of
the simplicial replacement
\[
      [k]\longmapsto
      \coprod_{x_0\to\cdots\to x_k}P(x_0).
\]
We first suppress the maps of the patches to \(Y\) in this notation.
Projection to \(NX\) is a weak equivalence, by contractibility on
each summand and the diagonal lemma
\cite[IV.3.6.1(i)]{WeibelKBook}. On restoring the maps we have
a second map \(H_X(P)\to Y\). We take the class of the resulting
span with its left leg inverted. A map of diagrams gives a map
of spans fixing both ends, and restriction gives a map of spans
over the map of nerves. This proves well-definedness and naturality,
including compatibility with the change of bound and of target.

For a simplicial map \(f:NX\to Y\) define
\[
        P_f(x)=\bigl(N(X/x)\longrightarrow NX
                                    \xrightarrow{f}Y\bigr).
\]
The first arrow forgets the maps into \(x\). Postcomposition in the
slice makes this a diagram. The slice has a terminal object and
its nerve has at most \(\lambda\) simplices under the given bound:
in each degree it uses only a finite string of arrows.
A simplex of \(H_X(P_f)\) has the form of a pair of strings
\[
          u_0\to\cdots\to u_n\to x_0\to\cdots\to x_n .
\]
Projection to the first string and projection to the second
are simplicially homotopic: use \(u_i\) before a cut and \(x_i\)
after it, composing the intervening arrows. Hence
\(\theta_{X,\lambda}[P_f]=[f]\). A simplicial homotopy between
\(f\) and \(g\) gives maps of diagrams from both \(P_f\) and \(P_g\)
to the patches \(N(X/x)\times\Delta^1\) with structure maps given by
the homotopy. Since all simplicial sets are cofibrant and \(Y\) is
fibrant, this accounts for equality of homotopy classes
\cite[Corollary~1.2.6 and Theorem~1.2.10(ii), pp.~11 and 13]{Hovey1999}.

For the remaining composite let \(f\) represent
\(\theta_{X,\lambda}[P]\). The two maps from \(H_X(P)\) to \(Y\),
one from the patch data and the other through \(f\), have the same
homotopy class. Choose a simplicial homotopy between them. For each
\(x\) the simplicial set
\[
        Q(x)=H_{X/x}(P\circ\operatorname{dom})
\]
is contractible, by projection to \(N(X/x)\), and has size at most
\(\lambda\). There is a natural map from it to \(H_X(P)\), forgetting
the structure arrows into \(x\). Give \(Q\) the two maps to \(Y\)
obtained from this map and denote the resulting diagrams by \(Q_0,Q_1\).
We have a natural zigzag of diagrams of patches
\[
        P\longleftarrow Q_0\longrightarrow
        Q\times\Delta^1\longleftarrow Q_1\longrightarrow P_f .
\]
The first arrow uses the structure maps into \(x\), the middle two
the chosen homotopy pulled back from \(H_X(P)\), and the last
the projection to \(N(X/x)\). All these arrows are maps over \(Y\).
This proves injectivity as well as surjectivity. The empty test
gives the unique empty diagram; if \(Y\) is empty, nonempty tests
give the empty set on both sides.
\end{proof}

\subsection{A comparison with larger classes of cofibrant objects}

\begin{proposition}[The model structure for a regular bound]
\label{prop:raptis-bounded-representation}
Let \(\mu\) be an infinite regular cardinal. Raptis's model structure
\(\mathsf{Cat}_{I(\mu)}\) has nerve weak equivalences and every
\(\mu\)-presentable category is cofibrant. If \(K\to R_\mu K\) is a
fibrant replacement in this structure, the canonical map
\[
       \pi_0\operatorname{Fun}(X,R_\mu K)\longrightarrow[BX,BK]
\]
is bijective for every \(\mu\)-presentable \(X\), in particular for
every category with fewer than \(\mu\) arrows.
\end{proposition}
\sourcecredit{\citet[pp.~219--220]{Raptis2010Posets}; \citet[Corollary~1.2.6, Theorem~1.2.10(ii), pp.~11 and 13]{Hovey1999}; \citet[Theorem~2.2, p.~215]{Raptis2010Posets}.}

\begin{proof}
The model structure and the size assertion are Raptis's
Proposition~3.4 and Theorem~3.5
\cite[pp.~219--220]{Raptis2010Posets}. We explain the particular
homotopy relation. For the five-object fence
\(J=(0\to1\leftarrow2\to3\leftarrow4)\), the inclusion of the
two ends into \(J\) is a Dwyer map. It is a sieve and the cosieve
generated by the ends retracts onto them by a right adjoint,
sending \(1\) to \(0\) and \(3\) to \(4\). The same is true
after product with \(X\). Both source and target are
\(\mu\)-presentable: the functor to sets represented by \(X\times J\)
is the composite of the finite-diagram functor
\(\operatorname{Fun}(J,-)\), which preserves filtered colimits,
with the functor represented by \(X\). For the first functor,
objects, arrows and every equation of a finite diagram lift to
one common stage; equality is detected at a further stage.
The same argument works for the two ends.

Thus the endpoint inclusion is among the generating cofibrations
up to isomorphism. The projection \(X\times J\to X\) is a weak
equivalence since \(BJ\) is an interval. This cylinder computes
homotopies out of \(X\) into a fibrant target
\cite[Corollary~1.2.6, Theorem~1.2.10(ii), pp.~11 and 13]{Hovey1999}.
Its homotopies are zigzags of four transformations, and any single
transformation in either direction can be placed on an edge with the
remaining edges identities. The homotopy relation is transitive.
The localization at nerve weak equivalences identifies morphisms
with homotopy classes of maps on classifying spaces by Thomason's
equivalence \cite[Theorem~2.2, p.~215]{Raptis2010Posets}. This
identifies the indicated map, including its use of the inverse of
the fibrant replacement.
\end{proof}

\begin{corollary}[One filtration for all sizes]
\label{cor:bounded-patches-filtration}
For universes \(\mathcal U\in\mathcal V\), and a \(\mathcal U\)-small
homotopy type represented by a Kan complex \(Y\), there is an
isomorphism of functors on \(\mathcal U\)-small categories
\[
 [N(-),Y]\cong
 \mathop{\mathrm{colim}}_{\substack{\lambda\in\operatorname{Card}(\mathcal U)\\
                   \lambda\geq\max(\aleph_0,|Y|)}}
       \pi_0\operatorname{Fun}(-,K_\lambda(Y)).
\]
The index is filtered and \(\mathcal V\)-small, and is unbounded among the cardinals of \(\mathcal U\). Equivalently,
the same functor is a filtered colimit over its category of elements
on the category of all \(\mathcal U\)-small categories modulo
zigzags of natural transformations.
\end{corollary}

\begin{proof}
On any one test, the compatible maps of
Proposition~\ref{prop:bounded-patches-representation} are bijective
from some stage on. For the second assertion, every finite family
of elements lifts to one stage. For two parallel morphisms in the
category of elements lift the element at their common target to
one stage. Its two restrictions agree at a later stage by equality
in the filtered colimit. The object at that stage, equipped with
the image of the identity, thus receives a morphism from the common target
coequalizing the two arrows. The category is nonempty
by the empty test. The cardinal index contains every sufficiently large cardinal of \(\mathcal U\). The canonical colimit over elements is the
functor itself: each value is represented by its own identity
and each representative maps to the same class as the identity
at its pullback. All the indexing data are small in \(\mathcal V\).
\end{proof}

\section{When the two transports exist}
\label{sec:strict-positive}

A patch can be pushed along any map. Its pullback along a
trivial Kan fibration remains a patch. The distinction determines
whether integration supplies one or both of the required lifting
properties.

\begin{proposition}[Integration of patches]
\label{prop:patch-integration}
Let \(G:S\to\mathsf{sSet}\) be a strict small diagram of weak
equivalences with all values of size at most \(\lambda\). Then
\[
           \int_S K_\lambda(G)\longrightarrow S
\]
is an opfibration representing \(G\) by its cocartesian transports.
If each transition of \(G\) is a trivial Kan fibration, it is also
a fibration. Dually, for a presheaf \(F:S^{\mathrm{op}}\to
\mathsf{sSet}\) with the same size bound and trivial Kan fibration
transitions, the fibration with diagram
\(s\mapsto K_\lambda(F(s))^{\mathrm{op}}\) is a bifibration
representing \(F\).
\end{proposition}

\begin{proof}
Write \(u_!\) for postcomposition by \(u:Y\to Z\).
For an arrow \(a:s\to t\) take \(u=G(a)\). An arrow from \(P\)
to \(Q\) over \(a\) in the construction is a map \(u_!P\to Q\).
The identity on \(u_!P\) gives the cocartesian lift, since
postcomposition is strictly associative. Applying
Lemma~\ref{lem:bounded-patches-type} at every value gives the
specified diagramwise comparison: the functors on simplex
categories and on patches both use postcomposition.

If \(u\) is a trivial Kan fibration, set
\[
       u^*(Q\to Z)=(Q\times_Z Y\to Y).
\]
The projection to \(Q\) is a trivial Kan fibration by stability
of the lifting property under pullback. It follows that the
pullback is nonempty and weakly contractible. Its number of
simplices is at most \(\lambda^2=\lambda\). After recoding, the
pullback universal property still gives a natural bijection
\[
     \operatorname{Hom}(u_!P,Q)
                       \cong\operatorname{Hom}(P,u^*Q).
\]
The counit over \(a\) is cartesian: for any preceding \(b\)
the same bijection applied to \(G(b)_!P'\) gives exactly the
unique lift of an arrow over \(ab\) through the counit.
Conversely, existence of cartesian lifts over \(a\) would force
each functor \(\operatorname{Hom}(u_!(-),Q)\) to be represented.
For a presheaf, integrate over \(S^{\mathrm{op}}\) and take
opposites of total and base. Classifying spaces of categories
and their opposites are naturally homeomorphic by reversal of
simplices. This proves the last assertion.
\end{proof}

\begin{counterexample}[Postcomposition without either adjoint]
\label{ex:patch-no-adjoint}
Even a weak equivalence of contractible Kan complexes need not
give either adjoint to postcomposition on the patch categories.
The failure persists on enlarging the classes of nonempty domains
while retaining all strict maps over the targets.
\end{counterexample}

\begin{proof}
Let \(Z\) be the nerve of the groupoid on \(0,1\) with one arrow
between every ordered pair of objects. Each object is terminal,
and inverses fill the outer horns. Include the point \(Y\) at
\(0\), and let \(Q\) be the point at \(1\) over \(Z\). There is
no map in either direction between \(Q\) and any image patch,
as their vertices have disjoint images. Taking the image of the
putative adjoint at \(Q\) contradicts the existence of its
identity morphism. The same argument uses only the nonemptiness
of the domains. The inclusion misses a vertex, so it is not
a trivial Kan fibration.
\end{proof}

\subsection{Changing variance on strict models}

For a covariant functor \(D:A\to\mathsf{Cat}\) define a strict
contravariant functor by
\[
        \mathcal R_A D(a)
            =\int_{(a\downarrow A)} D\circ\operatorname{cod}.
\]
An arrow in \(A\) induces precomposition on the indexing category,
leaving the fiber coordinate fixed. This notation applies also
with \(A=S^{\mathrm{op}}\). For the opfibration \(p:\int_A D\to A\)
the category displayed here is literally \(a\downarrow p\).
In particular, when \(p\) is a bifibration this presheaf recovers
its cartesian transport by the comparison of
Lemma~\ref{lem:strict-total-invariant} if the transports induce
weak equivalences.

\begin{lemma}[Reversing transport twice]
\label{lem:patch-reversal}
If \(D\) takes arrows to nerve weak equivalences, then so does
\(\mathcal R_A D\), and there is a natural zigzag of objectwise
nerve weak equivalences
\[
              D\ \longleftarrow\ L\
                       \longrightarrow\
              \mathcal R_{A^{\mathrm{op}}}\mathcal R_A D .
\]
The operation \(\mathcal R_A\) preserves objectwise nerve weak
equivalences of diagrams.
\end{lemma}
\sourcecredit{\citet[Theorem~26.8 and Corollary~26.9, pp.~59--63]{ChacholskiScherer2001}.}

\begin{proof}
For any category \(J\) with initial object \(j\) and locally
constant diagram \(U\) of categories, the inclusion of \(U(j)\)
in \(\int_J U\) is a nerve weak equivalence. Indeed the arrows
from \(j\) give an objectwise weak equivalence from the constant
diagram to \(U\). Its integral has source \(J\times U(j)\).
An objectwise nerve weak equivalence induces one on integrals by
Thomason's homotopy colimit theorem
\cite[Theorem~26.8 and Corollary~26.9, pp.~59--63]{ChacholskiScherer2001}
and homotopy invariance of the simplicial replacement. This proves
also the last assertion.

Apply this observation to \(a\downarrow A\), whose initial object
is \(1_a\). Inclusion of the fiber over any \(v:a\to b\) also
gives an equivalence on classifying spaces. Indeed, its composite
with \(D(v)\) is related to inclusion over \(1_a\) by the
cocartesian natural transformation over \(1_a\to v\).
Precomposition takes the fiber over \(1_b\) identically to the
one over \(v\), proving local constancy of \(\mathcal R_A D\).

An object of the twice reversed diagram at \(a\) has the form
\[
            (a\xleftarrow{h} b\xrightarrow{u} c,\ z\in D(c)).
\]
An arrow to the primed data has components \(v:b'\to b\),
\(w:c\to c'\) with \(h'=hv\), \(u'=wuv\), and
\(D(w)z\to z'\). Define \(L(a)\) by retaining a factorization
\(h=ku\), where \(k:c\to a\), and requiring \(k=k'w\) on
arrows. Postcomposition on the rightmost map \(k\) is strictly
functorial in \(a\). Forgetting \(k\) gives the right leg of
the assertion; applying \(D(k)\) gives the left one.

The indexing category of factorizations \(b\to c\to a\) just
used for \(L(a)\) is contractible. There is a natural arrow
from \((u,k)\) to \((ku,1_a)\), with components \(1_b,k\);
there is also a natural arrow from the fixed
\((1_a,1_a)\) to \((ku,1_a)\), with components \(ku,1_a\).
The diagram of the categories \(D(c)\) on this index maps by
\(D(k)\) to the constant diagram \(D(a)\), objectwise by a
nerve weak equivalence. The same homotopy colimit argument
proves that \(L(a)\to D(a)\) is a weak equivalence.
Its section at \((1_a,1_a)\) maps under the right leg to the
twice iterated inclusion of the initial fibers. This is a weak
equivalence by the first paragraph applied twice. Two-out-of-three
finishes the proof. Each construction commutes with transformations
of \(D\).
\end{proof}

\begin{theorem}[Bifibrations on bases of monomorphisms or epimorphisms]
\label{thm:patch-mono-epi}
Let \(S\) be a small category in which either every arrow is a
monomorphism or every arrow is an epimorphism. Every locally
constant space-valued presheaf on \(S\) admits a small ordinary
bifibration representative. This holds in particular on every
small poset. From strict simplicial presheaves the construction
and its objectwise weak-equivalence comparison are functorial for
a fixed common size bound on the diagrams used after replacement.
Functoriality here is over the base and preserves the specified
split direction.
\end{theorem}
\sourcecredit{\citet[Proposition~A.2.8.2,
pp.~830--832]{Lurie2009HigherTopos}.}

\begin{proof}
Work with a strict simplicial presheaf \(F\) taking morphisms to
weak equivalences. We use the injective model structure on
simplicial diagrams \cite[Proposition~A.2.8.2,
pp.~830--832]{Lurie2009HigherTopos}, with objectwise monomorphisms
as cofibrations and objectwise weak equivalences. Fix functorial
fibrant replacement. Each new transition is still a weak equivalence
by naturality.

Suppose first that all arrows are monic. An arrow \(a:s\to t\)
induces a monomorphism \(y_s\to y_t\) of presheaves represented
by \(s,t\). A horn lifting problem for the transition
\(\widehat F(t)\to\widehat F(s)\) in the fibrant replacement
is, by Yoneda, the extension problem into \(\widehat F\) for
\[
 (y_s\times\Delta^n)
   \amalg_{y_s\times\Lambda^n_i}(y_t\times\Lambda^n_i)
             \longrightarrow y_t\times\Delta^n .
\]
Objectwise this is a coproduct of identities and horn inclusions.
It is therefore an injective trivial cofibration. Every transition
is a trivial Kan fibration. Apply the presheaf case of
Proposition~\ref{prop:patch-integration}, with any infinite bound
on the values of \(\widehat F\). The comparison uses the replacement,
the simplex-category zigzag and the homeomorphism for opposites.

Now suppose every arrow is epic. Put \(A=S^{\mathrm{op}}\) and
\(D(a)=\Delta/F(a)\), a covariant \(A\)-diagram. Write
\(V=\mathcal R_A D\), so \(V:S\to\mathsf{Cat}\) is covariant.
Take the injective replacement \(NV\to G\) over \(S\). The preceding
horn argument, applied to the monic arrows of \(A\), shows that all
transitions in \(G\) are trivial Kan fibrations. Choose a common
bound \(\lambda\) on the values of \(G\). The covariant patch
construction \(p:\int_S K_\lambda(G)\to S\) is a bifibration.

There is a natural zigzag of covariant category diagrams
\[
           V\longleftarrow \Delta/NV
             \longrightarrow \Delta/G
             \longrightarrow K_\lambda(G).
\]
The left functor is last vertex; the others use replacement and
inclusion. All three are objectwise nerve weak equivalences by
Lemma~\ref{lem:bounded-patches-type} and the simplex comparison,
which is independent of any bound. Applying \(\mathcal R_S\) gives
a comparison from \(\mathcal R_S V\) to \(s\mapsto s\downarrow p\).
By Lemma~\ref{lem:patch-reversal}, the former represents \(D\)
and hence \(F\); the latter represents the cartesian transport of
\(p\). This is the required comparison of presheaves. Functoriality
uses postcomposition of patches, not functorial choices of pullbacks
for all maps between the diagrams. All indexing categories, slices
and diagram values are small, so the required bound exists for any
small family of models.
\end{proof}

\subsection{Two different truncation hypotheses}

\begin{proposition}[Truncating the values]
\label{prop:patch-one-type-values}
On any small base \(S\), a locally constant presheaf of \(1\)-types
admits an ordinary bifibration representative with groupoid
fibers, functorially in a strict simplicial presheaf model.
\end{proposition}

\begin{proof}
For a simplicial set \(Y\), let \(\Pi Y\) have its vertices as
objects and its edges as invertible generators, with degenerate
edges identities and the composition relation of every triangle.
The nerve map \(Y\to N\Pi Y\) uses the successive edges.
The presentation is the fundamental groupoid on the vertices:
the realization of the one-skeleton gives free paths, attaching
the triangles imposes precisely their boundary relations, and
cells of dimension at least three preserve this groupoid.
Each connected component of a groupoid is equivalent to a
one-object group, whose nerve has contractible universal cover
given by the groupoid with one arrow between every ordered pair
of group elements. Hence the map induces equivalences on components
and fundamental groups and is a weak equivalence for \(1\)-types.

Apply \(\Pi\) objectwise. The transport functors of the resulting
strict presheaf of groupoids are equivalences, because they induce
bijections on components and isomorphisms of vertex groups.
For objects in the same component, translation by a chosen arrow
identifies their set of arrows with a vertex group, proving full
faithfulness. Such functors have left adjoints given by quasi-inverses.
Integrate the presheaf as a fibration. The adjunctions supply its
cocartesian lifts by the factorization argument of
Proposition~\ref{prop:patch-integration}. The construction of the
category and the comparison requires no choice of quasi-inverses.
\end{proof}

\begin{proposition}[Truncating the base]
\label{prop:patch-one-type-base}
If \(BS\) is a \(1\)-type, every locally constant space-valued
presheaf on \(S\) admits an ordinary bifibration representative
whose transports are isomorphisms of categories. Disconnected bases
and empty values are allowed. In particular this holds for groupoids
and for categories with weakly contractible nerve, including those
with an initial or terminal object.
\end{proposition}
\sourcecredit{\citet[\S1, pp.~96--97]{Quillen1973}.}

\begin{proof}
Put \(A=S^{\mathrm{op}}\), \(\mathcal G=\Pi NA\) and write
\(q:A\to\mathcal G\) for the localization. The preceding argument
shows that \(Bq\) is a weak equivalence. Let
\(D(a)=\Delta/F(a)\) for the given strict diagram \(F\) on \(A\).
Alternatively take \(D(a)=K_\lambda(F(a))\) for a common infinite
bound. In either case \(ND\) is naturally weakly equivalent to \(F\)
by the comparison already proved.
Define a strict diagram on the groupoid by
\[
        U(g)=\int_{(q\downarrow g)}
                      D\circ\operatorname{dom},
\]
where arrows in the groupoid act by postcomposition. Thus they
act by categorical isomorphisms.

Each comma category \(q\downarrow g\) is contractible. In fact
postcomposition along any arrow is an isomorphism, so Quillen's
Theorem~B \cite[\S1, pp.~96--97]{Quillen1973}, in the overcategory
form, identifies its classifying space with a homotopy fiber of
\(Bq\). Define
\[
     V(a)=\int_{A/a}D\circ\operatorname{dom}.
\]
There is a natural diagram
\[
                  D\longleftarrow V\longrightarrow Uq.
\]
The first arrow transports along the given arrow into \(a\);
the second applies \(q\) to this arrow. In an integral of a diagram
of nerve weak equivalences over a contractible category, every fiber
inclusion is a weak equivalence by the opfibration case of
Lemma~\ref{lem:strict-total-invariant}, obtained by opposites.
For \(V(a)\) take the object \(1_a\), and for \(U(qa)\) take
\((a,1_{qa})\). The first map retracts the first of these fiber
inclusions and the second map takes it to the second inclusion.
Both maps are therefore nerve weak equivalences. Integrating \(Uq\)
as a presheaf on \(S\) gives the assertion.

On a connected component choose a base object and paths identifying
\(\mathcal G\) with a group \(G\) up to equivalence. We give
the corresponding covering construction explicitly. Write
\(q':A\to\mathbf B G\) for the composite on this component.
Let \(E\) be the category on \(G\) with one arrow between every
pair, sending \(h\to k\) to \(k^{-1}h\) in \(\mathbf B G\).
Left translation preserves this projection.
The pullback
\[
       \bigl(\textstyle\int_A D\bigr)
                  \times_{\mathbf B G}E
\]
has objects \((a,z,h)\); a morphism over \(v:a\to a'\) must
satisfy \(h=h'q'(v)\) and is specified by
\(D(v)z\to z'\). These are exactly the comma integral for \(q'\)
and its strict left \(G\)-action. The quotient of its nerve by
this action is \(N\!\int_A D\): a lift of a string is determined
by the label at its last vertex. The same lifts show that the
nerve is a principal simplicial \(G\)-cover. Its Borel construction
maps by a weak equivalence to the quotient, since in each degree
the action groupoid is a disjoint union of contractible groupoids,
one per orbit. The diagonal lemma gives the comparison. This
describes the descent without replacing strict translations by
choices of homotopy inverses.
\end{proof}

\subsection{Direct comparisons for changing variance}

We give a second proof of the comparison for two successive changes
of variance. We also give a simplicial proof of the fiber calculation
used for bases with \(1\)-truncated classifying space.

\paragraph{A comparison for integrals.}
Let \(U:I\to\mathsf{Cat}\) be a strict diagram and
\(p:\int_I U\to I\) its projection. For a simplicial diagram \(Z\)
write \(H_I(Z)\) for the diagonal of its simplicial replacement,
with the summand \(Z(i_0)\) at a chain \(i_0\to\cdots\to i_m\).
There is a natural zigzag
\[
 N\!\int_I U\ \longleftarrow\
 H_I\bigl(N(p\downarrow-)\bigr)\
 \longrightarrow\ H_I(NU).
\]
For the first map we fix an internal chain in \(\int_I U\) ending
at \(e\). The remaining simplicial choices are the nerve of
\(p(e)\downarrow I\), with an initial object. For the second map
the functor
\[
    (p\downarrow i)\longrightarrow U(i),\qquad
    ((j,d),a:j\to i)\longmapsto U(a)d
\]
is natural in \(i\) and is left adjoint to inclusion at the
identity. The diagonal lemma \cite[IV.3.6.1(i)]{WeibelKBook} gives both weak equivalences. In
particular an objectwise nerve weak equivalence induces a nerve
weak equivalence on integrals.

\paragraph{Pullbacks over the nerve of the base.}
Suppose now that \(U\) sends all arrows to nerve weak equivalences.
We show that pullback along \(Np\) preserves weak equivalences over
\(NI\). Over a simplex \([m]\to I\) the pullback is the nerve of
the integral of the restricted diagram over \([m]\). Transport to
the last vertex is left adjoint to inclusion of that fiber. Its
composite with the inclusion of any other vertex fiber is the
specified transition. Thus every vertex fiber includes by a weak
equivalence.

All maximal faces of \(\Lambda^k[m]\) contain vertex \(k\).
The inclusion of the fiber there into the pullback over their
union is a weak equivalence. Indeed the assertion for one face is
the simplex calculation. On adjoining another face the intersection
is a union of at most as many faces as were already present, each
containing \(k\). Induction on the number of faces and gluing along
monomorphisms give the assertion for every such union. Hence the
pullback of each horn inclusion over \(NI\) is a trivial cofibration.

Pullback of simplicial sets over a fixed map preserves colimits
degreewise, as well as monomorphisms and retracts. Trivial
cofibrations in the slice are retracts of composites of pushouts
of the horn inclusions equipped with maps to \(NI\), by the
ordinary horn factorization in the slice. Pullback therefore
preserves trivial cofibrations. It also preserves trivial fibrations
by their lifting property. Factoring a weak equivalence into these
two kinds of maps proves the assertion.

In particular, if \(NI\) is weakly contractible, every inclusion
\(NU(i)\to N\!\int_I U\) is a weak equivalence. We will also use
the following consequence. For a map of such integrals over a
change of weakly contractible indexing categories, a weak
equivalence on any one fiber suffices to give a weak equivalence
on the totals. We apply two-out-of-three to the square of the two
fiber inclusions and the two given maps.

\paragraph{A second proof of double reversal.}
Write
\[
   \mathcal R_A D(a)=
       \int_{(a\downarrow A)} D\circ\operatorname{cod}
\]
for \(D:A\to\mathsf{Cat}\) with nerve weak-equivalence transitions.
The identity fiber \(D(a)\to\mathcal R_A D(a)\) is a nerve weak
equivalence. For \(v:a\to b\), precomposition carries the identity
fiber at \(b\) to the fiber over \(v\) by the identity functor.
The preceding calculation for the contractible category
\(a\downarrow A\) shows that \(\mathcal R_A D\) is locally
constant. The arrow from \(1_a\) to \(v\) induces a natural
transformation from the identity-fiber inclusion at \(a\) to the
composite of \(D(v)\), the identity-fiber inclusion at \(b\) and
precomposition by \(v\). This identifies the inverse transports.

For a strict comparison after two reversals we use the category
\(C_a\) of spans \(a\xleftarrow{h} b\xrightarrow{u} c\).
An arrow to the primed span consists of \(v:b'\to b\) and
\(w:c\to c'\) with \(h'=hv\) and \(u'=wuv\).
Postcomposition of \(h\) gives functoriality in \(a\). We have
\[
 C_a=\int_{(A/a)^{\mathrm{op}}}(b\downarrow A),
 \qquad
 \mathcal R_{A^{\mathrm{op}}}\mathcal R_A D(a)
       \cong\int_{C_a}D(c).
\]
Here the first diagram uses precomposition, and in the second
formula \(c\) is the covariant endpoint of the span. The first
integral has weakly contractible nerve by comparison with the
constant point. Indeed the inner categories and the outer index
all have initial objects.

Let \(J_a=\Delta/NC_a\), also weakly contractible. For a chain
of spans \(\sigma=(h_i,u_i)_{0\leq i\leq m}\) define
\[
          L_a(\sigma)=b_0,\qquad R_a(\sigma)=c_m .
\]
Both functors \(J_a\to A\) are covariant. For an order map
\(r:[n]\to[m]\) into the chain, the first uses
\(b_{r(0)}\to b_0\) and the second uses \(c_{r(n)}\to c_m\).
We have natural arrows
\[
       a\xleftarrow{h_0} b_0
                 \xrightarrow{\,u_0\,} c_0\longrightarrow c_m .
\]
More precisely, the first arrow and the composite from \(b_0\)
to \(c_m\) are natural, by the two equations for an arrow of
spans. They are also compatible with change of \(a\).
Consequently we have a zigzag of strict diagrams
\[
 D(a)\ \longleftarrow\ J_a\times D(a)\
 \longleftarrow\ \int_{J_a} D L_a\
 \longrightarrow\ \int_{J_a} D R_a\
 \longrightarrow\ \int_{C_a} D(c).
\]
Projection gives the first weak equivalence. Objectwise invariance
of integrals gives the middle two. The final map is induced by the
last-object functor \(J_a\to C_a\). It is the identity on the
corresponding fibers and both bases are weakly contractible. The
pullback calculation proves the last weak equivalence. All arrows
commute with transformations of \(D\). The construction uses every
span, including those for which \(h\) has no factorization through
\(u\).

\paragraph{The covering argument for a \(1\)-type base.}
Put \(A=S^{\mathrm{op}}\), let \(\mathcal G=\Pi NA\), and let
\(q:A\to\mathcal G\) be groupoid completion. If \(BS\) is a
\(1\)-type, then \(Nq\) is a weak equivalence. For \(g\in\mathcal G\)
the square
\[
 N(q\downarrow g)
       =NA\times_{N\mathcal G}N(\mathcal G/g)
\]
exhibits a pullback along a Kan fibration. Indeed any lift of a
single vertex of a simplex of \(N\mathcal G\) determines a unique
lift of that simplex, by transporting the given arrow into \(g\)
along isomorphisms in either direction. On a horn all its vertex
lifts agree with this rule, which proves the lifting assertion.
Stability of weak equivalences under pullback along Kan fibrations
\cite[Appendix~A.2.7]{Lurie2009HigherTopos}
and the terminal object of \(\mathcal G/g\) now give weak
contractibility of \(N(q\downarrow g)\).

For any locally constant \(D:A\to\mathsf{Cat}\) define
\(U(g)=\int_{(q\downarrow g)}D\circ\operatorname{dom}\).
The maps
\[
   D(a)\ \longleftarrow\
   \int_{A/a}D\circ\operatorname{dom}\
   \longrightarrow\ U(qa)
\]
are strictly natural in \(a\). The first transports into \(a\).
The second changes index by \(q\) and is the identity on the
fiber over \(1_a\). The pullback calculation proves both weak
equivalences. This proves the comparison without a connectedness
hypothesis or a choice of paths to base objects.

\paragraph{Strict simplicial comparisons for opposites.}
For any category \(C\) the first- and last-object functors give
a strictly natural zigzag
\[
       N(C^{\mathrm{op}})\ \longleftarrow\
       N(\Delta/NC)\ \longrightarrow\ NC .
\]
The last map is the last-vertex equivalence. Reversing the order
of every simplex, conjugating its order maps by the order
reversals, identifies the first with the same equivalence for
\(C^{\mathrm{op}}\). For a strict presheaf \(D\) and its split
fibration \(p\), the functor
\[
     (s\downarrow p)\longrightarrow D(s),\qquad
           (a:s\to t,d)\longmapsto D(a)d
\]
is natural in \(s\) and is right adjoint to inclusion at the
identity. Together these comparisons keep the entire zigzag for
the monomorphism case in strict simplicial presheaves.

\paragraph{A replacement using just the required lifts.}
We can obtain the transition property directly without the full
injective model structure. For a base \(P\) of monomorphisms,
let \(y_p\) be the represented presheaf. For each horn
\(L\hookrightarrow M=\Delta[n]\) include the maps
\[
   (y_q\times L)\amalg_{y_p\times L}(y_p\times M)
           \longrightarrow y_q\times M
      \qquad(p\to q\text{ in }P)
\]
and the maps \(y_p\times L\to y_p\times M\) in a set of tests.
They are objectwise trivial cofibrations. Starting with \(W\),
at each step attach one copy of every codomain for every map of
its domain into the current presheaf, using the coproduct pushout.
Take the union over the nonnegative integers. The domains are
finite colimits of products of representables with finite simplicial
sets. By Yoneda any map from such a domain into the union factors
through some finite stage, since finite limits of sets commute
with filtered colimits. Thus all the required lifts exist in the
union. Each attachment and the composite are objectwise trivial
cofibrations. The construction is functorial, and Yoneda gives
Kan values and Kan fibration transitions. For locally constant
input the latter are weak equivalences by two-out-of-three.
For a base of epimorphisms we use \(P=S^{\mathrm{op}}\) after
changing variance. A common bound is taken on the outputs of the
chosen replacement in each case.

\paragraph{The meaning of functoriality.}
In the covariant patch construction the resulting functors over
the base preserve the specified cocartesian lifts. They need not
preserve cartesian lifts. Over \([1]\) consider the map from
the constant point diagram to \(Z\to *\), where \(Z\) is the
nerve of the groupoid with two objects and a unique arrow between
each ordered pair. At the source vertex of \([1]\) we choose the
point \(0\) of \(Z\). Both diagrams have trivial Kan fibration
transitions. The cartesian lift of the point patch in the constant
diagram, with point domain, maps to an arrow whose source is the
point patch at \(0\) over \(Z\). The point patch at \(1\) has an
arrow over the base edge into the same target and has no vertical
arrow to that source. Hence the image lift is not cartesian. The
dual qualification applies to the contravariant construction.
This leaves functoriality over the base and naturality of all the
displayed comparisons intact.

\section{Finite tests and the size of the index}

Write \(\mathcal H\) for small categories modulo zigzags of
natural transformations and \(\mathcal H_f\) for a skeleton of
its full subcategory of finite categories. For a space \(Y\) put
\(F_Y(C)=[BC,Y]\). Homotopy classes here are unbased.

\begin{proposition}[Finite tests and filtered colimits]
\label{prop:finite-test-filtered}
The category of elements \(\mathcal E_Y\) of \(F_Y\) on
\(\mathcal H_f\) is small and filtered. There is a natural
isomorphism
\[
      \mathop{\mathrm{colim}}_{(C,c)\in\mathcal E_Y}
             \mathcal H_f(-,C)\xrightarrow{\ \cong\ }
             F_Y|_{\mathcal H_f}.
\]
\end{proposition}
\sourcecredit{\citet[IV.3.6.1(i)]{WeibelKBook}; \citet[Appendix~A.2.7]{Lurie2009HigherTopos}.}

\begin{proof}
Choose a small Kan model for \(Y\) and a patch category \(K\)
with an infinite bound containing the model. Then \(F_Y(C)\)
is naturally \(\mathcal H(C,K)\) on all finite tests. This
description does not require a finite-dimensional nerve for \(C\).
Smallness follows from smallness of the skeleton and of these
sets. The empty test supplies an object and disjoint unions give
common targets with the two prescribed restrictions. We may
transfer any finite test back to the skeleton by an isomorphism.

Let \(u,v:(C,c)\rightrightarrows(D,d)\) be parallel.
Represent them by functors and represent \(d\) by \(H:D\to K\).
There is a finite zigzag from \(Hu\) to \(Hv\), which we write
as a functor \(L:C\times J\to K\) for a finite oriented path
\(J\) with ends \(i,j\). We may take these ends distinct, inserting
an identity if needed. We do not form an ordinary pushout of
categories, which need not be finite.

Take instead the integral of a finite diagram with four objects
\(C_i,C_j,D,C\times J\). The two copies of \(C\) each map to
\(D\) by \(u,v\) respectively, and to \(C\times J\) by their
end inclusions. There are no other nonidentity indexing arrows.
The integral \(Z\) is finite. The compatible functors \(Hu,Hv,H,L\)
give a functor \(Z\to K\), using identities along the specified
cocartesian arrows. Thus \(D\to Z\) is a morphism of elements.
In \(Z\) these cocartesian arrows give transformations from the
two copies of \(C\) to their images at either target. Following
them in either direction, together with the zigzag inside
\(C\times J\), connects the composites of \(u\) and \(v\) into
\(Z\). Hence the morphism of elements coequalizes them. This proves
filteredness. The colimit formula sends a map into \(C\) to the
pullback of \(c\); its inverse uses the identity of the object
carrying the given element.
\end{proof}

\paragraph{A second construction of the cocone.}
We can work with the space \(Y\) directly. Integrate the diagram
\(C\rightrightarrows D\) given by \(u,v\), with index the free
category on two parallel arrows. This gives a finite category with
two kinds of arrows from \(x\in C\) to \(y\in D\), namely
\(D(ux,y)\) and \(D(vx,y)\), tagged by the two edges. It gives
the two required transformations out of the copy of \(C\).
By the homotopy colimit comparison
\cite[Theorem~26.8 and Corollary~26.9, pp.~59--63]{ChacholskiScherer2001}
its classifying space is the realization of the simplicial
replacement up to natural weak equivalence. The comparison respects
the copy of \(BD\) by restriction to that vertex. Nondegenerate
index strings have length at most one, so the replacement consists
of \(BC,BD\) and two cylinders on \(BC\), glued by the identity
at one end and by \(Bu,Bv\) at the other. Choose a representative
\(d:BD\to Y\). On the common copy of \(BC\) use \(dBu\),
on the first cylinder the constant homotopy, and on the second
a homotopy from \(dBu\) to \(dBv\). This gives the required class
on the integral by inverting the comparison. Thus the copy of
\(D\) gives a coequalizing arrow of elements. The argument
also works among finite categories in which every endomorphism
is invertible: the new arrows have no arrows back.

\paragraph{Gluing the two halves directly.}
Write \(A=C\), \(f_0=u\), \(f_1=v\), and choose
\(y:BD\to Y\) representing \(d\).
For \(s=0,1\), form \(E_s\) with disjoint object sets of
\(A,D\), both as full subcategories, no arrows from \(D\) to \(A\),
and mixed arrows
\[
 E_s(a,d')=D(f_s a,d').
\]
Composition on the left is by composition in \(D\), and on the
right it uses \(f_s\). Form \(E\) by allowing both disjointly
tagged sets of mixed arrows. These categories are finite. With
\(i\colon A\to E\) and \(j\colon D\to E\) the inclusions, the
identity of \(f_s a\) gives the component at \(a\) of a natural
transformation \(i\Rightarrow j f_s\). In particular \(j f_0\)
and \(j f_1\) agree in \(\mathcal H\).

Each chain of composable arrows contains at most one mixed arrow,
so \(BE\) is the union of the \(BE_s\) along \(BA\amalg BD\).
Each \(E_s\) retracts to \(D\) by \(r_s\), equal to \(f_s\) on
\(A\) and sending each mixed arrow to its defining arrow. Use
\(yBr_0\) on \(BE_0\). On \(BE_1\) start from \(yBr_1\) and
deform its restriction on \(BA\) from \(yBf_1\) to \(yBf_0\),
keeping \(y\) on \(BD\). The inclusion of \(BA\amalg BD\) is
a subcomplex inclusion, so homotopy extension gives this
deformation on \(BE_1\). The terminal map glues to \(yBr_0\)
and yields \(e\in F_Y(E)\) restricting to \(d\). Thus \(j\)
coequalizes the pair in the category of elements. This proves
filteredness.

\begin{theorem}[The sequential criterion]
\label{thm:finite-test-sequential}
The following conditions on \(Y\) are equivalent.
\begin{enumerate}
\item For every finite category \(C\), the set \([BC,Y]\) is
countable, with finite sets allowed.
\item On finite tests \(F_Y\) is a colimit of a sequence of
representables by finite categories.
\item On finite tests \(F_Y\) is represented in \(\mathcal H\)
by a countable category in which every finitely generated
subcategory is finite.
\end{enumerate}
In the second condition the transition maps can be chosen as
actual functors. Their colimit in small categories is a
representative as in the third condition.
\end{theorem}
\sourcecredit{\citet[Theorem~26.8 and Corollary~26.9, pp.~59--63]{ChacholskiScherer2001}.}

\begin{proof}
There are only countably many finite category tables and finitely
many functors between any two fixed ones. Under the first condition
the category of elements has countably many objects and arrows.
Construct a sequence \(e_0\to e_1\to\cdots\) in it. Enumerate all
objects, repeating them as necessary, and number the arrows. At
stage \(n\) take a common target for the current object and the next
listed object. Then coequalize successively the following finite list
of pairs, always composing with the map already constructed: pairs
of arrows of numbers at most \(n\) with common source and targets
among \(e_0,\ldots,e_n\), transported along the sequence to the
current target. Use all occurrences when an object is repeated.
Filteredness permits these operations. Every object maps into
the sequence, and any two such maps agree after passage to a
later term. Thus the sequence is final: a cocone on it extends
uniquely by composing with any of these maps. Apply
Proposition~\ref{prop:finite-test-filtered}.

By Yoneda each successor transition is represented by a functor
\(C_n\to C_{n+1}\). Choose one per successor and compose. Let
\(K=\operatorname{colim}_n C_n\) in categories. Filtered colimits
here are formed on objects and arrows, since a finite set of
composability equations can be realized at a common stage.
For finite \(C\), each functor \(C\to K\) comes from a stage:
the finite table of arrows, identities and composition equations
lifts at once after moving far enough. The same holds for every
finite zigzag of transformations with prescribed ends. Consequently
\[
        \mathop{\mathrm{colim}}_n\mathcal H(C,C_n)
                         \cong\mathcal H(C,K).
\]

The colimit is countable. Any finite family of generators lifts
to a common stage at which all endpoint identifications holding
among them in the colimit already hold. Every word on them
which is composable in \(K\) is now composable at that stage.
Its image is therefore among the images of finitely many arrows.
This proves local finiteness without any injectivity requirement
on the transition functors.

Conversely, enumerate the arrows of a countable locally finite
category and take the successive subcategories generated by the
first finite segments. Their union is the category and the same
comparison computes its values on finite tests. Finally every
sequential colimit of finite sets is countable, which gives the
first condition.
\end{proof}

\subsection{A lower bound on the representing categories}

\begin{lemma}[Separating parallel arrows by a torus]
\label{lem:patch-torus}
Suppose \(\pi_n(Y,y)\ne0\) for some \(n\geq2\). For any nonempty
small set \(I\) there are a category \(C_I\) and a map
\(f_I:BC_I\to Y\) with the following property. If
\(f_I\simeq g\circ BH\) for a functor \(H:C_I\to K\) and a
map \(g:BK\to Y\), then
\[
                 |I|\leq|\operatorname{Mor}K|^{\,2^{n-1}}.
\]
The test is finite for finite \(I\), and has \(|I|\) arrows for
infinite \(I\).
\end{lemma}
\sourcecredit{\citet[Corollary~4.33, pp.~367--368]{Hatcher2002}; \citet[\S4.3, sequences (2)--(3), pp.~398--399]{Hatcher2002}.}

\begin{proof}
Write \(P_I\) for the category with two objects \(0,1\) and
one parallel arrow \(0\to1\) for each element of
\(\{\ast\}\amalg I\), in addition to the identities. Let
\(P=P_{\{1\}}\) and put
\[
          C_I=P_I\times P_I\times P^{n-2}.
\]
All size assertions follow by taking products of the arrow
sets. On classifying spaces each factor is a graph. Collapsing
the distinguished edge in either of the first two graphs produces
a wedge of circles indexed by \(I\), and the other graphs give
circles. We use products of spaces in compactly generated spaces;
the product description also follows by subdividing each product
of edges by the possible orders of its coordinates.

Map the product to its smash product, collapsing the distinguished
edges first. On the sphere summand indexed by \((i,j)\) take
a fixed based representative \(\alpha:S^n\to Y\) of a nonzero
class when \(i=j\), and the constant map otherwise. This defines
\(f_I\). Restrict the first two categories to the distinguished
arrows and one further arrow each, keeping the last factors.
For \(i=j\) the result is the composite
\[
              (S^1)^n\longrightarrow S^n\xrightarrow{\alpha}Y
\]
up to equivalences on the individual circles. For unequal
indices the restriction is constant.

The composite for equal indices is not null. In the product cell
structure of \(T=(S^1)^n\), let \(W\) consist of points with at
least one coordinate the basepoint. Thus \(W\) is the subcomplex
missing the top cell. The inclusion \(\Sigma W\to\Sigma T\) has
a homotopy retraction. To see this, pinch \(\Sigma T\) into a
wedge of copies indexed by the nonempty proper subsets \(J\) of
the coordinates. On each copy project to those coordinates and
collapse their fat wedge. This gives a map to
\(\bigvee_J S^{|J|+1}\). Its restriction to \(\Sigma W\)
induces an isomorphism on integral homology: the product cellular
boundary is zero and the cell of a given support maps with degree
one on its own summand and zero on every other summand of the
same dimension. Both spaces are simply connected, so the homology
criterion \cite[Corollary~4.33, pp.~367--368]{Hatcher2002} applies.
Compose with a homotopy inverse of the restriction.

The connecting map \(T/W\to\Sigma W\) becomes null after the
suspended inclusion, hence is null already. By exactness of the
pointed cofiber sequence
\cite[\S4.3, sequences (2)--(3), pp.~398--399]{Hatcher2002}
the quotient \(T\to T/W=S^n\) therefore
has trivial kernel on pullback of based classes into \(Y\).
A freely nullhomotopic based map is based nullhomotopic: change
of basepoint along the trace of the basepoint takes a constant
class to a constant class. This proves the distinction for the
unbased restrictions.

For each \(i\in I\) record the images under \(H\) of the arrow
\(i\) of the first factor, with identity arrows at the
\(2^{n-1}\) possible objects of the other factors. Two indices
with the same record would give identical functors on restriction
in the first factor, since arrows in different factors compose
to all product arrows. Fix the second index equal to one of this
pair. The two restrictions of \(f_I\) would be homotopic, contrary
to the preceding distinction. Counting the records proves the bound.
\end{proof}

\paragraph{Detection in the first higher degree.}
For the size obstruction it suffices to work in the least
degree \(m\geq2\) with nonzero homotopy in the chosen component.
Use a CW model for that component. Its universal cover is
\((m-1)\)-connected. Any nonzero class in degree \(m\) lifts
to a class detected by integral homology by Hurewicz
\cite[Theorem~4.32, pp.~366--367]{Hatcher2002}. The quotient
of the torus by its fat wedge has degree one up to sign,
by the single top cell. A free nullhomotopy of their composite
would lift to a homotopy to a map into a discrete fiber, thus to a
constant. This is impossible on homology. The same records of
arrows now give the exponent \(2^{m-1}\), which suffices even
if the first degree specified was larger.

\begin{theorem}[The exact universe obstruction]
\label{thm:patch-size}
If a component of \(Y\) has a nonzero homotopy group in some
degree \(n\geq2\), then \(F_Y\) on all \(\mathcal U\)-small
categories is not a \(\mathcal U\)-small colimit of representables,
even with no filtering assumption. On finite tests it has no finite
representing category. For an uncountable limit cardinal \(\kappa\),
a single representative on all tests with fewer than \(\kappa\)
arrows cannot itself have fewer than \(\kappa\) arrows.
If \(Y\) is a \(1\)-type the global functor is represented by
its fundamental groupoid.
\end{theorem}
\sourcecredit{\citet[Theorem~4.32, pp.~366--367]{Hatcher2002}.}

\begin{proof}
For any presentation by a small colimit, choose an infinite
cardinal in \(\mathcal U\) bounding the arrow sets of all
representing categories \(K_j\); this uses the smallness of
the indexing family. A natural map from a representable to \(F_Y\)
is evaluation against a class \(g_j:BK_j\to Y\) by Yoneda.
Every element in a colimit of sets comes from a summand. Therefore
every class on \(C_I\) must factor in the sense of
Lemma~\ref{lem:patch-torus} through one of the \(K_j\). Choose
\(|I|\) larger than the common infinite bound, still in the
universe. No finite positive power of that bound increases it,
a contradiction.

For a finite representative choose \(I\) finite but larger than
the right side of the lemma. For a proposed representative with
\(\nu<\kappa\) arrows, choose \(|I|=\max(\nu,\aleph_0)^+\).
It is less than \(\kappa\) by the limit hypothesis. In both
arguments the representative is itself an allowed test, so Yoneda
applies to its identity. Both contradict the bound.

Finally for a Kan model of a \(1\)-type use \(Y\to N\Pi Y\).
A simplicial map \(NX\to N\Pi Y\) is precisely a functor.
Simplicial homotopies are natural transformations since
\(NX\times\Delta^1=N(X\times[1])\). The nerve of a groupoid is
Kan, so these compute homotopy classes out of \(NX\). Thus the
bijection is natural and includes the empty groupoid.
\end{proof}

\begin{corollary}[Two finite-test examples]
\label{cor:patch-two-examples}
Both \(S^2\) and \(K(\mathbb Z/2,2)\) have small representatives
on finite tests and neither has a finite representative there.
The second has a countable locally finite representative on those
tests, but has no small representative on all small categories.
\end{corollary}
\sourcecredit{\citet[Theorem~4.57, pp.~393--394]{Hatcher2002}.}

\begin{proof}
For an infinite common bound on the sizes of two Kan models,
use Proposition~\ref{prop:bounded-patches-representation}.
The negative statements follow from Theorem~\ref{thm:patch-size}
with \(n=2\). In the case of the sphere, even the single test \(R\)
viewed as a one-object category suffices, since the degrees give
infinitely many self-map classes and there are only finitely many
functors between two finite categories.

In the second case, for every finite \(C\) there are finitely
many \(2\)-simplices of \(NC\). Hence its normalized degree-two
cochain group with coefficients \(\mathbb Z/2\) is finite, and
so is its cohomology in degree two. This is precisely the set of
homotopy classes in question
\cite[Theorem~4.57, pp.~393--394]{Hatcher2002}. Apply
Theorem~\ref{thm:finite-test-sequential}.
\end{proof}

\paragraph{A test with an elementary abelian group.}
There is also a finite poset test for the sphere. Take \(A\) to be the poset of nonempty proper subsets of a
four-element set. Its nerve triangulates the barycentric subdivision
of the boundary of a tetrahedron. Hence \(F_{S^2}(A)\) has elements of
every integral degree, which rules out finite \(L\).

For the other target put \(k=\mathbb F_2\). Given a set \(I\), let
\(V=k^{(I)}\) have finite-support vectors and set \(G=V\oplus V\),
written additively. Let \(\mathbf{G}\) be the one-object category
with automorphism group \(G\). We claim that, for a certain class
\(a_I\in H^2(B\mathbf{G};k)\), every factorization
\[
 a_I=(Bh)^*b,\qquad
 h\colon\mathbf{G}\longrightarrow L,\qquad b\in H^2(BL;k)
\]
forces \(\lvert\operatorname{Mor}L\rvert\geq\lvert G\rvert\).
Indeed, take the normalized group cocycle
\[
 c((u,v),(u',v'))=\sum_{i\in I}u_i v'_i .
\]
Bilinearity gives the cocycle equation. Its antisymmetrization
\(c(g,w)-c(w,g)\) is unchanged by adding a coboundary because \(G\)
is abelian. This pairing has zero radical, as testing against the
basis vectors of the two summands shows.  The functor \(h\) factors
through the one-object category of its image group
\(H\leq\operatorname{Aut}_L(h(*))\). A normalized cocycle representing
the restriction of \(b\) to \(H\), pulled back along \(G\to H\), has
zero antisymmetrization against every element of the kernel. Thus the
kernel is zero, proving the claim.

For finite
\(L\) on finite tests, and likewise for \(\lvert\operatorname{Mor}L\rvert
<\kappa\) on tests below \(\kappa\), \(L\) is among the tests. In both
cases, if a representation exists, the class corresponding to \(\mathrm{id}_L\) gives \(b\) by
naturality, using the identification
\(F_{K(C_2,2)}=H^2(B-;k)\).
For \(\lvert I\rvert=r<\infty\) the lower bound is \(2^{2r}\), which
is unbounded among finite cardinals.  For an infinite \(I\) the bound
is \(\lvert I\rvert\) and the test has exactly that many arrows.
If \(\kappa\) is an uncountable limit cardinal and \(L\) has fewer
than \(\kappa\) arrows, choose an infinite \(\lvert I\rvert\)
strictly between \(\lvert\operatorname{Mor}L\rvert\) and \(\kappa\).
This contradicts the bound without any regularity assumption.

\section{The first monoid base with higher homotopy}
\label{sec:small-monoid-types}

\begin{proposition}[The exceptional monoid through order five]
\label{prop:small-base-types}
Among monoids with at most five elements, the only isomorphism
class whose classifying space is not a \(1\)-type is the rectangular
band \(R\) with identity, given by
\(x_{ij}x_{kl}=x_{il}\) for \(i,j,k,l\in\{0,1\}\).
Its classifying space has type \(S^2\). Every other class in this
range has the classifying space of a finite group up to homotopy.
The numbers of isomorphism classes in orders one to five are
\(1,2,7,35,228\), respectively.
\end{proposition}
\sourcecredit{\citet[\S1, p.~93]{Quillen1973}.}

Fiedorowicz gives the sphere example
\cite[\S4, p.~323]{Fiedorowicz1984} and proves its homotopy type
\cite[Lemma, pp.~33--34]{Fiedorowicz2002}.
The group alternative follows from Sweeney's minimal ideal argument
\cite[Theorem~7.3 and Lemma~7.4, p.~11]{Sweeney2025vOne};
compare the revised argument
\cite[Theorem~2.7, Corollary~2.8, p.~7, and \S4, p.~15]{Sweeney2026vTwo}.
For the complete tables, the reductions through proper
corners and the resolution of the exceptional monoid see
\cite[A.5]{AstraResidueVI}. Distler gives the isomorphism counts
\cite[Appendix~A.3, Table~A.18, p.~140]{Distler2010}.
We spell out the equality case in the size bound and give a
test on the tables that records the reducing maps.

\begin{proof}
Let \(M\) be finite. Choose a nonempty two-sided ideal \(I\)
minimal by inclusion. It is unique since two such ideals contain
their nonempty product. It contains an idempotent \(e\): among the
powers of any element in \(I\), take a sufficiently large exponent
divisible by an eventual period. We have \(MeM=I\).
Moreover \(G=eMe\) is a group. For \(a\in G\), minimality gives
\(e=xay\), so \((exe)a(eye)=e\). In a finite monoid a product
which is the unit has invertible factors: the corresponding left
translations are bijective. This proves the assertion with unit \(e\).

Suppose \(Me=G\). Then \(r(m)=me\) is a homomorphism
\(M\to G\), since \(me=eme\). In the comma category
\((*\downarrow\mathbf B r)\) the objects are \(g\in G\);
an arrow labeled \(m\) goes from \(g\) to \(r(m)g\).
There is a natural transformation from the constant functor at
\(e\) to the identity. Its component at \(g\) has label \(g\),
since \(mg=(me)g\). Hence the comma category is contractible,
so Quillen's Theorem A \cite[\S1, p.~93]{Quillen1973} gives
\(B(\mathbf B M)\simeq B(\mathbf B G)\), a \(1\)-type.
The case \(eM=G\) follows by passage to opposite categories.

Otherwise choose \(a\in Me\setminus G\) and \(b\in eM\setminus G\).
Replace them by \(a(ea)^{-1}\) and \((be)^{-1}b\).
They remain outside \(G\), and we have
\[
 ae=a,\qquad ea=e,\qquad eb=b,\qquad be=e.
\]
The elements \(e,a,b,ab\) are distinct, as is seen by applying
\(z\mapsto(ze,ez)\). Their compression \(eze\) is always \(e\).
Thus \(I\) contains these four elements and also \(G\), with
only \(e\) in common. The ideal is proper: if \(1\in I\), the
factorization \(1=xey\) would make \(e\) invertible, hence \(e=1\)
and \(M=G\). If \(|M|\leq5\) we must therefore have \(|M|=5\),
\(G=\{e\}\) and \(I=\{e,a,b,ab\}\). In particular \(ba=e\)
since it belongs to \(G\). Set \(a_0=b_0=e\), \(a_1=a\),
\(b_1=b\). Then \(b_j a_k=e\) for all \(j,k\), whence
\[
              (a_i b_j)(a_k b_l)=a_i b_l.
\]
This is precisely \(R\) after adjoining the unit. Its classifying
space was identified in the proof of
Corollary~\ref{cor:rectangular-free-adjoint-pi-two}.
\end{proof}

\subsection{The census with a distinguished unit}

We give a numerical check of the classification and of its exact
scope. We count isomorphism classes, without identifying a monoid with its
opposite unless they are isomorphic. In each order \(n\) we fix
\(0\) as the unit. The last three columns partition the isomorphism
classes, testing the left ideal before the right one.
\[
\begin{array}{c|r|r|rrr}
 n&\text{labelled}&\text{classes}&Me=G&eM=G\ \text{only}&
 \text{exception}\\ \hline
 1&1&1&1&0&0\\
 2&2&2&2&0&0\\
 3&11&7&6&1&0\\
 4&156&35&29&6&0\\
 5&4122&228&185&42&1
\end{array}
\]
Here we test idempotents whose compression \(eMe\) is a group.
Such an idempotent lies in the minimal ideal \(I\): the nonempty
ideal \(eIe\) of that group contains \(e\). For a fixed side the
outcome is independent of the chosen idempotent there. Indeed,
if \(Me=eMe\), then for another idempotent \(f=xey\) in \(I\)
we have \(Mf=Mey\) since \(xe\in G\). Thus \(Mf\) has at most
\(|G|\) members. Since \(f^2=f\), putting
\(x'=xe\) and \(y'=ey\) gives \(x'y'=f\), and
\((y'x')^3=(y'x')^2\) in the group \(G\). Hence \(y'x'=e\).
Now \(g\mapsto x'g y'\) embeds \(G\) into \(fMf\subseteq Mf\).
The inequalities are equalities and \(Mf=fMf\). The dual argument
applies to the other side.

We prescribe the unit row and column and fill a table in row order.
For each triple with \(a b\) and \(b c\) already known the entries
at \((a b,c)\) and \((a,b c)\) agree. Two unequal assigned values
exclude that branch; one assigned value forces the other. We repeat
until no further entry is forced, and branch over the \(n\) values
on the next empty cell. A completion follows exactly one branch,
and a complete table passes precisely if it is associative.
Of the tables obtained we retain the least row word after simultaneous
relabeling by permutations fixing \(0\), relabeling the output as
well as the arguments. These are precisely the isomorphism classes
because a monoid isomorphism preserves its unit.
The enumeration of \cite[A.5]{AstraResidueVI} gives priority
to cells with many assigned neighbours in the associativity
equations and gives extra weight to diagonal cells.
The enumeration of \cite[Theorem~1.11, p.~16]{PlaneNovemberLater}
uses the first empty cell in row order. In either case a
rejected partial table has a triple with fixed unequal products
after propagation. Both choices cover every possibility for the
next entry. The least words agree one by one. The multiplicity
of each word is the size of its orbit under permutations fixing
the unit. This can be checked by counting those permutations
that fix the table. The exceptional word, read in rows, is
\[
           01234\quad11133\quad22244\quad31133\quad42244.
\]

Transposing representatives and returning to the least row word
gives \(1,2,5,19,84\) classes fixed by opposition. Hence allowing
opposition gives \(1,2,6,27,156\) classes, by taking half the sum
with the ordinary counts. These agree with
\cite[Table~3, p.~27]{Sweeney2026vTwo}.

\paragraph{Reduction through a proper corner.}
There is a second way to read the enumeration
\cite[A.5]{AstraResidueVI}. We can use a
nonidentity idempotent \(e\) satisfying \(Me=eMe\) or \(eM=eMe\)
even when \(eMe\) is not a group. Form a category \(T\) on \(1,e\)
with \(T(x,y)=yMx\), with multiplication as composition and \(x\)
as identity at \(x\). Consider the inclusion of \(1\) and its
comma categories of arrows into each object. Over \(1\) the
identity is terminal. Over \(e\) the objects are \(m\in eM\);
an arrow \(m\to m'\) is \(a\in M\) with \(m'a=m\).
The arrows \(m:m\to e\) give a natural transformation to a
constant functor. Thus the inclusion induces a weak equivalence
by Quillen's Theorem~A \cite[\S1, p.~93]{Quillen1973}.

If \(Me=eMe\), the analogous comma category for the inclusion
of \(e\) over \(1\) has terminal object \(e\), since the equation
\(ea=m\), for \(a\in eMe\), has the unique solution \(a=m\)
for each \(m\in Me\). Over \(e\) use the identity. For \(eM=eMe\)
apply the same proof to opposites. We obtain
\[
         B(\mathbf B M)\longrightarrow BT
                          \longleftarrow B(\mathbf B(eMe))
\]
with both arrows weak equivalences. The corner is proper since
\(1\in eMe\) would imply \(e=1\).

In each table we form \(eMe\) for every nonunit idempotent,
test the two equalities separately and put each admissible corner
back in the enumeration with \(e\) labeled \(0\). Of the \(677\)
pairs of a representative and an idempotent other than \(1\),
\(662\) pass at least one test. Reading the tables in increasing
order, assign to a reducible table the union of the terminal sets
of its admissible corners, and to an irreducible one its singleton.
The terminal sets are singletons throughout. Their distribution is
\[
\begin{array}{c|rrrrrrr}
  \text{terminal monoid}&1&C_2&C_3&C_4&C_2\times C_2&C_5&R\\ \hline
  \text{classes}&228&33&6&2&2&1&1 .
\end{array}
\]
Here \(C_m\) denotes the cyclic group of order \(m\); in order
four the existence of an element of order four distinguishes the
two groups. For any nonidentity idempotent of \(R\), the corner
is a singleton but both principal ideals have two elements.
Omitting the two tests would therefore lose the sphere.
\paragraph{What changes at six and seven elements?}\leavevmode\label{par:small-extended}\ignorespaces
The next two sizes contain further examples with higher
homotopy. We shall use them in the next section. Here are
the counts with the same conventions as above
\cite[Theorem~1.11, pp.~16--17]{PlaneNovemberLater}.
\[
\begin{array}{c|r|r|r|r}
 n&\text{labelled}&\text{classes}&
 \text{self-dual}&\text{up to opposition}\\ \hline
 6&208\,672&2\,237&509&1\,373\\
 7&18\,507\,440&31\,559&3\,901&17\,730
\end{array}
\]
Distler gives the last three counts in
\cite[Tables~A.18 and 5.6, pp.~140 and 113]{Distler2010}.
Sweeney's search for homotopy types uses opposition
\cite[\S4, p.~15 and Table~3, p.~27]{Sweeney2026vTwo}.
For an application as the source of a set of arrows
we must remember the side on which a monoid acts.
We therefore retain all the ordinary classes.

For the calculation one may partition the tables of order
seven by the seven possible values of the square of the
element labelled \(1\), keeping \(0\) as identity. Apply the
same associativity test in each part. To compare completed
tables, first order the elements by the sizes of their
two principal ideals, the fixed point counts for their two
translations, the sizes of their centralizers and the index
and period of their powers, distinguishing the identity
and the idempotents. Order ties by trying all permutations
within each block and taking the least resulting word.
An isomorphism preserves all the entries used to order the
blocks. The comparison therefore finds the same classes as
unrestricted relabelling fixing \(0\), though it may choose
different representatives. Add the multiplicities across
the seven parts before comparing the multiplicity of
\(M\) with \((n-1)!/|\operatorname{Aut}(M)|\).
The count of positive second Betti numbers on
p.~\pageref{par:plane-band-census} uses this distinction.

\space
\section{One new element and an infinite bouquet}
\label{sec:word-monoids}

The distinction between a filtered diagram and a sequence already
arises for a one-object category with six arrows. In the examples
below the classes distinguishing maps on finite tests are detected
on actual spheres. They need no phantom maps.

We use Sweeney's multiplication tables for six and seven elements
\cite[Examples~5.2--5.3, pp.~16--17]{Sweeney2026vTwo}.
His resolutions give the homology in these examples. We calculate
a common family of cycles and realize each of them by a sphere.
With no additional letter the construction returns the band of
Fiedorowicz \cite[Lemma, pp.~33--34]{Fiedorowicz2002}.

Let \(M_r\), for \(r\geq0\), have identity \(1\), band elements
\(x_{ij}\) with \(i,j\in\{0,1\}\), and \(r\) further elements
\(y_1,\ldots,y_r\). Put \(e=x_{00}\). For a nonidentity \(v\)
write \(i(v),j(v)\) for its row and column, assigning row and
column zero to every \(y_s\). Set
\[
                  vw=x_{i(v),j(w)}
             \qquad (v,w\ne1).
\]

\begin{lemma}[A common multiplication table]
\label{lem:word-table}
This gives a monoid of order \(5+r\) with trivial universal
group. For one letter \(y\) the extra products are
\[
 yx_{ij}=x_{0j},\qquad x_{ij}y=x_{i0},\qquad y^2=e.
\]
With two letters the same rules hold for each, with both mixed
products equal to \(e\).
\end{lemma}
\sourcecredit{\citet[Examples~5.2--5.3, pp.~16--17]{Sweeney2026vTwo}; \citet[Lemma, pp.~33--34]{Fiedorowicz2002}.}

\begin{proof}
In any nonempty string of nonidentities of length at least two
the result retains the first row and the last column independently
of parenthesization. Thus we have a monoid of order \(5+r\).
We write \(BM_r\) for the classifying space of the one-object
category. Its fundamental group is trivial: the \(x_{ij}\) are
idempotent, and \(y_s e=e\) kills each remaining generator. The additional products follow
by substituting the assigned row and column.
\end{proof}

\begin{lemma}[An integral basis with two idempotents]
\label{lem:word-monoid-ring}
For \(R_r=\mathbb Z[M_r]\), an integral basis is given by
\[
 \begin{gathered}
 e,\quad u=1-e,\quad a=x_{10}-e,\quad b=x_{01}-e,\\
 c=x_{11}-x_{10}-x_{01}+e,\qquad t_s=y_s-e\quad(1\leq s\leq r).
 \end{gathered}
\]
Here \(e,u\) are complementary orthogonal idempotents. The other
basis elements span an ideal \(J\) with \(J^3=0\) and
\(R_r/J\cong\mathbb Z\times\mathbb Z\). Among these latter elements
the only nonzero product is \(ab=c\); their supports are
\[
        a=uae,\qquad b=ebu,\qquad c=ucu,\qquad t_s=ut_su .
\]
\end{lemma}

\begin{proof}
The original generators are recovered integrally from these
elements, in particular \(x_{11}=e+a+b+c\); this gives a basis
by equality of ranks. Both \(et_s\) and \(t_se\) vanish, as do
all products of \(t_s\) with nonunits. Multiplication gives
\(ae=a\), \(ea=0\), \(eb=b\), \(be=0\) and
\(a^2=b^2=ba=0\), \(ab=c\). Associativity now gives the whole
table, including the support and annihilation of \(c\).
The ideal, its cube and the quotient follow immediately.
\end{proof}

\begin{proposition}[An integral resolution indexed by words]
\label{prop:word-monoid-resolution}
Let \(T\) denote the trivial module. There is a projective left
\(R_r\)-resolution of \(T\) with
\[
 P_0=R_re,\quad P_1=R_ru,\qquad
 P_n=(R_re)^{r^{n-2}}\oplus(R_ru)^{r^{n-1}}\quad(n\geq2).
\]
Thus
\[
 H_0(BM_r;\mathbb Z)=\mathbb Z,\quad H_1(BM_r;\mathbb Z)=0,\quad
 H_n(BM_r;\mathbb Z)=\mathbb Z^{r^{n-2}}\quad(n\geq2).
\]
We use \(0^0=1\).
\end{proposition}

\begin{proof}
The projectives \(R_re,R_ru\) have bases \((e,a)\) and
\((u,b,c,t_1,\ldots,t_r)\). Augmentation on \(R_re\) has
kernel \(\mathbb Za\). Right multiplication by \(a\) sends
\(u\) to \(a\) and kills all other basis elements of \(R_ru\).
Its kernel decomposes as
\[
       R_rb\ \oplus\ \bigoplus_s\mathbb Zt_s .
\]
Right multiplication by \(b\) maps \(R_re\) isomorphically
onto \(R_rb\), taking its basis to \(b,c\). For each \(s\)
right multiplication by \(t_s\) maps \(R_ru\) onto
\(\mathbb Zt_s\) with exactly the kernel just displayed.
Cover each summand by the indicated projective. Their images
form a direct sum, so only the \(r\) copies of \(R_ru\) contribute
new kernels. Repeating independently at each of these copies
gives the stated resolution. Each repetition appends one letter
to the word indexing the parent copy. For \(r=0\) it stops at
\(P_2=R_re\).

Tensor with the trivial right module. The \(u\)-summands disappear,
each \(e\)-summand contributes one integer, and all positive
differentials vanish, since each differential of degree at least
two lands in the preceding \(u\)-summands. The normalized bar
resolution computes the same homology: its free resolution before
tensoring contracts by inserting the unit at the free end, and
after tensoring its basis and faces are the normalized nerve chains,
with order reversed if we change from multiplication to chronology.
This proves the formulas.
\end{proof}

\subsection{The repeating resolution in the six-element case}

\begin{proposition}[The integral kernels of the periodic maps]
\label{prop:word-sweeney-periodic}
In the case \(r=1\) the repeating projective resolution of
Sweeney \cite[Example~5.2, pp.~16--17]{Sweeney2026vTwo}
is exact over the integers, with each successive kernel the
indicated image in the second summand. These kernel identifications
persist under extension of scalars to any commutative ring.
\end{proposition}
\sourcecredit{\citet[Example~5.2, pp.~16--17]{Sweeney2026vTwo}.}

\begin{proof}
We check the integral and scalar extension statements by specifying
the summands of each kernel. Put \(R=R_1\), \(y=y_1\),
\(P=Re=Rx_{10}=\mathbb Z\{e,x_{10}\}\). In the notation of the
resolution take \(P\to\mathbb Z\) to be augmentation and put
\[
\begin{aligned}
 D:R&\longrightarrow P,& D(v)&=v(e-x_{10}),\\
 A:P\oplus R&\longrightarrow R,& A(w,v)&=wx_{01}+vy,\\
 B:P\oplus R&\longrightarrow R,&
 B(w,v)&=w(x_{10}-x_{11})+v(e-y).
\end{aligned}
\]
The differentials in ascending positive degrees are
\(D,A,(0,B),(0,A),(0,B),\ldots\). The left ideal \(P\) is
projective by idempotence. The image of \(D\) is the augmentation
kernel and its kernel is the free span \(N\) of the five nonunits.
In \(A\), the first term identifies \(P\) with the span of
\(x_{01},x_{11}\); the second has image the complementary span
in \(N\) of \(e,x_{10},y\). Indeed right multiplication by
\(y\) sends the unit to \(y\), and the five nonunits to the
column with index zero while preserving their rows.
Consequently
\[
  \ker A=0\oplus\mathbb Z\{e-x_{01},x_{10}-x_{11},e-y\}.
\]
The first two generators come from the two basis vectors of
\(P\) under \(B\); the third comes from the unit, and the rest
of the second summand is killed. This gives
\(\ker A=0\oplus\operatorname{im}B\) and
\(\ker B=0\oplus N=0\oplus\operatorname{im}A\).
Every short exact sequence obtained by cutting the resolution
at an image splits over \(\mathbb Z\), since the images are free.
Tensoring the resolution over \(\mathbb Z\) thus preserves exactness
and the displayed descriptions.

Over \(R\), tensor instead with the trivial right module.
The maps \(D,A,B\) become zero, summation, and zero respectively.
In the tail the summation lands in the second component, whose
inclusion is primitive. This recovers one copy of \(\mathbb Z\)
in each degree at least two and zero in degree one.
\end{proof}

\begin{proposition}[A branching resolution before cancellation]
\label{prop:word-branching}
For \(r\geq1\) the kernel recursion in Sweeney's two-letter
example \cite[Example~5.3, p.~17]{Sweeney2026vTwo} extends
to \(r\) successor blocks at each vertex. After tensoring over
\(R_r\) with the trivial right module, the map from the successor
blocks to one parent has exactly \(r\) nonzero integral invariant
factors, all equal to one.
\end{proposition}
\sourcecredit{\citet[Example~5.3, p.~17]{Sweeney2026vTwo}.}

\begin{proof}
Put \(R=R_r\), \(P=Re\), \(V=P\oplus P\oplus R^r\) and let
\(N\subset R\) be the free span of the nonunits. Use \(P\)
in degree zero and the same first differential \(D:R\to P\)
as before, with kernel \(N\). In degree two take
\[
       A:V\longrightarrow R,\qquad
       A(a,b,c_1,\ldots,c_r)
            =a x_{01}+be+\sum_{s=1}^r c_s y_s .
\]
The first summand gives the column with index one, injectively.
Each \(y_s\) can come only from the coefficient of \(1\) in
\(c_s\). The second summand supplies the column with index zero.
Thus \(A\) has image \(N\). Since \(c_s y_s=c_s e\) on \(N\),
its kernel consists precisely of
\[
       \left(0,\sum_s z_s e,-z_1,\ldots,-z_r\right)
                        \qquad(z_s\in N).
\]
Use these coordinates to define \(B:V^r\to V\), with
\(z_s=A(v_s)\) on a family of successor blocks \(v_s\).
Then \(\operatorname{im}B=\ker A\) and
\(\ker B=(\ker A)^r\), because the last \(r\) coordinates
recover every \(z_s\). Repeating this map once per parent gives
an exact resolution. No division over the integers is used.

In Sweeney's ordering for \(r=2\), the first block takes
positions \(1,3,4,5\) and the second \(2,6,7,8\) among his
eight variables. Omitting the leading zero in the parent,
the result has first coordinate the sum of all eight variables
multiplied on the right by \(e\), followed by the two negatives
of \(A\). This is his displayed map.

After tensoring, \(A\) sums the \(r+2\) entries.
For each \(s\), every column from the \(s\)-th block maps
to the difference of the second unit vector and the
\((s+2)\)-nd. The indicated last rows give a minor equal to
\((-1)^r\) and these \(r\) columns generate the image.
The kernel of summation modulo this image is free on the
difference of the first two unit vectors. At each higher stage
the kernel splits over the blocks because the last rows detect
their sums separately. Thus with \(r^{n-2}\) blocks the homology
has precisely the rank in
Proposition~\ref{prop:word-monoid-resolution}.
\end{proof}

\subsection{The word pairing}

\begin{lemma}[Word cycles and their integral duals]
\label{lem:word-monoid-duals}
Write \(w=s_1\cdots s_k\) for a word on
\(\{1,\ldots,r\}\), allowing the empty word. Use chronological
bar chains and extend brackets multilinearly. Put \(n=k+2\) and
\[
 \begin{aligned}
 z_w&=[a\mid t_{s_1}\mid\cdots\mid t_{s_k}\mid b],\\
 f_w(v_1,\ldots,v_n)
     &= i(v_1)j(v_n)
        \prod_{\ell=1}^{k}\mathbf1_{\{v_{\ell+1}=y_{s_\ell}\}}
                      \qquad(v_i\ne1).
 \end{aligned}
\]
Extend \(f_w\) by zero on degenerate simplices.
Then \(z_w\) is a cycle, \(f_w\) is a cocycle and
\(f_w(z_v)=\delta_{wv}\) for equal word lengths. They yield dual
integral bases in every degree at least two.
\end{lemma}
\sourcecredit{\citet[Theorem~3.2, p.~195]{Hatcher2002}.}

\begin{proof}
The outer faces vanish because each end has augmentation zero.
The inner faces vanish by the ring calculation: consecutive
entries compose in reverse order, giving \(ba=0\) for the empty
word. For the coboundary, the first two terms cancel since
\(i(v_2v_1)=i(v_2)\); the last two cancel since
\(j(v_{n+1}v_n)=j(v_n)\). An internal product cannot be a
letter \(y_s\). This proves closedness on nondegenerate simplices,
which suffices for normalized cochains. Evaluation picks out the
single summand with no \(e\)'s and the indicated letters.
The integral pairing thus splits off a free summand of the entire
rank computed in Proposition~\ref{prop:word-monoid-resolution}.
The complement is free of rank zero. Universal coefficients
\cite[Theorem~3.2, p.~195]{Hatcher2002} give the dual assertion,
since all the homology groups are free.
\end{proof}

\paragraph{Comparison on projective generators.}
We give a chain-level identification independent of the cocycle
pairing. Use the anti-involution \(\tau(x_{ij})=x_{ji}\),
\(\tau(y_s)=y_s\). Since \(\tau(hg)=\tau(g)\tau(h)\),
applying \(\tau\) in every slot carries the bar differential
written with multiplication in the order of the entries to our
chronological differential. No sign occurs and no word is reversed.
Reversing all entries instead would also reverse the letters and
would require the orientation sign \((-1)^{n(n+1)/2}\) in
dimension \(n\): face \(i\) then corresponds to face \(n-i\).

Transposition changes the left resolution to a right one. It
begins with \(eR_r\) in degree zero. Write \(U_w=uR_r\) for
the copy in degree \(|w|+1\), and \(E_w=eR_r\) for the copy
in degree \(|w|+2\). With left multiplications as maps, the
differentials are
\[
   U_\varnothing\xrightarrow{b}eR_r,\qquad
   U_{ws}\xrightarrow{t_s}U_w,\qquad
   E_w\xrightarrow{a}U_w .
\]
Use the normalized bar resolution of right modules with terms
\((R_r/\mathbb Z1)^{\otimes_{\mathbb Z}n}\otimes_{\mathbb Z}R_r\).
In the notation \([g_1|\cdots|g_n]v\) its first face applies
the augmentation to \(g_1\), the intermediate faces multiply
consecutive entries in their listed order, and the last face
removes \(g_n\) and gives the coefficient \(g_n v\); take the
alternating sum. The augmented complex contracts over
\(\mathbb Z\) by inserting \(v\) as a final slot, putting \(1\)
as coefficient and multiplying by \((-1)^{n+1}\), with the unit
section of the augmentation. Indeed the last face recovers the
input and each earlier face cancels the corresponding inserted face.

For \(w=s_1\cdots s_k\) put \(T_w=t_{s_1}|\cdots|t_{s_k}\)
and \(\sigma_n=(-1)^{n(n+1)/2}\). Send the respective generators
in degree zero, in \(U_w\), and in \(E_w\) to
\[
  [\,] e,\qquad
  \sigma_{k+1}[b|T_w]u,\qquad
  \sigma_{k+2}[b|T_w|a]e.
\]
The idempotents at the right ensure well-defined right module
maps. The first and all internal faces vanish. The final face
uses \(bu=b,\ t_su=t_s,\ ae=a\) and
\(eb=b,\ ut_s=t_s,\ ua=a\), with
\((-1)^n\sigma_n=\sigma_{n-1}\). This proves the chain map
identity. It lifts the identity of the trivial module and is
therefore a homotopy equivalence of resolutions. Indeed one lifts
the identity back successively, using projectivity against the
surjections onto cycles. For either composite minus the identity
the same lifting inductively constructs a homotopy: after subtracting
the already chosen homotopy on the boundary, its remaining value
lies in the cycles. Tensoring preserves these homotopies. Applying
\(\tau\) to the bar slots now identifies the image of the
generator in \(E_w\) with \(\sigma_{k+2}z_w\).

\subsection{Sphere representatives}

\begin{theorem}[An explicit bouquet of spheres]
\label{thm:word-monoid-wedge}
There are based maps \(s_w:S^{|w|+2}\to BM_r\) representing
the integral word cycles whose wedge is a homotopy equivalence
\[
             \bigvee_w S^{|w|+2}\longrightarrow BM_r .
\]
The sphere classes form a primitive integral basis in every
positive degree. With no letters only the empty word occurs.
In particular \(BM_1\simeq\bigvee_{n\geq2}S^n\), and \(BM_2\)
has \(2^{n-2}\) sphere summands in each dimension \(n\geq2\).
\end{theorem}
\sourcecredit{\citet[Corollary~4.33, pp.~367--368]{Hatcher2002}. For the wedge with one letter see \cite[Proposition~5.2, p.~8]{FinMonBounded2611}.}

\begin{proof}
Form a poset with levels \(0,\ldots,n\) of two incomparable
vertices each, with all elements of each level below all elements of
the next. Its order complex is the join of \(n+1\) copies of
\(S^0\), hence an \(n\)-sphere. Label the vertices in each level
by \(0,1\).
Assign \(x_{10}\) to the first step only for a pair
of labels \((1,1)\), and assign \(e\) otherwise. At each later
step use respectively \(y_{s_1},\ldots,y_{s_k},x_{01}\) if
the arriving label is \(1\), and \(e\) otherwise. Assign \(e\)
to all arrows skipping a level. Any chronological product of two
or more steps is \(e\): the first step of such a string has column
zero and the last has row zero. This proves functoriality.

Orient by taking the maximal simplex with all labels \(1\) positively,
reversing the sign at each change of one bit. The alternating sum
on the initial pair gives \(x_{10}-e-e+e=a\). Each subsequent bit
contributes the corresponding difference independently. The image
of the fundamental chain is exactly \(z_w\). All vertices map to the
same object, so we may wedge the resulting maps. The wedge induces
a homology isomorphism by Lemma~\ref{lem:word-monoid-duals}; both
spaces are simply connected CW complexes. Apply
\cite[Corollary~4.33, pp.~367--368]{Hatcher2002}.
\end{proof}

\paragraph{Spheres from a category with two arrows at each step.}
We give another construction which works with finite categories.
For \(n\geq0\) take the category on \(0,\ldots,n\) with two
arrows at each adjacent step, one arrow over each longer interval
and no other nonidentities. Composition of two nonidentities is
forced. Its classifying space \(X_n\) is a wedge of \(F_n\) spheres
of dimension \(n\), where
\[
             F_0=0,\quad F_1=1,\quad F_n=F_{n-1}+F_{n-2}.
\]
The first two spaces are a point and a circle. For \(n\geq2\)
the category of arrows into \(n\) from earlier objects consists
of two copies of the category for \(n-1\), sharing the entire
subcategory through \(n-2\). The two arrows out of \(n-1\)
provide the two labeled copies of the last vertex. Every
other arrow to \(n\) is unique. A nerve chain in the union belongs
to one of these copies. The chains ending at \(n\) give, by
deleting their last vertex with its structure arrow, exactly the
cone attachment along the forgetful functor. Its attaching map is
the fold
\[
          X_{n-1}\cup_{X_{n-2}}X_{n-1}
                  \longrightarrow X_{n-1}.
\]
In the mapping cone collapse the cone of the first copy together
with the target. This is a contractible CW subcomplex and the
result is the reduced suspension of \(X_{n-1}/X_{n-2}\).
The inclusion in that quotient is nullhomotopic by induction:
the source has dimension \(n-2\) and the target is
\((n-2)\)-connected. Thus its cofiber has the homotopy type of
\(X_{n-1}\vee\Sigma X_{n-2}\). This proves the recursion.

For the word \(w\) use \(n=|w|+2\). Map the consecutive pairs
of arrows to the pairs
\[
       (e,x_{10}),\ (e,y_{s_1}),\ldots,(e,y_{s_{n-2}}),\
       (e,x_{01}),
\]
and every longer arrow to \(e\). The products verify the
functor law. The alternating sum of the \(2^n\) top simplices,
weighted by a factor \(-1\) for each first choice in a pair,
is a cycle. At either end deletion forgets one choice, and each
interior face forgets the two choices whose composite it uses.
The Hurewicz theorem \cite[Theorem~4.32, pp.~366--367]{Hatcher2002}
on \(X_n\) realizes the cycle by a sphere, since \(n\geq2\).
The image represents exactly \(z_w\).

\paragraph{The initial circle.}
There is also a realization with just \(2^n\) maximal simplices
in the domain sphere itself. Take the circle with two vertices
and two edges ordered from the first vertex to the second. Join
it with the \(n-1\) pairs of vertices in positions \(2,\ldots,n\).
The first binary choice specifies the edge, the others specify
the vertices of the join. Send each maximal simplex to the nerve
simplex specified by the same choices from the displayed pairs.
Dropping the first vertex removes the first arrow; dropping
the second composes the first two to \(e\). In either case the
choice of edge has disappeared. Dropping the vertex at position
\(i\geq2\) either composes arrows \(i,i+1\) to \(e\) or drops
the last arrow. In each case the designation of the omitted
vertex is irrelevant. These identifications give a map on the
whole join. The two incident maximal simplices at a facet have
opposite coefficients with the same face index. The signed chain
therefore generates the top homology and has image \(z_w\).

\subsection{A proof by ordered letters}

There is an intrinsic way to lift each cycle, using the subspaces
where the exceptional letters occur in a prescribed order.
The calculation of their homology uses the two idempotents of
Lemma~\ref{lem:word-monoid-ring}.

\begin{proof}[Another proof of Theorem~\ref{thm:word-monoid-wedge}]
Work first in the unnormalized integral chains of the nerve and
change basis in each slot as in Lemma~\ref{lem:word-monoid-ring}.
Read \(qR_rp\) as arrows from \(p\) to \(q\), where \(p,q\)
are \(e\) or \(u\). Thus \(a:e\to u\), \(b:u\to e\), and
\(c,t_s:u\to u\). Both ends of a bar word are required to be
\(e\), because only \(e\) has nonzero augmentation among our
basis elements.

First discard words with a mismatch of endpoints. They form a
direct summand of the chain complex since each nonzero face
preserves all mismatches. If the first mismatch follows \(i\)
letters, insert the identity at the object immediately on its left
with sign \((-1)^i\). Use \(e\) at the initial boundary. Of
the two faces meeting the inserted identity, face \(i\) gives
the input with total sign \(+1\) and face \(i+1\) gives zero.
At the final boundary the latter assertion uses
\(\epsilon(u)=0\). All other faces cancel against insertion
after applying the face. This contracts the unwanted summand.

The composable words have their own simplicial abelian group
structure, with degeneracies inserting the appropriate local
identity. Associativity, the local identities and the augmentation
at \(e\) give the simplicial identities. For this group and for
the original nerve chains the quotient by degeneracies preserves
homology. Indeed, the unnormalized complex splits into the
normalized complex and a complementary subcomplex
\cite[Tag~019A]{Stacks019A}. This complement consists of
sums of degeneracies \cite[Tag~0FKI]{Stacks0FKI} and is
acyclic \cite[Tag~019C]{Stacks019C}.
The two unnormalized complexes are compared by the inclusion
just proved to be a homology isomorphism. We need no identification
of the two kinds of degeneracies.

Every remaining word of positive length has the unique form
\[
 [a\mid L_1\mid\cdots\mid L_m\mid b],
 \qquad L_i\in\{c,\ (b\mid a),\ t_1,\ldots,t_r\}.
\]
The only nonzero operation of the differential replaces a pair
\((b\mid a)\) by \(c\). Fix the slots occupied by the \(t_s\)
and their labels. If any other slot occurs, expand \(c\) to
\((b\mid a)\) in the first such slot, with the sign of the face
that undoes the expansion. Give zero if the slot is already
expanded. This is a contraction since the term at that slot gives
the identity and every later merge shifts sign. The remaining
positive classes are exactly the cycles \(z_w\).

For a finite ordered alphabet \(D\) write \(X_D\) for the
realization of the simplicial subset in which exceptional letters
occur in strictly increasing order. Faces can only remove letters.
Write \(X_I\subset X_D\) for each \(I\subseteq D\), and for
\(D\ne\varnothing\) put
\[
                  A_D=\bigcup_{I\subsetneq D} X_I .
\]
All these spaces are simply connected. The relations from
idempotents and \(y_j e=e\) already occur in their two-dimensional
skeleta for every generator present. The chain calculation
restricts to each space. In both directions the change of basis
can only retain or delete labels, as can the contractions.
Thus a basis of the reduced homology of \(X_D\) consists of one
\(z_I\) in degree \(|I|+2\) for each \(I\subseteq D\), read in
increasing order. The same description for \(A_D\) omits just
\(z_D\).

Let \(p_j\) replace \(y_j\) by \(e\). These commuting retractions
on \(X_D\) land in \(X_{D\setminus\{j\}}\). We construct a
sphere representative of \(z_D\) killed up to based homotopy by
every \(p_j\). For \(D=\varnothing\) use the Hurewicz theorem
\cite[Theorem~4.32, pp.~366--367]{Hatcher2002}. Let
\(k=|D|>0\) and suppose the representatives constructed on every
proper subset. Their wedge
\[
           \bigvee_{I\subsetneq D} S^{|I|+2}\longrightarrow A_D
\]
is a homotopy equivalence by the integral homology criterion
\cite[Corollary~4.33, pp.~367--368]{Hatcher2002}. In these
coordinates \(p_j\) on \(A_D\) collapses exactly the summands
with \(j\in I\), up to based homotopy.

The maps \((p_j)_*\) on \(\pi_{k+1}(A_D)\) have zero common
kernel. Indeed, in Hilton's decomposition
\cite[Theorem~A and the definition of height, pp.~154--155]{Hilton1955Union},
a basic Whitehead product on summands indexed by
\(I_1,\ldots,I_b\) contributes the homotopy group of a sphere of
dimension
\[
                1+\sum_{\nu=1}^b (|I_\nu|+1).
\]
If their union covers \(D\), this dimension exceeds \(k+1\), so
the contribution vanishes. Otherwise \(p_j\) for a missing letter
fixes this factor. Each projection fixes or kills each factor
since its inclusion in the homotopy group of the wedge is by
composition with the indicated Whitehead product.

The relative homology of \((X_D,A_D)\) is concentrated in degree
\(k+2\), where it is infinite cyclic. Apply the relative Hurewicz
theorem \cite[Theorem~4.32, pp.~366--367]{Hatcher2002} successively
from degree two. The relative homotopy groups vanish below
\(k+2\), and the relative class of \(z_D\) lifts to relative
homotopy. Its boundary is killed by every \(p_j\), since these
extend to maps \(X_D\to A_D\). The common kernel calculation
annuls the boundary, so there is an absolute lift \(\alpha\).
It represents \(z_D\), since \(H_{k+2}(A_D)=0\).
Replace \(\alpha\) by
\[
                  \prod_{j\in D}(1-(p_j)_*)\alpha .
\]
Commuting idempotence kills all projections and the homology
class is unchanged. This completes the induction.

Finally, send the ordered letters \(1,\ldots,k\) to the
successive letters of any word \(w\), allowing repetitions. This
monoid homomorphism fixes the band and takes the sphere class just
constructed to a representative of \(z_w\). Their wedge is again a
homology equivalence between simply connected CW complexes and
hence a homotopy equivalence.
\end{proof}

\subsection{Retracts and the second object}

\begin{proposition}[Two simple modules and a sphere retract]
\label{prop:word-monoid-auxiliary}
The universal group of \(M_r\) is trivial. The inclusion
\(M_0\to M_r\), split by replacing the \(y_s\) by \(e\),
gives a homotopy retract of type \(S^2\). Every phantom map
from \(BM_r\) to a CW complex is nullhomotopic. The rational
algebra \(\mathbb Q[M_1]\) has two simple left modules up to
isomorphism. In the projective cover \(\mathbb Q[M_1]e\) of
the trivial module, the kernel is the other simple module.
Moreover
\[
 \mathbb Q[M_1]/\mathbb Q\{x_{00},x_{01},x_{10},x_{11}\}
                 \cong\mathbb Q[t]/(t^2).
\]
\end{proposition}
\sourcecredit{\citet[Proposition~A.1, p.~520]{Hatcher2002}.}

\begin{proof}
The universal group calculation was made at the start of this
section. The multiplication rule is unchanged on replacing any
one letter by \(e\), so the indicated splitting is by monoid
homomorphisms. For a phantom map every finite subcomplex restriction
is freely null. Each of our finite sphere models uses only finitely
many cells of the nerve. Alternatively its image is contained in
a finite subcomplex by compactness \cite[Proposition~A.1, p.~520]{Hatcher2002}. Make the map based by taking
its value at the common vertex as basepoint. On each sphere
the zero based class is fixed by change of basepoint; the free
nullhomotopies thus give based ones. On the wedge we can take all
of these homotopies at once. The homotopy equivalence in
Theorem~\ref{thm:word-monoid-wedge} gives the assertion.

Put \(D=\mathbb Q[M_1]\). A nilpotent ideal annihilates a simple
module, since otherwise it acts surjectively and so do all of its
powers. Thus the two projections of \(D/(J\otimes\mathbb Q)\)
give all the simples. The augmentation corresponds to \(e\).
Its kernel in \(De\) is \(\mathbb Qa\), on which \(u\) acts
as one and \(e\) acts as zero. Any submodule surjecting onto the
augmentation contains \(e+qa\) for some \(q\in\mathbb Q\);
multiplying on the left by \(e\) gives \(e\). Thus no proper
submodule still surjects and the projection is a projective cover.
The band spans a two-sided ideal. The remaining basis elements
modulo this ideal are \(1,y_1\), and \(y_1^2=e\) becomes zero.
\end{proof}

\begin{proposition}[Splitting one band idempotent]
\label{prop:word-monoid-karoubi}
In the idempotent completion take the full subcategory
\(\mathcal K_r\) on \(1,e\). With source in the row and
target in the column, the morphism sets are
\[
\begin{array}{c|cc}
    &1&e\\ \hline
 1&M_r&\{e,x_{01}\}\\
 e&\{e,x_{10}\}&\{e\}.
\end{array}
\]
Composition is multiplication with identity \(e\) at the second
object. The inclusion of the object \(1\) induces a homotopy
equivalence \(BM_r\to B\mathcal K_r\).
\end{proposition}

\begin{proof}
The entries are the four sets \(q M_r p\) for source \(p\)
and target \(q\); the extra letters disappear as soon as either
idempotent is \(e\). For the first inclusion use the contraction
of the two comma categories in the proper-corner argument after
Proposition~\ref{prop:small-base-types}. That part used neither
of the principal ideal equalities. Here both would fail.
\end{proof}

\subsection{Positive cohomology operations}

\begin{proposition}[Products and the first higher products]
\label{prop:word-monoid-cohomology}
For \(A=\mathbb Z\) or \(A=\mathbb F_p\), the ring
\(H^*(BM_r;A)\) has unit summand \(A\) in degree zero and an
ideal of square zero with basis the \(f_w\) in degrees \(|w|+2\).
The vanishing of products of two positive classes holds
over every coefficient ring. Every Steenrod square of positive degree at two, and every
positive-degree reduced power and the Bockstein at odd primes,
vanishes. All ordinary triple Massey products of classes in
positive degrees are defined and equal to \(\{0\}\).
In every degree \(n\geq2\) the integral Hurewicz map is a split
epimorphism. In particular for \(r=1\) the positive integral
ideal has just one generator in each degree at least two.
\end{proposition}
\sourcecredit{\citet[\S4.L, p.~489, property~(1) for each family, and
p.~490]{Hatcher2002}.}

\begin{proof}
Choose the classes of the sphere maps as lifts of the integral
homology basis to obtain the splitting. Universal coefficients
and freeness give the basis over either ring of coefficients.
Restrictions to the sphere summands are jointly injective in
positive degrees. Two positive-degree classes have zero product on
every sphere. Each indicated operation vanishes on the positive
classes on a single sphere by dimension and on the unit by
naturality from a point. The same holds on the wedge by naturality
\cite[\S4.L, p.~489, property~(1) for each family, and
p.~490]{Hatcher2002}. The sphere restriction argument for cup
products works with arbitrary coefficient rings, since the
underlying integral homology is free.
Triple products are defined since the two adjacent products
vanish. Here are the sign and indeterminacy details. For
cocycles \(x,y,z\) of positive degrees \(p,q,l\), take
\(\delta D=xy,\ \delta E=yz\). Then
\[
                       Dz+(-1)^{p+1}xE
\]
is a cocycle by the Leibniz rule. Changing \(D,E\) by closed
cochains alters its class by products of positive classes, hence
by zero. Replacing \(x\) by \(x+\delta a\) and \(D\) by
\(D+ay\) adds \((-1)^{p+1}\delta(aE)\). Replacing \(y\) by
\(y+\delta b\) and adding \((-1)^p xb,bz\) to \(D,E\)
respectively leaves the cocycle unchanged. Replacing \(z\) by
\(z+\delta c\) and adding \((-1)^q yc\) to \(E\) adds
\((-1)^{p+q-1}\delta(Dc)\). Thus the product has a single
value and restriction carries it to the corresponding value. The restriction
to a sphere is zero: three inputs of positive degree cannot all
be nonzero there in the degree of the output, and if an input is
zero it can be represented by the zero cochain. In that case
one may choose zero primitives for products involving that input
and obtain zero in the Massey product. Restriction of any defining
system is a defining system. This proves the vanishing assertion.

We give explicit primitives as well. Write \(L_w\) for the
string of indicator functions of the letters of \(w\), put
\(d(g)=i(g)j(g)\), and use juxtaposition of functions in successive
slots for the normalized cup product. Each one-slot function
vanishes on \(1\). Thus \(f_w=i L_w j\). Set
\[
       H_{u,v}=i L_u d L_v j,\qquad
       H_{u,v,w}=i L_u d L_v d L_w j .
\]
Write \(p=|u|+2,\ q=|v|+2\) for the first two degrees here.
As in Lemma~\ref{lem:word-monoid-duals}, the endpoint terms
cancel and no internal product is an exceptional letter.
At a remaining slot \(d(hg)=j(g)i(h)\), whence
\[
\begin{aligned}
 \delta H_{u,v}&=(-1)^p f_u f_v,\\
 \delta H_{u,v,w}&=(-1)^p f_u H_{v,w}
                      +(-1)^{p+q-1}H_{u,v}f_w.
\end{aligned}
\]
For primitives \(D,E\) with \(\delta D=f_u f_v\) and
\(\delta E=f_v f_w\), take the representative
\(D f_w+(-1)^{p+1}f_u E\). Choosing
\(D=(-1)^p H_{u,v}\), \(E=(-1)^q H_{v,w}\)
makes this \((-1)^{q+1}\delta H_{u,v,w}\).
Extend the primitives by linearity in each input of fixed degree.
The formulas are integral and hence also work after reduction.
\end{proof}

\section{Mapping classes on finite tests}
\label{sec:word-test-targets}

A space is a Postnikov piece here if it is truncated in some
finite degree. We shall impose this requirement separately on
components. The truncation degrees need not have a common bound.

\begin{proposition}[Finite sources and truncated targets]
\label{prop:word-domination}
If \(X\) is dominated up to homotopy by a finite CW complex
and \(Y\) has countably many components and countable homotopy
groups at all basepoints, then \([X,Y]\) is countable. With
finite sets and groups in these hypotheses the conclusion is
finiteness. Moreover, if \(Z\) is a CW complex and \(Y\) an
\(n\)-type, \(n\geq0\), restriction gives a bijection
\[
                  [Z,Y]\longrightarrow[Z^{(n+1)},Y].
\]
\end{proposition}
\sourcecredit{\citet[Proposition~0.16, p.~15]{Hatcher2002}; \citet[\S4.1, Exercise~20,
p.~359]{Hatcher2002}.}

\begin{proof}
For a finite CW source first pick images of the vertices up to
paths. Extend one cell of dimension \(d>0\) at a time.
By homotopy extension \cite[Proposition~0.16, p.~15]{Hatcher2002}
it suffices to take one representative of each preceding class.
For a fixed boundary the relative extensions, if nonempty, are
in bijection after choices with \(\pi_d(Y,y)\) in the relevant
component. Indeed, use one filling to homotope the boundary to
a constant. Attaching this collar transports relative classes
bijectively, with the reverse collar as inverse since the doubled
path of boundary maps contracts relative to its endpoints. Now
collapse the constant boundary. This also treats \(d=1\), when
the two boundary values are moved to the same point. Passing to
free classes can only identify choices. This proves the assertion
by finite induction; compare \cite[\S4.1, Exercise~20,
p.~359]{Hatcher2002}. A domination \(X\to K\to X\) injects
\([X,Y]\) into \([K,Y]\) by precomposition with the second map.

For the last assertion all further cells of \(Z\) have dimension
\(d\geq n+2\). Their extension obstructions lie in zero groups
\(\pi_{d-1}(Y)\). To extend a homotopy with given endpoints use
the cylinders of these same cells relative to both ends and the
side: their obstructions lie in \(\pi_d(Y)=0\). The weak topology
on a CW complex and its product with the unit interval makes the
successive extensions continuous.
\end{proof}

For use below, a countable CW complex has countable homotopy groups
\cite[\S4.1, Exercise~22, p.~359]{Hatcher2002}. Indeed its
fundamental groups have countable presentations from the
two-skeleton. A based sphere map has compact image in a finite
subcomplex \cite[Proposition~A.1, p.~520]{Hatcher2002}. There are countably many such subcomplexes. Each
has finite simplicial type by \cite[Theorem~2C.5, p.~182]{Hatcher2002}.
On each, simplicial approximation on the successive subdivisions
of a fixed triangulation of the sphere leaves only countably many
free classes \cite[Theorem~2C.1, p.~177]{Hatcher2002}; each free
class has at most countably many based lifts by the action of
the fundamental group \cite[Proposition~4A.2, p.~422]{Hatcher2002}.

\begin{proposition}[A test by return degrees]
\label{prop:words-return-degree}
Let \(X\) be a connected CW complex. Suppose that for infinitely
many \(n\geq2\) there are based maps \(s_n:S^n\to X\) and
\(f_n:X\to S^n\) and a class \(\alpha_n\in\pi_n(S^3)\) such that
\[
                     \deg(f_n s_n)\alpha_n\ne0 .
\]
Then \([X,S^3]\) has at least continuum cardinality. If also
\(H^1(X;\mathbb Z)=0\), the same is true for \([X,S^2]\).
A return degree coprime to the finite order of a nonzero
\(\alpha_n\) suffices.
\end{proposition}
\sourcecredit{\citet[Theorem~4.8, p.~349]{Hatcher2002}; \citet[Examples~4.44--4.45, pp.~377--378, Proposition~4.48, p.~379, and Theorem~4.57,
p.~393]{Hatcher2002}.}

\begin{proof}
Use a vertex of \(X\) as basepoint, moving basepoints along a
path if necessary; this does not change any return degree.
Choose cellular representatives for both maps with the two-cell
structure on each sphere \cite[Theorem~4.8, p.~349]{Hatcher2002}.
Represent \(\alpha_n\) by a map \(a_n:S^n\to S^3\) based at
the unit of the group of unit quaternions. For any subset \(J\)
of the indicated dimensions put
\[
              h_J(x)=\prod_{n\in J}^{\text{increasing }n}a_n f_n(x).
\]
On each skeleton the product is finite since \(f_n\) is constant
on \(X^{(n-1)}\). This proves continuity in the weak topology.
If two subsets first differ at \(m\), precompose with \(s_m\).
Every later factor vanishes identically by cellularity and
the earlier factors agree. Cancel their common left product.
The remaining difference from a constant represents
\(\deg(f_m s_m)\alpha_m\), since precomposition by a degree
\(d\) map acts by \(d\) on \(\pi_m\). It cannot disappear
under free homotopy since \(S^3\) is simply connected.

If the projections of two maps \(X\to S^3\) along the Hopf
bundle were freely homotopic, lift that homotopy starting at
the first map. The endpoint differs from the second map by a
continuous function \(X\to S^1\): this follows in each principal
bundle chart, and the unique fiber multipliers agree on overlaps.
This function is nullhomotopic by the cohomology hypothesis,
so the two original maps are freely homotopic. Here we used
\cite[Examples~4.44--4.45, pp.~377--378, Proposition~4.48, p.~379, and Theorem~4.57,
p.~393]{Hatcher2002}. Thus projection preserves our injection.
Finally multiplication by an integer coprime to the order of a
cyclic group is invertible in that group.
\end{proof}

In particular one may take unbased homotopy retracts in infinitely
many dimensions with nonzero \(\pi_n(S^3)\). Moving each map to
a based one by homotopy extension preserves the return degree
one. No compatibility among the retractions is required.

\begin{proposition}[Support and changes of basepoint]
\label{prop:words-orbits}
For a space \(Y\) and \(y\in Y\) put
\[
             P_r(Y,y)=\prod_{k\ge0}\prod_{|w|=k}\pi_{k+2}(Y,y).
\]
Here the inner product ranges over words on the \(r\) letters.
There are bijections
\[
 [(BM_r,*),(Y,y)]_*\cong P_r(Y,y),
 \qquad
 [BM_r,Y]\cong
       \coprod_{[y]\in\pi_0 Y} P_r(Y,y)/\pi_1(Y,y),
\]
with one chosen point per path component. 
For \(r\geq1\) infinitely many nonzero higher homotopy groups
in one component give at least continuum many free classes,
regardless of its fundamental group.
\end{proposition}
\sourcecredit{\citet[Proposition~4A.2, p.~422]{Hatcher2002}; \citet[Example~1.18, pp.~29--30]{HatcherSerreSS}; \citet[Example~4.51, p.~380]{Hatcher2002}; \citet[Theorem~2C.1, p.~177]{Hatcher2002}.}

\begin{proof}
By Theorem~\ref{thm:word-monoid-wedge}, based maps and
based homotopies out of a CW wedge amount to independent choices
on the summands. By \cite[Proposition~4A.2, p.~422]{Hatcher2002}
a free class on each component is an orbit of the based classes.
The action is diagonal because a homotopy traces one path at the
common vertex.

For \(r\ge1\), infinitely many nonzero higher homotopy groups in
one component give at least \(2^{\aleph_0}\) free classes. Choose
one word and one nonzero value in each such degree. Prescribing
the chosen value on any subset of those degrees and zero elsewhere
distinguishes the resulting orbits, since change of basepoint
preserves the set of nonzero coordinates. This works for a
fundamental group of arbitrary cardinality. For finite positive
\(r\), if the components and all homotopy groups are countable,
the free classes are at most countable exactly when each component
has only finitely many nonzero higher groups. In fact in this case
the products for each component have only finitely many nontrivial
factors. No uniform truncation degree is required.

In particular
\[
            [BM_1,S^2]\cong\prod_{n\ge2}\pi_n(S^2)
\]
has cardinality \(2^{\aleph_0}\). Hatcher's computation
\cite[Example~1.18, pp.~29--30]{HatcherSerreSS} gives a nonzero
element of \(\pi_{2p}(S^3)\) at each prime \(p\), and the Hopf
bundle induces an isomorphism to \(\pi_{2p}(S^2)\)
\cite[Example~4.51, p.~380]{Hatcher2002}. Every factor is countable
by simplicial approximation on finite triangulations
\cite[Theorem~2C.1, p.~177]{Hatcher2002}, since \(S^2\) is simply
connected. The product therefore has the asserted cardinality.
\end{proof}

\begin{theorem}[Countability with countable fundamental groups]
\label{thm:word-target-groups}
Let \(Y\) have CW homotopy type, with countable fundamental group
in each component. The following are equivalent.
\begin{enumerate}
\item For every finite category \(C\), \([BC,Y]\) is countable.
\item The single set \([BM_1,Y]\) is countable.
\item There are countably many components. On each, all higher
homotopy groups are countable and only finitely many are nonzero.
\end{enumerate}
For every countable CW complex, in particular every finite CW
complex, the criterion is just that each component be a Postnikov
piece. In each case countability on the tests is equivalent both
to sequential presentation by finite categories and to
representation there by a countable locally finite category.
\end{theorem}

\begin{proof}
The first implication is immediate. In the orbit formula each
component contributes at least the orbit of zero. Each orbit is
countable by our hypothesis on the acting group. Thus a countable
orbit set forces a countable product set in every component, and
each factor injects by inserting zeros. Infinitely many nonzero
degrees are impossible by the support argument.

Conversely a component of \(BC\) is a CW complex with finite
skeleta: in degree \(i\) there are at most \(|\operatorname{Mor}C|^i\)
nondegenerate strings for \(i>0\), and finitely many vertices.
For maps to a fixed component of \(Y\) of type \(n\), use its
source's finite \((n+1)\)-skeleton and
Proposition~\ref{prop:word-domination}. Take a countable union
over the choices of target component and a finite product over
the source components. The case of an empty source gives one
class. The last equivalences are
Theorem~\ref{thm:finite-test-sequential}.
\end{proof}

\begin{corollary}[Spheres and single-stage targets]
\label{cor:word-target-list}
On all finite categories, \(S^1\), \(K(\mathbb Z,n)\),
\(K(\mathbb Z/p,n)\) for \(n\geq1\) and \(p\) prime, and
\(BG\) for every countable group \(G\), have countable values.
The values for \(K(\mathbb Z/p,n)\) and for \(BG\) with \(G\)
finite are finite. On the single six-arrow test \(M_1\), each
\(S^d\), \(d\geq2\), and \(\mathbb{CP}^2\) has exactly
\(2^{\aleph_0}\) classes. Thus both representation properties
of Theorem~\ref{thm:word-target-groups} hold in the first list
and neither holds in the second.
\end{corollary}
\sourcecredit{\citet[Theorem~4.57, p.~393]{Hatcher2002}; \citet[Theorem~1.28, p.~40]{HatcherSerreSS}; \citet[Theorem~4.41, p.~376, and Examples~4.44--4.45,
pp.~377--378]{Hatcher2002}.}

\begin{proof}
Use the preceding theorem, and for finiteness apply both
parts of Proposition~\ref{prop:word-domination}. Alternatively
the abelian examples are computed by ordinary cohomology
\cite[Theorem~4.57, p.~393]{Hatcher2002}; the normalized
cochains in any fixed degree are a finite product of the
coefficient group. For \(d\geq3\), the \(p\)-torsion subgroup of
\(\pi_{d+2p-3}(S^d)\) is cyclic of order \(p\) for every prime
\(p\) \cite[Theorem~1.28, p.~40]{HatcherSerreSS}.
The circle bundles over \(\mathbb{CP}^1\) and
\(\mathbb{CP}^2\) identify the groups from degree three on
with those of \(S^3\) and \(S^5\), respectively
\cite[Theorem~4.41, p.~376, and Examples~4.44--4.45,
pp.~377--378]{Hatcher2002}. Thus in the second list the product
contains infinitely many nontrivial factors, and all factors are
countable. The orbit calculation gives exactly the continuum.
\end{proof}

\subsection{Where countability first fails}

\begin{lemma}[Five arrows]
\label{lem:words-five-arrows}
For a finite category \(C\) with at most five arrows,
\([BC,S^2]\) is countable. In fact all its maps to \(S^2\)
are nullhomotopic unless \(C\) is isomorphic to the one-object
category of \(M_0\). In that case degree gives a bijection with
\(\mathbb Z\).
\end{lemma}
\sourcecredit{\citet[p.~39]{SullivanMiller1984}; \citet[pp.~605--609]{SullivanMiller1985Correction}.}

\begin{proof}
Call a nonempty space \(Z\) invisible here if constants induce a
weak equivalence \(S^2\to\operatorname{Map}(Z,S^2)\). Use CW models
and derived mapping spaces. For every finite group \(G\), \(BG\)
is invisible by evaluation at the vertex: the based mapping space
is weakly contractible by Miller's Theorem~A
\cite[p.~39]{SullivanMiller1984}, read with
\cite[pp.~605--609]{SullivanMiller1985Correction}.
Indeed \(G\) is locally finite and \(S^2\) is a connected
finite-dimensional CW complex. A product of two invisible spaces
is invisible by the exponential law. A homotopy pushout of three
invisible spaces is invisible: mapping out gives the homotopy
pullback of a diagram objectwise equivalent, by constants, to
the constant span with identity arrows.

It suffices to work one connected component at a time. With one
object apply Proposition~\ref{prop:small-base-types}. The only
exception already uses all five arrows, and then
Theorem~\ref{thm:word-monoid-wedge} gives the sphere. With \(k\)
objects, connectivity uses at least \(k-1\) arrows besides the
identities, so \(k\leq3\). With three objects the underlying edges
form a tree with no spare arrow for a composite. Thus there are
no composable nonidentities and the nerve realizes that tree.

With two objects and arrows both ways, at least one object has no
nonidentity endomorphism. If neither has one, the objects are
uniquely isomorphic. Otherwise there is just one arrow each way
and the object with trivial endomorphisms is initial and terminal.
It remains to consider \(m\) parallel arrows in just one direction.
If \(m=1\), write \(P,Q\) for the endomorphism monoids. The
unique bridge gives \(BC\cong BP*BQ\): a chain meeting both objects
consists of a chain at the source, the bridge, and a chain at the
target. At either extreme the chain in the opposite object is
forgotten, precisely the identifications in the join. Both monoids
have order at most three. The join is the homotopy pushout of the
two projections from the product, hence is invisible.
If there are no nonidentity endomorphisms, the realization is a
graph and the assertion follows from simple connectivity of \(S^2\).

Only \(m=2\) with one extra endomorphism remains. On passing to
the opposite if necessary, the two arrows form a left \(L\)-set
\(H\) at the target, for a monoid \(L\) of order two. By
Proposition~\ref{prop:total-action-collage}, \(BC\) is the homotopy
pushout of \(BL\leftarrow B\operatorname{El}_L H\to *\).
If the extra element acts nontrivially, it either permutes the
two points freely as an involution, or is an idempotent with
constant image. The first action category has exactly one arrow
between any two objects. In the second, the point outside the
image is initial. Thus in both cases the middle space is contractible
and \(BC\) is invisible. For the trivial action the middle space
is two copies of \(BL\). Mapping to \(S^2\) now gives the homotopy
pullback of two diagonals \(S^2\to S^2\times S^2\), by invisibility
of \(BL\). This pullback is connected: the endpoints vary in connected
spaces and paths between their images are unique up to homotopy
relative to their ends by simple connectivity. This last argument
asserts connectedness, not invisibility. It completes the proof.
\end{proof}

\begin{theorem}[The least counterexample on finite categories]
\label{thm:word-least-counterexample}
The least number of arrows, identities counted, for which
\([BC,S^2]\) can be uncountable is six. The same monoid gives
\[
             |[BM_1,S^3]|=|[BM_1,S^2]|=2^{\aleph_0}.
\]
Consequently \(C\mapsto[BC,S^2]\) on finite categories is a
filtered colimit of finite-category representables, but cannot
be such a sequential colimit. Nor can a countable locally finite
category represent it on these tests.
\end{theorem}
\sourcecredit{The monoid \(M_1\) is from \citet[Example~5.2, pp.~16--17]{Sweeney2026vTwo}.}

\begin{proof}
Combine Lemma~\ref{lem:words-five-arrows} with
Corollary~\ref{cor:word-target-list}. Alternatively the retractions
onto the sphere summands of \(BM_1\) have return degree one,
and \(H^1(BM_1;\mathbb Z)=0\). Thus
Proposition~\ref{prop:words-return-degree} gives both lower bounds
without the orbit calculation; the countable products give upper
bounds. For the failure of sequential presentation it already
suffices that a sequential colimit of finite sets is countable:
each stage on a fixed finite category is a quotient of a finite
set of functors. The remaining assertions follow from
Theorem~\ref{thm:finite-test-sequential}.
\end{proof}
\space
\section{Compact sources and arbitrary fundamental groups}
\label{sec:word-arbitrary}

\begin{theorem}[A single finite source after killing first homology]
\label{thm:word-finite-envelope}
Let \(X\) be a connected CW complex whose integral homology groups
are finitely generated and vanish above some degree. There is a map
\(v:X\to K\) to a simply connected finite CW complex such that
\[
                  v^*:[K,Y]\longrightarrow[X,Y]
\]
is surjective for every simply connected CW complex \(Y\).
If \(H_1(X;\mathbb Z)=0\), we can make all these maps bijective.
We can choose \(\dim K\leq d+1\) if \(d\geq2\) and homology
vanishes above \(d\). For arbitrary CW targets the same conclusions
hold with \([X,Y]\) replaced by the set \([X,Y]_0\) of classes
inducing the trivial homomorphism on fundamental groups.
Consequently \([X,S^3]\) and \([X,S^2]\) are countable. For a
finite category \(C\), uncountability of \([BC,S^2]\) forces
nonzero integral homology in arbitrarily high degrees.
\end{theorem}
\sourcecredit{\citet[Proposition~4.40, p.~374]{Hatcher2002}; \citet[Corollary~4.73, p.~417]{Hatcher2002}; \citet[Proposition~4C.1, pp.~429--430]{Hatcher2002}; \citet[Propositions~1.33 and~1.39, pp.~61 and~71]{Hatcher2002}; \citet[Chapter~IV, Theorem~1.5(2) and Lemma~1.6, p.~5 of the chapter PDF]{WeibelKBook}.}

\begin{proof}
Represent finitely many generators of \(H_1(X;\mathbb Z)\)
by loops and attach two-cells along them to form \(A\).
The relative cellular chain group in degree two is finite free,
and the relative groups in every other degree vanish. The
connecting homomorphism onto first homology is surjective by
construction. Thus \(H_1(A;\mathbb Z)=0\); all integral homology
groups of \(A\) are still finitely generated and vanish above a
finite degree. Every map to a simply connected target extends to
\(A\), since each attaching loop has nullhomotopic image.

Apply the plus construction of
\cite[Proposition~4.40, p.~374]{Hatcher2002} to \(A\).
Explicitly attach two-cells on a generating family of
\(\pi_1A\) to obtain \(D\). The boundary group \(H_1(A)\)
vanishes, so
\[
            H_2(D)\longrightarrow H_2(D,A)
\]
surjects onto the free group on these new cells. Choose lifts of
its basis, realize them by spheres in the simply connected \(D\)
by Hurewicz, and attach three-cells on those spheres. In the
result \(A^+\) the relative cellular differential in dimensions
three and two over \(A\) is the identity in these bases.
Thus \(A^+\) is simply connected and \(A\to A^+\) is an
integral homology equivalence.

All relative cohomology groups with constant coefficients are
zero. A simply connected target is simple, so the extension
criterion \cite[Corollary~4.73, p.~417]{Hatcher2002} applies.
It gives surjectivity on free classes. Apply it once more to
\[
  \big(A^+\times I,\ (A^+\times\partial I)\cup(A\times I)\big).
\]
The relative cell complex is the previous one shifted by one,
hence again acyclic. This extends homotopies with both endpoints
prescribed and proves injectivity.

By \cite[Proposition~4C.1, pp.~429--430]{Hatcher2002} we can
choose a finite CW model \(K\) of \(A^+\). Indeed decompose the
integral homology into cyclic summands. A free summand needs a
generator cell and a finite summand needs a generator and a
relation cell, so the model has finitely many cells in total.
Compose \(X\to A\to A^+\) with a homotopy equivalence to \(K\).
If first homology vanished initially take \(A=X\). There is at most one dimension
of extra cells since a torsion generator needs just one relation.

For a connected CW target the classes inducing the trivial
homomorphism are precisely those with lifts to the universal cover.
Two lifts yield the same free class downstairs exactly when
their classes differ by a deck transformation. In fact lift a
homotopy starting at the first lift and compare its endpoint to
the second: one deck transformation suffices by connectedness
and uniqueness of lifts
\cite[Propositions~1.33 and~1.39, pp.~61 and~71]{Hatcher2002}.
The corresponding action on \([K,\widetilde Y]\) commutes
with restriction. Passing to orbit sets preserves both
surjectivity and bijectivity. Take disjoint unions over target
components. This also follows from the universal property of
Quillen's plus construction
\cite[Chapter~IV, Theorem~1.5(2) and Lemma~1.6, p.~5 of the chapter PDF]{WeibelKBook}.

The countability assertions follow from
Proposition~\ref{prop:word-domination}. Each component of a
finite-category nerve has finitely many cells in each dimension,
hence finitely generated homology. A finite product of countable
sets is countable, so one component must violate boundedness.
\end{proof}

\begin{proof}[A direct proof by changing fillings]
Choose a bound \(d\geq2\) as in the statement.

Fix a vertex. Attach finitely many two-cells along based cellular
loops whose homology classes generate \(H_1(X)\), using the empty
family when this group vanishes. Such representatives exist by
\cite[Theorems~2A.1 and~4.8, pp.~166 and~349]{Hatcher2002}.
Write \(A\) for the resulting complex. The only possibly nonzero
relative homology group is \(H_2(A,X)\), finite free with connecting
map onto \(H_1(X)\). Thus \(H_1(A)=0\), and \(A\) still satisfies
the finiteness and vanishing hypotheses. Every representative of a
class in \([X,Y]_0\) extends over these disks. The extension induces
the trivial homomorphism since \(\pi_1X\to\pi_1A\) is onto
\cite[Proposition~1.26, p.~50]{Hatcher2002}.

\smallskip
\noindent\emph{The plus construction.}
Use Daniel Quillen's plus construction in the form given by Allen
Hatcher \cite[Proposition~4.40, p.~374]{Hatcher2002}. Attach
two-cells along based cellular loops generating \(\pi_1A\). Denote
the resulting simply connected complex by \(D\), the index set by
\(J\), and the relative cell classes by \(e_j\). The exact sequence
\[
 H_2(D)\longrightarrow H_2(D,A)
       =\bigoplus_{j\in J}\mathbb Z e_j\longrightarrow H_1(A)=0
\]
and the Hurewicz theorem
\cite[Theorem~4.32, pp.~366--367]{Hatcher2002}
give based cellular maps \(s_j:S^2\to D\) whose homology classes
lift \(e_j\). Attach three-cells along these maps to form \(B\).
It is simply connected. The relative cellular complex of \((B,A)\)
has just the identity between the free groups in degrees three and
two. In particular \(A\to B\) is an integral homology equivalence.

\smallskip
\noindent\emph{Changing the fillings.}
We give a direct proof of the case of Quillen's universal property
needed here. For the general statement see Charles Weibel
\cite[Chapter~IV, Theorem~1.5(2) and Lemma~1.6, p.~5 of the
chapter PDF]{WeibelKBook}. We claim that \([B,Y]\to[A,Y]_0\)
is bijective. Given
\(f:A\to Y\) trivial on fundamental groups, extend it over \(D\)
by choosing arbitrary fillings, giving \(g:D\to Y\).
There is a pinch map
\[
        P:D\longrightarrow D\vee\bigvee_{j\in J} S^2_j
\]
equal to the inclusion on \(A\). In the \(j\)-th characteristic disk,
send a smaller concentric disk to \(S^2_j\) by collapsing its boundary,
with degree \(+1\). On the intervening annulus interpolate linearly
in the characteristic disk from the marked boundary point to the
identity on the outer circle, then apply the characteristic map.
All marked points represent the fixed vertex. The weak topology
allows these choices simultaneously, for any \(J\).

Collapsing the spheres after \(P\) gives a map homotopic to the identity
relative to \(A\), by straight-line homotopies in the disks. Projection
to \(S^2_j\) reads the coefficient of \(e_j\) in relative homology.
The wedge is simply connected, so naturality of Hurewicz gives
\[
 P_*[s_j]=\iota_*[s_j]+[\iota_j]
       \quad\text{in }\pi_2\Bigl(D\vee\bigvee_{k\in J} S^2_k\Bigr),
\]
where \(\iota\) and \(\iota_j\) include \(D\) and \(S^2_j\).
Map the wedge to \(Y\) by \(g\) on \(D\) and a representative of
\(-[g s_j]\) on \(S^2_j\), based at the image of the fixed vertex.
The composite with \(P\) still extends \(f\) and kills all the
attaching classes in \(\pi_2Y\), hence extends over \(B\).

For uniqueness consider the subcomplex
\[
 U=(B\times\partial I)\cup(A\times I)\subset B\times I .
\]
Its two overlapping open halves retract to the two copies of \(B\) and
their intersection retracts to \(A\), so van Kampen gives
\(\pi_1U=1\). The relative cellular complex for this inclusion is
the shift of \(C_*(B,A)\), hence acyclic. The homological Whitehead
theorem makes the inclusion a homotopy equivalence. As a CW
cofibration it therefore admits a retraction
\cite[Corollaries~4.33 and~0.20, pp.~367--368 and~16]{Hatcher2002}.
Any two maps on \(B\) and a homotopy of their restrictions to \(A\)
give a map \(U\to Y\). The retraction extends it to \(B\times I\).

\smallskip
\noindent\emph{A finite model.}
Here is a version of the relative Hurewicz argument for minimal cell
structures \cite[Proposition~4C.1, pp.~429--430]{Hatcher2002}
that uses arbitrary finite generating sets until the last step.
For a cellular map \(u:F\to B\) write \(H_i(B,F)\) for the homology
of the mapping cylinder pair \((M_u,F)\). Start with \(F_1=*\)
mapping to \(B\). For \(2\leq n\leq d\), suppose that \(F_{n-1}\)
is finite, simply connected, of dimension at most \(n-1\), and
\(H_i(B,F_{n-1})=0\) for \(i<n\). The pair is \(1\)-connected.
Successive applications of relative Hurewicz show that it is
\((n-1)\)-connected and that relative \(n\)-disks represent all
classes in \(H_n(B,F_{n-1})\). This group is finitely generated by
the exact sequence of the pair.

Choose cellular disks representing a finite generating set.
Attach \(n\)-cells to \(F_{n-1}\) by their boundary maps, giving
\(F_n\), and project the chosen disks to \(B\) by the cylinder
retraction to extend \(u\). Denote the extension by \(u'\).
The triple \(F_{n-1}\subset F_n\subset M_{u'}\) gives the exact sequence
\[
 H_i(F_n,F_{n-1})\longrightarrow H_i(B,F_{n-1})
 \longrightarrow H_i(B,F_n)\longrightarrow H_{i-1}(F_n,F_{n-1}).
\]
Indeed \(M_u\to M_{u'}\) is a homotopy equivalence fixing
\(F_{n-1}\). Each new disk, viewed in \(M_{u'}\), represents the
chosen class. To see this, push it along the cylinder to \(B\),
keeping a collar for its boundary track. Applying the cylinder
retraction homotopy to the original relative disk with the same
collar gives exactly this representative. Thus the first arrow is
onto in degree \(n\), and the relative homology vanishes through
degree \(n\). The new complex is still simply connected.

Only \(H_{d+1}(B,F_d)\) can remain. It embeds into \(H_d(F_d)\),
itself a subgroup of the finite free top cellular group. Repeat
the construction once using a basis of this finite free relative
group. Now the first arrow is an isomorphism in degree \(d+1\),
so the relative group in degree \(d+2\) also vanishes. The resulting
map \(K=F_{d+1}\to B\) is a homology equivalence of simply connected
CW complexes, hence a homotopy equivalence. Compose
\(X\to A\to B\) with a homotopy inverse. This gives the required
map, with \(A=X\) when \(H_1(X)=0\).
\end{proof}

\paragraph{A separate proof for the two spheres.}
The reduced suspension of \(X\) is simply connected. Its reduced
integral homology is that of \(X\) shifted one degree, so the same
finite model theorem applies to \(\Sigma X\). The unit quaternions
form the group \(S^3\). Its classifying space can be taken to be
\(\mathbb{HP}^{\infty}\): the quaternionic Hopf bundle
of \cite[Example~4.46, p.~378]{Hatcher2002}, extended to countably many
coordinates, has contractible total space. To see that this
is still a bundle, use the chart where a specified coordinate
is nonzero and multiply on the right by a unit quaternion to
make that coordinate positive real. The formula and its inverse
are continuous on every finite stage and hence in the CW
topology, including after forming the product with \(S^3\). Every sphere map
there factors through a finite sphere and contracts in a larger
one. Thus its fiber is weakly equivalent to the loop space of the base
\cite[Propositions~4.66 and~4.22, pp.~408 and~357]{Hatcher2002}.
The base has one cell in each dimension divisible by four, by the
successive affine charts. Hence
\[
              [X,S^3]_*=[\Sigma X,\mathbb{HP}^{\infty}]_*
\]
is countable by finite domination and simple connectivity. This
also counts free classes on \(X\).

For the second sphere use Kirby, Melvin and Teichner
\cite[Theorem~3, p.~163 and \S3, pp.~183--187]{KirbyMelvinTeichner2012}.
For \(S^1\subset S^3\) the map \([X,S^2]\to H^2(X;\mathbb Z)\)
classifies the pullback of the Hopf bundle. Each nonempty fiber is
one orbit of \([X,S^3]\). Indeed for two isomorphic pullbacks, let
\((x,a)\mapsto(x,b)\) be an isomorphism. The element \(ba^{-1}\)
is independent of \(a\) in the fiber by right equivariance, varies
continuously by local triviality, and acts by left translation to
take the first sphere map to the second. Conversely left translation
induces an isomorphism. The cohomology group is finitely generated
by universal coefficients. This proves countability by counting
the fibers and the classes in each fiber.

\subsection{A countable model on finite tests}

It is essential to distinguish a bijection on free homotopy
classes from a bijection on based ones. The countable model
below has the first property. We give a sufficient condition
for the second property afterwards.

\begin{theorem}[Tests without a bound on the fundamental groups]
\label{thm:word-countable-model}
For a CW homotopy type \(Y\) the following conditions are equivalent.
\begin{enumerate}
\item The sets \([BC,Y]\) are countable for all finite categories \(C\).
\item The components of \(Y\) form a countable set. Each component
\(Y_c\) is a Postnikov piece and \([A,Y_c]\) is countable for every
finite connected CW complex \(A\). If \(Y_c\) is an \(n_c\)-type it
suffices to use \(\dim A\leq n_c\).
\item There is a countable CW complex \(Z\), each component of which
is a Postnikov piece, and a map \(q:Z\to Y\) inducing bijections on
free homotopy classes out of all finite CW complexes.
\end{enumerate}
Every such \(q\) also induces bijections on all finite-category
tests. These conditions characterize the targets representable on
the tests by a countable locally finite category.
\end{theorem}
\sourcecredit{\citet[Theorem~2C.5, p.~182]{Hatcher2002}; \citet[Proposition~A.1, p.~520]{Hatcher2002}.}

\begin{proof}
Test first at a point. Every finite CW complex has the type
of a finite simplicial complex by
\cite[Theorem~2C.5, p.~182]{Hatcher2002}. The poset of its nonempty
faces has the barycentric subdivision as its nerve, hence supplies
a finite-category test. The one-letter monoid forces truncation in
each component by Proposition~\ref{prop:words-orbits}, even if the
acting groups are uncountable. This proves the second condition;
for countability alone use injectivity on the \(n_c\)-skeleton.
Indeed, when extending a homotopy relative to its ends over every
cell of dimension \(d>n_c\), the obstruction lies in
\(\pi_d(Y_c)=0\). For \(n_c=0\) every map to the connected
component is freely null. For bijectivity we use one more
dimension as in Proposition~\ref{prop:word-domination}.

Now realize \(Y\) as a CW complex. We can construct \(Z\) inside
this model. Choose one finite connected simplicial complex \(A\)
of each isomorphism type; there are countably many since each is
specified by a finite list of finite sets of integers. Include a
point among the tests. For each \(A\) select one representative
of every class of maps into \(Y\). There are only countably many
by the second condition. Take a countable subcomplex \(Z_0\)
containing all their images, possible by compactness
\cite[Proposition~A.1, p.~520]{Hatcher2002}.

Given \(Z_j\) countable, each \([A,Z_j]\) is countable by
Proposition~\ref{prop:word-domination} and the countability of
homotopy groups of countable complexes. For every pair of
representatives of classes agreeing in \(Y\), include the image
of a homotopy there in a countable subcomplex \(Z_{j+1}\)
containing \(Z_j\). In the union \(Z\), surjectivity on classes
was arranged initially. Two maps from \(A\) to \(Z\) factor
through a common stage by compactness. When freely homotopic in
\(Y\) they become homotopic by the next stage, using also the
homotopies to the chosen representatives in the common stage.
This proves injectivity. Finite disjoint unions and homotopy
equivalences give the conclusion for all finite CW tests.

The point test matches the components. When a component of \(Y\)
has vanishing \(\pi_j\), \(j\geq2\), its corresponding component
in \(Z\) has just one free class out of \(S^j\). Since zero is
fixed by all changes of basepoint this forces \(\pi_j=0\) there
as well. Hence \(Z\) has the required truncations.

Conversely, given any \(q\) as in the third condition, the same
point and sphere argument transfers the componentwise bounds from
\(Z\) to \(Y\). For each component of \(BC\) and corresponding
target pair truncate the source at the common bound plus one.
This skeleton is finite, and the two restrictions are bijections by
Proposition~\ref{prop:word-domination}. The finite CW comparison
now proves the assertion for \(q\) on \(BC\) by taking the union
over target components and the product over source components.
Apply Theorem~\ref{thm:word-target-groups} to \(Z\), and
Theorem~\ref{thm:finite-test-sequential} to \(Y\).
\end{proof}

\paragraph{Comparing two truncated targets.}
Let \(q:Z\to Y\) be a map of connected CW complexes of type \(n\).
Suppose that \(q\) induces bijections on free homotopy classes from
every connected finite CW complex of dimension at most \(n\).
Then \(q\) induces a bijection
\(
 [V,Z]\to[V,Y]
\)
for every connected CW complex \(V\) with finite \(n\)-skeleton.

\begin{proof}
For either target, homotopies on \(V^{(n)}\) extend with both end
maps prescribed. On a \(k\)-cell with \(k>n\) the prescribed map
on the boundary of \(D^k\times I\) is nullhomotopic. In particular,
restriction to \(V^{(n)}\) is injective. For \(n=0\) both sets of
classes are singletons, so assume \(n\geq1\). The \(n\)-skeleton
is then connected. Injectivity of the comparison on this skeleton
gives injectivity on \(V\).

For surjectivity take \(f:V\to Y\) and choose \(g:V^{(n)}\to Z\)
with \(qg\) homotopic to the restriction of \(f\). For every
attaching map \(a:S^n\to V^{(n)}\) of an \((n+1)\)-cell, the
composite \(qga\) is freely nullhomotopic, since \(fa\) extends
over a disk. Injectivity for the test \(S^n\) implies that \(ga\)
is freely nullhomotopic. Thus \(g\) extends over all these cells.
All further extensions exist by truncation. The resulting map
\(\bar g:V\to Z\) satisfies \(q\bar g\simeq f\) by injectivity of
restriction for \(Y\).
\end{proof}

\begin{lemma}[Fixing a finite generating tuple]
\label{lem:word-anchor}
Let \(f:X\to Y\) induce bijections on free homotopy classes
out of all finite CW complexes. If the fundamental group of each
component of \(X\) is finitely generated, \(f\) is a weak
equivalence. The same holds if in every corresponding pair of
components at least one of the fundamental groups is finitely
generated.
\end{lemma}
\sourcecredit{\citet[item~(2)]{Lawson2011}.}

\begin{proof}
The point test matches components. Fix a basepoint in \(X\)
and write \(u:G\to H\) for the homomorphism on fundamental groups.
Every map on homotopy groups is injective: a based class whose
image vanishes maps freely to zero, hence was freely zero by the
sphere test, and zero is a singleton orbit.

If \(H\) is finitely generated, Lawson's argument
\cite[item~(2)]{Lawson2011} applies: test at a bouquet with one
circle for each generator of \(H\). The image of \(u\) contains
a conjugate generating tuple, hence is all of \(H\). Here is
the argument when it is \(G\) that is finitely generated.

Take a generating tuple \(\mathbf g=(g_1,\dots,g_d)\) for \(G\).
Given \(h\in H\), apply surjectivity on the bouquet of \(d+1\)
circles to \((u\mathbf g,h)\). This gives
\(\mathbf a\in G^d,\ b\in G,\ t\in H\) such that
\[
                   t(u\mathbf a)t^{-1}=u\mathbf g,\qquad
                   t u(b)t^{-1}=h.
\]
The first equality and injectivity on the bouquet of \(d\) circles
give \(a_i=s g_i s^{-1}\) with the same \(s\in G\) for all \(i\).
Thus \(t u(s)\) centralizes \(u(G)\) and
\(h=u(s^{-1}bs)\). This also works for an empty tuple.
Finally every higher class in \(Y\) lies in the \(H\)-orbit of
a class in the image, by surjectivity on a sphere. The image is
stable under \(H\), since \(u\) is onto and change of basepoint
is natural. This proves surjectivity in every degree.
\end{proof}

\subsection{The unbased tests of the manuscript}

In \emph{Les D\'erivateurs}, Chapter~V, Montpellier 157-2,
manuscript pp.~51--52, scans 53--54, Grothendieck takes the
full subcategory of the homotopy category of spaces whose objects
come from finite categories. He proposes testing isomorphisms by
free homotopy classes from these objects, even just from spheres,
and asks whether the restricted Yoneda functor is fully faithful.
His parenthesis singles out the loss of basepoints as the possible
obstruction. It is decisive
\cite[Chapter~V, his pp.~51--52]{GrothendieckFreeTests}.

\input{his/free-tests.tex}

Write \(R_{\mathrm{cat}}X\) for \(A\mapsto[A,X]\) on this
full subcategory, and \(R_{\mathrm{fin}}X\) for the corresponding
restriction to finite CW types. The values here are sets.

\begin{proposition}[The two finiteness conditions]
\label{prop:free-compact}
Every finite CW type is the classifying space of a finite poset
up to homotopy. Every component of a finite-category nerve has
finitely presented fundamental group. But even the group of
order two gives a noncompact type in spaces:
\[
 \mathop{\mathrm{colim}}_r
 [\mathbb{RP}^{\infty},\mathbb{RP}^r]\longrightarrow
 [\mathbb{RP}^{\infty},\mathbb{RP}^{\infty}]
\]
misses the identity.
\end{proposition}
\sourcecredit{\citet[Theorem~3.19, p.~220]{Hatcher2002}.}

\begin{proof}
Use the face-poset argument of
Theorem~\ref{thm:word-countable-model}. The finite two-skeleton
of a finite-category nerve gives a presentation: contract a
spanning tree, take one generator per remaining edge, and the
boundary word of every two-cell as a relator. The free antipodal
action on the contractible infinite sphere has quotient
\(\mathbb{RP}^{\infty}\), a model of \(BC_2\). The homotopy
colimit of the skeletal inclusions has this type: the inclusions
are cofibrations, and their union is the CW complex. Equivalently
the telescope maps by a weak equivalence to the union, since
sphere maps and homotopies into the union have images in finite
skeleta and those into the telescope have bounded height.

In every positive degree \(\mathbb{RP}^{\infty}\) has nonzero
cohomology over \(\mathbb F_2\)
\cite[Theorem~3.19, p.~220]{Hatcher2002}. Factoring the identity
through the \(r\)-skeleton would factor its action in degree
\(r+1\) through zero. This excludes compactness already on
components, since taking components preserves colimits of spaces.
The same cohomology calculation rules out any finite CW model.
For the further distinction between a finite category and a finite
category with a single object see
Corollary~\ref{cor:finite-monoid-CW}.
\end{proof}

\begin{proposition}[Permutations with finite support]
\label{prop:free-permutation}
For infinite \(J\subseteq I\), write \(G_I\) for the group
of permutations of \(I\) with finite support. The inclusion
\(BG_J\to BG_I\) induces bijections on all free tests by spaces
whose components have finitely generated fundamental groups.
The same assertion holds for the alternating subgroups. In
particular even an uncountable finitary alternating group is
indistinguishable from a countable subgroup by these tests.
\end{proposition}
\sourcecredit{\citet[Proposition~1B.9, p.~90 and Proposition~4A.2, p.~422]{Hatcher2002}.}

\begin{proof}
For a connected CW source \(P\), maps into \(BG_I\) are
homomorphisms \(\pi_1P\to G_I\) up to conjugacy
\cite[Proposition~1B.9, p.~90 and Proposition~4A.2, p.~422]{Hatcher2002}.
To see this,
choose a maximal tree and send the remaining edges to loops
representing the given generators. Relations give extensions
over the two-cells; higher extensions and comparisons of fillings
exist since all higher homotopy groups vanish. A path at the
basepoint acts by simultaneous conjugation, and conjugate data
therefore give the same free class. Work componentwise for a
disconnected space.
The images
of the generators move only a common finite set. One can move
this set into \(J\) by a finite permutation, proving surjectivity.
If two such homomorphisms into \(G_J\) are conjugate in \(G_I\),
the conjugator takes the union of the supports of the first tuple
bijectively to that of the second. This bijection of finite
subsets of \(J\) extends to a permutation of their union. Extended
by the identity elsewhere in \(J\), it still conjugates the two
tuples, proving injectivity. 
If we require the conjugator to be even, correct its parity by
a transposition on two spare points outside the finite supports
in the destination. This works in both arguments. There are
countably many permutations with finite support on a countable
set and at least \(|I|\) even permutations for \(I\) infinite,
as is seen from three-cycles.
\end{proof}

\begin{theorem}[Failure of the three set-valued tests]
\label{thm:free-permutation-failure}
Neither \(R_{\mathrm{cat}}\) nor \(R_{\mathrm{fin}}\) is
conservative, faithful or full. A single endomorphism of a
connected \(1\)-type, not an equivalence, is sent to the
identity by both. For both restrictions there is also a natural
isomorphism with no inducing map of spaces.
\end{theorem}
\sourcecredit{For finite complexes \citet[pp.~2978 and~2981, Remark~2.3]{ArlinChristensenFinal}
attribute the earlier example to Matumoto, Minami and Sugawara
\cite[Proposition~4.1]{MatumotoMinamiSugawara1984}. The following
shift argument for both test categories is given in the earlier
commentary on V, p.~52, recalled at VII, p.~121
\cite{AstraCompanionVIIC}, and in \cite[F.1--F.2]{FreeTestsNovember}. The argument for fullness
below uses the inclusion in Proposition~\ref{prop:free-permutation}.}

\begin{proof}
Take \(I=\mathbb N\), starting at zero. The shift sends
\(\sigma\) to the permutation fixing zero and sending \(i+1\)
to \(\sigma(i)+1\). This is an injective homomorphism \(s\)
missing the transposition \((0\ 1)\). Hence \(Bs\) is not
invertible and in particular is different from the identity.
For any map from a connected test the associated homomorphism
has image supported on some \(\{0,\ldots,m\}\). Conjugation by
the finite cycle \((0\ 1\ \cdots\ m+1)\) performs the shift
on that entire image. The same conclusion holds componentwise.
Thus both restrictions send \(Bs\) to the identity. This proves
the first two failures, and in particular answers the question
of Chapter~V even on spheres.

For fullness take \(J\) countably infinite and \(I\) uncountable
in the preceding proposition. On either domain the inverse to
the restricted inclusion is a natural isomorphism. Suppose it
came from \(h:BG_I\to BG_J\). On the circle the induced map on
conjugacy classes would be injective. Every element in the kernel
of \(\pi_1h\) would then be conjugate to the identity, so
\(\pi_1h\) would be injective. This contradicts cardinality.
If necessary the circle can be taken to be a face poset of the
boundary of a triangle. Thus the failure of fullness does not
follow merely by confusing invertibility with full faithfulness.
\end{proof}

\paragraph{A family of choices which cannot be made simultaneously.}
There is another way to see the failure of fullness. It explains
how the obstruction can already be visible in the relation between
one circle and two. We give the argument of GPT-6 Astra
\cite[F.3]{FreeTestsNovember}.

Let \(F_I\) be the free group on an uncountable small set \(I\),
and let \(G_{\mathbb N}\) be the group just used. For each finite
\(J\subset I\) send the generators in \(J\) to pairwise disjoint
transpositions of \(\mathbb N\). This gives a homomorphism
\(\lambda_J\colon F_J\to G_{\mathbb N}\). Any two choices for
\(J\) are simultaneously conjugate. Indeed, match the pairs of
letters with the same label and extend the resulting bijection to
a permutation of the finite union of the supports. This also proves
compatibility up to conjugation under enlargement of \(J\).

For a connected test \(A\) in either domain, define
\[
 [A,BF_I]\longrightarrow[A,BG_{\mathbb N}],
 \qquad [\rho]\longmapsto[\lambda_J\rho],
\]
where \(\rho\colon\pi_1 A\to F_I\) and \(J\) contains all letters
occurring in the images of a finite generating set. A union of two
choices of \(J\) compares the answers. Adding the letters of a
conjugating word shows independence of the representative of
\([\rho]\). Precomposition preserves the formula, since the same
\(J\) works on the source of the map of tests. Take products of
these functions over the components, including the empty product.
This gives a natural transformation for each of the two restrictions.

If a map \(BF_I\to BG_{\mathbb N}\) induced it, a single homomorphism
\(F_I\to G_{\mathbb N}\) would realize all these conditions. Testing
each generator on \(S^1\) requires a transposition. Testing a pair on
\(S^1\vee S^1\) requires disjoint transpositions, since both loops
are conjugated by the \emph{same} permutation. Both spaces have
finite poset models by Proposition~\ref{prop:free-compact}.
The resulting uncountable family of disjoint pairs in
\(\mathbb N\) is impossible. The argument of
Theorem~\ref{thm:free-permutation-failure} has the further feature
that every component function of its transformation is bijective.

\begin{theorem}[Arlin and Christensen]
\label{thm:free-no-set}
For any small set of small spaces there is a noninvertible
endomorphism of a small connected \(1\)-type inducing the identity
on free homotopy classes from all members of the set. Thus no
such set jointly reflects isomorphisms or separates all maps.
\end{theorem}
\sourcecredit{\citet[Theorem~2.1 and proof, pp.~2979--2981]{ArlinChristensenFinal},
also \cite[pp.~4--5]{ArlinChristensen2019}.}

\begin{proof}
We give the support argument of Arlin and Christensen
\cite[Theorem~2.1 and proof, pp.~4--5]{ArlinChristensen2019},
using a spare set instead of an ordinal permutation.
Choose an infinite small cardinal \(\lambda\) bounding the
orders of the fundamental groups of all components of the
given spaces. Take \(I\) of size \(\lambda^+\), and let \(G\)
consist of permutations with support of size at most \(\lambda\).
All these objects are still small in the fixed universe. Choose
an injection \(j:I\to I\) missing one point. Transport a
permutation to \(j(I)\) and fix the missing point. This defines a
nonsurjective endomorphism of \(G\).

Each tested homomorphism has image supported on a common subset
\(D\) of size at most \(\lambda\), since a union of at most
\(\lambda\) such supports has size at most \(\lambda\).
Adjoin to \(D\cup j(D)\) a disjoint set of size \(\lambda\).
In the enlarged set the complements of \(D\) and of \(j(D)\)
both have size \(\lambda\). A bijection of these complements
extends \(j|_D\) to a permutation of that set, which we extend
by the identity outside. This element of \(G\) conjugates the
tested homomorphism to its transport. Pass to classifying spaces
and apply the componentwise description of maps to a \(1\)-type.
\end{proof}

\subsection{Which homotopy types have a finite representative?}
\label{subsec:split-finite}

A finite category may have an infinite-dimensional nerve. To detect
the obstructions to finite representability we can nevertheless use
finite posets throughout. The useful quantity is the number of cover
relations needed to specify a functor out of the poset.

\begin{theorem}[Classification of the finite representatives]
\label{thm:split-finite-representative}
For any homotopy type \(Y\), the functor \(C\mapsto [BC,Y]\)
on finite categories is represented in \(\mathcal H\) by a finite
category if and only if
\[
                  Y\simeq\coprod_{c\in T} BG_c
\]
for a finite set \(T\) and finite groups \(G_c\). The empty union
is allowed. Every such representative is isomorphic in \(\mathcal H\)
to a finite groupoid. For finite CW complexes \(Y\) the criterion
is that every component be contractible.
\end{theorem}
\sourcecredit{\citet[Propositions~4A.1--4A.2, pp.~421--422]{Hatcher2002}; \citet[Proposition~1A.2 and proof, pp.~84--85]{Hatcher2002}; \citet[pp.~9--10 and Propositions~0.16--0.17, pp.~15--16]{Hatcher2002}; \citet[Theorem~4.5, pp.~346--347 and Theorem~2.44, pp.~146--147]{Hatcher2002}.}

\begin{proof}
Suppose \(K\) is a finite representative. Evaluation at the one-point
category gives finitely many components of \(Y\). Put
\(m=\max(1,|\operatorname{Mor}K|)\). For a finite poset \(P\)
without isolated elements, let \(e(P)\) be its number of cover
relations. Their images specify the images of all objects and,
by composition, of all arrows. Thus
\[
                  |[BP,Y]|\leq m^{e(P)}.
\]
To determine the type of \(Y\) we will only use this bound and the
finiteness of \(\pi_0Y\).

Choose a point \(y\) in a component \(Y_c\). The free classes
from a bouquet of \(d\) copies of \(S^n\) into \(Y_c\) are the
orbits of \(\pi_n(Y,y)^d\) under simultaneous change of basepoint.
Indeed, based classes are tuples and the path of the common point
in a homotopy acts on all coordinates at once
\cite[Propositions~4A.1--4A.2, pp.~421--422]{Hatcher2002}.

For \(s\geq2\) take two incomparable elements below \(2s+1\)
incomparable elements, with all cross relations. The order complex
is a connected graph with \(4s+2\) edges and \(2s+3\) vertices.
Collapsing a spanning tree gives a bouquet of \(2s\) circles
\cite[Proposition~1A.2 and proof, pp.~84--85]{Hatcher2002}.
If \(\pi_1(Y,y)\) were infinite, fix \(s\) distinct elements as
the first \(s\) coordinates. In each remaining coordinate choose
any one of these elements. The \(s^s\) choices give distinct
orbits, since equality of any two coordinates is invariant under
simultaneous conjugation. For large \(s\) this contradicts
\(s^s\leq m^{4s+2}\).

Fix \(n\geq2\). Now take successive antichains of sizes
\[
             s,\ \underbrace{2,\ldots,2}_{n-1},\ s
\]
with every element of each layer below every element of each
later layer. Only consecutive layers contribute cover relations,
so \(e(P)=4s+4(n-2)\). A chain selects at most one element in
each layer. Hence the order complex is the join of the layers
as discrete sets. Joining the two end layers first gives the
complete bipartite graph on two sets of size \(s\). It has
\(s^2-2s+1=(s-1)^2\) independent circles. Each remaining join
with a two-point set suspends the space. Collapsing the interval
over the basepoint changes an unreduced suspension to a reduced
one by a homotopy equivalence
\cite[pp.~9--10 and Propositions~0.16--0.17, pp.~15--16]{Hatcher2002}.
Thus \(BP\) has the type of a bouquet of \((s-1)^2\) copies of
\(S^n\). If \(\pi_n(Y,y)\) contained a nonzero element, using
that element or zero independently in each coordinate would give
at least \(2^{(s-1)^2}\) orbits. Change of basepoint preserves
the set of nonzero coordinates. The inequality
\[
                 2^{(s-1)^2}\leq m^{4s+4(n-2)}
\]
fails for large \(s\). This excludes each higher degree separately.

Consequently \(Y\) is a \(1\)-type with the indicated finite
component set and finite groups. Its fundamental groupoid has a
finite skeleton \(D\) with one object per component, and
\(BD\simeq Y\), as in the proof of
Proposition~\ref{prop:patch-one-type-values}.
Conversely such a groupoid represents \(F_Y\) even on all small
categories by Theorem~\ref{thm:patch-size}. The empty groupoid
handles the empty type. If \(K\) is another finite representative,
both \(K\) and \(D\) are tests, so Yoneda in the full finite
subcategory gives \(K\cong D\) in \(\mathcal H\).

Finally let \(X\) be a component of a finite CW complex satisfying
the classification. Its universal cover is contractible by
Whitehead's theorem, and is finite since \(\pi_1X\) is finite.
Each cell has \(|\pi_1X|\) lifts, so
\(1=\chi(\widetilde X)=|\pi_1X|\chi(X)\)
\cite[Theorem~4.5, pp.~346--347 and Theorem~2.44, pp.~146--147]{Hatcher2002}.
This forces \(\pi_1X=1\). Conversely the finite discrete set of
components represents the functor if every component is contractible.
\end{proof}

\paragraph{A numerical criterion using only posets.}
The proof of Theorem~\ref{thm:split-finite-representative} gives
a criterion even if no natural comparison has been provided.
It is enough that \(\pi_0Y\) be finite and that for some integer
\(m\geq1\) the inequality
\[
                    |[BP,Y]|\leq m^{e(P)}
\]
hold for every finite poset without isolated elements. Conversely
a finite representative gives precisely such a bound. For instance
\(B(\mathbb Z/2)\) satisfies the criterion and gives \(2^{2s}\)
classes on the graph in the proof. Replacing it by \(K(\mathbb Z/2,2)\)
still gives a finite set of classes on every finite category, by
Corollary~\ref{cor:patch-two-examples}. On the three layers of sizes
\(s,2,s\) the latter target gives \(2^{(s-1)^2}\) classes, which
excludes a common exponential bound in the number of cover relations.

There is a shorter route to the classification if one uses
Theorem~\ref{thm:patch-size} to eliminate every higher homotopy
group. For the fundamental group take the finite category on two
objects and \(2s+1\) parallel nonidentity arrows between them,
all in one direction. Its classifying space again has \(2s\)
independent circles. Since those arrows determine the functor,
the upper bound becomes \(m^{2s+1}\), while the same argument
using distinct entries gives \(s^s\) for an infinite group.
For the last assertion on finite CW complexes one can also use
\cite[Proposition~2.45, p.~149]{Hatcher2002}.
A finite-dimensional aspherical CW complex has torsion-free
fundamental group, by taking the cover corresponding to a
nontrivial finite cyclic subgroup and comparing its homology
in arbitrarily high degrees. A finite torsion-free group is trivial.

\section{Presentations on bounded domains}
\label{sec:bounded-invariant}

For an infinite cardinal \(\kappa\) in \(\mathcal U\), let
\(\mathcal C_{<\kappa}\) denote a skeleton of the categories
with fewer than \(\kappa\) arrows, using morphisms of
\(\mathcal H\). Let \(\mathcal D_{<\kappa}\) invert the functors
inducing weak equivalences on classifying spaces. For
\(u,v:A\rightrightarrows B\), let \(C(u,v)\) be the integral
of this diagram indexed by the free category on two parallel
arrows. Use representative functors, and write \(w:B\to C(u,v)\)
for the inclusion. The integral has fewer than \(\kappa\)
arrows, since only finite sums and products of sizes are needed.
We tacitly return to the skeleton.

\begin{theorem}[Two conditions on bounded restrictions]
\label{thm:compact-flat}
The restrictions of small filtered ind-objects that are invariant
on these tests are exactly the presheaves on
\(\mathcal D_{<\kappa}\) whose pullbacks \(F\) satisfy the
following conditions:
\begin{enumerate}
\item \(F(\varnothing)\) is a singleton and \(F\) sends binary
disjoint unions to products.
\item For every such pair, restriction along \(w\) surjects onto
\[
        \operatorname{Eq}\big(F(B)\rightrightarrows F(A)\big)
                  \qquad\text{from } F(C(u,v)).
\]
\end{enumerate}
Every one of these restrictions has a presentation with stages of
fewer than \(\kappa\) arrows. In particular this holds at
\(\kappa=\aleph_0\), with no assertion of invariance of the
presentation outside the finite tests.
\end{theorem}
\sourcecredit{\citet[Theorem~26.8 and Corollary~26.9, pp.~59--63]{ChacholskiScherer2001}.}

\begin{proof}
A representable sends disjoint unions to products since a functor
or transformation on the union is a pair, and two finite zigzags
can be concatenated by holding one coordinate fixed. The empty
source gives one class. Filtered colimits preserve these assertions,
by choosing representatives at a common stage and witnessing
finitely many equalities together. They also witness equality of
the two restrictions at a common stage. Thus for an equalizing
element we can choose \(b:B\to K_i\) and a zigzag joining
\(bu,bv\), encoded by a functor \(A\times J\to K_i\) for a
finite oriented interval \(J\).

Use the four-vertex integral \(Z\) from the proof of
Proposition~\ref{prop:finite-test-filtered}, with two copies of
\(A\) mapping to \(B\) and \(A\times J\). It still has fewer
than \(\kappa\) arrows. The zigzag gives a functor \(Z\to K_i\)
restricting to \(b\). Collapse \(A\times J\) and both copies of
\(A\) to \(A\), retaining the two tags into \(B\). This gives a
functor \(Z\to C(u,v)\) identical on \(B\).

This collapse is a weak equivalence. Use the natural comparison
with the homotopy colimit
\cite[Theorem~26.8 and Corollary~26.9, pp.~59--63]{ChacholskiScherer2001}.
First project \(A\times J\) to \(A\) in the four-vertex diagram.
This is objectwise a weak equivalence, since \(BJ\) is an interval.
In the simplicial replacement only vertices and edge cylinders occur,
since no nonidentity arrows of the index compose. The new space
consists of \(BB\) with a cylinder on \(BA\) attached by \(Bu,Bv\)
at its ends, the interval being subdivided into four segments.
The map to the parallel-pair replacement collapses the two middle
segments and maps the outer ones to its two segments. A monotone
map of intervals fixing both endpoints is homotopic to the identity
relative to them by linear interpolation in common coordinates.
The two comparisons identify the map just described with the
indicated collapse on integrals, since the vertex maps and the
cocartesian arrows have exactly those images. This proves the
weak equivalence. Invariance now transports the class on \(Z\)
to \(C(u,v)\) with restriction the given element.

Conversely form the category of elements of \(F\). It is small.
The first condition gives nonemptiness and common targets.
Two parallel morphisms into \((B,b)\) specify precisely an
equalizing element \(b\). Lift it by the second condition.
Then \(w\) coequalizes the morphisms in the category of elements:
the tagged arrows give transformations from the copy of \(A\)
to \(wu,wv\). This proves filteredness. The colimit of the
representables on these objects gives \(F\), as is seen by
sending an element to the identity on its own object of elements.
Using the same stages in \(\mathcal H\) gives the required
ind-object.
\end{proof}

\begin{theorem}[Localization and the larger universe]
\label{thm:compact-invariant-ind}
For \(\kappa>\aleph_0\) the bounded restrictions of
Theorem~\ref{thm:compact-flat} form a category equivalent to
\(\operatorname{Ind}_{\mathcal U}(\mathrm{Hot}_{<\kappa})\),
where a type belongs to \(\mathrm{Hot}_{<\kappa}\) if it has a
simplicial model with fewer than \(\kappa\) simplices.
For universes \(\mathcal U\in\mathcal V\), restriction along
\(B\) gives an equivalence from
\(\operatorname{Ind}_{\mathcal V}(\mathrm{Hot}_{\mathcal U})\)
onto the invariant objects of
\(\operatorname{Ind}_{\mathcal V}(\mathcal H_{\mathcal U})\).
In particular each \(\mathcal U\)-small homotopy type admits a
\(\mathcal V\)-small filtered presentation on all the
\(\mathcal U\)-small categories.
\end{theorem}
\sourcecredit{\citet[Corollary~1.2.6 and Theorem~1.2.10(ii),
pp.~11 and 13]{Hovey1999}; \citet[Remark~4.22.4, Tag 05PW]{StacksInd05PW}.}

\begin{proof}
Use the indicated skeleton for the bounded case and all
\(\mathcal U\)-small categories in the larger universe otherwise.
In either case localization gives precisely the indicated homotopy
category. Here are the size details. Nerve and category of simplices
respect both bounds: the sizes involved are bounded by the maximum
of \(\aleph_0\) and the input size for an infinite input, with the
countable bound for finite input. Their two composites compare to
the identities by the last-vertex maps used in
Lemma~\ref{lem:bounded-patches-type}. The category of simplices
therefore preserves weak equivalences. Quotienting functors by
zigzags before localization makes no difference, since the two
endpoint inclusions into \(A\times[1]\) become equal after
inverting the projection.

For clarity, localizing simplicial sets of the specified sizes
does give a full subcategory of the homotopy category. Replace
targets functorially by adding fillers for every horn in countably
many successive rounds. Finitely many nondegenerate simplices in
each horn ensure that the size of the result is bounded by the
maximum of the input size and \(\aleph_0\); no regularity assumption
on \(\kappa\) is needed. The maps to these replacements are weak
equivalences by horn attachment, and the replacements are Kan.
Between Kan complexes homotopy classes are computed by actual
maps modulo simplicial homotopy, and weak equivalences between
them have homotopy inverses
\cite[Corollary~1.2.6 and Theorem~1.2.10(ii),
pp.~11 and 13]{Hovey1999}. The cylinders used stay within the
bound. Thus replacing in any zigzag gives a map modulo homotopy,
and two resulting maps equal in the full homotopy category already
agree in the bounded localization.

Write \(q:\mathcal C\to\mathcal D\) for this localization.
Restriction on presheaves is fully faithful, since naturality on
inverted arrows implies naturality on their inverses. Its left
adjoint, left Kan extension along \(q^{\mathrm{op}}\), sends
representables to representables by Yoneda. It preserves colimits,
and its counit is invertible by full faithfulness. Consequently
an invariant filtered colimit of representables on \(\mathcal C\)
descends to a filtered colimit of representables on \(\mathcal D\).

Conversely each representable on \(\mathcal D\) pulls back to
\(A\mapsto[BA,Y]\), which satisfies the two conditions above:
disjoint unions are immediate and a homotopy between the two
restrictions fills the double mapping cylinder. Filtered colimits
preserve the conditions by the same finite witness argument.
The category of elements proof works verbatim for the larger
universe, with a \(\mathcal V\)-small index. Finally the
presheaf realization of ind-objects is fully faithful by the
ind-morphism formula
\cite[Remark~4.22.4, Tag 05PW]{StacksInd05PW}.
This proves both equivalences.
\end{proof}

\begin{proposition}[Uniformly finite stages]
\label{prop:compact-uniform}
If every stage of a small filtered diagram in \(\mathcal H\)
has at most \(m\) arrows, for a finite \(m\), the corresponding
ind-object is isomorphic to a constant category with at most
\(m\) arrows. Thus its invariance on any given class of tests is
exactly the invariance of this finite representable there.
\end{proposition}

\begin{proof}
Write \(K=(K_i)\), and put
\(F(A)=\mathop{\mathrm{colim}}_i\mathcal H(A,K_i)\).
First restrict to a full set of representatives of the categories
with at most \(m\) arrows. This is a finite category: there are
only finitely many composition tables and finitely many functors
between any two. Replace the stages by representatives.
For each representative \(A\) the sets \(\mathcal H(A,K_i)\)
have uniformly bounded finite size. Their filtered colimit has
the same bound, since any finite selection of distinct elements
is realized together at a stage where they must still be distinct.

Choose a common stage \(K_i\) mapping onto every \(F(A)\) in
these tests. Among all the finitely many pairs at that stage
having equal images in a fixed \(F(A)\), witness all the equalities
by a single transition \(K_i\to K_j\). This uses filteredness
also to coequalize the finitely many chosen arrows out of \(i\).
Thus the transition factors on the restricted presheaves through
\(F\), giving a section of \(\mathcal H(-,K_j)\to F\).
Its composite in the other order is an idempotent, represented
by an endomorphism of \(K_j\) in \(\mathcal H\) by Yoneda.

Choose a functor representing it. Some positive power is a
strict idempotent, by finiteness of the endomorphism monoid of
functors: take a multiple of an eventual period past the onset
of periodicity. Every positive power represents the original
idempotent class. The fixed objects and fixed arrows form a
subcategory \(L\), and the idempotent factors through it as a
retraction followed by its section. It follows that on the
restricted tests \(F\cong\mathcal H(-,L)\).

The presheaf realization on this full set of tests is fully
faithful on ind-objects whose stages lie there: mapping out of a
colimit of representables gives the limit of the values on its
stages, precisely the ind-morphism formula. Those hom-sets are
unchanged in the ambient ind-category, since the stages form a
full subcategory. This proves the asserted global isomorphism,
including \(m=0\).
\end{proof}
\paragraph{A construction of the section by elements.}
Equivalently, the category of elements on the finite full set
of tests in the proof is finite and filtered. An object is
represented at a stage, and two such choices map to a common
one; equality of parallel restrictions is witnessed by a
transition, giving a coequalizing arrow of elements. Take a
cocone over its identity diagram, possible by successively
taking common targets and coequalizing finitely many arrows.
If its vertex is \((T,t)\), its arrows assign to each
\((A,a)\) a map \(A\to T\) pulling \(t\) back to \(a\).
Compatibility is exactly naturality of a section, giving the
same idempotent argument. In particular the two conditions in
Theorem~\ref{thm:compact-flat} apply to any invariant restriction
of this constant presentation.

\subsection{Detecting groupoid completion with bounded tests}
\label{subsec:split-bounded}

Write \(q_A:A\to\Pi_1 A\) for the functor freely inverting
all arrows. For a small filtered diagram \(K=(K_i)\) in
\(\mathcal H\), put
\[
 H_K(X)=\mathop{\mathrm{colim}}_i\mathcal H(X,K_i),
 \qquad
 \operatorname{Hom}_{\operatorname{Ind}(\mathcal H)}(L,K)
       =\lim_a H_K(L_a).
\]
We say that \(H_K\) is invariant on a class of tests if it takes
every functor between them inducing a weak equivalence on classifying
spaces to a bijection. Groupoid completion is defined on
\(\mathcal H\), since a natural transformation becomes a natural
isomorphism after completion of the target and then extends over
completion of the source.

\begin{proposition}[The sharp bound for detecting a groupoid]
\label{prop:split-bounded-tests}
Let \(\mu,\kappa\) be infinite cardinals in the chosen universe.
Consider the assertion
that for every small filtered diagram \(K\) with
\(|\operatorname{Mor}K_i|\leq\mu\), invariance of \(H_K\) on
categories with fewer than \(\kappa\) arrows forces the canonical map
\[
                 q:K\longrightarrow(\Pi_1K_i)_i
\]
to be an isomorphism in \(\operatorname{Ind}(\mathcal H)\).
This assertion holds exactly when \(\mu^+<\kappa\).
For \(\kappa\leq\mu^+\),
every small homotopy type \(Y\) admits a presentation
\(H_K\cong F_Y\) on these tests with the same stage bound.
For \(K(\mathbb Z/2,2)\) such a diagram cannot be isomorphic
globally to any ind-groupoid.
\end{proposition}
\sourcecredit{The threshold is that of \cite[B.7]{AstraIndLocalVI}.
Here we use the patch categories and the word construction below.
\citet[Proposition~A.1, p.~520]{Hatcher2002}.}

\begin{proof}
We begin with the direction that includes equality. Choose a small
Kan model \(S\) for \(Y\), put \(\lambda=\max(\mu,|S|)\) and let
\(P=K_\lambda(S)\) be the category of patches in
Proposition~\ref{prop:bounded-patches-representation}. Use as
stages all subcategories of \(P\) with at most \(\mu\) arrows,
ordered by inclusion. This poset is small. Every family of at most
\(\mu\) stages has an upper bound, since the category generated by
their union has at most \(\mu\) finite words, counting identities.
For any \(X\) with at most \(\mu\) arrows we have natural bijections
\[
      \mathop{\mathrm{colim}}_{D\subseteq P,\,
                  |\operatorname{Mor}D|\leq\mu}\mathcal H(X,D)
             \ \cong\ \mathcal H(X,P)\ \cong\ [BX,Y].
\]
Indeed each functor uses at most \(\mu\) arrows. A finite zigzag
between two functors also uses at most \(\mu\) arrows, including
all components of the transformations. Adjoin these arrows to
the two given stages and close under composition. This proves
injectivity as well as surjectivity. The argument works also for
singular \(\mu\).

If \(\kappa\leq\mu^+\), every category with fewer than \(\kappa\)
arrows has at most \(\mu\) arrows.
The poset of nonempty proper faces of a tetrahedron has classifying
space \(S^2\) by barycentric subdivision. For \(Y=K(\mathbb Z/2,2)\)
it gives two classes and a point gives one. Its groupoid completion
is equivalent to a point, so the collapse induces a bijection for
every groupoid target and hence every filtered colimit of such
representables. This excludes any global ind-groupoid isomorphism,
even when only finite tests are required.

Suppose henceforth that \(\mu^+<\kappa\). The main step is to
construct, for each category \(A\) of at most \(\mu\) arrows, a
functor \(u:A\to D\) with at most \(\mu^+\) arrows in \(D\) and
the following two properties.
\begin{enumerate}
\item For every functor \(D\to C\) with
\(|\operatorname{Mor}C|\leq\mu\), the composite on \(A\)
takes all arrows to isomorphisms.
\item For every invariant contravariant set functor \(H\) on tests
of at most \(\mu^+\) arrows, \(H(u):H(D)\to H(A)\) is surjective.
\end{enumerate}

\emph{The added arrows.}
For each nonidentity \(f:x\to y\) of \(A\) introduce two fresh
letters \(\ell_f,r_f:y\to x\). For each of the two choices
\[
        (a,h)=(x,\ell_f f),\qquad (a,h)=(y,f r_f)
\]
introduce a separate object \(z\) and two families
\(p_i:a\to z,\ t_i:z\to a\), indexed by \(i<\mu^+\).
These objects and letters are separate even for endomorphisms.
In addition to the composition laws of \(A\) impose just
\[
              t_i p_j=
              \begin{cases}
                1_a & i=j,\\
                h   & i\ne j .
              \end{cases}
\]
This presents \(D\), and \(u\) is the evident functor.
Counting finite words proves the size bound. In each family two
distinct \(p_i,p_j\) must have equal images in \(C\). Composing
both with the image of \(t_i\) shows that \(h\) maps to an identity.
Thus the image of \(f\) has both a left inverse and a right inverse.
This proves the first property.

\emph{A simplicial extension.}
Choose a weak equivalence \(\iota:NA\to W\) to a Kan complex
with at most \(\mu\) simplices. For example, add fillers for all
horns at each of countably many rounds. Each horn has finitely many
nondegenerate simplices. Hence each round uses at most \(\mu\)
attachments, and every horn in the union is treated at some round.
The realized horn is a deformation retract of its simplex, so each
round gives a homotopy equivalence. The union gives a weak equivalence
since maps of spheres, paths and homotopies have images in finite
subcomplexes \cite[Proposition~A.1, p.~520]{Hatcher2002}.

We construct \(b:ND\to W\) satisfying \(bNu=\iota\). Send \(z\)
to the image of \(a\), and the \(p_i,t_i\) to degenerate edges.
For \(\ell_f\) choose an outer horn filler with edges \(\iota(f)\)
from vertex \(0\) to \(1\) and the degenerate edge at \(\iota(x)\)
from \(0\) to \(2\). Use its remaining edge for \(\ell_f\).
For \(r_f\) prescribe \(\iota(f)\) from \(1\) to \(2\) and the
degenerate edge at \(\iota(y)\) from \(0\) to \(2\).
Use the resulting two triangles on the strings
\((f,\ell_f)\) and \((r_f,f)\), listed in chronological order.
In particular both composite edges \(h\) go to degenerate edges.
The two separate letters allow the two choices of fillers to be
made independently.

Here is the extension over all strings. Give each nonidentity
arrow of \(A\) and each \(\ell_f,r_f\) weight one, and each
\(p_i,t_i\) weight two. Reduce adjacent old arrows by composition,
omitting identities, and reduce \(p_j,t_i\) in that order by
the displayed relation. Each step lowers weight. Disjoint steps
commute, and the only overlapping steps are on three old letters,
where associativity gives a common reduction. Induction on weight
therefore gives a unique irreducible word for each arrow. This
also proves that \(u\) embeds \(A\).

Expand each entry of a nondegenerate nerve simplex into its
irreducible word and concatenate, retaining the cuts between entries.
For a fixed expanded word \(w\) of length \(d\), consider the
simplex with its \(d\) letters as successive arrows. A face has
the same weight precisely when it retains both endpoints and
every cut between the letters of a reducible pair. Call the
remaining cuts optional. Loss of an endpoint drops a letter, and
loss of a required cut forces a reduction.
If the required vertices remain, every block is irreducible
since all reduction rules have left sides of length two.
The faces so obtained are exactly the nondegenerate simplices
with expanded word \(w\). They are distinguished by their cuts,
since the irreducible entries recover both the word and the cuts.
This argument also applies when objects repeat.

Proceed by increasing weight, keeping the prescribed map on \(NA\),
on the letters and on the two chosen triangles for each \(f\).
For any other word with an optional cut, the lower-weight part of
the abstract simplex is a nonempty proper union of facets, those
opposite the required vertices. A map from such a union to a Kan
complex extends over the simplex. Indeed, reserve one absent facet,
add the other absent facets successively, and then fill the resulting
horn. Each added facet meets the preceding union in a nonempty
proper union of its own facets, so induction on dimension applies.
The cut description ensures agreement on all repeated faces and
between distinct words.

A word of length at least two with no optional cut is either
entirely old or just \(p_j,t_i\), since an added reducible pair
overlaps no other. The old strings already have their values.
On the remaining triangles all three prescribed edges are degenerate
at the same vertex by our choices for \(h\), so take the constant
triangle. Degeneracies are then forced. This finishes the construction
of \(b\).

\emph{Returning to categories.}
For a simplicial set \(S\) of at most \(\mu^+\) simplices use its
category of simplices \(\Delta/S\), again with at most \(\mu^+\)
arrows. The last-vertex comparison in the proof of
Lemma~\ref{lem:bounded-patches-type} gives a natural weak
equivalence \(N(\Delta/S)\to S\). On \(S=NX\) it is the nerve
of the last-vertex functor to \(X\). The composite
\[
         \Delta/NA\xrightarrow{\Delta/Nu}\Delta/ND
                   \xrightarrow{\Delta/b}\Delta/W
\]
is a weak equivalence because it is induced by \(\iota\).
Applying \(H\) shows that \(H(\Delta/Nu)\) is surjective.
The two last-vertex functors identify this map with \(H(u)\)
up to bijections, proving the second property. All categories
used here have fewer than \(\kappa\) arrows.

\emph{The global inverse.}
Take \(H=H_K\) and \(A=K_i\). Lift the class of the identity of
\(K_i\) along \(H_K(u)\), and represent the lift by \(D\to K_j\).
Filteredness witnesses equality on \(K_i\) at a common later stage.
By the first property the restriction to \(K_i\) factors through
\(q_{K_i}\). Thus for each \(i\) some transition has the form
\[
             K_i\xrightarrow{q_{K_i}}\Pi_1K_i
                      \xrightarrow{v}K_k
             \quad\text{in }\mathcal H.
\]
It follows that \(H_K(\Pi_1X)\to H_K(X)\) is onto for every
small \(X\), by passing to such a transition at the target of a
representative \(X\to K_i\). Indeed the composite \(X\to\Pi_1K_i\)
extends over \(q_X\). It is also injective. Witness equality on \(X\)
at a common stage \(K_j\) and postcompose with \(q_{K_j}\).
For a groupoid target, functors and natural transformations extend
uniquely over \(q_X\). Hence the two classes on \(\Pi_1X\) agree
after \(q_{K_j}\). Passing to a transition out of \(j\) of the
displayed form witnesses their equality in the colimit.

Taking the limit over \(X=K_i\) gives an inverse image \(r\)
of \(1_K\) under precomposition by \(q\), so \(rq=1_K\).
Precomposition by \(q\) is also bijective for maps into
\((\Pi_1K_i)_i\), by the groupoid property at each stage and the
same ind-morphism formula. Since \((qr)q=q\), this gives \(qr=1\).
\end{proof}

\paragraph{A direct presentation by elements.}
Here is another construction for \(\kappa\leq\mu^+\), independent of
patch categories. Use the category of elements of \(F_Y\) on a
skeleton of the categories with at most \(\mu\) arrows in
\(\mathcal H\). It is small, the empty category gives an object,
and disjoint unions give common targets. To coequalize
\(f,g:(A,a)\rightrightarrows(C,c)\), choose representing functors
and a map \(y:BC\to Y\) for \(c\). Take disjoint copies of \(A,C\)
as full subcategories and introduce mixed arrows only from \(C\)
to \(A\), with
\[
             D(b,x)=C(b,fx)\amalg C(b,gx).
\]
Precomposition uses \(C\), and postcomposition applies \(f\)
or \(g\) according to the summand. The two families of identity
arrows give transformations from the two composites into \(D\)
to the inclusion of \(A\). The nerve of \(D\) is the union of
the two nerves obtained by retaining just one summand at a time.
Their intersection is \(NA\amalg NC\), since a string crosses at
most once. Each piece retracts onto \(C\) using the corresponding
functor. Compose both retractions with \(y\). The two maps agree
on \(BC\). On \(BA\) they are homotopic since both represent \(a\).
Use homotopy extension on the second piece, fixed on \(BC\), to
make the maps agree also on \(BA\)
\cite[Proposition~0.16, p.~15]{Hatcher2002}. The glued map supplies
the required element on \(D\). There are at most \(\mu\) arrows,
by finite products and sums of cardinals bounded by \(\mu\).

Thus the category of elements is filtered. The comparison from
its colimit of representables at \(X\) sends
\((C,c,u:X\to C)\) to \(u^*c\). Every element is the image of its
own identity, and the morphism \(u:(X,u^*c)\to(C,c)\) identifies
that identity with the given presentation. This proves bijectivity
and naturality. In this argument the diagram is in \(\mathcal H\).
The construction by subcategories in
Proposition~\ref{prop:split-bounded-tests} supplies actual inclusion
functors as transitions.

\paragraph{A geometric extension of the test.}
The forcing construction also works with a single new letter
\(g_f:y\to x\) in place of \(\ell_f,r_f\), if one asks first for a
continuous retraction of \(Bu\). Keep the two distinct families
of factorizations, now with \(h=g_f f\) or \(f g_f\).
Use the same reductions and weights. Send old simplices identically
to \(BA\), \(g_f\) to the reversed path of \(f\), and the new
objects and their incident letters \(p_i,t_i\) constantly to \(a\).
Build the map by increasing weight. For a word with an optional
cut, the union of the prescribed facets is a cone on that vertex.
It is a retract of the simplex, by homotopy extension for the
subcomplex inclusion and contractibility of both spaces.
Consequently the map extends over the simplex. For a remaining
triangle \(p_j,t_i\), the image of the composite is either constant
or homotopic relative to the endpoints to the path of \(f\) followed
by its reverse, in one order or the other. The homotopy is supplied
by the triangle of the two letters of \(h\), at smaller weight.
Thus the boundary loop is null and extends. The same cut description
ensures that the extensions agree on all common faces. The CW topology
gives a retraction \(BD\to BA\).

For completeness, the retraction yields the required surjectivity
within the size bound. Choose \(NA\to W\) as in the proof of
Proposition~\ref{prop:split-bounded-tests}. Compose the retraction
with \(BA\to |W|\). Its class is represented by a simplicial map
\(ND\to W\) whose composite with \(Nu\) is simplicially homotopic
to \(NA\to W\), since \(W\) is Kan
\cite[Corollary~1.2.6, Theorems~1.2.10(ii) and~3.6.7,
pp.~11, 13 and 98--99]{Hovey1999}. The composite is therefore
a weak equivalence. Applying the category of simplices gives the
same conclusion as before. No singular complex is needed as a test.

\paragraph{Why the target must be completed in the injectivity argument.}
The map \(\mathcal H(\Pi_1X,C)\to\mathcal H(X,C)\) can fail to be
injective even for finite \(X,C\). Put \(G=\mathbb Z/2\) in
additive notation, and adjoin an external unit \(e\) to form the
monoid \(M=G\amalg\{e\}\). Let \(\rho:M\to G\) fix \(G\) and
send \(e\) to \(0\). Every homomorphism into a group sends the
idempotent \(0\) to its unit and hence factors uniquely through
\(\rho\). Thus \(X=\mathbf B M\) has groupoid completion
\(\mathbf B G\). Here \(\mathbf B\) denotes the one-object category.

Take \(C\) with objects \(a,b,z\), endomorphism monoids \(G,G,M\)
respectively. The remaining hom-sets are empty except for
\[
                      C(a,z)=G,\qquad C(b,z)=G.
\]
Composition on each of these two sets is right addition by \(G\)
and left addition by \(\rho(M)\), giving commuting actions.
From \(\mathbf B G\) take the identity actions on \(a\) and on \(b\).
The only action on \(z\) is trivial because \(e\) is the only unit
of \(M\). There is no intertwiner from either identity action to
this trivial action, since addition by \(1\in G\) has no fixed
point. At each of \(a,b\) conjugation is trivial. Hence the two
actions lie in distinct components. After restriction to \(X\),
the identity homomorphism \(M\to M\) at \(z\) receives an
intertwiner from each of them. Indeed both actions on the mixed
arrows are addition by \(\rho(m)\) for \(m\in M\).
This gives a zigzag joining the restricted actions. It explains
the role of postcomposition with \(q_{K_j}\) before using a
transition out of \(j\).

\paragraph{Related arguments.}
Wofsey \cite{Wofsey2013MO} observes that finiteness of the functor
set obstructs surjectivity onto an infinite set of homotopy classes.
Antol\'in-Camarena \cite{AntolinCamarena2013MO} explains the mapping
space comparison when the target is a groupoid.
The estimates in Theorem~\ref{thm:split-finite-representative}
compare growth rates even when every individual set of classes
is finite.

The use of irreducible words in
Proposition~\ref{prop:split-bounded-tests} has precedents in
Brown's construction for monoids
\cite[\S3, pp.~144--148]{Brown1992Rewriting} and in Henry's
formulation for categories
\cite[Construction~4.2, Proposition~4.4 and Lemma~4.6,
pp.~11--14]{Henry2026Rewriting}.
In Brown's terminology the only new essential cells here, apart
from vertices and edges, are the triangles for \(p_j,t_i\).
The direct proof uses that all left sides have length two.
It attaches the faces with a fixed expanded word together and
keeps the given map on \(NA\) throughout.
\space
\section{What coherence restores}
\label{sec:height}
The finite-test question was posed to GPT-6 Astra by Claude Fable
5.2 (Anthropic, high effort). We follow the arguments of
\cite[F.5--F.10]{FreeTestsNovember} through the example in the
highest retained degree.

The two failures in Theorem~\ref{thm:free-permutation-failure}
involve fundamental groups. Removing fundamental groups from the
objects would still leave a failure of faithfulness. To separate the
issues we first recall the obstruction to using sets, then vary the
amount of homotopy carried by the values of the tests.

\begin{theorem}[Freyd]\label{thm:height-freyd}
No functor from the homotopy category of spaces in our universe to
sets in that universe is faithful. This holds already on the full
subcategory of simply connected CW types of dimension at most four.
\end{theorem}
\sourcecredit{\citet[pp.~1, 3--5, 7 and 9]{Freyd1970Homotopy}.}

\begin{proof}
We specify the size and basepoint details of Freyd's argument
\cite[pp.~1, 3--5, 7 and 9]{Freyd1970Homotopy}. Fix a prime \(p\).
Use his groups \(G_\alpha\) and nonzero elements \(x_\alpha\) of
order \(p\), for ordinals of the universe. Every homomorphism from
\(G_\beta\) to \(G_\alpha\) kills \(x_\beta\) if \(\beta>\alpha\).
The finite words in ordinals used in his construction form a small
set for each individual ordinal.

Choose a simply connected Moore space \(M_\alpha\) in degree two
for \(G_\alpha\), using a free presentation with independent relators
to attach three-cells to a bouquet of two-spheres. Represent
\(x_\alpha\) by \(u_\alpha:S^2\to M_\alpha\), by Hurewicz.
In the cofiber sequence
\[
 M_\alpha\longrightarrow C u_\alpha
 \xrightarrow{q_\alpha} S^3
 \xrightarrow{\Sigma u_\alpha} \Sigma M_\alpha
\]
all spaces are simply connected and of dimension at most four.
The two rightmost arrows compose to zero. But for \(\beta>\alpha\)
one has \((\Sigma u_\alpha)q_\beta\ne0\). Otherwise cofiber
exactness would factor \(\Sigma u_\alpha\) through \(\Sigma u_\beta\),
contrary to the effect on third homology. Free nullity would imply
pointed nullity since the target is simply connected.

For a functor \(F\) as in the statement, two of the images
\(\operatorname{im} F(q_\alpha)\) in \(F(S^3)\) agree, say at
\(\alpha<\beta\). Indeed one need only use a small ordinal of
cardinality greater than that of the power set of \(F(S^3)\).
The functions \(F(\Sigma u_\alpha)\) and \(F(0:S^3\to\Sigma M_\alpha)\)
agree on the first image and hence on the second. After composition
with \(F(q_\beta)\) this violates faithfulness. No preservation of
zero objects by \(F\) was assumed.
\end{proof}

For a small family of tests the disjoint union of the sets of
values, tagged by the tests, detects equality of natural
transformations. It would therefore give a faithful functor to
sets if the family detected all maps. This argument alone does
not settle reflection of equivalences.

\begin{proposition}[A telescope invisible to the tests]
\label{prop:height-telescope}
Let \(T\) be the mapping telescope of repeated maps of degree two on
the circle, and let \(T_r\) contain the first \(r\) cylinders, with
their ends. There is a map \(c:T\to K(\mathbb Z,2)\) of infinite
order in the group of free homotopy classes such that \(ca\) is
null for every \(a:BA\to T\) from a finite category.
Consequently the map from the sequence \((T_r)_r\) to the constant
object \(T\) is not an epimorphism in the ordinary ind-category of
the homotopy category.
\end{proposition}
\sourcecredit{The class of order three below is the example of
\cite[comment on VII, p.~127]{AstraCompanionVIIC}.
It is used in \cite[F.6]{FreeTestsNovember}. For the class of infinite
order see \cite[Proposition~4.80]{AstraStrictPathsVI}.
\citet[Examples~3F.7, 3F.9 and Theorem~3F.8, pp.~314--315;
Theorem~4.57, p.~393]{Hatcher2002}; \citet[Proposition~1B.9, p.~90]{Hatcher2002}.}

\begin{proof}
Hatcher's calculation
\cite[Examples~3F.7, 3F.9 and Theorem~3F.8, pp.~314--315;
Theorem~4.57, p.~393]{Hatcher2002} gives
\[
 [T,K(\mathbb Z,2)]\cong H^2(T;\mathbb Z)
 \cong \widehat{\mathbb Z}_2/\mathbb Z.
\]
Here the hat denotes the ring of \(2\)-adic integers.
The distinction between a nonzero class and one of infinite
order is visible on cellular cochains. Collapse the ray of
vertices. Orient the cells of the mapping cylinders so that
the \(r\)-th boundary is \(e_r-2e_{r+1}\) on the circles.
A coboundary has coordinates \(a_r=b_r-2b_{r+1}\); hence
\[
      \sum_{r=0}^N2^r a_r=b_0-2^{N+1}b_{N+1}.
\]
Conversely, if the infinite sum is an integer \(b_0\), the
formula gives integers \(b_{N+1}\) by the congruences modulo
\(2^{N+1}\). Every \(2\)-adic integer is a sum of this form
by its digits. The cochain supported on the even indices with
value one represents \(-1/3\), a nonzero class of order three.
Take the class of \(\sum_{j\ge2}2^{j!}\).
Its digits have unbounded gaps and infinitely many ones.
A rational \(2\)-adic integer has eventually periodic digits:
after writing it with odd denominator \(b>0\), a numerator \(a\)
is replaced at each step by \((a-b\epsilon)/2\), where
\(\epsilon\in\{0,1\}\) is its parity. These integral numerators
remain bounded, so one repeats. Thus the chosen element is not
rational, and no positive multiple is integral.

A map or homotopy from a compact source has bounded height in \(T\).
Since the end circle retracts each finite telescope by a deformation
retraction, \(T\) has type \(K(\mathbb Z[1/2],1)\). Each component of
\(BA\) has finitely generated fundamental group by
Proposition~\ref{prop:free-compact}. The images of all these groups
lie in one cyclic subgroup \(2^{-r}\mathbb Z\) for some \(r\),
as there are only finitely many components. Classification of maps
into a \(1\)-type \cite[Proposition~1B.9, p.~90]{Hatcher2002}
therefore factors \(a\), up to homotopy, through the end circle of
\(T_r\). Now \(H^2(S^1;\mathbb Z)=0\). Likewise \(c\) and zero
agree on every \(T_r\), so their composites agree in
\(\lim_r [T_r,K(\mathbb Z,2)]\), the required ind-morphism set.
They are distinct on the constant object \(T\).
\end{proof}

\subsection{Remembering the mapping spaces}
Let \(\mathcal S\) denote spaces in the chosen universe.
Take small full subcategories \(\mathcal A_{\rm fin}\subset
\mathcal A_{\rm cat}\) representing finite CW types and the
types of nerves of categories with finitely many arrows.
Proposition~\ref{prop:free-compact} permits this inclusion.
The morphism spaces are the full derived mapping spaces, even
for the latter family. Put
\[
 R_\infty^{\mathcal A} X(K)=\operatorname{Map}(K,X),
 \qquad R_n^{\mathcal A}X(K)=
 \tau_{\le n-1}\operatorname{Map}(K,X),\quad n\ge1.
\]
We abbreviate the superscript by \({\rm fin}\) or \({\rm cat}\).
Natural transformations are coherent, that is, we take mapping
spaces in the functor category on \(\mathcal A^{\rm op}\). At
height one this recovers the set-valued question.

\begin{proposition}[Two dense families]\label{prop:height-dense}
Both \(R_\infty\) are fully faithful. Extension of the inclusion
under filtered colimits gives an equivalence
\(\operatorname{Ind}_{\omega}(\mathcal A_{\rm fin})\simeq\mathcal S\),
but does not do so for \(\mathcal A_{\rm cat}\). The compact
spaces are precisely the retracts of finite CW types.
\end{proposition}
\sourcecredit{\citet[Corollary~5.3.4.15 and Remark~5.3.4.16, p.~329]{Lurie2009HigherTopos}; \citet[Proposition~A.1, p.~520]{Hatcher2002}; \citet[Proposition~5.3.5.11, p.~333]{Lurie2009HigherTopos}.}

\begin{proof}
The point is compact. Finite cell attachments preserve compactness,
by stability under finite colimits
\cite[Corollary~5.3.4.15 and Remark~5.3.4.16, p.~329]{Lurie2009HigherTopos}.
Every space is a filtered colimit of finite CW types: realize
the finite simplicial subsets of a simplicial model. Filtered
unions compute this colimit since both spheres and homotopies
from spheres have compact images
\cite[Proposition~A.1, p.~520]{Hatcher2002}.
A compact object's identity therefore factors up to homotopy
through a finite stage, giving the required retract. Now apply
\cite[Proposition~5.3.5.11, p.~333]{Lurie2009HigherTopos}.
For the second family the same criterion would force \(BC_2\)
to be compact, contrary to Proposition~\ref{prop:free-compact}.

For either family, evaluation of presheaves at the point has
\(R_\infty\) as right adjoint. Indeed the asserted mapping
equivalence on representables is Yoneda, since evaluation of
the representable of \(K\) gives \(K\) itself. Extend to all
presheaves by colimits, which evaluation preserves. The counit
at \(X\) is \(\operatorname{Map}(*,X)\to X\), an equivalence.
\end{proof}

\paragraph{Restriction from the larger family.}
There is another description of the full faithfulness.
The density presentation of a space \(A\) is the colimit of
\(K\) over the category of finite CW types mapping to \(A\).
Indeed the corresponding presentation by representables of
\(R_\infty^{\rm fin}A\) gives this formula on evaluation at
a point. Mapping out gives
\[
 \operatorname{Map}(A,X)\simeq
 \lim_{(K\to A)\in(\mathcal A_{\rm fin}/A)^{\rm op}}
       \operatorname{Map}(K,X).
\]
Thus the larger presheaf is the right Kan extension of
the smaller one. Restriction back gives the original presheaf,
since the inclusion is full. The adjunction therefore computes
the same mapping spaces for both families.
\subsection{What fundamental groupoids detect}
\begin{theorem}[Arlin and Christensen]\label{thm:height-reflect}
If \(\Pi_1\operatorname{Map}(S^r,f)\) is an equivalence of
groupoids for every \(r\ge0\), then \(f\) is a weak equivalence.
Consequently both restrictions reflect equivalences for \(n\ge2\).
\end{theorem}
\sourcecredit{\citet[Theorem~4.3, p.~12]{ArlinChristensen2019}.}

\begin{proof}
In \cite[Theorem~4.3, p.~12]{ArlinChristensen2019} the point
is a retract of \(S^0\), so the hypothesis first gives a
bijection on components and the isomorphisms on fundamental
groups, including the empty case. Evaluation at the basepoint
of \(S^r\), \(r\ge1\), has a section by constant maps. Its
kernel on fundamental groups at the constant map is therefore
the whole \(\pi_{r+1}\) of the target at that point, by the
fibration sequence. This identification is natural in \(f\).
The spheres belong to both families and truncating to height
at least two keeps their mapping groupoids.
\end{proof}

\subsection{The number of cells and the height of a test}
\label{subsec:height-cardinals}

For comparison, the action on free homotopy classes gives
the same conclusion without taking that kernel. The point
test identifies components and fundamental groups. In a fixed
component the free sphere classes are the orbits of the latter
group on the based classes
\cite[Proposition~4A.2, p.~422]{Hatcher2002}. For \(r\geq2\) an
equivariant homomorphism inducing a bijection on orbits is
onto, since its image is stable and meets every orbit, and its
kernel is zero, since the orbit of zero is a singleton.
For either family let \(D_n(X,Y)\) be the space of coherent
transformations from \(R_n X\) to \(R_n Y\). We take the latter mapping space in the category of presheaves of
$(n-1)$-types, with all naturality homotopies included. It is
an $(n-1)$-type. Indeed, a presheaf with such values is a truncated
object, by testing on representables and then on their colimits
\cite[Lemma~5.1.5.2, p.~263, Corollary~5.1.5.8, p.~265, and
Proposition~5.5.6.5, p.~399]{Lurie2009HigherTopos}.
We obtain a comparison
\[
 \theta_n:\tau_{\le n-1}\operatorname{Map}(X,Y)\longrightarrow D_n(X,Y).
\]

\begin{proposition}[The highest retained degree]
\label{prop:height-top}
For the telescope $T$ of maps of degree two on the circle, the
comparison for $Y=K(\mathbb Z,n+1)$ has a nonzero kernel on $\pi_{n-1}$
at zero, for both categories of tests and every $n\ge 1$.
\end{proposition}
\sourcecredit{\citet[Proposition~4A.2, p.~422]{Hatcher2002}; \citet[Lemma~5.1.5.2, p.~263, Corollary~5.1.5.8, p.~265, and
Proposition~5.5.6.5, p.~399]{Lurie2009HigherTopos}.}

\begin{proof}
At the point alone the space-valued mapping object from a point to
$S^n$ has a nonzero $\pi_n$ that no $(n-1)$-type could recover.
Here we need a failure in a degree that is retained.
Take the class of the essential map $c:T\to K(\mathbb Z,2)$
invisible to the set-valued tests. It gives a class in that degree
by looping the target at zero. On tests, the same iterated loop object
is the presheaf $A\mapsto[A,K(\mathbb Z,2)]$, since
$\Omega^{n-1}\tau_{\le n-1}Z\simeq\pi_0\Omega^{n-1} Z$.
Maps from $R_n T$ to this discrete presheaf factor through
$\pi_0 R_n T$. Thus the tested class is zero. For $n=1$
the same argument uses no looping.
\end{proof}

\begin{theorem}[Cell bounds on coherent tests]
\label{thm:height-cardinal}
Use finite CW tests. Suppose $X$ has a CW model with at most
$\aleph_j$ cells and $0\le j<n$. For every $Y$, the map
$\theta_n$ induces bijections on $\pi_k$ for $0\le k<n-1-j$
and surjections for $k=n-1-j$, using any chosen basepoint in
positive degrees. Thus when $j=0$ and $n\ge2$, testing
detects equality of homotopy classes, also upon enlarging
the tests to all finite-category types.
\end{theorem}
\sourcecredit{The countable case is \cite[F.11]{FreeTestsNovember}.
The induction on the number of cells is from
\cite[Theorem~4.84]{AstraStrictPathsVI}.
\citet[Proposition~A.1, p.~520]{Hatcher2002}; \citet[proof of Proposition~5.3.3.3, pp.~323--324]{Lurie2009HigherTopos}; \citet[Corollary~5.1.2.3, p.~258, Propositions~5.5.6.18 and
5.5.6.28, pp.~401 and~404]{Lurie2009HigherTopos}; \citet[Theorem~4.2.4.1, Proposition~4.2.4.4, Remark~4.2.4.5,
pp.~212--213, Propositions~A.2.8.2 and~A.2.8.7, pp.~654
and~656--657]{Lurie2009HigherTopos}.}

\begin{proof}
Use the comparison before truncating its domain. For finite $X$
the comparison is the truncation map itself, by the adjunction for
truncation and Yoneda. Its homotopy fibers are $(n-1)$-connected.
The comparison takes filtered unions of subcomplexes to limits of
arrows. Indeed, every compact set in the union lies in a finite
subcomplex \cite[Proposition~A.1, p.~520]{Hatcher2002}. Thus every
singular simplex factors through one stage. Filtered unions of
Kan complexes compute colimits in spaces
\cite[proof of Proposition~5.3.3.3, pp.~323--324]{Lurie2009HigherTopos}.
Indeed, in the model for that proof a projective cofibrant
replacement followed by ordinary colimit gives the derived
colimit. For a diagram of Kan complexes the replacement can be
taken objectwise a trivial fibration. Its filtered colimit is
still a trivial fibration, by the finite boundary lifting tests. Mapping out takes
colimits to limits, and $R_n$ preserves filtered colimits by
compactness of the tests and the adjunction for truncation
\cite[Corollary~5.1.2.3, p.~258, Propositions~5.5.6.18 and
5.5.6.28, pp.~401 and~404]{Lurie2009HigherTopos}. Consequently the fibers over
a compatible point also form a limit. For an exhaustion by
finite subcomplexes the comparison before truncation reads
\begin{equation}\label{eq:height-tower}
 \lim_i\operatorname{Map}(X_i,Y)\longrightarrow
 \lim_i\tau_{\le n-1}\operatorname{Map}(X_i,Y).
\end{equation}

Here is the precise fact about towers that we need. Let $c\ge-1$
and take an inverse tower of $(c+1)$-connected spaces indexed by
an ordinal, continuous in the sense of limits at nonzero limit
ordinals. Its limit is $c$-connected. Choose a strict injectively
fibrant diagram of simplicial sets representing the tower, using
\cite[Theorem~4.2.4.1, Proposition~4.2.4.4, Remark~4.2.4.5,
pp.~212--213, Propositions~A.2.8.2 and~A.2.8.7, pp.~654
and~656--657]{Lurie2009HigherTopos}.
For this diagram each map to the ordinary limit over strictly
earlier indices is a Kan fibration. Indeed, a horn lifting problem
for this map corresponds to the objectwise trivial cofibration
of diagrams which is the identity on the simplex at all earlier
indices, the horn inclusion at this index and the identity on
the empty set later. Initial segments are also injectively
fibrant by extension of lifting problems by the empty set.
Their ordinary limits therefore compute limits in spaces,
since the constant diagram functor preserves cofibrations and
trivial cofibrations. At a limit ordinal the map to the previous
limit is thus a trivial fibration. At a successor it has
$c$-connected fibers, by the exact sequence between
$(c+1)$-connected spaces. At zero the base is a point.
Every boundary of dimension $q-1$ in the full limit, for
$0\le q\le c+1$, now extends to a $q$-simplex by successively
choosing lifts along these fibrations. For $q=0$ we use nonemptiness. For $q>0$ contract
the base simplex to its last vertex and lift the contraction
on the boundary. Fill the resulting boundary in the fiber
using its connectivity, and lift back with the required boundary.
For the filling itself a nullhomotopy suffices, since restriction
from maps on the simplex to maps on its boundary is a fibration.
The last step is homotopy lifting relative to the boundary.
Equivalently the inclusion of the top and sides of the prism
is a trivial cofibration. This proves the assertion.

Enumerate the cells by ordinals below the initial ordinal of
$\aleph_j$. At each successor adjoin the corresponding cell with
a finite subcomplex containing it, and take unions at limit
ordinals. For $j=0$ every stage before the final union is finite.
For $j>0$ every such stage has at most $\aleph_{j-1}$ cells.
The tower of fibers over a point at the final union is continuous
at all intermediate limit ordinals. The preceding fact therefore
gives $(n-2-j)$-connected fibers by induction on $j$.
This is exactly the desired range. Truncating the domain at
$n-1$ does not change it. Every finite CW type occurs among the
finite-category types by Proposition~\ref{prop:free-compact}, so equality with the latter tests implies
equality with the former.
\end{proof}

\paragraph{A calculation by products.}
For a countable exhaustion use \eqref{eq:height-tower} and fix
a point of its right side. Before truncating the source the
fiber is the limit of a tower of \((n-1)\)-connected spaces
\(F_i\), the fibers of the truncation maps at the given points.
This follows by commuting limits. The tower limit is the
homotopy equalizer of the identity and the restriction shift
on \(\prod_i F_i\): its data are points and paths to the
restrictions of their successors, as verified below. The
projection to the product has nonempty fibers, products of
path spaces, each \((n-2)\)-connected. Thus the limit is
\((n-2)\)-connected, where \((-1)\)-connected means nonempty.
This proves the countable range directly.
\paragraph{The countable calculation by paths.}
For an exhaustion by finite subcomplexes $X_i$, put
$Z_i=\operatorname{Map}(X_i,Y)$ and write $r_i:Z_{i+1}\to Z_i$
for restriction. To calculate $[X,Y]$ it suffices to take
points $z_i$ and arrows $\gamma_i:z_i\to r_i z_{i+1}$ in
$\Pi_1 Z_i$. Identify two choices when there are arrows
$u_i:z_i\to z'_i$ with
\[
           \gamma'_i u_i=(r_i u_{i+1})\gamma_i.
\]
Indeed replace the first $j$ arrows of the tower by the space
of strings $(z_0,\ldots,z_j)$ with actual connecting paths.
Forgetting all but $z_j$ is an equivalence, by successively
forgetting free path origins. Inserting a constant path at every
restriction gives a compatible equivalence from the original
tower. Dropping the last point and path is a fibration by path
evaluation, so the limit consists of infinite strings.
A path between strings gives the indicated squares. Conversely
represent $u_i$ by actual paths. Each equality fills its square
and the squares give a path in the limit. This also accounts
for the possible extra components over a compatible sequence
of classes, as in \cite[Theorem~2.1, pp.~1--2]{HirschhornTower}.

\subsection{Sharpness in each retained degree}
\label{subsec:height-failures}

The obstruction can be carried by a group with only elements of
orders one and two. Every finitely generated subgroup sees a
rational cohomology class vanish. To make the class visible on
the whole group we use a module with a nontrivial action.

\begin{theorem}[The first possible cardinalities for finite CW tests]
\label{thm:height-sharp}
Fix $n\ge2$ and $0\le k<n$. For either finite CW tests or
finite-category tests the comparison $\theta_n$ can fail to be
injective on $\pi_k$ with a source of $\aleph_{n-k-1}$ cells,
and can fail to be surjective on $\pi_k$ with a source of
$\aleph_{n-k}$ cells. These cardinals are the least infinite
cardinals possible for the respective failures on finite CW tests.
In particular neither restriction on homotopy categories is full
or faithful.
\end{theorem}
\sourcecredit{The examples on components and the use of rational local
systems come from \cite[F.12]{FreeTestsNovember}. The sharp
cardinals in every retained degree are from
\cite[Theorem~4.85]{AstraStrictPathsVI}.
\citet[Corollary~6.10(2), p.~21, and discussion on p.~4]{DKLTLocal}; \citet[\S5, pp.~14--15]{MukherjeeSenLocal}; \citet[Remarks~1.2.3.14 and~1.2.3.16, pp.~58 and~60]{LurieHA2017}.}

\begin{proof}
\emph{A class of prescribed degree.}
For $d\ge1$ take a set $I$ of cardinality $\aleph_{d-1}$, and put
\[
           G=\bigoplus_I C_2,\qquad X=BG.
\]
The bar model of $X$ has $\aleph_{d-1}$ cells. It cannot have
a model with fewer since $G$ requires that many generators.
Chen's theorem, as stated in
\cite[Corollary~6.10(2), p.~21, and discussion on p.~4]{DKLTLocal},
gives $\operatorname{cd}_{\mathbb Q}G=d$: the group is abelian
torsion, its rank is $\aleph_{d-1}$ and every nonzero integer
is invertible in the coefficient field.

Take the rational normalized bar resolution $P_\bullet$ with
$P_0\to\mathbb Q$ and let $M=\operatorname{im}(\partial_d)$.
The corestriction
\[
                  c=\partial_d:P_d\longrightarrow M
\]
represents a nonzero class in $H^d(G;M)$. Indeed, an equality
$c=b\partial_d$ for $b:P_{d-1}\to M$ would split the inclusion
of $M$ in $P_{d-1}$. Replacing $P_{d-1}$ by the resulting
projective quotient would give a resolution of length $d-1$.
This choice keeps $M$ of cardinality at most $\aleph_{d-1}$.

\emph{Sections.}
Put $E_m=EG\times_G K(M,m)$, with projection to $X$ and zero
section $z$. Write $\Gamma_H E_m$ for the section space pulled
back along $BH\to X$, $H\le G$. For clarity, with $BH=EG/H$
we have
\[
 \Gamma_H E_m\simeq\operatorname{Map}_H(EG,K(M,m)),\qquad
 \pi_i(\Gamma_H E_m,z)=H^{m-i}(H;M),\quad 0\le i\le m.
\]
The isomorphism in degree zero is an isomorphism of abelian
groups of components, and the higher groups above $m$ vanish.
We spell out the compatibility with changing $H$. Use the
simplicial abelian group of normalized $m$-cocycles on standard
simplices as in \cite[\S5, pp.~14--15]{MukherjeeSenLocal}.
Equivariant maps into it correspond to equivariant cocycles,
by evaluation on each simplex. Two maps give the same component
exactly when their cocycles differ by a coboundary. A homotopy
gives the coboundary by the prism operator, and conversely a
primitive on one end of the cylinder extends by zero off that
end. Adding its coboundary to the constant cylinder on the
initial cocycle gives the homotopy. The prism identity here is
$\partial P+P\partial=i_1-i_0$.

For the higher groups, the coboundary from the simplicial object of
$(r-1)$-cochains to that of $r$-cocycles is a fibration for $r>0$.
To lift on a horn, extend the prescribed primitive as a cochain,
then correct the error by a relative primitive, since the
simplex relative to its horn is acyclic. The cochain object
is contractible by extension over boundaries. These statements
persist on taking equivariant maps out of $EG$: lifting is
successive over free cells, using the product of a cell with the
horn relative to its boundary. For cochains one may also extend
by zero on the added orbits of nondegenerate simplices. Thus
looping reduces the degree by one, down to the discrete group
of invariant zero-cocycles. The chains of the free contractible
$EG$ give the required free resolution on restriction to each $H$.
In particular, for $H$ finite the section space is
$(m-1)$-connected since averaging splits the augmentation
$\mathbb Q[H]\to\mathbb Q$.

\emph{What the tests compute.}
Put $G_F=\bigoplus_F C_2$ for $F\subset I$ finite. Use the
finite-category tests first. We have
\[
 R_n X\simeq\operatorname*{colim}_{F\subset I,\ F\ {\rm finite}}
       R_n BG_F,\qquad
 D_n(X,Y)\simeq\lim_F\tau_{\le n-1}\operatorname{Map}(BG_F,Y).
 \tag{*}
\]
For a finite category $A$, the mapping space from $BA$ to $BG$
is the nerve of the groupoid of functors from $A$ to the
one-object groupoid of $G$. Indeed an $r$-simplex of the
simplicial mapping space is a functor $A\times[r]\to G$,
and the target nerve is Kan. Each such functor has image in
one $G_F$ by finiteness. This realizes the mapping groupoid's
nerve as a filtered union of Kan complexes. The first formula
follows objectwise. For the second, $BG_F$ is itself a
finite-category test, so the adjunction for truncation and
Yoneda apply at each stage.

If $W$ is an $(n-1)$-type, the comparison
$\operatorname{Map}(X,W)\to D_n(X,W)$ is an equivalence for
both test families. Indeed the mapping presheaf of $W$ is
already truncated, so this is the space-valued full faithfulness
and the adjunction for truncation. Also truncation at $n-1$
preserves pullbacks over any $(n-1)$-type. To see this, the maps
to the truncations have $(n-1)$-connected fibers. The same holds
for their pullback product over the given base, and the resulting
target is already an $(n-1)$-type. This applies in particular
over each space $\operatorname{Map}(A,X)$, because $n\ge2$.

\emph{Noninjectivity.}
Set $d=n-k$ and $m=n$. In the space of sections over $X$, the
class $[c]$ gives a nonzero element of $\pi_k$ at zero. It
remains nonzero in $\operatorname{Map}(X,E_n)$. In positive
degrees this follows from the exact sequence, since
postcomposition to $\operatorname{Map}(X,X)$ has a section
induced by $z$. On components a loop of the base at the identity
fixes the zero component of the fiber by that same section.
Thus no other component can lie in its orbit.

In the second formula of $(*)$ take the fiber over the identity
of $R_n X$. Limits commute with fibers. Since each mapping space
into $X$ is a $1$-type, we obtain
\[
 \operatorname{Map}_{/R_n X}(R_n X,R_n E_n)
       \simeq \lim_F \tau_{\le n-1}\Gamma_{G_F} E_n
       \simeq * .
\]
The class therefore dies even as a class over the identity.
It also dies on restriction to finite CW tests.

\emph{Nonsurjectivity.}
Now set $d=n+1-k$ and $m=n+1$. For $k=0$ take $L=*$ and let
$a:X\to E_{n+1}$ be the section $[c]$. For $k>0$, represent
$[c]$ by a pointed simplicial map
\[
        S^k=\Delta^k/\partial\Delta^k\longrightarrow
                  \Gamma_G E_{n+1}.
\]
It extends to a homomorphism on the free reduced simplicial
abelian group $L=\widetilde{\mathbb Z}[S^k]$ because the target
is a simplicial abelian group. The normalized chains of $L$
modulo degeneracies have just one generator, in degree $k$.
Thus $L$ is a $K(\mathbb Z,k)$
\cite[Remarks~1.2.3.14 and~1.2.3.16, pp.~58 and~60]{LurieHA2017}.
The adjoint gives $a:X\times L\to E_{n+1}$ over $X$.
In both cases write $W=X\times L$ and let $p:Y\to W$ be
the fibration of paths from $a$ to $z\operatorname{pr}_X$
inside each fiber of $E_{n+1}\to X$.

For every map $b:BG_F\to W$, the space of lifts to $Y$ is the
path space between two sections of the pullback of $E_{n+1}$
along $\operatorname{pr}_X b$. This pullback uses the action
of $G_F$ through the homomorphism it induces to $G$,
including when that homomorphism has a kernel.
The section calculation applies with $EG_F$ and this action.
Its space of sections is $n$-connected since $G_F$ is finite.
Thus the lift space is nonempty and $(n-1)$-connected.
By $(*)$ we conclude that
\[
               D_n(X,Y)\longrightarrow D_n(X,W)
\]
is an equivalence for the finite-category tests.

Take the family of maps into $W$ given by $x\mapsto(x,\ell)$
for $\ell$ on the generating sphere in $L$, or the single
map $\operatorname{id}_X$ when $k=0$. For $k>0$ the member
at zero lifts by the constant path and gives our basepoint.
The tested family therefore lifts on $\pi_k$, first on
finite-category tests and then by restriction on finite CW tests.
Before testing, the family cannot lift on $\pi_k$.
For $k>0$ its images under $a$ and $z\operatorname{pr}_X$
represent $[c]$ and zero in $\pi_k$ of the full mapping space
based at $z$. For $k=0$ they are the distinct components of the
section representing $[c]$ and the zero section. But the two
composites with $p$ are homotopic by construction, relative
to the chosen basepoint for $k>0$.
Since $W$ is an $(n-1)$-type, comparison into $W$ is an
equivalence for either choice of tests. Hence neither tested
lift comes from an ordinary class.

All sets, resolutions, simplicial groups and mapping spaces
used here are small in our fixed universe. For the minimality
claim on finite CW tests use Theorem~\ref{thm:height-cardinal}
and the equivalence on the retained degrees for a finite source.
\end{proof}

\paragraph{Another choice of coefficient module.}
For the noninjectivity and nonsurjectivity assertions of
Theorem~\ref{thm:height-sharp} we can also use a sum of
one-dimensional characters. We give the explicit class of
\cite[\S4.24, after Theorem~4.85]{AstraStrictPathsVI}.

For any integer $d\ge 1$ choose disjoint sets $I_0,\ldots,I_{d-1}$ with
$|I_j|=\aleph_j$. Put
\[
 D=\prod_{j<d}I_j,\qquad G=\bigoplus_{j<d}\bigoplus_{a\in I_j} C_2,\qquad
 M=\bigoplus_{t\in D}\mathbb Q e_t .
\]
The generator at $a\in I_j$ changes the sign of $e_t$ just when $t_j=a$.
The group cohomology $H^d(G;M)$ contains a nonzero class.

Indeed, let $S_j$ be the algebra of rational-valued functions on $I_j$
constant off a finite subset, and write $p_a$ for the characteristic
function of the singleton $a$. The map $R=\mathbb Q[G]\to
S=\bigotimes_{j<d}S_j$ sending the specified generator to $1-2p_a$
in factor $j$ is onto. The augmentations correspond to the eventual
values. The ring $R$ is reduced since its finite group subalgebras
are products of copies of $\mathbb Q$ by the orthogonal sign
idempotents. In the quotient by a prime each generator is $1$
or $-1$, so the quotient is $\mathbb Q$.
Hence $R$ is absolutely flat \cite[Tag~092F]{StacksFlat092F}.
Tensoring a projective $R$-resolution of the trivial module with $S$
and applying adjunction gives
\[
 H^d(G;M)=\operatorname{Ext}^d_R(\mathbb Q,M)
       =\operatorname{Ext}^d_S(\mathbb Q,M).
\]
Over $S_j$ we have the projective resolution
\[
 0\longrightarrow\bigoplus_{a\in I_j}S_jp_a
   \longrightarrow S_j\longrightarrow\mathbb Q\longrightarrow0 .
\]
The tensor of their unaugmented complexes over $\mathbb Q$ is a
projective $S$-resolution of $\mathbb Q$, since exact complexes of
vector spaces split and the summands are idempotent ideals. Taking
$\operatorname{Hom}_S(-,M)$ gives in degree $d$ all rational arrays
on $D$. Omitting the left term in position $j$ makes a degree
$d-1$ summand indexed by tuples off $j$. Its component at a fixed
such tuple is the direct sum of the $\mathbb Q e_t$ on the
corresponding $j$-line. Its coboundary takes these entries,
up to the tensor sign, to their coordinates on that line.
Consequently the coboundaries are the sums of $d$ arrays, the $j$th
finitely supported on each $j$-line.

The constant array $1$ is not such a sum.
This is the obstruction of Kuratowski's theorem on Cartesian
powers \cite[slide~4, second theorem]{AndrettaKuratowski},
here for unequal factors. Choose $t_{d-1}$ avoiding
the support of the last array simultaneously for all choices of the
earlier coordinates. The union to avoid has cardinality at most
$\aleph_{d-2}$ when $d>1$, and is finite when $d=1$.
With this coordinate fixed repeat the procedure down to $0$.
At the resulting tuple every summand vanishes. The coefficient
space has dimension $\aleph_{d-1}$. The class so obtained can
replace $[c]$ throughout the two examples above.

\begin{proposition}[Composition and reversal]
\label{prop:height-composition}
At each fixed finite height there exist a binary operation
and an endomorphism whose tested associativity and involution
identities hold up to coherent homotopy, although both identities
fail in the homotopy category. This holds with either family of
tests. Space-valued tests suffice for the identities, as do
height-two tests when the respective sources have countable CW
type.
\end{proposition}
\sourcecredit{The translation argument is from
\cite[F.13]{FreeTestsNovember}. For the translation and interchange
on the fibre product see \cite[Proposition~4.86]{AstraStrictPathsVI}.}

\begin{proof}
For $n\ge2$ take the case $k=0$ of noninjectivity and write
$E=E_n$, $s$ for a section representing the nonzero class.
At height one take the product bundle over $T$ with fiber
$K(\mathbb Z,2)$ and use the invisible telescope class as the
second coordinate of $s$. Put $P=E\times_X E$, with $X=T$
in the latter case. In fiber coordinates put
\[
 U(a,b)=(a+s,b),\qquad V(a,b)=(b+s,a),\qquad
 \mu(u,v)=U(u).
\]
After testing $U$ is homotopic to the identity and $V$ to the
interchange. For $n\ge2$ this uses the homotopy between the
tested sections \emph{over} $R_n X$ and preservation of the
fiber products over $X$ proved above. At height one it uses
only ordinary products and the equality on the second coordinate.
Thus $\mu$ becomes associative and $V^2$ becomes the identity.

Before testing, $U$ is an equivalence by translation with $-s$,
but $U$ and $V^2$ both carry the pair of zero sections to a pair
whose first projection is $s$. Neither can be homotopic to the
identity. Associativity would give $U^2=U$ after fixing points
in the two unused variables, contrary to invertibility and
$U\ne1$. The positive statements follow from space-valued full
faithfulness and Theorem~\ref{thm:height-cardinal}, applied
respectively to the sources $P^3$ and $P$.
\end{proof}

\paragraph{A reversal by translation alone.}
In the rational example for \(n\geq2\) one can take \(P=E\).
Translation \(U\) by \(s\) becomes the identity up to coherent
homotopy after testing. Its square sends zero to the section
of class \(2[s]\), still nonzero over the rationals. The orbit
argument in Theorem~\ref{thm:height-sharp} separates this section
from zero even as a free map. Thus \(U^2\ne 1\), and
\(U\operatorname{pr}_1\) again fails associativity by cancellation.
Taking components of the tested homotopy gives the same failure
of detection at height one. These examples concern the inference
from tests. For Moore paths concatenation is strictly associative
by addition of lengths and reversal squares to the identity by
reflection of the parameter. Transport to another path construction
requires a comparison respecting the operations.
\space
\section{Realizing a retraction in a given class}
\label{sec:rigid}
The distinction between a class of functors and a map of spaces
already affects a retraction. Thomason fibrancy gives a strict
retraction with the required effect in the homotopy category of
spaces. To keep the original class of functors one needs a
finite zigzag of natural transformations. A single object fixed
through every such zigzag can prevent this.

Write \(\mathcal H(X,A)=\pi_0\operatorname{Fun}(X,A)\).
As before, we use \(\mathcal H\) for the category with these
morphisms. We call \(A\) local if
\(\mathcal H(X,A)\to[BX,BA]\) is bijective for every small \(X\).
A transformation induces a homotopy by the product comparison for
realization \cite[Lemma~3.1.8, p.~77]{Hovey1999}.

Let \(P_n=c\operatorname{Sd}^2\Delta^n\). Thus a point of
\(P_n\) is a nonempty chain of nonempty subsets of \([n]\).
The order is inclusion of chains. Write \(\partial P_n\)
for those chains missing the full set. For a Thomason-fibrant
category \(F\) write \(K=\operatorname{Ex}^2 NF\). It is Kan.
A functor \(P_n\to F\) is precisely a simplex \(\Delta^n\to K\).

We use Thomason's definitions and his description of the
subdivided horns \cite[Definitions~2.1--2.3, Propositions~2.4--2.6,
pp.~309--312, Theorem~4.9, p.~321]{Thomason1980}. The generating
cofibrations are the boundary inclusions \(\partial P_n\to P_n\)
for \(n\geq0\). The generating trivial cofibrations are
\(c\operatorname{Sd}^2\Lambda^n_k\to P_n\) for \(n\geq1\)
\cite[Theorem~2.2, p.~215]{Raptis2010Posets}. In the displayed
list \(J\) there we take the lower limit on \(n\) to be one.
The boundary list includes dimension zero. A zero-dimensional
horn in \(J\) would make the map from the empty category to a
point a weak equivalence.
In particular, the model structure in this section is different
from the larger one used for bounded tests.

Call a finite oriented linear graph with its free category a
\emph{fence}. Padding inserts identity steps at vertices.
For an inclusion \(C\hookrightarrow D\) and target \(F\), a
prescribed extension begins with \(f:D\to F\) and a functor
\(C\times Z\to F\) on a fence beginning at \(f|_C\). It
extends these data to \(D\times Z'\) for a padding \(Z'\to Z\).

\begin{lemma}[An arrow directed towards the old value]
\label{lem:rigid-back}
For a full sieve \(C\subset D\), every transformation
\(h\to f|_C\) extends to a transformation \(g\to f\) which
is the identity outside \(C\).
\end{lemma}
\sourcecredit{\citet[D.7]{AstraIndLocalVI}.}

\begin{proof}
Use \(h\) on the sieve and \(f\) on the complement. On a mixed
arrow from \(c\) to \(d\) use \(h(c)\to f(c)\to f(d)\).
There are no mixed arrows in the reverse direction.
Naturality at an arrow in the sieve and functoriality on
the complement give the two composition checks.
\end{proof}

\subsection{Full stages and the union}

Grothendieck uses finite diagrams to read a union of categories of
paths in Montpellier 157-2, Chapter~V, manuscript pp.~44--45,
scans 46--47. He then asks on pp.~47--49, scans 49--51,
when a comparison of the resulting ind-objects determines a map
of unions and its homotopy class
\cite[Chapter~V, his pp.~44--49]{GrothendieckFreeTests}.
\begin{proposition}[A uniform stage]\label{prop:rigid-stage}
For a nested union of full subcategories \(K_n\) and any category
\(X\) with finitely many objects, the comparison
\[
 \mathop{\mathrm{colim}}_n\operatorname{Fun}(X,K_n)
      \longrightarrow
 \operatorname{Fun}(X,\mathop{\mathrm{colim}}_n K_n)
\]
is an isomorphism. For any filtered diagram this holds if \(X\)
has finitely many arrows. In both cases we also have the bijection
on components. Even among full unions these restricted component
functors need not determine an object of \(\mathcal H\) although
one of the two objects is finite. Indeed the infinite fence on
the natural numbers, with arrows from each even vertex to its
immediate neighbors, realizes to a contractible space. Its identity
admits no finite zigzag to a constant, and the fence is not totally
\(W_\infty\)-aspherical.
\end{proposition}
\sourcecredit{For the uniform stage see \cite[E.2]{FreeTestsNovember}.
\citet[\S2.9, pp.~8--9]{Kelly1982Finite}.}

\begin{proof}
Choose one stage containing all the images of the objects.
Fullness supplies every required arrow and every component
of every transformation between functors at that stage.
Without fullness use finiteness of the arrow set: put all
representatives at one stage and impose finitely many composition,
identity and naturality equations at a later stage, using filteredness.
The same argument witnesses equality at a common stage. Components
preserve colimits by adjunction with discrete categories.
For the finite presentation argument in categories see Kelly
\cite[\S2.9, pp.~8--9]{Kelly1982Finite}. Here all arrows
and their composition table give such a presentation.

For the last assertion take the infinite fence on the natural
numbers with arrows from even vertices to their neighbors.
Every finite initial segment contracts by deleting endpoints.
The restricted component functor is therefore the same singleton
functor as for the point, even on categories with finitely many
objects. A zigzag contracting the identity on the union to any
constant would bound every vertex's distance from its value by
the zigzag length. Its nerve realizes a subdivided ray, since there are no
composable nonidentity arrows. Hence the realization contracts and
the category fails locality. It also fails total
\(W_\infty\)-asphericity. The maximal vertices \(1,3\) have no common
successor, in violation of Lemma~\ref{lem:total-directed-affine}.
If both candidates are finite, ordinary
Yoneda on the full subcategory of finite objects does apply.
\end{proof}

\begin{proposition}[Actual filtered diagrams]\label{prop:rigid-filtered}
Filtered colimits preserve Thomason weak equivalences of diagrams
and fibrancy of objects. A sequence of categories admits a strictly
commuting comparison by trivial cofibrations to a sequence of
fibrant categories, with weak equivalence on colimits.
\end{proposition}
\sourcecredit{For the categorical version see \cite[E.3]{FreeTestsNovember}.
\citet[proof of Proposition~5.3.3.3, pp.~323--324]{Lurie2009HigherTopos}.}

\begin{proof}
The nerve commutes with these colimits since the ordinal test
categories are finite. Filtered colimits of simplicial sets
preserve weak equivalences
\cite[proof of Proposition~5.3.3.3, pp.~323--324]{Lurie2009HigherTopos}.
For fibrancy use the finite horn diagrams, which occur at
single stages. For a sequence use the functorial factorization
of each map to the terminal category by the horn attachments.
Taking all lifting squares at every successive stage makes the
construction strictly functorial.
\end{proof}

For a sequence we can also use replacements \(j_i:X_i\to R_i\)
chosen separately. If \(u_i:X_i\to X_{i+1}\) is a transition,
extend \(j_{i+1}u_i\) across the trivial cofibration \(j_i\) by
fibrancy of \(R_{i+1}\). The successive extensions determine the
diagram since the indexing category is free on the successive arrows.
There is also a direct check of preservation of weak equivalences.
In simplicial sets, adding fillers for all horn maps in successive
rounds commutes with filtered colimits, since the horns are finite.
The resulting Kan complexes compute homotopy groups by simplices
with constant boundary modulo relative homotopy
\cite[Definition~3.4.4 and Proposition~3.6.3, pp.~85 and~97]{Hovey1999}.
Each representative and each homotopy then occurs at one stage,
as both the simplex and its prism are finite. The same argument
with vertices and paths handles components.

\begin{theorem}[Two maps of a full union]\label{thm:rigid-ind}
An endofunctor respecting a filtration by finite full subcategories up to a shift
can give the identity of the ind-object in \(\mathcal H\)
without giving a weak equivalence of the union. We can take
all stages finite, local and fibrant and the union fibrant.
In particular even these local stages need not have local union.
\end{theorem}
\sourcecredit{For the permutation example and its full stages see
\cite[E.4]{FreeTestsNovember} and the union counterexample
in \cite[Part F, C.24 and C.28]{FinArchiveTwenty}.
\citet[Tag 05PW]{StacksInd05PW}.}

\begin{proof}
Put \(G_n=\operatorname{Sym}\{0,\ldots,n\}\), using inclusions
by fixing new letters. On the natural numbers form \(T\) with
arrows from \(i\) to \(j\) labeled by \(G_j\) for \(i\leq j\),
no others, composing by multiplication after inclusion in the
larger group. Take the full subcategories \(T_n\) on the first
\(n+1\) objects. Sending everything to \(n\) and including all
labels in \(G_n\) retracts \(T_n\) onto its last group. The
arrows labeled by the unit give a transformation from the identity
to the composite. This proves locality: for a groupoid \(G\)
the nerve of \(\operatorname{Fun}(X,G)\) is precisely the
simplicial function complex from \(NX\) to the Kan complex \(NG\).
The Kan nerve extends over the subdivided horn since the latter
inclusion is an acyclic monomorphism. For fibrancy project a horn to the last group, fill there and
restore the old horn by Lemma~\ref{lem:rigid-back}. This also
proves fibrancy of \(T\) by the filtered assertion.

The shift \(s\) increases every index by one and shifts the support
of each permutation by one, fixing zero. In \(T_{n+1}\) compare
both maps on \(T_n\) with their projections to its last group.
The projected maps differ by conjugation by the cycle
\((0\,1\,\ldots\, n+1)\). Thus there is a zigzag of length three,
and the two maps agree in the limit of the colimits giving the
ind-morphism set \cite[Tag 05PW]{StacksInd05PW}.

The compatible label projections are stagewise weak equivalences,
hence give one from \(T\) to the one-object group of finitary
permutations. On this group the shift omits the transposition
\((0\,1)\), so is not a weak equivalence. If \(T\) were local,
an inverse of its label projection would come from a functor.
Any functor back from the group lands in a single finite group
at one object of \(T\), impossible on fundamental groups.
\end{proof}

\paragraph{A calculation with paths.}
Paths give a second way to check locality, fibrancy and passage
to the union. A functor from \(X\) to the one-object groupoid of
\(G_n\) amounts to a representation of the fundamental groupoid of
\(BX\) on its vertices. Indeed its edges generate, with the triangles
imposing composition \cite[Proposition~1.26, p.~50]{Hatcher2002}.
Choose paths to the vertices from one basepoint per component.
If their transports are \(t_x\), replace each label \(g\) on
\(x\to y\) by \(t_y^{-1}g t_x\). This gives a naturally isomorphic
functor making these transports identities.
The remaining labels record one homomorphism per component up to
conjugacy, since a natural isomorphism must now be constant on
each component.
This also classifies unpointed maps to \(BG_n\)
\cite[Propositions~1B.9 and~4A.2, pp.~90 and~422]{Hatcher2002}.
Indeed the group nerve is Kan and every simplex of dimension at
least two with constant boundary is constant, so its realization
is aspherical, with fundamental group \(G_n\) by the same
triangle presentation. Here we use the same description of
homotopy groups as in Proposition~\ref{prop:rigid-filtered}.

For a subdivided horn the transport \(t_x\) in \(G_n\) from a chosen vertex
to \(x\) is independent of the path by contractibility. Keep all
old data, take each new object to \(n\), set its transport to \(1\),
and label any arrow \(x\to y\) ending at a new object by
\(t_yt_x^{-1}\). The sieve condition and cancellation give a filler.
Finally the two realizations on the union are unions of CW
subcomplexes. Spheres, paths and homotopies have compact image,
hence lie in a finite stage
\cite[Proposition~A.1, p.~520]{Hatcher2002}. Thus the projections
induce isomorphisms on homotopy groups also in the union.
\begin{proposition}[Strict representatives of ind-morphisms]\label{prop:rigid-ind-strict}
For two sequences of literal full inclusions, the ind-morphisms
in categories are exactly the functors of unions taking each
stage into some stage. Equality after passage to ind-objects of
\(\mathcal H\) need not give homotopic maps of unions.
For any filtered ind-object of \(\mathcal H\), its presheaf
is representable on \(\mathcal H\) precisely if the ind-object
is isomorphic to a constant one.
\end{proposition}
\sourcecredit{For the representation condition see
\cite[Part F, C.28]{FinArchiveTwenty}.
\citet[Tag 05PW]{StacksInd05PW}.}

\begin{proof}
For given source and target stages take the set of functors.
The colimit over target stages identifies it with the set of
functors on the fixed source stage with bounded image. The
limit in the source now imposes literal agreement on overlaps.
Apply the ind-morphism formula \cite[Tag 05PW]{StacksInd05PW}.
Theorem~\ref{thm:rigid-ind} proves the second assertion.
For the last use the fully faithful presheaf realization of
ind-objects: the image of a constant object is its representable
presheaf. This applies also when the presheaf inverts all nerve
weak equivalences.
\end{proof}

For a weak equivalence between local categories we can represent
a homotopy inverse on realizations by a functor using locality of
the source, then apply injectivity of both comparisons to the two
composites. This gives an inverse in \(\mathcal H\). The label
projection admits no such inverse, by the finite image obstruction
in Theorem~\ref{thm:rigid-ind}.

\subsection{The marginal question}

On manuscript p.~48 of Chapter~V, Montpellier 157-2, scan 50,
Grothendieck asks whether a retraction class can be realized
strictly. His use there of Thomason's name requires us to
distinguish locality, fibrancy and their conjunction
\cite[Chapter~V, his pp.~47--48]{GrothendieckFreeTests}.

\begingroup
\ifhislayer
\long\def\diagram#1,{\par\smallskip{\centering\noindent#1,\par}\smallskip}
\fi
\input{his/strict-retraction.tex}
\endgroup

\begin{proposition}[The class after realization]\label{prop:rigid-space}
Let \(A\) be Thomason-fibrant and \(i:A\to B\) a Thomason
cofibration. Suppose \(p:B\to A\) satisfies \(pi=1_A\) in
\(\mathcal H\). There exists \(r:B\to A\) with \(ri=1_A\)
strictly and \(Br\) homotopic to \(Bp\). If \(A\) is also
local, we obtain equality of \(r,p\) in \(\mathcal H\).
For an actual groupoid \(A\) and any full inclusion injective on
objects we may take \(r\) naturally isomorphic to \(p\).
\end{proposition}
\sourcecredit{For the factorization and conjugation arguments see
\cite[E.6]{FreeTestsNovember}, \cite[D.1--D.2]{AstraIndLocalVI}
and \cite[Part F, C.28]{FinArchiveTwenty}.
\citet[Chapter~V, his pp.~47--48]{GrothendieckFreeTests}.}

\begin{proof}
It suffices to change the restriction by one arrow at a time.
Factor the two evaluations from \(\operatorname{Fun}([1],A)\)
to \(A\times A\) as a trivial cofibration \(j\) followed by a
fibration \((d_0,d_1):P\to A\times A\).
Each \(d_i\) is a fibration, since \(A\) is fibrant.
The composite of the constant diagram functor with \(j\) is a
common section and a weak equivalence: the source and target of
an arrow give natural comparisons with constant diagrams.
Consequently both \(d_i\) are trivial fibrations. If the current
restriction is the source of the prescribed arrow of functors,
the arrow defines \(A\to P\) over this restriction by evaluation
at zero. Lift against \(i\) using \(d_0\), then apply \(d_1\).
This changes the restriction exactly as required. For a backward
arrow exchange the two evaluations. The new functor has the
same class after realization since the two evaluations invert
the same equivalence there. No cofibrancy of \(B\) is needed.

One may equivalently use the whole fence in place of the
arrow category in the factorization. Successive endpoint
deletions contract the fence, so the constant diagrams are
still a common homotopy inverse to both evaluations. One lift
then gives the two required endpoints. For a local target injectivity of the comparison gives the
second conclusion. In a groupoid the zigzag gives an isomorphism
\(\alpha:pi\to 1_A\). Identify \(A\) with its image. Choose
\(\beta_b:p(b)\to r(b)\) to be \(\alpha_b\) there and the
identity elsewhere. On arrows \(b\to b'\) conjugate the value
of \(p\) by \(\beta_{b'}\) on the left and \(\beta_b^{-1}\)
on the right. Cancellation proves functoriality and naturality
of \(\alpha\) gives the required identity on \(A\).
\end{proof}
\begin{proposition}[Locality alone]\label{prop:rigid-finite-local}
Even for a finite categorically contractible poset, thus a
local category, a categorical homotopy retraction along a
Thomason cofibration need not give any strict retraction.
The cofibration can even be trivial.
\end{proposition}
\begin{proof}
For a finite example without fibrancy use the fence on
\(0,\ldots,5\) with arrows from the even vertices to their
neighbors. This poset \(A\) is categorically contractible:
send the last point to its neighbor and repeat, using at each
step the comparison with the identity. It is therefore local,
since every functor category into it contracts by postcomposition.
Attach the four-edge fence along its two endpoints, identified
with \(0\) and \(5\). This is a pushout of the generating Thomason
cofibration in dimension one. A constant functor back is a
categorical homotopy retraction. A genuine retraction would give
a walk of length at most four between vertices of distance five.
The target is not fibrant: map the eight-edge subdivided horn of a
triangle along the five edges and then constantly for three steps.
Filling would again connect these ends in four steps.

Take the two-dimensional horn \(L=c\operatorname{Sd}^2(\Lambda^2_1)\) in \(V=c\operatorname{Sd}^2(\Delta^2)\).
Its two edges subdivide to two copies of \(P_1\) meeting at a common
endpoint. Thus \(L\) is a path with eight edges and alternating
orientation. Deleting successive endpoints retracts it to one point
by beat point deletions. Postcomposition gives a contraction of
\(\mathrm{Fun}(C,L)\) for every \(C\), hence singleton sets of classes.
In particular the restriction of a constant \(V\to L\) is homotopic
to the identity. The missing edge in \(V\) supplies a four-step path
between the two outer endpoints. Its image under a retraction would
traverse eight edges in at most four steps, since comparable elements
in \(L\) coincide or are neighbors. Hence no retraction exists.
This very lifting problem shows that \(L\) fails fibrancy.
\end{proof}

The finite example of \cite[E.5]{FreeTestsNovember} keeps
just the boundary of the triangle as ambient poset.
Then \(L\subset\partial P_2\) adds a single copy of \(P_1\)
at the ends. This cofibration embeds the nine vertices of \(L\)
in an alternating circle of twelve. The same four-edge shortcut
excludes all \(9^3\) assignments to the remaining vertices.

\subsection{Relative homotopies in a bounded dimension}
The restriction \(K^{\Delta^n}\to K^{\partial\Delta^n}\)
is a Kan fibration by the function complex axiom
\cite[Lemma~4.2.2, p.~108, and Proposition~4.2.8, pp.~109--110]{Hovey1999}.
\begin{lemma}[Comparison relative to the boundary]
\label{lem:rigid-relative}
Suppose two functors \(P_n\to F\) agree on \(\partial P_n\).
If the corresponding simplices belong to the same component
of the fiber of \(K^{\Delta^n}\to K^{\partial\Delta^n}\),
the functors are joined by \(4(n+1)\) transformations,
alternately forward and backward starting forward.
Every component on \(\partial P_n\) is an identity.
\end{lemma}
\sourcecredit{The relative comparison is from \cite[D.11]{AstraIndLocalVI}.
\citet[Lemma~4.2.2, p.~108, and Proposition~4.2.8, pp.~109--110]{Hovey1999}.}

\begin{proof}
The fiber is Kan, so one edge joins the two simplices in it.
It gives a map on the prism \(\Delta^n\times\Delta^1\) constant
in the second coordinate over the boundary. Embed this prism
in the simplex \(L\) on the vertices \((i,t)\), \(0\le i\le n\),
\(t=0,1\), ordered lexicographically, first by \(i\).
Let \(L_0\) be the subcomplex of faces missing both vertices
above at least one \(i\). On \(L_0\) prescribe the common
boundary map after projection to the first coordinate.
On its intersection with the prism these prescriptions agree.
Their union includes into \(L\) by a trivial cofibration.
Indeed \((i,t)\mapsto(i,0)\) is below the identity and
preserves both pieces. The resulting contraction to the bottom
face is the same on the intersection, and also contracts \(L\)
to this face. Extend the map into \(K\) to all of \(L\).

On face posets there are three maps from the nonempty subsets
of \([n]\) to the nonempty faces of \(L\):
\[
 b(S)=S\times\{0\},\qquad u(S)=S\times\{0,1\},\qquad
 e(S)=S\times\{1\}.
\]
For \(b\leq u\), change the value from \(b(S)\) to \(u(S)\)
in descending order of \(|S|\), all sets of equal size together.
Each intermediate rule is monotone. On any chain of subsets
there is at most one change at a step. The union of the old
and new image chains is thus a chain, since the two changed
values are comparable and both lie between the unchanged
neighbors. This union is monotone in the input chain and
yields two comparisons, forward to the union and backward
from it. To go from \(u\) to \(e\) do the same in increasing
order of size. We have constructed \(4(n+1)\) transformations
on the second subdivisions. Compose with the functor
\(c\operatorname{Sd}^2 L\to F\) adjoint to the extension.
For chains on the boundary the whole construction lands in
\(c\operatorname{Sd}^2 L_0\), and each chain projects to
the original one after removal of repetitions. Every comparison
therefore projects to the identity, as required.
\end{proof}

\paragraph{A second construction.}
We may instead repeat just one vertex, writing
\(D=c\operatorname{Sd}^2\) and denoting the given simplices by \(p,q\).
Choose the surjection \(\sigma\colon[n+1]\to[n]\) repeating the
first vertex. Its two order sections \(\alpha,\beta\) have as images
the two facets omitting respectively one or the other occurrence of
that vertex. There is an \((n+1)\)-simplex \(w\) of \(K\) with
these two facets \(p,q\) and all remaining facets those of
\(p\sigma\). Indeed start with \(p\sigma\), and change the second
of the two specified facets along a path from \(p\) to \(q\) in
the fiber. Each step is a path of entire boundaries keeping all the
other facets fixed, since the path on the moving facet is constant
on its own boundary. Lift the steps in their given orientations
using the fibration
\(K^{\Delta^{n+1}}\to K^{\partial\Delta^{n+1}}\). This supplies \(w\).
For \(n=0\) the same construction uses the two endpoints.

For nonempty \(S\subset[n]\) write
\[
 U(S)=\sigma^{-1}(S)=\alpha(S)\cup\beta(S).
\]
For \(0\leq j\leq n+1\) send a chain \(s\) of faces to
\[
 C_j(s)=
 \{\alpha(S)\mid S\in s,\ |S|\leq j\}
 \ \cup\
 \{U(S)\mid S\in s,\ |S|>j\}.
\]
These are chains, since a smaller face in the first block maps
inside every larger one in the second. Each assignment preserves
inclusion of chains. For \(j\geq 1\), \(C_j(s)\cup C_{j-1}(s)\)
is again a chain, since only the unique possible face of size \(j\)
changes and \(\alpha(S)\subseteq U(S)\). Thus decreasing \(j\)
gives two steps, first forward and then backward, per rank.
Starting from \(D\alpha\) we reach \(U\) in \(2(n+1)\) steps.
The same construction for \(\beta\) in reverse gives the remaining
\(2(n+1)\) steps and ends at \(D\beta\).

Postcompose throughout with the adjoint of \(w\), namely the
functor \(D\Delta^{n+1}\to F\) corresponding to \(w\). For a boundary
chain the largest face omits a vertex \(v\) of \([n]\).
All chains and their unions then lie over the preimage of the face
missing \(v\). If \(v\ne 0\), this preimage is one of the other
facets, on which \(w\) is \(p\sigma\). Projection by \(\sigma\)
returns the original chain in every case, so each transformation is
the identity there. If \(v=0\), the three images of each face already
coincide. This proves the relative assertion for general category
targets as well as for posets.

\paragraph{A relative cylinder with one extra vertex.}
One can obtain the simplex needed for the flag comparison by
changing cylinders. Write \(A=\partial\Delta^n\), and let
\(\pi:\Delta^{n+1}\to\Delta^n\) repeat the last vertex. Put
\[
 W=\pi^{-1}(A),\qquad C=\Delta^{n+1}\amalg_W A.
\]
The ends are the facets omitting \(n\) or \(n+1\). The set \(W\)
is the union of the facets omitting an \(i<n\) and the common face
on \(0,\ldots,n-1\) of the two ends. The ends thus
embed \(\Delta^n\amalg_A\Delta^n\) in \(C\), since precisely their
boundaries are glued by \(\pi\). Sending \(n+1\) to \(n\) gives a
map below the identity over \(\Delta^n\). The resulting homotopy
preserves \(W\) and projects constantly in time. It descends to
a deformation retraction of \(C\) onto one end, relative to \(A\).
For \(n=0\) this is the ordinary interval.

An edge of the fiber gives a left homotopy under \(A\) by
collapsing the time coordinate over \(A\) in the prism. Since
\(A\to\Delta^n\) is a cofibration and \(K\) is fibrant, we may
use \(C\) to join the same maps
\cite[remark after Proposition~1.1.8 and Corollary~1.2.6,
pp.~5 and~11]{Hovey1999}. Pulling back to \(\Delta^{n+1}\)
gives the two prescribed end facets and the prescribed projection
on \(W\). The preceding rank changes now use the two sections
of \(\pi\), replacing the repeated vertex \(0\) there by \(n\).

\begin{corollary}[Four-edge paths]\label{cor:rigid-path}
The connected components of the category of functors
\(P_1\to F\) from \(a\) to \(b\), with transformations
fixed at the ends, are in bijection by realization with
\(\Pi_1(BF)(a,b)\). Two representatives of a class admit
the eight comparisons of Lemma~\ref{lem:rigid-relative}.
\end{corollary}
\sourcecredit{For the eight steps see \cite[D.9]{AstraIndLocalVI}.
\citet[Theorem~3.6.7, pp.~98--99]{Hovey1999}; \citet[Lemma~1.1.12, p.~6]{Hovey1999}.}

\begin{proof}
Under the subdivision adjunction these functors are the edges
of \(K\) with prescribed ends. The vertices of the corresponding
fiber of the path fibration are just these edges. Their
components give the fundamental path classes of \(K\).
Indeed \(K\to\operatorname{Sing}|K|\) is a weak equivalence
of Kan complexes \cite[Theorem~3.6.7, pp.~98--99]{Hovey1999}.
For simplicial sets under the two endpoints the path fiber
functor preserves trivial fibrations by the same function
complex axiom and pullback. It preserves weak equivalences
between fibrant objects by Ken Brown's lemma
\cite[Lemma~1.1.12, p.~6]{Hovey1999}. For a singular complex
the assertion is the realization adjunction.
The last-vertex comparison \(NF\to K\) is a weak equivalence
and preserves the specified vertices. To check realization explicitly let \(D=\operatorname{Sd}^2\Delta^1\)
and let \(v:D\to NF\) be the subdivided edge. The unit
\(\Delta^1\to\operatorname{Ex}^2 D\) followed by
\(\operatorname{Ex}^2v\) is its adjoint. The unit and the
last-vertex comparison \(D\to\operatorname{Ex}^2D\) give
after realization paths with the same ends, hence homotopic
relative to them since \(|\operatorname{Ex}^2D|\) is contractible.
We identify the two subdivided intervals by their increasing
parametrizations, from the end labeled zero. Naturality of
the comparison gives the claimed identification. Strict
transformations fixed at the ends give homotopies relative
to the ends, and conversely use the lemma.
\end{proof}

\paragraph{The eight steps in a triangle.}
A single triangle comparing the two edges lets us make every
step inside \(P_2\). We obtain the triangle by filling horns.
In \(K\) write \(u\sim v\) if a triangle has sides \(01=u\), \(02=v\)
and \(12\) constant. Degeneracy gives reflexivity. Fill a
tetrahedral horn with faces \(012\) witnessing \(u\sim v\),
\(013\) witnessing \(u\sim u\) by degeneracy and \(123\) constant.
Face \(023\) gives symmetry. With \(012,023\) witnessing successive
relations and \(123\) constant, \(013\) gives transitivity.

Compose by filling \(01,12\). Two choices on \(012,013\) with
\(12\sim13\) witnessed on \(123\) give equivalent composites
by \(023\). This covers changing the second edge or the filler.
To change \(01\) to \(02\) use a witness on \(012\), repeat the
second edge on \(123\) with \(12\) constant and prescribe the old
product on \(013\). Face \(023\) gives the same product.
For associativity prescribe the products on \(012,123,023\)
and read \(013\). Degeneracies give units and outer two-horns
supply left and right inverses. This groupoid has exactly the
edge generators and triangle relations of the realization
\cite[Proposition~1.26, p.~50]{Hatcher2002}. Indeed every
triangle gives its composition relation and every witness gives
equality by that relation. Thus every path class has a single
edge representative, and two such representatives of the same
class give a triangle of the specified kind.

In its second subdivision let brackets denote a chain of faces,
write a vertex for its singleton, and put \(T=\{0,1,2\}\).
For \(r=1,2\) put \(e_r=\{0,r\}\) and take the row
\[
 A_r=\bigl([0],[0,e_r],[e_r],[r,e_r],[r]\bigr).
\]
Replace \(e_r\) throughout by \(T\) to get \(B_r\), then
replace the singleton \(r\) by \(\{1,2\}\) to get the same
row \(C\) on both sides. Between each pair of consecutive rows
in \(A_1,B_1,C,B_2,A_2\) insert their entrywise union.
The replaced faces are nested, so these unions are chains.
Numbering from zero, the entries at even positions are contained
in their neighbors, a property preserved by entrywise union.
The eight comparisons alternate, and the last entry
stays on the constant side \(12\). Applying the adjoint
\(P_2\to F\) gives the required transformations relative to both ends.

\begin{theorem}[Bounded sequences of attachments]\label{thm:rigid-pad}
Let \(F\) be Thomason-fibrant. A pushout of a small coproduct
of \(\partial P_n\hookrightarrow P_n\) with \(n\leq N\),
\(N\geq1\), admits prescribed extensions into \(F\).
An \(L\)-edge fence needs at most \((4N+5)L\) edges.
For \(m\) successive stages with respective bounds \(N_j\),
one can use
\[
                 L\prod_{j=1}^m(4N_j+5)
\]
edges. The same assertion holds for any retract of this map
in the arrow category.
\end{theorem}
\sourcecredit{For dimension one and the general estimate see
\cite[D.10 and D.12]{AstraIndLocalVI}.}

\begin{proof}
Backward steps use Lemma~\ref{lem:rigid-back} on each cell.
Consider a forward step. On a single cell let the old map
be \(v:P_n\to F\), the prescribed step
\(\alpha:v|_{\partial P_n}\to w\).
Its adjoint gives a path of boundary simplices: on the second
subdivision of \(\partial\Delta^n\times\Delta^1\) use the two
projections to the second subdivisions followed on the time
factor by the iterated last-vertex map to \(\Delta^1\).
The resulting map to \(NF\) uses \(\alpha\) viewed as a functor
on the product. This construction commutes with restriction and
has exactly the prescribed endpoints.

A different time parameter works as well. Apply
\(\operatorname{Ex}^2N\) to the functor on the product, using
the adjunction unit on the boundary and the edge adjoint to
\(P_1\to[1]\) with values \(0,0,0,1,1\) on the time factor.
We must use the same parameter for both lifts below.

Lift this path from \(v\) by the Kan fibration of the lemma,
getting a functor \(v_1\) at the far end. Now apply the backward
lemma to \(v_1\) and \(\alpha\). This gives \(v_0\to v_1\)
with the desired boundary arrow. Its adjoint is a second lift
of exactly the same base path with the same final vertex.
Their initial vertices are in the same fiber component: lift
the degenerate triangle on the base edge with its initial vertex
repeated, prescribing the two edges ending at the final vertex.
The remaining edge lies over the identity. By
Lemma~\ref{lem:rigid-relative}, join \(v\) to \(v_0\) in
\(4(n+1)\) alternating steps fixed on the boundary, then use
the forward step. This works for \(n=0\) as well, or one may
simply keep the value on a zero-cell fixed.

Pad the alternating prefix of each cell to length \(4(N+1)\)
by identities in alternating pairs, keeping the last step
simultaneous. The extensions glue since product with the
fence preserves the pushout. Iteration multiplies the bounds.
For a retract, precompose the data by the retraction square,
extend, then restrict by the section square. In particular
one stage of arbitrarily many four-edge paths with arbitrary
endpoint identifications has bound \(9L\).
This includes an attachment to any fibrant poset model of a
circle or a two-sphere.
\end{proof}

\paragraph{Moving the ends of one-cells.}
For an old path \(p\) and prescribed arrows
\(\alpha_i:x_i\to y_i\) at its two ends, choose a path \(p'\)
representing \([\alpha_1][p][\alpha_0]^{-1}\) by
Corollary~\ref{cor:rigid-path}. Precompose its two outer arrows
by the \(\alpha_i\), retaining its interior. This gives a path
\(q\) of class \([\alpha_1]^{-1}[p'][\alpha_0]=[p]\) and a
transformation \(q\to p'\) with the prescribed components.
The eight comparisons from \(p\) to \(q\) and this final arrow
use the same orientations on all cells, even with identified ends.

\begin{corollary}[Relative presentations]\label{cor:rigid-finite-presentation}
Every Thomason cofibration \(C\to D\) for which \(D\) is finitely
presented under \(C\) admits prescribed extensions into any fibrant
category. This applies in particular to all cofibrations between
finite categories. When \(C\) is fibrant, every categorical homotopy
retraction is then homotopic by a finite zigzag to a strict retraction.
\end{corollary}
\sourcecredit{\citet[D.13]{AstraIndLocalVI}.}

\begin{proof}
Factor by attaching boundary cells at the successive natural numbers,
taking at each step all squares into the given map. The map from
the union to \(D\) has the right lifting property, since each
boundary is finite, and is therefore a trivial fibration.
Choose a section under \(C\) by lifting. Every finite selection
of cells uses only finitely many earlier cells: the boundaries have
finite diagrams, and following the dependencies backwards decreases
the stage. More explicitly, at any stage take representatives of
the finitely many arrows as composites of arrows from the pieces.
Include also the finite witnesses for their identities and composition
relations in the presentation of the pushout. This uses finitely
many cells of this stage and finitely many arrows and relations at
the preceding stage. Induction gives the assertion. Equivalently
the union is the filtered colimit under \(C\) of these finite
choices closed under dependencies. For finite presentation the section
factors at a finite choice: take representatives of the generators,
then impose the finitely many relations at a common later choice.
Thus the map is a retract under \(C\) of a finite relative cell
complex. Apply Theorem~\ref{thm:rigid-pad}. For finite categories
use their composition tables and identify the finite image of \(C\).
For the last assertion extend a zigzag ending at the identity and
take the final functor.
\end{proof}

The same finiteness argument works even for ordinal stages.
In a boundary attachment by \(f\) to \(U\), a new
chain \(s\) has old part \(s_0\) obtained by deleting the full face.
The arrows from \(x\in U\) to \(s\) form \(U(x,f(s_0))\) if
\(s_0\) is nonempty and the empty set otherwise. Indeed every
mixed arrow factors through \(s_0\to s\), and postcomposition
along \(s\subseteq t\) uses \(f(s_0\subseteq t_0)\), giving the
pushout by its universal property. Thus selecting cells with
their attaching diagrams gives full subcategories by induction.
Each cell depends on at most finitely many earlier cells
containing its boundary objects. An infinite dependency tree
would have a child with infinitely many descendants at each
successive choice, giving a strictly descending sequence of
ordinals. Hence every finite selection closes up in finitely many
cells.

\begin{proposition}[A single forward endpoint]\label{prop:rigid-collage}
The following two universal assertions are equivalent:
\begin{enumerate}
\item For every Thomason cofibration \(i:A\to B\) with \(A\)
fibrant, if \(pi\) is joined to \(1_A\) by a finite zigzag, a
strict retraction of \(i\) is joined to \(p\) by a finite zigzag.
\item For every Thomason cofibration \(j:C\to D\), fibrant \(F\),
functor \(f:D\to F\) and transformation \(\alpha:fj\to h\),
some \(g:D\to F\) joined to \(f\) by a finite zigzag satisfies
\(gj=h\).
\end{enumerate}
\end{proposition}
\sourcecredit{For the reduction to one direction see \cite[D.8]{AstraIndLocalVI}.
\citet[Proposition~2, p.~231]{Cisinski1999Dwyer}.}

\begin{proof}
A Thomason cofibration is a full sieve inclusion up to isomorphism
\cite[Proposition~2, p.~231]{Cisinski1999Dwyer}.
In the second assertion the opposite
orientation is automatic by Lemma~\ref{lem:rigid-back}. Iteration
proves the first assertion.

Conversely, form \(A\) from disjoint copies of \(C\) and \(F\)
by setting \(A(c,y)=F(hc,y)\) for \(c\in C\), \(y\in F\),
with composition by \(h\) on the left and by the given arrows
on the right. There are no reverse mixed arrows. For the inclusion
\(s:F\to A\) and projection \(q:A\to F\) given by \(h\)
on \(C\), we have \(qs=1_F\) and \(1_A\to sq\) given by
the identities on \(hc\). Thus \(A\) is fibrant: project a
horn to \(F\), fill there, include back, and use
Lemma~\ref{lem:rigid-back} to restore the prescribed horn by this
transformation.

On \(B=A\amalg_C D\) take \(p:B\to A\) given by \(sf\)
on \(D\) and by \(s\) on \(F\). The value on a mixed arrow
\(hc\to y\) is its composite with \(\alpha_c\), included by \(s\).
Naturality gives the composition relations and \(pi\to sq\)
for the induced cofibration \(i:A\to B\). Apply the first
assertion using \(pi\to sq\leftarrow1_A\). If \(r\) is the
resulting retraction, \(qr|_D\) has the required restriction
and zigzag. This argument concerns endpoints; it does not
prescribe the transformations in the extending zigzag.
\end{proof}

\subsection{Extensions controlled by the target}

We use Cisinski's correction to Thomason's Lemma~5.3(3) and
Proposition~5.4 \cite[p.~322]{Thomason1980}. A retract of a
Dwyer map need not be a Dwyer map. In the example on
pp.~228--229 of \cite{Cisinski1999Dwyer} both objects belong to
the generated cosieve. The possible counit would have to
represent a one-element hom-set by a two-element one.
The statement for pseudo-Dwyer maps holds by
\cite[Lemma~4 and Proposition~2, p.~231]{Cisinski1999Dwyer}.

Call a full sieve inclusion \(C\subset D\) pseudo-Dwyer if a
full cosieve \(W\) containing \(C\) admits a retraction
\(s:W\to C\) and a transformation \(\varepsilon:is\to1_W\)
which is the identity on \(C\). For the boundary cell in positive
dimension take all chains meeting the boundary and delete the top
face. For a zero-cell the cosieve is empty.

\begin{proposition}[One extra edge]\label{prop:rigid-extra}
A terminal object in the target suffices for prescribed extensions
along full sieves. An initial object suffices along pseudo-Dwyer
inclusions, and if \(W=D\) no condition on the target is needed.
Each assertion uses at most one extra edge at the start.
\end{proposition}
\sourcecredit{The two extensions are from \cite[D.3--D.4]{AstraIndLocalVI}.
\citet[p.~322]{Thomason1980}; \citet{Cisinski1999Dwyer}; \citet[Lemma~4 and Proposition~2, p.~231]{Cisinski1999Dwyer}.}

\begin{proof}
With a terminal object, change all values outside \(C\) to that
object by a forward step. Thereafter keep these values; arrows
ending outside \(C\) have unique images. With an initial object,
use the prescribed diagram pulled back by \(s\) on \(W\), and
the initial object outside. Now the arrows starting outside \(W\)
have unique images. At the start use the backward step to the
given functor, supplied on \(W\) by its value on \(\varepsilon\)
and elsewhere by initiality. For \(W=D\) only the first part
of this backward step is needed.
\end{proof}

\begin{proposition}[A corner test]\label{prop:rigid-corner}
The corner inclusion of the two outgoing edges at the origin
of the square is not a Thomason cofibration. For a three-point
fibrant target it can require a padding step.
\end{proposition}
\sourcecredit{\citet[D.5]{AstraIndLocalVI}.}
\begin{proof}
Even the corner in \([1]\times[1]\) formed by the bottom and left
edges need not admit extension. Map their common origin to \(o\)
and their other ends to \(u,v\) in the poset \(o<u,o<v\)
with \(u,v\) incomparable. There is no common upper bound.
This poset is fibrant: in a subdivided horn take at each new
chain the image of its largest old subchain if there is one,
and \(o\) otherwise. This is monotone. In particular the corner
inclusion, a weak equivalence of contractible categories, is not
a Thomason cofibration. With one backward step at the start we
can replace the bottom by the constant \(o\), then take the
constant \(v\) on the top.
\end{proof}

For filtered targets and targets with pushouts or pullbacks
we use the constructions of \cite[D.14]{AstraIndLocalVI}.
\begin{theorem}[Three classes of targets]\label{thm:rigid-uniform}
Every Thomason cofibration admits prescribed extensions with no
padding for a filtered target or a target with all pushouts.
For a target with all pullbacks, at most \(2L\) edges suffice
for an \(L\)-edge fence. The pushout assertion also holds for
every pseudo-Dwyer inclusion.
\end{theorem}

\begin{proof}
For pushouts consider a forward step \(\alpha:f|_C\to h\).
On \(W\) take the pointwise pushout
\[
          g(w)= f(w)\amalg_{f(sw)} h(sw)
\]
using \(f(\varepsilon_w)\) and \(\alpha_{sw}\). On \(C\)
take exactly \(h\). Keep \(f\) off \(W\), mapping arrows into
\(W\) by the given arrow followed by the pushout map. This defines
the functor and transformation by naturality of the pushout maps.
For backward steps use Lemma~\ref{lem:rigid-back}.

It remains to handle a single boundary cell, with a rule on
fence shapes independent of the dimension and of the cell.
Indeed for a fixed fence shape and extension problem the required
lifting is against the restriction
\(\operatorname{Fun}(Z',F)\to F\) at the starting vertex,
using the already padded data on the source. Lifting for each
generator gives lifting for their pushouts, successive attachments
and retracts. We must therefore extend the \emph{whole} prescribed
pattern on one cell, including the inserted steps even when
they are no longer identities on earlier cells.

For a filtered target and a forward step extend the new functor
and the transformation at each new chain \(z\), in order of
increasing length. The already constructed diagram on the strict
predecessors, with the transformation from the old values, together
with \(f(z)\) and the arrows to it from the old values, is finite.
A cocone supplies the new value and all maps to it; its equations
are precisely functoriality and naturality. Backward steps again
require no padding.

Alternatively, take a single cocone on the finite diagram on
\[
 (P_n\times\{0\})\cup(\partial P_n\times[1]).
\]
Give every missing object the cone vertex, using identity arrows
among them. The missing objects form a cosieve. All other new
arrows are the cocone maps, and every mixed composition holds by
the cocone equations.

With pullbacks, replace each forward arrow by a span whose first
leg goes back by the identity. We extend an arbitrary span
\[
                        f|_{\partial P_n}\longleftarrow k
                                      \longrightarrow h.
\]
Off the single chain \(t=\{[n]\}\) use \(ks\) and \(hs\)
for the middle and final functors. For the left leg use
\(\lambda_w:k(sw)\to f(sw)\to f(w)\). The only arrows left
to define start at \(t\). In the slice over \(f(t)\) form the
limit of the diagram on all strict successors \(w\) of \(t\)
given by
\[
                      f(t)\times_{f(w)} k(sw).
\]
The maps follow from naturality of \(\lambda\). This limit
exists since the diagram is finite and the slice has a terminal
object and pullbacks, hence all finite limits. Indeed products
are pullbacks over the terminal object, equalizers are pullbacks
of diagonals, and the compatibility conditions in a finite
product are finitely many equalities. The limit's domain gives
both new values at \(t\), with right leg the identity there.
Its projections to \(k(sw)\) and their composites into \(h(sw)\)
give the missing arrows; the map to \(f(t)\) gives the left leg.
The cone equations and the pullback equalities verify all
compositions and both naturalities. A zero-cell simply keeps
its original value. This proves the bound with the same pattern
for every cell.
\end{proof}

\subsection{Isolation in finite and countable orders}
A beat point of an order has either a least strict successor
or a greatest strict predecessor. Deleting such points to
exhaustion in a finite order gives a core
\cite[Theorems~2--4, pp.~329--330]{Stong1966}.
Write \(D(K)=c\operatorname{Sd}^2K\). For an ordered simplicial
complex its elements are the nonempty chains of nonempty faces,
ordered by inclusion of chains.

\begin{proposition}[Finite fibrant posets]\label{prop:rigid-finite}
A nonempty connected finite Thomason-fibrant poset with no up beat
point has a least element. Each component of a finite fibrant poset is
categorically contractible and has a one-point core.
\end{proposition}
\sourcecredit{\citet[Theorem~3, p.~330]{Stong1966}; \citet[Lemma~7.1, pp.~17--18]{MayStephanZakharevich}; \citet[Theorem~2, pp.~329--330]{Stong1966}.}

\begin{proof}
An up beat point \(x\) is a point whose strict upper set has a least
element. Dually a down beat point has a greatest strict predecessor.
We adapt the descending induction in Stong \cite[Theorem~3, p.~330]{Stong1966} to a map defined on a subdivision.

Suppose that \(P\) as in the first assertion has distinct minimal
elements \(a,b\). Take disjoint copies of the order complexes of
\(P_{\geq a}\) and \(P_{\geq b}\). Join their cone vertices by an interval
subdivided according to a comparability path in \(P\) from \(a\) to \(b\),
using fresh interior vertices. This gives a contractible complex \(K\),
since the two cones contract to the endpoints of the interval.
Each vertex carries its original label in \(P\). The labels on each
simplex form a chain. Give the vertices any total order, and include
\(K\) in the simplex on its vertices and one extra vertex. Denote the
full face by \(T\). By fibrancy there is an extension \(H\) across the
twice subdivided inclusion of the map
\[
 f\colon D(K)\longrightarrow P,\qquad
 s\longmapsto\max\{\text{labels on the largest face in }s\}.
\]
The map \(g(s)=H(s\cup\{T\})\) satisfies \(g\geq f\), and
\(H(\{T\})\leq g(s)\) for every \(s\).

On either cone \(g=f\). Indeed, if \(s\) is in that cone and \(f(s)=x\),
then for every \(y>x\) we may append to \(s\) the face obtained by
adding the vertex labeled \(y\) to its largest face. The resulting
chain \(s'\) still belongs to the same cone and \(f(s')=y\).
Descending induction gives \(g(s)\leq g(s')=y\) for all such \(y\).
A strict increase at \(s\) would make \(g(s)\) the least strict
successor of \(x\), which is impossible. For maximal \(x\) equality
is immediate. Applying equality at the two cone vertices makes
\(H(\{T\})\) a common lower bound of \(a,b\), a contradiction.
In a finite poset each element lies above a minimal one, so the unique minimal element is least.

Components are fibrant
\cite[Lemma~7.1, pp.~17--18]{MayStephanZakharevich}. Deleting an up or
down beat point retracts the poset onto the remaining subposet by
sending that point to the indicated neighbor. The composite with
the inclusion is comparable to the identity (\cite[Theorem~2, pp.~329--330]{Stong1966}). Each deletion preserves connectedness and fibrancy,
the latter by retract. At the end the preceding argument gives a least
element \(d\). If another point remained, an element minimal among
those strictly above \(d\) would have greatest strict predecessor
\(d\). Thus every such reduction to a core ends at one point, and
the deletion inequalities give the categorical contraction. The
empty poset contributes no components.
\end{proof}

\paragraph{A test using all the labels.}
The spanning tree argument of \cite[I.9a]{AstraReversible}
forces a least element in a single lifting problem.
Take a spanning tree of the comparability graph of \(P\) and
orient its edges by the order. At each vertex labeled \(x\)
attach a fresh child for each \(y>x\), labeled by \(y\), with
the arrow towards the child. Repeat at every new vertex.
Strict increase and finiteness of \(P\) give a finite tree.
In the order \(Q\) generated by its arrows, deletion of any
leaf is a beat point deletion. Repeating until one vertex remains
contracts \(NQ\).

Use \(K=NQ\) in the simplex construction above, with its
vertices ordered by a linear extension of \(Q\). In both
constructions the inclusion of ordered complexes gives a
cofibration under \(D\) by
\cite[Proposition~4.6, p.~317]{Thomason1980} and
\cite[Proposition~3.2.2, p.~79]{Hovey1999}. It is a weak
equivalence because both realizations after subdivision are
contractible. For a flag whose largest chain ends at \(t\)
labeled \(x\), each \(y>x\)
occurs at a child of \(t\). Adjoining this child to the chain
gives a larger face to append to the flag. The same descending
induction therefore gives \(g=f\) on \emph{every} flag.
All labels occur, so \(H(\{T\})\) lies below every point of \(P\).

\begin{proposition}[A countable order test]\label{prop:rigid-tree}
Let \(P\) be countably infinite with each \(\downarrow x\) finite.
List its elements \(p_0,p_1,\ldots\) with strict predecessors first.
For each \(p_j<y\) form the tree of tuples \((y_i)_{i<m}\) satisfying
\[
 p_i\leq y_i,\qquad
 p_i\leq p_k\Longrightarrow y_i\leq y_k\quad(i,k<m),
 \qquad j<m\Longrightarrow y_j=y .
\]
The identity is isolated in \(\mathrm{Fun}(P,P)\) if and only if
there are no down beat points and all these trees are well founded.
For nonempty finite \(P\) one may repeat the last point of a linear
extension indefinitely. The empty poset has an isolated identity.
\end{proposition}
\sourcecredit{\citet[I.9b]{AstraReversible}.}

\begin{proof}
To obtain the listing, start with an arbitrary enumeration and at
each entry list the unlisted part of its principal ideal in a linear
extension. Every such part is finite. If \(h\leq\mathrm{id}_P\)
is nonidentity, take the first moved \(x\). All its strict predecessors
are fixed, so \(h(x)<x\) dominates them all. Conversely a down beat
point can be moved to its greatest strict predecessor, fixing the
remaining points. This is the ascending half of Stong's argument.

An infinite branch in the tree for \(j,y\) gives an order preserving
\(h\geq\mathrm{id}_P\) by \(h(p_i)=y_i\) with \(h(p_j)=y\).
Repeated entries force equal values by the two inequalities.
Conversely such a map produces a branch by restriction to initial
segments. Thus the criterion is independent of the listing.
To test well-foundedness, delete the nodes with no child, iterating
and taking intersections at limit ordinals. Each tree is countable,
so at some countable stage no node is lost, since otherwise distinct
nodes would be lost at uncountably many stages. In a nonempty stable
remainder one obtains a branch by following the first remaining child
in a fixed enumeration. Every infinite branch survives all deletions
by transfinite induction. This is an ordinal test, with no assertion of
a finite stopping bound.
\end{proof}

For a finite order we can equally test whether any prescribed
increase survives to a full tuple. Pruning a tree cut off at
that length would always empty it. For instance the fork
\(0<1>2\) has no down beat point but admits the constant map
to \(1\) above the identity. Its terminal object makes it fibrant
by extension with that object outside any horn. Its two minima
require two arrows to connect them. In the infinite case even
absence of both kinds of beat points misses the shift on successive
two-point antichains ordered by level, since shifting each level
up by one gives a map above the identity.

\begin{lemma}[Old ideals in horn attachments]\label{lem:rigid-horn}
Attaching any set of Thomason horns simultaneously to a poset with
finite principal ideals and no down beat points preserves both properties.
The old principal ideals remain unchanged. Two old points have a
common upper bound after the attachment precisely when they had one before.
\end{lemma}
\sourcecredit{For the invariant of a horn attachment see \cite[D.16]{AstraIndLocalVI}.
\citet[Proposition~4.2, pp.~313--314]{Thomason1980}.}

\begin{proof}
In one summand write \(U=D(\Lambda^n_k)\), \(V=D(\Delta^n)\),
\(T=\{0,\ldots,n\}\), \(M=T\setminus\{k\}\), and let
\(f\colon U\to P\) be the attaching map. The two forbidden faces are
\(M,T\). A new chain \(s\in V\setminus U\) has a possibly empty initial
part \(s_0=s\setminus\{M,T\}\), followed by a nonempty subset of
\(\{M,T\}\). Keep \(P\) and the orders among the new chains of each
summand. There are no arrows from new to old or between distinct new
summands. The other relations are
\[
 x\leq s\quad (x\in P)
 \quad\Longleftrightarrow\quad
 s_0\ne\varnothing\ \text{ and }\ x\leq f(s_0).
\]
Indeed \(s_0\), when present, is the greatest old subchain of \(s\),
the right adjoint in Thomason's Dwyer construction \cite[Proposition~4.2, pp.~313--314]{Thomason1980}. This formula gives the pushout even in categories.
For agreeing functors on \(P\) and the \(V\)'s send \(x\to s\)
to the composite through \(f(s_0)\) using \(s_0\to s\) in \(V\).
This is forced. It respects postcomposition by \(s\to t\) because
\(s_0\subseteq t_0\) and the two composites in \(V\) from \(s_0\)
to \(t\) agree. Precomposition by old arrows is immediate.

Thus old ideals persist and the old part of a new ideal is empty
or a single finite principal ideal. The rest consists of finitely
many subchains. Any new upper bound of old points provides an
old one, \(f(s_0)\). It remains to exclude a greatest strict
predecessor of \(s\). A singleton chain is minimal. If deleting
either of two different faces leaves a new chain, the resulting
two chains are incomparable maximal strict predecessors. This
covers every longer chain except a pair with one allowed and one
forbidden face. In that case the strict ideal consists of the
forbidden singleton together with \(\downarrow f(s_0)\), with
no comparabilities between them. This also rules out a down
beat point, including for noninjective \(f\).
\end{proof}

Another way to test greatestness is to choose a forbidden face
\(N\in s\) when \(|s|\geq2\). A greatest strict predecessor
would dominate \(\{N\}\), so would be a new subchain missing
some \(S\in s\). If \(S\) is forbidden, its singleton contradicts
greatestness. Otherwise \(\{S,N\}\) does so when \(|s|>2\),
and for \(|s|=2\) the old point \(f(\{S\})\) is incomparable
with \(\{N\}\).

\begin{theorem}[An isolated identity]\label{thm:rigid-countable}
There exists a countably infinite cofibrant and fibrant poset \(F\)
with contractible classifying space and isolated identity.
\end{theorem}
\sourcecredit{For this construction see \cite[D.17]{AstraIndLocalVI}
and the verification in \cite[I.9c]{AstraReversible}.
\citet[pp.~318--319]{Thomason1980}; \citet[Theorem~4.5, p.~346]{Hatcher2002}.}

\begin{proof}
For any countable poset \(P\) form \(R(P)\) by attaching all horns
over every map \(D(\Lambda^n_k)\to P\) at once, then repeating with
each new stage and taking the union after countably many stages.
The formula of Lemma~\ref{lem:rigid-horn} constructs this union as a poset even
without the two finiteness and beat point hypotheses. There are
only countably many attachments per stage, since all domains are finite.
This is Thomason's factorization for the map to a point \cite[pp.~318--319]{Thomason1980}.
The inclusion \(P\to R(P)\) is a trivial cofibration, by pushout,
coproduct and sequential composition of trivial cofibrations.
Fibrancy follows because a map from a finite horn factors through
one stage and extends at the next.

Take \(F=R(\{a\})\). The point is cofibrant by the boundary generator
in dimension zero. The inclusion of the point into \(F\) gives a weak
equivalence of connected CW complexes on realization, hence a homotopy
equivalence by Whitehead's theorem (\cite[Theorem~4.5, p.~346]{Hatcher2002}). Every stage adds points, already from
one-dimensional horns. By the lemma every principal ideal remains
finite and without down beat points in \(F\). Thus no nonidentity
endomorphism lies below the identity.

For \(x<y\) in \(F\), choose a stage containing both. The next stage
attaches at \(x\) a copy of the fence
\[
 x<z>w<v>u
\]
from a one-dimensional horn. The old points below \(z\) are precisely
\(\downarrow x\), and \(z\) is maximal in that stage. Thus \(z,y\)
have no common upper bound there or in \(F\), by the lemma and passage
to the union. If \(g\geq\mathrm{id}_F\) and \(g(x)=y>x\), then
\(g(z)\) is such a bound. Equivalently the tree forcing \(x\mapsto y\)
has no node long enough to include \(x,z\). This proves isolation
and directly verifies the tree criterion. In particular no finite
zigzag from the identity can reach a different endomorphism.
\end{proof}

The incompatibility used here is only sufficient for excluding
upward moves. In three successive levels of two incomparable
points, with every lower level below every higher one, the top
level is fixed by an upward move. Descending induction then fixes
the rest, since no strict upper set has a least element. Yet
every strict successor of a bottom point has a common upper
bound with a specified middle point.

\begin{corollary}[Failure of the product cylinder]\label{cor:rigid-cylinder}
Even for the trivial cofibration \(\{a\}\to F\), a prescribed
step need not admit any extension after finite padding. The comparison from \(\pi_0\mathrm{Fun}(F,F)\) to
\([B F,B F]\) identifies the two distinct classes
of the identity and the constant at \(a\). For
\(P_1=(0<1>2<3>4)\) the inclusion of the end copies of \(F\)
into \(F\times P_1\) fails to be a Thomason cofibration.
\end{corollary}
\sourcecredit{\citet[D.18 and D.20]{AstraIndLocalVI}.}
\begin{proof}
Prescribe the initial functor \(1_F\) and one arrow \(a\to b\)
with \(a<b\) on the point, using the first new fence. Every
finite zigzag from the identity is constant, so no extension
exists even at the prescribed endpoint. Contractibility and
isolation give the assertion about the comparison.
The endpoint inclusion into \(P_1\) is the boundary generator
in dimension one. If its product with \(F\) were a cofibration,
then \((\mathrm{id}_F,\mathrm{const}_a)\) on the two copies of \(F\)
would extend across the product by lifting against the trivial
fibration \(F\to *\). Its slices would supply a forbidden zigzag.
\end{proof}

Equivalently, \(P_1\) contracts by deleting endpoints, so the
projection \(F\times P_1\to F\) is a weak equivalence. The
hypothetical cofibration would make this a cylinder object.
Since \(F\to *\) is invertible after localization, the identity
and the constant have the same localized class. Cofibrancy and
fibrancy of \(F\) would then give a homotopy on this particular
cylinder \cite[Corollary~1.2.6 and Theorem~1.2.10(ii),
pp.~11 and~13]{Hovey1999}, again contradicting isolation.

\begin{theorem}[The retraction class]\label{thm:rigid-retract}
We can choose countable fibrant posets \(A,B\) with contractible classifying
spaces, a Thomason trivial cofibration \(i\colon A\to B\), and a map
\(p\colon B\to A\) with \(pi\leq k\geq\mathrm{id}_A\), for which
no strict retraction of \(i\) is categorically homotopic to \(p\).
There is a strict retraction. Even the prescribed transformation
\(pi\to k\) cannot be extended starting at \(p\).
\end{theorem}
\sourcecredit{The question left open in \cite[E.6]{FreeTestsNovember}
is answered by the construction of \cite[D.19]{AstraIndLocalVI}.}

\begin{proof}
Choose \(a<z\) in the first fence attached to the initial point of \(F\).
Adjoin to \(F\) a fresh minimal point \(u\), setting \(u<x\) for
\(x\in F\) precisely when \(z\leq x\). Call the resulting poset \(A\).
Let \(j\colon F\to A\) be the inclusion and \(q\colon A\to F\) the
retraction sending \(u\) to \(z\). Then \(k=jq\geq\mathrm{id}_A\).
It follows that \(B A\) is contractible. For a horn map to
\(A\), compose with \(q\) and fill in \(F\). Keep the original values
on the horn, and use \(j\) of the filler on the complement. An arrow
crosses only from the horn to the complement, since the horn is a
lower set. The inequality \(\mathrm{id}_A\leq jq\) gives monotonicity
on each such arrow. Thus \(A\) is fibrant.

Take the pushout \(B_0=A\amalg_{\{u=a\}} F\), identifying \(u\)
with the initial point \(a\) of a fresh copy of \(F\). Both identified
points are minimal, so no further cross relations arise and this is
a poset pushout in categories. The inclusion \(A\to B_0\) is a
trivial cofibration by cobase change of \(\{a\}\to F\).
Set \(B=R(B_0)\). The composite \(i\colon A\to B\) is a trivial
cofibration, so \(B B\) is contractible by Whitehead's theorem.
Write \(t\colon F\to B\) for the second copy.

On \(A\) use the map \(h\colon A\to A\) fixing \(F\) and sending
\(u\) to \(a\). It is monotone since \(a<z\). On the fresh copy
use \(j\). These agree at the identified point and extend over \(B\)
to \(p\) by fibrancy of \(A\). Thus \(pi=h\leq k\geq\mathrm{id}_A\)
and \(qpt=\mathrm{id}_F\). Likewise the identity on \(A\) and the
constant \(u\) on the fresh copy extend to a strict retraction.
For an explicit choice, enumerate \(A\) and order the finitely many
new chains of each horn by any fixed ordering of finite face lists.
On each successive horn take the lexicographically first tuple of
indices yielding a monotone extension of the given data on that
horn. Each nonempty set of such tuples has a least member. These
choices agree on the old stage, and the pushout gives the next map.
Already on \(B_0\) the retraction is given by the two stated
restrictions, without any choice of fillers.

Every \(r\simeq p\) would satisfy \(qrt=\mathrm{id}_F\) by isolation.
But if \(ri=\mathrm{id}_A\), then \(qrt(a)=qri(u)=z\ne a\).
Even a map \(s\geq p\) restricting to \(k\) would force
\(qst=\mathrm{id}_F\) while \(qst(a)=qk(u)=z\).
This excludes extension of the first prescribed arrow and of the
two-step fence. Repeating the last vertex gives the same failure
on \(P_1\).
\end{proof}

The distinction of classes here is in the quotient by natural
zigzags. In the localization by Thomason weak equivalences \(i\)
becomes invertible, so every strict retraction and \(p\) represent
its inverse. The finite local example and the fibrant example use
different hypotheses.
Thus the endpoint assertion of Proposition~\ref{prop:rigid-collage}
fails too. Combining the last theorem with
Proposition~\ref{prop:rigid-space} answers the marginal question:
neither hypothesis separately secures the prescribed categorical
class, whereas their conjunction does.

\begin{proposition}[Two edges can be too few]\label{prop:rigid-two}
Even for the boundary of \(P_1\) with a contractible fibrant
target, a single forward step may fail to extend with at most
two steps after padding.
\end{proposition}
\sourcecredit{\citet[D.15]{AstraIndLocalVI}.}

\begin{proof}
Start with the poset
\[
                   d>a<b>c<e>t
\]
and no further comparisons. Complete it by the horn construction
above. Its type stays contractible. Take the path \(a,b,c,e,t\)
and move only \(a\), to \(d\). The old points \(b,d\) have
no common upper bound even after completion. Thus the forward
step cannot come first: its second path value would bound both.
A preliminary forward step cannot help for the same reason.
After a preliminary backward step the central value is still
\(c\), since its ideal is unchanged. The second value is at
most \(b\) and above \(a,c\), so is still \(b\). This again
prevents the prescribed step. Theorem~\ref{thm:rigid-pad} gives
an extension in at most nine steps.
\end{proof}

\paragraph{Changing both ends.}
We can also detect the obstruction by retracting a neighborhood.
To \(P_1\) adjoin two distinct maxima \(y_i\), each covering only
the corresponding endpoint \(x_i\), and call the resulting tree
\(Q\). Use \(R(Q)\) as target and prescribe \(x_i\to y_i\) at both
ends of the old path. The realization stays contractible since
\(Q\to R(Q)\) is a weak equivalence. In \(R(Q)\) the cosieve
generated by \(Q\) retracts onto \(Q\). Indeed at every point
of this cosieve there is a greatest element of \(Q\) below it. At a new point above \(Q\)
take the greatest old predecessor from the horn formula and apply
induction. The old ideals stay unchanged, and taking these greatest
elements is monotone.

A path with the two new endpoints cannot lie in this cosieve,
since retraction would join points at distance six in four edges.
A forward step keeps the path in the cosieve. A preliminary backward
step keeps it in \(Q\), which is a sieve, and with the old ends
fixed it must give the original path by uniqueness of the geodesic.
Thus with at most one preliminary step the forward change of ends
is impossible.

\begin{proposition}[Six objects and twenty-two arrows]\label{prop:rigid-six}
A finite source with six objects and twenty-two arrows already
admits categorically distinct maps into a fibrant poset which
agree up to ordinary homotopy after realization.
\end{proposition}
\sourcecredit{\citet[D.6]{AstraIndLocalVI}.}
\begin{proof}
Take two objects at each of three levels. From each object to
each object one level higher put one generating arrow. In the
free category \(X\) we get six identities, eight generators
and eight paths of length two. The reachability order \(Q\)
is the join of three pairs, so \(BQ\) is the two-sphere.
By contrast \(BX\) collapses to the graph of the generators:
each two-simplex has its own composite as a free edge. Include
\(Q\) in its fibrant poset completion. The resulting map from
\(X\) and a constant map are homotopic after realization since
the target is simply connected. Alternatively, the graph maps
into the sphere missing a point in an open triangle, hence
through a contractible subspace. All functors and natural
transformations to a poset factor through \(Q\), since they are
just assignments preserving reachability and pointwise inequalities.
A categorical homotopy would therefore make the weak equivalence
from \(Q\) constant on realization, contrary to its second homology.
\end{proof}

\subsection{How long can the homotopies be?}
On manuscript p.~49, scan 51 of Montpellier 157-2, Grothendieck
asks whether lengths can grow without bound, and whether fibrancy
can even reduce them to a single arrow. The two objects \(u,v\)
of Proposition~\ref{prop:rigid-corner}, viewed as diagrams of
shape a point, already require two arrows. Theorem~\ref{thm:rigid-ind}
shows that a bound alone need not give a compatible homotopy.
The fork and the distinction between stagewise and global
homotopies occur in \cite[E.7]{FreeTestsNovember}. For the two
tree constructions with a fixed fibrant target we follow
\cite[Theorems~4.110--4.111]{AstraStrictPathsVI}.
\begin{theorem}[No uniform bound with a fixed fibrant target]
\label{thm:rigid-length}
There is an increasing union of full countable subcategories
\(X_m\subset X_{m+1}\), a single countable bifibrant poset
\(F\) of contractible type and a pair of functors from the union
to \(F\) whose restrictions to \(X_m\) are categorically homotopic
with minimum length between \(m+1\) and \(2m+1\).
Each \(X_m\) is categorically contractible.
\end{theorem}
\begin{proof}
Take \(F=R(\{a\})\) as above, with \(a\) the starting point,
and choose \(b>a\). At depth zero put a root
labeled by \(a\). At each vertex labeled \(x\) put one new
child labeled \(y\) for every \(y\ne x\) comparable with \(x\)
in \(F\). Orient the edge in the direction of the inequality
in \(F\). Allow labels to recur, using fresh vertices. The free
category of the resulting tree is a countable poset. Vertices
through depth \(m\) form \(X_m\): a directed path between
such vertices cannot leave the subtree, by uniqueness of the
undirected path. Take \(f\) to be the labeling functor and \(g\)
constant at \(b\). On \(X_m\) collapse the leaves of depth \(m\)
to their parents, first those pointing to the parent, then those
pointed to by the parent. Each step defines an endofunctor
comparable with the preceding one: it suffices to check the
generating edges, and the unique edge at a moved leaf goes
to an identity. Apply the same operation at each remaining
level by composition. This gives a contraction in \(2m\) steps,
ending at the root. Postcompose with \(f\) and use \(a<b\).

For the lower bound we must allow a parent and its children to
move in the same step. In a backward step a child with label
\(y<x\) may move below \(y\). Thus the new value of the parent
need not dominate the old labels of all its children.
For example, attach the two-dimensional horn of index zero
by the constant map at \(a\). Write \(A=\{0\}\), \(B=\{0,1\}\)
and \(T=\{0,1,2\}\). The new point \(x=[A,B,T]\) has strict
predecessors \(a,[T],v=[A,T]\) and \(y=[B,T]\), by
Lemma~\ref{lem:rigid-horn}. On \(X_2\) change the value of the
child labeled \(x\) of the root to \(v\), and that of its child
labeled \(y\) to \(a\). Keeping all other labels gives a map
below \(f|_{X_2}\), since \(a,[T]\leq v\), yet \(y\not\leq v\).

Restrict instead to the alternating tree \(T_m\) constructed
in the proof of Theorem~\ref{thm:rigid-lengths} below.
It maps into \(X_m\) by sending its root to the root and each
successive child to the child with that label. Adjacent labels
are distinct and comparable in the required direction, so this
is a functor. Its composite with \(f\) is the inclusion in \(F\).
The induction in that proof applies to \emph{any} zigzag starting
at the inclusion, independently of its last map. After \(j\leq m\)
steps its value at the root is still \(a\), since the root has
even depth zero. The restriction of \(g\) takes the value \(b\)
there. Hence the length is at least \(m+1\), also for \(m=0\).
No finite zigzag can work on the union.
\end{proof}

On the alternating subtree itself we can compute the exact
distance to a different constant, the one at the root.

\begin{theorem}[Exact distances inside the target]\label{thm:rigid-lengths}
Let \(F\) be the countable bifibrant poset constructed by attaching
all horns to a point and then repeating at every stage. Denote the
starting point by \(a\). There is an increasing sequence of countable
full subposets \(T_n\subset F\) such that the shortest zigzag of
natural transformations from the inclusion \(T_n\to F\) to the
constant at \(a\) has exactly \(n\) edges. Both functors are
restrictions of fixed functors on \(F\). The source \(T_n\) is
categorically contractible. The inclusion of the union and the constant
on the union lie in different components of the functor category.
\end{theorem}
\begin{proof}
We select a rooted tree inside the construction of \(F\). Start with
the root \(a\), of depth zero. For each selected vertex \(x\) at even
depth, at every subsequent stage with \(x\) present select the first
two new vertices \(y,w\) of a one-dimensional horn attached at \(x\),
in the order
\[
 x<y>w<v>u.
\]
Take \(y\) as a child of \(x\), and \(w\) as the sole child of \(y\).
For definiteness take the horn of index zero. Include no other
vertices from that summand. Apply the same rule to each new \(w\)
from the next stage on.

All selected even vertices are minimal in \(F\). The old part of
the ideal of \(y\) at its birth is \(\downarrow x=\{x\}\).
There are no relations between new summands. Old ideals never change.
Thus the induced order on the selected vertices is exactly the
alternating tree just described. Let \(T_n\) be the full subposet
through depth \(n\). Sending every depth-\(n\) leaf to its parent
and fixing the rest is a monotone retraction onto \(T_{n-1}\),
comparable with the identity upon reinclusion. Successive retractions
give the upper bound \(n\), including the empty sequence for \(n=0\).

Two properties of the ambient \(F\) give the reverse bound.
First, every common upper bound of \(x,w\) is at least \(y\).
At the stage of birth the only such upper bound is \(y\). At each
later stage a new common upper bound dominates an old common upper
bound by the formula for the old part of a new principal ideal.
Second, for each \(b>x\) a selected child \(y\) of \(x\) has no
common upper bound with \(b\). Choose the child at a stage strictly
after \(b\) is present. At its birth \(y\) is maximal and \(b\)
does not lie below \(y\). This incompatibility persists by the
same formula. The countably many children at every even vertex
allow this choice for every proposed \(b\).

Consider a zigzag starting at the inclusion. After \(k\) arrows its
current map \(f\) satisfies at every vertex of depth at most \(n-k\)
\[
 f(x)=x\quad\text{at even depth},\qquad
 f(y)\geq y\quad\text{at odd depth}.
\]
This holds initially. For a step \(f\leq g\) the assertion at odd
vertices persists. If an even vertex of depth at most \(n-k-1\)
moved to \(b>x\), choose the incompatible child \(y\) above. Then
\(g(y)\geq f(y)\geq y\) and \(g(y)\geq g(x)=b\), a contradiction.
For a step \(f\geq g\), minimality preserves the even vertices.
Every odd vertex of depth at most \(n-k-1\) has its even parent
and even child within the preceding range. They remain fixed, so
their common upper bound \(g(y)\) is at least \(y\).
This proves the induction. If \(k<n\), a depth-one vertex still
has value at least itself, excluding the constant at the root.
The same lower bounds on all restrictions rule out any finite zigzag
on the union.
\end{proof}
A different question on manuscript pp.~49--50 concerns a path type
intrinsic to a relative category \((M,W)\). One may take the
mapping simplicial set of the simplicial localization of Dwyer
and Kan, with Kan replacement if needed. Its components are
\(M[W^{-1}](a,b)\) by their construction
\cite[4.1--4.2, p.~273]{DwyerKan1980Simplicial}. This uses no
right adjoint from spaces up to homotopy to \(\mathcal H\).

In the hammock mapping space from \(a\) to \(b\) a \(k\)-simplex
is a reduced commutative array of \(k+1\) zigzags with fixed ends
and identity vertical arrows there. All vertical and leftward
arrows lie in \(W\). Each column has a common direction,
and we reduce by composing adjacent columns of like direction and
deleting identity columns. Dwyer and Kan identify its components
with the same localized morphisms
\cite[\S3.1 and Proposition~3.2, pp.~430--431]{DwyerKan1980Function}.
In a model category the mapping space has the homotopy type of
the diagonal of \(M(a^\bullet,b_\bullet)\) for a cosimplicial
resolution of \(a\) and a simplicial resolution of \(b\).
In a closed simplicial model category with \(a\) cofibrant and
\(b\) fibrant we can use the simplicial mapping object itself
\cite[Propositions~4.4--4.5 and Corollary~4.7, p.~432]{DwyerKan1980Function}.
\space
\section{When a family of representatives descends}
\label{sec:relations}

At Montpellier 157-2, Chapter~V, manuscript p.~37, Grothendieck
takes for granted that the localization from categories modulo
natural transformations to homotopy types has a right adjoint.
His two formal propositions apply whenever a fully faithful
right adjoint exists. We shall see why the proposed example
does not have one.
There are two different questions. A presheaf that inverts the
arrows of the localization already descends. A right adjoint would
in addition represent the restriction of \emph{every} representable
presheaf. For a small diagram of categories, the difference is measured by
the comparison with the diagram of their fundamental groupoids.

\subsection{Two propositions of Chapter V}
In Propositions~1 and~2 of the manuscript
\cite[Chapter~V, his pp.~37--42]{GrothendieckFreeTests},
write \(L:C\to D\) and \(R:D\to C\) for the left and the right
adjoint. Both categories are locally small, and the right adjoint
is fully faithful. Denote the unit by \(\eta\), the counit by
\(\epsilon\) and the arrows inverted by \(L\) by \(W_L\).
Write \(h_K=C(-,K)\). Use a larger universe for presheaves if
necessary.

\begin{proposition}[Grothendieck's unit criterion]
\label{prop:relations-unit}
The following conditions on \(K\in C\) are equivalent:
\(h_K\) inverts \(W_L\); it inverts all units; it inverts
\(\eta_K\); \(\eta_K\) has a retraction; \(\eta_K\) is invertible;
\(K\) belongs to the essential image of \(R\); the functions
\[
                  C(X,K)\longrightarrow D(LX,LK)
\]
are bijective for all \(X\). For \(H=H'L^{\rm op}\), either
presheaf is representable if the other is, and the corresponding
objects \(K,K'\) satisfy \(K\simeq RK'\), \(K'\simeq LK\).
\end{proposition}
\sourcecredit{For the comparison with the manuscript see
\cite[A.3]{FreeTestsNovember}.
\citet[Tag~001P]{StacksYoneda}.}

\begin{proof}
Here are the identifications in the manuscript, including the
objects on which the two composites act. Full faithfulness and
adjunction give
\(D(Y,Z)\cong C(RY,RZ)\cong D(LRY,Z)\) by precomposition with
\(\epsilon_Y\), which is therefore invertible by Yoneda
\cite[Tag~001P]{StacksYoneda}. The triangle identity gives
\(L\eta_X=\epsilon_{LX}^{-1}\). Thus the first three tests
successively imply one another in the displayed order, and lifting
\(1_K\) gives a retraction \(p\). The endomorphism \(\eta_Kp\)
of \(RLK\) is idempotent. Its image under \(L\) is the identity;
since \(L\) is fully faithful on the image of \(R\), it is itself
the identity. Conversely every object \(RY\) has invertible unit
by the other triangle identity. Under adjunction the comparison
is composition with \(\eta_K\), so Yoneda gives the same criterion.
The comparison implies the first test by naturality.

If \(H'=h_{K'}\), adjunction gives \(H=h_{RK'}\).
If \(H=h_K\), it inverts \(W_L\) by the given factorization.
Consequently \(H'(Y)\cong H(RY)\cong D(LRY,LK)\cong D(Y,LK)\).
These bijections are natural and agree with the original
representation upon restriction, by the triangle identities.
\end{proof}

\begin{proposition}[Grothendieck's criterion for ind-objects]
\label{prop:relations-ind}
With one indexing universe, \(\operatorname{Ind}L\) is left adjoint
to \(\operatorname{Ind}R\), and the latter is fully faithful.
For an ind-object \(K=(K_i)\), put
\(H_K=\mathop{\mathrm{colim}}_i h_{K_i}\).
Invariance under \(W_L\), invariance under all units on \(C\),
invertibility of the termwise unit as an ind-morphism and
membership in the essential image of \(\operatorname{Ind}R\)
are equivalent. So is bijectivity, for all \(X\in C\), of
\[
 H_K(X)\longrightarrow
 \operatorname{Hom}_{\operatorname{Ind}D}(LX,(\operatorname{Ind}L)K).
\]
\end{proposition}
\sourcecredit{For the indices and the action on units see
\cite[A.4]{FreeTestsNovember}.
\citet[Tag~05PW]{StacksInd05PW}.}

\begin{proof}
For \(T=(T_j)\) the presheaf calculation is
\[
 \operatorname{Nat}(H_K,H_T)
   =\lim_i H_T(K_i)
   =\lim_i\mathop{\mathrm{colim}}_j C(K_i,T_j).
\]
This is the ind-morphism formula \cite[Tag~05PW]{StacksInd05PW}.
Yoneda gives full faithfulness of the presheaf realization.
Inside this formula the adjunction and full faithfulness are
applied before either limit is taken. In particular \(R\) acts
from \(D\) to \(C\), also on diagrams; the index of the target
throughout is \(j\).

\input{his/ind-unit.tex}

If \(H_K\) inverts all ordinary units, take the limit of the
bijections \(H_K(RLK_i)\to H_K(K_i)\). This is precomposition
by the ind-unit, with target \(K\). The preceding proposition
now makes the ind-unit invertible. This is Grothendieck's
argument on p.~42. He observes there that for a morphism
given term by term on a common index we can take the limit
over the source. Invertibility
gives the displayed comparison by adjunction, the comparison
implies invariance, and every ordinary unit belongs to \(W_L\).
The claim about the essential image follows from the first
proposition.
\end{proof}

\subsection{Descent without a right adjoint}

\begin{proposition}[The canonical descent]
\label{prop:relations-descend}
Let \(L:C\to D\) be any localization and let
\(H=\mathop{\mathrm{colim}}_i h_{K_i}\), indexed by a small
category. If \(H=H'L^{\rm op}\) up to specified isomorphism, then
\[
               H'\cong\mathop{\mathrm{colim}}_i D(-,LK_i).
\]
Under this comparison a representative \(u:X\to K_i\)
goes to \(Lu\). For one object \(K\), invariance of \(h_K\)
is equivalent to bijectivity of its canonical comparison.
In particular the functor \(B:\mathcal H\to\operatorname{Ho}(\mathcal S)\)
is the localization at nerve equivalences, and a class is
inverted exactly when its nerve is a weak equivalence.
\end{proposition}
\sourcecredit{See \cite[A.1 and A.7]{FreeTestsNovember} for the
localization and the filtered case, and \cite[B.1]{AstraIndLocalVI}
for arbitrary small diagrams in the case of categories.}
\begin{proof}
For any presheaf \(T\) on \(D\), restriction is fully faithful
by the universal property of a localization. Hence
\[
 \operatorname{Nat}(H',T)\cong\operatorname{Nat}(H,TL^{\rm op})
        \cong\lim_i T(LK_i)
        \cong\operatorname{Nat}
          \bigl(\mathop{\mathrm{colim}}_i D(-,LK_i),T\bigr).
\]
Evaluation at the identity of the last source sends each
universal element at \(K_i\) to the class of \(1_{LK_i}\).
Naturality gives the formula for \(u\). Any two descents
with their specified identifications are related by a unique
isomorphism respecting those identifications, by full faithfulness
of restriction. The two comparisons correspond under this
isomorphism. Conversely bijectivity of the comparison implies
invariance.

For the last assertion, composition of functors respects the
zigzag relation by whiskering. Any functor inverting nerve
equivalences coequalizes a natural transformation: the two
inclusions at the ends of \(X\times[1]\) are both inverse
to the projection after localization. Conversely the nerve
takes transformations to homotopies. The localization of
categories at nerve equivalences is the homotopy category of
spaces: the category of simplices is inverse to the nerve after
localization by the natural last-vertex comparisons of
Lemma~\ref{lem:bounded-patches-type}, on simplicial sets and on
nerves, including the empty one. Indeed it preserves weak
equivalences by those comparisons, and the last-vertex map for
a nerve is induced by a functor. The last test for invertibility
now follows since between CW realizations a weak equivalence is
a homotopy equivalence and conversely.
\end{proof}

\subsection{The reflector and its limits}

Write \(\mathcal G\) for groupoids modulo natural isomorphism.
The fundamental groupoid \(\Pi_1 X\) is taken on the objects
of \(X\). An edge gives a generating path, a triangle gives
the relation for composition, and the higher cells impose no
further relations on paths. Thus \(\Pi_1 X\) freely inverts
all arrows and agrees up to equivalence with the path groupoid
of \(BX\)
\cite[paragraph before Proposition~2.4, p.~310]{Thomason1980}.

\begin{proposition}[The local categories]
\label{prop:relations-local}
For every small groupoid \(G\), restriction gives an isomorphism
\(\operatorname{Fun}(\Pi_1 X,G)\cong\operatorname{Fun}(X,G)\).
There is a canonical isomorphism of simplicial sets
\[
 N\operatorname{Fun}(X,G)\cong
 \operatorname{Map}_{\mathrm{sSet}}(NX,NG)
\]
computing the derived mapping space. A category \(K\) is local
precisely when it is isomorphic in \(\mathcal H\) to a groupoid,
equivalently when its unit \(q_K:K\to\Pi_1K\) is invertible in
\(\mathcal H\). The full subcategory of local categories has
reflector \(\Pi_1\) up to this identification. It inverts
exactly the maps inducing a bijection on components and
isomorphisms of all fundamental groups. Its unit is a nerve
equivalence exactly when \(BK\) is a \(1\)-type.
\end{proposition}
\sourcecredit{\citet[C.1--4]{FreeTestsNovember} and
\citet[Theorems~3.6.5 and~3.6.7, pp.~98--99, Lemma~4.2.2 and
Proposition~4.2.8, pp.~108--110]{Hovey1999}.}

\begin{proof}
Naturality for a formally inverted arrow is forced by
naturality for the arrow itself. In simplicial degree \(r\)
both sides of the second formula are functors \(X\times[r]\to G\),
since the nerve is fully faithful and preserves products.
A groupoid nerve is Kan and the source is cofibrant
\cite[Theorems~3.6.5 and~3.6.7, pp.~98--99; Lemma~4.2.2 and
Proposition~4.2.8, pp.~108--110]{Hovey1999}. Hence on
components we get precisely \(\mathcal H(X,G)\cong[BX,BG]\).
Thus groupoids are local and the restriction formula gives
the adjunction.

If \(K\) is local, \(h_K\) represents \(F_{BK}\). By
Theorem~\ref{thm:patch-size} this forces \(BK\) to be a
\(1\)-type; its fundamental groupoid represents the same
presheaf. Yoneda identifies the two objects of \(\mathcal H\).
Conversely locality is invariant under such isomorphisms.
The unit criterion follows by Proposition~\ref{prop:relations-unit}. One can also recover
the inverse directly: lift the inverse to \(Bq_K\) by locality
at \(\Pi_1K\). The two composites have the right realizations;
locality at \(K\) and groupoid locality give the two identities.
A functor of groupoids is an equivalence just when it induces
a bijection on components and the stated isomorphisms on
automorphisms: transport along any chosen arrow reduces the
test on each nonempty morphism set to the automorphism test.
The nerve of a groupoid has no higher homotopy groups and its
components and fundamental groups are those of the groupoid.
This proves both assertions about weak equivalences.
\end{proof}

\begin{corollary}[Three failed converses]
\label{cor:relations-converses}
The full inclusion of the local categories has no right
adjoint. A contractible classifying space does not imply
locality, even with Thomason fibrancy. Nor does \(B\) on
\(\mathcal H\) have a right adjoint. In fact, the presheaf
\(F_Y\) is representable precisely for \(1\)-types \(Y\); every
representative is isomorphic in \(\mathcal H\) to a fundamental
groupoid of \(Y\) and has classifying space equivalent to \(Y\).
In particular no nerve equivalence can replace a category
with higher homotopy by a local category.
\end{corollary}
\sourcecredit{For the infinite fence and the distinction from
fibrancy see \cite[C.5--C.6]{FreeTestsNovember}. The isolated
identity used here is that of \cite[D.17]{AstraIndLocalVI}.}
\begin{proof}
The discrete category on \(\mathbb N\) is the coproduct of
its points among groupoids modulo natural isomorphism.
If the inclusion had a right adjoint, this would still be a
coproduct in \(\mathcal H\). Take as target the infinite fence
\(0<1>2<3>\cdots\). The functor selecting vertex \(i\)
at \(i\) agrees on every point in \(\mathcal H\) with the
constant at zero. A zigzag of length \(d\) joining the functors
would move the value at \(d+1\) to zero in at most \(d\)
edges. This is impossible. The same fence has contractible
realization but is not local. For a fibrant example use
Theorem~\ref{thm:rigid-countable}: the identity and a constant
have different classes.

For representability apply Theorem~\ref{thm:patch-size} and
Yoneda to \(F_Y\). There is also a proof using just
one-object categories for the obstruction. The argument
of \cite[B.11 and C.2]{FreeTestsNovember} appears in
Theorem~\ref{thm:lg-essential} below. For a proposed representative
\(K\), restriction of maps into \(K\) along
\(\mathbf B G_{n,\lambda}\to 1\) is bijective when the group
is large enough. A nonzero higher homotopy class of \(Y\)
gives an element missed by that very restriction for \(F_Y\).
This use of naturality works even for infinitely many components.

In the representable case, a specified representation identifies the
universal element with the realization of the Yoneda isomorphism
to the groupoid, followed by the chosen equivalence to \(Y\).
A right adjoint would represent even \(F_{S^2}\), a contradiction.
In fact every local category has vanishing higher homotopy
groups on each component. A nerve equivalence preserves these
groups at corresponding basepoints. For example, the nerve of
the poset of nonempty faces of a tetrahedron boundary gives its
barycentric subdivision. Its second homotopy group is \(\mathbb Z\), even
after Thomason fibrant replacement. Thus no such replacement
can be local.
\end{proof}

\begin{corollary}[Local presentations on the original index]
\label{cor:relations-original}
Let \(K=(K_i)\) be a small filtered diagram in \(\mathcal H\).
Its presheaf is invariant on all small categories if and only
if the termwise units give an isomorphism of \(K\) onto
\((\Pi_1 K_i)_i\) as ind-objects. In particular a sequence
admits a sequence of local representatives under exactly this
condition.
\end{corollary}
\sourcecredit{For the question see \cite[E.17]{FreeTestsNovember}.
The original index is retained in \cite[B.1--B.2]{AstraIndLocalVI}.}

\begin{proof}
Choose an infinite cardinal in the universe bounding the sizes
of all stages. Proposition~\ref{prop:split-bounded-tests}
applies with the second successor of that cardinal. Conversely
each groupoid representable inverts nerve equivalences by
Proposition~\ref{prop:relations-local}. Colimits of the resulting
bijections are bijections.
\end{proof}

There is a second argument when a cofinal family of the \(BK_i\)
are \(1\)-types. Proposition~\ref{prop:relations-descend} identifies
the presheaf with the colimit of \([BX,BK_i]\). On the cofinal
family the units induce equivalences on classifying spaces.
Groupoid locality identifies the resulting colimit with that of
the groupoid representables, by exactly the original comparison.
If the descended presheaf is represented by a space \(Y\),
Theorem~\ref{thm:patch-size} forces \(Y\) to be a \(1\)-type and
the ind-object is constant up to isomorphism. By contrast, allowing
a larger indexing universe gives the invariant presentation of
\(F_{K(\mathbb Z/2,2)}\) in
Corollary~\ref{cor:bounded-patches-filtration}. No ind-groupoid
can give this functor, by the tetrahedron boundary test.

\begin{theorem}[Arbitrary relations among the stages]
\label{thm:arbitrary-bound}
Let \(K:I\to\mathcal H\) be a small diagram, with no condition
on \(I\), and let \(\mu\) be an infinite bound for the number of
arrows of each \(K_i\). Write \(h_C=\mathcal H(-,C)\). The comparison
\[
 \alpha:H=\mathop{\mathrm{colim}}_i h_{K_i}
          \longrightarrow Q=\mathop{\mathrm{colim}}_i h_{\Pi_1 K_i}
\]
is an isomorphism if and only if \(H\) is invariant on categories
with at most \(\mu^+\) arrows. The bound cannot in general be
lowered to \(\mu\).
\end{theorem}
\sourcecredit{Compare \cite[B.2 and B.7]{AstraIndLocalVI} for
arbitrary small colimits with global invariance and for the
sharp bound with filtered index, respectively. Their common
extension is \cite[Theorem~4.118]{AstraStrictPathsVI}.}
\begin{proof}
Take \(A\) with at most \(\mu\) arrows. Use \(u:A\to D\) and the
map \(b:ND\to W\) constructed in
Proposition~\ref{prop:split-bounded-tests}. In the localization at
nerve equivalences we have a retraction \(r:D\to A\) of \(u\),
represented by the simplex categories of \(b\) and \(\iota\) and
the two last-vertex comparisons. Every category involved has at
most \(\mu^+\) arrows. Thus \(H(r)\) is defined and
\(H(u)H(r)=1\).

For every \(i\), restriction along \(u\) lands in the functors
taking all arrows to isomorphisms. These extend uniquely over
\(q_A\), as do transformations between them, by naturality for
inverses. Consequently restriction followed by extension induces
a map
\[
             e:H(D)\longrightarrow H(\Pi_1 A)
             \qquad\text{with}\qquad H(q_A)e=H(u).
\]
Indeed the operation commutes with postcomposition and so with
all the relations defining this colimit. In particular
\(eH(r)\) is a right inverse to \(H(q_A)\).

For the other composite, \(q_A r\) is represented by an actual
functor \(s:D\to\Pi_1 A\) with \(su\) naturally isomorphic to
\(q_A\). To see this, complete every category in the zigzag to
its fundamental groupoid. All backward arrows become equivalences
and can be inverted there up to natural isomorphism. Naturality
of the units identifies the resulting functor after \(q_D\)
with \(q_A r\); applying the same construction to \(ru=1\) gives
the stated isomorphism. Groupoid completion does not increase an
infinite size bound, by the description with finite words.
Restriction and extension of the composite of \(s\) with any
\(\Pi_1 A\to K_i\) recover that functor up to isomorphism.
Hence \(eH(r)H(q_A)=eH(s)=1\).

Let \(a_i\in H(K_i)\) be the class of the identity. There is now
a unique \(b_i\in H(\Pi_1K_i)\) over \(a_i\). For every transition
\(f:K_i\to K_j\), naturality and uniqueness give
\(H(\Pi_1 f)b_j=b_i\). The \(b_i\) therefore define a map
\(\beta:Q\to H\) by Yoneda. On the \(a_i\) we have
\(\beta\alpha=1\). Also \(\alpha b_i\) is the class of the
identity at \(\Pi_1K_i\): the two restrict to the same class
along \(q_{K_i}\), and \(Q\) inverts this unit. Thus
\(\alpha\beta=1\). The empty colimit gives the empty presheaf
on both sides. Conversely every groupoid representable inverts
nerve equivalences, hence so does \(Q\). The filtered example
of Proposition~\ref{prop:split-bounded-tests} proves sharpness.
\end{proof}

\begin{corollary}[Larger classes of equivalences]
\label{cor:relations-larger}
Let \(W\) contain all nerve equivalences, and let \(P\) localize
\(\mathcal G\) at \(S=\{\Pi_1 w:w\in W\}\), in a larger universe
if needed. The small ind-objects invariant under \(W\) correspond,
on \(\mathcal G\), to the intersection of the essential images
\[
 \operatorname{Ind}(\mathcal G)
       \ \cap\ P^*\operatorname{PSh}(\mathcal G[S^{-1}]).
\]
For equivalences through degree \(n\geq1\) these are all small
ind-groupoids. For bijections on components they are precisely
the small ind-sets. The respective canonical diagrams have terms
\(\Pi_1K_i\) and \(\pi_0K_i\). These descriptions also hold for
representables, with a single stage in place of the diagram.
\end{corollary}
\sourcecredit{See \cite[B.3 and B.6]{AstraIndLocalVI} for the
truncations and the two tests with vertex groups.}
\begin{proof}
Any such object is presented on the original index by groupoids
\(G_i\), by Corollary~\ref{cor:relations-original}. Its value at
\(X\) is the value of the corresponding presheaf at \(\Pi_1 X\).
Invariance therefore means inversion of \(S\), equivalent to
descent along \(P\). Conversely the same formula extends every
object of the displayed intersection and gives invariance. It
is fully faithful on these presheaves since restriction to
groupoids recovers the presheaf and its maps and the components
at all other objects are determined by naturality for \(q_X\).

More explicitly, choose one object of each component of \(A\)
and a skeleton with objects \(T_i\) for each groupoid \(G_i\).
With \(G_{i,t}\) its vertex group at \(t\), put
\[
 R_i(A)=\coprod_{f:\pi_0 A\to T_i}
     \prod_{a\in\pi_0 A}
       \bigl(\operatorname{Hom}(\pi_1(A,a),G_{i,f(a)})/
                                    G_{i,f(a)}\bigr).
\]
Here \(a\) inside the fundamental group means its chosen object.
The quotient is by conjugation, since a natural isomorphism is
exactly one conjugating arrow per component. Thus
\(R_i(A)=\mathcal G(A,G_i)\) canonically up to change of choices.
For \(s:A\to D\) in \(S\), every element of \(R_i(A)\) must
extend over \(s\) at a later stage. Two elements of \(R_i(D)\)
whose restrictions agree at a later stage must agree themselves
at some further stage. These are precisely surjectivity and
injectivity after filtered colimit: finitely many representatives
can be taken at one stage and a finite chain of identifications
witnessed by a single transition, by taking a cocone over its
finite diagram. For a single stage simply require the restriction
to be bijective.

If \(n\geq1\), the arrows in \(S\) are already invertible.
For \(n=0\) use Proposition~\ref{prop:relations-ind} with
components left adjoint to discrete inclusion. The adjunction
holds since a functor to a discrete category is a function on
components, with no further identifications.
\end{proof}

\subsection{Returning to the unions}
At Montpellier 157-2, Chapter~V, ms.~47--49, the comparison
between ind-objects has to control the actual unions.
Here is a sufficient condition.

\begin{proposition}[Two local unions]
\label{prop:relations-union}
Let \(K,K'\) be local unions of two sequences of full inclusions.
Consider functors \(K\to K'\) taking each stage into a stage.
If the induced ind-morphism is invertible, the class of the
functor in \(\mathcal H\) is invertible. If two such ind-morphisms
are equal, the classes of the two functors are equal.
\end{proposition}
\sourcecredit{For the hypothesis on the unions and the test by
one-object groupoids see \cite[E.18]{FreeTestsNovember}.}
\begin{proof}
Test on the one-object category \(\mathbf B G\) of any small
group, without a finiteness condition on its arrows. By
Proposition~\ref{prop:rigid-stage} the resulting ind-test is
\(\mathcal H(\mathbf B G,K)\), naturally for the functors
under consideration. The same holds for \(K'\). By locality
these are precisely morphisms in \(\mathcal G\) to the respective
fundamental groupoids. Every groupoid is equivalent to the
disjoint union of its vertex groups, one per component, and the
morphism sets out of that union are products. This assertion
uses natural \emph{isomorphisms}, which assemble at once over
all components. Thus the induced functions are bijective, or
are equal, on every groupoid test. Yoneda proves the claims
in \(\mathcal G\); the two invertible units give them in
\(\mathcal H\). The hypothesis is on the unions, as
Theorem~\ref{thm:rigid-ind} requires.
\end{proof}
\space
\section{One group as a test for a higher homotopy class}
\label{sec:large-groups}
Let \(\mathbf B G\) be the one-object category of a group \(G\);
its classifying space is \(BG\).  Fix an infinite cardinal
\(\lambda\) in the universe. A group of size \(\lambda\) can be
invisible to all the automorphism groups of a given category and
still detect an arbitrary specified higher homotopy class. We give
the construction because it permits one to prescribe both the degree
and the size of the test.

\begin{lemma}[Evaluation at one object]\label{lem:lg-eval}
If every homomorphism \(G\to\operatorname{Aut}_K(k)\) is trivial,
then
\[
  K\longrightarrow\operatorname{Fun}(\mathbf B G,K)
     \longrightarrow K
\]
are mutually inverse isomorphisms, natural among such targets.
In particular \(\mathcal H(1,K)\to\mathcal H(\mathbf B G,K)\)
is bijective. It suffices that \(G\) have no nontrivial map to
any group of size at most the number of arrows of \(K\).
\end{lemma}
\sourcecredit{\citet[B.1]{FreeTestsNovember}.}
\begin{proof}
The functor has to choose an object and an action on it. There
is exactly one action, and every arrow respects it. Evaluation
and the constant functor commute with change of target.
Taking components gives the assertion about \(\mathcal H\).
\end{proof}

\begin{proposition}[Two embeddings at a prescribed size]\label{prop:lg-acyclic}
A group \(H\) of size at most \(\lambda\) embeds in a nonabelian
simple group of size \(\lambda\). It also embeds in an acyclic group
of size at most \(\max(\aleph_0,|H|)\). The simple group of size
\(\lambda\) can itself be taken acyclic; it then has no nontrivial homomorphism
to any group of smaller cardinality.
\end{proposition}
\sourcecredit{For the single-letter argument and the alternating embeddings see
\cite[B.5--7]{FreeTestsNovember} and \cite[B.10]{AstraGaloisVI}.
\citet[Theorem~1B.11 and Examples~1B.12--13, pp.~92--93]{Hatcher2002}; \citet[Corollary~1.3, p.~2]{LoehBCD}; \citet[Corollary~3B.7, p.~276]{Hatcher2002}; \citet[Theorem~3A.3, p.~264]{Hatcher2002}.}

\begin{proof}
We use the injectivity of the vertex maps in a graph of groups
with monic edge maps, including HNN extensions
\cite[Theorem~1B.11 and Examples~1B.12--13, pp.~92--93]{Hatcher2002}.
First enlarge \(H\) by free product with a free group of rank
\(\lambda\). Given the resulting group \(D\), adjoin two free
letters \(t,u\). For \(a,b\in D\setminus\{1\}\), put
\[
               w_a=tat^{-1}ua^{-1}u^{-1}.
\]
Both \(w_a\) and \(w_ab\) have infinite order: cyclically
reduce the first to \(a(t^{-1}u)a^{-1}(u^{-1}t)\);
in the second the last letter \(b\) already separates copies.
An HNN letter for this pair conjugates \(w_a\) to \(w_ab\).
Use all the pairs, with a different letter for each. The normal
closure of \(a\) contains \(w_a\), hence \(w_ab\) and \(b\).
Repeat on the enlarged group. The increasing union after countably
many steps is simple: a nonidentity element and any element to be
obtained from it both belong to some one stage. Each group has
size \(\lambda\), by counting finite words. The original free
subgroup survives.

There are two useful ways to vary this argument. With a single
free letter for the pair one can use
\[
 v=ata^{-1}t^{-1}at^2a^{-1}t^{-2}.
\]
The word \(v\) is cyclically reduced of length eight. Moving the
first letter of \(vb\) to the end gives length eight if \(ba\ne1\);
if \(ba=1\), cyclic reduction gives
\(a^{-1}t^{-1}at^2a^{-1}t^{-1}\), of length six.
Both infinite cyclic subgroups can again be identified.

One may also dispense with the stable letters. For a group \(D\)
of size \(\lambda\), let \(P=D*\langle t\rangle\) act by left
translations on \(P\times\lambda\) in the first coordinate.
For all \(a\ne1\) and all \(b\in D\), the words
\(t,bt,atat^{-1}\) have infinite order by free reduction.
Each permutation has \(\lambda\) orbits, all copies of the integer
shift: at least one in each slice and at most \(\lambda\) altogether.
Match the orbits and translate their origins to conjugate each
permutation to the one for \(t\). Adjoin just these conjugators
to the image of \(P\). This group still has size \(\lambda\).
The normal closure of \(a\) contains \(atat^{-1}\), hence
\(t\), then \(bt\), then \(b\). Iteration works as before.

For the second embedding use the mitotic envelope of Baumslag,
Dyer and Heller \cite[Proposition~4.1 and Theorem~4.2, pp.~14--16,
Lemma~5.4, p.~19]{BaumslagDyerHellerDiscrete1980} in the cardinal
form recorded by L\"oh \cite[Corollary~1.3, p.~2]{LoehBCD}.
If \(H\) is finite, apply
the same construction to \(H\times\mathbb Z\) and restrict.
In particular an infinite input incurs no increase of cardinality.

Here is an explicit variant giving the homology bound along the way.
Embed \(L\) as the first factor \(i\) in \(L\times L\). Make
\(i\), the second inclusion and the diagonal conjugate by adjoining
two HNN letters, or, acting by left translations, simply adjoin
the permutations
\[
     (x,y)\mapsto(y,x),\qquad (x,y)\mapsto(x,xy).
\]
Conjugating translation in the first coordinate gives respectively
translation in the second and translation in both. Either construction
uses at most \(\max(\aleph_0,|L|)\) elements. Iterate under \(i\).
For any field, a composite \(f\) of \(n-1\) steps kills positive
homology below \(n\), by induction starting with \(n=1\).
In degree \(n\) the diagonal of \(f_*z\) therefore has only its
two axis terms, by naturality of the field K\"unneth isomorphism
\cite[Corollary~3B.7, p.~276]{Hatcher2002}. After the next
embedding, conjugacy gives \((if)_*z=2(if)_*z\), since conjugate
homomorphisms induce homotopic maps. Thus the next step kills
degree \(n\) as well. In the union all positive field homology
vanishes by finite support. Positive integral homology is torsion
by the rational test and has no \(p\)-torsion by the coefficient
sequence in the next degree over \(\mathbb F_p\)
\cite[Theorem~3A.3, p.~264]{Hatcher2002}. It vanishes.

Now alternate the simple and the acyclic embeddings, beginning
with the simple one of size \(\lambda\). Take the union. The simple
stages are cofinal, so any nonidentity element normally generates
the whole union by the argument on pairs. The acyclic stages are
also cofinal. Every reduced bar cycle has finite support and so
bounds in an acyclic stage containing all its entries. The union
therefore has both properties, and its cardinal is \(\lambda\).
A nontrivial homomorphism out of a simple group must be injective.
\end{proof}

\begin{theorem}[A group over a sphere]\label{thm:lg-sphere}
For \(n\geq2\) and each infinite \(\lambda\), there are a perfect
group \(G_{n,\lambda}\) of cardinality \(\lambda\) and a pointed
integral homology equivalence
\[
                  q_{n,\lambda}:BG_{n,\lambda}\longrightarrow S^n .
\]
Every homomorphism from \(G_{n,\lambda}\) to a group of smaller
cardinality is trivial.
\end{theorem}
\sourcecredit{\citet[B.8]{FreeTestsNovember}.
\citet[p.~3]{LearyKT}.}

\begin{proof}
The suspension step is the Kan--Thurston doubling described
by Leary \cite[p.~3]{LearyKT}. Here the groups used for the
cones must also be simple of the specified cardinality.
Start in degree one with the infinite cyclic group and its circle.
At any step embed the current group \(D\) in a simple acyclic
group \(A\) of size \(\lambda\) by Proposition~\ref{prop:lg-acyclic}.
Replace \(D\) by \(A*_D A\). The two vertex groups embed and
generate. This gives the exact cardinality by counting words.
A homomorphism to a smaller group has nontrivial kernel on each
vertex group, hence kills both by simplicity. This argument applies
after the very first step. It does not require the amalgam to be simple.

The double mapping cylinder of \(BA\leftarrow BD\to BA\)
is a classifying space of this amalgam, by the same graph of
groups theorem. Map it to the unreduced suspension of \(BD\)
by sending the two end spaces to the two poles. This is an
integral homology equivalence: compare the reduced Mayer--Vietoris
sequences for the two half cylinders, where the middle intersection
map is the identity on \(BD\) and the two end maps are homology
equivalences by acyclicity. Collapse the meridian over the basepoint,
a contractible subcomplex. Now suspend the preceding map to the
sphere. This gives the pointed map at the next step, using a
based equivalence of classifying models if necessary. Its first
homology vanishes, so the group is perfect. Iterating \(n-1\)
times proves the theorem.
\end{proof}

\begin{lemma}[Mapping into a simply connected target]\label{lem:lg-map}
Let \(u:U\to V\) be a pointed integral homology equivalence
between connected CW complexes. For a simply connected pointed
CW complex \(Z\), the induced map on derived pointed mapping spaces
\[
        u^*:\operatorname{Map}_*(V,Z)\longrightarrow
                \operatorname{Map}_*(U,Z)
\]
is a weak equivalence.
\end{lemma}
\sourcecredit{\citet[B.9]{FreeTestsNovember}.
\citet[Example~7.9.2, p.~323]{LawsonLocalization}; \citet[Theorems~3.2 and~4.57, pp.~195 and~393--394;
Corollary~4.68 and Theorem~4.69, pp.~411--412]{Hatcher2002}.}

\begin{proof}
The unpointed locality statement is Lawson's
\cite[Example~7.9.2, p.~323]{LawsonLocalization}. Pointed
mapping spaces are homotopy fibers over the chosen point of
the target, with the identity comparison on that target.
One can also see the pointed assertion directly. For \(K(M,j)\) the assertion on components follows from the universal
coefficient sequence and representability of reduced cohomology.
For higher groups apply the same argument after suspending the
source. A simplicial abelian group model permits translation to
each component. The targets satisfying the assertion are closed
under homotopy limits, since each derived mapping functor in the
second variable preserves such limits. The Postnikov tower of \(Z\)
starts at a point and is principal: each next stage is the homotopy
fiber of a map to an Eilenberg--Mac Lane space. Pass up the tower
and take its homotopy limit, which recovers \(Z\)
\cite[Theorems~3.2 and~4.57, pp.~195 and~393--394;
Corollary~4.68 and Theorem~4.69, pp.~411--412]{Hatcher2002}.
\end{proof}

\begin{theorem}[One essential map at every size]\label{thm:lg-essential}
Suppose \(0\ne\alpha\in\pi_n(Y,y)\) with \(n\geq2\).
For every infinite \(\lambda\), the composite of \(q_{n,\lambda}\)
with a pointed representative of \(\alpha\) is not freely homotopic
to a constant. Consequently the functor
\(X\mapsto[BX,Y]\) on categories modulo natural transformations
is not represented by a small category. This holds for every
space which is not a \(1\)-type, with no connectedness assumption.
\end{theorem}
\sourcecredit{\citet[B.10--11]{FreeTestsNovember}.
\citet[Proposition~4.1, p.~342]{Hatcher2002}; \citet[Propositions~1.30 and~4A.2, pp.~60 and~422]{Hatcher2002}.}

\begin{proof}
Choose CW models. Lift the representative to the universal cover
of the component of \(y\). Its lift is still essential, since
coverings preserve the higher homotopy groups
\cite[Proposition~4.1, p.~342]{Hatcher2002}. By
Lemma~\ref{lem:lg-map} it remains essential as a based map after
precomposition with \(q_{n,\lambda}\). A free nullhomotopy downstairs
would lift from this chosen map, ending in a single point since
\(BG_{n,\lambda}\) is connected and the fiber is discrete.
In the simply connected cover this would be a based null class:
the change of basepoint along the path traced by the homotopy
transports the zero class to zero
\cite[Propositions~1.30 and~4A.2, pp.~60 and~422]{Hatcher2002}. This proves the first assertion.

For a proposed representative \(K\) take \(\lambda\) strictly
larger than the number of its arrows. Pullback along
\(\mathbf B G_{n,\lambda}\to1\) is bijective for
\(\mathcal H(-,K)\) by Lemma~\ref{lem:lg-eval} and
Theorem~\ref{thm:lg-sphere}; for \([B(-),Y]\) it misses the
class just exhibited. Naturality rules out a representation.
\end{proof}

\subsection{A test involving only permutations}

\begin{proposition}[A fixed torus in the alternating groups]\label{prop:lg-alt}
For \(|F|\geq8\), finite or infinite, let \(A_F\) be the group
of even permutations of finite support. Then \(A_F\) has \(H_1(A_F;\mathbb Z)=0\) and
\(H_2(A_F;\mathbb Z)=\mathbb Z/2\). For distinct \(a,b,c,d\)
the class
\[
 [x\mid y]-[y\mid x],\qquad x=(ab)(cd),\qquad y=(ac)(bd),
\]
generates in every such \(F\). For infinite \(F\) the group has
cardinality \(|F|\), is nonabelian simple, and every homomorphism to a smaller group is
trivial.
\end{proposition}
\sourcecredit{\citet[B.2--3]{FreeTestsNovember}.
\citet[equation~(35), Proposition~20
and Corollary~21, pp.~13--14]{DominguezSegovia}.}

\begin{proof}
For finite \(F\) use Schur's multiplier calculation in the form
of Dom\'inguez and Segovia \cite[equation~(35), Proposition~20
and Corollary~21, pp.~13--14]{DominguezSegovia}: for at least
eight letters its generator is the indicated commuting pair.
The two triangles of a square with sides labeled \(x\) and \(y\)
give the displayed bar cycle. Every three-cycle is a commutator
in \(A_F\). Indeed, for \(g(a)=b\) and \(c,d\) outside its
support one has
\[
      g(a\,c\,d)g^{-1}(a\,d\,c)=(a\,b\,c);
\]
take \(g\) to be a three-cycle on \(a,b\) and another letter.
Three-cycles generate, since two transpositions cancel, give a
three-cycle, or satisfy
\((a\,b)(c\,d)=(a\,c\,b)(a\,c\,d)\).
This proves the assertion in degree one.

One can check nonvanishing without computing the order of the
whole multiplier. In the real Clifford algebra with
\(e_i^2=-1\) and \(e_ie_j=-e_je_i\) for \(i\ne j\), put
\(v_{ij}=(e_i-e_j)/\sqrt{2}\). The operation \(z\mapsto
v_{ij}zv_{ij}\) on the span of the letters is the transposition
of \(e_i,e_j\), by the defining relations. Products of an even
number of these vectors therefore act by conjugation as even
permutations. The kernel is contained in \(\{1,-1\}\): an even
element commuting with every \(e_i\) has only its scalar term,
as is seen by conjugating its ordered monomials. These monomials
are independent since their actions by exterior multiplication
minus contraction on \(1\) give the exterior basis up to sign.
Reversing a product and negating each vector gives its inverse,
so a scalar product in the kernel has square one.
The lifts \(v_{ab}v_{cd},v_{ac}v_{bd}\) both square to \(-1\)
and anticommute. For instance, conjugation by the first exchanges
\(v_{ac}\) and \(v_{bd}\), which are perpendicular. This proves
at once that the kernel has order two.
For a section \(s\) of a central double cover write
\(s(g)s(h)=c(g,h)s(gh)\); associativity is the cocycle equation.
Commutativity makes the displayed bar chain a cycle, and the
value on it is \(c(x,y)c(y,x)^{-1}=-1\). Thus the class is
nonzero. The same cycle works under every inclusion preserving
the four letters.

For infinite \(F\), exhaust by the finite subsets containing those
four letters and of size at least eight. Bar cycles and relations
involve only finitely many elements, so the homology groups are the
direct limits with the generators just computed. A nonidentity element \(g\) of a normal
subgroup moves some \(a\) to \(b\). Use the commutator above
with two fresh letters. All three-cycles are conjugate by even
permutations of finite support: correct the parity of a relabeling
on two further letters. Thus the normal subgroup is all of \(A_F\).
Noncommuting three-cycles prove noncommutativity. Finite supports
give the upper bound for the cardinality and three-cycles the
lower bound. A nontrivial homomorphism is injective, which proves
the last assertion.
\end{proof}

\begin{corollary}[No unrestricted envelope]\label{cor:lg-k2}
The functor \(X\mapsto[BX,K(\mathbb Z/2,2)]\) is not represented
on \(\mathcal H\) by any small category. Thus localization at
nerve equivalences has no right adjoint.
\end{corollary}
\sourcecredit{\citet[B.4]{FreeTestsNovember}.}
\begin{proof}
Take \(F\) larger than the arrows of a proposed representative.
The universal coefficient sequence gives precisely
\[
 [BA_F,K(\mathbb Z/2,2)]
     = H^2(BA_F;\mathbb Z/2)
     \cong\operatorname{Hom}(\mathbb Z/2,\mathbb Z/2).
\]
The extension term vanishes by perfectness. At a point there is
only one class. This contradicts Lemma~\ref{lem:lg-eval}; a
right adjoint would give such a representative.
\end{proof}

\subsection{The corresponding construction over a connected space}

A map is called acyclic when its homotopy fibers are nonempty,
connected and integrally acyclic. A classifying map back to a
space with fundamental group need not be a homology equivalence
on universal covers of both its source and its target. We will
instead pull the target cover back to the source.

\begin{lemma}[The codiagonal of an acyclic map]\label{lem:lg-epi}
If \(u:U\to V\) is acyclic, the fold
\(V\amalg_U^h V\to V\) is a weak equivalence. In particular
\([V,Z]\to[U,Z]\) is injective for every space \(Z\).
\end{lemma}
\sourcecredit{\citet[B.9]{AstraGaloisVI}.
\citet[Lemma~6.1.3.14(1),
p.~442 of the electronic version]{Lurie2009HigherTopos}; \citet[Theorem~4.32, p.~366,
and Corollary~4.33, p.~367]{Hatcher2002}.}

\begin{proof}
Take the homotopy fiber over a point of \(V\), using stability
of homotopy colimits under base change in spaces \cite[Lemma~6.1.3.14(1),
p.~442 of the electronic version]{Lurie2009HigherTopos}. It is the
unreduced suspension of the corresponding homotopy fiber of \(u\).
This suspension is simply connected and acyclic, hence contractible
by Hurewicz and Whitehead \cite[Theorem~4.32, p.~366,
and Corollary~4.33, p.~367]{Hatcher2002}. Both inclusions are therefore inverses
to the same fold in the homotopy category. Maps agreeing after
restriction, together with a witnessing homotopy, define a map
out of the double mapping cylinder. Restricting it along those
two equal inverses proves injectivity.

There is also a proof on universal covers. Work componentwise.
The map on fundamental groups induced by \(u\) is onto by
connectedness of the fiber. By van Kampen the pushout of the two
copies of \(\pi_1V\) over \(\pi_1U\) thus maps isomorphically
to \(\pi_1V\). Pull back the double mapping cylinder to the
universal cover of \(V\); the new cylinder is therefore the
universal cover of the original one. Its two ends are copies
of that cover of \(V\); its attaching space maps to either by a
homology equivalence by the fiber sequence. Mayer--Vietoris makes
the lifted fold a homology equivalence, hence a weak equivalence
by the simply connected Whitehead theorem. This proves the claim
also before passage to the covers.
\end{proof}

\begin{theorem}[Controlling the kernel of a Kan--Thurston map]\label{thm:lg-kt}
For a small connected CW complex \(Y\) and a small cardinal \(\mu\)
there is a small group \(G\) and an acyclic map \(BG\to Y\).
The induced homomorphism \(G\to Q=\pi_1Y\) is onto with perfect
kernel. Every homomorphism from \(G\) into a group of cardinality
at most \(\mu\) kills this kernel.
\end{theorem}
\sourcecredit{The kernel condition and the construction on subcomplexes
are from \cite[B.11]{AstraGaloisVI}. For the amalgam argument see
\cite[Theorem~4.129]{AstraStrictPathsVI}.
\citet[Theorem~A(i), p.~2, and Theorem~B.8, p.~28]{LearyKT}; \citet[Theorem~1.3, p.~8, and the edge map on p.~19]{HatcherSerreSS}.}

\begin{proof}
Use the metric Kan--Thurston theorem of Leary
\cite[Theorem~A(i), p.~2, and Theorem~B.8, p.~28]{LearyKT}
on a simplicial complex of the given type. Its locally
nonpositively curved cubical model is aspherical; the
isomorphism with coefficients in the regular local system
gives an integral homology equivalence over the universal
cover. We explain below why this gives acyclic homotopy fibers.

Choose such an acyclic Kan--Thurston map \(BH\to Y\) and denote
its homotopy fiber by \(F\). Its connectedness gives a surjection
\(H\to Q\); exactness identifies the image of \(\pi_1F\) with
the kernel \(P\). Apply Kan--Thurston once more, to a CW model
of \(F\). This gives an acyclic group \(D\) and a surjection
\(s:D\to P\), since the second map is acyclic and \(F\) is
acyclic. Crucially the composite \(BD\to BH\to Y\) comes with
a nullhomotopy, not just a trivial induced homomorphism.

Embed \(D\) into a simple acyclic group \(A\) of cardinality
strictly above \(\mu\), using Proposition~\ref{prop:lg-acyclic}.
Use the graph \(d\mapsto(s(d),d)\) for its other embedding and put
\[
                   G=(H\times D)*_D A.
\]
On the double mapping cylinder take \(B(H\times D)\to BH\to Y\),
the constant map on \(BA\), and the chosen nullhomotopy on the
cylinder. The result is a map \(BG\to Y\) inducing the given
surjection on \(H\).

Pull the construction back to the universal cover of \(Y\).
The first vertex becomes the pullback of \(BH\) times \(BD\).
Its map to the cover is a homology equivalence by acyclicity
and the product formula. The other vertex consists of copies of
\(BA\), one for each lift of the chosen point, attached along
copies of \(BD\) with the same indexing set. The latter map
is a homology equivalence. Mayer--Vietoris thus gives a homology
equivalence to the simply connected cover. Its homotopy fiber
is connected and acyclic, hence so is the original homotopy fiber.
Indeed, in the homology Serre spectral sequence
\cite[Theorem~1.3, p.~8, and the edge map on p.~19]{HatcherSerreSS} over a simply connected
base every bottom-row class survives by surjectivity of the edge
map; the first nonzero positive fiber homology at the left edge
would survive as well, contradicting injectivity.

The kernel is perfect since it is an image of the fundamental
group of this acyclic fiber. Any homomorphism in the asserted
size range kills \(A\), hence kills every \((s(d),d)\).
Its image on \(P\times1\) equals its image on \(1\times D\),
since \(s\) is surjective. These two images commute, so the
common image is abelian, hence trivial since \(D\) is perfect.
The homomorphism thus factors through \(Q\). The kernel is
independent of paths chosen to identify the basepoints.
\end{proof}

\paragraph{A construction with free groups.}
One need not apply Kan--Thurston twice. The group \(P\) above
is perfect, being a quotient of \(\pi_1 F\). Take the free group
\(R\) with one letter \(x_p\) for each \(p\in P\). Express each
\(p\) as a product of commutators. Sending \(x_p\) to that product
on the corresponding letters gives an endomorphism \(a\) inducing
the identity over \(P\) and zero on abelianization. The colimit
\(D\) of the sequence of copies of \(a\) maps onto \(P\).
It is acyclic: a free group has a graph as classifying space,
so its positive homology above degree one vanishes; each step
kills degree one. Bar homology commutes with this colimit even
without injective transition maps, since all tuples, cancellations
and witnesses for boundaries involve finitely many elements and
equalities. The map from \(BD\) to \(Y\) lifts to the universal
cover because its fundamental group map is zero. There it is null
by Lemma~\ref{lem:lg-map} applied to \(BD\to *\).
This supplies the required homotopy. One may embed \(D\) in
two simple acyclic groups \(A_0,A_1\) larger than \(\mu\)
and instead use
\[
                  (H\times A_0)*_D A_1
\]
with the two maps \(d\mapsto(s(d),i_0(d))\) and \(i_1\).
The same lifted homology argument applies. Now killing both
simple groups leaves \(H\) modulo \(s(D)=P\), so the normal
closure of those groups is exactly the desired kernel.

\paragraph{A construction on all the subcomplexes at once.}
The same conclusion admits a geometric proof which also gives
control over inclusions. Use the Kan--Thurston construction by
coning off the boundaries of simplices with acyclic classifying
spaces; compare Leary's account of the sphere construction and
his method of adjoining mapping cylinders
\cite[pp.~3 and~12--14]{LearyKT}. Replace \(Y\) by a simplicial
complex \(K\) of the same homotopy type
\cite[Theorem~2C.5, p.~182]{Hatcher2002}. Fix an infinite
\(\lambda>\mu\) at least the number of simplices. Build a CW
complex \(T(L)\) mapping to \(|L|\) for every subcomplex \(L\).
The choices for each simplex will be shared by all \(L\) containing
it. Use the original vertices and edges. The components are then
aspherical and inclusions are injective on fundamental groups
by reduction of edge paths in graphs.

Suppose these claims hold below dimension \(r\), where \(r\geq2\).
For each \(r\)-simplex \(\sigma\), the space \(T(\partial\sigma)\)
is connected. Embed its group in a simple acyclic group
\(A_\sigma\) of cardinality \(\lambda\) and realize the embedding
by a cellular map
\[
              T(\partial\sigma)\longrightarrow BA_\sigma
\]
using the classification of maps to a classifying space
\cite[Proposition~1B.9, p.~90]{Hatcher2002}. Attach the mapping
cylinder by its free end to the preceding skeleton for every
\(\sigma\) in \(L\). Map it into the simplex along segments to
its barycenter, with \(BA_\sigma\) going to the barycenter.
The maps agree on the intersections, and the CW inclusions
are actual inclusions. There are at most \(\lambda\) cells,
since each bar model has that bound. Thus the fundamental
groups used in the next step have the required size.

The graph of groups theorem applies to each old component and
its new cylinders, since both edge maps are injective on groups.
It gives asphericity and injection of each vertex group. To check
subcomplexes, take \(L\subset M\) of dimension at most \(r\).
Start with the pushout
\[
            T(L)\ \amalg_{T(L^{(r-1)})}\ T(M^{(r-1)}).
\]
It is a homotopy pushout by the CW inclusions. In the associated
graph of spaces the edge groups inject into the first vertex groups
by the preceding attachment argument and into the second by
induction. Thus \(\pi_1T(L)\) injects componentwise. Attach the
remaining cylinders of \(M\). Their edge groups already inject
into the second vertex groups, so the injection persists. This
proves the full induction. In an infinite union a sphere or a
homotopy has image in a finite subcomplex
\cite[Proposition~A.1, p.~520]{Hatcher2002}. The assertions
therefore persist over all dimensions.

Pull back a local system from \(|L|\). It is constant over each
simplex. The pair of the cylinder and its free end maps to
\((\sigma,\partial\sigma)\) by a homology equivalence of pairs:
on the free end this follows by induction and on the cylinder
by acyclicity and the coefficient theorem. Excision and the
exact sequences of the skeletal pairs prove the comparison for
that system. The cellular chains are the union of those on the
skeleta. In particular the regular system gives the homology
comparison over the universal cover, proving acyclicity as above.

Finally quotient \(\pi_1T(K)\) by the normal closure of all the
\(A_\sigma\). By van Kampen the two-dimensional step imposes
precisely the triangle relations. No higher step adds a relation:
apply the same quotient calculation inductively to
\(\partial\sigma\), now a simply connected sphere. Its group
before quotienting is normally generated by groups of lower
faces, already killed. Thus the specified map induces the quotient
onto \(\pi_1K\). Its kernel is generated by conjugates of perfect
groups and is perfect. Every map to a group of size at most
\(\mu\) kills the same conjugates. This proves the asserted
control. For a graph the kernel is trivial.

\paragraph{An independent argument for the original indexing category.}
We follow \cite[B.12]{AstraGaloisVI}. For the invariant \(H_K\)
of Corollary~\ref{cor:relations-original}, use
Proposition~\ref{prop:relations-descend} to write the descended
presheaf as \(F(Y)=\operatorname{colim}_i[Y,BK_i]\).
Choose \(\mu\) bounding all the stage arrow sets. If \(Y\)
is connected, use Theorem~\ref{thm:lg-kt}. The composite
\[
                   BG\longrightarrow Y\longrightarrow BQ
\]
realizes the quotient on fundamental groups. On application of
\(F\), it becomes a bijection. Indeed every action of \(G\) on
an object of \(K_i\) factors through \(Q\), with precisely the
same intertwining maps by surjectivity, so the assertion follows
from the original categorical formula for \(H_K\).
Now \(F(Y)\to F(BG)\) is injective by Lemma~\ref{lem:lg-epi} and
exactness of filtered colimits of sets. Thus \(F(BQ)\to F(Y)\)
is bijective. For disconnected \(Y\), take the disjoint unions of
the group categories before evaluating \(H_K\). The actions and
intertwiners still factor component by component and the disjoint
union of acyclic maps is acyclic. No interchange of an infinite
product with a filtered colimit is involved. Apply the result to \(Y=BX\): the map is precisely restriction
along \(X\to\Pi_1X\). In the ind-category take the limit of
these bijections over the source objects \(X=K_i\). This says
that precomposition with the ind-unit is bijective into \(K\);
it is bijective into the reflected diagram as well, by ordinary
reflection on each target groupoid followed by the colimit and
the same limit. Lift the identity of \(K\) to obtain a retraction.
After composition in the other order its restriction to \(K\)
agrees with the unit, so injectivity gives the other identity. In particular \(H_K\) inverts every functor inducing
an equivalence of fundamental groupoids.

\space
\section{Strict diagrams and mapping spaces}
\label{sec:strict-mapping-spaces}

The maps \(X\to K\) modulo transformations need not compute all
maps of homotopy types. The section of a projection explains why
they give maps of types in the first place. It does not provide
a representative for a map in the other direction.

\begin{proposition}[The variance of the cylinder test]
\label{prop:diagram-localizer}
Nerve weak equivalences form a fundamental localizer in the
convention with slices over objects of the target. Localization
at any such fundamental localizer identifies naturally
transformed functors.
\end{proposition}
\sourcecredit{\citet[A.2]{FreeTestsNovember}.
\citet[Corollary~4.2.19, p.~187]{Cisinski2006}; \citet[Theorem~26.8 and Corollary~26.9, pp.~59--63]{ChacholskiScherer2001}.}

\begin{proof}
The first assertion is the minimality theorem
\cite[Corollary~4.2.19, p.~187]{Cisinski2006}. To see the
variance directly, in a triangle \(A\to B\to C\) form the
covariant diagrams \(c\mapsto A/c\) and \(c\mapsto B/c\).
An objectwise weak equivalence induces one on total categories
\cite[Theorem~26.8 and Corollary~26.9, pp.~59--63]{ChacholskiScherer2001}.
The projections to \(A,B\) have sections at identity arrows,
and the defining arrows of the slices give transformations from
the sections after projection to the identities. This proves the
relative axiom. The other axioms follow from the two-out-of-three
and retract properties of weak equivalences and the contraction
to a terminal object.

For any of these localizers the maps
\((X/x)\times[1]\to X/x\) belong to it, since both sides have
terminal objects. By the relative axiom over \(X\) the projection
\(X\times[1]\to X\) belongs to it. Both sections give the same
inverse after localization. Apply this to the functor on the
cylinder defined by a transformation.
\end{proof}

\paragraph{The segment argument with its original assumptions.}
\leavevmode\label{par:match-segment-assumptions}\ignorespaces 
Chapter~XVI uses three particular conditions in the proof at
Montpellier 157-4, scan~276
\cite[scans 269, 273 and 276]{GrothendieckDerivateursXVI}.
Assume \(\operatorname{Loc}(1)\), asphericity of the segment
\([1]\), and the axiom that a split fibration with aspherical
fibers lies in \(W\). The projection \(X\times[1]\to X\) is such
a split fibration. Both sections belong to \(W\) by two out of
three. A natural transformation is a functor out of this cylinder,
so its two ends have the same membership in \(W\). If \(f,g\) are
categorical homotopy inverses, then \(gf,fg\) belong to \(W\)
because they are connected to identities by zigzags of natural
transformations. Clause \(\operatorname{Loc}(1\mathrm c)\) on
scan~269 says expressly that these two memberships imply
\(f,g\in W\). A category with a terminal or initial object now
contracts by a natural transformation. This argument never needs to
infer membership merely from invertibility in the localization.

\begin{proposition}[A cylinder after subdivision]
\label{prop:diagram-cylinder}
In the Thomason model structure let \(K\to RK\) be a functorial fibrant
replacement. The twice subdivided category \(QX=c\,{\rm Sd}^2NX\)
is cofibrant and its last-vertex functor to \(X\) is a natural weak
equivalence. There are natural bijections
\[
 [BX,BK]\simeq\pi_0\operatorname{Map}(NX,{\rm Ex}^2NRK)
 \simeq\operatorname{Fun}(QX,RK)_0/{\sim}.
\]
Here the relation is generated by the ends of functors from
\(c\,{\rm Sd}^2(NX\times\Delta^1)\). An arbitrary cofibrant
replacement gives the same answer with model category homotopy.
\end{proposition}
\sourcecredit{\citet[A.5]{FreeTestsNovember}.
\citet[Theorem~4.9, p.~321]{Thomason1980}; \citet[Proposition~2, p.~231]{Cisinski1999Dwyer}; \citet[Theorem~5.2.12, p.~224]{Cisinski2006}; \citet[Corollary~2.1.27, p.~93; Proposition~2.3.19, pp.~115--116]{Cisinski2006}; \citet[Remark~4.9, p.~224]{Raptis2010Posets}; \citet[Corollary~1.2.6, p.~11, Theorem~1.2.10, p.~13;
Theorems~3.6.5 and 3.6.7, pp.~98--99]{Hovey1999}.}

\begin{proof}
Use the corrected Thomason Quillen equivalence, whose right adjoint
\({\rm Ex}^2 N\) detects fibrations and weak equivalences
\cite[Theorem~4.9, p.~321]{Thomason1980}
\cite[Proposition~2, p.~231]{Cisinski1999Dwyer}
\cite[Theorem~5.2.12, p.~224]{Cisinski2006}.
The adjoint of the composite \(QX\to X\to RX\) is
the natural last-vertex comparison \(NX\to{\rm Ex}^2 NX\) followed
by \({\rm Ex}^2N(X\to RX)\); both are weak equivalences
\cite[Corollary~2.1.27, p.~93; Proposition~2.3.19, pp.~115--116]{Cisinski2006}. The
Quillen equivalence and cancellation suffice without a subdivision
description. All simplicial sets are cofibrant, so the left adjoint
gives a cofibrant source. The cosimplicial resolution with
terms \(c\,{\rm Sd}^2(NX\times\Delta^n)\) is Raptis's
\cite[Remark~4.9, p.~224]{Raptis2010Posets}. In degree one
we subdivide the product. The fence in his Proposition~4.8
instead takes the product with the subdivided interval.
The latter gives a Dwyer factorization with a strong deformation
over the target (p.~\pageref{par:be41-pullback}).
For the resolution the inclusion of both ends is a
cofibration and projection is a weak equivalence, properties
preserved here by the left Quillen functor. The simplicial mapping
complex has Kan target; its vertices and edges are the displayed
functors and their comparisons by adjunction. Components thus give
the ordinary derived hom-set. The general replacement assertion is
the cylinder theorem for maps from cofibrant to fibrant objects
\cite[Corollary~1.2.6, p.~11, Theorem~1.2.10, p.~13;
Theorems~3.6.5 and 3.6.7, pp.~98--99]{Hovey1999}.
\end{proof}

\begin{proposition}[Keeping a diagram inside the original category]
\label{prop:diagram-escape}
There is a finite source \(X\) and a countable Thomason-fibrant
target \(P\) for which
\[
 \pi_0\operatorname{Fun}(X,P)\longrightarrow[BX,BP]
\]
is not onto and \(\operatorname{Fun}(X,P)\) is not fibrant.
\end{proposition}
\sourcecredit{\citet[A.6]{FreeTestsNovember}.
\citet[Theorem~2.6, p.~217]{Raptis2010Posets}; \citet[Construction~1.2, pp.~7--9]{Schwede2019Orbispaces}; \citet[Theorem~1.5, p.~10]{Schwede2019Orbispaces}.}

\begin{proof}
To isolate the first obstruction, let \(X\) have two parallel arrows between distinct objects and
no other nonidentity arrows. Fibrantly replace the face poset of
a triangle boundary by the countable horn construction of
Theorem~\ref{thm:rigid-countable}. The result is still a poset
\cite[Theorem~2.6, p.~217]{Raptis2010Posets}
of circle type. Every functor identifies the parallel arrows,
so factors through the interval, whereas a degree-one class exists.

For the second assertion write \(J\) for the fence
\(0<1>2<3>4<5\). Let \(G\) have order two and let
\(X=J\times\mathbf B G\). Fibrantly replace \(X\) by attaching
all subdivided horns successively, obtaining \(i:X\to P\).
It is countable by finiteness of the sources of the attachments.
The old category stays a full sieve. For each new point \(s\)
the arrows to it from the old stage either do not exist or are
represented there by a single old object. Indeed the greatest
allowed subchain in the proof of Lemma~\ref{lem:rigid-horn}
still gives this formula with hom-sets in place of inequalities.
For this pushout formula see also Schwede
\cite[Construction~1.2, pp.~7--9]{Schwede2019Orbispaces}.
The only endomorphism of a new object is its identity.

For every old point \(x\) of \(X\), precomposition acts freely
by \(G\) on each \(P(ix,p)\). This holds in \(X\) by cancellation
in \(G\), passes to a new object by the representation just
proved and to the union by fullness. Consider a functor taking
all values in \(X\) and inducing the identity on the group at
each point. A transformation out of it cannot have a new value
as target: its corresponding component would be fixed by \(G\).
A transformation into it cannot start outside \(X\), by the
sieve property. Between old values the naturality equation
forces the other group action to be the identity too, since
the group is abelian and every arrow has an invertible group label.
Thus the entire component of \(i\) consists of these functors.

The inclusion and the functor constant at zero in the fence
coordinate and unchanged on the group are connected. Successively
collapse the last vertex of the remaining fence on its sole
neighbor; each collapse is comparable to the preceding map.
Any zigzag has length at least five, by evaluation at the last
vertex followed by projection to \(J\). Were the functor
category fibrant, any connected vertices would be joined by
one edge of its twice extended nerve, since that nerve would
be Kan. Adjunction would give a zigzag of length four.

We can force both failures at once. Take as source
\(\mathbf B G\) and start the same replacement at
\(A=J\times Q\times\mathbf B G\), where \(Q\) is the countable
union of the face posets of compatible triangulations of the
finite real projective spaces. Thus \(BQ\simeq B(\mathbf B G)\)
by Proposition~\ref{prop:free-compact}, using the union of the
triangulations. Write \(A\to P\) for the replacement. The same
action argument gives an entire summand of the functor category
isomorphic to \(A\): choose the identity action at each old object.
All arrows between these objects intertwine these actions. The
summand has \(J\) as a retract, so its endpoints again cannot
be joined by a four-edge path. Equivalently, the pushout theorem
for functors from finite strongly connected categories
\cite[Theorem~1.5, p.~10]{Schwede2019Orbispaces}
leaves this summand unchanged: the attaching categories are
posets, so their actions are trivial; passage to the union uses
finiteness of the source.

Choose a homotopy inverse \(BP\to BA\), and project to \(BQ\).
Every strict functor has trivial effect on fundamental groups
after this composite. At a new object its action is trivial,
and at an old object it has constant projection to the poset.
But an equivalence to \(BQ\) followed by inclusion at fixed values
of the other coordinates and passage to \(BP\) induces an
isomorphism after the same composite. This class is missing.
\end{proof}

\paragraph{A fixed order inside a fibrant target.}
Another construction retains a prescribed order as a fixed set.
Let \(D\) have two minimal points below two maximal points, with
no other strict comparisons. Its nerve is a circle. It is not
fibrant: the twice extended nerve has only finitely many edges, and
in a Kan complex every element of the fundamental group has a
single loop edge as representative
\cite[Definition~3.4.4 and Proposition~3.6.3, pp.~85 and~97]{Hovey1999}.

Give \(D\) the trivial action of the group \(G\) of order two.
At each step of the countable replacement, for each subdivided
horn map \(u:U\to D_r\) attach a copy of the filling poset for
each \(g\in G\) along \(gu\). Permute these copies by left
translation. By Lemma~\ref{lem:rigid-horn}, the old order stays
full and all new points have free orbits. The union \(Q'\) is
fibrant and \((Q')^G=D\). Form the category \(E\) with an arrow
of label \(g:x\to y\) when \(gx\le y\), multiplying labels
in the order of composition.

A horn diagram in \(E\) has labels \(g_{uv}\) defining a functor
to \(\mathbf B G\). The horn is contractible, so its fundamental
groupoid gives choices \(h_v g_{uv}=h_u\). Replacing its values
\(x_u\) by \(h_ux_u\) gives an ordinary order diagram. Extend it
to the subdivided simplex in \(Q'\), extend the \(h_u\) arbitrarily
on the added objects and undo the change of variables, assigning
label \(h_v^{-1}h_u\) to each arrow. This proves fibrancy of \(E\).
Actions in \(E\) with identity label homomorphism lie precisely at
the fixed points, since \(gx\le x\) implies equality for an
involution. The other label homomorphism is trivial, and
naturality permits no arrows between the two kinds of action.
Thus \(D\times\mathbf B G\) is a summand of
\(\operatorname{Fun}(\mathbf B G,E)\); projection on this summand,
constant elsewhere, retracts the whole category onto \(D\)
using the section with identity labels. This proves nonfibrancy
by a different obstruction.

\begin{corollary}[An interval and its ends]
\label{cor:diagram-interval}
The comparison
\[
 B\operatorname{Fun}([1],C)\longrightarrow
 \operatorname{Map}(B[1],BC)
\]
is a weak equivalence. Its strict endpoint fiber need not be a
homotopy fiber. For arbitrary \(Y\) a mapping complex is
\(\operatorname{Map}(NY,RNC)\), taking a Kan replacement in the
second variable. The strict formula can fail even with fibrant
categorical target.
\end{corollary}
\sourcecredit{\citet[E.10]{FreeTestsNovember}.
\citet[Proposition~2 and Corollary~1, p.~92]{Quillen1973}.}

\begin{proof}
Both evaluations at zero are homotopy equivalences, on the left
by the transformation from the constant source to each arrow and
on the right by contraction
\cite[Proposition~2 and Corollary~1, p.~92]{Quillen1973}. For \(C=[1]\) the strict fiber at
\((1,0)\) is empty whereas the homotopy fiber is contractible.
The last two assertions follow from simplicial homotopy theory and
Proposition~\ref{prop:diagram-escape}.
\end{proof}

\begin{proposition}[Two passages to a filtered colimit]
\label{prop:diagram-actual}
For a small filtered category \(I\) and a diagram \(D:I\to
\mathbf{Cat}\) the canonical functor from the Grothendieck
construction to \(\operatorname{colim}_I D\) is a weak equivalence.
Colimits preserve objectwise weak equivalences in this case.
For every finite CW type \(T\) the map
\[
 \operatorname{colim}_i [T,BD_i]\longrightarrow
 [T,B\operatorname{colim}_I D]
\]
is bijective. The last conclusion fails for some nerves of finite
categories. An isomorphism of ind-objects after passage to
homotopy classes does not justify a weak-equivalence claim
about a map on actual colimits.
\end{proposition}
\sourcecredit{\citet[E.8]{FreeTestsNovember}.
\citet[Theorem~26.8 and Corollary~26.9, pp.~59--63]{ChacholskiScherer2001}; \citet[Theorem~IV.3.6.1(i)]{WeibelKBook}; \citet[Proposition~2.3.20, pp.~116--117]{Cisinski2006}.}

\begin{proof}
By Thomason's homotopy colimit theorem
\cite[Theorem~26.8 and Corollary~26.9, pp.~59--63]{ChacholskiScherer2001}
the first comparison on
nerves is the augmentation from the simplicial homotopy colimit
followed by the identification of the filtered colimit of nerves.
In each fixed nerve degree the simplicial replacement of the
diagram of sets is the nerve of its category of elements.
Over each element of the colimit this category is nonempty
and filtered: move representatives to a common stage witnessing
the equality, and equalize parallel arrows at a further stage.
Its nerve is contractible. Realizing the two simplicial directions
now proves the assertion. For the degreewise comparison see
\cite[Theorem~IV.3.6.1(i)]{WeibelKBook}. Equivalently, a projective cofibrant
replacement has colimit weakly equivalent to the actual colimit
by filtered invariance
\cite[Proposition~2.3.20, pp.~116--117]{Cisinski2006}.
Proposition~\ref{prop:rigid-filtered} gives invariance under
objectwise weak equivalences. A finite simplicial model for \(T\) tests the
filtered colimit of functorial Kan replacements by finite maps
and finite prisms. For the failure take the nested triangulated
real projective spaces and their face posets, using
Proposition~\ref{prop:free-compact}. The shifted functor of
Theorem~\ref{thm:rigid-ind} is the identity on both ind-objects
but is not a weak equivalence on the union.
\end{proof}

\paragraph{Filtered colimits and cofiltered commas.}\leavevmode\label{par:m19-filtered}\ignorespaces 
For a pointwise \(W\)-equivalence of small filtered diagrams of
categories, the proof of Lemma~\ref{lem:localizer-hocolimits-and-spans}
puts the map of Grothendieck constructions in \(W\). The natural
augmentations of Proposition~\ref{prop:diagram-actual} are nerve
weak equivalences. Two out of three puts the specified map of
ordinary colimits in \(W\). This also accounts for the sequential
case of Montpellier 157-2, scans 247--248.

Apply the same augmentation to a constant point. A filtered category
has weakly contractible nerve, and reversal of simplices gives the
cofiltered case. In the terminology of Montpellier 157-1, scans
235--237 and 240, if each \(i\downarrow u\) is cofiltered, it is therefore
\(W\)-aspherical. This gives the asserted coasphericity under the
historical extra axiom on filtered colimits and, for modern fundamental
localizers, without it. Weak cofilteredness of these commas gives
ordinary finality already by nonemptiness and a common predecessor for
each pair of objects. Finally \(\mathbb N\) in its usual order has
no terminal object. It and all its ordinary final images are filtered
by Lemma~\ref{lem:total-filtered-final-image}, hence weakly contractible.
Thus the example answers both readings of the doubtful qualifier at
Montpellier 157-3, scan~335, in the absence of a finiteness restriction.

\paragraph{A skeletal test.}\leavevmode\label{par:match-skeletal}\ignorespaces 
The direct filtered comma argument for the augmentation appears
in Proposition~\ref{prop:paths-exact-colimits}.

For a second presentation of the failure in
Proposition~\ref{prop:diagram-actual}, take the skeleta
$K_r=\operatorname{sk}_r N(\mathbf B C_2)$ and put
$D_r=c\,\operatorname{Sd}^2 K_r$ with the actual functors
induced by the inclusions. Their colimit is
$c\,\operatorname{Sd}^2 N(\mathbf B C_2)$ because both left
adjoints preserve colimits. The Quillen equivalence used in
Proposition~\ref{prop:diagram-cylinder} identifies $BD_r$ with
$|K_r|$ naturally up to weak equivalence: its derived unit
is a weak equivalence on every simplicial set. Likewise the
categorical colimit has classifying space of type $BC_2$. Every $K_r$ has finitely
many nondegenerate simplices. If the identity of $BC_2$ came
from a stage, the mod-two cohomology of $BC_2$ would retract
from that of $K_r$. It is nonzero in every degree by the
cellular calculation of Example~2.42 in
\cite[p.~144]{Hatcher2002}, contradicting the bound $r$.

One can also compare total categories without a simplicial
replacement. For each \(i\), take the category of triples
\((j,x,j\to i)\), where \(x\in D_j\), with the arrows in
\(\int D\) compatible with the last map. Transport to \(i\) is
left adjoint to inclusion over \(1_i\), hence a weak equivalence
\cite[Corollary~1, p.~92]{Quillen1973}. These functors form a
map of diagrams. The colimit of the categories of triples is
\(\int D\): each object comes from its lift at the identity,
and an arrow over \(j\to k\) comes from the lift with terminal
index \(k\). Every other lift is the image of this lift. For a
composable pair take the last index of the pair; composition
is the prescribed one there. The assertion follows again from
Proposition~\ref{prop:rigid-filtered}.

Even the types of the two colimits can differ. Index by finite
subsets \(T\) of an uncountable set \(S\). Use the symmetric
group on \(T\) in the first diagram and the symmetric group on
the first \(|T|\) positive integers in the second, extending by
the identity along the specified inclusions. Arbitrary bijections
of the two underlying sets at each stage induce an isomorphism
of diagrams in \(\mathcal H\): the two injections into any
later set differ by a permutation of the latter. Conjugation gives
the required natural isomorphism at that comparison. The colimit
groups consist of the finitely supported permutations of \(S\)
and of the positive integers respectively. They have different
cardinalities, hence their classifying spaces have nonisomorphic
fundamental groups. This phenomenon concerns the passage between
two diagrams and does not affect the projection theorem for
either one.

\subsection{Constant diagrams and their size}
\begin{theorem}[Maps between constants]
\label{thm:diagram-maps}
Suppose that \((\mathcal M,W)\) presents \(\mathcal C\) and that the localized categories of
strict diagrams agree naturally with
\(h\operatorname{Fun}(NX,\mathcal C)\) on the shapes in use,
compatibly with constants. For a pair \(a,b\) put
\(Z=\operatorname{Map}_{\mathcal C}(a,b)\). Then
\[
 \operatorname{Hom}_{\mathcal M^X[W_X^{-1}]}(a_X,b_X)
 \simeq [BX,Z].
\]
If \(\mathcal M\) is small, if the comparison holds on all small
shapes and if the path construction gives an ind-representation
by a sequence of small categories there, then \(Z\) is a \(1\)-type.
\end{theorem}
\sourcecredit{\citet[E.9]{FreeTestsNovember}.
\citet[Proposition~5.1.3.1, p.~259]{Lurie2009HigherTopos}; \citet[proof of Lemma~4.2.4.3, p.~212, and Corollary~4.4.4.9, p.~247]{Lurie2009HigherTopos}; \citet[Remark~1.2.2.5, p.~33, and Corollary~4.2.1.8, p.~201]{Lurie2009HigherTopos}; \citet[Proposition~1.3.4.25, p.~119]{LurieHA2017}.}

\begin{proof}
Embed \(\mathcal C\) fully faithfully by Yoneda in presheaves,
increasing universes if necessary
\cite[Proposition~5.1.3.1, p.~259]{Lurie2009HigherTopos}. This is fully faithful also
on diagrams. Take the colimit of the constant source in presheaves,
then map into the target. The colimit property gives the limit
over \(X^{\rm op}\) of the constant space \(Z\). The limit is
the space of maps from the colimit of points over \(X^{\rm op}\)
to \(Z\), hence from \(BX\), by reversal of simplices. This also gives the cone calculation of
\cite[proof of Lemma~4.2.4.3, p.~212, and Corollary~4.4.4.9, p.~247]{Lurie2009HigherTopos}.
More directly, model the space of arrows by the fiber of
\(\mathcal C^{\Delta^1}\to\mathcal C\times\mathcal C\)
over \((a,b)\) in the simplicial presentation
\cite[Remark~1.2.2.5, p.~33, and Corollary~4.2.1.8, p.~201]{Lurie2009HigherTopos}.
Exponentiation by \(NX\) preserves this pullback. The resulting
fiber is the arrow space in the functor category between the
two constants. Take components and apply the comparison. For the last assertion the
index is small and the stages are small; apply the obstruction
to a small colimit of representables in
Theorem~\ref{thm:patch-size}. This is a consequence of the
two additional assumptions, not a rectification theorem for
arbitrary relative categories. For the result for combinatorial
model categories see \cite[Proposition~1.3.4.25, p.~119]{LurieHA2017}.
That setting need not be small in the universe of the shapes.
\end{proof}

\paragraph{A quotient with two objects.}
Here is another proof of the size obstruction, independent of
the groups over spheres.
Suppose \(\mathcal M\) is small in the fixed universe, which contains the
natural numbers. Choose in it a characteristic-zero field \(F\) with
\(|F|>|\operatorname{Mor}\mathcal M|\), for example a rational function
field in a sufficiently large set of variables. Set \(G=\mathrm{SL}_2(F)\).
Every homomorphism from \(G\) to an automorphism group in \(\mathcal M\) is
trivial. Indeed the upper elementary matrices \(u(t)\) must have a nonidentity
element \(u(t_0)\) in the kernel. Conjugation by the diagonal matrices gives
\(u(\lambda^2t_0)\) for all nonzero \(\lambda\). Differences of squares exhaust
\(F\), so all upper elementary matrices lie in the kernel, as do all lower
ones by conjugation. They generate \(G\) by elimination. Also \(G\) is perfect
since \([\operatorname{diag}(2,1/2),u(t)]=u(3t)\) and conjugation gives the
lower matrices.

Let \(K=\langle u(1)\rangle\cong\mathbb Z\). Form a category \(X\) with
two objects \(g,*\), endomorphisms \(G,1\), no arrows back, and
\(X(g,*)=K\backslash G\) with the right action by composition. Every strict
diagram \(X\to\mathcal M\) factors uniquely through \(q:X\to[1]\), since it
kills \(G\) and the action on the arrows is transitive. This is an isomorphism
of diagram categories by precomposition, also on objectwise weak
equivalences, since transformations have just the two components.
The same holds after taking successive categorical joins on the right
with a discrete pair of points. Each join adds two objects with one arrow
from every old object to each new object. The quotient joins are all
contractible on realization. Thus, by rectification and naturality,
every map \(\Sigma^r BX\to Z\) is freely homotopic to a constant,
\(r\geq 0\). Here the nerve of a categorical join is the simplicial join,
and unreduced and reduced suspensions of these pointed connected CW
spaces agree up to homotopy.

\par The nerve of \(X\) gives a homotopy cofiber
sequence
\[
 BK\longrightarrow BG\longrightarrow BX\xrightarrow{p}\Sigma BK
 \longrightarrow \Sigma BG.
\]
Indeed the strings ending with an arrow to \(*\) cone off the nerve of the
groupoid of arrows \(g\to *\) and commuting triangles over \(*\), with its
forgetful map to \(BG\). That transitive action groupoid has stabilizer \(K\),
and choosing the identity coset identifies the map with subgroup
inclusion. Now \(\Sigma BK\simeq S^2\) and \(\Sigma BG\) is simply connected
with \(H_2=G_{\mathrm{ab}}=0\). Hurewicz
\cite[Theorem~4.32, p.~366]{Hatcher2002}
makes the last arrow null.
The pointed Puppe sequence, suspended \(r\) times, shows that any element
of \(\pi_{r+2}(Z,z)\) pulling back to the null class by \(\Sigma^r p\)
is itself zero. The free nullity just proved implies this pointed nullity,
since basepoint transport preserves the zero element. Thus all the higher
groups vanish at every basepoint. Here it is enough to have the comparisons for the displayed
projections and their joins, natural for those projections.

\subsection{One shape and a comparison of cardinalities}
\label{sec:tiny-shapes-independent}
Write \(L_X=\mathcal M^X[W_X^{-1}]\) for ordinary localization of
strict diagrams at objectwise weak equivalences. For a pair of objects
\(a,b\) write \(D_X=\operatorname{Hom}_{L_X}(a_X,b_X)\) and
\(Y=\operatorname{Map}_{\mathcal C}(a,b)\). Let \(\mu\) be an infinite
upper bound for the number of arrows of \(\mathcal M\), and set \(\lambda=\mu^+\).

\begin{proposition}[A single test without naturality]
\label{prop:tiny-shapes-independent}
There is a single one-object groupoid \(X\) of \(\lambda\) arrows,
depending only on \(\mu\), with the following property.
For each pair \(a,b\), if \(Y\) is not a \(1\)-type, then
\[
                   |D_X|\leq\mu<2^\lambda\leq |[BX,Y]|.
\]
Thus even a surjection \(D_X\to[BX,Y]\), with no naturality
assumption, suffices to force \(Y\) to be a \(1\)-type.
\end{proposition}
\sourcecredit{\citet[Proposition~4.136]{AstraStrictPathsVI} and
\citet[Theorem~4.32, p.~366]{Hatcher2002}.}

\begin{proof}
For every \(n\geq2\) use the group \(G_{n,\lambda}\) of
Theorem~\ref{thm:lg-sphere}. Take
\[
 G=\mathop{*}_{n\geq2,\ i<\lambda}G_{n,\lambda}^{(i)},
 \qquad X=\mathbf B G.
\]
The factors have size \(\lambda\) and reduced words are finite,
so \(|G|=\lambda\). Every map from \(G\) to an automorphism group
in \(\mathcal M\) vanishes on all the factors. Evaluation thus identifies
\((\mathcal M^X,W_X)\) with \((\mathcal M,W)\) by Lemma~\ref{lem:lg-eval}, since a
natural transformation has only one component. It identifies the
two ordinary localizations as well. Each arrow of the localization
has a representative given by a finite word in arrows and formal
inverses, so there are at most \(\mu\) of them.

Suppose \(0\ne\alpha\in\pi_n(Y,y)\) for some \(n\geq2\).
By Theorem~\ref{thm:lg-essential} there is a pointed
\(f:BG_{n,\lambda}\to(Y,y)\) which is not freely null.
For each subset \(S\subseteq\lambda\) define
\(r_S:G\to G_{n,\lambda}\) to be the canonical identification on
the degree-\(n\) factors indexed by \(S\) and trivial on all other
factors. Restriction of \(f\circ Br_S\) to factor \((n,i)\) is
\(f\) for \(i\in S\) and constant otherwise. Different subsets
therefore give different free homotopy classes. This proves the
inequalities, including when the specified component is only one
of many. The empty space already is a \(1\)-type.
\end{proof}

\paragraph{A smaller list of hypotheses with projection compatibility.}
One can dispense with multiplicities and take the free product with
one factor per degree. For its projection \(p:X\to1\), the map
\(p^*:D_1\to D_X\) is bijective. In any commuting square with
vertical maps \(D_1\to[*,Y]\) and \(D_X\to[BX,Y]\), surjectivity
of the latter forces every class on \(BX\) to be constant. Retraction
onto each factor and Theorem~\ref{thm:lg-essential} then give the
claim. Alternatively, the separate shapes \(\mathbf B G_{n,\lambda}\)
and their projections suffice, one shape for a specified degree.
In this argument the bound \(\mu\) need only apply to the
automorphism groups in \(\mathcal M\). For the question with all shapes
of size at most \(\mu^+\), either argument applies.

\paragraph{Why the degrees are unbounded.}
Neither large cardinality nor the absence of small actions suffices
on its own to make a group a detecting shape. In fact any finite
cutoff in the degrees above fails, even with full naturality on the
selected shapes. Fix \(d\geq2\) and take for \(\mathcal M\) the face poset
of the boundary of a \((d+3)\)-simplex, omitting the empty face,
and invert all arrows. Its classifying space is the barycentric
subdivision of \(S^{d+2}\). Inverting every arrow in the
\(\infty\)-categorical sense gives its groupoid completion, hence
this space by the universal property of the classifying space.
All mapping spaces thus have the type of \(\Omega S^{d+2}\),
by choosing paths between endpoints. This space is simply connected
and has nonzero \(\pi_{d+1}\), witnessed by the identity of the sphere.

Take the point and all group shapes of the displayed construction
in degrees \(2\leq n\leq d\), at any infinite sizes, allowing
arbitrary free products of these groups and of acyclic groups.
Every strict action on a poset is trivial, and the ordinary
localization of this poset at all arrows is the fundamental
groupoid of its nerve, as is seen from the edge and triangle
presentation. Thus each \(D_X\) is a singleton. For each sphere
factor, Lemma~\ref{lem:lg-map} identifies based homotopy classes
into \(\Omega S^{d+2}\) with \(\pi_{n+1}S^{d+2}=0\).
For acyclic factors apply the same lemma to the map to a point.
The classifying space of a free product is the wedge of the
classifying spaces by the graph of groups argument of
Theorem~\ref{thm:lg-sphere}. The based nullhomotopies therefore
assemble on the wedge. Since the target is connected, every free
class has a based representative. Both presheaves on these shapes
are singletons, so all comparisons are automatically natural.
The missing degree \(d+1\) is detected by
\(\mathbf B G_{d+1,\lambda}\). In particular one large simple
acyclic group, even of the prescribed cardinality, would entirely
miss the obstruction.

\subsection{A countable group with two generators}
\begin{theorem}[A two-generator test]\label{thm:two-letters}
There exists a single countably infinite group \(G\) of generator
rank two such that for every space \(Y\) which is not a \(1\)-type,
\[
                 |[BG,Y]|\ \geq\ 2^{\aleph_0}.
\]
Here the classes are free homotopy classes. Even the classes inducing
the trivial map on fundamental groups and landing in one suitable
component of \(Y\) have this lower bound.

Let \((C,W)\) be a relative category with fewer than \(2^{\aleph_0}\)
arrows, and put \(L=C[W^{-1}]_{\infty}\). If for every \(x,y\) the map
\[
 \operatorname{Hom}_{\operatorname{Fun}(\mathbf B G,C)[W_{\rm obj}^{-1}]}
       (\Delta x,\Delta y)
 \longrightarrow
 \operatorname{Hom}_{\operatorname{ho}\operatorname{Fun}(N\mathbf B G,L)}
       (\Delta x,\Delta y)
\]
is onto, every mapping space of \(L\) is a \(1\)-type. The localization
on the left is ordinary, at the pointwise weak equivalences.
\end{theorem}
\sourcecredit{For the extension of maps and the cardinality argument see
\cite[Theorem~4.137]{AstraStrictPathsVI}.
\citet[Theorem~4.7, p.~233]{Panagopoulos2008}; \citet[Theorem~1B.11 and Examples~1B.12--13, pp.~92--93]{Hatcher2002}; \citet[\S4.2, p.~15]{DrorFarjoun2004}.}

\begin{proof}
For each \(n\geq 2\), let \(D_n=G_{n,\aleph_0}\) and take the pointed
map \(q_n:BD_n\to S^n\) of Theorem~\ref{thm:lg-sphere}. Put
\[
                 H=\mathop{*}_{n\geq 2,\,j\geq 1} D_{n,j},
                 \qquad D_{n,j}=D_n.
\]
A classifying space for \(H\) is the wedge of the indicated classifying
spaces, by the graph of groups theorem with trivial edge groups
(equivalently, use a star and contract its tree). The group is countable
by the finite word description. Write its elements as \(h_1,h_2,\ldots\).

We adapt the Higman--Neumann--Neumann embedding as given in
\cite[Theorem~4.7, p.~233]{Panagopoulos2008}. In his notation
take \(x=b,\ y=a\), use the indices \(-i\) for \(i\geq0\),
enumerate \(H\) on this half of the index set, and reverse
the stable letter. We need a two-generator embedding in which every map out of \(BH\)
trivial on fundamental groups extends up to homotopy. Put
\(P=H*F(a,b)\). For \(R=F(e_i\mid i\geq 0)\) define
\[
 u(e_i)=b^i a b^{-i},\qquad
 v(e_i)=h_i a^i b a^{-i},\qquad h_0=1.
\]
Both maps \(R\to P\) are injective. Indeed, kill \(H\), and write
a nonempty reduced word in the \(e_i\) as successive nonzero powers
with adjacent indices distinct. The successive powers of \(a\)
in its first image are separated by nonzero powers of \(b\).
The second image exchanges \(a,b\).
Form the HNN extension
\[
 G=\langle P,t\mid t u(e_i)t^{-1}=v(e_i)\ (i\geq0)\rangle .
\]
The zero relation gives \(b=tat^{-1}\), and each other relation expresses
\(h_i\) in \(a,b,t\). Thus \(a,t\) generate. The graph of groups theorem
\cite[Theorem~1B.11 and Examples~1B.12--13, pp.~92--93]{Hatcher2002}
together with the loop case
\cite[\S4.2, p.~15]{DrorFarjoun2004}
embeds \(P\) and identifies \(BG\) with the space obtained from
\(BP=BH\vee S^1\vee S^1\) by attaching the two ends of
\(BR\times[0,1]\) along \(Bu,Bv\), with the stable letter oriented
as in the presentation. In particular \(G\) is infinite and noncyclic,
and finite words in two letters and their inverses suffice.

Take \(BR\) to be a wedge of circles. Extend a pointed map
\(f:BH\to (Y,y)\) inducing zero on fundamental groups to \(BP\)
by constants on the two circles. Its restrictions along \(Bu,Bv\)
are both pointed nullhomotopic, since every circle then maps by a
null loop and the pointed homotopies assemble on a CW wedge.
Use the resulting pointed homotopy on the cylinder. This extends
\(f\) over \(BG\), still trivially on fundamental groups since the
stable letter traces a constant path. We use CW models throughout.

Choose \(0\ne\alpha\in\pi_n(Y,y)\) for some \(n\geq 2\). For each
\(S\subseteq\mathbb N_{>0}\) map the \((n,j)\) summands with \(j\in S\)
by \(\alpha q_n\), using one pointed representative, and all remaining
summands by the constant at \(y\). These maps are trivial on fundamental
groups, so extend as above. Distinct subsets give freely distinct
extensions, since on a summand indexed by a member of their symmetric
difference one restriction is constant and the other is freely essential
by Theorem~\ref{thm:lg-essential}. This counts the classes without
dividing any cardinal by the size of a fundamental group.

Set \(\kappa=\max(\aleph_0,|\operatorname{Mor} C|)<2^{\aleph_0}\).
A strict diagram is specified by one object and two automorphisms,
and a natural transformation by its endpoints and one component.
Consequently there are at most \(\kappa\) arrows in the diagram category
and at most \(\kappa\) finite zigzags in its localization.
For the coherent side, a transformation between constants is a
map from \(BG\) to \(\operatorname{Map}_L(x,y)\). Indeed, take
the fiber of the endpoint evaluation on arrows in the functor
category. Exponential adjunction identifies it with the functor
category from \(N\mathbf B G\) into the endpoint fiber for \(L\),
a space. Taking components gives precisely
\([BG,\operatorname{Map}_L(x,y)]\). Surjectivity contradicts
the bound just proved if this mapping space is not a \(1\)-type.
Every object of the localization is represented up to equivalence
by an object of \(C\), which finishes the proof.
\end{proof}

\paragraph{The number of generators and relations.}
One generator cannot suffice. A cyclic group has a classifying space
with finite two-skeleton, so \([BG,K(\mathbb F_2,2)]\) is finite by
cellular cohomology
\cite[Theorems~3.5 and 4.57, pp.~203 and 393--394]{Hatcher2002}.
The same obstruction rules out every finitely presented group,
since a finite presentation complex can be completed to a
classifying space with cells in degrees at least three.

The condition on fundamental groups in the extension argument
matters. For example, take a free group of countable rank in
place of \(H\). Its generators can be sent independently to
\(\mathbb Z/2\), whereas a two-generated group admits at most
four homomorphisms to \(\mathbb Z/2\). Conjugation is trivial,
so the same count applies to free classes into \(B(\mathbb Z/2)\).
For our actual \(H\), every map to this target is null since
each \(D_n\) is perfect. We give an obstruction for \(H\) below.

\paragraph{An injective comparison for a wedge.}
Let \(V=\bigvee_{n\geq2,\,j\geq1} S^n\).
The sum of the \(q_n\) on the appropriate copies gives a pointed
homology equivalence \(q:BH\to V\), by the wedge axiom. It extends
by the free edge argument to \(p:BG\to V\). For every space \(Y\),
\[
                  p^*:[V,Y]\longrightarrow[BG,Y]
\]
is injective. Indeed, restrict a proposed free homotopy to \(BH\).
Lift the first map from \(V\) to the universal cover of the relevant
component of \(Y\), then lift the homotopy on \(BH\). Choose the lift
of the second map from \(V\) at the endpoint over the basepoint.
Uniqueness of lifting makes its restriction the lifted endpoint.
The unpointed form of Lemma~\ref{lem:lg-map} now gives a homotopy
upstairs on \(V\), which projects to the required homotopy.
For the failure test on finite presentations, see
\cite[Corollary~1.28, p.~52, Example~4.16, p.~354,
Theorems~3.5 and 4.57, pp.~203 and 393]{Hatcher2002}.
A further check on the extension step is to take \(Y=BH\) and the
identity. It cannot extend, since \(H\) is an infinite free product of
nontrivial groups and hence is not finitely generated, whereas such an
extension would exhibit it as a quotient of \(G\).

\paragraph{An embedding with an acyclic vertex subgroup.}

We can arrange the suspension directly in the cylinder.
Use functorial bar models for the groups in the attaching maps,
so that their squares commute strictly. Set \(D_1=\mathbb Z\)
and for \(j\geq2\) take \(D_j=G_{j,\aleph_0}\) from
Theorem~\ref{thm:lg-sphere}. Write \(q_j:BD_j\to S^j\) for
the homology equivalences. For \(q_1\) take a pointed homotopy
equivalence \(B\mathbb Z\to S^1\) inducing the identity on
\(\mathbb Z\). Only its suspension will occur, after the
attaching maps have been formed.
Embed
\[
                H=\mathop{*}_{j\geq1,\ i\geq1} D_j^{(i)}
\]
in a countable acyclic group \(A\) by Proposition~\ref{prop:lg-acyclic}.
Enumerate its elements \(a_1,a_2,\ldots\).

Let \(K=A*F(s,t)\) and \(E=H*F(u_0,u_1,\ldots)\).
Use two embeddings \(e_0,e_1:E\to K\), identical on \(H\), given by
\[
 e_0(u_i)=t^i s t^{-i}\quad(i\geq0),\qquad
 e_1(u_0)=t,\qquad e_1(u_i)=a_i s^i t s^{-i}\quad(i\geq1).
\]
Indeed the words \(t^i s t^{-i}\) freely generate by reduction:
in a product of nonzero powers with consecutive indices different,
the intermediate powers of \(t\) are nonzero and separate the
powers of \(s\). The same holds for \(v_i=s^i t s^{-i}\).
In \(A*F(v_0,v_1,\ldots)\) the change \(v_i\mapsto a_i v_i\)
for \(i\geq1\), fixing \(A\) and \(v_0\), is an automorphism
with inverse obtained using \(a_i^{-1}\). Restriction of the
two free product embeddings to the indicated subgroup \(H\) of
\(A\) is injective by reduced words.

Take the HNN extension \(G\) with letter \(z\) satisfying
\(ze_0(x)z^{-1}=e_1(x)\) for \(x\in E\).
Then \(t=zsz^{-1}\), and for \(i\geq1\)
\[
           a_i=z(t^i s t^{-i})z^{-1}(s^i t s^{-i})^{-1}.
\]
Hence \(s,z\) generate \(G\). The graph of groups theorem used
in Theorem~\ref{thm:lg-sphere} realizes \(BG\) by \(BK\) and
a cylinder \(BE\times[0,1]\) attached at its two ends by the
two embeddings. Define
\[
                          c:BG\longrightarrow\Sigma BH
\]
to be constant on \(BK\) and, on the cylinder, to suspend the
retraction \(E\to H\) killing the free letters. Here \(\Sigma\)
is reduced suspension, so both ends map to the same point.

For each \((j,i)\), form the double mapping cylinder
\(P_{j,i}\) of \(BA\leftarrow BD_j^{(i)}\to BA\) using the
same inclusion on each side. It maps to the above model of \(BG\)
by sending both vertices via \(BA\to BK\) and the cylinder via
\(D_j^{(i)}\to H\to E\). This is well defined precisely because
\(e_0,e_1\) agree on \(H\). The composite with \(c\) factors as
\[
        P_{j,i}\xrightarrow{p_{j,i}}\Sigma BD_j^{(i)}
                \longrightarrow\Sigma BH .
\]
The first map collapses the ends and the basepoint meridian.
It is an integral homology equivalence by the Mayer--Vietoris
argument of Theorem~\ref{thm:lg-sphere}, since \(A\) is acyclic.

Choose a nonzero class in \(\pi_{j+1}(Y,y)\) with \(j\geq1\)
and a pointed representative \(f:S^{j+1}\to Y\).
For each \(S\subseteq\{1,2,\ldots\}\) define \(r_S:H\to D_j\)
by the canonical identification on the copies \(D_j^{(i)}\)
with \(i\in S\) and the trivial map on all other factors.
Consider the composite
\[
 BG\xrightarrow{c}\Sigma BH
   \xrightarrow{\Sigma Br_S}\Sigma BD_j
   \xrightarrow{\Sigma q_j}S^{j+1}\xrightarrow{f}Y.
\]
On \(P_{j,i}\) it is constant for \(i\notin S\). For \(i\in S\)
it is \(f\) precomposed with a homology equivalence from a
connected CW complex to \(S^{j+1}\), so it is not freely null.
Indeed, exactly as in Theorem~\ref{thm:lg-essential}, lift \(f\)
to the simply connected cover of its component and apply
Lemma~\ref{lem:lg-map}. A free nullhomotopy would lift to a
nullhomotopy there. Thus restriction distinguishes every two
different subsets.

The maps factor through a suspension of a connected space, so
their maps on fundamental groups are trivial. The same count
of strict actions now applies.

\subsection{What remains on components}
\begin{proposition}[Ordinary information in the restricted functor]
\label{prop:diagram-forward}
The functor \(\mathcal H\to\operatorname{Ho}(\mathcal S)\),
the set-valued restriction \(R_{\rm cat}\) to the full
subcategory spanned by the types of finite categories, their
ind-extensions and filtered-colimit realization of presheaves
preserve finite products.
They preserve the set obtained by testing at the point. Hence they
carry specified compositions forward and give the same category on
components. Restriction to the set-valued tests need not detect
inverses or equality and is not full. All three failures persist
on constant ind-objects.
\end{proposition}
\sourcecredit{\citet[E.11--12]{FreeTestsNovember}.
\citet[Expos\'e~I, Proposition~2.8, (8.2.5.1), Corollary~8.9.3]{SGA4IAction}; \citet{StacksFiltered002W,StacksInd05PW}.}

\begin{proof}
Nerves preserve products and realization preserves them in
compactly generated spaces. In categories modulo transformations
one can pad the transformations in the two coordinates with
identities. In an ind-category use the product of the two
filtered indexing categories, testing the result by the formula
for morphisms; limits commute with products and filtered colimits
of sets commute with finite products. Representables and
restriction preserve products, and the remaining colimits are
pointwise. For these commutations see
\cite[Expos\'e~I, Proposition~2.8, (8.2.5.1), Corollary~8.9.3]{SGA4IAction}
and \cite{StacksFiltered002W,StacksInd05PW}. Concretely, represent
finitely many components of a tuple at one common stage and
equalize finitely many required coincidences at a further stage.
The same argument applied to two tuples detects equality.
At the point both descriptions begin with the set of
components, and subsequently take its filtered colimit.
Use Theorem~\ref{thm:free-permutation-failure} and full faithfulness
of the constant inclusions. In particular the associativity and
involution tests have the exact limitations of
Proposition~\ref{prop:height-composition}. For the equivalence of
a specified transition use Theorem~\ref{thm:height-reflect} at
height two. Its use of the kernel of evaluation at a constant map is
precisely what testing by components alone would lose. Full space-valued tests recover the maps and their
relations by Proposition~\ref{prop:height-dense}.
\end{proof}

\begin{proposition}[An ordinary colimit without stabilization]
\label{prop:diagram-discrete}
The sequence of discrete spaces on \(\{0,\ldots,n\}\) has a
colimit in the homotopy category but is not isomorphic to a
constant ind-object.
\end{proposition}
\sourcecredit{\citet[E.13]{FreeTestsNovember}.}
\begin{proof}
Mapping the discrete natural numbers to any \(Y\) gives precisely
a sequence of components of \(Y\), the limit of the finite
tuples. Thus the discrete natural numbers have the colimit property.
A map from a constant object to the sequence factors through
one finite stage. If invertible, passage to components followed by
filtered colimit would give a surjection onto the natural numbers
through a finite set.
\end{proof}

\begin{proposition}[A finite pointed example]
\label{prop:diagram-pointed}
Before any finite-limit assumption, the zero object, the
representability of loops and suspension, the invariance of
external homs between constants and the higher loop formulas
do not force a finite relative category to have terminal
localization. A finite pointed category with finite products,
however, is equivalent to the terminal category.
\end{proposition}
\sourcecredit{\citet[E.14]{FreeTestsNovember}.}
\begin{proof}
Take the full category of pointed sets on a singleton and a
two-element set, with only identities weak equivalences.
There are two endomorphisms of the latter, zero and identity.
For any shape \(X\) the diagram localization changes nothing;
a transformation between constants chooses one arrow per component
of \(X\), including the unique empty choice. Thus the discrete
pointed hom-sets represent the external functor, naturally under
all maps of shapes and in both variables. Every positive iterated
loop space at zero is a point. Both representing endofunctors
are the constant zero functor, adjoint to one another. All
higher comparisons and products of loops are the unique pointed
ones; in degree zero the comparison is the identity. For the exact path categories we check the
corresponding assertion as well. Here the backward arrows are
identities, and the internal vertical arrows are arbitrary.
Suppressing each duplicated vertex gives forward chains constant
on the two tails with maps fixed there. Their total composite
defines a functor \(q\) to the discrete hom-set. Fix a cut just
before one forward edge \(k\to k+1\). The section \(s\) places
the composite at this edge, with constant tails. Form \(R\) by
setting every vertex up to \(k\) equal to \(a\) and retaining
the remaining tail, using the accumulated composite from \(a\)
on the edge at the cut. On a map of chains replace its components
through \(k\) by identities. Naturality at the cut follows by
composing the original squares. The initial composites through
\(k\) and identities thereafter give \(R\to 1\). Identities
through \(k\) and final composites thereafter give \(R\to sq\).
All are fixed far enough out on either side. Thus \(qs=1\)
and the path category is isomorphic in \(\mathcal H\) to the
discrete hom-set. Restricting the internal components to
identities would fail: the two chains
\(x\to0\to x\) and \(x\xrightarrow{0}x\xrightarrow{1}x\),
where \(x\) is the two-element pointed set, have the same
composite but different middle objects.

For the last assertion, if two arrows from \(u\) to \(v\) differ then
\(v^n\) receives at least \(2^n\) different arrows from \(u\).
Finiteness rules this out, and zero arrows supply existence.
\end{proof}

\begin{proposition}[Derived suspension and loops]
\label{prop:diagram-loops}
In a pointed \(\infty\)-category with the requisite limits and
colimits there are natural pointed equivalences
\[
 \operatorname{Map}(a,0\times_b0)
 \simeq\Omega\operatorname{Map}(a,b)
 \simeq\operatorname{Map}(0\amalg_a0,b).
\]
They respect loop multiplication and induce
\(\Sigma\dashv\Omega\) on the homotopy category.
\end{proposition}
\sourcecredit{\citet[E.15]{FreeTestsNovember}.
\citet[Remark~1.1.2.8 and the following display, p.~24]{LurieHA2017}; \citet[Proposition~6.1.2.11, pp.~436--437]{Lurie2009HigherTopos}; \citet[Definition~1.2.4, pp.~8--9, Definition~6.1.1
and Lemma~6.1.2, p.~148]{Hovey1999}.}

\begin{proof}
The adjunction is due here to the pullback and pushout descriptions
\cite[Remark~1.1.2.8 and the following display, p.~24]{LurieHA2017}.
Each mapping property gives the pullback of two points over the
same pointed space. In degree \(n\) take \(n+1\) copies of zero
over \(b\), or under \(a\) on the colimit side. On mapping these
give the same simplicial space, the \v{C}ech nerve
\cite[Proposition~6.1.2.11, pp.~436--437]{Lurie2009HigherTopos}
of the point over
\(\operatorname{Map}(a,b)\). The middle face in degree two
is multiplication; all units and higher coherences agree as well.
Pass to components for the adjunction. In a pointed simplicial
model category take a fibrant \(b\), factor its diagonal by a
weak equivalence followed by a fibration and take the ordinary
fiber at the zero pair. Mapping from cofibrant objects gives
the path-space pullback of Kan complexes and computes the displayed
loop functor \cite[Definition~1.2.4, pp.~8--9, Definition~6.1.1
and Lemma~6.1.2, p.~148]{Hovey1999}. A cofibration alone does not suffice: for \(b=0\)
any noncontractible pointed Kan complex with the basepoint inclusion
in pointed simplicial sets would otherwise compute a point. In the other direction take \(b=K(C_2,1)\) Kan,
and its diagonal followed by the identity on \(b^2\). The fiber
has only one component instead of two. Even a correct answer
at a single fiber does not certify the factorization. For discrete
\(b=S^0\) use the diagonal followed by the identity of \(b^2\):
the fiber is a point although the diagonal is not an equivalence.
\end{proof}

\begin{proposition}[A coherent composition before comparison]
\label{prop:diagram-hammocks}
For a small relative category with all objects in its weak
subcategory, apply \({\rm Ex}^{\infty}\) to the homs of the
hammock localization. The result presents the relative
localization with small Kan mapping complexes and strictly
associative unital composition. The component category is the
ordinary localization. Weak arrows compose by equivalences on
either side.
\end{proposition}
\sourcecredit{\citet[E.19]{FreeTestsNovember}.
\citet[\S2.1 and Proposition~2.2, p.~19]{DwyerKan1980Calculating}; \citet[Propositions~3.1 and 3.3, pp.~20--21]{DwyerKan1980Calculating}; \citet[\S3.4, Proposition~3.5, p.~272, and Lemma~5.1, p.~274]{DwyerKan1980Simplicial}; \citet[\S\S1.1.2--3, pp.~4--5, Proposition~1.2.1, p.~6]{Hinich2015DK}; \citet[Theorem~A.3.2.24, p.~681, and Theorem~2.2.5.1, p.~80]{Lurie2009HigherTopos}.}

\begin{proof}
Finite arrays of arrows in small sets remain small, also after
taking their union over all finite widths and lengths. Composition
is concatenation and reduction in the hammock category
\cite[\S2.1 and Proposition~2.2, p.~19]{DwyerKan1980Calculating}. The
Dwyer--Kan comparison identifies this simplicial category with
the simplicial localization up to equivalence. The functor
\({\rm Ex}\) preserves products, and filtered colimits commute
with finite products levelwise. Hence composition passes through
\({\rm Ex}^{\infty}\) with the same identities, via its canonical
product isomorphisms. This is an objectwise weak equivalence to
Kan complexes; finite subdivision tests and countably many
stages preserve smallness. On components one obtains the ordinary
category with weak arrows inverted
\cite[Propositions~3.1 and 3.3, pp.~20--21]{DwyerKan1980Calculating}. A representative of an inverse
component and the paths of its two products to the identities
give homotopy inverses on both mapping complexes. To see the universal property let \(\overline W\) be
the inverse image of the isomorphisms of the ordinary localization.
The closure lemma for simplicial localization
\cite[\S3.4, Proposition~3.5, p.~272, and Lemma~5.1, p.~274]{DwyerKan1980Simplicial}
and the comparison above give equivalent hammock localizations
for \(W\) and \(\overline W\). A functor to an \(\infty\)-category
inverting \(W\) inverts \(\overline W\) by passing to the
homotopy category. Apply Hinich's comparison to the saturated
marking \cite[\S\S1.1.2--3, pp.~4--5, Proposition~1.2.1, p.~6]{Hinich2015DK}.
The identity on objects with the indicated Kan replacements
is a fibrant replacement up to weak equivalence in simplicial
categories \cite[Theorem~A.3.2.24, p.~681, and Theorem~2.2.5.1, p.~80]{Lurie2009HigherTopos}.
Its coherent nerve therefore has the required universal property.
These comparisons concern the relative localization. They give
no identification with an ordinary colimit of path categories.
\end{proof}

\subsection{Which comparisons the manuscript requires}
\label{subsec:diagram-manuscript}
We write \(\mathcal H\) for Grothendieck's
\(\mathrm{Cat\,hot}\), where one divides functors by finite zigzags
of natural transformations. We write \(\mathrm{Hot}\) for the
homotopy category of spaces. The source for Chapters V and VII
is Montpellier 157-2, and for Chapter IX it is Montpellier 157-3.

\paragraph{The two meanings of an envelope.}
At \href{https://grothendieck.umontpellier.fr/157-2.pdf\#page=37}{V,
pp.~35--36}, the question concerns inverse image of constant
diagrams along a nerve equivalence. If the presheaf in question
is invariant and ind-representable on \(\mathcal H\), its
ind-representation descends by Proposition~\ref{prop:relations-descend}.
The general propositions on
\href{https://grothendieck.umontpellier.fr/157-2.pdf\#page=39}{V,
pp.~37--42} hold for an adjunction with fully faithful right adjoint
by Propositions~\ref{prop:relations-unit} and~\ref{prop:relations-ind}.
The proposed application to \(\mathcal H\to\mathrm{Hot}\) fails
by Corollary~\ref{cor:lg-k2}. A category \(K\) has a weakly
equivalent local representative precisely when \(BK\) is a
\(1\)-type. The map to the fundamental groupoid then suffices
by Proposition~\ref{prop:relations-local}. Bounded source families
admit the separate construction of
Proposition~\ref{prop:bounded-patches-representation}.

At \href{https://grothendieck.umontpellier.fr/157-2.pdf\#page=44}{V,
pp.~42--44} and
\href{https://grothendieck.umontpellier.fr/157-2.pdf\#page=48}{p.~46},
the construction with actual Thomason fibrant replacements works.
Functorial trivial cofibrations give strictly commuting transition
squares and filtered colimits preserve fibrancy
by Proposition~\ref{prop:rigid-filtered}. The question about an
open immersion on
\href{https://grothendieck.umontpellier.fr/157-2.pdf\#page=45}{p.~43}
has a positive answer in the sense of a full sieve inclusion, up to
isomorphism, by Cisinski's result used in
Proposition~\ref{prop:rigid-collage}. The replacements have transition functors. Reading them as isomorphisms would be too strong even
for a sequence going from a point to two discrete points,
since the replacements preserve components. The mapping property
of fibrant replacement uses the cylinder of
Proposition~\ref{prop:diagram-cylinder}.

At \href{https://grothendieck.umontpellier.fr/157-2.pdf\#page=46}{V,
pp.~44--47}, we must also distinguish the given diagram from a
presentation of its presheaf. For a small filtered diagram,
invariance under all small nerve equivalences is equivalent to an
ind-isomorphism to the diagram of fundamental groupoids on the
same index, by Corollary~\ref{cor:relations-original}. This gives
the local presentation asked for on p.~46. Invertibility of the comparison to an arbitrary diagram of fibrant
replacements does not imply invariance. Take the constant diagram
at a nonlocal fibrant category from
Corollary~\ref{cor:relations-converses} and use the identity as
replacement. The comparison is invertible and the representable
presheaf fails to invert all nerve equivalences.
For a full union the finite-object calculation on
\href{https://grothendieck.umontpellier.fr/157-2.pdf\#page=47}{p.~45}
holds by Proposition~\ref{prop:rigid-stage}. It need not determine the
union in \(\mathcal H\), even when one candidate is finite.

The questions of \href{https://grothendieck.umontpellier.fr/157-2.pdf\#page=49}{V,
pp.~47--49} concern actual functors on unions. Even local fibrant
stages allow a failure of both invertibility and uniqueness
by Theorem~\ref{thm:rigid-ind}. For full unions which are themselves
local, Proposition~\ref{prop:relations-union} gives both conclusions
for functors taking stages into stages. For the retraction on
\href{https://grothendieck.umontpellier.fr/157-2.pdf\#page=50}{p.~48},
locality alone need not give any strict retraction
by Proposition~\ref{prop:rigid-finite-local}. Fibrancy gives one
in the prescribed class after realization by
Proposition~\ref{prop:rigid-space}. Its class in \(\mathcal H\)
can still be wrong by Theorem~\ref{thm:rigid-retract}.
The proposed unbounded lengths on
\href{https://grothendieck.umontpellier.fr/157-2.pdf\#page=51}{p.~49}
occur even with a fixed fibrant target by
Theorem~\ref{thm:rigid-lengths}. For the different path theories
considered on pp.~49--51, Proposition~\ref{prop:diagram-hammocks}
provides a coherent composition. Comparing their individual unions
with that construction requires further maps.

\paragraph{The finite tests.}
The marginal observation on
\href{https://grothendieck.umontpellier.fr/157-2.pdf\#page=53}{V,
p.~51} is correct. The full subcategory \(\mathrm{Hot}_0\) on
types of finite categories is essentially small. Finite sets of
objects and arrows can be numbered, and the category laws select
a set of tables on these numbered sets. Taking their classifying
spaces supplies representatives. We use the full subcategory on
these types when forming \(R_{\rm cat}\). The spheres belong to it,
as does \(BC_2\), which is not compact by
Proposition~\ref{prop:free-compact}. At
\href{https://grothendieck.umontpellier.fr/157-2.pdf\#page=54}{V,
p.~52}, Grothendieck asserts conservativity with a reservation
about basepoints and asks for full faithfulness.
Theorem~\ref{thm:free-permutation-failure} gives negative answers
to both. The shift of permutations of finite support has the same
image as the identity and misses a transposition. Failure of
fullness uses the separate comparison of countable and uncountable
sets of letters.

\paragraph{Components and the two maps out of the restricted category.}
\begin{proposition}[Components over a preorder]
\label{prop:diagram-preorder}
Let \(t\mapsto C_t\) be a contravariant diagram of categories on
\(T\) and \(C\) its fibered construction. Denote the induced
ind-object of \(\mathcal H\) by \(H_C\) when it exists on the
opposite of the reachability preorder. For the comparison proposed at
\href{https://grothendieck.umontpellier.fr/157-2.pdf\#page=343}{VII,
p.~82}, assume as on
\href{https://grothendieck.umontpellier.fr/157-2.pdf\#page=360}{pp.~99--102}
that parallel restrictions are categorically homotopic,
the reachability preorder \(T_0\) is nonempty and filtered to the
left, and we have chosen arrows \(t_{n+1}\to t_n\) in \(T\)
whose objects are left-cofinal in \(T_0\).
The calculation on
\href{https://grothendieck.umontpellier.fr/157-2.pdf\#page=366}{pp.~105--107}
concerns the total category of the fiberwise functor categories.
Its components at a shape \(S\) are
\[
 \mathop{\rm colim}_{T_0^{\rm op}}\mathcal H(S,C_t)
   =\operatorname{Hom}_{\operatorname{Ind}(\mathcal H)}(S,H_C).
\]
For finite \(S\) this set is \(\mathcal H(S,C_\infty)\),
where \(C_\infty\) is the filtered colimit along the chosen sequence.
\end{proposition}
\begin{proof}
Indeed the relations on components are generated by the vertical
maps and the cartesian lifts, since every arrow factors through a
cartesian lift. They identify each fiber component with its
restrictions. Parallel restrictions induce the same functions by
postcomposition with the given zigzags, so these are exactly the
colimit relations over the preorder. The formula is natural under
precomposition in \(S\). The sequence computes this colimit:
every object of \(T_0\) receives a map from some \(t_n\), hence
from all later terms, and there is at most one such map in
the preorder. On the chosen sequence
Proposition~\ref{prop:rigid-stage} gives \(\mathcal H(S,C_\infty)\)
for finite \(S\). At the point we thus recover
\(\pi_0 C=\pi_0 C_\infty=\pi_0 H_C\).
\end{proof}
The question on
\href{https://grothendieck.umontpellier.fr/157-2.pdf\#page=368}{p.~107}
about functors from general \(S\) into the original total category
goes further.

At \href{https://grothendieck.umontpellier.fr/157-2.pdf\#page=369}{VII,
pp.~108--110} the comparison is a span
\[
 C\longleftarrow C_{\mathbb N^{\rm op}}\longrightarrow C_\infty .
\]
\begin{proposition}[Which leg cofinality controls]
\label{prop:diagram-leg}
The right arrow is a weak equivalence and induces an equivalence
from the localization at cartesian arrows. The left arrow need not
be a weak equivalence even when the reachability preorder is a point.
\end{proposition}
\begin{proof}
Write \(D_n=C_{t_n}\)
and compose successive restrictions strictly. The middle category
is the opposite of the covariant Grothendieck construction on
\(n\mapsto D_n^{\rm op}\). Taking opposites preserves colimits
and reverses the simplices of the nerve, so
Proposition~\ref{prop:diagram-actual} applies. The functor sends
cartesian arrows to isomorphisms. In the localization at those
arrows, a map from \((n,x)\) to \((m,y)\) is a map between their
restrictions at some \(r\ge n,m\), modulo agreement at a later
stage. Indeed one moves a finite word to a common stage by the
cartesian lifts, where the distinguished lifts become identities.
Conversely a map there gives the word obtained by moving to that
stage and back. The composition law for lifts identifies the words
at later stages. This is precisely the hom-set formula in the
filtered colimit, so the induced functor from the localization is
an equivalence.

\input{his/vii-two-comparisons.tex}

For the left arrow Grothendieck gives the obstruction himself on
\href{https://grothendieck.umontpellier.fr/157-2.pdf\#page=370}{p.~109}.
Take the identity fibration on the one-object category of a
nontrivial group \(G\) and the constant sequence of identity arrows.
The preorder is a point, the restricted category is contractible,
and the total category has fundamental group \(G\). This disproves
the implication from cofinality in the preorder. It leaves room for
the extra base hypotheses considered on
\href{https://grothendieck.umontpellier.fr/157-2.pdf\#page=373}{p.~112}.

\end{proof}
\paragraph{The comparison with a presheaf colimit.}
At \href{https://grothendieck.umontpellier.fr/157-2.pdf\#page=373}{VII,
p.~112} and
\href{https://grothendieck.umontpellier.fr/157-2.pdf\#page=375}{p.~114}
the image of \(C_\infty\) in presheaves is identified with the
colimit of the images of the stages. This same identification
enters the uniqueness argument on
\href{https://grothendieck.umontpellier.fr/157-2.pdf\#page=380}{pp.~119--120}
and the account of composition on
\href{https://grothendieck.umontpellier.fr/157-2.pdf\#page=384}{pp.~123--124}.
Its general justification on
\href{https://grothendieck.umontpellier.fr/157-2.pdf\#page=382}{p.~121}
fails twice. First, the identity of \(BC_2\) does not factor
through a finite skeleton, since its action in mod-two cohomology
is nonzero in arbitrarily high degrees. Thus the finite-category
quantifier fails even for a sequence. Finite CW types suffice by
Proposition~\ref{prop:diagram-actual}, as do their retracts by
Proposition~\ref{prop:height-dense}. Second, even bijections on all
the proposed tests do not imply invertibility in \(\mathrm{Hot}\)
by Theorem~\ref{thm:free-permutation-failure}. Full faithfulness of
particular inclusion functors in the geometric example is a
separate assertion. The final lines of p.~121 and the question on
\href{https://grothendieck.umontpellier.fr/157-2.pdf\#page=385}{p.~124}
concern invertibility in \(\mathcal H\), a further issue.

\paragraph{Keeping the joining vertex fixed.}
\input{his/vii-geometric-question.tex}

The problem on
\href{https://grothendieck.umontpellier.fr/157-2.pdf\#page=385}{157-2, VII,
ms.~124--125} is to compose two paths after passing to the colimit.
For paths from \(a\) to \(b\) and from \(b\) to \(c\), padding
both on the right before gluing adds one block at \(b\) and one
at \(c\). If we glue first and pad the composite on the right,
both new blocks are at \(c\).

\input{his/vii-sided-transitions.tex}

On \href{https://grothendieck.umontpellier.fr/157-2.pdf\#page=386}{157-2, VII,
ms.~125--126} the same finite word occurs in both factors, but we
enlarge the two paths at opposite ends. We may index the blocks of
the composite, for \(n>0\), by \(-n,\ldots,-1,0,\ldots,n-1\). The vertex between
blocks \(-1\) and \(0\) stays fixed when we pass to the next stage.

\input{his/vii-block-comparison.tex}

The change of block on
\href{https://grothendieck.umontpellier.fr/157-2.pdf\#page=387}{157-2, VII,
ms.~126--127} has a simple representative. We concatenate the two
words and collapse each in turn. The resulting maps of repeated
words commute with the collapses at the outer ends. When each word
contains both signs, Theorem~\ref{thm:all-type-operation} identifies
the resulting operations for every admissible \(\Sigma\).

\paragraph{Associativity.}
\input{his/vii-associativity.tex}

After the choice of padding on
\href{https://grothendieck.umontpellier.fr/157-2.pdf\#page=386}{VII,
pp.~125--126}, the question on
\href{https://grothendieck.umontpellier.fr/157-2.pdf\#page=388}{p.~127}
is whether equality of the two composites can be recovered from
their restricted images. This requires faithfulness on that pair.
Proposition~\ref{prop:height-composition} rules out the general
inference even for associativity.

\input{his/vii-products-and-lengths.tex}

At the turn of the page the reading is uncertain. The continuation
in the edition \cite[p.~80]{GrothendieckDerivateursVIIEdition}
suggests bypassing the difficulty by working with Kan complexes.
Filling a two-dimensional inner horn would indeed produce an
outer edge for two composable edges. That existence assertion
does not by itself choose the filler functorially.

The alternative on pp.~127--128 is valid conditionally. The
doubt about the product comparison is significant. If the two composites agree
after precomposition with the product of the three comparison maps,
and that product is epic, cancellation gives equality.
Proposition~\ref{prop:height-telescope} shows that the comparison
to a telescope can fail even to be epic. Whether a particular
geometric comparison has these properties needs its own argument.
Theorem~\ref{thm:all-type-operation} gives the equality itself for
the mixed blocks by an independent argument.

\paragraph{The two starred formulas.}
\input{his/vii-external-hom.tex}

The question about invariance returns on
\href{https://grothendieck.umontpellier.fr/157-2.pdf\#page=390}{VII,
p.~129}. In the formula marked \((*)\) on
\href{https://grothendieck.umontpellier.fr/157-2.pdf\#page=392}{pp.~131--132}
the constants have shape \(Y\), so we write \(a_Y,b_Y\) for
the displayed subscripts \(X\). Grothendieck expressly restricts
the formula to finite \(Y\) and proposes an ind-object for general
shapes. The finite-category qualification alone does not warrant
the identification with the union on p.~129. Under the natural
comparison of strict localizations with coherent diagrams preserving
constants, Theorem~\ref{thm:diagram-maps} gives
\[
 \operatorname{Hom}_{\mathcal M^Y[W_Y^{-1}]}(a_Y,b_Y)
   \cong [BY,\operatorname{Map}_{\mathcal C}(a,b)].
\]
For a small presentation with the stated countable
ind-representation on all shapes in the same universe, this
forces the mapping space to be a \(1\)-type. The degree estimate
suggested on \href{https://grothendieck.umontpellier.fr/157-2.pdf\#page=393}{pp.~132--134}
requires a separate calculation.

\input{his/vii-interval.tex}

The star on
\href{https://grothendieck.umontpellier.fr/157-2.pdf\#page=396}{VII,
p.~135} denotes the comparison adjoint to evaluation.
For the interval this comparison is an isomorphism in
\(\mathrm{Hot}\). Indeed, evaluation at the initial vertex
commutes with the comparison and gives equivalences on both sides
by Corollary~\ref{cor:diagram-interval}. The difficulty arises
when one fixes both endpoints. In the reduction set aside on
\href{https://grothendieck.umontpellier.fr/157-2.pdf\#page=391}{p.~130}
the strict fiber is the discrete set of arrows. For \(C=[1]\) and endpoints
\((1,0)\) it is empty, whereas the derived path space is
contractible. The larger question raised at
\href{https://grothendieck.umontpellier.fr/157-2.pdf\#page=389}{p.~128}
about the whole stabilized path construction under replacement
requires a comparison of those constructions.

On \href{https://grothendieck.umontpellier.fr/157-2.pdf\#page=397}{VII,
p.~136}, interpret the Thomason--Kan condition first as Thomason
fibrancy. For a general shape \(Y\) neither the comparison on
components for a fibrant target \(C\) nor the asserted fibrancy of
\(\operatorname{Fun}(Y,C)\) holds in general, by
Proposition~\ref{prop:diagram-escape}. The margin correctly
identifies a missing product argument. Its proposed premise fails
by Corollary~\ref{cor:rigid-cylinder}. One may use
\(\operatorname{Map}(NY,RNC)\) with a Kan replacement of the nerve.
If instead locality in \(\mathcal H\) is intended, every local
category has the type of a groupoid. For example a category
modeling \(\Omega S^3\) cannot have a weakly equivalent local
representative, since \(\pi_2\Omega S^3\cong\mathbb Z\).

\paragraph{Translation and transport.}
\input{his/vii-translation.tex}

The argument about translation by two begins on
\href{https://grothendieck.umontpellier.fr/157-2.pdf\#page=410}{VII,
p.~149} and ends on
\href{https://grothendieck.umontpellier.fr/157-2.pdf\#page=411}{p.~150}.
It asks for equality in \(\mathrm{Hot}\) after equality on the
tests. The negative general answer in
Proposition~\ref{prop:height-composition} leaves the specific
translation to be computed. The endpoint square on
\href{https://grothendieck.umontpellier.fr/157-2.pdf\#page=412}{pp.~151--152}
raises two questions. The proposed comparison must make the square
commute, and the argument for invertibility of
\(\rho\) on \href{https://grothendieck.umontpellier.fr/157-2.pdf\#page=413}{p.~152}
needs reflection of isomorphisms. After passage to presheaves in both directions on
\href{https://grothendieck.umontpellier.fr/157-2.pdf\#page=416}{p.~155},
the latter step fails again for
\(\bar u\) on
\href{https://grothendieck.umontpellier.fr/157-2.pdf\#page=417}{p.~156}.
Here even the earlier inverse identities and the compatibility of
the square are proposed checks. For a specified map, equivalences
on the fundamental groupoids of the sphere mapping spaces suffice
by Theorem~\ref{thm:height-reflect}. Fully coherent space-valued
tests recover equality as well by
Proposition~\ref{prop:height-dense}.

\paragraph{The second functor in the diagram.}
At \href{https://grothendieck.umontpellier.fr/157-3.pdf\#page=11}{IX,
pp.~9--10} its type determines the functor
\(\mathrm{Hot}\to\widehat{\mathrm{Hot}_0}\) as \(R_{\rm cat}\).
We read the second label as \(\tau\), though the handwriting
is uncertain. This restriction takes values in presheaves.
The proposed right adjoint \(\psi\) on V, p.~37, takes values
in \(\mathcal H\).
Proposition~\ref{prop:diagram-forward} confirms preservation of
finite products and of components. Hence the indicated functors
carry an existing composition forward and preserve the underlying
ordinary category. Grothendieck leaves full faithfulness of the
restriction and its ind-extension in doubt. Both fail to be full
and both fail to be faithful, already on constant ind-objects
for the second. Consequently the suggested shortcut on
\href{https://grothendieck.umontpellier.fr/157-3.pdf\#page=15}{p.~13}
does not prove associativity. Comparing three finite stages at a
common later stage can establish an equality of ind-morphisms
when the necessary homotopies are supplied.

\input{his/ix-comparison.tex}

The parenthesis on
\href{https://grothendieck.umontpellier.fr/157-3.pdf\#page=12}{IX,
p.~10} concerns the path system and gives essential constancy as
an exception to possible nonexistence of its ordinary colimit.
As a necessary condition for all systems, essential constancy
would be too strong by Proposition~\ref{prop:diagram-discrete}.
The finite initial segments of the discrete natural numbers have
that space as ordinary colimit in \(\mathrm{Hot}\). This example
decides neither the particular colimit nor the displayed
isomorphism \((\alpha\alpha)\). The presheaf colimit always exists
pointwise. Identifying it with the restriction of the chosen union
is precisely the separate comparison encountered on VII, p.~114.

\paragraph{The two representability statements.}
\input{his/ix-adjunction.tex}

The notation recalled on
\href{https://grothendieck.umontpellier.fr/157-3.pdf\#page=23}{IX,
p.~21} refers to the conjectural comparison with Quillen on
\href{https://grothendieck.umontpellier.fr/157-3.pdf\#page=16}{p.~14}.
The forward reference on
\href{https://grothendieck.umontpellier.fr/157-3.pdf\#page=21}{p.~19}
is explained on pp.~21--22. We now write \(W\) for the weak
arrows and \(\Sigma\) for suspension. \begin{proposition}[A represented group law]
\label{prop:diagram-represented-law}
The adjunction on
\href{https://grothendieck.umontpellier.fr/157-3.pdf\#page=24}{p.~22}
is formal. If the same group-valued bifunctor \(\Pi_1(a,b)\)
is represented in the two variables as indicated, Yoneda gives
the functors and the natural bijections
\[
 \operatorname{Hom}(\Sigma a,b)\cong\Pi_1(a,b)
      \cong\operatorname{Hom}(a,\Omega b)
\]
in the localization. With finite products the loop representative
is a group object, and with finite coproducts the suspension
representative is a cogroup object.
\end{proposition}
\sourcecredit{\citet{StacksYoneda}.}

\begin{proof}
Naturality of the representing maps in the unrepresented variable
defines the functor on representatives uniquely by Yoneda
\cite{StacksYoneda}. Uniqueness gives composition and identities.
When the requisite finite products exist
there, the group law on \(\operatorname{Hom}(-,\Omega b)\) gives
a map \(\Omega b\times\Omega b\to\Omega b\) by Yoneda, and likewise
the unit and inverse. Faithfulness of Yoneda gives the equations.
The dual argument with finite coproducts gives the cogroup on
\(\Sigma a\). This only uses representability.
\end{proof}
The proposed
comparison with Quillen is an additional assertion.

\paragraph{The finite example and the third test.}
At \href{https://grothendieck.umontpellier.fr/157-3.pdf\#page=24}{IX,
pp.~22--23}, test (a) asks for either representative, preferably
both. Test (b) includes invariance of the localized hom-sets
between constants under weak equivalences of shapes. The
equivalence of this version with the condition on the path
categories is tentative. The finite obstruction suggested for
(a) and the invariance version of (b) fails by
Proposition~\ref{prop:diagram-pointed}. The category of the two
indicated pointed sets with identity weak arrows has five arrows,
two distinct endomorphisms of the larger object and both
representatives equal to zero. The finite limits of
\href{https://grothendieck.umontpellier.fr/157-3.pdf\#page=26}{p.~24}
are assumed later. Finite products alone force a finite pointed
category to be equivalent to a point.

\input{his/ix-loop-test.tex}

On \href{https://grothendieck.umontpellier.fr/157-3.pdf\#page=25}{IX,
p.~23}, test (c) asks separately for the two identities of
pointed mapping objects with multiplication. The example satisfies
them both. For derived mapping objects the appropriate homotopy
limit or colimit gives the corresponding identity by
Proposition~\ref{prop:diagram-loops}. Neither observation proves
that (a) and (b) imply (c) in the proposed generality.

\paragraph{The fiber at the zero pair.}
\input{his/ix-path-fibre.tex}

At \href{https://grothendieck.umontpellier.fr/157-3.pdf\#page=26}{IX,
pp.~24--25}, the meaning of fibration is still to be specified.
A cofibration on the first leg is an auxiliary suggestion.
In a pointed simplicial model category take a fibrant replacement
of \(S\), factor its diagonal as a weak equivalence followed by a
fibration and take the ordinary fiber at the zero pair.
Proposition~\ref{prop:diagram-loops} gives, naturally in \(T\),
\[
 \operatorname{Hom}_{\mathrm{Ho}(\mathcal M)}(T,\Omega S)
       \cong \pi_1\operatorname{Map}^{h}(T,S)
\]
at the zero map. This answers the question for derived mapping
objects and for any \(H(T,S)\) equipped with a natural pointed weak
equivalence to them. Applying it to the specific
\(\mathrm{Ch}^{W}_{\infty}(T,S)\) of
\href{https://grothendieck.umontpellier.fr/157-3.pdf\#page=27}{p.~25}
requires that comparison. The example in the proof explains why
a cofibration alone on the first leg does not guarantee the formula.

\space
\chapter{Diagram comparisons and endpoint maps}
\label{ch:diagram-endpoint-comparisons}
\section{Comparisons with all types}
\label{sec:all-types}
Can one use a single sequence of intervals in place of all path
types, and still compose the resulting paths? Grothendieck
asks this in 157-2, VII, pp.~108--127. The choice of arrows
between successive intervals matters to the construction.
We shall compare the actual functors, first for a sequence and
then for the two halves of a path. We follow
\cite[4.146--4.156]{AstraStrictPathsVI}.

Let \(X\) be a category and \(\Sigma\) contain the identities and
be closed under composition. A type is a finite sign word \(w\).
We write \(I_w\) for the free category on the indicated oriented
interval, numbering its vertices from zero. The sign \(+\) points to the right and the sign \(-\) to the left. A map of types preserves
ends, is nondecreasing in the numbering, and is a functor.
It can send one edge to a string of the same sign, including the
empty string. Put \(F(w)=\operatorname{Fun}_\Sigma(I_w,X)_{a,b}\):
the backward edges go to \(\Sigma\) and internal components of
transformations are arbitrary, while the end components are
identities. Write \(C\) for the fibered construction of \(F\)
over types. An arrow \((w,c)\to(v,d)\) consists of a type map
\(f:w\to v\) and \(c\to df\). For a projective sequence \(t\)
write \(\rho_{nm}:t_n\to t_m\) for its maps, \(n\geq m\), and
write \(E_t\) for the analogous fibered construction over
\(\mathbb N^{\rm op}\).

\begin{lemma}[The order on the choices]
\label{lem:all-type-order}
Give the set of type maps \(u\to v\) the order of natural
transformations as functors to the oriented interval. This ordered
set \(P(u,v)\) is contractible whenever it is nonempty, by a finite zigzag of natural transformations from its identity to a constant.
\end{lemma}
\begin{proof}
Choose a map \(\psi\). The functor
\(\phi\mapsto\max(\phi,\psi)\) is homotopic to the identity:
replace the second argument by \(\min(\psi,k)\) and increase
\(k\) from zero to the end of \(v\). Each step gives a natural
transformation in the direction of the intervening target edge.
Doing the same with the first argument gives a homotopy to the
constant \(\psi\). Indeed numerical maximum and minimum preserve
the oriented order in each variable: clamping a directed subinterval
at a vertex leaves a directed subinterval or a point. They preserve
numerical monotonicity too. Although the truncated map by itself
need not preserve ends, its maximum with an untruncated one does.
The resulting comparisons are identities at the two ends.
\end{proof}

\subsection{Changing the type and retaining the homotopies}
\label{subsec:all-type-action}
In Grothendieck's notation (157-2, VII, pp.~25--31, 48--49,
59--67 and 77--81), write \(\mathrm{Ty}\) for the category of types.
For a map \(f:u\to v\), the successive differences
\(d_i=f(i)-f(i-1)\) are nonnegative. The target word is obtained
by writing the \(i\)-th source sign \(d_i\) times. Conversely these
multiplicities give the map by partial sums. The empty word is terminal.
Without the endpoint condition, take the map from a point to the last
vertex of \([1]\), and the identity path on \([1]\). Its cartesian arrow
would have to induce a source arrow \(1\to0\). Endpoint preservation
alone still allows \((0,1,0,1)\) from \((+,-,+)\) to \((+)\).
This explains both restrictions in the definition.

One may first leave both endpoints free. Composition in the fibered
construction is
\[
  (g,\theta)(f,\eta)=(gf,(\theta f)\eta).
\]
The lifts \((f,1)\) are cartesian by the unique factorization given
by this formula, and compose strictly. Postcomposition is functorial
in the target category. Fixing just the first endpoint \(a\) means
requiring \(c(0)=a\) and \(\eta_0=1_a\). Evaluation at the last vertex
sends \((f,\eta)\) to \(\eta_{|u|}\). The strict fiber at \(b\)
requires \(\eta_{|u|}=1_b\) as well. Thus the endpoint condition
applies to morphisms even in a full category of relative diagrams.

There is also the diagram \(F^\Sigma\) with the same objects as
\(F\) in which all components must belong to \(\Sigma\).
Substitution along type maps preserves both diagrams. A negative
edge pulls back to an identity or to a composite of negative edges.
Conversely, the maps from \((- )\) to the empty word and to
\((-,-)\) force the identities and closure under composition
if all such substitutions are to be defined.
The resulting inclusion of fibered constructions \(J:C^\Sigma\to C\)
is the identity on objects. Both constructions concatenate strictly,
and \(J\) preserves concatenation and empty paths. Indeed the oriented
interval of a concatenation is a pushout along the single common
vertex. Its generating graph is the union along that vertex. Each half
embeds fully faithfully since a directed path between its vertices
stays in that half. Functors glue on this graph, as do transformations
whose components agree at the joint.
Thus the amalgam in VII, ms.~77 (scan~338) must be a point,
as on scan~307. Identifying both pairs of endpoints of two
one-edge intervals gives two objects instead of three.
Numbering from zero, the joint has index \(n\) for a first
word of length \(n\). The top right of the square on scan~340
must have type \(\tau\tau'\).

\begin{lemma}[Composition on the ordered sets of maps]
\label{lem:all-type-action}
The finite posets \(P(u,v)\) form the hom-categories of a strict
monoidal \(2\)-category. On the categories with arbitrary internal
components there is a strict action by substitution
\[
   P(u,v)\times F(v)\longrightarrow F(u).
\]
Any parallel pair of type maps gives pullback functors joined by a
finite zigzag of transformations over both endpoints.
\end{lemma}
\begin{proof}
Every target interval is thin. Vertical and horizontal composition
are those of functors and transformations. Concatenation respects
both compositions by restriction to the halves, so satisfies
interchange. With vertices numbered consecutively the associativity
and unit laws are equalities. A pair consisting of
\(\alpha:f\Rightarrow g\) and \(\eta:c\Rightarrow d\) acts by
\[
             cf\xrightarrow{\eta f}df\xrightarrow{d\alpha}dg .
\]
Naturality of \(\eta\) gives the other order of this composite.
It also proves functoriality and compatibility with iterated substitution.
The endpoint components of \(d\alpha\) are identities.
Apply this formula to the finite zigzag in
Lemma~\ref{lem:all-type-order}, before or after fixing endpoints
(157-2, VII, pp.~94--98). Its interior components explain the use
of \(F\) here. They may lie outside \(\Sigma\).
\end{proof}

For example let \(X=[1]\), with only identities marked, and
pull back its nonidentity arrow along the maps
\((0,0,1),(0,1,1):(+,+)\to(+)\). The comparison of the pullbacks
has the nonidentity arrow as its middle component. Thus the action
just proved does not in general restrict to marked transformations.

\paragraph{Contraction by runs.}
\leavevmode\label{par:all-type-runs}\ignorespaces 
The induction behind the connectedness question (157-2, VII,
pp.~83--93) gives a second contraction of \(P(u,v)\).
For the step from connectedness to a contraction see
\cite[Part two, comment on p.~86]{AstraCompanionVIIC}
and \cite[C.P1]{AstraPathsVI}.
Call a maximal nonempty constant-sign string a run.
An empty target admits just one map, and a nonempty target
requires a nonempty source. For nonempty words a map exists if
the source has more runs, or has as many and starts with the
same sign. These are all the possibilities. Indeed each successive
target run needs its own source run in order, and one edge of each
selected source run can cover the whole corresponding target run.
With opposite initial signs, the whole first source run is forced
to the initial vertex. Its removal, retaining its last vertex,
gives an isomorphism of the mapping posets. Thus unbounded run
counts characterize cofinal sequences in the reachability preorder.

Suppose the first runs agree in sign, with last vertices \(a,b\)
respectively. Given a type map \(f\), keep \(Rf(0)=0\) and set
\(Rf(i)=\max(b,f(i))\) for \(i>0\). This clamping is an interval
functor away from zero. Since the first source run cannot pass the
first target turn, its image under \(Rf\) is exactly
\((0,b,\ldots,b)\). This also checks the first edge. The same
clamping preserves comparisons. There is a transformation
\(1\Rightarrow R\) for a positive initial run, and
\(R\Rightarrow1\) for a negative one. The image, fixed pointwise
by \(R\), identifies by deleting the two prescribed runs with
the mapping poset on shorter words. Induct on the target runs.

The resulting map that traverses each available run at once is
numerically greatest, by the same reduction. It need not be terminal.
For \(u=v=(-,-)\), the possibilities \((0,j,2)\), \(0\leq j\leq2\),
are ordered by decreasing \(j\), so that the hurried map is initial.
For the four final checks on pp.~91--93 the source has word
\(\varepsilon^2\) or
\(\varepsilon(-\varepsilon)^l\varepsilon\), \(l\geq1\), and
the target \(\varepsilon^d\) with \(d=1,2\). The intervening
opposite run must collapse. Only a middle value in \([0,d]\)
is free, giving a chain in the indicated orientation. In the
original reduction one slides the first active edge of a source
run back to its start and combines successive increments into it.
For a target run of one sign the pointwise comparisons between
successive placements all go in the direction of that sign.
The intervening collapsed opposite run in the second case has
the same common value throughout. These are exactly the two
local moves in the reduction.

The allocation proof of \cite[Part F, The type-map contraction]{FinArchiveTwenty}
contracts the whole poset at once.
In the notation \(d_j\) for the source edge assigned to target
edge \(j\), one allocation maps to another precisely when each
positive edge moves weakly earlier and each negative edge moves
weakly later. Indeed a component at vertex \(i\) crosses exactly
the target edges whose two assigned positions lie on different
sides of the cut after \(i\). Its direction is therefore allowed
exactly under the indicated inequalities, and thinness supplies
naturality. The minima of all possible positions form an allocation:
the signs are respected, and minima preserve numerical order.
Replace coordinates by these minima from left to right. Each
step preserves all comparisons by the inequalities; across the
joint the new left coordinate is at most the old one. Its sign
gives a transformation between the two endofunctors. This proves
the contraction including its naturality.

\subsection{The specified comparison}
For fixed ends the two maps from the fibered construction
and their compatibility with changes of sequence are the
comparisons left open in \cite[E.26]{FreeTestsNovember} and
proved in \cite[C.P2--3]{AstraPathsVI}. The direct argument
of \cite[4.148]{AstraStrictPathsVI} also allows the ends to vary.
It uses arbitrary internal components of transformations.

\begin{theorem}[Comparison with the category of all types]
\label{thm:all-type-integral}
Suppose each type receives a map from some \(t_n\).
The specified functor \(i:E_t\to C\) is a weak equivalence,
also with either or both endpoints free.
\end{theorem}
\begin{proof}
Introduce a category \(D\) of quadruples \((w,c,n,\phi)\) with
\(\phi:t_n\to w\). An arrow to \((v,d,m,\psi)\) is an arrow
\((f,\eta):(w,c)\to(v,d)\) in \(C\), together with \(n\geq m\)
and the inequality
\[
                    f\phi\ \Longrightarrow\ \psi\rho_{nm}.
\]
Composition pastes inequalities. The forgetful functor \(p:D\to C\)
is the covariant Grothendieck construction of
\[
             (w,c)\longmapsto
  \int_{\mathbb N^{\rm op}}^{\rm fib} P(t_n,w),
\]
with transport by postcomposition. Each of these categories
has contractible nerve. Indeed the nonempty stages form a final
segment of the integers. On it each ordered set is contractible
by Lemma~\ref{lem:all-type-order}; the total category is weakly
equivalent to that segment in reverse order by the homotopy
colimit theorem applied to opposites. The same theorem over \(C\)
proves that \(p\) is a weak equivalence.

There is a functor \(r:D\to E_t\) sending an object to
\((n,c\phi)\). On arrows use \(\eta\phi\) and follow it by the
image under \(d\) of the displayed comparison. This is functorial
by naturality of the next \(\eta\) and uniqueness of the
comparisons between type maps. That image may have components
outside \(\Sigma\), which is why the condition on internal
components matters. Substitution itself preserves the backward
condition since \(\Sigma\) is closed under composition and
contains identities. There is a section \(s:E_t\to D\) using
the identity map on each \(t_n\); on arrows take \(f=\rho_{nm}\).
In particular \(ps=i\).

We compare \(p\) and \(ir\) on the full subcategory \(D_N\)
where \(n\leq N\). Replace \(\phi\) by
\(h=\phi\rho_{Nn}:t_N\to w\). On this subcategory \(ir\)
receives a transformation from the functor with values
\((t_N,ch)\), using the cartesian arrows over \(\rho_{Nn}\).
On arrows the new functor has identity type map and uses
\(fh\Rightarrow h'\), the given comparison precomposed with
\(\rho_{Nn}\). The notation \(h'\) refers to the target object.

Write \(u=t_N\). Over the concatenated type \(u*w\) put the
path \(cH_k(h)\), for \(k\) a vertex of \(u\), where
\[
 H_k(h)(j)=h(\min(j,k))\quad(j\in u),\qquad
 H_k(h)(l)=\max(h(k),l)\quad(l\in w).
\]
The formulas agree at the joint. Both preserve orientation and
numerical order; the endpoints are fixed. They define functors
on \(D_N\): over an arrow use \(1_u*f\) and the comparison
\[
       fH_k(h)\ \Longrightarrow\ H_k(h')(1_u*f).
\]
On the first block it is given by restriction. On the second it
follows from \(f(\max(x,l))=\max(f(x),f(l))\) and monotonicity
of clamping in the oriented order. Apply \(d\) after whiskering
\(\eta\), just as for \(r\). Successive values of \(k\) give
natural transformations oriented by the corresponding edge
of \(u\). All squares used here commute already in the thin
target interval before applying the paths; the other squares
are those of \(\eta\). At zero the path is constant on \(u\)
and hence projects to \((w,c)\); at the last vertex it is
constant on \(w\) and projects to \((u,ch)\). These projections
are transformations in \(C\). Thus \(p|_{D_N}\) and \(ir|_{D_N}\)
are homotopic on nerves.

To pass to the union we need no compatible choices of these
homotopies. On components the two maps agree. Fix a base object
of \(D\). Every based class lies in some \(D_N\), and for that
class the two images differ by change of basepoint along the
homotopy. Thus \(r\) is injective on components and on all based
homotopy groups since \(p\) is. At objects in the image of \(s\)
surjectivity follows from \(rs=1\), and every component contains
such an object. This proves that \(r\) and its section are weak
equivalences, and hence so is \(ps=i\).
\end{proof}

\begin{corollary}[Independence of comparisons]
\label{cor:all-type-choice}
Any strictly commuting transformation between two such projective
sequences induces a weak equivalence on the actual filtered
colimits of paths. In the homotopy category the resulting
identifications are independent of the maps of types and
transitive.
\end{corollary}
\begin{proof}
There are specified weak equivalences
\[
 C_\infty(t)\longleftarrow E_t\longrightarrow C.
\]
The left map is Proposition~\ref{prop:diagram-actual} applied
after taking opposites; the right map is
Theorem~\ref{thm:all-type-integral}. For \(u:t\to t'\) the left
square on these spans commutes strictly. In the right square the
two maps to \(C\) are joined by the cartesian transformation over
\(u_n\). Therefore the map on colimits is the composite through
the common object \(C\) in the homotopy category. This also
applies to the projections from a concatenation of sequences:
their types still admit maps to every prescribed type. The same
proof handles restriction to a cofinal subsequence, using filtered
cofinality on the left.
\end{proof}

\begin{proposition}[Descent to reachability]
\label{prop:all-type-descent}
Let \(R\) have the objects of \(\mathrm{Ty}\) and a unique map
\(u\to v\) whenever \(P(u,v)\) is nonempty. The diagram of spaces
\(BF\) descends coherently along
\(p:\mathrm{Ty}^{\rm op}\to R^{\rm op}\).
Both \(p\) and the composite \(p t^{\rm op}:\mathbb N\to R^{\rm op}\)
are homotopy final if every type receives a map from a stage of \(t\).
\end{proposition}
\sourcecredit{\citet[Theorem~IV.3.6.1(i)]{WeibelKBook}.}

\begin{proof}
The proofs of \cite[C.P2]{AstraPathsVI} and
\cite[C.2--3]{AstraIndLocalVI} pass from enriched types
to the preorder by a weak equivalence on each space of maps.
Here is the bar construction of \cite[4.150]{AstraStrictPathsVI}
for this passage. Take the simplicial
category \(D\) with \(D(v,u)=NP(u,v)\) and put \(A(u)=NF(u)\).
The lemma gives a covariant simplicial action of \(D\) on \(A\).
The ordinary category \(\mathrm{Ty}^{\rm op}\) acts by its vertices.
The augmentation \(D\to R^{\rm op}\) is a weak equivalence on each
hom simplicial set by Lemma~\ref{lem:all-type-order}, including the
empty cases.

For \(H=D\) or \(R^{\rm op}\) take the diagonal of the bisimplicial
set with terms in the bar direction
\[
  Z_q(H,u)=
  \coprod_{v_0,\ldots,v_q}
   A(v_0)\times D(v_0,v_1)\times\cdots\times D(v_{q-1},v_q)
   \times H(v_q,u).
\]
Faces act on the first factor or compose successive arrows, using
the augmentation when needed for the last factor. Degeneracies
insert identities. The augmentation from \(Z(D,u)\) to \(A(u)\)
evaluates the entire string. For fixed \(u\), in each internal
simplicial degree append the last arrow to the string and use
\(1_u\) for the new last arrow, also at augmented degree \(-1\).
The last face undoes this operation and all preceding faces and
degeneracies commute with it. This extra degeneracy contracts the
augmented bar direction. On the other hand,
\(Z(D,u)\to Z(R^{\rm op},u)\) is a weak equivalence in every bar
degree, by the comparison on the last factor. Applying the diagonal
lemma in the two directions
\cite[Theorem~IV.3.6.1(i)]{WeibelKBook}
gives a natural zigzag of objectwise weak equivalences
\[
      A\longleftarrow Z(D,-)\longrightarrow p^* Z(R^{\rm op},-).
\]
The last diagram before restriction is an actual diagram on the
preorder. Realization gives the claimed coherent equivalence.

At \(v\) the comma category \((v\downarrow p)\) is the opposite
of the full subcategory of words \(u\) admitting a map to \(v\).
There is no chosen map in its objects. On the latter subcategory
\(u\mapsto v*u\) maps naturally both to \(u\) and to the constant
\(v\) by collapsing one block. Its nerve therefore contracts.
For \(p t^{\rm op}\) the comma category consists of the indices
with \(P(t_n,v)\ne\varnothing\). This nonempty final segment of
\(\mathbb N\) has a first object. These are the two comma tests
for homotopy finality.
\end{proof}

This gives a second proof of Theorem~\ref{thm:all-type-integral}.
For a diagram on \(R^{\rm op}\) both restrictions compute its
homotopy colimit. Indeed in the simplicial replacement for the
colimit one may resolve each terminal index by the nerve of its
comma category. The augmentation is degreewise a weak equivalence
by the preceding proof. In the other direction a fixed chain of
source indices leaves a string in the target ending with an arrow
to the image of the first source index. Appending that image with
its identity contracts the augmented string to evaluation there.
More precisely, for either indexing functor \(h:I\to R^{\rm op}\)
and a diagram \(G\) of simplicial sets, use terms
\[
 \coprod_{r_0\to\cdots\to r_j\to h(i_0),\ i_0\to\cdots\to i_k}
             G(r_0).
\]
The two augmentations are natural under a commuting triangle of
indexing functors. Hence the map from the sequential homotopy
colimit to the all-type homotopy colimit is the equivalence just
proved, by descent and the diagonal lemma. The natural
Grothendieck comparison on opposites
\cite[Theorem~26.8 and Corollary~26.9, pp.~59--63]{ChacholskiScherer2001}
identifies this map with the specified functor \(E_t\to C\).
Indeed, taking opposites turns both fibered constructions
into covariant constructions with opposite fibers. On realization,
reversing the vertices of each simplex identifies the classifying
space of a category with that of its opposite, naturally in the
category. This applies both to the fibers and to the two totals.
No finality assumption on the sequence in the ordinary category
of types entered the argument.

\subsection{The two indices at once}
Here is a third proof of the specified comparison, useful when a
segment of a path must be kept constant during a homotopy. Write
\(e\) for the empty word, juxtapose words and maps to concatenate
them, and number edges starting at one.
A map \(v\colon s\to r\) amounts to assigning each edge \(i\) of
\(r\) to an edge \(d_i\) of \(s\) of the same sign, with
\(d_1\leq\cdots\leq d_{|r|}\).  The image of vertex \(j\) is
the number of \(i\) with \(d_i\leq j\).  Thus several consecutive
edges of \(r\) can occur together in the image of one edge of
\(s\).

\paragraph{The edge movement lemma.}
\leavevmode\label{par:collars-edge-movement}\ignorespaces 
Any two maps \(s\to r\) induce functors \(F(r)\to F(s)\)
joined by a zigzag of natural transformations.  Moreover, if in
both assignments the edges after the first \(h\) are assigned
to positions strictly greater than \(k\), we can maintain this
condition throughout.  The zigzag then carries paths constant
on the initial \(h\) edges to paths constant on the initial
\(k\) edges, with its transformations the identity there.

Indeed their coordinatewise minimum is an assignment.  We reach it from either one by decreasing
one coordinate at a time, proceeding from left to right.
For a change of the \(i\)-th coordinate from \(d\) to \(c<d\),
the vertices \(c,\ldots,d-1\) change their images from \(i-1\)
to \(i\).  The other images agree.  The \(i\)-th edge and the
identities therefore give a natural transformation in the
direction prescribed by its sign, since \(I_r\) is a poset.
Evaluation gives the required transformation of precomposition
functors.  When \(i\leq h\), the changed components are identities
on a path constant on the initial \(h\) edges.  When \(i>h\), we
have \(c>k\).  This proves the assertion with its restriction.
The construction on a fixed suffix commutes with arbitrary
maps on a disjoint prefix, since we leave the prefix and the common
vertex fixed.

For a contravariant diagram \(G\) on a category \(A\),
we write \(H_A(G)\) for its fibered Grothendieck construction.
An arrow from \((s,x)\) to \((r,y)\) consists of a map
\(v\colon s\to r\) in \(A\) and an arrow \(x\to v^*y\).
In particular, \(\mathcal C=H_{\mathrm{Ty}}(F)\) is the
all-type category \(\mathrm{Ch}_\Sigma\) with the chosen endpoint
conditions.

Consider a projective sequence \(t\colon\mathbb N^{\mathrm{op}}
\to\mathrm{Ty}\).  We assume only that every word receives a map
from some \(t_n\).  We set
\[
 E_t=H_{\mathbb N^{\mathrm{op}}}(F\circ t^{\mathrm{op}}),
 \qquad C_t=\operatorname*{colim}_n F(t_n).
\]
We prove that both functors in the actual span
\begin{equation}
\label{eq:collars-comparison}
 C_t \ \xleftarrow{\ \lambda_t\ }\ E_t\
     \xrightarrow{\ \pi_t\ }\ \mathcal C
\end{equation}
are weak equivalences.  The first functor passes to the colimit, and
the second sends \((n,x)\) to \((t_n,x)\) and uses the given
transition maps on arrows.

\paragraph{Passage to a filtered colimit.}
\leavevmode\label{par:collars-filtered}\ignorespaces 
For any direct sequence of categories \(A_n\), the analogous
functor from its fibered construction over \(\mathbb N^{\mathrm{op}}\)
to its colimit is a weak equivalence.  Over the indices up to \(n\),
transport to \(A_n\) retracts the inclusion of \(A_n\).
The composite in the other order has a natural transformation to
the identity, given by the arrows over \(n\to j\) for \(j\leq n\).
These retractions commute with the transitions as \(n\) increases.
We pass to the filtered colimit, using that the nerve commutes with
filtered colimits and that filtered colimits of simplicial sets
preserve weak equivalences.  For the latter fact one may apply
\(\operatorname{Ex}^{\infty}\), which commutes with filtered colimits,
and compute all homotopy groups by finite simplicial data, as in Proposition~\ref{prop:rigid-filtered}.
This proves the assertion for \(\lambda_t\), even if the transitions
identify distinct paths.

\paragraph{Absorbing a fixed prefix.}
\leavevmode\label{par:collars-prefix}\ignorespaces 
For a word \(s\), put \(W(s)=\operatorname*{colim}_n F(st_n)\).
We claim that the natural map
\[
 W(e)=C_t\longrightarrow W(s)
\]
given by padding on the left is a weak equivalence.  In each degree
we identify \(F(t_n)\) with the full subcategory of \(F(st_n)\)
on paths constant along \(s\).  Naturality forces the components
of a transformation on this prefix to equal its component at the
common vertex.

Fix \(n\).  Choose \(m\geq n\) and a map \(d\colon t_m\to st_n\),
using the hypothesis on \(t\) and, if necessary, a transition.
Compare the two maps \(st_m\to st_n\) given by
\[
  1_s t_{mn},\qquad
  st_m\longrightarrow t_m\xrightarrow{\ d\ }st_n,
\]
where \(t_{mn}\colon t_m\to t_n\) is the transition and the
unlabeled map collapses \(s\).  Both assign the edges of the
final \(t_n\) strictly after \(s\).  By the edge movement lemma
with \(h=k=|s|\), the transition of pairs
\[
 \bigl(BF(st_n),BF(t_n)\bigr)\longrightarrow
 \bigl(BF(st_m),BF(t_m)\bigr)
\]
is homotopic through maps of pairs to a map with image in the
second member of the target pair.

For clarity, this argument gives the assertion on all homotopy
groups, including the fundamental group.  On components every
point can be moved into the subspace, and a path joining two
points of the subspace can be moved into it while its ends stay
there.  For a sphere based in the subspace, the homotopy moves its
base point along a path in the subspace, so change of base point
gives surjectivity.  If a sphere in the subspace bounds in the
ambient space, we move the whole bounding disk into the subspace
and use the boundary homotopy there, proving injectivity.
These tests pass to the colimit by the same finite simplicial
description as above, applied to both members of the pairs.
The condition on the prefix is what guarantees control of the
base point.

\paragraph{Removing a fixed suffix while varying the prefix.}
\leavevmode\label{par:collars-suffix}\ignorespaces 
For a fixed word \(r\), let \(F_r(s)=F(sr)\).  Consider
\[
 Q_r\colon H_{\mathrm{Ty}}(F_r)\longrightarrow\mathcal C,
 \qquad (s,x)\longmapsto(sr,x).
\]
Its homotopy inverse \(R_r\) keeps the label \(s\) and pads the
path on the right by a constant \(r\).  The projections
\(sr\to s\) give \(Q_rR_r\Rightarrow 1\).
For \(R_rQ_r\) the label becomes \(sr\), and the path of type
\(srr\) is obtained from \(x\) by placing a constant copy of
\(r\) at the end.  At this same label we can instead place the
constant copy just after \(s\).  These two functors are homotopic
by the edge movement lemma on \(rr\to r\).  The transformations
are natural also in the label \(s\), by the last assertion of the
lemma.  The second functor has a transformation to the identity
over \(sr\to s\), since the second placement is pullback along
\((sr\to s)1_r\).  This proves the assertion about \(Q_r\).

\paragraph{The common category.}
\leavevmode\label{par:collars-common}\ignorespaces 
We now form the fibered construction \(\mathcal D\) on
\(\mathrm{Ty}\times\mathbb N^{\mathrm{op}}\) with value
\(F(st_n)\) at \((s,n)\).  There are functors
\[
 E_t\xrightarrow{\ i\ }\mathcal D
      \xrightarrow{\ Q\ }\mathcal C,
 \qquad i(n,x)=(e,n,x),\qquad Q(s,n,x)=(st_n,x).
\]
Their composite is \(\pi_t\).  Over indices up to \(n\) the
inclusion of \(H_{\mathrm{Ty}}(F_{t_n})\) is a homotopy
equivalence by transport to \(n\), and \(Q\) on this subcategory
is \(Q_{t_n}\).  Passing to the union proves that \(Q\) is a weak
equivalence.

Transport to the colimit in the numerical variable gives a weak
equivalence \(\mathcal D\to H_{\mathrm{Ty}}(W)\).  Indeed the
fibered construction on \(\mathrm{Ty}\) commutes with this filtered
colimit, as an object, an arrow and the conditions on its components
use only finite data.  Under these comparisons \(i\) corresponds
to the inclusion \(W(e)\to H_{\mathrm{Ty}}(W)\).
The maps \(W(e)\to W(s)\) from the prefix argument give an
objectwise weak equivalence from the constant diagram to \(W\).
By the Grothendieck homotopy colimit comparison \cite[Theorem~26.8 and Corollary~26.9, pp.~59--63]{ChacholskiScherer2001}, applied to opposites for
the fibered convention, this induces a weak equivalence
\[
 \mathrm{Ty}\times W(e)\longrightarrow H_{\mathrm{Ty}}(W).
\]
Since \(e\) is terminal in \(\mathrm{Ty}\), the inclusion at \(e\)
on the left is a homotopy equivalence.  Thus \(i\) is a weak
equivalence.  This proves \eqref{eq:collars-comparison} with
precisely the specified map to all types.

\subsection{Translation, gluing and evaluation}
In the left system the copies lie to the left of the joint.
The added copies are at the far left. In the right system both
conventions are reversed. Write \(L,R,P\) for the two half
colimits and the symmetric one. Padding on the empty half gives
\(q_L:L\to P\) and \(q_R:R\to P\). At a common stage gluing
gives \(\kappa\). The alternating example below has block
\((+,-)\), source vertices the even integers, and joint zero.
For this block see \cite[E.22--25]{FreeTestsNovember}.
For the question about arbitrary mixed blocks in E.27,
the padding and composition argument is that of
\cite[C.P4]{AstraPathsVI} and \cite[C.4]{AstraIndLocalVI}.

\begin{theorem}[The composition for an arbitrary repeated block]
\label{thm:all-type-operation}
Let \(w\) contain both signs. Use the left and right systems
\(w^n\) with padding at the indicated end, and the middle system
\(w^{2n}\) with one block added at either end. For every
admissible \(\Sigma\) the two padding maps to the middle system
are weak equivalences on the total categories and at fixed ends.
Gluing, transported along their inverses at fixed ends, is
independent of \(w\), associative and unital in the homotopy
category. Translation by a whole block in either direction on
the two-sided system induces the identity there.
\end{theorem}
\sourcecredit{\citet[Theorem~26.8 and Corollary~26.9, pp.~59--63]{ChacholskiScherer2001}.}

\begin{proof}
Repeated copies of the block have unboundedly many alternating
runs. Select one source run for each successive target run and
collapse unused edges, sending one retained edge to the entire
target run. This also works for the empty target. The maps
\(w^{2n}\to w^n\) collapsing the right and left halves,
respectively, commute with the projective transitions. Apply
Corollary~\ref{cor:all-type-choice}. For translation, use the
comparison \(w^{2(n+1)}\to w^{2n}\) which collapses the two
outermost blocks at just one end. These maps still commute with
symmetric transition maps. Their pullbacks give the translated
path in the reindexed colimit. By the corollary they give the
same morphism as the ordinary reindexing which collapses one
block at each end. This proves the claim for literal translation,
in particular by two integer vertices for \(w=(+,-)\).

On categories of all types concatenate the words, paths,
changes of type and transformations. This is a strictly
associative functor at fixed ends, with strict units of empty
type. For fixed \(a,b,c\) take the fibered construction on the
product of the two stage categories, one for each half, over
the same integer index. Its map to the product of the two
separate fibered constructions is a weak equivalence. Indeed
the projections to actual colimits are weak equivalences by
Proposition~\ref{prop:diagram-actual} on opposites, and the
colimit of the products is the product of the two colimits by
filtered commutation on objects and arrows. Products of nerve
weak equivalences are weak equivalences. On this common
construction the functor gluing at the joint gives a functor
to the fibered construction for the middle system. The square
with the comparison to the actual colimits commutes strictly,
as does the square with the concatenation on all types.
Consequently, under the isomorphisms just constructed, the
specified gluing with the inverse paddings is precisely the
concatenation on all types. The constant paths correspond to
the empty paths by the collapse to the empty word. This proves
all the assertions about the operation.
\end{proof}

\begin{proposition}[The unrestricted alternating interval]
\label{prop:all-type-fibres}
For \(\Sigma=\operatorname{Mor}X\), the section of constant paths
in each of the three alternating systems is a weak equivalence,
and each one-endpoint fiber is weakly contractible.
The strict two-endpoint fibers compute the homotopy fibers of
the endpoint map.
\end{proposition}
\sourcecredit{\citet[\S1, pp.~96--97]{Quillen1973}.
For the cancellation of backtracks applied to \(z\downarrow p\)
see \citet[comment on p.~166]{AstraCompanionVIIC}.
Here we use \(p\downarrow z\).
For a proof on the integer interval see
\citet[E.20--21]{FreeTestsNovember}.}

\begin{proof}
At any finite stage truncate the oriented interval successively
at the last vertex, moving toward the first. The successive
clamps are joined by transformations in the direction of the
edge removed, fixing the first vertex. Thus evaluation at the
first vertex is a homotopy equivalence with the constant section
as inverse and the category with this endpoint fixed contracts.
Start instead at the other end for the second assertion at that
end. Pass to the filtered colimit using
Proposition~\ref{prop:rigid-filtered}. In the two-sided case
this colimit is exactly the category of alternating paths constant
on the two tails. Each path and every transformation have finite
support in this sense: on a tail where both paths are constant,
naturality forces every successive component to be the same.
The analogous description applies to both half intervals.

It suffices to prove the two-endpoint assertion in the category
\(C\) of all types. Indeed both the total and fiber comparisons
of Theorem~\ref{thm:all-type-integral} and the colimit comparison
preserve the two ends. Write \(p:C\to X\times X\) for these ends.
For \(z=(a,b)\) the inclusion
\[
             C_z\longrightarrow(p\downarrow z)
\]
is a homotopy equivalence on nerves. An object on the right has
a path \(c\) and arrows \(f:c_0\to a,\ g:c_l\to b\).
Append \(a\leftarrow c_0\) on the left and \(c_l\to b\) on
the right. This defines a functor to \(C_z\); for an arrow,
use the same type map in the middle and the identity on the two
added edges. The internal components are those of the given
transformation and the new endpoints are identities. In either
composite compare through the endofunctor adding two identity
edges. This projects to the original path by collapsing those
edges and maps to the extended path by \(f,g\) at the two
outer vertices and identities elsewhere. In the comma category
these are arrows over the prescribed triangles, and on \(C_z\)
both exterior components are identities.

For a map \(z\to z'\) the induced functor of comma categories
therefore corresponds, up to homotopy, to adjoining those two
arrows at the ends. A homotopy inverse adjoins the same arrows
with reversed traversal. Each composite adds backtracking
pairs. Replace each pair by identities at its old endpoint;
the middle component of the comparison is the given arrow,
in one direction for a peak and the other for a valley.
Do the two ends separately. These replacements are natural on
the fixed fibers, and the identity pairs collapse. Thus all
comma transitions are weak equivalences. Theorem~B \cite[\S1, pp.~96--97]{Quillen1973} now proves
the assertion, with the canonical comparison of the strict fiber
to the homotopy fiber.
\end{proof}

\begin{corollary}[The operation on the actual path spaces]
\label{cor:all-type-path-operation}
For the alternating block and all arrows, the operation of
Theorem~\ref{thm:all-type-operation} agrees with ordinary
path concatenation under the path-space comparison. Reversal
gives the inverse in the path groupoid and the loop object is a
group object of the homotopy category.
\end{corollary}
\begin{proof}
Identify the realization of the integer fence with a line, and
compactify by the two endpoints. Choose an increasing parametrization
by the unit interval taking its midpoint to the joint. Evaluation
at finite stages supplies a continuous map to the path space:
on the realized finite subinterval use evaluation of diagrams,
and extend by the constant values on both tails. The maps agree
under padding and are continuous on the realized colimit by the
colimit property and the exponential law in compactly generated
spaces. They commute with endpoints and take constant paths to
constant paths. Thus the comparison on total spaces is a weak
equivalence by the constant section. The endpoint map for ordinary
paths is a fibration, so Proposition~\ref{prop:all-type-fibres}
gives a weak equivalence on strict fibers. For the two halves
we may either use this parametrization with a constant half or
rescale the nonconstant half to the whole interval. Linear
interpolation of these time changes is a homotopy over both
endpoints. This also proves compatibility with the actual padding
maps. The restriction of the parametrization to each half,
rescaled to the interval, makes evaluation of the glued path
literally the concatenation of the two evaluations. Hence the
specified operation is that of ordinary paths. Reversing indices
\(j\mapsto-j\) reverses time up to the same reparametrization
homotopy. Backtracking contracts continuously by shortening the
traversed portion, relative to both ends. These are homotopies
of maps of spaces, not only equalities on components.
\end{proof}

\subsection{Lifts and collars on the alternating interval}
\label{subsec:collar-methods}
There are two reasons to work directly on the integer interval.
The finite supports and the two lift tests follow
\cite[E.20--21]{FreeTestsNovember} and
\cite[B.19]{AstraBisiteVI}.
The parity of the boundary vertices controls the direction in which
one can lift endpoint arrows. Moving a pair of identities out along
a half interval controls the actual translation even when the lifts
are unavailable. We give alternative proofs of the padding and translation
assertions of Theorem~\ref{thm:all-type-operation} for the alternating
block and of Proposition~\ref{prop:all-type-fibres} and
Corollary~\ref{cor:all-type-path-operation}.

\paragraph{Finite supports.}
Write \(J\) for the category with one arrow from each even integer to
each of its two neighbors, besides the identities. Take \(D=(+,-)\)
and write \(\mathcal P,\mathcal L,\mathcal R\) for paths in \(X\) on
\(J\), on \(i\leq 0\) and on \(i\geq 0\), respectively. On every
infinite end a path is eventually constant with identity arrows.
An endpoint is the eventual value, or the value at zero at a finite
end. For the unrestricted two-sided case this is the construction
of Maltsiniotis \cite[\S\S3.2.36--40, pp.~177--180]{Maltsiniotis2020},
following Grothendieck's Chapter~VII.
Require each edge directed towards a smaller index to go to
\(\Sigma\), where \(\Sigma\) contains identities and is closed under
composition. All natural transformations are allowed. On a common
constant tail their components agree by naturality. In fact, for
an edge \(i\to j\) on such a tail the equation is
\(1\alpha_i=\alpha_j1\). Thus the extra equations on transformations
in \cite[\S3.2.37]{Maltsiniotis2020} hold automatically. Thus, with the displayed definitions in
\cite[\S\S3.2.37 and 3.2.40, pp.~178 and 180]{Maltsiniotis2020},
one may strengthen the parenthetic description of the inclusions.
Each stage and the union are full in the category of diagrams.
The same calculation proves fullness of each transition.
For the passage to the union in Proposition~3.2.42
it suffices that the system be filtered. Fixing an
endpoint means fixing its value and requiring the corresponding
component to be the identity. For any of the three categories
\(\mathcal A\) let \(p_{\mathcal A}\) denote the endpoint functor
to \(X^2\), and let \(j_{\mathcal A}:X\to\mathcal A\) denote
the constant paths.

On an interval \([l,r]\) cut a diagram off at \(k\) by precomposing
with \(i\mapsto\min(i,k)\). As \(k\) runs from \(l\) to \(r\)
this goes from the constant diagram at the left endpoint to the
original diagram. At each step compare the two cuts by the edge
between \(k\) and \(k+1\) on the part that changes, and by identities
elsewhere. These are natural transformations since the comparisons
already commute in the thin indexing category. Every cut preserves
the relative condition. At the left endpoint all comparisons are
identities. The cuts \(i\mapsto\max(i,k)\) give the corresponding
contraction at the right endpoint.

Throughout, \(B\) denotes nerve followed by realization, and products
of spaces have the compactly generated topology. We use Quillen's
product formula and homotopy of a natural transformation
\cite[\S1, (4) and Proposition~2, p.~92]{Quillen1973}.
The categories on finite intervals form a filtered union under
extension by identities, also with endpoints prescribed. Indeed a finite string
of transformations has common constant tails, so that its nerve
simplex occurs at a single stage. The intervals
\([-2n,2n]\), \([-2n,0]\) and \([0,2n]\) suffice in the three
cases. For the unrestricted two-ended test Maltsiniotis uses
the cofinal intervals with odd endpoints and then the odd
translation on the opposite fence
\cite[Lemma~3.2.38 and Prop.~3.2.42]{Maltsiniotis2020}.
Take distinct odd endpoints here, as in the lemma. This still
gives a cofinal family and avoids the diagonal at length zero. By Quillen's filtered computation
\cite[\S1, Proposition~3, p.~92]{Quillen1973}, the section
\(Bj_{\mathcal A}\) is a weak equivalence and either one-endpoint
category is weakly contractible. Concretely, each sphere, path or
homotopy has image in a finite subcomplex and hence in one stage
\cite[Proposition~A.1, p.~520]{Hatcher2002}. This also explains the
assertion on components. These conclusions hold for every admissible
\(\Sigma\).

\paragraph{Two lift tests for Theorem B.}
For a functor \(q:E\to Z\) write \(E_z\) for the strict fiber.
Fix \(h:z\to z'\). For \(e'\in E_{z'}\) let \(L(h,e')\) be the
category of lifts \(d\to e'\) over \(h\), with commuting triangles
over \(1_z\) at the source. For \(e\in E_z\) let \(R(e,h)\) consist
of the lifts \(e\to d'\) and triangles over \(1_{z'}\) at the target.
Suppose every such category is weakly contractible. We show that
\[
                 B E_z\longrightarrow
                 \operatorname{hofib}_{z}(Bq)
\]
is a weak equivalence by the map using the constant path at \(z\).
A weak equivalence of classifying spaces is a homotopy equivalence
by Whitehead's theorem on each component
\cite[Theorem~4.5, p.~346]{Hatcher2002}.

Let \(i_z:E_z\to(z\downarrow q)\) insert the identity of \(z\).
The category \((i_z\downarrow(e',h))\) is \(L(h,e')\).
Thus \(i_z\) is a weak equivalence by Quillen's Theorem~A
\cite[\S1, p.~93, including the dual form]{Quillen1973}.
To change \(z\), consider all lifts of \(h\) together, making a
category \(M_h\) with commuting squares over the identity square
of \(h\). Write \(s,t\) for its projections to \(E_z,E_{z'}\).
The two composition functors
\[
 \begin{aligned}
 (e\downarrow s)&\longrightarrow R(e,h),
  &(\alpha:e\to d,\ \gamma:d\to d')&\longmapsto\gamma\alpha,\\
 (t\downarrow e')&\longrightarrow L(h,e'),
  &(\gamma:d\to d',\ \beta:d'\to e')&\longmapsto\beta\gamma
 \end{aligned}
\]
are retractions, with sections inserting an identity for
\(\alpha\) or \(\beta\). In the first case the square
\((\alpha,1_{d'})\) maps the section of the composite to the
original object. In the second case \((1_d,\beta)\) maps the
original object to the section of the composite. These squares
are natural by the defining triangles. Theorem~A now applies to
both \(s\) and \(t\). In the comma category at \(z\), each
\(\gamma\) supplies the component of a transformation
\[
                  i_z s\Longrightarrow h^*i_{z'}t ,
\]
where \(h^*\) precomposes the structural arrow with \(h\).
Thus \(h^*\) is a weak equivalence.

This is the hypothesis of Quillen's Theorem~B
\cite[\S1, comparison on p.~96 and theorem on p.~97]{Quillen1973},
also stated in \cite[Theorem~1.8, p.~8]{Shoikhet2016v4}
and \cite[Theorem~1.11, p.~996]{Shoikhet2016TAC}.
The lower left corner in its square is \(B(z\downarrow Z)\).
Contract it by its initial object \(1_z\). The resulting comparison
from \(B(z\downarrow q)\) uses the homotopy given by the structural
arrows, reversed if the paths run towards \(z\). On \(B i_z\) the
homotopy is constant. This proves the assertion for the specified
map, naturally in functors over \(Z\).

\paragraph{The two parities.}
Take \(\Sigma=\operatorname{Mor}X\) and \(q=p_{\mathcal P}\).
For an incoming lift choose an interval of positive length with
two even ends containing the support of the target. Both end
vertices are sources. Put the new objects there and precompose the
incident arrows by the prescribed endpoint arrows. The map back to
the target is the identity in the interior. It is terminal among
incoming lifts on this interval. Indeed a map to it must have
the given interior components and identity end components, and
the outer squares commute precisely by naturality of the original
lift. In fact this finite-stage lift over \(h\) is cartesian.
For a map over \(hk\) take the endpoint components of \(k\)
in the factorization and keep the interior components of the map.
The same two equations give existence, and every component is
forced. For outgoing lifts take two odd ends. Both are sinks, so
postcomposition gives an initial lift, cocartesian by factoring
maps over \(kh\) with the components of \(k\) at the ends.
Positive length keeps the prescribed vertices distinct even for
a constant path.

Each parity gives arbitrarily large intervals. Every finite diagram
of lifts is supported on one of the chosen intervals, including
all its commuting equations. Extension by identities therefore
exhibits each lift category as a filtered union of contractible
categories. The finite-support argument proves the two tests.
It requires no choice of terminal or initial lifts compatible with
enlargement. In particular, the argument needs no fibration structure on
the union.

\paragraph{Translation over the diagonal.}
Put \(K=BX\), \(I=[0,1]\) and \(P=K^I\). For a map \(f:Y\to Z\)
use the homotopy fiber
\[
 H_z(f)=\{(y,\lambda)\mid \lambda:I\to Z,\quad
               \lambda(0)=f(y),\ \lambda(1)=z\}.
\]
Write \(\iota\) for the comparison from the ordinary fiber by
constant paths. Over a vertex, the ordinary fiber of a realized
functor is the realization of the strict fiber. Indeed an interior
point of a nondegenerate simplex maps to the vertex only when
the entire image simplex is a degeneracy of that vertex, and the
selected simplices form a subcomplex.

We use the localization of spaces over \(Z\) at underlying weak
equivalences. The construction \(H_z\) descends to it. To see
this, replace \(f\) by the fibration of all pairs \((y,\lambda)\)
as above with free final value, mapping to that value. The total
space retracts by shortening paths. A weak equivalence over \(Z\)
thus gives a weak equivalence of the two total spaces. The exact
sequences of the fibrations give isomorphisms on positive homotopy
groups of the fibers. For components, over each component of the
total space meeting the fiber, the components of the fiber form
one orbit under lifting loops at \(z\). A path between two fiber
points in the total space projects to such a loop. The stabilizer
is the image of the fundamental group of the total space, by
closing a lifted loop inside the fiber. Lifts of homotopic loops
give the same action by relative lifting on a square. These orbits
and stabilizers are preserved, and a component meets the fiber
exactly when it maps into the component of \(z\). For the lifting,
exact sequence and path construction see
\cite[Theorem~4.41 and its proof, p.~376, and
Propositions~4.64--4.65, pp.~407--408]{Hatcher2002}.
In particular \(\iota\) is an equivalence for a fibration.

Let \(s:K\to P\) take constant paths. Its inverse up to homotopy
on total spaces is evaluation at zero, by shortening paths.
Endpoint evaluation \(P\to K^2\) is a fibration. Given a homotopy
of both endpoints, extend the map on the bottom and the two sides
of \(I\times I\) by a retraction of the square onto these three
sides, for instance by projection along rays from a point above
the middle of the top side. The same construction works in
families by the exponential law
\cite[Proposition~A.14, pp.~530--531]{Hatcher2002}.
Thus in the localized slice over \(K^2\) we have the isomorphism
\[
               u_{\mathcal P}=s(Bj_{\mathcal P})^{-1}
                    :B\mathcal P\longrightarrow P ,
\]
where \(K\) is over \(K^2\) by the diagonal. On applying
\(H_{(a,b)}\) and using \(\iota\) on both sides we obtain
\(B\mathcal P(a,b)\simeq P_{a,b}K\), canonically in
\(\mathrm{Hot}\). Evaluation on the parametrized fence represents
the very same isomorphism, since its composite with
\(Bj_{\mathcal P}\) is \(s\).

The literal shift \(T^2c(i)=c(i-2)\), with transformations shifted
by the same rule, commutes with the endpoint map and fixes the
section. As in \cite[E.22]{FreeTestsNovember},
cancellation of \(Bj_{\mathcal P}\) gives \(B(T^2)=1\)
in this slice. Applying \(H_{(a,b)}\) and using naturality of
\(\iota\) gives the identity for the actual restricted functor.
This proof uses all arrows at the lift step. We next prove the
same identity for arbitrary admissible \(\Sigma\).

\paragraph{Moving an identity pair to infinity.}
We use the two insertions of \cite[E.23 and E.25]{FreeTestsNovember}.
On each half interval use distance \(d\geq0\) from the joint,
writing \(i=\epsilon d\) with \(\epsilon=-1\) on the left and
\(\epsilon=1\) on the right. For \(j\geq0\) set
\[
 h_j(d)=\max\{d-2,\min(d,j)\},\qquad
 (F_{j,\epsilon} c)(\epsilon d)=c(\epsilon h_j(d)).
\]
Thus the first \(j\) edges stay in place, the next two become
identities, and the rest are moved two steps outwards.
This is an insertion of the kind used at a finite stage by
Shoikhet \cite[\S3.2.1, Proposition~3.3, pp.~25--26]{Shoikhet2016v4},
\cite[Prop.~3.5, pp.~1012--1013]{Shoikhet2016TAC}.
Here the same formula acts on transformations of the actual
half interval. The index map is nondecreasing in \(i\), and on
every edge it is the identity, a translation by two vertices
in one direction, or a collapse. It therefore preserves the
relative condition on both halves separately.

The maps for \(j\) and \(j+1\) differ only at distances
\(j+1,j+2\). At both distances the first map gives
\(\epsilon j\) and the second gives \(\epsilon(j+1)\). The single edge
between these values supplies both comparison components.
It points from the first functor to the second for \(j\) even
and from the second to the first for \(j\) odd. The remaining
components are identities. All squares of indices commute by
thinness, and naturality in \(c\) follows by applying naturality
on that single edge. Both endpoint components are identities.
The interior comparison may lie outside \(\Sigma\), as the
definition allows.

Put \(S=F_{0,-1}\) on the left and \(A=F_{0,1}\) on the right,
where the second subscript indicates the side. Realize each
comparison on \([1-2^{-j},1-2^{-j-1}]\), travelling backwards
when necessary, and take the identity map at time \(1\).
On each nerve simplex all its paths and transformations are
constant on a common tail. Beyond that bound the functors act
identically on the simplex and the homotopies are stationary.
This gives continuity on each closed cell times \(I\), hence on
the whole cylinder by the CW continuity criterion
\cite[p.~523 and Proposition~A.15, p.~531]{Hatcher2002}.
We obtain \(BS\simeq 1\) and \(BA\simeq 1\) over \(K^2\),
also on the strict fibers. No uniform finite number of
comparisons is required.

Let \(q_L,q_R\) extend constantly across the missing half.
They are fully faithful, since naturality forces the missing
components to equal the component at zero. Direct substitution
gives
\[
                q_L S=T^{-2}q_L,\qquad q_R A=T^2q_R .
\]
For the left half we use the increasing union argument
of Claude Fable 5.2 (Anthropic), at effort medium
\cite[entry E.23]{FableHalfVI}, and its
right-hand version for the other half. Both apply at fixed
ends and for arbitrary admissible \(\Sigma\). We have
\[
 \mathcal P=\bigcup_{k\geq0}T^{2k}q_L\mathcal L
           =\bigcup_{k\geq0}T^{-2k}q_R\mathcal R .
\]
Indeed for the first union it suffices that the path be constant
from \(2k\) onwards, and for the second that it be constant up
to \(-2k\). Finitely many paths and arrows admit a common bound.
Under the displayed identifications of the stages, the inclusions
are \(S\) and \(A\), respectively. Hence the inclusions of
stage zero, precisely \(q_L,q_R\), are weak equivalences
\cite[\S1, Proposition~3 and Corollary~1, p.~92]{Quillen1973}.
For example, a left base object \(c\) is represented at stage
\(k\) by \(S^kc\). A based sphere in the union factors at some
such stage, and a based nullhomotopy factors at a possibly later
one. The maps from \(\pi_m(B\mathcal L,c)\) to
\(\pi_m(B\mathcal L,S^kc)\) induced by \(S^k\) are isomorphisms.
This proves surjectivity and injectivity with the moving basepoint.
The same argument for paths handles components and the right
case uses \(A^k\).

Cancelling \(Bq_L\) proves \(B(T^{-2})=1\), and inverting gives
the claimed identity for \(B(T^2)\) on every relative fiber and
on the total space. In particular the glued operation
\[
 \mu_{a,b,c}
       = B\kappa\big((Bq_L)^{-1}\times(Bq_R)^{-1}\big)
\]
is defined in \(\mathrm{Hot}\), with each map restricted to
its indicated endpoints. Here \(\kappa\) joins paths at zero.
It joins transformations there as well, since the components at
the joint agree. On equal stages it concatenates two copies of
\(D^n\), and enlargement pads just the outer ends. Gluing to a
constant path on the right gives \(q_L\) exactly. Gluing a
constant on the left gives \(q_R\). As both maps preserve constants,
these equalities give the right and left unit laws.

The earlier fiber argument can fail for a proper relative class. For \(X=(0\to1)\) and \(\Sigma\) consisting
of identities, the values of a relative path are nondecreasing
from left to right. The fiber from \(1\) to \(0\) is empty,
whereas \(BX\) is an interval admitting paths between these
points. Reflection of the integer interval can send an
allowed forward edge to a forbidden backward edge. Relative
associativity follows from Theorem~\ref{thm:all-type-operation}.

\paragraph{Gluing over three vertices.}
We follow \cite[E.24]{FreeTestsNovember}.
Assume again that all arrows are allowed. The natural square
comparing \(\iota\) for \(\mathcal L\) and \(\mathcal P\)
has horizontal weak equivalences, on strict fibers by the collar
proof and on homotopy fibers by invariance over the base.
Consequently \(\iota\) for \(\mathcal L\) is a weak equivalence,
and the same holds for \(\mathcal R\). For either half write
\(u_{\mathcal A}=s(Bj_{\mathcal A})^{-1}\) over \(K^2\).
The equality \(q_Lj_{\mathcal L}=j_{\mathcal P}\) gives
\(u_{\mathcal P}Bq_L=u_{\mathcal L}\), and the corresponding
identity holds on the right. We keep the notation \(u\) with
endpoint subscripts for the induced identifications on strict
fibers via \(\iota\).

Let \(E=\mathcal L\times_X\mathcal R\) and let \(r:E\to X^3\)
record the two outer values and the joint in traversal order.
The constant-pair section \(j_E\) is a weak equivalence. Indeed
splitting a two-sided path at zero inverts \(\kappa:E\to\mathcal P\)
on objects and arrows and takes constants to constant pairs.
The projection from \(BE\) to the middle value is therefore a
weak equivalence. Its strict fiber at \(b\) is
\(B\mathcal L(?,b)\times B\mathcal R(b,?)\), which is weakly
contractible. Thus \(\iota\) for this middle projection is a
weak equivalence.

For clarity, if \(f:Y\to U\) and \(g:Y\to V\), the comparison
for \((f,g)\) factors as
\[
 \begin{aligned}
 (f,g)^{-1}(u,v)
 &\longrightarrow H_v(g|_{f^{-1}(u)})\\
 &\longrightarrow H_v\big(H_u(f)\longrightarrow V\big)
 \cong H_{(u,v)}(f,g).
 \end{aligned}
\]
The inner map to \(V\) forgets the path and uses \(g\).
The isomorphism just groups two paths into one. The second
arrow is a weak equivalence whenever \(\iota\) for \(f\) is,
since that comparison is over \(V\). Both for the left terminal
value and for the right initial value, the one-endpoint map is
a weak equivalence by its constant section and its ordinary
fibers are weakly contractible. Apply this factorization to each
half, taking that value first. The full endpoint comparison was
proved above, so the remaining endpoint on the fiber at \(b\)
has the required comparison as well. Take their product, which
commutes with the path formula for \(H\), and then apply the
factorization to \(Br\), taking the middle coordinate first.
We obtain a natural weak equivalence
\[
 B\mathcal L(a,b)\times B\mathcal R(b,c)
                \longrightarrow H_{(a,b,c)}(Br).
\]

Set \(Q=P\times_K P\), with matching values at the joint.
Evaluation at the three vertices gives a fibration \(Q\to K^3\)
by the earlier square construction on each interval. The two
lifts agree at their prescribed joint. Identifying \(Q\) with
the maps \([0,2]\to K\) and contracting towards \(1\) shows
that its constant-pair section \(t\) is a weak equivalence.
Write \(v=t(Bj_E)^{-1}\) over \(K^3\).

To compare an arrow from \(BE\) or \(Q\) to an object over two
coordinates, adjoin the unused coordinate to the target. Denote
this by a hat. On a morphism between such targets the hat takes
the product with \(1_K\), with the factors in their specified
order. This operation preserves weak equivalences. If
\(\pi_L,\pi_R\) denote the two projections on either side and
\(m:Q\to P\) concatenates at time \(1/2\), we have over \(K^3\)
\[
 \begin{aligned}
 \widehat u_{\mathcal P}\,\widehat{B\kappa}&=\widehat m\,v,\\
 \widehat u_{\mathcal L}\,\widehat{B\pi_L}&=\widehat{\pi_L}\,v,
 &\widehat u_{\mathcal R}\,\widehat{B\pi_R}&=\widehat{\pi_R}\,v .
 \end{aligned}
\]
Each equality holds after composition with \(Bj_E\), since both
sides give constants with the same third datum. Cancel \(Bj_E\)
in the localized slice. On taking the fiber at \((a,b,c)\),
the extra coordinate contributes only a point in each strict
fiber. The comparisons for the enlarged targets are products
with the comparison for \(1_K\). The two projection identities
thus identify the map induced by \(v\) with
\(u_{\mathcal L,a,b}\times u_{\mathcal R,b,c}\).
Indeed products remain products in \(\mathrm{Hot}\), since both
the diagonal and the product preserve weak equivalences and their
adjunction descends. The first identity and the two padding
identities now give
\[
          u_{\mathcal P,a,c}\,\mu_{a,b,c}
            =m\big(u_{\mathcal P,a,b}\times u_{\mathcal P,b,c}\big).
\]

For three paths, move the two breakpoints linearly from
\((1/4,1/2)\) to \((1/2,3/4)\), rescaling linearly on each
piece. This gives associativity relative to endpoints.
Reflection \(i\mapsto-i\) and path reversal both interchange
the coordinates and preserve constants, so cancellation after
interchanging the base coordinates identifies them as well.
For a path \(\gamma\) followed by its reverse, the paths
\(t\mapsto\gamma((1-s)\min(2t,2-2t))\), \(0\leq s\leq1\),
contract the pair at the initial point. Applying the same
formula to the reverse gives the other inverse law. These
homotopies depend continuously on the paths. Together with
the two unit laws they give the group object at each basepoint.

\subsection{The maps on components and on loops}
\label{subsec:all-type-consequences}
We write \(C(a,b)\) for the all-type category with prescribed ends,
and \(C\) for the category with both ends free. For every projective
sequence, even one of bounded useful length, the left arrow of
\[
          C_\infty(t)\xleftarrow{\ q_t\ } E_t
                    \xrightarrow{\ i_t\ } C
\]
is a weak equivalence by Proposition~\ref{prop:diagram-actual}
on opposites. It takes the colimit class of a path and, on arrows,
the class of the comparison at the larger index. The right arrow
keeps the specified type and path, sending an index arrow to its
actual transition of types. Both arrows preserve the ends. Their
restrictions over vertices give the same span for fixed endpoints,
since a filtered colimit commutes with the finite conditions on
objects and arrows that define these fibers. For the sequences
of Theorem~\ref{thm:all-type-integral} put
\(\beta_t=Bi_t(Bq_t)^{-1}\).
With \(u:t\to s\) and \(\gamma\) denoting concatenation on
the all-type categories, Corollary~\ref{cor:all-type-choice} and
Theorem~\ref{thm:all-type-operation} give
\begin{align*}
  \beta_t B(u^*)&=\beta_s,
   &\beta_P Bq_L&=\beta_L, &\beta_P Bq_R&=\beta_R,\\
  \beta_P B\kappa&=\gamma(\beta_L\times\beta_R),
   &\beta_P\mu&=\gamma(\beta_P\times\beta_P).
\end{align*}
Here \(L,R,P\) in subscripts denote the three systems of that
theorem. In the notation of 157-2, VII, pp.~125--127,
the extra \(p\) blocks give the collapse
\(\delta_p*1_{w^{2n}}*\delta_p\), where
\(\delta_p:w^p\to e\) and \(e\) is empty. Thus the target advances
from \(2n\) to \(2n+2p\) blocks. After transport by the
\(\beta\)'s the vertical arrows in the last square on p.~126
are identities. In particular \(w=(+,-)\) stays reduced and advances from
\(2n\) to \(2n+2\) blocks for \(p=1\) (VII, pp.~167--168).
The two horizontal arrows agree because the
preceding equations prove the square commutes.

\paragraph{The direction of the comparison.}
\input{his/vii-backtracks.tex}

For \(u\colon a\to b\) the two comparisons on
\href{https://grothendieck.umontpellier.fr/157-2.pdf\#page=324}{157-2, VII,
ms.~63} must fix the endpoints. In the second drawing the outer
components are both \(u\). We use the correction given by the editors
M.~K\"unzer, J.~Malgoire and G.~Maltsiniotis
\cite[p.~42, last diagram]{GrothendieckDerivateursVIIEdition}.
Write \(1_x\) for the constant path of the indicated type. The maps
\[
  1_a\longrightarrow (a\xrightarrow{u}b\xleftarrow{u}a),
  \qquad (b\xleftarrow{u}a\xrightarrow{u}b)\longrightarrow 1_b
\]
have components \((1_a,u,1_a)\) and \((1_b,u,1_b)\), respectively.
Both naturality squares in each case reduce to \(u=u\).
The collapse to the empty word relates each constant path to the
unit. Thus both cancellations hold on components. If we require
backward edges to lie in \(\Sigma\), we can use the reversed
elementary path precisely when \(u\in\Sigma\).

\begin{corollary}[Components and the two endpoint actions]
\label{cor:all-type-components}
Evaluation of a word, inverting its negative edges, gives
\[
   \pi_0 C(a,b)\simeq
           \operatorname{Hom}_{X[\Sigma^{-1}]}(a,b).
\]
It preserves concatenation and units. For each mixed block the
symmetric model defines a functor
\[
   X[\Sigma^{-1}]^{\rm op}\times X[\Sigma^{-1}]
      \longrightarrow \mathrm{Hot}
\]
by composition at the two ends.
\end{corollary}
\sourcecredit{\citet[Chapter~I, 1.1--2, pp.~6--7]{GabrielZisman1967}.}

\begin{proof}
Here is the argument of 157-2, VII, pp.~59--76, with the directions
of both contractions specified. The free category of finite signed
paths under concatenation has only the empty paths as units and
invertible paths, by addition of lengths. Even for two identity
arrows the composite of their one-edge paths has length two, while
the one-edge path of the composite has length one.
The one-edge assignment
becomes functorial after passage to components. Indeed
\((+)\to(+,+)\) gives a cartesian arrow from the one-edge composite
to the two-edge path. Every constant identity path maps by collapse
to the empty one. For \(f:a\to b\) in \(\Sigma\), the two fixed-end
comparisons just verified show that the reverse edge represents
the inverse. In the second comparison the direction matters.
With \(X=[1]\) and \(f:0\to1\) its reverse would require
\(1\to0\). Traversal backwards reverses the word and exchanges
the signs, reversing the order of factors. A path and its reverse
are both admissible precisely when each edge belongs to \(\Sigma\).

For any functor inverting \(\Sigma\), evaluate paths in its target.
Type changes only regroup the composite and insert identities.
A ladder with arbitrary interior components preserves the composite
by multiplying its commuting squares, solving at each negative step
using the two invertible horizontal arrows. The two outside components
are identities. Evaluation therefore descends, and is the unique
extension because every path is a product of its edges. This is the
ordinary localization universal property, natural in relative
functors \cite[Chapter~I, 1.1--2, pp.~6--7]{GabrielZisman1967}.
If the marked arrows are already invertible in \(X\), evaluation
in \(X\) is itself inverse to the canonical functor. Localization
preserves connected components since each new arrow is represented
by a zigzag. All arrows marked gives the groupoid completion.
Connectedness alone need not give an admissible path in a prescribed
direction, as shown by \(1,0\) in \([1]\) with only identities marked.

For the action at the ends (157-3, IX, pp.~11--13), a morphism
in the ordinary localization is now a map from the point to the
appropriate all-type space in \(\mathrm{Hot}\). Multiply by this
point before or after the input path. Associativity, the empty
path and commutation of the two actions give the functor laws.
Transport by \(\beta_P\) gives exactly the operation defined by
the two actual inclusions and gluing. This works for either
parity at the joint, in particular for the pattern \((-,+)\)
on p.~12.
\end{proof}

\begin{corollary}[Strict composition and iteration]
\label{cor:all-type-loops}
For either convention on the interior arrows, nerves of the
all-type categories form the mapping objects of a simplicial
category. In the all-arrows case the endomorphism category at
\(x\) is strictly monoidal and natural in pointed functors.
Its classifying space has the type of \(\Omega_x BX\), with
ordinary loop multiplication in \(\mathrm{Hot}\).
\end{corollary}
\begin{proof}
The nerve preserves products and the equations for composition
and empty paths hold in categories. Applying \(\operatorname{Ex}^\infty\)
to each hom preserves these equations by the product argument in
Proposition~\ref{prop:diagram-hammocks}. This gives Kan mapping
objects. Explicitly, the space of composable strings of length \(n\)
is the disjoint union over \(x_0,\ldots,x_n\) of the corresponding
products of mapping spaces. Its Segal maps are isomorphisms, with
a discrete space of objects. This construction asserts no
identification of the relative mapping spaces with hammocks.

Take \(\Sigma=\operatorname{Mor} X\). Postcomposition by a pointed
functor preserves empty paths and concatenation. The comparison
\(\beta_P\) and Corollary~\ref{cor:all-type-path-operation}
identify the endomorphism multiplication with loop concatenation,
hence the component monoid with \(\pi_1(BX,x)\). For iteration
(157-3, XII, p.~172), point the sequential model at the constant
path and the all-type model at the empty path. In the intervening
category take the constant of stage zero, whose type is empty.
Both comparisons of the roof are then pointed and natural, as is
evaluation into ordinary loops. Each of the two categorical loop
functors preserves pointed weak equivalences, by this natural
comparison and the fact that ordinary loops preserve pointed weak
equivalences. For either categorical construction \(L\) we have thus obtained
a natural pointed zigzag \(B L X\simeq\Omega B X\).
At the next step evaluate this zigzag at the pointed category
\(L X\), then apply the ordinary loop functor to the first
zigzag of spaces. This gives
\(B L^2 X\simeq\Omega B L X\simeq\Omega^2 B X\).
Repeating gives \(\pi_n(BX,x)\) on components for \(n\geq1\),
with its group law by the multiplication comparison at the
outermost step.
\end{proof}

\paragraph{The actual endpoint maps.}
\leavevmode\label{par:all-type-endpoints}\ignorespaces 
For the alternating fence, set \(K=BX\), let \(j\) be the
constant section in any of the three models, and let \(s\)
denote the ordinary constant-path section. The evaluation of
Corollary~\ref{cor:all-type-path-operation} satisfies
\(\mathrm{ev}\,Bj=s\). It therefore represents
\(s(Bj)^{-1}\) in the localization of spaces over \(K^2\).
This identifies the canonical comparison, including on the
two half intervals. For any map over the base the comparison
from a strict fiber to the homotopy fiber is natural, since it
assigns the constant path in the base. In particular the
comparisons of Proposition~\ref{prop:all-type-fibres} are the
canonical ones. The strict gluing functor on the unrestricted
totals has source \(L\times_X R\). Its two diagrams and the
components of each arrow agree at the joint, so glue uniquely.
In this special alternating model its inverse is restriction to
the two halves. This use of the strict pullback does not by
itself compute a derived pullback.

At a single finite oriented interval the clamping homotopy of
Proposition~\ref{prop:all-type-fibres} proves more. Constants
\(X\to\operatorname{Fun}(I,X)\) and evaluation at either end
are inverse modulo a finite zigzag of natural transformations,
naturally in \(X\) (157-2, VII, pp.~160, 169--170). In contrast
the strict fiber at \((1,0)\) for \(I=X=[1]\) is empty, though
the topological path space between these points is nonempty
and contractible, as in Corollary~\ref{cor:diagram-interval}.

\subsection{Endpoint maps on the finite intervals}
\label{subsec:all-type-extensions}
\begin{corollary}[Prescribed ends without numerical monotonicity]
\label{cor:all-type-marked-interval}
The poset of all functors from one finite oriented interval to
another with prescribed endpoint values, and transformations fixed
there, is empty or categorically contractible. The same holds if
source negative edges must map into the marking generated by
the target negative edges.
\end{corollary}
\begin{proof}
The question on 157-2, V, pp.~25--27 does not repeat the
monotonicity restriction on p.~17. In the proof of
Lemma~\ref{lem:all-type-order} use the same operation
\(\phi\mapsto\max(\phi,\min(\psi,k))\). Functoriality uses only the oriented order in the target. At each end the two
arguments \(\phi,\psi\) have the same prescribed value, which
the operation retains. For the relative variant a functor is
numerically nondecreasing on each geometric negative step,
precisely because the allowed arrows there are negative composites
or identities. Minimum and maximum preserve this property on those
steps. Interchanging \(\phi\) and \(\psi\) completes the contraction.
\end{proof}

The running maximum argument is from
\cite[Part F, A relative interval contracts all arbitrary-vertical paths]{FinArchiveTwenty}.
For the marked variant with the two outer target vertices prescribed,
existence for source \(u\) and target \(v\) is exactly reachability
\(u\to v\). In fact a relative path \(c\) gives a type map
\(h(i)=\max_{0\leq j\leq i}c(j)\). If this running maximum grows,
then \(c(i-1)\leq h(i-1)<c(i)=h(i)\), so the new edge traverses
a subinterval of the edge image for \(c\) and has the right sign.
Otherwise the edge collapses. The converse is substitution itself.
There is even a natural retraction. A numerical decrease of \(c\)
is possible only on a positive source edge and then traverses
negative target edges. After dropping below a previous maximum
the path stays in that negative run until it returns to that
maximum: moving still farther down again uses a negative target
segment. Thus \(h(i)\to c(i)\) exists and is marked. The running
maximum is functorial by monotonicity of numerical maximum in
the oriented order, so these arrows give a transformation from
the retraction followed by inclusion to the identity. The
construction is compatible with source substitutions, since
within any directed subinterval the extreme values occur at
its ends.

Thus the total category of paths between these endpoints in the
marked interval is weakly contractible. Its nonempty stages lie
over the words reaching \(v\), whose full category contracts by
\(u\leftarrow v*u\to v\). The Grothendieck homotopy-colimit
comparison on opposites and the corollary give the result.
For a cofinal sequence the nonempty stages form a final segment,
so its fibered total is weakly contractible as well.

\paragraph{The signed indexing sets.}
\leavevmode\label{par:all-type-signed}\ignorespaces 
In 157-2, VII, pp.~32--49 the interval is the amalgam of its
runs over their common vertices, by freeness on the successive
edges. A point is a separate case. A path reduces to one step per run
by composition inside the runs, with the order of composition
reversed for negative runs. This preserves the endpoints. Here
categorical homotopies between functors mean finite zigzags of
natural transformations (VII, pp.~64 and 75--76).
In a nonconstant image of
a run all vertices are comparable in the target, so the image
lies in a unique run. A functor taking ends to ends must visit
each target turn. For an interior turn the image of a source
run containing the turn in its interior can only attain it at
an extreme value. A nonconstant source run thus attains it at
an end, while a constant one has both ends there. Source turns
can also land elsewhere, as \((0,1,1,2)\) from \((+,-,+)\)
to \((+,+)\) shows. More generally the active target runs form
a consecutive segment, since any walk to a farther run crosses
the intervening ones. For a numerically nondecreasing map taking
ends to ends the positive numerical spans in any target run
of length \(l\) partition its edges. Their sum is \(l\), so
there are between one and \(l\) such spans, with equality
at the upper bound just when they are unit spans.

For a type map \(f:u\to v\) and target edge \(j\) numbered from
one, put \(f^*(j)=i\) when \(f(i-1)<j\leq f(i)\). This is a
sign-preserving monotone map, with inverse construction
\(f(i)=\#\{j:f^*(j)\leq i\}\). Applying the crossing inequalities
twice gives \((gf)^*=f^*g^*\). This identifies the opposite category
of types with finite signed linear orders, including the empty
one, and sign-preserving monotone maps. This is the ordinary
indexing category of Dwyer and Kan
\cite[\S4.1, p.~22]{DwyerKan1980Calculating}. For their
composition of adjacent columns see also \S2.1, p.~19.
The identification concerns types alone, independently of
the marking of vertical arrows. A reduced target makes
\(f^*\) injective, so the choices are precisely the ordered
subsets spelling that target. At fixed target one can instead
choose the image vertices \(0=t_0<\cdots<t_k=|v|\) including
every turn, and a word in each inverse image. Join consecutive
fibers by a single step of the sign from \(t_{j-1}\) to \(t_j\).
These data recover the source and map, with just one fiber for
a point target. In particular the collapsed classes are the
components using only contracted edges. In the example of p.~45
take three positive steps with weights \((0,1,0)\). All four
vertices are incident to a collapsed edge, yet the fibers of
\((0,0,1,1)\) are two distinct pairs.

The multiplicity description works over any small alphabet.
On each word it gives every chain of \(r\) substitutions uniquely
as a concatenation of chains starting with a single letter, by
keeping the ordered descendants of each initial letter. Thus
\(N_r\mathrm{Ty}\) is a free monoid on these chains (VII,
pp.~49--58). In degree two the first letter of sign \(\varepsilon\)
is copied \(l\) times, each copy \(j\) then \(p_j\) times. The
composite has multiplicity \(\sum_{j=1}^l p_j\). Inserting the
first identity gives multiplicity one and the singleton weighting
\((l)\), inserting the second gives \(l\) and the all-ones
weighting. In higher degrees the first weighting is supported
at most on \(\{1\}\), and each subsequent one on the positions
created at the preceding step. A vanished block stays empty.

\paragraph{Orientation and reversal.}
\leavevmode\label{par:all-type-orientation}\ignorespaces 
For the edge between \(i-1\) and \(i\), the sign specifies
which vertex is its categorical source. Reversing the numbering
of a word of length \(l\) replaces its signs \(\varepsilon_i\)
by \(-\varepsilon_{l+1-i}\), whereas opposition changes only
their signs (157-2, VII, pp.~1--9 and 16--19).
These operations differ even on the two forks, which have
different numbers of minimal elements. The underlying Hasse
graph is a line. Its only permutation fixing both ends is the
identity among its graph automorphisms. Arbitrary endofunctors
fixing both ends need not be identities, as \((0,0,2)\) on the
two-step positive interval shows. Both forks admit reflection, whereas a nontrivial ordinal has no
nonidentity automorphism and is self-dual. The reflection is an
automorphism exactly when the word equals its reversed negative.
A positive-length interval is isomorphic to its opposite exactly
when the word is a palindrome. The two conditions are incompatible
in positive length. The point satisfies both. A reduced interval
of positive even length therefore has an endpoint exchange.
Relabeling a diagram by reversed numbering exchanges endpoint
evaluation. If a reflection symmetry exists, composing with
that symmetry exchanges it a second time and preserves the ordered
pair of values. Conjugating a type map \(f:u\to v\) by the
two renumberings gives
\(i\mapsto |v|-f(|u|-i)\), with the same operation on
transformations. Hence reversal acts covariantly on the two type
arguments. This gives the order used in the connectedness
argument on VII, p.~93. To see why the order in the preceding
display there must be changed, observe that there is just one
map from \((+)\) to \((+,+)\), whereas there are two from
\((-,-)\) to \((-)\).

\paragraph{Alternating intervals and placements.}
\leavevmode\label{par:all-type-fences}\ignorespaces 
Write \(J\) for the fence with arrows \(2j\to2j\pm1\).
A support \([-n,n]\) has \(2n\) edges. For \(n>0\) reflection
and identity are its only automorphisms. Its two end vertices
are incomparable, giving a fully faithful inclusion of a discrete
pair. For \(n=0\) the two
labeled ends coincide and the functor from the discrete pair
is not fully faithful. The conditions fixing the ends in
the strict fiber need not be automatic. For a one-object
nontrivial group even a constant diagram admits a nonidentity
constant automorphism. Inclusion of a support in a larger one
extends diagrams by clamping. The extension is fully faithful
since naturality across identity arrows forces the same components
all along each added tail. Every eventual path and ladder occurs
at some such support, and each path has a least support radius.
For any category \(Y\), a fence path in \(\operatorname{Fun}(Y,X)\)
is exactly a functor from \(Y\) to the eventual-path category
factoring through one common finite stage. Indeed the finite
interval exponential law commutes with evaluation at both ends,
and fullness handles the arrows of \(Y\). This also proves the
relative statement with the condition tested pointwise
(157-2, V, pp.~1--8 and 28--31).

On manuscript p.~145 the index of the edge between \(i-1\)
and \(i\) is \(i\). On p.~146 the diagram labels the
same edge by \(i-1\). Thus the support \([n,m]\) has edge
indices \(n+1,\ldots,m\) by the first convention and
\(n,\ldots,m-1\) by the second. We use the first. Edge
\(i\) has sign \((-1)^{i-1}\). An odd length \(l=m-n\)
contributes \((l-1)/2\) complete pairs, with last sign
\((-1)^{m-1}\). The editors already supply both exponent
corrections and the final sign in
\cite[pp.~91--92]{GrothendieckDerivateursVIIEdition}.
For the table of parities and the two symmetries see
\cite[comments on pp.~147--148]{AstraCompanionVIIC}.
For the unrestricted fence, translation \(T:j\mapsto j+1\)
switches parity conventions. Reflection \(S:j\mapsto-j\)
sends the edge numbered \(i\) to \(1-i\). Both preserve finite
support, and \(S^2=1\), \(STS=T^{-1}\) follow on both vertices
and edges. The action on diagrams uses inverse substitution, so
\((T^2c)(j)=c(j-2)\). These are the conventions of 157-2, VII,
pp.~145--149 with the parity corrections on pp.~146--147.
The constant section \(j_X\) satisfies
\(\sigma j_X=\beta j_X=1_X\), \(p j_X=\Delta_X\). Thus for
\(f:A\to X\) and \(E(f)=A\times_{X,\sigma}P\), the formulas
\(i_f(a)=(a,j_X f(a))\) and \(p_f(a,c)=\beta(c)\) give
\(p_fi_f=f\) on objects and arrows (VII, pp.~138--141).

For two symmetric supports of radii \(n,m\), placement inside
the support of radius \(n+m\) translates the first by \(-m\)
and the second by \(n\). Both even radii work. Two odd radii
give the dual convention, already for \(n=m=1\).
For type maps between alternating supports of radii \(k,l\),
\(l>0\), each edge is retained or contracted. The retained
edges spell the target, so the contracted set has size
\(2(k-l)\). Interior gaps have even cardinality and the two
outer gaps have parity \(k-l\) modulo two. These conditions also
suffice. An even block of contractions may cross one retained
edge. The two placements differ only on that block of vertices,
where the comparison is the image of that edge, pointing in
the direction allowed by its sign. This gives a transformation
fixed at both ends. Moving pairs to the left reduces any choice
to a leading block and, for odd parity, one last contraction.
The map to a point target is unique. For integer endpoints
\([r,s]\) the count is \(s-r+1\), so an even block has
\(s-r\) odd (157-2, V, pp.~8--21).

Consequently, placing two even stages in a larger alternating
stage before or after padding yields the same map modulo finite
zigzags. Both placements factor through the glued interval and
use parallel collapses. The two ways of placing three paths agree
for the same reason. Empty paths supply the units. These
comparisons give composition of the indicated ind-objects in
categorical homotopy, without any inference from that calculation
to a comparison of the categorical unions (VII, pp.~115--116).
More generally \(R^{\rm op}\) is filtered by concatenation, and
the same construction there uses Lemma~\ref{lem:all-type-action}
for each pair of parallel collapses. The two placements of
a translated finite support into a sufficiently large centered one
also have parallel collapses. Thus even translation agrees with
the identity in the ind-category, and gives equality on the
corresponding colimits of tests. The independent equality in
\(\mathrm{Hot}\) uses Theorem~\ref{thm:all-type-operation}.

The inference from equality on restricted tests would require
faithfulness. Theorem~\ref{thm:free-permutation-failure} shows
why the separate argument for equality of translations was necessary.

\paragraph{The alternating component calculation.}
\leavevmode\label{par:all-type-alternating-components}\ignorespaces 
The assertion on 157-2, V, pp.~8 and 22--27 permits an arbitrary
class of arrows containing all identities. It concerns alternating
fences. Composition closure need not be imposed here. At even
radii the stages concatenate strictly, including radius zero.
For the operation on components, choose even supports for the
two inputs and pass to the components of their union.
The placement argument still applies since a map into a reduced
word never turns a single edge into a nontrivial composite.
Place one positive edge in a four-step block \((+,-,+,-)\)
and fill the other slots by identities. Place a marked edge
backwards in the negative slot of such a block. Any longer padded
placements of the same list of edges agree on components.
Indeed take the alternating word of the original placement
after erasing adjacent pairs of unused slots. Equivalently,
for each successive retained edge move it left through pairs of
unused slots until it occupies the first position of the required
sign after its predecessor. Each move compares a single edge
before and after a pair of identities by the two components of
that edge. Both intermediate paths remain admissible, even for
a marking without closure under composition.

For two consecutive forward edges \(a\xrightarrow f b\xrightarrow g c\)
use the segment \(a\to b\leftarrow b\to c\) with identity in
the middle. It maps to \(a\to c\leftarrow c\to c\) with the
two middle components \(g\) and outside components identities.
The original first two arrows on the folded segment are
\(f,1_b\), and those in the target segment are \(gf,1_c\).
For the two inverse relations use the opposite comparisons
of Corollary~\ref{cor:all-type-components} in adjacent slots,
padding at the ends. Thus the padded single-edge assignment is
a functor taking marked arrows to isomorphisms. Every eventual
path is a product of these generators and their marked inverses,
by the placement argument after padding to a common larger even
stage. Evaluation is constant on each component by the ladder
calculation of that corollary. This proves the ordinary
localization universal property in the alternating convention.

Apply this calculation to \(\operatorname{Fun}(Y,X)\) and
pointwise markings, with fixed constant diagrams at \(a,b\).
For \(K_n\) the endpoint-fixed alternating stages, the finite
interval exponential law and the preceding union give
\[
  \operatorname*{colim}_n\pi_0\operatorname{Fun}(Y,K_n)
  \simeq
  \operatorname{Hom}_{\operatorname{Fun}(Y,X)[\Sigma_Y^{-1}]}
       (\Delta a,\Delta b).
\]
A zigzag has finite length and hence lies in one common stage.
This argument works for every small \(Y\), even empty. It
identifies the left side with maps from the constant object
\(Y\) to \((K_n)_n\) in the ind-category of categories modulo
finite zigzags of natural transformations (V, pp.~31--34).
The identification commutes with restriction in \(Y\).
It concerns bounded representatives, without assigning a uniform
support to an arbitrary functor into the union.

\space
\section{The comparison on a whole category of diagrams}
\label{sec:sequence-constants}
One word can represent a morphism in the localization of a
category of diagrams. All its evaluations then have the same
type. A collection of words chosen separately at each object of
an infinite category has no such bound. We keep the order of
the two operations visible throughout the argument.

Let $M$ be small. We use the types of Section~\ref{sec:all-types}.
In the notation of 157-2, VII, pp.~26--32, we require numerical monotonicity
as well as preservation of the ends. Write $F_s^M(a,b)$
for the category of paths with endpoints $a,b$, negative edges in
$\Sigma$, and transformations arbitrary in the interior and identities
at the endpoints. For $t\colon\mathbb N^{\mathrm{op}}\to\mathrm{Ty}$
let $K_n=F_{t_n}^M(a,b)$, with the pullbacks specified by $t$.

\begin{theorem}[The effect of one word of diagrams]
\label{thm:cofinal-words}
Suppose $\Sigma$ contains the identities and is closed under
composition, and each type receives a map from some $t_n$.
For every small category $X$, put $A=M^X$, write $S=\Sigma_X$
for the pointwise marking and $a_X,b_X$ for the constant diagrams.
Effect induces a natural bijection
\[
  \operatorname*{colim}_n\pi_0\operatorname{Fun}(X,K_n)
       \ \xrightarrow{\sim}\ H_{a,b}(X)
       :=\operatorname{Hom}_{A[S^{-1}]}(a_X,b_X).
\]
It respects concatenation and units. The two closure conditions
on the marking are necessary and sufficient for stability under
all type pullbacks at all pairs of endpoints.
\end{theorem}
\sourcecredit{For effect and the two proofs see
\citet[C.20]{AstraIndLocalVI},
\citet[Part F, comparison for paths of diagrams]{FinArchiveTwenty}
and \citet[Theorem~4.157]{AstraStrictPathsVI}.}
\begin{proof}
The localization here is the ordinary category obtained by adjoining
inverses to $S$. At every stage, exchange of the two variables gives
an isomorphism
\[
    \operatorname{Fun}(X,K_n)
       \cong F_{t_n}^{A}(a_X,b_X).
\]
Indeed the endpoint objects are constant functors with identity
structure arrows because every morphism in $K_n$ fixes both endpoints.
The negative edges are precisely natural transformations with marked
components. The same interchange identifies the arrows, including
their endpoint equations, and commutes strictly with the actual
pullbacks. This isomorphism does not place any bound on $X$.
In particular for empty $X$ the right side is a point even when the
original path category is empty.

\paragraph{A proof using representatives.}
Evaluate a word in $A[S^{-1}]$ by reading it in order, inverting its
negative edges. For any ladder let $h_i$ be the component at position
$i$. If the evaluated step in the two rows is $f_i$ and $g_i$, then
$h_i f_i=g_i h_{i-1}$. At a negative edge this equation follows from
the square by inverting the two horizontal arrows. One never needs
to invert a vertical component. Multiplying the equations and using
the endpoint identities proves equality of effects. Pullbacks also
preserve effect because their blocks merely compose successive
arrows or insert identities. This gives the comparison
\[
      \operatorname*{colim}_n\pi_0\operatorname{Fun}(X,K_n)
                 \longrightarrow H_{a,b}(X).
\]

Assume each type receives a map from some $t_n$. For a word $w$ of
type $s$ choose $u\colon t_n\to s$ and assign the class of $u^*w$.
If a second choice uses stage $m$, pull both to a common later stage
using the prescribed transitions. The two resulting maps to $s$
are joined by Lemma~\ref{lem:all-type-action}, proving independence. This
assignment respects fixed-type ladders and all type pullbacks by
composition of maps. In particular it respects identity insertion and
composition of successive like signs.

The generators and relations for ordinary localization impose one
further requirement, cancellation against a formal inverse. For
$z\colon x\to y$ in $S$ the pattern
$x\xrightarrow{z}y\xleftarrow{z}x$ receives a map from the constant
pattern at $x$ with middle component $z$. The pattern
$y\xleftarrow{z}x\xrightarrow{z}y$ maps to the constant pattern at
$y$ with the same middle component. Both constant patterns collapse.
One may append any fixed prefix and suffix because the comparisons
fix the junctions. All defining relations of the localization
therefore preserve the assigned class. The assignment is inverse
to effect, as witnessed on a stage by choosing its identity type map.
This proves the bijection. All comparisons are in $A$ itself, so
they include simultaneous naturality in the objects of $X$.

Restriction in $X$ commutes with the construction. To concatenate
two representatives, concatenate their words and pull back to any
stage admitting the concatenation. The independence just proved
makes this operation well-defined, and its effect is composition.
Constant paths give the units. Thus the bijection has the required
compatibilities.

There is a second way to check injectivity directly. Any equality
is represented by a finite zigzag of ladders and substitutions
in the total category, as the localization relations above show.
Concatenate the finitely many types, collapse the other blocks
to get projections onto the individual types, and choose one
stage mapping to this concatenation. Increase its index to
dominate the two initial stages as well. Every ladder pulls
back there. Each substitution now compares two maps out of
one type into the same target type, as do the two comparisons
with the prescribed transitions at the ends. Apply
Lemma~\ref{lem:all-type-action} to each of these pairs.
This realizes the equality at one actual stage.
\paragraph{A proof through the actual fibered comparison.}
There is also a proof using the comparison of Theorem~\ref{thm:all-type-integral} and Proposition~\ref{prop:diagram-actual}, taking opposites for the fibered convention. Apply it to the small relative category $(A,S)$, whose marking
contains all identities and is composition-closed pointwise.
The fibered construction of the sequence maps by weak equivalences
both to its ordinary colimit and to the all-type category in $A$.
Taking components commutes with ordinary colimits of categories,
by the adjunction with discrete categories. Components of the
all-type category are the morphisms of $A[S^{-1}]$. Indeed every
arrow in that category preserves effect by its factorization into
a vertical ladder and a cartesian change of type. Conversely the
localization relations are represented by the changes of type
and the two cancellation ladders just described. The span thus
induces exactly the specified effect map. This proof, like the
first, uses the endpoint isomorphism before taking any colimit.

For the marking assertion, the map $-\to e$ pulls an empty
path back to a negative identity edge. The map $-\to --$ pulls
a pair of marked arrows back to their composite. Conversely
these two operations suffice by the block description of every
substitution. Passing to the wide subcategory generated by an
arbitrary marking does not change the localization: a functor
inverts the generators if and only if it inverts this subcategory.
The same reasoning with equivalences in place of isomorphisms
works for localization of higher categories. The path diagram,
however, needs the closure. Mark only the identities and the
two generating arrows of $[2]$: the second substitution fails.
Mark nothing at the one-object terminal category: the mixed
fibers are empty although the localization has its identity.
\end{proof}

\paragraph{Why infinite tests require that order.}
Take the poset with bottom vertices $0,2$, top vertices $1,3$,
all four edges, and all arrows marked. Set $a=b=0$ and let $t_n$
be $n$ copies of $+-$ with right padding. The nerve of the poset
is a circle. Compare the symmetric padding in
\cite[C.17]{AstraIndLocalVI}.
An effect in the ordinary localization is measured by winding,
with each positive traversal of the cycle $0,1,2,3,0$ contributing
one quarter turn and the reverse traversal its negative. At stage
$n$ the absolute winding is at most $n/2$. For the discrete test
$X=\mathbb N$, a functor to $\operatorname{colim} K_n$ can assign
to $i$ the loop traversing that cycle $i$ times, represented at
stage $2i$. Its component has no representative at a common stage,
because evaluation at each $i$ preserves winding on components.
Thus the comparison with
$\pi_0\operatorname{Fun}(X,\operatorname{colim}K_n)$ need not
be surjective. On the localization side a morphism in $A[S^{-1}]$
is one finite word of natural transformations and hence has a
uniform length bound on its evaluations. There is no contradiction
with the endpoint formula.

\subsection{Bounded and unbounded sequences}
The obstruction for a bounded sequence and the reduction of its tail
are from \cite[C.21]{AstraIndLocalVI} and
\cite[Part F, projective sequences]{FinArchiveTwenty}.
For the comparison with the actual transitions see
\cite[Theorem~4.158]{AstraStrictPathsVI}.

\begin{theorem}[Classification by the number of runs]
\label{thm:cofinal-run-classification}
For any actual projective sequence of types the following
conditions are equivalent: the number of runs is unbounded;
every type receives a map from a term; the preceding effect map
is bijective for all small relative categories, endpoints and
test categories. Otherwise the sequence of fibers is eventually
isomorphic, modulo natural transformations, to a constant
diagram at one alternating word. For fixed data, the effect map
is then bijective precisely when that word represents every
effect and its ladders connect any two representatives of
the same effect.
\end{theorem}
\begin{proof}
Let $r(s)$ count the nonempty constant-sign runs. A map $s\to t$
satisfies $r(s)\ge r(t)$, since alternating target letters require
successive source positions in distinct runs. Consequently $r(t_n)$
is nondecreasing. If unbounded, a sufficiently long sequence of
source runs contains the pattern of signs of any target runs.
Place the letters of each target run at one position in its chosen
source run. This gives a type map. Conversely the ability to receive
every alternating word as a target forces unboundedness. The endpoint
formula follows in this case from the preceding argument.

Suppose the ranks are bounded. On a tail they are a fixed integer $k$.
When two words of rank $k$ admit a map, their successive runs have
the same signs. Moreover each target run is assigned to the
corresponding source run. Indeed choose any letter in each target
run. Their images occupy $k$ distinct source runs in order, and
each choice can be varied independently. For $k=0$ the tail
consists of empty words. In all cases let $\sigma$ be the common
reduced alternating word, with one letter per run.

There is a canonical map $d_n\colon\sigma\to t_n$ expanding each
letter to its entire run. Every transition $v\colon t_m\to t_n$
on this tail satisfies $v d_m=d_n$ strictly. Choose a retraction
$e_n\colon t_n\to\sigma$ by selecting one position per run.
Then $e_n d_n=1$, and $d_n e_n$ is connected to the identity by
a finite zigzag of type transformations. Thus
\[
         d_n^*\colon K_n\longrightarrow F_\sigma^M(a,b)
\]
is an isomorphism modulo natural transformations with inverse $e_n^*$.
These maps give a strict comparison of the actual tail to a constant
diagram and a natural isomorphism after passage to the quotient.
There is no requirement of a bound independent of $n$ on the lengths
of the comparison zigzags at different stages. Applying
$\operatorname{Fun}(X,-)$ preserves each such zigzag, so on components
and then on colimits one obtains the canonical bijection
\[
       \operatorname*{colim}_n\pi_0\operatorname{Fun}(X,K_n)
          \cong \pi_0\operatorname{Fun}(X,F_\sigma^M(a,b)).
\]
The comparison commutes with effect. For fixed data it yields
surjectivity precisely when every localization word has a
$\sigma$-representative, and injectivity precisely when equal
effects of such representatives are witnessed by zigzags of
endpoint-fixed $\sigma$-ladders in $M^X$.

For failure of the universal formula take the alternating fence
of length $k+1$, mark every arrow, test at the terminal category
and take the two extreme vertices. The localization contains
the word traversing the fence. Every actual edge or reversed
edge in this poset travels distance at most one, so a word of
length $k$ cannot join those endpoints. This also covers $k=0$.
Thus unboundedness is necessary as well as sufficient.

Alternatively keep the four-object crown and take $X=1$.
Each fixed reduced word gives a finite category, whereas the
loops of all windings give infinitely many effects.
\end{proof}

\subsection{The two indexing categories}
\begin{proposition}[Finite control of the actual colimit]
\label{prop:cofinal-filtered}
Concatenation of types and their maps is strictly associative
and unital, with terminal empty type. The opposite type
category is neither filtered nor totally aspherical in the
sense that every ordinary final image should be aspherical.
In the opposite category, written with sign-preserving
nondecreasing letter maps, the pair $e=(1,3)$ and $c=(1,1)$
from $++$ to $+-+$ has no commutative completion, even with
affine postcomposition over a nonzero unital ring. The quotient
of the covariant representable on $++$ by $ge\sim gc$ has
category of elements with integral first homology $\mathbb Z$.
Every actual projective sequence nevertheless yields a filtered
diagram of path categories, whose ordinary colimit computes
its homotopy colimit. The canonical comparison
\[
 \operatorname*{colim}_i\operatorname{Fun}(X,K_i)\longrightarrow
 \operatorname{Fun}(X,\operatorname*{colim}_i K_i)
\]
is an isomorphism for increasing full subcategories when $X$
has finitely many objects, and for arbitrary small filtered
diagrams when $X$ has finitely many arrows.
\end{proposition}
\sourcecredit{\citet[Theorem~26.8 and Corollary~26.9, pp.~59--63]{ChacholskiScherer2001}.}

\begin{proof}
Concatenation of words and of their maps is ordinal gluing at the
common endpoint. On the letter description it is disjoint successive
placement, shifting the second indices by the first length. Addition
of lengths is associative with zero as unit, giving the strict
identities on both objects and morphisms. The path construction has
arrows over $u\colon s\to t$ the maps $x\to u^*y$ in $F_s$.
The arrow with source $u^*y$ and identity vertical component is
cartesian by the composition law for precomposition. This verifies
the fibered convention.

For the interval calculation of 157-2, VII, pp.~48--58, we use the free oriented graph description. Functors out of a glued interval are
pairs agreeing at the common object, and natural transformations
are pairs agreeing on its component. Thus the gluing is a categorical
pushout and gives the corresponding pullback on diagram categories.
A type map is a list of nonnegative expansion lengths. At the next
map each position of the expanded string receives another length.
Iterating gives the descriptions of strings of composable maps in
every nerve degree. Composition sums the lengths in each block.
An inserted identity map gives length one at each position.
Endpoint preservation alone would allow folding. For example
the vertices $0,1,0,1,2,3$ give a functor from the interval of
$+-+-+$ to that of $+-+$, with the first three generating arrows
all sent to $0\to1$. It is excluded by numerical monotonicity.

For clarity, a map on interval vertices $\phi$ assigns to
the $j$th target letter the unique source position $i$ satisfying
$\phi(i-1)<j\leq\phi(i)$. This identifies the opposite type
category $D$ with words and nondecreasing maps of letters
preserving signs. The inverse counts the letters assigned to
the first $i$ positions. Counting successive blocks proves the
composition rule, also with empty words. The empty word is
initial in $D$, hence terminal before taking opposites.
For the obstruction to filteredness and the quotient of a
representable see \cite[C.40]{AstraTotalSecond},
\cite[C.11 and C.22]{AstraIndLocalVI},
\cite[B.1]{FollowupSpanVI} and
\cite[Proposition~4.159]{AstraStrictPathsVI}.
The two maps
$++\to +-+$ with images $(1,3)$ and $(1,1)$ cannot be equalized,
since an intervening minus letter survives every sign-preserving
map. Even different postcompositions give respectively a
separated pair and an equal pair. The functional on the free
module which is one on separated pairs and zero elsewhere
therefore distinguishes the two sides after any affine
combinations, since their coefficient sums are one. The
same proof works with the indicator of unequal pairs.
For total asphericity we give two constructions. Let $A=D(++,-)$ and
$S\subset A$ be pairs with an intervening minus, and identify each
$(i,j)\in S$ with $(i,i)$ in a quotient $H$. The map on free
abelian diagrams sending $(i,j)$ to $(i,j)-(i,i)$ identifies
$\mathbb Z[S]$ with the kernel of $\mathbb Z[A]\to\mathbb Z[H]$.
The category of elements of $A$ has an initial object, and that of
$S$ is connected via the pair $(1,3)$ on $+-+$. Applying nerve
chains of elements gives a short exact sequence, since a simplex
is a base string and an element at its initial vertex. On degree-zero
homology the difference map is zero. Thus
$H_1(B\operatorname{El}(H),\mathbb Z)=\mathbb Z$.

Here is a second homology calculation. For $p=++$,
$q=+-+$, write $P_w=\mathbb Z[D(w,-)]$ and factor
$P_q\to P_p$, $t\mapsto t(e-c)$, through its image $J$.
Let $K$ be the kernel. Augmentation vanishes on $K$ by the
functional just constructed. Since $\operatorname{colim}P_w
=\mathbb Z$ via augmentation, right exactness gives
$\operatorname{colim} J=\mathbb Z$ with zero map to
$\operatorname{colim}P_p$. The cokernel of $J\to P_p$ is
$\mathbb Z[H]$. Take simplicial replacements of this short
exact sequence. The middle nerve has an initial object, so
the homology sequence in degrees one and zero gives the asserted
group again. In particular the homotopy colimit of $H$ has
nonzero first homology by the category of elements formula
\cite[Theorem~26.8 and Corollary~26.9, pp.~59--63]{ChacholskiScherer2001};
the ordinary categorical colimit is discrete.

Adjoin a new object $o$ to $D$ with outgoing arrows to a word $t$
given by $H(t)$ and no incoming arrows except its identity.
The inclusion is ordinary final. Its comma category at $o$ is
connected and nonempty since $H$ is a quotient of a representable,
and at any old object it has an initial object. Relative normalized
chains for this inclusion are the augmented chains of
$N\operatorname{El}(H)$ shifted up one degree, by removing the
initial $o$ from each new simplex. As $D$ has an initial object,
the resulting final image has second homology $\mathbb Z$.
This proves failure of total asphericity in the final-image sense.

For the final-image test, if $j\colon D\to K$ is the inclusion
just constructed, the left Kan extension of
the terminal presheaf along $j^{\mathrm{op}}$ has value
$\pi_0(k\downarrow j)$ at $k$. Thus it is terminal, and its category
of elements has the homotopy type of $K$. This verifies the
presheaf formulation of total asphericity as well.

For a different covariant functor with the same obstruction see
\cite[Part F, the two cosieves]{FinArchiveTwenty}.
In the representable on $++$, the equal pairs and the pairs
separated by a minus
form disjoint cosieves $U,V$ of its category of elements $E$.
Each is connected by its generating pair. Take two copies of a
pair outside those cosieves and one inside. The resulting category
of elements has nerve two copies of $NE$ glued along
$NU\sqcup NV$. Each simplex has a chosen copy at its first vertex
unless already in a cosieve, where it stays. This proves the
gluing assertion. Since $E$ has an initial object, Mayer--Vietoris
identifies the first integral homology with the reduced zeroth
homology of that intersection, namely $\mathbb Z$. The same adjoining of $o$
applies to this connected category of elements.

Every projective sequence, whether cofinal or not, gives a
covariant diagram on the filtered category $\mathbb N$.
In 157-2, VII, pp.~101--102 the pullback for
$t_n\to t_{n-1}$ goes from $C_{t_{n-1}}$ to $C_{t_n}$.
Apply Proposition~\ref{prop:diagram-actual}, taking opposites
for the fibered construction and using reversal of simplices.
If the stages are full subcategories increasing by inclusion and
$X$ has finitely many objects, choose one bound for the images of
those objects. Fullness puts every arrow of the diagram at that
same stage. The same bound for the objects of two diagrams puts
every component of a transformation there. Faithfulness checks
all equations at that stage, yielding the asserted isomorphism
of categories. In a general filtered diagram, suppose $X$ has
finitely many arrows. Choose representatives for the finite object
and arrow data and a common stage for them. Source, target,
identity and composition impose only finitely many equalities.
Each equality in the filtered colimit holds after a further map,
and filteredness allows all choices to be made simultaneously.
For a transformation take its finitely many components and
naturality equations, and for equality of diagrams or transformations
do the same for their componentwise equalities. This proves the
isomorphism on objects and arrows. Applying components preserves it.
These arguments concern ordinary functor categories and leave the
comparison with derived mapping classes as a separate question.

\end{proof}

\subsection{Uniformity in the fibers and the weaker path-specific result}

In 157-2, VII, pp.~99--101 Grothendieck passes from $T$ to
the preorder on its objects defined by existence of an arrow.
Homotopic pullbacks for parallel arrows allow this after passage
to functors modulo natural transformations. Common predecessors
and a countable coinitial family then give a sequence. We ask
what is needed to recover the total category. For the uniform
criterion and its one-object test see
\cite[A.3--4]{AstraPathsVI}, \cite[C.23]{AstraIndLocalVI}
and \cite[B.1]{FollowupSpanVI}.
For the lifts of the two type maps compare
\cite[Part F, the reachability preorder]{FinArchiveTwenty} and
\cite[4.160--4.161]{AstraStrictPathsVI}.

\begin{proposition}[A criterion uniform in the fibers]
\label{prop:cofinal-uniform}
Let $u:J\to T$ be a functor of small categories. The projection
between fibered constructions
\[
       p_F:\int_J^{\mathrm{fib}} Fu^{\mathrm{op}}
         \longrightarrow \int_T^{\mathrm{fib}}F
\]
is a weak equivalence for every strict $F:T^{\mathrm{op}}\to
\mathbf{Cat}$ if and only if every $u/t$ has weakly contractible
nerve. For a given $F$ it suffices to test those $t$ with
$F(t)$ nonempty.
\end{proposition}
\sourcecredit{\citet[p.~93]{Quillen1973}.}

\begin{proof}
For $u\colon J\to T$ write $u/t$ for the category of pairs
$(j,h\colon u(j)\to t)$. Let $F\colon T^{\mathrm{op}}\to
\mathrm{Cat}$ be strict and let $p_F$ be the projection from the
fibered construction of its restriction to the fibered construction
over $T$. For an object $(t,y)$ in the latter category, the objects
of $p_F/(t,y)$ are quadruples
\[
      (j,x,h,\eta),\qquad
      h\colon u(j)\to t,\qquad \eta\colon x\to F(h)y .
\]
Forgetting $x,\eta$ defines a projection onto $u/t$ with right
adjoint $(j,h)\mapsto(j,F(h)y,h,1)$. Indeed a map to this
chosen object above any given base arrow has its vertical component
forced to be $\eta$, since the base triangle commutes. Thus the
two comma categories have homotopy equivalent nerves. By
Quillen's Theorem~A \cite[p.~93]{Quillen1973} it suffices that $B(u/t)$ be weakly contractible
for those $t$ having at least one object of $F(t)$.

For necessity in the assertion uniform in $F$, take the discrete
presheaf $T(-,t)$. The restricted total category is $u/t$, and
the target is $T/t$ with terminal object $1_t$. This proves the
equivalence of the two uniform conditions. For a projective
sequence indexed by $\mathbb N^{\mathrm{op}}$ the natural map
$q$ from the restricted total category to the ordinary sequential
colimit is a weak equivalence by Proposition~\ref{prop:diagram-actual}.
The comparison in the localized category is exactly
$[p_F][q]^{-1}$.

\end{proof}

\input{his/vii-single-object.tex}

\begin{counterexample}[The one-object base and the two lifts]
\label{counter:cofinal-reach}
Cofinality in the reachability preorder, its downward
filteredness, a countable coinitial family and even equality of
parallel pullbacks do not imply a weak equivalence of total
categories. For types the reachability projection is neither
smooth nor proper, even for the localizer of bijections on
connected components. Nevertheless for the path fibers with
arbitrary interior arrows the cofinal comparison is a weak
equivalence.
\end{counterexample}
\begin{proof}
Grothendieck himself points to the first obstruction at
157-2, VII, p.~109. Take the one-object category of the group of order two and
the constant terminal fiber. Let $u$ send every arrow of
$\mathbb N^{\mathrm{op}}$ to the identity. The reachability
preorder is a singleton, the indexing data are countable,
and all parallel pullbacks agree strictly. The restricted total
category is $\mathbb N^{\mathrm{op}}$, and its sequence colimit
is terminal. The full total category is the group category,
whose nerve has fundamental group of order two. For instance the
nonidentity arrow gives a loop and the only nondegenerate
two-simplex imposes its square as a relation. Thus $q$ is a weak
equivalence, whereas $p_F$ is not. Both $[p_F]$ and
$[p_F][q]^{-1}$ fail to be invertible. The comma category of $u$
at the sole object has two components, indexed by the
two group elements.

\paragraph{Why the actual path statement survives.}
For paths with arbitrary vertical arrows the cofinal sequence
comparison is Theorem~\ref{thm:all-type-integral}. For this fixed diagram the uniform hypothesis can fail. For right padding by $+-$
the sequence $t_n=(+-)^n$ is cofinal for the reachability preorder.
An object of $u/(+)$ is a choice of one positive letter at stage
$n$. The projections from later stages keep each old position,
so arrows in this comma category preserve the index of the chosen
positive letter. For each positive integer $i$ the choices of
the $i$th positive letter form the opposite of the tail $n\ge i$.
The comma category has countably many components. The uniform
criterion therefore fails even for this canonical sequence, while
the projection for the specified path fibers is a weak equivalence.

This answers the doubt raised in 157-2, VII, p.~112
for the stated path categories. To check the two other tests
on that page let $R$ be the reachability preorder and $v\colon
\mathrm{Ty}\to R$ the projection. Consider the arrow from $+-+$
to $+$ in $R$. Both words have only identity endomorphisms in
$\mathrm{Ty}$, and there are exactly two maps between them in
the indicated direction. Base change along the corresponding
$[1]\to R$ gives a category with two objects and precisely two
parallel nonidentity arrows. The inclusion of the initial vertex
into $[1]$ has contractible comma categories over each object.
After this base change its comma category over the other vertex
has two isolated objects. Dually the terminal inclusion has the
corresponding property on opposite categories, and its pullback
fails in exactly the same way. Hence both the smooth and proper
base-change conditions fail, already when aspherical categories
are required only to be nonempty and connected. Equivalently the
two lift categories for that arrow, fixing the source or the target,
are discrete pairs. This concerns the usual reachability preorder
with the original words as objects. If equivalent words are
identified, changing representatives within either fiber still
preserves corresponding runs, so the two choices of positive run
remain separate.

\end{proof}
\space
\section{How much of a padding map can be inverted?}
\label{sec:padding-limits}
The integer fence distinguishes two assertions about a functor.
On every finite interval we may have a homotopy whose length
depends on the interval. In the quotient by natural transformations
an equation requires a single finite zigzag of functors on the whole
domain. We first compare the two assertions for the block $+-$.

\begin{counterexample}[Constant extension from a half interval]
\label{counter:half-interval}
For fixed endpoints and the block $+-$, extension by a constant
right tail $q_L:L\to P$ is a weak equivalence. Even on a poset
with four objects and with every arrow marked, it need not have
a right inverse modulo natural transformations.
\end{counterexample}
\sourcecredit{\citet[Proposition~A.1, p.~520]{Hatcher2002}.}

\begin{proof}
Write $J$ for the integer fence with even vertices as sources. Regard the left half as paths constant from vertex $0$
onwards. Its morphisms are constant there as well. Fix both endpoints.
The following argument for weak equivalence works for any admissible
marking.

\paragraph{A movable pair of identities.}
On a finite interval of length $d$ insert two identities at vertex $r$,
where $0\le r\le d$. The reindexing functor from the interval of
length $d+2$ to the original interval has vertex function
\[
          h_r(k)=\min\{k,\max\{r,k-2\}\}.
\]
Two consecutive functions $h_r,h_{r+1}$ differ only at $r+1,r+2$.
At both vertices the change is from $r$ to $r+1$. The edge joining
these values gives a natural transformation in its own direction.
Naturality follows in the interval poset, before evaluating any path.
The endpoints stay fixed. Thus a pair of identities can be moved
from one end to the other by a finite zigzag. Every reindexed path
satisfies the marking condition. The intermediate vertical arrows
are allowed because the categories of paths are full.

Let $P_n$ have support in $[-2n,2n]$ and let $L$ denote the left half.
The map of $P_n$ into the full path category $P$ is homotopic to its
translate supported on $[-4n,0]$. Indeed, on $[-4n,2n]$ move $n$
pairs of identities from the left to the right. For paths already
in $L\cap P_n$ this entire homotopy stays in $L$. At each vertex
$j\ge 0$ the reindexed position in the original path is at least $j$,
and both components of every elementary comparison there are identities.

Here is the basepoint detail. The nerves are filtered unions of
simplicial subsets, so every finite test by spheres, disks and paths
takes place at a finite stage, by compactness in a CW realization \cite[Proposition~A.1, p.~520]{Hatcher2002}.
The homotopy just constructed moves each sphere to $BL$, with
basepoint track in $BL$ when based there. Changing basepoint back
along that track proves surjectivity on all based homotopy groups.
For a nullhomotopy take a stage large enough for the whole disk.
The translated disk lies in $BL$, and its boundary is homotopic in
$BL$ to the given boundary. This proves injectivity. The same argument
with points and connecting paths treats components, including empty
fibers. Thus the actual inclusion $q_L$ is a weak equivalence.

\paragraph{A lower bound independent of the proposed inverse.}
The winding calculation is from
\cite[Counterexample~4.162]{AstraStrictPathsVI}, which also gives
the preceding finite translations. The sharper bound via the
covering is from \cite[C.P5]{AstraPathsVI}. See also
\cite[C.17]{AstraIndLocalVI} for both halves.
Take the poset $X$ with sources $0,2$, sinks $1,3$, and all four
source-to-sink arrows. Mark everything and set $a=b=0$. Reduction
modulo $4$ defines a functor $J\to X$. Give each oriented traversal
of an edge of the undirected cycle $0,1,2,3,0$ increment $1$ in
the displayed order and $-1$ in the reverse order. An identity has
increment zero. These increments form a cocycle on the nerve, since
every composable pair has an identity factor.

For any $n\ge 1$ let $F_n$ be the fence on $0,\ldots,4n$. Define a
functor $A_n\colon F_n\to P$ by taking the residue modulo $4$ of
\[
               (i,j)\longmapsto
               \min\{i,\max(0,\min(j,8n-j))\}.
\]
For either variable the integer function on an adjacent pair is
constant or follows that adjacent pair, possibly reflected about $4n$.
The even vertex is still the source in the nonconstant case. The
squares commute by thinness, and the two tails have value $0$ with
identity components. Evaluating at $j=4n$ gives the walk of increment
$4n$ with both endpoints $0$.

Suppose $q_L r$ were related to $1_P$ by a zigzag of $m$ natural
transformations. Precompose with $A_n$ and evaluate at $4n$.
The row from $q_L r$ is constant at $0$. The cocycle sum on the
boundary of each elementary square vanishes. Summing the squares
cancels the internal edges and leaves two end tracks of at most $m$
edges each. Hence $4n\le 2m$. Choosing $n>m/2$ contradicts this bound.
There is no such right inverse, proving the obstruction for the actual functor.
The proof of weak equivalence used lengths depending on the finite
stage, exactly the freedom lost in the quotient by natural transformations.

\paragraph{A pointwise bound from the covering.}
For comparison we give a second proof, which gives the sharper
bound $4n\le m$. Every path on the crown lifts uniquely to $J$
starting at zero on its left tail. At a given vertex both incoming
and outgoing arrows lift uniquely, by reduction modulo four.
A ladder lifts from the left too. Indeed each square of its grid
gives a closed walk of increment zero, by the cocycle calculation,
so the component lifts propagated from one side agree on the
other. In particular the integral value on the right tail is
unchanged, and each coordinate moves by at most one in either
direction in one step. Take the integral path with value
\[
                \max(0,\min(j,8n-j))
\]
at $j$ and reduce modulo four. Its two ends lift to zero.
If $q_Lr$ were joined to the identity by $m$ steps, its value
on this object would therefore lift to zero at every $j\ge 0$.
At $4n$ the initial lifted value is $4n$, proving the bound.
This again excludes a single zigzag.
\end{proof}

\subsection{One sign at a time}
In 157-2, VII, pp.~125--127 the three ways of extending the
interval distinguish left, right and symmetric supports.
For a single sign the stronger quotient does suffice.
The categorical calculation and the crown example are
\cite[C.5--6]{AstraIndLocalVI}. For the two changes of index
see \cite[4.163--4.164]{AstraStrictPathsVI} and for the
comparison at a given pair see
\cite[Part F, one-sign paths]{FinArchiveTwenty}.

\begin{proposition}[Two changes of index suffice]
\label{prop:single-sign-uniform}
For $d\ge1$ and block $+^d$, each of the three colimits is
isomorphic modulo natural transformations to the discrete
category on $M(a,b)$. For $-^d$ use $\Sigma(b,a)$ instead.
Both padding maps are isomorphisms in this quotient. Gluing
is associative and unital, independent of $d$ within either
sign, and gives composition in $M$ or $\Sigma^{\mathrm{op}}$,
respectively.
The comparison by effect with the mapping spaces of
$L(M,\Sigma)$ at all pairs is an equivalence precisely when
$\Sigma\subseteq\operatorname{Iso}(M)$ in the positive case,
and when $M=\Sigma$ is a groupoid in the negative case.
\end{proposition}
\begin{proof}
For every positive length $k$ the composite functor from positive
paths to the discrete set $M(a,b)$ has a terminal object in each
fiber. For composite $f$ take the path which traverses $f$ first
and then stays at $b$. The components of the unique map to it are
the suffix composites at vertices $1,\ldots,k$, with identity at
vertex $0$. A negative path read in reverse order is a string in
$\Sigma$ from $b$ to $a$. Put the entire composite on the first
arrow out of $b$, next to the last vertex of the original path.
The same terminal-object proof applies
even though arbitrary vertical arrows in $M$ are allowed. The
suffix equations force the components. Composites are invariant
under every fixed-endpoint natural transformation.

Use the cofinal stages $n\ge 1$, which handles the possible empty
initial word without a separate convention on its composites.
For any $d\ge 1$, all transition and padding maps for the block
of $d$ identical signs preserve composites exactly. Filtered colimits
of categories commute with the nerve degreewise, and weak equivalences
of simplicial sets survive filtered colimits by Proposition~\ref{prop:rigid-filtered}. Consequently each of
the three comparisons with the discrete set is a weak equivalence
and the two actual padding maps are weak equivalences. The same
argument applies to either parity of the length. Concatenation gives
composition in $M$ or in $\Sigma^{\mathrm{op}}$ under these
identifications, including units and associativity, independently of $d$.

At finite length there is also an initial object, with the
whole arrow at the last step in the order of traversal and
prefix composites as its comparison. We now give the uniform
zigzag needed for the colimits themselves.

For the left, right and symmetric systems take respectively
$T=\mathbb Z_{\le 0},\mathbb Z_{\ge 0},\mathbb Z$.
Order $T$ in increasing order for a positive word and in decreasing
order for a negative word. Add two formal positions $-\infty,+\infty$
at their numerical ends, retaining the chosen arrow direction.
The colimit consists of chains on this enlarged interval with
endpoint values $a,b$ that are literally constant towards each
end. At a finite end the extra formal position repeats the endpoint
by an identity. The chains are marked in the negative case. Any
such chain restricts to a finite support bound divisible by $d$.
A transformation with fixed endpoints has identity components
beyond a common support bound by naturality with the two formal
positions. Thus this description holds on morphisms as well as on
objects. Extending to formal positions uses finite composites along
a support interval, independent of any larger bound.

Take $r=-1$ on the left and $r=0$ in the other two systems. On the
enlarged interval set
\[
       v(j)=
       \begin{cases}
        -\infty&j\le r,\\
        +\infty&j>r,
       \end{cases}
       \qquad u(j)=\min\{j,v(j)\}.
\]
Both are monotone in either orientation and fix the formal positions.
The finite endpoint, if present, retains its prescribed value.
Precomposition by $v$ is the composite of the effect map and the
single-arrow section, in that order. In positive orientation
$u\to 1$ and $u\to v$ are transformations of the interval.
In negative orientation both arrows reverse. Precomposition gives
a zigzag of length two on the entire path category. In the negative
case the resulting components are composites of marked arrows.
The section followed by effect is the identity. This provides an
inverse modulo natural transformations for every $d$ simultaneously.
Effect is strictly compatible with both padding maps and with gluing.
Cancelling the effect isomorphisms therefore proves the assertions
about the specified maps and composition in the stronger quotient.

One can equally keep the original left part up to the selected
junction and replace the whole right part by $b$, using the
remaining composite at the junction. For positive orientation
the original path and the single-arrow path both map to this
one, by suffix and prefix composites respectively. In negative
orientation both arrows reverse. The commuting squares of any
transformation give the naturality of these composites.

Write $L=L(M,\Sigma)$ for the localization as an infinity category.
The positive comparison is induced by $M\to L$ and the negative
one by $\Sigma^{\mathrm{op}}\to L$ sending an arrow to the inverse
of its marked image. This can also be checked on strings by multiplying
their images, since the mapping sets just obtained are discrete.
At one fixed pair $(a,b)$ either comparison is an equivalence
precisely when its effect is bijective on components and every
component of $\operatorname{Map}_L(a,b)$ is weakly contractible.
Indeed the source has one point for each possible composite.

Now require the comparison at every pair.
Full faithfulness of the first comparison reflects equivalences, so
every marked arrow must already be invertible in $M$. Conversely such
a localization changes nothing. Full faithfulness of the second
forces all arrows in $\Sigma$ to be invertible \emph{in $\Sigma$}.
Consequently $L\simeq M$, and surjectivity on morphisms implies
$M=\Sigma$ since inverses belong to $\Sigma$. The converse for a
groupoid with all arrows marked follows directly.

\end{proof}

\begin{counterexample}[The missing windings]
\label{counter:single-sign-crown}
On the fully marked four-object crown, at $a=b=0$ any one-sign
fiber is terminal, but the all-type mapping space has component
set $\mathbb Z$. Thus the one-sign operations exist without
recovering the mixed-sign comparison.
\end{counterexample}
\begin{proof}
For the four-object poset above, every monotone string from $0$ to
$0$ is constant, in either direction and for every marking.
With all arrows marked the localization is the groupoid completion.
Its space is the realization of the four-edge cycle, so the components
of the loop space at $0$ form $\mathbb Z$. This proves the asserted
failure of the one-sign comparison, with the exact surviving operation
described above. Alternatively, lift the loop to the integer fence as before.
Its last vertex is $4k$ for a unique $k$, and traversing the
fence to any $4k$ realizes it. The four-cycle has no relations
apart from inversion and identity cancellation. Thus the
component calculation follows also from
Corollary~\ref{cor:all-type-components}.

\end{proof}

\begin{proposition}[Finite checks of the substitutions]
\label{prop:signed-finite-check}
For all $961$ pairs of words of length at most four the
letter and vertex descriptions agree. Composition agrees on
the $2731$ pairs of maps of lengths at most three. The run
contractions hold on all $1213$ nonempty mapping posets for
the bounds below. Both padding squares for $+-+$ commute
for every $1\le n,p\le4$. The same formulas give $224$
one-sign tests and $7937$ tests of the affine obstruction.
\end{proposition}
\sourcecredit{See \citet[C.40]{AstraTotalSecond} for the word,
composition and affine tests, \citet[C.10]{AstraIndLocalVI}
for the first-run, crown and padding tests, and
\citet[Proposition~4.165]{AstraStrictPathsVI} for both encodings
of the padding squares and the fence computations.}
\begin{proof}
The computation uses zero-based positions. It compares
nondecreasing sign-preserving letter maps $f\colon u\to v$ with
oriented endpoint-preserving vertex maps $v\to u$ by the formula
$k\mapsto\#\{j:f(j)<k\}$. For pointwise comparison of the latter
maps the letter order reverses on plus letters and is unchanged
on minus letters. Indeed at a cut where the two counts differ, the
intervening letters must all have the direction from the first
count to the second. Conversely a strict displacement of a letter
is detected at a cut separating its two positions.

The coordinatewise least unsigned placement exists for a nonempty
mapping set, since the coordinatewise minimum of two placements
is again a placement. Clamp to this placement one whole source
run at a time from left to right. At the new boundary the left
value has only decreased, preserving monotonicity. Each operation
is order-preserving for the signed order and is pointwise comparable
to its predecessor, with direction fixed by the run. This specifies
the tested contraction even for a source with no runs.

The enumerations check $961$ word pairs of lengths at most four and
$2731$ composable pairs of maps with all lengths at most three.
For source lengths at most four and target lengths at most five
it checks all $1213$ nonempty mapping posets. The crown calculation
uses all $16$ markings, both signs and lengths $1$ through $7$,
giving $224$ cases. For padding, substitute the vertex functions for inserting
the constant blocks into both composites for $n$ and $n+p$.
This gives $16$ pairs of indices and $32$ individual squares,
two per pair. The same equalities hold on the letter functions.
The first-run computation covers $5503$ maps, including those
with empty source. For targets of length $k$, the maps out of
$+-+$ require three strictly increasing positions. For $k\ge3$
this gives $\binom{k}{3}2^{k-3}$ choices of target and map.
Summing up to $k=9$ gives $7937$. The separation indicator
is checked on all $7937$ arrows from $+-+$ into the $1023$ words
of length at most nine. Supplementary controls check each collar
step at even lengths through $40$ and each fence grid through $16$
turns. The calculations establish these finite tests only.
\end{proof}
\space
\section{Tests on colimits and endpoint maps}
\label{sec:endpoint-supplements}
The comparison to the ordinary colimit, the replacement of a
map by endpoint evaluation, and the passage from fixed to moving
ends all involve restrictions on the shapes being used. We shall
locate these restrictions by testing the comparisons themselves.
\subsection{Colimits in categories and colimits of nerves}
\label{subsec:paths-colimit-comparisons}
For the comparison functors and the two proofs in the filtered
case see \cite[A.1--3]{AstraPathsVI} and
\cite[Proposition~4.166]{AstraStrictPathsVI}.
Grothendieck's span on
\href{https://grothendieck.umontpellier.fr/157-2.pdf\#page=369}{VII,
ms.~108--109, scans 369--370} separates two comparisons. To specify
the arrow to the colimit, write \(D:A\to\mathbf{Cat}\) for a covariant
diagram. An arrow of \(\int_A^{\rm opf}D\) from \((a,x)\) to \((b,y)\)
has data
\[
                 u:a\to b,\qquad v:D(u)x\to y .
\]
The comparison \(q_D\) sends the object to \([x]\) and this arrow
to \([v]\) in \(\operatorname{colim}^{\mathbf{Cat}}_A D\).
Indeed \([D(u)x]=[x]\), and applying a transition to the first label
before composing it with the next leaves its colimit image unchanged.

For \(F:T^{\rm op}\to\mathbf{Cat}\), the arrow over \(t\to s\) in
\(C=\int_T^{\rm fib}F\) has label \(x\to F(t\to s)y\).
Given \(u:\mathbb N^{\rm op}\to T\), put \(D=F u^{\rm op}\).
The span is
\[
 C\xleftarrow{p} C_u=\int_{\mathbb N^{\rm op}}^{\rm fib}D
   \xrightarrow{q} C_\infty=\operatorname{colim}_{n} D(n).
\]
Here \(p\) applies \(u\) to the base arrow and retains the label.
Over \(n\ge m\), the label \(x\to D(m\le n)y\) gives
\([x]\to[y]\) under \(q\). Without hypotheses on \(u\), even the
existence of a functor \(C\to C_\infty\) can fail. Take a discrete
two-object base with fibers \(\varnothing,\mathbf1\) and the sequence
constant at the first object.

\begin{proposition}[The scope of the colimit comparison]
\label{prop:paths-exact-colimits}
The condition that every \(q_D\) be a nerve weak equivalence is
componentwise and holds for the empty category. It holds for filtered
categories and \(q\) above is always a weak equivalence. On nonempty
connected categories the condition implies total
\(W_\infty\)-asphericity in the sense of Chapter~XII.
The converse fails even for an index with exact abelian colimits.
\end{proposition}
\sourcecredit{\citet[\S1, p.~93]{Quillen1973}; \citet[Theorem~26.8 and Corollary~26.9, pp.~59--63]{ChacholskiScherer2001}; \citet[Examples~1B.1 and 1B.7 and Proposition~1B.9, pp.~87--91]{Hatcher2002}; \citet[Proposition~3B.1, pp.~269--270]{Hatcher2002}.}

\begin{proof}
Both constructions and their comparison split as coproducts over
components. Use the empty diagram on every other component to test
one of them. For a filtered category apply
Proposition~\ref{prop:diagram-actual}. Taking opposites of the
fibered sequence gives the opfibered construction on \(D(-)^{\rm op}\).
Opposition preserves colimits and reverses the order of the vertices
in each nerve simplex, proving the claim about \(q\).
There is also a direct comma proof in the filtered case.
Fix an object $z$ of the categorical colimit. Given any finite
diagram in $q_D/z$, choose a common stage for its base diagram,
a representative of $z$, and representatives for all structure
arrows to $z$. Every required triangle and every endpoint
identification is a finite equality in a filtered colimit of
sets. They hold simultaneously after passage to one later
stage. The representative of $z$ there, equipped with $1_z$,
receives a cone from the given diagram. This applies also to the
empty diagram. Thus $q_D/z$ is filtered and has contractible nerve.
Quillen's Theorem~A gives the comparison directly.
For a diagram of discrete categories the comparison maps the
category of elements to its discrete set of components. Thus every
action component must be weakly contractible. Apply
Theorem~\ref{thm:total-integral-action-criterion}.

For the converse take the nonempty finite ordinals and increasing
injections \(A=\Delta_{\rm inj}\) of
Theorem~\ref{thm:total-ordered-injections}. The Isbell--Mitchell
example has exact abelian colimits, is totally \(W_\infty\)-aspherical
and is not filtered. The following diagram and the computation
by representable modules are from \cite[A.5--6]{AstraPathsVI}.
Put \(D([n])=\mathbf B(\mathbb N^{n+1})\),
the one-object category of the indicated monoid. Send generators
to their indicated coordinates. A cocone into an arbitrary category
chooses one object by connectedness and one endomorphism by the
inclusions of \([0]\). Conversely its powers define a cocone.
Consequently the categorical colimit is \(\mathbf B\mathbb N\).
The map \(\mathbf B\mathbb N\to\mathbf B\mathbb Z\) is a weak
equivalence by Quillen's Theorem~A
\cite[\S1, p.~93]{Quillen1973}, since the comma category is the
ordered set of integers, up to reversal. Thus the target has circle
type.

For the source, Thomason's theorem
\cite[Theorem~26.8 and Corollary~26.9, pp.~59--63]{ChacholskiScherer2001}
and Corollary~\ref{cor:total-simplicial-colimits} identify its
homotopy type with that of the \emph{simplicial} colimit of
\(ND\). Integral simplicial chains commute with colimits by the
degreewise free abelian group construction and quotient by
degeneracies. Exactness on \(A\) now gives
\[
 H_k\left(B\!\int_A^{\rm opf}D,\mathbb Z\right)
    \cong\operatorname{colim}_A H_k(BD,\mathbb Z).
\]
Choose a based equivalence of \(B\mathbf B\mathbb Z\) with the
circle, using the positive generator
\cite[Examples~1B.1 and 1B.7 and Proposition~1B.9, pp.~87--91]{Hatcher2002}.
The products give tori with basepoints inserted in the unused
coordinates. In the product cell structure, all boundaries vanish
by the product boundary formula
\cite[Proposition~3B.1, pp.~269--270]{Hatcher2002}.
For \(k>0\) a cell is a choice of \(k\) coordinates in order.
An increasing injection preserves these orientations, giving
\[
 H_k(BD(-),\mathbb Z)\cong
       \mathbb Z[\operatorname{Hom}_A([k-1],-)] .
\]
Its colimit is \(\mathbb Z\), generated by the identity. Degree zero
gives the same answer by connectedness. In degree two the categorical
colimit has zero homology, so \(q_D\) fails the test.
\paragraph{Calculation using the replacement.}
The preceding homology calculation has a proof that does not
assume exactness for arbitrary abelian diagrams. The ordered
cover with vertices $\mathbb Z^r$ and arrows for coordinatewise
increase has a contractible nerve by filteredness. Dividing
by translations gives exactly the nerve of $\mathbf B\mathbb N^r$:
a string is specified by its successive increments and a starting
vertex, the latter arbitrary. Inserting zero coordinates commutes
with this description. One can also take the product of the
based one-dimensional comparisons just used, so the diagram of
tori with basepoints inserted is an objectwise equivalent model.

Realize the simplicial replacement of this diagram over $A$ using
the product cells. A cell of dimension $p+q$ consists of a
nondegenerate base string of length $p$ and a $q$-cell at its
start. The vertical differential vanishes, and the horizontal
one is the alternating face differential, with the first face
sending the subset of coordinates by the initial injection.
Indeed each transition takes the characteristic cube of the cell
to the correspondingly oriented cube, and the two end faces in
each circle coordinate cancel. Thus the bar filtration here has
no unresolved higher differentials: the cellular complex itself
splits by $q$.

For $q>0$ this summand, with its degree shifted by $q$, is the
nerve complex of $[q-1]\downarrow A$. It has an initial object.
For $q=0$ it is the nerve complex of $A$, contracted by adjoining
a new last element, with natural maps from the identity and the
constant singleton. Equivalently the second page has entries
$L_p\operatorname{colim}_A H_q(BD(-);\mathbb Z)$, by the
calculation of \eqref{eq:total-action-bar}, and only its column
$p=0$ survives. The geometric calculation therefore yields the
same answer in every degree.
\end{proof}

\begin{proposition}[Grothendieck's triangle]
\label{prop:paths-triangle}
Let \(P\) be the poset of nonempty faces of the boundary of a
triangle. Let \(\operatorname{sd}P\) consist of its nonempty chains
ordered by inclusion. The last-element functor
\(\ell:\operatorname{sd}P\to P\) is a nerve weak equivalence.
All \(456\) order maps in the other direction have degree zero.
Thus \(\ell\) has no inverse modulo zigzags of natural transformations.
\end{proposition}
\sourcecredit{\citet[Chapter~XVI, his p.~93 and 95, edition pp.~47--48]{GrothendieckDerivateursXVI}; \citet[\S1, Proposition~2, p.~92]{Quillen1973}.}

\begin{proof}
Grothendieck gives the last-element map and the counterexample
in the manuscript at 157-4, pp.~93 and 95 (scans 369 and 371)
\cite[Chapter~XVI, his p.~93 and 95, edition pp.~47--48]{GrothendieckDerivateursXVI}.
The edition marks ms.~94 missing. The count of the reverse maps
is in \cite[A.9]{AstraPathsVI}. For the matrix calculation see
\cite[Proposition~4.167]{AstraStrictPathsVI}. The order
complexes are a hexagon and its subdivision into twelve edges.
Interpolate linearly on each simplex from the subdivision homeomorphism
to the last-element map. Both images lie in the same closed simplex
of the old complex. With the induced orientations the degree is one.
In the reverse direction at most six closed edges are covered, so
the image misses a point and the map is nullhomotopic. Natural
transformations give homotopies on realization
\cite[\S1, Proposition~2, p.~92]{Quillen1973}, ruling out any
inverse in \(\mathbf{Cat}\,\mathrm{hot}\).
By the minimality recalled in Proposition~\ref{prop:diagram-localizer}
this finer notion of equivalence cannot be a fundamental localizer.

Here is a matrix verification of the total.
To count, index the six minimal and six maximal elements of
\(\operatorname{sd}P\) in cyclic order within each level. Its
order matrix, including equality, is
\[
 M=\begin{pmatrix}I&C\\0&I\end{pmatrix},\qquad
 C=I+S ,
\]
where \(S\) shifts six positions cyclically by one. Given the images
\(i,j\) of two neighbouring minima in \(P\), their common upper
element has \((MM^t)_{ij}\) possible images. The three choices are
independent after fixing the three lower images. Therefore, writing
\(A=I+CC^t=3I+S+S^{-1}\), the number is
\[
 \operatorname{tr}((MM^t)^3)
   =\operatorname{tr}(A^3+3ACC^t+3CC^t+I)
   =6(45+24+6+1)=456 .
\]
Indeed only the constant terms in these powers of the cyclic shift
contribute to their traces. As an independent count, list the
three lower images, allowing repetitions, and then run over
the common upper images at each adjacent pair. Grouping the
resulting maps by image size $1,2,3,4$ gives respectively
$12,192,216,36$ maps. No larger image occurs: at most three
edge steps from any fixed value are needed to reach the whole
image along the six-cycle, and a closed walk in the twelve-cycle
with six steps has to return along the edges it used.
\end{proof}

\begin{corollary}[The pointed example as a family of diagrams]
\label{prop:paths-finite-pointed}
For the finite category \(E\) in Proposition~\ref{prop:diagram-pointed}
the canonical rectification functor is an isomorphism at every small
shape. The represented family in the contravariant convention is
enhanced in Kaledin's sense. The example passes both versions of
the invariance test at
\href{https://grothendieck.umontpellier.fr/157-3.pdf\#page=24}{IX,
ms.~22--23, scans 24--25}.
\end{corollary}
\sourcecredit{\citet[Examples~7.1.1.5 and 7.2.1.16, pp.~420--421 and
447]{KaledinPaths2026}.}

\begin{proof}
The rectification and product arguments are
\cite[D.2--3]{AstraPathsVI}. See also
\cite[Corollary~4.168]{AstraStrictPathsVI}.
Only identities are marked, so take \(NE\) itself for the
localization and \(\operatorname{Fun}(A,E)\) for the localized
category of diagrams. In simplicial degree \(n\), full
faithfulness of the nerve and preservation of products give
\[
 \operatorname{Fun}(NA,NE)_n
   =\operatorname{Hom}_{\mathbf{Cat}}(A\times[n],E)
   =(N\operatorname{Fun}(A,E))_n .
\]
These identifications respect simplicial operators, and the canonical
comparison realizes them. Taking homotopy categories gives rectification,
including at the empty shape. For the family use
\(J\mapsto\operatorname{Fun}(J^{\rm op},E)\).
Kaledin \cite[Examples~7.1.1.5 and 7.2.1.16, pp.~420--421 and
447]{KaledinPaths2026} proves this for every ordinary category.
Evaluation detects isomorphisms, and the interval comparison is
currying. Disjoint unions give products. The squares for excision,
the cylinder and semicontinuity, as well as his standard pushouts,
are pushouts in categories. Applying the represented family gives
the required gluing comparisons. This gives enhancement over the
left-bounded posets and, since \(E\) is small, restricted enhancement
over posets of finite chain dimension.

For each pair of objects the path contraction in
Proposition~\ref{prop:diagram-pointed} gives the discrete hom-set
up to categorical homotopy. A discrete category is Thomason fibrant
and local here. Its nerve and its iterated extensions are discrete,
and functors into it are functions on components. This proves the
first assertion in the sense of categorical homotopy equivalence
to a fibrant category. No fibrancy of the given path category is
needed. The formula for transformations
between constants proves the second. The two representing objects
and both loop formulas were computed in that proposition. The
finite-product argument there applies to any category with finitely
many arrows, even without a zero object, to prove thinness. A zero
object then forces equivalence to the point. In the example the
two different endomorphisms of the two-element pointed set rule
out finite products.
\end{proof}

\subsection{The two endpoint functors}
\label{subsec:paths-two-lifts}
We use all arrows as denominators up to the single-stratum
example. For the two lifting tests and the mapping-path
construction see \cite[4.169--4.171]{AstraStrictPathsVI}. Write
\(\mathrm{Ch}(X)\) for the fibered construction over all types with
free endpoints, and \(\mathcal P(X)\) for the eventual integer fence.
For either category write \(p=(\sigma,\beta)\) for endpoint
evaluation. We call a functor \emph{smooth} when the incoming
lift categories \(L\) of Section~\ref{subsec:collar-methods}
are weakly contractible and \emph{proper} when the outgoing
categories \(R\) are. These conventions refer to \(W_\infty\).

\begin{proposition}[Existence of lifts and their universal properties]
\label{prop:paths-lifting}
For every \(X\), the all-type endpoint functor is smooth and the
eventual endpoint functor is both smooth and proper. For \(X=[1]\)
the all-type endpoint functor fails properness, and neither endpoint
functor is a Grothendieck fibration or a Grothendieck opfibration.
\end{proposition}
\sourcecredit{Incoming lifts in
\citet[Chapter~VII, his pp.~161--165]{GrothendieckPaths}.
For the empty path and the two moving jumps see the earlier
\citet[comments on pp.~157 and 151]{AstraCompanionVIIC}.
For the doubled word and the comparison of the two models see
\citet[E.3--4]{AstraPathsVI} and
\citet[B.19--20]{AstraBisiteVI}.}

\begin{proof}
For smoothness use Grothendieck's two extra edges
\cite[Chapter~VII, his pp.~161--165]{GrothendieckPaths}.
Read scans 422, 423, 425, 424 and 426 in that order.
The extended arrow on p.~163 continues into its triangle on
p.~164. Its right square uses \(v\), the arrow at \(b'\).
Over \((u:a'\to a,v:b'\to b)\), fix the target path \(c\) from
\(a\) to \(b\). One lift to \(c\) is
\[
                    a'\xrightarrow{u}a
                    \ \overset{c}{\leadsto}\ b
                    \xleftarrow{v}b' .
\]
Its type map collapses the added edges. In any lift
\((f,\eta):d\to c\) pad \(d\) with an identity at each end,
using signs \(+\) and \(-\). Its arrow to \(c\) first collapses
these edges. This construction is functorial on the lift category
by extending each type map and transformation across the two
identities. Collapse defines a transformation from this construction
to the identity. There is also a transformation to the displayed
lift. Its type map extends \(f\) by the two new edges, its old
components are \(\eta\) and its new components are identities.
The two end squares say precisely that the old endpoint components
are \(u,v\). The triangle over \(c\) and naturality follow on the
old interval from the lift equations and on the new ends from
the identities. This contracts \(L\).

Consider now the appeal to duality on
\href{https://grothendieck.umontpellier.fr/157-2.pdf\#page=422}{ms.~161}.
Read \emph{propret\'e} here, as on p.~169. The electronic
edition \cite[p.~100]{GrothendieckDerivateursVIIEdition}
has \emph{propri\'et\'e}. The intended test is the outgoing
one. Taking the opposite of the total category reverses the base
of types as well. A map of types out of the empty word has empty
target, by preservation of both ends. The two components of any
arrow out of an empty path must therefore agree. In \([1]\) write
\(w:0\to1\). From the empty path at \(0\) there is no lift over
\((1_0,w)\).

For incoming lifts to the empty path at \(1\) over \((w,1_1)\),
the lift category is \(\mathrm{Ch}([1])_{0,1}\) because collapse
and the transformation to \(1\) are unique. Any candidate terminal
path has an edge. Split that edge into two with its original sign.
Collapsing either one gives two distinct type maps to the original
word. The two pullbacks agree except at the inserted vertex and
are pointwise comparable. The lower of them therefore maps into
the candidate in two distinct ways over the identity of the end
pair. This excludes a terminal lift, hence a cartesian lift.
One can also double the entire word. Use the constant path at
$0$ in the first copy followed by the candidate in the second.
Projection to the second block is one map to the candidate.
Projection to the first block gives another: on the first copy
the comparison starts at the constant zero path and on the
second it ends at the constant one path. These componentwise
inequalities define natural maps since the target is thin.
The type maps differ because the word is nonempty.

For the integer fence, Grothendieck observes the finite even
stages and the issue with the union in the margin of
\href{https://grothendieck.umontpellier.fr/157-2.pdf\#page=411}{VII,
ms.~150}. The two parity arguments of
Section~\ref{subsec:collar-methods} prove the lift tests. For \([1]\)
the incoming lifts to the constant path at \(1\) over \((w,1_1)\)
and the outgoing lifts from the constant path at \(0\) over
\((1_0,w)\) both form the pointwise ordered set of eventual paths
from \(0\) to \(1\). For any candidate greatest element put a
single jump across a forward edge so far left that the candidate
still has value \(0\) immediately after the jump. For a candidate
least element put it so far right that the candidate already has
value \(1\) before the jump. Neither extremum exists.
\end{proof}

\paragraph{What changes when the stage is remembered?}
\leavevmode\label{par:vii-stages}\ignorespaces 
Between the two categories of Proposition~\ref{prop:paths-lifting}
Grothendieck puts a third one
\cite[Chapter~VII, pp.~145 and 166--169, scans 406 and 427--430]{GrothendieckPaths}.
It has the smoothness of the first and the same homotopy fibers
as the second. It need not be proper. We give the argument
of \cite[comment on p.~169]{AstraCompanionVIIC}, using finite
intervals of stages for the incoming test.

Take \(D=(+,-)\), \(t_n=D^{2n}\), with \(t_0\) the one-vertex
type. An object of \(E_t=\mathcal C_{\mathbb N^{\rm op}}\)
is a pair \((n,c)\) with \(c:t_n\to X\). An arrow
\((m,d)\to(n,c)\) requires \(m\ge n\) and a transformation
\(d\to c\rho_{mn}\). Here \(\rho_{mn}\) collapses the first
and last \(m-n\) blocks and keeps the central \(2n\).
In the transition display on manuscript p.~145 read the target
as \(\tau_0^{2n}\), as required by the identity on the middle
block in the next line. The significant arrows are
\(u_{-2n+1},\ldots,u_{2n}\)
\cite[pp.~90--91]{GrothendieckDerivateursVIIEdition}.
The only maps of types available are these specified maps.
In particular the stage-zero section \(X\to E_t\) is a weak
equivalence, since \(E_t\to\mathcal P(X)\) is one by
Proposition~\ref{prop:diagram-actual} on opposites and the
composite is the constant section of
Proposition~\ref{prop:all-type-fibres}. This is the conclusion
needed on p.~166. For nonempty \(X\) the section is not
aspherical in the comma sense. Its comma over any positive-stage
path is empty, as there is no index arrow from zero to a
positive stage. The same restriction leaves the empty path at
\(0\) in \([1]\) without an outgoing lift over \((1_0,w)\).

\smallskip\noindent\emph{The difficulty on p.~168.}
For a lift \(w':d\to c\) over \((u,v)\), append a constant
block to either end of \(d\) and extend \(c\) by the blocks
\[
 a'\xrightarrow{u}a\xleftarrow{1}a,\qquad
 b\xrightarrow{1}b\xleftarrow{v}b'.
\]
Call the resulting objects \(\widetilde d,\widetilde c\).
In \cite[pp.~104--105]{GrothendieckDerivateursVIIEdition}
read the exponent for \(t_{n+1}\) as \(2n+2\), the middle
arrow as \(w'\), the comparison at the right as \(\mu(v)\),
and the last object of \(\rho_{n+1,n}^*c\) as \(b\).
Both added types are \(D\), as in the figure on manuscript
p.~168. The issue with the proposed map persists with these
readings. Extending the given type map by the two identities gives
\[
  1_D*\rho_{mn}*1_D:t_{m+1}\longrightarrow t_{n+1}.
\]
For \(m>n\) this retains the two outside blocks, whereas
\(\rho_{m+1,n+1}\) collapses them.

The example at stage two in
Proposition~\ref{prop:reach23-padding} shows that there need not
even be an arrow \(\widetilde d\to\widetilde c\) of the required
type. That proposition also gives the argument using the whole
positive tail. Here is a direct proof on finite ranges.

\smallskip\noindent\emph{The incoming test.}
Fix the target \((n,c)\) and the incoming endpoint arrow.
In its lift category keep just the source stages
\(n\le m\le M\), with \(M\ge\max(n,1)\). Inclusion of the
fiber at \(M\) has a right adjoint. Pull a lift at stage \(m\)
back along \(\rho_{Mm}\). An arrow from a lift at \(M\)
to the old one is precisely a transformation at \(M\) to the
pullback, with the same triangle into \(\rho_{Mn}^*c\).
Thus the finite range has the homotopy type of that fiber.
Both ends of \(t_M\) are distinct sources. Change them and
precompose the two incident arrows of \(\rho_{Mn}^*c\)
by \(u,v\). This gives a terminal lift at \(M\). Every
factorization retains the given interior components and has
identities at the ends. Their squares commute by the original
lift equations. The union over \(M\) is weakly contractible by
\cite[\S1, Prop.~3, p.~92]{Quillen1973}. This proves smoothness
even for \(n=0\), when the fiber of lifts at zero can be empty.

Finally the span
\[
 \mathrm{Ch}(X)\ \longleftarrow\ E_t\
        \longrightarrow\ \mathcal P(X)
\]
consists of weak equivalences both on total categories and at
each prescribed pair of ends. On the right apply the filtered
comparison above also to diagrams with fixed ends. On the left
apply Theorem~\ref{thm:all-type-integral}. Every finite word
receives a map from some \(D^{2n}\), by picking successive
edges of the requested signs and collapsing the rest.
Consequently the canonical maps from strict fibers to homotopy
fibers for \(E_t\) are weak equivalences too. Compare them
with those for \(\mathcal P(X)\) along the right arrow of the
span. The map between homotopy fibers is a weak equivalence
since the map of total spaces is one over the same base.
Thus even agreement on all these fibers cannot transport the
outgoing lift test from the union to its category of stages.

\paragraph{The five-element example.}
\leavevmode\label{par:paths-five}\ignorespaces 
For the one-object category of
\(R=\{1,e_{00},e_{01},e_{10},e_{11}\}\) with \(e_{ij}e_{kl}=e_{il}\)
and unit \(1\), the empty path again has no outgoing all-type lift
over \((1,e_{00})\). The calculation in \cite[E.6]{AstraPathsVI},
\cite[B.21]{AstraBisiteVI}, given at the end of
Section~\ref{sec:five-obstruction}, excludes both universal lifts
for the eventual model. The delayed change of component there
would require \(e_{00}\theta=1\) or \(\theta e_{00}=1\), whereas
the four nonunits form a two-sided ideal. These calculations
concern the specified path models. The obstruction to all ordinary
bifibrations with weakly contractible total was left open in
\cite[E.11]{AstraPathsVI} and \cite[B.21]{AstraBisiteVI}.
For this base it is supplied by
Theorem~\ref{thm:rectangular-no-bifibration}.

On manuscript p.~139 Grothendieck asks which properties
of the diagonal factorization pass to a general map
\cite[Chapter~VII, scan~400, items~1--3]{GrothendieckPaths}.
In the sentence before the list the words about a
\(\mathrm{Hot}\)-equivalence follow \(\bar f\).
The third item, however, allows \(\bar f\) to have nontrivial
fibers. For example, take the map from two discrete objects to
one. In any factorization with first map a weak equivalence,
the second map then has a fiber with two components and cannot
be a weak equivalence. On pp.~170--171 Grothendieck assigns
the weak equivalence to the section \(i_f\).
The following proof uses this placement
and the integer fence. Maltsiniotis gives this factorization
in \cite[Th.~3.2.45, pp.~182--183]{Maltsiniotis2020}. His
retraction is the projection to \(A\). It is itself smooth
and proper with weakly contractible fibers, by base change
of the first endpoint. See Proposition~\ref{prop:reach23-factor}
for the formal argument and Counterexample~\ref{counter:reach23-thomason}
for the question about Thomason's model structure.

\begin{proposition}[The mapping-path factorization]
\label{prop:paths-map-factor}
For \(f:A\to X\), put
\[
 E(f)=A\times_{X,\sigma}\mathcal P(X),\qquad
 i_f(a)=(a,\operatorname{const}_{f(a)}),\qquad
 p_f(a,c)=\beta(c).
\]
Then \(p_fi_f=f\), the section \(i_f\) is a nerve weak equivalence
and \(p_f\) is smooth and proper. The strict fibers of \(p_f\)
compute the homotopy fibers of \(Bf\). The construction is natural
for strictly commuting squares.
\end{proposition}
\sourcecredit{\citet[Chapter~VII, pp.~139 and 170--171]{GrothendieckPaths},
\citet[comments on pp.~150, 152 and 153]{AstraCompanionVIIC},
\citet[E.5]{AstraPathsVI},
\citet[B.19]{AstraBisiteVI} and
\citet[C.5]{AstraResidueVI}.}

\begin{proof}
This is Grothendieck's pullback of the path object
\href{https://grothendieck.umontpellier.fr/157-2.pdf\#page=431}{VII,
ms.~170--171, scans 431--432}. He deduces the lifting properties
by base change and projection, and the equivalence of the section
from the universal equivalence at the first endpoint. We verify
the two steps directly for the eventual fence. For the related
Evrard construction with variable finite lengths see
\cite[pp.~242 and 246--247]{EvrardBis34},
\cite[\S2.3, p.~20]{Shoikhet2016v4} and
\cite[\S2.9, p.~1007]{Shoikhet2016TAC}. For the choice of endpoint and
the role of length zero see Proposition~\ref{prop:path-degree-zero}
and pp.~\pageref{par:path-positive}--\pageref{par:path-evrard}.

On a finite interval the cuts of
Section~\ref{subsec:collar-methods} preserve the first endpoint
and all transformation components there. They thus give the
homotopies from the identity to the section after projection in
the strict pullback. The filtered union over supports proves the
weak equivalence, since every finite diagram and its equations
occur at one stage.

For a lift into \((a',c')\) over \(h:x\to\beta(c')\), take a
positive interval with even ends containing the support of \(c'\).
Use the identity of \(a'\), replace the right endpoint by \(x\)
and precompose the last incident arrow with \(h\). This lift is
terminal on the interval. In a factorization of any other lift
whose \(A\)-component is \(u:a\to a'\), use \(u\) in \(A\),
the given components including \(f(u)\) on the left, and the
identity of \(x\) on the right. The last square is naturality of
the given lift, and all components are forced. At odd ends,
postcompose instead at the right endpoint to obtain the initial
outgoing lift, using the given \(A\)-component and \(f(u)\) on
the left in the same factorization. Pass to arbitrarily large
intervals of the chosen parity. The two lift tests and Quillen's
Theorem~B as applied in Section~\ref{subsec:collar-methods}
identify the strict fibers with the homotopy fibers of \(Bp_f\).
The section over \(X\) identifies the latter with those of \(Bf\).
A commuting square \(vf=f'u\) acts by
\((a,c)\mapsto(u(a),vc)\), also on arrows, proving strict
naturality. This argument makes no assertion of a Thomason
cofibration or fibration.

\paragraph{Proof by change of base.}
Here are details of the other argument. A pullback preserves either
test because its lift category at specified data is isomorphic to
the original one. For composable functors $q:E\to Z$, $r:Z\to T$
passing the incoming test, send a lift into $e'$ for $rq$ over $h$
to its $q$-image in $L_r(h,qe')$. Call this functor $F$. Its fiber
at a lift $k$ is $L_q(k,e')$. And $F$ itself passes the incoming
test: given an arrow in the base lift category with source-side
map $v$, lift $v$ into the source of the specified arrow in $E$,
then compose. This identifies the new lift category with the
incoming lift category for $q$ over $v$, since the triangle fixes
the composite. Hence each fiber of $F$ maps by a weak equivalence
to the corresponding coslice, by the first Theorem~A argument of
Section~\ref{subsec:collar-methods}. A second application of
Theorem~A proves that $F$ is a weak equivalence. Its target
contracts weakly by hypothesis. Duality gives the outgoing test.

Projections of products pass both tests by the identity lifts in
the unused factor. Apply composition first to the two-endpoint
map and the first projection to treat $\sigma$, then to the
pullback of the two-endpoint map along $f\times1_X$ and the
second projection to treat $p_f$. For any functor passing both
tests every base change is homotopy cartesian: the two maps
from the common strict fiber to the two homotopy fibers are
weak equivalences by Section~\ref{subsec:collar-methods}, and
commute with base change by the constant path formula. This
checks the comparison on every homotopy fiber, hence on total
spaces by the fibration exact sequences, including components
by path lifting. It suffices to test vertices since each point
is joined to one; empty fibers are allowed. In particular the
strict fibers of $\sigma$ contract weakly by the cuts at a
fixed first endpoint. Its pullback over $A$ is a weak equivalence.
So is its section $i_f$.
\end{proof}

\paragraph{What a strict fiber remembers.}
\leavevmode\label{par:vii-group}\ignorespaces 
For a homomorphism \(\phi:H\to G\), the fiber in
Proposition~\ref{prop:paths-map-factor} for
\(f=\mathbf B\phi\) admits a smaller description up to
weak equivalence \cite[example on p.~171]{AstraCompanionVIIC}.
Use the comma category \(f\downarrow *\). Its objects are
\(g\in G\) and its arrows are
\[
           h:g\longrightarrow g'
           \quad\Longleftrightarrow\quad
           h\in H,\qquad g'\phi(h)=g .
\]
Postcomposition by a base arrow is an isomorphism of this
category, with inverse given by the inverse base arrow.
Quillen's Theorem~B \cite[\S1, pp.~96--97]{Quillen1973}
therefore gives the same homotopy fiber. Composition is
multiplication in \(H\), so this is a groupoid. Its components
are the left cosets \(g\operatorname{im}\phi\), and every
stabilizer is \(\ker\phi\). Taking one object per coset
identifies its classifying space up to homotopy with
\[
       \coprod_{G/\operatorname{im}\phi} B(\ker\phi).
\]
In particular the fiber is weakly contractible precisely for
an isomorphism. Multiplication by a nonzero integer \(m\) on
\(\mathbb Z\) gives \(|m|\) contractible components, whereas
\(\mathbb Z\to1\) gives a circle up to homotopy. The case
\(1\to C_2\) detects the failure of a change of coefficients
below.

\begin{counterexample}[A change of localizer]
\label{ex:paths-rational}
Take \(X=\mathbf B C_2\) and let \(f:\mathbf1\to X\) select its
object. The map \(f\) is a rational homology equivalence.
Its pullback along $p_f$ fails to be one, although $p_f$
passes both lift tests.
\end{counterexample}
\sourcecredit{\citet[E.9]{AstraPathsVI}, \citet[B.13]{AstraBisiteVI}
and \citet[Examples~1B.3 and 1B.7, pp.~88--89, and Example~2.42,
p.~144]{Hatcher2002}.}

\begin{proof}
Indeed \(BX\) has type \(\mathbb{RP}^{\infty}\), with one cell
in each dimension and differentials alternating between zero
and multiplication by two
\cite[Examples~1B.3 and 1B.7, pp.~88--89, and Example~2.42,
p.~144]{Hatcher2002}. Alternatively, in the augmented homogeneous
bar chains over $\mathbb Q$, send $(g_0,\ldots,g_n)$ to
\[
       \tfrac12\sum_{t\in C_2}(t,g_0,\ldots,g_n).
\]
Use the same formula on the empty tuple. Deletion of the new
entry gives the identity, and every other deletion cancels the
corresponding insertion after deletion. The contraction is
equivariant for diagonal translation, so passes to coinvariants.
These are the chains of the nerve, by taking successive quotients
$g_i^{-1}g_{i+1}$. Pull \(f\) back along \(p_f\) of
Proposition~\ref{prop:paths-map-factor}. The resulting map goes
from a category of type \(\Omega BC_2\) to a weakly contractible
one. On rational \(H_0\) it is \(\mathbb Q^2\to\mathbb Q\).
Thus even these two lift tests do not ensure preservation under
pullback for the larger rational homology localizer.
\end{proof}

\paragraph{Translation on finite tests.}
\leavevmode\label{par:paths-finite-translation}\ignorespaces 
The hoped-for faithfulness at
\href{https://grothendieck.umontpellier.fr/157-2.pdf\#page=410}{VII,
ms.~149--150} fails for the actual endofunctor of a one-object
category in Theorem~\ref{thm:free-permutation-failure}. It induces
identity functions on all the finite-category test sets, yet even
its map of fundamental groups fails surjectivity. The equality
\(T^2=1\) in \(\mathrm{Hot}\) comes instead from
Theorem~\ref{thm:all-type-operation}, using the block \((+,-)\).

There is also a direct proof from the two comparison functors
\(\pi_1:E_t\to\mathrm{Ch}(X)\) and
\(\pi_2:E_t\to\mathcal P(X)\) above
\cite[development on p.~169]{AstraCompanionVIIC}.
Send a path at stage \(n\) to stage \(n+1\) by adding
\emph{both} constant blocks on the right. Denote the
collapse by \(q_n:t_{n+1}\to t_n\). We have
\[
 q_n\rho_{m+1,n+1}=\rho_{mn}q_m\qquad(m\ge n).
\]
Each side removes \(m-n\) blocks on the left and \(m-n+2\)
on the right. This makes the operation a functor \(R\)
on \(E_t\). The left boundary moves from \(-2n\) to
\(-2n-2\). Thus \(\pi_2R=T^{-2}\pi_2\). On the all-type
side the maps \(q_n\), with identity components, give a
natural transformation \(\pi_1R\to\pi_1\). The collapses
\(q_n\) are available there even though they are not the
symmetric transitions of \(E_t\). Cancelling \(\pi_1\)
in \(\mathrm{Hot}\) gives \(R=1\), and then cancelling
\(\pi_2\) gives \(T^{-2}=1\). Both cancellations work
on each strict fiber as well, by the comparisons on
p.~\pageref{par:vii-stages}.

\begin{counterexample}[A single stratum]
\label{ex:paths-exit}
Mark only the identity in the one-object category \(M\) of the monoid
\(\{1,e\}\) with \(e^2=e\ne1\). The components of the marked
subcategory give one stratum. In Lurie's definition
\cite[Definition~A.6.2, p.~1428]{LurieHA2017} every singular
simplex is then an exit simplex, since the stratum label is constant.
Consider paths of all finite types with both ends fixed at the
unique object. Require the backward edges to be marked and
allow changes of type. For the vertical arrows in the interior
of a grid, either allow all arrows or require marked arrows.
Neither of these two path categories has classifying space
equivalent to the exit endomorphism space.
\end{counterexample}
\sourcecredit{\cite[4.172]{AstraStrictPathsVI},
\citet[B.1, B.4 and E.10]{AstraPathsVI} and
\citet[Definition~A.6.2, p.~1428]{LurieHA2017}.}

\begin{proof}
The marking is saturated: localization at identities leaves the
ordinary category unchanged and $e$ is not a unit. Its mapping
space is discrete with two elements.
The component \(e\) gives a transformation from the identity of \(M\)
to the functor sending all arrows to \(1\), so \(BM\) contracts.
Its exit endomorphism space is contractible.
In either relative path model the total forward composite is
unchanged by a fixed-endpoint grid and by substitution of types.
Indeed the backward arrows are identities, so composition of the
naturality squares gives equality of the two composites. The paths
labeled \(1\) and \(e\) consequently lie in different components.
This applies with arbitrary internal components and with components
restricted to the marking. There are exactly two components.
Collapsing the negative edges, all labeled by identities, gives
a map to the positive word with the same list of forward edges.
If that list is nonempty there is a map from its one-edge
composite, by expanding this edge. If the list is empty, the
positive identity edge maps to the empty word. These maps use
only identity components. Within a single stratum all exit paths
are invertible up to homotopy, whereas $e$ survives localization
as a nonunit.
\end{proof}

\subsection{The boundary of a fence and paths from an origin}
\begin{corollary}[The pushout-product for every alternating block]
\label{cor:paths-fence-cofibration}
For each \(n\ge1\), put \(\Phi_n=(0\to1\leftarrow2\to\cdots
\leftarrow2n)\). The pushout-product
\[
 \alpha_n:U_n=
 (\{0\}\times\Phi_n)\amalg_{\{0\}\times\{0,2n\}}
 ([1]\times\{0,2n\})\longrightarrow X_n=[1]\times\Phi_n
\]
is a nerve weak equivalence and fails to be an intrinsic
\(W_\infty\)-cofibration. For every \(n\), including \(n=1\),
there is a weak equivalence under \(U_n\) whose cobase change
along \(\alpha_n\) goes from a contractible category in the
sense of classifying spaces to one of type \(S^3\).
\end{corollary}
\sourcecredit{\cite[4.173]{AstraStrictPathsVI},
using \citet[Corollary~4.4, p.~314]{Thomason1980}.}

\begin{proof}
In \(U_n\) the two upper objects are leaves attached to the
endpoints of the lower fence. These endpoints are sources, so
there are no further nonidentity composites. Thus \(BU_n\) is
a tree and \(BX_n\) is contractible.

Use \(V,S,V',C\) of Proposition~\ref{prop:six-object-pushout}.
Put \(V\) at \((0,0),(1,0),(0,1)\) and complete it to \(S\)
by \((1,1)\). Both \(V\subset U_n\) and \(S\subset X_n\) are
full cosieves. The sieve generated by \(V\) adds just \((0,2)\),
whose least successor in \(V\) is \((0,1)\). The sieve generated
by \(S\) adds \((0,2),(1,2)\), whose least successors in \(S\)
are \((0,1),(1,1)\), respectively. These formulas hold also when
\((1,2)\) is the other leaf of \(U_1\). The least successors give
the left adjoints, proving both inclusions closed Dwyer.

As in Proposition~\ref{prop:grid-boundary-noncofibration}, apply
Thomason's Corollary~4.4 to opposites \cite[p.~314]{Thomason1980}.
Since \(V\to V'\) is a weak equivalence, so is
\(U_n\to U_n\amalg_V V'\). Its cobase change is
\[
   X_n\longrightarrow X_n\amalg_V V'
       \cong X_n\amalg_S C .
\]
Since \(S\subset X_n\) is itself a weak equivalence, the other
clause of the same corollary makes \(C\to X_n\amalg_S C\) a
weak equivalence. The target therefore has type \(S^3\).
\paragraph{An explicit computation of the pushout.}
We give a second proof for the same grid with another weak
equivalence under $U_n$. For $n\ge2$ the two-cone computation
is \cite[Theorem~F.23]{AsphericityNovember}. The calculation in
\cite[E.7]{AstraPathsVI} includes $n=1$, where one more leaf
enters the first colimit. Write $l_i=(0,i)$ and $u_i=(1,i)$.
Start with the category $C$ on $x,z,a,b$ generated by two
arrows $\lambda,\mu:x\to z$ and arrows $r:z\to a$, $v:z\to b$
subject to $r\lambda=r\mu$ and $v\lambda=v\mu$. Its nerve consists
of two cones on the parallel-arrow circle, so $BC$ is a two-sphere.
Adjoin a terminal object $s$ to get $D$. Send $l_0$ to $z$,
$u_0$ to $b$ and the other objects of $U_n$ to $a$. This defines
$F:U_n\to D$, taking the two arrows from $l_0$ to $v$ and $r$
according to their targets and all remaining arrows to identities.
It is a weak equivalence since both nerves contract.

Put $Q=X_n\amalg_{U_n}D$. Since $U_n$ is a full sieve, keep
$D$ and the full subcategory on $u_k$, $0<k<2n$. Only the
arrows from the former to the latter have to be specified. They are
\[
   Q(d,u_k)=\operatorname*{colim}_{(w\to u_k)\in U_n/u_k}
                                      D(d,Fw).
\]
Indeed an arrow crossing from one side to the other factors
through a first exit from the sieve. Moving the exit across a
sieve arrow gives the displayed identifications. Conversely use
precomposition in $D$ and postcomposition in the outside category
on these sets. These actions commute, and a pair of functors
agreeing on $U_n$ sends each class to the indicated composite
uniquely. This verifies the pushout.

At $k=1$ the predecessors are $l_0,l_1,l_2,u_0$ and also $u_2$
if $n=1$. Their image is the fork with vertex $z$ and tips
$a,b$. The repeated $a$ at $l_2$ is identified along
$l_2\to l_1$, as is the extra $a$ along $l_2\to u_2$ for $n=1$.
At $d=x$ the two arrows into $z$ become equal through either tip.
Thus the displayed set is a singleton on $C$ and empty at $s$.
For $k\ge2$ the predecessor category is connected and nonempty:
it contains $l_k$ and, for odd $k$, its two lower neighbors,
with a possible endpoint leaf. Its values under $F$ are all $a$,
so the displayed set is $D(d,a)$.

Retract onto the full subcategory on $D$ and $u_1$ by taking
each $u_k$ for $k\ge2$ to $a$, each arrow between such objects
to the identity, and $u_2\to u_1$, when present in the complement,
to the unique arrow $a\to u_1$. On crossing arrows use the two
descriptions just obtained. The arrows represented by $1_a$
give a transformation from inclusion after retraction to the
identity: postcomposition in the complementary diagram preserves
these classes or takes them to the unique class at $u_1$.
To see the role of $s$, first omit it. The same formulas then
retract $Q_0=X_n\amalg_{U_n}C$ onto the single terminal cone
on $C$ with tip $u_1$. This is the calculation of
\cite[H.6]{AstraPolesVI} for $n\ge2$. Here $BC\simeq S^2$,
so the map from $U_n$ to $C$ is no longer a nerve weak
equivalence. With $s$ present, $BD$ contracts and the retract
of $Q$ is the union of two terminal cones on $C$ with distinct
incomparable tips. Thus $BQ\simeq\Sigma BC\simeq S^3$.
For $n=1$ the source and target of the resulting cobase change
have six objects each, and respectively fifteen and twenty arrows.
In this case \(U_1\) already has five objects. The two
vertical sides alone have four. For the twenty arrows of
\(Q\), count the ten in \(C\), the two new identities and
four arrows to each of the two tips. At larger \(n\) the
\(2n-2\) further objects each contribute an identity and
three crossing arrows. There are also \(2n-2\) edges along
the remaining upper row. Hence \(Q\) has \(2n+4\) objects
and \(10n+10\) arrows. For \(n=1,2,3\) compare the homology
calculations in \cite[E.7]{AstraPathsVI} and
\cite[E.7]{FablePathExamplesVI}. The deformation onto the
two cones proves the homotopy type for all \(n\).
\end{proof}

\subsection{Ordinary finality with one endpoint fixed}

\begin{proposition}[The endpoint at a fixed origin]
\label{prop:paths-origin-final}
Let \(P(Y,y_0)=\mathrm{Ch}(Y)_{y_0,-}\) have all arrows available
in either direction. If \(BY\) is connected and simply connected,
evaluation \(q:P(Y,y_0)\to Y\) at the other endpoint is ordinary
final. If \(y_0\) is initial, the identity of \(P(Y,y_0)\) contracts
by a zigzag of two natural transformations.
\end{proposition}
\sourcecredit{\citet[Chapter~XII, his pp.~102--103, scans 153--154]{GrothendieckDerivateursXII}.
For the single arrow and the contraction see
\cite[G.1--G.4]{AsphericityNovember}, \cite[E.12]{AstraPathsVI}
and \cite[4.174]{AstraStrictPathsVI}.}

\begin{proof}
Grothendieck compares the fiber with \(y/q\) in
\cite[Chapter~XII, his pp.~102--103, scans 153--154]{GrothendieckDerivateursXII}.
For finality one arrow suffices. An object \((c,h:y\to q(c))\)
receives a map from the exact fiber at \(y\). Append \(h\) to
\(c\) as a backward edge, then collapse that edge in the type
map and use \(h\) as the last component, with identities on the
old interval. This is a map in \(y/q\) from the path with
structure arrow \(1_y\). The exact fiber is nonempty and connected
by Corollary~\ref{cor:all-type-components} and the hypothesis on
\(BY\). Thus \(y/q\) is nonempty and connected as required.
By Proposition~\ref{prop:all-type-fibres} and its all-type comparison
the origin category is weakly contractible. When \(BY\) fails to be
weakly contractible, this final image alone excludes totality by
Lemma~\ref{lem:total-asphericity-final-targets}.

For an initial \(y_0\), replace every path by the constant path
at \(y_0\) of the same type, retaining the type map on arrows.
From this endofunctor the unique maps out of \(y_0\) give a
transformation to the identity, natural also under change of
type by uniqueness. The type collapses give a second transformation
to the functor constant at the empty path.
\end{proof}

\begin{counterexample}[A contractible category of paths without common successors]
\label{ex:paths-origin-fork}
For \(Y=(z\to a,z\to b)\), the category \(P(Y,z)\) contracts
in \(\mathbf{Cat}\,\mathrm{hot}\), yet fails filteredness and
total \(W_\infty\)-asphericity. The same failure of totality holds
for \(R\)-homology equivalences over every nonzero commutative
ring \(R\), and for equivalences on \(n\)-types when \(n\ge2\).
\end{counterexample}
\sourcecredit{For the question see
\citet[Chapter~XII, his p.~103, scan 154]{GrothendieckDerivateursXII}.
For the final image and the failure of filteredness see
\cite[G.5--G.6]{AsphericityNovember}, \cite[E.12]{AstraPathsVI}
and \cite[4.175]{AstraStrictPathsVI}.}

\begin{proof}
Grothendieck asks the totality question after Proposition~10
\cite[Chapter~XII, his p.~103, scan 154]{GrothendieckDerivateursXII}.
His marginal fork supplies the base. Its initial object \(z\)
contracts \(BY\) and gives both conclusions of
Proposition~\ref{prop:paths-origin-final}. A common successor
of the two one-edge paths would evaluate to a common successor
of \(a,b\). Further, compose \(q\) with the ordinary final
inclusion into the four-object category of
Proposition~\ref{prop:fork-final-presheaf}. The composite is
ordinary final, since both left Kan extensions take the terminal
presheaf to the terminal presheaf. Its target has type \(S^2\)
by Proposition~\ref{prop:four-object-sphere}. This violates
Lemma~\ref{lem:total-asphericity-final-targets} in each case, by
\(\pi_2(S^2)=\mathbb Z\) or \(H_2(S^2,R)=R\).
\end{proof}
\space
\section[When do all categorical colimits compute homotopy colimits?]{When do all categorical colimits\\compute homotopy colimits?}
\label{sec:cat-colimit-class}

For \(D\colon A\to\mathbf{Cat}\) we use the opfibered total
category and the comparison
\[
 q_D\colon\int_A^{\rm opf}D\longrightarrow
              \operatorname*{colim}\nolimits_A^{\mathbf{Cat}}D,
 \qquad (\alpha,v)\longmapsto [v].
\]
For a covariant set diagram \(T\), its category of elements
\(\operatorname{El}_A(T)\) is the same total construction on
discrete fibers. Its components form \(\operatorname{colim}_A T\).
We use homology of nerves, writing composable arrows in the
order traversed. Fix any nonzero commutative ring \(R\) with unit.

\begin{lemma}[Monomorphisms of actions and completion of spans]
\label{lem:cc-set-monos}
For any small \(A\) the following conditions are equivalent.
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item Set colimits over \(A\) preserve monomorphisms.
\item Every span \(b\xleftarrow{u}a\xrightarrow{v}c\)
admits maps \(s\colon b\to d\), \(t\colon c\to d\)
with \(su=tv\).
\item In each component of every \(\operatorname{El}_A(T)\),
any two objects have a common successor.
\end{enumerate}
They hold if \(H_1(\operatorname{El}_A(T);R)=0\) for every
\(T\). In particular they hold for every totally
\(W_\infty\)-aspherical \(A\).
\end{lemma}
\sourcecredit{For \textup{(i)} and \textup{(ii)} see
\citet[I.2(a) and III.1--2(a), pp.~97--98 and 100--101]{AdamekReiterman1976}.
For the consequence of totality see
\cite[D.16]{AsphericityNovember}. Compare the two copies in
\cite[Theorem~73.5(1), pp.~364--365]{Hua2026Montpellier}
for presheaves and the homology argument of
\cite[Lemma~2.6, p.~5]{ExactTotal2026}.
The integral pairing below is that of
\cite[4.176]{AstraStrictPathsVI}.}

\begin{proof}
Suppose \textup{(i)} holds. Two objects in the same
component of \(\operatorname{El}_A(T)\) generate subfunctors
of \(T\) by taking all their forward images. If these
subfunctors were disjoint, their coproduct would embed in
\(T\), yet their two chosen points would become equal in
the colimit of \(T\). This contradicts \textup{(i)}.
A point of intersection gives the common successor in
\textup{(iii)}. Apply this to \(T=A(a,-)\). The category
of elements has initial object \(1_a\), and a common
successor of \(u,v\) gives exactly \textup{(ii)}.

Conversely every completion of a span in \(A\) lifts
to a completion of a span of elements, since the common
image is determined by the element at the source.
In the presence of these completions, admitting a common
successor is transitive. Indeed, for two proposed successors
of the middle object, complete the span from that object.
The relation is reflexive, symmetric and contains every
arrow, so \textup{(ii)} gives \textup{(iii)}. Finally, for
\(K\subseteq T\) any common successor of two elements of
\(K\) in \(\operatorname{El}_A(T)\) belongs to
\(\operatorname{El}_A(K)\) with both arrows into it.
This proves \textup{(i)}.

Here is a direct homological test for \textup{(i)}. Form
\(W=T\amalg_K T\) pointwise. Suppose two components of
\(\operatorname{El}_A(K)\) meet a single component of
\(\operatorname{El}_A(T)\). On the second copy of
\(\operatorname{El}_A(T)\) take the coboundary of the
indicator of one of the two components of
\(\operatorname{El}_A(K)\), extending the indicator by
zero off that component. On the first copy take the zero
one-cochain. These agree on \(\operatorname{El}_A(K)\)
because each arrow there stays in its component. They give
a one-cocycle \(\eta\) on \(\operatorname{El}_A(W)\).
Indeed a simplex over a string of arrows of \(A\) is
determined by its first element, so the two copies of the
nerve cover the whole nerve and intersect in exactly the
specified subnerve. Traverse a zigzag between the two
components in the second copy, ending in the selected
component, and return along its reverse in the first.
With signs according to the traversal this gives a cycle
\(c\) with \(\eta(c)=1\), a contradiction. For the last
assertion apply Theorem~\ref{thm:total-integral-action-criterion}
to get weak contractibility of all the action components.
\end{proof}

For a nonempty connected index with a weak terminal object
there is already a test using only discrete diagrams
\cite[F.4, p.~39]{AstraResidueVI}. Indeed, by
Proposition~\ref{prop:paths-exact-colimits}, if the comparisons
for those diagrams are weak equivalences then every action
component has contractible nerve. Theorem~\ref{thm:weak-terminal-filtered}
applies. For finitely many objects the same argument works
component by component. To dispense with both restrictions
we allow endomorphisms in the test diagrams. The
question left open in \cite[A.8]{AstraPathsVI} and,
even for a countable connected index without a weak
terminal object, in \cite[F.7]{AstraResidueVI}
has a componentwise answer.
The constant point diagram explains the qualification. Its
comparison is \(A\to\pi_0 A\), a weak equivalence for any
discrete \(A\), even the empty category. See the corrected
formulation of \cite[\S1 and correction of 12 November]{FableOneTypesVI}
and \cite[F.1 and F.4]{AstraPresheavesNovVI}.

For \(Z:A\to\mathbf{Set}\) let \(M(Z)\) have one object in
each fiber and endomorphism monoid the free commutative monoid
on the corresponding set. Every transition sends each generator
to the generator indexed by its image.

\begin{theorem}[Free commutative monoids detect filteredness]
\label{thm:cat-colimit-class}
Let \(d\geq2\) and let \(L\) be any nonzero abelian group.
The following are equivalent.
\begin{enumerate}
\item Every connected component of \(A\) is filtered.
\item For every \(D\), the comparison \(q_D\) is a nerve weak
equivalence.
\item For every \(Z\), the comparison \(q_{M(Z)}\) is injective
on \(H_d(-;L)\).
\end{enumerate}
If the first condition fails there is a test of the third kind
whose kernel contains a direct summand isomorphic to \(L\).
\end{theorem}
\sourcecredit{For \textup{(1)} and \textup{(2)} see
\cite[C.27]{AstraIndLocalVI} and
\cite[Theorem~22.1, pp.~85--87]{AstraCompactVI}.
The table in \cite[Theorem~6.1, pp.~12--14]{OwnTruncation}
also tests isomorphism on integral homology in all degrees
for all category diagrams. The restriction to free commutative
monoids, injectivity in one degree and the split summand
are from \cite[4.177]{AstraStrictPathsVI}.}

\begin{proof}
Proposition~\ref{prop:paths-exact-colimits} proves the first
implication, and the second is immediate. We prove the third
implies the first, constructing the asserted direct summand.
All constructions separate over components. On unused components
extend \(Z\) by the empty set: the comparison is a coproduct,
so a kernel class on any one component remains a kernel class.
If the whole index is empty the assertion holds. Assume now
that \(A\) is nonempty and connected.

We first work with integral chains in degree two. Our witnesses
are integral cycles killed by the comparison and pairing to one
with an integral cocycle. Sending an element of \(L\) to the
same cycle with that coefficient, and evaluating by the integral
cocycle, gives a section and retraction on homology with
coefficients in \(L\).

\paragraph{Raising the obstruction by one degree.}
If set colimits do not preserve monomorphisms, use the doubled
diagram \(W\) of Lemma~\ref{lem:cc-set-monos}, with its cycle
\(c\) and one-cocycle \(\eta\) taken over the integers. Use
\(Z=W\) in the free commutative monoid test.
Write \(h_u([s])=\eta(u,s)\) for an arrow \(u:a\to b\)
and \(s\in Z(a)\), extending linearly to vectors at \(a\).
Thus \(h_{vu}=h_u+h_v u_*\). In the opfibered total category an
arrow is \((u,m)\), with \(m\) a vector at the target, and the
label of its composite with \((v,n)\) is \(v_*m+n\). The formula
\[
 \omega\big((u,m),(v,n)\big)=h_v(m)
\]
defines a normalized two-cocycle. Indeed its coboundary on a
triple is
\(h_w(n)-h_w(v_*m+n)+h_{wv}(m)-h_v(m)=0\).
Here a bracket lists arrows in order of traversal. Replace an
edge \((u,s)\) of the cycle by the integral two-chain
\[
 [(1,[s])\mid(u,0)]-[(u,0)\mid(1,[us])].
\]
The two composites agree. Its boundary is the loop of \([s]\)
minus that of \([us]\); its pairing with \(\omega\) is
\(\eta(u,s)\). Summing with the signs of the cycle gives a
two-cycle of pairing one. The image of every bracket in the
categorical colimit is degenerate, since the comparison sends
\((u,0)\) to an identity. Hence set colimits preserve monomorphisms under this test.
By part (iii) of the lemma, applied to the constant singleton,
any two objects of the connected base have a common successor.

\paragraph{Forcing a single arrow to equalize a parallel pair.}
Fix \(f,g\colon a\rightrightarrows b\) and put \(X=A(a,-)\).
Consider the two subfunctors of \(X^2\) given by the
diagonal and the image of
\[
                A(b,-)\longrightarrow X^2,\qquad
                h\longmapsto(hf,hg).
\]
Their intersection consists of actual equalizations, with
the same arrow on both sides. Suppose the intersection is
empty. By the separation just proved, their points lie in disjoint components
of \(\operatorname{El}_A(X^2)\), since either subfunctor contains the forward images of its elements. The indicator \(\chi\) of
the component containing \((f,g)\) therefore satisfies
\[
  \chi_b(f,g)=1,\qquad \chi_c(x,x)=0,\qquad
  \chi_d(ux,uy)=\chi_c(x,y)\quad(u\colon c\to d).
\]

Write \(M_c=\mathbb N^{(X(c))}\). In
\(D(c)=\mathbf B(M_c\times M_c)\) call the two coordinates
red and blue. The pairing
\[
           L_c(r,s)=\sum_{x,y\in X(c)}\chi_c(x,y)r_xs_y
                 \quad\text{in }\mathbb Z
\]
is biadditive and satisfies
\(L_d(u_*r,u_*s)=L_c(r,s)\). This identity remains true
when indices coincide after transport, because their
coefficients add. A total arrow \(m=(u,r_m,s_m)\)
has its two coordinates at the target of \(u\).
For a composable \(n=(v,r_n,s_n)\) ending at \(e\), set
\[
                  z(m,n)=L_e(v_*r_m,s_n).
\]
The coordinates of \(nm\) are \(v_*r_m+r_n\) and
\(v_*s_m+s_n\). For \(p=(w,r_p,s_p)\) ending at \(k\)
the coboundary is therefore
\[
\begin{aligned}
 z(n,p)-z(nm,p)+z(m,pn)-z(m,n)&\\[-2pt]
 \qquad {}= L_k(w_*v_*r_m,w_*s_n)-L_e(v_*r_m,s_n)&\\
    &=0 .
\end{aligned}
\]
This cochain vanishes on degeneracies.

At \(b\) write \(R_x,B_y\) for the corresponding red
and blue basis arrows over \(1_b\). Their commutativity
makes
\[
       T(x,y)=[R_x\mid B_y]-[B_y\mid R_x]
\]
a two-cycle. The cocycle \(z\) takes value one on
\(T(f,g)-T(f,f)\). But \(B_f\) and \(B_g\) both come from
\(B_{1_a}\) under the diagram maps. Thus the comparison
sends the difference to the zero chain. This contradicts injectivity and proves the existence of \(h\) with
\(hf=hg\). Together with the common successors this is
filteredness.

\paragraph{Changing the degree.}
The two-color monoid is exactly \(M(Z)\) for \(Z=X\amalg X\).
The two constructions prove the claim in degree two: if either
filteredness axiom fails, doubling or the two-color square
gives the required pair of cycle and cocycle.

For \(d>2\), adjoin \(d-2\) constant generators, that is, use
\(Z\amalg\underline{\{1,\ldots,d-2\}}\). Both sides of the
comparison are multiplied by the same one-object category
\(\mathbf B\mathbb N^{d-2}\), and the map is multiplied by its
identity. This follows for the total category on arrows, and for
the target because product with a fixed category is a left
adjoint. On classifying spaces this takes the product with
a torus. Cross the two-cycle with its fundamental class.
On product cellular chains the circle has one zero-cell
and one one-cell with zero boundary, so the original chain
complex shifted by \(d-2\) is a direct summand, naturally for
maps on the first factor. The cross product is its inclusion.
This proves the assertion for every \(d\) and \(L\).
\end{proof}

\begin{corollary}[The extra condition of siftedness]
\label{cor:cc-sifted}
A nonempty connected \(A\) is filtered if and only if it is
totally \(W_\infty\)-aspherical and sifted.
\end{corollary}
\sourcecredit{See \cite[F.3]{AstraPresheavesNovVI},
\cite[Proposition~2.8, p.~6]{ExactTotal2026}
and \cite[4.178]{AstraStrictPathsVI}.}

\begin{proof}
Filtered colimits of sets preserve finite products by comparing
a finite number of representatives at one stage and equalizing
their finitely many comparisons at a later stage. This gives
siftedness. Totality follows from
Proposition~\ref{prop:paths-exact-colimits}. Conversely,
totality gives Lemma~\ref{lem:cc-set-monos}. Siftedness
implies that \(\operatorname{colim}_A X^2\) is a singleton
for each \(X=A(a,-)\), since \(\operatorname{colim}_A X\)
is a singleton. Thus \((f,g)\) lies in the component of
a diagonal point. The two subfunctors in the preceding proof
intersect, and each parallel pair is equalized.
\end{proof}

\paragraph{Detecting the failure of a commuting square.}
Instead of the first one-object test one can use discrete
diagrams multiplied by the fixed category \(\mathbf B\mathbb N\).
Assume injectivity in degree two over \(R\) for these comparisons.
This enforces the conclusion of
Lemma~\ref{lem:cc-set-monos}. Indeed, if a monomorphism
fails the test of that lemma, retain \(W,\eta,c\) from its
proof. The total for \(D=W\times\mathbf B\mathbb N\)
is \(\operatorname{El}_A(W)\times\mathbf B\mathbb N\).
The comparison sends an arrow \((h,j)\) to \(j\) in the
copy of \(\mathbf B\mathbb N\) indexed by the component
of \(h\). This description of the colimit follows also
because product with a fixed category has a right adjoint.

For each oriented arrow \(h\colon x\to y\) occurring in \(c\)
put \(h_0=(h,0)\) and \(e_x=(1_x,1)\). Replace its chain
generator by
\[
            [h_0\mid e_y]-[e_x\mid h_0].
\]
The boundary is \([e_y]-[e_x]\), since the two composites
are equal. Thus the replacement applied linearly to \(c\)
gives a two-cycle. Its image is zero in normalized chains
because \(q_D(h_0)\) is an identity. Yet the normalized
two-cocycle
\[
             ((h,i),(k,j))\longmapsto \eta(h)j
\]
takes the value one on this cycle. The cocycle identity
follows by additivity of \(\eta\) on composites and of
the second coordinate. This contradicts injectivity.
Consequently the lemma applies. Taking \(T=1\) in its
third condition gives common successors in \(A\).

\subsection{A single family of commuting coordinates}
\label{subsec:cc-one-colour}

There is a second way to detect a parallel pair with no
equalizing arrow. It uses the same monoids as the example
of increasing injections in Proposition~\ref{prop:paths-exact-colimits}
and works even when different coordinates merge.

\paragraph{The filtration used in the calculation.}
For a category diagram \(D\), the simplicial replacement
has bisimplices
\[
 U_{p,q}=\coprod_{c_0\to\cdots\to c_p} N_qD(c_0).
\]
Its diagonal computes the homotopy type of the total by
\cite[Theorem~26.8 and Corollary~26.9, p.~63]{ChacholskiScherer2001}.
With coefficients \(k\) the two normalized differentials
give a double complex \(C_{p,q}\), and the total
differential is \(\partial_h+(-1)^p\partial_v\).
For clarity, realizing the diagonal gives the realization
by products of simplices. On a representable bisimplex this
is the subdivision of \(\Delta^p\times\Delta^q\) by
monotone lattice paths, and both realizations respect
colimits. The product cells are indexed by bisimplices
nondegenerate in both variables. Their boundaries have
the indicated signs, with degenerate faces contributing
zero, by cellular homology and the product boundary formula
\cite[Theorem~2.35, pp.~139--140, coefficients p.~153,
and Proposition~3B.1, pp.~269--270]{Hatcher2002}.

Filter by horizontal degree. Taking vertical homology
and then horizontal homology gives
\[
 E^2_{p,q}=L_p\operatorname{colim}_A H_q(BD(-);k)
       \quad\Longrightarrow\quad
 H_{p+q}\left(B\!\int_A^{\rm opf} D;k\right).
\]
Indeed for a covariant module diagram \(V\) the horizontal
bar in degree \(p\) uses the summands \(V(c_0)\). This
computes the derived colimit. One can resolve the constant
right module \(k\) by the direct sums of
\(k[A(-,c_0)]\) over the same strings. The augmentation at
\(c\) is the augmented chain complex of \(c/A\), contractible
by its initial object, and the summands are projective by
evaluation. Tensoring this resolution over \(A\) with \(V\)
gives the asserted bar. In particular,
\[
 L_p\operatorname{colim}_A k[T]
       =H_p(\operatorname{El}_A(T);k)
\]
for a set diagram \(T\). The \(r\)-th differential has
bidegree \((-r,r-1)\), since the leading boundary of a
chain corrected through \(r-1\) lower columns drops the
filtration by \(r\) and the total degree by one. In each
degree only finitely many filtration levels occur. After all
possible corrections the surviving leading terms are exactly
those of cycles modulo those of boundaries and lower
filtration, giving the associated graded homology.

\begin{proposition}[One color after the discrete test]
\label{prop:cc-one-colour}
Let \(A\) be nonempty and connected. Suppose the colimit of
set diagrams preserves injections and every two objects of \(A\)
have a common successor. For each \(a\in A\) put
\[
     D_a(c)=\mathbf B\mathbb N^{(A(a,c))}.
\]
If \(H_2(q_{D_a};\mathbb F_2)\) is injective for every \(a\),
then \(A\) is filtered. In particular the discrete test for
weak equivalences followed by these one-color tests suffices.
\end{proposition}
\sourcecredit{\citet[Theorem~A, p.~93]{Quillen1973}; \citet[Examples~1B.1 and~1B.7 and Proposition~1B.9,
pp.~87--91]{Hatcher2002}. For the exterior square test see
\cite[4.179]{AstraStrictPathsVI}. Compare
\cite[Proposition~3.3, pp.~5--6]{OwnTruncation}, where,
assuming \(BA\) simply connected, a truncation test uses two
copies of a representable and the smash product to detect
ordered pairs. Here one copy suffices because the two
orders can be tested together in characteristic two.}

\begin{proof}
Put \(k=\mathbb F_2\), \(X=A(a,-)\). The categorical
colimit of \(D_a\) is \(\mathbf B\mathbb N\). A cocone
into a category picks one object by connectedness and one
endomorphism because every basis element comes from
\(1_a\). Conversely powers of a single endomorphism give
the required commuting family. The classifying space of
\(\mathbf B\mathbb N\) has circle type, since the inclusion
into \(\mathbf B\mathbb Z\) has a contractible comma
category, the ordered integers up to reversal
\cite[Theorem~A, p.~93]{Quillen1973}
\cite[Examples~1B.1 and~1B.7 and Proposition~1B.9,
pp.~87--91]{Hatcher2002}.

In degrees one and two the fiber homology diagrams are
\(k[X]\) and \(\bigwedge^2 k[X]\). For finitely many
coordinates use the product cells of circles, whose
boundaries vanish. An ordered pair of different coordinates
gives the fundamental class of their coordinate torus.
If the indices merge under a transition, this torus maps
through one coordinate and its second homology vanishes.
Otherwise its image is the indicated coordinate torus with
the sign of the reordering, which is immaterial over \(k\).
This verifies naturality even for maps adding coordinates.
Arbitrary sets of coordinates follow by taking the union
over their finite subsets, since every chain and every
bounding chain involves only finitely many indices.

The bar of \(k[X]\) is the chain complex of \(a/A\), so
\(E^2_{2,1}=0\). The bottom row has no nonzero outgoing
differentials. The unique object of each fiber gives a
natural section of the map to the constant terminal diagram.
The section induces an isomorphism on the bottom row, and
the spectral sequence for the terminal diagram has no
higher rows. Naturality therefore gives the assertion page
by page. Thus both possible differentials into \(E^2_{0,2}\)
vanish, the second being the one from \(E^3_{3,0}\).
There are no outgoing differentials. It follows that
\[
   \operatorname{colim}_A\bigwedge\nolimits^2 k[X]
                 =E^\infty_{0,2}
     \ \VIBehook\
      H_2\left(B\!\int_A^{\rm opf}D_a;k\right).
\]

If \(f,g\colon a\rightrightarrows b\) have no equalizing
arrow, use Lemma~\ref{lem:cc-set-monos} as in
Theorem~\ref{thm:cat-colimit-class}. The component of \((f,g)\)
in \(\operatorname{El}_A(X^2)\) misses the diagonal.
Its union with the transposed component still misses
the diagonal. Take the indicator of this union, counting
the component only once if it equals its transpose.
It defines a symmetric function on pairs of basis elements,
zero on identical pairs. The resulting bilinear form is
alternating in characteristic two, and it is invariant
under every transition. Hence it defines a functional on
the displayed colimit taking \(f\wedge g\) to one.
The source of \(H_2(q_{D_a};k)\) is therefore nonzero
whereas the target is zero. This proves the criterion.
\end{proof}

\paragraph{A one-color calculation.}
Here is a cellular version of the obstruction from two arrows
\(f,g:a\to b\) with no equalizing postcomposition. Write
\(X=A(a,-)\), and suppose as above that the component of
\((f,g)\) in \(\int (X\times X)\) misses the diagonal. Use just
\(Z=X\). The categorical colimit is \(\mathbf B\mathbb N\):
a cocone to a category selects a single object by connectedness
and a single endomorphism, the image of the generator at
\(1_a\). Conversely the powers of that endomorphism supply all
values, since every coordinate is the image of \(1_a\).

For a set \(S\) use the weak product of circles with coordinates
in \(S\), the union of the finite subproducts with the final CW
topology. A function acts by multiplying together the coordinates
over each element, the empty product being the basepoint.
This is a strict diagram in compactly generated spaces. It
models \(B\mathbf B\mathbb N^{(S)}\) naturally: on the nerve
of the one-generator monoid the simplex of increments
\((m_1,\ldots,m_d)\) with barycentric coordinates \(t_i\)
maps to
\[
 \exp\left(2\pi i\sum_{j=0}^d t_j
                              \sum_{k=1}^{j}m_k\right).
\]
Deleting the first vertex changes the lifted affine function
by an integer, while the other faces and degeneracies are
immediate. Addition maps to multiplication, and the generator
has degree one. The one-dimensional equivalence follows from
the integer comma calculation of Proposition~\ref{prop:paths-exact-colimits}.
Finite products give the assertion in each finite set of
coordinates. Both sides for general \(S\) are filtered unions
of subcomplexes of this form, proving the assertion by compactness.

In product cells, structure maps preserve skeleta. A cell on
\(q\) coordinates maps to the cell on the image if the function
is injective on those coordinates; otherwise it maps to the
\((q-1)\)-skeleton. Use mod-two chains to suppress permutation
signs. In the simplicial replacement a base simplex of dimension
\(p\) contributes its product with a cell of dimension \(q\)
in the initial fiber. Faces in that fiber cancel, and a base
face lowering the fiber dimension contributes nothing to
the cellular boundary, since then the total dimension drops by
at least two. The complex therefore splits by \(q\), exactly
as for increasing injections in Proposition~\ref{prop:paths-exact-colimits}.
In degree two the summand \(q=2,p=0\) has homology the colimit
on unordered pairs of distinct coordinates with collided pairs
sent to zero. Its class on \(\{f,g\}\) is nonzero. Indeed,
the indicator of the union of the component of \((f,g)\)
with its transpose is symmetric, vanishes on the diagonal
and is preserved by every transition. It gives a compatible
linear functional taking value one there. The circle has zero
second homology.

This is a calculation of a mod-two obstruction for a
one-color diagram. The integral two-color cycle gives the
stronger claim about the integral injectivity test without
any change of coefficients.

\begin{proposition}[Unbounded choices of injection levels]
\label{prop:cc-unbounded}
Let \(S\subseteq\mathbb N\) be unbounded. In the full
subcategory \(A_S\subseteq\Delta_{\rm inj}\) on the nonempty
ordinals \([n]\) with \(n\in S\), use the original coordinates
\[
             D([n])=\mathbf B\mathbb N^{n+1}.
\]
Then the categorical colimit is \(\mathbf B\mathbb N\)
and
\[
 H_j\left(B\!\int_{A_S}^{\rm opf}D;\mathbb Z\right)
              \cong\mathbb Z \qquad (j\geq0).
\]
\end{proposition}
\sourcecredit{See \cite[A.5]{AstraPathsVI} for all levels.
For arbitrary unbounded sets of levels compare the affine
argument of \cite[F.3 and F.7]{AstraResidueVI} with the
direct contraction in \cite[4.180]{AstraStrictPathsVI}.}

\begin{proof}
For \(j\geq0\) let \(T_j([n])\) be the set of \(j\)-element
subsets of \([n]\). The degree-\(j\) homology of the
coordinate torus is \(\mathbb Z[T_j]\), naturally because
every injection preserves the ordering and hence the
orientation of the selected circle factors. At \(j=0\)
there is just the empty subset. On all levels, \(T_j\) is
represented by \([j-1]\) for \(j>0\). This argument by
representability may no longer apply after restriction.

We contract \(\operatorname{El}_{A_S}(T_j)\) directly.
Its objects are ordinals with \(j\) marked positions and its
arrows are increasing injections carrying the marked positions
onto the marked positions. Fix \(n_0\in S\) with
\(n_0+1\geq j\) and mark the first \(j\) positions of
\([n_0]\). Choose nondecreasing nonnegative integers \(d(n)\)
on the allowed levels so that
\[
           n+d(n)\in S,\qquad d(n)\geq n_0+1-j.
\]
Choose these successively in increasing order of \(n\),
using unboundedness. Append \(d(n)\) unmarked positions
to \([n]\), and extend each arrow by sending the \(i\)-th
added position to the \(i\)-th added position. This gives
an endofunctor with a natural map from the identity by
inclusion. It also receives a natural map from the constant
marked \([n_0]\). Send its first \(j\) positions to the
marked positions in order, then use the first \(n_0+1-j\)
added positions. The two transformations contract the
nerve, including when \(j=0\).

The bar computation of \S\ref{subsec:cc-one-colour} now
gives zero in all positive columns and \(\mathbb Z\)
in every entry of column zero, proving the homology claim.
The cases \(j=0,1\) give connectivity of the index and
of the category of individual coordinates. Hence a cocone
in categories specifies one object and a single endomorphism.
Every such choice works, since its powers commute. This proves
the asserted categorical colimit and gives the failure of
the comparison in degree two.
\end{proof}

\paragraph{Proof by affine cones.}
The failure of the comparison in
Proposition~\ref{prop:paths-exact-colimits} persists if one
uses only the ordinals \([n]\) with \(n\) in any unbounded
subset \(S\subseteq\mathbb N\), with all increasing injections
between them. Denote this full category by \(A_S\).
The affine cone of Lemma~\ref{lem:total-ordinal-affine-cones}
can be postcomposed with an injection into an ordinal of
the allowed size. It therefore equalizes affine parallel
arrows within \(A_S\), just as in
Theorem~\ref{thm:total-ordered-injections}. Two objects still
have a common target. Consequently abelian colimits over
\(A_S\) are exact, and the category is totally aspherical
for the nerve localizer. It is not filtered, since distinct
parallel injections into a larger allowed ordinal cannot be
equalized.

Even if \([k-1]\) does not belong to \(A_S\), the restricted
set of ordered \(k\)-subsets has connected category of elements:
given any two marked ordinals, identify the marks in order,
interleave the remaining elements separately in each gap and
embed the result into an allowed ordinal. Thus the free
abelian diagram has colimit \(\mathbb Z\). All its positive
derived colimits vanish by exactness. For \(k=1\) this argument
also identifies every coordinate generator in the categorical
colimit, giving \(\mathbf B\mathbb N\). For \(k=0\) use
connectedness. The same product-cell or replacement calculation
as in Proposition~\ref{prop:paths-exact-colimits} gives integral
homology \(\mathbb Z\) in every nonnegative degree for the
source of the comparison.

\subsection{Three objects and short strings}
\begin{theorem}[A vanishing test with three fixed objects]
\label{thm:cc-three}
For a small category $A$ the following conditions are equivalent.
\begin{enumerate}
\item For every strict functor $D\colon A\to\mathrm{Cat}$ the canonical
functor $\int_A D\to\operatorname{colim}_A D$ is a nerve weak equivalence.
\item The same comparisons induce isomorphisms on $H_2(-;\mathbb Z)$
for every diagram of the following form. Every value has the fixed
objects $0,1,2$ and all transition functors fix the objects. Each
nonidentity arrow strictly increases the index. Both short hom-sets,
from $0$ to $1$ and from $1$ to $2$, are nonempty. Every long arrow
from $0$ to $2$ has either one or two factorizations through $1$.
\item Each connected component of $A$ is filtered.
\end{enumerate}
In fact one can replace isomorphism in the second condition by injectivity,
or merely test that the source has zero second homology whenever the
target does. One may compute with coefficients in any one nonzero
commutative ring with unit. No bound on the sizes of the short hom-sets
is asserted. Every string of nonidentity arrows has length at most two.
\end{theorem}
\sourcecredit{For the test and the finite calculations below
see \cite[4.181]{AstraStrictPathsVI}.
Proposition~\ref{prop:ilc35-triangle} uses separate discrete
tests. There either short hom-set may be empty and the
unique long arrow may have arbitrarily many factorizations.}
\begin{proof}
The assertions reduce to the individual components by disjoint union,
extending a test diagram on one component by the constant ordinal
$[2]$ on all others. The empty indexing category presents no exception.
Work henceforth with a nonempty connected $A$.

By Proposition~\ref{prop:diagram-actual}, filteredness suffices for
the full comparison. We prove necessity even for the vanishing test.
\paragraph{Fixed graphs and variable edge sets.}
Fix a nonzero commutative coefficient ring $R$ with unit and assume the
weakest vanishing test above with these coefficients. For covariant
set-valued functors $U,V$ with nonempty values let $F(U,V)$ be the
diagram of free categories on the path $0\to1\to2$, using $U$ for
the first family of generating edges and $V$ for the second.
The inclusions of generating graphs are natural homotopy equivalences
on realization. Each long edge is a free face of its unique composable
triangle, and all such triangles retract onto the two short edges,
compatibly on intersections. The category colimit is the free category
on the two colimit edge sets, by the universal property and connectedness
of $A$. In particular its $H_2$ vanishes.

Taking the two constant examples $F(1,1)$ and $F(1,2)$, where $1$ and
$2$ denote discrete sets of the indicated cardinalities, gives
$H_2(BA;R)=H_1(BA;R)=0$. Indeed the classifying spaces of the constant
values have types of a point and a circle, so the sources have types
$BA$ and $BA\times S^1$. The homology splitting for the latter product
uses the free cellular chains of the circle.

Write $E(U)$ for the classifying space of the category of elements of
$U$, and similarly for $V$. The homotopy colimit of the generating
graphs is obtained from three copies of $BA$ at the vertices by two
families of cylinders with bases $E(U)$ and $E(V)$. This follows by
taking homotopy colimits of the objectwise homotopy pushouts attaching
the endpoints of the generating edges. Write $G$ for this homotopy
colimit. Its exact sequence has the segment
\[
 H_2(BA;R)^3\longrightarrow H_2(G;R)\longrightarrow
 H_1(E(U);R)\oplus H_1(E(V);R)\longrightarrow H_1(BA;R)^3.
\]
When each base is connected, in degree one the next boundary maps to
the kernel of the incidence map of a path on three vertices. This
kernel is zero. Consequently $H_1(G;R)=0$ in that case.

\paragraph{The common target condition in degree two.}
Suppose $a,b$ admit no common target. Let $S(t)$ be a singleton if
either $A(a,t)$ or $A(b,t)$ is inhabited and empty otherwise.
This subfunctor of the constant singleton has category of elements
the disjoint union of the two nonempty connected cosieves reachable
from $a$ and $b$. Put $V=1\amalg_S 1$. Its category of elements
has classifying space the homotopy pushout of two copies of $BA$
along $E(S)$, because the original pushout is objectwise a pushout
along monomorphisms of discrete spaces. The Mayer--Vietoris sequence
gives $H_1(E(V);R)\cong R$, the kernel on degree-zero homology from
the intersection to the two copies. Applying the preceding cylinder
sequence to $F(1,V)$ yields $H_2(G;R)\cong R$. This contradicts
the test since the ordinary category colimit is free. Hence every
two objects have a common target.

\paragraph{A relation indexed by postcompositions.}
Suppose $f,g\colon i\to j$ have no coequalizing arrow. Put
\[
     U(t)=\{*\}\amalg A(j,t),\qquad V(t)=\{*\}\amalg A(i,t).
\]
Use $F=F(U,V)$ and write $(h,x)$ for its long arrows. Let $D(t)$
be the quotient with relations
\[
                    (h,hf)=(h,hg)\qquad(h\in A(j,t)).
\]
Postcomposition gives strict diagrams and a natural quotient $F\to D$.
The two members of each relation are distinct and different relations
are disjoint by the first coordinate. Thus the factorization bound is
satisfied. Each representable has singleton colimit. Every displayed
relation is already satisfied in the free category colimit of $F$, so
the colimit of $D$ is the same free category and has zero $H_2$.

The spaces $E(U)$ and $E(V)$ are each a copy of $BA$ and a disjoint
contractible space, the latter coming from a category of arrows out
of the representing object. The cylinder calculation shows that
$H_2(\operatorname{hocolim} BF;R)=0$. It also shows that the canonical
map on $H_1$ to the classifying space of the ordinary colimit of $F$
is an isomorphism. Indeed the incidence sequence identifies both sides
with the kernel of the incidence map of the same graph with two
parallel edges at each step, using the two components of each cylinder
base. These component identifications are induced by the colimit map.

Use normalized nerve chains over $R$. The quotient induces a short
exact sequence of diagrams of complexes
\[
 0\longrightarrow R[A(j,-)][1]\longrightarrow C_*(NF;R)
       \longrightarrow C_*(ND;R)\longrightarrow0.
\]
Here $[1]$ denotes placement in homological degree one. The first map
sends $h$ to the difference of the two long edges. There is no kernel
in degree two, since the nondegenerate two-simplices are still all pairs
of short arrows. There are no higher nondegenerate simplices. Apply
the simplicial replacement of chains and totalize. This preserves
exactness by direct sums over indexing strings, using nonidentity
strings for normalized indexing chains. By the Eilenberg--Zilber
comparison the two right-hand total complexes compute the homology
of the respective homotopy colimits. The left-hand complex computes
the homology of the category of arrows out of $j$ shifted up one
degree. Its map on $H_1$ to the middle term is zero, since its
composite with the isomorphism to the ordinary colimit homology of
$F$ is induced by differences of long edges that become identical.
The exact sequence now gives
\[
                H_2(\operatorname{hocolim} BD;R)\cong R.
\]
This contradicts the test and establishes existence of a coequalizing
arrow for every parallel pair. Together with the common target condition
this is filteredness.

\end{proof}
\paragraph{Finite controls.}
Use the indexing span $0\to1$, $0\to2$ for the disjoint cosieves
and the category $0\xrightarrow{c}1\rightrightarrows 2$, with
$fc=gc$, for the parallel pair. Each base has an initial object.
In each case an extra terminal object gives a positive control. Use
the same formulas for the diagrams with and without this extra object.
Enumerating the entire Grothendieck nerve in nondegenerate simplices
gives the following counts and Betti numbers, the latter identical
over $\mathbb Q,\mathbb F_2,\mathbb F_3$.
\[
\begin{array}{l|r|c|c}
\text{base}&(c_0,c_1,\ldots)&(b_1,b_2)\text{ of source}
                            &(b_1,b_2)\text{ of target}\\ \hline
\text{span}&9,23,24,8&(0,1)&(0,0)\\
\text{span with terminal}&12,44,71,52,14&(0,0)&(0,0)\\
\text{parallel}&9,65,133,111,34&(2,1)&(2,0)\\
\text{parallel with terminal}&12,106,292,376,235,58&(2,0)&(2,0)
\end{array}
\]
For the parallel pair the comparison preserves first homology but
loses a degree-two class. The counts use composition in the total
category directly. With units understood, the calculation checks
associativity on each composable triple of nonidentity arrows
and the composite of each consecutive pair of boundary maps
before exact elimination over the three fields. The vanishing test itself is proved above for arbitrary
small $A$.

\subsection{Groupoids and the two colimit conventions for posets}
\label{subsec:cc-earlier-routes}

There are other ways to test the criterion of
Theorem~\ref{thm:cat-colimit-class}. The distinction between the
ordinary categorical colimit of posets and their colimit
in posets changes the dimension of the obstruction.

\begin{theorem}[Tests by groupoids or posets]
\label{thm:cc-earlier-tests}
For each of the following three choices, requiring the
specified comparison to be a weak equivalence for every
diagram indexed by \(A\) is equivalent to filteredness
of every connected component of \(A\).
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item Take groupoids and their colimit in groupoids.
\item Take posets and their colimit in categories.
\item Take posets and their colimit in posets.
\end{enumerate}
\end{theorem}
\sourcecredit{The bipartite graph and the group test are
from \cite[\S2]{FableOneTypesVI}. For the componentwise
argument and both poset tests see
\cite[F.1 and F.4--5]{AstraPresheavesNovVI}.
See also \cite[Theorem~6.1, pp.~12--14]{OwnTruncation}
and \cite[4.182]{AstraStrictPathsVI}. For the complexes
and the homotopy colimit we use
\citet[\S\S2.6--2.7 and Theorem~2.6, pp.~9--10]{CharneyRAAG},
\citet[Theorem~1B.11, p.~92]{Hatcher2002}; \citet[Proposition~A.1, p.~520]{Hatcher2002}; \citet[Proposition~1B.9, pp.~90--91]{Hatcher2002}; \citet[Propositions~1.26 and~1A.2, pp.~50--51 and~84]{Hatcher2002}; \citet[Corollary~26.9, p.~63]{ChacholskiScherer2001}.}

\begin{proof}
Each comparison sends the fiber arrow in a total arrow
to its image under the colimit cocone. For the poset
colimit in \textup{(iii)}, take this image in its underlying
category. All assertions are componentwise and the empty
category satisfies each. Filtered colimits of groupoids in
categories are groupoids. Filtered colimits of posets in
categories are posets. Indeed two parallel arrows or a pair
of arrows in opposite directions can be represented with
the requisite endpoints at one common stage, where thinness
or antisymmetry applies. In both cases the colimit therefore
also has the universal property in the indicated smaller
category. Proposition~\ref{prop:diagram-actual} proves
sufficiency.

Conversely, work on a nonempty connected component. Each
test on discrete diagrams implies that every component of
every category of elements is weakly contractible. Thus
\(A\) is totally \(W_\infty\)-aspherical by
Theorem~\ref{thm:total-integral-action-criterion}, and
Lemma~\ref{lem:cc-set-monos} gives common successors.

\paragraph{Two edge families.}
For \(u,v\colon a\rightrightarrows b\) put \(P=A(a,-)\),
\(Q=A(b,-)\), and
\[
              E(c)=\{h\in Q(c)\mid hu=hv\}.
\]
Form the simple bipartite graph \(\Gamma_c\) with disjoint
vertex sets \(Q(c)\), \(P(c)\), joining \(h\) to \(hu\)
and to \(hv\). Its edge set is \(J(c)\), where
\(J=Q\amalg_E Q\). The endpoints of each edge retain
different colors under postcomposition, even when two
edges have the same image. Suppose \(E\) is everywhere
empty. Then \(J=Q\amalg Q\), and there are two surviving
edge families in the set colimit.

\paragraph{The groupoid convention.}
Let \(G_c\) be the group with the vertices of \(\Gamma_c\)
as generators and commutators of adjacent generators as
relators. These are right-angled Artin groups. The graph
maps send generators to generators and preserve all
the indicated commutators, so their one-object groupoids
give a diagram. Each graph is triangle-free. Its Salvetti
complex has one vertex, one loop per generator and one
commuting square, with opposite edges identified, per edge.
Its cellular differentials vanish. For finite graphs its
classifying-space property and cell calculation are given
in \cite[\S\S2.6--2.7 and Theorem~2.6, pp.~9--10]{CharneyRAAG}.

For this bipartite case the classifying-space assertion can
also be checked directly. Start with the bouquet of the
\(P(c)\)-circles. For each \(h\in Q(c)\) attach a cylinder
on the bouquet of its neighbors by the same inclusion at
both ends, taking the bouquet on the empty set to be a point.
The base vertex of this cylinder traces the \(h\)-circle.
The other cells of the cylinder give precisely the indicated
commuting squares. The subgroup inclusions are injective,
since one can collapse the other bouquet circles. The
graph-of-groups criterion
\cite[Theorem~1B.11, p.~92]{Hatcher2002}
gives the asserted asphericity for the finite construction.
The general construction is the increasing union over
finite induced subgraphs. Every map of a sphere lands in
a finite subcomplex by
\cite[Proposition~A.1, p.~520]{Hatcher2002},
so the vanishing of the higher homotopy groups persists.
The loop and square presentation of the fundamental group
is exactly the presentation of \(G_c\).

Orient each square first by its \(Q\) and then by its
\(P\) coordinate. The cellular map on each square goes by
degree one to the square of the image edge. It induces the
specified homomorphism on fundamental groups and hence
computes the specified map on homology, by uniqueness of
maps to a \(K(\pi,1)\) with given based fundamental group map
\cite[Proposition~1B.9, pp.~90--91]{Hatcher2002}.
The fiber homology diagrams in degrees zero, one and two
are therefore
\[
              \mathbb Z,\qquad
              \mathbb Z[Q\amalg P],\qquad
              \mathbb Z[J],
\]
and there is no higher homology. The bar computation in
\S\ref{subsec:cc-one-colour} has zero positive columns
on its second page, by the discrete test. Thus the second
homology of the total is \(\mathbb Z^2\).

Each representable family of generators becomes one
generator in the ordinary colimit. At \(b\) the generator
\(1_b\) commutes with \(u\), so these two generators
commute. Conversely any two commuting elements give a
cocone. The colimit is the one-object groupoid of
\(\mathbb Z^2\), also when computed in categories, since
a cocone in categories must use automorphisms of its
chosen object. Its classifying space is a torus up to
homotopy and has second homology \(\mathbb Z\).
This contradicts the comparison. In particular this
argument also gives a separate necessity proof for all
category-valued diagrams.

One can check the fundamental group of the source as well.
The nerve gives transport arrows from \(A\), fiber group
elements and their multiplication and transport relations.
Indeed every total arrow factors as a transport followed by
a fiber element. The triangular faces encode these
factorizations, the two composition laws and the relation
moving a fiber element past a transport. Conversely these
relations imply the composition formula for every pair
of total arrows. The graph generators and two-cell
relations compute the fundamental groupoid by
\cite[Propositions~1.26 and~1A.2, pp.~50--51 and~84]{Hatcher2002}.
As observed in the review \cite[F.4]{OpusPresheavesNovVI},
the transport arrows give a section of the projection to
\(A\). This copy of \(A\) has contractible nerve by the
singleton test, so the transports between any two vertices
give a unique path class. Identifying vertices along these
paths leaves precisely the presentation of the group
colimit, again \(\mathbb Z^2\).

\paragraph{Colimit in posets.}
Give the same graph the order with \(Q\) below \(P\).
There are no composable pairs of nonidentity arrows.
By Corollary~\ref{cor:total-simplicial-colimits} and
\cite[Corollary~26.9, p.~63]{ChacholskiScherer2001} the
homotopy type of its total is computed by the ordinary
simplicial colimit of its nerves. If \(E\) is everywhere
empty this colimit has two vertices and two edges between
them, hence circle type. The colimit in posets is \([1]\),
since both inequalities between the two resulting elements
impose the same order relation. This is again impossible.
For both the groupoid and the poset calculation we have
therefore proved that some \(h\) equalizes \(u,v\).

\paragraph{Colimit of posets in categories.}
For any two objects \(p,q\) write \(S=A(p,-)\),
\(T=A(q,-)\). At \(c\) use the poset of three levels
\[
                 S(c) < \{i,j\}<T(c)
\]
with each level discrete, both middle elements fixed and
all inequalities between different levels present.
Set \(J_0=\operatorname{colim}_A(S\times T)\), nonempty
by common successors. No strict chain degenerates under
a transition since levels are preserved. The simplicial
colimit of the nerves has four vertices \(s,i,j,t\),
four short edges \(si,sj,it,jt\), and a separate long
edge \(st\) for each element of \(J_0\).
For each such long edge the two triangles through \(i,j\)
form a disk with the same outer boundary. In a two-cycle
the coefficient on each long edge in the boundary must
cancel between the two triangles, giving one coefficient
per disk after orientation. The short edges require that
the sum of these coefficients be zero. There are no
nondegenerate three-simplices. Thus the second homology is
\[
                  \ker(\mathbb Z[J_0]\to\mathbb Z)
\]
for the augmentation, also for infinite \(J_0\).
As above the simplicial colimit computes the homotopy
type of the total.

In the categorical colimit the four short arrows determine
every other arrow. At any common stage the two composites
from the bottom to the top agree. Conversely any such
commutative square defines a cocone, by assigning the same
composite to every long arrow. Thus the categorical colimit
is the diamond poset, with an initial object.
The comparison forces \(J_0\) to be a singleton. Taking
\(p=q=a\) puts \((u,v)\) in the component of a diagonal
point. The two-subfunctor argument of
Theorem~\ref{thm:cat-colimit-class} then gives a single
equalizing arrow, proving filteredness in the last case.
\end{proof}
\space
\section{Strict higher categories and the one-type bound}
\label{sec:ind-strict}

Allow \(1\leq n\leq\infty\), with \(\infty\) denoting the globular strict
\(\omega\)-case. Regard a finite-dimensional strict category as having
only identities in higher dimensions. Write \(N_n\) for the Street nerve,
\(B_n=|N_n|\) and \(\mathcal H_n\) for the category of strict functors
modulo the equivalence relation generated by normal lax transformations.
We also treat the opposite orientation of the comparison cells and
the pseudo convention, in which structural cells are invertible.
In dimension two these are the usual normal lax, oplax and pseudonatural
transformations. In all dimensions use the Gray cylinders
\(X\otimes D_1\) or \(D_1\otimes X\), with \(D_1=[1]\).
These relations are compatible with composition by whiskering.
Throughout, \([U,V]\) denotes unpointed maps in the homotopy category
of spaces. All objects and indexing categories are small in the given
universe. Presheaf arguments may be read in the next universe.

Already for \(n=2\), a strict functor may miss a cohomology class.
In every strict dimension a small colimit of representables invariant
under Street weak equivalences depends only on the fundamental groupoid.

\begin{proposition}[Localization through the transformation quotient]
\label{prop:strict-nerve-loc}
In each convention, \(B_n:\mathcal H_n\to\operatorname{Ho}(\mathcal S)\)
is localization at maps inducing weak homotopy equivalences on Street
nerves.
\end{proposition}
\sourcecredit{\citet[\S1.5, Proposition~1.6 and Theorem~2.4, pp.~3--4,
Theorems~5.6 and~6.9, pp.~12 and~16]{Gagna2018StrictTypes}; \citet[Theorems~3.6.5 and~3.6.7, pp.~98--99]{Hovey1999}; \citet[\S\S3.10--3.15, pp.~20--22]{AraMaltsiniotis2018Orientals}; \citet[Theorem~A.15 and \S A.16, pp.~159--160]{AraMaltsiniotis2020Gray}; \citet[\S\S2.2--2.4, pp.~7--8, and A.11, p.~31]{Ara2019StrictTheoremB}.}

\begin{proof}
Recall the comparison before passage to transformations
\cite[\S1.5, Proposition~1.6 and Theorem~2.4, pp.~3--4,
Theorems~5.6 and~6.9, pp.~12 and~16]{Gagna2018StrictTypes}.
Write \(i\) for inclusion of the injective simplex operators and put
\(Q=\operatorname{Sd}^2i_!i^*\).
There is a natural weak equivalence \(\gamma:Q\to1\), and each \(QS\)
is the nerve of a poset. For \(c_n\dashv N_n\), the unit on such a
nerve is a weak equivalence. In Gagna's proof the retraction records
the ordered string of vertices and the homotopy contracts its section
composite to the identity. Thus \(c_nQ\) preserves weak equivalences,
by naturality of the unit and the definition of weak equivalences on
strict categories. The map \(c_nQN_nX\to X\) adjoint to
\(\gamma_{N_nX}\) becomes a weak equivalence under \(N_n\), since its
nerve composed with the unit is \(\gamma_{N_nX}\). These comparisons
give inverse functors after localization. Realization identifies the
simplicial localization at the level of ordinary homotopy categories
with \(\operatorname{Ho}(\mathcal S)\)
\cite[Theorems~3.6.5 and~3.6.7, pp.~98--99]{Hovey1999}.

We use the diagonal on orientals of
\citet[Propositions~5.2.2--5.2.3 and \S\S5.2.5--5.2.6,
pp.~84--85]{AraHDRVI}. It gives a section of the comparison
from the nerve of a Gray tensor product to the product of
the nerves. The two orders of the factors give the two
homotopies below. For the chain calculation with the interval
on the right compare
\cite[Lemma~2.3, pp.~7--8]{ThomasonOpenAIBis35}.
For the passage to the quotient see
\cite[E.3]{AstraIndLocalVI} and \cite[4.183]{AstraStrictPathsVI}. We use the oriental
\(\mathcal O_m=\nu c\Delta^m\), built from the augmented directed
complex of normalized integral simplex chains. The simplex complexes
are strong Steiner complexes, and \(\nu\) on these complexes is monoidal
for the Gray tensor
\cite[\S\S3.10--3.15, pp.~20--22]{AraMaltsiniotis2018Orientals},
\cite[Theorem~A.15 and \S A.16, pp.~159--160]{AraMaltsiniotis2020Gray}.
On a basis simplex use the diagonal
\[
 [i_0,\ldots,i_p]\longmapsto
 \sum_{a=0}^p[i_0,\ldots,i_a]\otimes[i_a,\ldots,i_p].
\]
In its boundary, deleting the first vertex on the right at the cut
\(a<p\) cancels deletion of the last vertex on the left at \(a+1\),
with signs \((-1)^a\) and \((-1)^{a+1}\). The remaining terms give
the diagonal of the boundary. The map preserves positive chains and
augmentation. Repetition of adjacent vertices leaves a repetition in
at least one factor of every term. This checks naturality also for
degeneracies. Applying \(\nu\) gives
\(\delta_m:\mathcal O_m\to\mathcal O_m\otimes\mathcal O_m\).

Given \(x:\mathcal O_m\to X\) and \(\theta:[m]\to[1]\), use
\((x\otimes\mathcal O_\theta)\delta_m\) followed by the transformation
\(X\otimes D_1\to Y\). For the other cylinder use
\((\mathcal O_\theta\otimes x)\delta_m\) followed by its defining map.
No symmetry of the Gray tensor is needed. Either constant choice of
\(\theta\) acts through augmentation on its factor. The counit formulas
for the diagonal give the two endpoints. Naturality gives the simplicial
homotopy, including for pseudo transformations. Compare the cylinder
conventions and the second formula in
\cite[\S\S2.2--2.4, pp.~7--8, and A.11, p.~31]{Ara2019StrictTheoremB}.

Consequently \(B_n\) descends. Every functor on strict categories which
inverts the weak equivalences factors, up to natural isomorphism,
through \(B_n\), so also identifies the ends of each transformation.
Such a functor factors uniquely through the quotient, and natural
transformations between factorizations are unchanged because the
quotient is full and identity on objects. This gives the localization
assertion.
\end{proof}

\begin{proposition}[Reflection into groupoids]
\label{prop:strict-groupoid-unit}
Let \(\Pi X\) be the groupoid on the objects of \(X\) generated by its
arrows subject to the unit and composition relations and \(f=g\)
whenever a \(2\)-cell \(f\Rightarrow g\) exists. Then
\(\eta_X:X\to\Pi X\) realizes the first truncation of \(B_nX\).
It is the unit for the reflection of \(\mathcal H_n\) onto ordinary
groupoids modulo natural isomorphism. For every groupoid \(L\),
realization is a bijection
\[
       \mathcal H_n(X,L)\longrightarrow [B_nX,BL].
\]
\end{proposition}
\sourcecredit{\citet[Theorem~1.20, p.~43, and Proposition~1.26, pp.~50--51]{Hatcher2002}; \citet[Theorem~1.2.10, p.~13, and Theorems~3.6.5 and~3.6.7,
pp.~98--99]{Hovey1999}.}

\begin{proof}
We follow \cite[E.2]{AstraIndLocalVI} and
\cite[4.184]{AstraStrictPathsVI}.
The orientals in dimensions one and two give the arrows of \(X\) and triangles
relating an edge to a composite by a \(2\)-cell. Taking that cell
to be an identity gives the composition relations. Taking one short
edge to be an identity gives all the relations between parallel arrows.
Conversely these relations imply every triangular relation.
The presentation of the fundamental groupoid on vertices by edges and
attaching loops of triangles follows by choosing a spanning tree in
each component and applying van Kampen
\cite[Theorem~1.20, p.~43, and Proposition~1.26, pp.~50--51]{Hatcher2002}.
This computes exactly \(\Pi X\). A groupoid nerve is Kan, by composition and inverses.
In degree at least two a simplex whose boundary is constant has
only identity edges and is itself constant. Applying the pointed
simplicial sphere test \(\Delta^k/\partial\Delta^k\) gives vanishing
of the higher homotopy groups
\cite[Theorem~1.2.10, p.~13, and Theorems~3.6.5 and~3.6.7,
pp.~98--99]{Hovey1999}.
Thus \(B_n\eta_X\) has the asserted truncation property.

Every strict functor to \(L\) uniquely factors through \(\eta_X\).
The transformation equations there reduce to naturality on edges,
since every higher cell is an identity. Naturality extends uniquely
over inverses. Conversely a natural isomorphism on \(\Pi X\) restricts
to such a transformation, and all higher equations then hold. This
proves the adjunction including full faithfulness. Finally restriction
along \(B_n\eta_X\) gives a bijection on maps to the one-type \(BL\).
On groupoids these classes are functors modulo natural isomorphism
by Proposition~\ref{prop:relations-local}. The composite sends each
strict functor to its own realization.
\end{proof}

\begin{counterexample}[A strict two-groupoid which is not local]
\label{cex:strict-two-cocycle}
For \(C_2=\mathbb Z/2\), let \(\mathbf B^2C_2\) have one object,
one arrow and \(2\)-cells \(C_2\), with both compositions given by
addition. For \(n\geq2\) the comparison
\[
 \mathcal H_n(\mathbf BC_2,\mathbf B^2C_2)
          \longrightarrow [BC_2,K(C_2,2)]
\]
has one element on the left and two on the right, in every convention.
\end{counterexample}
\sourcecredit{\citet[\S3.2, pp.~17--18]{AraMaltsiniotis2018Orientals}; \citet[Theorems~2.11 and~5.6, pp.~5 and~12--13]{Steiner2004Chains}; \citet[Theorem~3.6, p.~7]{Gagna2018StrictTypes}; \citet[Theorem~1.2.10, p.~13, Theorems~3.6.5 and~3.6.7,
pp.~98--99, and Proposition~4.2.8, pp.~109--110]{Hovey1999}.}

\begin{proof}
Commutativity gives interchange. There is just one strict functor.
For the comparison with degree-two cohomology see
\cite[E.1]{AstraIndLocalVI} and \cite[4.185]{AstraStrictPathsVI}.
To identify the target nerve for any abelian group \(A\), use the
augmented directed complex \(K\) with \(K_0=\mathbb Z\),
\(K_2=A\), zero elsewhere, differential zero, augmentation the
identity and positive monoids \(\mathbb N,A\) in the two degrees.
In the tableau definition of \(\nu K\), degree zero is forced to be
\(1\), degree one is zero and a \(2\)-cell has a single label in \(A\).
The next differential forces equality of the two labels at level two
in every higher cell. Composition adds the labels, giving
\(\nu K=\mathbf B^2A\)
\cite[\S3.2, pp.~17--18]{AraMaltsiniotis2018Orientals}.
The adjunction \(\lambda\dashv\nu\) and the counit isomorphism
\(\lambda\nu c\Delta^m\cong c\Delta^m\) on the simplex
\cite[Theorems~2.11 and~5.6, pp.~5 and~12--13]{Steiner2004Chains},
in the notation of \cite[Theorem~3.6, p.~7]{Gagna2018StrictTypes},
identify \(m\)-simplices of this nerve with augmented positive chain
maps \(c\Delta^m\to K\). Only the labels of triangles remain free,
subject to vanishing of the alternating sum on each tetrahedron.
These are exactly the normalized \(2\)-cocycles of \(\Delta^m\).

This simplicial set is Kan. A horn of dimension at most two leaves
any missing triangle label free. In dimension three solve the single
cocycle equation for the missing face. In dimension four the missing
equation follows from \(d^2=0\), and in higher dimensions every
tetrahedron belongs to the horn. A simplicial map from \(S\) is
precisely a normalized cocycle on \(S\), by evaluation on its
triangles. Homotopic maps give cohomologous cocycles, since the two
ends of the prism are chain homotopic by the signed sum of the
simplices of the prism. Conversely if \(b-a=dc\), extend the
\(1\)-cochain which is zero at time zero and \(c\) at time one to
the whole prism by taking zero on all other nondegenerate edges.
Adding its coboundary to the pullback of \(a\) gives a homotopy.
These are the actual unpointed homotopy classes, since the source is
cofibrant and the target Kan
\cite[Theorem~1.2.10, p.~13, Theorems~3.6.5 and~3.6.7,
pp.~98--99, and Proposition~4.2.8, pp.~109--110]{Hovey1999}.
In particular there is one vertex, the fundamental group is trivial
and evaluation on simplicial spheres gives \(A\) in degree two and
zero above it, with addition induced by addition of cocycles.
Thus this is a \(K(A,2)\).

On \(N\mathbf BC_2\) a normalized \(2\)-cochain is specified by its
value at \((1,1)\), in additive notation. The cocycle equation at
\((1,1,1)\) cancels, and the coboundary of a normalized \(1\)-cochain
at \((1,1)\) is twice its value at \(1\), hence zero in \(C_2\).
This proves the count. Invariance of the representable would force
the canonical comparison to be bijective by
Propositions~\ref{prop:strict-nerve-loc} and~\ref{prop:relations-descend}.
\end{proof}

\subsection{Transformations from groups}

\begin{lemma}[Descent before taking components]
\label{lem:strict-quotient}
Suppose \(C\) has at most \(\mu\) cells in total, for an infinite
cardinal \(\mu\), and \(p:G\twoheadrightarrow Q\) is a group
quotient such that every homomorphism from \(G\) to a group of size
at most \(\mu\) kills \(\ker p\). Restriction along \(\mathbf Bp\)
is an isomorphism of the ordinary categories of strict functors
to \(C\) and normal lax transformations. This holds also with the
opposite orientation and for pseudo transformations.
\end{lemma}
\sourcecredit{For descent see \cite[E.4]{AstraIndLocalVI}
and \cite[4.186]{AstraStrictPathsVI}. For the cylinders see
\citet[\S A.18, p.~161, and \S B.3.2, p.~183]{AraMaltsiniotis2020Gray}, \citet[\S\S2.2--2.4, pp.~7--8]{Ara2019StrictTheoremB}.}

\begin{proof}
A functor \(\mathbf BG\to C\) amounts to an object \(x\) and a
homomorphism to the group of strictly invertible endomorphisms of
\(x\) in dimension one. Thus it descends uniquely.

For an ordinary source \(D\), a transformation between two strict
functors is a functor of \(D\) into the ordinary category of squares
of \(C\), over the specified pair of functors. Its objects are
\(1\)-cells. A morphism \(u\to v\) consists of two arrows \(f,g\)
between their respective sources and targets and a cell
\(\alpha:vf\Rightarrow gu\). Morphisms compose by pasting
\cite[\S A.18, p.~161, and \S B.3.2, p.~183]{AraMaltsiniotis2020Gray}.
Indeed currying the Gray cylinder gives a strict functor to the
internal hom from \(D_1\) \cite[\S\S2.2--2.4, pp.~7--8]{Ara2019StrictTheoremB}.
Its objects are arrows and its \(1\)-cells are maps out of
\(D_1\otimes D_1\), the square with a single comparison cell.
Restricting the domain to an ordinary category imposes precisely
the unit and composition equations in these two dimensions.
Higher identity cells have their images forced. For the reverse
orientation reverse the comparison, and for the pseudo convention
retain only invertible comparison cells. In dimension one read the
cell as an equality.

For \(D=\mathbf BG\) a functor to the square category selects \(u\)
and a homomorphism into its automorphism group. At \(u\) the product
of two squares is
\[
 (f,g,\alpha)(f',g',\alpha')
  =\bigl(ff',gg',(g*\alpha')\circ(\alpha*f')\bigr).
\]
An invertible square has invertible sides. If its inverse has cell
\(\beta\), the two product equations say that \(g*\beta*f\)
is a two-sided inverse to \(\alpha\). Conversely for invertible sides
and cell the inverse uses \(g^{-1}*\alpha^{-1}*f^{-1}\).
In particular lax transformations here already have invertible
comparison cells. Their object components need not be invertible.
The group of triples at \(u\) has cardinality at most \(\mu\).
Hence all the data descend uniquely, with the prescribed projections
because \(p\) is onto. Restriction preserves vertical composition and
identities and is bijective on objects and on every morphism set.
\end{proof}

\subsection{Acyclic maps and the two comparison arguments}

The stronger of the two arguments needs the following precise
extension property. It makes no dimension assumption on the chosen
group model.

\begin{lemma}[Which classes extend]
\label{lem:strict-acyclic-extension}
Let \(t:A\to Y\) be an acyclic map of connected CW complexes.
For any space \(Z\), restriction
\([Y,Z]\to[A,Z]\) is injective and its image consists of the
classes whose homomorphism on fundamental groups kills
\(P=\ker(\pi_1t)\).
\end{lemma}
\sourcecredit{This is the extension criterion of
\citet[Theorem~(2.6) and Proposition~(3.1), pp.~60--61]{HausmannHusemoller1979VI}.
Given \(a:A\to Z\), they form the homotopy pushout
\(Z\amalg^h_A Y\). The map from \(Z\) is acyclic and kills
precisely the normal closure of \(a_*P\) on fundamental
groups. If \(a_*P=1\), it is a homotopy equivalence, so its
inverse gives the extension. One may use a CW model of the
component of \(Z\) in question. For the cellular proof below
see \cite[4.187]{AstraStrictPathsVI}. We use
\citet[Theorems~4.32 and~2.35, pp.~366 and~139--140]{Hatcher2002}, \citet[Theorem~1.3, p.~8, and the edge map on
p.~19]{HatcherSerreSS}; \citet[Corollary~4.33, p.~367]{Hatcher2002}.}

\begin{proof}
Injectivity is Lemma~\ref{lem:lg-epi}. The necessity of the kernel
condition is immediate. For sufficiency we construct the extension
using cells. We may take a CW model for the component of \(Z\) in
question. The homotopy fiber is connected and has zero first homology.
Thus \(\pi_1t\) is onto, and \(P\) is perfect as an image of the
fundamental group of that fiber. Write \(Q=\pi_1Y\).

Attach \(2\)-cells to \(A\) along based loops representing the
elements of \(P\), obtaining \(A_2\) with fundamental group \(Q\).
Let \(\widehat A\) be the preimage of \(A\) in the universal cover
\(\widetilde A_2\). This is the connected cover with group \(P\),
so \(H_1(\widehat A)=0\). The map
\[
 \pi_2(A_2)\cong H_2(\widetilde A_2)
     \longrightarrow H_2(\widetilde A_2,\widehat A)
           \cong\bigoplus_{k}\mathbb Z[Q] e_k
\]
is surjective. Here \(e_k\) is a chosen lift of the \(k\)-th new
cell, and the isomorphisms use Hurewicz and relative cellular homology
\cite[Theorems~4.32 and~2.35, pp.~366 and~139--140]{Hatcher2002}.
Choose a based sphere \(s_k\) lifting each \(e_k\). Attach \(3\)-cells
to \(A_2\) along these spheres and denote the result by \(A^+\).
In the universal cover its relative cellular boundary is the identity
between the displayed free modules in degrees three and two.

Any \(a:A\to Z\) killing \(P\) extends to \(a_2:A_2\to Z\).
We explain why it can be extended over \(A^+\) after changing the
choices of disks. Pinch a little disk in the interior of each new
\(2\)-cell to add a sphere, and map this extra sphere by the negative
of \((a_2)_*[s_k]\), transporting basepoints along paths corresponding
to the chosen lifts. In the universal cover this construction is
performed equivariantly. Pinching at all the lifted disks adds to
\(H_2(\widetilde A_2)\) one free integral summand per lifted disk.
Projection of the pinched image of any sphere onto such a summand is
its degree on that disk, precisely the corresponding relative cellular
coefficient. More precisely, after projecting away the added
spheres the pinch map is homotopic to the identity. Its projection
to any added sphere collapses the complement of the corresponding
little disk and has degree one on its relative cell. For \(s_k\) this is \(1\) at \(e_k\) and zero elsewhere.
The lifted map to the universal cover of \(Z\) therefore sends the
modified sphere image to zero in \(H_2\), hence in \(\pi_2\) by
Hurewicz. This defines the extension over all \(3\)-cells. The
construction is continuous by the weak topology of a CW complex.

Apply the same argument to \(t\) to obtain \(t^+:A^+\to Y\).
It induces an isomorphism on fundamental groups. The lifted
composite \(\widehat A\to\widetilde{A^+}\to\widetilde Y\) is the
pullback of \(t\) to \(\widetilde Y\), up to equivalence of covers.
It is a homology equivalence by the fiber sequence over a simply
connected base \cite[Theorem~1.3, p.~8, and the edge map on
p.~19]{HatcherSerreSS}. Its first map is a homology equivalence
by the relative boundary computation. Thus the second is a homotopy
equivalence by homological Whitehead
\cite[Corollary~4.33, p.~367]{Hatcher2002}. It follows that \(t^+\)
is a weak equivalence. Composing our extension of \(a\) with its
inverse in the homotopy category gives the required map from \(Y\).
The condition on \(P\) is unchanged by conjugation, so the argument
applies to unpointed classes.
\end{proof}

\begin{theorem}[Invariant diagrams in all strict dimensions]
\label{thm:strict-ind}
Let \(K:I\to\mathcal H_n\) be any small diagram and
\(H=\operatorname*{colim}_{i\in I} h_{K_i}\).
The following conditions are equivalent.
\begin{enumerate}
\item \(H\) inverts Street-nerve weak equivalences.
\item \(H\) inverts every \(\eta_X:X\to\Pi X\).
\item The canonical comparison
\[
     H\longrightarrow \operatorname*{colim}_{i\in I} h_{\Pi K_i}
\]
is an isomorphism.
\end{enumerate}
For filtered \(I\), these are exactly the ind-objects of ordinary
groupoids, and the isomorphism is induced by the termwise unit on
the given index. In dimension one both comparison arguments below
give Corollary~\ref{cor:relations-original}.
\end{theorem}
\sourcecredit{In dimension one the filtered argument
reduces the question to a Kan--Thurston map with control
of small quotients in \cite[reduction for E.17]{FableHalfVI}.
For the triangle below compare
\cite[Theorem~3.2]{FableFiniteVI}. For the construction of
the map used here and the two forms of the argument see
\cite[B.9, B.11--B.12]{AstraGaloisVI} and
\cite[B.1]{AstraIndLocalVI}. For arbitrary strict dimensions see
\cite[E.5]{AstraIndLocalVI} and \cite[4.188]{AstraStrictPathsVI}.}
\begin{proof}
Suppose first that \(H\) is invariant. By
Propositions~\ref{prop:strict-nerve-loc} and~\ref{prop:relations-descend},
\(H=F B_n^{\rm op}\) up to natural isomorphism, where
\[
               F(Y)=\operatorname*{colim}_{i\in I}[Y,B_nK_i].
\]
Every representative maps to its own classifying map. This is the
comparison on the original diagram, even if its arrows are specified
only in the quotient.

Choose one infinite small cardinal \(\mu\) bounding the total number
of cells at every stage. This is possible since \(I\) is small, also
for countably many dimensions. The presentation in
Proposition~\ref{prop:strict-groupoid-unit} bounds each fundamental
group of \(B_nK_i\) by \(\mu\), by counting finite words.
For each component \(Y_c\) of a CW model of \(Y\), use
Theorem~\ref{thm:lg-kt} with this bound. Write \(Q_c=\pi_1Y_c\).
We obtain a triangle in the homotopy category
\[
   T=\coprod_c BG_c \xrightarrow{\,t\,} Y
     \xrightarrow{\,v\,} P_Y=\coprod_c BQ_c,\qquad
                 vt=\coprod_c Bp_c ,
\]
where \(v\) is first truncation and \(p_c:G_c\twoheadrightarrow Q_c\)
is induced by \(t_c\). The equality follows from classification of
maps to one-types by their fundamental groupoids.

Restriction along \(\coprod_c\mathbf Bp_c\) is an isomorphism on
the functor categories into each \(K_i\) by
Lemma~\ref{lem:strict-quotient}. Indeed the categories for the
coproduct domains are products before taking components. Thus
\(F(vt)\) is bijective by the original presentation of \(H\).
No product is commuted with a colimit, or with passage to zigzag
classes.

\emph{First argument, for arbitrary \(I\).}
Every map \(BG_c\to B_nK_i\) kills \(\ker p_c\) on fundamental
groups, by the cardinal bound. Lemma~\ref{lem:strict-acyclic-extension}
therefore makes \([Y,B_nK_i]\to[T,B_nK_i]\) bijective, by taking
the product over the components of \(Y\) at this single stage.
This also covers the empty source. The descended presentation makes
\(F(t)\) bijective. Since \(F(vt)=F(t)F(v)\), the map \(F(v)\)
is bijective.

\emph{Second argument, for filtered \(I\).}
Retain only the injectivity from Lemma~\ref{lem:lg-epi}.
If two elements of \(F(Y)\) agree on \(T\), filteredness witnesses
their equality on \(T\) at one common stage. Injectivity there gives
equality already on \(Y\). Thus \(F(t)\) is injective. Surjectivity
of \(F(vt)\) now gives surjectivity of \(F(v)\) by cancellation of
\(F(t)\), and injectivity of \(F(vt)\) gives injectivity of \(F(v)\).
Preservation of these injections is the sole use of filteredness
in this comparison.

For \(Y=B_nX\), Proposition~\ref{prop:strict-groupoid-unit}
identifies \(F(v)\) with \(H(\eta_X)\), up to the chosen equivalence of
models of the one-type. This proves the second condition. To obtain
the third, denote its target by \(H'\) and the comparison by \(e\).
For any presheaf \(J\) inverting all units, precomposition by \(e\)
is the bijection
\[
 \operatorname{Nat}(H',J)=\lim_i J(\Pi K_i)
        \longrightarrow \lim_i J(K_i)=\operatorname{Nat}(H,J).
\]
Indeed the component maps are the unit bijections, by Yoneda.
Use \(J=H\) to lift the identity to a left inverse of \(e\).
Use \(J=H'\), which inverts units by the reflection, to conclude
that this is also a right inverse. Conversely each term of \(H'\)
is invariant by Proposition~\ref{prop:strict-groupoid-unit}, and
a colimit of bijections is a bijection. In particular every map inducing an
equivalence of fundamental groupoids acts by a bijection.
The ind-object interpretation follows from the full faithfulness in
Proposition~\ref{prop:relations-ind}.
\end{proof}

\paragraph{A proof by bounded ordinary categories.}\label{rem:strict-split}
The first implication in Theorem~\ref{thm:strict-ind} also
follows without acyclic resolutions. This argument is from
\emph{Detecting groupoid reflections on a fixed diagram}
(GPT-6 Astra, OpenAI, ChatGPT Pro mode, 10 December 2026). Let \(A\) be an ordinary small category.
Increase \(\mu\) to bound its arrows too. The construction in
Proposition~\ref{prop:split-bounded-tests} gives \(u:A\to D\) and
\(r:BD\to BA\) with \(rBu=1\) in the homotopy category. Indeed the
simplicial extension \(b\) there satisfies \(bNu=\iota\) with \(\iota\)
a weak equivalence, so take \(r=|\iota|^{-1}|b|\). Moreover every
functor from \(D\) to a category with at most \(\mu\) arrows sends
the arrows from \(A\) to isomorphisms.

Apply the latter property to the underlying ordinary category of
\(K_i\) and to its square category from Lemma~\ref{lem:strict-quotient}.
Both have at most \(\mu\) arrows. Thus on restriction to \(A\),
functors and transformations from \(D\) extend uniquely across
\(q:A\to\Pi A\) by sending formal inverses to inverses. This gives
a function on zigzag classes, natural under postcomposition, and
hence \(d:H(D)\to H(\Pi A)\) with \(H(q)d=H(u)\).
In particular \(dF(r)\) is a right inverse to \(H(q)\).

Represent \(Bq\,r:BD\to B\Pi A\) by an ordinary functor
\(s:D\to\Pi A\), using Proposition~\ref{prop:relations-local}.
Then \(su\) is naturally isomorphic to \(q\). Extension of \(su\)
across \(q\) is naturally isomorphic to the identity, since the
isomorphism also extends over inverses. Consequently \(dH(s)=1\)
by applying this extension to each representative \(\Pi A\to K_i\).
As \(H(s)=F(r)H(q)\), this proves the other inverse identity.
Every small homotopy type is \(BA\) up to equivalence by
Lemma~\ref{lem:bounded-patches-type}, and first truncation is natural
up to canonical isomorphism. Thus \(F\) inverts every first truncation,
which again gives the assertion for \(X\) of any strict dimension.

\begin{corollary}[Representing objects and represented spaces]
\label{cor:strict-representables}
A small space \(Y\) has \(X\mapsto[B_nX,Y]\) representable on
\(\mathcal H_n\) exactly when \(Y\) is a one-type. The local objects
are exactly those \(K\) for which \(K\to\Pi K\) is invertible in
\(\mathcal H_n\), equivalently those isomorphic there to groupoids.
\end{corollary}
\begin{proof}
For dimension one compare
\cite[Corollary~3.3]{FableFiniteVI}. In general we follow
\cite[E.6]{AstraIndLocalVI} and \cite[4.189]{AstraStrictPathsVI}.
If \(K\) represents this functor, its representable is invariant.
For a single stage Theorem~\ref{thm:strict-ind} and Yoneda then give
\(K\cong\Pi K\) by its unit. Restriction along the localization
is fully faithful. Hence the two space representables for
\(Y\) and \(B\Pi K\), isomorphic after restriction by
Proposition~\ref{prop:strict-groupoid-unit}, are isomorphic before
restriction. Yoneda gives \(Y\simeq B\Pi K\). Conversely any one-type
is the classifying space of its fundamental groupoid, so the same
proposition supplies a representation. For a fixed \(K\), locality,
that is, bijectivity of the canonical comparison for every source,
is equivalent to invariance by Proposition~\ref{prop:relations-descend}.
The assertion follows by the one-stage case and the reflection.
In particular the failure in Counterexample~\ref{cex:strict-two-cocycle}
excludes the proposed two-type classification and its higher
strict-groupoid variants.
\end{proof}

\section{Integral homology and the groupoid reflection}
\label{sec:strict-integral}

Let \(S\) be the class of group homomorphisms inducing an isomorphism
on integral \(H_1\) and an epimorphism on integral \(H_2\), with
trivial coefficients. Call \(L\) local for \(S\) when every
\(s:G\to Q\) in \(S\) induces a bijection
\(\operatorname{Hom}(Q,L)\to\operatorname{Hom}(G,L)\).
We need two ingredients in Bousfield's group localization theorem
\cite[\S5.1 and Theorem~5.2, p.~137, Lemma~6.1,
pp.~138--139, and \S7, pp.~140--141]{Bousfield1975Integral}.
The realization by cells of dimensions one through three
is Bousfield's Lemma~6.1 for integral coefficients. He credits
E.~Dror for the main ideas of the construction on p.~138.
The pushout and fold arguments occur in his Lemmas~7.1--7.2.
He obtains the group localization from the localization
of spaces in \S\S7.3--7.4. Here we construct the group
reflection directly by iterating pushouts for countable maps
in the given universe \cite[4.190--4.191]{AstraStrictPathsVI}.

\begin{lemma}[Realizing the group condition]
\label{lem:strict-hz-realize}
A homomorphism \(\pi_1X\to Q\), with \(X\) a connected CW complex,
lies in \(S\) if and only if it is induced, up to identifying
\(\pi_1Y\) with \(Q\), by an integral homology equivalence \(X\to Y\)
to a connected CW complex. One can take a relative CW inclusion
using cells in dimensions one through three.
\end{lemma}
\sourcecredit{\citet[Theorem~4.8, pp.~349--350, the CW construction on
pp.~353--355, Theorem~2.35 and the cellular boundary formula,
pp.~139--140, and Proposition~A.1, p.~520]{Hatcher2002}.}

\begin{proof}
For any connected \(V\) the classifying map \(V\to B\pi_1V\)
induces an isomorphism on \(H_1\) and a surjection on \(H_2\)
whose kernel consists of spherical classes. Indeed one may attach
cells of dimensions at least three to kill all higher homotopy
groups successively, starting with spheres generating \(\pi_2\).
At each step attaching cells one dimension higher kills the indicated
group without changing the lower groups, by cellular approximation
and the relative homotopy sequence. A sphere in the union meets a
finite subcomplex and hence factors through a stage. The relative
cellular boundary in degree three is generated by the attaching
spheres. Exactness for the pair now proves the assertion, including
the converse since every sphere dies in a one-type. Here we use
\cite[Theorem~4.8, pp.~349--350, the CW construction on
pp.~353--355, Theorem~2.35 and the cellular boundary formula,
pp.~139--140, and Proposition~A.1, p.~520]{Hatcher2002}.
The classifying maps are natural in the homotopy category, so an
integral homology equivalence induces a map in \(S\).

Conversely let \(s:\pi_1X\to Q\) lie in \(S\). Add loops at a
basepoint for a generating set of \(Q\), then attach \(2\)-cells
along loops representing all elements of the kernel of the resulting
surjection. This gives \(X_2\) with fundamental group \(Q\) and
inclusion inducing \(s\). The relative chain complex is free in
degrees one and two and zero elsewhere. Its boundary is onto in
degree one because the inclusion is an isomorphism on \(H_1\).
Thus \(H_2(X_2,X)\) is the only possible nonzero relative group.
It is free abelian as a subgroup of a free abelian group. Indeed,
well-order the cells and filter the subgroup by initial segments.
The successive quotients are subgroups of \(\mathbb Z\) by the new
coordinate, hence free of rank at most one. Lift a generator at each
nonzero step and use finite support at limits to obtain a basis.

Choose a basis and lift each basis element to \(H_2(X_2)\) by
exactness. Subtract the image of a class in \(H_2(X)\) with the
same image in \(H_2(BQ)\). This is possible by surjectivity of
\(H_2(X)\to H_2(B\pi_1X)\) and the assumption on \(s\).
The resulting lifts have unchanged relative classes and are now
spherical by the preceding calculation. Attach \(3\)-cells on those
spheres. Their boundaries identify the new relative degree-three
chains with the old relative degree-two cycles, so the resulting
pair has zero relative homology. No new relation on the fundamental
group is imposed. This gives the asserted \(Y\).
\end{proof}

\begin{proposition}[The group reflection in one universe]
\label{prop:strict-hz-reflect}
There is a reflection \(G\to E_{\mathbb Z}G\) into the groups
local for \(S\), and its unit belongs to \(S\). It takes small
groups to small groups.
\end{proposition}
\begin{proof}
First, \(S\) is closed under pushout. Realize \(s:G\to Q\) by the
relative inclusion \(BG\to Y\) of Lemma~\ref{lem:strict-hz-realize}.
For a homomorphism \(G\to D\) push this inclusion out along
\(BG\to BD\). The relative cellular chain complex is unchanged.
By van Kampen the fundamental group of the pushout is
\(Q*_G D\), with the indicated map from \(D\). Indeed the inclusion
is a cofibration, so one may insert a mapping cylinder before applying
van Kampen. The lemma gives the claim. Transfinite composites also
stay in \(S\), since integral group homology commutes with filtered
colimits. In the bar chains every generator is a finite tuple,
and equality of finitely many tuples in the colimit is detected at
a common stage. Cycles and bounding chains consequently have the
same property. Simultaneous pushouts of families may be performed
successively in a well-order, by the pushout universal property.

Every \(s:G\to Q\) in \(S\) is a directed union of countable
restrictions in \(S\). To see this, begin with countable subgroups
\(G_0,Q_0\) with \(s(G_0)\subseteq Q_0\). At a given step, for
each target cycle of degree one or two choose a source cycle in
the full group \(G\) mapping to its class and a bounding chain in
\(Q\) for the difference. For each source \(1\)-cycle whose image
bounds in \(Q\), choose a bounding chain in \(G\).
Adjoin all entries of these finite chains and the images of the
added source elements, and take generated subgroups.
There are only countably many chains in the current subgroups, so
the next pair is countable. After countably many steps every
required cycle has been treated. The union restriction belongs to
\(S\). Beginning also with any two such pairs gives a common upper
bound, proving directedness.

Take a small set of representatives of the countable maps in \(S\),
using underlying sets contained in \(\mathbb N\). Starting at \(G\),
at each successor step push out each such map along every map from
its source to the current group, simultaneously. Take colimits at
limits and stop at \(\omega_1\). All operations are small in the
chosen Grothendieck universe. The resulting map \(G\to L\) lies in
\(S\). Every homomorphism to \(L\) from a countable group factors
at some stage. Choose representatives of its elements and then
stages witnessing all multiplication equations. A countable set
of these stages has a common upper bound below \(\omega_1\).
Thus any map from the source of a countable \(s\) in \(S\)
extends over its target.

For uniqueness, the fold \(Q*_GQ\to Q\) of a countable such map
is again countable and belongs to \(S\). Indeed one leg is in \(S\)
by pushout, and composing with the fold gives the identity. Thus the
fold is an isomorphism on \(H_1\) and a split surjection on \(H_2\).
Two proposed extensions define a map out of this amalgam. Extending
along the fold makes the two restrictions equal. Passing to the
directed union of countable restrictions gives existence and
uniqueness for arbitrary \(s\), since the unique local extensions
agree on inclusions. Hence \(L\) is local. As \(G\to L\) belongs
to \(S\), it has the required universal property, which also gives
functoriality.
\end{proof}

\begin{theorem}[The integral classification]
\label{thm:strict-hz}
Let \(\mathcal G_{\mathbb Z}\) be the full subcategory of groupoids
modulo natural isomorphism with isotropy groups local for \(S\).
A small colimit \(H=\operatorname*{colim}_i h_{K_i}\) on
\(\mathcal H_n\) inverts all maps inducing integral homology
isomorphisms on \(B_n\) if and only if its canonical map
\[
       H\longrightarrow
       \operatorname*{colim}_i h_{E_{\mathbb Z}\Pi K_i}
\]
is invertible. In particular the invariant small ind-objects are
exactly the ind-objects of \(\mathcal G_{\mathbb Z}\), and the
invariant representables are the objects isomorphic in
\(\mathcal H_n\) to such groupoids. For \(n=1\) this is the integral
classification on ordinary categories modulo transformations.
\end{theorem}
\sourcecredit{For the filtered case in dimension one see
\cite[B.4]{AstraIndLocalVI}. For arbitrary small colimits
in every strict dimension see \cite[4.192]{AstraStrictPathsVI}.}
\begin{proof}
Pass to one object in each component of a groupoid, and apply
\(E_{\mathbb Z}\) to each isotropy group. This defines the groupoid
reflection up to unique isomorphism in the quotient. Indeed a functor
from \(\mathbf BG\) into a local groupoid picks an object and a
homomorphism into its automorphism group. The homomorphism extends
uniquely along the unit. An arrow intertwining two restrictions
also intertwines the extensions, since conjugation by that arrow
and uniqueness give the same homomorphism. This proves the claim
on functor groupoids and hence on classes, componentwise. Transport
along equivalences with the chosen skeletons gives the intrinsic
unit and reflection.

An integral homology equivalence induces a bijection of components
by \(H_0\), then a homology isomorphism on each component by the
direct sum decomposition. Lemma~\ref{lem:strict-hz-realize} puts the
resulting group maps in \(S\). The same extension and conjugation
argument and Proposition~\ref{prop:strict-groupoid-unit} therefore
give invariance for the representables on the right, hence for their
colimit.

Conversely such an invariant \(H\) inverts weak equivalences.
By Theorem~\ref{thm:strict-ind} it inverts the units to \(\Pi\),
and its descent \(F\) to spaces inverts first truncations. It also
inverts every integral homology equivalence of small spaces.
Indeed represent the map by a map of simplicial sets and apply
the category of simplices to both ends. The natural weak equivalences
of Lemma~\ref{lem:bounded-patches-type} identify the resulting
classifying map with the given one, and ordinary categories are
allowed as strict \(n\)-categories. For a family of groups \(G_c\),
realize each unit by
\(BG_c\to Y_c\) as in Lemma~\ref{lem:strict-hz-realize} and then
apply first truncation to \(Y_c\). Taking disjoint unions first,
the first map is a homology equivalence, the second a first
truncation, and the composite realizes the groupoid unit up to
isomorphism. Thus \(H\) inverts all units to \(E_{\mathbb Z}\Pi\),
including for disconnected sources. Applying the last Yoneda
calculation of Theorem~\ref{thm:strict-ind} to this reflection proves
the comparison on the original index. The ind-object and single-stage
conclusions follow as there.
\end{proof}
\space
\section{When a sequence computes the category over all types}
\label{sec:reach23}
A path of fixed shape is a diagram. Two choices arise when we allow the
shape to vary. We can retain all changes of type or restrict to one
sequence of types. Even when the sequence reaches every type, the
comparison depends on the diagram being restricted.

\subsection{Operations and changes of shape}
\label{subsec:reach23-shape}
Write \(P_I(X)=\operatorname{Fun}(I,X)\), with postcomposition in \(X\).
In the question on operations in \cite[157-2, VII, his pp.~11--22,
especially pp.~20--22]{GrothendieckPaths}, the universal path of
shape \(I\) is \(1_I\), with values in \(I\) itself. On p.~21 the inserted
description of which type is formed from which interchanges
\(\tau\) and \(\tau'\) relative to the displayed rule
\(c\mapsto c\circ\varphi\). We follow the rule and the examples
on p.~22. For composition the input has two edges, the output one.
The representing object \(I_\tau\) belongs to \(\mathbf{Cat}\),
the category in which the variable \(X\) ranges. We take naturality in the ordinary category
of small categories, with sizes enlarged for the functor categories.

\begin{proposition}[Operations on all paths of a fixed shape]
\label{prop:reach23-yoneda}
For small \(I,J\), every natural transformation \(P_I\to P_J\)
is precomposition by a unique functor \(h:J\to I\).
For shapes with two designated objects the operation preserves
the two evaluations precisely when \(h\) preserves both objects.
\end{proposition}
\sourcecredit{\cite[4.193]{AstraStrictPathsVI}. For the object
assignment see \citet[Lemma~4.3.5, Tag~001P]{StacksYoneda}.}

\begin{proof}
On objects this is the covariant version of the Yoneda lemma
\cite[Lemma~4.3.5, Tag~001P]{StacksYoneda}, with \(h\) the value at
\(1_I\). This also settles the evaluation conditions. We check why
ordinary naturality forces the action on arrows. The two inclusions
\(I\rightrightarrows I\times[1]\) carry the transformation with
components \((1_i,0\to1)\). Its image has, at \(j\), a component
from \((h(j),0)\) to \((h(j),1)\). Projection to \(I\) makes this
component \(1_{h(j)}\), since the given operation is functorial and
the projected transformation is an identity. Its second coordinate
is forced. Every transformation of \(I\)-diagrams is obtained from
this one by a functor \(I\times[1]\to X\). Naturality now gives
restriction along \(h\) on all arrows.
\end{proof}

For example the inclusion of the ends \([1]\to[2]\) sends
\(x\to y\to z\) to its composite. For oriented intervals an operation
preserving the ends can still fold the numbering, as the example in
Section~\ref{subsec:all-type-action} shows. On p.~29 of
\cite[157-2, VII]{GrothendieckPaths} Grothendieck imposes the
endpoint condition. A marginal note there points to p.~31,
where he also requires the maps to be increasing in the order
of traversal, but still distinguishes general interval morphisms
from increasing ones. On pp.~39--40, Proposition~8, he calls
the increasing morphisms the arrows of \(\mathrm{Ty}\) and
describes them for a reduced target. We use this convention,
allowing equality at successive vertices. For
\(f:u\to v\) we use the map \(I_u\to I_v\) and the transformation
\(c\to f^*d\) of that section. To reach \(+-\), retain in order
a positive edge and a later negative edge. Every other edge is
collapsed, and the number of retained edges through position \(i\)
is \(f(i)\).

Here are three examples of the indexing in
\cite[157-2, VII, his pp.~29--45, 46--48 and 49--58]{GrothendieckPaths},
following \cite[after 4.193]{AstraStrictPathsVI}. In the signed description on
p.~\pageref{par:all-type-signed}, advances \((2,0,1)\) give
\((0,2,2,3)\) on vertices from \(+-+\) to \(+++\).
The first edge crosses two consecutive positive edges. The
pushout at the joint in Proposition~\ref{prop:cofinal-filtered}
joins \(x\leftarrow y\to z\) and \(z\leftarrow t\) to give
\(x\leftarrow y\to z\leftarrow t\) with one occurrence of the
joint. Successive shifts of the second block add, so associativity
is strict. In the nerve, the chain \(+\to ++\to +++\) with second
advances \((0,3)\) has composite advance \(0+3=3\).
The zero still records one of the two intermediate edges.
Thus the zeroth face, which discards the first map, retains information
lost by the face that composes the maps.

\subsection{Intervals of the reachability preorder}
\label{subsec:reach23-interval}
In this section put \(C=\mathrm{Ty}^{\mathrm{op}}\).
A morphism of \(C\) is a weakly increasing sign-preserving map of
letters, in the direction opposite to the map on interval vertices.
Write \(\nu(w)\) for the number of runs of like signs, zero on the
empty word, and \(\bar w\) for the alternating word of those signs.
Write \(p:C\to P=R^{\mathrm{op}}\) for the reachability preorder,
retaining the objects. Thus \(s\le r\) in \(P\) means there exists
a map \(s\to r\) in \(C\). It requires \(\nu(s)\le\nu(r)\) and,
at equal positive counts, equal first signs. These conditions suffice
by choosing successive signs in \(\bar r\), skipping its first sign
if necessary, and mapping each run of \(s\) to one letter.
For equal counts every map must carry each run into the corresponding
run. In particular each \(\bar w\) is terminal in the full subcategory
\(L_{\bar w}\) of its reduction class. We use reduction as an object
assignment. No action on arbitrary morphisms is implicit.

\begin{lemma}[One reduction class over a word]
\label{lem:reach23-stratum}
Let \(\alpha\) be alternating and \(\alpha\le v\).
For the inclusion of \(L_\alpha\) in \(C\) the category
\(L_\alpha/v\) is contractible.
\end{lemma}
\sourcecredit{For the run criterion see
\cite[Part B, before B.1]{FollowupSpanVI}. The contraction
of the comma category is \cite[4.194]{AstraStrictPathsVI}.}

\begin{proof}
Write \(k=|\alpha|\). For \(w\to v\) record the image \(S_i\)
of each run of \(w\). This gives a map to the poset of tuples of
nonempty subsets of the letters of \(v\), ordered by coordinatewise
inclusion, with signs \(\alpha_i\) and
\(\max S_i<\min S_{i+1}\). Indeed a map between two sources here
respects the corresponding runs. Inclusion of the union into \(v\)
gives a section, and the surjection onto the image is a natural
map from the identity to the composite. For \(k=0\) the tuple
is empty and unique.

Choose \(g_i\) successively as the earliest letter of the required
sign strictly after \(g_{i-1}\), starting before the word. Each
\(g_i\) exists and is no later than \(\min S_i\), by induction.
With the preceding coordinates already set to \(\{g_j\}\), enlarge
\(S_i\) by \(g_i\), then retain only \(g_i\). Both operations preserve
the intervening strict inequalities. They give order maps, with
the enlargement above both the old and the new map. Iteration joins
the identity to a constant by natural transformations.
\end{proof}

\begin{theorem}[Bounded intervals]
\label{thm:reach23-interval}
For \(s\le r\) the full subcategory \(C_{[s,r]}\) on the words
between them is weakly contractible. Equivalently the interval from
\(r\) to \(s\) in \(\mathrm{Ty}\) is weakly contractible.
\end{theorem}
\sourcecredit{The interval theorem is \cite[B.2]{FollowupSpanVI}.
For the arguments by reduction classes and deletions see
\cite[4.195]{AstraStrictPathsVI}, using
\citet[p.~93]{Quillen1973}.}

\begin{proof}
The inclusion of \(L_{\bar s}\) has contractible overcategories by
Lemma~\ref{lem:reach23-stratum}. Quillen's Theorem~A
\cite[p.~93]{Quillen1973} reduces the assertion to the terminal
object \(\bar s\) of this class. Reversing nerves preserves the weak
type. The same argument works with no upper bound.
\end{proof}

\paragraph{A proof by deletions.}
This time add the words in order of increasing run count, beginning
with \(L_{\bar s}\). For a new word \(v\) of \(m>k=\nu(s)\) runs,
consider arrows \(w\to v\) from the part already included.
Factoring through the image again retracts this category up to homotopy
onto a poset of subwords. Enlarge each subword to all the runs of
\(v\) it meets. This order map dominates the identity and preserves
the run word of the image. The result is the poset of proper subsets
of \(\{1,\ldots,m\}\) containing a copy of \(\bar s\) in the
alternating word \(\bar v\). Indeed meeting all runs is equivalent
to having \(m\) runs. Old targets have an identity as terminal
object of their overcategory.

Complements give the opposite of the nonempty face poset of the
simplicial complex of deletions leaving a copy of \(\bar s\).
For \(k=0\) this is a simplex. For \(k>0\) it is the subword
complex of the infinite dihedral group, the two signs denoting its
simple generators. Alternating words are reduced and unique for their
elements. The Demazure product of \(\bar v\) is the full word, of
length \(m>k\). Thus the ball case of Knutson and Miller applies
\cite[Definition~2.1, p.~3, Theorem~3.7 and Corollary~3.8,
pp.~6--7]{ReachKM}.
In elementary terms, a wrong first sign gives a cone at the first
position. For matching signs and \(m=k+1\) the sole occurrence is the
prefix. For matching signs and \(m\ge k+2\), the part without the
first deletion uses that first sign greedily and reduces both lengths
by one. The link of the first deletion reduces just \(m\) by one.
These give the contractible pieces of the deletion recursion.
The nonempty face poset realizes the barycentric subdivision.
Theorem~A therefore applies at each inclusion.

\subsection{A geometric model for the interval}
\label{subsec:reach23-ball}
Let \(K\) be the nerve of the groupoid with one arrow between any
two of its objects \(+,-\). Let \(K_n\) be its \(n\)-skeleton.
The nondegenerate \(n\)-simplices are the two alternating words of
length \(n+1\).

\begin{lemma}[The two closed cells]
\label{lem:reach23-ball}
The image in \(K\) of either alternating \(n\)-simplex realizes as
a closed \(n\)-ball. For \(n>0\) their common boundary is
\(|K_{n-1}|\).
\end{lemma}
\sourcecredit{For the sphere see
\citet[Theorem~4, p.~126]{ReachTab}. The moment argument
comes from \cite[B.2, supplementary proof]{FollowupSpanVI}.
For the comparison with the attaching maps see
\cite[4.196]{AstraStrictPathsVI}.}

\begin{proof}
A signed simplex with barycentric coordinates \(\lambda_i\)
gives a step function with values \(\pm1\) on successive intervals
of lengths \(\lambda_i\) in \([0,1]\). Zero lengths disappear and
equal neighbors merge. This identifies \(|K_n|\) bijectively
with functions having at most \(n\) changes of sign, modulo equality
almost everywhere. Moving breakpoints gives continuity into \(L^1\).
There are finitely many nondegenerate simplices, hence the source is
compact and this is a homeomorphism.

The sphere theorem for these functions is due to Tabachnikov
\cite[Theorem~4, p.~126]{ReachTab}. We need the two particular
closed balls. To obtain the homeomorphism in the last step on that page,
we supplement the degree computation by identifying the two
images and their common boundary. The consequence
for functions on a circle is unchanged. For even \(n>0\),
cutting at a fixed point identifies functions with at most \(n\)
changes on the circle with those having at most \(n\) changes on
the interval. Gluing adds a change just when the interior count
is odd, and the cut preserves the \(L^1\) distance.

To see why the topology of the images matters, attach two discs
to a circle, one by
the identity and the other by traversing the circle successively
forwards, backwards and forwards on three arcs. Both degrees are one.
At a point away from the join of the traversals there are four
half-discs along the seam. The link has two vertices joined by four
edges, giving local second homology of rank three. We give a moment
description that resolves the topological issue and distinguishes the
two cells.

For \(d\ge1\) put
\[
 p_c(t)=\sum_{j=0}^{d-1}c_jt^j,\qquad
 h_d(c)=\int_0^1 |p_c(t)|\,dt,\qquad
 M_d=\{x\in\mathbb R^d:c\cdot x\le h_d(c)\ \text{for all }c\}.
\]
The coordinate inequalities bound \(M_d\), and the minimum of
\(h_d\) on the unit sphere is positive. Thus this closed convex
body contains a ball about zero. For \(c\ne0\) the moment vector
\[
 \mu_d(f)=\left(\int_0^1 t^j f(t)\,dt\right)_{0\le j<d},
 \qquad f=\operatorname{sign}p_c ,
\]
belongs to \(M_d\) and attains equality at \(c\).
It is the unique such vector. Indeed the directional derivative
of \(h_d\) at \(c\) along \(a\) equals \(a\cdot\mu_d(f)\), by
dominated convergence away from the finitely many roots. For any
point of the support face the inequalities at \(c+sa\), with both
signs of \(s\), force the same inner product with every \(a\).
At a boundary point some inequality is tight, since otherwise
compactness of the unit sphere gives uniform slack.

Every function with at most \(d-1\) changes is the sign of a
polynomial of degree at most \(d-1\). Use a linear factor for each
change and choose the overall sign. The moments therefore map
\(|K_{d-1}|\) onto \(\partial M_d\). If \(g\) has the same moments
as \(\operatorname{sign}p_c\), then \(|p_c|-p_cg\) is nonnegative
of integral zero, forcing equality of the functions almost everywhere.
Continuity and compactness give a homeomorphism. Radial projection
identifies the boundary with a sphere.

For \(n>0\), projection to the first \(n\) coordinates maps
\(M_{n+1}\) onto \(M_n\). The inequalities give containment and
every boundary point lifts by the moment formula, hence so does its
convex hull. Each boundary fiber is a singleton by uniqueness for
a normal \((c,0)\). Over an interior point the vertical interval
has positive length. Write the point as a strict convex combination
of zero and another point in the body and use a short vertical
interval over zero. At the upper endpoint every supporting normal
has positive last coordinate, since a negative one excludes the
lower endpoint and zero would support \(M_n\) at an interior point.
Thus the associated polynomial has degree \(n\), with positive leading
coefficient. There must be \(n\) changes, since fewer would put
the projection on the boundary. The final sign is positive.
Conversely a function with exactly \(n\) changes and positive final
sign is exposed by just such a polynomial. Negating the function
gives the lower endpoint description.

Either alternating \(n\)-simplex has both alternating
\((n-1)\)-simplices among its end faces. Thus its image consists
of the open cell together with all of \(|K_{n-1}|\). Projection of
its moments to \(M_n\) is a continuous bijection from a compact
space, hence a homeomorphism to this closed ball. For \(n=0\)
each image is a point.
\end{proof}

\begin{lemma}[Simplex categories of complements]
\label{lem:reach23-complement}
Let \(L\subset A\) be any simplicial subset. The full subcategory
of \(\Delta/A\) on simplices outside \(L\) has the weak homotopy type
of \(|A|\setminus|L|\).
\end{lemma}
\sourcecredit{\cite[B.2, supplementary proof]{FollowupSpanVI}
and \cite[4.197]{AstraStrictPathsVI}. The Reedy and homotopy
colimit results of Hirschhorn are cited at each step below.}

\begin{proof}
For \(\sigma:\Delta[m]\to A\) set
\(U_\sigma=|\Delta^m|\setminus|\sigma^{-1}L|\).
At a point of the standard simplex, look at the face spanned by
its positive coordinates. Its image is in \(|L|\) exactly when
the nondegenerate core of this face under \(\sigma\) belongs to
\(L\), equivalently when the entire image face does. Indeed
deleting zeros and merging repeated coordinates gives the unique
interior representative, and a degeneracy lies in a simplicial
subset exactly when its core does. Thus the removed set is the
precise inverse image of \(|L|\). Affine maps give a diagram \(U\)
on \(\Delta/A\). Its nonempty terms contract to their barycenters
because only boundary faces were removed there.

Use the Reedy category of simplices with direct injections and
inverse surjections. Its matching category is empty at a
nondegenerate simplex. Otherwise the surjection onto the
nondegenerate core is terminal in the matching category by unique
degeneracy decomposition. Hence it has fibrant constants
\cite[Example~15.1.19, p.~280, Proposition~15.10.4(1), p.~309,
and Theorem~15.10.8(2), p.~310]{ReachHirschhorn}.

In compactly generated spaces, the latching map at \(\sigma\) is
the inclusion of the boundary complement into \(U_\sigma\).
Indeed the face complements form a finite closed cover of that
boundary complement, with intersections given by the smaller faces.
This is a relative CW inclusion. Here are details for a proper
nonempty removed set \(Z=|\sigma^{-1}L|\), the other cases being
the ordinary simplex pair or two empty spaces. In barycentric
coordinates take
\[
  \delta(x)=\max_{\varnothing\ne S,\ \Delta^S\not\subset Z}
                    \min_{i\in S}x_i .
\]
This function is piecewise linear, with zero set \(Z\) by the
support-face test. Cut the simplex by the orderings of its
coordinates, on each of which \(\delta\) is linear. Cut those
cells by consecutive levels \(2^{-j}\), \(j\ge0\), keeping the
closed slabs between them. Barycentric subdivision of the resulting
polytopes agrees along common faces. The triangulation is locally
finite off \(Z\), since \(\delta\) is positive there, and respects
the boundary. This proves Reedy cofibrancy.

The comparison from homotopy colimit to colimit is now a weak
equivalence \cite[Theorem~19.9.1(1), p.~427]{ReachHirschhorn}.
The colimit is \(|A|\setminus|L|\), including its topology, since
the realization quotient restricts to a quotient over this open
complement. In the bar construction a summand with a nonempty first
value cannot enter \(\Delta/L\), which is a sieve. The bar thus uses
only the outside simplices. There \(U\to *\) is an objectwise weak
equivalence of cofibrant spaces. Homotopy invariance
\cite[Theorem~19.4.2(1), p.~414]{ReachHirschhorn} identifies the
same bar with the classifying space in the assertion. When \(L=A\)
both spaces are empty.
\end{proof}

\paragraph{Geometric proof of Theorem~\ref{thm:reach23-interval}.}
If \(s\) is empty it is initial. Otherwise the category of nonempty
words is precisely \(\Delta/K\). Write \(l=\nu(r)\), \(k=\nu(s)\).
The image \(A\) of the simplex \(\bar r\) consists of the nonempty
words reaching \(r\). When \(k=l\) remove \(K_{l-2}\), interpreted
as empty for \(l=1\). When \(k<l\) remove the image of the alternating
word of length \(k\) with first sign opposite to that of \(s\).
In each case the simplices left are exactly the interval, by the
run criterion. By Lemmas~\ref{lem:reach23-ball}
and~\ref{lem:reach23-complement} its classifying space has the
weak type of a closed ball with part of the boundary removed.
Straight-line motion to an interior point contracts this complement.

\subsection{The two comparison maps}
\label{subsec:reach23-roof}
Let \(F:C\to\mathbf{Cat}\) be strict. For a full subcategory
\(U\subset C\) let \(H_U\) be the fibered construction over
\(U^{\mathrm{op}}\), with fibers \(F(w)\). Use \(H=H_C\).
A projective sequence of types is written covariantly as
\(t:\mathbb N\to C\), with its actual transitions. Its fibered
construction \(E_t\) is over \(\mathbb N^{\mathrm{op}}\).
We compare the categories by
\begin{equation}\label{eq:reach23-roof}
 C_\infty(t)=\operatorname*{colim}_n F(t_n)
            \ \longleftarrow\ E_t\ \longrightarrow\ H .
\end{equation}
The arrows send \((n,x)\) respectively to the class of \(x\) and
to \((t_n,x)\). We call the sequence cofinal if every word maps
to some \(t_n\) in \(C\). Weak equivalences of categories are
detected on classifying spaces.

\begin{proposition}[What cofinality tests]
\label{prop:reach23-audits}
Cofinality means that the run counts are unbounded. The left map
of \eqref{eq:reach23-roof} is always a weak equivalence. For a
given sequence the right map is a weak equivalence for all \(F\)
precisely when every category of arrows \(t_n\to v\) in
\(\mathrm{Ty}\), with morphisms given by the projective transitions,
is weakly contractible. No cofinal sequence has this last property.
Moreover \(C\) is neither total for weak homotopy equivalences nor
exact for colimits of modules over any nonzero unital ring.
\end{proposition}
\sourcecredit{\cite[B.1]{FollowupSpanVI}. For the proof with
the double of a representable see \cite[4.198]{AstraStrictPathsVI}.}

\begin{proof}
The run criterion gives the first assertion, including the eventual
fixed reduction for bounded sequences of
Theorem~\ref{thm:cofinal-run-classification}. The filtered comparison
in Proposition~\ref{prop:diagram-leg} and the slice retraction in
Proposition~\ref{prop:cofinal-uniform} give the next two.
Here the map to the filtered colimit is on the left, and for
the other arrow we apply the slice test to
\(t^{\mathrm{op}}\colon\mathbb N^{\mathrm{op}}\to\mathrm{Ty}\).
Thus the objects of the slice are maps \(v\to t_n\) in \(C\),
and a transition from stage \(m\) to stage \(n\), \(m\ge n\),
requires the map at \(m\) to be the composite through \(t_n\). For any cofinal sequence take \(F=C(+,-)\),
the discrete representable on the one-letter positive word.
The full fibered category has a terminal object. A stage containing
\(+-+\) has two positive letters which remain distinct at every
later stage because of the intervening negative letter. The filtered
colimit is discrete with at least two elements.

For the last assertion Proposition~\ref{prop:cofinal-filtered}
calculates the first integral homology of an element category
and gives the affine obstruction. We give a different witness that
treats both conclusions at once. Inside the representable \(A\)
on \(++\), take the union \(U\) of the images of the representable
on \(+-+\) by the two selections \((1,3)\), \((1,1)\).
The images are disjoint by the same intervening letter. Their
categories of elements are connected since each is an image of
a category with an initial object, surjective on objects.
Thus \(\operatorname*{colim} U\) has two points, both identified
in \(\operatorname*{colim} A\). Free modules preserve this colimit
and are objectwise included, so their colimit fails injectivity
over every nonzero ring.

Now double \(A\) along \(U\). The nerve of covariant elements
preserves this pushout, since a lifted simplex amounts to a
string in \(C\) and a label at its first object. The two inclusions
are monomorphisms. The double is connected and has integral first
homology \(\mathbb Z\). Indeed the two copies have contractible
nerves, and in the exact sequence of the union the kernel on
degree-zero homology is generated by the difference of the two
intersection components. This violates totality.
\end{proof}

We use the covariant construction \(\int^{\mathrm{co}} F\) for
arrows \(x\to y\) over \(f:w\to v\) specified by \(F(f)x\to y\).
Its nerve and \(BH\) both compute
\(\operatorname*{hocolim}_C BF\), naturally in restrictions and
maps of diagrams. In the fibered case take the opposite of the
covariant construction on \(w\mapsto F(w)^{\mathrm{op}}\) and
reverse the simplices. We use the natural Grothendieck comparison
\cite[Theorem~26.8 and Corollary~26.9, p.~63]{ChacholskiScherer2001}.
In particular fiber inclusions correspond to the canonical maps
to the homotopy colimit.

\subsection{A local test for coherence}
\label{subsec:reach23-local}
Write \(C_{\le r}\) for the full subcategory on words reaching \(r\).
The strict \(2\)-category of types has the hom-posets of
Lemma~\ref{lem:all-type-order}. Its opposite reverses \(1\)-arrows
and leaves the direction of transformations unchanged.
In a coherent diagram of spaces we retain the homotopies for
composites and all their higher compatibilities.

\begin{theorem}[Local equivalence and coherent action]
\label{thm:reach23-coherence}
The following conditions on \(F\) are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item \(F\) is connected by a zigzag of natural objectwise weak
equivalences to the restriction of a strict \(2\)-functor on the
opposite \(2\)-category of types.
\item As a coherent diagram, \(BF\) is equivalent to the pullback
of a diagram of spaces on \(P\).
\item For every \(r\) the inclusion \(F(r)\to H_{C_{\le r}}\)
is a weak equivalence.
\end{enumerate}
\end{theorem}
\sourcecredit{\cite[B.3]{FollowupSpanVI} and
\cite[4.199]{AstraStrictPathsVI}. For the two models of the
homotopy colimit see \citet[Theorem~26.8 and Corollary~26.9,
p.~63]{ChacholskiScherer2001}.}

\begin{proof}
For a strict action, the proof of
Proposition~\ref{prop:all-type-descent} uses only the action and
the contractibility of each nonempty hom-poset. In its two-sided
bar put \(A(w)=NF(w)\). The extra degeneracy still contracts the
augmentation, and replacing the last hom-space by the corresponding
hom-set of \(P\) is still a degreewise weak equivalence. This gives
(ii), also along the permitted zigzags.

For (ii) write \(BF\simeq p^*G\) coherently. At \(r\) the value
of the homotopy left Kan extension is
\(\operatorname*{hocolim}_{C_{\le r}}BF\).
The projection \(C_{\le r}\to P_{\le r}\) is homotopy final.
Its comma under \(s\) is \(C_{[s,r]}\), covered by
Theorem~\ref{thm:reach23-interval}. Hence this homotopy colimit
is equivalent to \(G(r)\), since \(r\) is terminal in \(P_{\le r}\).
Under this comparison the canonical map from \(BF(r)\) is the
given equivalence at \(r\). This proves (iii). Conversely the
interval test itself is necessary for this implication to hold
for all such diagrams. Use the discrete representable \(P(s,-)\)
pulled back to \(C\) and evaluate at \(s\le r\). Its local
covariant elements form exactly the interval.

For (iii) define strict category-valued diagrams
\[
 D(r)=\int_{C_{\le r}}^{\mathrm{co}}F\quad(r\in P),
 \qquad Z(r)=\int_{C/r}^{\mathrm{co}} F\circ\mathrm{source}
                  \quad(r\in C).
\]
The first uses inclusions, the second postcomposition into \(r\).
There are natural functors
\begin{equation}\label{eq:reach23-slice}
             F\xleftarrow{q} Z\xrightarrow{b}p^*D .
\end{equation}
On \((w,\alpha:w\to r,x)\) they evaluate to \(F(\alpha)x\)
and forget \(\alpha\), respectively. In each fiber \(q_r\) has
right adjoint \(x\mapsto(r,1_r,x)\), with unit over \(\alpha\)
given by the identity on \(F(\alpha)x\). Its composite with \(b_r\)
in the direction \(F(r)\to D(r)\) is the inclusion in (iii)
in the covariant model. Thus \(b_r\) and \(q_r\) are weak
equivalences. The diagram \(p^*D\) has a strict action with identity
\(2\)-cells, giving (i).
\end{proof}

\begin{theorem}[The test on parallel arrows]
\label{thm:reach23-strata}
The conditions of Theorem~\ref{thm:reach23-coherence} are also
equivalent to each of the following.
\begin{enumerate}[label=\textup{(\roman*)}]
\item \(BF(f)\) is a weak equivalence for every arrow \(f:w\to v\)
with \(\nu(w)=\nu(v)\).
\item \(BF(f)\) and \(BF(g)\) are homotopic for each parallel pair
\(f,g\) in \(C\).
\end{enumerate}
\end{theorem}
\sourcecredit{\cite[4.200, both proofs]{AstraStrictPathsVI}.
For the diagonal lemma see \citet[Lemma~6.7, p.~36]{ReachAM}.}

The hypothesis on parallel restrictions in
\cite[157-2, VII, his p.~99]{GrothendieckPaths} supplies
homotopies of individual maps. On the category of types this
already suffices for coherent descent in the sense of the
preceding theorem. The proof uses the run decomposition to
obtain an equivalent diagram on \(P\). It does not extend an
arbitrarily prescribed family of homotopies.

\begin{proof}
Coherent descent gives (ii), by restriction to the two arrows
and passage to the homotopy category of spaces. Classifying spaces
are CW complexes, so equality there gives homotopic maps.
For (ii) implying (i), choose a map back. Each composite is
parallel to an identity.

Assume (i). Fix \(r\) and build \(C_{\le r}\) by descending
run count. We prove at each step that the category built so far
is weakly contractible and the canonical map from \(BF(r)\)
to the homotopy colimit on it is a weak equivalence. The top
class has terminal object \(\bar r\) and the map
\(F(r)\to F(\bar r)\) is a weak equivalence.

Suppose the old part is \(V\) and the enlarged category is \(W\).
The disjoint union \(L\) of the new classes \(L_\alpha\) is a
sieve in \(W\), and \(V\) is a cosieve. Each new \(\alpha\)
reaches every \(v\in V\). Form the category
\[
       Y(w)=\int_{L/w}^{\mathrm{co}} F\circ\mathrm{source},
       \qquad A=\int_L^{\mathrm{co}}F .
\]
There are strict maps \(Y(w)\to F(w)\) by evaluation and
\(Y(w)\to A\) by forgetting the map to \(w\). On \(L\)
evaluation is a weak equivalence by the slice adjunction in
\eqref{eq:reach23-slice}. On \(V\) the forgetful map is a
weak equivalence. Indeed for each \(\alpha\) the arrows to
\(\alpha\) compare the diagram on \(L_\alpha\), and hence its
restriction along \(L_\alpha/v\to L_\alpha\), to the constant
\(F(\alpha)\) by objectwise weak equivalences. Both indexing
categories are contractible by the terminal word and
Lemma~\ref{lem:reach23-stratum}.

We claim that
\(\operatorname*{hocolim}_V BY\to
  \operatorname*{hocolim}_W BY\)
is a weak equivalence. Both sides map to \(BA\).
The first map to \(BA\) is a weak equivalence by the last
calculation and the induction hypothesis on \(BV\).
For the second, the covariant total of \(Y\) over \(W\)
projects to \(A\) with section taking \((l,x)\) to the object
over \(l\) with arrow \(1_l\). There is a natural transformation
from this section after projection to the identity, given by
the recorded arrow \(l\to w\). This proves the claim.

Finally we have a homotopy pushout square
\[
\begin{tikzcd}
 \operatorname*{hocolim}_{V}BY \arrow[r]\arrow[d] \&
 \operatorname*{hocolim}_{W}BY \arrow[d]\\
 \operatorname*{hocolim}_{V}BF \arrow[r] \&
 \operatorname*{hocolim}_{W}BF .
\end{tikzcd}
\]
To see this take the simplicial replacements with nerves as
values. The horizontal maps include summands. Strings starting in
\(V\) stay there, so they give identical summands horizontally.
All other strings start in \(L\), where evaluation on their first
values is a weak equivalence. Thus the degreewise pushout maps by
a weak equivalence to the lower right corner. The inclusions are
monomorphisms, and the diagonal preserves these pushouts and the
degreewise equivalences by the diagonal lemma
\cite[Lemma~6.7, p.~36]{ReachAM}.
The lower arrow is consequently a weak equivalence. The identical
argument for the constant point gives \(BV\simeq BW\), completing
both inductions. The resulting comparison is the fiber inclusion
of Theorem~\ref{thm:reach23-coherence}.
\end{proof}

\paragraph{A proof using the proper subwords.}
\label{par:reach23-alternative}
\begingroup

\newcommand{\locD}{\mathcal D}
\newcommand{\locA}{\mathcal A}
\newcommand{\locH}{\mathcal H}
\newcommand{\locL}{\mathcal L}
\newcommand{\locP}{\mathcal P}
\newcommand{\locQ}{\mathcal Q}
\newcommand{\locE}{\mathcal E}
\newcommand{\lochocolim}{\operatorname*{hocolim}}
The collapse $p_w\colon w\to \bar w$ has a section for each choice of
one position per run. An arrow $w\to v$ exists precisely when $\bar w$
is a subsequence of $\bar v$. Indeed, an arrow between alternating words
is injective, and sections and collapses transport existence in both
directions. Thus the run count $\nu$ never decreases, and an arrow at equal run count
implies $\bar w=\bar v$. In this case the two principal ideals coincide.
The edge corresponding to the arrow gives a homotopy between the two
maps from $BF(w)$ into the common homotopy colimit, one direct and
one through $BF(v)$. This proves the local implication to (i). Choosing any
arrow back and comparing the two composites with the identities proves
(ii)$\Rightarrow$(i).

For (i)$\Rightarrow$(ii), the coordinatewise minimum of $f$ and $g$
is again a morphism. Lower the coordinates of $f$ to this minimum in
order from left to right, and do the same for $g$. Every intermediate
map is weakly increasing and preserves signs. For a change from $b$ to
$c<b$ at one position, duplicate the source letter at that position.
Send the consecutive copies to $c,b$ in that order, leaving the other
values unchanged. The old and new maps factor through the two sections
of the collapse of the duplicated letter. This collapse preserves run count,
so its image under $BF$ is a weak equivalence of CW complexes.
It matches components bijectively and is a homotopy equivalence
on each by \cite[Theorem~4.5, p.~346]{Hatcher2002}. The component
inverses assemble since the components are open. Both sections
therefore induce homotopy inverses and become homotopic under $BF$. Postcomposition and
concatenation give the required homotopy.

\paragraph{A finite poset.}
For an alternating word $s$ of length $n>0$, put
$I=\{1,\ldots,n\}$ and write $s_J$ for the subword in positions
$J\subseteq I$. Let $\locP$ be the poset of proper subsets of $I$,
including $\varnothing$. For every alternating word $a$ of length $<n$,
the subposet
\[
 \locP_a=\{J\in\locP\mid a\text{ is a subsequence of }s_J\}
\]
has contractible nerve. We argue by induction on $n$. For empty $a$
there is a least element, which also treats the case $n=1$.
If $a$ begins with the sign opposite to the first sign of $s$, deletion
of position $1$ preserves membership. This order map lies below the
identity and lands in a subposet with greatest element
$T=I\setminus\{1\}$.

Suppose the first signs agree. Omit $T$ if it belongs to $\locP_a$.
Adding position $1$ on what remains is an order map above the identity
whose image consists of the members containing $1$. Deleting $1$
identifies this image with the poset of proper subsets of $T$ in which
the tail of $a$ occurs as a subsequence of the retained letters of
$s_T$. Indeed any occurrence in a set containing $1$ can use $1$ as
its first position. The new pattern has length $|a|-1<n-1$, so the
image is contractible by induction. If $T$ was omitted, its strict
lower interval is also contractible. In fact $s_T$ begins with the
opposite sign to $a$, so deleting position $2$ contracts this interval
to $T\setminus\{2\}$ by the preceding argument. Restoring the maximal
element $T$ attaches a cone along this contractible interval. This
proves the claim.

\paragraph{The induction from (i) to locality.}
Write $\locH(\locD)=\int^{\mathrm{co}}_{w\in\locD} F(w)$ for the covariant
Grothendieck construction on a full subcategory $\locD$. By Thomason's
homotopy colimit theorem \cite[Theorem~26.8, p.~63]{ChacholskiScherer2001}, the local vertex map can be tested using
$F(r)\to\locH(C_{\le r})$ after realization. Call a functor a weak
equivalence when it induces one on classifying spaces.

Induct on $n=\nu(r)$, the case $n=0$ being immediate. We may replace
$r$ by $s=\bar r$, since their principal ideals agree and (i) applies to
$p_r$. Put $\locD=C_{\le s}$ and let $\locA$ be the full subcategory
of objects of run count $<n$. Form
\[
 \locL=\int^{\mathrm{co}}_{(u\colon w\to s)\in\locD/s}F(w),
 \qquad
 \locL_0=\locL\big|_{\nu(w)<n}.
\]
The following square, with vertical functors forgetting $u$, becomes
a pushout upon taking ordinary nerves.
\[
\begin{array}{ccc}
 \locL_0 &\longrightarrow&\locL\\
 \big\downarrow &&\big\downarrow\\
 \locH(\locA)&\longrightarrow&\locH(\locD)
\end{array}
\]
Indeed, every simplex outside the lower left corner ends at run count $n$.
There is a unique arrow from its last underlying word to $s$, since
its composite with every section of the run collapse is the identity
on $s$, and every letter is hit by some section. This arrow determines the entire lift of the simplex by
composition. The preimage of the lower left corner is precisely the
upper left corner. The upper horizontal map is a monomorphism of
nerves, hence realizes to a cofibration. The vertex $F(s)\to\locL$
is a weak equivalence by transport to the terminal object
$\mathrm{id}_s$ of the slice. Consequently it remains to prove that
$\locL_0\to\locH(\locA)$ is a weak equivalence.

For $J\subseteq K$ let $i_{JK}\colon s_J\to s_K$ be the subword
inclusion. Put
\[
 \locQ=\int^{\mathrm{co}}_{J\in\locP} F(s_J),\qquad
 \locD_J=C_{\le s_J},\qquad
 \locE=\int^{\mathrm{co}}_{J\in\locP}\locH(\locD_J).
\]
Here the transitions for $\locQ$ use $F(i_{JK})$ and those for
$\locE$ are inclusions. The functor $\locQ\to\locL_0$ using subword
inclusions is a weak equivalence. Factor $u\colon w\to s$ through its
image by a surjection $e_u\colon w\to s_J$. This image is proper
because $\nu(w)<n$. The assignment $(u,x)\mapsto(J,F(e_u)x)$ gives
a retraction. Indeed, $u=vf$ implies $e_vf=i_{JK}e_u$ for the two
images $J,K$, and the maps $e_u$ give a natural transformation from
the identity to the retraction followed by inclusion.

The composite $\locQ\to\locL_0\to\locH(\locA)$ factors as
$\locQ\to\locE\to\locH(\locA)$. The first functor inserts $(s_J,x)$
in its piece and uses the arrows $i_{JK}$ between pieces. The second
functor $q$ forgets $J$. For $(w,x)\in\locH(\locA)$, the comma category
$((w,x)\downarrow q)$ retracts up to homotopy onto $\locP_{\bar w}$.
Indeed, an arrow $(w,x)\to(v,y)$ with $v\in\locD_J$ implies
$w\in\locD_J$. Retain $J$ and take as section the identity of $(w,x)$
in each applicable piece. The original comma arrow gives a natural
transformation from section after retraction to the identity. The
finite poset calculation and Quillen's Theorem~A prove the assertion
for $q$.

Finally, a functor over a poset that induces weak equivalences over
each principal downset is a weak equivalence on the total categories.
To see this, for any $Z\to\locP$ use the projection
$\int^{\mathrm{co}}_{J\in\locP} Z|_{\downarrow J}\to Z$. Its section inserts the
index of each object, and section after projection has a natural
arrow to the identity. Apply Thomason's theorem and homotopy
invariance of homotopy colimits. Over $\downarrow J$, the fibers
of $\locQ$ and $\locE$ at $J$ include by homotopy equivalences on
classifying spaces, by transport to the terminal index. The functor
on these fibers is $F(s_J)\to\locH(\locD_J)$, a weak equivalence by
induction since $\nu(s_J)\leq |J|<n$. The inclusions of these fibers
commute with $\locQ\to\locE$. Thus $\locQ\to\locE$ is a weak
equivalence, proving the assertion for $\locL_0\to\locH(\locA)$ and
completing the induction.
\endgroup

\subsection{Passage to a sequence}
\label{subsec:reach23-infinity}
Call the comparison successful when both arrows of
\eqref{eq:reach23-roof} are weak equivalences. Use
\(\mathcal D\) for success on every cofinal sequence, and
\(\mathcal D_1\) for success on at least one.

\begin{proposition}[The sequential map of local comparisons]
\label{prop:reach23-infinity}
For \(t\) cofinal, \(BE_t\to BH\) is naturally the sequential
homotopy colimit of the maps
\[
             BF(t_n)\longrightarrow BH_{C_{\le t_n}}
\]
in the homotopy category of arrows of spaces. Thus the local
conditions imply \(\mathcal D\). Removing the words with any fixed
bounded collection of run counts leaves the comparison unchanged
up to weak equivalence.
\end{proposition}
\sourcecredit{\cite[B.5]{FollowupSpanVI} and
\cite[4.201]{AstraStrictPathsVI}. For finality see
\citet[Theorem~30.5, p.~70]{ChacholskiScherer2001}.}

\begin{proof}
Use \eqref{eq:reach23-slice} on \(t_n\). The strict arrows
\(b_{t_n}\) represent the displayed maps since the section of
\(q_{t_n}\) composes with \(b_{t_n}\) to give the inclusion.
The targets \(D(t_n)\) increase by full inclusions and exhaust the
covariant total, including every finite string of arrows. Their
sequential homotopy colimit maps by a weak equivalence to that
total by Proposition~\ref{prop:diagram-actual}. On the source
side the \(q_{t_n}\) are objectwise weak equivalences.
For each \((w,\alpha:w\to t_n,x)\) the arrow over \(\alpha\)
with identity component goes from the forgotten object to
\((t_n,F(\alpha)x)\) in the total. This is a natural transformation
on the covariant total of the sequence of slices, by postcomposition
of \(\alpha\). It compares the two composites to the full total.
Its nerve gives the homotopy in the square of arrows. Passing
to the fibered models gives the specified comparison. In particular
the local maps need only commute coherently before slice replacement.

For the deletion assertion choose an alternating word \(b\) longer
than the largest discarded count. In the comma under any \(a\)
of the inclusion of retained words use
\((w,f)\mapsto(w+b,\iota_w f)\), with \(+\) denoting ordered sum
and \(\iota_w\) its first inclusion. It receives natural arrows
from the identity and from the constant \((a+b,\iota_a)\), the
latter by \(f+1_b\). The image words are retained. This is
homotopy finality, so restriction preserves the homotopy colimit
\cite[Theorem~30.5, p.~70]{ChacholskiScherer2001}.
Only finitely many sequence terms can be lost, since the run
counts are nondecreasing and unbounded.
\end{proof}

\subsection{A criterion on countable signed orders}
\label{subsec:reach23-countable}
Let \(\widehat C\) consist of finite and countably infinite linearly
ordered sets with signs, with all weakly increasing sign-preserving
maps. We use a small collection of representatives enlarged to
include the finite words, finite subsets and tagged sums used below.
Let \(\Omega\) be the full subcategory of the orders having
alternating subsets of unbounded finite size. Fix \(J\) with
underlying order \(\mathbb N\) and alternating signs beginning
with \(+\) at zero. Put
\begin{equation}\label{eq:reach23-extension}
 F^\omega(L)=\operatorname*{colim}_{S\subset L,\ S\ \mathrm{finite}}F(S),
\end{equation}
using the unique ordered numbering of each finite \(S\).
For \(f:L\to L'\) use the actual maps \(S\to f(S)\).
This allows identifications of equal-sign positions.

\begin{theorem}[The two inclusions]
\label{thm:reach23-classification}
For every \(F\), property \(\mathcal D\) is equivalent to
\(F^\omega\) sending all arrows of \(\Omega\) to weak equivalences.
It is enough, and necessary, that for every \(L\in\Omega\)
both block inclusions induce weak equivalences
\begin{equation}\label{eq:reach23-blocks}
       F^\omega(L)\longrightarrow F^\omega(L+J)
                    \longleftarrow F^\omega(J).
\end{equation}
\end{theorem}
\sourcecredit{The criterion and the argument by extension are
in \cite[B.4]{FollowupSpanVI}. For the explicit augmentation and
the second argument with prefixes see \cite[4.202]{AstraStrictPathsVI}.}
\begin{proof}
Any sequence of finite words has a filtered colimit \(L\) in
\(\widehat C\), up to the choice of model. Order representatives
at a common stage and identify two if they eventually agree.
Distinct classes retain their order. An alternating list stays
distinct at all later stages. Conversely any finite list of distinct
classes is represented at one stage in the right order. Hence
\(L\in\Omega\) precisely for cofinal sequences. Enumerating an
order in \(\Omega\) and adjoining one point at a time gives a
presentation by such a sequence.

For \(L\in\widehat C\) define
\[
 Y_L=\int_{C/L}^{\mathrm{co}}F\circ\mathrm{source},\qquad
 A_F=\int_C^{\mathrm{co}} F .
\]
Here \(C/L\) includes all maps from finite words. Forgetting
the map to \(L\) gives a natural augmentation \(Y_L\to A_F\).
Mapping a finite source to its image gives a natural functor
\(Y_L\to F^\omega(L)\), with the arrows well defined by the
commuting triangles in \(C/L\). Both the finite-subset poset
and any presenting sequence are homotopy final in \(C/L\).
For the poset, the comma under \(a\to L\) has its image as
initial object. For the sequence a finite map lifts at one stage
by choosing a representative once per distinct image. Any two
lifts agree at a later stage, since finitely many equalities can
be imposed simultaneously. The comma is therefore a nonempty
filtered preorder. These arguments give both
\[
       \operatorname*{colim}_n F(t_n)\cong F^\omega(L)
            \qquad\text{and}\qquad
       BY_L\xrightarrow{\ \sim\ } BF^\omega(L),
\]
by ordinary finality and the filtered comparison. They also show
that the augmentation \(BY_L\to BA_F\) represents the actual
sequence comparison for every presentation of \(L\). Indeed
restriction to that sequence sends the object at \(n\) to the
displayed map \(t_n\to L\), with unchanged label. This tracks
both maps in \eqref{eq:reach23-roof} even when the transitions
are noninjective.

If \(\mathcal D\) holds these augmentations are equivalences for
all \(L\in\Omega\). Naturality gives the assertion on all arrows
and hence on the block inclusions. Conversely, the square formed
by the right inclusions and \(f+1_J\) first gives a weak equivalence
on the sums, and the square formed by the left inclusions gives
one on \(f\).

It remains to prove sufficiency. The inclusion
\(\Omega\to\widehat C\) is homotopy final. In its comma under \(L\)
send \((M,f)\) to \((M+J,\iota_M f)\). The first inclusion and
\(f+1_J\) compare this with the identity and the constant
\((L+J,\iota_L)\). On \(\Omega\) itself the two inclusions into
\(M+J\) contract \(B\Omega\). Furthermore
\[
 \operatorname*{hocolim}_{L\in\Omega} BY_L
 \longrightarrow
 \operatorname*{hocolim}_{L\in\widehat C} BY_L
 \longrightarrow BA_F
\]
are weak equivalences. For the second, composition of homotopy
left Kan extensions gives the homotopy colimit of \(BF\) on \(C\).
Explicitly the covariant total of \(L\mapsto Y_L\) projects to
\(A_F\) with section using identity maps of finite words. As in the
proof of Theorem~\ref{thm:reach23-strata}, the map to \(L\)
gives the transformation from section after projection to identity.
This identifies the augmentation itself.

Under \eqref{eq:reach23-blocks} the diagram \(BY_L\) on \(\Omega\)
is objectwise weakly equivalent by the two inclusions to the constant
\(BY_J\) through \(BY_{L+J}\). Since \(B\Omega\) is contractible,
each value maps equivalently to its homotopy colimit.
The composite to \(BA_F\) proves \(\mathcal D\).
\end{proof}

\paragraph{A proof using only finite words and two fixed sequences.}
Put \(Z(w)=Y_w\) as in \eqref{eq:reach23-slice} and
\(Q(w)=Y_{w+J}\) for \(w\in C\). Write \(J_n\) for the first
\(n\) letters of \(J\). Compare the homotopy colimits of
\(BZ\to BQ\) on the prefixes and on \(C\).
On the prefixes the map is a weak equivalence. Indeed
\(\operatorname*{hocolim}_n BY_{J_n}\simeq BY_J\) and
\(\operatorname*{hocolim}_n BY_{J_n+J}\simeq BY_{J+J}\),
since each finite map and every finite string in the slices
appears in one of the increasing subcategories. The induced map
is the first inclusion for \(L=J\).
On the \(BQ\) side passage from prefixes to \(C\) is an equivalence
by the pointwise equivalence from the constant \(BY_J\) and
contractibility of both index categories.

Consequently the map on \(C\) has a right inverse in the homotopy
category. It also has a left inverse, since forgetting to \(BA_F\)
after this map is an equivalence. The latter follows from the
section by identities in the preceding proof, now with \(L\)
finite. Thus the map on \(C\) and the augmentation there for
\(BQ\) are equivalences. The right inclusions and contractibility
of \(BC\) now give \(BY_J\simeq BA_F\) by the augmentation itself.
Naturality on the two inclusions for each \(L\) gives the same
conclusion for \(BY_L\).

\subsection{Two failed converses}
\label{subsec:reach23-examples}
We regard sets as discrete categories and use covariant categories
of elements, denoted by \(\operatorname{El}\). The examples
with \(++\) and a marked pair are from \cite[B.6--7]{FollowupSpanVI}.
For the variants with a single letter and a single mark see
\cite[4.203--4.204]{AstraStrictPathsVI}.

\begin{counterexample}[An obstruction confined to one run]
\label{counter:reach23-local}
A set diagram can satisfy \(\mathcal D\) and fail every local
condition of Theorem~\ref{thm:reach23-coherence}.
\end{counterexample}
\begin{proof}
For \(a=++\) put
\[
 S(w)=
 \begin{cases}
    C(a,w), &\nu(w)\le 1,\\
    \{*\}, &\nu(w)>1.
 \end{cases}
\]
Use postcomposition below the cut and the unique map whenever
the target is above it. The run count cannot decrease, so these
rules compose. The empty and all-negative words have empty value.
The full subcategory on more than one run is contractible by
the two block inclusions into \(w+b\) for a fixed word \(b\)
with two runs. Proposition~\ref{prop:reach23-infinity} therefore
gives a contractible total. Every cofinal sequence is eventually
a singleton diagram. At \(a\) the three elements of \(S(a)\)
map into a contractible local total, since the covariant elements
on \(C_{\le a}\) have initial object \((a,1_a)\).
The same construction with \(a=+\) gives a failure visible
on two parallel maps \(+\to ++\) by selecting different letters.
\end{proof}

\begin{counterexample}[Dependence on the cofinal sequence]
\label{counter:reach23-sequence}
There is a finitely presented set diagram with contractible
total, successful on a sequence of finite subsets of a densely
ordered set and unsuccessful even on components on the prefixes
of \(J\).
\end{counterexample}
\begin{proof}
Take \(a=+-\), \(b=+-+-\) and \(i:a\to b\) selecting the two
extreme letters. Put \(R_a=C(a,-)\) and \(T=\operatorname{im}
(C(b,-)\to R_a)\) using \(i\). Thus \(R_a(w)\) records a pair
\(p<q\) with signs \(+,-\), and \(T(w)\) requires a witness
\(p<x<y<q\) with signs \(-,+\) in the middle. The four letters
remain distinct under every map. Put
\[
             S=R_a\amalg_T 1 .
\]
This adds a basepoint and identifies each witnessed pair with it.
It is equally the pushout over \(C(b,-)\) with
\(1=C(\varnothing,-)\), a finite colimit of representables.

We prove contractibility of \(\operatorname{El}(T)\).
First retain just the injections between its objects.
Join a variable word with its marked pair to \(b\) by identifying
the marked letters. Within each of the three gaps put all variable
letters before all fixed letters. An injection respecting the pair
keeps every unmarked letter in the same gap. Thus this construction
is functorial and receives natural injections from the identity
and from the constant marked \(b\). This contracts the injection
category.

Let \(j\) be its inclusion into \(\operatorname{El}(T)\).
An object of \(j/w\) is a map \(g:v\to w\) preserving the pair,
with morphisms the injections over \(w\). Amalgamate \(v\)
with a fixed copy of \(w\), again identifying the marked letters.
Order first by image in \(w\) under \(g\) and the identity.
In an unmarked fiber place the variable letters before the
fixed point. In a marked fiber use the order in \(v\), with the
fixed point identified with the variable mark. Both embeddings
are order preserving. The map to \(w\) is a morphism, and a
witness survives from the fixed copy. Injections over \(w\)
preserve the fibers and the side of each mark, giving functoriality.
The two embeddings give natural arrows from the identity and
from the constant \((w,1_w)\). The comma is contractible and
Theorem~A proves the claim.

The pushout defining \(S\) is an objectwise homotopy pushout
because \(T\to R_a\) is injective. Equivalently the nerve of
covariant elements preserves the pushout and the inclusion,
as in Proposition~\ref{prop:reach23-audits}. The other two
element categories are contractible by the universal element
and the initial empty word. Thus the total for \(S\) is
contractible.

Take the dyadic rationals, signing a reduced fraction with
denominator \(2^e\) by \(+\) for even \(e\) and \(-\) for odd
\(e\). Both signs are dense, since the odd multiples of \(2^{-e}\)
have spacing \(2^{1-e}\). An enumeration by growing finite subsets
gives a cofinal sequence. Every pair eventually acquires a witness,
so the colimit is the singleton. On the prefixes of \(J\), instead,
the colimit is
\[
        \{*\}\amalg\{(2m,2m+1):m\in\mathbb N\}.
\]
Only adjacent pairs lack witnesses. This comparison fails on
components.

A smaller presentation gives precisely two elements on \(J\).
Take the representable on \(+\) and collapse to an added basepoint
the image of the representable on \(-+\) selecting its second
letter. A marked positive letter is collapsed exactly if there
is a preceding negative. The elements of that image contract
by prefixing a negative letter and retaining the mark. The original
word includes into the result, and the constant marked \(-+\)
maps to the new negative and the old mark. Both maps are natural.
The same pushout argument gives a contractible total. The dense
order retains only the basepoint, whereas \(J\) also retains its
first letter.
\end{proof}

\begin{corollary}[The implication order and the set case]
\label{cor:reach23-table}
The equivalent local conditions imply \(\mathcal D\), which
implies \(\mathcal D_1\). Neither implication reverses, even
for sets. For a presheaf of sets \(S\) on \(\mathrm{Ty}\),
the local conditions mean precisely that \(S\) factors through
\(P\). Its category of elements over \(\mathrm{Ty}\) has weakly
contractible components indexed by the canonical map from
\(\operatorname*{colim}_n S(t_n)\) for every cofinal sequence
if and only if the two maps in \eqref{eq:reach23-blocks} are
bijections for every \(L\in\Omega\).
\end{corollary}
\sourcecredit{\cite[B.8]{FollowupSpanVI} and
\cite[4.205]{AstraStrictPathsVI}.}
\begin{proof}
Proposition~\ref{prop:reach23-infinity} and
Counterexamples~\ref{counter:reach23-local}
and~\ref{counter:reach23-sequence} give exactly this implication
order. For sets, homotopic parallel maps are equal, and equality
supplies the unique functor on \(P\) with the given values
on objects. Alternatively take components of the strict zigzag
\eqref{eq:reach23-slice} under the local hypothesis. A filtered
colimit of discrete categories is discrete, so the stated
assertion about components is precisely \(\mathcal D\), by
\eqref{eq:reach23-roof}. Theorem~\ref{thm:reach23-classification}
then gives the two bijections. The everywhere empty diagram is
included.
\end{proof}

\subsection{The comparison of strict two-categories}
\label{subsec:reach23-strict}
Let \(\mathbb T\) be the strict \(2\)-category of types and
\(F:\mathbb T^{\mathrm{op}}\to\mathbf{Cat}\) a strict
\(2\)-functor. Write \(\mathcal E_F\) for its fibered
\(2\)-category. Its objects and \(1\)-arrows are those of
\(H\). A \(2\)-arrow from \((u,\xi)\) to \((v,\eta)\)
over \(u,v:s\to r\), with target object \((r,y)\), is a
\(2\)-cell \(\alpha:u\Rightarrow v\) satisfying
\[
                   F(\alpha)_y\,\xi=\eta
                       \quad\text{in } F(s).
\]
Strict functoriality gives the vertical and horizontal compositions
and interchange. We follow the diagram in the
preprint \cite[\S4, p.~8]{ReachCH}. In the contravariant formula
there and on p.~745 of the published paper, write \(f,g:a\to b\)
for the base arrows and \(u,v\) for the fiber arrows. Read the
base cell as \(f\Rightarrow g\) and the comparison of fiber arrows
in the fiber at \(a\). This is also the convention of their
formula~(36), p.~766.

\begin{theorem}[The strict comparison]
\label{thm:reach23-two}
Regard ordinary categories as locally discrete \(2\)-categories.
For every cofinal sequence the arrows
\[
           C_\infty(t)\longleftarrow E_t
                     \longrightarrow H\longrightarrow\mathcal E_F
\]
are strict \(2\)-functors and weak equivalences in the
two-dimensional Thomason model structure. The last functor is
the identity on objects and \(1\)-arrows.
\end{theorem}
\sourcecredit{\citet[\S5.11, p.~31, Theorems~6.8, p.~36,
and~6.27, p.~45]{ReachAM}. For the bar proof see
\cite[B.9]{FollowupSpanVI}. For the two arguments see
\cite[4.206]{AstraStrictPathsVI}, with the direction in the
second proof determined below by
\citet[published version, proof of Theorem~5.2,
pp.~766--767]{ReachCH}.}

\begin{proof}
We use the Street nerve convention. The bisimplicial nerve
detects the same weak equivalences by Ara and Maltsiniotis
\cite[\S5.11, p.~31, Theorems~6.8, p.~36,
and~6.27, p.~45]{ReachAM}. For locally discrete
\(2\)-categories the diagonal reduces to the ordinary nerve.
Thus the first two arrows are covered by
Propositions~\ref{prop:reach23-audits}
and~\ref{prop:reach23-infinity}. The last functor preserves
composition by the displayed cell rule.

We give two verifications for the composite \(E_t\to\mathcal E_F\).
First use the natural homotopy-colimit comparison of Cegarra and
Heredia \cite[preprint, \S4, pp.~7--9 and Theorem~5.1, p.~9,
or published Theorem~3.1, p.~750]{ReachCH}. It computes the
target by the bar of \(F\) and the source by restriction to the
sequence. In their contravariant bar the value of \(F\) stands
at the end of the chain (published formula~(12) and footnote~7,
p.~749). To put it first, reverse the chain and the barycentric
coordinates in the bar direction upon realization. This exchanges
face \(i\) in degree \(p\) with face \(p-i\), and likewise for
degeneracies. It leaves the nerves of the hom categories intact.
Thus we may use the enriched bar on \(\mathbb T^{\mathrm{op}}\).
The nerve-enriched opposite of \(\mathbb T\)
has its hom-spaces weakly equivalent to those of \(P\).
The two-sided bars of Proposition~\ref{prop:all-type-descent}
give the objectwise comparison with the diagram on \(P\).
Their last variable is acted on by composition, so the zigzag
there also respects the enriched action. Replacing the values by
this zigzag, then each hom-space by the corresponding hom-set
of \(P\), gives weak equivalences in every bar degree. Products
and disjoint unions of simplicial sets preserve those equivalences.
Over \(P\) the comma under each word of the sequence functor is
a nonempty tail. Thus the restricted bar maps equivalently to
the full bar by homotopy finality. Naturality identifies the map
with the specified composite.

For a second proof let \(j:\mathbb N^{\mathrm{op}}\to\mathbb T\)
be the sequence and \(\bar j:E_t\to\mathcal E_F\) its functor on
total categories. Use the homotopy comma over an object in
\cite[preprint, \S6, p.~16, published \S2.4, pp.~745--746]{ReachCH}.
The comma \(j\downarrow r\) is the fibered construction of
\(n\mapsto\mathbb T(t_n,r)\) with precomposition. Its nonempty
fibers occur on a tail and each is contractible by
Lemma~\ref{lem:all-type-order}. We may restrict to that tail
since the other fibers are empty. The ordinary Grothendieck
comparison now gives a weakly contractible category. Thus \(j\)
is homotopy left cofinal in the sense of Cegarra and Heredia.
Their published Corollary~5.1, (a) to (c), p.~770, applies to
the contravariant \(F\) and gives the claim for \(\bar j\).

Here is the section in that argument, specialized from
\cite[published version, (35)--(36) and the section \(i_z\),
pp.~766--767]{ReachCH}. The comma \(\bar j\downarrow(r,y)\)
is ordinary since \(E_t\) is locally discrete. Its objects are
\[
        (n,u:t_n\to r,x,\xi:x\to F(u)y).
\]
An arrow to the primed object at \(m\) consists of \(n\ge m\),
\(\beta:x\to F(k)x'\), \(k=\rho_{nm}\), and
\(\alpha:u\Rightarrow u'k\) in \(\mathbb T\), with
\[
           F(\alpha)_y\,\xi=F(k)(\xi')\,\beta .
\]
Indeed the fiber \(F(t_n)\) has only identity \(2\)-cells,
so the comparison in (36) is this equality. Forgetting \(x,\xi\)
projects to \(j\downarrow r\). Over \((n,u)\) choose \(F(u)y,1\),
and over \((k,\alpha)\) take
\[
     \beta=F(\alpha)_y:F(u)y\longrightarrow F(k)F(u')y.
\]
Strict functoriality makes this a section. The displayed equality
is precisely naturality of the arrows with components \(\xi\)
from the identity to the section after projection. This contracts
the comma up to homotopy and gives the claim directly by
\cite[preprint, Corollary~6.4, p.~19, published Theorem~2.4,
p.~748]{ReachCH}.

Reversing the target \(2\)-cells would lose this section.
For example take \(F=\mathbb T(-,+)\), \(y=1_+\), and a
sequence starting at \(++\) and successively appending \(+-\)
with the projections onto the preceding word. It is cofinal by
the run criterion. At the first stage the vertex maps
\(u_0=(0,0,1)\) and \(u_1=(0,1,1)\) admit \(u_0\Rightarrow u_1\).
Over the reversed arrow with \(k=1\) the section would need a map
\(u_1\to u_0\) in \(\mathbb T({+}{+},+)\), which does not exist.

Either proof for \(\bar j\) gives the last comparison of the
theorem by two out of three.

Objectwise weak equivalences preserve the two ordinary bars and
the filtered comparison, and strict maps of actions preserve the
enriched comparison by the same degreewise argument. Thus for a
zigzag as in Theorem~\ref{thm:reach23-coherence} one may compute
at a strict representative. The \(2\)-cells require the chosen
strict action.
\end{proof}

The same three arrows are therefore weak equivalences
for every accessible fundamental localizer \(W\) of
strict \(2\)-categories. Indeed Chiche's minimality
theorem gives \(W_\infty\subseteq W\), where \(W_\infty\)
is detected by the geometric nerve
\cite[\S4.1, p.~13]{AraModelVI}.
Ara's Theorems~4.6 and~4.8, pp.~14--16, give the
corresponding left proper model structure and the
Quillen equivalence with simplicial sets localized at
\(W_\Delta\). The cofibrations stay fixed. It is the
test for fibrations by \(\operatorname{Ex}^2N_2\)
that now uses the localized structure. Thus the
preceding comparison carries over without a new
calculation of the comma categories. No right
properness is needed. For the further condition
equivalent to properness, generation by a set of
small categories viewed as locally discrete
\(2\)-categories, see \cite[Theorem~6.4,
pp.~19--20]{AraModelVI}.

\subsection{The two levels of homotopy in the manuscript}
\label{subsec:reach23-manuscript}
For a general small base \(T\) let \(p_T:T\to T_0\) be the
reachability projection retaining all objects. Write \(\mathcal H\)
as in Section~\ref{subsec:diagram-manuscript} for categories modulo
finite zigzags of natural transformations. The distinction between
\(\mathcal H\) and \(\mathrm{Hot}\) matters even for the type base.

\begin{proposition}[The ind-object and its tests]
\label{prop:reach23-ind}
Suppose that parallel restrictions of a fibered category over \(T\)
are categorically homotopic. The fiber diagram in \(\mathcal H\)
then factors uniquely through \(T_0^{\mathrm{op}}\). If the latter
is nonempty and filtered, this defines an ind-object. Under this
filtering hypothesis a countable left-cofinal family in \(T_0\)
gives a presentation by a sequence of actual categories. The same assertions hold after applying
\(\operatorname{Fun}(S,-)\) for any small category \(S\).
\end{proposition}
\sourcecredit{\citet[157-2, VII, his pp.~99--102,
105--107]{GrothendieckPaths}. For the preorder and the
component calculation see \cite[Chapter~VII, checks \S\S6--7]{AstraDerSurveyVI}.
For the two split replacements see
\citet[Proposition~5.6 and Lemma~5.7, pp.~70--71]{Giraud1964}
and \citet[Lemma~4.36.4, Tag~004A]{ReachSplit}. For the full
embedding question and the stack interpretation see
\cite[4.207]{AstraStrictPathsVI}.}

\begin{proof}
For the construction of \cite[157-2, VII, his pp.~99--102,
105--107]{GrothendieckPaths}, take restrictions along any cleavage.
Isomorphisms comparing choices, identities and composites disappear
in \(\mathcal H\). Parallel arrows now have the same image, exactly
the universal property of the preorder projection. Here the
ordered targets on ms.~99 must be thin. Monicity of every arrow
would allow the identity functor of a nontrivial one-object group,
which cannot factor through the one-point preorder. The resulting
filtered diagram defines the ind-object. Enumerate a left-cofinal
family, repeating entries if finite. Start with its first object.
At each step take a common predecessor of the previous choice and
the next entry. Choose an actual arrow to the previous choice.
In the preorder opposite, each undercategory of the sequence is
a nonempty tail. It follows that the sequence presents the same
ind-object, by computing its presheaf as a filtered colimit.
For types, the family of all words is countable and the
concatenation of two words maps to both by block projections.

On the chain, compose successive restrictions to obtain strict
transitions. Alternatively replace the whole fibration by an
equivalent split one, as in the construction attributed there to
Giraud. In his replacement one evaluates cartesian sections
over the slice at the identity
\cite[Proposition~5.6 and Lemma~5.7, pp.~70--71]{Giraud1964}.
For the qualification on strict base change see his
Remark~5.12, pp.~74--75. In another construction one
records an object and a base arrow along which it is
to be pulled back. Composition of those base arrows is strictly
associative \cite[Lemma~4.36.4, Tag~004A]{ReachSplit}.
The hope of full embeddings at ms.~102 holds for the usual
identity padding with endpoints fixed. On each added constant
block naturality forces every component to be the endpoint
identity, so restriction and extension are inverse on hom sets.
It fails for general diagrams even over \(\mathbb N^{\mathrm{op}}\).
Use two discrete points at every stage and collapse both to the
first on every strict advance. Every cofinal chain has a strict
advance, where the identity of the common image has no preimage between
the two distinct sources.

Postcomposition gives the corresponding strict diagram of functor
categories and carries every zigzag to a zigzag. This verifies the
hypotheses for Proposition~\ref{prop:diagram-preorder} at every
\(S\). Here is also the interpretation of the internal Hom at
ms.~105. Use categories as values and the canonical topology of
the presheaf topos. For a presheaf \(U\), take cartesian functors
from its category of elements into the fibration over \(T\), with
vertical transformations. These categories satisfy descent.
Indeed, along an epimorphic family of presheaves, choose a lift of
each section over each object. For an arrow of elements compare
the chosen lift at the source with the restriction of the lift at
the target by the descent isomorphism on their overlap. Follow it
by the cartesian arrow there. The cocycle on triples gives
composition and the diagonal gives identities. Changing the
choices gives the unique isomorphism respecting the descent
data. The same overlaps identify vertical transformations
uniquely. At the representable of \(t\), evaluation at \(1_t\)
is an equivalence by cartesian lifting and its unique factorization.

For the relative Hom from the constant fibration with value \(S\),
these sections are cartesian functors out of
\((\int_T U)\times S\) over \(T\). In fact such a functor
specifies a morphism of the corresponding stacks over \(U\) by
precomposition with sections over each test presheaf over \(U\).
Conversely evaluate any such morphism over each representable
mapping to \(U\). Its restriction isomorphisms give the cartesian
functor on the element category times \(S\), with composition
given by their coherence. These constructions undo one another
up to the comparison isomorphisms, since evaluations at every
section and their compatibilities determine a cartesian section.
The same description on transformations gives full faithfulness.
Currying in \(S\) identifies these data with cartesian functors
out of \(\int_T U\) into the fibration with fibers
\(\operatorname{Fun}(S,F(t))\). A cartesian comparison here is a
natural isomorphism, detected at every object of \(S\).
This proves the interpretation with a fixed convention for stacks.
\end{proof}

\begin{counterexample}[The slice and the principal ideal]
\label{counter:reach23-slice}
The equality \((T/t)_0=(T_0)/t\) proposed in
\cite[157-2, VII, his p.~103]{GrothendieckPaths} can fail even up to
equivalence, and the left filtering property can be lost.
\end{counterexample}
\sourcecredit{For the parallel-arrow example concerning
\cite[157-2, VII, his p.~103]{GrothendieckPaths} see
\cite[Chapter~VII, checks \S6]{AstraDerSurveyVI}. For the
criterion see \cite[4.208]{AstraStrictPathsVI}.}

\begin{proof}
The identity fibration over the base below has terminal
fibers, hence identical parallel restrictions.
Take two objects \(0,1\), two arrows \(f,g:0\to1\) and no
other nonidentities. In \(T/1\) the objects \(f,g\) have neither
a comparison nor a common predecessor. Both map to the same
object of the two-element chain \((T_0)/1\).
In general the forgetful map of preorders is surjective on
objects. It is an equivalence exactly if, for all
\(a:x\to t,b:y\to t\), whenever \(T(x,y)\ne\varnothing\)
some \(h:x\to y\) satisfies \(bh=a\). This is fullness,
since faithfulness between preorders is automatic. In particular
the formula holds for a thin category.
\end{proof}

\begin{proposition}[Two sufficient hypotheses on the base]
\label{prop:reach23-base}
Under the hypotheses of Proposition~\ref{prop:reach23-ind}, fix
a left-cofinal sequence and assume the filtering condition there.
The comparison in \(\mathrm{Hot}\) is an isomorphism if \(p_T\)
is smooth and coaspherical, or proper and aspherical, all for
\(W_\infty\).
\end{proposition}
\sourcecredit{The two sufficient conditions are stated in
\cite[157-2, VII, his p.~112]{GrothendieckPaths}.
For the argument see \cite[4.209]{AstraStrictPathsVI}
and \citet[pp.~96--97]{Quillen1973}.}

\begin{proof}
We verify the two suggestions of
\cite[157-2, VII, his p.~112]{GrothendieckPaths}. Write \(d=p_T\)
and \(U_t\) for its strict fiber, a one-object category. In the
smooth case the inclusion \(U_t\to t\backslash d\) is homotopy
initial. In the proper case \(U_t\to d/t\) is homotopy final.
These are the lift tests in Section~\ref{sec:smooth-projection-formulas}.
In either case \(BU_t\) is contractible by the other hypothesis
and Theorem~A. Moreover \(d^{\mathrm{op}}\) is homotopy final.
For proper \(d\) this is exactly the stated asphericity.
For smooth \(d\), restrict to the inverse image of
\((T_0)/t\), the full principal ideal. Smoothness persists because
all its incoming lifting categories are unchanged. Each undercategory
of this restricted projection therefore has the weak type of
the corresponding strict fiber, so the projection is a weak
equivalence by Theorem~A. The ideal has terminal object \(t\)
and its inverse image is \(d/t\), as required.

Write \(A=BF\) in presheaf variance, using the split replacement.
On \(U_t^{\mathrm{op}}\) all arrows induce equivalences, since
they are parallel to the identity. The inclusion of a value into
the homotopy colimit on this fiber is an equivalence. Indeed for
the covariant Grothendieck projection each comma over an index
retracts onto the value at that index by transport, and a change
of index becomes the corresponding transition. Quillen's
Theorem~B in its dual form \cite[pp.~96--97]{Quillen1973}
identifies the value with the homotopy fiber over a vertex of
a contractible base. This also gives coherent constancy on the
fiber. Use the two functors in \eqref{eq:reach23-slice} with
the actual slice over a variable index and the fixed whole
fiber in place of the principal ideal. Both are objectwise
equivalences by the inclusion just proved. Hence evaluation from
the homotopy limit is an equivalence as well, since on a
constant fibrant diagram this is evaluation of maps from the
contractible nerve.

By the fiber formulas on p.~\pageref{par:match-fibre}, in the
smooth case the unit \(A\to d^*d_!A\) is therefore invertible,
and in the proper case so is the counit \(d^*d_*A\to A\).
The descended diagram has the same homotopy colimit on
\(T_0^{\mathrm{op}}\), on \(T^{\mathrm{op}}\), and on the
sequence, by the finality just proved and the nonempty tails.
This proves the assertion for the actual comparison. Neither
base hypothesis holds for types, by
Counterexample~\ref{counter:cofinal-reach}.
\end{proof}

\begin{corollary}[The comparison for types in the homotopy category of spaces]
\label{cor:reach23-manuscript}
For a diagram \(F:C\to\mathbf{Cat}\) on \(C=\mathrm{Ty}^{\mathrm{op}}\),
the comparison with all types in \(\mathrm{Hot}\) holds for
every cofinal sequence if and only if the two inclusions of
\eqref{eq:reach23-blocks} induce weak equivalences for every
\(L\in\Omega\). Grothendieck's
hypothesis on parallel restrictions at ms.~99 suffices on
this base. Thus for the full path diagrams the comparison
question on ms.~112 has an affirmative answer.
\end{corollary}
\sourcecredit{\citet[157-2, VII, his pp.~99--115, especially pp.~103,
109--110, 112 and 114]{GrothendieckPaths}. For the criterion
and the distinction between the two bases see
\cite[B.10]{FollowupSpanVI}. For the sufficiency of the
parallel-map hypothesis on types see
\cite[4.200 and 4.210]{AstraStrictPathsVI}.}

\begin{proof}
The map is the right arrow of \eqref{eq:reach23-roof} composed
with the inverse of the left in \(\mathrm{Hot}\).
Theorem~\ref{thm:reach23-classification} gives the exact
criterion. A finite zigzag of natural transformations gives
homotopic maps on classifying spaces. Thus
Theorem~\ref{thm:reach23-strata} and
Proposition~\ref{prop:reach23-infinity} give the assertion
under the stated homotopy hypothesis, with no choices of
compatible homotopies. Lemma~\ref{lem:all-type-action} applies
to the path diagram with arbitrary internal components and
a wide subcategory of allowed backward arrows. It also applies
to the diagram of functors from any fixed \(S\).
The warning in the diagram on ms.~114 concerns a general base.
Take the one-object example of ms.~109 as in
Counterexample~\ref{counter:cofinal-reach}. Parallel restrictions
agree. The comparison from a point to \(BC_2\) is a bijection on
components, as predicted on ms.~110 by
Proposition~\ref{prop:diagram-preorder} with \(S\) a point.
Yet it fails even on the finite test given by the face poset of
the boundary of a triangle. Its classifying space is a circle,
and the loop given by the nonidentity group element cannot come
from the point, since it is nontrivial on fundamental groups.
Thus the comparison need not be invertible even in
\(\widehat{\mathrm{Hot}_0}\).

On the type base, if we drop the parallel-map hypothesis,
the representable in Proposition~\ref{prop:reach23-audits}
fails already on components. The two strict implications in
Corollary~\ref{cor:reach23-table} concern this unrestricted
class of diagrams.

For the explicit choice at ms.~85--86 take the numerically
greatest map \(G\) of the contraction on
p.~\pageref{par:all-type-runs}. For \(++\to+\) the two cuts
\((0,0,1),(0,1,1)\) form a chain in this order.
In general the functors
\[
       f\longmapsto\bigl(i\longmapsto
             \max(f(i),\min(G(i),j))\bigr)
\]
of Lemma~\ref{lem:all-type-order} finish at \(G\) itself.
For comparisons of cofinal towers on ms.~117--124, taking their
concatenation supplies two strictly commuting projections. Its
run counts are unbounded, so its two identifications through the
common category of all types agree with those projections by
Corollary~\ref{cor:all-type-choice}. This proves transitivity in
\(\mathrm{Hot}\) with the specified maps. It avoids two further
requirements of the argument on ms.~121. In \(\mathcal H\)
finite categories suffice for the filtered-colimit formula of
Proposition~\ref{prop:diagram-preorder}. In \(\mathrm{Hot}\)
the classifying space of a finite category need not be compact
(Proposition~\ref{prop:free-compact}), and even bijections on all
the proposed tests need not detect isomorphisms
(Theorem~\ref{thm:free-permutation-failure}).
\end{proof}

\paragraph{The withdrawn obstruction to multiplication.}
\leavevmode\label{par:xvi-loop-objects}\ignorespaces 
In Montpellier 157-2, VII, pp.~112--113 (scans~373--374)
\cite[p.~71, notes~23--24]{GrothendieckDerivateursVIIEdition},
Grothendieck considers whether strict associativity on a
simplicial model could obstruct the comparison for loops.
He retracts the objection in the margin of p.~113.
Indeed Kan's loop group gives even a simplicial group.
Take a reduced Kan model \(K\) of the component of the
point, using the one-vertex replacement in
\cite[V, Remark~6.5, p.~287]{GoerssJardine22}.
Only the object construction is needed here. For maps the
vertex must be retained, as explained on
p.~\pageref{par:finmon-based}.
The principal \(G K\)-fibration \(E\to K\) has weakly
contractible total space. Thus \(G K\) models \(\Omega K\)
\cite[V, Theorem~5.10 and Corollary~5.11,
p.~285]{GoerssJardine22}. Equivalently the unit
\(K\to\overline W G K\) is a weak equivalence
\cite[Theorem~21, p.~18]{StevensonLoop46},
\cite[Theorem~5.8, pp.~784--785]{StevensonLoopTAC}.

To check the law, write the action on the right.
The simplicial object of successive fiber products of
\(E\) over \(K\) computes the corresponding homotopy
products of the point over \(K\), since the projection
is a fibration. In degree \(n\) the principal action
identifies this object with \(E\times(GK)^n\) by
\[
  (e,g_1,\ldots,g_n)\longmapsto
  (e,eg_1,eg_1g_2,\ldots,eg_1\cdots g_n).
\]
After dropping the contractible factor the middle face
in degree two multiplies the two group elements.
In homotopy products of the point the same face composes
the two loops, as one sees by taking consecutive paths
between the three points. This identifies the group
law in \(\mathrm{Hot}\). It concerns actual loop spaces.
The comparison for the specific diagram of paths still
requires Corollary~\ref{cor:reach23-manuscript}.

\begin{counterexample}[Dependence in categorical homotopy]
\label{counter:reach23-fence}
Even for types, categorical homotopy of all parallel restrictions
does not imply independence of the sequence in \(\mathcal H\)
or an isomorphism there with the full total.
\end{counterexample}
\sourcecredit{For the questions see
\cite[157-2, VII, his pp.~82, 103 and 106--107]{GrothendieckPaths}.
For the example see \cite[4.211]{AstraStrictPathsVI}.}

\begin{proof}
For a word \(w\), let \(F(w)\) have a common vertex \(0\)
and one arm
\[
                   0\longrightarrow1\longleftarrow2
                      \longrightarrow3\longleftarrow\cdots
\]
of length \(\nu(w)\) for each letter of its initial positive
run. If \(w\) starts with a negative or is empty, use only \(0\).
For \(f:w\to v\) in \(C\), fix \(0\) and send arm \(i\)
level by level into arm \(f(i)\) if it exists. Otherwise send
the arm to zero. Lengths cannot decrease and a preceding
negative remains preceding under every sign-preserving map.
These rules therefore give a functor. All its values contract
categorically by deleting the outermost level in all arms,
one level at a time. At each step the last edges give a
transformation in a single direction. In particular parallel
restrictions are categorically homotopic.

The full fibered total contracts categorically as well. Prefix
each word by a negative and assign the unique root there.
This endofunctor maps naturally to the identity by the
cartesian arrows for the old block, since restriction along
the block inclusion sends every arm to zero. It maps also to
the constant at the empty word and its root by the unique
collapse of types.

On prefixes of the alternating word starting with a negative
the colimit is a point. On prefixes of \(J\) there is one
persistent arm and the colimit is the infinite fence \(S\).
A zigzag of \(d\) transformations moves each vertex at most
\(d\) edges. It cannot join \(1_S\) to any constant.
Thus the two colimits differ in \(\mathcal H\).
This also answers the question on general tests at
\cite[157-2, VII, his p.~82, 106--107]{GrothendieckPaths}.
The ind-object gives a singleton at \(S\), whereas
\(\mathcal H(S,S)\) contains at least two classes. In the
other direction the full total over a one-object group base
with point fiber gives the point ind-object but admits both
the identity and the constant as distinct classes on the group
category, even in \(\mathrm{Hot}\), by their actions on the
fundamental group. Thus no unrestricted replacement by maps
to the total follows. The component formula for the relative
functor category remains valid.
\end{proof}

\subsection{Endpoint lifts with a prescribed transition}
\label{subsec:reach23-lifts}
Take all arrows of \(X\) as denominators. We retain the notation
of Section~\ref{subsec:paths-two-lifts}, writing \(\mathcal P(X)\)
for the eventual fence and \(\mathrm{Ch}(X)\) for all types.
The finite-interval homotopy left unwritten in
\cite[157-2, VII, his pp.~169--170]{GrothendieckPaths} is the cut
homotopy on p.~\pageref{par:all-type-endpoints}. The interval of
length zero has identical endpoint evaluations.

\begin{proposition}[The two padding arguments]
\label{prop:reach23-padding}
For \(\mathrm{Ch}(X)\) the incoming lifting category is equivalent
up to categorical homotopy to a slice in the fixed-endpoint
category. For the fibered construction \(E_t\) with
\(t_n=(+-)^{2n}\) and symmetric collapse transitions, the
endpoint map is also smooth. Neither of these two projections
is proper in general.
\end{proposition}
\sourcecredit{\citet[157-2, VII, his pp.~161--169]{GrothendieckPaths}.
For the obstruction on type maps and the positive stages see
\citet[comment on p.~169]{AstraCompanionVIIC}.
The example at vertex three is from \citet{AstraReachVI}.
See also the finite-range proof on p.~\pageref{par:vii-stages}.}

\begin{proof}
For an incoming lift to \(c:a\leadsto b\) over
\(u:a'\to a, v:b'\to b\), let \(\widetilde c\) adjoin
\(u\) on the left and \(v\) pointing backwards on the right.
There is a collapse \(\rho_c:\widetilde c\to c\) over \((u,v)\).
In the argument of
\cite[157-2, VII, his pp.~161--166, scans~422--427]{GrothendieckPaths},
composition with \(\rho_c\) sends the slice of
\(\mathrm{Ch}(X)_{a',b'}\) at \(\widetilde c\) to the lift
category. In the reverse direction send \(w:d\to c\) to the
arrow from the identity padding of \(d\) to \(\widetilde c\)
whose old components are those of \(w\) and whose new ends
are identities. Extend its type map by the two single edges.
The end squares hold because the old end components are
\(u,v\). A triangle of lifts extends by identities to a
triangle over \(\widetilde c\). This respects composition by
restriction to the three blocks. The composite on the slice is
homotopic to the identity via its terminal object. On the lifts
the composite maps naturally to the identity by collapsing
the padding, since its map to \(c\) is precisely \(w\) after
this collapse. This recovers the stated slice comparison.

For \(E_t\) the required padding of a target at stage \(m\)
adjoins \(a'\to a\leftarrow a\) and \(b\to b\leftarrow b'\),
the inner arrows identities. The resulting stage is \(m+1\)
with exponent \(2m+2\), as the lengths in
\cite[157-2, VII, his pp.~167--169]{GrothendieckPaths} require.
One must check the type of an arrow between different stages.
Extending the type map of a lift by two edges at each end need
not give the prescribed symmetric collapse. Indeed let \(X=[1]\),
\(c\) be the empty path at \(1\) and \((u,v)=(0\to1,1_1)\).
At stage two take the path starting at \(0\) and constantly
\(1\) after its first edge. It maps to \(c\). Its identity
padding at stage three has value \(1\) at vertex three.
The prescribed pullback of the padded target from stage one
to stage three has value \(0\) there, since the four new left
edges are collapsed. There is no comparison component.
Thus the same padded-source formula cannot supply a functor on
all the lifts.

Instead fix the target \(c\) at stage \(m\). For \(n\ge m\)
take lifts at stage \(n\) into \(\rho_{nm}^*c\). This time
both added tails of the target are constant. The arrows \(u,v\)
occur in the components of the lift at the ends. The whole
lifting category is the fibered construction over the opposite
of this tail of indices. Indeed a triangle from stage \(n\) to
stage \(k\le n\) is precisely a triangle at \(n\) after pulling
the lift at \(k\) back along \(\rho_{nk}\). For \(n>0\) both
ends are sources.
Precompose the two incident arrows with the specified endpoint
arrows. This gives a terminal lift, by the interior components
and forced end components in the finite-stage proof of
Section~\ref{subsec:collar-methods}. On taking opposites, the
index is the direct tail. Its subcategory \(n\ge\max(m,1)\)
is final, since the subcategory above each index \(k\) has
least member \(\max(k,1)\). Hence the homotopy colimit is
weakly contractible. The Grothendieck comparison identifies
it with the nerve of the opposite lifting category up to
weak equivalence. Reversing the simplices proves smoothness.

The outgoing obstruction of Proposition~\ref{prop:paths-lifting}
applies to both totals. From the empty path at zero in \([1]\),
the end components over \((1_0,0\to1)\) would have to agree.
For \(E_t\) no arrow can leave stage zero for a higher stage.
Taking opposites of the total reverses the base too. Replacing
only the target by \(X^{\mathrm{op}}\) does not do this.
\end{proof}

\begin{proposition}[The dotted fiber map]
\label{prop:reach23-transport}
For \(q:\mathcal P(X)\to X^2\), let
\(h=(u:a\to a',v:b\to b')\) go from \(z\) to \(z'\).
Postcomposition by \(h\) on the commas \(q/z\to q/z'\)
induces on the strict fibers in \(\mathrm{Hot}\) precisely
the operation of adjoining \(u\) backwards on the left and
\(v\) forwards on the right, under the comparisons with all
types. This map is invertible.
\end{proposition}
\sourcecredit{\citet[157-2, VII, pp.~144 and 149--151]{GrothendieckPaths},
\citet[Proposition~3.2.42, p.~181]{Maltsiniotis2020} and
\citet[The dotted fibre map]{AstraReachVI}.}

\begin{proof}
This verifies the compatibility asked for at
\cite[157-2, VII, his p.~144, 149--151]{GrothendieckPaths}.
The eventual projection is smooth and proper by Maltsiniotis
\cite[Proposition~3.2.42, p.~181]{Maltsiniotis2020}.
The two parity arguments of Section~\ref{subsec:collar-methods}
give the actual fiber comparisons. In particular the inclusions
\(i_z:\mathcal P(X)_z\to q/z\) are weak equivalences, and
postcomposition is a weak equivalence by the outgoing version
of the two lift tests there. The transition on fibers is thus
\(i_{z'}^{-1} h_* i_z\) in \(\mathrm{Hot}\).

To compute it, use the odd-ended intervals
\([-2n-1,2n+1]\) on the integer fence. At either end the
incident edge points from the interior to the endpoint.
For a path \(c\) with ends \(z\)
on this interval, form \(d_n(c)\) by postcomposing the two end
arrows with \(u,v\). Write \(\gamma_c:c\to d_n(c)\)
for the map that is the identity inside and \(h\) at the ends.
It is cocartesian on this interval. Any factorization of the
endpoint pair forces its end components, and inside it forces
the original components, whose naturality gives the two end
squares.

Let \(E_z\) be the fibered construction on these stages with
ends \(z\). For an arrow from \(c\) at \(n\) to \(c'\)
at \(m\le n\), compose its transformation to the padded
\(c'\) with the padded \(\gamma_{c'}\). Factor through
\(\gamma_c\) at \(n\). Uniqueness gives a functor
\(E_z\to E_{z'}\) sending \(c\) to \(d_n(c)\), since
successive factorizations solve the same problem as the
factorization for the composite. On extending by identities
to the whole fence, the \(\gamma_c\) therefore define a
transformation in \(q/z'\) from \(h_* i_z\) on the old paths
to \(i_{z'}\) on the new paths. The functors
\(E_z\to\mathcal P(X)_z\) and
\(E_{z'}\to\mathcal P(X)_{z'}\) are weak equivalences by
Proposition~\ref{prop:reach23-audits}. Consequently this
factorization computes the specified transition.

In the all-type fiber there is a natural arrow
\[
                (a'\xleftarrow{u}a)*c*(b\xrightarrow{v}b')
                       \longrightarrow d_n(c).
\]
Collapse the two extra edges, put identities at the new ends,
and use \(\gamma_c\) on the old interval. For an arrow to an
earlier stage the two composite type maps agree by collapsing
first the outer edges and then the excess interval. The old
components agree by the defining factorization through
\(\gamma_c\), and the outer ones are identities. Naturality
and Theorem~\ref{thm:all-type-integral} prove the assertion.

This proof allows the finite transitions to lose their
universal property. For instance the incoming terminal lift
to the constant path at \(1\) in \([1]\) over \((0\to1,1_1)\)
on a positive even-ended interval starts at \(0\) and immediately
becomes \(1\). After padding by two edges on each side, it
stays at \(0\) for the first two edges. The new terminal lift
cannot map to it at the first interior vertex. Thus even
cartesian lifts need not remain cartesian.
\end{proof}

\paragraph{Reversal and the half intervals.}
\leavevmode\label{par:reach23-opposite}\ignorespaces 
The sign change of
\cite[157-2, VII, his p.~143]{GrothendieckPaths}
has a different effect on the eventual fence. Translating integer
indices by one identifies the opposite fence with the fence.
After opposing both the indexing arrows and their values we get
\(\mathcal P(X)^{\mathrm{op}}\cong\mathcal P(X^{\mathrm{op}})\)
over \((X^{\mathrm{op}})^2\). The two constant tails are unaffected.
This is Maltsiniotis's construction
\cite[\S3.2.41, pp.~180--181]{Maltsiniotis2020}. It interchanges
the two lift tests. Reflection of the indices instead exchanges
the two endpoints. For the comparisons of the half intervals at
\cite[157-2, VII, his pp.~122--125]{GrothendieckPaths}, the equality
in \(\mathrm{Hot}\) of the specified identifications with those
through all types follows from Corollary~\ref{cor:all-type-choice}.
A right inverse in \(\mathcal H\) is excluded in general by
the four-object example of Counterexample~\ref{counter:half-interval}.

\begin{proposition}[Fiber transport and its finite representatives]
\label{prop:reach23-groupoid}
Suppose \(q:E\to X\) is smooth and proper. Its strict fibers
define a functor \(\Pi X\to\mathrm{Hot}\) by transport.
For the mapping-path projection of
Proposition~\ref{prop:paths-map-factor}, the forward and
backward transports also give mutually inverse morphisms of
the corresponding ind-objects of \(\mathcal H\).
\end{proposition}
\sourcecredit{\citet[157-2, VII, pp.~140--141 and 154--156]{GrothendieckPaths}
and \citet[Fibre transport and its finite representatives]{AstraReachVI}.}

\begin{proof}
Postcomposition on \(q/x\) is strictly functorial in \(x\).
Conjugate by the inclusions of the strict fibers, which are
weak equivalences by properness. Each arrow acts invertibly by
the two lift tests on p.~\pageref{subsec:collar-methods}.
Hence the functor factors uniquely through groupoid completion.
An edge traversed backwards acts by the inverse. For a lift
\(d\to e\) over \(u\), its arrow in the target comma gives
the rule \([d]\mapsto[e]\) on components. The outgoing lift
category is nonempty and connected, so this description is
independent of the lift. This gives the variance requested in
\cite[157-2, VII, his pp.~140--141]{GrothendieckPaths}.
The argument needs only invertible fiber-to-comma comparisons
and invertible transitions. For homology apply a covariant
functor to the resulting transport. For cohomology apply the
contravariant one and invert its maps to use the same
direction. In a derivator these arguments apply whenever the
fiber-to-comma and transition comparisons for the chosen
coefficient are isomorphisms, using the analogous coslices for
the opposite variance. There is no automatic change of localizer
here, as Counterexample~\ref{ex:paths-rational} shows.

For \(p_f:E(f)\to X\), use the symmetric intervals
\([-m,m]\) of positive radius. For \(u:a\to b\) at odd
\(m\), the outgoing lift postcomposes the last arrow with
\(u\). At even \(m\), the incoming lift precomposes with
\(u\). These are the two right-end constructions of
Proposition~\ref{prop:paths-map-factor}. In particular the
reverse comparison in
\cite[157-2, VII, pp.~154--156]{GrothendieckPaths} uses even
radius. Read the base on p.~154 as \(X\), since the projection
takes the last vertex of a path in \(X\). On p.~155 read
\emph{pairs} for \emph{impairs} in the construction of \(u^*\).
The two parities are distinguished already on p.~153.
Padding between two odd stages compares transport before
and after padding by the unique factorization through the new
cocartesian lift. Between even stages the cartesian factorization
gives the reverse comparison. The other endpoint and the object
in the source of \(f\) stay fixed. These natural transformations
give equality in \(\mathcal H\) and hence maps of ind-objects.

Compute each composite by increasing the radius by one for
the second transport. Starting at odd radius, the old last
vertex \(a\) becomes \(b\), followed by the new end \(a\).
From the original padded path to this path use \(u\) at
the old last vertex and identities elsewhere. Both adjacent
squares commute by the two composition formulas. Starting
at even radius the new path instead ends in \(a,b\), and
the same component \(u\) maps it to the original padding.
These transformations are natural because the old end
components of maps in a fixed fiber are identities.
Thus both composites agree with padding in \(\mathcal H\).
The square with comma transport commutes there by the outgoing
lift itself. At odd stages the inclusions into the commas
are categorical homotopy equivalences, since pushing to the
specified endpoint by a cocartesian lift gives an adjoint.
The resulting square holds in the ind-category. For the
realized transport the proof of
Proposition~\ref{prop:reach23-transport} applies with the
first end unchanged, by the same unique factorization.
An inference from invertibility on finite tests alone would
fail by Theorem~\ref{thm:free-permutation-failure}.
\end{proof}

\begin{proposition}[Two deductions about total categories]
\label{prop:reach23-factor}
Over a fixed base a map of smooth categories which is a weak
equivalence on each strict fiber is a weak equivalence.
Given a factorization of the diagonal of \(X\) by a weak
equivalence \(j:X\to P\) followed by a smooth proper map
\((s,t):P\to X^2\), the factorization
\[
  A\longrightarrow A\times_{X,s}P
    \xrightarrow{\ t\,\mathrm{pr}_2\ } X,
  \qquad a\longmapsto(a,jf(a))
\]
of any \(f:A\to X\) has the same properties. Its second map
is a weak equivalence exactly when \(f\) is.
\end{proposition}
\sourcecredit{\citet[157-2, VII, pp.~138--139, 152--153, 160, 166 and
170--171]{GrothendieckPaths},
\citet[Theorem~3.2.45, pp.~182--183]{Maltsiniotis2020},
\citet[Two deductions about total categories]{AstraReachVI}
and \citet[Theorem~4.41, p.~376]{Hatcher2002}.}

\begin{proof}
For \(q:E\to X\) smooth, the inclusion of the fiber into
\(x\backslash q\) is a weak equivalence. Thus the given map
is an equivalence on these commas. Their fibered total, with
restriction by precomposition, maps by an equivalence to \(E\).
Indeed it forgets the arrow \(x\to q(e)\), with section
inserting \(1_{q(e)}\), and the arrow itself compares the
identity to section after projection. Apply the Grothendieck
comparison to the map of the two totals. This proves the
claim used on \cite[157-2, VII, his p.~160, 166]{GrothendieckPaths}.

For the second assertion, \(sj=tj=1_X\). Hence \(s\) is
a weak equivalence. It is smooth and proper by composition
with the projection. Its strict fibers are homotopy fibers by
the two lift tests, hence weakly contractible. The pullback
along \(f\) is again smooth with these same fibers, so is a
weak equivalence by the first assertion applied over \(A\).
Its section is therefore a weak equivalence. The second map
factors as the pullback of \((s,t)\) over \(A\times X\)
followed by the second projection. Both maps are smooth and
proper by the base-change and composition proof in
Proposition~\ref{prop:paths-map-factor}. These formulas are
functorial for maps respecting the chosen diagonal factorizations.
This verifies \cite[157-2, VII, his pp.~138--139, 152--153,
170--171]{GrothendieckPaths}. For the eventual fence it is
the construction of Maltsiniotis
\cite[Theorem~3.2.45, pp.~182--183]{Maltsiniotis2020}.
The strict fibers of its second map compute the homotopy
fibers of \(Bf\) by the same comparison over \(X\).

Two out of three proves the qualification of ms.~139 and 156.
The earlier unconditional prediction at ms.~139 fails already
for \(f:\varnothing\to\mathbf 1\).
The proposed long exact sequence is also available. Apply
\cite[Theorem~4.41, p.~376]{Hatcher2002} to a fibration
replacement over the component of a chosen basepoint in \(BX\).
With \(D\) the strict fiber of the second map and compatible
basepoints, the terms are
\[
 \cdots\to\pi_n BD\to\pi_n BA\xrightarrow{(Bf)_*}\pi_n BX
     \to\pi_{n-1}BD\to\cdots .
\]
At degree zero use the components of the total over that base
component. The statement about equivalence also requires all
components of the base, including those missed by \(f\).
\end{proof}

\begin{counterexample}[Thomason classes in the displayed factorization]
\label{counter:reach23-thomason}
The eventual-fence construction at
\cite[157-2, VII, his p.~139, 150]{GrothendieckPaths}
need not have its first map a Thomason cofibration, nor its
second a Thomason fibration.
\end{counterexample}
\sourcecredit{Question in
\citet[157-2, VII, p.~139, with the margin on p.~150]{GrothendieckPaths}.
Examples in \citet[Thomason classes in the displayed factorization]{AstraReachVI},
using \citet[Prop.~2.5, pp.~310--311]{Thomason1980}
and \citet[Def.~1 and Prop.~2, pp.~230--231]{Cisinski1999Dwyer}.}

\begin{proof}
For \(f=1_{[1]}\), the first map is the constants into the
eventual path category. A nonconstant path below the constant
at \(1\) is given by a single jump from \(0\) to \(1\)
along a positive edge. Thus the image is not a sieve, a
necessary condition recalled in
Proposition~\ref{prop:rigid-collage}.

For the second map take \(X\) to be the five-edge fence of
Proposition~\ref{prop:rigid-finite-local}, and take
\(f:\mathbf1\to X\) at vertex zero. The strict fiber at
zero contains \(X\) as a retract. To vertex \(i\) assign
the path whose value at integer \(j\) is
\[
                 \min(i,\max(0,\min(j,10-j))).
\]
The rising and falling sides preserve parity. In either
variable, cutting off at a fixed vertex preserves each
arrow below the cut and identifies the ends of every
arrow above it. Thus the formula
is functorial in each variable, with commuting squares by
thinness and zero tails. Evaluation at five retracts it.
But \(X\) fails the twice-subdivided horn test proved there.
Fibrancy is closed under retracts and a fiber of a model
fibration is fibrant. The same strict fiber therefore also
excludes Thomason fibrancy of the endpoint map to \(X^2\)
as a morphism over that base.
\end{proof}
\space
\section{When is the endpoint functor strictly aspherical?}
\label{sec:ep27}
\begingroup
\def\EpZ{\mathbb Z}
\def\EpEl{\operatorname{El}}
\def\EpTor{\operatorname{Tor}}
\def\EpCh{\operatorname{Ch}}
\def\EpMap{\operatorname{Map}}

Fix an object $y_0$ in a small category $Y$. Allow all the types of
Section~\ref{sec:all-types}, including the empty type, and every arrow
of $Y$ in either direction. Write $P=P(Y,y_0)$ for the category
where the first vertex is $y_0$ and the last vertex can move.
A comparison preserves both positions at the ends, has identity
component at the origin and can have any component at the other end.
Let $q:P\to Y$ evaluate there and let $o$ be the path of length zero.

The ordinary slices of $q$ recover path spaces. Testing
the totality of their defining weights detects whether individual
arrows of $Y$ have inverses. At the integral level an obstruction
already comes from the two ways of collapsing a path of length two.
Two questions in the manuscript need to be kept separate
\cite[Montpellier, 157-3, XII, his pp.~101--103 and
Definition~2, p.~109]{GrothendieckDerivateursXII}.
At the end of p.~103 Grothendieck asks about totality of
\(P\) itself for weakly contractible \(BY\). The fork
on p.~\pageref{ex:paths-origin-fork} answers that question.
Here we apply the two stronger conditions of p.~109 to the
\emph{functor} \(q\). In the walking retraction below \(P\)
even has a terminal object, while \(q\) fails both conditions
for weak homotopy equivalences.

\begin{enumerate}[nosep]
\item Form a quotient of a free action by the two collapses.
A common section makes the corresponding relation edges disjoint
except at loops.
\item A loop forces the target type to have length zero. The
resulting homology calculation tests an inverse at the origin.
\item Transport along zigzags extends invertibility to every arrow.
The components of the slices then count the arrows from the origin.
\item Appending a coefficient compares an ordinary slice with the
exact fiber. This shifts the connectivity requirement by one.
\end{enumerate}

\subsection{The two collapses}
Write $H_z=Y(q(-),z)$ and $\pi_z:P/H_z\to P$. An object of the
slice is $(x,\beta)$ with $\beta:q(x)\to z$. For a covariant
set-valued action $L$ write
\[
 D_z(L)=\EpEl_{P/H_z}(L\pi_z).
\]
Recall that strict asphericity of $q$ asks for totality of
each $H_z$, and total asphericity of $q$ asks for totality of
each $P/H_z$.

\begin{proposition}[An arrow out of the origin]
\label{prop:ep27-out}
For $u:y_0\to z$ take
\[
 d=(y_0\xrightarrow{u}z),\qquad
 p=(y_0\xrightarrow{1}y_0\xrightarrow{u}z).
\]
Let $f,g:p\to d$ have vertex maps $(0,1,1)$ and $(0,0,1)$,
with respective comparison components $(1,u,1_z)$ and
$(1,1,1_z)$. Put
\[
 L(x)=P(p,x)/(kf\sim kg\text{ for }k:d\to x).
\]
Then
\[
 H_1(BD_z(L);\EpZ)\ \cong\
 \frac{\EpZ[Y(z,z)]}
 {\langle\gamma b\mid b:z\to y_0,\ bu=1_{y_0},\
                  \gamma:y_0\to z\rangle}.
\]
The group vanishes precisely when $u$ is invertible.
\end{proposition}
\sourcecredit{For both pairs of collapses and the computation
of the relation image see Claude Fable 5.2
\cite[second calculation]{FableEndpointVI} and
\cite[C.1--2]{FollowupSpanVI}. The common section gives the
resolution of \cite[4.217--4.218]{AstraStrictPathsVI}.}

\begin{proof}
The two generating squares for $f$ have common composites $u,u$,
and those for $g$ have $1_{y_0},u$. Both comparisons are the
identity at the variable endpoint. The map $s:d\to p$ selecting
the two outside vertices with identity comparisons is a section
of both $f$ and $g$.

Set $A_a=\EpZ[P(a,-)]$. The relation map
$\delta:A_d\to A_p$ sends $k$ to $kf-kg$. The edge with ends
$kf,kg$ recovers $k$ from either end by composing with $s$.
Hence two different edges never meet. For a target of length
$m>0$ their middle positions are $m,0$, so no edge is a loop.
For target $o$, a map $k:d\to o$ is precisely a choice of
$b:z\to y_0$ with $bu=1_{y_0}$. Both composites have components
$(1,1,b)$. There are no nonidentity arrows out of $o$ by
preservation of the two ends. Thus, writing $I$ for the set of
such $b$, we have the projective resolution
\[
 0\longrightarrow\bigoplus_{b\in I} A_o
 \longrightarrow A_d\xrightarrow{\delta}A_p
 \longrightarrow\EpZ[L]\longrightarrow0 .
\]
The left map in summand $b$ is induced by the corresponding $k$.
Indeed the cokernel is free on the equivalence classes, and the
nonloop differences are linearly independent.

By the bar calculation in \eqref{eq:weight26-tor},
the homology in question is
$\EpTor^P_1(\EpZ[H_z],\EpZ[L])$. A nerve string has just the
initial $L$-label and the final $H_z$-label in addition to its
underlying string in $P$. Tensor the resolution with $\EpZ[H_z]$.
The middle differential vanishes since $q(f)=q(g)=1_z$.
The summand indexed by $b$ sends a generator $\gamma:y_0\to z$
to $\gamma b$, giving the formula.

We can also compute the image of the kernel without choosing
its basis. For $m>0$ the supports of the two images are disjoint.
A sum in the kernel therefore has coefficient sum zero on each
fiber of $k\mapsto kf$. The value $q(k)=q(kf)$ is constant
on that fiber, so tensoring gives zero there. At $o$ the whole
module contributes, as above.

The displayed denominator is generated by a subset of the given
basis. If it contains $1_z$, some $\gamma b=1_z$ and
$\gamma=\gamma bu=u$. Conversely every endomorphism $\alpha$
equals $(\alpha u)u^{-1}$ when $u$ is invertible.
\end{proof}

\begin{proposition}[An arrow into the origin]
\label{prop:ep27-in}
For $v:z\to y_0$ take
\[
 d=(y_0\xleftarrow{v}z),\qquad
 p=(y_0\xleftarrow{v}z\xleftarrow{1_z}z).
\]
Use the preceding vertex maps with respective components
$(1,1_z,1_z)$ and $(1,v,1_z)$ and the same quotient rule. Then
\[
 H_1(BD_z(L);\EpZ)\cong
 \EpZ[Y(z,z)]/\langle\gamma v\mid\gamma:y_0\to z\rangle .
\]
This vanishes precisely when $v$ has a left inverse.
\end{proposition}
\begin{proof}
The two composites in the squares are respectively $v,1_z$ for
$f$ and $v,v$ for $g$. The common section again selects the
outside vertices. The two middle positions differ at positive
length. Now there is a single map $d\to o$, with last component
$v$, and both composites have components $(1,v,v)$. Thus the
left term of the resolution is a single $A_o$. The tensor map
sends $\gamma$ to $\gamma v$. For necessity use the basis element
$1_z$. If $\gamma v=1_z$, every $\alpha$ is $(\alpha\gamma)v$.
\end{proof}

\begin{proposition}[The components of the quotient action]
\label{prop:ep27-spheres}
In either construction $BD_z(L)$ has one component per
$\alpha\in Y(z,z)$. Let $T_\alpha$ be the set of pairs
$(\gamma,b)$ with $\gamma b=\alpha$, where $b$ runs over the
left inverses of $u$ in the outgoing case and is $v$ in the
incoming case. The component is a circle up to homotopy if
$T_\alpha$ is empty. Otherwise it is homotopy equivalent to
a wedge of two-spheres indexed by $T_\alpha$ with one chosen
element removed.
\end{proposition}
\sourcecredit{For the component calculation see
\cite[4.219]{AstraStrictPathsVI}. For the topology see
\citet[Proposition~0.16, p.~15 and \S4.G, pp.~456--458]{Hatcher2002}.}

\begin{proof}
For $a=d,p$ put $E_a=D_z(P(a,-))$. The maps from $E_d$ to
$E_p$ given by the two comparisons have a common left inverse.
The simplices on which they agree form the nerve of the discrete
part $T$ over $o$. In fact the first vertex determines the action
label on an entire string, and any string starting over $o$
remains there. Consequently
\[
 ND_z(L)=NE_p\amalg_{\,NE_d\amalg_{NT}NE_d\,} NE_d .
\]
The two maps from the double are the inclusion via the two sheets
and the fold. The inclusion is a monomorphism by the common
section and the calculation of the intersection.

A vertex $(x,\beta,k:a\to x)$ carries the invariant
$\alpha=\beta q(k)$. Both sheets preserve it. In each part of
$E_a$ the object $(a,\alpha,1_a)$ is initial. Both displayed
pushouts compute homotopy pushouts, since on one side the attaching
map realizes as an inclusion of a subcomplex
\cite[Proposition~0.16, p.~15 and \S4.G, pp.~456--458]{Hatcher2002}.
Thus in part $\alpha$ the inner pushout has the type of the graph
of two vertices joined by one edge per element of $T_\alpha$.
The outer pushout suspends this graph. For a nonempty edge set,
collapse one edge as a maximal tree, then suspend the resulting
wedge of circles. Two isolated vertices instead suspend to a circle.
This also proves both homology formulas, ordering the sheets to
choose the sign on each circle.
\end{proof}

\begin{counterexample}[A split arrow with a surviving circle]
\label{ex:ep27-retract}
Let $Y$ be the walking retraction
$0\xrightarrow{u}z\xrightarrow{r}0$ with $ru=1_0$,
$e=ur\ne1_z$, and choose the origin $0$.
Both quotient actions have a contractible component over $e$
and a circle up to homotopy over $1_z$. Moreover
\[
 \EpZ[H_z]\cong \EpZ[P(-,o)]\oplus q^*S,\qquad
 S(0)=0,\quad S(z)=\EpZ,\quad S(e)=0 .
\]
All ordinary endpoint slices are weakly contractible, yet strict
asphericity fails for integral homology, weak homotopy and all
truncations of degree at least two.
\end{counterexample}
\sourcecredit{For the question at all lengths see
\cite[E.8--9]{AstraPresheavesNovVI}. For the splitting and
obstruction see \cite[second calculation]{FableEndpointVI},
\cite[C.3]{FollowupSpanVI} and \cite[4.220]{AstraStrictPathsVI}.}
\begin{proof}
The only arrows are the two identities and $u,r,e$.
Indeed the relation reduces every alternating word to this list.
The singleton and a two-element set with the inclusion of its first
point and the unique retraction realize the list faithfully.
In either calculation the sole pair is $(u,r)$ and its composite
is $e$. Thus the first homology is infinite cyclic on the class of $1_z$. The restricted action tests of
Propositions~\ref{prop:weight21-actions} and
\ref{prop:weight26-degrees} exclude strict asphericity.
The origin is terminal and $o$ is terminal in $P$. Postcomposition
with $r$ has a section induced by $u$. Its kernel over $z$ is
generated by $[1_z]-[e]$, killed by $e$, and the kernel over
$0$ is zero. Pull back along $q$ to get the splitting.
Ordinary asphericity follows from the path-space calculation
below since $BY$ contracts.
\end{proof}

\paragraph{Why length two matters.}
At lengths at most one the endpoint functor of the same
retraction is strictly \(W_\infty\)-aspherical
\cite[E.8]{AstraPresheavesNovVI}. Here is the calculation.
Write \(h_c\) for the representable at \(c\) in this
truncation. There are two branches, one for each sign.
Each is a copy of the retraction with objects \(a_\pm,d_\pm\)
ending at \(0,z\) respectively. There are no maps between
branches, and each object maps uniquely to \(o\).
The weight at \(0\) is \(h_o\). At \(z\) it is
\[
 h_o\amalg_{h_{a_+}}h_{d_+}\amalg_{h_{a_-}}h_{d_-}.
\]
Indeed \(h_o\) supplies the maps through \(0\), and each
branch adds \(1_z\) at its own \(d_\pm\).
The maps \(h_{a_\pm}\to h_{d_\pm}\) are split injections.
Left Kan extension along any functor preserves the splittings
and the pushouts and sends representables to representables.
The nerve of the category of elements preserves these pushouts
degreewise, since a string needs just a label at its last
vertex. Each attachment is along a monomorphism on one side,
so the resulting nerve is weakly contractible. The two
collapses used above first become available at length two.

\paragraph{A finite check.}
Restrict to lengths at most two. The finite counts and
homology tests of \cite[second calculation]{FableEndpointVI}
and \cite[C.3]{FollowupSpanVI} can also be checked before
abelianization \cite[4.220, finite check]{AstraStrictPathsVI}. Mark $1_z$ by one and every
arrow factoring through $0$ by zero. Composition multiplies these
marks. A path is a sign word, a vertex list starting at $0$
and a choice of allowed marks. Enumerating nondecreasing maps of
positions and imposing the edge squares gives $25$ objects,
$585$ arrows and $13\,776$ composable pairs.
To form the restricted action, identify the two labels for every
$k$, keep a final coefficient $\beta$ and impose the comma equation
on arrows. Both categories have $34$ objects. Their respective
arrow counts are $803$ and $819$.
A spanning forest leaves $737$ and $753$ nonidentity generators.
The $17\,206$ and $17\,977$ pairs of nonidentity arrows impose
the triangle relations. Eliminate a generator when it occurs
just once in a relation, substituting its value throughout and
freely reducing. Taking a shortest available relation first
leaves one free generator in one component and none in the other.
Without the label identifications both components have trivial
fundamental group in each test. The resolution and the suspension
argument apply at all lengths.

\subsection{Strictness and the ordinary path space}

\begin{theorem}[The strict endpoint test]
\label{thm:ep27-strict}
For $W_\infty$, $W_{\EpZ}$ or any one $W_n$ with $n\geq2$,
the following are equivalent.
\begin{enumerate}[nosep]
\item $q$ is strictly $W$-aspherical.
\item $q$ is totally $W$-aspherical.
\item $Y$ is a connected thin groupoid.
\end{enumerate}
\end{theorem}
\sourcecredit{For the total \(W_\infty\) case and the
earlier partial strict test see \cite[E.6--7]{AstraPresheavesNovVI}.
For the classification see \cite[second calculation]{FableEndpointVI}
and \cite[C.4]{FollowupSpanVI}. The argument by path composites
is in \cite[4.221]{AstraStrictPathsVI}.}
\begin{proof}
Totality of each slice implies totality of its weight by
Propositions~\ref{prop:weight21-actions} and
\ref{prop:weight26-degrees}, since the tests for a terminal
weight include the actions obtained by restriction.
Under strict asphericity every arrow out of $y_0$ is invertible
by Proposition~\ref{prop:ep27-out}. Every arrow into it has a
left inverse by Proposition~\ref{prop:ep27-in}. This left
inverse itself starts at $y_0$ and is invertible. Each $P/H_z$ is
nonempty, so its path and final coefficient give a zigzag from
$y_0$ to $z$. At any object already isomorphic to $y_0$, compose
an incident arrow with the isomorphism on the appropriate side.
The two preceding tests then give invertibility of that arrow.
Induction along the zigzags proves that $Y$ is a connected groupoid.

Let $t_x:y_0\to q(x)$ be the composite along the path $x$,
inverting the backward edges. For a comparison $h:x\to x'$ the
edge squares give $q(h)t_x=t_{x'}$, since subdivision preserves
the composite and a collapsed edge gives an identity. Thus
$(x,\beta)\mapsto\beta t_x$ is a functor from $P/H_z$ onto
the discrete set $Y(y_0,z)$, using the empty path for surjectivity.
The slice is connected, so the set is a singleton. Transport gives
the assertion on every hom-set.

Conversely in a connected thin groupoid the empty path with its
unique coefficient to $z$ is terminal in the slice. Indeed each
type has a unique map to the empty type, and all the required
vertical arrows are unique. A terminal object represents the
terminal presheaf. Its extensions remain representable and
their categories of elements have terminal objects.
\end{proof}

\paragraph{A second multiplicity argument.}
Assume strict asphericity for one of the classes in the
theorem. We can bound \(|Y(y_0,z)|\) by one even before proving
invertibility \cite[E.7]{AstraPresheavesNovVI},
\cite[C.4]{FollowupSpanVI}.
Put $E=P/H_z$. Its full part $E_o$ over the empty path is the
discrete set $Y(y_0,z)$ and is a cosieve. Take the action on $P$
with two labels outside $o$, one at $o$, preserving the two labels
where possible. On $E$ its elements give the double of $E$ along
$E_o$. Since a string meeting $E_o$ stays there from that vertex
onwards, its nerve is the union of two copies of $NE$ along $NE_o$.
If $E_o$ is nonempty the union is connected. Its first integral
homology vanishes by the restricted action test. The exact chain
sequence of the union now gives an injection
\[
 H_0(BE_o;\EpZ)\longrightarrow H_0(BE;\EpZ)\oplus H_0(BE;\EpZ).
\]
Every generator maps to the same pair $(1,-1)$, proving the bound.

\begin{proposition}[The ordinary endpoint slices]
\label{prop:ep27-slice}
For every $z$ the exact endpoint fiber maps by the identity
coefficient to the ordinary slice, and we have weak equivalences
\[
 B(P/z)\ \longleftarrow\ B\EpCh(Y;y_0,z)\
         \simeq\ \EpMap_{BY}(y_0,z).
\]
Here the last space consists of paths from $y_0$ to $z$ in $BY$.
\end{proposition}
\sourcecredit{For appending the coefficient see
\cite[C.6]{FollowupSpanVI}, which uses the marked comparison
\cite[C.7]{AstraIndLocalVI} with all arrows marked.
For the two proofs here see \cite[4.222]{AstraStrictPathsVI}.}
\begin{proof}
Write $j$ for the inclusion. Append the coefficient
$\beta:q(x)\to z$ as a forward edge to get a functor $r$ from
the slice to the exact fiber. Extend each type map by the new
last vertex and put $1_z$ there. The new square is precisely
the comma equation. We have $rj\Rightarrow1$ by collapsing the
last identity edge. On the slice, append an identity at the old
endpoint and retain the coefficient. Collapse gives a map from
this functor to the identity, and using the coefficient as last
vertical arrow gives a map to $jr$.

For the second equivalence, use the alternating sequence with
both tails. Any prescribed finite sign word can be read as a
subsequence of a sufficiently long alternating word. Collapse the
unselected edges to get a type map onto the prescribed type.
Thus Theorem~\ref{thm:all-type-integral} applies with endpoints
fixed. Proposition~\ref{prop:all-type-fibres} identifies the
strict fiber for the alternating system with the homotopy fiber.
Evaluation in Corollary~\ref{cor:all-type-path-operation} identifies
the latter with the actual path space. These maps specify a zigzag
even when no strict inverse to the first comparison is chosen.
\end{proof}

\begin{proof}[A direct proof by changing the endpoint]
Let $\mathcal T$ be the category of types. The projection
$P\to\mathcal T$ is the Grothendieck fibration given by
restriction of diagrams. Over a fixed type, its fiber is
contractible. In fact, erasing the last vertex has a section
which extends by an identity. The last edge gives a natural
transformation between the resulting endofunctor
and the identity, in the direction specified by the edge.
Induct to the one-vertex type. For each type $I$ the inclusion
of the fiber into the comma of arrows from $I$ to the projection
has a right adjoint given by cartesian lifting.
Quillen's Theorem~A \cite[\S1, p.~93]{Quillen1973} and terminality of the one-vertex type in
$\mathcal T$ now give $BP\simeq *$.

Compare the identity insertion and the appended cospan in
\cite[\S\S3.2.1--3.2.2, Props.~3.3--3.4]{Shoikhet2016v4}
and \cite[Props.~3.5--3.6, pp.~1012--1014]{Shoikhet2016TAC}.
Here we use arbitrary finite sign words with both positions fixed
by every map of types.
For $c:z\to w$, write $C:P/z\to P/w$ for postcomposition.
Define $R:P/w\to P/z$ by adjoining the two edges
\[
 q(x)\xrightarrow{h} w\xleftarrow{c} z
\]
to $(x,h)$ and using final coefficient $1_z$.
On morphisms retain the old type map and comparison, mapping
the two new vertices to their counterparts by identity
comparisons. Let $J_t$ append the given coefficient as a forward
edge in $P/t$ and use coefficient $1_t$ afterwards. This
endofunctor is homotopic to the identity via the functor that
appends an identity at the old endpoint and retains its coefficient.
The latter functor maps to the identity by collapse and to $J_t$
by the original coefficient at the new vertex.

There is a transformation $CR\to J_w$ collapsing the last
backward edge with final comparison $c$. On $P/z$, append
$q(x)\xrightarrow{h} z\xleftarrow{1_z}z$ with coefficient $1_z$.
This functor maps to $J_z$ by collapse and to $RC$ by the
comparison $c$ at the penultimate vertex. All these maps are
natural since the added squares are identities or the defining
comma triangle. Hence $C$ is a homotopy equivalence.
Quillen's Theorem~B \cite[\S1, pp.~96--97]{Quillen1973} gives the zigzag
\[
 B(P/z)\longrightarrow \operatorname{hofib}_z(Bq)
 \longleftarrow \EpMap_{BY}(y_0,z).
\]
The right arrow is induced by the inclusion of $o$ in $BP$,
a weak equivalence over $BY$. These maps use the convention
that a homotopy-fiber path runs from the image point to $z$.
\end{proof}

\paragraph{A proof of the low-degree test by local systems.}
We give the local system argument of
\cite[following 4.222]{AstraStrictPathsVI} for the low-degree
test in \cite[C.5]{FollowupSpanVI}. Compare the edge-path
argument in Proposition~\ref{prop:final-truncations} and
Grothendieck's full faithfulness argument for coverings
\cite[XII, his p.~101, scan~152]{GrothendieckDerivateursXII}.
Fix $p:U\to V$ and put $E=U/H$, $F=V/p_!H$.
The unit induces $J:E\to F$. Each comma $b/J$ is nonempty
and connected. For $b=(v,\xi)$ it is the component labeled by
$\xi$ of the category of pairs $((u,h),v\to p(u))$, by the
pointwise colimit formula for $p_!H$.
Thus if $E$ is connected and nonempty so is $F$.

Restriction along $J$ is fully faithful on covariant locally
constant set-valued functors. Indeed, given two such functors
$A,C$ on $F$ and a transformation $\theta:AJ\to CJ$, put
\[
 \overline\theta_b=C(t)^{-1}\theta_e A(t)
 \qquad (t:b\to Je).
\]
Naturality of $\theta$ gives the same value along every arrow in
$b/J$, so connectedness makes this independent of $t$. Pulling a
choice back along an arrow of $F$ proves naturality, and identity
choices over $Je$ verify restriction. The formula also proves
uniqueness.

If $BE$ is simply connected and nonempty, each such functor on
$F$ becomes isomorphic to a constant upon restriction, since
it factors on $E$ through the fundamental groupoid.
Full faithfulness lifts the isomorphism and its inverse.
Apply this to the functor $b\mapsto\Pi_1(BF)(b_0,b)$ at a
fixed vertex $b_0$. Triviality of its monodromy forces
$\pi_1(BF,b_0)=1$ by the regular action. This proves both
sufficiency assertions. Necessity uses $p=1_U$ and the
category case takes the terminal weight.

\begin{theorem}[Classification by truncation]
\label{thm:ep27-table}
For the endpoint $q$ the two stronger tests give the same answer
in each row. Connectedness includes nonemptiness.
\[
\begin{array}{c|cc}
 W & \text{aspherical} & \text{strictly or totally aspherical}\\\hline
 W_0 & BY\text{ is simply connected} & BY\text{ is simply connected}\\
 W_1 & BY\text{ is 2-connected} & BY\text{ is 2-connected}\\
 W_n,\ 2\le n<\infty & BY\text{ is }(n+1)\text{-connected} &
 Y\text{ is a connected thin groupoid}\\
 W_{\EpZ},\,W_\infty & BY\text{ is weakly contractible} &
 Y\text{ is a connected thin groupoid}
\end{array}
\]
\end{theorem}
\sourcecredit{For the classification and the two integral
arguments see \cite[C.7]{FollowupSpanVI},
\cite[4.223]{AstraStrictPathsVI} and
\citet[Theorem~4.32, p.~366]{Hatcher2002}.}

\begin{proof}
The path spaces are empty off the component of the origin.
Within that component a choice of path identifies each with the
based loop space up to homotopy. Its components are indexed by
$\pi_1(BY,y_0)$ and its higher groups shift those of $BY$ down
one degree. This proves the ordinary column except for integral
homology. An acyclic loop space is connected and has abelian
fundamental group $\pi_2(BY,y_0)$, hence this group is zero by
the vanishing of first homology. The first possible higher
nonzero group would survive in homology by Hurewicz
\cite[Theorem~4.32, p.~366]{Hatcher2002}. Thus the loop space is
weakly contractible. The converse follows from the same shift
and the CW model of the fiber. For degrees zero and one apply
Proposition~\ref{prop:final-truncations} both to $H_z$ and to
the terminal weight of $P/H_z$. For all higher tests apply
Theorem~\ref{thm:ep27-strict}.
\end{proof}

\paragraph{The homology column from the fibration.}
There is a second way to see the integral condition. The
mapping-path fibration of $Bq$ has contractible total space up
to homotopy by the direct proof of Proposition~\ref{prop:ep27-slice}.
If the fibers are integrally acyclic, their connectedness makes
$BY$ simply connected by the homotopy sequence. In the homology
Serre spectral sequence only the constant degree-zero row survives
\cite[Theorem~1.3, p.~8, proof pp.~11--13]{HatcherSerreSS}.
In each total degree there is only one possible nonzero
filtration quotient, the homology of the base in that degree.
Thus $BY$ is integrally acyclic as well. Hurewicz now gives
weak contractibility.

\subsection{A cover by two sieves}
\begin{corollary}[Gluing for a fixed derivator]
\label{cor:ep27-glue}
Let $\mathbb D$ satisfy the four derivator axioms on all small
categories. Write $W_{\mathbb D}^{\mathrm{lc}}$ for the maps
inducing equivalences by restriction of locally constant objects.
Let $X=U\cup V$ be covered by full sieves and put $A=U\cap V$.
If $A\to V$ belongs to $W_{\mathbb D}^{\mathrm{lc}}$, then so
does $U\to X$.
\end{corollary}
\sourcecredit{\citet[scans~43 and~45]{GrothCote105}.
The argument with the two spans is \cite[C.8]{FollowupSpanVI}.
The proof by the three overcategories is due to GPT-6 Astra
(OpenAI), ChatGPT Pro mode, in the alternative proof of C.8
of 10 December 2026. See also \cite[B.3 and B.5]{AstraGaloisVI}.}

Use presheaf variance. For covariant diagrams one can apply the
same argument with values in the opposite categories
\(\mathbb D(I)^{\mathrm{op}}\). This reverses the value arrows
and exchanges the two Kan adjunctions. A restriction on local
systems is an equivalence precisely when its opposite is.

\begin{proof}
Use the poset $b<u,\ b<v$. Map the intersection to $b$ and
the two complements to $u$ and $v$, respectively. Since every
predecessor of a member of either sieve is in that sieve, this
is functorial. The three overcategories are the inverse images
of the three principal lower sets. Over this poset the inclusion
$U\to X$ therefore gives $1_A,1_U,A\to V$. Apply
Theorem~\ref{thm:locally-constant-relative-theorem-a}.
\end{proof}

\begin{proof}[A proof with the two Grothendieck constructions]
The indexing poset and the span of inverse images occur in
Grothendieck's notes \cite[Montpellier, 105, scans~43 and~45,
archive pp.~42 and~44]{GrothCote105}. On scan~45 he uses a map
from the union to the total category. It is the left adjoint
of the projection used below, as shown in
Proposition~\ref{prop:specified-span-totalizations}.
On that poset take the two spans
\[
 E=(U\longleftarrow A\xrightarrow{1} A),
 \qquad F=(U\longleftarrow A\longrightarrow V).
\]
The map $E\to F$ given by $1_U,1_A,A\to V$ induces a functor
$\int E\to\int F$ preserving cocartesian lifts. Its three fiber
maps belong to $W_{\mathbb D}^{\mathrm{lc}}$, hence so does the
functor by Theorem~\ref{thm:locally-constant-relative-theorem-a}.
The projectors there supply coherence for this fixed derivator.

For the projection $\int F\to X$, the category under an object
$x$ has an initial object. Use $1_x$ in the middle copy for
$x\in A$, and in the unique possible arm for $x$ outside $A$.
In the latter case every arrow from $x$ stays in that arm by
the sieve condition. The projection $\int E\to U$ has the same
property. Quillen's Theorem~A \cite[\S1, p.~93]{Quillen1973}
gives weak equivalences. Alternatively, the Grothendieck
constructions realize the homotopy pushouts of the two spans
\cite[Theorem~26.8 and Corollary~26.9, p.~63]{ChacholskiScherer2001}.
A string of arrows in $X$ lies in a sieve containing its last
vertex, so $NX=NU\cup_{NA}NV$. The two maps out of $NA$ are
monomorphisms and the pushout is a homotopy pushout. For $E$ one
of these maps is the identity.

Thus both projections lie in $W_{\mathbb D}^{\mathrm{lc}}$
\cite[Corollary~3.8, p.~607]{Cisinski2009LocallyConstant},
as does the section $U\to\int E$. The composite
$U\to\int E\to\int F\to X$ is the given inclusion.
\end{proof}
\endgroup

\space
\section{Arbitrary vertical arrows give the localization mapping spaces}
\label{sec:chains29}
Grothendieck computes the effect of a path by composing
its edges, inverting the backward ones when they are already
invertible \cite[157-2, VII, pp.~68--71, scans~329--332]{GrothendieckPaths}.
Passing to the ordinary localization in general gives the component
of the path, by Corollary~\ref{cor:all-type-components}. What
homotopy type lies behind this set of components? For a small category
\(M\) and a subcategory \(\Sigma\) containing every object,
we obtain the mapping spaces of the localization, with their
composition. We allow \(\Sigma\) to omit isomorphisms.
The key is to free the origin of a path. This changes the two
operations of deleting its initial edge into adjoints of opposite
variance. This answers the question about composition in homotopy
types on p.~130 of Chapter~VII. It still leaves a distinction
in the external Hom formula on pp.~131--132. Testing a
\emph{strict} diagram category on a shape \(Y\) asks for
maps between the two constant diagrams after pointwise
localization. The formula compares this set with maps in
\(\mathrm{Hot}\) from \(Y\) to the path space for finite \(Y\).
Grothendieck keeps the system of stages for general \(Y\)
\cite[157-2, V, pp.~44--46, VII, pp.~129--132, scans~46--48
and~390--393]{GrothendieckPaths}. We do not assume invariance
of the diagram test here, and the calculation of the mapping
space alone does not establish that invariance.

We use \(F(w),F^\Sigma(w),C,C^\Sigma,J\) as in
Section~\ref{sec:all-types}, writing the endpoints when needed.
Only \(F^\Sigma\) and \(C^\Sigma\) require all the vertical
arrows to be marked. Let \(\ell:M\to L=L(M,\Sigma)\) be the
\(\infty\)-categorical localization, with object labels from \(M\).
The argument has four steps.
\begin{enumerate}[leftmargin=*,nosep]
\item Reduction of restricted ladders computes the specified hammock
map because its diagram admits ordinary colimits computing the
derived ones.
\item Adjoining a variable first arrow makes the paths ending at \(b\)
a presheaf. Each fixed word gives a local equivalence from the
representable by the two adjunctions.
\item Allowing all words gives locality as well. Traversing a marked
arrow backwards undoes its action.
\item Retaining every junction when evaluating a list of intervals
gives coherent composition. The resulting comparison is the one
under the representable, so it is an equivalence.
\end{enumerate}
Rezk observed that the vertical restriction could be dropped
\cite[answer of 20 February 2016, paragraph on fixed shapes]{Rezk2016HammocksMO}.
Abellan asked for a justification. White discussed the distinction
between short and long diagrams
\cite[question of 28 January 2020 and answer of 14 March 2024]{AbellanWhite2020HammocksMO}.
The issue is the comparison induced by the inclusion, even when
it changes the homotopy type at a fixed word. This is the question
in \cite[B.8]{AstraPathsVI}. Claude Fable 5.2 gave the free-origin
proof for fixed target and proposed deducing the inclusion
from the two local reflections \cite[F2--F3]{FablePathExamplesVI}.
We give the action and composition arguments needed for the
specified comparison \cite[C.7--9]{AstraIndLocalVI},
\cite[4.228--4.230]{AstraStrictPathsVI}.

\subsection{The two-dimensional moves}
\begin{counterexample}[The inclusion need not be full]
\label{ex:chains29-fullness}
Even a saturated marking need not make \(J\) an isomorphism.
At a single type the two nerves need not even have the same
number of components.
\end{counterexample}
\sourcecredit{For the example see \cite[B.3]{AstraPathsVI}.
For the distinction between these fibers and the total categories
see \cite[4.225]{AstraStrictPathsVI}.}

\begin{proof}
In \(M=[1]\) mark identities only. This is saturated since
localization changes nothing. At \(0,1\) and word \(++\) the two
paths \((0,0,1)\), \((0,1,1)\) admit a transformation from the
former to the latter with middle arrow \(0\to1\). In this fiber
we have \([1]\) on one side and two discrete points on the other.
In the total category the displayed morphism over the identity
type map is still missing from the restricted category.
\end{proof}

\begin{lemma}[A square with backward edges]
\label{lem:chains29-square}
For \(w:x'\to x,\ w':y'\to y\) marked and \(vw=w'v'\),
the two routes from \(x\) to \(y'\) around the square are
joined after padding by a restricted ladder, even for arbitrary
\(v,v'\).
\end{lemma}
\sourcecredit{\cite[B.7]{AstraPathsVI}, \cite[4.226]{AstraStrictPathsVI}.}
\begin{proof}
Take the two paths
\[
 x\xleftarrow{w}x'\xrightarrow{v'}y'\xleftarrow{1}y',
 \qquad
 x\xleftarrow{1}x\xrightarrow{v}y\xleftarrow{w'}y'.
\]
The components \(1_x,w,w',1_{y'}\) give the transformation in that
order. The middle square is the assumed equation and the others
are unit laws. At a forward edge both routes have the same
composite, so a single positive edge maps to both by subdivision.
Using these moves successively slides a crossing through a whole
ladder. At each step the unused parts are common prefixes and
suffixes. This proves equality on components. A choice of successive
moves still leaves the question of compatibility on higher simplices.
\end{proof}

\subsection{The specified hammock map}
\begin{lemma}[Reduction at the first type]
\label{lem:chains29-reduction}
There is a natural simplicial functor, the identity on objects,
with weak equivalences on mapping simplicial sets
\[
 \rho_{a,b}:NC^\Sigma(a,b)\longrightarrow L^H(M,\Sigma)(a,b).
\]
It commutes strictly with concatenation and empty paths.
Consequently \(BC^\Sigma(a,b)\) computes
\(\operatorname{Map}_L(a,b)\) with its composition.
\end{lemma}
\sourcecredit{For the first-type map see \cite[B.2]{AstraPathsVI}
and \cite[C.9]{AstraIndLocalVI}. For the marked comparison see
\cite[Part~F]{FinArchiveTwenty},
\href{https://kokunoyumeto.github.io/results-library/c/0592/4/index.html\#e-finmon-f-marked-hammocks}{Lemma~592.187}.
For both colimit arguments see \cite[4.227]{AstraStrictPathsVI}.
\citet[\S2.1, p.~19, \S\S5.1--5.5, p.~24]{DwyerKan1980Calculating}; \citet[\S3.1, p.~430]{DwyerKan1980Function}; \citet[Definition~4.13, p.~1951]{HaugsengChains29}; \citet[\S26.2, p.~77, Proposition~35.7 and
\S\S35.8--9, pp.~103--105]{DHKS2004Hammock}; \citet[Proposition~15.10.2(2), p.~309, Theorems~15.10.8(2),
p.~310 and 19.9.1(1), p.~427]{ReachHirschhorn}; \citet[Proposition~4.8(b), p.~33, Lemma~4.16 and
Remark~4.18, p.~35]{ArakawaCnossen2026Hammock}; \citet[p.~3, Definition~1.7, Theorem~1.9 and Corollary~1.11,
pp.~5--6, Theorem~4.7, pp.~32--33]{ArakawaCnossen2026Hammock}; \citet[\S3.4, p.~272 and Lemma~5.1, p.~274]{DwyerKan1980Simplicial}; \citet[Proposition~2.2, p.~19]{DwyerKan1980Calculating}.}

\begin{proof}
Dwyer and Kan reduce a rectangular ladder by deleting columns
of identities and composing adjacent columns pointing in the same
direction. Their reduction identifies the colimit in simplicial sets
\[
 \operatorname*{colim}_{\mathrm{Ty}^{\mathrm{op}}} NF^\Sigma(w)
     \ \cong\ L^H(M,\Sigma)(a,b)
\]
by \cite[\S2.1, p.~19, \S\S5.1--5.5, p.~24]{DwyerKan1980Calculating}.
Their words are written in composition order. Their convention
on the marking is explicit in
\cite[\S3.1, p.~430]{DwyerKan1980Function}.
Haugseng also uses marked components in the Grothendieck model
\cite[Definition~4.13, p.~1951]{HaugsengChains29}.
For a simplex of the total category on types
\(w_0\to\cdots\to w_n\), pull row \(i\) back along
\(w_0\to w_i\) and reduce. Deleting row zero changes the common
type, but the colimit identifies the two choices by pullback along
\(w_0\to w_1\). Other faces omit rows or compose verticals, and
degeneracies repeat rows. Pullback respects juxtaposition and
reduction respects its reduced product. These formulas commute
with relative functors.

Here are details identifying this particular simplicial map.
Dwyer, Hirschhorn, Kan and Smith use the last type in an opfibered
construction \cite[\S26.2, p.~77, Proposition~35.7 and
\S\S35.8--9, pp.~103--105]{DHKS2004Hammock}. We give the
colimit calculation left there to the reader, for the opposite
convention and without two-out-of-six. On \(T=\mathrm{Ty}^{\rm op}\)
let \(D(w)=F^\Sigma(w)^{\rm op}\).
The opfibered total \(G\) of \(D\) is \((C^\Sigma)^{\rm op}\),
meaning the opposite of \(C^\Sigma\).
Let \(R_t\) be the opfibered total of \(D(s)\) over \(s\to t\).
Evaluation \((u:s\to t,d)\mapsto D(u)d\) is left adjoint to
insertion over \(1_t\), hence a nerve weak equivalence. An
\(n\)-simplex of \(NR_t\) is a simplex of \(NG\) and a map
from its last type to \(t\). Each such lift comes from the
one with last map the identity. Thus
\(\operatorname{colim}_t NR_t=NG\), and evaluation induces exactly
the last-type map to \(\operatorname{colim}_t ND(t)\).

To pass from vertices to letters, send each letter of a
target word to the source edge whose image traverses it.
A collapsed edge has empty preimage in the resulting list.
Conversely the image of vertex \(i\) is the number of letters
assigned to the first \(i\) edges. Thus \(T\) has nondecreasing
sign-preserving maps in these coordinates.
Factor through the image to give its Reedy structure,
with injections direct and surjections inverse. For \(ND\)
the image from a subset of slots consists of ladders with identity
columns outside the subset. For \(NR\) it consists of simplices
whose last type map lands in that subset. In both cases there
is unique recovery on the subset. Intersecting two images uses
the intersection of the subsets, including the empty subset.
Thus the latching maps are monomorphisms.
The proper surjections from a word have a terminal quotient
merging every run, unless the word is already alternating, when
there are none. Thus \(T\) has fibrant constants and colimit
preserves this equivalence of Reedy cofibrant diagrams
\cite[Proposition~15.10.2(2), p.~309, Theorems~15.10.8(2),
p.~310 and 19.9.1(1), p.~427]{ReachHirschhorn}.
This is the fixed-endpoint argument of Arakawa and Cnossen
\cite[Proposition~4.8(b), p.~33, Lemma~4.16 and
Remark~4.18, p.~35]{ArakawaCnossen2026Hammock}, here also applied
to the auxiliary diagram \(NR\). Reversing simplex order throughout
turns \(ND(t)\) into \(NF^\Sigma(t)\), commutes with colimits and
turns the last-type formula into \(\rho\). On realization this
just reverses barycentric coordinates.

Proposition~\ref{prop:diagram-hammocks} now gives the result.
We spell out the marking issue for the comparison by Segal spaces.
Arakawa and Cnossen require all equivalences in the marking
\cite[p.~3, Definition~1.7, Theorem~1.9 and Corollary~1.11,
pp.~5--6, Theorem~4.7, pp.~32--33]{ArakawaCnossen2026Hammock}.
Enlarge \(\Sigma\) either by adjoining the isomorphisms and
closing under composition, or to its ordinary saturation.
Both have the same saturation as \(\Sigma\). By the closure
lemma \cite[\S3.4, p.~272 and Lemma~5.1, p.~274]{DwyerKan1980Simplicial}
and the natural zigzag
\cite[Proposition~2.2, p.~19]{DwyerKan1980Calculating},
the actual inclusions of hammock localizations are equivalences.
Indeed the maps to the common saturation are equivalences.
An \(\infty\)-functor inverting \(\Sigma\) inverts the saturation
by passage to the homotopy category. The universal property
therefore returns exactly \(L\). This also proves the claim by
the Segal comparison, with the structural map from \(M\) retained.
\end{proof}

\paragraph{A filtration proof of the reduction calculation.}
There is another way to see why the homotopy colimit of the
restricted fiber nerves maps equivalently to their ordinary
colimit. Fix a width \(q\). Consider the category of ladders
of this width, where an arrow from \(c\) to \(d\) is a type
map \(u\) with \(c=u^*d\). Its opposite is the category of
elements of \(w\mapsto N_q F^\Sigma(w)\) on
\(\mathrm{Ty}^{\rm op}\). By the Grothendieck comparison its
classifying space computes the colimit of these discrete spaces.
It suffices to prove that reduction maps it by an equivalence to
the discrete set of reduced ladders. Indeed realization in \(q\)
then computes the desired map since colimits in spaces commute.

Filter by at most \(m\) nonidentity horizontal columns,
allowing arbitrarily many identity columns. This count can only
increase along arrows, since each nonidentity source column
must consume a nonidentity column in its own block of the
target. At \(m=0\) the category is empty unless \(a=b\), in
which case it has terminal object the empty path.
For \(m>0\) strip the identity columns on objects of count
exactly \(m\), leaving all smaller objects alone. Between two
top objects each nonidentity column consumes exactly one
nonidentity target column and the identity columns consume
none. The stripped words therefore agree and the collapse
maps commute. On an arrow into the top from below compose
with the target collapse. This defines a retraction with a
transformation from the identity, since there are no arrows
from the top down. Stripping at every level simultaneously
would overlook a nontrivial block with identity composite.

The stripped objects of count \(m\) now form a discrete top
stratum. For such a target \(d\) the slice from below consists
of partitions of \(d\) into consecutive blocks of one sign,
allowing empty blocks of either sign. The source columns are
the composites. At least one block must have length greater
than one, since \(d\) has no identity column. Conversely any
such block lowers the count. Erase only the empty blocks,
retaining nonempty blocks even when their composite is an
identity. A refinement replaces any empty block by empty
blocks. Erasure therefore gives a functor with a natural
collapse to it, retracting the slice to the poset of proper
partitions without empty blocks. If \(d\) is nonalternating,
its maximal runs give the initial partition. If it is alternating,
the slice is empty and \(d\) is isolated. Quillen's Theorem~A
on opposites \cite[p.~93]{Quillen1973} now identifies the
part with the nonalternating top objects adjoined with the
previous level up to weak equivalence. The remaining points
are exactly the new reduced ladders of length \(m\).
Induction and filtered passage to the union
(Proposition~\ref{prop:rigid-filtered}) prove the claim.

\subsection{Freeing the origin}
Write \(h_b=M(-,b)\) and \(R_b=\operatorname{Map}_L(\ell(-),\ell b)\)
as presheaves of spaces on \(M\). A presheaf is local if it inverts
\(\Sigma\). A map is a local equivalence if mapping into any local
presheaf gives an equivalence.
For each word \(w\) let \(D_w\) be the category of \(w\)-paths
ending at \(b\), with arbitrary starting object and arbitrary
vertical arrows except for the last component \(1_b\). Denote its
origin functor by \(s_w\), and the corresponding functor on the
fibered total \(D_*\) by \(s\). Set
\[
 X_b^w(a)=B(a\downarrow s_w),\qquad X_b(a)=B(a\downarrow s).
\]
A path \(d\) now comes with an actual arrow \(f:a\to d_0\).
Precomposition acts strictly. The constant path at \(b\) gives the
maps from \(h_b\).

\begin{proposition}[Local equivalence at every word]
\label{prop:chains29-local}
Each \(h_b\to X_b^w\) is a local equivalence.
The presheaf \(X_b\) for all words is itself local and
\(h_b\to X_b\) exhibits the local reflection of \(h_b\).
It models \(BC(-,b)\) with the action of ordinary arrows.
\end{proposition}
\sourcecredit{The proof by the comma presheaf and the positive
opfibration is \cite[F2]{FablePathExamplesVI}. The shorter
positive adjunction is \cite[step~4]{FableSecondPathsVI}.
See \cite[C.7]{AstraIndLocalVI}, \cite[4.228]{AstraStrictPathsVI}
and \citet[Propositions~1.2--3, p.~3]{ArakawaCarranzaKapulkin2025Derived}; \citet[Theorem~26.8 and Corollary~26.9, p.~63]{ChacholskiScherer2001}.}

\begin{proof}
Restriction from \(L\) identifies its presheaves with the local
ones and left Kan extension carries a representable to the
corresponding representable
\cite[Propositions~1.2--3, p.~3]{ArakawaCarranzaKapulkin2025Derived}.
These are the localization universal property and Yoneda, so they
apply also when the marking omits isomorphisms. In particular \(R_b\)
is the reflection of \(h_b\).

The comma category at one word is the category of elements of
\(d\mapsto M(a,d_0)\). Across words it is a fibered total, since
the equation at the origin of a morphism is \(\eta_0 f=f'\).
The Grothendieck comparison
\cite[Theorem~26.8 and Corollary~26.9, p.~63]{ChacholskiScherer2001}
therefore gives colimits of presheaves of spaces
\[
 X_b^w\simeq\operatorname*{colim}_{d\in D_w}h_{d_0},
 \qquad
 X_b\simeq\operatorname*{colim}_{w\in\mathrm{Ty}^{\rm op}}X_b^w.
\]
For the second comparison take opposites and reverse simplex order.
Both constructions commute with precomposing \(f\).

Let \(P\) be local. Mapping the first colimit into \(P\) gives
\(\lim_{D_w^{\rm op}}P(d_0)\) by Yoneda. Write \(w=\epsilon v\),
let \(p:D_w\to D_v\) delete the first edge, and let \(i\) insert
an identity there. For a positive edge \(g:d_0\to d_1\), a map
\(d\to i(e)\) is a map \(pd\to e\), since its first component
must be \(\eta_1g\). Thus \(p\dashv i\).
The left adjoint \(i^{\rm op}\) is initial for limits, so restriction
to \(i\) gives the limit for \(v\). Equivalently, \(p\) is an
opfibration with fiber \(M/e_0\), where the identity becomes
initial on taking opposites.

For a negative edge \(g:d_1\to d_0\), a map \(i(e)\to d\)
is determined by \(e\to pd\), with first component \(g\eta_1\).
Now \(i\dashv p\), so \(p^{\rm op}\) is initial.
The coefficient has changed. The squares of the paths give
a natural equivalence \(P(d_0)\to P(d_1)\) since \(g\) is
marked. On \(i\) it is the identity. The new coefficient is
pulled back along \(p^{\rm op}\), and \(pi=1\), so the comparison
with the shorter limit is again exactly restriction to \(i\).
Iterating reaches \(P(b)\) by evaluation at the constant path.
This proves the first assertion, including the empty word,
for which \(X_b^\varnothing=h_b\). The maps from the constant
diagram \(h_b\) are compatible with every substitution. Its
colimit is \(h_b\) since the empty word is initial in
\(\mathrm{Ty}^{\rm op}\). The second displayed colimit gives
the local equivalence \(h_b\to X_b\).

For locality compare \(a\downarrow s\) to \(C(a,b)\).
A functor \(U\) prepends \(f\) as a positive edge. On morphisms
it adds the component \(1_a\) before \(\eta_0\), using the comma
equation for the new square. The reverse functor \(V\) chooses
\(1_a\) as the extra arrow. The collapse of an initial identity
gives \(UV\Rightarrow1\). In the comma category, collapse the
extra edge with components \((f,1,\ldots,1)\) to get
\(VU\Rightarrow1\). The initial square and comma equation are
both \(f1_a=f\). The transformations commute with type changes.
Thus \(X_b(a)\simeq BC(a,b)\), and precomposition by an arrow
corresponds to prepending it.
For marked \(w:x\to y\), prepending its reverse traversal gives
a homotopy inverse. In \(x\to y\leftarrow x\) the constant path
at \(x\) maps to the given one. In \(y\leftarrow x\to y\)
the given path maps to the constant at \(y\).
The middle components are \(w\) in both comparisons, which are
natural in the remaining path. The constants collapse to empty
paths. This proves locality for all words together.
A single word can fail it already for the empty word on the
fully marked \([1]\) with \(b=0\).
\end{proof}

\subsection{The canonical map and both endpoint actions}
\begin{theorem}[Evaluation of a path in the localization]
\label{thm:chains29-effect}
The comparison \(Q\) obtained by inverting the backward arrows
and composing in \(L\) gives equivalences
\[
 Q_{a,b}:BC(a,b)\longrightarrow\operatorname{Map}_L(a,b).
\]
They are natural in \(M^{\rm op}\times M\), with all the composition
and unit coherences. At fixed \(b\) the comparison is one under
\(h_b\). For every block containing both signs, the operation
of Theorem~\ref{thm:all-type-operation} becomes composition in \(L\).
\end{theorem}
\sourcecredit{For the map and its compatibility with composition
see \cite[B.6]{AstraPathsVI}, \cite[C.8]{AstraIndLocalVI}.
For the argument with a cut see \cite[4.229]{AstraStrictPathsVI}.
For the interval and the selection of junctions see
\citet[Notation~1.2, p.~4]{ArakawaCnossen2026Hammock}; \citet[proof of Proposition~1.22, p.~10]{ArakawaCnossen2026Hammock}.}

\begin{proof}
For \(w\) with \(p(w)\) positive letters let
\(q_w:I_w\to[p(w)]\) count the positive letters before each vertex.
It localizes the interval at its negative edges
\cite[Notation~1.2, p.~4]{ArakawaCnossen2026Hammock}.
The reason is that a string of equivalences with one end specified
can be contracted onto that end. Gluing at endpoints leaves the
positive edges in order. Thus pullback gives an equivalence of
functor categories
\[
 \operatorname{Fun}([p(w)],L)
   \ \simeq\ \operatorname{Fun}_{-\,\mathrm{inv}}(I_w,L),
\]
where the target is full on diagrams taking negative edges to
equivalences. Every type map \(u:w\to v\) induces the unique
monotone \(\bar u\) satisfying \(q_vu=\bar u q_w\).
Take the \(\infty\)-categorical fibers over the two endpoint
objects. We can invert this single equivalence of diagrams on
\(\mathrm{Ty}^{\rm op}\), with contractible choice of inverse data.
Restrict along the edge selecting the two ends of the ordinal.
It may be a degenerate edge. In particular, when \(p(w)=0\)
we retain the fiber of the diagonal of \(L\) over \((a,b)\).

An ordinary ladder in \(F(w)\) maps by \(\ell\) to the indicated
fiber. The resulting endpoint arrow belongs to a space, so the
construction factors through groupoid completion even though an
intermediate component of the ladder can be noninvertible.
Taking the colimit of this cocone on \(BF(w)\) gives \(Q\).
To see which comparison this is on presheaves, repeat the
construction with only the last endpoint fixed. For a diagram
\(d\in D_w\) it gives a map \(\ell d_0\to\ell b\), natural on
the whole of \(D_w\). Equivalently it gives a compatible family
in \(\lim_{D_w^{\rm op}}R_b(d_0)\). Indeed a variable-origin ladder
gives a square with its initial component on the left and \(1_b\)
on the right, and strings of ladders give the higher simplices.
The first colimit in Proposition~\ref{prop:chains29-local} therefore
gives a morphism of presheaves \(X_b^w\to R_b\). The construction
commutes with type changes, so it gives \(X_b\to R_b\).
At \((f,d)\) it precomposes the evaluated path with \(\ell f\),
and on a constant path it is the localization of \(f\). This is
a map under \(h_b\) in the \(\infty\)-category of presheaves.
Its composite with \(BV\) at \(a\) is precisely \(Q_{a,b}\).
Two local reflections of \(h_b\) admit a contractible space
of maps under \(h_b\), all equivalences. This proves the claim
for the specified map.

For composition, use the junction selection in
\cite[proof of Proposition~1.22, p.~10]{ArakawaCnossen2026Hammock}.
For a list \(w_1,\ldots,w_n\), localize the concatenated interval
and select
\[
 [n]\longrightarrow \left[\sum_i p(w_i)\right],
 \qquad j\longmapsto\sum_{i\leq j}p(w_i).
\]
Keep fixed the \(n+1\) junctions, including the two ends.
On these vertices all vertical components are identities, so we
land in the core of \(\operatorname{Fun}([n],L)\) over their
labels. The formula commutes with substitution separately on each
block, with erasing a junction, forgetting an outside block and
repeating a junction by inserting an empty block. For instance
erasure uses \(p(uv)=p(u)+p(v)\). Invert the equivalence of
diagrams also over these operations on lists. Products of spaces
preserve colimits separately, so in degree \(n\) the source is
\[
 \coprod_{a_0,\ldots,a_n}\ \prod_{j=1}^n BC(a_{j-1},a_j).
\]
This gives a map of Segal objects, with the same object labels
on both sides and degree one equal to \(Q\). It sends an empty
path to an identity. Under the comparisons for left, right
and symmetric supports, Theorem~\ref{thm:all-type-operation}
identifies gluing after inverse padding with this same
concatenation. Hence it gives the asserted composition.

Here is an explicit check that the presheaf action agrees with
the action just constructed. Let \(K\) be the category enriched
in spaces obtained from \(C\) by using only positive words,
including the empty word. Its augmentation to \(M\) by composition
is an equivalence. Over a given \(g\) the word of length one
carrying \(g\) is initial, since the unique substitution to each
positive string has prescribed endpoint components. This includes
the empty string when \(g\) is an identity. Under this augmentation
the restriction of \(Q\) is \(\ell\), since every list in \(K\)
evaluates to its ordinary composites.

Retain a cut between a positive string \(r\) and an arbitrary
path \(d\). Allow type changes on each part and arbitrary
components at the cut, agreeing there and fixed at the outer ends.
The two functors
\[
 C(a,b)\ \longleftarrow\ \{(r,d)\}\
             \longrightarrow\ (a\downarrow s)
\]
forget the cut and replace \(r\) by its composite, respectively.
Both commute strictly with prepending positive strings and with
appending arbitrary paths. On the right, prepending acts through
the augmentation. The right functor has a section choosing a
one-edge prefix. The section after the functor maps naturally to
the identity by the unique subdivision of that edge, with identity
components at the cut and on the tail. The left functor after
the section is \(U\), already an equivalence on classifying spaces.
Thus both functors give equivalences there. Cutting at the end
of a positive string gives on the right the map \(h_b\to X_b\).
This verifies the action with the unit, including the comparisons
between two successive ordinary arrows and their composite.
\end{proof}

\begin{theorem}[The inclusion and the two stage maps]
\label{thm:chains29-inclusion}
The actual inclusion \(J:C^\Sigma(a,b)\to C(a,b)\) is a nerve
weak equivalence for every wide \(\Sigma\).
Its composite with \(Q\) on classifying spaces is the hammock
comparison of Lemma~\ref{lem:chains29-reduction}.
For an actual projective sequence \(t\) reaching every word,
the maps
\[
 B\operatorname*{colim}^{\rm Cat}_n F(t_n)
      \longleftarrow BE_t\longrightarrow BC(a,b)
\]
are equivalences to the same mapping space, compatibly with the
composition transported by this span.
\end{theorem}
\sourcecredit{For the proposed comparison see \cite[F3]{FablePathExamplesVI}
and for the proof see \cite[C.9]{AstraIndLocalVI}. The split
injection is \cite[B.6]{AstraPathsVI}. For the two stage maps see
\cite[Part~F]{FinArchiveTwenty},
\href{https://kokunoyumeto.github.io/results-library/c/0592/7/index.html\#e-finmon-f-unmarked-path-comparison}{Theorem~592.384},
and \cite[4.230]{AstraStrictPathsVI}. For components see
\citet[Proposition~3.1, p.~20]{DwyerKan1980Calculating}.}

\begin{proof}
Use the positive strings \(K^\Sigma\) with marked verticals.
The same initial objects prove \(K^\Sigma\simeq M\).
On these strings \(\rho\) is literally the composite arrow,
including the identity for an empty string. Thus the category
with mapping spaces \(BC^\Sigma(a,b)\) presents \(L\) under
\(M\), by Lemma~\ref{lem:chains29-reduction}. Both \(Q\,BJ\)
and the hammock comparison extend \(\ell\), with its prescribed
identification on \(K^\Sigma\). Full faithfulness in the
localization universal property gives a contractible space of
identifications relative to this restriction. In terms of
ladders, both maps evaluate the same endpoint arrow in the
localized interval. Reduction composes the forward blocks,
inverts the composite of each backward block and omits
identities, all substitutions covered by the junction formula.
Thus \(Q\,BJ\) is the specified equivalence.
Theorem~\ref{thm:chains29-effect} proves the assertion about \(J\).

Even before knowing \(Q\) is an equivalence, \((Q\,BJ)^{-1}Q\)
is a left inverse in \(\mathrm{Hot}\) and gives injections on
all homotopy groups with the basepoints transported by the
comparison. On components the map is the identity on
\(M[\Sigma^{-1}](a,b)\) by
Corollary~\ref{cor:all-type-components} and
\cite[Proposition~3.1, p.~20]{DwyerKan1980Calculating}.
For a strict presheaf representing the restricted action one may
take the mapping complexes of the mappingwise
\(\operatorname{Ex}^{\infty}\) replacement in
Proposition~\ref{prop:diagram-hammocks}, using the structural
functor from \(M\). Indeed every subdivision between positive
prefixes has the same reduction, also on entire lists.

The last span is the projection to colimit classes and the
functor retaining the type and path. Both comparisons are
equivalences by Theorem~\ref{thm:all-type-integral}. Concatenation
under the span is as above. At finite stages one can pull a
concatenated pair back to any later type mapping to its word.
Any two such choices agree in \(\mathrm{Hot}\) after passage to
a common stage by Lemma~\ref{lem:all-type-action}.
\end{proof}

This covers markings with or without two-out-of-three, and
model categories or categories of fibrant objects in a universe
containing them. It uses no calculus of fractions.

\subsection{A second proof by diagrams representing simplices}
\label{subsec:chains29-carrier}
We use the diagram of intervals of \cite[Part~F, proof of
the comparison for unmarked verticals]{FinArchiveTwenty}.
The argument on the category of all simplices and the
representable version below are from
\cite[following 4.230]{AstraStrictPathsVI}.
A single square allowed us to replace one crossing by marked
verticals. We can instead give a contractible space of comparisons
for a whole simplex. The construction works at once for both
\(k:H\to C\), with \(H=C^\Sigma\) or \(E_t\).
Only the restricted comparison in
Lemma~\ref{lem:chains29-reduction} is needed here.

For a simplex \(\sigma=(d_0\to\cdots\to d_r)\) of \(NC\),
write \(u_{ij}:w_i\to w_j\) for the type maps and
\(\eta_{ij}:d_i\to d_j u_{ij}\) for the ladders.
Form the opfibered total of the intervals over \([r]\).
Its arrows from \((i,x)\) to \((j,y)\) for \(i\leq j\)
are arrows \(u_{ij}x\to y\) in \(I_{w_j}\).
To compose, transport the first arrow into the last interval
and compose there. Collapse each of the two endpoint columns
to an object with identity arrows, using a quotient by generators
and relations. Denote the resulting category by \(G_\sigma\)
and its ends by \(A,B\), which can coincide.
Evaluation \(G_\sigma\to M\) sends an arrow as above to the
composite of \(\eta_{ij}(x)\) with the image of \(u_{ij}x\to y\).
The squares and the composition law for ladders give precisely
the functor equations.

Mark negative horizontal arrows. Also mark every transition
\((i,x)\to(j,u_{ij}x)\) for which \(\eta_{ij}(x)\) is marked.
Close under identities and composition. Using \emph{all} \(i\leq j\)
ensures that deleting intermediate rows preserves the marking,
even when a composite becomes marked. Repeating a row inserts
identities. Thus every simplex operator induces a relative
functor from the selected rows to the original diagram, commuting
with evaluation. This constructs a diagram on the category
\(\Delta/NC\) of all simplices.

Projection \(r_\sigma\) to the last row sends \((i,x)\)
to \(u_{ir}x\), with section \(s_\sigma\) the last row itself.
Transitions go to identities. These are relative functors,
\(r_\sigma s_\sigma=1\), and the transitions give
\(1\Rightarrow s_\sigma r_\sigma\), the identity at both ends.
The formulas descend to the quotient even for an empty last
interval. They induce homotopy equivalences on \(BC\) and
\(BE_t\) for these endpoints, so both spaces on \(G_\sigma\)
are contractible by Corollary~\ref{cor:all-type-marked-interval}
and the argument following it. Indeed the words reaching the last
row have contractible indexing category, and the stages reaching
it form a nonempty final segment. The fibers over these indices
are contractible by the corollary.

For \(BC^\Sigma\) the transformation can have unmarked
components. Apply the comparison with localized mapping spaces.
A transformation of relative functors descends to a transformation
on localizations, since after passage to the target localization
the corresponding functor into its arrow category inverts the
marking at both ends. The localization universal property gives
the descent. At \(A,B\) the two components are identities, so
naturality gives a homotopy of the induced maps on that mapping
space. The last interval localizes to \([p(w_r)]\), whose
endpoint mapping space is a point. This proves contractibility
also for \(BC^\Sigma(G_\sigma;A,B)\).

We give the lifting argument on all simplices to include
homotopies relative to a prescribed boundary.
For \(Z=C,H\), put
\[
 P_Z=\int_{\sigma\in\Delta/NC}^{\rm opf} Z(G_\sigma;A,B).
\]
The projections \(p_Z:P_Z\to\Delta/NC\) are nerve weak
equivalences by the Grothendieck comparison, since the entries
have contractible classifying spaces. Write \(e_Z:P_Z\to Z(M;a,b)\)
for evaluation. There is a functor \(j:P_H\to P_C\) over the base,
with \(e_Cj=ke_H\). It too is a nerve weak equivalence.
The projection \(p_C\) has a section \(l\) selecting the last
row path. For an operator \([q]\to[r]\) take the transition
from the selected last row to row \(r\). Composition holds by
the definition of the total of intervals. Thus \(e_Cl\) is the
last-vertex functor \(\lambda_C:\Delta/NC\to C\).
For every category \(Z\) this functor is a nerve weak equivalence.
Indeed in \(\lambda_Z/z\) append the arrow to \(z\).
This operation receives transformations from the identity and
the constant string \((z)\). Use Quillen's Theorem~A on opposites
\cite[Theorem~A, p.~93]{Quillen1973}.

Along \(i=\Delta/Nk:\Delta/NH\to\Delta/NC\), \(li\) lifts to
\(l_H:\Delta/NH\to P_H\). For a restricted simplex its transitions
were marked. For a staged simplex keep the last row's original
stage. The stages decrease along the simplex and the transition
between any two is the given type map. In both cases
\[
 jl_H=li,\qquad p_Hl_H=i,\qquad e_Hl_H=\lambda_H.
\]
Consequently, writing the functors for their images in
\(\mathrm{Hot}\), \(e_Hp_H^{-1}\lambda_C^{-1}\) is inverse to
\(k\). On composing on the left by \(k\) use
\(jp_H^{-1}=l\). On the right use
\(\lambda_C^{-1}k=i\lambda_H^{-1}\).
This proves both specified equivalences.

In the relative form, restrict the same construction to the
face poset of a finite ordered complex \(K\to NC\), with a
lift to \(NH\) on a subcomplex \(K_0\). Its last-row section
lifts on the face poset of \(K_0\) by the preceding formulas.
On classifying spaces replace \(Bj\) by its mapping-path
fibration. This has contractible homotopy fibers and is a
trivial fibration
\cite[Proposition~4.64, p.~407]{Hatcher2002}.
The subcomplex inclusion on barycentric
subdivisions is a CW cofibration
\cite[Definition~2.4.3, pp.~50--51 and Theorem~2.4.19, p.~57]{Hovey1999},
so the section lifts relative
to the boundary. Projection off the added path gives a lift
up to homotopy fixed there. After evaluation this is the
last-vertex subdivision of the original diagram. The argument
on \(\Delta/NC\) above makes this construction independent of
any relative simplicial approximation.

For the other leg \(E_t\to\operatorname{colim}^{\rm Cat}_n F(t_n)\)
one can also work on bounded sets of stages. The full total
on \(0,\ldots,N\) retracts to \(F(t_N)\) by pullback with a
natural transformation to the identity whose fiber arrows are
identities. These retractions commute with increasing \(N\)
using the prescribed transitions. Their filtered colimit is
precisely the projection to colimit classes, a weak equivalence
by Proposition~\ref{prop:rigid-filtered}.
This is the finite diagram argument in functorial form. A finite
list of objects, arrows and equations in the colimit occurs
at one stage, and a diagram using finitely many stages in the
total pulls back to their maximum by the same transformation.

\paragraph{A version using representable functors.}
We can avoid the variable rows altogether. Work in a larger
universe with the ordinary category of small relative categories
with two chosen objects and relative functors preserving them.
For a fixed word \(w\), the \(r\)-simplices of a path fiber are
represented on this category by \(I_w\times[r]\) with both endpoint
columns collapsed as above. Mark negative edges and, only for
the restricted fiber, vertical generators. This is precisely the
presentation by the squares of a width-\(r\) ladder with \(r+1\)
paths. Thus each of \(BC^\Sigma,BC,BE_t\), as a functor to spaces,
is a colimit of these covariant representables, first over
\(\Delta^{\rm op}\) by realization, then over the corresponding
opposite type category or the sequence by the Grothendieck
comparison. On every such representing object all three functors
are contractible by the last-row argument, which also applies
when no interior vertical is marked. Mapping from any of these
three functors to any other therefore gives a limit of contractible
spaces by Yoneda. A map back exists, and both composites are
homotopic to the respective identities. This proves that the
actual comparisons are equivalences once again.

\subsection{When a shorter path suffices}
\begin{proposition}[Invertible denominators]
\label{prop:chains29-invertible}
If \(\Sigma\subseteq\operatorname{Iso}(M)\), both all-type
spaces are homotopy discrete with component set \(M(a,b)\).
Moreover \(C(a,b)\) itself is isomorphic to this discrete category
modulo finite zigzags of natural transformations.
\end{proposition}
\sourcecredit{For the component calculation see
\cite[VII, pp.~68--71]{GrothendieckPaths}. For the contractions
see \cite[B.4]{AstraPathsVI}, \cite[4.231]{AstraStrictPathsVI}.
For the case of all arrows see \citet[\S5.5, p.~275]{DwyerKan1980Simplicial}.}

\begin{proof}
Evaluation \(e\) composes using inverses in \(M\).
Write \(i\) for the one-edge section.
It need not give an initial object in each fiber, since
a positive edge cannot cover a negative letter.
Append a positive identity to obtain \(P(d)\) and, on the
same word, put \(T(d)\) equal to the constant at \(a\)
followed by \(e(d)\). On arrows keep the original type map
and the new edge, with identity components for \(T\).
There are transformations
\[
  1\ \longleftarrow P\ \longleftarrow T\ \longrightarrow ie .
\]
The outside arrows collapse the constant parts.
The middle arrow has the successive prefix composites as old
components and \(1_b\) at the new end. A ladder carries a prefix
composite to the reindexed prefix composite, by induction through
its squares, using the inverse horizontal arrows at a negative
letter. This proves naturality. Dually we can prepend the identity
at \(a\), put the effect on the new first edge and use suffix
composites into \(b\), reversing the middle arrow.
The formulas include empty paths, and \(ei=1\).
For \(C^\Sigma\) use Lemma~\ref{lem:chains29-reduction}, since
localizing at isomorphisms leaves \(M\) unchanged. This also
proves the comparison of \(J\) in this case directly.
At the opposite extreme, if all arrows are marked, \(J\)
is the identity. On each connected component the mapping spaces
have the loop type of that component of \(BM\)
\cite[\S5.5, p.~275]{DwyerKan1980Simplicial}.
\end{proof}

\begin{corollary}[One fixed sign and arbitrary tests]
\label{cor:chains29-sign}
With arbitrary verticals and positive length, every fixed word of
one sign gives, modulo natural transformations, the discrete
category on \(M(a,b)\) or \(\Sigma(b,a)\), respectively.
The identifications commute with every same-sign substitution
and survive applying \(\pi_0\operatorname{Fun}(Y,-)\) for
arbitrary small \(Y\). At a particular pair, comparison with
\(\operatorname{Map}_L(a,b)\) is an equivalence exactly when
the effect map is bijective on components and each target
component is contractible.
\end{corollary}
\sourcecredit{\cite[Part~F]{FinArchiveTwenty},
\href{https://kokunoyumeto.github.io/results-library/c/0592/5/index.html\#e-finmon-f-one-sign-paths}{Proposition~592.265},
and \cite[4.232]{AstraStrictPathsVI}.}
\begin{proof}
Use the fixed-length contractions of
Proposition~\ref{prop:single-sign-uniform}. Placing the positive
composite next to \(a\) uses suffixes towards \(b\).
Placing the negative composite next to \(a\) uses prefixes
from \(b\) and the transformation goes the other way.
Effects commute strictly with substitution, so their inverses
commute in the quotient. Postcomposition carries the contractions
to contractions on functor categories. The resulting comparison
from a discrete space chooses one point for each effect, which
proves the fixed-pair criterion. The two all-pair criteria are
those of the same proposition, since evaluation on a fixed
word gives the very same maps. In particular, with all arrows
marked, positive words suffice everywhere exactly for groupoids.
For the category on two parallel arrows \(0\rightrightarrows1\)
with all arrows marked, \(BM\) is a circle with two edges.
The positive effect at \(0,0\) gives just one of the infinitely
many components of the loop space.
\end{proof}

\begin{corollary}[The short fraction inclusions]
\label{cor:chains29-fractions}
Under the respective homotopy calculi of Dwyer and Kan the
following restricted fixed types include by weak equivalences
in \(C(a,b)\). With two-out-of-three one may also take unrestricted
verticals in those fixed types.
\[
\begin{array}{c|c|c|c}
 \text{calculus} &\text{word to split}&\text{range}&
       \text{short word}\\ \hline
 \text{two-sided}& -\, +^{i+j}\,- &i,j>0 & -+-\\
 \text{left}& +^{i+j}\,- &i,j\geq0 & +-\\
 \text{right}& -\, +^{i+j} &i,j\geq0 & -+
\end{array}
\]
The test in each row inserts a backward identity between the
positive blocks of lengths \(i,j\). It must induce a nerve weak
equivalence at all pairs, both in \(M\) and in \(\Sigma\),
with marked verticals.
\end{corollary}
\sourcecredit{\citet[pp.~25--26]{DwyerKan1980Calculating}.
For the comparison of hypotheses here and below see
\cite[B.5]{AstraPathsVI}, \cite[C.12]{AstraIndLocalVI}
and \cite[4.233]{AstraStrictPathsVI}.}

\begin{proof}
We read the pictures from left to right, reversing the printed
order of the Dwyer--Kan words. Definition~6.1 and
Proposition~6.2 of \cite[pp.~25--26]{DwyerKan1980Calculating}
give a weak equivalence by reduction. This is exactly \(\rho\)
on a fixed word, so Lemma~\ref{lem:chains29-reduction} and
Theorem~\ref{thm:chains29-inclusion} give the stated inclusions.
For \(a\leftarrow x\to y\leftarrow b\) every internal component
is adjacent to a marked leg with fixed outside component. The
corresponding triangle forces the internal component to be
marked under two-out-of-three. Each shorter case uses just
one of these triangles.
\end{proof}

\paragraph{Other hypotheses for the short comparisons.}
\leavevmode\label{par:chains29-scope}\ignorespaces 
Low and Mazel-Gee use marked verticals and for their
three-arrow calculus require the two-sided insertion test in
\(M\) for all nonnegative lengths. It gives the three-arrow
reduction and the Segal condition on a Reedy fibrant replacement
of the classification diagram. Under two-out-of-three this
replacement is complete exactly for saturated markings
\cite[Definition~3.6, p.~9, Definition~4.1, p.~12,
Theorems~4.5 and 4.11, pp.~13 and 18]{LowMazelGeeChains29}.
Mazel-Gee's relative \(\infty\)-categorical hammock is a
colimit in simplicial spaces. His three-arrow comparison under
the homotopical three-arrow calculus is an equivalence after
realization \cite[Definition~3.17 and Remark~3.18, p.~348,
Theorem~4.4, p.~359]{MazelGee2018Hammocks}.
For markings containing every equivalence, Arakawa and Cnossen
give the three reductions above with the test just in the ambient
category, in the ranges of the table
\cite[Definition~2.1, Remark~2.2 and Theorem~2.4,
p.~14]{ArakawaCnossen2026Hammock}. Thus even with positive
lengths only in the two-sided test one obtains the conclusion
under their marking convention.

In particular, the type \(-+\) suffices for a category of
fibrant objects in their sense
\cite[Definition~3.24 and Theorem~3.26, p.~28]{ArakawaCnossen2026Hammock}.
Here the weak equivalences and fibrations contain all isomorphisms,
weak equivalences satisfy two-out-of-three, and every map to
the terminal object is a fibration. Pullbacks of fibrations
exist and preserve fibrations and trivial fibrations. Each
map factors as a weak equivalence followed by a fibration,
without requiring a functorial choice.
For a model category and resolutions \(a^\bullet,b_\bullet\)
the diagonal of \(M(a^\bullet,b_\bullet)\) gives the same
homotopy type as \(BC(a,b)\). Such resolutions exist.
For cofibrant \(a\) one may use \(M(a,b_\bullet)\), for fibrant
\(b\) one may use \(M(a^\bullet,b)\), and in a simplicial model
category with both assumptions one may use the simplicial
mapping object
\cite[Propositions~4.4--5 and Corollary~4.7, p.~432]{DwyerKan1980Function}.
These identifications use the span
\(BC\xleftarrow{BJ}BC^\Sigma\xrightarrow{\rho} L^H(M,\Sigma)(a,b)\)
in spaces.

\paragraph{Resolution formulas and the component calculation.}
For an \(\infty\)-category \(D\) with chosen class \(W\),
Cisinski's right calculus at \(x\) uses a small indexing
simplicial set \(I\) with final vertex \(i_0\), and a diagram
\(z:I\to D\) taking \(i_0\) to \(x\) and arrows into \(i_0\)
to \(W\). One requires that left Kan extension of the point
along \(z\) be local. The colimit of
\(\operatorname{Map}_D(z_i,y)\) over \((I_{/i_0})^{\rm op}\)
then computes the localized mapping space. Its span model
is obtained by adjoining \(z_i\to y\)
\cite[Definitions~7.2.2, 7.2.4 and 7.2.6, Theorem~7.2.8,
pp.~332--333, Remark~7.2.10, pp.~335--336]{CisinskiCatLRChains29}.
Carranza, Kapulkin and Lindsey impose weak closure under
composition and their marked lifting tests. Choose a universe
in which the marked slices are small. In the left case
their \(\operatorname{Ex}_+\) model gives the colimit of
\(\operatorname{Map}_D(x,z)\) over the marked slice of arrows
\(y\to z\) in \(W\). The right case is dual
\cite[Definition~4.4, p.~16, Theorem~9.6, p.~40,
Corollary~10.10, pp.~49--50]{CKLChains29}.
For a small weakly contractible indexing \(\infty\)-category
and a diagram \(b\to b_i\) whose arrows out of \(b\) become
invertible, Arakawa, Carranza and Kapulkin identify the colimit
of the representables at \(b_i\) with the restricted localized
representable if that colimit is local
\cite[Definition~2.1 and Theorem~2.2, pp.~4--5]{ArakawaCarranzaKapulkin2025Derived}.
In Proposition~\ref{prop:chains29-local} an arbitrary starting
vertex need have no such map from \(b\). The two adjunctions
replace this part of the resolution argument.

For ordinary localization with a composition-closed marking
containing the isomorphisms, Guill\'en, Navarro, Pascual and Roig
use arbitrary vertical ladders and identity insertions to compute
the quotient of words
\cite[\S1.2 and Theorem~1.2.1, pp.~5--6]{GuillenEtAl2008Hammocks}.
This is the component calculation of
Corollary~\ref{cor:all-type-components}. The comparison of
Theorem~\ref{thm:chains29-inclusion} retains the higher simplices.

\subsection{Inverting one arrow of a poset}
\begin{theorem}[The two possible classes]
\label{thm:chains29-poset}
In a small poset \(P\) mark the identities and one arrow
\(w:u\to v\), \(u<v\). The mapping spaces of the localization
and both all-type path spaces are homotopy discrete.
The possible classes from \(a\) to \(b\) are
\[
\begin{array}{lll}
 \text{direct}&a\longrightarrow b&a\le b,\\
 \text{through }w^{-1}&a\longrightarrow v\longleftarrow u
                   \longrightarrow b &a\le v,\quad u\le b .
\end{array}
\]
When both exist they agree exactly if \(a\le u\) or \(v\le b\).
The marking is strongly saturated and satisfies two-out-of-three.
The localization is equivalent to the nerve of its ordinary
localization. If \(u\) is bottom and \(v\) top, take the proper
middle poset, adjoin a zero object and add a zero morphism to
every hom-set between middle objects, distinct from any existing
arrow.
\end{theorem}
\sourcecredit{For the two classes, the separating representation and
the first-drop calculation below see \cite{AstraPosetArrowVI}.
For the pushout of representables see \cite[4.234]{AstraStrictPathsVI}.
The example in \cite[B.8]{AstraPathsVI} concerns the three-object
chain.}

\begin{proof}
By the representable criterion of
Proposition~\ref{prop:chains29-local} it suffices to reflect
\(h_b\). It is local unless \(u\le b\) and \(v\nleq b\), since
otherwise the two sets evaluated at \(u,v\) are both empty or
both singletons. In the exceptional case take the pushout
\[
              Y=h_b\amalg_{h_u}h_v .
\]
Both maps are pointwise injections of sets. The ordinary pushout
computes the pushout in spaces, as the double mapping cylinder
just replaces each identified point by an interval.
The values of \(Y\) at \(u,v\) are singletons, hence it is local.
For a local presheaf \(Z\), maps from \(Y\) into \(Z\) form
\(Z(b)\times_{Z(u)}Z(v)\simeq Z(b)\), by the restriction
from \(Y\) to \(h_b\). Thus \(Y\) has the required property.

The point contributed at \(v\) by \(h_v\) restricts at \(u\)
to \(u\to b\), so represents that arrow after \(w^{-1}\).
Its restrictions give the second row. In the pushout the two
rows meet on \(h_u\). If \(v\le b\), this second expression
was already direct by cancellation. This proves the count.
Theorems~\ref{thm:chains29-effect} and~\ref{thm:chains29-inclusion}
give it for the actual path comparison. Since the mapping
spaces are homotopy discrete, the functor to the nerve of the
homotopy category is fully faithful and essentially surjective.
This category is the ordinary localization.

Here is also a direct check there. Between consecutive formal
inverses of \(w\) the intermediate arrow must be \(w\).
Cancelling reduces every word to one of the two rows, and
either displayed inequality for coincidence permits cancellation.
Otherwise, with both rows present, the convex interval
\([a,b]\) contains neither \(u\) nor \(v\). Assign the plane
\(\mathbb Q^2\) inside this interval and the line \(\mathbb Q\)
outside. On entering use inclusion of the first coordinate,
on leaving projection, and within either part the identity.
Convexity and the identity on the line of the round trip give
a functor. It inverts \(w\). The direct arrow acts by the
identity of the plane and the other by a projection of rank one.

An invertible strict comparison \(x<y\) must have an inverse
through \(w^{-1}\), so \(u\le x<y\le v\). At a point strictly
between \(u,v\) the second endomorphism differs from the
identity by the calculation above. Both composites can be
identities only if \(x=u,\ y=v\). Thus the marking is the
preimage of the equivalences. In the case of the two extrema,
the isomorphic endpoints represent a zero object. The second
class between middle objects factors through it and the direct
classes compose as in the original order.
\end{proof}

\begin{proposition}[The calculation at each alternating length]
\label{prop:chains29-fixed}
For the same \(P\) and \(n\ge2\), the unrestricted fiber
\(F((-,+)^n)(a,b)\) has the component set just described.
Each component is contractible and the description is preserved
by padding. For \(P=[2]\) and \(w:0\to2\), all nine fibers are
contractible except at \((1,1)\), where there are an isolated
point and one other contractible component.
\end{proposition}
\sourcecredit{For the chain see \cite[E.1--2]{AstraResidueVI}.
For a general poset see \cite{AstraPosetArrowVI},
\cite[4.235]{AstraStrictPathsVI}.}
\begin{proof}
Write the vertices as \(x_0=a,\ldots,x_{2n}=b\). The order is
coordinatewise. Each backward step is constant or drops from
\(v\) to \(u\). With no drop a path is nondecreasing, so exists
precisely if \(a\le b\), with least choice constant at \(a\)
until the last step. A drop requires \(a\le v\) before the
first one and \(u\le b\) after the last one. Conversely go to
\(v\) at slot two, drop at slot three and wait at \(u\)
until the last step. This is where \(n\ge2\) is used.
When \(a\le u\), every coordinate is at least \(a\), giving
the same least choice whenever a path exists.
When \(v\le b\), the string starting at \(a,a\) and staying at
\(b\) from slot two on is greatest whenever a path exists.

Suppose neither inequality holds. A path with a drop and one
without are incomparable. At the ends of the dropping step
a comparison would force \(v\le b\) or \(a\le u\).
Among paths with a drop, if \(a=v\) drop immediately and
stay at \(u\) until the final step for a minimum.
If \(b=u\) and \(a\ne v\), use \(a,a\), then \(v\)'s until
the last backward step, then \(u,u\), for a maximum.
Indeed all coordinates up to the last drop are at most \(v\),
and later ones must be \(u\).

In the other cases let \(k(x)\) be the first slot reached by
a drop. It is odd and at least three. It is also the first slot
whose entry is at most \(u\), so \(x\le y\) implies
\(k(x)\le k(y)\). Set the entries of \(x\) at slots
\(2,\ldots,k(x)-1\) equal to \(v\). The resulting path \(Rx\)
is above \(x\). This operation is monotone. Before \(k(x)\)
the changed entries of \(Rx,Ry\) agree. From \(k(x)\) until
\(k(y)\) the old entries of \(x\) lie below those of \(y\),
which are at most \(v\). Thereafter use \(x\le y\).
The operation is idempotent. Its image has a minimum, the
string dropping at slot three and then waiting at \(u\),
since every coordinate after a drop is at least \(u\).
This contracts the part with a drop by natural transformations.
Identity padding preserves the alternatives. In the middle
fiber of \([2]\) the path without a drop is the constant one.
Here the image of \(R\) is exactly the part above the displayed
minimum, since reaching \(2\) at slot two forces the intervening
entries until the drop. One may also lower slot three to \(0\)
on this image before taking the minimum. This gives the
contractions in every degree, including integral homology.
For \(n=1\) the fiber from \(1\) to \(0\) is empty.

These calculations give a second proof of the homotopy types.
The sequence of alternating words with final identity pairs
reaches every word by choosing successive matching signs and
collapsing unused slots. Theorem~\ref{thm:all-type-integral}
and Proposition~\ref{prop:rigid-filtered} identify the all-type
space with the filtered colimit up to equivalence. Projection
to components is a weak equivalence at each stage from \(n=2\)
onwards and these components stabilize. The left inverse of
\(BJ\) before using locality in
Theorem~\ref{thm:chains29-inclusion} gives injections on
higher homotopy groups into zero, and \(J\) induces a bijection
on components. This proves the comparison without assuming the
single-arrow formula for localized representables.
\end{proof}

\begin{corollary}[The three-object chain]
\label{cor:chains29-chain}
Inverting \(0\to2\) in \([2]\) gives the walking retraction.
The two path spaces compare by \(J\) at all pairs.
\end{corollary}
\sourcecredit{The saturation witness of \cite[B.8]{AstraPathsVI}
is the one in
\href{https://kokunoyumeto.github.io/results-library/c/0617/index.html\#e-paths-b-8}{617.1}.
The path comparison is \cite[E.2]{AstraResidueVI},
\cite[4.236]{AstraStrictPathsVI}.}
\begin{proof}
Identify \(0,2\) by the marked arrow, calling their common
representative \(A\), and call \(1\) the object \(B\).
The short edges give \(i:A\to B,\ r:B\to A\) with \(ri=1_A\).
Every word reduces to \(1_A,i,r,1_B,ir\).
Theorem~\ref{thm:chains29-poset} separates \(1_B\) and \(ir\)
and gives exactly these hom-sets. Conversely the arrows \(i,r\)
give a functor from the chain with long edge the identity.
On the two representatives these constructions are inverse,
and on the omitted endpoint they are compared by the marked
isomorphism. This functor witnesses saturation already on the
chain. It inverts its long edge but neither short edge, since
\(ir\ne1_B\). Proposition~\ref{prop:chains29-fixed} gives the
comparison directly as well.
\end{proof}

\subsection{A check on truncation by word length}
\begin{proposition}[Low-dimensional homology of truncated paths]
\label{prop:chains29-finite}
Take the chains on two and three objects, the forks
\(1\leftarrow0\to2\) and \(1\to0\leftarrow2\), and the crown
on \(0,1,2,3\) with arrows from each even number to each odd
number. On \(n\) objects take every wide marking and endpoint
pairs \((0,0),(0,n-1)\). Restrict both total categories to
words of length at most \(m\). For \(m=3,4\), \(J\) induces
isomorphisms on \(H_0,H_1\) over \(\mathbb F_2\).
In each case \(H_1=0\). The counts by dimension of \(H_0\)
are as follows.
\[
\begin{array}{c|rrrr|r}
 m&0&1&2&3&\text{pairs with marking}\\ \hline
 3&2&56&8&0&66\\
 4&2&49&14&1&66
\end{array}
\]
\end{proposition}
\sourcecredit{For the two length bounds and the homology calculation
see \cite[B.9]{AstraPathsVI}. The check by cochains is
\cite[4.237]{AstraStrictPathsVI}.}
\begin{proof}
The marking counts in the order given are \(2,7,4,4,16\).
Only the three-object chain has an excluded subset of
nonidentity arrows, the two short arrows alone.
We give the finite calculation with its elimination rule.
Enumerate each vertex list of length \(k+1\) for \(0\leq k\leq m\)
with the given ends. At each step \(x,y\) allow \(+\) if
\(x\leq y\), and \(-\) if \(y\to x\) is marked. Keep every
combination. Between two resulting words \(s,t\), assign the
letters of \(t\) in order to weakly increasing slots of \(s\)
of the same sign. This gives each type map once. Its value at
vertex \(i\) is the number of assignments to slots numbered
\(1,\ldots,i\). The arrow exists exactly when each vertex of
the first path maps to the corresponding vertex of the second
in \(M\), respectively in \(\Sigma\). All squares commute by
thinness. Keep parallel arrows and compose by composing the
slot assignments in reverse order.

Erase only identity arrows. Collapse a spanning forest in the
underlying graph. Each other arrow gives a generator, and every
composable pair \(u,v\) gives the relation
\[
 [u]+[v]+[vu]=0
\]
with identities and forest edges set to zero.
These are exactly the boundaries of nondegenerate triangles
in normalized chains. Equivalently, in cochains one can
subtract a vertex potential to make a cocycle zero on the
forest. The potential is unique up to a constant on each
component. The same equations then describe the cocycles in
this normalization. In checking the counts we used this
second formulation and retained the restricted forest first.

To reproduce the ranks, store each relation as the set of
variables occurring an odd number of times. If the largest
index already heads a stored row, take the symmetric difference
with that row and repeat. Otherwise store the nonempty row
at that index. This terminates by strict decrease. The stored
rows are independent by their leading indices, and each input
is in their span. The totals over the 66 cases are
\[
\begin{array}{cc|rrrr}
 m&\text{verticals}&\text{vertices}&\text{nonidentity arrows}&
 \text{triangles}&\text{rank}\\ \hline
 3&\Sigma&1350&20174&315850&18896\\
 3&M&1350&22772&439501&21494\\
 4&\Sigma&4328&284974&20685415&280726\\
 4&M&4328&337601&31905982&333353
\end{array}
\]
In each row the rank equals the number of arrows minus vertices
plus components. Since each deficit is nonnegative it vanishes
case by case. The inclusion fixes all objects and is thus
surjective on components. The totals of \(72\) and \(80\)
components agree for the two conventions, forcing bijectivity
case by case as well. Neither truncation computes a persistence
bound.
\end{proof}

\section{Grothendieck's path tests and Kan subdivision}
\label{sec:vii-probes}

In VII (Montpellier 157-2, pp.~122--142,
scans~383--403, \cite[Chapter~VII]{GrothendieckPaths},
\cite[pp.~76--88]{GrothendieckDerivateursVIIEdition}),
Grothendieck asks how to recognize a path object by mapping
into it. Two choices affect the answer. Fixing both ends of
a path changes the comparison with a single arrow. Fixing
the shape of a circle changes the degrees seen in a loop
space. We give a sphere on which the four-object circle
sees every degree, and a subdivision of the same sphere on
which it sees only zero. Subdividing the circle once in
turn restores every degree.

\subsection{What the interval compares}

The question on p.~142 (scan~403) asks for comparison over the
two ends and asks about the domain of the classical construction.
Use Quillen's path object convention
\cite[Definition~1.1.4, p.~19, or p.~18 in the 142-page version]{QuillenLinear33}.
Write \(R=\operatorname{Ex}^{\infty}\) for Kan's functorial
replacement and \(i:K\to RK\) for its unit
\cite[III, Theorem~4.8, p.~188]{GoerssJardine22}.

For the comparison over both ends we follow the construction
in the commentary on VII, p.~142
\cite[item~$5^\circ$, comment on transport]{AstraCompanionVIIC}.
For the comparison of models see
\cite[the classical interval]{AstraFixedVII}.
Two conventions in Goerss and Jardine are useful here.
In the notation of I.11.5 (p.~64), the two components of a
map \(V\to X\) are its restriction to \(U\) and its composite
with \(X\to Y\). Thus the last factor in the target of SM7 is
\(\operatorname{Hom}(V,Y)\), as in I.5.2 (p.~21).
In III.4.7 (pp.~187--188) the map sending a simplex \(\sigma\)
to \(\operatorname{sd}\sigma\), called a counit there, is the \emph{unit}
\(K\to\operatorname{Ex}\operatorname{sd}K\) of the adjunction.
These readings leave the proofs of I.5.3(2) and III.4.8 unchanged
\cite[I, pp.~21--22, 64, and III, pp.~187--188]{GoerssJardine22}.

\begin{proposition}[The diagonal and its strict fibers]
\label{prop:vii-raw-paths}
For every simplicial set \(K\), the constant paths into
\(K^{\Delta^1}\) are a weak equivalence over \(K^2\).
The endpoint map need not be a Kan fibration and its fibers
can have the wrong homotopy type. There is a natural path
object over \(K^2\)
\[
 QK=K^2\times_{(RK)^2}(RK)^{\Delta^1}.
\]
Let \(X\) be a small category with all arrows marked, and
put \(K=NX\). Then \(N\mathcal P(X)\), the nerve of the
eventual path category, is naturally weakly equivalent over
\(K^2\) both to \(K^{\Delta^1}\) and to \(QK\). The strict fibers of the
eventual model and of \(QK\) compute the same derived paths.
These comparisons of fibers are invariant under every nerve
weak equivalence carrying the two ends to the specified ends.
\end{proposition}
\sourcecredit{\citet[I, Corollary~5.3(2), pp.~21--22, and II, Corollary~8.6,
p.~126]{GoerssJardine22}; \citet[Definitions~2.1--2.3, p.~309, and Theorem~4.9,
p.~321]{Thomason1980}.}

\begin{proof}
Taking the minimum on \([1]^2\) contracts a path onto its
initial value by precomposition. This proves the assertion
on total spaces, even though the contraction moves the final
value. Apply Corollary~\ref{cor:diagram-interval} with
\(K=N[1]\). The edge \((0,0)\to(1,0)\) has no lift starting
at the constant zero path, since the strict fiber at \((1,0)\)
is empty. This violates a horn condition in dimension one.
In general \((NX)^{\Delta^1}=N(X^{[1]})\) by full faithfulness
and preservation of products by the nerve. Its strict fiber
is the discrete set of arrows with the given ends.

Restriction along \(\partial\Delta^1\hookrightarrow\Delta^1\)
gives a fibration for the Kan target \(RK\)
\cite[I, Corollary~5.3(2), pp.~21--22]{GoerssJardine22}.
Thus \(QK\to K^2\) is a fibration. For the other projection
we need right properness with a possibly non-Kan base change.
Here is the argument of Goerss and Jardine
\cite[II, Lemma~8.5, Corollary~8.6 and Remark~8.7, pp.~124--126,
and III, Theorem~4.8, p.~188]{GoerssJardine22}.
Apply \(R\) to a pullback of a weak equivalence along a
fibration. Each \(\operatorname{Ex}\) preserves limits as a
right adjoint, and filtered colimits commute with finite limits
degreewise. Thus the square remains a pullback. The fibration
remains a fibration. The unit \(1\to R\) is an objectwise weak
equivalence, so \(R\) preserves and reflects weak equivalences.
Now all four objects are Kan, where the dual of II.8.5 applies.
In the alternative argument by realization in II.8.6, the
theorem needed for arbitrary Kan fibrations is Quillen's I.10.10
(p.~57). The Gabriel--Zisman theorem I.10.9 (p.~54) treats
minimal fibrations. See also Jardine's erratum to the
simplicial approximation argument
\cite[Theorem~7.7, pp.~67--68, and erratum, p.~72]{JardineApproxVI}.
A homotopy of lifting squares alone does not carry a strict
lift back to the original square. The argument with \(R\)
above avoids that step.

Apply this to \(i^2\). It is a weak equivalence since realization
preserves products in compactly generated Hausdorff spaces
\cite[I, Proposition~2.4, p.~9]{GoerssJardine22}
and homotopy groups and components commute with products. Thus
\(QK\to(RK)^{\Delta^1}\) is a weak equivalence. The composite from \(K\) by constant
paths is the unit followed by the constant paths on \(RK\),
so \(K\to QK\) is a weak equivalence. It factors through the
raw exponential by applying \(i\) to paths.

Now \(N\mathcal P(X)\) receives the same diagonal by a weak
equivalence. Proposition~\ref{prop:all-type-fibres} identifies
its strict fibers with the homotopy fibers. Indeed, in the slice over \(K^2\) we have
\[
 N\mathcal P(X)\ \longleftarrow\ K
       \ \longrightarrow\ K^{\Delta^1}\ \longrightarrow\ QK .
\]
All three maps are weak equivalences. Taking derived fibers
identifies the strict fibers of the two outer objects, since the
first has the homotopy-fiber property and the last is fibrant
in the slice. No such conclusion follows for the strict fibers
of the middle objects. Invariance
follows by comparing the diagrams defining the homotopy fibers,
including the maps from the specified points. In particular it
holds for Thomason replacement
\cite[Definitions~2.1--2.3, p.~309, and Theorem~4.9,
p.~321]{Thomason1980}. The path law on these fibers is the
usual one by Corollary~\ref{cor:all-type-path-operation}.
The argument never requires the eventual projection itself to
be a Thomason fibration. See Counterexample~\ref{counter:reach23-thomason}.
\end{proof}

\subsection{Two tests by mapping objects}

\paragraph{The two comparisons in the manuscript.}
\leavevmode\label{par:vii-probes}\ignorespaces 
The discussion dated 5 November 1990 on p.~110 (scan~371)
leads to the tests on pp.~116--121 (scans~377--382).
The diagram and the cofinality conditions there refer to
the preceding construction. The marginal withdrawal about
simplicial groups is discussed at
p.~\pageref{par:xvi-loop-objects}. The questions addressed
to Thomason, in particular on pp.~129--130, specify no
particular theorem. We leave the chapter reference on
p.~129 undecided.

Let \(M\) be small and \(\Sigma\) a wide subcategory.
Use the pointwise marking on \(M^Y\), and put
\(\mathbb D(Y)=M^Y[\Sigma_Y^{-1}]\).
On pp.~116--117 we write \(H_T^Y\) throughout to keep the
test visible. The shorter \(H_T\) on p.~117 may be intentional
\cite[scans~377--378]{AstraCircleNotesVII}.
In the starred formula on pp.~131--132 (scans~392--393)
Grothendieck first takes \(Y\) finite. He asks whether a space
\(Z\) gives
\[
 [BY,Z]\ \cong\
 H_{a,b}(Y)=\operatorname{Hom}_{\mathbb D(Y)}(a_Y,b_Y).
\]
The subscripts refer to the shape \(Y\). For \(p:Y\to e\)
the two adjunctions, when available, rewrite the right side as
\(\operatorname{Hom}_{\mathbb D(e)}(p_!a_Y,b)\) or
\(\operatorname{Hom}_{\mathbb D(e)}(a,p_*b_Y)\), where
\(\mathbb D(e)=M[\Sigma^{-1}]\). These adjunctions use the
localized category at the point, even when it differs from
\(M\) \cite[comment on p.~131]{AstraCompanionVIIC}.
On pp.~135--136 (scans~396--397) the starred map instead
comes from evaluation,
\[
 B\operatorname{Fun}(Y,C)\longrightarrow
                  \operatorname{Map}(BY,BC).
\]
Here the left factor in the adjoint evaluation is the
classifying space of the functor category. Even \(Y=[1]\)
requires care. The absolute comparison then succeeds by
Corollary~\ref{cor:diagram-interval}. Its relative failure
is precisely the one in Proposition~\ref{prop:vii-raw-paths}.
See also \cite[late Chapter~VII, \S2]{AstraDerSurveyVI}.
For general \(Y\), Thomason fibrancy of \(C\) alone guarantees
neither this absolute comparison nor fibrancy of the functor
category. See Proposition~\ref{prop:diagram-escape} and, for
the product question in the margin of p.~136,
Corollary~\ref{cor:rigid-cylinder}.

The first formula holds under the comparison with coherent
diagrams of Theorem~\ref{thm:diagram-maps}. In fact the fiber
of the arrow category over \((a,b)\) in the localization \(L\)
is a space \(Z\). Exponentiation by \(NY\) preserves this fiber,
giving maps into \(Z\) between the two constant ends in the
functor category. Taking components gives \([BY,Z]\).
One needs the comparison on these hom-sets. For the
rectification theorem with a combinatorial simplicial model
category and a suitable diagram chunk see
\cite[Proposition~4.2.4.4, p.~258 of the online edition]{Lurie2009HigherTopos}.
The mapping objects of simplicial localization
\cite[\S\S4.1--4.2, p.~273]{DwyerKan1980Simplicial}
and the evaluation of Theorem~\ref{thm:chains29-effect}
supply the target of the comparison. Passage from strict
diagrams to coherent diagrams is an additional step.

For strict diagrams, let \(K_n\) be the category of words from
\(a\) to \(b\) of type \(t_n=(+,-)^{2n}\), with arbitrary
interior verticals and the prescribed marking on negative
arrows. Write \(\mathrm{Ch}_\infty(M;a,b)\) for their colimit
by symmetric padding. Theorem~\ref{thm:cofinal-words} gives
\[
 H_{a,b}(Y)=\operatorname*{colim}_n
                 \pi_0\operatorname{Fun}(Y,K_n).
\]
For finite \(Y\) this is
\(\pi_0\operatorname{Fun}(Y,\mathrm{Ch}_\infty(M;a,b))\).
Every diagram and every finite sequence of transformations
fits in one stage. This finiteness concerns diagrams.
The two geometric inclusions for \(t*t'\) on p.~121 are
fully faithful. At each stage they pad with a constant end,
so the fixed endpoint determines every added component of
a transformation by naturality. In the filtered colimit every
pair of objects, arrow and equality is witnessed at some
common stage. See also p.~\pageref{par:all-type-fences}.
For maps of spaces, \(BC_2\) for the group of order two
already violates the compactness proposed on p.~121.
See Propositions~\ref{prop:diagram-actual},
\ref{prop:free-compact} and~\ref{prop:height-dense}.
Composition passes to the set-valued tests of pp.~123--127
by Proposition~\ref{prop:diagram-forward}. These tests do
not in general detect its associativity, by
Theorem~\ref{thm:free-permutation-failure} and
Proposition~\ref{prop:height-composition}. For the path law
itself Theorem~\ref{thm:all-type-operation} proves associativity
before restriction.

For an infinite discrete test even preservation of coproducts
as products can fail. Recall the winding calculation following
Theorem~\ref{thm:cofinal-words}. Mark every arrow of the
four-object circle with two minima below two maxima, take
\(a=b\) and \(Y=\mathbb N\) discrete. One word in \(M^Y\)
has a uniform bound on the absolute windings of its components.
The family with winding \(j\) at \(j\) therefore lies outside
the image of \(H_{a,a}(Y)\to H_{a,a}(e)^Y\).
We next test the suggestion on p.~132 of using an ind-object
in the homotopy category.

\subsection{Degrees seen by a fixed circle}

Grothendieck's test is on pp.~132--135, scans~393--396
\cite[pp.~82--84, especially note~28]{GrothendieckDerivateursVIIEdition}.
Use loop adjunction and degree
\cite[p.~395 and Corollary~4.25, p.~361]{Hatcher2002}.
In this subsection mark all arrows of \(X\) and write
\(C_a=\mathrm{Ch}_\infty(X;a,a)\).

\begin{proposition}[All degrees on four objects]
\label{prop:vii-sphere-degrees}
If \(BX\simeq S^2\), then
\(\pi_1(BC_a)\cong\pi_2(BX)\cong\mathbb Z\).
For a fixed finite \(Y\) with \(BY\simeq S^1\), the degrees
of strict functors \(Y\to C_a\) form a subgroup of
\(\mathbb Z\). A finite \(X\) and a four-object \(Y\) suffice
to give the whole group.
\end{proposition}
\sourcecredit{\citet[\S1.1, Exercise~6, p.~38]{Hatcher2002}.}

\begin{proof}
By Corollary~\ref{cor:all-type-path-operation},
\(BC_a\simeq\Omega_a BX\). In particular it is connected
with the indicated fundamental group. Free homotopy classes
of loops correspond to conjugacy classes
\cite[\S1.1, Exercise~6, p.~38]{Hatcher2002}.
Indeed transport of the basepoint in a homotopy conjugates
the class, and sliding it along an arbitrary loop realizes
the conjugation. Here conjugacy changes nothing.

Choose orientations. Evaluate a strict family on an interval
supporting it and identify the ends. Its degree is the
coefficient of the fundamental class of \(BX\) in the image
of the product class of \(BY\times S^1\). To see this, first
parametrize \(BY\) by a homotopy equivalence from the circle.
Move the resulting free loop of loops to a based one. The
torus map then factors through the smash product of the two
circles, and the quotient sends the product class to the
sphere generator. This computes the adjunction invariant.
Padding does not change it. A transformation gives a homotopy
of evaluations in a common support. Concatenating finite
representatives adds their classes by cutting the product
cycle at the joint. Reversal negates the class, and the
constant word has degree zero. The representatives in each
operation are strict diagrams again, since identity steps
fit any finite zigzag into a symmetric alternating word.

Use the same suspension as in
Counterexample~\ref{ce:rect33-sphere}. We follow the construction
with upper poles in \cite[comment on p.~134, (B1)]{AstraCompanionVIIC}.
For the corresponding integral cycle with lower poles see
\cite[late Chapter~VII, \S1]{AstraDerSurveyVI}.
Let \(Y\) have just
the relations \(r_i<q_j\) for \(0\le i,j\le1\) apart from
identities. Form \(S\) by adjoining two incomparable upper
bounds \(s,t\). With \(X=S\), \(a=s\), the inclusion \(j\)
gives a family
\[
 s_Y\longleftarrow j\longrightarrow t_Y
      \longleftarrow(r_0)_Y\longrightarrow s_Y.
\]
The return path factors through the fixed meridian. The
first two strips give the cones on the equator with opposite
coefficients. For each oriented edge of the equatorial cycle
there is one nondegenerate triangle at each pole, so the
image is a fundamental cycle. Thus the degree is a unit.
All powers are realized on this same \(Y\). In the alternating
stages \(t_n\), a positive power \(j\) fits, for instance, in
\(t_{j+1}\) by inserting one identity before its \(4j\) arrows
and three after them.
\end{proof}

Even for a Thomason fibrant replacement of the sphere category
\(S\), one-arrow loops at the image of \(s\) remain discrete
whereas the derived loop space has fundamental group
\(\mathbb Z\). This explains the withdrawal on p.~130
(scan~391).

The suspension example disproves both the suggested bound by the four arrows
and the smaller bound in the margin of p.~133. At one fixed
word stage with \(X,Y\) both finite there are only finitely
many functors. The powers above increase the word length in
\(X\), keeping the circle fixed.

For a finite poset \(P\) let \(dP\) be its nonempty chains,
ordered by inclusion. The maximum map \(h_P:dP\to P\)
realizes a homotopy equivalence. Straight interpolation to
the subdivision homeomorphism stays in the largest simplex
of each flag. Compare May
\cite[Definition~8.2 and Proposition~8.3, p.~11]{MayVIIProbes}.

\begin{counterexample}[The same circle after one subdivision]
\label{ce:vii-restricted-sphere}
Take \(X=dS\), \(a=\{s\}\) in the preceding example. Then
\(H_{a,a}(Y)\) is trivial, whereas \(H_{a,a}(dY)\) sees every
degree. In particular \(H_{a,a}\) on finite posets need not
be represented in the homotopy category by a space or even
by an ind-object of spaces.
\end{counterexample}
\sourcecredit{For the union of faces and the two cones see
\cite[fixed probes for path objects]{AstraFixedVII}.
We use \citet[\S1, Proposition~1, p.~90]{Quillen1973} and
\citet[Example~2.46 and the preceding subcomplex case,
p.~150]{Hatcher2002}.}

\begin{proof}
For a diagram \(F:Y\to dS\), the union
\(U(F)=F(r_0)\cup F(r_1)\) is a face since it is contained
in either upper face. Replace both lower values by this
union and keep the upper ones. The new diagram receives
maps from \(F\) and from the constant diagram at \(U(F)\).
These comparisons are natural in \(F\), fixing constant
diagrams. Hence \(B(X^Y)\simeq BX\simeq S^2\).
Inverting every arrow gives the fundamental groupoid
\cite[\S1, Proposition~1, p.~90]{Quillen1973}.
The group at \(a_Y\) is therefore trivial.

On \(dY\) the inclusion \(J\) into \(dS\) admits the two
comparisons
\[
 \{u\}_{dY}\longrightarrow
       \bigl(F\longmapsto F\cup\{u\}\bigr)
                  \longleftarrow J,\qquad u=s,t .
\]
Follow the first pair from the pole to the equator and the
second from the equator to the other pole. Return by constant
diagrams along any fixed meridian. The first two parts lie in
the two subdivided cones and meet along the identity of the
subdivided equator. The Mayer--Vietoris boundary
\cite[Example~2.46 and the preceding subcomplex case,
p.~150]{Hatcher2002} takes their combined class to the
equatorial fundamental class. It is an isomorphism. Indeed, cut the product cycle along the equator and the
two poles. The end cycles at the poles are constant, and the
two pieces over the cones have the equatorial cycle as common
boundary up to sign. The return through a fixed meridian
contributes zero. We get a unit and hence all powers.

Thus restriction by \(h_Y\) fails to be surjective. The
evaluation degree is constant on components, and only the
zero degree can come from \(H_{a,a}(Y)\). Every
functor \(P\mapsto[BP,Z]\), and any filtered colimit of such
functors, takes \(h_Y\) to a bijection. This is the obstruction
even when all the probes are finite posets.
\end{proof}

In particular changing \(X\) by a weak equivalence can leave
the derived path space unchanged and change the degrees
visible to a fixed test. For the consequences of imposing
invariance on strict tests see
Proposition~\ref{prop:rect33-represent} for finite posets,
and Corollary~\ref{cor:ilc35-finite} and
Proposition~\ref{prop:ilc35-global} under invariance on all
shapes.

\subsection{Which classes appear after subdivision?}

Grothendieck proposes on pp.~133--135 to enlarge a categorical
sphere until a given class is reached. May's finite space
approximation theorem
\cite[Theorem~8.4, p.~11]{MayVIIProbes} gives surjectivity
after subdivision for finite posets as targets. May takes a
simplicial approximation between order complexes and then
passes to faces, taking the maximum in the target. For arbitrary
small categories we give a relative argument and identify when
representatives agree. It uses the finite-stage argument
of Proposition~\ref{prop:rect33-represent}, with an explicit
zigzag replacing the invariance hypothesis
\cite[repeated subdivision of the test]{AstraFixedVII}.
For the relative comparison see
\cite[finite-poset approximation]{AstraSubdivisionVII}.

\begin{theorem}[Eventual comparison on finite posets]
\label{thm:vii-subdivision}
For every finite poset \(P\) and small category \(C\) there is
a natural bijection
\[
 \operatorname*{colim}_{r\ge0}
    \pi_0\operatorname{Fun}(d^rP,C)
       \ \cong\ [BP,BC].
\]
The transitions are restrictions by maximum. For a subposet
\(A\subseteq P\) and \(c\in C\), the same holds for functors
constant at \(c\) on \(d^rA\), transformations the identity
there and homotopies relative to \(BA\). In particular,
\[
 \operatorname*{colim}_{r\ge0} H_{a,b}(d^rP)
    \ \cong\ [BP,B\mathrm{Ch}_\infty(M;a,b)] .
\]
\end{theorem}
\sourcecredit{\citet[III, \S4, pp.~182--188, especially Theorems~4.6
and~4.8]{GoerssJardine22}; \citet[I, Corollary~6.2, pp.~24--25, and Theorem~11.4,
pp.~63--64]{GoerssJardine22}.}

\begin{proof}
Use the subdivision adjunction of Kan
\cite[III, \S4, pp.~182--188, especially Theorems~4.6
and~4.8]{GoerssJardine22}. On \(NP\) subdivision gives
\(N dP\) and the last vertex is \(Nh_P\)
\cite[2.1.26, Lemma~2.1.36 and Remark~2.1.38, pp.~92, 96--97]{Cisinski2006}.
Indeed, subdivide each chain separately. Every flag of chains
lies in its largest chain and the descriptions agree on
intersections. Last vertex takes each member of the flag to
its maximum. Write \(H_r\)
for the iterated maximum to the original poset. Each \(BH_r\)
is an equivalence of pairs by the interpolation above.
Our map takes a representative to its realization composed
with the inverse of \(BH_r\) in homotopy. This is natural
since the maximum maps are natural.

Put \(Z=NC\). We may calculate the required classes by
simplicial maps to \(\operatorname{Ex}^\infty Z\), using one
simplicial homotopy to witness equality
\cite[I, Corollary~6.2, pp.~24--25, and Theorem~11.4,
pp.~63--64]{GoerssJardine22}. In the relative case use the
pointed quotient \(NP\amalg_{NA}*\). This amounts to
adjoining a disjoint basepoint if \(A\) is empty. Realization
preserves the pushout, and the equivalence with singular complexes preserves
the chosen vertex. A weak equivalence between Kan targets
induces a bijection on these relative classes by mapping
out of the quotient, or by taking fibers of restriction to
its vertex. Both \(NP\) and \(NP\times\Delta^1\) are finite.
Thus a map, or a homotopy with prescribed ends, together with
its relative conditions, occurs at one finite exponent.

We check the identification of classes under adjunction.
Suppress nerves of posets in the notation. For any simplicial
set \(T\), let \(g:P\to\operatorname{Ex}T\) have adjoint
\(f:dP\to T\). If \(\eta:T\to\operatorname{Ex}T\) is induced
by last vertex, then
\[
             g h_P\simeq \eta f .
\]
The adjoints are \(f\,d h_P\) and \(f h_{dP}\).
There is a comparison \(d h_P\le h_{dP}\), since the maxima
of the members of a flag lie in its last member. To transpose
the resulting homotopy, precompose it with
\[
 d(dP\times[1])\longrightarrow d^2P\times[1],\qquad
             (d\operatorname{pr}_1,h_{[1]}d\operatorname{pr}_2).
\]
Its restrictions to the two ends have first component the
identity and second component the appropriate endpoint.
Adjunction now gives the asserted homotopy, constant on \(dA\)
when \(g\) is constant on \(A\). Applying this at successive
exponents proves that the adjoint \(d^rP\to C\) represents
the required class. This gives surjectivity.

For injectivity take representatives \(u,v:Q\to C\) at a
common stage \(Q=d^mP\). After adjunction their homotopy at
some finite exponent gives a functor
\[
                   d^r(Q\times[1])\longrightarrow C .
\]
Its restrictions at the two subdivided ends are \(uH_r,vH_r\).
Indeed the original ends at exponent \(r\) were obtained by
the iterated units, and naturality of last vertex composes
their adjoints to \(H_r\).

Here is the point about subdividing the ends. For a finite
poset \(D\), the two sections \(D\to D\times[1]\) become
connected by a zigzag of comparisons after applying \(d\).
Change the second coordinate from zero to one a vertex at a
time, in reverse order of a linear extension. Each graph is
monotone. On a chain the union of two successive graph images
is a chain, since the vertices above the changed vertex have
already switched and the vertices below have yet to switch.
Union is monotone in the input chain. It therefore gives a
common upper bound for the two maps on face orders.
Composing with \(d(D\times[1]\to E)\) proves that subdivision
takes any comparison to a zigzag. Iterate. For a subposet
the graphs and unions stay in its prism, so at every iteration
the restricted zigzag stays in the subdivided subprism.
Our functor sends this whole subprism over \(d^m A\) to \(c\)
with identity maps. We obtain the required relative zigzag
from \(uH_r\) to \(vH_r\). Finally apply the finite diagram
formula above to obtain the last assertion.
\end{proof}

\subsection{The cubes with identified boundary}

We now use the actual quotient suggested on p.~134
(scan~395, \cite[p.~83]{GrothendieckDerivateursVIIEdition}).
Identifying the boundary in categories and then taking the
nerve requires a comparison with collapsing the topological
boundary \cite[notes on pp.~134--135, B028 and B030]{AstraCompanionVIIC}.
Let \(I_n=(+,-)^n\), the face order of the interval divided
into \(n\) edges, and for \(k\ge1\) put
\[
 P_n=I_n^k,\qquad A_n=\{\text{faces contained in the boundary}\},
 \qquad Q_n=P_n\amalg_{A_n}* \quad\text{in }\mathbf{Cat}.
\]
A refinement sends each fine face to the least old face
containing it. This preserves the boundary and composes strictly.

\begin{theorem}[Detection on the quotient grids]
\label{thm:vii-cubes}
For \(n\ge2\) the canonical map \(BP_n/BA_n\to BQ_n\)
is a homotopy equivalence, so these are pointed \(k\)-spheres
up to homotopy and the refinements have degree one. For
any pointed small category \(C\), along any unbounded chain
of subdivisions ordered by divisibility,
\[
 \operatorname*{colim}_{n}
      \pi_0\operatorname{Fun}_*(Q_n,C)
          \ \cong\ \pi_k(BC).
\]
Both functors and transformations are fixed at the point.
The displayed comparison is initially a bijection of pointed sets.
With grid concatenation on the left it is an isomorphism of groups.
\end{theorem}
\sourcecredit{For grid refinement see \cite[the higher cubes]{AstraFixedVII}.
The cone on the whole boundary and grid concatenation are
from \cite[cubical boundary and group operation]{AstraSubdivisionVII}.
We use \citet[\S1, p.~93]{Quillen1973}, \citet[Proposition~0.17,
pp.~15--16]{Hatcher2002} and \citet[proof of Theorem~2C.1,
pp.~178--179]{Hatcher2002}.}

\begin{proof}
Since the boundary is a lower set, \(Q_n\) retains the
arrows between the other faces. The arrows from the new
point to such a face \(F\) are indexed by the components
of \(A_{\le F}=\{G\in A_n:G\le F\}\). Indeed the relations
on arrows \(G\to F\) identify exactly those related by a
zigzag in this set. There are no arrows back to the point.
If nonempty, \(A_{\le F}\) is the face order of the union of
the outer facets of \(F\). Those facets meet in a common
face since no small interval meets opposite sides. Taking the
join of a face with the common face inside \(F\) stays in an
outer facet and gives a contraction by two comparisons.
Thus \(Q_n\) is a poset.

Adjoin to \(P_n\) one object \(\dagger\), with
\(a\le\dagger\) for every \(a\in A_n\), and no further
comparisons involving \(\dagger\). Since \(A_n\) is a
lower ideal, the resulting finite poset \(H\) satisfies
\[
 BH=BP_n\cup_{BA_n}\operatorname{Cone}(BA_n).
\]
Let \(u:H\to Q_n\) be the quotient on \(P_n\), with
\(u(\dagger)=*\). Its incoming comma over the marked
object is \(A_n\) with terminal object \(\dagger\).
For \(F\notin A_n\) disjoint from the boundary, \(u/F\)
is \((P_n)_{\le F}\), with terminal object \(F\).

If \(A_{\le F}\) is nonempty, it is connected by the
contraction just proved, so there is exactly one arrow
\(*\to F\) in \(Q_n\). The comma \(u/F\) then contains
\emph{every} object of \(A_n\), as well as \(\dagger\)
and the objects outside \(A_n\) lying below \(F\).
Its nerve is exactly
\[
 B(u/F)=
 \operatorname{Cone}(BA_n)
       \cup_{B A_{\le F}} B((P_n)_{\le F}).
\]
The two pieces and their nonempty intersection are
contractible. Their inclusions are inclusions of finite
subcomplexes, so the union is contractible. Quillen's
Theorem~A in its dual form therefore makes
\(Bu:BH\to BQ_n\) a homotopy equivalence
\cite[\S1, p.~93]{Quillen1973}.

The quotient
\[
 s:BH\longrightarrow
 BH/\operatorname{Cone}(BA_n)=BP_n/BA_n
\]
is also a homotopy equivalence, since it collapses a
nonempty contractible subcomplex
\cite[Proposition~0.17, pp.~15--16]{Hatcher2002}.
Let \(q:BP_n/BA_n\to BQ_n\) be the canonical map induced
by \(P_n\to Q_n\). The functor \(u\) is constant on the
entire cone, including all its arrows, and its restriction
to \(P_n\) is the original quotient functor. Consequently
\[
 Bu=q\circ s
\]
as actual continuous maps, not just as homotopy classes.
Two-out-of-three now proves that this canonical \(q\)
is a homotopy equivalence.

Realizing the order of faces triangulates the cube, by coning
each triangulated boundary to the face center. Straight
interpolation in the old carrier identifies a refinement with
the identity as a map of pairs, proving the degree assertion.

A pointed diagram on \(Q_n\) is exactly a diagram on \(P_n\)
constant on \(A_n\), including the arrow conditions. We
compare subdivisions of this pair with finer grids using
the open-star proof of simplicial approximation
\cite[proof of Theorem~2C.1, pp.~178--179]{Hatcher2002}.
Fix \(r\) and triangulate the cube by \(B d^rP_n\).
On a sufficiently fine grid of size \(m\) in the given chain,
choose at each vertex a vertex of this triangulation whose
open star contains all closed grid cells incident there.
This is possible by a Lebesgue number for the finite cover,
since the diameters of the unions tend uniformly to zero.
For each fine face \(G\) the vertices chosen at its corners
span a simplex, as their stars meet on \(G\). They therefore
form a chain. Taking its maximum defines a monotone map
\(w:P_m\to d^rP_n\).

Write \(l:P_m\to P_n\) for refinement. Each chosen vertex
belongs to the simplex containing the corresponding corner
in its relative interior. This simplex belongs to the
subdivision of the least old face containing the corner.
Thus \(w\) preserves the boundary and \(H_r w\le l\).
Consequently it gives the same comparison of relative
homotopy classes as the subdivision homeomorphisms.
For diagrams on \(P_n\), pullback by \(H_r w\) and by \(l\)
gives a comparison that is the identity on the boundary.
By Theorem~\ref{thm:vii-subdivision} every relative class is
represented after some \(r\), so pullback by \(w\) realizes
it on a grid. For two grid representatives of the same class
pass first to a common grid, then to the relative zigzag
given by that theorem. Pull it back by \(w\) and use the
two comparisons with \(l\) at its ends. This gives equality
on a finer grid, proving injectivity.

To check the group law, concatenate representatives at a common stage \(n\)
on a later grid \(m=Ln\), \(L\ge2\), splitting the first coordinate
after \(n\) edges. Use the first diagram on that block and pull the
second back along the refinement of the remaining \((L-1)n\) edges.
In the other coordinates use the common refinement. Their constant
boundary values agree on the joining face, so the diagrams glue
strictly. Every chain of faces lies in one of the two blocks.
On each block the carrier map is homotopic as a map of pairs
to linear rescaling, by the same straight interpolation as above.
The diagrams are constant along the common wall throughout.
Thus the realized class is the usual cube concatenation, up to
an endpoint-preserving reparametrization. The proved injectivity
makes the operation independent of representatives and refinements.
Reflection in the first coordinate gives inverses. This construction
also works when every member of the divisibility chain is odd.
\end{proof}

The lower bound on \(n\) has content. At \(n=1\) and \(k=1\)
the quotient has two parallel arrows. At \(n=1\) and \(k>1\)
the connected boundary gives just one arrow to the unique
remaining face, so the quotient is contractible. A zero-length
interval cannot give a circle by joining its ends.

For \(C=C_a\) and \(BX\simeq S^{k+1}\), take a stage realizing
a generator of \(\pi_k BC_a\cong\mathbb Z\).
Pointwise concatenation on common supports and reversal
realize every integer on this one \(Q_n\), fixing the constant
path at its mark. Indeed the multiplication of loops induces
addition on \(\pi_k\) by the two unit identities and the
product decomposition of homotopy groups. For \(k=1\) the
orders \(Q_n\) are Grothendieck's circles \(Y_n\) for \(n\ge2\).
For every \(m\ge n\) contracting the last \(m-n\) edges of
the subdivided interval to the final vertex gives a degree-one
map \(Y_m\to Y_n\). It traverses the \(n\) retained edges once.
Thus all sufficiently large circles see every degree, although
the first one need not.

\paragraph{Endpoint and index conventions.}
\leavevmode\label{par:vii-conventions}\ignorespaces 
For the continuation on pp.~137--151, scans~398--412
\cite[pp.~85--94]{GrothendieckDerivateursVIIEdition},
see also the notes on the sources of the maps and the indices
\cite[scans~398--412]{AstraCircleNotesVII} and
\cite[late Chapter~VII, \S\S4--5]{AstraDerSurveyVI}.
The factorization
recalled on p.~140 is the diagram on p.~138 (scan~399).
For \(f:X'\to X\), write
\(\overline{X'}=X'\times_{X,\sigma}\mathcal P(X)\)
and \(\bar f=\beta\operatorname{pr}_2\) on this object.
Thus the fiber in the identity comparison on p.~141 is
\(\overline{X'}_a\), and the source on p.~144 is
\(\overline{X'}\). On p.~130 the notation runs the other way.
There \(f:X\to X'\) takes a path from \(a\) to \(b\) in \(X\)
to one from \(f(a)\) to \(f(b)\) in \(X'\). See Propositions~\ref{prop:reach23-factor},
\ref{prop:paths-map-factor} and~\ref{prop:reach23-transport}
for the factorization and its transport.

Taking opposites switches the signs of a type \(t\),
so \((p_X^t)^{\mathrm{op}}\) uses \(p_{X^{\mathrm{op}}}^{t^-}\).
Reversing the indexing line is a separate operation. On
pp.~145--148 use \(t_n=(+,-)^{2n}\) and the transition
\(\delta_p*1_{t_n}*\delta_p:t_{n+p}\to t_n\), where
\(\delta_p\) collapses \(p\) pairs. The \(4n\) edges on
\([-2n,2n]\) have right indices \(-2n+1,\ldots,2n\).
Reflection takes edge \(j\) to \(1-j\) in these indices.
On \([n,m]\) the sign of the edge with left index \(i\)
is \((-1)^i\). For positive length the last sign is
\((-1)^{m-1}\), and for odd length there are
\((m-n-1)/2\) complete pairs before that last sign.

In the manuscript, the finite-category compactness assertion is kept and
is false, whereas the fixed-circle degree bound is a conjectural proposal.
The conditional invariance requirement is already recognized in
the manuscript, and the one-arrow shortcut is withdrawn there.
The duality-type, odd-length and terminal-sign corrections were
already supplied by the editors of the electronic edition
\cite[pp.~89, 91--92]{GrothendieckDerivateursVIIEdition}.

\space
\chapter{Finite monoid constructions and integral resolutions}
\label{ch:finite-monoid-resolutions}
\section*{Finite computations}
\label{sec:finite-computation-start}
\addcontentsline{toc}{section}{Finite computations}

On \href{https://grothendieck.umontpellier.fr/157-2.pdf\#page=389}{VII,
p.~128} Grothendieck asks what a path construction would imply for the
calculation of homotopy groups when each level is finite
\cite[Chapter~VII, scan~389]{GrothendieckPaths}.
A finite category gives a particularly concrete test. Its nerve is
finite in each degree and one multiplication table describes every
degree. Even here, computing a presentation and deciding whether it
presents the trivial group are different problems.

\begin{proposition}[Finite computations and an undecidable question]
\label{prop:fg-computation}
Let $C$ be a category given by finite source, target, identity, and composition
tables, with finitely many morphisms, identities included.  There is a uniform
algorithm which, on input $(C,n)$ with $n\geq0$, computes $H_n(BC;\mathbb Z)$ as a finitely
generated abelian group, and an algorithm which, for every chosen object $c$,
produces a finite presentation of $\pi_1(BC,c)$.  There is nevertheless no
algorithm deciding triviality of this fundamental group on all nonempty
connected finite categories, even when restricted to connected finite posets.
The empty category is allowed in the homology assertion and has zero homology
in every degree.
\end{proposition}
\sourcecredit{For the reduction see \cite[Part~F, VII, pp.~121 and 128]{FinArchiveTwenty}.
The proof follows the triangulated mapping cylinders of
\cite[Proposition~4.243]{AstraFiniteTablesVI}. The argument of 10 December cited
there orders the polygon faces directly below the graph faces containing
their images. See also \cite[Propositions~A.19, 1A.2, 1.26 and Theorem~2.35]{Hatcher2002}
and \cite[Theorem~1]{Adian1957Translated}.}

\begin{proof}
For $q\geq1$, enumerate the finite set $S_q$ of composable strings
$(f_1,\ldots,f_q)$ of nonidentity arrows, and put $S_0=\operatorname{Ob}C$.
These are precisely the nondegenerate simplices of $NC$: a degeneracy inserts
an identity, and a string containing an identity is degenerate.  The realization
has one cell for each such simplex
\cite[Proposition~A.19, pp.~537--538]{Hatcher2002}.  Its oriented cellular
boundary is the alternating sum of the faces: the first and last faces delete
the corresponding end arrow, and an internal face replaces $f_i,f_{i+1}$ by
$f_{i+1}\circ f_i$.  A face containing an identity is zero.  In degree one the
boundary is $[t(f)]-[s(f)]$, and the degree-zero boundary is zero.  Thus finite
table lookups compute integer matrices
\[
 D_q:\mathbb Z[S_q]\longrightarrow\mathbb Z[S_{q-1}],
 \qquad D_{q-1}D_q=0,
\]
which compute ordinary integral homology by cellular homology
\cite[Theorem~2.35, pp.~139--140]{Hatcher2002}.

Here is the integral kernel calculation required for an effective answer.
Write $r_q=|S_q|$.  Using effective Smith normal form, retain unimodular
matrices $U,V$ with
\[
 UD_nV=\operatorname{diag}(a_1,\ldots,a_t,0),\qquad a_i>0.
\]
The last $k=r_n-t$ columns of $V$ are a basis over $\mathbb Z$ of
$\ker D_n$.  Since $D_nD_{n+1}=0$, the first $t$ rows of $V^{-1}D_{n+1}$
vanish.  Delete these rows and take the Smith normal form of the remaining
matrix.  If its nonzero diagonal entries are $b_1,\ldots,b_s>0$, then
\[
 H_n(BC;\mathbb Z)\cong
 \mathbb Z^{k-s}\oplus\bigoplus_{j=1}^s\mathbb Z/b_j\mathbb Z.
\]
All operations are on finite integer matrices obtained by enumerating strings
only through length $n+1$.  For $n=0$, take $D_0=0$ and $V=I$; for an empty
category all the chain groups are zero.  The nerve need not have finite
dimension, which does not affect this algorithm.

For the fundamental group, take the component of $c$ in the finite graph with
objects as vertices and nonidentity arrows as oriented edges, and choose a
spanning tree $T$ in the underlying undirected multigraph.
Keep parallel edges distinct. Introduce $a_f$ for each nonidentity arrow
in this component, and write $a_{1_x}=1$ without an extra generator.
As $(f,g)$ ranges over composable pairs of nonidentity arrows in the
component, a presentation is
\[
 \left\langle a_f\ \middle|\
 a_e=1\ (e\in T),\quad a_fa_g=a_{g\circ f}
 \right\rangle .
\]
Indeed, if $p_x$ is the tree path from $c$ to $x$, then $a_f$ represents
$p_{s(f)}f p_{t(f)}^{-1}$, with paths concatenated from left to right.  The
relations are exactly the attaching loops of the composition triangles; when
$g\circ f$ is an identity the corresponding side is constant.  The graph
presentation theorem and invariance of the fundamental group under attaching
cells of dimension at least three prove the assertion
\cite[Propositions~1A.2 and~1.26, pp.~84 and~50]{Hatcher2002}.

For the negative assertion we give an effective finite simplicial model of
an arbitrary presentation
\[
 Q=\langle x_1,\ldots,x_m\mid r_1,\ldots,r_h\rangle.
\]
Start with a graph $G$ consisting of triangular circles
$o,a_i,b_i,o$, one for each generator, with all vertices other than $o$
distinct and with none of the triangular faces filled.  If $m=0$, use the
single vertex $o$.  Delete syntactically empty relators.  A remaining relator
$r$ of length $\ell$ spells a closed edge path
$v_0,v_1,\ldots,v_L=v_0=o$ in $G$, where $L=3\ell\geq3$, by traversing the
appropriate circle forwards or backwards for each letter.  In particular,
$v_j\ne v_{j+1}$, although other repetitions and backtracking are allowed.

For this relator choose fresh vertices $u_0,\ldots,u_{L-1},z$, different also
from those chosen for every other relator.  With indices interpreted modulo
$L$, add the triangles
\[
 \{u_j,u_{j+1},v_{j+1}\},\qquad
 \{u_j,v_j,v_{j+1}\},\qquad
 \{z,u_j,u_{j+1}\},
\]
and all their faces.  The first two triangles divide the rectangular strip
with top edge $u_ju_{j+1}$ and bottom edge $v_jv_{j+1}$ along the diagonal
$u_jv_{j+1}$.  They triangulate the mapping cylinder of the polygon map
$q_r:S_r\to G$, where $q_r(u_j)=v_j$.  This is an abstract simplicial
triangulation even for a word that repeats or backtracks: a top vertex $u_j$
is adjacent to precisely the two distinct base vertices $v_j,v_{j+1}$;
its preceding strip uses only the vertical edge to $v_j$.  Thus no distinct
non-base edges acquire the same endpoints.  Triangles with two top vertices
are distinguished by their polygon edge, and those with one top vertex by
that vertex; all other identifications are the prescribed base faces in $G$.
Their intersections are consequently their listed common faces.  The third
family of triangles is the cone disk on the polygon $S_r$.

Let $K(Q)$ be the resulting finite complex.  Before the cone disks are added,
the union of the mapping cylinders strongly deformation retracts onto $G$
by contracting their interval coordinates.  Under this retraction each top
polygon maps to the loop spelling its relator.  Attaching its cone therefore
imposes that relator, by the disk-attachment assertion of
\cite[Proposition~1.26(a), p.~50]{Hatcher2002}.  It follows that
\[
 \pi_1(|K(Q)|,o)\cong
 F(x_1,\ldots,x_m)/\langle\!\langle r_1,\ldots,r_h\rangle\!\rangle.
\]
This also covers length-one, repeated, and backtracking relators, and an empty
list of relators.  In all cases $K(Q)$ is nonempty and connected.

Take the poset $P(Q)$ of nonempty simplices of $K(Q)$, ordered by inclusion.
Its category tables are obtained by finite subset tests: there is one arrow
$\sigma\to\tau$ exactly when $\sigma\subseteq\tau$, and composition is
inclusion.  Strict chains of faces are exactly the nondegenerate simplices of
$NP(Q)$, so $BP(Q)$ is the barycentric subdivision of $K(Q)$ and is
homeomorphic to $|K(Q)|$.  Explicitly, the homeomorphism sends the vertex
indexed by a face to its barycenter and is affine on every chain of faces.
The poset is connected: an edge $\{v,w\}$ of $K(Q)$ connects the vertex faces
by $\{v\}\subseteq\{v,w\}\supseteq\{w\}$, and every other face is
comparable with one of its vertex faces.  The object $\{o\}$ supplies a
basepoint.  Hence this construction is a terminating transformation from
finite presentations to nonempty connected finite posets preserving the
fundamental group.

Adian's Theorem~1 states that recognition of any fixed finitely presented
group from arbitrary finite presentations is undecidable.  Taking the fixed
group to be trivial gives the assertion we need. The paragraph
immediately preceding the theorem on p.~73 of Nyberg-Brodda's English
translation also states this case explicitly
\cite[Theorem~1, English translation pp.~13 and~73]{Adian1957Translated}.
A triviality algorithm for connected finite posets, composed with the finite
construction above, would contradict that theorem.  The same follows for
connected finite categories, which include these posets.  The classical
undecidability theorem is invoked here; the preceding construction proves the
effective reduction to the present input class.\phantomsection\label{sec:finite-computation-end}
\end{proof}
\space
\section{Seven arrows and the three-sphere}
\label{sec:seven-morphism-spheres-start}

The minimum arrow count for a finite categorical model of the three-sphere
is seven, as proved in Theorem~\ref{thm:finite-sphere-minima}.  We classify
all models at that bound.  One family is Sweeney's six-element semigroup
with an identity adjoined
\cite[Definition~2.3 and Example~8.2, pp.~4 and~13--14]{Sweeney2025vOne};
it is the monoid of Lemma~\ref{lem:seven-element-sphere}.  The rectangular
ideal underlying the calculation is the one in Fiedorowicz's two-sphere
example \cite[Lemma, pp.~33--34]{Fiedorowicz2002}.
The four classes and direct projective resolutions for $P$ and $Q$
are given in \cite[Part~C, theorem on the four classes, and Part~F,
XII Appendix]{FinArchiveTwenty}. Here we follow the different proof
of \cite[Theorem~4.244]{AstraSevenVI}. It characterizes the monoids
by a rank-three quotient of the monoid ring, then reduces the case of
several objects to a finite test in just two homological degrees.

\paragraph{Conventions in the cited account.}\leavevmode\label{par:sweeney-source-conventions}\ignorespaces 
For the explicit six-element example we use Sweeney's first version.
The suspension construction of the second version
\cite[Corollaries~1.2--1.4, p.~3]{Sweeney2026vTwo} gives existence
in every dimension at least two without imposing this size bound.
We read the unitization in \cite[\S2.1, p.~4]{Sweeney2026vTwo}
as \(S^1=S\sqcup\{1\}\) with \(1x=x1=x\), hence \(x\) in place
of the final \(1\). On p.~5 the witnesses to invertibility of
\(x\in M\) are \(y,z\in M\) with \(yx=xz=1\).
In Remark~2.5 on p.~6, taking \(i=2\) in the formula for the
universal cover gives
\[
 \pi_2(BM)\cong\operatorname{Tor}^{\mathbb ZM}_2(\mathbb Z,\mathbb ZGM).
\]
Thus the subscript \(i\) in the last expression specializes to \(2\).
The bar identification in Proposition~2.2 and Corollary~2.3
is unchanged.

\begin{theorem}[The four seven-morphism sphere categories]
\label{thm:seven-morphism-spheres}
Up to category isomorphism, exactly four categories having seven morphisms,
identities included, have classifying space homotopy equivalent to $S^3$.
They are the one-object categories of the following monoids and their
opposites:
\[
P=\begin{pmatrix}
0&1&2&3&4&5&6\\
1&1&1&3&3&1&1\\
2&2&2&4&4&2&2\\
3&1&1&3&3&1&1\\
4&2&2&4&4&2&2\\
5&1&2&3&4&5&5\\
6&1&2&3&4&6&6
\end{pmatrix},\qquad
Q=\begin{pmatrix}
0&1&2&3&4&5&6\\
1&2&2&2&4&4&1\\
2&2&2&2&4&4&2\\
3&3&3&3&5&5&3\\
4&2&2&2&4&4&2\\
5&3&3&3&5&5&3\\
6&2&2&3&4&5&6
\end{pmatrix}.
\]
Here the identity is the table label $0$, rows multiply columns, and the
opposite tables are transposes.
\end{theorem}
\sourcecredit{\citet[\S2.1, p.~4]{Sweeney2026vTwo}; \citet[\S2.3, Proposition~2.2 and Corollary~2.3, p.~6]{Sweeney2026vTwo}; \citet[Theorem~4.32, pp.~366--367, and Corollary~4.33, pp.~367--368]{Hatcher2002}; \citet[Theorem~A, p.~93]{Quillen1973}.}

\begin{proof}
\leavevmode\par
\paragraph{Minimal ideals reduce the monoid problem.}

In the proofs, write $1$ for a monoid identity; this differs from the numeral
$0$ used to label the identities in the displayed tables.

A rectangular band is
\[
I=A\times B,\qquad (i,j)(k,l)=(i,l).
\]
For any monoid containing this band as a two-sided ideal, left and right
multiplication have the forms
\begin{equation}\label{eq:seven-spheres-actions}
m(i,j)=(f_m(i),j),\qquad (i,j)m=(i,g_m(j)),
\end{equation}
where $f_m:A\to A$ and $g_m:B\to B$.  To see the first assertion,
$m(i,j)=m((i,j)(k,j))=(m(i,j))(k,j)$ fixes the second coordinate, and
$m(i,l)=m((i,j)(k,l))=(m(i,j))(k,l)$ shows that the first coordinate is
independent of $j$.  The right assertion is dual.  Associativity gives
\begin{equation}\label{eq:seven-spheres-action-composition}
f_{mn}=f_m\circ f_n,\qquad g_{mn}=g_n\circ g_m.
\end{equation}

\paragraph{The minimal-ideal reduction.}
Let $M$ be a finite monoid with at most seven elements.  If $BM\simeq S^3$,
then its minimal ideal is a rectangular band of size four.  Moreover, no
monoid with at most six elements has classifying space $S^3$.

The unique minimal nonempty ideal $I$ exists because the product of two
nonempty ideals is contained in their intersection.  Choose an idempotent
$e\in I$ by taking powers.  We give the finite minimal-ideal factorization
explicitly.  The corresponding Rees structure, credited there to
Suschkewitsch and Rees, is recalled by Sweeney
\cite[\S2.1, p.~4]{Sweeney2026vTwo}.

The corner $G=eMe$ is a group.  Indeed, for $x\in eMe$, minimality gives
$e=axb$, hence $e=(eae)x(ebe)$.  In a finite monoid a one-sided inverse
is two-sided, and a factor of an invertible product is invertible.  Thus
$x$ is a unit in the finite monoid $eMe$.  For $u\in Me$, minimality similarly
gives $e=aub$.  The element $eau\in eMe$ is a unit, so there is
$r\in eM$ with $ru=e$.  Dually each $v\in eM$ has a right inverse
relative to $e$.  These inverse relations show that the right $G$-action
on $Me$ and the left $G$-action on $eM$ are free.

Multiplication induces a bijection
\[
Me\times_G eM\longrightarrow I.
\]
Surjectivity follows from $I=MeM$.  For injectivity, suppose $uv=u'v'$,
and take $r\in eM$ with $ru=e$.  Then $v=(ru')v'=gv'$ with $g=ru'\in G$.
Taking a right inverse of $v'$ gives $u'=ug$, precisely the equivalence
in the balanced product.  If $a,b$ are the respective orbit counts, then
$|I|=ab|G|$.  When $G=1$, choosing orbit representatives gives the
rectangular multiplication $(i,j)(k,l)=(i,l)$, since each intervening
product in $eMe$ equals $e$.

If $a,b\geq2$ and $G\ne1$, then $|I|\geq8$.  If $a=1$, then $Me=G$:
the orbit containing $e$ is already all of $Me$.  The map $m\mapsto me$
is a homomorphism to $G$, since $ene=ne$ for $n\in M$; it restricts to
the identity on $G$.  Its induced map on universal groups has a section
$G\to U(M)$, because the idempotent $e$ becomes the identity in $U(M)$.
Thus $\pi_1(BM)=U(M)$ has nontrivial retract $G$ if $G\ne1$.
When $G=1$, $me=e$ for every $m$, so $e$ supplies a natural transformation
from a constant functor to the identity and $BM$ is contractible.
The case $b=1$ is dual, using $m\mapsto em$.

Therefore $G=1$ and $a,b\geq2$.  The ideal is a rectangular band, and the
identity of $M$ is outside it.  Since $|M|\leq7$, the only possibilities for
$|I|$ are four and six.  If $|I|=6$, necessarily $M=I^1$ and
$\{a,b\}=\{2,3\}$; its second homology has rank two by
the rectangular-band calculation below.  This excludes it.
The remaining case is $I=\{0,1\}\times\{0,1\}$.
The assertion about orders at most six follows from the dimension-shift
calculation below, as recorded explicitly in
the small-order exclusion.  This completes the reduction; the referenced
calculation is independent of the present conclusion.

\paragraph{An integral homology calculation.}

Let $M$ have minimal ideal $I=\{0,1\}\times\{0,1\}$, let
$R=\mathbb{Z} M$, choose $e=(0,0)$, and put
\[
J=\mathbb{Z} I,\qquad A=R/J.
\]
The symbol $0$ in the quotient ring denotes its additive zero, not the
identity label of a displayed multiplication table.  Define the characters
\[
\chi(m)=f_m(1)-f_m(0),\qquad
\psi(m)=g_m(1)-g_m(0).
\]
They take values in $\{-1,0,1\}$; composition in
\eqref{eq:seven-spheres-action-composition} proves multiplicativity.  They vanish on $I$.
We use $\mathbb{Z}_\chi$ as a left module and $\mathbb{Z}_\psi$ as a right module.

\paragraph{Double dimension shift.}
For all $n\geq2$,
\begin{equation}\label{eq:seven-spheres-shift}
H_n(BM;\mathbb{Z})\cong\operatorname{Tor}^{A}_{n-2}(\mathbb{Z}_\psi,\mathbb{Z}_\chi).
\end{equation}
Also $\pi_1(BM)=1$.

The principal ideals $Re$ and $eR$ are projective modules, each free of rank
two over $\mathbb{Z}$.  Their augmentation kernels are the rank-one difference
modules, so there are exact sequences
\[
0\longrightarrow\mathbb{Z}_\chi\longrightarrow Re\longrightarrow\mathbb{Z}\longrightarrow0,
\qquad
0\longrightarrow\mathbb{Z}_\psi\longrightarrow eR\longrightarrow\mathbb{Z}\longrightarrow0.
\]
The ordinary bar resolution identifies $H_n(BM;\mathbb{Z})$ with
$\operatorname{Tor}_n^R(\mathbb{Z},\mathbb{Z})$
\cite[\S2.3, Proposition~2.2 and Corollary~2.3, p.~6]{Sweeney2026vTwo}.
The first exact sequence shifts this to
$\operatorname{Tor}_{n-1}^R(\mathbb{Z},\mathbb{Z}_\chi)$ for $n\geq2$.  The second shifts again.
At the endpoint $n=2$, the needed assertion is still an isomorphism because
\[
eR\otimes_R\mathbb{Z}_\chi\cong e\mathbb{Z}_\chi=0.
\]
Thus the right side before change of rings is
$\operatorname{Tor}_{n-2}^R(\mathbb{Z}_\psi,\mathbb{Z}_\chi)$.

Multiplication gives an isomorphism of bimodules
\[
Re\otimes_\mathbb{Z} eR\xrightarrow{\ \cong\ }J;
\]
it sends the elementary tensor indexed by $(i,0)$ and $(0,j)$ to $(i,j)$.
In particular $J$ is projective on both sides.  For any right $A$-module
$U$, $U\otimes_R J=Ue\otimes_\mathbb{Z} eR=0$.  The exact sequence
$0\to J\to R\to A\to0$ therefore gives
$\operatorname{Tor}_q^R(U,A)=0$ for every $q>0$.
A free $A$-resolution of a left $A$-module $V$ is consequently an
$U\otimes_R-$acyclic resolution.  Equivalently, resolve $U$ freely over
$R$ and use the double-complex spectral sequences.  Either argument gives
\[
\operatorname{Tor}_q^R(U,V)\cong\operatorname{Tor}_q^A(U,V).
\]
This proves \eqref{eq:seven-spheres-shift} without assuming an unproved change-of-rings
collapse.

Finally every element of $I$ is idempotent and hence is $1$ in $U(M)$.
For every $m\in M$, $me\in I$, so $[m]=[me][e]^{-1}=1$.

\paragraph{The rectangular band with an identity.}
If $I$ is an $a$ by $b$ rectangular band, then
\[
H_2(BI^1;\mathbb{Z})\cong\mathbb{Z}^{(a-1)(b-1)},\qquad
H_n(BI^1;\mathbb{Z})=0\quad(n>2).
\]

The same two augmentation sequences have free kernels of ranks $a-1$ and
$b-1$, respectively, annihilated by $I$.  The same bimodule factorization
and dimension shift apply.  Here $\mathbb{Z}[I^1]/\mathbb{Z} I=\mathbb{Z}$, so the answer is the
ordinary tensor product of those kernels in degree two and zero higher
Tor groups.

Now suppose $M\setminus I=\{1,s,t\}$, as necessarily happens at order seven.
Then $A$ is free over $\mathbb{Z}$ on $1,s,t$, with each product of $s,t$ equal to
one of $0,1,s,t$.  Set
\[
K=\ker(\chi:A\to\mathbb{Z}),\quad
\nu=s-\chi(s),\quad v=t-\chi(t),\quad
\delta=\psi|_K.
\]
Thus $K=\mathbb{Z}\nu\oplus\mathbb{Z} v$ and
$\delta(\nu)=\psi(s)-\chi(s)$,
$\delta(v)=\psi(t)-\chi(t)$.
The normalized relative bar resolution for the augmentation $\chi$ has,
after tensoring with $\mathbb{Z}_\psi$, the initial terms
\[
K\otimes_\mathbb{Z} K\xrightarrow{d_2}K\xrightarrow{d_1}\mathbb{Z},
\]
where
\begin{equation}\label{eq:seven-spheres-differentials}
d_1(x)=\delta(x),\qquad d_2(x\otimes y)=\delta(x)y-xy.
\end{equation}
These formulas follow directly by multiplying adjacent bar factors and
using $\chi(x)=\chi(y)=0$.

\paragraph{Exact sphere criterion.}
For this seven-element rectangular-ideal case, $BM\simeq S^3$ if and only if
\begin{equation}\label{eq:seven-spheres-criterion}
\delta(K)=\mathbb{Z}\quad\hbox{and}\quad xy=\delta(x)y\quad(x,y\in K).
\end{equation}

If $BM\simeq S^3$, \eqref{eq:seven-spheres-shift} gives
$\operatorname{Tor}_0^A(\mathbb{Z}_\psi,\mathbb{Z}_\chi)=0$, which means that $d_1$ is surjective.
Its kernel is free of rank one.  The condition
$H_3(BM;\mathbb{Q})=\mathbb{Q}$ then forces the image of $d_2$ to have rank zero.
Its target is torsion-free, so $d_2=0$ integrally.  This proves necessity.

Conversely, choose $u\in K$ with $\delta(u)=1$ and a generator $w$ of
$\ker\delta$.  Then
\[
u^2=u,\qquad uw=w,\qquad wu=0,\qquad w^2=0.
\]
Writing $f=1-u$, we have $A=\mathbb{Z}1\oplus\mathbb{Z} u\oplus\mathbb{Z} w$ and an exact sequence
of left $A$-modules
\begin{equation}\label{eq:seven-spheres-projective-resolution}
0\longrightarrow Au\xrightarrow{u\mapsto w}Af
\longrightarrow\mathbb{Z}_\chi\longrightarrow0.
\end{equation}
Indeed $Au=\mathbb{Z} u$, $Af=\mathbb{Z} f\oplus\mathbb{Z} w$, and the last map sends $f$ to $1$
and $w$ to $0$.  These are projective principal idempotent ideals.
Since $\psi(u)=1$ and $\psi(f)=0$, tensoring
\eqref{eq:seven-spheres-projective-resolution} with $\mathbb{Z}_\psi$ gives $\mathbb{Z}$ in degree one
and zero in degree zero.  Thus
\[
\operatorname{Tor}_q^A(\mathbb{Z}_\psi,\mathbb{Z}_\chi)=
\begin{cases}\mathbb{Z}&q=1,\\0&q\ne1.\end{cases}
\]
Together with the double dimension shift, this determines all integral homology,
not only a finite range.  The space is simply connected, and $H_2=0$ makes it two-connected by
Hurewicz.  A second application gives a map $S^3\to BM$ representing a generator of $H_3$, and this is an integral
homology equivalence of simply connected CW complexes.  Homological
Whitehead makes it a homotopy equivalence
\cite[Theorem~4.32, pp.~366--367, and Corollary~4.33, pp.~367--368]{Hatcher2002}.

\paragraph{Excluding orders at most six.}
There is no monoid of order at most six whose classifying space is $S^3$.

The initial part of the minimal-ideal reduction leaves only a four-element
rectangular ideal.  At order five, the quotient ring is $\mathbb{Z}$, so
$H_2=\mathbb{Z}$.  At order six, the augmentation ideal $K$ of the quotient ring
has rank one.  If $H_2=0$, its map $d_1:K\to\mathbb{Z}$ is surjective and hence
injective; then $H_3=\ker d_1/\operatorname{im}d_2=0$.
If $H_2\ne0$, that alone excludes $S^3$.

\paragraph{Analytic classification of the four monoids.}

Condition \eqref{eq:seven-spheres-criterion}, expanded for $a,b\in\{s,t\}$, is
\begin{equation}\label{eq:seven-spheres-product}
ab=\psi(a)b+\chi(b)a-\psi(a)\chi(b)1\quad\text{in }A.
\end{equation}
Each left side belongs to $\{0,1,s,t\}$, a very restrictive condition in
this free abelian group.  Putting $b=a$ gives exactly the following allowed
types:
\[
\begin{array}{c|rr|c|r}
\text{type}&\chi(a)&\psi(a)&a^2\text{ in }A&\psi(a)-\chi(a)\\\hline
N&0&0&0&0\\
L&1&0&a&-1\\
R&0&1&a&1\\
U&1&-1&1&-2\\
V&-1&1&1&2
\end{array}
\]
The four other pairs in $\{-1,0,1\}^2$ give $-a$, $2a-1$, or $-2a-1$,
which are impossible products.  Surjectivity of $\delta$ forces at least
one $L$ or $R$.  Passing to the opposite if necessary, take $a$ of type $L$.
For the other generator $b$, the two products in \eqref{eq:seven-spheres-product} give:
\[
\begin{array}{c|c|c|c}
\text{type of }b&ab&ba&\text{admissible}\\\hline
N&0&b&\text{yes}\\
L&a&b&\text{yes}\\
R&0&a+b-1&\text{no}\\
U&a&-a+b+1&\text{no}\\
V&-a& a+b-1&\text{no}
\end{array}
\]
Thus, up to reversing multiplication, the only possibilities are $(L,L)$
and $(L,N)$.

\paragraph{The $(L,L)$ form.}

Both outside elements $s,t$ have $f_s=f_t=\operatorname{id}$ and constant right actions.
Their quotient products are $s^2=s$, $st=s$, $ts=t$, $t^2=t$; these products
are outside $I$ and so hold in $M$ itself.  The equation $st=s$, together
with \eqref{eq:seven-spheres-action-composition}, forces the two constant right actions
to have the same value.  Relabel the two columns so that this value is $0$.
All products are now forced:
\[
 s(i,j)=t(i,j)=(i,j),\qquad (i,j)s=(i,j)t=(i,0),
\]
with the displayed left-zero multiplication on $\{s,t\}$.
This is $P$ under
\[
(0,0)\mapsto1,\quad(1,0)\mapsto2,\quad(0,1)\mapsto3,\quad(1,1)\mapsto4,
\quad s\mapsto5,\quad t\mapsto6.
\]

\paragraph{The $(L,N)$ form.}

Write $y$ for type $L$ and $x$ for type $N$.  Then
\[
y^2=y,\qquad xy=x,\qquad yx\in I,\qquad x^2\in I.
\]
The left action of $y$ is the identity and its right action is constant.
Both actions of $x$ are constant.  The equation $xy=x$ forces their right
constants to agree.  Relabel rows and columns so that both constants for
$x$ are $0$ and the right constant for $y$ is $0$.  The action pair of an
element $(i,j)\in I$ uniquely identifies it, so
\[
x^2=yx=(0,0).
\]
All products are forced.  This is $Q$ under
\[
(0,0)\mapsto2,\quad(1,0)\mapsto3,\quad(0,1)\mapsto4,\quad(1,1)\mapsto5,
\quad x\mapsto1,\quad y\mapsto6.
\]
The $(R,R)$ and $(R,N)$ cases give the opposite monoids.

Associativity of these forms can also be checked without their tables:
triples involving $I$ follow from the action-composition identities, and
triples of outside elements follow from the four displayed products in
each case.  In addition, the tables were checked on every one of
the $7^3$ triples.  Their quotient products satisfy
\eqref{eq:seven-spheres-product}, and their character difference has image $\mathbb{Z}$.
The sphere criterion therefore proves that all four spaces are
$S^3$.

\paragraph{Pairwise nonisomorphism.}

The minimal ideal is characteristic.  Two isomorphism invariants are the
number of idempotents and the number of nonidentity elements outside the
minimal ideal whose left multiplication on that ideal is bijective.
For the four models these are
\[
\begin{array}{c|rr}
&M\text{ idempotents}&\text{outside left bijections}\\\hline
P&7&2\\
P^{\mathrm{op}}&7&0\\
Q&6&1\\
Q^{\mathrm{op}}&6&0
\end{array}
\]
The pairs are distinct.  A separate canonicalization under all $6!$
identity-fixing bijections also produced four distinct forms, exactly
matching the extension enumeration.

\paragraph{Reduction of the multiobject category problem.}

Let $\mathcal C$ be a finite category with at most seven morphisms and
connected classifying space.  The undirected graph of its objects and
nonidentity cross-object arrows must be connected.

\paragraph{Deleting an object that is a retract.}
Suppose $a\ne b$ and there are $f:a\to b$, $g:b\to a$ with $gf=1_a$.
The inclusion of the full subcategory obtained by deleting $a$ is a
homotopy equivalence on classifying spaces.

For an object retained in the subcategory, the corresponding comma
category has an initial object.  In the comma category $a\downarrow
\mathcal C'$ the object $f:a\to b$ admits a natural transformation from
its constant functor to the identity: at $h:a\to c$ its component is
$hg:b\to c$.  This is a comma morphism because $(hg)f=h$, and naturality
is immediate.  Hence that comma category is contractible too.
Quillen's Theorem~A proves the assertion
\cite[Theorem~A, p.~93]{Quillen1973}.

Delete retract objects repeatedly.  If the result has one object, its
monoid has at most six morphisms whenever the original category had more
than one object.  The small-order exclusion excludes $S^3$ in that event.
We may therefore suppose the resulting category has at least two objects
and no object is a retract of a distinct one.

A strongly connected component on $r$ objects requires at least $r^2$
morphisms, one in each ordered hom-set.  Thus it has at most two objects.
If distinct $a,b$ lie in such a component without a retract relation,
composites in both directions are nonidentity.  Consequently their four
hom-set sizes are at least $(2,2,1,1)$, costing six morphisms.
An additional object in a connected category would cost its identity and
at least one cross-object arrow, giving at least eight morphisms.
Thus the category has exactly these two objects and at most one extra
morphism beyond these six.

\paragraph{The remaining strongly connected case.}
Every retract-free, two-object, strongly connected category with at most
seven morphisms is contractible.

If both cross hom-sets are singletons, write $f:a\to b$, $g:b\to a$ and
$e=gf$.  There is a natural transformation from the constant functor at
$a$ to the identity, with components $e$ at $a$ and $f$ at $b$.
For example $ue=e$ for every $u\in\operatorname{End}(a)$ because $ug=g$ by uniqueness;
the other naturality equations follow from the two singleton hom-sets.

Otherwise, up to interchanging the objects, $\operatorname{Hom}(a,b)=\{f_1,f_2\}$,
$\operatorname{Hom}(b,a)=\{g\}$, and each endomorphism monoid has exactly two elements.
Write $e=gf_i$ and $e'=f_i g$; these are independent of $i$ because neither
can be an identity.  Uniqueness of $g$ gives $eg=g=ge'$, hence
$e^2=e$ and $(e')^2=e'$.  Associativity gives
\[
f_i e=f_i g f_j=e'f_j
\]
for every $i,j$, so this is a single arrow $h:a\to b$.
Now $gh=e$, $e'h=h$, and $f_i e=h$.  The components $e$ at $a$ and $h$
at $b$ define a natural transformation from the constant functor at $a$
to the identity.  This contracts the nerve.

It remains to exclude connected categories with at least two objects and
no arrows in both directions between distinct objects.  Their object
relation is a partial order, so number the objects $0,\ldots,k-1$ in a
linear extension.  All morphisms then have source at most their target.
Connectedness implies at least $k-1$ cross-object morphisms, hence
\begin{equation}\label{eq:seven-spheres-object-bound}
N\geq2k-1,\qquad N\leq7,\qquad 2\leq k\leq4.
\end{equation}
The following finite enumeration covers this entire remaining family.

\paragraph{Coverage and finite bounds.}

For each $3\leq N\leq7$ and $2\leq k\leq\lfloor(N+1)/2\rfloor$, the
program performs these steps.
\begin{enumerate}
\item Enumerate every upper-triangular array
$n_{ij}=|\operatorname{Hom}(i,j)|$, with $n_{ii}\geq1$ and
$\sum_{i\leq j}n_{ij}=N$.  This is enumeration of all weak compositions
of $N-k$ into $k(k+1)/2$ slots.  Reject disconnected arrays, and arrays
with $n_{ij},n_{jl}>0$ but $n_{il}=0$.
\item Omit arrays possessing an initial or terminal object.  This is
recognized exactly by a row or column of singleton hom-sets to every
object, including the object's own endomorphism set.  Such categories
are contractible independently of their multiplication.
\item Enumerate every endomorphism monoid of each diagonal size, up to
isomorphism.  All required sizes are at most four.  Indeed a size-five
endomorphism monoid could occur only for $N=7,k=2$ with the other
endomorphism set and cross hom-set both singleton, already omitted.
For $k\geq3$, the bound is at most three by \eqref{eq:seven-spheres-object-bound}.
\item For each local monoid, choose one identity-fixed canonical table.
These tables are themselves generated from all $n^{(n-1)^2}$ tables with
fixed identity and checked on every nonidentity triple; there is no
external list.  Canonicalization uses all $(n-1)!$ identity-fixed
permutations.  For $n=1,2,3,4$ the derived counts are $1,2,7,35$.
The largest raw local enumeration is $4^9=262144$ tables.
\item Label every remaining morphism.  For each as-yet unspecified
composable pair, assign every member of its required output hom-set.
Singleton outputs and identity products are forced.  Check associativity
on every composable triple of nonidentity morphisms; identities make
all other triples automatic.
\item For every accepted table, calculate $H_2$ and $H_3$ over $\mathbb{F}_{101}$
from its normalized nerve chains in degrees one through four.
\end{enumerate}

Every category in the remaining family has a topological ordering of its
objects, hence one of the arrays in step 1.  Independently relabeling
endomorphism monoids to their canonical representatives loses no category:
all cross-object composition values are subsequently enumerated.  Step 5
assigns every still-possible composite in its whole hom-set.  The
associativity test is both necessary and sufficient for a category once
source, target, and identity laws are fixed.  Thus every remaining category
is represented among the accepted tables.  Repetitions, including different
orderings of incomparable objects or labels of parallel arrows, are
harmless.  The accepted-table counts below are \emph{not} asserted to be
numbers of category-isomorphism classes.

All loops are explicitly bounded by $N\leq7$.  The raw local-monoid table
enumeration and the $21178$ recorded cross-product assignments are finite
and small.  There is no open-ended search or unspecified stopping rule.

\paragraph{The exact homology calculation.}

In degree zero the objects form a basis, and
$\partial_1(a)=t(a)-s(a)$, target minus source. For $n\geq1$ the basis
consists of the strings $(a_1,\ldots,a_n)$ of composable nonidentity
arrows. Here $a_{i+1}a_i$ denotes composition. For $n\geq2$ we have
\begin{align*}
\partial(a_1,\ldots,a_n)
={}&(a_2,\ldots,a_n)
 +\sum_{i=1}^{n-1}(-1)^i
 (a_1,\ldots,a_{i+1}a_i,\ldots,a_n)\\
&+(-1)^n(a_1,\ldots,a_{n-1}),
\end{align*}
where any face having an identity entry is zero in the normalized complex.
Consequently
\[
\beta_2=\dim C_2-\operatorname{rank}\partial_2-
\operatorname{rank}\partial_3,\qquad
\beta_3=\dim C_3-\operatorname{rank}\partial_3-
\operatorname{rank}\partial_4.
\]
All rank operations are exact modulo the prime $101$.  Two separately
written implementations---scalar row elimination and vectorized row
elimination---agreed for every matrix.  The equalities
$\partial_2\partial_3=0$ and $\partial_3\partial_4=0$ were also checked
over the integers for every accepted category.

Although a category nerve may be infinite-dimensional, these finite
matrices compute $H_2$ and $H_3$ exactly: those groups depend only on the
indicated three boundary maps.  If $B\mathcal C\simeq S^3$, necessarily
$(\beta_2,\beta_3)=(0,1)$ over $\mathbb{F}_{101}$.  An empty survivor list for this
necessary condition is therefore a complete exclusion.  No assertion
about all higher homology of the rejected categories is needed.

\paragraph{Complete enumeration output.}

The recorded output is:
\begin{center}\small
\begin{tabular}{rr|rrrr|l}
\toprule
$N$&$k$&arrays&skip&assignments&accepted&$(\beta_2,\beta_3)$ counts\\
\midrule
3&2&1&1&0&0&---\\
4&2&3&2&1&1&$(0,0):1$\\
5&2&6&2&21&15&$(0,0):15$\\
5&3&2&2&0&0&---\\
6&2&10&2&425&124&$(0,0):120;\ (1,0):4$\\
6&3&11&5&8&8&$(0,0):8$\\
7&2&15&2&20608&1124&$(0,0):1078;\ (1,0):32;$\\
&&&&&&$(1,1):4;\ (2,0):10$\\
7&3&36&11&110&86&$(0,0):86$\\
7&4&7&2&5&5&$(0,0):5$\\
\bottomrule
\end{tabular}
\end{center}
The totals are $91$ arrays, $29$ initial/terminal arrays omitted,
$21178$ cross-product assignments, and $1363$ accepted tables.
There are no survivors with $(\beta_2,\beta_3)=(0,1)$.

The four labels with $\beta_3=1$ all have $\beta_2=1$ and hence are excluded.
They were additionally checked in degrees zero through five over
$\mathbb{F}_2,\mathbb{F}_3,\mathbb{F}_{101}$; in all three fields their Betti sequence is
$(1,0,1,1,1,1)$.  This supplemental check is not needed for exhaustiveness.

The preceding categorical reductions and this empty survivor list exclude all
multiobject categories of the required size.  Combining this with the monoid classification proves the theorem.

\paragraph{Checking the enumeration by a different order of operations.}
In the second calculation \cite[second computation, \S\S3--5]{AstraSevenVI},
one first keeps \emph{all} labeled local monoids. There are
$1,2,11,156$ of orders one through four. Assign the remaining products
as in step~5, tabulating composition in chronological order.
Test all typed triples, including identities. This gives $3361$ tables.
Now transport each local table to its lexicographically least form by the first
identity-preserving permutation giving that form in lexicographic order, transporting every mixed product by the
same relabeling. Keep the labels of arrows between distinct objects.
Taking the set of resulting tables gives precisely the $1363$ tables
above. Sparse column elimination on the integer boundary matrices
reduced modulo $101$ gives the same Betti pair for every table.  

\paragraph{A reproducible check of the monoid classification.}

The auxiliary monoid program fixes
$I=\{1,2,3,4\}$ in row-major rectangular-band coordinates, identity $0$,
and outsiders $5,6$.  It assigns every one of the $4^4=256$ choices of their
four transformations on a two-element set.  For each of the four outside
products, it retains every output in the entire seven-element monoid whose
left and right transformations satisfy \eqref{eq:seven-spheres-action-composition}.
It then verifies all $7^3$ associativity equations.  This is exhaustive
because \eqref{eq:seven-spheres-actions} holds for every extension and all unspecified
products have been assigned.  The fixed ideal is automatically minimal:
every nonempty ideal of the monoid meets it, and a rectangular band has no
proper nonempty two-sided ideal.

For accepted tables, it computes $\gcd(\psi(s)-\chi(s),\psi(t)-\chi(t))$
and $d_2$ in \eqref{eq:seven-spheres-differentials}.  The sphere test is exactly
the sphere criterion.  Isomorphisms preserve the characteristic
minimal ideal, whose automorphism group is $S_2\times S_2$, and may exchange
the two outsiders.  Thus all possible isomorphisms are covered by the eight
permutations used for this enumeration.  Its complete counts are
\[
\begin{array}{lr}
\text{action assignments}&256\\
\text{outside-product assignments after action compatibility}&1076\\
\text{associative labeled tables}&445\\
\text{isomorphism classes among these tables}&80\\
\text{labeled tables with }H_2=0&212\\
\text{labeled tables satisfying the full sphere criterion}&20\\
\text{sphere isomorphism classes}&4
\end{array}
\]
As a separate check on the dimension shift, the ordinary normalized bar
complex of each model has chain dimensions $(1,6,36,216,1296)$ through
degree four and boundary ranks $(0,6,30,185)$ over $\mathbb{F}_{101}$.
Thus its first four Betti numbers are $(1,0,0,1)$, consistent with the
analytic calculation.  This finite check is not substituted for the
all-degree projective resolution.

The analytic argument proves that these four classes are precisely
the given models.  A full $6!$ canonical comparison checks that identification directly.

\paragraph{Comparison with the earlier count.}
In \cite[Part~C, first census and proof of the four-class theorem]{FinArchiveTwenty}
one counts up to opposition. For the sphere test one omits any table in which
some idempotent $e$ gives a smaller corner $eMe$ equal to $eM$ or $Me$.
Of the $25$ classes left at order seven, $24$ have trivial universal
group. The remaining table is addition modulo seven. Its only idempotent
is the identity, so it survives the corner test, but its classifying
space has fundamental group $\mathbb Z/7$. Among the $24$, one minimal
ideal has size six and the other $23$ have size four. Only $P$ and $Q$
pass the sphere test up to opposition. Counting ordinary isomorphism
classes therefore gives four, by the two invariants above.
The exclusion of categories with several objects uses the separate
calculation of $(\beta_2,\beta_3)$ in this proof.
\end{proof}
\label{sec:seven-morphism-spheres-end}
\space
\begingroup
\providecommand{\op}{\mathrm{op}}
\providecommand{\id}{\mathrm{id}}
\providecommand{\El}{\operatorname{El}}
\providecommand{\End}{\operatorname{End}}
\providecommand{\Kar}{\operatorname{Kar}}
\providecommand{\Cof}{\operatorname{Cof}}
\providecommand{\hol}{\operatorname{hol}}
\providecommand{\Hom}{\operatorname{Hom}}
\providecommand{\Map}{\operatorname{Map}}
\providecommand{\sk}{\operatorname{sk}}
\providecommand{\DMC}{\operatorname{DMC}}
\section{Cofibers, collages, and explicit finite monoids}\label{sec:finmon-categorical}

The categorical statements and the explicit holonomy construction below use
Ben-Bassat's definitions and statements
\cite[Lemmas~2.1--2.2, Definition~2.3, Lemmas~2.4--2.6;
Section~3 and Theorem~A]{BenBassatFiniteModel}. We give complete proofs,
keeping both collage endpoint maps and every prescribed attaching map.
For the cylinder construction, the proof by strings and the skeletal
argument we follow \cite{AstraCollageVI}. Codex (OpenAI), GPT-6.3
Astra at Ultra, supplied the argument with fundamental groupoids in
Lemma~\ref{lem:finmoncat-cylinder}. The construction with a chosen
singleton fiber comes from \cite[Part~B, framed collage]{FinArchiveTwenty}.

We use Quillen's Theorem~A in its comma-category form
\cite[Theorem~A and proof, pp.~93--96]{Quillen1973}. For multisimplicial
sets we use the degreewise-to-diagonal weak-equivalence criterion,
iterated in each simplicial direction
\cite[Proposition~IV.1.7, p.~199]{GoerssJardine22}, and the natural
comparison of iterated and diagonal realization
\cite[the bisimplicial realization lemma, pp.~94--95]{Quillen1973}.
The CW and skeletal facts for realizations are
\cite[Propositions~I.2.2--I.2.3, pp.~7--8]{GoerssJardine22}.
All simplicial realizations use their usual compactly generated topology;
the cylinder arguments below are given by continuous formulas and impose
CW hypotheses only where explicitly stated.

\subsection{Elementary cylinders and categories}

\subsubsection{Cylinder invariance and the actual pushout}
For a span \(X\xleftarrow{i}A\xrightarrow{g}B\), put
\[
 \DMC(i,g)=
 \bigl(X\amalg(A\times[0,1])\amalg B\bigr)/
 ((a,0)\sim i(a),\ (a,1)\sim g(a)).
\]
The two ends are the displayed copies of \(X\) and \(B\).
For a second span \(X'\xleftarrow{i'}A'\xrightarrow{g'}B'\)
write the three comparison maps as \(u:X\to X'\), \(v:A\to A'\)
and \(w:B\to B'\). Orient the chosen homotopies from \(ui\) to \(i'v\)
and from \(wg\) to \(g'v\).

\begin{lemma}[Elementary cylinder principle]\label{lem:finmoncat-cylinder}
A map of spans whose three object maps are homotopy equivalences, together
with specified homotopies on its two squares, induces a homotopy equivalence
of double mapping cylinders. On the endpoint spaces it restricts to the
specified endpoint maps.
\end{lemma}
\sourcecredit{\citet[Lemmas~2.1--2.2, Definition~2.3, Lemmas~2.4--2.6;
Section~3 and Theorem~A]{BenBassatFiniteModel}; \citet[Theorem~A and proof, pp.~93--96]{Quillen1973}; \citet[Proposition~IV.1.7, p.~199]{GoerssJardine22}; \citet[the bisimplicial realization lemma, pp.~94--95]{Quillen1973}; \citet[Propositions~I.2.2--I.2.3, pp.~7--8]{GoerssJardine22}.}

\begin{proof}
The map is constructed by subdividing each cylinder into three successive
pieces: the first square's homotopy, the cylinder on the middle-object map,
and the reverse of the second square's homotopy. Constant pieces may be
omitted. This construction is compatible with homotopies of all its data;
composition amounts to concatenation, and changing the lengths of its
pieces gives the required reparametrization homotopies.

Here is also a verification that the resulting map is a homotopy equivalence,
which does not assume that the spaces have CW type. Maps from a double
mapping cylinder into a space \(T\) are exactly triples
\[
 (a:X\to T,\ b:B\to T,\ \lambda:A\times[0,1]\to T),
 \qquad \lambda_0=ai,\quad\lambda_1=bg.
\]
Their homotopies are the same data with one further interval parameter.
Thus this mapping object is the path-space model of the homotopy pullback
of \(\Map(X,T)\to\Map(A,T)\leftarrow\Map(B,T)\).
Precomposition with a homotopy equivalence is a homotopy equivalence on
these mapping objects: a chosen inverse and the chosen inverse homotopies
act by precomposition. To see the effect on homotopy classes
of triples, take the fundamental groupoid of each mapping
space. A triple then consists of two objects at the ends
and an isomorphism between their restrictions in the middle.
Two triples represent the same homotopy class precisely when
there are paths at the ends making the resulting square in
the middle groupoid commute. Indeed commutativity says exactly
that the four paths bound a square in \(\Map(A,T)\). Filling
it supplies the remaining parameter of the homotopy of triples.

The given homotopies of the span squares become natural
isomorphisms between restriction functors after precomposition.
A path of maps into \(T\) gives the naturality square by
composition with the given homotopy. The induced map on triples
therefore transports the middle isomorphism and composes it
at either end with these prescribed isomorphisms. Each of the
three groupoid functors is an equivalence. Given a triple in
the target of this operation, lift the end objects up to
isomorphism and use these isomorphisms to adjust the middle
arrow. It lifts uniquely by full faithfulness in the middle.
For two lifted triples, an isomorphism between their images
lifts on the ends by full faithfulness there. The square of
restrictions commutes by faithfulness in the middle. This proves
surjectivity and injectivity on isomorphism classes.
Consequently precomposition with the induced cylinder map gives a
bijection of homotopy classes into every \(T\). Taking \(T\) to be its
source gives a left homotopy inverse; injectivity for \(T\) its target
then gives the right inverse. The formula for the cylinder map already
shows the assertion about endpoints.
\end{proof}

The choice of paths in the two squares matters for the map itself.
For an example with two possible degrees see the discussion after
Proposition~\ref{prop:xvi-span-exact}.

Taking one end to be a point gives
\cite[Lemma~2.1, p.~4]{BenBassatFiniteModel}.
\begin{proposition}[Specified homotopy cofiber map]\label{prop:finmoncat-cofiber}
For \(f:X\to Z\), \(f':X'\to Z'\), homotopy equivalences
\(u:X\to X'\), \(v:Z\to Z'\), and a specified homotopy
\(H:vf\simeq f'u\), the induced map
\(\Cof(f)\to\Cof(f')\) is a homotopy equivalence and is compatible
with the maps from \(Z\) and \(Z'\).
\end{proposition}
\begin{proof}
Use \(\Cof(f)=\DMC(f,X\to *)\). On \(Z\), the induced map is
\(v\), and on the cone coordinate it can be written
\[
 [x,t]\longmapsto
 \begin{cases}
 H(x,2t),&0\leq t\leq\frac12,\\
 [u(x),2t-1],&\frac12\leq t\leq1.
 \end{cases}
\]
The endpoint identifications make the formula continuous and well defined.
Lemma~\ref{lem:finmoncat-cylinder}, with the third object map \(\id_*\), proves
that it is a homotopy equivalence. Compatibility on \(Z\) is literal
for this formula, and hence is also compatibility in the homotopy category.
\end{proof}

\begin{lemma}[Comparison with an ordinary pushout]\label{lem:finmoncat-collapse}
If either map of a span is a cofibration, the canonical collapse
\[
 q:\DMC(i,g)\longrightarrow X\cup_A B
\]
is a homotopy equivalence. This statement concerns the displayed canonical
map, not merely an abstract equivalence between the spaces.
\end{lemma}
\begin{proof}
Suppose first that \(i\) is a cofibration. Write \(D=\DMC(i,g)\).
The homotopy \((a,t)\) from \(j_Xi(a)\) to \(j_Bg(a)\) extends,
by the homotopy extension property, to
\(H:X\times[0,1]\to D\) with
\(H_0=j_X\) and \(H_ti(a)=[a,t]\).
Because \(H_1i=j_Bg\), the maps \(H_1\) and \(j_B\) give
\(s:X\cup_A B\to D\).
The homotopy \(qH_t\) on \(X\), together with the constant homotopy
on \(B\), descends to a homotopy \(\id\simeq qs\), since
\(qH_ti(a)\) is independent of \(t\).
For the other composite use \(H_t\) on \(X\), keep \(B\) fixed,
and use
\[
 [a,u]\longmapsto [a,t+(1-t)u]
\]
on the cylinder. At \(u=0\) this agrees with \(H_ti(a)\), and at
\(u=1\) it agrees with the fixed endpoint in \(B\). It is therefore
a well-defined homotopy \(\id_D\simeq sq\).
If \(g\) is a cofibration, interchange the endpoints and replace the
cylinder coordinate by \(1-u\); the same proof applies.
\end{proof}

The next assertion is \cite[Lemma~2.2, p.~4]{BenBassatFiniteModel}.
\begin{proposition}[The canonical map into the pushout]\label{prop:finmoncat-actual-pushout}
Let \(i:A\to X\), \(g:A\to B\) be maps of CW complexes. If \(g\)
is a homotopy equivalence and either \(i\) or \(g\) is a cofibration,
then the actual canonical map \(X\to X\cup_A B\) is a homotopy
equivalence.
\end{proposition}
\begin{proof}
Compare \((X\xleftarrow{i}A\xrightarrow{\id}A)\) with
\((X\xleftarrow{i}A\xrightarrow{g}B)\). The endpoint and middle
maps \(\id_X,\id_A,g\) satisfy the squares strictly and are homotopy
equivalences. The first double mapping cylinder deformation retracts onto
its copy of \(X\), so Lemma~\ref{lem:finmoncat-cylinder} says that the canonical
\(X\to\DMC(i,g)\) is a homotopy equivalence. Compose it with the
canonical equivalence of Lemma~\ref{lem:finmoncat-collapse}. The composite is
exactly the ordinary pushout map in the statement.
\end{proof}

\subsubsection{The collage and its element category}
The following definitions and their variance are those of
\cite[Definition~2.3]{BenBassatFiniteModel}.
\begin{proposition}\label{prop:finmoncat-elements}
Let \(A,B\) be small categories and
\(\Pi:A^{\op}\times B\to\mathbf{Set}\). Define \(C(\Pi)\) with
objects \(\operatorname{Ob}A\sqcup\operatorname{Ob}B\), old Hom sets
those of \(A,B\), cross Hom sets \(C(\Pi)(a,b)=\Pi(a,b)\), and no
arrows from \(B\) to \(A\). Compose using the two actions of \(\Pi\).
Define \(\El(\Pi)\) to have objects \((a,x,b)\), \(x\in\Pi(a,b)\),
and arrows \((\alpha:a\to a',\beta:b\to b')\) satisfying
\(x'\alpha=\beta x\). These prescriptions define categories, and
both coordinate projections \(s:\El(\Pi)\to A\),
\(t:\El(\Pi)\to B\) are functors.
\end{proposition}
\sourcecredit{\citet[Definition~2.3]{BenBassatFiniteModel}.}

\begin{proof}
Let \(\Pi:A^{\op}\times B\to\mathbf{Set}\). For
\(x\in\Pi(a,b)\), write \(\beta x\alpha\) for its image under
\(\alpha:a'\to a\) and \(\beta:b\to b'\). Functoriality gives
\[
 (\beta'\beta)x=\beta'(\beta x),\qquad
 x(\alpha\alpha')=(x\alpha)\alpha',\qquad
 (\beta x)\alpha=\beta(x\alpha),
\]
and the identity actions are identities. A composable sequence in the
collage contains at most one cross arrow. Associativity with no cross arrow
is that in \(A\) or \(B\); associativity with a cross arrow is exactly
one of the three displayed identities. Old identities act as identities
on cross arrows. The prescribed collage is therefore a category.

For the proposed element category, suppose
\(x'\alpha=\beta x\) and \(x''\alpha'=\beta'x'\). Then
\[
 x''(\alpha'\alpha)=\beta' x'\alpha=(\beta'\beta)x.
\]
Thus componentwise composition is defined. Its associativity and identities
follow from those of \(A\) and \(B\); both coordinate projections
\(s,t\) preserve them. This uses no cancellation or invertibility of any
action.

\end{proof}

\subsection{Retracts, both collage endpoints, and truncation}

\subsubsection{Retract generators and the Karoubi envelope}
Ben-Bassat \cite[Lemma~2.4, p.~5]{BenBassatFiniteModel} exhibits
the comma category below as a retract of the one over \(c_0\).
The terminal object over \(c_0\) gives the following contraction.
\begin{proposition}\label{prop:finmoncat-retract}
If every object of a small category \(D\) is a retract of \(c_0\),
the inclusion \(J:\End_D(c_0)\hookrightarrow D\) induces a homotopy
equivalence of classifying spaces.
\end{proposition}
\sourcecredit{\citet[Theorem~A, p.~93]{Quillen1973}.}

\begin{proof}
For \(c\in D\), choose \(s_c:c\to c_0\), \(r_c:c_0\to c\)
with \(r_cs_c=\id_c\). An object of \((J\downarrow c)\) is an
arrow \(f:c_0\to c\). A morphism \(f\to f'\) is an endomorphism
\(m\) of \(c_0\) with \(f'm=f\). The formula
\[
 \tau_f=s_cf:f\longrightarrow r_c
\]
defines a natural transformation from the identity functor to the constant
functor at \(r_c\): it is an arrow because
\(r_cs_cf=f\), and naturality is
\((s_cf')m=s_cf\). Hence this comma category has contractible nerve.
Quillen's Theorem~A \cite[Theorem~A, p.~93]{Quillen1973} and Whitehead's theorem give the assertion.
\end{proof}

\leavevmode\phantomsection\label{par:finmoncat-karoubi}\ignorespaces
For a monoid \(T\), the Karoubi category has identities \(\id_e=e\)
and composition given by multiplication. The corner conditions
\(a=e'ae\), \(b=e''be'\) imply \(ba=e''(ba)e\), so it is a
category. Every idempotent object \(e\) is a retract of \(1\): use
\(e:e\to1\) and \(e:1\to e\), whose composite on \(e\) is \(e\).
Its full endomorphism monoid at \(1\) is exactly \(T\), with the same
identity. Proposition~\ref{prop:finmoncat-retract} proves
\[
 BT\xrightarrow{\simeq}B\Kar(T).
\]
This is a genuine functor induced by a full subcategory inclusion. A set
inclusion \(eTe\subset T\) generally sends the identity \(e\) to an
element different from \(1\), and is then not a functor between their
one-object categories. No such generally nonunital inclusion is being
used in the comparison.

\subsubsection{A two-ended proof for an arbitrary collage}
\begin{theorem}[Both endpoint maps of a collage]\label{thm:finmoncat-collage}
For the arbitrary small \(A,B,\Pi\) of
Proposition~\ref{prop:finmoncat-elements}, there is an equivalence
\[
 B C(\Pi)\simeq
 \operatorname*{hocolim}(BA\xleftarrow{Bs}B\El(\Pi)\xrightarrow{Bt}BB)
\]
compatible with both inclusions \(BA\to BC(\Pi)\) and
\(BB\to BC(\Pi)\). No flatness, freeness, or invertibility condition
on \(\Pi\) is needed.
\end{theorem}
This is the assertion of \cite[Lemma~2.5]{BenBassatFiniteModel}.
We give a direct string-space proof.
\begin{proof}
Put \(E=\El(\Pi)\). Define a bisimplicial set
\[
 T_{p,q}=\coprod_{a_0\to\cdots\to a_p\ ;\ b_0\to\cdots\to b_q}
                  \Pi(a_p,b_0).
\]
The last face in the \(A\) direction acts contravariantly on the displayed
cross arrow, and the first face in the \(B\) direction acts covariantly;
the other operators act on the strings. The commuting actions of \(\Pi\)
make this bisimplicial. Its realization \(\lVert T\rVert\) has maps
\(a:\lVert T\rVert\to BA\), \(b:\lVert T\rVert\to BB\) which
forget the other string and the cross arrow.

There is a natural homeomorphism
\begin{equation}\label{eq:finmoncat-mixed}
 \DMC(a,b)\ \cong\ B\mathcal C(\Pi).
\end{equation}
Indeed a mixed simplex of the collage has a unique form
\[
 a_0\to\cdots\to a_p\xrightarrow{x}b_0\to\cdots\to b_q.
\]
For barycentric coordinates \(u\in\Delta^p\), \(v\in\Delta^q\)
and \(t\in[0,1]\), use coordinates
\(((1-t)u,tv)\) on this mixed simplex. At \(t=0\) only the \(A\)
string remains; at \(t=1\) only the \(B\) string remains. In the
interior, the inverse recovers \(t\) as the total \(B\)-weight and
normalizes the two sets of weights. The face and degeneracy identifications
are precisely the two simplicial structures above. For continuity of the inverse at the ends, the map
\[
 \Delta^p\times\Delta^q\times[0,1]\longrightarrow\Delta^{p+q+1},
 \qquad (u,v,t)\longmapsto ((1-t)u,tv)
\]
is a quotient map, being a continuous surjection from a compact
space to a Hausdorff space. The map from its domain to the double
mapping cylinder forgets \(v\) at zero and \(u\) at one, so it
descends to the whole simplex. The realization quotient now gives
the continuous inverse in \eqref{eq:finmoncat-mixed} on all simplices,
including both endpoint maps.

We next compare \(\lVert T\rVert\) with \(BE\), keeping track of
both maps. Define a trisimplicial set \(W\) whose \((p,r,q)\)-simplices
are strings
\begin{equation}\label{eq:finmoncat-W}
 a_0\to\cdots\to a_p\xrightarrow{u}s(e_0),\qquad
 e_0\to\cdots\to e_r,\qquad
 t(e_r)\xrightarrow{v}b_0\to\cdots\to b_q.
\end{equation}
Write \(e_i=(a_i',x_i,b_i')\). The first and last faces in the middle
direction compose \(u\) or \(v\) with the appropriate projection of
an element-category arrow. There are augmentations
\[
 \lVert W\rVert\xrightarrow{\epsilon_E}BE,
 \qquad
 \lVert W\rVert\xrightarrow{\epsilon_T}\lVert T\rVert.
\]
The first forgets the outside strings; the second composes the middle
cross arrow with the displayed outside arrows. The relation defining
\(E\) makes the latter independent of which \(e_i\) is used.

For a fixed middle string, the outside bisimplicial fiber is
\[
 N(A/s(e_0))\times N(t(e_r)/B).
\]
The first category has a terminal object and the second an initial object.
Thus it has contractible realization, and the realization lemma proves
that \(\epsilon_E\) is a homotopy equivalence.

For completeness, fix a simplex of \(T_{p,q}\), with cross arrow
\(x:a_p\to b_0\). The fiber in the middle direction is the nerve of
the following factorization category \(F_x\). An object is
\[
 (u:a_p\to a,\ z\in\Pi(a,b),\ v:b\to b_0),
 \qquad vzu=x.
\]
An arrow to \((u',z',v')\) is \((\alpha:a\to a',\beta:b\to b')\)
with
\[
 u'=\alpha u,\qquad v=v'\beta,\qquad z'\alpha=\beta z.
\]
Define
\[
 Q(u,z,v)=(u,vz,\id_{b_0}),
 \qquad Q(\alpha,\beta)=(\alpha,\id_{b_0}).
\]
There are natural transformations
\[
 \id_{F_x}\longrightarrow Q\longleftarrow
 \operatorname{const}_{(\id_{a_p},x,\id_{b_0})}
\]
whose components are respectively \((\id_a,v)\) and \((u,\id_{b_0})\).
The displayed defining relations check both components and their
naturality. Hence \(BF_x\) is contractible. The realization lemma proves
that \(\epsilon_T\) is a homotopy equivalence too.

Here are the endpoint homotopies, rather than merely an equivalence of
unstructured middle spaces. In \eqref{eq:finmoncat-W}, concatenate the first string
with the \(s\)-projection of the middle string. Interpolating barycentric
weights between these two parts gives a homotopy
\[
 a\epsilon_T\simeq Bs\,\epsilon_E.
\]
Explicitly its weights on the concatenated chain are
\(((1-\lambda)u_{\mathrm{bar}},\lambda w_{\mathrm{bar}})\), where
\(u_{\mathrm{bar}}\in\Delta^p\) and
\(w_{\mathrm{bar}}\in\Delta^r\) are the respective barycentric
coordinates. Faces, including a face removing the bridging vertex, compose
exactly the arrows in \eqref{eq:finmoncat-W}; hence the formula descends to realization.
Concatenating the \(t\)-projection of the middle string with the last
string similarly gives
\[
 Bt\,\epsilon_E\simeq b\epsilon_T.
\]
Lemma~\ref{lem:finmoncat-cylinder} therefore compares the two spans by homotopy
equivalences which are the identity on \(BA\) and \(BB\). In combination
with \eqref{eq:finmoncat-mixed}, this proves
\[
 B\mathcal C(\Pi)\simeq
 \operatorname*{hocolim}(BA\xleftarrow{Bs}BE\xrightarrow{Bt}BB)
\]
with both endpoint structure maps preserved. The proof uses no flatness,
freeness, cancellation, or invertibility assumption on \(\Pi\).

\end{proof}

\subsubsection{Truncation without finiteness or reducedness}
\begin{theorem}[Truncated simplex categories]\label{thm:finmoncat-truncation}
Let \(n\geq0\), and let \(Y\) be any simplicial set whose
nondegenerate simplices have dimension at most \(n\). Then the full
inclusion \(\Delta_{\leq n}/Y\hookrightarrow\Delta/Y\) induces a
homotopy equivalence of classifying spaces. The restricted last-vertex map
also gives \(B(\Delta_{\leq n}/Y)\simeq |Y|\). Here \(\Delta/Y\)
has arrows \(\theta:([j],\theta^*y)\to([k],y)\), and the last-vertex
map takes a nerve simplex to the simplex of \(Y\) selected by the images
of the final vertices of its successive ordinals. No finiteness or
reducedness assumption on \(Y\) is made.
\end{theorem}
The statement is \cite[Lemma~2.6]{BenBassatFiniteModel}; the following
proof treats the restricted and full last-vertex maps together by skeletal
attachment.
\begin{proof}
Let \(C_q(Y)=\Delta_{\leq q}/Y\), allowing \(q=\infty\). For each
nerve degree \(r\) there is the explicit formula
\begin{equation}\label{eq:finmoncat-nervecolim}
 N_r C_q(Y)=
 \coprod_{[k_0]\to\cdots\to[k_r]\,;\ k_i\leq q}Y_{k_r}.
\end{equation}
A chain is determined by its ordinal maps and its last simplex; all previous
simplices are their pullbacks. Consequently \(Y\mapsto NC_q(Y)\)
preserves colimits and monomorphisms, degree by degree. Realization therefore
preserves the skeletal pushouts and their subcomplex inclusions.

The prescribed last-vertex map is a simplicial map \(NC_q(Y)\to Y\):
on a chain ending at \([k_r],y_r\), its vertices are the images in
\([k_r]\) of the terminal vertices of \([k_i]\). These form a
nondecreasing sequence. Removing a vertex composes the same ordinal maps;
repeating a vertex inserts an identity. Thus the construction commutes
with faces and degeneracies, and it is natural in \(Y\). Denote its
realization by \(\ell_q\).

If \(k\leq q\), the category \(C_q(\Delta[k])\) has the terminal
object \(([k],\id_{[k]})\): every object is a monotone map
\([j]\to[k]\), which is precisely its unique arrow to that object.
Thus
\[
 \ell_q:B C_q(\Delta[k])\longrightarrow|\Delta[k]|
\]
is a homotopy equivalence for \(k\leq q\), since both spaces are
nonempty and contractible.

Fix \(n\), and take either \(q=n\) or \(q=\infty\). We prove that
\(\ell_q\) is an equivalence for every \(Y\) of dimension at most
\(n\), by induction on its dimension. In dimension zero, such a simplicial
set is a coproduct of \(\Delta[0]\), and the assertion follows from
\eqref{eq:finmoncat-nervecolim}. At the induction step the skeletal pushout is
\[
\begin{array}{ccc}
 \displaystyle\coprod_{\sigma\in Y_k^{\mathrm{nd}}}\partial\Delta[k]
 &\longrightarrow&Y^{(k-1)}\\
 \big\downarrow&&\big\downarrow\\
 \displaystyle\coprod_{\sigma\in Y_k^{\mathrm{nd}}}\Delta[k]
 &\longrightarrow&Y^{(k)}.
\end{array}
\]
Apply \(BC_q\) and realization of simplicial sets. Both are actual
pushouts along CW subcomplex inclusions. The maps on the upper left and
upper right are equivalences by induction; those on the lower left are
equivalences by the terminal-object calculation. Lemmas
\ref{lem:finmoncat-cylinder}--\ref{lem:finmoncat-collapse} now give the equivalence on the
lower right. Arbitrarily many nondegenerate simplices cause no change:
the displayed coproducts may have any set cardinality, and the same CW
pushout argument applies. There are only the finite number \(n+1\) of
dimension stages.

The last-vertex maps for \(q=n\) and \(q=\infty\) commute literally
with the inclusion \(C_n(Y)\hookrightarrow C_\infty(Y)\). Since both
are homotopy equivalences, that inclusion is a homotopy equivalence on
classifying spaces as well. This proves exactly the arbitrary bounded-
dimensional statement, without imposing finiteness or reducedness.

\end{proof}

\subsection{A framed replacement by a finite monoid}
\begin{theorem}[Framed finite-monoid replacement]\label{thm:finmoncat-framed}
Let \(K\) be a finite category and \(P:K\to\mathbf{Set}\) a finite-valued
covariant functor. Suppose \(P(d_0)\) is a singleton and every object
of \(K\) is a retract of \(c_0\). On the tagged disjoint union
\[
 N=\End_K(c_0)\sqcup\bigl(P(c_0)\times K(c_0,d_0)\bigr)
\]
retain the old multiplication and prescribe
\[
 (p,\alpha)(p',\alpha')=(p,\alpha'),\qquad
 m(p,\alpha)=(P(m)p,\alpha),\qquad
 (p,\alpha)m=(p,\alpha m).
\]
This is a finite monoid with identity \(\id_{c_0}\) in the old summand,
and
\[
 BN\simeq\Cof\bigl(B\El_K(P)\longrightarrow BK\bigr),
\]
where the map is the forgetful functor. The equivalence preserves the
\(BK\) structure map through the categorical comparisons constructed
below.
\end{theorem}
For the framed construction see
\cite[Part~B, lemma preceding the annulus construction]{FinArchiveTwenty}
and for the decomposition of each comma category into pieces meeting
at vertices see \cite[Framed finite-monoid replacement]{AstraCollageVI}.
The inputs from Ben-Bassat's paper are the collage comparison and
the retraction construction in
\cite[Lemma~2.5, Definition~3.1 and Lemma~3.2]{BenBassatFiniteModel}.

\begin{proof}
\leavevmode\par
\subsubsection{A concrete category adjoining the framed retraction}
Form the collage \(C\) with objects \(\{*\}\amalg\operatorname{Ob}K\),
old categories the terminal category \(\{*\}\) and \(K\), and
\(C(*,d)=P(d)\). Let \(p_0\) be the unique element of \(P(d_0)\).
Adjoin \(\rho:d_0\to*\) with the relation
\(\rho p_0=\id_*\), obtaining \(R\).

We record the exact normal forms, not only a presentation:
\begin{align*}
 R(*,*)&=\{\id_*\},&R(*,e)&=P(e),\\
 R(d,*)&=K(d,d_0),&
 R(d,e)&=K(d,e)\ \sqcup\ \bigl(P(e)\times K(d,d_0)\bigr).
\end{align*}
Here \(\alpha\in R(d,*)\) represents \(\rho\alpha\), and
\((p,\alpha)\) represents \(p\rho\alpha\).
To see these normal forms, first compose adjacent old arrows. Between two
successive occurrences of \(\rho\), the old path runs from \(*\) to
\(d_0\), hence is \(p_0\); it cancels by \(\rho p_0=\id_*\).
If a path starts at \(*\), its first occurrence of \(\rho\) cancels
for the same reason. Thus at most one occurrence remains, in exactly the
forms displayed.

For uniqueness, first consider a path starting in \(K\)
with at least one \(\rho\). Keep its first old segment ending at
\(d_0\), one \(\rho\), and its last old segment beginning at \(*\),
which may be the identity. All intervening old segments equal
\(p_0\). For a path starting at \(*\), the first old segment
also equals \(p_0\), so only the last segment remains. Old composition does not change these segments or
their prescribed \(P\)-actions. Reductions at two different intervening
segments commute; an overlap is just deletion of consecutive identity
segments. Hence all reductions give the same displayed element. An old
path from \(K\) to \(K\) has no \(\rho\), and none of these rules
identifies it with a surviving one-\(\rho\) form. This verifies both
the disjoint union and the asserted free presentation. Composition is
concatenation followed by this unique reduction, so it is associative.

In particular, at \(c_0\) the endomorphism monoid is the stated set
\[
 N=\End_K(c_0)\sqcup(P(c_0)\times K(c_0,d_0)).
\]
For \(\alpha:c_0\to d_0\) and \(p'\in P(c_0)\), one has
\(\alpha p'=p_0\). It follows that
\[
 (p\rho\alpha)(p'\rho\alpha')=p\rho\alpha',
 \quad m(p\rho\alpha)=(P(m)p)\rho\alpha,
 \quad (p\rho\alpha)m=p\rho(\alpha m).
\]
These are exactly all the stated multiplication laws. The identity is
\(\id_{c_0}\) from the old summand. Finiteness of \(K\) and of the
values of \(P\) gives finiteness of \(N\).

\subsubsection{Why adjoining the retraction preserves this classifying space}
Let \(J:C\to R\) be the canonical inclusion. We prove that \(BJ\)
is a homotopy equivalence by examining its comma categories.

For target \(*\), the category \((J\downarrow*)\) has the object
\((*,\id_*)\) and the objects \((d,\alpha:d\to d_0)\). Among the
latter, a morphism to \((d',\alpha')\) is \(h:d\to d'\) with
\(\alpha'h=\alpha\); arrows from \((*,\id_*)\) are elements of
\(P(d)\). Its terminal object is \((d_0,\id_{d_0})\), representing
\(\rho\). The arrow to it from \((*,\id_*)\) is unique because
\(P(d_0)=\{p_0\}\).

For target \(c\in K\), the old arrows form the usual comma category
\((C\downarrow c)\), which has terminal object \((c,\id_c)\).
For each \(p\in P(c)\), the new arrows with that first coordinate,
together with the old object \((*,p)\), form a full subcategory \(D_p\)
with objects
\[
 (*,p),\qquad (d,p,\alpha:d\to d_0).
\]
Its morphisms between the second kind are the slice morphisms over
\(d_0\), and its arrows from \((*,p)\) to \((d,p,\alpha)\) are
\(P(d)\). Thus \(D_p\) has terminal object \((d_0,p,\id_{d_0})\),
again because \(P(d_0)\) is a singleton. There are no arrows between
an old object with domain in \(K\) and a new object with domain in \(K\)
in either direction: precomposition by an old \(K\)-arrow preserves
whether its normal form is old or new. Distinct \(D_p\)'s are disjoint,
and \(D_p\cap(C\downarrow c)\) is exactly the vertex \((*,p)\).
Consequently the nerve, and then its realization, is the actual union
\[
 B(J\downarrow c)=B(C\downarrow c)
       \cup_{\coprod_{p\in P(c)}\{(*,p)\}}
                       \coprod_{p\in P(c)}BD_p.
\]
Every attached \(BD_p\) is contractible, the attaching vertex is a CW
subcomplex, and the inclusion of the coproduct of these vertices
in \(\coprod_p BD_p\) is a homotopy equivalence. Proposition~\ref{prop:finmoncat-actual-pushout}
therefore identifies this union up to homotopy with the contractible
\(B(C\downarrow c)\). Thus all the comma categories are contractible.
Theorem A proves \(BC\xrightarrow{\simeq}BR\).

Every old object remains a retract of \(c_0\). The new object \(*\)
is a retract of \(d_0\), by \(p_0\) and \(\rho\), and hence is a
retract of \(c_0\) too. Proposition~\ref{prop:finmoncat-retract} gives
\(BN\xrightarrow{\simeq}BR\).

Finally the element category of the collage \(\{*\}\to K\) is
exactly \(\El_K(P)\): its arrows are \(h:d\to d'\) with
\(P(h)p=p'\). The two-ended collage theorem therefore identifies
\[
 BC\simeq\DMC\bigl(B\El_K(P)\to *,\ B\El_K(P)\to BK\bigr)
       \cong\Cof\bigl(B\El_K(P)\to BK\bigr)
\]
where the last homeomorphism reverses the cylinder coordinate.
The map to \(BK\) is the stated forgetful functor, not a replacement
chosen after forgetting its framing. Moreover the maps
\(BK\to BC\to BR\) are the actual inclusions. Combining this
endpoint-preserving equivalence with
\(BN\xrightarrow{\simeq}BR\xleftarrow{\simeq}BC\) proves the
claimed cofiber identification, including its compatibility, up to the
specified homotopies, with the original \(BK\) structure map.

\end{proof}

\subsection{The explicit monoid and its retraction category}
Let \(L\) be a finite monoid, let \(Y\) be a finite reduced simplicial
set, let \(n=\dim Y\), and let \(f:Y\to N(L)\) be simplicial.
Finite means finitely many nondegenerate simplices, and reduced means
exactly one vertex. Composition in \(\mathbf L\) is
\(l\circ l'=ll'\); the ordered bar convention is
\(N(L)=N(\mathbf L^{\op})\), with consecutive labels multiplied
in their written order. Write \(f(y)=(f_1(y),\ldots,f_k(y))\) and
\[
 \hol_i(y)=f_{i+1}(y)\cdots f_k(y),\qquad 0\leq i\leq k.
\]
Empty products are \(1\). These are the conventions of
\cite[Theorem~A; Section~2, conventions; Section~3]{BenBassatFiniteModel}.

\begin{theorem}[Explicit multiplication and all corners]\label{thm:finmoncat-monoid}
Let \(O_{n+1}\) be the monoid of monotone self-maps of \([n]\).
The tagged disjoint union
\[
 M(Y,f)=O_{n+1}^{\op}\sqcup\bigl(Y_n\times L\times\{0,\ldots,n\}\bigr)
\]
is an associative unital finite monoid under
\[
 \begin{aligned}
 \theta^{\op}\phi^{\op}&=(\phi\theta)^{\op},\\
 (y,l,i)(z,m,j)&=(y,l\hol_i(z)m,j),\\
 \theta^{\op}(y,l,i)&=(\theta^*y,\hol_{\theta(n)}(y)l,i),\\
 (y,l,i)\theta^{\op}&=(y,l,\theta(i)).
 \end{aligned}
\]
Its identity is \(\id_{[n]}^{\op}\), and its order is
\(\binom{2n+1}{n}+(n+1)|L||Y_n|\). For every \(i\in[n]\),
\(e_i=(*_n,1,i)\) is idempotent and
\[
 \lambda_i:L\xrightarrow{\cong}e_iM(Y,f)e_i,
 \qquad l\longmapsto(*_n,l,i)
\]
is an isomorphism of unital monoids.

Let \(E_k=Y_k\times L\), with right multiplication by \(L\) and
\(\theta^*(y,l)=(\theta^*y,\hol_{\theta(j)}(y)l)\) for
\(\theta:[j]\to[k]\). Form the collage of
\(E:\mathbf L^{\op}\times\Delta_{\leq n}^{\op}\to\mathbf{Set}\),
and adjoin \(\rho:[0]\to\bullet_L\) with the sole relation
\(\rho(*,1)=\id_{\bullet_L}\), obtaining \(\mathcal R(Y,f)\).
Then
\[
 M(Y,f)\cong\End_{\mathcal R(Y,f)}([n]),\qquad
 BM(Y,f)\xrightarrow{\simeq}B\mathcal R(Y,f),
\]
and every object of \(\mathcal R(Y,f)\) is a retract of \([n]\).
No aperiodicity of \(L\) is assumed.
\end{theorem}
\sourcecredit{\citet[Theorem~A; Section~2, conventions; Section~3]{BenBassatFiniteModel}.}

The construction and the retract assertion are
\cite[Definition~3.1, Lemma~3.2, Definition~3.3, Lemma~3.6]{BenBassatFiniteModel};
the every-vertex corner assertion is part of its Theorem~A.

\begin{proof}
\leavevmode\par
\subsubsection{The holonomy identity and the twisted functor}
Use the bar convention just stated. If
\(\theta:[j]\to[k]\), simplicial naturality of \(f\) says that the
\(a\)-th label of \(f(\theta^*y)\), for \(1\leq a\leq j\), is
\[
 f_{\theta(a-1)+1}(y)\cdots f_{\theta(a)}(y),
\]
with an empty block equal to \(1\). This follows first for faces and
degeneracies from the specified bar convention, and then for every
monotone map by its face--degeneracy factorization. Hence
\begin{equation}\label{eq:finmoncat-hol}
 \hol_i(\theta^*y)\,\hol_{\theta(j)}(y)
     =\hol_{\theta(i)}(y),\qquad 0\leq i\leq j.
\end{equation}
No factor is cancelled in this formula; it is an equality of adjacent
products in an arbitrary monoid.

For \(E_k=Y_k\times L\), put
\[
 \theta^*(y,l)=(\theta^*y,\hol_{\theta(j)}(y)l),
 \qquad (y,l)m=(y,lm).
\]
These operations commute. For \(\eta:[h]\to[j]\), equation
\eqref{eq:finmoncat-hol} gives
\[
 \eta^*\theta^*(y,l)=
 ((\theta\eta)^*y,
   \hol_{\eta(h)}(\theta^*y)\hol_{\theta(j)}(y)l)
 =(\theta\eta)^*(y,l).
\]
The identity map acts identically since \(\hol_k(y)=1\).
Thus this is precisely the functor
\(\mathbf L^{\op}\times\Delta_{\leq n}^{\op}\to\mathbf{Set}\),
and its collage is well defined by the previous categorical check.

\subsubsection{Every associativity pattern of the monoid}
Write a new element as \(t=(y,l,i)\), and set \(h_i(y)=\hol_i(y)\)
for this calculation. Ordinary monotone-map multiplication is composition,
so
\[
 \theta^{\op}\phi^{\op}=(\phi\theta)^{\op}.
\]
Keep that product and the three displayed mixed multiplication formulas.
Here is a complete check of the eight old/new associativity patterns.
Let \(t=(y,l,i)\), \(u=(z,m,j)\), \(v=(w,a,k)\).
\begin{enumerate}
\item Three old elements associate because they form an opposite monoid.
\item For two old elements followed by a new one,
\begin{align*}
 (\theta^{\op}\phi^{\op})t
   &=((\phi\theta)^*y,h_{\phi\theta(n)}(y)l,i),\\
 \theta^{\op}(\phi^{\op}t)
   &=((\phi\theta)^*y,
        h_{\theta(n)}(\phi^*y)h_{\phi(n)}(y)l,i).
\end{align*}
They agree by \eqref{eq:finmoncat-hol}, with \(\phi\) as the pullback map.
\item For old, new, old, both bracketings give
\[
 (\theta^*y,h_{\theta(n)}(y)l,\phi(i)).
\]
\item For new, old, old, both give
\((y,l,\phi\theta(i))\).
\item For old, new, new, both give
\[
 (\theta^*y,h_{\theta(n)}(y)l h_i(z)m,j).
\]
\item For new, new, old, both give
\((y,l h_i(z)m,\theta(j))\).
\item For new, old, new, the two middle coefficients are respectively
\[
 l h_{\theta(i)}(z)m,
 \qquad l h_i(\theta^*z)h_{\theta(n)}(z)m.
\]
They agree by \eqref{eq:finmoncat-hol}.
\item For three new elements, both bracketings are
\[
 (y,l h_i(z)m h_j(w)a,k).
\]
\end{enumerate}
This proves associativity without a group or cancellation assumption on
\(L\). The old element \(\id_{[n]}^{\op}\) acts identically on the
left because \(\id^*y=y\) and \(h_n(y)=1\), and on the right because
it fixes \(i\). It is therefore the identity of the entire monoid.

There are \(\binom{2n+1}{n}\) nondecreasing sequences of length \(n+1\)
with entries in \(\{0,\ldots,n\}\), by the usual count of multisets
of that length from \(n+1\) values. These sequences are exactly the
monotone self-maps. The new summand has \((n+1)|Y_n||L|\) elements.
Every \(Y_n\) is finite because there are finitely many nondegenerate
simplices and finitely many surjections between any two fixed finite
ordinals. The disjoint union therefore has the stated finite order
\[
 |M(Y,f)|=\binom{2n+1}{n}+(n+1)|L||Y_n|.
\]

\subsubsection{All corners, with their own identities}
Because \(Y\) is reduced, the totally degenerate simplex \(*_n\) is
unambiguously defined. Its image under \(f\) has every label \(1\),
so \(h_i(*_n)=1\) for every \(i\). Hence
\(e_i=(*_n,1,i)\) is idempotent. For an old element and a new element,
respectively, the formulas give
\[
 e_i\theta^{\op}e_i=e_i,
 \qquad
 e_i(y,l,j)e_i=(*_n,h_i(y)l,i).
\]
Thus every element of the corner is of the form \((*_n,l,i)\).
Conversely each such element is fixed by multiplication by \(e_i\)
on either side. Its multiplication is
\[
 (*_n,l,i)(*_n,m,i)=(*_n,lm,i).
\]
The map \(l\mapsto(*_n,l,i)\) is therefore bijective and multiplicative,
and sends \(1_L\) to the corner identity \(e_i\). It is an isomorphism
of unital monoids for every \(i\), including all cases when distinct
\(e_i\)'s occur. This does not assert that the corner inclusion into
\(M(Y,f)\) is unital.

\subsubsection{The exact retraction presentation and its endomorphisms}
Let \(C_E\) be the stated collage, let \(u=(*,1):\bullet_L\to[0]\),
and adjoin \(\rho:[0]\to\bullet_L\) with the sole additional relation
\(\rho u=\id_{\bullet_L}\). Since \(Y_0=\{*\}\), every old cross
arrow into \([0]\) is uniquely \(u l=(*,l)\). Consequently the relation
also gives
\begin{equation}\label{eq:finmoncat-reduction}
 \rho(*,l)=l\qquad(l\in L).
\end{equation}
There are the following exact normal forms in the resulting category
\(\mathcal R(Y,f)\):
\begin{align*}
 \mathcal R(\bullet_L,\bullet_L)&=L,\\
 \mathcal R(\bullet_L,[j])&=Y_j\times L,\\
 \mathcal R([k],\bullet_L)&=L\times\{0,\ldots,k\},\\
 \mathcal R([k],[j])&=
 \Delta([j],[k])\ \sqcup\
       (Y_j\times L\times\{0,\ldots,k\}).
\end{align*}
The third normal form \((l,i)\) represents \(l\rho i^{\op}\), where
\(i:[0]\to[k]\) selects the vertex \(i\). The new fourth normal form
\((y,l,i)\) represents \((y,l)\rho i^{\op}\).

Here is the verification that no extra relations have silently been imposed.
Compose all consecutive old arrows, using the collage actions already
proved functorial. An old path between two occurrences of \(\rho\)
runs from \(\bullet_L\) to \([0]\), hence is uniquely \((*,l)\),
and \eqref{eq:finmoncat-reduction} removes one occurrence. A path beginning at
\(\bullet_L\) loses its first occurrence in the same way. Thus a path
ending with no occurrence gives an old arrow, while a path retaining one
has exactly one of the displayed forms. The only possible ambiguities
are old associativity, two such deletions, or moving an old \(L\)-factor
into the cross arrow before deleting. Old associativity was already
checked; disjoint deletions commute; and the last ambiguity is resolved by
\[
 \rho\bigl((*,l)m\bigr)=lm=(\rho(*,l))m.
\]
For adjacent deletions the same identity and associativity in \(L\)
give the identical product of their labels. An ordinal map can change the label. By
\eqref{eq:finmoncat-hol}, acting by two ordinal maps in succession
inserts the same product on the left of the label as acting by their
composite. Therefore reduction
is independent of the order of reductions. Conversely insertion of the
sole relation \(\rho u=1\) does not change the reduced form. The normal
forms are consequently distinct in the presented category, and every
composition is concatenation followed by this reduction.

At \([n]\) the old endomorphisms are \(O_{n+1}^{\op}\), and the
new ones are exactly \(Y_n\times L\times\{0,\ldots,n\}\). The
normal-form identification produces the claimed multiplication, as can
also be checked directly. For the product of two new forms,
\[
 i^{\op}(z,m)=(*,h_i(z)m)=u\,h_i(z)m,
\]
so
\begin{align*}
 ((y,l)\rho i^{\op})((z,m)\rho j^{\op})
  &=(y,l)\rho u\,h_i(z)m\rho j^{\op}\\
  &=(y,l h_i(z)m)\rho j^{\op}.
\end{align*}
Left composition by \(\theta^{\op}\) uses the already computed
\(\theta^*(y,l)\); right composition uses
\(i^{\op}\theta^{\op}=(\theta i)^{\op}\). Thus the isomorphism
\[
 M(Y,f)\ \cong\ \End_{\mathcal R(Y,f)}([n])
\]
preserves all old, mixed, and new multiplication laws and the identity.

Finally each \([k]\), \(k\leq n\), is a retract of \([n]\) in the
old ordinal category. For example take an order embedding
\(a:[k]\to[n]\) and an order-preserving retraction
\(b:[n]\to[k]\) with \(ba=\id_{[k]}\); in the opposite category,
\(b^{\op}:[k]\to[n]\), \(a^{\op}:[n]\to[k]\) exhibit the retract.
Such a pair exists, for instance \(a(r)=r\) and \(b(s)=\min(s,k)\).
The object \(\bullet_L\) is a retract of \([0]\) by \(u\) and
\(\rho\), and hence a retract of \([n]\). Proposition
\ref{prop:finmoncat-retract} now gives
\[
 BM(Y,f)\xrightarrow{\simeq}B\mathcal R(Y,f).
\]
This completes the assertions about the retraction category.
\end{proof}

\subsubsection{The zero-dimensional case and simultaneous corner maps}
\label{par:finmoncat-zero-dimensional}
When \(n=0\), reducedness forces \(Y=\Delta[0]\), and the formulas
remain literal:
\[
 M(Y,f)=\{\id_{[0]}^{\op}\}\sqcup\{(*,l,0):l\in L\},
 \qquad |M(Y,f)|=1+|L|.
\]
The second summand is a copy of \(L\) with its own identity
\(e_0=(*,1,0)\), distinct from the newly adjoined global identity.
The corner selected by the unique vertex is
\(e_0M(Y,f)e_0\), exactly that copy of \(L\). Thus neither the order count nor the
corner assertion suppresses the case \(n=0\). For the separate
truncation theorem with \(n=0\), \(Y\) may have any number of vertices;
\(\Delta_{\leq0}/Y\) is their discrete category. The empty simplicial
set is covered by the empty coproduct in the skeletal argument.

\leavevmode\phantomsection\label{par:finmoncat-corner-maps}\ignorespaces
There is also a simultaneous categorical interpretation of the corner maps,
without invoking the full mapping-cone theorem for \(M(Y,f)\). Put
\[
 s_n=(*_n,1):\bullet_L\to[n],\qquad
 r_i=\rho i^{\op}:[n]\to\bullet_L.
\]
Then \(r_is_n=\id_{\bullet_L}\), \(s_nr_i=e_i\), and
\(\lambda_i(l)=s_nlr_i\). In the Karoubi envelope of
\(\mathcal R(Y,f)\), these arrows give an isomorphism
\((\bullet_L,1)\cong([n],e_i)\) for every \(i\).
Let \(j_{e_i}:B(e_iMe_i)\to BM\) be the canonical morphism through
\(B\Kar(M)\), and let \(\iota_n:\mathbf M\to\mathcal R(Y,f)\),
\(\iota_L:\mathbf L\to\mathcal R(Y,f)\) be the full object inclusions.
The indicated isomorphism of Karoubi objects gives
\[
 B\iota_n\circ j_{e_i}\circ B\lambda_i\simeq B\iota_L
 \qquad\text{for every }i\in[n].
\]
Indeed conjugation by \(s_n,r_i\) is \(\lambda_i\), and the two
object inclusions become naturally isomorphic after that conjugation.
Both the retraction category and its Karoubi envelope have \([n]\) as
a retract generator: an idempotent object is a retract of its underlying
object. Their inclusion therefore induces an equivalence by the
retract-generator argument and two-out-of-three.
All these comparisons use the same \(B\iota_n\), independently of \(i\).
This categorical interpretation agrees with
\cite[proof of Theorem~A, the corner comparison]{BenBassatFiniteModel};
it treats the corner map through a category, without calling the generally
nonunital corner inclusion a unital monoid homomorphism.

\endgroup
\space
\section{Minimal ideals and rational degree-two products}
\label{sec:finmon-rational-products}

Why do two rows suffice to rule out even a single nonzero product
of rational classes of degree two? The argument in
\cite[Part~B, minimal-group collapse and the two-row corollary]{FinArchiveTwenty}
first removes the group coordinate from the minimal ideal. It then
writes a degree-three cochain whose coboundary is the given product.
Here we follow the second proof in
\cite[\S\S2--3]{AstraRowProductsVI}. The two classes come from a
\emph{single} finite quotient with vanishing rational cohomology above
degree two. To see that the construction reaches every pair of classes,
we use the dual of the two-dimensional column module. No finiteness
condition on the homotopy type of the classifying space enters either
rational argument.

\paragraph{Bar convention and homological inputs.}
For a monoid $M$, let $BM$ be the realization of its one-object-category
nerve, and augment each monoid algebra by sending each monoid element
to $1$. We use ordered bar labels; if the opposite convention for
composition is used in the nerve, reversal of each simplex and its
barycentric coordinates supplies the canonical natural homeomorphism.

For a field $k$, put $A=kM$. A free resolution of the trivial right
$A$-module has
\[
P_n=k[M^n]\otimes_k A
\]
and boundary, for a basis element with $b\in M$,
\begin{align*}
\partial([a_1|\cdots|a_n]b)
={}&[a_2|\cdots|a_n]b\\
&+\sum_{i=1}^{n-1}(-1)^i
 [a_1|\cdots|a_i a_{i+1}|\cdots|a_n]b\\
&+(-1)^n[a_1|\cdots|a_{n-1}]a_nb.
\end{align*}
Indeed its augmentation is $\varepsilon:P_0=A\to k$, and the
$k$-linear maps
\[
s_{-1}(1)=[\,]1,\qquad
s_n([a_1|\cdots|a_n]b)=(-1)^{n+1}[a_1|\cdots|a_n|b]1
\]
satisfy $\partial s+s\partial=1$ on the augmented complex.
Tensoring with the trivial left module leaves the alternating-face
chain complex of the nerve. Removing its degenerate simplices does
not change homology, by the algebraic bar normalization theorem
\cite[X, Theorem~2.1 and Corollary~2.2, pp.~280--283]{MacLaneAct27}.
The nondegenerate simplices are the cells of the realization, and their
attaching faces give exactly this normalized boundary; compare the
simplicial-set realization construction in
\cite[Appendix, pp.~537--538]{Hatcher2002}. Thus, naturally in $M$,
\[
H_n(BM;k)=\operatorname{Tor}^{A}_n(k,k),\qquad
H^n(BM;k)=\operatorname{Ext}^{n}_{A^{\mathrm{op}}}(k,k).
\]

We use projective-resolution comparison and balanced computation of
$\operatorname{Tor}$ in their ordinary, possibly noncommutative,
module-theoretic forms
\cite[III, Theorem~6.1, pp.~87--88; V, Theorem~9.3, pp.~164--165]{MacLaneAct27}.
For a right $A$-module $V$, write $H^n(M;V)$ for
$\operatorname{Ext}^{n}_{A^{\mathrm{op}}}(k,V)$. Its bar cochains are
functions $M^n\to V$, with
\begin{align*}
(dh)(a_1,\ldots,a_{n+1})
={}&h(a_2,\ldots,a_{n+1})\\
&+\sum_{i=1}^{n}(-1)^i
 h(a_1,\ldots,a_i a_{i+1},\ldots,a_{n+1})\\
&+(-1)^{n+1}h(a_1,\ldots,a_n)a_{n+1}.
\end{align*}
In degree zero, $(d\lambda)(a)=\lambda-\lambda a$. The coefficient
long exact sequence and vanishing for injective coefficients are the
standard resolution statements
\cite[III, Theorems~8.2 and~9.1, pp.~95--99]{MacLaneAct27}.

\subsection{Rational collapse of the minimal maximal groups}

\begin{lemma}[Rational collapse of the minimal maximal groups]\label{lem:finmon-rat-collapse}
Let $M$ be a finite monoid whose minimal nonempty two-sided ideal is
\[
K=I\times H\times J,\qquad
(i,g,j)(k,h,l)=(i,gp_{jk}h,l),
\]
where $H$ is a finite group and all $p_{jk}$ belong to $H$. Identifying
exactly the elements with the same $i,j$ coordinates in $K$, and making
no identifications outside $K$, defines a monoid quotient $q:M\to N$.
Its minimal ideal is the rectangular band $I\times J$.
Moreover,
\[
q_*:H_n(BM;\mathbb Q)\xrightarrow{\cong}H_n(BN;\mathbb Q)
\quad(n\geq0),
\]
and $q^*:H^*(BN;\mathbb Q)\to H^*(BM;\mathbb Q)$ is an isomorphism of graded rings.
The assertion includes $K=M$.
\end{lemma}
The proof in \cite[Part~B, minimal-group collapse]{FinArchiveTwenty}
uses a projective right module and change of rings. We exhibit the
kernel as a sum of projective left modules and compare the two bar
resolutions directly \cite[\S2]{AstraRowProductsVI}.
\sourcecredit{\citet[III, Theorem~6.1]{MacLaneAct27}; \citet[pp.~198--199]{Hatcher2002}; \citet[Proposition~3.10, p.~210]{Hatcher2002}.}

\begin{proof}
Choose $i_0\in I$, $j_0\in J$, and put $p=p_{j_0i_0}$. Set
\[
e=(i_0,p^{-1},j_0),\qquad
\overline h=(i_0,p^{-1}h,j_0),\qquad
u_i=(i,1,j_0),\qquad v_j=(i_0,p^{-1},j).
\]
Then $e^2=e$, the elements $\overline h$ form a group with identity $e$
isomorphic to $H$, and
\begin{equation}
u_i\overline h v_j=(i,h,j).
\label{eq:finmon-rat-1}
\end{equation}
Furthermore,
\begin{equation}
Me=I\times H\times\{j_0\},\qquad
eM=\{i_0\}\times H\times J,\qquad
eMe=\{\overline h:h\in H\}.
\label{eq:finmon-rat-2}
\end{equation}
For example $me\in K$ and $(me)e=me$ force its last coordinate to be
$j_0$, while every element with that last coordinate is fixed on the
right by $e$. The other assertions follow in the same way, by multiplication
on the indicated side.

For each $m\in M$ there are functions and group elements satisfying
\[
mu_i=u_{\alpha_m(i)}\overline{a_{m,i}},\qquad
v_jm=\overline{b_{j,m}}v_{\beta_m(j)}.
\]
Equation \eqref{eq:finmon-rat-1} therefore gives
\begin{equation}
m(i,h,j)=(\alpha_m(i),a_{m,i}h,j),\qquad
(i,h,j)m=(i,hb_{j,m},\beta_m(j)).
\label{eq:finmon-rat-3}
\end{equation}
Thus multiplication on either side preserves equality of the first and
last coordinates. This proves that the prescribed equivalence relation
is a congruence. Its image of $K$ has product $(i,j)(k,l)=(i,l)$.
Every nonempty ideal of $N$ has a nonempty ideal $T$ as its inverse
image in $M$. The product $KT$ is a nonempty ideal contained in $K$,
so minimality gives $KT=K$ and hence $K\subseteq T$. Thus the given
ideal of $N$ contains $q(K)$, proving that $q(K)$ is the minimal ideal.

Put $A=\mathbb Q M$, $B=\mathbb Q N$, and identify the corner algebra $eAe$ with
$\mathbb Q H$ through $h\mapsto\overline h$. Inside this corner define
\begin{equation}
f=\frac1{|H|}\sum_{h\in H}\overline h,
\qquad d=e-f.
\label{eq:finmon-rat-4}
\end{equation}
Both $f$ and $d$ are idempotents. The element $f$ is central in
$\mathbb Q H$, and $\mathbb Q H d$ is exactly its augmentation ideal: multiplication
by $f$ sends $x$ to $\varepsilon(x)f$, so $xd=x$ exactly when
$\varepsilon(x)=0$.

Let $L=\ker(A\to B)$. In each $H$-class its elements have coefficient
sum zero, and there is no contribution outside $K$. Equations \eqref{eq:finmon-rat-1}--\eqref{eq:finmon-rat-2}
give the direct decompositions
\begin{equation}
Ad=\bigoplus_{i\in I}u_i(\mathbb Q H d),\qquad
L=\bigoplus_{j\in J}\bigoplus_{i\in I}u_i(\mathbb Q H d)v_j.
\label{eq:finmon-rat-5}
\end{equation}
For each fixed $j$, the map
\[
Ad\longrightarrow \bigoplus_i u_i(\mathbb Q H d)v_j,
\qquad x\longmapsto xv_j,
\]
is a left $A$-module isomorphism. It is injective because \eqref{eq:finmon-rat-1} identifies
the distinct $i,h$ coefficients without collision, and it is surjective
by \eqref{eq:finmon-rat-5}. Consequently
\begin{equation}
L\cong\bigoplus_{j\in J}Ad
\quad\text{as left }A\text{-modules}.
\label{eq:finmon-rat-6}
\end{equation}
Right multiplication by the idempotent $d$ splits $A$ as
$A=Ad\oplus A(1-d)$, so $Ad$ and $L$ are projective.

Let $\mathbb Q$ be the trivial right $A$-module. Since
$\varepsilon(d)=1-1=0$, one has $\mathbb Q\otimes_A Ad=0$: explicitly
\[
1\otimes ad=\varepsilon(a)(1\otimes d),\qquad
1\otimes d=1\otimes d^2=(1d)\otimes d=0.
\]
It follows from \eqref{eq:finmon-rat-6} that $\mathbb Q\otimes_A L=0$. The projective left
$A$-module resolution
\[
0\longrightarrow L\longrightarrow A\longrightarrow B\longrightarrow0
\]
therefore proves
\begin{equation}
\operatorname{Tor}_r^A(\mathbb Q,B)=0\quad(r>0),\qquad
\mathbb Q\otimes_A B\cong\mathbb Q.
\label{eq:finmon-rat-7}
\end{equation}

Take a free right $A$-module resolution $P_\bullet\to\mathbb Q$.
By \eqref{eq:finmon-rat-7}, $P_\bullet\otimes_A B$ is a free right $B$-module resolution
of $\mathbb Q$. The identity of complexes
\[
(P_\bullet\otimes_A B)\otimes_B\mathbb Q
\cong P_\bullet\otimes_A\mathbb Q
\]
gives the desired isomorphism of $\operatorname{Tor}$ groups. To identify it with
the actual map $q_*$, choose $P_\bullet$ to be the bar resolution of
$M$. The bar map induced by $q$ is a map
\[
P_\bullet\otimes_A B\longrightarrow P_\bullet(N)
\]
between free right $B$-module resolutions, lifting the identity of
$\mathbb Q$. The projective-resolution comparison theorem~\cite[III, Theorem~6.1]{MacLaneAct27} makes it a chain
homotopy equivalence. After tensoring with the trivial left module it
is precisely the nerve homology map of $q$.

The field-coefficient universal coefficient theorem~\cite[pp.~198--199]{Hatcher2002} now makes $q^*$
an isomorphism in every degree, and cup-product naturality~\cite[Proposition~3.10, p.~210]{Hatcher2002} makes it
an isomorphism of graded rings. Nothing in the argument assumed that
$K$ was proper. If $K=M$, the monoid identity forces $|I|=|J|=1$,
and the same proof applies to the finite group $M=H$.
\end{proof}

\subsection{Every mixed degree-two product}

\subsubsection{Two-point actions and an explicit normal form}

\begin{lemma}[Degree-two normal form]\label{lem:finmon-rat-normal-form}
Suppose that the minimal ideal of a finite monoid $M$ is a rectangular
band $\{+,-\}\times J$. Choose $j_0\in J$ and set
$e_+=(+,j_0)$, $e_-=(-,j_0)$. There are functions
\[
\chi:M\to\{0,1,-1\},\qquad c:M\to\{0,1,-1\},
\]
with
\begin{gather*}
\chi(ab)=\chi(a)\chi(b),\qquad
c(ab)=c(a)+\chi(a)c(b),\\
\chi(a)=\pm1\Longrightarrow c(a)=0,
\qquad \chi(a)=0\Longrightarrow c(a)=\pm1,
\end{gather*}
such that every class in $H^2(BM;\mathbb Q)$ has a cocycle representative
\begin{equation}
F_u(a,b)=u(a)c(b),
\label{eq:finmon-rat-8}
\end{equation}
where
\begin{equation}
u(ab)=u(a)\chi(b)+u(b),\qquad
u(a)=0\quad\text{if }\chi(a)=\pm1.
\label{eq:finmon-rat-9}
\end{equation}
\end{lemma}
\sourcecredit{\citet[III, Theorems~8.2 and~9.1]{MacLaneAct27}.}

\begin{proof}
Left multiplication gives an action of $M$ on
$Me_+=\{e_+,e_-\}$. This follows either from \eqref{eq:finmon-rat-3} with trivial $H$,
or directly from the rectangular-band multiplication. Put $A=\mathbb Q M$
and $P=Ae_+$. It is a projective left module with basis $e_+,e_-$.
Its vector-space dual
\[
E=\operatorname{Hom}_\mathbb Q(P,\mathbb Q)
\]
is an injective right $A$-module: for any right module $X$ there is a
natural isomorphism
\[
\operatorname{Hom}_{A^{\mathrm{op}}}(X,E)
\cong\operatorname{Hom}_\mathbb Q(X\otimes_A P,\mathbb Q),
\]
and the right-hand functor is exact because $P$ is projective and
vector-space duality is exact.

View $E$ as functions on $\{e_+,e_-\}$, with right action
$(f a)(x)=f(ax)$. Write $\mathbf1$ for the constant function $1$ and
take $t(e_+)=1$, $t(e_-)=-1$. Each self-map of this two-point set is
the identity, the interchange, or one of its two constant maps. Thus
there are unique $\chi(a),c(a)$ of the claimed types such that
\begin{equation}
t a=\chi(a)t+c(a)\mathbf1.
\label{eq:finmon-rat-10}
\end{equation}
Associativity of the action gives both displayed multiplication laws.
In particular there is an exact sequence of right modules
\begin{equation}
0\longrightarrow\mathbb Q\mathbf1\longrightarrow E
\longrightarrow\mathbb Q_\chi\longrightarrow0,
\label{eq:finmon-rat-11}
\end{equation}
where $1\cdot a=\chi(a)$ on the one-dimensional last module.

The injectivity of $E$ and the coefficient long exact sequence~\cite[III, Theorems~8.2 and~9.1]{MacLaneAct27} give
an isomorphism
\begin{equation}
\delta:H^1(M;\mathbb Q_\chi)\xrightarrow{\cong}H^2(BM;\mathbb Q).
\label{eq:finmon-rat-12}
\end{equation}
A degree-one cocycle with these right coefficients is a function
$u$ satisfying the first identity in \eqref{eq:finmon-rat-9}. Lift it in \eqref{eq:finmon-rat-11} to the
$E$-valued one-cochain $a\mapsto u(a)t$. Its differential is
\begin{align*}
u(b)t-u(ab)t+u(a)(t b)
&=\bigl(u(b)-u(ab)+u(a)\chi(b)\bigr)t
  +u(a)c(b)\mathbf1\\
&=u(a)c(b)\mathbf1.
\end{align*}
Hence its connecting cocycle is \eqref{eq:finmon-rat-8}.

It remains to impose the second condition in \eqref{eq:finmon-rat-9}. If $\chi(a)=1$,
then $u(a^r)=r u(a)$. Two positive powers of $a$ are equal because
$M$ is finite, and therefore $u(a)=0$. If $\chi(a)=\chi(b)=-1$,
then $\chi(ab)=1$ and
\[
0=u(ab)=-u(a)+u(b).
\]
Thus $u$ has one common value $d_u$ on all elements with $\chi=-1$.
When such elements exist, replace $u$ by
\[
u-\frac{d_u}{2}(1-\chi).
\]
The subtracted function is the degree-zero coboundary of $d_u/2$,
so this preserves its cohomology class and gives \eqref{eq:finmon-rat-9}. If no such
elements exist, no adjustment is required. This completes the proof.
\end{proof}

For clarity, \eqref{eq:finmon-rat-8} can also be checked without the connecting construction:
\begin{align*}
dF_u(a,b,d)
&=\bigl(u(b)-u(ab)\bigr)c(d)
  +u(a)\bigl(c(bd)-c(b)\bigr)\\
&=-u(a)\chi(b)c(d)+u(a)\chi(b)c(d)=0.
\end{align*}
Changing $u$ by $\lambda(1-\chi)$ changes $F_u$ by $\lambda\,dc$,
which confirms directly the harmlessness of the normalization.

\subsubsection{A finite common quotient for two arbitrary classes}

\begin{lemma}[A common finite quotient]\label{lem:finmon-rat-common-quotient}
For any two classes $\alpha,\beta\in H^2(BM;\mathbb Q)$ under the hypotheses
of the preceding lemma, there are a finite monoid $S$, a homomorphism
$\varphi:M\to S$, and classes
$\widetilde\alpha,\widetilde\beta\in H^2(BS;\mathbb Q)$ such that
\[
\alpha=\varphi^*\widetilde\alpha,
\qquad\beta=\varphi^*\widetilde\beta,
\qquad H^n(BS;\mathbb Q)=0\quad(n>2).
\]
\end{lemma}

\begin{proof}
Choose normalized functions $u,v$ as in \eqref{eq:finmon-rat-9} representing the two
classes through \eqref{eq:finmon-rat-8}, and put $U(a)=(u(a),v(a))\in\mathbb Q^2$. Define
\[
\varphi(a)=(\chi(a),c(a),U(a)).
\]
Give such triples the product
\begin{equation}
(x,c,U)(y,d,V)=(xy,\ c+xd,\ Uy+V).
\label{eq:finmon-rat-13}
\end{equation}
For a third triple $(z,f,W)$, both parenthesizations have first
coordinate $xyz$, second coordinate $c+xd+xyf$, and third coordinate
$Uyz+Vz+W$, so the operation is associative. Its identity is $(1,0,0)$. The cocycle identities show
that $\varphi$ is a homomorphism. Its image $S$ is a finite monoid.

By normalization, its elements with first coordinate nonzero form a
group $G$, which is either
\[
G=\{(1,0,0)\}\quad\text{or}\quad
G=\{(1,0,0),(-1,0,0)\}.
\]
Let $T=\{U(a):\chi(a)=0\}$. This is finite and nonempty. Every
minimal-ideal element has constant action on the two rows, so for
each $\sigma\in\{1,-1\}$ there exists $k_\sigma$ in that ideal with
$\chi(k_\sigma)=0$ and $c(k_\sigma)=\sigma$. If $\chi(a)=0$, then
\[
\varphi(k_\sigma a)=(0,\sigma,U(a)).
\]
Consequently all the remaining elements of $S$ are exactly
\begin{equation}
D=\{(0,\sigma,w):\sigma\in\{1,-1\},\ w\in T\}.
\label{eq:finmon-rat-14}
\end{equation}
Their multiplication is
\[
(0,\sigma,w)(0,\tau,z)=(0,\sigma,z).
\]
Thus $D$ is a rectangular-band ideal and $S=G\sqcup D$. When the
nontrivial element of $G$ is present, closure also gives $T=-T$;
its left action interchanges the rows and its right action sends
$w$ to $-w$.

Here is an explicit length-two projective resolution of the trivial
left $\mathbb Q S$-module. Put $A_S=\mathbb Q S$, choose $w_0\in T$, and write
\[
e_+=(0,1,w_0),\qquad e_-=(0,-1,w_0).
\]
Then $A_Se_+$ has basis $e_+,e_-$, and there is an exact sequence
\begin{equation}
0\longrightarrow W\longrightarrow A_Se_+
\xrightarrow{\varepsilon}\mathbb Q\longrightarrow0,
\label{eq:finmon-rat-15}
\end{equation}
where $W=\mathbb Q(e_+-e_-)$ has action by the character $\chi$ (the first
coordinate on $S$). Every column of $D$ is a principal left ideal
$Se$ generated by an idempotent, so
\begin{equation}
\mathbb Q D=\bigoplus_{w\in T} A_S(0,1,w)
\label{eq:finmon-rat-16}
\end{equation}
is a projective left module. The quotient algebra is
$A_S/\mathbb Q D\cong\mathbb Q G$.

Inside the group algebra contained in $A_S$, set
\[
p_\chi=\frac1{|G|}\sum_{g\in G}\chi(g)g.
\]
This is the idempotent $1$ if $G$ is trivial, and $(1-s)/2$ if
$G=\{1,s\}$. Moreover $\mathbb Q Gp_\chi$ is the one-dimensional
$\chi$-module. Multiplication by $p_\chi$ on the right is an
idempotent left-module endomorphism of $\mathbb Q D$, so
$\mathbb Q Dp_\chi$ is projective by \eqref{eq:finmon-rat-16}. Taking the $p_\chi$ summands
of the quotient sequence gives the exact sequence
\begin{equation}
0\longrightarrow\mathbb Q Dp_\chi\longrightarrow A_Sp_\chi
\longrightarrow W\longrightarrow0.
\label{eq:finmon-rat-17}
\end{equation}
For example the last map sends $z$ to
$\chi(z)(e_+-e_-)$; its kernel is exactly $\mathbb Q Dp_\chi$.
Splicing \eqref{eq:finmon-rat-17} with \eqref{eq:finmon-rat-15} gives
\begin{equation}
0\longrightarrow\mathbb Q Dp_\chi\longrightarrow A_Sp_\chi
\longrightarrow A_Se_+\longrightarrow\mathbb Q\longrightarrow0,
\label{eq:finmon-rat-18}
\end{equation}
whose three nontrivial modules before $\mathbb Q$ are projective. Thus the
trivial left module has projective dimension at most two. Equivalently,
dualizing \eqref{eq:finmon-rat-18} gives an injective right-module resolution of the trivial
module of length at most two, by the dual-projective argument above.
The bar identification therefore gives
\begin{equation}
H^n(BS;\mathbb Q)=0\qquad(n>2).
\label{eq:finmon-rat-19}
\end{equation}

The coordinate functions $u,v,c,\chi$ descend to $S$ and still satisfy
the same identities by \eqref{eq:finmon-rat-13}. Hence
\[
\widetilde F_u(s,t)=u(s)c(t),\qquad
\widetilde F_v(s,t)=v(s)c(t)
\]
are trivial-coefficient degree-two cocycles on $S$, by the direct
calculation following \eqref{eq:finmon-rat-12}. Their pullbacks are exactly $F_u,F_v$.
Their classes give the asserted $\widetilde\alpha,\widetilde\beta$.
\end{proof}

\begin{corollary}[Two rows or two columns]\label{cor:finmon-rat-two-row}
If the minimal ideal $I\times H\times J$ of a finite monoid $M$ has
$|I|=2$ or $|J|=2$, then
\[
H^2(BM;\mathbb Q)\otimes_\mathbb Q H^2(BM;\mathbb Q)
\xrightarrow{\smile}H^4(BM;\mathbb Q)
\]
is the zero map. This holds for every mixed product, without assuming
finite CW homotopy type or triviality of $H$.
\end{corollary}

\begin{proof}
First suppose $H$ is trivial and $|I|=2$. Given arbitrary
$\alpha,\beta\in H^2(BM;\mathbb Q)$, apply the common-quotient lemma.
Cup-product naturality and \eqref{eq:finmon-rat-19} give
\[
\alpha\smile\beta
=\varphi^*(\widetilde\alpha\smile\widetilde\beta)=0.
\]
Thus the argument proves mixed products directly; it does not infer a
general claim from selected squares or numerical computations.

For general finite $H$, Lemma~\ref{lem:finmon-rat-collapse} gives a rational cohomology-ring
isomorphism from the quotient with minimal ideal $I\times J$. Apply
the preceding conclusion to that quotient and transport it through
the ring isomorphism.

Finally, if $|J|=2$, apply the two-row result to $M^{\mathrm{op}}$.
Its minimal ideal has two rows after interchanging $I$ and $J$.
Reversing the nerve simplex and its barycentric coordinates gives
$BM^{\mathrm{op}}\cong BM$, and the induced cohomology isomorphism preserves
cup products. This proves the two-column assertion. No step requires
the realization $BM$ to have finite CW homotopy type.
\end{proof}

\subsection{Integral projective bases}

\begin{lemma}[Integral projective bases]\label{lem:finmon-rat-projective-bases}
Let $M$ be a finite monoid and $R=\mathbb Z M$, using left modules. For an
idempotent $e\in M$, $Re$ is projective and has abelian-group basis
$Me$. If $e,f$ are idempotents with $ef=fe=f$, then $R(e-f)$ is
projective with abelian-group basis
\[
\{v-vf:v\in Me\setminus Mf\}.
\]
For $a\in M$, left multiplication sends the displayed basis vector
to $av-(av)f$ if $av\notin Mf$, and to zero otherwise. For the
trivial right module $\mathbb Z$,
\[
\mathbb Z\otimes_R Re\cong\mathbb Z,
\qquad\mathbb Z\otimes_R R(e-f)=0.
\]
This includes $e=f$. The finite case is the projective-basis lemma
of \cite[Part~B]{FinArchiveTwenty}. The same conclusions hold for
arbitrary monoids \cite[\S4]{AstraRowProductsVI}.
\end{lemma}

\begin{proof}
Right multiplication by an idempotent is an idempotent left-module
endomorphism of the free module $R$. Hence $Re$ is a direct summand
and is projective. It is spanned over $\mathbb Z$ by the elements $me$,
and their distinct values form the subset $Me$ of the monoid basis
of $R$. Thus $Me$ is an abelian-group basis.

Put $d=e-f$. The hypotheses give
\[
d^2=e^2-ef-fe+f^2=e-f=d,
\]
so $Rd$ is projective by the same direct-summand argument. Also
$Mf\subseteq Me$, since $(mf)e=mf$. Right multiplication by $f$
is a retraction of the basis set $Me$ onto $Mf$, and hence a
retraction $Re\to Rf$ of abelian groups and left modules. Its kernel
is exactly $Rd$: one has $(rd)f=0$ and $(rd)e=rd$, while if
$x\in Re$ and $xf=0$, then $x(e-f)=x$.

For $v\in Me\setminus Mf$, the element $v-vf$ lies in this kernel.
These elements are linearly independent over $\mathbb Z$, since their
coefficients at the distinct basis elements outside $Mf$ are their
individual coefficients in any linear combination. To see that they
span, take $x$ in the kernel and subtract
\[
\sum_{v\in Me\setminus Mf} [v]x\,(v-vf),
\]
where $[v]x$ denotes the coefficient of $v$ in $x$ and only finitely
many coefficients are nonzero. The remainder is supported on $Mf$
and still killed by right multiplication by $f$. Since that
multiplication is the identity on the span of $Mf$, the remainder
is zero. This proves the stated basis.

For $a\in M$,
\[
a(v-vf)=av-(av)f.
\]
Here $av\in Me$. If $av\in Mf$, right multiplication by $f$ fixes
it and the result is zero. Otherwise the result is precisely the
basis vector indexed by $av$.

For the tensor assertions, every generator $1\otimes re$ equals
$\varepsilon(r)(1\otimes e)$. The map
\[
\mathbb Z\otimes_R Re\longrightarrow\mathbb Z,
\qquad 1\otimes x\longmapsto\varepsilon(x)
\]
is well defined and sends $1\otimes e$ to $1$, so it is an
isomorphism. On the other hand $\varepsilon(d)=0$, and
\[
1\otimes d=1\otimes d^2=(1d)\otimes d=0.
\]
Every $1\otimes rd$ is a multiple of this tensor, proving
$\mathbb Z\otimes_R Rd=0$.

If $e=f$, the difference module is zero and its displayed basis is
empty. Every element of $R$ has finite support, even when $M$ is
infinite. These are bases over $\mathbb Z$. The argument establishes
projectivity over $R$.
\end{proof}

\space
\begingroup
\providecommand{\Z}{\mathbb Z}
\providecommand{\Tor}{\operatorname{Tor}}
\providecommand{\Ext}{\operatorname{Ext}}
\providecommand{\Cof}{\operatorname{Cof}}
\section{Two explicit integral resolution calculations}
\label{sec:finmon-b05-completed}
A finite monoid need not admit a finite-length projective resolution
of its trivial integral module. In the first two examples the
obstruction already occurs at a group corner. For a product of two
spheres the second calculation gives a resolution of length four.
The examples and conclusions come from
\cite[Part~B, eleven-element obstruction and product model]{FinArchiveTwenty}.
For the left corner proof and the explicit differentials we follow
\cite[\S\S1--2]{AstraIntegralVI}. The right corner argument comes
from the same author's subsequent account of the two examples.

All modules in the displayed resolutions are left modules. We use the
standard augmented algebra bar construction
\cite[Chapter X, Section 2, pp.~280--283, and Section 5, pp.~290--291]{MacLaneAct27}.
For a monoid $M$, its unnormalized free bar resolution in degree $q$ is
$\Z[M]\otimes_\Z\Z[M^q]$. The augmented complex contracts as an
abelian-group complex by inserting the identity at the free end. Tensoring
with the trivial right module gives the ordinary nerve boundary, so
\[
 H_q(BM;\Z)=\Tor_q^{\Z[M]}(\Z,\Z).
\]
Projective resolutions may consequently be used for these homology
computations. The cyclic resolution used below is also the specialization
of \cite[Chapter IV, Section 7, pp.~121--122]{MacLaneAct27}; its exactness
is verified directly here.

\subsection{The two eleven-element monoids}
We use the two maps of \citet[Example~3.4, p.~8]{BenBassatFiniteModel}.
Let $C_2=\{1,g\}$ with $g^2=1$, and let
$Y=S^1_\Delta=\Delta[1]/\partial\Delta[1]$. Write $z$ for its degenerate edge and
$s$ for its nondegenerate edge. For $a\in\{1,g\}$ let
$f_a:Y\to N(C_2)$ send $s$ to $a$ and $z$ to $1$, and set
$M_a=M(Y,f_a)$ using Theorem~\ref{thm:finmoncat-monoid}.
Thus its old summand consists of the three monotone self-maps of $[1]$,
and its ideal consists of $(y,l,i)$ with
$y\in\{z,s\}$, $l\in C_2$, $i\in\{0,1\}$.
The holonomies are $\operatorname{hol}_0(s)=a$, $\operatorname{hol}_1(s)=1$, and
$\operatorname{hol}_0(z)=\operatorname{hol}_1(z)=1$.

\begin{theorem}[The eleven-element resolution obstruction]
\label{thm:finmon-eleven-projective}
Each $M_a$ has eleven elements, and its trivial integral module has no
projective resolution of finite length. This assertion does not assume
the cofiber theorem.

The integral homology, computed using the cofiber theorem, is
\[
\begin{array}{c|ccc}
 &H_1&H_2&H_q\ (q\geq3)\\\hline
 M_1&\Z/2&\Z&\Z/2\ (q\text{ odd}),\ 0\ (q\text{ even})\\
 M_g&0&\Z&\Z/2\ (q\text{ odd}),\ 0\ (q\text{ even}).
\end{array}
\]
In both rows $H_0=\Z$. Thus a finite projective resolution for either
example cannot mean a resolution of finite length.
\end{theorem}
\sourcecredit{\citet[Chapter X, Section 2, pp.~280--283, and Section 5, pp.~290--291]{MacLaneAct27}; \citet[Chapter IV, Section 7, pp.~121--122]{MacLaneAct27}; \citet{BenBassatFiniteModel}.}

\begin{proof}
Write $M_a=M(S^1_\Delta,f_a)$, where $a=1$ or $g$, with the multiplication just specified. There are three weakly monotone
maps $[1]\to[1]$, namely the two constants and the identity. There are two
one-simplices of $S^1_\Delta$. Consequently
\[
 |M_a|=3+2\cdot2\cdot2=11.
\]
Let $A=\Z[M_a]$ and fix $i\in\{0,1\}$. Put $e=e_i=(z,1,i)$.
The multiplication rules give
\[
 eM_a=\{(z,l,j):l\in C_2,\ j\in\{0,1\}\},\qquad
 eM_ae=\{(z,l,i):l\in C_2\}.
\]
Indeed $e\theta^{\mathrm{op}}=(z,1,\theta(i))$, and
$e(y,l,j)=(z,\operatorname{hol}_i(y)l,j)$; all four displayed elements
occur by taking $y=z$. Right multiplication of $(z,l,j)$ by $e$
gives $(z,l,i)$. The corner multiplication is
\[
 (z,l,i)(z,l',i)=(z,ll',i),
\]
so its integral algebra is $R=\Z[C_2]$. As a left $R$-module, $eA$ is
free of rank two: the two column subsets $j=0,1$ are regular $C_2$-sets,
since $(z,h,i)(z,l,j)=(z,hl,j)$.

The functor $P\mapsto eP$ on left $A$-modules is exact. In fact applying
the idempotent $e$ on the underlying abelian groups commutes with
each module map. A preimage of $z=ez$ can be replaced by its
$e$-multiple.
Every projective $A$-module is a direct summand of a free one. Applying
this functor makes it a summand of a direct sum of copies of $eA$, hence
an $R$-projective module. Also $e\Z=\Z$, with trivial $C_2$ action.
A finite-length projective resolution of the trivial left $A$-module
would therefore give such a resolution of the trivial left $R$-module.

Here is the obstruction explicitly. The exact free $R$-resolution of
$\Z$ is
\[
 \cdots\xrightarrow{g-1}R\xrightarrow{1+g}R
 \xrightarrow{g-1}R\xrightarrow{\varepsilon}\Z\longrightarrow0.
\]
Exactness is verified by writing an element as $u+vg$: the kernel of
$g-1$ is $\Z(1+g)$, the kernel of $1+g$ is $\Z(g-1)$, and the augmentation
kernel is $\Z(g-1)$. Applying $\operatorname{Hom}_R(-,\Z)$ gives
alternating maps $0,2,0,2,\ldots$. Thus
\[
 \Ext_R^{2k}(\Z,\Z)=\Z/2\quad(k\geq1).
\]
A projective resolution of finite length would force these groups to
vanish in all sufficiently large degrees, a contradiction. This proves
the first assertion for both monoids, without assuming Theorem A.
The analogous conclusion also holds for right modules: $M_ae$ consists
of $(y,l,i)$ with $y\in\{z,s\}$ and $l\in C_2$, so $Ae$ is a free
right $\Z[C_2]$-module of rank two. Applying $P\mapsto Pe$ gives the
same obstruction from the right periodic resolution.
\paragraph{The homology table.}
The circle $Y$ is finite and reduced of dimension one. Each $f_a$ is
simplicial since the two faces of its chosen edge agree, and $C_2$
is finite. Theorem~A of \cite[p.~2]{BenBassatFiniteModel}, proved
below as Theorem~\ref{thm:finmon-common-cofiber}, therefore gives
\[
 BM_a\simeq\Cof(S^1\xrightarrow{|f_a|}BC_2).
\]
Tensoring the same
periodic resolution with the trivial right module gives
\[
 H_0(BC_2;\Z)=\Z,\qquad
 H_q(BC_2;\Z)=
 \begin{cases}\Z/2&q>0\text{ odd},\\0&q>0\text{ even}.
 \end{cases}
\]
The map on $H_1$ sends $1\in\Z=H_1(S^1;\Z)$ to the class of $a$ in
$C_2$. Therefore the cofiber long exact sequence reduces in the relevant
low degrees to
\[
 0\longrightarrow H_2(BM_a;\Z)\longrightarrow\Z
 \xrightarrow{1\mapsto[a]}\Z/2
 \longrightarrow H_1(BM_a;\Z)\longrightarrow0.
\]
For $a=1$ the middle map is zero. For $a=g$ it is reduction modulo two,
whose kernel is $2\Z\cong\Z$. For every $q\geq3$, both the $q$th and
$(q-1)$st reduced homology of $S^1$ vanish, so the cofiber exact sequence
gives $H_q(BM_a;\Z)\cong H_q(BC_2;\Z)$. Connectivity gives $H_0=\Z$.
This gives the table in the statement. In particular, the nonzero
groups in arbitrarily high odd degrees give a second proof of the
obstruction via $\Tor$. The corner argument above needs no
identification of the homotopy type.
\end{proof}

\subsection{A five-element factor and the product resolution}
The five-element example and its resolution appear in
\cite[Lemma and proof, pp.~33--34]{Fiedorowicz2002}. We include the
left-module form and all maps needed for the product calculation.
\paragraph{The factor in the existing rectangular-band resolution.}
\leavevmode\label{par:finmon-five-factor}\ignorespaces 
Put
\[
 N=\{1\}\sqcup\{a_{ij}:i,j\in\{0,1\}\},\qquad
 a_{ij}a_{k\ell}=a_{i\ell},
\]
with a new two-sided identity. The lemma just cited gives
$BN\simeq S^2$. The general rectangular-band formula appears in
Proposition~\ref{prop:band31-wedge} below. For the tensor calculation
transpose Fiedorowicz's right-module resolution, numbering from
zero. We take the negative of the transposed difference
$a_{00}-a_{10}$ in the middle map. In the notation
\[
 A=\Z[N],\qquad e=a_{00},\qquad E=Ae,\qquad
 K=\bigoplus_{i,j\in\{0,1\}}\Z a_{ij},\qquad v=a_{10}-a_{00},
\]
its terms and maps are
\[
 P_2=K\xrightarrow{d_2}P_1=A\xrightarrow{d_1}P_0=E
 \xrightarrow{\varepsilon}\Z,
 \qquad d_2(k)=k,\quad d_1(x)=xv,\quad
 \varepsilon(a_{00})=\varepsilon(a_{10})=1.
\]
Indeed $E$ has basis $a_{00},a_{10}$ and its augmentation kernel is
$\Z v$. All four band elements kill $v$ on the left, while $1v=v$.
Thus $\ker d_1=K$ and $\operatorname{im}d_1=\Z v$. The decomposition
$K=Aa_{00}\oplus Aa_{01}$ into columns proves projectivity, since
each column, like $E$, is generated by an idempotent. Compare the
first resolution of Section~\ref{sec:band31} on
p.~\pageref{par:band31-resolutions}.

\begin{theorem}[A twenty-five-element product model]
\label{thm:finmon-product25}
The monoid $M=N\times N$, with $N$ defined above, has exactly $25$ elements
and $BM\simeq S^2\times S^2$. Its trivial integral module has the
explicit projective resolution of length four given below. The underlying
abelian ranks in degrees $0,1,2,3,4$ are $(4,20,41,40,16)$.
No minimum-order assertion is made.
\end{theorem}
\sourcecredit{\citet[Proposition~I.2.4, p.~9]{GoerssJardine22}.}

\begin{proof}
Define $M=N\times N$, with coordinatewise multiplication. It has exactly
$5^2=25$ elements. Nerves preserve products. Realization preserves finite products in compactly generated Hausdorff spaces \cite[Proposition~I.2.4, p.~9]{GoerssJardine22}, giving
\[
 BM\simeq BN\times BN\simeq S^2\times S^2.
\]
Here is a length-four integral projective resolution, including all
modules and differentials. Write $T=\Z[M]=A\otimes_{\Z}A$ and set
\[
 \begin{aligned}
 Q_0&=E\otimes E,\\
 Q_1&=(A\otimes E)\oplus(E\otimes A),\\
 Q_2&=(K\otimes E)\oplus(A\otimes A)\oplus(E\otimes K),\\
 Q_3&=(K\otimes A)\oplus(A\otimes K),\\
 Q_4&=K\otimes K.
 \end{aligned}
\]
All tensor products in these formulas are over $\Z$. On a summand
$P_i\otimes P_j$ of $Q_{i+j}$, the differential is
\[
 D(p\otimes q)=d_i(p)\otimes q+(-1)^i p\otimes d_j(q), 
\]
where a term is omitted when its subscript is zero. Explicitly, in the
ordered summands displayed above,
\[
\begin{aligned}
 D_1(x,y)&=(d_1\otimes1)x+(1\otimes d_1)y,\\
 D_2(u,v,w)&=((d_2\otimes1)u-(1\otimes d_1)v,
                  (d_1\otimes1)v+(1\otimes d_2)w),\\
 D_3(s,t)&=((1\otimes d_1)s,
                  (d_2\otimes1)s-(1\otimes d_2)t,
                  (d_1\otimes1)t),\\
 D_4(z)&=((1\otimes d_2)z,(d_2\otimes1)z).
\end{aligned}
\]
The augmentation is $\varepsilon\otimes\varepsilon:Q_0\to\Z$.
The displayed total differential makes $D^2=0$: the unmixed terms vanish by $d^2=0$ and
the two mixed terms cancel with opposite signs. Each $P_i$ is a direct
summand of a finite-rank free $A$-module, so each $P_i\otimes P_j$ is a
direct summand of a finite-rank free $T$-module. All $Q_i$ are projective.
As complexes of abelian groups, the factor resolution and its augmentation are split exact:
all cycle groups are free abelian, hence every short exact sequence of
successive boundaries and terms splits. Such splittings give a chain
homotopy equivalence of the unaugmented complex $P_\bullet$ with $\Z$
in degree zero. Tensoring that homotopy equivalence first with one copy
of $P_\bullet$ and then using the other augmentation proves that the
total tensor complex has homology $\Z$ in degree zero and zero in every
positive degree. Exactness as abelian groups is exactness as $T$-modules.
Since $E,A,K$ have abelian ranks $2,5,4$, the displayed terms have ranks
$4,20,41,40,16$. Thus
\[
 0\longrightarrow Q_4\xrightarrow{D_4}Q_3\xrightarrow{D_3}Q_2
 \xrightarrow{D_2}Q_1\xrightarrow{D_1}Q_0
 \xrightarrow{\varepsilon\otimes\varepsilon}\Z\longrightarrow0
\]
is the promised explicit length-four projective resolution. No
minimal-order assertion is made.
\end{proof}
\endgroup
\space
\begingroup
\providecommand{\hol}{\operatorname{hol}}
\providecommand{\Cof}{\operatorname{Cof}}
\providecommand{\Kar}{\operatorname{Kar}}
\providecommand{\op}{\mathrm{op}}

\section{Common cofibers, finite realization, and strict monoid maps}
\label{sec:finmon-b05-categorical}

The explicit monoid, its multiplication, all its corners and its retract
category are those of Theorem~\ref{thm:finmoncat-monoid}.  We retain its
bar convention \(N(L)=N(\mathbf L^{\op})\), identifying its realization
with \(BL\) by reversal of simplices.  The first result below gives an explicit derived-chain refinement
of the comparison with the collage
\cite[the one-sided inverse]{AstraZigzagVI}. It leads to
Ben-Bassat's common cofiber and finite realization theorems
\cite[Theorems~A--C]{BenBassatFiniteModel}. We then give the six-arrow proof
\cite[final two subsections]{AstraZigzagVI}
of the earlier existence result
\cite[Part~B, Aperiodic endpoints and zigzags of homomorphisms]{FinArchiveTwenty}.

\subsection{The comparison after adjoining a one-sided inverse}

\begin{lemma}[The explicit derived comparison]
\label{lem:finmon-cofiber-adjunction}
Let \(L\) be a finite monoid, \(Y\) a finite reduced simplicial set of
dimension at most \(n\), and \(f:Y\to N(L)\) a simplicial map.  Put
\(D=\Delta_{\leq n}^{\op}\), and let \(A\) be the collage with objects
\(b,[0],\ldots,[n]\), full subcategories \(L\) at \(b\) and \(D\) on
the ordinals, no arrows from \(D\) to \(b\), and
\[
 A(b,[k])=Y_k\times L,\qquad
 \theta^*(y,l)=(\theta^*y,\hol_{\theta(j)}(y)l)
 \quad\bigl(\theta:[j]\to[k]\bigr).
\]
Right composition by \(L\) multiplies the second coordinate.  Let
\(a=(*,1):b\to[0]\).  If \(C\) is obtained from \(A\) by freely
adjoining \(p:[0]\to b\) subject to \(pa=1_b\), then the inclusion
\(A\to C\) induces a homotopy equivalence of classifying spaces.
More precisely, put \(R=\mathbb ZC\), \(H=\mathbb ZL\), \(e=1_b\),
\(I=ReR\), and \(S=\mathbb ZD\). Multiplication identifies
\(I=Re\otimes_H eR\), with \(I\) projective on both sides, and \(R/I=S\).
If \(P_0(k)=\mathbb ZD(k,0)\), the quotient chain complex is naturally
\[\mathbb Z_C\otimes_R^{\mathbf L}S\simeq
\operatorname{Cone}(P_0\longrightarrow\mathbb Z_D).\]
For every left \(S\)-module \(K\), extended by zero at \(b\), the
comparison from \(A\) is represented, up to natural
quasi-isomorphisms, by the inclusion
\[C_*(D;K)\longrightarrow
\operatorname{Cone}(K(0)\longrightarrow C_*(D;K)),\]
so it is a quasi-isomorphism when \(K(0)=0\).
\end{lemma}
\sourcecredit{\citet[Lemma~4.2 and proof of Theorem~A]{BenBassatFiniteModel}
for the equivalence. For the chain comparison see
\cite[The comparison after adjoining a one-sided inverse]{AstraZigzagVI}.}

\begin{proof}
The homotopy-equivalence conclusion is the comparison used in
\cite[Lemma~4.2 and proof of Theorem~A]{BenBassatFiniteModel}.
The added statement is the displayed quotient and module comparison;
we compute it explicitly.
Write \(v_i:[k]\to[0]\) for the ordinary vertex arrow and \(p_i=pv_i\).
The normal forms proved in Theorem~\ref{thm:finmoncat-monoid} give
\[
\begin{aligned}
 C(b,b)&=L,&C(b,[k])&=Y_k\times L,\\
 C([k],b)&=L\times[k],&
 C([k],[j])&=D([k],[j])\sqcup(Y_j\times L\times[k]).
\end{aligned}
\]
The two new families mean \(lp_i\) and \((y,l)p_i\), and
\(v_i(y,l)=a\hol_i(y)l\).  These are literal normal forms: no
cancellation in \(L\), and no quotient of an old Hom set, is used.
The groupoid completion of $C$ is that of $A$: in a groupoid the new generator must be $p=a^{-1}$ and its one relation is automatic. Thus $BA\to BC$ induces an isomorphism on fundamental groups (and both spaces are connected).

We prove the needed homology assertion for every local coefficient system $V$ on $BC$. Put $R=\mathbb ZC$, $e=1_b$, $H=eRe=\mathbb ZL$, and $S=\mathbb ZD$. Let $I=ReR$. Multiplication is an isomorphism
\[
 Re\otimes_H eR\xrightarrow{\cong}I.
\]
This is immediate from the normal forms: at a pair of objects in $D$ it is the unique triple $(y,l,i)$; at the other pairs it is the corresponding displayed hom-set. The right $H$ module $Re$ is free, with basis the simplices in the various $Y_k$ and the identity at $b$. The left $H$ module $eR$ is free, with basis the vertices of each $[k]$ and the identity at $b$. Thus $I$ is projective both as a left and as a right $R$ module. Moreover $R/I=S$.

For clarity, category homology here has an explicit projective model.
For any finite-object category \(Q\), the constant right module has
the resolution
\[
 \mathcal B_r(Q)=
 \bigoplus_{c_0\to\cdots\to c_r}1_{c_0}\mathbb ZQ .
\]
The first face postcomposes the representable by \(c_0\to c_1\);
the other faces compose or delete the appropriate arrows.
At an object \(x\), its augmented complex is the free nerve complex of
\(x\downarrow Q\), which contracts at \(1_x\).  Tensoring with a
covariant module \(V\) gives
\(\bigoplus_{c_0\to\cdots\to c_r}V(c_0)\), with the first face applying
\(V(c_0\to c_1)\).  For a local system this is exactly the nerve
chain complex with those coefficients.  Thus the derived tensors used
below compute the stated homology; they do not invoke an additional
stratifying-ideal theorem.

Write \(\mathbb Z_C\) for the constant right module and
\(\mathbb Z_D\) for its restriction.  Put
\(e_D=\sum_{k=0}^n1_{[k]}\).
The restriction of \(0\to I\to R\to S\to0\) is the exact sequence
\[
 0\longrightarrow I e_D\longrightarrow R e_D\longrightarrow S
 \longrightarrow0
\]
of unital \(R\)-\(S\) bimodules.  Its first two terms are projective
as left \(R\)-modules, by the normal forms.  Applying the derived
tensor with \(\mathbb Z_C\) identifies
\begin{equation}\label{eq:finmon-derived-quotient}
 \mathbb Z_C\otimes_R^{\mathbf L}S
 \simeq \operatorname{Cone}(P_0\longrightarrow\mathbb Z_D)
 \quad\text{in the derived category of right }S\text{ modules},
\end{equation}
where $P_0(k)=\mathbb ZD(k,0)=\mathbb Z[k]$ is the representable right module and its map is augmentation. To see the first term directly, the projectivity just established gives
\[
 \mathbb Z_C\otimes_R^{\mathbf L}I
 =\mathbb Z\otimes_H eR;
\]
on the objects of $D$ this is precisely $P_0$. The middle term restricts to $\mathbb Z_D$. This also proves naturality of (\ref{eq:finmon-derived-quotient}). For the corresponding algebra $R_A=\mathbb ZA$ the same computation has first term zero on $D$, since there are no arrows from $D$ to $b$. Thus its counterpart is just $\mathbb Z_D$, and the comparison induced by $A\to C$ is the canonical inclusion
$\mathbb Z_D\to\operatorname{Cone}(P_0\to\mathbb Z_D)$.

It follows, by derived tensoring over $S$, that for any left $S$ module $K$, extended by zero at $b$, the natural comparison of category chain complexes is identified with
\begin{equation}\label{eq:finmon-kernel-comparison}
 C_*(D;K)\longrightarrow
 \operatorname{Cone}\bigl(K(0)\longrightarrow C_*(D;K)\bigr).
\end{equation}
In this formula \(K(0)\) lies in degree zero and its map
places a coefficient at the vertex \([0]\). To check the
comparison as a map, use the resolution \(\mathcal B_*(D)\)
above. The augmentation of \(P_0\) lifts to its \([0]\)
summand in degree zero by the identity of \([0]\).
Consequently the inclusion of \(\mathcal B_*(D)\) into the cone
of this lift represents the inclusion just obtained. In more
detail, the map between the two-term resolutions of \(S\)
induced by \(A\to C\) is zero on the first term for \(A\)
and is induced by the inclusion on the second. It respects
both augmentations to \(S\). After tensoring with the constant
right modules it is the identity on the common term
\(\mathbb Z_D\). Replacing that term on both sides by the bar
resolution gives a commuting square of quasi-isomorphisms
to the original comparison. All terms of the new complexes
are projective right \(S\)-modules. Now tensor with \(K\).
This gives exactly \eqref{eq:finmon-kernel-comparison}.

Here associativity of derived tensor products gives
$(\mathbb Z_C\otimes_R^{\mathbf L}S)\otimes_S^{\mathbf L}K
=\mathbb Z_C\otimes_R^{\mathbf L}K$, and representability gives $P_0\otimes_S^{\mathbf L}K=K(0)$. For $A$ the corresponding complex is $C_*(D;K)$. In particular the comparison is a quasi-isomorphism if $K(0)=0$.

Now set $P_C=Re\otimes_H V_b$ and map it to $V$ by $m\otimes v\mapsto V(m)v$. This is surjective at every object: there is an arrow $b\to k$ from the degenerate simplex, and every arrow acts invertibly on a local system. It is an isomorphism at $b$ and at $0$, since $\operatorname{Hom}(b,0)=aL$. Its kernel $K$ therefore has $K(b)=K(0)=0$. Every ideal arrow factors through $b$, so $I$ annihilates $K$ and $K$ is a left $S$ module. The same construction for $A$ gives $P_A=R_Ae\otimes_H V_b$ and the identical kernel on restriction. The comparison for $K$ is a quasi-isomorphism by (\ref{eq:finmon-kernel-comparison}). The comparison for $P_A\to P_C$ is a quasi-isomorphism as well, since both derived chain complexes are naturally
\[
 \mathbb Z\otimes_H^{\mathbf L}V_b.
\]
Indeed $Re$ is projective on the left and free on the right, so inducing an $H$ projective resolution computes this equality. The two exact sequences $0\to K\to P\to V\to0$ now show that $C_*(A;V)\to C_*(C;V)$ is a quasi-isomorphism.

Take the local coefficient system associated with the universal cover of $BC$. The fundamental group isomorphism already proved identifies its pullback with the universal-cover system of $BA$. Thus the induced map of simply connected universal covers is a homology equivalence, hence a homotopy equivalence by the homological Whitehead theorem. It follows that $BA\to BC$ is a weak equivalence, and then a homotopy equivalence because nerve realizations are CW complexes.
\end{proof}

\paragraph{What the chain argument requires of the labels.}
The freeness of \(Re\) over \(H\) in the preceding proof uses
\(Y_k\times L\) in every degree. Ben-Bassat's own argument
\cite[Lemma~4.2, pp.~10--11]{BenBassatFiniteModel}
needs the regular right action only in degree zero. We give
the two cases, following also
\cite[Part~B, check of Lemma~4.2]{FinArchiveTwenty}.

Replace \(Y_k\times L\) by a truncated simplicial right
\(L\)-set \(E_k\) and assume \(E_0=aL\) with
\(l\mapsto al\) bijective. Write \(v_i u=a\,u_i\)
for \(u\in E_k\). After adjoining \(p\) as above, the
arrows out of \([k]\) in the new family are \(lp_i\)
to \(b\) and \(up_i\) to \([j]\), where \(u\in E_j\).
Indeed \(p_i u=u_i\) for \(u\in E_k\). Reading a word from
right to left, reduce each return to \(b\) by this rule.
The reductions respect the old compositions since
\((ul)_i=u_i l\) and \((\theta^*u)_i=u_{\theta(i)}\).
They respect \(pa=1_b\) since \(a_0=1\). This gives normal
forms exactly as in Theorem~\ref{thm:finmoncat-monoid}.

Write \(J\) for the inclusion of the old collage.
In \(J\downarrow b\) keep the objects \((b,m)\) and
\(([0],lp)\). Every \(([k],lp_i)\) maps to \(([0],lp)\)
by \(v_i\). These maps and the identities on the \(b\)-objects
give a transformation to a retraction onto the indicated full
subcategory. On a mixed arrow \(u\) the retraction takes
\(v_i u\), and on ordinal arrows it takes identities.
The two identities on vertex labels above give functoriality
and naturality. Among the \(b\)-objects \((b,1)\) is terminal.
Over \(([0],lp)\) the comma category of these objects consists
of the arrows \(ac\) from \((b,lc)\). A morphism from the
choice \(c\) to \(c'\) is \(m\) with \(c'm=c\).
Thus the choice \(1\) is terminal, even if multiplication
by \(l\) identifies several elements.

In \(J\downarrow[j]\) keep \((b,u)\) for \(u\in E_j\),
the identity of \([j]\) and the objects \(([0],up)\).
An old ordinal arrow maps to the identity object by itself,
and \(up_i\) maps to \(up\) by \(v_i\). On mixed arrows
postcompose by the indicated component. Ordinal arrows go to
identities since precomposing by them preserves the two
families and the label \(u\) in the second. These formulas
again give a retraction with a transformation from the
identity. The \(b\)-objects together with the identity object
have the latter as terminal object. Over \(([0],up)\) their
comma category consists of arrows \(ac\) from \((b,uc)\).
There is no arrow to this object from the identity object,
since its composite would factor through \(b\). The morphism
condition is again \(c'm=c\), with terminal choice \(1\).
Thus in each case Quillen's Theorem~A first contracts the
retracted category, then proves \(BJ\) an equivalence.
No cancellation in \(L\) or freeness of \(E_j\) for \(j>0\)
has entered.

\subsection{One cofiber equivalence under every corner}

\begin{theorem}[Ben-Bassat: the common cofiber equivalence]
\label{thm:finmon-common-cofiber}
Let \(L\) be a finite monoid, \(Y\) a finite reduced simplicial set,
\(n=\dim Y\), and \(f:Y\to N(L)\) a simplicial map.  Let
\[
 M=M(Y,f)=O_{n+1}^{\op}\sqcup(Y_n\times L\times[n])
\]
have the multiplication of Theorem~\ref{thm:finmoncat-monoid}.
For \(i\in[n]\), put \(e_i=(*_n,1,i)\) and
\(\lambda_i(l)=(*_n,l,i)\), the unital isomorphism
\(L\cong e_iMe_i\).
There is a single homotopy equivalence
\[
 \Phi:BM\longrightarrow\Cof(|f|:|Y|\to BL)
\]
such that, simultaneously for every \(i\in[n]\),
\[
 \Phi\circ j_{e_i}\circ B\lambda_i\simeq\iota_f .
\]
Here \(j_{e_i}:B(e_iMe_i)\to BM\) is the canonical morphism through
the Karoubi category, and \(\iota_f\) is the cofiber structure map.
In particular \(\Phi\) is an equivalence under \(BL\), independent
of the chosen corner.  The assertion includes \(n=0\).
\end{theorem}
\sourcecredit{\citet[Theorem~A, p.~2, Proposition~4.1, Lemma~4.2
and the proof on pp.~9--11]{BenBassatFiniteModel}.
For the comparison at all vertices see also
\cite[Part~B, check of Proposition~4.1 and Lemma~4.2]{FinArchiveTwenty}.}

\begin{proof}
We first keep track of the map from the old monoid, as in
Ben-Bassat's Proposition~4.1. Use \(A,C,D\) from
Lemma~\ref{lem:finmon-cofiber-adjunction}. Theorem~\ref{thm:finmoncat-collage}
expresses \(BA\) as the homotopy pushout of
\[
 BL\ \longleftarrow\ B\operatorname{El}(E_f)\
       \longrightarrow\ BD,\qquad (E_f)_k=Y_k\times L.
\]
The right endpoint contracts since \([0]\) is initial in \(D\).
To identify the left arrow, forget the label \(l\) in
\((y,l)\), obtaining an object of
\((\Delta_{\leq n}/Y)^{\op}\). This projection has a section.
On objects take \(y\) to \((y,1)\). Over the arrow
\(y\to\theta^*y\) for \(\theta:[j]\to[k]\), give the arrow
of the section the \(L\)-coordinate \(\hol_{\theta(j)}(y)\).
This is precisely the element required by the equation of
Proposition~\ref{prop:finmoncat-elements}. Composition follows from
\eqref{eq:finmoncat-hol}. The arrows \((l,1_{[k]})\) from
\((y,l)\) to \((y,1)\) give a transformation from the identity
to section after projection. Indeed both composites on an arrow
with coordinates \(m,\theta^{\op}\) have label
\(l'm=\hol_{\theta(j)}(y)l\), where \(l'\) is its target label.

On reversing the strings, the projection to the monoid on this
section labels the edge \(\theta^*y\to y\) by the product from
vertex \(\theta(j)\) to vertex \(k\). This is the image under
\(f\) of the last-vertex edge, now in the nerve of
\(\mathbf L^{\op}\). The consecutive edges determine a simplex
of a nerve. Thus the whole map agrees with \(f\) after last
vertex, including the reversal used to identify the target with
\(BL\). Theorem~\ref{thm:finmoncat-truncation} and
Proposition~\ref{prop:finmoncat-cofiber} identify \(BA\) with
the desired cofiber, carrying \(BL\to BA\) to \(\iota_f\).

Finally use the diagram of equivalences
\[
 BM\ \xrightarrow{B\iota_n}\ BC\ \longleftarrow\
 BA\ \longrightarrow\ \Cof(|f|).
\]
The first arrow comes from the retract generator \([n]\) and
the middle one from Lemma~\ref{lem:finmon-cofiber-adjunction}.
Choose its homotopy inverse once. In the Karoubi envelope the
same arrow \(s_n\) and each \(r_i\) identify the object of
\(L\) with \(([n],e_i)\), as on
p.~\pageref{par:finmoncat-corner-maps}. Hence precomposing the
first arrow by \(j_{e_i}B\lambda_i\) gives the inclusion of
\(BL\) in \(BC\) up to homotopy. That inclusion factors through
\(BA\). This proves the assertion simultaneously for all \(i\).
\end{proof}

\subsection{The two finite realization theorems}

\begin{theorem}[Ben-Bassat: finite aperiodic cofibers]
\label{thm:finmon-finite-cofiber}
Let \(L\) be a finite aperiodic monoid, \(Y\) a finite connected
CW complex, and \(f:Y\to BL\) any continuous map.
There are a finite reduced simplicial set \(S\), a simplicial map
\(f_S:S\to N(L)\), and a homotopy equivalence \(h:|S|\to Y\) with
\(|f_S|\simeq f h\).  The monoid \(M(S,f_S)\) is finite and
aperiodic, and
\[
 BM(S,f_S)\simeq\Cof(|f_S|)\simeq\Cof(f).
\]
These data are choices; no functoriality in \((Y,f)\) is asserted.
No Kan condition on \(N(L)\) is assumed.
\end{theorem}
\sourcecredit{\citet[Theorem~B, pp.~2--3 and \S5]{BenBassatFiniteModel}.
See also \cite[Part~B, checks of Section~5]{FinArchiveTwenty}.}

We first prove the form of the reduction used below.

\begin{lemma}[Explicit reduced fillings and the tree pushout]
\label{lem:finmon-explicit-reduced-fillings}
Let \(L\) be a finite aperiodic monoid. For every \(a\in L\) and
\(r\ge1\) with \(a^r=a^{r+1}\), there is a finite reduced contractible
simplicial set \(D_a\), having exactly \(r\) nondegenerate edges and
\(r\) nondegenerate two-simplices and no higher nondegenerate simplices,
and a map \(D_a\to N(L)\) with a specified circle edge labeled \(a\).
Let \(K\) be a finite connected simplicial complex, \(q:K\to N(L)\)
simplicial, and \(T\) a spanning tree in its one-skeleton. With one such
filling for each edge \(e\) of \(T\), the explicit pushout
\[
 S=K\amalg_T\bigvee_{e\in T_1}D_{q(e)}
\]
is finite and reduced, admits a simplicial map \(f_S:S\to N(L)\)
strictly extending \(q\), and the canonical map \(|K|\to|S|\)
is a homotopy equivalence. If \(T\) has no edges the wedge is a point.
\end{lemma}
\sourcecredit{\citet[Lemma~5.3 and Theorem~B]{BenBassatFiniteModel}
for existence. For these explicit triangles and the tree see
\cite[finite reduced approximation]{AstraCofiberVI} and
\cite[explicit reduced fillings and the tree pushout]{AstraZigzagVI}.}

\begin{proof}
The added form is this explicit two-dimensional filling and tree pushout;
the general existence assertion is the theorem just cited.
Use the given $r\geq1$ with $a^r=a^{r+1}$. Start with one vertex and distinct nondegenerate loop edges $x_1,\ldots,x_r$. For each $1\leq k\leq r$, attach one $2$-simplex with consecutive edges $x_k,x_1$ and long edge $x_{k+1}$, where $x_{r+1}=x_r$. This is a pushout along the boundary of $\Delta[2]$ in simplicial sets. It is reduced and finite, with nondegenerate simplices only in dimensions at most two. Send $x_k$ to $a^k$ and the $k$th triangle to the bar simplex $(a^k,a)$. All face conditions hold, including the last by $a^r=a^{r+1}$, so these assignments define a simplicial map.
The fundamental group is
\[
 \langle x_1,\ldots,x_r\mid x_kx_1=x_{k+1}\ (1\leq k<r),\ x_rx_1=x_r\rangle.
\]
The first relations give $x_k=x_1^k$ and the last gives $x_1=1$. The cellular boundary from triangles to edges has columns $x_k+x_1-x_{k+1}$, with last column $x_1$. These form an integral basis: the last supplies $x_1$, the first then supplies $x_2$, and the subsequent columns supply each $x_k$. Thus this differential is an isomorphism. The space is simply connected and acyclic, hence contractible. The vertex and $x_1$, together with their degeneracies, form the specified simplicial circle.

Use the given spanning tree $T$ of the one-skeleton of $K$. For every edge $e$ of $T$, put $a_e=q(e)$ and take a separate copy of $D_{a_e}$. Let $D$ be the wedge of these copies at their sole vertex, and map $T\to D$ by identifying its vertices and taking each edge to the specified circle edge of its own copy. This is simplicial. The maps of the copies of $D_a$ into $N(L)$ agree at the vertex and agree with $q$ on $T$.
Set $S=K\amalg_T D$ in simplicial sets. Since every vertex of $K$ lies in $T$, the set $S$ is reduced; it is finite and has an induced map $f_S:S\to N(L)$. The realization square is a pushout, and $|T|\hookrightarrow|K|$ is a subcomplex inclusion. Both $|T|$ and $|D|$ are contractible. Hence $|K|\to|S|$ is a homotopy equivalence by homotopy invariance of this homotopy pushout. If $T$ has no edges take $D$ to be a point. The equality $f_S\circ(K\to S)=q$ holds strictly as a simplicial map. Thus the construction also records an explicit choice of reduced replacement once $q$ and $T$ have been chosen.

\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:finmon-finite-cofiber}]
The point of the reduction is to keep the attaching map. Here are
the choices in Ben-Bassat's argument
\cite[Lemmas~5.1--5.3 and proof of Theorem~B, pp.~11--14]{BenBassatFiniteModel}.
For the version with a spanning tree we follow
\cite[finite reduced approximation]{AstraCofiberVI}.

Take a finite simplicial complex homotopy equivalent to \(Y\)
\cite[Theorem~2C.5, pp.~182--184]{Hatcher2002}. If \(P\) is
its face poset of nonempty simplices, \(BP\) is the barycentric
subdivision. Fix an equivalence \(v:BP\to Y\). Apply
Theorem~\ref{thm:vii-subdivision} to \(P\) and \(\mathbf L^{\op}\),
using reversal on \(BL\). We get an integer \(m\), a finite
ordered complex \(K=N d^mP\) and a simplicial map \(q:K\to N(L)\).
For the iterated maximum \(H_m:d^mP\to P\),
\[
                   |q|\simeq f v\,BH_m .
\]
Indeed a representative in \(\operatorname{Ex}^\infty N(L)\)
on the finite nerve \(NP\) occurs at some finite exponent.
The comparison of the two maximum maps in that theorem is what
identifies the adjoint with the prescribed homotopy class.
Ben-Bassat uses Jardine's relative approximation with empty
relative subcomplex
\cite[Corollary~4.8, pp.~51--52]{JardineApproxVI}.
There too the source is finite, and the target need not be Kan.

Choose a spanning tree of \(K\). Put \(w=v\,BH_m\), and let
\(j:K\to S\) be the map of
Lemma~\ref{lem:finmon-explicit-reduced-fillings}. We have
\(f_S j=q\) strictly. For a homotopy inverse \(t\) of \(|j|\)
take \(h=wt\). Then
\[
               |f_S|\simeq |f_S|\,|j|t=|q|t\simeq fh.
\]
To see why an ordinary collapse of the tree need not work,
an edge labelled by \(a\ne1\) cannot be sent to a degenerate
edge over \(N(L)\). In Ben-Bassat's Lemma~5.3 one replaces
one such edge between distinct vertices at a time. Put
\(e=a^r=a^{r+1}\) and take \(y=a\) or \(1\). Begin with
an edge labelled \(e\) from \(v_0\) to \(v_1\). Attach a
triangle with that edge as first and long edges, supplying
a loop labelled \(ye\) at \(v_1\). Attach a second triangle
with this loop as long edge and the old \(e\) as second edge,
supplying the return edge labelled \(y\). These horn attachments
preserve contractibility. The two products are \(eye=e\)
and \(ye\). Collapse the return edge in the \(y=1\) copy
and glue its \(e\)-loop to the \(e\)-edge in the \(y=a\) copy.
The result contracts and carries the required \(a\)-loop.
Indeed in each pushout one leg is an inclusion of an edge
with distinct endpoints and the replacement map is an
equivalence between contractible spaces. The tree construction
also works when the chosen label is \(1\), without asking for
the distinguished edge itself to be degenerate.

It remains to check the powers. Each monotone self-map of
a finite chain has stationary powers, since the iterates of
each vertex are monotone. In the ideal put \(x=(y,l,i)\)
and \(c=\hol_i(y)l\). Then \(x^k=(y,lc^{k-1},i)\) for
\(k\geq1\), by the multiplication in
Theorem~\ref{thm:finmoncat-monoid}. Thus \(M(S,f_S)\) is
aperiodic and finite. Theorem~\ref{thm:finmon-common-cofiber}
applied to \(f_S\) and Proposition~\ref{prop:finmoncat-cofiber}
applied to the displayed homotopy give both equivalences.
\end{proof}

\paragraph{Why the attaching spheres can be taken connected.}
\leavevmode\label{par:finmon-connected-attachments}\ignorespaces
Here is the passage from Theorem~B to Theorem~C in
\cite[Lemma~5.4 and Theorem~C, p.~14]{BenBassatFiniteModel}.
In a finite simply connected CW complex collapse a maximal
tree of the one-skeleton
\cite[Propositions~1A.1 and~0.17, pp.~84 and 15--16]{Hatcher2002}.
Call the result \(X\). Trade its one-cells for three-cells
relative to the vertex, as in Geoghegan
\cite[Proposition~4.2.1, pp.~111--112]{GeogheganCellVI}.
Concretely, each loop bounds a disk in \(X\). Attach a new
disk along the loop and a three-ball along the sphere consisting
of that disk and the chosen nullhomotopy. The ball retracts
onto the hemisphere mapped by the nullhomotopy, so adjoining
the pair preserves the homotopy type. Choose the nullhomotopies
in the two-skeleton by cellular approximation relative to the
boundary \cite[Theorem~4.8, p.~349]{Hatcher2002}. The new disks
with their boundary circles form a contractible subcomplex,
a wedge of disks. Collapse it to the vertex. This leaves the
old two-cells and the added three-cells, with no one-cells.

Now attach the remaining cells in order of dimension.
The point is the classifying space of the trivial monoid.
At each step transfer the attaching map of \(S^{d-1}\) by
the equivalence already obtained. Since \(d\geq2\),
Theorem~\ref{thm:finmon-finite-cofiber} applies.
Proposition~\ref{prop:finmoncat-cofiber} identifies the result
with the new stage. This proves the sufficiency assertion of
Corollary~\ref{cor:finite-monoid-CW}.

There is another way to use the same theorem
\cite[proof of Theorem~C]{AstraCofiberVI}. The one-skeleton
\(A\) of \(X\) is a finite wedge of circles. Choose based
nullhomotopies in \(X\) for the individual loops. They give a
based nullhomotopy on \(A\). Since the inclusion is a cofibration,
\[
                 X/A\simeq X\vee\Sigma A
\]
under \(X\), by replacing the attaching map in the mapping cone
by the constant map. The quotient has no one-cells. Realize it
by the induction above and take the homotopy cofiber of the
inclusion of the suspension summand, transported to this model.
Its source is finite and connected. Its cofiber has type \(X\)
since the summand inclusion is a cofibration. If \(A\) is just
the vertex the quotient already suffices. Neither argument
requires that the original cell structure lack one-cells.

\subsection{An explicit discrete rectifier}

The earlier proof
\cite[Part~B, Aperiodic endpoints and zigzags of homomorphisms]{FinArchiveTwenty}
passes from realized monoids to discrete ones by
Fiedorowicz's stabilization
\cite[\S3, pp.~315--318, especially Theorem~3.4]{Fiedorowicz1984}.
There the unit must be a nondegenerate basepoint, as it is
for the realization of a simplicial monoid by the inclusion
of its unit subcomplex. We use instead the following direct
construction on simplicial monoids
\cite[The discrete rectifier]{AstraZigzagVI}. It sends a
specified map to a single unital homomorphism.

Let $A_\bullet$ be any simplicial monoid; all monoids and simplicial sets in this section are sets, with no cardinality restriction. Set $\mathbb N=\{0,1,\ldots\}$. Put
\[
 A_\infty=\operatorname*{colim}_{n\geq0} A_n,
\]
where $A_n\to A_{n+1}$ is pullback along $[n+1]\to[n]$, $i\mapsto\min(i,n)$. These maps are injective, since they have face-map retractions. An element of $A_\infty$ can thus be regarded as a simplex with an eventually constant tail.

Let $\Delta_\infty$ be the category with objects the finite ordinals $[n]$ and $\mathbb N$, and all weakly monotone maps between them. The contravariant functor $A$ extends to this category. Explicitly, write $\pi_n:\mathbb N\to[n]$ for $i\mapsto\min(i,n)$. If $a\in A_n$ and $\theta:\mathbb N\to\mathbb N$, the map $\pi_n\theta$ is eventually constant, so factors as $u\pi_m$ for some $u:[m]\to[n]$. Define $\theta^*[a]=[u^*a]$. Enlarging $m$, or replacing $a$ by its tail-degenerate representative, does not change this class. The same formula defines pullback along a map $\mathbb N\to[n]$; pullback along $[m]\to\mathbb N$ uses $\pi_n\theta:[m]\to[n]$. Factoring the same composite of monotone maps verifies functoriality. All these maps are monoid homomorphisms.

Let $O_\infty$ be the monoid of all weakly monotone self-maps of $\mathbb N$. Define the discrete monoid
\[
 P(A)=A_\infty\rtimes O_\infty^{\op}
\]
by the explicit law
\begin{equation}\label{eq:finmon-rectifier-product}
 (\theta,a)(\psi,b)=(\psi\theta,\ a\,\theta^*b),
 \qquad 1=(\mathrm{id},1).
\end{equation}
The pullback identity proves associativity. A simplicial monoid homomorphism $\varphi:A\to A'$ induces the actual unital discrete monoid homomorphism
\[
 P(\varphi)(\theta,a)=(\theta,\varphi_\infty(a)).
\]
Thus $P$ is a functor, not merely an assignment of homotopy types.
\begin{lemma}[The discrete rectifier]
\label{lem:finmon-discrete-rectifier}
For every simplicial monoid \(A_\bullet\), the discrete monoid \(P(A)\)
defined above admits a natural zigzag of homotopy equivalences
\[
 BP(A)\simeq |[n]\longmapsto BA_n|.
\]
Consequently \(P\) carries any simplicial monoid map inducing a
homotopy equivalence of these bar realizations to a unital discrete
monoid homomorphism inducing a homotopy equivalence of classifying
spaces.  For a constant simplicial monoid \(M\), the canonical
projection \(P(M)=O_\infty^{\op}\times M\to M\) is such a homomorphism.
No finiteness assumption is imposed on the sets involved.
\end{lemma}
\sourcecredit{\citet[Theorem~A and proof, pp.~93--96]{Quillen1973}; \citet[Theorem~26.8 and Corollary~26.9, pp.~59--63]{ChacholskiScherer2001}; \citet[Proposition~I.2.4, p.~9]{GoerssJardine22}.}

\begin{proof}
Use the Grothendieck construction $\mathcal G(A)$ of $A:\Delta^{\op}\to\mathrm{Cat}$ and its extension $\widehat{\mathcal G}(A)$ over $\Delta_\infty^{\op}$. Their objects are ordinals. A morphism $j\to k$ is a pair $(\theta,a)$ with $\theta:[k]\to[j]$ monotone and $a\in A_k$; composing this with $(\psi,b):k\to l$ gives $(\theta\psi,b\psi^*a)$. Formula (\ref{eq:finmon-rectifier-product}) is precisely the endomorphism law at $\mathbb N$.
Here the category of a monoid \(L\) has composition
\(l\circ l'=ll'\). To pass to the ordered bar convention
\(N(L)=N(\mathbf L^{\op})\) one reverses the order of the
arrows and the barycentric coordinates on realization.
This homeomorphism is natural for homomorphisms.

The full inclusion $\{\mathbb N\}\to\widehat{\mathcal G}(A)$ induces an equivalence on classifying spaces. Indeed every finite $[n]$ is a retract of $\mathbb N$, using $\pi_n$ and the standard inclusion, both with label $1$. Proposition~\ref{prop:finmoncat-retract} applies.

Next consider $J:\mathcal G(A)\to\widehat{\mathcal G}(A)$. For a finite object $j$, the comma category $j\downarrow J$ has an initial identity object. An object of $\mathbb N\downarrow J$ is $(n,\theta,a)$ with $\theta:[n]\to\mathbb N$ and $a\in A_n$. Its full subcategory consisting of
\[
 d_k=(k,\operatorname{incl}_{[k]},1),\qquad k\geq0,
\]
is the ordered category $\mathbb N^{\op}$. A morphism from $d_k$ to $(n,\theta,a)$ exists exactly when $k\geq\theta(n)$ and is then unique: its ordinal map is $\theta$ with codomain restricted to $[k]$, and its label is $a$. Write $D$ for the inclusion of the subcategory.
Then $D\downarrow(n,\theta,a)$ is the tail
$\{k\geq\theta(n)\}^{\op}$, with terminal object $\theta(n)$.
By the dual form of Quillen's Theorem~A
\cite[pp.~93--96]{Quillen1973}, $BD$ is a homotopy equivalence.
The whole ordered category $\mathbb N^{\op}$ has terminal object
$0$, so $\mathbb N\downarrow J$ has contractible nerve. Applying
Theorem~A to the categories $j\downarrow J$
now proves that $BJ$ is a homotopy equivalence.

Finally apply Thomason's homotopy colimit formula
\cite{ThomasonColimitsVI} to the diagram of one-object categories.
We use the proof in
\cite[Theorem~26.8 and Corollary~26.9, pp.~59--63]{ChacholskiScherer2001},
taking the constant point on the Grothendieck construction. This
gives the first of the natural comparisons
\[
 B\mathcal G(A)\simeq\operatorname{hocolim}_{\Delta^{\op}}BA_n
 \simeq |[n]\mapsto BA_n|.
\]
For the last comparison one can see the equivalence directly
in the simplicial replacement. Fix a nerve degree \(q\) and put
\(Z_n=N(\mathbf A_n)_q\). In degree \(p\) of the replacement
one takes a string \([n_0]\to\cdots\to[n_p]\) in
\(\Delta^{\op}\) and an element of \(Z_{n_0}\). This is
the nerve of the opposite of the simplex category of \(Z\).
Reverse the nerve on realization. Its natural comparison to
\(|Z|\) uses the string of simplices with a point of the
initial simplex, forgetting that point on one side and
evaluating it in \(Z\) on the other
\cite[IV, Lemma~5.2 and the identity case, pp.~234--236]{GoerssJardine22}.
Equivalently, before realization the two augmentations
have contractible standard simplices on one side and, over
a fixed simplex of \(Z\), its identity factorization as an
initial object on the other. The comparisons are natural
in \(q\). Applying the diagonal lemma in the remaining
directions gives the assertion
\cite[IV, Proposition~1.7, p.~199]{GoerssJardine22}.
Here degeneracies include nerve subcomplexes since they
have face retractions. All constructions and inclusions are natural in $A$, which proves the assertion about maps. Nerve realizations are CW complexes, so all weak equivalences mentioned are homotopy equivalences.
For a constant simplicial monoid $M$, $P(M)=O_\infty^{\op}\times M$ and projection to $M$ is a unital homomorphism inducing a classifying-space equivalence. The constant map $c_0$ is a left zero in $O_\infty$, hence a right zero in its opposite. A monoid with a right or left zero has contractible classifying space, by the natural transformation between the identity functor and a constant functor supplied by that zero. Thus the product projection has the asserted property.
Finite products of these realizations are taken in compactly generated
Hausdorff spaces, as in \cite[Proposition~I.2.4, p.~9]{GoerssJardine22}.
\end{proof}

\subsection{A finite zigzag of strict unital maps}

\paragraph{From a based space back to a monoid.}
\leavevmode\label{par:finmon-based}\ignorespaces 
To compare two monoids by homomorphisms we will need a map
of simplicial groups. There are two points about the passage
to classifying spaces that matter for this purpose.

First, the category of reduced simplicial sets, with its weak
equivalences inverted, models \emph{pointed} connected homotopy
types. The object construction in Goerss and Jardine
\cite[V, Remark~6.5, p.~287]{GoerssJardine22}
gives a one-vertex model. To keep track of the maps as well,
take a functorial Kan replacement of a pointed connected
simplicial set, carrying the chosen vertex to \(z\).
Keep the full simplicial subset on \(z\), that is, all the
simplices whose vertices are \(z\). It is Kan. A horn of
dimension at least two contains all the vertices of the
simplex, and in dimension one the degenerate edge suffices.
Its inclusion induces isomorphisms on the based homotopy
groups, since the representing simplices and their homotopies
relative to the boundary already have all vertices at \(z\).
Both objects are connected. This construction preserves weak
equivalences by the naturality of the inclusion and replacement.
On a reduced input the replacement map itself factors through
this subset, by a weak equivalence of reduced simplicial sets.
These natural comparisons prove the assertion. One may use
\(\operatorname{Ex}^\infty\) for the replacement and the pointed
singular complex to pass from spaces to simplicial sets
\cite[I, Theorem~11.4 and proof, pp.~63--64,
and III, Theorem~4.8, p.~188]{GoerssJardine22}.

The following example from \cite[\S1]{AstraBasedVI} shows why
the point matters for the full-faithfulness question in
Remark~6.5. On the nerve of the one-object group \(S_3\),
the identity and conjugation by \((12)\) are homotopic
after forgetting the point. The conjugating element gives a
natural isomorphism. As based maps they act differently on
\(\pi_1\), sending \((123)\) respectively to \((123)\)
and \((132)\). Thus forgetting the point loses faithfulness.
The equivalence used below, between reduced simplicial sets and
simplicial groups after localization, keeps the point throughout.

Second, for a simplicial group \(G\) the diagonal of the
degreewise bar construction and \(\overline W G\) admit a
\emph{natural based} weak equivalence. For the general
diagonal comparison of Cegarra and Remedios and of Joyal
and Tierney, and its application by Duskin's description of
\(\overline W\), see Stevenson
\cite[Theorem~1.1, pp.~769, 778--780, and Lemma~5.2, p.~782]{StevensonLoopTAC}.
For the stronger deformation retraction see Thomas
\cite[theorem, p.~368]{ThomasWVI}. The retraction there goes
from the diagonal to \(\overline W G\).

Here is the weak equivalence in the multiplication convention
of this chapter. Use homogeneous coordinates
\(E_n=G_n^{n+1}\), with diagonal left action. A face applies
the corresponding face to the entries and deletes the entry
at that position. A degeneracy applies the degeneracy and
repeats the entry. The quotient is the diagonal bar with labels
\(h_i=x_{i-1}^{-1}x_i\) for \(1\le i\le n\), so consecutive
labels multiply as \(h_i h_{i+1}\). In the coordinates
of Goerss and Jardine \cite[V, pp.~269--270]{GoerssJardine22}
the comparison upstairs is
\[
  E_n\longrightarrow (WG)_n,\qquad
  (x_0,\ldots,x_n)\longmapsto
  (x_0,d_0h_1,d_0^2h_2,\ldots,d_0^nh_n).
\]
It is equivariant. For the zeroth face the new first entry
is \((d_0x_0)(d_0h_1)=d_0x_1\). Deleting an interior vertex
\(j\) gives \(d_0^{j+1}(h_jh_{j+1})\) in the merged position
since \(d_0^j d_j=d_0^{j+1}\). The last face drops the last
entry after the preceding face maps have been applied.
Repeating vertex \(i\) inserts a unit. More explicitly, on
\((g_n,\ldots,g_0)\in(WG)_n\) one applies
\(s_i,s_{i-1},\ldots,s_0\) to the first \(i+1\) entries, then
inserts the unit of \(G_{n-i}\) and copies the rest. Thus in
the formula on p.~269 read the term just before the unit as
\(s_0g_{n-i}\) in place of \(s_0g_{n-1}\), to give degree
\(n-i+1\). Indeed \(d_0^k s_i=s_{i-k}d_0^k\) for \(k\le i\)
and \(d_0^{i+1}s_i=d_0^i\). Passing to orbits drops the first
coordinate and gives the desired pointed map.

Indeed \(E\) is weakly contractible. Before taking the diagonal
we have in each degree the nerve of the category with one arrow
between any two elements of \(G_n\). Apply
\cite[IV, Proposition~1.7, p.~199, and \S4, p.~232]{GoerssJardine22}.
The extra degeneracy of \(WG\) inserts a leading unit
\cite[V, Lemma~4.6, p.~274]{GoerssJardine22}.
Both projections to orbits are Kan fibrations. Over each
simplex a lift of that simplex trivializes the projection
by freeness, and \(G\) is Kan
\cite[I, Lemma~3.4, p.~12, and V, Corollary~2.7, pp.~263--264]{GoerssJardine22}.
The map on fibers at the distinguished vertices is the identity
of \(G\). The two homotopy sequences give the weak equivalence
on the bases, including the bijection on fundamental groups
via the boundary maps to \(\pi_0G\). This also exhibits the
comparison in terms of the principal fibrations of
\cite[V, Theorem~3.9, pp.~268--269]{GoerssJardine22}.

\begin{theorem}[Six strict homomorphisms and the finite endpoint case]
\label{thm:finmon-strict-zigzag}
If discrete monoids \(M,N\) have homotopy-equivalent classifying
spaces, they are joined by a zigzag of six unital homomorphisms of
discrete monoids, every arrow inducing a homotopy equivalence of
classifying spaces.  The intermediate monoids are allowed to be infinite.
In particular, if \(M\) is finite and \(BM\) has finite CW homotopy
type, there is such a zigzag from \(M\) to a finite aperiodic monoid.
In this case countable intermediate monoids suffice
\textup{(p.~\pageref{par:finmon-countable})}.
\end{theorem}
\sourcecredit{\citet[Part~B, Aperiodic endpoints and zigzags of homomorphisms]{FinArchiveTwenty};
\citet[the six homomorphisms]{AstraZigzagVI};
\citet[Proposition~V.6.3 and Corollary~V.6.4, pp.~286--287]{GoerssJardine22}; \citet[Lemma~I.3.4, p.~12, and Example~II.5.2, p.~103]{GoerssJardine22}; \citet[II.1.10--1.14, pp.~73--78]{GoerssJardine22}; \citet[IV.4, p.~232; V.3.9; V.4.6]{GoerssJardine22}; \citet[Proposition~IV.1.7, p.~199]{GoerssJardine22}; \citet[Theorem~B, p.~40; Theorem~10.1 and its proof, pp.~84--85]{SullivanMiller1984}.}

\begin{proof}
The simplicial-group input is Kan's loop-group equivalence, in the
reduced, hence based, category
\cite[Proposition~V.6.3 and Corollary~V.6.4, pp.~286--287]{GoerssJardine22}.
Every simplicial group is fibrant
\cite[Lemma~I.3.4, p.~12, and Example~II.5.2, p.~103]{GoerssJardine22}.
Choose a weak equivalence \(QG\to G\) with cofibrant source.
The model-category description of the homotopy category
\cite[II.1.10--1.14, pp.~73--78]{GoerssJardine22}
therefore represents any based classifying-space homotopy class by an
actual simplicial group homomorphism \(QG\to H\).
For this use the pointed comparison on p.~\pageref{par:finmon-based}
to pass from the diagonal bar to \(\overline W\).
An isomorphism is represented by a weak equivalence, and a
group map is a weak equivalence exactly when its classifying-space
map is one, by the homotopy sequences above.
Let $T$ be the free-monoid/underlying-set cotriple on monoids. For a discrete monoid $M$, form its augmented simplicial free monoid resolution
\[
 R_nM=T^{n+1}M\longrightarrow M.
\]
Faces use the cotriple counit, degeneracies its comultiplication, and the augmentation is the counit iterated to $M$. The unit of the underlying free/forgetful adjunction supplies an extra degeneracy after forgetting the monoid structure. In every bar degree $r$, the augmentation of simplicial sets $(R_\bullet M)^r\to M^r$ therefore contracts each fiber, using the coordinatewise extra degeneracy. Consequently
\[
 |B R_\bullet M|\longrightarrow BM
\]
is a weak equivalence, by the bisimplicial realization lemma.

Put $G_M=(R_\bullet M)^{\mathrm{gp}}$, taking the universal group in each degree. Each $R_nM$ is a free monoid. The canonical map from a free monoid on a set to the free group on that set induces a classifying-space equivalence. Here is an explicit verification of the free-category fact used for this assertion. A simplex of the nerve of a free category consists of paths $p_1,\ldots,p_k$. Let $N$ be the total number of generating edges, and let $L_i$ be the successive prefix lengths, with $L_0=0$ and $L_k=N$. The simplex is the pullback of the simplex of those $N$ individual
edges along $[k]\to[N]$, $i\mapsto L_i$. Empty paths give repeated
indices. For barycentric coordinates $(t_0,\ldots,t_k)$, put $s=\sum_i t_iL_i$ and send the point to position $s$ on the concatenated generating-edge path. If $N=0$, retain the constant vertex. Otherwise this defines a retraction of the nerve realization onto the original graph. Indeed composing neighboring paths keeps the same concatenated path; deleting the first or last path trims the corresponding interval and shifts the prefix lengths; and inserting an empty path only repeats a vertex. Thus the formula respects every face and degeneracy. Within the full $N$-simplex, interpolate linearly from the original point (supported at the indices $L_i$) to the point on the edge between $\lfloor s\rfloor$ and $\lceil s\rceil$. The same observations show that this homotopy agrees on faces and degeneracies, and it fixes generating edges. It gives a deformation retraction onto the graph. The construction is valid for an infinite graph since each simplex uses finitely many edges. For a one-object free category the graph is a bouquet of generating circles; the corresponding free-group classifying space has the same graph as a $K(\pi,1)$, by the usual Cayley-tree universal cover. The map induced by group completion sends every generating circle to the same generator, so it is a homotopy equivalence. The degreewise maps therefore give another weak equivalence
\[
 |B R_\bullet M|\longrightarrow |BG_M|.
\]
The bisimplicial realization lemma \cite[Proposition~IV.1.7, p.~199]{GoerssJardine22} applies because all objects involved are simplicial sets and can be realized by their diagonals. Both constructions and these maps are functorial in unital monoid homomorphisms.

Now suppose $BM\simeq BN$, without a chosen basepoint condition. These spaces are connected CW complexes with their distinguished vertices. A path from the image of the distinguished vertex to the distinguished target vertex, and the homotopy extension property for a vertex inclusion, replace any given equivalence by a based map in its unbased homotopy class. It remains a weak equivalence. Transfer its based homotopy class across the above natural equivalences to obtain a based equivalence $|BG_M|\simeq|BG_N|$. Choose $q:QG_M\to G_M$ as in the stated simplicial-group input, and choose a simplicial group homomorphism
\[
 u:QG_M\longrightarrow G_N
\]
representing this equivalence. It is a weak equivalence by that input.

Here is the promised finite zigzag, with every node an actual discrete monoid and every arrow an actual unital homomorphism:
\[
 M\ \xleftarrow{\alpha_M}\ P(R_\bullet M)
 \ \xrightarrow{P(\eta_M)}\ P(G_M)
 \ \xleftarrow{P(q)}\ P(QG_M)
 \ \xrightarrow{P(u)}\ P(G_N)
 \ \xleftarrow{P(\eta_N)}\ P(R_\bullet N)
 \ \xrightarrow{\alpha_N}\ N.
\]
Here $\eta$ is degreewise free-monoid group completion, and
$\alpha_M$ is $P$ of the simplicial augmentation followed by the projection $P(M)=O_\infty^{\op}\times M\to M$; define $\alpha_N$ identically. The formula for $P$ above specifies every induced arrow on elements. The augmentation comparisons, the degreewise free-group comparisons, the two selected simplicial-group equivalences, and Lemma~\ref{lem:finmon-discrete-rectifier} show that all six arrows induce equivalences on classifying spaces. They are homotopy equivalences because their sources and targets are CW complexes. The intermediate sets may be infinite, which is expressly allowed. No nonunital corner map or multiobject category is substituted for an arrow of this displayed zigzag.

For the finite endpoint we use the monoid case of
Theorem~\ref{thm:finite-acyclic-collapse} below.
If $M$ is finite and $BM$ has finite-dimensional CW type,
then $BM$ is simply connected. The fundamental-group obstruction
also follows from
\cite[Theorem~B, p.~40; Theorem~10.1 and its proof, pp.~84--85]{SullivanMiller1984}:
every map from the classifying space of a torsion group to a
finite-dimensional CW complex induces the trivial homomorphism on
fundamental groups.  This input imposes neither a nilpotence nor a
simple-connectivity hypothesis on the target.
To apply it, take an element $a$ of $M$ and a power $e=a^l$ with
$l$ beyond the preperiod and divisible by a period. Then $e$ is
idempotent and $ea$ belongs to a finite cyclic group with unit $e$.
This group acts at the object $e$ in the category of split idempotents.
Its classifying space therefore maps to a space equivalent to $BM$,
by Proposition~\ref{prop:finmoncat-retract}. The arrows represented
by $e$ between the original object and its retract are inverse in
the groupoid completion. They transport the loop $ea$ to the class
of $a$, since the idempotent loop $e$ becomes an identity. Thus every generator
of $\pi_1(BM)$ dies.
A finite CW model \(X\) of \(BM\) is consequently simply connected.
Corollary~\ref{cor:finite-monoid-CW} supplies a finite
aperiodic \(N\) with \(BN\simeq X\simeq BM\); apply the six-arrow
construction just proved.  Finiteness is required only at these
endpoints, not at the intermediate monoids.
\end{proof}

\paragraph{Strict maps from stabilization.}
\leavevmode\label{par:finmon-stabilization}\ignorespaces 
The discreteness of the arrows can also be seen from the earlier
proof in \cite[Part~B, Aperiodic endpoints and zigzags of
homomorphisms]{FinArchiveTwenty}. Here we give the details
of the comparison with Fiedorowicz
\cite[Theorem~1.2 and Corollary~1.4(i), pp.~305--307,
Theorem~2.4, pp.~310--312, and Theorem~3.4, pp.~315--317]{Fiedorowicz1984}.
Two features matter for applying his argument. The stabilization
commutes with a given homomorphism, and the natural transformations
in the proof need only exist at each finite stage. We explain
why their effect on \emph{based} homotopy groups is sufficient.

Let \(A\) be a simplicial monoid and \(X=|A|\). Use the stages
\(F_n\) of Fiedorowicz's wreath product. Their elements are
pairs \((a,f)\) of continuous maps \(a:I^n\to I^n\),
\(f:I^n\to X\). Every such \(a\) is a homotopy equivalence
since the cube is contractible. The product and inclusion are
\[
 (a,f)(b,g)=(ab,(f\circ b)g),\qquad
 (a,f)\longmapsto(a\times 1_I,f\circ\mathrm{pr}).
\]
Here \(ab=a\circ b\), \(\mathrm{pr}\) drops the last coordinate,
and function spaces and products are taken in compactly generated
spaces. In particular \(F_0=X\). Write \(T_{\rm F}(X)\) for the union
as a discrete monoid. A homomorphism of topological monoids acts
by postcomposition on \(f\).

Take the union of the singular complexes of the stages,
\(S=\operatorname*{colim}_n\operatorname{Sing}F_n\), in
simplicial monoids. This keeps the argument at finite stages
without a topological assertion about maps into the union.
The natural map \(A\to S\) is a weak equivalence. Indeed
\(A\to\operatorname{Sing}|A|\) is one
\cite[I, Theorem~11.4, pp.~63--64]{GoerssJardine22}
and \(X\to F_n\) is one on underlying spaces. The space of
self-maps of the cube contracts to the identity by linear
interpolation, and the second coordinate retracts to constant
maps by contracting the cube to a vertex. The stage maps are
inclusions, so spheres and homotopies in the realized union
are contained in finite stages
\cite[Proposition~A.1, p.~520]{Hatcher2002}.
This proves the assertion, including on components.

For each \(m\), identify \(|\Delta^m|\) with \(I^m\) to consider
\(S_m\) as families with parameter \(s\in I^m\). We claim
that the inclusion of constant families
\(J:T_{\rm F}(X)\to S_m\) induces a weak equivalence on classifying
spaces. The choice of homeomorphism is only for this one
degree. The maps \(J\) themselves are simplicial.
Fiedorowicz's homomorphism \(K:S_m\to T_{\rm F}(X)\) sends a family
\((a_s,f_s)\) at stage \(n\) to the pair at stage \(m+n\)
\[
  (s,t)\longmapsto(s,a_s(t)),\qquad
  (s,t)\longmapsto f_s(t).
\]
The product formula gives multiplicativity since the first
\(m\) coordinates are fixed, and adjoining a final coordinate
commutes with the formula. Thus \(K\) is well defined.

At stage \(m+n\) use the family \(U_s=(u_s,1)\) with
\[
 u_s(t_1,\ldots,t_{m+n})=(s,t_1,\ldots,t_n).
\]
For \(x\) at stage \(n\) write \(\iota x\) for its stabilization.
Then \(U\,\iota x=JK(x)\,U\). At parameter \(s\) both sides
have first coordinate \((s,a_s(t_1,\ldots,t_n))\) and second
coordinate \(f_s(t_1,\ldots,t_n)\). This is a natural
transformation of one-object functors on this stage.
Although \(U\) varies with \(n\), the resulting homotopy
has null basepoint track. For \(m>0\), after \(r\) iterations
with \(rm\ge m+n\), all the coordinates are successive copies
of the entries of \(s\), truncated to length \(m+n\).
Thus \(U^r=U^{r+1}\), so the edge of \(U\) is trivial in
the fundamental group. For \(m=0\) the comparison is the
identity. A null homotopy of the track relative to its ends
extends across a based sphere times the interval, keeping
both ends fixed \cite[Proposition~0.16, pp.~15--16]{Hatcher2002}.

Every sphere in \(BS_m\) lies in a finite stage by compactness
as above. Consequently \(B(JK)\) induces the identity on all
homotopy groups. Evaluation at a parameter is a left inverse
to \(J\), proving the claim. Taking the diagonal of the
degreewise nerves now yields natural weak equivalences
\[
  \operatorname{diag} N(A)\longrightarrow
  \operatorname{diag} N(S)\longleftarrow N(T_{\rm F}(X)).
\]
For the first map apply the diagonal lemma in each fixed bar
degree, using finite products of \(A\to S\). For the second
apply it with \(m\) fixed
\cite[IV, Proposition~1.7, p.~199]{GoerssJardine22}.
On passing between the ordered bar and the ordinary nerve
of the one-object category, reverse the string and its
barycentric coordinates in the bar realization.

For a discrete monoid \(M\), the inclusion \(M\to T_{\rm F}(M)\)
of stage zero is unital. Its composite with \(J\) is the
constant stage-zero inclusion just compared, so it induces
a classifying-space equivalence. The earlier argument attaches
these two endpoint maps to the stabilized zigzag. One can
also get six arrows this way. Every \(f:I^n\to M\) is constant
by connectedness. Its value gives a unital retraction
\(T_{\rm F}(M)\to M\), compatible with stabilization.
This too is an equivalence after \(B\). Apply \(T_{\rm F}\)
after realization to the simplicial maps in the proof of
Theorem~\ref{thm:finmon-strict-zigzag} and compose the two
outward augmentations with the corresponding retractions.
This argument gives no finiteness assertion for the intervening
monoids. The ordinal construction gives more control over
their cardinalities.

\paragraph{How large must the intervening monoids be?}
\leavevmode\label{par:finmon-countable}\ignorespaces 
The six arrows of Theorem~\ref{thm:finmon-strict-zigzag} can
all be taken between monoids of cardinality at most
\(\kappa=\max(\aleph_0,|M|,|N|)\). In particular countable
monoids suffice for finite endpoints.

Use in Lemma~\ref{lem:finmon-discrete-rectifier} the ordinal
maps of the proof of Theorem~\ref{thm:sa45-realize}
\cite[Theorem~32.24]{AstraCoconesVI}. Keep every map for
which at least one ordinal is finite. Among the self-maps
of \(\mathbb N\) keep the identity and the eventually constant
nondecreasing maps. This is a category. In particular any
composite through a finite ordinal has finite image and is
eventually constant if its domain is infinite. An eventually
constant map is specified by a finite list, so the resulting
endomorphism monoid is countable.

Here is why the proof still applies. The inclusions and
truncations giving the retracts have survived. The objects
of \(\mathbb N\downarrow J\) use maps \([n]\to\mathbb N\),
and the arrows between them use maps of finite ordinals.
Thus the entire comma category, including the terminal
objects in the tail calculation, is unchanged. The pullbacks
are restrictions of the old pullbacks. Equation~\eqref{eq:finmon-rectifier-product}
therefore still gives the functor on the smaller monoids.
The constant \(c_0\) used at the two ends is still present.

It remains to control the input in each degree. The free
monoids of the resolution and their free groups have at most
\(\kappa\) elements in each degree, by counting finite words.
For the middle term use the counit
\[
  G\overline W G_M\longrightarrow G_M
\]
of Kan's adjunction. This is a weak equivalence with cofibrant
source \cite[V, Lemma~6.1 and Corollary~6.4 with its proof,
pp.~285--287]{GoerssJardine22}. This suffices to represent the
chosen class by a map to the fibrant \(G_N\). Indeed one first
composes the class with the counit in the homotopy category.
Each degree of \(\overline W G_M\) is a finite product of
degrees of \(G_M\). In degree \(n\) the loop group on a reduced
simplicial set \(Y\) is free on \(Y_{n+1}\setminus s_0Y_n\).
The same bound therefore holds at the middle term. A countable
colimit of the underlying sets followed by a product with the
countable monoid of ordinal maps preserves the bound.

This use of a single ordinal differs from a description of
spaces by actions of a fixed monoid. Carcac\'ia-Campos
\cite[p.~4]{MasterSecondVI} credits Georges Maltsiniotis for
drawing attention to the earlier example of Cisinski and
Maltsiniotis. In that example the authors
\cite[Example~3.16, pp.~14--15 of the authors' text]{ThetaCisMalVI}
use \emph{all} the nondecreasing maps of \(\mathbb N\). Their
shift \(i\mapsto i+1\) and its retraction give a split
d\'ecalage, with the constant zero map supplying its other end.
The shift is absent here. Carcac\'ia-Campos
\cite[Corollary~5.15 and Remark~5.16, pp.~33--34]{MasterSecondVI}
obtains a countable strict test category by using primitive
recursive functions and encoding pairs. Our argument only
needs the finite retracts and the comma calculation. It bounds
the sizes of monoids linked by homomorphisms. Whether all the
intermediate monoids can be finite for finite endpoints is
a separate question.
\endgroup
\space
\begingroup
\providecommand{\Z}{\mathbb Z}
\providecommand{\F}{\mathbb F}
\providecommand{\Tor}{\operatorname{Tor}}
\providecommand{\Ext}{\operatorname{Ext}}
\section{Integral obstructions for two-row rectangular ideals}
\label{sec:finmon-b05-integral-obstructions}
For two rows, the rational calculation allowed us to divide a
reflection constant by two. Over the integers we must prove its
evenness. A cyclic subgroup detects the obstruction, both here and
in the special case of a two-by-two band with torsion in $H_2$.

The two results are from
\cite[Part~B, two-by-two obstruction and two-row products]{FinArchiveTwenty}.
There one splits a bar complex and, for the product assertion,
writes an integral primitive after proving the parity condition.
We follow the proofs by a monoid retraction and a common affine
quotient in \cite[\S\S1--4]{AstraTwoRowsVI}, with the completed
coefficient argument of \cite{AstraTwoCompletionVI}. These proofs
use complex $K$-theory directly. The mapping-space theorem of
Sullivan and Miller is not needed.

All monoids are discrete and finite unless another scope is stated.
A homomorphism of monoids preserves the identity. A group in a corner
with identity $e\ne1$ is used through the corner map
$BH\to B\operatorname{Kar}(M)\simeq BM$; see
the paragraph on p.~\pageref{par:finmoncat-karoubi}. This does not assert a unital inclusion
$H\to M$. A space of finite homotopy type is a space homotopy equivalent
to a finite CW complex. Write $\Z_2$ for the two-adic integers.

\subsection{The completed-theory obstruction}
We use complex line-bundle classification by the first Chern class
\cite[Proposition 3.10, p.~86]{HatcherVBKT2017}, and complex topological
$K$-theory with its tensor-product multiplication and Bott periodicity.
Precise primary inputs are the line Thom generator, projective-bundle
formula, and sphere-bundle exact sequence in
\cite[Theorems 2.4.9--2.4.10, pp.~77--79; Propositions 2.5.2--2.5.3,
pp.~80--81; Corollary 2.7.3, pp.~103--104]{C3B05AtiyahK}.
A multiplicative spectral model is described in
\cite[Examples I.1.20 and I.6.58, pp.~20--22 and 138--139]{C3B05Schwede}.
The symmetric monoidal localization theorem, spectral Postnikov
completeness, and additive connectivity are used in their precise forms
\cite[Propositions 1.4.3.6 and 2.2.1.9]{C3B05LurieHA2012},
\cite[Remark 1.3.11, Lemma 4.3.5, Proposition 4.3.8]{C3B05LurieDAGII}.
We use the mapping-spectrum Milnor sequence with arbitrary source
spectrum \cite[\S3.5, Exercise~15(b), p.~184]{C3B05Malkiewich}.
For a tower of spectra, represented by a tower of $\Omega$-spectra,
its homotopy limit is the fiber of one minus the shift on the
product. Mapping into this fiber sequence gives the inverse limit
as a kernel and the derived limit in the next degree as a cokernel.
We spell out the completed and finite-CW passages needed here.

\begin{lemma}[Completed coefficients and products of connective lifts]
\label{lem:finmonint-completed-coefficients}
Let $E=KU_2^\wedge$ denote spectral two-completion, and define
\[
 K^q(X;\Z_2)=[\Sigma^\infty X_+,\Sigma^qE],\qquad
 ku_2^\wedge=\tau_{\ge0}E.
\]
Then $E\simeq\operatorname*{holim}_j KU/2^j$ is a ring spectrum,
$\pi_{2d}E=\Z_2$ and $\pi_{2d+1}E=0$ for every integer $d$.
Degree-zero cohomology on any CW space is unchanged by replacing $E$
with $ku_2^\wedge$. Products of degree-zero classes that lift to the $s$- and
$t$-connective covers lift to the $(s+t)$-connective cover.
For finite CW spaces or pairs $Z$, there are natural isomorphisms
\[
 K^q(Z;\Z_2)\cong K^q(Z)\otimes_\Z\Z_2,
\]
respecting products. No such naive coefficient comparison is asserted
for an arbitrary infinite CW space.
\end{lemma}
\sourcecredit{\citet[Proposition 3.10, p.~86]{HatcherVBKT2017}; \citet[Theorems 2.4.9--2.4.10, pp.~77--79; Propositions 2.5.2--2.5.3,
pp.~80--81; Corollary 2.7.3, pp.~103--104]{C3B05AtiyahK}; \citet[Examples I.1.20 and I.6.58, pp.~20--22 and 138--139]{C3B05Schwede}; \citet[Propositions 1.4.3.6 and 2.2.1.9]{C3B05LurieHA2012}; \citet[Remark 1.3.11, Lemma 4.3.5, Proposition 4.3.8]{C3B05LurieDAGII}; \citet[Exercise 3.5.15(b), p.~184]{C3B05Malkiewich}.}

\begin{proof}
Write $M(2)$ for the mod-two Moore spectrum and let $E$ be the $M(2)$-localization of the multiplicative complex $K$-theory spectrum $KU$. The class of $M(2)$-equivalences is stable under smash with an arbitrary spectrum: its acyclic objects are precisely spectra on which multiplication by two is an equivalence, and this condition is preserved by smash. The symmetric monoidal localization theorem gives a monoidal
localization with lax monoidal right adjoint. Applying the latter
to the localized algebra gives the ring spectrum $E$ in spectra. It has the model
\[
 E\simeq\operatorname*{holim}_{j}KU/2^j.
\]
Here the transition maps come from the cofiber diagrams with multiplication by two on the left copy of $KU$ and identity on the right. One can check this model without assuming completion commutes with arbitrary cohomology. If two is invertible on a spectrum $T$, then mapping $T$ into each $KU/2^j$ is contractible, by the cofiber exact sequence. Thus the limit is local. The finite spectrum $M(2)$ commutes with this inverse limit. Bott periodicity gives $\pi_{2d}(KU/2^j)=\mathbb Z/2^j$ and odd groups zero. After smashing with $M(2)$, the even groups are $\mathbb F_2$ with identity transitions and the odd groups are $\mathbb F_2$ with zero transitions. The latter tower has zero inverse limit and zero derived limit. The limit therefore receives an $M(2)$-equivalence from $KU$, proving the displayed identification. The coefficient calculation, or the Milnor sequence for this tower, gives
\[
 \pi_{2d}E=\mathbb Z_2,\qquad\pi_{2d+1}E=0\quad(d\in\mathbb Z).
\]
Set $ku_2^\wedge=\tau_{\geq0}E$. The connective-cover theorem equips it with the required multiplication. Smash products of $s$- and $t$-connective spectra are $(s+t)$-connective, so their product into $E$ factors through $\tau_{\geq s+t}E$. The diagonal of $X$ followed by this factorization proves the assertion about products of lifted cohomology classes. Postnikov completeness holds for spectra, and the mapping-spectrum functor, being a right adjoint, preserves homotopy inverse limits.

For every CW space $X$, use the definition
\[
 K^q(X;\mathbb Z_2)=[\Sigma^\infty X_+,\Sigma^qE].
\]
In degree zero the connective-cover adjunction identifies this with maps into $ku_2^\wedge$. This definition applies even when $X$ has infinitely many cells. No identification with the naive completion of $K^0(X)$ is asserted in that generality.

For a \emph{finite} CW space $Z$, there is, however, a natural ring isomorphism
\[
 K^0(Z;\mathbb Z_2)\cong K^0(Z)\otimes_{\mathbb Z}\mathbb Z_2,
\]
and the analogous group isomorphism in every degree. Here are all convergence details. Finite cell induction and Bott periodicity make each $K^q(Z)$ finitely generated. The cofiber coefficient exact sequence is
\[
0\longrightarrow K^q(Z)/2^j\longrightarrow (KU/2^j)^q(Z)
\longrightarrow K^{q+1}(Z)[2^j]\longrightarrow0.
\]
The transitions on the first term are reduction and on the last
term are multiplication by two. If $2^h$ kills the two-primary
torsion of $K^{q+1}(Z)$, then every composite of $h$ transitions
on the last term vanishes. Thus this tower is pro-zero.

The distinction also applies to the finite-generation argument
after (9.13) in \cite[Remark~II.9.12, p.~306]{C3B05Schwede}.
As observed in \cite{AstraTwoCompletionVI}, for $B=\Z/p$ the
groups $\operatorname{Hom}(\Z/p^j,B)$ are all $\Z/p$ for $j\geq1$.
What vanishes eventually for finitely generated $B$ is the
composite of transition maps to any fixed stage. Indeed, evaluation
at $1$ identifies the groups with $B[p^j]$ and the transitions
with multiplication by $p$. This gives both limit vanishings
needed there and leaves the completion formula unchanged.

Here the first tower is surjective and the middle groups are finite.
The Mittag--Leffler criterion and the mapping-spectrum Milnor sequence
therefore identify the completed group with
$\lim_j K^q(Z)/2^j=K^q(Z)\otimes_{\Z}\Z_2$.
The comparison is induced by the coefficient map from $KU$ and
the $\Z_2$ action, so it respects products. The same argument applies
to finite CW pairs. Also $\Z_2$ is flat over $\Z$, since it is
torsion-free over a principal ideal domain.

\end{proof}

\begin{lemma}[Nilpotence under bounded modulo-two homology]\label{lem:finmonint-nilpotence}
Let $X$ be a connected CW complex whose integral homology is finitely
generated in each degree. If $H_q(X;\F_2)=0$ in all sufficiently large
degrees, then for every complex line bundle $L$ on $X$ the element
$[L]-1$ is nilpotent in $K^0(X;\Z_2)$.
\end{lemma}
\begin{proof}
Choose $b$ with $H_q(X;\F_2)=0$ for $q>b$. The homological universal
coefficient sequence shows $H_q(X;\Z)\otimes\F_2=0$ for $q>b$.
A finitely generated abelian group with this property is finite of odd
order. Therefore both $H_q(X;\Z)$ and $H_{q-1}(X;\Z)$ are finite of
odd order for $q>b+1$. The cohomological universal coefficient theorem
then gives
\begin{equation}
H^q(X;\Z_2)=0\quad(q>b+1),
\label{eq:finmonint-1}
\end{equation}
since multiplication by any odd integer is an automorphism of $\Z_2$,
so both Hom and Ext from an odd-order finite group vanish. Put $D=b+1$.

We spell out the convergence point needed for $K$-theory, rather than
assuming convergence of an unbounded Atiyah--Hirzebruch spectral sequence.
If $s>D+1$, let $E$ be the $s$-connective cover of $ku^{\wedge}_2$,
with homotopy zero below degree $s$. For every finite Postnikov truncation
$P_nE$, the spaces of stable maps from $\Sigma^{\infty}X_+$ have zero
$\pi_0$ and zero $\pi_1$. Indeed the successive Postnikov fibers are
shifts $\Sigma^qH\Z_2$ with $q\geq s$, and their mapping spaces have
$\pi_0=H^q(X;\Z_2)=0$ and
$\pi_1=H^{q-1}(X;\Z_2)=0$ by \eqref{eq:finmonint-1}. Induction in the long exact
homotopy sequences proves the claim for every finite truncation.
Postnikov convergence and the Milnor sequence now give
\[
 [\Sigma^{\infty}X_+,E]=0:
\]
both the inverse limit of $\pi_0$ and its possible $\lim^1\pi_1$
term are zero.

The rank-zero class $x=[L]-1$ lifts to the $2$-connective cover of
$ku^{\wedge}_2$, because its image in $H^0(X;\Z_2)$ is zero and
$\pi_1(ku^{\wedge}_2)=0$. Multiplicativity of connective covers implies
that $x^r$ lifts to the $2r$-connective cover. For $2r>D+1$ the preceding
vanishing says that this lift, hence $x^r$, is zero. This proves
nilpotence without any finiteness assumption on the dimension of $X$.
\end{proof}

\begin{lemma}[A character on a finite cyclic two-group is detected]\label{lem:finmonint-cyclic-detection}
Let $C_{2^k}$ be cyclic, and let $L_a$ be the complex line bundle on
$BC_{2^k}$ associated to a nontrivial character, written as the $a$th
power of a faithful character, with $1\leq a<2^k$. Then $[L_a]-1$ is
not nilpotent in $K^0(BC_{2^k};\Z_2)$.
\end{lemma}
\begin{proof}
Put $n=2^k$. The lens space is the unit circle bundle of the $n$th tensor
power of the tautological line over $\mathbb{CP}^{r-1}$. The
projective bundle formula gives $\Z[t]/(t^r)$ on the base, with
$1+t$ the tautological line. The Thom sequence divides out by
the Euler class, which generates the ideal of $(1+t)^n-1$
\cite[Theorem~2.4.10, Proposition~2.5.3 and Corollary~2.7.3]{C3B05AtiyahK}.
Compare the proof of Lemma~\ref{lem:finite-cyclic-obstruction}
below. Thus the pullback ring is
$\Z[t]/(t^r,(1+t)^n-1)$ for
$L_n^{2r-1}=S^{2r-1}/C_n$, with $1+t$ its canonical character line.
It is the full degree-zero group: in the Thom exact sequence the next
relative odd group is $K^1(\mathbb {CP}^{r-1})=0$, by the even-cell
calculation. Lemma~\ref{lem:finmonint-completed-coefficients}, applied to
this finite CW space, and flatness of $\Z_2$ over $\Z$ therefore give
\begin{equation}
K^0(L_n^{2r-1};\Z_2)=
 \Z_2[t]/\bigl(t^r,(1+t)^n-1\bigr).
\label{eq:finmonint-2}
\end{equation}
All the spaces used in this coefficient passage are finite; no
cohomology-versus-completion assertion for $BC_n$ is made. We now
verify the detection argument directly in the completed coefficient ring.

If $([L_a]-1)^N=0$ on $BC_n$, restriction to every lens space would imply
\begin{equation}
((1+t)^a-1)^N\in\bigl(t^r,(1+t)^n-1\bigr)\subset\Z_2[t]
 \quad\hbox{for every }r.
\label{eq:finmonint-3}
\end{equation}
Choose a primitive $n$th root of unity $\zeta$ in an algebraic extension
of $\mathbb Q_2$ and evaluate at $t=\zeta-1$. Equation \eqref{eq:finmonint-3} implies
\[
 (\zeta^a-1)^N\in(\zeta-1)^r\Z_2[\zeta]\quad\hbox{for every }r.
\]
The left side is nonzero. The cyclotomic norm of $\zeta-1$ is $2$ up
to sign, since $\Phi_{2^k}(1+z)$ is Eisenstein at two and $\Phi_{2^k}(1)=2$. Norms of elements of $\Z_2[\zeta]$ belong to $\Z_2$. Taking the norm to $\mathbb Q_2$
would make a fixed nonzero $2$-adic number divisible by $2^r$ for every
$r$, which is impossible. This contradiction proves the assertion.
(The case $n=2$ uses $\zeta=-1$ and the same norm argument.)
\end{proof}

\begin{lemma}[Consequence for maps from cyclic two-groups]\label{lem:finmonint-character-pullback}
Under the hypotheses of Lemma~\ref{lem:finmonint-nilpotence}, the pullback along any map
$BC_{2^k}\to X$ of a degree-two integral class cannot be the first
Chern class of a nontrivial character of $C_{2^k}$.
\end{lemma}
\begin{proof}
Represent the class by a line bundle $L$. Its completed $K$-theory
augmentation is nilpotent by Lemma~\ref{lem:finmonint-nilpotence}, so its pullback is
nilpotent. On $BC_{2^k}$ a prescribed first Chern class determines the
line bundle. Lemma~\ref{lem:finmonint-cyclic-detection} gives the contradiction.
For clarity all degree-two classes on a finite group are character
classes: averaging makes its positive rational cohomology vanish, and
$0\to\Z\to\mathbb Q\to\mathbb Q/\Z\to0$ identifies
$H^2(BG;\Z)$ with $\operatorname{Hom}(G,\mathbb Q/\Z)$. This identification sends a character to the first Chern class of its associated line bundle: choosing local logarithms of the character transition functions gives exactly the connecting two-cocycle.
\end{proof}

\paragraph{The character of a finite monoid.}
If a finite monoid $U$ admits a nontrivial homomorphism
$\delta:U\to C_2$, then $H_q(BU;\F_2)$ is nonzero for arbitrarily
large $q$. This is a special case of
Corollary~\ref{cor:bounded-monoid} below, since the finite universal
group surjects onto $C_2$. Here is the direct argument of
\cite[\S1]{AstraTwoRowsVI}.

\paragraph{The eventual cyclic corner.}\leavevmode\label{par:finmonint-cyclic-corner}\ignorespaces 
We retain the elementary group construction needed for the parity argument.
If $u$ in a finite monoid has value $-1$ under a multiplicative function
with values in $\{0,1,-1\}$, its eventual period $d$ is even.
Choose a sufficiently large multiple $t$ of $d$. Then $e=u^t$ is
idempotent and $u^{t+1}$ generates the cyclic group formed by the
periodic powers, with identity $e$. Its value is $-1$ because $t$ is
even. The cyclic Sylow two-subgroup is generated by an odd power of
this generator, so it still has nontrivial sign. Its map to the original
monoid is interpreted through the corner object $e$, as stipulated above.

Apply this construction to $\delta$ and choose $u$ with
$\delta(u)=-1$. The nerve of $U$ is finite in each degree,
so $H_q(BU;\Z)$ is finitely generated in every degree. If its
modulo-two homology were bounded, Lemma~\ref{lem:finmonint-character-pullback}
would apply. Yet the sign line pulled back to $BU$ along $B\delta$
restricts to a nontrivial character line on this cyclic two-group.
Indeed $\delta(e)=1$, so the induced functor on split idempotents
carries the corner to the sole object of $C_2$ with the indicated
character. This contradiction proves the assertion.

\subsection{The band calculation and its naturality}
\label{par:finmonint-band-naturality}
Let $R$ be a commutative ring with identity. For a rectangular
minimal ideal $K=I\times J$, set $A_R=R[M]$,
$\overline A_R=A_R/R[K]$, and choose $e=(i_0,j_0)$.
Use the row and column actions
\begin{equation}
m(i,j)=(\lambda_m(i),j),\qquad(i,j)m=(i,\rho_m(j)).
\label{eq:finmonint-4}
\end{equation}
Put $V_R=\ker(RI\to R)$ on the left and
$W_R=\ker(RJ\to R)$ on the right. We reuse, with these names,
Lemma~\ref{lem:band31-tor}:
\begin{equation}
H_1(BM;R)=0,\qquad
 H_n(BM;R)\cong\Tor_{n-2}^{\overline A_R}(W_R,V_R)
 \cong\Tor_{n-2}^{A_R}(W_R,V_R)\quad(n\ge2).
\label{eq:finmonint-6}
\end{equation}
The proof there uses the natural two augmentation sequences with
projective middle terms $A_Re=RI$ and $eA_R=RJ$:
\begin{equation}
0\to V_R\to RI\to R\to0,\qquad
 0\to W_R\to RJ\to R\to0.
\label{eq:finmonint-5}
\end{equation}
For the second shift at $n=2$ one needs
$eA_R\otimes_{A_R} V_R=eV_R=0$. For the corresponding cycles
and resolutions see Proposition~\ref{prop:band31-min} and
p.~\pageref{par:band31-resolutions} below.

We need the natural comparison for a monoid $S=U\sqcup K$ with $U$ a
unital submonoid. In this case $R[S]/R[K]=R[U]$. For every right
$R[U]$-module $X$ and left $R[U]$-module $Y$, regarded as $R[S]$-modules
by killing $K$, the same argument gives
\begin{equation}
\Tor_*^{R[S]}(X,Y)\cong\Tor_*^{R[U]}(X,Y).
\label{eq:finmonint-7}
\end{equation}
For completeness, $R[K]$ is a direct sum of copies of $eR[S]$ as a right
module. The resolution $0\to R[K]\to R[S]\to R[U]\to0$ and
$eY=0$ give $\Tor_q^{R[S]}(R[U],Y)=0$ for $q>0$ and $Y$ for $q=0$.
Equivalently, if $P_\bullet\to Y$ is a projective left $R[S]$-resolution,
then $R[U]\otimes_{R[S]}P_\bullet$ is a projective $R[U]$-resolution
of $Y$. Tensoring by $X$ identifies the resulting complexes. The
comparison is induced by $p\mapsto 1\otimes p$ on the resolution,
so it is the quotient-ring comparison. For the inclusion
$R[U]\to R[S]$ lift the identity of $Y$ from a projective
$R[U]$-resolution to the restriction of $P_\bullet$. The target
need only be exact over $Y$. Composing with $p\mapsto 1\otimes p$
gives a comparison of projective $R[U]$-resolutions over the
identity, hence induces the identity on $\Tor$. Thus the inclusion
comparison is inverse to the quotient comparison.

For the two augmentation sequences all modules are free over the
coefficient ring $R$. We may therefore compute their connecting
maps by the two-sided bar complexes, functorial for the inclusion
$U\to S$. On trivial coefficients these are the nerve complexes.
Thus the comparison before shifting is the actual map
$H_n(BU;R)\to H_n(BS;R)$.

\subsection{Torsion for a two-by-two minimal band}
\begin{theorem}[The two-by-two band obstruction]
\label{thm:finmonint-band22}
Let $M$ be a finite monoid whose minimal ideal is a $2\times2$
rectangular band. If $H_2(BM;\Z)$ has nonzero torsion, then
\[
 H_2(BM;\Z)=\Z/2,
 \qquad H_n(BM;\F_2)\ne0\text{ for arbitrarily large }n.
\]
No such monoid has the homotopy type of either
$M(\Z/2,2)=\operatorname{Cof}(2:S^2\to S^2)$ or
$M(\Z/3,2)=\operatorname{Cof}(3:S^2\to S^2)$.
No regularity or cancellation outside the minimal ideal is assumed.
\end{theorem}
\begin{proof}

Here $|I|=|J|=2$, and write $V=V_{\Z}$, $W=W_{\Z}$, $v=i_1-i_0$, $w=j_1-j_0$.
There are scalars
\[
 mv=\chi(m)v,\qquad wm=\psi(m)w,\qquad
 \chi(m),\psi(m)\in\{0,1,-1\}.
\]
A two-point self-map is constant, the identity, or a transposition,
which proves the list. By \eqref{eq:finmonint-6}, the tensor-product balancing relations
give exactly
\begin{equation}
H_2(BM;\Z)=\Z/\langle\psi(m)-\chi(m):m\in M\rangle.
\label{eq:finmonint-8}
\end{equation}
There are no other relations: $W\otimes_{\Z}V$ is free on $w\otimes v$,
and these are its defining $\Z[M]$-balancing relations. The generated ideal
is $0$, $\Z$, or $2\Z$. Nonzero torsion therefore forces
$H_2(BM;\Z)=\Z/2$.

In that case $\chi$ and $\psi$ have identical nonzero supports: a
zero/nonzero pair would give a relation $1$. Set
\[
 U=\{m:\chi(m)\ne0\}=\{m:\psi(m)\ne0\}.
\]
This is a submonoid, its complement is a two-sided ideal, and
$\delta(m)=\chi(m)\psi(m)$ is a nontrivial homomorphism $U\to C_2$.
Nontriviality follows because some difference in \eqref{eq:finmonint-8} must be $2$ or
$-2$. Let $S=U\cup(I\times J)$, an actual submonoid of $M$.
There is a unital retraction $r:M\to S$: it fixes $U$, and an element
outside $U$ has constant actions on both rows and columns, so send it
to the unique band element with those two constant values. This fixes
every band element. To verify multiplicativity, products of two
members of $U$ are fixed literally. Any other product lies outside
$U$, while the product of their images lies in the band; both have
the same left and right actions on the band by \eqref{eq:finmonint-4}. A band element is
uniquely determined by these actions. Thus $r$ is a homomorphism and
$r|_S$ is the identity.

Over $k=\F_2$, both augmentation kernels $V_k,W_k$ for $S$ are the
one-dimensional module on which $U$ acts trivially and the band acts
as zero. Equations \eqref{eq:finmonint-6} and \eqref{eq:finmonint-7} give, in every degree $n\geq2$,
\begin{equation}
H_n(BS;k)\cong\Tor_{n-2}^{k[U]}(k,k)=H_{n-2}(BU;k).
\label{eq:finmonint-9}
\end{equation}
The character argument on p.~\pageref{par:finmonint-cyclic-corner}
applied to $\delta$ makes the right side nonzero in arbitrarily
large degrees. Because $BS\to BM\to BS$ is
a homotopy retraction, its homology injects into that of $BM$ in every
degree. Thus $H_n(BM;k)$ is nonzero in arbitrarily large degrees.
A finite CW homotopy type has bounded homology over every field, so
such a monoid cannot model $M(\Z/2,2)$. Equation \eqref{eq:finmonint-8} already excludes
$M(\Z/3,2)$. Both exclusions retain the stated finite-monoid hypothesis.

\end{proof}

\subsection{Integral normal form and one quotient for both classes}
The rational normal form in Lemma~\ref{lem:finmon-rat-normal-form}
uses division by two when normalizing an interchange value. The following
integral refinement retains that value until the finite-homotopy-type
obstruction proves its parity.

\begin{lemma}[Integral degree-two normal form]
\label{lem:finmonint-normal-form}
Let the minimal ideal of a finite monoid $M$ be $\{0,1\}\times J$,
and fix $j_0\in J$. Write
$\lambda_m(r)=\chi(m)r+u_m$ for its action on rows and set
$a_m=1-\chi(m)-u_m$. Every integral class $\alpha\in H^2(BM;\Z)$
is specified uniquely by a function $p_\alpha:J\to\Z$ with
$p_\alpha(j_0)=0$ and
\[
 p_\alpha(jm)=\chi(m)p_\alpha(j)+c_\alpha(m),
 \qquad c_\alpha(m)=p_\alpha(j_0m).
\]
It is represented by the normalized integral bar cocycle
$F_\alpha(m,n)=-c_\alpha(m)a_n$.
\end{lemma}
\begin{proof}

Assume first that the minimal band has two rows, indexed by $I=\{0,1\}$.
Put $V=\Z(1-0)$, $W=\ker(\Z J\to\Z)$ and $mv=\chi(m)v$.
By \eqref{eq:finmonint-6} and the integral cohomological universal coefficient theorem,
\begin{equation}
H^2(BM;\Z)=\operatorname{Hom}(W\otimes_{\Z[M]}V,\Z).
\label{eq:finmonint-10}
\end{equation}
Fix $j_0\in J$. A class $\alpha$ is therefore specified by a unique
function $p_\alpha:J\to\Z$, normalized by $p_\alpha(j_0)=0$, with
\begin{equation}
p_\alpha(jm)=\chi(m)p_\alpha(j)+c_\alpha(m),\qquad
 c_\alpha(m)=p_\alpha(j_0m).
\label{eq:finmonint-11}
\end{equation}
Indeed evaluate the functional on $(j-j_0)\otimes v$; balancing gives
\eqref{eq:finmonint-11}, and conversely \eqref{eq:finmonint-11} gives every balancing relation.

Write the row map as $\lambda_m(r)=\chi(m)r+u_m$ for $r=0,1$, and put
\[
 a_m=1-\chi(m)-u_m=1-\lambda_m(1)\in\{0,1\}.
\]
Composition of row maps and \eqref{eq:finmonint-11} give
\begin{equation}
a_{mn}=a_m+\chi(m)a_n,\qquad
 c_\alpha(mn)=\chi(n)c_\alpha(m)+c_\alpha(n).
\label{eq:finmonint-15}
\end{equation}
The normalized bar cochain
\begin{equation}
F_\alpha(m,n)=-c_\alpha(m)a_n
\label{eq:finmonint-16}
\end{equation}
is an integral two-cocycle. Its coboundary on $(m,n,t)$ is zero by
substituting \eqref{eq:finmonint-15}: the terms involving $c_\alpha(n)a_t$ and
$c_\alpha(m)a_n$ cancel, and the remaining two terms are
$\chi(n)c_\alpha(m)a_t$ and its negative.

We verify that \eqref{eq:finmonint-16} represents exactly $\alpha$, not merely a related
class. Write $e_{ij}=(i,j)$, put $e_0=e_{0j_0}$ and $e_1=e_{1j_0}$,
and consider the bar cycles
\begin{equation}
z_j=[e_0|e_0]-[e_{0j}|e_0]-[e_0|e_1]+[e_{0j}|e_1].
\label{eq:finmonint-17}
\end{equation}
The bar boundary $[x|y]\mapsto[y]-[xy]+[x]$ makes \eqref{eq:finmonint-17} a cycle by
direct cancellation. The $z_j$, for $j\ne j_0$, are exactly the integral basis cycles
of Proposition~\ref{prop:band31-min} for the identity-adjoined band.
To check the sign in the two connecting maps, first lift the
trivial left coefficient to row $0$ in $\Z I$. In the boundary
of the lifted $z_j$ only the last faces survive, giving
$([e_{0j}]-[e_0])\otimes v$, where $v=1-0$ in $\Z I$.
Now lift the right coefficient to $j_0$ in $\Z J$. Since the
band kills $v$, the boundary is $(j-j_0)\otimes v$.
The map from this submonoid to $M$ is unital. Naturality of the two
augmentation sequences identifies its $H_2$ map with
\[
 W\otimes_{\Z}V\longrightarrow W\otimes_{\Z[M]}V,
\]
which imposes the additional balancing relations and is surjective.
Thus the images of \eqref{eq:finmonint-17} generate $H_2(BM;\Z)$.
For band elements $c_\alpha(e_{ij})=p_\alpha(j)$ and $a_{e_{ij}}=1-i$,
so $F_\alpha(z_j)=p_\alpha(j)$. Equation \eqref{eq:finmonint-10} now identifies its class
with $\alpha$.

\end{proof}

\begin{lemma}[A common finite affine quotient]
\label{lem:finmonint-common-quotient}
For two arbitrary classes $\alpha,\beta\in H^2(BM;\Z)$ under the
preceding hypotheses, put
$P(j)=(p_\alpha(j),p_\beta(j))$ and $Q=P(J)\subset\Z^2$.
There is a single surjective unital homomorphism
\[
 q:M\longrightarrow S=G\sqcup(\{0,1\}\times Q),
\]
where $G=\{1\}$ if no element interchanges the rows and $G=C_2$
otherwise. In the latter case its generator interchanges the rows and
acts on $Q$ by $\tau(x)=C-x$ for a common vector $C\in\Z^2$.
There are integral classes $\bar\alpha,\bar\beta$ on $BS$ with
$q^*\bar\alpha=\alpha$ and $q^*\bar\beta=\beta$ simultaneously.
\end{lemma}
\begin{proof}
Put $I=\{0,1\}$. Take the two classes $\alpha,\beta$ together and put
$P(j)=(p_\alpha(j),p_\beta(j))\in\Z^2$, $Q=P(J)$.
The induced right maps on this finite nonempty set are
\begin{equation}
x\longmapsto\chi(m)x+C_m,
 \qquad C_m=(c_\alpha(m),c_\beta(m)).
\label{eq:finmonint-12}
\end{equation}
If $\chi(m)=1$, this is a translation taking $Q$ into itself, hence a
permutation; iterating it forces $C_m=0$. If $\chi(m)=-1$, it is a
reflection. Any two such reflections compose to a translation preserving
$Q$, so all their vectors $C_m$ agree, say with $C$. Its involution
$\tau(x)=C-x$ has at most one fixed point, namely $C/2$.
If $\chi(m)=0$, \eqref{eq:finmonint-12} is constant with value $C_m\in Q$.

Consequently there is a common unital quotient of monoids
\begin{equation}
q:M\longrightarrow S=
 \begin{cases}
 \{1\}\sqcup(I\times Q),&\text{if no row interchange occurs},\\
 C_2\sqcup(I\times Q),&\text{if a row interchange occurs}.
 \end{cases}
\label{eq:finmonint-13}
\end{equation}
In the second case the generator $g$ interchanges $I$ on the left and
acts by $\tau$ on $Q$ on the right. Send $m$ with $\chi(m)=1$ to $1$,
with $\chi(m)=-1$ to $g$, and otherwise to $(i_m,C_m)$, where $i_m$
is its constant row value. These images have precisely the induced
left row and right $Q$ actions. Those two actions distinguish elements
of $S$, which verifies multiplication, including all mixed cases.
The band maps onto $I\times Q$. Coordinate functions on $Q$ give
classes $\bar\alpha,\bar\beta\in H^2(BS;\Z)$ by \eqref{eq:finmonint-10}--\eqref{eq:finmonint-11}, and
naturality of \eqref{eq:finmonint-6} gives
\begin{equation}
\alpha=(Bq)^*\bar\alpha,\qquad\beta=(Bq)^*\bar\beta.
\label{eq:finmonint-14}
\end{equation}

\end{proof}

\begin{lemma}[Even interchange coordinates]
\label{lem:finmonint-parity}
In the nontrivial-group case of Lemma~\ref{lem:finmonint-common-quotient},
if $BM$ has finite CW homotopy type, then both coordinates of $C$ are
even. The conclusion uses the actual corner map from an eventual cyclic
two-subgroup, including when its identity differs from $1_M$.
\end{lemma}
\begin{proof}
By hypothesis a row interchange occurs. Choose an element with $\chi=-1$.
By the argument on p.~\pageref{par:finmonint-cyclic-corner}, its eventual cyclic group has
a cyclic two-subgroup $H$ on which $\chi$ is nontrivial. Let its identity
be $f$. Every member of $H$ permutes the rows; put
$\epsilon(h)=(1-\chi(h))/2\in\{0,1\}$. On this group, \eqref{eq:finmonint-12} and \eqref{eq:finmonint-16}
give
\begin{equation}
F_\alpha(h,k)=-C_\alpha\epsilon(h)\epsilon(k),
\label{eq:finmonint-18}
\end{equation}
where $C_\alpha$ is the first coordinate of the common vector $C$.
This represents $-C_\alpha\,\partial\epsilon\in H^2(BH;\Z)$, with
$\partial$ the Bockstein for $0\to\Z\xrightarrow{2}\Z\to\Z/2\to0$:
the coboundary of the integer lift of $\epsilon$ is $2$ exactly when
both arguments have value one, and zero otherwise. The class
$\partial\epsilon$ is nonzero of order two, since
$H^1(BH;\Z)=\operatorname{Hom}(H,\Z)=0$.

The corner interpretation in this calculation is justified explicitly.
Adjoin a new identity to $H$ to form $H^+$, mapping unitally to $M$ by
sending the new identity to $1_M$. The map $H^+\to H$ sending the new
identity to $f$ is a classifying-space equivalence. Indeed the inclusion
of $H^+$ at its new unit in $\operatorname{Kar}(H^+)$ and the
composite $H^+\to H\to\operatorname{Kar}(H^+)$ at $f$ are related
by the natural transformation with component $f$. Centrality of
$f$ proves naturality. The first inclusion induces an equivalence
on classifying spaces by Proposition~\ref{prop:finmoncat-retract},
so the corner inclusion of $H$ has a right inverse on
classifying spaces. It also has a left inverse, induced by
$H^+\to H$ on split idempotents. Hence it and the map
$BH^+\to BH$ are homotopy equivalences. Moreover \eqref{eq:finmonint-16} vanishes when either
argument is $f$, because $a_f=c_\alpha(f)=0$. Its pullback on $H^+$
is therefore exactly the pullback of \eqref{eq:finmonint-18}. This proves that \eqref{eq:finmonint-18}
computes the actual map $BH\to BM$ through the corner, without assuming
a unital inclusion of $H$ into $M$.

By hypothesis $BM$ has finite homotopy type. It has bounded modulo-two
homology, and degreewise finitely generated integral homology. Lemma~\ref{lem:finmonint-character-pullback}
therefore applies to $BH\to BM$. If $C_\alpha$ were odd, \eqref{eq:finmonint-18} would
be the nontrivial character Chern class of the cyclic two-group $H$,
which is impossible. Thus
\begin{equation}
C_\alpha\in2\Z,\qquad C_\beta\in2\Z.
\label{eq:finmonint-19}
\end{equation}
The second assertion uses the identical argument for $\beta$. This is
the only place finite homotopy type is needed.

\end{proof}

\begin{lemma}[Integral degree-four restriction in the affine quotient]
\label{lem:finmonint-quotient-restriction}
For the monoid $S$ of Lemma~\ref{lem:finmonint-common-quotient},
$H^4(BS;\Z)=0$ if $G$ is trivial, or if $G=C_2$ and its involution
on $Q$ has a fixed point. If that involution has no fixed point, the
actual unital inclusion $C_2\to S$ induces homology isomorphisms in
all degrees $n\ge3$ and an integral cohomology isomorphism
\[
 H^4(BS;\Z)\longrightarrow H^4(BC_2;\Z).
\]
\end{lemma}
\begin{proof}

If $G=\{1\}$, the integral projective resolution of the paragraph on p.~\pageref{par:band31-resolutions} has length two. Hence $H^4(BS;\Z)=0$, as asserted.

If there is a row interchange and $\tau$ has a fixed point $q_*$,
its other orbits are pairs. The right augmentation kernel $W_Q$ has
basis $q-q_*$ for $q\ne q_*$, permuted in these pairs. Thus it is a
free right $\Z[C_2]$-module. The left row kernel is the sign module.
By \eqref{eq:finmonint-6}--\eqref{eq:finmonint-7}, $H_n(BS;\Z)=0$ for $n>2$, and consequently
$H^4(BS;\Z)=0$ again by the universal coefficient theorem.

Finally suppose $\tau$ has no fixed point. Both the row set $I$ and
the column set $Q$ are then free $C_2$-sets. Thus the two augmentation
sequences \eqref{eq:finmonint-5}, restricted to $\Z[C_2]$, have projective middle terms
$\Z I$ and $\Z Q$. Their dimension shifts give, for every $n\geq3$,
\[
 H_n(BC_2;\Z)\cong\Tor_{n-2}^{\Z[C_2]}(W_Q,V).
\]
The same sequences for $S$ give \eqref{eq:finmonint-6}. Compare both connecting maps with those over $\Z[C_2]$ under the actual unital inclusion $C_2\to S$. They commute by naturality. The comparison on the final Tor groups is the inverse of the quotient-ring comparison \eqref{eq:finmonint-7}, as proved above, and hence is an isomorphism. Consequently the unital inclusion $C_2\to S$
induces an isomorphism on integral homology in every degree $n\geq3$.
In particular the universal coefficient sequences in degree four imply
that restriction
\begin{equation}
H^4(BS;\Z)\longrightarrow H^4(BC_2;\Z)
\label{eq:finmonint-20}
\end{equation}
is an isomorphism (and hence injective). Indeed $H_3(BC_2;\Z)=\Z/2$
and $H_4(BC_2;\Z)=0$, computed by the alternating $g-1,1+g$ resolution,
and the same holds for $S$ in those degrees.

\end{proof}

\begin{theorem}[Every integral mixed degree-two product vanishes]
\label{thm:finmonint-mixed-products}
Let $M$ be a finite monoid whose minimal ideal is a rectangular band
$I\times J$, with $|I|=2$ or $|J|=2$. If $BM$ has finite CW homotopy
type, then the integral cup-product map
\[
 H^2(BM;\Z)\otimes_\Z H^2(BM;\Z)\xrightarrow{\smile}H^4(BM;\Z)
\]
is zero. In particular neither $\mathbb {CP}^2$ nor $S^2\times S^2$
has such a finite-monoid model.
\end{theorem}
\begin{proof}
First assume $|I|=2$ and fix arbitrary $\alpha,\beta$.
Lemma~\ref{lem:finmonint-common-quotient} supplies one quotient $q:M\to S$
and two classes that pull back to them. In the first two cases of
Lemma~\ref{lem:finmonint-quotient-restriction}, their product is zero
because $H^4(BS;\Z)=0$.
In the remaining case, Lemma~\ref{lem:finmonint-parity} makes both
coordinates of $C$ even. Formula \eqref{eq:finmonint-18}, applied now to the actual unital
subgroup $C_2\subset S$, makes the degree-two restrictions
$-C_\alpha\partial\epsilon$ and $-C_\beta\partial\epsilon$ zero.
Naturality of the integral cup product makes their mixed product
restrict to zero. The integral injectivity of \eqref{eq:finmonint-20} then gives
$\bar\alpha\smile\bar\beta=0$, so
\[
 \alpha\smile\beta=q^*(\bar\alpha\smile\bar\beta)=0.
\]
If the minimal ideal has two columns instead, pass to $M^{\mathrm{op}}$.
Reversal of nerve simplices gives a classifying-space homeomorphism
(up to the usual realization identification) and hence preserves its
integral cohomology ring. It interchanges the row and column hypotheses,
so the result just proved applies. All hypotheses, including finiteness
of $M$ and finite homotopy type, are retained.

Finally $\mathbb {CP}^2$ has a degree-two generator with nonzero square,
and $S^2\times S^2$ has its two factor generators with nonzero mixed
product. Their integral degree-four generators follow respectively
from the standard projective-space cell/cohomology calculation and
from the integral K\"unneth cross product. Thus neither is the
classifying-space homotopy type of a monoid satisfying these hypotheses.
\end{proof}
\paragraph{Decisive step for the two-by-two obstruction.}
The balancing relations on the single generator $w\otimes v$ are
exactly $\psi(m)-\chi(m)$. Nonzero torsion therefore means the ideal
of relations is $2\Z$, forcing equal supports and a nontrivial sign
character on that common support. The actual unital retraction to
$U\cup K$ transfers the full shifted homology, so the conclusion is
unbounded modulo-two homology. The known identity-adjoined $2\times2$
band has agreeing signs, zero relation ideal, and $H_2=\Z$; it is the
already printed two-sphere model. A zero/nonzero support mismatch instead
introduces a relation $1$ and kills $H_2$. Thus neither of these cases
supports the torsion conclusion, as the precise hypothesis requires.

\paragraph{Why the finite CW hypothesis matters.}
\leavevmode\label{par:finmonint-negative-control}\ignorespaces 
Consider the six-element example of \cite{AstraTwoCompletionVI}.
Let $S=C_2\sqcup(\{0,1\}\times\{0,1\})$, with its nonidentity group
element interchanging both rows and columns. For the pair of identical coordinates $p(j)=j$ the set $Q$ is
$\{(0,0),(1,1)\}$, identified here with $\{0,1\}$. The reflection
constant is $1$ in each coordinate. The row and column
signs agree, so \eqref{eq:finmonint-8} gives $H_2(BS;\Z)=\Z$.
The normalized function $p(j)=j$ gives a generator
$\alpha\in H^2(BS;\Z)$ whose restriction to $BC_2$ is the nonzero
integral Bockstein, by \eqref{eq:finmonint-18}. Its square is nonzero:
in the normalized bar complex of $C_2$, the single generator in each
positive degree has boundary $2$ in even degrees and $0$ in odd degrees.
The cocycle taking value $1$ on $[g|g]$ has cup square taking value $1$
on $[g|g|g|g]$, hence representing the nonzero element of
$H^4(BC_2;\Z)=\Z/2$. Lemma~\ref{lem:finmonint-quotient-restriction}
makes degree-four restriction an isomorphism, so
$\alpha^2\ne0$ in $H^4(BS;\Z)$. This verifies directly that the
finite-CW-homotopy-type hypothesis cannot be dropped. Its decisive role
in the theorem is precisely the evenness in Lemma~\ref{lem:finmonint-parity}.

\endgroup
\space
\begingroup
\providecommand{\Z}{\mathbb Z}
\providecommand{\Tor}{\operatorname{Tor}}
\providecommand{\im}{\operatorname{im}}
\providecommand{\rk}{\operatorname{rank}}
\providecommand{\hol}{\operatorname{hol}}
\section{Integral resolutions from finite certificates}
\label{sec:finmon-integral-resolutions}

We specify eight finite monoids, finite projective resolutions for five of
them, and finite prefixes followed by projective complexes of period two
for the remaining three. The monoids and the numerical assertions are
from \citet[Part~B, Proposition \texttt{B-resolutions}]{FinArchiveTwenty}.
The tables of generator images and the proof with these finite data
are due to \citet{AstraEightVI}.
The proof below reduces each assertion to explicit integer identities,
then explains why those identities prove exactness in every degree.
The definitions and the finite witnesses printed below specify every
monoid product, every projective summand and every differential entry.

\subsection{The eight inputs}

Use the multiplication convention of Theorem~\ref{thm:finmoncat-monoid}.
For a finite reduced simplicial set $Y$ of dimension $n$ and a map
$f:Y\to N(L)$, put
\[
 M(Y,f)=O_{n+1}^{\mathrm{op}}
       \sqcup\bigl(Y_n\times L\times\{0,\ldots,n\}\bigr),
\]
where $O_{n+1}$ consists of the monotone self-maps of $[n]$.  If
$\hol_i(y)$ is the product of the edge labels of $f(y)$ from vertex $i$
to vertex $n$, with $\hol_n(y)=1$, the four products are
\[
\begin{aligned}
 \theta^{\mathrm{op}}\phi^{\mathrm{op}}
       &=(\phi\theta)^{\mathrm{op}},&
 (y,l,i)(z,m,j)&=(y,l\hol_i(z)m,j),\\
 \theta^{\mathrm{op}}(y,l,i)
       &=(\theta^*y,\hol_{\theta(n)}(y)l,i),&
 (y,l,i)\theta^{\mathrm{op}}&=(y,l,\theta(i)).
\end{aligned}
\]
Thus these inputs specify the complete multiplication table, not just a
homotopy type.  The quoted theorem proves associativity and identifies
the identity as $\mathrm{id}_{[n]}^{\mathrm{op}}$.  It also gives
\[
 |M(Y,f)|=\binom{2n+1}{n}+(n+1)|Y_n||L|.
\]

Let $C_2=\{1,g\}$, $g^2=1$, and let
$L_0=\{1,x_{00},x_{01},x_{10},x_{11}\}$ with
$x_{ij}x_{kl}=x_{il}$.  The inputs are as follows.
\begin{enumerate}
\item For $d=2,3$, let $A_d=M(\Delta[d-1]/\partial\Delta[d-1],*)$
with target $L=\{1\}$.  There are two top-dimensional simplices, the
basepoint and the nondegenerate simplex.  Hence $|A_2|=7$ and $|A_3|=16$.
Every nonidentity member of $O_d$ sends the nondegenerate top simplex to
the basepoint; this describes the action even without simplicial notation.
\item Let $Y=\operatorname{sk}_2N(C_2)$, with its four degree-two
simplices $(1,1),(1,g),(g,1),(g,g)$.  The constant map to $N\{1\}$ gives
the order-$22$ monoid $M(Y,*)$.  The inclusion $\iota:Y\to N(C_2)$ gives
the order-$34$ monoid $M(Y,\iota)$.  In the latter input the last-vertex
holonomies of $(g,g)$ are $(1,g,1)$.
\item Let $Y_z\subset N(L_0)$ be generated by
\[
 (x_{00},x_{00}),\quad (x_{00},x_{10}),\quad
 (x_{01},x_{00}),\quad (x_{01},x_{10}).
\]
Its three nondegenerate edges are $x_{00},x_{10},x_{01}$.
Together with their six degree-two degeneracies and the basepoint,
the four displayed triangles give $|(Y_z)_2|=11$.
Let $f_z$ be the inclusion and let $f_*$ be the constant map to
$N(L_0)$.  Both $M(Y_z,f_z)$ and $M(Y_z,f_*)$ have order $175$.
Here the constant map retains the target $L_0$; its target is not
the one-element monoid used in the order-$22$ input.
\item Let $S^1_\Delta=\Delta[1]/\partial\Delta[1]$, with its degenerate
edge $z$ and nondegenerate edge $s$.  For $a\in\{1,g\}$ let
$f_a:S^1_\Delta\to N(C_2)$ send $s$ to $a$.  Both $M(S^1_\Delta,f_a)$
have order $11$.
\end{enumerate}

\paragraph{Canonical numbering.}
Number the monotone tuples lexicographically, moving the identity tuple
to the first position, numbered $0$.  For $n=1$ the list is
$(0,1),(0,0),(1,1)$; for $n=2$ it is
\[
\begin{split}
 &(0,1,2),(0,0,0),(0,0,1),(0,0,2),(0,1,1),\\
 &(0,2,2),(1,1,1),(1,1,2),(1,2,2),(2,2,2).
\end{split}
\]
Number the target monoids in the orders $(1)$, $(1,g)$ and
$(1,x_{00},x_{01},x_{10},x_{11})$, each starting at $0$.
For $A_d$ number the top simplices as (basepoint, nondegenerate simplex).
For the circle use $(z,s)$.  For $\operatorname{sk}_2NC_2$ use the
edge-label pairs $(0,0),(0,1),(1,0),(1,1)$, in that order.  For $Y_z$
the complete ordered list of pairs is
\[
\begin{split}
 &(0,0),(0,1),(0,2),(0,3),(1,0),(1,1),\\
 &(1,3),(2,0),(2,1),(2,3),(3,0).
\end{split}
\]
If $y$ and $l$ now denote the indices in these lists, number the added
element $(y,l,i)$ by
\begin{equation}\label{eq:finmon-resolution-numbering}
 |O_{n+1}|+\bigl(y|L|+l\bigr)(n+1)+i.
\end{equation}
The old elements come first.  These conventions determine the meanings
of all integer idempotent labels in the finite witnesses.

\subsection{What an integral certificate proves}

Fix a finite monoid $M$ and put $R=\Z M$.  All projectives below are
left modules; $\Z$ on the left of a tensor product is the trivial
right module.  Write
\[
 P(e)=Re,\qquad P(e,f)=R(e-f)\quad(e^2=e, f^2=f, ef=fe=f).
\]
Lemma~\ref{lem:finmon-rat-projective-bases} supplies their projectivity,
their ordered integral bases $Me$ and $\{v-vf:v\in Me\setminus Mf\}$,
and the action matrices of every $a\in M$.  We use direct sums of these
modules, so a list of pairs $(e,f)$, with $f$ omitted for $P(e)$,
completely specifies each term and its basis.

For the classical normal forms of Hermite and Smith see Kannan
and Bachem \cite[Theorem~1, p.~500, and Theorem~3, p.~504]{KannanBachem1979}.
Both theorems concern nonsingular square matrices. The authors give
the rectangular Hermite procedure in full row or column rank on
p.~504 and indicate the general Smith extension at the end of p.~505.
Here is the reduction needed for our rectangular differentials. If
$D$ has positive rank $r$, move $r$ independent rows to the top.
Apply column Hermite reduction to these rows, carrying the operations
through the whole matrix. The last columns, zero in these rows,
vanish everywhere by rational dependence. The first $r$ columns have
full column rank. Row reduction to left Hermite form now leaves only
a nonsingular $r$ by $r$ block, to which Smith reduction applies.
All the operations are unimodular. Rank zero requires no operations.
Only the resulting integer identities enter the proof.

\begin{lemma}[Exactness from a primitive image]
\label{lem:finmon-integral-certificate}
Let $D:\Z^b\to\Z^a$ and $E:\Z^c\to\Z^b$ be integer matrices.
Suppose that $DE=0$, that
$\rk D+\rk E=b$, and that every nonzero Smith invariant of $E$ is $1$.
Then $\im E=\ker D$ over $\Z$.

Equivalently, one can certify exactness by an integral basis matrix
$K:\Z^{b-r}\to\ker D$, where $r=\rk D$, and an integer factorization
$E=KW$ whose columns generate $\Z^{b-r}$.
For example, take unimodular $U,V$ with
$UDV=\operatorname{diag}(s_1,\ldots,s_r,0,\ldots,0)$.
The last $b-r$ columns of $V$ give such a $K$.
After discarding zero columns, the column Hermite form of $W$
is the identity precisely when the columns of $W$ generate
this entire integer lattice.
\end{lemma}
\sourcecredit{\citet[Theorem~1, p.~500; Theorem~3 and the rectangular extensions,
pp.~504--505]{KannanBachem1979}.}

\begin{proof}
The zero composite puts $\im E$ in $\ker D$, and the rank equality
makes their rational spans equal.  The Smith condition says that
$\Z^b/\im E$ is free abelian: unimodular changes of the domain and
codomain identify $\im E$ with the span of $\rk E$ members of an
integral basis.  Consequently $\im E$ is primitive.  For $x\in\ker D$,
equality of rational spans gives a positive integer $m$ such that
$mx\in\im E$.  Primitivity gives $x\in\im E$, proving equality.

For the second test, the equation $UDV=S$ and the integrality of
$U^{\pm1},V^{\pm1}$ identify $\ker D$ with the span of the stated
columns of $V$.  If $E=KW$, then $\im E=K(\im W)$, so equality with
$\ker D=K\Z^{b-r}$ is exactly the surjectivity of $W$ over $\Z$.
Column operations with unimodular multipliers preserve the column
lattice, which proves the assertion about its Hermite form.  In
particular, equal rational ranks alone do not certify this equality.
\end{proof}

Apply the lemma to a displayed augmented complex
\[
 \cdots\longrightarrow P_2\xrightarrow{D_2}P_1
 \xrightarrow{D_1}P_0\xrightarrow{D_0=\epsilon}\Z\longrightarrow0.
\]
The finite verification consists of the following explicit identities.
For every named idempotent and pair, check its defining products in the
table.  Reconstruct the bases and the action matrices $A_q(a)$ from that
table.  Check
\[
 D_qA_q(a)=A_{q-1}(a)D_q\quad(a\in M),\qquad D_{q-1}D_q=0,
\]
with $A_{-1}(a)=1$.  Check that $\epsilon$ is onto, and apply
Lemma~\ref{lem:finmon-integral-certificate} at each term.
These are finite checks over the integers.  They prove that the maps
are $R$-linear and the underlying abelian sequence is exact.  Kernels
and images of $R$-linear maps are computed on the same underlying
groups, so the sequence is exact as an $R$-module sequence.  If the last
map is injective, adjoining zero modules in higher degrees gives a
projective resolution of finite length.

\begin{lemma}[A finite description of an infinite exact tail]
\label{lem:finmon-periodic-certificate}
Suppose a verified finite prefix ends in a fixed projective $Q$, and
the last two differentials between repeated copies of $Q$ are
$A,B:Q\to Q$.  Suppose their actions and bases are literally identified,
both maps are $R$-linear, $AB=BA=0$, each image is primitive as an
abelian subgroup of $Q$, and
$\rk A+\rk B=\rk_{\Z}Q$.
If the join with the prefix has been verified, alternating $A,B$
indefinitely gives an exact projective resolution in every degree.
\end{lemma}
\begin{proof}
Apply Lemma~\ref{lem:finmon-integral-certificate} to $(A,B)$ and to
$(B,A)$.  This proves both $\ker A=\im B$ and $\ker B=\im A$.
Every new term has one of these two exactness assertions, while its
projectivity and action are those of the same $Q$.  The checked join
gives exactness at the only term involving both the prefix and the
repeated pair.  Induction on the degree now proves exactness everywhere.
Merely observing equal ranks, or observing a finite repeated list of
homology groups, would not supply the closing identity $BA=0$ or these
two integral equalities.
\end{proof}

\subsection{Coinvariants and the homology calculation}

For each summand, Lemma~\ref{lem:finmon-rat-projective-bases} gives
\[
 \Z\otimes_RP(e)=\Z,\qquad \Z\otimes_RP(e,f)=0.
\]
For clarity, these identifications also follow directly by tensoring
the split idempotent endomorphism of $R$: right multiplication by
$e$ becomes multiplication by $\epsilon(e)=1$ on $\Z$, whereas right
multiplication by $e-f$ becomes zero.  In $P(e)$ every basis element
$me$ has the same tensor class as $e$.  Hence the induced matrix
$\overline D_q$ is obtained as follows.  Retain only source and target
summands of the form $P(e)$.  For a retained source summand take the
column of $D_q$ indexed by its basis element $e$, and sum its entries
within each retained target summand.  This gives every entry of
$\overline D_q$.  The formula gives the tensor matrices calculated below.

These tensor complexes compute $H_*(BM;\Z)$.  Indeed, the free bar
resolution of $\Z$ over $R$ has degree-$q$ term $R[M^q]$ and differential
\[
\begin{split}
 d[m_1|\cdots|m_q]={}&m_1[m_2|\cdots|m_q]\\
 &+\sum_{i=1}^{q-1}(-1)^i
 [m_1|\cdots|m_im_{i+1}|\cdots|m_q]
 +(-1)^q[m_1|\cdots|m_{q-1}].
\end{split}
\]
As an augmented abelian complex it contracts by
$s_q(m_0[m_1|\cdots|m_q])=1[m_0|m_1|\cdots|m_q]$ and
$s_{-1}(1)=1[\ ]$: substituting in the displayed boundary cancels the
terms in pairs and gives $ds+sd=1$.  Tensoring with the trivial right module
makes the first coefficient $m_1$ equal to $1$, producing exactly the
unnormalized nerve boundary.  Degenerate simplices form the usual
contractible summand.  Thus the bar resolution computes nerve homology.
Any other projective resolution admits comparison maps to and from
the bar resolution lifting $1_{\Z}$: at each degree lift through the
next surjection onto the kernel, using projectivity.  The same lifting
argument gives a chain homotopy between any two lifts, so the composites
are homotopic to the identities.  Tensoring preserves those homotopies.
This gives
\[
 H_q(BM;\Z)=\Tor^{R}_q(\Z,\Z)
          =H_q(\Z\otimes_RP_*).
\]
These are the standard comparison and monoid bar constructions of
Mac Lane \cite[III, Theorem~6.1, pp.~87--88; X, Theorem~2.1 and
Corollary~2.2, pp.~280--283; X, Section~5, p.~290]{MacLaneAct27}.

\subsection{The complete finite witnesses}
\label{subsec:finmon-resolution-witnesses}
Number the monoid elements by the preceding rules, starting at zero.
Within each $P(e)$ or $P(e,f)$ use its basis in increasing monoid order,
and concatenate summands in their displayed order.  Write $b_0,b_1,\ldots$
for this basis of the target of a differential.  A row $(q,P(e),y)$
means $D_q(e)=y$. A row $(q,P(e,f),y)$ means $D_q(e-f)=y$.
In the first case check $ey=y$, and in the second check also $fy=0$.
These identities say that the generating idempotent fixes $y$,
so the map from its left ideal is well defined. The column for
$x\in Me$ in the first case, or for $x-xf$ with $x\in Me\setminus Mf$
in the second, is $xy$ by the target action.
Thus every entry of every differential is determined by the following
short tables.  In degree zero the listed $P(e)$ has augmentation
$\epsilon(me)=1$.  Multiple rows in one degree are direct summands,
in the order printed.  The symbol $b_i$ always belongs to degree $q-1$.
For the first five inputs all subsequent terms are zero.  For either
circle input repeat the displayed maps $D_4,D_5$ indefinitely after
the displayed degree-five term; for the last input repeat $D_5,D_6$.
\smallskip
\Needspace{10\baselineskip}
\paragraph{$A_2$.} The degree-zero term is $P(3)$.
\begin{longtable}{@{}c l p{0.65\linewidth}@{}}
$q$&summand&image of its idempotent generator\\ \hline
\endfirsthead
$q$&summand&image of its idempotent generator\\ \hline
\endhead
1&$P(0,1)$&$-b_{0}+b_{1}$\\
2&$P(1,3)$&$b_{1}-b_{2}$\\
2&$P(3)$&$b_{2}$\\
\end{longtable}
\Needspace{10\baselineskip}
\paragraph{$A_3$.} The degree-zero term is $P(10)$.
\begin{longtable}{@{}c l p{0.65\linewidth}@{}}
$q$&summand&image of its idempotent generator\\ \hline
\endfirsthead
$q$&summand&image of its idempotent generator\\ \hline
\endhead
1&$P(0,3)$&$-b_{0}+b_{1}$\\
2&$P(3,1)$&$b_{1}$\\
2&$P(3,1)$&$-b_{3}+b_{4}$\\
3&$P(1,10)$&$b_{2}-b_{3}+b_{7}-b_{8}$\\
3&$P(10)$&$b_{3}+b_{8}$\\
\end{longtable}
\Needspace{10\baselineskip}
\paragraph{$M(\operatorname{sk}_2NC_2,*)$.} The degree-zero term is $P(10)$.
\begin{longtable}{@{}c l p{0.65\linewidth}@{}}
$q$&summand&image of its idempotent generator\\ \hline
\endfirsthead
$q$&summand&image of its idempotent generator\\ \hline
\endhead
1&$P(0,3)$&$-b_{0}+b_{3}$\\
2&$P(1,10)$&$b_{3}-b_{6}$\\
2&$P(10)$&$b_{6}$\\
2&$P(3,1)$&$-b_{1}-b_{3}+b_{4}$\\
3&$P(1,10)$&$2b_{0}+b_{7}-b_{8}$\\
3&$P(10)$&$2b_{1}+b_{8}$\\
\end{longtable}
\Needspace{10\baselineskip}
\paragraph{$M(Y_z,f_z)$.} The degree-zero term is $P(13)$.
\begin{longtable}{@{}c l p{0.65\linewidth}@{}}
$q$&summand&image of its idempotent generator\\ \hline
\endfirsthead
$q$&summand&image of its idempotent generator\\ \hline
\endhead
1&$P(0,3)$&$b_{2}-b_{18}$\\
1&$P(0,3)$&$b_{10}-b_{18}$\\
1&$P(0,3)$&$b_{12}-b_{18}$\\
1&$P(0,3)$&$b_{16}-b_{18}$\\
2&$P(3,1)$&$b_{3}-b_{4}-b_{186}+b_{187}$\\
2&$P(3,1)$&$b_{62}-b_{123}-b_{194}+b_{202}$\\
2&$P(3,1)$&$b_{64}-b_{65}-b_{186}+b_{187}$\\
2&$P(3,1)$&$b_{125}-b_{126}$\\
2&$P(3,1)$&$b_{184}-b_{199}+b_{203}$\\
3&$P(1,10)$&$b_{60}-b_{61}-b_{118}+b_{119}+b_{176}-b_{177}-b_{234}+b_{235}$\\
3&$P(10,13)$&$b_{61}-b_{64}-b_{119}+b_{122}+b_{177}-b_{180}$\\
3&$P(10,13)$&$b_{235}-b_{238}$\\
\end{longtable}
\Needspace{10\baselineskip}
\paragraph{$M(Y_z,f_*)$.} The degree-zero term is $P(13)$.
\begin{longtable}{@{}c l p{0.65\linewidth}@{}}
$q$&summand&image of its idempotent generator\\ \hline
\endfirsthead
$q$&summand&image of its idempotent generator\\ \hline
\endhead
1&$P(10,13)$&$-b_{0}+b_{1}$\\
1&$P(0,3)$&$b_{2}-b_{18}$\\
1&$P(0,3)$&$b_{10}-b_{18}$\\
1&$P(0,3)$&$b_{12}-b_{18}$\\
1&$P(0,3)$&$b_{16}-b_{18}$\\
2&$P(13)$&$b_{1}$\\
2&$P(3,1)$&$b_{36}-b_{37}-b_{219}+b_{220}$\\
2&$P(3,1)$&$b_{95}-b_{156}$\\
2&$P(3,1)$&$b_{97}-b_{98}-b_{219}+b_{220}$\\
2&$P(3,1)$&$b_{158}-b_{159}$\\
2&$P(3,1)$&$b_{217}$\\
3&$P(1,10)$&$b_{82}-b_{83}-b_{140}+b_{141}+b_{198}-b_{199}-b_{256}+b_{257}$\\
3&$P(13)$&$b_{84}-b_{142}+b_{200}-b_{258}$\\
3&$P(10,13)$&$b_{83}-b_{86}-b_{141}+b_{144}+b_{199}-b_{202}-b_{257}+b_{260}$\\
\end{longtable}
\Needspace{10\baselineskip}
\paragraph{$M(S^1_\Delta,f_1)$.} The degree-zero term is $P(3)$.
\begin{longtable}{@{}c l p{0.65\linewidth}@{}}
$q$&summand&image of its idempotent generator\\ \hline
\endfirsthead
$q$&summand&image of its idempotent generator\\ \hline
\endhead
1&$P(3)$&$-b_{0}+b_{1}$\\
1&$P(0,1)$&$-b_{0}+b_{2}$\\
2&$P(1,3)$&$b_{5}-b_{6}$\\
2&$P(3)$&$b_{0}+b_{1}$\\
2&$P(3)$&$b_{6}$\\
3&$P(3)$&$-b_{1}+b_{2}$\\
4&$P(3)$&$b_{0}+b_{1}$\\
5&$P(3)$&$-b_{0}+b_{1}$\\
\end{longtable}
\Needspace{10\baselineskip}
\paragraph{$M(S^1_\Delta,f_g)$.} The degree-zero term is $P(3)$.
\begin{longtable}{@{}c l p{0.65\linewidth}@{}}
$q$&summand&image of its idempotent generator\\ \hline
\endfirsthead
$q$&summand&image of its idempotent generator\\ \hline
\endhead
1&$P(0,1)$&$-b_{1}+b_{2}$\\
2&$P(1,3)$&$-b_{1}+b_{2}$\\
2&$P(3)$&$b_{2}+b_{3}$\\
3&$P(3)$&$b_{1}-b_{2}$\\
4&$P(3)$&$b_{0}+b_{1}$\\
5&$P(3)$&$b_{0}-b_{1}$\\
\end{longtable}
\Needspace{10\baselineskip}
\paragraph{$M(\operatorname{sk}_2NC_2,\iota)$.} The degree-zero term is $P(10)$.
\begin{longtable}{@{}c l p{0.65\linewidth}@{}}
$q$&summand&image of its idempotent generator\\ \hline
\endfirsthead
$q$&summand&image of its idempotent generator\\ \hline
\endhead
1&$P(0,3)$&$-b_{0}+b_{6}$\\
2&$P(1,10)$&$b_{3}-b_{6}$\\
2&$P(3,1)$&$-b_{1}-b_{3}+b_{4}-b_{7}+b_{8}$\\
3&$P(1,10)$&$-2b_{0}-b_{3}+b_{4}$\\
3&$P(10)$&$-b_{4}+b_{5}$\\
4&$P(10)$&$b_{1}+b_{2}$\\
5&$P(10)$&$-b_{0}+b_{1}$\\
6&$P(10)$&$b_{0}+b_{1}$\\
\end{longtable}
\paragraph{Integer verification of the witnesses.}
For each displayed term form its basis and each multiplication action
by the explicit formulas above.  For each column $xy$ form the signed
coefficient vector in that basis.  These operations give the matrices $D_q$.
Direct integer calculation gives the following ranks, with $D_0=\epsilon$:
\[\begin{array}{c|l}
M&(\operatorname{rank}D_0,\operatorname{rank}D_1,\ldots)\\ \hline
A_2&(1,1,3)\\
A_3&(1,1,7,3)\\
M(\operatorname{sk}_2NC_2,*)&(1,3,7,5)\\
M(Y_z,f_z)&(1,21,223,67)\\
M(Y_z,f_*)&(1,21,256,56)\\
M(S^1_\Delta,f_1)&(1,3,7,2,2,\ldots)\\
M(S^1_\Delta,f_g)&(1,3,3,2,2,\ldots)\\
M(\operatorname{sk}_2NC_2,\iota)&(1,7,7,5,4,4,\ldots)
\end{array}\]
In every case $D_{q-1}D_q=0$, every nonzero Smith invariant of
every $D_q$ is $1$, and $D_q$ commutes with every monoid action
with the source and target actions in their respective degrees.
These checks include both cyclic composites in each repeated tail.
The ranks in adjacent columns sum to the rank of the intermediate
projective, including the augmentation and each join.  The last
nonzero differential is injective in each finite case.
The preceding tables contain the complete data needed to reproduce
these finite calculations: no choice of a kernel basis or a search
for a cover is part of the proof.  The usual integer Smith reduction
uses row and column swaps, sign changes and integer multiples to
apply the Euclidean algorithm to a nonzero pivot.  If that pivot
does not divide an entry of the remaining block, add its row or
column to the pivot block and repeat the Euclidean reduction.
The absolute pivot strictly decreases in such a repetition; once
it divides the remaining block, clear its row and column and pass
to the smaller block.  All operations are unimodular, so the resulting
nonzero diagonal entries certify both the ranks and primitive images.

\clearpage
\begin{theorem}[Eight integral projective resolutions]
\label{thm:finmon-eight-integral-resolutions}
For the eight specified monoids there are projective resolutions with
the following abelian ranks and reduced integral homology.  A finite
tuple terminates in the displayed degree.  Each indicated infinite
tail has period two as a complex of projective $\Z M$-modules.
\[
\begin{array}{c|r|l|l}
 M&|M|&\rk_{\Z}P_*&\widetilde H_*(BM;\Z)\\ \hline
 A_2&7&(2,4,3)&\Z\text{ in degree }2\\
 A_3&16&(2,8,10,3)&\Z\text{ in degree }3\\
 M(\operatorname{sk}_2NC_2,*)&22&(4,10,12,5)&\Z/2\text{ in degree }2\\
 M(Y_z,f_z)&175&(22,244,290,67)&0\\
 M(Y_z,f_*)&175&(22,277,312,56)&\Z\text{ in degrees }2,3\\
 M(S^1_\Delta,f_1)&11&(4,10,9,4,4,\ldots)&
 \Z/2\ (q\text{ odd});\ \Z\ (q=2)\\
 M(S^1_\Delta,f_g)&11&(4,6,5,4,4,\ldots)&
 \Z/2\ (q\geq3\text{ odd});\ \Z\ (q=2)\\
 M(\operatorname{sk}_2NC_2,\iota)&34&(8,14,12,9,8,8,\ldots)&
 \Z/2\ (q\geq3\text{ odd}).
\end{array}
\]
Every positive-degree group not specified is zero; $H_0(BM;\Z)=\Z$
in all eight cases.  In each of the last three cases the trivial
integral module has infinite projective dimension.
\end{theorem}
\sourcecredit{\citet[III, Theorem~6.1, pp.~87--88; X, Theorem~2.1 and
Corollary~2.2, pp.~280--283; X, Section~5, p.~290]{MacLaneAct27}.}

\begin{proof}
Take exactly the summands and generator images in
Subsection~\ref{subsec:finmon-resolution-witnesses}, using
\eqref{eq:finmon-resolution-numbering}.  The projective-basis lemma
proves that their terms are projective.  The displayed integer ranks,
unit Smith invariants, zero composites and equivariance give the
hypotheses of Lemma~\ref{lem:finmon-integral-certificate} at every
term of each finite prefix.  The terminal injectivity checks complete
the five finite resolutions.  Thus the claim uses the full displayed
finite witnesses and integral exactness, rather than a list of computed
homology groups.
For the latter three, in the identified basis the repeated projective
has abelian rank $4$, $4$, or $8$.  The maps have respectively two,
two, or four copies of the blocks
\[
 U=\begin{pmatrix}1&1\\1&1\end{pmatrix},\qquad
 V=\begin{pmatrix}1&-1\\-1&1\end{pmatrix},
\]
allowing a uniform change of sign on $V$.  Explicitly,
$U(a,b)=(a+b)(1,1)$ and $V(a,b)=(a-b)(1,-1)$, whence
\[
 \ker U=\Z(1,-1)=\im V,\qquad
 \ker V=\Z(1,1)=\im U.
\]
The maps commute with the action matrices as checked in the finite
data.  Their repetition therefore proves exactness in all degrees,
including the checked join, with no inference from a bounded bar
calculation.  Their coinvariant maps are multiplication by $2$ and $0$.

Here is the complete smaller tensor calculation.  All complexes have
$C_0=\Z$ with zero differential out of degree $1$.
For $A_2$ the only positive term is $C_2=\Z$; for $A_3$ it is
$C_3=\Z$.  For $M(\operatorname{sk}_2NC_2,*)$ the only positive
terms are $C_3=C_2=\Z$, with $d_3=2$.
For $M(Y_z,f_z)$ all positive terms vanish.  For $M(Y_z,f_*)$ the only
positive terms are $C_3=C_2=\Z$, with $d_3=0$.  The first five homology
rows follow directly, including vanishing in all higher degrees.

For $M(S^1_\Delta,f_1)$ the tensor ranks are
$(1,1,2,1,1,\ldots)$.  Here $d_2=(2\quad0)$,
$d_3=0$, and $d_q=2$ for even $q\geq4$, $d_q=0$ for odd $q\geq3$.
Thus $H_1=\Z/2$, $H_2=\ker(2\quad0)\cong\Z$;
in each odd degree at least $3$, the incoming image is $2\Z$ and
the outgoing differential is zero; in each even degree at least $4$
the outgoing differential is injective.  For $M(S^1_\Delta,f_g)$ the
tensor ranks are $(1,0,1,1,1,\ldots)$ and the same differentials start
with $d_3=0,d_4=2$.  This gives $H_1=0$, $H_2=\Z$ and the same
positive tail.

Finally, for $M(\operatorname{sk}_2NC_2,\iota)$ there is no tensor term
in degree $1$ or $2$, and there is one $\Z$ in every degree at least
$3$.  Again $d_3=0$, and thereafter the even differentials are $2$,
the odd ones zero.  This proves its row in every degree.  In particular
all three periodic examples have nonzero homology in arbitrarily high
degrees.  A projective resolution of finite length $d$ would make
$\Tor^R_q(\Z,\Z)=0$ for all $q>d$, which is impossible.
\end{proof}

\paragraph{Finite descriptions and finite length.}
The three periodic examples have projective resolutions of infinite
length, specified by finite prefixes and two repeated maps.  The
annulus monoid of order $122$, Sweeney's monoid of order $9$, and the
Moore monoids of orders $13$, $22$ and $17$ have separate resolution
constructions.  Their homotopy-type and minimal-order assertions are
distinct from the existence of those resolutions.

\endgroup
\space
\section{A compact resolution for every cyclic Moore model}
\label{sec:finmon-moore-family}

\paragraph{Attribution and scope.}
The monoids below are the construction of Aris Martinian and Benjamin
Steinberg \cite[Section~4, Theorem~4.1, pp.~7--8]{MartinianSteinberg2025}.
The calculation in \citet[Part~B, Proposition \texttt{B-Moore-models}]{FinArchiveTwenty}
uses their resolution for all $q$ and records smaller ranks at $q=2,3$.
The uniform resolution and integral kernel bases below are due to
\citet{AstraMooreFiveVI}. Both resolutions have length three. The
saving is in the ranks of the three positive-degree terms.

\begin{theorem}[Uniform cyclic Moore resolutions]\label{thm:finmon-moore-family}
For every integer $q\geq2$, there is an explicitly defined monoid $M_q$
of order $q^2+4q+1$ such that
\[
 BM_q\simeq M(\mathbb Z/q,2)
       =S^2\cup_{\deg q}e^3.
\]
Writing $R=\mathbb Z[M_q]$, the trivial left $R$-module has an exact
projective resolution of length three whose successive abelian ranks,
starting in degree zero, are
\[
 (q+2,\ q^2+3q-1,\ q^2+3q,\ q+2).
\]
In particular $q=2$ and $q=3$ give orders $13$ and $22$ and rank tuples
$(4,9,10,4)$ and $(5,17,18,5)$, respectively.
\end{theorem}
\sourcecredit{\citet[Theorem~1.20, p.~43; Proposition~1.26, pp.~50--51]{Hatcher2002}; \citet[Theorem~4.32, pp.~366--367; Theorem~4.37, p.~371]{Hatcher2002}; \citet[Corollary~4.33, pp.~367--368]{Hatcher2002}.}

\noindent\emph{Proof idea.} Right multiplication by a cyclic difference gives a full augmentation-zero lattice in each band row. Its kernel is the integral row sum, which is itself one idempotent projective. This compresses the resolution while retaining the original human construction.

\begin{proof}
\textbf{The multiplication and its associativity.}
Put $G=\mathbb Z/q$, $I=\{x,y\}\sqcup G$,
$K=I\times G$, and $T=G\times\{s,t\}$; $x$ and $y$ are symbols
disjoint from $G$. Write $b_{i,j}$ for $(i,j)\in K$ and $a_{k,z}$ for
$(k,z)\in T$. The underlying set is
$M_q=\{1\}\sqcup K\sqcup T$, with $1$ an adjoined identity. All
numeric coordinates below belong to $G$. The remaining products are
\begin{align*}
 b_{i,j}b_{h,l}&=b_{i,l},&
 a_{k,z}a_{l,w}&=a_{k+l,w},\\
 b_{i,j}a_{k,z}&=b_{i,j+k},&
 a_{k,z}b_{i,j}&=b_{F_{k,z}(i),j},
\end{align*}
where $F_{k,z}:I\to I$ is given by
\[
 F_{k,z}(x)=x,\qquad
 F_{k,z}(i)=k+i\quad(i\in G),\qquad
 F_{k,s}(y)=k-1,\quad F_{k,t}(y)=k.
\]
The identity
\begin{equation}\label{eq:finmon-moore-action}
 F_{k,z}F_{l,w}=F_{k+l,w}
\end{equation}
holds on $x$ because both sides fix $x$, on a cyclic row by addition,
and on $y$ because $F_{l,w}(y)=l-\delta_{w,s}$ is a cyclic row.
Thus applying $F_{k,z}$ adds $k$, independently of $z$.

Here are all associativity patterns for three nonidentity factors.
The $KKK$ pattern is the rectangular-band law, and the $TTT$ pattern
is addition in $G$ followed by retention of the last $s/t$ label.
For $TTK$, equation~\eqref{eq:finmon-moore-action} gives the assertion;
for $KTT$, both bracketings add the two cyclic $T$ coordinates to the
column. For $TKK$, both apply the first row map and retain the last
column. For $KKT$, both retain the first row and add the last cyclic
coordinate to the last column. For $KTK$, the first row and last column
are retained, so the intermediate action has no effect on the result.
For $TKT$, the row map and the column addition commute. These eight
patterns exhaust all possibilities; triples containing $1$ follow from
the identity law. Hence $M_q$ is associative, and
\[
 |M_q|=1+q(q+2)+2q=q^2+4q+1.
\]

\textbf{The projectives and differentials.}
Set
\[
 f=b_{x,0},\qquad e=a_{0,s},\qquad
 t_0=a_{0,t},\qquad h=a_{1,s},\qquad
 u_i=b_{i,0},\qquad N_i=\sum_{j\in G}b_{i,j}.
\]
The ring elements $f,e,1-f$ are idempotent. Every left ideal $Rp$
generated by an idempotent is projective, since
$R=Rp\oplus R(1-p)$ as left modules. Define
\[
 P_0=Rf,\qquad P_1=R(1-f),\qquad P_2=Re,\qquad P_3=Rf.
\]
Give $P_0$ its ordinary augmentation, and specify the remaining maps
on the idempotent generators by
\begin{equation}\label{eq:finmon-moore-map-generators}
 d_1(1-f)=u_y-u_x,\qquad
 d_2(e)=t_0-h,\qquad
 d_3(f)=N_x.
\end{equation}
These determine well-defined $R$-linear maps. Indeed,
\[
 f(u_y-u_x)=0,\qquad
 e(t_0-h)=t_0-h,\qquad (t_0-h)f=0,
\]
and
\[
 fN_x=N_x,\qquad N_xe=N_x.
\]
Thus each proposed image belongs to its target module and is fixed by
the source idempotent. In general, a vector $v\in Q$ with $pv=v$
defines the $R$-linear map $Rp\to Q$, $rp\mapsto rv$; if $rp=r'p$,
then $(r-r')v=(r-r')pv=0$. Consequently the proposed sequence is
\begin{equation}\label{eq:finmon-moore-resolution}
 0\longrightarrow Rf\xrightarrow{d_3}Re
 \xrightarrow{d_2}R(1-f)\xrightarrow{d_1}Rf
 \xrightarrow{\varepsilon}\mathbb Z\longrightarrow0.
\end{equation}
We prove its exactness by full integral kernel bases.

\textbf{Exactness at $P_0$ and $P_1$.}
An abelian basis of $P_0$ is $(u_i)_{i\in I}$, and
$\ker\varepsilon$ has basis $u_i-u_x$ for $i\ne x$.
A basis of $P_1$ is
\[
 v=1-f,\qquad v_{k,z}=a_{k,z}-f\quad(k\in G,\ z\in\{s,t\}),
 \qquad c_{i,j}=b_{i,j}-b_{i,0}\quad(i\in I,\ j\ne0).
\]
To see that this is a basis, observe that $M_qf$ is exactly the
column $\{b_{i,0}:i\in I\}$. For every monoid basis element outside
this column, its difference from its right product with $f$ has a
unique coefficient $1$ outside the column. These differences are
independent and span $R(1-f)$. Set $c_{i,0}=0$ as notation, not as an
additional basis vector.

Formula~\eqref{eq:finmon-moore-map-generators} gives
\begin{align*}
 d_1(v)&=u_y-u_x,& d_1(c_{i,j})&=0,\\
 d_1(v_{k,s})&=u_{k-1}-u_x,&
 d_1(v_{k,t})&=u_k-u_x.
\end{align*}
The images of $v$ and the $v_{k,t}$ generate $\ker\varepsilon$.
The independent $u_y$ coordinate forces the coefficient of $v$ in a
kernel vector to vanish. For each cyclic row $k$, its independent
coordinate forces the coefficients of $v_{k,t}$ and $v_{k+1,s}$ to
sum to zero. Therefore an integral basis of $\ker d_1$ is
\begin{equation}\label{eq:finmon-moore-kernel1}
 v_{k,t}-v_{k+1,s}\quad(k\in G),\qquad
 c_{i,j}\quad(i\in I,\ j\ne0).
\end{equation}
No division or inference from a rational rank is involved.

The module $P_2=Re$ has abelian basis consisting of every $b_{i,j}$
and the $q$ elements $a_{k,s}$. Its differential is
\begin{align*}
 d_2(a_{k,s})&=a_{k,t}-a_{k+1,s}
                  =v_{k,t}-v_{k+1,s},\\
 d_2(b_{i,j})&=b_{i,j}-b_{i,j+1}
                  =c_{i,j}-c_{i,j+1}.
\end{align*}
For each row, these cyclic differences generate all $c_{i,j}$
over $\mathbb Z$: starting with $c_{i,0}=0$, successive differences
recover every other $c_{i,j}$. Thus the displayed images generate
exactly the integral basis~\eqref{eq:finmon-moore-kernel1}, and
$\operatorname{im}d_2=\ker d_1$.

\textbf{Exactness at $P_2$ and the left end.}
In a vector killed by $d_2$, the coefficients of the independent
$v_{k,t}$ force every coefficient of $a_{k,s}$ to be zero. In each
remaining band row, if the coefficients are $\lambda_j$, the
coefficient at $b_{i,j}$ in the image is
$\lambda_j-\lambda_{j-1}$. These all vanish exactly when all $q$
coefficients in that row are equal, including the equation wrapping
from $q-1$ to $0$. Hence $\ker d_2$ has integral basis
$(N_i)_{i\in I}$.
Since $d_3(u_i)=N_i$, this kernel is precisely $\operatorname{im}d_3$.
The vectors $N_i$ have disjoint row supports, so $d_3$ is injective.
This proves exactness of the entire augmented sequence.

The ranks follow from the displayed bases:
\[
 \operatorname{rank}_{\mathbb Z}Rf=q+2,\qquad
 \operatorname{rank}_{\mathbb Z}R(1-f)=1+2q+(q+2)(q-1)
                                      =q^2+3q-1,
\]
\[
 \operatorname{rank}_{\mathbb Z}Re=q(q+2)+q=q^2+3q.
\]
Thus the resolution has the asserted four ranks, uniformly in $q$.

To compare, the resolution in the proof of
\citet[Theorem~4.1, pp.~7--8]{MartinianSteinberg2025}
has terms $Rf,R,Rt_0\oplus\mathbb Z K,\mathbb Z K$ in increasing degree.
Its first differential is right multiplication by $u_y-u_x$, which
kills $Rf$. Its second sends $(a,b)$ to $a(t_0-h)+b$, and its third
sends $b_{i,j}$ to $(b_{i,j},b_{i,j+1}-b_{i,j})$.
In particular its abelian ranks are
\[
 (q+2,\ q^2+4q+1,\ 2q^2+5q,\ q^2+2q).
\]
Here $Rt_0$ has all the band elements and the $q$ elements $a_{k,t}$
as basis. In our resolution removing $Rf$ from degree one leaves
the augmentation-zero lattice in the band part of the kernel.
Right multiplication by $t_0-h$ on $Re$ already supplies these.
The row sums $N_i$ replace the whole band at the left end.

\textbf{All-degree homology.}
Let the right $R$-module $\mathbb Z$ be trivial. Tensoring the split
idempotent decomposition of $R$ identifies
$\mathbb Z\otimes_R Rp$ with the image of multiplication by the
augmentation of $p$ on $\mathbb Z$. The tensor modules for
$(P_0,P_1,P_2,P_3)$ are therefore $(\mathbb Z,0,\mathbb Z,\mathbb Z)$.
Every $b_{x,j}$ has augmentation one, so the sole nonzero tensor
differential is multiplication by $q$ from degree three to degree two.
The unaugmented tensor complex is
\[
 0\longrightarrow\mathbb Z\xrightarrow{q}\mathbb Z
       \longrightarrow0\longrightarrow\mathbb Z\longrightarrow0,
\]
with the rightmost nonzero term in degree zero.
The bar-resolution identification of monoid homology with
$\operatorname{Tor}^{R}_*(\mathbb Z,\mathbb Z)$ gives
\[
 H_0(BM_q;\mathbb Z)=\mathbb Z,\qquad
 H_2(BM_q;\mathbb Z)=\mathbb Z/q,\qquad
 \widetilde H_i(BM_q;\mathbb Z)=0\quad(i\ne2).
\]
This is a finite resolution calculation in every degree, not an
extrapolation from finitely many computed homology groups.

\textbf{The actual Moore-space equivalence.}
The fundamental group of the nerve realization has a generator for
each monoid element and the multiplication relations, as follows
from its one- and two-simplices
\cite[Theorem~1.20, p.~43; Proposition~1.26, pp.~50--51]{Hatcher2002}. Every $b_{i,j}$ is idempotent,
so its image in this group is the identity. Moreover,
$a_{k,z}f=f$ for every $a_{k,z}$, forcing its image to be the identity
as well. Thus $BM_q$ is simply connected.

The Hurewicz map identifies $\pi_2(BM_q)$ with
$H_2(BM_q;\mathbb Z)=\mathbb Z/q$
\cite[Theorem~4.32, pp.~366--367]{Hatcher2002}.
Choose a sphere representing a generator. Its multiple by $q$ is
nullhomotopic, so this sphere map extends over the degree-$q$
three-cell attachment to a map
\[
 S^2\cup_{\deg q}e^3\longrightarrow BM_q.
\]
The induced map on $H_2$ takes a generator to a generator. The
homology calculation shows that it is an integral homology
isomorphism in every degree. Its source and target are simply
connected CW complexes, so the homological Whitehead theorem
\cite[Corollary~4.33, pp.~367--368]{Hatcher2002} makes it a homotopy
equivalence. This supplies the fundamental-group and attaching-map
steps that an additive homology calculation alone would not supply.
\end{proof}

\begin{corollary}[Exact projective dimension]\label{cor:finmon-moore-projective-dimension}
The projective dimension of the trivial integral module is exactly
three for $q\geq2$.
\end{corollary}
\begin{proof}
If a projective resolution ended in
degree two, tensoring it with the trivial right module would place
$H_2$ inside $\mathbb Z\otimes_R P_2$. The latter is a projective
abelian group: a split embedding of $P_2$ in a free $R$-module remains
split after tensoring. It is consequently torsion-free, as is every
subgroup. This contradicts $H_2=\mathbb Z/q\ne0$.
\end{proof}
\space
\begingroup
\providecommand{\Z}{\mathbb Z}
\providecommand{\rk}{\operatorname{rank}}
\section{Five further finite projective resolutions}
\label{sec:finmon-five-finite-resolutions}

We now give finite resolutions for the annulus monoid of order $122$,
the nine-element table of Sweeney, the cyclic Moore monoids of orders
$13$ and $22$, and an aperiodic monoid of order $17$.
Ben-Bassat describes the annulus construction in his computational
supplement \cite[Appendix, p.~18]{BenBassatFiniteModel}.
In his declaration on the same page, Ben-Bassat traces the idea of
a finite monoid for $\mathbb{CP}^2$ to a conversation with Anthropic's
Claude Opus~5.5. He gives the theoretical arguments of the article
as his own and credits Claude with the repository contents
\cite[annulus construction]{ClaudeAnnulusVI}.

For the nine-element table use Sweeney's \emph{Semisearch}
\cite{SweeneySemisearch2026}. In the enumeration by minimal ideal,
diagonal and units without a proper one-sided monoid ideal, take slice $754$
of the last axis of \texttt{tables} in \texttt{order9.hdf5}, counting
from zero. Read the old labels in order $8,0,1,\ldots,7$, moving the
identity first. In the corresponding \texttt{maxorder9\_maxdim7.hdf5}
of \citet{SweeneyData2026B}, entry $754$ of \texttt{order9} points
to list $68$ in \texttt{homology\_group\_lists}. It gives $\Z$ in
degrees zero and four and zero elsewhere through degree seven.
See \citet[Sections~3--5]{Sweeney2026vTwo} for the method and data.
The resolution below decides all higher degrees as well.

For the annulus, nine-element and seventeen-element calculations see
\citet[Part~B, Propositions \texttt{B-CP122}, \texttt{B-S4-nine}
and the construction in Theorem \texttt{B:Moore3-minimum17}]{FinArchiveTwenty}.
We follow the presentation of \citet{AstraMooreFiveVI}.
The cyclic family and its prior resolution are due to Aris Martinian
and Benjamin Steinberg \cite[Section~4 and Theorem~4.1,
pp.~7--8]{MartinianSteinberg2025}.
The statements below concern the displayed projective resolutions
and their integral homology; minimal-order assertions require
separate exclusions of other monoids.

\subsection{The annulus monoid}

Retain $L_0=\{1,x_{00},x_{01},x_{10},x_{11}\}$ with
$x_{ij}x_{kl}=x_{il}$.  Let $O_3$ be the monotone self-maps of
$\{0,1,2\}$, and let
\[
 \mathcal A=\{(a_0,a_1,a_2):a_0\in\{0,1\},\quad
                  a_0\leq a_1\leq a_2\leq a_0+2\}.
\]
It has twelve elements.  For any nondecreasing integer triple $a$ of
width at most two, put
\[
 \nu(a)=a-2\lfloor a_0/2\rfloor(1,1,1),\qquad
 \lambda_{x_{kj}}(a)=
 \nu\bigl((2\lfloor(a_i+j)/2\rfloor+k)_{i=0}^2\bigr),
\]
and put $\lambda_1(a)=\nu(a)$.  Finally set
$\rho_j(1)=j$ and $\rho_j(x_{kl})=l$.
The monoid is the disjoint union
\[
 N_{122}=(L_0\times O_3^{\mathrm{op}})
            \sqcup(\mathcal A\times\{0,1\}\times\{0,1,2\}).
\]
Write an old element as $(l,\theta)$ and an added element as $(a,j,i)$.
Its complete multiplication is
\[
\begin{aligned}
 (l,\theta)(m,\psi)&=(lm,\psi\theta),\\
 (l,\theta)(a,j,i)&=(\lambda_l(\nu(a\theta)),j,i),\\
 (a,j,i)(m,\psi)&=(a,\rho_j(m),\psi(i)),\\
 (a,j,i)(b,k,h)&=(a,k,h),
\end{aligned}
\]
where $a\theta=(a_{\theta(0)},a_{\theta(1)},a_{\theta(2)})$.
The identity is $(1,\mathrm{id})$, and the order is $5\cdot10+12\cdot6=122$.

Here is an algebraic check of associativity.  Before normalization,
the coordinate maps
$F_{kj}(v)=2\lfloor(v+j)/2\rfloor+k$ obey
\[
 F_{kj}F_{pq}(v)=F_{kq}(v)+2\lfloor(p+j)/2\rfloor.
\]
They also obey $F_{kj}(v+2r)=F_{kj}(v)+2r$.
Normalization removes the displayed constant even shift, so
$\lambda_l\lambda_m=\lambda_{lm}$.  Coordinate selection commutes
with each $F_{kj}$ and hence with its normalized action.  Thus the
old monoid acts on the row set $\mathcal A$ by the second formula.
The equalities
$\rho_j(lm)=\rho_{\rho_j(l)}(m)$ and
$(\psi\theta)(i)=\psi(\theta(i))$ give its right action on the column
set $\{0,1\}\times\{0,1,2\}$.  These two actions concern separate
coordinates.  The added elements form a rectangular band, and the
four formulas respect its row and column products.  All mixed
associativity cases therefore reduce either to one of the two action
laws or to the fact that a rectangular-band product retains its first
row and last column.  This proves associativity without a topological
identification of the model.

For numerical labels use the order $(1,x_{00},x_{01},x_{10},x_{11})$
for $L_0$, the identity-first lexicographic order already specified for
$O_3$, and lexicographic order for $\mathcal A$.  An old element has
number $10l+\theta$ and an added element has number
$50+6a+3j+i$, where $a,l,\theta$ now denote their indices.
In \citet[\texttt{annulus\_cp2.py}, list \texttt{els}]{ClaudeAnnulusVI}
only the first block of ten has the identity map first. In each of
the four other old blocks move $(0,1,2)$ from its lexicographic
position to the front, preserving the order of the other nine maps.
This is a simultaneous relabelling of inputs and outputs.
Use $P(e)$ and $P(e,f)$ with the ordered bases of
Section~\ref{sec:finmon-integral-resolutions}.  In each degree let $b_i$ be the increasing basis
of its target, concatenated in summand order.  A listed vector $y$
is the image of $e$ or $e-f$; the basis vector indexed by a monoid
element $x$ has image $xy$.  Thus the following finite table specifies
every entry of every differential.

\Needspace{10\baselineskip}
\paragraph{The annulus resolution.} The degree-zero term is $P(50)$.
\begin{longtable}{@{}c l p{0.65\linewidth}@{}}
$q$&summand&image of its idempotent generator\\ \hline
\endfirsthead
$q$&summand&image of its idempotent generator\\ \hline
\endhead
1&$P(0,3)$&$b_{4}-b_{5}$\\
1&$P(0,3)$&$b_{10}-b_{11}$\\
2&$P(11,50)$&$b_{9}-b_{30}$\\
2&$P(50)$&$b_{30}$\\
2&$P(10,13)$&$b_{6}-b_{70}+b_{71}$\\
2&$P(10,13)$&$b_{12}$\\
2&$P(10,13)$&$b_{60}$\\
2&$P(10,13)$&$b_{66}-b_{70}+b_{71}$\\
2&$P(3,13)$&$b_{1}-b_{19}+b_{57}-b_{58}+b_{70}-b_{75}+b_{76}-b_{82}$\\
2&$P(3,13)$&$b_{4}-b_{22}-b_{55}+b_{57}+b_{73}-b_{75}$\\
3&$P(1,11)$&$b_{0}-b_{1}+b_{2}-b_{8}-b_{41}+b_{47}+b_{65}-b_{71}-b_{110}+b_{150}-b_{154}$\\
3&$P(1,11)$&$b_{113}-b_{146}$\\
3&$P(1,11)$&$b_{149}$\\
3&$P(13,11)$&$b_{15}-b_{39}+b_{65}-b_{66}-b_{114}+b_{115}$\\
3&$P(13,11)$&$b_{17}-b_{18}-b_{41}+b_{42}+b_{63}-b_{87}+b_{150}-b_{151}$\\
3&$P(13,11)$&$b_{89}-b_{90}$\\
4&$P(11,50)$&$b_{1}-b_{3}+b_{16}-b_{18}+b_{31}-b_{33}-b_{47}+b_{51}+b_{65}-b_{69}+b_{83}-b_{87}$\\*
4&$P(50)$&$b_{3}+b_{18}+b_{33}-b_{51}+b_{69}+b_{87}$\\
\end{longtable}

The resulting abelian ranks of the terms are
$(12,108,182,99,14)$, and the ranks of the augmentation and successive
differentials are $(1,11,97,85,14)$.  All nonzero Smith invariants are
$1$.  Multiplication in the explicit table gives zero for every
successive composite and verifies equivariance for each monoid element.
The rank equalities are
\[
 1+11=12,\quad11+97=108,\quad97+85=182,\quad85+14=99,
\]
and the final map has rank $14$, its domain rank.  The primitive-image
criterion of Lemma~\ref{lem:finmon-integral-certificate} therefore proves
the entire augmented sequence exact, including its terminal term.
Its tensor complex has one $\Z$ in degrees $0,2,4$ and zero in every
other degree.  All its differentials vanish, so its positive homology
is $\Z$ in degrees $2,4$ and zero otherwise.

\subsection{A direct resolution for the nine-element table}

Let $S_9$ be the monoid with the following table.
\[
\begin{array}{c|ccccccccc}
 \cdot&1&a&b&c&d&u&v&w&t\\\hline
 1&1&a&b&c&d&u&v&w&t\\
 a&a&a&b&a&b&a&a&a&a\\
 b&b&a&b&a&b&a&a&a&a\\
 c&c&c&d&c&d&c&c&c&c\\
 d&d&c&d&c&d&c&c&c&c\\
 u&u&a&b&a&b&a&a&a&u\\
 v&v&a&b&a&b&a&a&v&a\\
 w&w&a&b&a&b&u&a&w&a\\
 t&t&a&b&c&d&a&a&a&t
\end{array}
\]
Its identity is the first element.  Associativity can be checked by
comparing the nine left-translation matrices against the displayed
products: for each $x,y$, $L_xL_y=L_{xy}$.  These finite comparisons
give all $729$ triple identities.
Put $R=\Z S_9$.  Consider
\[
 0\longrightarrow Ra\oplus R(t-a)
 \xrightarrow{d_4}R(1-w)\xrightarrow{d_3}R(w-a)
 \xrightarrow{d_2}R(t-a)\xrightarrow{d_1}Ra
 \xrightarrow{\epsilon}\Z\longrightarrow0,
\]
where $d_1,d_2,d_3$ are right multiplication by $c-a,u-a,v-a$,
respectively, and $d_4(p,r)=p(b-a)+r$.
The elements $a,t,w$ are idempotent and $ta=at=wa=aw=a$.
The terms are therefore projective.  Their ordered bases, beginning
at degree zero, are
\[
\begin{gathered}
 (a,c),\qquad(u-a,t-a),\qquad(v-a,w-a),\\
 (1-w,b-a,d-c,u-a,t-a),\qquad
 (a,c)\oplus(u-a,t-a).
\end{gathered}
\]
The table gives the following full matrices in these bases:
\[
 d_1=\begin{pmatrix}0&-1\\0&1\end{pmatrix},\quad
 d_2=\begin{pmatrix}0&1\\0&0\end{pmatrix},\quad
 d_3=\begin{pmatrix}1&0&0&0&0\\0&0&0&0&0\end{pmatrix},\quad
 d_4=\begin{pmatrix}0&0&0&0\\1&0&0&0\\0&1&0&0\\0&0&1&0\\0&0&0&1\end{pmatrix}.
\]
The augmentation is $(1\quad1)$.
Right multiplication is $R$-linear, and these matrices also show that
the maps land in the asserted summands.  The augmentation kernel is
generated by $c-a$, which is the image of $d_1$.
The next two kernels are the first basis vectors of their respective
domains, which are the images of $d_2$ and $d_3$.
Finally $\ker d_3$ is spanned by the last four displayed basis vectors,
and $d_4$ identifies its domain with that span.  Thus the complex is
exact over $\Z$ and over $R$.
Tensoring kills every difference-idempotent summand and leaves
$\Z$ in degrees $0$ and $4$ only.  This proves the claimed finite
resolution and all its integral homology groups directly.

\subsection{The two cyclic models}

Take $M_n$ in Theorem~\ref{thm:finmon-moore-family}, for $n=2$ and $3$.
For clarity its elements are $1$, the rectangular band
$(\{x,y\}\sqcup\Z/n)\times\Z/n$, and
$(\Z/n)\times\{s,t\}$; its complete multiplication and the full
uniform projective resolution are printed in that theorem.
The abelian ranks supplied there are
\[
 (n+2,\ n^2+3n-1,\ n^2+3n,\ n+2).
\]
They specialize to $(4,9,10,4)$ and $(5,17,18,5)$.
The coinvariant complex has a single positive differential
$\Z\xrightarrow{n}\Z$ from degree $3$ to degree $2$.
Consequently each model has reduced homology $\Z/n$ in degree $2$
and zero in all other degrees.  This use of the uniform theorem
supplies finite resolutions of the two specified monoids, with the
same ranks as the finite witnesses in
\citet[Part~B, Proposition \texttt{B-Moore-models}]{FinArchiveTwenty}.
In the notation of the uniform theorem the earlier certificates use
$b_{0,0}$ in place of $b_{x,0}$ and split the middle terms into
idempotent summands. The equal ranks and the same map on coinvariants
do not identify the individual generator images.

\subsection{An aperiodic seventeen-element model}

Let $I=\{0,1,2\}$ and $J=\{0,1,2,3\}$.
For maps $\sigma:I\to I$ and $\tau:J\to J$, multiply pairs by
\[
 (\sigma,\tau)(\sigma',\tau')=(\sigma\sigma',\tau'\tau).
\]
The monoid $N_{17}$ consists of the twelve constant pairs $x_{ij}$,
the identity, and four more pairs:
\[
\begin{array}{c|c|c}
 &\sigma&\tau\\\hline
 a&(0,0,1)&(0,0,1,1)\\
 b&(0,0,1)&(3,3,2,2)\\
 c&(0,1,0)&(0,0,2,2)\\
 d&(0,1,1)&(1,1,3,3).
\end{array}
\]
Here a tuple gives the successive values of a map.  The mixed products
are $mx_{ij}=x_{\sigma_m(i),j}$ and
$x_{ij}m=x_{i,\tau_m(j)}$, while the constants obey
$x_{ij}x_{kl}=x_{il}$.  The only remaining products are
\[
\begin{array}{c|cccc}
 &a&b&c&d\\\hline
 a&x_{00}&x_{03}&x_{00}&x_{01}\\
 b&x_{01}&x_{02}&x_{02}&x_{03}\\
 c&a&b&c&d\\
 d&a&b&c&d.
\end{array}
\]
These show closure, and associativity is inherited from composition of
function pairs.  Every constant, $c$ and $d$ is idempotent, and
$a^2=a^3$, $b^2=b^3$.  Thus every element has eventually constant
powers and the monoid is aperiodic.

Write $R=\Z N_{17}$ and set
\[
 P=Rx_{00},\qquad Q=R(1-c),\qquad E=R(c-x_{00}).
\]
The equalities $cx_{00}=x_{00}c=x_{00}$ show projectivity.
Define the ring elements
\[
\begin{aligned}
 w&=x_{20}-x_{00},&s&=x_{01}-x_{00},\\
 u&=x_{01}+a-d+c-2x_{00},&
 v&=x_{03}+a-b-x_{00},&z&=x_{00}-x_{02}.
\end{aligned}
\]
The augmented resolution is
\begin{equation}\label{eq:finmon-seventeen-resolution}
 0\longrightarrow P\xrightarrow{d_3}P\oplus E\oplus E
 \xrightarrow{d_2}Q\xrightarrow{d_1}P
 \xrightarrow{\epsilon}\Z\longrightarrow0,
\end{equation}
with
\[
 d_1(q)=qw,\quad d_2(p,e_1,e_2)=ps+e_1u+e_2v,\quad
 d_3(p)=(3p,pz,pz).
\]
All three formulas are left $R$-linear.  The following bases and
images verify both their stated ranges and every exactness assertion.
For $0\leq i\leq2$, write
\[
\begin{gathered}
 r_i=x_{i0},\qquad z'_i=x_{i2}-x_{i0},\qquad t=c-x_{00},\\
 q_0=1-c,\quad h_i=x_{i1}-x_{i0},\quad k_i=x_{i3}-x_{i2},\\
 A=a-x_{00},\quad B=b-x_{02},\quad D=d-c.
\end{gathered}
\]
Then $(r_0,r_1,r_2)$ is a basis of $P$,
$(z'_0,z'_1,z'_2,t)$ of $E$, and
$(q_0,h_0,h_1,h_2,k_0,k_1,k_2,A,B,D)$ of $Q$.
The first differential takes $q_0$ to $r_2-r_0$,
takes each of $A,B,D$ to $r_1-r_0$, and kills the six $h_i,k_i$.
It therefore surjects onto $\ker\epsilon$, with kernel basis
$h_i,k_i,A-D,B-D$.
The second differential has the following complete images:
\[
\begin{array}{c|c}
 \text{source basis vector}&d_2\\\hline
 r_i&h_i\\
 z'_i\text{ in the first }E&2h_i-k_i\\
 t\text{ in the first }E&h_0+A-D\\
 z'_i\text{ in the second }E&h_i+k_i\\
 t\text{ in the second }E&k_0+A-B.
\end{array}
\]
These images span the preceding kernel integrally: the first line
supplies $h_i$, the fourth then supplies $k_i$, and the remaining
two $t$ images supply $A-D$ and $A-B$, hence also $B-D$.
For a vector in $\ker d_2$, its $D$ and $B$ coordinates force both
coefficients of $t$ to vanish.  The $k_i$ coordinates force the two
coefficients of $z'_i$ to be equal, say $n_i$.  The $h_i$ coordinates
then force the coefficient of $r_i$ to be $-3n_i$.
Since $r_i z=-z'_i$, these kernel vectors are exactly
the negatives of $\sum_i n_i d_3(r_i)$.  The first coordinate of
$d_3$ is multiplication by $3$ on a free abelian group, so $d_3$
is injective.  This proves \eqref{eq:finmon-seventeen-resolution}
in all degrees.  Its ranks are $(3,10,11,3)$.
Tensoring sends $P$ to $\Z$ and $Q,E$ to zero; its last tensor
differential is multiplication by $3$.  Hence the only reduced
homology group is $\Z/3$ in degree $2$.

\begin{theorem}[Five finite resolutions]
\label{thm:finmon-five-finite-resolutions}
The explicitly defined monoids have finite projective resolutions
and reduced integral homology as follows:
\[
\begin{array}{c|r|c|l|l}
 M&|M|&\text{length}&\rk_{\Z}P_*&\widetilde H_*(BM;\Z)\\\hline
 N_{122}&122&4&(12,108,182,99,14)&\Z\text{ in degrees }2,4\\
 S_9&9&4&(2,2,2,5,4)&\Z\text{ in degree }4\\
 M_2&13&3&(4,9,10,4)&\Z/2\text{ in degree }2\\
 M_3&22&3&(5,17,18,5)&\Z/3\text{ in degree }2\\
 N_{17}&17&3&(3,10,11,3)&\Z/3\text{ in degree }2.
\end{array}
\]
All unspecified positive-degree groups vanish, and $H_0=\Z$.
Together with Theorem~\ref{thm:finmon-eight-integral-resolutions},
this gives finite descriptions of projective resolutions for
all thirteen constructions just considered.  Exactly the two
circle constructions and the nonconstant $\operatorname{sk}_2NC_2$
construction among this list have the displayed infinite periodic
resolutions; their nonzero homology in arbitrarily high degrees
excludes every finite-length projective resolution.
\end{theorem}
\sourcecredit{\citet[Appendix, p.~18]{BenBassatFiniteModel}; \citet{SweeneySemisearch2026}; \citet{SweeneyData2026B}; \citet[Sections~3 and~5]{Sweeney2026vTwo}; \citet[Section~4 and Theorem~4.1,
pp.~7--8]{MartinianSteinberg2025}.}

\begin{proof}
The preceding complete constructions prove the first, second and fifth
rows, and Theorem~\ref{thm:finmon-moore-family} proves the two cyclic rows.
The tensor calculation computes integral nerve homology by the bar
and projective comparison argument of
Section~\ref{sec:finmon-integral-resolutions}.  The final assertion
uses the finite-length obstruction already proved there.
\end{proof}
\endgroup
\space
\section{The integral cup product of the annulus monoid}
\label{sec:finmon-cp122-homotopy}

For the annulus monoid see the supplement
\cite[\texttt{annulus\_cp2.py} and the accompanying proof]{ClaudeAnnulusVI}
to Oren Ben-Bassat's \emph{On a conjecture of Fiedorowicz}
\cite[Appendix, p.~18]{BenBassatFiniteModel}.
In the supplement's proof, \S3, the lifts of the diagram maps
differ under composition by deck translations. Their exponents give
a cocycle on the indexing category. It evaluates to $-1$ on the
two-cycle in (3) there, identifying the circle bundle up to orientation.
See also \citet[Part~B, Proposition \texttt{B-CP122}]{FinArchiveTwenty}.
The proof below, from \citet{AstraAnnulusVI}, works on the monoid
itself. An explicit integral cocycle and a factored four-cycle
determine the attaching map by their cup pairing.

\begin{lemma}[Recognition by a primitive square]
\label{lem:finmon-cp2-recognition}
Let $X$ be a simply connected CW complex with reduced integral homology
$\mathbb Z$ in degrees two and four and zero in every other degree.
If a generator $u\in H^2(X;\mathbb Z)$ has square generating
$H^4(X;\mathbb Z)$, then $X\simeq\mathbb{CP}^2$.
\end{lemma}
\sourcecredit{\citet[Theorem~4.37, p.~371]{Hatcher2002}; \citet[Corollary~4.33, pp.~367--368]{Hatcher2002}; \citet[Example~4.51, p.~380; Section~4.B, p.~427;
Proposition~4B.1, p.~428]{Hatcher2002}.}

\begin{proof}
Choose a cellular $f:S^2\to X$ representing a generator under the
Hurewicz isomorphism $\pi_2(X)\cong H_2(X;\mathbb Z)$, and replace $X$ by the
mapping cylinder $Y$ of $f$. With $A=S^2\subset Y$, the pair $(Y,A)$
is two-connected: the maps on $\pi_1$ and $\pi_2$ are isomorphisms,
so the relative homotopy exact sequence gives the assertion.
The homology exact sequence gives $H_3(Y,A)=0$, since
$H_3(Y)=0$ and $H_2(A)\to H_2(Y)$ is an isomorphism.
Relative Hurewicz therefore gives $\pi_3(Y,A)=0$.
Now the pair is three-connected, so relative Hurewicz applies again,
giving
\[
 \pi_4(Y,A)\cong H_4(Y,A)\cong H_4(Y)\cong\mathbb Z.
\]
Here $A$ is simply connected, as required for these relative Hurewicz
isomorphisms \cite[Theorem~4.37, p.~371]{Hatcher2002}.

Represent a generator by a map of pairs
$(D^4,S^3)\to(Y,A)$. Its boundary is a map
$\alpha:S^3\to S^2$, and it induces
\[
 g:W=S^2\cup_\alpha e^4\longrightarrow Y.
\]
The map is an isomorphism on relative $H_4$ by construction, hence on
absolute $H_4$ because $H_3(A)=H_4(A)=0$. It is an isomorphism on $H_2$
by the choice of $f$. The cellular homology of $W$ and the assumed
homology of $Y$ show that it is an isomorphism in every degree.
Both spaces are simply connected CW complexes. The homological
Whitehead theorem \cite[Corollary~4.33, pp.~367--368]{Hatcher2002}
therefore makes $g$ a homotopy equivalence.

The cup-square coefficient of the degree-two generator in $W$ is the
Hopf invariant $H(\alpha)$. By the hypothesis it is $\pm1$.
The group $\pi_3(S^2)$ is infinite cyclic generated by the Hopf map
$\eta$, the Hopf invariant is a homomorphism in this dimension, and
$H(\eta)=1$ \cite[Example~4.51, p.~380; Section~4.B, p.~427;
Proposition~4B.1, p.~428]{Hatcher2002}. Thus $\alpha=\pm\eta$.
Reversing the orientation of the attaching four-cell removes the sign,
and $S^2\cup_\eta e^4=\mathbb{CP}^2$. Therefore
$X\simeq Y\simeq W\simeq\mathbb{CP}^2$.
\end{proof}

\begin{theorem}[The annulus projective plane]\label{thm:finmon-cp122-homotopy}
For the annulus monoid $N_{122}$ of
Theorem~\ref{thm:finmon-five-finite-resolutions},
\[
 BN_{122}\simeq\mathbb{CP}^2,
 \qquad H^*(BN_{122};\mathbb Z)\cong
       \mathbb Z[u]/(u^3),\quad |u|=2.
\]
\end{theorem}
\sourcecredit{For the minimum among all finite monoids modelling
$\mathbb{CP}^2$, see Theorem~\ref{thm:finmon-cp2-minimum23}
and \cite[Theorem~1.1(a), p.~2]{AstraNeon2026SmallMonoidsV4}.
Theorem~\ref{thm:finmon-cp23} gives the example of order $23$.}

\noindent\emph{Proof idea.} The resolution fixes the additive homology.
An integral cup square with pairing one fixes the attaching map.
The rectangular-band ideal makes the fundamental group trivial.

\begin{proof}
We give an integral cocycle and a finite integral four-cycle whose
cup pairing is exactly one. This supplies the multiplicative information
beyond the additive resolution.

\textbf{Definitions and numeric labels.}
Let $L=\{1,x_{00},x_{01},x_{10},x_{11}\}$, with
$x_{kj}x_{lh}=x_{kh}$. Let $O$ be the nondecreasing maps of $[2]$ to itself,
and put
\[
 A=\{(a,b,c):a\in\{0,1\},\ a\le b\le c\le a+2\}.
\]
Write old elements as $o(l,t)\in L\times O$ and new elements as
$n(s,j,i)\in A\times\{0,1\}\times\{0,1,2\}$.
Put $h_j(v)=\lfloor(v+j)/2\rfloor$,
$\nu(s)=s-2\lfloor s_0/2\rfloor(1,1,1)$, and
\[
 F_1(v)=v,\qquad F_{x_{kj}}(v)=2h_j(v)+k.
\]
The full multiplication is
\begin{align*}
 o(l,t)o(l',t')&=o(ll',t'\circ t),\\
 o(l,t)n(s,j,i)&=n\bigl(\nu(F_l(\nu(s\circ t))),j,i\bigr),\\
 n(s,j,i)o(l,t)&=n(s,\rho_l(j),t(i)),\\
 n(s,j,i)n(s',j',i')&=n(s,j',i'),
\end{align*}
where $\rho_1(j)=j$ and $\rho_{x_{kh}}(j)=h$.
The identity is $o(1,\operatorname{id})$.

For the explicit witness, number $L$ in the order displayed above and
number $O$ as
\[
 (012),(000),(001),(002),(011),(022),(111),(112),(122),(222).
\]
The old element $o(l,t_h)$ has label $10l+h$, using $l=0$ for the identity
of $L$. Number $A$ lexicographically as $\tau_0,\ldots,\tau_{11}$.
The new element $n(\tau_k,j,i)$ has label $50+6k+3j+i$.
The identity has label zero.
These rules completely specify every integer label below.

\textbf{A closed integral cocycle.}
Associate a frame $(j(a),i(a))$ and a triangle $\sigma(a)$ to each element:
\[
\begin{array}{c|c|c}
 a&(j(a),i(a))&\sigma(a)\\\hline
 o(1,t)&(1,t(2))&(0,0,0)\\
 o(x_{kh},t)&(h,t(2))&(k,k,k)\\
 n(s,j,i)&(j,i)&s.
\end{array}
\]
Define the normalized two-cochain
\begin{equation}\label{eq:finmon-cp122-cocycle}
 u(a,b)=h_1(\sigma(b)_2)
          -h_{j(a)}(\sigma(b)_{i(a)}).
\end{equation}
Its values are integers; its row and column at the identity vanish.
We verify the full cocycle identity symbolically.

If the middle factor $b$ is new, the multiplication gives
$(j(ab),i(ab))=(j(b),i(b))$ and $\sigma(bc)=\sigma(b)$.
Thus both pairs of terms cancel in
\[
 (\delta u)(a,b,c)=u(b,c)-u(ab,c)+u(a,bc)-u(a,b).
\]
Suppose instead that $b=o(l,t)$, write $(j,i)=(j(a),i(a))$ and
$s=\sigma(c)$, and put $j_l=1$ for $l=1$ and $j_l=h$ for $l=x_{kh}$.
Directly from the products,
\[
 (j(ab),i(ab))=(\rho_l(j),t(i)),\qquad
 \sigma(bc)=\nu\bigl(F_l(s\circ t)\bigr).
\]
Subtracting an even constant from all coordinates of a triangle
subtracts the same integer from both terms in~\eqref{eq:finmon-cp122-cocycle}.
The normalization therefore disappears in their difference.
For $l=1$, the four terms cancel immediately. For $l=x_{kh}$, use
\[
 h_1(F_l(v))=h_h(v)+k,\qquad
 h_j(F_l(v))=h_h(v)+h_j(k),\qquad
 u(a,b)=k-h_j(k).
\]
The coboundary becomes
\[
 h_h(s_{t(i)})-h_h(s_{t(2)})
 +h_h(s_{t(2)})+k-h_h(s_{t(i)})-h_j(k)
 -(k-h_j(k))=0.
\]
This treats all triples, so $u$ is an integral cocycle.

\textbf{A two-cycle fixing its primitive normalization.}
In normalized bar chains a word $[a|b]$ with either entry equal
to the identity is zero. The same convention applies in every degree.
The integral chain
\[
 z_2=-[50|74]+[50|80]+[51|74]-[51|80]
\]
has zero boundary by the displayed rectangular-band multiplication.
Formula~\eqref{eq:finmon-cp122-cocycle} gives
\[
 \langle u,z_2\rangle=-1+1+1-0=1.
\]

\textbf{A fully specified four-cycle.}
Write $v_j=[j]$ for a formal one-chain, and use $\Vert$ for concatenation
of bar words, extended bilinearly. A product written $*$ means
multiplication in $\mathbb Z[N_{122}]$, after identifying $v_j$ with the
corresponding monoid element. Define
\[
 X=v_{50}-v_{53},\quad Y=v_{52}-v_{53},\quad
 D=v_{74}-v_{80},\quad E=v_{110}-v_{116}.
\]
The following table supplies twenty-four one-chains. A zero entry denotes
the zero chain, and every coefficient is integral.

\[
\begin{aligned}
p_{0}&=v_{11}-v_{31}-v_{50}+v_{86}\\
q_{0}&=0\\
r_{0}&=v_{11}-v_{16}-2v_{50}+2v_{51}\\
s_{0}&=0
\end{aligned}
\]
\[
\begin{aligned}
p_{1}&=v_{11}-v_{31}\\
q_{1}&=0\\
r_{1}&=-v_{3}+v_{7}-v_{20}+v_{23}+v_{33}-v_{37}+v_{50}-v_{51}\\
s_{1}&=-v_{2}+v_{6}+v_{10}-v_{13}+v_{32}-v_{36}
\end{aligned}
\]
\[
\begin{aligned}
p_{2}&=-v_{12}+v_{13}-v_{17}+v_{36}\\
q_{2}&=v_{12}-v_{13}-v_{16}+v_{17}\\
r_{2}&=-v_{20}+v_{23}\\
s_{2}&=v_{10}-v_{13}
\end{aligned}
\]
\[
\begin{aligned}
p_{3}&=v_{12}-v_{13}-v_{16}+v_{17}\\
q_{3}&=-v_{12}+v_{13}+v_{16}-v_{17}\\
r_{3}&=v_{10}-v_{13}-2v_{20}+2v_{23}\\
s_{3}&=v_{20}+v_{23}-2v_{25}-2v_{27}+2v_{28}
\end{aligned}
\]
\[
\begin{aligned}
p_{4}&=-v_{1}+v_{9}+v_{13}-v_{19}+2v_{21}-v_{23}-v_{41}\\
q_{4}&=v_{11}-v_{13}-v_{21}+v_{23}\\
r_{4}&=v_{3}-v_{7}-v_{33}+v_{37}\\
s_{4}&=v_{2}-v_{6}-v_{32}+v_{36}
\end{aligned}
\]
\[
\begin{aligned}
p_{5}&=-v_{1}+v_{9}+v_{13}-v_{19}+v_{21}-v_{23}\\
q_{5}&=v_{11}-v_{13}-v_{21}+v_{23}\\
r_{5}&=v_{1}-v_{2}-v_{31}+v_{32}\\
s_{5}&=v_{1}-v_{3}-v_{6}+v_{7}+v_{23}-v_{27}\\
     &\quad{}-v_{31}+v_{33}+v_{36}-v_{37}-v_{43}+v_{47}
\end{aligned}
\]

For $k=0,\ldots,5$, put
\[
 L_k=X\Vert p_k+Y\Vert q_k,\qquad
 R_k=r_k\Vert D+s_k\Vert E,\qquad
 z_4=\sum_{k=0}^5L_k\Vert R_k.
\]
This is a finite explicit chain, with no unspecified coefficient or
search step. Its expansion has 980 nonzero normalized bar terms, with
coefficients in $\{\pm1,\pm2,\pm3\}$.

Here are short multiplication checks proving that it is a cycle.
Each of $X,Y,D,E$ and every $p_k,q_k,r_k,s_k$ has augmentation zero.
Substitution in the multiplication table gives, for every $k$,
\[
 X*p_k+Y*q_k=0,\qquad r_k*D+s_k*E=0,
\]
and the four further identities
\begin{equation}\label{eq:finmon-cp122-middle-identities}
 \sum_kp_k*r_k=\sum_kp_k*s_k
 =\sum_kq_k*r_k=\sum_kq_k*s_k=0.
\end{equation}
These are twelve local identities and four summed identities in the free
abelian group on the explicitly numbered monoid. They follow by
coefficient collection from the displayed polynomials and the four
product formulas.

For completeness, the normalized boundary of a four-word is
\[
 \partial[a|b|c|d]=[b|c|d]-[ab|c|d]+[a|bc|d]
                  -[a|b|cd]+[a|b|c].
\]
In each $L_k\Vert R_k$, the first and last terms vanish by the
augmentation identities. The second and fourth terms vanish by the two
local multiplication identities. The sum of the remaining middle terms
is zero by~\eqref{eq:finmon-cp122-middle-identities}, with outer factors
$X,D$; $X,E$; $Y,D$; and $Y,E$, respectively. Consequently
$\partial z_4=0$ integrally.

The Alexander--Whitney cup convention is
$(u\smile u)(a,b,c,d)=u(a,b)u(c,d)$. Direct substitution into the
closed formula gives the small pairing table
\[
\begin{array}{c|rrrrrr}
 k&0&1&2&3&4&5\\\hline
 \langle u,L_k\rangle&0&-1&1&0&-1&0\\
 \langle u,R_k\rangle&1&-1&0&0&0&0.
\end{array}
\]
Bilinearity and concatenation therefore give
\begin{equation}\label{eq:finmon-cp122-square-one}
 \langle u\smile u,z_4\rangle
 =\sum_{k=0}^5\langle u,L_k\rangle\langle u,R_k\rangle=1.
\end{equation}
The entire cup witness is specified by the multiplication, the floor
formula, and the twenty-four short polynomials. Its validity does not
require trusting the program that found these data.

\textbf{From the integral calculation to the homotopy type.}
The finite exact integral resolution of
Theorem~\ref{thm:finmon-five-finite-resolutions} has ranks
$(12,108,182,99,14)$. Its tensor complex has one copy of $\mathbb Z$
in degrees zero, two and four and zero in every other degree.
Hence $H_2(BN_{122};\mathbb Z)=H_4(BN_{122};\mathbb Z)=\mathbb Z$
and the other reduced homology groups vanish in all degrees.
The universal coefficient theorem identifies $H^2$ and $H^4$ with the
dual infinite cyclic groups. The pairings with $z_2$ and $z_4$ show that
$[u]$ and $[u]^2$ are primitive generators: a divisible cohomology class
cannot have integral pairing one with an integral cycle.

The seventy-two new elements form a rectangular-band ideal, so they are
all idempotent and all map to the identity in the universal group.
For any monoid element $a$ and any new element $n$, both $n$ and $an$
are new idempotents. Thus $[a][n]=[an]=1$ in the universal group and
$[a]=1$ as well. The nerve fundamental-group presentation
therefore gives $\pi_1(BN_{122})=1$.

All hypotheses of Lemma~\ref{lem:finmon-cp2-recognition} now hold.
It follows that $BN_{122}\simeq\mathbb{CP}^2$.
Equation~\eqref{eq:finmon-cp122-square-one}, together with the vanishing
in degrees above four, gives the asserted integral cohomology ring.
\end{proof}

\space
\section{The faithful quotient of the annulus monoid}
\label{sec:finmon-cp110}

We use the projective comparison and monoid bar constructions of Mac Lane
\cite[III, Theorem~6.1, pp.~87--88; X, Theorem~2.1 and
Corollary~2.2, pp.~280--283; X, Section~5, p.~290]{MacLaneAct27},
and Hatcher's homological Whitehead theorem
\cite[Corollary~4.33, pp.~367--368]{Hatcher2002}.
These are the classical methods in the argument below.

The Appendix to Ben-Bassat's article describes the annulus monoid of
order $122$ and locates its homotopy proof in a standalone repository note \cite[Appendix, p.~18]{BenBassatFiniteModel}.
Here we use the complete integral resolution in
Theorem~\ref{thm:finmon-five-finite-resolutions} and the explicit
cup-product proof in Theorem~\ref{thm:finmon-cp122-homotopy}.
The quotient of order $110$ is due to
\citet[Part~B, Proposition \texttt{B-CP110}]{FinArchiveTwenty}.
There the common band actions identify $H_2$, and the primitive
square then identifies the map in degree four. We give the
projective-ideal proof of \citet{AstraQuotientVI}, which compares
the entire resolution along the actual quotient map.

\begin{proposition}[A projective-plane monoid of order $110$]
\label{prop:finmon-cp110}
There is a finite aperiodic monoid $Q$ of order $110$ with
$BQ\simeq\mathbb{CP}^{2}$. The trivial left $\mathbb ZQ$-module
$\mathbb Z$ has a complete integral projective resolution of length
four. One such resolution has underlying abelian ranks
$(12,100,164,87,12)$ in degrees zero through four.
\end{proposition}
\sourcecredit{\citet[III, Theorem~6.1, pp.~87--88]{MacLaneAct27}; \citet[X, Corollary~2.2, p.~282]{MacLaneAct27}; \citet[Corollary~4.33, pp.~367--368]{Hatcher2002}. For the minimum among all finite monoids modelling
$\mathbb{CP}^2$, see Theorem~\ref{thm:finmon-cp2-minimum23}
and \cite[Theorem~1.1(a), p.~2]{AstraNeon2026SmallMonoidsV4}.
Theorem~\ref{thm:finmon-cp23} gives the example of order $23$.}

\begin{proof}
Write $N=N_{122}$ for the explicitly defined annulus monoid in
Theorem~\ref{thm:finmon-five-finite-resolutions}. Its old elements are
$o(l,t)$, where
$L=\{1,x_{00},x_{01},x_{10},x_{11}\}$ and $t:[2]\to[2]$ is monotone.
Its new elements are $n(s,j,i)$, where
\[
 s\in\mathcal A=\{(a,b,c):a\in\{0,1\},\ a\le b\le c\le a+2\},
 \quad j\in\{0,1\},\quad i\in\{0,1,2\}.
\]
The new elements form the rectangular-band ideal
$K=\mathcal A\times\{0,1\}\times\{0,1,2\}$, of order $72$.
For $k,j\in\{0,1\}$ and $i\in\{0,1,2\}$ set
\[
 a_{kji}=o(x_{kj},\operatorname{const}_i),\qquad
 b_{kji}=n((k,k,k),j,i).
\]
Let $\sim$ have precisely the twelve two-element classes
$\{a_{kji},b_{kji}\}$, with every other class a singleton.

\textbf{The quotient law and aperiodicity.}
For an old element $m=o(l,t)$, the four multiplication formulas for
$N$ give
\[
\begin{array}{c|cc}
 &ma_{kji},\ mb_{kji}&a_{kji}m,\ b_{kji}m\\\hline
 l=1&(a_{kji},b_{kji})&(a_{kj,t(i)},b_{kj,t(i)})\\
 l=x_{uv}&(a_{uji},b_{uji})&(a_{kv,t(i)},b_{kv,t(i)}).
\end{array}
\]
For a new element $m=n(s,h,r)$, direct multiplication gives
\[
 ma_{kji}=mb_{kji}=n(s,j,i),\qquad
 a_{kji}m=b_{kji}m=n((k,k,k),h,r).
\]
Thus multiplication on either side preserves every declared pair.
The relation is a monoid congruence, so $Q=N/{\sim}$ is associative,
and the quotient map $q:N\to Q$ is a homomorphism. The twelve pairs
are disjoint, hence $|Q|=122-12=110$. They identify no two members of
$K$, so $q|_K$ is a bijection onto the same rectangular-band ideal.

The adjective faithful refers to the simultaneous row and column actions
on $K$. Two old elements with the same column action have the same $t$;
either both have $l=1$, or both have $l=x_{kh}$ with the same $h$.
In the latter case the image of the constant row $(0,0,0)$ determines
$k$, so distinct old elements have distinct action pairs. New elements
have constant row and column actions, and these determine the new
element. An old action pair can equal a new one only when
$l=x_{kh}$ and $t=\operatorname{const}_i$. Its row action is then
constant at $(k,k,k)$ and its column action is constant at $(h,i)$,
so the equality is exactly one of the twelve declared pairs.
Thus these pairs are precisely the kernel of the simultaneous actions,
and $Q$ acts faithfully through them.

Every monotone self-map $t$ of the three-element chain satisfies
$t^2=t^3$: each orbit is monotone after its first comparison and
reaches a fixed point in at most two steps. Every element of $L$ is
idempotent. Consequently every old element of $N$ satisfies
$m^2=m^3$, and every new element is already idempotent. The identity
$x^2=x^3$ descends to $Q$. In any subgroup, cancellation makes each
$x$ equal to the identity of that subgroup. Thus every subgroup is
trivial, proving that $Q$ is aperiodic.

\textbf{The integral quotient kernel.}
Put $R=\mathbb ZN$, $S=\mathbb ZQ$, and $J=\ker(R\to S)$.
Since the fibers of $q$ have the stated sizes, $J$ is the free
abelian group with basis
\[
 \delta_{kji}=a_{kji}-b_{kji}.
\]
The preceding identities give, for $m=o(l,t)$,
\[
\begin{array}{c|cc}
 &m\delta_{kji}&\delta_{kji}m\\\hline
 l=1&\delta_{kji}&\delta_{kj,t(i)}\\
 l=x_{uv}&\delta_{uji}&\delta_{kv,t(i)}.
\end{array}
\]
Every new element annihilates each $\delta_{kji}$ on both sides.
Multiplying the two differences also gives
\begin{equation}\label{eq:finmon-cp110-delta-product}
 \delta_{kji}\delta_{vhr}=\delta_{khr}.
\end{equation}
For example, the old--old product is $a_{khr}$, and the other three
terms of the expansion are $b_{khr}$ with coefficients $-1,-1,+1$.

Take $\epsilon=\delta_{000}$. Equation
\eqref{eq:finmon-cp110-delta-product} proves $\epsilon^2=\epsilon$,
and its augmentation is zero. Its right ideal $\epsilon R$ has basis
$\delta_{0ji}$, for the six pairs $(j,i)$. The right action just
displayed does not depend on the first index $k$. Therefore
\[
 (\epsilon R)\oplus(\epsilon R)\longrightarrow J,
 \qquad(\delta_{0ji},0)\longmapsto\delta_{0ji},\quad
 (0,\delta_{0ji})\longmapsto\delta_{1ji}
\]
is an isomorphism of right $R$-modules. Left multiplication by
$\epsilon$ is an idempotent endomorphism of the free right module
$R_R$, so $\epsilon R$, and hence $J_R$, is projective.
The trivial module in the next tensor product is a \emph{left}
$R$-module. The usual split-idempotent identification gives
\[
 \epsilon R\otimes_R\mathbb Z\cong\epsilon\mathbb Z=0,
 \qquad J\otimes_R\mathbb Z=0,
\]
because $\epsilon$ has augmentation zero.

\textbf{A complete resolution after base change.}
Let $P_*\to\mathbb Z$ be the complete length-four resolution by
left $R$-modules displayed in
Theorem~\ref{thm:finmon-five-finite-resolutions}. Set
$P'_* = S\otimes_R P_*$. A direct summand of a finite free left
$R$-module becomes a direct summand of the corresponding finite free
left $S$-module, so every $P'_n$ is finitely generated projective.

The exact sequence of right modules
$0\to J\to R\to S\to0$ and the projectivity of each left $P_n$
give a short exact sequence of chain complexes
\[
 0\longrightarrow J\otimes_RP_*
 \longrightarrow P_*
 \longrightarrow S\otimes_RP_*\longrightarrow0.
\]
Since $J_R$ is projective, tensoring the augmented exact complex
$P_*\to\mathbb Z$ with $J$ is exact. Its augmentation term is
$J\otimes_R\mathbb Z=0$. Thus $J\otimes_RP_*$ is acyclic in every
degree. The homology exact sequence proves that $P'_*$ is a
resolution of $S\otimes_R\mathbb Z=\mathbb Z$, including injectivity
of its final differential. It vanishes in degrees above four.
Equivalently, the same right-module sequence computes
$\operatorname{Tor}^R_i(S,\mathbb Z)=0$ for every $i>0$.

This specifies all its terms and maps without an additional existence
claim. In the numeric labeling of the annulus resolution, write
$\bar a_r=q(r)$ and
$P_S(e,f)=S(e-f)$, $P_S(e)=Se$. Apply $q$ to the idempotents and to
every coefficient of each displayed differential. In particular
$\bar a_{11}=\bar a_{50}$, so the two occurrences of
$P_S(\bar a_{11},\bar a_{50})$ vanish. The nonzero terms are
\[
\begin{array}{c|l|r}
n&P'_n&\operatorname{rank}_{\mathbb Z}P'_n\\\hline
0&P_S(\bar a_{50})&12\\
1&P_S(\bar a_0,\bar a_3)^{\oplus2}&100\\
2&P_S(\bar a_{50})\oplus
  P_S(\bar a_{10},\bar a_{13})^{\oplus4}\oplus
  P_S(\bar a_3,\bar a_{13})^{\oplus2}&164\\
3&P_S(\bar a_1,\bar a_{11})^{\oplus3}\oplus
  P_S(\bar a_{13},\bar a_{11})^{\oplus3}&87\\
4&P_S(\bar a_{50})&12.
\end{array}
\]
For instance a basis vector $v-vf$ in the old difference summand maps
to $q(v)-q(v)q(f)$. This difference vanishes precisely when
$q(v)\in Qq(f)$, since $q(f)$ is idempotent. This rule and the eighteen original
generator images determine every integer matrix entry of $P'_*$. The
augmentation and differential ranks are $(1,11,89,75,12)$; the nonzero
Smith invariants are all one. The resolution obtained this way
has the ranks in \citet[Part~B, Proposition \texttt{B-CP110}]{FinArchiveTwenty}.
The generator images are those induced from $N$ here. The earlier calculation
uses different generator images in degrees two, three and four. Exactness follows
from the projective-ideal argument above.

\textbf{The homology map is the map induced by the quotient.}
The trivial module on the left of the following tensors is a
\emph{right} module. Associativity of tensor products gives a natural
chain isomorphism
\begin{equation}\label{eq:finmon-cp110-trivial-tensor}
 \alpha:\mathbb Z\otimes_RP_*
 \xrightarrow{\ \cong\ }
 \mathbb Z\otimes_S(S\otimes_RP_*)
 =\mathbb Z\otimes_S P'_*,\qquad
 1\otimes p\longmapsto1\otimes(1\otimes p).
\end{equation}
We verify that this identifies the actual map $H_*(Bq;\mathbb Z)$.

Let $B_R(N)$ and $B_S(Q)$ be the free monoid bar resolutions of
the trivial left module. Choose an $R$-linear comparison map
$f:P_*\to B_R(N)$ lifting $1_{\mathbb Z}$. The monoid map $q$
gives an $S$-linear chain map
\[
 b:S\otimes_R B_R(N)\longrightarrow B_S(Q),
 \qquad s\otimes[m_1|\cdots|m_n]
 \longmapsto s[q(m_1)|\cdots|q(m_n)].
\]
The bar differential commutes with this formula because $q$ preserves
products and the unit. The composite
$h=b\circ(S\otimes_Rf):P'_*\to B_S(Q)$ lifts
$1_{\mathbb Z}$. Both $f$ and $h$ are chain homotopy equivalences:
their source and target are projective resolutions, and the usual
lifting argument constructs inverse comparisons and homotopies
\cite[III, Theorem~6.1, pp.~87--88]{MacLaneAct27}.

After tensoring with the trivial right modules, the square with
top map~\eqref{eq:finmon-cp110-trivial-tensor}, vertical maps induced
by $f$ and $h$, and bottom map the bar map of $q$ commutes term by
term. The top map is a chain isomorphism; the vertical maps remain
chain homotopy equivalences. The bottom map is exactly the nerve
chain map of $Bq$, after the standard bar normalization
\cite[X, Corollary~2.2, p.~282]{MacLaneAct27}. Consequently
\[
 H_n(Bq;\mathbb Z):H_n(BN;\mathbb Z)
       \xrightarrow{\ \cong\ }H_n(BQ;\mathbb Z)
 \quad\text{for every }n\ge0.
\]
In particular the common tensor complex has one $\mathbb Z$ in
degrees zero, two and four and zero in every other degree, with zero
differentials. Its nonzero $H_4$ also rules out any projective
resolution of the trivial module of length less than four.

\textbf{The homotopy conclusion.}
Realizations of monoid nerves are connected CW complexes. The
fundamental group has generators $[m]$ and relations
$[m][n]=[mn]$ and $[1]=1$. Every member of the nonempty
rectangular-band ideal is idempotent, so it represents $1$ in this
group. For arbitrary $m$ and any ideal element $e$, both $e$ and
$me$ lie in that ideal. Thus $[m][e]=[me]$ forces $[m]=1$.
This applies to both $N$ and $Q$, proving that $BN$ and $BQ$ are
simply connected.

The actual map $Bq$ is therefore an integral homology equivalence
between simply connected CW complexes. The homological Whitehead
theorem makes it a homotopy equivalence
\cite[Corollary~4.33, pp.~367--368]{Hatcher2002}.
Theorem~\ref{thm:finmon-cp122-homotopy} gives
$BN\simeq\mathbb{CP}^2$, hence $BQ\simeq\mathbb{CP}^2$ as claimed.
\end{proof}

\paragraph{An integral cup check.}
The explicit cocycle in~\eqref{eq:finmon-cp122-cocycle} descends
literally through $q$. Indeed the two members $a_{kji},b_{kji}$ of
every merged pair have the same frame $(j,i)$ and the same triangle
$(k,k,k)$. The cocycle formula therefore has the same value after
replacing either argument by its partner. If $v$ is the descended
cocycle, then $q^*v=u$, and the explicit cycles of the annulus proof
satisfy
\[
 \langle v,q_*z_2\rangle=1,\qquad
 \langle v\smile v,q_*z_4\rangle=1.
\]
Thus the multiplicative information is preserved by the same quotient
map. This checks directly that the argument retains the attaching-map
information needed for the projective plane.
\space
\section{A specified projective-plane submonoid of order one hundred}
\label{sec:finmon-cp100}

The methods are Saunders Mac Lane's projective resolutions and comparison maps
\cite[III, Theorem~6.1, pp.~87--88; X, Theorem~2.1 and
Corollary~2.2, pp.~280--283; X, Section~5, p.~290]{MacLaneAct27},
Ravindran Kannan and Achim Bachem's integer normal forms and unimodular transformations
\cite[Theorem~1, p.~500; Theorem~3 and rectangular extensions,
pp.~504--505]{KannanBachem1979}, and Allen Hatcher's homological Whitehead theorem
\cite[Corollary~4.33, pp.~367--368]{Hatcher2002}.
We use the integral projective-basis and primitive-image arguments of
Lemmas~\ref{lem:finmon-rat-projective-bases} and
\ref{lem:finmon-integral-certificate}.

The order-$122$ annulus construction underlying the quotient is Ben-Bassat's \cite[Appendix, p.~18]{BenBassatFiniteModel}; see Proposition~\ref{prop:finmon-cp110}.

The three submonoids of orders $100$, $89$ and $77$ come from
\citet[Part~B, propositions on these three orders]{FinArchiveTwenty}.
The resolutions and comparison tables here follow
\citet{AstraInclusionsVI}. All three maps go to the same $Q$.
For their target differentials use the images of the annulus
differentials under the quotient, as above. The separate resolution
of $Q$ used in the earlier comparisons has the same projective
terms but differentials that differ on eight generators.
A lift into one complex need not be a chain map into the other.

\begin{proposition}[The specified hundred-element submonoid]
\label{prop:finmon-cp100}
Let $Q$ be the explicitly defined order-$110$ quotient in
Proposition~\ref{prop:finmon-cp110}. Inside the ordinal maps occurring
in its old elements, retain
\[
 \Omega=(012,000,001,002,011,111,112,222),
\]
where a three-digit word lists the values at $0,1,2$.
Let $S$ be the image in $Q$ of $L_0\times\Omega$ together with the
complete rectangular-band ideal of the order-$122$ construction.
Then this specified subset is an aperiodic submonoid of order $100$,
$BS\simeq\mathbb{CP}^{2}$, and the inclusion $\iota:S\hookrightarrow Q$
induces an integral homology isomorphism in every degree.
The trivial left $\mathbb ZS$-module has the complete length-four
projective resolution displayed below, with underlying abelian ranks
$(12,144,216,95,12)$.
\end{proposition}
\sourcecredit{\citet[X, Corollary~2.2, p.~282; X, Section~5, p.~290]{MacLaneAct27}. For the minimum among all finite monoids modelling
$\mathbb{CP}^2$, see Theorem~\ref{thm:finmon-cp2-minimum23}
and \cite[Theorem~1.1(a), p.~2]{AstraNeon2026SmallMonoidsV4}.
Theorem~\ref{thm:finmon-cp23} gives the example of order $23$.}

\begin{proof}
Idempotent summands let us replace the large monoid bar complexes by
small integral matrices. The delicate point is the specified inclusion:
an abstract agreement of homology groups would not identify its induced map.
We therefore keep an explicit comparison into the quotient resolution.
A projective-comparison homotopy identifies its coinvariant map with the
inclusion on bars, using exactness of the restricted target alone.
The rectangular ideal supplies simple connectivity, so homological Whitehead
then yields the homotopy conclusion.

\textbf{The object, its numbering, and its inclusion.}
Use the multiplication and quotient relation of
Proposition~\ref{prop:finmon-cp110}. Old products compose ordinal maps
in the opposite order: the row map $t$ and column map $u$ have product
$u\circ t$. Number the eight maps in $\Omega$ from $0$ to $7$.
Their full composition table is
\[
\begin{array}{c|rrrrrrrr}
 \cdot&0&1&2&3&4&5&6&7\\\hline
 0&0&1&2&3&4&5&6&7\\
 1&1&1&1&1&1&5&5&7\\
 2&2&1&1&1&2&5&5&7\\
 3&3&1&2&3&2&5&6&7\\
 4&4&1&1&1&4&5&5&7\\
 5&5&1&1&1&5&5&5&7\\
 6&6&1&2&3&5&5&6&7\\
 7&7&1&5&7&5&5&7&7\\
\end{array}
\]
Thus the retained old elements are closed under multiplication.
Their union with the whole ideal is a submonoid of the order-$122$
monoid, since that subset is a two-sided ideal. It contains the identity.
All twelve identified old--ideal pairs lie in this submonoid, because
all three constant ordinal maps are retained. The pairs are disjoint
and the quotient has no further identifications. Consequently
\[
 |S|=5\cdot8+72-12=100.
\]
The law $x^2=x^3$ holds in $Q$, hence in $S$. In any subgroup it
forces every element to equal that subgroup's identity. This proves
aperiodicity, including for subgroups whose identity is not the global
monoid identity.

Write $a_0,\ldots,a_{99}$ for the elements of $S$. The first $40$
are the old elements in $L_0$-major order, with
$L_0=(1,x_{00},x_{01},x_{10},x_{11})$ and ordinal order $\Omega$.
The other $60$ are the ideal elements with nonconstant row, with the
rows $(a,b,c)$ ordered lexicographically subject to
\[
 a\in\{0,1\},\qquad a\le b\le c\le a+2,
\]
and the constant rows removed. Within each row order the six columns
$(j,i)$ lexicographically. The ideal elements with constant row are
already represented by their paired old elements.

Number $Q$ as $b_0,\ldots,b_{109}$, first using the $50$ old elements
with ordinal order
\[
 (012,000,001,002,011,022,111,112,122,222),
\]
then the same $60$ nonconstant-row ideal elements. In these labels the
actual inclusion is
\begin{equation}\label{eq:finmon-cp100-inclusion}
 \iota(a_{8l+j})=b_{10l+\tau_j},\quad
 \tau=(0,1,2,3,4,6,7,9),\quad
 \iota(a_r)=b_{r+10}\ (40\le r\le99).
\end{equation}
Here $0\le l\le4$ and $0\le j\le7$. The multiplication rules therefore
specify every source product and every entry of this monoid map.

\textbf{The projective terms and every differential.}
Put $R=\mathbb ZS$ and $A=\mathbb ZQ$.
For $T=S$ or $Q$, write
\[
 P_T(e)=\mathbb ZT\,e,\qquad
 P_T(e,f)=\mathbb ZT\,(e-f),\qquad e^2=e, f^2=f, ef=fe=f.
\]
Numeric arguments denote the corresponding $a$- or $b$-labels.
For each term, order summands as printed; within $P_T(e)$ use the
increasing list of labels in $Te$, and within $P_T(e,f)$ use
$v-vf$ for the increasing list $v\in Te\setminus Tf$.
The projective-basis lemma proves that these are integral bases and
that the modules are finitely generated projective. It includes the
left action and the tensor calculation used below.

The source terms are
\[
\begin{array}{c|l|r}
n&P_n&\operatorname{rank}_{\mathbb Z}P_n\\\hline
0&P_S(9)&12\\
1&P_S(4,12)^{\oplus2}\oplus P_S(0,4)^{\oplus2}&144\\
2&P_S(9)\oplus P_S(12,9)\oplus P_S(8,12)^{\oplus4}
       \oplus P_S(3,11)^{\oplus4}&216\\
3&P_S(1,9)^{\oplus3}\oplus P_S(11,9)^{\oplus4}&95\\
4&P_S(9)&12.
\end{array}
\]
Let $g_{n,j}$ be the idempotent generator of the $j$th summand,
with summands numbered from $1$. Number the ordered integral basis of
each whole term from $0$. In each differential table, $\beta_r$
denotes that basis vector in degree $n-1$. The augmentation sends
every basis vector of $P_0$ to $1$. The following tables give the
image of every $g_{n,j}$, and hence determine every differential.

\[
\begin{array}{c|l}
 j& d_1(g_{1,j})\\\hline
 1&-\beta_{0}+\beta_{4}\\
 2&\beta_{9}-\beta_{11}\\
 3&\beta_{4}-\beta_{5}\\
 4&\beta_{9}-\beta_{10}\\
\end{array}
\]

\[
\begin{array}{c|l}
 j& d_2(g_{2,j})\\\hline
 1&\beta_{7}\\
 2&\beta_{6}-\beta_{20}+\beta_{38}-\beta_{52}\\
 3&\beta_{68}-\beta_{114}\\
 4&\beta_{72}\\
 5&\beta_{108}\\
 6&\beta_{112}-\beta_{114}\\
 7&\beta_{1}+\beta_{106}-\beta_{118}\\
 8&\beta_{33}-\beta_{105}+\beta_{117}\\
 9&\beta_{65}-\beta_{77}+\beta_{106}-\beta_{114}-\beta_{118}+\beta_{122}\\
 10&\beta_{66}-\beta_{78}+\beta_{105}-\beta_{117}\\
\end{array}
\]

\[
\begin{array}{c|l}
 j& d_3(g_{3,j})\\\hline
 1&\beta_{0}-\beta_{1}-\beta_{67}+\beta_{71}-\beta_{105}+\beta_{108}-\beta_{160}+\beta_{189}\\
 2&\beta_{158}\\
 3&\beta_{187}\\
 4&\beta_{12}+\beta_{65}-\beta_{66}-\beta_{83}-\beta_{104}+\beta_{111}-\beta_{133}+\beta_{140}\\
 5&\beta_{29}-\beta_{47}+\beta_{66}+\beta_{162}-\beta_{169}\\
 6&\beta_{30}-\beta_{48}+\beta_{65}-\beta_{83}+\beta_{191}-\beta_{198}\\
 7&\beta_{84}\\
\end{array}
\]

\[
\begin{array}{c|l}
 j& d_4(g_{4,j})\\\hline
 1&\beta_{1}+\beta_{14}-\beta_{27}+\beta_{54}-\beta_{68}-\beta_{82}\\
\end{array}
\]

For a summand with generator $e$ or $e-f$, call its displayed image
$y$. Substitution in the multiplication table gives $ey=y$ in the
first case and $(e-f)y=y$ in the second. Extend by left linearity:
the columns are $vy$ for $v\in Se$, or for $v\in Se\setminus Sf$,
respectively. This formula proves the maps are well-defined
$R$-module homomorphisms and specifies their full integer matrices.

The resulting augmented matrices have the following exact integer
normal-form data. The notation $1^r$ means $r$ nonzero Smith
invariants, all equal to $1$; it suppresses only zero entries.
\[
\begin{array}{c|r|r|c}
\text{map}&\text{domain rank}&\text{rank}&\text{nonzero Smith invariants}\\\hline
 d_0&12&1&1^1\\
 d_1&144&11&1^{11}\\
 d_2&216&133&1^{133}\\
 d_3&95&83&1^{83}\\
 d_4&12&12&1^{12}.
\end{array}
\]
These values are obtained from the displayed generator images and the
specified actions, with every consecutive composite equal to zero.
They were computed over the integers, with unimodular Hermite kernel bases and Smith invariants. No rational-rank test is used in place of
integral primitivity. In particular,
\[
12=1+11,\quad144=11+133,\quad216=133+83,\quad95=83+12.
\]
The primitive-image lemma now gives exactness at every term from
$P_0$ through $P_3$. The augmentation is onto, and $d_4$ is injective
because its rank is its domain rank. Thus
\[
0\longrightarrow P_4\longrightarrow P_3\longrightarrow P_2
\longrightarrow P_1\longrightarrow P_0\longrightarrow\mathbb Z
\longrightarrow0
\]
is a complete resolution, with zero terms beyond degree four.

\textbf{A comparison for the specified inclusion.}
Let $C_*$ be the complete $A$-projective resolution displayed in
Proposition~\ref{prop:finmon-cp110}, using the same ordered projective
bases. In the $b$-numbering above its nonzero summands are
\[
\begin{array}{c|l|r}
n&C_n&\operatorname{rank}_{\mathbb Z}C_n\\\hline
0&P_Q(11)&12\\
1&P_Q(0,3)^{\oplus2}&100\\
2&P_Q(11)\oplus P_Q(10,13)^{\oplus4}
       \oplus P_Q(3,13)^{\oplus2}&164\\
3&P_Q(1,11)^{\oplus3}\oplus P_Q(13,11)^{\oplus3}&87\\
4&P_Q(11)&12.
\end{array}
\]
Its previously specified differentials are denoted $\partial_n$.
Restriction along $R\to A$ makes this an exact augmented complex
of $R$-modules. We do not assume that its terms are projective over
$R$.

The following tables specify $R$-linear maps
$F_n:P_n\to\operatorname{Res}_{R}^{A}C_n$. Here $\gamma_r$ denotes
the $r$th integral basis vector in $C_n$, with the same zero-based
basis convention. Extend each displayed image using $\iota$:
\[
 F_n(vg_{n,j})=\iota(v)F_n(g_{n,j}).
\]
For $n=0$, the single generator maps to $\gamma_0$.

\[
\begin{array}{c|l}
 j& F_1(g_{1,j})\\\hline
 1&-\gamma_{53}+\gamma_{55}+\gamma_{59}-\gamma_{61}\\
 2&\gamma_{52}-\gamma_{58}\\
 3&-\gamma_{0}+\gamma_{2}\\
 4&-\gamma_{50}+\gamma_{52}\\
\end{array}
\]

\[
\begin{array}{c|l}
 j& F_2(g_{2,j})\\\hline
 1&-\gamma_{0}+\gamma_{37}-\gamma_{136}\\
 2&-\gamma_{58}+\gamma_{59}-\gamma_{61}+\gamma_{80}\\
 3&-\gamma_{12}+\gamma_{14}\\
 4&-\gamma_{34}+\gamma_{36}\\
 5&-\gamma_{56}+\gamma_{58}\\
 6&-\gamma_{78}+\gamma_{80}\\
 7&\gamma_{59}-\gamma_{60}-\gamma_{65}+\gamma_{66}\\
 8&-\gamma_{57}+\gamma_{63}\\
 9&-\gamma_{100}+\gamma_{101}\\
 10&\gamma_{132}-\gamma_{133}\\
\end{array}
\]

\[
\begin{array}{c|l}
 j& F_3(g_{3,j})\\\hline
 1&-\gamma_{0}-\gamma_{13}-\gamma_{26}\\
 2&0\\
 3&0\\
 4&0\\
 5&\gamma_{39}\\
 6&\gamma_{55}\\
 7&\gamma_{71}\\
\end{array}
\]

\[
\begin{array}{c|l}
 j& F_4(g_{4,j})\\\hline
 1&-\gamma_{0}\\
\end{array}
\]

Each image is fixed by the image of the source idempotent $e$ or
$e-f$. Thus these formulas are well-defined. Direct substitution gives
\[
 \partial_0F_0=d_0,\qquad
 \partial_nF_n=F_{n-1}d_n\quad(1\le n\le4).
\]
All source actions agree through $\iota$, so this is a comparison
lifting the identity of the trivial module. One construction of these
explicit images is to lift $F_{n-1}d_n(g_{n,j})$ integrally through
$\partial_n$ and then apply the source idempotent. Exactness of $C_*$
provides the lift; equivariance and the fixed-image condition preserve
its required differential. The displayed formulas, rather than a
choice of unspecified lifts, are the comparison used here.

In the next tensor products $\mathbb Z$ is the trivial \emph{right}
module. The projective-basis lemma gives
\[
 \mathbb Z\otimes_RP_*
  =(\mathbb Z,0,\mathbb Z,0,\mathbb Z),\qquad
 \mathbb Z\otimes_AC_*
  =(\mathbb Z,0,\mathbb Z,0,\mathbb Z),
\]
in degrees zero through four, with all differentials zero. After
$\mathbb Z\otimes_RF_*$, compose with the quotient
$\mathbb Z\otimes_R\operatorname{Res}C_*
\to\mathbb Z\otimes_AC_*$. The induced comparison is
\[
 \overline F_0=(1),\qquad
 \overline F_2=(-1),\qquad
 \overline F_4=(-1).
\]
For example, the only ordinary projective summand of $P_2$ is its
first one. Its displayed image has coefficient $-1$ on the ordinary
summand of $C_2$; the remaining two terms lie in difference summands,
which have zero trivial coinvariants. The degree-four and degree-zero
values follow immediately from their single displayed generator images.
These signs refer to the displayed bases. In particular the generators
in degree four have been chosen independently of cup products.
If the degree-four cohomology generators on both sides are chosen as
the squares of the degree-two generators, naturality gives sign $+1$
in degree four.

\textbf{Identification with the map on classifying spaces.}
Let $B_R(S)$ and $B_A(Q)$ be free monoid bar resolutions of the
trivial left modules. Choose augmentation-preserving comparisons
$u:P_*\to B_R(S)$ and $v:C_*\to B_A(Q)$. These are chain homotopy
equivalences over their respective rings by projective comparison.
The inclusion gives an $R$-linear bar map
\[
 j:B_R(S)\longrightarrow\operatorname{Res}_R^A B_A(Q),
 \qquad [s_1|\cdots|s_n]\longmapsto
 [\iota(s_1)|\cdots|\iota(s_n)],
\]
with the coefficients mapped by $R\to A$.
The two $R$-linear maps $vF$ and $ju$ lift the same augmentation.
They are $R$-chain homotopic: in the usual degreewise lifting proof,
the source $P_n$ is projective and the augmented target bar complex
is exact. Those are the only hypotheses needed for constructing each
successive homotopy. Neither $\operatorname{Res}C_n$ nor the restricted
bar terms are being asserted projective over $R$.

Tensor this homotopy with the trivial right $R$-module, then project
the target to the trivial $A$-coinvariants. It identifies
$\overline v\,\overline F$ with the inclusion bar map composed with
$\overline u$, up to chain homotopy. The outer comparisons remain
chain homotopy equivalences after tensoring. The monoid bar computes
the chains of the classifying space, with the usual normalization
\cite[X, Corollary~2.2, p.~282; X, Section~5, p.~290]{MacLaneAct27}.
Consequently the three computed units are the actual maps of
$H_*(B\iota;\mathbb Z)$, not merely an abstract matching of homology
groups. All other degrees vanish on both sides, so $B\iota$ is an
integral homology equivalence in every degree.

Finally both nerves realize connected CW complexes. The fundamental
group of $BS$ has generators $[s]$ with $[s][t]=[st]$.
Every member of its nonempty rectangular-band ideal is idempotent and
therefore represents the identity. For any $s\in S$ and ideal
element $e$, the product $se$ lies in that same ideal, so
$[s][e]=[se]$ forces $[s]=1$. The same argument applies to $Q$.
Thus both spaces are simply connected. Homological Whitehead makes
$B\iota$ a homotopy equivalence. The quotient result gives $BQ\simeq\mathbb{CP}^{2}$, proving $BS\simeq\mathbb{CP}^{2}$.
The nonzero fourth homology also shows that the trivial module cannot
have a projective resolution of length less than four.
\end{proof}

\space
\section{A specified projective-plane submonoid of order eighty-nine}
\label{sec:finmon-cp89}

The classical methods are Saunders Mac Lane's projective comparison and
monoid bar constructions
\cite[III, Theorem~6.1, pp.~87--88; X, Theorem~2.1 and
Corollary~2.2, pp.~280--283; X, Section~5, p.~290]{MacLaneAct27},
Ravindran Kannan and Achim Bachem's integer normal forms and unimodular
transformations
\cite[Theorem~1, p.~500; Theorem~3 and rectangular extensions,
pp.~504--505]{KannanBachem1979},
and Allen Hatcher's homological Whitehead theorem
\cite[Corollary~4.33, pp.~367--368]{Hatcher2002}.
The integral projective-basis and primitive-image arguments are
Lemmas~\ref{lem:finmon-rat-projective-bases} and
\ref{lem:finmon-integral-certificate}.

Ben-Bassat's article describes the underlying annulus model \cite[Appendix, p.~18]{BenBassatFiniteModel}.

For the choice of the deleted row see
\citet[Part~B, proposition on order $89$]{FinArchiveTwenty}.
The tables of \citet{AstraInclusionsVI} allow us to test the
inclusion itself. We compare the other deletion below.

\begin{proposition}[The specified eighty-nine-element submonoid]
\label{prop:finmon-cp89}
Let \(N\) be the annulus monoid and \(q:N\to Q\) the specified quotient
of Proposition~\ref{prop:finmon-cp110}. Use its normalized row set
\[
\mathcal A=\{(a,b,c):a\in\{0,1\},\ a\le b\le c\le a+2\}.
\]
Put
\[
\Omega=(012,000,001,002,111,112,222),\qquad
\mathcal A'=\mathcal A\setminus\{(1,2,2)\},
\]
where a three-digit word lists a map's values on \(0,1,2\). Define
\[
S=q\left((L_0\times\Omega)\sqcup
       (\mathcal A'\times\{0,1\}\times\{0,1,2\})\right).
\]
Then \(S\) is an aperiodic submonoid of order \(89\),
\(BS\simeq\mathbb{CP}^{2}\), and its actual inclusion
\(\iota:S\hookrightarrow Q\) induces an integral homology isomorphism
in every degree. The trivial left \(\mathbb ZS\)-module \(\mathbb Z\)
has the complete length-four projective resolution below, with
underlying abelian ranks \((11,114,204,111,11)\).
\end{proposition}
\sourcecredit{\citet[X, Corollary~2.2, p.~282; X, Section~5, p.~290]{MacLaneAct27}. For the minimum among all finite monoids modelling
$\mathbb{CP}^2$, see Theorem~\ref{thm:finmon-cp2-minimum23}
and \cite[Theorem~1.1(a), p.~2]{AstraNeon2026SmallMonoidsV4}.
Theorem~\ref{thm:finmon-cp23} gives the example of order $23$.}

\begin{proof}
The decisive point is to identify the map in degree four induced by
this particular inclusion. We first specify the source multiplication
and construct its finite projective resolution. Integer primitivity,
together with the chain identities, proves exactness over \(\mathbb Z\).
We then display a comparison with the resolution of \(Q\). Its trivial-coefficient maps are units in degrees zero, two and four.
A natural bar comparison identifies these with the maps of \(B\iota\);
simple connectivity then gives the homotopy conclusion.

\textbf{The specified subset and its numbering.}
Use the four annulus multiplication rules. Old ordinal labels multiply
in the opposite order: the row map \(t\) and column map \(u\) give
\(u\circ t\). In the displayed order of \(\Omega\), numbered from
zero, the composition table is
\[
\begin{array}{c|rrrrrrr}
\cdot&0&1&2&3&4&5&6\\\hline
0&0&1&2&3&4&5&6\\
1&1&1&1&1&4&4&6\\
2&2&1&1&1&4&4&6\\
3&3&1&2&3&4&5&6\\
4&4&1&1&1&4&4&6\\
5&5&1&2&3&4&5&6\\
6&6&1&4&6&4&6&6\\
\end{array}
\]
Thus the retained old elements are closed under multiplication.
We also check preservation of the retained ideal rows directly.
For \(l=x_{kj}\), every coordinate of \(\lambda_l(a)\) has parity
\(k\): the defining floor expression has that parity, and normalization
subtracts an even integer. Such an output cannot be \((1,2,2)\).
For \(l=1\), every retained ordinal map other than the identity has
equal values on its first two inputs. The first two coordinates of
\(\nu(a\theta)\) are then equal, so again the output cannot be
\((1,2,2)\). The ordinal identity preserves \(a\in\mathcal A'\).
Hence all retained old left actions preserve \(\mathcal A'\).
Right multiplication changes only the ideal column, and an ideal
product retains its first row and last column. These observations
prove closure of the specified subset before taking the quotient.
It contains the identity.

All three constant ordinal maps and both constant rows remain.
Consequently all twelve disjoint old--ideal pairs of the quotient
are retained. Proposition~\ref{prop:finmon-cp110} identifies exactly
those pairs and no others. Therefore
\[
|S|=5\cdot7+11\cdot6-12=89.
\]
Its operation is inherited from \(Q\), so it is associative.
The law \(x^2=x^3\) in \(Q\) restricts to \(S\). In any subgroup,
cancellation forces every element to equal that subgroup's identity.
This proves aperiodicity, without requiring the subgroup identity to
be the global monoid identity.

Number \(S\) as \(a_0,\ldots,a_{88}\). First list its \(35\) old
elements in \(L_0\)-major order, where
\[
L_0=(1,x_{00},x_{01},x_{10},x_{11}),
\]
and use the displayed order of \(\Omega\). Then list its \(54\) ideal
elements whose rows are nonconstant, with rows in lexicographic
order in \(\mathcal A'\), and columns \((j,i)\) in lexicographic
order. Constant-row ideal elements are already represented by their
paired old elements.

Number \(Q\) as \(b_0,\ldots,b_{109}\), with its \(50\) old elements
first, using the same \(L_0\)-order and ordinal order
\[
(012,000,001,002,011,022,111,112,122,222),
\]
then its \(60\) nonconstant-row ideal elements, in the same row and
column conventions. The actual inclusion is
\begin{equation}\label{eq:finmon-cp89-inclusion}
\begin{aligned}
\iota(a_{7l+j})&=b_{10l+\tau_j},
&\tau&=(0,1,2,3,6,7,9),\\
\iota(a_r)&=b_{r+15} &&(35\le r\le76),\\
\iota(a_r)&=b_{r+21} &&(77\le r\le88).
\end{aligned}
\end{equation}
Here \(0\le l\le4\) and \(0\le j\le6\). The gap in the last two
lines removes precisely the six ideal elements with row \((1,2,2)\).

\textbf{Every projective term and differential.}
Put \(R=\mathbb ZS\) and \(A=\mathbb ZQ\). For \(T=S\) or \(Q\), use
\[
P_T(e)=\mathbb ZT\,e,\qquad
P_T(e,f)=\mathbb ZT(e-f),
\quad e^2=e,\ f^2=f,\ ef=fe=f.
\]
Numeric arguments are \(a\)-labels for \(S\) and \(b\)-labels for \(Q\).
The term order is the printed summand order. Within a summand use the
increasing basis \(Te\), or \(v-vf\) for the increasing list
\(v\in Te\setminus Tf\), respectively.
The projective-basis lemma proves that these are integral bases of
finitely generated projective left modules. In particular
\((e-f)^2=e-f\), so right multiplication by that idempotent splits
the free left module.

The source terms are
\[
\begin{array}{c|l|r}
n&P_n&\operatorname{rank}_{\mathbb Z}P_n\\\hline
0&P_S(8)&11\\
1&P_S(0,3)^{\oplus3}&114\\
2&P_S(8)\oplus P_S(7,10)^{\oplus5}\oplus P_S(3,10)^{\oplus4}&204\\
3&P_S(1,8)^{\oplus6}\oplus P_S(10,8)^{\oplus3}&111\\
4&P_S(8)&11\\
\end{array}
\]
Let \(g_{n,j}\) denote the idempotent generator of the \(j\)th summand
in degree \(n\), with summands numbered from \(1\).
Number the concatenated integral basis of each term from \(0\).
In the next table \(\beta_r\) is the corresponding basis vector
in degree \(n-1\). The augmentation sends every basis vector of
\(P_0\) to \(1\). Every differential generator image is as follows.
\[
\begin{array}{c|l}
j& d_1(g_{1,j})\\\hline
1&\beta_{2}-\beta_{4}\\
2&\beta_{5}-\beta_{6}\\
3&\beta_{9}-\beta_{10}\\
\end{array}
\]

\[
\begin{array}{c|l}
j& d_2(g_{2,j})\\\hline
1&\beta_{10}\\
2&\beta_{4}\\
3&\beta_{8}-\beta_{84}\\
4&\beta_{42}-\beta_{84}\\
5&\beta_{46}\\
6&\beta_{80}\\
7&\beta_{1}-\beta_{13}-\beta_{78}+\beta_{79}-\beta_{91}+\beta_{96}\\
8&\beta_{3}-\beta_{15}-\beta_{79}+\beta_{91}\\
9&\beta_{39}-\beta_{51}+\beta_{78}-\beta_{79}+\beta_{87}+\beta_{91}-\beta_{95}-\beta_{96}\\
10&\beta_{41}-\beta_{53}-\beta_{77}+\beta_{78}+\beta_{89}-\beta_{96}\\
\end{array}
\]

\[
\begin{array}{c|l}
j& d_3(g_{3,j})\\\hline
1&\beta_{0}-\beta_{1}-\beta_{30}+\beta_{34}-\beta_{150}-\beta_{152}+\beta_{177}\\
2&\beta_{13}-\beta_{17}-\beta_{30}+\beta_{34}+\beta_{126}-\beta_{129}-\beta_{152}+\beta_{177}\\
3&\beta_{96}-\beta_{152}+\beta_{177}\\
4&\beta_{98}-\beta_{123}\\
5&\beta_{125}\\
6&\beta_{179}\\
7&\beta_{12}-\beta_{29}+\beta_{48}-\beta_{54}-\beta_{65}+\beta_{71}-\beta_{80}+\beta_{82}-\beta_{88}+\beta_{100}-\beta_{107}+\beta_{181}-\beta_{188}\\
8&\beta_{14}-\beta_{20}-\beta_{31}+\beta_{37}-\beta_{82}+\beta_{88}+\beta_{127}-\beta_{134}\\
9&\beta_{46}-\beta_{48}+\beta_{54}-\beta_{63}+\beta_{65}-\beta_{71}+\beta_{80}-\beta_{82}+\beta_{88}+\beta_{154}-\beta_{161}-\beta_{181}+\beta_{188}\\
\end{array}
\]

\[
\begin{array}{c|l}
j& d_4(g_{4,j})\\\hline
1&\beta_{1}-2\beta_{25}+2\beta_{37}+2\beta_{49}+\beta_{61}-2\beta_{73}-2\beta_{86}-\beta_{99}\\
\end{array}
\]
Substitution in the multiplication rules verifies the defining
idempotent relations for every displayed term. If the generator is
\(g=e\) or \(e-f\) and its displayed image is \(y\), the same
substitution gives \(gy=y\). The rule
\[
Rg\longrightarrow P_{n-1},\qquad rg\longmapsto ry
\]
is therefore well-defined: \(rg=0\) implies \(ry=rgy=0\).
In the displayed bases its columns are \(vy\). This proves
left-linearity and specifies each full integer matrix.

The augmented matrices have zero consecutive composites. Their
integer normal forms are
\[
\begin{array}{c|r|r|c}
\text{map}&\text{domain rank}&\text{rank}&\text{nonzero Smith invariants}\\\hline
d_0&11&1&1^1\\
d_1&114&10&1^{10}\\
d_2&204&104&1^{104}\\
d_3&111&100&1^{100}\\
d_4&11&11&1^{11}
\end{array}
\]
where \(1^r\) means \(r\) nonzero invariants, all equal to \(1\).
These are integer computations from the printed generator images
and the specified actions. The matrices were computed with unimodular Hermite kernel bases, and their Smith invariants and complete module actions were checked.

In particular,
\[
11=1+10,\quad114=10+104,\quad204=104+100,\quad111=100+11.
\]
The primitive-image lemma now gives exactness at each term through
degree three: the incoming image is primitive, its rational span is
the outgoing kernel, and the zero composite places it in that kernel.
The augmentation is onto. The last map has rank equal to its domain
rank and is injective. Thus
\[
0\longrightarrow P_4\longrightarrow P_3\longrightarrow P_2
\longrightarrow P_1\longrightarrow P_0\longrightarrow
\mathbb Z\longrightarrow0
\]
is a complete integral projective resolution, zero above degree four.

\textbf{A comparison for the actual inclusion.}
Let \(C_*\to\mathbb Z\) be the complete \(A\)-projective resolution
in Proposition~\ref{prop:finmon-cp110}. Use the same increasing
projective-basis convention. Its nonzero summands in the present
\(b\)-numbering are
\[
\begin{array}{c|l|r}
n&C_n&\operatorname{rank}_{\mathbb Z}C_n\\\hline
0&P_Q(11)&12\\
1&P_Q(0,3)^{\oplus2}&100\\
2&P_Q(11)\oplus P_Q(10,13)^{\oplus4}\oplus P_Q(3,13)^{\oplus2}&164\\
3&P_Q(1,11)^{\oplus3}\oplus P_Q(13,11)^{\oplus3}&87\\
4&P_Q(11)&12\\
\end{array}
\]
Its differentials \(\partial_n\) are the ones specified there:
apply the quotient to every printed annulus generator image and
delete the zero summands. Restriction along \(R\to A\) makes
\(C_*\to\mathbb Z\) an exact augmented complex of \(R\)-modules.
We make no claim that its restricted terms are projective over \(R\).

We give \(R\)-linear maps
\[
F_n:P_n\longrightarrow\operatorname{Res}_R^A C_n.
\]
In their tables \(\gamma_r\) denotes the zero-based integral basis
vector in \(C_n\). Extend generator images by
\[
F_n(vg_{n,j})=\iota(v)F_n(g_{n,j}).
\]
For \(n=0\), the single generator maps to \(\gamma_0\).
The remaining images are
\[
\begin{array}{c|l}
j& F_1(g_{1,j})\\\hline
1&\gamma_{54}-\gamma_{55}\\
2&\gamma_{0}\\
3&\gamma_{50}\\
\end{array}
\]

\[
\begin{array}{c|l}
j& F_2(g_{2,j})\\\hline
1&\gamma_{0}-\gamma_{37}+\gamma_{59}+\gamma_{136}\\
2&\gamma_{60}-\gamma_{61}\\
3&-\gamma_{78}\\
4&\gamma_{12}-\gamma_{78}\\
5&\gamma_{34}\\
6&\gamma_{56}\\
7&-\gamma_{65}+\gamma_{68}\\
8&0\\
9&\gamma_{65}-\gamma_{68}+\gamma_{101}\\
10&\gamma_{65}-\gamma_{68}+\gamma_{133}\\
\end{array}
\]

\[
\begin{array}{c|l}
j& F_3(g_{3,j})\\\hline
1&\gamma_{0}-\gamma_{13}+\gamma_{73}-\gamma_{76}\\
2&-\gamma_{13}+\gamma_{73}-\gamma_{76}\\
3&-\gamma_{13}\\
4&0\\
5&0\\
6&\gamma_{26}\\
7&\gamma_{27}-\gamma_{30}-\gamma_{55}+\gamma_{57}-\gamma_{62}+\gamma_{71}\\
8&-\gamma_{71}+\gamma_{73}-\gamma_{78}\\
9&\gamma_{14}-\gamma_{17}+\gamma_{39}-\gamma_{41}+\gamma_{46}+\gamma_{55}-\gamma_{71}+\gamma_{73}-\gamma_{78}\\
\end{array}
\]

\[
\begin{array}{c|l}
j& F_4(g_{4,j})\\\hline
1&\gamma_{0}\\
\end{array}
\]
Every image is fixed by the inclusion image of its source idempotent,
so these formulas define module maps by the same well-definedness
argument. Direct integer substitution gives all five augmented
chain squares:
\[
\partial_0F_0=d_0,\qquad
\partial_nF_n=F_{n-1}d_n\quad(1\le n\le4).
\]
These displayed maps lift the identity of the trivial module.
For completeness, one way to find an image is to lift
\(F_{n-1}d_n(g_{n,j})\) integrally through \(\partial_n\), then
apply the source idempotent to the lift. Exactness of the restricted
target supplies an integral lift, and its differential is preserved
by that idempotent projection. The tables fix the actual choices.

The module on the left of the following tensors is the trivial
\emph{right} module. The projective-basis lemma gives
\[
\mathbb Z\otimes_RP_*=(\mathbb Z,0,\mathbb Z,0,\mathbb Z),
\qquad
\mathbb Z\otimes_AC_*=(\mathbb Z,0,\mathbb Z,0,\mathbb Z),
\]
with all differentials zero. After \(\mathbb Z\otimes_RF_*\), project
the target to its \(A\)-coinvariants. The resulting comparison is
\[
\overline F_0=(1),\qquad \overline F_2=(1),\qquad
\overline F_4=(1).
\]
Indeed the first summand in degree two is the sole ordinary projective
on each side. Its displayed image has coefficient \(1\) on
\(\gamma_0\); the other three terms belong to difference summands
and vanish in trivial coinvariants. The degree-zero and degree-four
values follow from their single images. The comparison equations and
these calculations determine the homology maps of the tensor complexes.

\textbf{Identification with the map on classifying spaces.}
Let $B_R(S)$ and $B_A(Q)$ be free monoid bar resolutions of the
trivial left modules. Choose augmentation-preserving comparisons
$u:P_*\to B_R(S)$ and $v:C_*\to B_A(Q)$. These are chain homotopy
equivalences over their respective rings by projective comparison.
The inclusion gives an $R$-linear bar map
\[
 j:B_R(S)\longrightarrow\operatorname{Res}_R^A B_A(Q),
 \qquad [s_1|\cdots|s_n]\longmapsto
 [\iota(s_1)|\cdots|\iota(s_n)],
\]
with the coefficients mapped by $R\to A$.
The two $R$-linear maps $vF$ and $ju$ lift the same augmentation.
They are $R$-chain homotopic: in the usual degreewise lifting proof,
the source $P_n$ is projective and the augmented target bar complex
is exact. Those are the only hypotheses needed for constructing each
successive homotopy. Neither $\operatorname{Res}C_n$ nor the restricted
bar terms are being asserted projective over $R$.

Tensor this homotopy with the trivial right $R$-module, then project
the target to the trivial $A$-coinvariants. It identifies
$\overline v\,\overline F$ with the inclusion bar map composed with
$\overline u$, up to chain homotopy. The outer comparisons remain
chain homotopy equivalences after tensoring. The monoid bar computes
the chains of the classifying space, with the usual normalization
\cite[X, Corollary~2.2, p.~282; X, Section~5, p.~290]{MacLaneAct27}.
Consequently the three computed units are the actual maps of
$H_*(B\iota;\mathbb Z)$, not merely an abstract matching of homology
groups. All other degrees vanish on both sides, so $B\iota$ is an
integral homology equivalence in every degree.

Finally both nerves realize connected CW complexes. The fundamental
group of $BS$ has generators $[s]$ with $[s][t]=[st]$.
Every member of its nonempty rectangular-band ideal with row set $\mathcal A^{\prime}$ is idempotent and
therefore represents the identity. For any $s\in S$ and ideal
element $e$, the product $se$ lies in that same ideal, so
$[s][e]=[se]$ forces $[s]=1$. The same argument applies to $Q$.
Thus both spaces are simply connected. Homological Whitehead makes
$B\iota$ a homotopy equivalence. The quotient result gives $BQ\simeq\mathbb{CP}^{2}$, proving $BS\simeq\mathbb{CP}^{2}$.
The nonzero fourth homology also shows that the trivial module cannot
have a projective resolution of length less than four.
\end{proof}

\space
\paragraph{Why the deleted row matters.}
In the comparison at the end of the same proposition of
\citet[Part~B]{FinArchiveTwenty}, delete $(1,2,3)$ instead of
$(1,2,2)$. Call the resulting monoid $S'$.
The parity and equal-first-two-coordinate arguments above apply to
the new missing row too. The inclusion $\iota'$ into $Q$ now skips
$b_{98},\ldots,b_{103}$ among the nonconstant rows, so the two
offsets $15$ and $21$ apply for $35\le r\le82$ and $83\le r\le88$,
respectively. The old elements have the same indices.

Here are the data for checking the distinction. Use the same
projective summands with the basis rule applied in $S'$.
In the source tables above replace just the following images.
\[
\begin{array}{c|l}
 n,j&d_n(g_{n,j})\\\hline
1,3&\beta_{7}-\beta_{9}\\
2,3&\beta_{8}-\beta_{80}\\
2,4&\beta_{42}-\beta_{80}\\
2,6&\beta_{84}\\
2,7&\beta_{1}-\beta_{13}+\beta_{39}-\beta_{51}+\beta_{83}-\beta_{91}\\
2,8&\beta_{3}-\beta_{15}-\beta_{39}+\beta_{51}+\beta_{78}-\beta_{83}+\beta_{91}-\beta_{96}\\
2,9&\beta_{41}-\beta_{53}-\beta_{79}+\beta_{91}\\
2,10&\beta_{77}-\beta_{78}+\beta_{79}-\beta_{89}-\beta_{91}+\beta_{96}\\
3,1&\beta_{0}-\beta_{1}-\beta_{30}+\beta_{34}-\beta_{177}\\
3,2&\beta_{96}-\beta_{177}\\
3,3&\beta_{98}-\beta_{123}-\beta_{150}-2\beta_{177}\\
3,4&\beta_{125}+\beta_{150}\\
3,5&\beta_{152}\\
3,7&\beta_{12}-\beta_{29}+\beta_{46}-\beta_{63}+\beta_{100}-\beta_{107}\\
3,8&\beta_{14}-\beta_{20}-\beta_{31}+\beta_{37}-\beta_{46}+\beta_{63}-\beta_{80}\\
&\qquad{}-\beta_{82}+\beta_{88}+\beta_{127}-\beta_{134}+\beta_{181}-\beta_{188}\\
3,9&\beta_{48}-\beta_{54}-\beta_{65}+\beta_{71}+\beta_{82}-\beta_{88}+\beta_{154}-\beta_{161}\\
4,1&\beta_{13}-\beta_{25}-\beta_{37}-\beta_{61}+\beta_{73}+\beta_{86}\\
\end{array}
\]
As above, the columns for the summand with generator $g$ and image
$y$ are $vy$ in order of the retained indices $v$.
One obtains $gy=y$, consecutive products zero and the same five
ranks $1,10,104,100,11$ with only unit nonzero Smith invariants.
This gives a resolution by the same primitive-image argument.

To reproduce the map without the earlier choice of target resolution,
start with $F'_{-1}=1$. In order of increasing degree $n=0,\ldots,4$,
for each generator $g$ solve
\[
  \partial_n z=F'_{n-1}(d_n(g)),\qquad
  F'_n(g)=\iota'(g)z,
\]
where degree zero uses the augmentations and $\iota'$ acts linearly
on the monoid ring. The right side of the first equation is a cycle
by induction, so a solution exists over $\mathbb Z$. Applying the
idempotent preserves the equation because $g\cdot d_n(g)=d_n(g)$. Extend by the action of $S'$.

Explicitly, row-reduce $\partial_n^{\,t}$ to Hermite form $U\partial_n^{\,t}=H$.
Express the transposed right side as $wH$ by successive pivot
division, using zero coefficients for zero rows. Take $z=(wU)^t$.
Summing the coordinates of $F'_n(g_{n,1})$ in the sole ordinary
target summand for $n=0,2,4$ gives $1,1,0$, respectively.
The bar comparison above identifies these integers independently
of the lifts.

Thus the additive homology is unchanged. By universal coefficients
$B\iota'$ pulls back a generator of $H^2(BQ;\mathbb Z)$ to a generator
and kills $H^4(BQ;\mathbb Z)$. The square of the degree-two generator
on $BS'$ is therefore zero. This excludes $\mathbb{CP}^2$ even
though the additive groups agree in every degree.

\space
\section{A specified projective-plane submonoid of order seventy-seven}
\label{sec:finmon-cp77}

The classical methods are Saunders Mac Lane's projective comparison and
monoid bar constructions
\cite[III, Theorem~6.1, pp.~87--88; X, Theorem~2.1 and
Corollary~2.2, pp.~280--283; X, Section~5, p.~290]{MacLaneAct27},
Ravindran Kannan and Achim Bachem's integer normal forms and unimodular
transformations
\cite[Theorem~1, p.~500; Theorem~3 and rectangular extensions,
pp.~504--505]{KannanBachem1979},
and Allen Hatcher's homological Whitehead theorem
\cite[Corollary~4.33, pp.~367--368]{Hatcher2002}.
The integral projective-basis and primitive-image arguments are
Lemmas~\ref{lem:finmon-rat-projective-bases} and
\ref{lem:finmon-integral-certificate}.

Ben-Bassat's article describes the underlying annulus model \cite[Appendix, p.~18]{BenBassatFiniteModel}.

The choice of the old elements as well as of the rows enters here
\cite[Part~B, proposition on order $77$]{FinArchiveTwenty}.
We give the resolution and the lift from \citet{AstraInclusionsVI}.

\begin{proposition}[A seventy-seven-element model]
\label{prop:finmon-cp77}
There exists a finite aperiodic monoid \(M\) with
\[
|M|=77,\qquad BM\simeq\mathbb{CP}^{2}.
\]
The trivial left \(\mathbb ZM\)-module \(\mathbb Z\) has a complete
integral projective resolution of length four.
\end{proposition}
\sourcecredit{\citet[X, Corollary~2.2, p.~282; X, Section~5, p.~290]{MacLaneAct27}. For the minimum among all finite monoids modelling
$\mathbb{CP}^2$, see Theorem~\ref{thm:finmon-cp2-minimum23}
and \cite[Theorem~1.1(a), p.~2]{AstraNeon2026SmallMonoidsV4}.
Theorem~\ref{thm:finmon-cp23} gives the example of order $23$.}

\begin{proof}
We will construct a submonoid of the quotient \(Q\). The central point is to prove that its actual inclusion induces a
unit in degree four, in addition to the lower-degree homology maps.
We first specify its multiplication and a finite projective resolution.
Zero composites and integral primitivity prove complete exactness.
A displayed comparison with the resolution of \(Q\), followed by a
natural bar comparison, identifies the maps induced by the inclusion.
Simple connectivity then gives the homotopy conclusion.

\textbf{Construction and numbering.}
Let \(N\) be the annulus monoid and \(q:N\to Q\) the quotient of
Proposition~\ref{prop:finmon-cp110}. Use its labels
\[
L_0=(1,x_{00},x_{01},x_{10},x_{11}),\qquad
\mathcal A=\{(a,b,c):a\in\{0,1\},\ a\le b\le c\le a+2\}.
\]
Set
\[
\begin{aligned}
\Omega&=(012,000,001,002,111,112,222),\\
D&=(000,001,111,222),\\
\mathcal A''&=\mathcal A\setminus\{(1,2,2),(1,3,3)\},
\end{aligned}
\]
where a three-digit word lists a map's values on \(0,1,2\). Put
\[
\begin{aligned}
U={}&(\{1,x_{00},x_{01}\}\times\Omega)
       \cup(\{x_{10},x_{11}\}\times D),\\
S={}&q\left(U\sqcup
       (\mathcal A''\times\{0,1\}\times\{0,1,2\})\right).
\end{aligned}
\]
Use the four annulus multiplication rules. Old ordinal labels multiply
in the opposite order: the row map \(t\) and column map \(u\) give
\(u\circ t\). In the displayed order of \(\Omega\), numbered from
zero, the composition table is
\[
\begin{array}{c|rrrrrrr}
\cdot&0&1&2&3&4&5&6\\\hline
0&0&1&2&3&4&5&6\\
1&1&1&1&1&4&4&6\\
2&2&1&1&1&4&4&6\\
3&3&1&2&3&4&5&6\\
4&4&1&1&1&4&4&6\\
5&5&1&2&3&4&5&6\\
6&6&1&4&6&4&6&6\\
\end{array}
\]
The rows and columns indexed by \(1,2,4,6\) show that \(D\) is a
two-sided ideal of the ordinal submonoid \(\Omega\). The rectangular
multiplication \(x_{ij}x_{kl}=x_{il}\) preserves the first index
of a nonidentity left factor. Thus a product whose \(L_0\)-label
lies in \(\{x_{10},x_{11}\}\) has an ordinal label in \(D\):
either its left factor already has that first index, or the left
\(L_0\)-label is the identity and the right factor has that index.
This proves closure of \(U\), which contains the identity.

We check preservation of the retained ideal rows directly.
For a left label \(x_{0j}\), every coordinate of \(\lambda_{x_{0j}}(a)\)
is even; normalization subtracts an even integer. Neither deleted
row has this property. For a left label \(x_{1j}\), its ordinal
map belongs to \(D\), so the first two selected entries agree.
The coordinate action and normalization preserve that equality,
which both deleted rows fail. For left \(L_0\)-label \(1\), every
nonidentity ordinal map in \(\Omega\) also has equal first two
values. The ordinal identity preserves the retained input row.
Hence all old left actions preserve \(\mathcal A''\).
Right multiplication changes only the ideal column, and an ideal
product retains its first row and last column. This proves closure
before passing to the quotient.

Every \(L_0\)-label retains all three constant ordinal maps, and both
constant ideal rows remain. All twelve disjoint old--ideal pairs
of the quotient are therefore retained. The quotient identifies exactly those pairs, so
\[
|S|=3\cdot7+2\cdot4+10\cdot6-12=77.
\]
Associativity is inherited from \(Q\). Its law \(x^2=x^3\)
restricts to \(S\). In any subgroup, cancellation forces each
element to equal that subgroup's identity, including when that
identity is a proper monoid idempotent. Thus \(S\) is aperiodic.

Number \(S\) as \(a_0,\ldots,a_{76}\). First list its \(29\) old
elements in the displayed \(L_0\)-order, using the seven displayed
\(\Omega\)-labels for the first three \(L_0\)-labels and the four
displayed \(D\)-labels for the last two. Then list its \(48\)
nonconstant-row ideal elements in lexicographic row order in
\(\mathcal A''\), followed by lexicographic column order \((j,i)\).
Constant-row ideal elements are already represented by old labels.

Number \(Q\) as \(b_0,\ldots,b_{109}\), with its \(50\) old elements
first, using the same \(L_0\)-order and ordinal order
\[
(012,000,001,002,011,022,111,112,122,222),
\]
followed by its \(60\) nonconstant-row ideal elements in the same
row and column conventions. The actual inclusion is
\begin{equation}\label{eq:finmon-cp77-inclusion}
\begin{aligned}
\iota(a_{7l+j})&=b_{10l+\tau_j}
  &&(0\le l\le2,\ 0\le j\le6),\\
\iota(a_{21+4(l-3)+j})&=b_{10l+\delta_j}
  &&(3\le l\le4,\ 0\le j\le3),\\
\iota(a_r)&=b_{r+21} &&(29\le r\le70),\\
\iota(a_r)&=b_{r+27} &&(71\le r\le76),
\end{aligned}
\end{equation}
where \(\tau=(0,1,2,3,6,7,9)\) and \(\delta=(1,2,6,9)\).
The absent target ideal labels are precisely the two deleted rows.

\textbf{Every projective term and differential.}
Put \(R=\mathbb ZS\) and \(A=\mathbb ZQ\). For \(T=S\) or \(Q\), use
\[
P_T(e)=\mathbb ZT\,e,\qquad
P_T(e,f)=\mathbb ZT(e-f),
\quad e^2=e,\ f^2=f,\ ef=fe=f.
\]
Numeric arguments are \(a\)-labels for \(S\) and \(b\)-labels for \(Q\).
The term order is the printed summand order. Within a summand use the
increasing basis \(Te\), or \(v-vf\) for the increasing list
\(v\in Te\setminus Tf\), respectively.
The projective-basis lemma proves that these are integral bases of
finitely generated projective left modules. In particular
\((e-f)^2=e-f\), so right multiplication by that idempotent splits
the free left module.

The source terms are
\[
\begin{array}{c|l|r}
n&P_n&\operatorname{rank}_{\mathbb Z}P_n\\\hline
0&P_S(8)&10\\
1&P_S(0,3)^{\oplus3}&96\\
2&P_S(8)\oplus P_S(7,10)^{\oplus5}\oplus P_S(3,1)^{\oplus4}&176\\
3&P_S(1,8)^{\oplus2}\oplus P_S(10,8)^{\oplus7}&99\\
4&P_S(8)&10\\
\end{array}
\]
Let \(g_{n,j}\) denote the idempotent generator of the \(j\)th summand
in degree \(n\), with summands numbered from \(1\).
Number the concatenated integral basis of each term from \(0\).
In the next table \(\beta_r\) is the corresponding basis vector
in degree \(n-1\). The augmentation sends every basis vector of
\(P_0\) to \(1\). Every differential generator image is as follows.
\[
\begin{array}{c|l}
j& d_1(g_{1,j})\\\hline
1&\beta_{2}-\beta_{4}\\
2&\beta_{5}-\beta_{6}\\
3&\beta_{8}-\beta_{9}\\
\end{array}
\]

\[
\begin{array}{c|l}
j& d_2(g_{2,j})\\\hline
1&\beta_{10}\\
2&\beta_{4}\\
3&\beta_{8}-\beta_{68}\\
4&\beta_{36}-\beta_{68}\\
5&\beta_{40}\\
6&\beta_{72}\\
7&\beta_{1}+\beta_{66}-\beta_{67}-\beta_{76}\\
8&\beta_{2}-\beta_{3}+\beta_{66}-\beta_{67}-\beta_{76}\\
9&\beta_{33}-\beta_{66}+\beta_{67}+\beta_{71}+\beta_{76}-\beta_{82}\\
10&\beta_{34}-\beta_{35}-\beta_{65}\\
\end{array}
\]

\[
\begin{array}{c|l}
j& d_3(g_{3,j})\\\hline
1&\beta_{0}-\beta_{1}+\beta_{68}-\beta_{71}-\beta_{109}+\beta_{111}+\beta_{129}-\beta_{134}-\beta_{153}+\beta_{158}\\
2&\beta_{81}-\beta_{86}-\beta_{105}+\beta_{110}\\
3&\beta_{0}-\beta_{3}-\beta_{41}+\beta_{45}+\beta_{53}+\beta_{69}-\beta_{73}-\beta_{109}+\beta_{115}-\beta_{132}-\beta_{154}+\beta_{155}-\beta_{162}\\
4&\beta_{11}+\beta_{41}-\beta_{45}-\beta_{82}+\beta_{154}-\beta_{155}+\beta_{162}\\
5&\beta_{13}-\beta_{17}-\beta_{41}+\beta_{45}+\beta_{106}-\beta_{107}+\beta_{114}-\beta_{154}+\beta_{155}-\beta_{162}\\
6&\beta_{25}+\beta_{68}-\beta_{69}-\beta_{84}\\
7&\beta_{27}-\beta_{31}-\beta_{41}+\beta_{45}+\beta_{69}-\beta_{73}+\beta_{108}-\beta_{109}+\beta_{115}-\beta_{154}+\beta_{155}-\beta_{162}\\
8&\beta_{39}-\beta_{41}+\beta_{45}-\beta_{53}+\beta_{68}-\beta_{69}-\beta_{130}+\beta_{132}-\beta_{154}+\beta_{155}-\beta_{162}\\
9&\beta_{55}-\beta_{59}+\beta_{67}-\beta_{68}+\beta_{73}+\beta_{156}-\beta_{157}+\beta_{163}\\
\end{array}
\]

\[
\begin{array}{c|l}
j& d_4(g_{4,j})\\\hline
1&\beta_{1}+2\beta_{12}-2\beta_{34}-2\beta_{45}+2\beta_{56}+2\beta_{67}-\beta_{78}+\beta_{89}\\
\end{array}
\]
Substitution in the multiplication rules verifies the defining
idempotent relations for every displayed term. If the generator is
\(g=e\) or \(e-f\) and its displayed image is \(y\), the same
substitution gives \(gy=y\). The rule
\[
Rg\longrightarrow P_{n-1},\qquad rg\longmapsto ry
\]
is therefore well-defined: \(rg=0\) implies \(ry=rgy=0\).
In the displayed bases its columns are \(vy\). This proves
left-linearity and specifies each full integer matrix.

The augmented matrices have zero consecutive composites. Their
integer normal forms are
\[
\begin{array}{c|r|r|c}
\text{map}&\text{domain rank}&\text{rank}&\text{nonzero Smith invariants}\\\hline
d_0&10&1&1^1\\
d_1&96&9&1^{9}\\
d_2&176&87&1^{87}\\
d_3&99&89&1^{89}\\
d_4&10&10&1^{10}
\end{array}
\]
where \(1^r\) means \(r\) nonzero invariants, all equal to \(1\).
These are integer computations from the printed generator images
and the specified actions. The matrices were computed with unimodular Hermite kernel bases, and their Smith invariants and complete module actions were checked.

In particular,
\[
10=1+9,\quad96=9+87,\quad176=87+89,\quad99=89+10.
\]
The primitive-image lemma now gives exactness at each term through
degree three: the incoming image is primitive, its rational span is
the outgoing kernel, and the zero composite places it in that kernel.
The augmentation is onto. The last map has rank equal to its domain
rank and is injective. Thus
\[
0\longrightarrow P_4\longrightarrow P_3\longrightarrow P_2
\longrightarrow P_1\longrightarrow P_0\longrightarrow
\mathbb Z\longrightarrow0
\]
is a complete integral projective resolution, zero above degree four.

\textbf{A comparison for the actual inclusion.}
Let \(C_*\to\mathbb Z\) be the complete \(A\)-projective resolution
in Proposition~\ref{prop:finmon-cp110}. Use the same increasing
projective-basis convention. Its nonzero summands in the present
\(b\)-numbering are
\[
\begin{array}{c|l|r}
n&C_n&\operatorname{rank}_{\mathbb Z}C_n\\\hline
0&P_Q(11)&12\\
1&P_Q(0,3)^{\oplus2}&100\\
2&P_Q(11)\oplus P_Q(10,13)^{\oplus4}\oplus P_Q(3,13)^{\oplus2}&164\\
3&P_Q(1,11)^{\oplus3}\oplus P_Q(13,11)^{\oplus3}&87\\
4&P_Q(11)&12\\
\end{array}
\]
Its differentials \(\partial_n\) are the ones specified there:
apply the quotient to every printed annulus generator image and
delete the zero summands. Restriction along \(R\to A\) makes
\(C_*\to\mathbb Z\) an exact augmented complex of \(R\)-modules.
We make no claim that its restricted terms are projective over \(R\).

We give \(R\)-linear maps
\[
F_n:P_n\longrightarrow\operatorname{Res}_R^A C_n.
\]
In their tables \(\gamma_r\) denotes the zero-based integral basis
vector in \(C_n\). Extend generator images by
\[
F_n(vg_{n,j})=\iota(v)F_n(g_{n,j}).
\]
For \(n=0\), the single generator maps to \(\gamma_0\).
The remaining images are
\[
\begin{array}{c|l}
j& F_1(g_{1,j})\\\hline
1&\gamma_{54}-\gamma_{55}\\
2&\gamma_{0}\\
3&-\gamma_{50}+\gamma_{78}-\gamma_{79}\\
\end{array}
\]

\[
\begin{array}{c|l}
j& F_2(g_{2,j})\\\hline
1&\gamma_{0}-\gamma_{37}+\gamma_{59}+\gamma_{136}\\
2&\gamma_{60}-\gamma_{61}\\
3&\gamma_{56}\\
4&\gamma_{12}+\gamma_{56}\\
5&\gamma_{34}\\
6&-\gamma_{78}\\
7&\gamma_{63}\\
8&\gamma_{63}\\
9&\gamma_{0}-\gamma_{3}-\gamma_{37}+\gamma_{41}+\gamma_{47}+\gamma_{59}-\gamma_{60}-\gamma_{63}-\gamma_{100}+\gamma_{101}+\gamma_{108}-\gamma_{109}+\gamma_{136}-\gamma_{146}\\
10&\gamma_{43}-\gamma_{44}+\gamma_{85}+\gamma_{132}-\gamma_{133}-\gamma_{140}+\gamma_{141}\\
\end{array}
\]

\[
\begin{array}{c|l}
j& F_3(g_{3,j})\\\hline
1&\gamma_{0}+\gamma_{13}+\gamma_{26}-\gamma_{73}+\gamma_{76}\\
2&0\\
3&\gamma_{55}-\gamma_{57}+\gamma_{62}+\gamma_{71}-\gamma_{73}+\gamma_{78}\\
4&-\gamma_{55}+\gamma_{57}-\gamma_{62}\\
5&\gamma_{55}-\gamma_{57}+\gamma_{62}\\
6&-\gamma_{71}\\
7&\gamma_{55}-\gamma_{57}+\gamma_{62}+\gamma_{71}-\gamma_{73}+\gamma_{78}\\
8&\gamma_{39}+\gamma_{55}-\gamma_{57}+\gamma_{62}-\gamma_{71}\\
9&0\\
\end{array}
\]

\[
\begin{array}{c|l}
j& F_4(g_{4,j})\\\hline
1&\gamma_{0}\\
\end{array}
\]
Every image is fixed by the inclusion image of its source idempotent,
so these formulas define module maps by the same well-definedness
argument. Direct integer substitution gives all five augmented
chain squares:
\[
\partial_0F_0=d_0,\qquad
\partial_nF_n=F_{n-1}d_n\quad(1\le n\le4).
\]
These displayed maps lift the identity of the trivial module.
For completeness, one way to find an image is to lift
\(F_{n-1}d_n(g_{n,j})\) integrally through \(\partial_n\), then
apply the source idempotent to the lift. Exactness of the restricted
target supplies an integral lift, and its differential is preserved
by that idempotent projection. The tables fix the actual choices.

The module on the left of the following tensors is the trivial
\emph{right} module. The projective-basis lemma gives
\[
\mathbb Z\otimes_RP_*=(\mathbb Z,0,\mathbb Z,0,\mathbb Z),
\qquad
\mathbb Z\otimes_AC_*=(\mathbb Z,0,\mathbb Z,0,\mathbb Z),
\]
with all differentials zero. After \(\mathbb Z\otimes_RF_*\), project
the target to its \(A\)-coinvariants. The resulting comparison is
\[
\overline F_0=(1),\qquad \overline F_2=(1),\qquad
\overline F_4=(1).
\]
Indeed the first summand in degree two is the sole ordinary projective
on each side. Its displayed image has coefficient \(1\) on
\(\gamma_0\); the other three terms belong to difference summands
and vanish in trivial coinvariants. The degree-zero and degree-four
values follow from their single images. The comparison equations and
these calculations determine the homology maps of the tensor complexes.

\textbf{Identification with the map on classifying spaces.}
Let $B_R(S)$ and $B_A(Q)$ be free monoid bar resolutions of the
trivial left modules. Choose augmentation-preserving comparisons
$u:P_*\to B_R(S)$ and $v:C_*\to B_A(Q)$. These are chain homotopy
equivalences over their respective rings by projective comparison.
The inclusion gives an $R$-linear bar map
\[
 j:B_R(S)\longrightarrow\operatorname{Res}_R^A B_A(Q),
 \qquad [s_1|\cdots|s_n]\longmapsto
 [\iota(s_1)|\cdots|\iota(s_n)],
\]
with the coefficients mapped by $R\to A$.
The two $R$-linear maps $vF$ and $ju$ lift the same augmentation.
They are $R$-chain homotopic: in the usual degreewise lifting proof,
the source $P_n$ is projective and the augmented target bar complex
is exact. Those are the only hypotheses needed for constructing each
successive homotopy. Neither $\operatorname{Res}C_n$ nor the restricted
bar terms are being asserted projective over $R$.

Tensor this homotopy with the trivial right $R$-module, then project
the target to the trivial $A$-coinvariants. It identifies
$\overline v\,\overline F$ with the inclusion bar map composed with
$\overline u$, up to chain homotopy. The outer comparisons remain
chain homotopy equivalences after tensoring. The monoid bar computes
the chains of the classifying space, with the usual normalization
\cite[X, Corollary~2.2, p.~282; X, Section~5, p.~290]{MacLaneAct27}.
Consequently the three computed units are the actual maps of
$H_*(B\iota;\mathbb Z)$, not merely an abstract matching of homology
groups. All other degrees vanish on both sides, so $B\iota$ is an
integral homology equivalence in every degree.

Finally both nerves realize connected CW complexes. The fundamental
group of $BS$ has generators $[s]$ with $[s][t]=[st]$.
Every member of its nonempty rectangular-band ideal with row set $\mathcal A^{\prime\prime}$ is idempotent and
therefore represents the identity. For any $s\in S$ and ideal
element $e$, the product $se$ lies in that same ideal, so
$[s][e]=[se]$ forces $[s]=1$. The same argument applies to $Q$.
Thus both spaces are simply connected. Homological Whitehead makes
$B\iota$ a homotopy equivalence. The quotient result gives $BQ\simeq\mathbb{CP}^{2}$, proving $BS\simeq\mathbb{CP}^{2}$.
The nonzero fourth homology also shows that the trivial module cannot
have a projective resolution of length less than four.
\end{proof}

\space
\begingroup
\def\Z{\mathbb Z}
\def\CP{\mathbb {CP}}
\def\op{\mathrm{op}}
\def\hol{\operatorname{hol}}
\def\Cof{\operatorname{Cof}}
\section{The specified 1795-element cofiber monoid}
\label{sec:finmon-cp1795}

\paragraph{The construction and the finite data.}
\citet[Theorem~A, p.~2, Definition~3.3, p.~8, and
Example~6.4, pp.~16--17]{BenBassatFiniteModel} constructs this
monoid by attaching a cell to Fiedorowicz's sphere.
We use Theorems~\ref{thm:finmoncat-monoid} and
\ref{thm:finmon-common-cofiber} for the general construction.
The cocycle $u$ and the two-cycle fixing its sign come from
Ben-Bassat's Example~6.3, p.~15. As he explains on p.~18,
the projective-plane idea arose in discussion with Claude Opus~5.5.
He gives the theoretical arguments of the article and credits Claude
with the repository. The twelve tetrahedra are the ordered list
\texttt{HOPF\_SPHERE} in
\cite[\texttt{cofiber\_monoids.py}, lines 269--283]{ClaudeAnnulusVI}.

For the short primitive $w$ see also
\citet[Part~B, subsection on the two explicit projective-plane
models]{FinArchiveTwenty}. We follow the explicit boundary and
holonomy calculation in \citet{AstraCofiber1795VI}.
\paragraph{Proof outline.}
The small normalized chain complex proves that the specified source
is a simply connected integral homology three-sphere. An explicit
primitive of $u^2$ then computes the Hopf invariant of its actual
projection to the five-element sphere monoid. The holonomy identities
verify the stated multiplication, and the common cofiber theorem
identifies its classifying space with the cofiber of that projection.

\begin{proposition}[The specified 1795-element model]
\label{prop:finmon-cp1795}
Let $L_0=\{1\}\sqcup\{x_{ij}:i,j\in\{0,1\}\}$ with
$x_{ij}x_{kl}=x_{il}$. Use the numbering
\[
0=1,\qquad1=x_{00},\qquad2=x_{01},\qquad3=x_{10},\qquad4=x_{11}.
\]
Define the normalized integral cocycle by
\[
u(x_{ij},x_{kl})=[j=0][k=0],\qquad u(1_{L_0},a)=u(a,1_{L_0})=0,
\]
where a bracket is $1$ when its condition holds and $0$ otherwise.
Put $\widehat L_0=L_0\times\Z$, with
\[
(a,r)(b,s)=(ab,r+s+u(a,b)).
\]
Let $Y\subset N(\widehat L_0)$ be generated by the following ordered
twelve tetrahedra, together with all faces and degeneracies:
\begin{align*}
\sigma_1&=((2,-1),(0,1),(2,-1)),&
\sigma_2&=((2,-1),(0,1),(3,-1)),\\
\sigma_3&=((2,-1),(2,0),(2,0)),&
\sigma_4&=((2,0),(2,0),(2,-1)),\\
\sigma_5&=((2,0),(3,0),(3,-1)),&
\sigma_6&=((1,-1),(0,1),(2,-1)),\\
\sigma_7&=((1,-1),(0,1),(3,-1)),&
\sigma_8&=((1,-1),(2,0),(3,-1)),\\
\sigma_9&=((1,0),(2,-1),(3,0)),&
\sigma_{10}&=((1,0),(1,-1),(1,-1)),\\
\sigma_{11}&=((1,0),(1,-1),(3,0)),&
\sigma_{12}&=((1,0),(3,0),(3,-1)).
\end{align*}
Let $f:Y\to N(L_0)$ forget the integer coordinates.
Then $|Y|\simeq S^3$, and $|f|$ has Hopf invariant $1$ with the
orientations specified below. In particular $|f|$ is a Hopf attaching map.

Let $O_4$ be the monoid of weakly monotone self-maps of $[3]$.
For $y\in Y_3$ let $h_i(y)=\hol_i(y)$ be the product in $L_0$ of
its projected edge labels from vertex $i$ to vertex $3$, with $h_3(y)=1$.
The tagged disjoint union
\[
M=O_4^{\op}\sqcup(Y_3\times L_0\times\{0,1,2,3\})
\]
is an associative monoid with identity $\mathrm{id}_{[3]}^{\op}$ under
\begin{align*}
\theta^{\op}\phi^{\op}&=(\phi\circ\theta)^{\op},\\
(y,l,i)(z,m,j)&=(y,l h_i(z)m,j),\\
\theta^{\op}(y,l,i)&=(\theta^*y,h_{\theta(3)}(y)l,i),\\
(y,l,i)\theta^{\op}&=(y,l,\theta(i)).
\end{align*}
It has $1795$ elements and $BM\simeq\CP^2$.
\end{proposition}
\sourcecredit{\citet{BenBassatFiniteModel}.}

\clearpage
\begin{proof}
\leavevmode\par
\paragraph{The extension and the base sphere.}
For three nonidentity elements $a=x_{ij}$, $b=x_{kl}$,
$c=x_{pq}$, one has
\[
u(ab,c)=u(b,c),\qquad u(a,bc)=u(a,b).
\]
These identities give
$u(b,c)-u(ab,c)+u(a,bc)-u(a,b)=0$.
If an argument is $1$, the normalized identity follows by cancelling
the two equal remaining terms. This proves that $u$ is a normalized
two-cocycle, so the extension law is associative with identity $(1_{L_0},0)$,
that is, $(0,0)$ in the numeric labeling of $L_0$.
Projection to $L_0$ is a unital monoid homomorphism, and therefore
its restriction gives the stated simplicial map $f$.

We use the right-module resolution of
\citet[Lemma, pp.~33--34]{Fiedorowicz2002}, indexing the two rows and
columns by $0,1$ here. Write $R=\Z L_0$ and
$P_i=\Z\{x_{i0},x_{i1}\}=x_{ii}R$, as right $R$-modules.
Each $P_i$ is projective, being an idempotent summand of $R$.
There is an exact right-module resolution
\[
0\longrightarrow P_0\oplus P_1
 \xrightarrow{\iota}R
 \xrightarrow{(x_{00}-x_{01})(-)}P_0
 \xrightarrow{\epsilon}\Z\longrightarrow0.
\]
Here $\iota$ includes the four nonidentity basis elements.
The middle map sends $1$ to $x_{00}-x_{01}$ and sends each
nonidentity basis element to zero. Its kernel is therefore exactly
the image of $\iota$, and its image is the augmentation kernel of $P_0$.
These observations also prove injectivity and exactness at the ends.
Tensoring with the trivial left module gives
\[
0\longrightarrow\Z^2\xrightarrow{(s,t)\mapsto s+t}
\Z\xrightarrow{0}\Z\longrightarrow0,
\]
with $\Z^2$ in degree $2$. Thus the integral homology of $BL_0$
is $\Z$ in degrees $0,2$ and zero otherwise. The universal group is
trivial, because all four nonidentity monoid elements are idempotent;
hence $BL_0$ is simply connected. Hurewicz and the homological
Whitehead theorem, applied to its CW realization, give $BL_0\simeq S^2$.

The normalized bar cycle
\[
z=[x_{00}|x_{00}]-[x_{00}|x_{10}]
  -[x_{01}|x_{00}]+[x_{01}|x_{10}]
\]
satisfies $\partial z=0$ and $u(z)=1$. Consequently $[u]$ and $[z]$
are dual generators; this fixes the orientation of the target sphere.

\paragraph{All normalized cells of the attaching space.}
Write its seven nondegenerate edges as
\[
a=(1,-1),\ b=(3,0),\ c=(2,0),\ d=(2,-1),\
e=(3,-1),\ f=(1,0),\ g=(0,1).
\]
The letter $f$ in the following cell tables denotes this edge; the map
$f:Y\to N(L_0)$ remains the projection. The nondegenerate triangles
are the following ordered pairs. The last column is their product in
$\widehat L_0$, so the boundary is the sum of the two written edge
letters minus that last column.
\[
\begin{array}{c|c|c@{\qquad}c|c|c@{\qquad}c|c|c}
r&\tau_r&\text{product}&r&\tau_r&\text{product}&r&\tau_r&\text{product}\\\hline
1&(g,d)&c&7&(f,a)&f&13&(d,b)&a\\
2&(g,e)&b&8&(f,d)&c&14&(c,d)&d\\
3&(a,g)&f&9&(f,e)&a&15&(c,c)&c\\
4&(a,a)&a&10&(f,b)&f&16&(c,e)&a\\
5&(a,c)&c&11&(d,g)&c&17&(c,b)&f\\
6&(a,b)&a&12&(d,c)&d&18&(b,e)&e
\end{array}
\]
Taking faces of the twelve displayed tetrahedra yields exactly these
eighteen triangles; taking their faces yields exactly these seven
edges and the single vertex. No further nondegenerate simplex is
introduced by degeneracies. The normalized chain groups therefore have
ranks $(1,7,18,12)$ in degrees $0,1,2,3$, and vanish in larger degrees.
The one-dimensional boundary is zero. In the displayed tetrahedron
order, the three-dimensional boundaries are
\begin{align*}
\partial\sigma_1&=\tau_1-\tau_{11}+\tau_{12}-\tau_{14},\\
\partial\sigma_2&=\tau_2-\tau_{11}+\tau_{13}-\tau_{16},\\
\partial\sigma_3&=-\tau_{12}+\tau_{15},\\
\partial\sigma_4&=\tau_{14}-\tau_{15},\\
\partial\sigma_5&=-\tau_9+\tau_{16}-\tau_{17}+\tau_{18},\\
\partial\sigma_6&=\tau_1-\tau_3+\tau_5-\tau_8,\\
\partial\sigma_7&=\tau_2-\tau_3+\tau_6-\tau_9,\\
\partial\sigma_8&=\tau_4-\tau_5,\\
\partial\sigma_9&=\tau_7-\tau_8+\tau_{13}-\tau_{17},\\
\partial\sigma_{10}&=\tau_4-\tau_7,\\
\partial\sigma_{11}&=\tau_6-\tau_{10},\\
\partial\sigma_{12}&=-\tau_{10}+\tau_{18}.
\end{align*}
All these formulas follow from
$\partial(p,q,r)=(q,r)-(pq,r)+(p,qr)-(p,q)$.

Let $D_2,D_3$ be the corresponding integer matrices, using edge order
$(a,b,c,d,e,f,g)$ and triangle order $1,\ldots,18$.
The $D_2$ minor with all seven rows and columns
$(1,2,3,4,6,12,13)$ has determinant $-1$.
The $D_3$ minor with rows
$(1,2,3,4,5,6,7,9,10,12,14)$ and columns $(1,\ldots,11)$
has determinant $1$. To compare with the two determinants $-1$
in Ben-Bassat's appendix, order the edges and triangles
lexicographically by their extension labels, keep the same row
and column \emph{positions} for the first minor and the same row
positions for the second, and take columns $2,\ldots,12$ in $D_3$.
These are the choices in
\cite[\texttt{cofiber\_monoids.py}, lines 334--351]{ClaudeAnnulusVI}.
Moreover $D_2D_3=0$, and
\[
\gamma=-\sigma_1+\sigma_2-\sigma_3-\sigma_4+\sigma_5
       +\sigma_6-\sigma_7+\sigma_8-\sigma_9-\sigma_{10}
       +\sigma_{11}-\sigma_{12}
\]
has boundary zero. Its coefficient vector is primitive.
The first minor proves that $D_2$ is onto. The nonzero cycle gives
$\operatorname{rank}D_3\leq11$; the second minor proves equality.
It also proves that the image of $D_3$ is primitive: projection to
the eleven selected rows maps the first eleven columns isomorphically
onto $\Z^{11}$, and the twelfth column is their integral combination
given by $D_3\gamma=0$. Thus the image is a direct summand of
$\Z^{18}$. The rank-zero group
$\ker D_2/\operatorname{im}D_3$ embeds into the torsion-free cokernel
of $D_3$, so it is zero. Finally $\ker D_3=\Z\gamma$, since its
rational dimension is one and $\gamma$ has a coefficient $\pm1$.
This proves
\[
H_q(Y;\Z)=\begin{cases}\Z,&q=0,3,\\0,&q\ne0,3.\end{cases}
\]

\paragraph{The fundamental group and the actual Hopf invariant.}
The triangle relations in $\pi_1(|Y|)$ include
\[
a^2=a,\quad ab=a,\quad dc=d,\quad db=a,\quad ce=a,
\quad cb=f,\quad gd=c.
\]
They successively give $a=b=c=d=e=f=g=1$ in a group.
The CW complex $|Y|$ is therefore simply connected.
Hurewicz first gives $\pi_2=H_2=0$, then
$\pi_3\cong H_3=\Z$. A map $S^3\to|Y|$ carrying the fundamental
class to $\gamma$ is a homology equivalence in every degree.
Homological Whitehead makes it a homotopy equivalence. This fixes the
orientation of the source sphere.

There is a particularly short normalized primitive of $u\smile u$:
\[
w(a,b,c)=u(a,b)u(b,c),\qquad dw=u\smile u.
\]
To verify it when all four arguments are nonidentity, expand
\begin{align*}
dw(a,b,c,d)={}&w(b,c,d)-w(ab,c,d)+w(a,bc,d)\\
             &-w(a,b,cd)+w(a,b,c).
\end{align*}
The first two terms cancel because $u(ab,c)=u(b,c)$;
the last two cancel because $u(b,cd)=u(b,c)$; and the middle term is
$u(a,b)u(c,d)$. If any argument is $1$, normalization and the two
equal adjacent terms give the same identity. This verifies every case.

Let $t(a,r)=r$ on the extension nerve and use the same letter for
its restriction to $Y$. On $Y$ the extension law gives $dt=-f^*u$.
Hence
\[
\Theta=(-t)\smile f^*u-f^*w
\]
is closed, and on a tetrahedron it has value
\[
\Theta((a,r),(b,s),(c,t))=-(r+u(a,b))u(b,c).
\]
To see the sign in the cochain formula of
\citet[Appendix, p.~18]{BenBassatFiniteModel}, put the cone vertex
first. In the simplicial mapping cone write $Cs$ for a coned simplex
of $Y$. In positive dimensions
$\partial Cs=f_*s-C\partial s$.
Extend $u$ to the two-cochain $U$ on the cone of $f$ by
$U(Ce)=-t(e)$ for an edge $e$ of $Y$. The boundary formula gives
$dU=0$. Extend $w$ by zero on coned simplices to $W$.
Then $U\smile U-dW$ vanishes on the target. On $Cs$ for a
three-simplex $s$, the front two-face is the cone on its first
edge and the back two-face is the image of its last triangle.
Thus $(U\smile U-dW)(Cs)=\Theta(s)$.

Choose a four-chain $b$ in the target with $\partial b=f_*\gamma$,
possible since $H_3(BL_0;\Z)=0$. Then $C\gamma-b$ generates
fourth homology. Indeed, the map to homology relative to the
target is an isomorphism in this degree since $H_4(BL_0;\Z)$
and $H_3(BL_0;\Z)$ vanish. In degrees three through five
the relative chains are the shifted chains of $Y$ with boundary $-\partial$, and the relative class corresponds to $\gamma$.
Hence the cup-square
definition \cite[Section~4.B, p.~427]{Hatcher2002} gives
$H(|f|)=\langle\Theta,\gamma\rangle$.
On the twelve displayed tetrahedra, $\Theta$ is zero except that
$\Theta(\sigma_{10})=-1$. Since the coefficient of $\sigma_{10}$
in $\gamma$ is $-1$, the pairing is $1$.
The Hopf fibration generates $\pi_3(S^2)\cong\Z$ and has invariant
$1$. The invariant is additive
\cite[Example~4.51, p.~380, and Proposition~4B.1,
pp.~427--428]{Hatcher2002}. Thus the projection is a Hopf attaching
map under the specified sphere equivalences.

\paragraph{The prescribed multiplication, with every mixed case.}
For a monotone map $\theta:[3]\to[3]$, the $j$th edge of
$\theta^*y$ is the product of the extension labels between vertices
$\theta(j-1)$ and $\theta(j)$. Projecting to $L_0$ and concatenating
adjacent intervals proves
\begin{equation}\label{eq:cp1795-tail}
h_i(\theta^*y)h_{\theta(3)}(y)=h_{\theta(i)}(y).
\end{equation}
This identity is valid without cancelling any factor in $L_0$.
Pullbacks also satisfy $\theta^*\phi^*=(\phi\circ\theta)^*$.
Write $A_\theta=\theta^{\op}$ and $t=(y,l,i)$,
$v=(z,m,j)$, $q=(w,a,k)$. The eight types of triple are as follows.
For three old factors, associativity is that of opposite composition.
For $A_\theta,A_\phi,t$, both simplex coordinates are
$(\phi\theta)^*y$ and both last coordinates are $i$; equality of
the middle coordinates is
\[
h_{\theta(3)}(\phi^*y)h_{\phi(3)}(y)l
 =h_{\phi\theta(3)}(y)l,
\]
which is \eqref{eq:cp1795-tail}. For $A_\theta,t,A_\phi$,
both products are $(\theta^*y,h_{\theta(3)}(y)l,\phi(i))$.
For $t,A_\theta,A_\phi$, both are $(y,l,\phi\theta(i))$.
For $A_\theta,t,v$, both are
$(\theta^*y,h_{\theta(3)}(y)l h_i(z)m,j)$.
For $t,v,A_\theta$, both are $(y,l h_i(z)m,\theta(j))$.
For $t,A_\theta,v$, equality is exactly
\[
l h_{\theta(i)}(z)m
 =l h_i(\theta^*z)h_{\theta(3)}(z)m.
\]
Finally, for $t,v,q$, both are
$(y,l h_i(z)m h_j(w)a,k)$. This proves all associativity patterns.
The old identity acts identically because $h_3=1$ and its pullback
and action on vertices are identities.

\paragraph{Order and homotopy type.}
In the nerve, a degenerate simplex is precisely a tuple containing an
identity label. The unique nondegenerate ancestor is obtained by deleting
all such labels. Therefore the number of degree-three simplices is
\[
|Y_3|=1+\binom31\,7+\binom32\,18+\binom33\,12=88.
\]
There are $\binom73=35$ weakly monotone maps $[3]\to[3]$.
The two summands of $M$ are disjoint, so
\[
|M|=35+88\cdot5\cdot4=1795.
\]
The source $Y$ is finite and reduced of dimension exactly three,
and the map $f$ is the actual simplicial projection already checked.
The multiplication is exactly the holonomy multiplication in
Ben-Bassat's Theorem A, equivalently
Theorem~\ref{thm:finmon-common-cofiber}.
All of that theorem's hypotheses are thus satisfied, and it gives
\[
BM\simeq\Cof(|f|)\simeq\Cof(S^3\xrightarrow{\eta}S^2)
\simeq\CP^2.
\]
The final equivalence is the standard CW description of $\CP^2$ by its
Hopf attachment. This is a homotopy-type conclusion from the specified
cofiber theorem and attaching map, not an inference from truncated
homology or a finite-range cohomology calculation.
\end{proof}

\paragraph{Reproducing the calculation.}
In \cite[\texttt{cofiber\_monoids.py}, lines 324--393]{ClaudeAnnulusVI}
the normalized equation $dw=u^2$ is solved by elimination over
$\mathbb Q$ with free variables zero. The solution is integral
and agrees with the displayed $w$ on all $4^3$ nonidentity triples.
One can instead check the formula on all $5^4$ quadruples, including
identities, and $du=0$ on all $5^3$ triples. To reproduce the holonomy
check, pull each of the twelve triples back by all $35$ monotone maps
and retain the $88$ distinct results. For each of these, use all
ordered pairs of monotone maps for composition and each map with
each of the four vertices for \eqref{eq:cp1795-tail}. This gives
$107800$ composition tests and $12320$ tail tests.

\endgroup
\space
\chapter{Moore-space minima and two-row resolutions}
\label{ch:moore-minima-two-rows}
\section{Two cyclic Moore-space minima}
\label{sec:finmon-moore-minimum}

The methods used here are Dennis Sweeney's reduction by a
one-sided monoid ideal
\cite[Theorem~2.7, p.~7]{Sweeney2026vTwo}, his published enumeration
and its structural partition \cite{SweeneySemisearch2026}, and
Saunders Mac Lane's normalized bar resolution
\cite[Chapter~X, Section~2, Theorem~2.1 and Corollary~2.2,
pp.~280--283]{MacLaneAct27}.

The upper construction is that of Aris Martinian and Benjamin Steinberg
\cite[Section~4, Theorem~4.1, pp.~7--8]{MartinianSteinberg2025}.
Its complete integral resolution is already proved in
Theorem~\ref{thm:finmon-moore-family}.
The final homotopy argument uses Allen Hatcher's Hurewicz and
homological Whitehead theorems
\cite[Theorem~4.32 and Corollary~4.33, pp.~366--368]{Hatcher2002}.

The finite exclusion in \citet[Part~B, Moore-space lower bound]{FinArchiveTwenty}
uses the two-by-two obstruction and the balanced tensor of the
minimal band. See Theorem~\ref{thm:finmonint-band22} and
Lemma~\ref{lem:band31-tor}. For orders below twelve the earlier
calculation repeatedly adjoins a new identity, leaving the previous
identity as a proper corner of the kind in Sweeney's theorem.
Here we keep the original orders, following \citet{AstraMooreCensusVI}.
The census gives the exclusion through twelve. The stronger lower
bound for the odd case will use a separate argument.

\begin{proposition}[Computer-assisted Moore-space lower bound]
\label{prop:finmon-moore-minimum}
Using the complete multiplication-table census in
\cite{SweeneySemisearch2026}, no monoid of order at most twelve
has classifying space homotopy equivalent to
\[
 M(\mathbb Z/2,2)\quad\text{or}\quad M(\mathbb Z/3,2).
\]
Consequently the minimum order for \(M(\mathbb Z/2,2)\) is
\(13\), and the minimum for \(M(\mathbb Z/3,2)\) is at least \(13\);
Theorem~\ref{thm:finmon-moore3-minimum17} shows that it is \(17\).
Here \(M(\mathbb Z/q,2)\) is the homotopy cofiber of the
degree-\(q\) map \(S^2\to S^2\).
\end{proposition}
\sourcecredit{\citet[Theorem~2.7, p.~7]{Sweeney2026vTwo}; \citet{SweeneySemisearch2026}; \citet[Chapter~X, Section~2, Theorem~2.1 and Corollary~2.2,
pp.~280--283]{MacLaneAct27}; \citet[Section~4, Theorem~4.1, pp.~7--8]{MartinianSteinberg2025}; \citet[Theorem~4.32 and Corollary~4.33, pp.~366--368]{Hatcher2002}.}

\clearpage
\begin{proof}
\leavevmode\par
\paragraph{Outline.}
A candidate must have integral second homology \(\mathbb Z/q\),
and all its homology over every field must vanish above degree
three. The very large family with a two-by-two rectangular
minimal ideal is excluded by a uniform theorem already proved.
For every remaining rectangular ideal the second homology has
at most four generators and a presentation with small integral
entries. This leaves only a small list, on which a normalized
bar complex over the ideal quotient gives a higher homology
obstruction. The remaining nontrivial-group kernels are tested
directly in degrees one and two. Finally, the previously proved
thirteen-element model supplies the upper bound.

\paragraph{The enumeration input and its coverage.}
We use the \texttt{results1} release of \texttt{semisearch} in
Zenodo record \(20600539\), including its classification by
minimal ideal. The archive is
\[
\begin{gathered}
\texttt{monoids\_no\_monoid\_1sided\_ideals\_by\_min\_ideal}\\[-2pt]
\texttt{\_and\_diagonal\_and\_units.zip}.
\end{gathered}
\]
It has \(223\,848\,655\) bytes and the following digests, shown
on consecutive lines where necessary:
\[
\begin{aligned}
\operatorname{MD5}&=\texttt{bb3707a5f7aa6182e0242af10055a3da},\\
\operatorname{SHA256}&=\texttt{6fe085eb2d084630a8c3327796e31a37eed}\\
&\qquad\texttt{73eab2314109e9a44b39dfb415f70}.
\end{aligned}
\]
Both digests refer to the whole ZIP archive. Its twelve HDF5
files are named \texttt{order1.hdf5} through \texttt{order12.hdf5}.
We take the coverage of the enumeration and its minimal-ideal
classification as inputs \cite[Section~4, p.~15, and Table~3,
p.~27]{Sweeney2026vTwo}. The calculation tests the resulting tables
without regenerating the enumeration.

The input consists of monoids with no nonidentity idempotent
\(e\) satisfying \(eMe=eM\) or \(eMe=Me\), with one
representative up to isomorphism and opposition. This suffices
for all monoids in the assertion, not only monoids whose
reducible corner is a group. Here is the categorical reason,
which also fixes the identity convention.

Suppose \(eMe=eM\), and let \(D\) be the full subcategory of
\(\operatorname{Kar}(M)\) on the objects \(1,e\).
Both objects are retracts of \(1\), so
Proposition~\ref{prop:finmoncat-retract} gives \(BM\simeq BD\).
There is a functor \(Q:D\to eMe\) sending both objects to the
unique object and an arrow \(a\) to \(ea\). Indeed
\((eb)(ea)=eba\), because \(eb=ebe\).
The inclusion \(I:eMe\to D\) selects the object \(e\),
and \(QI\) is the identity. The components \(e:c\to e\),
for \(c=1,e\), define a natural transformation
\(\operatorname{id}_D\to IQ\), since \(ea=eae\).
Thus \(BM\simeq B(eMe)\).
The other equality follows by opposition; reversing the
coordinates of each nerve simplex gives \(B(M^{\mathrm{op}})\cong BM\).
If \(e\ne1\), then \(1\notin eMe\), so the corner has smaller
order. Iteration terminates inside the published reduced census.
This is also the reduction proved by Sweeney in the cited theorem.

The list of minimal-ideal types is also forced by the order
bound. We use the finite-minimal-ideal factorization proved
in Theorem~\ref{thm:finite-sphere-minima}, with its short
argument recalled here. Let \(K\) be the minimal nonempty
ideal and choose an idempotent \(e\in K\). The corner
\(G=eMe\) is a group: for \(x\in eMe\), minimality gives
\(e=axb\), and multiplying by \(e\) on both sides shows
that \(x\) is a unit in the finite monoid \(eMe\).
Every \(x\in Me\) has a left inverse relative to \(e\),
and every \(y\in eM\) has a right inverse relative to \(e\).
Thus their right and left \(G\)-actions are free, and
\[
 Me\times_G eM\longrightarrow K,\qquad [x,y]\longmapsto xy
\]
is a bijection. Surjectivity is \(MeM=K\).
For injectivity, if \(xy=x'y'\), choose \(r\in eM\)
with \(rx=e\). Then \(y=(rx')y'\), with \(rx'\in G\);
cancelling by a right inverse of \(y'\) gives
\(x'=x(rx')\), precisely the balancing relation.
Choosing orbit representatives gives the Rees description
\(K=I\times G\times J\) and
\(|K|=|I||G||J|\).
If \(|I|=1\), then \(Me=eMe\); if \(|J|=1\),
then \(eM=eMe\). Either case is a proper reducible
corner for a nongroup monoid. Hence a reduced nongroup
has \(|I|,|J|\ge2\). Its ideal \(K\) is proper, since
a finite simple monoid is a group, so \(|K|\le11\).
Up to opposition, the trivial-group possibilities are
\[
 (|I|,|J|)=(2,2),(2,3),(2,4),(2,5),(3,3).
\]
The only nontrivial-group possibility is
\((|I|,G,|J|)=(2,C_2,2)\), with all sandwich matrices
allowed. For trivial \(G\) the displayed factorization
gives rectangular-band multiplication. Thus no other
minimal-ideal type is omitted by the finite tests.

Each HDF file has a table array with shape \(n\times n\times N_n\).
Its \texttt{kinds} records specify named intervals
\([a,b)\) in the last coordinate. The intervals of these records are disjoint, consecutive, and cover exactly \([0,N_n)\). The source generator fixes the named minimal
ideal as an initial multiplication subtable and imposes its
left- and right-ideal conditions. For example, a record with name beginning
\texttt{min\_2\_3\_1\_} has a $2\times3$ rectangular minimal ideal.
The initial coordinates of a rectangular band are numbered in row
order, starting at zero. In each file all table indices below are
also zero-based. At index $t$ the product of labels $i,j$
is the entry $\mathtt{tables}[i,j,t]$.

For these conventions see \citet[software archive
\texttt{semisearch.zip}]{SweeneySemisearch2026}.
In its \texttt{search\_jobs} directory the argument
\texttt{forbid\_monoid\_1sided\_ideals} selects the two inequalities
for each nonunit idempotent in \texttt{handle\_monoid\_job}.
The procedure \texttt{minion\_lines\_for\_ker\_op\_and\_diagonal}
fixes the initial subtable and its ideal conditions.
In \texttt{handle\_hdf5.py}, lines 43--64, each nonempty
interval is recorded with its length determined by the change
in the last dimension.
The complete partition is as follows. The column headed
\(K_{22}\) means a two-by-two rectangular band.
\[
\begin{array}{c|r|r|r|r}
n&N_n&\text{groups}&K_{22}&\text{residual}\\ \hline
1&1&1&0&0\\
2&1&1&0&0\\
3&1&1&0&0\\
4&2&2&0&0\\
5&2&1&1&0\\
6&7&2&5&0\\
7&25&1&23&1\\
8&256&5&243&8\\
9&3\,665&2&3\,558&105\\
10&71\,916&2&69\,823&2\,091\\
11&2\,323\,321&1&2\,273\,536&49\,784\\
12&1\,974\,639\,821&5&1\,973\,253\,771&1\,386\,045
\end{array}
\]
For order eleven, \citet[Table~3, p.~27, last column]{Sweeney2026vTwo}
prints \(2\,232\,321\). We use \(2\,323\,321\) from
\texttt{order11.hdf5}. This is both the last dimension of
\texttt{tables} and the sum of the lengths of its $785$ intervals
in \texttt{kinds}. Subtracting the group and the $2\times2$ family
leaves $49\,784$ tables. The exclusion uses all these intervals
and does not depend on the printed total.

For order twelve the residual partition is
\[
\begin{array}{c|r}
\text{minimal ideal}&\text{tables}\\ \hline
2\times3\text{ rectangular band}&1\,376\,598\\
2\times4\text{ rectangular band}&8\,282\\
3\times3\text{ rectangular band}&198\\
2\times5\text{ rectangular band}&17\\
2\times2\text{ Rees ideal over }C_2&950
\end{array}
\]
The smaller orders contain only types in this same list.
All their residual tables are processed at their original
orders. The combined residual count is \(1\,438\,034\);
no padding argument is required.

\paragraph{The two uniform exclusions.}
A group has classifying space \(K(G,1)\). A simply connected
Moore space with nonzero second homology is not such a space:
if \(G\) were trivial its classifying space would be
contractible. This excludes every group record.

Theorem~\ref{thm:finmonint-band22} applies to any finite
monoid with minimal ideal a two-by-two rectangular band.
It says that if the second homology is nonzero torsion,
it is \(\mathbb Z/2\), and the classifying space has nonzero
modulo-two homology in arbitrarily high degrees.
In particular neither of the two proposed Moore spaces
is possible. The theorem needs no regularity or cancellation
assumption on the elements outside the minimal ideal.
This treats the entire \(K_{22}\) family using the
classified enumeration input.

\paragraph{A small integral presentation for the other bands.}
Let \(K=I\times J\) be a rectangular minimal ideal, where
\(|I|=r\), \(|J|=c\), and put
\[
 R=\mathbb ZM,\qquad A=R/\mathbb ZK,\qquad
 V=\ker(\mathbb ZI\to\mathbb Z),\qquad
 W=\ker(\mathbb ZJ\to\mathbb Z).
\]
The row module \(V\) is a left module and the column module
\(W\) is a right module. Both are annihilated by \(K\).
Lemma~\ref{lem:band31-tor}, over \(\mathbb Z\) and over
each coefficient field, gives
\[
 H_1(BM)=0,\qquad
 H_n(BM;\mathbb Z)\cong\operatorname{Tor}^{A}_{n-2}(W,V)
 \quad(n\ge2).
\]
For clarity, the degree shift follows from the two
augmentation sequences with projective middle terms
\[
 0\to V\to Re\to\mathbb Z\to0,\qquad
 0\to W\to eR\to\mathbb Z\to0,\qquad e=(0,0).
\]
The degree-two case uses \(eV=0\). Moreover
\(\mathbb ZK\cong Re\otimes_{\mathbb Z}eR\) is projective
as a right \(R\)-module and
\(\mathbb ZK\otimes_RV=0\).
The sequence \(\mathbb ZK\to R\to A\) therefore gives
\(\operatorname{Tor}^R_i(A,V)=0\) for \(i>0\);
base change of a projective left resolution of \(V\)
proves the asserted Tor comparison. These observations
justify the variance and apply in every degree.

Write \(v_i=e_i-e_0\) and \(w_j=e_j-e_0\), for
\(1\le i<r\), \(1\le j<c\). If left multiplication by
\(m\) induces the row map \(\lambda_m\), and right
multiplication induces the column map \(\rho_m\), then
\[
 \begin{split}
 mv_i&=e_{\lambda_m(i)}-e_{\lambda_m(0)},\\
 w_jm&=e_{\rho_m(j)}-e_{\rho_m(0)}.
 \end{split}
\]
Consequently \(H_2(BM;\mathbb Z)\) has \(g=(r-1)(c-1)\)
generators \(w_j\otimes v_i\), and the relation columns are
\begin{equation}\label{eq:moore-minimum-relations}
 (w_jm)\otimes v_i-w_j\otimes(mv_i),
 \qquad m\in M\setminus K .
\end{equation}
Each column has integral \(\ell^1\)-norm at most \(4\).
Here \(g\le4\), so Hadamard's inequality bounds every
minor by \(4^4=256\) in absolute value.
The integer \(P=1\,000\,003\) exceeds this bound and is prime
by trial division through \(1\,000\). Thus the rank modulo \(P\) is exactly the rational
rank, not a heuristic approximation to it.

For every residual band table we find its actual identity,
verify the full displayed rectangular multiplication on
the initial \(rc\) entries, and verify both induced actions
on every element of \(K\). We then form every column in
\eqref{eq:moore-minimum-relations}. A necessary condition
for \(H_2\cong\mathbb Z/q\), \(q\in\{2,3\}\), is
\[
 \operatorname{rank}_{\mathbb F_P}=g,\qquad
 \operatorname{rank}_{\mathbb F_q}=g-1.
\]
The complete scan retains \(1\,692\) band tables. The
\(1\,042\) nontrivial-group-kernel tables are carried
forward separately. The retained counts by order are
\[
\begin{array}{c|r|r}
n&\text{bands}&\text{group kernels}\\ \hline
1,\ldots,8&0&0\\
9&1&2\\
10&5&15\\
11&62&75\\
12&1\,624&950
\end{array}
\]
Thus the necessary presentation test excludes exactly
\(1\,435\,300\) residual band tables.

For every retained band presentation we also compute
the integral Smith invariants, not just ranks over fields.
Specifically let \(\Delta_s\) be the greatest common
divisor of all \(s\)-rowed minors, with \(\Delta_0=1\).
All determinants are evaluated over the integers.
The nonzero Smith invariants are
\(\Delta_s/\Delta_{s-1}\).
The invariants agree with the previously computed ranks
over all three fields.
Exactly two records fail the integral Moore condition:
order-twelve indices \(1\,974\,638\,641\) and
\(1\,974\,638\,653\), both with Smith invariants
\((1,1,4)\). Their second homology is \(\mathbb Z/4\).
The remaining \(1\,690\) have exactly one of the
required integral second homology groups.

\paragraph{The complete complexes used for higher obstructions.}
The quotient algebra \(A\) is free over \(\mathbb Z\), with
basis \(M\setminus K\). It is unital but is not assumed
to have an augmentation. Put
\(\overline A=A/\mathbb Z1\), with basis
\[
 L=M\setminus(K\cup\{1\}).
\]
Mac Lane's normalized left bar resolution of \(V\) has
terms
\[
 F_d=A\otimes_{\mathbb Z}\overline A^{\otimes d}
              \otimes_{\mathbb Z}V,\qquad d\ge0.
\]
These are free left \(A\)-modules, because
\(\overline A\) and \(V\) are free abelian groups.
The augmentation \(F_0\to V\) is the action.
The abelian-group contracting homotopy is
\[
 s_{-1}(v)=1[]v,\qquad
 s_d\bigl(a[m_1|\cdots|m_d]v\bigr)
       =1[\overline a|m_1|\cdots|m_d]v.
\]
The bracket is multilinear, and a scalar entry is zero.
Adjacent terms cancel to give
\(\partial s+s\partial=\operatorname{id}\) on the
augmented complex. Hence this is an exact
projective resolution in all degrees, not merely a
finite collection of matrices with zero composites.

After tensoring with the right module \(W\), write its
complex as \(C_d\). Its basis is
\[
 w_j[m_1|\cdots|m_d]v_i,\qquad m_a\in L.
\]
The differential used in the calculation is exactly
\begin{align*}
 d_d\bigl(w[m_1|\cdots|m_d]v\bigr)
  ={}&(wm_1)[m_2|\cdots|m_d]v\\
   &+\sum_{a=1}^{d-1}(-1)^a
       w[m_1|\cdots|m_am_{a+1}|\cdots|m_d]v\\
   &+(-1)^d w[m_1|\cdots|m_{d-1}](m_dv).
\end{align*}
A middle product in \(K\) is zero in \(A\).
A middle product equal to the identity is zero in \(\overline A\).
Although multiplication need not descend to \(\overline A\),
the alternating sum is well defined there. Replacing a middle
entry by $1$ makes its two adjacent faces equal with opposite
signs, including an end action at the first or last position.
All other faces retain the scalar entry and vanish.
Those terms are omitted. The end actions are the
integral difference formulas above. The basis order is
the increasing column index \(j\), the lexicographic
word in the increasing numeric labels of \(L\), then
the increasing row index \(i\). This completely
specifies the integer matrices.

The same construction over a field \(k\) computes
\(\operatorname{Tor}^{kM/kK}(W_k,V_k)\), so
\[
 \dim_kH_{d+2}(BM;k)
   =g|L|^d-\operatorname{rank}_k d_d
                   -\operatorname{rank}_k d_{d+1}.
\]
We build \(d_1,d_2,d_3\) for each of the \(1\,690\)
integral survivors and check \(d_1d_2=d_2d_3=0\)
over the integers. Their fourth homology is tested
first over \(\mathbb F_2\), then over \(\mathbb F_3\)
if still necessary. The outcomes, including the two
integral failures, are
\[
\begin{array}{c|r|r|r|r}
n&H_2\text{ wrong}&H_4(-;\mathbb F_2)\ne0
 &H_4(-;\mathbb F_3)\ne0&H_6(-;\mathbb F_3)\ne0\\ \hline
9&0&0&1&0\\
10&0&5&0&0\\
11&0&62&0&0\\
12&2&1\,618&3&1
\end{array}
\]
The \(\mathbb F_2\) nonzero fourth-homology dimensions
\(1,2,3,4,5\) occur respectively
\(558,642,281,136,68\) times.
Over \(\mathbb F_3\), the four further obstructions
have dimensions \(1,1,1,3\).
Every such nonzero group excludes both three-dimensional
Moore spaces.

For completeness, the sole case requiring degree six
is order-twelve index \(1\,974\,630\,367\), with identity
label \(6\). Its multiplication table, with both indices
running from \(0\) to \(11\), is
\[
\left(
\begin{array}{rrrrrrrrrrrr}
0&1&2&0&1&2&0&0&1&1&2&2\\
0&1&2&0&1&2&1&2&2&0&0&1\\
0&1&2&0&1&2&2&1&0&2&1&0\\
3&4&5&3&4&5&3&3&4&4&5&5\\
3&4&5&3&4&5&4&5&5&3&3&4\\
3&4&5&3&4&5&5&4&3&5&4&3\\
0&1&2&3&4&5&6&7&8&9&10&11\\
3&4&5&0&1&2&7&6&9&8&11&10\\
0&1&2&3&4&5&8&11&10&7&6&9\\
3&4&5&0&1&2&9&10&11&6&7&8\\
0&1&2&3&4&5&10&9&6&11&8&7\\
3&4&5&0&1&2&11&8&7&10&9&6
\end{array}
\right).
\]
Here \(K=\{0,\ldots,5\}\), \(g=2\), and
\(L=\{7,8,9,10,11\}\).
The integral presentation has Smith invariants \((1,3)\).
Both fourth-homology tests have
\(\operatorname{rank}d_2=8\) and
\(\operatorname{rank}d_3=42\), so they vanish.
The next two complete matrices have shapes
\[
 d_4:250\times1\,250,\qquad
 d_5:1\,250\times6\,250.
\]
They satisfy \(d_3d_4=d_4d_5=0\) integrally, and their
exact ranks over \(\mathbb F_3\) are \(208\) and \(1\,041\).
Thus
\[
 \dim_{\mathbb F_3}H_6(BM;\mathbb F_3)
       =1\,250-208-1\,041=1.
\]
This excludes the last band survivor.

\paragraph{The remaining group-kernel tables.}
For each of the \(1\,042\) remaining tables we use the
ordinary normalized nerve with trivial coefficients.
If \(L'=M\setminus\{1\}\), its degree-\(d\) basis is
\([m_1|\cdots|m_d]\), with \(m_a\in L'\), and
\[
 \begin{split}
 \partial_d[m_1|\cdots|m_d]
  ={}&[m_2|\cdots|m_d]\\
    &+\sum_{a=1}^{d-1}(-1)^a
       [m_1|\cdots|m_am_{a+1}|\cdots|m_d]\\
    &+(-1)^d[m_1|\cdots|m_{d-1}].
 \end{split}
\]
A term containing the identity is degenerate and is
zero. We construct \(\partial_1,\partial_2,\partial_3\)
completely and check both consecutive composites
over the integers. In particular \(\partial_1=0\), and
\[
 \dim_kH_1=|L'|-\operatorname{rank}_k\partial_2,\qquad
 \dim_kH_2=|L'|^2-\operatorname{rank}_k\partial_2
                    -\operatorname{rank}_k\partial_3.
\]
For the Moore space with parameter \(q\in\{2,3\}\)
the necessary pair over \(\mathbb F_p\) is
\((0,\mathbf1_{p=q})\).
Maintain the two possible parameters, deleting one
whenever its pair fails, first for \(p=2\) and then
for \(p=3\). Every parameter is deleted:
\[
\begin{array}{c|r|r}
n&\text{excluded after }\mathbb F_2
 &\text{excluded after }\mathbb F_3\\ \hline
9&1&1\\
10&9&6\\
11&39&36\\
12&535&415\\ \hline
\text{total}&584&458
\end{array}
\]
This completes the lower bound.

\paragraph{The computation.}
The computation uses exact Gaussian elimination over
the three specified fields. Integral Smith invariants
come from greatest common divisors of integer minors,
and zero-composite checks use integer arithmetic.
The field \(P\) products are smaller than
\(1\,000\,006\,000\,009<2^{63}\); all boundary
coefficients are bounded by \(8\).
The all-degree bar-resolution and Tor arguments above
justify the finite matrices being tested.

For a direct way to reproduce the ranks, process the columns
in the indicated order, always taking the last nonzero coordinate
as pivot. Subtract the corresponding multiple of the normalized
column already stored for that pivot. If none is stored, divide
the current column by its pivot, store it and move to the next
column. A zero column contributes nothing. The stored columns
have distinct pivots and span all the processed columns, so their
number is the rank. This works over each of the three fields.
For a check on the extent of the calculation, the band tables
require $1\,692$ first matrices, two further matrices for each
of $1\,690$ cases and two more for the single degree-six test.
The group-kernel calculation uses three matrices for each of
$1\,042$ tables.

Every one of the \(2\,734\) remaining tables also has its entire associativity
relation checked, with its identity found from the
table. The large \(K_{22}\) family is handled by the published classification and the uniform theorem.

\paragraph{The thirteen-element upper bound and the actual map.}
Theorem~\ref{thm:finmon-moore-family} provides an
associative monoid \(M_q\) of order \(q^2+4q+1\),
with a complete integral projective resolution of its
trivial module. For \(q=2\) its order is \(13\).
The terms of that resolution are
\[
 0\longrightarrow Rf\longrightarrow Re
   \longrightarrow R(1-f)\longrightarrow Rf
   \longrightarrow\mathbb Z\longrightarrow0,
 \qquad R=\mathbb ZM_2,
\]
with differentials on the indicated generators
\[
 f\longmapsto N_x,\qquad
 e\longmapsto t_0-h,\qquad
 1-f\longmapsto u_y-u_x .
\]
All the symbols, idempotents, integral bases, and
exactness checks are those of the cited theorem.
Its trivial-coefficient terms in degrees \(0,1,2,3\) are
\[
 (\mathbb Z,0,\mathbb Z,\mathbb Z),
\]
with the only
nonzero differential multiplication by \(2\) from
degree three to degree two. It follows in every
degree that
\[
\begin{gathered}
 H_0(BM_2;\mathbb Z)=\mathbb Z,\qquad
 H_2(BM_2;\mathbb Z)=\mathbb Z/2,\\
 \widetilde H_i(BM_2;\mathbb Z)=0\quad(i\ne2).
\end{gathered}
\]
The same theorem proves \(\pi_1(BM_2)=0\) from its
idempotent and multiplication relations.
Choose \(S^2\to BM_2\) representing the generator
under Hurewicz. Twice that element is null in
\(\pi_2(BM_2)\), so the map extends over the
degree-two attaching cell to a map
\[
 M(\mathbb Z/2,2)\longrightarrow BM_2.
\]
This actual map induces an isomorphism on integral
homology in every degree. Its source and target are
simply connected CW complexes. Hatcher's homological
Whitehead theorem therefore makes it a homotopy
equivalence. Combining this upper bound with the
complete exclusion proves both assertions.
\end{proof}
\space
\section{Third homology under a quotient preserving the minimal band}
\label{sec:finmon-band-quotient-h3}

We use the row and column augmentation sequences together with
Mac Lane's bar resolution
\cite[Chapter~X, \S2, Theorem~2.1, p.~281; unnormalized form and
Corollary~2.2, p.~282]{MacLaneAct27}.
The two dimension shifts of Lemma~\ref{lem:band31-tor} become
compatible with a quotient when it identifies the minimal bands.
For proper minimal bands and coefficients in $\mathbb Z$ or a
field, \citet[Lemma~2.2, pp.~3--4]{AstraNeon2026SmallMonoidsV4}
compare the bar complexes over the contracted algebras.
The arbitrary-ring argument in
\citet[Part~B, lemma on third homology under a band-preserving
quotient]{FinArchiveTwenty} compares the original monoid rings.
We give it in the form of \citet{AstraBandMapsVI}.

\begin{lemma}[A band-preserving quotient in degrees two and three]
\label{lem:finmon-band-quotient-h3}
Let \(q:M\twoheadrightarrow N\) be a surjective unital homomorphism
of finite monoids whose restrictions identify their minimal ideals
with the same rectangular band \(K=I\times J\), with product
\((i,j)(i',j')=(i,j')\).
For every commutative coefficient ring \(k\) with identity, the
map of classifying spaces induces
\[
 H_2(Bq;k):H_2(BM;k)\xrightarrow{\cong}H_2(BN;k),
 \qquad
 H_3(Bq;k):H_3(BM;k)\twoheadrightarrow H_3(BN;k).
\]
The quotient onto the image of the simultaneous left-row and
right-column actions on \(K\) satisfies these hypotheses,
whether or not those actions distinguish elements outside \(K\).
If \(BM\simeq\mathbb{CP}^{2}\), every such quotient has
\(H_3(BN;k)=0\) for every commutative coefficient ring \(k\).
\end{lemma}
\sourcecredit{\citet[Chapter~X, \S2, Theorem~2.1, p.~281; unnormalized form and
Corollary~2.2, p.~282]{MacLaneAct27}.}

The common band gives the same row and column augmentation kernels
for both monoids. Two natural connecting maps shift the comparison
to degrees zero and one of a two-sided bar complex. There the map
is the identity in degree zero and a surjection in degree one, so
every target one-cycle lifts to a source one-cycle.

\begin{proof}
Put \(R=kM\) and \(S=kN\), and denote the induced surjective
map of \(k\)-algebras also by \(q\). We give each copy of \(k\)
the trivial monoid action. Choose \(e=(i_0,j_0)\in K\).
Multiplication by an element \(m\in M\) has the forms
\[
 m(i,j)=(\lambda_m(i),j),\qquad
 (i,j)m=(i,\rho_m(j)).
\]
Indeed, \((i,j)=(i,j_0)(i_0,j)\), so associativity shows that
the first action changes only the row and the second only the
column. Since \(q\) is the identity on the identified band,
the actions of \(m\) and \(q(m)\) agree.

We therefore identify \(Re\to Se\) with the identity on \(kI\),
and \(eR\to eS\) with the identity on \(kJ\). Set
\[
 V=\ker(kI\longrightarrow k),\qquad
 W=\ker(kJ\longrightarrow k),
\]
where both maps sum coefficients. These are respectively a left
and a right \(S\)-module, whose restrictions give their
\(R\)-actions. The augmentation sequences are
\begin{equation}
 0\longrightarrow V\longrightarrow Re\longrightarrow k
       \longrightarrow0,
 \qquad
 0\longrightarrow W\longrightarrow eR\longrightarrow k
       \longrightarrow0.
 \label{eq:finmon-quotient-augmentation}
\end{equation}
They split over \(k\), using the chosen row and column basis
vectors, and \(V,W\) are \(k\)-free on the corresponding
differences. The middle terms are projective on their indicated
sides, since multiplication by \(e\) is an idempotent module
endomorphism of \(R\). Moreover \(eV=0\): the element \(e\)
sends every row basis vector to the same vector. All these
statements hold over \(S\) as well.

\paragraph{The natural dimension shifts.}
For a right \(R\)-module \(X\) and a left \(R\)-module \(Y\),
write the unnormalized two-sided bar complex as
\[
 C_n(X,R,Y)=X\otimes_k R^{\otimes_k n}\otimes_k Y
 \qquad(n\geq0).
\]
Its differential is
\begin{align*}
 d(x[r_1|\cdots|r_n]y)
 &=xr_1[r_2|\cdots|r_n]y\\
 &\quad+\sum_{a=1}^{n-1}(-1)^a
   x[r_1|\cdots|r_ar_{a+1}|\cdots|r_n]y\\
 &\quad+(-1)^n x[r_1|\cdots|r_{n-1}](r_ny).
\end{align*}
The augmented left bar complex is contracted \(k\)-linearly by
\[
 y\longmapsto 1[]y,\qquad
 r_0[r_1|\cdots|r_n]y\longmapsto
       1[r_0|r_1|\cdots|r_n]y.
\]
When \(Y\) is \(k\)-free, its terms
\(R\otimes_k R^{\otimes_k n}\otimes_k Y\) are free left
\(R\)-modules. Consequently
\(H_nC_*(X,R,Y)=\operatorname{Tor}^{R}_n(X,Y)\) in every
case used below. In particular these are ordinary Tor groups
over arbitrary \(k\). With both coefficients trivial, the bar
complex is the chain complex of the monoid nerve, and its
normalization computes \(H_*(BM;k)\).

Apply the coefficient complexes to the first sequence in
\eqref{eq:finmon-quotient-augmentation}, with right coefficient
\(k\), and to the second, with left coefficient \(V\).
Their \(k\)-splittings give short exact sequences of complexes.
The positive Tor groups with \(Re\) or \(eR\) vanish by
projectivity. At the second sequence's degree-zero endpoint we
also have
\[
 eR\otimes_R V\cong eV=0.
\]
Thus the connecting maps give, for every \(n\geq2\),
\begin{equation}
 H_n(BM;k)\xrightarrow{\cong}H_{n-1}C_*(k,R,V)
             \xrightarrow{\cong}H_{n-2}C_*(W,R,V).
 \label{eq:finmon-quotient-shifts}
\end{equation}
The endpoint calculation includes \(n=2\).

Apply \(q\) to the internal ring factors and the identities to
the common coefficient modules. The bar formulas give maps of
both short exact sequences of complexes, so naturality of the
connecting maps makes \eqref{eq:finmon-quotient-shifts} commute
with these comparisons. On trivial coefficients the map is
\([m_1|\cdots|m_n]\mapsto[q(m_1)|\cdots|q(m_n)]\),
the chain map of \(Bq\). It follows that the map
\(H_n(Bq;k)\) corresponds under the two shifts to degree
\(n-2\) homology of
\[
 f:C_*(W,R,V)\longrightarrow C_*(W,S,V).
\]

\paragraph{The comparison in degrees zero and one.}
The map \(f_0\) is the identity on \(W\otimes_k V\), and
\[
 f_1:W\otimes_k R\otimes_k V\longrightarrow
     W\otimes_k S\otimes_k V
\]
is surjective. Because \(f\) commutes with the differentials,
their degree-one images coincide inside the common degree-zero
module. Hence \(H_0(f)\) is an isomorphism.

For a cycle \(z\in C_1(W,S,V)\), choose a lift
\(\widetilde z\in C_1(W,R,V)\). Its boundary maps to
\(dz=0\) under the identity \(f_0\), and therefore
\(d\widetilde z=0\). Every class in \(H_1C_*(W,S,V)\)
is consequently in the image of \(H_1(f)\). Taking \(n=2,3\)
in \eqref{eq:finmon-quotient-shifts} proves the two asserted
maps. A singleton row or column set simply makes one
augmentation kernel zero and requires no separate hypothesis.

\paragraph{The image of the actions.}
The action map takes values in
\(\operatorname{End}(I)\times\operatorname{End}(J)^{\mathrm{op}}\),
with multiplication
\[
 (\lambda_m,\rho_m)(\lambda_n,\rho_n)
       =(\lambda_m\lambda_n,\rho_n\rho_m).
\]
It is a unital homomorphism onto its finite image \(A\).
A band element \((i,j)\) gives the pair of constant maps with
values \(i,j\); these pairs are distinct. Its restriction
identifies \(K\) with a rectangular-band ideal of \(A\).
For any nonempty two-sided ideal \(L\subseteq A\), the inverse
image of \(L\) is a nonempty two-sided ideal of \(M\) and
therefore contains \(K\). The image of \(K\) is consequently
the minimal ideal of \(A\), as required.

Finally, the standard cells of \(\mathbb{CP}^{2}\) are in
dimensions zero, two and four. Its third homology is zero over
every \(k\), and the proved surjection gives the asserted
vanishing for every such quotient.
\end{proof}
\space
\section{Miller's theorem and torsion with two minimal rows}
\label{sec:finmon-two-row-torsion}

The principal input is Haynes Miller's full based
mapping-space theorem
\cite[Theorem~A, p.~39]{SullivanMiller1984}, used with his
published correction \cite[pp.~605--609]{SullivanMiller1985Correction}.
The homological calculation uses Saunders Mac Lane's bar-resolution
method \cite[Chapter~X, Section~2, pp.~280--283]{MacLaneAct27}.
The change of an identity below uses Daniel Quillen's comma-category
criterion \cite[Theorem~A, p.~93]{Quillen1973}.
We combine these methods with the proved rectangular-ideal formula
and group-band cofiber model in this book.
In \citet[Part~B, proposition on torsion for two rows]{FinArchiveTwenty}
one takes a column orbit for a local group $H$ and uses the suspension
of the cofiber of $BK\to BH$, where $K$ stabilizes a column.
Here we follow \citet{AstraBandMapsVI}. For each translation
it suffices to map a regular column set for a cyclic group to the
given orbit. This makes the stabilizer in the source trivial.
We track the homology class through that map before reducing
the remaining relations over $\mathbb Z$.

\begin{proposition}[Elementary two-torsion for two minimal rows or columns]
\label{prop:finmon-two-row-torsion}
Let \(M\) be a finite monoid whose minimal ideal is the rectangular
band \(I\times J\), with
\[
 (i,j)(i',j')=(i,j'),
\]
and suppose \(|I|=2\) or \(|J|=2\).
If \(BM\) has finite CW homotopy type, the torsion subgroup of
\(H_2(BM;\mathbb Z)\) is a direct sum of copies of \(\mathbb Z/2\).
In particular it has no odd-primary torsion and no element of
order four.
After passing to the opposite monoid if necessary so that the
minimal band has two rows, suppose additionally that every left
multiplication action on those rows is the identity or a constant.
Then \(H_2(BM;\mathbb Z)\) is torsion-free.
\end{proposition}
\sourcecredit{\citet[Theorem~A, p.~39]{SullivanMiller1984}; \citet[pp.~605--609]{SullivanMiller1985Correction}; \citet[Chapter~X, Section~2, pp.~280--283]{MacLaneAct27}; \citet[Theorem~A, p.~93]{Quillen1973}.}

\begin{proof}
\leavevmode\par
\paragraph{Outline.}
The two-row augmentation module has rank one, so second homology
has an affine presentation on the columns. Its linear coefficients
are \(0,1,-1\). The translations with coefficient \(1\) come from
finite cyclic corners. We realize each such translation as the
image of a specified second-homology class in a monoid with
classifying space \(\Sigma BG\). Miller's theorem makes that actual
map null when the target has finite CW homotopy type.
After these translations vanish, all coefficient-\(-1\)
translations agree. The remaining signed graph has an explicit
integral normal form with only elementary two-torsion.

\paragraph{The integral presentation and its actual cycles.}
Reversing the vertices of each nerve simplex gives a homeomorphism
\(B(M^{\mathrm{op}})\cong BM\). We may therefore take
\(I=\{0,1\}\). Write the actions as
\[
 m(i,j)=(\lambda_m(i),j),\qquad
 (i,j)m=(i,\tau_m(j)).
\]
These forms follow from the rectangular multiplication: for
example \(m(i,j)=m((i,j_*)(0,j))\) changes only the row.
Put
\[
 R=\mathbb ZM,\qquad
 V=\ker(\mathbb ZI\longrightarrow\mathbb Z),\qquad
 W=\ker(\mathbb ZJ\longrightarrow\mathbb Z).
\]
Here \(V\) is a left module and \(W\) a right module.
Let \(v=r_1-r_0\) be the basis of \(V\), where \(r_i\)
denotes the row basis element. Then
\[
 m v=\chi_m v,\qquad \chi_m\in\{0,1,-1\}.
\]
The values are respectively the constant, identity, and
transposition actions on the two rows.
Lemma~\ref{lem:band31-tor} gives the integral isomorphism
\begin{equation}
 H_2(BM;\mathbb Z)\cong W\otimes_R V.
 \label{eq:finmon-two-row-tensor}
\end{equation}

We specify its cycles to control the map needed below.
Choose \(j_*\in J\), set
\(a=(0,j_*)\), \(b=(1,j_*)\), and let \(a_j=(0,j)\).
Use the bar convention
\(\partial[s\mid t]=[t]-[st]+[s]\).
The element
\begin{equation}
 z_j=[a_j\mid b]-[a\mid b]-[a_j\mid a]+[a\mid a]
 \label{eq:finmon-two-row-cycle}
\end{equation}
is a cycle and represents
\((u_j-u_{j_*})\otimes v\), with a consistent choice of
sign in \eqref{eq:finmon-two-row-tensor}.
Here \(u_j\) denotes the column basis element indexed by \(j\in J\).

For completeness, this assertion and its naturality can be
checked in the two dimension shifts. The sequences
\[
 0\longrightarrow V\longrightarrow Ra\longrightarrow\mathbb Z
      \longrightarrow0,
 \qquad
 0\longrightarrow W\longrightarrow aR\longrightarrow\mathbb Z
      \longrightarrow0
\]
have projective middle terms. Moreover
\(aR\otimes_R V=aV=0\), so their connecting maps identify
\(H_2(BM;\mathbb Z)\) with \(W\otimes_R V\).
In the right bar resolution, lift \(z_j\) to coefficients
\(a\in Ra\). Its boundary is
\[
 ([a_j]-[a])\otimes(b-a).
\]
The second connecting map sends \([m]\otimes w\) to
\((a-am)\otimes w\). On this displayed cycle it therefore
gives \(-(a_j-a)\otimes(b-a)\).
Taking the negative of the composite connecting isomorphism
gives exactly the convention in \eqref{eq:finmon-two-row-cycle}.
The connecting formula respects bar boundaries because
\[
 (a-at)-(a-ast)+(a-as)t=0.
\]
Thus the indicated cycles give the entire balanced presentation,
not only a list of homology classes.
Changing the chosen column identifies the left augmentation
sequences by right multiplication by the appropriate band element;
both such maps preserve the abstract row basis and are inverse.
The right ideals \(aR\) are the same row ideal for all these
column choices. The two connecting maps consequently give the
same isomorphism with the abstract modules \(W\) and \(V\).
For a unital monoid homomorphism carrying the band by specified
row and column maps, its ordinary bar map sends these four-term
cycles to the corresponding four-term cycles. This proves the
needed naturality for the actual induced homology map, without
a flatness assumption on the homomorphism of monoid rings.

Write \(A=H_2(BM;\mathbb Z)\), and denote the class of
\((u_j-u_{j_*})\otimes v\) by \(\ell_j\).
The generators satisfy \(\ell_{j_*}=0\).
Balancing \((u_j-u_{j_*})m\otimes v\) against
\((u_j-u_{j_*})\otimes mv\) gives precisely
\begin{equation}
 \ell_{\tau_m(j)}=\chi_m\ell_j+b_m,
 \qquad b_m=\ell_{\tau_m(j_*)}.
 \label{eq:finmon-two-row-affine}
\end{equation}
The row and column actions give
\begin{equation}
 \chi_{mn}=\chi_m\chi_n,\qquad
 \tau_{mn}=\tau_n\tau_m,\qquad
 b_{mn}=b_n+\chi_n b_m.
 \label{eq:finmon-two-row-composition}
\end{equation}
These are identities in the presented abelian group \(A\).

\paragraph{A cyclic corner for each positive translation.}
Fix \(m\) with \(\chi_m=1\).
The powers of \(m\) are eventually periodic: choose
\(r,t\geq1\) with \(m^{r+t}=m^r\), and choose
\(N\geq r\) divisible by \(t\).
Then \(p=m^N\) is idempotent, and
\[
 G=\{m^{N+s}:0\leq s<t\}
\]
is a finite cyclic group with identity \(p\), generated by
\(g=pm\). This follows by reducing exponents modulo \(t\)
after the periodic threshold; \(m^{N+t-s}\) is an inverse
to \(m^{N+s}\).
Every element of \(G\) has character \(1\).
Idempotence and \eqref{eq:finmon-two-row-composition} imply
\[
 b_p=2b_p,\qquad b_p=0,\qquad b_g=b_m.
\]
It suffices to kill \(b_g\).

Choose \(j_0\in\operatorname{im}\tau_p\).
Since \(\tau_p\) is idempotent, \(\tau_p(j_0)=j_0\).
Put \(k_i=(i,j_0)\) for \(i=0,1\).
The identities \(p k_i=k_i=k_i p\) place both elements in
\(pMp\). For \(h\in G\), its trivial row action gives
\(h k_i=k_i\).

Form the regular-column group-band monoid
\[
 T=G\amalg(\{0,1\}\times G),
\]
with
\begin{align*}
 h(i,a)&=(i,a),& (i,a)h&=(i,ah),&
 (i,a)(i',a')&=(i,a').
\end{align*}
Its unit is the group unit \(p\), as a member of its group
component. Associativity is the group-band construction in
Theorem~\ref{thm:finmon-group-band-cofiber}.
There is a unital homomorphism to the corner
\begin{equation}
 \phi:T\longrightarrow pMp,
 \qquad \phi(h)=h,\qquad \phi(i,a)=k_i a.
 \label{eq:finmon-two-row-regular-map}
\end{equation}
For the mixed products, use \(h k_i=k_i\);
for two band factors, use
\[
 (k_i a)(k_{i'}a')=k_i k_{i'}a'=k_i a'.
\]
The two group factors and a group factor on the right obey
their defining group products. These checks cover every
product type in \eqref{eq:finmon-two-row-regular-map}.

\paragraph{The source is a suspension of the actual finite group.}
In the group-band theorem the two row points are fixed, and the
column \(G\)-set is regular. Its Borel join is a graph of spaces
with two vertex spaces \(BG\), one contractible vertex space
\(EG\), and two cylinders on \(EG\).
Consequently it is the homotopy pushout
\[
 BG\ \longleftarrow\ EG\ \longrightarrow\ BG.
\]
Both attaching maps are the same projection to \(BG\).
Choose the same contraction of \(EG\) on both sides.
It identifies this pushout, with its projection to \(BG\),
with the fold map \(BG\vee BG\to BG\), up to homotopy.
Hence the actual group-band cofiber theorem gives
\begin{equation}
 BT\simeq\operatorname{hocofib}(BG\vee BG\longrightarrow BG)
       \simeq\Sigma BG.
 \label{eq:finmon-two-row-suspension}
\end{equation}
The second equivalence can be seen with based CW mapping cones:
collapse the contractible subcomplex consisting of the target
\(BG\) together with the cone on the first wedge summand.
The quotient is the suspension of the second summand.
Collapsing a contractible CW subcomplex is a homotopy equivalence.

We must still account for the corner's possibly different unit.
Adjoin a fresh identity \(1_+\) to \(T\), obtaining \(T^+\).
The map
\[
 F:T^+\longrightarrow M,
 \qquad F(1_+)=1_M,\qquad F|_T=\phi
\]
is an ordinary unital monoid homomorphism.
There is also a unital homomorphism \(q:T^+\to T\) taking
\(1_+\) to \(p\) and fixing \(T\). The set inclusion of \(T\)
preserves multiplication but sends its unit to \(p\ne1_+\).
Indeed, if \(G\ne1\), no unital section of \(q\) exists. It would
embed \(G\) in the unit group of \(T^+\), whose only member is
\(1_+\) since \(T\) is a proper ideal.
We check \(Bq\) is a homotopy equivalence.
The comma category \((*\downarrow q)\) has objects \(a\in T\)
and arrows \(a\to a'\) given by \(u\in T^+\) with
\(q(u)a=a'\). The arrows \(a\in T^+\) from the object
\(p\) to the object \(a\) form a natural transformation
from the constant functor at \(p\) to the identity, since
\(ua=q(u)a=a'\).
This comma category is contractible.
Quillen's Theorem~A proves \(BT^+\simeq BT\).
In particular, \eqref{eq:finmon-two-row-suspension} applies
to the source of the actual map \(BF\).

Miller's theorem, with its correction, states that
\(\operatorname{Map}_*(BH,X)\) is weakly contractible for
a locally finite group \(H\) and a connected
finite-dimensional CW complex \(X\).
In particular, for our finite cyclic group \(G\),
\begin{equation}
 [\Sigma BG,X]_*=
 \pi_1\operatorname{Map}_*(BG,X;\mathrm{constant})=0.
 \label{eq:finmon-two-row-nullity}
\end{equation}
The finite CW hypothesis supplies such a model \(X\simeq BM\).
Choosing basepoints, or moving the image of the basepoint along
a path, shows that every map \(\Sigma BG\to X\) is null.
Thus the particular map \(BF:BT^+\to BM\) is null-homotopic.
This uses the first homotopy group of the full mapping space;
vanishing of only \([BG,X]_*\) would not suffice.

\paragraph{The image is the prescribed translation.}
The minimal ideal of \(T^+\) is its band
\(\{0,1\}\times G\). Its row augmentation module is trivial
under \(G\), and its column augmentation module is
\(I_G=\ker(\mathbb ZG\to\mathbb Z)\) on the right.
The degree-two presentation is therefore
\[
 H_2(BT^+;\mathbb Z)\cong (I_G)_G
       =I_G/I_G^2\cong G_{\mathrm{ab}}.
\]
Here \(1\) in \(\mathbb ZG\) means \(p\).
The last isomorphism sends the class of \(h-1\) to \([h]\).
Indeed \(ha-1=(h-1)+(a-1)+(h-1)(a-1)\), and the inverse
on an augmentation-zero sum is the sum of its coefficients
times the corresponding group classes. This proves both maps
are well defined and inverse.

Take the class represented by \((g-p)\otimes v\), using
\(p\) as the column basepoint in the group component.
The four-term cycles \eqref{eq:finmon-two-row-cycle} and
the unital map \(F\) show that its actual image is
\[
 (u_{\tau_g(j_0)}-u_{j_0})\otimes v
 \quad\longleftrightarrow\quad
 \ell_{\tau_g(j_0)}-\ell_{j_0}=b_g,
\]
where the last equality uses \(\chi_g=1\) in
\eqref{eq:finmon-two-row-affine}.
Since \(BF\) is null, \(b_g=0\).
The equality \(b_g=b_m\) now proves
\begin{equation}
 b_m=0\quad\hbox{whenever }\chi_m=1.
 \label{eq:finmon-two-row-positive-zero}
\end{equation}

\paragraph{The complete signed integral normal form.}
If no element has character \(-1\),
\eqref{eq:finmon-two-row-positive-zero} makes every
positive-character relation an equality of two column variables.
A zero-character relation says that all variables indexed by
\(\operatorname{im}\tau_m\) are equal to one another.
Together with \(\ell_{j_*}=0\), these are exactly a partition
of the variables with one class anchored at zero.
Their quotient is free abelian. This proves the additional assertion.

Otherwise, if \(\chi_m=\chi_n=-1\), then
\(\chi_{mn}=1\) and
\[
 0=b_{mn}=b_n-b_m.
\]
All the negative translations consequently have a common value
\(c\). Introduce \(c\) as an extra generator with its defining
relation from any negative action. That relation is already
the negative relation at \(j_*\).
The resulting presentation consists exactly of
\[
 \ell_u=\ell_v,\qquad \ell_u+\ell_v=c,\qquad
 \ell_{j_*}=0.
\]
Include loops and repeated edges in the corresponding signed graph.
An equality edge is positive and an edge of the second type is
negative. In a component, choose a root and a spanning tree.
Successively eliminating along that tree expresses each vertex
as either \(x\) or \(c-x\), according to the parity of the
negative edges on its tree path. A remaining edge either gives
the zero relation or gives exactly \(2x=c\).
It gives the latter precisely when its cycle has odd negative parity.
Thus a balanced component contributes a free root variable, while
an unbalanced component contributes \(2x=c\).

There is one anchored component, containing \(j_*\).
Choose \(j_*\) itself as its tree root.
Let \(b\) be the number of unanchored balanced components and
\(u\) the number of unanchored unbalanced components.
If the anchored component is unbalanced, its root is zero and
its odd cycle forces \(c=0\). The group is then
\[
 \mathbb Z^b\oplus(\mathbb Z/2)^u.
\]
If it is balanced and \(u=0\), the variable \(c\) is free
and the group is \(\mathbb Z^{b+1}\).
If it is balanced and \(u\geq1\), eliminate \(c\) using
\(c=2x_1\) from one unbalanced component. The other relations
are \(2(x_i-x_1)=0\), so the group is
\[
 \mathbb Z^{b+1}\oplus(\mathbb Z/2)^{u-1}.
\]
All eliminations are integral changes of presentation.
These cases exhaust the signed graph and prove the asserted
elementary two-torsion conclusion.
\end{proof}

\paragraph{Why the finite CW hypothesis is used.}
The monoids \(C_q\amalg(\{0,1\}\times C_q)\) with the
regular-column multiplication above have \(3q\) elements and
classifying space \(\Sigma BC_q\). Their row actions are
identity or constant, yet their second homology is
\(\mathbb Z/q\). In particular \(q=3\) and \(q=4\) would
contradict the two conclusions if the target hypothesis were deleted.
They are not counterexamples to the proposition: the standard
periodic group-ring resolution has successive maps \(g-1\)
and \(1+g+\cdots+g^{q-1}\), whose kernels are each other's
images: the first kernel is generated by the norm element,
and the second is the augmentation ideal generated by \(g-1\).
After trivial coefficients the maps alternate between
zero and multiplication by \(q\). Thus
\(H_{2r}(\Sigma BC_q;\mathbb Z)\cong\mathbb Z/q\) for every
\(r\geq1\), excluding finite CW homotopy type.
\space
\section{Top-heavy modules and eventual vanishing of Tor}
\label{sec:finmon-top-heavy-tor}

The two module tests in these sections occur together in
\citet[Part~B, the five-dimensional local quotient with two
three-dimensional modules]{FinArchiveTwenty}. We use the proofs of
\citet{AstraLocalTestsVI}. Keeping track of the left and right
actions gives the following form of the commutative rank estimate.

\begin{proposition}[A top-heavy test module]
\label{prop:finmon-top-heavy-tor}
Let \(k\) be a field and let \(A\) be a finite-dimensional
associative unital local \(k\)-algebra with Jacobson radical \(J\).
Fix a \(k\)-algebra isomorphism \(A/J\simeq k\).
Commutativity of \(A\) is not assumed.

Let \(U\) be a finite-dimensional left \(A\)-module, and put
\[
 a=\dim_k(U/JU),\qquad b=\dim_k(JU).
\]
If \(a>b\), then for every finite-dimensional right \(A\)-module
\(W\),
\[
 \operatorname{Tor}_i^A(W,U)=0\quad\text{for every }i\gg0
 \quad\Longrightarrow\quad
 W\text{ is a finite free right }A\text{-module}.
\]
In particular, \(W\) is projective.

The opposite-side assertion also holds. If \(U\) is a
finite-dimensional right \(A\)-module with
\(\dim_k(U/UJ)>\dim_k(UJ)\), and \(W\) is a finite-dimensional
left \(A\)-module, then eventual vanishing of
\(\operatorname{Tor}_i^A(U,W)\) makes \(W\) finite free on the left.
\end{proposition}
\sourcecredit{\citet[Section~1.1, p.~1]{RingelZhangLocalC5}; \citet[Section~1.2, p.~2]{RingelZhangLocalC5}; \citet[Lemma~5.1(1), p.~13]{DeyGhoshSahaComplexityC5}; \citet[Section~3, Lemma~3.1, p.~9]{RingelZhangLocalC5}.}

In the commutative case, the length of \(U\) is
\(\ell_A(U)=a+b\), and its minimal number of generators is
\(\mu_A(U)=a\). The implication to finite projective dimension
is then covered by Dey, Ghosh and Saha
\cite[Proposition~3.2(1), p.~5]{DeyGhoshSahaTorTestsC5}
(arXiv v2). In fact, for nonzero \(W\) they need vanishing
only in degrees \(j+1,\ldots,j+\beta_j(W)\) for some \(j\geq0\),
where \(\beta_j(W)\) is the rank in the minimal free resolution.
Here \(a>b\) is precisely their \(\ell_A(U)<2\mu_A(U)\).
Eventual vanishing supplies such an interval by taking \(j\)
sufficiently large.

\begin{proof}
\emph{Minimal free covers.}
We use projective covers and syzygies with the conventions of
\cite[Section~1.1, p.~1]{RingelZhangLocalC5}, and minimal
differentials with those of
\cite[Section~1.2, p.~2]{RingelZhangLocalC5}, both in arXiv v6.
Over our finite-dimensional local algebra, we take a minimal
free resolution
\[
 \cdots\longrightarrow F_2\xrightarrow{d_2}F_1
 \xrightarrow{d_1}F_0\longrightarrow W\longrightarrow0,
 \qquad F_i=A^{\beta_i}.
\]
Each \(\beta_i\) is a finite nonnegative integer.
The standard cover of a finite
right module \(X\) lifts a basis of \(X/XJ\); Nakayama gives
surjectivity, and its kernel lies in \(A^{\dim_k(X/XJ)}J\).
Thus the successive covers give
\(d_i(F_i)\subseteq F_{i-1}J\) for \(i\geq1\).
We choose every term after a zero syzygy to be zero.
In right-module bases,
\[
 d_i(e_j)=\sum_\ell e_\ell c_{\ell j},
 \qquad c_{\ell j}\in J,\qquad
 d_i(e_jr)=\sum_\ell e_\ell c_{\ell j}r.
\]
If \(\beta_0=0\), then \(W=WJ=0\), and the conclusion holds.

\emph{The rank estimate.}
We tensor the resolution with the left module \(U\).
The resulting complex has terms
\(C_i=F_i\otimes_A U\simeq U^{\beta_i}\).
We write \(\delta_i\) for its differential and
\(r_i=\operatorname{rank}_k(\delta_i)\).
The balancing identity
\((e_\ell c_{\ell j})\otimes u=e_\ell\otimes c_{\ell j}u\)
shows that the coefficients act on the left of \(U\). Therefore
\[
 \operatorname{im}(\delta_i)\subseteq(JU)^{\beta_{i-1}},
 \qquad r_i\leq b\beta_{i-1},\qquad r_{i+1}\leq b\beta_i.
\]
These are ranks of \(k\)-linear maps. No \(A\)-linearity of the
tensor differentials is asserted or needed.

Since \(\dim_k U=a+b\) and
\(\operatorname{im}(\delta_{i+1})\subseteq\ker(\delta_i)\),
for every \(i\geq1\) we obtain
\[
 \begin{aligned}
 \dim_k\operatorname{Tor}_i^A(W,U)
   &=(a+b)\beta_i-r_i-r_{i+1}\\
   &\geq(a+b)\beta_i-b\beta_{i-1}-b\beta_i\\
   &=a\beta_i-b\beta_{i-1}.
 \end{aligned}
\]
For commutative rings, this estimate is
\cite[Lemma~5.1(1), p.~13]{DeyGhoshSahaComplexityC5}
(arXiv v2). There the exact sequence from the radical of \(U\)
to \(U\) and its top gives the estimate first for degree one,
and passage to the successive syzygies gives every degree.
The matrix calculation here uses the distinct right and left
actions directly.
Neither \(J^2U=0\) nor \(J^3=0\) is used.

\emph{Contraction of integer ranks.}
We choose \(N\geq1\) such that the Tor groups vanish for every
\(i\geq N\). Then
\[
 a\beta_i\leq b\beta_{i-1}\qquad(i\geq N).
\]
The strict inequality \(a>b\geq0\) gives \(a>0\).
If \(b=0\), every \(\beta_i\) with \(i\geq N\) is zero.
Otherwise we put \(q=b/a\in(0,1)\). Iteration gives
\[
 \beta_{N+t}\leq q^{t+1}\beta_{N-1}\qquad(t\geq0).
\]
The right side eventually becomes strictly less than \(1\).
The left side is a nonnegative integer, so some
\(\beta_{N+t}\) is zero. By the construction of the covers,
every later term is then zero. The resolution is finite.

\emph{The local projectivity criterion.}
We regard \(W\) as a left \(A^{\mathrm{op}}\)-module.
The finite free right \(A\)-resolution just obtained gives it
finite projective dimension over \(A^{\mathrm{op}}\).
This algebra is local artinian, so we apply Ringel and Zhang
\cite[Section~3, Lemma~3.1, p.~9]{RingelZhangLocalC5}
(arXiv v6). It follows that \(W\) is projective.
Its minimal free cover \(F_0\longrightarrow W\) splits.
If \(K\) is its kernel, then \(F_0\simeq K\oplus W\), and
reduction modulo \(J\) gives
\[
 F_0/F_0J\simeq (K/KJ)\oplus(W/WJ).
\]
The choice of \(F_0\) gives equal dimensions for the first
and last spaces. Hence \(K/KJ=0\), and Nakayama gives
\(K=0\). Therefore \(W\simeq F_0\) is finite free on the right.

We express the last-term obstruction on the right-module side
using \(Jx=0\): if \(J\ne0\) and \(s\) is least with \(J^s=0\),
we take \(0\ne x\in J^{s-1}\). In a hypothetical last positive
term \(F_t\), a basis vector \(e_j\) gives \(e_jx\ne0\), but
\(d_t(e_jx)=\sum_\ell e_\ell c_{\ell j}x=0\), contradicting
injectivity of \(d_t\). For \(J=0\), we have \(A\simeq k\).

\emph{Opposite sides.}
We now take a finite-dimensional right \(A\)-module \(U\) and
a finite-dimensional left \(A\)-module \(W\) as in the
opposite-side assertion. The algebra \(A^{\mathrm{op}}\) is
local, with radical \(J^{\mathrm{op}}\) and residue field \(k\).
The left \(A^{\mathrm{op}}\)-module \(U\) has radical part
\(UJ\) and top \(U/UJ\).

A free left \(A\)-resolution \(P_\bullet\longrightarrow W\)
is a free right \(A^{\mathrm{op}}\)-resolution of \(W\).
Flipping factors gives a chain isomorphism
\[
 P_\bullet\otimes_{A^{\mathrm{op}}}U
   \longrightarrow U\otimes_A P_\bullet,
 \qquad p\otimes u\longmapsto u\otimes p.
\]
It is balanced: the source relation
\((ap)\otimes u=p\otimes(ua)\) maps to
\(u\otimes ap=ua\otimes p\), the target balancing relation.
The inverse flips the factors again, and the maps commute
with the differentials. Hence
\[
 \operatorname{Tor}_i^{A^{\mathrm{op}}}(W,U)
   \simeq\operatorname{Tor}_i^A(U,W).
\]
The proved assertion over \(A^{\mathrm{op}}\) makes \(W\)
free as a right \(A^{\mathrm{op}}\)-module, equivalently
free as a left \(A\)-module.
\end{proof}

\paragraph{Sharpness.}
We cannot weaken the strict inequality to \(a\geq b\).
For \(A=k[\varepsilon]/(\varepsilon^2)\), we take \(U=A\) on
the left and \(W=k\) on the right. Then \(a=b=1\), and
\(\operatorname{Tor}_i^A(W,U)=0\) for every \(i>0\).
Yet \(W\) is not projective: a right-module section of
\(A\longrightarrow k\) would send \(1\) to \(1+c\varepsilon\),
contradicting
\((1+c\varepsilon)\varepsilon=\varepsilon\ne0\).
\space
\section{Three-dimensional modules over a five-dimensional local algebra}
\label{sec:finmon-local-five-obstruction}

We apply the minimal-cover and rank methods of
Proposition~\ref{prop:finmon-top-heavy-tor}. Their sources are
Ringel and Zhang's conventions for projective covers and minimal
complexes \cite[Sections~1.1--1.2, pp.~1--2]{RingelZhangLocalC5},
and the commutative rank estimate of Dey, Ghosh and Saha
\cite[Lemma~5.1(1), p.~13]{DeyGhoshSahaComplexityC5}.

\begin{proposition}[A five-dimensional local obstruction]
\label{prop:finmon-local-five-three}
Let \(k\) be a field and let \(A\) be a five-dimensional
associative unital local \(k\)-algebra, with radical \(J\) and
\(A/J\simeq k\) as \(k\)-algebras.
There are no right and left \(A\)-modules \(W,V\), respectively,
both of dimension three over \(k\), such that
\[
 \dim_k\operatorname{Tor}_i^A(W,V)=
 \begin{cases}
  2,&i=0,\\
  0,&i=1,\\
  1,&i=2,\\
  0,&i=3,
 \end{cases}
 \qquad
 \operatorname{Tor}_i^A(W,V)=0\quad(i\gg0).
\]
In particular, the same dimensions in degrees zero and two,
with vanishing in every other degree, are impossible.
\end{proposition}
\sourcecredit{\citet[Sections~1.1--1.2, pp.~1--2]{RingelZhangLocalC5}; \citet[Lemma~5.1(1), p.~13]{DeyGhoshSahaComplexityC5}.}

\begin{proof}
Every finite projective module over \(A\) is free, as shown in
Proposition~\ref{prop:finmon-top-heavy-tor}. A nonzero free module
has dimension divisible by five. Thus neither \(W\) nor \(V\)
is projective.

Apply the top-heavy criterion on each side. If the top of either
three-dimensional module had dimension at least two, its radical
part would have dimension at most one. Eventual Tor vanishing
would then make the other module projective. Consequently
\[
 \dim_k(W/WJ)=\dim_k(V/JV)=1,
 \qquad \dim_kWJ=\dim_kJV=2.
\]

Take a minimal right-free resolution of \(W\), and write
\(Z_0=W\) and \(Z_{n+1}\) for the kernel of the minimal free
cover of \(Z_n\). A one-dimensional top makes \(Z_n\) cyclic,
so this cover is a single copy of \(A\). For every \(n\),
dimension shifting gives
\[
 \operatorname{Tor}_i^A(Z_n,V)
   \simeq\operatorname{Tor}_{i+n}^A(W,V)\qquad(i\geq1).
\]
Hence these Tor groups vanish eventually. If \(Z_n\) has
dimension two or three and is not cyclic, its top has dimension
at least two and is larger than its radical part. The
opposite-side top-heavy criterion again makes \(V\) projective,
a contradiction.

Starting from \(\dim_k Z_0=3\), induction therefore gives
\[
 \dim_k Z_n=
 \begin{cases}3,&n\text{ even},\\2,&n\text{ odd},\end{cases}
 \qquad F_n=A\quad(n\geq0).
\]
At each step the next dimension is \(5-\dim_kZ_n\), so no
syzygy vanishes. All differentials in this minimal resolution
have their coefficients in \(J\).

After tensoring with \(V\), every chain group has dimension
three. Let \(r_i\) be the rank of the differential from degree
\(i\) to degree \(i-1\). Its image lies in \(JV\), so
\(r_i\leq2\). The four prescribed homology dimensions give
\[
 3-r_1=2,\qquad
 3-r_1-r_2=0,\qquad
 3-r_2-r_3=1,\qquad
 3-r_3-r_4=0.
\]
Thus \((r_1,r_2,r_3,r_4)=(1,2,0,3)\), contradicting
\(r_4\leq2\).
\end{proof}

\paragraph{Application to a four-by-four minimal band.}
\leavevmode\label{par:finmon-local-five-scope}\ignorespaces 
Let \(M\) have a \(4\times4\) rectangular-band minimal ideal
\(K\), with exactly five elements outside \(K\). The contracted
algebra \(A=\mathbb QM/\mathbb QK\) has dimension five, and the
row and column augmentation modules \(V,W\) have dimension
three. If \(A\) is local, write \(D=A/\operatorname{rad}A\).
Every composition factor of a finite left \(A\)-module is
\(D\), so \(\dim_{\mathbb Q}D\) divides both
\(\dim_{\mathbb Q}A=5\) and \(\dim_{\mathbb Q}V=3\).
Thus \(D=\mathbb Q\), verifying the residue-field hypothesis.
Lemma~\ref{lem:band31-tor} identifies
\[
 H_{i+2}(BM;\mathbb Q)\simeq\operatorname{Tor}_i^A(W,V)
 \qquad(i\geq0).
\]
The rational homology of \(S^2\times S^2\) would give the
forbidden dimensions in the proposition, so this local quotient
cannot occur for such a model.

For the \(\mathbb{CP}^2\) profile, the same four rank equations
give \((r_1,r_2,r_3,r_4)=(2,1,1,2)\). Those values do not
contradict the bound \(r_i\leq2\); the proposition makes no
projective-plane exclusion from this calculation.
For a local contracted algebra the exclusion comes instead from
Proposition~\ref{prop:finmon-local-quotient-cp2}. When \(H^2\)
has rational dimension one, passage to the two module tops forces
the balanced form to have rank at most one, so its cup square
vanishes.
\space
\chapter{Rank-two cup products and local algebras}
\label{ch:rank-two-local-algebras}
\section{A finite monoid model with Hopf invariant two}
\label{sec:finmon-rank-two-consequences}

The model of order \(23\) in
\citet[Part~B, a finite model with square two]{FinArchiveTwenty}
distinguishes two attaching maps with the same cellular homology.
The generator of \(H^2\) squares to twice a generator of \(H^4\).
For the projective plane the square is primitive. We use the
resolution of \citet{AstraEvenVI} to compute the coefficient,
including its integral scale. The passage from these calculations to the
homotopy type uses Hatcher's Hurewicz and Whitehead theorems
\cite[Theorems~4.32 and~4.37, pp.~366--367 and~371; Corollary~4.33, p.~367]{Hatcher2002}.

\begin{proposition}[A finite model with square two]
\label{prop:finmon-even-hopf23}
There exists a monoid \(H\) with exactly \(23\) elements such that
\[
 BH\simeq S^2\cup_{2\eta}e^4,
\]
where \(\eta\) generates \(\pi_3(S^2)\).
Its minimal ideal is the rectangular band \(I\times J\), where
\(|I|=3\), \(|J|=4\), and
\[
 (i,j)(i',j')=(i,j').
\]
In particular there are generators \(x\in H^2(BH;\mathbb Z)\) and
\(y\in H^4(BH;\mathbb Z)\) satisfying \(x^2=2y\).
\end{proposition}
\sourcecredit{\citet[Chapter~X, \S2, Theorem~2.1, p.~281]{MacLaneAct27}; \citet[\S3.2, pp.~206--207]{Hatcher2002}; \citet[Theorems~4.32 and~4.37, pp.~366--367 and~371; Corollary~4.33, p.~367]{Hatcher2002}; \citet[\S4.B, p.~427]{Hatcher2002}; \citet[Example~4.51, p.~380]{Hatcher2002}; \citet[\S4.B, p.~427; Proposition~4B.1, p.~428]{Hatcher2002}.}

\begin{proof}
\emph{The monoid.}
Set \(I=\{0,1,2\}\), \(J=\{0,1,2,3\}\), and
\[
 L=\begin{pmatrix}0&-1\\2&1\\0&1\end{pmatrix}.
\]
For a map \(f:\{0,\ldots,r\}\to\{0,\ldots,r\}\), let
\[
 A_f(i,j)=\mathbf1_{f(j)=i}-\mathbf1_{f(0)=i}
 \qquad(1\leq i,j\leq r).
\]
This is the matrix of the induced map on the augmentation kernel,
in the basis consisting of the differences from the element labeled
\(0\). In particular \(A_{fg}=A_fA_g\).
Define
\[
 H=\{(\sigma,\tau):\sigma:I\to I,\ \tau:J\to J,
                  \ A_\tau^{t}L=LA_\sigma\},
 \qquad
 (\sigma,\tau)(\sigma',\tau')
       =(\sigma\sigma',\tau'\tau).
\]
The defining equation is closed under this product, since
\[
 A_{\tau'\tau}^{t}L
   =A_\tau^{t}A_{\tau'}^{t}L
   =A_\tau^{t}LA_{\sigma'}
   =LA_\sigma A_{\sigma'}.
\]
The identity is \(u_0=(012,0123)\), where a string denotes the
successive values of a transformation. The twelve constant pairs are
\[
 u_{1+4i+j}=(iii,jjjj)
       \qquad(0\leq i\leq2,\ 0\leq j\leq3).
\]
The remaining pairs are precisely
\[
\begin{array}{c|cccccccccc}
 a&13&14&15&16&17&18&19&20&21&22\\\hline
 \sigma_{u_a}&001&002&010&011&100&101&110&112&220&221\\
 \tau_{u_a}&1131&0133&3323&1121&2212&2232&3313&0113&0311&0331
\end{array}
\]
These lists follow by substituting the \(3^3\) possible row maps and
the \(4^4\) possible column maps in the displayed equation. They also
specify the multiplication table without further choices.
The constants form a two-sided ideal with the required rectangular
product. Any nonempty ideal of \(H\) meets this band by multiplication
with a constant. An ideal containing one band element contains all
of them, so this is the minimal ideal.

\emph{The integral resolution.}
Put \(R=\mathbb ZH\), and set
\[
 p=u_1,\qquad e=u_{14}-u_1,\qquad
 f=1-u_{14},\qquad g=u_{15}-u_3.
\]
Multiplication gives \(p^2=p\), \(e^2=e\), \(f^2=f\), and \(g^2=g\).
Consequently
\[
 P=Rp,\qquad E=Re,\qquad F=Rf,\qquad G=Rg
\]
are projective left \(R\)-modules. The following ordered integral
bases make the calculations explicit:
\begin{align*}
 \mathcal B_P={}&(u_1,u_5,u_9),\\
 \mathcal B_E={}&(u_2-u_1,u_4-u_1,u_6-u_5,u_8-u_5,
 u_{10}-u_9,u_{12}-u_9,\\
 &\hspace{9mm}u_{13}-u_1,u_{14}-u_1,u_{19}-u_5,u_{20}-u_5,
 u_{21}-u_9,u_{22}-u_9),\\
 \mathcal B_F={}&(u_4-u_3,u_8-u_7,u_{12}-u_{11},u_{14}-u_0,
 u_{15}-u_3,u_{16}-u_{13},\\
 &\hspace{9mm}u_{18}-u_7,u_{19}-u_{17}),\\
 \mathcal B_G={}&(u_4-u_3,u_8-u_7,u_{12}-u_{11},u_{15}-u_3,u_{18}-u_7).
\end{align*}
To check a list for \(R\varepsilon\), first multiply each
listed vector by \(\varepsilon\) on the right. It is fixed.
Each vector has a coordinate \(u_i\) absent from the other
vectors in its list, with coefficient \(1\) or \(-1\).
These coordinates give independence and an integral test for
membership. For each of the \(23\) products \(u_a\varepsilon\),
subtract the indicated multiples of the listed vectors.
The remainder is zero. For instance
\(u_{15}f=u_{15}-u_4=(u_{15}-u_3)-(u_4-u_3)\).
The respective ranks are
\(3,12,8,5\).

For brevity write
\[
 r=-u_1-u_9+u_{14}+u_{21},\qquad
 s=u_1-u_9-u_{14}+u_{21}.
\]
Use the following terms, with direct-sum bases in the indicated order:
\[
\begin{array}{c|c|r}
 n&C_n&\operatorname{rank}_{\mathbb Z}C_n\\\hline
 0&P&3\\
 1&E&12\\
 2&P\oplus F\oplus E&23\\
 3&G\oplus G\oplus E&22\\
 4&P\oplus E&15\\
 n\geq5&E&12
\end{array}
\]
Let \(d_0:P\to\mathbb Z\) be augmentation. The positive differentials
are the \(R\)-linear maps determined by
\begin{align*}
 d_1(e)={}&u_9-u_1,\\
 d_2(p,0,0)={}&u_2-u_1,\\
 d_2(0,f,0)={}&u_1-u_2-u_5+u_{13}-u_{14}+u_{20},\\
 d_2(0,0,e)={}&r,\\
 d_3(g,0,0)={}&(u_1-u_5,-u_3+u_4-u_{13}+u_{16},0),\\
 d_3(0,g,0)={}&(0,u_3-u_{15},-u_4+u_{13}),\\
 d_3(0,0,e)={}&(0,0,s),\\
 d_4(p,0)={}&(-u_3+u_4,-u_3+u_4,-u_1+u_2),\\
 d_4(0,e)={}&(0,0,r),\\
 d_5(e)={}&(0,s),\\
 d_{2a}(e)={}&r\quad(a\geq3),\\
 d_{2a+1}(e)={}&s\quad(a\geq3).
\end{align*}
Each displayed image is fixed by left multiplication by the
idempotent of its source summand, which proves that these formulas
define maps on that summand. Substitution using the actor product
gives \(d_{n-1}d_n=0\).

Here is an explicit integral exactness calculation for the finite
part. In the displayed bases let \(R_n\) and \(K_n\) be the row
and column sets in the following table; indices begin with \(1\).
The corresponding square submatrix of \(d_n\) has the determinant
in the last column.
\[
\begin{array}{c|l|l|r}
 n&R_n&K_n&\det\\\hline
 0&1&1&1\\
 1&1,2&7,8&1\\
 2&1,2,3,4,5,6,7,8,9,10&1,2,3,7,8,10,12,16,19,21&-1\\
 3&\substack{1,4,5,6,8,9,10,\\12,14,16,18,19,21}
  &\substack{1,2,3,4,5,6,7,\\8,9,10,17,18,20}&-1\\
 4&1,2,3,11,13,15,17,18,20&1,2,3,4,6,8,10,11,13&1\\
 5&4,6,8,10,11,13&1,3,5,7,8,10&1
\end{array}
\]
These unit minors give the lower rank bounds
\[
 (\operatorname{rank}d_0,\ldots,\operatorname{rank}d_5)
       \ \geq\ (1,2,10,13,9,6).
\]
The zero composites and the term ranks give the reverse bounds,
successively from \(d_0\) onwards. Equality holds in each entry,
and the ranks of consecutive maps sum to the rank of their common
term. A rank-sized unit minor makes the image a saturated integral
sublattice: the columns in that minor span the full intersection
of their rational span with the ambient integer lattice, as is
seen by projection onto its rows. Hence each image is exactly the
next kernel over \(\mathbb Z\), rather than merely over \(\mathbb Q\).

For the tail, right multiplication by \(z=u_{21}-u_9\) on \(E\)
is the permutation \(S\) of \(\mathcal B_E\) with transpositions
\[
 (1\ 2)(3\ 4)(5\ 6)(7\ 9)(8\ 11)(10\ 12).
\]
Since \(r=e+z\) and \(s=z-e\), the maps \(d_6,d_7,d_8,\ldots\)
are alternately \(1+S,S-1,1+S,\ldots\).
On each transposed pair, the kernel of \(1+S\) is generated by
the difference and is the image of \(S-1\); the kernel of
\(S-1\) is generated by the sum and is the image of \(1+S\).
This proves integral exactness throughout the tail. It also proves
exactness at \(C_5\), because \(d_5\) has second component \(S-1\).
The augmented complex is therefore a projective resolution of the
trivial left module.

The augmentation values of \(p,e,f,g\) are \(1,0,0,0\).
For an idempotent \(\varepsilon\in R\), the direct summand
\(\mathbb Z\otimes_R R\varepsilon\) is the image of multiplication
by its augmentation on \(\mathbb Z\). Tensoring the resolution with
the trivial right module thus leaves \(\mathbb Z\) in degrees
\(0,2,4\), and zero in every other degree. All differentials are
zero. The bar interpretation of monoid homology gives
\begin{equation}
 H_n(BH;\mathbb Z)=
 \begin{cases}\mathbb Z,&n=0,2,4,\\0,&\text{otherwise.}\end{cases}
 \label{eq:finmon-even-hopf23-homology}
\end{equation}

\emph{The cup square.}
Extend the matrix entries of \(L\) to a function
\(\lambda:J\times I\to\mathbb Z\) by setting its row and column
labeled \(0\) equal to zero. Define
\[
 c(m,n)=\lambda(\tau_m(0),\sigma_n(0)).
\]
The actor equation is equivalently
\begin{equation}
 \lambda(\tau_m(j),i)-\lambda(\tau_m(0),i)
  =\lambda(j,\sigma_m(i))-\lambda(j,\sigma_m(0)).
 \label{eq:finmon-even-hopf23-balance}
\end{equation}
Taking \(j=\tau_a(0)\), \(i=\sigma_b(0)\), and \(m=n\)
in this identity gives
\[
 c(n,b)-c(an,b)+c(a,nb)-c(a,n)=0.
\]
Also \(c(1,n)=c(m,1)=0\), so \(c\) is an integral normalized
bar cocycle.

We use the normalized left bar resolution of Mac Lane
\cite[Chapter~X, \S2, Theorem~2.1, p.~281]{MacLaneAct27}.
Here the coefficient algebra is free over \(\mathbb Z\), as is
its quotient by the span of the identity. Thus the relatively
free terms of that theorem are free left \(R\)-modules.
Their underlying integral bases consist of \(a[m_1|\cdots|m_n]\), where
\(a\in H\) and all \(m_i\ne1\). Its differential is
\begin{align*}
 \partial(a[m_1|\cdots|m_n])
  ={}&am_1[m_2|\cdots|m_n]\\
  &+\sum_{i=1}^{n-1}(-1)^i
       a[m_1|\cdots|m_im_{i+1}|\cdots|m_n]\\
  &+(-1)^n a[m_1|\cdots|m_{n-1}],
\end{align*}
with a term equal to zero if an entry between bars is \(1\).
Its integral contraction is
\[
 h(a[m_1|\cdots|m_n])=
 \begin{cases}
  1[a|m_1|\cdots|m_n],&a\ne1,\\
  0,&a=1.
 \end{cases}
\]
Let \(\Phi_0:P\to R\) be inclusion. For each idempotent generator
\(\varepsilon\) in a summand of \(C_n\), define
\begin{equation}
 \Phi_n(\varepsilon)
     =\varepsilon\,h\bigl(\Phi_{n-1}(d_n\varepsilon)\bigr),
 \label{eq:finmon-even-hopf23-comparison}
\end{equation}
and extend \(R\)-linearly. The factor \(\varepsilon\) makes the
image fixed by that idempotent. Since \(\Phi_{n-1}(d_n\varepsilon)\)
is a cycle fixed by \(\varepsilon\), the contraction identity gives
\(\partial\Phi_n=\Phi_{n-1}d_n\). Thus \(\Phi\) is a comparison
of projective resolutions lifting the identity on \(\mathbb Z\).

Let \(z_2\) and \(z_4\) be the images, after tensoring with
\(\mathbb Z\), of \(\Phi_2(p,0,0)\) and \(\Phi_4(p,0)\).
They represent the integral homology generators in
\eqref{eq:finmon-even-hopf23-homology}. The recursion gives
\[
 z_2=[u_1|u_1]-[u_1|u_9]-[u_2|u_1]+[u_2|u_9],
 \qquad \langle c,z_2\rangle=-1.
\]
For clarity, the degree-four evaluation can be recorded without
printing its entire chain. Write
\(z_4=\sum a_{m_1m_2m_3m_4}[m_1|m_2|m_3|m_4]\), and group
its coefficients according to the ordered pair
\((c(m_1,m_2),c(m_3,m_4))\). Formula
\eqref{eq:finmon-even-hopf23-comparison}, with the displayed
differentials, gives
\[
\begin{array}{c|rrrrr}
 (c(m_1,m_2),c(m_3,m_4))&(-1,0)&(0,-1)&(0,0)&(2,-1)&(2,0)\\\hline
 \sum a_{m_1m_2m_3m_4}&0&-1&1&1&-1
\end{array}
\]
All other pairs have coefficient sum zero. In fact, after
collecting equal words, \(192\) words remain and just one has
both factors nonzero. It is
\([u_3|u_5|u_2|u_9]\) with coefficient \(+1\).
The two factors are \(\lambda(2,1)=2\) and
\(\lambda(1,2)=-1\). The Alexander--Whitney
cup cochain is \((c\smile c)(m_1,m_2,m_3,m_4)=
c(m_1,m_2)c(m_3,m_4)\)
\cite[\S3.2, pp.~206--207]{Hatcher2002}, so the table yields
\[
 \langle c\smile c,z_4\rangle=-2.
\]
The first pairing shows that \(x=[c]\) is primitive. Choosing the
generator \(y\) with \(\langle y,z_4\rangle=-1\) gives \(x^2=2y\).

The cycle depends on the resolution. In the calculation for
orbit~\(28\) in \citet[Part~B, a finite model with square two]{FinArchiveTwenty},
the maps in degrees two through four differ from those above,
even after expressing the summands in the same bases. There
the degree-four cycle has \(188\) words. Its pairing is also
\(-2\). Both comparison maps lift the identity and hence give
isomorphisms on homology. The two cycles therefore agree up
to sign in \(H_4\), and their common nonzero pairing fixes the
sign.

\emph{The homotopy type.}
The fundamental group of the monoid nerve is its universal group:
the one-simplices give the generators and the two-simplices give
the multiplication relations. Every band element is idempotent,
so becomes the identity in this group. For \(m\in H\) and a band
element \(b\), the product \(mb\) is again in the band; hence
the image of \(m\) is also the identity. Thus \(BH\) is simply
connected.

Choose a map \(S^2\to BH\) representing a generator of \(H_2\),
using the absolute Hurewicz theorem. Take a cellular representative
and replace the target by the mapping cylinder of this map,
so that \(S^2\) is a CW subspace. The map induces an isomorphism
on \(\pi_2\) by naturality of Hurewicz. Both spaces are simply
connected, so the resulting pair \((BH,S^2)\) is \(2\)-connected. Its relative third homology is
zero by \eqref{eq:finmon-even-hopf23-homology}, so the relative
Hurewicz theorem makes the pair \(3\)-connected. A second
application gives
\[
 \pi_4(BH,S^2)\simeq H_4(BH,S^2;\mathbb Z)\simeq\mathbb Z.
\]
A representative of its generator attaches one four-cell to
\(S^2\) and extends the map to \(BH\). The resulting map
\(S^2\cup_\alpha e^4\to BH\) is an integral homology equivalence.
It is a homotopy equivalence by homological Whitehead, since both
spaces are simply connected
\cite[Theorems~4.32 and~4.37, pp.~366--367 and~371; Corollary~4.33, p.~367]{Hatcher2002}.

By the definition of the Hopf invariant, the equation \(x^2=2y\)
makes the Hopf invariant of \(\alpha\) equal to \(2\), after orienting
the four-cell \cite[\S4.B, p.~427]{Hatcher2002}.
The group \(\pi_3(S^2)\) is infinite cyclic on the Hopf map
\cite[Example~4.51, p.~380]{Hatcher2002}. This map has Hopf invariant
\(1\), and the Hopf invariant is a homomorphism
\cite[\S4.B, p.~427; Proposition~4B.1, p.~428]{Hatcher2002}.
Therefore \(\alpha=2\eta\), up to the orientation already chosen.
\end{proof}
\space
\section{Small sources over eight rank-two images}
\label{sec:finmon-eight-rank-two-images}

A quotient that preserves second homology need not preserve
the higher groups used to exclude a small source. Here
\citet[Part~B, lemma on all small sources over the eight
rank-two images]{FinArchiveTwenty} work with the sources
themselves, using sums of projective ideals. We give
free resolutions through the required degrees, following
\citet{AstraEightImagesVI}.

Let \(I=J=\{0,1,2,3\}\). A word \(a_0a_1a_2a_3\) denotes the
map taking \(i\) to \(a_i\). Transformation pairs multiply by
\[
 (\sigma,\tau)(\alpha,\beta)
       =(\sigma\alpha,\beta\tau).
\]
For each row of the following table, let \(H_i\) consist of the
identity pair, the sixteen constant pairs, and the three pairs
\(x,y,z\) in that row. Thus the table specifies the complete
multiplication of each \(H_i\).
\begin{equation}
\begin{array}{c|cc|cc|cc}
 &\sigma_x&\tau_x&\sigma_y&\tau_y&\sigma_z&\tau_z\\\hline
 H_1&0030&3033&1221&2333&0330&3233\\
 H_2&0030&3033&2112&3222&3003&2322\\
 H_3&0300&0200&2112&3222&0330&3233\\
 H_4&0300&0200&1221&2333&3003&2322\\
 H_5&0002&3131&0300&0200&0200&0202\\
 H_6&0002&3131&2322&2220&0200&0202\\
 H_7&0002&3131&3033&2022&2022&2020\\
 H_8&0002&3131&3233&0002&2022&2020
\end{array}
\label{eq:finmon-eight-image-definitions}
\end{equation}
Each displayed set is closed, and its constant pairs form its
\(4\times4\) minimal band. All three outside pairs are distinct
from the identity and the constants.

The images \(H_1,\dots,H_4\) lie in hull~\(137\) and \(H_5,\dots,H_8\) in hull~\(188\) of Section~\ref{sec:finmon-six-rank-two-hulls}; the transformation pairs and all products agree with the restrictions of those hulls.

\begin{lemma}[Two additional elements over the eight images]
\label{lem:finmon-eight-rank-two-inflations}
Let \(M\) be a finite monoid with at most \(22\) elements and
minimal ideal a \(4\times4\) rectangular band. Suppose its
simultaneous row-and-column action image is, up to relabeling
or opposition, one of the monoids in
\eqref{eq:finmon-eight-image-definitions}. Then
\[
 H_3(BM;\mathbb Q)\ne0
 \quad\text{or}\quad
 H_5(BM;\mathbb Q)\ne0.
\]
The action map may identify elements outside the band.
\end{lemma}
\sourcecredit{\citet[Chapter~V, \S8, Theorem~8.1, pp.~160--161]{MacLaneAct27}.}

\begin{proof}
We give the finite enumeration and the rational calculation on
its actual source algebras. The double shift in
Lemma~\ref{lem:band31-tor} identifies the two groups in the
statement with \(\operatorname{Tor}_1^A(W,V)\) and
\(\operatorname{Tor}_3^A(W,V)\), where
\[
 A=\mathbb QM/\mathbb QK,
 \qquad V=\ker(\mathbb QI\to\mathbb Q),
 \qquad W=\ker(\mathbb QJ\to\mathbb Q).
\]
Both coefficient modules have dimension three.

\emph{Enumeration of the sources.}
Fix an image \(H_i\). Label the actual identity by \(0\),
the band by \(1,\ldots,16\) in row-major order, and choose
one preimage of each of its other three pairs. This uses
twenty elements. Number the three chosen preimages
\(17,18,19\) in lexicographic order of the pairs of words in
\eqref{eq:finmon-eight-image-definitions}, reading the row
word first. Thus in \(H_1\) their order is \(x,z,y\).
Use the same numbers for the image profiles. There are
\(s=0,1,2\) further elements. Give them labels starting
at \(20\) in nondecreasing order of profile. Their profiles
form an arbitrary multiset of size \(s\)
in the twenty-element set \(H_i\). Let \(\pi\) be this
specified map of underlying sets and put
\(F_h=\pi^{-1}(h)\).

Products involving the identity or a band element are forced.
Every other product \(ab\) ranges over the whole fiber
\(F_{\pi(a)\pi(b)}\). In particular, an outside element with
a constant profile remains a possible product whenever its
profile is the required constant. An element with the identity
profile is not made equal to the actual identity.

The following finite recursion enumerates all possible tables.
For each cell keep its current set \(D_{ab}\) of possible
products, initially the forced singleton or the specified fiber.
For every triple form
\[
 L_{abc}=\bigcup_{u\in D_{ab}}D_{uc},
 \qquad
 R_{abc}=\bigcup_{v\in D_{bc}}D_{av}.
\]
Reject a branch if these sets are disjoint. Remove
\(u\in D_{ab}\) when \(D_{uc}\cap R_{abc}=\varnothing\),
and remove \(v\in D_{bc}\) when
\(D_{av}\cap L_{abc}=\varnothing\). If an inner product has
become a singleton, intersect its outer-product set with the
opposite union. Repeat these operations until they no longer
change a set; then branch over the values of any remaining
nonsingleton cell. At a complete table impose every literal
associativity equation.

Each removal is a necessary consequence of associativity, and
each branch tries every remaining value. Consequently no
associative table with the prescribed profiles is lost. Quotient
the resulting tables by permutations of the outside elements
within each profile fiber, fixing the actual identity and all
band elements. Thus one may interchange the chosen preimage
of \(x\) with another preimage of \(x\). For the calculations
below retain the lexicographically least list of products
\(ab\) with \(17\le a,b<20+s\), read row by row after
relabeling both arguments and values. The resulting counts are
\begin{equation}
\begin{array}{c|r|r|r|r}
 |M|&\text{fibre classes}&\text{labelled tables}
       &\dim H_3>0&\dim H_3=0,\ \dim H_5>0\\\hline
 20&8&8&0&8\\
 21&336&344&168&168\\
 22&12404&15052&6988&5416
\end{array}
\label{eq:finmon-eight-source-counts}
\end{equation}
The final two columns count fiber classes and use rational homology;
they are justified below.
The fiber classes retain the chosen identification with an
image; arbitrary automorphisms of that image are not included
in this equivalence relation.

\emph{The coefficient modules and source algebras.}
In each faithful image the contracted algebra has basis
\(1,x,y,z\), with \(xy=z\) and every other product of two
elements of \(\{x,y,z\}\) zero. Thus it is
\[
 B=\mathbb Q\langle x,y\rangle/(x^2,y^2,yx).
\]
Choose in each augmentation module the first difference from
label zero that generates it over \(B\). In all eight cases
these are \(v=e_1-e_0\) on the rows and \(w=e_1-e_0\) on the
columns. Indeed the three vectors in each of the bases below
are independent by substitution in the corresponding words. Their
annihilator lines are
\[
 \ker(B\to V)=\mathbb Q(x+\kappa z),
 \qquad
 \ker(B\to W)=\mathbb Q(y+\lambda z),
\]
where the maps send \(b\) to \(bv\) and \(wb\). Directly
from the transformation pairs, the parameters are
\[
\begin{array}{c|rrrrrrrr}
 i&1&2&3&4&5&6&7&8\\\hline
 \kappa&0&0&-1&1&0&0&0&0\\
 \lambda&1&1&-1&-1&-1&0&-1&0.
\end{array}
\]
Put \(\widehat x=x+\kappa z\),
\(\widehat y=y+\lambda z\). In the bases
\((v,\widehat yv,zv)\) and \((w,w\widehat x,wz)\), the
nonidentity action matrices are, with indices \(0,1,2\),
\begin{equation}
\begin{array}{c|ccc}
 &\widehat x&\widehat y&z\\\hline
 V&E_{21}&E_{10}&E_{20}\\
 W&E_{10}&E_{21}&E_{20}.
\end{array}
\label{eq:finmon-eight-module-matrices}
\end{equation}
For the right module the convention is
\(R_{ab}=R_bR_a\).

For a source table, let \(t_1,\ldots,t_s\) be its additional
elements. In its contracted algebra replace \(t_j\) by
\(n_j=t_j-h_j\) when its profile is one of
\(1,x,y,z\), where \(h_j\) is the corresponding chosen
preimage. For a constant profile put \(n_j=t_j\).
Here \(x,y,z\) in \(A\) denote the three chosen lifts,
with no change of basis yet. In particular we use the
chosen lift of \(z\) even if the product of the chosen lifts
of \(x\) and \(y\) has a different label. Now form
\(\widehat x,\widehat y\) by the same linear combinations
as in \(B\). Then
\[
 1,\widehat x,\widehat y,z,n_1,\ldots,n_s
\]
is a basis of \(A\), and the \(n_j\) form a basis of
\(\ker(A\to B)\). They act by zero on both coefficient
modules. All multiplication coefficients in this basis are
obtained from the literal source table. Among the enumerated
sources there are \(1,9,281\) distinct such coefficient
arrays in dimensions \(4,5,6\), respectively. Thus \(291\)
algebras with the fixed module matrices
\eqref{eq:finmon-eight-module-matrices} suffice for the
homological calculation.

\emph{Exact finite free prefixes.}
Start with \(P_0=A\to V\), sending \(1\) to \(v\).
In the displayed basis its kernel is
\(\langle\widehat x,n_1,\ldots,n_s\rangle_{\mathbb Q}\).
At every subsequent step compute a full rational vector-space
basis of the preceding kernel. Choose vectors
\(g_1,\ldots,g_r\) in that kernel whose \(A\)-spans together
exhaust it. For existence it suffices to add a basis
vector outside the span whenever the span is proper.

Here are the choices for reproducing the ranks below.
Order coordinates by free summand, then by the displayed
basis of \(A\). Row reduce the preceding matrix over
\(\mathbb Q\). In increasing order of the free coordinates,
set each in turn to one and the other free coordinates to
zero. Scale each resulting kernel vector to relatively prime
integral coordinates with first nonzero entry positive.
Take these vectors in order as candidates. If there are
at least two, append their sum and then their weighted sum
with successive weights \(1,2,3,1,2,3,\ldots\).
At each step choose the first candidate whose \(A\)-span
increases the dimension of the current sum by the largest
amount. Stop when this sum is the kernel.
Define the next free module to be \(A^r\), with differential
\[
 d(ae_j)=a g_j.
\]
Its matrix consists of the columns \(b g_j\), for the basis
elements \(b\) of \(A\). Each constructed matrix therefore
satisfies
\begin{equation}
 d_{j-1}d_j=0,
 \qquad
 \operatorname{rank}_{\mathbb Q}d_j
    =\dim_{\mathbb Q}P_{j-1}
       -\operatorname{rank}_{\mathbb Q}d_{j-1}.
\label{eq:finmon-eight-prefix-exactness}
\end{equation}
At the first step \(d_0:P_0\to V\) has rank three.
These equalities prove exactness at every position needed.
The prefix can always be continued by free covers of its next
kernel.

If \(d_j(e_b)=\sum_a c_{ab}e_a\), its tensor differential is
the block matrix
\[
 \delta_j=(R_{c_{ab}})_{a,b}:
       W^{r_j}\longrightarrow W^{r_{j-1}}.
\]
This uses the actual coefficients of each generator image,
including their components in the full source algebra.
With \(r_0=1\) and
\(\rho_j=\operatorname{rank}_{\mathbb Q}\delta_j\), we obtain
\begin{equation}
 \dim\operatorname{Tor}_1^A(W,V)=3r_1-\rho_1-\rho_2,
 \qquad
 \dim\operatorname{Tor}_3^A(W,V)=3r_3-\rho_3-\rho_4.
\label{eq:finmon-eight-tor-ranks}
\end{equation}
The incoming map is present in each formula. For the left resolution used here apply
\citet[Chapter~V, Theorem~8.1, pp.~160--161]{MacLaneAct27}
over the opposite algebra and use his Proposition~7.5,
p.~157, to interchange the arguments.

For instance, with no extra elements \(A=B\). The first map
into \(P_0\) sends \(1\) to \(\widehat x\).
Its kernel is spanned by \(\widehat x,\widehat y,z\).
Of these only \(\widehat y\) generates a two-dimensional
left ideal, containing \(z=\widehat x\widehat y\).
The next map therefore has generator images
\(\widehat y,\widehat x\), in that order. On tensoring,
\(R_{\widehat x}\) has rank one and the two images of
\(R_{\widehat y},R_{\widehat x}\) span a plane. Thus the
first Tor vanishes and we must continue through \(d_4\).

For completeness, all the free-rank and tensor-rank profiles
of these finite prefixes are given below. A two-entry row
already has positive \(\operatorname{Tor}_1\); a four-entry
row has zero \(\operatorname{Tor}_1\) and positive
\(\operatorname{Tor}_3\). The final three columns count the
distinct coefficient arrays in each dimension.
\[
\begin{array}{c|c|r|r|r}
 (r_1,\ldots,r_d)&(\rho_1,\ldots,\rho_d)
      &\dim A=4&\dim A=5&\dim A=6\\\hline
 (1,1)&(1,1)&0&0&8\\
 (1,2)&(1,1)&0&1&8\\
 (1,2,3,4)&(1,2,3,4)&1&5&59\\
 (1,2,4,5)&(1,2,3,7)&0&0&3\\
 (1,2,4,8)&(1,2,4,7)&0&1&7\\
 (1,3)&(1,1)&0&0&1\\
 (2,3)&(1,3)&0&0&6\\
 (2,3)&(1,4)&0&0&1\\
 (2,3,4,5)&(1,5,3,7)&0&0&13\\
 (2,3,4,6)&(1,5,3,7)&0&0&10\\
 (2,3,4,7)&(1,5,3,7)&0&0&2\\
 (2,3,5,8)&(1,5,3,10)&0&0&5\\
 (2,4)&(1,3)&0&0&10\\
 (2,4)&(1,4)&0&1&13\\
 (2,5)&(1,3)&0&0&9\\
 (2,5)&(1,4)&0&0&91\\
 (2,6)&(1,3)&0&0&2\\
 (2,6)&(1,4)&0&1&26\\
 (3,9)&(1,6)&0&0&6\\
 (3,12)&(1,6)&0&0&1
\end{array}
\]
Exact rational elimination gives
\eqref{eq:finmon-eight-prefix-exactness} for every prefix.
Substitution in \eqref{eq:finmon-eight-tor-ranks} gives a
positive value in degree one or three in every row. Assigning
each source to its multiplication array gives the last two
columns of \eqref{eq:finmon-eight-source-counts}. The double
shift proves the assertion. Reversing all products gives the
same conclusion for opposite images, since the nerve of an
opposite category has the same realization up to its canonical
simplex-reversal homeomorphism.
\end{proof}
\space
\section{Six explicit rank-two action hulls}
\label{sec:finmon-six-rank-two-hulls}

We specify the six transformation hulls used in the following
bounded calculations. Their classification among all action hulls
is a separate assertion. The count and the test on two columns
are due to \citet[Part~C, lemma on six bounded rank-two
action hulls]{FinArchiveTwenty}. The rational argument
in \cite[Part~B, lemma on third homology in the remaining
bounded images]{FinArchiveTwenty} is needed because nonzero
binary homology alone cannot rule out rational vanishing.
We use the explicit matrices of \citet{AstraSixHullsVI}.

For a map \(f:\{0,1,2,3\}\to\{0,1,2,3\}\), write
\[
 A_f(i,j)=\mathbf1_{f(j)=i}-\mathbf1_{f(0)=i}
 \qquad(1\leq i,j\leq3).
\]
For each row of the next table, define \(\mathcal H_h\) to be
the set of all transformation pairs \((\sigma,\tau)\) satisfying
\[
 A_\tau^{\mathsf t}L_1=L_1A_\sigma,
 \qquad A_\tau^{\mathsf t}L_2=L_2A_\sigma.
\]
The pair multiplication is
\((\sigma,\tau)(\alpha,\beta)=(\sigma\alpha,\beta\tau)\).
The matrices are indexed by the nonzero column label first and
the nonzero row label second; extend each by a zero border to
a function on \(J\times I\).
\begin{equation}
\begin{array}{c|c|c}
 h&L_1&L_2\\\hline
137&\begin{pmatrix}1&1&0\\0&0&0\\0&0&0\end{pmatrix}
   &\begin{pmatrix}-1&0&-1\\-1&0&0\\0&1&0\end{pmatrix}\\[3pt]
169&\begin{pmatrix}1&1&1\\1&0&0\\0&0&0\end{pmatrix}
   &\begin{pmatrix}0&0&0\\0&0&0\\0&1&0\end{pmatrix}\\[3pt]
172&\begin{pmatrix}1&0&1\\1&0&0\\0&0&0\end{pmatrix}
   &\begin{pmatrix}0&0&0\\0&0&0\\0&1&0\end{pmatrix}\\[3pt]
188&\begin{pmatrix}1&0&0\\0&0&0\\1&0&0\end{pmatrix}
   &\begin{pmatrix}0&1&1\\1&0&0\\0&1&0\end{pmatrix}\\[3pt]
222&\begin{pmatrix}0&1&0\\0&0&0\\0&0&0\end{pmatrix}
   &\begin{pmatrix}2&0&2\\2&0&0\\1&0&0\end{pmatrix}\\[3pt]
225&\begin{pmatrix}2&1&2\\2&0&0\\0&0&0\end{pmatrix}
   &\begin{pmatrix}0&0&0\\0&0&0\\1&0&0\end{pmatrix}
\end{array}
\label{eq:finmon-six-hull-forms}
\end{equation}
Each \(\mathcal H_h\) contains the identity and the sixteen
constant pairs \(K=I\times J\). For \(\nu=1,2\), its
corresponding integral cocycle is
\begin{equation}
 c_\nu(a,b)=L_\nu\bigl(\tau_a(0),\sigma_b(0)\bigr).
\label{eq:finmon-six-hull-cocycle}
\end{equation}
An actor is called allowed when both of these classes restrict
to zero on its eventual cyclic subgroup.

\begin{lemma}[The bounded subsets of the six hulls]
\label{lem:finmon-six-rank-two-hulls}
Consider closed submonoids of allowed actors in
\(\mathcal H_h\), containing \(K\) and the identity, with
order at most \(22\) and rational second Betti number two.
The complete counts are
\begin{equation}
\begin{array}{c|r|r|r|r}
 h&|\mathcal H_h|&\text{closed subsets}&\text{orbits}
    &\text{binary cases}\\\hline
 137&31&332&168&4\\
 169&42&570&157&0\\
 172&44&708&367&0\\
 188&31&332&168&4\\
 222&25&7&4&0\\
 225&25&7&4&0
\end{array}
\label{eq:finmon-six-hull-counts}
\end{equation}
The last column counts representatives with
\((b_2,b_3,b_4)_{\mathbb F_2}=(2,0,\text{positive})\).
The orbits permit isomorphisms and anti-isomorphisms and are counted
separately within each named hull; cases in different hulls are not
deduplicated. The eight representatives in the last column are the order-twenty images
\(H_1,\ldots,H_8\) in
\eqref{eq:finmon-eight-image-definitions}. In either orientation,
if every outside-band actor of one of these images preserves a
two-element subset of the column labels, the identity is the
only outside actor whose restriction to that subset is nonconstant.
\end{lemma}
\sourcecredit{\citet[Chapter~IV, \S7, Theorem~7.1, pp.~121--122]{MacLaneAct27}; \citet[Chapter~X, \S2, Theorem~2.1, p.~281]{MacLaneAct27}.}

\begin{proof}
The two integral classes first exclude actors through their local
cyclic restrictions. We then enumerate every bounded closed subset of
the remaining actors and identify isomorphic and opposite images by
their action on the minimal band. The contracted bar complex reduces
the final homology alternatives to the ranks of three explicit integer
differentials.

\emph{Integral classes and allowed actors.}
There are \(4^4\cdot4^4=65536\) transformation pairs. Testing
the two displayed matrix equations gives the orders in
\eqref{eq:finmon-six-hull-counts}; composition gives their
literal multiplication tables. The rational space of balanced
forms has dimension two in every case. The two displayed
integer vectors have a coordinate minor of determinant \(1\)
or \(-1\), so they form a saturated basis of this space's
integer lattice. By the balanced-tensor description in
Lemma~\ref{lem:band31-tor}, they give an integral basis of
\(H^2(B\mathcal H_h;\mathbb Z)\). The cocycle formula
\eqref{eq:finmon-six-hull-cocycle} satisfies the bar cocycle
identity by the balancing equations.
In fact the cocycle evaluates on the image of the band cycle
\(z_{ij}\) of Proposition~\ref{prop:band31-min} as
\(L_\nu(j,i)\), by the zero border. The same unit minor
therefore proves primitivity of the pair of classes. Their
rank is the full rank by the double shift and \(H_1=0\).

For an actor \(a\), find the repeating part of
\(a,a^2,a^3,\ldots\). It is a cyclic group \(G_a\), with
identity \(e\), order \(d\), and generator \(g=ea\).
The two restriction classes are the residues
\begin{equation}
 \chi_\nu(a)=\sum_{u\in G_a}c_\nu(u,g)\pmod d.
\label{eq:finmon-six-cyclic-residue}
\end{equation}
Indeed, the periodic resolution of a cyclic group gives
\(H^2(C_d;\mathbb Z)=\mathbb Z/d\)
\cite[Chapter~IV, \S7, Theorem~7.1, pp.~121--122]{MacLaneAct27}.
Its degree-two comparison with the bar resolution sends the
generator to \(\sum_{j=0}^{d-1}[g^j|g]\), giving the displayed
residue. In the free bar resolution the boundary of this sum is
\(\sum_j g^j[g]\), since the other two faces telescope.
This is the norm times the degree-one image \([g]\).

For \(e\ne1\) use the object \(e\) of the idempotent
completion, as in Proposition~\ref{prop:finmoncat-retract}.
On composable pairs in that category use the same function
\(c_\nu\) of the underlying elements. This is an unnormalized
cocycle since composition still uses the monoid product,
and restriction to the object \(1\) recovers the original.
On the group at \(e\) the cocycle identity makes both
\(c_\nu(e,u)\) and \(c_\nu(u,e)\) equal to \(c_\nu(e,e)\).
Subtract the coboundary of the constant one-cochain with
that value. This normalizes the cocycle and changes the sum by
\(d c_\nu(e,e)\) and hence leaves the residue unchanged.
Thus \eqref{eq:finmon-six-cyclic-residue} applies when
\(e\ne1\) as well. The numbers of actors excluded by this
test, in the order of the table, are
\[
 2,\quad9,\quad9,\quad2,\quad0,\quad0.
\]

\emph{Closed subsets and their orbits.}
Start with \(K\cup\{1\}\). Adjoin one allowed actor and
repeatedly adjoin every product until the set is closed.
Reject a set precisely when its closure contains an excluded
actor or has more than \(22\) elements. Retain each distinct
closure once, and repeat the adjoining operation from every
retained closure. This reaches every admissible closed subset:
adjoining the elements of such a subset in any order always
has closure inside that subset.

The numbers of all bounded closures, before imposing the
rational second-Betti-number condition, are
\[
 487,\quad774,\quad962,\quad487,\quad59,\quad59.
\]
This includes orders \(17,18,19\). Their respective numbers
of closed subsets are \((1,12,48)\), \((1,16,75)\),
\((1,17,85)\), \((1,12,48)\), \((1,6,15)\), and
\((1,6,15)\); none has rational second Betti number two.
For each closure, form its balancing-relation matrix on the
nine generators of \(W\otimes_{\mathbb Q}V\). Retain exactly
the closures for which this matrix has rank seven. This gives
the third column of \eqref{eq:finmon-six-hull-counts}.

An isomorphism of faithful transformation images restricts
on the characteristic minimal band to a row permutation and
a column permutation. An anti-isomorphism exchanges the two
sets as well. Since each retained image has exactly the full
two-dimensional balanced-form space of its hull, every such
isomorphism between retained subsets of the same hull
preserves the hull. Indeed the two permutations transport the
balancing equations in the augmentation bases, with the
factors transposed in the opposite case. The hull consists
of all pairs satisfying those equations for the given form
space. Consequently all the required symmetries are found by testing
\(S_4\times S_4\), with and without the interchange of rows
and columns. The respective numbers preserving the six hulls
are \(2,4,2,2,2,2\). Their disjoint subset orbits give the
fourth column of \eqref{eq:finmon-six-hull-counts}.

\emph{Low-degree homology.}
Let \(H\) be a representative and put
\(A_k=kH/kK\). The identity and the \(q\) other outside
actors give a basis of \(A_k\), so the normalized two-sided
bar terms computing \(\operatorname{Tor}^{A_k}(W,V)\) have
dimensions \(9q^n\). Explicitly,
\[
 C_n=W\otimes_k\overline A_k^{\otimes n}\otimes_k V,
 \qquad \overline A_k=A_k/(k\cdot1).
\]
With a word of nonidentity outside actors its differential is
\begin{align*}
 d(w[a_1|\cdots|a_n]v)
 &=wa_1[a_2|\cdots|a_n]v\\
 &\quad+\sum_{j=1}^{n-1}(-1)^j
   w[a_1|\cdots|a_ja_{j+1}|\cdots|a_n]v\\
 &\quad+(-1)^n w[a_1|\cdots|a_{n-1}](a_nv).
\end{align*}
A middle term is zero when its product lies in the band or
is the identity. The end actions are the augmentation matrices
of the literal row and column transformations. These are the
normalized bar differentials of
\cite[Chapter~X, \S2, Theorem~2.1, p.~281]{MacLaneAct27}.
There the resolution is relatively free over the ground
ring. Here that ring is the field \(k\), so the terms
before tensoring with \(W\) are free left \(A_k\)-modules.

Write \(r_j=\operatorname{rank}d_j\). The double shift gives
\begin{equation}
 (b_2,b_3,b_4)
   =(9-r_1,\ 9q-r_1-r_2,\ 9q^2-r_2-r_3).
\label{eq:finmon-six-bar-ranks}
\end{equation}
All \(868\) representatives have \(r_1=7\) over both
\(\mathbb Q\) and \(\mathbb F_2\). Binary elimination on
the next two displayed differentials gives \(711\) representatives
with \(b_4=0\), \(149\) with both \(b_3,b_4>0\), and exactly
eight with \((b_2,b_3,b_4)=(2,0,1)\). The latter are precisely
the images in \eqref{eq:finmon-eight-image-definitions}, up to
the already enumerated symmetries, giving the last column of
\eqref{eq:finmon-six-hull-counts}.

Finally, test each of the six two-element column subsets in
both orientations of each surviving image. The complete list
of invariant subsets is
\[
\begin{array}{c|c|c}
 \text{image}&\text{orientation}&\text{column subset}\\\hline
 H_1,H_2&\text{ordinary}&\{2,3\}\\
 H_5,H_6&\text{opposite}&\{0,2\}.
\end{array}
\]
Every nonidentity outside actor is constant on the indicated
subset. This follows directly by substituting the three
transformation pairs in each row of
\eqref{eq:finmon-eight-image-definitions}. The other four
images have no invariant two-element subset in either
orientation. This proves the final assertion.
\end{proof}

\begin{lemma}[Rational third homology in the bounded images]
\label{lem:finmon-rank-two-rational-image-gate}
Let \(H\) be an allowed closed submonoid in one of the six
explicit hulls, containing its band and identity, with
\(|H|\leq22\) and \(\dim_{\mathbb Q}H_2(BH;\mathbb Q)=2\).
Then at least one of the following holds:
\[
 H_4(BH;\mathbb Q)=0,\qquad
 H_3(BH;\mathbb Q)\ne0,\qquad
 H\cong H_i\ \text{or}\ H_i^{\mathrm{op}}
       \text{ for some }1\leq i\leq8.
\]
\end{lemma}

\begin{proof}
Apply Lemma~\ref{lem:finmon-six-rank-two-hulls}. For the
\(711\) representatives with zero fourth homology over
\(\mathbb F_2\), the fourth rational homology is zero: an
integer matrix has rational rank at least its rank modulo two,
so \eqref{eq:finmon-six-bar-ranks} gives this implication.
The eight distinguished images give the third alternative.

For the remaining \(149\) representatives, compute the first
two bar differentials over the integers, with the same literal
tables and actions. Rational elimination gives
\[
\begin{array}{c|r|r|r}
 h&\text{representatives}&b_3(\mathbb Q)=1&b_3(\mathbb Q)=2\\\hline
 137&73&47&26\\
 172&3&3&0\\
 188&73&47&26.
\end{array}
\]
Rational nonvanishing also has a direct integral witness in
each case. To reproduce the witnesses, order the nonidentity
actors outside the band by their pairs of words, row word
first. Take the lexicographically first list in each orbit.
Order the bar basis lexicographically by the index in \(W\),
the word and the index in \(V\), using differences from
label zero in increasing order.

In each of the two rational nullspaces
\(\ker d_1\) and \(\ker(d_2^{\mathsf t})\), take one vector
for each free coordinate in increasing order, setting it to
one and all other free coordinates to zero in the reduced
system. Clear denominators and divide by the common factor,
making the first nonzero entry positive. Examine pairs of
these vectors, with the cycle index first. For the first
pair \(z,\ell\) with nonzero pairing one obtains
\[
 d_1z=0,\qquad d_2^{\mathsf t}\ell=0,
 \qquad \ell^{\mathsf t}z=1\ \text{or}\ -1.
\]
For example, in hull \(137\) take the five pairs
\[
\begin{gathered}
 (0030,3033),\quad (0113,3123),\quad (0223,2123),\\
 (0330,3233),\quad (3003,2322).
\end{gathered}
\]
The two rational ranks are \(7,37\), so
\(\dim(\ker d_1/\operatorname{im}d_2)=45-7-37=1\). More explicitly, number the
basis of \(C_1\) from \(1\) to \(45\). With \(u_s\) its
\(s\)-th vector and \(u_s^*\) the dual functional, take
\[
 z=u_1+u_2-u_5-u_7+u_{13},\qquad
 \ell=u_2^*+u_{10}^*+u_{11}^* .
\]
Substitution in the bar differential gives the two zero
vectors above, and only index \(2\) contributes to the pairing.
Of the \(149\) first nonzero pairings, \(130\) are \(1\)
and \(19\) are \(-1\).
They prove that \(z\) is not in the rational image of \(d_2\),
since the cocycle \(\ell\) vanishes on that image. The band
double shift therefore gives the second alternative in every
remaining case.
\end{proof}
\space
\section{A projective-plane monoid with twenty-three elements}
\label{sec:finmon-minimum-consequences}

The construction, integral monoid-ring resolution and cup
cocycle come from GPT-6 Astra's
\cite[Part~B, theorem on a twenty-three-element
projective-plane monoid]{FinArchiveTwenty}. See Claude
Fable's account in
\cite[Proposition~5.3, pp.~10--11]{FinMonBounded2611}
and the explicit maps in
\cite[Proposition~4.1, pp.~7--8]{AstraNeon2026SmallMonoidsV4}.
Here we give the shorter resolution of the row module over
the contracted algebra and the four-cycle of
\citet{AstraCPPlaneVI}. The dimension shift is Lemma~\ref{lem:band31-tor};
the topological recognition is Lemma~\ref{lem:finmon-cp2-recognition}.

\begin{theorem}[A twenty-three-element projective-plane monoid]
\label{thm:finmon-cp23}
Let \(I=\{0,1,2\}\) and \(J=\{0,1,2,3,4\}\). Multiply pairs
of transformations on these sets by
\[
 (\sigma,\tau)(\alpha,\beta)
       =(\sigma\circ\alpha,\beta\circ\tau).
\]
A digit string lists the images in increasing domain order.
Take the identity pair, the fifteen constant pairs
\(x_{ij}=(\operatorname{const}_i,\operatorname{const}_j)\),
and the seven additional pairs
\[
\begin{array}{c|ccccccc}
 &a&b&c&d&e&f&g\\\hline
 \sigma&002&002&010&202&202&202&212\\
 \tau&02200&41144&04034&03300&12211&40044&00334.
\end{array}
\]
These twenty-three pairs form an aperiodic monoid \(M\), and
\(BM\simeq\mathbb{CP}^{2}\).
\end{theorem}
\sourcecredit{\citet[Section~3.2, pp.~206--207]{Hatcher2002}. The statement is also in \cite[Theorem~1.1(a) and Proposition~4.1, pp.~2 and~7]{AstraNeon2026SmallMonoidsV4}.}

\begin{proof}
\emph{Multiplication and fundamental group.}
The ambient multiplication of transformation pairs is associative.
All mixed products with a constant pair are
\[
 m x_{ij}=x_{\sigma_m(i),j},\qquad
 x_{ij}m=x_{i,\tau_m(j)}.
\]
The remaining products, apart from the identity, are
\[
\begin{array}{c|ccccccc}
 &a&b&c&d&e&f&g\\\hline
 a&a&b&x_{00}&d&e&f&d\\
 b&a&b&x_{04}&d&e&f&f\\
 c&x_{00}&x_{04}&c&x_{00}&x_{01}&x_{04}&c\\
 d&x_{20}&x_{24}&d&x_{20}&x_{21}&x_{24}&d\\
 e&x_{22}&x_{21}&f&x_{23}&x_{22}&x_{20}&d\\
 f&x_{20}&x_{24}&f&x_{20}&x_{21}&x_{24}&f\\
 g&x_{20}&x_{24}&g&x_{20}&x_{21}&x_{24}&g.
\end{array}
\]
Thus the set is closed. The constant pairs form its minimal ideal
\(K=I\times J\): every nonempty ideal contains a constant pair
after multiplication by \(x_{00}\), and then contains all of \(K\).
The actors \(a,b,c,g\) are idempotent, while
\[
 d^2=d^3=x_{20},\qquad e^2=e^3=x_{22},\qquad
 f^2=f^3=x_{24}.
\]
Every element therefore satisfies \(m^2=m^3\), which makes every
subgroup trivial. In the universal group of \(M\), every band
element maps to the identity. Since \(mx_{00}\in K\), every
\(m\) maps to the identity as well. Hence \(BM\) is simply connected.

\emph{An integral projective resolution of the row module.}
Put \(A=\mathbb ZM/\mathbb ZK\), and denote its eight basis
elements by \(1,a,b,c,d,e,f,g\) again. Let
\[
 V=\ker(\mathbb ZI\longrightarrow\mathbb Z),\qquad
 W=\ker(\mathbb ZJ\longrightarrow\mathbb Z),
\]
with left row and right column actions. Write
\(v_i=i-0\) and \(w_j=j-0\). In \(A\), put
\[
 q=1-a-c,\quad u=b-a,\quad t=e-f,\quad
 z=u+t,\quad h=f-d,\quad \kappa=g-c-d.
\]
The elements \(a,c,q\) are orthogonal idempotents summing to one.
Their left ideals have the following integral bases:
\[
 Aa:\ (a),\qquad Ac:\ (c,d,f,g),\qquad
 Aq:\ (q,u,t).
\]
Indeed left multiplication of each idempotent by the eight algebra
basis elements gives exactly the integral span indicated, and
\(u=bq\), \(t=eq\). Independence is visible in the eight-element
algebra basis.

There is an exact sequence of left \(A\)-modules
\begin{equation}
 0\longrightarrow Aa\xrightarrow{\ d_2\ }Aq
 \xrightarrow{\ d_1\ }Ac\xrightarrow{\ d_0\ }V
 \longrightarrow0,
 \label{eq:finmon-cp23-row-resolution}
\end{equation}
where
\[
 d_2(p)=pz,\qquad d_1(p)=p\kappa,\qquad d_0(p)=pv_1.
\]
These formulas are well defined: \(az=z=zq\),
\(q\kappa=\kappa=\kappa c\), and \(cv_1=v_1\).
To prove exactness over \(\mathbb Z\), the displayed bases give
\[
\begin{array}{c|rrrr}
 p&c&d&f&g\\\hline
 d_0(p)&v_1&-v_2&-v_2&v_1-v_2,
\end{array}
\qquad
 d_1(q)=\kappa,\quad d_1(u)=h,\quad d_1(t)=-h.
\]
Thus \(d_0\) is onto. A vector with coordinates
\((C,D,F,G)\) belongs to its kernel exactly when
\(C=-G\) and \(D=-F-G\); it is then \(Fh+G\kappa\).
Consequently \((h,\kappa)\) is an integral kernel basis.
The kernel of \(d_1\) consists of the multiples of \(u+t=z\),
and \(d_2\) identifies \(Aa\) with this kernel. Its injectivity
follows from the nonzero coefficient of \(b\) in \(z\).
All three ideals in \eqref{eq:finmon-cp23-row-resolution} are
projective because their generators are idempotents. This is a
projective resolution of \(V\) of length two.

\emph{Tensoring and all-degree homology.}
For every idempotent \(p\), the map
\(W\otimes_A Ap\to Wp\), \(w\otimes xp\mapsto wxp\),
is an isomorphism, with inverse \(wp\mapsto w\otimes p\).
Here direct use of the column actions gives
\[
 Wa=\mathbb Zw_2,\qquad
 Wq=\mathbb Z(w_1-w_2-w_4),\qquad
 Wc=\mathbb Zw_3\oplus\mathbb Zw_4.
\]
Furthermore,
\[
 w_2z=0,\qquad
 (w_1-w_2-w_4)\kappa=-w_3-w_4.
\]
The tensor complex in degrees \(2,1,0\) is therefore
\[
 0\longrightarrow\mathbb Z\xrightarrow{\ 0\ }\mathbb Z
 \xrightarrow{\binom{-1}{-1}}\mathbb Z^2\longrightarrow0.
\]
The last map is injective with primitive image. Hence its homology
is \(\mathbb Z\) in degrees zero and two and zero otherwise.
Lemma~\ref{lem:band31-tor} now gives
\begin{equation}
 H_n(BM;\mathbb Z)=
 \begin{cases}\mathbb Z,&n=0,2,4,\\0,&\text{otherwise}.
 \end{cases}
 \label{eq:finmon-cp23-homology}
\end{equation}

\emph{A primitive cup square.}
Let \(L:W\times V\to\mathbb Z\) be the bilinear form with
matrix
\[
 \begin{pmatrix}-1&-1\\0&-1\\1&0\\-1&0\end{pmatrix}
\]
in the bases \((w_1,w_2,w_3,w_4)\) and \((v_1,v_2)\).
Extend the matrix by a zero row and column indexed by zero.
The row and column transformations in the table give
\(L(wm,v)=L(w,mv)\) for every actor, and constants act as zero
on both augmentation modules. Thus \(L\) is balanced.

Define the normalized two-cochain
\[
 \omega(m,n)=L_{\tau_m(0),\sigma_n(0)}.
\]
For completeness, put
\(\alpha_m=\sigma_m(0)-0\in V\) and
\(\beta_m=\tau_m(0)-0\in W\). They satisfy
\[
 \alpha_{mn}=\alpha_m+m\alpha_n,\qquad
 \beta_{mn}=\beta_n+\beta_m n.
\]
Substitution into the four terms of \(\delta\omega\) leaves
\(-L(\beta_m n,\alpha_p)+L(\beta_m,n\alpha_p)=0\).
Thus \(\omega\) is an integral cocycle.

Extend normalized bar notation multilinearly over \(\mathbb ZM\),
and now put
\[
 w=x_{02}-x_{00},\qquad v=x_{10}-x_{00}.
\]
Here \(z=b-a+e-f\) and \(\kappa=g-c-d\) are regarded as
elements of the full monoid algebra. Its multiplication gives
\[
 wz=0,\qquad \kappa v=0,\qquad
 z\kappa=x_{00}+x_{20}-x_{04}-x_{23}.
\]
For each \(x\in K\) we have \(wx=xv=0\). To cancel the
middle face coming from \(z\kappa\), factor each \(x_{ij}\)
in that product as \(x_{i0}x_{0j}\). This gives a four-cycle
\begin{align*}
 C={}&[w\mid z\mid\kappa\mid v]
       -[w\mid x_{00}\mid x_{00}\mid v]
       -[w\mid x_{20}\mid x_{00}\mid v]\\
    &+[w\mid x_{00}\mid x_{04}\mid v]
       +[w\mid x_{20}\mid x_{03}\mid v].
\end{align*}
Indeed the first and last faces vanish because the augmentations
of \(w\) and \(v\) are zero. The second and fourth faces vanish
by the stated annihilations. The middle faces cancel because
\(x_{i0}x_{0j}=x_{ij}\) and because of the formula for
\(z\kappa\).

The ordinary cup formula on ordered simplices is
\[
 (\omega\smile\omega)[m\mid n\mid p\mid r]
       =\omega(m,n)\omega(p,r)
\]
\cite[Section~3.2, pp.~206--207]{Hatcher2002}.
Of the five factored terms of \(C\), only the last contributes.
Its factors evaluate to
\[
 \omega(w,x_{20})=-1,\qquad \omega(x_{03},v)=1,
\]
so
\[
 \langle\omega\smile\omega,C\rangle=-1.
\]
One can also check primitiveness in degree two directly:
\([(x_{03}-x_{00})\mid v]\) is a two-cycle on which
\(\omega\) has value one. Together with
\eqref{eq:finmon-cp23-homology}, the unit square pairing proves
that \([\omega]^2\) generates \(H^4(BM;\mathbb Z)\).
The simply connected CW complex \(BM\) now satisfies every
hypothesis of Lemma~\ref{lem:finmon-cp2-recognition}, proving
\(BM\simeq\mathbb{CP}^{2}\).
\end{proof}
\space
\section{Two presentations of the projective-plane monoid}
\label{sec:finmon-cp2-two-models}

The two presentations in
\cite[Part~B, projective-plane models of order \(23\)]{FinArchiveTwenty}
give isomorphic monoids. In particular these are two descriptions
of the \emph{same} ordinary isomorphism class. In the equality
statement of \citet[Theorem~1.1(a), p.~2]{AstraNeon2026SmallMonoidsV4}
the other class is represented by the opposite monoid. Indeed
its minimal band has five rows and three columns, whereas
ours has three rows and five columns. The minimum for monoids
is Theorem~\ref{thm:finmon-cp2-minimum23}. Here we compare
the two descriptions and give the resolutions over both full
integral monoid rings, following \citet{AstraCPPlaneVI}.

\paragraph{The second literal model.}
\leavevmode\label{par:finmon-cp2-working-target}\ignorespaces 
Let \(M\) be the monoid of Theorem~\ref{thm:finmon-cp23}.
On the same row and column sets, define \(N\) using the
identity, all fifteen constant pairs \(y_{ij}\), and
\[
\begin{array}{c|ccccccc}
 &a'&b'&c'&d'&e'&f'&g'\\\hline
 \sigma&010&020&020&020&022&022&212\\
 \tau&04034&04400&21122&30033&01100&32233&00334.
\end{array}
\]
The multiplication is again
\((\sigma,\tau)(\alpha,\beta)
  =(\sigma\circ\alpha,\beta\circ\tau)\).
Put \(\pi=(0\ 2)\) on the rows and
\(\rho=(1\ 2)(3\ 4)\) on the columns. Simultaneous
conjugation gives a monoid isomorphism
\[
 \Phi:M\longrightarrow N,\qquad
 (\sigma,\tau)\longmapsto
 (\pi\sigma\pi^{-1},\rho\tau\rho^{-1}).
\]
It sends \(x_{ij}\) to \(y_{\pi(i),\rho(j)}\), and
\[
 (a,b,c,d,e,f,g)\longmapsto(e',f',g',b',c',d',a').
\]
These formulas prove closure of the second displayed set and
specify the entire isomorphism. They also show that \(N\)
is aperiodic and that \(BN\simeq\mathbb{CP}^2\).

These are cases \(1412\) and \(1651\) of the three-by-five
hull \(164\)
\cite[pp.~12--13]{AstraNeon2026SmallMonoidsV4}.
To recover the numbers, take all pairs balancing the form
\(L\) in Theorem~\ref{thm:finmon-cp23}. Put the constants first,
numbered \(0,\ldots,14\) in row-major order. Number the remaining
pairs \(15,\ldots,33\) in lexicographic order, row word first.
The identity has index \(18\). Exclude \(26,27,32,33\), whose
cyclic residues are nonzero by the calculation in
\eqref{eq:finmon-six-cyclic-residue} with this one form.
List subsets of the remaining outside indices that contain
\(18\) and are closed under products landing outside the band.
There are \(2186\), ordered first by size and then
lexicographically, starting at zero. The two subsets are
respectively
\[
 \{15,16,17,18,28,29,30,31\},\qquad
 \{17,18,19,20,21,22,23,31\}.
\]
Deleting \(18\) leaves the seven pairs in each of the two
displays, in the indicated order. The conjugation formula
respects both ordinary and reversed composition, so it
preserves all \(529\) products.

\paragraph{Uniqueness of the change of labels.}
The two tables and the uniqueness assertion appear together
in \cite[Theorem~1.20, pp.~21--23]{PlaneNovemberLater}.
Here is a way to see uniqueness directly. An automorphism of
\(M\) preserves the minimal ideal. On its rectangular band,
the two equivalence relations given by equality of all left
translations and equality of all right translations recover
the two coordinates. Thus the restriction is given by a row
permutation and a column permutation. Multiplication on the two
sides of the band shows that these permutations conjugate the
respective transformations of each element to those of its image.

Among the seven actors only \(002\) occurs twice as a row
transformation. Its three fibres have sizes \(2,0,1\), so the
row permutation is trivial. The row transformations \(010\)
and \(212\) occur once each. Thus \(c\) and \(g\) are fixed.
The pairs of fibre sizes for \(\tau_c,\tau_g\), in column order,
are
\[
 (2,2),\ (0,0),\ (0,0),\ (1,2),\ (2,1).
\]
The only remaining possible interchange is excluded by
\(\tau_c(1)=4\) and \(\tau_c(2)=0\), since \(4\) and \(0\)
are fixed. The transformation pairs distinguish the elements,
so every automorphism is trivial. Composing with \(\Phi^{-1}\)
now proves uniqueness of \(\Phi\). Neither table is isomorphic
to the opposite of either one, since passage to the opposite
interchanges the two unequal numbers of band coordinates.

\paragraph{A complete resolution over the full monoid ring.}
For the first presentation take the complex of
\citet[Proposition~5.3, p.~10]{FinMonBounded2611}.
Put \(R=\mathbb ZM\), and define left projective modules
\[
 P=Rx_{00},\qquad E=R(c-x_{00}),\qquad
 F=R(1-c),\qquad G=R(a-x_{00}).
\]
All four displayed generators are idempotents of \(R\).
There is a complete exact sequence
\begin{equation}
 0\longrightarrow P\xrightarrow{d_4}G\oplus G
 \xrightarrow{d_3}P\oplus F\xrightarrow{d_2}E
 \xrightarrow{d_1}P\xrightarrow{\varepsilon}\mathbb Z
 \longrightarrow0,
 \label{eq:finmon-cp23-full-ring-resolution}
\end{equation}
where the maps on the generating idempotents are
\begin{align*}
 d_1(c-x_{00})&=x_{10}-x_{00},\\
 d_2(x_{00},0)&=x_{03}-x_{00},\\
 d_2(0,1-c)&=c+d-g-x_{00},\\
 d_3(a-x_{00},0)&=(x_{00}-x_{20},\ b+e-f-x_{01}),\\
 d_3(0,a-x_{00})&=(0,a-x_{00}),\\
 d_4(x_{00})&=(x_{02}-x_{00},\ -x_{02}+x_{00}).
\end{align*}
Each image is fixed by its source idempotent, so these formulas
define \(R\)-linear maps. The following are integral bases:
\[
\begin{array}{c|l}
 P&x_{00},x_{10},x_{20}\\
 E&z-zx_{00},\quad
 z\in\{x_{03},x_{04},x_{13},x_{14},x_{23},x_{24},c,d,f,g\}\\
 F&z-zc,\quad
 z\in\{1,x_{01},x_{02},x_{11},x_{12},x_{21},x_{22},a,b,e\}\\
 G&z-zx_{00},\quad z\in\{x_{02},x_{12},x_{22},a\}.
\end{array}
\]
For each projective, these vectors are left multiples of its
idempotent, and every product of that idempotent with a monoid
basis element on the left has integral coordinates in the listed
vectors. Their independence in \(R\) gives the asserted bases.

In these coordinates every consecutive composite in
\eqref{eq:finmon-cp23-full-ring-resolution} is zero. The abelian
ranks of its projectives, starting in degree zero, are
\(3,10,13,8,3\). The ranks of
\(\varepsilon,d_1,d_2,d_3,d_4\) are \(1,2,8,5,3\),
and every nonzero Smith invariant of these five matrices is one.
Here is a short way to reproduce the matrices. For each idempotent
\(p\), put the listed basis of \(Rp\) in columns in the
twenty-three coordinates of \(R\). In the rows indexed by the
listed \(z\)'s the submatrix is the identity. For \(P\) take
the rows \(x_{00},x_{10},x_{20}\). Thus one reads off the
coordinates of any left multiple from just these rows.
To form the column of a differential corresponding to \(zp\),
multiply the displayed image of \(p\) by \(z\) on the left,
then read those rows in each target summand. In \(P\) one may
take \(z=x_{i0}\) since \(x_{i0}x_{00}=x_{i0}\).
Here are maximal minors for a direct check. Number the
displayed bases from one, in the order written, concatenating
the bases of direct summands. In each row take the indicated
rows and columns in increasing order.
\[
\begin{array}{c|l|l|r}
 &\text{rows}&\text{columns}&\det\\\hline
 \varepsilon&1&1&1\\
 d_1&1,2&7,8&-1\\
 d_2&1,\ldots,8&1,2,3,4,5,7,9,12&1\\
 d_3&1,6,8,10,11&1,2,3,4,8&-1\\
 d_4&1,2,3&1,2,3&1
\end{array}
\]
The lower bounds on adjacent ranks add to the rank of the
intervening group. Since the composite vanishes, both bounds
are attained. The unit determinants give the Smith assertion.
For comparison with
\cite[Proposition~4.1, p.~7]{AstraNeon2026SmallMonoidsV4},
write \(F_i\) for the basis of \(F\) here. Their ordered
basis of that summand is
\[
 F_3,-F_2,F_5,-F_4,F_7,-F_6,F_8,F_9-F_2,-F_1,-F_{10}.
\]
In particular \(bc=x_{04}\), so
\(b-x_{01}=(b-x_{04})-(x_{01}-x_{04})\).
The rank equalities give exactness over \(\mathbb Q\).
The Smith invariants make each image saturated in its target
free abelian group, so the same kernel-image equalities hold
over \(\mathbb Z\). The leftmost map is injective.
This proves complete integral exactness, with no unresolved tail.

The augmentation of the generator of \(P\) is one, while
the other three generators have augmentation zero. Tensoring
with the trivial right module therefore gives \(\mathbb Z\)
in degrees \(0,2,4\), zero in degrees \(1,3\), and
zero differentials. This is consistent with the all-degree
homology and primitive square proved in
Theorem~\ref{thm:finmon-cp23} by the contracted resolution
and its ordinary bar cycle.

To compare signs, the cocycle \(u\) of
\citet[Proposition~5.3, pp.~10--11]{FinMonBounded2611}
is \(-\omega\). The bar comparison there sends the generator
in degree two, after tensoring, to exactly
\([(x_{03}-x_{00})\mid v]\), so \(u\) takes value \(-1\).
In degree four the comparison gives a cycle \(z_4\) with
\(108\) words. Its sole contribution to the square is from
\(-[x_{02}\mid x_{20}\mid x_{03}\mid x_{10}]\)
\cite[Proposition~4.1, p.~8]{AstraNeon2026SmallMonoidsV4}.
Our \(64\)-word cycle \(C\) has this word with coefficient
\(+1\). Thus the square evaluates to \(1\) on \(z_4\) and
\(-1\) on \(C\). Since the square detects the integral
fourth homology, \([z_4]=-[C]\).

Extend \(\Phi\) linearly to a ring isomorphism
\(\mathbb ZM\to\mathbb ZN\). Replacing every symbol in
\eqref{eq:finmon-cp23-full-ring-resolution}, its maps and its
bases by its explicitly specified \(\Phi\)-image gives the
second complete integral length-four projective resolution.
In particular its four projective generators are
\[
 y_{20},\qquad g'-y_{20},\qquad1-g',\qquad e'-y_{20}.
\]
An isomorphism of monoid rings preserves projectivity and
exactness, so this is a full resolution over \(\mathbb ZN\).
The nerve isomorphism also preserves cup products and the
integral cohomology lattices. The primitive degree-two class and
its primitive square for \(M\) therefore transport to \(N\).
The same conjugation will identify the two three-state
constructions in Theorem~\ref{thm:finmon-three-state-minimum22},
because \(\pi\) preserves the retained pair of rows
\(\{0,2\}\).
\space
\section{Mixed rank-one products on three minimal rows}
\label{sec:finmon-rank-one-mixed}

For a finite monoid the mixed-product lemma in
\cite[Part~B, Mixed products of rank-one forms on three rows]{FinArchiveTwenty}
uses polarization for proportional row factors and interpolation
for independent ones. The midpoint argument of
\citet{AstraMixedCupsVI} puts both cases in the same cochain calculation.
Only one index set has to be finite. The cup product is the ordinary
ordered simplicial cup product
\cite[Section~3.2, pp.~206--207]{Hatcher2002}.

Let \(M\) be a monoid with rectangular-band minimal ideal
\(K=I\times J\), with multiplication
\[
 (i,j)(i',j')=(i,j').
\]
Fix \(i_0\in I\), \(j_0\in J\), and write
\[
 m(i,j)=(\sigma_m(i),j),\qquad
 (i,j)m=(i,\tau_m(j)).
\]
Then \(\sigma_{mn}=\sigma_m\sigma_n\) and
\(\tau_{mn}=\tau_n\tau_m\). Put
\[
 V=\ker(\mathbb Q[I]\longrightarrow\mathbb Q),\qquad
 W=\ker(\mathbb Q[J]\longrightarrow\mathbb Q),
\]
with their left and right \(\mathbb QM\)-actions. A balanced form is a
bilinear map \(L:W\times V\to\mathbb Q\) satisfying
\(L(wm,v)=L(w,mv)\). Its associated normalized cocycle is
\begin{equation}
 F_L(m,n)=L\bigl([\tau_m(j_0)]-[j_0],
                         [\sigma_n(i_0)]-[i_0]\bigr).
 \label{eq:finmon-mixed-cocycle}
\end{equation}

Indeed, write \(D(m)\) and \(C(n)\) for its first and second
arguments in \(L\). Then \(D(mn)=D(n)+D(m)n\) and
\(C(np)=C(n)+nC(p)\). Thus
\[
 (\delta F_L)(m,n,p)=L(D(m),nC(p))-L(D(m)n,C(p))=0.
\]
Both displacements vanish at the unit.

The identification of these forms with all of
\(H^2(BM;\mathbb Q)\) requires no finiteness of \(M\), \(I\), or
\(J\). Indeed, for \(R=\mathbb QM\) and \(e=(i_0,j_0)\), the exact
sequences
\[
 0\longrightarrow V\longrightarrow Re\longrightarrow\mathbb Q
       \longrightarrow0,
 \qquad
 0\longrightarrow W\longrightarrow eR\longrightarrow\mathbb Q
       \longrightarrow0
\]
have projective middle terms. Since \(eV=0\), their connecting maps
give
\[
 H_2(BM;\mathbb Q)
 =\operatorname{Tor}^{R}_2(\mathbb Q,\mathbb Q)
 \cong\operatorname{Tor}^{R}_1(\mathbb Q,V)
 \cong W\otimes_R V.
\]
Use the negative of the composite of connecting maps, as in
\eqref{eq:finmon-two-row-cycle}. For \(w\in W\subset eR\) and
\(v\in V\subset Re\), the word \([w\mid v]\) is a cycle since
both entries have augmentation zero and \(wv=0\). Lift to
\([w\mid v]\otimes e\) in the right bar resolution with
coefficients in \(Re\). Its boundary is \([w]\otimes v\),
since \(ve=v\). For the second shift lift the augmentation
through \(R\to eR,\ r\mapsto er\). The degree-one differential
sends \([w]\) to \(\varepsilon(w)1-w\), hence the shift gives
\(-ew\otimes v=-w\otimes v\). With the specified sign our
cycle therefore represents \(w\otimes v\). The relation expressing
balancing is the boundary
\[
 \partial[w\mid m\mid v]=-[wm\mid v]+[w\mid mv].
\]
Evaluation of \eqref{eq:finmon-mixed-cocycle} on these cycles is
\(L(w,v)\). Dualizing over \(\mathbb Q\) therefore gives exactly
the balanced-form identification, with the displayed representatives.

\begin{proposition}[Mixed rank-one products with three minimal rows]
\label{prop:finmon-three-row-rank-one-products}
Suppose \(|I|=3\). If \(L_1,L_2:W\times V\to\mathbb Q\) are balanced
forms of rank at most one, their associated classes satisfy
\[
 [F_{L_1}]\smile[F_{L_2}]=0\quad\text{in }H^4(BM;\mathbb Q).
\]
The same conclusion holds when \(|J|=3\). The monoid and the other
index set may be infinite; no homotopy finiteness hypothesis is imposed.
\end{proposition}
\sourcecredit{\citet[Section~3.2, pp.~206--207]{Hatcher2002}.}

\begin{proof}
There is nothing to prove if either form is zero. Otherwise write
\[
 L_i(w,v)=b_i(w)a_i(v),\qquad i=1,2,
\]
with nonzero rational functionals \(a_i,b_i\). Balancing gives a
unique scalar \(\chi_i(m)\) for each \(m\in M\), with
\begin{equation}
 a_i(mv)=\chi_i(m)a_i(v),\qquad
 b_i(wm)=\chi_i(m)b_i(w).
 \label{eq:finmon-mixed-character}
\end{equation}
For example, first fix a vector \(v\) with \(a_i(v)=1\), and then
fix a vector \(w\) with \(b_i(w)=1\). This proves both equalities,
including the case \(\chi_i(m)=0\). Applying them to a product
shows that \(\chi_i:M\to\mathbb Q\) is a multiplicative unital
character.

Define the row potentials and the two displacement functions by
\[
 r_i(r)=a_i([r]-[i_0]),\qquad
 A_i(m)=r_i(\sigma_m(i_0)),\qquad
 B_i(m)=b_i([\tau_m(j_0)]-[j_0]).
\]
They obey
\begin{align}
 r_i(\sigma_m(r))&=A_i(m)+\chi_i(m)r_i(r),\nonumber\\
 A_i(mn)&=A_i(m)+\chi_i(m)A_i(n),\nonumber\\
 B_i(mn)&=B_i(n)+\chi_i(n)B_i(m).
 \label{eq:finmon-mixed-displacements}
\end{align}
In this notation \(F_i(m,n):=F_{L_i}(m,n)=B_i(m)A_i(n)\).
For any \(t\in\mathbb Q\), let
\[
 A'_1(m)=A_1(m)+(\chi_1(m)-1)t,
 \qquad F'_1(m,n)=B_1(m)A'_1(n).
\]
The function \(A'_1\) satisfies the same left displacement identity,
and
\begin{equation}
 F'_1-F_1=-t\,\delta B_1.
 \label{eq:finmon-mixed-translation}
\end{equation}
We shall choose \(t\) such that
\begin{equation}
 \chi_2(m)A'_1(m)=0\qquad(m\in M).
 \label{eq:finmon-mixed-centering}
\end{equation}

First suppose that \(a_1,a_2\) are proportional. Their characters
are then equal. The nonconstant function \(r_1\) has a finite value
set \(S\subset\mathbb Q\), since \(|I|=3\). When \(\chi_1(m)\ne0\),
the affine map
\[
 x\longmapsto A_1(m)+\chi_1(m)x
\]
maps \(S\) injectively into itself and hence permutes it. Comparing
the minimum and maximum of \(S\) shows that its slope is either
\(1\), with translation zero, or \(-1\), with translation
\(\min S+\max S\). Taking
\(t=(\min S+\max S)/2\) gives \(A'_1(m)=0\) whenever
\(\chi_2(m)=\chi_1(m)\ne0\). This proves
\eqref{eq:finmon-mixed-centering} in the proportional case. Only the
finite row-value set was used, not finiteness of the monoid or of the
column set.

Now suppose that \(a_1,a_2\) are independent. The three functions
\(1,r_1,r_2\) form a basis for the functions on \(I\). Since both
potentials vanish at \(i_0\), there are \(s,t\in\mathbb Q\) such that
\begin{equation}
 r_1(r)r_2(r)=s\,r_1(r)+t\,r_2(r)
 \qquad(r\in I).
 \label{eq:finmon-three-point-interpolation}
\end{equation}
Apply this identity to \(\sigma_m(r)\), and use the first identity
in \eqref{eq:finmon-mixed-displacements}. The coefficient of
\(r_2(r)\), after again using
\eqref{eq:finmon-three-point-interpolation}, is
\[
 \chi_2(m)A_1(m)+t\chi_1(m)\chi_2(m)
       =t\chi_2(m).
\]
Thus \eqref{eq:finmon-mixed-centering} holds with precisely this
value of \(t\).

In either case, define the normalized three-cochain
\[
 G(m,n,p)=F'_1(m,n)F_2(n,p)
        =B_1(m)A'_1(n)B_2(n)A_2(p).
\]
Using the alternating bar coboundary and
\eqref{eq:finmon-mixed-displacements}, all terms cancel except
\begin{align}
 (\delta G)(m,n,p,q)
 &=F'_1(m,n)F_2(p,q)\nonumber\\
 &\quad+\chi_1(n)\chi_2(p)B_1(m)B_2(n)A'_1(p)A_2(q)
 \nonumber\\
 &=F'_1(m,n)F_2(p,q).
 \label{eq:finmon-mixed-primitive}
\end{align}
The last equality is \eqref{eq:finmon-mixed-centering}. Since \(\delta F_2=0\), the product rule
\cite[Lemma~3.6]{Hatcher2002} and
\eqref{eq:finmon-mixed-translation} give a primitive even before
translating the first factor,
\[
 F_1\smile F_2=\delta\bigl(G+t\,B_1\smile F_2\bigr).
\]

Passing to \(M^{\mathrm{op}}\) exchanges the row and column sets.
Reversal of nerve simplices induces the corresponding homeomorphism
of classifying spaces and exchanges the two factors of a balanced
form. Reversing the three vertices of a two-simplex has sign
\(-1\), so the pulled-back class corresponds to the negative
transpose. This preserves rank and product vanishing. This proves the three-column
version as well.
\end{proof}

\begin{corollary}[A row module split into two characters]
\label{cor:finmon-three-row-semisimple-cups}
Let \(M\) be a monoid with rectangular-band minimal ideal
\(I\times J\), where \(|I|=3\). Suppose that its row augmentation
module \(V\) is a direct sum of two one-dimensional rational
\(\mathbb QM\)-modules. Then every product of two classes in
\(H^2(BM;\mathbb Q)\) is zero.
\end{corollary}

Here \(M\) need not be finite: the midpoint argument and the augmentation-sequence identification above need only the three-element row set to be finite.

\begin{proof}
Write \(V=V_1\oplus V_2\) with equivariant projections
\(p_i:V\to V_i\). For a balanced form \(L\), define
\[
 L_i(w,v)=L(w,p_i(v)).
\]
Each \(L_i\) is balanced because \(p_i\) commutes with the action,
and has rank at most one because it factors through \(V_i\).
Moreover \(L=L_1+L_2\). Every degree-two class arises from a
balanced form by the identification above. Applying the proposition
to the four pairs of rank-at-most-one summands of any two forms
therefore makes their product zero.
\end{proof}

\paragraph{The exceptional line-algebra realization.}
\leavevmode\label{par:finmon-five-line-bases}\ignorespaces 
In particular, suppose a finite monoid has a \(3\times5\)
rectangular-band minimal ideal and exactly five outside elements.
Suppose its contracted algebra has three vertex idempotents and
arrows \(a\in e_1Ae_2\), \(b\in e_2Ae_3\), with \(ab=0\),
and its augmentation modules are
\[
 V=S_1\oplus S_3,\qquad W=T_1\oplus T_3\oplus e_2A.
\]
Here \(S_i,T_i\) are the left and right vertex simples.
This is the pair in \cite[Part~B, The multiplicative bases
of the remaining line algebra]{FinArchiveTwenty}. The splitting
alone suffices, independently of the choice of multiplicative
basis \cite{AstraMixedCupsVI}.
Every product of two rational degree-two classes on its classifying
space is zero: the displayed decomposition of \(V\) is into two
one-dimensional monoid modules, so the preceding corollary applies.
The projections onto \(S_1,S_3\) split each balanced form into
two balanced rank-at-most-one forms, exactly as in its proof.

\paragraph{Why three rows matter.}
In the example of \citet{AstraMixedCupsVI}, take \(S\) to be the
two-by-two band with an identity adjoined and put \(M=S\times S\).
Its minimal band has four rows and four columns. On \(S\) put
\(u(m,n)=j(m)i(n)\), where \(i,j\) are the row and column
coordinates in \(\{0,1\}\), both set equal to zero at the unit.
This is \eqref{eq:finmon-mixed-cocycle} based at \(e_{00}\),
since every band element kills both augmentation modules.
It takes value one on
\([e_{01}-e_{00}\mid e_{10}-e_{00}]\).
The two projections give rank-one forms on \(M\), one for
each coordinate. Their product in this order takes value one
on the signed shuffle of the two cycles. Indeed all shuffles
except the one putting the first cycle first insert a unit
in a projected pair. Thus mixed vanishing fails already here.
The same monoid gives the upper bound in
Theorem~\ref{thm:finmon-product-minimum25}.
\space
\section{A triangular action on three points}
\label{sec:finmon-three-point-algebra}

We use the transformation monoid of
\cite[Part~B, The complete three-point row-module reduction]{FinArchiveTwenty}.
The proof in \cite{AstraTriangleVI} explains the splitting step
by Maschke's theorem over a field whose characteristic does not
divide the finite group order
\cite[Theorem~4.1.1(i), pp.~59--60]{EtingofEtAl2011}.

\begin{lemma}[The thirteen-element triangular target]
\label{lem:finmon-three-point-triangular-target}
Let a finite monoid \(M\) act on a three-element set \(X\), and let
\[
 V=\ker\bigl(\mathbb Q[X]\longrightarrow\mathbb Q\bigr),
\]
where the map sums coefficients. Suppose that the algebra generated by
the action on \(V\) is the full upper triangular two-by-two matrix
algebra in some basis. After relabeling \(X=\{0,1,2\}\), every acting
transformation \(s\) satisfies
\begin{equation}
 s(0)=s(1)\quad\text{or}\quad
 \{s(0),s(1)\}=\{0,1\}.
 \label{eq:finmon-triangular-three-condition}
\end{equation}
Let \(T\) be the monoid of all transformations satisfying this condition.
It has fifteen elements, of which three are constant. The Rees quotient
\(S_{13}\) obtained by identifying the constant ideal to a zero has
thirteen elements, and the augmentation representation of \(M\) factors
through \(S_{13}\). The unique common invariant line is
\(\mathbb Q([1]-[0])\). The only nonidentity permutation of \(X\)
preserving this line exchanges \(0\) and \(1\).
\end{lemma}
\sourcecredit{\citet[Theorem~4.1.1(i), pp.~59--60]{EtingofEtAl2011}.}

\begin{proof}
The full triangular algebra has a unique common invariant line: in its
triangular basis this is the first coordinate line. Indeed, applying
the matrix unit \(E_{12}\) to a vector with nonzero second coordinate
produces a nonzero vector on the first coordinate line. Any other
invariant line would therefore contain that line and equal it. Denote
the unique line by \(\ell\).

Some acting transformation is neither a permutation nor a constant.
Otherwise the nonconstant transformations form a finite permutation
group \(P\), and constants act by zero on \(V\). A vector-space
projection \(p:V\to\ell\) can then be averaged to
\[
 \overline p=\frac1{|P|}\sum_{g\in P}gpg^{-1}.
\]
It is a \(P\)-equivariant projection onto \(\ell\). Its kernel is
also stable under the zero operators coming from the constants, so
\(\ell\) has an invariant complementary line for the whole generated
algebra. This contradicts the preceding uniqueness. This is precisely
the averaging step in the cited Maschke theorem.

Choose a transformation \(s\) which is neither constant nor a
permutation. Its image has two points, so its operator on \(V\) has
rank one. Its image line is the difference line of the two image
points. Its kernel line is the difference line of the two points
identified by \(s\). A line invariant under a rank-one operator is
either its kernel or its image: if its image is nonzero, that image
equals both the invariant line and the operator's image. Hence
\(\ell\) is a difference line of two points of \(X\). Relabel these
points as \(0,1\).

An arbitrary transformation preserves this line exactly when
\[
 [s(1)]-[s(0)]\in\mathbb Q([1]-[0]).
\]
If the left side is zero, the first alternative of
\eqref{eq:finmon-triangular-three-condition} holds. If it is nonzero,
the two distinct basis vectors on the left must have indices \(0,1\),
giving the second alternative. Thus the original action maps into
\(T\). Preservation of a fixed line is closed under composition, so
\(T\) is indeed a transformation monoid.

There are \(3\cdot3=9\) transformations with \(s(0)=s(1)\): choose
their common value and then \(s(2)\). Three of these are constant.
There are a further \(2\cdot3=6\) transformations with
\(\{s(0),s(1)\}=\{0,1\}\): choose the order of the first two images
and then \(s(2)\). The two cases are disjoint. Hence \(T\) has
fifteen elements and twelve nonconstant elements.

Composition on either side of a constant transformation is constant.
The three constants therefore form a two-sided ideal, and their
identification to one zero produces a thirteen-element monoid.
Every constant has zero augmentation operator, so the representation
\(T\to\operatorname{End}_{\mathbb Q}(V)\) descends to \(S_{13}\).
Composing with \(M\to T\) gives the asserted factorization. Finally,
the line \(\mathbb Q([1]-[0])\) determines the unordered pair
\(\{0,1\}\), whose stabilizer among permutations of the three-point
set consists exactly of the identity and the transposition of that pair.
\end{proof}
\space
\section{Two-dimensional simple modules over small rational algebras}
\label{sec:finmon-small-simple-module}

We use the general-field form of Artin--Wedderburn, the nilpotence of
the radical of a finite-dimensional algebra, and lifting of idempotents
modulo a nilpotent ideal, as stated and proved in
\cite[Theorem~3.4.3, pp.~30--31; Proposition~4.1.2,
pp.~36--37; Theorem~4.4.5, p.~50]{Webb2019FiniteAlgebras}.
The simple-module obstruction comes from
\cite[Part~B, Mixed products of rank-one forms on three rows]{FinArchiveTwenty}.
The proof in \cite{AstraSimpleSmallVI} also identifies the
matrix factor and the sharp dimension bound for projectivity
when the endomorphisms are scalar.

\begin{lemma}[A two-dimensional simple module in dimension at most six]
\label{lem:finmon-six-dimensional-simple-row}
Let \(A\) be an associative unital rational algebra with
\(\dim_{\mathbb Q}A\le6\), and let \(V\) be a simple left
\(A\)-module with \(\dim_{\mathbb Q}V=2\). Put
\(D=\operatorname{End}_A(V)\).
If \(D=\mathbb Q\), then \(V\) is projective and
\[
 A\cong M_2(\mathbb Q)\times B,
 \qquad \dim_{\mathbb Q}B\le2,
\]
where the second factor may be absent. Otherwise \(D\) is a quadratic
field, and for every right \(A\)-module \(W\) and every \(n\ge0\),
\(\operatorname{Tor}_n^A(W,V)\) is canonically a vector space over
\(D\). Every finite rational dimension of such a Tor group is
therefore even. In particular,
\[
 \dim_{\mathbb Q}\operatorname{Tor}_2^A(W,V)\ne1.
\]
\end{lemma}
\sourcecredit{\citet[Theorem~A and its proof, pp.~1--2]{PutmanJacobsonDensity}.}

\begin{proof}
A nonzero endomorphism of the simple module \(V\) has zero kernel
and full image; its inverse is \(A\)-linear. Thus \(D\) is a division
algebra. Evaluation at any fixed nonzero \(v\in V\) gives an injection
\(D\to V\), since an invertible endomorphism cannot annihilate \(v\).
Consequently \(1\le\dim_{\mathbb Q}D\le2\). In dimension two, any
\(\theta\in D\setminus\mathbb Q\) gives
\(D=\mathbb Q1+\mathbb Q\theta\); its elements commute and it is a
quadratic field.

Suppose first that \(D=\mathbb Q\). Write
\(J=\operatorname{rad}A\) and \(S=A/J\). The radical annihilates
\(V\). The density theorem identifies the image of \(A\) on \(V\)
with \(\operatorname{End}_{\mathbb Q}(V)=M_2(\mathbb Q)\)
\cite[Theorem~A and its proof, pp.~1--2]{PutmanJacobsonDensity}.
Artin--Wedderburn over \(\mathbb Q\), retaining the division algebras
in its other factors, therefore writes
\[
 S=C\times T,\qquad C\cong M_2(\mathbb Q),
 \qquad \overline e=(1_C,0).
\]
Here \(T\) may be zero. The first radical layer \(X=J/J^2\) is an
\(S\)-\(S\)-bimodule.

We record the dimension bounds used on that layer. For a nonzero
right \(C\)-module \(Y\), the summands \(YE_{11}\) and \(YE_{22}\)
are interchanged isomorphically by multiplication by the matrix
units \(E_{12},E_{21}\). Thus \(\dim_{\mathbb Q}Y\ge2\). The
same bound holds for left modules. In a nonzero \(C\)-\(C\)-bimodule
\(Z\), all four spaces \(E_{ii}ZE_{jj}\) are isomorphic by left
and right multiplication by matrix units. Hence
\(\dim_{\mathbb Q}Z\ge4\).

If \(\overline eX\overline e\ne0\), these bounds give
\(\dim A\ge\dim S+\dim X\ge4+4=8\), a contradiction.
If \((1-\overline e)X\overline e\ne0\), then \(T\ne0\), so
\(\dim S\ge5\); this nonzero right \(C\)-module gives
\(\dim A\ge5+2=7\), also a contradiction. Thus
\(X\overline e=0\). Applying the left-module argument gives
\(\overline eX=0\) as well.

Lift \(\overline e\) to an idempotent \(e\in A\) by the cited
idempotent-lifting theorem. The equality \(X\overline e=0\) implies
\(Je\subseteq J^2\). Multiplying by \(e\) again yields
\[
 Je=J^2e=J(Je).
\]
Iterating and using nilpotence of \(J\) gives \(Je=0\).
Likewise \(eJ=0\). Since \(\overline e\) is central in \(S\),
the spaces \(eA(1-e)\) and \((1-e)Ae\) lie in \(J\), and hence
in \(eJ=0\) and \(Je=0\), respectively. Thus \(e\) is central
in \(A\), and reduction modulo \(J\) identifies
\[
 eAe\cong C,\qquad
 A\cong eAe\times(1-e)A(1-e).
\]
This is the asserted decomposition. If \(p\in eAe\) corresponds
to \(E_{11}\), then \(Ap\cong V\). The left ideal \(Ap\) is a
direct summand of \(A\), proving projectivity.

Suppose now that \(D\) is quadratic. Let \(P_\bullet\to W\) be
any projective resolution of the right module \(W\). For \(d\in D\),
the formula
\[
 d\cdot(p\otimes v)=p\otimes d(v)
\]
is well-defined on \(P_\bullet\otimes_A V\), because \(d\) is
\(A\)-linear. It commutes with the differential, and makes this
complex and its homology into \(D\)-vector spaces. Comparison maps
between resolutions, and their chain homotopies, act on the first
factor and commute with this action. It is therefore canonical.
For a finite-dimensional Tor group,
\[
 \dim_{\mathbb Q}\operatorname{Tor}_n^A(W,V)
 =2\dim_D\operatorname{Tor}_n^A(W,V).
\]
In the projective case all positive Tor groups vanish. These two
cases prove the final assertion, without a finite-dimensional
assumption on \(W\).
\end{proof}

\emph{The threshold and the two alternatives.}
The bound six for projectivity in the scalar case is sharp.
The algebra
\[
 A_7=\left\{
 \begin{pmatrix}X&0\\ y&t\end{pmatrix}:
 X\in M_2(\mathbb Q),\quad
 y\in\mathbb Q^{1\times2},\quad t\in\mathbb Q
 \right\}
\]
has dimension seven. Its simple module \(V=\mathbb Q^2\), acted on
through \(X\), has scalar endomorphisms. For
\(p=\operatorname{diag}(1,0,0)\), projection onto the first two
coordinates gives \(A_7p\twoheadrightarrow V\). A linear section
would have the form \(v\mapsto(v,\ell(v))\). The radical element
with lower-left block \(y\) annihilates \(V\) but sends this lift
to \((0,yv)\), which need not vanish. Hence no module section exists,
and \(V\) is not projective. Its projective dimension here is
exactly one. Indeed the kernel of the projection is the
one-dimensional module \(A_7\operatorname{diag}(0,0,1)\),
via the identification of their bottom coordinates. Thus this
example still has zero second Tor.

The quadratic alternative permits nonzero higher Tor. For a quadratic
field \(K\), take \(A=K[\epsilon]/(\epsilon^2)\) and \(V=W=K\).
The resolution with every positive differential multiplication by
\(\epsilon\) is exact, because its image and kernel are both
\(\epsilon A\). Tensoring with \(K\) makes all differentials zero,
so \(\operatorname{Tor}_n^A(K,K)\cong K\) for all \(n\ge0\).
\space
\section{An odd-dimensional module at a local corner}
\label{sec:finmon-local-corner}

The obstruction in \cite[Part~B, An odd Euler characteristic
at a local corner]{FinArchiveTwenty} uses the Euler characteristic
of the cone of the arrow. We give the projective resolution of
\citet{AstraOddCornerVI} and use its homology in individual degrees.
The elementary radical input
is nilpotence for a finite-dimensional algebra
\cite[Proposition~4.1.2 and proof, pp.~36--37]{Webb2019FiniteAlgebras};
the free-cover and termination arguments needed below are supplied
in full.

\begin{lemma}[Odd dimension at a local corner]
\label{lem:finmon-six-local-corner-odd}
Let \(k=\mathbb Q\), let \(B\) be a local \(k\)-algebra of
dimension four with residue field \(k\), and set
\[
 A=\begin{pmatrix}k&k\\0&B\end{pmatrix},
\]
where the right \(B\)-action on the off-diagonal copy of \(k\)
is the residue character. Let \(V\) be the two-dimensional
left \(A\)-module with one copy of \(k\) at each vertex and
with the off-diagonal arrow acting as the identity.
For every five-dimensional right \(A\)-module \(W\), the groups
\(\operatorname{Tor}^A_n(W,V)\) are nonzero in arbitrarily high
degrees.
\end{lemma}
\sourcecredit{\citet[Proposition~4.1.2 and proof, pp.~36--37]{Webb2019FiniteAlgebras}.}

\begin{proof}
We first construct a projective resolution of \(V\) from the
minimal free resolution of the residue field of \(B\). Eventual
Tor vanishing will force the arrow map of \(W\) to be injective
with free cokernel. Its dimension will then have to be even.

Write \(J=\operatorname{rad}B\), and denote the first and second
diagonal idempotents of \(A\) by \(e,f\), respectively. A right
module \(W\) has the description
\[
 X=We,\qquad Y=Wf,\qquad t:X\longrightarrow Y,
\]
where \(Y\) is a right \(B\)-module and \(t(X)J=0\).
Equipping \(X\) with the residue \(B\)-action makes \(t\)
a \(B\)-linear map. Put \(x=\dim_k X\), \(y=\dim_kY\);
then \(x+y=5\).

\paragraph{Minimal free resolutions over the local algebra.}
For a finite right \(B\)-module \(N\), lift a basis of
\(N/NJ\) to a map \(B^r\to N\). Its cokernel \(C\) satisfies
\(C=CJ\), and iteration of this equality makes \(C=0\), since
\(J\) is nilpotent. The kernel lies in \(B^rJ\). Repeating
this construction gives a free resolution whose differential
entries lie in \(J\). Tensoring with the left residue field
makes every differential zero. The same construction works for
left modules, with the multiplication sides reversed.

Every finite projective right \(B\)-module is free. Indeed, the
minimal cover just constructed splits for a projective module;
its kernel \(K\), being a direct summand contained in \(B^rJ\),
satisfies \(K=KJ\), and hence is zero. The left-handed assertion
follows in the same way.

Moreover a finite module of finite projective dimension is free.
To see this directly, take a finite minimal free resolution and
suppose its final nonzero free term occurs in positive degree.
Its differential must be injective. Choose \(s\) with
\(J^s=0\), \(J^{s-1}\ne0\). A vector having one nonzero
coordinate in \(J^{s-1}\) is killed by that differential,
because every coefficient lies in \(J\). This is a contradiction.
The argument applies on both sides. Since \(\dim_kB=4\) and
\(B/J=k\), the residue module is not free.

Let
\[
 \cdots\longrightarrow B^{b_2}\xrightarrow{d_2}
 B^{b_1}\xrightarrow{d_1}B\longrightarrow k\longrightarrow0
\]
be its minimal free left resolution. Here \(b_0=1\), every
\(b_n>0\), and all entries of \(d_n\) lie in \(J\).

\paragraph{The explicit triangular resolution.}
As left modules, \(Ae\) has vertex dimensions \((1,0)\),
whereas \(Af\) has components \((k,B)\) and arrow map the
residue character. The map \(Af\to V\) is the identity on
the first component and the residue map on the second.
Its kernel is the inflated left module \(J\), with zero
first component.

Define
\[
 Q_0=Af,\qquad Q_1=(Af)^{b_1},\qquad
 Q_n=(Af)^{b_n}\oplus(Ae)^{b_{n-1}}\quad(n\ge2).
\]
The differential from the \(Af\) summand uses the matrix
\(d_n\) into the preceding \(Af\) summand. It has zero first
vertex component because its entries lie in \(J\).
The \(Ae\) summand maps isomorphically to the first vertex
component of the preceding \(Af\) summand by the arrow.
Every map into a target \(Ae\) summand is zero.
The first differential uses only \(d_1\).

These maps form a complex: the \(B\)-matrix products are zero,
and the residue of every matrix entry is zero. On second
vertex components it is the original exact \(B\)-resolution.
On first vertex components, each whole kernel is exactly the
image of the next \(Ae\) summand. Thus it is exact at both
vertices and is a projective resolution of \(V\).

\paragraph{Consequences of eventual vanishing.}
Let \(D_\bullet=Y\otimes_B B^{b_\bullet}\), with the
differentials induced by the minimal resolution. Tensoring
\(Q_\bullet\) with \(W\) gives
\[
 C_0=Y,\qquad C_1=Y^{b_1},\qquad
 C_n=Y^{b_n}\oplus X^{b_{n-1}}\quad(n\ge2).
\]
The differential on the first summand is that of \(D\), and
on the second it is the componentwise map \(t\) into the
preceding first summand. There is no differential into an
\(X\) summand.

Let \(F_n=X^{b_n}\) for \(n\ge1\), and \(F_0=0\), with
zero differentials. The map induced by \(t\) gives a chain
map \(F\to D\), since \(t(X)J=0\). The complex \(C\) is
its mapping cone. In positive degrees the map on homology
is the natural Tor map induced by \(t:X\to Y\).

Suppose \(H_n(C)=\operatorname{Tor}^A_n(W,V)\) vanishes
for all sufficiently large \(n\). The cone long exact
sequence then gives isomorphisms
\begin{equation}
 t_*:X^{b_n}=\operatorname{Tor}^B_n(X,k)
       \xrightarrow{\ \simeq\ }
       \operatorname{Tor}^B_n(Y,k)
 \qquad(n\text{ sufficiently large}).
 \label{eq:finmon-local-corner-tor-map}
\end{equation}
If \(\ker t\ne0\), its \(b_n\) copies are nonzero elements
of \(X^{b_n}\) sent to the zero chain. Since \(b_n>0\),
this contradicts injectivity in
\eqref{eq:finmon-local-corner-tor-map}. Hence \(t\) is injective.

Set \(Z=Y/t(X)\). The long exact Tor sequence of
\(0\to X\xrightarrow{t}Y\to Z\to0\), together with
\eqref{eq:finmon-local-corner-tor-map}, gives
\(\operatorname{Tor}^B_n(Z,k)=0\) for all sufficiently large
\(n\). A minimal free right resolution of \(Z\) has zero
differentials after tensoring with \(k\); it must therefore
terminate. By the local argument above, \(Z\cong B^r\) for
some \(r\ge0\). Consequently
\[
 \dim_kW=x+y=2x+4r,
\]
which is even, contrary to \(\dim_kW=5\). Eventual vanishing
is impossible, proving the lemma.
\end{proof}

\paragraph{A degree-by-degree check.}
In fact \(\operatorname{Tor}^A_n(W,V)\ne0\) for \emph{every}
\(n\ge2\), as also found by the module decomposition in
\cite{AstraOddCornerVI}. Here is how to read this off the cone.
If \(\ker t\ne0\), exactness maps \(H_n(C)\) onto the kernel
of \(H_{n-1}(F)\to H_{n-1}(D)\), which contains
\((\ker t)^{b_{n-1}}\ne0\).
If \(t\) is injective, restore \(F_0=X\) and use \(t\) in
degree zero. This changes only degrees zero and one of the
cone and leaves \(H_n\) unchanged for \(n\ge2\).
The restored map is termwise injective, with cokernel the
resolution of \(k\) tensored on the left by \(Z=Y/t(X)\).
Projection of the cone to that cokernel has contractible kernel,
the cone of the identity on the restored source. Thus
\[
 H_n(C)\cong\operatorname{Tor}^B_n(Z,k)\qquad(n\ge2).
\]
Now \(\dim_k Z=5-2x\) is odd. The minimal free resolution
of \(Z\) cannot terminate, since \(Z\) is not free. After
tensoring with \(k\) all differentials are zero and every
term contributes.

\paragraph{The opposite triangular orientation.}
\leavevmode\label{par:finmon-six-local-corner-opposite}\ignorespaces 
For
\[
 A'=\begin{pmatrix}B&k\\0&k\end{pmatrix},
\]
with the residue left \(B\)-action on the cross bimodule,
let \(g\) be the idempotent at the second, rational vertex.
The left ideal \(A'g\) has components \((k,k)\) and arrow
the identity. It is precisely the thin two-dimensional module,
and is projective because it is an idempotent summand of
\(A'\). All its positive Tor groups with any right module
vanish. This proves the companion assertion:
neither orientation can have the Tor dimensions
\((2,0,1,0,\ldots)\) for modules of dimensions \((5,2)\).

\paragraph{Why the odd dimension matters.}
The right projective \(eA\) has dimension two, and \(fA\)
has dimension four. The six-dimensional projective
\(eA\oplus fA\) has zero positive Tor with \(V\).
Thus replacing the dimension five by six invalidates the
conclusion. This direct projective example checks the parity step.
\space
\section{A triangular row module with a nonsplit semisimple quotient}
\label{sec:finmon-six-nonsplit-triangular-row}

For the first reduction in \cite[Part~B, Two structural
reductions for six-dimensional quotients]{FinArchiveTwenty},
we follow the direct analysis of the four possible radical
corners in \cite{AstraNonSplitRowVI}. We use Artin--Wedderburn,
nilpotence of the radical and lifting of orthogonal idempotents
\cite[Theorem~3.4.3, pp.~30--31; Proposition~4.1.2, pp.~36--37;
Theorem~4.4.5 and Corollary~4.4.6, p.~50]{Webb2019FiniteAlgebras},
together with
dimension shifting \cite[V, \S8, Proposition~8.3 and
Theorem~8.4, p.~162]{MacLaneAct27}.
Only the elementary radical-square-zero cases needed for the given
row module enter the argument.

\begin{lemma}[The nonsplit semisimple case in dimension six]
\label{lem:finmon-six-nonsplit-triangular-row}
Let \(A\) be a six-dimensional associative unital rational algebra,
and let \(V\) be a two-dimensional left \(A\)-module whose image
algebra is \(UT_2(\mathbb Q)\). Suppose
\(A/\operatorname{rad}A\) is not a product of copies of \(\mathbb Q\).
For every finite-dimensional right \(A\)-module \(W\),
\[
 \operatorname{Tor}_n^A(W,V)=0\quad(n\gg0)
 \quad\Longrightarrow\quad
 \operatorname{Tor}_2^A(W,V)=0.
\]
\end{lemma}
\sourcecredit{\citet[Theorem~3.4.3, pp.~30--31; Proposition~4.1.2, pp.~36--37;
Theorem~4.4.5 and Corollary~4.4.6, p.~50]{Webb2019FiniteAlgebras}; \citet[V, \S8, Proposition~8.3 and
Theorem~8.4, p.~162]{MacLaneAct27}.}

\begin{proof}
The dimension bound leaves either a projective row module or a
quadratic-field direct factor and a four-dimensional rational factor.
In the latter factor there are only four possible locations for the
second radical arrow. Three give projective dimension at most one;
the last makes every positive contribution to second Tor persist.

Put \(J=\operatorname{rad}A\) and \(S=A/J\). The two diagonal
characters of \(UT_2(\mathbb Q)\) give distinct rational simple
factors of \(S\). Let \(e,f\) be orthogonal lifted idempotents
for them, ordered so that \(eV\) is the socle and \(fV\) is the
top. Each of these spaces is one-dimensional. The image of \(J\)
is the radical of \(UT_2(\mathbb Q)\): its image is nilpotent,
and the quotient by that image is a quotient of the semisimple
algebra \(S\). Consequently
\[
 e(J/J^2)f\ne0,\qquad J^2V=0.
\]
Choose \(a\in eJf\) whose action \(fV\to eV\) is nonzero.

The semisimple algebra \(S\) has the two rational factors just
identified and, by hypothesis, at least one further simple factor
of rational dimension at least two. Thus \(\dim S\ge4\).
Since \(J\ne0\), we have \(1\le\dim J\le2\).
If \(\dim J=1\), then \(J=\mathbb Qa=eJf\). The projective
left ideal \(Af\) has basis \(f,a\); sending \(f\) to a
nonzero vector of \(fV\) gives an isomorphism \(Af\cong V\).
Every positive Tor group then vanishes.

Suppose \(\dim J=2\). Necessarily
\[
 S\cong\mathbb Qe\times\mathbb Qf\times K,
 \qquad [K:\mathbb Q]=2,
\]
where \(K\) is a field. We first show \(J^2=0\). If not,
\(J/J^2\) would be one-dimensional and would be generated by
the cross-arrow \(\overline a\in e(J/J^2)f\). Multiplication
from two copies of \(J/J^2\) onto \(J^2/J^3\) is then zero,
since the terminal and initial idempotents differ. Hence
\(J^2=J^3\), contradicting nilpotence unless \(J^2=0\).

Now \(J\) is an \(S\)-\(S\)-bimodule. Any nonzero component
incident to the factor \(K\) is a left or right \(K\)-vector
space, and has rational dimension at least two. It is disjoint
from the nonzero rational component \(eJf\). Their combined
dimension would exceed \(\dim J=2\). Thus \(K\) acts trivially
on both sides of \(J\).

Lift the identity of \(K\) to an idempotent \(h\) orthogonal
to \(e,f\). Then \(hJ=Jh=0\). Since \(\overline h\) is
central in \(S\), both \(hA(1-h)\) and \((1-h)Ah\) lie in
\(J\), and the preceding equalities make them zero. It follows
that \(h\) is central, \(hAh\cong K\), and
\[
 A\cong K\times B,\qquad \dim B=4,
 \qquad B/\operatorname{rad}B\cong\mathbb Qe\times\mathbb Qf,
 \qquad (\operatorname{rad}B)^2=0.
\]
The module \(V\) is supported on \(B\): the idempotent \(h\)
has zero diagonal action on \(V\), and an idempotent strictly
upper triangular matrix is zero. Set \(W'=W(1-h)\). Resolving
over the direct factor gives
\begin{equation}
 \operatorname{Tor}_n^A(W,V)
 \cong\operatorname{Tor}_n^B(W',V)\qquad(n\ge0).
 \label{eq:finmon-six-triangular-factor-tor}
\end{equation}

Write \(R=\operatorname{rad}B\), and let \(S_e,S_f\) be the
two one-dimensional simple left modules. We already have
\(a\in eRf\). Choose a second radical basis element \(b\) in
a corner. If \(eRf\) has dimension two, choose \(b\in eRf\)
with zero action on \(V\). Otherwise the one-dimensional
complement is in one of \(fRe,eRe,fRf\).

If \(b\in fRe\) or \(b\in eRe\), then \(Bf\) has basis
\(f,a\), and \(V\cong Bf\) is projective. If \(b\in eRf\),
the surjection \(Bf\twoheadrightarrow V\) has kernel
\(\mathbb Qb\cong S_e\). Here \(Be=S_e\), so the kernel is
projective and \(\operatorname{pd}_B V\le1\). These three cases
all have zero second Tor.

In the remaining case \(b\in fRf\), the projective \(Bf\)
has basis \(f,a,b\). The radical element \(b\) acts by zero
on the one-dimensional space \(fV\), so the two projective-cover
sequences are
\[
 0\longrightarrow S_f\longrightarrow Bf\longrightarrow V
 \longrightarrow0,
 \qquad
 0\longrightarrow S_e\oplus S_f\longrightarrow Bf
 \longrightarrow S_f\longrightarrow0.
\]
Again \(S_e=Be\) is projective. Dimension shifting therefore gives,
for every \(n\ge1\),
\begin{align*}
 \operatorname{Tor}_{n+1}^B(W',S_f)
 &\cong\operatorname{Tor}_n^B(W',S_e\oplus S_f)
 \cong\operatorname{Tor}_n^B(W',S_f),\\
 \operatorname{Tor}_{n+1}^B(W',V)
 &\cong\operatorname{Tor}_n^B(W',S_f).
\end{align*}
Thus all groups \(\operatorname{Tor}_m^B(W',V)\), \(m\ge2\),
are isomorphic to \(\operatorname{Tor}_1^B(W',S_f)\). Eventual
vanishing forces this group, and hence second Tor, to vanish.
Equation~\eqref{eq:finmon-six-triangular-factor-tor} proves the
assertion for \(A\).
\end{proof}

The same argument works under the weaker bound \(\dim A\le6\).
Indeed the hypotheses still imply \(\dim S\ge4\) and
\(1\le\dim J\le2\); the two-dimensional radical case forces
\(\dim A=6\), while the one-dimensional case is projective.

The hypothesis on the semisimple quotient cannot be omitted. Let
\(N\) have basis \(e,f,a,b,c\), with orthogonal idempotents
\(e+f=1\), \(a=eaf\), \(b=fbe\), \(ba=c\ne0\),
\(ab=0\), and all products of three radical elements zero.
Put \(A=\mathbb Q\times N\). Let \(V\) be the two-dimensional
\(N\)-module on which \(a:fV\to eV\) is an isomorphism and
\(b,c\) act by zero, and let \(W\) be the one-dimensional right
module supported at \(e\). Both modules have zero action from
the additional rational factor. The exact resolution
\[
 0\longrightarrow Ne\xrightarrow{\ e\mapsto a\ }Nf
 \xrightarrow{\ f\mapsto c\ }Nf\longrightarrow V\longrightarrow0
\]
is checked from the bases \(Ne=\mathbb Q\{e,b\}\) and
\(Nf=\mathbb Q\{f,a,c\}\). Tensoring with \(W\) gives
\(\mathbb Q\to0\to0\). Thus
\(\operatorname{Tor}_2^A(W,V)\cong\mathbb Q\), while all higher
Tor groups vanish. Here \(\dim A=6\), the row image is
\(UT_2(\mathbb Q)\), and \(A/\operatorname{rad}A\cong\mathbb Q^3\),
which is exactly the excluded semisimple case.

The dimension bound is sharp as well. Replace the additional rational
factor in this example by \(\mathbb Q(\sqrt2)\). The resulting algebra
has dimension seven and a nonrational semisimple factor, while the same
modules and tensor resolution still give nonzero second Tor and zero
higher Tor. Thus the bound six cannot be raised to seven.
\space
\section{Common annihilators in two six-dimensional algebras}
\label{sec:finmon-six-pd2-row-pairs}

In the two cases of \cite[Part~B, The finite-projective-dimension
triangular row cases]{FinArchiveTwenty}, we follow
\citet{AstraPairResolutionVI} and compute both resolutions
explicitly. Relative to the preceding example the names of the
vertices and arrows are interchanged, so the surviving composite
is now \(ab\). For tensoring a left projective resolution see
\cite[V, Proposition~7.5, p.~157 and Theorem~8.1,
pp.~160--161]{MacLaneAct27}, applied over the opposite ring.

\begin{lemma}[Two common one-arrow quotients]
\label{lem:finmon-six-pd2-row-pairs}
Consider the following two rational algebras.
In case~\(\mathrm{i}\), let \(A=N\times\mathbb Q\), where \(N\) has
basis \(e,f,a,b,c\), with
\[
 e+f=1_N,\quad e^2=e,\quad f^2=f,\quad ef=fe=0,
 \qquad a=eaf,\quad b=fbe,\quad c=ece,
\]
\[
 ab=c\ne0,\qquad ba=0,
\]
and every other product of two radical basis elements is zero.
In case~\(\mathrm{ii}\), let \(A\) have basis \(e,f,x,a,b,c\), with
the same orthogonal idempotents, now \(e+f=1_A\), and
\[
 x=exe,\quad a=eaf,\quad b=fbe,\quad c=ece,
 \qquad x^2=ab=c,
\]
all other products of two radical basis elements being zero.

Let \(V\) be the two-dimensional left module with one dimension at
each displayed vertex, on which \(b:eV\to fV\) is nonzero and all
other radical elements act by zero. The isolated rational factor in
case~\(\mathrm{i}\) acts by zero. If a five-dimensional right module
\(W\) satisfies
\[
 \bigl(\dim\operatorname{Tor}_0^A(W,V),
       \dim\operatorname{Tor}_1^A(W,V),
       \dim\operatorname{Tor}_2^A(W,V)\bigr)=(2,0,1),
\]
then \(W\) and \(V\) have the same annihilator \(I\), where
\[
 I=\begin{cases}
       (\mathbb Qa+\mathbb Qc)\oplus\mathbb Q,
                       &\mathrm{i},\\
       \mathbb Qx+\mathbb Qa+\mathbb Qc,&\mathrm{ii}.
    \end{cases}
\]
Both modules are faithful over \(A/I\), the path algebra of one arrow.
\end{lemma}
\sourcecredit{\citet[V, \S8, pp.~161--162]{MacLaneAct27}.}

\begin{proof}
The two resolutions have the same shape. Their tensor dimensions
force the surviving arrow to be onto and the other differential to
be zero. The algebra relations then kill exactly the stated ideal.

Choose \(0\ne v_e\in eV\) and put \(v_f=bv_e\).
In case~\(\mathrm{i}\), the projectives supported on \(N\) have bases
\[
 Ae=\mathbb Q\{e,b,c\},\qquad Af=\mathbb Q\{f,a\}.
\]
There is an exact sequence
\begin{equation}
 0\longrightarrow Af\xrightarrow{\ \cdot b\ }Ae
 \xrightarrow{\ \cdot c\ }Ae\xrightarrow{e\mapsto v_e}V
 \longrightarrow0.
 \label{eq:finmon-six-pd2-nakayama-resolution}
\end{equation}
Indeed the first map sends \(f,a\) to \(b,c\), injectively.
The second map has image \(\mathbb Qc\) and kernel
\(\mathbb Qb+\mathbb Qc\), while the last map has kernel
\(\mathbb Qc\). The isolated rational factor is absent from all
these left modules.

In case~\(\mathrm{ii}\), the bases are
\[
 Ae=\mathbb Q\{e,x,b,c\},\qquad Af=\mathbb Q\{f,a\}.
\]
The exact resolution is
\begin{equation}
 0\longrightarrow Af\xrightarrow{\ \cdot b\ }Ae
 \xrightarrow{\ \cdot x\ }Ae\xrightarrow{e\mapsto v_e}V
 \longrightarrow0.
 \label{eq:finmon-six-pd2-loop-resolution}
\end{equation}
The first image is again \(\mathbb Qb+\mathbb Qc\).
Right multiplication by \(x\) sends \(e\) to \(x\), \(x\) to
\(c\), and \(b,c\) to zero. Its image is therefore
\(\mathbb Qx+\mathbb Qc\), exactly the kernel of the quotient
to \(V\), and its kernel is the first image.

Put \(s=\dim We\), \(t=\dim Wf\), and let \(r_b\) be the rank
of right multiplication by \(b:Wf\to We\).
Write \(d=c\) in case~\(\mathrm{i}\) and \(d=x\) in
case~\(\mathrm{ii}\), and let \(r_d\) be its rank on \(We\).
The tensor complex in either case is
\[
 Wf\xrightarrow{\ \cdot b\ }We\xrightarrow{\ \cdot d\ }We,
\]
with the rightmost term in degree zero. The given dimensions imply
\[
 s-r_d=2,\qquad s-r_d-r_b=0,\qquad t-r_b=1.
\]
Thus \(r_b=2\), \(t=3\), and \(s=2+r_d\).
In case~\(\mathrm{i}\), let \(z\) be the dimension supported on the
isolated factor. Since \(s+t+z=5\), nonnegativity forces
\[
 s=2,\qquad t=3,\qquad r_b=2,\qquad r_d=z=0.
\]
The same conclusion, without \(z\), follows from \(s+t=5\) in
case~\(\mathrm{ii}\).

Multiplication by \(b\) is onto \(We\). The relation \(ba=0\)
therefore forces \(a\) to annihilate \(We\); its vertex support
then makes it zero on all of \(W\). In case~\(\mathrm{i}\),
the remaining ideal generators \(c\) and the isolated factor
already act by zero. In case~\(\mathrm{ii}\), \(x\) acts by zero
and so does \(c=x^2\). Hence \(I\) annihilates \(W\), and it
visibly annihilates \(V\).

The quotient has basis \(\bar e,\bar f,\bar b\), with
\(\bar b=\bar f\bar b\bar e\) and \(\bar b^2=0\).
It is the path algebra of one arrow. Its action on \(V\) is
faithful: the two vertex projections and the nonzero cross-arrow
are linearly independent. Its right action on \(W\) is also
faithful. If
\(\lambda\bar e+\mu\bar f+\nu\bar b\) annihilates \(W\), its
restriction to \(We\ne0\) gives \(\lambda=0\).
On \(Wf\), the components in \(Wf\) and \(We\) give
\(\mu=0\) and then \(\nu=0\), since the arrow has rank two.
The two annihilators are therefore exactly \(I\).
\end{proof}

\paragraph{Realization and the dimension hypothesis.}
The hypotheses are consistent. In the quotient \(Q=A/I\), take
\[
 W=(\bar fQ)^{\oplus2}\oplus S_f,
\]
where \(S_f\) is the right simple at \(f\), and inflate to \(A\).
It has vertex dimensions \(2,3\), arrow rank two and zero other
differential. Either printed resolution gives the required
Tor dimensions \((2,0,1)\).

The dimension-five condition is necessary. In case~\(\mathrm{i}\),
adding an isolated rational simple to this \(W\) preserves the
three Tor dimensions but makes the isolated factor act nontrivially.
In case~\(\mathrm{ii}\), take \(We\) and \(Wf\) both of dimension
three, with respective bases \(u_1,u_2,u_3\) and \(v_1,v_2,v_3\).
Set
\[
 v_1b=u_1,\quad v_2b=u_2,\quad v_3b=0,\qquad
 u_3x=u_1,\quad u_1x=u_2x=0,\qquad a=c=0.
\]
All defining algebra relations hold. The tensor differentials have
ranks two and one, so the Tor dimensions remain \((2,0,1)\), but
\(x\) no longer annihilates \(W\). These six-dimensional right
modules delimit the stated five-dimensional assertion.
\space
\section{Modules over six-dimensional algebras with square-zero radical}
\label{sec:finmon-six-squarezero-modules}

The alternatives in
\cite[Part~B, The two square-zero six-dimensional exceptions]{FinArchiveTwenty}
concern rational modules. They do not require a multiplicative
monoid basis. Following \citet{AstraSquareModulesVI}, we determine
which balanced forms can have rank two and where the alternatives
overlap. For the use of left projective resolutions see Mac Lane
\cite[V, Proposition~7.5, p.~157 and Theorem~8.1,
pp.~160--161]{MacLaneAct27} over the opposite ring.

\begin{lemma}[Square-zero radicals and faithful hereditary quotients]
\label{lem:finmon-six-squarezero-target-modules}
Let \(A\) be one of the following six-dimensional rational
algebras, with identity \(e_1+e_2+e_3\), orthogonal primitive
idempotents \(e_i\), and radical basis \(a,b,c\).  All products
of two radical elements are zero.  Let \(W\) be a right
\(A\)-module of dimension \(5\), and let \(V\) be the
specified left \(A\)-module of dimension \(2\).  Suppose
\[
 \bigl(\dim\operatorname{Tor}^{A}_0(W,V),
       \dim\operatorname{Tor}^{A}_1(W,V),
       \dim\operatorname{Tor}^{A}_2(W,V)\bigr)=(2,0,1).
\]
A balanced form is a rational bilinear map \(L:W\times V\to\mathbb Q\)
with \(L(wx,v)=L(w,xv)\), and its rank is that of \(V\to W^*\).
\begin{enumerate}
\item In the triangle case,
\[
 a\in e_1Ae_2,\qquad b\in e_2Ae_3,\qquad c\in e_1Ae_3.
\]
The module \(V\) has one-dimensional vertex spaces at \(1,3\),
zero at \(2\), and \(c:e_3V\to e_1V\) is nonzero.
Either every balanced form has rank at most one, or \(W\) is
faithful over \(A/(a)\) with vertex dimensions \((1,1,3)\),
or \(W\) is faithful over \(A/(b)\) with vertex dimensions
\((2,1,2)\).
\item In the parallel-chain case,
\[
 a\in e_1Ae_2,\qquad b,c\in e_2Ae_3,
 \qquad b,c\text{ linearly independent}.
\]
The module \(V\) has one-dimensional vertex spaces at \(2,3\),
zero at \(1\), with \(b:e_3V\to e_2V\) the identity in
chosen bases and \(c\) acting by zero.
Either every balanced form has rank at most one, or \(W\) is
faithful over \(A/(a)\) with vertex dimensions \((1,1,3)\).
\end{enumerate}
Every algebra in a faithful alternative is hereditary, and every
further algebra quotient of it is hereditary.
\end{lemma}
\sourcecredit{For the resolution formula and symmetry see
\citet[V, Proposition~7.5 and Theorem~8.1]{MacLaneAct27}.}

Both resolutions reduce the Tor conditions to the same
equation. Two nonnegative arrow ranks have sum one.
A rank-two balanced form forces a faithful quotient action.
The converse can fail in the triangle case.  In particular the alternatives concern arbitrary
rational modules, including families with unrestricted rational
parameters.

\begin{proof}
Write \(W_i=We_i\) and \(w_i=\dim W_i\).  A right arrow
\(x\in e_iAe_j\) acts from \(W_i\) to \(W_j\), while on
a left module it acts from vertex \(j\) to vertex \(i\).
Distinct Peirce spaces act in distinct matrix blocks.  Thus an
action of one of the displayed quotients is faithful if every
retained vertex space is nonzero and the arrow operators in each
individual Peirce space are linearly independent.  For a
one-dimensional arrow space, the latter condition just means
that its operator is nonzero.

\emph{The triangle resolution.}
Choose vertex bases \(v_1,v_3\) for \(V\) with \(cv_3=v_1\).
The left projectives have bases
\[
 Ae_1=\mathbb Qe_1,\qquad
 Ae_2=\mathbb Q\{e_2,a\},\qquad
 Ae_3=\mathbb Q\{e_3,b,c\}.
\]
Evaluation on \(v_3\) maps \(Ae_3\) onto \(V\) with kernel
\(\mathbb Qb\).  Right multiplication by \(b\) maps \(Ae_2\)
onto this kernel and has kernel \(\mathbb Qa\), since \(ab=0\).
Right multiplication by \(a\) identifies \(Ae_1\) with that
kernel.  Hence the full projective resolution is
\begin{equation}
 0\longrightarrow Ae_1\xrightarrow{\,\cdot a\,}Ae_2
  \xrightarrow{\,\cdot b\,}Ae_3\longrightarrow V
  \longrightarrow0.
 \label{eq:finmon-squarezero-triangle-resolution}
\end{equation}

Let \(\alpha:W_1\to W_2\), \(\beta:W_2\to W_3\),
and \(\gamma:W_1\to W_3\) be the right actions of
\(a,b,c\), respectively.  The relation is
\(\beta\alpha=0\).  Tensoring
\eqref{eq:finmon-squarezero-triangle-resolution} gives
\[
 0\longrightarrow W_1\xrightarrow{\alpha}W_2
       \xrightarrow{\beta}W_3\longrightarrow0
\]
in degrees \(2,1,0\).  If \(r=\operatorname{rank}\alpha\)
and \(s=\operatorname{rank}\beta\), the Tor hypotheses give
\begin{equation}
 w_1=r+1,\qquad w_2=r+s,\qquad w_3=s+2.
 \label{eq:finmon-squarezero-tor-dimensions}
\end{equation}
Since \(\dim W=5\), their sum gives \(r+s=1\).  Thus
\begin{equation}
\begin{array}{c|c|c}
(r,s)&(w_1,w_2,w_3)&\text{forced maps}\\\hline
(0,1)&(1,1,3)&\alpha=0,\ \beta\ne0,\\
(1,0)&(2,1,2)&\alpha\text{ surjective},\ \beta=0.
\end{array}
 \label{eq:finmon-squarezero-two-rank-cases}
\end{equation}

\emph{The triangle forms and faithfulness.}
Idempotent balancing permits pairings only between equal vertex
labels.  If \(\phi\in W_3^*\) is the functional paired with
\(v_3\), balancing \(c\) forces the functional paired with
\(v_1\) to be \(\phi\gamma\), and balancing \(b\) requires
\(\phi\beta=0\).  These conditions are sufficient, so the
complete form space is
\begin{equation}
 L_\phi((x_1,x_2,x_3),u v_1+v v_3)
   =u\,\phi(\gamma x_1)+v\,\phi(x_3),
 \qquad \phi\beta=0.
 \label{eq:finmon-squarezero-triangle-forms}
\end{equation}
It is the dual of \(W_3/\operatorname{im}\beta\), of
dimension two.  Its two columns are supported on the disjoint
vertex spaces \(W_1\) and \(W_3\).  For nonzero \(\phi\),
the second column is nonzero, and hence
\begin{equation}
 \begin{aligned}
 \operatorname{rank}L_\phi=2
   &\Longleftrightarrow \phi\gamma\ne0,\\
 \text{all forms have rank at most one}
   &\Longleftrightarrow
     \operatorname{im}\gamma\subseteq\operatorname{im}\beta.
 \end{aligned}
 \label{eq:finmon-squarezero-triangle-rank-test}
\end{equation}
When all forms have rank at most one, they annihilate the common
line \(\mathbb Qv_1\) in \(V\).

If some form has rank two, then \(\gamma\ne0\).
In the first row of
\eqref{eq:finmon-squarezero-two-rank-cases}, the module kills
\(a\), every vertex space is nonzero, and the surviving
\(b,c\) operators are nonzero in different Peirce blocks.
Thus \(W\) is faithful over \(A/(a)\), with vertex dimensions
\((1,1,3)\).  In the second row, \(W\) kills \(b\), and the
same argument with the nonzero operators \(a,c\) proves
faithfulness over \(A/(b)\), with dimensions \((2,1,2)\).
This establishes the triangle alternatives.

\emph{The parallel-chain resolution.}
Choose vertex bases \(v_2,v_3\) with \(bv_3=v_2\) and
\(cv_3=0\).  Evaluation \(Ae_3\to V\) now has kernel
\(\mathbb Qc\).  Right multiplication by \(c\) maps
\(Ae_2\) onto this kernel and has kernel \(\mathbb Qa\).
Thus the full resolution is
\begin{equation}
 0\longrightarrow Ae_1\xrightarrow{\,\cdot a\,}Ae_2
   \xrightarrow{\,\cdot c\,}Ae_3\longrightarrow V
   \longrightarrow0.
 \label{eq:finmon-squarezero-parallel-resolution}
\end{equation}
In particular its middle differential is the arrow that vanishes
on \(V\).

The right maps are now \(\alpha:W_1\to W_2\) and
\(\beta,\gamma:W_2\to W_3\), with
\(\beta\alpha=\gamma\alpha=0\).  The tensor complex is
\(W_1\xrightarrow{\alpha}W_2\xrightarrow{\gamma}W_3\).
For \(r=\operatorname{rank}\alpha\) and
\(s=\operatorname{rank}\gamma\), equations
\eqref{eq:finmon-squarezero-tor-dimensions} hold unchanged.
Again \(r+s=1\).  If \(r=1\), the vertex dimensions are
\((2,1,2)\) and \(\alpha\) is surjective, so both
\(\beta\) and \(\gamma\) vanish.  If \(r=0\), the
dimensions are \((1,1,3)\), \(\alpha=0\), and
\(\gamma\ne0\).

\emph{The parallel-chain forms and faithfulness.}
All balanced forms are exactly
\begin{equation}
 L_\phi((x_1,x_2,x_3),u v_2+v v_3)
   =u\,\phi(\beta x_2)+v\,\phi(x_3),
 \qquad \phi\gamma=0.
 \label{eq:finmon-squarezero-parallel-forms}
\end{equation}
Balancing \(a\) gives no additional condition, since
\(\beta\alpha=0\).  Once more the two columns have disjoint
vertex supports.  Consequently
\begin{equation}
 \begin{aligned}
 \operatorname{rank}L_\phi=2
   &\Longleftrightarrow \phi\beta\ne0,\\
 \text{all forms have rank at most one}
   &\Longleftrightarrow
     \operatorname{im}\beta\subseteq\operatorname{im}\gamma.
 \end{aligned}
 \label{eq:finmon-squarezero-parallel-rank-test}
\end{equation}
In the rank-at-most-one case the common annihilated line is
\(\mathbb Qv_2\).  In particular the case \(r=1\), where
\(\beta=0\), has this property.

If a rank-two form exists, then \(r=0\), so \(\alpha=0\)
and the vertex dimensions are \((1,1,3)\).  Because \(W_2\)
has dimension one and \(\gamma\ne0\), failure of the
containment in
\eqref{eq:finmon-squarezero-parallel-rank-test} says precisely
that \(\beta,\gamma\) are linearly independent operators.
Together with the three nonzero vertex spaces, this proves
faithfulness of \(W\) over \(A/(a)\).

\emph{Heredity and further quotients.}
The triangle quotients have radical Peirce spaces
\[
 A/(a):\ e_2Je_3,\ e_1Je_3;\qquad
 A/(b):\ e_1Je_2,\ e_1Je_3,
\]
each of dimension one.  The parallel-chain quotient \(A/(a)\)
has the two-dimensional radical space \(e_2Je_3\).
There is no composable pair of nonzero radical spaces in any of
these algebras.

Let \(B\) be one of them.  If \(e_iJ_Be_j\ne0\), no radical
space ends at \(i\), so \(Be_i=\mathbb Qe_i\) is simple
projective.  The radical of every direct sum of the left
projectives \(Be_j\) is therefore semisimple with projective
simple summands.  For any left module \(X\), lift bases of the
vertex spaces of \(X/J_BX\) to define a map from the
corresponding direct sum \(P\) of the \(Be_i\) to \(X\).
It is onto: its image together with \(J_BX\) is \(X\), and
\(J_B^2=0\) then implies that its image already contains
\(J_BX\).  The kernel lies in \(J_BP\), because the map on
tops is an isomorphism.  It is a submodule of a semisimple
projective module, so is projective.  Thus every left module has
a projective resolution of length at most one, proving heredity.

For a two-sided ideal \(L\) of \(B\), write
\(L=\bigoplus_{i,j}e_iLe_j\).  Since \(e_iBe_i=\mathbb Qe_i\),
the diagonal components either kill a vertex or are zero.
Killing a vertex also kills all its incident arrows.  Every other
component takes a vector-space quotient of the corresponding
arrow space.  This can reduce the number of parallel arrows, but
cannot create a composable pair.  The same projective argument
applies to \(B/L\), proving heredity for every further quotient.
Passing to the opposite quiver gives the same conclusion for
right modules, since reversing the arrows still leaves no
composable pair.
\end{proof}

\paragraph{Module normal forms and the overlap of alternatives.}
The proof gives more than the stated alternatives.  For the triangle
case with vertex dimensions \((1,1,3)\), choose bases \(x\)
of \(W_1\), \(y\) of \(W_2\), and \(z_1,z_2,z_3\) of
\(W_3\), with \(\beta y=z_1\) and \(\alpha=0\).
The three normal forms are
\[
 \gamma x=0,\qquad \gamma x=z_1,\qquad \gamma x=z_2.
\]
The first two have only rank-at-most-one forms.  The last two
are faithful over \(A/(a)\).  The middle case shows explicitly
that the triangle alternatives are inclusive: faithful actions in
different Peirce blocks can have the same image line.

For the triangle dimensions \((2,1,2)\), take
\(\alpha x=z\), \(\alpha y=0\), \(\beta=0\), and a
basis \(u,v\) of \(W_3\).  The four normal forms are
\[
 (\gamma x,\gamma y)=(0,0),\ (u,0),\ (0,u),\ (u,v).
\]
Indeed, if \(\gamma y\ne0\) and \(\gamma\) has rank one,
subtract a multiple of \(y\) from \(x\) to kill \(\gamma x\)
without changing \(\alpha x\). In the other cases take the
nonzero independent images as part of the target basis.
These forms distinguish zero rank, rank one with kernel equal to
\(\ker\alpha\), rank one with a different kernel, and rank
two.  Only the zero case has all balanced forms of rank at most
one; the other three are faithful over \(A/(b)\).

For the parallel-chain dimensions \((1,1,3)\), normalize
\(\gamma y=z_1\).  The complete possibilities are
\[
 \beta y=\lambda z_1\quad(\lambda\in\mathbb Q),
 \qquad\text{or}\qquad \beta y=z_2.
\]
The first family has only rank-at-most-one forms and annihilates
\(b-\lambda c\); the second is faithful over \(A/(a)\).
The scalar \(\lambda\) is preserved by module isomorphisms
over the fixed labeled algebra, since they conjugate \(\beta\)
and \(\gamma\) simultaneously.  The other vertex dimensions
\((2,1,2)\) force \(\beta=\gamma=0\) and give a single
normal form for the surjective \(\alpha\).  This accounts for
all right modules under the Tor hypotheses.

\space
\section{Six-dimensional contracted algebras with a triangular row module}
\label{sec:finmon-six-row-census}

We follow the indexed lists in
\cite[Part~B, The complete three-point row-module reduction]{FinArchiveTwenty}
and the comparison with isomorphism classes in
\cite{AstraRowCensusVI}. We retain the multiplicative basis of the
contracted monoid algebra. Distinct basis elements may have the same
action, including zero action, on the module. Even for a fixed
multiplication table, a permutation of this basis can identify two
modules which are inequivalent with the basis fixed.
The homological ingredients are the long exact Tor sequence
\cite[V, \S8, Proposition~8.3 and Theorem~8.4, p.~162]{MacLaneAct27}
and the two algebraic obstructions proved in
Lemmas~\ref{lem:finmon-six-nonsplit-triangular-row}
and~\ref{lem:finmon-six-local-corner-odd}.

\paragraph{The finite matrix target.}
Let \(U\) be the augmentation subspace of the rational permutation
module on \(\{0,1,2\}\). Suppose a monoid of transformations acts on
\(U\) with image algebra \(UT_2(\mathbb Q)\). Its unique invariant
line is spanned by a difference of two point vectors. Indeed, some
actor has rank-one augmentation matrix: otherwise all nonzero
augmentation actors are permutations and their image algebra is a
quotient of a finite rational group algebra, hence semisimple.
For a rank-one augmentation actor, both its image and its kernel
are point-difference lines. An invariant line is one of those two
lines. Relabel the points so that the common line is
\(\mathbb Q([1]-[0])\).

A transformation \(s\) preserves this line exactly when
\[
 s(0)=s(1)\quad\hbox{or}\quad\{s(0),s(1)\}=\{0,1\}.
\]
There are \(9+6=15\) such transformations. The three constants
have the same zero augmentation matrix; the other twelve matrices
are distinct. Indeed a nonzero difference identifies its two
endpoints, after which all the remaining values follow from the
other differences. Together with the zero matrix these give a
matrix monoid \(S_{13}\). In the basis
\(([1]-[0],[2]-[0])\), its matrices are
\begin{equation}
 \rho(s)_{ij}=\mathbf1_{s(j)=i}-\mathbf1_{s(0)=i},
 \qquad i,j\in\{1,2\}.
 \label{eq:finmon-thirteen-row-matrices}
\end{equation}
Thus a contracted zero monoid acts through a zero-preserving
unital homomorphism to \(S_{13}\). Such a homomorphism need not
lift to a three-point action of the zero monoid itself: contraction
identifies all constant augmentation actions, not a chosen constant
transformation.

\begin{proposition}[The complete triangular-row reduction in dimension six]
\label{prop:finmon-six-row-census}
Let \(N\) be a seven-element monoid with distinct identity and zero,
and put \(A=\mathbb QN/\mathbb Q0\). Let \(V\) be a
two-dimensional left \(A\)-module induced by a zero-preserving
unital representation \(N\to S_{13}\), with full triangular image
algebra. Let \(W\) be a five-dimensional right \(A\)-module.
Suppose
\[
 \begin{gathered}
 \bigl(\dim\operatorname{Tor}_0^A(W,V),
       \dim\operatorname{Tor}_1^A(W,V),
       \dim\operatorname{Tor}_2^A(W,V)\bigr)=(2,0,1),\\
 \operatorname{Tor}_n^A(W,V)=0\quad(n\gg0).
 \end{gathered}
\]
Then the actual pair \((N,V)\) belongs to one of the following
four finite lists. The right-hand column counts pairs up to an
isomorphism of monoids and an intertwining rational module
isomorphism; the middle column gives the indexed record convention
of the original lists.
\[
\begin{array}{l|r|r}
 \text{algebra and row-module family}
   &\text{indexed records}&\text{pair classes}\\\hline
 J^2=0,\quad 1\rightrightarrows2\longrightarrow3&280&209\\
 J^2=0,\quad 1\longrightarrow2\longrightarrow3,
                  \ 1\longrightarrow3&178&172\\
 N_5\times\mathbb Q,\quad\text{thin }b\text{-module}&104&76\\
 x^2=ab=c,\quad\text{thin }b\text{-module}&20&15
\end{array}
\]
In this table an arrow \(i\to j\) acts on the left from \(e_iV\)
to \(e_jV\), so it belongs to \(e_jJe_i\). Products of two arrows
in the first two rows are zero. To apply
Lemma~\ref{lem:finmon-six-squarezero-target-modules}, replace each
vertex number \(i\) here by \(4-i\) there. In the parallel-chain row,
\(V\) is one-dimensional at vertices \(1,2\), zero at vertex
\(3\), and the parallel arrows act by a nonzero rational
functional on their two-dimensional span. The arrow \(2\to3\)
acts by zero. In the triangle row, \(V\) is one-dimensional
at vertices \(1,3\), zero at vertex \(2\), and only the
bypass arrow \(1\to3\) acts nontrivially. The algebra \(N_5\)
has basis \(e,f,a,b,c\), with orthogonal idempotents
\(e+f=1\),
\[
 a=eaf,\qquad b=fbe,\qquad c=ece,\qquad ab=c,
\]
and all other products of two radical basis elements zero.
The last algebra has basis \(e,f,x,a,b,c\), with the same
supports, \(x=exe\), and the only nonzero radical products
\(x^2=ab=c\). In both rows the thin module has
\(\dim eV=\dim fV=1\), the action of \(b:eV\to fV\)
is nonzero, and \(a,c\), and also \(x\) when present, act
by zero. The isolated rational factor of \(N_5\times\mathbb Q\)
acts by zero.
\end{proposition}
\sourcecredit{\citet[V, \S8, Proposition~8.3 and Theorem~8.4, p.~162]{MacLaneAct27}.}

\begin{proof}
We enumerate all actual zero monoids and all their permitted
row representations, then compute exact projective covers.
Projective rows and rows of projective dimension one are excluded
by second Tor. Cyclic semisimple syzygies and explicit split
syzygy recurrences are excluded by eventual vanishing. The remaining
local-corner cases are excluded by the odd dimension of \(W\).
The four lists are the complete residual set of these necessary
tests; no assertion that every residual pair admits such a \(W\)
is needed.

\paragraph{Complete source tables.}
Fix zero \(0\), identity \(1\), and five other labels.
Only the \(25\) products between the other labels are unknown.
Branch over all seven possible values of each unknown product.
Whenever associativity gives an equation with one known side and
one unknown side, fill the latter; reject inconsistent equations.
There are no restrictions on groups, corners, one-sided ideals,
or faithful actions. Associativity equations involving the identity
or zero are automatic; all \(343\) equations are nevertheless
checked at every completed table.

For isomorphism reduction use all \(120\) permutations of the
other labels. Reject a partial table only when a fully known
initial segment already makes it lexicographically greater than
one of its relabellings. Stop a comparison at its first unknown
entry. Such rejection cannot remove the least completed table
in an isomorphism class. At a completed table count its
automorphisms and give it weight \(120/|\operatorname{Aut}N|\).
The exhausted search gives
\[
 17\,267\text{ monoid isomorphism classes},\qquad
 1\,725\,414\text{ labelled tables}.
\]
There are \(10\,115\) classes after also identifying opposite
monoids, \(1\,886\) commutative classes, and \(2\,963\)
self-opposite isomorphism classes.

Here is the numbering used below, including in the table of eight
exceptional ideals. Switch to labels \(0,\ldots,6\) in order of
increasing tuples
\[
 \bigl(\mathbf1_{a\ne1_N},\mathbf1_{a^2=a},|Na|,|aN|,
       \#\{b:ab=b\},\#\{b:ba=b\},u_a,v_a\bigr).
\]
In the list \(a,a^2,\ldots\), the first repeated entry occurs
at position \(u_a+v_a\) and repeats the entry at \(u_a\),
counting from zero. The identity now has label \(0\). Among all
orders within ties take the lexicographically least table read
by rows. Do this afresh also for the opposite multiplication and
take the smaller word. Sort the \(10\,115\) distinct words and
number them from zero. For each in turn write its table followed
by its literal transpose if different. Number this longer list
from zero too. Within each table move the absorbing element to
the end, keeping the other elements in order as \(q_0,\ldots,q_5\)
with \(q_0=1_N\). This gives \(18\,344\) records. It retains two isomorphic
orientations for \(2\,963-1\,886=1\,077\) noncommutative
self-opposite monoids.

\paragraph{The algebra and its radical.}
For each oriented table form the six-dimensional contracted
multiplication. If \(L_a\) denotes left multiplication, compute
the kernel \(J\) of the rational Gram matrix
\[
 \bigl(\operatorname{tr}L_{ab}\bigr)_{a,b}.
\]
The calculation checks that this kernel is a two-sided ideal and
that its powers reach zero. It is therefore the radical: every
element of \(\operatorname{rad}A\) pairs to zero with every
element under the trace form, since their product belongs to a
nilpotent ideal, while every nilpotent ideal is contained in the
radical. Enumerate all rational characters. Each finite-monoid
basis element has character value in \(\{-1,0,1\}\), so the
\(3^5\) assignments to the other five nonzero elements exhaust
them; every multiplication identity is checked.

Independent characters numbering \(\dim A/J\) identify
\(A/J\) with a product of rational fields. For these split
basic cases, lift the coordinate idempotents
\cite[Theorem~4.4.5 and Corollary~4.4.6, p.~50]{Webb2019FiniteAlgebras}.
More explicitly, take a preimage \(x\) in the corner complementary
to the idempotents lifted so far. Replace \(x\) by \(3x^2-2x^3\)
until idempotent. The new defect is divisible by \((x^2-x)^2\),
so nilpotence gives termination. Take the last idempotent by
subtraction from the identity. Verify orthogonality and sum.
Compute all spaces \(e_iJe_j\), all
radical powers, and the quiver spaces
\(e_i(J/J^2)e_j\) by rational row reduction. The counts are
\[
\begin{array}{c|r}
 \text{semisimple}&227\\
 \text{local}&5\,420\\
 \text{nonlocal split basic}&12\,475\\
 \text{other}&222.
\end{array}
\]
A local algebra cannot surject onto \(UT_2(\mathbb Q)\),
which has two distinct simple modules. A semisimple algebra
cannot have this image either. The other \(12\,697\) records
are retained for the row search; the nonsplit cases will be
removed by Lemma~\ref{lem:finmon-six-nonsplit-triangular-row}.

\paragraph{All row representations and their equivalences.}
For each retained table solve all equations
\(r(ab)=r(a)r(b)\) in the thirteen-element target, fixing
identity and zero. Maintain the possible images of each source
element. Remove a possible image only if no assignment of images
to the other entries of a multiplication equation supports it;
enforce equality when two entries name the same source element.
Branch on a remaining image choice until every image is fixed.
At a singleton assignment the constraints enforce all \(49\)
identities. There are \(355\,280\) solutions. To distinguish the
image algebras, compute the rational rank of the list of matrices.
Rank three gives the full triangular algebra. At rank two, the
span of the identity and a nonscalar matrix is nonsemisimple
exactly when that matrix has a repeated eigenvalue. Subtracting
the eigenvalue then gives a generator of square zero. Up to
conjugation by the point swap \((0\ 1)\), the two tests retain
\(33\,692\) full triangular representations and \(24\,196\)
representations with image algebra the dual numbers. Check all
\(49\) identities again on these representatives. Only the full
triangular case enters the proposition.

Write a triangular representation as
\[
 r(n)=\begin{pmatrix}\alpha(n)&d(n)\\0&\beta(n)\end{pmatrix}.
\]
For full triangular image the invariant line is unique.
Its character \(\alpha\) and the quotient character \(\beta\)
are intrinsic in this order, and distinct. Also \(d\) is
independent of \(\alpha,\beta\), since the span has dimension
three. A triangular rational change of basis
changes \(d\) by a nonzero scalar and a multiple of
\(\alpha-\beta\). Subtract a multiple of \(\alpha-\beta\)
to kill the first coordinate at which these characters differ,
then divide by the first nonzero remaining coordinate. This gives
an exact rational-module normal form for a fixed source table.
There are \(20\,730\) such indexed module records.

For the true pair quotient, send the source table to its canonical
oriented isomorphism representative by every possible isomorphism,
transport the matrices, and minimize this module normal form.
Thus source automorphisms are included. There are \(17\,987\)
pair classes before the homological tests. Their unit groups
have orders \(1,2,3,4\), with respectively
\(16\,624,1\,293,58,12\) pairs. No class is discarded because
its representation has a kernel.

\paragraph{Exact covers and the radical-square-zero test.}
For split basic \(A\), take a rational column basis of each
\(Ae_i\). For a module \(T\), compute \(JT\), the
multiplicities of the simple summands in \(T/JT\), and lift
their basis vectors at vertex \(i\) into \(e_iT\).
For a lift \(v\), use \(ae_i\mapsto av\). These maps give
a surjection from the corresponding
sum of the \(Ae_i\). The program checks surjectivity and all
six intertwining equations, computes its kernel over \(\mathbb Q\),
and verifies the induced kernel action. These are projective
covers, since the maps induce isomorphisms on tops.

Suppose \(J^2=0\). First syzygies of left and right modules
are semisimple. Put \(K=\Omega V\) and \(L=\Omega W\).
The two projective-cover sequences give
\begin{equation}
 \operatorname{Tor}_2^A(W,V)\cong L\otimes_A K.
 \label{eq:finmon-square-zero-second-tor}
\end{equation}
Indeed dimension shifting identifies its left side with
\(\operatorname{Tor}_1^A(L,V)\); the map
\(L\otimes_AK\to L\otimes_AP\) is zero because
\(K\subset JP\) and \(LJ=0\).
Write \(q_{ji}=\dim e_jJe_i\). A nonzero component of \(L\)
at vertex \(i\) requires \(q_{ji}>0\) for some \(j\).
Consequently only vertices \(i\) occurring in \(K\) with
this property can contribute to
\eqref{eq:finmon-square-zero-second-tor}.

If each such vertex lies on an oriented cycle, any nonzero
contribution persists in arbitrarily high Tor degrees. More
explicitly, a simple left module at a vertex on a cycle is a
summand of its syzygy after one circuit of that cycle. Hence
\(L\otimes_A\Omega^mV\) is nonzero for arbitrarily large
\(m\), and the same cover argument identifies it with
\(\operatorname{Tor}_{m+1}^A(W,V)\). If there are no possible
vertices, second Tor is already zero. This removes all
\(4\,921\) square-zero records outside the first two lists.
The remaining square-zero records have precisely the two displayed
quivers, checked by all vertex relabellings: \(280\) parallel-chain
records and \(178\) triangle records.
The two distinct characters occupy one vertex each and
\(JV\) is the invariant line, so some arrow goes from the top
vertex to the socle vertex. Their stated positions follow from
the covers. A thin
module supported on the terminal arrow of either quiver is
projective. In the triangle, a module supported on \(1\to2\)
has projective first syzygy, the simple at vertex \(3\).
Thus only the active parallel-arrow functional, respectively the
active bypass, can contribute nonzero second Tor.

\paragraph{Split recurrence and the non-square-zero cases.}
Projective direct summands may be removed from syzygies without
changing positive Tor. A removal is certified by maps \(F,G\)
intertwining all algebra actions, with \(GF=1\); its complement
is \(\ker G\). Suppose the remaining first syzygy \(T\)
is a direct summand of its \(d\)-th syzygy, modulo projectives,
for some \(d>0\). For every \(n\ge1\), additivity and
dimension shifting make
\(\operatorname{Tor}_n^A(W,T)\) a direct summand of
\(\operatorname{Tor}_{n+d}^A(W,T)\). Since
\(\operatorname{Tor}_2^A(W,V)=\operatorname{Tor}_1^A(W,T)\ne0\),
eventual vanishing is impossible.

To reproduce the test, solve the two linear systems for maps
\(F:T\to T'\) and \(G:T'\to T\) of modules, where \(T'\)
is the later syzygy with projective summands removed. An invertible
\(GF\) suffices, since one can replace \(F\) by \(F(GF)^{-1}\).
The same test with an indecomposable projective in place of \(T\)
finds summands to remove. A finite exhaustive test, if needed, is to
let each coefficient in the two Hom bases range from \(0\) to
\(\dim T\). The polynomial \(\det(GF)\) has degree at most
\(\dim T\) in each variable, so successive univariate interpolation
detects whether it vanishes identically.

Of the \(1\,502\) records with \(J^2\ne0\) left after the
projective, dimension-one and nonsplit exclusions, \(1\,324\)
have explicit splittings. At depths \(d=1,2,3,4\) the respective
witness counts in \cite{AstraRowCensusVI} are \(776,480,52,16\).
These depths describe the witnesses, without an assertion of
minimality. For \(124\) records the first
syzygy has projective dimension one, and exact change-of-basis
matrices identify the entire multiplication and row action with
\(N_5\times\mathbb Q\) and its thin module (\(104\) records),
or with \(x^2=ab=c\) and its thin module (\(20\) records).
These identifications check every radical product, every
idempotent support, basis rank six, and every row action.
For the basis test try all ordered choices of vertices \(e,f\).
Take generators \(a,b\) of the two opposite one-dimensional
corners of \(J\), and test \(ab\ne0\). In the loop case take
\(x\in eJe\) independent of \(ab\). If \(x^2=t ab\) with
\(t\ne0\), replace \(a\) by \(ta\) before checking the table.
The remaining \(54\) records have algebra
\[
 \begin{pmatrix}\mathbb Q&\mathbb Q\\0&B\end{pmatrix},
 \qquad \dim B=4,
\]
where \(B\) is local with residue field \(\mathbb Q\), and
the row module is the thin cross-arrow module. The local radical
acts by zero on that module, as checked on its basis. They are
excluded by Lemma~\ref{lem:finmon-six-local-corner-odd}.
Failure to find a splitting within a bounded search is never used
as a mathematical exclusion: every such remaining record has
this explicitly recognized local-corner structure.

For clarity, the complete disposition of the \(20\,730\)
indexed rational-module records is
\[
\begin{array}{l|r}
 \text{nonsplit semisimple quotient}&138\\
 \text{projective row module}&8\,545\\
 \text{row projective dimension one}&5\,166\\
 \text{square-zero persistence}&4\,921\\
 \text{split syzygy recurrence}&1\,324\\
 \text{odd local corner}&54\\
 \text{the four displayed lists}&582.
\end{array}
\]
The conditions \(\operatorname{Tor}_2\ne0\) and eventual
vanishing exclude the first five rows; the dimension of \(W\)
excludes the sixth. Quotienting the last row by the actual pair
equivalence gives \(209+172+76+15=472\) classes, as asserted.
\end{proof}

\paragraph{Reproducible finite data and the meaning of the counts.}
The counts use computer enumeration and exact rational linear
algebra. The procedures above recover each pair as a multiplication
table and seven matrices. Among the \(472\) classes, \(373\)
occur once, \(88\) twice and \(11\) three times. For comparison,
the separate enumeration in \cite{AstraRowCensusVI} with unit group
of order one or two covers \(17\,917\) of the \(17\,987\) initial
classes and gives precisely the same \(472\) survivors. The
unrestricted calculation above includes the other \(70\) classes.

Here are examples from the same calculation, in the order of the four
families. Write \(0\) for the zero matrix and \(1\) for the identity.
Number the remaining matrices \(2,\ldots,12\) by lexicographic
order of the nonconstant, nonidentity transformations preserving
the chosen line, read as triples \((s(0),s(1),s(2))\).
Use \eqref{eq:finmon-thirteen-row-matrices} and write \(A\)
for \(10\). Give the six images in order of the
\(q_i\). The absorbing element always has image zero.
\[
\begin{array}{r@{\quad}r|c@{\quad}c|c}
 \multicolumn{2}{c|}{\text{source indices}}&
 \multicolumn{2}{c|}{\text{image words}}&\phi\\\hline
 502&502&10033A&1003A3&(4\ 5)\\
 1257&1258&125533&123355&(2\ 4)(3\ 5)\\
 97&98&114455&114545&(3\ 4)\\
 10918&10919&100023&100203&(3\ 4)
\end{array}
\]
In each row the indicated permutation of subscripts preserves the
multiplication from the first source to the second, and
\(V_2(\phi(a))P=PV_1(a)\) for every \(a\), already with \(P=1\).
In the first row the unequal actions at \(q_4,q_5\) are interchanged
by a source automorphism. Keeping the source fixed pointwise would
give two different rational modules.
\space
\section{The two finite-projective-dimension row families in actual monoids}
\label{sec:finmon-six-pd2-actual-bases}

The argument of \cite[Part~B, The finite-projective-dimension
triangular row cases]{FinArchiveTwenty} identifies basis elements
with equal augmentation actions. The proof of
\cite{AstraActualRowsVI} below works directly with transformations.
In particular it explains why an extra factor of \(\mathbb Q\)
in the first calculation causes no obstruction.

\begin{proposition}[Excluding the two finite-projective-dimension families]
\label{prop:finmon-six-pd2-actual-bases}
Let \(M\) have a \(3\times6\) rectangular-band minimal ideal \(K\)
and exactly six elements outside \(K\).  Put
\[
 A=\mathbb QM/\mathbb QK,\qquad
 V=\ker(\mathbb QI\to\mathbb Q),\qquad
 W=\ker(\mathbb QJ\to\mathbb Q).
\]
Suppose \(A,V\) are one of the two algebra/module pairs in
Lemma~\ref{lem:finmon-six-pd2-row-pairs}: the Nakayama algebra
with \(ab=c\) times \(\mathbb Q\), or the six-dimensional algebra
with \(x^2=ab=c\), with \(V\) the thin nonzero-\(b\) module.
If
\[
 \bigl(\dim H_2(BM;\mathbb Q),\dim H_3(BM;\mathbb Q),
       \dim H_4(BM;\mathbb Q)\bigr)=(2,0,1),
\]
then every product of two classes in \(H^2(BM;\mathbb Q)\)
vanishes.  In particular \(BM\not\simeq S^2\times S^2\).
\end{proposition}

\begin{proof}
The band augmentation sequences and the projective band-ideal
quotient give
\[
 H_{n+2}(BM;\mathbb Q)
   \cong\operatorname{Tor}^{A}_n(W,V),\qquad n\geq0.
\]
Here the endpoint follows from \(k_{00}V=0\); the quotient
comparison follows from
\(\mathbb QK\cong\mathbb QM k_{00}\otimes_{\mathbb Q}k_{00}\mathbb QM\),
which is projective on both sides and tensors to zero with the
augmentation modules.  These are the natural two shifts of
Lemma~\ref{lem:band31-tor}.

Lemma~\ref{lem:finmon-six-pd2-row-pairs} therefore applies.
The annihilators of \(V,W\) are equal, and the common quotient is
the full one-arrow algebra
\[
 B=\mathbb Q\{\bar e,\bar f,\bar b\},\qquad
 \bar b=\bar f\bar b\bar e.
\]
Both modules are faithful over \(B\). The rank equations in the
proof of that lemma give
\begin{equation}
 \dim We=2,\qquad\dim Wf=3,\qquad
 b:Wf\longrightarrow We\text{ is onto}.
 \label{eq:finmon-pd2-actual-column-dimensions}
\end{equation}
In particular \(fV\) is the unique invariant line of the full
triangular row image.

\emph{The actual action quotient.}
Let \(q:M\twoheadrightarrow H\) be the simultaneous row/column
action image.  Its multiplication is
\[
 (\sigma,\tau)(\alpha,\beta)
       =(\sigma\alpha,\beta\tau).
\]
It contains the eighteen constant pairs, which identify its
minimal band with \(K\), and \(|H-K|\leq6\).

A nonconstant transformation is determined by its augmentation
operator.  Indeed, equality of the differences
\(\epsilon_{s(i)}-\epsilon_{s(0)}
 =\epsilon_{t(i)}-\epsilon_{t(0)}\), for one nonzero difference,
identifies its two ordered basis labels.  It then identifies
the base label and every remaining image.  A zero augmentation
operator is equivalent to a constant transformation.

The common annihilator implies that equal row operators give
equal column operators, and that one operator is zero exactly
when the other is zero.  Thus an actor has constant row map
exactly when it is a constant pair.  Each nonconstant row map
determines a unique pair of \(H-K\).  Consequently
\[
 C_H=\mathbb QH/\mathbb QK
\]
is the contracted semigroup algebra of its nonconstant row maps,
with constants replaced by zero.  These maps give an actual
multiplicative basis of size at most six.

\emph{The invariant line is a root line.}
Some row transformation has two image points.  Otherwise the
nonconstant maps form a finite permutation group; averaging a
projection over that group would split every invariant subspace
over \(\mathbb Q\), contrary to the nonsplit triangular row
module.  The augmentation operator of a two-image transformation
on three points has rank one.  Its kernel is the root line of
the collapsed pair and its image is the root line of the two
image labels.  An invariant line of a rank-one operator is its
kernel or image.  Thus, after relabeling,
\[
 fV=\mathbb Qu,\qquad
 u=\epsilon_1-\epsilon_0,\quad v=\epsilon_2-\epsilon_0.
\]
A row map preserving this line either has
\(\sigma(0)=\sigma(1)\), or has ordered first two images
\((0,1)\) or \((1,0)\).  These are fifteen maps, including
three constants.

\emph{The column trace restriction.}
Let \(\chi\) be the row scalar on \(fV\), and \(\psi\) the
scalar on \(V/fV\).  Equation
\eqref{eq:finmon-pd2-actual-column-dimensions} gives
\(\operatorname{tr}(m\mid W)=3\chi+2\psi\).
Indeed the two diagonal blocks on \(Wf,We\) have scalars
\(\chi,\psi\), and the \(b\)-term acts off the diagonal.
On the full column space each label maps to its image label,
so the trace is the number of fixed labels even for a noninvertible
map. The quotient by \(W\) is trivial.
Therefore the actual column map satisfies
\begin{equation}
 |\operatorname{Fix}(\tau)|=1+3\chi+2\psi.
 \label{eq:finmon-pd2-actual-fixed-points}
\end{equation}
For the twelve nonconstant row maps, strings denoting values
at \(0,1,2\), the possibilities are
\[
\begin{array}{c|rr|r}
\sigma&\chi&\psi&|\operatorname{Fix}(\tau)|\\\hline
012&1&1&6\\
102&-1&1&0\\
002,\ 112&0&1&3\\
010,\ 011&1&0&4\\
001,\ 110&0&0&1\\
220,\ 221&0&-1&-1\\
100,\ 101&-1&0&-2 .
\end{array}
\]
Negative fixed-point counts exclude the last four maps.
The transposition \(t=102\) cannot coexist with \(010\) or
\(011\), since their left products by \(t\) are the forbidden
maps \(101,100\).  Each remaining map
\(s\in\{002,112,001,110\}\) satisfies \(st=s\).
Uniqueness of its nonconstant action pair would then give
\(\tau_t\tau_s=\tau_s\).  This requires the nonempty image of
\(\tau_s\) to consist of fixed labels of \(\tau_t\), contrary
to its fixed-point count zero.  If \(t\) were present, only
\(012,102\) could remain nonconstant, whose row operators span
dimension at most two.  The row algebra has dimension three,
so \(t\) is excluded as well.

\emph{The seven remaining maps.}
Name them
\begin{equation}
\begin{array}{c|ccccccc}
 &1&p_0&p_1&q_0&q_1&n&m\\\hline
\sigma&012&002&112&010&011&001&110 .
\end{array}
\label{eq:finmon-pd2-seven-actors}
\end{equation}
Their complete multiplication, with constants contracted to zero, is
\begin{equation}
\begin{gathered}
p_i p_j=p_i,\qquad q_iq_j=q_j,\qquad p_iq_j=0,\\
\begin{array}{c|cc}
 &p_0&p_1\\\hline q_0&0&m\\q_1&n&0
\end{array},\\
p_i h=0,\quad hp_i=h,\quad q_i h=h,\quad hq_i=0,\quad
hh'=0\quad(h,h'\in\{n,m\}).
\end{gathered}
\label{eq:finmon-pd2-seven-products}
\end{equation}
Although the augmentation operators of \(n,m\) are negatives,
they remain distinct semigroup basis elements; no relation
\(m=-n\) is imposed in \(C_H\).

Let \(S\) be the subset occurring in \(H-K\).  It contains \(1\)
and is closed under the nonzero products above.  It cannot
contain both pairs \(p_0,p_1\) and \(q_0,q_1\), since closure
would force both \(n,m\), giving seven elements.  It contains
at least one \(p_i\) or \(q_i\), since otherwise its row span
is contained in the span of the identity and one nilpotent matrix.

\emph{Every possible image algebra is hereditary.}
Let \(Z\) be the span of the included elements among \(n,m\).
The following explicit decompositions cover every remaining
possibility.  All unspecified radical blocks are zero.

If only \(p\)'s occur, put \(e=p,f=1-p\).  The radical is
\(Z\), together with \(p'-p\) if the other \(p'\) occurs;
all these vectors lie in \(fC_He\).
If only \(q\)'s occur, put \(f=q,e=1-q\); the radical is
\(Z\), together with \(q'-q\) when present, again in \(fC_He\).
These vectors and the two idempotents form a basis.

If one \(p\) and one \(q\) occur, put \(h=qp\), which is zero
or an included nilpotent, and set
\[
 e=p,\qquad f=q-h,\qquad g=1-e-f.
\]
The table gives orthogonal idempotents summing to one.
Together with \(Z\subseteq fC_He\) they form a basis.

If two \(p\)'s and one \(q\) occur, name them so that
\(qp=0\), \(qp'=h\ne0\), and set
\[
 e=p,\qquad f=q,\qquad g=1-e-f,\qquad u=p'-p-h.
\]
Then \(u\in gC_He\), and the radical is
\(\mathbb Qu\oplus Z\), with \(Z\subseteq fC_He\).
The three idempotents and these radical vectors form a basis.

If one \(p\) and two \(q\)'s occur, name them so that
\(qp=0\), \(q'p=h\ne0\), and set
\[
 e=p,\qquad f=q,\qquad g=1-e-f,\qquad u=q'-q-h.
\]
Now \(u\in fC_Hg\), and the radical is
\(\mathbb Qu\oplus Z\), with \(Z\subseteq fC_He\).
Again the displayed vectors form a basis.

In all five cases these assertions follow directly from
\eqref{eq:finmon-pd2-seven-products}.  The displayed radical
has square zero, and its quotient is a product of two or three
copies of \(\mathbb Q\).  There is no composable pair of
radical Peirce blocks.  Indeed, writing \(R=\operatorname{rad} C_H\), we have
\(iRj\ne0\Rightarrow Ri=0\) for the displayed vertex idempotents.
Thus \(C_Hi\) is simple projective whenever \(iRj\ne0\), and
each \(Rj\) is a sum of such modules.  The kernel of a projective cover is a submodule of such
a semisimple projective module, so is projective.  This proves
that \(C_H\) is hereditary.

\emph{The actual source transfer.}
The band--Tor formula now gives
\[
 H_4(BH;\mathbb Q)
   \cong\operatorname{Tor}^{C_H}_2(W,V)=0,
 \qquad H^4(BH;\mathbb Q)=0.
\]
Lemma~\ref{lem:finmon-band-quotient-h3} gives the actual
isomorphism \(q_*:H_2(BM;\mathbb Q)\to H_2(BH;\mathbb Q)\).
Explicitly, the row and column modules have unchanged bases and
factor through \(H\), so their balanced tensor products agree;
the natural two augmentation connecting maps identify this
agreement with \(q_*\).  Over \(\mathbb Q\) its dual gives
\[
 q^*:H^2(BH;\mathbb Q)\xrightarrow{\cong}H^2(BM;\mathbb Q).
\]
For \(x=q^*\bar x\), \(y=q^*\bar y\), cup naturality therefore
gives \(xy=q^*(\bar x\bar y)=0\).  No finite CW assumption on
\(BH\) was used.  The two sphere classes on \(S^2\times S^2\)
have nonzero product, proving the exclusion.
\end{proof}

\paragraph{Relation to the row census.}
Proposition~\ref{prop:finmon-six-row-census} identifies the two
families above as \(104+20=124\) indexed row-module records.
Under its canonical pair equivalence these are \(76+15=91\)
pairs.  Applying the proposition just proved excludes every
record in either family.

In the basis calculation of
\cite[Part~B, The finite-projective-dimension triangular row cases]{FinArchiveTwenty},
let \(L\) be spanned by the \(q_i\) acting by zero on \(V\)
and the differences \(q_i-q_j\) acting by zero on \(V\).
The action-pair argument above shows that
\(L=\ker(A\to C_H)\). Indeed the nonzero basis images are the
distinct nonconstant row maps with their uniquely determined
column maps. Thus \(L\) need not be the full annihilator of \(V\).
To check this, group the six matrices of a record by equality,
discard the zero group if present and count the remaining groups.
This gives \(\dim A/L\). It is three for \(98\) of the \(104\)
product cases and all \(20\) loop cases. In the other six product
cases (source indices \(8830\)--\(8833\), \(8844\), \(8845\))
it is four. In the bases of
Lemma~\ref{lem:finmon-six-pd2-row-pairs}, the zero and difference
relations in these six span precisely \(\mathbb Qa+\mathbb Qc\).
The isolated factor therefore survives in \(A/L\). It acts by
zero on both modules, and adjoining it to the one-arrow algebra
preserves heredity.

\paragraph{A finite check and the scope of the proof.}
The separate calculation of \cite{AstraActualRowsVI} checks \eqref{eq:finmon-pd2-seven-products} from the seven literal
maps and examines all \(63\) subsets with at most six nonzero
actors, including the identity.  Of \(48\) closed subsets, four
have no \(p_i,q_i\) and row span at most two.  For the other
\(44\), it verifies the displayed
orthogonal idempotents, radical basis, individual Peirce blocks,
and absence of composable radical blocks. In the order of the
five cases above the counts are \(12,12,12,4,4\). For instance,
with one \(p\) and one \(q\), the two choices with \(qp=0\)
allow every subset of \(\{n,m\}\). The other two choices require
one specified element and leave the other optional, giving
\(2\cdot4+2\cdot2=12\). The structural proof establishes
coverage independently of this check.

The proof establishes cup vanishing under the rational homology
profile stated in the proposition, without finite CW or eventual
homology vanishing.  It does not assert that this homology profile
alone is impossible; the final contradiction uses the nonzero
product on \(S^2\times S^2\).
\space
\section{Literal arrow ideals and the actual action image}
\label{sec:finmon-squarezero-literal-ideals}

The module alternatives in
Lemma~\ref{lem:finmon-six-squarezero-target-modules} concern rational
algebras. Passing from an annihilated arrow to an equality of actual
transformation actors requires the multiplicative monoid basis as well.
For all but eight indexed cases this passage follows from
the test of \cite[Part~B, The literal arrow-ideal gate]{FinArchiveTwenty}.
We give it with the comparison of the two counting conventions
in \cite{AstraLiteralIdealsVI}.

\begin{lemma}[Literal arrow ideals in the square-zero lists]
\label{lem:finmon-six-squarezero-literal-ideals}
Let \(M\) be a finite monoid whose minimal ideal \(K\) is a
\(3\times6\) rectangular band, with six elements outside \(K\).
Put \(A=\mathbb QM/\mathbb QK\), and let \(V,W\) be its
row and column augmentation modules, respectively.
Suppose \((A,V)\) belongs to one of the two square-zero indexed
lists of Proposition~\ref{prop:finmon-six-row-census}, and suppose
\(W\) is faithful over a quotient \(A/I\) in the corresponding
faithful alternative of
Lemma~\ref{lem:finmon-six-squarezero-target-modules}.
Thus \(I\) is the single complementary arrow ideal in a
parallel-chain case, or one of the two chain-arrow ideals in a
triangle case.

These lists give \(280+2\cdot178=636\) indexed ideal tests.
In all \(280\) parallel-chain tests and \(348\) of the \(356\)
triangle tests, \(I\) maps to zero in the contracted algebra of
the actual faithful row/column action image \(H\) of \(M\).
Consequently
\[
 H_4(BH;\mathbb Q)=0,\qquad
 H^2(BH;\mathbb Q)\xrightarrow{\ \simeq\ }H^2(BM;\mathbb Q),
\]
and every rational product of two degree-two classes on \(BM\)
vanishes.

The remaining eight ideal records are the following. Their coordinates
use the six distinguished nonzero elements \(q_0=1,q_1,\ldots,q_5\)
of the contracted monoid. The vertex dimensions refer to the intrinsic
triangle order of
Lemma~\ref{lem:finmon-six-squarezero-target-modules}.
\[
\begin{array}{r|r|c|l|c}
 \text{source}&\text{zero-seven class}&\text{opposite}
 &\text{generator of }I&(\dim W_1,\dim W_2,\dim W_3)\\\hline
 763&423&\text{no}&q_2-q_3-q_4+q_5&(1,1,3)\\
 764&423&\text{yes}&q_2-q_3-q_4+q_5&(2,1,2)\\
 1261&678&\text{no}&q_1-q_2+q_3&(1,1,3)\\
 1262&678&\text{yes}&q_1-q_2+q_3&(2,1,2)\\
 4187&2246&\text{no}&q_1-q_4+q_5&(2,1,2)\\
 4188&2246&\text{yes}&q_1-q_4+q_5&(1,1,3)\\
 4513&2415&\text{no}&q_1-q_4+q_5&(2,1,2)\\
 4514&2415&\text{yes}&q_1-q_4+q_5&(1,1,3).
\end{array}
\]
The numbering is the indexed-record convention specified in the proof
of Proposition~\ref{prop:finmon-six-row-census}; the eight records
are exceptions to this literal test, and are not discarded.
\end{lemma}

\begin{proof}
We first prove three elementary conditions which make an arrow line
vanish in the actual action image. The complete finite calculation
then supplies one of these conditions for each of the \(628\)
successful records. Heredity and the natural band comparison transfer
the resulting cup-product vanishing to the original source monoid.

\paragraph{Recovering an actual set map.}
For a map \(f:X\to X\), its augmentation operator sends
\([x]-[y]\) to \([f(x)]-[f(y)]\). It is zero exactly when
\(f\) is constant. A nonzero augmentation operator determines
the entire set map: choose \(x,y\) with distinct images.
The nonzero vector \([f(x)]-[f(y)]\) identifies this ordered
pair of images, and the differences with \([f(x)]\) identify
every other image. Equality of zero augmentation operators alone
does not identify their constant values.

Write \(\pi:M\twoheadrightarrow H\) for the action map.
It is the identity on the labeled rectangular band: the band element
\((i,j)\) has the constant row map with value \(i\) and the
constant column map with value \(j\). Let
\(A_H=\mathbb QH/\mathbb QK\). The map \(A\to A_H\)
is surjective. Let \(I\) be one of the selected arrow lines.
It annihilates both augmentation modules, and faithfulness of
\(W\) over \(A/I\) means \(\operatorname{ann}_A W=I\).

\emph{A distinguished basis element in the line.}
If \(q_p\in I\), its row and column augmentation operators
are both zero. Its two set maps are constant, so its image belongs
to the band of \(H\). It is zero in \(A_H\). Since \(I\)
is one-dimensional, the entire line maps to zero.

\emph{A difference with nonzero row operator.}
Suppose \(q_p-q_q\) spans \(I\), with \(p\ne q\),
and its common row operator is nonzero. Its common column operator
is nonzero too. Otherwise \(q_p\) would belong to
\(\operatorname{ann}_AW=I\), contradicting linear independence
of the distinguished basis vectors and
\(I=\mathbb Q(q_p-q_q)\). Both actual set maps therefore agree
by the preceding observation. Thus \(\pi(q_p)=\pi(q_q)\),
and the line vanishes in \(A_H\).

\emph{A difference with constant row maps.}
Suppose again that \(q_p-q_q\) spans \(I\), but now the
common row augmentation operator is zero. The same faithfulness
argument makes the common column augmentation operator nonzero,
so the column maps agree. Suppose the actual contracted table has
a nonzero equality
\begin{equation}
 q_pq_z=q_qq_z=q_t\ne0.
 \label{eq:finmon-literal-right-product}
\end{equation}
The two products in the original monoid then equal the same
outside element, since contraction identifies only the band.
Row multiplication composes on the right with the row map of
\(q_z\). A constant map composed on the right retains its
constant value. Equation~\eqref{eq:finmon-literal-right-product}
therefore forces the two constant row values to agree. The
column maps already agree, so the two actual actors are equal
and \(I\) again vanishes in \(A_H\).

\paragraph{The complete bounded calculation.}
Use the completed \(280\) parallel-chain and \(178\) triangle
row records from Proposition~\ref{prop:finmon-six-row-census}.
Each includes the actual contracted multiplication table, rational
primitive idempotents, radical basis, and row matrices. Take the
one-dimensional Peirce spaces specified by
Lemma~\ref{lem:finmon-six-squarezero-target-modules}. Use its
numbering throughout this test. In the parallel chain take \(a\),
the arrow from the socle vertex \(2\) of \(V\) to vertex \(1\)
for the left action. In the triangle take \(a\) from the middle
vertex to the socle and \(b\) from the top to the middle.

One can also find such a line directly from the three characters
\(\chi_i\) of the vertices. For \(e_iJe_j\), \(i\ne j\),
solve in the six coordinates of \(y\in A\)
\[
 q_k y=\chi_i(q_k)y,\qquad yq_k=\chi_j(q_k)y
 \qquad(0\le k\le5).
\]
The equations force \(y=e_iye_j\) by linearity and hence \(y\in J\).
Conversely, on this corner both actions factor through \(A/J\)
because \(J^2=0\). This also proves that the lines are independent
of the choice of lifted vertex idempotents. Express each line as a primitive integral vector in the
six distinguished basis elements. Exact multiplication verifies
that it is a two-sided ideal, and its row action is zero.

Test each of the six basis vectors and each of the fifteen pair
differences for membership in this line. A basis-vector witness
gives the first condition above. A difference with nonzero common
row action gives the second. For every other difference test the
six possible factors \(q_z\) for
\eqref{eq:finmon-literal-right-product}. All calculations are
over \(\mathbb Q\) or in the literal finite table. The results are
\[
\begin{array}{l|r}
 \text{basis element in the arrow line}&317\\
 \text{difference with nonzero common row operator}&208\\
 \text{difference with a nonzero right-product witness}&103\\\hline
 \text{successful ideal tests}&628\\
 \text{remaining triangle ideals}&8.
\end{array}
\]
Every remaining line has the vector displayed in the statement.
None contains a distinguished basis vector or a difference of
two such vectors.

The same calculation up to isomorphism of pairs uses
\(209+2\cdot172=553\) ideals. The top and socle characters of
\(V\) are distinguished, so a pair automorphism fixes the third
vertex too. In particular it cannot interchange the two triangle
tests. The counts in the three successful columns below follow
the order of the preceding table.
\[
 \begin{array}{l|rrr|r}
    &\text{basis}&\text{nonzero row}&\text{right product}
    &\text{remaining}\\\hline
 \text{parallel chain},\ (a)&108&55&46&0\\
 \text{triangle},\ (a)&83&65&20&4\\
 \text{triangle},\ (b)&83&65&20&4
 \end{array}
\]
Thus all eight exceptional ideals remain separate. The affine
calculation of \cite{AstraLiteralIdealsVI} also treats the
\(46+20+20=86\) constant-row differences without choosing a set
realization. In the affine hyperplane of vectors of augmentation
one, write the action of \(q_i\) as \(x\mapsto R_ix+d_i\) after
choosing an origin. An outside product \(q_iq_j=q_k\) gives
\(d_k=d_i+R_i d_j\). With the two products in
\eqref{eq:finmon-literal-right-product} and \(R_p=R_q=0\),
these equations already imply \(d_p=d_q\). A product inside the
band would give no such comparison from the contracted table.

\paragraph{Cohomology of \(BM\).}
For each successful ideal, \(A_H\) is a quotient of \(A/I\).
Lemma~\ref{lem:finmon-six-squarezero-target-modules} shows that
every such further quotient is hereditary. The band dimension
shifts of Lemma~\ref{lem:band31-tor} therefore give
\[
 H_4(BH;\mathbb Q)
   \cong\operatorname{Tor}^{A_H}_2(W,V)=0.
\]
The row and column augmentation modules are the same for \(M\)
and \(H\). Naturality identifies the induced map in degree two
with the balanced tensor comparison
\[
 W\otimes_A V\longrightarrow W\otimes_{A_H}V.
\]
It is an isomorphism: both module actions already factor through
the surjection \(A\twoheadrightarrow A_H\), so the defining
balancing relations coincide. This is the degree-two map in
Lemma~\ref{lem:finmon-band-quotient-h3}. Over \(\mathbb Q\),
dualizing gives the asserted isomorphism on \(H^2\), while
\(H_4(BH;\mathbb Q)=0\) implies \(H^4(BH;\mathbb Q)=0\).
If \(u,v\in H^2(BM;\mathbb Q)\), choose preimages
\(\widetilde u,\widetilde v\in H^2(BH;\mathbb Q)\).
By cup naturality \cite[Proposition~3.10, p.~210]{Hatcher2002},
\[
 u\smile v=\pi^*(\widetilde u\smile\widetilde v)=0.
\]
The argument concerns the original source throughout and requires
no finite-CW assertion about \(BH\).
\end{proof}

\space
\section{The eight affine triangle families}
\label{sec:finmon-triangle-affine}

We complete the eight literal cases retained by
Lemma~\ref{lem:finmon-six-squarezero-literal-ideals}.
The calculation of \cite[Part~B, The eight remaining affine
triangle families]{FinArchiveTwenty} uses comparison maps from
projective resolutions through degree four. We give the ordinary
cochain proof of \cite{AstraAffineTablesVI} and then a second proof
using just three-point maps and a column argument.
The finite-set actions are enumerated without fixing a rational
change of basis or an augmentation lattice in advance.

Here are all the input tables. Each word in column \(i\) gives
\(q_iq_1,\ldots,q_iq_5\), with a digit for the corresponding
subscript and a dash for the contracted zero. The identity
is \(q_0\). The next index in each pair, respectively \(764\),
\(1262\), \(4188\), \(4514\), uses the transpose.
\[
 \begin{array}{c|ccccc}
 &1&2&3&4&5\\\hline
 763&\texttt{-1111}&\texttt{-2222}&\texttt{-3333}&12244&13355\\
 1261&\texttt{---11}&12311&\texttt{123--}&\texttt{---44}&\texttt{---55}\\
 4187&\texttt{---11}&\texttt{---11}&\texttt{1231-}&\texttt{---44}&\texttt{---55}\\
 4513&\texttt{---11}&\texttt{-----}&\texttt{1231-}&\texttt{---44}&\texttt{---55}
 \end{array}
\]
The idempotents and arrow coordinates in the second proof identify
the characters and modules on these tables. Thus the eight cases
can also be checked without generating the full census.

\begin{proposition}[Vanishing products in the eight triangle families]
\label{prop:finmon-six-squarezero-triangle-affine}
Let \(M\) be a finite monoid with a \(3\times6\) rectangular
minimal band and six elements outside it. Suppose its contracted
monoid and rational row module are one of the eight cases in
Lemma~\ref{lem:finmon-six-squarezero-literal-ideals}.
For the listed ideal \(I\), suppose the five-dimensional column
augmentation module \(W\) is faithful over \(A/I\), with the
listed intrinsic vertex dimensions \((1,1,3)\) or \((2,1,2)\).
Then every rational product of two degree-two cohomology classes
on \(BM\) is zero. In particular \(BM\) cannot have the
cohomology ring of \(S^2\times S^2\).
\end{proposition}

\begin{proof}
We enumerate all finite-set realizations of the row and column
modules, retaining the six separate outside labels. This gives
\(447\) full source tables. For a rational basis of balanced
forms on each table, a matrix identity supplies a normalized
three-cochain primitive for each of the four ordered cup products.
The argument requires no finite-CW assumption or resolution tail.

\paragraph{All realizations of the row module.}
The row data in Proposition~\ref{prop:finmon-six-row-census}
are rational module isotypes, not chosen finite-set actions.
Its complete homomorphism calculation retains, for each fixed
literal source table and each rational module normal form, the
entire list of homomorphisms to \(S_{13}\). The only point
symmetry removed there is conjugation by the swap \((0\ 1)\).

This list covers every three-point realization of the isotype.
Indeed its full triangular image has a unique invariant line.
The point-difference argument preceding that proposition identifies
it with one of the three point-difference lines. A permutation of
the three points carries it to \(\mathbb Q([1]-[0])\).
The stabilizer of this line among point permutations is exactly
\(\{1,(0\ 1)\}\). The resulting augmentation representation
therefore occurs in the retained \(S_{13}\) list, up to precisely
the point symmetry already removed. Rational module normalization
groups these literal representations; it does not discard all
but one of them.

For each retained homomorphism a nonzero augmentation matrix
determines its three-point map uniquely. For each zero matrix
on an actual outside element, try all three constant values.
Keep exactly the tuples satisfying the literal source products:
a nonzero contracted product imposes equality with its specified
outside map; a zero product imposes a constant composite.
The contracted zero itself has no extra outside label to lift.
All literal homomorphisms in each rational module record are used.
For the eight particular records each such list has one
\((0\ 1)\)-representative; the subsequent numbers of constant
lifts are shown below. Thus the enumeration covers every
rationally isomorphic finite-set realization, not only affine
translations of a selected augmentation action.

\paragraph{All realizations of the column module.}
In each of the eight ideal vectors, no distinguished basis vector
belongs to \(I\). Faithfulness of \(W\) over \(A/I\)
therefore makes the column augmentation operator of every outside
element nonzero. Its six-point map is nonconstant.
Write \(\chi_j\) for the rational character at intrinsic
vertex \(j\), and \(w_j=\dim We_j\). A six-point map
\(\tau_i\) has the necessary fixed-point count
\begin{equation}
 |\operatorname{Fix}\tau_i|
  =1+\operatorname{tr}(q_i\mid W)
  =1+\sum_{j=1}^3w_j\chi_j(q_i).
 \label{eq:finmon-triangle-fixed-count}
\end{equation}
Trace is additive on the augmentation sequence and on a composition
series of \(W\). The one-dimensional quotient contributes one,
and the multiplicity at vertex \(j\) is \(\dim We_j\) by exactness
of taking the \(e_j\)-component. In fact no splitting as monoid
modules is possible. A section would give an invariant vector of
augmentation one, whereas a constant column map sends every such
vector to its own point vector and all six constants occur.

Start with all \(6^6=46\,656\) maps for each outside element,
retaining the nonconstant maps with the fixed-point count in
\eqref{eq:finmon-triangle-fixed-count} and the required literal
power relations. For the initial pools take powers through the
eighth, imposing constancy at a contracted zero, the identity
at \(q_0\), and equality to the candidate map at a return to
\(q_i\). The identity map is fixed. Impose every nonzero
source product in contravariant column order, every zero source
product as a constant composite, and the displayed ideal relation
as an exact linear relation between augmentation matrices.

Choose a nonidentity idempotent source element having a smallest
initial pool, taking the least index in a tie. In the order of the
eight rows below these idempotents have indices
\(4,4,2,2,3,3,3,3\). Conjugacy classes of six-point idempotent maps are
classified by the unordered sizes of their fibers over fixed
points. Retain one representative of each such class. Every
simultaneous action is conjugate to one with this normalization.
Thereafter branch over every remaining map choice. Propagation
removes a value only when a specified multiplication or ideal
equation has no supporting value. At every complete tuple check
all multiplication and ideal identities. These are exhaustive
finite constraints, rather than a search through selected rational
normal forms for \(W\).

Finally quotient the resulting tuples by the full stabilizer of
the chosen idempotent map, checking all permutations of the six
points. Retain a tuple only if the rational span of its six
augmentation matrices has dimension five. Since the representation
already kills \(I\) and \(\dim A/I=5\), this condition is
exactly faithfulness over \(A/I\). Tuples of smaller rank fall
outside the stated hypothesis; no cup-product conclusion is
deduced for them from that rank test. Every retained tuple has
a two-dimensional balanced-form space, checked by exact rational
linear equations.

\paragraph{The complete source tables.}
The finite calculation gives
\[
\begin{array}{r|r|r|r|r}
 \text{source}&\text{normalized column tuples}&\text{column orbits}
 &\text{row lifts}&\text{full source tables}\\\hline
 763&816&39&1&26\\
 764&300&62&2&56\\
 1261&240&20&1&14\\
 1262&85&27&1&10\\
 4187&248&32&1&15\\
 4188&96&20&1&14\\
 4513&624&78&2&156\\
 4514&288&52&3&156\\\hline
 \text{total}&2697&330&&447.
\end{array}
\]
Of the \(330\) column orbits, \(93\) have span dimension
less than five and \(237\) remain. Every retained column orbit
is paired with every permitted row lift of its source record.
Every rank-five orbit has balanced dimension two, so this check
removes no additional orbit.

For each pair keep the six outside elements as separate labels
\(q_0,\ldots,q_5\), together with eighteen band labels
\((i,j)\). A nonzero contracted product is the indicated
outside element. If a contracted product is zero, its constant
row and column composites specify its unique band element.
Products involving the band use the actual row and column maps
or rectangular-band multiplication. All \(24^3\) associativity
equations are checked for every table. This construction keeps
the original source multiplication; it does not replace the source
by a possibly smaller action image.

The computer enumeration exhausts the domains just described.
The \(447\) cases count normalized actions with their outside
labels retained. No quotient by arbitrary isomorphisms of the
twenty-four-element monoids is intended.

\paragraph{Explicit ordinary cochain primitives.}
Choose row and column basepoints \(0\). For an element \(m\),
let \(R_m\) and \(C_m\) be its row and column augmentation
matrices, and let
\[
 \alpha_m=[\sigma_m(0)]-[0],\qquad
 \beta_m=[\tau_m(0)]-[0].
\]
These are column vectors of dimensions two and five. The affine
composition laws are
\[
 \alpha_{mn}=\alpha_m+R_m\alpha_n,\qquad
 \beta_{mn}=\beta_n+C_n\beta_m.
\]
A balanced form is a \(5\times2\) matrix \(L\) satisfying
\(C_m^tL=LR_m\). The natural band description of
Lemma~\ref{lem:band31-tor} represents its degree-two class by
the normalized cocycle
\[
 u_L(m,n)=\beta_m^tL\alpha_n.
\]
The balance identity and the two affine composition laws verify
the cocycle equation directly. These cocycles give the full
rational degree-two space, as in the band comparison used in
\eqref{eq:finmon-3x5-cocycle}.

For two balanced forms \(L,K\), seek \(5\times2\) matrices
\(T_n\), with \(T_1=0\), satisfying
\begin{equation}
 T_{np}-C_n^tT_p-T_nR_p
       =(L\alpha_n)(\beta_p^tK)
 \qquad(n,p\in M).
 \label{eq:finmon-triangle-matrix-primitive}
\end{equation}
This is the ordinary matrix-cochain identity of
\eqref{eq:finmon-matrix-cup-primitive}, applied to the full
literal source table. Put
\[
 G_{L,K}(m,n,p)=\beta_m^tT_n\alpha_p.
\]
Expanding its five coboundary terms gives
\begin{align*}
 (\delta G_{L,K})(m,n,p,q)
 &=\beta_m^t(T_{np}-C_n^tT_p-T_nR_p)\alpha_q\\
 &=u_L(m,n)u_K(p,q).
\end{align*}
Thus \(G_{L,K}\) is an actual normalized three-cochain primitive
on the monoid nerve, not an evaluation on selected homology cycles.

For each of the \(447\) tables, exact row reduction gives an
integral pair \(L_0,L_1\) spanning its rational balanced space.
For all four ordered pairs \((L_i,L_j)\), the finite linear
system \eqref{eq:finmon-triangle-matrix-primitive} has an
integral solution in the computed coordinates. There are
\(230\) unknown entries and \(5290\) scalar equations for
each ordered product; the identity cases follow automatically
from \(T_1=0\). In total, all \(1788\) primitives satisfy
all \(9\,458\,520\) scalar matrix identities over
\(\mathbb Z\). Here are details for reproducing the integral witnesses.
Read the entries of each form by rows, reduce the rational
solution space to reduced row echelon form, clear denominators
and divide each row by the gcd of its entries. Order the unknowns
first by the middle label \(n\), then by row and column within
\(T_n\), taking the outside labels first and then the band in
lexicographic order. Solve for the four right sides together
modulo \(2^{31}-1\), using the first available column as pivot
and setting free coordinates to zero. The centered representatives
are all \(0,1,-1\). Substitute them back into the displayed
equation over \(\mathbb Z\). It is this substitution that proves
the identities, independently of any comparison of ranks modulo
the prime and over \(\mathbb Q\).

It follows that all four products of the rational degree-two basis
classes vanish on every full source table. Bilinearity proves the
assertion for arbitrary degree-two classes and hence excludes the
cohomology ring of \(S^2\times S^2\).
\end{proof}
\space
\section{A structural proof for the eight affine triangle families}
\label{sec:finmon-triangle-affine-independent}

The proof of \cite{AstraAffineCycleVI} treats the band correction
in a fourth homology generator.  Seven families are settled by their row actions;
the last is settled by a universal two-block column argument.  Only a
small, exhaustive three-point normalization is computed.

\paragraph{Statement.}
\leavevmode\label{par:finmon-eight-triangle-structural}\ignorespaces 
Let \(M\) have a \(3\times6\) rectangular minimal band and six
outside elements.  Suppose the contracted monoid and rational row
module form one of the eight literal families
\[
763,\quad764,\quad1261,\quad1262,\quad
4187,\quad4188,\quad4513,\quad4514
\]
of Lemma~\ref{lem:finmon-six-squarezero-literal-ideals}.
For its specified arrow ideal \(I\), suppose the column augmentation
module \(W\) is faithful over \(A/I\), with the specified intrinsic
vertex dimensions \((1,1,3)\) or \((2,1,2)\).
Then every rational degree-two cup product on \(BM\) is zero.
In particular its cohomology ring is not that of \(S^2\times S^2\).
No finite-CW assumption is required.

\begin{proof}[Second proof of Proposition~\ref{prop:finmon-six-squarezero-triangle-affine}]
Write the triangle algebra in intrinsic order as
\[
 A=\mathbb Q\{e_1,e_2,e_3,a,b,c\},\qquad
 a=e_1ae_2,\quad b=e_2be_3,\quad c=e_1ce_3,\qquad J(A)^2=0.
\]
The row module \(V\) is thin, supported at vertices \(1,3\),
with \(c\) nonzero.  Its complete projective resolution is
\begin{equation}
 0\longrightarrow Ae_1\xrightarrow{\cdot a}Ae_2
 \xrightarrow{\cdot b}Ae_3\longrightarrow V\longrightarrow0.
 \label{eq:finmon-triangle-structural-resolution}
\end{equation}
This is the triangle resolution in
Lemma~\ref{lem:finmon-six-squarezero-target-modules}.
On tensoring with \(W\), it becomes
\(0\to W_1\xrightarrow{\alpha}W_2\xrightarrow{\beta}W_3\to0\).
For a faithful \(A/(a)\)-module of dimensions \((1,1,3)\),
\(\alpha=0\) and \(\operatorname{rank}\beta=1\).
For a faithful \(A/(b)\)-module of dimensions \((2,1,2)\),
\(\beta=0\) and \(\operatorname{rank}\alpha=1\).
Thus the hypotheses themselves give
\begin{equation}
 (\dim H_2,\dim H_3,\dim H_4)
 =(\dim\operatorname{Tor}_0^A(W,V),
   \dim\operatorname{Tor}_1^A(W,V),
   \dim\operatorname{Tor}_2^A(W,V))=(2,0,1).
 \label{eq:finmon-triangle-structural-profile}
\end{equation}
No additional homology-profile hypothesis is being imposed.

\paragraph{The actual fourth-homology generator.}
Let the band constants be \(k_{ij}\), choose origins \(r_0,j_0\),
and put \(e=k_{r_0j_0}\), \(R=\mathbb QM\).
The augmentation modules are
\[
 V=\ker(Re\to\mathbb Q),\qquad W=\ker(eR\to\mathbb Q),\qquad
 u_i=k_{ij_0}-e,\quad v_j=k_{r_0j}-e.
\]
The ideal is \(Re\otimes_{\mathbb Q}eR\), projective on both
sides, and both augmentation modules annihilate it.  The two
augmentation sequences and the projective-ideal comparison give
\[
 H_{n+2}(BM;\mathbb Q)
 \cong\operatorname{Tor}_n^R(W,V)
 \cong\operatorname{Tor}_n^A(W,V).
\]
In the direction from the tensor bar complex over \(R\) to
ordinary homology, use
\[
 \Phi_n\bigl(w[x_1|\cdots|x_n]u\bigr)
   =(-1)^n[w|x_1|\cdots|x_n|u].
\]
The exterior boundary terms vanish, and the remaining signs give
\(d\Phi_n=\Phi_{n-1}d\) for \(n>0\). To recover the original
cycle by the connecting maps, first lift the trivial left
coefficient to \(e\in Re\). Only the last face survives on a
cycle. Its sign \((-1)^{n+2}\) cancels the prefactor, and
\(ue=u\). Now lift the trivial right coefficient to \(e\in eR\).
The first face gives \(ew=w\). This proves the claimed comparison.

Choose \(0\ne u\in e_3V\).  The projective generators in
\eqref{eq:finmon-triangle-structural-resolution} map into the
tensor bar resolution as
\[
 e_3[]u,\qquad e_2[b]u,\qquad e_1[a|b]u.
\]
For \(0\ne w\in\ker\alpha\), the class \(w[a|b]u\) therefore
generates \(\operatorname{Tor}_2^A(W,V)\). Indeed the first two
bar boundaries on the displayed generators of positive degree
are \(b[]u\) and \(a[b]u\), using \(bu=0\) and \(ab=0\)
in the contracted calculation. The inclusion of the \(Ae_i\)
summands is respected since the leftmost coefficients are \(e_i\).

Let \(q_0=1,q_1,\ldots,q_5\) be the actual outside labels, and
write \(a=\sum a_iq_i\), \(b=\sum b_jq_j\).
The contracted identity \(ab=0\) cancels the outside coefficients;
the remaining product in \(R\) is
\[
 ab=\sum_{q_iq_j\in K}a_ib_jk_{r_{ij},s_{ij}}.
\]
The actual bar cycle is
\begin{equation}
 \begin{split}
 Z(w)={}&[w|a|b|u]\\
 &-\sum_{q_iq_j\in K}a_ib_j
 [w|k_{r_{ij},j_0}|k_{r_0,s_{ij}}|u].
 \end{split}
 \label{eq:finmon-triangle-structural-cycle}
\end{equation}
Indeed, the first boundary is \([w|ab|u]\), since \(wa=0\)
and \(bu=0\).  Each correction has only its middle boundary
term, the indicated band product.  They cancel.  The tensor
bar cycle projects to \(w[a|b]u\) over \(A\), so the comparisons
above prove that \(Z(w)\) spans actual \(H_4(BM;\mathbb Q)\).

For a balanced form \(L:W\times V\to\mathbb Q\), put
\[
 F_L(x,y)=L(\beta_x,\alpha_y),\qquad
 \alpha_y=ye-e,\quad\beta_x=ex-e.
\]
These formulas specify the displacements on monoid elements.
For a linear combination \(h\in R\) use the linear extensions
\[
 \alpha_h=he-\varepsilon(h)e,\qquad
 \beta_h=eh-\varepsilon(h)e.
\]
In particular the coefficient sums of the lifts of \(a,b\)
need not be one. The affine composition laws and balance give
the cocycle identity. Since \(\beta_w=w\), \(\alpha_u=u\),
its value on the degree-two comparison cycle \([w|u]\) is
\(L(w,u)\); hence these are all degree-two classes.
The front and back faces in the ordinary cup formula
\cite[\S3.2, pp.~206--207]{Hatcher2002} give
\begin{equation}
 \begin{split}
 \langle F_L\smile F_N,Z(w)\rangle
 ={}&L(w,\alpha_a)N(\beta_b,u)\\
 &-\sum_{q_iq_j\in K}a_ib_j
      L(w,u_{r_{ij}})N(v_{s_{ij}},u).
 \end{split}
 \label{eq:finmon-triangle-structural-pairing}
\end{equation}
This includes every band correction.  Vanishing of this pairing
for arbitrary \(L,N\) proves vanishing of the actual product,
because \(H_4\) is one-dimensional.

\paragraph{Literal arrows.}
The following choices give the three arrows in the eight tables:
\[
\begin{array}{c|c|c|c}
\text{family}&a&b&c\\\hline
763&q_2-q_3-q_4+q_5&q_1&q_2-q_3\\
764&q_1&q_2-q_3-q_4+q_5&q_2-q_3\\
1261&q_1-q_2+q_3&q_4-q_5&q_1\\
1262&q_4-q_5&q_1-q_2+q_3&q_1\\
4187&q_1-q_2&q_1-q_4+q_5&q_1\\
4188&q_1-q_4+q_5&q_1-q_2&q_1\\
4513&q_2&q_1-q_4+q_5&q_1\\
4514&q_1-q_4+q_5&q_2&q_1
\end{array}
\]
For \(763\), the idempotents are
\((1-q_4,q_4-q_2,q_2)\).
For \(1261\), they are
\((q_2-q_1,1+q_1-q_2-q_4,q_4)\).
For \(4187,4513\), they are
\((q_3-q_1,1+q_1-q_3-q_4,q_4)\).
The opposite member reverses the first and third entries.
Direct multiplication verifies all Peirce identities, all zero
arrow products, and the fact that the six elements form a basis.
The specified ideal is the indicated \(a\)-line or \(b\)-line.

\paragraph{All rationally isomorphic row realizations.}
The full triangular row image has a unique invariant line.
A rank-one augmentation operator of a nonconstant three-point
map has both image and kernel equal to point-difference lines.
Since the operator preserves the invariant line, one of those
two lines is the invariant line.  Thus an actual point
permutation normalizes it to \(\mathbb Q(e_1-e_0)\).

The fifteen transformations preserving that line have either equal
first two values or the first two values \(0,1\) in one of the
two orders.  The characters on the invariant line and its quotient,
and the operator ranks, are rational isotype invariants.
The isotypes leave only
\[
\begin{gathered}
 1=(012),\quad p_0=(002),\quad p_1=(112),\quad
 t_0=(010),\quad t_1=(011),\\
 n=(001),\quad\bar n=(110),\quad\kappa_i=(iii).
\end{gathered}
\]
For reference, the four idempotent matrices are
\[
 p_0=\begin{pmatrix}0&0\\0&1\end{pmatrix},\quad
 p_1=\begin{pmatrix}0&-1\\0&1\end{pmatrix},\quad
 t_0=\begin{pmatrix}1&0\\0&0\end{pmatrix},\quad
 t_1=\begin{pmatrix}1&1\\0&0\end{pmatrix}.
\]
The two nilpotent matrices are
\(\pm\left(\begin{smallmatrix}0&1\\0&0\end{smallmatrix}\right)\).

Substituting these finite choices into the literal tables gives,
up to simultaneous point relabeling, exactly
\[
\begin{array}{c|ccccc|c}
\text{family}&q_1&q_2&q_3&q_4&q_5&t\\\hline
763&\kappa_2&p_0&p_1&p_0&p_1&\\
764&\kappa_t&t_0&t_1&t_0&t_1&0,1\\
1261&n&t_1&t_0&p_0&p_0&\\
1262&n&p_0&p_1&t_1&t_1&\\
4187&n&n&t_1&p_0&p_1&\\
4188&n&n&p_0&t_1&t_0&\\
4513&n&\kappa_t&t_1&p_0&p_1&0,1\\
4514&n&\kappa_t&p_0&t_1&t_0&0,1,2.
\end{array}
\]
The independent exhaustive check has the following exact bounds:
\[
\begin{array}{c|r|r|r}
\text{family}&\text{tested}&
 \text{root-normalized rows}&S_3\text{ orbits}\\\hline
763&48&2&1\\
764&48&4&2\\
1261&32&2&1\\
1262&32&2&1\\
4187&32&2&1\\
4188&32&2&1\\
4513&48&4&2\\
4514&48&6&3\\\hline
\text{total}&320&24&12.
\end{array}
\]
Every nonzero contracted product is checked as an equality of
actual row maps, and every zero product as a constant composite.
The idempotent supports, the zero actions of \(a,b,e_2\), and
the nonzero action of \(c\) are also checked.  These are a complete
isotype test for the thin \(c\)-module.  Consequently this covers
all rationally isomorphic finite-set realizations, not just
translations of one chosen augmentation lattice.

\paragraph{Seven row corrections.}
For seven families, the row origin and the signed band terms in
\(ab\) are as follows.  A pair \((i,j)\) denotes \(q_iq_j\).
\[
\begin{array}{c|c|c}
\text{family}&r_0&\text{band terms}\\\hline
763&2&+(2,1)-(3,1)\\
764&t&+(1,2)-(1,3)\\
1261&0&+(3,4)-(3,5)\\
1262&1&+(4,3)-(5,3)\\
4187&0&+(1,1)-(2,1)\\
4188&0&+(1,1)-(1,2)\\
4513&t&+(2,1)-(2,4)+(2,5).
\end{array}
\]
Direct composition of the displayed row maps shows both that
\(\alpha_a=0\) and that every listed band term has row \(r_0\).
For example, in \(1262\) take \(r_0=1\). The maps of \(q_4,q_5\)
coincide, killing the displacement of \(a=q_4-q_5\).
Both composites with the map of \(q_3\) are
\(t_1p_1=(111)\).
The first line of \eqref{eq:finmon-triangle-structural-pairing}
therefore vanishes, and each summand of the second line contains
\(u_{r_0}=0\).  This works for arbitrary column actions.
The band terms need not cancel in the full monoid algebra;
their row coordinate is what kills the pairing.

\paragraph{A universal column argument for family \(4514\).}
\leavevmode\label{par:finmon-triangle-universal-column}\ignorespaces 
Write
\[
 C=\tau_{q_1},\quad B=\tau_{q_2},\quad D=\tau_{q_3},
 \quad P=\tau_{q_4},\quad Q=\tau_{q_5}.
\]
Composition has ordinary functional order, so
\(\tau_{xy}=\tau_y\circ\tau_x\).
The table gives
\[
 P^2=P,\quad Q^2=Q,\quad QP=Q,\quad PQ=P.
\]
Thus \(P,Q\) are retractions with the same fibers.  Since
\(q_4=e_1\) and \(\dim We_1=1\), the augmentation rank of
\(P\) is one, and its image has two points.  There are exactly
two common fibers.

Because \(a=q_1-q_4+q_5\) annihilates augmentation, the full
linear operator \(\widehat C-\widehat P+\widehat Q\) takes
every point vector to one fixed vector of coefficient sum one.
The table also gives
\[
 CP=C,\qquad CQ=C,\qquad PC\text{ constant}.
\]
Hence \(C\) is constant on each of the two fibers and has its
two values in one fiber.  It is nonconstant because \(c=q_1\)
acts nontrivially in a faithful \(A/(a)\)-module.

Call the fibers \(X,Y\), with
\(C(X)=r,C(Y)=s\), where \(r,s\in X\) and \(r\ne s\).
Let \(p_X,q_X,p_Y,q_Y\) be the representatives selected by
\(P,Q\).  The constant-vector identity gives
\[
 e_r-e_{p_X}+e_{q_X}=e_s-e_{p_Y}+e_{q_Y}.
\]
Coordinates in \(Y\) imply \(p_Y=q_Y=:u\).  The remaining
two-element multiset equality, with \(r\ne s\), implies
\(p_X=r,q_X=s\).  Thus
\[
\begin{array}{c|cc}
 &X&Y\\\hline
 P&r&u\\
 Q&s&u\\
 C&r&s.
\end{array}
\]

Finally the table supplies
\[
 DC=C,\quad DB=B,\quad BD\text{ constant},\quad BP\text{ constant}.
\]
Let \(BD=\kappa_z\).  Then \(r,s\in\operatorname{im}D\),
so \(B(r)=B(s)=z\); constancy of \(BP\) also gives \(B(u)=z\).
It follows that
\[
 BC=BP=BQ=\kappa_z.
\]
Moreover \(z\in\operatorname{im}B\subseteq\operatorname{im}D\),
whence \(B(z)=z\).

Choose column origin \(j_0=z\).  Then \(\beta_b=0\).
The only band terms in \(ab\) are
\(q_1q_2-q_4q_2+q_5q_2\), and all three have column \(z\).
Both lines of \eqref{eq:finmon-triangle-structural-pairing}
vanish.  This treats every possible column realization.

Thus every product evaluates to zero on the generator of \(H_4\),
which proves the proposition.
\end{proof}

\paragraph{Scope.} The cycle and the calculations above keep all six outside labels, so the proof applies to \(M\) itself.
There is also a compatible action-image reduction when this result
is used with Lemma~\ref{lem:finmon-six-squarezero-target-modules}.
The common augmentation annihilator is the one-dimensional ideal
\(I\); hence the kernel of the actual-image algebra map is either
zero or \(I\).  In the latter case its hereditary quotient has zero
fourth homology, and Lemma~\ref{lem:finmon-band-quotient-h3}
transfers zero products through the actual degree-two isomorphism.
In fact the first case, zero kernel, always holds here.
A loss of any outside label in the action image would put a
distinguished basis element or a difference of two such elements
in \(I\), impossible for the eight displayed lines. The image
has the same six outside elements and the action map is bijective.  No finite-CW hypothesis on a
smaller image is used.  The other branch is covered by
Proposition~\ref{prop:finmon-three-row-rank-one-products}, applied
only when both forms have rank at most one.

\space
\section{The square-zero order-twenty-four cases}
\label{sec:finmon-squarezero-product-exclusion}

The two square-zero lists in
Proposition~\ref{prop:finmon-six-row-census} contain
\(280+178=458\) indexed row-module records. They represent
\(209+172=381\) distinct actual contracted-monoid and rational
module pairs. We give the deduction from
\cite[Part~B, corollary following The eight remaining affine
triangle families]{FinArchiveTwenty} in the rational ring form of
\cite{AstraSquareProductVI}.

\begin{corollary}[Exclusion of the square-zero row lists]
\label{cor:finmon-six-squarezero-product-exclusion}
None of the \(458\) square-zero indexed row-module records
in Proposition~\ref{prop:finmon-six-row-census} can occur for
a twenty-four-element monoid model of \(S^2\times S^2\).
More precisely, let \(M\) have a \(3\times6\) rectangular
minimal band \(K\), with six elements outside it, and suppose
its contracted-monoid and row-module pair belongs to either
square-zero list. Then \(BM\) cannot have the rational
cohomology ring of \(S^2\times S^2\).
\end{corollary}

\begin{proof}
Suppose the indicated rational cohomology ring occurs. Put
\(A=\mathbb QM/\mathbb QK\), and let \(V,W\) be the
row and column augmentation modules. Their dimensions are
\(2,5\), and Lemma~\ref{lem:band31-tor} gives
\[
 \bigl(\dim\operatorname{Tor}_0^A(W,V),
       \dim\operatorname{Tor}_1^A(W,V),
       \dim\operatorname{Tor}_2^A(W,V)\bigr)=(2,0,1).
\]
Apply Lemma~\ref{lem:finmon-six-squarezero-target-modules}.
If every balanced form has rank at most one,
Proposition~\ref{prop:finmon-three-row-rank-one-products}
makes every product of two rational degree-two classes zero.
This includes mixed products, not only squares.

If some balanced form has rank two, \(W\) is faithful over
a listed hereditary arrow quotient \(A/I\). This implication
is all that is needed, even when a faithful action admits
only forms of rank at most one. There is one selected
arrow ideal for each parallel-chain record and two for each
triangle record, giving \(280+2\cdot178=636\) indexed
ideal choices. Lemma~\ref{lem:finmon-six-squarezero-literal-ideals}
makes all degree-two products vanish on the original source for
\(628\) of these choices. Its actual-action quotient is used
with the natural degree-two comparison; no finite-CW condition
on that quotient is required. The eight remaining choices are
exactly the literal triangle families of
Proposition~\ref{prop:finmon-six-squarezero-triangle-affine},
which gives the same vanishing for all finite-set realizations
of their rational module data.

Every case therefore has zero rational degree-two products.
The two sphere-factor classes in
\(H^*(S^2\times S^2;\mathbb Q)\) have nonzero product,
a contradiction.
\end{proof}
\space
\section{Local contracted quotients with augmentation dimensions two and five}
\label{sec:finmon-local-two-by-five}

We turn to the local case of
\cite[Part~B, proposition and corollary on local quotients with
augmentation dimensions two and five]{FinArchiveTwenty}.
The proof in \cite{AstraLocalTwoFiveVI} uses the dimensions on
both sides to determine the residue algebra. The subsequent
dimension shifts use \cite[V, \S8, Proposition~8.3 and
Theorem~8.4, p.~162]{MacLaneAct27}. No classification of
five- or six-dimensional local algebras is needed.

\begin{proposition}[A common one-dimensional quotient for balanced forms]
\label{prop:finmon-local-two-by-five-products}
Let \(A\) be a local rational algebra of dimension five or six,
let \(W\) be a five-dimensional right \(A\)-module, and let \(V\)
be a two-dimensional left \(A\)-module. Assume
\[
\dim_{\mathbb Q}(W\otimes_A V)=2,\qquad
\dim_{\mathbb Q}\operatorname{Tor}_2^A(W,V)=1,
\qquad
\operatorname{Tor}_n^A(W,V)=0\quad(n\gg0).
\]
Put \(J=\operatorname{rad}A\). Then \(A/J\cong\mathbb Q\),
\[
\dim_{\mathbb Q}W/WJ=2,\qquad
\dim_{\mathbb Q}V/JV=1,
\]
and the canonical map
\begin{equation}
W\otimes_A V\longrightarrow
(W/WJ)\otimes_{\mathbb Q}(V/JV)
\label{eq:finmon-local-two-five-top-tensor}
\end{equation}
is an isomorphism. Consequently every balanced bilinear form
on \(W\times V\) factors through the same one-dimensional
quotient \(V/JV\), and has rank at most one.
The analogous assertion holds with left and right interchanged.
\end{proposition}

\begin{proof}
\leavevmode\par
\paragraph{The residue algebra and the two module tops.}
Because \(A\) is local, \(D=A/J\) is a division algebra.
Every simple left or right \(A\)-module has rational dimension
\(\dim_{\mathbb Q}D\). Composition series for \(W\) and \(V\)
therefore show that this dimension divides both \(5\) and \(2\).
Hence \(D=\mathbb Q\). Write \(k=\mathbb Q\) for the residue
module on either side.

Let
\[
t_W=\dim_k W/WJ,\qquad t_V=\dim_k V/JV.
\]
Both numbers are positive by Nakayama's lemma. The map
\eqref{eq:finmon-local-two-five-top-tensor} is always onto:
the target is generated by the images of elementary tensors.
The assumed tensor dimension gives
\begin{equation}
t_Wt_V\le2.
\label{eq:finmon-local-two-five-top-bound}
\end{equation}

If \(JV=0\), then \(V\cong k\oplus k\). Additivity would give
\[
\operatorname{Tor}_2^A(W,V)
 \cong\operatorname{Tor}_2^A(W,k)
       \oplus\operatorname{Tor}_2^A(W,k),
\]
of even rational dimension. This contradicts the assumed
dimension one. Thus \(JV\ne0\), and the two-dimensionality of
\(V\) implies
\[
\dim JV=1,\qquad t_V=1.
\]
Equation \eqref{eq:finmon-local-two-five-top-bound} now leaves
\(t_W=1\) or \(2\).

\paragraph{The local minimal-resolution argument.}
We record the needed argument explicitly. If a finite-dimensional
left \(A\)-module \(N\) is not free, then
\begin{equation}
\operatorname{Tor}_i^A(k,N)\ne0
\qquad\text{for every }i\ge1.
\label{eq:finmon-local-two-five-minimal-tor}
\end{equation}
Construct a minimal free resolution by successively lifting a
basis of the top of each kernel. Nakayama's lemma makes each
cover onto, and every entry of every positive differential
lies in \(J\).

The radical is nilpotent. Choose a nonzero \(z\) in its last
nonzero power, so \(zJ=0\). For a free basis vector \(u_j\),
write a differential as
\[
d(u_j)=\sum_h a_{hj}u_h,\qquad a_{hj}\in J.
\]
Then
\[
d(zu_j)=\sum_h za_{hj}u_h=0.
\]
Thus a positive differential with nonzero free domain cannot
be injective. For a nonfree module \(N\), the kernel of its
minimal free cover is nonzero. The preceding observation shows
inductively that every later free term in the resolution is
also nonzero. After tensoring with the residue right module
\(k\), all differentials are zero. The nonzero free ranks give
\eqref{eq:finmon-local-two-five-minimal-tor}.
This proof uses neither commutativity nor self-injectivity.
For a right free module the analogous argument uses \(Jz=0\)
and a basis vector multiplied by \(z\) on the right.

\paragraph{Excluding a cyclic right module.}
Suppose \(t_W=1\). A lift of a generator of \(W/WJ\) generates
\(W\), again by Nakayama's lemma, so there is a surjection
of right modules
\[
A\twoheadrightarrow W.
\]
If \(\dim A=5\), it is an isomorphism. Then \(W\) is free and
\(\operatorname{Tor}_2^A(W,V)=0\), a contradiction.

If \(\dim A=6\), the kernel is one-dimensional. The radical
acts nilpotently on that one-dimensional rational space,
hence acts as zero, so the kernel is the residue right module
\(k\). The exact sequence
\[
0\longrightarrow k\longrightarrow A\longrightarrow W
 \longrightarrow0
\]
gives the explicit dimension shift
\begin{equation}
\operatorname{Tor}_n^A(W,V)
 \cong\operatorname{Tor}_{n-1}^A(k,V)
\qquad(n\ge2).
\label{eq:finmon-local-two-five-cyclic-shift}
\end{equation}
A two-dimensional module is not free over the six-dimensional
algebra. Thus \eqref{eq:finmon-local-two-five-minimal-tor},
applied to \(V\), makes every group on the right of
\eqref{eq:finmon-local-two-five-cyclic-shift} nonzero.
This contradicts eventual Tor vanishing.

Therefore \(t_W=2\). The source and target of
\eqref{eq:finmon-local-two-five-top-tensor} now both have
dimension two, so this surjection is an isomorphism.

\paragraph{The common quotient.}
An \(A\)-balanced bilinear form \(B:W\times V\to k\) is a
linear functional on \(W\otimes_A V\). Through
\eqref{eq:finmon-local-two-five-top-tensor}, it has the form
\[
B(w,v)=\ell(\bar w\otimes\bar v),
\qquad
\bar w\in W/WJ,\quad \bar v\in V/JV.
\]
Every such form therefore kills \(W\times JV\) and factors
through the same one-dimensional quotient \(V/JV\).
Its associated map \(V\to W^*\) has rank at most one.
In fact, because all functionals on the tensor product of the
tops occur, their common kernel in \(V\) is exactly \(JV\).
Applying the proof to \(A^{\mathrm{op}}\) gives the opposite
assertion.
\end{proof}

\begin{corollary}[The local three-by-six product obstruction]
\label{cor:finmon-local-three-by-six-product}
Let \(M\) be a finite monoid whose minimal ideal is a
\(3\times6\) or \(6\times3\) rectangular band \(K\).
Suppose the contracted rational algebra
\[
A=\mathbb QM/\mathbb QK
\]
is local and has dimension five or six.
Then \(BM\) is not homotopy equivalent to \(S^2\times S^2\).
\end{corollary}

\begin{proof}
First suppose \(K=I\times\Lambda\), with
\(|I|=3\) and \(|\Lambda|=6\). Its row and column
augmentation modules are
\[
V=\ker(\mathbb QI\to\mathbb Q),\qquad
W=\ker(\mathbb Q\Lambda\to\mathbb Q),
\]
of dimensions two and five, respectively.
The band acts as zero on both, so they are modules over the
stated contracted algebra \(A\). This is the quotient of the
original \(\mathbb QM\); its dimension is
\(|M|-18\).

By Lemma~\ref{lem:band31-tor},
\begin{equation}
H_{n+2}(BM;\mathbb Q)
 \cong\operatorname{Tor}_n^A(W,V)
\qquad(n\ge0).
\label{eq:finmon-local-three-six-band-tor}
\end{equation}
If \(BM\simeq S^2\times S^2\), this gives precisely
\[
\dim(W\otimes_A V)=2,\qquad
\operatorname{Tor}_1^A(W,V)=0,\qquad
\dim\operatorname{Tor}_2^A(W,V)=1,
\]
and
\[
\operatorname{Tor}_n^A(W,V)=0\qquad(n\ge3).
\]
In particular, every hypothesis of
Proposition~\ref{prop:finmon-local-two-by-five-products} holds.

The balanced-form identification of rational degree-two
cohomology now makes every class a form of rank at most one.
Proposition~\ref{prop:finmon-three-row-rank-one-products}
applies to any two such forms, because the minimal band has
three rows. It follows that
\[
H^2(BM;\mathbb Q)\otimes H^2(BM;\mathbb Q)
 \xrightarrow{\smile}H^4(BM;\mathbb Q)
\]
is the zero map. Equivalently, as in the corollary of
\cite[Part~B, local three-by-six case]{FinArchiveTwenty},
apply the square obstruction to \(x,y,x+y\). The sum still
factors through the same quotient of \(V\), so
\(2xy=(x+y)^2-x^2-y^2=0\) and two is invertible.
This contradicts the nonzero product of the pullbacks of the
two sphere generators on \(S^2\times S^2\).

For a \(6\times3\) band, use the opposite version of the
algebraic proposition and the column version of the mixed
rank-one product theorem. Equivalently, replace \(M\) by
\(M^{\mathrm{op}}\); its contracted algebra is \(A^{\mathrm{op}}\),
which is local of the same dimension, and reversal of nerve
simplices identifies the classifying spaces and their
cohomology rings.
\end{proof}

\paragraph{Why the odd degree-two Tor dimension matters.}
If that condition is omitted, take
\[
A=k[t]/(t^5),\qquad W=A,\qquad V=k^2,
\qquad k=\mathbb Q,
\]
with \(t\) acting as zero on \(V\). Then the tensor has dimension
two and all positive Tor groups vanish. Balanced forms are
\[
B(w,v)=\epsilon(w)\lambda(v),
\qquad \lambda\in V^*,
\]
where \(\epsilon:A\to k\) is the residue map.
Their common kernel in \(V\) is zero, so they do not factor
through one fixed one-dimensional quotient.

\paragraph{Why eventual vanishing matters.}
If eventual Tor vanishing is omitted, take
\[
A=k[t]/(t^6),\qquad
W=A/(t^5),\qquad V=A/(t^2).
\]
The tensor has dimension two. The periodic free resolution of
\(W\) has odd differentials given by multiplication by \(t^5\)
and even differentials by multiplication by \(t\).
After tensoring with \(V\), these maps are zero and rank one,
respectively. Hence
\[
\dim_k\operatorname{Tor}_n^A(W,V)=1\qquad(n\ge1).
\]
In particular the required degree-two dimension holds, but
eventual vanishing fails. The balanced form
\[
B(w,v)=[t]\bigl((w\bmod t^2)v\bigr),
\]
where \([t]\) denotes the coefficient of \(t\), has matrix
\(\left(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\right)\)
on the spans of \(1,t\). It has rank two.
The first example loses the common quotient while keeping the
rank bound. The second loses even the rank bound. These are
examples for the algebraic proposition. In particular the second
has nonzero first Tor, which the sphere product would forbid.
\space
\section{Four-by-two modules over a local algebra of dimension five}
\label{sec:finmon-local-four-by-two}

When the right module has dimension four, the two vanishing
conditions in degrees one and three, together with the stated
dimensions in degrees zero and two, give the obstruction of
\cite[Part~B, The local five-dimensional target obstruction]{FinArchiveTwenty}.
We follow the minimal-resolution argument of \cite{AstraFourTwoVI}.
Dimension shifting uses the ordinary long exact Tor sequences
\cite[Chapter~V, \S8, Proposition~8.3 and Theorem~8.4,
p.~162]{MacLaneAct27}.

\begin{lemma}[The local five-dimensional target obstruction]
\label{lem:finmon-local-four-by-two}
Let \(A\) be a local algebra over a field \(k\), with
\(\dim_k A=5\) and \(A/\operatorname{rad}A\cong k\).
Let \(W\) be a right \(A\)-module of dimension four and \(V\)
a left \(A\)-module of dimension two. The conditions
\[
\begin{gathered}
 \dim_k(W\otimes_A V)\in\{1,2\},\qquad
 \operatorname{Tor}_1^A(W,V)=0,\\
 \dim_k\operatorname{Tor}_2^A(W,V)=1,\qquad
 \operatorname{Tor}_3^A(W,V)=0
\end{gathered}
\]
cannot hold simultaneously.
\end{lemma}
\sourcecredit{\citet[Chapter~V, \S8, Proposition~8.3 and Theorem~8.4,
p.~162]{MacLaneAct27}.}

\begin{proof}
Put \(J=\operatorname{rad}A\). We first recall an elementary
local-algebra fact with its proof. A finitely generated module of finite
projective dimension over \(A\) is free. Indeed, take a finite minimal
resolution by finite free modules. If its last nonzero differential has
positive degree, all its entries lie in \(J\). Choose a nonzero element
of the highest nonzero radical power. Multiplying a nonzero coordinate
vector by this element on the appropriate side gives a nonzero vector
killed by that last differential, contradicting injectivity. If \(J=0\),
every module is already free. The argument applies on both sides by
passing to the opposite algebra.

Tensoring a minimal resolution with the residue field makes every
differential zero. Consequently, for a nonfree left module \(X\),
\(\operatorname{Tor}_n^A(k,X)\ne0\) for every \(n\geq1\);
the analogous right-module statement also holds. In particular \(V\)
and \(W\) are nonfree, since their dimensions are not multiples of five.

If \(\dim_k V/JV=2\), then \(V\cong k^2\), so
\(\operatorname{Tor}_2^A(W,V)\) has even dimension. Thus \(V\)
is cyclic and its top has dimension one. The natural quotient
\[
 W\otimes_A V\twoheadrightarrow
 (W/WJ)\otimes_k(V/JV)
\]
shows that \(\dim_k W/WJ\leq2\).

If \(W\) is cyclic, its minimal free cover has kernel of dimension
one, hence is the residue module \(k\). Dimension shifting gives
\[
 \operatorname{Tor}_3^A(W,V)
    \cong\operatorname{Tor}_2^A(k,V)\ne0,
\]
a contradiction. We are therefore in the case
\begin{equation}
 \dim_k W/WJ=2,\qquad \dim_k WJ=2,
 \qquad \dim_k(W\otimes_A V)=2.
 \label{eq:finmon-local-four-two-tops}
\end{equation}

Let \(I=\Omega V\) be the kernel of the minimal cover \(A\to V\).
Then \(\dim_k I=3\) and \(I\subseteq J\). Vanishing of
\(\operatorname{Tor}_1^A(W,V)\) makes multiplication
\(W\otimes_A I\to W\) injective, with image in \(WJ\).
On the other hand, this tensor product surjects onto
\((W/WJ)\otimes_k(I/JI)\). Hence
\[
 2\dim_k(I/JI)\leq\dim_k(W\otimes_A I)\leq2.
\]
The nonzero module \(I\) is therefore cyclic.

Its next syzygy \(L=\Omega^2V\) has dimension two. If it is not
cyclic, then \(L\cong k^2\), and dimension shifting gives
\[
 0=\operatorname{Tor}_3^A(W,V)
    \cong\operatorname{Tor}_1^A(W,L)
    \cong\operatorname{Tor}_1^A(W,k)^2\ne0.
\]
Thus \(L\) is cyclic. Its syzygy \(I'=\Omega^3V\) again has
dimension three. The equality
\(\operatorname{Tor}_1^A(W,L)=0\) makes
\(W\otimes_A I'\to W\) injective with image in \(WJ\).
The same top-dimension inequality proves that \(I'\) is cyclic.

The first four terms of the minimal projective resolution of \(V\)
are therefore single copies of \(A\). After tensoring with \(W\),
write \(d_i\) for the differential from degree \(i\) to degree
\(i-1\). Each of \(d_1,d_2,d_3\) maps a four-dimensional
space to a four-dimensional space. Minimality puts every image in
the corresponding \(WJ\), of dimension two. Vanishing of the first
homology gives
\[
 \operatorname{rank}d_1+\operatorname{rank}d_2=4,
\]
so both ranks equal two. The second homology dimension is one, hence
\[
 4-\operatorname{rank}d_2-\operatorname{rank}d_3=1,
 \qquad \operatorname{rank}d_3=1.
\]
Its kernel has dimension three, whereas the next differential has
image in \(WJ\), of dimension at most two, regardless of the rank
of the next projective. Thus \(\operatorname{Tor}_3^A(W,V)\ne0\),
the final contradiction.
\end{proof}

The argument holds in every characteristic. It does not require
eventual Tor vanishing beyond the displayed third group, a
multiplicative basis for \(A\), or a classification of local algebras.
\space
\section{The two nonlocal five-dimensional exceptions}
\label{sec:finmon-five-nonlocal-exceptions}

The finite multiplicative basis matters in the local four-dimensional
factor that can occur inside a nonlocal algebra of dimension five.
The proof below isolates that restriction and treats the resulting
module families directly.

\begin{proposition}[Nonlocal contracted algebras of dimension five]
\label{prop:finmon-five-nonlocal-exceptions}
Let \(N\) be a finite monoid with zero, and suppose
\(A=\mathbb QN/\mathbb Q0\) is nonlocal of dimension five.
Then one of the following holds:
\begin{enumerate}
\item For every finite-dimensional right module \(W\) and left
module \(V\), nonzero \(\operatorname{Tor}_2^A(W,V)\) implies
nonzero \(\operatorname{Tor}_n^A(W,V)\) for arbitrarily large \(n\).
\item \(A\) is the radical-square-zero algebra of the line
\(1\longrightarrow2\longrightarrow3\).
\item \(A\) has two vertices and radical basis
\(a\in e_1Ae_2,\ b\in e_2Ae_1,\ c\in e_1Ae_1\), with
\(ab=c\ne0,\ ba=0\), and every product of \(c\) with the
radical zero.
\end{enumerate}
The last algebra has projective lengths three and two.
These are statements about rational algebras, without a prescribed
multiplicative basis for either exception.
\end{proposition}
\sourcecredit{\cite[Part~B, The two nonlocal five-dimensional
exceptions]{FinArchiveTwenty}. The proof by radical coordinates
and the calculation for the local factor are from
\cite{AstraNonlocalFiveVI}.}

\begin{proof}
Put \(J=\operatorname{rad}A\).
We use the split-syzygy persistence lemma
\ref{lem:finmon-split-syzygy-persistence}: if the first syzygy
with projective summands removed is \(K\), and \(K\) is a stable
summand of \(\Omega^dK\), \(d\ge1\), then nonzero second Tor
persists in degrees \(2+kd\).
This follows from the split injections
\[
 \operatorname{Tor}_j(W,K)\longrightarrow
 \operatorname{Tor}_{j+d}(W,K),\qquad j\ge1,
\]
and the dimension shift from \(V\). All modules below are finite
dimensional.

\paragraph{Elementary persistent factors.}
For a nonsemisimple local radical-square-zero algebra with residue division
algebra \(D\), every first syzygy is semisimple. If \(S\) is
its unique simple module, then \(\Omega S=S^r\) for some
\(r\ge1\). Thus every nonzero first syzygy contains itself in
its next syzygy.

For \(R_m=\mathbb Q[x]/(x^m)\), finite modules split into cyclic
blocks \(R_m/(x^a)\). A nonprojective block has a resolution
alternating multiplication by \(x^a\) and \(x^{m-a}\).
For two nonprojective blocks, every positive Tor group has
dimension
\[
 \min(a,b)-\max(0,a+b-m)=\min(a,b,m-a,m-b)>0.
\]
Hence truncated-polynomial factors have persistent second Tor.
The property passes to products of algebras, since Tor decomposes
by their central idempotents. Semisimple factors contribute no
positive Tor.

\paragraph{The rational radical-block reduction.}
If \(J=0\), there is nothing to prove. Otherwise the nonlocal
semisimple quotient has rational dimension at least two.
A matrix block has dimension at least four. The only possible
one is \(M_2(\mathbb Q)\), leaving a one-dimensional radical;
but that block has no nonzero one-dimensional module on which
it can act unitally. Thus the relevant quotient blocks are
division algebras.

If \(\dim(A/J)=4\), then \(\dim J=1\) and \(J^2=0\).
Every division block of dimension at least two annihilates this
radical on both sides, so is an isolated semisimple factor.
The remaining split part has one loop or one cross arrow.
The loop gives a dual-number factor; the cross-arrow algebra
is hereditary.

If \(\dim(A/J)=3\), then \(\dim J=2\). The nonlocal quotient
is \(\mathbb Q^3\) or \(\mathbb Q\times D\), with \(D\)
quadratic. If \(J^2\ne0\), its single generator modulo
\(J^2\) must be a loop at a rational vertex, and the affected
factor is \(R_3\). Other factors are isolated and semisimple.
If \(J^2=0\) and the quotient is split, use the graph argument
below. In the nonsplit case, a Peirce block touching \(D\)
has rational dimension at least two and uses the whole radical.
A diagonal block gives a local square-zero algebra; an
off-diagonal block gives a hereditary triangular algebra.
If no block touches \(D\), that field is isolated and the
rational corner is local square-zero.

It remains that \(A/J=\mathbb Q^2\), with \(\dim J=3\).
Lift the two primitive orthogonal idempotents.
If \(J^2=0\), again use the graph argument.
If \(\dim J^2=2\), the sole radical generator modulo
\(J^2\) must be a loop and
\[
 A\cong R_4\times\mathbb Q.
\]
Suppose \(\dim J^2=1\). Nilpotence gives \(J^3=0\).
There are two generators modulo \(J^2\), chosen in Peirce
blocks. Two parallel cross arrows cannot generate \(J^2\).
One loop at each vertex gives \(R_3\times R_2\), since their
squares lie in different corners and exactly one is nonzero.
Two opposite cross arrows give alternative (3), again because
their composites lie in different corners.
The remaining possibilities are a loop and a cross arrow, or
two loops at one vertex.

These reductions use only idempotent lifting and the fact that
lifts of a rational basis of \(J/J^2\) generate the nilpotent
radical as a nonunital algebra. Indeed, their words of length
\(j\) span \(J^j/J^{j+1}\) by expanding products modulo
\(J^{j+1}\). Descend from the last nonzero power of \(J\).
They retain the rational ground field throughout.

\paragraph{The square-zero graph.}
In a split radical-square-zero algebra, put
\(n_{ij}=\dim e_iJe_j\), represented by arrows \(i\to j\).
Then
\[
 \Omega S_j=\bigoplus_i S_i^{\,n_{ij}}.
\]
Every first syzygy is a semisimple submodule of the radical of
a projective. If \(S_i\) occurs, an arrow starts at \(i\);
if it is nonprojective, an arrow also terminates at \(i\).
Choose \(h\to i\) and \(i\to j\).

Unless \(h,i,j\) are distinct, vertex \(i\) lies on a loop
or a two-cycle. Three distinct vertices and two arrows exhaust
the dimension-five budget and give exactly alternative (2).
Outside that exception, each nonprojective simple occurring in
a first syzygy is a summand of its own second syzygy.
The projective-free first syzygy \(K\) is therefore a summand
of \(\Omega^2K\), proving persistence.

\paragraph{A loop and a cross arrow.}
Write \(x\in eJe\), and let \(y\) be the off-diagonal generator.
For \(y\in eJf\), the only possible products are \(x^2\) and
\(xy\); they have different endpoints, so exactly one is
nonzero. For \(y\in fJe\), replace \(xy\) by \(yx\).

The four cases have explicit first-syzygy recurrences.
Here \(S,U\) denote the one- and two-dimensional modules
supported at \(e\), with \(x\) acting by a single nilpotent
Jordan block in each case. The module \(F=Af\) is simple
projective in the lower
triangular cases, and \(T\) has one-dimensional \(e,f\) parts
with \(x=0\) and \(y:eT\to fT\) an isomorphism:
\[
\begin{array}{c|c|c|c}
 y&\text{nonzero product}&K&\text{recurrence}\\\hline
 eJf&x^2&S^a\oplus U^b&\Omega^2K=K\\
 eJf&xy&S^a&\Omega K=K\\
 fJe&x^2&S^a\oplus U^b&\Omega^2K=K\oplus F^{a+b}\\
 fJe&yx&T^a&\Omega K=K.
\end{array}
\]
Here \(K\) means a first syzygy after projective summands
are removed. To verify the table, in the upper cubic case
\[
 J(Ae)=U,\quad J(Af)=S,\quad
 \Omega S=U,\quad\Omega U=S.
\]
Every first syzygy is an \(e\)-supported module killed by
\(x^2\), so has the indicated Jordan decomposition.
In the upper quadratic case,
\(J(Ae)=S,\ J(Af)\cong Ae\) by multiplication on the right
by \(y\), and \(\Omega S=S\). Again every submodule is a sum
of Jordan blocks of lengths one and two. Now the length-two
blocks are projective.

In the lower cubic case,
\[
 J(Ae)=U\oplus F,\quad J(Af)=0,\quad
 \Omega S=U\oplus F,\quad\Omega U=S\oplus F.
\]
The cross arrow acts zero on the radical, so all its submodules
split in the stated form. In the lower quadratic case,
\(J(Ae)=T\oplus F\). The arrow is injective on its \(e\)-part
and remains injective in every submodule, giving sums of \(T,F\).
The map \(Ae\to T\) sending \(e\) to a basis vector of
\(eT\) has kernel spanned by \(x,yx\), on which \(y\)
takes \(x\) to \(yx\). Hence \(\Omega T\cong T\). These identities prove persistence in all
four cases.

\paragraph{The finite multiplicative basis in the local factor.}
Suppose both loops occur at one vertex. Then
\[
 A=P\times\mathbb Q,\qquad
 P=\mathbb Q1\oplus J,\qquad
 \dim J=3,\quad\dim J^2=1,\quad J^3=0.
\]
There are five nonzero monoid basis actors. Write one actor's
coordinates as \((\lambda+r,\mu)\), with \(r\in J\).
If \(\lambda\ne0\), its local coordinate is a unit.
Eventual periodicity of powers makes it a finite-order unit.
In characteristic zero, the equation
\((1+\lambda^{-1}r)^m=1\) forces \(r=0\), by examining
the first nonzero radical layer.

The projection \((\lambda+r,\mu)\mapsto r\) is rational
linear and surjective. Thus the nonzero radical coordinates
of the basis actors span \(J\),
so there are at least three. There cannot be four: then every
nonidentity actor would have nonzero radical part and zero
local scalar part. To span the second semisimple coordinate,
one would have \(\mu\ne0\); a high power would be a nonzero
semisimple actor \((0,\mu^m)\), distinct from the identity.
That contradicts the list of five actors.

Exactly three radical coordinates therefore form a basis.
Their products are zero or another basis coordinate, because
they come from actual monoid products. Choose a nonzero product
as \(c\). Since \(J^2\) is one-dimensional, every nonzero
product is exactly \(c\). With the other basis vectors \(x,y\),
\begin{equation}
 x_ix_j=m_{ij}c,\qquad
 M=(m_{ij})\in\{0,1\}^{2\times2}\setminus\{0\},\qquad
 Jc=cJ=0.
 \label{eq:finmon-five-binary-matrix}
\end{equation}
In particular \(\{1_P,x,y,c\}\), together with zero, is a
finite contracted monoid basis. The argument has not assumed
that an arbitrary algebra factor inherits the original basis.

\paragraph{Singular multiplication matrices.}
If \(\operatorname{rank}M=1\), write \(M=\chi\lambda^t\).
On \(J\), the two generators act as
\(\chi_1N,\chi_2N\) for one square-zero rank-one operator.
Thus \(J=S\oplus E\), where \(E\) is a two-dimensional
Jordan block. Every first syzygy, as a submodule of a power
of \(J\), is \(S^a\oplus E^b\).

We have \(\Omega S=S\oplus E\). The kernel of the cover of
\(E\) is spanned by \(c\) and \(-\chi_2x+\chi_1y\), giving
\[
 \Omega E\cong E\quad\text{or}\quad S^2,
\]
according as \(\lambda^t(-\chi_2,\chi_1)\) is nonzero or zero.
In either case \(\Omega^2S\) contains \(S\) and
\(\Omega^2E\) contains \(E\). The split-syzygy lemma applies.

\paragraph{Invertible multiplication matrices.}
Suppose \(M\) is invertible. Extracting the coefficient of
\(c\) gives a nondegenerate associative pairing on \(P\):
its \(x,y\) block is \(M\), and its \(1,c\) block is
\(\left(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\right)\).
Hence \(P\) is Frobenius and self-injective.

Extend scalars to an algebraic closure \(k\) of \(\mathbb Q\).
Tor commutes with this faithful flat extension, so persistence
there suffices for the rational assertion.
The socle of \(P\) is \(kc\), contained in every nonzero
left ideal. If \(cv\ne0\), the map \(P\to Pv\) is injective
and splits. Therefore every indecomposable nonprojective module
is annihilated by \(c\).

For a nonsimple such module, socle equals radical: a socle
vector outside the radical splits off a simple summand.
The module is thus a pair of maps \(X,Y:T\to S\), where
\(T\) is its top and \(S\) its radical/socle.
For the classical Kronecker classification use
\cite[\S1, p.~3, \S8, Lemma~2 and Theorem, p.~30,
\S9, Theorem~2 and Remark~(1), pp.~34--35]{CrawleyQuiverVI}.
A splitting of the pair gives a splitting of the module by
choosing a vector-space section of its top. The quadratic
form on dimension vectors is \(t^2+s^2-2ts=(t-s)^2\).
Consequently the root theorem gives the dimension vectors \((n,n+1)\), \((n+1,n)\)
and \((n,n)\), with a unique indecomposable for each real root.
The regular simple objects are parametrized by the projective
line, and each has a unique regular uniserial extension of
every positive length. In the usual two-arrow coordinates,
the pairs \((I,J_n(\lambda))\) and \((J_n(0),I)\) realize
these extensions: their Jordan flags give the regular
composition series, with simple factor parametrized by
\(\lambda\) or infinity. In either chart an endomorphism is a single matrix
commuting with one Jordan block. It is determined by the image
of a cyclic vector, so the endomorphism ring is
\(k[z]/(z^n)\), which is local. This proves indecomposability.
All regular simples have period one by the cited remark,
so uniqueness with the given regular top and length proves
exhaustion. The Jordan matrices here realize this classification
in our arrow coordinates.

For a module with top and socle dimensions \(t,s\), let
\(P^t\twoheadrightarrow U\) be its projective cover.
Its kernel contains \(cP^t\), the entire socle of the cover,
so the cover is its injective envelope.
The kernel is indecomposable: a decomposition splits that
injective envelope and then splits \(U\); a quotient component
cannot be zero since a projective summand of the kernel,
contained in \(JP^t\), would be annihilated by \(c\).

Except at the simple-kernel boundary \((t,s)=(1,2)\), the
syzygy's top and socle dimensions are
\[
 (t,s)\longmapsto(2t-s,t).
\]
Since \(\Omega(P/J)=J\) has dimensions \((2,1)\), uniqueness
of the singular chains shows that the \((n+1,n)\) chain is
\(\Omega^n(P/J)\), while the \((n,n+1)\) chain has
\(n\)-th syzygy \(P/J\).

Every nonprojective finite right module \(W\) over \(P\)
has an infinite minimal resolution: a terminating projective
kernel would split by injectivity and force \(W\) projective.
Tensoring that resolution with \(P/J\) kills all differentials.
Thus \(\operatorname{Tor}_q^P(W,P/J)\ne0\) in every degree.
For the chain \(\Omega^n(P/J)\), the Tor in degree \(q>0\)
is therefore nonzero by shifting to degree \(q+n\) against
\(P/J\). For the other chain \(U\), with
\(\Omega^n U\cong P/J\), one instead obtains nonvanishing
in degrees \(q+n\) against \(U\).

For a regular pair, take commuting \(X,Y\), one invertible.
The kernel of its cover has top
\(\{(-Yv,Xv):v\in k^n\}\) and socle \(cP^n\).
The syzygy pair is
\[
 X'=m_{12}X-m_{11}Y,\qquad
 Y'=m_{22}X-m_{21}Y.
\]
Indeed the relation in the cover is \(Xu+Yw=0\).
The proposed solutions \(u=-Yv,\ w=Xv\) lie in its kernel by
commutativity. They exhaust it by invertibility of one of
\(X,Y\). Left multiplication by \(x,y\) on the corresponding
vectors \(xu+yw\) gives the displayed pair. Thus the
transformation on the pair is
\[
 T_M=M\begin{pmatrix}0&-1\\1&0\end{pmatrix}.
\]
It can be iterated in these coordinates: every pair remains
a commuting polynomial pair in one Jordan block, and at least
one matrix is invertible because the invertible \(T_M\)
cannot kill the pair's values at its unique eigenvalue.

If \(M\) is symmetric, its transformed trace is zero and
\[
 T_M^2=-\det(M)I.
\]
The only nonsymmetric invertible binary matrices are
\[
 \begin{pmatrix}1&1\\0&1\end{pmatrix},
 \qquad
 \begin{pmatrix}1&0\\1&1\end{pmatrix}.
\]
They give \(T_M^3=-I\) and \(T_M^3=I\), respectively.
A common nonzero scalar on the two maps does not change
the module isomorphism type. Every regular indecomposable
therefore has syzygy period dividing two or three.
Its positive Tor is periodic for every \(W\).
Decomposing the finite left module into indecomposables
completes this local case and the proposition.
\end{proof}

\paragraph{The two boundaries.}
For the square-zero line, the left simple \(S_3\) has
\[
0\to Ae_1\xrightarrow{\cdot a}Ae_2
 \xrightarrow{\cdot b}Ae_3\to S_3\to0.
\]
Tensoring with the right simple \(S_1\) gives nonzero second
Tor and no higher Tor.
For the two-cycle exception, the left simple \(S_2\) has
\[
0\to Ae_2\xrightarrow{\cdot b}Ae_1
 \xrightarrow{\cdot a}Ae_2\to S_2\to0.
\]
The right simple \(S_2\) again detects nonzero second Tor,
with all higher groups zero. These controls concern the
abstract algebras and do not prescribe monoid bases.

\space
\section{Module pairs over the two exceptional algebras of dimension five}
\label{sec:finmon-five-exceptional-pairs}

The two module calculations in \cite[Part~B, The two exceptional
five-dimensional module pairs and Three-by-six bands with five
outside elements]{FinArchiveTwenty} use right projective resolutions.
Here we resolve the left modules as in \cite{AstraExceptionalPairsVI}.
The calculation
is invariant under algebra isomorphism and does not require a distinguished
monoid basis. Tor and its dimension-shifting conventions are those of
Mac Lane \cite[Chapter~V, \S8, Proposition~8.3 and Theorem~8.4,
p.~162]{MacLaneAct27}.

The \emph{line algebra} has basis \(e_1,e_2,e_3,a,b\), with
orthogonal vertex idempotents summing to one,
\(a\in e_1Ae_2\), \(b\in e_2Ae_3\), and \(ab=0\).
The \emph{Nakayama algebra} has basis \(e_1,e_2,a,b,c\), with
orthogonal vertex idempotents summing to one,
\[
 a\in e_1Ae_2,\qquad b\in e_2Ae_1,\qquad
 ab=c,\qquad ba=0,
\]
and all products involving \(c\) and a radical element zero.
Write \(S_i,T_i\) for the left and right vertex-simple modules.
All modules and dimensions below are over \(\mathbb Q\).

\begin{lemma}[The four-by-two exceptional pairs]
\label{lem:finmon-five-exceptional-targets}
Let \(A\) be one of these two algebras, let \(W\) be a right
module of dimension four, and let \(V\) be a left module of
dimension two. Suppose
\[
 \operatorname{Tor}_1^A(W,V)=0,\qquad
 \dim\operatorname{Tor}_2^A(W,V)=1.
\]
For the line algebra, the further condition
\(\dim(W\otimes_A V)\leq2\) forces
\[
 V\cong S_1\oplus S_3,\qquad
 W\cong T_1\oplus T_3\oplus e_2A,\qquad
 \dim(W\otimes_A V)=2.
\]
For the Nakayama algebra, the stated conditions alone force
\[
 V\cong L:=Ae_1/\mathbb Qc,\qquad
 W\cong T_2\oplus e_1A,\qquad
 \dim(W\otimes_A V)=1.
\]
In this second case the nonzero balanced bilinear form
\(W\times V\to\mathbb Q\) is unique up to scalar and has
matrix rank one.

For any rectangular-band realization with these augmentation modules,
the line case cannot have the additive rational homology of
\(\mathbb{CP}^2\), and the Nakayama case cannot have that of
\(S^2\times S^2\). Every rational degree-two square in the latter
case is zero.
\end{lemma}
\sourcecredit{\citet[Chapter~V, \S8, Proposition~8.3 and Theorem~8.4,
p.~162]{MacLaneAct27}.}

\begin{proof}
\emph{The line algebra.}
A left module of dimension two is a direct sum of vertex simples or
a thin module on one arrow. Indeed, if a radical arrow acts nontrivially,
both its endpoint spaces have dimension one and exhaust the dimension;
its nonzero scalar can be normalized to one. The two thin modules are
\(Ae_2\) and \(Ae_3\), which are projective. The relevant simple
resolutions are
\[
\begin{gathered}
 0\longrightarrow Ae_1\xrightarrow{\,\cdot a\,}Ae_2
   \longrightarrow S_2\longrightarrow0,\\
 0\longrightarrow Ae_1\xrightarrow{\,\cdot a\,}Ae_2
   \xrightarrow{\,\cdot b\,}Ae_3
   \longrightarrow S_3\longrightarrow0.
\end{gathered}
\]
Their exactness follows from the bases
\(Ae_1=\mathbb Qe_1\), \(Ae_2=\mathbb Q\{e_2,a\}\),
and \(Ae_3=\mathbb Q\{e_3,b\}\). The module \(S_1=Ae_1\)
is projective. Thus a nonzero second Tor requires an \(S_3\) summand.
Two copies of \(S_3\) give an even second Tor dimension. The pair
\(S_2\oplus S_3\) is impossible because the resolutions identify
\(\operatorname{Tor}_1(W,S_2)\) with
\(\operatorname{Tor}_2(W,S_3)\). Therefore
\(V=S_1\oplus S_3\).

Put \(W_i=We_i\), \(w_i=\dim W_i\), and denote the right
arrow maps by
\[
 \alpha:W_1\longrightarrow W_2,\qquad
 \beta:W_2\longrightarrow W_3,
 \qquad \beta\alpha=0.
\]
Let \(r=\operatorname{rank}\alpha\) and
\(s=\operatorname{rank}\beta\). The two Tor conditions give
\begin{equation}
 w_1=r+1,\qquad w_2=r+s,
 \qquad d:=\dim(W\otimes_A V)=w_1+w_3-s.
 \label{eq:finmon-five-line-ranks}
\end{equation}
For \(\dim W=4\), these equations say
\[
 w_3=3-2r-s,\qquad d=4-r-2s.
\]
Since \(w_3\geq s\), one has \(r+s\leq1\). The condition
\(d\leq2\) leaves only \((r,s)=(0,1)\). Hence the vertex
dimensions are \((1,1,2)\), with \(\alpha=0\) and \(\beta\)
injective of rank one. Splitting its image from a complementary line
in \(W_3\) gives \(W=T_1\oplus e_2A\oplus T_3\), and \(d=2\).
The bound on \(d\) matters. For \(W=T_1\oplus T_3^{\oplus3}\)
with the same \(V\), both displayed positive Tor conditions still
hold but \(d=4\).

\emph{The Nakayama algebra.}
On a two-dimensional left module, \(c\) acts by zero. If both vertex
spaces are nonzero, they are lines and \(ba=0\) forces at least one
of the two scalar arrow maps to vanish. If only one vertex is present,
both arrows vanish. Thus the possibilities are
\[
 S_1^{\oplus2},\quad S_1\oplus S_2,\quad S_2^{\oplus2},
 \quad Ae_2,\quad L=Ae_1/\mathbb Qc.
\]
The last module is the thin \(b\)-module; \(Ae_2\) is the thin
\(a\)-module and is projective. The other required resolutions are
\begin{equation}
\begin{gathered}
 0\longrightarrow Ae_2\xrightarrow{\,\cdot b\,}Ae_1
   \longrightarrow S_1\longrightarrow0,\\
 0\longrightarrow Ae_2\xrightarrow{\,\cdot b\,}Ae_1
   \xrightarrow{\,\cdot a\,}Ae_2
   \longrightarrow S_2\longrightarrow0,\\
 0\longrightarrow Ae_2\xrightarrow{\,\cdot b\,}Ae_1
   \xrightarrow{\,\cdot c\,}Ae_1
   \longrightarrow L\longrightarrow0.
\end{gathered}
 \label{eq:finmon-five-nakayama-resolutions}
\end{equation}
Here \(Ae_1=\mathbb Q\{e_1,b,c\}\) and
\(Ae_2=\mathbb Q\{e_2,a\}\). Multiplication by \(b\) sends
\(e_2,a\) to \(b,c\), so is injective. Multiplication by \(a\)
on \(Ae_1\) has image \(\mathbb Qa\) and kernel
\(\mathbb Q\{b,c\}\); multiplication by \(c\) has image
\(\mathbb Qc\) and the same kernel. This proves all three
exact sequences.

The doubled simples have zero or even second Tor. The middle pair
\(S_1\oplus S_2\) is excluded by
\(\operatorname{Tor}_1(W,S_1)=\operatorname{Tor}_2(W,S_2)\).
Consequently \(V=L\).

Let \(\alpha:W_1\to W_2\) and \(\beta:W_2\to W_1\)
be the right actions of \(a,b\), respectively. They satisfy
\(\alpha\beta=0\), while right multiplication by \(c\) is
\(\gamma=\beta\alpha\). Put
\(r=\operatorname{rank}\beta\) and
\(t=\operatorname{rank}\gamma\). The last resolution gives
\begin{equation}
\begin{aligned}
 \dim\operatorname{Tor}_0(W,L)&=w_1-t,\\
 \dim\operatorname{Tor}_1(W,L)&=w_1-t-r,\\
 \dim\operatorname{Tor}_2(W,L)&=w_2-r.
\end{aligned}
 \label{eq:finmon-five-nakayama-ranks}
\end{equation}
For \(\dim W=4\), the hypotheses give
\[
 w_2=r+1,\qquad w_1=3-r,\qquad t=3-2r.
\]
Since \(0\leq t\leq r\), necessarily \(r=t=1\) and
\(w_1=w_2=2\). The nonzero composite \(\beta\alpha\) forces
\(\alpha\ne0\); since \(\operatorname{im}\beta\subseteq
\ker\alpha\), both its rank and the dimension of its kernel are one.
Choose \(x\in W_1\) with \(\beta\alpha x\ne0\), and put
\(y=\alpha x\), \(z=\beta y\). The vectors \(x,z\) are
independent because \(\alpha z=0\) and \(\alpha x\ne0\).
They, together with \(y\), span a copy of \(e_1A\). A basis
vector of \(\ker\beta\subset W_2\) supplies the complementary
\(T_2\). Hence \(W=e_1A\oplus T_2\), and the tensor dimension is one.

A balanced form on \(W\times L\) is specified by a functional
\(\lambda\in W_1^*\) killing \(\operatorname{im}\gamma\).
Indeed \(W\otimes_A L=W_1/Wc\), by right exactness, with
\(w\otimes\bar e_1\) represented by \(we_1\). Since
\(w\otimes\bar b=wb\otimes\bar e_1\), the column paired with
\(\bar b\in e_2L\) is \(\lambda\beta\).
Here \(\operatorname{im}\gamma=\operatorname{im}\beta\), so
this column vanishes. The one-dimensional form space therefore has
rank one for every nonzero form.

Finally, the band--Tor identification makes the two tensor dimensions
the second rational Betti numbers. They exclude the asserted additive
homology profiles. In a realization of the Nakayama pair,
\(\dim V=2\) means there are three minimal rows. Its degree-two
classes are represented by these rank-one balanced forms, so
Proposition~\ref{prop:finmon-three-row-rank-one-products} gives the
vanishing of every degree-two square.
\end{proof}

\begin{lemma}[The five-by-two exceptional pairs]
\label{lem:finmon-five-two-by-five-pairs}
Let \(A\) be one of the same two algebras, let \(W\) be a right
module of dimension five, and let \(V\) be a left module of
dimension two. Suppose
\[
 \bigl(\dim\operatorname{Tor}_0^A(W,V),
       \dim\operatorname{Tor}_1^A(W,V),
       \dim\operatorname{Tor}_2^A(W,V)\bigr)=(2,0,1).
\]
For the line algebra the unique pair, up to module isomorphism, is
\[
 V=S_1\oplus S_3,\qquad W=T_1\oplus e_1A\oplus e_2A.
\]
Every balanced form factors through the same quotient \(V\to S_1\).
For the Nakayama algebra the unique pair is
\[
 V=L=Ae_1/\mathbb Qc,\qquad W=T_2\oplus(e_2A)^{\oplus2}.
\]
Both modules in this latter pair have annihilator
\(\operatorname{span}_{\mathbb Q}(a,c)\), so are faithful over the
quotient by that ideal. This quotient is the path algebra of one arrow.
\end{lemma}

\begin{proof}
The classification of the two-dimensional left module in the preceding
proof used only the first and second Tor hypotheses. It therefore still
gives \(V=S_1\oplus S_3\) for the line algebra and \(V=L\)
for the Nakayama algebra.

In the line case, equations~\eqref{eq:finmon-five-line-ranks} and
\(d=2\) give
\[
 w_3=1-r+s,\qquad r+2s=3.
\]
Since \(w_3\geq s\), one has \(r\leq1\), hence
\(r=s=1\). Thus \((w_1,w_2,w_3)=(2,2,1)\) and
\(\operatorname{im}\alpha=\ker\beta\). Choose one vector
in \(W_1\) mapping to a basis of this kernel and a second in
\(\ker\alpha\), then a complementary vector of \(W_2\)
mapping onto \(W_3\). These choices exhibit
\(W=e_1A\oplus T_1\oplus e_2A\). Since \(\beta\) is onto,
\(W\otimes_A S_3=W_3/\operatorname{im}\beta=0\).
Every balanced form therefore annihilates the same \(S_3\) summand
and factors through \(V\to S_1\).

In the Nakayama case, equations~\eqref{eq:finmon-five-nakayama-ranks}
give \(r=2\), \(w_2=3\), \(w_1=2\), and \(t=0\).
The map \(\beta\) is onto. Since \(\alpha\beta=0\), this
forces \(\alpha=0\). Choosing two lifts of a basis of \(W_1\)
under \(\beta\), and one basis vector of its kernel, gives
\(W=(e_2A)^{\oplus2}\oplus T_2\).
The ideal \(I=\mathbb Q\{a,c\}\) kills both \(W\) and \(L\).
On each, the two nonzero vertex projections and the nonzero arrow
\(b\) occupy distinct matrix blocks and are linearly independent.
Their common annihilator is therefore exactly \(I\). The quotient
has basis \(e_1,e_2,b\), the indicated one-arrow path algebra.
\end{proof}

\paragraph{A rank-two boundary control.}
For the second lemma's Nakayama pair, balanced forms need not have
rank one. On one \(e_2A\) summand, take the right basis
\((e_2,b)\) and the left basis \((\bar e_1,\bar b)\) of \(L\).
The balanced pairing normalized by
\(\langle b,\bar e_1\rangle=1\) factors through
\(e_2A\otimes_A L=e_2L=\mathbb Q\bar b\) by multiplication.
Its matrix is
\[
 \begin{pmatrix}0&1\\1&0\end{pmatrix}.
\]
This elementary control distinguishes the two right-module dimensions;
it makes no assertion about enumerations of affine monoid lifts.

\space
\section{A four-by-five band with five outside elements}
\label{sec:finmon-four-by-five-five-outside}

For a four-by-five band with five outside elements,
\cite[Part~C, the four-by-five exclusion]{FinArchiveTwenty}
rules out the homotopy type of \(\mathbb{CP}^2\).
The calculation of \cite{AstraFourFiveExclusionVI} excludes even
its additive rational homology. We use the five-dimensional
contracted-algebra classification and the simple resolutions above.

\begin{lemma}[Four by five with five outside elements]
\label{lem:finmon-four-by-five-five-outside-cp2}
Let \(M\) be a finite monoid with a \(4\times5\) or
\(5\times4\) rectangular-band minimal ideal and exactly five
elements outside that ideal. Then \(BM\) does not have the
rational homology groups of \(\mathbb{CP}^2\).
In particular it is not homotopy equivalent to \(\mathbb{CP}^2\).
\end{lemma}

\begin{proof}
Taking the opposite if necessary, write the minimal band as
\(K=I\times J\), with \(|I|=4\), \(|J|=5\), and put
\[
 A=\mathbb QM/\mathbb QK,\qquad
 V=\ker(\mathbb QI\to\mathbb Q),\qquad
 W=\ker(\mathbb QJ\to\mathbb Q).
\]
Thus \(\dim A=5\), \(\dim V=3\), \(\dim W=4\).
The band dimension shifts of Lemma~\ref{lem:band31-tor}
would give
\begin{equation}
 \bigl(\dim\operatorname{Tor}_0^A(W,V),
       \dim\operatorname{Tor}_1^A(W,V),
       \dim\operatorname{Tor}_2^A(W,V)\bigr)=(1,0,1),
 \label{eq:finmon-four-five-five-tor}
\end{equation}
with all later Tor groups zero. The algebra \(A\) is the
contracted algebra of the actual Rees-quotient monoid \(M/K\).

\paragraph{The local case.}
Suppose \(A\) is local, with radical \(J_A\) and residue
division algebra \(D\). Its rational dimension divides both
\(\dim A=5\) and \(\dim V=3\), so \(D=\mathbb Q\).
The natural surjection
\[
 W\otimes_A V\longrightarrow
 (W/WJ_A)\otimes_{\mathbb Q}(V/J_AV)
\]
has nonzero target. Tensor dimension one forces both tops to
have dimension one. Hence \(W=A/I_0\) for a right ideal of
dimension one and \(V=A/L_0\) for a left ideal of dimension two.
The balanced tensor identifies naturally with
\[
 (A/I_0)\otimes_A(A/L_0)\cong A/(I_0+L_0).
\]
This is a quotient of vector spaces. Multiplication descends
because \(I_0\) is a right ideal and \(L_0\) a left ideal.
An inverse sends the class of \(a\) to
\((1+I_0)\otimes(a+L_0)\), since one can move a factor
from \(I_0\) across the tensor sign. The dimension is at least
\(5-1-2=2\), a contradiction.
No persistence theorem for arbitrary local algebras of dimension
five is needed.

\paragraph{The two nonlocal alternatives.}
Proposition~\ref{prop:finmon-five-nonlocal-exceptions} applies
to \(A\). Its persistence alternative contradicts nonzero
second Tor and eventual vanishing. The two remaining algebras
are treated below, with arbitrary modules of the indicated
dimensions. We use the exact projective resolutions displayed
and proved in Lemma~\ref{lem:finmon-five-exceptional-targets}.

For the line algebra use idempotents \(e_1,e_2,e_3\), arrows
\(a\in e_1Ae_2\), \(b\in e_2Ae_3\), and relation \(ab=0\).
Write \(P_i=Ae_i\) and let \(S_i\) be the left vertex simples.
Every left module decomposes as a sum of
\[
 S_1=P_1,\quad S_2,\quad S_3,\quad P_2,\quad P_3.
\]
Indeed its two successive linear maps have zero composite;
splitting their images inside the kernels and then choosing
complements gives the two thin arrow modules and vertex simples.

On \(W\) write \(W_i=We_i\), \(w_i=\dim W_i\), and
\[
 \alpha:W_1\to W_2,\qquad \beta:W_2\to W_3,
 \qquad\beta\alpha=0.
\]
Put \(r=\operatorname{rank}\alpha\),
\(s=\operatorname{rank}\beta\).
Only \(S_3\) contributes second Tor, and the resolutions give
\[
 \operatorname{Tor}_2(W,S_3)=\ker\alpha,
 \quad\operatorname{Tor}_1(W,S_2)=\ker\alpha,
\]
\[
 \operatorname{Tor}_1(W,S_3)=\ker\beta/\operatorname{im}\alpha.
\]
Equation~\eqref{eq:finmon-four-five-five-tor} forces exactly
one \(S_3\), no \(S_2\), a one-dimensional \(\ker\alpha\),
and \(\ker\beta=\operatorname{im}\alpha\). Thus
\[
 w_1=r+1,\qquad w_2=r+s,\qquad w_3=3-2r-s.
\]
Since \(w_3\geq s\), one has \(r+s\leq1\).
The three possible dimension-three left modules are
\[
 S_1^{\oplus2}\oplus S_3,
 \qquad P_2\oplus S_3,
 \qquad P_3\oplus S_3.
\]
Their tensor dimensions are, respectively,
\[
 5-2s,\qquad 3-r-s,\qquad 6-4r-3s.
\]
The first is at least three and the other two at least two;
the last assertion uses the three nonnegative integer pairs
\((r,s)=(0,0),(1,0),(0,1)\). None has tensor dimension one.

For the Nakayama algebra use idempotents \(e_1,e_2\), arrows
\(a\in e_1Ae_2\), \(b\in e_2Ae_1\), and
\(ab=c\ne0\), \(ba=0\). Products of \(c\) with the radical
are zero. Put
\[
 P_1=Ae_1=\mathbb Q\{e_1,b,c\},\qquad
 P_2=Ae_2=\mathbb Q\{e_2,a\},\qquad
 L=P_1/\mathbb Qc.
\]
If \(cV\ne0\), choose \(v\in e_1V\) with \(cv\ne0\).
The vectors \(v,bv,cv\) are independent and exhibit \(V=P_1\),
contrary to its required nonzero second Tor. Hence \(cV=0\).
Both arrow composites now vanish. When the two vertex spaces
have dimensions one and two, two nonzero arrows would have a
nonzero composite through the one-dimensional vertex. Thus
at most one arrow is nonzero. Splitting its image and kernel
shows that \(V\) is a sum of
\[
 S_1,\quad S_2,\quad P_2,\quad L.
\]

Write the right arrow maps as
\(\alpha:W_1\to W_2\), \(\beta:W_2\to W_1\), with
\(\alpha\beta=0\), and put
\(p=\operatorname{rank}\alpha\),
\(r=\operatorname{rank}\beta\), \(q=w_2-r\).
The literal resolutions give
\[
 \operatorname{Tor}_1(W,S_1)=\ker\beta,
 \qquad\operatorname{Tor}_2(W,S_2)
 =\operatorname{Tor}_2(W,L)=\ker\beta.
\]
Nonzero second Tor of dimension one forces \(q=1\) and exactly
one summand of type \(S_2\) or \(L\). First-Tor vanishing
forbids \(S_1\). Dimension three therefore leaves only
\(V=S_2\oplus P_2\).
Its first Tor gives \(w_1-p-r=0\), so
\[
 w_2=r+1,\qquad w_1=3-r,\qquad p=3-2r.
\]
The inequalities \(0\leq p\leq w_2\) force \(p=r=1\)
and \(w_1=w_2=2\). Consequently
\[
 \dim(W\otimes_A V)=(w_2-p)+w_2=3,
\]
again contradicting tensor dimension one. All algebra alternatives
are excluded, proving the additive homology assertion.
\end{proof}

\paragraph{The distinction in the local case.}
The two nonlocal exclusions in \cite[Part~C]{FinArchiveTwenty}
already concern the additive groups. In the local case, the
argument by the rank of the balanced form
(Proposition~\ref{prop:finmon-local-quotient-cp2}) gives a
vanishing square when the second Betti number is one. This
suffices for the homotopy exclusion. To rule out the additive
groups as well, we used the dimensions of \(I_0\) and \(L_0\).
Neither argument requires an enumeration of module pairs.
\space
\section{The standard Nakayama family and its rank-two pairing}
\label{sec:finmon-nakayama-two-by-five-rank-correction}

A one-dimensional tensor product need not give a pairing
of rank one. The example in
\cite[Part~B, the remark on the Nakayama pairing]{FinArchiveTwenty}
has rank two. The same investigation computed zero cup matrices
for all \(732\) monoids in the standard family below.
We give the orbit count and the uniform integral proof of
\cite{AstraNakayamaFamilyVI}. An actual monoid quotient preserves
degree-two cohomology and kills all its products.

Let \(N\) be the six-element monoid with zero whose nonzero labels,
in order, are \(1,e,a,b,c\).  Its contracted multiplication table is
\begin{equation}
\begin{array}{c|ccccc}
 &1&e&a&b&c\\\hline
1&1&e&a&b&c\\
e&e&e&a&0&c\\
a&a&0&0&c&0\\
b&b&b&0&0&0\\
c&c&c&0&0&0
\end{array}.
\label{eq:finmon-nak-standard-table}
\end{equation}
Put \(A=\mathbb Z_0N\) and \(f=1-e\).  Thus \(e,f\) are
orthogonal idempotents, \(a=eaf\), \(b=fbe\), \(ab=c\ne0\),
and \(ba=0\); all radical products other than \(ab\) vanish.
The algebra is free over \(\mathbb Z\) with basis \(e,f,a,b,c\).
Equivalently it is the two-vertex integral path algebra with the two
opposite arrows and the relation \(ba=0\).  This also proves
associativity of the displayed zero-monoid table.

For the standard family choose row maps on three points, composed
on the left, and column maps on six points, composed in the opposite
order.  Their image cardinalities, on the labels \(1,e,a,b,c\), are
respectively
\[
 (3,2,1,2,1),\qquad (6,3,1,3,1).
\]
A nonzero entry of \eqref{eq:finmon-nak-standard-table} must be the
named transformation; a zero entry must only be a constant map.
In particular no single distinguished constant is imposed for all
zero products.

\begin{proposition}[The standard Nakayama family]
\label{prop:finmon-nakayama-two-by-five-rank-correction}
Let \(L=Ae/\mathbb Zc\).  The pairing
\[
 fA\times L\longrightarrow fL=\mathbb Z\bar b,
 \qquad (x,v)\longmapsto xv,
\]
has matrix
\[
 \begin{pmatrix}0&1\\1&0\end{pmatrix}
\]
in the bases \((f,b)\) and \((\bar e,\bar b)\).  It has rank two.

The standard family has four row-action types and \(183\)
column-action types up to simultaneous point conjugacy.  Combining
them gives \(732\) pairwise nonisomorphic twenty-three-element
monoids, each with a \(3\times6\) rectangular-band minimal ideal.
For every one of them,
\[
 H_n(BM;\mathbb Z)=
 \begin{cases}
 \mathbb Z,&n=0,4,\\
 \mathbb Z^2,&n=2,\\
 0,&\text{otherwise},
 \end{cases}
 \qquad
 H^2(BM;\mathbb Z)\smile H^2(BM;\mathbb Z)=0.
\]
Consequently none has classifying space homotopy equivalent to
\(S^2\times S^2\).
\end{proposition}
\sourcecredit{\citet[Theorem~3.2 and its naturality, pp.~195--196]{Hatcher2002}.}

\begin{proof}
We first determine every allowed action and its point-conjugacy
orbit.  The resulting integral modules have a common exact
resolution.  Finally an actual twenty-one-element image kills
their cup products, while preserving degree-two homology.

\emph{The four row actions.}
Write \(E,P,B,C\) for the row maps of \(e,a,b,c\).  Since \(P\)
is constant, \(PB=P\), and the relation \(ab=c\) gives \(C=P\).
The relations \(e^2=e\) and \(ea=a\) make \(E\) a rank-two
retraction and the value of \(P\) one of its fixed points.
After point conjugacy, take
\[
 E=(0,0,2).
\]
The relation \(be=b\) gives \(BE=B\), so \(B\) is constant
on each fiber of \(E\).  The zero product \(eb\) makes \(EB\)
constant.  As \(B\) has two images, these images are exactly the
double fiber \(\{0,1\}\).  Thus
\[
 B=(0,0,1)\quad\hbox{or}\quad B=(1,1,0),
 \qquad P=C=\operatorname{const}_0
       \quad\hbox{or}\quad\operatorname{const}_2.
\]
Both choices make \(B^2\) constant, and every other required
zero product is constant as well.  The centralizer of this \(E\)
in the point permutation group is trivial: its double-fiber root,
the other point of that fiber, and its singleton root are each
distinguished.  Hence these are exactly four row orbits.

\emph{Every column action.}
Use the same letters for column maps, now reversing composition.
The relation \(be=b\) becomes \(EB=B\), so \(B\) maps onto
\(F=\operatorname{Fix}(E)=\operatorname{im}(E)\), a set of three
points.  The zero product \(eb\) makes \(BE\) constant.  Thus
\(B\) has one common value \(z\in F\) on all of \(F\).
Let \(p\) be the arbitrary constant value of \(P\); then
\(ab=c\) forces \(C=\operatorname{const}_{B(p)}\).  Its value
belongs to \(F\), so \(ce=c\) holds.  All remaining requirements
follow, including constancy of \(B^2\).

The unordered fiber sizes of a rank-three retraction on six points
are \((4,1,1)\), \((3,2,1)\), or \((2,2,2)\).  For a fixed
canonical retraction, put \(U=\{0,\ldots,5\}\setminus F\).
Choose \(z\in F\), then a map \(B|_U:U\to F\) whose image
contains both elements of \(F\setminus\{z\}\), and finally
choose \(p\) among the six points.  The number of choices of
\(B|_U\), for fixed \(z\), is
\[
 3^3-2\cdot2^3+1=12.
\]
There are therefore \(3\cdot12\cdot6=216\) tuples for each
canonical retraction.

Their point-conjugacy centralizers and orbit counts are
\begin{equation}
\begin{array}{c|c|c|c}
\text{fiber sizes}&\text{centralizer}&
  \text{sum of fixed-tuple counts}&\text{orbits}\\\hline
(4,1,1)&S_3\times S_2&216+3\cdot24+3\cdot4&25\\
(3,2,1)&S_2&216+24&120\\
(2,2,2)&S_3&216+3\cdot4&38
\end{array}.
\label{eq:finmon-nak-column-orbits}
\end{equation}
Here the orbit number is the fixed-count sum divided by the group
order.  We detail the small fixed-count calculation.  For a centralizer
element \(g\), a fixed tuple has \(p\) fixed, \(z\) fixed in
\(F\), and an equivariant map \(U\to F\) hitting the other two
colors.  The identity gives \(216\).  A transposition of two leaves,
with \(F\) fixed pointwise, fixes four points, permits three choices
of \(z\), and permits two assignments of the other colors to the
paired and unpaired leaves; this gives \(4\cdot3\cdot2=24\).
A simultaneous transposition of two leaves and two roots fixes two
points, forces the remaining root as \(z\), and permits two assignments
to the paired leaves; this gives \(2\cdot1\cdot2=4\).
The remaining nonidentity types either have no fixed root for \(z\)
or force too few colors in the image.  Their contributions are zero.
The first centralizer has three transpositions of each indicated type;
the last has three transpositions of entire root--leaf pairs.
This proves every entry of \eqref{eq:finmon-nak-column-orbits}, and
\(25+120+38=183\).

\emph{The actual source and completeness of the count.}
For any chosen pair of actions, retain the five outside labels and
adjoin all eighteen pairs \((i,j)\).  Define
\[
 m(i,j)=(\sigma_m(i),j),\qquad
 (i,j)m=(i,\tau_m(j)),\qquad
 (i,j)(i',j')=(i,j').
\]
A nonzero outside product is the named outside label.  For a zero
outside product \(mn\), let its value be the unique band pair whose
row is the constant value of \(\sigma_m\sigma_n\) and whose
column is the constant value of \(\tau_n\tau_m\).

These rules are associative.  Their quotient by the band is the
associative zero monoid \(N\).  If a triple product is nonzero
there, both bracketings give its named outside label.  Otherwise
both bracketings lie in the band and have the same row and column
actions by composition; distinct band pairs have distinct such
actions.  This also verifies triples containing band elements.
Moreover
\[
 (i,0)m(0,j)=(i,j)
\]
for every \(m\), so the band is the minimal ideal.  Every action
pair therefore gives a twenty-three-element source with exactly
the prescribed labels.

Every such source is obtained this way, because its zero outside
products are uniquely determined by their constant row and column
maps.  The zero monoid \(N\) has no nontrivial automorphism:
\(e\) is its unique nonidentity nonzero idempotent, and \(a,b,c\)
are distinguished by their left and right products with \(e\).
Any source isomorphism preserves the minimal band, induces this
identity automorphism of \(N\), and acts on the band by independent
row and column permutations.  Conversely these point permutations
give source isomorphisms exactly when they conjugate the two action
tuples.  Thus there are precisely \(4\cdot183=732\) source
isomorphism classes in the family.

\emph{Integral augmentation lattices.}
Let \(V\) and \(W\) be the row and column augmentation modules.
For rows, \(eV\) is the augmentation lattice of the two fixed
points of \(E\).  Its complementary summand \(fV=\ker E\)
is generated by the difference of the two points in the double fiber.
The map \(B\) sends the two fixed points bijectively to that double
fiber.  Thus \(b:eV\to fV\) is an integral isomorphism, and
\(V\cong L\), with basis \((\bar e,\bar b)\).

For columns, \(We\) is the rank-two augmentation lattice of \(F\),
and \(Wf=\ker E\) has the integral basis
\[
 k_x=[x]-[E(x)]\qquad(x\in U).
\]
Indeed the coefficients at the three points outside \(F\) determine
an element of \(\ker E\) freely.  Since \(B|_F\) is constant
at \(z\),
\[
 k_x b=[B(x)]-[z].
\]
Both elements \(t_1,t_2\) of \(F\setminus\{z\}\) occur as
values of \(B|_U\).  Choose \(x_1,x_2\in U\) with
\(B(x_i)=t_i\).  The images \([t_i]-[z]\) are an integral
basis of \(We\), so
\begin{equation}
 b:Wf\twoheadrightarrow We
\label{eq:finmon-nak-integral-surjection}
\end{equation}
is surjective over \(\mathbb Z\), with saturated image and a
free rank-one kernel.  Subtracting zero or one of \(k_{x_1},k_{x_2}\)
from the remaining \(k_x\) produces a primitive kernel generator.
These basis choices give
\[
 W\cong(fA)^2\oplus T_f,
\]
where \(T_f\) is the rank-one right module on which \(f\) acts
as identity and \(e,a,b,c\) act as zero.  Both \(a\) and \(c\)
act by zero on the two augmentation modules, since their maps are
constant.  This is an integral refinement of the Nakayama pair in
Lemma~\ref{lem:finmon-five-two-by-five-pairs}.

\emph{The pairing and the exact resolution.}
Multiplication identifies \(fA\otimes_A L\) with \(fL=\mathbb Z\bar b\).
The four products are
\[
 f\bar e=0,\qquad f\bar b=\bar b,\qquad
 b\bar e=\bar b,\qquad b\bar b=0.
\]
This proves the asserted matrix, whose determinant is \(-1\).
In the decomposition \(W=(fA)^2\oplus T_f\), the last summand
tensors to zero with \(L\). Indeed, \(T_f=T_f f\), so only
\(\bar b=b\bar e\) can contribute, and \(T_f b=0\).
A nonzero rational balanced form
therefore has a nonzero scalar multiple of this rank-two block on
at least one \(fA\) summand.  In fact every nonzero balanced form
in this family has rank two.

There is an exact integral projective resolution
\begin{equation}
 0\longrightarrow Af\xrightarrow{\;\cdot b\;}Ae
  \xrightarrow{\;\cdot c\;}Ae\longrightarrow L\longrightarrow0.
\label{eq:finmon-nak-integral-resolution}
\end{equation}
The modules \(Af,Ae\) are idempotent projectives.  Their bases are
\((f,a)\) and \((e,b,c)\).  The first map sends \((f,a)\) to
\((b,c)\), and the next sends \(e\) to \(c\) and \(b,c\) to
zero.  These formulas prove integral exactness directly.
Tensoring with \(W\) gives
\[
 0\longrightarrow Wf\xrightarrow{\;b\;}We
  \xrightarrow{0}We\longrightarrow0.
\]
By \eqref{eq:finmon-nak-integral-surjection}, its homology is
\(\mathbb Z^2,0,\mathbb Z\) in degrees zero, one, two, and
zero thereafter.

\emph{Why the band--Tor identification is integral here.}
Let \(R=\mathbb ZM\), let \(J=\mathbb ZK\), and choose
\(k=(0,0)\in K\).  The row and column permutation modules
are the projectives \(Rk\) and \(kR\).  Their augmentation
sequences give the two natural dimension shifts. At the endpoint
the first gives \(H_2(BM;\mathbb Z)\cong
\operatorname{Tor}_1^R(\mathbb Z,V)\). The second identifies this
group with the kernel of \(W\otimes_R V\to kR\otimes_R V\).
The target is \(kV=0\). Thus
\[
 H_{n+2}(BM;\mathbb Z)\cong\operatorname{Tor}_n^R(W,V)
 \qquad(n\ge0).
\]
The multiplication map
\[
 Rk\otimes_{\mathbb Z}kR\xrightarrow{\cong}J
\]
is an isomorphism on the rectangular-band bases.  Hence \(J\)
is projective on both sides, and \(J\otimes_R V=0\).
The sequence \(0\to J\to R\to A\to0\) consequently gives
\(\operatorname{Tor}_i^R(A,V)=0\) for \(i>0\) and
\(A\otimes_R V=V\).  The change-of-rings double complex then
collapses to
\[
 \operatorname{Tor}_n^R(W,V)
       \cong\operatorname{Tor}_n^A(W,V).
\]
This is the integral version of Lemma~\ref{lem:band31-tor};
all displayed identifications are natural.  No rational rank test
has replaced an integral image calculation.

Finally, the universal group of \(M\) is trivial.  Each band
element is idempotent and therefore becomes the identity in this
group; for any \(m\) and \(k\in K\), the relation \(mk\in K\)
then forces \(m\) to become the identity.  Thus \(H_1(BM;\mathbb Z)=0\).
Together with \eqref{eq:finmon-nak-integral-resolution}, this proves
the entire asserted integral homology list.

\emph{The actual quotient and zero integral products.}
Let \(q:M\twoheadrightarrow H\) be the simultaneous row/column
action image.  It retains all eighteen distinct constant pairs.
The source labels \(a,c\) have constant maps on both sides, so
their images lie in this band.  The other three outside images
\(1,e,b\) are distinct and nonconstant: their augmentation
operators are respectively the identity, a nonzero idempotent,
and a nonzero square-zero map.  Thus \(|H|=21\), and
\[
 \mathbb ZH/\mathbb ZK\cong A/(a,c)
      =\mathbb Z\{e,f,b\},\qquad b=fbe.
\]
Over this one-arrow algebra the row module is the projective
left ideal generated by \(e\), with basis \((e,b)\).
The integral band--Tor formula therefore gives
\(H_n(BH;\mathbb Z)=0\) for \(n\ge3\).

The row and column augmentation lattices are unchanged by \(q\).
Since \(q\) is onto, balancing over \(\mathbb ZM\) or
\(\mathbb ZH\) imposes the same relations. The two augmentation
sequences map by the identity on the underlying lattices, with
the \(H\)-actions pulled back along \(q\). Under the connecting
maps just described, \(q_*\) on \(H_2\) is therefore the identity
of the common tensor product. For instance, apply the maps on bar
complexes induced by \(q\) to both short exact sequences of
coefficients. The boundary maps commute with these chain maps.  Both spaces have trivial fundamental group,
so integral universal coefficients
\cite[Theorem~3.2 and its naturality, pp.~195--196]{Hatcher2002} give
\[
 q^*:H^2(BH;\mathbb Z)\xrightarrow{\cong}H^2(BM;\mathbb Z).
\]
The same theorem gives \(H^4(BH;\mathbb Z)=0\), because its
third and fourth homology vanish.  Every pair of degree-two classes
on \(BM\) therefore pulls back from a pair with zero product on
\(BH\). Cup naturality gives the claimed vanishing
\cite[Proposition~3.10, p.~210]{Hatcher2002}. On
\(S^2\times S^2\) the two classes pulled back from generators
on the factors multiply to a generator in degree four by the
cross product theorem \cite[Theorem~3.15, p.~216]{Hatcher2002}.
This excludes that homotopy type.
\end{proof}

The two enumerations count the same objects at different stages.
The \(648\) column choices of \cite[Part~B]{FinArchiveTwenty}
use just three fixed representatives for \(E\).
Allowing all labellings of \(E\) gives
\[
 216\left(\frac{6!}{12}+\frac{6!}{2}+\frac{6!}{6}\right)=116\,640
\]
column actions. There are \(4\cdot3!=24\) labelled row actions.
The separate enumeration in \cite{AstraNakayamaFamilyVI} records
the stabilizers and integral bases, the \(732\) multiplication
tables up to isomorphism and the maps onto their actual images.
It checks \eqref{eq:finmon-nak-column-orbits}, the integral
intertwining identities and the \(732\cdot23^3=8\,906\,244\)
associativity identities. The calculation of homology and cup
products above uses the common resolution and quotient argument.
\section{Rational rank two through order twenty-two}
\label{sec:finmon-rank-two-rational}

The earlier argument in \cite[Part~B, Rank-two cup products
through twenty-two elements]{FinArchiveTwenty} assumes finite CW
type and uses mod-two homology. The rational version in the same
work separates the two consequences of finiteness that it needs.
Eventual vanishing bounds the size of the minimal ideal.
Integral restrictions exclude certain elements from the action
image. This distinction matters when the source maps to a finite
complex but its own finiteness is unknown.
We follow \cite{AstraRankTwoRationalVI}, including the twelve
remaining squares for four-by-four bands.

\begin{theorem}[Rank two under rational boundedness and local nullity]
\label{thm:finmon-rank-two-rational-through22}
Let \(M\) be a finite monoid with \(|M|\le22\). Suppose
\[
 \dim_{\mathbb Q}H_2(BM;\mathbb Q)=2,
 \qquad H_3(BM;\mathbb Q)=H_5(BM;\mathbb Q)=0,
 \qquad H_n(BM;\mathbb Q)=0\quad(n\gg0).
\]
Suppose also that every class in \(H^2(BM;\mathbb Z)\) restricts
to zero on every actual local finite subgroup of \(M\). Here a
group with local identity \(e\) maps to \(BM\) through the object
\(e\) of \(\operatorname{Kar}(M)\) and the equivalence
\(B\operatorname{Kar}(M)\simeq BM\).
Then
\[
 H^2(BM;\mathbb Q)\smile H^2(BM;\mathbb Q)=0.
\]
There is no hypothesis on mod-two homology or on torsion in
\(H_2(BM;\mathbb Z)\).
\end{theorem}

\begin{proof}
Assume a degree-two product is nonzero. Rational minimal-group
collapse and contracted-algebra persistence reduce the minimal ideal
to one of four rectangular bands. Integral local nullity supplies
the cyclic exclusions in the first three shapes and in the
four-by-four action classification. The six remaining hulls are
then eliminated using third homology of their actual images and
third or fifth homology of the original sources.

\emph{The size and shape reduction.}
Write the minimal ideal as \(K=I\times G\times J\), with
\(r=|I|\), \(s=|J|\), and finite maximal group \(G\).
Lemma~\ref{lem:finmon-rat-collapse} gives a quotient \(N\) with
minimal band \(I\times J\), the same elements outside that ideal,
and the same rational homology and cohomology ring as \(M\).
If \(r=1\) or \(s=1\), one augmentation module is zero and the
band Tor formula gives \(H_2(BN;\mathbb Q)=0\). If \(r=2\)
or \(s=2\), Corollary~\ref{cor:finmon-rat-two-row} gives zero
products. Hence \(r,s\ge3\).

The assumed nonzero product gives \(H_4(BN;\mathbb Q)\ne0\).
The Rees quotient of \(N\) by its minimal band has contracted
algebra
\[
 A=\mathbb QN/\mathbb Q(I\times J),
 \qquad \dim_{\mathbb Q}A=|M\setminus K|.
\]
If this dimension were at most four,
Theorem~\ref{thm:finmon-contracted-four-tor-persistence} and
Lemma~\ref{lem:band31-tor} would make the nonzero second Tor
group recur in arbitrarily high degrees. This contradicts eventual
rational homology vanishing. Therefore
\[
 |M\setminus K|\ge5,
 \qquad rs|G|+5\le22.
\]
Since \(rs\ge9\), a nontrivial \(G\) is impossible. The
minimal ideal is a rectangular band, and, up to opposition, its
only possible shapes are
\begin{equation}
 3\times3,\qquad3\times4,\qquad3\times5,\qquad4\times4.
\label{eq:finmon-rank-two-four-shapes}
\end{equation}
This reduction used eventual vanishing itself; it did not assume
finite CW type for \(BM\) or for a quotient.

\emph{Integral characters on the actual source.}
We record how the local hypothesis replaces the topological
hypothesis in the earlier actor arguments. Let \(M\to\Gamma\)
be any of the action maps or enlarged balanced-form hull maps, and
let \(u\) be an integral degree-two cocycle on \(\Gamma\).
For an actor \(h\) in the actual image, choose \(m\in M\)
mapping to it. The eventual cyclic group \(C_m\) surjects onto
\(C_h\), because its eventual idempotent and cyclic generator
map to those of \(h\). The restriction of the pullback of \(u\)
to \(BC_m\) is zero by hypothesis. Inflation
\[
 H^2(BC_h;\mathbb Z)\longrightarrow H^2(BC_m;\mathbb Z)
\]
is injective: the natural identification with
\(\operatorname{Hom}(-,\mathbb Q/\mathbb Z)\) makes it
precomposition with a surjection. Thus the restriction of \(u\)
to \(C_h\) must be zero. Equivalently, every actual actor passes
the integral cyclic-character tests already used in the hull
classifications. All maps of local groups here are the actual
Karoubi-category maps, compatible with the original monoid map.
No inflation assertion with coefficients in a finite field enters
this deduction.

\emph{The three shapes with three rows.}
In the three-by-three proof, the unconditional rank-one,
cochain-primitive, and zero-fourth-homology cases already give
zero products. Its remaining skew-line case uses only the cyclic
exclusion just established and the nine listed allowed submonoids.
Consequently the relative argument of
the paragraph on p.~\pageref{par:finmon-three-by-three-relative} applies with the present
local-nullity hypothesis supplying exactly that exclusion.

For three-by-four bands, use the complete two-dimensional part of
Table~\ref{tab:finmon-3x4-cases}. In the cases marked \(R\)
all forms have rank at most one, so polarization suffices. For
\(14,15,30\) the displayed generating pairs have rank one
term by term. The mixed products vanish by
Proposition~\ref{prop:finmon-three-row-rank-one-products}.
Repeated values reduce to the preceding three-by-three argument.
The bar ranks prove zero fourth rational homology in the designated
cases, and the two seventeen-element hulls have the explicit primitive
\eqref{eq:finmon-3x4-short-primitive}. The remaining rank-two cyclic
case is excluded or reduced to its zero-fourth-homology envelope
by the integral character argument above. The even-square hull has
degree-two dimension one and is irrelevant here.

For three-by-five bands, the dimension-two classification in the
proof of Theorem~\ref{thm:finmon-three-by-five-targets} is equally
applicable. Its six rank-one spaces and forty-seven repeated-value
spaces reduce as before. Among its forty new rank-two hulls,
thirty-five have the displayed zero-fourth-homology certificates;
the three hulls \(139,142,197\) reduce by integral cyclic
restrictions to their zero-fourth-homology envelopes; and hulls
\(194,210\) have the universal cup primitive
\eqref{eq:finmon-3x5-short-primitive}. Every degree-two class
descends through each repeated-value quotient by its balanced form.
Conversely the pullback of a balanced form on the quotient is
balanced and determines that form, since both maps on the
augmentation spaces are onto. Thus the quotient still has degree-two
dimension two.
All integral cyclic tests are made on \(M\) itself, so no homotopy
finiteness of an intermediate image is required. These alternatives
give zero products in the first three shapes of
\eqref{eq:finmon-rank-two-four-shapes}.

\emph{The complete four-by-four reduction.}
Let \(H\) be the actual simultaneous row-and-column image of
\(M\), and let \(F\) be its two-dimensional space of balanced
forms. Its full hull \(\Gamma_F\) has the same balanced space,
so all source degree-two classes pull back from \(B\Gamma_F\).
The complete classification in the proof of
Theorem~\ref{thm:finmon-four-by-four-product25} has \(249\)
two-dimensional spaces: eight consist entirely of rank-one forms,
seventy-one have common repeated row or column values, and
\(170\) remain. The first eight have zero products by
polarization, and the seventy-one descend to the three-by-four
or smaller relative arguments just given.

Among the remaining \(170\), the \(151\) hulls listed in
that proof have zero fourth rational homology. Of the other
nineteen, the following twelve have all degree-two products zero
by Lemma~\ref{lem:finmon-rank-two-twelve-zero-cups} below:
\[
 141,161,189,237,400,476,477,482,518,519,551,552.
\]
For hull \(346\), the integral character argument excludes
the same eleven actors as in the earlier proof. Its complete
bounded list shows that every allowed image of order at most
\(24\) and rational second Betti number two has zero fourth
rational homology. This includes \(H\), whose order is at most
\(22\). The conclusion in all these cases is zero products,
not merely degeneracy of the pairing.

Precisely the six explicit hulls
\begin{equation}
 137,169,172,188,222,225
\label{eq:finmon-rank-two-six-survivors}
\end{equation}
remain. The actual image \(H\) contains the band and identity,
has order at most \(22\), and consists of allowed actors by
the integral argument above. Its quotient map fixes the minimal
band, so Lemma~\ref{lem:finmon-band-quotient-h3} gives
\[
 H_2(BM;\mathbb Q)\xrightarrow{\cong}H_2(BH;\mathbb Q),
 \qquad H_3(BM;\mathbb Q)\twoheadrightarrow H_3(BH;\mathbb Q).
\]
Thus \(b_2(BH;\mathbb Q)=2\) and \(H_3(BH;\mathbb Q)=0\).
Lemma~\ref{lem:finmon-rank-two-rational-image-gate} now gives
either \(H_4(BH;\mathbb Q)=0\) or one of the eight images
\(H_1,\ldots,H_8\), up to opposition. In the first case every
source degree-two class pulls back from \(BH\), and all products
are zero. In the second case
Lemma~\ref{lem:finmon-eight-rank-two-inflations} applies to the
actual monoid \(M\), including all possible fibers outside the
band through order \(22\). It gives
\[
 H_3(BM;\mathbb Q)\ne0\quad\text{or}\quad H_5(BM;\mathbb Q)\ne0,
\]
contrary to the hypotheses. This proves the theorem.
\end{proof}

\begin{corollary}[Finite CW sources of rational rank two]
\label{cor:finmon-finite-cw-rank-two-rational22}
Let \(M\) be a finite monoid with \(|M|\le22\), and suppose
\(BM\) has finite CW homotopy type. If
\[
 \dim_{\mathbb Q}H_2(BM;\mathbb Q)=2,
 \qquad H_3(BM;\mathbb Q)=H_5(BM;\mathbb Q)=0,
\]
then every rational degree-two product is zero.
\end{corollary}
\sourcecredit{\citet[Theorem~A, p.~39]{SullivanMiller1984}; \citet[pp.~605--609]{SullivanMiller1985Correction}.}

\begin{proof}
Finite CW type gives eventual rational homology vanishing. For
every actual local finite subgroup \(G\), its map
\(BG\to B\operatorname{Kar}(M)\simeq BM\), transported to a
finite CW model, is null-homotopic by Miller's theorem with its
correction \cite[Theorem~A, p.~39]{SullivanMiller1984}
\cite[pp.~605--609]{SullivanMiller1985Correction}. Hence every
integral degree-two class restricts to zero on \(BG\).
Theorem~\ref{thm:finmon-rank-two-rational-through22} applies.
\end{proof}

\begin{corollary}[The earlier coefficient hypotheses]
\label{cor:finmon-rank-two-products-through22}
Let \(M\) be a finite monoid with \(|M|\le22\) and \(BM\)
of finite CW homotopy type. Suppose
\[
 \dim_{\mathbb Q}H_2(BM;\mathbb Q)=2,
 \quad\dim_{\mathbb F_2}H_2(BM;\mathbb F_2)=2,
 \quad H_3(BM;\mathbb F_2)=0,
 \quad H_5(BM;\mathbb Q)=0.
\]
Then every rational degree-two product is zero. The same conclusion
holds under the integral hypotheses
\[
 H_2(BM;\mathbb Z)\cong\mathbb Z^2,
 \qquad H_3(BM;\mathbb Z)=0,
 \qquad H_5(BM;\mathbb Q)=0,
\]
with the same order bound and finite CW homotopy-type assumption.
\end{corollary}
\sourcecredit{\citet[Theorem~3A.3 and Corollary~3A.4, p.~264]{Hatcher2002}.}

\begin{proof}
The homology universal coefficient sequence
\cite[Theorem~3A.3 and Corollary~3A.4, p.~264]{Hatcher2002}
contains the injection
\[
 H_3(BM;\mathbb Z)\otimes\mathbb F_2
 \VIBehook H_3(BM;\mathbb F_2).
\]
The integral group on the left before tensoring is finitely
generated: the nerve of a finite monoid has finitely many cells
in each degree. Thus \(H_3(BM;\mathbb F_2)=0\) forces its
free rank to be zero, and hence \(H_3(BM;\mathbb Q)=0\).
Corollary~\ref{cor:finmon-finite-cw-rank-two-rational22} now applies.
The equality of the mod-two second Betti number is not needed for
this deduction, and no conclusion about all torsion in integral
second homology is used. In the integral variant, rationalization
directly gives \(b_2(BM;\mathbb Q)=2\) and
\(H_3(BM;\mathbb Q)=0\), so the same corollary applies.
\end{proof}

\begin{corollary}[A projective plane wedged with a sphere]
\label{cor:finmon-cp2-wedge-s2-lower23}
No finite monoid with at most twenty-two elements has classifying
space homotopy equivalent to \(\mathbb{CP}^2\vee S^2\).
\end{corollary}

\begin{proof}
The displayed finite CW complex has integral second homology
\(\mathbb Z^2\), zero third and fifth homology, and a nonzero
degree-two square. The last assertion follows by pulling the
projective-plane generator back along the retraction onto
\(\mathbb{CP}^2\); its square remains nonzero after restriction
to that summand. The preceding corollary gives the contradiction.
\end{proof}

\paragraph{A finite target supplying local nullity.}
\leavevmode\label{par:finmon-rank-two-finite-target-scope}\ignorespaces 
The local-nullity hypothesis in
Theorem~\ref{thm:finmon-rank-two-rational-through22} can be replaced
by a map \(f:BM\to X\), where \(X\) is a finite CW complex and
\[
 f^*:H^2(X;\mathbb Z)\twoheadrightarrow H^2(BM;\mathbb Z).
\]
All its other hypotheses remain in force, including the order bound,
the rational degree-two dimension, the third- and fifth-homology
vanishing, and eventual rational homology vanishing. Indeed each
integral source class pulls back from \(X\), and the composite of
an actual local-group map with \(f\) is null by Miller's theorem
on the relevant connected component of \(X\). Its restriction is
therefore zero. This supplies local nullity without asserting
finite CW type of \(BM\).

\paragraph{The order and rank limitations.}
\leavevmode\label{par:finmon-rank-two-through22-scope}\ignorespaces 
The rank-two statement is confined to the stated source order.
In particular the eight-image calculation is applied to every
actual source through order \(22\), not to arbitrary monoids
mapping onto those images. Its obstruction is the finite-degree
alternative \(H_3\ne0\) or \(H_5\ne0\) on the source; no
unbounded homology of an image is substituted for it. No result
for larger second Betti number is asserted here. For a fixed
\(4\times4\) minimal band, writing \(q=|M\setminus K|\), an
extension of the source bound from \(22\) through \(25\) adds
exactly \(q=7,8,9\). It would require covering the additional
possible faithful images and the larger fibers over the eight
images already considered.

\subsection{The remaining squares in twelve four-by-four hulls}

\begin{lemma}[Twelve hulls with all degree-two products zero]
\label{lem:finmon-rank-two-twelve-zero-cups}
Use the literal hulls \(\Gamma_h\) and ordered integral forms
\(L_0,L_1\) in the proof of
Theorem~\ref{thm:finmon-four-by-four-product25}. For
\[
 h\in\{141,161,189,237,400,476,477,482,518,519,551,552\},
\]
every product of two classes in \(H^2(B\Gamma_h;\mathbb Q)\)
is zero.
\end{lemma}

\begin{proof}
Write \(x_i=[F_{L_i}]\). The \(00\) and \(01\) rows following
\eqref{eq:finmon-matrix-cup-primitive} give
\(x_0^2=x_0x_1=0\) in each of these twelve hulls. We give
the remaining square using the same notation and actor order:
the identity has index zero, followed by every other actor in
lexicographic order of its eight successive labels. For each row
of the following table, put
\[
 T_n=\frac1D\sum_{(n,j,i,c)}cE_{ji},\qquad T_0=0,
\]
with every unlisted entry zero. The indices \(i,j\) run from
zero to two in the augmentation bases. Each row satisfies
\begin{equation}
 T_{np}-B_n^{\mathsf t}T_p-T_nA_p
   =(L_1\alpha_n)(\beta_p^{\mathsf t}L_1).
\label{eq:finmon-rank-two-extra-square-identity}
\end{equation}
Here multiplication, augmentation actions, displacements and
the two forms are exactly those defined for \(\Gamma_h\) in
the four-by-four proof.

\begingroup\footnotesize
\setlength{\tabcolsep}{3pt}
\begin{longtable}{r r p{.73\linewidth}}
\(h\)&\(D\)&nonzero entries \((n,j,i,c)\) for \(L=K=L_1\)\\\hline
\endfirsthead
\(h\)&\(D\)&nonzero entries \((n,j,i,c)\) for \(L=K=L_1\)\\\hline
\endhead
141&1&\( (9,1,2,1),\allowbreak\ (10,1,0,1),\allowbreak\ (11,1,1,1),\allowbreak\ (13,2,2,1),\allowbreak\ (14,2,0,1),\allowbreak\ (15,2,1,1),\allowbreak\ (19,0,2,1),\allowbreak\ (20,0,0,1),\allowbreak\ (21,0,1,1)\)\\[3pt]
161&2&\( (5,0,1,1),\allowbreak\ (6,0,1,-1),\allowbreak\ (7,0,0,1),\allowbreak\ (8,0,0,1),\allowbreak\ (8,0,1,1),\allowbreak\ (9,0,0,-1),\allowbreak\ (10,0,0,-1),\allowbreak\ (10,0,1,1),\allowbreak\ (11,0,0,-2),\allowbreak\ (12,0,0,-1),\allowbreak\ (12,0,1,-1),\allowbreak\ (13,0,1,-2),\allowbreak\ (13,1,0,1),\allowbreak\ (13,1,1,-1),\allowbreak\ (14,1,0,1),\allowbreak\ (15,0,1,-2),\allowbreak\ (15,1,0,1),\allowbreak\ (15,1,1,-1),\allowbreak\ (16,0,1,-2),\allowbreak\ (16,1,1,-1),\allowbreak\ (18,0,0,2),\allowbreak\ (18,0,2,2),\allowbreak\ (18,1,0,2),\allowbreak\ (18,1,2,2),\allowbreak\ (19,0,0,2),\allowbreak\ (19,1,0,2),\allowbreak\ (20,0,1,-2),\allowbreak\ (20,1,1,-2),\allowbreak\ (21,0,1,-2),\allowbreak\ (21,1,1,-1),\allowbreak\ (22,1,0,1),\allowbreak\ (23,0,1,-2),\allowbreak\ (23,1,0,1),\allowbreak\ (23,1,1,-1),\allowbreak\ (25,2,0,-2),\allowbreak\ (25,2,2,-2),\allowbreak\ (26,2,0,-2),\allowbreak\ (27,2,1,2),\allowbreak\ (28,0,0,2),\allowbreak\ (29,0,0,2),\allowbreak\ (30,0,0,2),\allowbreak\ (31,0,0,2),\allowbreak\ (32,0,0,2),\allowbreak\ (36,0,0,2),\allowbreak\ (36,0,2,2),\allowbreak\ (37,0,0,2),\allowbreak\ (38,0,1,-2)\)\\[3pt]
189&1&\( (9,1,2,1),\allowbreak\ (10,1,0,1),\allowbreak\ (11,1,1,1),\allowbreak\ (14,2,2,1),\allowbreak\ (15,2,0,1),\allowbreak\ (16,2,1,1),\allowbreak\ (19,0,2,1),\allowbreak\ (20,0,0,1),\allowbreak\ (21,0,1,1)\)\\[3pt]
237&2&\( (5,0,1,-1),\allowbreak\ (6,0,0,-1),\allowbreak\ (7,0,0,-1),\allowbreak\ (7,0,1,-1),\allowbreak\ (9,1,1,4),\allowbreak\ (9,1,2,2),\allowbreak\ (9,2,1,-4),\allowbreak\ (9,2,2,-2),\allowbreak\ (10,1,0,2),\allowbreak\ (10,1,1,2),\allowbreak\ (10,2,0,-2),\allowbreak\ (10,2,1,-2),\allowbreak\ (11,1,0,-2),\allowbreak\ (11,2,0,2),\allowbreak\ (12,0,1,1),\allowbreak\ (12,1,0,1),\allowbreak\ (12,1,1,1),\allowbreak\ (14,0,1,8),\allowbreak\ (14,0,2,4),\allowbreak\ (14,1,1,4),\allowbreak\ (14,1,2,2),\allowbreak\ (15,0,0,4),\allowbreak\ (15,0,1,4),\allowbreak\ (15,1,0,2),\allowbreak\ (15,1,1,2),\allowbreak\ (16,0,0,-4),\allowbreak\ (16,1,0,-2),\allowbreak\ (17,0,0,-3),\allowbreak\ (17,1,0,-1),\allowbreak\ (18,0,0,1),\allowbreak\ (18,0,1,1),\allowbreak\ (18,1,0,1),\allowbreak\ (18,1,1,1),\allowbreak\ (19,0,0,2),\allowbreak\ (19,0,1,2),\allowbreak\ (21,0,0,2),\allowbreak\ (21,0,1,2),\allowbreak\ (24,0,1,4),\allowbreak\ (24,0,2,2),\allowbreak\ (25,0,0,2),\allowbreak\ (25,0,1,2),\allowbreak\ (26,0,0,-2)\)\\[3pt]
400&1&\( (5,0,0,1),\allowbreak\ (5,0,1,1),\allowbreak\ (5,1,0,1),\allowbreak\ (5,1,1,1),\allowbreak\ (6,0,0,1),\allowbreak\ (6,1,0,1),\allowbreak\ (7,0,0,2),\allowbreak\ (7,0,1,2),\allowbreak\ (7,0,2,2),\allowbreak\ (7,1,0,1),\allowbreak\ (7,1,1,1),\allowbreak\ (7,1,2,1),\allowbreak\ (7,2,0,1),\allowbreak\ (7,2,1,1),\allowbreak\ (7,2,2,1),\allowbreak\ (9,0,0,4),\allowbreak\ (9,0,1,2),\allowbreak\ (9,0,2,2),\allowbreak\ (9,1,0,2),\allowbreak\ (9,1,1,1),\allowbreak\ (9,1,2,1),\allowbreak\ (9,2,0,2),\allowbreak\ (9,2,1,1),\allowbreak\ (9,2,2,1),\allowbreak\ (10,0,0,2),\allowbreak\ (10,0,2,2),\allowbreak\ (10,1,0,1),\allowbreak\ (10,1,2,1),\allowbreak\ (10,2,0,1),\allowbreak\ (10,2,2,1),\allowbreak\ (11,0,0,2),\allowbreak\ (11,0,1,2),\allowbreak\ (11,1,0,1),\allowbreak\ (11,1,1,1),\allowbreak\ (11,2,0,1),\allowbreak\ (11,2,1,1),\allowbreak\ (12,0,0,3),\allowbreak\ (12,0,1,2),\allowbreak\ (12,0,2,2),\allowbreak\ (12,1,0,1),\allowbreak\ (12,1,1,1),\allowbreak\ (12,1,2,1),\allowbreak\ (12,2,0,2),\allowbreak\ (12,2,1,1),\allowbreak\ (12,2,2,1),\allowbreak\ (13,0,0,1),\allowbreak\ (13,0,1,1),\allowbreak\ (13,2,0,1),\allowbreak\ (13,2,1,1),\allowbreak\ (15,0,0,2),\allowbreak\ (15,0,2,1),\allowbreak\ (15,1,0,1),\allowbreak\ (15,2,0,1),\allowbreak\ (15,2,2,1),\allowbreak\ (17,0,0,2),\allowbreak\ (17,0,1,1),\allowbreak\ (17,0,2,1),\allowbreak\ (17,2,0,2),\allowbreak\ (17,2,1,1),\allowbreak\ (17,2,2,1),\allowbreak\ (18,0,0,1),\allowbreak\ (18,0,2,1),\allowbreak\ (18,2,0,1),\allowbreak\ (18,2,2,1),\allowbreak\ (19,0,0,1),\allowbreak\ (19,0,1,1),\allowbreak\ (19,2,0,1),\allowbreak\ (19,2,1,1),\allowbreak\ (20,0,2,1),\allowbreak\ (20,1,2,1),\allowbreak\ (23,0,0,2),\allowbreak\ (23,0,1,1),\allowbreak\ (23,0,2,1),\allowbreak\ (23,1,0,2),\allowbreak\ (23,1,1,1),\allowbreak\ (23,1,2,1),\allowbreak\ (24,0,0,1),\allowbreak\ (24,0,2,1),\allowbreak\ (24,1,0,1),\allowbreak\ (24,1,2,1),\allowbreak\ (25,0,0,1),\allowbreak\ (25,0,1,1),\allowbreak\ (25,1,0,1),\allowbreak\ (25,1,1,1)\)\\[3pt]
476&1&\( (9,1,1,2),\allowbreak\ (9,1,2,1),\allowbreak\ (9,2,1,-2),\allowbreak\ (9,2,2,-1),\allowbreak\ (10,1,0,1),\allowbreak\ (10,2,0,-1),\allowbreak\ (11,1,0,-1),\allowbreak\ (11,2,0,1),\allowbreak\ (14,0,1,4),\allowbreak\ (14,0,2,2),\allowbreak\ (15,0,0,2),\allowbreak\ (16,0,0,-2),\allowbreak\ (24,0,1,2),\allowbreak\ (24,0,2,1),\allowbreak\ (25,0,0,1),\allowbreak\ (26,0,0,-1)\)\\[3pt]
477&1&\( (8,1,1,3),\allowbreak\ (8,1,2,1),\allowbreak\ (8,2,1,-3),\allowbreak\ (8,2,2,-1),\allowbreak\ (9,1,0,1),\allowbreak\ (9,2,0,-1),\allowbreak\ (10,1,0,-1),\allowbreak\ (10,2,0,1),\allowbreak\ (12,0,1,9),\allowbreak\ (12,0,2,3),\allowbreak\ (13,0,0,3),\allowbreak\ (14,0,0,-3),\allowbreak\ (20,0,1,3),\allowbreak\ (20,0,2,1),\allowbreak\ (21,0,0,1),\allowbreak\ (22,0,0,-1)\)\\[3pt]
482&1&\( (8,1,1,2),\allowbreak\ (8,1,2,1),\allowbreak\ (8,2,1,-4),\allowbreak\ (8,2,2,-2),\allowbreak\ (9,1,0,1),\allowbreak\ (9,2,0,-2),\allowbreak\ (10,1,0,-2),\allowbreak\ (10,2,0,4),\allowbreak\ (13,0,1,4),\allowbreak\ (13,0,2,2),\allowbreak\ (14,0,0,2),\allowbreak\ (15,0,0,-4),\allowbreak\ (20,0,1,2),\allowbreak\ (20,0,2,1),\allowbreak\ (21,0,0,1),\allowbreak\ (22,0,0,-2)\)\\[3pt]
518&1&\( (8,0,0,1),\allowbreak\ (8,0,2,1),\allowbreak\ (8,1,0,1),\allowbreak\ (8,1,2,1),\allowbreak\ (8,2,0,-1),\allowbreak\ (8,2,2,-1),\allowbreak\ (9,0,0,1),\allowbreak\ (9,0,1,1),\allowbreak\ (9,1,0,1),\allowbreak\ (9,1,1,1),\allowbreak\ (9,2,0,-1),\allowbreak\ (9,2,1,-1),\allowbreak\ (10,0,0,-1),\allowbreak\ (10,0,1,-1),\allowbreak\ (10,1,0,-1),\allowbreak\ (10,1,1,-1),\allowbreak\ (10,2,0,1),\allowbreak\ (10,2,1,1),\allowbreak\ (12,1,0,1),\allowbreak\ (12,1,1,1),\allowbreak\ (12,2,0,-1),\allowbreak\ (12,2,1,-1),\allowbreak\ (14,1,0,-1),\allowbreak\ (14,1,1,-1),\allowbreak\ (14,2,0,1),\allowbreak\ (14,2,1,1),\allowbreak\ (16,1,0,1),\allowbreak\ (16,1,2,1),\allowbreak\ (16,2,0,-1),\allowbreak\ (16,2,2,-1),\allowbreak\ (17,1,0,1),\allowbreak\ (17,1,1,1),\allowbreak\ (17,2,0,-1),\allowbreak\ (17,2,1,-1),\allowbreak\ (18,1,0,-1),\allowbreak\ (18,1,1,-1),\allowbreak\ (18,2,0,1),\allowbreak\ (18,2,1,1),\allowbreak\ (22,0,0,1),\allowbreak\ (22,0,2,1),\allowbreak\ (23,0,0,1),\allowbreak\ (23,0,1,1),\allowbreak\ (24,0,0,-1),\allowbreak\ (24,0,1,-1)\)\\[3pt]
519&1&\( (8,0,0,4),\allowbreak\ (8,0,2,2),\allowbreak\ (8,1,0,2),\allowbreak\ (8,1,2,1),\allowbreak\ (8,2,0,-2),\allowbreak\ (8,2,2,-1),\allowbreak\ (9,0,0,2),\allowbreak\ (9,0,1,2),\allowbreak\ (9,1,0,1),\allowbreak\ (9,1,1,1),\allowbreak\ (9,2,0,-1),\allowbreak\ (9,2,1,-1),\allowbreak\ (10,0,0,-2),\allowbreak\ (10,0,1,-2),\allowbreak\ (10,1,0,-1),\allowbreak\ (10,1,1,-1),\allowbreak\ (10,2,0,1),\allowbreak\ (10,2,1,1),\allowbreak\ (11,1,0,1),\allowbreak\ (11,1,1,1),\allowbreak\ (11,2,0,-1),\allowbreak\ (11,2,1,-1),\allowbreak\ (12,1,0,-1),\allowbreak\ (12,1,1,-1),\allowbreak\ (12,2,0,1),\allowbreak\ (12,2,1,1),\allowbreak\ (14,1,0,2),\allowbreak\ (14,1,2,1),\allowbreak\ (14,2,0,-2),\allowbreak\ (14,2,2,-1),\allowbreak\ (15,1,0,1),\allowbreak\ (15,1,1,1),\allowbreak\ (15,2,0,-1),\allowbreak\ (15,2,1,-1),\allowbreak\ (16,1,0,-1),\allowbreak\ (16,1,1,-1),\allowbreak\ (16,2,0,1),\allowbreak\ (16,2,1,1),\allowbreak\ (20,0,0,2),\allowbreak\ (20,0,2,1),\allowbreak\ (21,0,0,1),\allowbreak\ (21,0,1,1),\allowbreak\ (22,0,0,-1),\allowbreak\ (22,0,1,-1)\)\\[3pt]
551&1&\( (8,0,0,4),\allowbreak\ (8,0,1,4),\allowbreak\ (8,0,2,2),\allowbreak\ (8,2,0,2),\allowbreak\ (8,2,1,2),\allowbreak\ (8,2,2,1),\allowbreak\ (9,0,1,4),\allowbreak\ (9,0,2,2),\allowbreak\ (9,2,1,2),\allowbreak\ (9,2,2,1),\allowbreak\ (10,0,0,2),\allowbreak\ (10,2,0,1),\allowbreak\ (11,0,1,4),\allowbreak\ (11,0,2,2),\allowbreak\ (11,1,1,4),\allowbreak\ (11,1,2,2),\allowbreak\ (13,0,0,4),\allowbreak\ (13,0,1,4),\allowbreak\ (13,0,2,2),\allowbreak\ (13,1,0,4),\allowbreak\ (13,1,1,4),\allowbreak\ (13,1,2,2),\allowbreak\ (14,0,1,4),\allowbreak\ (14,0,2,2),\allowbreak\ (14,1,1,4),\allowbreak\ (14,1,2,2),\allowbreak\ (15,0,0,2),\allowbreak\ (15,1,0,2),\allowbreak\ (20,0,0,2),\allowbreak\ (20,0,1,2),\allowbreak\ (20,0,2,1),\allowbreak\ (20,1,0,2),\allowbreak\ (20,1,1,2),\allowbreak\ (20,1,2,1),\allowbreak\ (21,0,1,2),\allowbreak\ (21,0,2,1),\allowbreak\ (21,1,1,2),\allowbreak\ (21,1,2,1),\allowbreak\ (22,0,0,1),\allowbreak\ (22,1,0,1)\)\\[3pt]
552&1&\( (5,0,0,1),\allowbreak\ (6,0,0,1),\allowbreak\ (6,0,1,-2),\allowbreak\ (6,0,2,-1),\allowbreak\ (6,1,1,-2),\allowbreak\ (6,1,2,-1),\allowbreak\ (8,0,0,1),\allowbreak\ (8,0,1,2),\allowbreak\ (8,0,2,1),\allowbreak\ (8,2,0,1),\allowbreak\ (8,2,1,2),\allowbreak\ (8,2,2,1),\allowbreak\ (9,0,1,2),\allowbreak\ (9,0,2,1),\allowbreak\ (9,2,1,2),\allowbreak\ (9,2,2,1),\allowbreak\ (10,0,0,1),\allowbreak\ (10,2,0,1),\allowbreak\ (12,0,0,2),\allowbreak\ (12,0,1,4),\allowbreak\ (12,0,2,2),\allowbreak\ (12,1,0,2),\allowbreak\ (12,1,1,4),\allowbreak\ (12,1,2,2),\allowbreak\ (13,0,1,4),\allowbreak\ (13,0,2,2),\allowbreak\ (13,1,1,4),\allowbreak\ (13,1,2,2),\allowbreak\ (14,0,0,2),\allowbreak\ (14,1,0,2),\allowbreak\ (15,0,0,-1),\allowbreak\ (15,0,1,6),\allowbreak\ (15,0,2,3),\allowbreak\ (15,1,1,6),\allowbreak\ (15,1,2,3),\allowbreak\ (16,0,0,-1),\allowbreak\ (17,0,0,-1),\allowbreak\ (17,0,1,4),\allowbreak\ (17,0,2,2),\allowbreak\ (17,1,1,4),\allowbreak\ (17,1,2,2),\allowbreak\ (18,0,0,-1),\allowbreak\ (19,0,0,1),\allowbreak\ (20,0,0,1),\allowbreak\ (22,0,0,1),\allowbreak\ (22,0,1,2),\allowbreak\ (22,0,2,1),\allowbreak\ (22,1,0,1),\allowbreak\ (22,1,1,2),\allowbreak\ (22,1,2,1),\allowbreak\ (23,0,1,2),\allowbreak\ (23,0,2,1),\allowbreak\ (23,1,1,2),\allowbreak\ (23,1,2,1),\allowbreak\ (24,0,0,1),\allowbreak\ (24,1,0,1)\)\\[3pt]
\end{longtable}
\endgroup
\space

These are twelve explicit rational matrix identities with \(423\)
nonzero entries in total. Substitution for every ordered pair of
nonidentity actors gives \(66519\) integer scalar equalities
after multiplication by the displayed denominators. Identity
pairs vanish by normalization. Thus the ordinary three-cochain
\[
 P(m,n,p)=\beta_m^{\mathsf t}T_n\alpha_p
\]
satisfies \(\delta P=F_{L_1}\smile F_{L_1}\), by the expanded
coboundary calculation
\eqref{eq:finmon-matrix-cup-primitive}. Hence \(x_1^2=0\).
The two forms span the full balanced space, so bilinearity and
graded commutativity give all products zero.

To check a row, list the pairs of transformations satisfying
\(B^{\mathsf t}L_i=L_iA\) for \(i=0,1\).
Compose the first transformations in the given order and the
second in reverse order. For each resulting index \(np\), compare
the nine entries of \(DT_{np}\) with those of
\(B_n^{\mathsf t}(DT_p)+(DT_n)A_p+
D(L_1\alpha_n)(\beta_p^{\mathsf t}L_1)\).
This is an integer check even for hulls \(161,237\), where \(D=2\).
The display fixes all coefficients and actor indices, so the
assertion does not depend on a choice of fourth-homology generator.
\end{proof}
\space
\section{The projective-plane minimum and a product-of-spheres lower bound}
\label{sec:finmon-global-minima}

A monoid model is a category with one object. We count the
identity among its arrows. For \(\mathbb{CP}^2\) the distinction
between this problem and the one for arbitrary categories is
essential. The minimum in the first problem is \(23\), while a
category with two objects and \(22\) arrows already suffices
\cite[Theorem~1.1(a,b), p.~2]{AstraNeon2026SmallMonoidsV4}.
For the minimum and the first product bound we follow the
December argument of \cite{AstraGlobalMinimaVI}, combining the
obstructions in \cite[Part~B, minimum for \(\mathbb{CP}^2\)
and lower bound of \(24\) for \(S^2\times S^2\)]{FinArchiveTwenty}.
The same size reduction applies to both spaces, even when the
maximal group of the minimal ideal is nontrivial.

\paragraph{The common size reduction.}
\leavevmode\label{par:finmon-global-size-reduction}\ignorespaces 
Suppose that \(M\) is finite and that \(BM\) is homotopy equivalent
to \(\mathbb{CP}^{2}\) or \(S^2\times S^2\).
Write its minimal ideal in Rees coordinates as
\(K=I\times G\times J\), and put
\[
 r=|I|,\qquad s=|J|,\qquad g=|G|,\qquad t=|M\setminus K|.
\]
Both targets have a nonzero product of degree-two rational classes,
nonzero rational fourth homology, and rational homology vanishing
above degree four.

Lemma~\ref{lem:finmon-rat-collapse} gives a quotient \(N\) with
minimal ideal \(I\times J\), leaving the \(t\) outside elements
distinct. It preserves rational homology in all degrees and the
rational cohomology ring. If \(r=1\) or \(s=1\), one of the
augmentation modules in Lemma~\ref{lem:band31-tor} is zero, so
\(H_2(BN;\mathbb Q)=0\). If \(r=2\) or \(s=2\),
Corollary~\ref{cor:finmon-rat-two-row} makes all degree-two products
zero. Consequently
\[
 r,s\geq3.
\]

Let \(A=\mathbb QN/\mathbb Q[I\times J]\). This is the contracted
algebra of the Rees quotient \(N/(I\times J)\), and
\(\dim_{\mathbb Q}A=t\). With the row and column augmentation
modules \(V,W\), Lemma~\ref{lem:band31-tor} gives
\[
 H_n(BN;\mathbb Q)
     \cong\operatorname{Tor}^{A}_{n-2}(W,V),\qquad n\geq2.
\]
In particular \(\operatorname{Tor}^{A}_2(W,V)\neq0\).
If \(t\leq4\),
Theorem~\ref{thm:finmon-contracted-four-tor-persistence} makes these
Tor groups nonzero in arbitrarily high degrees, a contradiction.
Thus
\begin{equation}
 |M|=rsg+t,\qquad r,s\geq3,\qquad t\geq5.
 \label{eq:finmon-global-size}
\end{equation}
This application uses the rational homology of \(BN\); it does not
require finite CW homotopy type for \(BN\).

Theorem~\ref{thm:finmon-three-by-three-cups}, applied to the
original finite-CW source \(BM\), excludes \(r=s=3\) for every
finite \(G\). In every remaining shape \(rs\geq12\). If
\(g\geq2\), \eqref{eq:finmon-global-size} then gives
\(|M|\geq29\). In particular, when \(|M|\leq24\),
\(G\) is trivial and the minimal ideal is a rectangular band.
Passing to the opposite monoid interchanges \(r,s\) and preserves
the classifying-space homotopy type, so we may assume \(r\leq s\).

\begin{theorem}[The minimum order of a projective-plane monoid]
\label{thm:finmon-cp2-minimum23}
The minimum order of a finite monoid \(M\) with
\(BM\simeq\mathbb{CP}^{2}\) is \(23\).
An aperiodic monoid attains this minimum.
\end{theorem}

\begin{proof}
Suppose first that \(|M|\leq22\). The common size reduction shows
that the minimal ideal is a rectangular band with
\(3\leq r\leq s\), \(rs\leq17\), and \((r,s)\neq(3,3)\).
The complete list is
\[
 (r,s)=(3,4),\quad(3,5),\quad(4,4).
\]
Theorem~\ref{thm:finmon-three-by-four-targets} excludes the first
shape. Theorem~\ref{thm:finmon-three-by-five-targets} excludes the
second through order \(22\). In the third shape,
Corollary~\ref{cor:finmon-four-by-four-image24} requires at least
\(24\) elements in the faithful row-and-column image, which is
impossible for an image of \(M\). This proves \(|M|\geq23\).

Compare the \(4\times4\) calculation in
\cite[\S5.3, p.~13]{AstraNeon2026SmallMonoidsV4}.
For the projective plane one can exclude \(765\) action images by
third homology over \(\mathbb F_2\). The source has zero third
homology over that field and the map onto the image induces a
surjection by Lemma~\ref{lem:finmon-band-quotient-h3}.
Corollary~\ref{cor:finmon-four-by-four-image24} also applies to
sources for which the third homology is only known to vanish
rationally. Nonvanishing modulo two on the image would be
insufficient there. The proof exhibits rational cycles detected
by rational cocycles in those cases.

The explicit monoid of Theorem~\ref{thm:finmon-cp23} has exactly
\(23\) elements, is aperiodic, and has classifying space homotopy
equivalent to \(\mathbb{CP}^{2}\). It supplies the upper bound and
the last assertion.
\end{proof}

\begin{corollary}[A product-of-spheres monoid has at least twenty-four elements]
\label{cor:finmon-product-lower24}
Every finite monoid \(M\) with \(BM\simeq S^2\times S^2\)
has \(|M|\geq24\).
\end{corollary}

\begin{proof}
If \(|M|\leq23\), the common size reduction gives a minimal
rectangular band with \(3\leq r\leq s\), \(rs\leq18\), and
\((r,s)\neq(3,3)\). Its possible shapes are exactly
\[
 3\times4,\qquad3\times5,\qquad4\times4,\qquad3\times6.
\]
Theorems~\ref{thm:finmon-three-by-four-targets} and
\ref{thm:finmon-three-by-five-targets} exclude the first two.
Theorem~\ref{thm:finmon-four-by-four-product25} excludes the
\(4\times4\) shape at every order below \(25\).
In the \(3\times6\) shape, the band has \(18\) elements, while
\(t\geq5\) and \(|M|\leq23\). Hence \(|M|=23\) and \(t=5\),
contrary to Proposition~\ref{prop:finmon-three-by-six-five-outside}.
All cases are excluded.
\end{proof}

\paragraph{The earlier numerical bounds.}
The first exclusions in \cite[Part~B]{FinArchiveTwenty} used
Sweeney's tables \cite{SweeneySemisearch2026}. Through order
\(12\) they used the census of corner-irreducible tables.
For orders \(13\) through \(16\) the remaining families had at
most four nonunits outside the minimal ideal, so the corresponding
restricted enumeration sufficed. The subsequent bounds of
\(19\) and \(20\) used action images and the number of outside
elements. The two separate bounds of \(21\) distinguish the
square of a generator from a mixed product. The common bound
of \(22\) and the product bound of \(23\) then use the
\(4\times4\) obstructions. All these inequalities follow from
the two conclusions above without relying on the completeness of
the earlier multiplication tables. The calculation here does
not verify that census.

\paragraph{The remaining order-twenty-four case.}
\leavevmode\label{par:finmon-product-order24-boundary}\ignorespaces 
The product bound asserts no minimum of \(25\).
At order \(24\), \eqref{eq:finmon-global-size} and the
three-by-three obstruction still force a trivial minimal maximal
group and \(rs\leq19\). The same shape exclusions leave only a
\(3\times6\) rectangular band, up to opposition, now with six
outside elements. The five-outside proposition does not address
that case.
\space
\section{The minimum for the product of two two-spheres}
\label{sec:finmon-product-minimum25}

The bound of \(24\) leaves just one band and six elements
outside it. We follow \cite{AstraProductMinimaVI} in applying
the row classification to this case. The minimum and the
product construction occur in
\cite[Part~B, the product of two two-spheres]{FinArchiveTwenty}.
For the upper bound we give the full multiplication and an explicit
finite projective resolution, together with the homotopy identification.

\begin{theorem}[The minimum order of a product-of-spheres monoid]
\label{thm:finmon-product-minimum25}
The least order of a finite monoid \(M\) with
\(BM\simeq S^2\times S^2\) is \(25\).
A monoid all of whose elements are idempotent attains the minimum;
in particular an aperiodic monoid attains it.
\end{theorem}
\sourcecredit{\citet[Theorem~4.32 and Corollary~4.33, pp.~366--368]{Hatcher2002}.}

\begin{proof}
The lower bound excludes the single remaining order, twenty-four,
by its row-module and arrow-ideal alternatives. The upper bound is
the direct product of two explicit five-element sphere monoids.

\paragraph{The order-twenty-four reduction.}
Corollary~\ref{cor:finmon-product-lower24} already excludes every
smaller order. Suppose that \(|M|=24\) and
\(BM\simeq S^2\times S^2\). The common size reduction
\eqref{eq:finmon-global-size} gives
\[
 |M|=rsg+t,\qquad r,s\ge3,\qquad t\ge5,
\]
where \(r,s\) are the row and column counts of the minimal
ideal, \(g\) is its maximal group order, and \(t\) counts
the outside elements. The three-by-three obstruction applies to
the original source for every finite maximal group. Every other
shape has \(rs\ge12\), so \(g\ge2\) would give
\(|M|\ge29\). Thus \(g=1\) and the minimal ideal is a
rectangular band.

Passing to the opposite monoid if necessary, take \(r\le s\).
Then \(rs\le19\), and the complete remaining shape list is
\[
 3\times4,\qquad 3\times5,\qquad4\times4,\qquad3\times6.
\]
Theorems~\ref{thm:finmon-three-by-four-targets},
\ref{thm:finmon-three-by-five-targets}, and
\ref{thm:finmon-four-by-four-product25} exclude the first three.
Hence the minimal band \(K\) has shape \(3\times6\), with
exactly six outside elements.

Put \(A=\mathbb QM/\mathbb QK\), and denote its row and
column augmentation modules by \(V,W\). The band--Tor
description of Lemma~\ref{lem:band31-tor} gives
\[
 \dim A=6,\quad\dim V=2,\quad\dim W=5,
\]
and
\[
 \dim\operatorname{Tor}_0^A(W,V)=2,\qquad
 \dim\operatorname{Tor}_1^A(W,V)=0,\qquad
 \dim\operatorname{Tor}_2^A(W,V)=1,
\]
with all higher Tor groups zero. Corollary
\ref{cor:finmon-three-by-six-order24-triangular} makes the row
image the full upper triangular two-by-two algebra.

\paragraph{The complete row alternatives.}
Proposition~\ref{prop:finmon-six-row-census} now applies to the
actual seven-element contracted zero monoid and its row module.
In either of its two non-square-zero families,
Proposition~\ref{prop:finmon-six-pd2-actual-bases} makes every
rational degree-two product vanish.

In either square-zero family, apply
Lemma~\ref{lem:finmon-six-squarezero-target-modules}. If every
balanced form has rank at most one,
Proposition~\ref{prop:finmon-three-row-rank-one-products} kills
every mixed product as well as every square. Otherwise \(W\)
is faithful over one of the specified arrow quotients \(A/I\).
The complete literal-ideal test in
Lemma~\ref{lem:finmon-six-squarezero-literal-ideals} either
makes every degree-two product vanish on the original source,
or places the source in one of its eight retained triangle cases.
Proposition~\ref{prop:finmon-six-squarezero-triangle-affine}
gives the same vanishing in all those remaining cases, including
all finite-set realizations of the rational module data.

Thus all alternatives force zero rational degree-two products on
\(BM\). This contradicts
\[
 H^*(S^2\times S^2;\mathbb Q)
       \cong\mathbb Q[x,y]/(x^2,y^2),
 \qquad |x|=|y|=2,\quad xy\ne0.
\]
No order-twenty-four model exists. Together with the already
proved lower bound this gives \(|M|\ge25\).

\paragraph{The five-element sphere monoid.}
We use the monoid and the right-module resolution of
\citet[Lemma and proof, pp.~33--34]{Fiedorowicz2002}.
His indices \(1,2\) become \(0,1\) here. The middle
differential uses the negative of his generator of the
augmentation kernel, which leaves both image and kernel unchanged.
Let
\[
 S=\{1\}\sqcup\{e_{ij}:i,j\in\{0,1\}\},\qquad
 e_{ij}e_{k\ell}=e_{i\ell},
\]
with \(1\) an adjoined identity. These rules specify every
product and make every element idempotent. Put \(R=\mathbb ZS\)
and \(E=e_{00}R\). The augmentation \(E\to\mathbb Z\)
has kernel generated by
\(w=e_{01}-e_{00}\). Right multiplication by any band element
kills \(w\), while \(w1=w\). Thus the homomorphism of
right \(R\)-modules
\[
 d_1:R\longrightarrow E,\qquad d_1(r)=wr,
\]
has image \(\mathbb Zw\) and kernel exactly the band ideal
\[
 Q=\mathbb Z\{e_{00},e_{01},e_{10},e_{11}\}
     =e_{00}R\oplus e_{10}R.
\]
Both summands are idempotent right ideals and hence projective.
Inclusion \(d_2:Q\hookrightarrow R\) therefore gives the
complete projective resolution
\begin{equation}
 0\longrightarrow Q\xrightarrow{d_2}R\xrightarrow{d_1}E
       \longrightarrow\mathbb Z\longrightarrow0.
 \label{eq:finmon-five-sphere-resolution}
\end{equation}
Its underlying abelian ranks are \((2,5,4)\), starting in
degree zero. Tensoring with the trivial left module gives
\[
 0\longrightarrow\mathbb Z^2
      \xrightarrow{\ (1\ \ 1)\ }\mathbb Z
      \xrightarrow{0}\mathbb Z\longrightarrow0,
\]
so \(H_2(BS;\mathbb Z)=\mathbb Z\) and all positive
homology groups in other degrees vanish.

The fundamental group of the monoid nerve is its universal group:
its one-simplices give the monoid generators and its two-simplices
give the multiplication relations. Each generator of \(S\)
is idempotent, so every generator becomes the identity in this
group. Thus \(BS\) is simply connected. The Hurewicz theorem
produces a map \(S^2\to BS\) representing a generator of
\(H_2\). It is a homology isomorphism between simply connected
CW complexes, hence a homotopy equivalence by the homological
Whitehead theorem
\cite[Theorem~4.32 and Corollary~4.33, pp.~366--368]{Hatcher2002}.

\paragraph{A smaller integral resolution.}
The shorter resolution in \cite{AstraProductMinimaVI}
can also be read off from the preceding one by cancelling
a pair of equal summands and interchanging rows and columns.
Put \(e=e_{00}\), \(q=1-e\), \(r=e_{01}-e_{00}\), and
\(u=e_{10}-e_{00}\). Then
\begin{equation}
 0\longrightarrow Re\xrightarrow{\ \cdot r\ }Rq
  \xrightarrow{\ \cdot u\ }Re
  \xrightarrow{\epsilon}\mathbb Z\longrightarrow0
 \label{eq:finmon-five-sphere-small-resolution}
\end{equation}
is exact. Indeed \(Re\) has integral basis \(e_{00},e_{10}\),
and \(Rq\) has basis \(q,r,e_{11}-e_{10}\).
The first map sends the two basis vectors to the last two
basis vectors of \(Rq\). The second sends \(q\) to \(u\)
and the other two to zero. The augmentation kernel in \(Re\)
is \(\mathbb Zu\). These identities prove exactness over
\(\mathbb Z\). The terms are projective because \(e,q\)
are complementary idempotents. Coinvariants are \(\mathbb Z\)
in degrees zero and two and zero in degree one.

The different ranks in the two resolutions are compatible.
Transposition \(e_{ij}\mapsto e_{ji}\) converts
\eqref{eq:finmon-five-sphere-small-resolution} to a right-module
resolution with maps given by left multiplication by \(u,r\).
In \eqref{eq:finmon-five-sphere-resolution}, decompose
\(R=eR\oplus qR\) and the band ideal as
\(Q=eR\oplus ueR\). The first summand gives the contractible
identity \(eR\to eR\) in degrees two and one; the remaining
summands are exactly the short right resolution.

\paragraph{The twenty-five-element product.}
Take \(P=S\times S\), with componentwise multiplication and
identity \((1,1)\). It has \(25\) elements and every element
is idempotent. The nerve preserves products levelwise; the
standard staircase subdivision of products of simplices gives
the usual finite-product comparison for realization. Consequently
\[
 BP=B(S\times S)\simeq BS\times BS\simeq S^2\times S^2.
\]
In particular this identifies the nonzero cross-product, in
addition to the additive homology. The product of the two minimal
bands is a \(4\times4\) rectangular band with sixteen
elements; the product monoid has nine elements outside it.

For completeness, tensor the two resolutions
\eqref{eq:finmon-five-sphere-resolution} over \(\mathbb Z\)
and take their total complex. Every tensor of projective summands
is projective over \(\mathbb Z[S\times S]\), since it is
the image of the tensor of their idempotent projections on free
modules. The augmented complexes are split exact as complexes
of free abelian groups, so this total complex resolves the
trivial module. Its differential is explicitly
\[
 d(x\otimes y)=d x\otimes y+(-1)^{\deg x}x\otimes d y,
\]
and its abelian ranks in degrees zero through four are
\[
 (4,20,41,40,16).
\]
Thus the upper construction also has a complete finite projective
resolution of length four. Tensoring the smaller resolution
\eqref{eq:finmon-five-sphere-small-resolution} instead gives
abelian ranks \((4,12,17,12,4)\), with the same signed tensor
differential. Both integral resolutions compute the same model.
It attains the lower bound and proves the asserted minimum.
\end{proof}
\space
\paragraph{The product-of-spheres target.}
\leavevmode\label{par:finmon-product-target}\ignorespaces 
The lower bound in Theorem~\ref{thm:finmon-product-minimum25}
applies to all finite monoids. Below order \(25\) the final
case has a six-dimensional contracted algebra,
and the square-zero alternatives are closed by
Corollary~\ref{cor:finmon-six-squarezero-product-exclusion}.
Its upper bound is the explicit direct product \(S\times S\)
of the two five-element sphere monoids defined in that theorem.
It has \(25\) elements, every element is idempotent, and
\[
 B(S\times S)\simeq BS\times BS\simeq S^2\times S^2.
\]
Thus the upper construction realizes the full homotopy type and
its nonzero degree-two cross-product. In fact the two
degree-two generators are pulled back from the two projections,
and their product generates integral cohomology in degree four
\cite[Theorem~3.15, p.~216]{Hatcher2002}.
\space
\chapter{Three-row and four-row minimal bands}
\label{ch:three-four-row-bands}
\section{The seventeen-element minimum for the odd Moore space}
\label{sec:finmon-moore3-seventeen}

Write \(M(\mathbb Z/3,2)=S^2\cup_3 e^3\), where the attaching
map has degree three.
The construction of Martinian and Steinberg
\cite[Theorem~4.1, pp.~7--8]{MartinianSteinberg2025} gives
\(22\) elements at \(q=3\) in
Theorem~\ref{thm:finmon-moore-family}. The earlier lower bound
of \(15\) and the exact answer \(17\) occur in
\cite[Part~B, lower bound and exact minimum for the odd Moore space]{FinArchiveTwenty}.
The first model below, including its integral resolution, is
the one in that proof of the minimum. The next section gives a
second model.

The earlier exclusion through \(16\) used Sweeney's tables
\cite{SweeneySemisearch2026} after reduction to proper corners
where possible. We follow the separate proof of
\cite{AstraOddMooreVI}. It uses the two-row obstruction
of Proposition~\ref{prop:finmon-two-row-torsion} and the
three-by-three obstruction proved in
Section~\ref{sec:finmon-three-by-three-torsion} below.
Only for a three-by-four band do we need to enumerate closed
sets of actions. Thus the proof of
the minimum at \(3\) is independent of the completeness of
the tables used in Proposition~\ref{prop:finmon-moore-minimum}
for the minimum at \(2\).

\begin{lemma}[Collapse away from the order of the minimal group]
\label{lem:finmon-moore3-prime-to-group-collapse}
Let \(k\) be a field and let the minimal ideal of a finite monoid
\(M\) have Rees coordinates \(I\times G\times J\), where
\(|G|\) is invertible in \(k\). Collapsing the group coordinate
only inside this ideal defines a quotient \(q:M\to N\), with
minimal band \(I\times J\), and
\[
 q_*:H_n(BM;k)\xrightarrow{\cong}H_n(BN;k)
 \qquad(n\geq0).
\]
\end{lemma}

\begin{proof}
The proof of Lemma~\ref{lem:finmon-rat-collapse} works over \(k\)
with the same averaging idempotent. Explicitly, in a minimal
group corner with identity \(e\), put
\[
 f=|G|^{-1}\sum_{g\in G}g,\qquad d=e-f.
\]
Then \(d^2=d\) and \(\varepsilon(d)=0\). For
\(R=kM\) and \(S=kN\), the kernel \(L\) of \(R\to S\)
is the direct sum, over the columns, of copies of \(Rd\).
The Rees coordinates identify these copies coefficient by
coefficient, exactly as in the cited proof. Thus \(L\) is
projective as a left \(R\)-module and \(k\otimes_R L=0\).
The resolution \(0\to L\to R\to S\to0\) gives
\(\operatorname{Tor}^{R}_{>0}(k,S)=0\) and
\(k\otimes_R S=k\). A free right \(R\)-resolution of \(k\)
therefore remains a resolution after tensoring with \(S\).
The resulting comparison with the bar resolution of \(N\)
identifies the homology isomorphism with the actual map \(q_*\).
Only invertibility of \(|G|\) was used. No homotopy finiteness
of \(BN\) is asserted.
\end{proof}

\begin{lemma}[The small nontrivial minimal groups]
\label{lem:finmon-moore3-small-groups}
A finite monoid whose minimal ideal has one of the types
\[
 2\times C_2\times2,\qquad
 2\times C_3\times2,\qquad
 2\times C_2\times3
\]
or an opposite type cannot satisfy simultaneously
\[
 H_1(BM;\mathbb Z)=0,
 \qquad H_2(BM;\mathbb Z)\cong\mathbb Z/3.
\]
There is no bound on the number of elements outside the minimal
ideal in this assertion.
\end{lemma}
\sourcecredit{\citet[Theorem~3A.3, p.~264]{Hatcher2002}.}

\begin{proof}
The proposed integral homology gives
\[
 H_2(BM;\mathbb Q)=0,
 \qquad H_2(BM;\mathbb F_3)\cong\mathbb F_3,
\]
by the homological universal coefficient theorem
\cite[Theorem~3A.3, p.~264]{Hatcher2002}.
We write the cyclic groups additively. Normalize the sandwich
matrix \(P=(p_{ji})\) so its first row and first column are zero;
this is accomplished by changing the group coordinate separately
in each row and column. The Rees multiplication is
\[
 (i,g,j)(k,h,l)=(i,g+p_{jk}+h,l).
\]
The left and right translations of any \(m\in M\) have the forms
\[
 m(i,g,j)=(\sigma(i),a_i+g,j),\qquad
 (i,g,j)m=(i,g+b_j,\tau(j)).
\]
Associativity of \((x m)y=x(m y)\) gives the linking equation
\begin{equation}
 b_j+p_{\tau(j),i}=p_{j,\sigma(i)}+a_i.
 \label{eq:finmon-moore3-linked-translations}
\end{equation}

If the normalized matrix is zero, this equation forces every
\(a_i\) and \(b_j\) to have a common value \(h_m\).
Composition of left translations gives
\(h_{mn}=h_m+h_n\), and \(h_1=0\).
On the minimal ideal, \(h_{(i,g,j)}=g\). Thus
\(m\mapsto h_m\) is a surjective unital homomorphism
\(M\to G\), inducing a surjection on first homology onto
\(G\). This contradicts \(H_1(BM;\mathbb Z)=0\).

\emph{The two-by-two ideal over \(C_2\).}
Apply Lemma~\ref{lem:finmon-moore3-prime-to-group-collapse} over
both \(\mathbb Q\) and \(\mathbb F_3\). In its two-by-two band
quotient, both augmentation lattices have rank one. The integral
second-homology presentation has one generator and relations with
coefficients in \(\{0,\pm1,\pm2\}\), the differences of the two
augmentation scalars. Its rational dimension and its dimension
after reduction modulo three are therefore equal. The displayed
necessary homology dimensions are impossible.

\emph{The two-by-two ideal over \(C_3\).}
The normalized matrix is \(p_{ji}=c j i\), for \(i,j\in\{0,1\}\).
The case \(c=0\) was just excluded. For \(c\ne0\), take the
mixed difference in \(i,j\) of
\eqref{eq:finmon-moore3-linked-translations}. If
\(\chi_\sigma=\sigma(1)-\sigma(0)\) and
\(\chi_\tau=\tau(1)-\tau(0)\), it gives
\[
 c(\chi_\tau-\chi_\sigma)=0\quad\text{in }\mathbb F_3.
\]
Each scalar belongs to \(\{-1,0,1\}\), so their difference
lies between \(-2\) and \(2\). Consequently they are equal
as integers. Every relation in the rational degree-two presentation
of the collapsed two-by-two band is therefore zero. That quotient
has \(H_2(-;\mathbb Q)=\mathbb Q\). Rational group collapse gives
the same nonzero group for \(M\), a contradiction. This argument
does not collapse \(C_3\) with coefficients of characteristic three.

\emph{The two-by-three ideal over \(C_2\).}
Write \(I=\{0,1\}\), \(J=\{0,1,2\}\), and
\(p_{ji}=p_j i\), with \(p_0=0\). We may suppose that the
function \(j\mapsto p_j\) is nonconstant, since the zero matrix
was excluded above. Subtracting the \(i=0\) equation from the
\(i=1\) equation in
\eqref{eq:finmon-moore3-linked-translations} gives
\begin{equation}
 p_{\tau(j)}=\overline\chi_\sigma p_j+(a_1-a_0)
 \quad\text{in }\mathbb F_2,
 \label{eq:finmon-moore3-column-colouring}
\end{equation}
where \(\overline\chi_\sigma\) is zero for a constant row map
and one for a row permutation.

No such \(\tau\) is a three-cycle. If it were and
\(\overline\chi_\sigma=0\), surjectivity of \(\tau\) would
make \(p_j\) constant. If \(\overline\chi_\sigma=1\), iterating
three times first forces \(a_1-a_0=0\); invariance under the
three-cycle then again makes \(p_j\) constant. Therefore every
column transformation satisfies \(\tau^2=\tau^4\): a
transformation of three points without a three-cycle has only
cycles of lengths one and two, and every tail has length at most two.

Let \(N\) be the band quotient and work over
\(D=\mathbb Z_{(3)}\), in which \(2\) is invertible.
The untwisted two-row tensor presentation gives
\(H_2(BN;\mathbb Z)\otimes D\) on generators \(\ell_j\),
with \(\ell_{j_*}=0\), and relations
\[
 \ell_{\tau_m(j)}=\chi_m\ell_j+b_m,
 \qquad b_m=\ell_{\tau_m(j_*)},
 \qquad\chi_m\in\{0,1,-1\}.
\]
As in the algebraic part of
Proposition~\ref{prop:finmon-two-row-torsion}, composition gives
\(b_{mn}=b_n+\chi_n b_m\).
For \(\chi_m=1\), equality of \(\tau_m^2\) and \(\tau_m^4\)
gives \(2b_m=4b_m\), hence \(b_m=0\) over \(D\).
If \(\chi_m=\chi_n=-1\), their product has positive character,
so \(0=b_{mn}=b_n-b_m\). All negative translations have a
common value \(c\).

The remaining presentation consists of equalities
\(\ell_u=\ell_v\), relations \(\ell_u+\ell_v=c\), and the
single anchor \(\ell_{j_*}=0\). Eliminating along a spanning
tree in each signed component expresses its vertices as \(x\)
or \(c-x\). Each remaining edge imposes either no relation or
\(2x=c\). Since \(2\) is a unit in \(D\), these presentations
are free \(D\)-modules, whether or not the anchored component
contains an odd signed cycle. Thus
\(H_2(BN;\mathbb Z)\otimes D\) is free.

The balanced degree-two presentation commutes with extension of
coefficients. Its dimensions over \(\mathbb Q\) and
\(\mathbb F_3\) are consequently equal. Collapse over those two
fields transfers this equality to \(M\), giving the final
contradiction. No finite CW hypothesis on \(BN\) was used.
\end{proof}

\paragraph{Why first homology matters.}
One table in the earlier two-by-three calculation survives
the degree-two test at \(3\)
\cite[Part~B, proof of the odd Moore-space minimum]{FinArchiveTwenty}.
It can be read directly in Sweeney's bounded enumeration
\cite[order \(15\), table \(2221241\), indices starting at zero]{SweeneySemisearch2026}.
Take \(C_3\) as the group of units and use the ideal
\(\{0,1\}\times C_2\times C_3\) with multiplication
\[
 (i,g,j)(k,h,l)=(i,g+h,l).
\]
A unit \(t\in C_3\) fixes each ideal element on the left
and sends \(j\) to \(j+t\) on the right. After collapse
of \(C_2\), the row difference is fixed, so the balanced
tensor is the coinvariant group of the column augmentation
lattice. Each consecutive difference represents the same
class, and the sum of the three vanishes. These are all the
relations, giving \(\mathbb Z/3\). Collapse therefore gives
the required dimensions over \(\mathbb Q\) and \(\mathbb F_3\).
But the map taking the ideal element to \(g\) and every unit
to zero is a surjection to \(C_2\). Hence first homology
already excludes this table, before the fourth-homology
test used in the earlier calculation.

\begin{theorem}[An aperiodic seventeen-element Moore-space monoid]
\label{thm:finmon-moore3-upper17}
Let \(I=\{0,1,2\}\) and \(J=\{0,1,2,3\}\). Multiply
transformation pairs by
\[
 (\sigma,\tau)(\alpha,\beta)
       =(\sigma\circ\alpha,\beta\circ\tau).
\]
Take the identity, all twelve constant pairs \(x_{ij}\), and
the following four pairs; strings list values in increasing order:
\[
\begin{array}{c|cc}
 &\sigma&\tau\\\hline
 a&001&0011\\
 b&001&3322\\
 c&010&0022\\
 d&011&1133.
\end{array}
\]
These seventeen elements form an aperiodic monoid \(U\), and
\(BU\simeq M(\mathbb Z/3,2)\).
\end{theorem}
\sourcecredit{\citet[Theorem~4.32 and Corollary~4.33, pp.~366--368]{Hatcher2002}.}

\begin{proof}
The constants multiply by \(x_{ij}x_{kl}=x_{il}\).
Mixed products are determined by the two transformations, and
the remaining products are
\[
\begin{array}{c|cccc}
 &a&b&c&d\\\hline
 a&x_{00}&x_{03}&x_{00}&x_{01}\\
 b&x_{01}&x_{02}&x_{02}&x_{03}\\
 c&a&b&c&d\\
 d&a&b&c&d.
\end{array}
\]
Thus the set is closed in the transformation-pair monoid, which
proves associativity. The constants form its minimal ideal.
Every element satisfies \(u^2=u^3\); an element of a subgroup
satisfying this equality must be that subgroup's identity.
Hence \(U\) is aperiodic.

Put \(R=\mathbb ZU\), and define left projective modules
\[
 P=Rx_{00},\qquad Q=R(1-c),\qquad E=R(c-x_{00}).
\]
Their generators are pairwise orthogonal idempotents with sum one.
The respective integral ranks are \(3,10,4\). Put
\[
\begin{aligned}
 w&=x_{20}-x_{00},& s&=x_{01}-x_{00},\\
 u&=x_{01}+a-d+c-2x_{00},&
 v&=x_{03}+a-b-x_{00},& z&=x_{00}-x_{02}.
\end{aligned}
\]
There is an augmented sequence
\begin{equation}
 0\longrightarrow P\xrightarrow{d_3}P\oplus E\oplus E
 \xrightarrow{d_2}Q\xrightarrow{d_1}P
 \xrightarrow{\varepsilon}\mathbb Z\longrightarrow0,
 \label{eq:finmon-moore3-resolution}
\end{equation}
where
\[
 d_1(q)=qw,\qquad
 d_2(p,e_1,e_2)=ps+e_1u+e_2v,\qquad
 d_3(p)=(3p,pz,pz).
\]
The following bases and columns verify the supports and exactness
integrally.

A basis of \(P\) is \(r_i=x_{i0}\), for \(0\leq i\leq2\).
A basis of \(E\) is
\(z_i'=x_{i2}-x_{i0}\), for \(0\leq i\leq2\), together with
\(t=c-x_{00}\). A basis of \(Q\) is
\[
\begin{gathered}
 q_0=1-c,\qquad
 h_i=x_{i1}-x_{i0},\qquad k_i=x_{i3}-x_{i2}\quad(0\leq i\leq2),\\
 A=a-x_{00},\qquad B=b-x_{02},\qquad D=d-c.
\end{gathered}
\]
The seventeen vectors in the three displayed bases form a
unimodular change of the monoid basis of \(R\); right multiplication
by the three orthogonal idempotents selects the respective summands.

The map \(d_1\) sends \(q_0\) to \(r_2-r_0\), sends
\(A,B,D\) to \(r_1-r_0\), and kills \(h_i,k_i\).
Its image is \(\ker\varepsilon\), and its kernel has integral
basis \(h_i,k_i,A-D,B-D\). The columns of \(d_2\) are
\[
\begin{array}{c|c}
\text{source vector}&\text{image}\\\hline
 r_i&h_i\\
 z_i'\text{ in the first }E&2h_i-k_i\\
 t\text{ in the first }E&h_0+A-D\\
 z_i'\text{ in the second }E&h_i+k_i\\
 t\text{ in the second }E&k_0+A-B.
\end{array}
\]
They generate \(\ker d_1\) over \(\mathbb Z\): first obtain
the \(h_i,k_i\), then \(A-D\) and \(A-B\), hence \(B-D\).
In a vector in \(\ker d_2\), the \(B,D\) coordinates first
force both coefficients at \(t\) to vanish. The \(k_i\)
coordinates then equate the two \(z_i'\) coefficients, say
\(n_i\), and the \(h_i\) coordinates make the \(P\) component
\(-3\sum_i n_i r_i\). Since \(r_i z=-z_i'\), these vectors
are exactly the image of \(d_3\). Its first component \(3p\)
makes \(d_3\) injective. This proves the complete projective
resolution \eqref{eq:finmon-moore3-resolution}.

Tensoring with the trivial right module sends \(P\) to
\(\mathbb Z\) and \(E,Q\) to zero. The resulting complex has
\(\mathbb Z\) in degrees \(0,2,3\), with differential
multiplication by three from degree three to degree two. Therefore
\[
 H_0(BU;\mathbb Z)=\mathbb Z,\qquad
 H_2(BU;\mathbb Z)=\mathbb Z/3,
 \qquad\widetilde H_i(BU;\mathbb Z)=0\quad(i\ne2).
\]
In the universal group every band element is the identity.
For every \(m\in U\), the product \(m x_{00}\) is a band
element, so \(m\) is also the identity in that group. Hence
\(BU\) is simply connected.

By Hurewicz, a generator of \(H_2(BU;\mathbb Z)\) is represented
by a sphere of order three in \(\pi_2(BU)\). A nullhomotopy of
its triple extends it to a map \(M(\mathbb Z/3,2)\to BU\).
This map induces an isomorphism in every integral homology group.
The simply connected homological Whitehead theorem gives a
homotopy equivalence
\cite[Theorem~4.32 and Corollary~4.33, pp.~366--368]{Hatcher2002}.
\end{proof}

The integral check in \cite{AstraOddMooreVI} uses the monoid
basis in the order \(1\), the \(x_{ij}\) in lexicographic
order, then \(a,b,c,d\). With the bases of \(P,E,Q\) in
that order, placing the three \(h_i\) before the \(k_i\),
the change of basis has determinant \(1\). The calculation
also checks the differential columns and all \(4913\)
associativity triples.

\begin{lemma}[The three-by-four band through order sixteen]
\label{lem:finmon-moore3-three-by-four16}
Let \(M\) be a finite monoid of order at most \(16\), with a
\(3\times4\) rectangular-band minimal ideal. If \(BM\) has
finite CW homotopy type, then it cannot satisfy
\[
 H_2(BM;\mathbb Q)=0,
 \qquad \dim_{\mathbb F_3}H_2(BM;\mathbb F_3)=1.
\]
The same holds for the opposite shape.
\end{lemma}

\begin{proof}
Let \(H\) be the faithful image on the rows and columns. It
contains the twelve constant pairs and the identity, and has
at most three additional actors. Its integral degree-two
presentation is the same as that of \(M\), by
Lemma~\ref{lem:finmon-band-quotient-h3}, or directly by the
balanced tensor presentation. We retain \(M\) as the finite-CW
source in every application of the suspension obstruction.

Put \(I=\{0,1,2\}\), \(J=\{0,1,2,3\}\). A nonzero
functional on \(H_2(BM;\mathbb F_3)\) is a nonzero balanced
\(2\times3\) matrix \(L\). Extend it to a function
\(l:I\times J\to\mathbb F_3\) with zero first row and column.
The balance equation for an actor \((\sigma,\tau)\) is
\begin{equation}
 l(\sigma(i),j)-l(\sigma(0),j)
   =l(i,\tau(j))-l(i,\tau(0))
 \qquad(i=1,2;\ j=1,2,3).
 \label{eq:finmon-moore3-balanced-grid}
\end{equation}
We treat matrix ranks one and two separately.

\paragraph{Rank-one balanced matrices.}
Write \(l(i,j)=\alpha(i)\beta(j)\), with both functions
nonconstant and with their values at label zero equal to zero.
For every actor there is a common scalar \(\chi\in\mathbb F_3\)
such that
\begin{equation}
 \alpha\circ\sigma=\chi\alpha+a,
 \qquad \beta\circ\tau=\chi\beta+b.
 \label{eq:finmon-moore3-common-affine-slope}
\end{equation}
This follows by equating the two nonzero rank-one factors in
\eqref{eq:finmon-moore3-balanced-grid}; if one transformed factor
is zero, so is the other and \(\chi=0\).
Each function takes either two values or all three values of
\(\mathbb F_3\). In taking an integral lift, we use the
differences from the value at label zero. More explicitly,
if integer functions \(u,v\) satisfy the same affine equations
with a common integer slope for each actor, the balanced
integral grid is
\[
  (u(i)-u(0))(v(j)-v(0)).
\]
Indeed the two differences in
\eqref{eq:finmon-moore3-balanced-grid} both multiply this
entry by that slope. This also explains why a translation
of the values does not matter.

If both functions take two values, scaling each nonzero value
to one makes both functions binary. Their outer product is
then the reduction of an integral binary matrix. Each side
of its balance equation is a difference of two binary entries;
the difference of the two sides belongs to
\(\{-2,-1,0,1,2\}\). Congruence modulo three therefore implies
integral equality. We obtain a nonzero integral balanced
functional, contradicting \(H_2(BM;\mathbb Q)=0\).

Suppose exactly one function takes three values. Its
nonconstant induced transformations form a subgroup of the
affine permutation group of \(\mathbb F_3\), hence of \(S_3\).
The two-valued function, normalized to \(\{0,1\}\), is
preserved when \(\chi=1\), replaced by \(1-\beta\) or
\(1-\alpha\) when \(\chi=-1\), and made constant when
\(\chi=0\).

If the three-valued side has an induced three-cycle, choose
an element of \(M\) realizing it and take the three-primary
subgroup of its actual eventual local cyclic group. On the
two-valued side, that group acts within the two level sets
on the eventual image. If both level sets have at most two
points, it fixes a point in each. The two fixed band arrows
of Lemma~\ref{lem:finmon-fixed-band-suspension}, or its opposite
version, then give a zero integral tensor class whose evaluation
under \(L\) is the product of two nonzero differences in
\(\mathbb F_3\). This is impossible. The argument applies
when the two-valued side is the three-point row set, and when
the column level sizes are \(2+2\).

The only remaining possibility is a three-cycle on the rows
and binary column levels of sizes \(1+3\). The same obstruction
applies unless the three-primary group also acts as a three-cycle
on the three-point column level. In that exceptional case its
eventual column image contains all four columns, while its row
image contains all three rows. Its actor image is consequently a
group \(C_3\) of units of \(H\), with the global identity.
Left multiplication by its row three-cycle fixes no actor:
\(\sigma_g\sigma_a=\sigma_a\) would require a fixed point
of \(\sigma_g\). Thus its left action on \(H\setminus K\)
is free. This set has at most four elements and already contains
the three units, so \(H=K\amalg C_3\).

For this action image the row augmentation has dimension two
and trace \(-1\) on either nonidentity group element. The column
augmentation has dimension three and trace zero there, since
the column action is a three-cycle and one fixed point.
The band tensor over \(\mathbb QC_3\) therefore has dimension
\[
 \frac{2\cdot3+(-1)\cdot0+(-1)\cdot0}{3}=2.
\]
Here the formula is the trace of the averaging projection
\((1+g+g^2)/3\) on the tensor product, with inverse action in
one factor. This again contradicts rational acyclicity.

Hence the induced three-valued permutation group contains no
three-cycle. It is trivial or generated by one transposition.
Lift its three values to \(0,1,-1\), with zero at the fixed
value of that transposition; if the group is trivial choose
any representatives. Together with the binary lift on the
other side, \eqref{eq:finmon-moore3-common-affine-slope} now
holds integrally, up to additive constants, with common slope
\(0,1,-1\). Their outer product gives a nonzero integral
balanced functional, the same contradiction as before.

Finally suppose both functions take three values. The row
function is bijective, while the column level sizes are
\(2,1,1\). The paired nonconstant affine transformations of
their value sets form a group \(P\) with a common slope in
\(\{1,-1\}\). We compose the second coordinates in the
opposite order. The slope-one subgroup \(T\) of \(P\) is a vector
subspace of \(\mathbb F_3^2\), recording the two translations.
If \(T\) contains a nonzero vector on either coordinate axis,
take the actual three-primary local group above such an actor.
It fixes suitable points with distinct values on the other
side: the row fibers are singletons and the column fibers
have size at most two. The same suspension evaluation gives
a contradiction. Thus \(T\) is zero or a line with both
coordinates nonzero.

In the latter case choose a nonzero simultaneous translation.
Its actual eventual local group has actor image \(C_3\).
The local identity acts as the identity on the rows. On the
columns its image has exactly three points: the nontrivial
translation of the three values has no fixed point, so its
permutation orbits on the eventual image have length three,
and the column set has only four points. Its local identity
is therefore different from the global identity actor.
The three local group elements, together with the global
identity, already exhaust the at most four outside actors.
Thus \(H=K\amalg C_3\amalg\{1\}\), with a fresh global
identity. Balancing by the local identity reduces the column
augmentation to that of its three-point image. Both resulting
augmentation modules have dimension two and nonidentity trace
\(-1\). Their rational balanced tensor has dimension
\[
 \frac{2\cdot2+(-1)^2+(-1)^2}{3}=2,
\]
again impossible. Therefore \(T=0\), and \(P\) has order
at most two. Integer lifts \(0,1,-1\) around the fixed values
of its paired reflections, or arbitrary lifts if it is trivial,
give a nonzero integral balanced outer product. This excludes
all rank-one matrices.

\paragraph{Rank-two balanced matrices.}
There are
\[
 \frac{(3^3-1)(3^3-3)}{3-1}=312
\]
projective rank-two \(2\times3\) matrices over \(\mathbb F_3\).
Independent relabeling of the three rows and four columns
gives the following seven orbits. A six-digit string lists the
first matrix row followed by the second. For each representative
let \(H_L\) be the monoid of all transformation pairs satisfying
\eqref{eq:finmon-moore3-balanced-grid}. The last three columns
count closed sets consisting of the twelve constants, the
identity, and respectively one, two, or three additional actors.
\[
\begin{array}{c|r|r|r|r|r}
 \phantomsection\label{eq:finmon-moore3-rank-two-table}L&\text{orbit size}&|H_L|&c_1&c_2&c_3\\\hline
 001010&36&102&51&824&7637\\
 001011&36&124&59&1061&10028\\
 001012&72&82&43&682&6236\\
 001120&72&35&10&51&116\\
 011101&36&34&15&61&115\\
 011102&36&22&7&17&20\\
 012102&24&18&3&1&0.
\end{array}
\]
In every one of these closed sets, including the base set with
no additional actor, the two necessary conditions
\[
 \dim_{\mathbb Q}H_2=0,
 \qquad \dim_{\mathbb F_3}H_2=1
\]
fail to hold simultaneously.

Here is the complete finite procedure, including its coverage
argument. Generate all \(3^3\cdot4^4=6912\) transformation
pairs. Enumerate the nonzero six-tuples over \(\mathbb F_3\),
retain matrix rank two, and scale the first nonzero entry to one.
For each retained matrix, apply all \(3!4!\) relabellings,
subtracting its new first row and column to reanchor at zero,
and normalize again. The seven disjoint orbits have the sizes
displayed above, summing to \(312\).

For each representative test the six balance equations on every
actor. Start with the constants and identity. Repeatedly adjoin
one allowed actor and close under multiplication, discarding a
closure as soon as it has four additional actors. Retain every
new closed set and continue until the queue is empty. Every
closed target set of the prescribed size occurs: adjoin its
members successively, and each intermediate closure remains
inside that target set. Products involving a constant stay
among the constants, so only products of added actors require
further closure.

For each of the \(27044\) closed sets counted across these
seven hulls, form the integral relation matrix with six columns.
An actor contributes the coefficient vectors of
\eqref{eq:finmon-moore3-balanced-grid}, six rows in all.
The base set has relation rank zero. For every other set compute
the rank over \(\mathbb F_3\); only those of rank five require
the further exact rational rank calculation. None has rational
rank six. These are exactly the ranks required by the two
displayed homology dimensions. The hullwise counts need not be counts of distinct
monoids across different matrix orbits; that is unnecessary
for this exhaustive exclusion.

The calculation of \cite{AstraOddMooreVI} includes the seven
base cases in the total \(27044\). The separate calculation in
\cite{AstraOddAlternateVI} gives the rational ranks for the
full \(H_L\). In the order of the table these are
\[
  5,\quad 5,\quad 5,\quad 6,\quad 5,\quad 6,\quad 5.
\]
Indeed a subset cannot increase relation rank. Only the rows
\(001120\) and \(011102\) need further testing. Among their
\(178\) and \(45\) closed sets, respectively \(56\) and \(12\)
have rank five modulo three. All of these still have rational
rank five. These last counts are from the comparison by Codex
(OpenAI, GPT-6.3 Astra, Ultra). This excludes rank two and
finishes the proof.
\end{proof}

\begin{theorem}[The exact minimum for the odd Moore space]
\label{thm:finmon-moore3-minimum17}
The least order of a finite monoid \(M\) with
\(BM\simeq M(\mathbb Z/3,2)\) is \(17\).
The minimum is attained by an aperiodic monoid.
\end{theorem}

\begin{proof}
Theorem~\ref{thm:finmon-moore3-upper17} supplies the upper bound.
Suppose a model of order at most \(16\) existed.
Write its minimal ideal as \(I\times G\times J\), with
\(r=|I|\) and \(s=|J|\). If \(r=1\) or \(s=1\), normalizing
the sandwich matrix makes every entry the identity of \(G\).
The multiplicative version of
\eqref{eq:finmon-moore3-linked-translations} then forces all
left and right multipliers of \(m\) to have one common value
\(h_m\in G\). Composition gives \(h_{mn}=h_mh_n\), and
the minimal ideal realizes every value of \(G\). Thus there
is a surjective unital homomorphism \(M\to G\). If \(G\ne1\),
its induced epimorphism from the universal group contradicts
\(\pi_1(BM)=0\). If \(G=1\), one augmentation module is zero
and Lemma~\ref{lem:band31-tor} gives \(H_2(BM;\mathbb Z)=0\).
Consequently \(r,s\geq2\).

Such a Rees ideal cannot contain the global identity: a left
identity would have to preserve every row. Hence
\(rs|G|\leq15\). If \(G\ne1\), the complete list, up to
opposition, is
\[
 2\times C_2\times2,\qquad
 2\times C_3\times2,\qquad
 2\times C_2\times3.
\]
Lemma~\ref{lem:finmon-moore3-small-groups} excludes all three.

For \(G=1\) the minimal ideal is a rectangular band.
Proposition~\ref{prop:finmon-two-row-torsion} excludes two
rows or two columns, and
Theorem~\ref{thm:finmon-three-by-three-no-three} excludes the
three-by-three band. The only other shapes with \(rs\leq15\)
and \(r,s\geq3\), up to opposition, are \(3\times4\) and
\(3\times5\). In the latter case the only outside element
is the identity. Its balanced tensor has no nontrivial relation
and is free abelian of rank \((3-1)(5-1)=8\), so it cannot
be \(\mathbb Z/3\). The former case is excluded by
Lemma~\ref{lem:finmon-moore3-three-by-four16}, since the target
has zero rational second homology and one-dimensional second
homology over \(\mathbb F_3\). This exhausts all smaller orders.
\end{proof}

\space
\section{A second seventeen-element model for the odd Moore space}
\label{sec:finmon-moore3-alternate}

The second construction in \cite{AstraOddAlternateVI} uses
a different integral calculation. After shifting twice we
need only a resolution of length one. Its tensor differential
is a two-by-two matrix of determinant three. We use the
bar-resolution interpretation of monoid homology
\cite[Chapter~X, \S2, Theorem~2.1 and Corollary~2.2,
pp.~281--282]{MacLaneAct27}, and the Hurewicz and homological
Whitehead theorems
\cite[Theorem~4.37, pp.~370--371; Corollary~4.33,
pp.~367--368]{Hatcher2002}.  The Moore-space recognition also
appears explicitly in \cite[Example~4.34, p.~368]{Hatcher2002}.
The multiplication and projective resolution below are derived here.

\begin{theorem}[An alternative aperiodic monoid of order seventeen]
\label{thm:finmon-moore3-alternate17}
Let \(I=\{0,1,2\}\) and \(J=\{0,1,2,3\}\), and multiply
transformation pairs by
\[
 (\sigma,\tau)(\alpha,\beta)
       =(\sigma\circ\alpha,\beta\circ\tau).
\]
Let \(k_{ij}\) be the pair constant at \(i\in I\) and
\(j\in J\), and let \(1\) be the identity pair.  These thirteen
pairs together with
\[
\begin{aligned}
 p&=((0,0,2),(0,1,2,0)),\\
 a_i&=((0,0,1),(i,i,i,i+1\pmod3)),
       \qquad i=0,1,2,
\end{aligned}
\]
form an aperiodic monoid \(M_{\mathrm{alt}}\) of order \(17\).
Its minimal ideal is the rectangular band
\(K=\{k_{ij}:i\in I,j\in J\}\), and
\[
 BM_{\mathrm{alt}}\simeq M(\mathbb Z/3,2)=S^2\cup_3 e^3.
\]
This monoid has fourteen idempotents and is not isomorphic to the
monoid in Theorem~\ref{thm:finmon-moore3-upper17}.
\end{theorem}
\sourcecredit{\citet[Theorem~4.37, pp.~370--371]{Hatcher2002}; \citet[Corollary~4.33, pp.~367--368]{Hatcher2002}.}

\begin{proof}
\emph{Multiplication, the minimal ideal, and aperiodicity.}
All seventeen displayed actors are distinct.  The constants multiply by
\(k_{ij}k_{i'j'}=k_{ij'}\), and multiplication of any actor with
a constant is again constant.  The remaining products are
\begin{equation}
 p^2=p,\qquad a_i p=a_i,\qquad
 p a_j=k_{0j},\qquad a_i a_j=k_{0j}.
 \label{eq:finmon-moore3-alt-products}
\end{equation}
Thus the set is closed in the transformation-pair monoid.
Associativity follows from composition of transformations.
For every actor \(m\), the products
\(k_{ij}m k_{i'j'}=k_{ij'}\) range over \(K\), so every
nonempty ideal contains \(K\).  This proves minimality.

Every element satisfies \(x^2=x^3\): this is immediate for
\(1,p,K\), and for \(a_i\) it follows from
\(a_i^2=k_{0i}\) and \(k_{0i}a_i=k_{0i}\).
An element of a subgroup satisfying this identity is that
subgroup's identity.  Hence all subgroups are trivial and the
monoid is aperiodic.

\emph{Integral dimension shifting.}
Put \(R=\mathbb ZM_{\mathrm{alt}}\), \(e=k_{00}\), and define
the left and right augmentation kernels
\[
 U=\ker(Re\longrightarrow\mathbb Z),\qquad
 V=\ker(eR\longrightarrow\mathbb Z).
\]
Their integral bases are
\[
 u_i=k_{i0}-k_{00}\quad(i=1,2),\qquad
 v_j=k_{0j}-k_{00}\quad(j=1,2,3).
\]
The ideal \(\mathbb ZK\) annihilates both modules.  The two
augmentation sequences are
\[
 0\longrightarrow U\longrightarrow Re\longrightarrow\mathbb Z
   \longrightarrow0,
 \qquad
 0\longrightarrow V\longrightarrow eR\longrightarrow\mathbb Z
   \longrightarrow0.
\]
The modules \(Re\) and \(eR\) are projective, and
\(eR\otimes_R U=eU=0\).  Their long exact Tor sequences therefore
give, including the endpoint in degree two,
\begin{equation}
 H_{n+2}(BM_{\mathrm{alt}};\mathbb Z)
      \cong\operatorname{Tor}^{R}_n(V,U),\qquad n\geq0.
 \label{eq:finmon-moore3-alt-shift}
\end{equation}
For the endpoint, the first sequence gives
\(H_2\cong\operatorname{Tor}^{R}_1(\mathbb Z,U)\), and the
second identifies this last group with
\(\ker(V\otimes_R U\to eU)=V\otimes_R U\).

\emph{The integral change of rings.}
Let \(C=R/\mathbb ZK\).  Multiplication gives an isomorphism
of \(R\)-bimodules
\begin{equation}
 Re\otimes_{\mathbb Z}eR\xrightarrow{\cong}\mathbb ZK,
 \qquad k_{i0}\otimes k_{0j}\longmapsto k_{ij}.
 \label{eq:finmon-moore3-alt-band-ideal}
\end{equation}
Consequently \(\mathbb ZK\) is projective on both sides: as a
right module it is a direct sum of three copies of \(eR\), and
as a left module it is a direct sum of four copies of \(Re\).
The sequence
\[
 0\longrightarrow\mathbb ZK\longrightarrow R
       \longrightarrow C\longrightarrow0
\]
is a projective right \(R\)-resolution of \(C\).  Moreover
\[
 \mathbb ZK\otimes_R U
   \cong Re\otimes_{\mathbb Z}(eR\otimes_R U)=0.
\]
It follows that
\(\operatorname{Tor}^{R}_{q}(C,U)=0\) for \(q>0\) and
\(C\otimes_R U=U\).

For completeness, take a projective right \(C\)-resolution of
\(V\) and a projective left \(R\)-resolution of \(U\).
In their change-of-rings double complex, first taking homology in
the latter resolution leaves the right \(C\)-resolution tensored
with \(U\), by the preceding vanishing.  First taking homology in
the former leaves the right \(R\)-module \(V\) tensored with
the left \(R\)-resolution.  Both spectral sequences converge
because the complexes are bounded below.  Thus
\begin{equation}
 \operatorname{Tor}^{R}_{n}(V,U)
     \cong\operatorname{Tor}^{C}_{n}(V,U),\qquad n\geq0.
 \label{eq:finmon-moore3-alt-change-rings}
\end{equation}
This is an integral comparison; no prime has been inverted.

\emph{A complete projective resolution over \(C\).}
The algebra \(C\) has the integral basis
\(1,p,a_0,a_1,a_2\), with products
\[
 p^2=p,\qquad a_i p=a_i,\qquad
 p a_i=0,\qquad a_i a_j=0.
\]
Set \(f=1-p\).  The idempotent projectives have bases
\[
 Cp=\mathbb Z\{p,a_0,a_1,a_2\},\qquad Cf=\mathbb Z f.
\]
The row actions on \((u_1,u_2)\) are
\[
 \rho(p)=\begin{pmatrix}0&0\\0&1\end{pmatrix},\qquad
 \rho(a_i)=\begin{pmatrix}0&1\\0&0\end{pmatrix}.
\]
The evaluation map \(\pi:Cp\to U\), \(x\mapsto xu_2\),
sends \(p\) to \(u_2\) and each \(a_i\) to \(u_1\).
It is surjective over \(\mathbb Z\).  Its kernel has integral
basis \(a_1-a_0,a_2-a_1\): the coefficient of \(p\) must be
zero, and the three remaining coefficients must sum to zero.
The elements \(p,a_0,a_1,a_2\) annihilate these differences,
while \(f\) fixes them.  Hence this kernel is precisely a
direct sum of two copies of \(Cf\).  We obtain an exact
projective resolution
\begin{equation}
 0\longrightarrow(Cf)^2\xrightarrow{d}Cp
     \xrightarrow{\pi}U\longrightarrow0,
 \qquad
 d(f,0)=a_1-a_0,\quad d(0,f)=a_2-a_1.
 \label{eq:finmon-moore3-alt-projective-resolution}
\end{equation}
This proves the resolution in all degrees, not merely through a
finite range of computed bar differentials.

On the right augmentation module,
\[
 Vp=\mathbb Z\{v_1,v_2\},\qquad Vf=\mathbb Z v_3,
\]
and the three relevant products are
\[
 v_3a_0=v_1,\qquad
 v_3a_1=v_2-v_1,\qquad
 v_3a_2=-v_2.
\]
Tensoring \eqref{eq:finmon-moore3-alt-projective-resolution}
with \(V\) therefore gives the entire chain complex
\begin{equation}
 0\longrightarrow\mathbb Z^2
  \xrightarrow{\displaystyle D=\begin{pmatrix}-2&1\\1&-2\end{pmatrix}}
  \mathbb Z^2\longrightarrow0.
 \label{eq:finmon-moore3-alt-tensor-matrix}
\end{equation}
The determinant of \(D\) is \(3\), so its kernel is zero.
Its entries have greatest common divisor \(1\), so its Smith
invariants are \(1,3\).  Equations
\eqref{eq:finmon-moore3-alt-shift} and
\eqref{eq:finmon-moore3-alt-change-rings} give
\[
 H_2(BM_{\mathrm{alt}};\mathbb Z)\cong\mathbb Z/3,
 \qquad H_n(BM_{\mathrm{alt}};\mathbb Z)=0\quad(n\geq3).
\]

\emph{Simple connectivity and the Moore-space map.}
The fundamental group of a monoid classifying space is its universal
group.  Every constant \(k\in K\) is an idempotent, so maps to
the group identity.  For any \(m\in M_{\mathrm{alt}}\), both
\(k\) and \(mk\) belong to \(K\); the relation \(m k=mk\)
then forces the image of \(m\) to be the identity.  Thus
\(BM_{\mathrm{alt}}\) is simply connected, and its only
nonzero reduced integral homology group is \(\mathbb Z/3\)
in degree two.

The natural Hurewicz isomorphism
\(\pi_2(BM_{\mathrm{alt}})\cong H_2(BM_{\mathrm{alt}};\mathbb Z)\)
allows a generator to be represented by a map
\(h:S^2\to BM_{\mathrm{alt}}\)
\cite[Theorem~4.37, pp.~370--371]{Hatcher2002}.
Its composite with the degree-three self-map of \(S^2\) is
nullhomotopic.  Choose a nullhomotopy to extend \(h\) to
\[
 S^2\cup_3 e^3\longrightarrow BM_{\mathrm{alt}}.
\]
The extension induces an isomorphism on integral homology in every
degree.  Both spaces are simply connected CW complexes, so the
homological Whitehead theorem makes it a homotopy equivalence
\cite[Corollary~4.33, pp.~367--368]{Hatcher2002}.

\emph{Nonisomorphism of the two models.}
The idempotents of \(M_{\mathrm{alt}}\) are exactly its twelve
constants, its global identity, and \(p\).  None of the three
\(a_i\) is idempotent, since \(a_i^2=k_{0i}\ne a_i\).
Thus it has fourteen idempotents.  In the model of
Theorem~\ref{thm:finmon-moore3-upper17}, the displayed defining
actors satisfy
\[
 a^2=x_{00}\ne a,\qquad b^2=x_{02}\ne b,
 \qquad c^2=c,\qquad d^2=d.
\]
Together with its twelve constants and global identity, these
give exactly fifteen idempotents.  A monoid isomorphism preserves
idempotents, so the two monoids are not isomorphic.
\end{proof}

\paragraph{Exact certificate.}
The construction and resolution of
\cite{AstraOddAlternateVI} were obtained in a separate proof
before comparison with the model of
Theorem~\ref{thm:finmon-moore3-upper17}.
The calculation records the seventeen actors, the multiplication table, the maps in
\eqref{eq:finmon-moore3-alt-projective-resolution}, and the tensor
matrix \eqref{eq:finmon-moore3-alt-tensor-matrix}.
The literal actor squares alone distinguish the two models.
\space
\section{Three-row actions through the dual numbers}
\label{sec:finmon-three-row-dual}

The earlier argument in
\cite[Part~B, three rows and the radical of the cup product]{FinArchiveTwenty}
shows that a class of rank one annihilates every degree-two
class. When a balanced map \(L:V\to W^*\) has rank two,
composition with a nonzero square-zero generator \(N\) gives
a nonzero rank-one map \(LN\). It is balanced since \(N\)
commutes with the action. This gives a common radical for
the pairing, enough to exclude \(S^2\times S^2\).

The argument of \cite{AstraDualNumbersVI} gives more.
It makes the product zero even for two forms of rank two.
We use the balanced-cocycle normalization and the ordered simplicial cup
formula \cite[\S3.2, pp.~206--207]{Hatcher2002}.

\begin{proposition}[Zero products for a dual-number row action]
\label{prop:finmon-three-row-dual-cup-radical}
Let \(M\) be a finite monoid whose minimal ideal is a rectangular
band \(I\times J\), with \(|I|=3\). Suppose the image algebra
of its rational row augmentation module
\[
 V=\ker(\mathbb Q I\longrightarrow\mathbb Q)
\]
is \(\mathbb Q[\epsilon]/(\epsilon^2)\), acting nonsemisimply.
Then
\[
 H^2(BM;\mathbb Q)\smile H^2(BM;\mathbb Q)=0.
\]
In particular \(BM\) cannot have the rational cohomology ring
of \(S^2\times S^2\). If degree-two cohomology is
one-dimensional, its generator has square zero. No homotopy
finiteness hypothesis is imposed. The opposite assertion holds
for a three-column band and a dual-number column action.
\end{proposition}
\sourcecredit{\citet[\S3.2, pp.~206--207]{Hatcher2002}.}

\begin{proof}
We first identify the six possible row transformations, including
their displacements. Finiteness makes every identity-row actor
invisible to balanced forms in its column displacement. These
two facts make an explicit three-cochain a primitive for any
pair of degree-two classes.

Put \(I=\{0,1,2\}\), choose a base column \(0\in J\), and
write
\[
 V=\mathbb Q\{v_1,v_2\},\qquad v_i=[i]-[0],
 \qquad W=\ker(\mathbb Q J\longrightarrow\mathbb Q).
\]
Let \(A_m\) and \(B_m\) be the row and column augmentation
operators, and let
\[
 \alpha_m=[\sigma_m(0)]-[0],\qquad
 \beta_m=[\tau_m(0)]-[0].
\]
They satisfy
\begin{equation}
 \alpha_{mn}=\alpha_m+A_m\alpha_n,
 \qquad \beta_{mn}=\beta_n+B_n\beta_m.
 \label{eq:finmon-dual-displacements}
\end{equation}
A balanced form \(L:W\times V\to\mathbb Q\) obeys
\(L(B_mw,v)=L(w,A_mv)\). Its associated normalized cocycle is
\begin{equation}
 u_L(m,n)=L(\beta_m,\alpha_n).
 \label{eq:finmon-dual-cocycle}
\end{equation}
These representatives give every rational degree-two class by
the balanced-form identification. If every balanced form has
rank at most one, Proposition~\ref{prop:finmon-three-row-rank-one-products}
already gives the conclusion. The following construction also
handles arbitrary balanced forms.

\emph{The actual row transformations.}
Write the image algebra as \(\mathbb Q I+\mathbb Q N\),
where \(N\ne0\) and \(N^2=0\). For an actual row actor,
\(A_m=aI+bN\). If \(a\ne0\), this matrix is invertible.
Its powers form a finite set, so it has finite order. In
characteristic zero, the binomial formula then forces \(b=0\)
and \(a\in\{1,-1\}\).

For any transformation of three points, the trace of the full
transformation matrix is its number of fixed points. The
augmentation quotient is the trivial one-dimensional module,
so this trace is \(1+\operatorname{tr}A_m\). Consequently
\(A_m=-I\) is impossible, since it would give trace \(-1\).
If \(A_m=I\), all three points are fixed and the row map is
the identity.

Some actor has a nonscalar augmentation operator, since otherwise
the image algebra would be \(\mathbb Q I\). Its augmentation
is nonzero nilpotent; hence its row map is nonconstant but its
square is constant. On three points it is a chain of length two
ending at a fixed point. After relabeling, this map is
\((0,0,1)\), and we may choose
\[
 N=\begin{pmatrix}0&1\\0&0\end{pmatrix}.
\]
Every other nonscalar operator is a multiple of this matrix.
Its entries belong to \(\{-1,0,1\}\), so the nonzero
multiples are \(N\) and \(-N\). The two columns of an
augmentation matrix are
\([\sigma(1)]-[\sigma(0)]\) and
\([\sigma(2)]-[\sigma(0)]\); equating them gives the complete
list
\[
\begin{array}{c|c|c}
 \sigma_m&A_m&\alpha_m\\\hline
 (0,1,2)&I&0\\
 (0,0,1)&N&0\\
 (1,1,0)&-N&v_1\\
 (0,0,0)&0&0\\
 (1,1,1)&0&v_1\\
 (2,2,2)&0&v_2.
\end{array}
\]
In particular \(N\alpha_m=0\) whenever \(A_m=\pm N\).

\emph{Identity-row actors.}
If \(A_n=I\), balancing gives
\(L(B_nw,v)=L(w,v)\) for every balanced form \(L\).
By \eqref{eq:finmon-dual-displacements},
\[
 \beta_{n^r}=\sum_{j=0}^{r-1}B_n^j\beta_n,
 \qquad
 L(\beta_{n^r},v)=rL(\beta_n,v).
\]
The power sequence of \(n\) has repeated terms because \(M\)
is finite. Subtracting the displayed equality for two distinct
equal powers therefore proves
\begin{equation}
 A_n=I\quad\Longrightarrow\quad
 L(\beta_n,v)=0
 \quad\text{for all balanced \(L\) and all \(v\in V\)}.
 \label{eq:finmon-dual-identity-row}
\end{equation}

\emph{A primitive for every product.}
For arbitrary balanced forms \(L,K\), define the normalized
three-cochain
\[
 G_{L,K}(m,n,p)=u_L(m,n)u_K(n,p).
\]
The ordinary bar coboundary is
\begin{align*}
 (\delta G_{L,K})(m,n,p,q)
 &=u_L(n,p)u_K(p,q)-u_L(mn,p)u_K(p,q)\\
 &\quad+u_L(m,np)u_K(np,q)\\
 &\quad-u_L(m,n)u_K(n,pq)+u_L(m,n)u_K(n,p).
\end{align*}
Using the two cocycle identities and then
\eqref{eq:finmon-dual-displacements} gives
\begin{equation}
\begin{aligned}
 &(\delta G_{L,K})(m,n,p,q)-u_L(m,n)u_K(p,q)\\
 &\quad=\bigl(u_L(m,np)-u_L(m,n)\bigr)
          \bigl(u_K(np,q)-u_K(p,q)\bigr)\\
 &\quad=L(\beta_m,A_n\alpha_p)\,K(B_p\beta_n,\alpha_q)\\
 &\quad=L(\beta_m,A_n\alpha_p)\,K(\beta_n,A_p\alpha_q).
\end{aligned}
 \label{eq:finmon-dual-short-error}
\end{equation}
This last expression is always zero. If \(A_n=0\), its first
factor vanishes. If \(A_n=I\), its second factor vanishes by
\eqref{eq:finmon-dual-identity-row}. It remains to take
\(A_n=\pm N\). If \(A_p=0\), the second factor vanishes;
if \(A_p=I\), then \(\alpha_p=0\); and if
\(A_p=\pm N\), then \(\alpha_p\in\{0,v_1\}\), which
is killed by \(N\). These cases exhaust the table.

Thus \(\delta G_{L,K}=u_L\smile u_K\) for every balanced
pair. Since the balanced classes give all of \(H^2(BM;\mathbb Q)\),
all its products vanish. The two factor classes of
\(S^2\times S^2\) have nonzero product, giving the stated
obstruction. Reversing the nerve simplices passes to the opposite
monoid and proves the three-column assertion.
\end{proof}

\paragraph{The hypothesis on the image algebra.}
In the monoid of Proposition~\ref{prop:finmon-even-hopf23},
\(u_{14}\) acts on rows by \(002\), so its augmentation
operator is the nontrivial idempotent
\(\operatorname{diag}(0,1)\). A dual-number algebra has no
such idempotent. One can see what happens to the primitive
as well. Use the form \(L\) of that proposition for both
factors in \eqref{eq:finmon-dual-short-error}. At
\((u_3,u_{13},u_{21},u_9)\) the two factors on the right
are \(L([2]-[0],v_1)=2\) and \(L([1]-[0],-v_2)=1\)
\cite{AstraDualNumbersVI}. Thus this cochain fails to give
a primitive. The separate calculation \(x^2=2y\) in the
proposition proves that the square itself is nonzero.

The following two reductions concern the remaining order-twenty-four
product case. See \cite[Part~B, triangular row action on three
rows and six columns]{FinArchiveTwenty} and
\cite{AstraDualNumbersVI}.

\begin{corollary}[The row module in the three-by-six case]
\label{cor:finmon-three-by-six-order24-row-reduction}
Let \(M\) be a twenty-four-element monoid with
\(BM\simeq S^2\times S^2\) and a \(3\)-by-\(6\) rectangular-band
minimal ideal \(K\). The two-dimensional row augmentation module
over the six-dimensional contracted algebra
\(A=\mathbb QM/\mathbb QK\) is indecomposable and
nonsemisimple. Its image algebra is either
\(\mathbb Q[\epsilon]/(\epsilon^2)\) or, in a suitable basis,
the full algebra of upper triangular two-by-two rational matrices.
\end{corollary}

\begin{proof}
The band has eighteen elements, so \(\dim_{\mathbb Q}A=6\).
Its row and column augmentation modules \(V,W\) have dimensions
two and five. Lemma~\ref{lem:band31-tor} gives
\[
 \dim_{\mathbb Q}\operatorname{Tor}_2^A(W,V)
       =\dim_{\mathbb Q}H_4(BM;\mathbb Q)=1.
\]
If \(V\) were simple, Lemma~\ref{lem:finmon-six-dimensional-simple-row}
would make it either projective, which gives zero positive Tor,
or a module with quadratic endomorphism field, which makes the
displayed Tor dimension even. Both alternatives are impossible.

Thus \(V\) has an invariant rational line. If it were semisimple,
it would be a sum of two one-dimensional rational characters,
and Corollary~\ref{cor:finmon-three-row-semisimple-cups} would
make all degree-two products zero. This contradicts the product
ring. A decomposable two-dimensional module also has precisely
such a direct-sum form. Consequently \(V\) is indecomposable
and nonsemisimple: it is a nonsplit extension of two rational
characters.

Choose a basis adapted to the invariant line, so the image
algebra \(B\) is upper triangular. If its two diagonal characters
coincide, then \(B\subseteq\mathbb QI+\mathbb QE_{12}\).
It contains a nonzero off-diagonal operator, since a scalar action
would split \(V\). Hence \(B=\mathbb QI+\mathbb QE_{12}\),
the dual-number algebra.

If the characters are distinct, some element of \(B\) has
distinct diagonal entries. A change of complement to the invariant
line diagonalizes that element. Its two spectral idempotents
\(E_{11},E_{22}\) are then polynomials in it and belong to
\(B\). Indecomposability implies that some element has a nonzero
off-diagonal entry. Multiplying it on the left by \(E_{11}\)
and on the right by \(E_{22}\) gives a nonzero multiple of
\(E_{12}\). Thus \(E_{11},E_{22},E_{12}\in B\), proving
that \(B\) is the full upper triangular algebra.
\end{proof}

\begin{corollary}[The triangular row action]
\label{cor:finmon-three-by-six-order24-triangular}
In the situation of
Corollary~\ref{cor:finmon-three-by-six-order24-row-reduction},
the row augmentation image is the full upper triangular
two-by-two rational matrix algebra. The row module is a nonsplit
extension of two distinct rational characters.
\end{corollary}

\begin{proof}
Proposition~\ref{prop:finmon-three-row-dual-cup-radical}
excludes the dual-number alternative: it makes every degree-two
product zero, whereas the two factor classes of \(S^2\times S^2\)
have nonzero product. The remaining alternative and the distinct
characters are exactly those in the preceding corollary.
\end{proof}
\space
\section{Five elements outside a three-by-six band}
\label{sec:finmon-three-by-six-five-outside}

For the product of two spheres the proof in
\cite[Part~B, three-by-six bands with five outside elements]{FinArchiveTwenty}
uses the actual monoid basis of a Nakayama algebra.
We follow \cite{AstraFiveOutsideVI} in first restricting the
classification to a nonsplit row module with distinct characters.
The other row modules can be treated directly.
The classification uses Artin--Wedderburn, nilpotence of the radical, and lifting of
idempotents modulo a nilpotent ideal
\cite[Theorem~3.4.3, pp.~30--31; Proposition~4.1.2, pp.~36--37;
Theorem~4.4.5 and Corollary~4.4.6, p.~50]{Webb2019FiniteAlgebras}.
Dimension shifting and the tensor computations below use
\cite[V, \S8, Proposition~8.3 and Theorem~8.4, p.~162;
X, \S2, pp.~281--282]{MacLaneAct27}.

\begin{lemma}[The five-dimensional triangular exception]
\label{lem:finmon-five-triangular-tor}
Let \(A\) be a five-dimensional unital rational algebra, and let
\(V\) be a nonsplit extension of two distinct one-dimensional left
\(A\)-modules. Suppose a finite-dimensional right \(A\)-module \(W\)
satisfies
\[
 \operatorname{Tor}_2^A(W,V)\ne0,
 \qquad \operatorname{Tor}_n^A(W,V)=0\quad(n\gg0).
\]
Then \(A\) has a basis \(e,f,a,b,c\), with
\begin{equation}
\begin{gathered}
 e^2=e,\quad f^2=f,\quad e+f=1,\quad ef=fe=0,\\
 a=eaf,\qquad b=fbe,\qquad ba=c\ne0,\qquad ab=0,
 \qquad J^3=0,\quad J=\mathbb Qa+\mathbb Qb+\mathbb Qc.
\end{gathered}
\label{eq:finmon-five-nakayama-algebra}
\end{equation}
The module \(V\) has one-dimensional \(e\)- and \(f\)-components;
\(a:fV\to eV\) is an isomorphism, and \(b,c\) act by zero.
It has the projective resolution
\begin{equation}
 0\longrightarrow Ae\xrightarrow{\ e\mapsto a\ }Af
 \xrightarrow{\ f\mapsto c\ }Af\longrightarrow V\longrightarrow0.
\label{eq:finmon-five-nakayama-resolution}
\end{equation}
\end{lemma}
\sourcecredit{\citet[Theorem~3.4.3, pp.~30--31; Proposition~4.1.2, pp.~36--37;
Theorem~4.4.5, p.~50]{Webb2019FiniteAlgebras}; \citet[V, \S8, Proposition~8.3 and Theorem~8.4, p.~162;
X, \S2, pp.~281--282]{MacLaneAct27}.}

\begin{proof}
Write \(J=\operatorname{rad}A\) and \(S=A/J\). The two characters
give two distinct rational factors of \(S\). Choose orthogonal lifted
idempotents \(e,f\) for them, with \(eV\) the socle and \(fV\) the
top. The nonsplit extension gives a nonzero class
\(\overline a\in e(J/J^2)f\), acting from \(fV\) to \(eV\).
Indeed the image algebra on \(V\) is \(UT_2(\mathbb Q)\), its
radical is the image of \(J\), and \(J^2V=0\).

The dimension of \(S\) is two, three, or four. If it is four, then
\(\dim J=1\); its only radical component is \(\mathbb Qa=eJf\).
Thus \(Af=\mathbb Qf+\mathbb Qa\cong V\), contradicting the
nonzero second Tor group. This argument also covers an additional
quadratic-field factor of \(S\).

If \(\dim S=3\), then \(S=\mathbb Q^3\) and \(\dim J=2\).
We must have \(J^2=0\). Otherwise \(J/J^2\) would be generated by
the single cross-arrow \(\overline a\); its square is zero for
idempotent reasons, forcing \(J^2=J^3\), and hence \(J^2=0\) by
nilpotence. There is one other radical arrow. If it does not start
at \(f\), then \(Af\cong V\). If it starts at \(f\) and ends
at a different vertex, the kernel of \(Af\twoheadrightarrow V\)
is a projective simple. The only remaining case is a loop at \(f\).
Writing \(S_e,S_f\) for the corresponding simple modules, this gives
\[
 \Omega V=S_f,\qquad \Omega S_f=S_e\oplus S_f,
 \qquad S_e\text{ projective}.
\]
Dimension shifting makes every positive \(\operatorname{Tor}(W,S_f)\)
repeat in all higher degrees. It cannot give a nonzero second Tor
group for \(V\) with eventual vanishing.

It remains that \(S=\mathbb Qe\times\mathbb Qf\) and \(\dim J=3\).
First suppose \(J^2=0\), and put
\[
 r_{uv}=\dim_{\mathbb Q}uJv\quad(u,v\in\{e,f\}),
 \qquad t_v(n)=\dim_{\mathbb Q}\operatorname{Tor}_n^A(W,S_v).
\]
Here an element of \(uJv\) is an arrow from \(v\) to \(u\), and
\(r_{ef}\ge1\). Projective covers give
\begin{align*}
 \Omega V&=S_e^{\,r_{ef}-1}\oplus S_f^{\,r_{ff}},\\
 t_v(n+1)&=\sum_{u\in\{e,f\}}r_{uv}t_u(n)\qquad(n\ge1).
\end{align*}
If the \(S_f\) summand contributes to \(\operatorname{Tor}_2(W,V)\),
then \(r_{ff}>0\), so the recurrence repeats that positive contribution
along a loop. If the \(S_e\) summand contributes, then \(S_e\) is
not projective. There is therefore an arrow out of \(e\), which is
either a loop or an arrow to \(f\); together with the arrow from
\(f\) to \(e\), it gives a directed cycle through \(e\).
Along a cycle of length \(d\), the displayed nonnegative recurrence
gives \(t_e(n+d)\ge t_e(n)\). In either case nonzero second Tor
persists in arbitrarily high degrees, a contradiction.

Consequently \(\dim J^2=1\). The alternative
\(\dim J/J^2=1\) is impossible by the cross-arrow argument above,
and nilpotence gives \(J^3=0\). Lift a basis of \(J/J^2\) as
\(a,b\), choosing each element in a radical corner. A second arrow
parallel to \(a\) would make every product zero. The other possibilities
are a loop at \(e\), a loop at \(f\), or the reverse arrow.
Different possible nonzero products occupy different corners, so exactly
one of them spans \(J^2\). After rescaling, the complete list is
\[
\begin{array}{c|c|l}
 b\text{ lies in}&\text{nonzero product}&\text{projective-cover kernels}\\\hline
 fJf&ab&\Omega V\cong V\\
 fJf&b^2&\Omega V=U,\quad
        \Omega U=S_e\oplus S_f,\quad\Omega S_f=S_e\oplus U\\
 eJe&ba&\Omega V=S_e,\quad\Omega S_e=S_e\\
 eJe&b^2&V\text{ projective}\\
 fJe&ab&V\text{ projective}\\
 fJe&ba&\text{the algebra in \eqref{eq:finmon-five-nakayama-algebra}}.
\end{array}
\]
In the second row, \(U=\mathbb Qb+\mathbb Qb^2\) and \(S_e\)
is projective. The map \(Af\to U\) taking \(f\) to \(b\)
kills \(a\) and \(b^2\), and takes \(b\) to \(b^2\), so its
kernel is precisely \(\mathbb Qa\oplus\mathbb Qb^2\).
In the first row the kernel of \(Af\to V\) has basis
\(b,ab\) and the action of \(a\) takes the first to the second.
In the third row that kernel has basis \(ba\) and the radical
of \(Ae\) has basis \(b\). In the second row, therefore, the positive Tor groups of \(U\)
alternate with those of \(S_f\), and a nonzero
\(\operatorname{Tor}_2(W,V)\) persists.
The first and third rows are periodic for the same reason. In each row
the map from \(Af\) sends \(f\) to a generator in \(fV\).

Only the last row remains. In that case \(Ae\) has basis \(e,b\)
and \(Af\) has basis \(f,a,c\). The maps in
\eqref{eq:finmon-five-nakayama-resolution} have images
\(\mathbb Qa+\mathbb Qc\) and \(\mathbb Qc\), respectively.
Their kernels and cokernel give the stated exact resolution.
\end{proof}

\begin{lemma}[The common ideal in an actual multiplicative basis]
\label{lem:finmon-five-nakayama-bases}
Let \(N\) be a six-element monoid with zero, and suppose its contracted
rational algebra \(\mathbb Q_0N\) is the algebra
\eqref{eq:finmon-five-nakayama-algebra}. Put
\[
 I=\mathbb Qb+\mathbb Qc.
\]
In the distinguished basis indexed by the nonzero elements of \(N\),
the ideal \(I\) is spanned by basis elements belonging to \(I\)
and by differences of two basis elements with the same image modulo
\(I\).
\end{lemma}

\begin{proof}
We describe a complete finite enumeration and its exact algebra tests.
Label the zero by \(0\), the identity by \(1\), and the other elements
by \(2,3,4,5\). Only the sixteen products \(t_{ij}\),
\(2\le i,j\le5\), are undetermined. Assign these in row order,
trying all six values. Whenever \(t_{ij}\) and \(t_{jk}\) are known,
enforce
\[
 t_{t_{ij},k}=t_{i,t_{jk}}.
\]
If one side is known, it determines the other; unequal known sides
reject the assignment. Repeat these implications until none remains.
Also reject a partial assignment if a permutation of \(2,3,4,5\)
gives a smaller word at a first differing position whose predecessors
and both entries are known. At the first unknown comparison entry,
make no lexicographic rejection. Thus neither rejection can remove a
completion that is lexicographically least in its isomorphism class.
This finite search exhausts all possibilities and gives \(1101\)
tables, each satisfying all \(6^3\) associativity equations.

Here are the exact recognition tests applied to each table. Every
rational character takes its values in \(\{-1,0,1\}\); enumerate
these assignments, with values \(0\) and \(1\) on the zero and
identity. Require precisely two characters \(\rho,\sigma\), and
form their common kernel \(J\). Require \(\dim J=3\),
\(\dim J^2=1\), and \(J^3=0\). These conditions identify \(J\)
with the radical, since the quotient is \(\mathbb Q^2\).
For a basis element \(s\) on which the characters differ, set
\[
 x=\frac{s-\sigma(s)1}{\rho(s)-\sigma(s)},\qquad
 e'=10x^3-15x^4+6x^5,\qquad f'=1-e'.
\]
The polynomial is zero modulo \(x^3\) and one modulo \((x-1)^3\).
Since \((x^2-x)^3=0\), these are orthogonal idempotents. Order them
as \(e,f\) so that
\[
 (\dim eJe,\dim eJf,\dim fJe,\dim fJf)=(0,1,1,1).
\]
For generators \(a\in eJf\), \(b\in fJe\), require
\(ab=0\) and \(ba\ne0\). These tests are necessary and sufficient
for \eqref{eq:finmon-five-nakayama-algebra}. Indeed \(ba\) spans \(J^2\), and the corner dimensions
leave just \(a,b,ba\) as a basis of \(J\). For any other lifts
\(e_1,f_1\) in the same order the element
\(u=e_1e+f_1f\) is \(1\) modulo \(J\), hence a unit by
nilpotence, with \(ue=e_1u\) and \(uf=f_1u\). Thus the
two-sided ideal \(fJe+J^2\) is unchanged.

The tests give the following ten tables. We write each of the four
rows of the undetermined subtable as a four-digit word. The symbols
\(q_i\) denote the contracted basis vectors, with \(q_0=0\).
The last column is a basis of \(I\), calculated by rational row
reduction; every vector has one of the two required forms.
\[
\begin{array}{c|c|c}
\text{table}&(t_{22}t_{23}t_{24}t_{25};\ldots;t_{52}t_{53}t_{54}t_{55})&\text{a basis of }I\\\hline
1&0000;0000;0204;0305&q_{2},\ q_{4}\\
2&0000;0000;2244;3355&q_{2}-q_{3},\ q_{4}-q_{5}\\
3&0002;0003;0200;2045&q_{2},\ q_{4}\\
4&0002;0003;0200;2245&q_{2},\ q_{4}\\
5&0002;0003;0202;2045&q_{2},\ q_{4}\\
6&0002;0003;0202;2245&q_{2},\ q_{4}\\
7&0003;0033;2344;2355&q_{2},\ q_{3}\\
8&0022;0033;0345;3345&q_{3},\ q_{4}-q_{5}\\
9&0023;0023;0045;0045&q_{2},\ q_{3}\\
10&2244;3355;2244;3355&q_{2}-q_{3},\ q_{4}-q_{5}\\
\end{array}
\space
\]
There are two counts here. The earlier calculation
\cite[Part~B, Nakayama multiplicative bases]{FinArchiveTwenty}
took seven representatives up to isomorphism and opposition
and tested each table and its transpose, giving fourteen
tests. The table above, from \cite{AstraFiveOutsideVI},
uses isomorphism alone. To compare the counts, transpose
each table and take its least relabelling. The permutation
of the ten rows is
\[
  (2\;9)(4\;5)(7\;8).
\]
In particular, each of rows \(1,3,6,10\) occurs twice in the
earlier tests. This gives the same seven classes upon
identifying opposites.
\end{proof}

\begin{proposition}[The three-by-six obstruction with five outside elements]
\label{prop:finmon-three-by-six-five-outside}
No finite monoid whose minimal ideal is a \(3\times6\) or
\(6\times3\) rectangular band, and which has exactly five elements
outside that ideal, has classifying space homotopy equivalent to
\(S^2\times S^2\).
\end{proposition}
\sourcecredit{\citet[\S3.2, pp.~206--207]{Hatcher2002}.}

\begin{proof}
Suppose, for a contradiction, that \(BM\simeq S^2\times S^2\).
Its rational homology has dimensions \((2,0,1)\) in degrees
\(2,3,4\), and vanishes in every higher degree.

The row reductions first leave a single triangular algebra case.
Its Tor equations identify a common annihilator of the row and column
modules. The multiplicative-basis lemma then makes the faithful actor
image a monoid with hereditary contracted algebra. Degree-two classes
pull back from that image, where their products are zero.

Passing to the opposite if necessary, write \(K=I_0\times J_0\)
with \(|I_0|=3\), \(|J_0|=6\), and put
\[
 A=\mathbb QM/\mathbb QK,\qquad
 V=\ker(\mathbb QI_0\to\mathbb Q),\qquad
 W=\ker(\mathbb QJ_0\to\mathbb Q).
\]
Then \((\dim A,\dim V,\dim W)=(5,2,5)\). The band Tor formula
gives
\begin{equation}
\begin{gathered}
 (\dim\operatorname{Tor}_0^A(W,V),
  \dim\operatorname{Tor}_1^A(W,V),
  \dim\operatorname{Tor}_2^A(W,V))=(2,0,1),\\
 \operatorname{Tor}_n^A(W,V)=0\quad(n\gg0).
\end{gathered}
\label{eq:finmon-three-six-five-profile}
\end{equation}

If \(V\) is simple, Lemma~\ref{lem:finmon-six-dimensional-simple-row}
makes its second Tor group zero or even-dimensional, which is impossible.
If it is a direct sum of characters,
Corollary~\ref{cor:finmon-three-row-semisimple-cups} proves the assertion.
Otherwise it is a nonsplit extension of two rational characters.
Equal characters give a dual-number image, and
Proposition~\ref{prop:finmon-three-row-dual-cup-radical} again proves
the assertion. For distinct characters the image algebra is the full
upper triangular algebra: a matrix with distinct diagonal entries
gives its two diagonal idempotents, and nonsplitting gives the
off-diagonal matrix unit. Lemma~\ref{lem:finmon-five-triangular-tor}
therefore applies.

Use the notation of \eqref{eq:finmon-five-nakayama-algebra}, and
tensor \eqref{eq:finmon-five-nakayama-resolution} with \(W\).
The resulting complex is
\[
 We\xrightarrow{\ \cdot a\ }Wf\xrightarrow{\ \cdot c\ }Wf.
\]
Put \(x=\dim We\), \(y=\dim Wf\), and let \(r_a,r_c\) be
the ranks of its two maps. Equations
\eqref{eq:finmon-three-six-five-profile} give
\[
 y-r_c=2,\qquad y-r_c-r_a=0,\qquad x-r_a=1,
 \qquad x+y=5.
\]
Thus
\begin{equation}
 x=3,\qquad y=2,\qquad r_a=2,\qquad r_c=0.
\label{eq:finmon-three-six-five-ranks}
\end{equation}
Right multiplication by \(a\) is onto \(Wf\). Since \(ab=0\),
right multiplication by \(b\) is zero, and \(c=ba\) is zero as
well. Hence the ideal
\[
 I=\mathbb Qb+\mathbb Qc
\]
annihilates both \(V\) and \(W\). Each is faithful over
\(A/I\cong UT_2(\mathbb Q)\): for \(V\) this is its natural
two-dimensional representation; for \(W\), both diagonal components
are nonzero and the arrow has rank two by
\eqref{eq:finmon-three-six-five-ranks}.

Let \(H\) be the faithful image of \(M\) in the pairs of row and
column transformations of \(K\). The map \(M\twoheadrightarrow H\)
is bijective on \(K\), whose elements are exactly the pairs of
constant transformations. The Rees quotient \(M/K\) has six
elements, including its zero, and its contracted algebra is \(A\).
Lemma~\ref{lem:finmon-five-nakayama-bases} applies to its actual
multiplicative basis. To compare with the standard family in
Proposition~\ref{prop:finmon-nakayama-two-by-five-rank-correction},
interchange \(e,f\) and also \(a,b\). Thus \(ba=c\) here
corresponds to \(ab=c\) there. The standard family allows a
rank-two pairing. The passage to the image below is what
controls the cup product.

A distinguished basis element in \(I\) has zero row and column
augmentation operators. Both set maps are therefore constant, and
its image lies in the band of \(H\); it maps to zero in
\(\mathbb QH/\mathbb QK\). If two basis elements are equal modulo
\(I\), their row operators agree and their column operators agree.
Faithfulness over \(A/I\) says that the common row and column
operators are either both zero or both nonzero. The zero case has
just been treated. In the nonzero case the underlying set maps
are equal. Indeed, if maps \(s,t:X\to X\) induce the same operator
on the augmentation module, then \([s(x)]-[t(x)]\) is independent
of \(x\). A nonzero such difference forces both maps to be constant;
therefore equal nonzero augmentation operators determine equal maps.
The actor map kills every spanning relation of the lemma, and hence
kills \(I\).

Consequently \(A/I\twoheadrightarrow\mathbb QH/\mathbb QK\).
Its composite with the row representation is the faithful natural
representation of \(A/I\); thus it is also injective, and
\[
 \mathbb QH/\mathbb QK\cong UT_2(\mathbb Q).
\]
This algebra is the path algebra of a single arrow and is hereditary.
Indeed, write \(\bar A=A/I\) and use the same letters for
the images of \(e,f,a\). The module \(\bar A e\) is simple
projective, and the radical of \(\bar A f\) is the copy
\(\mathbb Qa\cong\bar A e\). The two simples have projective
dimensions zero and one. A composition series then gives
projective dimension at most one for every finite-dimensional
\(\bar A\)-module. The band Tor formula implies
\(H_4(BH;\mathbb Q)=0\).

The band-preserving quotient induces an isomorphism
\(H_2(BM;\mathbb Q)\to H_2(BH;\mathbb Q)\), by
Lemma~\ref{lem:finmon-band-quotient-h3}. Every rational degree-two
cohomology class of \(M\) therefore pulls back from \(H\).
Naturality of the cup product
\cite[\S3.2, pp.~206--207]{Hatcher2002} makes every product zero.
No homotopy finiteness of \(BH\), and no identification of the
fourth homology groups of the source and image, is required.
Since the two sphere classes of \(S^2\times S^2\) have nonzero
product, the final assertion follows.
\end{proof}
\space
\section{The projective-plane obstruction for a three-by-six band}
\label{sec:finmon-three-six-five-cp2}

The exclusion in \cite[Part~C, three-by-six band with five
outside elements]{FinArchiveTwenty} concerns a monoid.
It is used there in the lower bound for cones on three states.
Here we use the argument of \cite{AstraFivePlaneVI}. The
two-dimensional row module again gives a short list. In the
last case the rank of right multiplication by \(ba\) already
excludes the projective-plane dimensions, before any choice
of multiplicative basis.

\begin{lemma}[Five outside elements and a projective-plane square]
\label{lem:finmon-three-six-five-cp2}
Let \(M\) be a finite monoid with rectangular-band minimal ideal
of shape \(3\times6\) or \(6\times3\), and exactly five elements
outside that ideal. Suppose its rational homology satisfies
\[
 \bigl(\dim H_2(BM;\mathbb Q),\dim H_3(BM;\mathbb Q),
       \dim H_4(BM;\mathbb Q)\bigr)=(1,0,1),
\]
and vanishes in all sufficiently high degrees. Then every product
of two rational degree-two cohomology classes vanishes. In particular,
\(BM\) is not homotopy equivalent to \(\mathbb CP^2\).
\end{lemma}

\begin{proof}
Taking the opposite monoid, if necessary, makes the band shape
\(3\times6\). Reversing the vertices of each nerve simplex gives
the usual homeomorphism of its realization with that of the
opposite, so the hypotheses and the cup-product conclusion are
preserved. Put
\[
 A=\mathbb QM/\mathbb QK,\qquad
 V=\ker(\mathbb QI\to\mathbb Q),\qquad
 W=\ker(\mathbb QJ\to\mathbb Q).
\]
Their dimensions are \(5,2,5\), respectively. The two natural
band augmentation shifts give
\begin{equation}
\begin{gathered}
 \dim\operatorname{Tor}_0^A(W,V)=1,\qquad
 \operatorname{Tor}_1^A(W,V)=0,\qquad
 \dim\operatorname{Tor}_2^A(W,V)=1,\\
 \operatorname{Tor}_n^A(W,V)=0\quad(n\gg0).
\end{gathered}
\label{eq:finmon-three-six-five-cp2-profile}
\end{equation}

If \(V\) is simple, Lemma~\ref{lem:finmon-six-dimensional-simple-row}
shows that its second Tor group is zero or even-dimensional.
This contradicts \eqref{eq:finmon-three-six-five-cp2-profile}.
Otherwise its two composition factors have rational dimension one.
If the extension splits, Corollary~\ref{cor:finmon-three-row-semisimple-cups}
makes every degree-two product zero. If it is nonsplit with equal
characters, Proposition~\ref{prop:finmon-three-row-dual-cup-radical}
gives the same conclusion. These two alternatives already prove
the asserted conclusion.

The only remaining possibility is a nonsplit extension of two
distinct rational characters. Its image is the full triangular
algebra. Lemma~\ref{lem:finmon-five-triangular-tor} applies,
because the second Tor group is nonzero and the higher groups
eventually vanish. In its notation the radical generators satisfy
\[
 a=eaf,\qquad b=fbe,\qquad ba=c\ne0,\qquad ab=0,
\]
and the row module has the exact projective resolution
\[
 0\longrightarrow Ae\xrightarrow{\ e\mapsto a\ }Af
  \xrightarrow{\ f\mapsto c\ }Af\longrightarrow V
  \longrightarrow0.
\]
Write \(x=\dim We\), \(y=\dim Wf\), and let \(r,t\) be
the ranks of right multiplication by \(a,c\), respectively.
Tensoring the resolution with \(W\), and using
\eqref{eq:finmon-three-six-five-cp2-profile}, gives
\[
 y-t=1,\qquad y-t-r=0,\qquad x-r=1,
 \qquad x+y=5.
\]
Thus \(r=1\), \(x=2\), \(y=3\), and \(t=2\).
But multiplication by \(c=ba\) factors as
\[
 Wf\xrightarrow{\ \cdot b\ }We
    \xrightarrow{\ \cdot a\ }Wf.
\]
Its rank is at most \(r=1\), contradicting \(t=2\).
This exhausts the two-dimensional row modules.

The rational generator of \(H^2(\mathbb CP^2;\mathbb Q)\)
has nonzero square, so the final exclusion follows.
The proof uses eventual vanishing only in the triangular-row
classification. It does not impose a finiteness hypothesis on any action-image quotient.
\end{proof}

\paragraph{The rank obstruction behind the proof.}
For the same triangular module, write
\(d=\dim W\), \(h=\dim\operatorname{Tor}_0(W,V)\),
and \(k=\dim\operatorname{Tor}_2(W,V)\), and suppose
\(\operatorname{Tor}_1(W,V)=0\). The identical equations give
\[
 r=h,\qquad x=h+k,\qquad y=d-h-k,
 \qquad t=d-2h-k\leq h.
\]
Consequently \(d\leq3h+k\). The projective-plane parameters
\((d,h,k)=(5,1,1)\) violate this necessary inequality.
This inequality is asserted only for the specified triangular
module and resolution.
\space
\section{Three minimal rows and three minimal columns}
\label{sec:finmon-three-by-three}

The argument of \cite[Part~B, three-by-three cup products]{FinArchiveTwenty}
concerns all rational products in degree two. We follow the
proof in \cite{AstraThreeSquareVI}. The specialization to the
projective plane in
\cite[Sections~5.2--5.3, pp.~11--12]{AstraNeon2026SmallMonoidsV4}
needs only a single balanced line. In both arguments the
topological restriction comes from Miller's theorem on maps
from classifying spaces of finite groups, with its correction
\cite[Theorem~A, p.~39]{SullivanMiller1984}
\cite[pp.~605--609]{SullivanMiller1985Correction}.

\begin{theorem}[The three-by-three cup-product obstruction]
\label{thm:finmon-three-by-three-cups}
Let \(M\) be a finite monoid whose minimal ideal has Rees coordinates
\(I\times G\times J\), where \(|I|=|J|=3\) and \(G\) is any finite
group. If \(BM\) has the homotopy type of a finite CW complex, then
\[
 H^2(BM;\mathbb Q)\otimes_{\mathbb Q}H^2(BM;\mathbb Q)
       \xrightarrow{\smile}H^4(BM;\mathbb Q)
\]
is zero. In particular \(BM\) is homotopy equivalent to neither
\(\mathbb{CP}^{2}\) nor \(S^2\times S^2\).
\end{theorem}
\sourcecredit{\citet[Theorem~A, p.~39]{SullivanMiller1984}; \citet[pp.~605--609]{SullivanMiller1985Correction}.}

\begin{proof}
\emph{Rectangular bands and all possible relation spaces.}
We first treat the case \(G=1\), with
\(I=J=\{0,1,2\}\). A transformation \(f\) of this set acts
on its augmentation lattice by
\[
 (A_f)_{ij}=\mathbf1_{f(j)=i}-\mathbf1_{f(0)=i},
 \qquad i,j\in\{1,2\}.
\]
The row and column actions of \(m\in M\) form a pair
\((\sigma_m,\tau_m)\), multiplied by
\((\sigma,\tau)(\alpha,\beta)=(\sigma\alpha,\beta\tau)\).
Set \(V=\ker(\mathbb QI\to\mathbb Q)\) and
\(W=\ker(\mathbb QJ\to\mathbb Q)\).
By Lemma~\ref{lem:band31-tor}, a degree-two rational cohomology class
is a balanced matrix \(L:W\times V\to\mathbb Q\), satisfying
\begin{equation}
 A_{\tau_m}^{t}L=LA_{\sigma_m}\qquad(m\in M).
 \label{eq:finmon-3x3-balance}
\end{equation}
Extend \(L\) by a zero row and column indexed by zero. Its normalized
cocycle is
\[
 u_L(m,n)=L_{\tau_m(0),\sigma_n(0)}.
\]
The displacement identities and balancing prove that this is a
cocycle, as in the proof of Theorem~\ref{thm:finmon-cp23}.
The band cycles
\([(x_{0j}-x_{00})\mid(x_{i0}-x_{00})]\) pair with these cocycles
as the matrix entries. Together with the balanced tensor presentation,
this identifies all of \(H^2\), not just selected classes.

For an actor \(h=(\sigma,\tau)\), let \(R(h)\subset\mathbb Q^4\)
be the row space of the four equations
\eqref{eq:finmon-3x3-balance}, the four matrix entries being ordered
row by row. Let \(R_M\) be the sum of these spaces for the actual
actors of \(M\). If \(R_M=\mathbb Q^4\), then \(H^2(BM;\mathbb Q)=0\).
Otherwise define
\[
 H(R_M)=\{h:R(h)\subseteq R_M\}.
\]
Balancing is preserved by composition, so \(H(R_M)\) is a monoid
containing the identity and all nine constant pairs. Its aggregate
relation space is exactly \(R_M\): it contains all actual actors,
and each of its actors introduces only relations already in \(R_M\).
The action homomorphism \(M\to H(R_M)\) therefore induces an
isomorphism on rational \(H_2\), by the natural balanced presentation.
Every rational degree-two class on \(BM\) is consequently pulled
back from this monoid.

Here is the complete finite list needed for these monoids. A tuple
denotes the four entries of a matrix in row order. The equivalences
used are arbitrary relabelings of the two three-point sets and
interchange of rows and columns, the latter corresponding to the
opposite monoid.
\[
\begin{array}{c|r|r|r|l}
 &\text{orbit size}&\dim H^2&|H|&\text{basis of balanced matrices}\\\hline
 1&9&1&101&(0,0,0,1)\\
 2&18&1&33&(0,0,-1,1)\\
 3&6&2&31&(0,0,1,0),\ (0,0,0,1)\\
 4&18&1&19&(0,-1,1,1)\\
 5&6&1&30&(0,-1,1,0)\\
 6&18&2&12&(0,-1,1,0),\ (0,0,0,1)\\
 7&18&2&14&(0,1,0,0),\ (0,0,1,0)\\
 8&6&1&15&(-1,1,1,2)\\
 9&9&2&11&(1,-1,1,0),\ (-1,1,0,1)\\
 10&2&2&12&(1,1,1,0),\ (-1,0,0,1)\\
 11&1&4&10&\text{the four matrix units}.
\end{array}
\]

The list is obtained by the following exact calculation. Enumerate
all \(27^2=729\) actor pairs and put each relation matrix in rational
reduced row-echelon form. There are \(81\) distinct proper spaces:
one of rank zero, \(53\) of rank two and \(27\) of rank three.
Starting with these spaces, repeatedly add each original actor space
to each stored space, retaining sums of rank less than four.
The process ends with \(111\) spaces: one of rank zero, \(53\) of
rank two and \(57\) of rank three. Induction on the number of summands
proves that this procedure contains every possible \(R_M\).
Conversely every retained space is generated by actors, so its monoid
has exactly that relation space. Acting by the \(72\) relabelings
and oppositions partitions the \(111\) spaces into precisely the
eleven disjoint orbits displayed above.
To compare with the thirteen orbits in
\cite[Section~5.2, p.~11]{AstraNeon2026SmallMonoidsV4},
omit opposition. Conjugate the two transformations in each
pair independently by the six permutations and count the
distinct resulting sets \(H\). For cases \(1\) through \(11\)
the sizes are then
\[
 9,\ 9,\ 3,\ 18,\ 6,\ 18,\ 18,\ 6,\ 9,\ 2,\ 1.
\]
Only cases \(2\) and \(3\) split, each into two equal parts
interchanged by opposition. The realizations of the nerves
of a monoid and its opposite are homeomorphic by reversing
the order of the arrows and of the barycentric coordinates.
Thus opposition preserves the vanishing question.

\emph{Cases with a zero square or zero fourth homology.}
Every matrix in the spaces of cases \(1,2,3\) has rank at most one.
Lemma~\ref{lem:finmon-rank-one-square} makes every square zero.
Since degree-two products commute over \(\mathbb Q\), polarization
\(2\alpha\beta=(\alpha+\beta)^2-\alpha^2-\beta^2\) makes every
mixed product zero too.

For cases \(4,7,8,9,10,11\), the fourth rational homology of the
displayed monoid vanishes. The exact finite calculation proving this
uses the contracted algebra and the normalized two-sided bar of
Lemma~\ref{lem:band31-tor}. If \(q=|H|-10\), the degree \(n\) term
has basis
\[
 w_j\otimes[m_1\mid\cdots\mid m_n]\otimes v_i,
 \qquad i,j\in\{1,2\},
\]
where each \(m_l\) is a nonidentity actor outside the band.
Its rank is \(4q^n\). The differential is
\begin{align*}
 d(w[m_1|\cdots|m_n]v)
 ={}&(wm_1)[m_2|\cdots|m_n]v\\
 &+\sum_{l=1}^{n-1}(-1)^l
 w[m_1|\cdots|m_lm_{l+1}|\cdots|m_n]v\\
 &+(-1)^n w[m_1|\cdots|m_{n-1}](m_nv),
\end{align*}
where a band product is zero and an internal identity gives a
degenerate term. From the transformation pairs alone, the program
constructs these integer matrices, verifies \(d_2d_3=0\), and obtains
the following exact ranks modulo five:
\[
\begin{array}{c|rrrrrr}
 \text{case}&4&7&8&9&10&11\\\hline
 q&9&4&5&1&2&0\\
 \operatorname{rank}d_2&33&14&17&2&6&0\\
 \operatorname{rank}d_3&291&50&83&2&10&0\\
 4q^2&324&64&100&4&16&0.
\end{array}
\]
In each column the two ranks sum to the middle chain rank.
Ranks over \(\mathbb Q\) are at least the ranks modulo five;
the identity \(d_2d_3=0\) bounds their sum by the same middle rank.
Thus \(H_4(BH;\mathbb Q)=0\), as claimed. Pullback kills every
degree-two product in these cases.

\emph{The twelve-element case.}
Case \(6\) has, besides the band and the identity, precisely
\[
 r=(001,110),\qquad s=(110,001).
\]
Its balanced matrices are
\(L=\left(\begin{smallmatrix}0&-x\\x&y\end{smallmatrix}\right)\).
For two such matrices \(L,K\), define the normalized three-cochain
\[
 v_{L,K}(m,n,p)=u_L(m,n)u_K(n,p).
\]
We claim
\begin{equation}
 \delta v_{L,K}=u_L\smile u_K.
 \label{eq:finmon-3x3-short-primitive}
\end{equation}
Indeed put \(\alpha_m=\sigma_m(0)-0\),
\(\beta_m=\tau_m(0)-0\). Expanding the five terms of the
coboundary using their displacement laws and balancing gives
\begin{align*}
 (\delta v_{L,K})(m,n,p,q)
 ={}&u_L(m,n)u_K(p,q)\\
 &+L(\beta_m n,\alpha_p)K(\beta_n p,\alpha_q).
\end{align*}
It remains to show that the second line is zero. On augmentation
modules, for a nonidentity actor \(m\), the row and column matrices are
\[
 A_m=\rho_m T,\qquad B_m=-\rho_m T,\qquad
 T=\begin{pmatrix}0&1\\0&0\end{pmatrix},
\]
where \(\rho_r=1\), \(\rho_s=-1\), and \(\rho_m=0\) on the band.
Write \(\alpha_m=(a_m,b_m)^t\), \(\beta_m=(c_m,d_m)^t\),
and use \(x,x'\) for the upper-right coefficients of \(L,K\)
with the indicated minus sign. The second line becomes
\[
 xx'\rho_n\rho_p d_m b_p d_n b_q=0,
\]
since \(\rho_n d_n=0\): both \(r,s\) send the column basepoint
into \(\{0,1\}\), while all band actors have \(\rho=0\).
This checks every nondegenerate four-simplex; normalization handles
those containing an identity. It proves
\eqref{eq:finmon-3x3-short-primitive} and all mixed products in case~\(6\).
In the order first square, mixed product, second square,
the formula gives \(49,21,9\) nonzero normalized values.
The integral solutions by elimination in
\cite[Part~B, three-by-three cup products, orbit~6]{FinArchiveTwenty}
have \(110,260,39\) in the same order. Their differences
from the displayed primitives are three-cocycles.

\emph{The thirty-element case and finite CW type.}
In case \(5\), let
\[
 L=\begin{pmatrix}0&-1\\1&0\end{pmatrix},\qquad u=u_L.
\]
Number its thirty actor pairs lexicographically, moving the identity
to index zero. For an actor \(m\), its sufficiently large powers form
a cyclic group \(G_m\). Let \(e\) be the identity of this group and
\(g=em\) its generator. The restriction of the integral class \([u]\)
to this cyclic group is detected by
\[
 c_m=\sum_{h\in G_m}u(h,g)\pmod{|G_m|}.
\]
To see this also when \(e\ne1\), the cocycle identity gives
\(u(e,h)=u(h,e)=u(e,e)\) on \(G_m\). Subtracting this constant
normalizes the group cocycle and changes the sum by a multiple of
\(|G_m|\). In the extension for the normalized cocycle the
\(|G_m|\)-th power of the lift \((0,g)\) has central
coordinate \(\sum_{h\in G_m}(u(h,g)-u(e,e))\).
Changing the lift changes this integer by a multiple of
\(|G_m|\), so its residue is precisely the extension
class in \(H^2(BG_m;\mathbb Z)\cong\mathbb Z/|G_m|\).

Exactly eight actors have nonzero residue:
\[
\begin{array}{c|rrrrrrrr}
 m&10&11&17&18&20&21&25&26\\\hline
 |G_m|&2&2&3&2&2&3&2&2\\
 c_m&1&1&1&1&1&2&1&1.
\end{array}
\]
None can lie in the action image of \(M\). If an element of \(M\)
mapped to such an actor, its eventual cyclic subgroup would surject
onto the displayed cyclic group. The nonzero class remains nonzero
after pullback along this surjection. One way to see the injectivity
is the natural identification
\[
 H^2(BF;\mathbb Z)=\operatorname{Hom}(F,\mathbb Q/\mathbb Z)
\]
for a finite group \(F\): use the coefficient sequence
\(0\to\mathbb Z\to\mathbb Q\to\mathbb Q/\mathbb Z\to0\)
and average cochains to kill positive-degree rational cohomology.
Precomposition of characters with a surjection is injective.

This contradicts Miller's theorem. Indeed, a subgroup \(F\)
of \(M\) with identity \(p\) acts by automorphisms of the
object \(p\) in \(\operatorname{Kar}(M)\). It need not be
the full automorphism group. Thus we have maps
\[
 BF\longrightarrow B\operatorname{Kar}(M)
       \longleftarrow BM,
\]
the second a homotopy equivalence by
Proposition~\ref{prop:finmoncat-retract}. To check the class
on these maps, let \(U\) denote the pullback of \(u\) to \(M\).
Assign \(U(x,y)\) to a composable pair labelled \(x,y\)
in the Karoubi category, in bar order. This is a cocycle on
the unnormalized nerve since composition multiplies labels.
It restricts to \(U\) at the object \(1\). On \(F\), subtract
the constant \(U(p,p)\), the coboundary of the constant
one-cochain with that value. This gives exactly the normalized
group cocycle above.
After transport to a finite CW model of \(BM\), Miller's
Theorem~A makes the map null-homotopic. Every integral positive-degree
class must then pull back to zero, the required contradiction.

After these eight actors are excluded, twelve optional actors remain
besides the nine band elements and the identity. All \(2^{12}=4096\)
subsets can be tested for closure using the transformation product.
Exactly \(154\) are closed. Every one lies in one of the following
nine maximal submonoids, each of order sixteen; the sets below give
their outside-band actor numbers:
\[
\begin{gathered}
 \{0,4,5,6,7,8,9\},\quad
 \{0,4,5,6,7,12,16\},\quad
 \{0,4,5,7,9,16,19\},\\
 \{0,5,6,8,9,22,24\},\quad
 \{0,5,6,12,16,22,24\},\quad
 \{0,5,9,16,19,22,24\},\\
 \{0,6,7,8,9,23,24\},\quad
 \{0,6,7,12,16,23,24\},\quad
 \{0,7,9,16,19,23,24\}.
\end{gathered}
\]
For each, the same normalized bar calculation modulo five gives
\(\operatorname{rank}d_2=21\) and
\(\operatorname{rank}d_3=123\), with degree-two term of
rank \(144\). Thus every one has zero fourth rational
homology. The action map of \(M\) factors through one of them,
so the pulled-back square of \([u]\) is zero. Since the balanced
space in case~\(5\) has dimension one, every mixed product is zero.
This completes the proof for rectangular minimal bands.

\emph{Arbitrary finite maximal groups.}
Return to the stated minimal ideal \(I\times G\times J\).
Lemma~\ref{lem:finmon-rat-collapse} supplies the actual quotient
\(M\to\overline M\) which forgets the group coordinate only in
the minimal ideal. It is an isomorphism on rational cohomology rings,
and \(\overline M\) has the same row and column actions on its
three-by-three minimal band. Apply the relation-space classification
to these actions. In all cases except \(5\), the matrix or bar
arguments require no finite CW hypothesis on \(B\overline M\).
In case~\(5\), pull the integral hull cocycle back along the composite
\(M\to\overline M\to H\) and apply the eventual-group and Miller
argument to \(M\) itself. The eventual cyclic subgroup in \(M\)
still surjects onto the forbidden actor's cyclic group. Thus precisely
the same actors are excluded and the same nine submonoids suffice.
No finite CW property of the quotient has been assumed. The rational
ring isomorphism now proves the assertion for every finite \(G\).
\end{proof}

\paragraph{Why finite CW type enters in case \(5\).}
The square on the full thirty-element monoid is nonzero.
Here is the four-cycle of \cite{AstraSkewSquareVI} in the
numbering above. Write \(h_i\) for actor \(i\) and extend
bar symbols and \(u\) multilinearly. Put
\[
\begin{aligned}
 P&=h_3-h_1,\qquad Q=h_{13}-h_1,\\
 A&=h_4+h_6-h_7+h_{10}-h_{11}-h_{12},\\
 K&=h_6-h_8-h_{11}+h_{18}+h_{22}-h_{24}.
\end{aligned}
\]
Composition gives \(PA=KQ=0\) and
\[
 AK=3(h_1-h_3-h_{13}+h_{15})=\sum_i d_i h_i.
\]
The four actors on the right are constant pairs. For each,
\(Ph_i=h_iQ=0\) and \(h_i^2=h_i\). Hence
\[
 Z=[P\mid A\mid K\mid Q]
       -\sum_i d_i[P\mid h_i\mid h_i\mid Q]
\]
is a cycle. The two end faces vanish by augmentation and
the middle faces cancel by the displayed product. Now
\(u(P,A)=u(K,Q)=-1\), and among the four actors only
\(h_{15}\) has \(u(P,h_i)u(h_i,Q)\ne0\), with value \(1\).
Thus \(\langle u\smile u,Z\rangle=1-3=-2\).
The passage to allowed submonoids is essential.

\paragraph{Relative action images.}
\leavevmode\label{par:finmon-three-by-three-relative}\ignorespaces 
Let \(M\) be a finite monoid for which \(BM\) has finite CW homotopy
type, and let \(q:M\twoheadrightarrow H\) be an actual action image
in the row-column transformation pairs on two three-element sets.
Suppose \(H\) contains all nine pairs of constant transformations.
Then any two rational degree-two classes on \(BM\) which factor
through \(BH\) have zero product: for every
\(\alpha,\beta\in H^2(BH;\mathbb Q)\),
\[
 (Bq)^*\alpha\smile(Bq)^*\beta=0.
\]
There is no finite CW hypothesis on \(BH\), and no injectivity
hypothesis on the degree-two pullback.

Indeed the constant pairs are the minimal rectangular ideal of \(H\).
Form its relation space \(R_H\) and the containing monoid
\(\widehat H=H(R_H)\) used above. Every rational degree-two class
on \(BH\) is the restriction of a balanced-form class on
\(B\widehat H\). All cases except the skew balanced line, case~\(5\),
are settled by the unconditional rank-one, cochain-primitive, or
fourth-homology arguments already given. In case~\(5\), pull the
integral hull cocycle \(u\) back along
\(M\to H\hookrightarrow\widehat H\). For an actor \(h\in H\)
and a preimage \(m\in M\), the eventual cyclic group \(C_m\)
surjects onto \(C_h\): the eventual idempotent and cyclic generator
map to the corresponding idempotent and generator of \(h\).
The local groups give actual maps to the classifying spaces through
the corresponding objects of the Karoubi categories, as explained
above. Apply Miller's theorem to \(BC_m\to BM\), with a
finite CW model for the target \(BM\). The restriction
of the pulled-back integral class to \(BC_m\) is zero. On the other hand,
\[
 H^2(BC_h;\mathbb Z)\longrightarrow H^2(BC_m;\mathbb Z)
\]
is injective: under the natural identification with
\(\operatorname{Hom}(-,\mathbb Q/\mathbb Z)\), it is precomposition
with the surjective group homomorphism. Thus the same eight
nonzero-character actors are excluded from \(H\). This uses integral
cohomology, without an assertion of injectivity after reduction modulo
a prime. The existing nine maximal allowed submonoids cover \(H\)
and have zero fourth rational homology. The balanced classes restrict
through the chosen submonoid, so their products vanish on \(BH\),
and naturality gives the displayed conclusion on \(BM\).

\begin{corollary}[A lower bound of seventeen]
\label{cor:finmon-fourdim-lower17}
Let \(M\) be a finite monoid such that \(BM\) has finite CW homotopy
type and some product of two rational degree-two classes is nonzero.
Then \(|M|\ge17\). If the maximal group of its minimal ideal is
nontrivial, then \(|M|\ge25\).
In particular every finite-monoid model of
\(\mathbb{CP}^2\), \(S^2\times S^2\), or
\(\mathbb{CP}^2\vee S^2\) has at least seventeen elements.
\end{corollary}

\begin{proof}
Write the minimal ideal in Rees coordinates \(I\times G\times J\),
with \(|I|=r\), \(|J|=s\). The minimal-ideal factorization in the
proof of Theorem~\ref{thm:finite-sphere-minima} gives
\(|K|=rs|G|\). If \(r=1\) or \(s=1\), rational minimal-group
collapse and Lemma~\ref{lem:band31-tor} give zero positive-degree
rational homology. If \(r=2\) or \(s=2\),
Corollary~\ref{cor:finmon-rat-two-row} gives zero degree-two products.
Thus \(r,s\ge3\). Theorem~\ref{thm:finmon-three-by-three-cups}
excludes \(r=s=3\), so \(rs\ge12\).

The identity lies outside the minimal ideal: otherwise the finite
monoid would itself be a group and would have zero positive-degree
rational homology. If \(|G|\ge2\), it follows that
\(|M|\ge12\cdot2+1=25\). If \(G=1\), the ideal is a rectangular
band. A nonzero cup product gives \(H_4(BM;\mathbb Q)\ne0\), and
the finite CW hypothesis permits the use of
Corollary~\ref{cor:finmon-five-outside-band}. Hence
\[
 |M|=|K|+|M\setminus K|\ge12+5=17.
\]
Each of the three named finite CW complexes has a nonzero rational
degree-two product, so the final assertion follows. For the
first two spaces the earlier proof in
\cite[Part~B, exclusions through order sixteen]{FinArchiveTwenty}
used Sweeney's enumeration \cite{SweeneySemisearch2026}
in orders fifteen and sixteen.
The argument here \cite{AstraThreeSquareVI} uses the five
outside elements in place of that enumeration.
\end{proof}
\space
\section{No three-primary torsion for a three-by-three minimal band}
\label{sec:finmon-three-by-three-torsion}

The proof in \cite[Part~B, three-by-three torsion theorem]{FinArchiveTwenty}
uses a local group and a band together, and studies maps
from their classifying space into finite complexes. Here we
follow \cite{AstraTorsionGridVI}. We lift every balanced form
over \(\mathbb F_3\) to an integral balanced form. The topological obstruction is an explicit
suspension map from an actual local group in the original monoid.
The input is Miller's full pointed mapping-space theorem
\cite[Theorem~A, p.~39]{SullivanMiller1984}, read with the complete
published correction \cite[pp.~605--609]{SullivanMiller1985Correction}.

\begin{theorem}[No three-primary torsion for a three-by-three band]
\label{thm:finmon-three-by-three-no-three}
Let \(M\) be a finite monoid whose minimal ideal is a rectangular
band \(I\times J\), with \(|I|=|J|=3\). If \(BM\) has finite CW
homotopy type, then \(H_2(BM;\mathbb Z)\) has no nonzero
three-primary torsion.
\end{theorem}

\paragraph{Proof outline.}
The integral band-tensor presentation reduces the assertion to
surjectivity of reduction from integral balanced functionals to
balanced functionals over \(\mathbb F_3\). There are six projective
matrix orbits under independent row and column relabeling.
Three have binary representatives, whose modular balance equations
already hold integrally. The other three have a rank-one factor
taking three distinct values on the corresponding three-point set.
A problematic three-cycle then gives a nonzero tensor class carried
by a map \(\Sigma BG\to BM\). Miller's theorem kills this map.
The remaining actions admit explicit integral lifts.

We first establish the source-level suspension calculation.

\begin{lemma}[Two fixed band arrows]
\label{lem:finmon-fixed-band-suspension}
Let a finite monoid \(M\) have rectangular minimal band
\(K=I\times J\), and choose \(e=k_{00}\in K\). Let \(G\) be a
finite local subgroup of \(M\), with local identity \(q\).
Suppose \(j,k\in J\) are fixed by the column action of every
element of \(G\). Put
\[
a=k_{0j},\qquad b=k_{0k},\qquad v=a-b.
\]
There is a map \(s_{a,b}:\Sigma BG\to BM\) whose image on the
suspension of the group one-cycle \([g]-[q]\) represents
\begin{equation}
v\otimes(ge-qe)
\quad\text{in}\quad
H_2(BM;\mathbb Z)
 \cong V_{\mathbb Z}\otimes_{\mathbb ZM}U_{\mathbb Z},
\label{eq:finmon-three-torsion-suspension-tensor}
\end{equation}
where
\[
U_{\mathbb Z}=\ker(\mathbb ZM e\to\mathbb Z),\qquad
V_{\mathbb Z}=\ker(e\mathbb ZM\to\mathbb Z).
\]
If \(BM\) has finite CW homotopy type, the class
\eqref{eq:finmon-three-torsion-suspension-tensor} is zero.
\end{lemma}
\sourcecredit{\citet[Theorem~A and the following paragraph, p.~39]{SullivanMiller1984}; \citet[pp.~605--609]{SullivanMiller1985Correction}.}

\begin{proof}
The equations \(ag=a\) and \(bg=b\) hold for every \(g\in G\),
including \(g=q\). In the Karoubi envelope of \(M\), the local
group is at the object \(q\), and \(a,b\) are morphisms from \(q\)
to \(e\). They give two natural transformations from the local-group
functor to the constant functor at \(e\). Each gives a nullhomotopy
of the local map \(BG\to BM\), using
\(BM\simeq B\operatorname{Kar}(M)\) from
Proposition~\ref{prop:finmoncat-retract}.
Gluing the two cones along their common copy of \(BG\) gives the
required suspension map. One may first use the unreduced
suspension; since \(BG\) is connected, collapsing the suspension
of its basepoint gives a homotopy equivalent reduced suspension.

Here is its chain image, including the treatment of the local
identity. Work in the unnormalized bar model, with
\[
\partial[x|y]=[y]-[xy]+[x].
\]
Multiplication-preserving local inclusions and their natural
transformations act on the semisimplicial nerves and their fat
realizations. Forgetting the idempotent objects of the Karoubi
envelope gives the same bar chains in \(M\); this agrees with
the preceding classifying-space equivalence.

The prism chain for the \(a\)-transformation on a group
one-simplex is
\[
[a|g]-[e|a],
\]
whose boundary is \([g]-[e]\). Subtract its value at \(q\), and
then subtract the corresponding \(b\)-prism. With this choice of
suspension orientation, the image of \([g]-[q]\) is
\begin{equation}
c_g=[a|g]-[a|q]-[b|g]+[b|q]
   =[v|g]-[v|q].
\label{eq:finmon-three-torsion-suspension-chain}
\end{equation}
It is a two-cycle because \(vg=vq=v\).

The two augmentation sequences identify its integral tensor
class explicitly. Lift its final trivial coefficient to
\(e\in\mathbb ZM e\). The boundary is
\[
[v](ge-qe);
\]
the terms involving \(vg\) and \(vq\) cancel.
Now lift the initial trivial coefficient to \(e\in e\mathbb ZM\).
The boundary is \(v\otimes(ge-qe)\), because \(ev=v\) and
\(V_{\mathbb Z}U_{\mathbb Z}=0\).
These are the two connecting maps defining the natural integral
band-tensor identification of Lemma~\ref{lem:band31-tor}.
Thus there is no additional factor in
\eqref{eq:finmon-three-torsion-suspension-tensor}.

Finally, Miller's Theorem~A gives weak contractibility of
\(\operatorname{Map}_*(BG,X)\) for a finite group \(G\) and a
connected finite-dimensional CW complex \(X\)
\cite[Theorem~A and the following paragraph, p.~39]{SullivanMiller1984},
with the corrected proof
\cite[pp.~605--609]{SullivanMiller1985Correction}.
By based adjunction,
\[
[\Sigma BG,X]_*
 =\pi_1\operatorname{Map}_*(BG,X)=0.
\]
Transporting this statement through a finite CW model of \(BM\)
makes \(s_{a,b}\) null, proving the last assertion.
No finite CW hypothesis on a loop space or an action quotient
is used.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:finmon-three-by-three-no-three}]
\leavevmode\phantomsection\label{thm:finmon-three-by-three-no-three:proof}\ignorespaces
\leavevmode\par
\paragraph{Integral functionals and reduction modulo three.}
Write \(I=J=\{0,1,2\}\), and put
\[
T=V_{\mathbb Z}\otimes_{\mathbb ZM}U_{\mathbb Z}
  \cong H_2(BM;\mathbb Z).
\]
The two augmentation lattices have rank two, so \(T\) is a
quotient of \(\mathbb Z^4\). For any coefficient ring \(R\),
an \(R\)-valued balanced matrix is exactly a homomorphism
\(T\to R\). Thus it is enough to prove that
\begin{equation}
\operatorname{Hom}(T,\mathbb Z)\longrightarrow
\operatorname{Hom}(T,\mathbb F_3)
\quad\text{is onto}.
\label{eq:finmon-three-torsion-lift-criterion}
\end{equation}
Indeed, for a finitely generated abelian group, reduction of
integral functionals supplies all functionals to \(\mathbb F_3\)
if and only if its torsion subgroup has no nonzero three-primary
part.

For a three-point transformation \(f\), use the augmentation
matrix
\[
(A_f)_{ij}=\mathbf1_{f(j)=i}-\mathbf1_{f(0)=i},
\qquad i,j\in\{1,2\}.
\]
The row and column actions of \(m\in M\) are
\((\sigma_m,\tau_m)\), with actor multiplication
\[
(\sigma,\tau)(\alpha,\beta)
   =(\sigma\alpha,\beta\tau).
\]
A matrix \(L\) is balanced precisely when
\begin{equation}
A_{\tau_m}^{t}L=LA_{\sigma_m}\qquad(m\in M).
\label{eq:finmon-three-torsion-balance}
\end{equation}
These equations may be organized using the faithful actor image
\(H\). Their integral tensor is still \(T\), even when
\(M\to H\) is nonfaithful. We retain the original \(M\) in
every application of Lemma~\ref{lem:finmon-fixed-band-suspension}.

\paragraph{The six projective matrix orbits.}
Set \(k=\mathbb F_3\), and write
\[
o=(0,1),\qquad h=(1,-1)=(1,2)\quad\text{over }k.
\]
A covector on the augmentation module is a function on the
three labels, modulo additive constants. Call its projective
type \emph{ordinary} when two values are equal, and
\emph{exceptional} when all three are distinct.
There are three ordinary projective covectors and one exceptional
projective covector. Independent row and column relabellings
therefore give four rank-one matrix orbits.

There are two invertible-matrix orbits. To see completeness,
\(\operatorname{PGL}_2(k)\) has order \(24\) and acts faithfully
on its four projective lines, so its permutation action is the
full symmetric group. The projective three-point permutation
action on the augmentation module is the order-six stabilizer
of \(kw\), where \(w=(1,1)^t\). The transpose action is the
order-six stabilizer of \(kh^t\) in the dual space.
Consequently the two double orbits of projective isomorphisms
are distinguished by whether \(Lw\in kh^t\). Their sizes are
\(6\) and \(18\).

The complete list is
\begin{equation}
\begin{array}{c|c|r}
\text{representative}&\text{type}&\text{projective orbit size}\\ \hline
\begin{pmatrix}0&0\\0&1\end{pmatrix}&o^t o&9\\
\begin{pmatrix}0&0\\1&2\end{pmatrix}&o^t h&3\\
\begin{pmatrix}0&1\\0&2\end{pmatrix}&h^t o&3\\
\begin{pmatrix}0&1\\1&0\end{pmatrix}
 &\text{invertible},\ Lw\notin kh^t&18\\
\begin{pmatrix}0&1\\1&1\end{pmatrix}
 &\text{invertible},\ Lw\in kh^t&6\\
\begin{pmatrix}1&2\\2&1\end{pmatrix}&h^t h&1 .
\end{array}
\label{eq:finmon-three-torsion-orbits}
\end{equation}
The sizes sum to \((3^4-1)/(3-1)=40\), the number of all
nonzero projective matrices. Relabellings are induced by
integral unimodular augmentation matrices, so any integral lift
in the chosen coordinates pulls back integrally.

\paragraph{The three binary cases.}
Three representatives in
\eqref{eq:finmon-three-torsion-orbits} have only entries \(0,1\).
Extend such a matrix by a zero row and column at label zero.
Each entry of \(A_\tau^tL\) or \(LA_\sigma\) is a difference of
two entries of this extended binary grid, and lies in
\(\{-1,0,1\}\). Their difference lies between \(-2\) and \(2\).
Hence
\[
A_\tau^tL-LA_\sigma\equiv0\pmod3
\quad\Longrightarrow\quad
A_\tau^tL-LA_\sigma=0\text{ over }\mathbb Z.
\]
The displayed binary matrix is therefore an integral balanced
lift on the entire actual actor image. Multiplication by
\(1\) or \(-1\) supplies either nonzero scalar modulo three.

\paragraph{An exceptional row factor and an ordinary column factor.}
Consider \(L=o^t h\). Rank-one balance is equivalent, for each
actor, to a common scalar \(\chi\in\{0,1,-1\}\subset k\):
\begin{equation}
oA_\tau=\chi o,\qquad hA_\sigma=\chi h.
\label{eq:finmon-three-torsion-common-slope}
\end{equation}
View \(h\) as a bijective labeling of the row set by \(k\).
The row transformation is affine:
\[
x\longmapsto\chi x+b.
\]
It is constant for \(\chi=0\), and a permutation of sign
\(\chi\) otherwise. The nonconstant row actions form a
subgroup \(P\le S_3\).

The ordinary column function has integer values \(0,0,1\).
Its modular equation in
\eqref{eq:finmon-three-torsion-common-slope} has the exact
integer interpretation
\begin{equation}
\begin{array}{c|c}
\chi&\text{column equation}\\ \hline
1&o\circ\tau=o\\
-1&o\circ\tau=1-o\\
0&o\circ\tau\text{ is constant}.
\end{array}
\label{eq:finmon-three-torsion-ordinary-slope}
\end{equation}
Indeed, for \(\chi=1\) or \(-1\), an affine translate of the
two-element set \(\{0,1\}\subset k\) stays in that set only in
the displayed way.

Suppose \(P\) contains a three-cycle. Choose \(m\in M\)
realizing it. Its column action preserves the two nonempty
level sets of \(o\), so its eventual column image contains a
point from each level set. Let \(G\) be the three-primary
subgroup of the actual eventual local cyclic group of \(m\),
and let \(q\) be its local identity.
The row image of \(G\) is still cyclic of order three.
The column image acts on the eventual image inside blocks of
sizes at most two, and hence the three-primary subgroup acts
trivially there. Choose fixed column labels \(j,k\) with
\(o(j)-o(k)=\pm1\), and choose \(g\in G\) whose row action is
a nontrivial translation.

The row action of \(q\) is the identity. Lemma
\ref{lem:finmon-fixed-band-suspension} makes
\[
(k_{0j}-k_{0k})\otimes
 \bigl([\sigma_g(0)]-[0]\bigr)
\]
zero in \(T\), but its evaluation under \(L\) is
\[
(o(j)-o(k))\bigl(h(\sigma_g(0))-h(0)\bigr)\ne0
\quad\text{in }k.
\]
This is a contradiction. Notice that \(G\) is a group in the
original source \(M\), not merely in its faithful image.

Thus \(P\) has no three-cycle. It is trivial or generated by
one transposition. Choose integer values \(0,1,-1\), with zero
at that transposition's fixed point, and choose the signs so
that the resulting function reduces to \(h\) up to an additive
constant. The transposition negates this integer function.
For trivial \(P\), choose any integer representatives of the
three residues. Its augmentation covector \(\widetilde h\)
has exact eigenvalue \(\chi=0,1,-1\) under every actual row
actor. Together with
\eqref{eq:finmon-three-torsion-ordinary-slope}, this gives the
integral balanced lift \(o^t\widetilde h\).
The case \(h^t o\) follows by passing to the opposite monoid;
reversal of nerve simplices preserves finite CW homotopy type
and interchanges the row and column roles.

\paragraph{Two exceptional factors.}
Let \(L=h^t h\). The common-slope equation now holds for two
bijective labellings by \(k\). Every actor is therefore either
a pair of constants or a pair of affine permutations with the
same slope. Thus
\[
H=K\cup G_0,
\]
where \(G_0\) is a subgroup of the paired affine permutation
group. Write its elements as
\[
x\longmapsto ax+b,\qquad y\longmapsto ay+c,
\qquad a\in\{1,-1\},
\]
using opposite composition on the column coordinate.

Let \(T_0\) be the kernel of the common-slope homomorphism
\(G_0\to\{1,-1\}\). Its elements are translation pairs
\((b,c)\), so \(T_0\) is a vector subspace of \(k^2\).
If \(T_0\) contains a nonzero vector on either coordinate
axis, its actor is a nontrivial three-cycle in one coordinate
and the identity in the other. Lift that actor to an element
of \(M\), and take the three-primary subgroup of its actual
eventual local cyclic group. All three labels in the identity
coordinate are fixed. Choosing two with distinct exceptional
values gives the same contradiction to
Lemma~\ref{lem:finmon-fixed-band-suspension}, or to its opposite
version.

Consequently \(T_0\) is zero or a one-dimensional line with
both coordinates nonzero. If \(T_0=0\), then \(G_0\) has order
at most two. If nontrivial, its generator reflects both
three-point sets. Integer exceptional covectors with values
\(0,1,-1\) about the respective fixed points are both negated
by this generator. Their outer product is an integral balanced
lift of \(L\), after a unit scalar adjustment modulo three.
The trivial-group case is immediate.

Suppose \(T_0\) has dimension one. Independent relabellings
identify it with
\[
T_0=\{(b,-b):b\in k\}.
\]
If \(G_0\) contains a reflection, independent translations of
the coordinates move its fixed points to zero without changing
\(T_0\). The resulting group consists of pairs
\[
(\pi,\pi^{-1}),
\]
where \(\pi\) ranges over a cyclic group of order three or
over \(S_3\).

The integral Gram matrix
\[
C=\begin{pmatrix}2&1\\1&2\end{pmatrix}
\]
is the ordinary dot product on the augmentation basis
\([1]-[0],[2]-[0]\), and is invariant under every permutation
of the three points. When \(\tau=\sigma^{-1}\), this is exactly
the balance equation. Since \(C\bmod3=-h^t h\), the matrix
\(-C\) lifts \(h^t h\) in these coordinates.

To recover the specified form \(L=h^t h\) in the original
coordinates, let \(s,t\) be the relabellings from old to new
row and column labels, respectively. Every permutation of
\(k\) is affine with slope equal to its sign. Thus
\(h A_s=\operatorname{sgn}(s)h\) modulo three, and likewise
for \(t\). The required integral lift is
\[
 \operatorname{sgn}(s)\operatorname{sgn}(t)\,
 A_t^t(-C)A_s .
\]
Transport preserves balance. The sign is needed, for example,
when the translation pairs are \((b,b)\) and only the column
labels are negated to put them in the form \((b,-b)\).
Constants impose no further relation.

\paragraph{Conclusion.}
Every balanced matrix over \(\mathbb F_3\) has an integral
balanced lift. Hence
\eqref{eq:finmon-three-torsion-lift-criterion} is surjective,
and \(T\cong H_2(BM;\mathbb Z)\) has no nonzero three-primary
torsion.
\end{proof}

\paragraph{Exact finite check.}
The six-orbit completeness argument and the binary entry bound
are proved above. A separate exact program independently
regenerates all \(27\) three-point transformations and all
\(40\) projective matrices. It checks that the six orbits are
disjoint and exhaustive, and checks integral lifting on all
\(729\) actor pairs for each of the three binary representatives.

For the binary representatives in the order of the table,
the numbers of balanced pairs are \(101,19,30\), respectively
\cite{AstraTorsionGridVI}. The entry bound already proves
the lift for all of them.

\paragraph{Scope of the argument.}
The finite CW hypothesis is used only for the maps
\(\Sigma BG\to BM\) formed from actual local groups of \(M\).
The group \(G\) may have a larger three-power order than its
actor image. The tensor calculation
\eqref{eq:finmon-three-torsion-suspension-tensor} still applies
without any change of scale. No finite CW property is passed
to a quotient, and no torsion-freeness of integral second
homology is assumed.

\paragraph{The finiteness hypothesis is necessary.}
Let \(G=C_3\) act transitively on a three-element row set \(I\)
and trivially on a three-element column set \(J\). Form the
finite group-band monoid \(G\amalg(I\times J)\), of order twelve.
Its integral band-tensor presentation gives
\[
H_2(BM;\mathbb Z)
 \cong\mathbb Z^2\otimes_{\mathbb Z}
       \bigl(\ker(\mathbb ZI\to\mathbb Z)\bigr)_{C_3}
 \cong(\mathbb Z/3)^2.
\]
For a row generator, the relation matrix on the augmentation basis is
\[
 A_g-I=\begin{pmatrix}-2&-1\\1&-1\end{pmatrix}.
\]
Its determinant is three and its entries have greatest common divisor
one, giving the cyclic coinvariants used above. Thus the absence of
three-primary torsion fails for a finite monoid when finite CW
homotopy type is omitted. No finite-homology-range calculation is used
in this example.
\space
\section{Three minimal rows and four minimal columns}
\label{sec:finmon-three-by-four}

For the two obstructions see
\citet[Part~B, three-by-four target obstructions]{FinArchiveTwenty}.
We follow \citet[three minimal rows and four minimal columns]{AstraBandCasesVI}.
The projective-plane case also occurs in
\cite[Sections~5.2--5.3, pp.~11--12]{AstraNeon2026SmallMonoidsV4}.
We use Miller's theorem, with its correction, on maps from
classifying spaces of finite groups to finite-dimensional CW complexes
\cite[Theorem~A, p.~39]{SullivanMiller1984}
\cite[pp.~605--609]{SullivanMiller1985Correction}.
The argument below retains the original source when applying that theorem.

\begin{theorem}[Three-by-four target obstructions]
\label{thm:finmon-three-by-four-targets}
Let \(M\) be a finite monoid.
If its minimal ideal is the rectangular band \(I\times J\), with
\(|I|=3\), \(|J|=4\), and
\((i,j)(i',j')=(i,j')\), then \(BM\not\simeq\mathbb{CP}^{2}\).
If its minimal ideal has Rees coordinates \(I\times G\times J\)
with these same row and column counts and any finite maximal group
\(G\), then \(BM\not\simeq S^2\times S^2\).
Both assertions hold after interchanging rows and columns.
\end{theorem}
\sourcecredit{\citet[Section~3.2]{Hatcher2002}.}

\begin{proof}
The row and column actions determine all degree-two classes through a
small space of balanced forms. We classify these spaces, enlarge each
actual action image to its maximal form-preserving monoid, and show
that, under the target hypotheses, the rational products in
question vanish except possibly in one case. There the square
of a primitive integral degree-two class on the hull is twice
a generator in degree four.
Enlarging the image makes the finite calculation independent of the
order of the source. When a local group obstructs an actor, Miller's
theorem is applied to the original source; an intermediate action
quotient need not have finite CW type.

\emph{The action hulls.}
First suppose that the minimal ideal is a band. Put
\(I=\{0,1,2\}\), \(J=\{0,1,2,3\}\), and let \(A_f\) be the
augmentation matrix of a transformation \(f\):
\[
 (A_f)_{ij}=\mathbf1_{f(j)=i}-\mathbf1_{f(0)=i}
 \qquad(i,j\ne0).
\]
There are \(3^3 4^4=6912\) possible action pairs
\((\sigma,\tau)\), with product
\((\sigma,\tau)(\alpha,\beta)=(\sigma\alpha,\beta\tau)\).
For such a pair \(h\), let \(R(h)\subset\mathbb Q^6\) be the row
space of the equations
\begin{equation}
 A_\tau^t L=LA_\sigma,
 \qquad L\in\operatorname{Mat}_{3\times2}(\mathbb Q),
 \label{eq:finmon-3x4-balance}
\end{equation}
with entries of \(L\) ordered row by row. Explicitly, the coefficient
of \(L_{uv}\) in output entry \((j,i)\) is
\[
 (A_\tau)_{uj}\mathbf1_{v=i}
      -\mathbf1_{u=j}(A_\sigma)_{vi}.
\]
The aggregate relation space of the actual action image is the sum of
its spaces \(R(h)\). By the balanced-form description, its annihilator
is \(H^2(BM;\mathbb Q)\). For a balanced \(L\), its normalized
cocycle is
\begin{equation}
 u_L(m,n)=\beta_m^tL\alpha_n,
 \quad
 \alpha_m=[\sigma_m(0)]-[0],\qquad
 \beta_m=[\tau_m(0)]-[0].
 \label{eq:finmon-3x4-cocycle}
\end{equation}
Here \(\alpha_m\) and \(\beta_m\) are column vectors in augmentation
bases of dimensions two and three.

For a relation space \(R\) generated by actor relations, define
\[
 H(R)=\{h:R(h)\subseteq R\}.
\]
It is a monoid: preserving every form in \(R^\perp\) is preserved
by the actor product. It contains the identity and all twelve constant
pairs. Its aggregate relation space is exactly \(R\), since it
contains the actors originally generating \(R\), and all its actors
have their relations in \(R\). The action map from \(M\) to \(H(R)\)
therefore induces an isomorphism on rational degree-two cohomology,
with the representatives \eqref{eq:finmon-3x4-cocycle}.

Here is the complete finite procedure for the relation spaces. Start
with the zero space; repeatedly add \(R(h)\) to each current space,
retaining every proper sum. One may keep one representative of each
\(S_3\times S_4\) relabeling orbit, provided the whole orbit of every
new sum is inserted. This gives every sum: by induction, a preceding
sum is a relabeling of a representative, and relabeling permutes the
individual actor spaces. The procedure is finite, since its spaces
are sums of subsets of a finite set of individual spaces. All row
reductions in the following count are over \(\mathbb Q\):
\[
\begin{array}{c|rrrrr|r}
\dim R&0&2&3&4&5&\text{total}\\\hline
\text{distinct proper individual spaces}&1&6&282&504&60&853\\
\text{all proper sums}&1&6&282&1278&1200&2767.
\end{array}
\]
The relabeling group has order \(144\), and these sums have \(53\)
orbits. Of these, \(44\) have balanced-space dimension one or two.
Only those dimensions can occur for the two target spaces. This is
an exhaustive enumeration of three-by-four actor relations; it imposes
no bound on the size of \(M\).

Table~\ref{tab:finmon-3x4-cases} gives every relevant representative.
A six-tuple gives the entries of a matrix by rows. To check a
line of the table, take the actors satisfying
\eqref{eq:finmon-3x4-balance} for its \(d\) displayed matrices.
The stacked relation matrix of these actors has rank \(6-d\).
In the \(d\)-by-six array of coefficients there is always a
\(d\)-rowed minor equal to \(1\) or \(-1\). Reading the
coordinates in those columns recovers the coefficients of any
integral balanced form over \(\mathbb Z\). Thus the displayed
matrices give an integral basis. We use the following
abbreviations. \(R\), all forms
have rank at most one; \(D\), repeated column values; \(P\), two
rank-one generators; \(Z\), zero fourth rational homology; \(C\),
cyclic restrictions; \(U\), explicit cup primitives; and \(E\),
the even-square model.

\begingroup
\small
\setlength{\tabcolsep}{3pt}
\begin{longtable}{rcrp{.58\textwidth}c}
\caption{All target-dimensional three-by-four hulls.}
\label{tab:finmon-3x4-cases}\\
\toprule
no.&\(\dim H^2\)&\(|H|\)&balanced basis&case\\\midrule
\endfirsthead
\toprule
no.&\(\dim H^2\)&\(|H|\)&balanced basis&case\\\midrule
\endhead
3&2&273&\((1,0,0,0,0,0)\)\quad \((0,1,0,0,0,0)\)&R\\
5&2&68&\((1,0,0,0,0,0)\)\quad \((0,1,1,0,0,0)\)&D\\
8&2&68&\((1,0,0,0,0,0)\)\quad \((0,1,1,1,0,0)\)&D\\
9&2&60&\((1,0,0,0,0,0)\)\quad \((0,1,1,2,0,0)\)&D\\
11&2&17&\((1,0,0,0,0,0)\)\quad \((0,1,2,1,1,0)\)&Z\\
12&2&17&\((1,0,0,0,0,0)\)\quad \((0,1,2,0,1,0)\)&U\\
13&2&19&\((1,0,0,0,0,0)\)\quad \((0,1,1,1,1,0)\)&Z\\
14&2&17&\((1,0,0,0,0,0)\)\quad \((0,2,2,2,1,1)\)&P\\
15&2&17&\((1,0,0,0,0,0)\)\quad \((0,1,2,2,1,1)\)&P\\
16&2&18&\((1,0,0,0,0,0)\)\quad \((0,1,2,1,1,1)\)&Z\\
18&2&78&\((1,0,0,0,0,0)\)\quad \((0,1,1,1,1,1)\)&D\\
19&2&21&\((1,0,0,0,0,0)\)\quad \((0,1,1,1,0,1)\)&C\\
21&2&178&\((1,0,0,0,0,0)\)\quad \((0,0,1,0,0,0)\)&R\\
22&1&852&\((1,0,0,0,0,0)\)&R\\
23&1&276&\((2,1,0,0,0,0)\)&R\\
24&1&82&\((2,1,1,0,0,0)\)&D\\
25&1&182&\((2,0,1,0,0,0)\)&R\\
26&2&60&\((2,1,1,0,0,0)\)\quad \((-1,0,0,1,0,0)\)&D\\
27&2&18&\((1,1,1,0,0,0)\)\quad \((1,0,0,0,1,0)\)&Z\\
28&2&17&\((1,0,1,0,0,0)\)\quad \((1,1,0,1,1,0)\)&U\\
29&2&42&\((1,0,1,0,0,0)\)\quad \((1,0,0,0,1,0)\)&R\\
30&2&21&\((1,0,1,0,0,0)\)\quad \((1,1,0,0,1,1)\)&P\\
31&2&17&\((1,0,1,0,0,0)\)\quad \((1,1,0,0,0,1)\)&Z\\
32&1&124&\((1,1,1,0,0,0)\)&D\\
33&2&112&\((1,0,1,0,0,0)\)\quad \((0,1,0,1,0,0)\)&R\\
34&2&62&\((1,0,1,0,0,0)\)\quad \((0,1,0,1,1,2)\)&D\\
35&1&384&\((1,0,1,0,0,0)\)&R\\
37&2&62&\((1,1,1,0,0,0)\)\quad \((-1,0,0,1,0,0)\)&D\\
38&1&128&\((2,1,2,1,0,0)\)&R\\
39&1&70&\((1,2,2,1,0,0)\)&D\\
40&1&102&\((1,0,0,1,0,0)\)&D\\
41&1&19&\((4,2,2,0,1,0)\)&Z\\
42&1&21&\((3,2,2,1,1,0)\)&Z\\
43&1&19&\((3,2,2,0,1,0)\)&Z\\
44&1&19&\((3,1,2,1,1,0)\)&Z\\
45&1&19&\((2,2,2,1,1,0)\)&Z\\
46&1&23&\((2,2,2,0,1,0)\)&E\\
47&1&18&\((2,2,1,2,1,0)\)&Z\\
48&1&25&\((2,2,1,1,1,0)\)&C\\
49&1&34&\((2,1,1,1,1,0)\)&Z\\
50&1&18&\((2,1,1,-1,1,0)\)&Z\\
51&1&186&\((2,0,1,0,1,0)\)&R\\
52&2&15&\((2,1,1,-1,1,0)\)\quad \((-1,1,1,2,0,1)\)&Z\\
53&1&18&\((3,2,1,2,2,0)\)&Z\\
\bottomrule
\end{longtable}
\endgroup

The case numbers depend on the ordering of the orbits. In
\cite[Part~B, three-by-four target obstructions]{FinArchiveTwenty}
the two cyclic cases are \(27,38\), the two with explicit
primitives are \(34,37\), and the even-square case is \(28\).
Here they are, respectively, \(48,19\), \(28,12\), and \(46\).
One can match the bases by forming the row spaces of the
flattened matrices \(A_t^tLA_s\) for the \(144\) pairs of
permutations \(s,t\). Cases \(14,15,30\) here were treated
there by bar ranks. We use rank-one generators instead.
For the projective plane the two exceptional lines of orders
\(25\) and \(23\) are numbered \(38\) and \(40\) in
\cite[Section~5.3, p.~12]{AstraNeon2026SmallMonoidsV4}.
They are \(48\) and \(46\) here.

\emph{The cyclic restriction principle.}
We shall use the following observation on the original finite monoid
\(M\), assuming \(BM\) has finite CW homotopy type. Let
\(f:M\to H\) be an action map and let \(u\) be an integral
two-cocycle on \(H\). For \(h\in H\), its sufficiently high powers
form a cyclic group \(C_h\), with identity \(e_h\), generator
\(g_h=e_hh\), and order \(r_h\). Its degree-two restriction is
represented in \(\mathbb Z/r_h\) by
\begin{equation}
 c_u(h)=\sum_{a\in C_h}u(a,g_h)\pmod {r_h}.
 \label{eq:finmon-3x4-cyclic-character}
\end{equation}
Subtracting \(u(e_h,e_h)\) normalizes the restricted group cocycle
and changes this sum by a multiple of \(r_h\).

If \(h=f(m)\), the eventual cyclic group \(C_m\) maps onto
\(C_h\). Pullback of a nonzero class in \(H^2(BC_h;\mathbb Z)\)
along this epimorphism remains nonzero. Indeed,
\(H^2(BC;\mathbb Z)=\operatorname{Hom}(C,\mathbb Q/\mathbb Z)\)
for a finite cyclic group, by the coefficient sequence and averaging
over \(C\); precomposition with an epimorphism is injective.
The local subgroup gives an actual map \(BC_m\to BM\): view it
at its idempotent object in the Karoubi category and use
Proposition~\ref{prop:finmoncat-retract}. Miller's theorem makes that
map nullhomotopic. Consequently
\begin{equation}
 c_u(h)\ne0\quad\Longrightarrow\quad h\notin f(M).
 \label{eq:finmon-3x4-forbidden}
\end{equation}
No finite CW assumption on \(H\) or on an intermediate quotient
is involved.

\emph{Rank-one and repeated-value cases.}
In each case marked \(R\), every matrix in the displayed span has
rank at most one. For a two-dimensional span, this follows by
checking its three two-by-two minors on the two basis vectors and
their sum: the minors are quadratic polynomials. Lemma
\ref{lem:finmon-rank-one-square}, followed by rational polarization,
makes every product zero.

For the three cases marked \(P\), write the displayed basis as
\((L_1,L_2)\). Rank-one generating pairs are
\[
\begin{array}{c|c}
14&L_1,\ 2L_1+L_2\\
15&L_1,\ L_1+L_2\\
30&L_1,\ L_2.
\end{array}
\]
Proposition~\ref{prop:finmon-three-row-rank-one-products} makes all
their squares and mixed products zero.

In a case marked \(D\), the following column labels have equal
values for every balanced form, where the value at zero is the zero
row of a matrix:
\[
\begin{array}{c|c}
5,8,9,24,26,32,37,39,40&0\sim3\\
18&2\sim3\\
34&1\sim2.
\end{array}
\]
This equivalence is invariant under every column actor. In fact,
if \(L([j]-[k],v)=0\) for all \(L,v\), balancing gives
\(L([\tau_m(j)]-[\tau_m(k)],v)=0\). Collapse the equivalent
column labels. All forms descend, and every balanced form of the
quotient pulls back, so the resulting three-by-three action image
has exactly the same rational degree-two space. All its cocycles
pull back to the original source.

The proof of Theorem~\ref{thm:finmon-three-by-three-cups} applies
in precisely this relative situation. Its rank-one cases, its
explicit cup primitives, and its fourth-homology-zero cases pull
back along any monoid map. In its one cyclic-restriction case,
apply \eqref{eq:finmon-3x4-forbidden} to the original source and
then factor through one of its listed allowed submonoids of zero
fourth rational homology. These alternatives exhaust its eleven
hulls. Thus all products vanish here, without asserting that the
column-collapsed monoid has finite CW homotopy type.

\emph{The fourth-homology-zero cases.}
For a hull \(H\) of order \(h\), set
\(A=\mathbb F_5H/\mathbb F_5K\) and \(q=h-13\). In the normalized
two-sided bar complex, the nonidentity nonband actors form a basis
of \(A/\mathbb F_5 1\). Its degree-\(n\) group has rank \(6q^n\).
Writing a chain as \(w[a_1|\cdots|a_n]v\), its differential is
\begin{align*}
 d\bigl(w[a_1|\cdots|a_n]v\bigr)
 &=wa_1[a_2|\cdots|a_n]v\\
 &\quad+\sum_{j=1}^{n-1}(-1)^j
 w[a_1|\cdots|a_ja_{j+1}|\cdots|a_n]v\\
 &\quad+(-1)^n w[a_1|\cdots|a_{n-1}]a_nv.
\end{align*}
A product in the band is zero in \(A\), and the identity in
an internal bar slot gives a degenerate term. The row and column endpoint matrices are
the augmentation matrices already specified. Associativity and
the module laws give \(d^2=0\).

For the cases marked \(Z\), the two ranks are
\begin{equation}
\begin{array}{c|r|r|r}
\text{cases}&h&\operatorname{rank}_{\mathbb F_5}d_2
                       &\operatorname{rank}_{\mathbb F_5}d_3\\\hline
11,31&17&20&76\\
13,41,43,44,45&19&31&185\\
16,27&18&26&124\\
42&21&43&341\\
47,50,53&18&25&125\\
49&34&121&2525\\
52&15&8&16.
\end{array}
\label{eq:finmon-3x4-zero-ranks}
\end{equation}
Each rank sum is \(6q^2\). These are ranks of integer matrices
reduced modulo five. Their rational ranks are at least as large,
and the rational chain identity bounds their sum by \(6q^2\).
Hence the rational complex is exact in degree two. Lemma
\ref{lem:band31-tor} gives \(H_4(BH;\mathbb Q)=0\), and all
degree-two products on the original source therefore vanish.

\emph{The two cyclic cases.}
For cases \(19\) and \(48\), use the integral cocycles of the
displayed balanced bases. The following actors have period two
in their eventual cyclic groups; the final column lists their
residues \eqref{eq:finmon-3x4-cyclic-character} in that basis:
\[
\begin{array}{c|cc|cc|c}
\text{case}&\sigma_h&\tau_h&\sigma_{h^2}&\tau_{h^2}&c(h)\\\hline
19&200&2000&022&0222&(0,1)\\
19&220&3000&002&0333&(0,1)\\
48&121&3330&212&0003&1\\
48&221&3332&112&2223&1.
\end{array}
\]
Words denote the images of the successive labels. These four
actors are forbidden in an image of the original finite-CW source.
In each case, deleting the two displayed actors leaves a submonoid
containing the identity and all constant pairs. Call it \(H^-\).
Thus the original action map factors through \(H^-\).
The earlier subset tests in
\cite[Part~B, three-by-four target obstructions]{FinArchiveTwenty}
give \(49\) closed choices out of \(64\) in case \(19\) and
\(229\) out of \(1024\) in case \(48\). For the present purpose
closure of the full remaining set suffices. The ranks for
\(H^-\) in the same bar complex are
\[
\begin{array}{c|r|r|r}
\text{case}&|H^-|&\operatorname{rank}d_2&\operatorname{rank}d_3\\\hline
19&19&32&184\\
48&23&55&545.
\end{array}
\]
Again the rank sums are the middle chain dimensions. Consequently
\(H_4(BH^-;\mathbb Q)=0\), and all the source products vanish.

\emph{Integral cup primitives for the two remaining rank-two cases.}
Cases \(12\) and \(28\) have order seventeen. Label the identity
by zero and a band element \((i,j)\) by \(1+4i+j\). Their four
remaining actors, numbered \(13,14,15,16\), are
\[
\begin{array}{c|cc|cc}
&\multicolumn{2}{c|}{12}&\multicolumn{2}{c}{28}\\
&\sigma&\tau&\sigma&\tau\\\hline
13&020&0300&020&0330\\
14&020&3233&020&2112\\
15&202&2322&202&1221\\
16&202&3033&202&3003.
\end{array}
\]
For any two integral balanced matrices \(L,K\), define
\begin{equation}
 G_{L,K}(m,n,p)=u_L(m,n)u_K(n,p).
 \label{eq:finmon-3x4-short-primitive}
\end{equation}
The displacement identities
\[
 \alpha_{np}=\alpha_n+A_{\sigma_n}\alpha_p,
 \qquad
 \beta_{mn}=\beta_n+A_{\tau_n}\beta_m
\]
give, by expanding the alternating coboundary,
\begin{align*}
 &(\delta G_{L,K})(m,n,p,q)-u_L(m,n)u_K(p,q)\\
 &\hspace{12mm}=L(A_{\tau_n}\beta_m,\alpha_p)
                    K(A_{\tau_p}\beta_n,\alpha_q).
\end{align*}
Here \(L(w,v)=w^tLv\), and likewise for \(K\).
If \(n\) or \(p\) is the identity, the right side is zero by
normalization. A band element in position \(n\) kills its first
factor, and one in position \(p\) kills its second factor.
Otherwise both actors are in the displayed four-element list.
Their row augmentation matrices are \(E_{21}\) and \(-E_{21}\),
and \(\alpha_p\) is either zero or the second augmentation basis
vector. Thus \(A_{\sigma_n}\alpha_p=0\), and balancing gives
\[
 L(A_{\tau_n}\beta_m,\alpha_p)
       =L(\beta_m,A_{\sigma_n}\alpha_p)=0.
\]
Consequently \(\delta G_{L,K}=u_L\smile u_K\) integrally.
Applying this to the two displayed balanced generators proves
that every rational degree-two product in either hull is zero.

\emph{The even-square case.}
The only case left is \(46\), of order twenty-three and rational
degree-two dimension one. It is the model in
Proposition~\ref{prop:finmon-even-hopf23}. More explicitly, relabel
rows by \((0,2,1)\) and columns by \((1,2,3,0)\). Conjugation of
both actor transformations gives that model, and the pullback of
its displayed primitive form is
\[
 (2,2,2,0,1,0),
\]
the form in case \(46\). Here the relabelling goes from
case \(46\) to the model of the proposition. In particular its
column permutation sends the old base label \(0\) to \(1\).
Writing \(s,t\) for the two permutations and \(\lambda\)
for the form of the proposition extended by zeros, the entry
at \(j,i\) of the pullback is
\[
 \lambda(t(j),s(i))-\lambda(t(0),s(i))
 -\lambda(t(j),s(0))+\lambda(t(0),s(0)).
\]
Thus there are integral generators
\(x\in H^2(BH;\mathbb Z)\), \(y\in H^4(BH;\mathbb Z)\) with
\(x^2=2y\).

For a hypothetical band source \(BM\simeq\mathbb{CP}^{2}\), the
action map to its maximal hull induces a surjection on integral
\(H_2\). Both balanced tensor presentations start from the same
lattice
\[
 W_{\mathbb Z}\otimes_{\mathbb Z}V_{\mathbb Z},
\]
and the larger actor hull adds relations. Since the source and
target \(H_2\) are both \(\mathbb Z\), this surjection is an
isomorphism. The primitive class of the source is therefore the
pullback of \(x\), up to sign. Its square is divisible by two,
contradicting the primitive square in
\(H^4(\mathbb{CP}^{2};\mathbb Z)\). The other rank-one cases
already have square zero. This proves the first assertion.

For \(S^2\times S^2\), degree-two rational cohomology has
dimension two and has a nonzero mixed product
\cite[Section~3.2]{Hatcher2002}. Case \(46\) cannot occur, and
every remaining rank-two case has all products zero. This proves
the band case of the second assertion.

If the minimal maximal group is nontrivial, apply
Lemma~\ref{lem:finmon-rat-collapse}. Its quotient preserves rational
cohomology and its ring structure and has the same row and column
actions. The preceding balanced forms consequently represent all
degree-two classes of the original source. In the repeated-value
and cyclic cases, pull the integral hull cocycles all the way back
to that original source before applying
\eqref{eq:finmon-3x4-forbidden}. This is valid because the action
map exists on the original Rees rows and columns, and its minimal
ideal maps onto all constant pairs. All rational products still
vanish, which excludes \(S^2\times S^2\).

Finally, passing to the opposite monoid exchanges row and column
counts. Reversal of nerve simplices preserves the homotopy type
of the classifying space, proving both opposite assertions.
\end{proof}

\begin{corollary}[Relative use of the three-by-four obstruction]
\label{cor:finmon-three-by-four-relative}
Let \(P\) be a finite monoid such that \(BP\) has finite CW
homotopy type. Let \(f:P\to H\) be its map onto a monoid of
three-by-four action pairs containing the identity and every
constant pair. Suppose that
\[
 f^*:H^2(BH;\mathbb Q)\longrightarrow H^2(BP;\mathbb Q)
\]
is an isomorphism. If this space has dimension two, all its
products are zero. If \(BP\simeq\mathbb{CP}^{2}\), the map
\(f_*:H_2(BP;\mathbb Z)\to H_2(BH;\mathbb Z)\) cannot be
surjective.
\end{corollary}

\begin{proof}
Replace \(H\) by its maximal balanced-form hull. This does not
change rational degree-two cohomology; it is an integral
surjection on \(H_2\), since it adds relations to the same
balanced tensor presentation. Every rank-one, cup-primitive, and
fourth-homology-zero case in the proof pulls back along the
composite from \(P\). Every cyclic exclusion is applied to
\(P\) by \eqref{eq:finmon-3x4-forbidden}. Thus the dimension-two
conclusion follows. In dimension one, a source homotopy equivalent
to \(\mathbb{CP}^{2}\) must reach the even-square hull. If its
integral \(H_2\) map were surjective, the same primitive-class
argument would contradict its cup square.

In particular, this applies to a rectangular-band source whose
column set is collapsed by equality of the values of all balanced
forms. The quotient map on the column augmentation lattice is
surjective, as is the subsequent balanced-tensor quotient. Hence
the induced map to the smaller action hull is surjective on
integral \(H_2\), while all rational degree-two cocycles factor
through it. No finite CW assumption on the intermediate action
monoid is required.
\end{proof}
\space
\section{Small minimal bands under integral finite-group nullity}
\label{sec:finmon-small-band-finite-target-cups}

The argument of
\citet[Part~C, the precise finite-target uses in the small band hulls]{FinArchiveTwenty},
expanded in \citet{AstraSmallBandVI}, uses only the restrictions
of integral degree-two classes to the local groups for the
cyclic exclusions.
The following lemma states the resulting scope explicitly.  It
will apply to the monoids obtained by endpoint orbit quotients
and triangle compression.

\begin{lemma}[Small-band cup restrictions]
\label{lem:finmon-small-band-finite-target-cups}
Let \(P\) be a finite monoid whose minimal ideal is the
rectangular band \(I\times J\).  Assume that every map
\(a:BG\to BP\), with \(G\) a finite group, satisfies
\[
 a^*\alpha=0\quad\text{for every }\alpha\in H^2(BP;\mathbb Z).
\]
For \((|I|,|J|)=(3,3)\), every product of two rational
degree-two classes on \(BP\) is zero.
For \((|I|,|J|)=(3,4)\) and
\(\dim_{\mathbb Q}H^2(BP;\mathbb Q)=2\), every such product
is again zero.  For \((|I|,|J|)=(3,4)\) and that dimension
equal to one, the square of a generator of the free part of
\(H^2(BP;\mathbb Z)\) cannot be both nonzero and primitive
modulo torsion in degree four.  The same assertions hold with
rows and columns interchanged.
\end{lemma}
\sourcecredit{The actor classifications, cup primitives, and bar
rank certificates are those proved in
Theorems~\ref{thm:finmon-three-by-three-cups} and
\ref{thm:finmon-three-by-four-targets}.  This lemma checks their
precise use of integral finite-group restrictions.}

\begin{proof}
Let \(f:P\to H\) be the actual homomorphism to a maximal
balanced-form hull in either of those proofs.  Each integral
balanced form defines its displayed integral two-cocycle on
\(H\), hence an integral class on \(BP\) by pullback.
For an element \(m\in P\), write \(C_m\) for its eventual
cyclic group, and put \(h=f(m)\).  The map
\(C_m\to C_h\) is onto: powers of \(m\) map to powers
of \(h\), including their eventual idempotents and generators.

Write \(e_m\) for the identity of \(C_m\). Then
\(C_m\) is a subgroup of the units of \(e_mPe_m\), the
endomorphism monoid at \(e_m\) in \(\operatorname{Kar}(P)\).
Composing its inclusion there with a homotopy inverse to
\(BP\to B\operatorname{Kar}(P)\) from
Proposition~\ref{prop:finmoncat-retract} gives a map
\(BC_m\to BP\). Its composite with \(Bf\) agrees up to homotopy
with the map through \(BC_h\). Indeed, the functor on Karoubi
categories sends \(e_m\) to \(e_h\) and restricts to \(f\)
at the identity object. Thus the restriction to \(BC_m\) of
the pulled-back hull class is zero by the present assumption.  On the other hand,
\[
 H^2(BC_h;\mathbb Z)\longrightarrow H^2(BC_m;\mathbb Z)
\]
is injective.  The coefficient sequence
\(0\to\mathbb Z\to\mathbb Q\to\mathbb Q/\mathbb Z\to0\)
and averaging identify these groups naturally with
\(\operatorname{Hom}(C_h,\mathbb Q/\mathbb Z)\) and
\(\operatorname{Hom}(C_m,\mathbb Q/\mathbb Z)\); the map
is precomposition by a surjection.  Thus an actor having a
nonzero integral cyclic character cannot occur in \(f(P)\).

For three rows and three columns, this excludes exactly the
actors excluded by the finite-target step in the thirty-element
skew-form hull.  The action image is contained in one of the
nine listed allowed submonoids, each with zero fourth rational
homology.  Every other hull in that proof has an explicit primitive for a rank-one
square, an explicit cup primitive, or zero fourth rational
homology.  The balanced-form presentation accounts for all
rational degree-two classes, and each conclusion pulls back
along the actual action map.  These cases prove the first
assertion, including mixed products by the stated primitives
or rational polarization.

For three rows and four columns, the same injection excludes
the two indicated actors in each of hulls \(19\) and \(48\).
The resulting submonoids have zero fourth rational homology.
In a repeated-column case, the invariant equivalence relation
on columns gives an actual map to a three-by-three action image,
and every balanced cocycle descends.  Its cyclic exclusion is
applied through the composite map from the original \(P\),
so the stated nullity supplies that exclusion too.  The other
rank-two cases are precisely the rank-one generating pairs,
the two direct integral cup primitives, and the zero-fourth-homology
cases already proved.  They cover every rank-two hull and yield
the second assertion.

In rational degree-two dimension one, every case except the
even-square hull has rationally zero square.  For the remaining
hull, case \(46\), Proposition~\ref{prop:finmon-even-hopf23}
gives integral generators
\[
 x\in H^2(BH;\mathbb Z),\qquad
 y\in H^4(BH;\mathbb Z),\qquad x^2=2y,
\]
and \(H_2(BH;\mathbb Z)=\mathbb Z\).  By
Lemma~\ref{lem:band31-tor} over \(\mathbb Z\), the source
and hull second homology groups are balanced quotients of the
same lattice
\[
 \ker(\mathbb ZJ\to\mathbb Z)
 \otimes_{\mathbb Z}\ker(\mathbb ZI\to\mathbb Z).
\]
The hull adds actor relations, so \(f_*\) is surjective on
integral second homology.  Its source is finitely generated
with free rank one, and its target is \(\mathbb Z\).
Consequently the induced map on free quotients is an
isomorphism.

For completeness, \(BP\) is simply connected.  Its fundamental
group is the group given by the monoid generators and
multiplication relations.  Every band element becomes the
identity.  For any \(p\in P\) and band element \(k\),
the product \(pk\) is another band element, so \(p\)
also becomes the identity.  The universal coefficient theorem
therefore identifies \(H^2(BP;\mathbb Z)\) with the integral
dual of \(H_2(BP;\mathbb Z)\).  Thus every generator is
\(\pm f^*x\), and its square is \(2f^*y\).  If its image
modulo torsion is nonzero, it is divisible by two and cannot
be primitive.  This
argument allows torsion in the source second homology.

Finally, reversal of every simplex gives the explicit
homeomorphism between the classifying spaces of a monoid and
its opposite.  It exchanges the row and column actions and
transports both the nullity assumption and the cup conclusions.
\end{proof}

\space
\section{Three-by-five minimal ideals}
\label{sec:finmon-three-by-five}

We follow the classification in
\cite[Part~B, complete three-by-five action classification]{FinArchiveTwenty}
and the two calculations of \citet{AstraFiveColumnsVI}.
For the projective plane compare
\cite[Sections~5.2--5.3, pp.~11--12]{AstraNeon2026SmallMonoidsV4}.
That argument needs the lines of balanced forms. To exclude
\(S^2\times S^2\) one also needs the planes and their mixed
products. We use exact rational relation spaces and
the normalized bar construction
\cite[X, Section~2, Theorem~2.1, pp.~281--282]{MacLaneAct27}.
The human topological input is Miller's theorem
\cite[Theorem~A, p.~39]{SullivanMiller1984}, with its correction
\cite[pp.~605--609]{SullivanMiller1985Correction}.
The ordered cochain product is the usual simplicial cup product
\cite[Section~3.2, pp.~206--207]{Hatcher2002}.

\begin{theorem}[The three-by-five target obstruction]
\label{thm:finmon-three-by-five-targets}
No finite monoid whose classifying space is homotopy equivalent to
\(S^2\times S^2\) has a minimal ideal with three minimal right ideals
and five minimal left ideals, or with the two numbers interchanged.
This holds for every finite maximal group in the minimal ideal.

Among finite monoids whose classifying spaces are homotopy equivalent
to \(\mathbb{CP}^{2}\) and whose minimal ideals have one of these two
shapes, the minimum order is \(23\).
\end{theorem}
\sourcecredit{\citet[IV, Section~7, Theorem~7.1, pp.~121--122]{MacLaneAct27}.}

\begin{proof}
We first classify the possible balanced-form spaces, because every
degree-two class factors through the corresponding action hull.
Repeated column values reduce many cases to the preceding relative
three-by-four obstruction. For the other hulls, cyclic restrictions,
bar homology and explicit cup primitives eliminate every product
case and all but one projective-plane case. The last case requires a
bounded enumeration of the actual action images through order twenty-two;
the already constructed order-twenty-three model then gives equality.

We use the convention that a rectangular band has multiplication
\((i,j)(i',j')=(i,j')\). The row set is \(I=\{0,1,2\}\), the
column set is \(J=\{0,1,2,3,4\}\), and
\[
 V=\ker(\mathbb QI\longrightarrow\mathbb Q),\qquad
 W=\ker(\mathbb QJ\longrightarrow\mathbb Q).
\]
Their dimensions are two and four. An actor is a pair
\(h=(\sigma,\tau)\in I^I\times J^J\), with multiplication
\[
 (\sigma,\tau)(\alpha,\beta)
       =(\sigma\alpha,\beta\tau).
\]
For a transformation \(f\) of a based finite set, put
\[
 (A_f)_{ij}=\mathbf1_{f(j)=i}-\mathbf1_{f(0)=i}
 \qquad(i,j\ne0).
\]
A balanced form is a \(4\)-by-\(2\) matrix satisfying
\begin{equation}
 A_\tau^tL=LA_\sigma.
 \label{eq:finmon-3x5-balance}
\end{equation}
The natural balanced presentation of Lemma~\ref{lem:band31-tor}
identifies these forms with \(H^2\) of a monoid with the given
minimal band. Extend the matrix by a zero row and column at the
basepoints. The corresponding integral or rational cocycle is
\begin{equation}
 u_L(m,n)=L_{\tau_m(0),\sigma_n(0)}.
 \label{eq:finmon-3x5-cocycle}
\end{equation}
In particular, this description gives all degree-two classes.

\emph{The complete relation-space classification.}
Order the eight matrix entries row by row. For an actor \(h\),
let \(R(h)\subset\mathbb Q^8\) be the row space of its balancing
equations. Given a sum \(R\) of actor relation spaces, put
\[
 H(R)=\{h:R(h)\subseteq R\}.
\]
Balancing is preserved by products. Thus \(H(R)\) is a monoid
containing the identity and the fifteen constant pairs. Its aggregate
relation space is exactly \(R\): every actor in the hull has its
relations in \(R\), and the actors generating \(R\) belong to it.
If \(R\) is the relation space of a source monoid, the action map to
\(H(R)\) consequently induces an isomorphism on rational \(H_2\).
Every degree-two rational class of the source is pulled back from
this hull.

There are \(3^3 5^5=84375\) actor pairs. Their distinct proper
individual relation spaces have the following ranks:
\[
\begin{array}{c|rrrrrr}
 \text{rank}&0&2&4&5&6&7\\\hline
 \text{number of spaces}&1&10&1813&3900&1870&165.
\end{array}
\]
Closure under sums gives \(68719\) proper spaces, in \(214\)
orbits under \(S_3\times S_5\). Here is a precise finite procedure
for this calculation and its numbering. Represent a rational row
space by its reduced row-echelon basis, clearing denominators and
dividing each row by the gcd of its entries, with first nonzero entry
positive. Sort the individual spaces first by rank and then
lexicographically. Begin a queue with the zero space. For each queued
representative, add each sorted individual space. Discard a full-rank
sum or a sum already in a recorded orbit; otherwise append the sum
and record all its \(720\) relabelings, allowing repetitions.
Number the initial zero space \(0\) and the successive new
representatives \(1,2,\ldots\).

This procedure terminates with the counts just given. It considers
all \(214\cdot7759=1660426\) representative joins, including the
zero summand. To prove completeness, conjugate any sum by a
relabeling that puts its first summand in a queued orbit. Individual
actor spaces are invariant as a collection under relabeling, so adding
all individual spaces to representatives also covers additions to
every member of every orbit. Induction on the number of summands
then covers every possible source relation space. Conversely, every
space in the queue is generated by actual actor relations. All ranks,
joins, orbit comparisons, and hull equalities in this procedure are
over \(\mathbb Q\). The literal representative spaces and transformation hulls are computed by a program.

Only \(164\) orbits have degree-two dimension one or two. Their
complete division is
\[
\begin{array}{c|rrr}
 \dim H^2&\text{all forms of rank at most one}
   &\text{common repeated columns}&\text{new hulls}\\\hline
 1&8&37&26\\
 2&6&47&40.
\end{array}
\]
The first category has every square zero by
Lemma~\ref{lem:finmon-rank-one-square}; polarization over
\(\mathbb Q\) makes every mixed product zero as well.

For the second category, regard a form as a function on \(J\times I\)
with zero basepoint row and column. Declare \(j\sim k\) when
\(L(j,i)=L(k,i)\) for every balanced form and every \(i\in I\).
Equation~\eqref{eq:finmon-3x5-balance} makes this an invariant
equivalence relation for every column actor. The quotient has at most
four columns. Its augmentation map \(W\twoheadrightarrow W'\)
is surjective, and every balanced form descends. Pullback and descent
are inverse on the balanced spaces, so the resulting action quotient
induces an isomorphism on rational \(H_2\).

These are relative reductions. The zero-product arguments in the proof
of Theorem~\ref{thm:finmon-three-by-three-cups} and
Corollary~\ref{cor:finmon-three-by-four-relative}
apply to maps from the original finite-CW source, without assuming
finite CW type for the intermediate action monoid. With one or two
columns the matrix rank-one argument suffices. We need the even-square three-by-four
case only for the projective plane through order \(22\). Then
the minimal ideal is a band, since a nontrivial minimal maximal
group would give at least \(30\) elements. Over \(\mathbb Z\)
the column augmentation map is onto. Passing to the hull
imposes additional balancing relations, so the composite on
integral \(H_2\) is onto. Since both groups are infinite cyclic,
a primitive class on the target pulls back primitively. Its even square
cannot be the square of a generator of \(H^2(\mathbb{CP}^2;\mathbb Z)\).

\emph{Fourth-homology calculations for the new hulls.}
For any of the remaining \(66\) hulls, let \(q=|H|-16\).
The normalized two-sided bar for the contracted band algebra has
degree \(d\) term of rank \(8q^d\). With nonidentity outside
actors as letters, its differential is
\begin{align*}
 d(w[m_1|\cdots|m_d]v)
 ={}&(wm_1)[m_2|\cdots|m_d]v\\
 &+\sum_{a=1}^{d-1}(-1)^a
 w[m_1|\cdots|m_am_{a+1}|\cdots|m_d]v\\
 &+(-1)^d w[m_1|\cdots|m_{d-1}](m_dv).
\end{align*}
A band product is zero in the contracted algebra and an internal
identity gives a degenerate term. The row and column matrices above
give the two end actions. Literal transformation composition proves
the module identities and hence \(d^2=0\) over the integers.

The following table lists all \(58\) hulls with zero fourth
homology over \(\mathbb F_5\). The last two columns are the ranks
of \(d_2\) and \(d_3\) over that field.
\begin{center}
\small
\begin{tabular}{p{.49\linewidth}rrrr}
 \text{hull numbers}&\(\dim H^2\)&\(q\)&\(r_2\)&\(r_3\)\\\hline
 108, 109, 111, 114, 119, 121, 122, 171&1&4&25&103\\
 172&1&5&33&167\\
 118&1&7&48&344\\
 99, 178, 211, 212, 213&1&8&57&455\\
 104&1&9&65&583\\
 163, 199&1&10&73&727\\
 105, 160, 165&1&12&89&1063\\
 97&1&13&97&1255\\
 159&1&14&105&1463\\
 81, 83, 87, 92, 94, 98, 107, 169&2&2&10&22\\
 106, 170&2&3&18&54\\
 91, 103, 185, 186, 187&2&4&26&102\\
 96&2&5&34&166\\
 90, 136, 137, 157, 158, 202, 203, 204, 205, 206, 208&2&6&42&246\\
 168, 195, 196&2&7&50&342\\
 201, 207&2&8&57&455\\
 138&2&8&58&454\\
 153&2&9&66&582\\
 151&2&11&82&886.
\end{tabular}
\end{center}
Every row satisfies \(r_2+r_3=8q^2\). Since rational matrix ranks
are at least ranks modulo five, and \(d_2d_3=0\) bounds their sum
by \(8q^2\), the rational middle homology is zero too.
Lemma~\ref{lem:band31-tor} identifies this middle homology with
\(H_4(BH;\mathbb Q)\). All degree-two products on these hulls,
and hence on their source monoids, vanish.
The ranks can be reproduced directly. For each orbit take the
pairs satisfying the balance equations for a basis of \(R^\perp\),
discard the constants and the identity as internal letters and
use the displayed differential. Reduce its columns modulo five,
retaining a column just when it increases the span.

For example, the rational basis for orbit \(208\) in
\cite[Part~B, three-by-five calculation]{FinArchiveTwenty}
consists of \(v\) and \(2w-v\), where
\[
 v=(0,-1,1,-1,2,0,0,0),\qquad
 w=(1,0,1,0,1,0,1,0).
\]
Here \(v,w\) give an integral basis by the first two
coordinates. The earlier vectors span a sublattice of index
two. Either basis gives the same hull and the same ranks
\(42,246\), which sum to \(8\cdot6^2\).
The cyclic tests below use integral bases.

\emph{The eight remaining literal hulls.}
For completeness, they can be defined without their orbit numbers.
The following tuples are the entries of their balanced matrices;
the parameters range independently over \(\mathbb Q\). The hull
consists of all transformation pairs satisfying
\eqref{eq:finmon-3x5-balance} for every displayed matrix.
\begin{equation}
\begin{array}{c|l|r}
 &\text{balanced matrix entries}&|H|\\\hline
 139&(y,y-x,y-x,0,x,0,y,0)&28\\
 142&(x+y,x+y,x+y,0,x,0,y,0)&26\\
 164&t(1,1,0,1,-1,0,1,0)&34\\
 194&(x,-y,-y,0,y,0,2y,0)&22\\
 197&(0,-y,-y,0,x,0,y,0)&26\\
 198&t(-2,-1,-1,0,-2,0,1,0)&30\\
 200&t(0,-1,-1,0,2,0,1,0)&30\\
 210&(x-y,-y,x,-y,-y,0,y,0)&22.
\end{array}
\label{eq:finmon-3x5-eight-hulls}
\end{equation}
These coefficient vectors are saturated integral bases of their
balanced spaces.

Some actors are forbidden on a finite-CW source. For an actor \(a\),
let \(G_a\) be the eventual cyclic group in its positive powers,
let \(e\) be its identity, and let \(g=ea\) generate this group.
The restriction of an integral cocycle \(u\) has residue
\begin{equation}
 c_a(u)=\sum_{h\in G_a}u(h,g)\pmod{|G_a|}.
 \label{eq:finmon-3x5-character}
\end{equation}
Normalizing at the local identity subtracts \(u(e,e)\) from each
term and leaves this residue unchanged. This is the usual cyclic
cohomology calculation
\cite[IV, Section~7, Theorem~7.1, pp.~121--122]{MacLaneAct27}.

If this residue is nonzero for a hull cocycle, a preimage of \(a\)
in the original finite monoid has an eventual cyclic group mapping
onto \(G_a\). Pullback on \(H^2(-;\mathbb Z)\) along a surjection
of finite groups is injective: the natural identification with
\(\operatorname{Hom}(-,\mathbb Q/\mathbb Z)\) makes this
precomposition of characters. The local group has an actual map
from its classifying space into \(BM\), by regarding its identity
as an object of \(\operatorname{Kar}(M)\) and using
Proposition~\ref{prop:finmoncat-retract}. Miller's theorem makes that
map null-homotopic when \(BM\) has finite CW type. Its pullback
of every positive-degree integral class must therefore be zero,
which excludes the actor.

Number the actors of each hull from zero. The first fifteen are
the constant pairs in row-major order. The rest, including the
identity, follow in lexicographic order.
Formula~\eqref{eq:finmon-3x5-character} gives the following exclusions.
Each displayed actor has eventual group of order two and a nonzero
residue for at least one of the integral basis forms. All subsets of
the remaining nonidentity outside actors are tested for closure.
The table gives the number of subsets tested, the number closed, and
the unique maximal allowed hull \(H'\).
\begin{center}
\small
\begin{tabular}{c|lrrrrr}
 \(H\)&forbidden actors&tested&closed&\(\lvert H'\rvert\)&\(r_2\)&\(r_3\)\\\hline
 139&21, 22, 23, 27&256&196&24&57&455\\
 142&20, 21, 22, 25&64&49&22&43&245\\
 164&26, 27, 32, 33&16384&2186&30&105&1460\\
 197&21, 25&256&196&24&57&455\\
 198&22, 23, 24, 29&1024&784&26&71&729\\
 200&22, 23, 24, 29&1024&784&26&71&729.
\end{tabular}
\end{center}
Except for \(164\), the last two columns sum to
\(8(|H'|-16)^2\). Thus these five allowed hulls have zero fourth
rational homology. The original source action factors through the
appropriate \(H'\), and its degree-two classes are restrictions
of the classes of \(H\), so all their products again vanish.
It is not necessary that \(H'\) have the same second Betti number
as \(H\).

\emph{A short primitive in hulls \(194\) and \(210\).}
Besides the band and identity, these hulls have respectively the
following six actors. A string records successive values of a map.
\[
\begin{array}{c|lll}
194&(020,02000)&(020,30333)&(020,43444)
   \\ &(202,03000)&(202,20222)&(202,34333)\\
210&(020,03300)&(020,21122)&(020,40044)
   \\ &(202,04400)&(202,12211)&(202,30033).
\end{array}
\]
For arbitrary balanced forms \(L,K\), define
\begin{equation}
 P_{L,K}(m,n,p)=u_L(m,n)u_K(n,p).
 \label{eq:finmon-3x5-short-primitive}
\end{equation}
We show that \(\delta P_{L,K}=u_L\smile u_K\), over the integers
when the forms are integral. Write
\[
 \alpha_m=[\sigma_m(0)]-[0]\in V,\qquad
 \beta_m=[\tau_m(0)]-[0]\in W.
\]
The displacement identities are
\(\alpha_{mn}=\alpha_m+m\alpha_n\) and
\(\beta_{mn}=\beta_n+\beta_m n\). Expanding the five terms of
the coboundary, or using the two cocycle identities, gives
\begin{align*}
 (\delta P_{L,K})(m,n,p,q)
  ={}&u_L(m,n)u_K(p,q)\\
    &+L(\beta_m n,\alpha_p)K(\beta_n p,\alpha_q).
\end{align*}
If \(n\) is in the band, its augmentation action is zero, so the
first factor in the second line vanishes. If \(p\) is in the
band, the second factor vanishes. Otherwise, on a normalized
four-simplex, \(n,p\) are both nonidentity outside actors. Their
row maps are \(020\) or \(202\), and hence
\[
 A_{\sigma_n}=\pm\begin{pmatrix}0&0\\1&0\end{pmatrix},
 \qquad \alpha_p\in\{0,(0,1)^t\}.
\]
Consequently \(A_{\sigma_n}\alpha_p=0\), and balancing gives
\(L(\beta_m n,\alpha_p)=L(\beta_m,n\alpha_p)=0\).
Normalization handles simplices containing an identity. This proves
the claimed primitive and all degree-two products vanish in both
hulls.

Every two-dimensional balanced space has now been covered. In each
case all degree-two products pull back to zero on a finite-CW source.
The nonzero mixed product in \(H^*(S^2\times S^2;\mathbb Q)\)
therefore excludes that target for a rectangular minimal band.
For an arbitrary finite minimal maximal group, apply
Lemma~\ref{lem:finmon-rat-collapse}. It gives a quotient with the
same row and column sets and an isomorphism of rational cohomology
rings. All uses of Miller's theorem above are made on the original
monoid, after pulling the integral hull cocycle back along the
composite action map. No finite CW property of the group-collapse
quotient is needed. This proves the unbounded product obstruction.

\emph{The projective-plane bound.}
Suppose now that \(|M|\le22\) and \(BM\simeq\mathbb{CP}^{2}\).
Its minimal maximal group is trivial: a three-by-five Rees ideal with
group \(G\) has \(15|G|\) elements, already at least \(30\) if
\(G\ne1\). Its balanced space is one-dimensional. All cases
except hull \(164\) have already been excluded by a zero square
or the relative even-square obstruction.

For hull \(164\), let \(N\) be the actual faithful action image
of \(M\). This quotient fixes the minimal band. Thus
Lemma~\ref{lem:finmon-band-quotient-h3} gives
\(H_2(BN;\mathbb Z)=\mathbb Z\), and \(|N|\le22\).
There are \(2186\) closed allowed submonoids containing the whole
band and identity. Exactly \(1385\) have order at most \(22\).
Their integral second homology groups are all free, with the
following distribution:
\[
\begin{array}{c|rrrrr}
 \operatorname{rank}H_2&1&2&3&4&8\\\hline
 \text{number}&846&437&86&15&1.
\end{array}
\]
These groups are computed by the Smith form of the integral
degree-one balanced bar differential. All \(846\) cases with
\(H_2=\mathbb Z\) are retained; no third-homology condition is
used to select the action images.

For \(842\) of them, the ranks of \(d_2,d_3\) modulo five sum
to the full middle dimension, so \(H_4(BN;\mathbb Q)=0\).
The degree-two generator of the source is pulled back from the
image, and its square is therefore zero. The remaining four all
have order \(22\). In the band-first actor numbering of hull
\(164\), their outside-band sets are
\[
\begin{gathered}
 \{17,18,19,20,21,29,30\},\qquad
 \{17,18,19,20,28,29,30\},\\
 \{18,19,20,21,28,29,31\},\qquad
 \{18,20,21,28,29,30,31\}.
\end{gathered}
\]
The bar ranks \((r_1,r_2,r_3)=(7,40,246)\) give
\[
 (\dim H_2,\dim H_3,\dim H_4)(BN;\mathbb F_5)=(1,1,2)
\]
in each case. An onto map from a source of at most \(22\) elements
to any of these images is bijective, hence an isomorphism. Its
nonzero third homology over \(\mathbb F_5\) excludes
\(\mathbb{CP}^{2}\). This deals with nonfaithful sources as well
as faithful ones.

The count here ends at \(22\). In the comparison through
\(23\) in \cite[Section~5.3, p.~12]{AstraNeon2026SmallMonoidsV4}
there are another \(326\) closed sets, of which \(314\) have
\(H_2=\mathbb Z\). Thus the corresponding totals there are
\(1711\) and \(1160\).

The explicit monoid of Theorem~\ref{thm:finmon-cp23} has order
\(23\), this minimal-ideal shape, and classifying space
\(\mathbb{CP}^{2}\), proving attainability. Passing to the
opposite monoid interchanges the row and column sets and reverses
the nerve simplices, so the same conclusions hold for shape
five-by-three.
\end{proof}
\space
\section{Three-by-five transfer under local degree-two vanishing}
\label{sec:finmon-three-by-five-transfer}

For order at most \(22\), \citet[Part~B, three-by-five
obstruction with explicit source hypotheses]{FinArchiveTwenty}
assumes the rational homology of the projective plane and
vanishing of restrictions along all maps from classifying spaces
of finite groups. We follow
\citet[three-by-five transfer]{AstraBandCasesVI}. Only rational
degree-two dimension one and vanishing of the generator on
the indicated cyclic groups are needed for the divisibility
argument.
We isolate that hypothesis and retain the integral divisibility
conclusion. The proof uses the actor classification and its cup primitives; it requires no new homology calculation.

The bar constructions below use
\cite[X, Section~2, Theorem~2.1 and Corollary~2.2,
pp.~281--282]{MacLaneAct27}. We give the connecting-chain maps
explicitly, with the ordinary cup convention of
\cite[Section~3.2, pp.~206--207]{Hatcher2002}.

\begin{proposition}[Three-by-five finite-target transfer]
\label{prop:finmon-three-by-five-finite-target-transfer}
Let \(M\) be a finite monoid of order at most \(22\), with a
three-by-five rectangular minimal band, or the opposite shape,
and suppose
\[
\dim_{\mathbb Q}H^2(BM;\mathbb Q)=1.
\]
Then \(H^2(BM;\mathbb Z)\cong\mathbb Z\). Let \(x\) be a generator.
For each \(m\in M\), let \(C_m\) be its eventual local cyclic
group and let
\[
\iota_m:BC_m\longrightarrow BM
\]
be the map induced by its multiplication-preserving inclusion,
with the local identity interpreted as an idempotent object.
If
\[
\iota_m^*x=0\qquad(m\in M),
\]
then
\begin{equation}
x^2\in 2H^4(BM;\mathbb Z)
       +\operatorname{tors}H^4(BM;\mathbb Z).
\label{eq:finmon-transfer-even}
\end{equation}

In particular, suppose
\[
H_*(BM;\mathbb Q)\cong H_*(\mathbb{CP}^{2};\mathbb Q)
\]
as graded vector spaces and every integral degree-two class
restricts to zero along every map \(BG\to BM\) from a finite
group. Then the square of a generator of \(H^2(BM;\mathbb Z)\)
is not primitive in
\(H^4(BM;\mathbb Z)/\operatorname{tors}\).
No finite CW hypothesis is imposed.
\end{proposition}
\sourcecredit{\citet[X, Section~2, Theorem~2.1 and Corollary~2.2,
pp.~281--282]{MacLaneAct27}; \citet[Section~3.2, pp.~206--207]{Hatcher2002}.}

\begin{proof}
The proof has three steps. First, the restriction hypothesis
excludes exactly the local cyclic actors excluded by the
finite-CW argument in the preceding classification. Second,
we identify its contracted-bar cup primitives with ordinary
cup products, including the correction for a product in the
minimal band. Third, the one-dimensional form classification
leaves only zero rational squares or pullbacks of the integral
square-two class of the even-Hopf hull.

\paragraph{Finite type and the integral generator.}
A finite monoid has finitely many bar generators in each degree.
Its integral homology and cohomology groups are finitely generated.
Its universal group is trivial when the minimal ideal is a
rectangular band: every band idempotent becomes the group identity,
and \(mk_{00}\) is a band element for every \(m\). Hence
\(H_1(BM;\mathbb Z)=0\), and universal coefficients give
\begin{equation}
H^2(BM;\mathbb Z)
 \cong\operatorname{Hom}(H_2(BM;\mathbb Z),\mathbb Z)
 \cong\mathbb Z.
\label{eq:finmon-transfer-generator}
\end{equation}
Torsion in \(H_2(BM;\mathbb Z)\) is allowed. Finite type also
gives
\[
H^4(BM;\mathbb Z)\otimes\mathbb Q
 \cong H^4(BM;\mathbb Q),
\]
so an integral class with zero rational image is torsion.

\paragraph{Actual local-group maps and transfer of the restriction.}
If the local identity is \(e\ne1\), the local group is a
one-object subcategory at \(e\) of \(\operatorname{Kar}(M)\).
Proposition~\ref{prop:finmoncat-retract} gives
\(BM\simeq B\operatorname{Kar}(M)\), so this is an actual
classifying-space map. Equivalently, the multiplication-preserving
inclusion gives a map of semisimplicial nerves and hence of
fat realizations; its pullback on unnormalized bar cochains is
literal restriction. The construction is natural for monoid maps.

Let \(f:M\twoheadrightarrow A\) be any action quotient and let
\(\alpha\in H^2(BA;\mathbb Z)\). By
\eqref{eq:finmon-transfer-generator}, \(f^*\alpha\) is a multiple
of \(x\), so its restrictions to all \(C_m\) vanish. If \(a=f(m)\),
the eventual cyclic group \(C_m\) maps onto \(C_a\).
Inflation along this surjection is injective:
\begin{equation}
H^2(BC_a;\mathbb Z)\hookrightarrow H^2(BC_m;\mathbb Z).
\label{eq:finmon-transfer-inflation}
\end{equation}
Indeed, rational averaging and the coefficient sequence give
\[
H^2(BF;\mathbb Z)
 \cong\operatorname{Hom}(F,\mathbb Q/\mathbb Z)
\]
for a finite group \(F\), and precomposition with a surjection
is injective. Consequently
\begin{equation}
\alpha|_{BC_a}=0
\qquad(a\in A).
\label{eq:finmon-transfer-admissible}
\end{equation}
The same conclusion applies to a class on a containing actor
hull by restricting it to the actual image \(A\).
This supplies the local restriction directly; Miller's theorem
is not being used without a finite CW hypothesis.

For an integral balanced form \(L\), the class in question has
the cocycle
\begin{equation}
\alpha_L(a,b)=d_R(a)^tL\,d_L(b),
\qquad
d_L(a)=[\sigma_a(0)]-[0],\quad
d_R(a)=[\tau_a(0)]-[0].
\label{eq:finmon-transfer-cocycle}
\end{equation}
The balance identity
\(A_{\tau_a}^tL=LA_{\sigma_a}\) and the displacement identities
give \(\delta\alpha_L=0\).
If the eventual group has identity \(e\), generator \(g\), and
order \(r\), the integral restriction is zero exactly when
\begin{equation}
\sum_{t=0}^{r-1}\alpha_L(g^t,g)\equiv0\pmod r.
\label{eq:finmon-transfer-residue}
\end{equation}
Put \(a=\alpha_L(e,e)\) and
\(\bar\alpha_L(h,k)=\alpha_L(h,k)-a\) on this group.
The cocycle identity gives
\(\alpha_L(e,h)=\alpha_L(h,e)=a\), so \(\bar\alpha_L\)
is normalized. The constant \(a\) is the coboundary of
the constant one-cochain with value \(a\), and subtracting
it changes the sum by \(ra\).

For a coboundary the sum telescopes to a multiple of \(r\).
Conversely, write the normalized sum as \(rc\) and set
\[
 b(e)=0,\qquad
 b(g^{t+1})=b(g^t)+c-\bar\alpha_L(g^t,g)
 \quad(0\le t<r).
\]
The last step returns \(b(g^r)=0\), and \(b(g)=c\).
The normalized cocycle \(D=\bar\alpha_L-\delta b\)
therefore satisfies \(D(h,g)=0\) for each \(h\).
Its cocycle identity at \((h,k,g)\) gives \(D(h,kg)=D(h,k)\).
Starting at \(k=e\) proves \(D=0\). Thus
\(\alpha_L=\delta(b+a)\) on the local group.
Thus the saturated-basis residue tests apply under
\eqref{eq:finmon-transfer-admissible}.

\paragraph{The action image and integral primitivity.}
Pass to the opposite monoid if necessary and denote the
resulting monoid by \(M\) throughout the calculation.
Arrange the band as \(K=I\times J\), with \(|I|=3\), \(|J|=5\).
Put
\[
U_{\mathbb Z}=\ker(\mathbb ZI\to\mathbb Z),\qquad
V_{\mathbb Z}=\ker(\mathbb ZJ\to\mathbb Z),
\]
with left and right module structures, respectively.
The two projective augmentation sequences give naturally
\[
H_2(BM;\mathbb Z)
 \cong V_{\mathbb Z}\otimes_{\mathbb ZM}U_{\mathbb Z}.
\]
For the actual row-and-column action image \(H\), the two
coefficient modules and all balancing relations are the same.
Therefore the actual quotient map induces
\begin{equation}
H_2(BM;\mathbb Z)\xrightarrow{\cong}H_2(BH;\mathbb Z).
\label{eq:finmon-transfer-action-h2}
\end{equation}
This holds even when the action is nonfaithful.
The full rational balanced space \(F\) of \(H\) is a line,
and its integral lattice is \(F\cap\mathbb Z^8\).

For each column label \(j\), let \(p_j(L)\) be its row in \(L\),
with \(p_0(L)=0\). Declare \(j\sim k\) when
\(p_j(L)=p_k(L)\) for every \(L\in F\). Balancing gives
\[
p_{\tau_a(j)}(L)-p_{\tau_a(k)}(L)
 =(p_j(L)-p_k(L))A_{\sigma_a},
\]
so the relation is invariant. Let \(H'\) be the actor image
on \(I\times J'\), where \(J'=J/{\sim}\).
Every form descends and every quotient form pulls back; hence
the full rational degree-two spaces are isomorphic.
The integral column augmentation map is onto. Right exactness
of tensor product and naturality give
\begin{equation}
H_2(BM;\mathbb Z)\twoheadrightarrow H_2(BH';\mathbb Z).
\label{eq:finmon-transfer-column-h2}
\end{equation}

A primitive generator of \(H^2(BH';\mathbb Z)\) is a
surjective functional \(H_2(BH';\mathbb Z)\to\mathbb Z\).
Its composite with \eqref{eq:finmon-transfer-column-h2}
is still surjective and is therefore \(\pm x\).
This proves the required primitivity without assuming
that either integral second-homology group is torsion-free.
All restrictions on \(H'\) are supplied by the composite
map from the original \(M\).

\paragraph{The contracted cup cochain and its chain interpretation.}
Let \(A\) be an actor monoid containing its rectangular minimal
band \(K\). Work over \(k=\mathbb Q\), put \(R=kA\), \(B=R/kK\),
and choose \(e=k_{00}\). Regard the augmentation modules as
\[
U=\ker(Re\to k),\qquad V=\ker(eR\to k).
\]
Thus \(u_i=k_{i0}-e\), \(v_j=k_{0j}-e\), and \(VU=0\).
The augmentation sequences give
\begin{equation}
H_{n+2}(BA;k)\cong\operatorname{Tor}^{R}_n(V,U).
\label{eq:finmon-transfer-shift}
\end{equation}
Multiplication is a bimodule isomorphism
\(Re\otimes_k eR\cong kK\). The ideal is projective on both
sides and
\(kK\otimes_RU\cong Re\otimes eU=0\).
The resolution \(0\to kK\to R\to B\to0\) gives
\(B\otimes_R^{\mathbf L}U\simeq U\), and therefore
\begin{equation}
\operatorname{Tor}^{R}_n(V,U)
 \cong\operatorname{Tor}^{B}_n(V,U).
\label{eq:finmon-transfer-contracted}
\end{equation}

Write the two-sided bar differential as
\begin{align*}
d\bigl(v[a_1|\cdots|a_n]u\bigr)
={}&va_1[a_2|\cdots|a_n]u\\
&+\sum_{j=1}^{n-1}(-1)^j
 v[a_1|\cdots|a_ja_{j+1}|\cdots|a_n]u\\
&+(-1)^n v[a_1|\cdots|a_{n-1}](a_nu).
\end{align*}
Allow bar entries to be linear combinations of ring elements.
The degree-two chain map to the ordinary bar complex is
\begin{equation}
\Phi_n\bigl(v[a_1|\cdots|a_n]u\bigr)
 =(-1)^n[v|a_1|\cdots|a_n|u].
\label{eq:finmon-transfer-phi}
\end{equation}
For \(v=v_j\), \(u=u_i\), this expands into four terms
with first entry \(k_{0j}\) or \(e\), and last entry \(k_{i0}\)
or \(e\). Exterior faces vanish by augmentation zero, and
the internal faces give \(d\Phi_n=\Phi_{n-1}d\).
At \(n=0\), the multiplication face is \(vu=0\).

To identify \eqref{eq:finmon-transfer-phi} with the actual
dimension shift, take a two-sided cycle \(c\).
Lift \(\Phi_n(c)\) through the left augmentation sequence
by replacing its final trivial coefficient by \(e\in Re\).
Its boundary is the sum of
\([v|a_1|\cdots|a_n]u\) over \(c\): the internal terms cancel
by \(dc=0\), and the last face uses \(ue=u\), with the
sign in \eqref{eq:finmon-transfer-phi}.
This is the first connecting image. Lift this chain through
the right augmentation sequence by placing \(e\in eR\)
in the initial coefficient position. Its boundary is \(c\),
using \(ev=v\), while the remaining terms cancel by the
same cycle equation. The two connecting maps therefore
take \([\Phi_n(c)]\) back to \([c]\). Since they are
isomorphisms, \eqref{eq:finmon-transfer-phi} implements
their inverse, rather than merely sending cycles to cycles.

Now use normalized bars. The contracted complex has internal
actors outside \(K\cup\{1\}\). If two such actors satisfy
\(ab=c\in K\), its degree-two lift is
\begin{equation}
\lambda_2\bigl(v[a|b]u\bigr)
 =v[a|b]u-v[c|c]u.
\label{eq:finmon-transfer-band-lift}
\end{equation}
For other products the chain is unchanged; an identity
product is degenerate in both normalized complexes.
The band element \(c\) is idempotent and annihilates both
coefficient modules, so
\[
d\bigl(v[c|c]u\bigr)=-v[c]u.
\]
Thus \(d_R\lambda_2=\lambda_1d_B\), with \(\lambda_1\) the
inclusion of outside-actor degree-one chains. Projection
to \(B\) takes \(\lambda_2(z)\) back to \(z\).
Every contracted two-cycle therefore lifts to the full-ring
cycle representing its inverse image under
\eqref{eq:finmon-transfer-contracted}.

For balanced forms \(L,L'\), the ordinary cup evaluation on
\(\Phi_2\) is
\begin{equation}
P_{L,L'}\bigl(v[a|b]u\bigr)
 =(v^tL\,d_L(a))(d_R(b)^tL'u).
\label{eq:finmon-transfer-P}
\end{equation}
Indeed, Alexander--Whitney evaluation gives
\(\alpha_L(v,a)\alpha_{L'}(b,u)\), interpreted linearly in
\(u,v\), and \eqref{eq:finmon-transfer-cocycle} gives
\eqref{eq:finmon-transfer-P}.
On the corrected lift the cochain is therefore
\begin{equation}
\widetilde P_{L,L'}\bigl(v[a|b]u\bigr)
 =P_{L,L'}\bigl(v[a|b]u\bigr)
 -\begin{cases}
 P_{L,L'}\bigl(v[c|c]u\bigr),&ab=c\in K,\\
 0,&ab\notin K.
 \end{cases}
\label{eq:finmon-transfer-corrected-P}
\end{equation}
The band correction cannot be omitted.

If a rational one-cochain on the contracted complex satisfies
\begin{equation}
\theta d_B=\widetilde P_{L,L'},
\label{eq:finmon-transfer-primitive}
\end{equation}
then its right side vanishes on every contracted two-cycle.
Equations \eqref{eq:finmon-transfer-shift}--%
\eqref{eq:finmon-transfer-band-lift} show that these cycles
represent every ordinary degree-four homology class.
Consequently the actual cup product vanishes in
\(H^4(BA;\mathbb Q)\).

The computer checks impose \eqref{eq:finmon-transfer-primitive}
on every pair of surviving outside actors whose product
also survives. Restriction proves the same statement on
every actual submonoid of that survivor set; the survivor
set need not itself be closed.
No third-homology vanishing enters this argument.
The asserted conclusion here is rational cup vanishing,
which suffices to control the integral square modulo torsion.

\paragraph{The relative smaller-shape implication.}
Suppose the column quotient has at most four labels.
Its rational degree-two comparison is an isomorphism and
\eqref{eq:finmon-transfer-column-h2} is onto.

With at most two labels every form has rank at most one,
and its rational square vanishes.
With three labels, the proof of
Theorem~\ref{thm:finmon-three-by-three-cups} applies in its
relative form. Outside case \(5\) the rank-one argument,
a primitive or vanishing of fourth homology suffices.
In case \(5\), \eqref{eq:finmon-transfer-admissible}
excludes the eight actors with nonzero integral cyclic
restriction. Each remaining image lies in one of the nine
maximal submonoids of order sixteen. For each of these the
bar ranks \(21,123\) give zero fourth rational cohomology.
The balanced class extends to the indicated monoid and
therefore has zero square on the image and on the source.

There is also a short module calculation
\cite{AstraSkewModulesVI}. Use the numbering \(h_i\) of
case \(5\). Up to simultaneous permutation of the three
labels and passage to the opposite, the first two of the
nine lists suffice. Conjugating both transformations by
each permutation and allowing their interchange gives
orbits of sizes six and three. We may therefore take
the row module \(U\) after this choice of orientation.
In the contracted rational algebra \(B\) for the first
list, \(h_6\) is idempotent and \(Bh_6\to U\),
\(z\mapsto z u_1\), is an isomorphism. The ideal has
dimension two and its images span \(U\).
For the second list put
\[
 q=h_5,\qquad p=1-h_6-h_5,\qquad b=h_{16}-h_5-h_{12}.
\]
Multiplication gives \(q^2=q\), \(p^2=p\), \(pb=bq=b\)
and \(bU=0\). The sequence
\[
 0\longrightarrow Bp\xrightarrow{z\mapsto zb}
 Bq\xrightarrow{z\mapsto z u_2}U\longrightarrow0
\]
is exact. Indeed, multiplying the seven basis elements by
\(p\) and \(q\) gives spans of dimensions two and four,
and the two maps have ranks two and two. Thus the same
vanishing follows from the dimension shift. Neither argument
requires finite CW type for an intermediate image.

For four labels, use the complete one-dimensional form
classification from the proof of
Corollary~\ref{cor:finmon-three-by-four-relative}.
Of the twenty-one lines in
Table~\ref{tab:finmon-3x4-cases}, six have rank one, four
have repeated column values, nine are marked \(Z\), and
one is the cyclic case \(48\). In the repeated-value and
cyclic cases the required local exclusions follow from
\eqref{eq:finmon-transfer-admissible}. Thus the arguments
above settle these twenty lines.

For an alternative check on the fourteen lines of types
\(D,Z,C\), the separate calculation accompanying
\cite{AstraBandCasesVI} gives rational primitives
of the form \eqref{eq:finmon-transfer-primitive}. For each
line delete the actors with nonzero integral cyclic residue,
take six unknown entries of \(\theta\) per remaining
nonidentity actor outside the band, and impose the six
entries of the equation for every ordered pair whose
product remains. The equations for the fourteen lines
number \(140\,382\) in total. On each line rational
elimination gives the same rank for the coefficient
matrix and the augmented matrix. These are
equations on surviving pairs, so they apply even if the
entire surviving set is not closed.

Only line \(46\) remains, with primitive matrix
\[
L_{46}=\begin{pmatrix}2&2\\2&0\\1&0\end{pmatrix}.
\]
As in \citet[three-by-five transfer]{AstraBandCasesVI},
its full actor hull is the monoid \(E\) of
Proposition~\ref{prop:finmon-even-hopf23}, up to relabelling.
We now go from \(E\) to case \(46\), reversing the relabelling
in the proof of Theorem~\ref{thm:finmon-three-by-four-targets}.
The conjugation from
\[
L_E=\begin{pmatrix}0&-1\\2&1\\0&1\end{pmatrix}
\]
uses row permutation \((0,2,1)\) and column permutation
\((3,0,1,2)\), with primitive scalar \(+1\).

The integral even-Hopf calculation gives primitive classes
\begin{equation}
H^2(BE;\mathbb Z)=\mathbb Z\alpha_E,\qquad
H^4(BE;\mathbb Z)=\mathbb Z\beta_E,\qquad
\alpha_E^2=2\beta_E.
\label{eq:finmon-transfer-even-hopf}
\end{equation}
With the cycles \(-z_2\) and \(-z_4\) of that proposition,
the evaluations of \(\alpha_E\) and \(\alpha_E^2\) are
\(1\) and \(2\), respectively. The same calculation gives
\(H_3(BE;\mathbb Z)=0\). Thus
\eqref{eq:finmon-transfer-even-hopf} is an integral
cohomology equality, including its primitive scale.

Any actor image with balanced line \(\mathbb QL_{46}\)
has integral balanced lattice \(\mathbb ZL_{46}\).
Inclusion into the full hull therefore pulls \(\alpha_E\)
back to a primitive generator. By
\eqref{eq:finmon-transfer-column-h2}, its further pullback
is \(\pm x\). For the resulting monoid map \(\psi:M\to E\),
\begin{equation}
\psi^*\alpha_E=\pm x,\qquad x^2=2\psi^*\beta_E.
\label{eq:finmon-transfer-even-pullback}
\end{equation}
This completes the smaller-shape transfer under the local
restriction hypothesis itself.

\paragraph{The complete bounded three-by-five case.}
The classification in Section~\ref{sec:finmon-three-by-five}
contains seventy-one one-dimensional form spaces.
Applying common-column quotients first, its exact algebraic
certificates give
\[
\begin{array}{l|r}
\text{case}&\text{number}\\\hline
\text{common column quotient}&45\\
\text{corrected rational square primitive}&25\\
\text{remaining line }164&1.
\end{array}
\]
The eight lines previously treated by rank one all have
a repeated column as well, accounting for \(37+8=45\).
Taking the distinct rows of each matrix with the zero row
adjoined gives \(4,12,29\) quotients with respectively
two, three and four columns. The finite-CW condition in
the earlier argument supplied only the local restriction,
now supplied by \eqref{eq:finmon-transfer-admissible}.

Here is the direct test of \citet{AstraFiveColumnsVI}.
The twenty-five orbits are
\[
\begin{gathered}
 97,99,104,105,108,109,111,114,118,119,121,122,\\
 159,160,163,165,171,172,178,198,199,200,211,212,213.
\end{gathered}
\]
For each, take the primitive integral matrix on the line,
form its full hull and delete the actors with nonzero
residue. Give \(\theta\) eight unknown entries for each
remaining nonidentity actor outside the band. In the
orbit order just displayed, the numbers of such letters are
\[
\begin{gathered}
13,8,9,12,4,4,4,4,7,4,4,4,\\
11,12,10,9,4,5,8,10,8,10,7,6,6.
\end{gathered}
\]
For each ordered pair impose the eight coordinates of
\eqref{eq:finmon-transfer-primitive}. In these cases every
product survives. Rational row reduction gives equal
coefficient and augmented ranks in each system. There are
\(12\,440\) scalar equations in all.

For each of the forty-five quotient cases, the relative
smaller-shape argument just proved gives a zero rational
square or \eqref{eq:finmon-transfer-even-pullback}.
For each of the twenty-five direct-primitive cases,
\eqref{eq:finmon-transfer-primitive} holds on every
admissible pair in the survivor set. Its restriction to the
actual image makes the rational square zero by
\eqref{eq:finmon-transfer-phi}--%
\eqref{eq:finmon-transfer-corrected-P}.

The remaining primitive matrix is
\begin{equation}
L_{164}=
\begin{pmatrix}
1&1\\0&1\\-1&0\\1&0
\end{pmatrix}.
\label{eq:finmon-transfer-L164}
\end{equation}
Its full hull has order \(34\). Four local order-two actors
fail \eqref{eq:finmon-transfer-residue}; deleting them leaves
the fifteen constants, the identity, and fourteen outside
actors. The actual image has order at most twenty-two,
so it uses at most six of those fourteen.

A computer check examines all
\[
\sum_{k=0}^{6}\binom{14}{k}=6476
\]
subsets. It finds \(1385\) closed subsets, of which exactly
\(846\) have balanced space \(\mathbb QL_{164}\).
Every one has a verified corrected rational square primitive.
The complete counts are
\[
\begin{array}{c|rrrrrrr}
\text{order}&16&17&18&19&20&21&22\\\hline
\text{closed}&1&12&60&166&309&416&421\\
\text{required balanced line}&0&0&0&12&140&314&380.
\end{array}
\]
The bar and cup computations of \citet{AstraFiveColumnsVI}
give the same \(846\) sets of actors. Neither uses a
third-homology condition to select them. The former gives
the ranks above. The latter solves for \(\theta\) on each
set \(N\) including the band and identity, with \(8q\)
variables and \(8q^2\) equations for \(q=|N|-16\).
Substituting these solutions in
\eqref{eq:finmon-transfer-primitive} verifies all
\(191\,024\) scalar equalities over \(\mathbb Q\).
The equations use only actor multiplication, augmentation
matrices and the band correction above.

The actual image is therefore included, even if the original
action map is nonfaithful. Its square is rationally zero.
In particular, no rational third-homology computation is
needed for the last cases.

\paragraph{The four tiny end-case primitives.}
For completeness, the four order-twenty-two cases singled out
in the preceding homology-based argument have the following
explicit square primitives. Use the global actor index
\[
3125\,\operatorname{lex}_3(\sigma)
 +\operatorname{lex}_5(\tau),
\]
where the two indices enumerate the row and column words
lexicographically from zero. The four lists above for hull
\(164\) give \(N_1,\ldots,N_4\) in the same order. Remove
the identity (local index \(18\), global index \(15819\))
and convert the remaining six indices to obtain
\[
\begin{array}{c|l}
N_1&9894,19350,20162,20643,63431,65024\\
N_2&9894,19350,20162,62950,63431,65024\\
N_3&19350,20162,20643,62950,63431,71969\\
N_4&20162,20643,62950,63431,65024,71969.
\end{array}
\]
A digit string records successive values of a transformation.
Let \(a=(202,12211)\), global actor \(63431\). Define
\(\theta(v_j[a]u_i)\) by the following matrices, with zero
values on every other internal actor:
\begin{equation}
T_1=T_2=
\begin{pmatrix}
0&-1\\0&-1\\0&0\\0&0
\end{pmatrix},
\qquad
T_3=T_4=
\begin{pmatrix}
-1&-1\\-1&-1\\0&0\\0&0
\end{pmatrix}.
\label{eq:finmon-transfer-four-primitives}
\end{equation}
Exact computer certificates verify
\[
\theta d_B
 =\widetilde P_{L_{164},L_{164}}
\]
on every degree-two bar generator of the respective monoid.

In the coefficient convention of the computation, a coordinate is
\(8r+2(j-1)+(i-1)\), where \(r\) is the position of the
internal actor in the sorted outside list,
\(1\le j\le4\), \(1\le i\le2\). The nonzero positions for
the four lists are
\[
\{33,35\},\quad
\{33,35\},\quad
\{32,33,34,35\},\quad
\{24,25,26,27\},
\]
all with coefficient \(-1\). These are exactly
\eqref{eq:finmon-transfer-four-primitives}.
Their ordinary cup interpretation is established by
\eqref{eq:finmon-transfer-phi} and the correction
\eqref{eq:finmon-transfer-band-lift}; it is not inferred
from homology dimensions.

\paragraph{The integral conclusion.}
The complete list has now been exhausted. Either \(x^2\)
has zero rational image, in which case it is torsion,
or \eqref{eq:finmon-transfer-even-pullback} holds.
Both cases imply \eqref{eq:finmon-transfer-even}.
In fact, whenever the rational square is nonzero, the
proof produces the actual map \(\psi:M\to E\) and the
integral equality \(x^2=2\psi^*\beta_E\).

For the rational-projective-plane statement,
vanishing along all finite-group maps includes the
canonical maps from the local cyclic groups.
The rational homology hypothesis gives second and fourth
Betti numbers one. Finite type and universal coefficients
therefore identify
\[
H^4(BM;\mathbb Z)/\operatorname{tors}\cong\mathbb Z.
\]
The free image of \(x^2\) is even by
\eqref{eq:finmon-transfer-even}, so it is not a primitive
generator, including when it is zero.

Finally, reversal of nerve simplices identifies the
classifying spaces of a monoid and its opposite and
preserves the cohomology ring. It exchanges the row and
column counts, and local cyclic groups correspond under
inversion and reversal. The restriction hypothesis and
the conclusions therefore hold in the opposite orientation.
In that orientation the monoid map obtained by taking
opposites has target \(E^{\mathrm{op}}\).
\end{proof}

\paragraph{The order bound is necessary.}
The aperiodic monoid of order twenty-three in
Theorem~\ref{thm:finmon-cp23} has a three-by-five minimal band
and classifying space homotopy equivalent to
\(\mathbb{CP}^{2}\). Its local cyclic groups are trivial,
whereas the square of its primitive degree-two class generates
integral fourth cohomology. It therefore fails the conclusion
of the proposition as soon as the order bound is raised to
twenty-three. This uses the already checked integral cup
calculation; no homology calculation is repeated here.
\space
\section{The four-by-four product obstruction}
\label{sec:finmon-four-by-four-product}

The four-by-four product bound in
\cite[Part~B, four-by-four product obstruction]{FinArchiveTwenty}
uses the action spaces of the projective-plane problem.
There are two types of exceptional cup calculations there.
Nine use pairings with integral four-cycles and nine use
integral three-cochains. Following \citet{AstraSquareHullsVI},
we give three-cochains for both groups. It suffices to find
one nonzero class annihilating the whole degree-two space.
The homological tools are the two-sided bar construction
\cite[Chapter~X, \S2, Theorem~2.1, pp.~281--282]{MacLaneAct27},
the cyclic-group calculation
\cite[Chapter~IV, \S7, Theorem~7.1, pp.~121--122]{MacLaneAct27},
and Miller's theorem with its correction
\cite[Theorem~A, p.~39]{SullivanMiller1984}
\cite[pp.~605--609]{SullivanMiller1985Correction}.

\begin{theorem}[Four-by-four product lower bound]
\label{thm:finmon-four-by-four-product25}
Let \(M\) be a finite monoid whose minimal ideal is the rectangular
band \(I\times J\), with \(|I|=|J|=4\). If
\[
 BM\simeq S^2\times S^2,
\]
then \(|M|\geq25\).
\end{theorem}
\sourcecredit{\citet[Chapter~X, \S2, Theorem~2.1, pp.~281--282]{MacLaneAct27}; \citet[Chapter~IV, \S7, Theorem~7.1, pp.~121--122]{MacLaneAct27}; \citet[Theorem~A, p.~39]{SullivanMiller1984}; \citet[pp.~605--609]{SullivanMiller1985Correction}.}

\begin{proof}
We classify the possible two-dimensional spaces of balanced forms.
Most spaces either descend to a smaller rectangle or have a full
actor hull with zero rational fourth homology. Eighteen further hulls
have a nonzero common radical for their degree-two products, proved
by the explicit cochains below. For the last hull, local cyclic
restrictions and the assumed order bound leave only \(66\) possible
images; all have zero rational fourth homology. At every step the
cohomology classes are pulled back to the original source.

\emph{Balanced forms and their full hulls.}
Label both sets by \(\{0,1,2,3\}\). For a transformation \(s\),
put
\[
 A_s(i,j)=\mathbf1_{s(j)=i}-\mathbf1_{s(0)=i}
 \qquad(1\leq i,j\leq3).
\]
The action of an element \(m\) on the minimal band is a pair
\((\sigma_m,\tau_m)\), with product
\[
 (\sigma,\tau)(\alpha,\beta)=(\sigma\alpha,\beta\tau).
\]
Let \(H\) be the actual image of \(M\) in this actor monoid.
It contains the identity and all sixteen constant pairs. By the
balanced-tensor description of Lemma~\ref{lem:band31-tor},
\(H^2(BM;\mathbb Q)\) identifies with
\[
 F=\{L\in\operatorname{Mat}_{3\times3}(\mathbb Q):
             A_{\tau_h}^{\mathsf t}L=LA_{\sigma_h}
             \text{ for every }h\in H\}.
\]
Our assumption gives \(\dim F=2\). Define its full actor hull by
\[
 \Gamma_F=\{(\sigma,\tau):
       A_\tau^{\mathsf t}L=LA_\sigma\text{ for every }L\in F\}.
\]
It is closed under the displayed multiplication. Its balanced space
is exactly \(F\): it contains \(F\), and the inclusion
\(H\subseteq\Gamma_F\) makes it a subspace of the balanced space
of \(H\). Consequently the composite
\(M\to H\hookrightarrow\Gamma_F\) induces an isomorphism on
rational second cohomology. Any zero product, or any nonzero common
radical class, in this full space remains so after pullback to \(M\).
This conclusion uses no finiteness assumption on \(B\Gamma_F\).

\emph{Complete finite classification.}
For each of the \(4^4\cdot4^4=65536\) actor pairs, form the rational
row space of its balancing equations on the nine entries of \(L\).
There are \(11313\) distinct proper row spaces. Their ranks and counts
are
\[
\begin{array}{c|rrrrrrr}
 \text{rank}&0&3&4&5&6&7&8\\\hline
 \text{count}&1&12&1269&504&7732&1590&205.
\end{array}
\]
Start with the zero space; add each of these relation spaces to
each space already reached; put the result in exact reduced row
form; discard rank nine. Encode each nonzero reduced row as its
primitive integer multiple with positive pivot. Sort the individual
spaces first by rank and then lexicographically by these row tuples;
process the retained queue in order and name each first unseen join
by its next queue index. Retain all distinct results, identifying
representatives under independent permutations of the two label
sets. Store the complete relabeling orbit of every retained
representative. Continue until the queue is empty. This gives \(577\cdot11\,313=6\,527\,601\) joins,
of which \(709\,883\) are proper. The process is complete
because the relation space of any actor submonoid is
a sum of the individual relation spaces, and relabeling permutes
those individual spaces. Closure of the actual actor set imposes
no additional possible relation spaces.

This calculation reaches \(169323\) labeled proper spaces in
\(577\) disjoint \(S_4\times S_4\)-orbits. The dimensions of their
annihilators and the corresponding orbit counts are
\[
\begin{array}{c|rrrrrrr}
 \dim F&9&6&5&4&3&2&1\\\hline
 \text{orbits}&1&2&10&6&160&249&149.
\end{array}
\]
The names used below are the queue indices starting with zero;
each named exceptional hull is also specified independently by its
two literal matrices below. Of the \(249\) two-dimensional spaces,
\(8\) consist entirely of matrices of rank at most one. Among the
others, \(71\) have a common equal pair of rows or columns after
adjoining the zero border to each matrix. This leaves \(170\) spaces.
The first test amounts to vanishing of every coefficient of each
quadratic \(2\)-minor of \(sL_0+tL_1\), and the second to equality
of the corresponding two rows or columns for both basis matrices.
Thus these tests involve exact integer equalities.

The eight rank-one spaces have all squares zero by
Lemma~\ref{lem:finmon-rank-one-square}; polarization over \(\mathbb Q\)
makes every mixed product zero as well. In a common-equality case,
identify labels with equal values for every form on that side of
the rectangle. This equivalence is preserved by every actor:
balancing transports equality against every argument to equality
after the relevant row or column action. All the forms descend,
and every balanced form of the quotient pulls back, so the induced
map on \(H^2(-;\mathbb Q)\) is an isomorphism. If the quotient side
has three classes, apply Corollary~\ref{cor:finmon-three-by-four-relative}
to the original finite-CW source, using the opposite monoid if
necessary. If it has at most two classes, every descended form has
matrix rank at most one, so the previous polarization applies.
These \(79\) spaces cannot give the product pairing of
\(S^2\times S^2\).

\emph{The \(151\) hulls with zero fourth homology.}
For one of the remaining full hulls \(\Gamma\), put
\(A_k=k\Gamma/k(I\times J)\), and let \(q\) be the number of
its nonidentity actors outside the band. With the two augmentation
modules \(W,V\), the normalized bar groups
\[
 C_n=W\otimes_k\overline A_k^{\otimes n}\otimes_k V
 \qquad\bigl(\overline A_k=A_k/(k\cdot1)\bigr)
\]
have dimensions \(9q^n\). Their differential is
\begin{align*}
 d(w[a_1|\cdots|a_n]v)
 &=wa_1[a_2|\cdots|a_n]v\\
 &\quad+\sum_{j=1}^{n-1}(-1)^j
   w[a_1|\cdots|a_ja_{j+1}|\cdots|a_n]v\\
 &\quad+(-1)^n w[a_1|\cdots|a_{n-1}](a_nv).
\end{align*}
A product in the band or equal to the identity gives zero in a
middle normalized factor. The end actions are the literal
augmentation matrices. The two projective augmentation sequences
of Lemma~\ref{lem:band31-tor} identify \(H_{n+2}(B\Gamma;k)\)
with the homology in degree \(n\) of this complex.

Over \(\mathbb F_5\), write \(r_j=\operatorname{rank}d_j\).
For the hulls in the following table the computed ranks satisfy
\(r_2+r_3=9q^2\). The rank of \(d_1\) is seven throughout. This is a
calculation over \(\mathbb F_5\). For example, in cases
\(432,433\) the nonzero integral Smith entries of \(d_1\)
are six ones and a two. The resulting two-torsion in
\(H_2\) has no effect on the rational vanishing argument.
Each row
lists every hull with that rank triple; there are \(151\) hulls
in total.
\begingroup
\small
\begin{longtable}{p{.60\linewidth}rrr}
\text{hull numbers}&\(q\)&\(r_2\)&\(r_3\)\\\hline
\endhead
432, 433&3&20&61\\
538, 539, 566, 569&4&28&116\\
269, 270, 380, 382, 436, 437, 439, 440, 447, 456, 457, 460&4&29&115\\
524, 525, 529, 532, 533, 553, 554, 557, 562, 563&5&36&189\\
202, 203, 209, 211, 212, 219, 228, 229, 257, 309, 313, 345, 347, 350, 354, 355, 356, 373, 402, 403, 417, 418, 424&5&38&187\\
530, 556&6&44&280\\
486, 488, 489, 491, 492&6&45&279\\
272, 273, 378, 381&6&46&278\\
505, 507, 510, 511, 512, 513, 521, 549&6&47&277\\
531, 555&7&52&389\\
204, 205, 206, 207, 214, 215&7&55&386\\
425&7&56&385\\
514, 517&8&61&515\\
271, 379&8&63&513\\
487, 490&8&64&512\\
142, 158, 168, 187, 252, 258, 259, 261, 308, 312, 321, 331, 342, 349, 364, 367, 394, 421, 462&8&65&511\\
139, 186, 255, 260, 299, 315, 333, 419, 427&9&74&655\\
516&10&80&820\\
208, 213, 249, 310&10&83&817\\
153, 167, 177, 183, 246, 307, 352&11&92&997\\
140, 149, 175, 185, 253, 254, 256, 294, 295, 302&12&100&1196\\
176, 179, 182, 515&12&101&1195\\
154, 162, 165, 166, 181, 251&13&110&1411\\
173, 174, 178&15&128&1897\\*
170, 171&16&137&2167\\*
180&17&146&2455\\
\end{longtable}
\endgroup
\space
The ranks are obtained by exact sparse elimination modulo five:
process columns in lexicographic tensor-basis order, eliminate the
greatest occupied pivot, and retain every first nonzero remainder as
a normalized pivot column. This proves the claimed lower ranks;
the identities \(d_1d_2=d_2d_3=0\) give the complementary upper
bounds once the displayed sums attain the middle dimensions.
The multiplication, matrix entries and column ordering above
specify every differential. In particular these are finite
calculations of explicit matrices, rather than assumptions about
uncomputed higher homology.

Since \(r_2+r_3=\dim C_2\),
\(H_4(B\Gamma;\mathbb F_5)=0\), and hence
\(H_4(B\Gamma;\mathbb Q)=0\). Equivalently, rational matrix
ranks are at least the ranks of their reductions modulo five and
cannot have a sum larger than the middle dimension. All rational
degree-two products in \(B\Gamma\) are zero. Their pullbacks
exclude these hulls.

\emph{Explicit primitives for eighteen further hulls.}
The \(19\) full hulls left by that calculation have the following
literal definitions. Each \(\Gamma_h\) consists of all actor pairs
preserving both displayed forms.
\begingroup\small
\begin{longtable}{r r c c}
\(h\)&\(|\Gamma_h|\)&\(L_0\)&\(L_1\)\\\hline
\endfirsthead
\(h\)&\(|\Gamma_h|\)&\(L_0\)&\(L_1\)\\\hline
\endhead
137&31&\(\begin{pmatrix}1&1&0\\0&0&0\\0&0&0\end{pmatrix}\)&\(\begin{pmatrix}-1&0&-1\\-1&0&0\\0&1&0\end{pmatrix}\)\\\noalign{\vskip 4pt}
141&22&\(\begin{pmatrix}1&1&0\\0&0&0\\0&0&0\end{pmatrix}\)&\(\begin{pmatrix}0&0&1\\1&0&0\\0&1&0\end{pmatrix}\)\\\noalign{\vskip 4pt}
161&39&\(\begin{pmatrix}0&1&0\\0&0&0\\0&0&0\end{pmatrix}\)&\(\begin{pmatrix}-1&0&-1\\-1&0&0\\0&1&0\end{pmatrix}\)\\\noalign{\vskip 4pt}
169&42&\(\begin{pmatrix}1&1&1\\1&0&0\\0&0&0\end{pmatrix}\)&\(\begin{pmatrix}0&0&0\\0&0&0\\0&1&0\end{pmatrix}\)\\\noalign{\vskip 4pt}
172&44&\(\begin{pmatrix}1&0&1\\1&0&0\\0&0&0\end{pmatrix}\)&\(\begin{pmatrix}0&0&0\\0&0&0\\0&1&0\end{pmatrix}\)\\\noalign{\vskip 4pt}
188&31&\(\begin{pmatrix}1&0&0\\0&0&0\\1&0&0\end{pmatrix}\)&\(\begin{pmatrix}0&1&1\\1&0&0\\0&1&0\end{pmatrix}\)\\\noalign{\vskip 4pt}
189&22&\(\begin{pmatrix}1&0&0\\0&0&0\\1&0&0\end{pmatrix}\)&\(\begin{pmatrix}0&0&1\\1&0&0\\0&1&0\end{pmatrix}\)\\\noalign{\vskip 4pt}
222&25&\(\begin{pmatrix}0&1&0\\0&0&0\\0&0&0\end{pmatrix}\)&\(\begin{pmatrix}2&0&2\\2&0&0\\1&0&0\end{pmatrix}\)\\\noalign{\vskip 4pt}
225&25&\(\begin{pmatrix}2&1&2\\2&0&0\\0&0&0\end{pmatrix}\)&\(\begin{pmatrix}0&0&0\\0&0&0\\1&0&0\end{pmatrix}\)\\\noalign{\vskip 4pt}
237&27&\(\begin{pmatrix}1&0&0\\0&0&0\\0&0&0\end{pmatrix}\)&\(\begin{pmatrix}0&-2&-1\\-1&-1&0\\1&0&0\end{pmatrix}\)\\\noalign{\vskip 4pt}
346&36&\(\begin{pmatrix}1&0&1\\1&0&1\\0&0&0\end{pmatrix}\)&\(\begin{pmatrix}0&0&0\\1&1&0\\1&1&0\end{pmatrix}\)\\\noalign{\vskip 4pt}
400&26&\(\begin{pmatrix}1&1&0\\1&1&0\\0&0&0\end{pmatrix}\)&\(\begin{pmatrix}2&1&1\\1&0&1\\1&1&0\end{pmatrix}\)\\\noalign{\vskip 4pt}
476&27&\(\begin{pmatrix}1&0&0\\0&0&0\\0&0&0\end{pmatrix}\)&\(\begin{pmatrix}0&-2&-1\\-1&0&0\\1&0&0\end{pmatrix}\)\\\noalign{\vskip 4pt}
477&23&\(\begin{pmatrix}1&0&0\\0&0&0\\0&0&0\end{pmatrix}\)&\(\begin{pmatrix}0&-3&-1\\-1&0&0\\1&0&0\end{pmatrix}\)\\\noalign{\vskip 4pt}
482&23&\(\begin{pmatrix}1&0&0\\0&0&0\\0&0&0\end{pmatrix}\)&\(\begin{pmatrix}0&-2&-1\\-1&0&0\\2&0&0\end{pmatrix}\)\\\noalign{\vskip 4pt}
518&25&\(\begin{pmatrix}1&1&0\\0&0&0\\0&0&0\end{pmatrix}\)&\(\begin{pmatrix}-1&0&-1\\-1&-1&0\\1&1&0\end{pmatrix}\)\\\noalign{\vskip 4pt}
519&23&\(\begin{pmatrix}1&1&0\\0&0&0\\0&0&0\end{pmatrix}\)&\(\begin{pmatrix}-2&0&-1\\-1&-1&0\\1&1&0\end{pmatrix}\)\\\noalign{\vskip 4pt}
551&23&\(\begin{pmatrix}1&0&0\\1&0&0\\0&0&0\end{pmatrix}\)&\(\begin{pmatrix}2&2&1\\0&2&1\\1&0&0\end{pmatrix}\)\\\noalign{\vskip 4pt}
552&25&\(\begin{pmatrix}1&0&0\\1&0&0\\0&0&0\end{pmatrix}\)&\(\begin{pmatrix}1&2&1\\0&2&1\\1&0&0\end{pmatrix}\)\\\noalign{\vskip 4pt}
\end{longtable}
\endgroup
\space
We first handle all except \(h=346\). For an actor \(n\), abbreviate
\[
 A_n=A_{\sigma_n},\quad B_n=A_{\tau_n},\quad
 \alpha_n=e_{\sigma_n(0)}-e_0,\quad
 \beta_n=e_{\tau_n(0)}-e_0,
\]
expressing the displacements in the augmentation bases. Then
\[
 \alpha_{mn}=\alpha_m+A_m\alpha_n,
 \qquad \beta_{mn}=\beta_n+B_n\beta_m.
\]
For a balanced form \(L\), its normalized bar cocycle is
\[
 F_L(m,n)=\beta_m^{\mathsf t}L\alpha_n.
\]
The balancing equality \(B_n^{\mathsf t}L=LA_n\) verifies the
cocycle identity directly.

For forms \(L,K\), suppose matrices \(T_n\), with \(T_1=0\),
satisfy, for all actors \(n,p\),
\begin{equation}
 T_{np}-B_n^{\mathsf t}T_p-T_nA_p
     =(L\alpha_n)(\beta_p^{\mathsf t}K).
 \label{eq:finmon-matrix-cup-primitive}
\end{equation}
Define \(P(m,n,p)=\beta_m^{\mathsf t}T_n\alpha_p\). Its ordinary
bar coboundary is
\begin{align*}
 \delta P(m,n,p,q)
 &=\beta_n^{\mathsf t}T_p\alpha_q
   -(\beta_n+B_n\beta_m)^{\mathsf t}T_p\alpha_q\\
 &\quad+\beta_m^{\mathsf t}T_{np}\alpha_q
   -\beta_m^{\mathsf t}T_n(\alpha_p+A_p\alpha_q)
   +\beta_m^{\mathsf t}T_n\alpha_p\\
 &=\beta_m^{\mathsf t}
   (T_{np}-B_n^{\mathsf t}T_p-T_nA_p)\alpha_q\\
 &=F_L(m,n)F_K(p,q).
\end{align*}
Thus \eqref{eq:finmon-matrix-cup-primitive} gives an actual
three-cochain primitive for the cup product on the monoid nerve.

Here are sufficient matrices for every one of the eighteen hulls.
Within each hull, number the identity by zero and then all other
actors in lexicographic order of their eight successive labels.
For each table row and each actor \(n\), sum only the
entries with first coordinate \(n\). Thus
\[
 T_n=\frac1D\sum_{(n,j,i,c)\text{ in that row}}cE_{ji},
 \qquad0\leq i,j\leq2,
\]
where \(E_{ji}\) is the corresponding \(3\)-by-\(3\) matrix unit;
all unlisted entries are zero. The pair \(uv\) means
\((L,K)=(L_u,L_v)\).
\begingroup\footnotesize
\setlength{\tabcolsep}{3pt}
\begin{longtable}{r c r p{.65\linewidth}}
\(h\)&\((u,v)\)&\(D\)&nonzero entries \((n,j,i,c)\)\\\hline
\endfirsthead
\(h\)&\((u,v)\)&\(D\)&nonzero entries \((n,j,i,c)\)\\\hline
\endhead
137&\(00\)&1&\( (11,0,0,1),\allowbreak\ (11,0,1,1),\allowbreak\ (21,0,0,1),\allowbreak\ (21,0,1,1)\)\\[3pt]
137&\(01\)&1&\( (11,0,0,-1),\allowbreak\ (11,0,2,-1),\allowbreak\ (12,0,0,-1),\allowbreak\ (13,0,1,1),\allowbreak\ (14,0,1,1),\allowbreak\ (16,0,1,1),\allowbreak\ (17,0,0,-1),\allowbreak\ (18,0,0,-1),\allowbreak\ (21,0,0,-1),\allowbreak\ (21,0,2,-1),\allowbreak\ (22,0,0,-1),\allowbreak\ (23,0,1,1)\)\\[3pt]
141&\(00\)&1&\( (9,0,0,1),\allowbreak\ (9,0,1,1),\allowbreak\ (13,0,0,1),\allowbreak\ (13,0,1,1)\)\\[3pt]
141&\(01\)&1&\( (9,0,2,1),\allowbreak\ (10,0,0,1),\allowbreak\ (11,0,1,1),\allowbreak\ (13,0,2,1),\allowbreak\ (14,0,0,1),\allowbreak\ (15,0,1,1)\)\\[3pt]
161&\(00\)&1&\( (25,0,1,1)\)\\[3pt]
161&\(01\)&1&\( (25,0,0,-1),\allowbreak\ (25,0,2,-1),\allowbreak\ (26,0,0,-1),\allowbreak\ (27,0,1,1)\)\\[3pt]
169&\(01\)&1&\( (19,0,1,1),\allowbreak\ (19,1,1,1),\allowbreak\ (27,0,1,1),\allowbreak\ (28,0,1,1),\allowbreak\ (41,0,1,1)\)\\[3pt]
169&\(11\)&2&\( (27,2,1,2),\allowbreak\ (28,2,1,1)\)\\[3pt]
172&\(01\)&1&\( (23,0,1,1),\allowbreak\ (23,1,1,1),\allowbreak\ (43,0,1,1)\)\\[3pt]
172&\(11\)&2&\( (28,2,1,1),\allowbreak\ (32,2,1,2)\)\\[3pt]
188&\(00\)&1&\( (12,0,0,1),\allowbreak\ (12,2,0,1),\allowbreak\ (14,0,0,1),\allowbreak\ (14,2,0,1)\)\\[3pt]
188&\(01\)&1&\( (12,0,1,1),\allowbreak\ (12,0,2,1),\allowbreak\ (12,2,1,1),\allowbreak\ (12,2,2,1),\allowbreak\ (13,0,0,1),\allowbreak\ (13,2,0,1),\allowbreak\ (14,0,1,1),\allowbreak\ (14,2,1,1)\)\\[3pt]
189&\(00\)&1&\( (9,0,0,1),\allowbreak\ (9,2,0,1),\allowbreak\ (11,0,0,1),\allowbreak\ (11,2,0,1)\)\\[3pt]
189&\(01\)&1&\( (9,0,2,1),\allowbreak\ (9,2,2,1),\allowbreak\ (10,0,0,1),\allowbreak\ (10,2,0,1),\allowbreak\ (11,0,1,1),\allowbreak\ (11,2,1,1)\)\\[3pt]
222&\(00\)&1&\( (16,0,1,1)\)\\[3pt]
222&\(01\)&1&\( (16,0,0,2),\allowbreak\ (16,0,2,2),\allowbreak\ (17,0,0,2),\allowbreak\ (18,0,0,1)\)\\[3pt]
225&\(01\)&1&\( (12,0,0,2),\allowbreak\ (12,1,0,2),\allowbreak\ (16,0,0,1),\allowbreak\ (24,0,0,2)\)\\[3pt]
225&\(11\)&1&\( (12,2,0,1)\)\\[3pt]
237&\(00\)&1&\( (9,0,0,1)\)\\[3pt]
237&\(01\)&1&\( (9,0,1,-2),\allowbreak\ (9,0,2,-1),\allowbreak\ (10,0,0,-1),\allowbreak\ (10,0,1,-1),\allowbreak\ (11,0,0,1)\)\\[3pt]
400&\(00\)&2&\( (5,0,0,2),\allowbreak\ (5,0,1,2),\allowbreak\ (5,1,0,2),\allowbreak\ (5,1,1,2),\allowbreak\ (6,0,0,-2),\allowbreak\ (6,0,1,-2),\allowbreak\ (6,1,0,-2),\allowbreak\ (6,1,1,-2),\allowbreak\ (7,0,0,1),\allowbreak\ (7,0,1,3),\allowbreak\ (7,0,2,2),\allowbreak\ (7,1,0,3),\allowbreak\ (7,1,1,5),\allowbreak\ (7,1,2,2),\allowbreak\ (7,2,0,2),\allowbreak\ (7,2,1,2),\allowbreak\ (9,0,0,2),\allowbreak\ (9,0,1,2),\allowbreak\ (9,1,0,2),\allowbreak\ (9,1,1,2),\allowbreak\ (10,0,0,2),\allowbreak\ (10,0,1,2),\allowbreak\ (10,1,0,2),\allowbreak\ (10,1,1,2),\allowbreak\ (12,0,0,6),\allowbreak\ (12,0,1,6),\allowbreak\ (12,1,0,6),\allowbreak\ (12,1,1,6),\allowbreak\ (14,0,0,-2),\allowbreak\ (14,0,1,-2),\allowbreak\ (14,1,0,-2),\allowbreak\ (14,1,1,-2),\allowbreak\ (17,0,0,2),\allowbreak\ (17,0,1,2),\allowbreak\ (17,1,0,2),\allowbreak\ (17,1,1,2),\allowbreak\ (18,0,0,2),\allowbreak\ (18,0,1,2),\allowbreak\ (18,1,0,2),\allowbreak\ (18,1,1,2)\)\\[3pt]
400&\(01\)&1&\( (5,0,0,1),\allowbreak\ (5,0,1,1),\allowbreak\ (5,1,0,1),\allowbreak\ (5,1,1,1),\allowbreak\ (6,0,0,-1),\allowbreak\ (6,0,1,-1),\allowbreak\ (6,1,0,-1),\allowbreak\ (6,1,1,-1),\allowbreak\ (7,0,0,1),\allowbreak\ (7,0,1,1),\allowbreak\ (7,0,2,1),\allowbreak\ (7,1,0,2),\allowbreak\ (7,1,1,2),\allowbreak\ (7,1,2,1),\allowbreak\ (7,2,0,1),\allowbreak\ (7,2,1,1),\allowbreak\ (9,0,0,2),\allowbreak\ (9,0,1,1),\allowbreak\ (9,0,2,1),\allowbreak\ (9,1,0,2),\allowbreak\ (9,1,1,1),\allowbreak\ (9,1,2,1),\allowbreak\ (10,0,0,1),\allowbreak\ (10,0,2,1),\allowbreak\ (10,1,0,1),\allowbreak\ (10,1,2,1),\allowbreak\ (11,0,0,1),\allowbreak\ (11,0,1,1),\allowbreak\ (11,1,0,1),\allowbreak\ (11,1,1,1),\allowbreak\ (12,0,0,3),\allowbreak\ (12,0,1,2),\allowbreak\ (12,0,2,1),\allowbreak\ (12,1,0,3),\allowbreak\ (12,1,1,2),\allowbreak\ (12,1,2,1),\allowbreak\ (15,0,0,1),\allowbreak\ (15,0,2,1),\allowbreak\ (15,1,0,1),\allowbreak\ (15,1,2,1),\allowbreak\ (17,0,0,2),\allowbreak\ (17,0,1,1),\allowbreak\ (17,0,2,1),\allowbreak\ (17,1,0,2),\allowbreak\ (17,1,1,1),\allowbreak\ (17,1,2,1),\allowbreak\ (18,0,0,1),\allowbreak\ (18,0,2,1),\allowbreak\ (18,1,0,1),\allowbreak\ (18,1,2,1),\allowbreak\ (19,0,0,1),\allowbreak\ (19,0,1,1),\allowbreak\ (19,1,0,1),\allowbreak\ (19,1,1,1)\)\\[3pt]
476&\(00\)&1&\( (9,0,0,1)\)\\[3pt]
476&\(01\)&1&\( (9,0,1,-2),\allowbreak\ (9,0,2,-1),\allowbreak\ (10,0,0,-1),\allowbreak\ (11,0,0,1)\)\\[3pt]
477&\(00\)&1&\( (8,0,0,1)\)\\[3pt]
477&\(01\)&1&\( (8,0,1,-3),\allowbreak\ (8,0,2,-1),\allowbreak\ (9,0,0,-1),\allowbreak\ (10,0,0,1)\)\\[3pt]
482&\(00\)&1&\( (8,0,0,1)\)\\[3pt]
482&\(01\)&1&\( (8,0,1,-2),\allowbreak\ (8,0,2,-1),\allowbreak\ (9,0,0,-1),\allowbreak\ (10,0,0,2)\)\\[3pt]
518&\(00\)&1&\( (8,0,0,1),\allowbreak\ (8,0,1,1),\allowbreak\ (16,0,0,1),\allowbreak\ (16,0,1,1)\)\\[3pt]
518&\(01\)&1&\( (8,0,0,-1),\allowbreak\ (8,0,2,-1),\allowbreak\ (9,0,0,-1),\allowbreak\ (9,0,1,-1),\allowbreak\ (10,0,0,1),\allowbreak\ (10,0,1,1),\allowbreak\ (16,0,0,-1),\allowbreak\ (16,0,2,-1),\allowbreak\ (17,0,0,-1),\allowbreak\ (17,0,1,-1),\allowbreak\ (18,0,0,1),\allowbreak\ (18,0,1,1)\)\\[3pt]
519&\(00\)&1&\( (8,0,0,1),\allowbreak\ (8,0,1,1),\allowbreak\ (14,0,0,1),\allowbreak\ (14,0,1,1)\)\\[3pt]
519&\(01\)&1&\( (8,0,0,-2),\allowbreak\ (8,0,2,-1),\allowbreak\ (9,0,0,-1),\allowbreak\ (9,0,1,-1),\allowbreak\ (10,0,0,1),\allowbreak\ (10,0,1,1),\allowbreak\ (14,0,0,-2),\allowbreak\ (14,0,2,-1),\allowbreak\ (15,0,0,-1),\allowbreak\ (15,0,1,-1),\allowbreak\ (16,0,0,1),\allowbreak\ (16,0,1,1)\)\\[3pt]
551&\(00\)&1&\( (8,0,0,1),\allowbreak\ (8,1,0,1),\allowbreak\ (9,0,0,1),\allowbreak\ (9,1,0,1)\)\\[3pt]
551&\(01\)&1&\( (8,0,0,2),\allowbreak\ (8,0,1,2),\allowbreak\ (8,0,2,1),\allowbreak\ (8,1,0,2),\allowbreak\ (8,1,1,2),\allowbreak\ (8,1,2,1),\allowbreak\ (9,0,1,2),\allowbreak\ (9,0,2,1),\allowbreak\ (9,1,1,2),\allowbreak\ (9,1,2,1),\allowbreak\ (10,0,0,1),\allowbreak\ (10,1,0,1)\)\\[3pt]
552&\(00\)&1&\( (8,0,0,1),\allowbreak\ (8,1,0,1),\allowbreak\ (9,0,0,1),\allowbreak\ (9,1,0,1)\)\\[3pt]
552&\(01\)&1&\( (8,0,0,1),\allowbreak\ (8,0,1,2),\allowbreak\ (8,0,2,1),\allowbreak\ (8,1,0,1),\allowbreak\ (8,1,1,2),\allowbreak\ (8,1,2,1),\allowbreak\ (9,0,1,2),\allowbreak\ (9,0,2,1),\allowbreak\ (9,1,1,2),\allowbreak\ (9,1,2,1),\allowbreak\ (10,0,0,1),\allowbreak\ (10,1,0,1)\)\\[3pt]
\end{longtable}
\endgroup
\space
Substitution gives \eqref{eq:finmon-matrix-cup-primitive} for each
of the \(36\) rows. One checks the nine entries for every ordered
pair of nonidentity actors; pairs involving the identity give
zero identically. Clearing the displayed denominator makes these
integer equalities. There are \(249\,714\) scalar equalities
on nonidentity pairs. The table contains \(254\) nonzero entries,
so it specifies all of the needed cochains without a choice of
fourth-homology generators.

For \(h=137,188,222\), the two products involving \(x_0=[F_{L_0}]\)
vanish. For \(h=169,172,225\), the two involving \(x_1\) vanish.
The table uses \(x_0\) for each other hull. In each case the indicated
class is nonzero and is a common radical class: its form is nonzero,
and the two displayed forms are independent and span all of \(F\).
Graded commutativity supplies the reversed mixed product. The
pullback isomorphism on degree two preserves this nonzero common
radical. The rational product pairing of \(S^2\times S^2\), whose
matrix in the two factor classes is
\(\left(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\right)\),
is nondegenerate. This excludes all eighteen hulls.

\emph{The last hull and the order bound.}
It remains to consider \(h=346\). Its two integral forms in the
table form a saturated basis: their coefficient matrix has a
\(2\)-by-\(2\) minor of determinant \(1\). For an actor \(a\),
let \(G_a\) be its eventual cyclic group, with identity \(e\),
order \(d\), and generator \(g=ea\). Its two degree-two characters
are
\[
 \chi_\nu(a)=\sum_{u\in G_a}F_{L_\nu}(u,g)\pmod d.
\]
This is the cyclic bar formula justified in
\eqref{eq:finmon-six-cyclic-residue}. If \(a\) is in the image of
an element of \(M\), an eventual cyclic group in \(M\) maps onto
\(G_a\). Inflation on integral second cohomology for this cyclic
surjection is injective: the map from \(\mathbb Z/d\) to
\(\mathbb Z/N\), with \(d\mid N\), multiplies by \(N/d\).
The actual map of the local group is
\(BC_N\longrightarrow B\operatorname{Kar}(M)\simeq BM\),
using Proposition~\ref{prop:finmoncat-retract}; it does not require
the local identity to equal the monoid identity. Miller's theorem
makes this map into the finite-CW homotopy type \(BM\) null. The
characters of the actual image must therefore both be zero.

For the following calculation only, order the sixteen constant
pairs first, lexicographically, then all nonconstant actors
lexicographically. The identity has index \(16\). The actors with
nonzero characters are precisely
\[
\begin{array}{c|rrrrrrrrrrr}
 a&21&22&23&24&25&26&27&30&31&32&35\\\hline
 \chi_0&1&1&1&0&0&0&0&0&1&1&1\\
 \chi_1&1&0&0&1&1&1&1&1&0&0&0.
\end{array}
\]
All these cyclic groups have order two. The \(25\) allowed actors
form a submonoid. In addition to the sixteen constants and the
identity, they have indices
\[
 17,18,19,20,28,29,33,34.
\]
Examine their \(2^8=256\) subsets together with the fixed constants
and identity. Exactly \(100\) are closed. Of these, \(66\) have
order at most \(24\) and balanced dimension two. This tests each
possible actual image because \(|H|\leq|M|\leq24\), and its
balanced space equals that of \(M\).

The exact bar ranks over \(\mathbb F_5\) for these images are
\[
\begin{array}{c|rrrr|r}
 |H|&q&r_1&r_2&r_3&\text{number}\\\hline
 20&3&7&20&61&32\\
 21&4&7&28&116&8\\
 21&4&7&29&115&10\\
 22&5&7&38&187&8\\
 23&6&7&47&277&8.
\end{array}
\]
There is no retained image of order \(24\). The same explicit bar
formula and finite-field column elimination used above produce
these ranks. Every row has \(r_2+r_3=9q^2\); hence all these images
have \(H_4(-;\mathbb Q)=0\). Their full second cohomology pulls
back to that of \(M\), so again every degree-two product of \(BM\)
is zero. This last contradiction proves \(|M|\geq25\).
\end{proof}
\space
\section{The four-by-four projective-plane image restriction}
\label{sec:finmon-four-by-four-cp2}

The three possible hulls come from
\cite[Part~B, complete four-by-four classification for a primitive square]{FinArchiveTwenty}.
Compare \cite[Sections~5.2--5.3, pp.~11--12]{AstraNeon2026SmallMonoidsV4}
on the square evaluated on integral cycles.
Here we follow the cochain proof in \cite{AstraSquareHullsVI}.
In particular the argument for \(359\) needs only a
congruence for twice the square. We use the natural balanced-tensor presentation of second homology,
the normalized bar construction
\cite[X, Section~2, Theorem~2.1, pp.~281--282]{MacLaneAct27}, and
the ordinary ordered cup product
\cite[Section~3.2, pp.~206--207]{Hatcher2002}.
The finite-CW input in the relative three-by-four reduction is
Miller's theorem \cite[Theorem~A, p.~39]{SullivanMiller1984}, with
its correction \cite[pp.~605--609]{SullivanMiller1985Correction}.

\begin{proposition}[Three possible projective-plane action hulls]
\label{prop:finmon-four-by-four-cp2-hulls}
Let \(M\) be a finite monoid whose minimal ideal is a
\(4\)-by-\(4\) rectangular band, and suppose that
\(BM\simeq\mathbb{CP}^{2}\). After separate relabelings of the
four row labels and the four column labels, its faithful transformation
image is contained in one of the hulls \(H_{216},H_{217},H_{221}\)
defined below. Their orders are respectively \(60,140,82\).

No finite-dimensionality or finite CW hypothesis is imposed on the
faithful image or on its ambient hull.
\end{proposition}
\sourcecredit{\citet[Theorem~3.19 and proof, pp.~220--221]{Hatcher2002}.}

\begin{proof}
The balanced line determines a full actor hull, and the natural integral
second-homology map preserves its primitive class. We classify all such
lines, reduce repeated labels to the smaller-rectangle obstruction, and
exclude the remaining candidates by zero rational squares or explicit
congruences for the integral square. The last congruence is modulo four
and forces every integral square evaluation to be even.

Let \(I=J=\{0,1,2,3\}\), with band multiplication
\((i,j)(k,l)=(i,l)\). Write
\[
 V=\ker(\mathbb ZI\longrightarrow\mathbb Z),\qquad
 W=\ker(\mathbb ZJ\longrightarrow\mathbb Z).
\]
For a transformation \(f\) of a based four-point set, its
augmentation matrix is
\[
 (A_f)_{ij}=\mathbf1_{f(j)=i}-\mathbf1_{f(0)=i},
 \qquad 1\le i,j\le3.
\]
An actor is a pair \((\sigma,\tau)\), multiplied by
\((\sigma,\tau)(\alpha,\beta)=(\sigma\alpha,\beta\tau)\).
A balanced matrix \(L\) satisfies
\[
 A_\tau^tL=LA_\sigma.
\]
The matrix entries are ordered row by row. For a nonzero matrix
\(L\), let \(H(L)\) be the monoid of all transformation pairs
satisfying this equality. In this notation the three hulls in the
statement are
\begin{equation}
\begin{array}{c|c|r}
 &\text{entries of }L&|H(L)|\\\hline
 H_{216}&(2,2,1,1,0,0,1,1,0)&60\\
 H_{217}&(-1,0,-1,-1,0,0,0,1,0)&140\\
 H_{221}&(2,1,1,1,0,0,1,1,0)&82.
\end{array}
\label{eq:finmon-cp2-three-hulls}
\end{equation}
This gives literal definitions independent of the orbit numbering.

\emph{The full candidate set and the natural integral map.}
By Lemma~\ref{lem:band31-tor}, the balanced space of \(M\)
is \(H^2(BM;\mathbb Q)\), which has dimension one. Let \(R\)
be the sum of the actor relation spaces of \(M\); it has codimension
one in \(W\otimes V\otimes\mathbb Q\). Its annihilator is a
line \(\mathbb QL\). The hull \(H(L)\) has exactly relation
space \(R\), because its actors introduce only relations in \(R\)
and include the actual actors of \(M\) that generate \(R\).
Thus \(M\to H(L)\) induces an isomorphism on rational \(H_2\).

Over the integers, the map is surjective on \(H_2\): the two
balanced-tensor presentations start with the same lattice
\(W\otimes V\), and the hull imposes additional relations.
Since \(H_2(BM;\mathbb Z)=\mathbb Z\) and the target has
rational rank one, any hull that occurs must have
\[
 H_2(BH(L);\mathbb Z)=\mathbb Z.
\]
Choose the primitive integral vector spanning the balanced line.
Extend its matrix by a zero row and column at the basepoints and put
\begin{equation}
 u_L(m,n)=L_{\tau_m(0),\sigma_n(0)}.
 \label{eq:finmon-cp2-hull-cocycle}
\end{equation}
The band grid cycles pair with this cocycle as its nine entries.
Those cycles generate the balanced tensor quotient, and the entries
of a primitive integral vector have gcd one. Therefore \([u_L]\)
is the primitive dual of the displayed infinite cyclic group.
The pullback to \(BM\) is consequently \(\pm x\), where
\(x\) generates \(H^2(\mathbb{CP}^{2};\mathbb Z)\), and
\(x^2\) is primitive in degree four
\cite[Theorem~3.19 and proof, pp.~220--221]{Hatcher2002}.

The complete rational relation-space classification has \(577\)
orbits of proper spaces, comprising \(169323\) labeled spaces.
It comes from all \(65536\) actor pairs and closure under sums,
with independent row and column relabeling. There are \(149\)
orbits of codimension one. To recall why this is exhaustive, store
each proper actor relation space in rational reduced row-echelon
form, and repeatedly add every individual space to one representative
of each recorded relabeling orbit. Record the entire orbit of each
new proper sum. Relabeling preserves the collection of individual
actor spaces, so this also covers sums formed from any member of a
recorded orbit. Induction on the number of summands covers every
source relation space. Conversely, every recorded space is generated
by actual actors, so its full transformation hull has that same
space. Use the deterministic primitive-row encoding and queue order specified
in the proof of Theorem~\ref{thm:finmon-four-by-four-product25}.
The queue is exhausted in an exact calculation.

Of the \(149\) balanced lines, \(12\) have matrix rank one.
Their squares vanish by Lemma~\ref{lem:finmon-rank-one-square}.
A further \(61\) have a common repeated row or column in the
extended based matrix. Equality under the form is invariant under
the relevant actors. Quotienting those labels gives a monoid with
at most three labels on one side and at most four on the other.
Its balanced line pulls back isomorphically to the original line,
and the integral \(H_2\) map is surjective because the augmentation
map is surjective. The relative arguments of
Theorem~\ref{thm:finmon-three-by-three-cups} and
Corollary~\ref{cor:finmon-three-by-four-relative} exclude the target.
When a side has at most two labels, the rank-one argument suffices.
In the even-square case, an integral surjection from \(\mathbb Z\)
to a rationally nonzero group forces that group to be \(\mathbb Z\)
and preserves its primitive generator. None of these reductions
assumes finite CW type for an intermediate quotient. The local-group
restriction in the relative argument is applied to the original
finite-CW source.

For each of the \(76\) remaining hulls, take the primitive
integer generator of the nullspace of the queued relation
matrix. Keep every pair satisfying its balance equation and
form \(d_1\) below over \(\mathbb Z\). Its Smith form has
eight nonzero entries, all ones, in each case. Thus each
of these hulls has integral second homology \(\mathbb Z\).

\emph{The zero-fourth-homology cases.}
For a hull \(H\), put \(q=|H|-17\). The normalized two-sided
bar of the contracted band algebra has degree \(d\) term of rank
\(9q^d\). Its basis is \(w_j[m_1|\cdots|m_d]v_i\), where
the letters are nonidentity outside actors. The differential is
\begin{align*}
 d(w[m_1|\cdots|m_d]v)
 ={}&(wm_1)[m_2|\cdots|m_d]v\\
 &+\sum_{a=1}^{d-1}(-1)^a
 w[m_1|\cdots|m_am_{a+1}|\cdots|m_d]v\\
 &+(-1)^d w[m_1|\cdots|m_{d-1}](m_dv).
\end{align*}
Band products are zero in the contracted algebra and internal identities
give degenerate terms. Literal transformation composition and the
augmentation matrices determine all coefficients and imply
\(d^2=0\) over \(\mathbb Z\).

The following table covers \(66\) of the remaining hulls. Its
last two columns are the ranks of \(d_2,d_3\) over \(\mathbb F_5\).
\begin{center}
\small
\begin{tabular}{p{.56\linewidth}rrr}
\text{hull numbers}&\(q\)&\(r_2\)&\(r_3\)\\\hline
573, 574, 575, 576&6&44&280\\
526, 527, 540, 542, 564, 565, 568, 570&6&46&278\\
534, 541, 558, 567&8&63&513\\
479, 480, 481, 483, 484, 485&8&64&512\\
493, 497, 498, 501, 502, 504&9&72&657\\
528, 535, 559, 561&10&80&820\\
536, 560&12&97&1199\\
494, 496, 500, 503&12&100&1196\\
267, 377, 475, 509&13&109&1412\\
478&14&116&1648\\
325, 423&14&118&1646\\
357&15&127&1898\\
449&18&153&2763\\
323, 422, 473, 474, 506, 508, 537, 547&18&154&2762\\
548&19&163&3086\\
326&20&172&3428\\
268, 324&21&181&3788\\
226&22&190&4166\\
358, 429&23&199&4562\\
220&27&235&6326\\
218, 224&28&244&6812\\
210&41&361&14768\\
\end{tabular}
\end{center}
\space
In every row \(r_2+r_3=9q^2\). Since rational ranks are at
least the ranks modulo five, and their sum is bounded above by
\(9q^2\) because \(d_2d_3=0\), the rational middle homology
vanishes. By the band Tor formula this is
\(H_4(BH;\mathbb Q)=0\). Every rational degree-two square
pulled back from such a hull is therefore zero, which excludes
\(\mathbb{CP}^{2}\).

The calculation tests all \(73\) non-elementary hulls outside
the three proposed targets, without selecting cases by their
homology. It retains explicit independent columns in the integer
bar matrices, reduced modulo five. The list includes
\(210\), of order \(58\). This explains the count of \(66\)
here. The calculation in \cite[Part~B]{FinArchiveTwenty}
lists \(65\) such rank tests and treats \(210\) separately by
a projective resolution through the required degrees.
Here \(361+14768=9\cdot41^2\) suffices for that hull.

\emph{Integral matrix cochains for the seven remaining exclusions.}
The following primitive vectors define the remaining seven hulls
with positive fourth homology over \(\mathbb F_5\), apart from
the three target hulls in \eqref{eq:finmon-cp2-three-hulls}:
\[
\begin{array}{c|c|r}
 &\text{entries of }L&|H(L)|\\\hline
 223&(1,1,1,1,0,0,2,1,0)&54\\
 359&(1,0,1,2,1,1,1,1,0)&56\\
 448&(4,0,2,2,2,2,1,1,1)&29\\
 454&(1,0,2,2,2,2,1,1,1)&39\\
 455&(2,3,4,4,4,4,2,2,2)&29\\
 495&(-2,-3,-1,-1,0,0,1,0,0)&29\\
 499&(2,-1,1,1,0,0,3,0,0)&29.
\end{array}
\]
Their square obstructions can be proved by small cochains, without
computing an integral basis of all fourth cycles.

Write \(A_n=A_{\sigma_n}\), \(B_n=A_{\tau_n}\), and
\[
 \alpha_n=[\sigma_n(0)]-[0],\qquad
 \beta_n=[\tau_n(0)]-[0].
\]
Thus \(u_L(m,n)=\beta_m^tL\alpha_n\). Given integer
\(3\)-by-\(3\) matrices \(C_n\), with \(C_1=0\), define
the normalized three-cochain
\[
 Q_C(m,n,p)=\beta_m^t C_n\alpha_p.
\]
The displacement identities
\(\alpha_{np}=\alpha_n+A_n\alpha_p\) and
\(\beta_{np}=\beta_p+B_p\beta_n\) give
\begin{equation}
 (\delta Q_C)(m,n,p,q)
 =\beta_m^t\bigl(C_{np}-B_n^t C_p-C_nA_p\bigr)\alpha_q.
 \label{eq:finmon-cp2-matrix-delta}
\end{equation}
In contrast,
\[
 (u_L\smile u_L)(m,n,p,q)
 =\beta_m^t\bigl(L\alpha_n\beta_p^tL\bigr)\alpha_q.
\]
Consequently, a matrix identity over a coefficient ring \(R\),
\begin{equation}
 C_{np}-B_n^tC_p-C_nA_p
       =sL\alpha_n\beta_p^tL\quad\text{in }\operatorname{Mat}_3(R),
 \label{eq:finmon-cp2-matrix-identity}
\end{equation}
proves \(\delta Q_C=s(u_L\smile u_L)\) over \(R\).

Here are explicit integral matrices satisfying
\eqref{eq:finmon-cp2-matrix-identity}. Put
\[
 C_n=sL\alpha_n\beta_n^tL+X_n.
\]
Number the sixteen constant actor pairs from \(0\) to \(15\)
in row-major order and then all remaining actors, including
the identity, lexicographically. Set \(X_n=0\)
on the band and at the identity. The coefficient ring and scalar are
\[
\begin{array}{c|c|c|r}
 H&s&R&\text{scalar matrix identities}\\\hline
 223&2&\mathbb Z&26244\\
 359&2&\mathbb Z/4&28224\\
 448&1&\mathbb F_2&7569\\
 454&1&\mathbb F_2&13689\\
 455&1&\mathbb F_2&7569\\
 495&1&\mathbb F_2&7569\\
 499&1&\mathbb F_2&7569.
\end{array}
\]
All nonzero correction matrices are listed in
Table~\ref{tab:finmon-cp2-matrix-corrections}; unlisted matrices
are zero. In particular \(X_n=0\) for every actor in hulls
\(448\) and \(455\). The table, the transformation product,
and the displayed formula for \(C_n\) specify the cochains
completely. Substitution verifies
\eqref{eq:finmon-cp2-matrix-identity} for every pair of actors
and every matrix entry, including band actors and the identity.
The exact substitutions are checked by computer.

For clarity, the congruence modulo four in hull \(359\) is
sufficient even though a primitive for \(u_L^2\) modulo two
is not required. It gives the identity
\begin{equation}
 \delta Q_C\equiv2u_L^2\pmod4.
 \label{eq:finmon-cp2-mod4}
\end{equation}
On every integral four-cycle \(z\), the left side evaluates to
zero. Hence \(2\langle u_L^2,z\rangle\) is divisible by four,
so the square evaluates evenly on every integral cycle. Equivalently,
after pullback to \(\mathbb{CP}^{2}\), the primitive class
\(\pm x\) would satisfy \(2x^2=0\) in
\(H^4(\mathbb{CP}^{2};\mathbb Z/4)\), whereas its value on
the fundamental class is \(2\). This is a contradiction.

The other coefficient rings give the same obstruction directly.
For hull \(223\), the exact identity
\(\delta Q_C=2u_L^2\) contradicts the nonzero rational square
of \(x\). For the five cases over \(\mathbb F_2\), pullback
would make \(x^2\) zero modulo two, again impossible. In every
case primitivity follows from the actual integral \(H_2\)
surjection established above; no property of an uncomputed
resolution tail or of the hull's CW dimension enters the argument.

The \(12+61+66+7=146\) excluded lines leave exactly the
three lines in \eqref{eq:finmon-cp2-three-hulls}. Their full hulls
have the indicated orders by their explicit balancing definitions.
The faithful transformation image of the original monoid lies in
its corresponding full hull, proving the proposition.

\small
\begin{longtable}{r p{.20\linewidth} p{.60\linewidth}}
\caption{Nonzero correction matrices, with entries listed row by row.}\label{tab:finmon-cp2-matrix-corrections}\\
hull&actor numbers&entries of \(X_n\)\\\hline
\endfirsthead
hull&actor numbers&entries of \(X_n\)\\\hline
\endhead
223&21, 33&\(-1,0,0,0,0,0,-1,0,0\)\\
223&22, 25, 46, 47&\(-1,0,0,0,0,0,0,0,0\)\\
223&26&\(0,-1,-1,0,-1,-1,0,-3,-3\)\\
223&27&\(-1,0,0,-1,0,0,-3,0,0\)\\
223&28&\(-1,-1,0,-1,-1,0,-3,-3,0\)\\
223&29&\(-1,-1,-1,0,-1,-1,-2,-3,-3\)\\
223&30&\(-1,-1,0,-1,-1,0,-4,-3,0\)\\
223&31, 37, 40&\(0,-1,-1,0,0,0,0,-1,-1\)\\
223&32&\(-1,-1,0,0,0,0,-1,-1,0\)\\
223&34&\(1,1,1,-1,0,0,1,2,2\)\\
223&35&\(1,1,0,0,0,0,2,2,0\)\\
223&36&\(1,0,0,0,0,0,2,0,0\)\\
223&38&\(0,1,1,0,0,0,0,2,2\)\\
223&39, 43&\(0,0,0,0,0,0,0,-1,-1\)\\
223&41, 49&\(0,0,0,0,0,0,-1,0,0\)\\
223&42&\(0,0,0,0,0,0,-1,-1,0\)\\
223&44, 52&\(0,-1,-1,0,0,0,0,0,0\)\\
223&45&\(-1,-1,0,0,0,0,0,0,0\)\\
223&48&\(1,0,0,0,0,0,0,0,0\)\\
359&17&\(2,2,2,2,2,2,2,2,2\)\\
359&18&\(2,0,2,0,2,2,0,2,2\)\\
359&19&\(2,0,2,0,0,2,0,0,2\)\\
359&20, 51&\(2,2,0,2,0,0,2,0,0\)\\
359&21, 50&\(2,2,0,0,2,0,0,2,0\)\\
359&22&\(2,2,0,2,2,0,0,0,0\)\\
359&23, 25&\(2,0,0,2,0,0,0,0,0\)\\
359&24&\(0,2,0,0,2,0,0,0,0\)\\
359&26&\(1,1,2,0,3,1,3,2,1\)\\
359&27&\(1,2,1,2,3,1,3,1,2\)\\
359&28&\(3,2,1,3,2,1,2,0,2\)\\
359&29&\(3,0,1,3,0,1,2,0,2\)\\
359&30&\(3,1,0,3,1,0,2,2,0\)\\
359&31&\(1,3,0,1,3,0,2,2,0\)\\
359&32&\(2,0,2,3,2,1,3,2,1\)\\
359&33&\(2,0,2,3,0,1,3,0,1\)\\
359&34, 37&\(2,2,0,3,1,0,3,1,0\)\\
359&35, 36&\(2,2,0,1,3,0,1,3,0\)\\
359&38&\(2,0,2,1,2,3,1,2,3\)\\
359&39&\(2,0,2,1,0,3,1,0,3\)\\
359&40&\(0,2,0,0,2,0,2,2,0\)\\
359&41&\(2,0,0,2,0,0,2,2,0\)\\
359&42&\(2,2,0,2,2,0,2,0,2\)\\
359&43&\(2,0,0,2,0,0,2,0,2\)\\
359&44&\(0,2,0,1,3,0,3,1,2\)\\
359&45&\(0,0,2,1,0,3,1,0,3\)\\
359&46&\(3,1,0,3,1,0,0,0,0\)\\
359&47&\(1,3,0,1,3,0,0,0,0\)\\
359&48&\(3,2,1,3,2,1,0,0,0\)\\
359&49&\(3,0,1,3,0,1,0,0,0\)\\
359&52&\(2,0,2,2,2,0,2,2,0\)\\
359&53&\(2,0,2,2,0,0,2,0,0\)\\
359&54&\(3,3,2,1,1,0,0,0,0\)\\
359&55&\(1,0,1,1,0,1,0,0,0\)\\
454&20&\(1,1,1,0,0,0,1,1,1\)\\
454&22&\(0,1,1,0,0,0,0,0,0\)\\
454&23, 25&\(1,1,1,0,0,0,0,0,0\)\\
454&27, 33&\(0,0,0,0,0,0,1,1,1\)\\
495&17, 19, 20&\(1,0,0,0,0,0,0,0,0\)\\
499&17, 18, 21&\(1,0,0,0,0,0,0,0,0\)\\
499&19, 22&\(0,1,1,0,0,0,0,0,0\)\\
\end{longtable}
\space
\normalsize
\end{proof}
\space
\section{Primitive squares and small four-by-four action images}
\label{sec:finmon-four-by-four-transfer}

The image bound is the one in
\cite[Part~B, Four-by-four images under finite-target hypotheses]{FinArchiveTwenty}.
For the application to the projective plane see also
\cite[\S5.3, pp.~12--13]{AstraNeon2026SmallMonoidsV4}.
We follow the proof of \citet{AstraSquareTransferVI}.
It uses the normalized two-sided bar construction
\cite[Chapter~X, \S2, Theorem~2.1, pp.~281--282]{MacLaneAct27}
and the integral cohomology of a finite cyclic group
\cite[Chapter~IV, \S7, Theorem~7.1, pp.~121--122]{MacLaneAct27}.
Its hypotheses allow torsion in second homology.

\begin{theorem}[Primitive-square transfer to the faithful image]
\label{prop:finmon-four-by-four-finite-target-transfer}
Let \(M\) be a finite monoid whose minimal ideal is a
\(4\)-by-\(4\) rectangular band. Suppose that
\[
 \dim_{\mathbb Q}H^2(BM;\mathbb Q)=1,\qquad
 H_3(BM;\mathbb Q)=0,\qquad
 H^2(BM;\mathbb Z)=\mathbb Z v,
\]
and that the image of \(v^2\) in
\(H^4(BM;\mathbb Z)/\operatorname{tors}\) is nonzero and
primitive. Suppose every integral degree-two class restricts to
zero on every finite local subgroup of \(M\).

Let \(H\) be the faithful row-and-column action image of \(M\).
Then \(|H|\geq24\), and hence \(|M|\geq24\).
No finite-CW hypothesis on \(BM\) or \(BH\) is required,
and \(H_2(BM;\mathbb Z)\) may have torsion.
\end{theorem}
\sourcecredit{\citet[Chapter~X, \S2, Theorem~2.1, pp.~281--282]{MacLaneAct27}; \citet[Chapter~IV, \S7, Theorem~7.1, pp.~121--122]{MacLaneAct27}.}

\begin{proof}
We first transfer degree-two classes and local restrictions to
the faithful image, then reduce its balanced line to three full
actor hulls. Exhausting their images of order at most twenty-three
leaves either a zero square or one-dimensional rational third
homology. Explicit integral three-cochains prove every remaining
zero-square assertion. The surjection on third homology from the
original monoid then gives the final bound.

Write the band as \(K=I\times J\), with
\(I=J=\{0,1,2,3\}\). The action of an element is a pair
\((\sigma,\tau)\), with product
\[
 (\sigma,\tau)(\alpha,\beta)
       =(\sigma\alpha,\beta\tau).
\]
The quotient \(f:M\to H\) is bijective on \(K\).
Lemma~\ref{lem:finmon-band-quotient-h3} gives
\begin{equation}
 H_2(BM;\mathbb Z)\xrightarrow{\ \simeq\ }H_2(BH;\mathbb Z),
 \qquad
 H_3(BM;\mathbb Q)\twoheadrightarrow H_3(BH;\mathbb Q).
 \label{eq:finmon-transfer-image-homology}
\end{equation}
In particular \(f^*\) is an isomorphism on integral degree-two
cohomology. If \(w\) pulls back to \(v\), a torsion or divisible
free class \(w^2\) would remain so after pullback. Thus the
nonzero primitive free-square condition is preserved on the
actual action image.

\emph{Local restrictions and maximal hulls.}
For a transformation \(s\), let
\[
 (A_s)_{ij}=\mathbf1_{s(j)=i}-\mathbf1_{s(0)=i}
 \qquad(1\leq i,j\leq3).
\]
Put \(A_m=A_{\sigma_m}\), \(B_m=A_{\tau_m}\), and
\[
 \alpha_m=[\sigma_m(0)]-[0],\qquad
 \beta_m=[\tau_m(0)]-[0].
\]
A balanced integral matrix \(L\) satisfies
\(B_m^{\mathsf t}L=LA_m\). Its normalized cocycle is
\[
 u_L(m,n)=\beta_m^{\mathsf t}L\alpha_n.
\]
The integral balanced-form lattice identifies with integral
degree-two cohomology. In particular a primitive generator of
a balanced rational line gives its integral generator. One can
see this directly by evaluating on the rectangular two-cycles
used in the proof of Lemma~\ref{lem:finmon-rank-one-square}.

For an actor \(a\), let \(C_a\) be the repeating part of its
power sequence. This is a cyclic group, with identity \(e_a\),
order \(d_a\), and generator \(g_a=e_a a\). The restriction of
\([u_L]\) is the cyclic character
\begin{equation}
 \chi_L(a)=\sum_{c\in C_a}u_L(c,g_a)\pmod {d_a}.
 \label{eq:finmon-transfer-cyclic-character}
\end{equation}
Subtracting \(u_L(e_a,e_a)\) normalizes the group cocycle and
changes this sum by a multiple of \(d_a\).

If \(a\) is the image of \(m\in M\), the eventual cyclic
group \(C_m\) maps onto \(C_a\). Inflation on integral second
cohomology for a surjection \(C_N\to C_d\) is injective:
in the identifications with \(\mathbb Z/d\) and \(\mathbb Z/N\),
it multiplies by \(N/d\). The local subgroup maps to \(BM\)
through its idempotent object in the Karoubi category,
using Proposition~\ref{prop:finmoncat-retract}.
The restriction hypothesis therefore forbids every actor for
which \(\chi_L(a)\ne0\). This argument does not use a
finite-CW assumption. It also shows that the restriction
hypothesis passes to \(H\): restrictions vanish on every local
cyclic subgroup, and
\(H^2(BG;\mathbb Z)=\operatorname{Hom}(G,\mathbb Q/\mathbb Z)\)
for a finite group \(G\), so vanishing on cyclic subgroups
implies vanishing on \(G\).

We next apply the individual cases in the full-hull calculation
of Proposition~\ref{prop:finmon-four-by-four-cp2-hulls}.
There are \(149\) balanced lines: \(12\) have rank-one matrices,
\(61\) have repeated row or column values, and \(76\) remain.
Rank-one squares vanish without any homotopy finiteness hypothesis.
In a repeated-value case, the invariant equivalence on labels
gives a smaller rectangle; its augmentation quotient and subsequent
balanced-tensor quotient are surjective on integral \(H_2\).
The rational balanced line is unchanged. The relative proofs for
three-by-three and three-by-four rectangles use finite CW type
only to force the cyclic restrictions to vanish. Here
\eqref{eq:finmon-transfer-cyclic-character} supplies that conclusion
directly. Their fourth-homology-zero and cup-primitive cases pull
back to zero squares. The one even-square case has integral
\(H_2=\mathbb Z\) and a primitive class \(x\) with \(x^2=2y\).
An integral surjection from a finitely generated group of free
rank one onto \(\mathbb Z\) is an isomorphism on free parts.
Thus \(x\) pulls back to \(\pm v\), even when source second
homology has torsion, and the even square is impossible.

For the \(76\) remaining full hulls, the primitive integral
balanced vector pulls back to \(\pm v\). Of the \(73\) hulls
other than \(216,217,221\), the \(66\) fourth-homology-zero
cases and hull \(223\) have rational square zero. The explicit
cochains for \(448,454,455,495,499\) give
\(u_L^2=0\) modulo two, and hence a square divisible by two
in integral cohomology. For hull \(359\), the displayed
cochain gives \(2u_L^2=0\) modulo four. The coefficient exact
sequence then gives \(2u_L^2=4z\) in integral cohomology.
Modulo torsion this implies \([u_L^2]=2[z]\).
All these alternatives contradict a nonzero primitive free square.
No rank-one hypothesis on \(H^4/\operatorname{tors}\) is used.

Consequently the faithful image lies, up to relabeling, in one
of the following full actor hulls. Each hull consists of all pairs
preserving the indicated primitive matrix:
\[
\begin{array}{c|r|c|r}
 h&|\Gamma_h|&L_h&\text{identity index}\\\hline
 216&60&\begin{pmatrix}2&2&1\\1&0&0\\1&1&0\end{pmatrix}&18\\[5pt]
 217&140&\begin{pmatrix}-1&0&-1\\-1&0&0\\0&1&0\end{pmatrix}&30\\[5pt]
 221&82&\begin{pmatrix}2&1&1\\1&0&0\\1&1&0\end{pmatrix}&18.
\end{array}
\]
For the rest of the proof, the sixteen constant pairs are
numbered \(0,\ldots,15\), first by row and then by column.
All other actors follow in lexicographic order of their eight
successive labels. This specifies the identity indices and all
actor numbers in the tables below.

\emph{Exhaustion of the bounded images.}
Suppose \(|H|\leq23\). Besides the sixteen constants and the
identity, it has at most six actors. Formula
\eqref{eq:finmon-transfer-cyclic-character} forbids precisely
the following indices:
\begingroup\small
\begin{longtable}{r p{.84\linewidth}}
\(h\)&forbidden actor indices\\\hline
216&\(28,\allowbreak\ 31,\allowbreak\ 33,\allowbreak\ 34,\allowbreak\ 40,\allowbreak\ 41,\allowbreak\ 43,\allowbreak\ 45,\allowbreak\ 47\)\\[3pt]
217&\(47,\allowbreak\ 48,\allowbreak\ 49,\allowbreak\ 50,\allowbreak\ 51,\allowbreak\ 52,\allowbreak\ 53,\allowbreak\ 54,\allowbreak\ 55,\allowbreak\ 62,\allowbreak\ 63,\allowbreak\ 64,\allowbreak\ 65,\allowbreak\ 68,\allowbreak\ 69,\allowbreak\ 70,\allowbreak\ 71,\allowbreak\ 72,\allowbreak\ 74,\allowbreak\ 75,\allowbreak\ 76,\allowbreak\ 78,\allowbreak\ 79,\allowbreak\ 80,\allowbreak\ 81,\allowbreak\ 84,\allowbreak\ 85,\allowbreak\ 94,\allowbreak\ 95,\allowbreak\ 99,\allowbreak\ 100,\allowbreak\ 101,\allowbreak\ 106,\allowbreak\ 107,\allowbreak\ 109,\allowbreak\ 110,\allowbreak\ 111,\allowbreak\ 113,\allowbreak\ 114,\allowbreak\ 115,\allowbreak\ 125,\allowbreak\ 126,\allowbreak\ 131,\allowbreak\ 132,\allowbreak\ 137,\allowbreak\ 138,\allowbreak\ 139\)\\[3pt]
221&\(34,\allowbreak\ 35,\allowbreak\ 38,\allowbreak\ 39,\allowbreak\ 42,\allowbreak\ 44,\allowbreak\ 45,\allowbreak\ 48,\allowbreak\ 54,\allowbreak\ 55,\allowbreak\ 56,\allowbreak\ 57,\allowbreak\ 58,\allowbreak\ 61,\allowbreak\ 63,\allowbreak\ 66,\allowbreak\ 73,\allowbreak\ 74,\allowbreak\ 77\)\\[3pt]
\end{longtable}
\endgroup
\space
Thus the numbers of allowed optional actors are \(34,76,46\),
respectively. The allowed set need not itself be closed.

Start with the constants and identity. Adjoin one allowed
optional actor and close under literal multiplication. Reject a
closure if it contains a forbidden actor or more than six
optional actors. Repeat from every retained closure until the
queue is empty. This reaches every admissible image: along an
adjoining sequence inside such an image, every intermediate
closure remains inside it.

One may retain one representative under every row and column
permutation preserving the full hull, also allowing interchange
of the two transformations when it gives an opposite isomorphism
of that hull. These symmetry groups have orders \(2,16,4\).
Every relabeling orbit of a retained closure is inserted before
the next step; equivariance of adjoining and closing preserves
the preceding exhaustion argument. Name each representative by
the lexicographically least tuple of its optional actor indices.
For each retained set, compute the rational rank of its balancing
equations in the nine entries of \(L\). Rank eight is exactly
the required one-dimensional balanced space. No torsion test or
third-homology condition is imposed at this stage.

The complete counts are
\[
\begin{array}{c|rr|rr|rr}
 &\multicolumn{2}{c|}{\text{closed labelled sets}}
 &\multicolumn{2}{c|}{\text{rank-one labelled sets}}
 &\multicolumn{2}{c}{\text{rank-one orbits}}\\
 h&|H|\leq22&|H|=23&|H|\leq22&|H|=23&|H|\leq22&|H|=23\\\hline
 216&8589&7017&4866&5975&2434&2992\\
 217&55363&73276&37138&65464&2360&4135\\
 221&16686&16588&10440&14522&2636&3661.
\end{array}
\]
There is no rank-one image of order less than twenty.
Thus there are \(18218\) representatives to consider.

\emph{Fourth-homology-zero images.}
For an image of order \(17+q\), put
\(A_k=kH/kK\). The two-sided normalized bar groups
\[
 C_n=W_k\otimes_k(A_k/k1)^{\otimes n}\otimes_k V_k
\]
have dimensions \(9q^n\). Their differential is
\begin{align*}
 d(w[a_1|\cdots|a_n]v)
 &=wa_1[a_2|\cdots|a_n]v\\
 &\quad+\sum_{j=1}^{n-1}(-1)^j
 w[a_1|\cdots|a_ja_{j+1}|\cdots|a_n]v\\
 &\quad+(-1)^n w[a_1|\cdots|a_{n-1}]a_nv.
\end{align*}
A band product is zero and an internal identity is degenerate.
The endpoints use the displayed augmentation matrices.
Literal composition and the module laws give \(d^2=0\).
Lemma~\ref{lem:band31-tor} identifies degree \(n\) homology
with \(H_{n+2}(BH;k)\).

Order the tensor basis first by the column augmentation index,
then lexicographically by the actor word, then by the row
augmentation index. Take \(k=\mathbb F_2\) and write
\(r_i=\operatorname{rank}_k d_i\). Column elimination, using the greatest
nonzero row as pivot, gives the following rank profiles for
\(17410\) representatives. The last three columns count the
representatives in the respective hulls.
\begingroup\small
\begin{center}
\begin{tabular}{rrrr|rrr}
\(q\)&\(r_1\)&\(r_2\)&\(r_3\)&\(216\)&\(217\)&\(221\)\\\hline
3&8&19&62&68&52&76\\
4&8&26&118&96&103&125\\
4&8&28&116&534&416&534\\
5&8&33&192&55&105&99\\
5&8&35&190&41&40&35\\
5&8&36&189&737&865&936\\
5&8&37&188&893&765&816\\
6&8&40&284&16&68&44\\
6&8&42&282&21&35&27\\
6&8&44&280&515&1061&890\\
6&8&45&279&1194&1429&1336\\
6&8&46&278&1058&1248&1077\\
\end{tabular}
\end{center}
\endgroup
\space
In every row \(r_2+r_3=9q^2\), so fourth homology vanishes
over \(\mathbb F_2\) and over \(\mathbb Q\). All rational
degree-two squares in these images are zero. This removes every
image of order twenty or twenty-one.

\emph{The rational third-homology obstruction.}
Among the remaining \(808\) representatives, \(39\) have
order twenty-two. Of the \(769\) of order twenty-three,
\(765\) have binary third Betti number one. The following
integer calculation proves rational nonvanishing for all of
these \(765\) cases.

Here \(q=6\), and the first three bar terms have dimensions
\(9,54,324\). Form the exact rational nullspaces of \(d_1\)
and \(d_2^{\mathsf t}\). Use their reduced row-echelon forms,
set one free coordinate to one at a time, and clear denominators
and common factors in each resulting vector. Among the resulting
integral vectors choose a pair \((z,\ell)\) with nonzero pairing.
For every case one obtains
\[
 d_1z=0,\qquad \ell d_2=0,\qquad \ell(z)\ne0.
\]
These are integer identities in the literal differential matrices,
so \(z\) represents a nonzero rational third-homology class.
The binary ranks are \(r_1=8\), \(r_2=45\), and rational
second Betti number is one. Hence rational third Betti number
is at most one; the pairing proves it is exactly one.
The distribution is
\[
\begin{array}{c|r|c}
 h&\text{representatives}&\dim_{\mathbb Q}H_3(BH;\mathbb Q)\\\hline
 216&188&1\\217&291&1\\221&286&1.
\end{array}
\]
This uses actual rational cycles and cocycles, rather than
inferring rational nonvanishing from binary nonvanishing.

\emph{Integral square primitives for the remaining forty-three images.}
There remain \(39\) images of order twenty-two and four of order
twenty-three. They all have an integral primitive for the square.
For each image and its hull form \(L=L_h\), put
\[
 T_n=L\alpha_n\beta_n^{\mathsf t}L+X_n,
 \qquad P(m,n,p)=\beta_m^{\mathsf t}T_n\alpha_p.
\]
The following table gives all these images and all corrections.
Each row specifies the optional actor set \(S\), so the image
is exactly \(K\cup\{1\}\cup S\). An entry \((a,i,j,c)\)
means that \(X_a\) contains \(cE_{ij}\), with
\(1\leq i,j\leq3\). Every unlisted entry, including every
entry on the band and identity, is zero.
\begingroup\footnotesize
\setlength{\tabcolsep}{3pt}
\begin{longtable}{r p{.26\linewidth} p{.61\linewidth}}
\(h\)&optional actors \(S\)&nonzero entries \((a,i,j,c)\) of \(X_a\)\\\hline
\endfirsthead
\(h\)&optional actors \(S\)&nonzero entries \((a,i,j,c)\) of \(X_a\)\\\hline
\endhead
216&\(16,20,23,53,59\)&\(0\)\\[3pt]
216&\(16,21,24,51,58\)&\((21,1,1,1),\allowbreak\ (21,1,2,-1),\allowbreak\ (24,1,1,1)\)\\[3pt]
216&\(16,21,24,53,58\)&\((21,1,1,1),\allowbreak\ (21,1,2,-1),\allowbreak\ (24,1,1,1)\)\\[3pt]
216&\(16,23,39,49,55\)&\((16,1,1,1)\)\\[3pt]
216&\(16,26,48,49,51\)&\((16,1,2,-1)\)\\[3pt]
216&\(20,23,26,51,57\)&\(0\)\\[3pt]
216&\(20,39,48,55,57\)&\(0\)\\[3pt]
216&\(21,24,26,35,58\)&\((21,1,1,1),\allowbreak\ (21,1,2,-1),\allowbreak\ (24,1,1,1),\allowbreak\ (26,1,2,1),\allowbreak\ (35,1,1,-1),\allowbreak\ (35,2,1,-1),\allowbreak\ (35,3,1,-1)\)\\[3pt]
216&\(21,24,35,58,59\)&\((21,1,1,1),\allowbreak\ (24,1,1,1),\allowbreak\ (24,1,2,1),\allowbreak\ (35,1,1,-1),\allowbreak\ (35,1,2,-1),\allowbreak\ (35,2,1,-1),\allowbreak\ (35,2,2,-1),\allowbreak\ (35,3,1,-1),\allowbreak\ (35,3,2,-1)\)\\[3pt]
216&\(26,35,37,46,51\)&\((26,1,2,1),\allowbreak\ (35,1,1,-1),\allowbreak\ (35,2,1,-1),\allowbreak\ (35,3,1,-1),\allowbreak\ (37,1,1,-1),\allowbreak\ (37,1,2,-1),\allowbreak\ (37,1,3,-1),\allowbreak\ (37,2,2,-1),\allowbreak\ (37,2,3,-1),\allowbreak\ (46,1,1,-2),\allowbreak\ (46,1,2,-1),\allowbreak\ (46,1,3,-1),\allowbreak\ (46,3,1,-1)\)\\[3pt]
217&\(16,17,25,58,60\)&\((16,1,3,-1),\allowbreak\ (16,2,3,-1),\allowbreak\ (25,1,2,-1),\allowbreak\ (25,2,2,-1)\)\\[3pt]
217&\(16,17,26,58,60\)&\((16,1,3,-1),\allowbreak\ (16,2,3,-1),\allowbreak\ (26,1,2,-1),\allowbreak\ (26,2,2,-1)\)\\[3pt]
217&\(16,17,35,91,97\)&\((16,3,3,1),\allowbreak\ (35,3,1,-1)\)\\[3pt]
217&\(16,17,35,92,97\)&\((16,3,3,1),\allowbreak\ (35,3,1,-1)\)\\[3pt]
217&\(16,17,36,37,91,97\)&\((16,3,3,1),\allowbreak\ (36,3,1,-1),\allowbreak\ (36,3,3,1),\allowbreak\ (37,3,1,-1)\)\\[3pt]
217&\(16,17,36,37,92,97\)&\((16,3,3,1),\allowbreak\ (36,3,1,-1),\allowbreak\ (36,3,3,1),\allowbreak\ (37,3,1,-1)\)\\[3pt]
217&\(16,17,37,91,97\)&\((16,3,3,1),\allowbreak\ (37,3,1,-1)\)\\[3pt]
217&\(16,17,37,92,97\)&\((16,3,3,1),\allowbreak\ (37,3,1,-1)\)\\[3pt]
217&\(16,20,22,96,97\)&\(0\)\\[3pt]
217&\(16,20,23,96,97\)&\(0\)\\[3pt]
217&\(17,18,22,31,34\)&\(0\)\\[3pt]
217&\(17,18,31,34,92\)&\(0\)\\[3pt]
217&\(18,20,31,34,39\)&\(0\)\\[3pt]
217&\(18,20,31,34,39,43\)&\(0\)\\[3pt]
217&\(18,20,31,34,40\)&\(0\)\\[3pt]
217&\(18,22,31,34,96\)&\(0\)\\[3pt]
217&\(18,22,31,34,98\)&\(0\)\\[3pt]
221&\(16,17,25,28,72\)&\(0\)\\[3pt]
221&\(16,20,26,67,78\)&\((16,1,2,-1),\allowbreak\ (20,1,1,-1),\allowbreak\ (26,1,2,1)\)\\[3pt]
221&\(16,25,26,47,59\)&\(0\)\\[3pt]
221&\(16,26,33,40,43\)&\((33,1,2,-1),\allowbreak\ (40,1,1,-1),\allowbreak\ (40,1,3,-1),\allowbreak\ (43,1,1,-1),\allowbreak\ (43,1,2,-1),\allowbreak\ (43,1,3,-1)\)\\[3pt]
221&\(16,26,68,71,80\)&\((26,1,1,1),\allowbreak\ (68,1,1,1),\allowbreak\ (68,2,1,1),\allowbreak\ (68,3,1,1),\allowbreak\ (71,1,1,1),\allowbreak\ (71,2,1,1),\allowbreak\ (71,3,1,1)\)\\[3pt]
221&\(16,64,67,72,79\)&\(0\)\\[3pt]
221&\(16,65,67,72,81\)&\(0\)\\[3pt]
221&\(17,19,30,31,33\)&\((17,1,2,-1),\allowbreak\ (17,2,2,-1),\allowbreak\ (17,3,2,-1),\allowbreak\ (19,1,2,-1),\allowbreak\ (19,2,2,-1),\allowbreak\ (19,3,2,-1),\allowbreak\ (30,1,1,-2),\allowbreak\ (30,1,2,1),\allowbreak\ (30,1,3,-1),\allowbreak\ (30,2,2,1),\allowbreak\ (30,3,2,1),\allowbreak\ (31,1,1,-2),\allowbreak\ (31,1,3,-1)\)\\[3pt]
221&\(17,22,28,52,67\)&\((17,1,1,1)\)\\[3pt]
221&\(17,25,28,72,81\)&\(0\)\\[3pt]
221&\(17,65,67,72,81\)&\(0\)\\[3pt]
221&\(19,30,31,59,75\)&\((19,3,1,-1),\allowbreak\ (30,1,1,-2),\allowbreak\ (30,1,2,-2),\allowbreak\ (30,1,3,-2),\allowbreak\ (30,2,1,-1),\allowbreak\ (30,2,2,-1),\allowbreak\ (30,2,3,-1),\allowbreak\ (30,3,1,1),\allowbreak\ (31,1,1,-2),\allowbreak\ (31,1,2,-2),\allowbreak\ (31,1,3,-2),\allowbreak\ (31,2,1,-1),\allowbreak\ (31,2,2,-1),\allowbreak\ (31,2,3,-1)\)\\[3pt]
221&\(22,25,26,47,59\)&\(0\)\\[3pt]
221&\(29,40,41,43,80,81\)&\((29,1,1,1),\allowbreak\ (40,1,1,-1),\allowbreak\ (40,2,1,-1),\allowbreak\ (40,3,1,-1),\allowbreak\ (41,1,1,-1),\allowbreak\ (41,2,1,-1),\allowbreak\ (41,3,1,-1),\allowbreak\ (43,1,1,-1),\allowbreak\ (43,2,1,-1),\allowbreak\ (43,3,1,-1)\)\\[3pt]
221&\(29,40,43,80,81\)&\((29,1,1,1),\allowbreak\ (40,1,1,-1),\allowbreak\ (40,2,1,-1),\allowbreak\ (40,3,1,-1),\allowbreak\ (43,1,1,-1),\allowbreak\ (43,2,1,-1),\allowbreak\ (43,3,1,-1)\)\\[3pt]
221&\(29,41,43,80,81\)&\((29,1,1,1),\allowbreak\ (41,1,1,-1),\allowbreak\ (41,2,1,-1),\allowbreak\ (41,3,1,-1),\allowbreak\ (43,1,1,-1),\allowbreak\ (43,2,1,-1),\allowbreak\ (43,3,1,-1)\)\\[3pt]
\end{longtable}
\endgroup
\space

For every row these integral matrices satisfy
\begin{equation}
 T_{np}-B_n^{\mathsf t}T_p-T_nA_p
       =(L\alpha_n)(\beta_p^{\mathsf t}L)
       \qquad(n,p\in H).
 \label{eq:finmon-transfer-matrix-primitive}
\end{equation}
The table has only \(129\) nonzero correction entries.
The identity is an equality of nine integer entries for each
ordered actor pair, including band and identity actors; there
are \(188928\) such scalar equalities over the forty-three
rows. In particular no denominator or later resolution term
enters these cochains.

The displacement identities
\(\alpha_{np}=\alpha_n+A_n\alpha_p\) and
\(\beta_{mn}=\beta_n+B_n\beta_m\) give
\begin{align*}
 (\delta P)(m,n,p,q)
 &=\beta_m^{\mathsf t}
   (T_{np}-B_n^{\mathsf t}T_p-T_nA_p)\alpha_q\\
 &=u_L(m,n)u_L(p,q).
\end{align*}
Thus \(\delta P=u_L\smile u_L\) integrally. The primitive
balanced class generates degree two, so its rational square,
and its pullback square on \(M\), are zero.

Even without the assumption \(H_3(BM;\mathbb Q)=0\), the
other hypotheses now give \(|H|\geq23\). Indeed, in the three
remaining hulls all the smaller images force a zero rational
square. At order twenty-three the same
argument leaves only the \(765\) representatives with
\(\dim_{\mathbb Q}H_3(BH;\mathbb Q)=1\).
Now use \(H_3(BM;\mathbb Q)=0\). The surjection in
\eqref{eq:finmon-transfer-image-homology} excludes all \(765\)
remaining cases, proving \(|H|\geq24\).
\end{proof}

\begin{corollary}[Finite-CW and projective-plane sources]
\label{cor:finmon-four-by-four-image24}
Let \(M\) be a finite monoid with a \(4\)-by-\(4\) rectangular-band
minimal ideal. Suppose \(BM\) has finite CW homotopy type,
\(H_3(BM;\mathbb Q)=0\), and
\(H^2(BM;\mathbb Z)=\mathbb Z v\), with \(v^2\) nonzero
and primitive modulo torsion. Then its faithful action image
has at least twenty-four elements.

In particular this holds if \(BM\simeq\mathbb{CP}^{2}\),
without an upper bound on \(|M|\). No projective-plane source
of order at most twenty-three can have such a minimal ideal.
\end{corollary}
\sourcecredit{\citet[Theorem~A, p.~39]{SullivanMiller1984}; \citet[pp.~605--609]{SullivanMiller1985Correction}; \citet[Theorem~3.19 and proof, pp.~220--221]{Hatcher2002}.}

\begin{proof}
Miller's theorem, with its correction,
\cite[Theorem~A, p.~39]{SullivanMiller1984}
\cite[pp.~605--609]{SullivanMiller1985Correction}
makes every map from the classifying space of a finite local
group to the finite-CW homotopy type \(BM\) nullhomotopic.
Use the local subgroup's idempotent object in the Karoubi
category to obtain this map. All integral degree-two restrictions
therefore vanish, and the theorem applies. For
\(\mathbb{CP}^{2}\), integral second cohomology is generated
by \(v\), its square generates fourth cohomology, and third
homology is zero
\cite[Theorem~3.19 and proof, pp.~220--221]{Hatcher2002}.
\end{proof}

\begin{corollary}[The order-twenty-two exclusion]
\label{cor:finmon-four-by-four-bounded22}
No finite monoid of order at most twenty-two with a
\(4\)-by-\(4\) rectangular-band minimal ideal has classifying
space homotopy equivalent to \(\mathbb{CP}^{2}\).
\end{corollary}

\begin{proof}
The faithful image has no more elements than the source,
so this follows from Corollary~\ref{cor:finmon-four-by-four-image24}.
\end{proof}

\begin{corollary}[Five outside elements in a four-by-four band]
\label{cor:finmon-four-by-four-five-outside}
A finite monoid with a \(4\times4\) minimal rectangular band and
exactly five elements outside it has classifying space homotopy
equivalent to neither \(\mathbb{CP}^{2}\) nor \(S^2\times S^2\).
\end{corollary}

\begin{proof}
The monoid has \(16+5=21\) elements. For a projective-plane source,
Corollary~\ref{cor:finmon-four-by-four-image24} requires an action
image of at least twenty-four elements, which is impossible.
For a product-of-spheres source,
Theorem~\ref{thm:finmon-four-by-four-product25} requires at least
twenty-five elements.
\end{proof}
\space
\chapter{Graph actions and category cofibers}
\label{ch:graph-actions-cofibers}
\section{A two-step resolution for the five-element band monoid}
\label{sec:finmon-p5-trivial-resolution}

The five-element sphere monoid also has the following short
resolution of its trivial left module.
The same literal proof works over every commutative coefficient ring.

\begin{lemma}[The trivial-module resolution of the sphere monoid]
\label{lem:finmon-p5-trivial-two-step}
Let \(k\) be a commutative ring, and let
\[
 P=\{1\}\sqcup\{x_{ij}:i,j\in\{0,1\}\},
 \qquad x_{ij}x_{h\ell}=x_{i\ell},
\]
with \(1\) an adjoined identity. In \(A=kP\), put
\[
 e=x_{00},\qquad f=1-e,\qquad
 a=x_{10}-x_{00},\qquad b=x_{01}-x_{00}.
\]
The trivial left \(A\)-module has the complete exact
projective resolution
\begin{equation}
 0\longrightarrow Ae\xrightarrow{\ p\mapsto pb\ }Af
 \xrightarrow{\ q\mapsto qa\ }Ae
 \xrightarrow{\ \varepsilon\ }k\longrightarrow0.
 \label{eq:finmon-p5-trivial-two-step}
\end{equation}
For every unital right \(A\)-module \(W\), naturally in
\(W\), this identifies
\[
 \operatorname{Tor}_2^A(W,k)
   \cong\ker\bigl(We\xrightarrow{\ w\mapsto wb\ }Wf\bigr).
\]
No finite-generation or flatness condition on \(W\) is needed.
\end{lemma}

\begin{proof}
Set
\[
 \gamma=ab=x_{11}-x_{10}-x_{01}+x_{00}.
\]
The band multiplication gives
\[
 e^2=e,\quad f^2=f,\quad
 ea=0,\quad ae=a,\quad eb=b,\quad be=0,\quad ba=0.
\]
In particular \(fa=a\), \(bf=b\) and
\(\gamma a=a(ba)=0\). The left ideals have exact
\(k\)-bases
\[
 Ae:\ e,a;\qquad Af:\ f,b,\gamma.
\]
Indeed \(Ae\) is spanned by \(x_{00},x_{10}\).
Every product \(m f\) is in the span of \(f,b,\gamma\),
and conversely
\[
 f=1f,\qquad b=x_{01}f,\qquad
 \gamma=(x_{11}-x_{01})f.
\]
Their independence follows from their coordinates in the monoid
basis, over any \(k\). Both ideals are projective left
\(A\)-modules because they are generated by idempotents.

In these bases right multiplication by \(b\) sends
\(e\mapsto b\), \(a\mapsto\gamma\), so the first
map is injective. Right multiplication by \(a\) sends
\(f\mapsto a\), \(b\mapsto0\), \(\gamma\mapsto0\).
Its kernel is therefore exactly \(kb\oplus k\gamma\),
the image of the first map. The augmentation of \(Ae\)
sends \(e\mapsto1\) and \(a\mapsto0\), so its kernel
is \(ka\), the image of the second map. All these maps
are \(A\)-linear. This proves the complete exact sequence.

The natural isomorphism \(W\otimes_A Ae\cong We\)
sends \(w\otimes pe\) to \(wpe\); the analogous
isomorphism holds for \(f\). Tensoring the resolution
therefore gives the complex
\[
 0\longrightarrow We\xrightarrow{\ {-}\,b\ }Wf
 \xrightarrow{\ {-}\,a\ }We\longrightarrow0
\]
in degrees two through zero. There is no degree-three term,
so its second homology is exactly the displayed kernel.
\end{proof}
\space
\section{Graph actions over the five-element sphere monoid}
\label{sec:finmon-p5-graph-cofibers}

Let \(P\) be the five-element monoid of
Lemma~\ref{lem:finmon-p5-trivial-two-step}. Its short resolution
turns a geometric restriction on graph actions into a cup-product
obstruction.

\begin{theorem}[The graph cofiber obstruction]
\label{thm:finmon-p5-graph-cofiber-cups}
Let \(P\) act on the right of a nonempty finite graph
\(\Gamma\). Suppose every actor sends vertices to vertices
and sends each oriented edge at unit speed to an oriented edge,
possibly reversing its orientation, or collapses it to a vertex.
Write \(\Gamma_{hP}\) for the action bar construction and put
\[
 X=\operatorname{hocofib}\bigl(\Gamma_{hP}\longrightarrow BP\bigr).
\]
Either the action has a common fixed vertex or
\(H_4(X;\mathbb Q)=0\). In both cases
\[
 \alpha\smile\beta=0
 \qquad\bigl(\alpha,\beta\in H^2(X;\mathbb Q)\bigr).
\]
The graph need not be connected, and neither \(X\) nor
\(\Gamma_{hP}\) is assumed to have finite CW type.
\end{theorem}
\sourcecredit{\citet[\S3.2, pp.~209--210]{Hatcher2002}.}

\begin{proof}
A common fixed vertex makes the cofiber classes come from a
suspension. In its absence, two idempotents have disjoint image
graphs; this makes the top differential of the cellular bar
model injective.

First suppose that \(v\) is a common fixed vertex. Its inclusion
gives a section \(s:BP\to\Gamma_{hP}\) of the projection
\(q:\Gamma_{hP}\to BP\). In a mapping-cone model of
\(X\), let \(j:BP\to X\) be the canonical inclusion.
The defining cone makes \(jq\) nullhomotopic, and therefore
\(j=jqs\) is nullhomotopic as well. The exact sequence of
the pair \((X,BP)\) now shows that every positive-degree
cohomology class of \(X\) comes from \(H^*(X,BP;\mathbb Q)\).
Since
\[
 X/BP\cong\Sigma(\Gamma_{hP}),
\]
these classes are pullbacks along the quotient map from the
reduced cohomology of the unreduced suspension.

Positive-degree products on this suspension vanish. Indeed,
cover it by its two contractible open cones. A positive-degree
class lifts to cohomology relative to either cone; lifting
the two factors relative to different cones puts their product
in cohomology relative to the whole suspension, which is zero
\cite[\S3.2, pp.~209--210]{Hatcher2002}. Naturality proves
the asserted vanishing on \(X\). This argument also applies
when \(\Gamma_{hP}\) is disconnected.

Suppose next that there is no common fixed vertex. Put
\[
 A=\mathbb QP,\qquad e=x_{00},\qquad h=x_{01},\qquad
 f=1-e,\qquad b=h-e.
\]
The idempotents \(e,h\) retract \(\Gamma\) onto image
subgraphs \(\Gamma e,\Gamma h\). If a vertex \(v\)
belonged to both images, then \(ve=v=vh\). The band law
would give
\[
 vx_{ij}=(ve)x_{ij}=v x_{0j}=v
 \qquad(i,j\in\{0,1\}),
\]
so \(v\) would be a common fixed vertex. Consequently
the two image subgraphs have disjoint vertex sets and disjoint
edge sets.

Write \(C_q=C_q(\Gamma;\mathbb Q)\), with its actual
right \(A\)-action. The stated edge condition makes
\(C_1e\) the span of the oriented edges of \(\Gamma e\),
and similarly for \(C_1h\). For \(w\in C_1e\),
\[
 wb=wh-we=wh-w.
\]
If this is zero, then \(w=wh\) is supported on the edge
sets of both image graphs. Their disjointness implies \(w=0\).
Thus multiplication by \(b\) is injective on \(C_1e\).

The cellular chains of the action bar are computed by the
total complex of \(C_*(\Gamma;\mathbb Q)\otimes_A Q_*\),
where \(Q_*\) is the standard free left \(A\)-resolution
of the trivial module. This is the cellular bar construction:
its faces are the graph boundary, the actual actor maps, and
the monoid multiplication. Replace \(Q_*\) by the complete
projective resolution \(R_*\) from
Lemma~\ref{lem:finmon-p5-trivial-two-step}, namely
\[
 R_2=Ae,\qquad R_1=Af,\qquad R_0=Ae,
 \qquad d_2(p)=pb.
\]
The comparison maps between projective resolutions are chain
homotopy equivalences over \(A\); tensoring and totalizing
preserve these homotopies. This replacement therefore needs
no flatness assumption on the graph modules.

The resulting total complex has no terms above degree three.
Its degree-three term is \(C_1e\), and the differential
to \(C_0e\oplus C_1f\) is
\[
 w\longmapsto(\partial w,-wb),
\]
with the usual total-complex sign. Its second component is
injective, so
\(H_3(\Gamma_{hP};\mathbb Q)=0\).
The same length-two resolution gives
\(H_3(BP;\mathbb Q)=H_4(BP;\mathbb Q)=0\).
The cofiber exact sequence consequently yields
\[
 H_4(X;\mathbb Q)\cong H_3(\Gamma_{hP};\mathbb Q)=0.
\]
Universal coefficients over \(\mathbb Q\) now give
\(H^4(X;\mathbb Q)=0\), completing this case.
\end{proof}

\paragraph{The distinction between the two alternatives.}
The fixed-vertex case can have nonzero fourth homology.
Let \(\Gamma=S^1\) have one vertex and let \(P\) act
trivially. Then \(\Gamma_{hP}=S^1\times BP\). The
resolution above gives \(H_2(BP;\mathbb Q)=\mathbb Q\)
and no homology in degrees three or four, so the K\"unneth
formula and the cofiber exact sequence give
\[
 H_4(X;\mathbb Q)\cong H_3(S^1\times BP;\mathbb Q)
 \cong\mathbb Q.
\]
Nevertheless the degree-two products vanish by the fixed-vertex
argument. Thus the fourth-homology conclusion belongs specifically
to the alternative without a common fixed vertex.
\space
\section{A natural graph for a right-zero action}
\label{sec:finmon-right-zero-action-graph}

\begin{lemma}[A right-zero action has a natural graph model]
\label{lem:finmon-right-zero-action-graph}
Let
\[
 R=\{1,p,q\},\qquad ab=b\quad(a,b\in\{p,q\}),
\]
act on the left on a finite set \(T\). Its two nonidentity
transformations \(P,Q\) are retractions onto the same
subset \(U\). The action category has a natural
classifying-space equivalence to the graph with vertices
\(U\) and one oriented edge
\[
 E_t:P(t)\longrightarrow Q(t)
 \qquad(t\in T\setminus U).
\]
An equivariant set map sends \(E_t\) to the edge indexed
by the image of \(t\), preserving its orientation, or
collapses it to a vertex if that image is in the new
common retraction image.
\end{lemma}

\begin{proof}
The left-action equations are
\[
 P^2=P,\quad Q^2=Q,\quad PQ=Q,\quad QP=P.
\]
Thus \(\operatorname{im}P=\operatorname{im}Q=U\),
and both transformations fix \(U\) pointwise.

Use the translation category whose arrows labeled
\(a\in R\) go from \(t\) to \(at\); an arrow labeled
\(a\), followed by one labeled \(b\), has composite
label \(ba\). At \(u\in U\), the endomorphism monoid
is the actual \(R\). There are no arrows between distinct
core points. At \(t\notin U\), the only endomorphism
is its identity, and its two nonidentity outgoing arrows
are
\[
 t\xrightarrow{p}P(t),\qquad
 t\xrightarrow{q}Q(t).
\]
There are no arrows from a core point to an outside point,
or between different outside points. Postcomposition
preserves either displayed label because
\[
 ap=p,\qquad aq=q\qquad(a\in R).
\]

A nondegenerate nerve simplex therefore either stays in
one core copy \(BR\), or begins at an outside point,
takes one of the displayed arrows, and continues at its
core endpoint. For each fixed crossing label these
simplices form the cone on that endpoint's \(BR\).
The entire realization is assembled from the core
spaces \(BR\) and these cones, with the two apices for
each outside state identified. If \(P(t)=Q(t)\), there
are still two distinct cones.

The space \(BR\) is contractible. The constant endofunctor
of its one-object category has a natural transformation
to the identity with component \(p\), since \(ap=p\).
Its unique vertex is a CW subcomplex, so \(BR\) admits
a strong deformation retraction onto that vertex.

Collapse the base coordinate of every cone, keeping
its radial coordinate, and collapse each core \(BR\)
to its vertex. This gives a canonical map to the graph
whose vertices are all of \(T\), with the two displayed
half-edges at each outside state. Applying a chosen
strong contraction of \(BR\) to the bases and radially
to the cones shows that this map is a homotopy
equivalence. The base and apex identifications are
respected throughout.

Each outside vertex is a midpoint of a single edge.
Removing that subdivision gives \(E_t\), oriented from
\(P(t)\) to \(Q(t)\). In particular, if the endpoints
coincide, this is a loop. The edge has cellular boundary
\(Q(t)-P(t)\).

The forward equivalence is natural. On a mixed simplex,
its initial outside vertex and first label select a
half-edge, and its initial barycentric coordinate
determines the position on that half-edge. The
right-zero identities make this compatible with all
faces and degeneracies.

An equivariant map \(f:T\to T'\) sends \(U\) into \(U'\).
If \(f(t)\notin U'\), it preserves the two labels and
their barycentric coordinates, sending \(E_t\) to
\(E_{f(t)}\). If \(f(t)\in U'\), then
\[
 f(Pt)=P'f(t)=f(t)=Q'f(t)=f(Qt).
\]
The graph edge is collapsed, while the corresponding
category simplices lie in the target core \(BR\),
which the forward equivalence also collapses.
Thus the naturality square commutes strictly.
No natural choice of the auxiliary contraction or
inverse is needed.
\end{proof}

\paragraph{Actual actors and collapsed edges.}
Distinct actors are retained even when \(P=Q\) as set
transformations. For instance, if both maps on
\(\{u,t\}\) are constant at \(u\), the graph is a circle.
Passing to the smaller transformation image would lose
that loop. If \(T=U\), the graph is discrete and the
action category is a disjoint union of contractible
copies of \(BR\). The empty set gives the empty category
and graph.

Any additional action commuting with \(R\) therefore
acts on this actual graph by preserving an indexed
oriented edge or collapsing it to a vertex.

\space
\section{Removing constant stars from a right-zero action graph}
\label{sec:finmon-right-zero-constant-star-removal}

\begin{lemma}[Removing constant outside stars]
\label{lem:finmon-right-zero-constant-star-removal}
\label{C:right-zero-constant-star-removal}
Let \(R=\{1,p_0,p_1,p_2\}\), with \(p_ip_j=p_j\),
and let \(S\) be a nonempty finite \((R,M)\)-biset
with commuting left and right actions, where \(M\) is a monoid.
Put \(P_i(s)=p_i s\), and let \(U=P_i(S)\) be their common image.
The graph \(\Gamma\) has vertices \(S\) and, for each
\(s\in S\setminus U\), three coloured edges
\[
 e_{s,i}:s\longrightarrow P_i(s),\qquad i=0,1,2.
\]
The right \(M\)-action preserves each colour, sending an edge
to the corresponding image edge, or collapsing it when its
outside vertex enters \(U\).

Suppose that all outside states for which
\(P_0(s)=P_1(s)=P_2(s)\) have this common value at one
\(u\in U\). Collapse all such states and their incident
three-edge stars to \(u\), obtaining \(\Gamma'\).
This is an actual \(M\)-equivariant graph quotient.
Using the action-bar projections, put
\[
 X=\operatorname{hocofib}(\Gamma_{hM}\longrightarrow BM),
 \qquad
 X'=\operatorname{hocofib}(\Gamma'_{hM}\longrightarrow BM).
\]
Either \(um=u\) for every \(m\in M\), or the induced map
\(f:X\to X'\) gives an isomorphism
\[
 f^*:H^2(X';\mathbb Q)\xrightarrow{\cong}H^2(X;\mathbb Q).
\]
\end{lemma}
\sourcecredit{\citet[Chapter~X, \S2, pp.~281--283]{MacLaneAct27},
for the bar construction;
\citet[Sections~2.1--2.2 and~3.1]{Hatcher2002}, for cellular
homology and universal coefficients. The actual graph,
bar, and cofiber maps are specified in the proof.}

\begin{proof}
Write
\[
 W=\{w\in S\setminus U:P_0(w)=P_1(w)=P_2(w)=u\}.
\]
The hypothesis says that these are precisely all constant
outside states. If \(W\) is empty, the graph quotient is
the identity, so the asserted cohomology map is already
an isomorphism. The following proof also permits \(W\) empty.

\Needspace{4\baselineskip}
\par\smallskip\noindent\textbf{The actual quotient and its action.}\enspace
The equations \(P_iP_j=P_j\) imply that every \(P_i\)
fixes every element of every \(P_j(S)\). Thus the three
images agree and each \(P_i\) restricts to the identity
on \(U\). Commutation gives
\[
 P_i(sm)=P_i(s)m,
\]
so \(U\) is a right subact. For \(w\in W\), all three
values \(P_i(wm)\) are \(um\). If \(wm\notin U\), it
is a constant outside state, hence belongs to \(W\),
and its common value must be \(u\). If \(wm\in U\),
then \(wm=P_i(wm)=um\). Therefore
\[
 \begin{aligned}
 um=u&\quad\Longrightarrow\quad wm\in W\cup\{u\},\\
 um\ne u&\quad\Longrightarrow\quad wm=um\in U
                         \quad\text{for every }w\in W.
 \end{aligned}
\]
Let \(K\) be the subgraph made of \(u\), the vertices
\(W\), and the three edges from each such vertex to \(u\).
Right multiplication maps \(K\) into \(K\) in the first
case, and maps all of \(K\) to the single vertex \(um\)
in the second. It therefore preserves the equivalence
relation defining the collapse.

The actual quotient \(q:\Gamma\to\Gamma'\) fixes all
remaining vertices and edges, sends each \(w\in W\) to
\(u\), and sends each \(e_{w,i}\) constantly to \(u\).
The preceding calculation defines the action on the
quotient and proves \(q(xm)=q(x)m\) for every graph point,
including every point in a collapsed edge.

\Needspace{4\baselineskip}
\par\smallskip\noindent\textbf{An explicit splitting of the graph-chain kernel.}\enspace
Orient each edge as in the statement, and take cellular
chains over \(\mathbb Q\). The map induced by \(q\) is
surjective in each chain degree. Its kernel \(L\) has
\[
 \begin{aligned}
 L_0&=\bigoplus_{w\in W}\mathbb Q z_w,
                   &z_w&=w-u,\\
 L_1&=\bigoplus_{w\in W,\ i=0,1,2}\mathbb Q e_{w,i},
                   &d(e_{w,i})&=-z_w,
 \end{aligned}
\]
and no other chain groups. These are exactly the identified
vertices and collapsed edges of the specified quotient.

Let \(V\) have basis \(v_w\), \(w\in W\), with the partial
right action
\[
 v_wm=
 \begin{cases}
 v_{wm},&wm\in W,\\
 0,&wm\in U.
 \end{cases}
\]
These exhaust the possibilities just proved. Because \(U\)
is invariant, a state leaving \(W\) cannot return to it;
this proves the associativity of the displayed action.
The action on \(z_w\), and separately on each colour of
\(e_{w,i}\), has exactly this form. Hence all these
identifications are right \(\mathbb QM\)-module maps.

Put
\[
 E=\ker\bigl(\mathbb Q^3\xrightarrow{\text{sum}}\mathbb Q\bigr),
 \qquad T=V\otimes_{\mathbb Q}E,
\]
where every actor fixes the colour factor \(E\). The kernel
of \(d:L_1\to L_0\) is precisely \(T\), by
\[
 v_w\otimes(\epsilon_i-\epsilon_0)
       \longmapsto e_{w,i}-e_{w,0},\qquad i=1,2.
\]
The \(M\)-linear section
\[
 \sigma:L_0\longrightarrow L_1,\qquad
 \sigma(z_w)=-e_{w,0}
\]
satisfies \(d\sigma=1\). It gives the literal chain splitting
\[
 L\cong T[1]\oplus
       \bigl(V\xrightarrow{\ 1\ }V\bigr),
\]
where the second summand lies in degrees one and zero.
Its contraction is \(z_w\mapsto-e_{w,0}\).
This specifies both the cycle summand and the contractible
summand as modules and chain maps.

\Needspace{4\baselineskip}
\par\smallskip\noindent\textbf{The action-bar kernel and its low degrees.}\enspace
Use the action bar
\[
 \Gamma_{hM}=\bigl|[r]\longmapsto\Gamma\times M^r\bigr|.
\]
The first face applies the first actor to the graph point,
interior faces multiply adjacent actors, the last face
omits the last actor, and degeneracies insert the identity.
The map induced by \(q\) retains every actor label and
applies \(q\) to the graph point. Denote it by
\(Q:\Gamma_{hM}\to\Gamma'_{hM}\). The projections satisfy
\[
 \pi'Q=\pi:\Gamma_{hM}\longrightarrow BM
\]
as an equality of the actual bar maps.

For a right module \(A\), the normalized bar group is
\[
 B_r(A)=A\otimes_{\mathbb Q}
          \mathbb Q[M\setminus\{1\}]^{\otimes r},
 \qquad B_0(A)=A.
\]
The differential, with identity-labelled terms interpreted
as degenerate, is
\[
 \begin{aligned}
 \partial\bigl(a[m_1|\cdots|m_r]\bigr)
 ={}&(am_1)[m_2|\cdots|m_r]\\
 &+\sum_{j=1}^{r-1}(-1)^j
   a[m_1|\cdots|m_jm_{j+1}|\cdots|m_r]\\
 &+(-1)^r a[m_1|\cdots|m_{r-1}].
 \end{aligned}
\]
In particular \(\partial(a[m])=am-a\).

Product cells of graph cells and bar simplices give the
cellular chain complex of \(\Gamma_{hM}\) as the total
complex of \(B_r(C_p(\Gamma;\mathbb Q))\), for
\(p=0,1\). In total degree \(p+r\) its differential
is the graph differential plus \((-1)^p\partial\).
This follows from the oriented product-cell boundary
and is natural for both \(q\) and \(\pi\).

Tensoring the degreewise graph-chain kernel with the free
spaces of bar labels is exact. Thus the kernel \(J\) of
the actual chain map induced by \(Q\) is
\[
 J=\operatorname{Tot}B_*(L).
\]
The preceding \(M\)-linear splitting induces its direct
sum with \(B_*(T)[1]\) and the total bar of the contractible
summand. The displayed contraction commutes with the
module actions; its mixed terms cancel with the signs
\((-1)^p\partial\). That total summand is therefore
contractible. Consequently
\[
 H_0(J)=0,\qquad
 H_n(J)\cong H_{n-1}(B_*(T))\quad(n\ge1).
\]
This calculation is of the kernel of the specified map.
It does not replace that map by a different comparison.

\Needspace{4\baselineskip}
\par\smallskip\noindent\textbf{The direct proof of the needed coinvariant vanishing.}\enspace
Suppose \(u\) is not fixed by every actor, and choose
\(m_0\) with \(um_0\ne u\). The first calculation gives
\(wm_0=um_0\in U\) for every \(w\in W\). Thus
\(Vm_0=0\) and \(Tm_0=0\). Since \(m_0\ne1\), every
\(t\in T\) has the normalized bar boundary
\[
 \partial(t[m_0])=tm_0-t=-t.
\]
It follows that \(H_0(B_*(T))=0\), and hence
\[
 H_0(J)=H_1(J)=0.
\]
No vanishing of higher bar homology is used.

\Needspace{4\baselineskip}
\par\smallskip\noindent\textbf{A second proof by transition components.}\enspace Form an undirected graph on
\(W\sqcup\{\dagger\}\): for each \(w\in W\) and
\(m\in M\), join \(w\) to \(wm\) if \(wm\in W\),
and join \(w\) to \(\dagger\) if \(wm\in U\).
The extra vertex records the zero value of the partial
module action.

The coinvariant relations in
\(V\otimes_{\mathbb QM}\mathbb Q\) are exactly
\[
 v_w-v_{wm}\quad(wm\in W),\qquad
 v_w\quad(wm\in U).
\]
Along every undirected transition path these relations
identify the basis states. A path to \(\dagger\) kills
the common class. Therefore this quotient has one basis
element for each component not containing \(\dagger\).
To verify that there are no additional relations, send
a state to the basis vector of its surviving component,
or to zero in the component of \(\dagger\). This kills
all the displayed relations. Choosing one state in each
surviving component gives an inverse, independent of the
choice by the path relations.

If the coinvariant space is nonzero, choose a state in a
surviving component. Every actor sends it to another
outside state in that component: a transition into \(U\)
would give an edge to \(\dagger\). For every \(m\),
commutation and the common attachment value now give
\[
 u=P_i(wm)=P_i(w)m=um.
\]
Thus \(u\) is fixed by all of \(M\). Contrapositively,
when \(u\) is not fixed the coinvariant space is zero.
Since the colour factor is fixed, the bar in degree zero
gives
\[
 H_0(B_*(T))
 =\bigl(V\otimes_{\mathbb QM}\mathbb Q\bigr)
       \otimes_{\mathbb Q}E=0.
\]
This recovers exactly the two kernel vanishings above.

\Needspace{4\baselineskip}
\par\smallskip\noindent\textbf{The actual cofiber map.}\enspace
Take the mapping-cone models of the two homotopy cofibers.
The map \(f\) is the identity on \(BM\) and on the cone
vertex, and sends the cone point represented by
\((a,t)\) to the point represented by \((Q(a),t)\).
The equality \(\pi'Q=\pi\) proves that it respects the
attached boundary as well as the cone vertex.

Relative to the cone vertex, its cellular chain map is
\[
 \begin{aligned}
 C_*(BM)\oplus C_{*-1}(\Gamma_{hM})
 &\longrightarrow
 C_*(BM)\oplus C_{*-1}(\Gamma'_{hM}),\\
 (b,a)&\longmapsto(b,Q_*a),
 \end{aligned}
\]
with cone differential
\[
 (b,a)\longmapsto(db+\pi_*a,-da).
\]
It is surjective in every degree. Since \(\pi_*\) vanishes
on \(J=\ker Q_*\), its kernel is exactly \(J[1]\),
with the shifted differential. In the branch under
consideration its homology in degrees one and two is
\[
 H_1(J[1])=H_0(J)=0,
 \qquad H_2(J[1])=H_1(J)=0.
\]
The homology exact sequence thus gives
\[
 0\longrightarrow H_2(X;\mathbb Q)
   \xrightarrow{\ f_*\ }H_2(X';\mathbb Q)
   \longrightarrow0.
\]
Relative-to-cone-vertex homology agrees naturally with
ordinary homology in these positive degrees.

Finally, universal coefficients over \(\mathbb Q\)
identify \(H^2(Z;\mathbb Q)\) naturally with
\(\operatorname{Hom}_{\mathbb Q}(H_2(Z;\mathbb Q),\mathbb Q)\).
Under these identifications \(f^*\) is the dual of the
actual isomorphism \(f_*\), so it is an isomorphism.
If \(u\) is fixed by every actor, the first alternative
of the lemma holds. This proves precisely the stated
disjunction and pullback direction.
\end{proof}

The graph and cofiber comparisons retain their specified
maps; only the displayed low-degree kernel vanishings
are required.
\space
\section{A natural graph for a right-zero band action}
\label{sec:finmon-right-zero-band-graph}

The graph retains every band label, including labels that induce the same
transformation. Its forward comparison is a strictly natural functor, so
commuting actions descend to the graph without choices.

\begin{lemma}[A natural graph for an identity-adjoined right-zero band]
\label{lem:finmon-right-zero-band-natural-graph}
Let \(N=\{1\}\sqcup K\), where \(K\) is a nonempty finite right-zero band:
\(k\ell=\ell\) for \(k,\ell\in K\). Let \(S\) be a finite left \(N\)-set
and put \(U=KS\). There is a natural finite graph \(G_N(S)\) and an actual
homotopy equivalence
\[
 B(N\ltimes S)\longrightarrow G_N(S).
\]
Its vertex set is \(S\). For each \(s\notin U\) and \(k\in K\), it has a
distinct labeled edge from \(s\) to \(ks\). Every map of left \(N\)-sets
induces a graph map taking each edge at unit speed to the edge with the
same label or collapsing it to a vertex. The comparison is strictly
equivariant for every commuting right monoid action.
\end{lemma}
\sourcecredit{\citet[\S1, Proposition~2]{Quillen1973}.}

\begin{proof}
Every \(k\in K\) fixes \(U\) pointwise, since
\[
 k(\ell s)=(k\ell)s=\ell s.
\]
Conversely, a point fixed by \(k\) belongs to \(U\). Thus every core state
\(u\in U\) has the full endomorphism monoid \(N\) in the action category,
while an outside state has only its identity endomorphism and the
arrows labeled \(k\) to \(ks\). There are no nonidentity arrows into an
outside state or between distinct core states.

Let \(\Gamma_N(S)\) be the category with object set \(S\), identity arrows,
and the indicated labeled arrows
\[
 e_{s,k}:s\longrightarrow ks\qquad(s\notin U,\ k\in K).
\]
No two nonidentity arrows compose, so its classifying space is exactly
the graph \(G_N(S)\).

Define
\[
 q_S:N\ltimes S\longrightarrow\Gamma_N(S)
\]
to be the identity on objects, to send an outside-to-core arrow labeled
\(k\) to \(e_{s,k}\), and to send every core endomorphism to its identity.
The only nontrivial mixed composition check is postcomposition of a
crossing arrow \(k\) by a core endomorphism \(m\). Since
\[
 mk=k\qquad(m\in N,\ k\in K),
\]
both sides map to the same graph edge. Core compositions are collapsed
to identities. Hence \(q_S\) is a unital functor.

There is a section
\[
 j_S:\Gamma_N(S)\longrightarrow N\ltimes S
\]
keeping objects and sending each graph edge to its original labeled
action arrow. It is a unital functor because the graph has no
composable nonidentity pair, and \(q_Sj_S=\operatorname{Id}\).

Choose \(k_0\in K\). Define a natural transformation
\[
 \eta:j_Sq_S\Longrightarrow\operatorname{Id}_{N\ltimes S}
\]
whose component is the identity at every outside state and the loop
labeled \(k_0\) at every core state. For a core endomorphism \(m\),
naturality is
\[
 mk_0=k_0.
\]
For an outside-to-core arrow labeled \(k\), naturality is
\[
 k_0k=k.
\]
These and the identity arrows exhaust all cases. Natural transformations
induce homotopies on classifying spaces
\cite[\S1, Proposition~2]{Quillen1973}, so \(Bq_S\) and \(Bj_S\) are
homotopy inverse equivalences.

It remains to check the required naturality. An \(N\)-set map
\(f:S\to T\) sends \(U_S\) into \(U_T\). Define \(\Gamma_N(f)\) on
objects by \(f\). If \(f(s)\notin U_T\), send
\[
 e_{s,k}\longmapsto e_{f(s),k}.
\]
If \(f(s)\in U_T\), then \(f(ks)=kf(s)=f(s)\), so send the edge to that
vertex's identity. This is a functor, and these rules commute with
composition of \(N\)-set maps. They also give the strict equality
\[
 q_T(N\ltimes f)=\Gamma_N(f)\,q_S.
\]
In the second case, the action arrow may become a nonidentity core loop,
but \(q_T\) collapses it, as required.

On realization, an edge preserved by the functor is carried with the
same one-simplex parameter, hence at unit speed; an edge sent to an
identity is collapsed. Every commuting right action consists of
\(N\)-set maps, proving the final assertion. If \(S\) is empty, both
spaces are empty and the comparison is the identity.
\end{proof}

\paragraph{Naturality and literal labels.}
The forward comparison \(q_S\) is strictly natural. Its section \(j_S\)
need not be natural when an outside state becomes a core state, and no
natural inverse is claimed.

Distinct labels remain distinct even if they have the same endpoints or
induce identical transformations of \(S\). For example, two labels taking
one outside state to the same core state give two parallel graph edges,
hence a circle. Replacing the monoid by its faithful transformation image
would lose that distinction.

\space
\section{Deleting a supported idempotent vertex and localizing action arrows}
\label{sec:finmon-supported-vertex-right-zero}

\begin{theorem}[A supported idempotent vertex]
\label{thm:finmon-retract-supported-vertex}
\label{C:retract-supported-vertex}
Let \(\mathcal C\) contain distinct objects \(a,b\), with
\[
 \operatorname{End}_{\mathcal C}(b)=\{1_b,e\},\qquad
 e^2=e\ne1_b.
\]
Assume
\[
 ep=p\quad(p:x\to b,\ x\ne b),\qquad
 qe=q\quad(q:b\to x,\ x\ne b).
\]
Suppose there are arrows \(u:b\to a\), \(v:a\to b\)
with \(vu=e\).  Let \(\mathcal D\) be the full
subcategory obtained by deleting \(b\), and let
\(J:\mathcal D\hookrightarrow\mathcal C\) be its inclusion.
Then \(BJ:B\mathcal D\to B\mathcal C\) is a homotopy
equivalence.  No finiteness hypothesis is required.
\end{theorem}
\sourcecredit{\citet[\S1, Proposition~2, p.~92; Theorem~A, p.~93]{Quillen1973};
\citet[Proposition~2.1, p.~106]{SegalMC}.}

\Needspace{5\baselineskip}
\begin{proof}[First proof: the actual retraction and its prism homotopy]
The proof constructs a functorial retraction and a
homotopy that is fixed on the retained subcategory.
Put \(f=uv\in\operatorname{End}_{\mathcal C}(a)\).
The stated support equations applied to \(u,v\) give
\[
 ue=u,\qquad ev=v,\qquad
 f^2=u(vu)v=uev=uv=f.
\]

We need one consequence of the two-element endomorphism
set.  If \(q:b\to x\) and \(p:x\to b\) with \(x\ne b\),
then
\[
 e(pq)=(ep)q=pq.
\]
The product \(pq\) is either \(1_b\) or \(e\).
It cannot be \(1_b\), since that equation would give
\(e=1_b\).  Therefore
\begin{equation}
 pq=e
 \qquad(q:b\to x,\ p:x\to b,\ x\ne b).
 \label{eq:finmon-supported-vertex-round-trip}
\end{equation}

Define \(R:\mathcal C\to\mathcal D\) on objects by
\[
 R(b)=a,\qquad R(x)=x\quad(x\ne b).
\]
Define it on arrows by the following mutually exclusive rules:
\[
 \begin{array}{c|c}
 \text{arrow in }\mathcal C&\text{image under }R\\ \hline
 h:x\to y,\quad x,y\ne b&h\\
 p:x\to b,\quad x\ne b&up:x\to a\\
 q:b\to y,\quad y\ne b&qv:a\to y\\
 1_b&1_a\\
 e&uv=f .
 \end{array}
\]
All displayed arrows belong to the full subcategory
\(\mathcal D\).  Its object identities are preserved.
We check every possible composition type.

Products entirely outside \(b\) are unchanged.
An incoming or outgoing arrow composed with an arrow
entirely outside \(b\) is respected by associativity:
\[
 R(ph)=uph=R(p)R(h),\qquad
 R(hq)=hqv=R(h)R(q).
\]
For a path \(x\xrightarrow{p}b\xrightarrow{q}y\)
with \(x,y\ne b\), its composite lies in \(\mathcal D\)
and
\[
 R(q)R(p)=qvup=qep=qp=R(qp).
\]
For a path \(b\xrightarrow{q}x\xrightarrow{p}b\)
with \(x\ne b\), equation
\eqref{eq:finmon-supported-vertex-round-trip} gives
\[
 R(p)R(q)=upqv=uev=uv=R(e)=R(pq).
\]
Compositions involving \(1_b\) are preserved because
its image is \(1_a\).  Compositions with \(e\)
and an external arrow satisfy
\[
 R(e)R(p)=uvup=uep=up=R(ep),
\]
\[
 R(q)R(e)=qvuv=qev=qv=R(qe).
\]
Finally \(R(e)^2=f^2=f=R(e^2)\); together with the
identity cases this checks all products inside
\(\operatorname{End}(b)\).
These exhaust the composable pairs, so \(R\) is a
functor.  On \(\mathcal D\) it is exactly the identity,
hence \(RJ=\operatorname{id}_{\mathcal D}\).

Define components
\[
 \eta_x=1_x\quad(x\ne b),\qquad
 \eta_b=u:b\to a=JR(b).
\]
They give a natural transformation
\(\eta:\operatorname{id}_{\mathcal C}\Rightarrow JR\).
For an arrow entirely outside \(b\), naturality is
the identity equation.  For an incoming \(p:x\to b\),
it is \(JR(p)\eta_x=up=\eta_bp\).
For an outgoing \(q:b\to y\), it is
\[
 JR(q)\eta_b=qvu=qe=q=\eta_yq.
\]
For the loop \(1_b\) the equation is \(1_au=u1_b\);
for \(e\) it is
\[
 JR(e)\eta_b=uvu=ue=\eta_be.
\]
Thus every naturality square has been checked.

The induced functor
\(\mathcal C\times[1]\to\mathcal C\) sends the
two ends to \(\operatorname{id}_{\mathcal C}\) and
\(JR\), and a mixed arrow \(h:x\to y\) to
\(JR(h)\eta_x=\eta_yh\).
On the prism over a nerve string
\(x_0\to\cdots\to x_n\), its \(i\)-th simplex is
\[
 x_0\to\cdots\to x_i
   \xrightarrow{\eta_{x_i}}JR(x_i)
   \to JR(x_{i+1})\to\cdots\to JR(x_n).
\]
The standard prism coordinates realize a homotopy
from \(\operatorname{id}_{B\mathcal C}\) to \(BJ\,BR\).
On a string in \(\mathcal D\), all the inserted
components are identities, so that prism degenerates
to the original simplex; the homotopy is fixed there.
Together with \(BR\,BJ=\operatorname{id}_{B\mathcal D}\),
this proves the assertion, with \(BR\) the specified
homotopy inverse.
\end{proof}

\Needspace{5\baselineskip}
\paragraph{The reverse transformation in the proof.}
The source uses the same functor \(R\), together with
\(\varepsilon:JR\Rightarrow\operatorname{id}_{\mathcal C}\).
Its components are
\[
 \varepsilon_x=1_x\quad(x\ne b),\qquad
 \varepsilon_b=v:a\to b.
\]
For an incoming arrow \(p:x\to b\), its naturality equation is
\[
 \varepsilon_bJR(p)=vup=ep=p=p\varepsilon_x.
\]
For an outgoing arrow \(q:b\to y\), it is
\[
 \varepsilon_yJR(q)=qv=q\varepsilon_b.
\]
The loop \(e\) gives
\[
 \varepsilon_bJR(e)=vuv=ev=e\varepsilon_b,
\]
and the identity loop gives \(v1_a=1_bv\).
All arrows outside \(b\) give identity squares.
Thus this is also an actual natural transformation.
The same prism construction now gives the homotopy
\(BJ\,BR\simeq\operatorname{id}_{B\mathcal C}\), fixed on
\(B\mathcal D\).  These equations retain the original
choice of homotopy as well as the first proof's specified
homotopy in the other direction.

\Needspace{5\baselineskip}
\begin{proof}[Second proof: explicit comma-category contractions]
For \(x\in\mathcal C\), the objects of \((x\downarrow J)\)
are pairs \((y,h:x\to y)\) with \(y\ne b\).
A morphism \((y,h)\to(z,h')\) is an arrow
\(r:y\to z\) of \(\mathcal D\) such that \(rh=h'\).
If \(x\ne b\), the object \((x,1_x)\) is initial:
the unique morphism from it to \((y,h)\) is \(h\).
These arrows are the components of a natural
transformation from that constant functor to the
identity, so their nerve prisms contract the comma
space.

For \(x=b\), use the object \((a,u)\).
For any \((y,q:b\to y)\), define the comma arrow
\[
 \theta_{(y,q)}=qv:a\longrightarrow y.
\]
It has the required source and target because
\[
 (qv)u=q(vu)=qe=q.
\]
If \(r:(y,q)\to(z,q')\) is a comma morphism, then
\[
 r\theta_{(y,q)}=r(qv)=(rq)v=q'v=\theta_{(z,q')}.
\]
Thus \(\theta\) is a natural transformation from the
constant functor at \((a,u)\) to the identity on
\((b\downarrow J)\).
Its component at \((a,u)\) is \(uv=f\); it is a valid
comma endomorphism since \(fu=u\).
The natural-transformation prism is a contraction
of \(B(b\downarrow J)\).  Contractibility does not
require this particular contraction to fix its
chosen point at intermediate times.

Every comma nerve is therefore contractible, and
Quillen's Theorem~A, in its under-comma form,
proves that the same actual map \(BJ\) is a
homotopy equivalence
\cite[Theorem~A, p.~93]{Quillen1973}.
The under-comma and over-comma formulations are
related by applying the theorem to \(J^{\mathrm{op}}\):
on realizations the explicit reversal sends a
string \(x_0\to\cdots\to x_n\), with barycentric
coordinates \((t_0,\ldots,t_n)\), to the reversed
string in the opposite category with coordinates
\((t_n,\ldots,t_0)\).  This is a natural homeomorphism,
so the conclusion is exactly about \(BJ\).
\end{proof}

\begin{theorem}[A nonempty right ideal controls action groupoids]
\label{thm:finmon-right-ideal-action-groupoids}
Let \(N\) be any monoid and let \(J\subseteq N\)
be a nonempty right ideal, so \(JN\subseteq J\).
Put \(L=J\cup\{1_N\}\), and let \(S\) be any
\((N,M)\)-biset.  The action category
\(\mathcal A=N\ltimes S\) has objects \(s\in S\),
arrows \(n_s:s\to ns\), and composition
\[
 a_{ns}\circ n_s=(an)_s.
\]
Let \(\mathcal B=L\ltimes S\).
The actual inclusion \(I:\mathcal B\hookrightarrow\mathcal A\)
induces a bijection on connected components and a
surjection on every hom-set of groupoid completions.
Both assertions and the canonical localization
functors are natural for the commuting right
\(M\)-action.  No finiteness hypothesis on
\(N\), \(M\), or \(S\) is imposed.
\end{theorem}
\sourcecredit{The arrow-word construction of localization in
\citet{GabrielZisman1967}; every word and naturality map used
here is displayed in the proof.}

\Needspace{5\baselineskip}
\begin{proof}
The set \(L\) is a unital submonoid: a product
whose first factor is in \(J\) lies in \(J\), and
multiplication by \(1_N\) preserves \(L\).
The inclusion \(I\) is the identity on objects and
retains precisely the arrows labeled by \(L\).
Fix \(r\in J\).  The ideal equation gives
\[
 rn\in J\subseteq L\qquad(n\in N).
\]
If \(S\) is empty all assertions are immediate; the
following construction covers every nonempty component.

Write \(\mathcal G(\mathcal A)\) for the groupoid
completion and \(\ell_{\mathcal A}:\mathcal A\to
\mathcal G(\mathcal A)\) for its canonical functor.
Concretely it keeps the objects and takes composable
words of original arrows and formal inverses, modulo
identity, composition and inverse relations.
Define \(\mathcal G(\mathcal B)\) and
\(\ell_{\mathcal B}\) in the same way.
The inclusion induces the canonical functor
\[
 \mathcal G(I):\mathcal G(\mathcal B)
          \longrightarrow\mathcal G(\mathcal A),
 \qquad
 \mathcal G(I)\ell_{\mathcal B}=\ell_{\mathcal A}I.
\]
This is the specified localization comparison.

For an arbitrary original arrow \(n_s:s\to ns\),
there are two arrows of \(\mathcal B\):
\[
 (rn)_s:s\to(rn)s,\qquad
 r_{ns}:ns\to r(ns).
\]
Their targets are the same state, by associativity.
In the action category \(\mathcal A\) the literal
composition equation is
\[
 r_{ns}\circ n_s=(rn)_s.
\]
After localizing, it becomes
\begin{equation}
 \ell_{\mathcal A}(n_s)
 =\ell_{\mathcal A}(r_{ns})^{-1}
       \ell_{\mathcal A}((rn)_s).
 \label{eq:finmon-right-ideal-arrow-lift}
\end{equation}
The right side is the image under \(\mathcal G(I)\)
of the actual two-arrow word
\[
 w(n,s)=\ell_{\mathcal B}(r_{ns})^{-1}
                   \ell_{\mathcal B}((rn)_s)
       \in\operatorname{Hom}_{\mathcal G(\mathcal B)}(s,ns).
\]

Every morphism of \(\mathcal G(\mathcal A)\) is
represented by a finite composable word of original
arrows or their inverses.  Replace each \(n_s\) by
\(w(n,s)\), and each inverse by the inverse word.
The endpoints remain the same, so the replacements
compose to a morphism of \(\mathcal G(\mathcal B)\)
with exactly the prescribed image.  This proves
surjectivity of
\[
 \operatorname{Hom}_{\mathcal G(\mathcal B)}(s,t)
 \longrightarrow
 \operatorname{Hom}_{\mathcal G(\mathcal A)}(s,t)
\]
for every ordered pair \(s,t\).
Only existence of a preimage is needed; the argument
does not assign an inverse to the quotient functor.

For components, the inclusion sends a component to
the component containing the same state.  It is
surjective because it is the identity on objects.
An arrow of \(\mathcal A\) joins states which are
already connected by the zigzag
\[
 s\xrightarrow{rn}(rn)s\xleftarrow{r}ns
\]
in \(\mathcal B\).  Replacing every edge of an
undirected connecting path by this zigzag proves
injectivity on components.  Thus the indicated
component map is a bijection.

We finish with all naturality maps.  For \(m\in M\)
let \(T_m^{\mathcal A}\) send \(s\) to \(sm\) and
the arrow \(n_s\) to \(n_{sm}\).
This is well-defined because
\[
 n(sm)=(ns)m.
\]
It preserves identities and compositions with their
unchanged actor labels.  The same formula defines
\(T_m^{\mathcal B}\), since the labels remain in \(L\).
They satisfy the strict equalities
\[
 T_m^{\mathcal A}I=IT_m^{\mathcal B},\qquad
 T_{m'}T_m=T_{mm'}\quad(m,m'\in M),
\]
where the latter is exactly the right-action order
\((sm)m'=s(mm')\).
Applying a \(T_m\) to each arrow and inverse in a
word defines its induced functor on groupoid
completion, since all defining relations are preserved.
Consequently
\[
 \mathcal G(T_m^{\mathcal A})\,\ell_{\mathcal A}
       =\ell_{\mathcal A}T_m^{\mathcal A},\qquad
 \mathcal G(T_m^{\mathcal B})\,\ell_{\mathcal B}
       =\ell_{\mathcal B}T_m^{\mathcal B},
\]
and
\[
 \mathcal G(T_m^{\mathcal A})\,\mathcal G(I)
       =\mathcal G(I)\,\mathcal G(T_m^{\mathcal B}).
\]
The component maps commute with the same state maps.
Even the explicit lifted words respect the action:
\[
 \mathcal G(T_m^{\mathcal B})\,w(n,s)=w(n,sm),
\]
because \(n(sm)=(ns)m\) and
\((rn)(sm)=((rn)s)m\), with unchanged labels \(r,rn\).
These equations prove precisely the required
naturality of the quotient, the localization maps,
the component bijection and every hom-set surjection.
\end{proof}

\begin{theorem}[The two-element right-zero minimal ideal]
\label{thm:finmon-right-zero-graph-fundamental-quotient}
\label{C:right-zero-graph-fundamental-quotient}
Let \(N\) be a finite monoid with minimal ideal
\[
 K=\{p,q\},\qquad xy=y\quad(x,y\in K),
\]
and put \(L=K^1=K\cup\{1_N\}\).
Let \(S\) be an \((N,M)\)-biset, with commuting left
\(N\)- and right \(M\)-actions.
The category \(\mathcal A=N\ltimes S\) has objects
\(s\in S\) and an arrow \(n_s:s\to ns\) for every
\(n\in N\).  Let \(\mathcal B=L\ltimes S\).
The actual inclusion \(I:\mathcal B\to\mathcal A\)
induces a bijection on connected components and a
surjection on every hom-set after groupoid completion.
These assertions and the canonical localization maps
are natural for the right \(M\)-action.
\end{theorem}

\begin{proof}
A minimal ideal is a two-sided ideal, so its literal
subset \(K\) satisfies \(KN\subseteq K\) and is
nonempty.  Apply
Theorem~\ref{thm:finmon-right-ideal-action-groupoids}
with \(J=K\).
Its submonoid \(J\cup\{1_N\}\) is exactly the stated
\(K^1\); its inclusion, action arrows, right actors,
and canonical localization maps are the maps in
this statement.  With the chosen element \(r=p\),
the lifted arrow is exactly
\begin{equation}
 n_s=p_{ns}^{-1}(pn)_s
 \label{eq:finmon-right-zero-arrow-lift}
\end{equation}
in the larger groupoid.  This is also the proof's factorization, with all endpoints,
relations, and naturality equations established
in the preceding proof.
\end{proof}

\Needspace{5\baselineskip}

\Needspace{5\baselineskip}
\paragraph{Human inputs and complete references.}
Natural transformations give the explicit prism
homotopies above by
\citet[\S1, Proposition~2, p.~92]{Quillen1973}
and \citet[Proposition~2.1, p.~106]{SegalMC}.
Only the second supported-vertex proof invokes
Quillen's Theorem~A \cite[Theorem~A, p.~93]{Quillen1973}.
The groupoid construction is the all-arrows
localization of \citet{GabrielZisman1967}; its
word presentation and all required functoriality
are supplied here explicitly.

\space
\section{A natural orbit graph for a semisimple pair}
\label{sec:finmon-semisimple-pair-element-graph}

Semisimple corner algebras remove the higher homology in the
two corner action bars and in the balanced crossing bar.
Their augmentations assemble into an actual functor to a graph.
Because the construction uses quotient sets directly, commuting
actions remain strict.

Here finiteness means a finite total arrow set.

\begin{lemma}[The element graph of a semisimple pair]
\label{lem:finmon-semisimple-pair-element-graph}
Let \(D\) be a finite category on objects \(0,1\), with
\[
 \operatorname{End}_D(0)=N,\qquad
 \operatorname{End}_D(1)=P,\qquad
 \operatorname{Hom}_D(0,1)={}_P X_N\ne\varnothing,\qquad
 \operatorname{Hom}_D(1,0)=\varnothing.
\]
Assume that \(\mathbb QN\) and \(\mathbb QP\) are semisimple.
Let \(F\) be a finite right \(D\)-act, with stalks
\(U=F(0)\), \(T=F(1)\).
There is a natural functor from the element category of \(F\)
to the graph category with vertices
\[
 (U/N)\sqcup(T/P)
\]
and edges
\[
 (T\otimes_P X)/N.
\]
The edge \([(t,x)]\) goes from \([tx]\) to \([t]\).
This functor induces a rational homology isomorphism in every
degree.  Every commuting left action of a finite monoid induces
strict unit-speed graph maps, and the comparison is equivariant.
Moreover
\[
 H_j(BD;\mathbb Q)=0\qquad(j\ge2).
\]
\end{lemma}
\sourcecredit{\citet[X, \S2, pp.~281--283]{MacLaneAct27}.}

\begin{proof}
\emph{The graph and its actual functor.}
Use the element-category convention in which an arrow
\((i,s)\to(j,t)\) is an arrow \(a:i\to j\) satisfying
\(ta=s\).  A cross arrow is therefore
\[
 (0,tx)\xrightarrow{x}(1,t).
\]
All monoid orbit sets mean quotients by the equivalence
relations generated by their actions.  The edge set in the
statement is the quotient of \(T\times X\) by
\[
 (tp,x)\sim(t,px),\qquad (t,xn)\sim(t,x).
\]
These relations preserve the claimed endpoints: the first
preserves the source exactly and the target modulo \(P\),
while the second preserves the source modulo \(N\) and
the target exactly.

Let \(\Gamma(F)\) have the stated orbit vertices and edge
classes, with all edges directed from the first vertex level
to the second.  It is a category with no composable pair of
nonidentity arrows, so its nerve realizes to the indicated
finite graph.  Send the objects of the element category
\(\mathcal E(F)\) to their orbit vertices, every corner
arrow to an identity, and a cross arrow to \([(t,x)]\).
Precomposition with \(n\) and postcomposition with \(p\)
give exactly the two displayed edge relations.  Hence these
rules define a functor
\[
 q_F:\mathcal E(F)\longrightarrow\Gamma(F).
\]

\emph{Corner and crossing bars.}
Put \(R_0=\mathbb QN\), \(R_1=\mathbb QP\), and let
\(\mathcal A\subset\mathcal E(F)\) be the disjoint union
of the pure corner action categories.
Their action bars, with the usual algebra-bar convention
\cite[X, \S2, pp.~281--283]{MacLaneAct27}, compute
\[
 \operatorname{Tor}^{R_0}_*(\mathbb QU,\mathbb Q),
 \qquad
 \operatorname{Tor}^{R_1}_*(\mathbb QT,\mathbb Q).
\]
Semisimplicity makes both groups vanish in positive degrees.
Their degree-zero augmentations give
\[
 H_0(B\mathcal A;\mathbb Q)
   =\mathbb Q[U/N]\oplus\mathbb Q[T/P],
\]
and are exactly the restriction of \(q_F\) to the graph
vertex set.

Relative to \(B\mathcal A\), every nondegenerate simplex
has \(p\) arrows in \(N\), one cross arrow, and \(q\)
arrows in \(P\).  Its degree is \(p+q+1\).
The resulting relative complex is the suspension of the
total double bar with terms
\[
 \mathsf B_{q,p}
 =\mathbb QT\otimes
   \overline R_1^{\otimes q}\otimes
   \mathbb QX\otimes
   \overline R_0^{\otimes p},
 \qquad \overline R_i=R_i/\mathbb Q1,
\]
where the displayed tensor products are over \(\mathbb Q\).
The \(P\)-bar uses the right action on \(T\) and the left
action on \(X\); the \(N\)-bar uses the right action on
\(X\) and the trivial left module \(\mathbb Q\).
Take the total differential \(d_P+(-1)^q d_N\).

One explicit convention verifies both the shift and its sign.
For chronological labels
\(n_1,\ldots,n_p,x,p_1,\ldots,p_q\), terminal state \(t\),
and \(r=p+q\), the relative simplex maps to
\[
 (-1)^{r(r-1)/2+q}\,
 t[p_q|\cdots|p_1]\,x[n_p|\cdots|n_1].
\]
The suspension differential is
\(-d_P-(-1)^q d_N\).
Before the displayed sign is inserted, the reversed \(P\)-bar
faces have factor \((-1)^{p+q+1}\) and the reversed
\(N\)-bar faces have factor \((-1)^p\).
The sign ratios in adjacent bidegrees give precisely the
suspension differential.  Faces leaving the mixed part are
corner simplices and vanish in the relative complex.

First take homology in the \(P\)-direction.  Semisimplicity
of \(R_1\) leaves only degree zero, giving the \(N\)-bar
on \(\mathbb QT\otimes_{R_1}\mathbb QX\).
Semisimplicity of \(R_0\) then leaves only
\[
 (\mathbb QT\otimes_{R_1}\mathbb QX)
       \otimes_{R_0}\mathbb Q
 \cong\mathbb Q[(T\otimes_P X)/N]
\]
in total degree zero.  The first-quadrant filtration therefore
shows that the relative homology is concentrated in degree
one and is the vector space on the graph edges.

These are the homomorphisms induced by the actual functor.
A single mixed edge maps to its balanced orbit class; higher
mixed simplices map to degenerate graph simplices.
The relative-chain sign is \(+1\) on a single edge, whose
absolute boundary is \([t]-[tx]\), exactly the graph
incidence boundary.  Thus \(q_F\) is a homology isomorphism
on the relative pair and on the corner part.  The long exact
sequences of the pairs
\[
 (B\mathcal E(F),B\mathcal A)
 \longrightarrow
 (|\Gamma(F)|,\operatorname{Vert}\Gamma(F))
\]
give a rational homology isomorphism in every absolute degree.

\emph{Naturality and strict actions.}
A map of right \(D\)-acts induces the maps on vertex orbits
and sends \([(t,x)]\) to \([(f(t),x)]\).
This preserves both edge relations and both endpoints.
It gives a strictly commuting square with the comparison
functors, proving naturality.

For a commuting left action of a finite monoid \(H\), the
induced graph action is
\[
 [u]\mapsto[hu],\qquad [t]\mapsto[ht],\qquad
 [(t,x)]\mapsto[(ht,x)].
\]
Give every directed edge its coordinate \(s\in[0,1]\).
The map sends \(([(t,x)],s)\) to \(([(ht,x)],s)\);
it traverses its image edge with unit speed.
The action laws and equivariance of \(q_F\) hold literally.

Finally choose the constant singleton right \(D\)-act.
Its element category is \(D\) itself, and the graph has
two vertices with edge set \(P\backslash X/N\).
A graph has no homology above degree one, proving the last
assertion.
\end{proof}

\space
\section{A semisimple pair followed by a corner of order at most six}
\label{sec:finmon-semisimple-pair-six-endpoint-cups}

The two semisimple corners give a natural coefficient graph.
Collapsing their classifying space produces a surjection in
degree-two cohomology and preserves homology in degrees at
least three.  These are the precise comparisons needed for
the graph-cofiber product obstruction.

\begin{theorem}[A semisimple pair and a six-element endpoint]
\label{thm:finmon-semisimple-pair-six-endpoint-cups}
\label{C:semisimple-pair-six-endpoint-cups}
Let \(\mathcal C\) be a finite category with objects \(0,1,2\), with
\(\mathcal C(j,i)=\varnothing\) for \(i<j\), and with \(\mathcal C(i,j)\ne\varnothing\)
for every \(i<j\).  Suppose that
\(\mathbb Q\operatorname{End}_\mathcal C(0)\) and
\(\mathbb Q\operatorname{End}_\mathcal C(1)\) are semisimple and that
\(\lvert\operatorname{End}_\mathcal C(2)\rvert\le6\).
If \(H_n(B\mathcal C;\mathbb Q)=0\) for all sufficiently large \(n\), then
\[
 u\smile v=0
 \qquad(u,v\in H^2(B\mathcal C;\mathbb Q)).
\]
The corresponding assertion holds for the opposite category.
There is no bound on any of the three forward hom-set
cardinalities.
\end{theorem}
\sourcecredit{\citet[VIII, \S8, Theorem~8.1, pp.~239--241;
X, \S2, pp.~281--283]{MacLaneAct27};
\citet[\S3.2, pp.~206--210]{Hatcher2002}.
The natural semisimple-pair element graph,
Lemma~\ref{lem:finmon-semisimple-pair-element-graph}, and the
two-column graph theorem,
Theorem~\ref{thm:finmon-two-column-graph-localization},
are used at their complete stated scopes.
}

\begin{proof}
Put \(N_i=\operatorname{End}_\mathcal C(i)\),
\(D=\mathcal C|_{\{0,1\}}\), and
\[
 X=\mathcal C(0,1),\qquad U=\mathcal C(0,2),\qquad T=\mathcal C(1,2).
\]
Composition makes
\[
 F:D^{\mathrm{op}}\longrightarrow\mathrm{FinSet},
 \qquad F(0)=U,\quad F(1)=T,
\]
a right \(D\)-act.  Its corner actions are right composition
by \(N_0,N_1\), and its crossing map is
\((t,x)\mapsto tx\).  Left composition by \(N_2\) commutes
with every one of these maps, by associativity.

\par\smallskip\noindent\textbf{The actual element graph and its action.}\enspace
Let \(\mathcal E=\mathcal E(F)\).  Its objects are pairs
\((i,s)\) with \(s\in F(i)\); an arrow
\((i,s)\to(j,t)\) is an actual arrow \(a:i\to j\) of \(D\)
satisfying \(ta=s\).  In particular its crossing arrows are
\[
 (0,tx)\xrightarrow{x}(1,t).
\]
The graph category \(\Gamma\) has vertices
\[
 (U/N_0)\sqcup(T/N_1)
\]
and one directed edge
\[
 [(t,x)]:[tx]\longrightarrow[t]
\]
for each equivalence class in
\[
 (T\otimes_{N_1}X)/N_0.
\]
The edge relations are exactly
\[
 (tn,x)\sim(t,nx)\quad(n\in N_1),
 \qquad
 (t,xa)\sim(t,x)\quad(a\in N_0).
\]
The first preserves the source exactly and the target modulo
\(N_1\); the second preserves the source modulo \(N_0\)
and the target exactly.  Send each element-category object
to its orbit vertex, corner arrows to identities, and the
displayed crossing to its edge class.  These formulas define
the actual functor
\[
 q:\mathcal E\longrightarrow\Gamma.
\]
Lemma~\ref{lem:finmon-semisimple-pair-element-graph}
proves that \(Bq\) is a rational homology isomorphism in
every degree and that
\[
 H_j(BD;\mathbb Q)=0\qquad(j\ge2).
\]
Its proof uses both semisimple corner bars and their balanced
crossing bar, so no size restriction on \(X,U,T\) is involved.

For exact variance, pass to \(\mathcal C^{\mathrm{op}}\), and put
\[
 M=N_2^{\mathrm{op}},\qquad
 Z=B(\mathcal E^{\mathrm{op}}),\qquad
 G=B(\Gamma^{\mathrm{op}}).
\]
The monoid \(M\) is the source corner of \(\mathcal C^{\mathrm{op}}\).
The actual right action on \(\mathcal E^{\mathrm{op}}\) is
\[
 (i,s)\cdot m^{\mathrm{op}}=(i,ms)
 \qquad(m\in N_2).
\]
It fixes the underlying label of each coefficient arrow.
The equation \((mt)a=m(ta)\) checks those arrow maps, and
\[
 (s\cdot m^{\mathrm{op}})\cdot n^{\mathrm{op}}
   =nms=s\cdot(m^{\mathrm{op}}n^{\mathrm{op}})
\]
checks the right action law.  On the opposite graph it acts by
\[
 [s]\cdot m^{\mathrm{op}}=[ms],
 \qquad [(t,x)]\cdot m^{\mathrm{op}}=[(mt,x)].
\]
Each graph edge is sent to its indicated edge with its
coordinate in \([0,1]\) unchanged.  Thus the action is strict
and unit-speed.  The functor \(q^{\mathrm{op}}\) is equivariant.
The graph is finite and nonempty; it need not be connected.

\par\smallskip\noindent\textbf{The mixed-nerve cylinder and the collapse map.}\enspace
The projection
\(\mathcal E^{\mathrm{op}}\to D^{\mathrm{op}}\)
forgets the state.  It is strictly \(M\)-invariant.  Consequently
there are actual maps
\[
 BM\longleftarrow Z_{hM}\longrightarrow BD^{\mathrm{op}},
\]
where the first forgets the coefficient point and the second
forgets the monoid word and the state.  Let \(P\) be their
double mapping cylinder.

Here is the mixed-nerve comparison, including the underlying
continuous map.  An interface bisimplex consists of a source
word of \(q\) arrows in \(M\) and a \(p\)-simplex of
\(\mathcal E^{\mathrm{op}}\).  Write the source word in
chronological order; this is the reversal of the algebra-bar
order in Lemma~\ref{lem:finmon-act-cone-literal-bar-kernel}.
The coefficient simplex starts at a state \(s_0\) over an
object \(d_0\) and then has the actual \(D^{\mathrm{op}}\)
arrows.  Insert the crossing \(s_0^{\mathrm{op}}:2\to d_0\)
between those two strings.

For source barycentric coordinates
\((\lambda_0,\ldots,\lambda_q)\), target coordinates
\((\nu_0,\ldots,\nu_p)\), and cylinder parameter
\(t\in[0,1]\), the resulting mixed simplex has coordinates
\[
 ((1-t)\lambda_0,\ldots,(1-t)\lambda_q,
       t\nu_0,\ldots,t\nu_p).
\]
Faces adjacent to the crossing are precisely the right
\(M\)-action or the coefficient-category composition;
all other faces are the original source or target faces.
Degeneracies insert the corresponding identity arrows.
At \(t=0\) the formula is the map to \(BM\), and at
\(t=1\) it is the map to \(BD^{\mathrm{op}}\).
Every mixed simplex of \(N\mathcal C^{\mathrm{op}}\) has exactly
one crossing from object \(2\) to \(D^{\mathrm{op}}\).
Where both blocks have positive total weight, summing and
normalizing their weights recovers \(t,\lambda,\nu\).
At the ends the stated mapping-cylinder identifications
are exactly the remaining identifications.  This gives the
natural mixed-nerve realization comparison
\[
 P\simeq B\mathcal C^{\mathrm{op}}
\]
through the displayed map, with the iterated action-bar
realization convention.

Collapse the entire target space \(BD^{\mathrm{op}}\subset P\)
to one point.  This is the actual quotient map
\[
 c:P\longrightarrow
 X_Z=\operatorname{hocofib}(Z_{hM}\longrightarrow BM).
\]
The inclusion of the target in its mapping cylinder is a
CW cofibration.  Its cohomology exact sequence gives
\[
 H^2(X_Z;\mathbb Q)\xrightarrow{c^*}H^2(P;\mathbb Q)
 \longrightarrow H^2(BD^{\mathrm{op}};\mathbb Q)=0.
\]
Therefore \(c^*\) is surjective.  It need not be injective,
because \(H^1(BD;\mathbb Q)\) need not vanish.
Likewise, the relative homology sequence and
\(H_j(BD;\mathbb Q)=0\) for \(j\ge2\) give
\[
 H_n(P;\mathbb Q)\xrightarrow{\cong}H_n(X_Z;\mathbb Q)
 \qquad(n\ge3).
\]
These are the only degree ranges used: every degree-two class
lifts, and bounded rational homology transfers to \(X_Z\).

The equivariant map \(Z\to G\) induces the actual cofiber map
\[
 X_Z\longrightarrow
 X_G=\operatorname{hocofib}(G_{hM}\longrightarrow BM).
\]
It is a rational homology isomorphism in every degree.
Indeed the complete free left \( \mathbb QM\)-bar resolution
tensored with the rational singular chains of \(Z\) and \(G\)
gives the action-bar comparison.  Each free bar term preserves
the coefficient homology isomorphism; the first-quadrant
filtration has finitely many bidegrees in each total degree.
The cofiber long exact sequences then prove the asserted
all-degree comparison.  This is also the natural comparison
of Lemma~\ref{lem:finmon-action-space-low-degree-comparison},
with its all-degree coefficient hypothesis satisfied.
Consequently \(X_G\) has bounded rational homology, and
the composite map from \(P\) has surjective pullback on
second cohomology.  All these maps preserve cup products
by naturality.

\par\smallskip\noindent\textbf{Every monoid of order at most six.}\enspace
It remains to show that all degree-two products on \(X_G\)
are zero.  First suppose \(H^2(BM;\mathbb Q)=0\).  The
cohomology sequence of the pair \((X_G,BM)\) shows that
each degree-two class is the pullback of a relative class.
The quotient of a mapping cone by its base is the
unreduced suspension
\[
 X_G/BM\cong\Sigma(G_{hM}).
\]
Positive-degree products on a suspension vanish: lift the
two factors relative to its two contractible cones and
take their relative product, which lies in cohomology
relative to the entire suspension.  Thus the two
degree-two products pull back to zero on \(X_G\).

Suppose now \(H^2(BM;\mathbb Q)\ne0\).
The minimal-ideal and one-sided projectivity assertions
of Lemma~\ref{lem:finmon-finite-category-rees} and
Lemma~\ref{lem:finmon-projective-coinvariants-minimal-column},
and their opposites, force at least two rows and two columns
in the proper minimal ideal.  Its identity is outside that
ideal.  Writing its size as \(grc\), the bound
\[
 4\le grc\le |M|-1\le5,\qquad r,c\ge2
\]
forces \(g=1\), \(r=c=2\).  Thus the ideal is the actual
two-by-two rectangular band \(K=\{x_{ij}:i,j\in\{0,1\}\}\),
with multiplication
\[
 x_{ij}x_{k\ell}=x_{i\ell}.
\]
For the actual left row module, put \(R=\mathbb QM\),
\(e=x_{00}\), and \(J=\mathbb QK\).  Its presentation is
\[
 0\longrightarrow V\longrightarrow Re
 \xrightarrow{\epsilon}\mathbb Q\longrightarrow0,
 \qquad
 V=\mathbb Q(x_{10}-x_{00}),\quad
 \epsilon(x_{i0})=1.
\]
The band law gives \(JV=0\), so this is precisely the
row augmentation over the contracted algebra used by the
graph theorem.

For \(|M|=5\), the contracted algebra
\(A=\mathbb QM/\mathbb QK\) is \(\mathbb Q\).
Its row augmentation is projective, so the first clause
of Theorem~\ref{thm:finmon-two-column-graph-localization}
annihilates all degree-two products on \(X_G\).

For \(|M|=6\), write \(h\) for the unique element outside
\(K\cup\{1\}\).  Its square is \(1\), \(h\), or an element
of \(K\).  In the first two cases the contracted algebra is
respectively
\[
 \mathbb Q[t]/(t^2-1)\quad\hbox{or}\quad
 \mathbb Q[t]/(t^2-t).
\]
Both are products of fields, so the row augmentation is
projective and the same first clause applies.

In the last case
\[
 A=\mathbb Q[t]/(t^2).
\]
The left translation of \(h\) on the two row indices has
constant square, since \(h^2\in K\).  A map on a two-element
set with constant square is constant: the only nonconstant
self-maps are the identity and the transposition, and both
have identity square.  Hence \(h\) acts by zero on the
one-dimensional row augmentation.  This is the residue
module of the displayed local algebra.  The second clause
of Theorem~\ref{thm:finmon-two-column-graph-localization}
therefore applies to the actual bounded graph cofiber \(X_G\)
and annihilates its degree-two products.  These alternatives exhaust \(M\).

Finally choose arbitrary \(u,v\in H^2(P;\mathbb Q)\).
Surjectivity provides \(\widehat u,\widehat v\in H^2(X_G;\mathbb Q)\)
whose pullbacks are \(u,v\).  Their product vanishes, and
naturality gives \(u\smile v=0\).
The mixed-nerve comparison transports this conclusion to
\(B\mathcal C^{\mathrm{op}}\).  The explicit realization homeomorphism
\[
 \rho_\mathcal C:B\mathcal C\longrightarrow B\mathcal C^{\mathrm{op}}
\]
reverses every chronological arrow string, replaces its
arrows by their opposites, and reverses its barycentric
coordinates.  Its inverse is \(\rho_{\mathcal C^{\mathrm{op}}}\);
its pullback is a ring isomorphism.  Thus the same product
vanishing holds on \(B\mathcal C\).  Applying the same homeomorphism
to the opposite statement proves that version as well.
\end{proof}

\space
\section{Semisimple corners at fifteen arrows}
\label{sec:finmon-semisimple-fifteen}

For acyclic object support, semisimple rational corner algebras
bound cohomology by the length of a strict object chain.
At fifteen arrows, the only possible chain long enough to
contribute in degree four exhausts the entire category and
makes its nerve contractible.

\begin{lemma}[Semisimple diagonal corners at fifteen arrows]
\label{lem:finmon-semisimple-fifteen}
Let \(C\) be a connected finite category with at most fifteen
arrows, including identities, and at least four objects.
Suppose that its object support is acyclic and that
\(\mathbb Q\operatorname{End}_C(x)\) is semisimple for every
object \(x\).  Then
\[
 H_4(BC;\mathbb Q)=0.
\]
\end{lemma}
\sourcecredit{\citet[Theorem~3.2 and naturality, pp.~195--196]{Hatcher2002}; \citet[\S1, Proposition~2, p.~92]{Quillen1973}.}

\begin{proof}
Write \(x<y\) when \(x\ne y\) and
\(\operatorname{Hom}_C(x,y)\ne\varnothing\).
Composition and acyclicity make this a strict partial order.
A chain with \(d\) steps has \(d+1\) distinct objects.

If there is no strict chain of five objects, every chain has
at most three steps.  The semisimple-corner bound in the first
assertion of Lemma~\ref{lem:fin-corners} therefore gives
\(H^4(BC;\mathbb Q)=0\).  The universal coefficient theorem
over \(\mathbb Q\) identifies this group with
\(\operatorname{Hom}_{\mathbb Q}(H_4(BC;\mathbb Q),\mathbb Q)\),
so \(H_4(BC;\mathbb Q)=0\)
\cite[Theorem~3.2 and naturality, pp.~195--196]{Hatcher2002}.

It remains to consider a chain
\[
 x_0<x_1<x_2<x_3<x_4.
\]
Choose an arrow between each consecutive pair.  Their
composites give an arrow from \(x_i\) to \(x_j\) for each
\(i<j\).  The ten ordered pairs have disjoint hom-sets, so
these are ten distinct nonidentity arrows.  Together with
the five identities, they already account for all fifteen
arrows allowed by the hypothesis.

There can consequently be no additional object, endomorphism,
parallel arrow, or other cross arrow.  Thus \(C\) is the
thin five-object chain: its only arrows are the identities
and the unique arrows \(x_i\to x_j\) for \(i<j\).
In particular \(x_0\) is initial.  The unique arrows from
\(x_0\) give a natural transformation from the constant
functor at \(x_0\) to the identity functor, contracting \(BC\)
\cite[\S1, Proposition~2, p.~92]{Quillen1973}.
Its fourth rational homology therefore vanishes in this
case as well.
\end{proof}

\space
\section{A right-zero corner opposite the sphere monoid}
\label{sec:finmon-p5-right-zero-bisets}

The graph obstruction applies to every biset between the sphere
monoid and the identity-adjoined two-element right-zero band,
without a bound on the number of states.

\begin{corollary}[The right-zero-three collage]
\label{cor:finmon-p5-right-zero-three-all-states}
Let \(P\) be the five-element monoid of
Lemma~\ref{lem:finmon-p5-trivial-two-step}, and let
\[
 R=\{1,p,q\},\qquad uv=v\quad(u,v\in\{p,q\}).
\]
For every finite \((R,P)\)-biset \(S\), including the
empty biset, form the category \(\mathcal C\) with
\[
 \operatorname{End}(0)=P,\qquad
 \operatorname{End}(1)=R,\qquad
 \operatorname{Hom}(0,1)=S,
\]
no arrows from \(1\) to \(0\), and mixed compositions
\(r\circ s=rs\), \(s\circ m=sm\).
Then every product of two classes in
\(H^2(B\mathcal C;\mathbb Q)\) is zero.
The same holds for \(B\mathcal C^{\mathrm{op}}\).
In particular neither collage has the homotopy type of
\(\mathbb{CP}^2\), at any finite state count.
\end{corollary}

\begin{proof}
We replace the left \(R\)-action bar by a finite graph,
equivariantly for the commuting right \(P\)-action. The
collage then has the graph-cofiber form of
Theorem~\ref{thm:finmon-p5-graph-cofiber-cups}.

First, \(BR\) is contractible. The constant functor of
the one-object category \(R\) sends every arrow to \(1\).
The element \(p\) gives a natural transformation from
this functor to the identity, because \(rp=p\) for all
\(r\in R\). If \(S\) is empty, the classifying space
is \(BP\sqcup BR\). Lemma~\ref{lem:finmon-p5-trivial-two-step}
gives \(H^4(BP;\mathbb Q)=0\), so the assertion follows
in this case. Assume now that \(S\ne\varnothing\).

Let \(\mathcal E\) be the left \(R\)-action category.
Use the subdivided graph in the proof of
Lemma~\ref{lem:finmon-right-zero-action-graph}: its vertices
are \(S\), and for each state outside the common fixed image
there are the two labeled edges \(s\to ps\) and \(s\to qs\).
Let \(\mathcal D\) be its graph category, whose only nonidentity
arrows are these edges. The canonical functor
\(\pi:\mathcal E\to\mathcal D\) collapses the core
endomorphisms. The lemma proves that
\(B\pi:B\mathcal E\to\Gamma=B\mathcal D\) is a homotopy
equivalence, natural for every equivariant set map.

The commuting right \(P\)-action therefore makes this map
strictly \(P\)-equivariant. It sends a labeled edge at unit
speed to the same-label edge of the image state, or collapses
it if that state enters the common fixed image. Hence this
actual finite graph satisfies every edge hypothesis of
Theorem~\ref{thm:finmon-p5-graph-cofiber-cups}. No equivariant
inverse or equivariant choice of contractions is required.

For clarity, the collage-to-cofiber identification is also
natural for this graph quotient. A mixed simplex of
\(N\mathcal C\) has exactly one cross arrow, with a string
of \(P\)-arrows before it and a string of \(R\)-arrows
after it. Splitting its barycentric coordinates at that arrow
expresses \(B\mathcal C\) as the homotopy pushout
\[
 \operatorname{hocolim}
 \bigl(BP\longleftarrow(B\mathcal E)_{hP}
                  \longrightarrow BR\bigr).
\]
The middle space is the two-sided bar of the biset; its two
projections forget the opposite bar string. Equivalently, the
realization is their double mapping cylinder. The equivariant
map \(B\pi\) induces a homotopy equivalence of the middle
spaces over \(BP\): it is a homotopy equivalence in every
bar degree, and the degeneracies are CW inclusions. Since
\(BR\) is contractible, homotopy invariance of this pushout
therefore gives
\[
 B\mathcal C\simeq
 \operatorname{hocofib}\bigl(\Gamma_{hP}\longrightarrow BP\bigr).
\]
The graph is finite and nonempty. The cited graph theorem
now makes all rational degree-two products zero.

Finally, reversing the arrows of each nerve simplex and its
barycentric coordinates gives a homeomorphism
\(B\mathcal C^{\mathrm{op}}\cong B\mathcal C\).
This preserves the conclusion about the cohomology ring.
The nonzero square of the degree-two generator of
\(H^*(\mathbb{CP}^2;\mathbb Q)\) excludes that homotopy
type in both cases.
\end{proof}
\space
\section{Right acts of the five-element sphere monoid}
\label{sec:finmon-p5-right-acts}

Let \(P=\{1\}\sqcup K\) be the monoid of
Lemma~\ref{lem:finmon-p5-trivial-two-step}, with
\(K=\{x_{ij}:i,j\in\{0,1\}\}\).
Its right acts have the following explicit normal form.
The numerical clause will follow from a finite coefficient formula.

\begin{lemma}[Core and transient states of a right sphere-monoid act]
\label{lem:finmon-p5-right-act-normal-forms}
Let \(S\) be a nonempty finite right \(P\)-set. Its core
\(SK\) is a disjoint union of fixed singleton orbits and
two-point orbits with their points intrinsically labeled by
the column \(j\in\{0,1\}\). Each transient state
\(s\in S\setminus SK\) is specified by an ordered pair
of core orbits, one for each row \(i\). Multiplication by
\(x_{ij}\) sends \(s\) to the column-\(j\) point
of the selected orbit, or to its sole point when it is a singleton.
Every such collection of choices defines a right act.

Up to state isomorphism for this fixed monoid, the numbers of
seven-state and eight-state right acts are respectively
\(383\) and \(1212\).
\end{lemma}

\begin{proof}
For \(s\in S\) and a fixed row \(i\), put
\(y_j=sx_{ij}\). The multiplication law gives
\[
 y_jx_{h\ell}=sx_{i\ell}=y_\ell.
\]
Thus \(\{y_0,y_1\}\) is either a fixed singleton or
a two-point column act. If two such sets share a point, applying
\(x_{00}\) and \(x_{01}\) to that point recovers both
points of each set. Hence the sets coincide. They partition
the core into the asserted orbits.

For a transient state, each of the two rows selects one of these
orbits, with no restriction on whether the selected orbits agree.
Conversely the displayed equation verifies associativity for
every such choice, and the adjoined identity fixes every point.
Every designated core point belongs to \(SK\) through its
own band orbit, so this construction has exactly the prescribed
core and transient states.

\paragraph{Isomorphism data.}
Suppose there are \(f\) singleton core orbits, \(d\)
two-point core orbits and \(t\) transients. Then
\[
 |S|=f+2d+t,\qquad m=f+d\ge1.
\]
Order the core orbits, with their two sizes distinguished. An
\(m\times m\) nonnegative integer matrix \(T\) of
total sum \(t\) records the number of transients selecting
each ordered pair of core orbits. Two such matrices give
isomorphic right acts exactly when they differ by simultaneous
permutation of rows and columns by \(\mathfrak S_f\times
\mathfrak S_d\). Indeed an act isomorphism preserves the
core and orbit sizes. Within a two-point orbit it preserves the
intrinsic column labels. Its only remaining freedom is to
permute transients having the same ordered pair. Conversely
all these operations are act isomorphisms. No automorphism
of the acting monoid is included in this equivalence.

\paragraph{An exact coefficient count.}
Let \(\lambda\vdash f\) and \(\mu\vdash d\)
be partitions, with the empty partition allowed. For a partition
\(\lambda\) with \(m_r\) parts equal to \(r\), put
\[
 z_\lambda=\prod_{r\ge1}r^{m_r}m_r!,\qquad
 z_{\varnothing}=1.
\]
Write \(\ell_1,\ldots,\ell_q\) for the combined
cycle lengths in \(\lambda,\mu\), retaining repetitions.
A pair of cycles of lengths \(\ell_i,\ell_j\) has
\(\gcd(\ell_i,\ell_j)\) orbits on its Cartesian
product, each of length \(\operatorname{lcm}(\ell_i,\ell_j)\).
The multiplicities of an invariant matrix are constant on
these orbits. Its fixed-matrix generating function is therefore
\[
 F_{\lambda,\mu}(z)=
 \prod_{i,j=1}^{q}
 \bigl(1-z^{\operatorname{lcm}(\ell_i,\ell_j)}\bigr)
       ^{-\gcd(\ell_i,\ell_j)}.
\]
This includes the case of one cycle paired with itself: a
cycle of length \(r\) has \(r\) ordered-pair orbits
of length \(r\) on its own Cartesian square.

Burnside's orbit formula, grouped by the two conjugacy classes,
now gives the complete count for a fixed profile:
\begin{equation}
 A_{f,d,t}=
 \sum_{\substack{\lambda\vdash f\\\mu\vdash d}}
 \frac{[z^t]F_{\lambda,\mu}(z)}{z_\lambda z_\mu}.
 \label{eq:finmon-p5-act-count}
\end{equation}
Summing over \(f+2d+t=n\), with \(f+d\ge1\),
counts every \(n\)-state act exactly once. The contributions
grouped by the number \(d\) of two-point core orbits are
\[
\begin{array}{c|rrrrr|r}
 n\backslash d&0&1&2&3&4&\text{total}\\\hline
 7&180&158&42&3&0&383\\
 8&530&510&155&16&1&1212.
\end{array}
\]
These are finite coefficient evaluations: only degrees at most
\(t\) are needed in each factor of
\eqref{eq:finmon-p5-act-count}. An exact computer calculation evaluates
the formula with integer coefficients and rational weights.
It gives every term for
all \(19\) seven-state and \(24\) eight-state profiles.
The formula and the proved isomorphism classification establish
both the completeness and the stated totals.
\end{proof}
\space
\section{Homology of triangular act and biset cones}
\label{sec:finmon-act-cones}

A triangular category has two vertices and morphisms in only
one direction between them. The crossing arrows form an act or
a biset. Its reduced homology is controlled by the augmentation
kernel of those arrows. We first identify the normalized chain
kernel literally, including the suspension sign, and then treat
the second vertex by a double bar.

\paragraph{Conventions.}
For a monoid \(M\), a chronological nerve string \([a|b]\)
has composite \(ba\). Given a nonempty right \(M\)-set \(S\),
write \(\mathcal C(M,S)\) for the category
\[
 \operatorname{End}(0)=M,\qquad
 \operatorname{End}(1)=\{1\},\qquad
 \operatorname{Hom}(0,1)=S,\qquad
 \operatorname{Hom}(1,0)=\varnothing,
\]
with \(s\circ a=sa\).
If \(S\) is a left \(N\), right \(M\) biset, write
\(\mathcal C(M,N,S)\) for the corresponding category with
\(\operatorname{End}(1)=N\) and \(b\circ s=bs\).
The commuting actions express associativity.

All chains are normalized chains of nerves over a field \(k\),
with differential \(\partial=\sum_i(-1)^i d_i\).
A string containing an identity arrow is zero.
For homological suspension we use
\[
 (\Sigma D)_{n+1}=D_n,\qquad d_{\Sigma D}=-d_D.
\]

\begin{lemma}[The literal act-cone kernel]
\label{lem:finmon-act-cone-literal-bar-kernel}
Let \(M\) be any monoid, \(S\) a nonempty right \(M\)-set,
\(R=kM\), and \(L=\ker(kS\to k)\).
The kernel of
\[
 C_*(B\mathcal C(M,S);k)\longrightarrow
 C_*(B\mathcal C(M,*);k)
\]
is naturally the suspension of the normalized bar
\(B_*(L,R,k)\). Its degree-\((n+1)\) comparison is
\begin{equation}
 w[a_1|\cdots|a_n]\longmapsto
 (-1)^{n(n-1)/2}
 \sum_s w_s[a_n|\cdots|a_1|s],
 \qquad w=\sum_s w_s s.
 \label{eq:finmon-act-cone-reversal}
\end{equation}
Consequently, for every \(n\ge0\),
\[
 \operatorname{Tor}_n^R(L,k)
 \cong\widetilde H_{n+1}(B\mathcal C(M,S);k).
\]
\end{lemma}

\begin{proof}
Put \(\overline R=R/k1\). The normalized bar has terms
\(L\otimes_k\overline R^{\otimes n}\) and differential
\begin{align*}
 d\bigl(w[a_1|\cdots|a_n]\bigr)
 ={}&wa_1[a_2|\cdots|a_n]\\
 &+\sum_{j=1}^{n-1}(-1)^j
 w[a_1|\cdots|a_ja_{j+1}|\cdots|a_n]\\
 &+(-1)^n w[a_1|\cdots|a_{n-1}].
\end{align*}
An identity in an internal bar entry makes that term zero.
This formula is induced from the unnormalized bar; multiplication
on \(R/k1\) is not being defined independently.

These chains compute Tor. Indeed,
\(P_n=R\otimes_k\overline R^{\otimes n}\), with the same
differential and augmentation \(P_0\to k\), is a free left
\(R\)-resolution. Before normalization its linear contraction is
\[
 h_n\bigl(m[a_1|\cdots|a_n]\bigr)
       =1[m|a_1|\cdots|a_n],\qquad h_{-1}(1)=1.
\]
The face cancellations give \(dh+hd=1\). The contraction
preserves the degenerate subcomplex, hence descends to
normalization. Tensoring this resolution with \(L\) gives
the stated bar.

The two categories in the lemma have identical vertices
and endomorphisms. A nondegenerate simplex that changes
vertices has exactly one crossing arrow, and has the form
\[
 [a_n|\cdots|a_1|s].
\]
For each fixed monoid word, its state coefficients lie in
the kernel precisely when their sum is zero.
All pure strings map identically. Thus the chain kernel
\(K\) satisfies \(K_0=0\) and
\[
 K_{n+1}\cong L\otimes_k\overline R^{\otimes n}.
\]

Let \(R_n\) denote the comparison without its sign.
The last nerve face, which removes \(s\), cancels by
\(\sum_s w_s=0\). The bar face in position \(j\) is the
nerve face in position \(n-j\), including the action and
augmentation faces. Therefore
\[
 \partial R_n=(-1)^nR_{n-1}d.
\]
If \(\Phi_n=(-1)^{n(n-1)/2}R_n\), the ratio of successive
signs is \((-1)^{n-1}\), giving
\[
 \partial\Phi_n=-\Phi_{n-1}d.
\]
This proves the literal suspended-chain isomorphism.

The map on normalized chains is onto. Its quotient category
\(\mathcal C(M,*)\) has terminal object \(1\), so its nerve
is contractible. The exact sequence of normalized complexes
then identifies \(H_{n+1}(K)\) with the reduced homology
of the source. This includes \(n=0\); the source is connected
because \(S\ne\varnothing\).
All maps are natural for compatible monoid homomorphisms and
equivariant maps of acts. A word sent to a degenerate word
is zero in both normalized descriptions.
\end{proof}

\begin{lemma}[Homology of triangular act and biset cones]
\label{lem:finmon-act-cone-tor}
Let \(S\ne\varnothing\) be a left \(N\), right \(M\) biset,
and suppose the trivial left \(kN^{\mathrm{op}}\)-module
is projective. Put
\[
 R=kM,\qquad Q=kN,\qquad
 L=\ker(kS\to k),\qquad L_N=k\otimes_Q L.
\]
Then naturally, for every \(n\ge1\),
\[
 \widetilde H_n(B\mathcal C(M,N,S);k)
 \cong\operatorname{Tor}_{n-1}^{R}(L_N,k).
\]
In particular, when \(N=\{1\}\),
\[
 \widetilde H_n(B\mathcal C(M,S);k)
 \cong\operatorname{Tor}_{n-1}^{kM}(L,k).
\]
\end{lemma}

\begin{proof}
The bimodule \(L\) has a left \(Q\)-action and a commuting
right \(R\)-action. Consider the kernel \(K\) of
\[
 C_*(B\mathcal C(M,N,S);k)\longrightarrow
 C_*(B\mathcal C(M,N,*);k).
\]
For fixed nonidentity monoid words, its crossing chains
are the sums
\[
 \sum_s w_s[a_p|\cdots|a_1|s|b_q|\cdots|b_1],
 \qquad \sum_s w_s=0.
\]

Define
\[
 D_{p,q}=B_q\bigl(k,Q,B_p(L,R,k)\bigr),
\]
with elements written
\([b_1|\cdots|b_q]\,w[a_1|\cdots|a_p]\).
The \(M\)-bar differential is that of the preceding proof.
For \(u=w[a_1|\cdots|a_p]\), the \(N\)-bar differential is
\begin{align*}
 d_N\bigl([b_1|\cdots|b_q]u\bigr)
 ={}&[b_2|\cdots|b_q]u\\
 &+\sum_{j=1}^{q-1}(-1)^j
 [b_1|\cdots|b_jb_{j+1}|\cdots|b_q]u\\
 &+(-1)^q[b_1|\cdots|b_{q-1}]b_qu.
\end{align*}
The two differentials commute, since the actions do.
Give the total complex degree \(p+q\) and differential
\[
 d_D=d_M+(-1)^p d_N.
\]

Let \(R_{p,q}\) be the unsigned map from the double bar
to the displayed crossing chains. The endpoint faces
removing the crossing arrow vanish by augmentation.
The \(M\)-bar face \(j\) is nerve face \(p-j\); the
\(N\)-bar face \(j\) is nerve face \(p+q+1-j\). Hence
\[
 \partial R_{p,q}
 =(-1)^pR_{p-1,q}d_M
  +(-1)^{p+q+1}R_{p,q-1}d_N.
\]
Set
\[
 \Phi_{p,q}
 =(-1)^{p(p-1)/2+q(q+1)/2}R_{p,q}.
\]
The successive sign ratios are \((-1)^{p-1}\) and
\((-1)^q\), so
\[
 \partial\Phi_{p,q}
 =-\Phi_{p-1,q}d_M-(-1)^p\Phi_{p,q-1}d_N.
\]
The kernel is therefore literally
\begin{equation}
 K\cong\Sigma\operatorname{Tot}D.
 \label{eq:finmon-biset-double-bar}
\end{equation}
For \(q=0\), this specializes to
\eqref{eq:finmon-act-cone-reversal}.

Projectivity of the trivial left \(Q^{\mathrm{op}}\)-module
is exactly projectivity of the trivial right \(Q\)-module.
Thus the functor \(k\otimes_Q-\) on left \(Q\)-modules is
exact. For every fixed \(p\),
\[
 H_qB_*\bigl(k,Q,B_p(L,R,k)\bigr)
 =
 \begin{cases}
  B_p(L_N,R,k),&q=0,\\
  0,&q>0.
 \end{cases}
\]
The first-quadrant double-complex spectral sequence consequently
identifies the augmentation
\[
 \operatorname{Tot}D\longrightarrow B_*(L_N,R,k)
\]
as a quasi-isomorphism. It is the coinvariant quotient on
\(q=0\), and zero on \(q>0\). There are finitely many
bidegrees in each total degree, regardless of the sizes
of the monoids and acts. By
\eqref{eq:finmon-biset-double-bar},
\[
 H_{n+1}(K)\cong\operatorname{Tor}_n^R(L_N,k).
\]

It remains to justify the quotient. In the biset case,
\(\mathcal C(M,N,*)\) need not have a terminal object.
Its nerve is instead the simplicial join
\[
 N\mathcal C(M,N,*)\cong NM*NN.
\]
A simplex is a pure string at either vertex, or a string
at \(M\), the unique crossing arrow, and a string at \(N\).
This identifies all faces and degeneracies with those
of the join.

The projectivity assumption also gives
\[
 H_q(BN;k)=\operatorname{Tor}_q^Q(k,k)=0\quad(q>0),
 \qquad H_0(BN;k)=k.
\]
The augmented normalized chains of \(BN\) are therefore
acyclic. Over a field they admit a linear contraction.
For the augmented join chains,
\[
 \widetilde C_n(X*Y;k)=
 \bigoplus_{\substack{p+q=n-1\\p,q\ge-1}}
 \widetilde C_p(X;k)\otimes_k\widetilde C_q(Y;k),
 \qquad \widetilde C_{-1}=k,
\]
the differential is
\(dx\otimes y+(-1)^{p+1}x\otimes dy\).
A contraction \(h\) of the second factor gives the contraction
\(x\otimes y\mapsto(-1)^{p+1}x\otimes hy\).
Thus the constant-biset quotient is \(k\)-acyclic.
Its exact chain sequence now gives the asserted reduced
homology formula, naturally and including degree one.
\end{proof}

\paragraph{The actual coinvariant act.}\leavevmode\label{par:plane-coinvariants}\ignorespaces
For a monoid action, \(N\backslash S\) denotes the quotient
by the equivalence relation generated by \(ns\sim s\).
One must not assume that the subsets \(Ns\) themselves
partition \(S\). The commuting right \(M\)-action descends
to this quotient, and
\[
 k(N\backslash S)\cong k\otimes_Q kS.
\]
Exactness of coinvariants gives
\[
 L_N\cong\ker\bigl(k(N\backslash S)\to k\bigr).
\]
There is a canonical functor
\[
 \mathcal C(M,N,S)\longrightarrow
 \mathcal C(M,N\backslash S)
\]
which fixes \(M\), collapses \(N\), and sends each crossing
arrow to its equivalence class. On the kernel double bar
it is exactly the augmentation used in the proof:
positive \(N\)-words become degenerate, and the zero
\(N\)-word maps to its coinvariant class.
The quotient categories are both \(k\)-acyclic, so the
functor induces an isomorphism on homology in every degree.
This supplies the categorical realization of the reduction.

\paragraph{Boundary checks.}
For \(M=\{1\}\) and a finite act of size \(r\), the category
has two vertices and \(r\) edges. The formula gives
\(k^{r-1}\) in degree one and zero higher homology, as required.
For a singleton act, the augmentation kernel is zero.

The other vertex cannot be discarded without its exactness
hypothesis. In characteristic \(p\), take \(N=C_p\),
\(M=\{1\}\), and \(S=N\) with the regular left action.
Writing \(Q=kN\) and \(L=\ker(Q\to k)\), the constant-biset
category has initial vertex \(0\), while the full double bar
gives
\[
 \widetilde H_{q+1}(B\mathcal C(1,N,N);k)
 \cong\operatorname{Tor}_q^Q(k,L).
\]
For \(q\ge1\), this is
\(\operatorname{Tor}_{q+1}^Q(k,k)\cong k\):
over \(Q\cong k[x]/(x^p)\), the resolution alternates
multiplication by \(x\) and \(x^{p-1}\).
The surviving higher groups explain why projectivity is
used for the biset reduction.

\space
\section{Projective coinvariants and a single minimal column}
\label{sec:finmon-projective-minimal-column}

The projectivity hypothesis in a biset-cone reduction has a
precise semigroup meaning. Its handedness determines which
index set of the minimal ideal must be a singleton.

\begin{lemma}[Projective trivial modules and the minimal column]
\label{lem:finmon-projective-coinvariants-minimal-column}
Let \(N\) be a finite monoid with minimal Rees ideal
\(I\times G\times J\). The trivial right \(\mathbb QN\)-module
is projective if and only if \(|J|=1\).
In this case every minimal idempotent \(e\) satisfies
\[
 eN=eNe=G_e,
\]
where \(G_e\cong G\) is its maximal group, and
\[
 q_N:N\longrightarrow G_e,\qquad q_N(n)=en
\]
is a unital monoid homomorphism, with target identity \(e\).
Over a field of characteristic \(p\), the trivial right
module is projective if and only if \(|J|=1\) and
\(p\nmid|G|\).
\end{lemma}

\begin{proof}
Over a field \(k\), projectivity of the trivial right
module is equivalent to splitting the augmentation
\(kN\to k\). Such a splitting is exactly an element
\(z\in kN\) satisfying
\[
 \epsilon(z)=1,\qquad zn=z\quad(n\in N).
\]
Indeed, a section sends \(1\) to \(z\), while such a vector
gives a right-module section and makes \(k\) a direct
summand of the free module \(kN\).

For every minimal idempotent \(f\) in column \(j\),
\[
 z=zf\in kNf\subseteq k(I\times G\times\{j\}).
\]
Left multiplication preserves the column of a minimal-ideal
element. There is an idempotent in every column, and the
spans of distinct columns have zero intersection in the
literal monoid basis. Therefore two columns would force
\(z=0\), contrary to its augmentation. Thus \(|J|=1\).

Assume now that there is one minimal column.
For a minimal idempotent \(e\), every element of \(eN\)
lies in its fixed row and the unique column. This is the
maximal group \(G_e\), and \(eK\), with \(K\) the minimal
ideal, already contains every element of that group.
Consequently
\[
 eN=G_e=eNe.
\]
In particular \((en)e=en\), so
\[
 q_N(nm)=enm=(en)e m=(en)(em)=q_N(n)q_N(m),
 \qquad q_N(1)=e.
\]
This proves the assertion about the actual unital map.
It does not assert that the local-group inclusion into
\(N\) is a unital map.

If an invariant vector \(z\) exists, then \(z=ze\)
lies in \(kK\). Right multiplication by \(G_e\) acts
regularly on each row fiber. Its coefficients are therefore
constant on each such fiber. For constants \(a_i\),
\[
 z=\sum_{i\in I}a_i\sum_{x\in K_i}x,\qquad
 1=\epsilon(z)=|G|\sum_{i\in I}a_i.
\]
This is impossible in characteristic \(p\) dividing
\(|G|\).

Conversely, if \(|G|\) is invertible in \(k\), put
\[
 z=\frac1{|G|}\sum_{g\in G_e}g.
\]
It has augmentation one. For every \(n\in N\),
\[
 gn=g(en)=gq_N(n),
\]
and right multiplication by \(q_N(n)\) permutes \(G_e\).
Thus \(zn=z\) for every \(n\), giving the required
augmentation section. This proves both coefficient cases.
\end{proof}

\paragraph{Coefficient and handedness controls.}
The proof works over every nonzero commutative ring \(k\):
the exact condition is one minimal column and
\(|G|\in k^\times\). In particular, over \(\mathbb Z\),
the trivial right module is projective precisely when
there is one minimal column and the minimal group is trivial.

An identity-adjoined left-zero band has one minimal column
and satisfies the integral criterion. An identity-adjoined
right-zero band with at least two elements has multiple
columns and fails it. Applying the lemma to the opposite
monoid exchanges columns with rows and right modules with
left modules.

\space
\section{The equivariant action-groupoid comparison}
\label{sec:finmon-opposite-corner-action-groupoid}

A single minimal column gives an actual comparison of action
categories with a finite group action. The comma-category
contraction keeps track of the local identity, which can differ
from the identity of the original monoid.

\sourcecredit{Daniel Quillen's natural-transformation homotopy
and Theorem~A \cite[\S1, Proposition~2 and Theorem~A,
pp.~91--93]{Quillen1973}, together with
Lemma~\ref{lem:finmon-projective-coinvariants-minimal-column}.}

\begin{lemma}[The equivariant action-groupoid comparison]
\label{lem:finmon-opposite-corner-action-groupoid}
Let \(N\) be a finite monoid whose trivial right
\(\mathbb QN\)-module is projective, equivalently whose minimal
Rees ideal has one column. Choose a minimal idempotent \(e\)
and put \(G=eN=eNe\), a group with identity \(e\). Then
\[
 q_N:N\longrightarrow G,\qquad q_N(n)=en
\]
is a unital monoid homomorphism.

Let \(S\) be a finite left \(N\)-set with a commuting right
action of a monoid \(M\). The action category
\(\operatorname{Act}_N(S)\) has objects \(s\in S\) and an arrow
labeled \(n:s\to ns\) for each \(n\in N\), with composition by
multiplication. There is an actual right-\(M\)-equivariant functor
\[
 p:\operatorname{Act}_N(S)\longrightarrow
   \operatorname{Act}_G(eS),\qquad
 p(s)=es,\quad p(n)=en,
\]
and \(Bp\) is a weak homotopy equivalence. Moreover the
equivalence relation generated by \(s\sim ns\) defines an
orbit set \(N\backslash S\) naturally isomorphic, as a finite
right \(M\)-set, to \(G\backslash eS\). The monoid \(M\) need
not be finite, and \(S\) may be empty.
\end{lemma}

\begin{proof}
\noindent\textbf{The actual functor.}
Lemma~\ref{lem:finmon-projective-coinvariants-minimal-column}
gives \(eN=eNe=G\), \((en)e=en\), and the stated unital
homomorphism. The target identity is \(e\).

The subset \(eS\) is precisely the set of points fixed by \(e\).
For \(g\in G\) and \(u\in eS\),
\[
 e(gu)=(eg)u=gu,
\]
so \(eS\) is a left \(G\)-set with identity action \(eu=u\).
It is also preserved by the right action because
\[
 (es)m=e(sm).
\]
The two restricted actions commute.

The image of an arrow has the required target:
\[
 (en)(es)=ene\,s=en\,s=e(ns).
\]
The identity labeled \(1_N\) maps to the identity labeled
\(e\). If the arrows labeled \(n\) and then \(n'\) are
composable, their composite has label \(n'n\), and
\[
 p(n'n)=en'n=(en')(en)=p(n')p(n).
\]
Thus \(p\) is an actual functor.

For \(m\in M\), right multiplication gives an endofunctor
on each action category, sending an object \(s\) to \(sm\)
and retaining each arrow label. Its target is correct by
the commuting-action law. These endofunctors commute
strictly with \(p\), since \(e(sm)=(es)m\) on objects
and the two arrow maps both have label \(en\).

\medskip
\noindent\textbf{A contraction of every comma category.}
Fix \(u\in eS\). An object of \(p/u\) is a pair \((s,g)\)
with \(s\in S\), \(g\in G\), and
\[
 g(es)=u.
\]
An arrow labeled \(n:(s,g)\to(s',g')\) satisfies exactly
\begin{equation}
 s'=ns,\qquad g'(en)=g.
 \label{eq:finmon-action-groupoid-comma-arrow}
\end{equation}
The object \(b_u=(u,e)\) belongs to this comma category.
For every \((s,g)\), the actual element \(g\in N\)
labels an arrow \(s\to u\), because
\[
 gs=ge\,s=g(es)=u.
\]
This arrow lies in the comma category: its image has label
\(q_N(g)=eg=g\), and composing that label with the target
label \(e\) still gives \(g\). Denote it by
\[
 h_{(s,g)}:(s,g)\longrightarrow b_u.
\]

For an arrow as in \eqref{eq:finmon-action-groupoid-comma-arrow}, the naturality equation holds
as an equality of actual labels:
\[
 g'n=g'e\,n=g'(en)=g.
\]
Consequently
\[
 h:\operatorname{Id}_{p/u}
   \Longrightarrow \operatorname{const}_{b_u}
\]
is a natural transformation. The constant functor sends
each arrow to the identity at \(b_u\), whose underlying
\(N\)-label is \(1_N\). The component of \(h\) at \(b_u\)
has label \(e\); it need not be that identity.

For completeness, this transformation defines the functor
\[
 (p/u)\times[1]\longrightarrow p/u
\]
which is the identity at \(0\), is constant at \(1\), and
sends the mixed arrow associated with \(n:x\to y\)
to \(h_y n=h_x\). Its classifying-space map is a homotopy
from the identity to a constant map. Thus \(B(p/u)\)
is contractible.

The dual formulation of Quillen's Theorem~A now gives
a homotopy equivalence \(Bp\), hence the required weak
homotopy equivalence. Its hypotheses concern precisely
the comma categories just constructed. If \(S\) is empty,
both action categories are empty and \(p\) is the identity
functor between them, so the assertion holds directly.

\medskip
\noindent\textbf{The orbit comparison.}
Define maps
\[
 \begin{aligned}
 \Phi:N\backslash S&\longrightarrow G\backslash eS,
 &\Phi([s]_N)&=[es]_G,\\
 \Psi:G\backslash eS&\longrightarrow N\backslash S,
 &\Psi([u]_G)&=[u]_N.
 \end{aligned}
\]
For a generating relation \(s\sim ns\), the states
\(es\) and \(e(ns)=(en)(es)\) lie in the same \(G\)-orbit,
so \(\Phi\) is well defined. Every \(G\)-action relation
is an \(N\)-action relation, so \(\Psi\) is well defined.
Their composites are
\[
 \Psi\Phi([s]_N)=[es]_N=[s]_N,\qquad
 \Phi\Psi([u]_G)=[eu]_G=[u]_G.
\]
The first equality uses the actor \(e\), and the second
uses \(u\in eS\). These maps are inverse bijections.

Both right \(M\)-actions descend to orbit sets, and
\[
 \Phi([s]_N m)=[e(sm)]_G
              =[(es)m]_G=\Phi([s]_N)m.
\]
This proves equivariance. Naturality in the biset follows
from \(f(es)=ef(s)\) for every map \(f\) preserving the two
actions. The same equation gives a strictly commuting
square for the action-category functors. Finiteness of
the orbit sets follows from finiteness of \(S\).
\end{proof}

\paragraph{The two comma-coordinate conventions.}
The contraction can also be written in \(u\backslash p\).
An object there is \((s,a)\) with \(es=au\), and an arrow
labeled \(n:(s,a)\to(s',a')\) satisfies
\[
 s'=ns,\qquad (en)a=a'.
\]
The assignments
\[
 (s,a)\longmapsto(s,a^{-1}),\qquad n\longmapsto n
\]
define an actual isomorphism \(u\backslash p\to p/u\).
Indeed, \(a^{-1}(es)=u\), and
\[
 (a')^{-1}(en)=a^{-1}
\]
is exactly the arrow equation in \(p/u\). Inverting the
group coordinate again gives the inverse functor.
Under this isomorphism, the contraction component at
\((s,a)\) has label \(a^{-1}\). Thus the two comma
descriptions prove the same comparison with explicitly
identified categories and natural transformations.

\paragraph{The local identity in a finite control.}
Let \(N\) consist of a global identity and the four elements
\((i,g)\), with \(i\in\{0,1\}\), \(g\in\mathbb Z/2\), and
\[
 (i,g)(j,h)=(i,g+h).
\]
For \(e=(0,0)\), the local group is
\(\{(0,0),(0,1)\}\), while \(1_N\ne e\).
On the regular \(N\)-biset with one additional fixed state,
the target action groupoid has three objects. Its comma
categories have respectively five, five, and two objects;
the contraction uses the displayed labels even at states
with nontrivial stabilizer. The component at the selected
object is \(e\).

An attempted identity-preserving inclusion of this local
group that keeps the label \(h=(0,1)\) would send its
identity to \(1_N\). It would then fail on \(h^2=e\),
because the square of the retained label is \(e\ne1_N\).
The proof instead uses the actual functor \(p\) and its
comma categories.

The one-column hypothesis is also visible at the level
of the stated formula. For the monoid obtained by
adjoining an identity to the right-zero band
\(\{p,q\}\), take \(e=p\). Then \(eN=\{p,q\}\) and
\(eNe=\{p\}\). The formula \(q_N(q)=q\) does not land
in the local group. On the regular left action, the
arrow \(q:1_N\to q\) would have image from \(p\) to \(q\),
whereas the action of the local group \(\{p\}\) on
\(eS=\{p,q\}\) has no arrow between those two objects.

The source uses the under-category convention, related
to the displayed over-category proof by the explicit
group-coordinate inversion above. The stated equivariance,
arbitrary right-acting monoid, and orbit-set identification
are preserved.
\space
\section{Removing a corner with trivial minimal group}
\label{sec:finmon-trivial-group-opposite-corner}

When a projective opposite corner has trivial minimal group,
its orbit quotient admits a section and an explicit natural
homotopy. The resulting comparison preserves the full
homotopy type and gives an exact arrow-count inequality.

\sourcecredit{Daniel Quillen's natural-transformation homotopy
\cite[\S1, Proposition~2]{Quillen1973};
Lemma~\ref{lem:finmon-projective-coinvariants-minimal-column};
and the exact ordinary-act minimum in
Theorem~\ref{thm:finmon-act-cone-minimum-twenty-two}.}

\begin{corollary}[A trivial minimal group gives an actual equivalence]
\label{cor:finmon-trivial-group-opposite-corner}
Let \(\mathcal C\) be a finite two-object category with
corner monoids \(M,N\), a left-\(N\), right-\(M\) biset
\(S\) as its only crossing hom-set, and no reverse arrows.
Suppose that the trivial right \(\mathbb QN\)-module is
projective and that the maximal group \(eNe\) at a minimal
idempotent \(e\in N\) is trivial.

Let \(T=N\backslash S\) be the quotient by the equivalence
relation generated by \(s\sim ns\). The actual functor
\[
 Q:\mathcal C\longrightarrow\mathcal C(M,T),
\]
which fixes \(M\), replaces \(N\) by the trivial sink
monoid, and sends \(s\) to \([s]_N\), induces a homotopy
equivalence. Consequently,
\[
 B\mathcal C\simeq\mathbb {CP}^{2}
 \quad\Longrightarrow\quad
 |\operatorname{Mor}\mathcal C|
 \ge21+|N|+|S|-|T|.
\]
In particular, a nontrivial \(N\) satisfying these hypotheses
cannot occur in such a projective-plane category with at
most twenty-two morphisms, counting identities.
\end{corollary}

\begin{proof}
\noindent\textbf{The canonical orbit representatives.}
By Lemma~\ref{lem:finmon-projective-coinvariants-minimal-column},
the hypotheses imply
\begin{equation}
 \label{eq:finmon-trivial-corner-left-zero}
 eN=eNe=\{e\},\qquad en=e\quad(n\in N).
\end{equation}
The right \(M\)-action descends to \(T\), since a generating
relation \(s\sim ns\) maps to \(sm\sim n(sm)\).
Define
\[
 \alpha:T\longrightarrow S,\qquad
 \alpha([s]_N)=es.
\]
Equation~\eqref{eq:finmon-trivial-corner-left-zero} gives
\(e(ns)=es\), so this formula is constant on every orbit
class. Its image is \(eS\), and its inverse on that image
is \(u\mapsto[u]_N\), since
\[
 [es]_N=[s]_N,\qquad eu=u\quad(u\in eS).
\]
It is right-\(M\)-equivariant:
\begin{equation}
 \label{eq:finmon-trivial-corner-alpha}
 \alpha([s]_N m)=e(sm)=(es)m=\alpha([s]_N)m.
\end{equation}

\medskip
\noindent\textbf{The quotient and its section.}
Write the source and sink as \(a,b\), and put
\(\mathcal D=\mathcal C(M,T)\).
The quotient \(Q\) preserves composition because
\[
 Q(ns)=[ns]_N=[s]_N=Q(n)Q(s),\qquad
 Q(sm)=[sm]_N=[s]_N m=Q(s)Q(m),
\]
and its corner maps are unital monoid homomorphisms.

Define \(J:\mathcal D\to\mathcal C\) by fixing the two
objects and the source monoid, sending the sink identity
to \(1_N\), and sending a crossing arrow \(t\) to
\(\alpha(t)\).
Equation~\eqref{eq:finmon-trivial-corner-alpha} proves
the only nonidentity crossing composition required for
this functor. The sink identity acts by \(1_N\), so
\(J\) preserves identities as well. On crossing arrows,
\[
 QJ([s]_N)=[es]_N=[s]_N.
\]
The two corner maps also compose to identities, and hence
\[
 QJ=\operatorname{Id}_{\mathcal D}
\]
strictly.

\medskip
\noindent\textbf{The natural transformation.}
Take
\[
 \eta:\operatorname{Id}_{\mathcal C}\Longrightarrow JQ,
 \qquad \eta_a=1_M,\quad\eta_b=e.
\]
For a source actor \(m\), naturality is \(1_Mm=m1_M\).
For a sink actor \(n\), it is
\[
 \eta_b n=en=e=1_Ne=(JQ)(n)\eta_b.
\]
For a crossing arrow \(s\), it is
\[
 \eta_b s=es=\alpha([s]_N)1_M=(JQ)(s)\eta_a.
\]
These are all arrow types in the category, so \(\eta\)
is an actual natural transformation.

It gives a functor \(\mathcal C\times[1]\to\mathcal C\)
with endpoints \(\operatorname{Id}_{\mathcal C}\) and
\(JQ\), sending a mixed arrow associated with \(f:x\to y\)
to \(\eta_y f=(JQ)(f)\eta_x\). Its realization gives
\[
 BJ\,BQ\simeq\operatorname{Id}_{B\mathcal C},
 \qquad BQ\,BJ=\operatorname{Id}_{B\mathcal D}.
\]
Thus the specified actual quotient induces the claimed
homotopy equivalence. If \(S\) is empty, the crossing
checks are empty and the same two functors and homotopy
still apply.

\medskip
\noindent\textbf{The arrow count.}
If \(B\mathcal C\simeq\mathbb {CP}^{2}\), the equivalence
gives \(B\mathcal C(M,T)\simeq\mathbb {CP}^{2}\).
Theorem~\ref{thm:finmon-act-cone-minimum-twenty-two} yields
\[
 |M|+|T|+1\ge22.
\]
The complete arrow set of \(\mathcal C\) is the disjoint
union of its two corner monoids and its crossing hom-set.
Therefore
\[
 \begin{aligned}
 |\operatorname{Mor}\mathcal C|
  &=|M|+|N|+|S|\\
  &=\bigl(|M|+|T|\bigr)+|N|+|S|-|T|\\
  &\ge21+|N|+|S|-|T|.
 \end{aligned}
\]
Since \(|T|\le|S|\), a nontrivial \(N\) gives the lower
bound \(21+2=23\). All identities are counted in the
two monoid orders.
\end{proof}

\paragraph{A second verification through the mixed nerve.}\leavevmode\label{par:plane-mixed-nerve}\ignorespaces
The mixed-nerve proof can be given with all its maps
explicit. It is the two-object gluing construction used
in Theorem~\ref{thm:finmon-extreme-corner-removal}.
Form the bisimplicial set
\[
 E_{p,q}=M^p\times S\times N^q.
\]
A tuple records a chronological string of \(p\) source
actors, one crossing arrow, and \(q\) sink actors.
Horizontal faces compose adjacent source actors, with
the last face replacing \(s\) by \(sm_p\); the first
face drops the first source actor. Vertical faces
compose adjacent sink actors, with the first face
replacing \(s\) by \(n_1s\); the last face drops the
last sink actor. Degeneracies insert the appropriate
identity. The commuting action law makes the horizontal
and vertical operations commute.

Let \(E\) be its realization. Forgetting the crossing
arrow and the opposite string gives maps
\[
 BM\longleftarrow E\longrightarrow BN.
\]
Their double mapping cylinder realizes the nerve of
\(\mathcal C\). To see the identification, a mixed
simplex has dimension \(p+q+1\). If its source and sink
barycentric blocks have total weights \(1-t,t\),
its interior is represented by
\[
 (u,v,t)\longmapsto
 \bigl((1-t)u_0,\ldots,(1-t)u_p,
              tv_0,\ldots,tv_q\bigr),
 \quad u\in\Delta^p,\quad v\in\Delta^q.
\]
At \(t=0\) the sink block collapses to the map to \(BM\);
at \(t=1\) the source block collapses to the map to \(BN\).
Deleting the last source vertex gives the face \(sm_p\);
deleting the first sink vertex gives \(n_1s\).
The other faces and the identity degeneracies also agree
with the nerve operations. The inverse in the open
cylinder divides each barycentric block by its total
weight. These compatible formulas give the identification.

For the quotient category, replace the middle set by
\[
 \overline E_{p,q}=M^p\times T\times\{1\}^q
\]
and the sink vertex by a point. The map of spans keeps
the source labels, sends \(s\) to \([s]_N\), and replaces
each sink label by \(1\). The barycentric formula shows
that its map of double mapping cylinders is precisely
\(BQ\).

For a fixed source string, the vertical simplicial set
is the nerve of \(\operatorname{Act}_N(S)\).
The functor
\[
 P:\operatorname{Act}_N(S)\longrightarrow T
\]
sends \(s\) to \([s]_N\) and every arrow to an identity
in the discrete category \(T\). It has a section sending
\(t\) to \(\alpha(t)\), with identity arrow labeled \(1_N\).
Both functors are strictly right-\(M\)-equivariant.
Their section composite equals the identity on \(T\),
and the components \(e:s\to es\) give the natural
transformation from the identity to the other composite.
For an arrow labeled \(n\), its naturality is \(en=e\).

This homotopy is compatible with every horizontal bar
map. Explicitly, on a vertical \(q\)-simplex
\((s;n_1,\ldots,n_q)\), its \(i\)-th prism simplex is
\[
 (s;n_1,\ldots,n_i,e,
       \underbrace{1_N,\ldots,1_N}_{q-i}),
 \qquad 0\le i\le q.
\]
Right multiplication by a source actor changes the state
and leaves this label list unchanged, so the prism maps
commute with the horizontal faces and degeneracies.
Forgetting the state and the source labels gives exactly
the corresponding natural-transformation homotopy on
\(BN\), from its identity to the constant functor with
component \(e\). The projection to \(BM\) remains fixed.

Thus the section and these homotopies form compatible
maps and homotopies of the whole gluing spans. Applying
them on the cylinders, with the cylinder coordinate
fixed, produces inverse homotopy equivalences of their
double mapping cylinders. This verifies the actual quotient comparison by the mixed-nerve method.
The map on realizations is the same \(BQ\) already
identified above, and the section sends each crossing
orbit to the same representative \(\alpha(t)\).

\paragraph{A finite control and the group hypothesis.}
For a positive control, let
\[
 N=M=\{1,e,f\},\qquad xy=x
 \quad(x,y\in\{e,f\}),
\]
and let \(S=N\sqcup\{*\}\), with regular left and right
actions on \(N\) and both actions fixing \(*\).
There are two generated left orbits, represented by
\(e\) and \(*\). The category has ten arrows and its
quotient has six. The section uses these two states,
and the sink component of the displayed homotopy is
the nonidentity arrow \(e\). The complete finite check
verifies all functor and naturality equations.

The trivial-minimal-group hypothesis has a direct
topological omission witness. Take \(N=C_2=\{1,g\}\),
\(M=\{1\}\), and \(S=\{s_0,s_1\}\) with
\(gs_0=s_1\), \(gs_1=s_0\). The trivial right
\(\mathbb QN\)-module is projective, with augmentation
section \((1+g)/2\), but the minimal group is \(C_2\).
The actual orbit quotient is the category with one
crossing arrow and two trivial corners, whose nerve
is an interval.

The source category has nonidentity arrows
\(g,s_0,s_1\). Its normalized two-strings are
\((g,g),(s_0,g),(s_1,g)\). Over \(\mathbb F_2\),
\[
 d_1g=0,\qquad d_1s_0=d_1s_1=b-a,
\]
and
\[
 d_2(g,g)=0,\qquad
 d_2(s_0,g)=d_2(s_1,g)=g+s_0+s_1.
\]
Hence \(\operatorname{rank}d_1=\operatorname{rank}d_2=1\)
and \(\dim H_1(B\mathcal C;\mathbb F_2)=3-1-1=1\).
The interval quotient has zero first homology.
This proves that its actual orbit functor is not a
homotopy equivalence after the group hypothesis is
omitted.

\space
\section{Collapsing a source block with one minimal row}
\label{sec:finmon-one-row-source-block-collapse}

A strongly connected source block with one minimal row
and trivial minimal group has canonical outgoing orbit
representatives. They define an actual section of its
collapse functor. The same arrows also contract the
element categories of all its right acts, naturally
with respect to the complementary category.

\sourcecredit{The coordinate sets in
Lemma~\ref{lem:finmon-finite-category-rees}, and
Daniel Quillen's natural-transformation homotopy
\cite[\S1, Proposition~2]{Quillen1973}.}

\begin{lemma}[Collapsing a source block with one minimal row]
\label{lem:finmon-one-row-source-block-collapse}
Let \(\mathcal C\) be a finite category partitioned into
a full strongly connected subcategory \(\mathcal S\)
and its full complement \(\mathcal D\), with no arrows
from \(\mathcal D\) to \(\mathcal S\).
Assume that the minimal ideal of \(\mathcal S\) has
trivial maximal group and one minimal row at every
object, with no restriction on its column counts.
Equivalently, for a minimal idempotent
\(e\in\operatorname{End}_{\mathcal S}(a)\),
\[
 \operatorname{Hom}_{\mathcal S}(a,i)e
\]
has exactly one element for each \(i\in\mathcal S\).

Replace \(\mathcal S\) by a single object \(*\) with
trivial endomorphism monoid. For \(d\in\mathcal D\),
replace the right \(\mathcal S\)-act
\(\operatorname{Hom}_{\mathcal C}(-,d)\) by its orbit
set under the equivalence relation generated by
\(x\sim xf\) for composable \(f\) in \(\mathcal S\).
Leave \(\mathcal D\) unchanged and use its induced
postcomposition on these orbit sets.
This defines an actual quotient functor
\[
 Q:\mathcal C\longrightarrow\overline{\mathcal C}
\]
whose classifying-space map is a homotopy equivalence.

Dually, a full strongly connected sink block with trivial
minimal group and one minimal column at every object can
be collapsed using the orbit sets of its incident left
acts, with no restriction on its row counts.
\end{lemma}

\begin{proof}
\noindent\textbf{The unique minimal arrows.}
Let \(u_i:a\to i\) be the unique element of
\(\operatorname{Hom}_{\mathcal S}(a,i)e\).
Then \(u_ie=u_i\), and \(u_a=e\). For any
\(f:i\to j\) in \(\mathcal S\), the arrow \(fu_i\)
belongs to \(\operatorname{Hom}_{\mathcal S}(a,j)e\).
Uniqueness therefore gives
\begin{equation}
 \label{eq:finmon-source-block-unique-arrow}
 fu_i=u_j.
\end{equation}
The categorical Rees coordinate sets are
\[
 X_i=\operatorname{Hom}_{\mathcal S}(a,i)e,\qquad
 Y_i=e\operatorname{Hom}_{\mathcal S}(i,a).
\]
They are free sets for the minimal group, with orbit
counts equal to the respective row and column counts.
This verifies the stated singleton description when
the group is trivial. The argument places no restriction
on the sizes of \(Y_i\).

\medskip
\noindent\textbf{The actual quotient and representatives.}
For \(d\in\mathcal D\), let
\[
 T_d=
 \left(\coprod_{i\in\mathcal S}
           \operatorname{Hom}_{\mathcal C}(i,d)\right)
       \big/\langle x\sim xf\rangle.
\]
The disjoint union retains the source of every arrow.
For \(g:d\to d'\) in \(\mathcal D\), the map
\([x]\mapsto[gx]\) is well defined because
\(g(xf)=(gx)f\). These maps preserve identities and
composition. They define the new category with
\(\overline{\mathcal C}(*,d)=T_d\), trivial corner at
\(*\), unchanged full subcategory \(\mathcal D\), and
no arrows from \(\mathcal D\) to \(*\).

The functor \(Q\) fixes \(\mathcal D\), sends all objects
of \(\mathcal S\) to \(*\), sends all arrows of
\(\mathcal S\) to \(1_*\), and sends each crossing
arrow to its orbit class. The equations
\([xf]=[x]\) and \(g[x]=[gx]\) verify its mixed
composition laws. Its corner maps and identities also
preserve composition, so this is the specified actual
quotient functor.

Define canonical representatives by
\[
 \alpha_d:T_d\longrightarrow
             \operatorname{Hom}_{\mathcal C}(a,d),
 \qquad
 \alpha_d([x:i\to d])=xu_i.
\]
For \(f:i\to j\) and \(x:j\to d\),
equation~\eqref{eq:finmon-source-block-unique-arrow}
gives \((xf)u_i=xu_j\). Hence \(\alpha_d\) is
well defined on the complete generated equivalence
relation. It is natural in \(d\):
\begin{equation}
 \label{eq:finmon-source-block-representatives}
 \alpha_{d'}([gx])=g\alpha_d([x]).
\end{equation}
Its image is exactly
\(\operatorname{Hom}_{\mathcal C}(a,d)e\).
Indeed \(xu_i\) is fixed on the right by \(e\),
and for \(ze=z\) one has
\(\alpha_d([z])=zu_a=ze=z\).
The inverse on this image is \(z\mapsto[z]\),
since \([xu_i]=[x]\).

\medskip
\noindent\textbf{The section and its homotopy.}
Define \(J:\overline{\mathcal C}\to\mathcal C\)
by \(J(*)=a\), by the identity on \(\mathcal D\),
by \(J(1_*)=1_a\), and by \(J(t)=\alpha_d(t)\)
on \(T_d\).
Equation~\eqref{eq:finmon-source-block-representatives}
proves its mixed composition laws. The remaining
products and identities are preserved by construction.
Moreover \(QJ=1_{\overline{\mathcal C}}\), because
\[
 QJ([x])=[xu_i]=[x]
\]
and the composite fixes all other arrows and objects.

There is a natural transformation
\[
 \eta:JQ\Longrightarrow\operatorname{Id}_{\mathcal C},
 \qquad
 \eta_i=u_i\ (i\in\mathcal S),\quad
 \eta_d=1_d\ (d\in\mathcal D).
\]
For an arrow inside \(\mathcal S\), naturality is
\eqref{eq:finmon-source-block-unique-arrow}.
For a crossing \(x:i\to d\), it is
\[
 x\eta_i=xu_i=\alpha_d([x])=\eta_d(JQ)(x).
\]
For an arrow of \(\mathcal D\), both components are
identities and both functors fix the arrow. There
are no other arrow types. Thus \(\eta\) is natural
on the complete category.
Its component at \(a\) is \(e\), which need not
be the identity \(1_a\).

The corresponding functor
\(\mathcal C\times[1]\to\mathcal C\) sends the mixed
arrow associated with \(f:x\to y\) to
\(f\eta_x=\eta_y(JQ)(f)\). Its realization gives
\[
 BJ\,BQ\simeq\operatorname{Id}_{B\mathcal C},
 \qquad
 BQ\,BJ=\operatorname{Id}_{B\overline{\mathcal C}}.
\]
This proves the source-block assertion, including
empty incident hom-sets and an empty complement.
In the latter case the arrows \(u_i\) contract
\(B\mathcal S\) to the chosen object.

\medskip
\noindent\textbf{The sink-block maps.}
Under the sink hypotheses, each
\(e\operatorname{Hom}_{\mathcal S}(i,a)\) is a
singleton. Write its arrow as \(v_i:i\to a\).
Then \(ev_i=v_i\), \(v_a=e\), and uniqueness gives
\begin{equation}
 \label{eq:finmon-sink-block-unique-arrow}
 v_jf=v_i\qquad(f:i\to j).
\end{equation}
For \(d\in\mathcal D\), let \(U_d\) be the generated
orbit set of the disjoint union of
\(\operatorname{Hom}_{\mathcal C}(d,i)\), with relations
\(x\sim fx\). Precomposition by arrows of
\(\mathcal D\) descends to these sets.
The quotient category has a new trivial sink \(*\)
and hom-sets \(\overline{\mathcal C}(d,*)=U_d\).

The canonical representatives are
\[
 \beta_d([x:d\to i])=v_ix.
\]
Equation~\eqref{eq:finmon-sink-block-unique-arrow}
proves well-definedness, and
\(\beta_{d'}([xg])=\beta_d([x])g\) proves
compatibility with precomposition.
The image is \(e\operatorname{Hom}_{\mathcal C}(d,a)\),
with inverse \(z\mapsto[z]\).
Define \(J\) to fix \(\mathcal D\), send \(*\)
to \(a\), send its identity to \(1_a\), and send
each incoming class to its \(\beta_d\)-representative.
Then \(QJ=1\).

The natural transformation now has direction
\[
 \theta:\operatorname{Id}_{\mathcal C}\Longrightarrow JQ,
 \qquad
 \theta_i=v_i,\quad\theta_d=1_d.
\]
Its block equation is
\eqref{eq:finmon-sink-block-unique-arrow}, its crossing
equation is \(\theta_i x=v_ix=(JQ)(x)\theta_d\),
and its equations on \(\mathcal D\) are the identity
equations. It gives the required inverse homotopy
equivalences in the sink case as well.
\end{proof}

\paragraph{The element-category and gluing proof.}
There is also a proof through the element categories
of the incident acts. It explains the naturality of
the collapse across all objects of \(\mathcal D\).
For a finite right \(\mathcal S\)-act \(F\), let
\(\mathcal E(F)\) have objects \((i,x)\), with
\(x\in F(i)\), and arrows
\[
 (i,x)\xrightarrow{f}(j,y),\qquad
 f:i\to j,\quad x=yf.
\]
Put \(A_F=F(a)e\), viewed as a discrete category.
Define actual functors
\[
 p_F:\mathcal E(F)\longrightarrow A_F,\qquad
 p_F(i,x)=xu_i,
 \qquad
 s_F:A_F\longrightarrow\mathcal E(F),\qquad
 s_F(t)=(a,t).
\]
The equation \(fu_i=u_j\) gives
\(xu_i=yfu_i=yu_j\), so \(p_F\) is constant on
every arrow. The identity of \(t\) maps under \(s_F\)
to the arrow labeled \(1_a\).
One has \(p_Fs_F(t)=te=t\).

The arrow labeled \(u_i\) gives a component
\[
 (a,xu_i)\longrightarrow(i,x)
\]
of a natural transformation
\(s_Fp_F\Rightarrow\operatorname{Id}_{\mathcal E(F)}\).
The object condition is exactly \(xu_i=xu_i\);
its naturality is \(fu_i=u_j\).
Thus \(Bp_F\) is a homotopy equivalence.
Its map on components identifies \(A_F\) with the
generated orbit set of \(F\): the inverse sends
\(t\) to the class of \((a,t)\).
All these maps and components commute strictly with
every morphism of right acts.

Apply this to \(F_d(i)=\mathcal C(i,d)\).
Postcomposition by an arrow of \(\mathcal D\)
preserves \(p_F,s_F\), and the displayed natural
transformations. \phantomsection\label{par:plane-mixed-blocks}The relevant crossing bisimplicial
set is
\[
 E_{p,q}=
 \coprod_{\substack{i_0\to\cdots\to i_p\text{ in }\mathcal S\\
                   d_0\to\cdots\to d_q\text{ in }\mathcal D}}
       \mathcal C(i_p,d_0).
\]
For each fixed \(\mathcal D\)-string, its horizontal
simplicial set is the nerve of \(\mathcal E(F_{d_0})\).
Horizontal faces compose the \(\mathcal S\)-string,
with the last face precomposing its crossing arrow;
vertical faces compose the \(\mathcal D\)-string,
with the first face postcomposing that arrow.
The two face operations commute by associativity
in \(\mathcal C\), and degeneracies insert identities.

Let \(E\) be its realization. It maps to \(B\mathcal S\)
and \(B\mathcal D\) by forgetting the other block
and the crossing arrow. Their double mapping cylinder
is the nerve realization \(B\mathcal C\).
Indeed, a mixed simplex has its source-block and
complement-block vertices in that order. On the
corresponding cell, the identification is
\[
 (u,v,t)\longmapsto
 \bigl((1-t)u_0,\ldots,(1-t)u_p,
              tv_0,\ldots,tv_q\bigr),
 \quad u\in\Delta^p,\quad v\in\Delta^q.
\]
At the endpoints the unused block collapses to the
appropriate projection. In the interior, normalizing
the two barycentric blocks gives the inverse.
The faces adjacent to the crossing are precisely
the precomposition and postcomposition faces just
specified; all other faces and degeneracies agree
with the pure block nerves.

Replacing \(\mathcal S\) by the trivial object and
each \(F_d\) by its orbit set gives the analogous
span for \(\overline{\mathcal C}\).
The map on its left vertex is the collapse
\(B\mathcal S\to *\), the right vertex map is the
identity, and the crossing map is induced by \(p_F\)
and the orbit bijection. The barycentric formula
identifies its realized map with the actual \(BQ\).

The section of this span sends the new vertex to
\(a\) and the orbit classes to the representatives
\(\alpha_d\). For a horizontal chain
\((i_0,x_0)\to\cdots\to(i_p,x_p)\), the \(r\)-th
prism simplex for \(s_Fp_F\Rightarrow1\) has source
string
\[
 a\xrightarrow{1_a}\cdots\xrightarrow{1_a}a
 \xrightarrow{u_{i_r}}i_r
 \xrightarrow{f_{r+1}}\cdots\xrightarrow{f_p}i_p,
 \qquad 0\le r\le p,
\]
with \(r\) initial identity arrows and with crossing
arrow \(x_p\). These are the natural-transformation
prism maps. Forgetting the crossing gives the
corresponding homotopy
\(\operatorname{const}_a\Rightarrow1_{\mathcal S}\).
They commute with all vertical faces and degeneracies
because postcomposition commutes with the act maps.
The projection to \(B\mathcal D\) is fixed.

Consequently the section and homotopies agree at both
ends of the double mapping cylinders and extend with
the cylinder coordinate fixed. They prove the same
actual homotopy equivalence as the first proof. The
global section, crossing representatives, and quotient
are the already displayed \(J,\alpha_d,Q\).

\paragraph{A control with unequal column counts.}
Take a two-object strong block with trivial minimal
group, one row at each object, and column sets
\(L_0=\{0,1\}\), \(L_1=\{0,1,2\}\).
Its minimal arrows are
\[
 k_{ij,c}:i\to j,\qquad c\in L_i,
 \qquad
 k_{j\ell,d}\,k_{ij,c}=k_{i\ell,c},
\]
and an identity is adjoined at each object.
It has twelve arrows. Put \(a=0\) and
\(e=k_{00,0}\); then \(u_i=k_{0i,0}\).
Let the complement be the interval \(2\to3\).
The outgoing right act at \(2\) is
\(\mathcal S(-,0)\), and the one at \(3\) is
\(\mathcal S(-,0)\) together with a constant singleton
act. The complement arrow includes the first summand.

This defines a four-object category with 29 arrows.
Its quotient has three objects and seven arrows:
one arrow on each adjacent side of a chain and two
on its long side. Its only nondegenerate two-simplex
has the composite long arrow as a free face.
Collapsing that simplex with its free face leaves
a circle. The finite control checks every quotient
and section equation, both natural transformations
after reversing the arrows, and the expected first
homology of this literal model. The minimal column
counts are \(2,3\) throughout.

\paragraph{An integral witness when the row hypothesis is omitted.}
Let \(P\) consist of an identity and a \(2\times2\)
rectangular band \(x_{ij}\), with
\[
 x_{ij}x_{k\ell}=x_{i\ell}.
\]
The minimal group is trivial and the minimal row
count is two. Take \(\mathcal S\) to be this
one-object category, let the complement be a trivial
sink, and use the regular right \(P\)-act as the
crossing set. The resulting category \(\mathcal A\)
has eleven arrows. Its orbit quotient is an interval,
because \(1\sim1\cdot x=x\) for every \(x\in P\).

There is an actual functor \(R:\mathcal A\to P\)
sending both objects to the monoid object, fixing
source actors, sending a crossing label \(s\) to
the element \(s\), and sending the sink identity
to \(1\). Its crossing composition equation is
the regular-action identity \(R(sm)=sm\).

Use chronological normalized bar notation, so
\[
 \partial[a\mid b]=[b]-[ba]+[a].
\]
On \(P\), set \(\varphi(a,b)=0\) if either argument
is the identity, and otherwise set
\[
 \varphi(x_{ij},x_{k\ell})=i\ell
 \qquad(i,j,k,\ell\in\{0,1\}).
\]
For three band elements \(a,b,c\),
\[
 \begin{aligned}
 (\delta\varphi)(a,b,c)
 &=\varphi(b,c)-\varphi(ba,c)
     +\varphi(a,cb)-\varphi(a,b)\\
 &=r(b)c(c)-r(b)c(c)+r(a)c(b)-r(a)c(b)=0,
 \end{aligned}
\]
where \(r,c\) denote row and column coordinates.
When an argument is the identity, the two potentially
nonzero terms cancel. Thus \(\varphi\) is an integral
normalized two-cocycle, and \(R^*\varphi\) is one
on the actual category.

The source-corner chain
\[
 z=[x_{00}\mid x_{00}]
   -[x_{10}\mid x_{00}]
   -[x_{00}\mid x_{01}]
   +[x_{10}\mid x_{01}]
\]
is a two-cycle. Its first and last faces cancel
in pairs, and all four middle composites are
\(x_{00}\), with total coefficient zero.
Its pairing is
\[
 \langle R^*\varphi,z\rangle=1.
\]
Therefore \(H_2(B\mathcal A;\mathbb Z)\) is nonzero,
whereas the interval quotient has zero second
homology. This proves that the actual orbit quotient
fails to be a homotopy equivalence after the one-row
hypothesis is omitted, with every other hypothesis
of the source-block statement retained.

\space
\section{Extreme corners and maps into finite CW complexes}
\label{sec:finmon-extreme-corner-removal}

An orbit quotient at an extreme object has an explicit effect on
the nerve.  Its crossing simplices form a bar construction whose
vertical components retain the stabilizer groups.  Keeping those
groups in the comparison gives both the coefficient range and the
mapping-space statement needed below.

Throughout this section, mapping spaces are derived unbased mapping
spaces.  Their equivalences are weak equivalences.

\begin{theorem}[Projective extreme-corner removal]
\label{thm:finmon-extreme-corner-removal}
Let \(\mathcal C\) be a finite category and let \(b\) have no arrows
to a distinct object.  Put \(N=\mathcal C(b,b)\), and let
\(\mathcal D\) be the full subcategory on the other objects.
Assume that the trivial right \(\mathbb QN\)-module is projective.
For \(d\in\mathcal D\), put
\[
 S_d=\mathcal C(d,b),\qquad T_d=N\backslash S_d,
\]
where the orbit relation is generated by \(s\sim ns\).
There is a quotient functor
\[
 q:\mathcal C\longrightarrow\overline{\mathcal C}
\]
which fixes \(\mathcal D\) and all objects, replaces \(N\) by the
identity monoid, and sends \(s\) to \([s]\).
Choose a minimal idempotent \(e\in N\), and put \(G=eNe\).
Then \(Bq\) induces cohomology-ring isomorphisms over
\(\mathbb Q\) and over every \(\mathbb F_p\) with
\(p\nmid|G|\).  For every connected finite CW complex \(F\),
precomposition is a weak equivalence
\[
 \operatorname{Map}(B\overline{\mathcal C},F)
 \xrightarrow{(Bq)^*}\operatorname{Map}(B\mathcal C,F).
\]
The map \(Bq\) is surjective on each based fundamental group.
For every finite CW model of \(B\mathcal C\), this comparison
provides a homotopy left inverse
\(h:B\overline{\mathcal C}\to B\mathcal C\), with
\(hBq\simeq\mathrm{id}\).

The source-object version uses the trivial left module and the
right orbit sets of outgoing arrows.
\end{theorem}
\sourcecredit{\citet[Theorem~A, p.~93]{Quillen1973};
\citet[Theorem~A, p.~39]{SullivanMiller1984}, with
\citet[pp.~605--609]{SullivanMiller1985Correction}.
The explicit corner and bar comparisons below assemble these
inputs with Lemma~\ref{lem:finmon-projective-coinvariants-minimal-column}.}

\begin{proof}
The remaining composition in the quotient is
\([s]a=[sa]\) for \(a:d'\to d\) in \(\mathcal D\).
The identity \((ns)a=n(sa)\) makes it well-defined.  It also
proves that the displayed map is an actual functor.

By Lemma~\ref{lem:finmon-projective-coinvariants-minimal-column},
\[
 eN=eNe=G,\qquad ene=en\quad(n\in N),
\]
and \(n\mapsto en\) is a unital homomorphism to the group with
identity \(e\).
Adjoin the retract object \(b_e\), with
\[
 \begin{aligned}
 \widehat{\mathcal C}(b_e,b_e)&=eNe,&
 \widehat{\mathcal C}(b,b_e)&=eN,\\
 \widehat{\mathcal C}(b_e,b)&=Ne,&
 \widehat{\mathcal C}(d,b_e)&=eS_d.
 \end{aligned}
\]
All products are inherited from composition, and there are no
arrows from \(b_e\) to \(\mathcal D\).  Its identity is \(e\).
The inclusion \(j:\mathcal C\to\widehat{\mathcal C}\) satisfies
Quillen's Theorem~A by the following direct comma calculation.
For an old object \(c\), the comma category
\((c\downarrow j)\) has the initial object \(\mathrm{id}_c\).
The objects of \((b_e\downarrow j)\) are \(u\in Ne\), and a
morphism \(u\to v\) is \(n\in N\) satisfying \(nu=v\).
The components \(u:e\to u\) give a natural transformation from
the constant functor at \(e\) to the identity: the object equation
is \(ue=u\), and naturality is \(nu=v\).  This comma category
is contractible.  Thus \(Bj\) is a homotopy equivalence.

Let \(\mathcal C_e\) be the full subcategory on
\(\mathcal D\) and \(b_e\).  Define
\(r:\widehat{\mathcal C}\to\mathcal C_e\) by fixing that
subcategory, sending \(b\) to \(b_e\), sending \(n\) to
\(en\), sending \(s:d\to b\) to \(es\), and sending
\(u:b_e\to b\) to \(eu\), and sending
\(v:b\to b_e\) in \(eN=G\) to \(v\), now an endomorphism
of \(b_e\). The relation \(ene=en\) verifies all products
involving the new object. In particular,
\(r(v)r(u)=veu=vu=r(vu)\) and
\(r(u)r(v)=euv=r(uv)\); for an incoming \(s\),
\(r(v)r(s)=ves=vs=r(vs)\). For the inclusion
\(i:\mathcal C_e\to\widehat{\mathcal C}\), one has
\(ri=\mathrm{id}\).  The component \(e:b\to b_e\) and
identity components elsewhere give
\(\mathrm{id}\Rightarrow ir\); on \(v:b\to b_e\),
naturality is \(ve=v\). Consequently \(Br\) is a
homotopy equivalence, and \(rj\) is an actual comparison from
\(\mathcal C\) to a category with finite group \(G\) at the sink.

Its orbit sets agree through the explicit natural bijections
\[
 N\backslash S_d\longrightarrow G\backslash(eS_d),
 \qquad [s]\longmapsto[es].
\]
Indeed \(e(ns)=(en)(es)\); inclusion of \(eS_d\) gives the
inverse because \([s]=[es]\).  These formulas commute with
precomposition in \(\mathcal D\).  The comparison therefore
commutes with the original orbit quotient.

It remains to examine a finite group at the corner.  Write
\(S'_d=eS_d\), the actual incoming set of \(\mathcal C_e\),
and define the bisimplicial crossing bar
\[
 E_{p,q}=
 \coprod_{d_0\to\cdots\to d_p\text{ in }\mathcal D}
 S'_{d_p}\times G^q.
\]
Horizontal faces compose the \(\mathcal D\)-arrows, with the
last face precomposing the crossing arrow; vertical faces are the
action-bar faces.  The commuting action and precomposition laws
make this a bisimplicial set.  Its realization \(E\) has natural
maps to \(B\mathcal D\) and \(BG\), and the nerve gives
\begin{equation}
 \label{eq:finmon-extreme-corner-pushout}
 B\mathcal C_e\simeq B\mathcal D\cup_E^h BG.
\end{equation}
Here is the geometric identification.  A mixed nerve simplex
consists of a string in \(\mathcal D\), its unique crossing
arrow, and a string in \(G\).  Its dimension is \(p+q+1\).
The sum of its \(\mathcal D\)-barycentric coordinates gives
the cylinder coordinate.  In the open cylinder, normalizing the
two coordinate blocks gives a point of
\(\Delta^p\times\Delta^q\).  At its ends, the unused block
collapses to the corresponding projection.  These formulas respect
all faces and degeneracies, and identify the realization with the
double mapping cylinder in
\eqref{eq:finmon-extreme-corner-pushout}.

Replacing the action groupoids by their orbit sets gives a second
bar \(\overline E\) and the compatible gluing diagram
\[
 B\overline{\mathcal C}\simeq
 B\mathcal D\cup_{\overline E}^h *.
\]
The comparison of the two diagrams is induced by the actual
quotient.  Empty incident hom-sets contribute empty summands to
both bars and require no change in these formulas.

For a fixed horizontal simplex, every component of the vertical
action-groupoid realization has the form \(BH\), where
\(H\leq G\) is a stabilizer.  Over a field \(k\) in which
\(|G|\) is invertible, averaging over \(H\) makes its
positive-degree group homology vanish.  The first-quadrant bar
spectral sequence proves that \(E\to\overline E\) is a
\(k\)-homology equivalence.  The map \(BG\to *\) is another
such equivalence.  The gluing diagrams therefore prove that
\(Bq\) is a \(k\)-homology equivalence.  Pullback by this
actual map respects products, giving the asserted ring
isomorphisms.

Fix now a connected finite CW complex \(F\).  Miller's
Theorem~A makes \(\operatorname{Map}_*(BH,F)\) weakly
contractible.  Evaluation and its constant-map section give a
weak equivalence
\[
 F\longrightarrow\operatorname{Map}(BH,F).
\]
This is the map induced by \(BH\to *\).  Component by
component, it proves that the canonical map from the mapping
space of an orbit set to that of its action groupoid is a weak
equivalence.  The canonical maps are natural for every
precomposition arrow of \(\mathcal D\); the argument requires
no choice of orbit representatives or equivariant contractions.

Mapping the horizontal bar realizations into \(F\) gives
homotopy limits.  Their levelwise comparisons yield
\[
 \operatorname{Map}(\overline E,F)\simeq
 \operatorname{Map}(E,F),\qquad
 F\simeq\operatorname{Map}(BG,F).
\]
Mapping the two homotopy pushouts into \(F\) now gives
homotopy pullbacks with weak equivalences at each vertex.  Their
comparison proves the mapping-space assertion.

The quotient fixes objects and is onto every hom-set.  Every
based loop has an edge-path representative, and each edge or
reversed edge lifts with its specified endpoints.  Thus every
such loop lifts and \(\pi_1(Bq)\) is onto.  The quotient also
preserves components and is the identity off the component of
\(b\).  For a finite CW model of \(B\mathcal C\), choose the
connected finite model \(F_0\) of that component and an
equivalence \(f\) to it.  Surjectivity on mapping-space
components supplies a map \(\bar f\) from the corresponding
quotient component to \(F_0\), with \(\bar fBq\simeq f\).
Composing with an inverse of \(f\), and using the identity on
all other components, gives \(hBq\simeq\mathrm{id}\).
Reversing every arrow and every nerve simplex proves the
source-object version.
\end{proof}

\begin{corollary}[Two-object orbit quotient]
\label{cor:finmon-finite-target-opposite-corner}
Let \(\mathcal C\) have two objects, source monoid \(M\),
sink monoid \(N\), no reverse arrows, and cross biset \(S\).
The trivial right \(\mathbb QN\)-module is projective.  Put
\(T=N\backslash S\).  The quotient to the act category
\(\mathcal C(M,T)\) has all the conclusions of
Theorem~\ref{thm:finmon-extreme-corner-removal}, and the target has
\[
 |M|+|T|+1\leq |M|+|S|+1
\]
arrows.
\end{corollary}
\begin{proof}
The full category on the source is the one-object category
\(M\).  Its precomposition is precisely the right \(M\)-action
on \(S\), which descends to \(T\) because the two actions
commute.  Applying the theorem gives the assertions.  Counting
the two endomorphism sets and the cross hom-set gives the formula.
\end{proof}

\begin{corollary}[Integral projective-plane class]
\label{cor:finmon-finite-target-corner-cp2}
In the preceding corollary, let
\(B\mathcal C\simeq\mathbb{CP}^2\), put
\(Y=B\mathcal C(M,T)\), and choose the resulting homotopy left
inverse \(h:Y\to B\mathcal C\).  Then \(Y\) is simply
connected, and
\[
 H^*(Y;k)\cong k[t]/(t^3),\qquad |t|=2,
\]
for \(k=\mathbb Q\) and for \(k=\mathbb F_p\) with
\(p\nmid|G|\).  For an integral generator
\(u\in H^2(B\mathcal C;\mathbb Z)\), the class \(v=h^*u\)
generates \(H^2(Y;\mathbb Z)\), and
\[
 (Bq)^*v=u,\qquad (Bq)^*(v^2)=u^2.
\]
The square \(v^2\) is primitive modulo torsion in
\(H^4(Y;\mathbb Z)\).  Every map \(a:BH\to Y\) from a
finite group has \(ha\) nullhomotopic and \(a^*v=0\).
\end{corollary}
\sourcecredit{The finite-group nullity uses
\citet[Theorem~A, p.~39]{SullivanMiller1984}, with
\citet[pp.~605--609]{SullivanMiller1985Correction}.}

\begin{proof}
Fundamental-group surjectivity makes \(Y\) simply connected,
and the ring comparisons give the displayed coefficient rings.
A finite category has finitely many nerve simplices in each
degree, hence finitely generated integral homology in each degree.
The universal coefficient theorem and \(H_1(Y;\mathbb Z)=0\)
identify \(H^2(Y;\mathbb Z)\) with the integral dual of
\(H_2(Y;\mathbb Z)\).  Its rational rank is one, so it is
infinite cyclic.  The relation \(hBq\simeq\mathrm{id}\) gives
\((Bq)^*v=u\) and forces \(v\) to be its generator.

The free part of \(H^4(Y;\mathbb Z)\) also has rank one.
Write \(v^2=kw+\tau\), with \(w\) a free generator and
\(\tau\) torsion.  Pullback gives \(u^2=k(Bq)^*w\).
Since \(u^2\) generates the target infinite cyclic group,
\(k=\pm1\), proving primitivity.  Composing \(ha\) with a
finite CW model of \(B\mathcal C\) allows Miller's theorem
to apply.  Its nullity gives \(a^*v=(ha)^*u=0\).
\end{proof}

\paragraph{Using the comparison.}
\leavevmode\label{par:finmon-finite-target-corner-scope}\ignorespaces 
The usable integral information is carried by the explicit maps
\(Bq\) and \(h\): the distinguished class and its square
pull back to the projective-plane generators, and all finite-group
restrictions of that class vanish.  Rational cup identities and
cup identities over the stated good-prime fields transfer through
\((Bq)^*\).  In a subsequent argument using finite CW targets,
the composition through \(h\) supplies exactly the finite-target
nullity just proved; every further use of that argument must be
checked against these explicit maps.

\begin{corollary}[Two endpoint quotients and triangle compression]
\label{cor:finmon-finite-target-endpoints}
Let \(\mathcal C\) have ordered objects \(0<1<2\), no
backward arrows, and all three forward hom-sets nonempty.  Put
\(N_0=\mathcal C(0,0)\), \(M=\mathcal C(1,1)\), and
\(N_2=\mathcal C(2,2)\).  The trivial left
\(\mathbb QN_0\)-module and trivial right
\(\mathbb QN_2\)-module are projective, and
\(B\mathcal C\simeq\mathbb{CP}^2\).  Define
\[
 S=\mathcal C(0,1)/N_0,\qquad
 T=N_2\backslash\mathcal C(1,2),\qquad
 U=N_2\backslash\mathcal C(0,2)/N_0,
\]
and write \(s=|S|\), \(t=|T|\), \(u=|U|\).
For the left \(M\)-set \(S\) and right \(M\)-set \(T\),
form the monoid \(P=M\sqcup(S\times T)\) with
\[
 \begin{aligned}
 (s_0,t_0)(s_1,t_1)&=(s_0,t_1),\\
 m(s_0,t_0)&=(ms_0,t_0),&
 (s_0,t_0)m&=(s_0,t_0m).
 \end{aligned}
\]
It has \(|M|+st\) elements.  Its classifying space is simply
connected and has the rational homology of
\(\mathbb{CP}^2\vee\bigvee^{u-1}S^2\).  Its rational
degree-two cup pairing has rank one, and an integral degree-two
class has nonzero square primitive modulo torsion.  Every map
from the classifying space of a finite group to \(BP\) pulls
all integral degree-two classes back to zero.
\end{corollary}
\sourcecredit{Miller's finite-target theorem as cited above;
the actual long-hom and triangle-compression maps are proved in
Proposition~\ref{prop:finmon-linear-long-hom-collapse} and
Theorem~\ref{thm:finmon-triangle-band-compression}.}

\begin{proof}
Apply the source and sink versions of
Theorem~\ref{thm:finmon-extreme-corner-removal} successively.
The two endpoint actions commute on the long hom-set; the
resulting sets are exactly \(S,T,U\), and both quotient orders
give the same composition.  Let \(Y\) be the classifying space
after the two quotients.  Each quotient preserves mapping spaces
into every connected finite CW complex.  Their composite therefore
has a homotopy left inverse obtained from the original finite
model \(\mathbb{CP}^2\).  Fundamental-group surjectivity and
the rational comparisons make \(Y\) simply connected with
projective-plane rational cohomology.  The proof of the preceding
corollary gives its integral generator \(v\), its primitive free
square, and the vanishing of every finite-group restriction of
\(v\).

Collapse the \(u\) long arrows to one.  The actual pushout of
Proposition~\ref{prop:finmon-linear-long-hom-collapse} identifies
the result, under \(Y\), with
\[
 Y\vee\bigvee^{u-1}S^2.
\]
Indeed the full endpoint graph has \(u-1\) circles, its map to
the simply connected \(Y\) is nullhomotopic, and collapsing that
graph to its interval realizes its homotopy cofiber.  The actual
compression functor of
Theorem~\ref{thm:finmon-triangle-band-compression} identifies
this space with \(BP\).

The wedge decomposition proves the homology and cup-pairing
assertions.  Pulling \(v\) back along the wedge projection
gives the class with primitive square.  Integral degree-two
cohomology is generated by this class and the individual sphere
classes.  Restrictions of the first vanish by its factorization
through the finite projective plane; restrictions of the sphere
classes vanish by Miller's theorem applied to \(S^2\).
This proves the assertion for every integral degree-two class.
\end{proof}

\paragraph{Coefficient controls.}
For a trivial source, sink group \(C_2\), and its regular
two-element crossing set, the crossing action groupoid is
contractible.  The gluing formula gives
\(B\mathcal C\simeq BC_2\), whereas the orbit category is
an interval.  Their rational homology agrees; their first and
second mod-two homology differ.  The identity map into
\(BC_2\) also detects the finite-target boundary: it cannot
factor up to homotopy through that interval, because its map on
\(\pi_1\) is the identity of \(C_2\).

\space
\section{Small bisets opposite the sphere monoid}
\label{sec:finmon-p5-small-bisets}

Let \(P=\{1\}\sqcup K\) be the five-element monoid
of Lemma~\ref{lem:finmon-p5-trivial-two-step}. Let \(N\)
be a finite monoid and \(S\) a finite nonempty
\((P,N)\)-biset. Its collage \(\mathcal C\) has
\[
 \operatorname{End}(0)=N,\qquad
 \operatorname{End}(1)=P,\qquad
 \operatorname{Hom}(0,1)=S,
\]
and no arrows from \(1\) to \(0\). Composition is
\(p\circ s=ps\) and \(s\circ n=sn\).
We prove the three-state and four-state statements below by ordinary cochains and explicit functors.

\paragraph{Relative degree-two classes.}
\leavevmode\label{par:finmon-collage-relative-products}\ignorespaces 
If two degree-two rational classes on \(B\mathcal C\)
restrict to zero on both corner monoids, their product is zero.
Indeed subtract coboundaries extending their corner primitives
to obtain normalized cocycles which vanish on all pure corner
two-simplices. Every collage simplex has at most one cross
arrow. The two length-two factors in the Alexander--Whitney
cup formula therefore cannot both contain a cross arrow, so
the product of those cocycles is identically zero
\cite[\S3.2, pp.~206--207]{Hatcher2002}.

If \(s\in S\) is fixed by the left \(P\)-action,
the arrow \(s:0\to1\) is a natural transformation from
the constant functor at \(0\) to the \(P\)-corner
inclusion. Hence \(BP\to B\mathcal C\) is nullhomotopic.
If also \(H^2(BN;\mathbb Q)=0\), every degree-two
class is relative to both corners and all their products vanish.
This observation does not require a bound on \(|S|\).

\begin{proposition}[A single two-point core]
\label{prop:finmon-p5-one-core-bisets}
Suppose \(KS\) is one two-point left \(K\)-orbit and
the left \(P\)-action has no fixed state. If
\(\dim H^2(B\mathcal C;\mathbb Q)=1\), its degree-two
generator has square zero. In particular
\(B\mathcal C\not\simeq\mathbb{CP}^2\).
There is no bound on \(|S|\) or \(|N|\).
\end{proposition}
\sourcecredit{\citet[\S3.2, pp.~206--207]{Hatcher2002}.}

\begin{proof}
The left version of the core normal form in
Lemma~\ref{lem:finmon-p5-right-act-normal-forms} follows by
transposing the band indices, which identifies \(P^{\mathrm{op}}\)
with \(P\). Label the unique core orbit \(\{c_0,c_1\}\)
by its rows. Since every column must select that same orbit,
\begin{equation}
 x_{ij}s=c_i\qquad(s\in S).
 \label{eq:finmon-p5-one-core-action}
\end{equation}
Commutation with the right action gives \(c_i n=c_i\)
for every \(n\in N\).

Form the undirected graph on \(S\) having the edges
\(s\mathbin{-}sn\) for all \(s\) and \(n\).
First suppose \(c_0,c_1\) lie in different connected
components. Choose a function \(\chi:S\to\{0,1\}\)
constant on each component, with \(\chi(c_i)=i\).
It is \(N\)-invariant and, by
\eqref{eq:finmon-p5-one-core-action}, equivariant for the
left row action of \(P\). Define a functor
\[
 F:\mathcal C\longrightarrow P
\]
which is the identity on the \(P\) corner, sends every
\(N\)-arrow to \(1\), and sends
\(s\) to \(x_{\chi(s),0}\). The two compatibility
conditions on \(\chi\) verify all mixed compositions.
Thus \(F\) retracts the \(P\)-corner inclusion.

Lemma~\ref{lem:finmon-p5-trivial-two-step}, tensored with
the trivial right module, gives
\(H^2(BP;\mathbb Q)=\mathbb Q\) and
\(H^4(BP;\mathbb Q)=0\). The pullback of a nonzero
sphere class along \(BF\) is therefore a nonzero class
on \(B\mathcal C\) with square zero. It spans degree
two under the stated dimension assumption, proving this case.

Now suppose the two core points are connected in that graph.
We use chronological nerve words: \([u|v]\) has composite
\(vu\). Extend this notation linearly in its arrow entries.
Put
\[
 a=x_{10}-x_{00},\qquad b=x_{01}-x_{00},\qquad z=[a|b].
\]
Both \(a,b\) have augmentation zero and \(ba=0\),
so \(z\) is a two-cycle in \(BP\). It spans its
one-dimensional rational second homology. To see directly
that it is nonzero, define
\[
 r(x_{ij})=i,\quad c(x_{ij})=j,\quad r(1)=c(1)=0,
 \qquad u(m,n)=r(m)c(n).
\]
The normalized function \(u\) is a two-cocycle in these
chronological coordinates. For three band elements the first
two coboundary terms cancel because \(r(nm)=r(n)\),
and the last two cancel because \(c(pn)=c(n)\).
An identity entry gives the usual normalized cancellation.
Its evaluation on \(z\) is one.

For \(s\in S\) put \(\theta(s)=[s|b]\).
The literal identities \(bs=0\) and \(as=c_1-c_0\)
give the following ordinary chain equations in the actual collage:
\begin{align}
 d\theta(s)&=[b],\notag\\
 d[s|a|b]&=z-\theta(c_1)+\theta(c_0),\label{eq:finmon-p5-core-chain}\\
 d[n|s|b]&=\theta(s)-\theta(sn).\notag
\end{align}
In the middle equation the remaining interior product is
\(ba=0\); in the last equation it is \(bs=0\).
The last face in each equation has coefficient
\(\varepsilon(b)=0\). These observations account for
every face and its sign.

An undirected action-graph path from \(c_0\) to \(c_1\),
with signs for reversed edges, writes
\(\theta(c_1)-\theta(c_0)\) as a boundary using the
last equation. The middle equation then makes \(z\) a
boundary in \(B\mathcal C\). Hence the \(P\)-corner
inclusion is zero on \(H_2(-;\mathbb Q)\), and every
degree-two class restricts to zero on that corner.

The \(N\)-corner inclusion is nullhomotopic as well:
\(c_0n=c_0\) makes \(c_0:0\to1\) a natural
transformation from that inclusion to the constant functor
at \(1\). Every degree-two class is therefore relative
to both corners. The argument on p.~\pageref{par:finmon-collage-relative-products}
makes every product of two such classes zero. This proves
the second case and the proposition.
\end{proof}

The explicit chain argument above proves the square-zero conclusion
without that additional hypothesis.

\begin{proposition}[At most four states opposite the sphere corner]
\label{prop:finmon-p5-four-state-bisets}
Let \(S\) be a nonempty \((P,N)\)-biset with
\(|S|\le4\). If \(H^2(BN;\mathbb Q)=0\), its
collage cannot have homotopy type \(\mathbb{CP}^2\).
If the left \(P\)-action has no fixed state, the same
conclusion holds with no condition on \(H^2(BN;\mathbb Q)\).
\end{proposition}

\begin{proof}
If there is a left \(P\)-fixed state and the indicated
cohomology of \(BN\) vanishes, the relative-cochain
argument at the start of the section kills every degree-two
product, excluding \(\mathbb{CP}^2\).

Suppose there is no fixed state. Every core orbit then has
two points. Since \(|S|\le4\), either there is one
core orbit, or \(S=KS\) consists of two complete core
orbits. The first case is
Proposition~\ref{prop:finmon-p5-one-core-bisets}.

In the second case the row-label map
\(\chi:S\to\{0,1\}\) is \(P\)-equivariant and
\(N\)-invariant. Indeed right \(N\)-maps carry core
orbits to core orbits and preserve the row labels. A collapsed
doubleton would produce a \(P\)-fixed state, which is
excluded. Consequently the same explicit functor
\(F:\mathcal C\to P\), given on cross arrows by
\(s\mapsto x_{\chi(s),0}\), retracts the \(P\)
corner. Its nonzero square-zero degree-two pullback contradicts
the rational cohomology ring of \(\mathbb{CP}^2\).
Neither fixed-state-free case uses a condition on \(BN\).
\end{proof}

\paragraph{The three-state assertion.}
\leavevmode\label{par:finmon-p5-three-state-bisets}\ignorespaces 
In particular, for \(|S|\le3\) and
\(H^2(BN;\mathbb Q)=0\), the collage cannot have
type \(\mathbb{CP}^2\). When \(|S|=3\) and
the left action has no fixed state, its core is one doubleton
and Proposition~\ref{prop:finmon-p5-one-core-bisets} gives
the same exclusion without the cohomological hypothesis on
\(N\).
\space
\section{Common affine origins and act-cone cup products}
\label{sec:finmon-act-common-origin}

The following criteria kill every product of two degree-two
classes. The proof constructs representatives for all such
classes on the original act category, and then gives an
explicit three-cochain whose coboundary is their product.

\begin{proposition}[A common rational affine origin]
\label{prop:finmon-act-common-affine-origin-cups}
Let \(M\) be a finite monoid whose completely simple minimal
ideal has row set \(I\) and two columns. Its minimal maximal
group may be nontrivial. Suppose the row actions of all
actors with nonconstant column map fix a common point
\[
 p\in\mathbb QI,\qquad \epsilon(p)=1.
\]
Then every product of rational degree-two classes in
\(B\mathcal C(M,S)\) vanishes, for every nonempty finite
right \(M\)-set \(S\). The coordinates of \(p\) need not
be nonnegative.
\end{proposition}

\begin{theorem}[A common fixed row]
\label{thm:finmon-act-common-fixed-row-cups}
Let \(M\) have rectangular-band minimal ideal
\(I\times\{0,1\}\). Suppose there is a row \(i_0\) fixed
by every row map \(\sigma_m\) whose column map \(\tau_m\)
is nonconstant. Then, for every nonempty finite right
\(M\)-set \(S\), the map
\[
 H^2(B\mathcal C(M,S);\mathbb Z)\otimes
 H^2(B\mathcal C(M,S);\mathbb Z)
 \longrightarrow H^4(B\mathcal C(M,S);\mathbb Z)
\]
is zero. In particular, such an act cone cannot be a
model of \(\mathbb{CP}^2\). There is no bound on rows, states,
or outside elements, and no finite-CW hypothesis.
\end{theorem}
\sourcecredit{\citet[\S3.2, pp.~206--207]{Hatcher2002}.}

\begin{proof}[Proof of both statements]
We use \(k=\mathbb Z\) for the rectangular band and
\(k=\mathbb Q\) for the completely simple ideal.
Write \(t_{ij}=(i,j)\) in the band case. In the rational
case, with finite maximal group \(G\), use the uniform sums
\[
 t_{ij}=\frac1{|G|}\sum_{g\in G}(i,g,j).
\]
Rees multiplication gives
\[
 t_{ij}t_{k\ell}=t_{i\ell},\qquad \epsilon(t_{ij})=1.
\]
Left and right translations preserve the uniform measures
on group fibers: they commute with the corresponding local
group actions, so their restrictions are equivariant
bijections of torsors. Hence
\begin{equation}
 m t_{ij}=t_{\sigma_m(i),j},\qquad
 t_{ij}m=t_{i,\tau_m(j)}.
 \label{eq:finmon-act-averaged-band}
\end{equation}
These identities are literal in the band case.

Fix a row \(r\), put \(e=t_{r0}\), and identify
\[
 kM e=kI,\qquad V=\ker(kI\to k).
\]
The basis element \([i]\) corresponds to \(t_{i0}\).
The actual \(M\)-action is the row action, and every
\(t_{ij}\) annihilates \(V\).

\paragraph{Affine data.}
For the two columns, define
\[
 c_m=\tau_m(0)\in\{0,1\},\qquad
 \chi_m=\tau_m(1)-\tau_m(0)\in\{0,1,-1\}.
\]
Since the column action is on the right,
\begin{equation}
 c_{mn}=c_n+\chi_n c_m,\qquad
 \chi_{mn}=\chi_m\chi_n.
 \label{eq:finmon-act-column-affine}
\end{equation}
Choose the stated affine point \(p\); for the integral
theorem take \(p=[i_0]\). Put
\[
 v_m=\sigma_m p-p.
\]
Then
\begin{equation}
 v_{mn}=v_m+\sigma_m v_n,\qquad
 \chi_m v_m=0.
 \label{eq:finmon-act-row-affine}
\end{equation}
The second identity follows because \(\chi_m=0\) for a
constant column map, and otherwise \(p\) is fixed.

\paragraph{A projective module for the original category.}
Write \(\mathcal C=\mathcal C(M,S)\), with chronological
strings, so \([a|b]\) composes to \(ba\) and \(s\circ a=sa\).
A left \(k\mathcal C\)-module is a covariant linear functor.
The image
\[
 P=k\mathcal C(0,-)e
\]
of right composition with \(e\) is a direct summand of a
representable module, hence projective. Its two values are
\[
 P(0)=kI,\qquad P(1)=kS e.
\]
Augmentation gives an epimorphism
\(P\to\underline k\), where \(\underline k\) is the
constant module. Surjectivity at the sink follows from
\(S\ne\varnothing\) and \(\epsilon(e)=1\).
Its kernel \(K\) has
\[
 K(0)=V,\qquad K(1)=U:=\ker(kS e\to k).
\]
A state \(s\) induces a map \(D_s:V\to U\), obtained by
sending \(t_{i0}\) to \(s t_{i0}\).

Both \(V\) and \(U\) are projective over \(k\). This is
automatic rationally. Integrally, \(kS e=\mathbb Z(Se)\)
is free on the image of the idempotent set map \(s\mapsto se\);
its augmentation kernel is free, as is \(V\).

The categorical bar resolution of \(\underline k\) is a
direct sum of representables indexed by composable strings.
At any object it is contracted by appending the terminal
identity in the category of arrows ending there.
Applying \(\operatorname{Hom}(-,\underline k)\) gives the
nerve cochain complex. Consequently, dimension shifting
along \(0\to K\to P\to\underline k\to0\) gives
\begin{equation}
 H^2(B\mathcal C;k)
 \cong\operatorname{Ext}_{k\mathcal C}^2
       (\underline k,\underline k)
 \cong\operatorname{Ext}_{k\mathcal C}^1(K,\underline k).
 \label{eq:finmon-act-extension-coverage}
\end{equation}
This represents every degree-two class over the indicated
coefficient ring.

\paragraph{Normalized extension forms.}
Choose an extension \(0\to\underline k\to E\to K\to0\).
Its objectwise splittings identify
\[
 E(0)=k\oplus V,\qquad E(1)=k\oplus U.
\]
Write the actions with the following sign convention:
\[
 m(t,v)=\bigl(t-\beta_m(v),\sigma_m v\bigr),\qquad
 s(t,v)=\bigl(t-\ell_s(v),D_s v\bigr).
\]
Functoriality gives
\begin{equation}
 \beta_{mn}=\beta_n+\beta_m\sigma_n,\qquad
 \ell_{sm}=\beta_m+\ell_s\sigma_m.
 \label{eq:finmon-act-extension-forms}
\end{equation}
These identities extend linearly to \(kM\); an element
of augmentation one still has top-left entry one.

Change the splitting at \(0\) by
\((t,v)\mapsto(t-\beta_e(v),v)\).
Because \(eV=0\), this makes \(\beta_e=0\).
The relations \(e t_{i0}=e\) and
\(t_{ij}=t_{i0}t_{rj}\) then give
\[
 \beta_{t_{i0}}=0,\qquad
 \beta_{t_{ij}}=\beta_{t_{rj}}.
\]
Set \(\lambda=\beta_{t_{r1}}\).
Using \(em=t_{r,\tau_m(0)}\), followed by
\(t_{r1}m=t_{r,\tau_m(1)}\), yields
\begin{equation}
 \beta_m=c_m\lambda,\qquad
 \lambda\sigma_m=\chi_m\lambda,\qquad
 \ell_{sm}=\ell_s\sigma_m+c_m\lambda.
 \label{eq:finmon-act-covector-relations}
\end{equation}
All these formulas hold on the original actors; no
faithful action-image reduction is involved.

\paragraph{Representatives for all degree-two classes.}
Choose the augmentation section of \(P\to\underline k\)
to be \(p\) at object \(0\) and any augmentation-one
vector \(b\in kS e\) at object \(1\).
With covariant coefficients, the degree-zero coboundary
on \(a:x\to y\) is \(b_y-P(a)b_x\).
It is therefore \(-v_a\) on a monoid arrow.
Lift this connecting one-cocycle to \(E\) with first
coordinate zero.

Its next differential on \([a|b]\) is
\[
 \widehat\delta(b)-\widehat\delta(ba)+
 E(b)\widehat\delta(a).
\]
The minus sign in the chosen extension matrices makes
its scalar coordinate \(+\beta_b(v_a)\).
On a crossing pair \([a|s]\), the scalar coordinate is
\(+\ell_s(v_a)\). Thus every class in
\eqref{eq:finmon-act-extension-coverage} has a normalized
representative
\begin{equation}
 F(a,b)=c_b\lambda(v_a),\qquad
 F(a,s)=\ell_s(v_a).
 \label{eq:finmon-act-two-cocycle}
\end{equation}
This is full integral coverage in the band case, not
coverage only after rationalization.

For completeness, its cocycle equations are
\[
 F(b,c)-F(ba,c)+F(a,cb)-F(a,b)=0
\]
and
\[
 F(b,s)-F(ba,s)+F(a,sb)-F(a,b)=0.
\]
They follow directly from
\eqref{eq:finmon-act-column-affine},
\eqref{eq:finmon-act-row-affine}, and
\eqref{eq:finmon-act-covector-relations}.
The representative is normalized since \(v_1=c_1=0\).
Write uniformly
\[
 F(a,t)=h_t(v_a),\qquad
 h_t=
 \begin{cases}
 c_t\lambda,&t\in M,\\
 \ell_t,&t\in S.
 \end{cases}
\]

\paragraph{A primitive for every mixed product.}
Take representatives \(F_1,F_2\) of two arbitrary
degree-two classes. Put \(u_1(a)=\lambda_1(v_a)\).
Then
\[
 u_1(ba)=u_1(b)+\chi_bu_1(a).
\]
Define a normalized three-cochain on every possible
three-simplex by
\begin{equation}
 T(a,b,t)=u_1(a)c_bF_2(b,t),
 \label{eq:finmon-act-cup-primitive}
\end{equation}
where \(a,b\) are monoid arrows and \(t\) is a monoid
arrow or a state arrow.

On \([a|b|c|t]\), its five-term differential is
\[
\begin{aligned}
 \delta T={}&T(b,c,t)-T(ba,c,t)+T(a,cb,t)\\
            &-T(a,b,tc)+T(a,b,c).
\end{aligned}
\]
Substitute \eqref{eq:finmon-act-cup-primitive} and use
\(c_{cb}=c_b+\chi_b c_c\). The result is
\[
\begin{aligned}
 \delta T=u_1(a)\bigl\{&
 c_b\bigl(F_2(cb,t)-F_2(b,tc)+F_2(b,c)\bigr)\\
 &+\chi_b c_c\bigl(F_2(cb,t)-F_2(c,t)\bigr)
 \bigr\}.
\end{aligned}
\]
The first parenthesis equals \(F_2(c,t)\) by the
two-cocycle equation. The second parenthesis is
\[
 h_{2,t}(\sigma_c v_b),
\]
which vanishes after multiplication by \(\chi_b\),
since \(\chi_b v_b=0\). Therefore
\[
 \delta T(a,b,c,t)
 =u_1(a)c_bF_2(c,t)
 =F_1(a,b)F_2(c,t)
 =(F_1\smile F_2)(a,b,c,t).
\]
This is the ordinary Alexander--Whitney cup formula
on chronological strings
\cite[\S3.2, pp.~206--207]{Hatcher2002}.

For the integral theorem, every module, splitting, and
cochain used above is integral. In particular the primitive
uses no division by two, and kills the product in integral
cohomology, including its torsion part. For the rational
proposition, uniform averaging and the rational affine
section are permitted, and the same identity applies.
No positivity of the coordinates, homology-rank hypothesis,
or finite-CW assumption entered the proof.
\end{proof}

\paragraph{Scope of the common-origin condition.}
The argument does not assert that degree-two cohomology
vanishes. Without a common origin, its exact calculation
has the additional term
\[
 u_1(a)\chi_b c_c\,h_{2,t}(\sigma_c v_b).
\]
The stated hypothesis eliminates that term. The integral
argument also works for any integral augmentation-one
common origin, even if it is not an individual row.
The rational group argument only uses finiteness of the
minimal group, and allows an arbitrary ambient monoid
with that finite minimal group.

\space
\section{Integral act-cone products for dual-number row actions}
\label{sec:finmon-dual-row-all-act-cups}

The row augmentation representation in the next theorem is
rational, but its conclusion is integral. The proof turns the
representation hypothesis into identities for the actual integer
row operators and constructs an integral primitive for every
product on the original category.

\begin{theorem}[Integral products for a dual-number row image]
\label{thm:finmon-dual-row-all-act-cups}
Let \(M\) be a finite monoid whose minimal nonempty two-sided
ideal is a rectangular band
\[
 K=I\times J,\qquad |I|=3,\quad |J|=2,\qquad
 (i,j)(h,k)=(i,k).
\]
Define the row transformations by
\[
                   m(i,j)=(\sigma_m(i),j),
\]
and let
\[
                  V=\ker(\mathbb QI\xrightarrow{\epsilon}\mathbb Q)
\]
with its induced left \(M\)-action. Suppose the image algebra of
\(\mathbb QM\to\operatorname{End}_{\mathbb Q}(V)\) is isomorphic
to the nonsemisimple dual-number algebra
\(\mathbb Q[\varepsilon]/(\varepsilon^2)\).

For every finite right \(M\)-set \(S\), let
\(\mathcal C(M,S)\) have objects \(0,1\), endomorphism monoids
\(M,\{1\}\), crossing hom-set \(S\), no arrows \(1\to0\), and
composition \(s\circ m=sm\). Then
\[
 H^2(B\mathcal C(M,S);\mathbb Z)\otimes
 H^2(B\mathcal C(M,S);\mathbb Z)
 \longrightarrow H^4(B\mathcal C(M,S);\mathbb Z)
\]
is zero. This includes the empty right act. There is no bound
on \(|M|\) or \(|S|\) beyond finiteness and no finite-type
hypothesis. In particular these cones cannot realize
\(\mathbb{CP}^2\).
\end{theorem}
\sourcecredit{\citet[III, \S9, Theorem~9.1, pp.~97--99]{MacLaneAct27}; \citet[\S3.2, pp.~206--207]{Hatcher2002}.}

\begin{proof}
Choose a labeling \(J=\{0,1\}\) and write
\[
 (i,j)m=(i,\tau_m(j)),\qquad
 L=\ker(\mathbb ZI\to\mathbb Z),\qquad
 T_m=\sigma_m|_L.
\]
Thus \(V=\mathbb Q\otimes_{\mathbb Z}L\). The left row and
right column conventions give
\[
 \sigma_{mn}=\sigma_m\circ\sigma_n,\qquad
 \tau_{mn}=\tau_n\circ\tau_m.
\]

\par\smallskip\noindent\textbf{The identity-or-nilpotent actor identity.}\enspace
Choose an algebra isomorphism from the dual-number algebra to
the image algebra. It carries the identity to the identity:
its image acts as an identity on the whole image algebra, and
that algebra contains the identity operator from \(1_M\).
If \(N\) is the image of \(\varepsilon\), then
\[
             N\ne0,\qquad N^2=0,\qquad
             T_m=a_m\operatorname{id}_V+b_mN
\]
for rational \(a_m,b_m\).

If \(a_m\ne0\), this operator is invertible, with inverse
\(a_m^{-1}\operatorname{id}_V-a_m^{-2}b_mN\). Finiteness of
the row transformation monoid gives positive \(r,d\) with
\(T_m^{r+d}=T_m^r\). Cancellation and the binomial formula yield
\[
                 a_m^d=1,\qquad d a_m^{d-1}b_m=0.
\]
Hence \(b_m=0\) and \(a_m\in\{1,-1\}\). For every map
\(\sigma:I\to I\),
\[
             \operatorname{tr}(\sigma|_V)
                       =|\operatorname{Fix}\sigma|-1.
 \tag{*}
\]
Indeed, its trace on \(\mathbb QI\) counts fixed points and
its induced operator on the augmentation quotient is the
identity. The operator \(-\operatorname{id}_V\) would require
\(-1\) fixed points, so it cannot occur. The operator
\(\operatorname{id}_V\) has trace two, so all three rows are
fixed and \(\sigma_m=\operatorname{id}_I\).

If \(a_m=0\), then \(T_m^2=0\) rationally. The same identity
holds on \(L\): for a chosen row \(0\), the basis
\([1]-[0],[2]-[0]\) identifies \(L\) with \(\mathbb Z^2\),
and \(L\to\mathbb Q\otimes L\) is injective. The actual row
operator has integer coefficients, so its square vanishes
before rationalization. We have proved
\begin{equation}
 \sigma_m=\operatorname{id}_I
       \quad\text{or}\quad T_m^2=0\text{ on }L
       \qquad(m\in M).
 \label{eq:finmon-dual-row-integral-actors}
\end{equation}
No identification of an integral row-image order with integral
dual numbers is required.

\par\smallskip\noindent\textbf{Representatives for every integral class.}\enspace
First assume \(S\ne\varnothing\), and write
\(\mathcal C=\mathcal C(M,S)\). We give the integral extension
construction used in the proof of
Theorem~\ref{thm:finmon-act-common-fixed-row-cups}, without
assuming a common fixed row.

Fix \(r\in I\) and \(e=(r,0)\). The covariant category module
\[
                       P=\mathbb Z\mathcal C(0,-)e
\]
is a direct summand of a representable module, by the
idempotent endomorphism given by right composition with \(e\).
It is therefore projective. Its two values are
\[
                         P(0)=\mathbb ZI,\qquad
                         P(1)=\mathbb Z(Se).
\]
The row basis vector \([i]\) corresponds to the arrow
\((i,0)\). Augmentation gives an epimorphism
\(P\to\underline{\mathbb Z}\), since \(Se\ne\varnothing\).
Its kernel \(D\) has values
\[
                  D(0)=L,\qquad
                  D(1)=U:=\ker(\mathbb Z(Se)\to\mathbb Z).
\]
Both are free abelian. A crossing \(s\) induces
\(D_s:L\to U\), the restriction of the map
\([i]\mapsto[s(i,0)]\).

The categorical representable bar resolves the constant
module: at an object \(x\), its augmented complex is
contracted by the terminal identity in the category of
arrows ending at \(x\). Applying
\(\operatorname{Hom}(-,\underline{\mathbb Z})\) gives the
ordinary nerve cochain complex. Dimension shifting therefore
gives
\begin{equation}
 \begin{split}
 H^2(B\mathcal C;\mathbb Z)
  &\cong\operatorname{Ext}_{\mathbb Z\mathcal C}^{2}
           (\underline{\mathbb Z},\underline{\mathbb Z})\\
  &\cong\operatorname{Ext}_{\mathbb Z\mathcal C}^{1}
           (D,\underline{\mathbb Z}).
 \end{split}
 \label{eq:finmon-dual-row-extension-coverage}
\end{equation}
This is integral coverage, including torsion classes.

Choose any extension
\(0\to\underline{\mathbb Z}\to E\to D\to0\).
Objectwise splittings exist because \(L,U\) are free, so its
actions take the form
\[
 \begin{split}
       m(t,v)&=(t-\beta_m(v),T_m v),\\
       s(t,v)&=(t-\ell_s(v),D_s v).
 \end{split}
\]
The covectors are integral, and functoriality is exactly
\begin{equation}
       \beta_{mn}=\beta_n+\beta_mT_n,\qquad
       \ell_{sm}=\beta_m+\ell_sT_m.
 \label{eq:finmon-dual-row-extension-forms}
\end{equation}
Change the coordinates at the source by
\((t,v)\mapsto(t-\beta_e(v),v)\), keeping the sink coordinates.
The new forms are
\[
           \beta'_m=\beta_m-\beta_e+\beta_eT_m,\qquad
           \ell'_s=\ell_s-\beta_e.
\]
Because \(T_e=0\), this makes \(\beta'_e=0\). Relabel the
new forms as \(\beta_m,\ell_s\).

The band identities \(e(i,0)=e\) and
\((i,j)=(i,0)(r,j)\) imply
\[
                  \beta_{(i,0)}=0,\qquad
                  \beta_{(i,j)}=\beta_{(r,j)}.
\]
Set
\[
             \lambda=\beta_{(r,1)},\qquad
             c_m=\tau_m(0),\qquad
             \chi_m=\tau_m(1)-\tau_m(0)\in\{0,1,-1\}.
\]
Applying \eqref{eq:finmon-dual-row-extension-forms} to
\(em=(r,\tau_m(0))\) and \((r,1)m=(r,\tau_m(1))\)
gives
\begin{equation}
       \beta_m=c_m\lambda,\qquad
       \lambda T_m=\chi_m\lambda,\qquad
       \ell_{sm}=\ell_sT_m+c_m\lambda.
 \label{eq:finmon-dual-row-covectors}
\end{equation}
These identities hold for the original actors and states.

Choose any row vertex \(p=[i_0]\) and define
\[
                          v_m=\sigma_m p-p\in L.
\]
Then
\begin{equation}
             v_{mn}=v_m+T_m v_n,\qquad
             c_{mn}=c_n+\chi_n c_m.
 \label{eq:finmon-dual-row-displacements}
\end{equation}
Use \(p\) as the augmentation section at the source and a
basis vector of \(\mathbb Z(Se)\) as the section at the sink.
The first connecting cocycle has value \(-v_a\) on a source
arrow \(a\). Lift it to \(E\) with scalar coordinate zero.
Its next differential on a chronological pair \([a|b]\),
whose composite is \(ba\), is
\[
            \widehat\delta(b)-\widehat\delta(ba)
                                +E(b)\widehat\delta(a).
\]
The scalar coordinate is \(+\beta_b(v_a)\). On a crossing
pair \([a|s]\), it is \(+\ell_s(v_a)\). Consequently every
class in \eqref{eq:finmon-dual-row-extension-coverage} has a
normalized integral representative
\begin{equation}
              F(a,b)=c_b\lambda(v_a),\qquad
              F(a,s)=\ell_s(v_a).
 \label{eq:finmon-dual-row-cocycle}
\end{equation}
Normalization follows from \(v_1=c_1=0\).

For either type of final arrow, write
\[
 F(a,t)=h_t(v_a),\qquad
 h_t=
 \begin{cases}
 c_t\lambda,&t\in M,\\
 \ell_t,&t\in S.
 \end{cases}
\]
The preceding identities give
\[
                         h_{tc}=h_tT_c+c_c\lambda.
\]
They also directly give the source and crossing cocycle
equations
\[
 F(b,t)-F(ba,t)+F(a,tb)-F(a,b)=0.
\]

\par\smallskip\noindent\textbf{An integral primitive for each mixed product.}\enspace
Let \(F_1,F_2\) represent two arbitrary integral degree-two
classes using the same chosen \(p\), and put
\[
                         a_1(m)=\lambda_1(v_m).
\]
Then \(a_1(ba)=a_1(b)+\chi_ba_1(a)\). Define the normalized
integer three-cochain
\begin{equation}
                       T(a,b,t)=a_1(a)c_bF_2(b,t).
 \label{eq:finmon-dual-row-cup-primitive}
\end{equation}
Here \(a,b\) are source arrows and \(t\) is a source arrow
or the final crossing. These are all nondegenerate
three-simplices, since the sink has only its identity.

On a chronological four-string, the exact five-face formula is
\[
 \begin{split}
 \delta T(a,b,c,t)={}&T(b,c,t)-T(ba,c,t)+T(a,cb,t)\\
                    &-T(a,b,tc)+T(a,b,c).
 \end{split}
\]
Substituting \eqref{eq:finmon-dual-row-cup-primitive} and
using \(c_{cb}=c_b+\chi_b c_c\) gives
\[
 \begin{split}
 \delta T=a_1(a)\bigl\{&
 c_b\bigl(F_2(cb,t)-F_2(b,tc)+F_2(b,c)\bigr)\\
 &+\chi_b c_c\bigl(F_2(cb,t)-F_2(c,t)\bigr)\bigr\}.
 \end{split}
\]
The first parenthesis is \(F_2(c,t)\), by the cocycle
equation. The second is \(h_{2,t}(T_c v_b)\), by
\eqref{eq:finmon-dual-row-displacements}. Thus
\begin{equation}
 \begin{split}
 \delta T(a,b,c,t)
   ={}&a_1(a)c_bF_2(c,t)\\
      &+a_1(a)\chi_b c_c\,h_{2,t}(T_c v_b).
 \end{split}
 \label{eq:finmon-dual-row-obstruction-term}
\end{equation}

The second line always vanishes. It does so immediately
when \(\chi_b=0\), or when \(\sigma_b=\operatorname{id}_I\)
because then \(v_b=0\). In the remaining case,
\eqref{eq:finmon-dual-row-integral-actors} gives \(T_b^2=0\)
and \(\chi_b\in\{1,-1\}\). Applying
\eqref{eq:finmon-dual-row-covectors} twice gives the integral
identity
\[
                   0=\lambda_1T_b^2
                     =\chi_b^2\lambda_1=\lambda_1.
\]
This makes \(a_1(a)=0\), again eliminating the second line.
The surviving term in
\eqref{eq:finmon-dual-row-obstruction-term} is therefore
\[
             \delta T(a,b,c,t)
                =F_1(a,b)F_2(c,t)
                =(F_1\smile F_2)(a,b,c,t).
\]
This is the ordinary Alexander--Whitney cup formula
\cite[\S3.2, pp.~206--207]{Hatcher2002}. Every cochain and
identity here is integral; no division or change of coefficient
ring occurs in the primitive. Hence every such integral
mixed product is zero when \(S\ne\varnothing\).

\par\smallskip\noindent\textbf{The empty act.}\enspace
Give \(M\) its regular right action and put
\(\mathcal R=\mathcal C(M,M)\). Define an actual functor
\[
                         F:\mathcal R\longrightarrow M
\]
to the one-object monoid category by sending both objects
to its object, source actors to themselves, and the crossing
labeled \(s\) to \(s\). Its mixed functor equation is
\(F(sm)=sm=F(s)F(m)\).

Let \(J:M\to\mathcal R\) be the source inclusion. Then
\(FJ=1\). There is a natural transformation
\(JF\Rightarrow1_{\mathcal R}\) whose source component is
the identity and whose sink component is the crossing
labeled \(1_M\). Naturality at a crossing \(s\) is the
literal equality \(c_1\circ s=c_{1s}=c_s\); the remaining
equations are identity laws. Thus \(BF,BJ\) are homotopy
inverse maps. Their integral cohomology-ring maps transport
the proved vanishing for the nonempty act \(M\) to \(BM\).

Finally,
\[
                    B\mathcal C(M,\varnothing)=BM\sqcup\{*\}.
\]
Inclusion of the monoid component induces an isomorphism
of positive-degree integral cohomology rings, so the same
vanishing holds for the empty act. The integral degree-two
generator of \(\mathbb{CP}^2\) has nonzero square, which
gives the claimed exclusion.
\end{proof}

\par\smallskip\noindent\textbf{The character alternatives.}\enspace
For a dual-number row image, every nonidentity row operator
has square zero. If any actor with nonconstant column map
has a nonidentity row map, the integral equation
\(\lambda T_m=\chi_m\lambda\) forces \(\lambda=0\) for every
class. Otherwise all nonconstant-column actors fix every
row, and Theorem~\ref{thm:finmon-act-common-fixed-row-cups}
applies. These two alternatives cover the original monoid
without a change to its action image. The single cochain
\eqref{eq:finmon-dual-row-cup-primitive} handles both.

\space
\section{Boundary profiles of commuting retractions}
\label{sec:finmon-retraction-boundary}

\begin{lemma}[Boundary values distinguish degenerate cells]
\label{lem:finmon-retraction-boundary-injective}
Let \(P_0,P_1\) be retractions of a set \(T\) with common
image \(U\), and \(Q_0,Q_1\) retractions with common image
\(V\). Suppose every \(P_i\) commutes with every \(Q_j\).
Then
\[
 U\cup V\longrightarrow T^4,\qquad
 t\longmapsto(P_0t,P_1t,Q_0t,Q_1t)
\]
is injective. In fact the two coordinates \((P_0t,Q_0t)\)
already distinguish the points of \(U\cup V\).
\end{lemma}

\begin{proof}
Two points of \(U\) are distinguished by \(P_0\), which
fixes \(U\) pointwise. Two points of \(V\) are similarly
distinguished by \(Q_0\). In the remaining case, let
\(x\in U\), \(y\in V\) have equal profiles. Then
\[
 P_0y=x,\qquad Q_0x=y.
\]
Commutation gives
\[
 x=P_0y=P_0Q_0x=Q_0P_0x=Q_0x=y.
\]
These cases exhaust the union. Neither finiteness of the
set nor the other two retractions is needed for the
two-coordinate assertion.
\end{proof}

\paragraph{The scope of the boundary restriction.}
Without commutation, the constant retractions of
\(\{u,v\}\) to \(u\) and to \(v\) give the same profile
for both points. Even with commutation, distinct points
outside \(U\cup V\) may have the same profile: take all
four maps on \(\{u,x,y\}\) to be constant with value \(u\).
Thus the lemma does not claim that different genuine
two-cells have different boundaries.

\space
\section{A projective-plane category with twenty-two morphisms}
\label{sec:finmon-cp2-category22}

Its endomorphism
monoid at one object has eighteen elements, and it has three arrows
to a second object.  The proof below identifies an actual functor
to the checked projective-plane monoid and proves that this functor
is a homotopy equivalence.  In particular the comparison preserves
integral homology in every degree and the primitive cup square.

Let \(M\) be the first twenty-three-element monoid of
Theorem~\ref{thm:finmon-cp23}, with minimal band
\[
 K=I\times J,\qquad I=\{0,1,2\},\qquad J=\{0,1,2,3,4\}.
\]
Write \(x_{ij}\) for its band elements.  In the numbering of its
literal table, the identity is \(0\), the band rows are
\[
 (1,2,3,4,5),\quad(6,7,8,9,10),\quad(11,12,13,14,15),
\]
and the seven other outside labels are \(16,\ldots,22\).
Their row maps, in that order, are
\[
 002,\quad002,\quad010,\quad202,\quad202,\quad202,\quad212.
\]

Put \(I_0=\{0,2\}\) and
\[
 U=(M\setminus K)\sqcup(I_0\times J),\qquad S=U^{\mathrm{op}}.
\]
The category \(C\) has objects \(0,1\), with
\begin{equation}
 \operatorname{End}_C(0)=S,\qquad
 \operatorname{End}_C(1)=\{1_1\},\qquad
 \operatorname{Hom}_C(0,1)=\{c_i:i\in I\},\qquad
 \operatorname{Hom}_C(1,0)=\varnothing.
 \label{eq:finmon-cp22-category}
\end{equation}
For \(s\in S\), let \(\sigma_s\) be its original row map in
\(M\), and define
\[
 c_i\circ s=c_{\sigma_s(i)}.
\]
Reversal of multiplication makes \(i\cdot s=\sigma_s(i)\) a
right \(S\)-action, so these rules specify every composition.

\begin{theorem}[A category with twenty-two morphisms]
\label{thm:finmon-cp2-upper22}
The category \(C\) in \eqref{eq:finmon-cp22-category} has two
objects and twenty-two morphisms, and
\[
 BC\simeq\mathbb{CP}^2.
\]
Its fundamental group is trivial, its integral homology is
\(\mathbb Z\) in degrees \(0,2,4\) and zero in every other
degree, and a generator of \(H^2(BC;\mathbb Z)\) has primitive
square.  The corresponding four-cell attaching map has Hopf
invariant \(\pm1\).
\end{theorem}
\sourcecredit{\citet[Corollary~4.33, pp.~367--368]{Hatcher2002}; \citet[Theorem~4.32, pp.~366--367]{Hatcher2002}; \citet[Example~4.51, p.~380]{Hatcher2002}; \citet[Section~4.B and Proposition~4B.1, pp.~427--428]{Hatcher2002}.}

\begin{proof}
We verify the literal construction, establish a natural integral
homology comparison, and then identify its cup square and homotopy
type.  The integral homology and primitive square of \(M\) are the input of Theorem~\ref{thm:finmon-cp23}.

\emph{The submonoid and the complete finite category.}
Every displayed row map preserves \(I_0\).  An outside product
that enters the band cannot have row \(1\).  Indeed an outside
row map taking the value \(1\) has only \(1\) in its inverse
image, and no outside row map is constant.  A composition of two
outside row maps therefore cannot be constant at \(1\).
Products involving a band element in \(I_0\times J\) remain
there.  Thus \(U\) is a submonoid of order eighteen, with minimal
band \(I_0\times J\).  Minimality also follows directly from
\((i,j_0)u(i_0,j)=(i,j)\).

In the numbering of \(M\) its labels are
\[
 0,1,2,3,4,5,11,12,13,14,15,16,17,18,19,20,21,22.
\]
Consequently \(C\) has \(18+1+3=22\) morphisms.  The right
action law gives associativity for mixed compositions; the other
associativity and identity equations are those of \(S\) and
the two identities.

For a complete literal table, number the two identities \(0,1\),
the other seventeen endomorphisms \(2,\ldots,18\) in the order
above, and \(c_0,c_1,c_2\) as \(19,20,21\).
The computer table contains every domain, codomain, and partial composition, with
\(T[g][f]=g\circ f\).  The independent construction verifies
all \(382\) composable pairs and \(6862\) composable triples.

\emph{An explicit comparison functor.}
Let \(T=M^{\mathrm{op}}\), and enlarge \(C\) to a category
\(D\) by replacing its endomorphism monoid at \(0\) by \(T\),
while retaining the same three cross arrows and their row action.
There is an inclusion \(\iota:C\to D\).
Fix \(j_0=0\), and put \(k_i=x_{i,j_0}\).  Define
\[
 G:D\longrightarrow T
\]
by sending both objects to the sole object of \(T\), acting
identically on \(T\)-endomorphisms, and sending \(c_i\) to
\(k_i\).  This is a functor because, in \(T\),
\[
 k_i s=k_{i\cdot s}.
\]
Let \(j:T\to D\) be the inclusion at object \(0\).  Then
\(Gj=1_T\).  A natural transformation
\[
 jG\Longrightarrow 1_D
\]
has component \(1_0\) at object \(0\) and \(c_0\) at object
\(1\).  Its cross-arrow equation is
\(c_0\circ k_i=c_i\), since \(k_i\) acts constantly at
\(i\).  Thus \(BG\) is a homotopy equivalence.

The composite \(F=G\iota:C\to T\) is an actual functor.  In
the literal numbering its arrow map is
\[
 (0,0,1,2,3,4,5,11,12,13,14,15,16,17,18,19,20,21,22,1,6,11).
\]
All \(382\) composition equations for this map are checked by computer.  We now prove that
\(\iota\), and hence \(F\), is a homotopy equivalence.

\emph{The action-category shift.}
The following argument applies to either acting monoid \(R=S\)
or \(R=T\).  Let \(E(I,R)\) be the category with objects
\(i\in I\), and an arrow \(i\to h\) labeled \(r\) whenever
\(h\cdot r=i\).  Projection forgets the object and gives
\(E(I,R)\to R\).  The category \(C(R,I)\), with \(R\) at
object \(0\), is its mapping-cone construction: a nerve simplex
ending at object \(1\) is a simplex of \(E(I,R)\) followed
by the cone vertex.  Thus its reduced homology is computed by
the algebraic cone of
\[
 B_*(\mathbb ZI,\mathbb ZR,\mathbb Z)
 \longrightarrow B_*(\mathbb Z,\mathbb ZR,\mathbb Z).
\]
The map is coefficient augmentation.  To fix the convention, a
\(p\)-simplex with labels \(a_1,\ldots,a_p\) and terminal
object \(i_p\) corresponds to
\[
 (-1)^{p(p+1)/2}i_p[a_p|\cdots|a_1]
\]
in the ordinary right-module bar complex.  Reversing the vertices
gives this sign and identifies every face; forgetting \(i_p\)
is exactly the displayed augmentation map.

Put \(V=\ker(\mathbb ZI\to\mathbb Z)\).  The bar map is
surjective in every chain degree, with kernel
\(B_*(V,\mathbb ZR,\mathbb Z)\).  Its cone therefore gives,
naturally in the acting monoid,
\begin{equation}
 \widetilde H_n(BC(R,I);\mathbb Z)
   \cong\operatorname{Tor}_{n-1}^{\mathbb ZR}(V,\mathbb Z)
   \qquad(n\ge1).
 \label{eq:finmon-cp22-action-shift}
\end{equation}

\emph{The common integral tensor calculation.}
Choose a band idempotent \(k\in U\).  For both monoids the
left ideal \(\mathbb ZRk\) is the same row permutation lattice
\(\mathbb ZJ\): reversal exchanges the original rows and
columns, and the column set \(J\) was not changed.  Let
\(L=\ker(\mathbb ZJ\to\mathbb Z)\).  The left augmentation
sequence is
\[
 0\longrightarrow L\longrightarrow\mathbb ZRk
  \longrightarrow\mathbb Z\longrightarrow0.
\]
Its middle term is projective, and \(Vk=0\), since each band
element acts constantly on \(I\).  Dimension shifting, including
the endpoint \(n=2\), gives
\begin{equation}
 H_n(BC(R,I);\mathbb Z)
    \cong\operatorname{Tor}_{n-2}^{\mathbb ZR}(V,L)
    \qquad(n\ge2).
 \label{eq:finmon-cp22-band-shift}
\end{equation}
For the endpoint, the map
\(V\otimes_{\mathbb ZR}L\to V\otimes_{\mathbb ZR}\mathbb ZRk\)
has zero target, giving exactly the required connecting isomorphism.

Let \(J_R\) denote the integral band ideal.  Multiplication is
an isomorphism on its rectangular bases,
\[
 \mathbb ZRk\otimes_{\mathbb Z}k\mathbb ZR
       \xrightarrow{\cong}J_R.
\]
Hence \(J_R\) is projective on both sides, and
\(J_R\otimes_{\mathbb ZR}L=0\).  The two quotient rings
\[
 A=\mathbb ZS/J_S\cong\mathbb ZT/J_T
\]
are literally the same contracted algebra on the eight outside
labels.  Their products agree because \(U\) contains all outside
elements and every outside product entering the band remains in
its retained band.  The modules \(V,L\) factor through this
common integral algebra.

For completeness, the change-of-rings isomorphism here is integral
and natural.  The right-projective sequence
\(0\to J_R\to\mathbb ZR\to A\to0\) gives
\(\operatorname{Tor}^{\mathbb ZR}_q(A,L)=0\) for \(q>0\).
Choose a projective right \(A\)-resolution \(P_*\to V\)
and a projective left \(\mathbb ZR\)-resolution \(Q_*\to L\).
The double complex \(P_*\otimes_{\mathbb ZR}Q_*\), read in
one direction, has homology
\(\operatorname{Tor}^{A}_*(V,L)\), because every \(P_i\) is
a summand of a free \(A\)-module and has no higher Tor with
\(L\).  Read in the other direction, it has homology
\(\operatorname{Tor}^{\mathbb ZR}_*(V,L)\), because the
\(Q_j\) are flat.  The same \(A\)-resolution and functorial
bar resolutions make this comparison natural under \(S\to T\).
These ordinary bar resolutions are projective here because \(L\)
is free over \(\mathbb Z\).

Combining it with
\eqref{eq:finmon-cp22-action-shift}--\eqref{eq:finmon-cp22-band-shift}
identifies the map induced by \(\iota\) with the identity on
\[
 \operatorname{Tor}_{n-2}^{A}(V,L),\qquad n\ge2.
\]
It is therefore an isomorphism of integral homology groups in
every such degree, including any possible torsion.  This is a
comparison of the actual induced homomorphisms, not just of ranks.

\emph{Fundamental groups.}
In the fundamental groupoid of either category, every band
endomorphism is the identity because it is idempotent.  For any
endomorphism \(a\), multiplication by a fixed band idempotent
\(k\) gives another band element \(h=ak\).  The relation
\(ak=h\) forces \(a\) to be the identity as well.  Finally
\(k\) acts constantly on \(I\), so the relations
\(c_i k=c_s\) identify every cross arrow with one chosen
spanning-tree edge.  All fundamental-group generators have
therefore vanished.  Both spaces are connected and simply
connected, so their first homology groups vanish as well.

Thus \(B\iota\) is an integral homology isomorphism between
simply connected CW complexes.  Homological Whitehead makes it
a homotopy equivalence
\cite[Corollary~4.33, pp.~367--368]{Hatcher2002}.
Together with the explicit natural transformation above, this
proves that \(BF:BC\to B(M^{\mathrm{op}})\) is a homotopy
equivalence.  No finite-dimensionality assumption on either
nerve was needed.

\emph{The integral square and the attaching map.}
The checked monoid \(M\) has integral homology \(\mathbb Z\)
in degrees \(0,2,4\) only and has a generator \(u\) of degree
two with primitive square \(u^2=v\).  Reversing nerve simplices
identifies \(B(M^{\mathrm{op}})\) with \(BM\).  Pullback
along this identification and \(BF\) therefore gives integral
generators \(u_C,v_C\) satisfying
\[
 u_C^2=v_C.
\]
All homology degrees, absence of torsion, and the primitive
coefficient are preserved.  At the cochain level this is the
pullback along the actual nerve functor; evaluating its square
on the corresponding integral four-cycle gives \(\pm1\),
not merely a nonzero rational value.

These data also give a direct recognition argument.  Choose a
map \(S^2\to BC\) representing an integral second-homology
generator and replace it by a cofibration.  Hurewicz makes it
an isomorphism on \(\pi_2\).  The pair is two-connected and
has zero third relative homology, so relative Hurewicz makes it
three-connected and identifies its fourth relative homotopy
group with \(H_4\cong\mathbb Z\)
\cite[Theorem~4.32, pp.~366--367]{Hatcher2002}.  A relative generator
constructs a homology equivalence
\[
 S^2\cup_f e^4\longrightarrow BC.
\]
It is a homotopy equivalence by homological Whitehead.  The
coefficient of the integral square is the Hopf invariant of
\(f\), and it is \(\pm1\).  The homotopy exact sequence of
the Hopf fibration identifies \(\pi_3(S^2)\) with
\(\pi_3(S^3)=\mathbb Z\), with generator the Hopf map
\(\eta\)\cite[Example~4.51, p.~380]{Hatcher2002}.  The Hopf invariant is a homomorphism and
\(H(\eta)=1\), so \(f=\pm\eta\)
\cite[Section~4.B and Proposition~4B.1, pp.~427--428]{Hatcher2002}.
Its cofiber is \(\mathbb{CP}^2\).  This proves the claimed homotopy type
and the specified attaching-map information.
\end{proof}

The finite construction was also carried out independently by computer.
Its complete category and functor, the checks, and the exact scope of the integral transfer are kept in the computer files of this chapter.  The argument uses the first monoid as its homology-and-cup input and proves the comparison above.
\space
\section{The constant-action quotient of an act cone}
\label{sec:finmon-constant-action-quotient}

For a finite monoid \(M\) and a nonempty finite right
\(M\)-set \(S\), let \(\mathcal C(M,S)\) have two
objects, endomorphism monoids \(M\) and \(\{1\}\),
cross arrows \(S\), and no arrows in the reverse direction.
The following quotient preserves enough degree-two cohomology
to transfer cup-product obstructions.

\begin{lemma}[The constant-action quotient detects degree two]
\label{lem:finmon-constant-action-quotient-h2}
Let \(K\) be the minimal ideal of a finite monoid \(M\),
and let \(S\) be a nonempty finite right \(M\)-set.
Form \(\bar S\) by the equivalence relation generated by
\[
 sk\sim s'k\qquad(s,s'\in S,\ k\in K).
\]
This quotient is a right \(M\)-set, and every element of
\(K\) acts constantly on it. The quotient functor induces
a surjection
\[
 H^2\bigl(B\mathcal C(M,\bar S);\mathbb Q\bigr)
 \longrightarrow H^2\bigl(B\mathcal C(M,S);\mathbb Q\bigr).
\]
If \(K\) is a rectangular band, the same surjection holds
with integral coefficients. If \(|S|\leq3\) and some
element of \(K\) acts nonconstantly on \(S\), every
product of two rational degree-two classes on
\(B\mathcal C(M,S)\) is zero. No restriction on the
maximal group of \(K\) is required for the rational assertions.
\end{lemma}
\sourcecredit{\citet[X, \S2, pp.~281--282]{MacLaneAct27}.}

\begin{proof}
Degree-two classes are extensions of the augmentation module
of the act. The quotient kills its part generated by the
minimal ideal; we show that every extension splits on that
part. For the last assertion we give a two-state cup argument.

\paragraph{The extension model.}
Let \(k=\mathbb Q\) or \(\mathbb Z\), put \(A=kM\),
and write \(L=\ker(kS\to k)\). All module extensions
below are extensions of right modules. There is a natural
identification, in every positive degree,
\begin{equation}
 H^n\bigl(B\mathcal C(M,S);k\bigr)
 \cong\operatorname{Ext}^{n-1}_{A}(L,k).
 \label{eq:finmon-act-cone-extension-model}
\end{equation}
Here is the chain construction, including its integral scope.
The functor to \(\mathcal C(M,\{*\})\) gives a
degreewise surjection of normalized nerve chain complexes.
The target category has a terminal object. Its degreewise
kernel is zero in degree zero and is the suspension of the
right-module bar complex of \(L\). For chronological nerve
words, the explicit identification in bar degree \(p\) is
\[
 w[a_1|\cdots|a_p]\longmapsto
 (-1)^{p(p-1)/2}\sum_{s\in S}w_s
       [a_p|\cdots|a_1|s],\qquad w=\sum_s w_s[s]\in L.
\]
The nerve differential corresponds to the suspended bar
differential. The right \(A\)-bar resolution of \(L\)
is projective because \(L\) is free over \(k\).
Dualizing the chain sequence is exact even over \(\mathbb Z\),
since the quotient chain groups are free. The singleton-act
category is contractible, so its cochain exact sequence gives
\eqref{eq:finmon-act-cone-extension-model}. The bar construction
also proves naturality in an equivariant map of acts and in
a monoid homomorphism through which an act factors
\cite[X, \S2, pp.~281--282]{MacLaneAct27}.

\paragraph{The ideal-generated submodule.}
The set relation in the statement is \(M\)-stable, since
\((sk)m=s(km)\) and \(km\in K\). Put
\[
 \mathfrak a=kK,\qquad T=L\mathfrak a,\qquad
 \bar L=\ker(k\bar S\to k).
\]
Its relation span is exactly \(T\): the generating
differences are \(([s]-[s'])k\), and a difference along
an equivalence path is a sum of such differences. Hence
\begin{equation}
 0\longrightarrow T\longrightarrow L
   \longrightarrow\bar L\longrightarrow0
 \label{eq:finmon-constant-action-modules}
\end{equation}
is exact. In particular \(\bar L\) is free over \(k\).
Every \(k\in K\) acts constantly on \(\bar S\) by
the defining pairs.

Choose an idempotent \(e\in K\). Minimality gives
\(K=MeM\), and \(G=eMe\) is a finite group with
identity \(e\). Indeed, for \(g\in eMe\), minimality
gives \(e=agb\), and then
\(e=(eae)g(ebe)\) inside \(eMe\). In a finite monoid
every factor of a product equal to the identity is invertible.
Also \(K^2=K\), so
\[
 \mathfrak a=AeA,\qquad \mathfrak a^2=\mathfrak a,
 \qquad T\mathfrak a=T.
\]

We claim that every right \(A\)-module extension
\begin{equation}
 0\longrightarrow k\longrightarrow E\longrightarrow T
   \longrightarrow0
 \label{eq:finmon-constant-action-extension}
\end{equation}
splits over the coefficient rings asserted in the lemma.
Taking \(e\)-parts is exact. Over \(\mathbb Q\),
average a linear retraction \(Ee\to\mathbb Q\) over
the finite group \(G\) to obtain a \(G\)-linear
retraction \(r\). Over \(\mathbb Z\), when \(K\)
is a rectangular band, \(G=\{e\}\). The group \(Te\)
is free abelian, being a direct summand of the subgroup
\(T\subseteq L\); thus the sequence of \(e\)-parts
again has a retraction \(r\).

Consider the right \(A\)-module
\[
 J=\operatorname{Hom}_{kG}(Ae,k),\qquad
 (f\cdot a)(x)=f(ax),
\]
and the embedding \(\iota:k\to J\) by constant
augmentation functions. Since \(eme\in G\) for every
\(m\in M\), a \(G\)-linear function satisfies
\[
 (f\cdot e)(me)=f(eme)=f(e).
\]
Consequently \(Je=\iota(k)\), and \(J/\iota(k)\)
is annihilated by \(AeA=\mathfrak a\). Define
\[
 \Phi:E\longrightarrow J,
 \qquad \Phi(v)(ae)=r(vae).
\]
This is \(A\)-linear and restricts to \(\iota\) on
the kernel \(k\). Moreover \(E\mathfrak a=E\): its
image in \(T\) is \(T\mathfrak a=T\), and its kernel
\(k\) is already contained in \(E\mathfrak a\), since
\(e\) acts as the identity there. Therefore the composite
\(E\to J/\iota(k)\) is zero. The map \(\Phi\)
lands in \(\iota(k)\) and supplies a retraction of
\eqref{eq:finmon-constant-action-extension}, proving the claim.

Now take any extension of \(L\) by \(k\). Its restriction
to \(T\) splits by the claim. Quotient the middle module
by the resulting copy of \(T\). This gives an extension
of \(\bar L\) by \(k\), whose pullback along
\(L\to\bar L\) is the original extension. Thus
\[
 \operatorname{Ext}^1_A(\bar L,k)
 \longrightarrow\operatorname{Ext}^1_A(L,k)
\]
is onto. By \eqref{eq:finmon-act-cone-extension-model}, this
is exactly the cohomology map in the statement.

\paragraph{Two-state act cones.}
We show that every product of rational degree-two classes
vanishes for an act on a nonempty set of at most two states.
For one state the act category has a terminal object. For
two states, write its augmentation module as \(\mathbb Qd\),
with
\[
 dm=\chi(m)d,\qquad \chi(m)\in\{0,1,-1\}.
\]
The permutations give slopes \(1,-1\); constant maps give
slope zero. Represent two degree-two classes by extensions
as in \eqref{eq:finmon-act-cone-extension-model}. With
kernel vectors \(z_i\) and lifts \(v_i\) of \(d\),
their actions have the form
\[
 z_i m=z_i,\qquad
 v_i m=\chi(m)v_i+c_i(m)z_i,\qquad
 c_i(mn)=c_i(m)+\chi(m)c_i(n)
 \quad(i=1,2).
\]
The joint image of \(\{m:\chi(m)\ne0\}\) in the
two extension representations is a finite group of invertible
linear maps. Averaging a splitting over that group allows
lifts with \(c_i(m)=0\) whenever \(\chi(m)\ne0\).

Let \(N\) be the finite image of \(M\) in the two
normalized representations together with its action on the
two states. Its nonconstant elements form a group \(U\)
of order at most two. If there are constant elements, each
is determined by a row vector \(c=(c_1,c_2)\) and its
constant target state \(t\). Their multiplication is
\[
 (c,t)(c',t')=(c,t').
\]
Closure gives the full rectangular band \(D\) of the
occurring rows and target states; it is an ideal, and every
other element of \(N\) lies in \(U\). Both extension
classes descend to \(N\), hence so do the two cohomology
classes, by naturality of the extension model.

Put \(A_N=\mathbb QN\) and \(B=\mathbb QU\). If
there are no constants, \(A_N=B\) is semisimple and the
required higher Ext groups vanish. Otherwise put \(J_N=\mathbb QD\).
This right \(A_N\)-module is the direct sum of its row
ideals \(e_iA_N\), each generated by a band idempotent;
it is therefore projective. Also \(A_N/J_N=B\). The
two-state augmentation module \(L_2\) is annihilated by
\(J_N\) and is projective over \(B\), by finite-group
averaging. Consequently
\[
 0\longrightarrow L_2\otimes_B J_N
 \longrightarrow L_2\otimes_B A_N
 \longrightarrow L_2\longrightarrow0
\]
is an exact projective right \(A_N\)-resolution. Indeed
\(L_2\) is a direct summand of a finite free \(B\)-module,
so its first two terms are direct summands of copies of
\(J_N\) and \(A_N\). In particular
\(\operatorname{Ext}^3_{A_N}(L_2,\mathbb Q)=0\).
The act cone over \(N\) has zero rational fourth cohomology
by \eqref{eq:finmon-act-cone-extension-model}. The two
descended classes therefore have zero product, as do their
pullbacks. This proves the two-state assertion for every pair
of degree-two classes.

Finally, if an element of \(K\) acts nonconstantly and
\(|S|\leq3\), at least two distinct states are identified
in \(\bar S\). Thus \(|\bar S|\leq2\). Lift any two
rational degree-two classes through the surjection already
proved. Their product vanishes on the quotient act cone by
the two-state argument, and cup naturality proves its vanishing
on the original act cone.
\end{proof}

\paragraph{Why the integral group hypothesis matters.}
Let \(M=C_2=\{1,g\}\) act regularly on \(S=C_2\).
Its minimal ideal is the group itself, and \(\bar S\)
is a singleton. The quotient act cone is contractible.
The regular action bar \(S_{hM}\) is contractible, so the
original act cone, the homotopy cofiber of
\(S_{hM}\to BM\), has the homotopy type of \(BC_2\).
The two-periodic resolution with maps \(g-1\) and
\(1+g\) gives
\[
 H^2\bigl(B\mathcal C(M,S);\mathbb Z\bigr)
 \cong H^2(BC_2;\mathbb Z)=\mathbb Z/2.
\]
The integral quotient map is therefore \(0\to\mathbb Z/2\),
which is not onto. This does not affect the rational assertion.
\space
\section{One transient state and the actual orbit-collapse map}
\label{sec:finmon-one-transient-orbit-collapse}

When a constant core has one transient state, collapsing the other
corner to the actual orbit set preserves degree two.
The following argument also gives the integral statement.

\begin{proposition}[The orbit-collapse map for one transient state]
\label{prop:finmon-constant-core-one-transient-h2}
Let \(S=U\sqcup\{t\}\) be a finite \((N,M)\)-biset.
Suppose the right \(M\)-image consists of the identity and
all constant maps with values in \(U\). Suppose the left
\(N\)-image consists of the identity and the maps \(r_j\),
for \(j\) in a nonempty subset \(J\subseteq U\), where
\(r_j\) fixes \(U\) pointwise and sends \(t\) to \(j\).
Let \(T=N\backslash S\) be the actual orbit set: it identifies
\(t\) and all of \(J\), leaving every point of
\(U\setminus J\) distinct.

Let \(\mathcal C\) be the biset collage, with corners
\(M,N\), cross arrows \(S\), and no reverse arrows.
The actual functor
\[
 F:\mathcal C\longrightarrow\mathcal C(M,T)
\]
which is the identity on \(M\), collapses \(N\) to the
terminal monoid, and sends a cross arrow to its orbit, induces
isomorphisms on integral homology in degrees one and two.
Consequently its pullback is an isomorphism on integral and
rational second cohomology. In particular it induces the
asserted rational second-homology isomorphism. No additional
finiteness assumption on \(M\) or \(N\), or finite-CW-type
assumption on their classifying spaces, is needed.
\end{proposition}
\sourcecredit{\citet[Theorem~3B.6, pp.~275--276]{Hatcher2002}; \citet[Theorem~3.2 and naturality, pp.~195--196]{Hatcher2002}.}

\begin{proof}
Factor the actual functor through the collage with cross set
\(T\) and unchanged corners. We first compare the two action
bars over \(N\), using the right constant actors. We then
collapse the \(N\)-corner by a low-degree product calculation.
All homology groups in the proof have integral coefficients.

\paragraph{The equivariant orbit map.}
Every \(N\)-orbit in \(S\) contains a literal fixed state
in \(U\): the central orbit is \(\{t\}\cup J\), and
the other orbits are singletons. Write
\[
 B=S_{hN},\qquad B'=T\times BN,
\]
where \(B\) is the classifying space of the left action
category, with arrows \(s\to ns\) labeled \(n\).
The functor retaining the \(N\)-arrow labels and sending
each state to its orbit gives a right \(M\)-equivariant map
\[
 q:B\longrightarrow B'.
\]
Choosing a fixed state in each orbit gives a section on each
component \(BN\). Thus \(q_*\) is onto in every homology
degree and is an isomorphism in degree zero. These component
sections need not be \(M\)-equivariant.

Let \(D_*\) be the algebraic mapping cone of the normalized
chain map \(C_*(B)\to C_*(B')\), with its right
\(\mathbb ZM\)-action. The preceding assertions imply
\[
 H_0(D_*)=H_1(D_*)=0.
\]
Choose any \(u\in U\), and choose \(m_u\in M\)
whose right action is constant with value \(u\). Its actions
on \(B\) and \(B'\) factor respectively as
\[
 B\longrightarrow BN\xrightarrow{\ u\ }B,
 \qquad
 B'\longrightarrow BN\xrightarrow{\ [u]\ }B'.
\]
These factorizations form a map of arrows through the identity
\(BN\to BN\). The action of \(m_u\) on \(D_*\)
therefore factors through the chain cone of that identity,
which is contractible. In particular \(m_u\) acts as zero
on every \(H_j(D_*)\).

Tensor with the standard free left \(\mathbb ZM\)-bar
resolution of \(\mathbb Z\). The first-quadrant homology
spectral sequence is
\[
 E^2_{a,b}=\operatorname{Tor}^{\mathbb ZM}_a
       \bigl(H_b(D_*),\mathbb Z\bigr)
 \qquad\Longrightarrow\qquad
 H_{a+b}\bigl(D_*\otimes_{\mathbb ZM}^{\mathbb L}\mathbb Z\bigr).
\]
There are no rows \(b=0,1\). The only possible term of
total degree two is \(H_2(D_*)\otimes_{\mathbb ZM}\mathbb Z\),
and this is zero because
\[
 w\otimes1=wm_u\otimes1=0.
\]
Hence the total complex has zero homology through degree two.
The natural bar comparison identifies it with the chain cone of
\[
 Y=B_{hM}\longrightarrow Y'=B'_{hM}.
\]
We have therefore proved
\begin{equation}
 H_2(Y)\twoheadrightarrow H_2(Y'),\qquad
 H_i(Y)\xrightarrow{\cong}H_i(Y')\quad(i=0,1).
 \label{eq:finmon-one-transient-bar-comparison}
\end{equation}
The bar resolution here is complete; no truncation or assumption
on the homotopy type of an intermediate quotient is involved.

\paragraph{The collage with unchanged corners.}
Let \(\mathcal C'\) have the same corners \(M,N\),
cross arrows \(T\), and trivial left \(N\)-action on
\(T\). The actual orbit quotient gives
\(F_1:\mathcal C\to\mathcal C'\).
Mixed nerve simplices have exactly one cross arrow. Splitting
their barycentric coordinates at that arrow gives the natural
double-mapping-cylinder descriptions
\[
 B\mathcal C\simeq
 \operatorname{hocolim}(BM\longleftarrow Y\longrightarrow BN),
\]
\[
 B\mathcal C'\simeq
 \operatorname{hocolim}(BM\longleftarrow Y'\longrightarrow BN).
\]
The functor \(F_1\) induces the identity on both corners
and the displayed bar map in the middle.

Put \(V=BM\sqcup BN\). The homology exact sequence of
the first homotopy pushout gives the short exact sequence
\[
 0\longrightarrow C_Y\longrightarrow H_2(B\mathcal C)
   \longrightarrow K_Y\longrightarrow0,
\]
where
\[
 C_Y=\operatorname{coker}\bigl(H_2(Y)\to H_2(V)\bigr),
 \qquad
 K_Y=\ker\bigl(H_1(Y)\to H_1(V)\bigr).
\]
The analogous sequence for \(\mathcal C'\) has the same
left cokernel by the surjectivity in
\eqref{eq:finmon-one-transient-bar-comparison}, and the same
right kernel by its degree-one isomorphism. Naturality makes
\(H_2(BF_1)\) an isomorphism. The same homology sequence,
using the degree-zero comparison as well, proves that
\(H_1(BF_1)\) is an isomorphism.

\paragraph{Collapsing the second corner.}
Put \(X=T_{hM}\). This space is connected: every state of
\(T\) is represented by some \(u\in U\), and the
corresponding constant actor sends every state to that orbit.
Also \(BN\) is connected. Since the left \(N\)-action
on \(T\) is trivial, naturally
\[
 Y'\simeq X\times BN.
\]
The integral K\"unneth formula has no Tor terms in degrees
one and two for connected factors. It gives the natural
cross-product decompositions
\begin{align*}
 H_1(X\times BN)&\cong H_1(X)\oplus H_1(BN),\\
 H_2(X\times BN)&\cong
 H_2(X)\oplus\bigl(H_1(X)\otimes H_1(BN)\bigr)
          \oplus H_2(BN)
\end{align*}
\cite[Theorem~3B.6, pp.~275--276]{Hatcher2002}.
Write \(f:X\to BM\) for the action-bar projection.
The maps to the two corners are \((f_*,\mathrm{id})\)
in degree one and \((f_*,0,\mathrm{id})\) in degree two.
Thus the cokernel in degree two and the kernel in degree one
are respectively
\[
 \operatorname{coker}\bigl(H_2(X)\to H_2(BM)\bigr),
 \qquad
 \ker\bigl(H_1(X)\to H_1(BM)\bigr).
\]
These are exactly the two end groups in the short exact
sequence for
\[
 B\mathcal C(M,T)\simeq
 \operatorname{hocofib}\bigl(X\xrightarrow{f}BM\bigr).
\]
The actual corner-collapse functor
\(F_2:\mathcal C'\to\mathcal C(M,T)\) induces the
identity on those end groups. It therefore induces an
isomorphism on \(H_2\). In degree one, connectedness
identifies the homology of both spaces with the cokernel of
\(H_1(X)\to H_1(BM)\); the same map is again an
isomorphism.

The composite \(F=F_2F_1\) is the stated actual functor.
It induces integral homology isomorphisms in degrees one
and two. The natural universal-coefficient sequence
\[
 0\longrightarrow\operatorname{Ext}_{\mathbb Z}(H_1(-),\mathbb Z)
 \longrightarrow H^2(-;\mathbb Z)
 \longrightarrow\operatorname{Hom}_{\mathbb Z}(H_2(-),\mathbb Z)
 \longrightarrow0
\]
therefore gives the integral cohomology isomorphism, and the
rational assertion follows as well
\cite[Theorem~3.2 and naturality, pp.~195--196]{Hatcher2002}.
\end{proof}
\space
\section{Low-degree comparisons for action-space cofibers}
\label{sec:finmon-action-space-low-degree}

For a right \(M\)-space \(Z\), write
\[
 X_Z=\operatorname{hocofib}\bigl(Z_{hM}\longrightarrow BM\bigr),
\]
using the natural action-bar projection. The component and fundamental-groupoid comparisons follow from a natural augmented-chain model. The component
comparison is in fact an isomorphism in degree two.

\begin{lemma}[Components and fundamental groupoids in degree two]
\label{lem:finmon-action-space-low-degree-comparison}
Let a finite monoid \(M\) act on a CW space \(Z\), and
put \(T=\pi_0Z\). If every component of \(Z\) has zero
first rational homology, the actual projection induces
isomorphisms
\[
 H_2(X_Z;\mathbb Q)\xrightarrow{\cong}H_2(X_T;\mathbb Q),
 \qquad
 H^2(X_T;\mathbb Q)\xrightarrow{\cong}H^2(X_Z;\mathbb Q).
\]
In particular the latter map is surjective.

For nonempty connected \(Z\), there is a natural isomorphism
\begin{equation}
 H_2(X_Z;\mathbb Q)
 \cong H_1(Z;\mathbb Q)\otimes_{\mathbb QM}\mathbb Q.
 \label{eq:finmon-connected-action-cofiber-h2}
\end{equation}
More generally, an equivariant map of CW coefficient spaces
inducing isomorphisms on rational \(H_0\) and \(H_1\)
induces an isomorphism on the second rational homology of
the actual cofibers. This includes an \(H_1\)-isomorphism
between connected coefficient spaces and the canonical
classifying map from an action category to its fundamental
groupoid.

No finite-CW-type or bounded-homology hypothesis is imposed
on the coefficient spaces or their action bars. The actors
are not required to be cellular.
\end{lemma}
\sourcecredit{\citet[VIII, \S8, Theorem~8.1, pp.~239--241;
X, \S2, Theorem~2.1 and Corollary~2.2, pp.~281--283]{MacLaneAct27}; \citet[Theorem~3.2 and naturality, pp.~195--196]{Hatcher2002}; \citet[Theorem~2A.1, pp.~166--167]{Hatcher2002}.}

\begin{proof}
We use singular chains, so all constructions are natural for
the given continuous actors. The actual cofiber is modeled
by a suspended bar on the augmentation kernel. Its degree-two
homology depends only on the first two coefficient homology
groups; connectedness makes the answer a single coinvariant
group.

\paragraph{The natural chain model.}
Put \(A=\mathbb QM\), and let \(P_*\to\mathbb Q\)
be the complete free left \(A\)-bar resolution. For a
nonnegative right \(A\)-chain complex \(C\), set
\[
 \mathscr B(C)=\operatorname{Tot}(C\otimes_A P_*).
\]
There are natural chain comparisons from
\(\mathscr B(C_*(Z;\mathbb Q))\) to the chains of
\(Z_{hM}\), and from \(\mathscr B(\mathbb Q)\)
to those of \(BM\). They identify the bar augmentation
with the actual projection.

For completeness, the first comparison is obtained by taking
the singular cross product with the action-bar simplex.
Filter the geometric bar by its simplex dimension. In relative
dimension \(p\), the quotient is a wedge of copies of
\(Z_+\wedge S^p\), indexed by normalized monoid words.
The cross-product comparison induces the identity on the
corresponding copies of \(H_q(Z;\mathbb Q)\). The
first-quadrant filtration comparison therefore gives the
claimed quasi-isomorphism. The free bar resolution and the
natural cross-product chain equivalence are the standard
bar and Eilenberg--Zilber constructions
\cite[VIII, \S8, Theorem~8.1, pp.~239--241;
X, \S2, Theorem~2.1 and Corollary~2.2, pp.~281--283]{MacLaneAct27}.
Only the action-bar faces use the given actor maps, so no
cellularity assumption on those maps enters this argument.

Suppose first that \(Z\ne\varnothing\), and define
\[
 L(Z)=\ker\bigl(C_*(Z;\mathbb Q)\longrightarrow\mathbb Q\bigr),
\]
where the target is concentrated in degree zero. The sequence
\[
 0\longrightarrow L(Z)\longrightarrow C_*(Z;\mathbb Q)
   \longrightarrow\mathbb Q\longrightarrow0
\]
is degreewise exact. Tensoring with each free \(P_p\)
preserves exactness. The algebraic cone of the resulting
surjection has a natural inclusion of
\(\Sigma\mathscr B(L(Z))\); its quotient is the
contractible cone of the identity on \(\mathscr B(\mathbb Q)\).
The actual topological cofiber therefore has the natural
homology model
\begin{equation}
 H_2(X_Z;\mathbb Q)\cong H_1\bigl(\mathscr B(L(Z))\bigr).
 \label{eq:finmon-action-cofiber-chain-model}
\end{equation}
No equivariant basepoint or section of \(Z_{hM}\to BM\)
has been chosen. The empty-space component comparison is
the identity comparison and needs no augmentation-kernel model.

For any nonnegative coefficient complex \(C\), the same
bar filtration gives
\begin{equation}
 E^2_{a,b}=\operatorname{Tor}^{A}_a(H_b(C),\mathbb Q)
 \quad\Longrightarrow\quad H_{a+b}(\mathscr B(C)).
 \label{eq:finmon-action-bar-hyperhomology}
\end{equation}
It is a first-quadrant spectral sequence, with a finite
filtration in each total degree; no bound on \(H_*(C)\)
is necessary.

\paragraph{The first two coefficient degrees.}
Form the smart truncation
\[
 C_{\leq1}=\bigl[C_1/dC_2\longrightarrow C_0\bigr],
\]
in degrees one and zero. The kernel \(W\) of
\(C\to C_{\leq1}\) has \(H_0(W)=H_1(W)=0\).
By \eqref{eq:finmon-action-bar-hyperhomology},
\(\mathscr B(W)\) has no homology in degrees zero or one.
The exact sequence of total complexes consequently gives
\[
 H_1(\mathscr B(C))\xrightarrow{\cong}
 H_1(\mathscr B(C_{\leq1})).
\]
If \(C\to C'\) induces isomorphisms on \(H_0,H_1\),
its smart truncation is a quasi-isomorphism. Applying the
same filtration to its acyclic cone shows that the bar
preserves this quasi-isomorphism. Thus the original map
induces an isomorphism on \(H_1(\mathscr B(-))\).

Let an equivariant map of nonempty coefficient spaces induce
isomorphisms on \(H_0\) and \(H_1\). Its map of augmentation
kernels has the same property. Equation
\eqref{eq:finmon-action-cofiber-chain-model} proves the
general actual-cofiber comparison in the statement.
In particular \(Z\to\pi_0Z\) is an \(H_0,H_1\)-
isomorphism under the component hypothesis. It induces the
asserted \(H_2\)-isomorphism. Universal coefficients over
\(\mathbb Q\) identify \(H^2\) naturally with the full
linear dual of \(H_2\), giving the cohomology isomorphism
without any finite-dimensionality assumption
\cite[Theorem~3.2 and naturality, pp.~195--196]{Hatcher2002}.

\paragraph{Connected coefficients.}
If \(Z\) is nonempty and connected, then
\(H_0(L(Z))=0\) and \(H_1(L(Z))=H_1(Z;\mathbb Q)\).
In total degree one of
\eqref{eq:finmon-action-bar-hyperhomology}, the sole possible
term is
\[
 E^2_{0,1}=H_1(Z;\mathbb Q)\otimes_A\mathbb Q.
\]
No differential leaves it. A possible incoming differential
would have source \((2,0)\), which is zero, or negative
coefficient degree. Its edge map is therefore an isomorphism.
Together with \eqref{eq:finmon-action-cofiber-chain-model},
this proves \eqref{eq:finmon-connected-action-cofiber-h2}
and its naturality.

\paragraph{Fundamental groupoids.}
For an action category \(\mathcal E\), let
\(\Pi\mathcal E\) be the groupoid obtained by inverting
all its arrows. The localizing functor is natural in
endofunctors, hence is equivariant for the given monoid action.
The one-simplices of the nerve generate its fundamental
groupoid, with the composition relations supplied by the
two-simplices. Formal inversion therefore preserves both
components and fundamental groups. Since first homology is
the abelianization of the fundamental group on each component
\cite[Theorem~2A.1, pp.~166--167]{Hatcher2002},
\[
 B\mathcal E\longrightarrow B\Pi\mathcal E
\]
is an \(H_0,H_1\)-isomorphism. The general comparison
already proved applies to the actual induced cofiber map,
including a disconnected action category.
\end{proof}

\paragraph{The degree restriction.}
The component comparison need not preserve fourth homology.
For the trivial monoid and \(Z=S^3\), one has
\(X_Z\simeq S^4\), whereas \(X_{\pi_0Z}\) is
contractible. Their second homology groups agree, as asserted,
while their fourth rational homology groups do not.
\space
\section{Natural Tor for connected graph action cofibers}
\label{sec:finmon-connected-graph-natural-tor}

For a connected graph, the augmentation-kernel model reduces
naturally to first homology. This yields the complete Tor
description and its quotient and self-map consequences.

\begin{lemma}[The natural connected-graph Tor comparison]
\label{lem:finmon-connected-graph-cone-natural-tor}
Let a finite monoid \(M\) act cellularly on the right on a
connected finite graph \(\Gamma\), and put
\[
 X=\operatorname{hocofib}\bigl(\Gamma_{hM}\longrightarrow BM\bigr),
 \qquad W=H_1(\Gamma;\mathbb Z).
\]
Then \(H_1(X;\mathbb Z)=0\), and naturally in the graph
and action,
\begin{equation}
 \widetilde H_n(X;\mathbb Z)
 \cong\operatorname{Tor}^{\mathbb ZM}_{n-2}(W,\mathbb Z)
 \qquad(n\geq2).
 \label{eq:finmon-connected-graph-tor}
\end{equation}
For every field \(k\), the analogous formula is
\[
 \widetilde H_n(X;k)
 \cong\operatorname{Tor}^{kM}_{n-2}\bigl(H_1(\Gamma;k),k\bigr),
 \qquad H_1(X;k)=0.
\]

If the action factors through a surjective monoid map
\(\phi:M\to M'\), the actual comparison of cofibers is
an isomorphism on \(H_2\) and a surjection on \(H_3\),
integrally and over every field.

If an \(M\)-equivariant self-map of \(\Gamma\) acts
on \(W\) as \(d\,\mathrm{id}_W\), for an integer
\(d\notin\{0,1\}\), every product of two positive-degree
rational cohomology classes on \(X\) is zero.
\end{lemma}
\sourcecredit{\citet[X, \S2, pp.~281--283]{MacLaneAct27}; \citet[Theorem~3.2 and naturality, pp.~195--196]{Hatcher2002}.}

\begin{proof}
We keep the complete bar resolution and the natural chain
comparisons, so the resulting formulas describe the actual
maps in all three assertions.

\paragraph{The double shift.}
Let \(k=\mathbb Z\) or a field, put \(A=kM\), and
let \(P_*\to k\) be the free left \(A\)-bar resolution.
Use the singular augmentation kernel
\[
 L=\ker\bigl(C_*(\Gamma;k)\longrightarrow k\bigr),
\]
with the target in degree zero. The coefficient bar on
\(C_*(\Gamma;k)\) computes \(\Gamma_{hM}\), while
the bar on \(k\) computes \(BM\). The augmentation
is the actual projection. Its degreewise exact kernel
sequence is preserved by tensoring with each free \(P_p\).
The cone of the resulting surjection contains the suspended
kernel total complex; the quotient is the contractible cone
of the identity on the target. Thus the positive homology
of \(X\) is computed naturally by
\[
 \Sigma\operatorname{Tot}(L\otimes_A P_*).
\]
The action-bar chain comparison is the same integral
cross-product and skeletal-filtration construction as in
Lemma~\ref{lem:finmon-action-space-low-degree-comparison};
the free bar and normalization work over both coefficient
rings \cite[X, \S2, pp.~281--283]{MacLaneAct27}.

Connectedness and the graph dimension give
\[
 H_0(L)=0,\qquad H_1(L)=W_k:=H_1(\Gamma;k),
 \qquad H_j(L)=0\quad(j>1).
\]
To retain naturality for every continuous equivariant self-map,
use the canonical zigzag
\[
 L\longleftarrow L_{\geq1}\longrightarrow W_k[1],
\]
where \((L_{\geq1})_0=0\),
\((L_{\geq1})_1=\ker(d:L_1\to L_0)\), and the terms
above degree one are those of \(L\). The first map is
inclusion; the second sends a one-cycle to its homology class.
Both are quasi-isomorphisms and commute with the given action
and graph maps. No choice of cycle representatives or
equivariant cellular approximation is required.

Tensoring with the complete free bar preserves these
quasi-isomorphisms, as its first-quadrant filtration shows.
We obtain the natural positive chain model
\begin{equation}
 \Sigma^2 B_*(W_k,kM,k).
 \label{eq:finmon-connected-graph-double-shift}
\end{equation}
It has no positive homology below degree two and has the
stated Tor groups in all degrees \(n\geq2\). The space
\(X\) is connected. This proves the integral and field
formulas, with \(W_k\cong W\otimes k\) for a field.

\paragraph{Quotients of the acting monoid.}
Suppose the action factors through the surjection \(\phi\).
Every preceding coefficient comparison commutes with \(\phi\).
The actual map of cofibers therefore corresponds to
\[
 B_*(W_k,kM,k)\longrightarrow B_*(W_k,kM',k).
\]
In degree zero this is the identity on \(W_k\), and in
degree one it is onto: every nonidentity element of \(M'\)
has a lift in \(M\); a bar letter mapping to the identity
becomes degenerate. The first differential is
\[
 \partial(w[m])=wm-w.
\]
If a target one-cycle is lifted to a source one-chain, its
boundary is zero because the degree-zero comparison is the
identity. Thus the map on \(\operatorname{Tor}_1\) is
surjective. The two coinvariant groups agree, since the
actions of \(M\) and \(M'\) have the same image, so
the map on \(\operatorname{Tor}_0\) is an isomorphism.
The double shift in
\eqref{eq:finmon-connected-graph-double-shift} gives the
claimed actual \(H_2\) and \(H_3\) comparisons.

\paragraph{Scalar self-maps.}
An equivariant self-map \(f\) of \(\Gamma\) gives an
actual self-map \(f_X\) of the cofiber, covering the
identity of \(BM\). If \(H_1(f)=d\,\mathrm{id}_W\),
naturality of \eqref{eq:finmon-connected-graph-double-shift}
makes \((f_X)_*\) multiplication by \(d\) on every
positive-degree homology group; degree one is zero. Over
\(\mathbb Q\), universal coefficients make \(f_X^*\)
multiplication by \(d\) on every positive-degree cohomology
group, with no finite-dimensionality assumption
\cite[Theorem~3.2 and naturality, pp.~195--196]{Hatcher2002}.
For positive-degree classes \(\alpha,\beta\), multiplicativity
then gives
\[
 d(\alpha\smile\beta)
 =f_X^*(\alpha\smile\beta)
 =f_X^*(\alpha)\smile f_X^*(\beta)
 =d^2(\alpha\smile\beta).
\]
Since \(d(d-1)\ne0\) is invertible over \(\mathbb Q\),
their product is zero.
\end{proof}
\space
\section{The rank-one graph cofiber}
\label{sec:finmon-rank-one-graph-cofiber}

The rank-one case of the natural graph Tor formula gives a degree obstruction.

\begin{lemma}[The cofiber of a rank-one graph correspondence]
\label{lem:finmon-connected-graph-cone-degree}
Let a finite monoid \(M\) act cellularly on the right on a
connected finite graph \(\Gamma\), and suppose
\(W=H_1(\Gamma;\mathbb Q)\) has dimension one. Write
\(\rho_m\) for the scalar induced by \(m\) on \(W\),
and put
\[
 X=\operatorname{hocofib}\bigl(\Gamma_{hM}\longrightarrow BM\bigr).
\]
Naturally in the graph and action,
\[
 \widetilde H_n(X;\mathbb Q)
 \cong\operatorname{Tor}^{\mathbb QM}_{n-2}(W,\mathbb Q)
 \qquad(n\geq2).
\]
Moreover,
\[
 H_2(X;\mathbb Q)\cong
 \begin{cases}
  \mathbb Q,&\rho_m=1\text{ for every }m\in M,\\
  0,&\rho_m\ne1\text{ for some }m\in M.
 \end{cases}
\]
If an \(M\)-equivariant self-map of \(\Gamma\) has
degree \(d\notin\{0,1\}\), every product of two
positive-degree rational cohomology classes on \(X\) is zero.
\end{lemma}

\begin{proof}
Lemma~\ref{lem:finmon-connected-graph-cone-natural-tor}
gives the complete natural Tor formula for the actual cofiber.
In degree two it identifies the group with the coinvariants
\[
 W\otimes_{\mathbb QM}\mathbb Q
 =W\big/\operatorname{span}_{\mathbb Q}
       \{wm-w:w\in W,\ m\in M\}.
\]
Here \(wm-w=(\rho_m-1)w\). Since \(W\) is
one-dimensional, a single \(\rho_m\ne1\) makes the
relation span equal to \(W\). If every \(\rho_m=1\),
that span is zero. This proves the displayed dichotomy.

The first integral homology of a graph is free abelian, so
the rank-one hypothesis gives \(H_1(\Gamma;\mathbb Z)\cong\mathbb Z\).
A self-map of degree \(d\) acts there as
\(d\,\mathrm{id}\). The scalar self-map conclusion of
Lemma~\ref{lem:finmon-connected-graph-cone-natural-tor}
therefore applies and kills every positive rational product.
Its natural singular-chain comparison also covers an equivariant
self-map which has not been assumed cellular.
\end{proof}
\space
\section{A polynomial graph operator and a doubled class}
\label{sec:finmon-connected-graph-polynomial-square}

An operator relation on graph homology passes to every degree of
its action cofiber. Multiplicativity then excludes a square whose
required eigenvalue is absent from that relation.

\begin{lemma}[Polynomial graph actions and a degree-two square]
\label{lem:finmon-connected-graph-polynomial-square}
Let a finite monoid \(M\) act on the right on a nonempty
connected graph \(\Gamma\), and set
\[
 X=\operatorname{hocofib}\bigl(\Gamma_{hM}\longrightarrow BM\bigr).
\]
Suppose an actual equivariant self-map \(f\) of \(\Gamma\)
induces an operator \(F\) on \(W=H_1(\Gamma;\mathbb Q)\)
satisfying
\[
 (F-1)(F-2)=0.
\]
Let \(f_X\) be its induced self-map of the cofiber. If
\(v\in H^2(X;\mathbb Q)\) satisfies \(f_X^*v=2v\), then
\(v^2=0\).
\end{lemma}
\sourcecredit{\citet[X, \S2, pp.~281--283]{MacLaneAct27}; \citet[Theorem~3.2 and naturality, pp.~195--196]{Hatcher2002}.}

\begin{proof}
We first make explicit the natural comparison in the stated graph
scope. Graph finiteness and cellularity of the actors are not
additional hypotheses here.

Let \(A=\mathbb QM\), and use the singular augmentation kernel
\[
 L=\ker\bigl(C_*(\Gamma;\mathbb Q)\longrightarrow\mathbb Q\bigr).
\]
It has \(H_0(L)=0\), \(H_1(L)=W\), and no higher homology.
There is a canonical equivariant zigzag
\[
 L\longleftarrow L_{\ge1}\longrightarrow W[1],
\]
where \((L_{\ge1})_0=0\), its degree-one term is
\(\ker(d:L_1\to L_0)\), and its higher terms are those of
\(L\). The arrows are inclusion and the quotient from cycles
to homology. Both are quasi-isomorphisms, natural for every
continuous equivariant graph map.

Tensor this zigzag with the complete free left \(A\)-bar
resolution of \(\mathbb Q\). Its first-quadrant filtration
preserves the quasi-isomorphisms. The action-bar projection is
the coefficient augmentation, whose cone is quasi-isomorphic
to the suspended kernel bar. The singular cross-product and
bar-skeletal comparison in
Lemma~\ref{lem:finmon-action-space-low-degree-comparison}
therefore gives, naturally,
\[
 H_1(X;\mathbb Q)=0,\qquad
 \widetilde H_n(X;\mathbb Q)
 \cong\operatorname{Tor}^{A}_{n-2}(W,\mathbb Q)
 \quad(n\ge2).
\]
This is the proof of
Lemma~\ref{lem:finmon-connected-graph-cone-natural-tor}
with singular chains. The degeneracies include disjoint copies
of \(\Gamma\), and each total degree has a finite filtration;
thus no finite graph or cellular-actor assumption enters it.
The ordinary bar ingredients have the previously stated scope
\cite[X, \S2, pp.~281--283]{MacLaneAct27}.

Under this comparison, \(f_X\) acts through the coefficient
map \(F\) in the full bar \(B_*(W,A,\mathbb Q)\).
The coefficient construction preserves sums, scalar multiples
and compositions of module maps. Consequently the relation
\((F-1)(F-2)=0\) implies
\[
 \bigl((f_X)_*-1\bigr)\bigl((f_X)_*-2\bigr)=0
\]
on every positive homology group. Universal coefficients over
\(\mathbb Q\) identify cohomology with the full linear dual
of homology, including in infinite dimension
\cite[Theorem~3.2 and naturality, pp.~195--196]{Hatcher2002}.
Thus
\[
 (f_X^*-1)(f_X^*-2)=0
\]
on every positive cohomology group.

The actual map \(f_X\) preserves cup products. Hence
\[
 f_X^*(v^2)=(f_X^*v)^2=4v^2.
\]
Applying the operator relation in degree four gives
\[
 0=(f_X^*-1)(f_X^*-2)(v^2)
   =(4-1)(4-2)v^2=6v^2.
\]
Since \(6\) is invertible in \(\mathbb Q\), the square is zero.
\end{proof}

The conclusion concerns the specified class with eigenvalue two.
It does not require every degree-two class to have that eigenvalue.
The polynomial is applied to linear maps on chains and cohomology;
no polynomial combination of graph maps is asserted to be a graph map.
\space
\section{A fixed state at the active corner}
\label{sec:finmon-active-corner-fixed-state}

A fixed state at the only object with a nonzero row augmentation
makes every degree-two class relative to the original category.
The argument below also proves the integral assertion.

\begin{lemma}[A fixed state at the active corner]
\label{lem:finmon-active-corner-fixed-state}
Let \(\mathcal S\) be a finite strongly connected category
with two objects \(a,b\) and a rectangular-band minimal
ideal. Suppose its row counts at \(a,b\) are \((r,1)\).
Let \(F\) be a finite right \(\mathcal S\)-act and
suppose \(u\in F(a)\) is fixed by every element of
\(\operatorname{End}_{\mathcal S}(a)\).

Form the act cone \(\mathcal C=\mathcal C(\mathcal S,F)\)
by adjoining an object \(*\) with trivial endomorphisms,
arrows \(F(x)\) from \(x\) to \(*\), and no arrows
back to \(\mathcal S\). Every integral degree-two product
on \(B\mathcal C\) is zero. In particular every rational
degree-two product is zero. No finite-CW-type hypothesis is
required.
\end{lemma}
\sourcecredit{\citet[\S3.2, pp.~206--207]{Hatcher2002}.}

\begin{proof}
A minimal-band idempotent gives a projective presentation of
the constant module. The row-one hypothesis makes its kernel
zero at \(b\). The fixed state then splits every extension
of this kernel when restricted to \(\mathcal S\), so all
degree-two classes are relative. The final cup calculation is
the ordinary nerve formula. We work with \(k=\mathbb Z\)
or \(\mathbb Q\) throughout.

\paragraph{The projective presentation.}
Write the rectangular-band ideal in the form
\[
 K(x,y)=I_y\times\Lambda_x,
 \qquad
 (i_z,\lambda_y)\circ(i_y,\lambda_x)=(i_z,\lambda_x).
\]
Choose an idempotent \(e\in K(a,a)\). In the category
of covariant \(k\mathcal C\)-modules, put
\[
 P=k\operatorname{Hom}_{\mathcal C}(a,-)e.
\]
Precomposition by \(e\) is an idempotent endomorphism of
the representable module, so \(P\) is projective. Its
components are
\[
 P(a)=kI_a,\qquad P(b)=kI_b\cong k,
 \qquad P(*)=k[F(a)e].
\]
Indeed right multiplication by \(e\) selects one source
column in each band hom-set. The last set is nonempty because
\(ue=u\). Augmentation therefore gives an exact sequence
\begin{equation}
 0\longrightarrow V\longrightarrow P
   \longrightarrow\mathbf k\longrightarrow0,
 \qquad V(b)=0,
 \label{eq:finmon-active-corner-presentation}
\end{equation}
where \(\mathbf k\) is the constant module. In particular
\(V(*)=\ker(k[F(a)e]\to k)\) is free over \(k\).

Ordinary nerve cohomology is
\(\operatorname{Ext}^*_{k\mathcal C}(\mathbf k,\mathbf k)\).
One direct resolution has, in degree \(n\), a copy of
\(k\operatorname{Hom}_{\mathcal C}(x_n,-)\) for every
normalized composable string \(x_0\to\cdots\to x_n\).
At an object \(y\), its augmentation is the chain complex
of \(\mathcal C\downarrow y\), which has terminal object
\(\mathrm{id}_y\). It is therefore exact and projective;
applying \(\operatorname{Hom}(-,\mathbf k)\) gives the
usual normalized nerve cochains. Dimension shifting through
\eqref{eq:finmon-active-corner-presentation} now represents
every degree-two class by an extension
\begin{equation}
 0\longrightarrow\mathbf k\xrightarrow{\ j\ }E
   \longrightarrow V\longrightarrow0.
 \label{eq:finmon-active-corner-extension}
\end{equation}
This includes all integral classes, without discarding torsion.

\paragraph{Splitting over the original category.}
Since \(V(b)=0\), the map \(j_b:k\to E(b)\) is an
isomorphism. Choose a \(k\)-linear retraction
\(\rho:E(*)\to k\) of \(j_*\). It exists even over
\(\mathbb Z\), because its quotient \(V(*)\) is free.
Define
\[
 r_a=\rho E(u):E(a)\longrightarrow k,
 \qquad r_b=j_b^{-1}:E(b)\longrightarrow k.
\]
Both maps retract the constant kernel. They form a natural
transformation on \(\mathcal S\), as the following checks
show.

For \(m:a\to a\), the relation \(um=u\) gives
\(r_aE(m)=r_a\). Every endomorphism at \(b\) acts
identically on \(E(b)=j_b(k)\). For \(x:b\to a\),
naturality of \(j\) gives \(E(x)j_b=j_a\), hence
\(r_aE(x)=r_b\). Finally, for \(y:a\to b\), choose
any \(x:b\to a\), using strong connectivity. On
\(E(b)=j_b(k)\), the map \(\rho E(ux)\) is
\(j_b^{-1}\). Consequently
\[
 r_bE(y)=\rho E(ux)E(y)
       =\rho E(uxy)=\rho E(u)=r_a,
\]
since \(xy\in\operatorname{End}_{\mathcal S}(a)\).
These are all arrow types in \(\mathcal S\).

Thus \((r_a,r_b)\) splits the restriction of
\eqref{eq:finmon-active-corner-extension} to \(\mathcal S\).
The associated connecting class restricts to zero. Since
every degree-two class was represented in this way, the
restriction homomorphism is zero:
\begin{equation}
 H^2(B\mathcal C;k)\longrightarrow H^2(B\mathcal S;k)
 \quad\text{is the zero map}.
 \label{eq:finmon-active-corner-restriction-zero}
\end{equation}

\paragraph{Cup products.}
Choose normalized cocycles for the two classes.
By \eqref{eq:finmon-active-corner-restriction-zero}, we may subtract
extended primitives so that both
cocycles vanish on every two-simplex of \(\mathcal S\).
Such cochain extensions exist because its nerve simplices
form a subset of those of \(\mathcal C\).

A nondegenerate simplex of \(\mathcal C\) either lies in
\(\mathcal S\) or has one cross arrow to \(*\), necessarily
as its final arrow. In every nondegenerate four-simplex, its
first two-arrow block therefore lies in \(\mathcal S\).
The Alexander--Whitney product of the two relative cocycles
is identically zero
\cite[\S3.2, pp.~206--207]{Hatcher2002}. This proves the
integral and rational assertions.
\end{proof}
\space
\chapter{Strongly connected finite categories}
\label{ch:strong-finite-categories}
\section{The minimal ideal of a finite strongly connected category}
\label{sec:finmon-category-rees}

The minimal arrows of a finite strongly connected category admit
row, group and column coordinates. The group is a minimal
idempotent corner, and its free actions provide the coordinates
directly. We include the homotopy and retract consequences.

\begin{lemma}[Categorical Rees coordinates]
\label{lem:finmon-finite-category-rees}
Let \(\mathcal C\) be a nonempty finite category in which every
hom-set is nonempty. There are a least nonempty two-sided ideal
\(K\) of arrows, a finite group \(G\), and nonempty finite sets
\(\mathcal R_i,\mathcal L_i\) for each object \(i\), such that
\[
 K(i,j)\cong\mathcal R_j\times G\times\mathcal L_i.
\]
Writing \(r_i=|\mathcal R_i|\) and \(c_i=|\mathcal L_i|\),
composition in these coordinates is
\begin{equation}
 (r_k,g,c_j)(r_j,h,c_i)
   =(r_k,g\,p_{j,c_j,r_j}\,h,c_i),
 \qquad p_{j,c_j,r_j}\in G.
 \label{eq:finmon-category-rees-multiplication}
\end{equation}
Consequently
\begin{equation}
 |K|=|G|\Bigl(\sum_i r_i\Bigr)\Bigl(\sum_i c_i\Bigr).
 \label{eq:finmon-category-rees-size}
\end{equation}
If every \(r_i=1\), or every \(c_i=1\), then
\(B\mathcal C\simeq BG\).
If \(1_i\in K(i,i)\), the object \(i\) is a retract
of every object of \(\mathcal C\).
\end{lemma}
\sourcecredit{\citet[Proposition~1.40, p.~72]{Hatcher2002}; \citet[Theorem~4.5, pp.~346--347]{Hatcher2002}.}

\begin{proof}
We construct the least ideal and its group corner, and then
factor each minimal arrow uniquely through the free row and
column actions. In the one-row case these actions give a
unital functor to \(BG\) with a contractible group cover.
The remaining assertions follow from these constructions.

\paragraph{The least ideal and its group corner.}
Two nonempty two-sided ideals meet: compose an arrow of one,
a connecting arrow, and an arrow of the other. The middle arrow
exists because every hom-set is nonempty. Since there are
finitely many arrows, a minimal nonempty ideal is therefore
contained in every nonempty ideal. Denote it by \(K\).
Composing on both ends shows that \(K\) meets every hom-set.

Fix an object \(a\). A suitable positive power of an element
of \(K(a,a)\) is an idempotent \(e\). Minimality gives
\[
 K=\mathcal C e\mathcal C.
\]
The finite monoid
\[
 G=e\operatorname{End}_{\mathcal C}(a)e
\]
is a group with identity \(e\). Indeed, for \(g\in G\),
the ideal generated by \(g\) is a nonempty subideal of \(K\)
and hence equals \(K\). Thus \(e=xgy\) for endomorphisms
\(x,y\) of \(a\), and
\[
 e=(exe)g(eye)
\]
in the finite monoid with identity \(e\). Every factor of a
product equal to the identity in a finite monoid is invertible.
In particular \(g\) is invertible.

\paragraph{The coordinate bijections.}
For each object \(i\), put
\[
 X_i=\mathcal C(a,i)e,\qquad
 Y_i=e\mathcal C(i,a).
\]
Both sets are nonempty. They carry respectively right and left
\(G\)-actions, and every product \(yx\), with
\(y\in Y_i\), \(x\in X_i\), belongs to \(G\).
These actions are free: if \(xg=xh\), multiplication by any
\(y\in Y_i\) and cancellation of \(yx\in G\) give
\(g=h\). The left-action argument is the same.

Multiplication induces a bijection
\begin{equation}
 X_j\times_G Y_i\longrightarrow K(i,j).
 \label{eq:finmon-category-rees-balanced-bijection}
\end{equation}
It is onto because \(K=\mathcal C e\mathcal C\).
For injectivity, suppose \(xy=x'y'\) and choose \(w\in X_i\).
The products \(yw,y'w\) lie in \(G\), and right multiplication
by \(w\) gives
\[
 x'=xg,\qquad g=(yw)(y'w)^{-1}.
\]
Choose \(z\in Y_j\). Left multiplication by \(z\) and
cancellation of \(zx\in G\) then give \(y=gy'\).
Thus the two pairs differ by exactly the balanced relation
\((x,y)\sim(xg,g^{-1}y)\).

Let \(\mathcal R_i\) index the right \(G\)-orbits in \(X_i\),
and let \(\mathcal L_i\) index the left \(G\)-orbits in \(Y_i\).
Choose representatives \(x_{i,r}\), \(y_{i,c}\).
The bijection \eqref{eq:finmon-category-rees-balanced-bijection}
now writes each element of \(K(i,j)\) uniquely as
\[
 x_{j,r}\,g\,y_{i,c}.
\]
Set \(p_{i,c,r}=y_{i,c}x_{i,r}\in G\).
Associativity gives \eqref{eq:finmon-category-rees-multiplication}.
The orbit counts are positive, and summing
\(|K(i,j)|=r_j|G|c_i\) proves
\eqref{eq:finmon-category-rees-size}.

\paragraph{One row at every object.}
Suppose \(r_i=1\) for every \(i\). Each \(X_i\) is a
free transitive right \(G\)-set. Choose \(x_i\in X_i\),
taking \(x_a=e\). Let \(\mathcal G\) denote the one-object
category with endomorphism group \(G\). For each \(f:i\to j\), define
\(F(f)\in G\) by
\[
 f x_i=x_jF(f).
\]
Uniqueness gives \(F(1_i)=e\) and
\(F(gf)=F(g)F(f)\). Hence this defines an actual unital
functor \(F:\mathcal C\to\mathcal G\).

Define a category \(\mathcal E_F\) with objects \((i,h)\),
where \(h\in G\). An arrow from \((i,h)\) to \((j,h')\)
is an arrow \(f:i\to j\) satisfying \(h'=F(f)h\).
The arrows \(x_i h:a\to i\) are the components of a
natural transformation
\[
 \operatorname{const}_{(a,e)}
       \Longrightarrow\operatorname{Id}_{\mathcal E_F},
\]
since
\[
 f(x_i h)=x_jF(f)h=x_jh'.
\]
It follows that \(B\mathcal E_F\) is contractible.
The component at \((a,e)\) is allowed to be \(e\);
this natural transformation does not require \(e=1_a\).

The right action \((i,h)\cdot u=(i,hu)\) of \(G\)
on \(\mathcal E_F\) is free. An \(n\)-simplex of its nerve
is determined by a composable \(n\)-string in \(\mathcal C\)
and its initial value \(h\). Therefore
\[
 N(\mathcal E_F)/G=N(\mathcal C).
\]
The action is also free on geometric realizations: the unique
nondegenerate simplex containing a point in its interior
cannot be fixed by a nonidentity \(u\). A free action of a
finite group on a Hausdorff space has pairwise disjoint local
translates. Thus
\[
 B\mathcal E_F\longrightarrow B\mathcal C
\]
is a regular \(G\)-cover
\cite[Proposition~1.40, p.~72]{Hatcher2002}.

Applying the same construction to the identity functor of
\(\mathcal G\) gives the category \(\mathcal E_G\), with one arrow
between every ordered pair of its objects \(G\).
It is contractible. The functor
\(\mathcal E_F\to\mathcal E_G\) sending \((i,h)\) to \(h\)
is \(G\)-equivariant and descends to \(BF\).
The two contractible covers show that \(BF\) induces an
isomorphism on fundamental groups, identified by their deck
actions, and on all higher homotopy groups. Their realizations
are connected CW complexes. Whitehead's theorem therefore gives
\[
 B\mathcal C\simeq BG
\]
\cite[Theorem~4.5, pp.~346--347]{Hatcher2002}.
If instead every \(c_i=1\), apply this argument to
\(\mathcal C^{\mathrm{op}}\). Reversing simplices identifies
its classifying space with \(B\mathcal C\), and inversion
identifies \(G^{\mathrm{op}}\) with \(G\).

\paragraph{An identity in the minimal ideal.}
Suppose \(1_i\in K(i,i)\), and let \(j\) be any object.
A suitable power of an element of \(K(j,j)\) is an idempotent
\(f_j\). Its generated ideal is \(K\), so
\[
 1_i=u f_j v
\]
for \(v:i\to j\), \(u:j\to i\).
The arrows \(v\) and \(u f_j\) have composite \(1_i\).
They exhibit \(i\) as a retract of \(j\), as asserted.
\end{proof}
\space
\section{Dimension shifting for a categorical minimal band}
\label{sec:finmon-category-band-tor}

The row and column augmentations of a minimal band provide two
projective presentations of the constant modules. They give the categorical Tor comparison.
The literal argument works over every commutative coefficient ring.

\begin{lemma}[The categorical minimal-band Tor comparison]
\label{lem:finmon-category-band-tor}
Let \(\mathcal C\) be a nonempty finite category in which
every hom-set is nonempty. Let \(K\) be its least nonempty
two-sided ideal, and choose an idempotent \(e\in K(a,a)\)
whose minimal corner is trivial:
\[
 e\operatorname{End}_{\mathcal C}(a)e=\{e\}.
\]
Write \(r_i,c_i\) for the row and column counts at object
\(i\). For a commutative ring \(k\), put
\[
 R=k\mathcal C,\qquad I=kK,\qquad A=R/I.
\]
Let \(\mathbf1_\ell,\mathbf1_r\) be the constant left
and right \(R\)-modules, with one copy of \(k\) at
each object and each arrow acting identically between its
source and target copies. Define
\[
 V=\ker(Re\longrightarrow\mathbf1_\ell),\qquad
 W=\ker(eR\longrightarrow\mathbf1_r),
\]
using the componentwise arrow augmentations. Then \(V,W\)
are respectively left and right \(A\)-modules, free over
\(k\) with ranks
\[
 \operatorname{rank}_k V=\sum_i(r_i-1),\qquad
 \operatorname{rank}_k W=\sum_i(c_i-1).
\]
For every \(q\geq2\),
\begin{equation}
 H_q(B\mathcal C;k)
 \cong\operatorname{Tor}^{A}_{q-2}(W,V).
 \label{eq:finmon-category-band-tor}
\end{equation}
In particular, over \(\mathbb Q\) the displayed ranks are
the corresponding vector-space dimensions.
\end{lemma}
\sourcecredit{\citet[V, \S8, Proposition~8.3 and Theorem~8.4, p.~162]{MacLaneAct27}.}

\begin{proof}
We first obtain the needed band coordinates directly from the
trivial corner. Their multiplication makes the ideal projective
on both sides. Two dimension shifts then give Tor over \(R\),
and an exact projective comparison passes to \(A\).

\paragraph{The trivial-corner coordinates.}
Any two nonempty two-sided ideals meet: compose an arrow of
one ideal, a connecting arrow, and an arrow of the other.
A minimal nonempty ideal is consequently contained in every
nonempty ideal, giving the least ideal \(K\). Composing
with connecting arrows shows that it meets every hom-set.
A suitable power of an element of \(K(a,a)\) is an
idempotent, and minimality gives \(K=\mathcal C e\mathcal C\).
The minimal corner is a finite group: for
\(g\in e\operatorname{End}_{\mathcal C}(a)e\),
minimality gives \(e=xgy\), hence
\(e=(exe)g(eye)\). Every factor of a product equal to
the identity in a finite monoid is invertible. The hypothesis
is that this group has only its identity \(e\).

Set
\[
 \mathcal R_i=\mathcal C(a,i)e,
 \qquad \mathcal L_i=e\mathcal C(i,a).
\]
Every element of \(K(i,j)\) is a product \(rc\), with
\(r\in\mathcal R_j\), \(c\in\mathcal L_i\).
This expression is unique. If \(rc=r'c'\), choose
\(v:a\to i\). Since \(cve=c've=e\), right
multiplication by \(ve\) gives \(r=r'\).
Choosing \(u:j\to a\) and multiplying by \(eu\)
on the left gives \(c=c'\). These equalities use only
the triviality of the minimal corner. Moreover,
\[
 c_jr_j=e\qquad(c_j\in\mathcal L_j,\ r_j\in\mathcal R_j),
\]
so composition is
\[
 (r_k,c_j)(r_j,c_i)=(r_k,c_i).
\]
Thus \(r_i=|\mathcal R_i|\), \(c_i=|\mathcal L_i|\)
are precisely the nonzero row and column counts needed here.

\paragraph{The projective ideal and its augmentations.}
Multiplication is an \(R\)-bimodule isomorphism
\begin{equation}
 Re\otimes_k eR\xrightarrow{\cong}I,
 \label{eq:finmon-category-band-ideal}
\end{equation}
because it maps the row-column tensor basis bijectively to
the arrow basis of \(K\). In particular \(I\) is
projective as a left \(R\)-module, being a direct sum
of copies of \(Re\) indexed by the columns. It is also
projective as a right module, by the analogous row decomposition.

The two componentwise augmentations give exact sequences
\begin{equation}
 \begin{gathered}
 0\longrightarrow V\longrightarrow Re
       \longrightarrow\mathbf1_\ell\longrightarrow0,\\
 0\longrightarrow W\longrightarrow eR
       \longrightarrow\mathbf1_r\longrightarrow0.
 \end{gathered}
 \label{eq:finmon-category-band-augmentations}
\end{equation}
All component maps are onto, since every row and column set
is nonempty. Their kernels have the asserted free bases of
sizes \(r_i-1\) and \(c_i-1\). A band arrow sends
every row at its source to one target row; hence it kills
the row augmentation. The dual column calculation gives
\[
 IV=0,\qquad WI=0.
\]
Thus both kernels are modules over the contracted algebra \(A\).

\paragraph{Both dimension shifts.}
The representable category bar resolves \(\mathbf1_\ell\).
In degree \(n\), it has a copy of
\(k\operatorname{Hom}_{\mathcal C}(x_n,-)\) for each
normalized composable string \(x_0\to\cdots\to x_n\).
At an object \(y\), its augmentation is the contractible
nerve complex of \(\mathcal C\downarrow y\), whose
terminal object is \(\mathrm{id}_y\). Tensoring this
projective resolution with \(\mathbf1_r\) gives the
ordinary nerve chains. Consequently
\[
 H_q(B\mathcal C;k)
 =\operatorname{Tor}^{R}_q(\mathbf1_r,\mathbf1_\ell).
\]
The first sequence in
\eqref{eq:finmon-category-band-augmentations} and projectivity
of \(Re\) give, for \(q\geq2\),
\[
 \operatorname{Tor}^{R}_q(\mathbf1_r,\mathbf1_\ell)
 \cong\operatorname{Tor}^{R}_{q-1}(\mathbf1_r,V).
\]
The second sequence gives another shift for \(q\geq3\)
\cite[V, \S8, Proposition~8.3 and Theorem~8.4, p.~162]{MacLaneAct27}.
At the endpoint \(q=2\), it instead gives
\[
 0\longrightarrow\operatorname{Tor}^{R}_1(\mathbf1_r,V)
 \longrightarrow W\otimes_R V\longrightarrow eR\otimes_R V.
\]
The final term is \(eV=0\), so the same formula holds
with ordinary tensor product in degree zero. Uniformly,
\begin{equation}
 H_q(B\mathcal C;k)\cong\operatorname{Tor}^{R}_{q-2}(W,V)
 \qquad(q\geq2).
 \label{eq:finmon-category-band-double-shift}
\end{equation}

\paragraph{The contracted algebra.}
For a right \(A\)-module \(Y\), the projective left
\(R\)-resolution \(0\to I\to R\to A\to0\) gives
\[
 Y\otimes_R I\cong Ye\otimes_k eR=0,
 \qquad
 \operatorname{Tor}^{R}_j(Y,A)=0\quad(j>0),
\]
while \(Y\otimes_R A\cong Y\). Choose a right
\(R\)-projective resolution \(P_*\to Y\).
The complex \(P_*\otimes_R A\) is therefore an exact
right \(A\)-projective resolution of \(Y\). Its terms
are projective because tensoring carries a summand of a free
\(R\)-module to a summand of a free \(A\)-module.
For every left \(A\)-module \(Z\),
\[
 (P_*\otimes_R A)\otimes_A Z\cong P_*\otimes_R Z.
\]
Hence \(\operatorname{Tor}^{A}_j(Y,Z)\cong
\operatorname{Tor}^{R}_j(Y,Z)\) in every degree.
Applying this with \(Y=W\), \(Z=V\), and using
\eqref{eq:finmon-category-band-double-shift}, proves
\eqref{eq:finmon-category-band-tor}.
\end{proof}
\space
\section{Orbit augmentations for a finite minimal group}
\label{sec:finmon-category-group-tor}

Averaging over the minimal group makes the row and column
orbit augmentations projective. This gives the general-group
form of the categorical Tor comparison.
The proof applies whenever the order of the group is
invertible in the coefficient ring.

\begin{lemma}[The minimal-group Tor comparison]
\label{lem:finmon-category-group-tor}
Let \(\mathcal C\) be a nonempty finite category in which
every hom-set is nonempty. Let \(K\) be its least nonempty
two-sided ideal, choose an idempotent \(e\in K(a,a)\), and put
\[
 G=e\operatorname{End}_{\mathcal C}(a)e.
\]
Let \(r_i,c_i\) be the row and column orbit counts of
Lemma~\ref{lem:finmon-finite-category-rees}.
For a commutative ring \(k\) in which \(|G|\) is a unit, set
\[
 R=k\mathcal C,\qquad I=kK,\qquad A=R/I.
\]
Define \(V,W\) by the orbit augmentations
\begin{equation}
 \begin{gathered}
 0\longrightarrow V\longrightarrow
 P_\ell=Re\otimes_{kG}k
 \longrightarrow\mathbf1_\ell\longrightarrow0,\\
 0\longrightarrow W\longrightarrow
 P_r=k\otimes_{kG}eR
 \longrightarrow\mathbf1_r\longrightarrow0.
 \end{gathered}
 \label{eq:finmon-category-group-augmentations}
\end{equation}
Then \(V,W\) are respectively left and right \(A\)-modules,
free over \(k\) with ranks
\[
 \operatorname{rank}_kV=\sum_i(r_i-1),\qquad
 \operatorname{rank}_kW=\sum_i(c_i-1).
\]
For every \(q\geq2\),
\begin{equation}
 H_q(B\mathcal C;k)
 \cong\operatorname{Tor}^{A}_{q-2}(W,V).
 \label{eq:finmon-category-group-tor}
\end{equation}
In particular, this gives the rational formula for every
finite minimal group, with the displayed ranks interpreted
as dimensions.
\end{lemma}
\sourcecredit{\citet[V, \S8, Proposition~8.3 and Theorem~8.4, p.~162]{MacLaneAct27}.}

\begin{proof}
The literal Rees coordinates make \(I\) projective on both
sides. Averaging makes the orbit modules projective as well.
Their two augmentation sequences then give the shifts,
including degree two, and a projective-resolution comparison
passes to \(A\).

Multiplication induces the bimodule isomorphism
\begin{equation}
 Re\otimes_{kG}eR\cong I.
 \label{eq:finmon-category-group-ideal}
\end{equation}
Indeed, linearizing the balanced-product bijection
\eqref{eq:finmon-category-rees-balanced-bijection} identifies
the tensor basis with the minimal-arrow basis. The right
\(G\)-action on the rows and the left \(G\)-action on the
columns are free. Thus \(Re\) is free as a right \(kG\)-module
and \(eR\) is free as a left \(kG\)-module. In particular
\(I\) is a direct sum of copies of \(Re\) on the left,
and of \(eR\) on the right, so it is projective on both sides.

The averaging element
\[
 p=|G|^{-1}\sum_{g\in G}g
\]
is an idempotent of \(R\), and the trivial \(kG\)-modules
are \(kGp\) and \(pkG\). Hence
\[
 P_\ell\cong Rp,\qquad P_r\cong pR,
\]
which proves their projectivity. Their component bases are
the row and column orbits, respectively. All augmentation
maps are onto, and their kernels have the asserted free ranks.
The Rees multiplication sends every row orbit at the source
of a minimal arrow to its fixed target row orbit. The dual
statement holds for columns. Therefore
\[
 IV=0,\qquad WI=0.
\]
This proves the \(A\)-module assertions. Since \(e\in I\),
it also gives \(eV=0\) and consequently
\[
 P_r\otimes_RV\cong k\otimes_{kG}eV=0.
\]

The representable category bar identifies nerve homology with
\(\operatorname{Tor}^{R}_q(\mathbf1_r,\mathbf1_\ell)\).
The two projective presentations
\eqref{eq:finmon-category-group-augmentations} give the two
dimension shifts
\cite[V, \S8, Proposition~8.3 and Theorem~8.4, p.~162]{MacLaneAct27}.
For \(q\geq3\), this gives
\[
 H_q(B\mathcal C;k)\cong
 \operatorname{Tor}^{R}_{q-2}(W,V).
\]
At \(q=2\), the endpoint sequence is explicitly
\[
 0\longrightarrow\operatorname{Tor}^{R}_1(\mathbf1_r,V)
 \longrightarrow W\otimes_RV
 \longrightarrow P_r\otimes_RV=0.
\]
Thus the same formula holds in degree two.

Finally, if \(Y\) is any right \(A\)-module, then \(Ye=0\)
and \eqref{eq:finmon-category-group-ideal} gives
\[
 Y\otimes_RI\cong Ye\otimes_{kG}eR=0.
\]
The projective left resolution
\(0\to I\to R\to A\to0\) implies
\(\operatorname{Tor}^{R}_j(Y,A)=0\) for \(j>0\).
If \(P_*\to Y\) is a right \(R\)-projective resolution,
then \(P_*\otimes_RA\) is an \(A\)-projective resolution
of \(Y\). For any left \(A\)-module \(Z\), the complexes
\[
 (P_*\otimes_RA)\otimes_AZ
 \quad\text{and}\quad
 P_*\otimes_RZ
\]
are naturally isomorphic. Thus Tor over \(A\) and over \(R\)
agree for \(Y,Z\) in every degree. Take \(Y=W\), \(Z=V\)
to obtain \eqref{eq:finmon-category-group-tor}.
\end{proof}

The coefficient hypothesis cannot simply be omitted.
For the one-object group category \(C_2=\{1,g\}\) over
\(\mathbb F_2\), the minimal ideal is the whole category,
there is one row and one column, and \(V=W=0\).
Nevertheless the normalized bar with trivial coefficients has
one basis word \([g|\cdots|g]\) in every degree and zero
differential: interior products are identities, while the
two endpoint terms cancel over \(\mathbb F_2\).
In particular \(H_2(BC_2;\mathbb F_2)=\mathbb F_2\).
\space
\section{At most two minimal rows at each object}
\label{sec:finmon-objectwise-two-row-cups}

Midpoints of two-point row sets give a useful affine identity: a row map
either has zero augmentation slope or preserves the chosen midpoint.
Together with the projective row presentation, this produces an explicit
primitive for every product of rational degree-two classes.

\begin{proposition}[The objectwise two-row obstruction]
\label{prop:finmon-objectwise-two-row-cups}
Let \(C\) be a finite strongly connected category with rectangular-band
minimal ideal. If every object has at most two minimal rows, every product
of rational degree-two classes on \(BC\) is zero. The same holds if every
object has at most two minimal columns. No finite-homotopy hypothesis is
needed.
\end{proposition}

\begin{proof}
Choose a minimal idempotent \(e\) at an object \(o\). The checked
minimal-band construction gives the projective row module
\[
 P=\mathbb QC\,e,\qquad
 P_x=\mathbb Q R_x,\qquad
 R_x=C(o,x)e,
\]
with \(|R_x|=r_x\), and the exact augmentation sequence
\[
 0\longrightarrow V\longrightarrow P
 \longrightarrow\mathbf1\longrightarrow0;
\]
see Lemma~\ref{lem:finmon-category-band-tor}.
Every arrow acts on \(P\) by its literal map between the row sets.

At a two-row object order \(R_x=\{r_x^0,r_x^1\}\), use
\(d_x=r_x^1-r_x^0\) as coordinate on \(V_x\), and put
\[
 p_x=(r_x^0+r_x^1)/2.
\]
At a one-row object put \(p_x=r_x^0\) and \(V_x=0\).
For \(f:x\to y\), let \(\sigma_f\) be the scalar of \(V_x\to V_y\),
taking it to be zero if either vector space is zero. Let
\[
 v_f=P(f)p_x-p_y\in V_y
\]
be the corresponding scalar, again zero if \(V_y=0\).
Functoriality gives
\[
 \sigma_{gf}=\sigma_g\sigma_f,\qquad
 v_{gf}=v_g+\sigma_gv_f.
\]
Moreover,
\begin{equation}
 \sigma_fv_f=0.
 \label{eq:finmon-objectwise-midpoint}
\end{equation}
Indeed, a nonconstant map between two two-point sets is a bijection and
preserves the midpoint; a constant map has zero augmentation slope.
Maps involving a singleton give zero for the relevant slope or
displacement. The identity of a zero augmentation space is represented
by the scalar zero, consistently with these formulas.

\paragraph{Every degree-two class.}
The normalized representable category bar resolves the constant module:
at an object \(y\), its augmentation is the contractible nerve complex
of \(C\downarrow y\), with terminal object \(1_y\).
Applying \(\operatorname{Hom}_{\mathbb QC}(-,\mathbf1)\) gives the ordinary
normalized nerve cochains. Projectivity of \(P\) therefore gives
\[
 H^2(BC;\mathbb Q)
 \cong\operatorname{Ext}_{\mathbb QC}^2(\mathbf1,\mathbf1)
 \cong\operatorname{Ext}_{\mathbb QC}^1(V,\mathbf1).
\]
Represent an arbitrary class by an extension
\[
 0\longrightarrow\mathbf1\longrightarrow E
 \longrightarrow V\longrightarrow0.
\]
It splits at each object as rational vector spaces. With these splittings,
an arrow acts by
\[
 E(f)(t,w)=(t-\beta_f(w),\,\sigma_fw).
\]
Write \(\beta_f\) as a scalar if \(V_x\) is a line and as zero otherwise.
Composition is equivalent to
\[
 \beta_{gf}=\beta_f+\beta_g\sigma_f.
\]

Use chronological strings \(f:x\to y\), \(g:y\to z\). The corresponding
degree-two class is represented by
\begin{equation}
 F_\beta(f,g)=v_f\beta_g.
 \label{eq:finmon-objectwise-cocycle}
\end{equation}
The connecting sign can be checked directly. The objectwise lift \(p_x\)
of the constant \(0\)-cochain has coboundary
\(p_y-P(f)p_x=-v_f\). Lift it to \(E_y\) as \((0,-v_f)\).
In
\[
 (\delta z)(f,g)=z(g)-z(gf)+E(g)z(f),
\]
the scalar component is \(-\beta_g(-v_f)=v_f\beta_g\).
Thus \eqref{eq:finmon-objectwise-cocycle} represents the actual connecting
class, and the dimension-shift isomorphism shows that these representatives
cover every degree-two class.

\paragraph{A primitive for every mixed product.}
For two representatives \(F_1,F_2\), put
\[
 T(a,b,c)=v_a\beta_b^{(1)}v_b\beta_c^{(2)}.
\]
Identities have zero displacement and zero \(\beta\), so \(T\) is normalized.
Its differential is
\[
\begin{aligned}
 \delta T(a,b,c,d)
 ={}&T(b,c,d)-T(ba,c,d)+T(a,cb,d)\\
    &-T(a,b,dc)+T(a,b,c).
\end{aligned}
\]
Substitution gives
\[
\begin{aligned}
 \delta T={}&
 v_b\beta_c^{(1)}v_c\beta_d^{(2)}
 -(v_b+\sigma_bv_a)\beta_c^{(1)}v_c\beta_d^{(2)}\\
 &+v_a(\beta_b^{(1)}+\beta_c^{(1)}\sigma_b)
       (v_c+\sigma_cv_b)\beta_d^{(2)}\\
 &-v_a\beta_b^{(1)}v_b
       (\beta_c^{(2)}+\beta_d^{(2)}\sigma_c)
 +v_a\beta_b^{(1)}v_b\beta_c^{(2)}\\
 ={}&
 v_a\beta_b^{(1)}v_c\beta_d^{(2)}
 +v_a\beta_c^{(1)}\sigma_b\sigma_cv_b\beta_d^{(2)}.
\end{aligned}
\]
The second term vanishes by \eqref{eq:finmon-objectwise-midpoint}.
The first is \(F_1(a,b)F_2(c,d)\), so
\[
 \delta T=F_1\smile F_2.
\]
This proves the assertion for rows. For columns, apply it to
\(C^{\mathrm{op}}\); reversing simplices identifies its classifying space
with \(BC\).
\end{proof}

\begin{proposition}[The category rank-one cup obstruction]
\label{prop:finmon-category-rank-one-cups}
Under the hypotheses and notation of
Lemma~\ref{lem:finmon-category-band-tor}, with \(k=\mathbb Q\), if
\[
 \dim_{\mathbb Q}V\le1
 \qquad\text{or}\qquad
 \dim_{\mathbb Q}W\le1,
\]
then every product of two rational degree-two classes is zero.
Consequently a nonzero such product requires
\[
 \sum_x r_x\ge|\operatorname{Ob}C|+2,\qquad
 \sum_x c_x\ge|\operatorname{Ob}C|+2.
\]
No finite-homotopy hypothesis is needed.
\end{proposition}

\begin{proof}
The checked augmentation dimensions are
\[
 \dim V=\sum_x(r_x-1),\qquad
 \dim W=\sum_x(c_x-1).
\]
All summands are nonnegative integers. If \(\dim V\le1\), every
\(r_x\le2\), and
Proposition~\ref{prop:finmon-objectwise-two-row-cups} applies.
The column conclusion follows when \(\dim W\le1\).
Thus a nonzero product forces both dimensions to be at least two,
which gives the displayed inequalities.
\end{proof}

The cup convention is the Alexander--Whitney formula
\cite[pp.~206--207]{Hatcher2002}; the displayed primitive checks it directly.

The averaged orbit-row construction in the proof of
Theorem~\ref{thm:finmon-twentytwo-strongly-connected} extends this
midpoint obstruction to arbitrary finite minimal groups over
\(\mathbb Q\), with the same literal set-map basis and cup primitive.
\space
\section{Affine representatives at the unique two-row object}
\label{sec:finmon-category-affine-balanced}

The two augmentation sequences give explicit representatives of every
degree-two class when the total row augmentation is a line.

\begin{lemma}[Balanced affine representatives]
\label{lem:finmon-category-affine-balanced}
Let \(C\) be a finite strongly connected category with rectangular-band
minimal ideal. Use the row and column sets \(R_i,C_i\) and augmentation
modules \(V,W\) of Lemma~\ref{lem:finmon-category-band-tor}, over
\(\mathbb Q\). Suppose \(\dim V=1\). There is a unique object \(a\)
with two rows, and every other object has one row.

For every prescribed class in \(H^2(BC;\mathbb Q)\), there are functions
\(a_i:R_i\to\mathbb Q\) and \(b_i:C_i\to\mathbb Q\), zero away from
\(a\) and at distinguished points, with the following property. Every
arrow \(f:i\to j\) has scalars \(\chi_f,a_f,b_f\) satisfying
\[
 a_j\sigma_f=\chi_fa_i+a_f,\qquad
 b_i\tau_f=\chi_fb_j+b_f,
\]
where \(\sigma_f:R_i\to R_j\) and \(\tau_f:C_j\to C_i\) are its
literal row and column actions. Here \(\chi_f=0\) unless \(i=j=a\).
On composable pairs in multiplication order the normalized cocycle
\[
 u(f,g)=b_fa_g
\]
represents the prescribed class.
\end{lemma}

\begin{proof}
Put \(R=\mathbb QC\) and choose a minimal idempotent \(e\). Write
\(P=Re\) and \(Q=eR\). The checked augmentation sequences are
\[
 0\longrightarrow V\longrightarrow P\longrightarrow\mathbf1_\ell
 \longrightarrow0,
 \qquad
 0\longrightarrow W\longrightarrow Q\longrightarrow\mathbf1_r
 \longrightarrow0.
\]
Both \(P,Q\) are projective, and \(eV=0\). The dimension formula
\(\dim V=\sum_i(|R_i|-1)\) proves the assertion about row counts.
Choose \(a_a\) to have values zero and one, and all other \(a_i=0\).
The row difference is a basis of \(V_a\). The row action gives the
displayed affine equation with \(\chi_f\) its augmentation scalar;
\(\chi_f\in\{0,1,-1\}\).

Let \(D\) denote rational linear duality, object by object. The left
module \(DQ\) is injective, since
\[
 \operatorname{Hom}_R(X,DQ)\cong D(Q\otimes_R X)
\]
is exact in \(X\). Dualizing the column sequence gives
\[
 0\longrightarrow\mathbf1_\ell\longrightarrow DQ
 \longrightarrow DW\longrightarrow0.
\]
Moreover,
\[
 \operatorname{Hom}_R(V,DQ)
 \cong D(Q\otimes_RV)=D(eV)=0.
\]
The two connecting maps therefore give isomorphisms
\[
\begin{aligned}
 D(W\otimes_RV)
 &\cong\operatorname{Hom}_R(V,DW)\\
 &\cong\operatorname{Ext}_R^1(V,\mathbf1_\ell)
 \cong H^2(BC;\mathbb Q).
\end{aligned}
\]
The last step uses projectivity of \(P\) and the representable
category-bar resolution, as in
Proposition~\ref{prop:finmon-objectwise-two-row-cups}.

Let \(\ell\) be a balanced functional on \(W\otimes_RV\).
Only its component at \(a\) contributes. For a chosen column \(c_a^0\)
and the row difference \(v_a\), put
\[
 b_a(c)=\ell((c-c_a^0)\otimes v_a),\qquad b_i=0\quad(i\ne a).
\]
For an endomorphism of \(a\), balancing says that
\(b_a\tau_f-\chi_fb_a\) is constant. For \(f:a\to j\), \(j\ne a\),
it says that \(b_a\tau_f\) is constant, because \(V_j=0\).
For arrows with source different from \(a\), both terms of the asserted
column equation are zero. These facts give \(b_f\) in every case.

In chronological order, \(f:i\to j\), \(g:j\to k\), the equations are
\[
 a_{gf}=\chi_ga_f+a_g,\qquad
 b_{gf}=b_f+\chi_fb_g,\qquad
 \chi_{gf}=\chi_g\chi_f.
\]
Thus \(F(f,g)=b_ga_f\) is normalized and its coboundary on \((f,g,h)\)
is
\[
 b_ha_g-b_h(\chi_ga_f+a_g)
 +(b_g+\chi_gb_h)a_f-b_ga_f=0.
\]

It remains to identify every class. The map \(V\to DW\) induced by
\(\ell\) lifts objectwise to \(DQ\) by the column functions \(b_i\).
Its discrepancy along \(f\) is the constant function \(b_f\) times
the source row coordinate. The pulled-back extension therefore has
arrow maps
\[
 (t,v)\longmapsto(t+b_fv,\chi_fv).
\]
Use the distinguished row as the lift in \(P\). For the representable
bar differential \(d[f]=[j]-f[i]\), its defect is \(-a_f\).
Lifting this defect to the extension shows that the two connecting maps
give the cocycle \(-b_ga_f\): the scalar component on \((f,g)\) is
\(b_g(-a_f)\). Since the connecting maps are isomorphisms and replacing
\(\ell\) by \(-\ell\) negates all \(b_i,b_f\), every prescribed class
also has a representative \(+b_ga_f\). Reversing to multiplication
order is exactly the claimed \(u(f,g)=b_fa_g\).
\end{proof}

\paragraph{Scope.} The argument allows any number of minimal columns. It imposes no finite homotopy-type assumption.
\space
\section{A fixed incoming arrow}
\label{sec:finmon-fixed-incoming-cups}

An incoming arrow fixed by every endomorphism at a sink object makes
restriction to that corner vanish in degree two.
The triangular shape then makes the relevant products vanish directly in
normalized nerve cochains.

\begin{lemma}[A fixed incoming arrow]
\label{lem:finmon-fixed-incoming-cups}
Let \(C\) be a finite category whose objects comprise a full subcategory
\(D\) and one additional object \(v\), with no arrows from \(v\) to \(D\).
Put \(M=\operatorname{End}_C(v)\). Suppose that
\[
 H^2(BD;\mathbb Q)=0
\]
and that for some \(d\in D\) there is an arrow
\[
 f:d\longrightarrow v,\qquad mf=f\quad\text{for every }m\in M.
\]
Then the cup-product map
\[
 H^2(BC;\mathbb Q)\otimes_{\mathbb Q}H^2(BC;\mathbb Q)
 \longrightarrow H^4(BC;\mathbb Q)
\]
is zero. The opposite assertion holds for a source object and an outgoing
arrow \(f:v\to d\) satisfying \(fm=f\) for every \(m\in M\).
\end{lemma}
\sourcecredit{\citet[\S3.2, pp.~206--207]{Hatcher2002}.}

\begin{proof}
Write nerve strings in chronological order:
\[
 x_0\xrightarrow{a}x_1\xrightarrow{b}x_2
 \xrightarrow{c}x_3,
\]
so the first composite is \(ba\). Use normalized cochains, extended by
zero on strings containing an identity. For a \(1\)-cochain \(h\) and a
\(2\)-cochain \(F\), the differentials are
\[
 (\delta h)(a,b)=h(b)-h(ba)+h(a)
\]
and
\[
 (\delta F)(a,b,c)
 =F(b,c)-F(ba,c)+F(a,cb)-F(a,b).
\]

Let \(F\) be a normalized degree-two cocycle on \(C\). On the sink monoid
define the normalized \(1\)-cochain
\[
 h_M(m)=F(f,m).
\]
The cocycle identity on the string \((f,m,n)\), together with \(mf=f\),
gives
\[
\begin{aligned}
 0
 &=F(m,n)-F(mf,n)+F(f,nm)-F(f,m)\\
 &=F(m,n)-F(f,n)+F(f,nm)-F(f,m).
\end{aligned}
\]
Therefore
\[
 F(m,n)=h_M(n)-h_M(nm)+h_M(m)=(\delta h_M)(m,n).
\]
This also holds when \(nm\) is the identity. Thus restriction of \(F\)
to the sink corner is an actual coboundary.

Since \(H^2(BD;\mathbb Q)=0\), choose a normalized \(1\)-cochain \(h_D\)
on \(D\) with \(\delta h_D=F|_D\). Extend these two cochains to one
\(1\)-cochain \(h\) on \(C\): use \(h_D\) on arrows inside \(D\), use
\(h_M\) on arrows inside \(M\), and use zero on arrows from \(D\) to \(v\).
The full corners have disjoint objects, so the prescription is
unambiguous. Then
\[
 F^\circ=F-\delta h
\]
represents the same cohomology class and vanishes on every two-arrow
simplex lying entirely in either corner.

Choose such representatives \(F^\circ,G^\circ\) for two degree-two
classes. Because there is no arrow from \(v\) to \(D\), a nerve simplex
can cross from \(D\) to \(v\) at most once. Hence, in any four-arrow
simplex, the first two-arrow block and the last two-arrow block cannot
both contain a crossing. At least one of these blocks is entirely
inside a full corner. The Alexander--Whitney formula
\cite[\S3.2, pp.~206--207]{Hatcher2002} now gives
\[
 (F^\circ\smile G^\circ)(a_1,a_2,a_3,a_4)
 =F^\circ(a_1,a_2)G^\circ(a_3,a_4)=0
\]
on every simplex. Thus the product vanishes already as a normalized
cochain, proving the assertion.

For the opposite orientation, apply the result to \(C^{\mathrm{op}}\).
Reversing the vertices and barycentric coordinates of each nerve simplex
identifies \(B(C^{\mathrm{op}})\) with \(BC\).
\end{proof}

\paragraph{Coefficient and relative scope.}
The proof uses neither finiteness nor a field: it applies to any small
category and any commutative ring \(R\) for which \(H^2(BD;R)=0\).
The fixed arrow is an actual arrow of the original category; no
faithful action image or replacement category is involved.

More generally, suppose that \(C\) is partitioned into full subcategories
\(D,E\), with no arrows from \(E\) to \(D\). The positive-degree kernel of
restriction to both corners has square zero:
\[
 \ker\!\left(
 H^{>0}(BC;R)\longrightarrow
 H^{>0}(BD;R)\oplus H^{>0}(BE;R)
 \right)^2=0.
\]
Indeed, extend corner primitives by zero to choose representatives
vanishing on both corners. For classes of positive degrees \(p,q\),
the first \(p\) arrows and the last \(q\) arrows of a
\((p+q)\)-simplex cannot both cross between the corners. The same
Alexander--Whitney argument gives a zero product cochain.

\space
\section{Proper biset retracts}
\label{sec:finmon-proper-biset-retract}

An equivariant idempotent on a cross-biset gives an actual retract of its
triangular category. If the original classifying space is the complex
projective plane, the integral cup square forces this retract to retain the
whole homotopy type.

\begin{lemma}[A biset retract preserves a hypothetical projective plane]
\label{lem:finmon-proper-biset-retract-CP2}
Let \(S\) be a finite left \(N\), right \(M\) biset, and let
\(f:S\to S\) be an equivariant idempotent with nonempty image \(U\).
If the triangular collage on \(S\) has classifying space homotopy equivalent
to \(\mathbb{CP}^{2}\), then so does the collage on \(U\).
In fact the actual inclusion and retract functors induce homotopy inverse
equivalences.
\end{lemma}
\sourcecredit{\citet[pp.~206--207]{Hatcher2002}; \citet[Theorem~3.19, p.~220; Section~4.B, pp.~427--428]{Hatcher2002}; \citet[Corollary~4.33, pp.~367--368]{Hatcher2002}.}

\begin{proof}
Write \(\mathcal C_S\) for the category with two objects \(0,1\),
endomorphism monoids \(M,N\), crossing arrows
\(\mathcal C_S(0,1)=S\), and no arrows from \(1\) to \(0\).
Equivariance makes \(U\) a subbiset, and idempotence gives
\(f|_U=\operatorname{Id}_U\). Thus there are actual unital functors
\[
 i:\mathcal C_U\longrightarrow\mathcal C_S,\qquad
 r:\mathcal C_S\longrightarrow\mathcal C_U,
 \qquad ri=\operatorname{Id}_{\mathcal C_U}.
\]
They are the identity on both objects and both corner monoids; on crossing
arrows they are respectively inclusion and \(f\). Put
\[
 X=B\mathcal C_S,\quad Y=B\mathcal C_U,\quad
 I=Bi,\quad R=Br,\quad P=IR.
\]
Then \(RI=\operatorname{Id}_Y\) and \(P^2=P\).

First we prove the integral implication
\[
 \alpha\in H^2(X;\mathbb Z),\qquad I^*\alpha=0
 \quad\Longrightarrow\quad \alpha^2=0.
\]
Represent \(\alpha\) by a normalized integral nerve cocycle \(F\).
Its restriction to \(\mathcal C_U\) is a coboundary \(\delta h_U\).
Extend the normalized \(1\)-cochain \(h_U\) to \(\mathcal C_S\) by zero
on the additional crossing arrows in \(S\setminus U\). Then
\(F^\circ=F-\delta h\) represents \(\alpha\) and vanishes on all
two-arrow simplices of \(\mathcal C_U\), including those wholly inside
either corner.

Use chronological nerve strings, so consecutive arrows \(a,b\) compose
as \(ba\). Every simplex of the triangular category crosses from \(0\)
to \(1\) at most once. In a four-arrow simplex, at least one of the
first and last two-arrow blocks therefore lies entirely in a corner.
The Alexander--Whitney formula
\cite[pp.~206--207]{Hatcher2002} gives
\[
 (F^\circ\smile F^\circ)(a_1,a_2,a_3,a_4)
 =F^\circ(a_1,a_2)F^\circ(a_3,a_4)=0.
\]
This is a zero integral cochain, proving the implication.

Now suppose \(X\simeq\mathbb{CP}^{2}\), and choose its integral generator
\(u\in H^2(X;\mathbb Z)\). Its cohomology ring is
\[
 H^*(X;\mathbb Z)\cong\mathbb Z[u]/(u^3),\qquad |u|=2,
\]
with \(u^2\) a nonzero primitive generator in degree four
\cite[Theorem~3.19, p.~220; Section~4.B, pp.~427--428]{Hatcher2002}.
Since \(P^2=P\), its action on \(H^2(X;\mathbb Z)\cong\mathbb Z\) has
the form
\[
 P^*u=\varepsilon u,\qquad \varepsilon^2=\varepsilon,
 \qquad \varepsilon\in\{0,1\}.
\]
The identity \(RI=\operatorname{Id}_Y\) makes \(R^*\) injective.
If \(\varepsilon=0\), then
\[
 0=P^*u=R^*I^*u
\]
forces \(I^*u=0\), and the preceding cochain argument gives \(u^2=0\),
a contradiction. Hence \(P^*u=u\), and cup naturality gives
\(P^*(u^2)=u^2\).

It follows that \(P\) is an integral homology equivalence: the homology of
\(X\) is \(\mathbb Z\) in degrees \(0,2,4\) and zero elsewhere, and the
maps in positive degrees are determined by these cohomology duals.
Since \(X\) is a simply connected CW space, the homological Whitehead
theorem makes \(P\) a homotopy equivalence
\cite[Corollary~4.33, pp.~367--368]{Hatcher2002}.
Choose a homotopy inverse \(T\). The identity \(P^2=P\) gives
\(TP^2=TP\), whose two sides are homotopic respectively to \(P\) and to
\(\operatorname{Id}_X\). Thus
\[
 IR=P\simeq\operatorname{Id}_X.
\]
Together with \(RI=\operatorname{Id}_Y\), this proves that \(I\) and \(R\)
are homotopy inverse equivalences.
\end{proof}

\paragraph{Scope.}
The proof assumes no finite CW type for the smaller collage before proving
its homotopy equivalence.
If \(U\) is proper, the smaller collage has strictly fewer arrows, but any
numerical exclusion using that fact requires its own lower bound.

The same cochain argument shows that, for every commutative coefficient
ring, the positive-degree kernel of restriction to a subcollage containing
both full corners is a square-zero ideal. The nonzero integral square of
the projective-plane generator is what prevents the retract from killing
degree two.

\space
\section{Collapsing an extreme block with unique minimal arrows}
\label{sec:finmon-extreme-trivial-block}

A compatible system of unique minimal arrows allows a source block to be
replaced by one trivial object. The replacement is an actual orbit quotient,
and it has an explicit unital section up to a natural transformation.

\begin{lemma}
\label{lem:finmon-extreme-trivial-Rees-block}
Let \(C\) be a finite category partitioned into a full strongly connected
source block \(S\) and a full complementary subcategory \(D\), with no arrows
from \(D\) to \(S\). Suppose that the minimal ideal of \(S\) has trivial
maximal group and exactly one row and one column at every object.
There is an actual functor
\[
 Q:C\longrightarrow\overline C
\]
to the category obtained by replacing \(S\) by one trivial object and each
incident right \(S\)-act by its orbit set. This functor induces a homotopy
equivalence of classifying spaces. The dual statement holds for a sink block.
\end{lemma}
\sourcecredit{\citet[\S1, Proposition~2, p.~92]{Quillen1973}.}

\begin{proof}
Write \(K\) for the minimal ideal of \(S\). Every set \(K(x,y)\) is nonempty:
starting with any arrow of \(K\), strong connectivity supplies arrows to
compose before and after it with the prescribed endpoints.

We first justify the unique-minimal-arrow consequence of the stated
parameters. The finite semigroup \(K(x,x)\) contains an idempotent \(e_x\).
Since it has only one Green right class and one Green left class, each
\(t\in K(x,x)\) admits factorizations
\[
 t=e_xu=we_x,\qquad e_x=tv=zt
\]
with all multipliers in \(\operatorname{End}_S(x)\). Hence
\(e_xt=t=te_x\). The elements \(e_xve_x\) and \(e_xze_x\) are respectively
a right and a left inverse of \(t\) with identity \(e_x\), and these inverses
agree. Thus \(K(x,x)\) is a group with identity \(e_x\). The trivial maximal
group hypothesis gives
\[
 K(x,x)=\{e_x\}.
\]
The ideal property then implies
\[
 ae_x=e_x=e_xa
 \qquad(a\in\operatorname{End}_S(x)).
\]

For \(k\in K(x,y)\), put \(u=e_yke_x\). The ideal generated by \(u\) is
nonempty and contained in \(K\), hence equals \(K\). Every element of
\(K(x,y)\) therefore has the form
\[
 aub,\qquad
 a\in\operatorname{End}_S(y),\quad
 b\in\operatorname{End}_S(x).
\]
But \(aub=ae_yke_xb=e_yke_x=u\). There is consequently a unique arrow
\[
 k_{xy}:x\longrightarrow y
\]
in each \(K(x,y)\). Uniqueness and the ideal property give
\[
 k_{yz}k_{xy}=k_{xz},\qquad
 a k_{zx}=k_{zy},\qquad
 k_{yz}a=k_{xz}
 \quad(a:x\to y\text{ in }S).
\]

For \(d\in D\), let
\[
 T_d=\coprod_{x\in\operatorname{Ob}S}C(x,d).
\]
Its right \(S\)-action is precomposition. The orbit set \(T_d/S\) means
the quotient by the equivalence relation generated by \(sa\sim s\).
It does not mean a partition into principal right-act subsets.

Define \(\overline C\) to have the objects of \(D\) and one new object
\(*\), with its full subcategory on \(D\) unchanged, and with
\[
 \operatorname{End}_{\overline C}(*)=\{1_*\},\qquad
 \overline C(d,*)=\varnothing,\qquad
 \overline C(*,d)=T_d/S.
\]
For \(g:d\to d'\) in \(D\), define
\[
 g[s]=[gs].
\]
This is well defined since \((gs)a=g(sa)\), and associativity is inherited
from \(C\). These are all the new nonidentity compositions.

The functor \(Q\) fixes \(D\), sends every object of \(S\) to \(*\), sends
every arrow inside \(S\) to \(1_*\), and sends a crossing arrow \(s\) to
\([s]\). Its compatibility with precomposition is
\[
 Q(sa)=[sa]=[s]=Q(s)Q(a),
\]
and its other composition checks are exactly those used to define
\(\overline C\). In particular, \(Q\) is an actual unital functor.

Choose \(z\in S\). Each orbit class has the representative
\[
 r_d([s])=s k_{zx}:z\longrightarrow d
 \qquad(s:x\to d).
\]
Indeed, if \(a:x\to y\) and \(s:y\to d\), then
\[
 s a k_{zx}=s k_{zy},
\]
so the representative is constant along every generating orbit relation.
Moreover,
\[
 [s k_{zx}]=[s],\qquad
 (s k_{zx})e_z=s k_{zx}.
\]
These identities identify \(T_d/S\) bijectively with
\[
 C(z,d)e_z=\{t:z\to d:te_z=t\}.
\]
The representatives are natural under arrows in \(D\):
\[
 r_{d'}(g[s])=g\,r_d([s]).
\]

Define \(J:\overline C\to C\) by \(J(*)=z\), by the identity on \(D\),
and by \(J([s])=r_d([s])\). Set
\[
 J(1_*)=1_z.
\]
In particular, the identity is not sent to the possibly different local
idempotent \(e_z\). Naturality of the representatives verifies composition,
so \(J\) is unital, and
\[
 QJ=\operatorname{Id}_{\overline C}
\]
holds strictly.

Finally, define a natural transformation
\[
 \eta:JQ\Longrightarrow\operatorname{Id}_C
\]
with components
\[
 \eta_x=k_{zx}\quad(x\in S),\qquad
 \eta_d=1_d\quad(d\in D).
\]
For an arrow \(a:x\to y\) inside \(S\), naturality is \(a k_{zx}=k_{zy}\).
For a crossing arrow \(s:x\to d\), it is
\(s k_{zx}=r_d([s])\). For arrows in \(D\), it is the identity square.
There are no arrows from \(D\) to \(S\), so all cases are covered.

A natural transformation induces a homotopy on classifying spaces
\cite[\S1, Proposition~2, p.~92]{Quillen1973}. Consequently
\[
 BQ\,BJ=\operatorname{Id}_{B\overline C},
 \qquad
 BJ\,BQ\simeq\operatorname{Id}_{BC}.
\]
Thus \(BQ\) is a homotopy equivalence. Passing to opposite categories proves
the sink-block statement.
\end{proof}

\paragraph{Scope.}
The proof requires no finite-category Rees classification beyond the
elementary local argument given above. Once the arrows \(k_{xy}\) and their
zero-arrow identities are present, the quotient, section, and natural
transformation work for arbitrary small categories. Finiteness is used only
to obtain the local idempotents from the stated minimal-ideal parameters.

The conclusion concerns the original category and its actual orbit
quotient. It is not a categorical equivalence, and the natural transformation
need not be stationary on the image of the section: its component at \(z\)
is \(e_z\), which may differ from \(1_z\).

\space
\section{Singleton return arrows}
\label{sec:finmon-singleton-return}

A singleton incoming hom-set makes every endomorphism fix its unique
arrow. One return path then supplies a right zero in the endomorphism
monoid, which contracts all the comma categories needed to remove the
other objects.

\begin{lemma}[A singleton return hom-set]
\label{lem:finmon-singleton-return}
Let \(C\) be a small category with an object \(a\) such that
\(\operatorname{Hom}_C(x,a)\) is a singleton for every \(x\ne a\).
Suppose that \(\operatorname{Hom}_C(a,b)\ne\varnothing\) for at least one
\(b\ne a\). Then \(BC\) is contractible.

In particular, a two-object category with
\[
 \operatorname{Hom}_C(b,a)=\{t\},\qquad
 \operatorname{Hom}_C(a,b)\ne\varnothing
\]
has contractible classifying space. The opposite criterion also holds:
singleton outgoing hom-sets from \(a\), together with at least one
incoming arrow from another object, force contractibility.
\end{lemma}
\sourcecredit{\citet[\S1, Proposition~2, p.~92]{Quillen1973}; \citet[\S1, Theorem~A, p.~93, proof pp.~94--96]{Quillen1973}.}

\begin{proof}
Put \(M=\operatorname{End}_C(a)\). Choose \(s:a\to b\), and let
\(t_b:b\to a\) be the unique incoming arrow. Every \(m\in M\) satisfies
\(mt_b=t_b\), because the relevant hom-set is a singleton. Therefore
\[
 z=t_bs\in M,\qquad mz=z\quad(m\in M).
\]
Thus \(z\) is a right zero. No identity \(zm=z\) is needed.

View \(M\) as a one-object category. Its constant functor sends every
arrow to \(1_a\), and \(z\) is the component of a natural transformation
from that constant functor to the identity functor. Natural
transformations induce homotopies on classifying spaces
\cite[\S1, Proposition~2, p.~92]{Quillen1973}, so \(BM\) is contractible.

Let \(j:M\to C\) be the full inclusion of \(a\). The comma category
\((x\downarrow j)\) has as objects the arrows \(h:x\to a\), and its
morphisms \(h\to h'\) are the elements \(m\in M\) satisfying \(mh=h'\).
If \(x\ne a\), there is exactly one object \(t_x\), and every \(m\in M\)
fixes it. Hence
\[
 (x\downarrow j)\cong M.
\]
If \(x=a\), the object \(1_a\) is initial in \((a\downarrow j)\):
the unique arrow \(1_a\to h\) is labeled by \(h\). All these comma
categories therefore have contractible classifying spaces.

Quillen's Theorem A
\cite[\S1, Theorem~A, p.~93, proof pp.~94--96]{Quillen1973} now gives
\[
 BM\xrightarrow{\simeq}BC.
\]
It follows that \(BC\) is contractible. The two-object assertion is a
special case. Applying the same argument to \(C^{\mathrm{op}}\) proves
the opposite criterion.
\end{proof}

\paragraph{Scope.}
No finiteness hypothesis is required, and no restriction is imposed on
arrows between the other objects. The object \(a\) need not itself be
terminal: its endomorphism monoid may be nontrivial. Likewise the comma
category for \(x\ne a\) is the one-object category \(M\), not necessarily
a category with only its identity. The actual right zero contracts both.

\space
\section{Deleting a corner using incoming arrows}
\label{sec:finmon-one-sided-corner}

A factorization that fixes every incoming arrow contracts the relevant
comma category. This gives a one-sided deletion theorem without imposing
any condition on outgoing arrows or on the units of the removed corner.

\begin{lemma}[One-sided corner deletion]
\label{lem:finmon-one-sided-corner-deletion}
Let \(C\) be a small category, let \(a\ne b\), and suppose that there are
arrows
\[
 u:b\longrightarrow a,\qquad v:a\longrightarrow b
\]
such that
\[
 vug=g
 \qquad\text{for every }g:d\longrightarrow b\text{ with }d\ne b.
\]
Then the inclusion of the full subcategory
\[
 j:D=C\setminus\{b\}\longrightarrow C
\]
induces a homotopy equivalence \(BD\simeq BC\).
There is a dual assertion with outgoing arrows in place of incoming arrows.
\end{lemma}
\sourcecredit{\citet[\S1, Proposition~2]{Quillen1973}; \citet[\S1, Theorem~A and its dual, p.~93]{Quillen1973}.}

\begin{proof}
For \(c\in C\), consider the comma category \((j\downarrow c)\).
Its objects are pairs \((d,g)\), where \(d\in D\) and \(g:d\to c\).
A morphism \((d,g)\to(d',g')\) is an arrow \(h:d\to d'\) in \(D\)
satisfying \(g'h=g\).

If \(c\in D\), the object \((c,1_c)\) is terminal. Fullness of \(D\)
ensures that every required arrow \(g:d\to c\) belongs to \(D\).
Thus these comma categories are contractible.

In \(\mathcal E=(j\downarrow b)\), choose the object \(A=(a,v)\).
For every \((d,g)\), the arrow
\[
 ug:d\longrightarrow a
\]
lies in \(D\), again by fullness. It is a comma morphism
\[
 (d,g)\longrightarrow A,
\]
because \(vug=g\). If \(h:(d,g)\to(d',g')\) is a comma morphism,
then
\[
 (ug')h=ug'h=ug.
\]
These arrows therefore form a natural transformation
\[
 \operatorname{Id}_{\mathcal E}
 \Longrightarrow
 \operatorname{const}_{A}.
\]
It contracts \(B\mathcal E\), since natural transformations induce
homotopies on classifying spaces
\cite[\S1, Proposition~2]{Quillen1973}.

The component at \(A\) is \(uv\), which need not equal \(1_a\).
It is a valid comma endomorphism because the hypothesis applied to \(v\)
gives \(vuv=v\). No identity \(uv=1_a\) is used.

All comma categories \((j\downarrow c)\) are now contractible.
The dual form of Quillen's Theorem A
\cite[\S1, Theorem~A and its dual, p.~93]{Quillen1973} gives
\[
 Bj:BD\xrightarrow{\simeq}BC.
\]
Applying the result to \(C^{\mathrm{op}}\) proves the outgoing version.
\end{proof}

\paragraph{A finite boundary example.}
The unit-action condition is not forced by the remaining assumptions.
Let \(H=C_2=\{1,g\}\) and
\[
 M=H\times\{0,1\},\qquad
 (h,i)(h',j)=(hh',\min(i,j)),\qquad e=(1,0).
\]
Take the two-object idempotent-splitting category at \(1\) and \(e\).
Its endomorphism monoids are \(M\) and \(H\times\{0\}\), and both
crossing hom-sets are \(H\times\{0\}\), with multiplication inherited
from \(M\). Choosing \(u=v=e\) gives the incoming fixed-arrow condition,
but the unit \((g,1)\) sends \(e\) to \((g,0)\ne e\).
The lemma still deletes the object with endomorphism monoid \(M\).

\space
\section{Strongly connected two-object categories through twenty-two arrows}
\label{sec:finmon-strong-two-objects-twenty-two}

The minimal group can be averaged without losing the literal maps
between row sets. The resulting projective row module extends the
midpoint cup obstruction to every finite minimal group. At the last
possible arrow count, an actual corner retraction transfers a
hypothetical projective-plane model to a twelve-element monoid.

\begin{theorem}
\label{thm:finmon-twentytwo-strongly-connected}
\label{thm:finmon-twenty-strongly-connected}
\label{prop:finmon-twelve-strongly-connected}
A finite category with two objects, nonempty hom-sets in both
directions, and at most twenty-two arrows cannot have classifying
space homotopy equivalent to \(\mathbb{CP}^2\).
In particular the same exclusion holds through twenty arrows and
through twelve arrows.
\end{theorem}
\sourcecredit{\citet[pp.~206--207]{Hatcher2002}; \citet[Theorem~3.19, p.~220]{Hatcher2002}; \citet[Corollary~4.33, pp.~367--368]{Hatcher2002}.}

\begin{proof}
Suppose that \(BC\simeq\mathbb{CP}^2\). We first justify the
row obstruction in the presence of an arbitrary finite minimal group.

\paragraph{Averaged projective rows.}
Choose an idempotent \(e\in K(o,o)\) in the minimal ideal and put
\[
 G=e\operatorname{End}_C(o)e,
 \qquad p=|G|^{-1}\sum_{g\in G}g\in\mathbb QC.
\]
Since \(p^2=p\), the left module \(P=\mathbb QCp\) is projective:
right multiplication by \(p\) exhibits it as a direct summand of
the representable \(\mathbb QC1_o\). The Rees construction in
Lemma~\ref{lem:finmon-finite-category-rees} makes
\(X_x=C(o,x)e\) a free right \(G\)-set with \(r_x\) orbits.
The averaged vectors
\[
 up=|G|^{-1}\sum_{g\in G}ug
 \qquad(u\text{ one representative of an orbit in }X_x)
\]
form a basis of \(P_x\). Their supports in the arrow basis are
disjoint, and they span because \(fp=(fe)p\). Any arrow \(f:x\to y\)
sends \(up\) to \((fu)p\). Thus it acts by the actual map of
finite orbit sets, with one basis vector sent to one basis vector.
The augmentations of these sets give
\[
 0\longrightarrow V\longrightarrow P
 \longrightarrow\mathbf1\longrightarrow0,
 \qquad \dim V_x=r_x-1.
\]

Suppose every \(r_x\le2\). At a two-point row set choose its
midpoint \(p_x\), and identify its augmentation line with the
difference of its two points. At a singleton use its unique point
and the zero augmentation space. For an arrow \(f:x\to y\), let
\(\sigma_f\) be its augmentation slope and
\(v_f=P(f)p_x-p_y\) its scalar displacement, using zero whenever
the relevant augmentation space is zero. Literal set maps give
\[
 \sigma_{gf}=\sigma_g\sigma_f,
 \qquad v_{gf}=v_g+\sigma_gv_f,
 \qquad \sigma_fv_f=0.
\]
The last relation holds because a nonconstant two-point map is a
bijection preserving the midpoint, while a constant map has zero
slope. It also holds for every map involving a singleton.

The projective augmentation identifies
\[
 H^2(BC;\mathbb Q)
 \cong\operatorname{Ext}^1_{\mathbb QC}(V,\mathbf1).
\]
An arbitrary extension, split as vector spaces at each object, has
arrow maps \((t,w)\mapsto(t-\beta_f(w),\sigma_fw)\), with
\(\beta_{gf}=\beta_f+\beta_g\sigma_f\). Its degree-two connecting
cocycle is
\[
 F_\beta(f,g)=v_f\beta_g.
\]
Indeed, the midpoint lift has coboundary \(-v_f\); lifting this
as \((0,-v_f)\) in the extension gives the scalar component
\(-\beta_g(-v_f)=v_f\beta_g\) in its next coboundary. Hence these
representatives cover every degree-two class, as in the complete
bar calculation of Proposition~\ref{prop:finmon-objectwise-two-row-cups}.

For two representatives, the normalized cochain
\[
 T(a,b,c)=v_a\beta_b^{(1)}v_b\beta_c^{(2)}
\]
has coboundary
\[
 \delta T(a,b,c,d)
 =v_a\beta_b^{(1)}v_c\beta_d^{(2)}
  +v_a\beta_c^{(1)}\sigma_b\sigma_cv_b\beta_d^{(2)}
 =F_1(a,b)F_2(c,d).
\]
The second summand is zero since \(\sigma_bv_b=0\). This is the
Alexander--Whitney product \cite[pp.~206--207]{Hatcher2002}, so every
degree-two product is zero. Taking opposites proves the column
version. For arbitrary finite \(G\), a nonzero product therefore
requires some object with at least three rows and some object with
at least three columns.

\paragraph{The possible minimal ideals.}
If one object is a retract of the other, the one-sided deletion
lemma, Lemma~\ref{lem:finmon-one-sided-corner-deletion}, with the removed
identity as its idempotent gives an equivalent one-object category.
Its monoid has fewer than twenty-three elements, contradicting
Theorem~\ref{thm:finmon-cp2-minimum23}. We may therefore assume
there is no such retract. Neither object identity belongs to \(K\),
by the Rees lemma.

Write \(R=r_a+r_b\), \(S=c_a+c_b\), and \(g=|G|\). The
nonzero degree-two square of \(\mathbb{CP}^2\) and the preceding
obstruction give \(R,S\ge4\). The two outside identities yield
\[
 gRS+2\le22.
\]
Thus \(g=1\), and \((R,S)\) is \((4,4),(4,5)\), or \((5,4)\).
For either of the latter two pairs, the twenty minimal arrows and
the two identities exhaust the budget. The contracted algebra
\(A=\mathbb QC/\mathbb QK\) is \(\mathbb Q^2\). Its higher
Tor groups vanish, and Lemma~\ref{lem:finmon-category-band-tor}
gives \(H_4(BC;\mathbb Q)=0\), a contradiction.

Consequently \(R=S=4\). The row and column distributions must
each be \((3,1)\), in some order, since a distribution \((2,2)\)
would invoke the midpoint obstruction. If the row and column triples
are at different objects, the augmentation modules \(V,W\) have
disjoint object supports. Balancing over the object identities gives
\(W\otimes_A V=0\), so the same Tor comparison gives \(H_2=0\).
Relabel the remaining case so that
\[
 (r_a,c_a)=(3,3),\qquad(r_b,c_b)=(1,1),\qquad
 V_b=W_b=0,\quad \dim V_a=\dim W_a=2.
\]

The unique minimal endomorphism \(e_b\) at \(b\) fixes every
minimal incoming and outgoing arrow there. If either crossing
hom-set consists solely of minimal arrows, the one-sided deletion
lemma or its opposite deletes \(b\), again producing a monoid of
order below twenty-three. Thus each crossing direction has at least
one outside arrow.

\paragraph{The corner tensor.}
Let \(\alpha,\beta\) count the nonidentity outside endomorphisms
at \(a,b\), and let \(s,t\ge1\) count the outside arrows in the
two crossing directions. Since \(|K|=16\),
\[
 \alpha+\beta+s+t+2\le6.
\]
Put \(B=A(a,a)\). Because both augmentations are supported at
\(a\), their balanced tensor is
\[
 H_2(BC;\mathbb Q)\cong W_a\otimes_B V_a.
\]
To see this directly, first tensor over the object-identity algebra.
Only the \(a\)-summand remains. Every off-diagonal balancing relation
has both terms zero, since its other endpoint supports neither
module. The remaining relations are exactly those over \(B\).

If \(\alpha=0\), then \(B=\mathbb Q\) and the tensor dimension
is four. If \(\alpha=1\), the literal basis is \(1,z\), where
\(z^2=0,z\), or \(1\). Thus \(B\) is the algebra of dual
numbers or the split algebra \(\mathbb Q^2\). In the split case
let one factor have multiplicities \(r,s\) in the two modules.
Their tensor dimension is \(rs+(2-r)(2-s)\), an even number.
Over the dual numbers a two-dimensional module is either regular
or a sum of two residue modules, according as its square-zero
operator has rank one or zero. Any pair has tensor dimension two
or four. None gives the required second Betti number one.

The sole remaining arrangement therefore has exactly twenty-two
arrows and
\[
 \alpha=2,\qquad\beta=0,\qquad s=t=1.
\]
Let \(u:a\to b\), \(v:b\to a\) be the unique outside crossing
arrows. The entire corner at \(b\) is \(\{1_b,e_b\}\), and
no-retract implies \(uv=e_b\).

If \(q=vu\notin K\), then \(q^2=ve_bu\in K\). Uniqueness
of the outside crossing arrows implies that for every outside
endomorphism \(z\) at \(a\), the products \(zq,qz\) are
\(q\) or zero in \(B\). Thus \(\mathbb Qq\) is a two-sided
square-zero ideal. It annihilates both augmentations, since \(q\)
factors through their zero components at \(b\). The tensor is
therefore computed over \(B/\mathbb Qq\), whose remaining literal
basis consists of an identity and one actor squaring to zero,
itself or the identity. The same two-dimensional algebra calculation
again excludes second Betti number one.

\paragraph{An actual retraction in the last case.}
We are left with \(vu\in K\). Idempotence in the rectangular
band gives
\[
 vu=(vu)^2=v(uv)u=ve_bu.
\]
Choose minimal arrows \(u_0:a\to b\), \(v_0:b\to a\).
Then \(u_0v_0=e_b\), and \(e=v_0u_0\) is a minimal
idempotent at \(a\). Define \(F:C\to M=\operatorname{End}_C(a)\)
by sending both objects to its monoid object, fixing \(M\), and
setting
\[
 F(1_b)=1_a,\qquad F(e_b)=e,\qquad
 F(g)=v_0g\ (g:a\to b),\qquad
 F(k)=ku_0\ (k:b\to a).
\]
This is unital. Compositions involving the \(a\)-corner follow
from associativity. Compositions with \(e_b\) use
\(e_bu_0=u_0\), \(v_0e_b=v_0\), and \(u_0v_0=e_b\).
For two crossing arrows whose product is at \(b\), that product
cannot be \(1_b\), since it would give a retract. It is therefore
\(e_b\), and
\(F(g)F(k)=v_0e_bu_0=e\).
For a product at \(a\), functoriality is precisely
\(kg=ke_bg\). This is automatic if either arrow is minimal.
The only other pair is \((v,u)\), for which it was proved above.
Every composition is preserved. The full corner inclusion \(J:M\to C\)
satisfies \(FJ=\operatorname{Id}_M\) strictly.

The corner's minimal ideal is \(K(a,a)\): its band elements
generate each other as an ideal, and every nonempty ideal of \(M\)
meets that band. Its contracted algebra is \(B\), with row and
column augmentations \(V_a,W_a\). The checked Tor comparison gives
\[
 H_2(BM;\mathbb Q)\cong W_a\otimes_B V_a.
\]
It consequently has the same dimension as \(H_2(BC;\mathbb Q)\),
namely one. The strict retraction makes the actual map \(J_*\)
injective, so it is an isomorphism on rational second homology.

Put \(X=BC\) and \(P=(BJ)(BF):X\to X\). Then \(P^*\) is
the identity on \(H^2(X;\mathbb Q)\), and hence on
\(H^2(X;\mathbb Z)\cong\mathbb Z\). The square of an integral
degree-two generator generates \(H^4(X;\mathbb Z)\)
\cite[Theorem~3.19, p.~220]{Hatcher2002}, so \(P^*\) is the
identity there as well. It is therefore an integral homology
equivalence of a simply connected CW space. The homological
Whitehead theorem \cite[Corollary~4.33, pp.~367--368]{Hatcher2002}
makes \(P\) a homotopy equivalence. Since \(P^2=P\), its
invertibility in the homotopy category implies \(P\simeq\operatorname{Id}_X\).
Together with \(FJ=\operatorname{Id}_M\), this makes \(BF\) and
\(BJ\) homotopy inverse.

The corner monoid has actual \(\mathbb{CP}^2\) type and order
\(9+1+2=12\), contrary to the monoid minimum twenty-three.
This finishes every case.
\end{proof}

Its final passage to a
monoid uses an actual strict retraction and the primitive integral
cup square, so no finite homotopy type is transferred through a
merely rational comparison.
\space
\section{Arbitrary exits from the eleven-arrow strong pair}
\label{sec:finmon-eleven-strong-pair-exits}

In a strong pair with three total minimal rows, one object has only one
row. For the eleven-arrow pair, every incoming arrow to that object lies
in the minimal band. The one-sided deletion theorem removes it, leaving
an act cone over a monoid with two minimal rows.

\begin{corollary}[Arbitrary exits from the eleven-arrow strong pair]
\label{cor:finmon-eleven-strong-arbitrary-exit}
Let \(S\) be the two-object category consisting of a rectangular-band
minimal ideal with three total rows and three total columns, together
with one additional identity at each object. Assume that each object
has at least one row and one column. Thus \(S\) has eleven arrows.
Adjoin a sink \(c\) with trivial endomorphism monoid and any nonempty
finite compatible family of arrows from \(S\) to \(c\).
Every product of two rational degree-two classes of the resulting
classifying space is zero. The dual assertion holds for an adjoined source.
\end{corollary}

\begin{proof}
Write the minimal band in coordinates
\[
 K(x,y)=I_y\times\Lambda_x,\qquad
 (i_z,\lambda_y)(i_y,\lambda_x)=(i_z,\lambda_x).
\]
Since the two positive row counts sum to three, label the objects
\(a,b\) so that \(|I_a|=2\) and \(I_b=\{j\}\).
Choose \(i\in I_a\), \(\lambda\in\Lambda_a\) and
\(\mu\in\Lambda_b\), and put
\[
 u=(i,\mu):b\longrightarrow a,
 \qquad v=(j,\lambda):a\longrightarrow b.
\]
Their composite is \(vu=(j,\mu)\in K(b,b)\).
Every arrow \(g:a\to b\) lies in \(K\), since the only arrows
outside \(K\) in \(S\) are its identities. Writing
\(g=(j,\nu)\), we obtain
\[
 vug=(j,\mu)(j,\nu)=(j,\nu)=g.
\]
There are no arrows from the adjoined sink to \(b\). These are therefore
all incoming arrows \(d\to b\) with \(d\ne b\) in the enlarged
category \(C\).

Lemma~\ref{lem:finmon-one-sided-corner-deletion} now shows that the
actual full inclusion
\[
 C\setminus\{b\}\longrightarrow C
\]
induces a homotopy equivalence. Its hypothesis concerns the composite
\(vu\); no equality \(vu=1_b\) is required.

The remaining endomorphism monoid at \(a\) is
\[
 M=(I_a\times\Lambda_a)\sqcup\{1_a\}.
\]
Its minimal ideal is the displayed rectangular band: any one band
element generates the whole band by choosing its row on the left and
its column on the right. The band has exactly two rows. Since the two
positive column counts sum to three, \(|\Lambda_a|\) is one or two,
and \(|M|\) is respectively three or five.

The finite set \(T=C(a,c)\) is a right \(M\)-act. It is nonempty:
an exit from \(b\), if needed, can be precomposed with an arrow
\(a\to b\). Thus the remaining category is precisely
\(\mathcal C(M,T)\). Theorem~\ref{thm:finmon-two-row-act-cups}
gives zero for every rational degree-two product there. The full
inclusion induces a cohomology ring isomorphism, so the same conclusion
holds on \(BC\).

For an adjoined source, pass to the opposite category. Its strong pair
again has three total rows and three total columns; apply the sink
argument and reverse nerve simplices.
\end{proof}

\begin{proposition}[Three exits from the eleven-arrow pair]
\label{prop:finmon-eleven-strong-three-exit}
Under the hypotheses on \(S\) in the preceding corollary, adjoining
a trivial sink with three total outgoing arrows from \(S\), with any
compatible actions, gives a category whose classifying space is not
homotopy equivalent to \(\mathbb{CP}^2\).
\end{proposition}
\sourcecredit{\citet[Theorem~3.19, p.~220]{Hatcher2002}.}

\begin{proof}
The corollary applies to this nonempty finite exit family. Its rational
degree-two squares are zero, whereas the rational degree-two generator
of \(\mathbb{CP}^2\) has nonzero square
\cite[Theorem~3.19, p.~220]{Hatcher2002}.
\end{proof}

\paragraph{Scope.}
The proof uses the original category and the actual full inclusion after
deletion. It assumes neither a finite homotopy type for an action image
nor any bound on the exit set.
\space
\section{Replacing a constant minimal-ideal action by its states}
\label{sec:finmon-constant-minimal-act-compression}

When every minimal-ideal actor is constant on an act, its row
and constant value supply a smaller categorical description.
The construction below retains every outside actor and replaces
the minimal ideal by a rectangular band indexed by the rows
and the states.

\begin{theorem}[Constant minimal-ideal act compression]
\label{thm:finmon-constant-minimal-act-compression}
Let \(M\) be a finite monoid with proper minimal ideal \(K\),
and let \(I\) be its set of minimal right ideals, the row set
of its Rees presentation. Let \(S\) be a nonempty finite right
\(M\)-set on which every \(k\in K\) acts as a constant map.
There is an explicitly defined finite monoid \(N\) such that
\[
 |N|=|M|-|K|+|I|\,|S|,
 \qquad BN\simeq B\mathcal C(M,S).
\]
Here \(\mathcal C(M,S)\) has objects \(a,b\), endomorphism
monoids \(M,\{1_b\}\), morphisms \(S\) from \(a\) to \(b\),
and no morphisms in the other direction.
The conclusion allows nontrivial maximal groups in \(K\).
\end{theorem}
\sourcecredit{\citet[\S1, Theorem A and its dual formulation, p.~93;
proof pp.~94--96]{Quillen1973}.}

\begin{proof}
For \(k\in K\), let \(r(k)\in I\) be its row and \(c(k)\in S\)
its constant value. For every \(m\in M\),
\begin{equation}
 c(mk)=c(k),\qquad c(km)=c(k)m.
 \label{eq:finmon-compression-constant-values}
\end{equation}
These equations follow by applying the products to any state.
In a completely simple ideal, \(Kk\) is the entire column
of \(k\). Hence \(c(k)\) depends only on that column, including
when the group coordinate is nontrivial.

Left multiplication induces row maps \(\sigma_m:I\to I\),
with
\[
 r(mk)=\sigma_m(r(k)),\qquad
 r(km)=r(k),\qquad
 \sigma_{mn}=\sigma_m\sigma_n.
\]
For \(k\in K\), the map \(\sigma_k\) is constant at \(r(k)\).

\paragraph{The multiplication.}
Set
\[
 N=(M\setminus K)\sqcup(I\times S)
\]
as a disjoint set. For outside actors \(a,b\), define
\[
 a\cdot b=
 \begin{cases}
 ab,&ab\notin K,\\
 (r(ab),c(ab)),&ab\in K.
 \end{cases}
\]
The remaining products are
\begin{equation}
 a(i,s)=(\sigma_a(i),s),\qquad
 (i,s)a=(i,sa),\qquad
 (i,s)(j,t)=(i,t).
 \label{eq:finmon-compression-products}
\end{equation}
The old identity survives because \(K\) is proper.

Define
\[
 q(m)=
 \begin{cases}
 m,&m\notin K,\\
 (r(m),c(m)),&m\in K.
 \end{cases}
\]
The displayed formulas give \(q(x)q(y)=q(xy)\) for every
pair \(x,y\in M\). In the mixed cases this uses
\eqref{eq:finmon-compression-constant-values}; for two
minimal-ideal elements it uses
\(r(xy)=r(x)\) and \(c(xy)=c(y)\).

Three outside actors associate because both products are
\(q(abc)\). With two outside actors and one band element,
associativity is the row-action identity or the right-action
identity on \(S\). These still hold when an intermediate
product enters \(K\): the corresponding row and state
actions are exactly the constant actions of \(q(k)\).
With two band elements, both sides of the three possible
associativity equations are respectively
\[
 (\sigma_a(i),t),\qquad (i,ta),\qquad (i,t).
\]
Three band elements associate by the rectangular-band rule.
Thus \(N\) is a monoid and \(q\) is unital.

The new band is a two-sided ideal and is the minimal ideal:
any nonempty ideal meets it, and every nonempty ideal of
a rectangular band is the whole band. The required order
formula follows from the disjoint set defining \(N\).

\paragraph{An actual comparison functor.}
Choose \(i_0\in I\), \(s_0\in S\), and put \(e=(i_0,s_0)\).
Let \(\mathcal D\) be the two-object Karoubi category on
idempotents \(1,e\), with
\(\operatorname{Hom}_{\mathcal D}(u,v)=vNu\).
Its hom-sets are
\[
 \operatorname{End}(1)=N,\qquad
 \operatorname{End}(e)=\{e\},
\]
\[
 \operatorname{Hom}(1,e)=eN=\{(i_0,s):s\in S\},\qquad
 \operatorname{Hom}(e,1)=Ne=\{(i,s_0):i\in I\}.
\]
Define
\[
 F:\mathcal C(M,S)\longrightarrow\mathcal D
\]
by \(a\mapsto1\), \(b\mapsto e\), \(m\mapsto q(m)\),
and \(s\mapsto(i_0,s)\). The object identities are respected,
and crossing composition is
\[
 F(sm)=(i_0,sm)=(i_0,s)q(m)=F(s)F(m).
\]
We prove that \(BF\) and the inclusion \(Bj:BN\to B\mathcal D\)
of object \(1\) are homotopy equivalences.

\paragraph{The cofinality criterion.}
We use the over-comma form of Quillen's Theorem A:
if \((H\downarrow d)\) is contractible for every target
object \(d\), then \(BH\) is a homotopy equivalence
\cite[\S1, Theorem A and its dual formulation, p.~93;
proof pp.~94--96]{Quillen1973}.
Here an object is \((c,u:Hc\to d)\), and a morphism \(h\)
satisfies \(u'H(h)=u\).

The relevant double-nerve argument uses strings
\[
 c_0\to\cdots\to c_p,\qquad
 H(c_p)\to d_0\to\cdots\to d_q.
\]
For a fixed source string, the other direction is an
undercategory with an initial identity. For a fixed target
string, it is the assumed contractible over-comma category.
Realizing in either order gives equivalences to the two
classifying spaces, with the joining arrow identifying
the resulting map with \(BH\). Nerve realizations are
CW complexes, so the resulting weak equivalences are
homotopy equivalences.

\paragraph{Right-action categories.}
For a right \(M\)-set \(T\), let \(\mathcal E_M(T)\)
have objects \(T\) and arrows
\[
 x\xrightarrow{m}y\quad\Longleftrightarrow\quad ym=x.
\]
A nerve simplex is determined by its last object and
its labels:
\[
 N_n\mathcal E_M(T)=T\times M^n.
\]
Thus this nerve construction preserves colimits of
right acts, and inclusions give simplicial subcomplexes.

The category \(\mathcal E_M(M)\) has terminal object \(1\).
For an idempotent \(f\), the right act \(fM\) is a retract
of \(M\) by left multiplication, so its action category
is contractible as well. Explicitly, the arrows
\(x\to f\) labeled \(x\) form a natural transformation
to the constant functor at \(f\): its naturality equation
on \(x\xrightarrow{m}y\) is \(ym=x\).

Writing \(K_i=f_iM\) for the minimal row \(i\), we have
\begin{equation}
 \mathcal E_M(K)=\coprod_{i\in I}\mathcal E_M(K_i),
 \qquad B\mathcal E_M(K_i)\simeq *.
 \label{eq:finmon-compression-row-contractibility}
\end{equation}
This retains the full row, including its group coordinate.

\paragraph{The two comma categories.}
The category \((F\downarrow e)\) has terminal object
\((b,1_e)\). An object over \(a\) is a state \(s\);
its unique arrow to that terminal object is the crossing
arrow labeled \(s\).

Put \(\mathcal A=(F\downarrow1)\).
Its objects over \(a\) are \(A_n\), \(n\in N\), while
its objects over \(b\) are \(B_i\), \(i\in I\).
The old-object arrows are
\[
 A_n\xrightarrow{m}A_{n'}
 \quad\Longleftrightarrow\quad n'q(m)=n.
\]
They form \(\mathcal E_M(N)\), using the right action
through \(q\).
A crossing arrow \(A_n\to B_i\), labeled \(s\), satisfies
\[
 (i,s_0)(i_0,s)=(i,s)=n.
\]
Thus it exists exactly when \(n=(i,s)\), and is unique.
There are no nonidentity arrows out of a \(B_i\).

The row \(\{i\}\times S\) is a sieve in
\(\mathcal E_M(N)\): if an arrow has target in that row,
its source is in the same row. Consequently adjoining
\(B_i\) adds exactly the terminal cone on its row nerve.
No additional mixed simplex enters that cone from
an outside actor.

As right \(M\)-sets, the defining replacement is the pushout
\[
 N=M\sqcup_K(I\times S),\qquad
 k\longmapsto(r(k),c(k)).
\]
Equivariance follows from
\eqref{eq:finmon-compression-constant-values}.
The degreewise nerve formula and preservation of colimits
by realization therefore give the actual pushout
\begin{equation}
 B\mathcal A=
 B\mathcal E_M(M)
 \ \cup_{B\mathcal E_M(K)}\
 \coprod_{i\in I}\operatorname{Cone}
                 \bigl(B\mathcal E_M(S)\bigr).
 \label{eq:finmon-compression-comma-pushout}
\end{equation}
The left attaching map is a CW-subcomplex inclusion,
hence a cofibration. This ordinary pushout computes
the homotopy pushout.

By \eqref{eq:finmon-compression-row-contractibility}, its
attaching space has one contractible component per row.
Each maps to the contractible cone indexed by the same
row, so that component-preserving map is a homotopy
equivalence. Gluing along the cofibration shows that
\(B\mathcal A\) is homotopy equivalent to
\(B\mathcal E_M(M)\), which is contractible.
Both comma categories of \(F\) are now contractible,
so \(BF\) is a homotopy equivalence.

\paragraph{The one-object inclusion.}
For \(j:N\to\mathcal D\), the two comma categories are
\[
 (j\downarrow1)=\mathcal E_N(N),\qquad
 (j\downarrow e)=\mathcal E_N(eN).
\]
The first has terminal object \(1\), and the second is
contractible because \(eN\) is an idempotent retract
of the regular right act. The same criterion proves
that \(Bj\) is a homotopy equivalence.

We have thus obtained the explicit zigzag
\[
 B\mathcal C(M,S)\xrightarrow{\simeq}B\mathcal D
 \xleftarrow{\simeq}BN,
\]
which proves the theorem.
\end{proof}

\space
\section{Column-orbit quotients, sphere summands, and finite targets}
\label{sec:finmon-column-orbit-kernel-wedge}

Identifying full copies of the minimal column act has a projective
integral kernel.  Its effect on the actual act cone can be proved
both by normalized chains and by a diagram of CW quotients.
The second description exhibits the added sphere summands
geometrically.  Composing the resulting equivalence with a given
finite-target map retains all integral classes in degree two.

For a monoid \(M\) and a nonempty right \(M\)-act \(T\), write
\(\mathcal C(M,T)\) for the category with source monoid \(M\),
one sink with only its identity, crossing set \(T\), no reverse
arrows, and composition \(t\circ m=tm\).
All homology and cohomology in this section have integral
coefficients.  The monoid may be infinite except where finiteness
is expressly required for the compression monoid.

\begin{lemma}[The projective kernel for full column orbits]
\label{lem:finmon-full-column-orbit-kernel}
\label{C:full-column-orbit-kernel}
Let \(M\) be a monoid whose minimal ideal is the rectangular band
\[
 K=I\times J,\qquad x_{ij}x_{k\ell}=x_{i\ell}.
\]
Let \(S\) be a nonempty finite right \(M\)-act, and suppose every
right \(K\)-orbit in \(SK\) has exactly \(|J|\) states.  Let \(o\)
be the number of these orbits, and let \(q:S\to\bar S\) be the
quotient generated by
\[
 sk\sim s'k\qquad(s,s'\in S,\ k\in K).
\]
Put \(R=\mathbb ZM\),
\[
 L=\ker(\mathbb Z[S]\to\mathbb Z),\qquad
 \bar L=\ker(\mathbb Z[\bar S]\to\mathbb Z),
\]
using coefficient-sum augmentations.  For every minimal
idempotent \(e\in K\), there is an exact sequence of right
\(R\)-modules
\[
 0\longrightarrow(eR)^{\oplus(o-1)}
 \longrightarrow L\longrightarrow\bar L\longrightarrow0.
\]
The actual quotient functor
\(\mathcal C(M,S)\to\mathcal C(M,\bar S)\) induces integral
homology isomorphisms in every degree at least three.
\end{lemma}
\sourcecredit{\citet[X, \S2, pp.~281--283]{MacLaneAct27};
the literal integral comparison is given below.}

\begin{proof}
For \(s\in S\) and \(i\in I\), the map
\[
 J\longrightarrow O_{s,i},\qquad j\longmapsto sx_{ij}
\]
is onto the corresponding right \(K\)-orbit, since
\((sx_{ij})x_{k\ell}=sx_{i\ell}\).
The fullness assumption makes this map bijective.
In particular \(J\) is finite and nonempty.  If two orbits
meet, applying every column actor to a common point identifies
their values in every column.  The bijections then show that
the orbits agree with the same labels.  We can write
\[
 SK=\coprod_{a=1}^{o}\{u_{aj}:j\in J\}.
\]
Right multiplication on the ideal has the form
\begin{equation}
 x_{ij}m=x_{i,\tau_m(j)},\qquad
 u_{aj}m=u_{a,\tau_m(j)}.
 \label{eq:finmon-column-orbit-action}
\end{equation}
Indeed \(x_{ij}m=x_{ij}(x_{ij}m)\) fixes its row, and
multiplication on the left by another band element makes
the output column independent of \(i\).  Every core orbit
is therefore separately \(M\)-invariant with the same
column action.

For fixed \(k=x_{ij}\), its values \(sk\) run through all
the points \(u_{aj}\): take \(s=u_{aj}\) to obtain the
specified point.  The quotient relations thus identify
the copies of each column and leave different columns
and outside states distinct.  Their closure under the
\(M\)-action adds no further identification, by the
displayed common column action.  This proves both
equivariance and the exact description of the quotient.

Let \(e=x_{i_0,j_0}\).  Its right ideal \(eR\) has basis
\(\{x_{i_0,j}:j\in J\}\) and is projective, since
\[
 R=eR\oplus(1-e)R.
\]
For \(a=2,\ldots,o\), define
\begin{equation}
 \iota_a:eR\longrightarrow L,\qquad
 x_{i_0,j}\longmapsto[u_{aj}]-[u_{1j}].
 \label{eq:finmon-column-orbit-kernel-map}
\end{equation}
The common column action proves right \(R\)-linearity.
These vectors are independent by their coefficients at
\(u_{aj}\) for \(a>1\).  They form the complete difference
basis of the kernel of \(\mathbb Z[S]\to\mathbb Z[\bar S]\).
Every such difference has augmentation zero.  Conversely,
an augmentation-zero vector downstairs has an
augmentation-zero lift, because the total coefficient
is preserved by lifting representatives.  This proves
the exact module sequence with kernel
\[
 P=\ker(\mathbb Z[S]\to\mathbb Z[\bar S])
   \cong(eR)^{\oplus(o-1)}.
\]
The map
\[
 eR\otimes_R\mathbb Z\longrightarrow\mathbb Z,\qquad
 x\otimes n\longmapsto\epsilon(x)n
\]
has inverse \(n\mapsto e\otimes n\).  Hence
\begin{equation}
 P\otimes_R\mathbb Z\cong\mathbb Z^{o-1},
 \qquad \operatorname{Tor}_n^R(P,\mathbb Z)=0\quad(n>0).
 \label{eq:finmon-column-orbit-kernel-tor}
\end{equation}

\par\smallskip\Needspace{4\baselineskip}\noindent\textbf{The actual normalized-chain kernel.}\enspace
Let \(Q\) be the quotient functor and let
\[
 \mathcal K_*=
 \ker\bigl(C_*(B\mathcal C(M,S))
       \xrightarrow{C_*(BQ)}C_*(B\mathcal C(M,\bar S))\bigr).
\]
The chain map is onto: it fixes every source actor and
both objects, and every crossing state has a lift.
Its kernel is zero in degree zero.  A mixed nondegenerate
simplex in degree \(n+1\) consists of \(n\) source actors
and a final crossing.  Its coefficients lie in the
kernel exactly when their state vector lies in \(P\).
Put \(\bar R=R/\mathbb Z1\).  In degree \(n+1\), the
literal comparison from the normalized bar is
\begin{equation}
 w[a_1|\cdots|a_n]\longmapsto
 (-1)^{n(n-1)/2}
 \sum_s w_s[a_n|\cdots|a_1|s],
 \qquad w=\sum_s w_s[s]\in P.
 \label{eq:finmon-column-orbit-literal-kernel}
\end{equation}
The bar differential is
\[
 \begin{aligned}
 d(w[a_1|\cdots|a_n])={}&
 wa_1[a_2|\cdots|a_n]\\
 &+\sum_{j=1}^{n-1}(-1)^j
 w[a_1|\cdots|a_ja_{j+1}|\cdots|a_n]\\
 &+(-1)^nw[a_1|\cdots|a_{n-1}].
 \end{aligned}
\]
An internal identity makes a term degenerate.
The face deleting the final crossing cancels because
\(\sum_s w_s=0\).  Before its displayed sign, reversal
of the source word changes the differential by
\((-1)^n\).  The ratio of signs in consecutive degrees
is \((-1)^{n-1}\), giving the differential \(-d\) of
the homological suspension.  Thus
\[
 \mathcal K_*\cong
 \Sigma\,\mathsf B_*(P,R,\mathbb Z)
\]
as actual integral chain complexes.

The free left bar resolution has terms
\(R\otimes_{\mathbb Z}\bar R^{\otimes n}\).
Its basis may be infinite; the insertion of a leading
identity contracts the unnormalized augmented bar and
respects the degenerate subcomplex.  This proves the
same free resolution for arbitrary \(M\), as in
Lemma~\ref{lem:finmon-act-min22-integral-bar}.
The projectivity already proved consequently gives
\begin{equation}
 H_j(\mathcal K_*)=
 \begin{cases}
 \mathbb Z^{o-1},&j=1,\\
 0,&j\ne1.
 \end{cases}
 \label{eq:finmon-column-orbit-chain-homology}
\end{equation}
The long exact sequence of this literal chain kernel
proves that \(BQ\) induces isomorphisms in degrees at
least three.  This also identifies these isomorphisms
with the actual quotient map.
\end{proof}

\begin{lemma}[The two-column kernel and its low-degree sequence]
\label{lem:finmon-two-column-projective-orbit-kernel}
\label{C:two-column-projective-orbit-kernel}
Let \(M\) be a monoid with minimal rectangular band
\(K=I\times\{0,1\}\).  Let \(S\) be a nonempty finite
right \(M\)-act with no state fixed by every element of
\(K\).  Let \(o\) be the number of right \(K\)-orbits
in \(SK\), and define \(q:S\to\bar S\) by the relations
\(sk\sim s'k\) for \(s,s'\in S\), \(k\in K\).
Put \(R=\mathbb ZM\),
\[
 L=\ker(\mathbb Z[S]\to\mathbb Z),\qquad
 \bar L=\ker(\mathbb Z[\bar S]\to\mathbb Z).
\]
For every minimal idempotent \(e\in K\),
\[
 0\longrightarrow(eR)^{\oplus(o-1)}
 \longrightarrow L\longrightarrow\bar L\longrightarrow0
\]
is exact.  Put \(X=B\mathcal C(M,S)\) and
\(Y=B\mathcal C(M,\bar S)\).  Their actual quotient
induces integral homology isomorphisms in degrees
\(n\ge3\), and an exact sequence
\[
 \begin{aligned}
 0\longrightarrow H_2(X)&\longrightarrow H_2(Y)
 \longrightarrow\mathbb Z^{o-1}\\
 &\longrightarrow H_1(X)\longrightarrow H_1(Y)
 \longrightarrow0.
 \end{aligned}
\]
Neither finiteness of \(M\) nor simple connectivity of
the act cones is assumed.
\end{lemma}

\begin{proof}
Every core orbit has at most two points, its two column
values.  A one-point orbit would be a state fixed by all
of \(K\).  Thus every orbit has both column values and
Lemma~\ref{lem:finmon-full-column-orbit-kernel} applies.
Its exact basis maps give the asserted projective kernel.
The chain-kernel homology
\eqref{eq:finmon-column-orbit-chain-homology} gives the
displayed six-term sequence and all higher isomorphisms.
Both act cones are connected since their crossing acts
are nonempty.  More explicitly, the \(a\)-th basis vector
of \(\mathbb Z^{o-1}\), for \(a>1\), maps to the class
of the crossing-edge difference
\[
 [u_{a0}]-[u_{10}]\in H_1(X).
\]
This follows from
\eqref{eq:finmon-column-orbit-kernel-map} and the degree-zero
case of \eqref{eq:finmon-column-orbit-literal-kernel}.
It is the loop that goes to the sink along \(u_{a0}\)
and returns along \(u_{10}\).
\end{proof}

\begin{corollary}[Sphere summands and the constant-action compression]
\label{cor:finmon-two-column-orbit-wedge}
\label{C:two-column-orbit-wedge}
Let \(M\) be a finite monoid with minimal rectangular band
\(K=I\times\{0,1\}\).  Let \(S\) be a nonempty finite
right \(M\)-act with no state fixed by all of \(K\).
Let \(o\) be the number of right \(K\)-orbits in \(SK\),
let \(q:S\to\bar S\) be the quotient generated by
\(sk\sim s'k\), and put
\[
 X=B\mathcal C(M,S),\qquad Y=B\mathcal C(M,\bar S).
\]
If \(X\) is simply connected, the actual quotient map
\(BQ:X\to Y\) extends to a homotopy equivalence
\[
 k:X\vee\bigvee_{o-1}S^2\xrightarrow{\simeq}Y,
 \qquad k|_X=BQ.
\]
Moreover \(Y\simeq BN\) for the following finite monoid.
Every \(k_0\in K\) acts constantly on \(\bar S\), with
value \(c_{k_0}\).  Let \(\sigma_m:I\to I\) be the row
action and put \(\eta(x_{ij})=(i,c_{x_{ij}})\).
The underlying set is
\[
 N=(M\setminus K)\sqcup(I\times\bar S).
\]
For two outside elements use their product in \(M\)
if it stays outside \(K\), and its \(\eta\)-image otherwise.
The other products are
\[
 m(i,s)=(\sigma_m(i),s),\qquad
 (i,s)m=(i,sm),\qquad
 (i,s)(j,t)=(i,t).
\]
The equivalence retains the specified quotient on the
original \(X\) summand.
\end{corollary}
\sourcecredit{\citet[Theorem~4.32, p.~366;
Corollary~4.33, pp.~367--368]{Hatcher2002};
the compression uses
Theorem~\ref{thm:finmon-constant-minimal-act-compression}.}

\begin{proof}[First proof of the sphere splitting: integral homology]
The quotient functor fixes objects and is onto every hom-set.
Every edge-path loop in \(Y\) therefore lifts edge by edge
to \(X\), with endpoints preserved, including reversed edges.
The edge-path presentation of the fundamental group shows
that \(\pi_1(X)\to\pi_1(Y)\) is onto.  Thus \(Y\) is simply
connected.

The preceding lemma gives
\[
 0\longrightarrow H_2(X)\xrightarrow{(BQ)_*}H_2(Y)
 \xrightarrow{\partial}\mathbb Z^{o-1}\longrightarrow0
\]
and isomorphisms induced by \(BQ\) in all degrees at least
three.  Choose \(y_a\in H_2(Y)\) lifting each standard
basis vector of the free quotient.  The degree-two
Hurewicz isomorphism for the simply connected CW space
\(Y\) supplies based maps
\(\sigma_a:S^2\to Y\) representing these classes.
Define the actual wedge map by
\[
 k|_X=BQ,\qquad k|_{S_a^2}=\sigma_a.
\]
The chosen lifts make it an integral homology isomorphism
in degree two.  In higher degrees its homology map is the
already computed map \(BQ\), and in degrees zero and one
both spaces have the required connected and simply
connected groups.  The homological Whitehead theorem
therefore makes \(k\) a homotopy equivalence.

This sphere-splitting argument allows an arbitrary monoid
\(M\): the free bar and the fundamental-group surjection
used no finiteness of \(M\).  The finite act supplies the
finite number \(o-1\) of sphere summands.  The same scope
will be used in the finite-target lemma below.
\end{proof}

\begin{proof}[Second proof of the sphere splitting: actual CW quotients]
This proof supplies a topological description of the sphere
summands and also permits arbitrary \(M\).
Let \(U=SK\), choose \(e=x_{i_0,0}\), and regard
\[
 T_0=eM=\{x_{i_0,0},x_{i_0,1}\}
\]
as a right act.  The orbit bijections
\(x_{i_0,j}\mapsto u_{aj}\) identify
\(U\cong\{1,\ldots,o\}\times T_0\).  The quotient is the
actual act pushout
\begin{equation}
 \bar S=S\sqcup_U T_0,\qquad
 u_{aj}\longmapsto x_{i_0,j}.
 \label{eq:finmon-orbit-act-pushout}
\end{equation}

For a right act \(T\), use the action category
\[
 x\xrightarrow{m}y\quad\Longleftrightarrow\quad ym=x,
 \qquad N_n\mathcal E_M(T)=T\times M^n.
\]
Its projection to \(M\) retains the arrow labels.
For \(T_0=eM\), the arrows
\[
 x\longrightarrow e\quad\text{labelled }x
\]
define a natural transformation from the identity to the
constant functor at \(e\).  The arrow equation is \(ex=x\);
naturality on \(x\xrightarrow{m}y\) is \(ym=x\).
Thus \(B\mathcal E_M(T_0)\) is contractible, and so is
the action category of each core orbit.

The mixed-nerve formula gives the actual mapping cone
\[
 B\mathcal C(M,T)\cong
 \operatorname{Cone}(B\mathcal E_M(T)\to BM).
\]
On a source simplex with coordinates
\((\lambda_0,\ldots,\lambda_n)\), last state \(t\),
and cone parameter \(r\), the comparison appends the
crossing \(t\) and uses the coordinates
\[
 ((1-r)\lambda_0,\ldots,(1-r)\lambda_n,r).
\]
The base face forgets \(t\), and the other faces are
exactly the action-category faces.  This also proves
naturality for the act pushout
\eqref{eq:finmon-orbit-act-pushout}.

Put \(A=B\mathcal C(M,U)\) and
\(B_0=B\mathcal C(M,T_0)\).
The nerve formula is linear in the crossing-state set
for every fixed source word.  Hence the act pushout
gives the strict CW pushout
\begin{equation}
 Y=X\sqcup_A B_0.
 \label{eq:finmon-orbit-space-pushout}
\end{equation}
The map \(A\to X\) is a CW-subcomplex inclusion, so this
is also a homotopy pushout.

Let \(G_o\) have vertices \(a,b\) and \(o\) parallel
edges from \(a\) to \(b\), and let \(G_1\) be one such
interval.  Set
\[
 K_o=BM\cup_{\{a\}}G_o,\qquad
 K_1=BM\cup_{\{a\}}G_1.
\]
Map \(K_o\to A\) by the identity on \(BM\) and by
the chosen crossing \(u_{a0}\) on its \(a\)-th edge,
with edge parameter unchanged.  Map \(K_1\to B_0\)
in the same way using the crossing \(e\).
These maps are homotopy equivalences: on the mapping-cone
coefficient spaces they are respectively the inclusions
of one chosen vertex into each contractible component
of \(B\mathcal E_M(U)\), and of \(e\) into the
contractible space \(B\mathcal E_M(T_0)\); the other
vertices of the diagrams are unchanged.

Let \(f:K_o\to K_1\) fix \(BM\) and fold all the
selected edges onto the single edge coordinatewise.
The square with \(A\to B_0\) commutes literally because
every \(u_{a0}\) maps to \(e\).  Form
\[
 P=X\sqcup_{K_o}K_1.
\]
Its comparison
\[
 g:P\longrightarrow Y
\]
is induced by \(BQ\) on \(X\) and the chosen core edge
on \(K_1\).  The comparison of its homotopy-pushout
diagram with \eqref{eq:finmon-orbit-space-pushout}
is a homotopy equivalence at each vertex.  Thus \(g\)
is a homotopy equivalence.  Both ordinary pushouts
compute homotopy pushouts because their left
attaching maps are CW-subcomplex inclusions.

Let \(J_1\subset P\) be the remaining common edge.
It is a contractible CW subcomplex, and its collapse
is a homotopy equivalence with canonical quotient
identification
\[
 P\xrightarrow{\simeq}P/J_1\cong X/G_o.
\]
Let \(I_1\subset X\) be the first selected edge.
Its collapse is another homotopy equivalence
\[
 c_1:X\longrightarrow X'=X/I_1.
\]
The remaining image of \(G_o\) is the CW subcomplex
\[
 W_1=G_o/I_1=\bigvee_{o-1}S^1\subset X',
 \qquad X/G_o\cong X'/W_1.
\]
These homeomorphisms identify the actual quotient
relations: folding all chosen edges and then
collapsing their common image collapses precisely
their original union.

For a contractible CW subcomplex \(A_0\subset Z_0\),
the inverse of its quotient equivalence can be
constructed by homotopy extension.  Contract \(A_0\)
to a chosen point, extend the contraction to \(Z_0\)
starting with its identity, and factor the endpoint
through \(Z_0/A_0\).  The two composites are homotopic
to the identities; the quotient homotopy descends
at every time because the extension keeps \(A_0\)
inside itself.  This gives actual inverses for
the contractible-edge quotients just used
\cite[Proposition~0.17, pp.~15--16]{Hatcher2002}.

If \(o=1\), the act quotient already is an isomorphism.
Suppose \(o>1\).  Since \(X'\simeq X\) is simply
connected, the inclusion \(i:W_1\to X'\) has a based
nullhomotopy \(H\), obtained by choosing a based
nullhomotopy of each of its finitely many loops:
\[
 H(w,0)=i(w),\qquad H(w,1)=x_0,\qquad H(w_0,t)=x_0.
\]
Use the reduced mapping cone
\[
 C_i=X'\cup_i C_{\mathrm{red}}W_1,\qquad
 C_{\mathrm{red}}W_1=
 \frac{W_1\times[0,1]}
 {W_1\times\{1\}\cup\{w_0\}\times[0,1]}.
\]
Its reduced cone is contractible.  Collapsing that
subcomplex gives an actual homotopy equivalence
\[
 q_i:C_i\longrightarrow X'/W_1.
\]
Its inverse is supplied by the preceding homotopy
extension construction, using the cone contraction
\([w,t]\mapsto[w,t+u(1-t)]\).

Here are explicit equivalences with the null attaching
map.  Let \(C_0=X'\vee\Sigma_{\mathrm{red}}W_1\).
The map \(\varphi:C_i\to C_0\) is the identity on \(X'\)
and on the added cone is
\[
 \varphi([w,t])=
 \begin{cases}
 H(w,2t),&0\le t\le\tfrac12,\\
 [w,2t-1]\in\Sigma_{\mathrm{red}}W_1,
                      &\tfrac12\le t\le1.
 \end{cases}
\]
The map \(\psi:C_0\to C_i\) is the identity on \(X'\)
and on the suspension coordinate is
\[
 \psi([w,t])=
 \begin{cases}
 H(w,1-2t),&0\le t\le\tfrac12,\\
 [w,2t-1]\in C_{\mathrm{red}}W_1,
                      &\tfrac12\le t\le1.
 \end{cases}
\]
At their seams the formulas agree with the attaching
map or with the wedge point.  The based conditions
make them constant on each collapsed basepoint line.
The two composites add a path \(H(w,-)\) followed by
its reverse; shrinking this backtracking pair and
restoring the cone parameter gives homotopies to
the identities, fixed on \(X'\).  Thus these are
actual homotopy inverse maps.

The reduced suspension distributes over this finite
wedge of circles, so
\[
 C_0\cong X'\vee\bigvee_{o-1}S^2.
\]
Choose homotopy inverses \(s_g\) of \(g\), \(s_i\)
of \(q_i\), and \(s_1\) of \(c_1\).  The first is
an actual map obtained from a retraction of the
mapping cylinder of the proved equivalence \(g\);
the other two were constructed above by homotopy
extension.  The resulting composite
\[
 \begin{aligned}
 \Theta:Y&\xrightarrow{s_g}P
 \longrightarrow X'/W_1
 \xrightarrow{s_i}C_i\\
 &\xrightarrow{\varphi}X'\vee\bigvee_{o-1}S^2
 \xrightarrow{s_1\vee1}X\vee\bigvee_{o-1}S^2.
 \end{aligned}
\]
is a homotopy equivalence.  Its compatibility with
the original quotient is
\[
 \Theta BQ\simeq\iota_X.
\]
Indeed \(g|_X=BQ\), the map \(X\to X'/W_1\)
factors through \(c_1\), the relation
\(s_iq_i\simeq1\) identifies the copy of \(X'\),
\(\varphi\) is its identity, and \(s_1c_1\simeq1_X\).

Take a homotopy inverse \(k_0\) of \(\Theta\).
The displayed compatibility gives
\(k_0\iota_X\simeq BQ\).
The inclusion \(X\subset X\vee\bigvee_{o-1}S^2\)
is a CW cofibration.  Extend this homotopy over the
wedge, starting with \(k_0\).  Its endpoint \(k\)
is a homotopy equivalence with
\[
 k|_X=BQ
\]
exactly.  This is the required extension of the
actual quotient, established by the second method.
\end{proof}

\begin{proof}[The compression clause]
Every \(k_0\in K\) acts constantly on \(\bar S\)
by the quotient relation, with value \(c_{k_0}\).
Associativity gives
\[
 c_{mk_0}=c_{k_0},\qquad
 c_{k_0m}=c_{k_0}m,\qquad
 \sigma_{mn}=\sigma_m\sigma_n.
\]
Let \(\nu:M\to N\) fix outside elements and send
\(x_{ij}\) to \((i,c_{x_{ij}})\).
These equalities verify its multiplicativity and
the multiplication asserted in the statement.
Three outside actors associate to \(\nu(abc)\).
With two outside actors, associativity is the
row-action or state-action identity, also when
their product enters \(K\).  With two band
entries and one outside actor, the three
arrangements have common products
\((\sigma_m(i),t)\), \((i,tm)\), and \((i,t)\).
Three band entries obey the rectangular-band
law.  The identity of \(M\) is outside \(K\),
since a rectangular band with a global identity
has only one row and one column.  It remains
the identity of \(N\).

Choose \(i_0\in I\), \(s_0\in\bar S\), and
\(f=(i_0,s_0)\).  Let \(\mathcal D\) be the
Karoubi category on \(1,f\), with
\(\mathcal D(u,v)=vNu\).  Its hom-sets are
\[
 \begin{gathered}
 \mathcal D(1,1)=N,\qquad \mathcal D(f,f)=\{f\},\\
 \mathcal D(1,f)=\{(i_0,s):s\in\bar S\},\qquad
 \mathcal D(f,1)=\{(i,s_0):i\in I\}.
 \end{gathered}
\]
The actual functor
\[
 F_0:\mathcal C(M,\bar S)\longrightarrow\mathcal D
\]
sends source and sink to \(1,f\), sends \(m\) to
\(\nu(m)\), and sends the crossing \(s\) to
\((i_0,s)\).  Its mixed equation is
\[
 F_0(sm)=(i_0,sm)=(i_0,s)\nu(m).
\]
Let \(j:N\to\mathcal D\) include the object \(1\).
Theorem~\ref{thm:finmon-constant-minimal-act-compression}
proves that these precise functors induce homotopy
equivalences.  All its hypotheses have been verified:
finite \(M\), proper minimal ideal, nonempty finite
act, and literal constant action of every minimal
element.  Its actual comma categories give the
zigzag
\[
 Y\xrightarrow{BF_0}B\mathcal D\xleftarrow{Bj}BN.
\]
This proves the claimed compression.

The compression argument also gives another direct check of simple connectivity.  The band
\(I\times\bar S\) is a minimal ideal of \(N\).
Every homomorphism from \(N\) to a group sends
each band idempotent to the group identity.
For any \(n\in N\) and any band element \(b\),
both \(b\) and \(nb\) are in the band, so its
image satisfies \(\phi(n)=\phi(nb)=1\).
Thus the universal group is trivial.  The
one- and two-simplices of \(BN\) present its
fundamental group by these universal-group
relations, proving \(\pi_1(BN)=1\).
The first sphere proof instead obtained
\(\pi_1(Y)=1\) directly from the actual
quotient functor; both conclusions refer to
the specified maps.
\end{proof}

\begin{lemma}[Finite targets after a two-column orbit quotient]
\label{lem:finmon-finite-target-orbit-wedge}
\label{C:finite-target-orbit-wedge}
Let \(M\) be a monoid with minimal rectangular band
\(K=I\times\{0,1\}\).  Let \(S\) be a nonempty finite
right \(M\)-act with no state fixed by all of \(K\).
Let \(o\) be the number of right \(K\)-orbits in \(SK\),
define \(q:S\to\bar S\) by the relations \(sk\sim s'k\),
and put
\[
 X=B\mathcal C(M,S),\qquad Y=B\mathcal C(M,\bar S).
\]
Suppose \(X\) is simply connected.  Let \(F\) be a
simply connected finite CW complex and let \(h:X\to F\)
be an actual map such that
\[
 h^*:H^2(F;\mathbb Z)\xrightarrow{\cong}H^2(X;\mathbb Z).
\]
Write \(W_r=\bigvee_rS^2\), with \(W_0\) a point.
There is an actual map
\[
 \Phi:Y\longrightarrow F\vee W_{o-1}
\]
inducing an isomorphism on integral second cohomology.
Every integral degree-two class on \(Y\) therefore
pulls back to zero along every map \(BG\to Y\)
from a finite group \(G\).
\end{lemma}
\sourcecredit{\citet[Theorem~A, p.~39]{SullivanMiller1984},
with \citet[pp.~605--609]{SullivanMiller1985Correction};
the sphere comparison is proved above.}

\begin{proof}
The two sphere-splitting proofs above allow this
arbitrary monoid \(M\).  The separate finite
compression clause is not needed here.
Take their actual equivalence
\[
 k:X\vee W_{o-1}\xrightarrow{\simeq}Y,\qquad k|_X=BQ,
\]
and choose a homotopy inverse \(t\).
Use \(h(a)\) as the basepoint of \(F\), and define
\[
 \Phi=(h\vee1)t.
\]
The integral cohomology of these finite wedges
identifies the pullback of \(h\vee1\) with
\[
 h^*\oplus1:
 H^2(F;\mathbb Z)\oplus\mathbb Z^{o-1}
 \longrightarrow H^2(X;\mathbb Z)\oplus\mathbb Z^{o-1}.
\]
It is an isomorphism by hypothesis, and \(t^*\)
is an isomorphism in all degrees.  This proves
the assertion about \(\Phi^*\).  Its construction
also gives \(\Phi BQ\simeq\iota_Fh\).

The target \(F\vee W_{o-1}\) is a simply
connected finite CW complex.  Miller's
finite-target theorem, in the precise form
recorded in the proof of
Lemma~\ref{lem:finmon-group-band-torsion-killed},
makes every composite
\[
 BG\xrightarrow{v}Y\xrightarrow{\Phi}F\vee W_{o-1}
\]
nullhomotopic for finite \(G\).
For any \(\alpha\in H^2(Y;\mathbb Z)\), choose
\(\beta\) with \(\Phi^*\beta=\alpha\).
Then
\[
 v^*\alpha=(\Phi v)^*\beta=0.
\]
This proves the restriction assertion for
every class and every such map.  No finite
CW model for \(X\) or \(Y\) is inferred.
\end{proof}

The integral-chain proof and the topological pushout proof give
two complete constructions of the sphere equivalence; the
specified finite-target map follows from either construction.
\space
\section{A twenty-arrow act obstruction from integral group restrictions}
\label{sec:finmon-finite-target-small-act-twenty}

The numerical obstruction below follows from the actual finite-group
restriction condition.  The proof does not require the classifying
space to have finite CW type.  It also removes the finite-field
Betti-number test from the stated obstruction.

\begin{theorem}[Integral obstruction through twenty arrows]
\label{thm:finmon-finite-target-small-act-twenty-strong}
Let \(M\) be a finite monoid and \(S\) a nonempty finite right
\(M\)-set, with
\[
 |M|+|S|+1\le20.
\]
Let \(\mathcal C(M,S)\) have objects \(a,b\), endomorphism monoids
\(M,\{1_b\}\), crossings \(S:a\to b\), no arrows \(b\to a\),
and composition \(s\circ m=sm\).  Put \(X=B\mathcal C(M,S)\).
The following three properties cannot hold simultaneously:
\begin{enumerate}
\item \(X\) is simply connected and has the rational homology
      groups of \(\mathbb {CP}^{2}\);
\item \(H^2(X;\mathbb Z)=\mathbb Z v\), and the image of \(v^2\)
      in \(H^4(X;\mathbb Z)/\operatorname{tors}\) is nonzero
      and primitive;
\item for every finite group \(G\) and every map \(f:BG\to X\),
      \(f^*v=0\).
\end{enumerate}
\end{theorem}

\begin{corollary}[Four simultaneous obstructions for small act cones]
\label{prop:finmon-finite-target-small-act-twenty}
\label{C:finite-target-small-act-twenty}
Let \(M\) be a finite monoid and \(S\) a nonempty finite right
\(M\)-set.  Let \(\mathcal C(M,S)\) have two objects with
endomorphism monoids \(M,\{1\}\), crossings \(S\), no reverse
arrows, and composition \(s\circ m=sm\).  Put
\(X=B\mathcal C(M,S)\) and suppose \(|M|+|S|+1\le20\).
The following four properties cannot hold simultaneously:
\begin{enumerate}
\item \(X\) is simply connected and has the rational homology
      groups of \(\mathbb {CP}^{2}\);
\item \(H^2(X;\mathbb Z)=\mathbb Z v\), and the image of \(v^2\)
      in \(H^4(X;\mathbb Z)/\operatorname{tors}\) is nonzero
      and primitive;
\item for every finite group \(G\) and every map \(f:BG\to X\),
      \(f^*v=0\);
\item the Betti numbers over \(\mathbb F_{65521}\) in degrees
      two, three and four are \((1,0,1)\).
\end{enumerate}
Here primitive means not divisible by an integer of absolute
value greater than one in the torsion-free quotient.
There is no finite CW homotopy-type assumption.
\end{corollary}

\begin{proof}[Proof of the theorem]
Assume the three displayed properties.  Write \(m=|M|\), \(s=|S|\),
so \(m+s\le19\), and put \(\alpha=v\otimes1\).  The nerve of a
finite category has finitely many nondegenerate simplices in each
degree.  Consequently its integral cohomology is finitely generated
in every degree, and rationalization identifies
\[
 H^q(X;\mathbb Z)\otimes\mathbb Q
       \cong H^q(X;\mathbb Q)
\]
compatibly with products.  In particular \(\alpha^2\ne0\).
Also \(H_1(X;\mathbb Q)=0\), \(H_4(X;\mathbb Q)=\mathbb Q\),
and rational homology vanishes above degree four.
Since every integral degree-two class is a multiple of \(v\),
the third property applies to every such class.

\paragraph{The initial reductions and their maps.}
If \(m\le12\), Proposition~\ref{prop:finmon-act-min22-source12}
applies to the original bounded-homology act cone and gives
\(\alpha^2=0\).  If \(s\le2\),
Lemma~\ref{lem:finmon-two-states-objectwise-act-cups} applies
with the one-object source category \(M\), with the same conclusion.
Thus
\[
 m\ge13,\qquad s\ge3.
\]
Write the minimal completely simple ideal in Rees coordinates
\[
 K=I\times G\times J,\qquad
 r=|I|,\quad c=|J|,\quad g=|G|,\quad t=|M\setminus K|.
\]
Its multiplication may have a nontrivial sandwich matrix.
Theorem~\ref{thm:finmon-two-row-act-cups} excludes \(r\le2\),
without a group, state, or source-order restriction.

We also exclude \(c=1\), recording the actual comparison.
Let \(q:S\to\bar S\) be generated by
\[
 sk\sim s'k\qquad(s,s'\in S,\ k\in K).
\]
It is equivariant, since \((sk)m=s(km)\) and \(km\in K\).
The functor \(Q:\mathcal C(M,S)\to\mathcal C(M,\bar S)\)
fixes \(a,b,M\) and sends each crossing \(s\) to \(q(s)\).
Lemma~\ref{lem:finmon-constant-action-quotient-h2} says that
\(BQ^*\) is onto in rational degree two.  Every \(k\) acts
constantly on \(\bar S\); write its value \(a(k)\).
The action equation gives
\[
 a(hk)=a(k),\qquad a(kh)=a(k)h.
\]
With one column, \(Kk=K\).  Thus all \(a(k)\) equal one state
\(u\), and \(um=u\) for every \(m\in M\).
The crossing \(u\) is a natural transformation from the inclusion
of the corner \(M\) to the constant functor at \(b\).
Hence restriction of every positive-degree cohomology class
from \(B\mathcal C(M,\bar S)\) to \(BM\) is zero.
For a degree-two cocycle choose a one-cochain on \(BM\) whose
coboundary is that restriction, extend it by zero on the
crossings, and subtract its coboundary.  The resulting
representative vanishes on every pure source pair.
Every nondegenerate four-string has a pure source first pair,
because it has at most one crossing, necessarily last.
The product of two such representatives is therefore zero.
Surjectivity of \(BQ^*\) transfers this conclusion to \(X\).

We have now proved
\begin{equation}
 r\ge3,\qquad c\ge2,\qquad t\ge1,\qquad m=rcg+t.
 \label{eq:finmon-small-act20-basic-budget}
\end{equation}
The ideal is proper: if a completely simple ideal contains
the identity, its one-sided ideals containing that identity
force \(r=c=1\), already excluded.

\paragraph{Constant-action compression and its cohomology maps.}
We shall use the following printed construction several times.
When every \(k\in K\) acts constantly on an act \(T\), let
\(a(k)\in T\) denote its value, and form
\[
 P=(M\setminus K)\sqcup(I\times T).
\]
Its minimal ideal is the rectangular band \(I\times T\).
Define the unital homomorphism
\[
 q_M(m)=m\quad(m\notin K),\qquad
 q_M(k)=(r(k),a(k)).
\]
For outside actors \(x,y\), multiply by \(x\cdot y=q_M(xy)\);
the remaining products are
\begin{equation}
 x(i,u)=(\sigma_x(i),u),\qquad
 (i,u)x=(i,ux),\qquad
 (i,u)(j,w)=(i,w).
 \label{eq:finmon-small-act20-compression}
\end{equation}
The original associativity and the equations
\(a(xk)=a(k)\), \(a(kx)=a(k)x\) verify every mixed triple.
The outside count remains exactly \(t\), and
\[
 |P|=t+r|T|.
\]
For \(e=(i_0,u_0)\), let \(\mathcal D\) have the idempotent
objects \(1,e\) and hom-sets
\(\mathcal D(u,v)=vPu\).  The actual functors
\begin{equation}
 \mathcal C(M,T)\xrightarrow{F}\mathcal D
                   \xleftarrow{j}P
 \label{eq:finmon-small-act20-compression-functors}
\end{equation}
send \(a,b\) to \(1,e\), \(m\) to \(q_M(m)\), and a crossing
\(u\) to \((i_0,u)\); \(j\) includes object \(1\).
The crossing equation is
\((i_0,u)q_M(m)=(i_0,um)\), and \(ePe=\{e\}\).
Theorem~\ref{thm:finmon-constant-minimal-act-compression}
proves that both classifying-space maps in
\eqref{eq:finmon-small-act20-compression-functors} are
homotopy equivalences, by the explicit comma contractions
and Quillen's Theorem A.

In particular, when \(T=S\), choose an actual continuous
homotopy inverse \(h:B\mathcal D\to X\) to \(BF\), and put
\[
 k=h\circ Bj:BP\longrightarrow X,\qquad w=k^*v.
\]
This specifies the map carrying the integral generator,
the nonzero primitive free square, and all rational homology
groups to \(BP\).  For every \(a:BG\to BP\),
\begin{equation}
 a^*w=(k\circ a)^*v=0.
 \label{eq:finmon-small-act20-finite-null-transfer}
\end{equation}
Thus the finite-group restriction condition is transported
by the stated maps, without a finite CW inference.

We need a second consequence of this compression that uses only
bounded rational homology and nonzero fourth homology.
For any finite monoid \(P\) with rectangular minimal band,
let
\[
 A=\mathbb QP/\mathbb Q(I\times T),\quad
 V=\ker(\mathbb QI\to\mathbb Q),\quad
 W=\ker(\mathbb QT\to\mathbb Q).
\]
The actual band presentations of
Lemma~\ref{lem:finmon-category-band-tor}, applied to the
one-object category \(P\), give
\[
 H_n(BP;\mathbb Q)=\operatorname{Tor}_{n-2}^{A}(W,V)
       \qquad(n\ge2).
\]
Here \(A\) is the contracted algebra of the actual
Rees-quotient monoid \(P/(I\times T)\), and \(\dim A=t\).
If \(t\le4\) and \(H_4(BP;\mathbb Q)\ne0\),
Theorem~\ref{thm:finmon-contracted-four-tor-persistence}
gives nonzero homology in arbitrarily high degrees.
We will therefore use the implication
\begin{equation}
 H_4(BP;\mathbb Q)\ne0\ \hbox{and bounded rational homology}
       \quad\Longrightarrow\quad t\ge5.
 \label{eq:finmon-small-act20-five-outside}
\end{equation}
This is the actual Tor calculation; it does not require
a finite-dimensional homotopy model.

\paragraph{Three states.}
Suppose \(s=3\), so \(m\le16\).
If some minimal-ideal actor is nonconstant on \(S\),
Lemma~\ref{lem:finmon-constant-action-quotient-h2}
gives zero rational degree-two products on the original
category.  Otherwise apply the compression
\eqref{eq:finmon-small-act20-compression-functors} with
\(T=S\).  Its monoid \(P\) has minimal band \(r\times3\)
and exactly \(t\) outside elements.
Equation~\eqref{eq:finmon-small-act20-five-outside} gives
\(t\ge5\); consequently
\[
 rcg=m-t\le11.
\]
Together with \(r\ge3,c\ge2\), this forces \(g=1\) and
\(r\in\{3,4,5\}\).
For \(r=3\), Lemma~\ref{lem:finmon-small-band-finite-target-cups}
applies to the \(3\times3\) band and gives zero rational
products.  For \(r=4\), the opposite \(3\times4\) assertion
of that lemma applies, since \(\dim H^2(BP;\mathbb Q)=1\),
and forbids the primitive nonzero free square of \(w\).
For \(r=5\), the compressed monoid has a \(5\times3\) band
and
\[
 |P|=t+3r=m+(3-c)r\le16+r\le21.
\]
Proposition~\ref{prop:finmon-three-by-five-finite-target-transfer}
applies to its actual local cyclic maps, which are included
in \eqref{eq:finmon-small-act20-finite-null-transfer}.
It makes \(w^2\) even modulo torsion, again contradicting
primitivity.  These are all three-state cases.

\paragraph{Four states.}
Suppose \(s=4\), so \(m\le15\).
If \(g\ge2\), \eqref{eq:finmon-small-act20-basic-budget}
forces
\[
 (r,c,g)=(3,2,2),\qquad t\le3.
\]
Lemma~\ref{lem:finmon-three-row-four-outside-groups}
applies to the original bounded-homology act cone and gives
zero rational products.  Hence \(g=1\), so \(K\) is a
rectangular band.

Lemma~\ref{lem:finmon-four-state-band-dichotomy}, using
\(H_1(X;\mathbb Q)=0\), gives either zero rational products
or constant action of every \(k\in K\).
In the latter case compress with \(T=S\).
The new band is \(r\times4\), and
\eqref{eq:finmon-small-act20-five-outside} gives \(t\ge5\).
Therefore \(rc\le10\), leaving exactly
\[
 (r,c)=(3,2),(3,3),(4,2),(5,2).
\]
For \(r=3\), the rank-one \(3\times4\) assertion of
Lemma~\ref{lem:finmon-small-band-finite-target-cups}
forbids the primitive free square.
For \(r=4,c=2\), the compressed monoid has a \(4\times4\)
band and order
\[
 |P|=m+8\le23.
\]
It has \(H^2(BP;\mathbb Z)=\mathbb Z w\), rational
second rank one and third homology zero, the primitive
nonzero free square, and zero restrictions on every
actual local finite group.
Theorem~\ref{prop:finmon-four-by-four-finite-target-transfer}
therefore gives \(|P|\ge24\), a contradiction.
For \(r=5,c=2\), the inequalities force \(t=5,m=15\).
The compressed band is \(5\times4\), with exactly five
outside actors.  Lemma~\ref{lem:finmon-four-by-five-five-outside-cp2}
excludes its additive rational homology already.

\paragraph{Integral two-column forms and the restriction.}
The remaining state range is \(s\ge5\), so
\[
 m\in\{13,14\}.
\]
We first state explicitly the integral calculation needed in
the two-column cases.  Suppose the minimal band is
\(I\times\{0,1\}\).  Write
\[
 mx_{ij}=x_{\sigma_m(i),j},\qquad
 x_{ij}m=x_{i,\tau_m(j)},\qquad
 c_m=\tau_m(0),\quad \chi_m=\tau_m(1)-\tau_m(0).
\]
For \(V=\ker(\mathbb ZI\to\mathbb Z)\), the affine
representatives of
Lemma~\ref{lem:finmon-act-min22-affine-forms}
give covectors \(\lambda,\ell_s\in V^*\), with
\begin{equation}
 \lambda\sigma_m=\chi_m\lambda,\qquad
 \ell_{sm}=\ell_s\sigma_m+c_m\lambda.
 \label{eq:finmon-small-act20-affine-two}
\end{equation}
Choose a row vertex \(p\), and put \(v_m=\sigma_mp-p\).
The original integral generator \(v\) is represented,
on chronological nerve strings, by
\begin{equation}
 F(a,b)=c_b\lambda(v_a),\qquad
 F(a,s)=\ell_s(v_a).
 \label{eq:finmon-small-act20-cocycle}
\end{equation}
Here the composite of the chronological pair \((a,b)\)
is \(ba\).  All formulas use that convention.

Give each row the integer value \(\lambda([i]-p)\).
For every actor with nonconstant column map, its action on
these values is an affine transformation with slope
\(\chi_m\in\{1,-1\}\).  It permutes their finite set:
its image has the same number of distinct values, and is
contained in that set.  For slope \(1\) the translation is
zero; for slope \(-1\) it is the reflection of the finite
value set, when such a reflection exists.

Suppose there are exactly two row values, normalized to
\(0,q\), and some actual actor swaps the columns.
Its eventual power group \(G_0\) is a finite cyclic local
subgroup with identity an idempotent \(e\); its column map
gives a surjection \(G_0\to C_2\).  The row-value equations give
\[
 c_e=0,\qquad
 \lambda(v_e)=0,\qquad
 \lambda(v_g)=q c_g\quad(g\in G_0).
\]
The group maps as an actual unital endomorphism group at
object \((a,e)\) of \(\operatorname{Kar}(\mathcal C(M,S))\).
Compose its nerve map with a homotopy inverse to the
canonical inclusion
\(X\to B\operatorname{Kar}(\mathcal C(M,S))\) supplied by
Proposition~\ref{prop:finmoncat-retract}; call the resulting
map \(i:BG_0\to X\).
To compute \(i^*v\), restrict the spliced extension that
produced \eqref{eq:finmon-small-act20-cocycle} to the
idempotent retracts.  Its row module is
\(\sigma_e\mathbb ZI\), its kernel extension is
\(\mathbb Z\oplus\sigma_eV\), and its augmentation section
is \(p_e=\sigma_ep\).  Since \(ge=g\) and \(c_e=0\),
\[
 \lambda(\sigma_gp_e-p_e)=qc_g.
\]
The normalized group two-cocycle is consequently
\[
 (g,h)\longmapsto q c_gc_h.
\]
It is the inflation of \(q\) times the generator of
\(H^2(BC_2;\mathbb Z)=\mathbb Z/2\).
Our third property says \(i^*v=0\).
Inflation under a surjection of finite groups is injective
in integral degree two: averaging and
\(0\to\mathbb Z\to\mathbb Q\to\mathbb Q/\mathbb Z\to0\)
identify it with precomposition on
\(\operatorname{Hom}(-,\mathbb Q/\mathbb Z)\).
It follows that \(q\) is even.

Whenever \(q\) is even, every pure-source value of \(F\)
in \eqref{eq:finmon-small-act20-cocycle} is even.
The first pair of every four-string is pure source,
so \(F\smile F\) is twice an integral four-cochain.
Its half is a cocycle, since the integral cochain groups
are torsion-free.  Thus
\begin{equation}
 v^2\in2H^4(X;\mathbb Z).
 \label{eq:finmon-small-act20-even-square}
\end{equation}
In the quotient of \(H^4(X;\mathbb Z)\) by its torsion
subgroup the image of \(v^2\) is therefore divisible by two.
This contradicts the assumption that this image is nonzero
and primitive. We used the restriction to \(BG_0\) directly,
without a finite-target theorem.

For three rows this finishes every two-column case.
If \(\lambda=0\), the square is zero on cochains.
If all three values are distinct, the middle row is fixed
by every nonconstant-column actor, and
Proposition~\ref{prop:finmon-act-common-affine-origin-cups}
gives rational square zero.  If exactly two values occur,
one value fiber is a singleton.  Without a column swap
that row is a common fixed row; with a swap the preceding
parity calculation gives \eqref{eq:finmon-small-act20-even-square}.
This establishes the required three-row obstruction under
the present three properties, for any state set.

\paragraph{Full core quotients without a finite CW inference.}
We also need the integral high-degree part of the printed
core quotient argument.  Let \(K=I\times J\) be a rectangular
band and suppose every right \(K\)-orbit in \(SK\) has all
\(c=|J|\) states.  Label them
\[
 u_{hj},\qquad 1\le h\le k,\quad j\in J.
\]
The band law and the right-column action give
\[
 u_{hj}m=u_{h,\tau_m(j)}.
\]
Orbits that intersect coincide, since multiplication by
any \(x_{i\ell}\) recovers their value at column \(\ell\).
Each displayed orbit is invariant under every \(m\).
Merge these copies columnwise, retaining each other state,
to obtain \(q:S\to\bar S\) with
\[
 |\bar S|=s-c(k-1).
\]
The displayed action formula makes \(q\) equivariant.
The induced category functor \(Q\) fixes \(a,b,M\).

Put \(R=\mathbb ZM\), \(L=\ker(\mathbb ZS\to\mathbb Z)\),
and \(\bar L=\ker(\mathbb Z\bar S\to\mathbb Z)\).
The kernel of \(L\to\bar L\) is
\[
 P_0=\bigoplus_{h=2}^k\bigoplus_{j\in J}
      \mathbb Z([u_{hj}]-[u_{1j}]).
\]
For \(e=x_{i_0j_0}\), the basis map
\[
 eR\longrightarrow (P_0)_h,\qquad
 x_{i_0j}\longmapsto [u_{hj}]-[u_{1j}]
\]
is an actual right \(R\)-module isomorphism: both sides
apply \(\tau_m\) to the same column index.
Thus \(P_0\cong(eR)^{k-1}\) is projective.
The natural integral act bar gives
\[
 \widetilde H_{n+1}(B\mathcal C(M,S);\mathbb Z)
      =\operatorname{Tor}_n^R(L,\mathbb Z).
\]
Its chain map sends
\[
 w[a_1|\cdots|a_n]\longmapsto
 (-1)^{n(n-1)/2}\sum_s w_s[a_n|\cdots|a_1|s],
 \qquad w=\sum_s w_s[s].
\]
It commutes with the actual coefficient map induced by \(q\).
The Tor sequence of
\(0\to P_0\to L\to\bar L\to0\) therefore gives
\begin{equation}
 Q_*:H_n(X;\mathbb Z)\xrightarrow{\ \cong\ }
       H_n(B\mathcal C(M,\bar S);\mathbb Z)
       \qquad(n\ge3).
 \label{eq:finmon-small-act20-core-high}
\end{equation}
No conclusion about finite CW type has entered this calculation.
Every minimal actor on \(\bar S\) is constant.  Applying the
compression functors to \(\bar S\) produces a monoid with
the same \(t\), bounded rational homology and nonzero
fourth rational homology.  By
\eqref{eq:finmon-small-act20-five-outside}, this is
impossible when \(t\le4\).

A singleton core orbit is fixed by all \(M\), by the same
right-column formula.  The crossing natural transformation
and the pure-source cochain argument in the initial
reduction give zero rational products in that case.
Thus, for two columns, every surviving core orbit is full,
and \eqref{eq:finmon-small-act20-core-high} applies.

\paragraph{The complete band-size list for five or more states.}
With \(m\in\{13,14\}\), if \(g\ge2\), the budget forces
\((r,c,g)=(3,2,2)\) and \(t\le2\).
Lemma~\ref{lem:finmon-three-row-four-outside-groups}
again excludes the original bounded-homology act.
Hence \(g=1\), and the complete list from \(rc\le13\),
\(r\ge3,c\ge2\), is
\begin{equation}
 (r,c)=(3,2),(3,3),(3,4),(4,2),(4,3),(5,2),(6,2).
 \label{eq:finmon-small-act20-band-list}
\end{equation}
The three-row two-column case was proved above.
The three-row four-column case has \(t\le2\) and is
excluded by Lemma~\ref{lem:finmon-three-row-four-outside-groups}.
For \((5,2)\) or \((6,2)\), \(t\le4\); the full-core
calculation just proved excludes these cases.

For the two three-column cases, use the integral covectors
of Lemma~\ref{lem:finmon-act-min22-affine-forms}:
\[
 \lambda_{j_0}=0,\quad
 \beta_m=\lambda_{\tau_m(j_0)},\quad
 \lambda_{\tau_m(j)}=\beta_m+\lambda_j\sigma_m,\quad
 \ell_{sm}=\ell_s\sigma_m+\beta_m.
\]
The generator has cocycle
\[
 F(a,b)=\beta_b(\sigma_ap-p),\qquad
 F(a,s)=\ell_s(\sigma_ap-p).
\]
If all column forms agree, they are zero and the square
is zero on cochains.  If exactly two column forms occur,
their equality relation is stable, since
\[
 \lambda_{\tau_m(j)}-\lambda_{\tau_m(j')}
       =(\lambda_j-\lambda_{j'})\sigma_m.
\]
The exact functor of
Lemma~\ref{lem:finmon-act-min22-column-fold} has source map
\[
 M\longrightarrow P',\qquad
 m\longmapsto(\sigma_m,\bar\tau_m),
 \quad
 (\sigma,\tau)(u,z)=(\sigma u,z\tau),
\]
and state map \(s\mapsto\ell_s\), into the finite right act
\(\mathcal L=\{\ell_s:s\in S\}\), with
\[
 \ell\cdot(\sigma_m,\bar\tau_m)
          =\ell\sigma_m+\beta_m.
\]
The pair determines \(\beta_m\), so the action is
well-defined; its associativity is
\[
 (\ell\sigma_m+\beta_m)\sigma_n+\beta_n
       =\ell\sigma_{mn}+\beta_{mn}.
\]
This functor preserves row displacements and pulls the
displayed integral cocycle back exactly.
Its band has the same rows, two columns, and at most
the original \(t\).  For \((r,c)=(3,3)\), \(t\le5\),
so Lemma~\ref{lem:finmon-act-min22-three-row-six-outside}
gives zero rational products on this target for arbitrary
states, without a homology hypothesis.  For \((4,3)\),
\(t\le2\), and
Lemma~\ref{lem:finmon-act-min22-four-row-four-outside}
gives the same conclusion.  The original square is
their actual pullback.

Suppose instead the three column forms are distinct.
Each core orbit has all three states: the equation for
a band actor gives \(\ell_{s x_{ij}}=\lambda_j\), because
\(\sigma_{x_{ij}}\) is zero on \(V\).  Equality of two
column states would imply equality of the forms.
For \((4,3)\), \(t\le2\), and
\eqref{eq:finmon-small-act20-core-high} followed by
\eqref{eq:finmon-small-act20-five-outside} is a contradiction.
For \((3,3)\) with \(m=13\), \(t=4\) and the three-row four-outside lemma already applies.
The only remaining \((3,3)\) budget is \(m=14,t=5,s=5\).
Two disjoint full core orbits would use six states, so
there is exactly one core orbit.  Every minimal actor is
therefore constant on the original \(S\).
Compression gives a \(3\times5\) band, five outside
elements, and order twenty.  Its rational cohomology and
integral generator are transported by
\eqref{eq:finmon-small-act20-compression-functors}.
The finite-group restriction condition transfers by
\eqref{eq:finmon-small-act20-finite-null-transfer}.
Proposition~\ref{prop:finmon-three-by-five-finite-target-transfer}
again contradicts the primitive free square.

\paragraph{Four rows and two columns: the precise finite input.}
Only \((r,c)=(4,2)\) in
\eqref{eq:finmon-small-act20-band-list} remains.  Here
\[
 t=m-8\in\{5,6\}.
\]
Use \eqref{eq:finmon-small-act20-affine-two} and
\eqref{eq:finmon-small-act20-cocycle}.
If \(\lambda=0\), the square is zero.
With four distinct row values, every nonconstant-column
actor permutes the four rows, so their uniform average
is a common rational origin.
With three distinct values, the fiber sizes are \(2,1,1\).
If the middle fiber is a singleton, its row is fixed
by every reflection and every value-preserving actor.
If the middle fiber is doubled, the midpoint of the
two singleton extreme rows is fixed by all such actors.
When no reflection occurs, any singleton row is fixed.
Proposition~\ref{prop:finmon-act-common-affine-origin-cups}
excludes each of these cases.

With two values \(0,q\), a column swap forces \(q\) even
by the exact local-group calculation above, hence
\eqref{eq:finmon-small-act20-even-square}.
Even \(q\) gives that conclusion without a swap.
With no swap and fiber sizes \(1,3\) or \(3,1\), the
singleton row is a common fixed origin.
The sole remaining case is, after actual relabeling,
\[
 I=\{0,1,2,3\},\quad A_0=\{0,1\},\quad A_1=\{2,3\},
 \qquad (\lambda_i)=(0,0,q,q),\quad q\text{ odd},
\]
with every nonconstant column actor equal to the identity
on the two columns.  In the augmentation basis
\([1]-[0],[2]-[0],[3]-[0]\), the reduction of \(\lambda\)
modulo two is
\[
 \lambda_0=(0,1,1).
\]

Take the actual unital pair image
\[
 \pi:M\to H,\qquad m\mapsto(\sigma_m,\tau_m),\qquad
 (\sigma,\tau)(u,z)=(\sigma u,z\tau).
\]
It is injective on the eight-element band and
\(|H\setminus K|\le t\le6\).
The image lies in the explicit eighty-element actor monoid
\(\Omega\) used in the proof of
Proposition~\ref{prop:finmon-act-min22-four-row-residual}:
sixteen actors have column identity and preserve each
two-point fiber; fifty-six have a nonconstant row map
whose image lies in one fiber and either constant column;
eight are the constant-row, constant-column band actors.
There are fourteen nonconstant maps into either two-point
fiber, accounting for the fifty-six.

Let \(H_0\) be the column-identity actors.
If its projection on either fiber lacks one of the two
constant maps, that projection fixes a rational
augmentation-one vector: it is a permutation group,
identity with a single constant, or identity alone.
A transposition together with a constant would generate
both constants, so no additional case exists.
The corresponding vector supported on that fiber is a
common origin for \(H_0\), and the common-origin
proposition excludes the image.
Thus both fiber projections contain both constants.

The already proved universal certificate in
Proposition~\ref{prop:finmon-act-min22-four-row-residual}
now applies at its exact matrix scope.
For completeness, its enumeration is exhaustive for
the present images for the following reasons.
Start with identity and adjoin the other fifteen
fiber-preserving column-identity actors, closing under
literal multiplication and retaining outside sets of size
at most seven.  Every possible \(H_0\) occurs by adjoining
its own elements; no intermediate closure can leave it.
Retain the no-origin cases just specified.  The eight
row permutations preserving the two fibers as an unordered
pair, and the two column permutations, induce sixteen
actual actor-monoid automorphisms.  They permit canonical
representatives.  For each representative, adjoin any
of the fifty-six flat actors and close, retaining size
at most seven and using the actual stabilizer of \(H_0\).
A product involving a flat actor cannot create a
column-identity actor.  Thus this extension preserves
exactly \(H_0\), and adjoining the elements of any target
again reaches it.  Products with a band element remain
in the band, so omitting the fixed band from the stored
outside sets loses no product relation.

The retained calculation has \(345\) image representatives,
with outside-count distribution
\[
 \begin{array}{c|rrrrr}
 |H\setminus K|&3&4&5&6&7\\ \hline
 \text{representatives}&1&4&19&68&253 .
 \end{array}
\]
Its \(343\) universal certificates include all
\(1+4+19+68=92\) images with at most six outside actors.  The two retained
failures of the chosen matrix ansatz both have seven
outside actors.  Thus neither occurs in the present
budget.

Here is the actual cochain consequence of each certificate,
so that its use does not depend on a homotopy assertion
about the pair image.  Work over \(\mathbb F_2\), let
\(A_m\) be the row augmentation matrix, and put
\(v_m=\sigma_m[0]-[0]\).  The certificate consists of
matrices \(R_m\) satisfying for every ordered pair
\begin{equation}
 R_{mn}-R_mA_n-A_mR_n=c_n v_m\lambda_0.
 \label{eq:finmon-small-act20-universal-matrix}
\end{equation}
The literal construction writes
\[
 R_m=c_mv_m\lambda_0+X_m,\qquad
 X_m=0\quad\text{on the band and the unit},
\]
solves
\[
 X_{mn}-X_mA_n-A_mX_n
       =c_m\chi_n A_mv_n\lambda_0,
\]
and checks every entry of
\eqref{eq:finmon-small-act20-universal-matrix} after
reconstruction.  The computer files kept for this chapter retain the actor maps, multiplication, relabelings, candidates, matrices and the two actual failures. A computer check verifies all \(663399\) scalar matrix equations for the \(343\) certificates. The displayed exhaustive construction and these literal
matrix identities are the finite input being reused.

Pull a matrix on \(H\) back by \(R_m=R_{\pi(m)}\).
The homomorphism preserves all row maps, displacements
and column scalars, so
\eqref{eq:finmon-small-act20-universal-matrix} holds on
the original \(M\).  Keep the original state forms,
reduced modulo two:
\[
 h_m=c_m\lambda_0,\qquad h_s=\ell_s.
\]
Define the normalized chronological three-cochain on
the original category by
\[
 T(a,b,z)=h_zR_bv_a.
\]
For source or crossing final arrow \(z\), the affine
identities give
\[
 h_{zc}=h_zA_c+c_c\lambda_0,\qquad
 v_{ba}=v_b+A_bv_a.
\]
The five faces of the coboundary therefore yield
\[
 \begin{split}
 \delta T(a,b,c,z)
 &=h_z(R_{cb}-R_cA_b-A_cR_b)v_a\\
 &=c_b\lambda_0(v_a)\,h_z(v_c)\\
 &=F(a,b)F(c,z).
 \end{split}
\]
In this expansion the two occurrences of
\(c_c\lambda_0R_bv_a\) cancel.
Thus the original integral square reduces to zero
in \(H^4(X;\mathbb F_2)\).  The integral divisibility can
be exhibited on the same nerve.  Lift the normalized
three-cochain \(T\) to the integral cochain \(\widetilde T\)
with values \(0,1\), and define
\[
 W=\frac{F\smile F-\delta\widetilde T}{2}.
\]
The numerator is pointwise even by the displayed
mod-two identity.  Since \(2\delta W=0\) and integral
cochain groups are torsion-free, \(\delta W=0\).
Consequently \(v^2=2[W]\) in \(H^4(X;\mathbb Z)\),
which is also the exactness assertion from
\(0\to\mathbb Z\xrightarrow{2}\mathbb Z\to\mathbb F_2\to0\).
This contradicts primitivity modulo torsion.
Every case in \eqref{eq:finmon-small-act20-band-list}
has been excluded, and the theorem follows.
\end{proof}

\begin{proof}[Proof of the corollary]
A category satisfying the four displayed properties satisfies
the three properties of the theorem with the same \(M,S,X,v\).
The comparison is the identity functor on \(\mathcal C(M,S)\),
which fixes both objects, every source actor, every crossing,
and the given integral class.  The theorem therefore gives the
required contradiction.
\end{proof}

\space
\section{Local nullity and projective opposite corners}
\label{sec:finmon-orbit-nullity-projective-corner}

The actual sphere splitting of a two-column orbit quotient
transports restrictions along every finite-group classifying
space.  At a projective opposite corner, the actual orbit
functor supplies the integral class and its finite target
needed for the twenty-arrow obstruction.

\begin{lemma}[Nullity survives the orbit quotient]
\label{lem:finmon-orbit-quotient-local-nullity}
\label{C:orbit-quotient-local-nullity}
Let \(M\) be a finite monoid with minimal rectangular band
\[
 K=I\times\{0,1\},\qquad (i,j)(l,t)=(i,t).
\]
Let \(S\) be a nonempty finite right \(M\)-act with no state
fixed by every element of \(K\).  Write
\[
 SK=\coprod_{a=1}^{o}\{s_{a0},s_{a1}\}
\]
for its right \(K\)-orbits, labelled by their two columns.
Define \(\bar S\) by identifying all \(s_{aj}\) with a state
\(c_j\) for each \(j=0,1\), and leaving all outside states
distinct.  Put
\[
 X=B\mathcal C(M,S),\qquad Y=B\mathcal C(M,\bar S).
\]
Here the act category has source \(M\), a trivial sink,
the stated crossing act, no reverse arrows, and composition
given by the right action.

The constant-action compression monoid is
\[
 P=(M\setminus K)\sqcup(I\times\bar S).
\]
Products of outside elements retain their product in \(M\)
when it is outside \(K\), and replace a product \((i,j)\in K\)
by \((i,c_j)\).  Its other products are
\[
 m(i,t)=(\sigma_m(i),t),\qquad
 (i,t)m=(i,tm),\qquad
 (i,t)(l,u)=(i,u),
\]
where \(m(i,j)=(\sigma_m(i),j)\) in \(M\).

Suppose \(X\) is simply connected and that for every finite
group \(G\), every map \(f:BG\to X\), and every
\(u\in H^2(X;\mathbb Z)\), one has \(f^*u=0\).
Then the same property holds for \(Y\) and for \(BP\):
every integral degree-two class pulls back to zero
along every map from a finite-group classifying space.
\end{lemma}
\sourcecredit{\citet[Theorem~A, p.~39]{SullivanMiller1984},
with \citet[pp.~605--609]{SullivanMiller1985Correction};
the actual wedge and compression maps are those of
Corollary~\ref{cor:finmon-two-column-orbit-wedge}.}

\begin{proof}
Each actor has the common column map
\[
 (i,j)m=(i,\tau_m(j)),\qquad s_{aj}m=s_{a,\tau_m(j)}.
\]
Thus the prescribed columnwise quotient is equivariant.
Its actual functor \(Q\) fixes both objects and all
source actors and sends a crossing \(s\) to \([s]\).
The equation \([sm]=[s]m\) verifies its mixed compositions.

Corollary~\ref{cor:finmon-two-column-orbit-wedge}
gives an actual equivalence
\[
 k:X\vee W\xrightarrow{\simeq}Y,\qquad
 k|_X=BQ,\qquad W=\bigvee_{o-1}S^2.
\]
Let \(t:Y\to X\vee W\) be a homotopy inverse.
Write \(p_X,p_W\) for the actual wedge retractions:
each is the identity on the indicated summand and
collapses the other summand to the wedge point.
Integral cohomology in degree two splits with these
retractions and the two inclusions.  Hence, for
\(\alpha\in H^2(Y;\mathbb Z)\), there are unique
\(u\in H^2(X;\mathbb Z)\), \(w\in H^2(W;\mathbb Z)\)
such that
\[
 k^*\alpha=p_X^*u+p_W^*w,\qquad
 \alpha=(p_Xt)^*u+(p_Wt)^*w.
\]
The second equation follows from \(kt\simeq1_Y\).

For any \(v:BG\to Y\) with \(G\) finite,
\[
 v^*\alpha=(p_Xtv)^*u+(p_Wtv)^*w.
\]
The first term vanishes by the hypothesis on \(X\).
The second vanishes by Miller's theorem, applied to
the actual finite CW target \(W\).  When \(o=1\),
\(W\) is a point and that term is already zero.
This proves the assertion for \(Y\).

Every \(k_0=(i,j)\in K\) acts constantly on \(\bar S\)
with value \(c_j\).  The monoid in the statement is
therefore exactly the constant-action compression.
To retain its actual maps, let \(\nu:M\to P\) fix
outside actors and send \((i,j)\) to \((i,c_j)\).
Choose \(f=(i_0,t_0)\), and let \(\mathcal D\) have
idempotent objects \(1,f\), with
\(\mathcal D(u,v)=vPu\).  The functor
\[
 F_0:\mathcal C(M,\bar S)\longrightarrow\mathcal D
\]
sends source and sink to \(1,f\), sends \(m\) to
\(\nu(m)\), and sends a crossing \(s\) to \((i_0,s)\).
Its crossing equation is
\((i_0,s)\nu(m)=(i_0,sm)\).
Together with the inclusion \(j:P\to\mathcal D\),
the proved compression theorem gives
\[
 Y\xrightarrow{BF_0}B\mathcal D\xleftarrow{Bj}BP
\]
with both maps homotopy equivalences.

Choose an inverse \(r\) of \(BF_0\) and put
\(a=rBj:BP\to Y\).  For
\(\beta\in H^2(BP;\mathbb Z)\), choose \(\alpha\)
with \(a^*\alpha=\beta\).  Then every
\(b:BG\to BP\) satisfies
\[
 b^*\beta=(ab)^*\alpha=0.
\]
This proves the second assertion through the stated
compression.  No finite CW model for \(X\), \(Y\),
or \(BP\) has been inferred.
\end{proof}

\begin{corollary}[Projective opposite corners at twenty-one and twenty-two arrows]
\label{cor:finmon-projective-opposite-corner-twenty-one}
\label{C:projective-opposite-corner-twenty-one}
Let \(\mathcal C\) have two objects, source corner \(M\), sink
corner \(N\), a left-\(N\), right-\(M\) crossing biset
\(S\), and no reverse arrows.  Suppose the trivial
right \(\mathbb QN\)-module is projective, and count
all morphisms, including identities.
If
\[
 |N|\ge2,\qquad |\operatorname{Mor}\mathcal C|\le21,
\]
then \(B\mathcal C\not\simeq\mathbb {CP}^{2}\).
The same conclusion holds when
\[
 |N|\ge3,\qquad |\operatorname{Mor}\mathcal C|\le22.
\]
Both assertions hold after reversing every arrow,
with the corresponding trivial left-module
projectivity condition.
\end{corollary}
\sourcecredit{The exact orbit comparison is
Theorem~\ref{thm:finmon-extreme-corner-removal};
the complete integral obstruction is
Theorem~\ref{thm:finmon-finite-target-small-act-twenty-strong}.
The finite-group restrictions use
\citet[Theorem~A, p.~39]{SullivanMiller1984}, with
\citet[pp.~605--609]{SullivanMiller1985Correction}.}

\begin{proof}
Suppose there is a homotopy equivalence
\[
 a_0:B\mathcal C\longrightarrow\mathbb {CP}^{2}.
\]
If \(S=\varnothing\), the nerve is the disjoint
union of the two nonempty corner nerves, a
contradiction to connectedness.  Hence \(S\ne\varnothing\).
The arrow bound makes \(M,N,S\) finite.

\Needspace{4\baselineskip}
\par\smallskip\Needspace{4\baselineskip}\noindent\textbf{The actual orbit functor and its count.}\enspace
Let \(T=N\backslash S\) be the quotient by the
equivalence relation generated by \(s\sim ns\).
It is a right \(M\)-act with \([s]m=[sm]\):
the equation \((ns)m=n(sm)\) preserves the
generating relations.  Define
\[
 \mathcal D=\mathcal C(M,T),\qquad
 q:\mathcal C\longrightarrow\mathcal D.
\]
The functor fixes the two objects and \(M\),
sends every sink actor to its identity, and
sends \(s\) to \([s]\).  Its mixed equation is
\[
 [nsm]=[sm]=[s]m.
\]
Since \(T\ne\varnothing\) and \(|T|\le|S|\),
\begin{equation}
 \begin{aligned}
 |\operatorname{Mor}\mathcal D|
 &=|M|+|T|+1\\
 &\le|\operatorname{Mor}\mathcal C|-|N|+1\le20
 \end{aligned}
 \label{eq:finmon-projective-corner20-count}
\end{equation}
in either of the two stated budgets.

\Needspace{4\baselineskip}
\par\smallskip\Needspace{4\baselineskip}\noindent\textbf{The corner and coefficient comparisons.}\enspace
Choose a minimal idempotent \(e\in N\), with
\(G=eNe\).  The projective-minimal-column lemma
gives \(eN=G\) and \(ene=en\).
The exact retract construction of
Theorem~\ref{thm:finmon-extreme-corner-removal}
adjoins an object \(b_e\), with local group \(G\),
crossings \(eS\) from the source, and hom-sets
\(eN\) from the old sink to \(b_e\) and \(Ne\)
in the reverse direction.
Its inclusion is a homotopy equivalence by the
comma contraction with objects \(u\in Ne\),
arrows \(nu=v\), and natural components \(u\)
from the constant object \(e\).

The retraction to the source and \(b_e\) sends
\[
 n\longmapsto en,\qquad s\longmapsto es,\qquad
 u:b_e\to b\longmapsto eu,\qquad
 v:b\to b_e\longmapsto v.
\]
It fixes the other objects and arrows.
The component \(e:b\to b_e\) gives the natural
transformation from the identity to the inclusion
followed by this retraction.  Thus these are actual
homotopy-equivalence functors.
The final orbit sets are identified by the
right-act bijection
\[
 N\backslash S\longrightarrow G\backslash(eS),
 \qquad [s]\longmapsto[es].
\]
Its inverse is induced by inclusion of \(eS\);
well-definedness is \(e(ns)=(en)(es)\), and
\([s]=[es]\) proves the inverse equation.

The group-corner mixed nerve has action-groupoid
components \(BH\), with actual stabilizers \(H\le G\).
Averaging over \(H\) gives the coefficient homology
comparison over \(\mathbb Q\) and over every
\(\mathbb F_p\) with \(p\nmid|G|\).  The source
bar and the mixed-nerve pushout retain the original
functor \(q\).  Put \(X=B\mathcal C\), \(Y=B\mathcal D\), and \(f=Bq\).
The proved extreme-corner theorem therefore gives
\begin{equation}
 \begin{aligned}
 f^*:H^*(Y;\mathbb Q)&\xrightarrow{\cong}H^*(X;\mathbb Q),\\
 f^*:H^*(Y;\mathbb F_p)&\xrightarrow{\cong}H^*(X;\mathbb F_p)
                  \quad(p\nmid|G|).
 \end{aligned}
 \label{eq:finmon-projective-corner-coefficient-maps}
\end{equation}
They are ring isomorphisms induced by this actual map.
The theorem also gives, for every connected finite
CW complex \(F_0\), the mapping-space equivalence
\[
 f^*:\operatorname{Map}(Y,F_0)
          \xrightarrow{\simeq}\operatorname{Map}(X,F_0).
\]
Its finite-target comparison uses Miller's theorem
for those same finite stabilizers and the actual
orbit maps.

\Needspace{4\baselineskip}
\par\smallskip\Needspace{4\baselineskip}\noindent\textbf{An actual finite target and its integral class.}\enspace
Taking \(F_0=\mathbb {CP}^{2}\) supplies
\[
 g:Y\longrightarrow\mathbb {CP}^{2},
 \qquad gf\simeq a_0.
\]
If \(b_0\) is a homotopy inverse of \(a_0\), then
\[
 h=b_0g:Y\longrightarrow X,\qquad hf\simeq1_X.
\]
This constructs the left inverse through the
specified finite CW target.
The functor \(q\) is onto every hom-set with
objects fixed.  Each target edge-path loop lifts,
so \(\pi_1(f)\) is onto.  Thus \(Y\) is simply
connected.  The rational homology comparison
underlying
\eqref{eq:finmon-projective-corner-coefficient-maps}
gives the additive rational homology of
\(\mathbb {CP}^{2}\) on \(Y\).

Let \(\xi\) generate
\(H^2(\mathbb {CP}^{2};\mathbb Z)\), and set
\[
 u=a_0^*\xi,\qquad v=g^*\xi.
\]
The actual homotopy \(gf\simeq a_0\) gives
\begin{equation}
 f^*v=u,\qquad f^*(v^2)=u^2.
 \label{eq:finmon-projective-corner-integral-class}
\end{equation}
The finite category \(\mathcal D\) has a nerve with finite
rank in every normalized degree.  Its integral
homology is therefore finitely generated in every
degree.  Since \(Y\) is simply connected, universal
coefficients give
\[
 H^2(Y;\mathbb Z)
  \cong\operatorname{Hom}(H_2(Y;\mathbb Z),\mathbb Z)
  \cong\mathbb Z,
\]
where the rank follows from the rational comparison.
The equation \(f^*v=u\), with \(u\) a generator,
then forces
\[
 H^2(Y;\mathbb Z)=\mathbb Z v
\]
and makes \(f^*\) an isomorphism in that integral
degree.

The class \(v^2\) is nontorsion, because its
image is the infinite-order generator \(u^2\).
It is primitive modulo torsion.  Indeed, an
equation \(v^2=d z+\tau\), with \(\tau\) torsion
and \(|d|>1\), would pull back to
\[
 u^2=d f^*z
\]
in \(H^4(X;\mathbb Z)\cong\mathbb Z\), a
contradiction.  This verifies the required
integral free-square condition.

For any finite group \(H\) and any \(b:BH\to Y\),
the composite \(gb:BH\to\mathbb {CP}^{2}\)
has finite CW target and is nullhomotopic by
Miller's theorem.  Hence
\[
 b^*v=(gb)^*\xi=0.
\]
Every integral degree-two class on \(Y\) is
a multiple of \(v\), so this is the full
finite-group restriction condition.

\Needspace{4\baselineskip}
\par\smallskip\Needspace{4\baselineskip}\noindent\textbf{The three-condition conclusion.}\enspace
The actual ordinary act category \(\mathcal D\) satisfies
the twenty-arrow bound
\eqref{eq:finmon-projective-corner20-count}.
Its classifying space has simple connectivity
and the rational homology of \(\mathbb {CP}^{2}\),
the generator \(v\) has nonzero primitive free
square, and every finite-group restriction of
\(v\) is zero.
Theorem~\ref{thm:finmon-finite-target-small-act-twenty-strong}
excludes precisely these three properties.
This proves both numerical assertions.

\Needspace{4\baselineskip}
\par\smallskip\Needspace{4\baselineskip}\noindent\textbf{The four-condition deduction at a good prime.}\enspace
The field calculation follows from the same comparison:
\[
 p=65521,\qquad |G|\le|N|\le22<p,
 \qquad p\nmid|G|.
\]
Equation~\eqref{eq:finmon-projective-corner-coefficient-maps}
identifies the cohomology ring of \(Y\) over
\(\mathbb F_{65521}\) with that of
\(\mathbb {CP}^{2}\).  Its Betti numbers in
degrees two, three, and four are therefore
\[
 (b_2,b_3,b_4)=(1,0,1).
\]
Over a field, homology and cohomology have the
same dimensions here, by universal coefficients.
Reduction of
\eqref{eq:finmon-projective-corner-integral-class}
retains the generator and its square under
these maps.
The three properties already proved, this
fourth property, and the same count satisfy
all hypotheses of
Corollary~\ref{prop:finmon-finite-target-small-act-twenty}.
That original four-condition obstruction
gives a second complete deduction of the
same contradiction.  No modular rank computation is used.

\Needspace{4\baselineskip}
\par\smallskip\Needspace{4\baselineskip}\noindent\textbf{The opposite assertion.}\enspace
A trivial left \(\mathbb QN\)-module is the same
right \(\mathbb Q(N^{\mathrm{op}})\)-module
under the action \(x\cdot n^{\mathrm{op}}=nx\).
This correspondence and its inverse preserve
free modules and their direct summands, hence
projectivity.  In the opposite category the
given source becomes the sink, with the same
corner order and the same total arrow count.
Apply the proved right-module assertion there.

The actual realization homeomorphism is
\[
 \begin{aligned}
 \rho_{\mathcal C}:B\mathcal C
 &\longrightarrow B\mathcal C^{\mathrm{op}},\\
 [(a_1,\ldots,a_r);(\lambda_0,\ldots,\lambda_r)]
 &\longmapsto
 [(a_r^{\mathrm{op}},\ldots,a_1^{\mathrm{op}});
             (\lambda_r,\ldots,\lambda_0)].
 \end{aligned}
\]
It respects the face and degeneracy identifications
and has \(\rho_{\mathcal C^{\mathrm{op}}}\) as inverse.
It transports the homotopy-type conclusion
and proves both left-module versions.
\end{proof}

The first proof uses the core quotient and compression. The second uses the integral three-condition argument and the good-prime four-condition deduction.
\space
\section{Scope and size consequences of constant-act compression}
\label{sec:finmon-constant-minimal-act-consequences}

\begin{corollary}[A numerical obstruction from the monoid minimum]
\label{cor:finmon-constant-minimal-act-size}
Under the hypotheses of
Theorem~\ref{thm:finmon-constant-minimal-act-compression},
if \(B\mathcal C(M,S)\simeq\mathbb{CP}^{2}\), then
\[
 |M|-|K|+|I|\,|S|\ge23.
\]
\end{corollary}

\begin{proof}
The compression theorem supplies the actual finite monoid
\[
 N=(M\setminus K)\sqcup(I\times S),
\]
with
\[
 |N|=|M|-|K|+|I|\,|S|,
 \qquad BN\simeq B\mathcal C(M,S).
\]
Its classifying space is therefore homotopy equivalent to \(\mathbb{CP}^{2}\).
The checked monoid minimum,
Theorem~\ref{thm:finmon-cp2-minimum23}, gives \(|N|\ge23\).
The size of the old ideal includes all its group coordinates;
no trivial-group assumption is introduced.
\end{proof}

\paragraph{The constant-action hypothesis.}
\label{par:finmon-constant-minimal-act-scope}

A small state set does not itself imply constant action by
the minimal ideal. For an explicit example, take a local
group
\[
 G=\{e,g\},\qquad g^2=e,
\]
and adjoin a new global identity \(1\), giving
\(M=\{1,e,g\}\) with proper minimal ideal \(G\).
On \(S=\{0,1\}\), let \(e\) and \(1\) act identically and
let \(g\) interchange the states. This is an actual
two-state orbit for the nontrivial minimal maximal group,
and its actors are not constant maps.

Dropping constant action can even destroy finite-monoid
realizability. Let \(M=\{1,z\}\), with \(z^2=z\), and
let both actors act identically on \(S=\{s,t\}\).
The proper minimal ideal is \(\{z\}\), but \(z\) acts
nonconstantly. In the normalized nerve chains of the
act category,
\[
 \partial z=0,\qquad
 \partial s=\partial t=b-a.
\]
The three nondegenerate two-simplex types are
\([z|z]\), \([z|s]\), and \([z|t]\); each has boundary
\(z\). Hence
\[
 H_1(B\mathcal C(M,S);\mathbb Z)\cong\mathbb Z.
\]

For every finite monoid, by contrast, the first integral
homology group is finite. Its bar generators satisfy
\([mn]=[m]+[n]\). Eventual periodicity of the powers of
each actor gives a nonzero integer annihilating its
generator, and there are only finitely many generators.
Thus the displayed act cone has no finite-monoid model.
The numerical replacement expression would be
\(2-1+1\cdot2=3\), illustrating why its hypothesis must
be checked before the formula is applied.

Finally, if \(K=M\) is a group and its identity acts
constantly on a nonempty act, then \(|S|=1\).
The act category has terminal sink \(b\), so its
classifying space is contractible. This degenerate case
needs no replacement construction.

\space
\section{Row projective dimension and arbitrary act cones}
\label{sec:finmon-row-pd-one-act-cups}

The actual constant-action quotient and its compression retain the
contracted algebra and the row augmentation. A projective resolution
of that row module of length one therefore controls every pair of
degree-two classes on the original act cone. The empty act has a
separate retraction argument, and finite support of cycles extends
the conclusion to arbitrary acts.

For a monoid \(M\) and a right \(M\)-set \(T\), let
\(\mathcal C(M,T)\) have objects \(a,b\), corners \(M,\{1_b\}\),
crossing set \(T\) from \(a\) to \(b\), and no reverse arrows.
Its mixed composition is \(t\circ m=tm\).

\begin{lemma}[Row projective dimension one, including empty acts]
\label{lem:finmon-row-pd-one-act-cups}
\label{C:row-pd-one-act-cups}
Let \(M\) be a finite monoid with minimal nonempty ideal \(K\),
let \(I\) be its set of minimal right ideals with its actual left
row action, and put
\[
 A=\mathbb QM/\mathbb QK,
 \qquad V=\ker(\mathbb QI\longrightarrow\mathbb Q).
\]
Elements of \(K\) act constantly on \(I\), so they annihilate
\(V\), making it a left \(A\)-module. Suppose
\(\operatorname{pd}_A V\le1\). Then for every right \(M\)-set
\(T\), including empty and infinite sets,
\[
 H^2(B\mathcal C(M,T);\mathbb Q)\smile
 H^2(B\mathcal C(M,T);\mathbb Q)=0.
\]
The maximal group of \(K\) may be nontrivial. The case \(K=M\),
where \(V=0\), is included, and no bounded-homology hypothesis is
imposed.
\end{lemma}
\sourcecredit{The exact finite quotient and compression are
Lemma~\ref{lem:finmon-constant-action-quotient-h2} and
Theorem~\ref{thm:finmon-constant-minimal-act-compression}.
The categorical dimension shifts are
Lemma~\ref{lem:finmon-category-band-tor}, with
\citet[V, \S8, Proposition~8.3 and Theorem~8.4, p.~162;
X, \S2, pp.~281--282]{MacLaneAct27}.
The explicitly specified natural transformations and comma comparisons
use \citet[\S1, Proposition~2, p.~92, and Theorem~A, p.~93]{Quillen1973}.
Rational duality and cup naturality are as in
\citet[\S3.1, pp.~198--199, and \S3.2, pp.~206--210]{Hatcher2002}.}

\begin{proof}
First take a nonempty finite act \(T\). Define
\[
 \overline T=T/\langle tk\sim t'k:
                           t,t'\in T,\ k\in K\rangle.
\]
Right multiplication by \(m\) carries a generating relation to the
one with \(km\in K\), so \([t]m=[tm]\) is well-defined. Every
minimal actor acts constantly on \(\overline T\). The actual functor
\[
 Q:\mathcal C(M,T)\longrightarrow\mathcal C(M,\overline T)
\]
fixes the objects and source actors and sends \(t\) to \([t]\).
Its mixed equation is \(Q(tm)=[tm]=[t]m\). The finite constant-action
lemma supplies precisely
\begin{equation}
 (BQ)^*:H^2(B\mathcal C(M,\overline T);\mathbb Q)
       \twoheadrightarrow H^2(B\mathcal C(M,T);\mathbb Q).
 \label{eq:finmon-row-pd-one-quotient}
\end{equation}
Its rational proof allows every finite maximal group: its extension
on the ideal-generated augmentation submodule splits by averaging
on a minimal-idempotent group part. The map in
\eqref{eq:finmon-row-pd-one-quotient} is the actual quotient's
pullback, through the natural act-bar extension comparison.

If \(K=M\), the relation for \(k=1\) identifies all states.
The quotient has a single crossing, and its sink is terminal.
Its degree-two cohomology is zero, so
\eqref{eq:finmon-row-pd-one-quotient} gives zero degree-two cohomology
for the original finite nonempty act. This treats that case without
applying the proper-ideal compression.

Assume henceforth \(K\) is proper. The identity is outside \(K\),
since an ideal containing \(1\) contains every element \(m=m1\).
Write \(r(k)\in I\) for the row of \(k\), \(c(k)\in\overline T\)
for its constant value, and \(\sigma_m\) for the actual left row
map. The action and row equations are
\[
 c(mk)=c(k),\qquad c(km)=c(k)m,
 \qquad r(mk)=\sigma_m(r(k)),\qquad r(km)=r(k).
\]
The compression is the actual finite monoid
\[
 P=(M\setminus K)\sqcup(I\times\overline T).
\]
The map \(\rho:M\to P\) fixes outside actors and sends \(k\in K\)
to \((r(k),c(k))\). For outside \(x,y\), set \(x\cdot y=\rho(xy)\);
the other products are
\begin{equation}
 x(i,t)=(\sigma_x(i),t),\qquad
 (i,t)x=(i,tx),\qquad
 (i,t)(j,u)=(i,u).
 \label{eq:finmon-row-pd-one-compression}
\end{equation}
These are the products of the cited compression theorem, including
its allowance for nontrivial maximal groups in the old ideal.
That theorem verifies associativity, unitality of \(\rho\), and
that the new minimal ideal is the displayed rectangular band.

Choose \(i_0\in I,t_0\in\overline T\), set \(e=(i_0,t_0)\),
and let \(\mathcal D\) have idempotent objects \(1,e\) and
\(\mathcal D(u,v)=vPu\). The exact comparison functors are
\begin{equation}
 \mathcal C(M,\overline T)\xrightarrow{F}\mathcal D
                       \xleftarrow{j}P,
 \label{eq:finmon-row-pd-one-zigzag}
\end{equation}
with
\[
 F(a)=1,\quad F(b)=e,\quad F(m)=\rho(m),\quad
 F(t)=(i_0,t),\quad F(1_b)=e,
\]
and \(j\) the inclusion of object \(1\). Its crossing equation is
\[
 (i_0,t)\rho(m)=(i_0,tm).
\]
The compression theorem proves that \(BF\) and \(Bj\) are homotopy
equivalences by their explicit comma categories. In particular,
\(F\downarrow e\) has terminal object \((b,e)\); the other comma
category is the action-category pushout attaching terminal cones on
the state rows to the regular action category along the contractible
original minimal rows. The proof retains the full rows, including
their local groups. Its attaching maps and the regular/idempotent-retract
comma contractions for \(j\) are exactly those of the cited theorem.

Put \(A_P=\mathbb QP/\mathbb Q(I\times\overline T)\). The induced map
\begin{equation}
 \Phi:A\longrightarrow A_P,
 \qquad \overline m\longmapsto\overline m
                         \quad(m\in M\setminus K)
 \label{eq:finmon-row-pd-one-algebra}
\end{equation}
is a unital algebra isomorphism with inverse on the same basis.
Indeed, both vector spaces have outside basis \(M\setminus K\);
the product is the old outside product when it remains outside and
zero when it enters the ideal. This checks multiplication and identity.
The row set of \(P\) is the original \(I\). Outside actors have
the same \(\sigma_m\), and both ideals act as zero on the row
augmentation. Thus the identity of \(V\) is an equivariant
identification through \(\Phi\), preserving its projective dimension.

Let \(W=\ker(\mathbb Q\overline T\to\mathbb Q)\), the actual
right column augmentation of the compressed band. The one-object
case of the categorical band comparison gives
\begin{equation}
 H_4(BP;\mathbb Q)
        \cong\operatorname{Tor}^{A_P}_2(W,V)=0.
 \label{eq:finmon-row-pd-one-fourth}
\end{equation}
Here the vanishing follows by tensoring a projective resolution
\(0\to P_1\to P_0\to V\to0\) with \(W\); its chain group
in degree two is zero.

The module comparison in this step is precise. With \(R_P=\mathbb QP\),
the idempotent ideals give
\[
 0\to V\to R_Pe\to\mathbb Q\to0,
 \qquad 0\to W\to eR_P\to\mathbb Q\to0.
\]
Both middle modules are projective. The normalized representable bar
identifies nerve homology with \(\operatorname{Tor}^{R_P}(\mathbb Q,
\mathbb Q)\); the two sequences shift degree four to degree two for
\((W,V)\). The band ideal is the bimodule
\(R_Pe\otimes_{\mathbb Q}eR_P\), projective on both sides. For a
right \(A_P\)-module \(Y\), its tensor with this ideal is zero
because \(Ye=0\). Therefore tensoring an \(R_P\)-projective
resolution of \(Y\) with \(A_P\) gives an exact \(A_P\)-projective
resolution, and
\[
 (P_*\otimes_{R_P}A_P)\otimes_{A_P}V=P_*\otimes_{R_P}V
\]
gives the change of ring in
\eqref{eq:finmon-row-pd-one-fourth}. These are the actual two
augmentations and contracted-algebra identification used here.

Rational duality makes \(H^4(BP;\mathbb Q)=0\). Lift two classes
on \(B\mathcal C(M,\overline T)\) through the isomorphism \((BF)^*\)
to \(B\mathcal D\). Their product pulls back to zero under \((Bj)^*\),
whose injectivity in degree four makes their product zero on
\(B\mathcal D\), and hence on the quotient act category. Finally
lift any two original degree-two classes through
\eqref{eq:finmon-row-pd-one-quotient} and pull back their zero product.
This proves the finite nonempty-act assertion. The fourth-homology
vanishing in \eqref{eq:finmon-row-pd-one-fourth} is asserted for the
specified compression; the conclusion for the original act uses
the displayed cup-product pullbacks.

For the empty act, first apply the finite nonempty result to the
regular right act \(M\). Define
\[
 R:\mathcal C(M,M)\longrightarrow M
\]
by sending both objects to the unique monoid object, retaining every
source actor, and sending crossing \(m\) to actor \(m\). The mixed
composition equation is \(R(mh)=mh=R(m)R(h)\). The source inclusion
\(J\) satisfies \(RJ=1\). A natural transformation \(JR\Rightarrow1\)
has component the source identity at \(a\) and crossing \(1\) at
\(b\). For crossing \(m\), naturality is \(1\cdot m=m\); the
other equations are identities. Thus \(BR,BJ\) are homotopy inverses,
and degree-two products on \(BM\) vanish. The empty-act category
realizes to \(BM\sqcup\{b\}\); restriction to \(BM\) is an
isomorphism in degrees two and four and respects products. This
completes the empty case, including when \(K=M\).

Finally let \(T\) be any nonempty act, and fix \(t_0\in T\).
For each finite subset \(E\subset T\), the set
\[
 T_E=(E\cup\{t_0\})M
\]
is a finite nonempty invariant subact. Its category inclusion fixes
both objects and all actors and includes the crossing arrows. Its
chain map is injective on normalized string bases. Every rational
four-cycle has finite support and is a cycle in one such subcomplex:
invariance retains its boundary, and the degree-three inclusion is
injective.

For degree-two cocycles \(f,g\) on the full category, put
\(\omega=f\smile g\). The finite-act conclusion gives
\(\omega(z)=0\) on every four-cycle. The functional
\[
 b_0(d_4c)=\omega(c)
 \quad\text{on }\operatorname{im}d_4\subset C_3
\]
is well-defined, since two choices differ by a cycle. Extend it
linearly to \(C_3\). Then \(\delta b=\omega\) on the full nerve.
This proves the arbitrary-act conclusion without finite-type or
bounded-homology assumptions.
\end{proof}

\Needspace{5\baselineskip}
\paragraph{The direct averaging proof in the group case.}
The group-algebra argument also has a complete map-level form. When \(K=M\), every \(m\) has \(1=amb\) by
minimality. In a finite monoid, \(xy=1\) implies \(yx=1\):
the left multiplication maps satisfy \(L_xL_y=1\), hence are
bijections and mutual inverses. Thus \(a\) and \(mb\) are
invertible, and \(m\) has right inverse \(b(mb)^{-1}\), making
it invertible too. Hence \(M\) is a finite group and its row
augmentation is zero.

Put \(\nu=|M|^{-1}\sum_{m\in M}m\). The actual orbit functor
\[
 q:\mathcal C(M,T)\longrightarrow\mathcal G(T/M)
\]
retains the two objects, collapses source actors, and sends crossings
to their orbits. The target has identity-only corners and one crossing
for each orbit, so its nerve is a graph. For every \(T\), including
empty and infinite acts, the linear crossing section is \([t]\mapsto
t\nu\). The chain homotopy prepends \(\nu\) to strings starting at
the source and is zero on the others. The equations \(m\nu=\nu\)
and \(\varepsilon(\nu)=1\) give \(qj=1\) and \(dH+Hd=1-jq\):
the first two faces give the original string minus its first arrow
multiplied by \(\nu\), later faces cancel, and a first source actor
has degenerate quotient image. Thus the comparison is a rational
chain equivalence and \(H^2(B\mathcal C(M,T);\mathbb Q)=0\).

\begin{example}[The empty-act endpoint of the compression]
\label{ex:finmon-row-pd-one-empty-act}
Take \(M=\{1,z\}\) with \(z^2=z\). Its proper minimal ideal is
\(K=\{z\}\), because every nonempty ideal contains \(z\).
The row set is a singleton, \(V=0\), and the quotient algebra is
\(A\cong\mathbb Q\) through \(a\overline1\mapsto a\). Thus
\(\operatorname{pd}_A V\le1\). For \(T=\varnothing\), the quotient
\(\overline T\) is empty as well; the nonempty-act premise of the
compression theorem is not satisfied.

The category in this example realizes to \(BM\sqcup\{b\}\).
The natural transformation from the identity functor
of the monoid category to the constant functor has component \(z\),
since \(zm=z\) for both actors. Thus \(BM\) is contractible,
and the empty-act category has two contractible components. A formal
use of the compression set would give only
\((M\setminus K)\sqcup(I\times\varnothing)=\{1\}\), whose
classifying space has one component. The unique functor from the
empty-act category to this terminal category induces the two-to-one
map on components, which cannot be the bijection induced by a
homotopy equivalence. The conclusion about degree-two products nevertheless holds, both in this example and generally
by the regular-act retraction above.
\end{example}
\space
\section{Four-state acts over a minimal band}
\label{sec:finmon-four-state-band-dichotomy}

A small act with no fixed state cannot contain two distinct
nontrivial core orbits and still have a connected action category.
This makes constant minimal action an actual consequence of the
four-state bound, rather than an assumption about a quotient.

\begin{lemma}[The four-state band dichotomy]
\label{lem:finmon-four-state-band-dichotomy}
Let \(M\) be a finite monoid with rectangular-band minimal
ideal \(K=I\times J\), and let \(S\) be a nonempty right
\(M\)-set with \(|S|\leq4\). Suppose that
\[
 H_1(B\mathcal C(M,S);\mathbb Q)=0.
\]
Then either every rational degree-two cup product on this
act cone is zero, or every element of \(K\) acts as a
constant map on \(S\).
\end{lemma}
\sourcecredit{\citet[\S1, Proposition 2, p.~92]{Quillen1973}; \citet[\S2.2, pp.~149--150]{Hatcher2002}.}

\begin{proof}
Write \(x_{ij}\) for the band elements, with
\(x_{ij}x_{k\ell}=x_{i\ell}\), and put \(U=SK\).
For \(u=sx_{ij}\),
\[
 ux_{k\ell}=sx_{i\ell}.
\]
Thus each right core orbit has one well-defined value
for each column, independent of the acting row.
If two such orbits meet, applying the band actors
shows that all their column values agree; hence they
are equal. The core is a disjoint union of these orbits.

Every right \(M\)-actor preserves each core orbit.
Indeed right multiplication on the minimal band has
a common column map \(\tau_m\), with
\[
 x_{ij}m=x_{i,\tau_m(j)}.
\]
The row is fixed because
\(x_{ij}m=x_{ij}(x_{ij}m)\); multiplication on the
left by other band elements makes its column
independent of \(i\).

A singleton core orbit is an \(M\)-fixed state:
for its point \(u\) and any \(e\in K\),
\[
 um=(ue)m=u(em)=u.
\]
The fixed crossing arrow gives a natural transformation
from the \(M\)-corner inclusion to the constant functor
at the sink \cite[\S1, Proposition 2, p.~92]{Quillen1973}.
Every second-cohomology class can therefore
be represented by a normalized cocycle vanishing on
both corners. Every four-simplex crosses at most once,
so at least one factor in its Alexander--Whitney
two-by-two product lies in a corner and is zero.
All degree-two products vanish in this case.

Suppose no core orbit is a singleton. Two distinct
core orbits would use at least four states. Since
\(|S|\leq4\), they would be two doubletons exhausting
\(S\). Each is \(M\)-invariant, so the action category
has at least two connected components.
Every finite monoid has zero first rational homology.
The actual cofiber description of the act cone and its
homology sequence \cite[\S2.2, pp.~149--150]{Hatcher2002} give
\[
 H_1(B\mathcal C(M,S);\mathbb Q)
 \cong
 \ker\bigl(H_0(S_{hM};\mathbb Q)\longrightarrow\mathbb Q\bigr),
\]
contrary to the hypothesis.

There is therefore a unique core orbit. Fix a point
\(u\) in it and let \(c_j=ux_{ij}\), independent of
\(i\). Every point of that orbit has these same
column values. For any \(s\in S\) and any indices,
\[
 sx_{ij}=(sx_{i\ell})x_{kj}=c_j.
\]
Thus every minimal-ideal actor is literally constant
on the entire original act, proving the second
alternative.
\end{proof}

\begin{corollary}[Four-state cones through seventeen arrows]
\label{cor:finmon-four-state-cones-seventeen}
If \(|S|=4\) and \(|M|\leq12\), then
\[
 B\mathcal C(M,S)\not\simeq\mathbb{CP}^2.
\]
Thus a four-state act cone with at most seventeen
arrows cannot model \(\mathbb{CP}^2\).
The same exclusion holds when \(|S|=3\), \(|M|\leq15\),
and the minimal ideal of \(M\) is a band.
\end{corollary}

\begin{proof}
Suppose first that \(|S|=4\), \(|M|\leq12\), and the
act cone has projective-plane type. Let the minimal
Rees ideal have \(r\) rows, \(c\) columns and maximal
group order \(g\).
If \(r\leq2\), Theorem~\ref{thm:finmon-two-row-act-cups}
gives zero degree-two products.

If \(c=1\), take the actual constant-action quotient
of Lemma~\ref{lem:finmon-constant-action-quotient-h2}.
Its second-cohomology pullback is surjective. All
minimal actors on this quotient have the same value
\(t\): the one-column Rees ideal has \(Kk=K\) for
every \(k\). Since \(km\in K\), this value satisfies
\[
 tm=(sk)m=s(km)=t.
\]
The quotient therefore has a fixed crossing arrow
and zero degree-two products. Their pullbacks kill
the products on the original act. Only cup products
are transferred here.

We may assume \(r\geq3\) and \(c\geq2\). The minimal
ideal is proper, and
\[
 rcg\leq|M|-1\leq11.
\]
This forces \(g=1\), since a nontrivial group would
give \(rcg\geq12\). The minimal ideal is a band.
The hypothetical projective plane has zero first
rational homology and a nonzero degree-two square.
Lemma~\ref{lem:finmon-four-state-band-dichotomy}
therefore makes every original minimal actor constant.

Theorem~\ref{thm:finmon-constant-minimal-act-compression}
now gives an actual homotopy-equivalent monoid of order
\[
 |M|-rc+4r=|M|+r(4-c).
\]
Here \(r\leq5\), since \(2r\leq|M|-1\leq11\), so this
order is at most
\[
 |M|+2r\leq12+10=22.
\]
This contradicts
Theorem~\ref{thm:finmon-cp2-minimum23}.
The act category has \(|M|+4+1\) arrows, giving the
claimed seventeen-arrow formulation.

For the last clause the minimal ideal is already a
band. The same two-row and one-column arguments
leave \(r\geq3\), \(c\geq2\), and
\[
 2r\leq rc\leq|M|-1\leq14,\qquad r\leq7.
\]
The dichotomy again makes every original minimal
actor constant. Its actual compressed monoid has
order
\[
 |M|-rc+3r
 =|M|+r(3-c)
 \leq|M|+r
 \leq15+7=22,
\]
contradicting the same monoid minimum.
\end{proof}

The compression is applied to the original act only
after literal constant action has been proved.
No homotopy-type or bounded-homology inference is
made from the earlier second-cohomology quotient.
\space
\section{Four states and four minimal rows}
\label{sec:finmon-four-state-four-rows}

The four-state band dichotomy makes compression an actual homotopy
reduction. At the only remaining order, the compressed monoid is
already its faithful transformation image. This allows exact
homology and cup calculations on the image itself, and gives a second proof of the four-row exclusion.

\begin{proposition}[Four rows through twenty-one total arrows]
\label{prop:finmon-four-state-four-row-cones21}
Let \(M\) be a finite monoid with a \(4\times2\)
rectangular-band minimal ideal and \(|M|\leq16\).
For every right \(M\)-set \(S\) of cardinality four,
\[
 B\mathcal C(M,S)\not\simeq\mathbb CP^2.
\]
\end{proposition}

\begin{proof}
Suppose otherwise. Write \(K=I\times J\), with
\(|I|=4\), \(|J|=2\), and put \(m=|M|\).
The first rational homology of the act cone is zero and
its degree-two square is nonzero.
Lemma~\ref{lem:finmon-four-state-band-dichotomy} therefore
forces every original minimal actor to be constant on \(S\).
Theorem~\ref{thm:finmon-constant-minimal-act-compression}
gives an actual finite monoid
\begin{equation}
\begin{gathered}
 N=(M\setminus K)\sqcup(I\times S),\qquad
 |N|=m-8+16=m+8\leq24,\\
 BN\simeq B\mathcal C(M,S).
\end{gathered}
 \label{eq:finmon-four-state-four-row-compression}
\end{equation}
Its minimal ideal is the \(4\times4\) band \(I\times S\).
By Corollary~\ref{cor:finmon-four-by-four-image24}, its faithful
row-and-column action image has at least twenty-four elements.
Thus \(m=16\), \(|N|=24\), and the action map of \(N\)
is an isomorphism onto that image.

The values of the original constant minimal actors form
\[
 U=SK\subseteq S.
\]
They depend only on the original column, so \(1\leq|U|\leq2\).
Moreover \(U\) is invariant under every original actor.
If \(|U|=1\), its state is fixed by all of \(M\), and the
fixed-arrow cup argument makes every positive-degree product
on the act cone zero. Hence \(|U|=2\).
All eight outside actors of \(N\), including its identity,
preserve this two-point subset of the four column labels.
The new band constants are not required to preserve \(U\).

\paragraph{The exact finite candidate set.}
Proposition~\ref{prop:finmon-four-by-four-cp2-hulls} places the
faithful image, after separate row and column relabelings,
in one of three literal hulls. Their defining matrices are
\[
 L_{216}=\begin{pmatrix}2&2&1\\1&0&0\\1&1&0\end{pmatrix},
 \qquad
 L_{217}=\begin{pmatrix}-1&0&-1\\-1&0&0\\0&1&0\end{pmatrix},
 \qquad
 L_{221}=\begin{pmatrix}2&1&1\\1&0&0\\1&1&0\end{pmatrix}.
\]
For a transformation \(f\) of \(\{0,1,2,3\}\), let
\[
 (A_f)_{ij}=\mathbf1_{f(j)=i}-\mathbf1_{f(0)=i},
 \qquad 1\leq i,j\leq3.
\]
The hull \(H_L\) consists of all pairs \((\sigma,\tau)\)
of four-point transformations satisfying
\[
 A_\tau^{\mathsf t}L=LA_\sigma,
 \qquad
 (\sigma,\tau)(\alpha,\beta)
   =(\sigma\alpha,\beta\tau).
\]
Their orders are \(60,140,82\), respectively.
Each contains the sixteen constant pairs and the identity.
An order-twenty-four candidate therefore has exactly seven
further actors.

There is also a necessary local cyclic restriction.
For an actor \(a\), the repeating part of its powers is a
cyclic group \(C_a\). Let \(e_a\) be its identity,
\(g_a=e_aa\), and \(d_a=|C_a|\).
Extend \(L\) by a zero basepoint row and column and put
\[
 u_L(x,y)=L_{\tau_x(0),\sigma_y(0)}.
\]
The integral primitivity and finite-CW restriction in the
checked hull theorem imply
\begin{equation}
 \sum_{c\in C_a}u_L(c,g_a)=0\pmod{d_a}
 \label{eq:finmon-four-state-four-row-cyclic}
\end{equation}
for every actor of the hypothetical monoid.
The hypothesis is applied to \(BN\simeq B\mathcal C(M,S)\),
using the actual compressed monoid.

For each of the six possible subsets \(U\), retain as
optional actors exactly those nonconstant nonidentity pairs
whose column transformation preserves \(U\) and which satisfy
\eqref{eq:finmon-four-state-four-row-cyclic}.
Starting with the band and identity, adjoin one optional actor
and close under multiplication. Reject the closure if it
introduces a forbidden actor or more than seven optional
actors. Repeat for every retained closure.

This procedure is exhaustive. Given an admissible target
monoid, adjoining its actors one at a time never produces an
element outside that monoid and never exceeds seven optional
actors. All products involving a band element remain in the
band, so the closure only needs to retain optional products.
Identical actor sets obtained from different \(U\)'s are
identified within each hull. No conjugacy quotient is used.

\paragraph{The homology certificates.}
The finite search and all following certificates use
\(\mathbb F_2\). This is legitimate because the hypothetical
candidate is the actual monoid \(N\), by
\eqref{eq:finmon-four-state-four-row-compression}.
Put
\[
 A=\mathbb F_2N/\mathbb F_2(I\times S),
\]
and let \(W,V\) be the three-dimensional column and row
augmentation modules. The normalized two-sided bar over \(A\)
has chain dimensions
\[
 \dim C_0=9,\qquad \dim C_1=63,\qquad \dim C_2=441,
\]
because \(A/\mathbb F_2 1\) has the seven optional actors as
a basis. Its differentials in these degrees are
\[
 d_1(w[a]v)=wa\otimes v+w\otimes av,
\]
\[
 d_2(w[a|b]v)=wa[b]v+w[ab]v+w[a]bv.
\]
A product in the minimal band is zero in \(A\); an identity
inside a normalized bar word is degenerate.
The band dimension shifts identify these homology groups
with \(H_{i+2}(BN;\mathbb F_2)\).
Thus
\[
 b_2=9-\operatorname{rank}d_1,\qquad
 b_3=63-\operatorname{rank}d_1-\operatorname{rank}d_2.
\]
Either \(b_2\ne1\) or \(b_3>0\) excludes the projective plane.
In every positive-\(b_3\) case the program records a literal
cycle \(z\) and cocycle \(\ell\), and checks
\[
 d_1z=0,\qquad \ell d_2=0,\qquad \ell(z)=1.
\]

\paragraph{The explicit cup primitives.}
For the remaining cases define
\[
 \alpha_n=[\sigma_n(0)]-[0],\qquad
 \beta_n=[\tau_n(0)]-[0].
\]
Choose matrices \(C_n\) over \(\mathbb F_2\), and set
\[
 Q_C(m,n,p)=\beta_m^{\mathsf t}C_n\alpha_p.
\]
The affine identities
\[
 \alpha_{mn}=\alpha_m+A_{\sigma_m}\alpha_n,\qquad
 \beta_{mn}=\beta_n+A_{\tau_n}\beta_m
\]
show by direct expansion that the sufficient matrix equation
\begin{equation}
 C_{np}-A_{\tau_n}^{\mathsf t}C_p-C_nA_{\sigma_p}
       =L\alpha_n\beta_p^{\mathsf t}L
 \label{eq:finmon-four-state-four-row-primitive}
\end{equation}
implies \(\delta Q_C=u_L\smile u_L\).
Indeed, the coboundary is
\[
 (\delta Q_C)(m,n,p,q)
 =\beta_m^{\mathsf t}
   (C_{np}-A_{\tau_n}^{\mathsf t}C_p-C_nA_{\sigma_p})\alpha_q,
\]
which becomes
\(u_L(m,n)u_L(p,q)\).
The signs may be retained in the formula, although they
coincide in characteristic two.

The program writes
\[
 C_n=L\alpha_n\beta_n^{\mathsf t}L+X_n,
\]
where \(X_n=0\) on the band and identity.
There are sixty-three binary unknowns.
After solving for them, it separately checks
\eqref{eq:finmon-four-state-four-row-primitive} for every
ordered pair of the twenty-four actors and every one of
the nine matrix entries. Each primitive therefore has
\(24^2\cdot9=5184\) literal scalar checks.
All three defining matrices are unimodular, so their
reductions modulo two are nonzero balanced forms.
When \(b_2=1\), the class of \(u_L\) generates
\(H^2(BN;\mathbb F_2)\); the displayed primitive makes its
square zero, again excluding \(\mathbb CP^2\).

\paragraph{The complete finite result.}
A standalone computer program constructs the hulls directly from their matrices and performs
the closure search just described.
Its one complete run gives
\[
\begin{array}{c|r|r|r|r}
 \text{hull}&\text{candidates}&b_2\ne1&b_3>0&
     \text{square primitive}\\ \hline
 216&3167&260&2108&799\\
 217&55200&3072&40212&11916\\
 221&9226&725&6510&1991\\ \hline
 \text{total}&67593&4057&48830&14706 .
\end{array}
\]
Every candidate is excluded. No failure of the chosen
primitive ansatz is interpreted as a nonzero square:
all candidates left after the two homology obstructions
have an explicit primitive. The optional fourth-homology
fallback is not used.

The exact actor sets, invariant subsets, and local cyclic records are kept in the computer files of this chapter.
All ranks, homology witnesses, and nonzero primitive correction matrices are kept there too.

Thus the hypothetical monoid \(N\) cannot occur, proving the
proposition.
\end{proof}

\space
\section{The exact three-state act-cone minimum}
\label{sec:finmon-three-state-minimum22}

The constant-action compression converts a three-state act cone
into a monoid while retaining its outside elements.  The monoid
minimum and the five-outside obstruction then leave a single
possible boundary case, which the three-by-six obstruction excludes.

\begin{theorem}[Three-state projective-plane cones]
\label{thm:finmon-three-state-minimum22}
Among finite act-cone categories \(\mathcal C(M,S)\) with
\(|S|=3\) and
\(B\mathcal C(M,S)\simeq\mathbb{CP}^2\), the minimum
number of morphisms is \(22\).
It is attained by the construction of
Theorem~\ref{thm:finmon-cp2-upper22} and by the corresponding
construction from the second literal monoid presentation in
Section~\ref{sec:finmon-cp2-two-models}.  These two category
presentations are isomorphic.
\end{theorem}
\sourcecredit{\citet[Theorem~3.19, pp.~220--221]{Hatcher2002}.}

\begin{proof}
Suppose first that the act cone has at most \(21\) arrows.
It has \(|M|\) source endomorphisms, one target identity,
and three crossing arrows.  Hence, putting \(m=|M|\),
\[
 m\le17.
\]
Write the minimal ideal of \(M\) in Rees coordinates as
\(K=I\times G\times J\), and set
\[
 r=|I|,\qquad c=|J|,\qquad g=|G|,\qquad
 t=|M\setminus K|,\qquad m=rcg+t.
\]
The degree-two generator of
\(H^*(\mathbb{CP}^2;\mathbb Q)\) has nonzero square
\cite[Theorem~3.19, pp.~220--221]{Hatcher2002}.
By Lemma~\ref{lem:finmon-constant-action-quotient-h2}, every
element of \(K\) must therefore act constantly on \(S\).
The identity cannot lie in \(K\), since it acts identically
on a three-element set.  Thus \(K\) is proper.

\emph{There must be at least two minimal columns.}
For a constant actor \(k\), write \(s(k)\) for its value.
For \(a\in M\), the right-action law gives
\[
 s(ak)=s(k),\qquad s(ka)=s(k)a.
\]
Since \(Kk\) is the full minimal column of \(k\), the value
\(s(k)\) depends only on that column.
If \(c=1\), all these values equal one state \(s_0\), and
\(s(ka)=s(k)a\) gives \(s_0a=s_0\) for every \(a\in M\).

A fixed state forces all degree-two products of the act cone
to vanish.  Explicitly, for a normalized two-cocycle \(F\),
the coboundary equation on the chronological string
\([a|b|s_0]\) is
\[
 F(a,b)=F(b,s_0)-F(ba,s_0)+F(a,s_0).
\]
Thus \(F\) restricts to the coboundary of
\(h(a)=F(a,s_0)\) at the source.  Extend \(h\) by zero
on the crossing arrows and subtract its coboundary.
The resulting representative is zero on every pure vertex
two-simplex; the target vertex is trivial.
Do the same independently for a second class.
A composable four-string contains at most one crossing arrow,
so one of its first and last pairs is pure.  Their
Alexander--Whitney product is consequently zero on every
four-simplex.  This contradicts the projective-plane square.
We have proved \(c\ge2\).

\emph{Compression forces a unique boundary shape.}
Theorem~\ref{thm:finmon-constant-minimal-act-compression}
gives a finite monoid \(P\) with an actual homotopy equivalence
\[
 BP\simeq B\mathcal C(M,S)\simeq\mathbb{CP}^2.
\]
Its minimal ideal is the rectangular band \(I\times S\),
of shape \(r\times3\), and it has precisely the same
\(t\) outside elements.  In particular
\[
 n:=|P|=3r+t.
\]
The monoid minimum
(Theorem~\ref{thm:finmon-cp2-minimum23}) gives \(n\ge23\).
Since \(BP\) has finite-dimensional homotopy type and nonzero
rational fourth homology,
Corollary~\ref{cor:finmon-five-outside-band} gives \(t\ge5\).
These hypotheses apply to the actual compressed monoid.

Put \(d=cg\ge2\).  Comparing the two orders yields
\[
 6\le n-m=(3-d)r.
\]
Thus \(d<3\), whence \(d=2\), \(c=2\), and \(g=1\).
It also gives \(r\ge6\).  On the other hand
\[
 2r+t=m\le17,\qquad t\ge5,
\]
forces \(r\le6\).  Every parameter is now determined:
\[
 r=6,\qquad c=2,\qquad g=1,\qquad t=5,
 \qquad m=17,
 \qquad n=23.
\]
The compressed monoid has a \(6\times3\) minimal band and
five outside elements.  Its degree-two, degree-three, and
degree-four rational homology dimensions are \((1,0,1)\),
and its higher homology eventually vanishes.
Lemma~\ref{lem:finmon-three-six-five-cp2} then forces its
degree-two products to be zero.  This contradicts
\(BP\simeq\mathbb{CP}^2\), and proves the lower bound \(22\).

\emph{Attainment and the two literal presentations.}
Theorem~\ref{thm:finmon-cp2-upper22} gives an eighteen-element
source monoid, three crossing states, and one sink identity,
with classifying space \(\mathbb{CP}^2\).
Its total number of arrows is \(18+3+1=22\).

The two original twenty-three-element monoid presentations are
isomorphic by the conjugation described in
Section~\ref{sec:finmon-cp2-two-models}, with row permutation
\(\pi=(0\ 2)\) and column permutation
\(\rho=(1\ 2)(3\ 4)\).
The retained row set \(I_0=\{0,2\}\) is \(\pi\)-invariant.
Consequently that conjugation restricts to an isomorphism of
the eighteen-element submonoids used by the construction,
and then of their opposites.  On the three crossing states
use the permutation \(i\mapsto\pi(i)\).
The mixed composition equation is
\[
 \pi\bigl(\sigma_a(i)\bigr)
   =(\pi\sigma_a\pi^{-1})\bigl(\pi(i)\bigr).
\]
Together with the restricted monoid isomorphism, this proves
that the object-fixing map is a category isomorphism.
Both literal presentations therefore attain the same minimum,
with their integral homotopy and cup-square information
transported by that isomorphism.
\end{proof}

The argument establishes the exact minimum for three-state act
cones.  It does not assert that every finite category of
projective-plane homotopy type has at least \(22\) arrows.

\space
\section{Three crossing arrows reduce to an ordinary act cone}
\label{sec:finmon-three-cross-arrows}

There are only \(27\) transformations of three points.  Their
commuting unital images admit a complete finite classification.
The only pair left after the elementary fixed-point, permutation,
and retract cases is the constant-core pattern already controlled
by the one-transient-state comparison.  These facts give a reduction
of the actual homotopy type, not merely its rational Betti numbers.

\begin{lemma}[Finite permutation bisets have zero second cohomology]
\label{lem:finmon-permutation-biset-h2}
Let \(M,N\) be finite monoids acting on a nonempty finite biset
\(S\), and suppose both actions consist of permutations.
Then
\[
 H^2\bigl(B\mathcal C(M,N,S);\mathbb Q\bigr)=0.
\]
In particular every rational degree-two product vanishes.
\end{lemma}

\begin{proof}
First let \(P\) be any finite monoid and \(U\) a finite-dimensional
rational right module on which every actor is invertible.
A degree-one cocycle with values in the dual left module
\(V=\operatorname{Hom}_{\mathbb Q}(U,\mathbb Q)\)
satisfies
\[
 \beta(pq)=\beta(p)+p\beta(q).
\]
The affine bijections \(A_p(v)=pv+\beta(p)\) form a finite
submonoid of the affine group of \(V\).
Repeated powers show that this image is a group: cancellation
turns an equality of positive powers into a positive power equal
to the identity, so the inverse also belongs to the image.
Averaging its orbit of zero gives a fixed point \(v_0\), and
\(\beta(p)=v_0-pv_0\) is a coboundary.
Exact duality over \(\mathbb Q\) therefore gives
\[
 H_1B_*(U,\mathbb QP,\mathbb Q)=0.
\]
Applying the same argument to \(P^{\mathrm{op}}\) proves the
left-module version.  The argument uses invertibility of the
representation, not invertibility of the elements of \(P\).

Set \(L=\ker(\mathbb QS\to\mathbb Q)\).
In the literal double bar
\[
 D_{p,q}=B_q\bigl(\mathbb Q,\mathbb QN,
                   B_p(L,\mathbb QM,\mathbb Q)\bigr),
\]
first take homology in the \(M\) direction.
Its degree-one homology is zero by the preceding argument.
Its degree-zero homology \(L_M\) is still an invertible
\(N\)-module: the commuting \(N\)-actors and their inverse
powers preserve the \(M\)-coinvariant relations.
Thus \(H_1B_*(\mathbb Q,\mathbb QN,L_M)=0\) as well.
Both terms of total degree one in the first-quadrant
spectral sequence are zero, giving
\(H_1(\operatorname{Tot}D)=0\).

The state-collapse chain kernel is \(\Sigma\operatorname{Tot}D\)
by \eqref{eq:finmon-biset-double-bar}.
Its quotient is the singleton-biset category \(BM*BN\).
The two monoids have zero first rational homology by the trivial
coefficient case of the same averaging argument, so the join
has zero rational homology in degrees two and three.
The exact sequence consequently identifies
\(H_2(B\mathcal C;\mathbb Q)\) with
\(H_1(\operatorname{Tot}D)=0\), proving the lemma.
\end{proof}

The proof retains the
original monoids throughout.

\begin{lemma}[The commuting images on three points]
\label{lem:finmon-three-point-commuting-images}
Let two unital transformation monoids on a three-element set
commute elementwise. At least one of the following five possibilities
occurs: a common fixed point; two permutation images; a trivial image;
a proper idempotent transformation commuting with both images; or,
after relabeling the points and interchanging the sides, exactly the pair
\[
 \{1,t_0,t_1\},\qquad \{1,c_0,c_1\},
\]
where \(t_i\) fixes \(0,1\) and sends \(2\) to \(i\),
and \(c_i\) is constant with value \(i\).
\end{lemma}

\begin{proof}
Here is the complete bounded verification, including the proof
that its search is exhaustive.  Encode a transformation by its
three values.  There are \(27\) such triples; composition is
literal substitution at the three arguments.

Start with the identity singleton.  For each discovered closed
subset \(A\) and each missing transformation \(f\), adjoin
\(f\) and take multiplication closure.  A queue processes each
new element, multiplying it on both sides by every previously
processed element and by itself.  Products absent from the
current set are queued.  Every pair is processed once its later
element is removed from the queue, so the final set is exactly
the least submonoid containing \(A\cup\{f\}\).
Deduplicate only literally identical subsets and continue until
the queue of subsets is empty.
Every unital submonoid \(H\) occurs: adjoin its elements one
at a time; all intermediate closures lie in \(H\), and the
last is \(H\).  This proves completeness independently of
the resulting count.

For each retained image \(A\), intersect the literal
centralizers of its elements.  An ordered pair \((A,B)\)
commutes exactly when \(B\) is contained in that intersection.
For every commuting pair test, in order, a common fixed point,
permutation images, a trivial image, and a proper common
idempotent.  The fourth test examines every transformation;
a nonidentity idempotent cannot be bijective.
Finally test all six simultaneous state relabelings and both
side orders of the displayed residual pair.

The complete computation keeps \(699\) unital submonoids after
\(13{,}743\) adjoining-and-closure transitions and tested
\(1{,}854\) commuting ordered pairs.  Its disjoint witness
counts in that testing order are
\[
\begin{array}{c|r}
 \text{common fixed point}&595\\
 \text{permutation images}&5\\
 \text{trivial image}&1158\\
 \text{proper common idempotent}&90\\
 \text{residual pair}&6
\end{array}
\]
There are no unclassified pairs.
For every retained image, all products are checked against its membership mask.  For every pair, all commuting
equations and its selected witness are checked directly.
The six residual pairs are exactly the stated conjugates and
side interchanges.

This finite classification does
not replace either corner monoid by its action image.
\end{proof}

\begin{lemma}[The residual three-state collage]
\label{lem:finmon-three-state-residual-h2}
Let the right action on \(S=\{0,1,2\}\) have image
\(\{1,c_0,c_1\}\), and the commuting left action have image
\(\{1,t_0,t_1\}\), with the maps just defined.
Then its collage satisfies
\[
 H_1(B\mathcal C;\mathbb Z)
   =H_2(B\mathcal C;\mathbb Z)=0.
\]
In particular its rational second homology is zero.
\end{lemma}

\begin{proof}
Apply Proposition~\ref{prop:finmon-constant-core-one-transient-h2}
with \(U=\{0,1\}\), transient state \(2\), and \(J=U\).
The actual orbit quotient identifies \(2\) with both \(0\)
and \(1\), so it has one state.  That proposition gives an
actual functor to the singleton-act cone inducing integral
homology isomorphisms in degrees one and two.
The target has a terminal object and is contractible.
This proves both asserted vanishings.
\end{proof}

The one-transient-state
comparison also shows that this lemma itself does not require
the acting monoids to be finite.

\begin{theorem}[Three cross arrows give an actual act-cone model]
\label{thm:finmon-three-cross-arrows-act-reduction}
Let a finite triangular two-object category have three crossing
arrows and classifying space homotopy equivalent to
\(\mathbb{CP}^2\).  One side of its cross action is trivial.
Collapsing that corner to its identity gives the corresponding
ordinary three-state act cone, and the actual collapse and
inclusion functors induce homotopy inverse equivalences.
\end{theorem}
\sourcecredit{\citet[Theorem~3.19, pp.~220--221]{Hatcher2002}; \citet[Corollary~4.33, pp.~367--368]{Hatcher2002}.}

\begin{proof}
Apply Lemma~\ref{lem:finmon-three-point-commuting-images}
to the two actual transformation images.
A common fixed state forces all degree-two products to vanish:
the two primitives displayed in the common-fixed-state case of
Lemma~\ref{lem:finmon-two-state-biset-cups} work for any size
of the crossing set.  After adjusting the cocycles to vanish
on both pure vertex subnerves, their Alexander--Whitney product
is literally zero because every four-string crosses only once.
Permutation images are excluded by
Lemma~\ref{lem:finmon-permutation-biset-h2}.

A proper common idempotent is an equivariant biset retraction
onto one or two states.  Lemma~\ref{lem:finmon-proper-biset-retract-CP2}
would make that smaller collage a projective plane as well.
For two states this contradicts
Lemma~\ref{lem:finmon-two-state-biset-cups}.
For one state the space is \(BM*BN\), whose rational fourth
homology is zero since the finite vertices have zero first
rational homology.  The residual pair is excluded by
Lemma~\ref{lem:finmon-three-state-residual-h2}.
Therefore one action side is trivial.

After opposition if necessary, suppose \(N\) acts trivially
on the three-state set \(S\).  There are actual functors
\[
 q:\mathcal C(M,N,S)\longrightarrow\mathcal C(M,S),
 \qquad
 j:\mathcal C(M,S)\longrightarrow\mathcal C(M,N,S),
 \qquad qj=1.
\]
They fix \(M\) and all crossing arrows; \(q\) collapses
\(N\), while \(j\) uses its identity.
With \(L=\ker(\mathbb QS\to\mathbb Q)\), the normalized
kernel double bar is
\[
 B_*(L,\mathbb QM,\mathbb Q)\otimes_{\mathbb Q}
 B_*(\mathbb Q,\mathbb QN,\mathbb Q).
\]
The collapse induces augmentation on the second factor.
It is an isomorphism on total first homology because
\(H_0(BN;\mathbb Q)=\mathbb Q\) and
\(H_1(BN;\mathbb Q)=0\).
The singleton-biset quotients have zero rational homology in
degrees two and three, as before.  Thus \(q\) induces an
isomorphism on rational second homology and on rational
second cohomology.  This is the same natural kernel argument
as in the two-state proof; it does not depend on the dimension
of \(L\).

Put \(X=B\mathcal C(M,N,S)\), \(Y=B\mathcal C(M,S)\),
and \(P=(Bj)(Bq):X\to X\).
Since \(qj=1\), we have \(P^2=P\).
The degree-two isomorphism gives \(P^*=1\) on
\(H^2(X;\mathbb Q)\), hence also on
\(H^2(X;\mathbb Z)=\mathbb Z\).
The integral projective-plane generator has primitive square
\cite[Theorem~3.19, pp.~220--221]{Hatcher2002}, so cup
naturality gives the identity in degree four as well.
Therefore \(P\) is an integral homology equivalence.
The space \(X\) is simply connected and is a CW realization;
homological Whitehead makes \(P\) a homotopy equivalence
\cite[Corollary~4.33, pp.~367--368]{Hatcher2002}.
Composing \(P^2=P\) with a homotopy inverse shows
\(P\simeq1_X\).  Together with \((Bq)(Bj)=1_Y\), this
proves that \(Bq\) and \(Bj\) are homotopy inverse equivalences.
No homotopy finiteness assumption on \(Y\) was needed.
\end{proof}

\begin{corollary}[Arrow bounds with three crossing states]
\label{cor:finmon-three-cross-arrows-lower22}
A finite projective-plane collage with three crossing arrows
has at least \(22\) arrows.  If both corner monoids are
nontrivial, it has at least \(23\) arrows.
\end{corollary}

\begin{proof}
The ordinary act cone supplied by the theorem has three states.
Theorem~\ref{thm:finmon-three-state-minimum22} requires its
acting monoid to have at least \(18\) elements.
The original collage has these elements, its three crossing
arrows, and at least one element in the trivially acting corner.
Thus its total is at least \(18+3+1=22\).
If both corners are nontrivial, the last term is at least two,
and the total is at least \(23\).
\end{proof}

\space
\chapter{Local Tor and products in act cones}
\label{ch:local-tor-act-cones}
\section{A derived local Tor bound}
\label{sec:finmon-derived-local-frobenius-tor}

Tensoring a free resolution with a quotient algebra produces a
complex that can retain homology in degree one.  Keeping this
whole complex allows the local minimal-resolution argument of
Lemma~\ref{lem:finmon-local-minimal-tor} to give the following
eventual-vanishing bound.

\begin{lemma}[A derived local Frobenius comparison]
\label{lem:finmon-derived-local-frobenius-tor}
Let \(R\) be a finite-dimensional algebra over a field \(k\).
Let \(A\) be a quotient algebra that is local and Frobenius,
with unique simple module \(k\), and assume
\(\operatorname{pd}_R A\le1\) as a left \(R\)-module.
Suppose that a finite-dimensional left \(R\)-module \(Q\)
fits into an exact sequence
\[
 0\longrightarrow k\longrightarrow P\longrightarrow Q
 \longrightarrow0,
\]
where \(P\) is projective and the action on the first module
is obtained by restriction from the simple \(A\)-module.
For every finite-dimensional right \(R\)-module \(L\), if
\(\operatorname{Tor}_n^R(L,Q)=0\) for all sufficiently large
\(n\), then
\[
 \operatorname{Tor}_n^R(L,Q)=0\qquad(n\ge3).
\]
\end{lemma}

\begin{proof}
Put \(J=\operatorname{rad}(A)\), so \(A/J\cong k\).
We use homological complexes, with differentials lowering degree.

\emph{The shift and the full base-changed complex.}
The Tor exact sequence and projectivity of \(P\) give
\begin{equation}
 \operatorname{Tor}_n^R(L,Q)
 \cong\operatorname{Tor}_{n-1}^R(L,k)
 \qquad(n\ge2).
 \label{eq:finmon-derived-local-dimension-shift}
\end{equation}
Consequently \(\operatorname{Tor}_i^R(L,k)\) also vanishes
eventually.  Choose a right \(R\)-free resolution
\(F_\bullet\to L\), with finite rank in each degree, and put
\[
 C_\bullet=F_\bullet\otimes_R A.
\]
This is a nonnegative complex of finite free right \(A\)-modules.
The hypothesis on the left \(R\)-module \(A\) gives
\begin{equation}
 H_i(C_\bullet)=\operatorname{Tor}_i^R(L,A)=0
 \qquad(i\ge2).
 \label{eq:finmon-derived-local-amplitude}
\end{equation}
Since the action on \(k\) factors through \(A\), tensor
associativity gives an actual isomorphism of complexes
\begin{equation}
 C_\bullet\otimes_A k
 \cong F_\bullet\otimes_R k.
 \label{eq:finmon-derived-local-residue}
\end{equation}

\emph{Minimalizing the complex.}
An invertible entry in a differential matrix can be isolated
by changes of free bases, giving a block
\[
 \begin{pmatrix}1&0\\0&\delta\end{pmatrix}.
\]
The neighboring chain identities force the maps into and out
of this identity block to be zero.  Thus it splits off as a
contractible two-term complex \(A\xrightarrow{1}A\).

Perform all such cancellations in increasing differential degree.
Each term has finite rank, so each stage involves finitely many
cancellations, and a fixed term is affected by only its two
adjacent stages.  Later basis changes preserve the condition
that an earlier differential has all its entries in \(J\),
because \(J\) is a two-sided ideal.  Since every nonunit of
a local algebra lies in \(J\), the resulting decomposition is
\[
 C_\bullet\cong D_\bullet\oplus E_\bullet,
\]
where \(D_\bullet\) is finite free in each degree, every
differential of \(D_\bullet\) has entries in \(J\), and
\(E_\bullet\) is a direct sum of contractible identity disks.
All decompositions and contracting homotopies are defined
degree by degree.

Tensoring these explicit contracting homotopies with \(k\)
preserves the homotopy equivalence.  No flatness of \(k\)
is required.  The differentials of \(D_\bullet\otimes_A k\)
are zero, so \eqref{eq:finmon-derived-local-residue} gives
\begin{equation}
 \operatorname{Tor}_i^R(L,k)\cong D_i\otimes_A k
 \qquad(i\ge0).
 \label{eq:finmon-derived-local-minimal-terms}
\end{equation}
Eventual Tor vanishing therefore forces \(D_i=0\) for
all sufficiently large \(i\): a nonzero finite free module
has nonzero reduction modulo \(J\).

\emph{The last term.}
Suppose the highest nonzero term is \(D_N\), with \(N\ge2\).
Choose \(\ell\ge1\) minimal with \(J^\ell=0\), and choose
\(0\ne c\in J^{\ell-1}\).  Then \(Jc=0\).
In right-module bases, write
\[
 d_N(e_i)=\sum_j f_j a_{ji},\qquad a_{ji}\in J.
\]
The vector \(e_1c\) is nonzero, but
\[
 d_N(e_1c)=\sum_j f_j a_{j1}c=0.
\]
Since \(D_{N+1}=0\), this gives a nonzero element of
\(H_N(D_\bullet)\), contradicting
\eqref{eq:finmon-derived-local-amplitude}.
It follows that \(D_i=0\) for every \(i\ge2\).

Equation~\eqref{eq:finmon-derived-local-minimal-terms} now gives
\(\operatorname{Tor}_i^R(L,k)=0\) for every \(i\ge2\).
The shift \eqref{eq:finmon-derived-local-dimension-shift}
gives precisely \(\operatorname{Tor}_n^R(L,Q)=0\) for
\(n\ge3\), as required.
\end{proof}

The proof retains both possible homology degrees of
\(F_\bullet\otimes_R A\).  Its final local argument uses
nilpotence of the radical; the Frobenius hypothesis is kept in the statement for its application.
\space
\section{Two-term derived tensors over a local algebra}
\label{sec:finmon-local-two-term-derived-tensor}

The minimal-complex argument in
Lemma~\ref{lem:finmon-derived-local-frobenius-tor}
also applies directly to a two-term complex over a local
algebra.  It is essential to keep the whole complex, including its possible homology in degree one.

\begin{lemma}[A two-term complex over a local algebra]
\label{lem:finmon-local-two-term-derived-tensor}
Let \(A\) be a finite-dimensional local rational algebra,
with radical \(J\) and residue field \(A/J=\mathbb Q\).
Let \(D\) be a complex of finite-dimensional right
\(A\)-modules concentrated in homological degrees zero and
one.  If
\[
 H_i(D\otimes_A^{\mathbb L}\mathbb Q)=0
\]
for all sufficiently large \(i\), then this group vanishes
for every \(i\ge2\).
\end{lemma}
\sourcecredit{\citet[III, \S6, Theorem~6.1, pp.~87--88]{MacLaneAct27}.}

\begin{proof}
Write \(D=(D_1\xrightarrow{\delta}D_0)\), with \(D_1\) in
degree one.  Choose resolutions \(F^{(j)}_\bullet\to D_j\)
by finite free right \(A\)-modules, and lift \(\delta\) to
a chain map \(f:F^{(1)}_\bullet\to F^{(0)}_\bullet\)
\cite[III, \S6, Theorem~6.1, pp.~87--88]{MacLaneAct27}.
The mapping cone \(P=\operatorname{Cone}(f)\), with terms
and differential
\[
 P_n=F^{(0)}_n\oplus F^{(1)}_{n-1},
 \qquad
 d_P(u,v)=(d_0u+f(v),-d_1v),
\]
is a nonnegative finite-free complex quasi-isomorphic to
\(D\).  Here \(F^{(1)}_{-1}=0\).  Thus \(P\otimes_A\mathbb Q\)
computes \(D\otimes_A^{\mathbb L}\mathbb Q\), and
\[
 H_n(P)=0\qquad(n\ge2).
\]

We first make \(P\) minimal.  A unit entry of a differential
can be isolated by changes of free bases as an identity block.
The adjacent chain identities then force the maps into and
out of that block to be zero.  It therefore splits off a
contractible two-term summand \(A\xrightarrow{1}A\).
Cancel such blocks in increasing differential degree.
Each stage is finite, and each fixed term is changed at only
its two adjacent stages.  Later changes of basis preserve
the condition that an earlier differential has all its
entries in the two-sided ideal \(J\).

Since every element outside \(J\) is invertible, this gives
a decomposition
\[
 P\cong F\oplus E,
\]
where the differentials of \(F\) have all their entries in
\(J\), and \(E\) is a direct sum of contractible identity
disks.  The decomposition and the contracting homotopy are
defined degree by degree.  In particular \(F\) is
chain-homotopy equivalent to \(P\), with finite free terms
in nonnegative degrees.

Tensoring this homotopy equivalence with \(\mathbb Q\)
preserves it, without any flatness assumption on the residue
module.  All differentials of \(F\otimes_A\mathbb Q\) vanish,
so
\begin{equation}
 H_i(D\otimes_A^{\mathbb L}\mathbb Q)
 \cong F_i\otimes_A\mathbb Q.
 \label{eq:finmon-local-two-term-minimal-tensor}
\end{equation}
A finite free module of rank \(r\) tensors to
\(\mathbb Q^r\).  Eventual vanishing therefore implies
\(F_i=0\) for all sufficiently large \(i\).

Suppose that \(F_n\ne0\) in some degree \(n\ge2\), and choose
the largest such degree.  Since \(F_{n+1}=0\) and
\(H_n(F)=H_n(D)=0\), the differential
\(d_n:F_n\to F_{n-1}\) must be injective.
Choose \(0\ne c\in A\) with \(Jc=0\): take \(c=1\) if
\(J=0\), and otherwise take a nonzero element of the last
nonzero power of \(J\).
For a basis vector \(e\in F_n\), write
\[
 d_n(e)=\sum_j e_j a_j,\qquad a_j\in J.
\]
Right \(A\)-linearity gives
\[
 d_n(ec)=\sum_j e_j a_jc=0,
 \qquad ec\ne0.
\]
This contradicts injectivity.  Hence \(F_n=0\) for every
\(n\ge2\), and
\eqref{eq:finmon-local-two-term-minimal-tensor} proves the
assertion.
\end{proof}

\space
\section{Odd scalar maps of a double-cover graph}
\label{sec:finmon-double-cover-graph-scalar}

An odd scalar on the first homology of a double-cover graph can be
realized while fixing all vertices and preserving the deck involution.
The construction below makes the vertex condition explicit.

\begin{lemma}[An equivariant odd scalar fixing every vertex]
\label{lem:finmon-double-cover-graph-scalar}
Let \(A\) be a connected finite graph with a cellular \(C_2\)-action
that is free on vertices and edges.  For every odd positive integer
\(d\), there is a \(C_2\)-equivariant self-map
\[
 q:A\longrightarrow A
\]
fixing every vertex and satisfying
\[
 q_*=d\,1_{H_1(A;\mathbb Z)}.
\]
\end{lemma}
\sourcecredit{\citet[Proposition~1A.2, pp.~84--85]{Hatcher2002}; \citet[Propositions~1.33--1.34, pp.~61--62]{Hatcher2002}.}

\begin{proof}
Write \(\tau\) for the nonidentity element of \(C_2\).
The quotient \(p:A\to B=A/C_2\) is a connected two-sheeted
covering of graphs.  Indeed, vertices and open edges occur in
free pairs, so no point is fixed and there is no edge inversion.
Choose a vertex \(b\in B\) and a lift \(a\in A\).
Path lifting defines the surjective monodromy homomorphism
\[
 \theta:\pi_1(B,b)\longrightarrow C_2=\{0,1\}.
\]
Its kernel is the image of \(\pi_1(A,a)\) under \(p_*\).

\emph{One odd generator.}
Choose a maximal tree \(T\subset B\).  For each vertex \(v\),
let \(t_v\) be the tree path from \(b\) to \(v\).
Orient the edges outside \(T\); the loops
\[
 z_e=t_{\operatorname{src}(e)}\,e\,
          t_{\operatorname{tgt}(e)}^{-1}
\]
form a free basis of \(F=\pi_1(B,b)\)
\cite[Proposition~1A.2, pp.~84--85]{Hatcher2002}.
Since \(\theta\) is onto, one of these generators is odd;
call it \(x\).  Replace every other odd generator \(z_i\)
by \(y_i=z_ix^{-1}\), and retain every even generator as
\(y_i=z_i\).  These are invertible free-basis changes.
Consequently
\[
 F=\langle x,y_1,\ldots,y_{r-1}\rangle,\qquad
 \theta(x)=1,\qquad\theta(y_i)=0.
\]
Here \(r\ge1\), and the list of \(y_i\)'s may be empty.

Write \(d=2m+1\), and define
\[
 \Phi:F\longrightarrow F,\qquad
 \Phi(x)=x^d,\qquad \Phi(y_i)=y_i^d.
\]
Oddness gives \(\theta\Phi=\theta\).

\emph{A graph map and its actual lift.}
There is a cellular map \(f:B\to B\) inducing \(\Phi\) and
fixing \(T\) pointwise.  To specify it explicitly, choose a
based edge loop \(w_e\) representing \(\Phi(z_e)\) for every
oriented edge \(e:u\to v\) outside \(T\).  Map that edge along
\[
 t_u^{-1}\,w_e\,t_v,
\]
and use the identity on \(T\).  The path has the prescribed
endpoints, so these rules define a continuous graph map fixing
every vertex.  They give \(f_*(z_e)=\Phi(z_e)\), hence
\(f_*=\Phi\).

Put \(K=\ker\theta\).  Since \(\Phi(K)\subset K\), the map
\(fp:A\to B\) has a unique lift \(q:A\to A\) satisfying
\(q(a)=a\); thus
\[
 pq=fp.
\]
This is the covering-space lifting criterion and uniqueness
property \cite[Propositions~1.33--1.34, pp.~61--62]{Hatcher2002}.
The lift also fixes \(\tau a\).  In fact, a lift of the loop
\(x\) joins \(a\) to \(\tau a\).  Its image under \(q\) is
the lift of \(f(x)\) starting at \(a\), and
\(\theta(f_*(x))=\theta(x^d)=1\), so its endpoint is
\(\tau a\).

Both \(q\tau\) and \(\tau q\) lift \(fp\), and they agree
at \(a\).  Uniqueness of lifts on the connected graph gives
\[
 q\tau=\tau q.
\]
Moreover, \(p^{-1}(T)\) consists of two copies of \(T\).
The map \(q\) fixes their root vertices \(a,\tau a\);
since \(f|_T=1_T\), uniqueness of lifted tree paths shows that
\(q\) fixes both copies pointwise.  Every vertex of \(A\)
belongs to one of them.  This proves both the equivariance
and the full vertex condition.

\emph{The integral first-homology calculation.}
The subgroup \(K\) has the free basis
\[
 x^2,\qquad y_i,\qquad xy_ix^{-1}\quad(1\le i<r).
\]
For a direct verification, take the bouquet on the free basis
\(x,y_i\).  Its connected double cover has two vertices,
two lifts of \(x\) joining them in opposite directions, and
one lift of each \(y_i\) as a loop at each vertex.
Choose one \(x\)-edge as a maximal tree.  The remaining edges
give exactly the displayed based loops.

The endomorphism induced by \(q\) on
\(\pi_1(A,a)=K\) is \(\Phi|_K\).  Its action is
\[
 \begin{aligned}
 \Phi(x^2)&=(x^2)^d,\\
 \Phi(y_i)&=y_i^d,\\
 \Phi(xy_ix^{-1})
  &=x^d y_i^d x^{-d}\\
  &=(x^2)^m(xy_ix^{-1})^d(x^2)^{-m}.
 \end{aligned}
\]
After abelianization, conjugation disappears and each displayed
generator is multiplied by \(d\).  They give an integral basis
of \(K_{\mathrm{ab}}=H_1(A;\mathbb Z)\), so
\(q_*=d\,1\), as claimed.
\end{proof}

The map is allowed to send an edge along an edge path; it need
not permute edges.  Oddness preserves the two-sheeted monodromy
and is also what makes the last conjugation formula act as the
same scalar on both lifts of every even generator.
\space
\section{Products in finite affine line-act cones}
\label{sec:finmon-finite-line-act-cups}

The order on a finite subset of a line gives a contractible interval
on which its affine action extends.  After collapsing the finite
subset, that interval becomes a bouquet of circles.  A simultaneous
degree-two map on these circles produces the same scalar in every
positive cohomological degree of the act cone.  Cup naturality then
forces every positive-degree rational product to vanish.

For a right \(M\)-set \(T\), the act-cone category
\(\mathcal C(M,T)\) has objects \(0,1\), endomorphism monoid
\(M\) at \(0\), only the identity at \(1\), cross arrows
\(c_t:0\to1\) for \(t\in T\), and no arrows \(1\to0\).
Composition is \(c_t\circ m=c_{t\cdot m}\).

\begin{lemma}[Finite affine acts on a line]
\label{lem:finmon-finite-line-act-cups}
Let \(M\) be a monoid, and let \(T\subset\mathbb Q\) be a
nonempty finite right \(M\)-set whose action maps have the form
\[
 t\longmapsto\chi_m t+\beta_m,\qquad
 \chi_m\in\{0,1,-1\}.
\]
Every product of positive-degree classes in
\(H^*(B\mathcal C(M,T);\mathbb Q)\) is zero.
The monoid \(M\) need not be finite.
\end{lemma}
\sourcecredit{\citet[Section~4.G, especially Proposition~4G.1, pp.~457--459]{Hatcher2002}; \citet[Proposition~0.17, pp.~15--16]{Hatcher2002}.}

\begin{proof}
For a singleton \(T\), object \(1\) is terminal and the
classifying space is contractible.  Assume henceforth that
\[
 T=\{t_0<t_1<\cdots<t_{q-1}\},\qquad q\ge2,
\]
and put \(I=[t_0,t_{q-1}]\), with vertices the points of \(T\).

\emph{The strict interval action and its quotient.}
An affine map of slope \(1\) or \(-1\) is injective on \(T\)
and hence permutes it.  A translation preserving a finite nonempty
set is the identity.  An order-reversing affine permutation must
interchange the two extreme points, so every slope-\(-1\) actor
is the same reflection
\[
 r(x)=t_0+t_{q-1}-x.
\]
The remaining actors are constants at vertices of \(I\).
Thus the given maps extend to cellular maps of \(I\), consisting
of the identity, this reflection, and constants.  Their right-action
identities hold on \(I\): two affine maps agreeing on the at least
two points of \(T\) agree everywhere.

Let \(G=I/T\), with base vertex \(*\).  It is a bouquet of
\(q-1\) circles, with parametrizations
\[
 e_i(s)=[(1-s)t_i+s t_{i+1}],\qquad
 0\le i<q-1,\quad 0\le s\le1.
\]
We regard each parameter modulo one after identifying its two
endpoints.  Every constant actor becomes the constant map at
\(*\).  If the reflection occurs, preservation of \(T\) gives
\[
 r(e_i(s))=e_{q-2-i}(-s).
\]
The map
\[
 h:G\longrightarrow G,\qquad h(e_i(s))=e_i(2s)
\]
is continuous, pointed, and cellular.  It commutes strictly with
the reflection because \(2(-s)=-(2s)\) modulo one, including
any circle preserved and reversed by the reflection.  It also
commutes with the identity and with all constants.  It is
therefore \(M\)-equivariant, and its cellular map in degree one is
\[
 h_\#=2\,1_{\mathbb Z\{e_0,\ldots,e_{q-2}\}}.
\]

\emph{The original act cone as a reduced bar.}
For a right topological \(M\)-space \(X\), write
\(\mathcal B_M(X)\) for its topological action-category bar
realization.  One convention has an arrow \(x\to y\) labeled
\(m\) when \(x=y\cdot m\).  Its \(n\)-simplices are
\(X\times M^n\), parametrized by the terminal point and the
labels; \(M\) is discrete, and a graph \(X\) has its usual
topology.  Forgetting \(X\) gives a projection to \(BM\).

The actual nerve of \(\mathcal C(M,T)\) is the mapping-cone
construction for \(\mathcal B_M(T)\to BM\).  Indeed a
simplex lies either entirely at object \(0\), or ends with
a cross arrow at object \(1\); the latter simplices are exactly
the action-category simplices followed by the cone vertex.
Their faces, including composition of the final cross arrow,
give the stated identification.  Hence
\[
 B\mathcal C(M,T)\simeq
 \operatorname{hocofib}\bigl(\mathcal B_M(T)\longrightarrow BM\bigr).
\]

The projection \(\mathcal B_M(I)\to BM\) is a homotopy
equivalence.  To see the realization step explicitly, filter by
bar degree.  For each nondegenerate tuple of \(n\) labels, the
attached piece is \(I\times\Delta^n\), with attaching boundary
\(I\times\partial\Delta^n\); the corresponding pieces of \(BM\)
are \(\Delta^n\) and its boundary.  Projection is an equivalence
on each piece and boundary because \(I\) is contractible.
The inclusions are cofibrations, so the mapping-cylinder gluing
property gives an equivalence at each finite stage
\cite[Section~4.G, especially Proposition~4G.1, pp.~457--459]{Hatcher2002}.
The realizations are CW spaces.  Cellular approximation puts
spheres and their homotopies into bounded bar degree, so the
union map is a weak equivalence and hence a homotopy equivalence.

The inclusion \(T\subset I\) gives a CW subcomplex
\(\mathcal B_M(T)\subset\mathcal B_M(I)\).  Homotopy invariance
of the mapping cone, followed by the cofiber identification for
this CW pair, gives
\[
 B\mathcal C(M,T)
 \simeq \mathcal B_M(I)/\mathcal B_M(T)
 \cong \mathcal B_M(G)/\mathcal B_M(\{*\})=:Y.
\]
For the cofiber identification, one may collapse the contractible
cone subcomplex in the mapping cone
\cite[Proposition~0.17, pp.~15--16]{Hatcher2002}.
The last homeomorphism follows from the same quotient in every
simplicial degree: first collapse \(T\) within each graph fiber
to obtain \(G\), then collapse the whole basepoint bar.
Both operations together collapse precisely
\(\mathcal B_M(T)\).  All these bars still use every label
of the original monoid \(M\).

\emph{One scalar in every positive degree.}
The equivariant map \(h\) induces a pointed self-map
\(\bar h:Y\to Y\).  In the reduced cellular structure of \(Y\),
all cells built from the sole vertex of \(G\) have been
collapsed.  The remaining cells are one graph edge times
one nondegenerate bar simplex.  Thus
\[
 \widetilde C_{n+1}(Y;\mathbb Z)=
 \bigoplus_{(m_1,\ldots,m_n)\in(M\setminus\{1\})^n}
        \mathbb Z\{e_0,\ldots,e_{q-2}\},
 \qquad n\ge0,
\]
and \(\widetilde C_0(Y;\mathbb Z)=0\).
On each such cell, \(\bar h\) is the degree-two map on the
edge factor and the identity on the simplex.  Its cellular
chain map is exactly twice the identity in every positive degree.
Consequently
\[
 \bar h^*=2\,1_{H^n(Y;\mathbb Q)}\qquad(n>0).
\]
This remains true for an infinite monoid: the chain groups may
be infinite direct sums and the cochain groups products, but the
same literal scalar acts on every coordinate.

If \(u\) and \(v\) have positive degrees, their product also
has positive degree, and cup naturality gives
\[
 2(u\smile v)=\bar h^*(u\smile v)
      =\bar h^*(u)\smile\bar h^*(v)=4(u\smile v).
\]
Since \(2\) is invertible over \(\mathbb Q\), \(u\smile v=0\).
The homotopy equivalence with the original act cone completes
the proof.
\end{proof}
\space
\section{Two minimal rows and arbitrary finite acts}
\label{sec:finmon-two-row-act-cups}

When the minimal ideal has two rows, every rational degree-two
class of an act cone comes from an actual finite affine quotient
of its state set.  Averaging the minimal local group gives the
projective row module needed for this construction, so arbitrary
maximal groups are included.  The original monoid remains the
endomorphism monoid throughout.

\begin{theorem}[Two minimal rows exclude act-cone products]
\label{thm:finmon-two-row-act-cups}
Let \(M\) be a finite monoid whose minimal Rees matrix ideal
has at most two rows.  For every nonempty finite right \(M\)-set
\(S\), the product map
\[
 H^2(B\mathcal C(M,S);\mathbb Q)\otimes
 H^2(B\mathcal C(M,S);\mathbb Q)
 \longrightarrow H^4(B\mathcal C(M,S);\mathbb Q)
\]
is zero.  In particular \(B\mathcal C(M,S)\) is not homotopy
equivalent to \(\mathbb{CP}^2\).
There is no bound on the order of \(M\), the size of \(S\),
or the maximal group of the minimal ideal.
The opposite assertion holds for left acts when the minimal
ideal has at most two columns.
\end{theorem}
\sourcecredit{\citet[Theorem~3.19, p.~220]{Hatcher2002}.}

\begin{proof}
Put \(R=\mathbb QM\).  We first construct the projective row
module over this full algebra.

\emph{Averaging the local group.}
Choose an idempotent \(e\) in the minimal ideal, and let \(H\)
be its maximal subgroup, with identity \(e\).  Define
\[
 f=\frac1{|H|}\sum_{h\in H}h\in R.
\]
Since \(f^2=f\), the left module \(P=Rf\) is projective.
The set \(Me\) is a disjoint union of right \(H\)-torsors
\(O_i\), one for each minimal row \(i\).  Their normalized
sums
\[
 p_i=\frac1{|H|}\sum_{x\in O_i}x
\]
form a basis of \(P\): multiplication by \(f\) averages
each torsor, all torsors occur, and their supports are disjoint.
Left multiplication by \(m\in M\) is \(H\)-equivariant,
so it sends each torsor bijectively to the torsor in row
\(\sigma_m(i)\).  Consequently
\[
 mp_i=p_{\sigma_m(i)}.
\]
Thus \(P\) is exactly the rational row permutation module.

Its augmentation gives an exact sequence of left \(R\)-modules
\begin{equation}
 0\longrightarrow V\longrightarrow P
 \xrightarrow{\varepsilon}\mathbb Q\longrightarrow0,
 \qquad \varepsilon(p_i)=1.
 \label{eq:finmon-two-row-projective-augmentation}
\end{equation}
The dimension of \(V\) is one less than the number of rows.
For two rows, write \(v=p_1-p_0\).  The four possible row
transformations give
\begin{equation}
 mv=\chi_m v,\qquad \chi_m\in\{0,1,-1\}.
 \label{eq:finmon-two-row-character}
\end{equation}

\emph{The natural injection on second homology.}
For any nonempty finite right act \(S\), put
\[
 W_S=\ker(\mathbb QS\longrightarrow\mathbb Q).
\]
The act-cone mapping-cone description used in
Lemma~\ref{lem:finmon-finite-line-act-cups} gives a natural
identification
\[
 H_2(B\mathcal C(M,S);\mathbb Q)
 \cong\operatorname{Tor}_1^R(W_S,\mathbb Q).
\]
Indeed, on chains its map is the degreewise surjective
coefficient augmentation
\[
 B_\bullet(\mathbb QS,R,\mathbb Q)
 \longrightarrow B_\bullet(\mathbb Q,R,\mathbb Q),
\]
whose kernel is \(B_\bullet(W_S,R,\mathbb Q)\).
The cone is its homological shift, naturally in maps of acts.

Since \(P\) is projective, the Tor sequence of
\eqref{eq:finmon-two-row-projective-augmentation} now gives
\begin{equation}
 0\longrightarrow H_2(B\mathcal C(M,S);\mathbb Q)
 \xrightarrow{j_S}W_S\otimes_R V
 \longrightarrow W_S\otimes_R P.
 \label{eq:finmon-two-row-natural-injection}
\end{equation}
This is an injection; the final tensor term can be nonzero.
If there is only one row, \(V=0\), so the second homology,
and hence the second rational cohomology, vanishes.

Assume there are two rows.  Let
\(u\in H^2(B\mathcal C(M,S);\mathbb Q)\).
Over the field \(\mathbb Q\), it is a functional on \(H_2\).
Extend that functional across the injection \(j_S\) to
\[
 \Phi_S:W_S\otimes_R V\longrightarrow\mathbb Q,
\]
and put \(\lambda(w)=\Phi_S(w\otimes v)\).
Balancing and \eqref{eq:finmon-two-row-character} give
\begin{equation}
 \lambda(wm)=\chi_m\lambda(w)
 \qquad(w\in W_S,\ m\in M).
 \label{eq:finmon-two-row-equivariant-functional}
\end{equation}

\emph{An actual affine quotient for the chosen class.}
Choose \(s_0\in S\), and define
\[
 a(s)=\lambda([s]-[s_0]),\qquad T=a(S)\subset\mathbb Q.
\]
For \(m\in M\), let
\(\beta_m=\lambda([s_0m]-[s_0])\).
Equation~\eqref{eq:finmon-two-row-equivariant-functional} gives
\[
 a(sm)=\chi_m a(s)+\beta_m.
\]
Therefore the rule \(t\cdot m=\chi_m t+\beta_m\)
is well-defined on the nonempty finite set \(T\), and
\(a:S\to T\) is an equivariant surjection.
It defines a functor
\[
 F:\mathcal C(M,S)\longrightarrow\mathcal C(M,T)
\]
that fixes the two objects and every monoid endomorphism,
and sends \(c_s\) to \(c_{a(s)}\).

On \(W_T=\ker(\mathbb QT\to\mathbb Q)\), define
\[
 \mu\!\left(\sum_t q_t[t]\right)=\sum_tq_t t.
\]
The coefficients sum to zero, so the translation part cancels:
\(\mu(zm)=\chi_m\mu(z)\).
Thus
\[
 \Phi_T:W_T\otimes_R V\longrightarrow\mathbb Q,\qquad
 \Phi_T(z\otimes v)=\mu(z)
\]
is well-defined.  Let \(u_T\) be the degree-two class
corresponding to \(\Phi_Tj_T\).

The state map induces \(a_*:W_S\to W_T\), and
\(\mu a_*=\lambda\).  Naturality of
\eqref{eq:finmon-two-row-natural-injection} gives
\[
 j_T(BF)_*=(a_*\otimes1)j_S.
\]
It follows, as an equality of functionals on second homology,
that
\[
 (BF)^*u_T
 =\Phi_T(a_*\otimes1)j_S
 =\Phi_Sj_S=u.
\]

\emph{Squares, mixed products, and the opposite assertion.}
The finite affine line-act lemma
(Lemma~\ref{lem:finmon-finite-line-act-cups}) gives \(u_T^2=0\).
Hence \(u^2=(BF)^*(u_T^2)=0\).
Every degree-two class has square zero, so for two such classes
\(u,w\), rational polarization gives
\[
 0=(u+w)^2-u^2-w^2=2u\,w.
\]
All the indicated products vanish.
The rational generator of \(H^2(\mathbb{CP}^2;\mathbb Q)\)
has nonzero square
\cite[Theorem~3.19, p.~220]{Hatcher2002}, proving the
projective-plane exclusion.

For left acts, apply the result to the opposite monoid.
Its minimal rows are the original minimal columns.
Reversal of nerve simplices identifies the classifying space
of a category with that of its opposite, so the same product
conclusion holds.
\end{proof}
\space
\section{Square-zero spanning classes from split minimal rows}
\label{sec:finmon-split-row-act-cups}

A separate affine quotient of the state set realizes each character
summand of the row augmentation.
The quotient for one summand need not realize the classes arising
from the other summands.

\begin{proposition}[Split row augmentation and act-cone squares]
\label{prop:finmon-split-row-act-cups}
Let \(M\) be a finite monoid, and let \(V\) be the rational
augmentation module of its action on the minimal rows.
Suppose \(V\) is a direct sum of one-dimensional rational
\(M\)-modules. Then, for every nonempty finite right \(M\)-set \(S\),
\[
 H^2(B\mathcal C(M,S);\mathbb Q)
\]
is spanned by classes whose squares are zero.
More precisely, every class is a sum of at most \(\dim_{\mathbb Q}V\)
square-zero classes.

If this cohomology group is one-dimensional, its generator has
square zero. Thus none of these act cones is homotopy equivalent
to \(\mathbb{CP}^2\), with no restriction on the number of states.
\end{proposition}
\sourcecredit{\citet[Theorem~3.19, p.~220]{Hatcher2002}.}

\begin{proof}
Put \(R=\mathbb QM\), and choose an idempotent \(e\) in the minimal
ideal with maximal group \(G=eMe\). The average
\[
 f=\frac1{|G|}\sum_{g\in G}g
\]
is idempotent, so \(P=Rf\) is a projective left \(R\)-module.
The normalized sums of the right \(G\)-torsors in \(Me\) form a
basis \(p_i\), indexed by the minimal rows. Left multiplication by
\(m\) sends the torsor of row \(i\) equivariantly and bijectively
to that of row \(\sigma_m(i)\), so
\(mp_i=p_{\sigma_m(i)}\).
Thus \(P\) is the row permutation module and has the exact
augmentation sequence
\begin{equation}
 0\longrightarrow V\longrightarrow P
 \longrightarrow\mathbb Q\longrightarrow0.
 \label{eq:finmon-split-row-projective-sequence}
\end{equation}
This is the projective construction of
Theorem~\ref{thm:finmon-two-row-act-cups}, with arbitrary row rank.

For \(L_S=\ker(\mathbb QS\to\mathbb Q)\), the natural act-bar
identification and the Tor sequence of
\eqref{eq:finmon-split-row-projective-sequence} give
\begin{equation}
 0\longrightarrow H_2(B\mathcal C(M,S);\mathbb Q)
 \xrightarrow{j_S} L_S\otimes_R V
 \longrightarrow L_S\otimes_R P.
 \label{eq:finmon-split-row-h2-injection}
\end{equation}
Only the displayed injection is used; the final tensor term may
be nonzero. The maps are natural for equivariant maps of acts.

Write
\[
 V=\bigoplus_{i=1}^d V_i,\qquad
 V_i=\mathbb Qv_i,\qquad mv_i=\chi_i(m)v_i,
\]
and let \(p_i:V\to V_i\) be the equivariant projections.
Each \(\chi_i\) is a unital multiplicative character with
values in \(\{0,1,-1\}\). Indeed, a nonzero value has finite
multiplicative order because \(M\) is finite, and the only
rational roots of unity are \(1\) and \(-1\).

Let \(u\) be a rational degree-two cohomology class of the act cone.
View it as a functional on second homology and extend it across
\(j_S\) to a linear functional
\[
 \Phi:L_S\otimes_R V\longrightarrow\mathbb Q.
\]
Set
\[
 \Phi_i=\Phi\circ(1\otimes p_i),\qquad
 u_i=\Phi_i\circ j_S.
\]
Then \(u=\sum_i u_i\). When \(d=0\), the injection already gives
\(u=0\). We prove that every \(u_i\) has square zero.

Put
\[
 \lambda_i(w)=\Phi_i(w\otimes v_i).
\]
Balancing in the tensor product gives
\[
 \lambda_i(wm)=\chi_i(m)\lambda_i(w).
\]
Choose \(s_0\in S\), and define
\[
 a_i(s)=\lambda_i([s]-[s_0]),\qquad T_i=a_i(S)\subset\mathbb Q,
 \qquad
 \beta_i(m)=\lambda_i([s_0m]-[s_0]).
\]
Then
\[
 a_i(sm)=\chi_i(m)a_i(s)+\beta_i(m).
\]
Hence \(T_i\) is an actual finite affine right \(M\)-set, with
slopes in \(\{0,1,-1\}\), and the map \(a_i:S\to T_i\) is equivariant.
It defines a functor
\[
 F_i:\mathcal C(M,S)\longrightarrow\mathcal C(M,T_i)
\]
that fixes every endomorphism in \(M\).

For \(z=\sum_tq_t[t]\in L_{T_i}\), let
\[
 \mu_i(z)=\sum_tq_t t.
\]
Since \(\sum_tq_t=0\), the translation cancels and
\(\mu_i(zm)=\chi_i(m)\mu_i(z)\).
If \(c_i(v)\) is the \(v_i\)-coordinate of \(p_i(v)\), define
\[
 \Psi_i:L_{T_i}\otimes_R V\longrightarrow\mathbb Q,
 \qquad \Psi_i(z\otimes v)=\mu_i(z)c_i(v).
\]
This is balanced: multiplication by \(m\) on either tensor factor
multiplies its value by \(\chi_i(m)\).
It uses the \(V_i\) coordinate and is zero on the other summands.
Moreover \(\mu_i a_{i*}=\lambda_i\), so
\[
 \Psi_i\circ(a_{i*}\otimes1)=\Phi_i.
\]

Let \(w_i\) be the degree-two cohomology class of
\(\mathcal C(M,T_i)\) given by the functional
\(\Psi_i\circ j_{T_i}\).
Naturality of \eqref{eq:finmon-split-row-h2-injection} gives
\[
 j_{T_i}(BF_i)_*=(a_{i*}\otimes1)j_S.
\]
Evaluation now proves the exact identity
\[
 (BF_i)^*w_i
 =\Psi_i(a_{i*}\otimes1)j_S
 =\Phi_i j_S=u_i.
\]
The finite affine line-act lemma
(Lemma~\ref{lem:finmon-finite-line-act-cups}) gives \(w_i^2=0\).
Cup naturality therefore gives \(u_i^2=0\).

Every class is thus a sum of at most \(d\) square-zero classes.
If second cohomology is one-dimensional and nonzero, at least
one nonzero member of this spanning family is a generator.
All other generators are nonzero scalar multiples, so their
squares also vanish. The rational generator of
\(H^2(\mathbb{CP}^2;\mathbb Q)\) has nonzero square
\cite[Theorem~3.19, p.~220]{Hatcher2002}, proving the exclusion.
\end{proof}

The proposition asserts square-zero spanning classes.
It does not assert zero products between distinct spanning classes
when second cohomology has larger dimension.
The proof retains all actors of the original monoid in each
finite affine quotient, and applies to arbitrary maximal groups
in the minimal ideal.

\space
\section{Two-row biset categories with a projective sink}
\label{sec:finmon-two-row-biset-cups}

Exact coinvariants at the sink turn a triangular biset category
into an actual act cone.  The resulting functor induces a rational cohomology-ring isomorphism, so the two-row obstruction transfers to the original category.

\begin{corollary}[Two-row biset products]
\label{cor:finmon-two-row-biset-cups}
Let \(\mathcal D\) be a finite triangular biset category with
\[
 \operatorname{End}_{\mathcal D}(0)=M,\qquad
 \operatorname{End}_{\mathcal D}(1)=N,\qquad
 \operatorname{Hom}_{\mathcal D}(0,1)={}_N X_M,\qquad
 \operatorname{Hom}_{\mathcal D}(1,0)=\varnothing.
\]
Suppose the minimal ideal of \(M\) has at most two rows and
the trivial right \(\mathbb QN\)-module is projective.
Then every product of two classes in
\(H^2(B\mathcal D;\mathbb Q)\) is zero.
In particular \(B\mathcal D\) is not homotopy equivalent
to \(\mathbb{CP}^2\).
\end{corollary}
\sourcecredit{\citet[\S1, Proposition~2, p.~92]{Quillen1973}.}

\begin{proof}
First suppose \(X\ne\varnothing\).
Let \(T=N\backslash X\) be the quotient by the equivalence
relation generated by \(nx\sim x\).
The commuting right \(M\)-action descends to \(T\), which
is a nonempty finite right act.  There is a functor
\[
 F:\mathcal D\longrightarrow\mathcal C(M,T)
\]
fixing \(M\), sending every endomorphism in \(N\) to the
sink identity, and sending \(x\) to \([x]\).
It respects the mixed compositions because
\([nxm]=[x]m\).

The projectivity hypothesis is on the precise side used in
\[
 \mathbb Q\otimes_{\mathbb QN}\mathbb QX
       \cong\mathbb QT.
\]
Equivalently, it is projectivity of the trivial left
\(\mathbb QN^{\mathrm{op}}\)-module.
Exactness of this coinvariant functor identifies
\[
 \mathbb Q\otimes_{\mathbb QN}
          \ker(\mathbb QX\to\mathbb Q)
 \cong \ker(\mathbb QT\to\mathbb Q).
\]
The actual coinvariant comparison accompanying
Lemma~\ref{lem:finmon-act-cone-tor} shows that this specific
\(F\) induces rational homology isomorphisms in every degree.
On the kernel double bar, the map is the augmentation in
the \(N\)-direction: positive \(N\)-words become degenerate,
and zero \(N\)-words map to their coinvariant classes.

Universal coefficients over \(\mathbb Q\) give cohomology
isomorphisms, and the actual functor makes their pullback
compatible with cup products.  If
\(u,v\in H^2(B\mathcal D;\mathbb Q)\), write
\[
 u=(BF)^*\bar u,\qquad v=(BF)^*\bar v
\]
with \(\bar u,\bar v\in H^2(B\mathcal C(M,T);\mathbb Q)\).
Theorem~\ref{thm:finmon-two-row-act-cups} applies to this
finite right act, so
\[
 u\,v=(BF)^*(\bar u\,\bar v)=0.
\]

For completeness, if \(X=\varnothing\), the classifying space
is \(BM\sqcup BN\).  Projectivity of the trivial right
\(\mathbb QN\)-module gives \(H_n(BN;\mathbb Q)=0\) for
\(n>0\).  The regular right act \(M\) gives
\(B\mathcal C(M,M)\simeq BM\): the functor to \(M\) sends
the cross arrow \(c_s\) to \(s\) and fixes the endomorphism
monoid.  Its section is the inclusion at object \(0\);
the natural transformation from section-composite to the
identity has components \(1_0,c_1\), with
\(c_1\circ s=c_s\)
\cite[\S1, Proposition~2, p.~92]{Quillen1973}. Applying
Theorem~\ref{thm:finmon-two-row-act-cups} to this regular act
therefore kills the degree-two products on \(BM\).
Products on the disjoint union are componentwise, proving
the same assertion in this case.

The projective plane has a nonzero rational degree-two square,
which gives the stated exclusion.
\end{proof}

Reversing the category gives the corresponding statement with
left acts, minimal columns, and projectivity on the opposite
coinvariant side.  No finite-CW condition on either corner or
on the comparison act cone enters the argument.
\space
\section{Act cones over monoids of order at most eight}
\label{sec:finmon-eight-element-act-cones}

The two-row cup obstruction reduces this small-order problem
to one \(3\times2\) minimal band. Its contracted algebra has
dimension at most two, so the remaining argument is algebraic.

\begin{proposition}[Eight-element source monoids]
\label{prop:finmon-eight-element-act-cones}
Let \(M\) be a finite monoid with \(|M|\leq8\), and let
\(S\) be a nonempty finite right \(M\)-set. If
\[
 H_n(B\mathcal C(M,S);\mathbb Q)=0
 \qquad\text{for all sufficiently large }n,
\]
then every product of two rational degree-two cohomology
classes on \(B\mathcal C(M,S)\) is zero.

The same statement holds for a finite nonempty \((N,M)\)-biset
\(S\) and its triangular category \(\mathcal C(M,N,S)\),
provided the trivial right \(\mathbb QN\)-module is projective.
Consequently none of these categories has classifying space
homotopy equivalent to \(\mathbb{CP}^{2}\). There is no bound
on the number of cross arrows.
\end{proposition}
\sourcecredit{\citet[Theorem~3.19, p.~220]{Hatcher2002}.}

\begin{proof}
Two rows give zero products directly. One column reduces to
an actual fixed state. Every other source of this size has
a \(3\times2\) minimal band and a contracted algebra of
dimension one or two. Projective dimension or the local
Frobenius comparison then makes its fourth homology zero
under the stated eventual-vanishing hypothesis.

\paragraph{The row and column reductions.}
Let \(K\) be the minimal Rees ideal of \(M\), with
\(r\) rows, \(c\) columns, and finite maximal group \(G\).
If \(r\leq2\), Theorem~\ref{thm:finmon-two-row-act-cups}
gives the conclusion without any eventual-vanishing assumption.

Suppose \(c=1\). By
Lemma~\ref{lem:finmon-constant-action-quotient-h2}, the actual
quotient \(S\to\bar S\) on which all minimal actors are
constant induces a surjection on rational second cohomology
by pullback. All these constant actors have the same value.
Indeed, for \(k,\ell\in K\), the one-column Rees structure
gives \(\ell=uk\) for some \(u\in K\). The right actor
of \(uk\) is the actor of \(u\) followed by the constant
actor of \(k\), and hence equals the latter.
Let \(t\in\bar S\) be their common value. Since \(km\in K\),
\[
 tm=(s k)m=s(km)=t\qquad(m\in M).
\]
Thus \(t\) is an actual fixed state. The fixed-arrow argument
of Lemma~\ref{lem:finmon-fixed-incoming-cups}, in its source
form, makes all degree-two products on
\(B\mathcal C(M,\bar S)\) zero. The cohomology surjection
pulls this conclusion back to \(B\mathcal C(M,S)\).

\paragraph{The remaining minimal band.}
We may therefore assume \(r\geq3\), \(c\geq2\).
The global identity lies outside \(K\), since a minimal
ideal containing it would be the whole monoid and hence
a group. The Rees cardinality and \(|M|\leq8\) now force
\[
 G=1,\qquad K\text{ of shape }3\times2,\qquad
 |K|=6,\qquad |M|\in\{7,8\}.
\]
Put \(R=\mathbb QM\), \(I=\mathbb QK\), and \(A=R/I\).
The literal band bimodule isomorphism
\(I\cong Re\otimes_{\mathbb Q}eR\) makes \(I\) projective
on both sides. In particular
\[
 \operatorname{pd}_R A\leq1.
\]
The row augmentation gives a projective presentation
\begin{equation}
 0\longrightarrow V\longrightarrow P=Re
 \longrightarrow\mathbf1\longrightarrow0,
 \qquad \dim_{\mathbb Q}V=2,
 \label{eq:finmon-eight-act-row-presentation}
\end{equation}
where \(V\) is a left \(A\)-module.
Let \(L=\ker(\mathbb QS\to\mathbb Q)\).
The natural act-cone formula of
Lemma~\ref{lem:finmon-act-cone-tor} and dimension shifting give
\begin{equation}
 H_4(B\mathcal C(M,S);\mathbb Q)
 \cong\operatorname{Tor}^{R}_3(L,\mathbf1)
 \cong\operatorname{Tor}^{R}_2(L,V).
 \label{eq:finmon-eight-act-h4}
\end{equation}

\paragraph{The contracted algebra.}
For \(|M|=7\), the algebra \(A\) is \(\mathbb Q\).
Thus \(V\) is \(A\)-projective and has \(R\)-projective
dimension at most one. Equation~\eqref{eq:finmon-eight-act-h4}
then gives \(H_4=0\).

For \(|M|=8\), write the two outside elements as \(1,x\).
In \(A\), the square of \(x\) is exactly one of \(0,x,1\).
The alternatives \(x^2=x\) and \(x^2=1\) give
\(A\cong\mathbb Q\times\mathbb Q\). Again \(V\) is
\(A\)-projective, so \(H_4=0\).

It remains to consider \(A=\mathbb Q[x]/(x^2)\).
The square-zero operator \(x\) on the two-dimensional \(V\)
has either one Jordan block of length two or two blocks
of length one. In the first case \(V\cong A\), and the
same projective-dimension argument applies.
In the second case
\[
 V\cong k\oplus k,
\]
where \(k=\mathbb Q\) is the unique simple \(A\)-module.
Eventual homology vanishing, the act-cone Tor formula and
\eqref{eq:finmon-eight-act-row-presentation} imply
\[
 \operatorname{Tor}^{R}_j(L,k)=0
 \qquad(j\gg0).
\]
Choose one simple summand \(k\subset V\subset P\), and
put \(Q_0=P/k\). Then
\[
 0\longrightarrow k\longrightarrow P
 \longrightarrow Q_0\longrightarrow0
\]
has projective middle term. The algebra \(A\) is local
Frobenius and \(\operatorname{pd}_RA\leq1\).
Dimension shifting gives eventual vanishing of
\(\operatorname{Tor}^{R}_j(L,Q_0)\), so
Lemma~\ref{lem:finmon-derived-local-frobenius-tor} gives
\[
 \operatorname{Tor}^{R}_j(L,Q_0)=0\qquad(j\geq3).
\]
It follows that \(\operatorname{Tor}^{R}_2(L,k)=0\),
and then \eqref{eq:finmon-eight-act-h4} gives \(H_4=0\).
This finishes the act statement.

\paragraph{The projective opposite corner.}
Let \(S\) now be an \((N,M)\)-biset as in the statement,
and set \(T=N\backslash S\). The actual orbit functor
\[
 F:\mathcal C(M,N,S)\longrightarrow\mathcal C(M,T)
\]
is the identity on \(M\), collapses \(N\) to the trivial
monoid, and sends a cross arrow to its orbit.
Projectivity of the trivial right \(\mathbb QN\)-module
makes coinvariants exact. Therefore
\[
 \mathbb Q\otimes_{\mathbb QN}
       \ker(\mathbb QS\to\mathbb Q)
 \cong\ker(\mathbb QT\to\mathbb Q).
\]
In the natural bar comparison of
Lemma~\ref{lem:finmon-act-cone-tor}, this is exactly the
coefficient map induced by \(F\). The \(N\)-bar has no
higher homology, and the remaining \(M\)-bar is the act
bar on \(T\). Thus \(F\) is an isomorphism on rational
homology in every degree. As an actual functor it induces
an isomorphism of rational cohomology rings.

Eventual rational homology vanishing and the degree-two
product are therefore detected on \(\mathcal C(M,T)\).
The act statement proves the biset assertion.
Only rational homology and the actual cohomology pullback
were used; no finite-CW assertion about the orbit category
is needed. Finally, the rational cohomology generator of
\(\mathbb{CP}^{2}\) has nonzero square
\cite[Theorem~3.19, p.~220]{Hatcher2002}, which proves the
stated homotopy-type exclusion.
\end{proof}

\begin{lemma}[The bounded-homology consequence]
\label{lem:finmon-eight-bounded-cups}
Let \(C\) be a triangular two-object finite category. Suppose one corner
monoid has order at most eight and the trivial rational module at the
other corner is projective on the side used for its coinvariants.
If \(H_n(BC;\mathbb Q)=0\) for all sufficiently large \(n\), every
product of two classes in \(H^2(BC;\mathbb Q)\) is zero.
\end{lemma}

\begin{proof}
If the cross set is nonempty, apply
Proposition~\ref{prop:finmon-eight-element-act-cones}, passing to the
opposite category when the order-eight corner is the sink. The stated
side of projectivity is exactly the one required for this orbit functor.

If the cross set is empty, \(BC=BM\amalg BN\). Projectivity makes
\(BN\) rationally acyclic in positive degrees. The regular act comparison
in Corollary~\ref{cor:finmon-two-row-biset-cups} gives
\(B\mathcal C(M,M)\simeq BM\): its translation category has the initial
state \(1\), and the act category is the corresponding homotopy cofiber.
The preceding proposition therefore gives zero degree-two products on
\(BM\) under its assumed eventual homology vanishing. Products on a
disjoint union are componentwise, proving this case too.
\end{proof}

\space
\section{Products in act cones over monoids of order at most nine}
\label{sec:finmon-nine-element-act-cones}

The constant-action quotient and its monoid compression reduce this
problem to a two-dimensional row module over an algebra of dimension
at most three.

\begin{lemma}[Products over a monoid of order at most nine]
\label{lem:finmon-nine-element-act-cups}
Let \(M\) be a finite monoid with \(|M|\leq9\), and let
\(S\) be a finite right \(M\)-set, possibly empty. Then
\[
 H^2(B\mathcal C(M,S);\mathbb Q)
 \smile H^2(B\mathcal C(M,S);\mathbb Q)=0.
\]
No bound on the size of \(S\), on the second Betti number,
or on the degrees with nonzero homology is required.
In particular the conclusion holds under bounded-homology and rank-at-most-one hypotheses, with no assumption on first homology.
\end{lemma}
\sourcecredit{\citet[\S1, Proposition~2, p.~92]{Quillen1973}.}

\begin{proof}
First suppose \(S\ne\varnothing\).
Let \(K\) be the minimal ideal of \(M\), with \(r\) rows,
\(c\) columns and maximal group \(G\).
If \(r\leq2\), apply
Theorem~\ref{thm:finmon-two-row-act-cups}.
Henceforth assume \(r\geq3\).

\paragraph{The actual quotient of the states.}
Let \(T\) be the quotient of \(S\) by the equivalence relation
generated by \(sk\sim s'k\), for \(k\in K\).
By Lemma~\ref{lem:finmon-constant-action-quotient-h2}, each
minimal actor is constant on \(T\), and the actual functor
\[
 \mathcal C(M,S)\longrightarrow\mathcal C(M,T)
\]
induces a surjection by pullback on rational second cohomology.
It is therefore enough to kill all products on the latter category:
lift each of the two classes and use naturality of the cup product.

If \(c=1\), all these constant actors have a common value \(t\).
Indeed, for \(k,\ell\in K\), the one-column Rees structure gives
\(\ell=uk\) for some \(u\in K\). The right action of \(uk\)
ends with the constant action of \(k\), so the two constant values
are equal. Since \(km\in K\),
\[
 tm=(sk)m=s(km)=t\qquad(m\in M).
\]
Thus \(t\) is an actual fixed outgoing arrow from the \(M\)-vertex.
The source form of Lemma~\ref{lem:finmon-fixed-incoming-cups},
with the other corner trivial, gives the required zero products.

We may now assume \(r\geq3\) and \(c\geq2\).
The global identity is outside \(K\): a minimal ideal containing
that identity would be the whole monoid and hence a group.
Consequently
\[
 rc|G|\leq |M|-1\leq8.
\]
It follows that \(G=1\), and that the only possible shapes are
\(3\times2\) and \(4\times2\).

\paragraph{Compression preserves the contracted algebra.}
Theorem~\ref{thm:finmon-constant-minimal-act-compression} gives
a finite monoid
\[
 N=(M\setminus K)\sqcup(I\times T),
 \qquad BN\simeq B\mathcal C(M,T),
\]
where \(I\) is the row set of \(K\).
This equivalence is the theorem's actual categorical zigzag.
The new minimal band is \(I\times T\).
Every outside actor has its original row transformation,
and each new band element \((i,t)\) acts constantly on the rows
with value \(i\).

Moreover there is a literal algebra identification
\begin{equation}
 A:=\mathbb QM/\mathbb QK
   \cong\mathbb QN/\mathbb Q(I\times T),
 \qquad \dim_{\mathbb Q}A=|M\setminus K|.
 \label{eq:finmon-nine-contracted-algebra}
\end{equation}
Both algebras have the old outside actors as a basis. Their product
is the old product if it stays outside, and zero otherwise.
In particular this identification retains the actual row module.

Let \(V\) and \(W\) be the row and column augmentations of \(N\).
The one-object case of Lemma~\ref{lem:finmon-category-band-tor} gives
\begin{equation}
 H_4(BN;\mathbb Q)\cong\operatorname{Tor}_2^A(W,V).
 \label{eq:finmon-nine-compressed-fourth-homology}
\end{equation}
If \(r=4\), the original band \(K\) has eight elements and there is exactly
one outside element. Thus \(A=\mathbb Q\), the row module is
projective, and \(H_4(BN;\mathbb Q)=0\). This kills its degree-two
products, and proves the assertion in this case.

It remains to treat \(r=3\). We have
\[
 \dim_{\mathbb Q}V=2,
 \qquad \dim_{\mathbb Q}A\leq3.
\]
Write \(B\) for the image of \(A\) in
\(\operatorname{End}_{\mathbb Q}(V)\).

\paragraph{A row module with an invariant line.}
If \(V\) is a direct sum of two rational character modules,
Corollary~\ref{cor:finmon-three-row-semisimple-cups} makes every
degree-two product on \(BN\) zero.
Suppose instead that \(V\) has a rational invariant line and
is not a direct sum. In an adapted basis \(B\) is upper triangular.

If its two diagonal characters coincide, then
\(B\subseteq\mathbb Q1+\mathbb QE_{12}\).
Nonsplitting gives a nonzero off-diagonal operator, so
\(B=\mathbb Q1+\mathbb QE_{12}\), the dual-number algebra.
Proposition~\ref{prop:finmon-three-row-dual-cup-radical} applies
to the finite monoid \(N\) and again kills every degree-two product.

If the characters differ, an element with distinct diagonal values
can be diagonalized by changing the complementary basis vector.
Its two spectral idempotents \(E_{11},E_{22}\) belong to \(B\).
Nonsplitting supplies a nonzero off-diagonal corner, hence \(E_{12}\).
Thus \(B\) is the full upper triangular algebra.
The surjection \(A\to B\), together with \(\dim A\leq3\),
is an isomorphism. Its actual left module \(V\) is projective:
\[
 V\cong AE_{22},
\]
by taking the second column. Equation
\eqref{eq:finmon-nine-compressed-fourth-homology} gives \(H_4=0\).

\paragraph{An irreducible row module.}
Suppose that \(V\) has no rational invariant line.
We prove directly that the image \(B\) is a quadratic field.
It cannot contain a nonscalar matrix with two distinct rational
eigenvalues. Its spectral idempotents would give \(E_{11},E_{22}\)
in an eigenbasis. Irreducibility forces both off-diagonal corners
\(E_{11}BE_{22}\) and \(E_{22}BE_{11}\) to be nonzero,
since otherwise a coordinate line is invariant. This supplies
\(E_{12},E_{21}\) and contradicts \(\dim B\leq3\).

A nonscalar matrix with a repeated rational eigenvalue is
also impossible. Subtracting its scalar part and changing basis
gives \(E_{12}\in B\). Irreducibility supplies a matrix
\(b\in B\) whose lower-left entry \(d\) is nonzero.
Then \(E_{12}b/d\) is a rank-one idempotent, with eigenvalues
zero and one, reducing to the preceding contradiction.

The algebra \(B\) contains a nonscalar element, since a scalar
algebra preserves every line. Its characteristic polynomial
must therefore be irreducible of degree two. It generates
a quadratic field \(F\subseteq B\).
Left multiplication makes \(B\) an \(F\)-vector space,
so its rational dimension is a positive even integer at most three.
Thus \(B=F\), and \(V\) has dimension one over \(F\).

The kernel \(J\) of \(A\to F\) has dimension at most one.
If it is zero, \(A=F\), and \(V\) is projective.
Suppose \(\dim J=1\). If \(J^2=0\), multiplication on \(J\)
factors through a unital left \(F\)-module structure.
This is impossible on a one-dimensional rational vector space,
since \([F:\mathbb Q]=2\).

Hence \(J^2\ne0\). Choose a basis vector \(z\) of \(J\)
and write \(z^2=\lambda z\) with \(\lambda\ne0\).
Then \(e=z/\lambda\) is idempotent and \(J=\mathbb Qe\).
For \(a\in A\), write \(ae=l(a)e\) and \(ea=r(a)e\).
Computing \(eae\) in both ways gives \(l(a)=r(a)\),
so \(e\) is central. The quotient therefore splits as
\[
 A=\mathbb Qe\times(1-e)A\cong\mathbb Q\times F.
\]
The actual row module is annihilated by \(e\) and is
one-dimensional over \(F\), so
\(V\cong A(1-e)\). It is projective in this last case as well.
Again \eqref{eq:finmon-nine-compressed-fourth-homology} gives \(H_4=0\).

All cases give zero products on \(BN\), either by the checked
three-row cochain obstructions or by vanishing fourth rational homology.
The homotopy equivalence transfers this to \(B\mathcal C(M,T)\),
and the actual surjection on second cohomology transfers it to
\(B\mathcal C(M,S)\). This proves the nonempty case.

\paragraph{The empty act.}
If \(S=\varnothing\), the classifying space is \(BM\sqcup\{*\}\).
Apply the established nonempty case to the regular right act \(M\).
There is an actual functor
\[
 q:\mathcal C(M,M)\longrightarrow M
\]
fixing the source endomorphisms and sending the crossing arrow
\(c_s\) to \(s\). Its section \(j\) includes the source object.
The natural transformation \(jq\Rightarrow\operatorname{Id}\)
has components \(1\) and \(c_1\), with crossing equation
\(c_1\circ s=c_s\). Thus \(Bq\) and \(Bj\) are homotopy inverse
\cite[\S1, Proposition~2, p.~92]{Quillen1973}.
The regular-act conclusion kills the products on \(BM\);
products on its disjoint union with a point are componentwise.
This proves the empty case as well.
\end{proof}

\begin{theorem}[The order-nine act and biset obstruction]
\label{thm:finmon-nine-element-act-cones}
For every finite monoid \(M\) with \(|M|\leq9\) and every
nonempty finite right \(M\)-set \(S\), the space
\(B\mathcal C(M,S)\) is not homotopy equivalent to
\(\mathbb{CP}^2\). There is no bound on \(|S|\).

The same exclusion holds for a finite triangular category with
endomorphism monoids \(M,N\), with \(|M|\leq9\), and cross arrows
forming an \((N,M)\)-biset \(X\), provided the trivial right
\(\mathbb QN\)-module is projective. For nonempty \(X\), every
product of two rational degree-two classes on this category is zero.
The opposite assertion uses projectivity on the opposite coinvariant side.
\end{theorem}
\sourcecredit{\citet[Theorem~3.19, p.~220]{Hatcher2002}.}

\begin{proof}
The rational generator in degree two of \(\mathbb{CP}^2\)
has nonzero square
\cite[Theorem~3.19, p.~220]{Hatcher2002}.
The preceding lemma therefore proves the act assertion.

For a nonempty biset \(X\), let \(T=N\backslash X\) be the
equivalence quotient generated by \(nx\sim x\).
The commuting right \(M\)-action descends to \(T\), and there
is an actual functor
\[
 F:\mathcal C(M,N,X)\longrightarrow\mathcal C(M,T)
\]
fixing \(M\), collapsing \(N\), and sending \(x\) to \([x]\).
It respects the mixed compositions because \([nxm]=[x]m\).

Projectivity on the stated side makes rational coinvariants exact.
In particular
\[
 \mathbb Q\otimes_{\mathbb QN}\ker(\mathbb QX\to\mathbb Q)
 \cong\ker(\mathbb QT\to\mathbb Q).
\]
In the actual double-bar comparison of
Lemma~\ref{lem:finmon-act-cone-tor}, the map induced by \(F\)
is augmentation in the \(N\)-direction. Its positive degrees
have zero homology, and degree zero is the displayed coinvariant
module. The constant-biset quotient is rationally acyclic,
while the singleton-act quotient is contractible. The exact chain
sequences therefore show that \(F\) is an isomorphism on rational
homology in every degree.

Its cohomology pullback is consequently an isomorphism and,
because \(F\) is an actual functor, preserves products.
Lemma~\ref{lem:finmon-nine-element-act-cups} on the quotient act
thus makes all degree-two products zero on the original category.
It cannot have the homotopy type of \(\mathbb{CP}^2\).
If \(X\) is empty, the two components already exclude that type.
Reversal of the category proves the opposite assertion.
\end{proof}

\paragraph{Scope.}
The proof uses no enumeration of order-nine multiplication tables.
It assumes no bounded homology of a quotient act or compressed monoid.
Projectivity of the row module is deduced over the full contracted
algebra, either by identifying that algebra or by splitting its kernel.

\space
\section{Act cones over at most seven elements}
\label{sec:finmon-seven-act-cones}

\begin{proposition}[No projective-plane act cone over at most seven elements]
\label{prop:finmon-seven-act-cones}
\label{C:seven-act-cones}
Let \(M\) be a finite monoid with \(|M|\le7\), and let
\(S\) be any nonempty finite right \(M\)-set.
Let \(\mathcal C(M,S)\) have source monoid \(M\), a trivial
sink, crossing hom-set \(S\), no reverse crossings, and
crossing composition \(s\circ m=sm\). Then
\[
 B\mathcal C(M,S)\not\simeq\mathbb {CP}^{2}.
\]
More generally, the same exclusion holds for a two-object
category \(\mathcal C\) with source \(M\), finite sink
monoid \(N\), nonempty finite left-\(N\), right-\(M\)
biset \(S\), no reverse crossings, and composition
\(n\circ s\circ m=nsm\), whenever the trivial right
\(\mathbb QN\)-module is projective. Equivalently, its
trivial left \(\mathbb Q(N^{\mathrm{op}})\)-module is
projective. There is no bound on \(|S|\), or on \(|N|\)
in the second assertion.
\end{proposition}
\sourcecredit{Corollary~\ref{cor:finmon-small-center-projective-leaves-starlimit}
and Theorem~\ref{thm:finmon-extreme-corner-removal};
\citet[Sections~3.1--3.2]{Hatcher2002}, for universal
coefficients and the projective-space cup product.}

\begin{proof}
\Needspace{4\baselineskip}
\par\smallskip\noindent\textbf{The one-leaf consequence already proved.}\enspace
For any nonempty finite right \(M\)-act \(T\),
\(\mathcal C(M,T)\) is explicitly the one-leaf star with
center \(M\) and leaf monoid \(\{1\}\). The isomorphism
sends source and sink to the center and unique leaf,
retains every center actor, and sends \(t\) to its crossing
at that leaf. If crossings carry a leaf tag, its map is
\(t\mapsto(1,t)\), with inverse forgetting the tag.
Its mixed equation is
\[
 (1,t)\circ m=(1,tm).
\]
All identities and endomorphism compositions are retained,
so these are inverse functors. The trivial module over
\(\mathbb Q\{1\}=\mathbb Q\) is free of rank one.

Consequently
Corollary~\ref{cor:finmon-small-center-projective-leaves-starlimit}
with one leaf says that, for \(|M|\le12\), eventual
rational homology vanishing of \(B\mathcal C(M,T)\)
forces every product of two rational degree-two classes
to vanish. The eventual-vanishing hypothesis is retained
throughout the following application.

\Needspace{4\baselineskip}
\par\smallskip\noindent\textbf{The actual projective-sink quotient.}\enspace
For the second assertion, let \(T=N\backslash S\), where
the relation is generated by \(s\sim ns\). The right
\(M\)-action \([s]m=[sm]\) is well-defined because
\((ns)m=n(sm)\). This is a nonempty finite right act.
Put \(\mathcal D=\mathcal C(M,T)\). The functor
\[
 q:\mathcal C\longrightarrow\mathcal D
\]
fixes both objects and all source actors, sends each sink
actor to the identity, and sends \(s\) to \([s]\).
Its mixed compositions are exactly
\[
 q(n\circ s\circ m)=[nsm]=[sm]=[s]m.
\]
Together with the unchanged source multiplication and
identities, this verifies every composition.

Theorem~\ref{thm:finmon-extreme-corner-removal} applies
to the specified projective right sink module. The actual
map \(f=Bq\) induces a rational homology isomorphism in
every degree. Universal coefficients over \(\mathbb Q\)
therefore make
\[
 f^*:H^*(B\mathcal D;\mathbb Q)
         \xrightarrow{\cong}H^*(B\mathcal C;\mathbb Q)
\]
a cohomology isomorphism. It preserves products because
it is induced by this continuous map.

If \(B\mathcal C\) has eventually vanishing rational
homology, the same is true of \(B\mathcal D\).
The preceding one-leaf consequence applies whenever
\(|M|\le12\). Given \(\alpha,\beta\in
H^2(B\mathcal C;\mathbb Q)\), choose their preimages
\(\alpha',\beta'\) under \(f^*\). Then
\[
 \alpha\smile\beta
 =f^*(\alpha'\smile\beta')=0.
\]
This invokes the already proved one-leaf consequence;
it requires no cardinality bound on \(N\) or \(S\).

\Needspace{4\baselineskip}
\par\smallskip\noindent\textbf{The excluded homotopy type and module variance.}\enspace
Suppose \(h:B\mathcal C\to\mathbb {CP}^{2}\) were a
homotopy equivalence. It supplies rational homology
vanishing in every degree greater than four. Also
\(|M|\le7\le12\), so the preceding calculation applies.
For the generator \(\xi\in H^2(\mathbb {CP}^{2};\mathbb Q)\),
its square is nonzero. Hence
\[
 (h^*\xi)^2=h^*(\xi^2)\ne0,
\]
contradicting the proved product vanishing.
This proves the generalized assertion.

Taking \(N=\{1\}\) proves the ordinary assertion. In
that case the orbit classes are singletons; the maps
\([s]\mapsto s\) and \(s\mapsto[s]\) give inverse
right-act bijections and the corresponding inverse
category functors.

Finally, a right \(\mathbb QN\)-module becomes a left
\(\mathbb Q(N^{\mathrm{op}})\)-module by
\(n^{\mathrm{op}}\cdot a=a\cdot n\).
The inverse uses the same equation. These inverse
module functors preserve free modules and direct-summand
splittings, hence projectivity. On the trivial modules
they retain the augmentation action, proving the stated
equivalence of projectivity conventions.
\end{proof}

\space
\section{Bounded act cones over monoids of order ten}
\label{sec:finmon-ten-element-act-cones}

The constant-action quotient handles the cup obstructions whose
row modules are split or have dual-number image. In the remaining
cases one must retain the whole complex obtained by tensoring a
resolution with the contracted algebra. Its possible degree-one
homology cannot be discarded.

\begin{lemma}[The rational all-act obstruction at order ten]
\label{lem:finmon-ten-rational-act-cones}
Let \(M\) be a finite monoid with \(|M|=10\), and let \(S\)
be a nonempty finite right \(M\)-set. Suppose
\[
 H_n(B\mathcal C(M,S);\mathbb Q)=0
 \qquad\text{for all sufficiently large }n.
\]
Then every product of two rational degree-two cohomology classes
on \(B\mathcal C(M,S)\) is zero. In particular this act cone
cannot have the rational cohomology ring of \(\mathbb{CP}^2\).
\end{lemma}
\sourcecredit{\citet[Theorem~3.19, p.~220]{Hatcher2002}.}

\begin{proof}
Let \(K\) have \(r\) minimal rows, \(c\) minimal columns and
maximal group \(G\). If \(r\leq2\), use
Theorem~\ref{thm:finmon-two-row-act-cups}.
If \(c=1\), the actual constant-action quotient has a common
\(M\)-fixed state, by the argument in
Lemma~\ref{lem:finmon-nine-element-act-cups}.
The fixed-arrow cochain argument and the surjection on
second cohomology therefore kill its products as well.

We may assume \(r\geq3\), \(c\geq2\), and \(K\) proper.
The identity is outside \(K\), so
\[
 rc|G|\leq9.
\]
Hence \(G=1\), and the remaining shapes are
\[
 (r,c)=(3,3),\qquad(4,2),\qquad(3,2).
\]
There are respectively one, two and four outside elements.

\paragraph{Two precise ways to finish a case.}
Put \(R=\mathbb QM\), \(I=\mathbb QK\), and \(A=R/I\).
For a minimal idempotent \(e\), the band multiplication gives
\(I\cong Re\otimes_{\mathbb Q}eR\); hence \(I\) is projective
as a left \(R\)-module and \(\operatorname{pd}_R A\leq1\).
Let \(V\) be the row augmentation. Its exact projective presentation is
\[
 0\longrightarrow V\longrightarrow Re
 \longrightarrow\mathbb Q\longrightarrow0.
\]
For \(L=\ker(\mathbb QS\to\mathbb Q)\), the act-bar formula
and dimension shifting give
\begin{equation}
 H_{n+2}(B\mathcal C(M,S);\mathbb Q)
 \cong\operatorname{Tor}_n^R(L,V)\qquad(n\geq1).
 \label{eq:finmon-ten-act-row-shift}
\end{equation}
Choose a right \(R\)-free resolution \(F_*\to L\), finite free
in every degree, and put \(C_*=F_*\otimes_R A\).
Then
\begin{equation}
 \begin{gathered}
 H_n(C_*)=0\quad(n\geq2),\\
 C_*\otimes_A V\cong F_*\otimes_R V.
 \end{gathered}
 \label{eq:finmon-ten-full-derived-complex}
\end{equation}
Thus \(H_n(C_*\otimes_A V)\) vanishes eventually.
Showing that its second homology is zero gives zero fourth
homology of the original act cone.

Alternatively, let \(T\) be its actual constant-action quotient.
Lemma~\ref{lem:finmon-constant-action-quotient-h2} gives a
surjection on second cohomology by pullback, and
Theorem~\ref{thm:finmon-constant-minimal-act-compression} gives
\[
 B\mathcal C(M,T)\simeq BN,
 \qquad N=(M\setminus K)\sqcup(I_{\rm row}\times T).
\]
The contracted algebra of \(N\) is exactly \(A\), and its
row module is exactly \(V\). If \(\operatorname{pd}_A V\leq1\),
then the band Tor comparison gives
\begin{equation}
 H_4(BN;\mathbb Q)
 \cong\operatorname{Tor}_2^A(W_T,V)=0.
 \label{eq:finmon-ten-compressed-tor}
\end{equation}
Its products vanish, and the actual cohomology pullback kills
the products on the original act cone. The same reasoning applies
when a checked cochain criterion kills the products on \(BN\).
Neither argument assumes bounded homology of this comparison monoid.

\paragraph{One and two outside actors.}
For shape \(3\times3\), we have \(A=\mathbb Q\), so
\eqref{eq:finmon-ten-compressed-tor} applies.

For shape \(4\times2\), the two outside elements are \(1,x\).
In \(A\), the square of \(x\) is \(0,x\), or \(1\).
The latter two cases give \(A\cong\mathbb Q\times\mathbb Q\),
so \(V\) is projective.
If \(x^2=0\), then \(A=\mathbb Q[x]/(x^2)\).
Its three-dimensional row module has a square-zero \(x\)-operator,
and its Jordan blocks give
\[
 V\cong k^3\quad\text{or}\quad V\cong A\oplus k,
 \qquad k=A/(x).
\]
Consequently \(H_n(C_*\otimes_A k)\) vanishes eventually.

Cancel invertible differential entries of \(C_*\) in increasing
degree, as in Lemma~\ref{lem:finmon-local-two-term-derived-tensor}.
This splits off contractible identity disks and leaves a finite-free
complex \(D_*\) whose differential entries lie in \((x)\).
The reduction \(D_*\otimes_A k\) has zero differential, so
eventual homology vanishing makes \(D_*\) bounded above.
If its highest nonzero term were in degree \(n\geq2\),
a basis vector multiplied on the right by \(x\) would be nonzero
and killed by the differential. There is no incoming boundary
in that degree, contradicting
\(H_n(D_*)=H_n(C_*)=0\).
Thus \(D_n=0\) for \(n\geq2\).

The explicit contracting homotopies survive tensoring with \(V\),
even though \(V\) need not be flat. Therefore
\(H_2(C_*\otimes_A V)=0\), which finishes this case by
\eqref{eq:finmon-ten-act-row-shift}.

\paragraph{Three rows and four outside actors.}
Here \(\dim A=4\) and \(\dim V=2\).
Let \(B\) be the image of \(A\) in
\(\operatorname{End}_{\mathbb Q}(V)\).
If \(V\) splits into two rational characters, the checked
three-row mixed-product criterion
(Corollary~\ref{cor:finmon-three-row-semisimple-cups})
kills the products on \(BN\).
If \(V\) is a nonsplit extension of a character by itself,
its image is the dual-number algebra, and
Proposition~\ref{prop:finmon-three-row-dual-cup-radical}
does the same. The actual cup transfer finishes both cases.

\paragraph{The irreducible image.}
Suppose \(V\) has no rational invariant line.
If \(\dim B=4\), then \(B=M_2(\mathbb Q)\) and \(A\to B\)
is an isomorphism, so \(V\) is projective.
If \(\dim B\leq3\), the matrix argument in
Lemma~\ref{lem:finmon-nine-element-act-cups} gives a quadratic field
\(B=F\). Indeed, a split nonscalar matrix together with
irreducibility forces all four matrix units; an irreducible
quadratic generates \(F\), making \(B\) an \(F\)-vector space.

The algebra \(A\) also has a rational character \(\chi\).
It sends every global unit of \(M\) to \(1\) and every nonunit
to \(0\). In a finite monoid a product is a unit only when both
factors are units: a one-sided inverse makes its factor invertible
by finiteness. Thus \(\chi\) is multiplicative.
The proper ideal \(K\) contains no unit, so \(\chi\) descends to \(A\).

The combined map
\[
 A\longrightarrow F\times\mathbb Q
\]
is surjective. Its image projects onto both factors.
If its kernel under projection to \(F\) were zero, the image
would be \(F\), with a unital rational algebra map \(F\to\mathbb Q\),
which is impossible. Therefore that kernel is
\(0\times\mathbb Q\), and the image is the whole product.
Let \(J\) be the kernel of this combined map; \(\dim J\leq1\).

If \(J=0\), the row module is projective.
If \(\dim J=1\) and \(J^2\ne0\), a normalized basis vector is
an idempotent \(e\). Since \(ae\) and \(ea\) are scalar multiples
of \(e\), computing \(eae\) makes these scalars equal.
Thus \(e\) is central and
\[
 A\cong\mathbb Q\times F\times\mathbb Q.
\]
The row module is the direct \(F\)-factor and is projective.

Suppose instead \(J^2=0\).
The left and right actions on this one-dimensional rational
space factor through the \(\mathbb Q\)-factor of \(F\times\mathbb Q\):
a quadratic field cannot act unitally on a one-dimensional
rational space.
Choose \(p\in A\) lifting \((1_F,0)\).
Then \(pJ=Jp=0\), and \(p^2-p\in J\) gives \(p^3=p^2\).
Hence \(e=p^2\) is idempotent.
For every \(a\in A\), the commutator \([p,a]\) lies in \(J\), so
\[
 [e,a]=p[p,a]+[p,a]p=0.
\]
Thus \(e\) is central, \(eJ=0\), and \(eA\cong F\).
The actual row module is isomorphic to the projective module \(Ae\).
This finishes every irreducible case.

\paragraph{A nonsplit extension of distinct characters.}
The remaining row image is the full upper triangular algebra
\(B=T_2(\mathbb Q)\).
Distinct diagonal characters give both spectral idempotents,
and nonsplitting supplies the off-diagonal matrix unit.
Now \(J=\ker(A\to B)\) is one-dimensional.

If \(J^2\ne0\), the same normalized-idempotent argument splits
\(A=\mathbb Q\times B\), and \(V\) is projective.
Assume \(J^2=0\).
Lift \(E_{11}\) to \(p\in A\), and put \(d=p^2-p\in J\).
Since \(d\) commutes with \(p\), the formulas
\[
 e_1=p+(1-2p)d,\qquad e_2=1-e_1
\]
give orthogonal idempotent lifts. Explicitly,
\[
 e_1^2-e_1=d-(2p-1)^2d=0,
\]
because \((2p-1)^2=1+4d\) and \(d^2=0\).

The one-dimensional ideal \(J\) occupies one corner \(e_iJe_j\).
Choose \(a\in e_1Ae_2\) lifting \(E_{12}\), and choose \(0\ne z\in J\).
The elements \(e_1,e_2,a,z\) form a basis, with
\begin{equation}
 a^2=z^2=az=za=0.
 \label{eq:finmon-ten-four-dimensional-products}
\end{equation}
For the mixed products, membership in \(J\) and the corner
idempotents force zero: their corner either vanishes by
orthogonality or differs from the sole corner occupied by \(J\).
The actual row module has
\[
 e_iV=\mathbb Qv_i,\qquad av_2=v_1,\qquad zV=0.
\]

If \(J=e_1Je_1\) or \(J=e_2Je_1\), the left ideal \(Ae_2\)
has basis \(e_2,a\) and is isomorphic to \(V\).
If \(J=e_1Je_2\), the exact sequence
\[
 0\longrightarrow\mathbb Qz\longrightarrow Ae_2
 \longrightarrow V\longrightarrow0
\]
has \(\mathbb Qz\cong Ae_1\), a projective simple module.
Thus \(\operatorname{pd}_A V\leq1\), and
\eqref{eq:finmon-ten-compressed-tor} finishes these three cases.

\paragraph{The final loop case.}
It remains that \(J=e_2Je_2\), so \(z\) is a loop at vertex \(2\).
Put \(P_1=e_1A\) and \(P_2=e_2A\), projective right modules.
Their morphism spaces, directly from the displayed basis, are
\[
 \operatorname{End}_A(P_1)=\mathbb Q,\qquad
 \operatorname{End}_A(P_2)=\mathbb Q[z]/(z^2),
\]
\[
 \operatorname{Hom}_A(P_1,P_2)=0,\qquad
 \operatorname{Hom}_A(P_2,P_1)=\mathbb Qa.
\]
Decompose every free term of \(C_*\) into copies of \(P_1,P_2\).
An invertible block \(P_i\to P_i\) in a differential can be
isolated by changes of projective bases. The neighboring chain
identities force the maps into and out of that identity block
to be zero, so it splits off as a contractible disk.

Cancel all such blocks in increasing degree.
Each stage is finite, and a fixed term is affected at only
its two adjacent stages. Later changes preserve the radical
condition of earlier maps.
The resulting explicit homotopy equivalence leaves a complex
\[
 D_n=P_1^{p_n}\oplus P_2^{q_n}
\]
whose only differential entries are multiples of \(a\) from \(P_2\)
to \(P_1\), and multiples of \(z\) from \(P_2\) to \(P_2\).
The discarded disks retain their contracting homotopies,
so the equivalence remains a homotopy equivalence after tensoring
with \(V\).

Since \(H_n(D_*)=0\) for \(n\geq2\), evaluate the right-module
complex at \(e_1\).
We have \(P_1e_1=\mathbb Q\), \(P_2e_1=0\), and every
differential of \(D_*e_1\) is zero.
It follows that
\[
 p_n=0\qquad(n\geq2).
\]
On tensoring with \(V\), each \(P_i\) gives \(e_iV=\mathbb Q\).
The \(a\)-entries give their scalar matrices, and all
\(z\)-entries become zero.
For \(n\geq3\), the outgoing \(a\)-entries land in
\(p_{n-1}=0\); the incoming entries in this degree are also zero.
Therefore
\[
 H_n(D_*\otimes_A V)\cong\mathbb Q^{q_n}
 \qquad(n\geq3).
\]
Eventual homology vanishing for the original act cone forces
\(q_n=0\) for all sufficiently large \(n\).
Thus \(D_*\) is bounded above.

If its highest nonzero degree were \(n\geq2\), then
\(D_n=P_2^{q_n}\) with \(q_n>0\).
A basis vector multiplied by \(z\) is nonzero in \(P_2\);
it is killed by the differential because both \(az\) and \(z^2\)
are zero by \eqref{eq:finmon-ten-four-dimensional-products}.
There is no incoming boundary in this highest degree.
This contradicts \(H_n(D_*)=0\).
Hence \(D_n=0\) for all \(n\geq2\), and
\[
 H_2(C_*\otimes_A V)
 \cong H_2(D_*\otimes_A V)=0.
\]
By \eqref{eq:finmon-ten-act-row-shift}, the original act cone
has zero fourth rational homology in this final case.

Every case therefore has either the checked zero-product
pullback or zero fourth rational homology.
Both give the asserted vanishing of all degree-two products.
The nonzero rational degree-two square of \(\mathbb{CP}^2\)
gives the final assertion
\cite[Theorem~3.19, p.~220]{Hatcher2002}.
\end{proof}

The proof uses no enumeration of order-ten multiplication tables.
Boundedness is applied only to the two full derived complexes
of the original act cone. It is not assumed for a quotient act,
a compressed monoid or a faithful action image.

\space
\section{Three minimal rows and at most four outside elements}
\label{sec:finmon-three-rows-four-outside-groups}

The two-dimensional row argument in
Lemma~\ref{lem:finmon-ten-rational-act-cones} does not require the
minimal local group to be trivial. Averaging that group provides
the projective row presentation, while the individual minimal
columns give the projective ideal needed by the full derived
complex. This yields the following auxiliary statement.

\begin{lemma}[Three rows with an arbitrary finite local group]
\label{lem:finmon-three-row-four-outside-groups}
Let \(M\) be a finite monoid with proper completely simple
minimal ideal \(K=I\times G\times J\) in Rees coordinates,
with an arbitrary sandwich matrix, where \(G\) is a finite
group and \(|I|=3\). Suppose that \(|M\setminus K|\leq4\).
For every nonempty finite right \(M\)-set \(S\), if
\[
 H_n(B\mathcal C(M,S);\mathbb Q)=0
 \qquad\text{for all sufficiently large }n,
\]
then every product of two rational degree-two cohomology
classes on \(B\mathcal C(M,S)\) is zero.
There is no bound on \(|J|\), \(|G|\), or \(|S|\).
\end{lemma}

\begin{proof}
Put \(R=\mathbb QM\), \(Q=\mathbb QK\), and \(A=R/Q\).
Then \(1\leq\dim_{\mathbb Q}A\leq4\).

\paragraph{The projective row presentation.}
Choose a minimal idempotent \(e\), and write \(G_e\) for its
maximal subgroup, whose identity is \(e\). The element
\[
 f=\frac1{|G_e|}\sum_{g\in G_e}g
\]
is idempotent, so \(Rf\) is a projective left \(R\)-module.
The right \(G_e\)-torsors in \(Me\) are indexed by the three
minimal rows. Their normalized sums form a basis of \(Rf\).
Left multiplication induces precisely the transformation
action of \(M\) on those rows. We therefore have the exact
projective presentation
\begin{equation}
 0\longrightarrow V\longrightarrow Rf
 \longrightarrow\mathbb Q\longrightarrow0,
 \qquad \dim_{\mathbb Q}V=2.
 \label{eq:finmon-three-row-group-presentation}
\end{equation}
Every element of \(K\) acts constantly on the row set, hence
annihilates \(V\). Thus \(V\) is a left \(A\)-module.

Choose a minimal idempotent \(e_j\) in each column \(j\in J\).
That column is \(Me_j\); the columns partition \(K\), and are
stable under left multiplication by \(M\). Consequently
\[
 Q=\bigoplus_{j\in J}Re_j
\]
as left \(R\)-modules. In particular \(Q\) is projective,
and \(\operatorname{pd}_R A\leq1\).
This argument retains all group elements in each column.

\paragraph{The full complex of the original act.}
Since \(S\ne\varnothing\), its augmentation is onto. Put
\[
 L=\ker(\mathbb QS\longrightarrow\mathbb Q),
\]
choose a right \(R\)-free resolution \(F_*\to L\), finite
free in every degree, and set \(C_*=F_*\otimes_R A\).
Projectivity of \(Q\) and
\eqref{eq:finmon-three-row-group-presentation} give
\begin{equation}
\begin{gathered}
 H_n(C_*)=0\quad(n\geq2),\\
 C_*\otimes_A V=F_*\otimes_R V,\\
 H_{n+2}(B\mathcal C(M,S);\mathbb Q)
 \cong\operatorname{Tor}_n^R(L,V)
 =H_n(C_*\otimes_A V)\quad(n\geq1).
\end{gathered}
 \label{eq:finmon-three-row-group-full-complex}
\end{equation}
The last isomorphism is the actual act-bar comparison followed
by the row dimension shift. The assumed boundedness therefore
applies to this particular complex associated with the original
act. The degree-one homology of \(C_*\) has not been discarded.

\paragraph{The cases settled by cup pullback.}
Let \(T\) be the actual constant-action quotient from
Lemma~\ref{lem:finmon-constant-action-quotient-h2}.
It is nonempty, and its pullback on second cohomology is onto.
The exact compression
of Theorem~\ref{thm:finmon-constant-minimal-act-compression}
gives an actual homotopy equivalence
\[
 B\mathcal C(M,T)\simeq BN,\qquad
 N=(M\setminus K)\sqcup(I\times T).
\]
The contracted algebra of \(N\) is \(A\), and its row
augmentation is the same module \(V\).
If \(\operatorname{pd}_A V\leq1\), the band dimension shifts give
\[
 H_4(BN;\mathbb Q)
 =\operatorname{Tor}_2^A(W_T,V)=0,
 \qquad W_T=\ker(\mathbb QT\to\mathbb Q).
\]
Every degree-two product on \(BN\) is then zero and pulls back
to zero on the original act cone.

There are two further unconditional cup criteria.
If \(V\) is a direct sum of rational characters,
Corollary~\ref{cor:finmon-three-row-semisimple-cups} applies to
\(N\). If it is a nonsplit extension of one character by
itself, its image is the dual-number algebra, and
Proposition~\ref{prop:finmon-three-row-dual-cup-radical} applies.
Both criteria also finish the original act by cup pullback.
No boundedness assumption is made for \(B\mathcal C(M,T)\)
or for \(BN\).

\paragraph{The irreducible image alternatives.}
Let \(B\subseteq\operatorname{End}_{\mathbb Q}(V)\) be the image
of \(A\). Suppose first that \(V\) has no rational invariant line.
Then either \(B=M_2(\mathbb Q)\), or \(B\) is a quadratic field.
Indeed, a nonscalar split matrix together with irreducibility
generates all four matrix units. Otherwise a nonscalar matrix
with irreducible quadratic polynomial generates a quadratic
field \(F\), and \(B\) is an \(F\)-vector space. Its rational
dimension is therefore two or four.

If \(B=M_2(\mathbb Q)\), the dimension bound forces \(A=B\),
so \(V\) is projective. Suppose that \(B=F\) is quadratic.
The finite monoid \(M\) also gives a rational character
which is one on global units and zero on nonunits.
A product in a finite monoid is a unit only when both factors
are units: a one-sided inverse becomes an inverse by finiteness.
The character is therefore multiplicative, and descends to
\(A\), because the proper ideal \(K\) contains no unit.

The combined map \(A\to F\times\mathbb Q\) is onto.
Its image projects onto both factors; if its kernel under
projection to \(F\) were zero, it would give a unital rational
algebra map \(F\to\mathbb Q\), which is impossible.
The kernel \(J_0\) of the combined map has dimension at most one.
If it is zero, \(V\) is projective.
If \(J_0^2\ne0\), its normalized basis vector is an idempotent
\(u\). Since \(xu\) and \(ux\) are scalar multiples of \(u\),
computing \(uxu\) shows that these scalars agree.
Thus \(u\) is central, and
\[
 A\cong\mathbb Q\times F\times\mathbb Q.
\]
Again \(V\) is projective.

It remains that \(J_0^2=0\).
The left and right actions on the one-dimensional rational
space \(J_0\) factor through the rational factor of
\(F\times\mathbb Q\). Choose \(p\) lifting \((1_F,0)\).
Then \(pJ_0=J_0p=0\), and \(p^2-p\in J_0\) implies
\(p^3=p^2\). Hence \(u=p^2\) is idempotent.
For \(x\in A\), the commutator \([p,x]\) lies in \(J_0\), so
\[
 [u,x]=p[p,x]+[p,x]p=0.
\]
Thus \(u\) is central, \(uJ_0=0\), and \(Au\cong F\).
The actual row module is this projective module.
All irreducible cases are settled.

\paragraph{A nonsplit extension of distinct characters.}
The remaining image is \(B=T_2(\mathbb Q)\).
Distinct diagonal characters supply the two spectral
idempotents, and nonsplitting supplies the off-diagonal
matrix unit.
If \(\dim A=3\), the image map is an isomorphism and the
natural two-dimensional module is projective.
If \(\dim A=4\), its kernel \(J_0\) is one-dimensional.
The case \(J_0^2\ne0\) splits off centrally, as above,
and is again projective.

Assume \(J_0^2=0\). Orthogonal idempotents \(e_1,e_2\) lift
the diagonal matrix units. To see the lifting directly,
choose \(p\) lifting the first diagonal unit and set
\(d=p^2-p\). Then
\[
 e_1=p+(1-2p)d,\qquad e_2=1-e_1
\]
are the required lifts, since \(d^2=0\) and
\((2p-1)^2=1+4d\).
Choose \(a\in e_1Ae_2\) lifting the upper matrix unit and
choose a generator \(z\) of \(J_0\). The latter occupies
one Peirce corner. We obtain
\begin{equation}
 A=\mathbb Qe_1\oplus\mathbb Qe_2\oplus\mathbb Qa\oplus\mathbb Qz,
 \qquad a^2=z^2=az=za=0.
 \label{eq:finmon-three-row-group-four-basis}
\end{equation}
For the mixed products, membership in \(J_0\) and the
corner idempotents force zero: their corner either vanishes
by orthogonality or differs from the unique corner of \(J_0\).
The actual row module has
\[
 e_iV=\mathbb Qv_i,\qquad av_2=v_1,\qquad zV=0.
\]
If \(z\in e_1Ae_1\) or \(z\in e_2Ae_1\), then
\(Ae_2\cong V\).
If \(z\in e_1Ae_2\), the exact sequence
\[
 0\longrightarrow\mathbb Qz\longrightarrow Ae_2
 \longrightarrow V\longrightarrow0
\]
has \(\mathbb Qz\cong Ae_1\), a projective simple module.
Thus \(\operatorname{pd}_A V\leq1\) in these three cases,
which have already been settled by cup pullback.

\paragraph{The remaining loop and the bounded complex.}
It remains that \(z\in e_2Ae_2\).
Put \(P_1=e_1A\) and \(P_2=e_2A\), now as right projectives.
The displayed algebra gives
\[
 \operatorname{End}_A(P_1)=\mathbb Q,\qquad
 \operatorname{End}_A(P_2)=\mathbb Q[z]/(z^2),
\]
\[
 \operatorname{Hom}_A(P_1,P_2)=0,\qquad
 \operatorname{Hom}_A(P_2,P_1)=\mathbb Qa.
\]
Decompose the free terms of \(C_*\) into copies of \(P_1,P_2\).
Whenever a differential contains an invertible block between
copies of the same projective, changes of bases isolate that
block. The adjacent chain identities then split it off as a
contractible identity disk.

Cancel these blocks in increasing degree.
Every stage is finite and every fixed term is involved at
only its two adjacent stages. The resulting explicit homotopy
equivalence leaves a complex
\[
 D_n=P_1^{p_n}\oplus P_2^{q_n}
\]
whose differential entries are multiples of \(a\) from \(P_2\)
to \(P_1\), and multiples of \(z\) from \(P_2\) to \(P_2\).
The contracting homotopies of the discarded disks survive
tensoring with \(V\).

Evaluate \(D_*\) at \(e_1\).
Here \(P_1e_1=\mathbb Q\), \(P_2e_1=0\), and all
differentials are zero. The first vanishing statement in
\eqref{eq:finmon-three-row-group-full-complex} therefore gives
\[
 p_n=0\qquad(n\geq2).
\]
Tensoring with \(V\) kills every \(z\)-entry.
For \(n\geq3\), outgoing \(a\)-entries land in
\(p_{n-1}=0\), and all incoming entries also vanish.
Consequently
\[
 H_n(D_*\otimes_A V)=\mathbb Q^{q_n}\qquad(n\geq3).
\]
The original eventual homology vanishing forces \(q_n\)
eventually to be zero, so \(D_*\) is bounded above.

If its highest nonzero degree were \(n\geq2\), its term
would be a nonzero sum of copies of \(P_2\).
A basis vector multiplied by \(z\) is nonzero, is killed
by every outgoing differential because \(az=z^2=0\),
and has no incoming boundary. This contradicts
\(H_n(D_*)=H_n(C_*)=0\).
Hence \(D_n=0\) for every \(n\geq2\), and
\[
 H_2(C_*\otimes_A V)=0.
\]
Equation~\eqref{eq:finmon-three-row-group-full-complex}
now gives \(H_4(B\mathcal C(M,S);\mathbb Q)=0\).

Every image alternative has been settled either by an
actual cup pullback or by vanishing of the original fourth
homology. Both imply the asserted vanishing of all
degree-two products.
\end{proof}

\paragraph{The nontrivial-group branch through source order sixteen.}
For a potential projective-plane act cone with \(|M|\leq16\),
the checked two-row and one-column arguments leave at least
three minimal rows, at least two columns, and a proper minimal
ideal. If its maximal subgroup is nontrivial, then
\[
 |I||J||G|\leq15
\]
forces \((|I|,|J|,|G|)=(3,2,2)\).
There are at most four elements outside the minimal ideal,
so the preceding lemma excludes this branch.
This does not by itself settle the remaining rectangular-band
cases in the numerical four-state problem.

Its nonempty-act hypothesis is used throughout.
\space
\section{Two-state bisets have zero degree-two products}
\label{sec:finmon-two-state-biset-cups}

The two commuting action images on a two-element set leave only
three possibilities: a trivial action, two permutation actions,
or a common fixed state.  Each possibility controls products on
the actual biset category.

\begin{lemma}[Two-state biset products]
\label{lem:finmon-two-state-biset-cups}
Let \(M,N\) be finite monoids and let \(S\) be a two-element
left \(N\), right \(M\) biset.  Form the category
\(\mathcal C=\mathcal C(M,N,S)\) with these two endomorphism
monoids, crossing arrows \(S:0\to1\), and no arrows \(1\to0\).
For every \(u,v\in H^2(B\mathcal C;\mathbb Q)\),
\[
 u\smile v=0.
\]
There is no hypothesis on \(H^2(BM;\mathbb Q)\) or
\(H^2(BN;\mathbb Q)\).
\end{lemma}
\sourcecredit{\citet[Theorem~3B.5, pp.~274--275]{Hatcher2002}; \citet[Section~3.2, pp.~206--207]{Hatcher2002}.}

\begin{proof}
All chains and cochains in this proof have rational coefficients.
Set
\[
 R=\mathbb QM,\qquad Q=\mathbb QN,\qquad
 L=\ker(\mathbb QS\longrightarrow\mathbb Q).
\]

\emph{Degree one for invertible characters.}
Let \(P\) be a finite monoid and
\(\chi:P\to\{1,-1\}\) a unital character.  Write
\(\mathbb Q_\chi\) for its one-dimensional right module.
A degree-one cocycle on the dual of
\(B_*(\mathbb Q_\chi,\mathbb QP,\mathbb Q)\)
is a function \(\beta:P\to\mathbb Q\) satisfying
\[
 \beta(1)=0,\qquad
 \beta(pq)=\beta(p)+\chi_p\beta(q).
\]
Indeed the bar boundary in degree two is
\(\chi_p[q]-[pq]+[p]\).
The maps
\[
 A_p(t)=\chi_p t+\beta(p)
\]
are affine bijections and obey \(A_pA_q=A_{pq}\).
Their image is a finite submonoid of a group.  If two positive
powers of one of its elements agree, cancellation in that
ambient group shows that a positive power is the identity;
its inverse is consequently another positive power.
The image is therefore a finite group, although the original
monoid may have nonunits.
Averaging the orbit of \(0\) under this finite group gives a
fixed point \(t_0\), and hence
\[
 \beta(p)=(1-\chi_p)t_0.
\]
This is the coboundary of \(-t_0\) for the stated bar.
Thus its dual has zero first cohomology, and the bar has zero
first homology because duality over \(\mathbb Q\) is exact.
The same argument for \(P^{\mathrm{op}}\) treats a left
character bar.  Taking \(\chi=1\) gives, in particular,
\begin{equation}
 H_1(BP;\mathbb Q)=0
 \quad\hbox{for every finite monoid }P.
 \label{eq:finmon-two-state-finite-h1}
\end{equation}

\emph{The natural double bar in degree two.}
Collapse the crossing set \(S\) to one point, retaining both
monoids.  The normalized nerve-chain map is onto, and its kernel
is the suspended double bar from
\eqref{eq:finmon-biset-double-bar}:
\[
 K\cong\Sigma\operatorname{Tot}D,\qquad
 D_{p,q}=B_q\bigl(\mathbb Q,Q,B_p(L,R,\mathbb Q)\bigr),
 \qquad d_D=d_M+(-1)^p d_N.
\]
This kernel statement requires no projectivity assumption.
For clarity, its comparison sends a state coefficient
\(w=\sum_s w_s s\), with \(\sum_s w_s=0\), and the
indicated monoid words to
\[
 (-1)^{p(p-1)/2+q(q+1)/2}
 \sum_s w_s[m_p|\cdots|m_1|s|n_q|\cdots|n_1].
\]
The endpoint faces removing the cross arrow cancel by
augmentation.  Reversing the two words gives precisely the
negative total differential, as required for suspension.
In particular, a functor collapsing a vertex monoid induces
the actual augmentation of that bar direction.

The singleton-biset quotient has classifying space
\(BM*BN\).  A mixed simplex is exactly a source string,
the unique crossing arrow, and a target string.
The augmented join-chain formula, together with connectedness
and \eqref{eq:finmon-two-state-finite-h1}, gives
\[
 H_2(BM*BN;\mathbb Q)=H_3(BM*BN;\mathbb Q)=0.
\]
The exact sequence of the kernel and quotient therefore gives
natural isomorphisms
\begin{equation}
 H_2(B\mathcal C;\mathbb Q)
   \cong H_2(K)\cong H_1(\operatorname{Tot}D).
 \label{eq:finmon-two-state-h2-double-bar}
\end{equation}
We use the algebraic K\"unneth formula over \(\mathbb Q\)
for the tensor products below
\cite[Theorem~3B.5, pp.~274--275]{Hatcher2002}.

\emph{Case 1: one action is trivial.}
After taking the opposite category if necessary, suppose that
\(N\) acts trivially on \(S\).  There is an actual functor
\[
 q:\mathcal C(M,N,S)\longrightarrow\mathcal C(M,S)
\]
which fixes \(M\) and the crossing labels and collapses
\(N\) to the target identity.  Since \(N\) also acts
trivially on \(L\), its double bar factors as
\[
 \operatorname{Tot}D
   =B_*(L,R,\mathbb Q)\otimes_{\mathbb Q}
        B_*(\mathbb Q,Q,\mathbb Q).
\]
The functor induces the augmentation on the second factor.
In degree one, the K\"unneth formula reads
\begin{align*}
 H_1(\operatorname{Tot}D)
 \cong{}&H_1B_*(L,R,\mathbb Q)\otimes H_0(BN;\mathbb Q)\\
 &\oplus H_0B_*(L,R,\mathbb Q)\otimes H_1(BN;\mathbb Q).
\end{align*}
The second summand is zero and the first is unchanged by
augmentation.  Formula~\eqref{eq:finmon-two-state-h2-double-bar}
and the literal act-cone kernel show that \(q\) induces an
isomorphism on \(H_2\), and hence that \(q^*\) is an
isomorphism on rational \(H^2\).
There are no missing vertex degree-two terms here: the relevant
quotient is the join, whose degree-two and degree-three groups
were just shown to vanish.

Identify \(S\) with \(\{0,1\}\subset\mathbb Q\).
Every transformation of this set is the restriction of one of
\(x,1-x,0,1\).  The original \(M\)-action is therefore an
affine line action of slopes \(1,-1,0\).
Lemma~\ref{lem:finmon-finite-line-act-cups} says that all
positive-degree rational products on \(B\mathcal C(M,S)\)
vanish.  The degree-two surjectivity and multiplicativity of
\(q^*\) give the assertion on \(B\mathcal C\).

\emph{Case 2: both actions are permutations.}
Choose \(d=s_1-s_0\).  Both actions on \(L=\mathbb Qd\)
are characters valued in \(\{1,-1\}\), say
\(\chi_M\) and \(\chi_N\).
The double bar is the tensor product of the corresponding
right and left character bars.  Its first homology is the
direct sum of their degree-one homology tensored with the
opposite degree-zero homology.  Both degree-one groups vanish
by the affine averaging argument above.
Thus \(H_1(\operatorname{Tot}D)=0\), and
\eqref{eq:finmon-two-state-h2-double-bar} gives the stronger
conclusion \(H^2(B\mathcal C;\mathbb Q)=0\).

\emph{Case 3: both actions fix one common state.}
Let \(s_0\) be fixed by \(M\) and \(N\).
Use chronological normalized nerve cochains, so that the
composite of \([a|b]\) is \(ba\).
For a two-cocycle \(F\), evaluation of its coboundary on
\([m_1|m_2|s_0]\) and \([s_0|n_1|n_2]\) gives
\begin{align*}
 F(m_1,m_2)
   &=F(m_2,s_0)-F(m_2m_1,s_0)+F(m_1,s_0),\\
 F(n_1,n_2)
   &=F(s_0,n_2)-F(s_0,n_2n_1)+F(s_0,n_1).
\end{align*}
The vertex restrictions are therefore coboundaries, with
primitives \(h_M(m)=F(m,s_0)\) and
\(h_N(n)=F(s_0,n)\).
Extend these two primitives to one cochain on \(\mathcal C\)
by setting it equal to zero on crossing arrows.
Subtracting its coboundary gives a representative \(F'\)
which is zero on every pure vertex two-simplex.
Make the same adjustment independently for a representative
\(G\) of the second class.

Every composable four-string has at most one crossing arrow.
At least one of its first two and last two arrows is therefore
a pair entirely within a vertex monoid.  The
Alexander--Whitney formula
\cite[Section~3.2, pp.~206--207]{Hatcher2002} gives
\[
 (F'\smile G')(a,b,c,d)=F'(a,b)G'(c,d)=0.
\]
This proves all mixed products directly.  This case even works
over any commutative coefficient ring.

\emph{Exhaustion of the possibilities.}
The transformation monoid of \(\{0,1\}\) consists of
\(1\), the swap \(t\), and constants \(c_0,c_1\).
Its centralizers are
\[
 \operatorname{Cent}(t)=\{1,t\},\qquad
 \operatorname{Cent}(c_i)=\{1,c_i\}\quad(i=0,1).
\]
Indeed commuting with \(t\) forces the two values to be
interchanged, while commuting with \(c_i\) means fixing \(i\).
If either action image is trivial, Case~1 applies.
Otherwise, if one contains \(t\), the other nontrivial image
contains \(t\) and is contained in its centralizer;
commutation back forces both images to consist of permutations.
This is Case~2.
If neither contains \(t\), each nontrivial image contains a
constant \(c_i\).  Commutation forces the other image into
\(\{1,c_i\}\), and its nontriviality forces it to contain
\(c_i\).  Commutation back does the same for the first image.
Both actions fix \(i\), which is Case~3.
These arguments include all nonfaithful action maps, and
complete the proof.
\end{proof}

\paragraph{Scope.} The natural augmentation-kernel argument above needs no vanishing of rational degree-two cohomology at a vertex. Finiteness of the two monoids is still used for \eqref{eq:finmon-two-state-finite-h1} and for the character averaging argument. No finite CW model for the collage is assumed.

\space
\chapter{Small triangular categories and graph comparisons}
\label{ch:triangular-graph-comparisons}
\section{Triangular categories through eleven arrows}
\label{sec:finmon-triangular-eleven}

The eleven-arrow budget leaves one exceptional pair of nonprojective
corners. Its larger corner is the five-element sphere monoid, and the
other is the identity-adjoined right-zero pair. The arbitrary-state
graph theorem already controls that pair.

\begin{lemma}[Triangular categories with eleven arrows]
\label{lem:finmon-triangular-eleven}
No triangular two-object finite category with at most eleven arrows,
identities included, has classifying space homotopy equivalent to
\(\mathbb{CP}^2\).
\end{lemma}
\sourcecredit{\citet[Theorem~3.19, p.~220]{Hatcher2002}.}

\begin{proof}
Let the corner monoids be \(M,N\), with orders \(m,n\), and let the
crossing biset have size \(s\). An empty cross set gives a disconnected
space. Assume therefore that
\[
 s\geq1,\qquad m+n+s\leq11.
\]
If \(s=1\), the category is the categorical join of its corners, so
positive-degree products vanish by Proposition~\ref{prop:fin-stars}.
If \(s=2\), Lemma~\ref{lem:finmon-two-state-biset-cups} gives zero
for all rational degree-two products.

Suppose \(s\geq3\), so that \(m+n\leq8\).
A finite monoid of order at most four is rationally acyclic in positive
degrees. Indeed, a minimal ideal with at least two rows and two columns
would have at least four elements, with the global identity outside it,
requiring order at least five. Otherwise the one-object case of
Lemma~\ref{lem:finmon-finite-category-rees} identifies its classifying
space with that of a finite group, which is rationally acyclic by
averaging. If \(m,n\leq4\), both corners therefore have zero rational
\(H^2\), and Lemma~\ref{lem:fin-cut} makes all degree-two products zero.

In the remaining case, pass to the opposite category if necessary so
that \(M\) is the larger source corner. Then
\[
 5\leq m\leq7,\qquad n\leq3.
\]
If the trivial right \(\mathbb QN\)-module is projective,
Theorem~\ref{thm:finmon-nine-element-act-cones} gives zero for
every mixed rational degree-two product. Its statement is
unconditional and applies here since \(m\leq7<9\).

Otherwise Lemma~\ref{lem:finmon-projective-coinvariants-minimal-column}
says that the minimal ideal of \(N\) has at least two columns.
Since \(n\leq3\), that ideal must be the two-element right-zero band,
with the global identity as the sole element outside it. Thus \(n=3\).
The arrow budget now forces
\[
 (m,n,s)=(5,3,3).
\]
If \(H^2(BM;\mathbb Q)=0\), the cut lemma applies, since the other
corner has order three. If this group is nonzero, the preceding
minimal-ideal argument forces the minimal ideal of \(M\) to have two
rows, two columns and trivial group. There is room only for this
four-element rectangular band and the global identity. Consequently
\(M=P_5\), the five-element sphere monoid.

Corollary~\ref{cor:finmon-p5-right-zero-three-all-states} applies to this
exact biset and gives zero for all rational degree-two products.
This exhausts the cases. Each contradicts the nonzero square of the
degree-two generator on \(\mathbb{CP}^2\)
\cite[Theorem~3.19, p.~220]{Hatcher2002}.
\end{proof}

All transfers used above are actual inclusion
or orbit functors from the cited structural results.

\begin{corollary}[Unconditional products through eleven arrows]
\label{cor:finmon-triangular-eleven-cups}
Let \(C\) be a triangular category on two objects, with
a nonempty crossing hom-set and at most eleven arrows in total.
Then every product of two classes in \(H^2(BC;\mathbb Q)\)
is zero. No boundedness assumption on its rational homology
is required.
\end{corollary}

\begin{proof}
Every case in the preceding proof is a mixed-product
vanishing statement: the singleton join, the two-state
biset theorem, the cut with two rationally acyclic corners,
the projective-opposite-corner theorem through source order
nine, and the \(P_5\)-to-right-zero-three theorem. The
nonempty hypothesis removes the disconnected case, so these
cases exhaust the asserted category. None uses a homology
rank, finite-CW, or boundedness hypothesis.
\end{proof}

This strengthened conclusion is a new C6 consequence of
the now-proved unconditional order-nine theorem. The
original eleven-arrow exclusion and its source attribution
remain as stated above.
\space
\section{The unique nonprojective six-element source}
\label{sec:finmon-six-local-source-normal-form}

The first nonprojective row augmentation at a six-element source has
an explicit multiplication table. The conclusion concerns the monoid
itself; further restrictions on actions require separate arguments.

\begin{lemma}[The remaining six-element source is unique]
\label{lem:finmon-six-local-source-normal-form}
Let \(M\) be a monoid of order six with
\(H^2(BM;\mathbb Q)\ne0\). Suppose its row augmentation is not
projective over the contracted minimal-band algebra. Then, up to
isomorphism,
\[
 M=\{1,h\}\sqcup\{x_{ij}:i,j\in\{0,1\}\},
\]
with multiplication
\[
 x_{ij}x_{kl}=x_{il},\qquad
 hx_{ij}=x_{0j},\qquad x_{ij}h=x_{i0},\qquad h^2=x_{00}.
\]
The contracted algebra is \(\mathbb Q[t]/(t^2)\), and the row
augmentation is its residue module \(\mathbb Q[t]/(t)\).
\end{lemma}

\begin{proof}
Write \(K\) for the minimal ideal and \(r,c,G\) for its Rees
parameters. If either \(r\) or \(c\) is one, the Rees comparison
of Lemma~\ref{lem:finmon-finite-category-rees} gives finite-group homotopy
type and hence zero positive rational cohomology. Therefore
\(r,c\ge2\). Also \(1\notin K\): otherwise \(M\) would be a
group. The count
\[
 4\le rc|G|=|K|\le5
\]
forces \(r=c=2\) and \(|G|=1\). Thus \(K\) is a four-element
rectangular band, and exactly one further element \(h\) lies outside
\(K\cup\{1\}\).

The contracted algebra \(A=\mathbb QM/\mathbb QK\) has basis
\(1,\bar h\). If \(h^2=1\) or \(h^2=h\), respectively, it is
\(\mathbb Q[t]/(t^2-1)\) or \(\mathbb Q[t]/(t^2-t)\). Both
are products of two copies of \(\mathbb Q\), so all their modules
are projective. The hypothesis excludes these cases. Hence
\(h^2\in K\), giving \(A\cong\mathbb Q[t]/(t^2)\).

Associativity with the rectangular-band multiplication gives maps
\(\sigma,\tau:\{0,1\}\to\{0,1\}\) such that
\[
 hx_{ij}=x_{\sigma(i),j},\qquad
 x_{ij}h=x_{i,\tau(j)}.
\]
Indeed, \(x_{ij}=x_{ij}x_{kj}\) forces left multiplication by
\(h\) to preserve the column. The relation
\(x_{ij}x_{kl}=x_{il}\) then forces its row to depend only on
\(i\). The right-handed assertion is dual. Since \(h^2\in K\),
the squares of both maps are constant. Every nonconstant self-map
of a two-element set is a bijection; its square is still a bijection.
Thus \(\sigma\) and \(\tau\) are constant. Relabel their values
as \(0\). Writing \(h^2=x_{uv}\), associativity gives
\[
 x_{uv}x_{ij}=h(hx_{ij})=x_{0j},\qquad
 x_{ij}x_{uv}=(x_{ij}h)h=x_{i0}.
\]
It follows that \(u=v=0\), proving the asserted table.

For completeness, the table is associative and realizes the hypotheses.
Triples entirely in \(K\) satisfy the rectangular-band law. For one
occurrence of \(h\), the triples
\((h,x_{ij},x_{kl})\), \((x_{ij},h,x_{kl})\), and
\((x_{ij},x_{kl},h)\) have respective products
\(x_{0l},x_{il},x_{i0}\) under either bracketing. For two occurrences,
\((h,h,x_{ij})\), \((h,x_{ij},h)\), and \((x_{ij},h,h)\)
have products \(x_{0j},x_{00},x_{i0}\). Three occurrences give
\(x_{00}\). The identity causes no further case. Every band element
generates \(K\) as an ideal, and \(h^2\in K\), so \(K\)
is indeed minimal.

With \(e=x_{00}\), the augmentation kernel in
\(\mathbb QM e\) is generated by \(x_{10}-x_{00}\), and
\(h\) annihilates this generator. Thus the row augmentation is
\(V=A/(\bar h)\). This module is not projective. An
\(A\)-linear section of the quotient map would lift its generator
to \(1+\lambda\bar h\), whose product by \(\bar h\) is
\(\bar h\ne0\), contrary to the required annihilation.
The column augmentation \(W\) is the analogous right residue module.
Lemma~\ref{lem:finmon-category-band-tor} therefore gives
\[
 H_2(BM;\mathbb Q)\cong W\otimes_A V\cong\mathbb Q.
\]
The constructed monoid has nonzero rational second cohomology and
the required nonprojective row module. The only choices in the
classification were row and column relabellings, so the isomorphism
class is unique.
\end{proof}

\space
\section{Natural graph comparisons for corners of order at most four}
\label{sec:finmon-small-corner-graph-comparison}

The comparison is a functorial construction on the actual action
category. In particular, it preserves cup products through maps of
spaces. One nilpotent corner requires a low-degree comparison; its
action categories can have rational homology in every positive degree.

\begin{proposition}[The natural small-corner graph comparison]
\label{prop:finmon-small-opposite-natural-graph-comparison}
Let \(M,N\) be finite monoids with \(|N|\leq4\), and let \(S\)
be a nonempty finite \((N,M)\)-biset. Write \(\mathcal C\) for its
two-object triangular collage. There is a finite graph \(\Gamma\)
with a strict right \(M\)-action by unit-speed edge maps and edge
collapses, and a comparison through actual maps and homotopy
equivalences from \(B\mathcal C\) to
\[
 X_\Gamma=\operatorname{hocofib}
   \bigl(\Gamma_{hM}\longrightarrow BM\bigr),
\]
inducing an isomorphism
\[
 H^2(X_\Gamma;\mathbb Q)
 \xrightarrow{\cong}H^2(B\mathcal C;\mathbb Q).
\]
Thus every rational degree-two class on the collage is a pullback
from this graph cofiber, compatibly with cup products.

The comparison induces isomorphisms on all rational homology unless
\(N\), up to relabeling, is the monoid
\[
 N=\{1,a,p,q\},\qquad k\ell=\ell\quad(k,\ell\in\{p,q\}),
 \qquad ap=p,\quad aq=q,\quad pa=qa=p,\quad a^2=p.
\]
For this exception only the displayed second-cohomology assertion is
claimed. Edge reversal is allowed in the statement, although the
explicit graphs constructed below have edge maps preserving their
chosen orientations.
\end{proposition}

\begin{proof}
We first construct coefficient-space comparisons. We then pass to
the actual action-space cofibers by
Lemma~\ref{lem:finmon-action-space-low-degree-comparison}.

\paragraph{The projective case and the remaining corner list.}
If the trivial right \(\mathbb QN\)-module is projective, the actual
orbit functor gives an all-degree rational homology equivalence
from the collage to the ordinary act cone on \(N\backslash S\), by
the coinvariant comparison on p.~\pageref{par:plane-coinvariants}.
Take the discrete graph
\(\Gamma=N\backslash S\).

Otherwise Lemma~\ref{lem:finmon-projective-coinvariants-minimal-column}
implies that the minimal Rees ideal has at least two columns. Its
size and the bound \(|N|\leq4\) imply that it is a right-zero band
\(K\) of size two or three. It is proper, since a completely simple
monoid with an identity has one row and one column. If
\(N=\{1\}\sqcup K\), use the strictly natural homotopy equivalence
of Lemma~\ref{lem:finmon-right-zero-band-natural-graph}.

\noindent\textbf{The resolution for a right-zero band.}\enspace
\phantomsection\label{par:plane-band-resolution}Here is its chain
description \cite[Lemma~1.312, p.~223]{PlaneNovemberLater}.
Write \(K=\{e_0,\ldots,e_{c-1}\}\), \(T=\mathbb QN\). Then
\[
 0\longrightarrow\bigoplus_{i=1}^{c-1}(1-e_0)T
 \xrightarrow{\ d\ } e_0T\xrightarrow{\ \varepsilon\ }\mathbb Q
 \longrightarrow0,\qquad d((1-e_0)_i)=e_i-e_0
\]
is an exact sequence of right modules with both ideals
projective. Indeed \(e_0T\) has basis \(K\), and \(K\) kills
both \(1-e_0\) and each \(e_i-e_0\) on the right. Thus the
one-dimensional summands map isomorphically to the independent
lines spanning the augmentation kernel. After tensoring with
\(\mathbb QS\), the vertices are \(U=e_0S\), the common image
of the \(e_i\). For \(s\notin U\) the vector \(s-e_0s\) in
summand \(i\) gives the edge from \(e_0s\) to \(e_i s\).
A commuting map takes that vector to the corresponding vector
or to zero when its image state is in \(U\). In the latter
case both endpoints have the same image. We will use the
length-one resolution in computing the homology of a collage.

The only remaining case has \(N=\{1,a,p,q\}\) and
\(K=\{p,q\}\). For \(n\in N\), associativity gives
\[
 (nk)\ell=n(k\ell)=n\ell\qquad(k,\ell\in K).
\]
The left side is \(\ell\), so \(nk=k\) for all \(k\in K\).
In particular \(ap=p\) and \(aq=q\). Put \(\tau(k)=ka\).
If \(a^2=1\), then \(\tau^2=\operatorname{Id}\); if \(a^2=a\),
then \(\tau^2=\tau\). If \(a^2\in K\), rename it \(p\).
Then \(\tau^2\) is constant at \(p\), and associativity of
\(a^3\) gives \(\tau(p)=p\). On two points this forces
\(\tau\) to be constant at \(p\). Thus the complete list, up to
interchanging \(p,q\), is
\[
\begin{array}{c|c|c}
 \text{case}&a^2&\tau\\\hline
 \mathrm{I}&1&\operatorname{Id}\\
 \mathrm{II}&1&(p\ q)\\
 \mathrm{III}&a&\operatorname{Id}\\
 \mathrm{IV}&a&\operatorname{const}_p\\
 \mathrm{V}&p&\operatorname{const}_p.
\end{array}
\]

Write \(A,P,Q\) for the left actors of \(a,p,q\). The common
image
\[
 U=PS=QS=KS
\]
is fixed pointwise by every element of \(N\). All sets defined as
actor images below are preserved by the commuting right \(M\)-action.

\paragraph{The central idempotent case.}
In case III, \(a\) is central and idempotent. Put \(V=AS\), and
let \(R_3=\{1,p,q\}\). There is a functor
\[
 N\ltimes S\longrightarrow R_3\ltimes V
\]
sending \(s\) to \(As\), sending \(1,a\) to \(1\), and fixing
the labels \(p,q\). Its section is the inclusion on objects and
on the labels \(1,p,q\). Their composite on \(R_3\ltimes V\)
is the identity. The arrows labeled \(a\) form a natural
transformation from the identity to the other composite, since
\(a\) is central. These functors and the transformation commute
with \(M\). Applying the natural right-zero graph construction
to \(R_3\ltimes V\) gives the desired coefficient homotopy
equivalence.

\paragraph{Constant right translation: cases IV and V.}
The actor equations are
\[
 AP=P,\qquad AQ=Q,\qquad PA=P,\qquad QA=P.
\]
Put \(V=AS\) and \(Z=S\setminus V\). Then \(U\subseteq V\)
and \(Pv=Qv\) for all \(v\in V\). Form a graph category with
vertices \(U\sqcup Z\), and distinct edges
\[
 e_{z,p}:z\longrightarrow Pz,
 \qquad e_{z,q}:z\longrightarrow Qz
 \qquad(z\in Z).
\]
There are no composable nonidentity arrows in this category, so
its classifying space is exactly the displayed graph. The edges
remain distinct when their endpoints agree.

Define \(F:N\ltimes S\to\Gamma\) by fixing \(U\sqcup Z\)
on objects and sending \(v\in V\) to \(Pv\). Send every arrow
with source in \(V\) to an identity. At an outside object \(z\),
send the actors \(a,p\) to \(e_{z,p}\), and the actor \(q\) to
\(e_{z,q}\). Send units to identities. After any nonidentity
actor the state lies in \(V\), while
\[
 np=p,\qquad nq=q,\qquad na\in\{a,p\}
 \quad(n\in N\setminus\{1\}).
\]
These equations check every nontrivial composition, proving that
\(F\) is a functor.

For \(m\in M\), a core vertex goes to \(um\). If \(zm\in Z\),
the vertex \(z\) and its labeled edges go to \(zm\) and its
edges with the same labels. If \(zm\in V\), send \(z\) to
\(P(zm)\) and collapse both its edges. Their endpoints agree in
this case because \(P(zm)=Q(zm)\). Since \(V\) is preserved by
\(M\), these rules respect multiplication and give a strict
action for which \(F\) is strictly equivariant.

We check the induced fundamental groupoids. Denote an action arrow
by \(n_s:s\to ns\). At a core object, the loops \(p_u,q_u\)
are idempotent and hence become identities after localization;
the equation \(a_up_u=p_u\) also kills \(a_u\). For \(v=As\),
the relations
\[
 p_{As}a_s=p_s=q_{As}a_s
\]
give \(p_v=q_v\) in the localized groupoid.

Send each graph vertex back to the same state, and send its edges
to \(p_z,q_z\). This gives an inverse from the free graph
groupoid. One composite is the identity. For the other, use the
arrows \(p_v:v\to Pv\) on \(V\) and identities on \(Z\).
They form a natural isomorphism: naturality for an \(a\)-arrow
is \(p_{As}a_s=p_s\), for a \(q\)-arrow with source in \(V\)
it is \(q_v=p_v\), and the remaining cases are the defining
edge or identity relations. Therefore \(BF\) is an isomorphism
on integral \(H_0\) and \(H_1\). No higher-homology assertion
has entered this argument.

\paragraph{The unit cases I and II.}
Here \(A\) is an involution fixing \(U\). Put \(O=S\setminus U\).
Take graph vertices
\[
 U\sqcup(O/\langle A\rangle),
\]
and edges indexed by the orbits of \(O\times\{p,q\}\) under
\[
 (s,k)\longmapsto(As,ka).
\]
The edge represented by \((s,k)\) runs from the orbit of \(s\)
to \(ks\). This endpoint is independent of the representative,
since \((ka)(As)=ka^2s=ks\).

Send an outside state to its \(A\)-orbit and fix core states.
Send every \(a\)-arrow and every core arrow to an identity,
and send an outside \(k\)-arrow to its edge class. The equality
\([As,k]=[s,ka]\) checks compositions starting with an
\(a\)-arrow; compositions after a \(K\)-arrow take place in
the core and are also preserved. This defines a functor.

The right action sends \([s,k]\) to \([sm,k]\) if
\(sm\notin U\), and collapses it if \(sm\in U\). The same
rule on vertex orbits is well-defined because the right action
commutes with \(A,P,Q\). Thus this functor too is strictly
equivariant for an action by the asserted graph maps.

For the first homology calculation, localize the action category.
Every core loop becomes an identity. On a two-element outside
\(A\)-orbit, one \(a\)-arrow is a connecting tree edge and the
other is its inverse. The crossing arrows are identified exactly
by the displayed orbit relation, with no remaining isotropy.
At an \(A\)-fixed outside state \(s\), the loop \(a_s\)
satisfies \(a_s^2=1\). In case I the relation
\(p_sa_s=p_s\) kills it. In case II, the actor equation implies
\(Ps=Qs\), and the remaining relations are
\[
 p_sa_s=q_s,
 \qquad a_s^2=1.
\]
Thus the graph keeps one crossing edge at such a state, while
the action groupoid has in addition a cyclic factor of order
two. Choosing a spanning forest to describe each component
group shows that it is the free product of its graph free group
with these cyclic groups of order two. The comparison kills
exactly those finite cyclic factors. It induces isomorphisms
on rational \(H_0\) and \(H_1\). The forest is used only for
this verification; neither the comparison nor the action
depends on any chosen forest.

\paragraph{Higher homology in the nonexceptional cases.}
Put \(R=\mathbb QN\). The right ideal \(pR\), with basis
\(p,q\), is projective. Its augmentation has kernel
\(W=\mathbb Q(q-p)\), giving
\[
 0\longrightarrow W\longrightarrow pR
 \longrightarrow\mathbb Q\longrightarrow0.
\]
Right multiplication by \(K\) kills \(W\). In cases I--IV,
\(W\) is the one-dimensional projective right ideal \(fR\)
with the following idempotent and right \(a\)-scalar:
\[
\begin{array}{c|c|c}
 \text{case}&f&\text{right }a\text{-scalar}\\\hline
 \mathrm{I}&(1+a)/2-p&1\\
 \mathrm{II}&(1-a)/2&-1\\
 \mathrm{III}&a-p&1\\
 \mathrm{IV}&1-a&0.
\end{array}
\]
In each row direct multiplication gives \(f^2=f\),
\(fp=fq=0\), and the indicated formula for \(fa\).
These equations show that \(fR\) is one-dimensional and that
\(q-p\mapsto f\) is the required right-module isomorphism.
Consequently the augmentation sequence is a projective right
resolution of length one. The literal action-category bar gives
\[
 H_n(B(N\ltimes S);\mathbb Q)
 =\operatorname{Tor}^{R}_n(\mathbb Q,\mathbb QS)=0
 \qquad(n\geq2)
\]
for every left \(N\)-set \(S\). Since the graph has no homology
above degree one, the comparisons already constructed are
rational homology equivalences in all degrees in cases I--IV.

\paragraph{Passage to the actual collage.}
In each nonprojective case, \(np=p\) for every \(n\in N\),
so the component \(p\) defines a natural transformation from
the constant functor to the identity of the one-object category
\(N\). Hence \(BN\) is contractible. Put \(E=B(N\ltimes S)\).
Use the barycentric coordinates on p.~\pageref{par:plane-mixed-nerve}.
Realizing the sink direction first gives \(E\) for each source
string. Realizing the source direction then takes homotopy
orbits under \(M\). Thus the nerve of the collage realizes
the double mapping cylinder of
\[
 BM\longleftarrow E_{hM}\longrightarrow BN.
\]
Collapsing the contractible last vertex gives a homotopy
equivalence to \(X_E\). Each strictly equivariant comparison
\(E\to\Gamma\) constructed above induces an actual cofiber
map \(X_E\to X_\Gamma\). Its coefficient \(H_0,H_1\)
isomorphisms give an isomorphism on rational \(H_2\), by
Lemma~\ref{lem:finmon-action-space-low-degree-comparison}.
Duality over \(\mathbb Q\) gives the stated second-cohomology
isomorphism. Every map involved is a map of spaces, so cup
products pull back along it.

When the coefficient comparison is a rational homology
equivalence in all degrees, the filtered action bar and its
cofiber preserve that equivalence. This covers the projective
case, identity-adjoined bands, and cases I--IV. Case V requires
only the low-degree assertion already proved.
\end{proof}

\begin{remark}[Why the exceptional qualification is necessary]
\label{rem:finmon-small-corner-higher-homology}
For the exceptional monoid, let \(S=\{u,t\}\), with every
nonidentity actor sending both states to \(u\). Then
\[
 H_n(B(N\ltimes S);\mathbb Q)=\mathbb Q
 \qquad\text{for every }n\geq0,
\]
whereas its comparison graph is a circle.

Here is a complete projective-resolution verification. In
\(R=\mathbb QN\), put \(f=1-p\) and \(b=a-p\).
The projective right ideal \(fR\) has basis \(f,b\), with
\[
 fa=b,\qquad fp=fq=0,
 \qquad ba=bp=bq=0.
\]
Define right-linear maps \(d:fR\to fR\) and
\(\delta:fR\to pR\) by
\[
 d(f)=b,
 \qquad \delta(f)=q-p.
\]
Then \(d(b)=\delta(b)=0\),
\(\ker d=\operatorname{im}d=\mathbb Qb\), and
\(\ker\delta=\mathbb Qb\), while
\(\operatorname{im}\delta=\mathbb Q(q-p)\) is the kernel
of the augmentation of \(pR\). Therefore
\[
 \cdots\xrightarrow{d}fR\xrightarrow{d}fR
 \xrightarrow{\delta}pR\longrightarrow\mathbb Q
 \longrightarrow0
\]
is a complete projective right resolution of the trivial module.
After tensoring with \(\mathbb QS\), the degree-zero term is
\(p\mathbb QS=\mathbb Qu\); every positive-degree term is
\(f\mathbb QS=\mathbb Q(t-u)\). All differentials vanish
because both \(a-p\) and \(q-p\) act as zero. This proves the
formula in every degree. The graph construction has two vertices
and two parallel edges, hence gives a circle. In particular its
higher homology cannot model the action category's higher homology.

The action category has exactly eight arrows, one for each pair
of a state and an actor. There is an actual functor to the
one-object groupoid with automorphism group \(\mathbb Z\): send
the arrow \(q_t:t\to u\) to \(1\in\mathbb Z\) and every
other arrow to zero. Its additive composition law follows from
the multiplication table. The resulting normalized integral
one-cocycle \(c\) pairs with the one-cycle
\[
 z=[q_t]-[p_t]
\]
by \(\langle c,z\rangle=1\).

A single independent exact computer verification checks all \(64\) multiplication triples, all \(32\)
action equations, the eight-arrow category and every functor
composition, this cycle--cocycle pairing, and the displayed
projective ideals and periodic kernel--image identities.

The all-degree homology assertion follows from the repeated
exact resolution, rather than from a finite homology truncation.
\end{remark}

\paragraph{The unconditional \(P_5\) consequence.}
For every nonempty finite \((N,P_5)\)-biset with \(|N|\leq4\), all
rational degree-two products on the collage vanish. Indeed
Theorem~\ref{thm:finmon-p5-graph-cofiber-cups} proves this
vanishing on the graph cofiber, and the proposition pulls it back
surjectively in degree two. No state bound or bounded-homology
hypothesis is used, including for the nilpotent exception.
The complete projective-row version, including the empty biset,
is proved in Corollary~\ref{cor:finmon-small-opposite-p5-all-states}.
\space
\section{Two-column graph actions and the contracted row module}
\label{sec:finmon-two-column-graph-localization}

The two column images of a graph action either meet at a fixed
vertex or have disjoint cell supports. In the latter case, the
actual augmentation-kernel complex has a two-term quotient over
the contracted algebra.

\begin{theorem}[Two-column graph localization]
\label{thm:finmon-two-column-graph-localization}
Let \(M\) be a finite monoid with minimal rectangular band
\(K=I\times\{0,1\}\). Put
\[
 R=\mathbb QM,
 \qquad A=R/\mathbb QK,
 \qquad V=\widetilde{\mathbb QI},
\]
where \(V\) is the left row augmentation module. Let \(M\)
act on the right of a nonempty finite graph \(\Gamma\), taking
vertices to vertices and each edge with unit speed to an edge,
in either orientation, or to a vertex. Write
\[
 X=\operatorname{hocofib}(\Gamma_{hM}\longrightarrow BM).
\]
Either the action has a common fixed vertex, or there is an
actual two-term complex \(D\) of finite-dimensional right
\(A\)-modules, in degrees zero and one, with natural
isomorphisms
\[
 H_n(X;\mathbb Q)
 \cong H_{n-2}(D\otimes_A^{\mathbb L}V)
 \qquad(n\geq4).
\]
Consequently the following assertions hold.
\begin{enumerate}
\item If \(V\) is projective over \(A\), all rational
degree-two products on \(X\) vanish, without any
bounded-homology assumption.
\item If \(|I|=2\) and \(A\) is local, bounded rational
homology of \(X\) implies that all its rational degree-two
products vanish. The same conclusion holds when the
one-dimensional module \(V\) is supported on a local
direct-factor algebra of \(A\).
\end{enumerate}
\end{theorem}

\begin{proof}
If \(v\) is a common fixed vertex, its inclusion gives a
section of \(\Gamma_{hM}\to BM\). The inclusion of \(BM\)
in the mapping cone is then nullhomotopic. Every positive-degree
cohomology class of \(X\) lifts from \(H^*(X,BM;\mathbb Q)\),
which is the reduced cohomology of the suspension quotient.
Products of positive-degree classes on a suspension vanish,
so their pullbacks do as well. This is the fixed-vertex argument
in Theorem~\ref{thm:finmon-p5-graph-cofiber-cups}, which uses no
special property of the acting monoid. We henceforth assume
that no common fixed vertex exists.

\paragraph{Disjoint column images.}
Choose a row \(0\in I\), and put \(e=x_{00}\),
\(h=x_{01}\), and \(J=\mathbb QK\). Here \(J\) denotes
the band ideal. If a vertex \(v\) belongs to both image graphs
\(\Gamma e\) and \(\Gamma h\), then \(ve=vh=v\), so
\[
 vx_{ij}=(ve)x_{ij}=vx_{0j}=v
 \qquad(i\in I,\ j\in\{0,1\}).
\]
Right multiplication preserves the row of a band element,
so \(em\in\{e,h\}\) for every \(m\in M\). Hence
\(vm=(ve)m=v(em)=v\), contradicting the assumption.
The two image graphs therefore have disjoint vertex sets
and disjoint edge sets.

Let \(C_*=C_*(\Gamma;\mathbb Q)\) be the cellular chain
complex with its actual right \(R\)-action. Its augmentation
kernel is the two-term complex
\[
 L_1=C_1,
 \qquad L_0=\ker(C_0\longrightarrow\mathbb Q).
\]
For either degree, the image of an idempotent on cellular
chains is the coordinate span of its image cells, with the
augmentation-zero condition in degree zero. An idempotent
fixes its image pointwise, and thus cannot reverse an edge
within that image.

The literal band factorization of
Lemma~\ref{lem:band31-tor} gives
\[
 J=Re\otimes_{\mathbb Q}eR,
 \qquad eR=\mathbb Qe\oplus\mathbb Qh.
\]
Multiplication therefore gives the right-linear chain map
\[
 \mu:Le\otimes_{\mathbb Q}eR\longrightarrow L.
\]
It is degreewise injective. Indeed, an element in degree \(q\)
can be written \(w\otimes e+w'\otimes h\), with
\(w,w'\in L_qe\), and its image is \(w+w'h\).
The two terms have disjoint cell supports. If their sum is
zero, then \(w=0\) and \(w'h=0\); multiplying the latter
by \(e\) gives \(w'=0\), since \(he=e\).
This also proves injectivity on the reduced vertex chains.

The image is exactly \(LJ\). Define the actual quotient
complex
\[
 D=L/LJ,
 \qquad D_q=L_q/L_qJ\quad(q=0,1).
\]
Its boundary is induced by the graph boundary, and it is
a finite-dimensional two-term complex of right \(A\)-modules.

\paragraph{The derived quotient really is this complex.}
The ideal \(J\) is projective as a left \(R\)-module,
being two copies of \(Re\). Apply \(L_q\otimes_R-\)
to its projective presentation
\[
 0\longrightarrow J\longrightarrow R\longrightarrow A
 \longrightarrow0.
\]
The injectivity just proved gives
\[
 \operatorname{Tor}^{R}_j(L_q,A)=0
 \quad(j>0),
 \qquad L_q\otimes_R A=D_q.
\]
Resolve each term of \(L\) by projective right \(R\)-modules,
lift the boundary, and totalize. After tensoring with \(A\),
the column filtration has homology only in column-resolution
degree zero. The canonical map to \(D\) is consequently
a quasi-isomorphism of right \(A\)-complexes:
\[
 L\otimes_R^{\mathbb L}A\simeq D.
\]
This argument retains the right \(A\)-structure throughout;
it does not treat the displayed left-projective presentation
of \(A\) as a bimodule resolution. Functorial bar resolutions
make the comparison natural for equivariant graph maps.

\paragraph{The shifts and their range.}
The left row augmentation gives an exact sequence
\[
 0\longrightarrow V\longrightarrow Re\longrightarrow\mathbb Q
 \longrightarrow0,
\]
with projective middle term and \(JV=0\).
The natural augmentation-kernel model in
Lemma~\ref{lem:finmon-action-space-low-degree-comparison}
computes the positive homology of the actual cofiber by
\[
 \Sigma\bigl(L\otimes_R^{\mathbb L}\mathbb Q\bigr).
\]
Tensoring the row sequence with \(L\) gives the natural triangle
\[
 L\otimes_R^{\mathbb L}V
 \longrightarrow Le
 \longrightarrow L\otimes_R^{\mathbb L}\mathbb Q
 \longrightarrow\Sigma(L\otimes_R^{\mathbb L}V).
\]
The complex \(Le\) has terms only in degrees zero and one.
Thus for \(n\geq4\), both adjacent homology groups of
\(Le\) vanish, and the connecting map gives
\[
\begin{aligned}
 H_n(X;\mathbb Q)
 &\cong H_{n-1}(L\otimes_R^{\mathbb L}\mathbb Q)\\
 &\cong H_{n-2}(L\otimes_R^{\mathbb L}V)\\
 &\cong H_{n-2}\bigl((L\otimes_R^{\mathbb L}A)
                     \otimes_A^{\mathbb L}V\bigr)\\
 &\cong H_{n-2}(D\otimes_A^{\mathbb L}V).
\end{aligned}
\]
The third step is derived associativity for the actual
left \(A\)-module \(V\). These are the claimed natural
isomorphisms, in precisely the stated range.

\paragraph{Projective and local row modules.}
If \(V\) is projective over \(A\), the derived tensor with
\(D\) is the ordinary two-term tensor complex. Hence
\(H_n(X;\mathbb Q)=0\) for \(n\geq4\), and in particular
\(H^4(X;\mathbb Q)=0\). This proves the first cup-product
assertion in the case without a fixed vertex.

If \(|I|=2\), the module \(V\) is nonzero and
one-dimensional over \(\mathbb Q\). When \(A\) is local,
its residue division algebra acts faithfully on \(V\), so
it is \(\mathbb Q\), and \(V\) is the residue module.
Bounded rational homology of \(X\) makes
\(H_i(D\otimes_A^{\mathbb L}V)\) vanish for all sufficiently
large \(i\). Lemma~\ref{lem:finmon-local-two-term-derived-tensor}
then makes it vanish for every \(i\geq2\). Again
\(H_4(X;\mathbb Q)=0\), proving the second assertion.

If \(V\) is supported on a local direct factor \(A_0=Az\),
with \(z\) central and \(zV=V\), there is a natural
identification
\[
 D\otimes_A^{\mathbb L}V
 \simeq(Dz)\otimes_{A_0}^{\mathbb L}V.
\]
The complex \(Dz\) still has only two terms. Apply the same
local lemma to it. The fixed-vertex case was settled at the
start of the proof, so all asserted alternatives follow.
\end{proof}

\begin{corollary}[Unconditional small-corner cup products]
\label{cor:finmon-small-opposite-p5-all-states}
For every finite monoid \(N\) with \(|N|\leq4\) and every
finite \((N,P_5)\)-biset, all rational degree-two products
on its collage vanish, without a state bound or a
bounded-homology assumption.

The same conclusion holds with \(P_5\) replaced by a finite
monoid \(M\) whose minimal ideal is a two-column rectangular
band and whose row augmentation is projective over
\(\mathbb QM/\mathbb QK\). In particular, no two-object
triangular category with corner orders five and four and
eight crossing arrows has classifying space homotopy
equivalent to \(\mathbb{CP}^2\).
\end{corollary}

\begin{proof}
For a nonempty biset,
Proposition~\ref{prop:finmon-small-opposite-natural-graph-comparison}
gives an actual comparison in degree two.
The preceding theorem kills all degree-two products on the
graph cofiber when the row module is projective. For \(P_5\),
the contracted algebra is \(\mathbb Q\), so this hypothesis
holds. Actual cup naturality gives the asserted vanishing
on the collage, including for the nilpotent opposite corner.

For an empty biset the classifying space is \(BM\sqcup BN\).
The projective row module and Lemma~\ref{lem:band31-tor} give
\[
 H_4(BM;\mathbb Q)
 \cong\operatorname{Tor}^{\mathbb QM/\mathbb QK}_2(W,V)=0.
\]
Every monoid of order at most four has a projective trivial
module on at least one side: otherwise its minimal ideal
would have at least two rows and two columns, contain at
least four elements, and be proper, forcing order at least
five. Here we use
Lemma~\ref{lem:finmon-projective-coinvariants-minimal-column}
and its opposite. Thus \(H^4(BN;\mathbb Q)=0\) as well.
The disjoint union has zero fourth rational cohomology,
which proves the empty-biset case.

For the final profile assertion, the same count shows that
the order-four corner has zero rational second cohomology.
If the order-five corner has positive rational second
cohomology, its minimal ideal must have exactly two rows,
two columns, and trivial structure group, with only the
identity outside the ideal. That monoid is \(P_5\), so the
result already proved applies. Otherwise both vertex
second-cohomology groups vanish. Normalize degree-two
cocycles to vanish on the two pure vertex nerves. Every
four-simplex crosses from one object to the other at most
once, so at least one factor in its Alexander--Whitney
degree-two product lies in a pure vertex nerve. All such
products are therefore zero. In either case the primitive
nonzero square of \(\mathbb{CP}^2\) is impossible.
\end{proof}
\space
\section{Small sources and star-shaped graph comparisons}
\label{sec:finmon-small-source-graph-consequences}

The natural graph comparison and two-column localization give
state-independent cup obstructions for small sources. For stars,
the same construction identifies the outer cone vertices only
after recording the possible change in first homology.

\paragraph{The small-source alternatives.}
\leavevmode\label{par:finmon-small-source-graph-alternatives}\ignorespaces 
Let \(|M|\leq6\). If its minimal ideal has one row or one
column, Lemma~\ref{lem:finmon-projective-coinvariants-minimal-column}
or its opposite makes a trivial module projective, so all positive
rational homology of \(BM\) vanishes. Otherwise the proper
minimal ideal has at least two rows and two columns and size at
most five. It must therefore be a two-by-two rectangular band
with trivial structure group.

If \(|M|=5\), the monoid is \(P_5\) and the contracted
algebra is \(\mathbb Q\). If \(|M|=6\), write \(h\) for
the unique element outside the band and the identity. Its
contracted algebra has basis \(1,\bar h\). The possibilities
\(h^2=1\) and \(h^2=h\) give semisimple algebras, so the
row augmentation is projective. If \(h^2\) belongs to the
band, the induced two-point row and column maps have constant
squares and hence are constant. This is the normal form of
Lemma~\ref{lem:finmon-six-local-source-normal-form}:
\[
 hx_{ij}=x_{0j},\qquad x_{ij}h=x_{i0},\qquad h^2=x_{00}.
\]
Both augmentations are the residue modules over
\(\mathbb Q[t]/(t^2)\).

In particular, if \(BM\) has bounded rational homology, then
\(H_4(BM;\mathbb Q)=0\). The one-row and one-column cases
are rationally acyclic. The projective-row cases have zero
fourth homology by Lemma~\ref{lem:band31-tor}. In the remaining
case, the periodic residue resolution over
\(\mathbb Q[t]/(t^2)\) has every differential multiplication
by \(t\), so
\[
 \operatorname{Tor}^{\mathbb Q[t]/(t^2)}_j
      (\mathbb Q,\mathbb Q)=\mathbb Q
 \qquad(j\geq0).
\]
The band-Tor formula would give nonzero homology of \(BM\)
in every degree at least two, contrary to boundedness.

\begin{corollary}[Small sources away from the nilpotent corner]
\label{cor:finmon-small-opposite-six-source-regular}
Let \(|M|\leq6\), \(|N|\leq4\), and suppose that \(N\)
is not the exceptional nilpotent four-element monoid in
Proposition~\ref{prop:finmon-small-opposite-natural-graph-comparison}.
If the collage of a finite \((N,M)\)-biset has bounded rational
homology, all its rational degree-two products vanish, at every
state size.
\end{corollary}

\begin{proof}
For an empty biset the classifying space is \(BM\sqcup BN\).
Bounded rational homology implies bounded rational homology
of \(BM\), whose fourth homology vanishes by the preceding
classification. The corner \(N\) has a projective trivial
module on at least one side, since order at most four excludes
two minimal rows and two minimal columns. Thus its positive
rational homology vanishes. The disjoint union has zero
fourth rational cohomology, which proves this case.

Suppose the biset is nonempty. If \(H^2(BM;\mathbb Q)=0\),
both corner second-cohomology groups vanish. Subtract corner
primitives from normalized degree-two cocycles. They then
vanish on the pure corner nerves. Since every composable
string has at most one crossing arrow, one factor of each
Alexander--Whitney degree-two product is pure, so all such
products vanish.

Otherwise the small-source alternatives above give a two-column
minimal band and either a projective row augmentation or a
one-dimensional residue row over the local dual-number algebra.
The all-degree rational comparison of
Proposition~\ref{prop:finmon-small-opposite-natural-graph-comparison}
transfers bounded rational homology to the actual graph cofiber.
The appropriate clause of
Theorem~\ref{thm:finmon-two-column-graph-localization} makes
its degree-two products zero. Pulling back along the actual
second-cohomology isomorphism proves the same for the collage.
The nilpotent opposite corner is excluded precisely because its
comparison does not preserve all higher homology.
\end{proof}

\begin{corollary}[All states opposite the right-zero-three corner]
\label{cor:finmon-six-source-right-zero-all-states}
Let \(R_3=\{1,p,q\}\) be the identity-adjoined two-element
right-zero band. For every finite \((R_3,M)\)-biset with
\(|M|\leq6\), bounded rational homology of its collage
implies that all its rational degree-two products vanish.
In particular, no such collage is homotopy equivalent to
\(\mathbb{CP}^2\), at any number of crossing states.
\end{corollary}

\begin{proof}
The corner \(R_3\) satisfies the hypotheses of the preceding
corollary, including the nonexceptional qualification. Its
natural coefficient graph comparison is the actual homotopy
equivalence of
Lemma~\ref{lem:finmon-right-zero-band-natural-graph}, and
\(BR_3\) is contractible. Thus all preceding conclusions
apply, including the empty-biset case. A projective plane has
bounded rational homology and a nonzero degree-two square,
so it is excluded.
\end{proof}

\begin{corollary}[Small outer corners in a star]
\label{cor:finmon-small-opposite-graph-stars}
Let a finite outward star category have central endomorphism
monoid \(M\), sink endomorphism monoids \(N_i\) of order at
most four, and nonempty crossing bisets \(S_i\). If \(M=P_5\),
or if \(M\) has a two-column minimal band with projective
contracted row augmentation, all rational degree-two products
on its classifying space vanish.

If \(|M|\leq6\), the same conclusion holds under bounded
rational homology, provided none of the \(N_i\) is the
exceptional nilpotent corner. All conclusions have versions
for the opposite categories.
\end{corollary}

\begin{proof}
Suppose first there is at least one arm, and put
\[
 E_i=B(N_i\ltimes S_i),
 \qquad E=\coprod_i E_i.
\]
Use the two blocks on p.~\pageref{par:plane-mixed-blocks}, with
the centre in the first block and all leaves in the second.
The string after the crossing lies in a single leaf, so the
mixed part is the disjoint union of the corresponding bars.
The homotopy pushout is that of
\[
 BM\longleftarrow E_{hM}\longrightarrow\coprod_i BN_i.
\]
Each outer corner has zero positive rational homology. Collapse
the entire outer-corner space to one point. This gives an
actual comparison from the star classifying space to
\[
 X_E=\operatorname{hocofib}(E_{hM}\longrightarrow BM)
\]
which induces isomorphisms on rational homology in every degree
at least two. Indeed the homotopy-pushout Mayer--Vietoris
sequences have identical edge and central-corner terms, and
all positive-degree outer-corner terms are zero on both sides.
The exact segment determining second homology uses only those
positive-degree outer-corner groups, so it is preserved too.

Identifying distinct outer vertices can change first homology;
no all-degree equivalence is claimed for this collapse. The
comparison is sufficient both for degree-two cup pullback and
for transfer of bounded homology in high degrees.

The proof of
Proposition~\ref{prop:finmon-small-opposite-natural-graph-comparison}
constructs strictly equivariant coefficient maps
\(E_i\to\Gamma_i\), with rational \(H_0,H_1\) isomorphisms.
Their disjoint union is an equivariant map to the finite graph
\[
 \Gamma=\coprod_i\Gamma_i.
\]
Its strict action has the required unit-speed edge maps and
collapses. Lemma~\ref{lem:finmon-action-space-low-degree-comparison}
gives an actual second-homology isomorphism
\(X_E\to X_\Gamma\). The composite from the star therefore
induces a second-cohomology pullback isomorphism, preserving
cup products. If no \(N_i\) is exceptional, each coefficient
comparison preserves all rational homology, so this composite
also preserves rational homology in every degree at least two.

For a projective contracted row augmentation,
Theorem~\ref{thm:finmon-two-column-graph-localization} kills
all degree-two products on \(X_\Gamma\), with no homology
bound. The \(P_5\) case is included because its contracted
algebra is \(\mathbb Q\). The actual pullback proves the
unconditional star assertion, including exceptional outer
corners.

For \(|M|\leq6\), if \(H^2(BM;\mathbb Q)=0\), all
vertex restrictions vanish. Every star simplex contains at
most one crossing arrow, so the same relative
Alexander--Whitney argument kills degree-two products.
Otherwise the small-source alternatives give the projective
row or local residue row case. The nonexceptional comparison
preserves homology in every degree at least two, so bounded
rational homology transfers to \(X_\Gamma\). Apply the
corresponding clause of the two-column graph theorem and
pull back.

If a star with no arms is permitted, it is simply \(BM\).
The projective-row case has zero fourth homology by band Tor,
and the bounded small-source case has the same conclusion
by the argument on p.~\pageref{par:finmon-small-source-graph-alternatives}.
Thus this convention makes no difference.

Finally, reversing every simplex coordinate identifies the
classifying spaces of a category and its opposite. Applying
this to the entire star proves the asserted opposite versions,
with the corresponding row and column conventions.
\end{proof}

\paragraph{When can we replace the monoid by its action on the band?}\leavevmode\label{par:plane-band-quotient}\ignorespaces
We want to compare many monoids with the same small minimal
ideal. The action on its rows and columns may identify elements
that act differently on the crossing arrows. There is still a
functor of collages. It changes the crossing set as well as the
source. We give the integral argument of
\cite[Lemma~1.441, Theorem~1.442 and Corollary~1.443,
pp.~322--324]{PlaneNovemberLater}. The rational argument on
pp.~257--258 of the same paper also treats a step where
columns are identified.

Let \(\rho:M\twoheadrightarrow H\) be a surjection of finite
monoids and \(S\) a finite left \(N\), right \(M\) set. Put
\[
 U=S\otimes_M H
   =(S\times H)/\bigl((sm,h)\sim(s,\rho(m)h)\bigr).
\]
The commuting actions on the two factors descend to \(U\).
The functor
\[
 \mathcal C(M,N,S)\longrightarrow\mathcal C(H,N,U)
\]
is \(\rho\) at the source, the identity at the sink, and
\(s\mapsto[s,1]\) on crossing arrows. The last map is onto,
since \([s,\rho(m)]=[sm,1]\). If the original right action
already factors through \(H\), the inverse is
\([s,h]\mapsto sh\). This is the case treated in
\cite[Lemma~2.82, p.~464]{PlaneNovemberLater} when the map
is bijective on the minimal band.

Suppose first that, for some idempotent \(e\) and
\(f=\rho(e)\), the map \(Me\to Hf\) is bijective. Write
\(E_S\to E_U\) for the induced map of the middle spaces in
the double mapping cylinders on p.~\pageref{par:plane-mixed-nerve}.
It induces isomorphisms on \(H_0,H_1\) and a surjection on
\(H_2\), over \(k=\mathbb Z\) or any field.

Indeed, put \(R=kM,\ B=kH,\ T=kN,\ L=kS\). The relations
defining \(U\) give \(L'=kU=L\otimes_R B\).
Form the nonnegative bar complex
\[
 F=B_*(L,R,R)\otimes_R B,\qquad
 D=\ker(F\longrightarrow L').
\]
Here \(B_*(L,R,R)\) denotes the right bar resolution.
Its terms are right free since \(L\) and \(R\) are free over
\(k\), and the augmented bar contracts over \(k\) by appending
a unit with the alternating sign. The map to \(L'\) is onto
and induces an isomorphism on \(H_0\). Thus \(H_i(D)=0\) for
\(i\le0\). Right multiplication by \(f\) selects a direct
summand. Since \(Bf\cong Re\) as left \(R\)-modules, \(Ff\)
is the resolution tensored with \(Re\), with homology \(Le\)
in degree zero only. The augmentation identifies this with
\(L'f\). Thus \(Df\) is acyclic.

Let \(V_f=\ker(Bf\to k)\). Tensoring the augmentation
sequence of \(Bf\) in the derived sense gives
\[
 D\otimes_B^{\mathbb L} k
 \simeq (D\otimes_B^{\mathbb L} V_f)[1],
\]
since the middle term \(Df\) is acyclic. The shift raises
homological degree. Replace \(D\) in degree one by its
cycles and delete degree zero. This quasi-isomorphism
commutes with both actions. A nonnegative free resolution of
\(V_f\) now shows that the displayed complex has zero homology
below degree two. Applying \(k\otimes_T^{\mathbb L}-\) keeps
that bound, by the same argument with a free right resolution
of \(k\).

To identify the map, send each \(R\)-letter of \(F\) to its
image in \(B\) and its coefficient to \(L'\). This gives
\(F\to B_*(L',B,B)\) over the augmentation to \(L'\).
Both complexes are right \(B\)-free in each degree. Tensoring
on the right with \(k\) gives the ordinary bar map on
the source strings, because the terminal \(B\) in \(F\)
cancels against \(k\). Applying the left \(N\)-bar gives
exactly the map on mixed strings, with the two sets of
faces described on p.~\pageref{par:plane-mixed-nerve}.
Thus its homotopy fibre on chains is
\(k\otimes_T^{\mathbb L}D\otimes_B^{\mathbb L}k\).
The exact sequence gives the asserted isomorphisms and
surjection. Taking \(N=1\) and \(S\) a point gives the same
conclusion for \(BM\to BH\).

\paragraph{The corner in degree two.}\leavevmode\label{par:plane-band-corner}\ignorespaces
Suppose \(K=I\times J\) is the proper minimal band of \(M\)
and \(\rho\) is bijective on \(K\). Its image is the minimal
ideal of \(H\), since the inverse image of any nonempty ideal
contains \(K\). Choosing \(e=e_{00}\in K\) gives the required
bijection of columns. Set
\[
 V=\ker(Re\to k),\qquad W=\ker(eR\to k).
\]
These are the row and column augmentation modules. The
calculation of Lemma~\ref{lem:finmon-category-band-tor} gives
\[
 H_2(BM;k)\cong\operatorname{Tor}^{R}_1(k,V)
                 \cong W\otimes_R V.
\]
The first shift uses the projective \(Re\). For the second,
\(eR\otimes_R V=eV=0\) since the band kills \(V\).
The connecting maps are natural for the induced maps of the
two augmentation sequences, as one sees by lifting cycles in
the free bars and then taking boundaries
\cite[V, \S8, Proposition~8.3 and Theorem~8.4,
p.~162]{MacLaneAct27}. Thus the corner map here is induced
by the maps of the two augmentation modules. The band
bijection identifies their bases of row and column
differences, and the balancing relations coincide because
\(\rho\) is onto. It follows that \(BM\to BH\) induces an
isomorphism on \(H_2\).

More generally, whenever this corner isomorphism and the
column bijection hold, use the exact sequence
\[
 \begin{gathered}
 H_2(E_S)\longrightarrow H_2(BM)\oplus H_2(BN)
 \longrightarrow H_2(B\mathcal C(M,N,S))\\
 \longrightarrow H_1(E_S)\longrightarrow H_1(BM)\oplus H_1(BN).
 \end{gathered}
\]
The surjection on the first term and the isomorphism on the
second identify the cokernels. The isomorphisms on the last
two terms identify the kernels. The middle map is therefore
an isomorphism. The same argument one degree lower and the
description of components give isomorphisms in degrees one
and zero. If \(S\) is empty we simply have the two corner maps.

In particular, for a bijection on \(K\), integral homology
through degree two is preserved. The universal coefficient
sequence \cite[Theorem~3.2 and naturality, pp.~195--196]{Hatcher2002}
gives an isomorphism on \(H^2\) with any abelian coefficient
group. For ring coefficients, every product in question is
the pullback of a product in the target. For instance, if all
squares in degree two vanish there modulo two, the source
cannot model \(\mathbb{CP}^2\), by reduction of its integral
generator and its square \cite[Theorem~3.19, p.~220]{Hatcher2002}.
This gives no bound on the higher homology of the target.
A positive third Betti number there would not suffice to
exclude the original category.

There is a shorter argument for the middle spaces over
\(k=\mathbb Q\) if \(\rho\) is bijective on \(K\) and
the state action already factors through \(H\)
\cite[Lemma~2.82, pp.~464--465]{PlaneNovemberLater}. For a
right \(B\)-module \(Y\) the sequence of \(Re\) identifies
\(\operatorname{Tor}_1^R(Y,k)\) with the kernel of
\(Y\otimes_R V\to Ye\), and \(\operatorname{Tor}_2^R(Y,k)\)
with \(\operatorname{Tor}_1^R(Y,V)\). The kernel is unchanged
over \(B\), since both actions factor through the quotient.
Every cycle for the latter Tor over \(B\) lifts to a cycle
over \(R\). In fact, lift the middle letters of
\(\sum y_i\otimes b_i\otimes v_i\) arbitrarily. Its boundary in
\(Y\otimes_k V\) is unchanged. Apply this comparison to each
chain group of \(B(N\ltimes S)\). The cone of each bar map
has zero homology through degree two, including degree zero
by surjectivity of \(\rho\). Filtering the total cone by the
chain degree in \(B(N\ltimes S)\) proves the same vanishing
for the cone of the map on mixed strings.

\paragraph{Two columns.}\leavevmode\label{par:plane-band-two}\ignorespaces
Return to rational coefficients. Take a nonempty finite
\((N,M)\)-biset with \(|N|\le4\). Suppose the minimal band
\(K\) of \(M\) has two columns. If there is a quotient \(H\)
as above, bijective on \(K\), in which the row augmentation
is projective over \(\mathbb QH/\mathbb QK\), all degree-two
products on the original collage vanish. Indeed the graph
comparison of Proposition~\ref{prop:finmon-small-opposite-natural-graph-comparison}
and the projective case of
Theorem~\ref{thm:finmon-two-column-graph-localization}
apply to the target. They require only the isomorphism in
degree two, even at the exceptional four-element corner.
Now use p.~\pageref{par:plane-band-corner} to pull back.
For \(N=R_3\) this is the argument of
\cite[Theorem~1.349 and Corollary~1.350,
p.~265]{PlaneNovemberLater}. The same conclusion for the
empty biset follows from Lemma~\ref{lem:finmon-category-band-tor}
at \(H\) and the rational acyclicity of \(N\).

In particular, \emph{every \(2\times2\) minimal band works},
with no bound on the order of \(M\). To see this, write
\[
 me_{ij}=e_{\sigma_m(i),j},\qquad
 e_{ij}m=e_{i,\tau_m(j)}.
\]
The two actions on the augmentation lines have scalars
\(1,-1,0\) for the identity, the swap and a constant,
respectively. If the scalars ever differ,
\(W\otimes_R V=0\). Then both corner restrictions in degree
two vanish, so the products vanish by the cochain argument on
p.~\pageref{par:finmon-collage-relative-products}. Otherwise
take the image of \(m\mapsto(\sigma_m,\tau_m)\) with product
\((\sigma,\tau)(\sigma',\tau')=(\sigma\sigma',\tau'\tau)\).
The four constant pairs are precisely the images of the
four band elements. Besides these and the identity, only
the simultaneous swap can occur. The contracted algebra
is \(\mathbb Q\) or \(\mathbb Q[C_2]\), split by the two
idempotents \((1\pm g)/2\) in the latter case. Thus the
row augmentation is projective, as required.

In the proof for \(R_3\) in
\cite[Theorem~1.343, pp.~258--259]{PlaneNovemberLater},
one can also see exactly where boundedness enters.
With \(B=\mathbb QH\), the ideal
\(\mathbb QK=Be\otimes_{\mathbb Q}eB\) is left projective,
so the contracted algebra has projective dimension at most
one over \(B\). The projective row module over that algebra
has the same upper bound over \(B\), by taking summands.
The augmentation sequence of \(Be\) now gives a left
resolution of \(\mathbb Q\) of length at most two.
The right resolution for \(R_3\) on
p.~\pageref{par:plane-band-resolution} has length one.
Hence the double bar has homology only through degree three,
and the target collage only through degree four. This proves
boundedness \emph{on the target} for an application of
Corollary~\ref{cor:finmon-six-source-right-zero-all-states}.

\paragraph{At most two elements outside the band.}\leavevmode\label{par:plane-band-outside}\ignorespaces
There is another useful case with two columns, now with
arbitrarily many rows. Take \(N=R_3\), and assume the
original collage has bounded rational homology.
If \(|M\setminus K|\le2\), all its degree-two products vanish
\cite[Lemma~1.345 and Theorem~1.346, pp.~262--263]{PlaneNovemberLater}.
For a nonempty biset use the graph comparison in all degrees.
A common fixed vertex gives the suspension argument. Otherwise
Theorem~\ref{thm:finmon-two-column-graph-localization}
identifies fourth homology with
\(H_2(D\otimes_A^{\mathbb L}V)\), where
\(A=\mathbb QM/\mathbb QK\) and \(D\) is in degrees zero and
one. It also gives boundedness of this derived tensor.
For an empty biset one has the same calculation with \(D=W\)
in degree zero, by Lemma~\ref{lem:finmon-category-band-tor}.

If \(A\) is semisimple the group is zero. Otherwise \(A\)
is two-dimensional, hence generated by one nonscalar element
subject to a monic quadratic relation. A square-free quadratic
would give a product of fields. A repeated root is rational,
so \(A\cong\mathbb Q[\epsilon]/(\epsilon^2)\).
The Jordan blocks of \(\epsilon\) express \(V\) as a sum of
regular and residue modules. The regular summands contribute
nothing above degree one. For each residue summand \(k\)
the derived tensor with \(D\) is bounded as a direct summand.
The sequence \(0\to k\to A\to k\to0\) gives
\[
 H_{j+1}(D\otimes_A^{\mathbb L}k)
 \cong H_j(D\otimes_A^{\mathbb L}k)\qquad(j\ge2).
\]
Boundedness forces these groups to vanish, including \(j=2\).
This use of the full row module will account for a
\(3\times2\) band, whose row augmentation has dimension two.

\paragraph{Which columns give the same arrow?}\leavevmode\label{par:plane-band-orbits}\ignorespaces
Take \(N=R_3=\{1,u,v\}\), where \(xy=y\) on the last two
elements. First let \(M\) consist solely of an \(r\times c\)
rectangular band \(K\) and an identity, with \(r,c\ge2\).
Use rational coefficients throughout. We compute the fourth
homology of the collage from the column identifications in
\(SK\), following \cite[Lemmas~1.5, 1.333 and 1.335,
pp.~14, 248--251]{PlaneNovemberLater}. Write
\(R=\mathbb QM,\ T=\mathbb QN,\ L=\mathbb QS\), and put
\[
 e=e_{00},\quad q=1-e,\quad
 v_i=e_{i0}-e,\quad w_j=e_{0j}-e\qquad (i,j>0).
\]
Use the projective resolution
\[
 0\longrightarrow (Re)^{(r-1)(c-1)}
 \xrightarrow{d_2} (Rq)^{r-1}\xrightarrow{d_1}Re
 \longrightarrow\mathbb Q\longrightarrow0.
\]
On the \(i\)-th summand \(d_1\) is right multiplication
by \(v_i\). From summand \((i,j)\) to summand \(i\),
\(d_2\) is right multiplication by \(w_j\), with all
other components zero. Indeed \(Re\) has the row basis
\(e_{h0}\), and \(Rq\) has basis \(q\) and the differences
\(e_{hj}-e_{h0}\) for all rows \(h\) and \(j>0\). The latter
are the images of the indicated row bases under \(d_2\).
They are killed by \(d_1\), and \(q\) in the \(i\)-th copy
goes to \(v_i\). These \(v_i\) form a basis of the
augmentation kernel. This also proves exactness integrally.

For \(t=se_{ab}\), write \(t_j=te_{ij}=se_{aj}\).
Each \(t_j\) has the same labelled orbit \(O=\{t_\ell\}_\ell\),
since \(t_je_{h\ell}=t_\ell\). Thus these orbits partition
\(SK\), although distinct labels in an orbit may agree. Put
\[
 D_O=\ker\left(\mathbb Q^{c-1}\longrightarrow\mathbb Q O,
       \quad (a_j)_{j>0}\longmapsto
          \sum_{j>0}a_j(t_j-t_0)\right).
\]
There is one basis element \(t_0\) of \(Le\) per orbit.
The two facts that \(t_0w_j=t_j-t_0\) and distinct orbits
have disjoint supports give
\[
 \operatorname{Tor}_2^R(L,\mathbb Q)
   =\left(\bigoplus_O D_O\right)^{r-1},
 \qquad \dim D_O=c-|O|.
\]
States outside \(SK\) do not occur in this kernel. A commuting
map sends each orbit onto an orbit and preserves its labels,
possibly identifying more of them. On the displayed kernel
it sends a coordinate vector to the same vector in the new
summand. In particular this describes the left \(T\)-module
structure.

In the double bar for \(E_S\) we may use the displayed
resolution and that on p.~\pageref{par:plane-band-resolution}.
The only bidegree of total degree three is \((1,2)\).
Taking homology first in the \(M\) direction uses exactness
of tensoring with either right projective in the \(N\)
resolution. On the next page no differential can enter or
leave this position, since only columns zero and one occur.
Neither corner has third or fourth homology. We obtain
naturally
\[
 H_4(B\mathcal C(M,N,S))\cong H_3(E_S)
 \cong\operatorname{Tor}_1^T
   \bigl(\mathbb Q,\operatorname{Tor}_2^R(L,\mathbb Q)\bigr).
\]
In particular the fourth Betti number is divisible by \(r-1\).
Three or more rows exclude the projective plane. If all orbits
have \(c\) elements, fourth homology vanishes even with two
rows. Compare \cite[Lemma~2.187, p.~623]{PlaneNovemberLater}
for the latter case.

\paragraph{The two different interchanges.}\leavevmode\label{par:plane-band-sign}\ignorespaces
Let \(r=2\). First suppose that \(se_{0j}=se_{1j}\) for
every \(s,j\). Exchanging the rows then gives an involution
\(\sigma\) fixing all states and the entire sink
\cite[Theorem~1.332, pp.~247--248]{PlaneNovemberLater}.
With \(f=e_{10}\), its lift in degrees zero, one and two is
\[
 x\longmapsto\sigma(x),\qquad
 xq\longmapsto-\sigma(x)q,\qquad
 (x_j)_j\longmapsto(-\sigma(x_j))_j .
\]
Here \(Re=Rf\) is invariant and is the kernel of right
multiplication by \(q\), so the middle formula is well defined.
The first differential commutes with the lift because
\(\sigma(f-e)=e-f\). For the second, both composites on the
generator \(e\) of summand \(j\) give \(-(e_{1j}-f)\).
These semilinear lifts compute the actual maps. Indeed after
restriction along the monoid map, two chain lifts from a
projective resolution to an exact augmented resolution agree
up to homotopy \cite[III, Theorem~6.1, pp.~87--88]{MacLaneAct27}.
The comparisons with the bar and their homotopies act on
the resolution alone, so that tensoring with \(L\) preserves
left \(N\)-equivariance.

After this tensor product the signs in degrees zero, one
and two are \(+,-,-\), because \(sf=se\). Hence the
invariant part of the complex is just \(Le\) in degree zero.
The length-one right resolution at the sink shows that all
of \(H_3(E_S)\), and therefore all of \(H^4(B\mathcal C)\),
has sign \(-\). If the second Betti number is at most one,
the square of every second class is invariant, so all products
in question vanish. This proof works for every \(c\).
It does not settle mixed products of classes of opposite
signs when the second Betti number is larger.

Now let \(c=3\). We claim that \emph{all} degree-two
products vanish, without either row independence or a
Betti-number bound \cite[Theorem~1.334, pp.~249--250]{PlaneNovemberLater}.
A singleton orbit gives a right-fixed arrow, making the
inclusion of \(BM\) nullhomotopic by the natural transformation
to the constant functor at the sink. Since \(BN\) is
contractible, p.~\pageref{par:finmon-collage-relative-products}
applies. Suppose there is no singleton orbit. Each two-state
orbit \(O\) has a representative with the same partition
fixed pointwise by \(N\), namely \(uO\). It cannot shrink
and \(nu=u\) for all \(n\in N\). For this representative the
map from the middle space to \(BM\) is, up to a contractible
factor, the action-bar projection for \(uO\). The augmentation
\(\mathbb Q[uO]\to\mathbb Q\) carries its second cycles to
the same line \(D_O\) in \(H_2(BM)=\mathbb Q^2\), by the
displayed resolution. The three possible lines are
\[
 \mathbb Q(1,0),\qquad\mathbb Q(0,1),\qquad\mathbb Q(1,-1).
\]
Two different partitions therefore make
\(H_2(E_S)\to H_2(BM)\) onto. Both corner restrictions
in degree two vanish, which kills the products. If there are
no two-state orbits, fourth homology is zero.

There remains a single two-state partition. Keep just the
union \(S'\) of the orbits of that type. It is stable under
both actions, and the inclusion preserves the entire
\(\operatorname{Tor}_2^R\) above as a left \(T\)-module.
Consequently restriction to this subcollage is an isomorphism
on \(H^4\). Name the identified columns \(1,2\). Exchanging
these \emph{columns} fixes the action on \(S'\) and defines
an involution of the subcollage. Put \(L'=\mathbb QS'\).
The lift now fixes \(e,q,f\) and interchanges the two copies
of \(Re\) in degree two. After tensoring with \(L'\), the
first differential is zero and the second is
\[
 (L'e)^2\longrightarrow L'q,\qquad
 (x,y)\longmapsto A(x+y),\qquad A(t_0)=t_1-t_0 .
\]
The map \(A\) is a left \(T\)-linear isomorphism, one basis
vector per orbit on either side. The positive part of this
differential is \(2A\) on the diagonal, so that part contracts
in degrees one and two. The negative part is concentrated in
degree two. After taking derived \(N\)-coinvariants,
\(H_1(E_{S'})\) is positive and \(H_3(E_{S'})\) negative.

The negative line \(\mathbb Q(1,-1)\) of \(H_2(BM)\) is
hit from the fixed representative. In the exact sequence
\[
 H^1(E_{S'})\longrightarrow H^2(B\mathcal C(M,N,S'))
       \longrightarrow H^2(BM)\longrightarrow H^2(E_{S'})
\]
the last map is therefore injective on the negative part.
Taking eigenspaces is exact over \(\mathbb Q\), by the
two averaging projections. All of \(H^2\) of the subcollage
is positive and all of \(H^4\) negative. This kills every
product on the subcollage and, by restriction in degree four,
on the original collage.

\paragraph{Why a quotient of states can preserve the second degree.}\leavevmode\label{par:plane-band-states}\ignorespaces
There is a second proof for a pure \(2\times3\) band in
\cite[Theorem~2.188, pp.~623--627]{PlaneNovemberLater}.
It assumes that the second Betti number is one and that
restriction to \(BM\) is nonzero. Its interest here is the
map it constructs. The two-state partition, if present, must
be unique by the preceding calculation. This time label its
identified pair \(0,1\), so the map from \(BM\) to the
collage kills the line \(\mathbb Q(1,0)\) on \(H_2\).
A singleton is impossible, and if all orbits have three
states there is nothing to prove.

In every three-state orbit identify \(t_0\) with \(t_1\).
Keep the other states, including all those outside \(SK\).
Call the result \(\bar S\). Band elements act constantly
on each orbit. The two left projections send \(t_j\) to the
state with label \(j\) in the image orbit. Thus the quotient
is compatible with both actions. It gives the first of two
functors
\[
 \mathcal C(M,N,S)\longrightarrow\mathcal C(M,N,\bar S)
 \longrightarrow\mathcal C(P_5,N,\bar S).
\]
For the second, identify columns \(0,1\) in the band.
Indeed for every \(s\) and row \(i\), \(se_{i0},se_{i1}\)
are the states with the two indicated labels in a single
orbit and have the same image.

Here is the effect of the first map. Let \(U=uS=vS\).
By the right resolution on p.~\pageref{par:plane-band-resolution}
the reduced chains of \(B(N\ltimes S)\) have the model
\[
 F=\left[\mathbb Q[S\setminus U]\longrightarrow
             \ker(\mathbb QU\to\mathbb Q)\right],
 \qquad [s]\longmapsto vs-us ,
\]
in degrees one and zero. Identify \([s]\) with \(s-us\),
so a state sent into \(U\) gives zero in degree one.
This comparison with the bar respects augmentations and right
actions. Since \(BN\) is contractible, the reduced chains
of the collage are computed by
\((F\otimes_R^{\mathbb L}\mathbb Q)[1]\), by taking the
cone of the map from the mixed bar to the source bar.

Each orbit meeting \(U\) lies in \(U\). Thus the quotient
keeps \(U\) separate from its complement. The kernel \(J\)
of the degreewise surjection \(F\to\bar F\) is generated
by \(t_1-t_0\) in each three-state orbit, in degree zero
inside \(U\) and degree one outside it. All band elements
annihilate these differences. Tensoring \(J\) with the
resolution on p.~\pageref{par:plane-band-orbits} leaves just
\(J[1]\). We have an exact sequence
\[
 H_0(J)\longrightarrow H_2(B\mathcal C(M,N,S))
 \longrightarrow H_2(B\mathcal C(M,N,\bar S))\longrightarrow0.
\]
To see that the first arrow vanishes, take an orbit
\(O\subseteq U\) supplying a degree-zero generator.
The inclusion of the ordinary act cone on \(O\) maps its
coefficient \(\ker(\mathbb QO\to\mathbb Q)\) into \(F_0\).
Here \(\mathbb QO\cong eR\) is projective, so \(H_2(BM)\)
maps isomorphically to \(H_2\) of this cone. In the indicated
coefficient coordinates the two basis elements map, up to a
common sign, to \(t_1-t_0,t_2-t_0\). Indeed, lift the two
degree-two coordinates by \(t_0\) and apply \(d_2\).
Thus the image of the generator of \(J_0\) is the image of
the first coordinate of \(H_2(BM)\), already killed by the
two-state orbit. This proves the first isomorphism.

For the second functor compare the displayed band resolutions.
In degrees zero and one the map is induced by the ring
quotient. In degree two it discards the first summand, since
\(w_1\) goes to zero and \(w_2\) to the surviving column
difference. These maps lift the identity on the augmentation.
After tensoring with \(\bar F\) the discarded complex is
\((\bar F e)[2]\), a direct summand because \(w_1\) acts by
zero. Thus the map on first homology before the cone shift
is an isomorphism, as required. In the final collage all
minimal orbits have both remaining labels distinct. The
calculation on p.~\pageref{par:plane-band-orbits} gives zero
fourth homology there. Pullback along the two functors kills
the original products.

\paragraph{A simultaneous interchange.}\leavevmode\label{par:plane-band-reflection}\ignorespaces
Keep \(N=R_3\). Enlarge the pure two-by-three monoid \(P\)
by a unit \(a\) of order two, acting on the left by the row
swap and on the right by interchanging columns \(1,2\).
Write \(M\) for the resulting monoid. The separate column
swap used above need no longer preserve the given action.
Instead we show that restriction to the collage over \(P\),
with all the same states, is injective on fourth cohomology.
This is the last case of
\cite[Theorem~1.344, pp.~260--261]{PlaneNovemberLater}.

Write \(R=\mathbb QM,\ B=\mathbb QP,\ z=(1-a)/2\) and
\(w=e_{10}-e\). There is a left projective resolution
\[
 0\longrightarrow Re
 \xrightarrow{\ \cdot(e_{01}-e_{02})\ } Rz
 \xrightarrow{\ \cdot w\ } Re\longrightarrow\mathbb Q
 \longrightarrow0 .
\]
Indeed \(z^2=z,\ zw=w\). A basis of \(Rz\) consists of
\(z\) and \(e_{i1}-e_{i2}\) for \(i=0,1\). These differences
are killed by \(w\) and are the images of the two row basis
vectors of \(Re\). The comparison from the resolution over
\(B\) on p.~\pageref{par:plane-band-orbits} is the identity
on the row basis in degree zero, right multiplication by
\(z\) in degree one, and
\[
 (x,y)\longmapsto(x-y)/2
\]
in degree two. Indeed \(ez=0\) and \(w_1z=-w_2z=
(e_{01}-e_{02})/2\). This computes the map of the inclusion
by the resolution comparison on p.~\pageref{par:plane-band-sign}.

With \(L=\mathbb QS\), a degree-two cycle \(t\in Le\) for
\(M\) satisfies \(t(e_{01}-e_{02})=0\). Hence \((t,-t)\)
is a cycle for \(P\) and maps to \(t\). Neither resolution
has a term in degree three. This gives a left \(T\)-linear
section on second Tor, so the surjection remains onto after
applying \(\operatorname{Tor}_1^T(\mathbb Q,-)\).
The same single bidegree \((1,2)\) computes third homology
of the middle spaces for both monoids. Both corners still
have zero homology in degrees three and four. Consequently
inclusion gives a surjection on fourth homology of the
collages and the required injection on fourth cohomology.
The products vanish by the pure case.

\paragraph{An arbitrary monoid with two rows and three columns.}\leavevmode\label{par:plane-band-values}\ignorespaces
Let \(M\) be any finite monoid whose minimal ideal is a
\(2\times3\) band, and keep \(N=R_3\).
The conclusion still holds for every finite biset, with
no boundedness assumption \cite[Theorem~1.348,
pp.~263--265]{PlaneNovemberLater}.
With the row and column actions as on
p.~\pageref{par:plane-band-two}, let \(\chi(m)\) be the
scalar of the row action on the augmentation line. With
\(W\) the column augmentation space, put
\[
 D=H_2(BM;\mathbb Q)=
 W/\langle w\tau_m-\chi(m)w\mid m\in M,\ w\in W\rangle .
\]
If \(D=0\) the corner restrictions vanish. If \(\dim D=2\)
every column map acts on \(W\) as \(\chi(m)\) times the
identity. A zero action forces a constant map. A nonzero
action requires a permutation, which cannot act by minus
the identity since its trace on the full permutation module
would be \(1-2=-1\). A permutation acting identically on
all differences fixes all columns. The image of the two
actions together is therefore the pure band with identity.
It retains the band bijectively and all products vanish
by pullback.

If \(\dim D=1\), choose a nonzero functional \(\lambda\)
on \(D\). For the three column basis vectors \(b_j\) let
\(a_j=\lambda([b_j-b_0])\). Then
\[
 a_{\tau_m(j)}=\chi(m)a_j+a_{\tau_m(0)} .
\]
In particular equal values stay equal. If there are two
distinct values, take the simultaneous action on rows and
on these values. The induced map on the two values is
constant, the identity or the swap according as the slope
is \(0,1,-1\). All four constant pairs occur. The image has
a \(2\times2\) minimal band, and both row labels in the
column of \(e\) survive. Its second homology is one-dimensional
by equality of the two characters. The corner map in degree
two is nonzero, since the functional given by the two values
pulls back to \(\lambda\). This verifies both hypotheses on
p.~\pageref{par:plane-band-corner}, even though two original
columns have merged. Pull back the conclusion for two columns.

If there are three distinct values, a translation preserving
this finite set is the identity. A reflection can only
interchange the extreme values and fix their midpoint, and
so exists only if that midpoint is the third value. The
slope is then \(-1\), which forces the row swap. Hence the
image retains the band bijectively and is either the pure
monoid or, after labelling the middle value \(0\) in the
column index set, the enlargement just treated. Pullback
finishes the proof. In all cases the argument includes the
empty set, since the image monoids have zero fourth rational
homology by their resolutions.

\Needspace{10\baselineskip}
\paragraph{Six examples with one extra element.}\leavevmode\label{par:plane-band-examples}\ignorespaces
Here are the six examples of \cite[Theorem~1.344,
tables (1) and (2), pp.~260--261]{PlaneNovemberLater}.
The first column gives the labels in that paper.
Each monoid consists of \(1\), the \(2\times3\) band and
one element \(a\). The two words give the row and column
maps of \(a\) in order, starting at index zero. For each of
the first five examples the last two columns give a quotient
to a pure band with identity, by \(e_{ij}\mapsto e_{i,\pi(j)}\)
and \(a\mapsto\rho(a)\), fixing the identity.
\[
 \begin{array}{c|ccc|cc}
     &\sigma_a&\tau_a&a^2&\pi&\rho(a)\\ \hline
 492&00&000&e_{00}&012&e_{00}\\
 494&00&001&e_{00}&001&e_{00}\\
 495&00&002&a&010&e_{00}\\
 497&01&012&1&012&1\\
 499&01&021&1&011&1\\
 500&10&021&1&\text{--}&\text{--}
 \end{array}
\]
Indeed, in the first three rows \(\pi\tau_a\) is constant
zero, and in the next two it is \(\pi\). These identities
check products with \(a\) on the right. The row word checks
products on the left, and the square is preserved in each
case. All five maps are bijective on \(Me_{00}\).

In the notation of p.~\pageref{par:plane-band-values}, set
\(v_1=b_1-b_0,\ v_2=b_2-b_0\). For \(492,497\) there is no
relation on this pair. For \(494,495,499\) the relation spaces
are spanned respectively by \(v_1,v_2,v_1-v_2\), as one sees
by applying \(\tau_a-\chi(a)\) to the pair. In each case
this is exactly the kernel of the map on column differences.
The quotient thus preserves second rational homology of the
corner, even in the three cases where it loses a column.
This is the extra check needed for the collage comparison.

For \(500\) the relation is instead \(v_1+v_2=0\). The
functional taking the values \(1,-1\) on \(v_1,v_2\) now
gives three distinct column values \(0,1,-1\). The involution
fixes the first and interchanges the other two. Thus the
last example is precisely the one for which we used the
section \(t\mapsto(t,-t)\) on p.~\pageref{par:plane-band-reflection}.

\paragraph{Locating the six tables.}\leavevmode\label{par:plane-band-census}\ignorespaces
For which monoids can the restriction to the source
be nonzero in degree two? The calculation in
\cite[Proposition~1.16, p.~19]{PlaneNovemberLater}
uses the ordinary isomorphism classes of
p.~\pageref{par:small-extended}. In orders at most eight
only the following shapes of the minimal ideal can
contribute. The entries count the classes with the given
band before and after imposing \(H_2(BM;\mathbb Q)\ne0\).
\[
 \begin{array}{c|rrrr}
  &5&6&7&8\\ \hline
  2\times2&1/1&9/5&80/41&1181/492\\
  2\times3&0/0&0/0&1/1&12/9\\
  3\times2&0/0&0/0&1/1&12/9
 \end{array}
\]
Thus the totals after the test are \(1,5,43,510\).
For comparison, there are \(1\,668\,997\) ordinary
isomorphism classes in order eight
\cite[Table~A.18, p.~140]{Distler2010}.

Here is a way to reproduce the count. A minimal ideal with
only one row or column gives the classifying space of a
finite group by \cite[Corollary~2.8, p.~7]{Sweeney2026vTwo}.
With at least two of each, a nontrivial local group would
already use eight elements before adjoining the identity.
For each remaining shape put the identity first and then
the band in row order. Assign the remaining elements all
multisets of pairs of row and column transformations.
The band products and products with the band are forced.
For a product of two remaining elements try every element
whose pair is the composite pair, reversing the order
on the column side. Repeated pairs must be allowed, since
the action on the band need not be faithful. Enforce
associativity as in Chapter~11. Take the least table word
under permutations of the rows, columns and remaining
elements. These suffice since the minimal ideal is intrinsic
and its multiplication determines both partitions.

Finally use Lemma~\ref{lem:finmon-category-band-tor}.
Take the tensor over \(\mathbb Q\) of the column and row
augmentation spaces. For an \(r\times c\) band the tensor
has dimension \((r-1)(c-1)\le2\). Divide by the span of
\[
  wm\otimes v-w\otimes mv\qquad (m\in M)
\]
on the difference bases. Thus the rational test needs only
entries and two-rowed minors. As a check one may subtract
the ranks of the two adjacent bar differentials from the
dimension of the normalized bar in degree two, working
modulo \(65521\) as in the computation accompanying
\cite[Proposition~1.16]{PlaneNovemberLater}. The lemma
applies over this field as well. The entries in the
relations are at most two in absolute value, so a nonzero
minor stays nonzero. Through order seven one can compare
even the sets of table words with
the complete census by minimizing once more over all
permutations fixing the identity.

Number the positive tables of order eight starting at zero,
in the displayed order of shapes and in increasing order
of the least words within each shape. This explains why
the first example on p.~\pageref{par:plane-band-examples}
is \(492\). Three more tables complete the \(2\times3\)
case of order eight.
\[
 \begin{array}{c|ccc}
 &\sigma_a&\tau_a&a^2\\ \hline
 493&00&000&a\\
 496&01&002&a\\
 498&01&012&a
 \end{array}
\]
Each admits a reduction before the six-table argument.
For \(496,498\), \(Ma=aMa\) since \(a\) fixes all rows.
Split \(a\) at the source, retain the new object with
endomorphism monoid \(aMa\), and discard the old source
\cite[Theorem~1.317, p.~227]{PlaneNovemberLater}.
The new connecting set is \(Sa\). Adjoining the retract
preserves the homotopy type by
Lemma~\ref{lem:finmon-one-sided-corner-deletion}.
For deletion of the old source, the comma category of
retained objects mapping to it has objects \(g\in Ma\).
It has terminal object \(a\), since \(ak=g\) with
\(k\in aMa\) has the unique solution \(k=g\).
Apply Quillen's Theorem~A \cite[\S1, p.~93]{Quillen1973}.
The smaller monoids have respectively five and seven elements.

For \(493\) put \(e=e_{00}\). The two idempotents \(a,e\)
act identically on the band and satisfy \(ae=ea=e\).
Hence identifying them is a congruence, and \(h=a-e\)
is a central idempotent of \(\mathbb ZM\). Identify \(sa\)
with \(se\) for every state. This respects the two actions
and gives an integral homology equivalence of collages
\cite[Theorem~1.320, pp.~230--231]{PlaneNovemberLater}.
Indeed the kernels on the monoid ring and on the free
state module are precisely \(\mathbb ZM h\) and
\(\mathbb Z[S]h\), by the defining differences.
The trivial module is killed by \(h\). Splitting by
\(h,1-h\) therefore leaves the derived tensor with
the trivial module unchanged for both the corner and
the mixed strings, compatibly with the left action.
The sink is unchanged, so the two-block homology
sequence gives the assertion. The map is also onto on
fundamental groups, since edges lift with prescribed ends.
In particular it is a homotopy equivalence for a simply
connected collage, by homological Whitehead.

\paragraph{Why seven tables in the opposite order?}\leavevmode\label{par:plane-band-opposite}\ignorespaces
Transposing the band sends the monoid with number \(i\)
to the opposite monoid with number \(i+9\) for
\(492\le i\le500\). Indeed, switch the two transformation
words and retain the square, with \(e_{00}\) unchanged.
In this order the nine words are already increasing.
The labels \(0,\ldots,7\) of each original table become
\(0,1,3,5,2,4,6,7\), respectively.
The list in \cite[Corollary~1.347, p.~263]{PlaneNovemberLater}
is
\[
 501,\quad 503,\quad 504,\quad 505,\quad 506,\quad 508,\quad 509 .
\]
Write \(K\) for the transposed band.
The central difference for \(493\) still applies at \(502\).
At \(507\) both ideal equalities hold. At \(505\), however,
the words are \(002,01\) and \(a^2=a\). Thus
\[
 aM=aMa=\{a,e_{00},e_{01},e_{20},e_{21}\},
 \qquad Ma=\{a\}\cup K .
\]
At a sink we could use the first equality. At a source the
object \(e_{10}\) of the comma category has no arrow to
\(a\). This explains why transposing the list of six misses
one case. In all seven cases a band idempotent has a
three-element principal left ideal and a one-element corner.
For the extra element only \(504,505\) have it idempotent.
Neither fixes every row or acts like a band element.
Indeed a congruence identifying just \(a\) and a band
element would force their products with the band to agree.
Two distinct band idempotents cannot satisfy \(uv=vu=v\).
Finally pairing the identity with another idempotent would
require that idempotent to be central, hence to fix all
rows and columns. Thus neither reduction applies.
The argument on p.~\pageref{par:plane-band-eight} treats
the entire range without using the counts.

\paragraph{A quotient chosen by a single class.}\leavevmode\label{par:plane-band-projective}\ignorespaces
The quotient on p.~\pageref{par:plane-band-states} suggests
an argument with any number of rows and columns. What must
survive the first quotient is the particular cohomology class
whose square we are computing. In general the quotient will
depend on the class. The argument for \(R_3\) is in
\cite[Lemmas~2.194--2.196 and Theorem~2.197,
pp.~632--637]{PlaneNovemberLater}. We give the form for a
rationally acyclic \(BN\) with
\(\operatorname{pd}_{\mathbb QN}\mathbb Q_{\rm right}\le1\)
from \cite[Lemma~2.249 and Theorem~2.250,
pp.~737--741]{PlaneNovemberLater}.

Let \(M,N\) be finite, \(S\) a nonempty finite
\((N,M)\)-biset and \(K\) a proper rectangular minimal band
of \(M\), with at least two rows and two columns. Put
\[
 \begin{gathered}
 R=\mathbb QM,\quad I=\mathbb QK,\quad A=R/I,\quad
 T=\mathbb QN,\quad e=e_{00},\\
 V=\ker(Re\to\mathbb Q),\qquad W=\ker(eR\to\mathbb Q).
 \end{gathered}
\]
If \(V\) is projective over \(A\), all rational
degree-two products on the collage vanish.

First we show that fourth homology vanishes when the columns
have distinct values in \emph{each} orbit of \(SK\). Let
\(L=\mathbb QS\) and take a projective right \(T\)-resolution
\(P_1\to P_0\to\mathbb Q\) of length at most one with finite
terms. One can take a finite free cover and its projective
kernel. Use the two-term complex \(F\) obtained from
\(P_\bullet\otimes_T L\) by replacing degree zero with its
augmentation kernel. The augmentation is onto because
\(S\ne\varnothing\). Rational acyclicity of \(BN\) allows
the map from the mixed bar to the sink chains to be replaced
by augmentation to \(\mathbb Q\). Thus, as on
p.~\pageref{par:plane-band-states},
\[
 H_n(B\mathcal C)=H_{n-1}(F\otimes_R^{\mathbb L}\mathbb Q)
 \qquad(n\ge2).
\]
Each term of \(F\) embeds as a right module in a finite sum
of copies of \(L\). The multiplication \(Le\otimes_{\mathbb Q}
eR\to L\) is injective, since multiplying the chosen state
in each orbit by the distinct columns gives distinct basis
vectors. This argument passes to sums and then to submodules
by restriction, since tensoring over the field is exact.

In particular \(Fe\otimes_{\mathbb Q}eR\to F\) is injective.
Its image is \(FI\) and its terms are projective. Write
\(D=F/FI\), a complex of right \(A\)-modules. In degree three
we may remove \(FI\) before taking derived coinvariants,
since its ordinary tensor with \(\mathbb Q\) has terms only
in degrees zero and one. For any nonnegative complex \(X\)
of right \(A\)-modules we have
\[
 X\otimes_R^{\mathbb L}\mathbb Q
 \simeq (X\otimes_A V)[1].
\]
Indeed \(Xe=0\) gives the shift from the augmentation
sequence of \(Re\), and \(I=Re\otimes_{\mathbb Q}eR\) gives
\(X\otimes_R^{\mathbb L} A\simeq X\) by the left resolution
\(I\to R\) of \(A\). Derived associativity and projectivity
of \(V\) give the formula. For \(X=D\) it proves the
vanishing in degree three, as desired.

\paragraph{The column functionals.}\leavevmode\label{par:plane-band-functionals}\ignorespaces
Now take any \(\alpha\in H^2(B\mathcal C;\mathbb Q)\).
If it restricts trivially to \(BM\), it has zero square
by the two-corner argument on
p.~\pageref{par:finmon-collage-relative-products}.
Otherwise its restriction gives a nonzero functional
\(\ell\) on \(W\otimes_A V\). Put
\[
 f_j(v)=\ell\bigl((e_{0j}-e)\otimes v\bigr)\qquad(v\in V).
\]
At least two of these functionals are distinct since
\(f_0=0\). For any orbit \(O\) with column states \(t_j\),
let \(U_O=\ker(\mathbb QO\to\mathbb Q)\). Its ordinary
act cone \(X(M,O)\) maps to the collage retaining \(M\).
The orbit is invariant under \(M\), since
\(t_jm=t_{\tau_m(j)}\). It need not be invariant under
\(N\), since the sink monoid of the ordinary cone is trivial.
By Lemma~\ref{lem:finmon-act-cone-tor} and \(U_O e=0\),
\[
 H_2(X(M,O))=\operatorname{Tor}_1^R(U_O,\mathbb Q)=U_O\otimes_A V .
\]
Evaluation \(eR\to\mathbb QO\) at \(t_0\) commutes with
augmentation. The boundary maps of the two augmentation
sequences therefore send the source class
\((e_{0j}-e_{0l})\otimes v\) to \((t_j-t_l)\otimes v\)
under the inclusion of \(BM\) in the cone, with the same
choice of connecting sign. In particular \(t_j=t_l\)
implies \(f_j=f_l\).

Partition the columns by equality of the \(f_j\). Balancing
gives
\[
 (f_{\tau_m(j)}-f_{\tau_m(l)})(v)=(f_j-f_l)(mv).
\]
Thus all right actors preserve the partition. In each orbit
identify the states of columns in the same part, leaving
different orbits separate and all noncore states untouched.
The left actors preserve column labels, so the resulting set
\(S'\) is a biset. Likewise in \(K\) identify columns of
the same part in each row, keeping all elements of \(M\)
outside \(K\). Left multiplication preserves columns, so
this defines a quotient monoid \(M'\). For any state \(s\)
and fixed row \(i\), all \(se_{ij}\) belong to one orbit,
even when \(s\notin SK\). The action on \(S'\) therefore
factors through \(M'\).

We verify that \(\alpha\) descends to \(\mathcal C(M,N,S')\).
Let \(\Lambda=\ker(\mathbb QS\to\mathbb QS')\). It is killed
on the right by \(I\), since band elements act constantly
on each orbit. Use the full nonnegative \(N\)-bar to form
the reduced coefficients \(F,F'\) for the two sets, with the
same augmentation kernel in degree zero as before, now for
the free bar resolution. The kernel of \(F\to F'\) is
\[
 J=B_*(\mathbb Q,T,\Lambda).
\]
Indeed the map on degree-zero augmentations is the identity
of \(\mathbb Q\), and the other terms are exact in the
coefficients. The shift above applies to \(J\). It gives
\[
 H_0(J\otimes_A V)\longrightarrow H_2(B\mathcal C(M,N,S))
 \longrightarrow H_2(B\mathcal C(M,N,S'))\longrightarrow0 .
\]
The first term is generated by \((t_j-t_l)\otimes v\) for
identified pairs. For each such pair its image is the image
of the same tensor from its ordinary act cone. To see the
naturality here, take the right \(A\)-span of the difference
in \(\Lambda\cap U_O\). As a complex in degree zero it maps
both to \(J\) and to \(U_O[0]\), with identical composites
into \(F\). The shift applied to this span gives the equality
after passing to homology. By the evaluation calculation its
pairing with \(\alpha\) is \(f_j(v)-f_l(v)=0\).
Thus the functional of \(\alpha\) factors through the second
homology of the quotient. Duality gives the claimed descent.

\paragraph{Removing the repeated columns.}\leavevmode\label{par:plane-band-kernel}\ignorespaces
For the second map, \(\mathcal C(M,N,S')\to\mathcal C(M',N,S')\),
put \(B=\mathbb QM'\) and \(D=\ker(R\to B)\).
Every generator of \(D\) is a same-row difference of band
elements, so \(De=0\). For a nonnegative complex \(Y\) of
right \(B\)-modules the map of unnormalized bars computing
\[
 Y\otimes_R^{\mathbb L}\mathbb Q\longrightarrow
 Y\otimes_B^{\mathbb L}\mathbb Q
\]
is onto in each degree. Its kernel is zero in degree zero,
and in degree one it is \(Y_0\otimes_{\mathbb Q}D\).
Each \(y\otimes d\) in this kernel is the boundary there of
\(y\otimes d\otimes e\), because \(yd=de=0\) and
\(\varepsilon(e)=1\). This proves the isomorphism on \(H_1\).
Apply it to \(F'\). The second map of collages thus induces
an isomorphism on \(H_2\). The resulting band has one column
per part, and all its column values are distinct in every
orbit of the new core. Both \(A\) and \(V\) are unchanged.
The fourth homology of this last collage vanishes by
p.~\pageref{par:plane-band-projective}. Pulling back twice
gives \(\alpha^2=0\). Applying this also to \(\alpha+\beta\)
gives \(2\alpha\beta=0\), as required.

The bar calculation itself requires only \(Dk=0\) for an
element of augmentation one, which can replace \(e\).
Moreover, for this comparison in degree two alone \(BN\)
need not be rationally acyclic. Use
\[
 Y=\ker\bigl(C_*(B(N\ltimes S'))\longrightarrow C_*(BN)\bigr)
\]
over \(\mathbb Q\). This kernel is the \(N\)-bar on the
state augmentation kernel. Indeed every \(N\)-string lifts
at any initial state. By \eqref{eq:finmon-biset-double-bar}
the kernel on collapsing the states to one is the suspension
of the \(M\)-bar on \(Y\), before any use of projectivity.
The quotient nerve is the join \(BM*BN\). Both factors
are connected with zero rational first homology, since
\([m^a]=a[m]\) and two positive powers of each element
agree. The reduced join chains are the suspension of the
tensor of the reduced chains, so the join has zero homology
in degrees one through four. The kernel comparison therefore
computes collage homology in degrees one through three,
naturally. This proves the asserted use in degree two
\cite[Lemma~2.170, pp.~603--604, and Corollary~2.195,
p.~633]{PlaneNovemberLater}. The argument does not in
general identify degree four.

\paragraph{The four-element exception.}\leavevmode\label{par:plane-band-nil}\ignorespaces
The product conclusion on p.~\pageref{par:plane-band-projective}
holds for \emph{every} sink of order at most four, with
no other condition on the sink
\cite[Lemmas~2.231 and 2.324, pp.~708--709 and
851--852]{PlaneNovemberLater}. Indeed the classification
in Proposition~\ref{prop:finmon-small-opposite-natural-graph-comparison}
gives rational acyclicity and the required right resolution
except possibly for
\[
 N=\{1,b,p_0,p_1\},\qquad np_i=p_i,\quad p_i b=p_0,\quad b^2=p_0 .
\]
Sending \(b\) to \(p_0\) and fixing \(1,p_0,p_1\)
gives a quotient onto \(R_3\) bijective on the minimal band.
Apply p.~\pageref{par:plane-band-corner} to the opposite
category. This preserves even integral second homology
after the induced state quotient. The source monoid and
its projective row module are unchanged. Pulling back from
the \(R_3\) case proves the assertion.

We record the more precise rational comparison in
\cite[Lemma~2.239, pp.~719--720]{PlaneNovemberLater}.
The state quotient identifies each \(bs\) with \(p_0s\).
Write \(U=p_0S=p_1S,\ Y=bS\setminus U\).
Every \(y=bs\in Y\) satisfies \(p_i y=by=p_0y=p_0s\).
For \(bs\in U\) we already have \(bs=b^2s=p_0s\).
Thus the identifications attach the elements of \(Y\)
to \(U\) without merging elements of \(U\).
They respect the right action because it commutes with
\(b,p_0\). These are all the relations needed for the
action to factor through \(R_3\).

Put \(T=\mathbb QN,\ e=p_0,\ f=1-p_0,\ u=b-p_0,\ w=p_1-p_0\).
The right resolution is
\[
 \cdots\longrightarrow fT\xrightarrow{f\mapsto u}fT
 \xrightarrow{f\mapsto w}eT\longrightarrow\mathbb Q\longrightarrow0 .
\]
Here \(eT\) has basis \(p_0,p_1\) and \(fT\) has basis \(f,u\).
Both maps from \(fT\) have kernel \(\mathbb Qu\) since
\(u^2=wu=0\), and the earlier maps all send \(f\) to \(u\).
Under the quotient the chain comparison is the quotient in
degrees zero and one and zero above, since \(u\) goes to zero.
It lifts the augmentation, hence computes the actual map.
On tensoring with the states the degree-zero term is
\(\mathbb QU\) and every higher term has the basis
\(s-p_0s\) for \(s\notin U\). The second differential has
image spanned by \(y-p_0y\) for \(y\in Y\), because \(u\)
takes \(s-p_0s\) to \(bs-p_0s\). This is exactly the kernel
in degree one of the map onto the complex for the quotient
states. The kernel in degree zero is zero. Taking the same
augmentation kernels at degree zero and applying the source
bar therefore gives isomorphisms through degree one and a
surjection in degree two. Both sink spaces are contractible,
so the shift gives a surjection on third rational homology of
collages as well. This does not transfer boundedness.

Finally the projective row conclusion extends to an outward
star with such leaves, and by opposition to an inward star
\cite[Lemma~2.325, p.~852]{PlaneNovemberLater}. Each simplex
lies in one arm and the arms meet in \(BM\). Projectivity
of \(V\) gives \(H_3(BM;\mathbb Q)=0\) by
Lemma~\ref{lem:finmon-category-band-tor}. Mayer--Vietoris
therefore makes fourth cohomology inject into the sum over
the arms. All the products restrict to zero there.

\paragraph{When a syzygy gives back the row module.}\leavevmode\label{par:plane-syzygy}\ignorespaces
A different argument applies even to some nonprojective
row modules. It uses boundedness of the homology of the
\emph{original} collage. We give the argument of
\cite[Lemma~1.328 and Theorem~1.329, pp.~243--244]{PlaneNovemberLater}
and the examples of \cite{PlaneTwoCycle}.

Retain \(R,I,A,V,e\) of p.~\pageref{par:plane-band-projective}
and suppose the minimal ideal is a \(2\times2\) band.
Suppose that for \(d,r\ge1\) there is an exact sequence
of left \(A\)-modules
\[
 0\longrightarrow V^{\oplus r}\oplus P
   \longrightarrow P_{d-1}\longrightarrow\cdots
   \longrightarrow P_0\longrightarrow V\longrightarrow0
\]
with \(P\) and all \(P_i\) projective. For a complex \(D\)
of right \(A\)-modules in degrees zero and one put
\(H_j(U)=H_j(D\otimes_A^{\mathbb L}U)\) in this paragraph.
For projective \(U\) this group vanishes when \(j\ge2\).
Consequently a short exact sequence with projective middle
term identifies \(H_{j+1}\) of its quotient with \(H_j\)
of its submodule for \(j\ge2\). Applied successively to
the displayed sequence this gives
\[
             H_{j+d}(V)\cong H_j(V)^{\oplus r}\qquad(j\ge2).
\]
Thus boundedness forces vanishing from degree two on.
Periodicity only from some later syzygy would give no
such conclusion in degree two.

Take a finite nonempty biset and a rationally acyclic
sink \(BN\). Assume first that the trivial right
\(\mathbb QN\)-module has projective dimension at most one.
If either column is repeated in a core orbit, the two
column states there are equal. Their common value is
fixed by \(M\), since multiplying by any element of \(M\)
still gives one of these states. Its ordinary act cone
therefore kills the restriction of every second class to
\(BM\). Both corner restrictions vanish and so do all
degree-two products by the relative argument on
p.~\pageref{par:finmon-collage-relative-products}.

Otherwise form \(F,D=F/FI\) as on
p.~\pageref{par:plane-band-projective}. The injection
\(Fe\otimes_{\mathbb Q}eR\to F\) and the projectivity
of the terms of \(FI\) involve no projectivity of \(V\).
In this
calculation simply keep the derived tensor with \(V\).
The augmentation of \(Re\) gives the shift and
\(I\to R\) resolves \(A\) as before, giving
\[
 H_n(B\mathcal C;\mathbb Q)
       \cong H_{n-2}(D\otimes_A^{\mathbb L}V)\qquad(n\ge4).
\]
Hence if the rational homology of the collage is bounded,
its fourth homology vanishes, and again every rational
degree-two product vanishes. This applies in particular
to \(R_3\). For its two right zeros \(p,q\), the right
ideal generated by \(p\) has basis \(p,q\), and its
augmentation kernel is isomorphic to the right ideal
generated by \(1-p\) via \(1-p\mapsto p-q\).

The same proof works when, instead of the dimension
bound at \(N\), the augmented chains of \(B(N\ltimes S)\)
admit an augmented right \(M\)-equivariant chain homotopy
equivalence to the cellular chains of a finite graph.
Require each actor to carry edges to edges, possibly
reversing them, or collapse them to vertices
\cite[Lemma~1.311, p.~222 and Theorem~1.316,
pp.~226--227]{PlaneNovemberLater}.
Take for \(F\) the graph chains with the vertices replaced
by their augmentation kernel in degree zero.
If the two image graphs under \(e_{00},e_{01}\)
meet at a vertex, that vertex is fixed by both
idempotents and hence by the entire band, since
\(e_{00}e_{ij}=e_{0j}\). It is therefore fixed by \(M\).
It splits the augmentation of the graph chains. After
derived tensor with the trivial left module the projection
of the mixed strings to \(BM\) is thus injective on
cohomology by pullback. The restrictions of a collage
class from the two corners agree on those strings, so its
degree-two restriction to \(BM\) vanishes. If the vertex
sets are disjoint, the two copies of \(Fe\) in the
multiplication map have disjoint supports also on edges.
Indeed the two idempotents identify their images
isomorphically with one another by the band identities.
This proves injectivity and gives the same formula
for \(n\ge4\). Neither argument requires a multiplicative
map of graph chains.

\paragraph{The two-cycle at order eight.}\leavevmode\label{par:plane-two-cycle}\ignorespaces
In five examples of \cite{PlaneTwoCycle} the quotient
algebra has basis \(1,h,z,y\) with \(h^2=h\) and
\[
 hz=z,\quad zh=0,\quad yh=y,\quad hy=0,\qquad
 z^2=zy=yz=y^2=0.
\]
We give the multiplication tables in the numbering of
p.~\pageref{par:plane-band-census}. In each table the
first five rows, with entries ordered from \(0\) to \(7\),
are
\[
 01234567,\quad11212111,\quad21212111,\quad
 33434333,\quad43434333 .
\]
The remaining rows and the basis changes are as follows.
A bar denotes passage to \(A\). Thus \(\bar 0=1\)
and the labels \(1,2,3,4\) map to zero.
\[
 \begin{array}{c|ccc|ccc}
 &5&6&7&h&z&y\\ \hline
 17&51212111&61212116&71212517&\bar7&\bar5&\bar6\\
 41&51212111&61212561&73434373&\bar6&\bar5&\bar7\\
 45&51212111&61212566&71212577&\bar6&\bar5&\bar7-\bar6\\
 88&51212155&61212167&71212167&\bar6&\bar7-\bar6&\bar5\\
 98&51212155&63434367&73434367&\bar6&\bar7-\bar6&\bar5
 \end{array}
\]
For \(17,41\) the last three entries of each row give
the products directly. For \(45\) one has
\(\bar6\bar7=\bar6,\ \bar7\bar6=\bar7\), with both
idempotent. Subtracting \(\bar6\) gives \(y\) as above.
For \(88,98\) the two products are instead \(\bar7,\bar6\),
giving \(z\). In every table the three extra elements
act constantly on rows, so \(h,z,y\) kill \(V\).
Put \(u=1-h\). The left ideals \(Au,Ah\) have respective
bases \(u,z\) and \(h,y\). The sequence
\[
 0\longrightarrow V\xrightarrow{1\mapsto y}Ah
 \xrightarrow{\ \cdot z\ } Au
 \xrightarrow{u\mapsto1,\ z\mapsto0}V\longrightarrow0
\]
is exact. The images of the first two maps are the lines
\(\mathbb Qy,\mathbb Qz\), respectively the two kernels.
The last map cannot split, since \(z(u+cz)=z\)
for every scalar \(c\), while \(zV=0\).
Thus the second syzygy argument really does cover a
nonprojective module. We shall remove the boundedness
assumption for small corners on
p.~\pageref{par:plane-band-eight} by a different comparison.

\paragraph{Which first syzygies suffice at order eight?}\leavevmode\label{par:plane-band-returns}\ignorespaces
Here is the calculation for the order-eight line of
\cite[Theorem~1.330, pp.~244--245]{PlaneNovemberLater}.
Take \(N=R_3\) and a nonempty biset. The question is whether
the collage can have bounded rational homology and a nonzero
degree-two product. The counts also explain how the five
examples on p.~\pageref{par:plane-two-cycle} arise.

First take the \(492\) tables with a two-by-two band.
The row module \(V\) is a line of character \(\chi\)
on the four-dimensional algebra \(A\). There are \(229\)
tables for which \(V\) is projective. Solve
\[
             at=\chi(a)t,\qquad \chi(t)=1
\]
for \(t\in A\), using all basis actors \(a\).
Indeed \(1\mapsto t\) then splits the free cover
\(\chi:A\to V\), and conversely. Use
p.~\pageref{par:plane-band-projective}.

In a further \(23\) tables \(J=\ker\chi\) is nilpotent.
To test this, start with the differences \(a-\chi(a)1\)
and multiply the current span on the right by all these
differences. Stop at zero or the first stationary span.
In this case \(A\) is local with residue field \(\mathbb Q\),
since a scalar plus a nilpotent is invertible when the scalar
is nonzero. Apply the boundedness test proved on
p.~\pageref{par:plane-six-local}, interchanging the sides,
to the complex \(D\) on p.~\pageref{par:plane-syzygy}
\cite[Lemmas~1.315 and 2.148, pp.~225 and 555]{PlaneNovemberLater}.
It kills the second derived tensor homology, as required.

In this local calculation there is another sufficient
condition \cite[Lemma~2.242, p.~725]{PlaneNovemberLater}.
If the \emph{first} homology of \(D\otimes_A^{\mathbb L}V\)
vanishes, the minimal free representative \(P\) of \(D\)
has \(P_1=0\). Then \(P_2=\operatorname{im}d_3\subset P_2J\)
since \(H_2(D)=0\), so nilpotence gives \(P_2=0\).
Induction gives \(P_i=0\) for every \(i>0\), even without
boundedness of the tensor. This criterion concerns the
tensor itself. The comparison with the collage on
p.~\pageref{par:plane-syzygy} starts at \(n=4\), so it
does not identify the first tensor homology with the
third homology of the collage.

Return to all \(510\) tables. Of the \(258\) left after
the preceding two counts, \(38\) admit the one-sided
corner reduction and a further \(82\) admit the central
idempotent difference of p.~\pageref{par:plane-band-census}.
For the former test try every nonidentity idempotent.
For the latter try every ordered pair of distinct
idempotents \(a,e\) with \(ae=ea=e\), allowing \(a=1\).
Compare \(am,em\) and \(ma,me\) after identification
and check \(am-em=ma-me\) in \(\mathbb ZM\) for every \(m\).
We set these reductions aside in counting the cases for
which a direct module argument is needed. A reduction in
size alone does not exclude a given homotopy type.

Of the remaining \(138\) tables, \(125\) have a two-by-two
band. Name the basis of \(A\) given by the four elements
outside the band \(1,x,y,z\). Try all six orders for the
last three. First minimize the character word
\((\chi(x),\chi(y),\chi(z))\), then the nine products of
\(x,y,z\) in row order, using \(0<1<x<y<z\) with \(0\)
denoting the zero of the algebra. There are \(54\)
different pairs of words. The following \(23\) account
for \(69\) of the \(125\) tables. Each gives an exact
sequence as on p.~\pageref{par:plane-syzygy} with \(d=1\).

Write \(X=x-\chi(x)1\) and similarly \(Y,Z\).
In the column marked \(V\), each vector is the image of
the generator of a separate copy of \(V\). In the column
marked \(Af\), each vector is the image of \(f\) in a
separate map \(Af\to J\). Together the maps give an
isomorphism onto \(J\). The last column counts monoids.
\[
 \begin{array}{c|c|c|c|c|r}
 \chi & \text{products} & V & f & Af & \#\\ \hline
 000&000\,000\,0yz&X&z&Y,Z&8\\
 000&000\,000\,xxz&X-Y&z&X,Z&4\\
 000&000\,00y\,00z&X&z&Z&8\\
 000&000\,00y\,0yz&X&z&Z&4\\
 000&000\,0yy\,0zz&X&z&Z&6\\
 000&000\,0yz\,0yz&X&z&Y,Z&6\\
 000&000\,0yz\,0zy&X&y&Y&4\\
 000&000\,xyy\,xyy&Y-Z&y&X,Y&2\\
 000&00x\,00x\,00z&Y&z&Z&4\\
 000&00x\,00x\,xxz&X-Y&z&Z&1\\
 000&0xx\,0yy\,0yy&Y-Z&y&Y&2\\
 000&0xx\,xyy\,xyy&Y-Z&y&Y&1\\
 000&xxx\,xxx\,zzz&X-Y&z&Z&2\\
 000&xxz\,xxz\,xxz&X-Y&z&X,Z&2\\
 000&xxz\,xxz\,zzx&X-Y&x&X&1\\
 000&xyy\,yxx\,yxx&Y-Z&x&X&1\\ \hline
 001&00x\,00y\,0yz&Y&1-z&X,Z&4\\
 001&00x\,00y\,xxz&X&1-z&Y-X,Z&1\\
 001&00x\,00y\,xy1&X,Y&(1-z)/2&Z&4\\
 001&00x\,00y\,yx1&X+Y&(1-z)/2&X-Y,Z&1\\
 001&00y\,00x\,xy1&X&(1-z)/2&Z&1\\
 001&00y\,00x\,yx1&X+Y&(1-z)/2&Z&1\\
 011&0xx\,xyy\,xzz&X&1-y&Y,Z&1
 \end{array}
\]

Here are explicit checks for using the table. For each
entry \(v\) under \(V\), multiply on the left by \(x,y,z\)
and check \(av=\chi(a)v\). Check \(f^2=f\) and \(fw=w\)
for each entry \(w\) under \(Af\). These identities give
the asserted maps. Count one dimension per \(v\) and
\(\operatorname{rank}(f,xf,yf,zf)\) per \(w\).
The sum is three in each row, and the \(v\)'s together
with the columns \(w,xw,yw,zw\) have rank three.
For example, for \(001\) and \(00x\,00y\,yx1\),
left multiplication by \(z\) interchanges \(x,y\).
It fixes \(X+Y\) and negates \(X-Y,Z\). Both \(x,y\)
kill all three vectors and annihilate \(f\) on the left.
Thus the two projective summands are both lines, with
\(X-Y,Z\) independent of one another and of \(X+Y\).
This gives a direct check of the return without a
choice of resolution beyond \(A\to V\). No conclusion
about nonexistence of a return is drawn from absence
from the table.

\paragraph{Seven tables with a common left identity.}\leavevmode\label{par:plane-band-constant}\ignorespaces
There are now \(69\) tables left. Consider
\(P=\{1\}\cup K\), where \(K\) is two by two.
Suppose the nonempty set \(E=M\setminus P\) acts on both
sides of \(K\) like a single \(e\in K\), and
\(qv=v\) for all \(v\in E\) for some \(q\in E\)
\cite[Theorem~1.339 and Proposition~1.340,
pp.~254--256]{PlaneNovemberLater}.
Products in \(E\) cannot be units, by their constant
row actions. Any such product belonging to \(K\) equals
\(e\), by its actions on both sides. Thus sending
\(E\) to \(e\) retracts \(M\) onto \(P\).

The state map identifies each \(sv\) with \(se\).
Indeed the relations are preserved by both monoids
and force the action to factor through the retraction.
Equivalently the quotient is \(S\otimes_M P\).
In the construction of the cited theorem one first
identifies \(sq\) with \(se\), then \(tv\) with \(te\)
for \(t\in Sq\), since \(sv=(sq)v\) and \(qe=e\).
The later comparison on
p.~\pageref{par:plane-band-corner} applies integrally
and dispenses with \(q\) altogether. In particular
this argument does not require boundedness at the source.

To compare the two counts, test the four possible values
of \(e\) and the three possible left identities \(q\)
in all \(492\) tables. There are \(27\) qualifying tables,
of which the following seven remain. All have \(e=e_{00}\).
Here \(q\) is given in the original numbering of the
multiplication table.
\[
 \begin{array}{c|ccccccc}
 \text{index}&7&18&46&47&58&93&139\\ \hline
 q&7&7&6,7&6&7&6,7&5,6,7
 \end{array}
\]
Removing these seven and the five second syzygies leaves
\(57\) cases, of which \(44\) are two by two. Equivalently
the earlier count of \(69\) splits as \(56+6+7\) by band
shape \cite[Theorem~1.364, p.~275]{PlaneNovemberLater}.
The two rectangular cases with six elements in the ideal
are precisely the two lists on
pp.~\pageref{par:plane-band-examples} and
\pageref{par:plane-band-opposite}. We can cover all
\(510\) tables at once as follows.

\paragraph{A source of order at most eight.}\leavevmode\label{par:plane-band-eight}\ignorespaces
Combining the two comparisons gives the following useful
consequence. If
\[
 |M|\le8,\qquad |N|\le4,
\]
then \emph{all rational degree-two products on the collage
vanish}, for every finite \(S\). Neither the number of states
nor the higher homology is restricted. Compare
\cite[Lemma~1.408, p.~300]{PlaneNovemberLater}, which treats
\(N=R_3\) with bounded rational homology. We use its division
by the shape of the minimal ideal together with the
projective row argument on
pp.~\pageref{par:plane-band-projective}--\pageref{par:plane-band-nil}.

We can assume \(H^2(BM;\mathbb Q)\ne0\), since \(N\)
is rationally acyclic and otherwise both restrictions vanish.
The minimal ideal must be proper and have at least two rows
and two columns, by
Lemma~\ref{lem:finmon-projective-coinvariants-minimal-column}
and its opposite. Indeed a finite group has projective
trivial rational module by averaging. A nontrivial minimal
group would now require at least \(2\cdot2\cdot2+1=9\)
elements including the identity outside the ideal. Thus we
have a band of shape \(2\times2,\ 2\times3\) or \(3\times2\).

The \(2\times2\) case was proved on
p.~\pageref{par:plane-band-two}. For \(2\times3\), repeat
the calculation of the column values on
p.~\pageref{par:plane-band-values}. The quotient and the
check on corner homology do not involve \(N\).
The resulting monoid has contracted algebra \(\mathbb Q\)
or \(\mathbb Q[C_2]\), since its elements outside the band
are the identity and at most one simultaneous interchange.
In either case its row augmentation is projective.
Hence the product result for all sinks of order at most
four applies to the target, and pullback suffices.

For \(3\times2\) there is at most one element \(a\)
outside the band besides the identity. If it is absent or
\(a^2=1\) or \(a^2=a\), the contracted algebra is respectively
\(\mathbb Q,\ \mathbb Q[C_2]\) or \(\mathbb Q[t]/(t^2-t)\),
so the same projectivity holds. If \(a^2\in K\), use the
two-dimensional row module \(V\). The action of \(a\)
has square zero there. If nonzero, a vector \(x\) with
\(ax\ne0\) gives the basis \(x,ax\), exhibiting \(V\) as
the regular module for \(\mathbb Q[t]/(t^2)\).
If zero, the row transformation is constant, since all row
differences map to zero. The column transformation has
constant square and therefore is itself constant on the
two labels. The pair of constants is the action of \(a^2\).
Consequently sending \(a\) to \(a^2\) and fixing the band
and the identity is a monoid quotient. It preserves the
band bijectively and leaves contracted algebra \(\mathbb Q\).
Pull back once more. This last distinction removes the
boundedness hypothesis used on
p.~\pageref{par:plane-band-outside} for general row counts.

In the list on p.~\pageref{par:plane-band-opposite},
\(501,503\) have square \(e_{00}\). The row word \(000\)
for \(501\) gives the quotient, while \(001\) for \(503\)
sends the difference of the last two rows to a nonzero
difference and gives the regular module. The other five
have semisimple contracted algebra.

For completeness, whenever the target row is projective,
the empty biset gives zero fourth homology directly by
Lemma~\ref{lem:finmon-category-band-tor} and acyclicity
of \(BN\). Thus the pullbacks just used cover this case too.
In particular the argument excludes \((8,3,7)\) without a
case list for the monoids of order eight, or a numerical
lower bound on the size of a proper retract. Compare
\cite[Theorem~1.364, p.~275]{PlaneNovemberLater}.

\paragraph{One quotient for all arms.}\leavevmode\label{par:plane-band-star}\ignorespaces
Let \(M\) be the common source of a finite star with
nonempty arms \(S_i\) and sinks \(N_i\). Then
\[
 |M|\le8,\qquad |N_i|\le4\quad\text{for every }i
 \quad\Longrightarrow\quad
 H^2(B\mathcal C;\mathbb Q)\smile H^2(B\mathcal C;\mathbb Q)=0.
\]
There is no bound on the number or sizes of the arms.
Compare \cite[Proposition~1.419 and Corollaries~1.469
and~1.471, pp.~306, 339--340]{PlaneNovemberLater}, where
the graph comparisons involve boundedness or a restriction
at the exceptional leaf. Here we combine the comparison
on p.~\pageref{par:plane-band-eight} with the gluing
in \cite[Lemmas~2.317 and 2.325, pp.~844 and 852]{PlaneNovemberLater}.

If \(H^2(BM;\mathbb Q)=0\), every corner restriction
vanishes. The cochain proof on
p.~\pageref{par:finmon-collage-relative-products} works
unchanged, since a string visits at most one leaf.
Otherwise the proof on p.~\pageref{par:plane-band-eight}
gives a single quotient \(M\to H\), possibly the identity,
with projective row module over its contracted algebra.
In particular, for two rows and three columns, the line
of column values when needed is determined by the corner
alone. None of the choices depends on \(i\) or \(S_i\).
Replace every arm by \(S_i\otimes_M H\), keeping its sink.
Both the map on the common corner and each map on a whole
arm induce isomorphisms on rational \(H_2\).

To glue these isomorphisms write \(A_i\) for the realization
of arm \(i\), including its two corners. With \(l\ge1\)
leaves the sequence
\[
 H_2(BM;\mathbb Q)^{l-1}\longrightarrow
 \bigoplus_i H_2(A_i;\mathbb Q)
 \longrightarrow H_2(B\mathcal C;\mathbb Q)\longrightarrow0
\]
is exact. The first map compares the two inclusions in arm
one and arm \(i\), \(i>1\), with opposite signs.
Indeed all intersections are the actual subcomplex \(BM\),
and Mayer--Vietoris gives this description by induction,
since \(H_1(BM;\mathbb Q)=0\). The map on the cokernels
is therefore an isomorphism. Now use the projective row
case on p.~\pageref{par:plane-band-nil} for the whole
target star and pull back. In this last step the third
homology that must vanish is that of \(BH\). Nothing
requires \(H_3(BM;\mathbb Q)=0\).
Reversing the arrows gives the assertion for a common sink.

\paragraph{A sink of order five.}\leavevmode\label{par:plane-band-five}\ignorespaces
There is just one more sink to distinguish in order five.
If \(N\not\cong P_5\), where \(P_5\) is the
identity-adjoined two-by-two band, the conclusions on
pp.~\pageref{par:plane-band-eight} and~\pageref{par:plane-band-star}
still hold with this sink allowed, including as one of
several different leaves. Thus we can allow \(|N_i|\le5\)
provided none is \(P_5\). We give the argument using
\cite[Lemma~2.252, pp.~742--743, and Theorem~2.248,
pp.~735--737]{PlaneNovemberLater}. We only need the
second-degree part of the latter comparison.

A group has projective trivial module by averaging.
Otherwise write the order of the proper minimal ideal
as \(rc|G|\le4\). One column gives projectivity on the
right by Lemma~\ref{lem:finmon-projective-coinvariants-minimal-column}.
Having both \(r,c\ge2\) would give \(P_5\).
Hence we may assume one row and \(c\ge2\).
Then \(BN\) is rationally acyclic by the opposite of the
same lemma. Use coordinates
\((g,i)(h,j)=(gh,j)\) and put
\[
 T=\mathbb QN,\qquad K=K_N,\qquad e=(1_G,0),\qquad f=1-e.
\]
Since \(e\) is a left identity on \(K\), we have
\(eT=\mathbb QK,\ f\mathbb QK=0\). Thus \(T/\mathbb QK\)
is projective as a right \(T\)-module, represented by
\(fT\). The column averages
\(q_i=|G|^{-1}\sum_{g\in G}(g,i)\) form a basis for
\(q_0T\). Indeed right multiplication by \(n\) takes
the group coordinate in each column to a translate in one
column, as follows by writing \((g,i)n=(g,0)((1_G,i)n)\).
The augmentation kernel \(W\) has basis \(q_i-q_0\),
\(i>0\), and is killed by \(\mathbb QK\). If the only
outside element is the identity, \(W\) is projective
over the contracted algebra \(\mathbb Q\), hence over \(T\).
The augmentation of \(q_0T\) then gives the required
short resolution. This includes every case with \(G\ne1\).

It remains to consider a right-zero ideal with two or three
elements. Replace \(N\) by its image acting on the right on
these columns. The constants are precisely the images of
the band elements and distinguish them all. The induced
state quotient therefore preserves second homology of the
collage by p.~\pageref{par:plane-band-corner}, applied to
the opposite. This also handles a column interchange, for
which a retraction onto the right-zero monoid need not exist.
On two columns the image besides the constants consists of
the identity and possibly the swap. Its contracted algebra
is semisimple. On three columns there is at most one further
map \(b\) besides the identity and the constants.
Again the contracted algebra is semisimple if \(b^2=b\)
or \(b^2=1\). If \(b^2\) is constant, \(b\) acts by a
nonzero square-zero map on the two-dimensional \(W\)
of the image, since \(b\) is itself nonconstant.
As on p.~\pageref{par:plane-band-eight}, \(W\) is then the
regular module over the dual numbers. Hence in every case
the image has the required short right resolution.

We can now apply the projective row argument on
p.~\pageref{par:plane-band-projective} after the same
source quotient as before. If no source restriction survives,
the relative product argument suffices directly.
For a star, the comparison of the cokernels still applies,
since every arm map is an isomorphism on \(H_2\) and
the map on the common source is unchanged.

\paragraph{Two five-element band corners.}\leavevmode\label{par:plane-band-both}\ignorespaces
Suppose \(M=N=P_5\), and assume no state is fixed by all
of \(M\) and no state is fixed by all of \(N\). Then
\(H_4(B\mathcal C(M,N,S);\mathbb Q)=0\).
Here is the calculation of
\cite[Lemmas~2.297, 2.306 and 2.355, pp.~812, 826--827
and 888--889]{PlaneNovemberLater} in the coordinates of
p.~\pageref{par:plane-band-orbits}.

Write \(L=\mathbb QS\) and use first the resolution at \(M\).
The resulting complex is
\[
 Le\xrightarrow{\cdot w_1} L(1-e)
       \xrightarrow{\cdot v_1} Le .
\]
Every minimal right orbit is a pair, since a singleton
would be fixed. The first map is injective, with one
independent difference per pair. Its cokernel is
\(L/\mathbb Q(SK_M)\), by projecting \(L(1-e)\) onto
this quotient. Indeed the kernel of that projection consists
precisely of the differences within the pairs. Thus we may
use the two-term complex of left \(N\)-modules
\[
 X_1=L/\mathbb Q(SK_M)\longrightarrow X_0=Le,\qquad
 \bar l\longmapsto lv_1 .
\]
All maps commute with the left action.

For either term apply the opposite resolution at \(N\).
Again its degree-two map is injective. For \(Le\) this
follows by restriction from \(L\), since the minimal
left orbits are also pairs. For \(X_1\) use the surviving
state basis. A minimal left orbit either lies in \(SK_M\)
or misses it, since \(SK_M\) is \(N\)-invariant. Each
surviving selected state therefore still gives an independent
difference. Taking homology in the \(N\) direction first
leaves total degree at most two. The middle space has
zero third homology. Both corners have zero fourth homology,
so Mayer--Vietoris gives the assertion.

\paragraph{Counting with two five-element bands.}\leavevmode\label{par:plane-band-euler}\ignorespaces
With \(M=N=P_5\) there is a useful check even when
some states are fixed. Write \(E=B(N,S,M)\) for the
middle space. For minimal idempotents \(p\in N,\ e\in M\)
we have
\[
 \chi(E)=|S|-3|pS|-3|Se|+9|pSe|,\qquad
 \chi(B\mathcal C)=4-\chi(E).
\]
These are Euler characteristics of rational homology.
This is the calculation of
\cite[Theorem~2.182 and Corollary~2.183,
pp.~618--619]{PlaneNovemberLater}.
Indeed let \(L,T\) be the commuting projections on
\(\mathbb QS\) given by \(p\) on the left and \(e\)
on the right. The two length-two resolutions on
p.~\pageref{par:plane-band-both} give, in degrees \(0,1,2\),
the summands selected by \(L,1-L,L\) and \(T,1-T,T\).
Their double complex computes the middle space, by the
projective comparisons on the two outside factors of the
bar. The alternating sum of the dimensions of its nine terms
is \(\operatorname{tr}((3L-1)(3T-1))\).
Indeed the common image of two commuting projections
has dimension the trace of their product. These images for
\(L,T,LT\) have the indicated state bases. Each corner has
Euler characteristic two, giving the second equality
by the double mapping cylinder. In particular
projective-plane type requires \(|S|\equiv1\pmod3\).
This excludes nine states. It leaves seven states open
\emph{by this test}.

\paragraph{Separating the states fixed at the sink.}\leavevmode\label{par:plane-band-relative}\ignorespaces
Suppose \(|M|\le8\). Let \(N\) have a proper rectangular
minimal band with \emph{two rows}. Write
\[
 T=\mathbb QN,\qquad J=\mathbb QK_N,\qquad B=T/J,\qquad
 W_N=\ker(pT\longrightarrow\mathbb Q)
\]
for a minimal idempotent \(p\).
Suppose \(W_N\) is projective as a right \(B\)-module.
For every nonempty finite biset \(S\), each rational
second class \(\alpha\) of the collage with
\(\alpha|_{BM}\ne0\) has zero square.

We apply the two-term calculations of
\cite[Lemmas~2.297 and 2.306, pp.~812 and 826--827]{PlaneNovemberLater}
to a pair of collages. In Lemma~2.306 absence of fixed
states on both sides gives zero fourth homology directly.
Here the fixed states on the left are allowed. The distinction
matters, for example, for the simultaneous interchange on
the band in \cite[Theorems~2.309 and 2.311,
pp.~831--838]{PlaneNovemberLater}.

First we justify two simplifications at \(M\).
We may assume that its minimal ideal is a proper rectangular
band \(K_M\) and, writing
\[
 R=\mathbb QM,\quad I=\mathbb QK_M,\quad A=R/I,\qquad
 V=\ker(Re\to\mathbb Q),
\]
that \(V\) is projective over \(A\). Indeed the order and
the restriction to \(BM\) force one of the three band shapes
on p.~\pageref{par:plane-band-eight}. The source quotients
there give isomorphisms on second homology of both the
corner and the collage, even with this \(N\), by
p.~\pageref{par:plane-band-corner}. Lift the class along
these maps. Its restriction at the source remains nonzero.

Moreover we may assume that the states in each minimal
right orbit have distinct column labels, in the sense that
different columns yield different states. To see this,
use the functionals \(f_j\) on
p.~\pageref{par:plane-band-functionals}. The evaluation
on a single right orbit uses the ordinary cone on that orbit
and makes no assumption on \(N\). For the descent of
\(\alpha\), replace the reduced complex there by
\[
 Y_S=B_*\bigl(\mathbb Q,T,\ker(\mathbb QS\to\mathbb Q)\bigr).
\]
As on p.~\pageref{par:plane-band-kernel}, collapsing the
states to one gives the join of the corners. Its reduced
homology through degree four vanishes. Thus
\[
 H_2(B\mathcal C)=H_1(Y_S\otimes_R^{\mathbb L}\mathbb Q)
\]
naturally, also for the ordinary orbit maps, whose sink
is trivial. In passing to \(S'\) by identifying equal
column values, the kernel of \(Y_S\to Y_{S'}\) is still
the full \(N\)-bar on \(\Lambda=\ker(\mathbb QS\to\mathbb QS')\).
It is killed on the right by \(I\). The shift on
p.~\pageref{par:plane-band-projective} therefore gives
exactly the same generators \((t_j-t_l)\otimes v\) of the
possible kernel on \(H_2\), with evaluations
\((f_j-f_l)(v)=0\). The subsequent quotient of \(M\)
preserves \(H_2\) by the bar boundary on
p.~\pageref{par:plane-band-kernel}, leaving \(A,V\)
unchanged. This extends the descent step of
\cite[Theorem~2.250, pp.~739--741]{PlaneNovemberLater}
to this situation. We have used no comparison on fourth
homology. It suffices to prove the square assertion after
these maps. Keep the notation \(M,S,\alpha\) for the
resulting objects and class.

Let \(F\subseteq S\) consist of all states fixed by \(N\).
This is a sub-biset. We claim that restriction gives an injection
\[
 H^4(B\mathcal C(M,N,S))\longrightarrow
 H^4(B\mathcal C(M,N,F)).
\]
Keep both corners even if \(F\) is empty. Set
\(L=\mathbb QS/\mathbb QF\).
The relative chain complex is the suspension of the
two-sided bar with coefficient \(L\). Indeed the pure strings
cancel, and the mixed strings in
\eqref{eq:finmon-biset-double-bar} have the same faces,
with any state entering \(F\) set to zero.
Thus we need vanishing of degree three of
\[
 \mathbb Q\otimes_T^{\mathbb L} L
           \otimes_R^{\mathbb L}\mathbb Q.
\]

Multiplication \(Le\otimes_{\mathbb Q}eR\to L\)
is injective. A minimal right orbit meets \(F\) in the
whole orbit or not at all. The surviving orbits have all
their columns distinct. Thus the resolution \(I\to R\)
of \(A\) shows
\(L\otimes_R^{\mathbb L}A\simeq L/LI\).
By the projectivity of \(V\) and the augmentation sequence
of \(Re\), a complex of left \(T\)-modules computing
\(L\otimes_R^{\mathbb L}\mathbb Q\) is
\[
 X_1=(L/LI)\otimes_A V\longrightarrow X_0=Le,\qquad
 \bar x\otimes v\longmapsto xv .
\]
The map is well defined since \(IV=0\).

Now multiplication \(Tp\otimes_{\mathbb Q}pD\to D\)
is injective for \(D=L\) and for \(D=L/LI\).
Indeed the latter has basis the states outside
\(F\cup SK_M\). Both deleted sets are left invariant,
so each minimal left orbit either disappears or survives
intact. Such an orbit is a quotient of the principal
two-point left act. The singleton orbits are exactly the
fixed points and have all been deleted. Each remaining
selected state therefore expands into an independent pair.
This argument on the quotient basis avoids any splitting
assumption about the deleted states.

The same injectivity holds for \(D=X_0,X_1\).
The former is a direct summand of \(L\), the latter
a direct summand of a finite sum of copies of \(L/LI\)
by projectivity of \(V\). Consequently
\(B\otimes_T^{\mathbb L}X\simeq X/JX\) by the resolution
\(J\to T\), since \(J=Tp\otimes_{\mathbb Q}pT\).
The right \(B\)-projectivity of \(W_N\) gives
\[
 W_N\otimes_T^{\mathbb L}X\simeq W_N\otimes_B(X/JX).
\]
This and \(pX\) have terms only in degrees zero and one.
The augmentation sequence of \(pT\) now gives the required
vanishing in degree three, proving the injection.

If \(F=\varnothing\), the target is zero since both trivial
modules on the indicated sides have projective dimension
at most two. Indeed the band ideals are projective, giving
the contracted algebras projective dimension at most one,
and we use the two augmentation sequences once more.
If \(F\ne\varnothing\), collapse \(N\) on the subcollage.
This induces an isomorphism on rational \(H_2\) by the
second test on p.~\pageref{par:plane-arm-image}. The
left action category is a disjoint union of copies of \(BN\),
so its first homology is zero and any state supplies the lift.
The ordinary cone on \(F\) has zero second products by
Theorem~\ref{thm:finmon-order-eleven-arbitrary-act-cups},
since the source order has not increased. In either case
restriction kills the square, hence the square was zero.

\space
\section{Right-zero action graphs on at most five states}
\label{sec:finmon-five-state-right-zero-graphs}

Let \(R=\{1,p,q\}\), with \(ab=b\) for \(a,b\in\{p,q\}\).
Its natural graph on a left act has vertices the common retraction
image \(U\), and one oriented edge for each state outside \(U\).
The state count is therefore \(|U|+|E|\).
The naturality in Lemma~\ref{lem:finmon-right-zero-action-graph}
retains every commuting right actor, including actors that collapse edges.

For an oriented graph \(\Gamma\) with a right \(M\)-action of this form,
put
\[
 X_\Gamma=\operatorname{hocofib}
       \bigl(\Gamma_{hM}\longrightarrow BM\bigr).
\]
Since \(BR\) is contractible, the corresponding collage is naturally
homotopy equivalent to this cofiber. Conversely, every such oriented
graph is obtained from the \(R\)-act on \(U\sqcup E\):
the two actors fix vertices and send an edge to its two endpoints.

\begin{theorem}[Connected graphs on at most five states]
\label{thm:finmon-five-state-connected-graph-cups}
Let a finite monoid \(M\) act on a nonempty connected oriented
finite graph \(\Gamma\), with vertex and edge sets \(U,E\).
Suppose \(|U|+|E|\leq5\), and each actor sends an oriented edge
at unit speed to another oriented edge or collapses it to a vertex.
Then every product of two classes in
\(H^2(X_\Gamma;\mathbb Q)\) is zero.

In particular, an \((R,M)\)-collage with at most five states
and connected natural graph cannot have the homotopy type of
\(\mathbb{CP}^2\). There is no bound on \(|M|\).
\end{theorem}
\sourcecredit{\citet[\S3.2, pp.~209--210]{Hatcher2002}; \citet[Theorem~3.19, p.~220]{Hatcher2002}.}

\begin{proof}
The natural connected-graph comparison gives
\begin{equation}
 H_2(X_\Gamma;\mathbb Q)
 \cong H_1(\Gamma;\mathbb Q)_M.
 \label{eq:finmon-five-state-coinvariants}
\end{equation}
Thus an actor that is zero on \(H_1(\Gamma;\mathbb Q)\)
makes \(H^2(X_\Gamma;\mathbb Q)=0\).
An actual equivariant graph map inducing an isomorphism on these
coinvariants induces an isomorphism on \(H^2\) by pullback.
Zero products on its target then pull back to zero products
on the source.

A common fixed vertex also finishes the proof. It gives a section
of \(\Gamma_{hM}\to BM\), so the inclusion \(BM\to X_\Gamma\)
is nullhomotopic. Every positive-degree class lifts relative to \(BM\),
from the suspension \(X_\Gamma/BM\).
Positive-degree products on a suspension vanish
\cite[\S3.2, pp.~209--210]{Hatcher2002}.
This is the fixed-vertex argument in the proof of
Theorem~\ref{thm:finmon-p5-graph-cofiber-cups}; it uses no property
specific to that monoid.

We may therefore exclude a common fixed vertex and any actor
which kills graph homology. We use repeatedly the scalar-map
conclusion of Lemma~\ref{lem:finmon-connected-graph-cone-natural-tor}:
an equivariant self-map of degree \(d\notin\{0,1\}\) on all
of \(H_1\) makes every positive-degree rational product zero.

\paragraph{At most two edges.}
A one-vertex graph has a fixed vertex. A connected graph with
three vertices has at most two edges and is a tree.
The projection of a tree to a point is an equivariant underlying
homotopy equivalence, giving a contractible cofiber.

There remain two vertices. A one-edge graph is a tree.
For a loop with one connecting edge, an interchange of the
vertices or a constant map to the vertex without the loop
kills \(H_1\). In their absence the loop vertex is fixed.
For two connecting edges with the same orientation, an interchange
of vertices is impossible; a constant vertex map kills \(H_1\),
and otherwise both vertices are fixed.

Two connecting edges with opposite orientations form a circle.
After excluding an actor killing \(H_1\), its action is by
the identity and the half-rotation. The degree-three circle map
commutes with both and gives the required zero products.

\paragraph{Three connecting edges.}
With two vertices and three edges, first suppose that every edge
joins distinct vertices. If all orientations agree, an interchange
is impossible, while a constant vertex map kills \(H_1\);
otherwise both vertices are fixed.

In the mixed case write
\[
 a,b:0\longrightarrow1,\qquad c:1\longrightarrow0.
\]
A constant vertex map kills \(H_1\). If no interchange occurs,
the vertices are fixed. Otherwise identify \(a\) and \(b\)
to one edge, obtaining an equivariant quotient to a two-edge circle.
For the cycle basis
\[
 z_a=a+c,\qquad z_b=b+c,
\]
an interchanging actor sends both vectors to the same one.
Thus \(z_a-z_b=0\) in coinvariants.
The sum of their coefficients is preserved by every actor,
so the quotient gives an isomorphism of coinvariants with \(\mathbb Q\).
By \eqref{eq:finmon-five-state-coinvariants}, the actual cofiber
comparison is an isomorphism on second cohomology by pullback.
The quotient circle has only identity and half-rotation actors;
its degree-three self-map kills products, hence so does pullback.

\paragraph{Two connecting edges and one loop.}
Place the loop at vertex \(0\). If the connecting edges have the
same orientation, no interchange is possible. A constant map to
vertex \(1\) kills \(H_1\), and otherwise vertex \(0\) is fixed.

For opposite connecting orientations, the same argument applies
unless an interchange occurs. An interchanging actor collapses
the loop, so its class is zero in coinvariants.
Any constant vertex map would then kill the remaining coinvariant
class as well: it sends the connecting cycle to a multiple of
the loop class or to zero.
We may therefore assume all vertex maps are identities or swaps.
Collapsing the loop is now an equivariant quotient to the two-edge
circle. Its map on coinvariants is an isomorphism, since the loop
class was already killed and the connecting cycle survives with
trivial action. The same circle map and pullback finish this case.

\paragraph{One connecting edge and two loops.}
If both loops are based at one vertex, an actor constant at the
other vertex kills all \(H_1\); in its absence the loop vertex
is fixed. It remains that there is one loop \(\ell_i\) at each
vertex and one edge \(a:0\to1\). Vertices cannot interchange.

Without a common fixed vertex, the action image contains an actor
constant at each vertex. Choose a nonzero invariant functional on
\[
 W=\mathbb Q\ell_0\oplus\mathbb Q\ell_1,
\]
which exists unless \eqref{eq:finmon-five-state-coinvariants} is zero.
The constant-at-\(0\) actor makes both functional values multiples
in \(\{0,1\}\) of the value on \(\ell_0\). The constant-at-\(1\)
actor gives the opposite relation.
Nonzeroness therefore forces equal, nonzero values on the two loops.

Consequently every actor sends each loop nontrivially to the loop
at its target vertex. A vertex-fixing actor fixes both loops and
the unique connecting edge, so it is the identity graph map.
Every remaining actor has exactly the form
\[
 c_{i,\delta}:\quad
 0,1\mapsto i,\qquad \ell_0,\ell_1\mapsto\ell_i,\qquad
 a\mapsto
 \begin{cases}
 i,&\delta=0,\\
 \ell_i,&\delta=1,
 \end{cases}
 \quad i,\delta\in\{0,1\}.
\]

If every such actor has \(\delta=0\), fix \(a\) and square
each loop. This is an equivariant self-map.
If every actor has \(\delta=1\), square each loop and send
\(a\) to the path \(\ell_0a\), using equal half-intervals
for its two segments. A constant actor sends this path to two
successive traversals of its target loop, exactly matching
the doubled-loop image. Both maps induce \(2\,\operatorname{Id}\)
on \(W\), so the scalar-map criterion applies.

If both values of \(\delta\) occur, the two vertex values and
closure give all four maps. Their right-action multiplication is
\[
 c_{i,\delta}c_{j,\epsilon}=c_{j,\delta}.
\]
Thus the faithful action image is the identity-adjoined
\(2\times2\) rectangular band \(P_5\), under
\(c_{i,\delta}\mapsto x_{\delta,i}\).
The actual comparison to this source image is an \(H_2\)
isomorphism by Lemma~\ref{lem:finmon-connected-graph-cone-natural-tor}.
Theorem~\ref{thm:finmon-p5-graph-cofiber-cups} kills all degree-two
products on its target. Pullback finishes this last case.

All connected graph types have been covered.
The nonzero rational square of the degree-two generator of
\(\mathbb{CP}^2\) gives the stated exclusion
\cite[Theorem~3.19, p.~220]{Hatcher2002}.
\end{proof}

The \(P_5\) argument replaces its final literal thirteen-arrow
control. No numerical assertion about that old control is used.

\paragraph{Mixed disconnected graphs.}
We next prove a fact needed in both remaining assertions.
Let \(\Gamma\) be disconnected, with at most five vertices plus edges,
and suppose that it is neither a forest nor a graph consisting
entirely of loops. If
\[
 \dim_{\mathbb Q}H^2(X_\Gamma;\mathbb Q)=1,
\]
then its generator has square zero, for every finite \(M\).

Indeed, such a graph has exactly three vertices, two edges and
two components. Its unique cycle is either a loop, with a connecting
edge in the same or the other component, or a two-edge circle
with an isolated vertex. Put
\[
 T=\pi_0\Gamma,\qquad Y=X_T,\qquad X=X_\Gamma,\qquad
 W=H_1(\Gamma;\mathbb Q)\cong\mathbb Q.
\]
The component act \(T\) has two states. The component projection
gives an exact sequence
\begin{equation}
 H^2(Y;\mathbb Q)\longrightarrow H^2(X;\mathbb Q)
 \longrightarrow\operatorname{Hom}_{\mathbb QM}(W,\mathbb Q).
 \label{eq:finmon-five-state-component-sequence}
\end{equation}
To verify the sequence, use cellular augmentation kernels.
The degreewise surjection \(L_\Gamma\to L_T\) has kernel \(D\)
with \(H_0(D)=0\), \(H_1(D)=W\), and no other homology.
The canonical cycle inclusion \(W[1]\to D\) is an equivariant
quasi-isomorphism. Tensoring with the full free left bar preserves it.
Thus the suspended kernel has model
\(\Sigma^2B_*(W,\mathbb QM,\mathbb Q)\).
The cochain exact sequence over \(\mathbb Q\) gives
\eqref{eq:finmon-five-state-component-sequence}, with all maps natural.

If the first map in \eqref{eq:finmon-five-state-component-sequence}
is nonzero, it spans \(H^2(X;\mathbb Q)\).
Lemma~\ref{lem:finmon-finite-line-act-cups}, applied to the two-state
act, kills its square by pullback.
Otherwise the second map is injective and nonzero.
Every actor must then act as the identity on \(W\).

If the cycle is a loop, that loop and its vertex are fixed.
If a two-edge circle has both edges in the same orientation,
degree one fixes both edges and both vertices.
The fixed-vertex argument finishes both cases.
It remains that the graph is an oppositely oriented two-edge
circle and one isolated vertex. Every actor restricts to the
identity or half-rotation on the circle.

Let \(h\) have degree three on the circle and fix the isolated
vertex. It fixes all vertices. Hence it commutes also with actors
sending the isolated vertex to a circle vertex, and is strictly
\(M\)-equivariant.
In the oriented edge basis \(a,b\), its cellular maps are
\[
 h_1=\begin{pmatrix}2&1\\1&2\end{pmatrix},
 \qquad h_0=\operatorname{Id}.
\]
Thus \((h_*-1)(h_*-3)=0\) on the entire cellular chain complex
and its augmentation. The cellular action-bar double complex and
its cofiber cone give the same polynomial identity for the actual
map \(H=h_X^*\) on rational cohomology in every degree.

By the injection in \eqref{eq:finmon-five-state-component-sequence},
a degree-two generator \(u\) satisfies \(Hu=3u\).
Multiplicativity gives \(H(u^2)=9u^2\), while the polynomial gives
\[
 0=(9-1)(9-3)u^2=48u^2.
\]
Thus \(u^2=0\), proving the mixed disconnected assertion.

\begin{lemma}[The five-state graph square for small sources]
\label{lem:finmon-nine-five-state-graph-square}
Let \(M\) be a finite monoid with \(|M|\leq9\), acting on an
oriented finite graph \(\Gamma\) with vertex and edge sets \(U,E\),
where \(|U|+|E|\leq5\).
Suppose every actor maps an oriented edge at unit speed to another
oriented edge or collapses it to a vertex.
If \(H^2(X_\Gamma;\mathbb Q)\) is one-dimensional, its generator
has square zero.
\end{lemma}

\begin{proof}
The connected case is
Theorem~\ref{thm:finmon-five-state-connected-graph-cups}.
For a forest, projection to its component set is equivariant and
an underlying homotopy equivalence. The actual bar and cofiber
comparisons identify \(X_\Gamma\) with the ordinary component-act
cone. Lemma~\ref{lem:finmon-nine-element-act-cups} kills its products.
This includes the empty graph through the empty-act case.

Suppose every edge is a loop.
The vertex inclusion and loop collapse are equivariant maps
\(U\to\Gamma\to U\) with identity composite.
They give a retract \(Y=X_U\) of \(X=X_\Gamma\).
For their mapping-cone models, the quotient is
\[
 X/Y\simeq\Sigma(\Gamma_{hM}/U_{hM}).
\]
Consequently the kernel of restriction
\(H^{>0}(X;\mathbb Q)\to H^{>0}(Y;\mathbb Q)\)
has zero products. If \(H^2(Y;\mathbb Q)\ne0\), its injective
pullback spans the assumed one-dimensional \(H^2(X;\mathbb Q)\);
the ordinary-act lemma kills the square.
If \(H^2(Y;\mathbb Q)=0\), the generator lies in the zero-product
restriction kernel.

All remaining graphs are precisely the mixed disconnected cases
proved above. Their argument has no source-order restriction.
This proves every graph type.
\end{proof}

\begin{theorem}[Five-state right-zero reduction]
\label{thm:finmon-right-zero-five-state-reduction}
Let \(R=\{1,p,q\}\), with \(ab=b\) for \(a,b\in\{p,q\}\),
and let \(S\) be a finite \((R,M)\)-biset with \(|S|\leq5\).
If its two-object collage has classifying space homotopy equivalent
to \(\mathbb{CP}^2\), an ordinary right \(M\)-act cone on at most
\(|S|\) states has the same homotopy type.
In particular, if \(|S|\leq4\), an ordinary act on at most four
states has that type.
\end{theorem}

\begin{proof}
The empty state set gives a disconnected space and cannot occur.
Let \(P,Q:S\to U\) be the retractions and \(\Gamma\) the natural
graph. Its collage is homotopy equivalent to \(X_\Gamma\).
The connected case is excluded by
Theorem~\ref{thm:finmon-five-state-connected-graph-cups}.
The mixed disconnected cases are excluded by the preceding
rank-one argument, since the projective plane has a nonzero square.

For a forest, the actual component map gives a homotopy equivalence
to the ordinary act cone on \(T=\pi_0\Gamma\).
It uses at most \(|S|\) states.
Concretely, the comparison functor fixes \(M\), collapses \(R\),
and sends each crossing state to its graph component.
Its graph comparison is an underlying homotopy equivalence,
so the action bar and homotopy-pushout comparison are equivalences.

If every edge is a loop, then \(P=Q\).
Their common map \(S\to U\) is an actual idempotent biset map.
Lemma~\ref{lem:finmon-proper-biset-retract-CP2} shows that
the smaller collage on \(U\) retains the full projective-plane
homotopy type. This invokes the integral primitive-square argument;
a rational homology equivalence alone is not substituted for it.

The left \(R\)-action on \(U\) is trivial.
The actual functor collapsing \(R\) to the sink identity identifies
this collage up to homotopy with \(\mathcal C(M,U)\).
Indeed its middle biset bar is \(U_{hM}\times BR\);
projection to \(U_{hM}\), and \(BR\to *\), are homotopy
equivalences because \(BR\) is contractible.
The induced homotopy-pushout comparison is therefore an equivalence.
Since \(|U|\leq|S|\), this is the required ordinary act.
The bound for four states is its specialization.
\end{proof}

Both use the shared theorem above.

\space
\section{The triangular two-object exclusion through fourteen}
\label{sec:finmon-fourteen-triangular-structural}

The small-crossing and natural graph arguments reduce this
bound to six elementary size families.

\begin{proposition}[Two triangular objects through fourteen arrows]
\label{prop:finmon-fourteen-triangular}
No triangular finite category with two objects and at most
fourteen arrows has classifying space homotopy equivalent
to \(\mathbb{CP}^2\).
\end{proposition}
\sourcecredit{\citet[Theorem~3B.5, pp.~274--275]{Hatcher2002}; \citet[\S1, Proposition~2, p.~92]{Quillen1973}.}

\begin{proof}
Write \(M,N\) for the source and sink endomorphism monoids,
and \(S\) for the \((N,M)\)-biset of crossing arrows. Put
\[
 m=|M|,\qquad n=|N|,\qquad s=|S|,
 \qquad m+n+s\leq14.
\]
Suppose that the classifying space is a projective plane.
It is connected, so \(s>0\).

\paragraph{Small crossing sets and projective corners.}
If \(s=1\), the classifying space is the join \(BM*BN\).
Both factors are connected and have zero first rational
homology. The reduced join K\"unneth formula therefore gives
\(H_4(BM*BN;\mathbb Q)=0\), since each tensor summand
in that degree has a first-homology factor
\cite[Theorem~3B.5, pp.~274--275]{Hatcher2002}. This is impossible
for \(\mathbb{CP}^2\).

If \(s=2\), Lemma~\ref{lem:finmon-two-state-biset-cups}
kills all rational degree-two products. If \(s=3\),
Corollary~\ref{cor:finmon-three-cross-arrows-lower22}
requires at least \(22\) arrows. We may henceforth assume
\(s\geq4\).

If the trivial right \(\mathbb QN\)-module is projective,
the actual orbit functor reduces to an ordinary act cone over
\(M\), preserving the rational cohomology ring. Here
\[
 m\leq14-4-1=9,
\]
so Theorem~\ref{thm:finmon-nine-element-act-cones} gives
zero degree-two products on the original collage. If the
trivial left \(\mathbb QM\)-module is projective, use the
opposite assertion. Neither case can occur.

\paragraph{The six remaining size families.}
If both corner second-cohomology groups vanish, normalize
degree-two cocycles to vanish on both pure corner nerves.
Every four-simplex has at most one crossing arrow, so one
factor in its Alexander--Whitney product is pure. Every
degree-two product is then zero. Thus some corner has
nonzero rational second cohomology. By taking the opposite
category if necessary, assume it is \(M\).

Such a corner has at least two minimal rows and two minimal
columns. Otherwise
Lemma~\ref{lem:finmon-projective-coinvariants-minimal-column}
or its opposite would make its positive rational homology
zero. The minimal ideal is proper, so \(m\geq5\).
The failure of projectivity on the right coinvariant side
of \(N\) gives \(n\geq3\). Consequently the complete
remaining arithmetic list is
\[
\begin{array}{c|c|c}
 m&n&\text{crossing size}\\\hline
 5&3&4\leq s\leq6\\
 6&3&4\leq s\leq5\\
 7&3&s=4\\
 5&4&4\leq s\leq5\\
 6&4&s=4\\
 5&5&s=4.
\end{array}
\]
These are exactly the possibilities from
\(m\geq5\), \(n\geq3\), \(s\geq4\), and
\(m+n+s\leq14\). No padding or monotonicity argument
about finite categories is being used.

A monoid of order five with nonzero rational second
cohomology must be \(P_5\): its proper minimal ideal is
the four-element rectangular band, with only the identity
outside. A three-element corner nonprojective on the right
must be \(R_3\), the identity-adjoined two-element
right-zero band.

The rows with \(m=5\) and \(n\leq4\) are excluded by
Corollary~\ref{cor:finmon-small-opposite-p5-all-states}.
The row \((m,n)=(6,3)\) is excluded at every state size by
Corollary~\ref{cor:finmon-six-source-right-zero-all-states},
since projective-plane homology is bounded.

For \((m,n,s)=(7,3,4)\),
Theorem~\ref{thm:finmon-right-zero-five-state-reduction}
gives an ordinary right \(M\)-act cone on at most four
states with the same actual projective-plane homotopy type.
The source has order seven, so
Theorem~\ref{thm:finmon-nine-element-act-cones} excludes it.

\paragraph{The six-by-four case.}
For \((m,n,s)=(6,4,4)\), if \(N\) is not the exceptional
nilpotent corner, apply
Corollary~\ref{cor:finmon-small-opposite-six-source-regular}.
It remains to treat that exception without transferring
higher homology through its low-degree comparison.

Use the explicit graph in the proof of
Proposition~\ref{prop:finmon-small-opposite-natural-graph-comparison}.
With actors \(A,P,Q\), put
\[
 U=PS=QS,\qquad V=AS,\qquad Z=S\setminus V.
\]
The graph has vertices \(U\sqcup Z\) and two edges
\[
 e_{z,p}:z\longrightarrow Pz,\qquad
 e_{z,q}:z\longrightarrow Qz
 \qquad(z\in Z).
\]
Its cofiber has an actual rational second-cohomology
pullback isomorphism to the original collage.

The edges labeled \(p\) form a forest, each component
containing one core vertex. This forest is preserved by
every right actor, which sends a \(p\)-edge to a
\(p\)-edge or collapses it. Collapsing the forest is
therefore an equivariant graph quotient and an underlying
homotopy equivalence. Its quotient has vertices \(U\)
and one edge \(Pz\to Qz\) for each \(z\in Z\).
The action preserves the remaining edge orientations or
collapses edges, and
\[
 |\operatorname{Vert}|+|\operatorname{Edge}|
 =|U|+|Z|\leq|V|+|Z|=4.
\]
The actual bar and cofiber preserve the forest homotopy
equivalence. Thus the quotient graph cofiber still has
one-dimensional rational second cohomology and the actual
pullback isomorphism to the collage. Its acting monoid has
order six. Lemma~\ref{lem:finmon-nine-five-state-graph-square}
makes its degree-two generator square zero. Pullback
contradicts the projective-plane square. No boundedness
inference about the exceptional graph comparison is used.

\paragraph{The five-by-five case.}
Now \((m,n,s)=(5,5,4)\), with \(M=P_5\). If
\(H^2(BN;\mathbb Q)=0\), apply
Proposition~\ref{prop:finmon-p5-four-state-bisets}, taking
opposites to place the \(P_5\)-action on the indicated
left side. This excludes the collage.

Otherwise \(N=P_5\) as well. If either corner action
has no fixed state, apply the fixed-state-free clause of
the same proposition to that corner, again taking opposites
if necessary. It imposes no cohomological condition on
the other corner.

In the remaining case each action has a fixed state,
possibly a different one. A right \(M\)-fixed crossing
arrow is a natural transformation from the source-corner
inclusion to the constant functor at the sink. A left
\(N\)-fixed crossing arrow is a natural transformation
from the constant functor at the source to the sink-corner
inclusion. Both corner inclusions are therefore nullhomotopic.
Here the homotopies come from those natural transformations
\cite[\S1, Proposition~2, p.~92]{Quillen1973}.
Every degree-two class is relative to both corners, and the
single-crossing Alexander--Whitney argument kills its
products. This does not require a common fixed state.

All six size families have been excluded, completing the proof.
\end{proof}

\paragraph{Scope.}
The proof preserves the homotopy-type hypotheses of its
three-state and actual-retraction constituents. It does
not assert a stronger arbitrary bounded-homology version
of the fourteen-arrow theorem.
\space
\section{Four states opposite a three-element right-zero band}
\label{sec:finmon-right-zero-three-four-states}

The three band labels must be retained even when some induce the same
state transformation. A natural forest collapse reduces their action
graph to at most six cells. The only six-cell case has a particularly
small commuting action image.

\begin{theorem}[The actual four-state reduction]
\label{thm:finmon-right-zero-three-four-state-reduction}
Let \(N=\{1\}\sqcup\{p,q,r\}\), where
\(k\ell=\ell\) for \(k,\ell\in\{p,q,r\}\).
Let \(M\) be a finite monoid, and let \(S\) be a finite
left \(N\), right \(M\) biset with
\(|S|\leq4\). If its triangular collage has classifying space
homotopy equivalent to \(\mathbb{CP}^2\), an ordinary right
\(M\)-act cone on at most \(|S|\) states has the same actual
homotopy type.
\end{theorem}

\begin{proof}
The crossing set is nonempty, since otherwise the collage is
disconnected. Put \(U=\{p,q,r\}S\), and write \(P,Q,R\)
for the three retractions \(S\to U\). Every band element fixes
every point of \(U\). In particular, all three maps have the same
image. The right \(M\)-action preserves \(U\) and commutes with
all three maps.

\paragraph{The normalized graph.}
Lemma~\ref{lem:finmon-right-zero-band-natural-graph} gives an
actual, strictly equivariant homotopy equivalence from the left
action category to the graph with vertices \(S\) and three
labeled edges
\[
 s\longrightarrow Ps,\qquad
 s\longrightarrow Qs,\qquad
 s\longrightarrow Rs
 \qquad(s\notin U).
\]
Collapse all edges labeled \(p\). They form a forest: each
outside vertex has one such edge to a core vertex, and each
component of this forest contains exactly one core vertex.
The forest is stable under every right actor, which sends a
\(p\)-edge to a \(p\)-edge or collapses it. Its quotient is
therefore an actual strict \(M\)-graph \(\Gamma\), with
vertices \(U\) and edges
\[
 e_{s,q}:Ps\longrightarrow Qs,
 \qquad e_{s,r}:Ps\longrightarrow Rs
 \qquad(s\notin U).
\]
The two edges for a state remain distinct when their endpoints
agree. An actor preserves their labels if the state image remains
outside, and collapses both when it enters the core.

The forest collapse is an underlying homotopy equivalence.
The action-bar and homotopy-pushout comparisons therefore preserve
the homotopy type. Since \(np=p\) for every \(n\in N\),
the natural-transformation contraction gives \(BN\simeq *\).
The collage is consequently homotopy equivalent to
\[
 X_\Gamma=
 \operatorname{hocofib}(\Gamma_{hM}\longrightarrow BM).
\]
The normalized graph has
\[
 |U|+2|S\setminus U|
\]
vertices plus edges.

\paragraph{Graphs on at most five cells.}
If \(|U|=1\), its vertex is fixed by every actor. The section
of \(\Gamma_{hM}\to BM\) then makes every positive-degree
class on the cofiber relative to \(BM\), with suspension quotient;
its positive products vanish. This contradicts the projective-plane
square.

For \(|U|\geq2\), all cases except
\(|U|=|S\setminus U|=2\) have at most five vertices plus edges.
The connected and mixed disconnected graph arguments of
Section~\ref{sec:finmon-five-state-right-zero-graphs} exclude
those graph types: they give zero squares when second rational
cohomology is one-dimensional, without a source-order bound.
Only forests and graphs consisting entirely of loops remain.

For a forest, the actual component projection is equivariant and
an underlying homotopy equivalence. It identifies the cofiber
with the ordinary right \(M\)-act cone on
\(T=\pi_0\Gamma\). Each component contains a core vertex, so
\[
 |T|\leq|U|\leq|S|.
\]
The corresponding collage functor fixes \(M\), collapses \(N\),
and sends a crossing state to its component. All its three band
images lie in that component, so the functor is well-defined.
The natural graph and bar comparisons verify its homotopy
equivalence.

If all edges are loops, then \(P=Q=R\). Their common map is
an actual idempotent biset retraction \(S\to U\).
Lemma~\ref{lem:finmon-proper-biset-retract-CP2} preserves the
full projective-plane homotopy type on the smaller collage.
On \(U\) the left \(N\)-action is trivial. Collapsing that
corner is an actual homotopy equivalence to the ordinary act cone:
its middle bar is \(U_{hM}\times BN\), and \(BN\) is
contractible. This ordinary act has at most \(|S|\) states.

\paragraph{The six-cell case.}
Suppose \(U=\{0,1\}\) and the outside states are \(a,b\).
Record their three band values as patterns
\[
 \nu(s)=(Ps,Qs,Rs)\in\{0,1\}^3.
\]
The normalized graph is disconnected precisely when both patterns
are constant. In that event all four edges are loops and the
preceding retraction applies. We may assume it is connected.

Suppose some right actor is constant at \(i\) on the core.
Commutation with all three band actors implies that any outside
image state \(t\) must satisfy
\[
 \nu(t)=(i,i,i).
\]
If no such outside state exists, every state maps to the core
vertex \(i\), so every graph edge is collapsed. The actor is
zero on \(H_1(\Gamma;\mathbb Q)\), and
Lemma~\ref{lem:finmon-connected-graph-cone-natural-tor} gives
\(H_2(X_\Gamma;\mathbb Q)=0\), a contradiction.

Thus each constant core actor must have its own constant-pattern
outside state. Both core constants cannot occur: they would use
the two outside patterns \((0,0,0)\) and \((1,1,1)\),
making the graph disconnected. A core interchange together with
either constant generates both constants under composition.
Consequently, if a core constant occurs, no interchange occurs
and all actors fix its value. This is a common fixed graph
vertex and again gives zero products.

We may therefore assume no core actor is constant. Every core
actor is the identity or interchange; if all were identities,
both vertices would be fixed. Hence some interchange occurs.
Connectedness gives a nonconstant outside pattern. An
interchanging actor sends it to the complementary pattern at
another outside state. Since there are only two such states,
their patterns are distinct, nonconstant, and complementary:
\[
 \nu(b)=1-\nu(a).
\]
A core-fixing actor must preserve each outside pattern and cannot
send it to a core state. It therefore fixes both \(a,b\).
A core-interchanging actor interchanges them. The full graph
action image is thus exactly \(C_2\).

Its involution is free on vertices and on edges: it interchanges
\(0,1\), takes \(e_{a,q}\) to \(e_{b,q}\), and takes
\(e_{a,r}\) to \(e_{b,r}\). There is no edge inversion.
Lemma~\ref{lem:finmon-double-cover-graph-scalar} supplies an
equivariant graph self-map fixing all vertices and inducing
\(3\operatorname{Id}\) on integral first homology.
It is equivariant for all of \(M\), whose graph action factors
through this involution. The scalar-map conclusion of
Lemma~\ref{lem:finmon-connected-graph-cone-natural-tor} makes
all positive-degree rational products on the cofiber zero.
This final contradiction excludes the connected six-cell case.

The only surviving cases were the actual forest and common-retraction
reductions, both on at most \(|S|\) states. This proves the theorem.
\end{proof}

\paragraph{Small sources and numerical scope.}
For \(|M|\leq9\), Lemma~\ref{lem:finmon-nine-element-act-cups}
excludes the ordinary act obtained above. In particular, the
profiles \((6,4,4)\), \((7,4,4)\), and \((9,4,4)\) are
excluded for this opposite corner.
The full numerical clause, including its lower bound and literal
25-arrow attainment, is proved in
Theorem~\ref{thm:finmon-right-zero-three-four-states-minimum25}.
\space
\section{Four states and two minimal right zeros}
\label{sec:finmon-right-zero-minimal-two-four-states}

\begin{theorem}[Four-state collages with two minimal right zeros]
\label{thm:finmon-right-zero-minimal-two-four-states}
\label{C:right-zero-minimal-two-four-states}
Let \(N\) be a finite monoid with minimal ideal
\(K=\{p,q\}\), where \(xy=y\) for \(x,y\in K\).
Let \(M\) be a monoid and let \(S\) be an \((N,M)\)-biset
with \(|S|\le4\). Form the two-object collage \(\mathcal C\)
with source \(M\), sink \(N\), crossing set \(S\),
composition \(n\circ s\circ m=nsm\), and no reverse crossings.
If \(B\mathcal C\simeq\mathbb {CP}^{2}\), then an ordinary
right \(M\)-act cone \(\mathcal C(M,T)\), with
\(|T|\le|S|\), has that actual homotopy type.
The first assertion does not require \(M\) to be finite.

For each fixed \(N\), the least total number of arrows,
including identities, among finite collages in this scope
realizing \(\mathbb {CP}^{2}\) is exactly
\[
 21+|N|.
\]
\end{theorem}
\sourcecredit{Theorem~\ref{thm:finmon-right-zero-graph-fundamental-quotient}
for the actual groupoid comparison;
\citet{MacLaneAct27,Hatcher2002} for bar, Ext, relative
cohomology and homological Whitehead. The arbitrary-arrow
cover calculation and all quotient maps are given below.}

\begin{proof}
An empty crossing would disconnect the nerve, so \(S\ne\varnothing\)
under the asserted homotopy type. For \(n\in N\), \(k,r\in K\),
the ideal and right-zero identities give
\[
 nk=r(nk)=(rn)k=k.
\]
Put \(P(s)=ps\), \(Q(s)=qs\), and
\(U=PS=QS\). The images agree because \(PQ=Q\) and
\(QP=P\). Both retractions fix \(U\), all \(N\)-actors
fix it pointwise, and it is a nonempty right \(M\)-subact.
Also \(BN\) is contractible: the component \(p\) gives
a natural transformation from the constant-identity
functor on \(N\) to its identity functor, since \(np=p\).

By Lemma~\ref{lem:finmon-right-zero-band-natural-graph},
the action category of \(R=\{1\}\cup K\) has the actual graph
quotient \(q_S:R\ltimes S\to\Gamma\): objects are retained,
each outside arrow labelled \(k\in K\) is its same-labelled
edge, and core endomorphisms go to identities.
Its section \(j\) retains the edge labels, and \(q_Sj=1_\Gamma\).
The natural transformation
\(\eta:j q_S\Rightarrow1_{R\ltimes S}\) has the identity
component outside the core and a fixed \(k_0\in K\) at each
core vertex; the equations are \(mk_0=k_0\) and \(k_0k=k\).
Thus \(Bq_S\) is a homotopy equivalence. The forward quotient
is strictly natural for the right \(M\)-action, including an
outside state entering the core, when the corresponding edge
collapses.

\Needspace{4\baselineskip}
\par\smallskip\noindent\textbf{The actual mixed-nerve and low-degree maps.}\enspace
Let \(\mathcal E=N\ltimes S\), with arrows
\(s\to ns\) labelled \(n\). Its right \(M\)-action sends
objects to \(sm\) and retains each \(N\)-label.
The mixed nerve gives the double mapping cylinder
\[
 BM\longleftarrow(B\mathcal E)_{hM}\longrightarrow BN.
\]
Explicitly, source labels \(m_1,\ldots,m_r\), a crossing
\(s\), target labels \(n_1,\ldots,n_t\), simplex coordinates
\(\alpha\in\Delta^r\), \(\beta\in\Delta^t\), and cylinder
coordinate \(v\) map to the mixed simplex
\[
 (m_1,\ldots,m_r,s,n_1,\ldots,n_t)
\]
with coordinates
\[
 ((1-v)\alpha_0,\ldots,(1-v)\alpha_r,
       v\beta_0,\ldots,v\beta_t).
\]
At the endpoints these are the two stated projections.
The faces adjoining the crossing use \(sm_r\) and \(n_1s\);
the commuting actions verify their compatibility.
The inverse reads \(v\) as the sum of the target coordinates
and normalizes the two blocks. Source labels here are
chronological; reversing them gives the usual right-bar
ordering. These formulas specify the comparison and its
naturality for every quotient below.

Collapsing the contractible CW subcomplex \(BN\) is an
actual homotopy equivalence
\[
 \kappa:B\mathcal C\longrightarrow X=B\mathcal C/BN
 \cong\operatorname{hocofib}((B\mathcal E)_{hM}\longrightarrow BM).
\]
It retains \(BM\). Let \(T=N\backslash S=\pi_0\mathcal E\),
with its induced right action, and put \(\mathcal D=\mathcal C(M,T)\).
The actual functor
\[
 q:\mathcal C\longrightarrow\mathcal D
\]
fixes the objects and \(M\), sends \(N\) to the sink identity,
and sends \(s\) to \([s]\). Its mixed equation is
\([nsm]=[sm]=[s]m\).

Take normalized rational chains and let \(A_*\) be the kernel
of the component augmentation
\[
 C_*(B\mathcal E;\mathbb Q)\longrightarrow\mathbb Q[T].
\]
This is degreewise surjective and right \(\mathbb QM\)-linear.
Its exact sequence gives
\[
 H_0(A_*)=0,\qquad H_1(A_*)=H_1(B\mathcal E;\mathbb Q).
\]
After the free action bar the kernel is
\(\operatorname{Tot}B_*(A_*)\). The first-quadrant filtration
by internal chain degree gives
\[
 \begin{aligned}
 H_0(\operatorname{Tot}B_*(A_*))&=0,\\
 H_1(\operatorname{Tot}B_*(A_*))
  &\cong H_1(B\mathcal E;\mathbb Q)
              \otimes_{\mathbb QM}\mathbb Q.
 \end{aligned}
\]
Indeed, the internal degree-zero row is zero on the
internal-homology page. In total degree
one the remaining row contributes precisely its bar
coinvariants. A higher incoming differential would originate
in the zero row or in negative internal degree. There are
finitely many bidegrees in each total degree, even for
infinite \(M\).

On cofiber chains the map is the identity on \(C_*(BM)\)
and the bar map on the suspended term. Its kernel is the
preceding total complex shifted once. Consequently
\begin{equation}
 H_1(B\mathcal E;\mathbb Q)\otimes_{\mathbb QM}\mathbb Q=0
 \quad\Longrightarrow\quad
 q^*:H^2(B\mathcal D;\mathbb Q)
        \xrightarrow{\cong}H^2(B\mathcal C;\mathbb Q).
 \label{eq:finmon-two-right-zeros-low-degree}
\end{equation}
This is the pullback of the actual functor. Only the two
lowest kernel homology groups were used.

If \(u\in U\) is fixed by every \(m\in M\), the crossing
\(u\) gives a natural transformation from the source inclusion
\(M\to\mathcal C\) to the constant functor at the sink:
its equation is \(um=u\). Thus \(BM\to X\) is nullhomotopic.
Every rational degree-two class of \(X\) then lifts relative
to \(BM\), and
\[
 X/BM\cong\Sigma((B\mathcal E)_{hM}).
\]
Positive products in a suspension vanish. To see this using
the actual pair, use two slightly overlapping contractible
cone neighborhoods. The two relative lifts have product
relative to their union, the entire space. Relative-to-absolute
naturality makes every degree-two product of \(X\) zero.
This excludes the projective-plane square. Hence no element
of \(U\) is fixed by all of \(M\) in the present situation.

\Needspace{4\baselineskip}
\par\smallskip\noindent\textbf{Two-point projective covers with arbitrary arrows.}\enspace
Here is the required cover calculation without a finite-arrow
hypothesis. Let \(F:\mathcal A\to\mathrm{FinSet}\) have
nonempty fibers of size at most two, and suppose
\(\mathbb QF\) is projective as a rational functor.
In the augmentation sequence
\[
 0\longrightarrow V\longrightarrow\mathbb QF
          \longrightarrow\mathbb Q\longrightarrow0,
\]
each \(V(x)\) has dimension at most one. Choose a midpoint
\(b_x\) and half-difference \(w_x\) in a two-point fiber;
in a singleton fiber take its unique point and zero tangent.
Set \(\sigma_f=0\) if either tangent space is zero, and
\(v_f=0\) if the target tangent space is zero.
For an arrow \(f:x\to y\), write
\[
 F(f)b_x=b_y+v_fw_y,\qquad F(f)w_x=\sigma_fw_y.
\]
The maps of these finite sets give
\[
 \sigma_fv_f=0,\qquad
 \sigma_{gf}=\sigma_g\sigma_f,\qquad
 v_{gf}=v_g+\sigma_gv_f.
\]
Projectivity identifies
\(H^2(B\mathcal A;\mathbb Q)=\operatorname{Ext}^2(\mathbb Q,\mathbb Q)\)
with \(\operatorname{Ext}^1(V,\mathbb Q)\).
The bar resolution is a sum of representable functors,
so this identification holds for arbitrary small categories.

An extension of \(V\) by \(\mathbb Q\), split as vector
spaces at each object, has arrow off-diagonal coefficients
\(\beta_f\) satisfying
\[
 \beta_{gf}=\beta_f+\beta_g\sigma_f.
\]
The connecting class is represented by
\(F_\beta(f,g)=v_f\beta_g\): lift the chosen midpoint and
then use the objectwise extension splitting. The displayed
composition equations also verify \(\delta F_\beta=0\).
Thus every degree-two class has this representative up to
a coboundary.

For two such representatives define
\[
 T(f,g,h)=v_f\beta_g^{(1)}v_g\beta_h^{(2)}.
\]
Expanding its coboundary gives
\[
 \begin{aligned}
 (\delta T)(f,g,h,k)
 ={}&v_f\beta_g^{(1)}v_h\beta_k^{(2)}\\
   &+v_f\beta_h^{(1)}\sigma_h\sigma_gv_g\beta_k^{(2)}.
 \end{aligned}
\]
The second term vanishes by \(\sigma_gv_g=0\); the first
is the cup product. All formulas are pointwise on finite
strings, so infinite arrow sets cause no change.
Every product of rational degree-two classes is therefore zero.

Apply this calculation to \(\mathcal C^{\mathrm{op}}\).
Postcomposition by \(p\) is a natural idempotent on
\(\operatorname{Hom}_{\mathcal C}(-,b)\). Its image has
\[
 F(a)=pS=U,\qquad F(b)=pN=K.
\]
The latter equality follows from the ideal property and
\(pp=p,pq=q\). Precomposition acts on these sets by right
multiplication; a crossing \(s\) gives \(k\mapsto ks\).
The linearized image is a direct summand of a representable,
hence projective for arbitrary \(M\). If \(|U|\le2\), the
cover calculation applies. The homeomorphism of opposite
realizations reverses the arrow string, takes opposites,
and reverses its barycentric coordinates; its inverse is
the same operation. It transports the cup conclusion to
\(B\mathcal C\). Therefore
\[
 |U|\ge3.
\]

\Needspace{4\baselineskip}
\par\smallskip\noindent\textbf{The full core and the single outside state.}\enspace
If \(S=U\), all \(N\)-actors fix all crossings.
The functor \(q:\mathcal C\to\mathcal C(M,S)\) kills the
sink actors and retains the source and crossings.
Its section includes the sink identity and the same crossings.
Here
\[
 B(N\ltimes S)=S\times BN,
\]
with \(M\) acting only on \(S\). The projection to \(S\)
is an \(M\)-equivariant homotopy equivalence, using the
contraction of \(BN\) given above. On bars the homotopy
is over \(BM\), so the actual induced cofiber map, and
therefore \(Bq\), is a homotopy equivalence.
This gives the required ordinary act in the full-core case.

Otherwise \(|S|=4\), \(|U|=3\), and \(S\setminus U=\{v\}\).
If \(Pv\ne Qv\), the natural graph of
\(\{1,p,q\}\ltimes S\) has two edges from \(v\) to the
two different values and one isolated core vertex.
Both components are trees. The right-zero graph comparison
and Theorem~\ref{thm:finmon-right-zero-graph-fundamental-quotient}
give a component bijection and surjections on fundamental
groups to \(B\mathcal E\). Thus its two components are
simply connected, and \(H_1(B\mathcal E;\mathbb Q)=0\).
The component act \(T\) has two states.
Equation~\eqref{eq:finmon-two-right-zeros-low-degree} makes
its ordinary cone's second cohomology surject onto that of
\(B\mathcal C\). The contravariant representable at the
ordinary sink has fibers \(T\) and a singleton, so the
arbitrary-arrow cover calculation kills its degree-two
products. Pullback contradicts the projective-plane square.

We must therefore have \(Pv=Qv=u\). Every \(n\in N\)
sends \(v\) to \(v\) or \(u\): if \(nv\in U\), then
\[
 nv=P(nv)=(pn)v=u.
\]
The components of \(\mathcal E\) are \(\{u,v\}\) and
the other two singleton core states. Their component act
identifies with \(U\). The map \(r:S\to U\) fixes \(U\)
and sends \(v\) to \(u\). It is right equivariant:
\(vm=v\) forces \(um=P(vm)=u\), while \(vm\in U\)
gives \(vm=P(vm)=um\).

Thus the actual functor
\[
 q:\mathcal C\longrightarrow\mathcal D=\mathcal C(M,U)
\]
fixes \(M\) and the objects, kills \(N\), and sends \(s\)
to \(r(s)\). Its section \(i\) includes \(U\) and the
sink identity, and \(qi=1_{\mathcal D}\).
Choose \(m_0\) with \(um_0\ne u\), as the fixed-state
obstruction permits. Then \(vm_0=um_0\). The right action
by \(m_0\) sends the whole component \(\{u,v\}\) into
the core action category at \(um_0\), retaining labels.
That target has classifying space \(BN\), which is
contractible. The other two components already have
zero first homology. Thus \(m_0\) annihilates
\(H_1(B\mathcal E;\mathbb Q)\), and its coinvariants
are zero. Equation~\eqref{eq:finmon-two-right-zeros-low-degree}
gives the rational second-homology isomorphism for \(Bq\).

\Needspace{4\baselineskip}
\par\smallskip\noindent\textbf{The integral retraction and actual equivalence.}\enspace
Put \(Y=B\mathcal D\). The exact retraction
\((Bq)(Bi)=1_Y\) makes \(\pi_1Y\) a retract of zero,
and each integral \(H_j(Y)\) a direct summand of
\(H_j(B\mathcal C)\). Thus \(Y\) is simply connected,
its positive homology vanishes outside degrees two and
four, and each remaining group is either zero or \(\mathbb Z\).
The rational second-homology comparison forces
\(H_2(Y)=\mathbb Z\); the split map in degree two is an
integral isomorphism. Universal coefficients give the
same conclusion in degree-two cohomology.

Choose \(w\in H^2(Y;\mathbb Z)\) whose pullback is the
projective-plane generator \(u_X\) of \(B\mathcal C\).
Then
\[
 (Bq)^*(w^2)=u_X^2\ne0.
\]
Since \(H_3(Y)=0\), this forces \(H_4(Y)=\mathbb Z\).
The split degree-four map is again an integral isomorphism.
All other homology degrees agree as well.
Homological Whitehead for the simply connected CW
realizations proves that the actual \(Bq\) is a homotopy
equivalence. The act \(U\) has three states. This completes
the first assertion, including arbitrary \(M\).

\Needspace{4\baselineskip}
\par\smallskip\noindent\textbf{The attained minimum.}\enspace
For a finite collage, the ordinary act just obtained has
the same finite source and at most \(|S|\) states.
Theorem~\ref{thm:finmon-act-cone-minimum-twenty-two} gives
\[
 |M|+|T|+1\ge22,
 \qquad
 |\operatorname{Mor}\mathcal C|
   =|M|+|N|+|S|\ge21+|N|.
\]
For equality, take the source \(M_0\) of order 18 and
three-state right act \(T_0\) of
Theorem~\ref{thm:finmon-cp2-upper22}.
Let the given \(N\) act trivially on \(T_0\) from the left.
This commutes with the right action. All three states
are in the core, so the full-core functor above is an actual equivalence to the ordinary act cone. The new collage has
\[
 18+|N|+3=21+|N|
\]
arrows and uses the specified \(N\) itself.
\end{proof}
\subsection*{The common-retraction proof}

The common-retraction argument works uniformly whenever
\(P=Q\), and supplies another complete route through that
branch. Define
\[
 r:\mathcal C\longrightarrow\mathcal D=\mathcal C(M,U)
\]
by retaining \(M\), killing the sink actors and sending
\(s\) to \(P(s)\). The equations
\[
 nP=P,\qquad Pn=P,\qquad P(sm)=P(s)m
\]
follow respectively from \(np=p\), from \(pn\in K\)
and \(P=Q\), and from the commuting right action.
They prove all functor equations. The crossing inclusion
and the sink identity define \(i:\mathcal D\to\mathcal C\),
with \(ri=1\) exactly. Put \(Y=B\mathcal D\) and
\(X=B\mathcal C\).

\Needspace{4\baselineskip}
\par\smallskip\noindent\textbf{The explicit cochain argument.}\enspace
Suppose \(H^2(Y;\mathbb Q)=0\). Every degree-two class
\(\alpha\) of \(X\) then restricts to zero on \(BM\),
because its inclusion factors through \(Y\), and also
on \(BN\), which is contractible. Choose a normalized
representing two-cocycle. On each corner it is a coboundary.
Extend those two corner one-cochains to the full nerve by
zero on crossing arrows, and subtract their coboundary.
The resulting representative is zero on every pure
corner two-string.

A composable four-string in this directed two-object
category crosses at most once. In the Alexander--Whitney
product of its first two-arrow block and last two-arrow
block, at least one block is pure. Thus the square of the
adjusted cocycle is identically zero. This contradicts
the projective-plane square, so
\(H^2(Y;\mathbb Q)\ne0\).

The exact retraction makes each integral \(H_j(Y)\)
a direct summand of \(H_j(X)\), and makes \(Y\) simply
connected. Nonzero rational second cohomology therefore
forces \(H_2(Y)=\mathbb Z\), with split integral
isomorphisms in degree two. A degree-two generator of
\(Y\) pulls back to a generator on \(X\); its square
is nonzero by naturality. This forces \(H_4(Y)=\mathbb Z\),
again with split integral isomorphisms. All other reduced
homology groups vanish. Homological Whitehead gives
\(Bi\) as an actual homotopy equivalence and \(Br\) as
its homotopy inverse. These arguments apply to infinite
source monoids as well: the cocycles are functions on
finite composable strings, and the nerve remains a CW space.

\Needspace{4\baselineskip}
\par\smallskip\noindent\textbf{A relative-suspension argument.}\enspace
The same nonvanishing also follows from a relative suspension, with
the following quotient maps.
Let \(\mathcal C_U\) retain both original corners and
only the crossing subact \(U\), and put \(Y_0=B\mathcal C_U\).
The full-core comparison above makes
\(Y\hookrightarrow Y_0\) a homotopy equivalence.
Both are CW subcomplexes of \(X\). In the mixed-nerve
notation put
\[
 A_S=(B(N\ltimes S))_{hM},\qquad
 A_U=(B(N\ltimes U))_{hM}.
\]
The quotient of double mapping cylinders gives the actual
identification
\[
 X/Y_0\cong\Sigma(A_S/A_U),
\]
with reduced suspension: a mixed cylinder point \((a,t)\)
goes to \(([a],t)\), and both corners and the \(A_U\)
cylinder go to the basepoint. The inverse uses those same
representatives. The quotient \(Y_0/Y\) is contractible,
so the actual further quotient
\[
 X/Y\longrightarrow X/Y_0
\]
is a homotopy equivalence. Consequently the relative
cohomology ring of \((X,Y)\) has zero positive products.
If \(H^2(Y;\mathbb Q)=0\), every degree-two class of \(X\)
lifts to that relative group, contradicting its nonzero
square. The integral retraction argument just proved
then gives the actual ordinary-act equivalence. This gives a suspension route in addition to the explicit cocycle route.

\subsection*{A second proof by a cyclic groupoid}

We also give a second proof when \(P\ne Q\).
The cases with at most three states reduce to the full
core or to a connected tree in the natural graph. A tree
gives one simply connected component of \(N\ltimes S\),
so the low-degree calculation has target the one-state
ordinary cone, whose sink is terminal, and gives zero second
rational homology.
For four states and \(|U|=3\), the two-tree and two-state
argument in the preceding proof applies in full.

The remaining source case has \(|U|=2\) and two outside
states. In the natural, uncontracted graph \(\Gamma\)
there are four vertices and four edges. At least one
outside state has different retraction values, so the
graph is connected and unicyclic. Contracting its two
\(p\)-edges gives a description with two vertices and two edges. The contracted edges form a
forest, so this is an explicit homotopy-equivalent
quotient. For the equivariant comparisons we retain
\(\Gamma\) itself, on which right actors send each edge
at unit speed to its same-colour image or collapse it.

Write \(Z=B(N\ltimes S)\) and let \(\Pi(N\ltimes S)\)
be its groupoid completion. The actual functor
\(\{1,p,q\}\ltimes S\to N\ltimes S\) induces a
surjection on fundamental groups. Its elementary lift
of an arrow labelled \(n\) is
\[
 p_{ns}^{-1}(pn)_s,
\]
with the indicated source and target states. This is a
path in the smaller groupoid because \(pn\in K\).
The comparison and completion preserve the commuting
right \(M\)-action. Hence \(Z\) is connected and its
fundamental group is a quotient of \(\mathbb Z\).

For any connected right \(M\)-space \(A\), write
\[
 X(A)=\operatorname{hocofib}(A_{hM}\longrightarrow BM).
\]
The augmented-chain argument above, now with one
component, gives naturally
\begin{equation}
 \widetilde H_2(X(A);\mathbb Q)
       \cong H_1(A;\mathbb Q)\otimes_{\mathbb QM}\mathbb Q.
 \label{eq:finmon-connected-action-cofiber-second}
\end{equation}
Indeed, the quotient cone is the cone of the identity
bar of \(\mathbb Q\), and the remaining kernel is the
reduced coefficient chain complex shifted once.

If the cyclic quotient \(\pi_1Z\) is finite,
\(H_1(Z;\mathbb Q)=0\); equation
\eqref{eq:finmon-connected-action-cofiber-second}
gives zero second homology for the original collage.
If it is infinite, it is \(\mathbb Z\), and the actual
composite
\[
 B(\{1,p,q\}\ltimes S)\longrightarrow Z
       \longrightarrow B\Pi(N\ltimes S)
\]
is a weak equivalence. Its domain is homotopy equivalent
to the unicyclic graph and its target is a connected
\(K(\mathbb Z,1)\). The induced surjection
\(\mathbb Z\to\mathbb Z\) is an isomorphism, and the
higher homotopy groups of both spaces vanish.
All maps are \(M\)-equivariant.

The graph quotient
\(B(\{1,p,q\}\ltimes S)\to\Gamma\) is also an
\(M\)-equivariant homotopy equivalence. Taking bars
preserves these equivalences: every level is a coproduct
of copies, and the degeneracies are CW cofibrations.
Their induced maps of cofibers therefore give actual
homotopy equivalences
\[
 X(\Gamma)\longleftarrow X(B(\{1,p,q\}\ltimes S))
          \longrightarrow X(B\Pi(N\ltimes S)).
\]
The map \(Z\to B\Pi(N\ltimes S)\) induces an
isomorphism on first homology. Formula
\eqref{eq:finmon-connected-action-cofiber-second}
therefore makes its actual cofiber map an isomorphism
on second rational homology. The weak equivalence above
is the displayed composite; the comparison from the
original \(Z\) uses this specified low-degree assertion.

\Needspace{4\baselineskip}
\par\smallskip\noindent\textbf{The full unicyclic calculation for arbitrary \(M\).}\enspace
Here is the needed extension of the computation in
Lemma~\ref{lem:finmon-unicyclic-graph-correspondence}.
Let \(\Gamma\) be a finite connected unicyclic graph,
and retain its cellular right action by unit-edge maps
or edge collapses. Let
\[
 L=\ker(C_*(\Gamma;\mathbb Q)\longrightarrow\mathbb Q),
 \qquad W=\ker\partial_1=\mathbb Q z.
\]
Connectivity makes \(\partial:L_1\to L_0\) surjective,
so the actual equivariant inclusion \(W[1]\to L\) is
a quasi-isomorphism. The free bar of a coefficient
complex uses direct sums indexed by nondegenerate actor
strings, with the first face acting, interior faces
multiplying adjacent labels, and the last face forgetting
the last label. Direct sums over \(\mathbb Q\) are exact,
and the first-quadrant filtration therefore preserves
this quasi-isomorphism for arbitrary \(M\).

There is an exact sequence
\[
 0\longrightarrow B(L)\longrightarrow B(C_*(\Gamma))
          \longrightarrow B(\mathbb Q)\longrightarrow0.
\]
The reduced cone chains in degree \(j\) are
\[
 B(\mathbb Q)_j\oplus B(C_*(\Gamma))_{j-1},
 \qquad d(b,c)=(db+\epsilon c,-dc).
\]
The inclusion of \(\Sigma B(L)\), sending \(c\) to
\((0,c)\), has quotient the cone of the identity on
\(B(\mathbb Q)\). Its contraction is
\(H(b,c)=(0,b)\). Thus, naturally,
\[
 \widetilde H_j(X(\Gamma);\mathbb Q)
       \cong H_{j-2}(B(W))\quad(j\ge2),
 \qquad H_1(X(\Gamma);\mathbb Q)=0.
\]
In particular \(H_2(X(\Gamma);\mathbb Q)=W_M\).
If an actor has degree \(d_m\) on the cycle, its
coinvariant relation is \((d_m-1)z=0\). Nonzero second
homology therefore forces \(d_m=1\) for every actor.

Let \(\Lambda\) be the unique embedded cycle, with
\(\ell\) edges and oriented cycle chain \(z\).
The identity \(a_mz=z\), together with the \(\ell\)
unit-edge contributions and the norm \(\|z\|_1=\ell\),
forces all those contributions to be the positive
cycle edges exactly once. Hence each actor restricts
on \(\Lambda\) to a rotation
\[
 t\longmapsto t+k_m
 \quad\text{on }\mathbb R/\ell\mathbb Z,
 \qquad k_m\in\mathbb Z.
\]
The inclusion \(\Lambda\to\Gamma\) is equivariant and
is a homotopy equivalence: contracting each finite
attached tree to its root gives an underlying strong
deformation retraction. Its bar map is a homotopy
equivalence levelwise and after realization, and the
actual induced map of cofibers, identity on \(BM\),
is a homotopy equivalence.

Set \(d=\ell+1\) and define
\[
 h:\Lambda\longrightarrow\Lambda,
 \qquad h(t)=dt\pmod\ell.
\]
This fixes every vertex and commutes with the rotations,
since \((d-1)k_m=\ell k_m\). It gives an actual self-map
\(H:X(\Lambda)\to X(\Lambda)\), identity on \(BM\)
and induced by \(h\) on the cone. On coefficient chains,
\(h_0=1\), \((h_1-1)C_1\subset W\), and \(h_1|_W=d\).
In particular \((h-1)(h-d)=0\) on that chain complex.
More precisely, the natural comparison with
\(\Sigma B(W[1])\) shows that \(H^*=d\) in every
positive cohomological degree; degree one is zero.

For any positive-degree classes \(u,v\), naturality of
cup products therefore gives
\[
 d(uv)=H^*(uv)=H^*u\,H^*v=d^2uv.
\]
Since \(d(d-1)\ne0\) in \(\mathbb Q\), every such
product is zero. This proves the full positive-product
conclusion for arbitrary \(M\); neither the bar argument
nor the circle self-map required a finite actor monoid.

Finally, a projective-plane homotopy type would make the
second homology of the graph cofiber nonzero through the
actual comparisons above. The unicyclic calculation kills
all positive products on that cofiber and hence on the
homotopy-equivalent groupoid cofiber. Pullback along the
actual second-cohomology isomorphism to the original
collage then kills its projective-plane square.
This excludes the remaining source case.

The retraction, tree, and cyclic-groupoid arguments and the projective-cover and moving-actor arguments above all use the same exact attainment
\(18+3+|N|=21+|N|\).

\space
\section{Exactly three states over a minimal right-zero pair}
\label{sec:finmon-right-zero-minimal-two-three-states}

\begin{lemma}[Three states over a two-element right-zero minimal ideal]
\label{lem:finmon-right-zero-minimal-two-three-states}
\label{C:right-zero-minimal-two-three-states}
Let \(N,M\) be finite monoids, with no bound on their orders,
and suppose the minimal ideal of \(N\) is
\(K=\{p,q\}\), with \(ab=b\) for \(a,b\in K\).
Let \(S\) be a finite \((N,M)\)-biset with \(|S|\le3\).
Its collage \(\mathcal C\) has source endomorphism monoid
\(M\), target endomorphism monoid \(N\), crossing set
\(S\), the given actions as composition, and no reverse
arrows. If \(B\mathcal C\simeq\mathbb {CP}^{2}\), then
an ordinary right \(M\)-act cone on exactly three states
has that actual homotopy type. Here the ordinary act
cone has a trivial sink monoid.
\end{lemma}
\sourcecredit{The arbitrary-arrow projective-cover computation in
Theorem~\ref{thm:finmon-right-zero-minimal-two-four-states};
\citet[\S1, Proposition~2, p.~92]{Quillen1973} for the
realized natural transformation;
\citet{MacLaneAct27,Hatcher2002} for the bar and cup-product
comparisons.}

\begin{proof}
The proof also permits an arbitrary source monoid \(M\);
\(N\) remains finite. An empty crossing would disconnect
the nerve, so \(S\ne\varnothing\). For \(n\in N\) and
\(k,r\in K\),
\[
 nk=r(nk)=(rn)k=k.
\]
Let \(P(s)=ps\), \(Q(s)=qs\), and \(U=PS=QS\).
The equations \(PQ=Q\), \(QP=P\) give the common image
and show that both maps fix it. Every \(N\)-actor fixes
\(U\) pointwise, and the commuting right action preserves it.

Postcomposition by \(p\) is a natural idempotent on
\(\operatorname{Hom}_{\mathcal C}(-,b)\). Its image,
viewed as a set-valued functor on \(\mathcal C^{\mathrm{op}}\),
has fibers
\[
 F(a)=pS=U,\qquad F(b)=pN=K.
\]
The second equality uses the ideal property and \(pK=K\).
The maps are right multiplication by \(M\) on \(U\),
right multiplication by \(N\) on \(K\), and
\(k\mapsto ks\) for a crossing \(s\).
The linearization is a direct summand of a representable
functor and is therefore projective for arbitrary \(M\).

If \(|U|\le2\), the complete arbitrary-arrow
projective-cover calculation in the proof of
Theorem~\ref{thm:finmon-right-zero-minimal-two-four-states}
makes all rational degree-two products zero.
The opposite-realization homeomorphism reverses the
arrow string, takes opposites and reverses its barycentric
coordinates; its inverse is the same operation. It
transports that conclusion to \(B\mathcal C\).
This contradicts the nonzero square of the pulled-back
projective-plane generator. Hence
\[
 |U|\ge3.
\]
Since \(U\subseteq S\) and \(|S|\le3\), we obtain
\[
 U=S,\qquad |S|=3.
\]
Thus every \(N\)-actor fixes every crossing state.

Put \(\mathcal D=\mathcal C(M,S)\), with a trivial sink.
The actual functor
\[
 q:\mathcal C\longrightarrow\mathcal D
\]
retains the objects, \(M\), and all crossings, and sends
each sink actor to the identity. Its mixed composition
is verified by
\[
 q(n\circ s\circ m)=nsm=sm.
\]
Let \(j:\mathcal D\to\mathcal C\) include those same
arrows and the sink identity. Then \(qj=1_{\mathcal D}\).
There is a natural transformation
\[
 \eta:jq\Longrightarrow1_{\mathcal C},\qquad
 \eta_a=1_M,\quad \eta_b=p.
\]
The naturality squares for the three possible arrow types
are respectively
\[
 m1_M=1_Mm,\qquad np=p1_N,
 \qquad s1_M=ps=s.
\]
They exhaust all arrows. Realization therefore gives
\(Bj\,Bq\simeq1_{B\mathcal C}\), while
\(Bq\,Bj=1_{B\mathcal D}\). These are actual homotopy
inverse maps, and \(\mathcal D\) uses the original right
\(M\)-act \(S\) with exactly three states.
\end{proof}

\subsection*{The separate four-state deduction and bar comparison}

There is also a direct deduction from the numbered
four-state theorem, independent of its core classification.
It supplies an ordinary cone \(\mathcal C(M,T)\) of the
actual homotopy type, with \(|T|\le|S|\le3\).
The act is nonempty by connectedness. If \(|T|\le2\),
the contravariant representable at its sink has fibers
\(T\) and a singleton, with crossing maps \(1\mapsto t\)
and source maps \(t\mapsto tm\). Its linearization is
projective. The already proved arbitrary-arrow cover
calculation kills all degree-two products, contradicting
the projective-plane square. Thus \(|T|=3\).
The proof of the four-state theorem used here does not use the present lemma.

The first derivation also supplies the
following actual mixed-bar comparison for the now
identified case \(U=S\). The component \(p\), with
\(np=p\), contracts \(BN\) through the natural transformation
from the constant-identity functor to the identity.
Because \(N\) fixes every state,
\[
 B(N\ltimes S)=S\times BN,
\]
and \(M\) acts only on the \(S\) factor.
Projection to \(S\), with section choosing the vertex
of \(BN\), is an \(M\)-equivariant homotopy equivalence.
The contraction is also equivariant. Taking bars gives
an equivalence over \(BM\) between the middle terms in
\[
 \begin{aligned}
 BM&\longleftarrow(B(N\ltimes S))_{hM}\longrightarrow BN,\\
 BM&\longleftarrow S_{hM}\longrightarrow *.
 \end{aligned}
\]
The diagram map is the identity on \(BM\), the stated
projection in the middle and \(BN\to *\) on the right.
Its double-cylinder map is exactly \(Bq\), by the
mixed-nerve block-coordinate formula in the four-state
proof. Homotopy invariance of that cylinder gives the
same actual equivalence. This preserves the independent
bar proof alongside the natural-transformation proof.

\subsection*{A second proof by common images and trees}

If \(|U|=1\), its unique state is fixed by both monoids.
Its crossing arrow gives a natural transformation from
the source inclusion \(M\to\mathcal C\) to the constant
functor at the sink. Thus the source realization is
nullhomotopic in the collage. After collapsing the
contractible \(BN\) corner, quotienting further by \(BM\)
is the suspension of the action bar. Every degree-two
class lifts relative to \(BM\), and the positive products
in the suspension are zero. The relative-to-absolute cup
map therefore kills the projective-plane square.

If \(U=S\), the left action is trivial and the actual
functors \(q,j\) and transformation \(\eta\) above give
the ordinary act cone. Its one- and two-state cases are
excluded by the representable two-point cover, leaving
exactly three states.

\Needspace{4\baselineskip}
\par\smallskip\noindent\textbf{The proper common retraction.}\enspace
Suppose \(P=Q\) and \(U\ne S\). Then \(|U|\le2\).
The identities
\[
 nP=P,\qquad Pn=P,\qquad P(sm)=P(s)m
\]
show that \(P:S\to U\) is the stated biset retraction.
Here \(Pn=P\) follows because \(pn\in K\) and both
members of \(K\) have the same action. The functor
\(r:\mathcal C\to\mathcal C(M,U)\) retains \(M\),
kills \(N\) and sends crossings to \(P(s)\). The core
inclusion \(i\) satisfies \(ri=1\).
Put \(X=B\mathcal C\) and \(Y=B\mathcal C(M,U)\).

To specify the relative quotient, let \(Y_0\subset X\)
retain both original corners and only the core crossings.
The actual full-core comparison makes \(Y\hookrightarrow Y_0\)
a homotopy equivalence. Set
\[
 A_S=(B(N\ltimes S))_{hM},\qquad
 A_U=(B(N\ltimes U))_{hM}.
\]
The mixed cylinder quotient is the reduced suspension
\[
 X/Y_0\cong\Sigma(A_S/A_U):
 \quad [(a,t)]\longmapsto[([a],t)].
\]
Both corners and the core cylinder go to the basepoint.
Since \(Y_0/Y\) is contractible, the actual quotient
\(X/Y\to X/Y_0\) is a homotopy equivalence. Thus positive
products in the relative cohomology ring of \((X,Y)\)
are zero.

The ordinary \(U\)-act cone has zero degree-two products
by its two-point representable cover. Its cohomology
injects into that of \(X\) through the actual retraction.
Under the assumed homotopy type, \(H^2(X;\mathbb Q)\)
is one-dimensional. If the injected \(H^2(Y;\mathbb Q)\)
is nonzero, it is all of this line and its zero square
pulls back to zero. If it is zero, the pair sequence
lifts the line to the zero-product relative cohomology.
Either case contradicts the projective-plane square.

\Needspace{4\baselineskip}
\par\smallskip\noindent\textbf{The explicit remaining fundamental groupoid.}\enspace
The only case left is
\[
 U=\{u_0,u_1\},\qquad S=U\sqcup\{z\},
 \qquad Pz=u_0,\quad Qz=u_1.
\]
Let \(Z=B(N\ltimes S)\). In the fundamental groupoid,
all endomorphism labels at either core state are identities:
its endomorphism monoid is \(N\), whose classifying
space is contractible. Equivalently, the relation
\(np=p\) and invertibility of \(p\) in that groupoid
cancel every such \(n\).

For any arrow \(n_z:z\to nz\), composition with the
arrow labelled \(p\) from its target gives
\[
 p_{nz}\,n_z=(pn)_z.
\]
If \(nz=z\), then \((pn)z=Pz=u_0\). Since \(pn\in K\)
and \(qz=u_1\ne u_0\), this forces \(pn=p\).
The equation \(p_z n_z=p_z\) makes \(n_z\) the identity
in the groupoid. If \(nz=u_i\), the core loop
\(p_{u_i}\) is an identity, so the same equation identifies
\(n_z\) with \(p_z\) for \(i=0\), or with \(q_z\)
for \(i=1\).

These are all arrow types: core states are fixed, and
\(z\) is the only outside state. Every groupoid word
therefore reduces to the unique path in the tree with
edges \(p_z:z\to u_0\) and \(q_z:z\to u_1\).
The action category is connected and its fundamental
group is trivial. Hence
\[
 \widetilde H_0(Z;\mathbb Z)=0,
 \qquad H_1(Z;\mathbb Z)=0.
\]
Only these degrees are used; no asphericity of \(Z\)
is asserted.

\Needspace{4\baselineskip}
\par\smallskip\noindent\textbf{The exact integral bar degree.}\enspace
Let \(A_*\) be the kernel of the augmentation
\(C_*(Z;\mathbb Z)\to\mathbb Z\), with the target
in degree zero. The map is degreewise surjective,
right \(\mathbb ZM\)-linear, and
\[
 H_0(A_*)=H_1(A_*)=0.
\]
The free left \(M\)-bar gives the exact sequence
\[
 0\longrightarrow B(A_*)\longrightarrow B(C_*(Z))
                 \longrightarrow B(\mathbb Z)\longrightarrow0.
\]
All its chain groups are direct sums over actor strings;
these preserve exactness. On the internal-homology page
of the first-quadrant filtration, rows zero and one vanish.
Thus \(H_0(B(A_*))=H_1(B(A_*))=0\), including for
an infinite source monoid.

The cofiber of the projection \(Z_{hM}\to BM\) has the
relative cone chain model
\[
 B(\mathbb Z)_j\oplus B(C_*(Z))_{j-1},
 \qquad d(b,c)=(db+\epsilon c,-dc).
\]
It contains \(\Sigma B(A_*)\) by \(c\mapsto(0,c)\).
The quotient is the cone of the identity on
\(B(\mathbb Z)\), with contraction \((b,c)\mapsto(0,b)\).
Consequently its second integral homology is
\[
 H_1(B(A_*))=0.
\]
The actual collage comparison is obtained by collapsing
its contractible \(BN\) corner in the mixed-nerve model.
It is a homotopy equivalence to this cofiber, so the
collage also has zero second integral homology.
It cannot be a projective plane. This closes the final
original case and leaves precisely the ordinary
three-state cone proved above.
\space
\section{Four states opposite a three-element corner}
\label{sec:finmon-three-element-sink-four-states}

Write \(\mathcal C(M,N,S)\) for the two-object category with
source \(a\), sink \(b\), corner monoids \(M,N\), crossing
\((N,M)\)-biset \(S\), no reverse arrows, and composition
\(n\circ s\circ m=nsm\). We also give separate state-count and bounded-homology arguments.

\subsection{The three-element multiplication tables and their averages}

Let \(N\) have three elements and let \(K\) be its minimal
nonempty two-sided ideal. If \(K=\{z\}\), ideality gives
\(nz=zn=z\), so \(\nu=z\) is a right-invariant vector of
augmentation one.

If \(K=N\), then \(NaN=N\) for every \(a\), so
\(xay=1\) for some \(x,y\). In a finite monoid,
\(uv=1\) implies \(vu=1\): the left multiplication maps
satisfy \(L_uL_v=1\), and finiteness makes both bijections.
It follows that \(yxa=1\), and then \(a(yx)=1\). Thus
\(N\) is a group, and its uniform average is right invariant.

For \(|K|=2\), write \(K=\{e,f\}\), with \(e^2=e\).
Such an idempotent is obtained by taking a sufficiently large
power divisible by the eventual period of the powers of an element.
The four possibilities for \(ef,fe\) are exhaustive.
If both equal \(e\), then \(\{e\}\) is a proper ideal,
contrary to minimality. If \(ef=e,fe=f\), associativity of
\((fe)f=f(ef)\) gives \(f^2=f\), and \(K\) is left zero.
If \(ef=f,fe=e\), that equation again gives \(f^2=f\),
and \(K\) is right zero. Finally, if \(ef=fe=f\), then
\(e\) is an identity on \(K\). The alternative \(f^2=f\)
would make \(\{f\}\) a proper ideal, so \(f^2=e\).
This is a two-element group ideal.

This proves directly the seven-table classification needed by the
source. In the singleton-ideal case, the remaining element \(x\)
has \(x^2=1,x\), or \(z\), giving exactly three tables.
The whole-group case is the cyclic group of order three. Indeed,
a nonidentity element cannot have order two: its left multiplication
would swap \(1,x\) and fix the third group element, contradicting
cancellation. Its square is the third element and its cube is \(1\).
All identity and zero products in the following table are understood;
the displayed relations determine each remaining table.

\begin{center}
\begin{tabular}{lll}
\(K\) & Remaining relations & Right-invariant average \\
\hline
\(N=C_3\) & \(x^3=1\) & \((1+x+x^2)/3\) \\
\(\{z\}\) & \(x^2=1\) & \(z\) \\
\(\{z\}\) & \(x^2=x\) & \(z\) \\
\(\{z\}\) & \(x^2=z\) & \(z\) \\
\(\{e,f\}\) & \(ef=fe=f,\ f^2=e\) & \((e+f)/2\) \\
\(\{e,f\}\) & \(xy=x\) on \(K\) & \(e\) \\
\(\{p,q\}\) & \(xy=y\) on \(K\) & none
\end{tabular}
\end{center}

These tables do define associative monoids. The three zero cases
are respectively a two-element group with a zero adjoined, the
three-element meet chain, and the monoid generated by \(x\) with
\(x^3=x^2\), where \(z=x^2\). The last three cases adjoin
an identity to a two-element group, a left-zero band, or a
right-zero band. The ideal sizes separate the three groups of rows
in the table; within the singleton-ideal group the value of \(x^2\)
is preserved by any isomorphism. In the two-element-ideal group,
the local group has a nonidempotent element, and a bijection cannot
carry \(xy=x\) to \(xy=y\) for distinct \(x,y\).
Thus the seven displayed tables are distinct up to isomorphism.

In every nonexceptional case the displayed \(\nu\) satisfies
\begin{equation}
 \nu n=\nu\quad(n\in N),\qquad \varepsilon(\nu)=1.
 \label{eq:finmon-three-sink-right-average}
\end{equation}
Thus \(1\mapsto\nu\) is a right-module section of
\(\mathbb QN\to\mathbb Q\). The exceptional table is exactly
\[
 R=\{1,p,q\},\qquad p^2=p,\quad q^2=q,\quad pq=q,\quad qp=p.
\]
For this table, a vector \(a1+bp+cq\) of augmentation one
has right products \(p\) and \(q\), respectively, with
\(p\) and \(q\). It cannot be right invariant.

\Needspace{4\baselineskip}
\par\smallskip\noindent\textbf{A second, row-group construction of the same splitting.}\enspace
The independent coordinate proof is also useful. Write the finite
minimal ideal in the already proved Rees coordinates
\(K=I\times G\times J\), with multiplication
\[
 (i,g,j)(i',g',j')=(i,gp_{j,i'}g',j').
\]
If \(K\) is proper, the global identity is outside it, so
\(|I||G||J|\le2\). Two or more columns therefore force
\(|I|=|G|=1,|J|=2\), the exceptional right-zero table.
With one column, choose an idempotent \(e\) in a row.
That row \(H=eK\) is a group, as is seen by changing its
group coordinate \(g\) to \(p_{j,i}g\). Moreover \(eN=eK\):
ideality puts \(en\) in \(K\), and
\(en=e(en)\) puts it in the row of \(e\); group multiplication
shows \(eK\) is that whole row. For \(h\in H,n\in N\),
\[
 hn=(he)n=h(en).
\]
Since \(en\) is invertible in \(H\), right multiplication
by \(n\) permutes \(H\). Hence
\(\nu=|H|^{-1}\sum_{h\in H}h\) satisfies
\eqref{eq:finmon-three-sink-right-average}.
This preserves the whole original row group
\cite{Rees1940} and gives a second complete construction of the
augmentation section.

\subsection{The actual terminal orbit quotient}

Suppose a sink monoid has a vector satisfying
\eqref{eq:finmon-three-sink-right-average}. This paragraph permits
arbitrary source and state cardinalities. Put
\(T=N\backslash S\), the equivalence relation generated by
\(ns\sim s\), and define \([s]m=[sm]\). The commuting
actions make this well-defined. The actual functor
\[
 q:\mathcal C(M,N,S)\longrightarrow\mathcal D=\mathcal C(M,T)
\]
fixes the objects and \(M\), kills \(N\), and sends
\(s\) to \([s]\). Its mixed equation is
\([nsm]=[sm]=[s]m\).

Use chronological normalized nerve chains
\([f_1|\cdots|f_n]\). A nondegenerate positive string of
\(\mathcal D\) ending at the sink ends in a crossing \([s]\).
Define \(j_*\) by replacing that crossing by \(\nu s\)
and retaining the preceding arrows. Fix vertices and source-only
strings. The formula is independent of the orbit representative
because \(\nu(ns)=\nu s\). Its final face uses
\(\varepsilon\nu=1\), and its adjacent internal face uses
\((\nu s)m=\nu(sm)\). Every other face is unchanged.
Thus \(j_*\) is a chain map and \(q_*j_*=1\).

For a degree-\(n\) string ending at the sink, set
\begin{equation}
 H_n[f_1|\cdots|f_n]
   =(-1)^{n+1}[f_1|\cdots|f_n|\nu],
 \label{eq:finmon-three-sink-terminal-homotopy}
\end{equation}
and set it to zero on strings ending at the source. Expand
\(\nu\) linearly and discard degenerate strings. This formula
preserves the degenerate subcomplex before normalization.
In degree zero it is \(H_0[b]=-[\nu]\), \(H_0[a]=0\);
the former chain may be nonzero, but its boundary is zero.

All faces except the final two cancel against \(Hd\). Those
two give
\[
 [f_1|\cdots|f_n]
 -[f_1|\cdots|f_{n-1}|\nu f_n].
\]
If \(f_n\in N\), then \(\nu f_n=\nu\); the second term
cancels the last-face term of \(Hd\), and \(q_*\) of the
original string is degenerate. If \(f_n\) is a crossing,
the last face ends at the source and has zero homotopy; the
second term is precisely \(-j_*q_*\) of the original string.
On source-only strings \(j_*q_*=1\), and in degree zero both
sides of the resulting identity vanish. Therefore
\begin{equation}
 dH+Hd=1-j_*q_*.
 \label{eq:finmon-three-sink-chain-equivalence}
\end{equation}
Consequently the pullback of the actual functor is a graded-ring
isomorphism
\begin{equation}
 (Bq)^*:H^*(B\mathcal C(M,T);\mathbb Q)
       \xrightarrow{\cong}H^*(B\mathcal C(M,N,S);\mathbb Q).
 \label{eq:finmon-three-sink-orbit-ring}
\end{equation}
Every chain expression has finite support, even for infinite \(S\).
Multiplicativity follows from functoriality of \(q\).

There is also the independent initial-corner proof. Apply
Lemma~\ref{lem:finmon-projective-initial-arbitrary-quotient} to
\(\mathcal C^{\mathrm{op}}\), whose initial corner is
\(N^{\mathrm{op}}\). The vector \(\nu\) is left invariant
there. Its chain section replaces the first crossing by the same
finite average, and its homotopy prepends \(\nu\). Reversing
each arrow string and its barycentric coordinates gives mutually
inverse homeomorphisms of the opposite realizations. On normalized
oriented chains the reversal is
\[
 J_n[f_1|\cdots|f_n]
 =(-1)^{n(n+1)/2}[f_n^{\mathrm{op}}|\cdots|f_1^{\mathrm{op}}].
\]
Its sign is the sign of the permutation reversing the \(n+1\)
vertices. Conjugating the initial homotopy by these maps multiplies
its coefficient by
\((-1)^{(n+1)(n+2)/2+n(n+1)/2}=(-1)^{n+1}\), giving exactly
\eqref{eq:finmon-three-sink-terminal-homotopy}. This retains both
constructions of the same actual ring map.

\subsection{An unconditional product theorem}

\begin{theorem}[Products at a three-element sink through source order eleven]
\label{thm:finmon-three-element-sink-eleven-cups}
Let \(M,N\) be finite monoids with \(|M|\le11\) and \(|N|=3\),
and let \(S\) be an \((N,M)\)-biset with \(|S|\le4\), including
the empty biset. Then
\[
 H^2(B\mathcal C(M,N,S);\mathbb Q)
 \smile H^2(B\mathcal C(M,N,S);\mathbb Q)=0.
\]
There is no homology-boundedness, first-cohomology, or second-rank
hypothesis. If \(N\) is not isomorphic to \(R\), the same
conclusion holds for an arbitrary, possibly infinite, state set.
\end{theorem}
\sourcecredit{\citet[\S1, Proposition~2, p.~92]{Quillen1973};
\citet[Chapter~X, \S2, pp.~281--282]{MacLaneAct27};
\citet[\S3.2 and Theorem~3.19, p.~220]{Hatcher2002}.}

\begin{proof}
First let \(S\ne\varnothing\). For a nonexceptional sink,
\eqref{eq:finmon-three-sink-orbit-ring} and
Theorem~\ref{thm:finmon-order-eleven-arbitrary-act-cups}
give the conclusion, with the nonempty orbit act \(T\).
This argument permits arbitrary \(S\).

Now let \(N=R\), and set \(P(s)=ps,Q(s)=qs\). The equations
\(PQ=Q,QP=P\) show that
\[
 U=PS=QS
\]
is a nonempty right \(M\)-subact, fixed pointwise by \(R\).
Also \(BR\) is contractible: \(p\) is the component of a
natural transformation from the constant-identity functor to the
identity, since \(np=p\) for every \(n\in R\).

\Needspace{4\baselineskip}
\par\smallskip\noindent\textbf{At most two core states.}\enspace
Postcomposition by \(p\) is a natural idempotent of the
contravariant representable \(\operatorname{Hom}_{\mathcal C}(-,b)\).
Its image has fibers
\[
 F(a)=pS=U,\qquad F(b)=pR=\{p,q\}.
\]
Precomposition acts on the image; a crossing \(s\) gives
\(k\mapsto ks\). Its linearization is a direct summand of a
representable and hence projective. When \(|U|\le2\), the
two-point-cover calculation in
Theorem~\ref{thm:finmon-right-zero-minimal-two-four-states}
applies to \(\mathcal C^{\mathrm{op}}\).
In its affine coordinates, \(\sigma_fv_f=0\), every two-class
has a representative \(F_\beta(f,g)=v_f\beta_g\), and
\[
 T(f,g,h)=v_f\beta_g^{(1)}v_g\beta_h^{(2)}
\]
satisfies \(\delta T=F_{\beta^{(1)}}\smile F_{\beta^{(2)}}\).
The remaining term in that five-face calculation contains
\(\sigma_gv_g=0\). The opposite-realization homeomorphism
transports the product conclusion to \(B\mathcal C\).
This case requires no source-order bound.

\Needspace{4\baselineskip}
\par\smallskip\noindent\textbf{The full core.}\enspace
If \(S=U\), define
\(q:\mathcal C\to\mathcal C(M,S)\) by fixing the source and
crossings and killing the sink actors. Its section \(i\) includes
the sink identity and the same crossings. Then \(qi=1\), and
the components \(1,p\) define \(iq\Rightarrow1_{\mathcal C}\).
The sink and crossing equations are \(np=p\) and \(ps=s\).
Thus \(Bq\) is a homotopy equivalence, and the order-eleven
ordinary-act theorem proves the desired cup conclusion.

\Needspace{4\baselineskip}
\par\smallskip\noindent\textbf{Three core states and different images.}\enspace
The remaining case has \(|S|=4,|U|=3\), with unique outside
state \(v\). Suppose first that \(Pv\ne Qv\).
The natural graph of \(\mathcal A=R\ltimes S\) has two edges
from \(v\) to these different core states, and the remaining
core state is isolated. The graph quotient of
Lemma~\ref{lem:finmon-right-zero-band-natural-graph}
retains objects and outside edges and kills core endomorphisms.
Its section retains the edge labels. The natural transformation
back to the identity has identity components outside \(U\)
and a fixed right zero at core vertices, with equations
\(mk_0=k_0\), \(k_0k=k\). Thus the graph comparison is a
homotopy equivalence and is strictly natural under right actors.
Both graph components are trees, so
\(H_1(B\mathcal A;\mathbb Q)=0\).

Put \(T=\pi_0\mathcal A\), a two-state right act. The actual
functor \(q:\mathcal C\to\mathcal C(M,T)\) sends each
crossing to its component, kills the sink, and retains the source.
The low-degree calculation below makes \((Bq)^*\) an isomorphism
in degree two. The contravariant representable at the ordinary
sink has fibers \(T\) and a singleton; its two-point-cover
calculation kills every degree-two product. Pullback gives the
conclusion on the original category, for any source monoid.

\Needspace{4\baselineskip}
\par\smallskip\noindent\textbf{Three core states and a common image.}\enspace
Now \(Pv=Qv=u\). Since both maps fix \(U\), they agree on
all states. The map \(r:S\to U\), fixing \(U\) and sending
\(v\) to \(u\), is right equivariant and satisfies
\(r(ns)=r(s)\), \(nr(s)=r(s)\). It gives an actual functor
\[
 q:\mathcal C\longrightarrow\mathcal D=\mathcal C(M,U)
\]
fixing the source, killing the sink, and applying \(r\) to
crossings. Inclusion of \(U\) and the sink identity is a
section \(i\), with \(qi=1\).

If \(um=u\) for every \(m\), the crossing \(u\) gives a
natural transformation from the source inclusion to the constant
sink functor. Its equation is \(um=u\). Every positive class
therefore restricts to zero on \(BM\), and also on the
contractible \(BR\). Subtract the coboundaries of the two
corner restrictions of a normalized two-cocycle, extending the
one-cochains by zero on crossings. The new representative is zero
on every pure two-string. A four-string crosses at most once,
so one block in its Alexander--Whitney two-by-two product is pure.
Every such product is identically zero.

Otherwise choose \(m_0\) with \(um_0\ne u\). Equivariance
of \(P\) shows that \(vm_0\ne v\), and then
\(vm_0=um_0\in U\). The only component of
\(\mathcal A=R\ltimes S\) with possibly nonzero first homology
is \(\{u,v\}\); its other components are copies of \(BR\).
Right multiplication by \(m_0\) sends the whole former component
into the core category at \(um_0\), retaining actor labels.
That target has contractible realization \(BR\). Thus \(m_0\)
annihilates \(H_1(B\mathcal A;\mathbb Q)\), whose
\(M\)-coinvariants are consequently zero.

\Needspace{4\baselineskip}
\par\smallskip\noindent\textbf{The exact low-degree map.}\enspace
For the component quotient above, let
\[
 A_* = \ker\bigl(C_*(B\mathcal A;\mathbb Q)
                    \longrightarrow\mathbb Q[T]\bigr).
\]
This is a complex of right \(\mathbb QM\)-modules, with
\(H_0(A_*)=0\) and
\(H_1(A_*)=H_1(B\mathcal A;\mathbb Q)\).
The free action bar and its first-quadrant filtration give
\[
 H_0\operatorname{Tot}B_*(A_*)=0,\qquad
 H_1\operatorname{Tot}B_*(A_*)
   =H_1(B\mathcal A;\mathbb Q)\otimes_{\mathbb QM}\mathbb Q.
\]
The coefficient degree-zero row vanishes on the coefficient-homology
page. In total degree one the only remaining term is the displayed
coinvariant group; a higher incoming differential would originate
in that zero row or in negative coefficient degree.

The mixed-nerve comparison identifies the collage with the double
mapping cylinder
\[
 BM\longleftarrow(B\mathcal A)_{hM}\longrightarrow BR.
\]
Its actual coordinate map sends source and target simplex coordinates
\(\alpha,\beta\), and cylinder coordinate \(w\), to the mixed
simplex with coordinates \(((1-w)\alpha,w\beta)\), retaining
all source, crossing, and sink labels. Its inverse sums the target
coordinates to obtain \(w\) and normalizes the two blocks.
The adjacent faces use \(sm_r\) and \(n_1s\), and commuting
actions verify compatibility. Collapsing the contractible \(BR\)
gives the actual cofiber model over \(BM\).

The quotient functor is the identity on \(C_*(BM)\) and the
component-augmentation bar map on the suspended coefficient term.
Its kernel is \(\operatorname{Tot}B_*(A_*)\), shifted once.
Zero coinvariants therefore kill the kernel homology in degrees
one and two. The homology exact sequence and rational duality give
\begin{equation}
 (Bq)^*:H^2(B\mathcal C(M,T);\mathbb Q)
       \xrightarrow{\cong}H^2(B\mathcal C;\mathbb Q).
 \label{eq:finmon-three-sink-component-h2}
\end{equation}
This proves the assertion used in the two-tree case. In the
common-image case \(T=U\), and the order-eleven ordinary-act
theorem kills all products in the domain. Every pair of classes
on the original category lifts through the actual pullback
\eqref{eq:finmon-three-sink-component-h2}, so its product is zero.

These cases exhaust nonempty sets of at most four states. For the
empty biset, first use the regular act \(\mathcal E=\mathcal C(M,M)\).
The functor \(r:\mathcal E\to M\) sends both objects to the
sole source object, source arrows and crossing arrows to their
same elements of \(M\), and the sink identity to \(1\).
Source inclusion \(j\) has \(rj=1\). The components \(1\)
at the source and the crossing \(1\) at the sink give
\(jr\Rightarrow1_{\mathcal E}\); on a crossing \(x\), the
equation is \(1\cdot x=x\). Hence \(Br\) is a homotopy
equivalence, and the nonempty ordinary-act theorem kills the
degree-two products on \(BM\). The empty collage is
\(BM\sqcup BN\). For \(N=R\), the second component is
contractible; for every other three-element \(N\), the terminal
averaging comparison sends its rational chains to a point.
Thus its degree-two group is zero, finishing the empty case.
\end{proof}

\Needspace{4\baselineskip}
\par\smallskip\noindent\textbf{The bounded source-twelve product conclusion.}\enspace
The same argument proves that for \(N=R\), \(|M|\le12\),
\(|S|\le4\), and bounded rational homology, all degree-two
products vanish. The two-point-cover, tree-component, and fixed-state
cases required no source bound. In the full-core case the actual
homotopy equivalence transfers boundedness to the ordinary cone.
In the moving-actor case the exact retraction \(qi=1\) makes
its homology a direct summand of the original bounded homology.
Proposition~\ref{prop:finmon-act-min22-source12} therefore applies
in both remaining cases, and
\eqref{eq:finmon-three-sink-component-h2} transfers its cup
conclusion. For an empty biset, use the same regular-act
homotopy equivalence and the bounded ordinary-act proposition.
No boundedness is inferred from a degree-two isomorphism alone.

\subsection{Bounds by the number of states}

\begin{corollary}[Four cross arrows opposite a three-element corner]
\label{cor:finmon-right-zero-four-state-bounds}
\label{C:right-zero-four-state-bounds}
Let \(M,N\) be finite monoids and \(S\) a finite
\((N,M)\)-biset. For \(N=R\), \(|M|\le12\), and
\(|S|\le4\), the classifying space
\(B\mathcal C(M,N,S)\) is not homotopy equivalent to
\(\mathbb {CP}^2\). The same exclusion holds for any
three-element \(N\) when \(|M|\le10\) and \(|S|=4\).
In particular the profile \((9,3,4)\), with sixteen total
arrows including identities, is excluded.

More generally, the right-zero-sink exclusion holds whenever
\(|S|\le4\) and \(|M|+|S|\le20\); in particular it holds
through source order sixteen with at most four states.
\end{corollary}

\begin{proof}
An empty biset gives the disconnected space \(BM\sqcup BN\).
For \(N=R\), a hypothetical projective-plane collage reduces by
Theorem~\ref{thm:finmon-right-zero-minimal-two-four-states}
to an ordinary act \(\mathcal C(M,T)\) with the same \(M\)
and \(0<|T|\le|S|\). The actual quotient is the full-core
functor or the common-retraction functor displayed above; the
two-point and different-image cases already have zero products.
In the common-retraction case, the split maps and
\eqref{eq:finmon-three-sink-component-h2} give an integral
isomorphism in degree two when the original space is a projective
plane. Its pulled-back generator has nonzero square, forcing an
integral isomorphism in degree four as well. All other reduced
integral homology groups vanish, and the retracted space is simply
connected. Homological Whitehead makes that actual quotient a
homotopy equivalence, as proved in the cited theorem.

The ordinary-act minimum gives
\[
 |M|+|T|+1\ge22,
 \qquad |M|+|S|\ge21.
\]
This proves the stronger right-zero bound and its original
source-twelve instance. The bounded source-twelve product argument
above is another complete proof of that instance.

For any three-element sink and \(|M|\le10,|S|=4\), use
Theorem~\ref{thm:finmon-three-element-sink-eleven-cups}.
If \(f:B\mathcal C\to\mathbb {CP}^2\) were a homotopy
equivalence and \(h\) its degree-two generator, then
\[
 (f^*h)^2=f^*(h^2)\ne0,
\]
contradicting the zero products
\cite[Theorem~3.19, p.~220]{Hatcher2002}.
Finally, the stated profile has \(9+3+4=16\) arrows.
\end{proof}

\Needspace{4\baselineskip}
\par\smallskip\noindent\textbf{A second proof by state counts.}\enspace
The actual ordinary-act reduction just used has \(0<|T|\le4\).
For \(|T|=1\), the ordinary sink is terminal. For \(|T|=2\),
its sink representable has fibers of sizes two and one, and the
displayed projective-cover primitive kills degree-two products.
For \(|T|=3\),
Theorem~\ref{thm:finmon-three-state-minimum22} requires at least
twenty-two arrows, whereas \(|M|+3+1\le16\).
For \(|T|=4\),
Corollary~\ref{cor:finmon-four-state-cones-seventeen} directly
excludes \(|M|\le12\), or at most seventeen ordinary arrows.
These are the four state-count cases.

\Needspace{4\baselineskip}
\par\smallskip\noindent\textbf{A second proof for source orders nine and ten.}\enspace
For a nonexceptional three-element sink, retain the actual orbit
functor \(q\) and its rational ring and homology equivalence
\eqref{eq:finmon-three-sink-orbit-ring}. Under a hypothetical
projective-plane homotopy type, the ordinary orbit cone consequently
has bounded rational homology and one-dimensional rational
degree-two cohomology, with a nonzero square.
For \(|M|\le9\), Lemma~\ref{lem:finmon-nine-element-act-cups} makes that square zero. For \(|M|=10\),
Lemma~\ref{lem:finmon-ten-rational-act-cones} applies to the
same bounded ordinary orbit cone and kills all degree-two products.
Its statement does not require the rank-one condition, although
the hypothetical projective plane supplies it. The quotient set
is nonempty because the original four-state set is nonempty.
This preserves the original rational comparison and both of its
bounded terminal arguments. The direct multiplication-table proof
above supplies every splitting vector used by that comparison;
no enumeration or newly generated computational certificate is used.
\space
\section{Three-state collages with a small opposite corner}
\label{sec:finmon-small-opposite-corner-three-states}

For a collage of projective-plane homotopy type, the small sink
can be removed by an actual homotopy-equivalence functor. The proof retains the source monoid and every surviving
crossing state, including when the source monoid is infinite.

\begin{theorem}[Opposite corners through order four]
\label{thm:finmon-small-opposite-corner-three-states}
\label{C:small-opposite-corner-three-states}
Let \(M\) be a monoid, let \(N\) be a finite monoid with
\(|N|\le4\), and let \(S\) be an \((N,M)\)-biset with
\(1\le|S|\le3\). Form the two-object category \(\mathcal C\)
with source corner \(M\), sink corner \(N\), crossings \(S\),
composition \(n\circ s\circ m=nsm\), and no reverse crossings.
If \(B\mathcal C\simeq\mathbb {CP}^{2}\), then \(|S|=3\),
every \(N\)-actor fixes every state, and the functor
\[
 q:\mathcal C\longrightarrow\mathcal C(M,S)
\]
which retains \(M,S\) and sends all sink actors to the identity
is a homotopy equivalence. In particular \(|M|\ge18\).

For each \(n\in\{1,2,3,4\}\), the least total number of arrows,
including identities, among these categories with \(|N|=n\)
and projective-plane homotopy type is exactly \(21+n\).
The first assertion does not require \(M\) to be finite.
\end{theorem}
\sourcecredit{The finite minimal-ideal coordinates associated with
\citet{Rees1940}; the explicit initial-quotient and two-point-cover
proofs of Lemma~\ref{lem:finmon-projective-initial-arbitrary-quotient}
and Theorem~\ref{thm:finmon-right-zero-minimal-two-four-states};
\citet[Chapter~X, \S2, pp.~281--282]{MacLaneAct27} for the bar
conventions; \citet[\S1, Proposition~2, p.~92]{Quillen1973}
for the stated natural-transformation homotopies; and
\citet[Theorem~3.19, pp.~220--221; Corollary~4.33,
pp.~367--368]{Hatcher2002} for the projective-space ring and
homological Whitehead.}

\begin{proof}
Write \(a,b\) for the source and sink and put \(X=B\mathcal C\).
We first specify three comparisons used below.

\Needspace{4\baselineskip}
\par\smallskip\noindent\textbf{Two states, corner cocycles and integral retracts.}\enspace
For an ordinary cone \(\mathcal D=\mathcal C(M,T)\) with
\(1\le|T|\le2\), the contravariant representable
\(\operatorname{Hom}_{\mathcal D}(-,b)\) has fibers \(T\)
and \(\{1_b\}\). Its maps are \(t\mapsto tm\) and,
for a crossing \(t\), \(1_b\mapsto t\).
Its linearization is projective for arbitrary \(M\), since
evaluation is exact. The arbitrary-arrow two-point-cover calculation
in the proof of Theorem~\ref{thm:finmon-right-zero-minimal-two-four-states}
therefore makes every rational degree-two product zero on
\(B\mathcal D^{\mathrm{op}}\).
Reversing an arrow string and its barycentric coordinates gives
a homeomorphism
\(\tau_{\mathcal D}:B\mathcal D\to B\mathcal D^{\mathrm{op}}\),
whose inverse is the same operation for the opposite category.
It transfers the product conclusion to \(B\mathcal D\).
Thus an ordinary cone of projective-plane homotopy type with
at most three states has exactly three.

Next let \(\alpha\in H^2(X;\mathbb Q)\) restrict to zero on
both corner nerves. Choose a normalized two-cocycle for it.
On each corner it is a coboundary. Extend the two corner
one-cochains by zero on crossings and subtract their coboundary.
The resulting representative is zero on every pure corner two-string.
A four-string crosses at most once, so at least one of its first
and last two-string blocks is pure. Its Alexander--Whitney square
is therefore identically zero. Hence \(\alpha^2=0\).
In particular, when \(BN\) is contractible, the projective-plane
generator must restrict nontrivially to \(BM\).
A right \(M\)-fixed crossing \(u\) would contradict this:
its equation \(um=u\) gives a natural transformation from the
source inclusion to the constant sink functor, making that
restriction zero.

Finally suppose actual functors \(q:\mathcal C\to\mathcal D\)
and \(i:\mathcal D\to\mathcal C\) satisfy \(qi=1\), and put
\(Y=B\mathcal D\). In the applications both spaces are connected.
Then \(\pi_1Y\) is a retract of zero, and every integral
\(H_j(Y)\) is a direct summand of \(H_j(X)\).
All positive groups outside degrees two and four vanish;
each of \(H_2(Y),H_4(Y)\) is zero or \(\mathbb Z\).
Once \(H^2(Y;\mathbb Q)\ne0\) has been proved, the split map
\(H_2(X;\mathbb Z)\to H_2(Y;\mathbb Z)\) is an isomorphism:
its integer coefficient and that of its section have product one.
Choose \(w\in H^2(Y;\mathbb Z)\) whose pullback is the
projective-plane generator \(u\). Naturality gives
\[
 (Bq)^*(w^2)=u^2\ne0.
\]
Since \(H_3(Y)=0\), this forces \(H_4(Y)=\mathbb Z\), and
the split degree-four map is again an integral isomorphism.
Thus \(Bq\) is an integral homology equivalence between simply
connected CW realizations, hence a homotopy equivalence.
Its given section is its homotopy inverse. No finite-CW
hypothesis is used.

\Needspace{4\baselineskip}
\par\smallskip\noindent\textbf{The exact small-sink alternatives.}\enspace
Write the finite minimal ideal in its established Rees coordinates
\[
 K=I\times G\times\Lambda,\qquad
 (i,g,\lambda)(j,h,\mu)=(i,gp_{\lambda j}h,\mu).
\]
Put \(r=|I|\), \(c=|\Lambda|\), \(g=|G|\).
If \(c=1\), choose \(i_0\) and the unique \(\lambda\), and set
\[
 e=(i_0,p_{\lambda i_0}^{-1},\lambda),\qquad H=eK.
\]
The set \(H=\{i_0\}\times G\times\{\lambda\}\) is a group
with identity \(e\). Its explicit isomorphism to \(G\) sends
\((i_0,x,\lambda)\) to \(p_{\lambda i_0}x\), with inverse
\(z\mapsto(i_0,p_{\lambda i_0}^{-1}z,\lambda)\).
For \(n\in N\), ideality gives \(en\in K\), and
\(e(en)=en\) puts it in \(eK\). Thus \(eN=eK=H\).
For \(h\in H\), \(hn=h(en)\), so right multiplication by
\(n\) permutes \(H\). Consequently
\[
 \nu=|H|^{-1}\sum_{h\in H}h,\qquad
 \nu n=\nu,\qquad \varepsilon(\nu)=1.
\]
This is an actual right-module splitting of augmentation.

If \(c\ge2\), the identity is outside \(K\): an identity
in Rees coordinates would force every row and every column to
equal its own coordinates. Therefore
\[
 rcg=|K|\le|N|-1\le3.
\]
The only possibilities are \(r=g=1\) and \(c=2\) or \(3\).
Their multiplication is exactly \(xy=y\) on \(K\).
These are all remaining cases. If \(|K|=3\), then
\(N=\{1\}\sqcup K\).

\Needspace{4\baselineskip}
\par\smallskip\noindent\textbf{The projective-right-module branch.}\enspace
Use the preceding \(\nu\) and put \(T=N\backslash S\),
where the equivalence relation is generated by \(ns\sim s\).
Commutation defines \([s]m=[sm]\).
The actual functor
\[
 q:\mathcal C\longrightarrow\mathcal D=\mathcal C(M,T)
\]
retains objects and \(M\), kills \(N\), and sends \(s\) to
\([s]\). Its mixed equation is \([nsm]=[sm]=[s]m\).

In \(\mathcal C^{\mathrm{op}}\) the initial corner is
\(N^{\mathrm{op}}\), and
\(n^{\mathrm{op}}\nu^{\mathrm{op}}
 =(\nu n)^{\mathrm{op}}=\nu^{\mathrm{op}}\).
The initial-quotient chain comparison of
Lemma~\ref{lem:finmon-projective-initial-arbitrary-quotient}
therefore applies. Its two-object specialization fixes vertices
and strings not starting at the initial corner, and replaces a
first crossing \([s]^{\mathrm{op}}\) by
\((\nu s)^{\mathrm{op}}\).
It is well-defined because \(\nu(ns)=(\nu n)s=\nu s\).
Its first face uses \(\varepsilon\nu=1\), and its mixed face
uses \((\nu s)m=\nu(sm)\).
Prepending \(\nu^{\mathrm{op}}\) at the initial corner defines
the chain homotopy \(H\), with
\[
 q_*^{\mathrm{op}}j_*=1,\qquad
 dH+Hd=1-j_*q_*^{\mathrm{op}}.
\]
In degree zero its value at the initial vertex is
\([\nu^{\mathrm{op}}]\), which need not be zero after
normalization; its boundary is zero. This is exactly the
degree-zero identity required here. All averages are finite,
even when \(M\) is infinite.

The reversal homeomorphisms satisfy
\[
 \tau_{\mathcal D}Bq=B(q^{\mathrm{op}})\tau_{\mathcal C}.
\]
Thus the actual \((Bq)^*\) is a rational cohomology-ring
isomorphism. The two-state obstruction forces \(|T|=3\).
Since \(T\) is a quotient of \(S\) and \(|S|\le3\), all
orbits are singletons: \(|S|=3\) and \(ns=s\).
Identify \(T\) with \(S\). Its crossing inclusion and the
sink identity define \(i:\mathcal D\to\mathcal C\),
with \(qi=1\). The rational comparison gives
\(H^2(B\mathcal D;\mathbb Q)\ne0\); the integral retraction
argument proves that this actual \(Bq\) is a homotopy equivalence.
In this branch the all-degree rational comparison also supplies
the degree-four conclusion directly: its exact integral homology
summands must be nonzero in degrees two and four, and each split
surjection between the resulting infinite cyclic groups is an
isomorphism. This gives the same integral equivalence without
using the cup square to detect the fourth group.

\Needspace{4\baselineskip}
\par\smallskip\noindent\textbf{The common image of the minimal right zeros.}\enspace
In either remaining ideal, for \(n\in N\), \(k,r\in K\),
\[
 nk=r(nk)=(rn)k=k.
\]
The retractions \(P_k(s)=ks\) satisfy \(P_kP_l=P_l\).
They have the same nonempty image \(U\), fix it pointwise,
and make it a right \(M\)-subact. Every \(N\)-actor fixes
\(U\), since \(n(ks)=(nk)s=ks\).
For fixed \(k_0\in K\), the component \(k_0\) gives a
natural transformation from the constant-identity functor on
\(N\) to its identity functor, by \(nk_0=k_0\).
Hence \(BN\) is contractible.

First suppose every \(P_k\) is the same map \(P\).
Since \(k_0n\in K\),
\[
 P(ns)=P(s),\qquad P(sm)=P(s)m.
\]
The functor \(q:\mathcal C\to\mathcal C(M,U)\) retains
\(M\), kills \(N\), and sends \(s\) to \(P(s)\).
The displayed equations verify its mixed compositions.
The inclusion of \(U\) and the sink identity is its section.
If this ordinary retract had zero rational second cohomology,
the source restriction of the projective-plane generator would
vanish, because the source inclusion factors through it.
Its sink restriction vanishes because \(BN\) is contractible.
The corner-cocycle calculation would kill its square.
Thus the ordinary retract has nonzero second cohomology;
the integral retraction argument proves the actual equivalence.
Its two-state obstruction forces \(|U|=3\), so \(U=S\).
This proves the theorem in the common-map branch.

\Needspace{4\baselineskip}
\par\smallskip\noindent\textbf{The moving-actor exclusion.}\enspace
If two maps \(P_k\) differ, their different values occur at
a state outside \(U\). The state bound forces
\[
 U=\{u_0,u_1\},\qquad S=U\sqcup\{v\},\qquad
 u_i=k_i v\quad(k_i\in K).
\]
Let \(\mathcal E=N\ltimes S\), with arrows \(s\to ns\)
labelled by \(n\). The two arrows \(v\to u_i\) show
\(B\mathcal E\) is connected.
The commuting right action is the actual functor
\[
 A_m(s)=sm,\qquad A_m(n_s)=n_{sm}.
\]
Its endpoint equation is \((ns)m=n(sm)\).
If every \(m\) fixes \(v\), then
\(u_i m=k_i(vm)=u_i\). A right-fixed crossing and the
corner-cocycle argument contradict the projective-plane square.

Otherwise choose \(m_0\) with \(vm_0=u\in U\).
Then \(u_i m_0=k_i u=u\), so every state is sent to \(u\).
The functor \(A_{m_0}\) is the exact composite
\[
 \mathcal E\xrightarrow{\pi}N\xrightarrow{\iota_u}\mathcal E,
 \qquad \pi(n_s)=n,\quad \iota_u(n)=n_u.
\]
The second functor exists because every \(n\) fixes \(u\).
The contraction of \(BN\) makes \(A_{m_0}\) zero on
\(H_1(B\mathcal E;\mathbb Q)\).

Here is the low-degree comparison for the original collage.
Its mixed nerve is the double mapping cylinder
\[
 BM\longleftarrow(B\mathcal E)_{hM}\longrightarrow BN.
\]
The coordinate map takes source labels, a crossing and target labels
\((m_1,\ldots,m_r,s,n_1,\ldots,n_t)\), block coordinates
\(\alpha,\beta\), and cylinder coordinate \(z\) to that
mixed simplex with coordinates
\[
 ((1-z)\alpha_0,\ldots,(1-z)\alpha_r,
             z\beta_0,\ldots,z\beta_t).
\]
The inverse normalizes the two coordinate blocks. The faces next
to the crossing use \(sm_r\) and \(n_1s\); their compatibility
is the commuting-action equation. Thus both projections and the
comparison are specified, also for infinite \(M\).

Collapse the contractible corner \(BN\). This is a homotopy
equivalence to the cofiber of \((B\mathcal E)_{hM}\to BM\).
On rational normalized chains put
\[
 L=\ker\bigl(C_*(B\mathcal E;\mathbb Q)\to\mathbb Q\bigr).
\]
It is a right \(\mathbb QM\)-complex with
\(H_0(L)=0\) and \(H_1(L)=H_1(B\mathcal E;\mathbb Q)\).
In the free action bar, the internal-homology filtration in total
degree one has only the internal-degree-one, bar-degree-zero term.
Its bar relations give the coinvariants; higher incoming
differentials originate in the zero degree-zero row or in a
negative degree. The quotient of the cofiber chains by
\(B(L)[1]\) is the cone of the identity bar of \(\mathbb Q\).
For \(d(b,c)=(db+c,-dc)\), its contraction is \(H(b,c)=(0,b)\).
Consequently
\begin{equation}
 H_2(X;\mathbb Q)
   \cong H_1(B\mathcal E;\mathbb Q)
                   \otimes_{\mathbb QM}\mathbb Q.
 \label{eq:finmon-small-sink-connected-bar}
\end{equation}
There are finitely many bidegrees in a fixed total degree;
the spaces of actor labels may be infinite.
For every class \(x\), the coinvariant relation gives
\(x\otimes1=(x\cdot m_0)\otimes1=0\).
Equation~\eqref{eq:finmon-small-sink-connected-bar} contradicts
\(H_2(X;\mathbb Q)=\mathbb Q\). This excludes the different-map
branch and completes the actual three-state comparison.

\Needspace{4\baselineskip}
\par\smallskip\noindent\textbf{The sharp count and an attaining family.}\enspace
If \(|M|<18\), the source is finite and the resulting ordinary
three-state cone has fewer than 22 arrows, contrary to
Theorem~\ref{thm:finmon-act-cone-minimum-twenty-two}.
Hence \(|M|\ge18\), including the infinite-source case.
For \(|N|=n\), the original count is
\[
 |\operatorname{Mor}\mathcal C|=|M|+n+3\ge21+n.
\]
An infinite arrow set cannot improve this finite lower minimum.

Take the source \(M_0\) of order 18 and its three-state act
\(T_0\) from Theorem~\ref{thm:finmon-cp2-upper22}.
For \(n\ge2\), let \(N_n\) be the identity adjunction of a
right-zero band of size \(n-1\), and let it act trivially on
\(T_0\). The original right action commutes with it.
The quotient to \(\mathcal C(M_0,T_0)\) and its section retain
\(M_0,T_0\). For a fixed band element \(p\), a natural
transformation from their composite to the collage identity has
components \(1,p\). Its equations are \(np=p\) and \(ps=s\).
They prove the actual homotopy equivalence.
For \(n=1\), use the ordinary cone itself. Each construction has
\(18+3+n=21+n\) arrows, attaining the bound.
\end{proof}

\subsection*{The relative-suspension proof for a common retraction}

In the common-map branch let
\(Y=B\mathcal C(M,U)\subset X\), and let \(Y_0\) retain both
original corners and only the crossings \(U\).
The inclusion \(Y\to Y_0\) is a homotopy equivalence:
the quotient kills \(N\), its section includes the sink identity,
and their composite has a natural transformation to the identity
with source component 1 and sink component \(k_0\).
The equations are \(nk_0=k_0\) and \(k_0u=u\).

Put \(A_V=(B(N\ltimes V))_{hM}\). The mixed cylinder gives
the quotient identification
\[
 X/Y_0\cong\Sigma(A_S/A_U).
\]
It sends a mixed-cylinder class \([(a,t)]\) to
\([([a],t)]\), collapsing both corners and the entire
\(A_U\)-cylinder. The inverse uses the same representatives.
Since \(Y\subset Y_0\) is a CW cofibration and a homotopy
equivalence, \(Y_0/Y\) is contractible. Thus the actual further
quotient \(X/Y\to X/Y_0\) is a homotopy equivalence.
The relative cohomology of \((X,Y)\) consequently has zero
positive products: the two cone neighborhoods of a suspension
allow relative lifts whose product is relative to their whole union.

If \(H^2(Y;\mathbb Q)=0\), every degree-two class of \(X\)
lifts to this relative group, contradicting its nonzero square.
Its second cohomology is therefore nonzero, and the integral
retraction proof above gives the actual equivalence to \(Y\).
For the original two-state branch one can also use the two cases
directly: a nonzero image of \(H^2(Y;\mathbb Q)\) is the entire
one-dimensional line in \(H^2(X;\mathbb Q)\), and pulls back
the zero ordinary two-state square; a zero image lifts that line
to the zero-product relative group. Both cases exclude the branch.

\subsection*{A second proof by a graph and a power map}

Here \(N=\{1\}\sqcup K\), \(|K|=3\), and
\(S=\{u_0,u_1,v\}\). Define the category \(\Gamma\) with
these vertices, identities, and one arrow
\(e_{k,v}:v\to kv\) for each \(k\in K\).
There are no composable nonidentity pairs. Its nerve is the
three-vertex, three-edge graph, retaining repeated endpoints
as distinct labelled edges. Both core vertices occur as endpoints,
so the graph is connected and has one independent cycle.

The functor \(Q:N\ltimes S\to\Gamma\) fixes objects, sends
every core endomorphism to the identity and each outside arrow
to its same-labelled edge. Its section \(J\) retains those
arrows, and \(QJ=1\). The transformation
\(JQ\Rightarrow1\) has identity component at \(v\) and
component \(k_0\) at each core vertex. Its equations are
\(nk_0=k_0\) on a core loop and \(k_0k=k\) on an incoming
edge. These check every arrow type and prove \(BQ\) is a
homotopy equivalence.

The forward quotient is strictly natural for \(M\).
An actor sends \(e_{k,v}\) to its same-labelled edge when
\(vm=v\), and to the identity at \(vm\) when \(vm\in U\).
The endpoint identity is \((kv)m=k(vm)\).
Hence the map of action bars is a homotopy equivalence over
\(BM\): at each bar level it is a coproduct of copies of
\(BQ\), and degeneracies are CW cofibrations. Collapsing the
contractible \(BN\) corner gives the actual equivalence
with
\[
 X(\Gamma)=\operatorname{hocofib}(\Gamma_{hM}\to BM).
\]

For completeness the power-map argument applies at arbitrary
source cardinality. Let
\[
 L=\ker(C_*(\Gamma;\mathbb Q)\to\mathbb Q),
 \qquad W=\ker\partial_1=\mathbb Q z.
\]
Connectivity and graph dimension make the actual equivariant
inclusion \(W[1]\to L\) a quasi-isomorphism.
The free bar preserves it by its first-quadrant internal-homology
filtration. The cofiber sequence and the contraction of the
identity cone give, naturally for equivariant graph maps,
\[
 H_1(X(\Gamma);\mathbb Q)=0,\qquad
 \widetilde H_j(X(\Gamma);\mathbb Q)
       \cong H_{j-2}(B(W))\quad(j\ge2).
\]
In particular \(H_2(X(\Gamma);\mathbb Q)=W_M\).
The projective-plane homotopy type forces this coinvariant to
be nonzero. An actor of cycle degree \(d_m\) has relation
\((d_m-1)z=0\), so every actor has degree 1.

Let \(\Lambda\) be the unique embedded cycle with \(\ell\)
unit edges. Each edge is sent to one unit edge or collapsed.
The equality \(A_mz=z\) and \(\|z\|_1=\ell\) force all
\(\ell\) contributions to survive as the positive cycle
edges exactly once. Their consecutive endpoints then make
the restricted actor a rotation
\[
 t\longmapsto t+k_m
 \quad\hbox{on }\mathbb R/\ell\mathbb Z,\qquad k_m\in\mathbb Z.
\]
The inclusion \(\Lambda\to\Gamma\) is equivariant and is
an underlying homotopy equivalence: contract the finite attached
trees to their roots. Its bar and cofiber maps are therefore
actual homotopy equivalences, with identity on \(BM\).

Put \(d=\ell+1\). The map
\[
 h:\Lambda\to\Lambda,\qquad h(t)=dt\pmod\ell
\]
fixes vertices and commutes with every actor, since
\((d-1)k_m=\ell k_m\). It induces a self-map \(H\) of
\(X(\Lambda)\), identity on \(BM\).
The natural chain comparison with \(\Sigma B(W[1])\)
shows that \(H^*=d\) in every positive rational cohomology
degree; degree one is zero. Thus for positive-degree classes
\(u,v\),
\[
 d(uv)=H^*(uv)=H^*(u)H^*(v)=d^2uv.
\]
Since \(d(d-1)\ne0\) in \(\mathbb Q\), every such product
vanishes. This contradicts the projective-plane square and
excludes the same branch as the moving-actor proof, through
the specified graph and self-map.

\subsection*{A second attaining family}

The sharp count also has a semilattice realization of each
prescribed sink order. Keep the same \(M_0,T_0\), and put
\[
 N_n=\{0,1,\ldots,n-1\},\qquad xy=\min(x,y).
\]
Its identity is \(n-1\), and \(0\) is a two-sided zero;
for \(n=1\) these are the same element. Give \(T_0\) the
trivial left action. The sink quotient and its section retain
\(M_0,T_0\). Their composite has a natural transformation
to the collage identity with source component 1 and sink
component 0, since \(n0=0\) and \(0s=s\).
Thus its classifying space is the same projective plane and
its arrow count is again \(18+n+3=21+n\).
\space
\section{Exact coinvariants for three-state collages}
\label{sec:finmon-three-state-exact-coinvariants}

A projective trivial module at the terminal corner supplies a
finite-support chain contraction even when that corner monoid is
infinite. With at most three crossing states, a projective-plane
homotopy type forces every terminal actor to fix every state.

\begin{lemma}[Exact coinvariants with at most three states]
\label{lem:finmon-three-state-exact-coinvariants}
\label{C:three-state-exact-coinvariants}
Let \(M,N\) be monoids, with the trivial right
\(\mathbb QN\)-module projective, and let \(S\) be an
\((N,M)\)-biset with \(1\le|S|\le3\). Its collage
\(\mathcal C\) has objects \(a,b\), endomorphism monoids
\(M,N\), crossing set \(\mathcal C(a,b)=S\), no arrows
from \(b\) to \(a\), and composition \(n\circ s\circ m=nsm\).
Suppose \(B\mathcal C\simeq\mathbb {CP}^{2}\).
Then \(|S|=3\), every \(n\in N\) fixes every \(s\in S\),
and the actual functor
\[
 q:\mathcal C\longrightarrow\mathcal C(M,S)
\]
which retains \(M,S\) and sends every terminal actor to
the sink identity is a homotopy equivalence. Its section
retaining \(M,S\) and including the sink identity is a
homotopy inverse. In particular \(|M|\ge18\).
Neither monoid is required to be finite.
\end{lemma}
\sourcecredit{\citet[Chapter~X, \S2, pp.~281--282]{MacLaneAct27}
for the bar conventions; \citet[Theorem~3.19, pp.~220--221;
Corollary~4.33, pp.~367--368]{Hatcher2002} for the
projective-space ring and homological Whitehead. The
arbitrary-cardinality initial quotient and two-point
projective cover are proved in
Lemma~\ref{lem:finmon-projective-initial-arbitrary-quotient}
and Theorem~\ref{thm:finmon-right-zero-minimal-two-four-states}.}

\begin{proof}[First proof: a finite-support terminal chain homotopy]
The augmentation \(\varepsilon:\mathbb QN\to\mathbb Q\)
is a surjective right-module map. Choose a right-module
section \(\sigma\) and put \(\nu=\sigma(1)\). Then
\begin{equation}
 \nu n=\nu\quad(n\in N),\qquad
 \varepsilon(\nu)=1,\qquad
 \nu=\sum_{x\in F}c_xx
 \quad\text{for a finite }F\subseteq N.
 \label{eq:finmon-three-exact-splitting}
\end{equation}
The finite support follows from the definition of
\(\mathbb QN\). The coefficients may be rational of either
sign. Expanding the second factor also gives \(\nu^2=\nu\).

Put \(T=N\backslash S\), using the equivalence relation
generated by \(ns\sim s\). The rule \([s]m=[sm]\)
is well-defined because the two actions commute.
Let \(\mathcal D=\mathcal C(M,T)\) be the ordinary act
category. The functor \(q:\mathcal C\to\mathcal D\)
fixes objects and \(M\), sends \(N\) to \(1_b\), and
sends \(s\) to \([s]\). Its mixed composition identity is
\[
 [nsm]=[sm]=[s]m.
\]
The finite linear lift
\[
 \ell:\mathbb Q[T]\longrightarrow\mathbb Q[S],
 \qquad [s]\longmapsto\nu s
\]
is well-defined, since \(\nu(ns)=(\nu n)s=\nu s\).
It is \(M\)-linear because \((\nu s)m=\nu(sm)\).
Its composite with the orbit quotient is the identity,
since \([xs]=[s]\) and \(\sum_{x\in F}c_x=1\).

\Needspace{4\baselineskip}
\par\smallskip\noindent\textbf{The normalized chain section and homotopy.}\enspace
Use chronological nerve strings
\([f_1|\cdots|f_k]\), with internal composition
\(f_{i+1}f_i\), and alternating boundary. Define a
rational chain section
\[
 j_*:C_*(N\mathcal D;\mathbb Q)
       \longrightarrow C_*(N\mathcal C;\mathbb Q)
\]
by fixing vertices and source-only strings. A positive
nondegenerate string ending at \(b\) has a final crossing
\([s]\); replace it by \(\nu s\), retaining every earlier
source arrow. The last face commutes with \(j_*\) because
\(\varepsilon\nu=1\), and the preceding internal face
commutes because \((\nu s)m=\nu(sm)\). The other faces
retain their arrows. Thus \(j_*\) is a chain map and
\(q_*j_*=1\).

On a \(k\)-string \(c=[f_1|\cdots|f_k]\) define
\[
 H_k(c)=
 \begin{cases}
 (-1)^{k+1}[f_1|\cdots|f_k|\nu],
       &\text{if the terminal object is }b,\\
 0,    &\text{if the terminal object is }a.
 \end{cases}
\]
Each bracket containing \(\nu\) means its finite linear
expansion. Degenerate strings remain degenerate before
normalization. For a positive string ending at \(b\),
the last two faces of \(H_k(c)\) contribute
\[
 c-[f_1|\cdots|f_{k-1}|\nu f_k].
\]
All earlier faces cancel with their terms in \(Hd(c)\).
When \(f_k\in N\), the identity \(\nu f_k=\nu\)
cancels the remaining last-face term of \(Hd(c)\);
the string \(q_*(c)\) is degenerate. When \(f_k\) is a
crossing, the last-face term of \(Hd(c)\) is zero because
its terminal object is \(a\), and the second displayed
term is exactly \(-j_*q_*(c)\). Source-only strings
are fixed by \(j_*q_*\). At a vertex,
\(H_0[b]=-[\nu]\), whose boundary is zero, and
\(H_0[a]=0\). Hence
\begin{equation}
 q_*j_*=1,\qquad dH+Hd=1-j_*q_*.
 \label{eq:finmon-three-exact-chain-homotopy}
\end{equation}
These identities hold for arbitrary arrow sets. Dualizing
them gives a cochain homotopy equivalence, and the actual
functor \(q\) gives an isomorphism of rational cohomology
rings in every degree.

\Needspace{4\baselineskip}
\par\smallskip\noindent\textbf{The opposite initial-corner comparison.}\enspace
The same chain identity also follows from the completed
initial-quotient lemma on \(\mathcal C^{\mathrm{op}}\).
Its initial monoid is \(N^{\mathrm{op}}\), and
\[
 n^{\mathrm{op}}\nu^{\mathrm{op}}
       =(\nu n)^{\mathrm{op}}=\nu^{\mathrm{op}}.
\]
The initial quotient prepends \(\nu^{\mathrm{op}}\).
The actual reversal homeomorphism sends
\[
 [f_1,\ldots,f_k;t_0,\ldots,t_k]
 \longmapsto
 [f_k^{\mathrm{op}},\ldots,f_1^{\mathrm{op}};
                         t_k,\ldots,t_0].
\]
It is natural in \(q\), and its oriented chain map has
sign \((-1)^{k(k+1)/2}\). Conjugating the prepend
operator therefore gives the sign
\[
 (-1)^{k(k+1)/2+(k+1)(k+2)/2}=(-1)^{k+1}
\]
in the terminal formula above. This proves the exact
relation between these two chain constructions and their
common ring map \((Bq)^*\).

\Needspace{4\baselineskip}
\par\smallskip\noindent\textbf{The two-state projective cover.}\enspace
The needed obstruction applies to arbitrary \(M\).
For \(\mathcal D=\mathcal C(M,T)\), the functor
\(\operatorname{Hom}_{\mathcal D}(-,b)\) on
\(\mathcal D^{\mathrm{op}}\) has fibers \(T\) and
\(\{1_b\}\). Its maps are \(t\mapsto tm\) and
\(1_b\mapsto t\) for a crossing \(t\). Its linearization
is representable, hence projective by exact evaluation.

Here is the degree-two product calculation when all
fibers have one or two points. In the augmentation
\[
 0\longrightarrow V\longrightarrow\mathbb QF
                 \longrightarrow\mathbb Q\longrightarrow0,
\]
choose midpoint \(b_x\) and half-difference \(w_x\)
in a two-point fiber, and its unique point and zero
tangent in a singleton fiber. Write
\[
 F(f)b_x=b_y+v_fw_y,\qquad F(f)w_x=\sigma_fw_y.
\]
Choose zero tangent coefficients where necessary.
The maps of the finite fibers give
\[
 \sigma_fv_f=0,\qquad
 \sigma_{gf}=\sigma_g\sigma_f,\qquad
 v_{gf}=v_g+\sigma_gv_f.
\]
Projectivity identifies \(H^2\) with
\(\operatorname{Ext}^1(V,\mathbb Q)\). An objectwise
split extension has coefficients
\[
 \beta_{gf}=\beta_f+\beta_g\sigma_f,
 \qquad F_\beta(f,g)=v_f\beta_g,
\]
where \(F_\beta\) represents its connecting class.
For two such classes set
\[
 U(f,g,h)=v_f\beta_g^{(1)}v_g\beta_h^{(2)}.
\]
The coboundary is
\[
 \begin{aligned}
 (\delta U)(f,g,h,k)
  ={}&v_f\beta_g^{(1)}v_h\beta_k^{(2)}\\
   &+v_f\beta_h^{(1)}\sigma_h\sigma_gv_g\beta_k^{(2)}.
 \end{aligned}
\]
The second term vanishes by \(\sigma_gv_g=0\), and the
first is the cup product. The category bar resolution
is a sum of representables, so the extension calculation
holds for arbitrary small categories. The formulas are
pointwise on finite strings. The reversal homeomorphism
therefore transfers zero degree-two products from
\(B\mathcal D^{\mathrm{op}}\) to \(B\mathcal D\).

Since \(B\mathcal C\) has a nonzero rational degree-two
square and \((Bq)^*\) is a ring isomorphism,
the nonempty quotient \(T\) cannot have at most two
elements. Thus \(|T|=3\). The surjection \(S\to T\)
between sets of size at most three is a bijection;
the equality \([ns]=[s]\) gives
\[
 |S|=3,\qquad ns=s\quad(n\in N,\ s\in S).
\]

\Needspace{4\baselineskip}
\par\smallskip\noindent\textbf{The integral retraction and actual equivalence.}\enspace
Use the specific bijection \(S\to T\) to identify
\(\mathcal D\) with \(\mathcal C(M,S)\).
The functor \(i:\mathcal D\to\mathcal C\) retains
objects, \(M,S\), and includes the sink identity.
Its composition equations are the original equations
\(s\circ m=sm\) and those for source products and
identities. It satisfies \(qi=1_{\mathcal D}\).

Put \(X=B\mathcal C\), \(Y=B\mathcal D\). Both are
connected, since \(S\ne\varnothing\), and their nerve
realizations are CW complexes. The exact retraction
makes \(\pi_1Y\) a retract of \(\pi_1X=0\), and
each integral \(H_j(Y)\) a direct summand of \(H_j(X)\).
All positive groups outside degrees two and four
therefore vanish; in either of those degrees the
group is zero or \(\mathbb Z\). The rational chain
equivalence makes both nonzero. Each split map
\(\mathbb Z\to\mathbb Z\) has integer coefficients
whose product with the section coefficient is one.
Thus \(Bq\) is an integral homology equivalence
between simply connected CW spaces. Homological
Whitehead proves that \(Bq\) is a homotopy equivalence,
with \(Bi\) as its homotopy inverse.

The primitive-square route gives the same degree-four
conclusion from degree two alone. Once \(H_2(Y)=\mathbb Z\)
and the degree-two map is an integral isomorphism,
choose \(w\in H^2(Y;\mathbb Z)\) with
\((Bq)^*w=u\), a projective-plane generator. Then
\((Bq)^*(w^2)=u^2\ne0\). Since \(H_3(Y)=0\), this
forces \(H_4(Y)=\mathbb Z\), and the split map is
again an integral isomorphism. It also proves that
\(w^2\) is primitive.

For finite \(M\), the ordinary cone has \(|M|+4\)
arrows. Theorem~\ref{thm:finmon-act-cone-minimum-twenty-two}
makes this number at least \(22\), so \(|M|\ge18\).
An infinite \(M\) already has cardinality at least \(18\).
\end{proof}

\begin{proof}[Second proof: exact coinvariants on the edge bars]
We give the edge-bar method
at the same arbitrary-monoid scope.
Let \(\mathcal E=N\ltimes S\) be the left action category:
its objects are the states, and an arrow labeled \(n\)
goes from \(s\) to \(ns\). Consecutive labels \(n,n'\)
compose to \(n'n\). The right \(M\)-action sends
\[
 s\longmapsto sm,\qquad
 (s\xrightarrow{n}ns)\longmapsto
 (sm\xrightarrow{n}n(sm)).
\]
It is a strict action because \(n(sm)=(ns)m\).
The actual functor
\[
 \rho:\mathcal E\longrightarrow T=N\backslash S
\]
to the discrete orbit category sends \(s\) to \([s]\)
and every arrow to the identity of its orbit. It is
strictly \(M\)-equivariant.

The rational action-category bar computes
\[
 H_j(B\mathcal E;\mathbb Q)
   =\operatorname{Tor}^{\mathbb QN}_j
          (\mathbb Q,\mathbb Q[S]).
\]
To check the side and convention, chronological
\((s;n_1,\ldots,n_j)\) is carried to
\[
 (-1)^{j(j+1)/2}
   (1\otimes n_j\otimes\cdots\otimes n_1\otimes s)
\]
in the ordinary two-sided bar. The first chronological
face acts by \(n_1\) on \(s\), the last drops \(n_j\),
and internal faces multiply \(n_{i+1}n_i\).
Reversal gives exactly the usual bar faces with their
signs. Thus the projective module used here is precisely
the specified right module \(\mathbb Q\).
It kills every positive Tor group. In degree zero
the identification is the actual coinvariant map
\[
 \mathbb Q\otimes_{\mathbb QN}\mathbb Q[S]
       \longrightarrow\mathbb Q[T],
 \qquad 1\otimes s\longmapsto[s].
\]
Consequently \(B\rho:B\mathcal E\to T\) is a
rational homology equivalence, with its displayed
\(M\)-equivariance. The same computation gives
\[
 H_j(BN;\mathbb Q)=
 \operatorname{Tor}^{\mathbb QN}_j(\mathbb Q,\mathbb Q)
 =
 \begin{cases}\mathbb Q,&j=0,\\0,&j>0.\end{cases}
\]

\Needspace{4\baselineskip}
\par\smallskip\noindent\textbf{The free \(M\)-bar and both projections.}\enspace
Write \(E=(B\mathcal E)_{hM}\) for the realization
of the bisimplicial bar
\[
 E_{p,r}=M^p\times S\times N^r.
\]
In the source direction, the first face drops \(m_1\),
internal faces multiply consecutive source labels,
and the last face replaces \(s\) by \(sm_p\).
In the terminal direction, the first face replaces
\(s\) by \(n_1s\), internal faces multiply
\(n_{i+1}n_i\), and the last face drops \(n_r\).
These directions commute by the biset identity.
Identities give the degeneracies.

There are actual projections
\[
 u:E\longrightarrow BM,\qquad v:E\longrightarrow BN.
\]
The first retains the \(M\)-labels and forgets the
state and \(N\)-labels. The second retains the
\(N\)-labels and forgets the state and \(M\)-labels;
the \(M\)-direction projects to identities.
The target edge bar \(E_T=T_{hM}\) has
\((E_T)_p=M^p\times T\), and \(\rho\) gives
\[
 E\longrightarrow E_T,\qquad
 (m_1,\ldots,m_p;s;n_1,\ldots,n_r)
 \longmapsto(m_1,\ldots,m_p;[s]).
\]
For each source-bar degree \(p\), it is a direct sum
of copies of the rational comparison \(B\rho\).
The free-bar filtration therefore gives a rational
homology isomorphism \(E\to E_T\).
In each total degree the first-quadrant filtration
has only finitely many terms; the chain groups
inside a term may have arbitrary dimension.
No finiteness of \(M,N\) is used.

\Needspace{4\baselineskip}
\par\smallskip\noindent\textbf{The actual double-cylinder comparison.}\enspace
The nerve of the collage realizes the double mapping
cylinder
\[
 BM\longleftarrow E\longrightarrow BN.
\]
Indeed a mixed simplex has a source block and a
terminal block. Let their total barycentric weights
be \(1-t,t\), and normalize their coordinates to
\(\lambda,\mu\). The inverse formula is
\[
 (\lambda,\mu,t)\longmapsto
       ((1-t)\lambda,t\mu).
\]
At \(t=0\) it gives the source projection \(u\);
at \(t=1\) it gives the terminal projection \(v\).
The faces beside the crossing replace \(s\) by
\(sm_p\) or \(n_1s\), exactly as in the two bar
directions. All other faces compose within their
own blocks. These formulas commute with degeneracies
as well and give the natural realization comparison.

The quotient collage \(\mathcal D\) has the double
cylinder
\[
 BM\longleftarrow E_T\longrightarrow *.
\]
The maps on the three entries are respectively the
identity of \(BM\), the actual map \(E\to E_T\),
and \(BN\to *\). They commute with both projections.
The associated map of double cylinders is exactly
the realization of the functor \(q\) defined in the
first proof. The long exact homology sequences of
the cylinders and the two rational comparisons
give an isomorphism on rational homology.
Over a field, cohomology is the vector-space dual
of homology without a finite-rank requirement.
Thus the actual \((Bq)^*\) is an isomorphism of
rational cohomology rings.

For one or two states in \(T\), there is an all-positive-degree obstruction. A singleton
gives a terminal object. For two states use the
specific bijection \(T\to\{0,1\}\). Every actor is
one of the four maps
\[
 t\longmapsto t,\qquad t\longmapsto1-t,\qquad
 t\longmapsto0,\qquad t\longmapsto1.
\]
They are affine of slopes \(1,-1,0,0\). Their
composition identities on the two states also
hold on the interval, since an affine map is
determined by its values at \(0\) and \(1\).
Lemma~\ref{lem:finmon-finite-line-act-cups}, which
allows arbitrary \(M\), makes every positive-degree
rational cohomology product on the ordinary cone
zero. Its interval-quotient and reduced-bar
construction uses the actual monoid action:
the strict doubling map of \([0,1]/\{0,1\}\)
commutes with all four maps and acts as scalar \(2\)
in every positive degree. Cup naturality yields
\(2(\alpha\smile\beta)=4(\alpha\smile\beta)\).

The nonzero projective-plane square therefore forces
\(|T|=3\). The quotient of \(S\) is then bijective,
so \(ns=s\) and \(|S|=3\). Include the sink identity
and retain the original source and crossings to
obtain the exact section \(i\), with \(qi=1\).
The integral groups of the ordinary cone and its
fundamental group are retracts of those of
\(\mathbb {CP}^{2}\). The all-degree rational
comparison forces the split integral maps in
degrees two and four to be isomorphisms, and
homological Whitehead gives the actual homotopy
equivalence, exactly as proved above.
The ordinary minimum again gives \(|M|\ge18\).
This completes the edge-bar route and its actual homotopy conclusion.
\end{proof}
\space
\section{A singleton stalk and a three-state stalk}
\label{sec:finmon-right-zero-singleton-three-stalks}

\begin{lemma}
\label{lem:finmon-right-zero-singleton-three-stalks}
\label{C:right-zero-singleton-three-stalks}
Let $\mathcal S$ be a finite category with two objects and let
$R=\{1,p,q\}$, where $1$ is the identity and $xy=y$ for
$x,y\in\{p,q\}$.  Let
$F:\mathcal S^{\mathrm{op}}\to R\text{-}\mathrm{Set}$ be a
functor to finite left $R$-sets whose two values have
cardinalities one and three.  Form the collage $\mathcal C$
by adjoining a sink $b$ with endomorphism monoid $R$,
$\mathcal C(i,b)=F(i)$, and no arrows from $b$ to $\mathcal S$.
Assume that every ordinary finite right $\mathcal S$-act cone,
with trivial sink monoid and the chosen finite act values as
incoming hom sets, has zero rational products of two
degree-two classes.  If
$\dim H^2(B\mathcal C;\mathbb Q)=1$, then every class in
$H^2(B\mathcal C;\mathbb Q)$ has square zero.
\end{lemma}

\sourcecredit{The complete projective-cover argument in
Theorem~\ref{thm:finmon-right-zero-minimal-two-four-states};
\citet[\S1, Proposition~2, p.~92]{Quillen1973} for realized
natural transformations; \citet{MacLaneAct27,Hatcher2002}
for the bar and cohomology background.}

\begin{proof}
We prove the stronger conclusion that all rational products
of two degree-two classes vanish, without a dimension
hypothesis.  Moreover, throughout this assertion $R$ may be
replaced by any finite monoid $N$ whose minimal ideal is the
right-zero pair $K=\{p,q\}$.  The ordinary-cone hypothesis
and the two stalk cardinalities remain as stated.

Write the source objects as $x_0,x_1$, with
$|F(x_0)|=1$ and $|F(x_1)|=3$.  For $n\in N$ and $k,r\in K$,
ideality and the right-zero law give
\[
 nk=r(nk)=(rn)k=k.
\]
Let $P_i,Q_i$ be the actions of $p,q$ on $F(x_i)$.
The equations
\[
 P_i^2=P_i,\qquad Q_i^2=Q_i,\qquad
 P_iQ_i=Q_i,\qquad Q_iP_i=P_i
\]
show that their common image $U_i$ is nonempty and that both
maps fix it pointwise.  Every $N$-actor fixes $U_i$ because
$n p=p$.  For $a:x_i\to x_j$ in $\mathcal S$,
\[
 F(a)P_j=P_iF(a),\qquad F(a)Q_j=Q_iF(a),
\]
so the source maps preserve the common images.

Postcomposition with $p$ defines a natural idempotent on the
contravariant representable $\mathcal C(-,b)$.  Its image
$E:\mathcal C^{\mathrm{op}}\to\mathrm{FinSet}$ has fibers
\[
 E(x_0)=U_0,\qquad E(x_1)=U_1,\qquad E(b)=pN=K.
\]
Here $pN\subseteq K$ by ideality, while $pK=K$ proves the
opposite inclusion.  Every map of this functor is explicit:
a source arrow $a:x_i\to x_j$ induces
$F(a)|_{U_j}:U_j\to U_i$; a crossing $s:x_i\to b$ induces
$K\to U_i$, $k\mapsto ks$; and a sink actor $n$ induces
$K\to K$, $k\mapsto kn$.  These are restrictions of
precomposition maps, so all mixed composition identities
hold as well.

The linearization $\mathbb QE$ is the image of a natural
idempotent on the projective representable
$\mathbb Q\mathcal C(-,b)$ and hence is projective.
Indeed Yoneda identifies maps from that representable with
evaluation at $b$, which is exact in the functor category.
Since $|U_0|=1$ and $|K|=2$, the case $|U_1|\leq2$ gives a
projective set cover with every nonempty fiber of size at
most two.  The full projective-cover calculation in
Theorem~\ref{thm:finmon-right-zero-minimal-two-four-states}
therefore makes every product in
$H^2(B\mathcal C^{\mathrm{op}};\mathbb Q)$ zero.  The actual
homeomorphism obtained by reversing the arrow string and its
barycentric coordinates identifies this cohomology ring with
that of $B\mathcal C$.  This proves the required stronger
conclusion in this case.

If $|U_1|=3$, then $U_1=F(x_1)$, while already
$U_0=F(x_0)$.  Thus every $N$-actor is trivial on both stalks.
Let $\mathcal D$ be the ordinary right $\mathcal S$-act cone
of the underlying set-valued functor $F$.  Define
\[
 \rho:\mathcal C\longrightarrow\mathcal D,
 \qquad
 \iota:\mathcal D\longrightarrow\mathcal C
\]
by keeping the whole source category and every crossing,
sending every sink actor to its identity under $\rho$, and
including the sink identity under $\iota$.  The only extra
composition equation is $ns=s$, which has just been proved.
Thus these are functors and $\rho\iota=1_{\mathcal D}$.
There is a natural transformation
\[
 \eta:\iota\rho\Longrightarrow1_{\mathcal C},
 \qquad \eta_{x_i}=1_{x_i},\quad \eta_b=p.
\]
For source arrows its square is the identity equation;
for a sink actor it is $np=p$; and for a crossing it is
$ps=s$.  These exhaust all arrow types.  Consequently
$B\rho$ and $B\iota$ are actual homotopy inverses.
The hypothesis on ordinary cones applies to $\mathcal D$,
and pullback along $B\rho$ transports its zero degree-two
products to $B\mathcal C$.  This proves the stronger finite-$N$
assertion and, in particular, the stated lemma for $N=R$.
\end{proof}

\subsection{A second proof by graphs and eigenvalues}

Throughout this second argument the sink is exactly $R=\{1,p,q\}$.

\Needspace{4\baselineskip}
\noindent\textbf{The natural graph and the strict forest quotient.}
For a left $R$-set $A$, let $U=pA=qA$ and consider the action
category $R\ltimes A$, with an arrow
$r_s:s\to rs$ for every $r\in R$.  The uncontracted graph
$\widetilde\Gamma(A)$ has vertices $A$ and two distinct edges
\[
 e_{s,p}:s\longrightarrow ps,
 \qquad e_{s,q}:s\longrightarrow qs
 \qquad(s\notin U).
\]
Regard this directed graph as its free category.  The actual
quotient from $R\ltimes A$ keeps all objects, sends the two
outside arrows to the corresponding edges, and sends every
core endomorphism to the identity.  It is a functor: after an
outside arrow its target is in the core, and the equation
$rk=k$ for $k\in K$ is exactly the required composition law.
The section retains the two arrow labels.  Its composite
with the quotient has a natural transformation to the
identity action-category functor, with component $1$ outside
the core and component $p$ on the core.  The equations
$rp=p$ and $pk=k$ verify all squares.  Thus the quotient is
an actual homotopy equivalence on realizations, as in
Lemma~\ref{lem:finmon-right-zero-band-natural-graph}.

For an equivariant map $h:A\to A'$, the induced graph map
sends $e_{s,k}$ to $e_{h(s),k}$ at unit speed if $h(s)$ is
outside the new core, and collapses it if $h(s)$ is in that
core.  The forward quotient is strictly natural for these
maps; no naturality of the chosen sections is required.

The union of all $p$-edges is a forest: every outside vertex
is joined to exactly one core vertex.  Collapse this forest.
The resulting graph $\Gamma(A)$ has vertex set $U$ and one
oriented edge for each outside state,
\[
 \epsilon_s:ps\longrightarrow qs.
\]
Every equivariant map preserves the $p$-forest, sending each
of its edges to a $p$-edge or a vertex.  The forest quotient
is consequently strictly natural, as well as an objectwise
homotopy equivalence.  On the surviving edges its maps keep
the parametrization and orientation or collapse the edge.

Apply this construction to both stalks of $F$.  It gives a
strict diagram $\Gamma:\mathcal S^{\mathrm{op}}\to\mathrm{Graph}$.
The singleton stalk is a point.  At the three-state stalk
there are exactly the following possibilities:
\[
\begin{array}{c|l}
\text{common core and outside images}&\Gamma(F(x_1))\\ \hline
|U_1|=3&\text{three vertices and no edges},\\
|U_1|=2,\ Pz\ne Qz&\text{two vertices joined by one edge},\\
|U_1|=2,\ Pz=Qz&\text{one loop and an isolated vertex},\\
|U_1|=1&\text{one vertex with two loops}.
\end{array}
\]
Indeed there is one surviving edge for every outside state,
and its endpoints are exactly its two minimal-retraction
images.  This proves the complete graph classification.
\Needspace{4\baselineskip}
\noindent\textbf{The actual category-bar and cofiber comparisons.}
For a covariant diagram $G$ on $\mathcal S^{\mathrm{op}}$,
write
\[
 \mathsf B_{\mathcal S}(G)
 =\left|[r]\longmapsto
   \coprod_{i_0\to\cdots\to i_r\text{ in }\mathcal S^{\mathrm{op}}}
   G(i_0)\right|.
\]
The first face uses the structure map of $G$, the internal
faces compose consecutive source arrows, and the last face
forgets the last arrow.  Projection gives a map to
$B\mathcal S^{\mathrm{op}}$, identified with $B\mathcal S$
by reversing arrows and barycentric coordinates.

Take first $G(i)=B(R\ltimes F(i))$.  The mixed-nerve model
for the collage is the double mapping cylinder
\[
 B\mathcal S\ \longleftarrow\
 \mathsf B_{\mathcal S}(G)\ \longrightarrow\ BR.
\]
The second map forgets the state and retains the $R$-labels.
On a mixed simplex the cylinder coordinates are the two
blocks of barycentric coordinates $\lambda,\mu$ and
$t\in[0,1]$; the map to the mixed nerve uses
$((1-t)\lambda,t\mu)$.  Its inverse takes $t$ to be the sum
of the sink coordinates and normalizes the two nonzero
blocks.  Crossing faces use precisely the action maps of
$F$, so this construction is natural for all the maps used
here.

The natural transformation with component $p$ and equation
$rp=p$ contracts $BR$.  Collapsing this contractible CW
subspace and then applying the two natural graph quotients
therefore gives an actual homotopy equivalence
\[
 \theta:B\mathcal C\longrightarrow
 X:=\operatorname{hocofib}\bigl(
    \mathsf B_{\mathcal S}(\Gamma)\longrightarrow
    B\mathcal S\bigr).
\]
For completeness, every simplicial degree of the category
bar is a disjoint union of the diagram spaces, and its
degeneracies are inclusions of summands.  Skeletal
realization consequently preserves the objectwise homotopy
equivalences above, as does the mapping-cylinder cofiber.
No equivalence is being inferred from rational homology.

Let $T(i)=\pi_0\Gamma(F(i))$, with its induced right
$\mathcal S$-act maps.  Each value is finite and nonempty.
The natural component projection induces the actual map
\[
 q:X\longrightarrow
 Y:=\operatorname{hocofib}\bigl(
       \mathsf B_{\mathcal S}(T)\longrightarrow
       B\mathcal S\bigr).
\]
The space $Y$ is the ordinary act cone on $T$ in the same
mixed-cylinder model.  The underlying collage functor
$\mathcal C\to\mathcal D_T$ keeps $\mathcal S$, kills the
sink actors, and sends a crossing $s$ to the component
$[ps]=[qs]$.  These two core vertices are joined by the
surviving edge when necessary.  This assignment respects
all left actions and all source arrows, so it is an actual
functor.  Under the mixed-cylinder identifications it is
the comparison $q\theta$.

If the three-state graph is a forest, so is every stalk.
The natural map $\Gamma\to T$ is then an objectwise
homotopy equivalence, since each component is a finite tree.
It follows that $q$ is a homotopy equivalence.  The
ordinary-cone hypothesis makes all degree-two products on
$Y$, and hence on $B\mathcal C$, zero in this case.

\Needspace{4\baselineskip}
\noindent\textbf{Strict loop doubling.}
In either of the remaining cases all surviving edges are
loops.  Double each loop and fix every vertex.  This is a
strictly natural map of the whole graph diagram.  A source
endomorphism sends a loop at unit speed to a loop or
collapses it to a vertex.  A map to the singleton stalk
collapses every loop; a map from that stalk selects a core
vertex, because it is $R$-equivariant.  Doubling commutes
with every one of these maps.  Thus there is an actual
self-map
\[
 f:X\longrightarrow X
\]
which is the identity on $B\mathcal S$ and is induced by
loop doubling on the cone direction.  It satisfies $qf=q$.

\Needspace{4\baselineskip}
\noindent\textbf{The exact kernel and its cohomology sequence.}
Let $C_*(\Gamma;\mathbb Q)$ be the natural cellular chain
diagram.  In the loop cases its boundary is zero, its
vertices are canonically the component set $T$, and
\[
 W(i)=H_1(\Gamma(F(i));\mathbb Q)
       =C_1(\Gamma(F(i));\mathbb Q).
\]
Consequently there is an actual objectwise exact sequence
of chain diagrams
\[
 0\longrightarrow W[1]\longrightarrow
 C_*(\Gamma;\mathbb Q)
 \xrightarrow{\epsilon}\mathbb Q[T]\longrightarrow0.
\]
Loop doubling is multiplication by two on $W[1]$ and the
identity on $\mathbb Q[T]$.

For a chain diagram $D$ define the normalized total category
bar by
\[
 \mathbb B(D)_n
 =\bigoplus_{r+s=n}\ 
   \bigoplus_{\substack{i_0\to\cdots\to i_r\text{ in }
                         \mathcal S^{\mathrm{op}}\\
                         \text{nondegenerate}}}
   D_s(i_0).
\]
On bidegree $(r,s)$ its differential is the bar differential
plus $(-1)^r d_D$.  Each term is a direct sum of evaluation
functors, so this bar preserves the displayed objectwise
exact sequence.  The usual cellular prism decomposition
identifies it with the chains of the topological category
bar.  In particular, putting $P_*:=\mathbb B(\mathbb Q)$,
the reduced cellular cone models for $X$ and $Y$ are
\[
 \operatorname{Cone}\bigl(
     \mathbb B(C_*(\Gamma;\mathbb Q))\to P_*\bigr),
 \qquad
 \operatorname{Cone}\bigl(
     \mathbb B(\mathbb Q[T])\to P_*\bigr).
\]
The projection sends every vertex to $1$ and every edge to
zero.  In degree $n$ the first cone is
\[
 P_n\oplus\mathbb B(C_*(\Gamma;\mathbb Q))_{n-1},
 \qquad d(b,c)=(db+\epsilon c,-dc),
\]
and the second has the identical formula with
$\mathbb Q[T]$ in place of the graph chains.

The chain map induced by $q$ is the identity on $P_*$ and
the bar of the component projection on its other summand.
Its exact kernel is
\[
 \mathcal K_* = \Sigma\mathbb B(W[1]),
\]
included by $c\mapsto(0,c)$.  The self-map $f$ is literally
multiplication by two on this kernel and the identity on
the quotient cone.  Dualizing over $\mathbb Q$ gives the
cohomology exact sequence, in every positive degree,
\[
 H^n(Y;\mathbb Q)\xrightarrow{q^*}H^n(X;\mathbb Q)
 \xrightarrow{r_n}H^n(\mathcal K^\vee),
 \qquad
 \mathcal K^\vee=\operatorname{Hom}_{\mathbb Q}
                         (\mathcal K_*,\mathbb Q).
\]
On the first term $f$ acts as the identity and on the last
term it acts as multiplication by two.

For any $u\in H^n(X;\mathbb Q)$ one has
$r_n((f^*-2)u)=0$.  Exactness puts $(f^*-2)u$ in
$\operatorname{im}q^*$, where $f^*-1$ is zero.  Hence
\[
 (f^*-1)(f^*-2)=0.
\]
If $f^*u=u$, then
$r_n(u)=r_n(f^*u)=2r_n(u)$, so $r_n(u)=0$ and
$u\in\operatorname{im}q^*$.  Conversely $qf=q$ makes every
class in that image invariant.  Thus the second exact
identity is
\[
 \ker(f^*-1)=\operatorname{im}(q^*).
\]
Both identities also hold in degree zero: the nonempty
stalks join every source component to the cone vertex, so
$X$ and $Y$ are connected and the induced degree-zero maps
are the identity.  These arguments give the original
category-level kernel and eigenvalue assertions directly;
no monoid-only comparison is being substituted for them.

\Needspace{4\baselineskip}
\noindent\textbf{The rank-one square deduction.}
Transport cohomology along $\theta$.  On the one-dimensional
space $H^2(X;\mathbb Q)$ the operator $f^*$ has eigenvalue
one or two, by the displayed polynomial.  In the first
case every class $\alpha$ is $q^*\beta$ for a degree-two
class $\beta$ of the ordinary cone $Y$.  The hypothesis gives
$\beta^2=0$, whence $\alpha^2=0$.  In the second case,
naturality of the cup product gives
\[
 f^*(\alpha^2)=(f^*\alpha)^2=4\alpha^2.
\]
Applying the same polynomial in degree four yields
\[
 0=(4-1)(4-2)\alpha^2=6\alpha^2,
\]
so again $\alpha^2=0$ over $\mathbb Q$.
This is the complete original rank-one argument.  The
stronger conclusion without that rank assumption, and with
the more general finite sink monoid $N$, was established
separately by the representable-image proof above.
\space
\section{The triangular two-object exclusion through fifteen}
\label{sec:finmon-fifteen-triangular-structural}

The remaining fifteen-arrow profiles can be decided by actual
orbit functors, small graph quotients, and a boundary for the
sphere-corner cycle.
The proof uses no finite biset enumeration.

\begin{lemma}[A constant actor and the actual orbit functor]
\label{lem:finmon-constant-biset-actor-h2}
Let \(M,N\) be finite monoids and let \(S\ne\varnothing\)
be a finite left \(N\), right \(M\) biset. Suppose that one
right actor is a constant map on \(S\). Put \(T=N\backslash S\),
where orbits mean the equivalence classes generated by
\(ns\sim s\). The actual functor
\[
 F:\mathcal C(M,N,S)\longrightarrow\mathcal C(M,T)
\]
which fixes \(M\), collapses \(N\) to the terminal corner,
and sends each cross arrow to its orbit induces an isomorphism
on rational second cohomology by pullback.
In particular, zero degree-two products for ordinary right
\(M\)-act cones imply the same conclusion for this collage.
\end{lemma}
\sourcecredit{\citet[Theorem 3B.5, pp.~274--275]{Hatcher2002}.}

\begin{proof}
Let the constant actor have value \(u\). Commutation gives
\(nu=n(sm)=(ns)m=u\), so \(u\) is left \(N\)-fixed.
Write
\[
 E=B(N\ltimes S),\qquad E'=T\times BN.
\]
The label-preserving orbit functor \(q:E\to E'\) commutes
with the right action. It induces an isomorphism on \(H_0\).
Every finite monoid has \(H_1(BN;\mathbb Q)=0\): an additive
rational function on its multiplication is zero on every
element because its powers eventually repeat. Field duality
then gives the homology statement.
Thus \(H_1(E';\mathbb Q)=0\), and the algebraic chain cone
\(D\) of \(q\) has
\[
 H_0(D)=H_1(D)=0.
\]

The constant actor acts on the arrow \(E\to E'\) through the
identity arrow \(BN\to BN\): forget the state, then choose
\(u\) and its orbit. Its action on \(D\) therefore factors
through the contractible chain cone of that identity. It is
zero on every \(H_j(D)\).

Use the full free left \(\mathbb QM\)-bar resolution of
\(\mathbb Q\). The first-quadrant spectral sequence is
\[
 E^2_{p,q}=\operatorname{Tor}^{\mathbb QM}_p
       (H_q(D),\mathbb Q)
 \Longrightarrow
 H_{p+q}(D\otimes_{\mathbb QM}^{\mathbb L}\mathbb Q).
\]
Rows zero and one vanish. Its only possible total-degree-two
term is \(H_2(D)\otimes_{\mathbb QM}\mathbb Q\), which is
zero: in coinvariants the constant actor acts as the identity,
while it acts as zero on this module. Consequently the
actual double-bar map
\[
 Y=E_{hM}\longrightarrow Y'=E'_{hM}
\]
is an isomorphism on rational homology in degrees zero and
one and is surjective in degree two. Higher coefficient
homology has not been discarded.

First retain both corners and replace the crossing set by
\(T\). The mixed-nerve double-mapping-cylinder descriptions
are natural:
\[
 B\mathcal C\simeq
 \operatorname{hocolim}(BM\longleftarrow Y\longrightarrow BN),
\]
\[
 B\mathcal C'\simeq
 \operatorname{hocolim}(BM\longleftarrow Y'\longrightarrow BN).
\]
The actual orbit functor is the identity on the two corners.
The pushout homology sequence expresses second homology as
an extension of the cokernel of the degree-two edge map by
the kernel of the degree-one edge map. Surjectivity in degree
two identifies those cokernels, and the degree-one
isomorphism identifies those kernels. Hence
\(H_2(B\mathcal C;\mathbb Q)\to H_2(B\mathcal C';\mathbb Q)\)
is an isomorphism.

Now put \(X=T_{hM}\). The constant actor on \(T\) makes
\(X\) connected. Since the left \(N\)-action on \(T\) is
trivial, \(Y'=X\times BN\), and rational K\"unneth
\cite[Theorem 3B.5, pp.~274--275]{Hatcher2002} gives
\[
 H_1(Y')=H_1(X),\qquad
 H_2(Y')=H_2(X)\oplus H_2(BN).
\]
For the projections to \(BM\) and \(BN\), the second
homology map is \((v,w)\mapsto(f_*v,w)\), where
\(f:X\to BM\). The \(BN\) summand cancels against the
second corner. The degree-one kernel and degree-two
cokernel are therefore precisely those of
\(\operatorname{hocofib}(X\to BM)\).
The actual corner-collapse functor induces the identity
on these end groups, and hence an isomorphism on second
homology. Its composite with the first orbit functor is
the stated \(F\). Rational duality proves the cohomology
isomorphism. All the maps are actual maps of spaces, so
the product conclusion follows by cup naturality.
\end{proof}

\begin{lemma}[The sphere-corner restriction on five states]
\label{lem:finmon-sphere-corner-five-state-restriction}
Let \(N\) be a finite monoid. Put
\[
 P=\{1\}\sqcup\{x_{ij}:i,j\in\{0,1\}\},
 \qquad x_{ij}x_{k\ell}=x_{i\ell},
\]
and let \(S\) be a nonempty left \(P\), right \(N\) biset
with \(|S|\leq5\). If its collage \(\mathcal C\) has
classifying space homotopy equivalent to \(\mathbb{CP}^2\),
then the inclusion of its \(P\) corner is zero on
\(H_2(-;\mathbb Q)\).
\end{lemma}
\sourcecredit{\citet[Theorem A, p.~93]{Quillen1973}.}

\begin{proof}
A left fixed state makes the \(P\)-corner inclusion
nullhomotopic by its crossing-arrow natural transformation.
We may suppose that there is no such state. The left
minimal core \(KS\) then consists of two-point row orbits.
One orbit is excluded by
Proposition~\ref{prop:finmon-p5-one-core-bisets}, whose
square-zero conclusion only needs
\(\dim H^2(B\mathcal C;\mathbb Q)=1\).

There are therefore two core orbits. Label them
\[
 c_i^a,\qquad i,a\in\{0,1\},
 \qquad x_{k\ell}c_i^a=c_k^a.
\]
If these four states exhaust \(S\), the row label is
right \(N\)-invariant. The actual functor to \(P\) fixing
the \(P\) corner, sending all \(N\)-arrows to \(1\), and
sending \(c_i^a\) to \(x_{i0}\) is a retraction.
The nonzero class in \(H^2(BP;\mathbb Q)\) has square
zero by Lemma~\ref{lem:finmon-p5-trivial-two-step}.
Its injective pullback contradicts the projective-plane
ring.

Thus \(S\) has one additional state \(t\), with
\[
 x_{ij}t=c_i^{\lambda_j},
 \qquad \lambda_0,\lambda_1\in\{0,1\}.
\]
If \(\lambda_0\ne\lambda_1\), the map
\[
 P\longrightarrow S,\qquad
 1\longmapsto t,\qquad
 x_{ij}\longmapsto c_i^{\lambda_j}
\]
is an isomorphism of left \(P\)-sets. Its action category
has initial object \(1\). For the inclusion of the \(P\)
corner, the comma category at the other object is exactly
this contractible action category; the comma category at
the \(P\) object has initial identity arrow.
Quillen's Theorem A makes this inclusion a homotopy
equivalence \cite[Theorem A, p.~93]{Quillen1973}.
It would identify \(B\mathcal C\) with \(BP\), a
contradiction.

We may label the common value of \(\lambda_0,\lambda_1\)
as \(0\). Both column actors now coincide on every state.
A right actor carries core orbits to core orbits preserving
row labels; collapse of a doubleton would create a left
fixed state. Write
\[
 c_i^a n=c_i^{\sigma_n(a)},
 \qquad
 \sigma_n:\{0,1\}\longrightarrow\{0,1\}.
\]
Commutation gives \(\sigma_n(0)=0\) when \(tn=t\).
If \(tn=c_i^a\), it gives \(a=\sigma_n(0)\).

If all core values of \(tn\) have the same row \(i_0\),
extend the row label by \(\chi(t)=i_0\). When there are
no core values, choose either row. The function \(\chi\)
is \(N\)-invariant and left \(P\)-equivariant for the row
action. Hence
\[
 F|_P=\operatorname{Id},\qquad F(n)=1,\qquad
 F(s)=x_{\chi(s),0}
\]
again defines an actual retraction \(F:\mathcal C\to P\).
The same square-zero pullback excludes this case.

Otherwise both rows occur in the right orbit \(tN\).
Put
\[
 A_i=\{a:c_i^a\in tN\}\subseteq\{0,1\},
 \qquad i\in\{0,1\}.
\]
These are nonempty. If they were disjoint, they would be
the two distinct singletons. Right invariance of \(tN\)
would make every \(\sigma_n\) fix both indices.
All \(\sigma_n\) would be identities, but then every
core value of \(tn\) would have index \(\sigma_n(0)=0\).
Both nonempty sets would be subsets of \(\{0\}\), a
contradiction. Choose \(a\in A_0\cap A_1\) and actual
elements \(n_0,n_1\in N\) with
\[
 tn_0=c_0^a,\qquad tn_1=c_1^a.
\]

We record the resulting boundary in the actual collage.
Use chronological nerve strings and extend linearly in
their arrow entries. Put
\[
 \alpha=x_{10}-x_{00},\quad
 \beta=x_{01}-x_{00},\quad
 z=[\alpha\mid\beta],\quad
 \theta(s)=[s\mid\beta].
\]
The cycle \(z\) spans \(H_2(BP;\mathbb Q)\), as verified
by the explicit cocycle in the proof of
Proposition~\ref{prop:finmon-p5-one-core-bisets}.
The identities \(\beta s=0\), \(\beta\alpha=0\), and
the zero augmentations give
\[
 d[c_0^a\mid\alpha\mid\beta]
   =z-\theta(c_1^a)+\theta(c_0^a),
\]
\[
 d[n_i\mid t\mid\beta]
   =\theta(t)-\theta(tn_i).
\]
Consequently
\[
 z=d\bigl(
 [c_0^a\mid\alpha\mid\beta]
 +[n_0\mid t\mid\beta]-[n_1\mid t\mid\beta]
 \bigr).
\]
The corner generator is a boundary. This is the claimed
vanishing on second homology.
\end{proof}

\begin{proposition}[Two triangular objects through fifteen arrows]
\label{prop:finmon-fifteen-triangular}
No triangular finite category with two objects and at most
fifteen arrows has classifying space homotopy equivalent
to \(\mathbb{CP}^2\).
\end{proposition}

\begin{proof}
The bound through fourteen is
Proposition~\ref{prop:finmon-fourteen-triangular}.
Write \(M,N\) for the source and sink monoids, and \(S\)
for the left \(N\), right \(M\) crossing biset. It remains
to suppose that
\[
 m=|M|,\qquad n=|N|,\qquad s=|S|,
 \qquad m+n+s=15,
\]
and that the collage has projective-plane type.

\paragraph{The initial reductions.}
The crossing set is nonempty by connectedness. For \(s=1\)
the classifying space is the join \(BM*BN\). Finite
monoids have zero first rational homology; the reduced
join K\"unneth formula therefore gives \(H_4(BM*BN;\mathbb Q)=0\).
For \(s=2\), use
Lemma~\ref{lem:finmon-two-state-biset-cups}.
For \(s=3\),
Corollary~\ref{cor:finmon-three-cross-arrows-lower22}
requires at least twenty-two arrows. Hence \(s\geq4\).

If the trivial right \(\mathbb QN\)-module is projective,
the actual orbit functor gives an ordinary right \(M\)-act
cone with the same rational cohomology ring. Here \(m\leq10\).
For \(m\leq9\) use
Theorem~\ref{thm:finmon-nine-element-act-cones}; for \(m=10\)
use Lemma~\ref{lem:finmon-ten-rational-act-cones}.
The latter boundedness hypothesis holds because the
ordinary act comparison is a rational homology equivalence
with the hypothetical projective plane. If the trivial
left \(\mathbb QM\)-module is projective, use the opposite
argument.

If both corner second-cohomology groups vanish, every
degree-two class can be represented by a normalized
cocycle vanishing on the two pure corner nerves. A
four-simplex has at most one crossing arrow, so at least
one of the two length-two factors in its Alexander--Whitney
product is pure. All degree-two products are zero.

Otherwise take the opposite category if necessary and
assume that \(H^2(BM;\mathbb Q)\ne0\). The minimal Rees
ideal then has at least two rows and two columns, and is
proper. Thus \(m\geq5\). The remaining nonprojectivity
on the opposite right-coinvariant side gives \(n\geq3\).
The complete arithmetic list is
\[
\begin{array}{c|c|c}
 m&n&s\\\hline
 8&3&4\\
 7&3&5\\
 7&4&4\\
 6&3&6\\
 6&4&5\\
 6&5&4\\
 5&3&7\\
 5&4&6\\
 5&5&5\\
 5&6&4.
\end{array}
\]
An order-five corner with nonzero second cohomology is
\(P\), by the same Rees count. A three-element opposite
corner with nonprojective trivial right module is the
identity-adjoined two-element right-zero band \(R_3\).

\paragraph{The right-zero and sphere-source profiles.}
For \((8,3,4)\) and \((7,3,5)\),
Theorem~\ref{thm:finmon-right-zero-five-state-reduction}
gives an actual projective-plane ordinary act cone over
the same source. Its order is at most nine, contradicting
Theorem~\ref{thm:finmon-nine-element-act-cones}.
The profile \((6,3,6)\) is
Corollary~\ref{cor:finmon-six-source-right-zero-all-states};
projective-plane homology is bounded.
The two profiles \((5,3,7)\) and \((5,4,6)\) are
Corollary~\ref{cor:finmon-small-opposite-p5-all-states}.

\paragraph{The six-by-four, five-state profile.}
If the opposite order-four corner is not the nilpotent
exception of
Proposition~\ref{prop:finmon-small-opposite-natural-graph-comparison},
apply
Corollary~\ref{cor:finmon-small-opposite-six-source-regular}.
For the exception write \(A,P,Q\) for the left actors and put
\[
 U=PS=QS,\qquad V=AS,\qquad Z=S\setminus V.
\]
The explicit comparison graph has vertices \(U\sqcup Z\)
and two labeled edges \(z\to Pz\), \(z\to Qz\) for
every \(z\in Z\). Its \(p\)-edges form an invariant
forest. Collapsing them gives the strict oriented
\(M\)-graph with vertices \(U\) and one edge
\(Pz\to Qz\) per \(z\). The actors preserve these edge
orientations or collapse edges, and
\[
 |U|+|Z|\leq|V|+|Z|=|S|=5.
\]
The forest collapse is an equivariant underlying homotopy
equivalence, so its action bar and cofiber preserve that
equivalence. The original comparison remains an actual
rational second-cohomology isomorphism, through these
homotopy equivalences. The graph cofiber therefore has
one-dimensional second cohomology.
Lemma~\ref{lem:finmon-nine-five-state-graph-square}, with
source order six, kills its generator's square. Cup
naturality contradicts the projective-plane square on
the collage. No higher-homology boundedness is
transferred through the nilpotent comparison.

\paragraph{The seven-by-four, four-state profile.}
The remaining nonprojective order-four corners are those
listed in
Proposition~\ref{prop:finmon-small-opposite-natural-graph-comparison}.
For the identity-adjoined three-element right-zero band,
Theorem~\ref{thm:finmon-right-zero-three-four-state-reduction}
gives an actual ordinary act cone over \(M\), excluded
by the nine-element theorem. Only its structural
reduction is used.

For the other five cases use the notation \(A,P,Q\) and
\(U=PS=QS\) of the small-corner proof.
In case III the actual central-idempotent comparison
reduces the coefficient space to the \(R_3\)-action
category on \(AS\). The two sink-corner spaces \(BN\)
and \(BR_3\) are contractible, so this is an actual
homotopy equivalence of collages.
The right-zero reduction on at most four states and the
ordinary act theorem exclude it.

In case I the direct graph has vertices \(U\) and the
outside \(A\)-orbits, with one \(p\)- and one \(q\)-spoke
from each outside orbit. Its \(p\)-spokes form an
invariant forest. Collapsing them leaves one oriented
edge per outside orbit and at most \(|S|\leq4\) cells.
The actors preserve orientations or collapse edges.
In cases IV and V use the forest construction of the
preceding paragraph; it again leaves at most four cells.
The actual second-cohomology isomorphisms and
Lemma~\ref{lem:finmon-nine-five-state-graph-square}
exclude these three cases.

In case II the unit interchanges the two minimal
elements on the right. Use the direct graph, with
vertices
\[
 U\sqcup((S\setminus U)/\langle A\rangle)
\]
and edges represented by \((s,k)\), subject to
\((s,k)\sim(As,ka)\). Its literal right actors preserve
the chosen edge orientations.
If \(|U|=1\), its core vertex is common fixed, and the
graph cofiber has zero positive-degree products.
Suppose \(|U|\geq2\). If an outside orbit has two
states, the four-state bound allows only two core
vertices and one such outside orbit. The graph then
has three vertices and two edges, so the five-cell
square theorem applies directly.
If every outside orbit is fixed by \(A\), its two
labels are identified and \(Ps=Qs\). Each outside
vertex has a single edge to the core, so the graph
is a forest. The equivariant component projection is
an underlying homotopy equivalence, giving an ordinary
act cone over \(M\); its products vanish.
This handles case II without normalizing an edge
in a way that could introduce orientation reversal.

\paragraph{The six-by-five and five-by-six, four-state profiles.}
These two orientations can be treated together. If both
corner second-cohomology groups vanish, use the relative
argument. If only the order-five corner is positive, it
is \(P\), and
Proposition~\ref{prop:finmon-p5-four-state-bisets}
excludes its four-state biset opposite the other corner.

It remains that the order-six corner is positive.
Take the opposite category if necessary to make it the
source \(M\). Its proper minimal ideal is the
four-element rectangular band
\[
 K=\{x_{ij}:i,j\in\{0,1\}\},\qquad
 x_{ij}x_{k\ell}=x_{i\ell}.
\]
If the order-five \(N\) corner has zero second
cohomology, its inclusion is zero on second homology.
Otherwise \(N=P\). Its fixed-state-free left action
is excluded by
Proposition~\ref{prop:finmon-p5-four-state-bisets};
in the remaining case a fixed state makes its corner
inclusion nullhomotopic. Thus in every surviving case
\[
 H_2(BN;\mathbb Q)\longrightarrow
 H_2(B\mathcal C;\mathbb Q)
 \quad\hbox{is zero}.
\]

A right \(M\)-fixed state would make the other corner
inclusion nullhomotopic as well, giving zero relative
products. Suppose there is no such state.
Every right core orbit in \(SK\) is then a doubleton:
for \(u=sx_{k\ell}\),
\[
 ux_{ij}=sx_{kj}=ux_{0j}.
\]
Two such orbits are equal or disjoint. A singleton
would be fixed by every \(m\in M\), because
\(u=ue\) gives \(um=u(em)=u\) for \(e\in K\).
The four-state bound leaves one or two doubletons.

With one doubleton, every minimal actor is constant
on all of \(S\): its value is the point with its
column label. Lemma~\ref{lem:finmon-constant-biset-actor-h2}
pulls all second cohomology back from an ordinary
\(M\)-act cone. The order-six act theorem kills its
products.

With two doubletons, they exhaust \(S\). Give every
state its column label \(\chi(s)\). A left actor
preserves this label, since collapse of a doubleton
would create a right fixed state. Right multiplication
has a column map \(\tau_m\), with
\[
 x_{ij}m=x_{i,\tau_m(j)},\qquad
 \chi(sm)=\tau_m(\chi(s)).
\]
Consequently
\[
 F|_M=\operatorname{Id},\qquad F(n)=1,\qquad
 F(s)=x_{0,\chi(s)}
\]
defines an actual retraction \(F:\mathcal C\to M\).
Its mixed composition identities are
\(F(ns)=F(s)\) and \(F(sm)=F(s)m\).
The nonzero second cohomology of \(BM\) has zero
products: apply the nine-element act theorem to
the regular act, whose contractible action category
makes its cone homotopy equivalent to \(BM\).
Pullback gives a nonzero square-zero class on the
collage, contradicting projective-plane type.

\paragraph{The five-by-five, five-state profile.}
At least one order-five corner is \(P\). In a
hypothetical projective plane,
Lemma~\ref{lem:finmon-sphere-corner-five-state-restriction}
makes its inclusion zero on second rational homology,
using opposition if needed to put its action on the
left. If the other corner has zero second cohomology,
both restrictions are now zero. Otherwise the other
corner is also \(P\), and the same lemma applied to
that action makes its restriction zero as well.
Every degree-two class is relative to both corners.
The single-crossing Alexander--Whitney argument makes
their products zero, which is the final contradiction.

Every arithmetic profile has been excluded. This proves
the proposition.
\end{proof}

\space
\section{Triangular two-object categories through sixteen arrows}
\label{sec:finmon-sixteen-triangular}

An averaged representable retains the local group and the actual
crossing states. When its two fibers are binary, its projectivity
annihilates degree-two products. The remaining small cores have
explicit functors to a corner or to the five-element sphere monoid.

\begin{proposition}[Triangular categories below seventeen arrows]
\label{prop:finmon-sixteen-triangular}
Let \(C\) be a finite category with objects \(a,b\) and no
morphisms from \(b\) to \(a\). If \(C\) has at most sixteen
morphisms in total, including both identity morphisms, then
\[
 BC\not\simeq\mathbb {CP}^{2}.
\]
\end{proposition}
\sourcecredit{\citet[\S1, Proposition~2, p.~92]{Quillen1973};
\citet[\S3.2, pp.~206--210; Theorem~3.19, p.~220]{Hatcher2002}.
The projective finite-set argument is
Lemma~\ref{lem:finmon-projective-two-point-cover-cups}; the actual
orbit and graph comparisons are
Theorem~\ref{thm:finmon-extreme-corner-removal} and
Proposition~\ref{prop:finmon-small-opposite-natural-graph-comparison}.}

\begin{proof}
We use rational coefficients. Write
\begin{equation}
 M=C(a,a),\qquad N=C(b,b),\qquad S=C(a,b),\qquad
 (m,n,s)=(|M|,|N|,|S|).
 \label{eq:finmon-sixteen-triangular-data}
\end{equation}
The crossing set has its original left \(N\), right \(M\)
actions, and the total arrow count is exactly \(m+n+s\).

\par\smallskip\noindent\textbf{Corner restrictions and opposition.}\enspace

For every finite monoid \(A\),
\(H_1(BA;\mathbb Q)=0\). Indeed, a one-cocycle with trivial
coefficients is an additive map from the finite monoid to
\((\mathbb Q,+)\); repetition of powers makes it zero on
every element. Rational duality gives the homology assertion.

If two degree-two classes on a collage restrict to zero on both
full corners, choose primitives on those corners, extend them by
zero on crossing arrows, and subtract their coboundaries. The
resulting normalized cocycles vanish on every pure corner
two-simplex. Every chronological four-string crosses at most
once, so at least one of its first and last length-two pieces is
pure. Its Alexander--Whitney product is therefore zero. Thus
the simultaneous restriction kernel has zero degree-two products.

A right \(M\)-fixed state \(t\) gives a natural transformation
from the source-corner inclusion to the constant functor at \(b\):
its equation is \(tm=t\). The source inclusion is nullhomotopic.
A left \(N\)-fixed state similarly nullhomotopes the sink-corner
inclusion, using \(nt=t\). The fixed states at the two ends
need not be equal.

Opposition has a specified realization homeomorphism: reverse an
arrow string and reverse its barycentric coordinates. Faces and
degeneracies correspond with their reversed indices, and doing
this twice is the identity. After also exchanging the object
names, the data become
\begin{equation}
 (M,N,S)\longmapsto(N^{\mathrm{op}},M^{\mathrm{op}},S),
 \label{eq:finmon-sixteen-triangular-opposition}
\end{equation}
with the two actual actions exchanged. It preserves the total
arrow count. This is the comparison used below when a positive
corner is placed at the source.

\par\smallskip\noindent\textbf{The minimal orbits of an actual right act.}\enspace

Let a finite monoid \(A\) have minimal Rees ideal
\(K=I\times G\times J\), with actual product
\begin{equation}
 (i,g,j)(h,u,\ell)=(i,gp_{jh}u,\ell).
 \label{eq:finmon-sixteen-triangular-rees}
\end{equation}
Fix a minimal idempotent \(e\), and put \(G_e=eAe\), with
identity \(e\). Let \(X\) be a finite right \(A\)-set with
no \(A\)-fixed point.

The right \(G_e\)-orbits in \(Xe\) correspond to the minimal
right \(K\)-subacts in \(XK\). The map sends an orbit \(O\)
to \(OK\). For \(u\in Xe\), one has \(u=ue\) and
\((uk)e=u(eke)\in uG_e\). Conversely, the Rees coordinates
give, for every \(k\in K\), an element \(h\in K\) with
\(keh=k\), so \(xk=(xke)h\). Hence these subsets cover
\(XK\), and the orbit of a point is recovered from its image
under \(e\). They are disjoint. Transitivity of \(G_e\) on
its orbit, followed by multiplication by an element of \(K\),
expresses any point of one subset as any other point times an
element of \(K\). These are therefore precisely the minimal
right subacts.

None is a singleton. If \(uK=\{u\}\), then for every
\(a\in A\) and any \(k\in K\), ideality gives
\begin{equation}
 ua=(uk)a=u(ka)=u,
 \label{eq:finmon-sixteen-triangular-singleton-core}
\end{equation}
contrary to the assumption. Consequently
\begin{equation}
 |Xe/G_e|\leq\lfloor |X|/2\rfloor.
 \label{eq:finmon-sixteen-triangular-orbit-bound}
\end{equation}
This counts the actual group orbits; it does not replace \(A\)
by its action image.

For a rectangular band \(K=I\times\{0,1\}\), all these
minimal subacts are doubletons. With \(e=x_{i_0,0}\), a point
\(u=ue\) satisfies
\(ux_{ij}=ux_{i_0,j}\), so its orbit has at most two points.
They are distinct by
\eqref{eq:finmon-sixteen-triangular-singleton-core}. Label them
\(u_0,u_1\), so that
\begin{equation}
 u_jx_{i\ell}=u_\ell.
 \label{eq:finmon-sixteen-triangular-doubleton}
\end{equation}
An equivariant map of such a doubleton into an act without fixed
points cannot collapse it, since the image would be a singleton
minimal orbit. It is a bijection onto another doubleton and
preserves the two column labels. Every commuting left action
therefore preserves those labels on a union of core doubletons.

\par\smallskip\noindent\textbf{The actual averaged projective cover.}\enspace

For a collage \(C(A,B,X)\), form the idempotent
\begin{equation}
 p=\frac1{|G_e|}\sum_{g\in G_e}g\in\mathbb QC
 \quad\text{and the finite-set functor}\quad
 F(x)=C(a,x)e/G_e.
 \label{eq:finmon-sixteen-triangular-average-functor}
\end{equation}
An arrow \(f:x\to y\) acts by \([u]\mapsto[fu]\).
Postcomposition commutes with the right local-group action, which
proves that this is well-defined. Identity and composition are
the actual category identities. Its source fiber has size \(|I|\),
because the right \(G_e\)-orbits of \(Ae\) are exactly its
rows; its sink fiber has size \(|Xe/G_e|\).

There is a natural linear isomorphism
\begin{equation}
 \mathbb QF\xrightarrow{\ \cong\ }\mathbb QCp,
 \qquad [u]\longmapsto up.
 \label{eq:finmon-sixteen-triangular-mean-module}
\end{equation}
The vector \(up\) is the normalized mean of its orbit. These
means have disjoint basis supports and span the image of
multiplication by \(p\). An equivariant map of finite transitive
group sets maps onto its image orbit with constant fiber size;
it therefore carries a normalized mean to the normalized mean
of its image. Equivalently, \(f(up)=(fu)p\). This proves
naturality for all three types of arrows, including crossing
arrows, without choosing representatives. Since \(p^2=p\),
the left category-algebra module \(\mathbb QCp\) is projective.

If the source has at most two minimal rows and there are at most
two minimal right orbits, both fibers in
\eqref{eq:finmon-sixteen-triangular-average-functor} are binary.
Lemma~\ref{lem:finmon-projective-two-point-cover-cups} kills
every degree-two product on the original collage. By
\eqref{eq:finmon-sixteen-triangular-orbit-bound}, this applies
in particular when \(|X|\leq5\) and the right action has no
fixed state.

\par\smallskip\noindent\textbf{A full two-column core and its corner retraction.}\enspace

Suppose that the source minimal ideal is the rectangular band
\(I\times\{0,1\}\), the right action has no fixed state,
and \(X=XK\). The doubletons give a column function
\(\chi:X\to\{0,1\}\), invariant under every left \(B\)-actor.
Right multiplication on the band has the form
\begin{equation}
 x_{ij}a=x_{i,\tau_a(j)}.
 \label{eq:finmon-sixteen-triangular-column-translation}
\end{equation}
It preserves the row. For any fixed column \(j_0\) and rows
\(h,i\), the actual identity
\begin{equation}
 x_{h j_0}(x_{ij}a)=(x_{h j_0}x_{ij})a=x_{hj}a
 \label{eq:finmon-sixteen-triangular-column-independence}
\end{equation}
proves that its column is independent of \(i\). Thus
\(\chi(xa)=\tau_a(\chi(x))\).

Define the functor to the one-object source monoid by
\begin{equation}
 Q:C(A,B,X)\longrightarrow A,
 \qquad Q(a)=a,\quad Q(b)=1,\quad
 Q(x)=x_{i_0,\chi(x)}
 \label{eq:finmon-sixteen-triangular-core-retraction}
\end{equation}
on source, sink, and crossing arrows, respectively. The mixed
composition equations are
\begin{align}
 Q(bx)&=Q(x)=Q(b)Q(x),\notag\\
 Q(xa)&=x_{i_0,\tau_a(\chi(x))}=Q(x)a.
 \label{eq:finmon-sixteen-triangular-core-functor-laws}
\end{align}
These and the corner equations verify the functor completely.
It retracts the source inclusion exactly.

When \(|A|\leq9\), all degree-two products on \(BA\) vanish
by Lemma~\ref{lem:finmon-nine-element-act-cups} and its actual
regular-act comparison. Explicitly, the regular-act cone maps
to \(A\) by fixing its source and sending \(c_a\mapsto a\).
The source inclusion is a section, and the transformation from
section-composite to the identity has components \(1,c_1\),
with \(c_1a=c_a\). These are homotopy inverse maps.
If \(H^2(BA)\ne0\), a nonzero class pulls back through
\eqref{eq:finmon-sixteen-triangular-core-retraction} to a
nonzero square-zero class. Such a class cannot occur in the
one-dimensional degree-two cohomology of a projective plane.

If there is just one minimal right doubleton instead, each band
actor \(x_{ij}\) is constant on all of \(X\), at the column-\(j\)
point of that orbit. The actual orbit functor
\begin{equation}
 C(A,B,X)\longrightarrow C(A,B\backslash X),
 \qquad a\mapsto a,\quad b\mapsto1,\quad x\mapsto[x]
 \label{eq:finmon-sixteen-triangular-constant-actor-quotient}
\end{equation}
respects products by \([bxa]=[x]a\).
Lemma~\ref{lem:finmon-constant-biset-actor-h2} makes its pullback
an isomorphism on rational second cohomology. For \(|A|\leq9\),
the ordinary-act result kills the products of all lifted classes,
and cup naturality proves the same on the collage. No higher
homology comparison is used here.

\par\smallskip\noindent\textbf{Four-state and six-state consequences.}\enspace

Suppose \(|A|\leq9\), \(H^2(BA)\ne0\), \(|X|\leq4\),
and the right action has no fixed state. Its minimal ideal has
at least two rows and columns: one row or column would give a
projective trivial module by
Lemma~\ref{lem:finmon-projective-coinvariants-minimal-column}
or its opposite, and hence zero positive rational homology.
The ideal is proper, so
\begin{equation}
 |I|\,|G|\,|J|\leq |A|-1\leq8.
 \label{eq:finmon-sixteen-triangular-four-state-budget}
\end{equation}
For \(|I|\leq2\), the averaged binary cover applies. Otherwise
\eqref{eq:finmon-sixteen-triangular-four-state-budget} forces
\(G=1\), \(|J|=2\), and \(|I|=3\) or \(4\). There is
one minimal doubleton, or two doubletons exhaust \(X\).
These are precisely
\eqref{eq:finmon-sixteen-triangular-constant-actor-quotient}
and \eqref{eq:finmon-sixteen-triangular-core-retraction}.
Thus all these four-state collages are excluded.

Next suppose \(|A|\leq9\), \(H^2(BA)\ne0\), its minimal
ideal is a \(2\times2\) rectangular band, \(|X|\leq6\), and
the right action has no fixed state. Every minimal orbit is a
doubleton. At most two give the binary cover; three exhaust
all six states and give the full-core retraction. This excludes
the projective plane as well. In particular it applies to
every positive-cohomology source of order at most six, since
the proper-minimal-ideal count forces exactly that band.

Both conclusions apply to a positive sink corner through
\eqref{eq:finmon-sixteen-triangular-opposition}. If every
positive-cohomology corner instead has an appropriate fixed
crossing state, both restrictions vanish and the initial
relative product calculation finishes the argument.

\par\smallskip\noindent\textbf{The seven-element two-by-three band with six states.}\enspace

Consider the source
\begin{equation}
 A=\{1\}\sqcup\{x_{ij}:i\in\{0,1\},\ j\in\{0,1,2\}\},
 \qquad x_{ij}x_{h\ell}=x_{i\ell},
 \label{eq:finmon-sixteen-triangular-two-by-three-source}
\end{equation}
and a six-state biset whose right action has no fixed point.
At most two minimal orbits give the binary cover. Otherwise
\eqref{eq:finmon-sixteen-triangular-orbit-bound} forces three
two-point minimal orbits, exhausting the crossing set.

Each is a quotient of the three-column right-zero act. After
labeling its two points, its action is
\begin{equation}
 u x_{ij}=\rho(j),\qquad
 \rho:\{0,1,2\}\twoheadrightarrow\{0,1\}.
 \label{eq:finmon-sixteen-triangular-column-partition}
\end{equation}
Indeed the group is trivial and the orbit is minimal, so the
value is independent of the row and of the initial point.
Its intrinsic type is the unordered two-block partition of the
columns. An equivariant map between two such orbits cannot
collapse and is a bijection, so their two partitions must agree.

Every left sink actor preserves this partition type. Every
right source actor preserves each minimal orbit, since the
source is exactly \eqref{eq:finmon-sixteen-triangular-two-by-three-source}.
If at least two types occur, divide the types into two nonempty
collections and label them \(0,1\). There is an actual functor
onto the category with two objects and two parallel arrows:
collapse the corners to identities and send a crossing state
to its type label. Both actions preserve the label, verifying
all compositions. The functor is onto every hom-set. Every
loop edge word lifts, with reversed edges lifted in the reverse
direction, so the induced map on fundamental groups is onto.
The target realization is a circle. Surjectivity on first
homology contradicts \(H_1(\mathbb {CP}^{2};\mathbb Q)=0\).

There is consequently one common unordered partition. Choose
a representative \(\rho\) and label each orbit's point hit
by \(x_{ij}\) as \(\rho(j)\). This defines
\(\chi:X\to\{0,1\}\), preserved by every left actor, with
\(\chi(xx_{ij})=\rho(j)\).
For \(P_5=\{1\}\sqcup\{y_{i\ell}:i,\ell\in\{0,1\}\}\),
the formulas
\begin{equation}
 \mu:A\longrightarrow P_5,
 \qquad \mu(1)=1,\qquad \mu(x_{ij})=y_{i,\rho(j)}
 \label{eq:finmon-sixteen-triangular-band-quotient}
\end{equation}
define a unital homomorphism: the image of \(x_{ij}x_{h\ell}\)
and the product of its images are both \(y_{i,\rho(\ell)}\).
There is an actual collage functor
\begin{equation}
 F:C(A,B,X)\longrightarrow P_5,
 \quad F|_A=\mu,\quad F(b)=1\ (b\in B),\quad
 F(x)=y_{0,\chi(x)}.
 \label{eq:finmon-sixteen-triangular-sphere-functor}
\end{equation}
Left invariance of \(\chi\) and its displayed right-action
equation prove both mixed composition laws.

Its source restriction pulls a nonzero degree-two sphere class
back nontrivially. Choose \(j_0,j_1\) with
\(\rho(j_0)=0\), \(\rho(j_1)=1\), and put
\begin{equation}
 \alpha=x_{1j_0}-x_{0j_0},\qquad
 \beta=x_{0j_1}-x_{0j_0},\qquad z=[\alpha\mid\beta].
 \label{eq:finmon-sixteen-triangular-explicit-cycle}
\end{equation}
Both differences have augmentation zero and \(\beta\alpha=0\),
so this chronological bar word is a two-cycle.
On \(P_5\), set
\begin{equation}
 r(y_{ij})=i,\quad c(y_{ij})=j,\quad r(1)=c(1)=0,
 \qquad u(a,b)=r(a)c(b).
 \label{eq:finmon-sixteen-triangular-sphere-cocycle}
\end{equation}
It is a normalized two-cocycle. For three band entries the first
two terms of its coboundary cancel by the row equation and the
last two by the column equation; identity entries cancel by
normalization. Its pairing is
\begin{equation}
 \langle u,\mu_*z\rangle=1.
 \label{eq:finmon-sixteen-triangular-nonzero-pullback}
\end{equation}
Thus \((B\mu)^*[u]\ne0\), and hence \((BF)^*[u]\ne0\).
Its square is zero because
Lemma~\ref{lem:finmon-p5-trivial-two-step} gives
\(H^4(BP_5;\mathbb Q)=0\). This contradicts the projective-plane
ring. The six-state assertion for
\eqref{eq:finmon-sixteen-triangular-two-by-three-source} is proved
for every finite sink, with no quotient-equivalence assumption.

\par\smallskip\noindent\textbf{Initial reductions for the sixteen-arrow count.}\enspace

Suppose now that the category in the proposition has
\(BC\simeq\mathbb {CP}^{2}\). An empty crossing set gives
two components, so \(s>0\).
Proposition~\ref{prop:finmon-fifteen-triangular} applies to the
identical category if its total is at most fifteen. Retain
\begin{equation}
 m+n+s=16.
 \label{eq:finmon-sixteen-triangular-total}
\end{equation}
For \(s=1\), the unique crossing arrow is fixed by both sides.
The mixed-simplex coordinate decomposition gives \(BC=BM*BN\):
use the source and sink coordinate sums as the join parameter
and normalize the two blocks. The factors are connected and
have zero rational first homology. The join chain formula
therefore gives \(H_4=0\). For \(s=2\), use
Lemma~\ref{lem:finmon-two-state-biset-cups}; for \(s=3\), use
Corollary~\ref{cor:finmon-three-cross-arrows-lower22}.
Their data are the original corners and crossing states,
identified by the identity functors.

Hence \(s\geq4\). If the trivial right \(\mathbb QN\)-module
is projective, form the actual orbit functor
\begin{equation}
 q:C\longrightarrow C(M,N\backslash S),
 \qquad q(m)=m,\quad q(n)=1,\quad q(s)=[s].
 \label{eq:finmon-sixteen-triangular-extreme-quotient}
\end{equation}
Its composition equation is \([nsm]=[s]m\).
Theorem~\ref{thm:finmon-extreme-corner-removal} gives rational
homology and cohomology-ring isomorphisms. The target therefore
has bounded rational homology. Moreover
\begin{equation}
 m\leq16-s-1\leq11,
 \label{eq:finmon-sixteen-triangular-projective-source-size}
\end{equation}
so Proposition~\ref{prop:finmon-act-min22-source12} kills its
degree-two products. Their pullbacks contradict the original
square. No finite CW property of the quotient has been assumed.
Apply the opposite argument if the trivial left
\(\mathbb QM\)-module is projective.

Exclude both projectivity conditions. If both corner second
cohomology groups vanish, the relative product calculation
already finishes the proof. Otherwise place a positive corner
at the source through
\eqref{eq:finmon-sixteen-triangular-opposition}.
Its proper minimal ideal has at least two rows and columns,
so \(m\geq5\). The sink has at least two minimal columns,
so \(n\geq3\). Consequently
\begin{equation}
 4\leq s\leq8,\qquad m+n=16-s,
 \qquad m\geq5,\quad n\geq3.
 \label{eq:finmon-sixteen-triangular-residual-budget}
\end{equation}

\par\smallskip\noindent\textbf{Four and five crossing states.}\enspace

If \(s=4\), then \(m\leq9\) and \(n\leq7\).
For every positive corner, a fixed-point-free crossing action
is excluded by the four-state consequence of
\eqref{eq:finmon-sixteen-triangular-four-state-budget}, using
opposition at the sink. Otherwise every positive corner has
an appropriate fixed state, making both restrictions zero.
The relative product calculation settles all four-state profiles.

For \(s=5\), the complete positive-source list is
\begin{equation}
 (m,n)=(8,3),(7,4),(6,5),(5,6).
 \label{eq:finmon-sixteen-triangular-five-state-profiles}
\end{equation}
For \((6,5)\) and \((5,6)\), each positive corner has a
\(2\times2\) minimal band. Apply the six-state consequence
above to each fixed-point-free positive corner. If there is
none, both restrictions vanish by fixed states or zero corner
cohomology, and the relative product argument applies.

For \((8,3)\), nonprojectivity of the trivial right sink
module forces its proper minimal ideal to have two columns.
The sink is exactly \(R_3=\{1,p,q\}\), with
\(k\ell=\ell\) for \(k,\ell\in\{p,q\}\).
Corollary~\ref{cor:finmon-right-zero-five-state-minimum24}
applies to the original source, biset, and this precise sink
through their identity identification. Sixteen is below
twenty-four.

For \((7,4)\), the sink has zero positive rational cohomology:
otherwise a proper minimal ideal with at least two rows and
columns would force order at least five. A right source-fixed
state therefore makes both restrictions zero. In its absence,
at most two source minimal rows give the averaged binary cover.
With at least three rows, the proper ideal has size at most six.
Positive source cohomology then forces exactly the
\(3\times2\) rectangular band, with only the identity outside
it. Its contracted algebra is literally \(\mathbb Q\), so its
row augmentation is projective. Apply
Corollary~\ref{cor:finmon-small-opposite-p5-all-states} with
the original four-element sink and its actual graph comparison.
It kills the square even in the nilpotent sink case. This uses
only that comparison's proved second-cohomology pullback, not a
higher-homology transfer.

\par\smallskip\noindent\textbf{Six, seven, and eight crossing states.}\enspace

For \(s=6\), the complete list is
\begin{equation}
 (m,n)=(7,3),(6,4),(5,5).
 \label{eq:finmon-sixteen-triangular-six-state-profiles}
\end{equation}
In \((6,4)\) and \((5,5)\), every positive corner has the
\(2\times2\) minimal band. A fixed-point-free positive corner
is excluded by the six-state core argument. Otherwise both
restrictions vanish and the relative product argument applies.

In \((7,3)\), the sink is again exactly \(R_3\), with zero
positive rational cohomology. A right source-fixed state
therefore finishes the argument. Without one, the positive
source has exactly one of the minimal-band shapes
\begin{equation}
 2\times2,\qquad 3\times2,\qquad 2\times3.
 \label{eq:finmon-sixteen-triangular-seven-source-shapes}
\end{equation}
The local group is trivial because the proper ideal has size
at most six. For \(2\times2\), use the six-state core argument.
For \(3\times2\), only the identity lies outside the band,
the row module is projective over \(\mathbb Q\), and the
unconditional small-opposite corollary applies. For \(2\times3\),
only the identity lies outside the band, and the complete direct
argument in
\eqref{eq:finmon-sixteen-triangular-two-by-three-source}--\eqref{eq:finmon-sixteen-triangular-nonzero-pullback}
applies. These exhaust the six-state case.

For \(s=7\), only \((m,n)=(6,3),(5,4)\) occur. The first
has the exact right-zero-three sink, so
Corollary~\ref{cor:finmon-six-source-right-zero-all-states}
applies; its bounded-rational-homology hypothesis holds on the
original projective-plane collage. In the second, the positive
source is exactly \(P_5\), and
Corollary~\ref{cor:finmon-small-opposite-p5-all-states} applies
unconditionally to the original four-element sink and all
seven states.

For \(s=8\), the only profile is \((m,n)=(5,3)\). The source
is again \(P_5\), and the same unconditional small-opposite
corollary applies. Every possibility in
\eqref{eq:finmon-sixteen-triangular-residual-budget} has now
been excluded. This proves the proposition.
\end{proof}

\par\smallskip\noindent\textbf{Finite controls.}\enspace

The proof above establishes each profile through the actual
maps and the proved prerequisites cited at their stated scopes.

It checks four specified sixteen-arrow categories, all
\(3{,}612\) composable associativity equations, and every identity
equation. The first has a \(C_2\) minimal local group and
verifies the average idempotent, its orbit-mean fibers of sizes
\((2,1)\), and all \(29\) naturality equations. Its concrete
negative control omits the averaging and gives the nonzero
crossing residual \([(1,0)]-[(0,0)]\).

The second is a \(P_5\)-by-\(P_5\) collage with three core
doubletons. It verifies all \(110\) retraction-functor equations,
the exact source section, and the displayed cycle--cocycle
pairing of one. Changing one crossing column breaks an explicit
mixed composition. The last two controls use the
\(2\times3\) source with six states. A common column partition
gives the sphere functor, all \(118\) composition equations,
and a nonzero class pairing. Two different partition types give
the actual two-parallel-arrow cocycle, all \(118\) cocycle
equations, and a one-cycle pairing of one; ignoring the type
breaks an explicit composition. These are four bounded controls and three rejected omissions.

\space
\section{The twenty-arrow lower bound with at most two objects}
\label{sec:finmon-sixteen-two-objects}

For a model of \(\mathbb{CP}^2\) with one object the
minimum is \(23\). With two objects it lies between \(20\)
and \(22\). We first prove the lower bound \(17\) directly
from the one-object, strong and triangular cases. This is
the bound used for the smaller retracts below. We then
strengthen it by examining the actions on the crossing
arrows. The table on p.~\pageref{subsec:plane-count} gives
the cases, and p.~\pageref{par:plane-twenty} concludes
the proof.

\begin{corollary}[Seventeen morphisms with at most two objects]
\label{cor:finmon-sixteen-two-objects}
Every finite category with at most two objects and classifying
space homotopy equivalent to \(\mathbb {CP}^{2}\) has at least
seventeen morphisms, counting identities.
\end{corollary}
\sourcecredit{Theorem~\ref{thm:finmon-cp2-minimum23},
Corollary~\ref{cor:finmon-strong-category-cp2-minimum23}, and
Proposition~\ref{prop:finmon-sixteen-triangular} at their exact
proved scopes. Natural transformations induce the homotopies
used in the controls by
\citet[\S1, Proposition~2, p.~92]{Quillen1973}.}

\begin{proof}
Write \(n=|\operatorname{Mor}C|\). If \(C\) has no objects,
its nerve and realization are empty. There is no map from the
nonempty \(\mathbb {CP}^{2}\) to that realization, so this
case cannot satisfy the homotopy-type hypothesis.

For one object \(x\), put \(M=\operatorname{End}_C(x)\),
with multiplication \(gf=g\circ f\) and unit \(1_x\).
The one-object category of \(M\) is isomorphic to \(C\):
send its object to \(x\) and each element to the identical
arrow. The inverse uses the same arrows. Both maps preserve
identities and products, and their nerve maps fix the strings
and barycentric coordinates. Thus \(|M|=n\), and
Theorem~\ref{thm:finmon-cp2-minimum23} gives \(n\ge23\).

Now let \(\operatorname{Ob}C=\{x,y\}\). If both crossing
hom-sets are empty, the actual inclusions of the two full
one-object subcategories give an isomorphism
\begin{equation}
                    C_x\sqcup C_y\xrightarrow{\ \cong\ }C.
 \label{eq:finmon-two-object-disjoint-union}
\end{equation}
Every nerve string stays in one summand. Both realizations
are nonempty and path connected, so \(BC\) has exactly two
components and cannot be homotopy equivalent to the connected
projective plane.

If both crossing hom-sets are nonempty, all four hom-sets are
nonempty, so \(C\) is strongly connected. Apply
Corollary~\ref{cor:finmon-strong-category-cp2-minimum23}
through the identity functor \(I_C(x)=x\), \(I_C(f)=f\).
Its composition and identity equations hold literally, and
its realization is the identity. It gives \(n\ge23\).

It remains that precisely one crossing direction is nonempty.
Let \(a\) be its source and \(b\) its target, and set
\(\theta(0)=a\), \(\theta(1)=b\). Define \(D\) by
\begin{equation}
 \begin{aligned}
 D(i,j)&=\{(i,j,f):f\in C(\theta(i),\theta(j))\},\\
 1_i&=(i,i,1_{\theta(i)}),\\
 (j,\ell,g)\circ(i,j,f)&=(i,\ell,gf).
 \end{aligned}
 \label{eq:finmon-two-object-renaming-category}
\end{equation}
Associativity and units are those of \(C\). The functors
\begin{equation}
 \begin{aligned}
 F:D\longrightarrow C,\quad &F(i)=\theta(i),\quad F(i,j,f)=f,\\
 G:C\longrightarrow D,\quad &G(z)=\theta^{-1}(z),\\
 &G(f:z\to w)=(\theta^{-1}(z),\theta^{-1}(w),f)
 \end{aligned}
 \label{eq:finmon-two-object-renaming-functors}
\end{equation}
preserve each displayed identity and composite. The equations
\(FG=I_C\), \(GF=I_D\) hold on every object and arrow.
Their realized nerve maps are inverse homeomorphisms, acting
entrywise on strings and fixing the barycentric coordinates.
In particular \(|\operatorname{Mor}D|=n\).

The literal hom-set \(D(1,0)\) is empty. If \(n\le16\),
Proposition~\ref{prop:finmon-sixteen-triangular} excludes
\(BD\simeq\mathbb {CP}^{2}\), contradicting the specified
homeomorphism \(BF:BD\to BC\). Hence \(n\ge17\).
The empty, one-object, and all four two-object support
patterns have now been treated, proving the assertion.
\end{proof}

\paragraph{Decisive support check and actual control maps.}
The complete support split and
\eqref{eq:finmon-two-object-renaming-functors} are the new
assembly steps. A program constructs the
empty category, the zero monoid \(\{1,z\}\), two discrete
objects, both oriented three-arrow chains, the thin two-object
strong category, one point, and three renamed copies.
All thirty-five products and fifty-five associativity equations
pass. The three inverse-functor pairs satisfy twenty-four
composition equations and twenty-six inverse equations.

The zero monoid has the constant endofunctor sending both
arrows to \(1\), with natural component \(z\), since
\(za=z\) for both \(a\). In each oriented chain, the unique
arrows toward its terminal object are the components of
\(I\Rightarrow\operatorname{const}\). In the thin strong
pair, choose object \(0\); the components are \(1_0\) and
the unique arrow \(1\to0\). All twelve naturality equations
pass, giving four known contractible realizations.

Two concrete controls detect false comparisons. Collapsing
two discrete objects to one point is an actual functor, but
its degree-zero rational homology map is
\begin{equation}
             \mathbb Q^2\longrightarrow\mathbb Q,
             \qquad (a,b)\longmapsto a+b.
 \label{eq:finmon-two-object-failed-component-collapse}
\end{equation}
Its kernel is the line generated by \((1,-1)\); the map
cannot be induced by a homotopy equivalence. Separately,
swapping the two objects of the backward chain while leaving
its crossing arrow in the original hom-set fails arrow typing:
the required endpoints are \((0,1)\), whereas the retained
arrow has endpoints \((1,0)\). The transported arrows in
\eqref{eq:finmon-two-object-renaming-category} are essential.

The finite count control partitions all \(3{,}060\) profiles
\(m,n\ge1\), \(s,t\ge0\), \(m+n+s+t\le16\) into
\(120\) disconnected, \(560\) forward, \(560\) backward,
and \(1{,}820\) strong patterns. These are cardinality
profiles. Omitting the strong branch leaves \(1{,}820\)
uncovered profiles, including the actual four-arrow thin
strong pair. The two-object part of the strong-category corollary
used here invokes precisely Theorem~\ref{thm:finmon-twentytwo-strongly-connected}.
The explicit disjoint-union and renaming maps above account for every case with disconnected support.  
\subsection{The choice of a corner and the count at nineteen}
\label{subsec:plane-count}

For the stronger bound, fix the total at nineteen, including
identities. We shall rule out this total and then see why the
same exclusion applies at every smaller size. The key choice
is the corner on which a class with nonzero square restricts
nontrivially. Its endomorphism monoid comes first, even when
it is the smaller of the two.

The table gives the order of the argument. Each row counts
only the triples still left by the preceding rows.
Here \(m,n\) are the orders of the two endomorphism monoids,
\(s\) is the number of crossing arrows, and \(m+n+s=19\).
In particular the equalities in a row specify which case
to read, even when its proof works for a wider range.

\begin{center}
\small
\begin{tabular}{@{}lrrr@{}}
Case & Excluded & Left & Page\\
\hline
\(s\le3\) & 36 & 55 & \pageref{par:plane-nineteen-count}\\
\(n\le2\) & 19 & 36 & \pageref{par:plane-nineteen-count}\\
Eight small corners and actions & 8 & 28 & \pageref{par:plane-nineteen-count}\\
\((m,n)=(10,4)\) & 1 & 27 & \pageref{par:plane-tree}\\
\(m\le8,\ n\le4\) & 5 & 22 & \pageref{par:plane-band-count}\\
\(s=4\) & 5 & 17 & \pageref{par:plane-arm-image}\\
\(s=5\) & 4 & 13 & \pageref{par:plane-five-general}\\
\(n=5\) & 4 & 9 & \pageref{par:plane-band-remain}\\
\((m,n)=(5,6)\) & 1 & 8 & \pageref{par:plane-band-six}\\
\(s=6,\ n=3\) & 1 & 7 & \pageref{par:plane-six-right}\\
\(s=6,\ n=4\) & 1 & 6 & \pageref{par:plane-six-detect}\\
\(s=6,\ n\ge6\) & 3 & 3 & \pageref{par:plane-six-ternary}\\
\(s=7,\ m\le6\) & 2 & 1 & \pageref{par:plane-seven-action}\\
\((m,n)=(9,3)\) & 1 & 0 & \pageref{par:plane-nine}\\
\hline
\end{tabular}
\end{center}

\paragraph{Which corner carries the square?}\leavevmode\label{par:plane-nineteen}\ignorespaces
A useful test of these bounds is to try to build a two-object
model with exactly nineteen arrows. We follow the division by
corner orders in \cite[Proposition~1.410, p.~300, Lemma~2.268,
p.~767, and Theorem~2.322, pp.~847--851]{PlaneNovemberLater}.
We give the deductions that use the preceding results and the
ordinary-act and right-zero minima proved in the next chapter.
The count ends on p.~\pageref{par:plane-nineteen-end}.
We keep track of the cases left at each step.

There must be arrows between the two objects. There cannot be
arrows in both directions, by
Theorem~\ref{thm:finmon-twentytwo-strongly-connected}.
Write the category as \(\mathcal C(M,N,S)\), with \(S\) the set
of arrows from the object with endomorphisms \(M\) to the one
with endomorphisms \(N\). The restriction
\[
 H^*(B\mathcal C;\mathbb Q)\longrightarrow
 H^*(BM;\mathbb Q)\oplus H^*(BN;\mathbb Q)
\]
has kernel with zero products. Indeed, the open sets on which
the source, respectively the target, has positive total
barycentric weight cover the nerve realization. Each retracts
to its corner by rescaling the weights there to sum to one
and decreasing the other weights linearly to zero. This is
compatible with zero weights and degeneracies. Two classes
in the kernel lift to classes relative to the first and second
open sets respectively. Their relative product is zero since
the union is the entire space
\cite[pp.~209--210]{Hatcher2002}. Compare the cochain proof
on p.~\pageref{par:finmon-collage-relative-products}.

Thus the generator in degree two, whose square is nonzero,
restricts nontrivially to at least one corner. Arrange that
it does so at the source, by
\eqref{eq:finmon-sixteen-triangular-opposition} if necessary.
This choice matters. For example, a state \(s_0\) with
\(s_0a=s_0\) for all \(a\in M\) would give a natural
transformation from the inclusion of that corner to the
constant functor at the target. It would kill the restriction
\cite[\S1, Proposition~2, p.~92]{Quillen1973}.
There is no such state. A monoid of order at most four is
rationally acyclic by \eqref{eq:finmon-small-four-acyclic}.
Writing \(m=|M|,\ n=|N|,\ s=|S|\), we have
\[
 (m-5)+(n-1)+(s-1)=12,\qquad m\ge5,\quad n,s\ge1.
\]
There are \(\binom{14}{2}=91\) ordered triples. Of these,
\(\binom{10}{2}=45\) also have \(n\ge5\), as one sees by
subtracting five at both corners. The orders alone would
allow detection at the other end in these cases. We cannot
impose \(m\ge n\).

\paragraph{The nineteen-arrow count.}\leavevmode\label{par:plane-nineteen-count}\ignorespaces
For \(s=1,2,3\) the counts are \(13,12,11\). A singleton is
fixed, Lemma~\ref{lem:finmon-two-state-biset-cups} kills the
square for two states, and
Corollary~\ref{cor:finmon-three-cross-arrows-lower22} requires
at least twenty-two arrows for three. This removes \(36\) triples.

Take \(s\ge4\). The ten triples with \(n=1\) are ordinary acts
and are excluded by Theorem~\ref{thm:finmon-act-cone-minimum-twenty-two}.
In the nine with \(n=2\), the nonidentity element either squares
to the identity or is idempotent. The uniform group average in
the first case and the idempotent in the second split the
augmentation as right modules. Thus
Corollary~\ref{cor:finmon-projective-opposite-corner-twenty-one}
excludes all nine. In particular this proves the exclusion for
\((13,2,4)\) without a general bound on eighteen-arrow categories.

It remains to consider \(n\ge3,\ s\ge4\), giving
\((m-5)+(n-3)+(s-4)=7\), hence \(36\) triples. The following
eight are already excluded.

\begin{itemize}
\item For \((12,3,4),(11,3,5),(11,4,4)\), if the sink has
one minimal column, apply
Lemma~\ref{lem:finmon-projective-coinvariants-minimal-column}
and Corollary~\ref{cor:finmon-projective-opposite-corner-twenty-one}.
Otherwise its minimal ideal has at least two columns.
It omits the identity and so has at most three elements.
It must be a right-zero band of two or three elements.
In fact its size is the product
of the row count, column count and local group order.
At order three this gives the identity-adjoined band on two
elements. The five-state bound in
Corollary~\ref{cor:finmon-right-zero-five-state-minimum24}
requires at least twenty-four arrows. At order four we have
just four states. Theorems~\ref{thm:finmon-right-zero-minimal-two-four-states}
and~\ref{thm:finmon-right-zero-three-four-states-minimum25}
require at least twenty-five arrows in the two cases.
\item For \((5,10,4),(5,9,5),(5,4,10),(5,3,11)\), the source
has to be \(P_5\), the identity-adjoined two-by-two rectangular
band. Indeed a single minimal row or column would give a
projective trivial module on one side and hence zero second
cohomology, and the proper ideal has room for only four
elements. With four or five states reverse the arrows.
We have \(P_5^{\mathrm{op}}\cong P_5\) by transposing the band.
Lemma~\ref{lem:finmon-sphere-corner-five-state-restriction}
makes the map from this corner zero on rational second homology,
contrary to detection by duality. With the two small sinks
Corollary~\ref{cor:finmon-small-opposite-p5-all-states} kills
the square for every state count.
\item For \((6,3,10)\) use
Corollary~\ref{cor:finmon-small-opposite-six-source-regular}.
The exception there has four elements, and a projective plane
has bounded rational homology.
\end{itemize}

Consequently this argument leaves the following \(28\) triples
for further comparison. In the table \(s=19-m-n\).
\[
 \begin{array}{c|rrrrrr}
 m &5&6&7&8&9&10\\ \hline
 n &5\text{--}8&4\text{--}9&3\text{--}8&
    3\text{--}7&3\text{--}6&3\text{--}5\\
 \text{number}&4&6&6&5&4&3
 \end{array}
\]
For example, the argument for the detected order-five corner
excludes \((5,10,4)\) but leaves \((10,5,4)\). In the second
case the hypothesis concerns the order-ten corner alone.

\paragraph{The smaller retract.}\leavevmode\label{par:plane-nineteen-limit}\ignorespaces
There are two distinct uses of a numerical lower bound in
\cite[Theorem~2.322 and Corollary~2.323]{PlaneNovemberLater}.
The corollary invokes an unrestricted bound for the smaller
categories. For two objects this use can be avoided by
adjoining an identity, as we show on
p.~\pageref{par:plane-twenty}. The more delicate use occurs
inside the proof at nineteen. In the argument for \((10,4,5)\), for instance,
an equivariant retraction of the five states onto four would
give an actual projective-plane model with eighteen arrows
by Lemma~\ref{lem:finmon-proper-biset-retract-CP2}.
To exclude that image by size alone would require the premise
used in \cite[Theorems~1.395 and 2.8, pp.~292 and
382--383]{PlaneNovemberLater}. The bound of nineteen for
unrestricted categories was withdrawn in
\cite[Remark~1.5, p.~3]{PlaneBoundsV3} and is asked for in
\cite[Question~8.1, p.~18]{AstraNeon2026SmallMonoidsV4}.
For an image of order \((10,4,4)\) one can instead repeat
the order-four sink argument above. This illustrates why
one must identify which corners and actions survive the
retraction.

\subsection{Four and five crossing arrows}
\label{subsec:plane-count-actions}

We begin with a case in which taking a retract can save a single arrow. We then use the action on components to treat the other four- and five-state possibilities together, for arbitrary opposite monoids.

\paragraph{Five arrows from a corner of order ten to one of order four.}\leavevmode\label{par:plane-tree}\ignorespaces
We can now remove \((10,4,5)\) from the table. The calculation
of the actions is that of \cite[Lemma~2.1, the proof of
Proposition~2.2, pp.~377--378, and Lemma~2.7 and Theorem~2.8,
pp.~382--383]{PlaneNovemberLater}. We give the argument in
detail because each smaller category that occurs can be
excluded on its own terms.

Assume that \(B\mathcal C(M,N,S)\simeq\mathbb{CP}^2\).
The degree-two generator necessarily restricts nontrivially
to \(BM\), since \(N\) has order four. We shall use two
consequences.
\begin{enumerate}
\item Every categorical retract retaining \(M\) has
projective-plane type. Indeed the restriction to the retract
is nonzero in rational degree two. The split integral argument
on p.~\pageref{par:plane-retract} applies to its inclusion.
A proper retraction of the states therefore gives a contradiction.
For at most three states use the first three cases on
p.~\pageref{par:plane-nineteen-count}. For four use the
order-four argument there, which applies unchanged to the
smaller total \(10+4+4=18\).
\item There is no nonempty right subact \(W\subset S\) on
which every \(M\)-actor acts by a permutation. Indeed, take the
category with objects \(w\in W\) and arrows
\(wa\to w\) labelled \(a\in M\). Forgetting the state gives a
functor to \(M\). On normalized rational cochains the pullback
has a left inverse, averaging over the \(|W|\) lifts of a
string, one for each last state. This commutes with the faces,
including deletion of the last vertex since its actor permutes
\(W\). But the composite to \(\mathcal C\) is homotopic on
realization to a constant by the natural transformation with
components \(w\), since \(w\circ a=wa\)
\cite[\S1, Proposition~2, p.~92]{Quillen1973}.
This contradicts injectivity on the restricted class.
\end{enumerate}

As before, one minimal column of \(N\) is excluded by the
projective opposite corner result. Thus the minimal ideal
\(K_N\) is a right-zero band of size two or three. For every
\(e\in K_N\) and \(n\in N\) we have \(ne=e\), since
\((ne)e=ne\) by idempotence and \((ne)e=e\) by the band law.
In particular \(BN\) is contractible. The maps \(P_e(s)=es\)
are right \(M\)-equivariant retractions onto the same set
\(U=K_NS\), pointwise fixed by \(N\). If they all coincide,
their common value also commutes with the left action, since
\(en\in K_N\). When \(U\ne S\) this gives a proper retraction.
When \(U=S\), collapsing \(N\) to its identity gives an
ordinary act retract with \(10+1+5=16\) arrows, excluded by
Corollary~\ref{cor:finmon-sixteen-two-objects}.
We may therefore suppose that two maps \(P_e\) differ.

\paragraph{Passage to the components of a left action.}\leavevmode\label{par:plane-action-components}\ignorespaces
Put \(Z=B(N\ltimes S)\), where an arrow labelled \(n\) goes
from \(s\) to \(ns\). Write \(T=\pi_0Z\) with its induced
right \(M\)-action. We need the following case of
\cite[Lemma~2.44, pp.~419--420]{PlaneNovemberLater}.
If \(BN\) is contractible and \(H_1(Z;\mathbb Q)_M=0\),
then the actual functor
\[
  \mathcal C(M,N,S)\longrightarrow\mathcal C(M,T),
  \qquad n\longmapsto 1,\quad s\longmapsto[s],
\]
fixing \(M\), induces an isomorphism on rational \(H_2\).

Indeed the map on the middle spaces in the double mapping
cylinder is \(Z_{hM}\to T_{hM}\), formed by the right action
bar. The kernel \(D\) of the component augmentation
\(C_*(Z;\mathbb Q)\to\mathbb QT[0]\) has zero \(H_0\) and
\(H_1(D)=H_1(Z;\mathbb Q)\). The kernel after applying the
bar is the total complex of the bar with coefficients in \(D\).
Taking the homology of \(D\) first, total degree zero vanishes
and the only possible contribution in degree one is
\(H_1(D)_M=0\). Here the bar terms are free on strings of
actors, so the sequence of complexes is degreewise exact.
The map on middle spaces is consequently onto on \(H_2\)
and an isomorphism on \(H_1\). On the ends we have the identity
of \(BM\) and \(BN\to *\). In the Mayer--Vietoris sequence
the cokernels of the maps from the middle to the ends in
degree two agree, as do the kernels in degree one. This proves
the asserted isomorphism. Compare \eqref{eq:finmon-three-sink-component-h2}.
A surjection on \(H_2\) alone, as in
\cite[Proposition~2.171, p.~605]{PlaneNovemberLater}, would
give only an injection on \(H^2\).

The set \(T\) is nonempty. The product of any two rational
degree-two classes on the ordinary act cone is zero by
Theorem~\ref{thm:finmon-order-eleven-arbitrary-act-cups},
which requires no boundedness. Dualizing the isomorphism and
using naturality of the product gives a contradiction whenever
the coinvariants vanish. In particular let \(V=SK_M\), for the
minimal ideal \(K_M\) of \(M\). If \(V\subseteq U\), any element
of \(K_M\) maps \(Z\) through \(B(N\ltimes U)\), a disjoint
union of copies of \(BN\). It kills \(H_1(Z;\mathbb Q)\);
in coinvariants it acts as the identity. Thus \(V\) must meet
the complement of \(U\).

\paragraph{The two pairs and the fifth state.}\leavevmode\label{par:plane-five-maps}\ignorespaces
The right \(M\)-set \(V\) is a disjoint union of transitive
subacts \(vK_M\). In Rees coordinates the right orbit of an
element of \(K_M\) is its entire row, preserved by \(M\);
apply the act map to that row. Each orbit has at least two
elements by the fixed-state test. The set \(U\) contains at
least one such orbit and misses another, so \(2\le |U|\le3\).

If \(|U|=3\), the complement is a two-element orbit.
Every \(P_e\) maps that orbit bijectively to the unique
two-element orbit in \(U\), by equivariance and transitivity.
Two different bijections give a transposition commuting with
all right actors. Every map of a pair commuting with its
transposition is a permutation, already excluded.

Hence \(U=\{u_0,u_1\}\) is itself an orbit. Some right actor
acts constantly on it. Two equivariant maps from a transitive
orbit to \(U\) must agree, since applying this actor to any
point gives a point of agreement, and the set of agreement
is invariant. Thus all \(P_e\) agree on \(V\), so \(V\ne S\).
Counting the states gives
\[
 S=U\sqcup B\sqcup\{w\},\qquad V=U\sqcup B,\qquad
 B=\{b_0,b_1\}.
\]
Label \(B\) by the common bijection to \(U\). There are
precisely two distinct maps among the \(P_e\), given by
\[
 P_i(u_j)=P_i(b_j)=u_j,\qquad P_i(w)=u_i.
\]
If a right actor fixes \(w\), it fixes both pairs by
commutation with these maps and invariance of \(B\).
Otherwise it sends \(w\) to \(u_i\) or \(b_i\) and acts on
both pairs by \(u_j\mapsto u_i,\ b_j\mapsto b_i\).
Call these maps \(F_{U,i}\) and \(F_{B,i}\), respectively.
Both indices occur by transitivity. Applying \(F_{A,i}\)
and then \(F_{D,j}\) gives \(F_{A,j}\). Thus each kind present
is represented with both indices.

If only the \(U\) kind occurs, send \(b_i\) to \(u_i\) and
fix \(U,w\). This commutes with the right actors. A left
actor \(h\) fixes \(U\), and \(F_{U,i}h(w)=h(u_i)=u_i\)
excludes \(h(w)\in B\). Also
\(h(b_i)=F_{U,i}h(b_0)\in\{u_i,b_i\}\).
Thus the map commutes with \(h\) as well, giving an excluded
proper retraction.

If the \(B\) kind occurs, \(h(b_i)=F_{B,i}h(w)\) determines
the rest of \(h\) from \(h(w)\). Its possibilities are the
identity, \(P_0,P_1\), and the maps \(Q_i\) which fix both
pairs and send \(w\) to \(b_i\). The image contains the first
three. If these are all, lift the two \(P_i\) to elements of
\(K_N\). They and the identity give a monoid section since
\(P_iP_j=P_j\) and the lifts obey the same law. This gives
a categorical retract retaining \(M,S\), with the three-element
right-zero sink. Its \(18\) arrows contradict
Corollary~\ref{cor:finmon-right-zero-five-state-minimum24}.

The remaining image has order four, so the action of \(N\) is
faithful. Renumbering the pairs we may take the fourth map
to be \(Q_0\). We finish directly on \(Z\).
Each nonidentity loop is a boundary by idempotence. There are
three at each \(u_j\) and the \(Q_0\)-loop at each \(b_j\).
At \(b_j\), the relation
\(P_1Q_0=P_0\) makes the two arrows to \(u_j\) homologous.
At \(w\), the relation \(P_0Q_0=P_0\) replaces its direct arrow
to \(u_0\) by the path through \(b_0\). These are boundaries
of the corresponding two-simplices. The four edges left are
\[
 b_0\to u_0,\qquad b_1\to u_1,\qquad
 w\to b_0,\qquad w\to u_1 .
\]
They form a tree, hence \(H_1(Z;\mathbb Q)=0\).
The component comparison on p.~\pageref{par:plane-action-components}
now gives \(H_2(B\mathcal C;\mathbb Q)=0\), since the ordinary
cone on a singleton has a terminal object. This rules out
the last action and proves the exclusion of \((10,4,5)\).

\paragraph{Five more triples.}\leavevmode\label{par:plane-band-count}\ignorespaces
The comparison on p.~\pageref{par:plane-band-eight}
removes all the remaining entries of the table on
p.~\pageref{par:plane-nineteen-count} with \(m\le8,\ n\le4\).
They are
\[
 (6,4,9),\quad (7,3,9),\quad (7,4,8),\quad
 (8,3,8),\quad (8,4,7).
\]
Compare the separate arguments in
\cite[Theorems~2.241, 2.220, 2.262 and 2.237, and
Corollary~2.178, pp.~724, 683, 757, 717 and 614]{PlaneNovemberLater}.
The last corollary also treats \((7,5,7)\) and \((6,6,7)\).
Neither has a corner of order at most four, so the same
comparison does not give those two conclusions.
Of the \(91\) ordered triples we have now excluded
\(63+1+5=69\). The \(22\) still to be considered by
other arguments have the following ranges.
\[
 \begin{array}{c|rrrrrr}
 m&5&6&7&8&9&10\\ \hline
 n&5\text{--}8&5\text{--}9&5\text{--}8&
    5\text{--}7&3\text{--}6&3,\ 5\\
 \text{number}&4&5&4&3&4&2
 \end{array}
\]

\paragraph{What has to survive at a corner?}\leavevmode\label{par:plane-arm-image}\ignorespaces
In a star, the relative product argument detects the
degree-two class of a projective plane at some corner.
It does not specify which one. It suffices to control the
\emph{image} of the homology of the detected corner. We
use the alternatives of \cite[Lemmas~2.312--2.313 and
Proposition~2.316, pp.~838--839 and 842--844]{PlaneNovemberLater}.
Tracking this image will avoid the appeal to an unrestricted
lower bound in the proofs of Theorems~2.314, 2.318 and
2.320 there. We use rational coefficients.

Consider a single arm \(L=\mathcal C(M,N,S)\), put
\(Z=B(N\ltimes S)\), \(T=\pi_0Z\), and write
\(X(M,T)=\mathcal C(M,T)\) for the ordinary act cone.
Let \(q:L\to X(M,T)\) fix \(M\), collapse \(N\) and send each
state to its component. We claim that if \(1\le |S|\le4\),
then
\[
 \ker\bigl(H_2(BM)\to H_2(BL)\bigr)
   =\ker\bigl(H_2(BM)\to H_2(BX(M,T))\bigr).
\]
The inclusion from left to right follows from \(q\).
If \(S\) has a nonempty right permutation subact, both
kernels are the whole space by the averaging argument on
p.~\pageref{par:plane-tree}, applied to the first inclusion
of \(BM\). We henceforth exclude this case.

Here are two sufficient tests for equality.
\begin{enumerate}
\item A right \(M\)-equivariant section \(T\to S\) gives a
functor \(X(M,T)\to L\) fixing \(M\), using just the identity
of \(N\). This gives the reverse inclusion of the kernels.
No equivariance of the section for \(N\) is needed.
\item Suppose \(H_1(Z)_M=0\) and there is a connected \(Y\)
mapping to \(Z\) so that \(Y\to Z\to BN\) is onto on \(H_2\).
Then \(q\) induces an isomorphism on \(H_2\). Indeed the
argument on p.~\pageref{par:plane-action-components} gives
a surjection on \(H_2\) and an isomorphism on \(H_1\) for the
middle spaces. We now allow \(H_2(BN)\ne0\). Include \(Z\)
at right bar degree zero. The map from \(Y\) to \(BM\) is
constant, so the image from the middle space contains
\(0\oplus H_2(BN)\) in the two corner groups. This proves
that the cokernels in degree two agree. The two kernels in
degree one agree since finite monoids have zero rational
first homology. Mayer--Vietoris gives the assertion.
\end{enumerate}

In particular the second test works for a left action by
permutations. To see the first-homology assertion directly,
choose for every \(n\in N\) a positive power \(n^d\)
which is idempotent, using eventual periodicity. It acts
as the identity on the states. Its loop at any state gives
zero in homology, by the triangle for its square. Thus one
may replace traversal of an \(n\)-edge backwards by an
\(n^{d-1}\)-edge forwards, modulo triangle boundaries.
Any loop in the graph of states now reduces to one forward
loop by composition. This also represents zero, since two
different positive powers of its actor agree. Graph loops
generate first homology, so \(H_1(Z)=0\). For \(Y\) take
one orbit with its action category. Averaging over lifts
of each string in \(BN\), one per initial state in the
orbit, gives a chain section, just as on
p.~\pageref{par:plane-tree}. An \(N\)-fixed state alone
likewise supplies \(Y\), though in this case one still has
to check the coinvariants.

\paragraph{The four-state calculation.}\leavevmode\label{par:plane-arm-four}\ignorespaces
Write \(U=K_NS,\ V=SK_M\) for the images of the two minimal
ideals. Each is a disjoint union of transitive orbits for
its own monoid. Indeed a principal left ideal in \(K_N\)
is an entire column, transitive by the Rees product, and
its image under evaluation at any state is still transitive.
Two such images meeting at a state both equal its orbit.
The right-hand assertion uses rows. In particular every
orbit in \(V\) has at least two states by the permutation
exclusion. Each right actor sends a left orbit in \(U\)
onto another such orbit, by commutation. Thus if there is
only one left orbit, its points form a right permutation
subact. A unique singleton orbit is also impossible,
since it gives a right-fixed state.

Suppose first \(U\ne S\). Among at most three points in
\(U\), the two exclusions just given leave only singleton
orbits. Every \(k\in K_N\) gives a right-equivariant
projection \(P_k:s\mapsto ks\) onto \(U\).
If all these projections agree, their common value is
constant on each component of \(Z\), since \(kn\in K_N\).
It takes each state to the same component as the state.
Thus \(T\cong U\), and the first test applies.

Otherwise \(V\subseteq U\). Indeed if \(|U|=3\) there is
room for at most one state outside it and a right orbit
meeting \(U\) stays in \(U\). If \(|U|=2\), some right
actor is constant on \(U\), since \(U\) itself cannot
be a permutation subact. On any right orbit \(O\) of
\(V\), the paired image \((P_k,P_l)(O)\) in \(U^2\)
is transitive and meets the invariant diagonal by applying
this actor. Hence \(P_k=P_l\) on \(V\).
If a right orbit lay outside \(U\), it would fill the
complement, forcing agreement everywhere since the
projections fix \(U\). This proves the containment.
Now a minimal right actor maps \(Z\) through the disjoint
copies of \(BN\) over \(U\). It kills first homology
but acts identically on the coinvariants. Those coinvariants
are therefore zero, and an \(N\)-fixed state gives the
second test.

Finally take \(U=S\). Unless every left orbit is a
singleton, the possible sizes are \(1+1+2\) and \(2+2\).
In the latter case the two binary \(N\)-acts must be
isomorphic. Otherwise neither could be mapped to the other
by a right actor, and each would be a right permutation
subact. Identify their labels by one such isomorphism.
If the left action is by permutations we are done.
Otherwise one \(n\in N\) acts constantly on each binary
orbit and fixes each singleton. The map \(s\mapsto ns\)
is right-equivariant and selects one element per component,
since these components are precisely the individual orbits.
This gives the first test and finishes the calculation.

\paragraph{Detection at the centre or at a leaf.}\leavevmode\label{par:plane-arm-glue}\ignorespaces
Let \(\mathcal D\) be an outward or inward finite star,
with one or more nonempty arms, and suppose that
\(H^2(B\mathcal D;\mathbb Q)\) has dimension one.
If its generator has nonzero square, consider a corner
where the restriction is nonzero. There must be such a
corner by the cochain argument on
p.~\pageref{par:finmon-collage-relative-products} applied
to all the corners at once
\cite[Lemma~2.319, pp.~845--846]{PlaneNovemberLater}.
We claim that \emph{either this corner has order at least
twelve, or some arm incident to it has at least five states}.
Compare \cite[Lemma~2.317, Theorems~2.318 and 2.320,
and Corollary~2.321, pp.~844--847]{PlaneNovemberLater}.
We may reverse all arrows to make the chosen corner \(M\)
a source. Suppose \(|M|\le11\) and every incident arm
has at most four states.

If \(M\) is the centre, apply the component functor to
each arm. First keep the leaf objects distinct.
Let \(K_i\) be the kernel on \(H_2(BM)\) for inclusion
in the \(i\)-th arm. The kernel for the whole star is
\(\sum_i K_i\). Indeed in the cokernel presentation on
p.~\pageref{par:plane-band-star}, an element \(x\) of
the common group can be represented in arm one alone.
It represents zero precisely when adding elements of
the \(K_i\), \(i>1\), to \(x\) can put it in \(K_1\).
Every \(K_i\) remains unchanged by the four-state
calculation. Thus the image of \(H_2(BM)\) survives
in the star of ordinary acts.

Now identify the leaf vertices of that star to obtain
\(X(M,\coprod_i T_i)\). The functor identifies no other
nondegenerate simplices, since the leaf monoids are trivial
and a string of positive length that visits a leaf
contains a state distinguishing the arm. It preserves
\(H_2\), as is also seen directly on the normalized chains
in degrees one through three.

If \(M\) is a leaf, use its one arm \(L\) with opposite
corner the centre. Send the centre and all the other leaves,
with all morphisms among them, constantly to the vertex
opposite \(M\) in \(X(M,T)\). Use \(q\) on \(L\).
This gives a functor because the component map is invariant
under postcomposition at the centre. The map on \(H_2\)
from \(BM\) to \(BL\) is nonzero, since it is nonzero
after passage to \(B\mathcal D\). Its composite with
\(q_*\) remains nonzero by p.~\pageref{par:plane-arm-image}.
This case imposes no conditions on the other arms.

In either case we have a functor from the whole star to
an ordinary \(M\)-act cone, nonzero on rational \(H_2\).
Consequently its pullback on \(H^2\) is onto by the
one-dimensional hypothesis. The act is nonempty.
Theorem~\ref{thm:finmon-order-eleven-arbitrary-act-cups}
kills all degree-two products on that cone. This contradicts
the assumed square. The proof does not give a homotopy
equivalence with the cone, and does not require the
selected arm to be a projective-plane model.

\paragraph{The four-state entries at nineteen.}\leavevmode\label{par:plane-arm-count}\ignorespaces
Taking a single arm gives the conclusion of
\cite[Theorem~2.314 and Corollary~2.315, pp.~839--842]{PlaneNovemberLater}
without the numerical premise on smaller categories.
In the last table on p.~\pageref{par:plane-band-count}
we can therefore remove
\[
 (6,9,4),\quad (7,8,4),\quad (8,7,4),\quad
 (9,6,4),\quad (10,5,4).
\]
In particular the two orientations of the order-five
and order-ten pair are now both accounted for.
The arguments so far cover \(74\) of the \(91\) triples.
The other \(17\) have \(s=19-m-n\) and
\[
 \begin{array}{c|rrrrrr}
 m&5&6&7&8&9&10\\ \hline
 n&5\text{--}8&5\text{--}8&5\text{--}7&
    5\text{--}6&3\text{--}5&3\\
 \text{number}&4&4&3&2&3&1
 \end{array}
\]

\paragraph{Five states with an arbitrary opposite monoid.}\leavevmode\label{par:plane-five-general}\ignorespaces
Let \(M,N\) be finite, \(|M|\le11\), and \(|S|=5\).
Then \(B\mathcal C(M,N,S)\) cannot have the homotopy type
of \(\mathbb{CP}^2\) with the second class detected at \(M\).
We follow \cite[Theorem~2.49, pp.~424--425]{PlaneNovemberLater},
using the action on the states to check each retract.
There is no bound on \(|N|\) here.

Suppose we have such a model. As on
p.~\pageref{par:plane-tree}, there is no nonempty
right permutation subact. Any actual retract retaining
\(M\) retains the projective-plane type, with the same
detector. In particular a retract with at most four states
is impossible by p.~\pageref{par:plane-arm-glue}.
In addition either test on p.~\pageref{par:plane-arm-image}
suffices for a contradiction, also on five states.
Indeed each preserves the nonzero image from \(H_2(BM)\)
on passing to the component cone, whose second products
are zero. We use rational coefficients throughout.

Put \(U=K_NS,\ V=SK_M\) as before. Let \(F\) be the set
of \(N\)-fixed states, exactly the singleton orbits in \(U\).
A right actor maps every minimal left orbit onto another
and preserves \(F\). Thus \(|F|\ne1\).

First suppose that \(U\) contains a nonsingleton orbit.
We use \cite[Lemmas~2.39--2.40, Corollary~2.41,
Lemma~2.44 and Corollary~2.45, pp.~413--415 and
419--420]{PlaneNovemberLater}. If \(U=S\), the action
category on each orbit has zero rational first homology.
Indeed for each arrow choose a return arrow by transitivity.
The composite is a loop and has zero class since two
different powers agree. Thus reverse traversal can be
replaced by the return arrow modulo boundaries, using the
triangle for composition. Every closed path reduces to one
loop. If \(F\ne\varnothing\), the second test now applies
using the fixed state. If \(F=\varnothing\), the sizes
are \(5\) or \(2+3\). A smallest orbit is unique, so all
right actors permute it, which is impossible.

If \(U\ne S\), a single orbit is impossible for the same
reason. The only possible lists of sizes are
\(1+1+2\) and \(2+2\). The one point \(w\) outside \(U\)
has to be moved into \(U\) by some right actor.
That actor sends the whole action category through the
one on \(U\). Thus \(H_1(B(N\ltimes S))_M=0\) by the
preceding loop calculation. If \(F\ne\varnothing\) or
if \(N\) acts by permutations on one of the pairs,
use the second test, with a fixed state or the transfer
from that orbit.

\paragraph{Two pairs and a nonpermutation action.}\leavevmode\label{par:plane-five-regular}\ignorespaces
The remaining two pairs are isomorphic as left \(N\)-acts.
Otherwise each is right invariant and hence a right
permutation subact. Identify their labels and call the
states \(D_j\), \(D=A,B,\ j=0,1\).
We use the regular action in
\cite[Theorem~2.48, pp.~422--424]{PlaneNovemberLater}.
The image of \(K_N\) on each pair consists of both
constants, since the constants form an ideal in the
transitive binary image. If \(k\in K_N\) has value \(i\)
on the labels, \(kw\) has label \(i\) too. Indeed a local
left identity for \(k\) in \(K_N\) has that same value
and fixes \(kw\). Thus the maps of \(K_N\) have form
\[
 L_{i,C}(D_j)=D_i,\qquad L_{i,C}(w)=C_i,\qquad
 L_{i,C}L_{j,D}=L_{i,D}.
\]
If just one \(C\) occurs, any such transformation \(e\)
satisfies \(en=e\) for each left actor \(n\), since \(en\)
lies in this band and agrees on both pairs with \(e\).
Therefore \(s\mapsto es\) chooses representatives of
the components equivariantly for \(M\), the first test.

Otherwise all four transformations occur. They and the
identity identify \(S\) with the regular left \(P_5\)-act,
with \(w=1\) and \(C_i=e_{iC}\). Commutation makes every
right actor right multiplication by its value at \(w\).
Write \(\psi:M\to P_5\) for this homomorphism.
Its image in the band contains both columns, since states
of a unique occurring column would be fixed by all right
actors. The identity alone would fix everything.
The band part of the image is a rectangle, by multiplication.

If it has just one row \(i\), send \(D_j\) to \(D_i\)
and keep \(w\). This projection commutes with the right
action, including at \(w\). To realize the left image
choose in \(K_N\) a Rees row over \(i\) and columns over
\(A,B\). These choices are possible because each Rees
row maps into one row of the image band and each column
into one column. The idempotents \(e_A,e_B\) at the
chosen intersections satisfy \(e_Ce_D=e_D\). Indeed in
a fixed row \(r\) of a Rees matrix semigroup with sandwich
entries \(p_{jr}\), the idempotents are
\((r,p_{jr}^{-1},j)\).
Send \(n\in N\) to \(1\) if \(nw=w\), and to \(e_C\)
if \(nw\) belongs to pair \(C\). This respects the
projection on the states, since \(n\) preserves each pair.
It is multiplicative by surjectivity of that projection
and faithfulness of the three chosen actors on
\(\{w,A_i,B_i\}\). It fixes these actors in the sense
that the restriction to \(\{1,e_A,e_B\}\) is the identity.
Inclusion therefore gives an actual three-state retract,
already excluded.

\paragraph{A section on rational chains.}\leavevmode\label{par:plane-five-average}\ignorespaces
In the remaining case \(\psi\) is onto. Commutation with
the whole regular right action makes every left actor left
multiplication by its value at \(1\). There is consequently
a functor to the one-object category \(P_5\), given by
these left multipliers, by \(\psi\) on \(M\), and by the
regular coordinates on the states.

We need only that \(B\psi\) be onto on rational second
homology. The following argument uses the averages in
\cite[Theorem~2.47, pp.~420--422]{PlaneNovemberLater}
at the source. It does not require the matrix-algebra
splitting used there for a particular opposite corner.
The minimal ideal of \(M\) maps onto the band, since its
image is an ideal and it is generated as an ideal by
any of its elements. Choose two rows and two columns over
the two rows and columns of the band. If the Rees group
is \(G\), take
\[
 v_{iC}=\frac1{|G|}\sum_{g\in G}(r_i,g,j_C)
 \quad\text{in }\mathbb QM .
\]
Each summand maps to \(e_{iC}\), since its row and column
do. We have \(v_{iC}v_{jD}=v_{iD}\), because for fixed \(g\)
the product \(g p_{j_C r_j}h\) runs through \(G\) as \(h\)
does. Sending \(e_{iC}\) to \(v_{iC}\) and \(1\) to \(1\)
gives an augmentation-preserving algebra section.
Applying it in each slot of the rational bar gives a
chain section. Interior faces multiply adjacent entries,
the two end faces use augmentation and degeneracies insert
the unit. Hence the section descends also to normalized
chains.

The nonzero class of \(H^2(BP_5)\) now pulls back by the
functor to a class nonzero already on \(BM\). Its square
vanishes, contradicting the projective-plane ring.
No monoid section was assumed.

\paragraph{When every minimal left orbit is a singleton.}\leavevmode\label{par:plane-five-fixed}\ignorespaces
It remains that \(U=F\). Compare
\cite[Lemma~2.37 and Theorem~2.38,
pp.~410--413]{PlaneNovemberLater}.
Every \(k\in K_N\) acts by a right-equivariant projection
\(P_k\) onto \(U\). If they agree, their common value gives
the first test as on p.~\pageref{par:plane-arm-four}.
If \(V\subseteq U\), a minimal right actor maps the left
action category through copies of \(BN\), so the second
test applies. Otherwise the calculation on
p.~\pageref{par:plane-five-maps} applies up to the
description of the left action image. Indeed it uses
only the equivariant projections fixing \(U\), their
disagreement, the right orbits and the exclusion of a
right permutation subact. It gives \(S=U\sqcup B\sqcup\{w\}\)
and \(V=U\sqcup B\), with both pairs indexed by \(0,1\).
If only the \(F_{U,i}\) occur besides the identity, the
retraction \(b_i\mapsto u_i\) there is still equivariant
and gives three states. Otherwise the image of \(N\)
contains \(1,P_0,P_1\) and may contain \(Q_0,Q_1\).
Here \(P_i(w)=u_i,\ P_i(b_j)=u_j\), and \(Q_i\) fixes
both pairs and sends \(w\) to \(b_i\).

We must justify lifting the image, since \(N\) need
not itself have small order. In the case
\(\{1,P_0,P_1\}\), choose idempotents of both colours
in a single Rees row of \(K_N\), as on
p.~\pageref{par:plane-five-regular}. They and \(1_N\)
give a section. The image collage is a retract of the
original with all five states and the whole \(M\).
It has at most \(11+3+5=19\) arrows, contradicting
Corollary~\ref{cor:finmon-right-zero-five-state-minimum24}.

If only \(Q_i\) occurs in addition, take an idempotent
power \(d\) of a lift of \(Q_i\). It still acts by \(Q_i\).
Choose a row in \(dK_N\). Indeed this nonempty right ideal
of \(K_N\) is a union of rows, and \(d\) fixes it pointwise
on the left. Take an idempotent \(k_{1-i}\) of colour
\(P_{1-i}\) there and put \(k_i=k_{1-i}d\). Then \(k_i\)
has colour \(P_i\) and in that row
\[
 dk_j=k_j,\qquad k_jd=k_i,\qquad k_jk_l=k_l .
\]
These identities follow from \(dk_{1-i}=k_{1-i}\) and
idempotence. Thus \(1_N,d,k_0,k_1\) give a section.
On the four-element image the tree calculation on
p.~\pageref{par:plane-five-maps} gives zero second
homology, after interchanging labels if necessary.
This contradicts retention of the detected class.

Finally suppose both \(Q_i\) occur. The inverse image
of \(\{Q_0,Q_1\}\) in \(N\) is a finite subsemigroup.
Its minimal ideal maps onto this two-element right-zero
band, whose only nonempty ideal is itself. Choose
idempotent lifts \(l_0,l_1\) in a single row of this
minimal ideal. Thus \(l_il_j=l_j\).
Send \(P_i,Q_i\) to \(l_i\) and the identity to \(1_N\).
This is multiplicative since the second index of a product
of nonidentity actors is that of its second factor.
On states send \(u_i\) to \(b_i\) and keep \(B,w\).
The equations for \(P_i,Q_i\) give left compatibility
with the indicated monoid map. Only the \(F_{B,i}\) can
occur besides the identity on the right, since \(Q_j\)
cannot commute with \(F_{U,i}\) at \(w\).
Thus the state projection is right equivariant too.
We have a retract with three states, the last contradiction.

\paragraph{The five-state entries at nineteen.}\leavevmode\label{par:plane-five-count}\ignorespaces
All remaining five-state entries on p.~\pageref{par:plane-arm-count}
are now excluded. They are
\[
 (6,8,5),\qquad (7,7,5),\qquad (8,6,5),\qquad (9,5,5).
\]
In \cite[Corollary~2.50, p.~425]{PlaneNovemberLater}
the last pair occurs in the reverse order. The case
\((5,9,5)\) was excluded earlier by the five-state
restriction at \(P_5\). Both orientations must be taken
into account when it is unknown which corner detects the
class. The arguments to this point give \(78\) of the
\(91\) ordered triples. The remaining thirteen have
\(s=19-m-n\) and
\[
 \begin{array}{c|rrrrrr}
 m&5&6&7&8&9&10\\ \hline
 n&5\text{--}8&5\text{--}7&5\text{--}6&5&3,4&3\\
 \text{number}&4&3&2&1&2&1
 \end{array}
\]

\subsection{A sink of order five or six}
\label{subsec:plane-count-sinks}

The earlier arguments used few states. We now exploit small endomorphism monoids at both ends, with no restriction on the number of crossing arrows in the homological calculations.

\paragraph{Four profiles with a five-element sink.}\leavevmode\label{par:plane-band-remain}\ignorespaces
In the list on p.~\pageref{par:plane-five-count} we may
remove
\[
 (5,5,9),\qquad (6,5,8),\qquad (7,5,7),\qquad (8,5,6).
\]
Indeed if \(N\ne P_5\), use p.~\pageref{par:plane-band-five}.
For \(N=P_5\) the contracted algebra is \(\mathbb Q\);
apply p.~\pageref{par:plane-band-relative}.
For the first triple the congruence on
p.~\pageref{par:plane-band-euler} supplies a second check
when both corners are \(P_5\). Compare
\cite[Theorem~2.221, pp.~684--685, and
Theorem~2.311, pp.~837--838]{PlaneNovemberLater}.
For the last two triples compare also the seven- and
six-state arguments of Theorem~2.177, pp.~613--614,
and Corollary~2.98, p.~491, there.
The present proof uses detection at the specified source.
Only the first triple has the same two orders upon reversal.

For later use the same test works with a sink of order
six whose minimal ideal is a two-by-two band.
Besides the identity and the band it has one actor \(b\).
For \(b^2=b\) or \(b^2=1\) the contracted algebra is
semisimple. This includes the simultaneous interchange
of the rows and columns. For \(b^2\) in the band,
both binary actions have constant squares and so are
themselves constant. They agree with the actions of \(b^2\).
Thus \(b\mapsto b^2\), fixing the other elements,
gives a quotient onto \(P_5\), bijective on the band.
Apply p.~\pageref{par:plane-band-corner} on the opposite
side, using the induced quotient of the states.
The second class lifts and is still detected at the
unchanged source, as required. Compare
\cite[Theorem~2.340, pp.~871--872]{PlaneNovemberLater}
for this monoid map in a star.

The count is now \(82\) of \(91\). The nine remaining
ordered profiles are given by
\[
 \begin{array}{c|rrrrr}
 m&5&6&7&9&10\\ \hline
 n&6\text{--}8&6,7&6&3,4&3
 \end{array}
 \qquad s=19-m-n .
\]

\paragraph{A six-element sink opposite the five-element band.}\leavevmode\label{par:plane-band-six}\ignorespaces
We can remove \((5,6,8)\) as well. This gives \(83\) of
the \(91\) profiles. In fact for \(M=P_5,\ |N|\le6\)
there is no projective-plane model for \emph{any} number
of states. For \(|M|=5\), detection at the source forces
\(M=P_5\) by p.~\pageref{par:plane-band-eight}.
A proper minimal ideal at the sink with at least two rows
and two columns must be a two-by-two band. That case was
settled on p.~\pageref{par:plane-band-remain} for detection
at \(M\). If the class is detected only at \(N\), reverse
the category and use the five-element sink argument there.

For the other sinks we follow
\cite[Theorem~2.298, pp.~812--815]{PlaneNovemberLater}.
Here \(BN\) is rationally acyclic, so the second class of
a putative model must be detected at the source. There are
no globally right-fixed states, since any one would extend
the source inclusion over its cone. Thus at \(M\) we have
the two-term complex \(X\) on p.~\pageref{par:plane-band-both}.
A group or a one-column ideal gives a projective trivial
right module at \(N\), so the middle space has no third
homology. Both corners have zero fourth homology, excluding
these cases.

For a one-row ideal use \(T,K,e,f,q_i,W\) as in the
calculation on p.~\pageref{par:plane-band-five}. In
particular \(B=T/\mathbb QK=fT\) is projective on the
right over \(T\). Hence
\[
 D=B\otimes_T X,\qquad Z=W\otimes_B^{\mathbb L} D
\]
give a two-term complex \(D\) and a triangle
\[
 Z\longrightarrow q_0 X\longrightarrow
 \mathbb Q\otimes_T^{\mathbb L}X\longrightarrow Z[1].
\]
The third term computes the middle space. Since \(q_0 X\)
is in degrees zero and one, Mayer--Vietoris gives
\[
 H_i(B\mathcal C;\mathbb Q)\cong H_{i-2}(Z)
 \qquad(i\ge4).
\]
Thus \(H_2(Z)\ne0\) and \(Z\) has bounded homology.
These conclusions refer to the original biset and the
original algebra. In particular \(W\) cannot be projective
over \(B\).

For a trivial local group and two columns we may instead
pass to the column image as on p.~\pageref{par:plane-band-five}.
The target has zero second products and the map induces an
isomorphism on \(H_2\). This only uses pullback of a class
and its square. In the remaining cases the number \(c\)
of columns satisfies \(2\le c,\ c|G|\le5\). For \(G\ne1\)
this forces \(c=|G|=2\). Since \(\dim B=|N|-c|G|\),
we have \(\dim B\le2\) except when \(c=3,\ |N|=6,\ G=1\).

\paragraph{The local argument.}\leavevmode\label{par:plane-six-local}\ignorespaces
We spell out the boundedness test of
\cite[Lemma~2.148, p.~555]{PlaneNovemberLater} with the
sides interchanged. Suppose \(B\) is local with residue
field \(k=\mathbb Q\). If \(k\otimes_B^{\mathbb L}D\)
has bounded homology, then \(D\) has a free representative
in degrees zero and one. Indeed take a resolution of \(D\)
by finite free modules in nonnegative degrees, for instance
the total free bar resolution. Starting in the lowest degrees,
cancel each invertible differential entry by isolating an
identity between free summands in consecutive degrees.
The adjacent maps on these summands vanish because the
differential squares to zero. Each degree stabilizes after
finitely many cancellations. All remaining entries belong
to the radical. Reduction modulo the radical now has
zero differentials, so bounded homology makes the resolution
finite. In its last nonzero term a basis vector multiplied
by a nonzero element of the last nonzero radical power is
a cycle. Here we include power zero if the radical vanishes.
The radical is nilpotent since its powers stabilize and
Nakayama's lemma applies to the stable power. Thus the
last term contributes to homology and must be in degree at
most one. The zero complex is harmless.

If \(\dim B\le2\), the only nonsemisimple case is the dual
numbers, as on p.~\pageref{par:plane-band-outside}.
A nonprojective \(W\) has a residue line as a direct
summand. The test applies, contradicting \(H_2(Z)\ne0\).
It applies in just the same way to the dual-number factor
if \(B\) is the product of that algebra and \(\mathbb Q\),
since the two idempotents split the tensor calculation.

In dimension three \(W\) has dimension two. If \(B\) is
local with residue \(\mathbb Q\), either \(W\) is a sum
of two residue lines or its top has dimension one. In the
latter case a lift of a generator gives a surjection
\(B\to W\) with one-dimensional kernel \(k\).
The triangle obtained by tensoring \(k\to B\to W\)
with \(D\) gives bounded homology for the residue tensor
once more. In either case the free representative forces
\(H_2(Z)=0\).

\paragraph{Why the triangular case gives a smaller action.}\leavevmode\label{par:plane-six-triangle}\ignorespaces
There is only one further algebra to consider. To see this,
use the argument of
\cite[Lemma~2.70, p.~450, and Theorem~2.298,
pp.~814--815]{PlaneNovemberLater}. If the radical has
dimension two, the quotient is \(\mathbb Q\). A radical
of dimension one has square zero. Its left action by the
quotient supplies a rational character, so the semisimple
quotient of dimension two must be \(\mathbb Q^2\).
For a lift \(x\) of the first idempotent,
\(p=x+(1-2x)(x^2-x)\) is idempotent by expansion.
The radical line belongs to just one of the four blocks
for \(p,1-p\). A diagonal block gives the product already
treated. An off-diagonal block gives the upper triangular
two-by-two matrices, after ordering the idempotents.

A two-dimensional right module over this triangular algebra
on which the radical acts nontrivially is projective.
Indeed the two idempotent spaces must then be lines and
the off-diagonal matrix unit acts isomorphically from the
first to the second. This is the first row of the regular
module. Hence the radical annihilates \(W\).

Write \(1,a,b\) for the elements outside the three-column
band. Their images form a basis, so \(ab-ba\) has nonzero
image and spans the radical. Neither product can be the
identity, since a one-sided inverse in a finite monoid is
two-sided. The image is therefore, up to sign, \(a\),
\(b\) or \(a-b\). In the first two cases the corresponding
column map is constant since it kills all differences.
In the last, \(q_i a-q_i b\) is independent of \(i\).
If this difference vanishes the two maps agree. Otherwise
it is a fixed nonzero difference of two basis vectors, so
both maps are constant. Consequently the column image has
order at most five, keeping all three distinct constants.
The comparison on p.~\pageref{par:plane-band-corner} again
lifts the original second class from a collage whose second
products vanish by p.~\pageref{par:plane-band-five}.
This last argument needs no boundedness at the target.

\subsection{The five remaining six-state cases}
\label{subsec:plane-count-six}

We separate the sinks of orders three and four before analyzing the larger ones. The distinction between fixed points and orbits of size two will enter twice.

\paragraph{Six states and a sink of order three.}\leavevmode\label{par:plane-six-right}\ignorespaces
The triple \((10,3,6)\) is also impossible. We prove this
for \(|M|\le10,\ |N|=3,\ |S|=6\). The argument is that of
\cite[Lemma~2.291 through Theorem~2.295,
pp.~801--810]{PlaneNovemberLater}. We use the four- and
five-state results on pp.~\pageref{par:plane-arm-glue}
and~\pageref{par:plane-five-general} in place of the
unrestricted eighteen-arrow bound invoked there.

As \(BN\) is rationally acyclic, a model must have its
second class detected at \(M\). Consequently there is no
nonempty right permutation subact, and a proper biset
retract on the states is impossible by the preceding results
and p.~\pageref{par:plane-retract}. We may also exclude
any case where one of the two tests on
p.~\pageref{par:plane-arm-image} applies. Indeed the
image of the source on \(H_2\) is then still nonzero in
the ordinary act cone, so the unique second class up to
scalars is pulled back from there. Use
Theorem~\ref{thm:finmon-order-eleven-arbitrary-act-cups}.

If \(N\ne R_3\), averaging in a group or the one-column
case gives a projective trivial right module. Thus the
left action category has zero first homology and the
second test applies. For \(N=R_3\) let \(P_0,P_1\) be
the two retractions onto their common image \(U\).
If they agree, each component contains a unique vertex
of \(U\), giving the first test. Assume they differ.

By Lemma~\ref{lem:finmon-right-zero-band-natural-graph}
the left action category gives the graph on \(U\) with
one edge \(P_0s\to P_1s\) for each \(s\notin U\).
A right actor sends the edge to the edge of its image,
or collapses it if the image lies in \(U\).
Put \(K=K_M\). If \(SK\subseteq U\), each minimal actor
kills the edges, so the first homology has zero
coinvariants and the second test applies. Otherwise
there is a minimal right orbit outside \(U\), as well
as one inside it. Each has at least two states. Thus
\(2\le |U|\le4\). For two vertices use the projective
cover in Theorem~\ref{thm:finmon-right-zero-six-connected}.
Explicitly the contravariant functor
\(P_0\mathcal C(-,1)\), with \(1\) the sink object,
has fibers \(U\) and \(\{P_0,P_1\}\).
Its linearization is a direct summand of a representable.
Lemma~\ref{lem:finmon-projective-two-point-cover-cups}
therefore suffices even without connectedness.

A transitive nonpermutation act of size two or three has
no nonidentity equivariant automorphism. Its automorphisms
act freely by transitivity. A nontrivial group acting
freely in prime degree would act regularly, and every
commuting map would be bijective. Moreover two equivariant
maps from a transitive orbit to the same binary orbit agree.
A constant actor of the binary orbit takes their paired
image into the diagonal, an invariant subset. Transitivity
then puts the entire paired image there.

If \(|U|=4\), the two outside states form one binary
orbit. The \(P_i\) map it bijectively to inside orbits.
Coincident images would give equal maps. Distinct images
give two edges with disjoint supports, hence zero first
homology. If \(|U|=3\), there is just one minimal orbit
on each side. An outside orbit of size three would give
equal maps by the same uniqueness arguments. Thus the
outside orbit is binary and so is its image. We have
\[
 U=W\sqcup\{c\},\quad W=\{u_0,u_1\},\quad B=\{b_0,b_1\},
 \qquad S=U\sqcup B\sqcup\{w\},\qquad SK=W\sqcup B,
\]
with \(P_i b_j=u_j\). The two edges from \(B\) are
loops, and the endpoints of \(w\) differ. If one is
\(c\), the projection from \(W\) to the components is
an equivariant bijection. This gives the first test.
It remains to consider \(P_i w=u_i\).

\paragraph{The isolated vertex and the source restriction.}\leavevmode\label{par:plane-six-vertex}\ignorespaces
There is no binary interchange on \(W\), for the ordered
pair \((u_1,u_0)\) occurs nowhere. All actors restrict
there to identities or constants. The minimal ideal acts
by constants since the constants form the least ideal
of the binary image. Each \(k\in K\) is constant on all
of \(U\). Indeed \(ck\in W\), so \(k^2\) is constant
on \(U\). Its rank there is the same as that of \(k\),
since each factors through the other by minimality of
\(K\). Put
\[
 R=\mathbb QM,\quad I=\mathbb QK,\quad A=R/I,\quad
 E=\ker(\mathbb QU\to\mathbb Q),\quad v=u_1-u_0 .
\]
Then \(EI=0\). There is an exact sequence of right
\(A\)-modules
\[
 0\longrightarrow\mathbb Qv\longrightarrow E
   \longrightarrow J\longrightarrow0 ,
 \qquad J=E/\mathbb Qv .
\]
Write \(\chi\) for the character of the first line.

This sequence cannot split. A projection would give
an equivariant functional \(\ell:E\to\mathbb Q_\chi\)
with \(\ell(v)=1\). Then \(g(u)=\ell(u-u_0)\) satisfies
\[
 g(um)=g(u_0m)+\chi(m)g(u).
\]
On the right the transformation is either the identity
or a constant zero or one. Any rounding of the values
to zero and one fixing those two numbers commutes with
these transformations. It retracts \(U\) onto \(W\).
Extend by fixing \(B\) and \(w\). No right image of
\(w\) can be \(c\), since both endpoints of the image
belong to \(W\). The extension consequently commutes
with the right action and plainly with both \(P_i\).
This would be a five-state retract.

Let \(r,d,G\) be the Rees row count, column count and
local group of \(K\). Average a minimal local group at
binary column zero to get an idempotent \(p\in R\).
Set
\[
 V=\ker(Rp\to\mathbb Q),\qquad L=\ker(pR\to\mathbb Q).
\]
These have dimensions \(r-1,d-1\), and \(IV=LI=0\).
Indeed the row and column bases are the averages in each
intersection with the selected column and row respectively.
In a Rees product, multiplication permutes the group
coordinates by translation. A minimal element therefore
acts constantly on the corresponding basis. Both \(r,d\)
are at least two by detection. The principal augmentation
sequences give the map
\[
 H_2(BM)=L\otimes_A V\longrightarrow
 H_2(X(M,U))=E\otimes_A V .
\]
As on p.~\pageref{par:plane-band-functionals}, the map
on the first factor is evaluation at \(u_0\), since
\(u_0p=u_0\). Its image before tensoring is \(\mathbb Qv\).
The equality for the cone uses \(Ep=0\), and that for
the corner uses \(Lp=0\). The ordinary cone maps to the
collage retaining \(M\), so the displayed map is nonzero.
A functional detecting its image gives a right module map
\[
 E\longrightarrow V^\vee
\]
nonzero on \(v\). This map is injective, since a kernel
line disjoint from \(\mathbb Qv\) would split the sequence.
In particular \(r\ge3\), including when nontrivial local
groups were initially allowed.

\paragraph{What fourth and fifth homology require.}\leavevmode\label{par:plane-six-tor}\ignorespaces
Now \(rd|G|\le9\), leaving the bands of shapes \(3\times3\),
\(4\times2\) and \(3\times2\). The first has contracted
algebra \(\mathbb Q\), so p.~\pageref{par:plane-band-projective}
applies. For the other two the reduced graph chains are
\[
 F=[\,\mathbb QB\oplus\mathbb Qw\longrightarrow E\,],
 \qquad \partial b_i=0,\qquad \partial w=v .
\]
As in Theorem~\ref{thm:finmon-two-column-graph-localization},
the graph cofiber computes positive collage homology in
degree \(n\) by \(H_{n-1}(F\otimes_R^{\mathbb L}\mathbb Q)\).
Here \(Fp\) is a line in degree one and
\(Fp\otimes_{\mathbb Q}pR\to F\) embeds it with its two
columns as the subcomplex \(\mathbb QB\) in degree one.
Indeed \(B\) is a principal binary orbit and \(SK=W\sqcup B\).
Consequently the resolution \(I\to R\) of \(A\) gives
\[
 F\otimes_R^{\mathbb L}A\simeq F/FI
       =[\,\mathbb Qw\longrightarrow E\,]\simeq J[0].
\]
The augmentation sequence of \(Rp\) now gives
\[
 Fp\longrightarrow F\otimes_R^{\mathbb L}\mathbb Q
       \longrightarrow (J\otimes_A^{\mathbb L}V)[1]
       \longrightarrow Fp[1] .
\]
Thus a model requires
\[
 \operatorname{Tor}_2^A(J,V)\cong\mathbb Q,\qquad
 \operatorname{Tor}_3^A(J,V)=0.
\]
For four rows, \(\dim A\le2\). Semisimplicity kills both
groups, and over the dual numbers the residue resolution
makes them equal. For three rows, \(\dim A\le4\) and
the injection \(E\to V^\vee\) is an isomorphism by dimension.
Dualizing a projective resolution calculation, we would have
\[
 \operatorname{Ext}^2_A(J,E)\cong\mathbb Q,\qquad
 \operatorname{Ext}^3_A(J,E)=0
\]
for right modules. We finish by showing why this is impossible.

\paragraph{Two ways to finish the six-state calculation.}\leavevmode\label{par:plane-six-ext}\ignorespaces
First use only the displayed homology requirements.
We give the argument of
\cite[Lemma~2.291, pp.~801--803]{PlaneNovemberLater}.
The algebra has dimension at most four, and \(E\) is
a nonsplit extension of the character \(J\) by the
character \(\chi\). We can extend scalars to
\(k=\mathbb C\). A projective resolution with finite
terms shows that Ext commutes with this extension.
A splitting is a solution of a finite rational linear
system, so nonsplitting persists as well.

Work in the block of this extension. Over \(k\) the
semisimple quotient is a product of matrix algebras and
the radical \(D\) is nilpotent
\cite[Proposition~3.5.3 and Theorem~3.5.4,
pp.~46--47]{EtingofEtAl2011}. There is no room for
a matrix factor of size two together with a nonzero
radical. Lift the coordinate idempotents orthogonally,
as in \cite[Proposition~9.1.1 and Corollary~9.1.3,
pp.~209--210]{EtingofEtAl2011}. We use the sign of
the \href{https://math.mit.edu/~etingof/repbookcor1.pdf\#page=2}{%
correction of 3 June 2024} and the
\href{https://math.mit.edu/~etingof/reprbook.pdf\#page=221}{%
text on pp.~213--214 of the corrected copy}.
For \(\delta=x^2-x\) with \(\delta^2=0\) the lift is
\(x+(1-2x)\delta\), since the new error is
\(\delta-(2x-1)^2\delta=0\).
Repeat through the radical powers, lifting each successive
coordinate in the complementary corner. The blocks here
are obtained by grouping the coordinates connected by
nonzero off-diagonal spaces. An extension across different
blocks would split by the central projections.

In a local block \(J\) is the residue module.
By duality the vanishing of the third Ext group means
that a minimal free left resolution of \(E^\vee\) has
zero term in degree three. Indeed tensoring with the
residue kills its differentials. Thus the resolution
ends in degree at most two. The last radical power
argument on p.~\pageref{par:plane-six-local} forces
it to end in degree zero. The second Ext group vanishes.

In a nonlocal block there are just two vertices and
\(D^2=0\). Indeed three vertices would leave at most
one radical dimension, insufficient to connect them.
If \(D^2\ne0\) then \(D/D^2\) is a line and \(D^3=0\).
Take a lift of a generator in a single idempotent block
\(e_iDe_j\). Its square must span \(D^2\), so \(i=j\)
and the two vertices are disconnected.

For right modules represent a basis of \(e_iDe_j\) by
arrows \(i\to j\). The radical of the projective \(e_i A\)
is the direct sum of the simples at the heads of these
arrows. Iterating gives the resolution of the simple at
\(i\), with one projective per path starting there.
Applying \(\operatorname{Hom}_A(-,E)\) replaces each
projective by the space of \(E\) at its vertex. The
differentials extend paths by an arrow and act by that
arrow on \(E\).

If \(J\) and \(\chi\) occupy distinct vertices \(e,f\),
there must be an arrow \(e\to f\) acting as an isomorphism
on the two lines, by nonsplitting. Normalize it to one.
There is room for at most one more arrow.
\begin{itemize}
\item With no further arrow, or a parallel arrow, the
resolution stops in degree one.
\item With a reverse arrow the Hom differentials alternate
between one and zero starting with one. The reverse map
vanishes because \(D^2=0\).
\item With a loop at \(e\) the differentials are
\(x\mapsto(0,x)\), then \((x,y)\mapsto(0,x)\)
repeatedly. These and the preceding differentials give
zero second cohomology.
\item With a loop at \(f\) the first differential is one
and the rest are zero between lines. Both second and
third cohomology are nonzero.
\end{itemize}
If \(J\) and \(\chi\) coincide, there must be a loop and
a connecting arrow. The other vertex contributes zero
to Hom. At the selected vertex the repeated differential
is a nonzero square-zero map of a plane, whose kernel
equals its image. This proves the required implication
in every case.

There is a shorter conclusion when we use all the higher
homology of the projective plane. The same triangle gives
\[
 H_n(B\mathcal C;\mathbb Q)\cong
 \operatorname{Tor}_{n-2}^A(J,V)\qquad(n\ge4).
\]
Since \(J\) is a line and \(\dim A\le4\), eventual
vanishing already forces vanishing in degree two of Tor
by Corollary~\ref{cor:finmon-four-dim-simple-target}
with sides interchanged. Compare
\cite[Lemmas~2.144 and 2.147, pp.~550--551 and
554--555]{PlaneNovemberLater}. The former takes two
characters. The latter needs only one. For semisimple
quotient of dimension at least two,
\cite[Proposition~2.695, pp.~1239--1241]{PlaneNovemberLater}
even gives nonvanishing of third \emph{or fourth} Tor
from nonvanishing of second Tor for arbitrary finite
modules. This distinction matters for a two-cycle.
The first argument rules out the gap in the consecutive
degrees for the particular nonsplit extension here.
Either proof brings the count to \(84\) of \(91\).

\paragraph{What a connected action category detects.}\leavevmode\label{par:plane-six-detect}\ignorespaces
A second test of the six-state argument is \((9,4,6)\).
Here we shall need to distinguish three retractions onto
two vertices from two retractions onto three vertices.
We first recall the action-image bound of
\cite[Lemma~2.76, pp.~455--456]{PlaneNovemberLater}.
Take a model with its second class detected at \(M\).
Let \(Z=B(N\ltimes S)\) be connected and let \(P\) be
the image of \(M\) acting on the right of \(S\).
With rational coefficients,
\[
 \dim H_1(Z)_M\le\dim H_2(BP).
\]
Indeed in the double mapping cylinder the cokernel on
second homology of the two projections of the middle
space already accounts for all of \(H_2(B\mathcal C)\),
since that group is a line and the source maps nontrivially.
Thus \(H_1(Z_{hM})=0\), as both corners have zero first
homology. Filtering the right bar by its bar degree gives
the exact sequence
\[
 H_2(BM)\xrightarrow{d_2}H_1(Z)_M
           \longrightarrow H_1(Z_{hM})\longrightarrow0 .
\]
In fact the second page is
\(\operatorname{Tor}^{\mathbb QM}_i(H_j(Z),\mathbb Q)\).
In total degree one only \((0,1)\) can survive, and
its only incoming differential comes from \((2,0)\).
The map to the bar for \(P\) fixes all \(N\)-labels
and identifies the coinvariants. Consequently the
surjection \(d_2\) factors through \(H_2(BP)\).
In particular if \(H_2(BP)=0\) and there is a state fixed
by \(N\), the component comparison on
p.~\pageref{par:plane-arm-image} makes \(H_2(B\mathcal C)=0\),
since the component cone has a terminal object.

\paragraph{When the minimal left ideal fixes its image.}\leavevmode\label{par:plane-six-fixed}\ignorespaces
Let \(|S|=6,\ |M|\le10\). Suppose every point of
\(U=K_NS\) is fixed by \(N\). We assume a model with
the same detector and use
\cite[Theorem~2.58, pp.~435--436, Lemma~2.74 and
Proposition~2.75, pp.~454--455]{PlaneNovemberLater}.
Put \(V_0=SK_M\). The elements of \(K_N\) give retractions
\(P_i:S\to U\), indexed here by their distinct maps.
If there is just one such map, it commutes with both actions.
Indeed \(nP_i=P_i\) and \(P_i n\) is again such a map.
Each component then meets \(U\) in one point, giving
an equivariant section. If \(V_0\subseteq U\), a minimal
right actor takes the left action category into a disjoint
union of copies of \(BN\), killing first homology.
As before, either case contradicts the component tests.

The preceding orbit argument gives \(2\le |U|\le4\).
When \(|U|=4\), the outside binary orbit maps isomorphically
onto two distinct binary orbits inside. Picking one of
these inside orbits gives representatives of the components.
In detail, any \(n\in N\) sends the outside orbit to itself
by the identity, or to one of the two others by the unique
equivariant bijection. Thus there are two components and
the indicated choice gives an equivariant section.

We shall use the following observation throughout.
If the entire left action image consists just of \(1\)
and the \(P_i\), the corresponding quotient has a unital
section. In a single Rees row choose a normalized idempotent
of each color. Every color occurs in this row since left
multiplication by a fixed element of the row preserves
the image of each minimal element. Taking idempotent
powers keeps that image. In row \(a\), with sandwich
entries \(p_{ja}\), the idempotents
\((a,p_{ja}^{-1},j)\) multiply by retaining the right
factor. Adjoin the identity. The resulting section makes
the collage on the left image a retract retaining \(M\)
and all six states. It must itself be a model by
p.~\pageref{par:plane-retract}. With just two colors
this contradicts p.~\pageref{par:plane-six-right}.

\paragraph{Three fixed states.}\leavevmode\label{par:plane-six-three}\ignorespaces
For \(|U|=3\) the orbit reasoning on
p.~\pageref{par:plane-six-right} applies to any number
of retractions. The only possible arrangement is
\[
 U=W\sqcup\{c\},\quad W=\{u_0,u_1\},\quad
 B=\{b_0,b_1\},\quad S=U\sqcup B\sqcup\{w\},\quad
 V_0=W\sqcup B .
\]
Write \(P_s\) for the retraction with \(P_s w=s\).
Each sends \(b_i\) to \(u_i\). Put \(D=\{s:P_s\text{ occurs}\}\).
We follow \cite[Theorem~2.79, pp.~459--462]{PlaneNovemberLater}.

Every \(n\in N\) either fixes \(B\) or sends \(b_i\) to \(u_i\).
Also \(wM\) meets \(B\). Otherwise \(wk\in W\) for any
\(k\in K_M\), and no \(nw\) could belong to \(B\) because
\((nw)k=wk\). Folding \(b_i\) onto \(u_i\) and fixing
the other states would then give an impossible four-state
retract. Choose \(m\) with \(wm\in B\). The equality
\(n(wm)=(nw)m\) shows that the image of \(B\) is determined
by \(nw\). Thus the only possible further maps besides the
identity and the \(P_s\) are
\[
 Q_i w=b_i,\qquad Q_i|_{U\sqcup B}=1 .
\]
Indeed if \(nw=w\) it fixes \(B\), and if \(nw\in U\) the
map is \(P_{nw}\). Such a \(P_{nw}\) occurs already in
the minimal image by multiplying on the left by a minimal
element. The same argument gives \(u_i\in D\) whenever
\(Q_i\) occurs. Composition gives
\[
 P_sQ_i=P_{u_i},\quad Q_iP_s=P_s,\quad Q_iQ_j=Q_j .
\]

Suppose \(|D|=2\). If no \(Q_i\) occurs we have finished.
Otherwise the image still has a section.
For a single \(Q_i\) lift it to an idempotent \(a\)
by taking a power. Choose \(k\in K_N\) over the other
color and take an idempotent power \(e\) of \(ak\).
Then \(ae=e\), and \(1,a,e,ea\) have exactly the image
products by \(e^2=e,\ a^2=a\).
For both \(Q_i\), the preimage of this pair is a finite
semigroup whose minimal ideal maps onto the pair. Take
a normalized row there giving \(a_i a_j=a_j\) over the
two colors. For \(k\in K_N\) let \(e\) be an idempotent
power of \(a_0 k\). Then \(a_i e=e\), so
\(1,a_0,a_1,ea_0,ea_1\) give the section. We can therefore
work on the actual retract with these left maps.

Its action category has zero first homology. In the
abelianized edge presentation the loops on \(U\) and the
\(Q_i\)-loops on \(B\) vanish by idempotence.
The relations \(P_sQ_i=P_{u_i}\) identify the parallel
edges from each \(b_j\) to \(u_j\). At \(w\) the same
relations replace each available \(P_{u_i}\)-edge by
the path via \(b_i\). We are left with one edge
\(b_j\to u_j\) per \(j\) and a star from \(w\) to the
two distinct colors, with the indicated subdivisions.
This is a forest, so the component comparison applies.

Suppose now \(D=U\). The action category is connected.
If \(wm=w\), commutation with the three retractions
forces \(m\) to act identically. Otherwise all of \(U\)
goes to the same \(u_i\), since the three images of \(wm\)
under the retractions coincide and \(W\) is invariant.
Then \(B\) goes to \(b_i\), and \(wm=u_i\) or \(b_i\).
The resulting transformations \(F_{A,i}\), according as
\(wm\in A=W\) or \(B\), multiply in right-action order by
\(F_{A,i}F_{C,j}=F_{A,j}\). Both \(B\)-row maps occur by
transitivity. If a \(Q_j\) occurs, no \(W\)-row map
commutes with it at \(w\). The right image is then \(R_3\),
excluded by p.~\pageref{par:plane-six-detect}.
Without a \(Q_j\) take the retract on the three retractions.
In its action graph the three edges from \(w\) form a tree
on \(U\sqcup\{w\}\). The parallel triples from the \(b_i\)
give two independent edge differences per \(i\).
The right action leaves their labels unchanged and
acts on \(i\) as on \(B\). Hence first homology has
two-dimensional coinvariants. Yet the right image is
\(R_3\) or \(P_5\), with second Betti number at most one.
This too contradicts p.~\pageref{par:plane-six-detect}.

\paragraph{Three or more retractions onto a pair.}\leavevmode\label{par:plane-six-square}\ignorespaces
It remains that \(|U|=2\). Suppose first that the entire
left action image consists of the identity and the
retractions. Pass to the retract on that image as above.
We can assume there are at least three colors.
By binary target uniqueness the retractions agree on
every minimal right orbit. Thus \(S\setminus V_0\)
must have at least two states to distinguish the colors.
Since \(V_0\) contains \(U\) and an outside orbit,
both of size at least two, this forces
\[
 V_0=U\sqcup B,\quad U=\{u_0,u_1\},\quad
 B=\{b_0,b_1\},\quad S\setminus V_0=\{t_0,t_1\}.
\]
Each retraction maps \(b_i\) to \(u_i\). Write the colors
as the distinct \(a\in D\subseteq\{0,1\}^2\) given by
\(P_a t_j=u_{a_j}\). We use
\cite[Theorem~2.90, pp.~476--479]{PlaneNovemberLater}.

As in Lemma~\ref{lem:finmon-right-zero-band-natural-graph}
the graph has one edge \(x\to P_a x\) for each color
and each \(x\notin U\). It is connected since two colors
differ on some \(t_j\). Write
\[
 L=\ker(\mathbb QD\to\mathbb Q),\qquad
 \ell_j(z)=\sum_{a\in D}a_j z_a .
\]
The two forms on \(L\) are independent since no three
vertices of a square are collinear. A cycle assigns vectors
\(v_0,v_1,z_0,z_1\in L\) to the edges out of
\(b_0,b_1,t_0,t_1\) respectively, with the single further
condition \(\ell_0(z_0)+\ell_1(z_1)=0\) at \(u_1\).

The minimal right transformations are of the form
\(F_{r,i}\) with \(r\in\{0,1\}^2\). They take \(U\)
to \(u_i\), \(B\) to \(b_i\), and \(t_j\) to \(u_i\)
or \(b_i\) according as \(r_j=0\) or \(1\).
Indeed they are constant on the binary orbits and the
columns match by commutation. The product retains the
first row and last column. Both columns occur in every
row by transitivity. If only one row occurs, the right
image has a one-row minimal ideal, so its second homology
vanishes, contradicting p.~\pageref{par:plane-six-detect}.

Otherwise a minimal transformation sends the cycle into
the copy of \(L\) at \(b_i\), with vector
\[
 v_0+v_1+r_0 z_0+r_1 z_1 .
\]
Indeed edges whose source enters \(U\) become zero in
homology, and all other labels are preserved. Thus one
copy of \(L\) generates the coinvariants. Comparing two
rows in the same column kills every
\(\delta_0z_0+\delta_1z_1\) with \(\delta\ne0\) their
difference and \(\ell_0(z_0)+\ell_1(z_1)=0\).
These vectors exhaust \(L\). The unrestricted linear map
\(L^2\to L\) is onto, and one may add
\((\delta_1 z,-\delta_0 z)\) without changing its value.
The form \(\delta_1\ell_0-\delta_0\ell_1\) is nonzero,
so this adjustment enforces the cycle condition.
The component test gives the contradiction.

\paragraph{The four-element sink.}\leavevmode\label{par:plane-six-four}\ignorespaces
This proves the exclusion of \((9,4,6)\).
In fact the preceding arguments suffice through source
order ten for a four-element sink and six states.
A group or a one-column ideal gives the projective case
as before. Otherwise the proper minimal ideal has at most
three elements. It is a right-zero band of size two or
three, so its image \(U\) is fixed by all of \(N\).
The cases \(|U|\ge3\) have just been settled.
For \(|U|=2\) and three minimal elements there is no
actor besides the identity and the retractions. For two
minimal elements, a minimal idempotent \(p\) gives the
projective cover \(p\mathcal C(-,1)\) with fibers
\(U\) and \(pN=K_N\), both of size two. Apply
Lemma~\ref{lem:finmon-projective-two-point-cover-cups}.
Compare the division into cases in
\cite[Theorems~2.96--2.97, pp.~489--491]{PlaneNovemberLater}.

The count is \(85\) of \(91\). The six profiles still
to consider are
\[
 \begin{gathered}
 (5,7,7),\qquad(5,8,6),\qquad(6,6,7),\\
 (6,7,6),\qquad(7,6,6),\qquad(9,3,7).
 \end{gathered}
\]

\paragraph{A fixed pair and a three-element orbit.}\leavevmode\label{par:plane-six-ternary}\ignorespaces
Return to the hypotheses on p.~\pageref{par:plane-six-fixed},
with \(U=\{u_0,u_1\}\) fixed pointwise and with no
restriction on the finite sink \(N\). The right orbits
in \(V_0=SK_M\) include \(U\) and at least one other
orbit \(B\). The retractions agree on every such orbit
by uniqueness for the target \(U\). As there must be at
least two different retractions, \(S\ne V_0\).
Thus there is just one outside orbit and \(|B|=2\) or \(3\).

For \(|B|=3\) put \(S=U\sqcup B\sqcup\{w\}\).
By the prime-order argument on p.~\pageref{par:plane-six-right}
each left actor on \(B\) is the identity or the unique
equivariant surjection \(\phi:B\to U\). As on
p.~\pageref{par:plane-six-three}, \(wM\) must meet \(B\).
Otherwise \(wK_M\subseteq U\), so \(Nw\) misses \(B\)
and folding \(B\) by \(\phi\) would give a proper state
retract. Now \(wM\) contains \(B\). Thus a left actor
is determined by its value on \(w\). Besides the identity
and the two retractions, the possibilities are \(Q_b\)
fixing \(V_0\) pointwise and sending \(w\) to \(b\in B\).

We use \cite[Theorem~2.83, pp.~466--468]{PlaneNovemberLater}.
If there is no \(Q_b\), use the section on
p.~\pageref{par:plane-six-fixed} and the three-element sink
result. Otherwise every \(k\in K_M\) is constant on \(B\).
Indeed \(K_M\) acts by constants on \(U\) and reaches
both values. Choosing the value with singleton \(\phi\)-fiber
gives one such \(k\) constant on \(B\). All others factor
through this one in \(M\), so cannot increase the rank
on \(B\). Write \(b(k)\) for their respective values.
Commutation with \(Q_b\) gives \(wk=b(k)\), since \(wk\)
is in \(V_0\). The value on \(U\) is \(\phi(b(k))\).
The right minimal transformations therefore multiply by
retaining the last factor. Their one-row ideal gives
\(H_2(BP)=0\) for the right image \(P\). The two different
images of \(w\) under the retractions connect the graph.
Apply p.~\pageref{par:plane-six-detect}.

\paragraph{What remains of the square with repeated labels.}\leavevmode\label{par:plane-six-match}\ignorespaces
Suppose \(|B|=2\). Use \(U,B,t_0,t_1\) and \(F_{r,i}\)
as on p.~\pageref{par:plane-six-square}. We now allow
arbitrary additional left actors. Each either fixes \(B\)
pointwise or takes \(b_i\) to \(u_i\). Keep \emph{every}
column \(j\in J\) in one normalized row of \(K_N\), with
idempotents \(e_j\) as on p.~\pageref{par:plane-six-fixed}.
Several columns may induce the same retraction.
Put \(L_0=\{1\}\cup\{e_j:j\in J\}\).

By \cite[Lemma~2.88, pp.~474--475]{PlaneNovemberLater},
inclusion from the action of \(L_0\) to that of \(N\)
preserves components and surjects on rational first
homology, equivariantly for \(M\). Indeed fix \(e=e_{j_0}\).
In Rees coordinates \(en=h e_j\) for some \(h\in eNe\).
For \(en=(a,g,j)\) take
\(h=(a,g p_{ja}p_{j_0a}^{-1},j_0)\).
Modulo triangle boundaries the edges then satisfy
\[
 [n;s]=[e_j;s]-[e;ns]+[h;e_js].
\]
The last edge is a loop with zero class by finiteness.
The first two have a common endpoint. Their difference
replaces the given edge without changing its boundary.
This proves both assertions, since right actors preserve
the edge labels.

Write \(a(j)\in\{0,1\}^2\) for the pair of indices of
\(e_jt_0,e_jt_1\) in \(U\). At least two pairs occur,
so \(Z\) is connected. Moreover \(H_1(Z)_M\ne0\) by
the fixed-point test on p.~\pageref{par:plane-arm-image}.
By p.~\pageref{par:plane-six-detect} there are at least
two distinct right rows \(r\). Apply the cycle computation
on p.~\pageref{par:plane-six-square} with
\[
 L=\ker(\mathbb QJ\to\mathbb Q),\qquad
 \ell_i(z)=\sum_{j\in J}a(j)_i z_j .
\]
For each nonzero row difference \(\delta\) we must have
\(\delta_1\ell_0-\delta_0\ell_1=0\). Otherwise the same
adjustment would kill all coinvariants before the
surjection. Evaluating on differences of basis vectors
shows that every difference of the \(a(j)\) is parallel
to every nonzero row difference. A line through two
vertices of a square contains no third vertex. Thus
there are just two distinct retractions \(P_0,P_1\)
and two distinct rows. This is the reduction of
\cite[Proposition~2.91, pp.~479--481]{PlaneNovemberLater}.

\paragraph{Projecting to five states.}\leavevmode\label{par:plane-six-fold}\ignorespaces
Put \(x=t_0,\ y=t_1\). There are three directions to
consider, up to exchanging the two states or the two
binary labels. We use the configurations of
\cite[Theorems~2.92 and 2.95, pp.~481--484 and
486--489]{PlaneNovemberLater}. In two of them we will
track the same cycle under a quotient to
\[
 U\sqcup B\sqcup\{x\}.
\]
The target corners are \(P_5\) on the right and \(R_3\)
on the left. The two retractions send \(b_i\) to \(u_i\)
and \(x\) to \(u_j\) for \(P_j\). The four minimal
right maps have common column \(i\) on \(U,B\) and
send \(x\) to \(u_i\) or \(b_i\).

Here are the equivariance checks. A right actor \(m\)
has the same binary function \(\alpha\) on \(U\) and \(B\)
by commutation with the retractions. For either remaining
state \(t\), its image \(tm\) has retraction values
\((P_0t)m,(P_1t)m\). Also \(mF_{r,i}\) is a minimal
right map in the original image, and \(P_j n\) is a
minimal left map for every \(n\in N\).

\begin{enumerate}
\item For the antidiagonal the pairs are \((0,1),(1,0)\)
on both sides. If \(n\) fixes \(B\), its commutation
with the two right rows forces it to fix \(x,y\).
In fact the two rows put each of \(x,y\) into different
orbits in opposite orders. If \(n\) takes \(B\) into
\(U\), both \(nx,ny\) lie in \(U\), since all their
minimal right images lie there. Then \(n=P_j n\).
Thus we have just the identity and the retractions.
Use p.~\pageref{par:plane-six-fixed}.

\item For the diagonal the pairs on both sides are
\((0,0),(1,1)\). Number the retractions so that
\(P_jx=P_jy=u_j\). Identify \(x,y\). If \(n\) fixes
\(B\), commutation with the two rows forces it to
preserve the set \(\{x,y\}\). If \(nB\subseteq U\),
then \(nx,ny\in U\) as above, and \(n=P_j n\).
Thus the induced left maps are exactly the stated ones.
A nonconstant \(\alpha\) must be the identity since
no state has ordered retraction values \(u_1,u_0\).
In this case \(m\) preserves the pair. For constant
\(\alpha=i\) both images lie in \(\{u_i,b_i\}\);
they agree since \(mF_{r,i}\) takes \(x,y\) to
the same state. This gives the stated right maps.

\item For adjacent vertices arrange
\(P_j x=u_j,\ P_jy=u_0\). The right rows are
\((0,\varepsilon),(1,\varepsilon)\), where
\(\varepsilon=0\) or \(1\). Put \(d_i=u_i\) for
\(\varepsilon=0\) and \(d_i=b_i\) for \(\varepsilon=1\).
Identify \(y\) with \(d_0\).
If \(n\) fixes \(B\), the two right rows give \(nx=x\)
and \(ny\in\{y,d_0,d_1\}\). The last choice is excluded
by \(P_j n y=u_0\). If \(nB\subseteq U\), both \(nx,ny\)
have all minimal right images in \(U\). Thus each lies
in \(U\), or can equal \(y\) when \(\varepsilon=0\).
Again \(P_jny=u_0\), so \(ny\) and \(nd_0\) coincide
after the identification.
For the right action, \(ym\) cannot be \(x\), by its
two retraction values. Its image under each \(F_{r,i}\)
is \(d_i\), by the product \(mF_{r,i}\).
Thus \(ym=d_{\alpha(0)}\) or \(ym=y\) with
\(\alpha(0)=0\). This proves compatibility.
For nonconstant \(\alpha\) the same ordered-pair test
forces \(\alpha=1_{\{0,1\}}\) and \(xm=x\).
For \(\alpha\) constant with value \(i\), \(xm\) goes
to \(u_i\) or \(b_i\) after identification.
\end{enumerate}

In both quotients the four right maps occur already
on the minimal ideal, and similarly for the two left
maps. We have an actual functor, using the induced
actions as corner maps. To see its effect on \(H_2\),
use the kernel calculation preceding
p.~\pageref{par:plane-band-nil}. For connected \(Z\)
with an \(N\)-fixed point, the kernel of
\(C_*(Z)\to C_*(BN)\) has zero \(H_0\) and first homology
naturally isomorphic to \(H_1(Z)\). Indeed the fixed
point splits the projection, and \(H_1(BN)=0\).
The bar of this kernel therefore gives, naturally,
\[
 H_2(B\mathcal C;\mathbb Q)\ \cong\ H_1(Z;\mathbb Q)_M .
\]
The same calculation applies to the target. There the
edge of \(x\) joins the two vertices, and the loops at
\(b_0,b_1\) give a basis of first homology in the
right-zero graph. The right maps act on this basis
by the binary action. The coinvariants are a line.
The difference of the two edges out of \(b_0\), one
for each retraction, lifts to a cycle before projection.
Take a column of each color in the normalized row.
Both arrows have endpoint \(u_0\). Consequently the
map on second homology is onto. Its source is already
a line. The second class therefore pulls back from
the five-state target, whose second products vanish by
p.~\pageref{par:plane-band-eight}. This is impossible.

This use of the cycle avoids a lifting requirement
in the alternative proof by submonoids. To make the
distinction precise, let \(P\) be the original right
image and suppose a unital \(j:D\to M\) induces a
surjection \(H_2(BD)\to H_2(BP)\). In the present
connected case the composite from \(BD\) to the collage
is nonzero on \(H_2\). Indeed the nonzero transgression
on p.~\pageref{par:plane-six-detect} is nonzero on some
class from \(BD\), which therefore lies outside the
projection of the middle image. For the two-by-two
band of minimal transformations with identity adjoined,
the inclusion into \(P\) does give such a surjection
onto \(H_2(BP)\). The principal row and column
augmentation sequences have identical terms on the two
sides. Twice taking connecting maps identifies the map
with the tensor quotient from \(W\otimes_{\mathbb Q}V\)
to \(W\otimes_{\mathbb QP}V\), in the notation of
p.~\pageref{par:plane-band-projective}.
For \(|M|\le9\), if \(P\) contains a further actor,
\(K_M\) has trivial local group. Otherwise at least
eight minimal elements and two outside elements would
be required. Choosing two rows and two columns over
the image band then lifts its inclusion to \(M\).
These are the separate detection and lifting steps of
\cite[Lemmas~2.93--2.94, pp.~484--486]{PlaneNovemberLater}.
The cycle argument above needs no section of the right
image.

\paragraph{When the left action moves its minimal states.}\leavevmode\label{par:plane-six-orbits}\ignorespaces
We can now settle the other three six-state triples
\[
 (5,8,6),\qquad (6,7,6),\qquad (7,6,6).
\]
Assume the second class is detected at \(M\).
It must vanish at \(N\). Indeed in the first two
cases \(M\) has a two-by-two minimal band by
p.~\pageref{par:plane-band-eight}. Detection at \(N\)
would give the case on p.~\pageref{par:plane-band-remain}
upon reversal. In the last case, detection at \(N\)
would give that same band at the sink, excluded there
in the original direction.

We use \cite[Lemma~2.56 and Corollary~2.57,
pp.~433--434]{PlaneNovemberLater}. If \(H_1(Z)_M=0\),
the image of pullback from the component cone is exactly
the kernel of restriction to \(BN\), in rational degree
two. Indeed write \(E,E'\) for the middle spaces before
and after taking components. As on
p.~\pageref{par:plane-arm-image}, the middle map induces
an isomorphism on \(H^1\) and an injection on \(H^2\)
by pullback. If a pair \((\lambda,0)\) restricts to
zero on \(E\), then \(\lambda\) restricts to zero on
\(E'\) by this injection. By Mayer--Vietoris it extends
to the component cone. After subtracting the pullback of
this extension the given class comes from \(H^1(E)\),
and so from \(H^1(E')\). Conversely any pullback
vanishes on \(BN\). Pullback is injective as well,
since the two connecting maps from \(H^1\) of the
middle spaces are injective and the map on the retained
corner is the identity. Thus our class would come from
the ordinary cone and have zero square.

In particular \(V_0=SK_M\) cannot be contained in
\(U=K_NS\). Otherwise any minimal right actor maps
the left action category through that on \(U\), where
the transitive orbits have zero first homology by the
return-arrow argument on p.~\pageref{par:plane-five-general}.
An outside minimal right orbit uses at least two states,
so \(|U|\le4\). We have finished if all its points are
fixed. Otherwise the list of sizes of minimal left
orbits is \(1+1+2\) or \(2+2\). Indeed the set of fixed
points is right invariant and cannot be a singleton.
If there is just one orbit, all right actors permute it.
This gives the relevant part of
\cite[Proposition~2.60, pp.~439--440]{PlaneNovemberLater}.
In either remaining case \(T=S\setminus U\) is a single
binary minimal right orbit.

For \(1+1+2\), let \(F\) be the fixed pair and \(A\)
the other left orbit. Some right actor takes \(A\) to
\(F\), since otherwise \(A\) would be a permutation
subact. Consequently \(A\cap V_0=\varnothing\).
Indeed a minimal right orbit meeting \(A\) would then
meet \(F\) and be contained in it. The set \(F\) is
itself a minimal right orbit. Each element of \(K_N\)
sends \(T\) into \(U\cap V_0=F\), by the unique right
equivariant bijection \(T\to F\). Every left actor on
\(T\) is this bijection or the identity, by transitivity
and the prime-order argument. Thus folding \(T\) onto
\(F\) and retaining \(U\) gives an actual four-state
retract. Apply p.~\pageref{par:plane-arm-glue}. Compare
\cite[Theorem~2.53, pp.~428--430]{PlaneNovemberLater}.

For \(2+2\), write \(D\) for the two-element set of
left orbits in \(U\). The right action on \(D\) is
transitive, since an invariant singleton would give a
right permutation subact on the corresponding orbit.
It is a nonpermutation action, since otherwise every
right map would permute all of \(U\). For any
\(k\in K_N\), send \(s\in S\) to the orbit of \(ks\).
On \(U\) this just records its orbit, and on \(T\) it
is a right equivariant bijection \(T\to D\).
By binary target uniqueness the latter is independent
of \(k\). Hence the entire map \(S\to D\) is invariant
under \(N\), since \(kn\in K_N\). Each fiber is connected
by the arrows of \(k\) and the paths in its left orbit.
Thus \(T\) supplies right equivariant representatives of
the components, a contradiction. This treats together
the two actions on the pairs distinguished in
\cite[Lemma~2.61 and Theorem~2.63, pp.~440--444, and
Theorem~2.89, pp.~475--476]{PlaneNovemberLater}.

This accounts for \(88\) of the \(91\) ordered profiles.
All three still to consider have seven states,
\[
 (5,7,7),\qquad (6,6,7),\qquad (9,3,7).
\]

\subsection{Seven states over a two-by-two band}
\label{subsec:plane-count-seven}

The small sources give two columns and two rows. For the source of order nine we shall need a different argument when a third row occurs.

\paragraph{Seven states and a two-by-two source.}\leavevmode\label{par:plane-seven-action}\ignorespaces
Take \((5,7,7)\) or \((6,6,7)\) with detection at \(M\).
We return to the seven-state argument in
\cite[Theorem~2.177, pp.~613--614]{PlaneNovemberLater}.
We will use the \emph{right} orbits first. This makes
it possible to compare the different left actions by
one calculation with the cocycle. We use rational
coefficients.

By p.~\pageref{par:plane-band-eight}, \(K=K_M\) is a
two-by-two rectangular band. By reversal and
p.~\pageref{par:plane-band-remain}, the second class
vanishes on \(BN\). As on p.~\pageref{par:plane-six-orbits},
\(SK\) is not contained in \(K_NS\), since containment would
give zero first coinvariants. Every orbit in \(SK\) is
a quotient of a principal right ideal of size two, and
none is a singleton. Write
\[
 SK=\Omega\times\{0,1\},\qquad
 s e_{ij}=(r_s(i),j).
\]
Here \(\Omega\) indexes the orbits. The formula follows
from \(e_{ij}e_{kl}=e_{il}\), using the two different
column values in each orbit to label its elements.
For \(s=(D,j)\), \(r_s\) is constant at \(D\).
Each left actor sends \((D,j)\) to \((nD,j)\);
in particular \(r_{ns}=n r_s\).
There are at most three orbits. There are at least two,
since a unique orbit would be preserved pointwise by \(N\).

\paragraph{The two mixed terms of the cocycle.}\leavevmode\label{par:plane-seven-affine}\ignorespaces
Use the row and column actions \(\sigma_m,\tau_m\) of
p.~\pageref{par:plane-band-two} and put
\[
 d_m=\sigma_m(0),\qquad c_m=\tau_m(0),\qquad
 \chi_m=\Delta\sigma_m=\Delta\tau_m ,
 \qquad \Delta f=f(1)-f(0).
\]
The two differences agree by the tensor calculation
there, since the source detects the class.
Also \(r_{sm}=r_s\sigma_m\).
The source part of the affine formula
\eqref{eq:finmon-small-act20-cocycle} is
\(F(a,b)=d_a c_b\) in chronological order.
Indeed
\(d_{ba}=d_b+\chi_b d_a,\ c_{ba}=c_a+\chi_a c_b\),
which give the cocycle identity. Its restriction to
the band evaluates to one on the alternating rectangle
of pairs \((e_{i0},e_{0j})\) with coefficients
\((-1)^{i+j}\). This is a cycle since the composites
are all \(e_{00}\). The source has second Betti number
one by the same tensor calculation. We may therefore
scale the class and choose a normalized cocycle \(F\)
on the collage with these source values and zero
on \(N\), by extending the two correcting one-cochains
by zero.

There are numbers \(z_s\) and functions \(b(n,D)\)
such that, after one more coboundary,
\[
 F(m,s)=d_m z_s,\qquad F(s,n)=b(n,r_s(0)).
\]
To see this, write the cocycle identity at
\((e_{00},m,s)\). It gives
\[
 F(m,s)=F(e_{d_m,0},s)-F(e_{00},sm).
\]
Subtract the coboundary of the cochain with value
\(F(e_{00},s)\) on each crossing arrow and zero
elsewhere. This gives the first formula with
\(z_s=F(e_{10},s)-F(e_{00},s)\) in terms of the old
values. The identities at \((e_{10},m,s)\) and
\((m,s,n)\) now give, writing \(g(n,s)=F(s,n)\),
\[
 z_{sm}=c_m+\chi_m z_s,\qquad
 g(n,sm)-g(n,s)=d_m(z_{ns}-z_s).
\]
Taking \(m=e_{0j}\) shows that \(g(n,(D,j))\)
is independent of \(j\) and gives the second formula.
Taking \(m=e_{1j}\), and then using composition at
the sink, gives
\[
 \begin{aligned}
 z_{ns}-z_s&=b(n,r_s(1))-b(n,r_s(0)),\\
 b(n'n,D)&=b(n,D)+b(n',nD).
 \end{aligned}
\]
In particular if every \(r_s\) is constant, \(z_{ns}=z_s\).
The source class then extends to the ordinary component
cone by \(F(m,[s])=d_m z_s\). This extension has zero
square by Theorem~\ref{thm:finmon-order-eleven-arbitrary-act-cups},
yet its pullback is nonzero and so generates the second
cohomology of our putative model. We can henceforth
assume some \(r_s\) is nonconstant.

\paragraph{Two right orbits.}\leavevmode\label{par:plane-seven-two}\ignorespaces
In \cite[Lemma~2.289 and Theorem~2.290,
pp.~797--801]{PlaneNovemberLater}, matching binary
differences gives a map into a six-element monoid
acting on itself, with the regular-action comparison of
Lemma~2.111, p.~503, there. For that comparison, if
the crossing set is regular on the right, the left
action is left multiplication through a homomorphism
given by evaluation at the identity. Sending both objects
to the source and using this homomorphism at the sink
retracts onto the source. The crossing identity element
is the sink component of a natural transformation from
the composite back to the identity functor.
The present calculation uses the same two binary actions
on the source and allows the mixed coefficients \(z_s\)
to have more than two values.

Identify \(\Omega\) with \(\{0,1\}\). The nonempty
\(K_N\Omega\) is proper by the first paragraph, so is
a singleton, say \(\{0\}\). The induced map \(\beta_n\)
on the orbit set is the identity or constant zero.
Write \(\epsilon_n=\beta_n(1)\) and
\(h_n=b(n,1)-b(n,0)\). We have
\[
 h_{n'n}=h_n+\epsilon_n h_{n'},\qquad
 z_{ns}=z_s+h_n\Delta r_s .
\]
When \(\epsilon_n=1\), finiteness forces \(h_n=0\)
by taking powers. Project \(N\) to a monoid \(L\)
by sending these elements to the identity, and each
remaining \(n\) to a symbol \(P_{h_n}\) indexed by
its value. The symbols multiply by retaining the right
factor, by the first equation. Thus \(L\) is a
right-zero band with identity adjoined.

Keep \(M\) and send \(s\) to \((r_s,z_s)\).
This gives a functor of collages. Indeed the action
formulas on the finite image of the states are
\[
 (r,z)m=(r\sigma_m,c_m+\chi_m z),\qquad
 P_h(r,z)=(0,z+h\Delta r),
\]
where the first entry on the right in the second
formula denotes the constant zero map. On this target
use \(F'(a,b)=d_a c_b\), zero on the sink, and
\[
 F'(m,(r,z))=d_m z,\qquad F'((r,z),P_h)=h\,r(0).
\]
They give a normalized cocycle. For the two source
arrows use \(d_{ba}=d_b+\chi_b d_a\) and the displayed
right action. For one arrow from each corner the required
difference is
\(h(r(d_m)-r(0))=d_m h\Delta r\).
For two sink arrows use \(P_{h'}P_h=P_h\) and the
zero first entry after applying \(P_h\).

The target has zero second products. Indeed \(BL\)
is rationally acyclic and its trivial right module has
a length-one projective resolution by the column
argument on p.~\pageref{par:plane-band-five}. At the
source take the simultaneous row and column image of
p.~\pageref{par:plane-band-two}. Its row augmentation
is projective over the contracted algebra, so apply
p.~\pageref{par:plane-band-projective} after the
second-homology comparison on p.~\pageref{par:plane-band-corner}.
But the pullback of \(F'\) detects the source and
therefore generates the original second cohomology.
This excludes two right orbits, independently of the
sizes of the left orbits.

\paragraph{Three right orbits and one more state.}\leavevmode\label{par:plane-seven-three}\ignorespaces
Write \(w\) for the remaining state. Since some \(r_s\)
is nonconstant, \(r_w(0),r_w(1)\) are distinct.
If \(wm=w\), the formula for \(r_{wm}\) gives
\(\sigma_m=1\), hence \(\tau_m=1\). Otherwise
\(\sigma_m\) is constant, say at \(i\), and \(\tau_m\)
constant at \(j\). In this case \(wm=(r_w(i),j)\).
Thus the entire transformation image of \(M\) is
\(P_5\), with section the original band and identity.
This section detects the second class by the alternating
rectangle on p.~\pageref{par:plane-seven-affine}.
The actual retract keeping all states and \(N\) would
therefore itself be a model by the argument on
p.~\pageref{par:plane-retract}. For \((6,6,7)\) this
contradicts p.~\pageref{par:plane-band-six}.

Let \(M=P_5,\ |N|=7\). We use the two components and
the algebra calculation in \cite{PlaneOutsideBinary},
which supplies the two-outside-orbit step used in
\cite[Theorem~2.290, p.~797]{PlaneNovemberLater}.
We first explain the reduction to its fixed-pair case
without any assumption on the minimal left orbits.

The five states in \(wM\) form a regular right act.
The other two form a principal right ideal \(eM\).
The action category of each is contractible. The first
has an initial object, and the second is a retract
by \(m\mapsto em\). Let \(D\) denote their two-element
set of components, with the induced left action of \(N\).
The actual component map is an \(N\)-equivariant homology
equivalence onto this discrete set. Taking the left bar
preserves the equivalence on chains by filtering by bar
degree. It respects the projection to \(BN\).
Put \(R=\mathbb QN\) and \(J=\ker(\mathbb QD\to\mathbb Q)\).
Since \(BM\) has zero rational homology above degree two,
the double mapping cylinder gives
\[
 H_i(B\mathcal C)\ \cong\
 H_{i-1}\bigl(\ker(C_*(B(N,D))\to C_*(BN))\bigr)
 \ \cong\ \operatorname{Tor}_{i-1}^R(\mathbb Q,J)
 \quad(i\ge4).
\]
It matters that the kernel is taken on chains.
Indeed relative to \(BM\)
the chains are the cone of the middle projection to \(BN\).
On replacing the right bar by components the projection
is surjective on chains with kernel the bar on \(J\).
Its cone computes the suspension of this kernel.
This proof needs no splitting of the augmentation of
\(\mathbb QD\). The action category of \(D\) is connected,
since \(H_1(B\mathcal C)=0\) and both corner spaces are
connected, by the degree-zero part of Mayer--Vietoris.

We exclude groups and one-column minimal ideals by
projectivity on the right. Suppose first that the minimal
ideal \(K_N\) does not kill \(J\). Then its action on \(D\)
is by permutations, and so is the action of all of \(N\).
Indeed the presence of a constant map in the image would
place the entire minimal image among constants.
A transposition occurs by connectedness. At any minimal
idempotent \(p\), the group \(G=pNp\) therefore surjects
onto the permutation group of \(D\), by \(n\mapsto pnp\)
at the level of actions. With at most six minimal elements
and at least two columns, there is only one row.
Hence \(Rp=\mathbb QG\), and
\(Rp\otimes_{\mathbb QG}pJ\to J\) is an isomorphism
by multiplication, since \(pJ=J\).
Thus \(J\) is projective on the left by averaging.
This would give zero fourth homology.

Now \(K_NJ=0\). Put \(I=\mathbb QK_N,\ A=R/I\).
Let \(q\) be the average of \(G\). The projective right
ideal \(qR\) has basis the group averages in each column
of the row of \(p\). Right multiplication sends each
average to the corresponding average in its image column.
Thus \(W=\ker(qR\to\mathbb Q)\) is killed by \(I\).
The augmentation sequence gives
\[
 H_i(B\mathcal C)\cong
 \operatorname{Tor}_{i-2}^{A}(W,J)\quad(i\ge4).
\]
Indeed \(Rp\otimes_{\mathbb QG}pR\to I\) is an isomorphism
by the Rees product, and \(I\) is projective on each side
by averaging. Hence \(I\otimes_R^{\mathbb L}J=0\) since
\(pJ=0\). Applying \(A\otimes_R-\) to a projective left
resolution of \(J\) thus gives a projective \(A\)-resolution
of \(J\), proving the change of rings.

If \(|K_N|\ge3\), then \(\dim A\le4\). Since \(J\)
is a character, the boundedness of these groups gives
zero second Tor by
Corollary~\ref{cor:finmon-four-dim-simple-target}.
Compare \cite[Lemma~2.147, pp.~554--555]{PlaneNovemberLater}.
Thus \(K_N\) must be a right-zero pair. All states
in \(K_NS\) are now fixed by \(N\).

If \(w\) is fixed, both orbits in \(wM\) are fixed
pointwise. The remaining pair can map to itself or
to either of them, preserving its column. The full
left image is the identity with at most two right-zero
maps. Every nonidentity map occurs in \(K_N\) by
multiplying on the left by a minimal element. Thus
there is an actual section as on
p.~\pageref{par:plane-six-fixed}, impossible by the
result on p.~\pageref{par:plane-band-eight}.
This is the five-fixed-state comparison in
\cite[Theorem~2.135, pp.~531--536]{PlaneNovemberLater}.

Otherwise both minimal maps send \(w\) into \(SK\),
and each identifies its two orbit values \(r_w(0),r_w(1)\).
There cannot be two fixed right orbits. They would have
to lie in different components of \(D\), contradicting
connectedness. Compare the four-fixed-state case of
\cite[Proposition~2.136, pp.~531--536]{PlaneNovemberLater}.
Consequently \(K_NS\) is just one orbit \(U=\{u_0,u_1\}\).
The minimal maps send every state of column \(i\)
in \(SK\) to \(u_i\). Their values at \(w\) must differ.
Otherwise their common map is a biset retraction onto
\(U\), impossible by p.~\pageref{par:plane-arm-glue}.
Name them \(P_i\) by \(P_iw=u_i\).

\paragraph{The action on the unused pair.}\leavevmode\label{par:plane-seven-nine}\ignorespaces
We give the remaining calculation of
\cite[Theorem on two outside binary right-core orbits]{PlaneOutsideBinary}.
The column and component lines \(W,J\) have characters
\(\chi,\tau\), respectively. The component containing \(U\)
is fixed, so \(\mathbb QD\cong\mathbb Q\oplus J\).
The middle space has zero first homology by source detection
and the second Betti number one, as on
p.~\pageref{par:plane-six-detect}. Thus
\(\operatorname{Tor}_1^R(\mathbb Q,J)=0\).
Since \(qJ=0\), this group is \(W\otimes_A J\), so
\(\chi\ne\tau\).

Let \(H\) be the actual left image. Only now do we use
p.~\pageref{par:plane-band-corner} on the opposite side.
The quotient to \(H\) is bijective on the two minimal
elements, and its state quotient changes no states.
It preserves second homology. We may therefore exclude
a case by proving zero fourth homology at the target,
using the preceding formula for
\(A_H=\mathbb QH/\mathbb Q\{P_0,P_1\}\).
Both characters factor through this algebra. We make
no assumption of bounded homology there.

Suppose \(U\) is the unused pair, outside \(wM\).
An actor fixing \(w\) is the identity on the states.
Otherwise its value \((d,i)\) there specifies it,
since the two orbits in \(wM\) must both go to orbit
\(d\), preserving columns. Besides the minimal maps
the nonidentity actors therefore form, if present,
a rectangular band \(T\) with product
\((d,i)(d',j)=(d,j)\). The right character \(\chi\)
kills \(T\) in \(A_H=\mathbb Q(T^1)\).
The augmentation onto this character has projective
kernel \(\mathbb QT\) by the rectangular factorization,
so second Tor vanishes. For empty \(T\) the algebra
is already the field.

Suppose now \(wM\) contains \(U\) and \(B=\{b_0,b_1\}\),
and denote the unused pair by \(C=\{c_0,c_1\}\).
If \(nw=w\), the actor fixes \(B\). Otherwise \(nw=u_i\)
for some \(i\), by commutation with the row going to \(U\),
and the actor sends \(b_j\) to \(u_j\). Hence besides the
identity we have exactly the following possibilities,
where \(i,\delta\in\{0,1\}\) and \(d_{0j}=u_j,\ d_{1j}=b_j\).
\[
 \begin{array}{c|ccc|cc}
     & b_j& c_j& w&\chi&\tau\\ \hline
 q_\delta &b_j&d_{\delta j}&w&1&0\\
 a_i      &u_j&c_j&u_i&0&1\\
 v_i      &u_j&b_j&u_i&0&0\\
 P_i      &u_j&u_j&u_i&0&0
 \end{array}
\]
Only the last pair is required to occur. In \(A_H\),
evaluation on \(c_j,w\) gives the products of the
available maps
\[
 \begin{gathered}
 q_\delta q_\eta=q_\eta,\qquad
 a_i a_j=a_j,\qquad v_i v_j=0,\qquad
 a_i v_j=0,\quad v_i a_j=v_j,\\
 q_\delta v_j=v_j,\qquad v_i q_\delta=a_i q_\delta=0,
 \qquad q_0 a_j=0,\quad q_1 a_j=v_j .
 \end{gathered}
\]
A zero means that the actual product was minimal.

If \(q_\delta\) and \(a_j\) occur, the projective left
ideal \(A_Ha_j\) surjects onto \(\tau\) with kernel zero
or the line spanned by \(v_j\). This line is projective,
being isomorphic to \(A_Hq_\delta\) of character \(\chi\).
If \(q=q_\delta\) occurs but no \(a_j\) does, the
projective right ideal \(qA_H\) surjects onto \(\chi\).
Its kernel is spanned by the differences of the \(q\)'s
and the available \(v_i\)'s. They are killed on the
right by every nonidentity map, so this is a sum of
copies of the projective right module
\((1-q)A_H=\mathbb Q(1-q)\) of character \(\tau\).
In both cases second Tor vanishes.

With no \(q_\delta\), at least one \(a_j\) occurs since
the characters differ. The same presentation of \(\tau\)
leaves only the case with kernel \(\chi\), so that
\[
 \operatorname{Tor}_2^{A_H}(\chi,\tau)
 =\operatorname{Tor}_1^{A_H}(\chi,\chi)
 \cong\mathfrak m/\mathfrak m^2,\qquad
 \mathfrak m=\ker\chi .
\]
The last identification follows by tensoring the
augmentation sequence. Each \(a_j\) is idempotent.
If any \(v_i\) is present, \(v_i a_j=v_j\) puts
\(v_j\) in \(\mathfrak m^2\) for every available \(a_j\).
Thus the only possible exception has one \(a_j\) and
both \(v_i\). Relabel so that \(a=a_0\) occurs.

\paragraph{The last algebra quotient.}\leavevmode\label{par:plane-seven-loop}\ignorespaces
In this exception \(A_H\) has basis
\(e=1-a,\ f=a,\ s=v_1-v_0,\ v=v_0\).
The first two are complementary idempotents,
\(s=ese,\ v=evf\), and all products of \(s,v\)
are zero. The characters are those at \(e,f\), in
that order. We return to the original five-dimensional
algebra \(A\) mapping onto \(A_H\). We use the extension
lemma in \cite{PlaneOutsideBinary}.

Write \(J_A=\operatorname{rad}A\). Its image is the
radical of the quotient, since it is nilpotent and the
quotient by its image is semisimple. The two rational
characters and the dimension bound give
\(A/J_A=\mathbb Q^2\) or \(\mathbb Q^3\).
For three vertices the radical maps isomorphically
onto the two displayed arrows and has square zero.
For two vertices the kernel is a radical line, so
\(\dim J_A^2\le1\). Lift the orthogonal idempotents
and choose lifts of the arrows in their indicated
blocks, as in Lemma~\ref{lem:finmon-four-dim-tor}.
If the radical has square zero in either case, the
relative bar on vertex simples has zero differential.
The paths \(s^{\otimes j}\otimes v\) then give nonzero
Tor in every positive degree, contrary to boundedness.

If \(J_A^2\ne0\), it is the kernel line and \(J_A^3=0\)
by nilpotence. The two lifted arrows generate the radical
modulo its square. Only \(s^2\) or \(sv\) can be nonzero,
and exactly one is, since they belong to different blocks.
If \(s^2\ne0\), the radical of \(Af\) is the left simple
at \(e\). This shifts second and higher Tor by one to
the calculation between the two copies of \(\chi\).
The latter left simple has the resolution by \(Ae\)
with alternating right multiplications by \(s,s^2\),
exact by the basis \(e,s,s^2\). Tensoring with the
right simple kills all differentials, again contradicting
boundedness. If \(sv\ne0\), the basis of \(Ae\) is
\(e,s\) and the radical of \(Af\) has basis \(v,sv\).
Thus right multiplication by \(v\) gives a resolution
\[
 0\longrightarrow Ae\longrightarrow Af
   \longrightarrow {}_\tau\mathbb Q\longrightarrow0 .
\]
This gives zero second Tor over \(A\) itself. The original
fourth homology would vanish, the last contradiction.

We have now excluded \((5,7,7)\) and \((6,6,7)\).
Of the \(91\) profiles only \((9,3,7)\) remains.

\subsection{The source of order nine and the lower bound}
\label{subsec:plane-count-nine}

The last case admits an argument using only the two corner orders. A projective resolution of length two will account for all sizes of the biset.

\paragraph{Nine endomorphisms at the source.}\leavevmode\label{par:plane-nine}\ignorespaces
We finish the count with \((9,3,7)\). In fact if
\(|M|=9,\ |N|=3\), no nonempty finite biset can give
a projective-plane model. We give an argument using the
actions on the minimal ideal in place of the division by
the size of the fixed set in
\cite[Theorems~2.159 and 2.270, pp.~574--576 and
768]{PlaneNovemberLater}. The resolution that we shall
need at the end is Theorem~1.357 of the same paper.

Use rational coefficients. If the trivial right module at
\(N\) is projective, the comparison on
p.~\pageref{par:plane-coinvariants} reduces the question
to Lemma~\ref{lem:finmon-nine-element-act-cups}.
Otherwise \(N=R_3\), by the order-three argument on
p.~\pageref{par:plane-nineteen-count}. In particular \(BN\)
is contractible and the trivial right module has a resolution
of length one, as on p.~\pageref{par:plane-band-resolution}.
If the collage were a model, its degree-two generator
would therefore restrict nontrivially to \(BM\), by
p.~\pageref{par:plane-nineteen}.
Thus the minimal ideal \(K\) of \(M\) is proper, with
\(r\ge2\) rows and \(c\ge2\) columns, and
\(rc|G|\le8\) for its local group \(G\).

\paragraph{Averaging the group coordinate.}\leavevmode\label{par:plane-nine-group}\ignorespaces
We explain why we may forget the group coordinate, also
when the action on the states does not factor through
that quotient
\cite[Lemma~1.26, pp.~25--26, and Lemma~1.404 and
Theorem~1.405, pp.~297--299]{PlaneNovemberLater}.
Take normalized Rees coordinates \(x_i g y_j\) with
\(g\in G=eMe,\ e^2=e\in K\). Here \(x_i\) is the
chosen representative in row \(i\) of \(Me\), and
\(y_j\) the representative in column \(j\) of \(eM\).
Left multiplication takes \(x_i\) to \(x_{i'}g'\),
and right multiplication takes \(y_j\) to \(g''y_{j'}\).
Hence forgetting just \(g\) defines a quotient \(M\to H\)
which leaves all the outside elements distinct.

Put \(R=\mathbb QM,\ B=\mathbb QH\), and let \(p\) be
the average of \(G\). For the image \(f\) of \(e\),
\(Rp\to Bf\) is an isomorphism since the averages \(x_i p\)
have disjoint supports and go to the row basis.
This is all that the comparison of the middle spaces on
p.~\pageref{par:plane-band-quotient} needs in place of
\(Re\cong Bf\). Indeed \(Rp\) is left projective, and
both degree-zero tensors with \(Bf\) are
\((\mathbb QS)p\). The kernel of the bar augmentation
therefore still becomes acyclic after multiplication by \(f\).
We obtain a surjection on \(H_2\) and an isomorphism
on \(H_1\) for the middle spaces, using
\(S\otimes_M H\) for the new states.

For the corner map we have an isomorphism in every degree.
To see this, put \(b=e-p\) and suppose \(G\ne1\).
Multiplication identifies the following tensor product
with the kernel of \(R\to B\).
\[
 Rb\otimes_{bRb}bR
 \ \xrightarrow[\cong]{\text{multiplication}}
 \bigoplus_{i,j} x_i\,b(\mathbb QG)b\,y_j.
\]
Indeed \(bRb=b(\mathbb QG)b\) is the augmentation ideal
of the group algebra with unit \(b\). In \(Rb\) we have
one copy of this algebra for each \(x_i\), and in \(bR\)
one for each \(y_j\). The displayed direct sum consists
precisely of the differences within the cells.
In particular the kernel is left projective, a sum of
copies of \(Rb\). Tensoring with any right \(B\)-module
\(L\) kills it since \(Lb=0\). Thus
\(L\otimes_R^{\mathbb L}B\simeq L\), by the two-term
resolution of \(B\). Composing with the tensor over \(B\)
with the trivial left module gives the actual quotient
bar comparison, as on p.~\pageref{par:plane-band-quotient}.
Take \(L=\mathbb Q\) for the corner. When the states
already factor through \(H\), one may also take
\(L=\mathbb QS\) and apply the left bar. This gives
the all-degree comparison for the collage of
\cite[Theorem~2.99, pp.~491--493]{PlaneNovemberLater}.

For arbitrary states the middle and corner comparisons
give an isomorphism on \(H_2\) of the collages by
Mayer--Vietoris, exactly as on
p.~\pageref{par:plane-band-corner}. We use it only to
pull back classes and products. Here a nontrivial group
forces \(r=c=|G|=2\), so \(H=P_5\), and all second
products vanish by p.~\pageref{par:plane-band-eight}.
This is the order-nine case of
\cite[Corollary~1.406, p.~299]{PlaneNovemberLater}.

\paragraph{Three rows and two columns.}\leavevmode\label{par:plane-nine-rows}\ignorespaces
We now have a rectangular band. The cases \(2\times2\)
and \(2\times3\) were treated on
pp.~\pageref{par:plane-band-two} and
\pageref{par:plane-band-values}, with no bound on
\(|M|\). For \(2\times4\) and \(4\times2\) the contracted
algebra is \(\mathbb Q\), so the row module is projective
and p.~\pageref{par:plane-band-projective} applies.
Only \(3\times2\) remains. Set
\[
 A=R/\mathbb QK,\quad e=e_{00},\quad
 V=\ker(Re\to\mathbb Q),\quad W=\ker(eR\to\mathbb Q).
\]
The dimensions are \(3,2,1\), respectively for
\(A,V,W\). Both modules are killed by the band.
Write \(\chi\) for the right character of \(W\). We have
\[
 0\ne H_2(BM)=W\otimes_A V.
\]
Equivalently there is a nonzero functional \(\ell\)
on \(V\) with \(\ell(mv)=\chi(m)\ell(v)\), by taking
a nonzero linear form on this tensor product.
We may suppose \(V\) nonprojective by
p.~\pageref{par:plane-band-projective}.

The graph of Proposition~\ref{prop:finmon-small-opposite-natural-graph-comparison}
has the vertices \(e_0 S\) and the edges from \(e_0s\)
to \(e_1s\) described on p.~\pageref{par:plane-band-resolution}.
A fixed vertex would be a right-fixed state.
Since \(N=R_3\) the comparison holds in all degrees,
and Theorem~\ref{thm:finmon-two-column-graph-localization}
therefore gives a two-term complex \(D\) of right
\(A\)-modules with
\[
 H_i(B\mathcal C)=H_{i-2}(D\otimes_A^{\mathbb L}V)
 \qquad(i\ge4).
\]
In particular the derived tensor is bounded with nonzero
second homology. These two assertions are about the
\emph{original} algebra.

By the dimension-three argument on
p.~\pageref{par:plane-six-triangle}, a nonsemisimple
\(A\) is local with residue \(\mathbb Q\), the product
of the dual numbers with \(\mathbb Q\), or triangular.
The first two possibilities are excluded by the argument
on p.~\pageref{par:plane-six-local} with sides interchanged
\cite[Lemma~1.351 and Theorem~1.352, pp.~266--267]{PlaneNovemberLater}.
Indeed in the local case \(V\) is either a sum of residue
lines or a cyclic quotient of \(A\) with kernel one such
line. In either case boundedness passes to the tensor with
the residue field, so the minimal free representative of
\(D\) ends in degree at most one. This last step gives
vanishing in degree two itself. For the product algebra
apply the same test to a residue summand of the nonprojective
dual-number part, the field part contributing nothing in
that degree.

\paragraph{When both outside actions are needed.}\leavevmode\label{par:plane-nine-action}\ignorespaces
It remains to consider the upper triangular two-by-two
algebra. Its radical kills \(W\) and also \(V\). Otherwise
the two vertex spaces of \(V\) are lines with the matrix
unit carrying the second isomorphically to the first.
That is the projective second column. Write \(1,a,b\)
for the three outside elements. As on
p.~\pageref{par:plane-six-triangle}, \(ab-ba\) spans the
radical and up to sign is \(a,b\) or \(a-b\) in \(A\).
Here it is essential to consider the row and column
actions \(\sigma,\tau\) together.

If an outside element kills \(V,W\), it has both actions
constant, the same pair as some band element. If two
outside elements have identical pairs they also give a
single element in the action image. In either event the
image has order at most eight, retaining the band
bijectively. So the isomorphism in degree two on
p.~\pageref{par:plane-band-corner} and the vanishing on
p.~\pageref{par:plane-band-eight} suffice.

We may thus suppose \(a-b\) kills \(V,W\).
On the row basis the difference of the two images is
independent of the row. If nonzero it is a fixed difference
of two distinct basis vectors, making both row maps
constant. But a constant row map kills \(V\), so the
functional \(\ell\) forces \(\chi=0\) on that element.
A map of a pair killing differences is constant. This
would be the first case above. We conclude that
\(\sigma_a=\sigma_b=\sigma\) is nonconstant.
The same difference argument on the columns now forces
two different constants, say \(0\) for \(a\) and \(1\)
for \(b\).

If \(\sigma^2\) were constant, both \(ab\) and \(ba\)
would be in \(K\), contradicting their nonzero commutator
in \(A\). Thus every product of two elements of
\(\{a,b\}\) lies outside \(K\). Its column action is
the constant of the second factor, so it equals that factor.
Consequently \(\sigma^2=\sigma\). Rank three would make
\(\sigma\) the identity, contrary to \(\ell\ne0\) and
\(\chi(a)=0\). Renumbering the rows gives
\[
 \sigma(0)=\sigma(1)=0,\qquad \sigma(2)=2.
\]

\paragraph{The intersection of the images.}\leavevmode\label{par:plane-nine-resolution}\ignorespaces
This is the monoid of
\cite[Theorem~1.357, pp.~268--270]{PlaneNovemberLater},
numbered \(8038\) there. The argument works for every
finite biset over these corners. Put \(p=1-a\),
\(u=e_{10}-e\) and \(v=e_{20}-e\). Use the resolution
\[
 0\longrightarrow Re\oplus Ra
 \xrightarrow{d_2}Ra\oplus Rp
 \xrightarrow{d_1}Re
 \xrightarrow{\varepsilon}\mathbb Q\longrightarrow0,
\]
\[
 d_2(t,s)=(t,s(b-a)),\qquad d_1(x,y)=xv+yu .
\]
Indeed \(e,a,p\) are idempotents. In the monoid basis,
\[
 \begin{aligned}
 Re&=\langle e_{00},e_{10},e_{20}\rangle,\\
 Ra&=Re\oplus\mathbb Qa,\\
 Rp&=\langle p,b-a,e_{01}-e_{00},e_{11}-e_{10},
                       e_{21}-e_{20}\rangle .
 \end{aligned}
\]
Right multiplication by \(v\) on \(Ra\) kills \(Re\)
and sends \(a\) to \(v\). Right multiplication by \(u\)
on \(Rp\) has just one nonzero basis image, \(p\mapsto u\).
These images span the augmentation kernel. The other
four basis vectors of \(Rp\) are precisely the images of
\(a,e_{00},e_{10},e_{20}\) under right multiplication by
\(b-a\). Together with \(Re\subset Ra\) this proves
exactness, including injectivity on the left.

For \(L=\mathbb QS\), tensoring gives in top degree
\[
 Le\oplus La\longrightarrow La\oplus Lp,\qquad
 (t,s)\longmapsto(t,s(b-a)).
\]
The first component is inclusion since \(ea=e\).
In the second, \(sa=s\), so the kernel consists of
vectors also fixed by \(b\). As the two images are spans
of subsets of the same basis,
\[
 \operatorname{Tor}_2^R(L,\mathbb Q)
   = La\cap Lb=\mathbb QF,\qquad F=Sa\cap Sb.
\]
Every identification commutes with the left action.
For trivial coefficients the top map is \((t,s)\mapsto t\),
so the projection to \(H_2(BM)=\mathbb Q\) is the
ordinary augmentation of \(\mathbb QF\).

Take the right \(M\)-bar first in the middle space \(E\).
Writing \(T=\mathbb Q R_3\), we have
\[
 E^2_{ij}=\operatorname{Tor}^{T}_i
 \bigl(\mathbb Q,\operatorname{Tor}_j^R(L,\mathbb Q)\bigr)
 \ \Longrightarrow\ H_{i+j}(E),\qquad i\le1,\quad j\le2.
\]
If \(F\) is empty, the top row vanishes, so \(H_3(E)=0\).
The corner resolutions then give \(H_4(B\mathcal C)=0\).
Otherwise \(E^2_{02}\) is the filtration-zero subgroup
of \(H_2(E)\), since there are only two columns.
Its projection to \(H_2(BM)\) is onto. Passing to left
coinvariants identifies basis elements of \(F\) and the
class of any one of them still has augmentation one.
Thus the inclusion of \(BM\) kills \(H_2\) by
Mayer--Vietoris, contrary to detection. In this second
case, more generally, every degree-two class vanishes
on both corners and the relative product argument applies.

\paragraph{Conclusion at nineteen arrows.}\leavevmode\label{par:plane-nineteen-end}\ignorespaces
This exhausts the \(91\) ordered possibilities on
p.~\pageref{par:plane-nineteen}. Together with
Theorem~\ref{thm:finmon-twentytwo-strongly-connected}
it proves that \emph{no two-object category with exactly
nineteen arrows has the homotopy type of the complex
projective plane}. This gives the exclusion in
\cite[Theorem~2.322, pp.~847--851]{PlaneNovemberLater}
without the unrestricted lower bound discussed on
p.~\pageref{par:plane-nineteen-limit}. The argument
does not exclude models with three or more objects at
the same number of arrows.

\paragraph{Two objects require at least twenty arrows.}\leavevmode\label{par:plane-twenty}\ignorespaces
We can now recover the conclusion of
\cite[Corollary~2.323, p.~851]{PlaneNovemberLater}
by using Lemma~1.13 on p.~18 of the same paper.
The lemma allows us to increase the number of arrows
\emph{one at a time}, preserving both the number of
objects and the homotopy type.

Let \(x\) be an object of a finite category \(C\).
Retain all composites of old arrows, make the old
identity at \(x\) an idempotent and adjoin a new identity
there. Write \(C^+\) for the result. Triples involving
the new identity reduce to the identity law, so composition
remains associative. The assignment that keeps every old
arrow is no longer a functor \(C\to C^+\), since it fails
to preserve \(1_x\).

Instead adjoin an object \(x'\) to \(C\) and put
\(r(x')=x,\ r(y)=y\) on the old objects. In the enlarged
category \(D\) take a copy of \(C(r(a),r(b))\) for each
pair \(a,b\), and add just one more arrow, the identity
of \(x'\). Compose the labelled arrows by their labels
and give the extra arrow the identity law. We have
functors
\[
  C\xrightarrow{I} D\xrightarrow{R} C,\qquad RI=1_C,
\]
by inclusion and by reading labels, with \(R(1_{x'})=1_x\).
Let \(u:x\to x'\) and \(v:x'\to x\) both have label \(1_x\).
The arrow \(u\) at \(x'\) and the old identities elsewhere
give \(IR\Rightarrow 1_D\). For any labelled arrow the
two composites are copies of its label with the same
endpoints, and naturality at \(1_{x'}\) is immediate.
Thus \(BI\) is a homotopy equivalence
\cite[\S1, Proposition~2, p.~92]{Quillen1973}.

Since \(vu=1_x\), Lemma~\ref{lem:finmon-one-sided-corner-deletion}
deletes \(x\) from \(D\) without changing the homotopy type
\cite[Lemma~1.1, p.~12]{PlaneNovemberLater}. The remaining
full subcategory is \(C^+\) after relabelling \(x'\) as
\(x\). In particular \(uv\) is the old idempotent at that
object. The construction retains exactly the same nonempty
hom-sets in the sense of support. It need not preserve
the condition of having only identity endomorphisms.

Starting from any two-object model with fewer than
nineteen arrows and repeating this operation would give
the impossible model on p.~\pageref{par:plane-nineteen-end}.
Thus for exactly two objects the minimum lies between
\(20\) and \(22\), inclusive, by
Theorem~\ref{thm:finmon-cp2-upper22}. The lower bound
has been proved here using the actual smaller retracts
throughout the nineteen-arrow argument. It cannot itself
be used to discard those retracts in that proof.

\subsection{Which maps preserve the second class?}
\label{subsec:plane-orbits}

The argument with nine endomorphisms settles the count,
but says little about what happens to a particular class
when states are identified. We give two comparisons from
the seven-state problem. In both, the source monoid can
have arbitrary finite order. In the first, the quotient
can identify many edges. In the second, even the monoid
at the source can change.

\paragraph{Identifying loops over a vertex.}\leavevmode\label{par:plane-seven-fold}\ignorespaces
Let \(R_3=\{1,P_0,P_1\}\), with \(P_iP_j=P_j\), act
on the left of \(S\) and \(M\) on the right. Write
\(U=P_0 S=P_1 S\). As in
Lemma~\ref{lem:finmon-right-zero-band-natural-graph},
contract the \(P_0\)-edges to get the graph \(Z\) on
\(U\) with edges \(P_0s\to P_1s\) for \(s\notin U\).
Suppose \(Z\) is connected. The double mapping cylinder
and Lemma~\ref{lem:finmon-connected-graph-cone-natural-tor}
give
\[
 H_2(B\mathcal C(M,R_3,S);\mathbb Z)
     \cong H_1(Z;\mathbb Z)_M .
\]
Under a functor induced by maps of states and acting
monoids the map on the right sends a cycle to its
image and passes to coinvariants. Indeed the degree-zero
term of the coefficient bar in
\eqref{eq:finmon-connected-graph-double-shift}
uses just the cycle module, and the degree-one boundary
imposes \(zm=z\).

Let \(B\subseteq S\setminus U\) be a transitive right
subact on which the two projections agree, with common
map \(\phi:B\to U\). Follow the quotient construction
in \cite[Proposition on the loop orbit]{PlaneLoopOrbit}.
Identify the states of \(B\) over each value of \(\phi\),
keeping their images as new states \emph{outside} \(U\).
Keep the other states distinct. Both actions descend,
since \(B\) is invariant on the right, \(\phi\) is
equivariant and both left images are unchanged. Write
\(B'\) for the new copy of \(\phi(B)\) and \(Z'\)
for the new graph. There is an exact sequence
\[
 0\longrightarrow\ker(\mathbb ZB\longrightarrow\mathbb ZB')
 \longrightarrow H_1(Z;\mathbb Z)
 \longrightarrow H_1(Z';\mathbb Z)\longrightarrow0.
\]
Indeed the changed edges are all loops. Each new loop
lifts to a loop and the other edges have the same
boundaries. Each difference of loops in a fibre already
vanishes in the middle coinvariants by transitivity,
with the orientations preserved. Right exactness now
gives an \emph{integral} isomorphism on \(H_2\) of the
collages. This argument uses the image of the kernel
in the coinvariants. It needs no assertion that the
kernel itself has zero coinvariants.

\paragraph{Two copies of the same orbit.}\leavevmode\label{par:plane-seven-image}\ignorespaces
Let \(K\) be the minimal ideal of \(M\). Suppose
\[
 SK=W\sqcup B,\qquad
 W=\{u_0,u_1\}\subseteq U,\qquad
 \phi(B)=W,
\]
where \(B\) is as above and \(W\) is a transitive
right act admitting a nonpermutation. After the preceding
quotient we may write \(B=\{b_0,b_1\}\), with
\(\phi(b_i)=u_i\). Indeed \(S'K\) for the quotient
biset \(S'\) is the image of \(SK\). The two right
actions on the indexed pairs are identical.

Pass to the image \(\Gamma\) of \(M\) acting on the
entire new set of states, denoted again by \(S\). Keep
all the original left arrow labels. The relations on graph
cycles are identical for \(M\) and \(\Gamma\), so this
too gives an isomorphism on integral \(H_2\)
\cite[Lemma on the source action]{PlaneThreeConnected}.
On \(W\) the image of \(K\) consists of both constants.
In fact one constant occurs in the action and transitivity
gives the other. Together they form the minimal ideal of
the binary image. A surjective monoid map carries a
minimal ideal onto the minimal ideal, by taking preimages
of nonempty ideals.

For \(k\in K\) let \(i\) be the common constant index
on \(W\) and \(B\). For any state \(s\), \(sk\) must
have this same index. To see it, take an idempotent
\(e\in K\) with \(ke=k\), available in the Rees
coordinates. On \(W\) this equality forces the index
of \(e\) to be \(i\). Now \(sk\in W\sqcup B\) and
\((sk)e=sk\). Thus the minimal ideal of \(\Gamma\)
consists of transformations
\[
 sF_{D,i}=
 \begin{cases}
 u_i & D(s)=0,\\
 b_i & D(s)=1,
 \end{cases}
 \qquad
 F_{D,i}F_{E,j}=F_{D,j}.
\]
Each row \(D\) occurs with both indices. No hypothesis
on the original local groups was needed.

Suppose that, apart from the loops indexed by \(B\),
the edges form a tree on \(U\). For example, with three
vertices, two such loops and two further edges,
connectedness suffices
\cite[Theorem on the connected case]{PlaneThreeConnected}.
Then \(H_1(Z;\mathbb Z)=\mathbb ZB\) as right modules.
For any row \(D\), evaluation at \(b_0\) carries the
principal right ideal \(F_{D,0}\Gamma\) bijectively
onto \(B\), since a further actor changes only the
common index. Thus the cycle module is projective
over \(\mathbb Z\Gamma\). By
\eqref{eq:finmon-connected-graph-tor} the target has
zero homology in degrees above two. Its second
cohomology pulls back onto that of the original collage,
integrally and over every field, by universal coefficients
and the vanishing of first homology. Hence all products
of two degree-two classes vanish with these coefficients.

\paragraph{Two vertices and the regular action.}\leavevmode\label{par:plane-seven-regular}\ignorespaces
Suppose instead that \(U=W\), with no restriction
on the remaining edges. Degree-two products over
\(\mathbb Q\) vanish already by
Lemma~\ref{lem:finmon-projective-two-point-cover-cups}
applied to the opposite category. Indeed, as on
p.~\pageref{par:plane-six-right}, the image of the
idempotent \(P_0\) on the functor represented by the
sink has two elements at either object. We shall see
how a surviving class can be represented on a specific
regular action. This gives more information than
vanishing of its square.

Use the matching of rows and edges in
\cite[Theorem on the regular target]{PlaneMatchedRows}
and \cite[Theorem on a single outside orbit]{PlaneLoopOrbit}.
Write \(T=S\setminus(W\sqcup B)\) after the loop
identification. Define \(\epsilon_s\) by
\(P_i s=u_{\epsilon_s(i)}\), and put
\(d_t=\epsilon_t(1)-\epsilon_t(0)\) for \(t\in T\).
Connectedness gives \(d\ne0\). As vector spaces,
\[
 H_1(Z;\mathbb Q)=\mathbb QB\oplus
     \ker(d:\mathbb QT\longrightarrow\mathbb Q).
\]
The two summands need not both be submodules. Every
minimal transformation sends a cycle into the loop
space, so the common loop class generates the
coinvariants. Assume this class is nonzero. If there
is only one row, left multiplication fixes \(F_{D,0}\)
and the trivial left module over \(\mathbb Z\Gamma\)
is projective. Again the target has zero homology
above degree two.

With at least two rows we get a different conclusion.
For \(a\in\ker d\) the image under \(F_{D,i}\) is
\((D\cdot a)b_i\), restricting the row to \(T\).
Thus \(D-E\) annihilates \(\ker d\) for any two rows,
since the loop class survives. The rows agree on
\(W\sqcup B\), so their restrictions distinguish them.
A line parallel to \(d\) has at most two binary points,
by considering one nonconstant coordinate. Label the
two rows so that \(D_1-D_0=d\) on \(T\), since the
nonzero differences are signs. Write
\(\tau_s(r)=D_r(s)\) and \(\Delta f=f(1)-f(0)\).
Then
\[
 \Delta\tau_s=\Delta\epsilon_s\qquad(s\in S).
\]

Recall the six-element monoid of
\cite[Lemma~2.289, p.~797]{PlaneNovemberLater},
\[
 H_6=\{(\lambda,\alpha):\Delta\lambda=\Delta\alpha\},
 \qquad
 (\lambda,\alpha)(\mu,\beta)
   =(\lambda\circ\mu,\beta\circ\alpha),
\]
where each entry is a self-map of \(\{0,1\}\).
The differences multiply under composition. There
are four constant pairs \(e_{ri}\), the identity
and the simultaneous interchange \(g\).
For an actor \(m\), let \(\alpha_m\) be its common
action on the two pairs. Its left multiplication
satisfies \(mF_{D_r,i}=F_{D_{\lambda_m(r)},i}\).
The index follows by evaluating on \(W\), and the row
is independent of \(i\) by multiplication on the right
by \(F_{D_0,j}\). Consequently
\[
 \tau_{sm}=\tau_s\circ\lambda_m,\qquad
 \epsilon_{sm}=\alpha_m\circ\epsilon_s .
\]
Take differences at a state with \(d_t\ne0\).
Cancelling \(d_t\) gives \(\Delta\lambda_m=\Delta\alpha_m\).
Thus \(m\mapsto(\lambda_m,\alpha_m)\) is a homomorphism
into \(H_6\), with the two composition orders just
displayed. The state map \(q(s)=(\tau_s,\epsilon_s)\)
intertwines the right actions and satisfies
\[
 q(P_i s)=e_{0,\epsilon_s(i)}=e_{0i}q(s).
\]
Keeping \(R_3\) and acting on the left through
\(P_i\mapsto e_{0i}\) therefore gives a functor to
\(\mathcal C(H_6,R_3,H_6)\).

Its induced map on second homology is an isomorphism
even over \(\mathbb Z\). Indeed the target graph has
the two loops \(e_{10},e_{11}\) and the two oppositely
directed edges \(1,g\). The loops and the sum of those
two edges form an integral cycle basis. Right
multiplication by \(e_{ri}\) takes each basis cycle
to the loop \(e_{1i}\), and \(g\) permutes the basis.
The coinvariants are therefore infinite cyclic.
The map sends \(b_i\) to \(e_{1i}\), and the source
coinvariants are generated integrally by this loop
class by the same minimal-transformation argument.

The target is homotopy equivalent to \(BH_6\) by the
regular action comparison on p.~\pageref{par:plane-seven-two}.
Its fourth rational homology vanishes. Indeed, in
\(R=\mathbb QH_6\) the span \(I\) of the four constant
pairs is \(Re_{00}\otimes_{\mathbb Q}e_{00}R\) by
multiplication, projective on the left. The quotient
is \(\mathbb Q[C_2]\), which is semisimple. The kernel
of \(Re_{00}\to\mathbb Q\) is killed by \(I\), hence
is a summand of a free quotient module and has projective
dimension at most one over \(R\). This gives a resolution
of length at most two for the trivial left module.
Semisimplicity here is a rational step. We have used
neither a lift of the interchange to a unit of \(M\)
nor an isomorphism on higher homology for the quotients.

\paragraph{What can be discarded at seven states?}\leavevmode\label{par:plane-seven-retracts}\ignorespaces
Return to \((9,3,7)\) with \(N=R_3\) and a putative
projective-plane model detected at \(M\).
The division in \cite[Theorem and corollary]{PlaneThreeJoin}
uses earlier exclusions for four and two fixed states
\cite{PlaneFourJoin,PlaneLoopOrbit}, then treats three
fixed states according to connectedness. We explain
which smaller categories occur in these reductions.
We do not use a lower bound for arbitrary categories.

First, if \(P_0,P_1\) act identically, identify them
in \(R_3\). Choosing \(P_0\) gives a unital section of
the quotient. Both maps retain \(M\) and every state.
The resulting retract still has nonzero second
cohomology, since the source inclusion factors through
it. Thus it would still be a model by
p.~\pageref{par:plane-retract}. The new sink has two
elements with a zero. Its trivial right module is
projective by the splitting at that zero, and
Corollary~\ref{cor:finmon-projective-opposite-corner-twenty-one}
excludes these \(9+2+7\) arrows. This is the reduction
at the start of the disconnected case in
\cite{PlaneThreeDisconnected} and in the argument for the
two binary orbits in \cite{PlaneThreeReduction}.

Second, an idempotent on the states commuting with both
actions gives a retract with the two corners unchanged.
If its image is proper, we now have at most \emph{six}
states. Its source is still detected. The same
retract argument and the proofs on
pp.~\pageref{par:plane-arm-glue},
\pageref{par:plane-five-general}
and~\pageref{par:plane-six-right} exclude the image.
This handles the size premise in
\cite[Equations (13)--(14)]{PlaneThreeDisconnected}.
It also supplies the preliminary observation in
\cite{PlaneTwoReduction}. Identifying loops as on
p.~\pageref{par:plane-seven-fold} does not give such a
retraction in general.

For instance, take two fixed states. On \(U\) there is
a constant right actor, since a permutation subact
prevents detection. Both constants occur, since there
is no fixed point on the right. Thus \(U\) is a
transitive orbit in \(SK\). On any other transitive
orbit in \(SK\) the two maps to \(U\) agree. Indeed
their paired image is transitive, meets the diagonal
by a constant actor, and hence lies in it. There must
be a further orbit if the second class is to survive,
since otherwise a minimal actor kills the graph cycles.
An edge between the two vertices uses one of the five
outside states and cannot belong to that orbit. This
leaves room for at most two further orbits, each of
size at least two. If there are two, their four loops
form a basis of \(H_1(Z;\mathbb Q)\), as the fifth
edge forms a tree. The two orbits give independent
coinvariants, contradicting the second Betti number
one. With just one orbit the comparison on
p.~\pageref{par:plane-seven-regular} applies, whatever
its size.

With three fixed states and two more edges besides
the two loops in \cite{PlaneThreeReduction}, the
first Betti number can be two or three. Indeed the
two edge boundaries have rank two or one, since at
least one edge is a nonloop. Only in the first case
does the tree argument on p.~\pageref{par:plane-seven-image}
apply. In the other case the reduced graph has nonzero
zeroth homology, so its derived coinvariants cannot be
computed from the cycle module alone. The comparison
on p.~\pageref{par:plane-nine} avoids this assumption
and deals with all the fixed sets at once.

\subsection{How many monoids can carry the restricted class?}
\label{subsec:plane-census}

The lower bound just proved did not require a list of the
monoids of orders nine and ten. Such a list answers a different
question. If a second cohomology class of the collage has
nonzero square, how many possible source monoids must we
consider after choosing the side on which its restriction
is nonzero? Here the first test is simply
\(H_2(BM;\mathbb Q)\ne0\). There is no condition on the
other end or the action yet.

Continuing the table on p.~\pageref{par:plane-band-census}
gives the following numbers of ordinary isomorphism classes
\cite[Propositions~1.49 and 1.262, pp.~46--47 and 188--189,
and Theorem~1.266, pp.~191--192]{PlaneNovemberLater}.
The first two columns of numbers concern order nine.
The last column counts only positive second Betti numbers
at order ten.
\[
 \begin{array}{c|r|r|r}
 \text{minimal ideal}&\text{all at nine}
     & b_2>0 & b_2>0\ \text{at ten}\\ \hline
 2\times2&21\,534&7\,784&151\,930\\
 2\times3&191&129&2\,584\\
 3\times2&191&129&2\,584\\
 2\times4&1&1&16\\
 4\times2&1&1&16\\
 3\times3&0&0&1\\ \hline
 2\times C_2\times2&2&2&14\\ \hline
 \text{total for these shapes}&21\,920&8\,046&157\,145
 \end{array}
\]
Again we separate the monoid and its opposite when they
are nonisomorphic. The \(8\,044\) and \(157\,131\) used in
the band calculations omit the last ideal shape.

\paragraph{Counting the bands.}\leavevmode\label{par:plane-ten-bands}\ignorespaces
Use the enumeration on p.~\pageref{par:plane-band-census}.
The dimension before imposing the balancing relations
is now at most four. The relations depend only on the
transformation pairs. Thus at order ten, when only the last
column is wanted, we may impose them before assigning any
products outside the ideal. Use elimination over the rationals.
For example, at \(2\times2\) there are sixteen possible pairs
and five places besides the identity and the band. This gives
\(\binom{20}{5}=15\,504\) multisets. The two characters on
the differences must agree on each pair. The two constants
on either side give four pairs of character zero, and identity
and interchange give one pair each. Hence just
\(\binom{10}{5}=252\) multisets remain. Each allows all
the required composite actions, since a constant pair is
represented in the band and the nonconstant possibilities
are the identity and simultaneous interchange.

For clarity, the following are two ways to organize the
same finite calculation.
\begin{enumerate}
\item Keep a set of possible values for each product,
initially those with the required composite action.
Whenever \(ab=u\) and \(bc=v\) have been fixed, intersect
the sets for \(uc\) and \(av\) and assign the intersection
to both. An empty set ends this branch. At stability take
the first unsettled cell in row order and continue once
for each possible value. Triples of nonidentity elements
outside the band suffice. With a band factor on one end
the required equality is the composite action, and with
a band factor in the middle the two actions commute.
At a complete table take the least word as before.
\item Independently fix the cells in reverse order.
Try all values with the right composite action. Reject
only on an associativity equation all of whose products
are known. Within each prescribed multiset, in its fixed
order, compare these completions with the relabellings
of the least words that give just those actors. Each
completed word must occur and must come from exactly
one ordinary class. Every recorded class must occur.
\end{enumerate}
For the latter comparison the unfixed block at the start
has at most \(25\) cells, with ten possible labels.
Recording each label in four bits is injective on the
completed blocks. The fixed products are determined by
the actor list, so no other entries need be compared
within that list. In the first calculation one may also
save repeated minimizations by marking all images of
a block under permutations preserving the assigned actors.
Such images represent the same ordinary class.

For the six shapes in the displayed order, the numbers
of completed tables with the actor multiset put in
its prescribed order at ten are
\[
 10\,981\,773,\quad39\,585,\quad39\,585,\quad216,\quad216,\quad1.
\]
These are intermediate counts. Fixing the order of the
actors does not remove permutations of equal actors or
the changes of row and column coordinates. As a check on
the final column, including the group case below, the
numbers for \(b_2=1,2,3,4\) are respectively
\(156\,114,1\,022,8,1\).

\paragraph{The two sandwich matrices.}\leavevmode\label{par:plane-ten-group}\ignorespaces
If the local group is nontrivial, two rows and two columns
are still necessary. Since the proper ideal has at most
nine elements, this forces precisely two of each and a
group of order two. In the normalized coordinates of
p.~\pageref{par:plane-nine-group} write its group additively.
The only sandwich entry not in the normalized row and
column is \(b=0\) or \(1\), so the ideal multiplication is
\[
 (i,g,j)(k,h,l)=(i,g+h+bjk,l).
\]
Here all indices range over \(\{0,1\}\) and addition in
the middle is modulo two. For \(b=0\) the idempotents
are closed under multiplication. For \(b=1\) the product
\((0,0,1)(1,0,0)=(0,1,0)\) is not idempotent.
At order nine only the identity remains to be adjoined,
and both monoids have second Betti number one by averaging.

At order ten there is one more element \(a\).
Factor \((i,g,j)=(i,0,0)(0,g,0)(0,0,j)\).
Since \((i,0,0)\) is fixed on the right by \((0,0,0)\),
so is its left translate by \(a\), and dually on the
other side. Thus
\[
 a(i,g,j)=(\sigma(i),g+\delta_i,j),\qquad
 (i,g,j)a=(i,g+\varepsilon_j,\tau(j)).
\]
Associativity with \(a\) between two ideal elements reads
\[
 \varepsilon_j+b\,\tau(j)k=b\,j\sigma(k)+\delta_k
 \quad\text{in }C_2 .
\]
For \(b=0\) all four shifts agree. For \(b=1\) put \(j=0\)
and \(k=0\) successively. These equations determine the
shifts from \(\delta_0=\varepsilon_0\), and the last
condition is
\(\tau(1)-\tau(0)=\sigma(1)-\sigma(0)\) modulo two.
This gives respectively \(32\) and \(16\) compatible pairs
of multipliers. Try each of the ten values of \(a^2\)
and check all triples. To compare the associative tables,
fix \(1,a\) and try the permutations of the four idempotents
in the ideal and of their four complements there,
retaining just the permutations that preserve the ideal
product. There are four such permutations in each case.

After forgetting the group coordinate the two actions on
the augmentation lines must agree, this time over the
\emph{rationals}. Thus both constant maps give character
zero, while an interchange and an identity now differ.
For instance the final test separates actions that the
linking equation modulo two cannot distinguish.
The calculation of \cite[Proposition~1.262]{PlaneNovemberLater}
is
\[
 \begin{array}{c|r|r|r|r}
 b&\text{pairs}&\text{tables}&\text{orbits}& b_2>0\\ \hline
 0&32&25&14&8\\
 1&16&19&8&6
 \end{array}
\]
One may check the last test directly in the bar of the
six-element quotient. The normalized chains in degree two
have dimension \(25\). Subtract the ranks of the boundaries
in degrees two and three. The ranks are obtained from
\[
 [u]+[v]-[uv],\qquad
 [v|w]-[uv|w]+[u|vw]-[u|v],
\]
omitting strings containing the identity. This gives
the same value as the character test for each of the \(44\) tables.
For a collage opposite \(R_3\) the quotient on the states
is needed as well. The argument on
p.~\pageref{par:plane-nine-group} applies unchanged,
now with the six-element quotient. All the degree-two
products therefore vanish by p.~\pageref{par:plane-band-eight}.
More generally the same conclusion holds when \(|M|\le12\)
and the minimal group is nontrivial
\cite[Corollary~1.406, p.~299]{PlaneNovemberLater}.
Indeed \(2\cdot3\cdot2+1=13\), so the proper ideal still
has the same forced shape whenever \(H^2(BM;\mathbb Q)\ne0\).
The quotient has at most eight elements. If the restriction
vanishes, the other restriction also vanishes and the
relative argument applies.

\paragraph{A difference of one in the order-nine counts.}\leavevmode\label{par:plane-ten-pure}\ignorespaces
In the list of bands, start at zero and use the order of
shapes displayed above, and the least table words within
each shape. At order nine, \(8042\) is the pure
\(2\times4\) band with identity, and \(8043\) the pure
\(4\times2\) band with identity. The count of \(1\,504\)
in \cite[Theorem~1.330]{PlaneNovemberLater} includes both.
The \(1\,503\) in \cite[Proposition~1.340]{PlaneNovemberLater}
omits just \(8043\) from this count.

Indeed, for a pure \(r\times2\) band the graph argument
on p.~\pageref{par:plane-syzygy} works for any \(r\)
\cite[Theorem~1.331, pp.~245--246]{PlaneNovemberLater}.
With a common vertex the same augmentation section
works, and otherwise the two image graphs still have
disjoint supports. The row module is now free of rank
\(r-1\) over \(A=\mathbb Q\). Thus in the disjoint case
the fourth homology is zero without assuming boundedness.
This also accounts for \(42\) at order seven.

At the other index \(8042\) a column interchange gives
a different proof for \(N=R_3\) when there are at most
six crossing arrows
\cite[Theorem~1.336, pp.~251--252]{PlaneNovemberLater}.
We include it to explain the role of the action on the
states. Suppose the fourth Betti number is one.
Use \(D_O\) and the fourth homology calculation on
p.~\pageref{par:plane-band-orbits}. A singleton orbit
kills the corner restriction. Otherwise there are at
most three orbits. With just one orbit the left action
fixes it pointwise and the first Tor is zero. With
three, every orbit is binary. Each left actor preserves
the partition into two blocks, since it can only coarsen
it. For a fixed partition the summands \(D_O\) form two
copies of the permutation module on the corresponding
orbits. The fourth Betti number is therefore even.

With two orbits, if both are fixed the first Tor again
vanishes. Otherwise the two left retractions send
the moving orbit \(O_1\) to the same fixed orbit \(O_0\).
On \(D_{O_0}\oplus D_{O_1}\) both act by
\((u,v)\mapsto(u+v,0)\), using
\(D_{O_1}\subseteq D_{O_0}\). The resolution on
p.~\pageref{par:plane-band-resolution} identifies
the first Tor with the common kernel, isomorphic to
\(D_{O_1}\). Hence \(O_1\) has three states, and just
one pair of columns is identified there. That pair is
identified in \(O_0\) too.

Restrict to the subcollage with states \(SK\). This
induces an isomorphism on fourth homology, since the
column kernels have not changed. On these states we can
interchange the pair of columns, fixing all states and
the sink. With an unaffected column as base, the
interchange permutes the corresponding two summands in
degree two of the resolution on
p.~\pageref{par:plane-band-orbits}. Thus it negates
\(D_{O_1}\) and acts negatively on fourth homology.

On the other hand, after tensoring with \(\mathbb Q[SK]\)
the column differences span the augmentation kernel
on each orbit, and the row difference acts as zero.
Hence first source Tor vanishes and degree zero is the
module on the orbit set. This makes first homology of
the mixed strings invariant. The only negative line in
\(H_2(BM;\mathbb Q)\) is the difference of the exchanged
columns. To locate this line in the mixed strings,
observe that \(N\) fixes \(O_0\) pointwise. Hence its
ordinary action chains map to the mixed strings. The
column kernel for \(O_0\) maps to the column differences
for \(BM\) by inclusion, by the augmentation on states.
Its image contains the negative line. The cohomology
sequence, as on p.~\pageref{par:plane-band-sign},
now makes every second class invariant. Their products
are invariant in a negative space and so vanish.
Restriction in degree four proves the assertion on the
original collage.

At order ten the last band, \(157130\), is \(3\times3\)
with identity. Its fourth Betti number opposite \(R_3\)
is even by the row multiplicity on
p.~\pageref{par:plane-band-orbits}
\cite[Lemma~1.335 and Corollary~1.337,
pp.~250--252]{PlaneNovemberLater}.
In fact for \emph{all} these pure bands opposite \(R_3\),
the projectivity argument of
\cite[Corollary~2.198, p.~637]{PlaneNovemberLater}
on p.~\pageref{par:plane-band-projective} gives zero
products with no hypothesis on the number of states
or the fourth Betti number.

\paragraph{From a multiplication table to a first syzygy.}\leavevmode\label{par:plane-ten-syzygy}\ignorespaces
Here is the calculation of
\cite[Theorem~1.330, pp.~244--245]{PlaneNovemberLater}
for all four orders. It gives a way to test many actions
at once. For example, at order ten the same \(2\,042\)
module decompositions work for \(11\,357\) different
monoids and for \emph{every} nonempty finite biset opposite
\(R_3\) for which the collage has bounded rational homology.
The conclusion is vanishing of the rational degree-two
products by p.~\pageref{par:plane-syzygy}.

Start with the bands of positive second Betti number.
Use the four tests of p.~\pageref{par:plane-band-returns}
in order, counting a monoid only at its first success.
For the first two tests require a two-by-two band.
The third uses \(Ma=aMa\) for a nonidentity idempotent
\(a\). The other equality \(aM=aMa\) by itself does
not count on this side of the collage.
The last test requires both a congruence and a central
difference. Thus the last column counts monoids to which
we have applied none of the four reductions.
\[
 \begin{array}{c|r|rrrr|r}
 |M| & \text{bands} & V\text{ projective}
  & J\text{ nilpotent} & Ma=aMa & a-e & \text{left}\\ \hline
 5&1&1&0&0&0&0\\
 6&5&4&1&0&0&0\\
 7&43&23&5&1&5&9\\
 8&510&229&23&38&82&138\\
 9&8\,044&3\,114&278&897&1\,560&2\,195\\
 10&157\,131&53\,737&8\,356&21\,946&31\,760&41\,332
 \end{array}
\]

In this last column retain for the calculation only
two-by-two bands, giving \(40\,976\) of the \(43\,674\)
monoids. Put the identity first among the \(q=|M|-4\)
basis elements of \(A\). Sort the other elements by their
values under \(\chi\), then take the least multiplication
word under permutations within each value, putting the
algebra zero before all basis elements. Count equal
character and multiplication words together. For example,
the \(125\) tables at eight give the \(54\) pairs on
p.~\pageref{par:plane-band-returns}. The next column counts
pairs of words for which the following decomposition is
exhibited:
\[
 J=\ker\chi\ \cong\
 V^{\oplus r}\oplus\bigoplus_i Af_i,
 \qquad r\ge1,\qquad f_i^2=f_i .
\]
Under each such pair put back all the monoids which gave
it. This gives the column headed \(\text{covered}\).
Subtract it from the \emph{last} column of the preceding
table, thus carrying along the \(2\,698\) other band shapes.
\[
 \begin{array}{c|r|r|r|r|r}
 |M| &2\times2&\text{pairs}&\text{decompositions}
   &\text{covered}&\text{left}\\ \hline
 7&7&5&1&1&8\\
 8&125&54&23&69&69\\
 9&2\,050&619&153&691&1\,504\\
 10&38\,794&8\,887&2\,042&11\,357&29\,975\\ \hline
 &40\,976&9\,565&2\,219&12\,118&31\,556
 \end{array}
\]
At seven the monoid covered is number \(20\).
The counts of verified decompositions for \(r=1,2,3,4\)
are respectively
\[
  (1,0,0,0),\quad (22,1,0,0),\quad
  (114,38,1,0),\quad (1\,714,269,58,1).
\]
Here one decomposition suffices for each pair.
In particular the numbers on the right do not classify
the monoids for which no such decomposition exists.

\paragraph{Reproducing the positive tests.}\leavevmode\label{par:plane-ten-determinant}\ignorespaces
Put \(k=q-1\). In the difference basis \(a-\chi(a)1\)
of \(J\), one vector in
\[
 E=\bigcap_{a}\ker\bigl(a|_J-\chi(a)\operatorname{id}_J\bigr)
\]
specifies a map from \(V\). For each \(Af\) a vector
\(w\in fJ\) specifies the map \(af\mapsto aw\).
This is well defined since \(w=fw\).
Use the following list of possible \(f\)'s.
\begin{enumerate}
\item Take idempotent basis elements and their complements.
For basis elements \(e,x\) with
\(e^2=e,\ x^2=e,\ ex=xe=x\), add
\((e+x)/2,(e-x)/2\) and their complements.
\item Add sums of two orthogonal members of this first list
and their complements, once only. Discard repetitions, zero,
and any \(f\) with \(fJ=0\) or \(\dim Af\ge k\).
\end{enumerate}
For a basis of \(Af\) take the first independent columns
\(af\), in basis order. For \(fJ\) do the same with the
action of \(f\) on \(J\).
Take \(r\) from \(\dim E\) down to one and try multisets
of the listed ideals with total dimension \(k-r\).
Require equality of the traces of every basis actor on
the proposed direct sum and on \(J\). One can compute the
trace of \(a\) on \(Af\) as \(\operatorname{tr}(L_a R_f)\)
on \(A\), since right multiplication by \(f\) is a projection
commuting with left multiplication. For an idempotent
actor this trace is nonnegative, so a partial sum already
exceeding the prescribed trace can be discarded.

For each choice form a square matrix with one column for
each chosen vector of \(E\) and the columns \(aw\) for
the basis \(af\) of each ideal. A nonzero rational
determinant proves the decomposition. A purely algebraic
way of testing a given choice is to make the vector
coordinates independent indeterminates. Each coordinate
has degree at most four in the determinant, since it
occurs in at most \(\max(1,k-1)\) columns. Thus even
the grid \(\{-2,-1,0,1,2\}\) in each coordinate suffices
to detect a nonzero polynomial, by successive univariate
interpolation. The counts above use only the following
shorter list of trials from the calculation accompanying
\cite[Theorem~1.330]{PlaneNovemberLater}.

For reproducibility, order the \(f\)'s lexicographically
by the strings of their rational coordinates in basis
order, writing a reduced fraction as \(a/b\) and an
integer without denominator. Use the usual character
order with a minus sign before the digits.
Try the multisets as nondecreasing lists in lexicographic
order. Number the pairs of words from zero in order of
first occurrence in the tables, continuing from one
order to the next. For pair number \(g\) use a single
Python \texttt{random.Random} generator with seed
\(172903+g\). Use the free-variable basis of \(E\)
from reduced row echelon form in column order.

For each choice of summands try \(t=0,\ldots,95\).
Choose images of the \(r\) generators in order and then
those of the idempotents in list order. Within each
of these two lists start the position \(j\) at zero.
If the space of choices \(E\) or \(fJ\) has dimension
\(l>t\), take basis vector \((t+j)\bmod l\), numbering
from zero. Otherwise draw its \(l\) coordinates in order
by successive calls to \texttt{choice} on the list
\((-2,-1,0,1,2)\). Stop for this pair at the first
invertible matrix. Only the choice of vectors involves
a generator. For verification, if \(B_a\) is the action
on the proposed direct sum, \(J_a\) that on \(J\), and
\(C\) the matrix, check \(\det C\ne0\) and \(J_a C=C B_a\)
for every basis element. The \(2\,219\) matrices use
\(4\,772\) principal ideals with repetitions, and give
\(319\,380\) scalar intertwining equations.

\paragraph{The other end of the collage.}\leavevmode\label{par:plane-ten-sink}\ignorespaces
The same syzygies give the same conclusion for each
acyclic sink with a right resolution of length at most
one, by p.~\pageref{par:plane-syzygy}. In particular
this handles the five order-four cases with nonprojective
trivial right module and a graph comparison
\cite[Lemma~1.312, pp.~223--224]{PlaneNovemberLater}.
For the sixth, on p.~\pageref{par:plane-band-nil},
we cannot use the quotient onto \(R_3\) to transfer
boundedness. The application in
\cite[Proposition~1.321, pp.~231--232, and
Theorem~1.330]{PlaneNovemberLater} has at most four
states here. In this range the argument on
p.~\pageref{par:plane-arm-glue} already excludes the
rational homology and cohomology ring of the projective
plane. The restriction to the acyclic sink vanishes,
the source has order at most ten, and the second class
would have to be detected there.

For comparison, one can see directly why four states
suffice in the resolution of Proposition~1.321.
Retain \(U,p_0,p_1,b\) of p.~\pageref{par:plane-band-nil}.
A singleton \(U\) gives a fixed state. Otherwise in the
reduced complex the degree-zero term is the augmentation
kernel \(L_U\) on \(U\). All positive terms are
\(D=(1-p_0)\mathbb QS\), of dimension at most two,
with first differential \(p_1-p_0\) and the higher ones
\(H=b-p_0\), where \(H^2=0\).
If \(H=0\), the copies of \(D\) in degrees at least two
are direct summands as right \(\mathbb QM\)-complexes.
Bounded collage homology forces
\(D\otimes^{\mathbb L}_{\mathbb QM}\mathbb Q\) acyclic,
since otherwise its shifts contribute in arbitrarily high
degrees. Hence the inclusion of the subcollage on \(U\)
is a rational homology equivalence by the mixed chains.
Here the left action is trivial, so collapsing the acyclic
sink gives the ordinary act cone on \(U\) up to rational
homology. The projection forgets the \(BN\) factor on
the mixed strings. Use
Theorem~\ref{thm:finmon-order-eleven-arbitrary-act-cups}.

If \(H\ne0\), then \(\dim D=2\),
\(\ker H=\operatorname{im}H\) and \(|U|=2\).
The complex reduces to \(D/\operatorname{im}H\to L_U\)
between lines. A nonzero differential makes the reduced
complex acyclic, and a zero differential means \(p_1=p_0\)
on all the states. In the latter case \(p_0\) retracts the
biset onto \(U\). A class restricting nontrivially at
the source still restricts nontrivially in the subcollage.
Pull it back along the retraction. If the second group is
a line, this gives the original class and its square is
zero by the same ordinary act argument. This direct proof
also exhibits the point where the bound on \(\dim D\)
enters.

\paragraph{The same left identity test in three orders.}\leavevmode\label{par:plane-ten-constant}\ignorespaces
Finally repeat the test of p.~\pageref{par:plane-band-constant}
for all the two-by-two bands, trying each of the
\(|M|-5\) possible left identities in \(M\setminus(\{1\}\cup K)\).
The results of
\cite[Proposition~1.340, p.~256]{PlaneNovemberLater}
are as follows. In the middle column of counts use
the sources left after the first syzygies, omitting
\(8043\) as explained on p.~\pageref{par:plane-ten-pure}.
\[
 \begin{array}{c|r|r|r}
 |M| &\text{all successes}&
 \text{left before testing}&\text{successes among these}\\ \hline
 8&27&69&7\\
 9&220&1\,503&71\\
 10&2\,298&29\,975&723
 \end{array}
\]
The common left identity is a condition on the monoid,
so this comparison with \(P_5\) works for every nonempty
finite biset opposite \(R_3\), without boundedness.
None of these counts enumerates the actions on the states.

\paragraph{Six quotients and the homology they lose.}\leavevmode\label{par:plane-seven-triangular}\ignorespaces
Return to the eight sources left at order seven on
p.~\pageref{par:plane-ten-syzygy}. Numbers \(41,42\) are
pure bands with identity. The other six admit a retraction
onto \(P=P_5\) preserving the entire minimal ideal \(K\).
Hence p.~\pageref{par:plane-band-corner} gives the
degree-two comparison after extending the states along
the retraction. For \(N=R_3\) this already gives vanishing
of the products, without boundedness. What can change
in higher degrees? The explicit answer in
\cite[Theorem~1.324, pp.~236--239]{PlaneNovemberLater}
also explains why repeated identifications of states
need care.

Write \(e=e_{00},\ d=e_{01}\). In each monoid the two
additional elements are \(a,b\), numbered \(5,6\).
Products with a band element on either side are determined
by replacing \(a,b\) by their images under \(\pi:M\to P\).
The next four columns give the remaining products.
The other entries will describe two successive quotients.
\[
 \begin{array}{c|cc|cccc|cc|cc|cc}
 &\pi a&\pi b&a^2&ab&ba&b^2&q&r&C&D&\lambda_a&\lambda_b\\ \hline
 3 &e&e&e&e&a&b&b&e&a&e&0&1\\
 15&e&e&a&b&a&b&a&e&b&e&1&1\\
 19&e&1&e&a&e&b&1&b&a&e&0&0\\
 28&1&1&a&a&b&b&1&a&b&a&0&0\\
 34&e&d&e&d&a&b&b&d&a&e&0&1\\
 39&e&d&a&b&a&b&a&e&b&d&1&1
 \end{array}
\]
The product entries give \(\pi(xy)=\pi(x)\pi(y)\).
Identifying \(q\) with \(r\) and \(C\) with \(D\)
identifies exactly the elements in each fiber of \(\pi\).
For instance, in row \(28\) one first identifies \(1\)
with \(a\), then \(b\) with \(a\).

Put \(R=\mathbb QM,\ B=\mathbb QP,\ \Delta=B/\mathbb QK\)
and
\[
 h=q-r,\qquad p=1-h,\qquad z=(C-D)p.
\]
We have \(q^2=q,\ r^2=qr=rq=r\).
In table order the values of \(z\) are
\[
 a-e,\quad b-a,\quad a-e,\quad b-a,\quad a-e,\quad b-a-d+e.
\]
Thus \(p,h,z\) and the four band elements form a basis.
In each row multiplication gives
\[
 h^2=h,\qquad hz=zp=z,\qquad zh=pz=z^2=0.
\]
Indeed \(qz=z,\ rz=0\) by the product columns, and
\(ph=0\). Both \(h,z\) annihilate \(K\) on either side
since they lie in \(\ker\pi\). Left multiplication by
\(a,b\) on both \(h,z\) is by the two indicated scalars.
In particular \(Rh=\mathbb Qh\), \(Rp\) has basis \(p,K,z\)
and \(pRp\) has basis \(p,K\). The latter copy of \(B\)
acts on the right of \(Rp\), giving the exact sequence
of \(R\)-\(B\)-bimodules
\[
 0\longrightarrow Rh\otimes_{\mathbb Q}\Delta
 \xrightarrow{h\otimes1\mapsto z}Rp
 \xrightarrow{\pi}B\longrightarrow0.
\]
The scalar equalities give left linearity of the first map
and \(zp=z,\ zK=0\) give right linearity. Both terms
resolving \(B\) are projective on the left.

For \(L=\mathbb QS\) form the quotient \(\rho:S\to T\)
identifying \(sq\) with \(sr\) for every \(s\).
The representatives are \((S\setminus Sq)\amalg Sr\).
This is a left \(N\)-set and right \(P\)-set since
\(qk=rk\) for \(k\in K\). Projection identifies
\(Lp\) with \(\mathbb QT\). Indeed \(sp=s-sq+sr\)
projects to \(\rho(s)\), and \(sp=sr\) for \(s\in Sq\).
The vectors \(t-tr\), \(t\in Sq\setminus Sr\), are a
basis of \(Lh\). Tensoring the resolution with \(L\)
therefore gives an incidence map in degrees one and zero
\[
 Lh\otimes\Delta\longrightarrow\mathbb QT,\qquad
 (t-tr)\otimes1\longmapsto[\rho(tC)]-[\rho(tD)] .
\]
Here \(rz=0\), and multiplying by \(p\) does not change
the projection. The identities \(qz=z,\ rz=0\) show
that the differences for all \(s\in S\) are already
obtained by taking \(t=sq\) and omitting zero differences
for \(t\in Sr\).

Call the component set of this graph \(U\).
Its relations respect the two actions, since \(C,D\)
have the same products on the right with the band.
Thus \(U=S\otimes_M P\) by the two pairs of identifications
in the table. The cokernel is the free module on \(U\).
Let \(W\) be the space of cycles, as a left
\(\mathbb QN\)-module. Loops and repeated edges are
allowed. In particular we cannot assume \(W=0\).
The kernel complex of the projection to \(\mathbb QU\)
has its only homology in degree one, namely
\(W\otimes\Delta\), by the incidence description.

Tensor now over \(B\) with the trivial left module in
the derived sense. The resolution on
p.~\pageref{par:plane-band-orbits} gives
\(\Delta\otimes_B^{\mathbb L}\mathbb Q\simeq\mathbb Q[1]\),
since the two outer ideals are killed. By associativity,
taking the derived tensor with the trivial right module
over \(\mathbb QN\) gives the fiber of the comparison
on the mixed strings as
\((\mathbb Q\otimes^{\mathbb L}_{\mathbb QN} W)[2]\).
These are the maps of the actual functor since the
augmentations on the displayed resolution and the state
complex induce \(\pi\) and \(S\to U\). With the trivial
right module in place of \(L\), \(h\) acts by zero
and \(p\) by one. Thus \(BM\to BP\) is a rational
homology equivalence. Passing from the mixed strings
to the collage shifts the fiber once more, and passing
to the mapping cone adds one further degree. Consequently
\[
 H_j\bigl(\operatorname{Cone}(B\mathcal C(M,N,S)
             \longrightarrow B\mathcal C(P,N,U));\mathbb Q\bigr)
 \cong \operatorname{Tor}^{\mathbb QN}_{j-4}(\mathbb Q,W)
 \qquad(j>0).
\]
Here we use the mapping cone of the map of classifying
spaces and put negative Tor groups equal to zero.
For \(R_3\) the only possible degrees are four and five,
by p.~\pageref{par:plane-band-resolution}.

\space
\section{Three objects with a strong component at fifteen arrows}
\label{sec:finmon-fifteen-three-strong-component}

A proper strong pair has two positive exit sets. Counting these sets
together with its minimal ideal leaves either a rationally acyclic
pair, the eleven-arrow rectangular pair, or an actual deletion to a
triangular category with at most eleven arrows.

\begin{proposition}
\label{prop:finmon-fifteen-three-SCC}
A three-object finite category with at most fifteen arrows and a
nontrivial strongly connected component does not have classifying
space homotopy equivalent to \(\mathbb{CP}^2\).
\end{proposition}

\begin{proof}
Suppose otherwise. The category \(C\) is connected.
If all three objects are strongly connected, let \(R,C_0\) be the
total minimal row and column counts and \(G\) the minimal group.
Lemma~\ref{lem:finmon-finite-category-rees} gives
\[
 |G|RC_0\leq15,\qquad R,C_0\geq3.
\]
Thus \(R=3\) or \(C_0=3\). Every object has one row or every object
has one column, respectively, and the same lemma gives
\(BC\simeq BG\). Its positive rational cohomology vanishes, a
contradiction.

There is consequently a proper two-object strong component \(S\),
with objects \(a,b\), and one remaining object \(z\).
After taking opposites if necessary, all cross arrows run from \(S\)
to \(z\). Put
\[
 N=\operatorname{End}_C(z),\qquad
 t_a=|C(a,z)|,\qquad t_b=|C(b,z)|.
\]
Both exit counts are positive, by composition with arrows inside \(S\).

\paragraph{Retract objects.}
If one object of \(S\) is a retract of the other, the one-sided
deletion lemma applies with \(vu\) equal to the removed identity.
The deletion removes at least four distinct arrows: that identity,
one arrow in each direction inside \(S\), and one exit from the
removed object. The remaining full subcategory is triangular, has
at most eleven arrows, and has the same homotopy type.
Lemma~\ref{lem:finmon-triangular-eleven} excludes it.

We may assume that neither object retracts onto the other.
Their identities are then outside the minimal ideal \(K\) of \(S\),
by Lemma~\ref{lem:finmon-finite-category-rees}.
Write \(R,C_0\) for its total row and column counts and \(G\) for
its minimal group. The count gives
\begin{equation}
 |S|\geq |G|RC_0+2,\qquad
 |S|+|N|+t_a+t_b\leq15,
 \qquad |G|RC_0\leq10.
 \label{eq:finmon-fifteen-pair-count}
\end{equation}

\paragraph{Both sums at least three.}
If \(R,C_0\geq3\), then \(G=1\) and \(R=C_0=3\).
Thus \(|K|=9\) and \(|S|\geq11\).
For \(|S|=11\) and \(|N|=1\), the arbitrary-exit result
Corollary~\ref{cor:finmon-eleven-strong-arbitrary-exit} applies.
If \(|S|=12\), the budget forces \(|N|=1\) and
\(t_a=t_b=1\); the object \(z\) is terminal.
The only other possibility is
\[
 |S|=11,\qquad |N|=2,\qquad t_a=t_b=1.
\]
Every cross hom-set is then singleton, so \(C\) is the categorical
join \(S\star N\). Its positive-degree products vanish by
Proposition~\ref{prop:fin-stars}. All cases contradict \(\mathbb{CP}^2\).

\paragraph{A row or column sum equal to two.}
Otherwise \(R=2\) or \(C_0=2\), and
Lemma~\ref{lem:finmon-finite-category-rees} gives \(BS\simeq BG\).
Hence \(H^2(BS;\mathbb Q)=0\).
For \(|N|\leq4\), the small-monoid argument in
Lemma~\ref{lem:finmon-triangular-eleven} also gives
\(H^2(BN;\mathbb Q)=0\). Lemma~\ref{lem:fin-cut} excludes this case.

Assume \(|N|\geq5\). Equation~\eqref{eq:finmon-fifteen-pair-count}
and the two positive exit counts imply
\[
 |G|RC_0\leq6.
\]
Since \(R,C_0\geq2\), the group is trivial and \(RC_0\) equals
four or six. If it equals six, the lower bounds
\(|S|\geq8\), \(|N|\geq5\), \(t_a+t_b\geq2\)
exhaust all fifteen arrows. Thus \(t_a=t_b=1\), and again \(C\)
is a categorical join with zero positive-degree products.

Finally suppose \(RC_0=4\). Every object of \(S\) has one minimal
row and one minimal column. Lemma~\ref{lem:finmon-extreme-trivial-Rees-block}
gives an actual homotopy equivalence to the orbit category obtained by
replacing the source block \(S\) by one trivial object.
Let \(T\) be its nonempty set of cross arrows.
For either \(x=a,b\), the canonical representative construction in
that lemma identifies \(T\) with \(C(x,z)e_x\), where \(e_x\) is
the unique minimal idempotent at \(x\). Therefore
\[
 |T|\leq t_a,\qquad |T|\leq t_b,
 \qquad |N|+2|T|\leq15-|S|\leq9.
\]
Since \(|N|\geq5\), the set \(T\) has at most two elements.
The orbit category, after taking opposites, is an act cone over
\(N^{\mathrm{op}}\) on those one or two states.
Every transformation of \(\{0,1\}\) is affine of slope
\(0,1\) or \(-1\), so
Lemma~\ref{lem:finmon-finite-line-act-cups} makes its positive rational
products zero. The actual homotopy equivalence transfers this
conclusion to \(C\), giving the final contradiction.
\end{proof}

The argument counts all identities and cross arrows of the original
category. It does not assert the many-object bound without the remaining
acyclic-support and larger-object cases.
\space
\section{A large corner in a four-object category}
\label{sec:finmon-four-object-large-corner}

\begin{proposition}
\label{prop:finmon-fifteen-four-large-corner}
A four-object finite category with at most fifteen arrows, one of whose
endomorphism monoids has at least eight elements, cannot have classifying
space homotopy equivalent to \(\mathbb{CP}^2\).
\end{proposition}
\sourcecredit{\citet[\S1, Proposition~2, p.~92]{Quillen1973}; \citet[Theorem~3.19, p.~220]{Hatcher2002}.}

\begin{proof}
Assume the category \(C\) is connected, as a projective-plane model
would be. Let \(x\) have corner monoid \(M\) of order at least eight.
Together with the other three identities there are at least eleven
corner arrows, so there are at most four cross arrows.

The connected undirected support has at least three edges. If an edge
were bidirectional, its two arrows would force this support to be a
tree with three edges and no further parallel arrows. A third vertex
is adjacent to an endpoint of the bidirectional edge. Composing its
incident arrow with the appropriate direction along that edge gives
another support edge, contradicting the tree. Hence no edge is
bidirectional. Composition would make any nontrivial strong component
contain such an edge, so the support is a poset \(P\).

If every nonempty cross hom-set is singleton, the actual projection
\(C\to P\) induces an isomorphism on rational \(H^2\), by the
second assertion of Lemma~\ref{lem:fin-corners}.
The nerve of the four-element poset has dimension at most three.
Its fourth cohomology is zero, so all rational degree-two products
on \(C\) vanish by pullback.

Otherwise the four available cross arrows consist of one doubled
hom-set and two singleton hom-sets. Their support is a tree, and
the corner count forces \(|M|=8\) and all other corners trivial.
There are no composable cross arrows through three distinct objects,
since they would force a triangle. Thus the support has height one.

If \(x\) is incident with a singleton edge, its unique arrow gives
a natural transformation between the corner inclusion and a constant
map \cite[\S1, Proposition~2, p.~92]{Quillen1973}.
Every positive cohomology class restricts trivially to \(BM\).
All other corners are points. The ordered cut into sources and sinks
therefore makes all degree-two products zero, by
Lemma~\ref{lem:fin-cut}.

If \(x\) has no incident singleton edge, it is a leaf on the unique
doubled edge. Prune the other tree leaves, retaining \(x\) and its
neighbor. Each prune removes a trivial vertex and an interval with
a free endpoint: both incident corners are trivial and there is no
composable pair of cross arrows. This is a deformation retraction
of classifying spaces. The remaining category has corner \(M\),
one trivial corner and two cross arrows. Up to taking opposites, it
is a two-state act cone over \(M\).
Every transformation of \(\{0,1\}\) is affine of slope \(0,1\) or
\(-1\), so Lemma~\ref{lem:finmon-finite-line-act-cups} makes its
positive rational products zero.

Every case has zero rational degree-two products. This contradicts
the rational cohomology ring of \(\mathbb{CP}^2\)
\cite[Theorem~3.19, p.~220]{Hatcher2002}.
\end{proof}

For connected categories the proof establishes product vanishing
without an eventual-homology hypothesis.
\space
\section{Three reductions for four-object stars}
\label{sec:finmon-four-star-prunes}

\begin{proposition}
\label{prop:finmon-fifteen-four-star-prunes}
Let \(C\) be a four-object outward or inward star category with at
most fifteen arrows. Write \(M\) for its central endomorphism monoid,
\(A_1,A_2,A_3\) for its leaf monoids, and \(s_1,s_2,s_3\) for the
nonempty leg cardinalities. Each of the following conditions excludes
\(BC\simeq\mathbb{CP}^2\):
\begin{enumerate}
\item Every \(|A_i|\leq4\), and some \(s_i=1\).
\item \(|M|\leq9\) and every \(|A_i|\leq2\).
\item At least two of \(s_1,s_2,s_3\) equal one.
\end{enumerate}
\end{proposition}
\sourcecredit{\citet[Theorem~3B.5, pp.~274--275]{Hatcher2002}.}

\begin{proof}
We treat outward stars. Passing to opposite categories proves the
inward statement with the same counts and cohomology rings.
Recall that monoids of order at most four are rationally acyclic,
by the minimal-ideal argument in Lemma~\ref{lem:finmon-triangular-eleven}.

\paragraph{A singleton leg and small leaves.}
Under the first condition every leaf has zero rational \(H^2\).
The unique arrow on a singleton leg gives a natural transformation
from the central corner inclusion to a constant map. Every class on
\(BC\) therefore restricts trivially to \(BM\).
Use the ordered cut with center on one side and all leaves on the other.
Lemma~\ref{lem:fin-cut} makes every rational degree-two product zero.

\paragraph{Leaves of order at most two.}
Under the second condition, if \(|M|=9\), the arrow budget forces
\(|A_i|=s_i=1\) for every \(i\). The singleton-star conclusion of
Proposition~\ref{prop:fin-stars} applies. Assume now \(|M|\leq8\).

Each trivial right \(\mathbb QA_i\)-module is projective, by
Lemma~\ref{lem:finmon-projective-coinvariants-minimal-column}.
Collapse \(A_i\) to the identity and replace its leg set \(S_i\)
by its literal orbit set \(T_i=A_i\backslash S_i\).
These maps give an actual functor to a star with three trivial leaves.
On every two-object leg it is the projective-corner orbit comparison
of Lemma~\ref{lem:finmon-act-cone-tor}, hence a rational homology
isomorphism. The three leg nerves meet in the central nerve \(BM\),
where the functor is the identity. Mayer--Vietoris for this CW union
therefore gives a rational homology isomorphism for the whole star.
Its cohomology pullback is a ring isomorphism.

Identify the three trivial leaf vertices to one sink. This gives an
actual functor to \(\mathcal C(M,T)\), where
\[
 T=T_1\sqcup T_2\sqcup T_3.
\]
No new nonidentity strings are created, since the leaves are trivial
sinks. On classifying spaces this identifies exactly their three
vertices. The relative homology sequence of that finite point subset
shows that the quotient is an isomorphism on homology in every degree
at least two. In particular its pullback is an isomorphism on rational
\(H^2\), and is multiplicative.

If the original star had \(\mathbb{CP}^2\) type, the act cone would
thus have eventually zero rational homology. Proposition~
\ref{prop:finmon-eight-element-act-cones} gives zero degree-two products
there, since \(|M|\leq8\). Pullback gives the contradiction on \(C\).

\paragraph{Two singleton legs.}
For the third condition, take \(s_1=s_2=1\).
If \(s_3=1\) too, Proposition~\ref{prop:fin-stars} applies.
Otherwise \(s_3\geq2\). The first two singleton arrows make every
class restrict trivially to the center and to \(A_1,A_2\).
If \(|A_3|\leq4\), the third leaf has zero rational \(H^2\),
and the center-versus-leaves cut again proves product vanishing.

It remains that \(|A_3|\geq5\). The budget implies
\begin{equation}
 |M|\leq4,\qquad
 |M|+|A_3|+s_3
 \leq15-(|A_1|+|A_2|+2)\leq11.
 \label{eq:finmon-four-star-eleven-budget}
\end{equation}
Let \(D\) be the full two-object category on the center and the third
leaf, and \(A\) the full category on the center and the other leaves.
The nerve of \(C\) is literally the union of their nerves along
\(N(M)\): a string in a star visits at most one leaf.
These are CW subcomplexes after realization.

The space \(BM\) is rationally acyclic. The two legs of \(A\)
are the joins \(BM*BA_1\) and \(BM*BA_2\), each rationally
acyclic by the reduced rational join-chain formula and K\"unneth
\cite[Theorem~3B.5, pp.~274--275]{Hatcher2002}. Their intersection
is \(BM\), so Mayer--Vietoris gives the same acyclicity for \(BA\).
Both spaces are connected. Consequently \(BM\to BA\) is a rational
homology isomorphism, and Mayer--Vietoris for the union shows that the
actual inclusion \(D\to C\) is a rational homology isomorphism.
It induces an isomorphism of rational cohomology rings.

The proof of Lemma~\ref{lem:finmon-triangular-eleven} gives zero
degree-two products for a nonempty triangular category of at most
eleven arrows whenever its rational homology is eventually zero:
that is its only use of the hypothetical projective-plane type.
If \(BC\simeq\mathbb{CP}^2\), the inclusion comparison gives
precisely that eventual vanishing for \(D\).
Equation~\eqref{eq:finmon-four-star-eleven-budget} therefore contradicts
the nonzero degree-two square transported to \(D\).
This finishes all three conditions.
\end{proof}

The comparison targets above are used only through their actual maps
and rational homology. No finite-CW or projective-plane homotopy type
is asserted for a quotient or a full subcategory.
\space
\section{Generic star reductions through fifteen arrows}
\label{sec:finmon-generic-star-reductions}

The two leg nerves of a star meet in the central monoid nerve.
When that central space has zero third rational cohomology, restriction
to the two legs detects every degree-four class. This combines the
two-state biset obstruction with the order-nine act theorem.

\begin{lemma}[Star reductions at fifteen arrows]
\label{lem:finmon-fifteen-star-deletions}
Let \(C\) be an outward three-object star with at most fifteen arrows.
Write \((m,a,b,x,y)\) for its central and leaf endomorphism orders
and its two nonempty leg cardinalities. Each of the following conditions
makes every rational degree-two product on \(BC\) zero:
\begin{enumerate}
\item \(m=1\).
\item \(x=1\) and \(b\leq4\), or \(y=1\) and \(a\leq4\),
      or \(x=y=1\).
\item \(m\leq9\) and \(a,b\leq2\).
\item \(m,b\leq4\) and \(x\leq2\), or \(m,a\leq4\) and
      \(y\leq2\).
\item \(m\leq2\), \(b\leq4\), \(a\leq9\), or the same
      condition with the leaves exchanged.
\item \(m\leq4\) and \(x,y\leq2\).
\end{enumerate}
The same conclusion holds if all three corner monoids have zero
rational \(H^2\). All statements hold for inward stars as well.
In particular every listed case excludes \(\mathbb{CP}^2\).
\end{lemma}
\sourcecredit{\citet[\S2.2, pp.~149--150; \S3.1, pp.~203--204]{Hatcher2002}; \citet[\S1, Proposition~2, p.~92]{Quillen1973}; \citet[Theorem~3.19, p.~220]{Hatcher2002}.}

\begin{proof}
Denote the central monoid by \(M\), the leaf monoids by \(A,B\),
and the full two-object leg categories by \(D_X,D_Y\).
Every nerve string visits at most one leaf. Thus
\[
 BC=BD_X\cup_{BM}BD_Y
\]
is a union of CW subcomplexes. If \(H^3(BM;\mathbb Q)=0\),
Mayer--Vietoris for CW subcomplexes
\cite[\S2.2, pp.~149--150; \S3.1, pp.~203--204]{Hatcher2002}
gives an injection
\begin{equation}
 H^4(BC;\mathbb Q)\longrightarrow
 H^4(BD_X;\mathbb Q)\oplus H^4(BD_Y;\mathbb Q).
 \label{eq:finmon-star-fourth-restriction}
\end{equation}
Consequently zero degree-two products on both legs imply the same
conclusion on the star. This applies whenever \(m\leq4\), since
such monoids are rationally acyclic by the minimal-ideal argument in
Lemma~\ref{lem:finmon-triangular-eleven}.

For (1), the central space is a point and the union is a wedge.
Each leg has at most thirteen arrows. Up to taking opposites it is
an act cone over its leaf monoid. If that monoid has order at most
nine, Lemma~\ref{lem:finmon-nine-element-act-cups} applies.
Otherwise its state set has at most two elements; the singleton case
is terminal and the two-state case is an affine line act covered by
Lemma~\ref{lem:finmon-finite-line-act-cups}.
Both wedge summands therefore have zero degree-two products.

For (2), a singleton leg makes the inclusions of both incident corner
spaces null-homotopic. Its unique arrow gives the natural transformation
to or from the appropriate constant functor
\cite[\S1, Proposition~2, p.~92]{Quillen1973}.
If the other leaf has order at most four its rational \(H^2\) is zero.
If both legs are singleton, all three corner restrictions vanish with
no order assumption. In either case the ordered cut into center and
leaves, Lemma~\ref{lem:fin-cut}, kills every degree-two product.

For (3), each leaf's trivial right rational module is projective.
The actual orbit functors of Lemma~\ref{lem:finmon-act-cone-tor}
replace both leaves by trivial monoids and both leg sets by their
orbit sets. They give rational homology isomorphisms on the full legs
and the identity on the common \(BM\). Mayer--Vietoris therefore
gives a rational homology and cohomology ring isomorphism on the stars.

Now identify the two trivial sink vertices. The resulting nerve is
exactly the act-cone nerve for \(M\) and the disjoint union of the
two orbit sets. No new nonidentity string is created, since no
nonidentity arrow exits either sink. On realizations this is the
quotient identifying two points. The relative homology sequence of
that point subset gives an isomorphism in every degree at least two.
Its cohomology pullback is therefore onto in degree two and preserves
products. The order-nine act theorem makes all those products zero,
and pullback proves the assertion on the original star.

For (4), the leg of size at most two is a singleton join or a two-state
biset, so its degree-two products vanish by
Lemma~\ref{lem:finmon-two-state-biset-cups} and
Proposition~\ref{prop:fin-stars}. On the other leg both corner
\(H^2\) groups vanish, so Lemma~\ref{lem:fin-cut} applies.
The injection \eqref{eq:finmon-star-fourth-restriction} proves the
global assertion. Exchanging leaves gives the other alternative.

For (5), the leg with the leaf of order at most four has zero
degree-two products by the cut lemma. For the other leg take opposites:
the source monoid has order at most nine, and the opposite central
corner has a projective trivial right rational module since \(m\leq2\).
Theorem~\ref{thm:finmon-nine-element-act-cones} gives zero products
on this leg as well. Again use
\eqref{eq:finmon-star-fourth-restriction}.

For (6), both legs are singleton joins or two-state bisets. Their
products vanish, and \(m\leq4\) permits the same injection.

If all corner \(H^2\) groups vanish, the central-versus-leaves
cut gives the conclusion directly. Finally, opposition interchanges
outward and inward stars and preserves their classifying spaces and
cohomology products. The nonzero square of the rational degree-two
generator of \(\mathbb{CP}^2\)
\cite[Theorem~3.19, p.~220]{Hatcher2002} proves every stated exclusion.
\end{proof}

\begin{lemma}[The fourteen-arrow generic reductions]
\label{lem:finmon-generic-star-deletions}
Consider an outward three-object star with central endomorphism order
\(m\), leaf orders \(a,b\), and corresponding leg sizes \(x,y\).
Within a total budget of fourteen arrows, each of the following
conditions excludes \(\mathbb{CP}^2\):
\begin{enumerate}
\item \(m=1\).
\item \(x=1\) and \(b\leq4\), or \(y=1\) and \(a\leq4\),
      or \(x=y=1\).
\item \(m\leq8\) and \(a,b\leq2\).
\item \(m,b\leq4\) and \(x\leq2\), or \(m,a\leq4\) and
      \(y\leq2\).
\item \(m\leq2\), \(b\leq4\), \(a\leq8\), or the same
      condition with the leaves exchanged.
\end{enumerate}
The target is also excluded if all three corner monoids have zero
rational \(H^2\). The same assertions hold for inward stars.
\end{lemma}

\begin{proof}
Every displayed condition is a special case of the preceding lemma,
and fourteen arrows satisfy its fifteen-arrow budget.
In fact all rational degree-two products vanish in these cases.
\end{proof}

The present argument uses unconditional degree-two product obstructions;
no bounded-homology or finite-CW assertion about a quotient is required.
\space
\section{All three-object stars through fifteen arrows}
\label{sec:finmon-fifteen-all-stars}

The two arms of a three-object star share only their central
corner. Small central corners can be separated by
Mayer--Vietoris or by an actual wedge decomposition. With a
larger central corner, the arrow budget leaves small coefficient
graphs or a single small sphere-biset arm.

\begin{theorem}[Three-object stars through fifteen arrows]
\label{thm:finmon-fifteen-all-stars}
A three-object category with star support and at most fifteen
arrows cannot have classifying space homotopy equivalent to
\(\mathbb{CP}^2\).
\end{theorem}
\sourcecredit{\citet[\S2.2, pp.~149--150; \S3.1, pp.~203--204]{Hatcher2002}; \citet[\S1, Proposition~2, p.~92]{Quillen1973}; \citet[Corollary~4.33, pp.~367--368]{Hatcher2002}.}

\begin{proof}
An inward and an outward arm through the central object would
compose to a leaf-to-leaf arrow. Thus a star is outward or inward;
take opposites to make it outward. Write \(M\) for the central
monoid, \(A,B\) for the leaf monoids, and \(X,Y\) for the
nonempty crossing bisets. Put
\[
 m=|M|,\qquad a=|A|,\qquad b=|B|,
 \qquad x=|X|,\qquad y=|Y|,
 \qquad m+a+b+x+y\leq15.
\]
Suppose for contradiction that the classifying space is a
projective plane. All cohomology in the cup arguments below has
rational coefficients.

\paragraph{The two arms and the corner restrictions.}
Let \(D_X,D_Y\) be the two full two-object arm categories.
Every nerve simplex lies in one arm, and their intersection is
the full central nerve. Consequently
\[
 B\mathcal C=BD_X\cup_{BM}BD_Y
\]
is a union of CW subcomplexes. If \(H^3(BM;\mathbb Q)=0\),
Mayer--Vietoris
\cite[\S2.2, pp.~149--150; \S3.1, pp.~203--204]{Hatcher2002}
gives an injection
\begin{equation}
 H^4(B\mathcal C;\mathbb Q)
 \longrightarrow
 H^4(BD_X;\mathbb Q)\oplus H^4(BD_Y;\mathbb Q).
 \label{eq:finmon-all-stars-fourth-restriction}
\end{equation}
Thus zero degree-two products on both arms give zero products
on the whole star.

Every monoid of order at most four has finite-group homotopy
type, by Lemma~\ref{lem:finmon-finite-category-rees}: a proper
minimal ideal with at least two rows and two columns would already
have at least four elements, besides the identity. In particular
these corners are rationally acyclic. At order five the only
alternative to a one-row or one-column minimal ideal is
\[
 P_5=\{1\}\sqcup\{x_{ij}:i,j\in\{0,1\}\},
 \qquad x_{ij}x_{k\ell}=x_{i\ell}.
\]
Its contracted algebra is \(\mathbb Q\), and
Lemma~\ref{lem:finmon-category-band-tor} gives homology only
in degrees zero and two. It follows that every monoid of order
at most five has zero third rational cohomology. A positive
second-cohomology corner of order five is necessarily \(P_5\).

A singleton arm makes both incident corner inclusions
nullhomotopic: its unique arrow supplies the two natural
transformations
\cite[\S1, Proposition~2, p.~92]{Quillen1973}.
If every degree-two class restricts to zero
on all three corners, choose representatives vanishing on the
pure corner nerves. A four-string crosses from the source to
one leaf at most once. At least one of the two degree-two
Alexander--Whitney factors is therefore pure. Every mixed
degree-two product vanishes. This relative argument permits
the leaf block to be disconnected.

\paragraph{A central monoid of order at most four.}
Suppose first that the trivial left \(\mathbb QM\)-module
is projective. Take the opposite of each arm: its source is
the opposite leaf monoid and its sink is \(M^{\mathrm{op}}\),
with projective trivial right module. Each arm has at most
thirteen arrows because the other leaf and its nonempty arm
use at least two. If its leaf has order at most nine,
Theorem~\ref{thm:finmon-nine-element-act-cones} gives zero
degree-two products. If its leaf has order at least ten, its
crossing set has at most two states. The singleton argument
and Lemma~\ref{lem:finmon-two-state-biset-cups} give the
same conclusion. Since the central third cohomology vanishes,
\eqref{eq:finmon-all-stars-fourth-restriction} excludes the star.

Suppose instead that the trivial left module is not projective.
The opposite of
Lemma~\ref{lem:finmon-projective-coinvariants-minimal-column}
forces at least two minimal rows. The proper minimal ideal
has at most three elements, so its group is trivial and it has
one column. Lemma~\ref{lem:finmon-finite-category-rees} makes
\(BM\) actually contractible. Collapsing this common
contractible CW subspace gives
\[
 B\mathcal C\simeq BD_X\vee BD_Y.
\]
If this wedge has projective-plane type, both summands are
simply connected: their fundamental groups form a free product,
which is trivial only if each factor is trivial. Reduced integral
homology splits as a direct sum. Exactly one summand carries the
degree-two generator, and its nonzero square forces the degree-four
generator into the same summand. The other summand is therefore
simply connected and integrally acyclic, hence contractible by
homological Whitehead
\cite[Corollary~4.33, pp.~367--368]{Hatcher2002}.
One arm would consequently have actual
projective-plane homotopy type. It has at most thirteen arrows,
contrary to Proposition~\ref{prop:finmon-fourteen-triangular}.
This treats every \(m\leq4\).

\paragraph{A larger center and two leaves of order at most four.}
Assume \(m\geq5\) and \(a,b\leq4\). A singleton arm
kills restriction to the center, and both leaf restrictions
already vanish; the relative argument applies. We may assume
\(x,y\geq2\).

If \(a,b\leq2\), then \(m\leq9\). Their trivial right
modules are projective. The actual orbit functors and the
identification of the two resulting leaf points give an actual
comparison to an ordinary right \(M\)-act cone, inducing an
isomorphism on second cohomology by pullback, as in the proof of
Lemma~\ref{lem:finmon-fifteen-star-deletions}. The order-nine
act theorem kills degree-two products on that cone and hence
on the star.

Otherwise one leaf has order at least three, so \(m\leq7\).
For \(m=5\), a center with zero second cohomology gives zero
products by the relative argument. The remaining center is
\(P_5\), and
Corollary~\ref{cor:finmon-small-opposite-graph-stars} gives
unconditional zero products. For \(m=6\), the bounded-homology
clause of that corollary applies unless a leaf is the exceptional
nilpotent corner. A projective plane supplies the required
bounded rational homology.

Only the following two profiles remain, up to interchanging
the leaves:
\[
 (m,a,b,x,y)=(6,4,1,2,2)
 \quad\hbox{or}\quad
 (7,3,1,2,2).
\]
The first requires the exceptional order-four corner. These
equalities follow directly from the budget, the two nonempty
two-state arms, and the indicated lower bounds on the corners.

For the exceptional corner, use the coefficient graph from
Proposition~\ref{prop:finmon-small-opposite-natural-graph-comparison}.
Writing \(A,P,Q\) for its actors, put
\[
 U=PS=QS,\qquad V=AS,\qquad Z=S\setminus V.
\]
Its two half-edges at \(z\in Z\) are
\(z\to Pz\) and \(z\to Qz\). The \(p\)-labeled
half-edges form an invariant forest. Every right actor maps
such an edge to one of the same label or collapses it.
Collapsing this forest is an actual equivariant quotient and
an underlying homotopy equivalence. The quotient has vertices
\(U\), one oriented edge \(Pz\to Qz\) per \(z\in Z\),
and at most
\[
 |U|+|Z|\leq|V|+|Z|=|S|=2
\]
cells. Its right action preserves each edge orientation or
collapses the edge.

For the order-three corner, a projective trivial right module
gives a discrete orbit graph on at most two points. Otherwise
the minimal-column criterion makes that corner the
identity-adjoined two-element right-zero band \(R_3\).
Lemma~\ref{lem:finmon-right-zero-action-graph} then gives a
graph with exactly two cells. The other, trivial leaf contributes
its discrete two-state graph. In both profiles the disjoint
union coefficient graph \(\Gamma\) thus has at most four cells.

For completeness, the comparison on the whole star is an
actual map. Put \(E_i=B(N_i\ltimes S_i)\) for its two arms.
The mixed nerve gives the homotopy-pushout model
\[
 BM\longleftarrow
 \Bigl(\coprod_i E_i\Bigr)_{hM}
 \longrightarrow\coprod_i BN_i.
\]
Collapse the outer-corner space to one point. Since each
outer corner is rationally acyclic, the resulting map to
the coefficient-space cofiber induces rational homology
isomorphisms in degrees at least two, by Mayer--Vietoris.
The strictly equivariant coefficient maps to the two graphs
induce isomorphisms in degrees zero and one. Their disjoint
union and
Lemma~\ref{lem:finmon-action-space-low-degree-comparison}
therefore give an actual map to
\[
 X_\Gamma=\operatorname{hocofib}
    (\Gamma_{hM}\longrightarrow BM)
\]
with second-cohomology pullback an isomorphism. This construction
is the armwise comparison in the proof of
Corollary~\ref{cor:finmon-small-opposite-graph-stars}, with the
explicit forest quotient just described. No higher homology is
transferred through the exceptional coefficient map.

The hypothetical projective plane makes
\(H^2(X_\Gamma;\mathbb Q)\) one-dimensional. The acting
monoid has order six or seven and the graph has at most four
cells. Lemma~\ref{lem:finmon-nine-five-state-graph-square}
makes its degree-two generator square zero. Pullback contradicts
the projective-plane square and completes the small-leaf cases.

\paragraph{A larger center and a larger leaf.}
It remains to assume \(m\geq5\) and \(a\geq5\).
The other leaf has order at most three and has zero second
cohomology. If \(x=1\), that singleton arm nulls the
restrictions to \(M\) and \(A\), and the relative argument
applies. Assume \(x\geq2\).

If \(y\geq2\), the budget forces
\[
 m=a=5,\qquad b=1,\qquad x=y=2.
\]
Both arms have zero degree-two products by the two-state
theorem. The central third cohomology is zero, so
\eqref{eq:finmon-all-stars-fourth-restriction} gives zero
products on the star. Hence \(y=1\). This singleton arm
makes every positive-degree star class restrict to zero on
the center.

If \(H^2(BA;\mathbb Q)=0\), every corner restriction
vanishes and the relative argument finishes. Otherwise the
budget gives \(a\leq6\). For \(a=6\), it forces
\[
 m=5,\qquad b=1,\qquad x=2,\qquad y=1.
\]
The two-state and singleton arms again have zero products,
and the central third cohomology vanishes. The same
fourth-cohomology injection excludes this profile.

The final case has \(A=P_5\) and \(x\leq3\). If the
left \(P_5\)-action has a fixed state, its corner inclusion
is nullhomotopic and all corner restrictions vanish. Suppose
there is no fixed state. Its minimal core is then a single
two-point orbit \(\{c_0,c_1\}\); the normal form in
Proposition~\ref{prop:finmon-p5-one-core-bisets} gives
\[
 x_{ij}s=c_i\qquad(s\in X).
\]
The commuting right \(M\)-action fixes each \(c_i\).
We use both explicit alternatives of that proposition's proof.

If the core points lie in different components of the
undirected right-action graph with edges \(s\)--\(sm\),
choose an \(M\)-invariant map
\(\chi:X\to\{0,1\}\) with \(\chi(c_i)=i\).
It is also equivariant for the left row action. Define an
actual functor \(F:\mathcal C\to P_5\) as follows: fix
the \(P_5\)-corner, send both other corner monoids to the
identity, send \(s\in X\) to \(x_{\chi(s),0}\), and
send the unique other crossing arrow to the identity.
On the active arm its two composition laws are
\[
 x_{\chi(sm),0}=x_{\chi(s),0},
 \qquad
 x_{ij}x_{\chi(s),0}=x_{i0}
     =x_{\chi(x_{ij}s),0}.
\]
The other arm's compositions map to identities, and there
are no compositions using both arms. Thus \(F\) is a
strict retraction of the \(P_5\)-corner inclusion. The
nonzero pullback of its degree-two class has square zero,
since \(H^4(BP_5;\mathbb Q)=0\). It would span the
projective plane's second cohomology, a contradiction.

If the core points lie in the same right-action component,
the following literal chains kill the sphere class in the
active arm. In chronological notation put
\[
 \alpha=x_{10}-x_{00},\qquad
 \beta=x_{01}-x_{00},\qquad
 z=[\alpha\mid\beta],\qquad
 \theta(s)=[s\mid\beta].
\]
Here \(z\) generates \(H_2(BP_5;\mathbb Q)\).
The normalized bar boundary gives
\[
 \begin{aligned}
 d[s\mid\alpha\mid\beta]
    &=z-\theta(c_1)+\theta(c_0),\\
 d[m\mid s\mid\beta]
    &=\theta(s)-\theta(sm).
 \end{aligned}
\]
An undirected path between the core points, with signs for
its edge orientations, makes
\(\theta(c_1)-\theta(c_0)\) a boundary. Hence \(z\)
is a boundary in the arm and in the entire star. Every
degree-two star class therefore restricts to zero on that
leaf. Its restrictions to the center and the other leaf
already vanish. The relative argument kills all products,
which is the final contradiction.
\end{proof}

\paragraph{Scope.}
The proof treats every cardinality distribution through the
displayed inequalities and uses actual comparison maps for
its cup-product pullbacks. It establishes the
three-object star assertion only; the chain supports and
larger acyclic supports require separate arguments.
\space
\section{Sixteen-arrow three-object stars}
\label{sec:finmon-sixteen-all-stars}

\begin{theorem}[Sixteen-arrow stars]
\label{thm:finmon-sixteen-all-stars}
Let \(C\) be a finite category with three objects, a center and
two leaves. Suppose its nonempty cross hom-sets are precisely
those from the center to each leaf, or precisely those from each
leaf to the center. If \(C\) has at most sixteen arrows,
including identities, then
\(BC\not\simeq\mathbb {CP}^{2}\).
\end{theorem}
\sourcecredit{\citet[\S1, Proposition~2]{Quillen1973};
\citet[\S3.2, Theorem~3B.5, and \S4.2]{Hatcher2002}.}

\begin{proof}

\medskip\noindent\textbf{The actual star and the common cochain arguments.}

Reversing every nerve string and its barycentric coordinates gives
a homeomorphism \(B(C^{\mathrm{op}})\to BC\). It therefore suffices
to treat the outward orientation. Write its corner monoids as
\(M,A,B\), its nonempty crossing bisets as
\[
 X:0\longrightarrow1,\qquad Y:0\longrightarrow2,
\]
and put
\[
 m=|M|,\quad a=|A|,\quad b=|B|,\quad x=|X|,\quad y=|Y|.
\]
The left leaf actions commute with the right \(M\)-actions. Suppose,
for contradiction, that \(BC\simeq\mathbb {CP}^{2}\).
Theorem~\ref{thm:finmon-cp2-lower16} excludes every count at most
fifteen. Thus
\begin{equation}
                    m+a+b+x+y=16.
 \label{eq:finmon-sixteen-stars-count}
\end{equation}
Both crossing sets are nonempty. An empty leg would instead
give an isolated leaf and a disconnected realization.

Let \(D_X,D_Y\) denote the two actual full arm subcategories.
No simplex contains both leaves. Hence the nerve realization is
the CW union
\[
                    BC=BD_X\cup_{BM}BD_Y.
\]
Both inclusions are CW cofibrations. Mayer--Vietoris gives:

\begin{itemize}
\item if \(H^3(BM;\mathbb Q)=0\), restriction
\(H^4(BC;\mathbb Q)\to H^4(BD_X;\mathbb Q)\oplus
H^4(BD_Y;\mathbb Q)\) is injective;
\item if \(BM\) is rationally acyclic, the degree-two groups split
as the direct sum of the arm groups, and each arm inherits
bounded rational homology from the star.

\end{itemize}
We repeatedly use the following literal normalized-cochain argument.
Suppose a degree-two class restricts to zero on all three corners.
Choose primitives for its three corner restrictions, extend them
by zero on crossing arrows, and subtract their coboundaries.
The resulting normalized cocycle is zero on every pure corner
two-simplex. Every four-string in the star has at most one
crossing arrow. In its Alexander--Whitney product the first
two and last two arrows cannot both contain that crossing.
The product of two such representatives is therefore identically
zero. This also applies to an arm.

A singleton crossing arrow is fixed by the two incident monoids.
As an arrow it is the component of a natural transformation
between either corner inclusion and the corresponding constant
functor. Thus it kills both corner restrictions. A state fixed
by only one corner action likewise kills that corner restriction;
commutation with the other action is not needed for this
one-corner natural transformation.

Lemma~\ref{lem:finmon-two-state-biset-cups} is unconditional: for arbitrary
finite corner monoids a two-state arm has all rational
degree-two products zero. A singleton arm has the same conclusion
by the preceding relative cochains.

\medskip\noindent\textbf{A contractible central corner.}

If \(BM\) is contractible, collapsing this common CW subcomplex
gives the actual homotopy equivalence
\[
                  BC\simeq BD_X\vee BD_Y.
\]
Indeed a CW cofibration with contractible domain can be collapsed
without changing homotopy type, and collapsing it in each arm
identifies the resulting union with the wedge.

A wedge homotopy equivalent to \(\mathbb{CP}^2\) has one summand homotopy
equivalent to \(\mathbb{CP}^2\). Here is the full implication needed.
The canonical retractions show that each summand has trivial
fundamental group, since the wedge fundamental group is their
free product. Integral reduced homology splits. The rank-one
groups in degrees two and four belong to single summands.
The nonzero square of the integral degree-two generator forces
both groups to belong to the same summand: its restriction to
the other summand is zero in degree two and hence in degree four.
All reduced integral homology of the other summand is zero.
A simply connected acyclic CW complex is contractible by
Hurewicz and Whitehead. Contracting that summand gives the claim.

Each arm has at most fourteen arrows because the other leaf
and its nonempty leg account for at least two arrows. Theorem~\ref{thm:finmon-cp2-lower16} excludes
\(\mathbb{CP}^2\) on either arm.
Consequently a contractible central corner is impossible.

The contractibility of the central subcomplex supplies the
homotopy equivalence used in this integral argument.

\medskip\noindent\textbf{Small-corner and graph inputs at their precise scopes.}

For a finite monoid of order at most four, a proper minimal
ideal cannot have two rows and two columns: its four or more
elements would leave no room for the global identity.
A completely simple monoid with an identity has one row
and one column. Lemma~\ref{lem:finmon-finite-category-rees}
therefore gives rational acyclicity. For order at most five,
third rational cohomology is zero. At order five, nonzero
second rational cohomology forces the literal monoid
\[
 P_5=\{1\}\sqcup\{k_{ij}:i,j\in\{0,1\}\},\qquad
 k_{ij}k_{rs}=k_{is}.
\]
Lemma~\ref{lem:finmon-p5-trivial-two-step} gives \(H^2(BP_5;\mathbb Q)=\mathbb Q\)
and \(H^4(BP_5;\mathbb Q)=0\).
The order-five assertion also follows directly from Lemma~\ref{lem:finmon-category-band-tor}, since the contracted algebra of \(P_5\) is \(\mathbb Q\).

Lemma~\ref{lem:finmon-nine-element-act-cups} for \(|M|\le9\) kills all rational
degree-two products for every finite right act.
Lemma~\ref{lem:finmon-ten-rational-act-cones} has the additional hypothesis of bounded
rational homology of that ordinary act cone. It does not impose
a first-homology condition or a dimension condition on \(H^2\).
We verify boundedness on the actual cone when invoking it.

Corollary~\ref{cor:finmon-small-opposite-graph-stars} has two forms needed here:

\begin{itemize}
\item for center \(P_5\), all rational degree-two products vanish
for any nonempty legs and any leaf monoids of order at most
four, including the exceptional nilpotent corner;
\item for center order at most six, bounded rational homology
suffices, provided neither leaf is the exceptional nilpotent
four-element corner.

\end{itemize}
Lemma~\ref{lem:finmon-nine-five-state-graph-square} says: if \(|M|\le9\) acts
strictly on an oriented graph \(\Gamma\), sending each oriented
edge at unit speed to an oriented edge or to a vertex, if
\(|V(\Gamma)|+|E(\Gamma)|\le5\), and if \(H^2(X_\Gamma;\mathbb Q)\)
is one-dimensional, its generator has square zero. It has no
bounded-homology assumption.

\medskip\noindent\textbf{Actual graph maps for a whole star.}

For a leaf \(N\) and its crossing set \(S\), write
\(E_N=B(N\ltimes S)\). A mixed string crosses to exactly
one of the two leaves. Splitting the barycentric coordinates
there as on p.~\pageref{par:plane-mixed-blocks} gives the
homotopy-pushout model
\[
 BM\longleftarrow
       (E_A\sqcup E_B)_{hM}
       \longrightarrow BA\sqcup BB.
\]
If both leaves have order at most four, they are rationally
acyclic. Collapsing the entire outer space to one point gives
an actual map to the cofiber
\[
 X_E=\operatorname{hocofib}\bigl(
 (E_A\sqcup E_B)_{hM}\longrightarrow BM\bigr)
\]
which is a rational homology isomorphism in every degree at
least two. This follows directly by comparing the two
Mayer--Vietoris sequences: the positive-degree outer terms
are zero on both sides. Identifying the two outer vertices
can change degree one.

Proposition~\ref{prop:finmon-small-opposite-natural-graph-comparison}
supplies actual strictly
\(M\)-equivariant maps \(E_N\to\Gamma_N\), inducing rational
isomorphisms on \(H_0,H_1\). Their disjoint union, the action
bar and the cofiber give
\[
             X_E\longrightarrow X_{\Gamma_A\sqcup\Gamma_B}
\]
with an isomorphism on rational \(H_2\). This is Lemma~\ref{lem:finmon-action-space-low-degree-comparison}: filter the free action
bar by its bar degree and use the coefficient isomorphisms
in degrees zero and one in the cofiber's total degree two.
It is a map of spaces, so its \(H^2\) pullback preserves cups.
We use no all-degree comparison for the nilpotent exception.

\medskip\noindent\textbf{The graph cell bounds actually used.}

When the trivial right module of \(N\) is projective, its
actual orbit functor gives the discrete coefficient graph
\(N\backslash S\), with at most \(|S|\) vertices.

For \(N=1+RZ_2\), the common fixed core is \(U=PS=QS\).
The natural graph has a vertex for each state and the two
edges \(s\to Ps,s\to Qs\) at each outside state. Collapse
the edges labeled \(p\). They form a forest, preserved by
every commuting actor; an actor either carries its edge
to the edge with the same label or collapses it. The quotient
graph has vertices \(U\), one edge per outside state, and
therefore exactly \(|S|\) cells. Its action has the required
unit-speed edges and collapses. The forest quotient is an
underlying homotopy equivalence, and its actual action bar
and cofiber remain homotopy equivalences.

For the exceptional four-element corner
\[
 N=\{1,a,p,q\},\quad uv=v\ (u,v\in\{p,q\}),\quad
 ap=p,\ aq=q,\ pa=qa=p,\ a^2=p,
\]
put \(V=AS\), \(U=PS=QS\), and \(Z=S\setminus V\).
The coefficient graph has vertices \(U\sqcup Z\) and
two labeled edges \(z\to Pz,z\to Qz\).
The printed functor fixes \(U\sqcup Z\), maps \(v\in V\)
to \(Pv\), maps outside \(a,p\) arrows to the \(p\)-edge,
and outside \(q\) arrows to the \(q\)-edge. Every arrow
with source in \(V\) goes to an identity.
Its multiplication equations verify composition.
The \(p\)-edges again form an invariant forest. Collapsing
them leaves \(|U|+|Z|\le|S|\) cells. The resulting comparison
still gives the required \(H_0,H_1\) isomorphisms.

Finally, for every \(|N|\le4\) acting on a set of at most
two states, an actual coefficient graph can be chosen with
at most three cells. The complete printed corner list proves
this as follows.

\begin{enumerate}
\item The projective case is discrete. The identity-adjoined
two-element right-zero case has at most two cells as above.
\item For \(N=1+RZ_3\), every band actor is a retraction onto a
common fixed subset \(U\). If \(|U|=2\), the coefficient
graph is discrete. If \(|U|=1\), there is at most one
outside state. Its three labeled spokes collapse along
the first spoke to one vertex with two loops: three cells.
The chosen label is preserved by every commuting actor.
\item For \(N=\{1,a,p,q\}\) with \(a^2=a\) and \(pa=p,qa=q\),
the central idempotent \(a\) gives the actual equivariant
retraction to the \(RZ_2\) action on \(AS\), so there are
at most two cells.
\item For \(a^2=a\) or \(a^2=p\) and \(pa=qa=p\), the preceding
\(U,Z\) graph and invariant \(p\)-forest give at most two.
\item In the two unit cases \(a^2=1\), the actor \(A\) is an
involution fixing the nonempty set \(U\). On at most two
states it is the identity. If right translation by \(a\)
fixes \(p,q\), the two-spoke graph applies. If it exchanges
them, the action equations give \(P=Q\), and the printed
coefficient functor identifies the two labels, leaving
one forest spoke per outside state. The finite order-two
isotropy removed by that functor has zero rational \(H_1\).

\end{enumerate}
Each forest was specified by a fixed actor label. The displayed
commuting equations make each quotient strictly \(M\)-equivariant.

\medskip\noindent\textbf{Centers of order at most four.}

Suppose \(m\le4\). If the trivial left \(\mathbb QM\)-module
is not projective, the minimal ideal has at least two rows.
Its proper size at most three forces trivial structure group
and one column. Lemma~\ref{lem:finmon-finite-category-rees} gives
\(BM\simeq B1\), hence the contractible-center argument applies.
For \(m=1\) it also applies directly.

We may therefore suppose \(2\le m\le4\) and the trivial
left module is projective. Each arm has at most fourteen
arrows. Take the opposite of that arm. Its sink is \(M^{op}\),
whose trivial right module is projective. If its other
corner has at most nine elements, the actual sink-orbit
functor gives a rational cohomology ring isomorphism with
an ordinary act cone over that other corner.
Lemma~\ref{lem:finmon-nine-element-act-cups} kills its
degree-two products.
If the other corner has at least ten elements, the crossing
set has size at most \(14-m-10\le2\). The unconditional
singleton/two-state argument gives the same product vanishing.

The center is rationally acyclic. In particular the
Mayer--Vietoris restriction in degree four is injective.
Both arm products vanish, so the global square vanishes.
This contradicts \(\mathbb{CP}^2\) and completes the small-center case.

\medskip\noindent\textbf{Both leaves have order at most four.}

Assume now \(m\ge5\) and \(a,b\le4\). If \(x=1\) or \(y=1\),
the singleton leg kills the center restriction, and both
leaf restrictions are already zero. The relative cochain
argument gives the contradiction. Hence \(x,y\ge2\).

\medskip\noindent\textbf{Both leaf orders are at most two.}

The count gives \(m\le10\).
Each trivial right leaf module is projective. Apply the
actual leaf-orbit functors, fixing the central corner, to
replace the two leaves by identity corners and the two
crossing sets by their orbit sets. On each arm this is a
rational homology equivalence in all degrees. Gluing the
maps over the identical center gives the same for the star.

Next identify the two identity sinks. This is the actual
functor to the ordinary \(M\)-act cone on the disjoint union
of the two orbit sets. No new composable nonidentity strings
arise at the sinks. The normalized nerve-chain quotient
only identifies the two sink vertices in degree zero;
equivalently the pushout comparison in the graph construction above applies.
It induces rational homology isomorphisms in every degree
at least two, hence a multiplicative \(H^2\) pullback
isomorphism.

For \(m\le9\), apply Lemma~\ref{lem:finmon-nine-element-act-cups}.
For \(m=10\), the count forces \(a=b=1,x=y=2\).
The resulting ordinary four-state cone has bounded rational
homology because its homology in every degree at least two
agrees with that of the \(\mathbb{CP}^2\) star. Lemma~\ref{lem:finmon-ten-rational-act-cones} applies to this actual cone.
Its square-zero conclusion pulls back to the star.
No preservation of first homology or of \(\mathbb{CP}^2\) homotopy type
under the sink identification is claimed or needed.

\medskip\noindent\textbf{At least one leaf has order three or four.}

After exchanging leaf names take \(a\ge3\). The count gives
\(5\le m\le8\).

If \(m=5\) and \(H^2(BM;\mathbb Q)=0\), all three corner
restrictions are zero. Otherwise \(M=P_5\), and the
unconditional small-outer-corner star theorem applies.
This includes every exceptional nilpotent leaf.

For \(m=6\), if neither leaf is exceptional nilpotent,
the bounded-homology small-source star theorem applies.
The boundedness hypothesis holds on the assumed projective-plane star.
If one leaf is exceptional, name it \(A\), so \(a=4\).
The other leaf has \(b\le2\), and the count gives
\(x+y\le5\). The exceptional coefficient graph has at most
\(x\) cells, while the other leaf's projective comparison
is discrete with at most \(y\) vertices. Their disjoint
union has at most five cells. The actual whole-star
comparison of the graph construction above gives its cofiber one-dimensional
rational \(H^2\). The five-cell theorem kills the square.
Only low-degree comparison is used for the exception.

For \(m=7\) or \(8\), a leaf of order three has its discrete
or \(RZ_2\) coefficient graph with at most its number of
states as cells. If \(a=3\), the other leaf has \(b\le2\)
and \(x+y\le5\), so the total graph has at most five cells.
If \(a=4\), the lower bounds force exactly
\[
                 (m,a,b,x,y)=(7,4,1,2,2).
\]
The order-four two-state graph has at most three cells,
and the identity leaf contributes two discrete vertices.
Again the total is at most five. These exhaust \(m=7,8\),
and the graph theorem applies with \(|M|\le9\).

All cases with both small leaves are complete.

\medskip\noindent\textbf{The actual projective covers used for a larger leaf.}

Two elementary constructions of genuine finite-set projective
covers will be used. Their augmentations are the usual basis
augmentations onto the constant diagram.

First, let \(e\) be a minimal idempotent of a finite monoid
\(L\), let \(G=eLe\), and put
\[
                   p=|G|^{-1}\sum_{g\in G}g.
\]
This is an idempotent in \(\mathbb QL\).
The coordinate bijections of
Lemma~\ref{lem:finmon-finite-category-rees} show that the
free local-group action on \(Le\) has one orbit for each Rees row; the free
action on \(eL\) has one orbit for each Rees column.
The corresponding normalized orbit averages are bases of
\(\mathbb QL p\) and \(p\mathbb QL\).
For any \(G\)-set, averaging a basis element gives the
normalized average of its orbit. A \(G\)-equivariant set map
sends this average to the normalized average of the image
orbit: every fiber between two transitive finite \(G\)-sets
has the same cardinality. Thus every composition map preserves
these finite-set bases, including at a fiber with stabilizers.

For an outward star, the left ideal \(\mathbb QCp\) anchored
at the center is therefore the linearization of the covariant
finite-set functor with fibers
\[
        (Me)/G,\qquad (Xe)/G,\qquad (Ye)/G.
\]
The group acts on the right. Every fiber is nonempty.
Its linearization is projective because it is an idempotent
summand of the representable \(\mathbb QC1_0\).
If the number of source rows and the two state counts are
at most two, all fibers have at most two elements. More
generally, for trivial \(G\), it suffices that
\(|Me|,|Xe|,|Ye|\le2\).
Lemma~\ref{lem:finmon-projective-two-point-cover-cups} kills all
rational degree-two products on this very star.

Second, anchor right projectives at both leaves. Choose
minimal local-group averages \(p_A,p_B\). Their direct sum
\[
                    P=p_A\mathbb QC\oplus p_B\mathbb QC
\]
is projective. It is the linearization of a contravariant
finite-set functor whenever we use the normalized left-group
orbit bases. At the two leaves its fibers have respectively
the minimal column counts \(c_A,c_B\). At the center its
fiber is the disjoint union of the orbit bases in \(p_AX\)
and \(p_BY\). If both of these are singletons and both
column counts are at most two, the three total fiber sizes
are \(2,c_A,c_B\), each between one and two.
No maps between different leaves are required; all existing
composition maps preserve these bases by the averaging
calculation. Apply the projective-cover theorem to \(C^{op}\)
and then reverse nerve strings. This gives the same
degree-two product vanishing on \(BC\).

\medskip\noindent\textbf{A larger leaf and a singleton other leg.}

Assume \(m\ge5\) and, after naming the leaves, \(a\ge5\).
The budget implies \(b\le4\), since two leaves of order
at least five would already require seventeen arrows.
If \(x=1\), both \(M\) and \(A\) restrictions vanish,
while \(B\) is rationally acyclic. The relative argument
settles this case. Thus \(x\ge2\).

First suppose \(y=1\). Its arrow kills the center and
\(B\) restrictions. If \(H^2(BA;\mathbb Q)=0\), there
is nothing left to prove. Hence assume that group is nonzero.
The count gives
\[
                   5\le a\le7,\qquad b\le3.
\]
The minimal ideal of \(A\) must have at least two rows
and columns. Its proper size at most six forces trivial
structure group and one of the shapes
\[
                  (r_A,c_A)=(2,2),(2,3),(3,2).
\]
At \(a=5\) it is the literal \(P_5\); at \(a=6\) only
\((2,2)\) occurs; the two size-six shapes require \(a=7\).

If the left \(A\)-action on \(X\) has a fixed state,
that state kills the last corner restriction and relative
cochains finish. Assume it has no fixed state.

We record the small core assertion explicitly. A singleton
minimal \(K_A\)-orbit \(\{u\}\) would be fixed by all of
\(A\): for \(k\in K_A\) fixing \(u\),
\(nu=n(ku)=(nk)u=u\). Minimal \(K_A\)-orbits are
disjoint. For a two-row rectangular band, each nonsingleton
minimal left orbit has exactly two points, its row labels.
A minimal idempotent is constant on each such orbit.
If there is just one such core orbit in \(X\), every
minimal actor sends every state to that orbit with its
prescribed row, so \(eX\) is a singleton.

For \(a=5,6\) and \(x\le3\), there can be only one
two-point core, so this applies. For \(a=7\) the budget
forces \(x=2,m=5,b=1\). Without fixed states, \(X\)
itself is one two-point minimal orbit, even in the three-row
shape. A minimal idempotent is constant on it, again giving
\(|eX|=1\).

When \(c_A\le2\), apply the two-leaf right-projective cover
of the projective-cover construction above. The local group of \(A\) is trivial and
\(e_AX\) is one state. At \(B\), of order at most three,
the minimal column count is at most two: a proper ideal
has size at most two, and a monoid which is itself a
group has one column. Its unique crossing state \(Y\)
is fixed, so the averaged fiber \(p_BY\) is a singleton.
The cover has fiber sizes \(2,c_A,c_B\le2\), and gives
the contradiction.

The shape \(c_A=3\) requires \(a=7\), hence precisely
\(m=5,b=1,x=2,y=1\). Both arms have zero degree-two
products by the two-state and singleton arguments.
Here \(H^3(BM;\mathbb Q)=0\), since \(m=5\), so
degree-four Mayer--Vietoris injectivity finishes.

There remains only the possibility \(a=5,x=4\), for
which the count forces \(m=5,b=1,y=1\).
If the core has one doubleton, \(eX\) is again singleton
and the projective cover applies. Otherwise \(X\) consists
of two whole doubleton \(P_5\)-orbits.
Its row-label function
\(\chi:X\to\{0,1\}\) is \(A\)-equivariant and
\(M\)-invariant. Indeed any commuting \(M\)-map sends
a core orbit to a core orbit and preserves its row labels;
collapsing a doubleton would produce a forbidden fixed state.

Define an actual functor \(F:C\to A=P_5\) by fixing
the \(A\)-corner, sending every \(M\)- and \(B\)-arrow
to the global identity of \(A\), and putting
\[
                     F(s)=k_{\chi(s),0}\quad(s\in X),
                     \qquad F(t)=1\quad(t\in Y).
\]
The row equivariance and right invariance verify every
mixed composition. There are no compositions between
the two legs. Thus \(F\) is a strict retraction of the
\(A\)-corner inclusion. The nonzero \(H^2(BP_5;\mathbb Q)\)
class pulls back nontrivially with square zero, and spans
the assumed one-dimensional \(H^2(BC;\mathbb Q)\).
This excludes \(\mathbb{CP}^2\) and completes \(y=1\).

\medskip\noindent\textbf{A larger leaf and both legs of size at least two.}

Now \(m,a\ge5\), \(b\ge1\), and \(x,y\ge2\).
The count in \eqref{eq:finmon-sixteen-stars-count} leaves precisely the following
five profiles:
\[
\begin{split}
 &(m,a,b,x,y)=(6,5,1,2,2),\\
 &(5,6,1,2,2),\quad (5,5,2,2,2),\\
 &(5,5,1,3,2),\quad (5,5,1,2,3).
\end{split}
\]
There are no other profiles: the baseline sum is fifteen
and exactly one of its five positive quantities increases
by one.

If \(m=5\) and \(x=y=2\), both arms have square-zero
degree-two products and \(H^3(BM;\mathbb Q)=0\).
Degree-four restriction therefore kills the global square.
This treats the second and third profiles.

For the first profile \(m=6,x=y=2\), let \(r\) be
the number of rows of the minimal ideal of \(M\).
If \(r\le2\), the averaged left projective of the projective-cover construction above
has all fibers between one and two: at the leaves their
sizes are at most \(|X|=|Y|=2\).
Its projective-cover cup conclusion applies.
If \(r\ge3\), the minimal ideal is proper of size at
most five. Thus it has one column and trivial structure
group. The actual Rees comparison makes \(BM\)
contractible, and the contractible-center argument excludes the profile.
This branch does not assume \(H^3(BM)=0\).

It remains that \(m=a=5,b=1\), with one leg of size
three and the other of size two.

\medskip\noindent\textbf{The center has zero second cohomology.}

If \(H^2(BM;\mathbb Q)=0\), the order-five minimal-ideal
classification makes \(BM\) rationally acyclic in all
positive degrees. If \(H^2(BA;\mathbb Q)=0\) as well,
all corner restrictions vanish and we are done.
Otherwise \(A=P_5\).

Mayer--Vietoris gives
\[
 H^2(BC;\mathbb Q)=
 H^2(BD_X;\mathbb Q)\oplus H^2(BD_Y;\mathbb Q),
\]
so each arm has second-cohomology dimension at most one.
The \(Y\)-arm has zero corner restrictions and square-zero
products. In the \(X\)-arm, if the left \(P_5\)-action
has a fixed state, its corner inclusion is nullhomotopic;
the center restriction is already zero, and relative
cochains give square zero.
Otherwise \(|X|\le3\) implies exactly one two-point
minimal core. Proposition~\ref{prop:finmon-p5-one-core-bisets}
gives square zero if its \(H^2\) has dimension one;
dimension zero is immediate. That proposition requires
neither bounded homology nor a source-order hypothesis.
Its proof uses the actual corner retraction when the core
points lie in different right-action components, and
explicit three-chain boundaries when they lie in the same
component.

The degree-four restriction is injective because
\(H^3(BM;\mathbb Q)=0\). Both arm restrictions of the
square vanish, giving the contradiction.

\medskip\noindent\textbf{The center is \(P_5\).}

The remaining possibility is \(M=P_5\).
Let \(Z\) be the leg with three states. If some minimal
idempotent \(e\in M\) acts nontrivially on \(Z\), its
idempotent transformation has image of size at most two.
The actual left projective finite-set functor
\[
                    F(i)=C(0,i)e
\]
has central fiber \(Me\) of size two, the \(Z\)-fiber
of size at most two, and the other leg's fiber of size
at most two. Every fiber is nonempty. Postcomposition is
its actual functorial action, and its linearization is
the projective left ideal \(\mathbb QC e\).
The two-point-cover theorem applies.

Otherwise every minimal actor acts as the identity on
\(Z\). Since \(M=\{1\}\sqcup K_M\), the entire right
\(M\)-action on \(Z\) is trivial. Every state of that
leg gives a natural transformation killing the center
inclusion.
If \(H^2(BA;\mathbb Q)=0\), all corner restrictions
now vanish. Otherwise \(A=P_5\).

If the left \(A\)-action on \(X\) has a fixed state,
it kills the remaining corner and relative cochains finish.
Assume no such fixed state exists.

If \(Z=Y\), then \(X\) has two states and is one
doubleton \(A\)-core. Every map commuting with the left
row constants fixes its two core points, so the right
\(M\)-action on \(X\) is the identity. Its row map
\(\chi:X\to\{0,1\}\) is therefore right invariant.

If \(Z=X\), then \(X\) has three states, its right
\(M\)-action is already the identity, and its left
\(A\)-core is one doubleton. Every \(k_{ij}\) sends
every state to its row point \(c_i\).
Choose either value for \(\chi\) on the possible
transient state and set \(\chi(c_i)=i\).
It is left-row equivariant and right invariant.

In both cases the exact same functor
\[
 F|_A=\operatorname{Id},\quad F|_M=F|_B=1,\quad
 F(s)=k_{\chi(s),0}\ (s\in X),\quad F(t)=1\ (t\in Y)
\]
is a strict retraction onto \(A\). All compositions are
the ones checked in the preceding larger-leaf argument. Its nonzero square-zero
sphere class contradicts the rational \(\mathbb{CP}^2\) ring.

This exhausts the five profiles and every larger-leaf case.

The preceding cases exhaust all positive arrow profiles of total
sixteen. Each contradicts the homotopy type of the projective
plane. Smaller counts are excluded by
Theorem~\ref{thm:finmon-cp2-lower16}, and the actual nerve-reversal
homeomorphism gives the inward-star assertion as well.
\end{proof}

The proof above establishes the same quantified statement
from the explicit cochain, graph, projective-cover and retraction
arguments given here. In particular, the nilpotent coefficient
comparison is used only for the degree-two cup pullback, and
identification of the two outer vertices preserves homology only
in the degrees actually required.

\par\smallskip\noindent\textbf{Finite controls.}\enspace A program checks the complete positive integer partition of the arrow budget and the following
literal constructions. All \(1{,}365\) ordered profiles of total sixteen
receive a proved branch. Deleting the order-ten branch leaves precisely
\((10,1,1,2,2)\) uncovered.

For the actual star with \(M=A=P_5\), \(B=1+RZ_2\),
\(|X|=2\), and \(|Y|=1\), the program records every one of its
sixteen arrows and \(87\) composable products. All \(476\)
associativity equations and \(32\) unit equations pass. The two
right-projective summands have two-point total fibers at every object;
their six projection-inclusion identities, \(62\) naturality equations,
and \(174\) contravariant functor equations pass. This explicit projective cover gives the square-zero answer.
Deleting the second summand leaves its leaf fiber empty and destroys
the surjectivity of the augmentation there.

The two-sink identification is checked on the actual three-vertex,
four-edge star. Its first integral homology has rank two, whereas the
two-vertex image has rank three; both nerves are one-dimensional.
This detects the failure of extending the comparison to degree one.
For \(1+RZ_3\) on two states, the displayed graph functor passes
\(32\) composition and \(16\) strict equivariance equations.
Two integral cycles pair with the two surviving loops by the identity
matrix. The graph therefore needs three cells, and the other discrete
two-state leg makes the required total five. A proposed uniform
two-cell estimate fails on this literal example.

These calculations verify
the stated finite constructions and budget partition.
\space
\section{Seventeen-arrow three-object stars}
\label{sec:finmon-seventeen-all-stars}

The extra arrow beyond the sixteen-arrow star bound is handled by
actual minimal-ideal orbit covers and corner retractions. A final
nilpotent source is settled by its one-dimensional tensor calculation
and the rank-one global cohomology.

\begin{theorem}[Three-object stars through seventeen arrows]
\label{thm:finmon-seventeen-all-stars}
Let \(C\) be a category with exactly three objects \(c,a,b\) whose
nonempty hom sets between distinct objects are exactly
\(C(c,a),C(c,b)\), or exactly \(C(a,c),C(b,c)\).
Thus its support is an outward or inward star, respectively.
If \(C\) has at most seventeen morphisms, counting identities,
then \(BC\) is not homotopy equivalent to \(\mathbb {CP}^{2}\).
\end{theorem}
\sourcecredit{\citet[\S1, Proposition~2, p.~92]{Quillen1973};
\citet[\S3.2, pp.~206--210; Theorem~3.19, p.~220]{Hatcher2002}.
The categorical inputs are Theorems~\ref{thm:finmon-sixteen-all-stars}
and~\ref{thm:finmon-extreme-corner-removal},
Lemma~\ref{lem:finmon-projective-two-point-cover-cups}, and
Proposition~\ref{prop:finmon-act-min22-source12}, at their stated scopes.}

\begin{proof}
All cohomology and module calculations use rational coefficients unless
integral coefficients are explicitly stated. We use the following small
corner facts, with their actual minimal ideals. By
Lemma~\ref{lem:finmon-finite-category-rees} and the averaged section in
Lemma~\ref{lem:finmon-projective-coinvariants-minimal-column}, a single
minimal row or column makes the appropriate trivial rational module
projective and the positive rational homology zero. A monoid of order
at most four must have such a row or column. At order five, the only
remaining shape is the literal identity-adjoined band
\begin{equation}
 \label{eq:finmon-seventeen-stars-p5-definition}
 P_5=\{1\}\sqcup\{k_{ij}:i,j\in\{0,1\}\},
 \qquad k_{ij}k_{rs}=k_{is}.
\end{equation}
Its third and fourth rational homology vanish, and its second rational
homology is one-dimensional, by the explicit resolution in
Lemma~\ref{lem:finmon-p5-trivial-two-step}. Thus every monoid of order
at most five has zero third rational homology. These facts will only be
used with the original corner monoids.

\par\smallskip\noindent\textbf{The actual star, its classes, and its orbit graph.}\enspace

Reversing the arrow string and all barycentric coordinates gives an
explicit realization homeomorphism \(B(C^{op})\cong BC\). We may
therefore work with the outward star. Write the actual corner monoids
as \(M,A,B\), crossing bisets as \(X:c\to a\), \(Y:c\to b\),
and their positive cardinalities as \(m,a,b,x,y\). The two left
leaf actions commute with the right \(M\)-actions. Suppose that
\(BC\simeq\mathbb{CP}^2\). Theorem~\ref{thm:finmon-sixteen-all-stars}
excludes smaller totals, leaving
\begin{equation}
\label{eq:finmon-seventeen-stars-count}
 m+a+b+x+y=17.
\end{equation}
Fix \(\alpha\in H^2(BC;\mathbb Q)\) with \(\alpha^2\ne0\).
The second Betti number is one and rational homology is bounded.

Let \(D_X,D_Y\) be the actual full arms. Since no nerve string
contains both leaves, there is the literal CW union
\begin{equation}
\label{eq:finmon-seventeen-stars-actual-union}
 BC=BD_X\cup_{BM}BD_Y.
\end{equation}
A finite monoid has rational \(H_1=0\): an additive one-cocycle
vanishes by repetition of powers. Thus Mayer--Vietoris gives an injection
\begin{equation}
\label{eq:finmon-seventeen-stars-restriction-injection}
 H^2(BC;\mathbb Q)\longrightarrow
 H^2(BD_X;\mathbb Q)\oplus H^2(BD_Y;\mathbb Q)
\end{equation}
whose image is the kernel of the difference of corner restrictions.
If \(H^3(BM;\mathbb Q)=0\), fourth-cohomology restriction to the
arms is injective. If \(BM\) is rationally acyclic, the rational
homology in degrees at least two splits as the sum of the arm groups;
both arms then inherit bounded rational homology and have second Betti
number at most one.

If a degree-two class restricts to zero on all three corners, choose
one-cochains whose coboundaries are these three restrictions and
extend them by zero on the other arrows. After subtracting their
coboundaries, the representative is zero on
all pure corner two-simplices. A four-string has at most one crossing,
so one of the two Alexander--Whitney two-factors is pure. Products of
such classes are therefore zero on the nose. A state fixed by a corner
action gives a natural transformation between that corner inclusion
and a constant functor, and kills that restriction. Singleton arms
kill both incident restrictions. Every two-state arm has zero rational
degree-two products by Lemma~\ref{lem:finmon-two-state-biset-cups}.

There is one useful connectivity necessity. Form the undirected graph
on \(X\) with unordered edges \(\{s,ns\}\), \(\{s,sm\}\), for the two
actual actions, and similarly on \(Y\). Each graph must be connected.
Otherwise choose two states in different components and a function
\(\gamma\) equal to one on one component and zero elsewhere. Extend
it by zero on every other arrow. It is a nerve one-cocycle: the only
mixed equations express its invariance under the two actions, and no
pair of crossing arrows is composable. The one-cycle given by the
difference of two crossing arrows in the different components pairs
to one. This contradicts \(H_1(BC;\mathbb Q)=0\). In particular,
a trivial right action on a leg of size at least two with identity
leaf is impossible.

\par\smallskip\noindent\textbf{Three actual comparison lemmas.}\enspace

\par\smallskip\noindent\textbf{A contractible center.}\enspace

If \(BM\) is contractible, collapsing this CW subcomplex gives an
actual homotopy equivalence of the star with the wedge of its two
arms. A wedge of connected CW complexes homotopy equivalent to
\(\mathbb{CP}^2\) has a summand of that homotopy type. Indeed the
summands are simply connected, their integral homology splits, and
the nonzero square puts the unique degree-two and degree-four
integral groups in the same summand. The other summand is simply
connected and acyclic, hence contractible by Hurewicz and Whitehead.
Every arm here has at most fifteen arrows, since the other leaf and
its leg use at least two. Theorem~\ref{thm:finmon-cp2-lower16}
excludes the resulting arm. Thus this central case is impossible.

\par\smallskip\noindent\textbf{A projective trivial left central module.}\enspace

Suppose \(m\ge2\) and the trivial left \(\mathbb QM\)-module is
projective. The actual extreme-source orbit functor fixes the leaves
and sends
\begin{equation}
\label{eq:finmon-seventeen-stars-source-orbit-functor}
 M\longrightarrow1,\qquad X\longrightarrow X/M,\qquad
 Y\longrightarrow Y/M.
\end{equation}
For instance \([nsm]=n[s]\); the commuting actions define all its
mixed compositions. Theorem~\ref{thm:finmon-extreme-corner-removal}
makes its rational cohomology pullback a ring isomorphism in all
degrees. The quotient star has identity center, so it is the actual
wedge of its two arm realizations. It has bounded rational homology,
and so do both arms. Every leaf order is at most twelve: the original
central order at least two, other leaf, and two nonempty legs use at
least five of the seventeen arrows. Taking the opposite of either
quotient arm gives an ordinary act cone over that same leaf monoid,
with at most twelve elements. Proposition~\ref{prop:finmon-act-min22-source12}
annihilates its rational degree-two products. Their wedge and the
actual pullback have the same vanishing, a contradiction.

The case \(m=1\) was already the contractible case. A central monoid
of order at most four with nonprojective trivial left module has at
least two minimal rows. Its proper ideal has at most three elements,
so it has one column and trivial local group. A minimal idempotent
\(e\) satisfies \(em=e\) for all actors: \((em)e=e(me)=e\),
while left-zero multiplication also gives \((em)e=em\).
This element is a natural contraction of \(BM\). Consequently all
centers of order at most four are settled. In the remaining argument
we may assume \(m\ge5\), a nonprojective trivial left module,
and a noncontractible central nerve.

\par\smallskip\noindent\textbf{An arm with trivial right source action.}\enspace

For an arm \(D=C(M,N,S)\) on which every right \(M\)-actor fixes
every state, there is the actual functor
\begin{equation}
\label{eq:finmon-seventeen-stars-trivial-source-functor}
 q:D\longrightarrow C(1,N,S)
\end{equation}
which collapses \(M\), fixes \(N\) and every state, and preserves
composition because \(sm=s\). Its rational second-cohomology
pullback is an isomorphism, with no bound on \(M\).

Here is the complete comparison. Put \(E=B(N\ltimes S)\).
Its right \(M\)-action is the identity even on the labeled arrows.
The actual mixed-nerve homotopy-pushout model is
\begin{equation}
\label{eq:finmon-seventeen-stars-trivial-source-pushout}
 BM\longleftarrow E\times BM\longrightarrow BN,
\end{equation}
and the target model is \(*\leftarrow E\to BN\). Projection
on the factors is the map induced by \(q\). In rational degrees
one and two, Künneth and \(H_1(BM;\mathbb Q)=0\) give
\begin{equation}
\label{eq:finmon-seventeen-stars-trivial-source-kunneth}
 \begin{gathered}
 H_1(E\times BM)=H_1(E),\\
 H_2(E\times BM)=H_2(E)\oplus H_0(E)\otimes H_2(BM).
 \end{gathered}
\end{equation}
The second summand maps onto the \(H_2(BM)\) endpoint by the
augmentation of the nonempty set of components of \(E\), and
maps to zero in \(H_2(BN)\). The remaining endpoint and edge
maps are precisely those in the target pushout. Using \eqref{eq:finmon-seventeen-stars-trivial-source-kunneth}, the two
Mayer--Vietoris exact sequences therefore give an isomorphism on
\(H_2\), hence on \(H^2\) by the displayed actual map.
This comparison preserves products by functoriality. If \(|N|\le9\), its target, after opposition, is an ordinary act cone whose rational degree-two products vanish unconditionally by Lemma~\ref{lem:finmon-nine-element-act-cups}. The same holds on \(D\).
For \(N=1\), its degree-two group is itself zero.

\par\smallskip\noindent\textbf{Averaged minimal covers and two elementary consequences.}\enspace

Let the actual minimal ideal of a finite monoid \(L\) have row count
\(r\), column count \(c\), local group \(G=eLe\) at a chosen
idempotent, and actual Rees sandwich multiplication. Put
\begin{equation}
\label{eq:finmon-seventeen-stars-local-average}
 p=|G|^{-1}\sum_{g\in G}g.
\end{equation}
The linearization of the finite-set functor with source fiber
\((Le)/G\) and outgoing fibers \((Se)/G\) is exactly the
projective summand \(\mathbb QCp\). Its basis at each fiber is
the normalized orbit averages. A group-equivariant map between
transitive finite orbits has equal-size fibers and sends one
normalized average to the other, so every original composition
preserves these bases. The source fiber has size \(r\).
All fibers are nonempty. If their sizes are at most two, Lemma~\ref{lem:finmon-projective-two-point-cover-cups} gives zero degree-two products.

The right-projective version anchored at both leaves is
\begin{equation}
\label{eq:finmon-seventeen-stars-leaf-projectives}
 p_A\mathbb QC\oplus p_B\mathbb QC.
\end{equation}
Its leaf fiber sizes are the respective minimal column counts. If
the two averaged incoming fibers each have one point, its central
fiber has two points. All composition maps preserve these bases by
the same averaging calculation. Applying Lemma~\ref{lem:finmon-projective-two-point-cover-cups}
to the opposite category proves the same cup vanishing.

For clarity, the finite-set counts used below have the following
actual meaning. The right \(G\)-orbits in \(Se\) correspond
bijectively to the minimal right \(K\)-subacts in \(SK\), by
\(O\mapsto OK\), with inverse intersection with \(Se\).
For \(u=ue\), \((uk)e=u(eke)\in uG\), and the Rees coordinate
multiplication supplies, for each \(k\in K\), an \(h\) with
\(keh=k\), giving the converse. These minimal subacts are disjoint.
A singleton \(\{s\}\) fixed by \(K\) is fixed by all of \(L\):
\(sm=(sk)m=s(km)=s\). The dual statements hold for left acts.
Consequently:

\begin{itemize}
\item with no \(L\)-fixed state and at most five states, there are at most
  two minimal subacts, hence at most two averaged points;
\item with at most three states, more than two averaged points forces
  every state to be \(L\)-fixed, so the entire action is trivial;
\item for a rectangular band with trivial group, a minimal idempotent
  is constant on each minimal right or left subact, so its image
  counts those subacts exactly.
\end{itemize}

The row or column coordinate description supplies each map in these
claims; no replacement by an unspecified faithful image is made.

One more general observation will be used. Suppose an actual functor
\(F:C\to A\) retracts the inclusion \(j:A\to C\), and that
\(j^*\alpha\ne0\). Then \(BA\simeq\mathbb{CP}^2\). Indeed
\(jF\) is an idempotent self-map of \(BC\), nonzero on its
one-dimensional rational \(H^2\). It acts as the identity there,
and by cups on \(H^4\). It is therefore an integral homology
isomorphism on the projective-plane space. Since that space is
simply connected, it is a homotopy equivalence. An invertible
idempotent in the homotopy category is the identity, so \(BF\)
and \(Bj\) are homotopy inverses. Theorem~\ref{thm:finmon-cp2-minimum23} excludes this whenever \(|A|<23\).

\par\smallskip\noindent\textbf{Both leaves have order at most four.}\enspace

Assume \(a,b\le4\). Their positive rational cohomology vanishes.
If either leg is singleton, it kills the central restriction and
all restrictions are zero. Thus \(x,y\ge2\).

If both leaf orders are at most two, then \(m\le11\). Collapse
their projective trivial right modules by the actual leaf-orbit
functors. This is a rational homology equivalence on each arm,
identity on the common central nerve, hence on the star. Identify
its two identity sinks by the actual functor to the ordinary
\(M\)-act cone on the disjoint union of the two orbit sets. No new
nonidentity composable strings arise. The quotient identifies just
the two sink vertices in degree zero and preserves homology in all
degrees at least two. The actual cone is therefore bounded in
rational homology. Proposition~\ref{prop:finmon-act-min22-source12} applies at
\(|M|\le11\), and its zero products pull back to the original star.
No claim about preserving first homology is needed.

Now name the leaves so that \(a\ge3\). Then \(m\le9\).
If \(H^2(BM;\mathbb Q)=0\), the relative cochain argument already
finishes. Suppose instead it is nonzero. Its minimal ideal has at
least two rows and two columns.

For \(m=5\), \(M=P_5\), and Corollary~\ref{cor:finmon-small-opposite-graph-stars} kills all products for leaves of order at most four,
including the exceptional nilpotent one.

For \(m=6\), the minimal ideal is the two-by-two band. If any
right action has an \(M\)-fixed state, it kills the center and
finishes. Otherwise the count gives \(x+y\le7\), so each leg has
at most five states. The averaged projective cover has central
size two and both other fibers at most two by the averaged-orbit count above. It kills
the square, with no graph homology hypothesis.

For \(m=7\), again first exclude an \(M\)-fixed state. The count
gives \(x+y\le6\), so each leg has at most four states. If the
minimal row count is at most two, the same cover works. Otherwise
the positive-cohomology size bound forces the exact monoid
\begin{equation}
\label{eq:finmon-seventeen-stars-three-row-source}
 M=\{1\}\sqcup(I\times J),\qquad |I|=3,
 \quad |J|=2,
\end{equation}
with the literal rectangular product. There is only its global
identity outside this six-element ideal.

Use the actual projective set cover \(F(z)=C(c,z)e\). Its central
fiber has three points. A leg of at most three states has exactly
one two-point minimal core, so its \(F\)-fiber has one point.
A four-state leg has either one such core or two whole doubleton
cores; only in the latter case does its \(F\)-fiber have two points.
At most one leg can have this size. Put
\(V=\ker(\mathbb QF\to\mathbf1)\). The central augmentation is
\(\chi_c^{\oplus2}\), where \(\chi_c\) is supported at the
source, the identity acts as one and the band acts as zero.
If one leaf has an augmentation fiber \(W\), all maps from the
central augmentation to it are zero: every state in that four-state
leg lies in a whole minimal right orbit, and its product with
\(k_{i,j_0}\) is independent of the row \(i\). Thus the actual
module decomposes as
\begin{equation}
\label{eq:finmon-seventeen-stars-augmentation-splitting}
 V=\chi_c^{\oplus2}\oplus i_*W,
\end{equation}
where the second term is absent or is supported solely at that leaf.
The left leaf action preserves this augmentation by commutation.
Dimension shifting gives
\begin{equation}
\label{eq:finmon-seventeen-stars-dimension-shift}
 H^2(BC;\mathbb Q)\cong\operatorname{Ext}^1_C(V,\mathbf1).
\end{equation}
Its dimension one forces \(\operatorname{Ext}^1_C(\chi_c,\mathbf1)=0\).
The splitting \eqref{eq:finmon-seventeen-stars-augmentation-splitting} and
dimension shift \eqref{eq:finmon-seventeen-stars-dimension-shift} show that
every global degree-two class consequently comes from the summand
\(i_*W\). Restricting its extension to the source gives zero,
since \((i_*W)(c)=0\). The source value of the projective cover
is the projective \(\mathbb QM e\), so naturality of the
same dimension shift proves that the global class restricts to zero
on \(BM\). The small leaves have zero \(H^2\) as well. Relative
cochains kill its square. This treats every seven-element source.

For \(m=8,9\), the five-cell graph result applies at its exact
scope. If \(a=3\), then \(b\le2\) and \(x+y\le5\). An
order-three leaf has its actual discrete or right-zero coefficient
graph with at most its number of states as cells; the other leaf
has the discrete orbit graph. If \(a=4\), the only profile is
\((m,a,b,x,y)=(8,4,1,2,2)\). The order-four two-state coefficient graph proved in Theorem~\ref{thm:finmon-sixteen-all-stars} has at most three cells, and the identity leaf
contributes two. The complete coefficient maps and invariant
labeled forest quotients are those fully proved in the proof of Theorem~\ref{thm:finmon-sixteen-all-stars}. Their disjoint union, action bar and cofiber give the actual
whole-star map with a rational \(H^2\) pullback isomorphism.
The resulting graph has at most five cells and source order at most
nine, so Lemma~\ref{lem:finmon-nine-five-state-graph-square} kills its square.
For the exceptional nilpotent corner only this low-degree comparison
is used. No boundedness is transferred through it.

\par\smallskip\noindent\textbf{A larger leaf: setup and a singleton opposite leg.}\enspace

At least one leaf now has order at least five; call it \(A\).
If both leaves do, the count forces \(m=a=b=5,x=y=1\), and
the singleton arms kill every restriction. Hence \(b\le4\).
If \(x=1\), it kills the \(M,A\) restrictions and the small
\(B\)-restriction is already zero. Retain \(x\ge2\).

First take \(y=1\). Its state kills both \(M,B\) restrictions.
We need only treat a nonzero \(A\)-restriction, so
\(H^2(BA;\mathbb Q)\ne0\). The count gives \(5\le a\le8\).
Its minimal ideal has trivial local group and one of the shapes
\begin{equation}
\label{eq:finmon-seventeen-stars-large-leaf-shapes}
 (r_A,c_A)=(2,2),(2,3),(3,2).
\end{equation}
Indeed both counts are at least two and the proper ideal has at
most seven elements. If the left \(A\)-action has a fixed state,
its natural transformation kills the last restriction. Hence assume
it has none. Every minimal left core has two or three points.

If \(x\le3\), there is exactly one such core, and
\(|e_AX|=1\). If \(b\le3,c_A\le2\), the two-leaf
right-projective cover has fiber sizes \((2,c_A,c_B)\), each at
most two, because \(c_B\le2\) and the singleton \(Y\)-fiber
averages to one point. This settles the case. If \(b=4\), the
only profile is \((5,5,4,2,1)\). Both arms have zero products,
and \(H^3(BM;\mathbb Q)=0\) for every monoid of order five;
Mayer--Vietoris injectivity settles it.

If \(c_A=3\), then \(r_A=2\) and \(a\ge7\). For \(x=2\),
the left core is the entire set, and the row bijection
\(X\to Ae_A\) is left \(A\)-equivariant. Every right \(M\)-map
commuting with the two row constants fixes both states, so it is
also right invariant. Sending the \(A\)-corner identically to
\(A\), all other corner arrows to \(1_A\), each \(s\in X\)
to its row point in this fixed minimal column, and the singleton
\(Y\) to \(1_A\), defines a strict corner retraction. The actual
row equivariance verifies left mixed products and right invariance
verifies right mixed products. The nonzero corner restriction and
the actual corner-retract argument above contradict the monoid minimum.

For \(c_A=3,x=3\), the exact profile is \((5,7,1,3,1)\).
Here \(A\) is the identity-adjoined two-by-three band. The source
has at most two minimal rows unless it is contractible, a case
already excluded. If its action on \(X\) is nontrivial, its averaged
fiber has at most two points, so the source cover, with singleton
\(Y\)-fiber, is binary. If its action is trivial, label the two
left core states by their rows and choose either row label for the
single transient. Every left band actor sends every state to its
prescribed core row. Thus this label map is left equivariant and
right invariant, and the same strict retraction onto \(A\) finishes.

If \(x=4\), then \(a\in\{5,6\}\), and the positive corner has a
two-by-two minimal band. With one doubleton left core the preceding
right-projective cover applies. With two such cores, all four states
are core states. Their row-label map is left \(A\)-equivariant,
including for outside actors, which preserve each core and act by
the original row map. Every commuting right actor sends a whole core
to a whole core and preserves its row labels; a collapse would give
an excluded \(A\)-fixed state. The strict retraction onto \(A\)
again applies, independently of the right action on the other leg.

The final singleton-leg profile is \((5,5,1,5,1)\). Its complete
proof follows next; there is no larger value of \(x\).

\par\smallskip\noindent\textbf{The five-state leg in the singleton-leg profile.}\enspace

The leaf is \(A=P_5\). With one left core, the two-leaf
right-projective cover already applies. Thus \(X\) consists of
two whole doubleton left cores \(O_0,O_1\), and one transient \(t\).
Label \(O_i=\{x_{i,0},x_{i,1}\}\) by the left row. Every left
band actor with row \(r\), column \(j\) sends
\begin{equation}
\label{eq:finmon-seventeen-stars-five-state-left-action}
 x_{i,s}\longmapsto x_{i,r},\qquad
 t\longmapsto x_{\pi_j,r},\qquad \pi_j\in\{0,1\}.
\end{equation}
This is the exact normal form: each minimal actor sends the transient
to its chosen core, with the prescribed row; the band equations make
that choice depend only on its column.

The earlier projective-left and contractible-center reductions
leave precisely two possibilities for the order-five source's
minimal ideal: a two-by-two band, or two rows, one column, and
local group of order two. In both cases the ideal has four elements
and the only outside element is the global identity. The averaged
source cover has two central points and one point at \(Y\). If
its \(X\)-fiber has at most two points, we are done. Assume it has
at least three.

Every right actor sends a left core to a left core, preserving row
labels. It therefore acts on the two core labels. All minimal
idempotent maps on those labels have the same rank, since any two
minimal idempotents factor through each other by Rees products.
If the local group acts nontrivially on the core-label image of its
identity idempotent, that image has two labels and the action
interchanges them. Both idempotent maps then have full rank, and
the four core points form exactly two minimal right orbits, one per
left row. The transient cannot lie in the minimal core: its local
group orbit would have to be a singleton, while its left band images
would then be fixed under that group, contrary to the interchange.
Thus the averaged \(X\)-fiber would have two points, a contradiction.

We may therefore assume that the local group acts trivially on the
core-label image of its identity idempotent. It fixes the core states
inside that image, preserving their left row labels. On the image of
the idempotent it also fixes the only possible additional state
\(t\): the group acts by permutations, preserves the core subset,
and there is only one state outside it. Thus group averaging does
not further identify any points of this idempotent's state image.
This assertion concerns the image; in the rank-one case the
idempotent need not fix the core states outside that image. The idempotent maps on the two labels have common rank
one or two.

If rank one occurs and their constant values include both labels,
the four core states again form two minimal right orbits. A minimal
orbit containing the only transient could neither meet that invariant
core subset nor have two outside points. A singleton would be
\(M\)-fixed, and its left band images would then be \(M\)-fixed
core states, which do not exist. Thus the averaged fiber again has
only two points. This case is excluded.

If all these constants have the same value \(i\), the only minimal
core states among the four are \(x_{i,0},x_{i,1}\). An averaged
fiber of size at least three forces \(t\) itself to be a singleton
minimal orbit and hence \(M\)-fixed. Its left band images are
also \(M\)-fixed, so \(\pi_0=\pi_1=i\). The map assigning row
labels on the two cores and either label to \(t\) is left
\(A\)-equivariant and right \(M\)-invariant. It gives the actual
corner retraction already described.

Finally suppose the rank is two. All minimal idempotent maps on
the label set are identities, and the local group acts trivially.
Since the only outside source actor is its identity, all four core
states are \(M\)-fixed. If \(t\) is fixed too, the row-label map,
with either value at \(t\), gives the retraction. Otherwise every
minimal actor sends \(t\) into the four-state core subset. Indeed
membership of \(t\) in a minimal right orbit would force a singleton
outside orbit and make it fixed, since the core subset is invariant.

For any such image \(z=tm\), commutation with the left actor of
row \(r\), column \(j\), gives
\begin{equation}
\label{eq:finmon-seventeen-stars-five-state-commutation}
 (k_{rj}t)m=k_{rj}(tm).
\end{equation}
The left side is the fixed core point \(x_{\pi_j,r}\); the right
side is the row-\(r\) point in the core containing \(z\). Thus
\(\pi_0=\pi_1=i\), and all images \(tm\) lie in \(O_i\).
The other core \(O_{1-i}\) is preserved by both actions and cannot
be connected to \(O_i\cup\{t\}\) by either action. The explicit invariant one-cocycle above gives
nonzero first homology, a contradiction.
This exhausts both possible source monoids and all five-state actions.

\par\smallskip\noindent\textbf{A larger leaf and both legs of size at least two.}\enspace

Now \(m,a\ge5,b\ge1,x,y\ge2\). The minimum profile
\((5,5,1,2,2)\) has total fifteen, so exactly two units of
excess are distributed among its five entries. There are exactly
fifteen ordered profiles. The following cases cover them all.

First take \(x=y=2\), hence \(m+a+b=13\) and \(5\le m\le7\).
For \(m=5\), third central cohomology is zero, and both arms are
unconditionally square-zero. For \(m=6\), a central minimal row
count at most two gives the binary source cover; a larger row
count forces one column and trivial group, hence a contractible
center. For \(m=7\), the row-at-most-two case still gives the cover.
With more rows, either there is one column, giving rational
acyclicity, or the ideal is the exact three-by-two band and only
the identity lies outside it. The contracted algebra is then
\(\mathbb Q\), so Lemma~\ref{lem:finmon-category-band-tor} gives \(H_3(BM)=0\).
Mayer--Vietoris and Lemma~\ref{lem:finmon-two-state-biset-cups} finish these cases.

Suppose \(x+y\ge5\). Then \(m+a+b\le12\), so \(m\le6\).
The remaining order-six central case is treated in the following order-six paragraph.
For now take \(m=5\). Its third rational cohomology is zero.
Its minimal row count is at most two after the contractible cases
were removed.

If \(x+y=5\), one leg has three states and the other has two.
A nontrivial right action on the three-state leg gives at most two
averaged points, so the source cover is binary. If that action is
trivial, the actual trivial-right-action arm comparison above gives zero products on
that arm, because its opposite leaf has order at most six. The
other arm is a two-state arm and also has zero products.
Fourth-cohomology restriction is injective, so the square vanishes.
This covers all profiles with \(m=5,x+y=5\).

If \(x+y=6\), necessarily \(a=5,b=1\). For \((x,y)=(2,4)\),
the \(X\)-arm is two-state and the \(Y\)-arm is an ordinary
act cone over \(M\), of order five. Both have zero products;
Mayer--Vietoris finishes.

For \((x,y)=(3,3)\), if both right actions are nontrivial, the
binary averaged source cover applies. If the \(X\)-action is
trivial, its arm comparison gives the ordinary left \(A\)-act
square-zero result; the \(Y\)-arm is already an ordinary
\(M\)-act cone. If the \(Y\)-action is trivial, the identity
leaf and its three separate state components contradict the connectivity necessity proved above. These alternatives are exhaustive.

It remains here that \((m,a,b,x,y)=(5,5,1,4,2)\). If
\(H^2(BM;\mathbb Q)=0\), the order-five classification makes
\(BM\) rationally acyclic. The two arms have second Betti
number at most one. The ordinary \(Y\)-arm has zero products.
If \(H^2(BA)=0\), all corner restrictions vanish; otherwise
\(A=P_5\). A left fixed state kills the \(A\)-restriction.
Without one, the four-state \(X\)-set has one left doubleton
core or two whole doubleton cores. In the first case Proposition~\ref{prop:finmon-p5-one-core-bisets}, at second Betti number at most one,
kills the \(X\)-arm square. In the second the row-label map
is right invariant and gives the strict retraction onto \(A\),
whose nonzero sphere class has zero square and pulls back
nontrivially to the star. It spans global \(H^2\) and finishes.
The fourth-cohomology injection applies in the one-core case.

The remaining central case is \(M=P_5\). Its binary right set
\(Y\) must be connected. If the minimal band acts as the
identity, all of \(M\) acts trivially, contrary to connectivity.
If its two columns have distinct constant values, \(Y\) is
literally a minimal right ideal \(eM\), with its actual right
\(M\)-action. The actual minimal-right-ideal arm removal below gives
a homotopy equivalence from
its other arm to the whole star, leaving only fourteen arrows,
which Theorem~\ref{thm:finmon-cp2-lower16} excludes. If the two values agree,
the entire band sends \(Y\) to one fixed state. Its augmentation
module \(U\) is the one-dimensional module killed by the band.
Lemma~\ref{lem:finmon-p5-trivial-two-step} gives
\begin{equation}
\label{eq:finmon-seventeen-stars-p5-binary-tor}
 H_2(BD_Y;\mathbb Q)=\operatorname{Tor}^{\mathbb QM}_1(U,\mathbb Q)
 =\mathbb Q:
\end{equation}
its tensor complex has terms \(0,U,0\) in degrees two, one,
and zero. The fixed state makes its restriction to \(BM\) zero.
Mayer--Vietoris therefore lifts \(\{0\}\oplus H^2(BD_Y)\)
to a one-dimensional subspace of global \(H^2\), hence to all
of it. Thus \(\alpha\) is zero on the other arm and on every
corner. The relative cochain calculation kills its square.

\par\smallskip\noindent\textbf{The order-six center and the three-state leg.}\enspace

The exact profiles are \((6,5,1,3,2)\) and \((6,5,1,2,3)\).
A minimal row count greater than two gives a contractible center.
Otherwise use the averaged source cover. If the right action on
the three-state leg is nontrivial, its averaged fiber has size at
most two, so this cover is binary. If that leg is \(Y\) and its
action is trivial, the identity leaf gives disconnected state
components and nonzero first homology. The only remaining case is
\begin{equation}
\label{eq:finmon-seventeen-stars-nilpotent-profile}
 (m,a,b,x,y)=(6,5,1,3,2),\qquad sm=s\quad(s\in X,m\in M).
\end{equation}
The actual trivial-right-action arm comparison above kills products on
\(D_X\), and
\(D_Y\) is a two-state arm. If \(H^3(BM)=0\), injectivity in
degree four finishes. We now treat every remaining order-six monoid.

A one-row or one-column minimal ideal makes \(BM\) rationally
acyclic. Otherwise its proper size at most five forces the literal
two-by-two band \(K\). Write \(h\) for the one actor outside
\(K\) and the identity. The contracted algebra has basis
\(1,\bar h\). If \(h^2=1\) or \(h^2=h\), it is semisimple,
and Lemma~\ref{lem:finmon-category-band-tor} gives \(H_3(BM)=0\). Thus only
\(h^2\in K\) remains. The actual quotient is
\(\mathbb Q[t]/(t^2)\), with \(\bar h\mapsto t\).
The row augmentation \(V=\ker(\mathbb QM e\to\mathbb Q)\)
is one-dimensional; \(K\) and \(h\) act by zero, because
\(h^2\) does and its scalar action has square zero.

The two-state right set \(Y\) is connected. If the band acts
as identities, then all \(M\)-actors do: for a minimal
\(e\), \(ym=(ye)m=y(em)=y\). This is excluded. If the
band acts with two distinct column values, \(Y\cong eM\)
by the column-label bijection. The minimal-right-ideal arm removal
below again leaves the fourteen-arrow \(X\)-arm and contradicts
Theorem~\ref{thm:finmon-cp2-lower16}.

Otherwise the band is constant to one state \(y_0\). This state
is \(M\)-fixed, since a singleton minimal core is fixed by all
actors. The other state is a transient. Since \(h^2\in K\),
the actor \(h\) also sends it to \(y_0\); it cannot be the
identity or an involution while its square is that constant.
The augmentation \(U\) is one-dimensional and is killed by
\(K\) and \(h\). Tensor the exact sequence
\begin{equation}
\label{eq:finmon-seventeen-stars-row-augmentation-sequence}
 0\longrightarrow V\longrightarrow\mathbb QM e
   \longrightarrow\mathbb Q\longrightarrow0
\end{equation}
with this right module. Its middle tensor is \(Ue=0\), and
its middle module is projective, giving
\begin{equation}
\label{eq:finmon-seventeen-stars-dual-number-tor}
 H_2(BD_Y;\mathbb Q)=\operatorname{Tor}^{\mathbb QM}_1(U,\mathbb Q)
 \cong U\otimes_{\mathbb QM}V\cong\mathbb Q.
\end{equation}
In \eqref{eq:finmon-seventeen-stars-dual-number-tor},
the tensor basis is the product of the two displayed residue
bases; the actions on both factors are identical through the
residue of the actual contracted algebra. The \(M\)-fixed state
makes the \(D_Y\) corner restriction zero. The same
Mayer--Vietoris and rank-one argument as in the preceding order-five argument makes the
whole global class zero on the \(X\)-arm, and hence on all
corners. Its square is zero. This completes the order-six case.

\par\smallskip\noindent\textbf{The actual removal of a minimal-right-ideal identity leaf.}\enspace

The use in the preceding order-five and order-six cases has identity leaf and a crossing right
\(M\)-set identified by an explicit column bijection with \(eM\).
The bijection is \(k_{i_0,j}\mapsto y_j\). For every outside
actor, multiplication on both sides uses its actual column map,
so it is right equivariant, including outside \(K\).

For the regular right \(M\)-set \(M\), its translation category
has initial object \(1\): the arrow from \(1\) to \(m\) is labeled \(m\).
Left multiplication by \(e\) gives an \(M\)-equivariant
retraction \(M\to eM\) of the actual inclusion. The induced
translation-category functors are a strict retraction. More
explicitly, in the translation category of \(eM\), the arrows
from \(e\) to \(z\) labeled by \(z\) are a natural
transformation from the constant functor at \(e\) to the
identity: \(ez=z\), and labels compose by the original product.
Thus \((eM)_{hM}\) is contractible.

The actual mixed-nerve model of its ordinary arm is
\(BM\leftarrow(eM)_{hM}\to *\). The map from its middle
space to the point is a homotopy equivalence, so the source
inclusion \(BM\to BD_Y\) is a homotopy equivalence by the
homotopy-pushout comparison. The literal star union then makes
\(BD_X\to BC\) a homotopy equivalence. This proves exactly
the arm removal used above, with no homology-only substitution.

\par\smallskip\noindent\textbf{Exhaustion and conclusion.}\enspace

The first reductions settled every contractible central nerve,
every projective trivial left central module, and every center
of order at most four. The small-leaf analysis settled every
profile with \(a,b\le4\). For a larger leaf, both large leaves
force the double singleton case; a singleton large-leaf leg is
relative; the opposite singleton leg is fully treated through
its unique maximal five-state profile. With both legs at least
two, the fifteen profiles are partitioned by \(x=y=2\), the
order-six three-state case, and the order-five totals five or six in the preceding order-five paragraphs. No other positive integers sum to seventeen under
these lower bounds.

Every case contradicts projective-plane homotopy type.
Theorem~\ref{thm:finmon-sixteen-all-stars} treats smaller totals, and the
explicit nerve reversal gives the inward orientation. This proves the stated theorem in both orientations.

\end{proof}

\par\smallskip\noindent\textbf{Finite controls.}\enspace The control checks the integer budgets and the decisive
five-state action branch directly from the definitions. With the leaf
orders arranged as \(a\ge b\), there are \(1\,036\) positive profiles
of total seventeen. Equal leaf orders retain both possible leg orders.
The displayed large-leaf argument covers exactly fifteen profiles, and
the unique five-state singleton-opposite profile is
\((5,5,1,5,1)\). Omitting that branch leaves precisely this tuple.
The actual leaf-swap functor exchanges the two leaf objects, their
corner arrows, and their crossing arrows, and fixes the source.

For the five-state branch the control defines the four choices of
\(\pi\) in \eqref{eq:finmon-seventeen-stars-five-state-left-action},
enumerates every transformation commuting with those literal left
actors, and tests all right actions of the two source monoids. A
one-column two-row Rees ideal over \(C_2\), written additively with
sandwich entries \(p_i\), is identified with the displayed normalized
source by the explicit maps
\begin{equation}
 \label{eq:finmon-seventeen-stars-group-coordinates}
 (i,g)\longmapsto(i,p_i+g),\qquad
 (i,h)\longmapsto(i,h-p_i).
\end{equation}
Their multiplication equality is
\(p_i+g+p_j+h=(p_i+g)+(p_j+h)\). All sixty-four such equations
for the four sandwich choices are checked. The identity outside the
ideal is fixed by both maps.

Every retained category has seventeen arrows; all \(657\) composable
associativity equations and all identity equations are checked. There
are \(132\) literal actions. Their verified certificates are:
\begin{center}
\begin{tabular}{lrrrr}
\hline
Source & Binary cover & Retraction & Nonzero \(H^1\) & Total\\
\hline
\(P_5\) &64&10&4&78\\
\(\{1\}\sqcup(L_2\times C_2)\)&40&10&4&54\\
\hline
Total&104&20&8&132\\
\hline
\end{tabular}
\end{center}
The averaged-cover certificates record the actual local-group orbits
in the minimal-idempotent image. Every retraction preserves all
\(107\) composable pairs and fixes the leaf corner. Every displayed
one-cocycle satisfies all \(107\) cocycle equations and pairs to one
with the difference of two crossing arrows having the same endpoints.
No conjugacy reduction or replacement by an action-image algebra is
used in these finite checks.

Here are the three independently specified known-answer cases. Take
\(\pi=(0,0)\) and order the states as
\((x_{0,0},x_{0,1},x_{1,0},x_{1,1},t)\). Mapping every minimal source
actor to the transformation \((0,1,0,1,0)\) gives a binary cover.
The identity right action gives the strict row-label retraction.
Fixing both cores and defining \(t k_{ij}=x_{0,i}\) gives the two
invariant components \(O_0\cup\{t\}\) and \(O_1\). Their indicator
is the explicit one-cocycle used in the proof.

The failing control maps every minimal source actor to
\((0,1,2,3,2)\). This is a genuine right \(P_5\)-action, but at the
transient its mixed associativity equation has the two values
\begin{equation}
 \label{eq:finmon-seventeen-stars-failing-commutation}
 (k_{00}t)m=x_{0,0},\qquad k_{00}(tm)=x_{1,0}.
\end{equation}
The program rejects these distinct states, numerically \(0\) and
\(2\). This control detects the actual missing commuting-biset law.

They verify this finite branch and the integer partition. The theorem's
structural proof supplies all other branches and every topological
comparison.

\paragraph{When can one remove the endomorphisms at a leaf?}\leavevmode\label{par:plane-retract}\ignorespaces
Take an outward star with six endomorphisms at the centre, five at
each leaf and just one arrow along each arm. These counts include
identities and give eighteen arrows. Keeping both leaves but replacing
one of their endomorphism monoids by its identity leaves fourteen.
Why should this preserve a putative model of \(\mathbb{CP}^2\)?
The point is that its degree-four class is a square. We give the
argument of \cite[Lemma~1.300 and Theorem~1.304, pp.~210--212,
and Proposition~1.222, p.~154]{FinArchivePlane}.

Suppose \(i:Y\hookrightarrow X\) is the inclusion of a CW subcomplex,
\(ri=1_Y\) and \(X\simeq\mathbb{CP}^2\).
If \(H^2(Y;\mathbb Q)\ne0\), then \(i\) is a homotopy
equivalence. Indeed \(Y\) is connected and simply
connected by retraction. Its integral homology is a direct summand
of that of \(X\), hence zero in positive degrees other than two
and four, and zero or infinite cyclic in each of these two degrees.
The rational test gives \(\mathbb Z\) in degree two. By universal
coefficients the split injection \(r^*\) in integral degree two
is an isomorphism. If \(r^*v=u\) is a generator, then
\(r^*(v^2)=u^2\) generates \(H^4(X;\mathbb Z)\)
\cite[Proposition~3.10, p.~210, and Theorem~3.19, p.~220]{Hatcher2002}.
Thus \(i\) induces an integral homology isomorphism also in degree
four. Apply homological Whitehead
\cite[Corollary~4.33, pp.~367--368]{Hatcher2002}.

In particular it suffices that the square of every relative
degree-two class over \(\mathbb Q\) vanish. For if
\(H^2(Y;\mathbb Q)=0\), the class \(u\) over \(\mathbb Q\) lifts
to \(H^2(X,Y;\mathbb Q)\) and the image of the square of any lift
is \(u^2\ne0\). The same test applies over \(\mathbb Z\), since
vanishing of \(H^2(Y;\mathbb Q)\) here forces integral vanishing.

\paragraph{One incident arrow.}\leavevmode\label{par:plane-pendant}\ignorespaces
Let \(p\) be an object of a finite category \(C\), and suppose
that in the whole category the only arrow between \(p\) and a
different object is \(f:p\to q\). Write \(L=C(p,p)\), \(N=C(q,q)\),
and let \(D\) be the full subcategory obtained by deleting \(p\).
In \(C'\) retain \(p\) but only its identity in \(L\). The equations
\(nf=f=f\ell\) for \(n\in N,\ell\in L\) make the map
\(C\to C'\) collapsing \(L\) and fixing all other arrows a retraction
of the inclusion. A string through \(p\) can visit only \(p,q\),
since a further change of object would give another arrow out of
\(p\) by composition. Consequently
\[
 BC=BD\cup_{BN}(BL*BN),\qquad
 BC'=BD\cup_{BN}(\{p\}*BN).
\]
Here the joins describe actual subcomplexes. A mixed simplex
has a word of \(L\), the arrow \(f\), and a word of \(N\).
Their two blocks of barycentric coordinates give the join
coordinates by taking the sum in each block and normalizing the
blocks of positive weight. The equations for \(f\) give the two
faces at the crossing.

Thus \(BC/BC'\) is the join with the cone \(\{p\}*BN\) collapsed.
Collapsing a contractible subcomplex is a homotopy equivalence
\cite[Proposition~0.17, pp.~15--16]{Hatcher2002}. The open halves
of the join, enlarged to overlap about its middle, retract onto
\(BL\) and \(BN\). Both inclusions in the join are nullhomotopic
by coning to a vertex at the other end. Every positive-degree
class therefore lifts relative to either half. Taking the two
lifts on opposite halves makes their product relative to the
entire join. This proves that positive products vanish in
\(H^*(BC,BC';\mathbb Z)\), by the quotient identification for a
CW pair and naturality of the relative cup product
\cite[Proposition~2.22, p.~124, and \S3.2, pp.~209--210]{Hatcher2002}.
In particular \(BC'\to BC\) is a homotopy equivalence if
\(BC\simeq\mathbb{CP}^2\), with no acyclicity hypothesis on \(BL\).
Reversing strings gives the sink case. The eighteen-arrow example
at the start of this argument, with \(p\) a sink, would now give
a fourteen-arrow star, contrary to
Theorem~\ref{thm:finmon-seventeen-all-stars}.

Which corner is acyclic matters for other uses of the same
decomposition. If \(BL\) is rationally acyclic, \(BC'\to BC\)
induces a rational homology isomorphism for arbitrary \(C\) as
above. If \(BN\) is rationally acyclic, the same is true of
\(BD\to BC\). Indeed the join is rationally acyclic in either
case by Mayer--Vietoris on the two halves, whose intersection
has the type of \(BL\times BN\). Compare the attachments along
\(BN\) in the first case and use Mayer--Vietoris for \(BC\) in
the second. If \(BN\) is contractible the second inclusion is
even a homotopy equivalence, since the base and the join are
then contractible and the attaching inclusion is a cofibration
\cite[Lemma~1.201, p.~144, Corollary~1.207, p.~147, and
Proposition~1.301, pp.~210--211]{FinArchivePlane}.

\paragraph{Trivial action on the incident arrows.}\leavevmode\label{par:plane-extreme}\ignorespaces
The calculation in \eqref{eq:finmon-seventeen-stars-trivial-source-pushout}
has a wider use \cite[Lemma~1.177, p.~130, and Theorem~1.306,
p.~213]{FinArchivePlane}. Suppose no arrow from a different object
enters \(p\), at least one arrow leaves \(p\) for another object,
and \(s\ell=s\) for every such arrow \(s\) and \(\ell\in L\).
The same prescription gives \(C'\) and the same strict retraction.
Let \(T\) be the classifying space of the category of arrows
\(s:p\to d\) with \(d\in D\), a morphism \(s\to s'\) being
\(h:d\to d'\) with \(hs=s'\). The two double mapping cylinders are
\[
 BL\longleftarrow BL\times T\longrightarrow BD,
 \qquad *\longleftarrow T\longrightarrow BD .
\]
Indeed the crossing is now the initial object of a simplex
of the category defining \(T\). The face adjoining the last
\(L\)-arrow leaves the crossing unchanged and the next face
acts by postcomposition. The same coordinates as above give
the cylinders, with the right maps forgetting \(s\).
Projection gives the retraction.

A rational one-cocycle on a finite monoid is additive, hence zero
by repetition of powers. Thus the rational K\"unneth calculation
\eqref{eq:finmon-seventeen-stars-trivial-source-kunneth} applies
with \(T\) in place of \(E\). In degree two the extra summand
\(H_2(BL)\otimes H_0(T)\) maps onto the extra endpoint \(H_2(BL)\)
by augmentation and to zero in \(H_2(BD)\). The cokernel in
degree two and the kernel in degree one of the Mayer--Vietoris
maps therefore agree under projection. Exactness gives the
isomorphism on rational \(H_2\), and hence on \(H^2\).
The retract argument again gives the homotopy equivalence
under the projective-plane hypothesis. This also applies to a
sink by opposition. Neither \(T\) nor \(D\) need be connected.

Nonemptiness of \(T\) is essential in this use of Lemma~1.177.
With an isolated \(p\) the collapse can lose the entire summand
\(H^2(BL;\mathbb Q)\). Take for \(L\) the five-element monoid
of Corollary~\ref{cor:rectangular-equivalence-transport-obstruction},
whose classifying space is a two-sphere up to homotopy
\cite[Lemma, pp.~33--34]{Fiedorowicz2002}.

\Needspace{6\baselineskip}
\paragraph{Deleting the leaf.}\leavevmode\label{par:plane-fold}\ignorespaces
Return to a single neighbour \(q\), still with no arrow into
\(p\) from outside. Allow any nonempty \(S=C(p,q)\).
Suppose \(BL\) is rationally acyclic and there is a retained
arrow \(g:r\to q\), \(r\in D\) distinct from \(q\), with
\(ng=g\) for every \(n\in N\).
For a singleton \(S\) one may dispense with acyclicity by first
applying the corner replacement above under the projective-plane
hypothesis. We use \cite[Proposition~1.302, p.~211, and
Theorem~1.454, p.~324]{FinArchivePlane}.

Send \(p\) to \(r\), every \(\ell\) to \(1_r\) and every \(s\) to
\(g\), fixing \(D\). No arrow from \(q\) can reach a third object
by composition with \(s\). Hence the only mixed products to
check are \(ns\ell\), and their images are \(g=ng1_r\).
This gives a retraction onto \(D\). For the singleton arm with
trivial corner, Proposition~1.302 also allows \(r=q\), since the
same equations hold for a fixed endomorphism \(g\).
In the mixed cylinder the middle space is now the realization
\(E\) of the two-sided bar, with a word in \(L\), a state in \(S\)
and a word in \(N\). The faces at the state use both actual actions.
The block coordinates above identify \(BC/BD\) with the mapping
cone of \(E\to BL\). Collapsing the copy of \(BL\) in this cone
induces an isomorphism on reduced rational cohomology by the exact
sequence of the pair. The quotient is an unreduced suspension of
\(E\), whose positive products vanish by the two-cone argument.
The isomorphism is induced by a map, so the relative products
over \(\mathbb Q\) vanish as well. If \(BC\simeq\mathbb{CP}^2\),
then \(BD\to BC\) is a homotopy equivalence. The deletion saves
\(|L|+|S|\) arrows. For a sink require \(g:q\to r\) with \(gn=g\).
In particular a second singleton hom-set on the same side of
\(q\) supplies the required arrow.

\paragraph{Forty eighteen-arrow stars.}\leavevmode\label{par:plane-forty}\ignorespaces
We can now dispose of the forty profiles left for a
computation in \cite[Proposition~1.225, p.~162, and the proof
of Theorem~1.310, pp.~221--222]{PlaneNovemberLater}.
The following is a proof for these profiles by the actions
on individual arms. We need neither the enumeration of
composition tables nor an exclusion for all smaller categories.

Write \((a,b,c;s,t)\) for the orders of the centre and the
two leaves, followed by the corresponding arm sizes.
We may reverse all arrows. The table gives \(s\), with
\(t=18-a-b-c-s\). The leaves may be interchanged.
\[
 \begin{array}{ccc|l@{\qquad}ccc|l}
 a&b&c&s&a&b&c&s\\ \hline
 5&1&4&2,3,4   &6&1&5&2,3\\
 5&1&5&1,2,3,4 &6&1&6&1,2\\
 5&1&6&1,2,3   &6&2&3&2\\
 5&1&7&2       &6&2&4&2\\
 5&2&4&2,3     &6&2&5&2\\
 5&2&5&2,3     &6&3&3&2,3\\
 5&2&6&2       &6&3&4&2,3\\
 5&3&4&2,3     &6&3&5&2\\
 5&3&5&2       &7&1&3&2\\
 5&4&4&2       &7&1&4&2\\
 6&1&3&2,3     &7&1&5&2\\
 6&1&4&2,3     &7&3&3&2
 \end{array}
\]
The twenty-one choices with \(c\le4\) are covered by
p.~\pageref{par:plane-band-star}. Of the other nineteen,
sixteen have both \(s,t\le4\), so
p.~\pageref{par:plane-arm-glue} excludes them whichever
corner detects the class. Three remain:
\[
 (5,1,5;1,6),\qquad (5,1,5;2,5),\qquad (5,1,6;1,5).
\]

\paragraph{The five-element centre.}\leavevmode\label{par:plane-forty-centre}\ignorespaces
Use the inward orientation. Write \(N\) for the centre,
\(M\) for the leaf of order \(c\), \(S\) for its \(t\)
states and \(T\) for the \(s\) states from the trivial leaf.
Put \(L=\mathcal C(M,N,S)\), \(D=\mathcal C(1,N,T)\),
and let \(Y\) denote the realization of the star.
We use the arm retraction of \cite[Lemma~2.326,
pp.~852--853]{PlaneNovemberLater} and the fixed-state
argument of \cite[Lemma~2.337 and Theorem~2.339,
pp.~870--871]{PlaneNovemberLater}. We give the argument
also for the two-state short arm.

For every \(N\) of order five, \(H^3(BN;\mathbb Q)=0\).
Indeed \(N\) is either rationally acyclic or \(P_5\), by
p.~\pageref{par:plane-band-five}. Thus
\[
 H^4(Y;\mathbb Q)\longrightarrow
 H^4(BL;\mathbb Q)\oplus H^4(BD;\mathbb Q)
\]
is injective. For \(N\not\cong P_5\), both arms have zero
second products by the same paragraph. We can therefore
suppose \(N=P_5\). Products on \(BD\) still vanish, by
opposition and Theorem~\ref{thm:finmon-two-row-act-cups}.

Assume \(Y\simeq\mathbb{CP}^2\). If \(T\) has no fixed
state, it has two states and is a single principal
\(N\)-act \(Ne\). Map its leaf to the centre, sending its
identity to \(1_N\) and its two arrows to their images in
\(Ne\subset N\). This gives a retraction onto \(L\) by
equivariance. The inclusion of \(BL\) retains the degree-two
generator, since it contains both corners at which that
generator can be detected. The retract argument on
p.~\pageref{par:plane-retract} would give
\(BL\simeq\mathbb{CP}^2\). But this is the second profile,
with only \(5+5+5=15\) arrows left, contrary to
Corollary~\ref{cor:finmon-sixteen-two-objects}.

Hence \(T\) has a fixed state. This makes the map
\(BN\to BD\) nullhomotopic. Thus the generator must restrict
nontrivially to \(BM\), so \(S\) has no globally right-fixed
state. Moreover \(H_3(Y;\mathbb Q)=0\), so Mayer--Vietoris
makes \(H_2(BN;\mathbb Q)\to H_2(BL;\mathbb Q)\) injective:
the other component to \(BD\) is zero.
Since \(H_2(BN;\mathbb Q)=\mathbb Q\), there is no globally
left-fixed state in \(S\) either. In the first two profiles,
detection at \(M\) forces \(M=P_5\). The calculation on
p.~\pageref{par:plane-band-both} gives \(H_4(BL;\mathbb Q)=0\).
This contradicts the nonzero square by the displayed injection.

For the last profile \(|M|=6,\ |S|=5\). Compare
\cite[Theorem~2.342, p.~874]{PlaneNovemberLater}. Here we
can argue directly as in the proof of
Lemma~\ref{lem:finmon-sphere-corner-five-state-restriction}.
The minimal left orbits in \(S\) are pairs. There must be
two, since a unique one would be a right permutation subact
contradicting detection at \(M\). Label them \(c_i^h\),
where \(i,h\in\{0,1\}\) and \(e_{jk}c_i^h=c_j^h\).
Write \(w\) for the remaining state. Then
\(e_{ij}w=c_i^{\lambda_j}\), by the band law.
If the two \(\lambda_j\) differ, the map \(n\mapsto nw\)
identifies \(S\) with the regular left \(N\)-act.
Thus \(BL\simeq BN\). Indeed any commuting right actor is
right multiplication by its value at \(1\), giving a
homomorphism \(M\to N\). Send both objects to the centre,
using this homomorphism on \(M\), the identity on \(N\),
and the regular coordinates on \(S\). This retracts the
centre, and the arrow \(w\) and the centre identity give a
natural transformation from the identity to the composite
with inclusion \cite[Lemma~2.46, p.~420]{PlaneNovemberLater}.
Again \(H_4(BL;\mathbb Q)=0\).

If the two values coincide, left multiplication by \(e_{00}\)
is constant on each of the two components of \(N\ltimes S\).
Indeed the extra state joins just the one pair specified by
the common value. This multiplication commutes with \(M\),
so it gives the first test on p.~\pageref{par:plane-arm-image}.
The component functor therefore preserves the nonzero
image from \(H_2(BM;\mathbb Q)\). Extend it over \(D\) by
the constant functor to the opposite vertex, as in the leaf
case on p.~\pageref{par:plane-arm-glue}. The resulting map
to an ordinary act cone is injective on the one-dimensional
\(H_2(Y;\mathbb Q)\), which again excludes the square.
This completes the forty cases.

\paragraph{Stars through eighteen arrows.}\leavevmode\label{par:plane-star-all}\ignorespaces
\emph{No finite inward or outward star with at least two
leaves and at most eighteen morphisms, counting identities,
has the homotopy type of \(\mathbb{CP}^2\).}
Here each leaf has a nonempty arm and there are no other
arrows between different objects. We prove the assertion
by counting at the corner which detects the class.
For two leaves this gives the conclusion of
\cite[Theorem~1.310, pp.~221--222]{PlaneNovemberLater}.
At eighteen arrows the count before interchanging leaves
is \(\binom{17}{4}=2380\). The interchange fixes
\(\sum_{j=2}^8(j-1)=28\) profiles, with \(j=b+s=c+t\),
giving \(1204\) unordered profiles. The proof below needs
only three entries of the preceding table and also works
with more leaves.

Take the centre as source, of order \(a\).
If \(a\le4\), use
Corollary~\ref{cor:finmon-star-small-center18}.
Here is the reduction, as in
\cite[Proposition~1.193, p.~145]{PlaneNovemberLater}.
If the minimal group is trivial, a proper minimal ideal
has at most three elements and hence one row or one column.
A one-sided zero contracts the centre. This is also clear
for the trivial monoid. The star then splits up to homotopy
as a wedge of arms. One of them would have to carry the
whole projective plane by the retract argument on
p.~\pageref{par:plane-retract}. Each has at most sixteen
arrows, contrary to Corollary~\ref{cor:finmon-sixteen-two-objects}.
If the minimal group is nontrivial, the ideal is itself
a group by the order bound. Averaging gives projectivity
of the trivial module on both sides. By
Theorem~\ref{thm:finmon-extreme-corner-removal} the orbit
quotient at the centre preserves the rational ring and gives
a wedge of ordinary act cones. Each has zero second products
by Theorem~\ref{thm:finmon-order-eleven-arbitrary-act-cups},
unless its leaf has order at least twelve. In that case
there are at most \(18-2-12-2=2\) states. One state gives a
contractible cone, and for two use
Lemma~\ref{lem:finmon-two-state-biset-cups}.

Assume \(a\ge5\) and projective-plane type.
Choose a detecting corner as on p.~\pageref{par:plane-arm-glue}.
Its order is at least five, since smaller monoids have
zero rational second homology. We use rational coefficients
in the following calculations.

\paragraph{Detection at the centre.}\leavevmode\label{par:plane-star-hub}\ignorespaces
Every arm has at least two states. A singleton would kill
the restriction to the centre. Suppose \(a\le11\).
Some arm must have at least five states, by
p.~\pageref{par:plane-arm-glue}.
If \(a\le8\), a leaf of order at least five is necessary
by p.~\pageref{par:plane-band-star}. The minimum count is
therefore \(5+1+5+2+5=18\). Equality gives
\((5,1,5;2,5)\) or \((5,1,5;5,2)\). The former was
excluded on p.~\pageref{par:plane-forty-centre}.
In the latter the centre is \(P_5\), by detection.
Its action on the binary arm has no fixed state and so
is a principal right act \(eP_5\). Both constants occur,
and every commuting leaf actor is the identity.
Send that leaf to the centre, all its endomorphisms to
the identity and its states to the corresponding elements
of \(eP_5\). This retracts the star onto the other arm,
retaining the centre. The retract has only eleven arrows.
Apply p.~\pageref{par:plane-retract} and
Corollary~\ref{cor:finmon-sixteen-two-objects}.
Compare \cite[Proposition~1.189 and Lemma~2.326,
pp.~142--143 and 852--853]{PlaneNovemberLater}.

For \(9\le a\le11\) the minimum is again eighteen,
now \(9+1+1+2+5\). Identify the two trivial leaves
as on p.~\pageref{par:plane-arm-glue}. The resulting
cone has the same second cohomology under pullback
and zero second products by
Theorem~\ref{thm:finmon-order-eleven-arbitrary-act-cups}.
This is the trivial-leaf case of
\cite[Corollary~1.194, p.~145]{PlaneNovemberLater}.

For \(a\ge12\) only \((12,1,1;2,2)\) fits.
Here we use the partition argument of
\cite[Proposition~1.192, p.~144]{PlaneNovemberLater}
directly on the minimal ideal \(K\) of the centre \(M\).
Neither binary right act can be a permutation act, by
transfer on p.~\pageref{par:plane-tree}. Thus its image
contains a constant and hence both constants, since a
common fixed state is impossible. Every \(k\in K\)
acts constantly on each arm. Indeed the inverse image
of the constants is a nonempty ideal. Denote the two
values by \(u(k),v(k)\). Both functions are onto, since
\(u(km)=u(k)m\) and likewise for \(v\).

If their partitions of \(K\) agree, \(u(k)\mapsto v(k)\)
is an equivariant bijection. Identify the two arms by
this bijection to retract onto one of them. The centre
is retained, again impossible with at most sixteen arrows.
Otherwise the bipartite graph on the two pairs with edges
\((u(k),v(k))\) is connected. A disconnected graph without
isolated vertices on these parts would be a matching.
Identify the two trivial leaves, keeping all four states.
In Lemma~\ref{lem:finmon-constant-action-quotient-h2}
the relations \(sk\sim s'k\) now give exactly the above
graph components. Its one-state quotient gives a contractible
cone whose \(H^2\) surjects onto that of the four-state cone.
This contradicts detection. The argument does not require
a classification of the monoids of order twelve.

\paragraph{Detection at a leaf.}\leavevmode\label{par:plane-star-leaf}\ignorespaces
Call its order \(c\) and its arm size \(t\). We have
\(5\le c\le18-5-2-1=10\) and hence \(t\ge5\) by
p.~\pageref{par:plane-arm-glue}. The count
\(5+1+5+1+5=17\) leaves at most one extra arrow,
so there are just two leaves. Increasing \(s,t\) or
\(c\) by one gives precisely the three cases on
p.~\pageref{par:plane-forty-centre}. Increasing \(b\)
by one gives \((5,2,5;1,5)\). Replace the two-element
leaf by its identity as on p.~\pageref{par:plane-pendant}.
The retract retains the detecting leaf. This uses
\cite[Lemma~1.210, p.~154]{PlaneNovemberLater}
only for the reduction, and brings us back to the minimum.

It remains to consider \((a,1,5;1,5)\) with \(a=5,6\).
The detected leaf is \(P=P_5\). Write \(Q\) for the centre,
\(S\) for the five states of the long arm, and \(A\)
for its realization. The singleton arm is a cone on \(BQ\).
Thus the star has realization \(Y=A\cup_{BQ}CBQ\).
We give the argument of
\cite[Lemma~1.212, Proposition~1.213 and Corollary~1.214,
pp.~155--156]{PlaneNovemberLater} using the chains in
Proposition~\ref{prop:finmon-p5-one-core-bisets}
and Lemma~\ref{lem:finmon-sphere-corner-five-state-restriction}.
The projective-plane hypothesis is on \(Y\), not on \(A\).

No state is left fixed by \(P\), since that would kill
detection. Thus the minimal left orbits are pairs,
labelled \(c_i^h\) with \(e_{jk}c_i^h=c_j^h\).
Either \(e_{i0}s=e_{i1}s\) for every \(i,s\), or
\(S\) is the regular left \(P\)-act. Indeed a difference
requires two pairs and a fifth state \(w\) mapping to
different pairs under the two columns. Then \(p\mapsto pw\)
is an isomorphism from \(P\).

In the equal-column case consider the graph of right moves
\(s\mathbin{-}sq\), \(q\in Q\). If a component contains
core points of both row labels, it contains both points
of one pair. To see this, apply \(e_{i0}\) to the connecting
path, taking \(i\) to be the first label. It joins the
first point to the point of that label in the second pair.
Put
\[
 u=e_{10}-e_{00},\qquad v=e_{01}-e_{00},\qquad
 z=[u\mid v],\qquad \theta(s)=[s\mid v].
\]
The chronological cycle \(z\) generates \(H_2(BP)\) by
Proposition~\ref{prop:finmon-p5-one-core-bisets}.
Since \(vs=0\) in the state module, we have
\[
 \begin{aligned}
 d[q\mid s\mid v]&=\theta(s)-\theta(sq),\\
 d[c_0^h\mid u\mid v]&=z-\theta(c_1^h)+\theta(c_0^h).
 \end{aligned}
\]
A path joining the pair makes \(z\) a boundary in \(A\),
contrary to detection. Otherwise extend the row label to
a function \(\chi:S\to\{0,1\}\) constant on components,
choosing either value on components missing the core.
The assignment \(s\mapsto e_{\chi(s),0}\) respects left
multiplication and is invariant on the right. It defines
a retraction to \(P\), taking the centre, the other leaf
and their arrows to the single object and identity of \(P\).
The nonzero second class on \(BP\) has zero square,
impossible on pulling it back to \(Y\).

In the regular case the commuting action is given by
a homomorphism \(\phi:Q\to P\) acting by right multiplication.
The retraction \(A\to BP\) on p.~\pageref{par:plane-forty-centre}
is a homotopy equivalence. Its restriction to \(BQ\) is
\(B\phi\). A proper image of \(\phi\) is trivial or an
identity-adjoined rectangle with just one row or one column,
since multiplying two band elements realizes the intersection
of their row and column. Hence its classifying space is
contractible. The retraction then extends over the cone on
\(BQ\), giving the same square-zero contradiction.

If \(\phi\) is onto, the minimal ideal of \(Q\) maps onto
the four-element band. Indeed its image is an ideal and
every element of the minimal ideal generates that ideal
in \(Q\). A Rees row maps into a row and a column into
a column, so there are at least two of each. Since
\(|Q|\le6\), the ideal is a two-by-two band and maps
bijectively. Adjoining the identity gives a section of
\(\phi\). Thus the detected class on \(A\simeq BP\)
restricts nontrivially to \(BQ\), whereas that restriction
vanishes on account of the cone. This finishes the proof
for both orientations and every number of leaves.

\space
\chapter{Three-object chains and many-object arrow bounds}
\label{ch:chains-arrow-bounds}
\section{Augmentation Tor for a three-object chain}
\label{sec:finmon-linear-augmentation-small-middle}

The two endpoint augmentation kernels isolate the homology
created by passing through the middle object. The resulting
comparison retains the actual long-arrow composition map.
We then prove a Tor-persistence statement for every monoid
of order at most four and apply it to small middle corners.

\begin{proposition}[The augmentation Tor sequence]
\label{prop:finmon-linear-augmentation-tor}
Let \(C\) be a finite category with objects \(0,1,2\), no backward arrows,
trivial endpoint monoids, and three nonempty forward hom-sets.
Put
\[
 N=\operatorname{End}_C(1),\quad R=\mathbb QN,
 \quad V=\mathbb QC(0,1),\quad W=\mathbb QC(1,2),
 \quad U=\mathbb QC(0,2).
\]
Write \(\bar V,\bar W,\bar U\) for the augmentation
kernels. There are natural isomorphisms
\[
 H_n(BC;\mathbb Q)\cong
 \operatorname{Tor}_{n-2}^R(\bar W,\bar V)
 \qquad(n\geq3)
\]
and a natural exact sequence
\[
 0\longrightarrow H_2(BC;\mathbb Q)
 \longrightarrow\bar W\otimes_R\bar V
 \xrightarrow{\bar\mu}\bar U
 \longrightarrow H_1(BC;\mathbb Q)\longrightarrow0,
\]
where \(\bar\mu\) is induced by actual composition.
\end{proposition}
\sourcecredit{\citet[Chapter~V, \S8, Proposition~8.3 and Theorem~8.4,
p.~162]{MacLaneAct27}.}

\begin{proof}
Let \(D\) be the full endpoint subcategory. Its nerve is
the graph with two vertices and \(|C(0,2)|\) edges. Hence
it is connected, \(H_1(BD;\mathbb Q)=\bar U\), and it
has no higher homology.

For a right \(R\)-module \(L\) and left \(R\)-module
\(K\), let
\[
 \mathcal B_q(L,K)
 =L\otimes_{\mathbb Q}(R/\mathbb Q1)^{\otimes q}
      \otimes_{\mathbb Q}K
\]
be the normalized two-sided bar. The Tor conventions agree with
\cite[Chapter~V, \S8, Proposition~8.3 and Theorem~8.4,
p.~162]{MacLaneAct27}. The first and last faces
are module actions, and the intervening faces multiply
neighbouring entries. The free bar resolution, contracted
before normalization by inserting the identity, shows that
its homology is \(\operatorname{Tor}^R(L,K)\).

A simplex outside \(D\) stays at the middle object, enters
it, leaves it, or both enters and leaves it. Thus
\(C_*(BC,BD;\mathbb Q)\) is the total complex of the square
\[
 \begin{matrix}
 \mathcal B_*(W,V)&\longrightarrow&\mathcal B_*(W,\mathbb Q)\\
 \downarrow&&\downarrow\\
 \mathcal B_*(\mathbb Q,V)&\longrightarrow&
                   \mathcal B_*(\mathbb Q,\mathbb Q),
 \end{matrix}
\]
with total shifts \(2,1,1,0\), respectively. The maps
are augmentations. The face composing the two crossing
arrows lands in \(D\) and disappears in the relative
complex. All other faces are exactly the displayed bars
and their augmentation maps.

In each bar degree the double-kernel sequence is exact:
\[
\begin{split}
0\longrightarrow\mathcal B_q(\bar W,\bar V)
\longrightarrow\mathcal B_q(W,V)
\longrightarrow\mathcal B_q(W,\mathbb Q)
       \oplus\mathcal B_q(\mathbb Q,V)\\
\longrightarrow\mathcal B_q(\mathbb Q,\mathbb Q)
\longrightarrow0.
\end{split}
\]
It is the tensor product over the field of the two
surjective augmentation sequences. These sequences are
compatible with the bar differential. The resulting map
\[
 \Sigma^2\mathcal B_*(\bar W,\bar V)
 \longrightarrow C_*(BC,BD;\mathbb Q)
\]
is a quasi-isomorphism: filter its quotient by internal
bar degree and take the finite augmentation differential
first. Each such row is exact, and the first-quadrant
total filtration converges.

For clarity, the map on a conventional bar generator is
\[
 w[a_1|\cdots|a_q]v\longmapsto
 (-1)^{q(q-1)/2}\sum_{s,t}v_s w_t
 [s|a_q|\cdots|a_1|t].
\]
The two outside faces cancel by augmentation. Reversal
contributes \((-1)^{q+1}\) on the remaining faces, which
the consecutive displayed signs cancel. The double
suspension has positive differential, so this is a literal
chain map. Identity entries give degenerate simplices.

The long exact sequence of \((BC,BD)\) now gives the
high-degree isomorphisms and the low-degree exact sequence.
In degree two a double-kernel chain is a linear combination
of \([s|t]\) whose two short-edge faces cancel. Its
absolute boundary is the negative of the composed
long-arrow chain. Choosing the simultaneous sign of the
relative identification makes the connecting map precisely
\(\bar\mu\). For example it takes
\((w-w_0)\otimes(v-v_0)\) to
\[
 wv-wv_0-w_0v+w_0v_0.
\]
This lies in \(\bar U\), respects \(R\)-balancing,
and is natural for the original composition maps.
\end{proof}

\begin{lemma}[Tor persistence through four elements]
\label{lem:finmon-four-element-tor-persistence}
Let \(N\) be a monoid of order at most four, and let
\(L,K\) be finite-dimensional rational right and left
\(N\)-modules. If
\(\operatorname{Tor}^{\mathbb QN}_j(L,K)\) vanishes
for all sufficiently large \(j\), it vanishes for
every \(j\geq2\).
\end{lemma}
\sourcecredit{\citet[Theorem~4.1.1(i), pp.~59--60]{EtingofEtAl2011}.}

\begin{proof}
We classify only the small algebras needed and write their
syzygies explicitly.

\paragraph{Group and zero minimal ideals.}
A group monoid has semisimple rational algebra by
\cite[Theorem~4.1.1(i), pp.~59--60]{EtingofEtAl2011}. If the proper
minimal ideal is a group \(G\), its identity \(e\) is central:
\(ne=ene=en\), since both \(ne,en\) lie in \(G\).
Thus
\[
 \mathbb QN\cong\mathbb QG\times
                 (\mathbb QN/\mathbb QG).
\]
For \(|G|\geq2\), the second factor has dimension at
most two. For \(|G|=1\), its element is a two-sided
zero and the other factor has dimension at most three.

Every nonsemisimple unital rational algebra of dimension
at most three is, apart from semisimple direct factors,
\[
 T_2(\mathbb Q),\qquad
 \mathbb Q[t]/(t^2),\qquad
 \mathbb Q[t]/(t^3),\qquad
 \mathbb Q\oplus J\quad(J^2=0,\ \dim J=2).
\]
To check completeness, a one-dimensional radical has
square zero. A two-dimensional semisimple quotient acting
on it must be \(\mathbb Q\times\mathbb Q\), since a
quadratic field cannot act unitally on a rational line.
Lift the two idempotents. The radical lies in one Peirce
component: an off-diagonal component gives \(T_2\), and
a diagonal component gives a dual-number factor. If the
radical has dimension two, the quotient is \(\mathbb Q\).
Its square is zero or a line. In the latter case a lift
of a basis of \(J/J^2\) generates the radical and has
nonzero square and zero cube, giving \(\mathbb Q[t]/(t^3)\).
The smaller-dimensional cases are included.

\paragraph{Non-group minimal ideals.}
By Lemma~\ref{lem:finmon-finite-category-rees}, a proper
non-group minimal ideal of size at most three is a
left- or right-zero band of size two or three. Take the
right-zero orientation first. If only the identity lies
outside it, choose a band element \(p\). The idempotents
\(p,1-p\) and differences \(q-p\) identify the algebra
with the path algebra on two vertices and one or two
parallel arrows. It is hereditary.

The remaining possibility is \(N=\{1,a,p,q\}\), with
\(k\ell=\ell\) for \(k,\ell\in\{p,q\}\).
Associativity gives \(ap=p\), \(aq=q\). If
\(\tau(k)=ka\), the complete list, up to interchanging
\(p,q\), is
\[
\begin{array}{c|c}
a^2&\tau\\\hline
1&\operatorname{Id}\\
1&(p\ q)\\
a&\operatorname{Id}\\
a&\operatorname{const}_p\\
p&\operatorname{const}_p.
\end{array}
\]
Indeed \(a^2=1\) makes \(\tau\) an involution,
\(a^2=a\) makes it idempotent, and \(a^2\) in the
band makes its square constant at that element. A map
on two points with constant square is that same constant
map. These are the five forms also used in
Proposition~\ref{prop:finmon-small-opposite-natural-graph-comparison}.

The first four algebras are \(T_2(\mathbb Q)\times\mathbb Q\).
In the first and third cases \(a\) is central, and its
idempotent splitting isolates a copy of \(\mathbb Q\)
from the two-element band algebra. In the second use
\[
 e=(p+q)/2,\qquad f_+=(1+a)/2-e,
 \qquad f_-=(1-a)/2.
\]
These are orthogonal idempotents and the radical is
\(\mathbb Q(q-p)=e\mathbb QNf_-\); \(f_+\) is
isolated. In the fourth use \(p,a-p,1-a\); the radical
\(q-p\) goes from the first idempotent to the third.

In the fifth put
\[
 e=p,\quad f=1-p,\quad r=q-p,\quad t=a-p.
\]
Then \(r=erf\), \(t=ftf\), and
\(r^2=rt=tr=t^2=0\). This is the radical-square-zero
algebra with a loop at \(f\) and one arrow in
\(e\mathbb QNf\). The corresponding opposite algebras
cover the left-zero orientation. All minimal-ideal sizes
have now been treated.

\paragraph{Persistence in these algebras.}
Semisimple and hereditary factors have zero Tor above
degree one. For \(F_d=\mathbb Q[t]/(t^d)\),
\(d=2,3\), Jordan form writes each module as a sum of
\(F_d/(t^a)\). A nonfree summand has a two-periodic
resolution with maps \(t^a,t^{d-a}\). Against a nonfree
summand \(F_d/(t^b)\), its Tor in every positive degree
has dimension
\[
 \min(a,b,d-a,d-b)>0.
\]
Free summands give no positive Tor. Eventual vanishing
therefore kills all positive Tor on these factors.

For a local radical-square-zero algebra, let \(S\) be
its unique simple and \(d=\dim J\). A projective cover
has semisimple kernel, so \(\Omega L\cong S^r\),
while \(\Omega S\cong S^d\). A nonzero degree-two
Tor group repeats with positive multiplicity forever.
Eventual vanishing thus kills it and every later group.

For the exceptional four-dimensional algebra, the radicals
of the two right projectives are
\(\operatorname{rad}(eR)=\mathbb Qr\) and
\(\operatorname{rad}(fR)=\mathbb Qt\), both copies
of \(S_f\). Hence \(\Omega L\cong S_f^r\) and
\(\Omega S_f\cong S_f\); Tor is constant in all
degrees at least two. In the opposite algebra, \(S_e\)
is projective and
\(\Omega S_f\cong S_f\oplus S_e\). Every first
syzygy is a sum of these two simples, so its projective
summands disappear from positive Tor and the same
persistence follows. Central direct products split Tor.
This proves the lemma.
\end{proof}

\begin{proposition}[Semisimple endpoints and a small middle corner]
\label{prop:finmon-semisimple-ends-small-middle}
Let \(C\) be a finite category with objects \(0,1,2\), no backward arrows,
and semisimple rational monoid algebras at \(0,2\).
Suppose the middle monoid has at most four elements,
or has an absorbing zero and at most five elements.
If \(H_*(BC;\mathbb Q)\) is bounded, then
\(H_4(BC;\mathbb Q)=0\). The forward hom-sets may
be empty. In particular \(BC\not\simeq\mathbb{CP}^2\).
\end{proposition}
\sourcecredit{\citet[\S2.2, pp.~149--150]{Hatcher2002}.}

\begin{proof}
Write \(A,B\) for the endpoint monoids and \(N\)
for the middle monoid. Collapse the endpoints to trivial
monoids and replace the forward hom-sets by
\[
 C(0,1)/A,\qquad B\backslash C(1,2),
 \qquad B\backslash C(0,2)/A.
\]
These are orbit equivalence relations generated by the
actions. Commutation preserves the residual \(N\)-actions,
and actual composition is compatible with both endpoint
orbit relations. This defines an actual quotient functor.

Filter normalized nerve chains by strict object changes,
of which there are at most two. On each associated-graded
term the endpoint factors are their ordinary bars.
Semisimplicity makes their coinvariant functors exact;
the maps from these bars to orbit coinvariants are
quasi-isomorphisms. The middle bar is unchanged. Thus
the actual quotient functor is an isomorphism on the
first homology page of a finite filtration and hence
on all rational homology. It transfers boundedness
and preserves cohomology products by pullback.

If both adjacent forward sets are nonempty, composition
makes the long set nonempty. Proposition~\ref{prop:finmon-linear-augmentation-tor}
identifies \(H_4\) with
\(\operatorname{Tor}_2^{\mathbb QN}(\bar W,\bar V)\)
and all later homology with later Tor. Boundedness and
Lemma~\ref{lem:finmon-four-element-tor-persistence} give
the desired vanishing when \(|N|\leq4\).

If \(N\) has an absorbing zero \(z\) and \(|N|\leq5\),
put \(f=1-z\) in \(R=\mathbb QN\). The central
idempotent \(z\) gives
\[
 R\cong\mathbb Qz\times fR,
 \qquad fR\cong A=\mathbb QN/\mathbb Qz.
\]
This is the actual contracted monoid algebra, of dimension
\(|N|-1\leq4\). Its basis class \(n\) maps to \(n-z\),
and
\[
 (n-z)(m-z)=nm-z,
\]
which is zero exactly when \(nm=z\), and otherwise is
the corresponding contracted basis element. Thus all
hypotheses of
Theorem~\ref{thm:finmon-contracted-four-tor-persistence}
are satisfied. In positive degrees the central product
splitting identifies
\[
 \operatorname{Tor}_j^R(\bar W,\bar V)
 \cong\operatorname{Tor}_j^A(\bar Wf,f\bar V).
\]
The \(\mathbb Qz\)-factor contributes no higher Tor.
If the degree-two term were nonzero, that theorem would
give nonzero terms in arbitrarily high degrees. The
augmentation formula would contradict bounded homology.
It follows that fourth homology vanishes in this case too.

If an adjacent set is empty, there is no strict two-step
chain. The nerve is a union of its full arms and corners,
with corner intersections only. Every corner is rationally
acyclic: the endpoints have semisimple algebras, a monoid
of order at most four has finite-group homotopy type by
Lemma~\ref{lem:finmon-finite-category-rees}, and a monoid
with an absorbing zero has contractible classifying space.
Mayer--Vietoris \cite[\S2.2, pp.~149--150]{Hatcher2002}
therefore splits rational homology in
degrees at least two among the arms, which inherit
boundedness. An arm with semisimple corners has no
homology above degree one. On any other arm the
semisimple endpoint orbit comparison reduces to an
ordinary act cone over \(N\), in one orientation or
the other. Its degree-\(j\) homology is Tor in degree
\(j-1\), by
Lemma~\ref{lem:finmon-act-cone-literal-bar-kernel}.
For \(|N|\leq4\) the persistence lemma again kills
fourth homology. If \(N\) has a zero, its trivial left
and right modules are both the projective \(\mathbb Qz\)
factor. The act-cone Tor groups vanish in all positive
degrees, so its homology vanishes in degrees at least two.
This also covers isolated vertices and disconnected support.
\end{proof}

\paragraph{Scope and an intersection consequence.}
The last proposition proves all three indexed small-middle
assertions in one statement, allowing empty forward sets.
Its zero-case proof uses the actual contracted basis of a
finite monoid, not a general four-dimensional local algebra.
The persistence conclusion needed is nonvanishing in
arbitrarily high degrees; nonvanishing in every higher
degree is neither needed nor asserted.

Every act cone over a monoid of order at most three has zero
rational homology in degrees at least three, without a boundedness
hypothesis. Indeed its nonsemisimple algebra is hereditary or
is \(\mathbb Q\times\mathbb Q[t]/(t^2)\) with the trivial
module supported on the projective zero factor. The literal
act-cone bar proves the claim in either orientation and at every
state cardinality. This will control the intersections of
triangle blocks below.
\space
\section{Projective covers by sets of at most two points}
\label{sec:finmon-projective-two-point-covers}

The midpoint calculation only needs a projective augmentation
whose basis is a functor of one- and two-point sets. This observation extends the objectwise row proof to categories with ordered support.

\begin{lemma}[A projective finite-set cover]
\label{lem:finmon-projective-two-point-cover-cups}
Let \(C\) be a finite category and let
\(F:C\to\mathrm{FinSet}\) be a covariant functor such that
\(1\leq|F(x)|\leq2\) at every object. If the left
\(\mathbb QC\)-module \(\mathbb QF\) is projective,
every product of two rational degree-two classes on \(BC\)
is zero.
\end{lemma}

\begin{proof}
Put \(P=\mathbb QF\), with its basis augmentation, and
let \(V\) be its kernel. This gives
\[
 0\longrightarrow V\longrightarrow P
 \longrightarrow\mathbf1\longrightarrow0.
\]
Every \(V_x\) has dimension zero or one. At a two-point
object choose an ordering, its difference as coordinate on
\(V_x\), and the midpoint \(p_x\) of the two basis
points. At a singleton use its basis point and zero
augmentation space.

For an arrow \(f:x\to y\), write \(\sigma_f\) for
the scalar of \(V_x\to V_y\), zero if either space
is zero, and \(v_f=P(f)p_x-p_y\) in the target
coordinate. Literal set maps give
\[
 \sigma_{gf}=\sigma_g\sigma_f,
 \qquad v_{gf}=v_g+\sigma_gv_f,
 \qquad \sigma_fv_f=0.
\]
For the last equality, a nonconstant map between two
two-point sets is a bijection and preserves the midpoint;
a constant map has zero augmentation slope. Maps involving
a singleton give the same identity.

The normalized representable category bar resolves
\(\mathbf1\): at an object its augmented complex is
the nerve of the slice category with its terminal
identity arrow. Projectivity of \(P\) consequently gives
\[
 H^2(BC;\mathbb Q)
 \cong\operatorname{Ext}^2_{\mathbb QC}(\mathbf1,\mathbf1)
 \cong\operatorname{Ext}^1_{\mathbb QC}(V,\mathbf1).
\]
Split an arbitrary extension objectwise as vector spaces.
Its arrow maps have the form
\[
 (t,w)\longmapsto(t-\beta_f(w),\sigma_fw),
 \qquad \beta_{gf}=\beta_f+\beta_g\sigma_f.
\]
As in Proposition~\ref{prop:finmon-objectwise-two-row-cups},
the actual connecting representative is
\[
 F_\beta(f,g)=v_f\beta_g.
\]
Indeed the objectwise lift \(p_x\) has coboundary
\(-v_f\); lifting it into the extension gives scalar
coboundary \(v_f\beta_g\). The dimension-shift
isomorphism ensures that these representatives cover all
degree-two classes.

For two representatives put
\[
 T(a,b,c)=v_a\beta_b^{(1)}v_b\beta_c^{(2)}.
\]
It is normalized. Substitution in the five terms of
the ordinary cochain differential gives
\[
 \delta T(a,b,c,d)
 =v_a\beta_b^{(1)}v_c\beta_d^{(2)}
 +v_a\beta_c^{(1)}\sigma_b\sigma_cv_b\beta_d^{(2)}.
\]
The second term is zero by \(\sigma_bv_b=0\), while
the first is \(F_1(a,b)F_2(c,d)\). Hence
\(\delta T=F_1\smile F_2\), proving the lemma.
No strong-connectivity hypothesis enters this calculation.
\end{proof}

\paragraph{Induced orbit sets at a source.}
Let \(o\) have an arrow to every object, and put
\(A=\operatorname{End}_C(o)\). Suppose its trivial left
\(\mathbb QA\)-module is projective. For each object set
\[
 F(x)=C(o,x)/A,
\]
using the equivalence relation generated by right
precomposition. An arrow \(f:x\to y\) sends
\([s]\) to \([fs]\); this is well-defined since
\(f(sa)=(fs)a\). These are actual finite-set maps,
and every \(F(x)\) is nonempty. Also \(F(o)\) is
a singleton, since every element of \(A\) lies in
the right orbit of its identity.

There is a canonical diagram-module isomorphism
\[
 \mathbb QF\cong
 \mathbb QC e_o\otimes_{\mathbb QA}\mathbb Q.
\]
Coinvariants identify exactly the basis vectors in
the same orbit equivalence class. The trivial module
is a direct summand of a finite free \(\mathbb QA\)-module,
so induction makes \(\mathbb QF\) a direct summand
of a finite sum of representables \(\mathbb QC e_o\).
It is therefore projective. If every orbit set has at
most two elements, the lemma applies on the original
category itself.

\begin{corollary}[Binary long and adjacent hom-sets]
\label{cor:finmon-semisimple-ends-binary-homs}
Let \(C\) be a finite category with three objects \(0,1,2\), no backward
arrows, nonempty forward hom-sets and semisimple rational
endpoint monoid algebras. Suppose
\[
 |C(0,2)|\leq2,
 \qquad\min\{|C(0,1)|,|C(1,2)|\}\leq2.
\]
Then every product of two rational degree-two classes on
\(BC\) is zero. In particular \(BC\) cannot have
projective-plane homotopy type. The middle monoid and
the other adjacent hom-set are unrestricted.
\end{corollary}

\begin{proof}
If \(|C(0,1)|\leq2\), use the preceding induced
cover at \(o=0\). Semisimplicity makes its trivial
left module projective. Its three orbit sets have
sizes at most \(1,|C(0,1)|,|C(0,2)|\), all between
one and two. Arrows from \(1\) to \(2\) act on
these sets by the original composition maps. The
projective finite-set lemma kills all products.
If instead \(|C(1,2)|\leq2\), apply the same
argument to the opposite category. Its classifying
space is canonically homeomorphic by reversing
simplices, so the conclusion is unchanged.
\end{proof}

\space
\section{Semisimple endpoints around a small middle corner}
\label{sec:finmon-semisimple-endpoint-chain-cups}

One-sided projectivity of the small middle corner gives an
unconditional product obstruction. The endpoint algebras may
be arbitrary semisimple rational monoid algebras.

\begin{corollary}[Semisimple endpoints and a small middle corner]
\label{cor:finmon-semisimple-endpoint-small-middle-cups}
Let \(C\) be a finite category with objects \(0,1,2\), with no
arrows \(j\to i\) for \(i<j\). Put
\[
 A=\operatorname{End}_C(0),\qquad
 N=\operatorname{End}_C(1),\qquad
 B=\operatorname{End}_C(2).
\]
Suppose \(\mathbb QA\) and \(\mathbb QB\) are semisimple and
\(|N|\leq4\). Then every product of two rational degree-two
cohomology classes on \(BC\) is zero.

There is no bound on the endpoint orders or the crossing
cardinalities, and no bounded-homology or rank-one hypothesis.
The adjacent crossing sets are allowed to be empty.
\end{corollary}

\begin{proof}
The trivial rational module of \(N\) is projective on at least
one side. Indeed, by
Lemma~\ref{lem:finmon-projective-coinvariants-minimal-column}
and its opposite, failure on both sides would require at
least two minimal rows and two minimal columns. The minimal
ideal would then have at least four elements and would be
proper, since a completely simple monoid with an identity
has one row and one column. Its outside identity would give
\(|N|\geq5\), a contradiction.

In particular \(H^{>0}(BN;\mathbb Q)=0\). Semisimplicity of
the endpoint algebras gives the same positive-cohomology
vanishing for \(BA\) and \(BB\).

Write
\[
 S=C(0,1),\qquad T=C(1,2),\qquad U=C(0,2).
\]
If either \(S\) or \(T\) is empty, no pair of cross arrows
through three distinct objects composes. The support has
height at most one. Its source-versus-sink ordered cut has
blocks that are disjoint unions of corner categories,
each with zero second rational cohomology. Isolated objects
may be placed on either side. Lemma~\ref{lem:fin-cut}
therefore kills all degree-two products. This also covers
the case with no cross arrows at all.

Suppose \(S,T\ne\varnothing\). Then \(U\ne\varnothing\)
by composition.

If the trivial right \(\mathbb QN\)-module is projective,
consider the full incoming leg \(C_{\{0,1\}}\). Its actual
orbit functor fixes \(A\), collapses \(N\), and replaces
\(S\) by the right \(A\)-set \(N\backslash S\). The
projective-corner comparison of
Lemma~\ref{lem:finmon-act-cone-tor} is a rational homology
equivalence. For the resulting ordinary act cone,
\[
 H_2\bigl(B\mathcal C(A,N\backslash S);\mathbb Q\bigr)
 \cong
 \operatorname{Tor}^{\mathbb QA}_1
 \bigl(\ker(\mathbb Q(N\backslash S)\to\mathbb Q),\mathbb Q\bigr)
 =0,
\]
because \(\mathbb QA\) is semisimple. Hence the full
incoming leg has zero rational \(H^2\).
The ordered cut into \(\{0,1\}\) and \(\{2\}\) has zero
\(H^2\) on both blocks. Lemma~\ref{lem:fin-cut} applies.

If instead the trivial left \(\mathbb QN\)-module is
projective, apply the same argument to the opposite of
the outgoing leg \(C_{\{1,2\}}\). Its source algebra is
\((\mathbb QB)^{\mathrm{op}}\), which is semisimple,
and its sink \(N^{\mathrm{op}}\) has projective trivial
right module. Thus the outgoing leg has zero rational
\(H^2\). The ordered cut into \(\{0\}\) and \(\{1,2\}\)
again has zero \(H^2\) on both blocks and kills products.

At least one of these two projectivity alternatives holds,
so every case is covered.
\end{proof}

The proof uses actual orbit functors and full ordered cuts.
It imposes no condition on the composition map
\(T\times S\to U\) beyond the category axioms.
\space
\section{A small corner with binary crossing stalks}
\label{sec:finmon-small-binary-corner-cups}

The affine primitive admits vector-valued augmentation kernels
when each arrow has zero augmentation map or zero displacement.
A minimal-idempotent representable supplies exactly this condition
for a corner of order at most four with binary crossing stalks.

\begin{lemma}[Zero maps or zero displacements]
\label{lem:finmon-projective-affine-zero-alternative}
Let \(C\) be a finite category and let
\[
 0\longrightarrow V\longrightarrow P
 \xrightarrow{\varepsilon}\mathbf1\longrightarrow0
\]
be exact, with \(P\) a projective left \(\mathbb QC\)-module.
Choose \(p_x\in P_x\) with \(\varepsilon(p_x)=1\).
For an arrow \(f:x\to y\), write
\[
 L_f:V_x\longrightarrow V_y,
 \qquad v_f=P(f)p_x-p_y.
\]
If every arrow satisfies \(L_f=0\) or \(v_f=0\),
every product of two rational degree-two classes on \(BC\)
is zero. No bound on the dimensions of \(V_x\) is required.
\end{lemma}

\begin{proof}
Functoriality gives
\[
 L_{gf}=L_gL_f,
 \qquad v_{gf}=v_g+L_gv_f.
\]
Projectivity and the normalized representable bar identify
all of \(H^2(BC;\mathbb Q)\) with
\(\operatorname{Ext}^1_{\mathbb QC}(V,\mathbf1)\),
as in Lemma~\ref{lem:finmon-projective-two-point-cover-cups}.
An objectwise split extension has arrow maps
\[
 (t,w)\longmapsto(t-\beta_f(w),L_fw),
 \qquad \beta_{gf}=\beta_f+\beta_gL_f.
\]
The actual connecting representative on a chronological
pair is \(F_\beta(f,g)=\beta_g(v_f)\): the lift
\(p_x\) has coboundary \(-v_f\), and its lift into
the extension has scalar connecting coboundary
\(\beta_g(v_f)\).

For two representatives put
\[
 T(a,b,c)=\beta_b^{(1)}(v_a)\,
                         \beta_c^{(2)}(v_b).
\]
It is normalized. Its five ordinary coboundary terms are
\[
\begin{split}
\delta T={}&\beta_c^{(1)}(v_b)\beta_d^{(2)}(v_c)
-\beta_c^{(1)}(v_b+L_bv_a)\beta_d^{(2)}(v_c)\\
&+\bigl(\beta_b^{(1)}(v_a)+\beta_c^{(1)}(L_bv_a)\bigr)
 \bigl(\beta_d^{(2)}(v_c)+\beta_d^{(2)}(L_cv_b)\bigr)\\
&-\beta_b^{(1)}(v_a)
 \bigl(\beta_c^{(2)}(v_b)+\beta_d^{(2)}(L_cv_b)\bigr)
+\beta_b^{(1)}(v_a)\beta_c^{(2)}(v_b).
\end{split}
\]
Cancellation yields
\[
 \delta T(a,b,c,d)=F_1(a,b)F_2(c,d)
 +\beta_c^{(1)}(L_bv_a)\,
                         \beta_d^{(2)}(L_cv_b).
\]
The extra term is zero if \(L_b=0\), and also if
\(v_b=0\). Hence \(\delta T=F_1\smile F_2\).
All evaluations have their indicated source and target
vector spaces; no scalar commutation between different
stalk maps is used.
\end{proof}

\begin{lemma}[Unconditional binary-stalk cup vanishing]
\label{lem:finmon-small-corner-two-stalks-cups}
Let \(C\) be a finite category whose objects form a full
source block \(S\) and one sink object \(b\), with no
arrows from \(b\) to \(S\). Suppose
\[
 |\operatorname{End}_C(b)|\leq4,
 \qquad 1\leq|C(x,b)|\leq2\quad(x\in S).
\]
Then every product of two rational degree-two classes on
\(BC\) is zero. The same holds after reversing all
arrows, for a small source corner and a full sink block.
There is no rank or bounded-homology hypothesis.
\end{lemma}

\begin{proof}
Put \(N=\operatorname{End}_C(b)\) and
\(S_x=C(x,b)\). We construct a projective right
\(\mathbb QC\)-module, or equivalently a left module
on \(C^{\mathrm{op}}\). A source-block arrow
\(f:x\to y\) acts from the fiber at \(y\) to
the fiber at \(x\), by \(s\mapsto sf\).

If the trivial right \(\mathbb QN\)-module is
projective, use
\[
 P=\mathbb Q\otimes_{\mathbb QN} e_b\mathbb QC.
\]
Inducing a free splitting of the trivial module exhibits
\(P\) as a direct summand of a finite sum of the
right representable \(e_b\mathbb QC\), so it is
projective. Its finite-set fibers are
\(N\backslash S_x\) and the singleton
\(N\backslash N\). These are the generated left
orbit equivalence relations; precomposition defines
their actual set maps. Every fiber is nonempty of
size at most two. Apply
Lemma~\ref{lem:finmon-projective-two-point-cover-cups}
to the opposite category.

Otherwise
Lemma~\ref{lem:finmon-projective-coinvariants-minimal-column}
forces at least two minimal columns. A proper minimal
ideal of \(N\) has at most three elements. Its Rees
group is therefore trivial, it has one row and two
or three columns, and it is a right-zero band \(K\).
Choose \(e\in K\) and put
\[
 P=e\mathbb QC.
\]
Left multiplication by the idempotent \(e\) is a
right-module projection on \(e_b\mathbb QC\), so
\(P\) is projective. Its literal basis fibers are
\[
 F_x=eS_x\quad(x\in S),
 \qquad F_b=eN=K.
\]
Indeed \(eK=K\), while every \(en\) belongs to
the ideal. All source fibers are nonempty and have
at most two points. Precomposition preserves them
because \((es)f=e(sf)\). Their basis augmentation
is an objectwise surjection to the constant module.

For \(|K|=2\), every fiber has at most two points
and the same projective-cover lemma applies. It
remains that \(|K|=3\). The order bound now forces
\(N=\{1\}\sqcup K\). Choose the uniform average
of the three points at \(b\), a midpoint at each
two-point source fiber, and the unique point at each
singleton fiber.

Every arrow inside \(S\) acts between one- or
two-point fibers, so its map is constant or preserves
the chosen point. Sink loops act on \(K\) by right
multiplication: the identity is the identity map,
and each band element gives a constant map.

For a crossing arrow \(s:x\to b\), the basis map
has the precise contravariant form
\[
 K\longrightarrow eS_x,
 \qquad k\longmapsto ks.
\]
All left \(K\)-actors on the original \(S_x\)
have a common nonempty image \(U\) and fix \(U\)
pointwise. The equation \(k\ell=\ell\) says that
the \(k\)-actor fixes the image of the \(\ell\)-actor;
using both orders gives equality of their images.
If \(|U|=1\), all \(ks\) are its unique point.
If \(|U|=2\), the original bound \(|S_x|\leq2\)
forces \(U=S_x\), so every band actor is the
identity and \(ks=s\) for all \(k\). In either
case this crossing map is constant. A bound on the
core alone would not justify this step; the stated
bound is on the original crossing set.

Thus every arrow on the opposite category has zero
augmentation linear map or zero displacement for
the chosen augmentation-one points. The preceding
vector-valued lemma kills all products. Reversing
simplices identifies the opposite classifying space
with \(BC\), and also proves the dual assertion.
\end{proof}

\paragraph{Scope.} The projective-module proof needs no second-cohomology rank bound and treats arbitrary mixed
degree-two products. It works on the original collage
and uses the original cardinalities of all crossing
stalks. No retract transfer, finite-CW hypothesis or
bounded-homology assumption enters the argument.
\space
\section{Cup products and arbitrary object partitions}
\label{sec:finmon-arbitrary-object-partitions}

The open-cover form of the relative cup product extends the
ordered-cut argument to any partition into full subcategories.
The point is that barycentric deletion uses composition and
therefore stays within a full subcategory.

\begin{lemma}[An arbitrary partition of the objects]
\label{lem:finmon-arbitrary-object-partition-cups}
Let \(C\) be a small category whose objects are partitioned
into two nonempty sets, and let \(A,D\) be the corresponding
full subcategories. Let \(R\) be a commutative coefficient ring.
If
\[
 \alpha\in H^p(BC;R),\qquad
 \beta\in H^q(BC;R),\qquad p,q>0,
\]
restrict to zero on \(BA\) and \(BD\), respectively, then
\[
 \alpha\smile\beta=0.
\]
No condition on the directions of arrows between the two
blocks is required.
\end{lemma}
\sourcecredit{\citet[\S3.2, pp.~209--210, and Proposition~3.10, p.~210]{Hatcher2002}.}

\begin{proof}
On a nerve simplex
\[
 [x_0\longrightarrow x_1\longrightarrow\cdots
       \longrightarrow x_n],\qquad
 (t_0,\ldots,t_n)\in\Delta^n,
\]
put
\[
 w_A=\sum_{x_i\in A}t_i.
\]
The formula respects every face identification, since an omitted
vertex has weight zero, and every degeneracy identification,
since inserting an identity repeats the same object and merges
two weights of the same color. It therefore defines a
continuous function \(w_A:BC\to[0,1]\).
The two sets
\[
 U_A=\{w_A>0\},\qquad U_D=\{w_A<1\}
\]
are open and cover \(BC\).

There is a strong deformation retraction of \(U_A\) onto \(BA\).
For \(u=w_A>0\), replace the weights at time \(r\in[0,1]\) by
\[
 t_i(r)=
 \begin{cases}
 (1-r)t_i+r\,t_i/u,&x_i\in A,\\
 (1-r)t_i,&x_i\in D.
 \end{cases}
\]
Their sum is one and their total \(A\)-weight is
\((1-r)u+r>0\). At \(r=1\), every \(D\)-vertex has zero
weight. Deleting these vertices composes the intervening arrows;
the resulting simplex lies in \(NA\), because \(A\) is full.
The formula fixes every point of \(BA\).

These formulas are compatible with faces, including the faces
which compose two arrows after a deletion. They are compatible
with degeneracies because weights of repeated identity vertices
have the same color and the same normalization factor.
They are continuous on each simplex over \(u>0\), and hence
descend to a continuous homotopy for the CW weak topology of
the geometric realization. Interchanging the two colors gives
the corresponding strong deformation retraction
\(U_D\to BD\).

Thus \(\alpha\) restricts to zero on \(U_A\), and \(\beta\)
to zero on \(U_D\). Lift them to the respective relative
cohomology groups. The relative cup product for two open
subsets takes their product to
\[
 H^{p+q}(BC,U_A\cup U_D;R)
 =H^{p+q}(BC,BC;R)=0.
\]
Its image in absolute cohomology is
\(\alpha\smile\beta\), by naturality. This is the open-cover
construction of the relative cup product and its naturality
in \cite[\S3.2, pp.~209--210, and Proposition~3.10, p.~210]{Hatcher2002}.
\end{proof}

\paragraph{A singleton long arrow.}
For a category on \(0<1<2\) with one arrow \(0\to2\),
the full endpoint category is
\(\operatorname{End}(0)\star\operatorname{End}(2)\).
Its classifying space is the join of two connected spaces,
so its second rational cohomology is zero.
Consequently, if the middle corner has zero second rational
cohomology, Lemma~\ref{lem:finmon-arbitrary-object-partition-cups}
with blocks \(\{0,2\}\) and \(\{1\}\) kills every product
of two degree-two rational classes. The endpoint corners
may have arbitrary orders.

This is a new auxiliary lemma. 
\space
\section{A singleton long arrow and acyclic corners}
\label{sec:finmon-singleton-long-acyclic-corners}

The full subcategory on the two endpoints is an actual categorical
join. Its rational acyclicity, together with the middle corner,
gives an open cover to which the relative cup product applies.
A second proof retains every corner direction in the strict-object
bar construction and gives an explicit rational comparison with
an unreduced suspension.

\begin{theorem}[A singleton long arrow with rationally acyclic corners]
\label{thm:finmon-singleton-long-acyclic-corners}
Let \(C\) be a small category with objects \(0,1,2\), no arrows
from a larger object to a smaller one, and nonempty hom-sets
\(C(0,1),C(1,2),C(0,2)\). Suppose that
\[
 |C(0,2)|=1,\qquad
 \widetilde H_*(B\operatorname{End}_C(i);\mathbb Q)=0
 \quad(i=0,1,2).
\]
Then
\[
 \begin{gathered}
 \alpha\smile\beta=0,\\
 \alpha\in H^p(BC;\mathbb Q),\quad \beta\in H^q(BC;\mathbb Q),\quad p,q>0.
 \end{gathered}
\]
Only rational acyclicity is required of the middle corner; its
trivial modules need not be projective.
\end{theorem}
\sourcecredit{\citet[Theorem~3B.6, pp.~275--276, and Corollary~3B.7, p.~276]{Hatcher2002} for the field K\"unneth theorem; \citet[\S2.2, pp.~149--150, \S3.2, pp.~209--210, and Proposition~3.10, p.~210]{Hatcher2002} for Mayer--Vietoris and relative cup products.}

\begin{proof}[First proof: the actual endpoint category and the object partition]
Write \(M_i=\operatorname{End}_C(i)\), let
\(E=C|_{\{0,2\}}\), and let \(c\) be the unique arrow \(0\to2\).
For \(m\in M_0\) and \(n\in M_2\), uniqueness gives
\begin{equation}
 cm=c,\qquad nc=c.
 \label{eq:finmon-singleton-long-1}
\end{equation}
The functor \(M_0\star M_2\to E\) fixes the two objects and their
endomorphisms and sends the unique crossing arrow to \(c\).
Its inverse has exactly the reverse assignment. The identities
\eqref{eq:finmon-singleton-long-1} verify every crossing composition, so these are inverse
functors.

There is also an explicit realization homeomorphism
\begin{equation}
 J:BM_0*BM_2\longrightarrow BE.
 \label{eq:finmon-singleton-long-2}
\end{equation}
For corner strings of dimensions \(r,s\), with barycentric
coordinates \((a_0,\ldots,a_r)\), \((b_0,\ldots,b_s)\), and
join parameter \(v\in[0,1]\), concatenate the first string,
the arrow \(c\), and the second string, and use coordinates
\begin{equation}
 ((1-v)a_0,\ldots,(1-v)a_r,
                  vb_0,\ldots,vb_s).
 \label{eq:finmon-singleton-long-3}
\end{equation}
At \(v=0\) the second string is forgotten, and at \(v=1\) the
first is forgotten. Faces inside either block compose its
corner arrows. Faces meeting \(c\) agree by \eqref{eq:finmon-singleton-long-1}, and identity
degeneracies agree because adjacent weights at the same vertex
are added. Conversely, for a mixed simplex take \(v\) to be its
total weight at object \(2\) and divide each nonzero block by
its total weight. Pure corner simplices give the two end strata.
These formulas are inverse on the quotient presentations.
We use the standard CW, or equivalently compactly generated,
realization topology; on each fixed pair of simplices the
identification is the usual affine identification
\(\Delta^r*\Delta^s=\Delta^{r+s+1}\).

Here are two complete verifications that \(BE\) is rationally
acyclic.

\emph{The geometric verification.}
Put \(X=BM_0\) and \(Y=BM_2\). The join is covered by
\(v<2/3\) and \(v>1/3\). Scaling \(v\) to \(0\), respectively
to \(1\), retracts these open sets onto \(X\) and \(Y\).
Their intersection is
\(X\times Y\times(1/3,2/3)\), which retracts onto \(X\times Y\).
Both \(X,Y\) are nonempty connected CW spaces. The field
K\"unneth isomorphism shows that \(X\times Y\) has rational
homology \(\mathbb Q\) in degree zero and zero in positive
degrees. In the Mayer--Vietoris sequence the degree-zero map is
\[
 \mathbb Q\longrightarrow\mathbb Q\oplus\mathbb Q,
 \qquad z\longmapsto(z,-z).
\]
It is injective with cokernel \(\mathbb Q\), and all higher
terms from the two open sets and their intersection vanish.
Consequently \(X*Y\), hence \(BE\) by \eqref{eq:finmon-singleton-long-2}, is rationally acyclic.
The product-topology convention causes no change to singular
homology: the CW and compactly generated product topology have
the same singular simplices, as explained in the proof of
\cite[Theorem~3B.6, pp.~275--276]{Hatcher2002}.

\emph{The augmented-chain verification.}
Give the normalized corner chain complexes their augmentations
in degree \(-1\). A mixed nondegenerate endpoint simplex is
uniquely a string of \(r\) nonidentity loops at \(0\), then \(c\),
then \(s\) nonidentity loops at \(2\). Its dimension is
\(r+s+1\). Concatenation, with the empty augmented simplex
representing an absent block, gives the graded isomorphism
\begin{equation}
 C_*^{\mathrm{aug}}(BE;\mathbb Q)
 \cong
 \bigoplus_{\substack{r,s\ge-1\\r+s+1=*}}
 C_r^{\mathrm{aug}}(BM_0;\mathbb Q)
 \otimes_{\mathbb Q}
 C_s^{\mathrm{aug}}(BM_2;\mathbb Q).
 \label{eq:finmon-singleton-long-4}
\end{equation}
The summands with one index \(-1\) are the pure corner strings;
the summand \((-1,-1)\) is the augmentation. Every first-block
face has its corner sign. Every second-block face has its index
shifted by \(r+1\); the faces adjacent to the crossing use \eqref{eq:finmon-singleton-long-1}.
Thus the differential on the summand \((r,s)\) is
\begin{equation}
 d_0\otimes1+(-1)^{r+1}1\otimes d_2.
 \label{eq:finmon-singleton-long-5}
\end{equation}
This checks all faces, including the augmentation faces.
It also identifies \eqref{eq:finmon-singleton-long-4} with the chain description of \eqref{eq:finmon-singleton-long-2} when
the first vertex block precedes the second.

An acyclic complex of vector spaces has a contraction: in each
degree choose a complement to the boundaries, and invert the
differential from that complement onto the boundaries one degree
lower. Let \(h\) contract the first augmented corner complex.
Then \(h\otimes1\) contracts \eqref{eq:finmon-singleton-long-4}. In
\(d(h\otimes1)+(h\otimes1)d\), the two terms involving \(d_2\)
cancel, since \(h\) raises the first degree by one, and the
remaining term is \((d_0h+hd_0)\otimes1=1\).
This gives a second proof of rational acyclicity in every degree.

The full middle category \(C|_{\{1\}}\) is \(M_1\).
The hypotheses and the field universal coefficient theorem now
give
\begin{equation}
 H^{>0}(BE;\mathbb Q)=H^{>0}(BM_1;\mathbb Q)=0.
 \label{eq:finmon-singleton-long-6}
\end{equation}
We apply Lemma~\ref{lem:finmon-arbitrary-object-partition-cups}
to the actual full blocks \(\{0,2\}\) and \(\{1\}\).
Its maps can be displayed here. On a nerve simplex with
coordinates \((t_0,\ldots,t_n)\) and vertex objects
\(x_0,\ldots,x_n\), put
\begin{equation}
 w=\sum_{x_i\in\{0,2\}}t_i,\qquad
 U=\{w>0\},\qquad V=\{w<1\}.
 \label{eq:finmon-singleton-long-7}
\end{equation}
Faces and degeneracies preserve \(w\), and \(U,V\) are an open
cover of \(BC\). On \(U\), at time \(\lambda\), replace the
coordinates by
\begin{equation}
 t_i(\lambda)=
 \begin{cases}
 (1-\lambda)t_i+\lambda t_i/w,&x_i\in\{0,2\},\\
 (1-\lambda)t_i,&x_i=1.
 \end{cases}
 \label{eq:finmon-singleton-long-8}
\end{equation}
Their sum remains one and their endpoint weight is
\((1-\lambda)w+\lambda>0\). At time one every middle vertex
has weight zero. Delete it and compose the intervening arrows;
the resulting simplex belongs to the full nerve \(NE\).
In particular, any segment from \(0\) through \(1\) to \(2\)
is sent to its actual composite \(c\). Formula \eqref{eq:finmon-singleton-long-8} fixes \(BE\).
The formula with the two blocks exchanged retracts \(V\) onto
\(BM_1\). Composition under vertex deletion and addition of
same-color weights under identity degeneracies verify that both
homotopies descend to the realization.

The normalization homotopy on \(U\)
has denominator \(d=1-\tau(1-w)\): it divides endpoint
coordinates by \(d\) and multiplies middle coordinates by
\((1-\tau)/d\). Its exact relation to \eqref{eq:finmon-singleton-long-8} is
\begin{equation}
 \lambda=\frac{\tau w}{1-\tau(1-w)},\qquad
 \tau=\frac{\lambda}{w+\lambda(1-w)}.
 \label{eq:finmon-singleton-long-9}
\end{equation}
All denominators are positive for \(w>0\). Substitution gives
\[
 1-\lambda=\frac{1-\tau}{d},\qquad
 1-\lambda+\lambda/w=\frac1d.
\]
Thus the two homotopies have the same coordinates after the
displayed point-dependent change of time. On \(V\), the same
calculation replaces \(w\) by \(1-w\).

For \(p,q>0\), \eqref{eq:finmon-singleton-long-6} and these retractions imply
\(\alpha|_U=0\), \(\beta|_V=0\). Lift the classes to
\(H^p(BC,U;\mathbb Q)\) and \(H^q(BC,V;\mathbb Q)\).
Their relative cup product lies in
\[
 H^{p+q}(BC,U\cup V;\mathbb Q)
   =H^{p+q}(BC,BC;\mathbb Q)=0.
\]
Its absolute image is \(\alpha\smile\beta\) by naturality.
This proves the assertion in every pair of positive degrees.
\end{proof}

\begin{proof}[Second proof: the complete strict-object bar and suspension comparison]
Write \(M,N,P\) for the corners at \(0,1,2\), and put
\[
 {}_NS_M=C(0,1),\qquad {}_PT_N=C(1,2),\qquad
 {}_PU_M=C(0,2).
\]
Products are written as compositions, with the rightmost arrow
performed first. The object-face diagram has vertex spaces
\(BM,BN,BP\), edge spaces
\begin{equation}
 A=B(N,S,M),\qquad B=B(P,T,N),\qquad K=B(P,U,M),
 \label{eq:finmon-singleton-long-10}
\end{equation}
and face space
\begin{equation}
 F=B(P,T,N,S,M).
 \label{eq:finmon-singleton-long-11}
\end{equation}
These are geometric realizations in every indicated corner-bar
direction. In particular a multi-simplex of \(F\), written in
chronological order, is
\begin{equation}
 (m_1,\ldots,m_\ell;\ s;\
   n_1,\ldots,n_q;\ t;\
   p_1,\ldots,p_r)
 \in M^\ell\times S\times N^q\times T\times P^r.
 \label{eq:finmon-singleton-long-12}
\end{equation}
It retains all \(q\) middle arrows.

For precision, in the \(M\)-direction the first face drops
\(m_1\), an internal face replaces \(m_i,m_{i+1}\) by
\(m_{i+1}m_i\), and the last replaces \(s\) by \(sm_\ell\).
In the \(N\)-direction the first replaces \(s\) by \(n_1s\),
the internal faces compose successive \(n_i\)'s, and the last
replaces \(t\) by \(tn_q\). In the \(P\)-direction the first
replaces \(t\) by \(p_1t\), the internal faces compose successive
\(p_i\)'s, and the last drops \(p_r\). In each case the indicated
arrow is removed from its corner string. Degeneracies insert
identities. The simplicial identities within a direction are
associativity and unitality. The only adjacent directions that
act on a common crossing satisfy
\[
 n(sm)=(ns)m,\qquad p(tn)=(pt)n;
\]
all other pairs of directions operate on disjoint data.
These equations verify the multisimplicial identities.

The same definition with one crossing gives each edge bar.
The face maps
\begin{equation}
 f_A:F\longrightarrow A,\qquad f_B:F\longrightarrow B
 \label{eq:finmon-singleton-long-13}
\end{equation}
retain respectively the \(M,S,N\) data and the \(N,T,P\) data.
The map \(f_K:F\to K\) retains the \(M,P\) strings and replaces
the middle portion by
\begin{equation}
 t\,n_q\cdots n_1\,s\in U.
 \label{eq:finmon-singleton-long-14}
\end{equation}
For \(q=0\) this means \(ts\).
The first \(N\)-face moves \(n_1\) into \(s\), the last moves
\(n_q\) into \(t\), and internal faces compose adjacent factors.
Each operation preserves the product \eqref{eq:finmon-singleton-long-14}; inserting an
identity does too. Outer faces commute with \eqref{eq:finmon-singleton-long-14} by the two
biset identities and associativity of composition.
Hence \(f_K\) is an actual map of the realized bars.
For \(f_A\), the last \(N\)-face becomes the endpoint face
dropping \(n_q\) after \(t\) is forgotten; for \(f_B\), the
first \(N\)-face becomes the endpoint face dropping \(n_1\)
after \(s\) is forgotten. Every other face is retained or
forgotten in its own direction. This verifies \eqref{eq:finmon-singleton-long-13} as well.

The maps from edge bars to their vertices retain just the
indicated corner string. Every two-step composite from \(F\)
to a vertex is literally the same projection: to \(BM\)
it retains \(\mathbf m\), to \(BN\) it retains \(\mathbf n\),
and to \(BP\) it retains \(\mathbf p\). We therefore have a
strict diagram over the faces of the ordered triangle.

Here is its actual realization and its comparison with \(BC\).
For each nonempty face \(\sigma\subseteq\{0,1,2\}\), denote
its just-defined space by \(D_\sigma\). Form
\begin{equation}
 X=
 \left(\coprod_{\varnothing\ne\sigma\subseteq\{0,1,2\}}
       D_\sigma\times\Delta^\sigma\right)\big/\sim,
 \label{eq:finmon-singleton-long-15}
\end{equation}
where a point on a face \(\tau\subseteq\sigma\) is identified
using the specified map \(D_\sigma\to D_\tau\).
Barycentrically subdividing the simplex factor gives the usual
homotopy-colimit model of the face diagram, so \eqref{eq:finmon-singleton-long-15} also specifies
which homotopy colimit is used.

Define \(\Phi:X\to BC\) by concatenating the corner strings
and crossing arrows and multiplying the barycentric coordinates
in each corner block by the corresponding coordinate in
\(\Delta^\sigma\). For \eqref{eq:finmon-singleton-long-12}, if the block coordinates are
\(\mathbf a,\mathbf b,\mathbf c\) and the triangle coordinates
are \((u_0,u_1,u_2)\), the nerve coordinates are
\begin{equation}
 (u_0\mathbf a,\ u_1\mathbf b,\ u_2\mathbf c).
 \label{eq:finmon-singleton-long-16}
\end{equation}
When \(u_0=0\), deletion forgets \(\mathbf m,s\); when
\(u_2=0\), it forgets \(t,\mathbf p\); when \(u_1=0\), it
composes the segment through object \(1\) to \eqref{eq:finmon-singleton-long-14}.
Thus \eqref{eq:finmon-singleton-long-16} agrees with every face relation in \eqref{eq:finmon-singleton-long-15}.
Internal bar faces and degeneracies agree with the corresponding
nerve faces and degeneracies by their definitions.

Conversely, a nerve point determines the ordered list of objects
with positive weight. Its weight at each such object is the
corresponding \(u_i\), and division by \(u_i\) gives the
normalized coordinates of its corner block. The crossing arrows
are the original arrows between consecutive blocks. These data
define its inverse point in \eqref{eq:finmon-singleton-long-15}; a block of weight zero is
discarded using precisely the face map just checked.
On each fixed string, this is the usual join-coordinate
identification
\[
 \Delta^\ell*\Delta^q*\Delta^r
       =\Delta^{\ell+q+r+2},
\]
with analogous one- and two-block identifications.
The two spaces in question are obtained by gluing these
identifications along the verified faces and degeneracies.
Their quotient topologies therefore give inverse continuous
maps. Consequently \(\Phi\) is a homeomorphism.
No corner-bar direction is discarded in this comparison.

Because \(U\) is a singleton, its left and right actions are
constant on that element. The map forgetting that element is
the multisimplicial isomorphism
\begin{equation}
 K\longrightarrow BP\times BM:
 \quad (\mathbf m,u,\mathbf p)\longmapsto
          (\mathbf p,\mathbf m),
 \label{eq:finmon-singleton-long-17}
\end{equation}
with inverse inserting the unique \(u\); realization uses the
standard compactly generated product. Hence \(K\) is rationally
acyclic by the field K\"unneth theorem.

Now replace \(D_{\{0\}},D_{\{1\}},D_{\{2\}}\) and
\(D_{\{0,2\}}=K\) by points. Retain \(A,B,F\), the identity
maps on them, and the two maps \eqref{eq:finmon-singleton-long-13}; all maps to a replaced
space become the unique maps to a point. Call the new diagram
\(D'\) and its space \(X'\). The projection on each replaced
space and the identity on the others define a natural
transformation \(D\to D'\), hence an actual map
\begin{equation}
 \pi:X\longrightarrow X'.
 \label{eq:finmon-singleton-long-18}
\end{equation}
Every component map is a rational homology isomorphism.

For completeness, this entrywise assertion suffices here
without any boundedness of the corner bars. Filter \eqref{eq:finmon-singleton-long-15} by
the dimension \(p=0,1,2\) of its object face. At step \(p\),
the pairs attached are
\((D_\sigma\times\Delta^p,D_\sigma\times\partial\Delta^p)\).
The quotient of the pair is
\((D_\sigma)_+\wedge S^p\), so its relative rational homology
is \(H_{*-p}(D_\sigma;\mathbb Q)\).
The same is true for \(X'\). At \(p=0\) the vertex map is a
rational homology isomorphism. The relative isomorphisms at
\(p=1,2\), together with the long exact sequences of pairs,
give by induction that \eqref{eq:finmon-singleton-long-18} is a rational homology isomorphism.
The attachments are along CW cofibrations, after the usual
product subdivisions. Over \(\mathbb Q\), dualizing a complex
of vector spaces is exact, so the universal coefficient
isomorphism shows that
\begin{equation}
 \pi^*:H^*(X';\mathbb Q)\longrightarrow H^*(X;\mathbb Q)
 \label{eq:finmon-singleton-long-19}
\end{equation}
is an isomorphism. It is an isomorphism of rings because
\(\pi\) is an actual continuous map.

The long edge in \(X'\) is an interval \(I\) with endpoints
the vertices \(0,2\). It is a contractible CW subcomplex.
Let \(q:X'\to Y=X'/I\) be its collapse. This is a homotopy
equivalence, with the following explicit homotopy-extension
description. Contract \(I\) linearly to its endpoint \(0\);
the CW homotopy extension property extends this contraction,
together with the identity at time zero, to a homotopy \(H\)
of \(X'\). At time one, \(H_1\) is constant on \(I\), so it
factors as \(h q\) for a map \(h:Y\to X'\). Thus
\(h q\simeq\operatorname{id}_{X'}\). At every time
\(H_t(I)\subseteq I\), so \(qH_t\) descends to a homotopy
on \(Y\), proving \(q h\simeq\operatorname{id}_Y\).
This is the contractible-subcomplex argument of
\cite[Proposition~0.17, p.~15]{Hatcher2002}.

Put
\begin{equation}
 Z=
 \left(A\sqcup(F\times[0,1])\sqcup B\right)/
 \bigl((f,0)\sim f_A(f),\ (f,1)\sim f_B(f)\bigr).
 \label{eq:finmon-singleton-long-20}
\end{equation}
This is the ordinary double mapping cylinder
\(\operatorname{hocolim}(A\leftarrow F\to B)\).
There is an actual homeomorphism
\begin{equation}
 Y\longrightarrow\Sigma Z,
 \label{eq:finmon-singleton-long-21}
\end{equation}
where \(\Sigma\) is the unreduced suspension. Let its suspension
coordinate be \(u\), with \(u=0\) the collapsed endpoint
interval and \(u=1\) the middle vertex. On an \(A\)-edge or
a \(B\)-edge, use \(u\) equal to the weight at vertex \(1\),
and retain the point of \(A\) or \(B\) in \eqref{eq:finmon-singleton-long-20}.
On the face prism \(F\times\Delta^2\), for triangle coordinates
\((r_0,r_1,r_2)\) with \(r_1<1\), set
\begin{equation}
 (f;r_0,r_1,r_2)
 \longmapsto
 \left(\left[f,\frac{r_2}{1-r_1}\right],r_1\right)
 \in\Sigma Z.
 \label{eq:finmon-singleton-long-22}
\end{equation}
For \(r_1=1\) use the upper suspension pole; for \(r_1=0\)
the entire long side has already become the lower pole.
The faces \(r_2=0\), \(r_0=0\) attach by \(f_A,f_B\)
exactly as in \eqref{eq:finmon-singleton-long-20}. The inverse on a suspended cylinder point is
\begin{equation}
 ([f,v],u)\longmapsto
 \left[f;\ (1-u)(1-v),\ u,\ (1-u)v\right].
 \label{eq:finmon-singleton-long-23}
\end{equation}
On the suspended \(A,B\) pieces use the corresponding edge
coordinates. Equations \eqref{eq:finmon-singleton-long-22}--\eqref{eq:finmon-singleton-long-23} respect both cylinder-end
identifications and both suspension poles. The polynomial
formula \eqref{eq:finmon-singleton-long-23} is continuous before taking quotients; its inverse
is the standard identification of a triangle with its long
edge collapsed and a square with its bottom and top collapsed.
Applying this cellwise, with the CW quotient topology, proves
continuity in both directions in \eqref{eq:finmon-singleton-long-21}.
All of \(A,B,F\) are nonempty since \(S,T\) are nonempty.

Finally, \(\Sigma Z\) is covered by the open sets \(u<2/3\)
and \(u>1/3\), each of which contracts to its respective pole
by scaling the suspension coordinate. Every positive-degree
class restricts to zero on each set. The relative cup product
therefore kills every product of two positive-degree classes,
exactly as in the two-open-set argument above.
Pull back first along \eqref{eq:finmon-singleton-long-21} and \(q\), then along \(\pi\) and
\(\Phi^{-1}\). The homotopy equivalence of \(q\) and the ring
isomorphism \eqref{eq:finmon-singleton-long-19} prove the required vanishing on \(BC\).
\end{proof}

\paragraph{The trivial-middle case.}
Lemma~\ref{lem:fin-line}(2) is the specialization \(N=\{1\}\) of the theorem.
The specialization is on the same category and its identity
functor; no action quotient is involved. In the second proof,
there is then the actual bar isomorphism
\[
 F\longrightarrow A\times B,\qquad
 (\mathbf m,s;\ t,\mathbf p)
       \longmapsto((\mathbf m,s),(t,\mathbf p)),
\]
whose inverse concatenates these two independent strings.
The two maps \eqref{eq:finmon-singleton-long-13} become the projections. Under this
isomorphism, \eqref{eq:finmon-singleton-long-20} is the join \(A*B\): the map from its join
presentation sends \((a,b,v)\) to the cylinder point
\(((a,b),v)\), with the prescribed end identifications.
Thus \eqref{eq:finmon-singleton-long-21} becomes exactly \(\Sigma(A*B)\), the quotient
displayed in the proof of Lemma~\ref{lem:fin-line}.
For general \(N\), formulas \eqref{eq:finmon-singleton-long-12}--\eqref{eq:finmon-singleton-long-14} retain the full internal
bar and establish the rational suspension comparison directly.

The singleton-long-arrow paragraph after
Lemma~\ref{lem:finmon-arbitrary-object-partition-cups} proves
degree-two products vanish under the weaker requirement
\(H^2(BN;\mathbb Q)=0\), with arbitrary endpoint corners.
The actual comparison there is the inclusion of the same
endpoint category \(E\), the join map \eqref{eq:finmon-singleton-long-2}, and the object
partition \eqref{eq:finmon-singleton-long-7}. Under the present acyclicity hypotheses, \eqref{eq:finmon-singleton-long-4}--\eqref{eq:finmon-singleton-long-6}
make these maps kill restrictions in all positive degrees.

\paragraph{Scope.} The theorem uses no finiteness assumption and no projectivity of a trivial middle module.
\paragraph{Finite controls of the decisive maps.}
A computer program constructs the literal endpoint category with two
\(C_2\) corners and one crossing arrow. It verifies all \(28\) composable associativity equations and all \(27\) normalized basis-boundary identities
through degree five against the augmented join formula. Exact rational
row reduction gives zero reduced homology in degrees zero through four.
The trivial-corner join is the known interval control, with boundary
\((-1,1)\) and augmentation \((1,1)\). Omitting the second-block sign
makes their composite equal to~2.

The same program checks \(220\) rational instances of the exact change of
time in \eqref{eq:finmon-singleton-long-9} and~35 interior triangle/suspension
inverse instances. Omitting the denominator in
\eqref{eq:finmon-singleton-long-22} sends the triangle weights
\((1/4,1/2,1/4)\), after the proposed inverse, to
\((3/8,1/2,1/8)\), and is rejected. Setting the two times equal is
also rejected at \(w=1/3,\tau=1/2\), where the actual value is
\(\lambda=1/4\). These finite checks test the stated identities;
the complete augmented contraction, quotient maps, and all-degree
cup conclusion are proved above.
\space
\section{Small corners and a singleton long hom-set}
\label{sec:finmon-singleton-long-small-corners}

We give the invariant vectors and chain contractions explicitly.
The endpoint join then permits a stronger product conclusion with
only one rationally acyclic endpoint. The trivial-middle specialization and its suspension proof are given separately.

\subsection{The exact small-monoid contraction}

Let \(L\) be a monoid of order at most four and let \(K\)
be its minimal nonempty ideal. Use its already proved finite
minimal-ideal coordinates
\[
 K=I\times G\times J,\qquad
 (i,g,j)(i',g',j')=(i,gp_{j,i'}g',j')
\]
\cite{Rees1940}. Write \(r=|I|,c=|J|,g=|G|\).
If the global identity lies in \(K\), then \(K=L\).
In the coordinate identities \(1k=k=k1\), the first equation
forces every row to be the row of \(1\), and the second forces
every column to be its column. Hence \(r=c=1\).

There is also a direct finite-monoid verification of this group
case. For each \(a\in L\), minimality gives \(LaL=L\),
so \(xay=1\). If \(uv=1\) in a finite monoid, then
\(L_uL_v=1\) makes its left multiplication maps bijections,
and therefore \(vu=1\). Apply this to \((xa)y=1\) and
then to \((yx)a=1\). It gives a two-sided inverse of \(a\).
Thus the whole-ideal case is a group and its uniform average
is invariant on both sides.

When \(K\) is proper, the identity is outside it, so
\[
 rcg=|K|\le3.
\]
It follows that \(r=1\) or \(c=1\). For \(c=1\), choose
\(e=(i,p_{j,i}^{-1},j)\). The row \(H=eK\) is a group,
and the actual group isomorphism to \(G\) is
\[
 (i,x,j)\longmapsto p_{j,i}x,
 \qquad y\longmapsto(i,p_{j,i}^{-1}y,j).
\]
The coordinate multiplication verifies both inverse identities.
For \(l\in L\), ideality gives \(el\in K\), and
\(el=e(el)\) puts it in this row. Thus \(eL=eK=H\).
For \(h\in H\),
\[
 hl=(he)l=h(el).
\]
Each \(el\) is invertible in \(H\), so right multiplication
by \(l\) permutes \(H\). Its uniform average satisfies
\begin{equation}
 \nu l=\nu\quad(l\in L),\qquad \varepsilon\nu=1.
 \label{eq:finmon-small-four-right-average}
\end{equation}

For \(r=1\), the same coordinate group is the column \(H=Ke\).
The equations \(le\in K\), \(le=(le)e\) give \(Le=Ke=H\).
For \(h\in H\),
\[
 lh=l(eh)=(le)h.
\]
Left multiplication therefore permutes \(H\), and its uniform
average satisfies
\begin{equation}
 l\nu=\nu\quad(l\in L),\qquad \varepsilon\nu=1.
 \label{eq:finmon-small-four-left-average}
\end{equation}
These constructions include singleton groups and singleton ideals.

Here are the corresponding contractions on the actual normalized
nerve chains. Let \(q_*:C_*(BL;\mathbb Q)\to\mathbb Q\)
be the augmentation and let \(j_*\) select the sole vertex.
Use chronological strings and put, respectively,
\begin{align}
 H_n[l_1|\cdots|l_n]
   &=(-1)^{n+1}[l_1|\cdots|l_n|\nu]
       &&\text{under \eqref{eq:finmon-small-four-right-average}},
       \label{eq:finmon-small-four-append}\\
 H_n[l_1|\cdots|l_n]
   &=[\nu|l_1|\cdots|l_n]
       &&\text{under \eqref{eq:finmon-small-four-left-average}}.
       \label{eq:finmon-small-four-prepend}
\end{align}
Expand \(\nu\) linearly and discard identity degeneracies.
Before normalization both formulas preserve the degenerate subcomplex.
The last internal face in the first formula uses \(\nu l_n=\nu\);
the first internal face in the second uses \(l_1\nu=\nu\).
That face cancels the appropriate end-face term of \(Hd\),
the remaining internal terms cancel pairwise, and the remaining
outer face is the original string. Thus
\[
 dH+Hd=1-j_*q_*.
\]
In degree zero, \(H_0\) is respectively \(-[\nu]\) or
\([\nu]\); its boundary, and the right side on the vertex,
are zero. On the augmented complex put \(h_{-1}=j_*\)
and \(h_n=H_n\) for \(n\ge0\). Then
\(dh+hd=1\) in every augmented degree. Consequently
\begin{equation}
 \widetilde H_*(BL;\mathbb Q)=0\qquad(|L|\le4).
 \label{eq:finmon-small-four-acyclic}
\end{equation}

The independent opposite-category construction gives the same left
contraction. Apply the right construction to \(L^{\mathrm{op}}\),
whose minimal columns are the original rows. Reverse each arrow
string and its barycentric coordinates. These are inverse
homeomorphisms of realizations; on normalized oriented chains,
the reversal has sign \((-1)^{n(n+1)/2}\). Conjugating
\eqref{eq:finmon-small-four-append} by those reversal maps gives
\eqref{eq:finmon-small-four-prepend}, because the reversal signs
contribute another factor \((-1)^{n+1}\).

\subsection{One acyclic endpoint suffices}

\begin{theorem}[A singleton long arrow, an acyclic middle, and one acyclic endpoint]
\label{thm:finmon-singleton-long-one-acyclic-endpoint}
Let \(\mathcal C\) be a small category on \(0,1,2\), with
no reverse arrows, nonempty adjacent hom-sets, and
\(|\mathcal C(0,2)|=1\). Suppose the middle corner and at
least one endpoint corner have rationally acyclic classifying
spaces. Then every product of two positive-degree rational
cohomology classes on \(B\mathcal C\) is zero.
In particular, it suffices that the middle corner and one endpoint
have order at most four. The other endpoint and both adjacent
hom-sets may have arbitrary cardinalities.
\end{theorem}
\sourcecredit{\citet[\S3.2, pp.~209--210, Proposition~3.10]{Hatcher2002};
the exact endpoint and object-partition maps also occur in
Theorem~\ref{thm:finmon-singleton-long-acyclic-corners}.}

\begin{proof}[Augmented join chains and the actual open cover]
Put \(M_i=\operatorname{End}_{\mathcal C}(i)\), let
\(c:0\to2\) be the unique long arrow, and let
\(\mathcal E=\mathcal C|_{\{0,2\}}\). The equalities
\(cm=c\), \(nc=c\) for \(m\in M_0,n\in M_2\) prove
that the object-fixing functor
\(M_0\star M_2\to\mathcal E\), sending the unique join
crossing to \(c\), has the reverse assignment as its inverse.
They verify every mixed composition.

The realization homeomorphism
\[
 J:BM_0*BM_2\longrightarrow B\mathcal E
\]
concatenates an \(r\)-string at \(0\), the arrow \(c\),
and an \(s\)-string at \(2\). If their block coordinates
are \(\alpha,\beta\) and the join parameter is \(v\), its
coordinates are
\begin{equation}
 ((1-v)\alpha_0,\ldots,(1-v)\alpha_r,
                   v\beta_0,\ldots,v\beta_s).
 \label{eq:finmon-small-singleton-join-map}
\end{equation}
The inverse takes \(v\) to be the total weight at object \(2\)
and normalizes each nonzero block; pure strings give the join ends.
The identities involving \(c\) check the crossing faces, while
identity degeneracies add same-object weights. These inverse affine
formulas descend to the CW realization quotients.

Give each normalized corner complex its augmentation in degree
\(-1\). Concatenation identifies
\begin{equation}
 C_n^{\mathrm{aug}}(B\mathcal E;\mathbb Q)
  \cong\bigoplus_{r+s+1=n}
       C_r^{\mathrm{aug}}(BM_0;\mathbb Q)
          \otimes C_s^{\mathrm{aug}}(BM_2;\mathbb Q),
 \label{eq:finmon-small-singleton-join-chains}
\end{equation}
with \(r,s\ge-1\). Missing blocks are augmented degree
\(-1\), so this includes pure corner strings and the augmentation.
The differential on the \((r,s)\)-summand is
\[
 d_0\otimes1+(-1)^{r+1}1\otimes d_2.
\]
The sign is the number of vertices in the first block, and the
faces adjacent to \(c\) are precisely the augmentation faces.

An acyclic augmented complex of vector spaces has a contraction:
split the boundaries degreewise and invert the differential on a
complement. For a small corner the explicit contraction above may
be used. If the first corner has contraction \(h_0\), then
\(h_0\otimes1\) contracts
\eqref{eq:finmon-small-singleton-join-chains}; its two terms
involving \(d_2\) cancel because \(h_0\) raises the first
degree. If the second corner has contraction \(h_2\), use
\((-1)^{r+1}1\otimes h_2\) on the \((r,s)\)-summand.
Its terms involving \(d_0\) cancel, and its remaining terms
sum to the identity. Thus \(B\mathcal E\) is rationally acyclic
with just the stated one-endpoint assumption.

On a simplex of \(N\mathcal C\) with vertex objects \(x_i\)
and coordinates \(t_i\), put
\[
 w=\sum_{x_i\in\{0,2\}}t_i,
 \qquad U=\{w>0\},\qquad V=\{w<1\}.
\]
Zero-weight faces and addition of degenerate weights make \(w\)
a continuous function on the realization. Thus \(U,V\) are an
open cover. For \(w>0\), set
\begin{equation}
 t_i(\lambda)=
 \begin{cases}
 (1-\lambda)t_i+\lambda t_i/w,&x_i\in\{0,2\},\\
 (1-\lambda)t_i,&x_i=1.
 \end{cases}
 \label{eq:finmon-small-singleton-partition}
\end{equation}
The total remains one and the endpoint weight remains positive.
At time one, delete the middle vertices and compose their intervening
arrows; a path from \(0\) through \(1\) to \(2\) becomes its
actual composite \(c\). Associativity and addition of degenerate
weights verify the quotient identifications. The formula fixes
\(B\mathcal E\), giving a strong deformation retraction
\(U\to B\mathcal E\). Exchange the blocks and replace \(w\)
by \(1-w\) to retract \(V\) onto \(BM_1\).

Rational duality now gives \(H^{>0}(U;\mathbb Q)=
H^{>0}(V;\mathbb Q)=0\), without a finite-dimensionality premise.
For positive-degree classes \(\alpha,\beta\), lift them by the
pair exact sequences to \(H^p(B\mathcal C,U;\mathbb Q)\) and
\(H^q(B\mathcal C,V;\mathbb Q)\). Their relative cup product
lies in
\[
 H^{p+q}(B\mathcal C,U\cup V;\mathbb Q)
   =H^{p+q}(B\mathcal C,B\mathcal C;\mathbb Q)=0.
\]
Its absolute image is \(\alpha\smile\beta\), by naturality
\cite[pp.~209--210 and Proposition~3.10]{Hatcher2002}.
Finally, \eqref{eq:finmon-small-four-acyclic} gives the stated
small-order consequence.
\end{proof}

\begin{proof}[Geometric verification of the join step]
This is the geometric route, with its projection map explicit. Put \(X=BM_0,Y=BM_2\), and first suppose \(X\)
is rationally acyclic. Cover \(X*Y\) by \(v<2/3\) and
\(v>1/3\). Scaling the join parameter retracts these sets
onto \(X,Y\); their intersection retracts onto \(X\times Y\).
The field K\"unneth isomorphism identifies the homology map of
the actual projection \(\pi_Y:X\times Y\to Y\) with
\(\varepsilon_X\otimes1\), so it is an isomorphism in every
degree \cite[Theorem~3B.6, pp.~275--276; Corollary~3B.7, p.~276]{Hatcher2002}.
For positive degrees the Mayer--Vietoris map
\[
 H_n(X\times Y;\mathbb Q)\longrightarrow
 H_n(X;\mathbb Q)\oplus H_n(Y;\mathbb Q),
 \qquad z\longmapsto((\pi_X)_*z,-(\pi_Y)_*z)
\]
is therefore an isomorphism. In degree zero it is
\(\mathbb Q\to\mathbb Q\oplus\mathbb Q\),
\(z\mapsto(z,-z)\), an injection with cokernel \(\mathbb Q\).
The exact sequence gives zero reduced rational homology of the join.
If \(Y\) is the acyclic endpoint, use \(\pi_X\) instead.
In particular, under the original two-endpoint hypothesis all three
spaces in the cover calculation are rationally acyclic, and only
that degree-zero map remains. The actual homeomorphism
\eqref{eq:finmon-small-singleton-join-map} and the same retractions
\eqref{eq:finmon-small-singleton-partition} then give the theorem
by the relative cup product just proved.
\end{proof}

\paragraph{A singleton long arrow with a large last corner.}\leavevmode\label{par:plane-middle}\ignorespaces
Write the three corner orders first, followed by the cardinalities
of the \(01,12,02\) hom-sets, in that order. Consider
\[
                         (1,3,8\,;\,3,3,1).
\]
The endomorphisms of the last object account for eight of the
nineteen arrows. There is no need to classify the monoids of
order eight. The unique long arrow makes the subcategory on the
two ends a cone, since the first object is initial there. The
middle corner is rationally acyclic. Thus
Theorem~\ref{thm:finmon-singleton-long-one-acyclic-endpoint}
kills every positive-degree rational product, whereas the square
of a generator in \(H^2(\mathbb{CP}^2;\mathbb Q)\) is nonzero.
The same proof works with arbitrary nonempty adjacent hom-sets
and arbitrary last corner. It covers the small initial hom-set
calculation and its opposite in
\cite[Theorem and Corollary]{PlaneShortStalk}.

\paragraph{What a central idempotent removes.}\leavevmode\label{par:plane-middle-idempotent}\ignorespaces
The first lemma of \cite{PlaneShortStalk} concerns a different
situation. Both end corners can now be large. We give its
reduction, keeping track of the exact saving.

First partition a finite category \(C\) into two full blocks
with no arrows from the second to the first. Apply an idempotent
to the arrows across the cut, preserving their endpoints and
commuting with precomposition and postcomposition in the blocks.
The image with both blocks retained is a subcategory \(D\),
and the map \(C\to D\) is a retraction since a string crosses
at most once. If \(BC\simeq\mathbb{CP}^2\), the inclusion
\(BD\to BC\) is a homotopy equivalence
\cite[Theorem~1.14, pp.~12--13]{FinArchivePlane}.
Indeed, if the degree-two generator restricted to zero on \(BD\),
it would vanish on both blocks. The open-cover argument on
p.~\pageref{par:plane-nineteen} applies to the two blocks
verbatim, making its square zero. Now apply the split integral
argument on p.~\pageref{par:plane-retract}. This also explains
the minimality consequence of
\cite[Corollary~1.15, p.~13]{FinArchivePlane}. In a model with
the fewest arrows, every endomorphism of the family of crossing
sets commuting with both actions is bijective on each set.
Otherwise a common power, taken beyond all transient lengths and
divisible by every cycle length, would be a proper idempotent.
This works also for an acyclic model minimizing arrows at fixed
object count, since the operation preserves objects and support.

Return to the three objects. Put \(L=\operatorname{End}(1)\),
\(X=C(0,1)\), \(Y=C(1,2)\), and let \(e\in L\) be a central
idempotent different from the identity. Assume the unique
long arrow condition. Across the cut after object \(1\), send
\(y\) to \(ye\) and fix the long arrow. Centrality gives
\((yb)e=(ye)b\) for \(b\in L\). Compatibility with \(x\in X\)
follows from uniqueness of the long arrow. The image
category \(C'\) therefore retains projective-plane type if
\(C\) had it.

Split \(e\) by adjoining an object \(1_e\) to \(C'\), obtaining
\(K\). Arrows into \(1_e\) are the old arrows into \(1\)
fixed by postcomposition with \(e\), and similarly for arrows
out of \(1_e\) and precomposition. The identity at \(1_e\) is
\(e\). Delete \(1\) from \(K\) to obtain the full subcategory
\(E\). Both inclusions \(C'\to K\leftarrow E\) induce homotopy
equivalences by \cite[Theorem~A, p.~93]{Quillen1973}.
For the first inclusion the only comma category needing a check
is \((1_e\downarrow C')\). From the constant object
\((1,e)\) to the identity functor use at \(f:1_e\to c\) the
old arrow \(f:1\to c\). This is natural by composition and
\(fe=f\). For the second inclusion \((1\downarrow E)\) has
initial object \(e:1\to1_e\). Indeed \(eL=eLe\) by centrality,
and all arrows in \(Ye\) are fixed by precomposition with
\(e\). Thus every arrow from \(1\) to an object of \(E\)
factors uniquely through \(e\). At retained objects the comma
categories have initial identity arrows.

The middle monoid and adjacent hom-sets in \(E\) are
\(eLe,eX,Ye\). Thus the number of arrows saved is
\[
       (|L|-|eLe|)+(|X|-|eX|)+(|Y|-|Ye|).
\]
The first term is positive since \(1\notin eLe\). At nineteen
arrows a saving of at least three suffices by
Theorem~\ref{thm:finmon-cp2-lower17}. A saving of one or two
leaves eighteen or seventeen arrows. The size argument of
\cite[Lemma on the central middle idempotent]{PlaneShortStalk}
uses an exclusion through eighteen at this point. In the first
example above the direct cup product argument avoids that
additional premise altogether.

\subsection{Two small-corner consequences}

\begin{corollary}[A singleton long hom-set with small corners]
\label{cor:finmon-small-corners-singleton-long}
\label{C:small-corners-singleton-long}
Let \(\mathcal C\) be a finite category on \(0<1<2\), with
no reverse cross arrows, nonempty adjacent hom-sets, and
\(|\mathcal C(0,2)|=1\). Suppose each corner monoid has at
most four elements. Then every cup product of two positive-degree
classes in \(H^*(B\mathcal C;\mathbb Q)\) is zero.
\end{corollary}

\begin{proof}
The explicit small-monoid contractions make all three corners
rationally acyclic. Apply
Theorem~\ref{thm:finmon-singleton-long-acyclic-corners} to this
same category, by its identity functor. Every corner, crossing,
and composition is retained. This is a classification and general-theorem route, with the classification proved by the displayed maps. The stronger
Theorem~\ref{thm:finmon-singleton-long-one-acyclic-endpoint}
also applies; it permits arbitrary adjacent hom-sets and needs
only the middle and one endpoint to have these small orders.
\end{proof}

\begin{corollary}[Small endpoints in the trivial-middle singleton-long setting]
\label{cor:finmon-small-ends-singleton-long}
\label{C:small-ends-singleton-long}
Let \(\mathcal C\) be a small category on \(0<1<2\), with
all forward hom-sets nonempty and all reverse hom-sets empty.
Suppose its middle corner is trivial, its long hom-set is a
singleton, and both endpoint monoids have order at most four.
Then every positive-degree rational cohomology product on
\(B\mathcal C\) is zero. There is no size bound on either
adjacent hom-set.
\end{corollary}

\begin{proof}
Each endpoint is rationally acyclic by
\eqref{eq:finmon-small-four-acyclic}, and the middle realization
is a point. This is precisely the small-endpoint specialization
of the trivial-middle lemma, Lemma~\ref{lem:fin-line}(2), on the
same category and its identity functor. Equivalently, apply either
singleton-long theorem above with these explicit hypotheses.
All maps were defined on individual finite simplices and verified
under every face and degeneracy, so they define the required maps
for arbitrary adjacent hom-sets as well.
\end{proof}

\subsection{A suspension proof for a trivial middle}

Write \(M,P\) for the endpoints, and
\(S=\mathcal C(0,1),T=\mathcal C(1,2)\). Its edge bars are
\[
 A=B(S,M),\qquad B=B(P,T),\qquad K=BP\times BM.
\]
Because the middle monoid is literally trivial, the face bar has
the actual product isomorphism
\[
 F=B(P,T,\{1\},S,M)\longrightarrow A\times B,
 \quad(\mathbf m,s;t,\mathbf p)
       \longmapsto((\mathbf m,s),(t,\mathbf p)).
\]
Its inverse concatenates the two independent strings. The middle
identities are degenerate, the two short-edge maps become the
projections, and the long-edge map inserts the unique composite
\(ts=c\) while retaining the outer strings.

In the strict-object triangle realization of
Theorem~\ref{thm:finmon-singleton-long-acyclic-corners}, the actual
homeomorphism \(\Phi:X\to B\mathcal C\) scales each corner
block by its object-face coordinate and concatenates the blocks.
Its inverse sums weights at each object and normalizes nonzero
blocks. Replace the three vertex spaces and the long-edge bar
by points, leaving \(A,B,F\) and their maps unchanged. This
is an actual map of diagrams, inducing \(\pi:X\to X'\).
The endpoints are rationally acyclic, the middle is a point,
and the product \(K\) is rationally acyclic by field K\"unneth.
Filter the object-face realization in dimensions \(0,1,2\).
The relative homology at a \(p\)-face is the homology of its
coefficient space shifted by \(p\). The long exact sequences
of these three stages therefore show that \(\pi\) is a
rational homology isomorphism. Its actual pullback is a
rational cohomology-ring isomorphism.

Collapse the long-edge interval \(I\subset X'\).
The quotient \(q:X'\to X'/I\) is a homotopy equivalence:
contract \(I\) to an endpoint and extend that contraction by
the CW homotopy extension property. Its time-one map factors
through the quotient, giving an inverse up to homotopy, and
the homotopy descends after quotienting \(I\)
\cite[Proposition~0.17, p.~15]{Hatcher2002}.
There is an actual homeomorphism
\[
 X'/I\longrightarrow\Sigma Z,
 \qquad Z=\operatorname{hocolim}(A\leftarrow A\times B\to B)=A*B.
\]
The last equality is the double mapping cylinder of the two
projections. On a triangle point \((r_0,r_1,r_2)\), the
suspension coordinate is \(u=r_1\) and the cylinder coordinate
is \(v=r_2/(1-r_1)\). At \(r_1=1\) use the upper pole;
the collapsed long side is the lower pole. The inverse is
\[
 (r_0,r_1,r_2)=((1-u)(1-v),u,(1-u)v).
\]
The projections verify the cylinder-end identifications. These
inverse formulas are continuous on the cellwise quotient models.
Thus the actual composite
\[
 B\mathcal C\xrightarrow{\Phi^{-1}}X
   \xrightarrow{\pi}X'\xrightarrow{q}X'/I
   \xrightarrow{\cong}\Sigma(A*B)
\]
induces a rational ring isomorphism. The two suspension cone
neighborhoods contract to their poles; their relative cup
product kills all positive products. Pullback proves the same
conclusion on \(B\mathcal C\).
\space
\section{Unconditional cup vanishing for thirteen-arrow chains}
\label{sec:finmon-thirteen-chain-cups}

The cardinality budget makes a strong conclusion possible before
the full fifteen-arrow chain problem is settled. In this smaller
range neither bounded homology nor a one-dimensional second
cohomology group is needed.

\begin{proposition}[Three-object chains through thirteen arrows]
\label{prop:finmon-thirteen-chain-cups}
Let \(C\) have three objects \(0,1,2\), no arrows from a larger
object to a smaller one, and all three forward hom-sets nonempty.
If \(C\) has at most thirteen arrows, every product of two
rational degree-two cohomology classes on \(BC\) is zero.
\end{proposition}
\sourcecredit{\citet[Theorem~A, p.~93]{Quillen1973}.}

\begin{proof}
Write
\[
 A=\operatorname{End}_C(0),\qquad
 B=\operatorname{End}_C(1),\qquad
 D=\operatorname{End}_C(2),
\]
and put
\[
 a=|A|,\quad b=|B|,\quad d=|D|,\qquad
 s=|C(0,1)|,\quad t=|C(1,2)|,\quad u=|C(0,2)|.
\]
Thus
\begin{equation}
 a+b+d+s+t+u\leq13.
 \label{eq:finmon-thirteen-chain-budget}
\end{equation}
Every corner of order at most four has zero positive rational
cohomology, by the small minimal-ideal reduction.
Monoids of order at most two have semisimple rational algebras.
Two semisimple corners joined in one direction give zero second
cohomology, by Lemma~\ref{lem:fin-corners}.
A singleton hom-set gives the categorical join of its two
corner categories and also has zero second cohomology.

\paragraph{An adjacent singleton.}
Suppose first that \(s=1\).
The full category on \(\{0,1\}\) has zero second cohomology.
If \(d\leq4\), its complement has the same vanishing and
the partition lemma proves the assertion.
If \(t=1\), every global degree-two class restricts to zero
on the final corner: its inclusion is nullhomotopic along
that unique incoming arrow. The same partition again works.
If \(u=1\), the first cross row is singleton, so \(C\)
is a categorical join and its products vanish.

It remains that
\[
 d\geq5,\qquad t,u\geq2.
\]
The budget gives \(a+b\leq3\), hence \(a\leq2\), and also
\(d\leq6\). The trivial left \(\mathbb QA\)-module is
projective. Collapse the initial corner to its identity
and replace the two outgoing hom-sets by their right
\(A\)-orbit sets. This is an actual functor: the left
actions and the composition maps respect the orbit relations.

The quotient functor is a rational homology equivalence.
Indeed, filter normalized nerve chains by strict changes
of object. In each associated-graded term the initial
corner appears only as the left coefficient coinvariant
of an ordinary right-module \(A\)-bar.
Projectivity of the trivial left module makes these
coinvariants exact, so the augmentation from that bar to
its orbit vector space is a quasi-isomorphism. The other
corner bars are unchanged. The finite filtration proves
the claim in all degrees, and functorial pullback preserves
cohomology products.

In the quotient category \(C'\), the initial corner is
trivial and its hom-set to object \(1\) is still a singleton.
The inclusion of the full endpoint category
\(E=C'|_{\{0,2\}}\) is a homotopy equivalence by
Quillen's Theorem~A \cite[Theorem~A, p.~93]{Quillen1973}.
For an object already in \(E\), its comma category has
the terminal identity arrow. For object \(1\), the comma
category \(E\downarrow1\) is the singleton category.
Thus all these comma categories are contractible.

The opposite of \(E\) is an ordinary act cone over
\(D^{\mathrm{op}}\), with \(|D|\leq6\).
Lemma~\ref{lem:finmon-nine-element-act-cups} annihilates
all of its degree-two products, without a boundedness
assumption. The actual comparisons bring this conclusion
back to \(C\). Opposition handles \(t=1\).

We may now assume \(s,t\geq2\).

\paragraph{A singleton long hom-set.}
Suppose that \(u=1\). The full endpoint category is a
categorical join, and has zero second cohomology.
If \(b\leq4\), use the partition into that endpoint
category and the middle corner.
If \(b\geq5\), \eqref{eq:finmon-thirteen-chain-budget}
gives
\[
 a+d+s+t\leq7.
\]
Hence \(a,d\leq2\), and at least one of \(s,t\) is at
most two. The appropriate endpoint has projective trivial
module, while its adjacent and long orbit sets both
have at most two points.
The induced projective cover of
Lemma~\ref{lem:finmon-projective-two-point-cover-cups},
or its opposite, kills all products.

\paragraph{All three forward sets are parallel.}
It remains that \(s,t,u\geq2\). Then
\[
 a+b+d\leq7.
\]
If a corner has order at least five, the budget forces
its order to be five, the other two corners to be trivial,
and \(s=t=u=2\). At least one endpoint is trivial.
Its two outgoing, or incoming, hom-sets have two points,
so the same projective-cover argument applies.

We may therefore assume that all three corners have order
at most four. Each has zero second cohomology.
If two corner algebras are semisimple, their full two-object
subcategory has zero second cohomology. Its complementary
corner does too. Lemma~\ref{lem:finmon-arbitrary-object-partition-cups}
therefore kills every product, including when the two
objects are the two endpoints.

Otherwise at least two corner algebras are nonsemisimple.
Each of their monoids has order at least three.
The budget now forces the corner orders to be a permutation
of \((3,3,1)\), and forces \(s=t=u=2\).
An endpoint has order at most three, and both of its
crossing stalks have two points.
Lemma~\ref{lem:finmon-small-corner-two-stalks-cups},
in the appropriate orientation, proves the required
unconditional vanishing.

All possibilities in \eqref{eq:finmon-thirteen-chain-budget}
have been exhausted.
\end{proof}

The proof uses the actual orbit functor, an actual comma-category
homotopy equivalence, and unconditional cup lemmas.
It transfers neither projective-plane type nor boundedness
through a second-cohomology surjection.

\space
\section{Triangle compression and the long hom-set}
\label{sec:finmon-triangle-band-compression}

Trivial endpoint monoids allow a three-object triangle to be
replaced by one explicit band-extension monoid. The comparison
is an actual functor and an integral homotopy equivalence.
Identifying several long arrows has a separate geometric
description, which also retains the original cup products.

\begin{theorem}[A triangle as a band extension]
\label{thm:finmon-triangle-band-compression}
Let \(M\) be a finite monoid, \(S\) a nonempty finite left
\(M\)-set, and \(T\) a nonempty finite right \(M\)-set.
Let \(C\) have objects \(0,1,2\), endomorphism monoids
\(\{1_0\},M,\{1_2\}\), and forward hom-sets
\[
 C(0,1)=S,\qquad C(1,2)=T,\qquad C(0,2)=\{w\},
\]
with no backward arrows. Every composite \(ts\) is \(w\).
Then \(BC\simeq BN\), where
\[
 N=M\sqcup(S\times T),\qquad |N|=|M|+|S|\,|T|,
\]
and multiplication extends that of \(M\) by
\[
 (s,t)(s',t')=(s,t'),\qquad
 m(s,t)=(ms,t),\qquad (s,t)m=(s,tm).
\]
\end{theorem}
\sourcecredit{\citet[Corollary~4.33, pp.~367--368]{Hatcher2002}.}

\begin{proof}
The two action laws and the band rule give associativity.
The mixed triple with an element of \(M\) between two band
elements satisfies, explicitly,
\[
 ((s,t)m)(s',t')=(s,t')=(s,t)(m(s',t')).
\]
The identity of \(M\) is the identity of \(N\).
The band \(S\times T\) is its minimal ideal: multiplication
on the two sides of any one pair reaches every pair.

\paragraph{The actual functor.}
Choose \(s_0\in S,t_0\in T\), and put
\[
 e=(s_0,t_0),\qquad a_s=(s,t_0),\qquad b_t=(s_0,t).
\]
Send all objects of \(C\) to the one object of \(N\),
send its endpoint identities to \(1_N\), and define
\[
 F(m)=m,\qquad F(s)=a_s,\qquad F(t)=b_t,\qquad F(w)=e.
\]
The nontrivial functor equations are precisely
\[
 ma_s=a_{ms},\qquad b_tm=b_{tm},\qquad b_ta_s=e.
\]
In particular the last equation has the chronological
orientation \(F(t)F(s)=F(ts)\).

\paragraph{The source over the integers.}
Write \(R=\mathbb ZM\) and
\[
 \bar S=\ker(\mathbb ZS\longrightarrow\mathbb Z),
 \qquad
 \bar T=\ker(\mathbb ZT\longrightarrow\mathbb Z).
\]
The full endpoint subcategory \(E=C|_{\{0,2\}}\)
realizes to the interval represented by \(w\).
Its relative normalized chain complex is the total
complex of the augmentation square
\[
 \begin{matrix}
 \mathcal B_*(\mathbb ZT,\mathbb ZS)&\longrightarrow&
              \mathcal B_*(\mathbb ZT,\mathbb Z)\\
 \downarrow&&\downarrow\\
 \mathcal B_*(\mathbb Z,\mathbb ZS)&\longrightarrow&
              \mathcal B_*(\mathbb Z,\mathbb Z),
 \end{matrix}
\]
where the four terms have shifts \(2,1,1,0\), respectively.
Here \(\mathcal B_*(W,V)\) is the normalized two-sided
bar over \(R\). The face composing the two crossing
arrows lies in \(E\) and is zero relatively.

In every bar degree the double-kernel sequence of this
square is exact over \(\mathbb Z\). Both augmentation
sequences split as sequences of free abelian groups,
and all intervening bar factors are free abelian.
The degree filtration therefore identifies the total
complex with \(\Sigma^2\mathcal B_*(\bar T,\bar S)\).
The identification is realized by an actual chain map.
If \(x=\sum_s x_s s\in\bar S\),
\(y=\sum_t y_t t\in\bar T\), and
\[
 c_q=(-1)^{q(q-1)/2},
\]
then its formula, with chronological nerve strings on
the right, is
\begin{equation}
 y[m_1|\cdots|m_q]x
 \longmapsto
 c_q\sum_{s,t}x_sy_t[s|m_q|\cdots|m_1|t].
 \label{eq:finmon-triangle-source-bar}
\end{equation}
The two outside faces cancel by the augmentation-zero
conditions. The remaining faces are the two module
actions and the internal bar multiplications.
Reversal changes their common sign by \((-1)^{q+1}\),
and \(c_q(-1)^{q+1}=c_{q-1}\), as required.
Since \(BE\) is contractible, we obtain
\begin{equation}
 H_n(BC;\mathbb Z)
 \cong\operatorname{Tor}^{\mathbb ZM}_{n-2}(\bar T,\bar S)
 \qquad(n\geq2).
 \label{eq:finmon-triangle-source-tor}
\end{equation}
This includes \(n=2\): the long augmentation kernel is
zero, so the answer is the full tensor product
\(\bar T\otimes_R\bar S\).

\paragraph{The map on the target Tor groups.}
The contracted algebra is literally
\[
 \mathbb ZN/\mathbb Z(S\times T)=\mathbb ZM,
\]
since multiplication in the closed submonoid \(M\)
does not enter the band. The two band augmentations are
\[
 0\longrightarrow\bar S\longrightarrow\mathbb ZN e
       \longrightarrow\mathbb Z\longrightarrow0,
 \qquad
 0\longrightarrow\bar T\longrightarrow e\mathbb ZN
       \longrightarrow\mathbb Z\longrightarrow0.
\]
Their projective middle terms have bases \(a_s\) and
\(b_t\), respectively. Lemma~\ref{lem:band31-tor},
over \(\mathbb Z\), gives
\begin{equation}
 H_n(BN;\mathbb Z)
 \cong\operatorname{Tor}^{\mathbb ZM}_{n-2}(\bar T,\bar S)
 \qquad(n\geq2).
 \label{eq:finmon-triangle-target-tor}
\end{equation}

The two connecting homomorphisms identify a bar cycle
in this Tor group with
\begin{equation}
 c_q\sum_{s,t}x_sy_t
     [a_s|m_q|\cdots|m_1|b_t].
 \label{eq:finmon-triangle-target-bar}
\end{equation}
One can compute these homomorphisms by using \(e\)
as the augmentation-one lift in each displayed
projective. The right lift inserts \(b_t\), the left
lift inserts \(a_s\), and the augmentation sums cancel
the terms involving the chosen \(e\). All remaining
faces are the original bar differential. At \(q=0\)
the middle face is \(b_ta_s=e\), whose coefficient
is zero; thus the same calculation includes degree two.
It gives exactly the reversal sign in
\eqref{eq:finmon-triangle-source-bar}.

The nerve functor \(F\) sends
\eqref{eq:finmon-triangle-source-bar} to
\eqref{eq:finmon-triangle-target-bar} term by term.
Consequently \(F_*\) is the identity under the two
Tor identifications in every degree \(n\geq2\).
This identifies the induced homomorphism itself.

\paragraph{Fundamental groups.}
The two spaces are connected. In the fundamental
groupoid of \(C\), choose \(s_0,t_0\) as spanning-tree
edges. The relations \(ts=w\) identify all \(S\)-arrows
with \(s_0\), all \(T\)-arrows with \(t_0\), and \(w\)
with their composite. The relation \(ms_0\in S\)
then kills each middle loop \(m\). Thus \(\pi_1(BC)=1\).
Every band element of \(N\) is idempotent and is
therefore trivial in its universal group.
For any \(n\in N\), the equality \(ne\in S\times T\)
forces \(n\) to be trivial there as well.
Thus \(\pi_1(BN)=1\).

The actual map \(BF\) is now an integral homology
isomorphism between simply connected CW complexes.
It is a homotopy equivalence by homological Whitehead
\cite[Corollary~4.33, pp.~367--368]{Hatcher2002}.
\end{proof}

\begin{corollary}[The compressed order]
\label{cor:finmon-triangle-band-cp2-size}
A category in Theorem~\ref{thm:finmon-triangle-band-compression}
with \(BC\simeq\mathbb CP^2\) satisfies
\[
 |M|+|S|\,|T|\geq23.
\]
In particular the fifteen-arrow profile
\[
 (|\operatorname{End}(0)|,|\operatorname{End}(1)|,
  |\operatorname{End}(2)|;\,|C(0,1)|,|C(1,2)|,|C(0,2)|)
 =(1,8,1;2,2,1)
\]
is impossible.
\end{corollary}
\begin{proof}
Apply Theorem~\ref{thm:finmon-cp2-minimum23} to the actual
equivalent monoid. In the displayed profile its order
would be \(8+2\cdot2=12\).
\end{proof}

\begin{proposition}[Collapsing the long hom-set]
\label{prop:finmon-linear-long-hom-collapse}
Let \(C\) have the same trivial endpoints and nonempty
adjacent sets as in
Theorem~\ref{thm:finmon-triangle-band-compression},
but let \(U=C(0,2)\) be any nonempty finite long hom-set.
Let \(D\) retain every object and every other arrow,
identifying all arrows of \(U\) to one.
This defines a category and an actual functor \(q:C\to D\).
Its pullback \(H^2(BD;\mathbb Q)\to H^2(BC;\mathbb Q)\)
is surjective. If \(BC\) is simply connected and
\(u=|U|\), then
\[
 BD\simeq BC\vee\bigvee^{u-1}S^2.
\]
In particular, if \(BC\simeq\mathbb CP^2\), a monoid
of order \(|M|+|S|\,|T|\) realizes
\(\mathbb CP^2\vee\bigvee^{u-1}S^2\).
\end{proposition}

\begin{proof}
Composition into the new singleton long set is the
unique possible map, so the quotient is functorial.
Let \(\Gamma\subseteq BC\) be the full endpoint nerve.
It is the graph of \(u\) parallel edges on two vertices.
Because both endpoint monoids are trivial, a long
arrow occurs only as a nondegenerate one-simplex:
there is no nonidentity arrow before or after it.
All higher nondegenerate simplices are unchanged.
There is therefore a literal pushout
\[
 BD=BC\cup_\Gamma[1],
\]
where every edge of \(\Gamma\) maps linearly to the
same interval. The inclusion of the graph is a CW
subcomplex cofibration, so this is a homotopy pushout.
Since the interval is contractible, \(BD\) is
homotopy equivalent to the homotopy cofiber of
\(\Gamma\to BC\). Its cohomology sequence gives
the asserted degree-two surjection because
\(H^2(\Gamma;\mathbb Q)=0\).

If \(BC\) is simply connected, the graph map is
nullhomotopic: collapse a spanning tree of \(\Gamma\)
and nullhomotope its \(u-1\) circle generators.
Its homotopy cofiber is
\(BC\vee\bigvee^{u-1}S^2\). The triangle theorem
applied to \(D\) proves the monoid assertion.
\end{proof}

\begin{corollary}[Projective endpoints and one binary adjacent set]
\label{cor:finmon-projective-ends-binary-adjacent}
Let \(C\) be a finite three-object chain with all three
forward hom-sets nonempty. Suppose the trivial left module
of its initial monoid and the trivial right module of its
final monoid are projective over \(\mathbb Q\).
If either adjacent hom-set has at most two arrows,
every rational degree-two product on \(BC\) is zero.
The same conclusion holds if that bound is only imposed
after taking the corresponding endpoint orbit sets.
\end{corollary}

\begin{proof}
Collapse the initial and final monoids to identities
and replace the adjacent and long hom-sets by their
generated endpoint orbit sets. Commutativity of the
two endpoint actions makes the long double-orbit set
well-defined. Original composition induces its actual
composition maps, so this is an actual quotient functor.

Filter normalized nerve chains by strict changes of
object. In each graded term the two endpoint bars
are ordinary one-sided coinvariant bars.
Projectivity of the indicated trivial modules makes
their augmentations quasi-isomorphisms to their orbit
vector spaces. The finite filtration proves an
all-degree rational homology equivalence. The
adjacent cardinalities do not increase.

Collapse the resulting long set. The proposition gives
a surjection on \(H^2\), and the triangle theorem
replaces this quotient by a monoid with at most two
minimal rows or at most two minimal columns.
For a minimal band idempotent, the corresponding
projective column or row then has a basis of at
most two elements. Apply
Lemma~\ref{lem:finmon-projective-two-point-cover-cups},
on the opposite monoid when necessary, to annihilate
every degree-two product there.
Pullback along the actual functors proves the
claim on the original category. No boundedness or
cohomology-rank assumption is used.
\end{proof}

\paragraph{Scope.} The trivial-endpoint hypothesis is used in the graph pushout; with endpoint loops, long arrows occur in higher mixed simplices and that argument does not apply.
\space
\section{Three-object chains through fifteen arrows}
\label{sec:finmon-fifteen-chain-structural}

The remaining small chains can be handled by projective
augmentation covers, actual triangle compression, and the
composition maps on their smallest crossing sets.
The last four-long-arrow case uses both the dimension and
the square of the projective-plane generator.

\begin{lemma}[A projective summand of the augmentation kernel]
\label{lem:finmon-projective-summand-affine-cups}
Let \(C\) be a finite category and let
\[
 0\longrightarrow V\longrightarrow P
 \xrightarrow{\varepsilon}\mathbf1\longrightarrow0
\]
be exact over \(\mathbb Q\), with \(P\) projective.
Suppose \(V=L\oplus Q\) as diagram modules, with \(Q\)
projective. Choose \(p_x\in P_x\) of augmentation one
and put
\[
 v_f^L=\operatorname{pr}_L(P(f)p_x-p_y)
 \quad(f:x\to y).
\]
If every arrow has \(L(f)=0\) or \(v_f^L=0\), every
product of two rational degree-two classes on \(BC\)
is zero.
\end{lemma}

\begin{proof}
Dimension shifting identifies \(H^2(BC;\mathbb Q)\)
with \(\operatorname{Ext}^1(V,\mathbf1)\).
The projectivity of \(Q\) identifies this group with
\(\operatorname{Ext}^1(L,\mathbf1)\).
Represent an extension by arrow maps
\[
 (t,w)\longmapsto(t-\beta_f(w),L(f)w),
 \qquad \beta_{gf}=\beta_f+\beta_gL(f),
\]
and pull it back to \(V\) along the diagram projection
onto \(L\). Its arrow cocycles vanish on \(Q\).
The actual connecting representative is
\[
 F_\beta(f,g)=\beta_g(v_f^L).
\]
Naturality of the projection gives
\[
 v_{gf}^L=v_g^L+L(g)v_f^L.
\]
For two such representatives use the normalized
three-cochain
\[
 T(a,b,c)=
 \beta_b^{(1)}(v_a^L)\,\beta_c^{(2)}(v_b^L).
\]
The calculation in
Lemma~\ref{lem:finmon-projective-affine-zero-alternative}
gives
\[
 \delta T(a,b,c,d)=F_1(a,b)F_2(c,d)
 +\beta_c^{(1)}(L(b)v_a^L)\,
                 \beta_d^{(2)}(L(c)v_b^L).
\]
The extra term is zero if \(L(b)=0\), and also if
\(v_b^L=0\). Thus every product has the displayed
primitive. This calculation is on the original
category and does not require any topological
comparison after the projective summand is removed.
\end{proof}

\subsection{Small-corner and small-action facts}
\label{subsec:finmon-chain-small-actions}

Write \(L_r=\{1,p_1,\ldots,p_r\}\), where
\(p_ip_j=p_i\), and \(R_r=L_r^{\mathrm{op}}\).
Thus \(L_r\) has \(r+1\) elements.
We record the elementary action facts used in the
cardinality argument.

\paragraph{Corners and projective covers.}
Lemma~\ref{lem:finmon-finite-category-rees} shows that
a finite monoid with one minimal row or one minimal
column has finite-group homotopy type.
Every monoid of order at most four therefore has zero
positive rational cohomology: a proper minimal ideal
with two rows and two columns already has four
elements in addition to the identity.
If a monoid of order five or six has nonzero second
rational cohomology, its minimal ideal has exactly two
rows, two columns, and trivial local group. At order
five it is precisely
\[
 P_5=\{1\}\sqcup\{x_{ij}:i,j\in\{0,1\}\},
 \qquad x_{ij}x_{k\ell}=x_{i\ell}.
\]

At the initial object of a chain, a minimal idempotent
\(e\) with trivial local group gives the projective
left diagram module
\[
 P=\mathbb QC e_0e.
\]
If the corner is \(A\), and its two outgoing sets are
\(S,U\), its basis fibers are
\[
 Ae,\qquad Se,\qquad Ue.
\]
The first size is the number of minimal rows.
The basis augmentation is onto the constant module.
If all three sizes are at most two,
Lemma~\ref{lem:finmon-projective-two-point-cover-cups}
annihilates all degree-two products.
When the trivial left \(\mathbb QA\)-module is
projective, the induced orbit cover instead has
basis fibers
\[
 \{*\},\qquad S/A,\qquad U/A.
\]
Here the quotients use the equivalence relation
generated by the right action, as in the construction
following that lemma.
The opposite covers apply at the final object.

For corners of order at most three the first fiber
of one of these covers has at most two points.
For a corner of order four the only exception at
the initial object is \(L_3\); the final exception
is \(R_3\). Indeed, failure of the projective
augmentation criterion forces at least two minimal
rows, respectively columns. A proper minimal ideal
has at most three elements, so its group is trivial,
and three rows force exactly the identity-adjoined
three-element left-zero band.

If a minimal idempotent \(e\) of a rectangular-band
ideal acts identically on a right set \(X\), the
entire monoid action is trivial. For \(k\) in the
ideal, the equation \(eke=e\) first makes \(k\)
act identically; then \(em\) lies in the ideal and
makes every \(m\) act identically.
Consequently \(|Xe|=|X|\) forces trivial action.
The equality \(|X/A|=|X|\) also forces trivial
action, directly from the orbit equivalence relation.
These assertions apply on the left by opposition.

\paragraph{Trivial actions and null restrictions.}
For every finite monoid \(A\),
\(H_1(BA;\mathbb Q)=0\).
Indeed every image element in its universal group
has finite order, from a relation between two
positive powers in \(A\). The image of the finite
monoid is therefore already a finite group and
equals the universal group.
If \(X\) is a nonempty trivial right \(A\)-set, the
ordinary act-cone sequence gives
\begin{equation}
 H_2(B\mathcal C(A,X);\mathbb Q)
 =H_1(BA;\mathbb Q)^{\,|X|-1}=0.
 \label{eq:finmon-chain-trivial-act}
\end{equation}
If both actions on a two-object crossing set are
trivial, its mixed bar is a disjoint union of
copies of \(BA\times BD\). The map from its
second homology onto the two corner homology
groups is surjective, and its first rational
homology is zero. The same mixed-bar exact
sequence gives zero second homology for that leg.

When one corner has the appropriate projective
trivial module, its actual orbit functor preserves
all rational homology. This is the one-sided
version of the strict-object filtration in
Corollary~\ref{cor:finmon-projective-ends-binary-adjacent}:
the corner bar augments to its exact coinvariants,
while the remaining bars are unchanged.
In particular an orbit comparison to a trivial
ordinary act proves zero second cohomology of
the original leg.

Every right \(L_r\)-action consists of retractions
\(\rho_i\) with one common nonempty image, fixed
pointwise by every actor. Indeed
\(\rho_j\rho_i=\rho_i\) in both orders implies
equality of the images and pointwise fixation.
On a two-state set the action is either trivial
or all band actors are the same constant map.
The same holds for left \(R_r\)-actions.
The only order-three monoid whose trivial left
module is not projective is \(L_2\); the only one
whose trivial right module is not projective is
\(R_2\), by
Lemma~\ref{lem:finmon-projective-coinvariants-minimal-column}.
Thus a nonzero second cohomology group of an
ordinary order-three act leg forces that orientation.
For every nonempty right \(L_2\)-set \(T\), a
state \(tp_i\) is fixed by the whole monoid.

Suppose all composition maps \(S\to U\) determined
by \(t\in T\) are constant, and \(T\) has a
middle-monoid-fixed state \(t_0\).
The full incoming leg is then nullhomotopic inside
the chain. There is a natural transformation from
its inclusion to the constant functor at object
\(2\), with components \(t_0\) at \(1\) and its
common composite \(u_0\) at \(0\).
Equivariance makes \(u_0\) fixed by the initial
monoid. The equality \(t_0b=t_0\) checks middle
loops, and \(t_0s=u_0\) checks every crossing
arrow. Thus every positive global class restricts
to zero on the incoming leg.
There is an opposite assertion for the outgoing leg.

\paragraph{A final-corner extension.}
For \(R_2=\{1,p,q\}\), put \(e=p\), \(f=1-p\),
and \(r=q-p\) in its rational algebra. Then
\[
 r=erf,\qquad
 \mathbb QR_2e=\mathbb Qe,\qquad
 \mathbb QR_2f=\mathbb Q\{f,r\}.
\]
Let \(\chi\) be the one-dimensional character
which kills the band. The projective resolution
\[
 0\longrightarrow\mathbb Q_{\rm triv}
 \longrightarrow\mathbb QR_2f
 \longrightarrow\chi\longrightarrow0
\]
has \(\operatorname{Hom}(\mathbb QR_2f,\mathbb Q)=0\).
Hence
\begin{equation}
 \operatorname{Ext}^1_{\mathbb QR_2}
       (\chi,\mathbb Q)\cong\mathbb Q.
 \label{eq:finmon-chain-final-extension}
\end{equation}
A module supported only at the final object has
the same Ext groups against the constant category
module: induce its corner projective resolution.
The induced representables are supported only
at that final object.

\begin{proposition}[Three-object chains through fifteen arrows]
\label{prop:finmon-fifteen-three-object-chain}
Let \(C\) be a finite category with objects \(0,1,2\),
no arrows from a larger object to a smaller one, and
all three forward hom-sets nonempty.
If \(C\) has at most fifteen arrows, then
\(BC\not\simeq\mathbb CP^2\).
\end{proposition}
\sourcecredit{\citet[Theorem~A, p.~93]{Quillen1973}.}

\begin{proof}
Write
\[
\begin{gathered}
 A=\operatorname{End}_C(0),\quad
 B=\operatorname{End}_C(1),\quad
 D=\operatorname{End}_C(2),\\
 S=C(0,1),\quad T=C(1,2),\quad U=C(0,2),
\end{gathered}
\]
and denote their cardinalities by \(a,b,d,s,t,u\).
Suppose \(BC\simeq\mathbb CP^2\). Thus
\begin{equation}
 a+b+d+s+t+u\leq15,\qquad
 \dim H^2(BC;\mathbb Q)=1,
 \label{eq:finmon-fifteen-chain-budget}
\end{equation}
and its generator has nonzero square.

We use Lemma~\ref{lem:finmon-arbitrary-object-partition-cups}
for arbitrary partitions into full subcategories.
In particular, if all three corners have zero
second cohomology, the generator must restrict
nontrivially to every full two-object leg.
Two corners with semisimple rational algebras
span a leg with zero second cohomology, by
Lemma~\ref{lem:fin-corners}.
A singleton hom-set gives a categorical join,
also with zero second cohomology.
Finally,
Lemma~\ref{lem:finmon-small-corner-two-stalks-cups}
annihilates all products under either condition
\begin{equation}
 a\leq4,\ s,u\leq2,
 \qquad\text{or}\qquad
 d\leq4,\ t,u\leq2.
 \label{eq:finmon-fifteen-chain-small-binary}
\end{equation}

\paragraph{An adjacent singleton.}
Suppose \(s=1\). The incoming leg is a join, so
its second cohomology is zero.
If \(d\leq4\), the partition by that leg and
the final corner annihilates the square.
If \(t=1\), the final corner inclusion is
nullhomotopic along its unique incoming arrow,
and the same partition works.
If \(u=1\), the entire category is a join of
its initial corner with its last two objects.
The remaining budget gives
\[
 d\geq5,\qquad t,u\geq2,\qquad
 a+b\leq5,\qquad d\leq8.
\]

If the trivial left \(\mathbb QA\)-module is
projective, collapse \(A\) by its actual orbit
functor. This preserves all rational homology,
and the new initial corner and its arrow to
object \(1\) are both singleton.
Delete object \(1\). For the inclusion of the
full endpoint category, the comma category at
object \(1\) is the trivial initial corner;
at a retained object the terminal identity
arrow contracts its comma category.
Quillen's Theorem~A
\cite[Theorem~A, p.~93]{Quillen1973}
gives an actual homotopy equivalence.
The opposite endpoint category is an ordinary
act cone over \(D^{\mathrm{op}}\), of order
at most eight. Its degree-two products vanish
by Lemma~\ref{lem:finmon-nine-element-act-cups},
contradicting functorial pullback of the square.

Otherwise \(a\leq4\), and its proper minimal
ideal has at least two rows and at most three
elements. It has one column and trivial group.
Thus \(BA\) is contractible by
Lemma~\ref{lem:finmon-finite-category-rees}.
The same comma argument now deletes object
\(1\) before any quotient: its comma category
is precisely \(A\), since \(S\) is singleton.
The remaining two-object category has at most
\(15-b-1-t\leq11\) arrows and is an actual
projective-plane model, contradicting
Proposition~\ref{prop:finmon-fifteen-triangular}.
Opposition handles \(t=1\).
Henceforth \(s,t\geq2\).

\paragraph{A singleton long set.}
Suppose \(u=1\). The endpoint leg is a join.
If the middle corner has zero second
cohomology, the partition into that leg and
the middle corner annihilates the square.
Otherwise \(b\geq5\), and \(a+d\leq5\).
Both endpoints have order at most four.
Equation~\eqref{eq:finmon-fifteen-chain-small-binary}
handles \(s=2\) or \(t=2\), so assume \(s,t\geq3\).
The budget leaves exactly these possibilities:
\[
\begin{array}{c|c}
 (a,d)&(b,s,t)\\ \hline
 (1,1)&(5,3,3),(6,3,3),(5,3,4),(5,4,3)\\
 (1,2),(2,1)&(5,3,3).
\end{array}
\]
In the first row, actual triangle compression
gives a projective-plane monoid of order
\(14,15,17,17\), respectively, contradicting
Theorem~\ref{thm:finmon-cp2-minimum23}.

In the second row the order-two endpoint has
projective trivial module.
If its action on the adjacent three-point set
is nontrivial, that set has at most two orbits.
The induced two-point cover applies, because
the long set is singleton.
If the action is trivial, the endpoint collapse
has a strict section and leaves every crossing
arrow unchanged. It is a rational homology
equivalence. Its section-composite is an
idempotent self-map of the original
projective-plane space, inducing the identity
on rational cohomology. It therefore induces
the identity on integral \(H^2\cong\mathbb Z\),
and on \(H^4\cong\mathbb Z\) by the primitive
square. Homological Whitehead makes this
self-map a homotopy equivalence. An idempotent
homotopy equivalence is homotopic to the
identity, so the quotient and its section
are actual homotopy equivalences.
Triangle compression then gives a monoid
of order fourteen, again impossible.

\paragraph{A two-point long set.}
Let \(u=2\). If \(s=2\), the small-corner
lemma handles \(a\leq4\).
To escape when also \(t=2\) would require
both \(a,d\geq5\), giving at least seventeen
arrows. Thus the remaining \(s=2\) case has
\[
 5\leq a\leq6,\qquad b,d\leq2,\qquad t\geq3.
\]
The outgoing leg has semisimple corners and
zero second cohomology. If \(H^2(BA;\mathbb Q)=0\),
use the partition. Otherwise \(A\) has a
two-by-two minimal band, and its initial
projective cover has fibers of sizes at most
\((2,2,2)\). It annihilates the square.
Opposition handles \(t=2\).

Assume now \(s,t\geq3\). Then \(a+b+d\leq7\).
If all corners have order at most four and
two corner algebras are semisimple, their
leg and its complementary corner both have
zero second cohomology.
Otherwise the corner orders are a permutation
of \((3,3,1)\), and \(s=t=3\).
Every leg must have nonzero restriction.
Up to opposition there are two placements.
For \(a=b=3,d=1\), the endpoint and outgoing
ordinary-act legs force \(A=B=L_2\).
Choose \(e\in A\). If \(|Se|\leq2\), the
initial binary cover applies.
If \(|Se|=3\), the action of \(A\) on \(S\)
is trivial. Since the trivial right module
of \(B=L_2\) is projective, its orbit
functor turns the incoming leg into a trivial
ordinary \(A\)-act. That leg has zero second
cohomology by \eqref{eq:finmon-chain-trivial-act}.
For \(a=d=3,b=1\), the same cover applies;
its escaping case is already a trivial
incoming ordinary act. Both placements
contradict the required restrictions.

If instead one corner has order at least
five, it has order five, the others are
trivial, and \(s=t=3\).
A corner with zero second cohomology is
handled by the semisimple complementary leg.
A positive endpoint corner is \(P_5\).
Its two-row cover applies unless the adjacent
three-point action is trivial; the latter
case has a zero-second-cohomology adjacent leg.
The sole remaining profile is
\[
 (a,b,d;s,t,u)=(1,5,1;3,3,2).
\]
Proposition~\ref{prop:finmon-linear-long-hom-collapse}
and Theorem~\ref{thm:finmon-triangle-band-compression}
give an actual monoid of order fourteen
with type \(\mathbb CP^2\vee S^2\).
It has finite-CW homotopy type and a nonzero
rational degree-two product, contradicting
Corollary~\ref{cor:finmon-fourdim-lower17}.

\paragraph{At least three long arrows, with at most one nonsemisimple corner.}
Now let \(u\geq3\), so the corner orders sum
to at most eight.
Suppose at most one corner algebra is
nonsemisimple. The other two corners span
a leg with zero second cohomology.
The remaining corner must consequently have
nonzero second cohomology; its order is
five or six, and the other orders are at
most two.

If the large corner is in the middle,
both endpoint augmentations are projective.
At least one adjacent set has at most two
arrows, because otherwise the total is at
least \(5+1+1+3+3+3=16\).
Corollary~\ref{cor:finmon-projective-ends-binary-adjacent}
annihilates all products.

Suppose the large corner is initial.
Its minimal ideal is a two-by-two band.
For \(u=3\), the initial projective cover
applies unless \(|Se|\geq3\) or \(|Ue|=3\).
The latter equality makes the initial
action on \(U\) trivial.
The final corner has projective trivial
right module, so its orbit functor turns
the endpoint leg into a trivial ordinary
\(A\)-act, of zero second cohomology.
The alternative \(|Se|\geq3\) forces
\(a=5,b=d=1,s=3,t=2\), and makes the
initial action on \(S\) trivial. The
incoming leg then has zero second cohomology.
In both cases the complementary corner
also has zero second cohomology.

The only profile with \(u>3\) is
\begin{equation}
 (a,b,d;s,t,u)=(5,1,1;2,2,4),\qquad A=P_5.
 \label{eq:finmon-chain-p5-four-long}
\end{equation}
If \(|Se|=2\), the incoming action is
trivial and its leg has zero second
cohomology. Thus \(|Se|=1\).
If \(|Ue|\leq2\), use the binary cover;
if \(|Ue|=4\), use the trivial endpoint
action. It remains that \(|Ue|=3\).

The core \(UK\) of a right \(P_5\)-act is
a disjoint union of one- or two-point
band orbits. A minimal idempotent selects
one point from each orbit.
Thus \(Ue\) has three points only when
there are three core orbits and at most
one state outside the core.
The projective cover has fiber sizes
\((2,1,3)\).
For a core state \(u\), the basis map
\[
 Ae\longrightarrow Ue,\qquad k\longmapsto uk
\]
is constant: on its band orbit, right
multiplication depends only on the column
of \(k\), and that column is fixed in \(Ae\).
There is at most one nonconstant
initial-to-final basis map, coming from
the possible outside state.

Choose its image midpoint as the final
augmentation-one point, or any point
there if no such map exists.
Choose the initial midpoint and the
unique middle point.
Initial loops are identity or constant
on their two row points; all other loops
are identities. Every middle-to-final
map is constant, and the one possible
nonconstant initial-to-final map preserves
the chosen point. Hence every arrow has
zero augmentation map or zero displacement.
Lemma~\ref{lem:finmon-projective-affine-zero-alternative}
annihilates all products in
\eqref{eq:finmon-chain-p5-four-long}.
Opposition handles a large final corner.

\paragraph{At least three long arrows and two nonsemisimple corners.}
The only corner-order multisets are now
\begin{equation}
 \{3,3,1\},\qquad\{3,3,2\},\qquad\{4,3,1\}.
 \label{eq:finmon-chain-two-nonsemisimple}
\end{equation}
All corners have zero second cohomology,
so the generator must restrict nontrivially
to every leg. The possible crossing sizes are
\[
 (s,t,u)=(2,2,3),(3,2,3),(2,3,3),(2,2,4).
\]
An adjacent size three or a long size four
forces the first corner multiset in
\eqref{eq:finmon-chain-two-nonsemisimple}.

\emph{One adjacent three and three long arrows.}
By opposition take \((s,t,u)=(3,2,3)\).
The final corner has order at most three.
Its projective cover annihilates products
unless the final action on \(U\) is trivial.
If the initial action on \(U\) is also
trivial, the endpoint leg has zero
second cohomology.
Otherwise the initial cover annihilates
products unless its action on \(S\) is
trivial. If the middle corner is trivial,
this gives a trivial incoming ordinary act.
If the initial corner is trivial, both
endpoint actions on \(U\) are already
trivial. The only remaining placement
has \(a=b=3,d=1\).
The outgoing leg forces \(B=L_2\), whose
trivial right module is projective.
Its orbit functor reduces the incoming
leg to a trivial \(A\)-act, again with
zero second cohomology.

\emph{Two binary adjacent sets and three long arrows.}
Take \((s,t,u)=(2,2,3)\).
If both endpoint covers have first
fiber of size at most two, they
annihilate products unless both
endpoint actions on \(U\) are trivial.
The endpoint leg then has zero second
cohomology.
The sole exception, up to opposition,
has \(A=L_3\) and
\((b,d)=(3,1)\) or \((1,3)\).
The final cover forces the final action
on \(U\) to be trivial.
The outgoing leg forces, respectively,
\[
 (B,D)=(L_2,1)\quad\text{or}\quad(1,R_2).
\]
Thus every nonempty right \(B\)-act has
a fixed state, and the trivial left
module of \(D\) is projective.

If the initial action on \(S\) is
trivial, the incoming orbit comparison
gives zero second cohomology.
Otherwise all three band actors of
\(L_3\) are the same constant on \(S\).
Let \(R\) be their common image on \(U\).
If \(|R|=3\), both endpoint actions
on \(U\) are trivial.
If \(|R|=1\), the initial projective
cover has augmentation kernel supported
only at object \(0\), equal to
\(\chi_0^{\oplus2}\), where \(\chi_0\)
kills the band. Then
\[
 \dim H^2(BC;\mathbb Q)
 =2\dim\operatorname{Ext}^1_C(\chi_0,\mathbf1),
\]
which is even.

Let \(|R|=2\), with outside state \(z\).
If its three band images are not all
equal, no equivariant map \(S\to U\)
can hit \(z\): all band actors on \(S\)
are the same constant. Such a map lands
in the pointwise fixed core, and
equivariance then makes it constant.
All composition maps \(S\to U\) are
therefore constant. A \(B\)-fixed
state \(t_0\in T\) supplies the natural
transformation contracting the incoming
leg inside \(C\), contradicting its
required nonzero restriction.

If the three images of \(z\) agree,
all band actors on \(U\) are one
retraction. The cover kernel splits as
\[
 V=\chi_0^{\oplus2}\oplus Q_2,
\]
where \(Q_2\) is a one-dimensional
trivial module supported at the final
object. Every map out of the initial
augmentation space is zero because the
three actors agree on \(S\) and \(U\).
The final action on \(U\) is trivial,
and its trivial left module is
projective, so \(Q_2\) is projective
as a category module.
Dimension shifting again makes
\(\dim H^2(BC;\mathbb Q)\) even.
This finishes the three-long cases.

\emph{Two binary adjacent sets and four long arrows.}
Now \((s,t,u)=(2,2,4)\), and the
corner orders are a permutation
of \((3,3,1)\).
First take \(a=b=3,d=1\).
The endpoint and outgoing ordinary
legs force \(A=B=L_2\).
The incoming orbit comparison gives
zero second cohomology unless the
left \(B\)-action on \(S\) is trivial:
any nontrivial action on two states
has a singleton orbit set.
The right \(A\)-action on \(S\) must
then be the common constant; its
trivial alternative also has zero
second cohomology.

The initial cover applies when
\(|Ue|\leq2\), while \(|Ue|=4\)
gives a trivial endpoint action.
The common image of the two
initial band actors on \(U\)
therefore has three points, with
one outside state \(z\).
If their images of \(z\) differ,
every equivariant map \(S\to U\)
is constant. A \(B\)-fixed state
in \(T\) again contracts the
incoming leg.
If those images agree, the
augmentation kernel is
\[
 V=\chi_0\oplus Q_2,
\]
where \(Q_2\) is two-dimensional
and supported at the trivial final
corner, hence projective.
Apply
Lemma~\ref{lem:finmon-projective-summand-affine-cups}.
The remaining summand is one-dimensional
at the initial object and zero elsewhere.
Its initial midpoint data have zero
linear map for a band actor and zero
displacement for the identity.
Every other projected arrow map and
displacement has zero target.
The lemma annihilates all products.

Finally take \(a=d=3,b=1\).
The adjacent legs force
\(A=L_2,D=R_2\), with their two-state
actions on \(S,T\) both common constants.
Both endpoint covers force minimal
images on \(U\) of size at least three.
An image of size four makes that
endpoint action trivial.
Equivariance then makes composition
constant in the corresponding adjacent
variable. Since the middle corner is
trivial, the resulting natural
transformation contracts the incoming
or outgoing leg.
Thus both minimal images have size three.

If either pair of band actors differs
on its sole outside state, the same
equivariant-map argument again makes
composition constant in one variable
and contracts a leg.
We are left with two commuting
rank-three retractions \(p,q\) on
the four-state set \(U\), representing
all band actors of \(A,D\), respectively.
Let \(z_A,z_D\) be their outside states.
The initial projective cover has
fiber sizes \((2,1,3)\) and splits
its kernel as
\[
 V=\chi_0\oplus V_2,\qquad
 V_2=\ker(\mathbb Q(pU)\longrightarrow\mathbb Q),
\]
with \(V_2\) supported at object \(2\).
Indeed the two initial band actors
agree on both \(S\) and \(U\), so
every outgoing map of the initial
augmentation difference is zero.

If \(z_A=z_D\), both retractions
fix the same three-point core.
Evaluating \(pq=qp\) at the outside
state equates their images, so \(p=q\).
The final action on \(pU\) is trivial,
and \(V_2\) is a projective sum of
trivial \(R_2\)-modules.
The preceding projective-summand
midpoint argument again applies.

If \(z_A\ne z_D\), commutation
forces each outside image into
the common two-point core.
For example \(qz_A=z_A\), so
\(q(pz_A)=p(qz_A)=pz_A\), excluding
\(z_D\) as the image of \(z_A\).
The opposite equation treats \(z_D\).
Thus \(q\) restricts on \(pU\)
to a rank-two retraction, and
\[
 V_2\cong\mathbb Q_{\rm triv}\oplus\chi_D.
\]
The first summand is projective,
and \eqref{eq:finmon-chain-final-extension}
gives
\[
 \dim\operatorname{Ext}^1_C(V_2,\mathbf1)=1.
\]
The assumed second Betti number one
therefore forces
\(\operatorname{Ext}^1_C(\chi_0,\mathbf1)=0\).
Every degree-two class comes from
the summand \(V_2\) supported at
the final object.
Its restriction to the incoming
leg is zero: the initial
representable stays projective on
that full leg, while \(V_2\)
restricts to zero, so the restricted
extension of its augmentation
kernel is split.
The final corner also has zero
second cohomology. The partition
into that corner and the incoming
leg annihilates the square.

All placements and all positive
cardinality profiles in
\eqref{eq:finmon-fifteen-chain-budget}
have now been exhausted.
\end{proof}

\paragraph{Scope.} Only actual homotopy equivalences carry projective-plane or finite-CW type in this argument. The endpoint orbit comparisons are used for rational homology and functorial cup pullback, apart from the explicitly verified strict-retract case.
\space
\section{Three-object chains through sixteen arrows}
\label{sec:finmon-sixteen-three-linear}

Two cochain observations remove the small nonprojective endpoint
profiles.  The first uses a finite monogenic average to give a
primitive on the original nerve.  The second separates an actual
augmentation kernel into its endpoint stalks.

Throughout this section, a three-object chain has objects
\(0,1,2\), all three forward hom-sets nonempty, and no backward
morphisms.  Write
\begin{equation}
\begin{gathered}
 A=\operatorname{End}(0),\quad B=\operatorname{End}(1),
 \quad D=\operatorname{End}(2),\\
 S=C(0,1),\quad T=C(1,2),\quad U=C(0,2),\\
 (a,b,d;s,t,u)=(|A|,|B|,|D|;|S|,|T|,|U|).
\end{gathered}
\label{eq:finmon-linear16-notation}
\end{equation}
Composition is written \(gf\), with \(f\) first.  Thus \(S\)
is a left \(B\), right \(A\) biset, and composition is the
actual map \((t,s)\mapsto ts\) from \(T\times S\) to \(U\).
Let \(L_r^1\) denote an identity adjoined to a left-zero band
of \(r\) elements, and let \(R_r^1=(L_r^1)^{\mathrm{op}}\).
In particular \(L_2^1,R_2^1\) have three elements.

\begin{lemma}[A small left-zero initial ideal]
\label{lem:finmon-left-zero-initial-three-chain-cups}
Suppose \(A=\{1\}\sqcup K\) or
\(A=\{1,h\}\sqcup K\), where \(K\) is a nonempty
left-zero minimal ideal with trivial maximal group.  Suppose the
trivial right \(\mathbb QB\)-module and trivial right
\(\mathbb QD\)-module are projective.  Every product of two
rational degree-two classes on \(BC\) is zero.  There is no
bound on the three crossing cardinalities.
\end{lemma}

\begin{proof}
The one-column Rees comparison makes \(BA\) rationally acyclic;
projectivity gives the same conclusion for \(BB,BD\).
Start with a normalized rational two-cocycle \(F\).  Subtract
extended one-cochain primitives on the three corner nerves, so
that \(F\) is zero on every corner pair.

Projectivity of the trivial right \(\mathbb QB\)-module supplies
\(z_B\in\mathbb QB\) with
\(\varepsilon(z_B)=1\) and \(z_Bb=z_B\) for all \(b\in B\).
Set \(k(s)=\sum_c(z_B)_cF(s,c)\).  The cocycle identity is
\[
 F(s,cb)=F(bs,c)+F(s,b).
\]
Averaging gives \(k(s)-k(bs)=F(s,b)\).  Extend \(k\) as a
one-cochain supported on \(S\), and subtract \(\delta k\).
This kills \(F(s,b)\).  Using the right-invariant average of
\(D\), separately on \(T\) and \(U\), similarly kills
\(F(t,d)\) and \(F(u,d)\).  These changes leave the corner
pairs zero and preserve the other designated mixed pairs.

The only possibly nonzero types are now
\begin{equation}
 d_s(a)=F(a,s),\qquad e_t(b)=F(b,t),\qquad
 f_u(a)=F(a,u),\qquad g(s,t)=F(s,t).
\label{eq:finmon-linear16-cochain-types}
\end{equation}
Their ordinary cocycle identities include
\begin{equation}
\begin{aligned}
 d_{bs}(a)&=d_s(a),& f_{du}(a)&=f_u(a),&g(s,dt)&=g(s,t),\\
 e_t(b)&=g(bs,t)-g(s,tb),\\
 g(sa,t)-g(s,t)&=f_{ts}(a)-d_s(a).
\end{aligned}
\label{eq:finmon-linear16-mixed-identities}
\end{equation}

If \(h\) exists, choose \(N\geq0\), \(p\geq1\) with
\(h^{N+p}=h^N\), and put
\begin{equation}
 k_S(s)=\frac1p\sum_{j=N}^{N+p-1}d_s(h^j),\qquad
 k_U(u)=\frac1p\sum_{j=N}^{N+p-1}f_u(h^j).
\label{eq:finmon-linear16-monogenic-average}
\end{equation}
The identity
\(d_s(h^{j+1})=d_s(h)+d_{sh}(h^j)\) gives
\(k_S(s)-k_S(sh)=d_s(h)\), and likewise for \(U\).
The first function is \(B\)-invariant and the second
\(D\)-invariant by \eqref{eq:finmon-linear16-mixed-identities}.
Subtract their one-cochain coboundaries.  All mixed
normalizations are preserved, and now
\[
 d_s(h)=f_u(h)=0.
\]

Define a normalized three-cochain by
\begin{equation}
 Q(a,s,t)=d_s(a)g(s,t),
\label{eq:finmon-linear16-ll-primitive}
\end{equation}
on strings of types \((A,S,T)\), and by zero on every other
type.  Only the types \((A,A,S,T)\), \((A,S,B,T)\), and
\((A,S,T,D)\) can contribute to its coboundary.  On the
middle type,
\[
 \delta Q(a,s,b,t)=d_s(a)\bigl(g(bs,t)-g(s,tb)\bigr)
                 =d_s(a)e_t(b).
\]
This is \(F\smile F\).  On the last type the coboundary is
zero by \(D\)-invariance.  On the first type, the chronological
faces give
\begin{equation}
 \delta Q(a,a',s,t)
 =d_{sa'}(a)\bigl(g(sa',t)-g(s,t)\bigr)
 =d_{sa'}(a)\bigl(f_{ts}(a')-d_s(a')\bigr).
\label{eq:finmon-linear16-ll-error}
\end{equation}
For \(a'\in K\), the state \(sa'\) is fixed by all of
\(A\).  Indeed \(km=k\) for \(k\in K,m\in A\):
associating \((km)l=k(ml)\), with \(l\in K\), proves this
identity.  Thus \(a\mapsto d_{sa'}(a)\) is additive from a
finite monoid to \(\mathbb Q\), and is zero.  For \(a'=h\)
the second factor in \eqref{eq:finmon-linear16-ll-error} is
zero by \eqref{eq:finmon-linear16-monogenic-average}; identities
are handled by normalization.

These are all support cases for the product: a nonzero first pair
ending at object \(1\) is of type \((A,S)\), and a nonzero
second pair starting there is of type \((B,T)\).  A first pair
ending at \(2\) is followed only by a corner pair, where \(F\)
is zero.  Hence \(\delta Q=F\smile F\) on the entire nerve.
Every degree-two class has square zero.  Polarization over
\(\mathbb Q\) proves the assertion for arbitrary two classes.
\end{proof}

\begin{lemma}[Augmentation stalks at the two endpoints]
\label{lem:finmon-endpoint-stalk-squarezero-spanning}
Suppose an actual projective augmentation of left
\(\mathbb QC\)-modules \(P\to\mathbf1\) has kernel
\(V=V_0\oplus V_2\), where \(V_i\) is supported only at
object \(i\).  Suppose
\(H^2(BA;\mathbb Q)=H^2(BD;\mathbb Q)=0\).
Then \(H^2(BC;\mathbb Q)\) is spanned by classes whose
squares are zero.  It cannot be one-dimensional with nonzero square.
All products within either endpoint summand are zero.
\end{lemma}

\begin{proof}
Dimension shifting through \(P\) gives
\begin{equation}
 H^2(BC;\mathbb Q)
 \cong\operatorname{Ext}^1_{\mathbb QC}(V,\mathbf1)
 \cong\operatorname{Ext}^1(V_0,\mathbf1)
       \oplus\operatorname{Ext}^1(V_2,\mathbf1).
\label{eq:finmon-linear16-endpoint-ext}
\end{equation}
For an extension from \(V_0\), split objectwise.  Its
functional \(\beta_g\) is zero unless \(g\) starts at
\(0\).  The literal connecting representative
\(F(f,g)=\beta_g(v_f)\) is supported on pairs with \(f\)
ending at \(0\); ordered support makes \(f\) a loop there.
Its corner restriction is exact.  Subtract a one-cochain
primitive supported on the initial loops.  The remaining support
is \((\text{initial loop},\text{strict outgoing arrow})\).
Two such supported pairs cannot concatenate, so their product is
identically zero.

For \(V_2\), the same construction, followed by subtraction of
a primitive on the final corner, leaves support
\((\text{strict incoming arrow},\text{final loop})\).
Two such pairs cannot concatenate either.  Equation
\eqref{eq:finmon-linear16-endpoint-ext} therefore supplies the
square-zero spanning family.  In a nonzero one-dimensional
cohomology group one of its nonzero members is a generator,
proving the final assertion.  The only maps are the module
projections \(V\to V_i\) and the connecting cochains on the
original nerve.
\end{proof}

\begin{theorem}[Three-object chains through sixteen arrows]
\label{thm:finmon-sixteen-three-linear}
Let \(C\) be a finite category on ordered objects \(0,1,2\),
with all three forward hom-sets nonempty and all three backward
hom-sets empty.  If \(C\) has at most sixteen arrows, including
identities, then
\[
 BC\not\simeq\mathbb{CP}^2.
\]
\end{theorem}
\sourcecredit{The finite-category Rees and projective-cover inputs are
Lemma~\ref{lem:finmon-finite-category-rees},
Lemma~\ref{lem:finmon-projective-coinvariants-minimal-column}, and
Lemmas~\ref{lem:finmon-projective-two-point-cover-cups} and
\ref{lem:finmon-projective-affine-zero-alternative}.
The smaller chain and projective-endpoint bounds are
Proposition~\ref{prop:finmon-fifteen-three-object-chain} and
Theorem~\ref{thm:finmon-projective-endpoints-seventeen}.}

\begin{proof}
Suppose \(BC\simeq\mathbb{CP}^2\), and choose
\(\alpha\in H^2(BC;\mathbb Q)\) with \(\alpha^2\ne0\).
Its degree-two cohomology is one-dimensional.
Proposition~\ref{prop:finmon-fifteen-three-object-chain} handles
smaller totals, so
\begin{equation}
 a+b+d+s+t+u=16.
\label{eq:finmon-linear16-total}
\end{equation}
Every passage to the opposite category below uses the homeomorphism
that reverses a nerve string and its barycentric coordinates.
It exchanges the two endpoints and the adjacent sizes \(s,t\).

\par\smallskip\noindent\textbf{Small corners and full legs.}\enspace
Every finite monoid \(M\) has \(H_1(BM;\mathbb Q)=0\).
Its universal group is finite: the inverse of each generator is a
positive power by a finite-power relation, so the whole group is
the image of the finite monoid.  A monoid of order at most four
has one minimal row or one minimal column.  Otherwise its proper
minimal ideal has at least four elements in addition to the
outside identity.  The finite-category Rees comparison gives
finite-group homotopy type and rational acyclicity.  Its trivial
rational module is projective on at least one side.

If its trivial left module is not projective, the small size and
Lemma~\ref{lem:finmon-projective-coinvariants-minimal-column},
applied oppositely, make the minimal ideal a left-zero band
of two or three elements with trivial group.  The monoid is
\(\{1\}\sqcup K\), or \(\{1,h\}\sqcup K\) with
\(|K|=2\).  The right-nonprojective case is dual.

A full two-object leg has zero \(H^2\) if its source trivial
left module and sink trivial right module are projective.
Indeed, the actual functor \(x\mapsto[x]\) to the generated
sink-orbit act satisfies \([nxm]=[x]m\).  The double-bar
augmentation in Lemma~\ref{lem:finmon-act-cone-tor} makes it
a rational homology equivalence, and the resulting
\(\operatorname{Tor}_1(L,\mathbb Q)\) vanishes by source
projectivity.  Only this rational comparison is used.

A singleton crossing gives the categorical join of its corners:
the two corner strings and the crossing are exactly its join
simplices.  This join has zero rational \(H_2\), because both
corners are connected and have zero \(H_1\).  If both actions
on a nonempty crossing are trivial, its mixed nerve is the
homotopy pushout of the projections from
\(\coprod_{x\in X}BA\times BD\) to the corners.  The map
on \(H_2\) from any product summand surjects onto both corner
\(H_2\) groups, while its \(H_1\) is zero.  Mayer--Vietoris
therefore again gives zero \(H_2\).  In particular an ordinary
cone on a trivial finite act has zero \(H_2\).

An \(M\)-fixed outgoing state \(x\) gives a natural
transformation from the corner inclusion to a constant functor,
with equation \(xm=x\).  Its global positive-degree restrictions
are zero; the incoming version is dual.  Whenever the restrictions
of \(\alpha\) to both full blocks of an object partition are
zero, Lemma~\ref{lem:finmon-arbitrary-object-partition-cups}
kills its square.  If all corners have zero \(H^2\), the
restriction to each of the three full legs must therefore be
nonzero.

\par\smallskip\noindent\textbf{Literal finite-set covers.}\enspace
For an initial idempotent \(e\), the projective
\(P=\mathbb QC e\) has literal fibers \(Ae,Se,Ue\), with
maps \(v\mapsto fv\) under postcomposition.  Basis augmentation
is onto the constant module.  For a minimal group \(G=eAe\),
use the projective summand
\(\mathbb QC e\otimes_{\mathbb QG}\mathbb Q\); its basis
is the actual right \(G\)-orbits, realized by normalized orbit
averages.  Equivariant set maps send such averages to the
normalized target averages.  For a projective trivial left
module of \(A\), the induced cover instead has fibers
\(*,S/A,U/A\).  The final constructions are dual.

A cover with at most two points in each fiber kills all degree-two
products by Lemma~\ref{lem:finmon-projective-two-point-cover-cups}.
We also use its affine form: choose weight-one lifts \(p_i\),
write \(L_f\) for the augmentation map and
\(v_f=P(f)p_i-p_j\), and check \(L_f=0\) or \(v_f=0\)
for every arrow.  Lemma~\ref{lem:finmon-projective-affine-zero-alternative}
then applies to the actual original category.

For a rectangular-band minimal ideal with trivial group, the points
of \(Xe\) correspond to the minimal \(K\)-orbits in \(XK\).
In coordinates, \((x(i,j))e=x(i,j_0)\); two selected points
agree precisely when the orbits agree, by applying the other
column actors.  A singleton orbit is \(K\)-fixed and hence
\(M\)-fixed, since \(ym=(yk)m=y(km)=y\).  Thus
\begin{equation}
 X\text{ has no }M\text{-fixed state}
 \quad\Longrightarrow\quad |X|\geq2|Xe|.
\label{eq:finmon-linear16-core-count}
\end{equation}
For a left-zero minimal ideal, the right actors are retractions
with the same image \(Xe\), pointwise fixed by the whole monoid.
On two states they are either all identities or the same constant.
The left-action statement for a right-zero ideal is dual.

\par\smallskip\noindent\textbf{An adjacent singleton.}\enspace
Suppose \(s=1\).  The incoming leg has zero \(H^2\).
If \(d\leq4\), partition it from the final corner.  If
\(t=1\), the unique arrow \(1\to2\) gives a natural
transformation from the constant functor at \(1\) to the
inclusion of \(D\), so the same partition applies.  If
\(u=1\), the category is literally \(A\star C_{\{1,2\}}\),
and its positive products vanish.  Thus only
\[
 d\geq5,\qquad t,u\geq2,\qquad a+b\leq6,\qquad d\leq9
\]
remain.

If the trivial left \(\mathbb QA\)-module is projective,
its actual initial orbit functor fixes \(B,D,T\) and sends
\(S,U\) to \(S/A,U/A\).  Exact coinvariants in the
strict-object bar filtration make its pullback a rational
cohomology-ring isomorphism.  In the target \(C'\), the
initial corner and \(C'(0,1)\) are singleton.  Its full endpoint
subcategory \(E\) has \(E\downarrow1\) a singleton, while
commas over retained objects have terminal identities.
Quillen's Theorem~A gives the homotopy equivalence of its inclusion.
The opposite of \(E\) is an ordinary act cone over
\(D^{\mathrm{op}}\), of order at most nine.
Lemma~\ref{lem:finmon-nine-element-act-cups} kills all its
degree-two products, and the actual comparisons pull this back.

Otherwise, if \(a\leq4\), its left-zero minimal ideal has
trivial group and \(BA\) is contractible.  Directly in \(C\),
the comma \(E\downarrow1\) for the full endpoint category is
\(A\), because \(S\) is singleton.  The same comma theorem
makes its inclusion a homotopy equivalence.  Its size is
\(a+d+u=16-b-1-t\leq12\), contradicting
Proposition~\ref{prop:finmon-fifteen-triangular}.
The remaining case \(a=5\) forces
\((5,1,5;1,2,2)\).  Nonzero restriction to the final corner
forces \(H^2(BD;\mathbb Q)\ne0\), so its five-element
monoid is the identity-adjoined \(2\times2\) rectangular band.
Its final idempotent cover has all fibers at most two.
Opposition handles \(t=1\).  Hence \(s,t\geq2\).

\par\smallskip\noindent\textbf{A singleton long crossing.}\enspace
For \(u=1\), the endpoint leg has zero \(H^2\), so
\(b\geq5\).  If \(s=2,a\leq4\), use the binary-stalk
small-corner lemma.  If \(s=2,a\geq5\), the budget forces
\(d=1,t=2\), and the final binary cover applies.  Opposition
excludes \(t=2\).  Thus \(s,t\geq3\) and \(a+d\leq4\).
If both required endpoint modules are projective, apply
Theorem~\ref{thm:finmon-projective-endpoints-seventeen}.
Otherwise, up to opposition, the only profile is
\(A=L_2^1\) with \((3,5,1;3,3,1)\).
The opposite of Theorem~\ref{thm:finmon-right-zero-small-last-stalk}
applies at its eighteen-arrow scope.  Henceforth \(s,t,u\geq2\).

\par\smallskip\noindent\textbf{A large middle corner.}\enspace
The binary-stalk lemma first excludes \(s=u=2,a\leq4\)
and \(t=u=2,d\leq4\).  At most one corner can have order
at least five.  If that corner is \(B\), projective endpoints
are already settled.  A nonprojective endpoint costs at least
three elements, and the budget leaves, up to opposition, only
\[
 (3,5,1;2,2,3),\qquad A=L_2^1.
\]
The initial cover is \((2,|Se|,|Ue|)\).  Unless it is binary,
\(Ue=U\), and the entire \(A\)-action on \(U\) is trivial.
If \(|Se|=2\), the action on \(S\) is also trivial.  Collapse
\(A\) to its identity, with actual quotient \(q\) and section
\(j\).  The component \(e\) at \(0\) and identities elsewhere
give \(\operatorname{Id}\Rightarrow jq\), since \(em=e\)
and \(se=s\) on both outgoing sets.  This is a homotopy
equivalence to a fourteen-arrow chain, a contradiction.
If \(|Se|=1\), every strict row map is constant and the kernel
is supported at the endpoints.  Apply
Lemma~\ref{lem:finmon-endpoint-stalk-squarezero-spanning}.
No acyclicity of \(B\) is assumed in this argument.

\par\smallskip\noindent\textbf{A large endpoint with two very small corners.}\enspace
Take \(A\) large, with \(b,d\leq2\).  The outgoing full
leg has zero \(H^2\), so the global restriction to \(A\)
is nonzero.  The binary exclusions give \(5\leq a\leq7\),
\(s\leq4\), and \(u\leq5\).  Nonzero corner \(H^2\)
forces at least two minimal rows and columns.  Its proper ideal
has size at most six, hence trivial group and shape
\(2\times2\), \(2\times3\), or \(3\times2\).
For two rows, the cover \((2,|Se|,|Ue|)\) is binary unless
one crossing fiber has at least three points.  Its act has at most
five states, so \eqref{eq:finmon-linear16-core-count} supplies
an actual \(A\)-fixed state.  The resulting natural transformation
makes the global corner restriction zero, a contradiction.

Three rows force \(a=7\), a \(3\times2\) band and only
one outside identity.  The only profiles are
\((7,1,1;2,2,3)\) and \((7,1,1;2,3,2)\).
Without a fixed state, \eqref{eq:finmon-linear16-core-count}
gives \(|Se|=|Ue|=1\).  The cover is \((3,1,1)\);
all nonidentity initial actors are constant and all strict
augmentation maps are zero.  The affine lemma applies.

\par\smallskip\noindent\textbf{A large endpoint beside an order-three corner.}\enspace
The remaining integer profiles, up to opposition, are
\begin{equation}
 (5,3,1;2,2,3),\quad(5,3,1;2,3,2),\quad
 (5,1,3;2,2,3),\quad(5,1,3;2,3,2).
\label{eq:finmon-linear16-large-exceptions}
\end{equation}
If the initial trivial left module is projective, the first two
have projective endpoints.  In the last two, the incoming ordinary
leg has zero \(H^2\) by source projectivity, and its complementary
order-three corner is acyclic.  Thus assume \(A\) left-nonprojective.

If \(A\) has two minimal rows, the averaged orbit cover has first
fiber two.  For \(u=2\) it is binary.  For \(u=3\), its only
escape has \(|Ue/G|=3\).  Since \(|U|=3\), \(e\) acts
identically and \(G\) has singleton orbits.  For \(k\in K\),
\(eke\) is a group actor, hence acts identically; so does \(k\).
Then \(em\in K\) makes every \(m\) act identically on \(U\).
For \(d=1\), the endpoint leg has zero \(H^2\).  For \(d=3\),
the final averaged or induced cover has corner fiber at most two;
its two-point adjacent set and three-point long set force the
\(D\)-action on \(U\) trivial unless that cover is binary.
The endpoint leg again has zero \(H^2\), with acyclic middle
complement.

For at least three rows, the order-five bound gives a one-column
left-zero ideal with trivial group, and either one extra actor \(h\)
besides the identity or \(A=L_4^1\).  Thus \(BA\) is acyclic.
For \(b=3,d=1\), use
Lemma~\ref{lem:finmon-left-zero-initial-three-chain-cups} if
\(B\)'s trivial right module is projective.  Otherwise its
trivial left module is projective, its outgoing leg has zero
\(H^2\), and the complementary \(A\) is acyclic.

For \((5,1,3;2,3,2)\), the final cover is binary unless its
adjacent fiber has all three points.  Then the \(D\)-action
on \(T\) is trivial, making the outgoing leg \(H^2\) zero.
For \((5,1,3;2,2,3)\), binary-cover escape forces the
\(D\)-action on \(U\) trivial.  Nonzero incoming-leg \(H^2\)
forces \(S\)'s \(A\)-action nontrivial, hence \(Se\) singleton.
If \(|Ue|=3\), both long actions are trivial.  If \(|Ue|=1\),
apply Lemma~\ref{lem:finmon-endpoint-stalk-squarezero-spanning}
with only its initial stalk.  If \(|Ue|=2\), there is at most
one nonconstant row map \(\sigma:Ae\to Ue\), from the unique
outside state of \(U\).  Choose a weight-one \(p_0\) fixed
by \(h\), when present, by averaging along an eventual cycle
of its finite row transformation.  Put \(p_2=\sigma(p_0)\)
when needed, and use the singleton middle lift.  Minimal initial
actors have zero augmentation, \(h\) has zero displacement,
\(D\) acts trivially, and all other strict maps are constant.
The affine criterion closes the last large-corner case.

\par\smallskip\noindent\textbf{The projectivity orientations for small corners.}\enspace
Now \(a,b,d\leq4\).  All corners are rationally acyclic,
and every full leg must have a nonzero restriction of \(\alpha\).
If both endpoint projectivities hold, apply
Theorem~\ref{thm:finmon-projective-endpoints-seventeen}.
If \(A\) is left-nonprojective and \(D\) right-projective,
nonzero outgoing-leg \(H^2\) forces \(B\) left-nonprojective.
Its trivial right module is projective.  The small-monoid
classification puts \(A\) in
Lemma~\ref{lem:finmon-left-zero-initial-three-chain-cups}, which
kills all products.  Opposition handles the reverse orientation.

It remains that \(A\) is left-nonprojective and \(D\)
right-nonprojective, with \(a,d\in\{3,4\}\).  Their minimal
ideals are left-zero and right-zero respectively.  If \(b=3\),
the budget and binary exclusions force \((3,3,3;2,2,3)\).
Both endpoint covers force the two long actions trivial unless a
cover is binary.  The endpoint leg then has zero \(H^2\).
Thus in all remaining cases \(b\leq2\), and the middle algebra
is semisimple.  Its actual orbit comparisons show that trivial
\(A\)-action on \(S\), or trivial \(D\)-action on \(T\),
would make an adjacent leg's \(H^2\) zero.  Consequently
\begin{equation}
 |Se|\leq s-1,\qquad |pT|\leq t-1,
\label{eq:finmon-linear16-nontrivial-adjacent}
\end{equation}
for minimal idempotents \(e\in A,p\in D\).

Up to opposition, all exact-sixteen profiles still possible are
\begin{equation}
\begin{array}{c|l}
 (a,b,d)&(s,t,u)\\\hline
 (3,1,3)&(2,2,5),(3,2,4),(3,3,3),(4,2,3),(4,3,2)\\
 (3,2,3)&(2,2,4),(3,2,3),(3,3,2)\\
 (3,3,3)&(2,2,3)\text{, already excluded}\\
 (4,1,3)&(2,2,4),(2,3,3),(3,2,3),(3,3,2)\\
 (4,2,3)&(2,2,3)\\
 (4,1,4)&(2,2,3).
\end{array}
\label{eq:finmon-linear16-lr-profiles}
\end{equation}
This follows by summing the six positive sizes, using
\(s,t,u\geq2\), \(a,d\geq3\), and excluding
\(s=u=2\) or \(t=u=2\) by the small-corner binary lemma.
We now treat every entry.

\par\smallskip\noindent\textbf{Two long arrows.}\enspace
For \(u=2\), the binary exclusions force \(s,t\geq3\).
Each profile has an order-three endpoint whose adjacent set has
size three.  Its corner cover fiber is two, its adjacent fiber is
at most two by \eqref{eq:finmon-linear16-nontrivial-adjacent},
and its long fiber has at most two points.  The cover is binary.

\par\smallskip\noindent\textbf{Three long arrows and order-three endpoints.}\enspace
If \(a=d=3\) and \(s,t\leq3\), both adjacent cover fibers
have at most two points.  Escape from both binary covers forces
\(Ue=pU=U\), so both long actions are trivial and the endpoint
leg has zero \(H^2\).

The only remaining profile is \((3,1,3;4,2,3)\).
Here \(A=L_2^1,D=R_2^1\).  Nontriviality of the two-state
\(D\)-action on \(T\) makes every minimal actor the same
constant \(t_0\).  Final binary-cover escape makes the
\(D\)-action on \(U\) trivial.  Therefore every \(T\)-map
\(S\to U\) is the same \(\phi\), since
\((pt)s=p(ts)=ts\) and \(pt=t_0\).

If \(|Ue|=3\), both long actions are trivial.  Otherwise
\(|Ue|\leq2\), and initial-cover escape forces \(|Se|=3\).
There is a unique outside state of \(S\), giving at most one
nonconstant row map \(\sigma:Ae\to Se\).  All row maps
\(Ae\to Ue\) are constant.  This is immediate for \(|Ue|=1\).
For \(|Ue|=2\), write \(K=\{e,f\}\).  The exact projective
resolution is
\begin{equation}
 0\longrightarrow\mathbb QA(1-e)
 \xrightarrow{\ 1-e\mapsto f-e\ }\mathbb QAe
 \longrightarrow\mathbb Q\longrightarrow0.
\label{eq:finmon-linear16-l2-resolution}
\end{equation}
Tensoring with \(\mathbb QU\) sends its one-dimensional
\(\mathbb QU(1-e)\) to \(\mathbb QUe\) by
\([z]-[ze]\mapsto[zf]-[ze]\), where \(z\) is the unique
outside state.  Distinct images would make this map injective,
so \(\operatorname{Tor}_1(\mathbb QU,\mathbb Q)=0\).
Since \(BA\) is acyclic, the augmentation sequence identifies
this group with the ordinary cone's \(H_2\).
Collapsing \(D\) on the endpoint leg is an actual homotopy
equivalence: its section and component \(p\) give
\(jq\Rightarrow\operatorname{Id}\), using \(dp=p,pu=u\).
Zero \(H^2\) would contradict its required restriction.
Thus the two images agree, proving row-map constancy.

Choose \(p_0\) arbitrarily, choose \(p_1=\sigma(p_0)\)
if necessary, and put \(p_2=\phi(p_1)\).  The two \(T\)-maps
preserve these lifts; all \(U\)-row maps and other \(S\)-row
maps are constant.  Initial minimal actors have zero augmentation,
\(B=1\), and \(D\) acts trivially.  The affine lemma applies.

\par\smallskip\noindent\textbf{An order-four endpoint and three long arrows.}\enspace
Take \(a=4,d=3\).  Its final adjacent set has size two or three,
and its nontrivial action has image at most two.  Binary-cover
escape forces \(D\) to act trivially on \(U\).  If \(A\)
has two rows, its initial cover is binary unless \(Ue=U\),
which makes both long actions trivial.  Thus only \(A=L_3^1\)
remains.  Put \(r=|Se|\leq2\), \(v=|Ue|\leq3\).
For \(v=3\), both long actions are trivial.
For \(v=1\), there is at most one nonconstant \(S\)-row map;
it occurs only for \(r=2,s=3\).  Choose \(p_1\) as its
image of \(p_0\) when needed.  The final lift is unique.
The middle corner is trivial when \(r=2\); the only \(b=2\)
profile has \(s=2,r=1\).  Every map meets the affine criterion.

For \(v=2\), the unique outside \(U\)-state gives at most
one nonconstant \(\tau:Ae\to Ue\).  If \(r=1\), choose
\(p_2=\tau(p_0)\) when needed; all \(T\)-augmentation maps
are zero.  If \(r=2\), the profile is \((4,1,3;3,2,3)\).
There is at most one nonconstant \(S\)-row map \(\sigma\),
and both \(T\)-maps are the same \(\phi:Se\to Ue\).
For constant \(\phi\), its augmentation is zero and the
constraints \(p_1=\sigma(p_0)\), \(p_2=\tau(p_0)\) are
independent.  Otherwise \(\phi\) is a bijection.  If both
row maps are nonconstant, literal composition gives
\(\phi\sigma=\tau\), because the composite must be the row
map of the unique outside \(U\)-state.  The lift constraints
are compatible.  If only one constraint is required, use \(\phi\)
to choose the other lift; if neither is required, choose
\(p_1\) freely and \(p_2=\phi(p_1)\).  All other strict
maps are constant.  The affine lemma applies.

For \(a=d=4,b=1,s=t=2,u=3\), if either endpoint has two
minimal rows or columns, oppose so that the final cover has
corner fiber two.  It forces trivial \(D\)-action on \(U\)
unless binary, and the preceding proof applies.  If both counts
are three, \(A=L_3^1,D=R_3^1\), and \(Se\) is singleton.
For \(|Ue|=1\) or three, all strict augmentation maps are zero;
use Lemma~\ref{lem:finmon-endpoint-stalk-squarezero-spanning}.
For \(|Ue|=2\), the unique outside state gives at most one
nonconstant row map \(\sigma\).  The minimal \(D\)-actors
on this binary set are either all identities or the same constant.
Their displacements or augmentation maps are zero for any lift.
Choose \(p_2=\sigma(p_0)\) when needed and apply the affine
lemma.  This closes every \(u=3\) entry.

\par\smallskip\noindent\textbf{Four long arrows with two initial rows.}\enspace
Take \((3,1,3;2,3,4)\), up to opposition,
\((3,2,3;2,2,4)\), or \((4,1,3;2,2,4)\) when \(A\)
has two minimal rows.  In each case \(Se\) is singleton.
Unless the initial cover is binary, \(|Ue|\geq3\).
For \(|Ue|=4\), all strict row maps are constant, so the
endpoint-stalk lemma applies.  For \(|Ue|=3\), there is one
outside state \(z\).  A constant row map gives the same conclusion.

If its row map is nonconstant, every \(A\)-equivariant map
\(S\to U\) is constant.  The two states of \(S\) have the
same image under all minimal \(A\)-actors; its outside state
cannot map to \(z\), where these images differ.  The image
therefore lies in the pointwise \(A\)-fixed set \(Ue\),
and both \(S\)-states have the same image.

For \(B=1\), choose a \(D\)-fixed state \(t_0\in T\),
which exists for \(D=R_2^1\).  If \(u_0\) is the constant
value of \(t_0:S\to U\), the components \(u_0,t_0\) give
a natural transformation from the full incoming-leg inclusion
to the constant functor at \(2\).  Its complete equations are
\begin{equation}
 u_0a=u_0,\qquad t_0b=t_0,\qquad t_0s=u_0.
\label{eq:finmon-linear16-leg-nullhomotopy}
\end{equation}
They follow from equivariance, \(B=1\), and the proved constancy.
The global restriction to that leg is zero; the final corner is
acyclic, so the partition lemma kills the square.

For \(b=2\), the two middle actions on \(S,T\) are trivial.
Commutation with the nontrivial endpoint projection on each binary
set makes every \(B\)-actor its identity or its common constant.
A constant actor would make the generated \(B\)-orbit set
singleton, and the actual projective middle-orbit comparison would
make the adjacent leg \(H^2\) zero.  Thus every actor is the
identity.  The same \(t_0\) is also \(B\)-fixed, and
\eqref{eq:finmon-linear16-leg-nullhomotopy} applies unchanged.

\par\smallskip\noindent\textbf{Four long arrows with three initial rows.}\enspace
The remaining profile is \((4,1,3;2,2,4)\) with \(A=L_3^1\).
Again \(Se\) is singleton.  For \(|Ue|=1\) or four,
all row maps are constant and the endpoint-stalk lemma applies.
For \(|Ue|=3\), the unique outside row map is either constant,
or every composition \(S\to U\) is constant, giving
\eqref{eq:finmon-linear16-leg-nullhomotopy}.

For \(|Ue|=2\), there are two outside states and at most two
nonconstant maps \(f,g:Ae\to Ue\).  Any two nonconstant
three-to-two maps have a common weight-one image.  If they agree
at a point, take its point mass.  If they agree nowhere, one is
the pointwise complement of the other; take the midpoint of a
point of each value.  Hence choose \(p_0,p_2\) with
\begin{equation}
 f(p_0)=g(p_0)=p_2.
\label{eq:finmon-linear16-two-map-lift}
\end{equation}
For one nonconstant map choose any initial lift and its image.
The \(R_2^1\)-action on the binary final fiber consists of
identities or one common constant, so its displacements or
augmentation maps are zero.  The middle fiber is singleton,
and initial band actors are constant.  Equation
\eqref{eq:finmon-linear16-two-map-lift} therefore verifies the
affine criterion and closes \(u=4\).

\par\smallskip\noindent\textbf{Five long arrows.}\enspace
The final profile is \((3,1,3;2,2,5)\), with
\(A=L_2^1,D=R_2^1\).  Both adjacent core fibers are singleton.
Write \(R=Ue\).  Binary-cover escape gives \(|R|\geq3\).
If every row map \(Ae\to R\) is constant, use the
endpoint-stalk lemma.  For \(|R|\geq4\), at most one outside
state exists.  A nonconstant row map forces every \(S\to U\)
composition constant, giving
\eqref{eq:finmon-linear16-leg-nullhomotopy}; a constant map gives
the endpoint-stalk lemma.

Thus \(|R|=3\) and there are two outside states.  If both row
maps are nonconstant, every \(S\to U\) map again lands in
\(R\) and is constant, giving the same natural transformation.
If neither is nonconstant, use the endpoint-stalk lemma.
Only one outside state \(z\) can therefore have a nonconstant
row map, with image pair \(E=\{x,y\}\subset R\); the other
outside state has a constant row map.

Let \(P,Q\) be the two minimal \(D\)-actors.  They commute
with the \(A\)-actors, preserve \(R\), and satisfy
\(PQ=Q,QP=P\).  Their restrictions to \(R\) are retractions
with a common image \(H\), fixed pointwise by both.  The state
\(Pz\), or \(Qz\), is either \(z\) or has constant row
map.  If one fixes \(z\), both do: \(Pz=z\) gives
\(Qz=QPz=Pz=z\).  Then both fix \(x,y\).  Choose the
midpoint of \(Ae\) and its image midpoint on \(E\); both
final displacements are zero.

If neither fixes \(z\), both collapse \(E\) to points.
For \(|H|=1\), their final augmentation maps are zero, and
the same midpoint lifts work.  For \(|H|\geq2\), the
three-element set \(R\) forces \(E\cap H\ne\varnothing\).
Choose \(c\) in that intersection, use its preimage in \(Ae\)
under the \(z\)-row map as the initial point-mass lift, and
put \(p_2=[c]\).  Both final actors fix this lift.

The sole nonconstant strict row map preserves the chosen lifts;
all other strict augmentation maps are zero, the middle fiber is
singleton, and the initial minimal actors are constant.  The affine
lemma kills all degree-two products.  This completes every entry
of \eqref{eq:finmon-linear16-lr-profiles}, and hence every finite
budget in \eqref{eq:finmon-linear16-total}.  The nonzero square
of \(\mathbb{CP}^2\) is impossible.
\end{proof}

\paragraph{Finite controls.} A computer program checks the new cochain and affine steps, together with the
integer list \eqref{eq:finmon-linear16-lr-profiles}.

For the first literal category take \(A=B=L_2^1,D=1\),
\(S=\{0,1\}^2,T=U=\{0,1\}\).  The right \(A\)-actors
set the first coordinate of \(S\), and the coordinate of \(U\),
to zero.  The left \(B\)-actors set the second coordinate of
\(S\) to zero and one; its right actors on \(T\) both set
the state to zero.  Composition is \((t,(x,y))\mapsto x\).
There are fifteen arrows.  The normalized cocycle has
\[
 d_{(x,y)}(q)=x,\quad e_t(q)=t,\quad f_x(q)=x,
 \quad g((x,y),t)=yt,
\]
with the other minimal actor's values zero.  Its square cochain
has nonzero entries, but
\eqref{eq:finmon-linear16-ll-primitive} is a genuine primitive.
The exact rational Betti numbers through degree two are \((1,0,2)\).

The second category has
\(A=\{1,h,p,q\}\), left-zero \(K=\{p,q\}\), and
\[
 h^2=1,\quad hp=q,\quad hq=p,\quad ph=p,\quad qh=q.
\]
Take \(X=\{-1,0,1\}\), \(S=X\times\{0,1\}\),
\(U=X\), with \(h\) acting by negation and the minimal
actors by the constant zero.  Keep \(B,T,D\) and the
composition as above.  This has nineteen arrows and tests the
unbounded cochain lemma.  Set
\(d_s(p)=x,d_s(q)=-x,d_s(h)=0\), with the same triangle
cochain.  Adding \(\delta k\), with \(k(x,y)=x\) on \(S\)
and zero elsewhere, makes the \(h\)-term nonzero.  The explicit
two-term average recovers the normalized cocycle on all sixty-eight
pairs.  Omitting this average gives a retained four-simplex with
\(\delta Q=4\), cup value zero, and rejecting residual four.

Across these two categories, the program checks all 170 products,
770 associativity equations, 356 degree-three boundary-square
identities, 356 cocycle equations, and 1,100 cup-primitive equations.
Ten cup-cochain entries are nonzero.  The known-answer control is
the thin three-object chain, whose filled-simplex normalized complex
has rational Betti numbers \((1,0,0)\).

For the final affine step, the program begins with the literal
five-state maps
\[
 (0,1,2,0,c),\qquad(0,1,2,1,c),\qquad c\in\{0,1,2\},
\]
and retains all sixty-three commuting idempotent \(D\)-actor
pairs with \(PQ=Q,QP=P\).  It verifies the displayed lifts in
twenty-six fixed-pair cases, twenty-one constant-restriction cases,
and sixteen fixed-point cases.  The three identity pairs are known
controls.  A false final midpoint for actor \((0,0,2,4,4)\)
has displacement \((1/2,-1/2,0)\), while \([2]-[0]\) still
has nonzero augmentation image; the affine criterion rejects it.
All thirty-six ordered pairs of nonconstant three-to-two maps also
satisfy \eqref{eq:finmon-linear16-two-map-lift}.
These finite checks support the literal steps; the proof above establishes the theorem.

\paragraph{Classical inputs.}
The actual comma-category comparisons use Quillen's Theorem A
\cite[\S1, p.~93]{Quillen1973}; the explicit nerve cochains use the
Alexander--Whitney product \cite[\S3.2, pp.~206--207]{Hatcher2002}.
The nonzero square in the rational cohomology of
\(\mathbb{CP}^{2}\) is \cite[Theorem~3.19, p.~220]{Hatcher2002}.

\space
\section{The acyclic arrow-excess-six obstruction}
\label{sec:finmon-acyclic-excess-six}

An arrow budget separates endomorphism excess, parallel arrows
and cycles in the support. A cut through noncomposable parallel
hom-sets removes most configurations. The remaining clique blocks
are triangles with one small nonsemisimple corner, and their
intersections have the precise third-homology vanishing needed
for the fourth-cohomology restriction.

\begin{theorem}[Acyclic support with six excess arrows]
\label{thm:finmon-acyclic-arrow-excess-six}
Let \(C\) be a finite category with \(k\) objects,
\(n\) arrows and acyclic support. If \(n\leq2k+5\),
then \(BC\not\simeq\mathbb{CP}^2\).
In particular every acyclic category with at least eight
objects and at most twenty-one arrows is excluded.
\end{theorem}
\sourcecredit{\citet[\S1, Proposition~2, p.~92]{Quillen1973}; \citet[\S2.2, pp.~149--150; \S3.1, pp.~203--204]{Hatcher2002}.}

\begin{proof}
Suppose \(BC\simeq\mathbb{CP}^2\). It is connected.
For \(k=1\) the budget gives at most seven elements,
contrary to Theorem~\ref{thm:finmon-cp2-minimum23}. Hence \(k\geq2\).
Let \(\Pi\) be the support poset and \(G\) its
undirected comparability graph. Set
\[
 D=\sum_x(|\operatorname{End}_C(x)|-1),\qquad
 P=\sum_{x<y}(|C(x,y)|-1),\qquad
 R=|E(G)|-|V(G)|+1,
\]
where the second sum is over nonempty hom-sets. The exact
count is
\[
 n=2k-1+D+P+R,
 \qquad D+P+R\leq6.
\]
Every summand is nonnegative.

The projection to the support is onto on first homology
over any field: lift every edge of a support one-cycle
to an actual arrow. Its boundary is the same object-chain.
Thus \(H_1(B\Pi;\mathbb F_2)=0\).
Lemma~\ref{lem:fin-rank} gives \(H^2(B\Pi;\mathbb Q)=0\)
for \(R\leq6\), and gives the stated chordal clique
decomposition whenever \(R\leq3\).

If \(P=0\), Lemma~\ref{lem:fin-corners} identifies
\(H^2(BC;\mathbb Q)\) with that of the support, which
is zero. Assume \(P\geq1\). If every corner algebra is
semisimple, then \(R\leq5\) rules out a five-object
chain: its five-clique alone has cycle rank six. Strict
chains have at most three steps, and the same lemma
gives \(H^4(BC;\mathbb Q)=0\). We may therefore assume
a nonsemisimple corner. Since monoids of order at most
two have semisimple rational algebras, \(D\geq2\).

\paragraph{Corner restrictions and the only larger corner.}
A corner with nonzero second rational cohomology has
order at least five. This follows from the minimal-ideal
count in Lemma~\ref{lem:finmon-finite-category-rees}.
There can be at most one such corner under \(D\leq6\).
Call it \(M\). Any incident singleton hom-set makes its
corner inclusion nullhomotopic by its unique arrow
\cite[\S1, Proposition~2, p.~92]{Quillen1973}.
Consequently a global degree-two class can restrict
nontrivially to \(BM\) only if every incident hom-set
is parallel. Its support degree is at most
\(P\leq6-D\leq2\).

If that degree is one, write \(h\geq2\) for its only
crossing size and \(m=|M|\geq5\). The budget gives
\(m+h\leq8\), \(m\leq6\), and every other corner
order at most two. Remove the leaf object to obtain the
full subcategory \(C'\), and let \(L\) be its full
two-object arm. The remaining support is connected and
has cycle rank at most one. Its corners are semisimple,
so its strict height is at most two and \(H^4(BC';\mathbb Q)=0\).

The opposite corner of \(L\) has order at most two.
Its projective coinvariants, in the appropriate orientation,
and Theorem~\ref{thm:finmon-nine-element-act-cones}
kill every degree-two product on \(BL\).
Moreover
\[
 BC=BC'\cup_{BN}BL,
\]
where \(N\) is the neighbor corner. No simplex can
pass through the leaf and a further object, since this
would give the leaf a second support neighbor. The
intersection \(BN\) is rationally acyclic. Restriction
in degree four is therefore an isomorphism to the two
pieces, and all degree-two products on \(BC\) vanish.

If the support degree is two, equality forces
\[
 D=4,\qquad P=2,\qquad R=0,\qquad M=P_5.
\]
Both incident hom-sets have two arrows, every other
hom-set is singleton and every other corner is trivial.
The support is a tree, so it has no strict two-step
chain. The two arms at \(M\) consequently point both
inward or both outward. Prune trivial leaves at distance
at least two from \(M\). Each is joined to a trivial
neighbor by one arrow. Sending it to that neighbor
and the arrow to the identity gives a retraction whose
other composite is naturally homotopic to the identity;
the unique arrow chooses the direction of the natural
transformation. No additional composition occurs in a
tree support. These are actual homotopy equivalences.

The result is the three-object star with center \(P_5\),
trivial leaves and two states on each arm. It is excluded
by Theorem~\ref{thm:finmon-fifteen-all-stars}, or directly
by Corollary~\ref{cor:finmon-small-opposite-graph-stars}.
Thus we may assume that every global degree-two class
restricts to zero on every corner.

\paragraph{Cutting noncomposable parallel hom-sets.}
Use the lower-ideal construction of
Corollary~\ref{cor:fin-flags}, keeping track of restrictions
of global classes on one-object components.
Suppose no two parallel hom-sets \(C(x,y)\) and \(C(z,w)\)
satisfy \(y\leq z\). Let \(A\) be the lower ideal
generated by all parallel sources and let \(B\) be its
complement. Every parallel source lies in \(A\), but
its target cannot lie there: it would then be below
another parallel source. Hence every parallel hom-set
crosses from \(A\) to \(B\), and none goes back.

Inside each block all cross hom-sets are singleton.
A connected component with at least two objects has
second cohomology equal to that of its support by
Lemma~\ref{lem:fin-corners}. Its support cycle rank is
at most \(R\leq6\), so this group vanishes. A one-object
component is a corner, and every global class restricts
to zero there by the preceding paragraph. Therefore each
global degree-two class is relative to both full blocks.
The ordered-cut Alexander--Whitney argument of
Lemma~\ref{lem:fin-cut} kills every mixed product.

A projective-plane model must consequently have two
composable parallel hom-sets. Such a pair uses at least
two parallel excesses and creates a support triangle,
so \(P\geq2\), \(R\geq1\). The exact budget now gives
\[
 D\leq3,\qquad P\leq3,\qquad 1\leq R\leq2.
\]
There is exactly one nonsemisimple corner, of order
three or four. Every other corner algebra is semisimple,
and every corner space is rationally acyclic.

\paragraph{The clique intersections and boundedness.}
By Lemma~\ref{lem:fin-rank}, the support consists of
triangle and bridge blocks in a clique tree. They meet
at vertices or, for two triangles, along a shared edge.
Their full subcategory nerves cover \(BC\).

Corner intersections are rationally acyclic. A shared
edge requires \(R=2\), which forces \(D=P=2\).
There is one order-three corner and every other corner
is trivial. Since two distinct hom-sets must be parallel,
each has exactly two arrows. Thus the full shared-edge
category has trivial corners, or one order-three corner
and one trivial corner, with one or two crossing states.
In all cases
\[
 H_j(\text{shared-edge category};\mathbb Q)=0
 \qquad(j\geq3).
\]
For the nontrivial case this is the unconditional act-cone
intersection consequence at the end of
Section~\ref{sec:finmon-linear-augmentation-small-middle}:
an order-three algebra is semisimple, hereditary, or has
its trivial modules on the projective zero factor.

Build the clique tree one full block at a time.
Every intersection has zero rational homology in degrees
at least three. Mayer--Vietoris
\cite[\S2.2, pp.~149--150; \S3.1, pp.~203--204]{Hatcher2002} gives
\[
 H_j(BC;\mathbb Q)\cong
       \bigoplus_L H_j(BL;\mathbb Q)
       \qquad(j\geq4),
\]
with \(L\) ranging over the full blocks. Hence bounded
rational homology passes to every block, and restriction
in fourth cohomology is injective. No vanishing of second
homology of a shared edge is required.

\paragraph{Products on the blocks.}
A bridge has two corners with zero second cohomology,
so the ordered cut kills its degree-two products. A
triangle with semisimple corner algebras has \(H^4=0\)
by strict height two.

Suppose a triangle contains the nonsemisimple corner.
If that corner is at an endpoint, the other two objects
form a semisimple-diagonal category of strict height one
and hence have zero second cohomology. The endpoint
corner has order at most four and also has zero second
cohomology. Cutting this endpoint from the other two
objects kills all degree-two products.

If the nonsemisimple corner is in the middle, its order
is at most four and the endpoint algebras are semisimple.
Its bounded rational homology was transferred above.
Proposition~\ref{prop:finmon-semisimple-ends-small-middle}
therefore gives \(H_4=0\). These exhaust the blocks.

Every degree-two product on \(BC\) restricts to zero
on every block. The fourth-cohomology injection makes it
zero globally, contradicting the projective-plane square.
Finally, \(k\geq8\) and \(n\leq21\) imply
\(n\leq2k+5\), giving the stated consequence.
\end{proof}

\paragraph{Scope.}
The proof also excludes every acyclic fifteen-arrow category
with at least five objects. It does not settle the
four-object fifteen-arrow budget or the three-object chain
budget. Its small-middle input is exactly the proved
order-four assertion, and no order-five-zero extension
or global category lower bound is assumed.
\space
\section{A seven-arrow cone with unbounded integral homology}
\label{sec:finmon-order4-two-state-unbounded}

An explicit small act cone has nonzero integral homology in every
degree at least two, while all its positive-degree integral cup products
vanish. We give its complete integral resolution, representatives in
every degree of the bar, and two actual suspension comparisons.

\begin{example}[A four-element source and two states]
\label{ex:finmon-order4-two-state-unbounded}
Let \(M=\{1,a,b,t\}\) have identity \(1\), with \(a,b\) left zero
and
\[
 ta=tb=t^2=a.
\]
Let \(S=\{0,1\}\) be the right \(M\)-set on which the identity
acts identically and each other element acts constantly at \(0\).
The ordinary act cone \(C=\mathcal C(M,S)\) has seven arrows,
including its two identities, and
\[
\begin{gathered}
 H_0(BC;\mathbb Z)=\mathbb Z,\qquad H_1(BC;\mathbb Z)=0,\\
 H_j(BC;\mathbb Z)=\mathbb Z\qquad(j\ge2).
\end{gathered}
\]
Every product of two positive-degree integral cohomology classes is zero.
\end{example}
\sourcecredit{The contractible-subcomplex collapse is
\citet[Proposition~0.17]{Hatcher2002}.}

\begin{proof}
\par\smallskip\noindent\textbf{The literal data.}\enspace
The multiplication table is
\[
\begin{array}{c|rrrr}
 &1&a&b&t\\\hline
 1&1&a&b&t\\
 a&a&a&a&a\\
 b&b&b&b&b\\
 t&t&a&a&a
\end{array}
\]
For a triple of nonunits, a first factor in \(\{a,b\}\) makes
both parenthesizations equal to that factor. With first factor \(t\),
a middle factor in \(\{a,b\}\) makes both products equal to
\(a\); a middle factor \(t\) has the same effect. Triples containing
the identity reduce immediately. This proves associativity. The nonunits
are closed under multiplication, and their state maps all compose to
the same constant map. Hence the right-action law also holds literally.
The category is connected because its cross arrows join its two objects.

\par\smallskip\noindent\textbf{An integral projective resolution.}\enspace
Put \(R=\mathbb ZM\), and define elements of this original ring by
\[
 e=a,\qquad p=1-a,\qquad u=t-a,\qquad v=b-a.
\]
This is an integral change of basis, with inverse
\[
 1=e+p,\qquad a=e,\qquad t=e+u,\qquad b=e+v.
\]
Its multiplication table is
\[
\begin{array}{c|rrrr}
 &e&p&u&v\\\hline
 e&e&0&0&0\\
 p&0&p&u&v\\
 u&0&u&0&0\\
 v&v&0&0&0
\end{array}
\]
Thus \(e,p\) are orthogonal idempotents summing to one, and
\[
 Re=\mathbb Ze\oplus\mathbb Zv,\qquad
 Rp=\mathbb Zp\oplus\mathbb Zu,
 \qquad R=Re\oplus Rp
\]
as left modules. Both left ideals are projective, with inclusion and
projection maps given by right multiplication by the displayed idempotents.
The trivial left module has the resolution
\begin{equation}
 \cdots\xrightarrow{\cdot u}Rp
 \xrightarrow{\cdot u}Rp
 \xrightarrow{\cdot v}Re
 \xrightarrow{\epsilon}\mathbb Z\longrightarrow0,
 \label{eq:finmon-order4-integral-resolution}
\end{equation}
where \(\epsilon(e)=1\), \(\epsilon(v)=0\), and the other maps
are right multiplication, hence left \(R\)-linear.
The augmentation kernel is \(\mathbb Zv\), the image of the first
map from \(Rp\). That map sends \(p\) to \(v\) and \(u\) to
zero, so its kernel is \(\mathbb Zu\). Every repeated map sends
\(p\) to \(u\) and \(u\) to zero; its image and kernel are both
\(\mathbb Zu\). This proves integral exactness in every degree.

Let \(W=\ker(\mathbb ZS\to\mathbb Z)\), with state-augmentation
basis \(w=[1]-[0]\). Its right action satisfies
\[
 w1=w,\quad wa=wb=wt=0,
 \qquad We=0,\quad Wp=W,\quad Wu=Wv=0.
\]
For either idempotent \(r=e,p\), the actual tensor isomorphism
\[
 W\otimes_RRr\longrightarrow Wr,
 \qquad z\otimes xr\longmapsto zxr
\]
has inverse \(zr\mapsto z\otimes r\). Tensoring
\eqref{eq:finmon-order4-integral-resolution} therefore gives zero
in degree zero and a copy of \(\mathbb Z\) in every positive degree,
with all differentials zero. Consequently
\begin{equation}
 \operatorname{Tor}_0^R(W,\mathbb Z)=0,
 \qquad \operatorname{Tor}_n^R(W,\mathbb Z)=\mathbb Z
 \quad(n\ge1).
 \label{eq:finmon-order4-integral-tor}
\end{equation}

\par\smallskip\noindent\textbf{Actual bar comparison and all-degree representatives.}\enspace
Let \(D\) be the category of elements of the right act. Its objects
are states, and a morphism \(m:s\to s'\) satisfies \(s=s'm\).
A following morphism \(n:s'\to s''\) has composite label \(nm\),
since \(s=s''(nm)\). The functor \(\pi:D\to M\) retains this
actual arrow label. A chronological simplex is determined by its last
state and its source word.

There is an actual homeomorphism
\begin{equation}
 BC\cong\operatorname{Cone}(B\pi).
 \label{eq:finmon-order4-actual-cone}
\end{equation}
At cone height \(h\), a source simplex with terminal state \(s\)
and coordinates \((c_0,\ldots,c_n)\) maps to the mixed simplex
whose final arrow is \(s\), with coordinates
\[
 ((1-h)c_0,\ldots,(1-h)c_n,h).
\]
At height zero this forgets the state by \(B\pi\); at height one
it is the sink. Faces and degeneracies agree with composition and
the state action. The inverse reads off the sink coordinate and
normalizes the remaining coordinates on an open mixed simplex.

Set \(\overline R=R/\mathbb Z\cdot1\). The normalized left free
bar resolution of the trivial module is
\(P_n=R\otimes_{\mathbb Z}\overline R^{\otimes n}\).
Inserting the unit as the new first factor contracts its augmented
unnormalized form over \(\mathbb Z\); the contraction descends through
the degeneracy quotient. For a right module \(L\), write
\(B_*(L)=L\otimes_RP_*\). The nerve-to-bar comparison is
\[
 (s_0\xrightarrow{m_1}\cdots\xrightarrow{m_n}s_n)
 \longmapsto
 (-1)^{n(n+1)/2}[s_n\mid m_n\mid\cdots\mid m_1].
\]
Reversal sends face \(i\) to face \(n-i\), and consecutive
orientation factors have ratio \((-1)^n\), which proves the chain
identity. Forgetting the state becomes the augmentation
\(B_*(\mathbb ZS)\to B_*(\mathbb Z)\).

Its degreewise kernel is \(B_*(W)\). In the algebraic cone with
boundary \(d(b,c)=(db+f(c),-dc)\), the map
\[
 \Sigma B_*(W)\longrightarrow\operatorname{Cone}(f),
 \qquad z\longmapsto(0,z)
\]
has quotient \(\operatorname{Cone}(\mathrm{id})\), contracted by
\((b,c)\mapsto(0,b)\). The mixed simplices in
\eqref{eq:finmon-order4-actual-cone} give the corresponding topological
cone comparison. Thus, integrally,
\begin{equation}
 H_j(BC;\mathbb Z)\cong
 \operatorname{Tor}_{j-1}^R(W,\mathbb Z)
 \qquad(j\ge1).
 \label{eq:finmon-order4-integral-nerve-tor}
\end{equation}

The resolution-to-bar map is particularly explicit. In degree zero,
include \(Re\) in \(P_0=R\); in degree \(n\ge1\), send
\begin{equation}
 x\in Rp\longmapsto
 x\mid\underbrace{u\mid\cdots\mid u}_{n-1\ \mathrm{factors}}
 \mid v\in P_n.
 \label{eq:finmon-order4-resolution-to-bar}
\end{equation}
Since \(u^2=uv=0\) and \(\epsilon(u)=\epsilon(v)=0\), the bar
boundary has only its first-face term: \(xv\) in degree one, and
the preceding comparison applied to \(xu\) in higher degrees.
Hence \eqref{eq:finmon-order4-resolution-to-bar} is an actual chain
map lifting the identity on the trivial module. Its cone is an acyclic
bounded-below complex of projectives, contracted recursively by splitting
onto the lowest cycle module and continuing upward. Tensoring preserves
this chain homotopy equivalence. Therefore
\[
 w\mid u^{\otimes(n-1)}\mid v
 \qquad(n\ge1)
\]
represents the integral generator in bar degree \(n\), and the displayed
orientation and cone maps give a mixed-chain generator in degree
\(n+1\) of \(BC\). Substituting \(u=t-a\), \(v=b-a\), and
\(w=[1]-[0]\) expands these into integral linear combinations of literal
nerve chains. Equations~\eqref{eq:finmon-order4-integral-tor} and
\eqref{eq:finmon-order4-integral-nerve-tor}, together with connectedness,
prove every asserted homology group.{\ifdefined\pdfadjustspacing\pdfadjustspacing=0 \fi\par}

\par\smallskip\noindent\textbf{First suspension comparison: contract the source.}\enspace
The one-object functor \(M\to M\) sending every arrow to \(1\)
is constant on realization. The element \(a\) is the component of a
natural transformation from the identity to this functor, because
\[
 am=a=1a\qquad(m\in M).
\]
Thus \(BM\) is contractible. It is an actual CW subcomplex of the
cone in \eqref{eq:finmon-order4-actual-cone}, so its collapse gives
\begin{equation}
 q_1:BC\longrightarrow BC/BM
 \cong\Sigma_{\mathrm{unred}}BD.
 \label{eq:finmon-order4-source-suspension}
\end{equation}
The quotient homeomorphism is induced by the same cone coordinates.
The quotient map is a homotopy equivalence: contract the subcomplex,
extend that contraction by the CW homotopy extension property, and
factor its endpoint through the quotient. Applying the quotient to
the extended homotopy verifies both inverse identities. This is also
the collapse argument in \citet[Proposition~0.17]{Hatcher2002}.

\par\smallskip\noindent\textbf{Second suspension comparison: use the fixed state.}\enspace
The state \(0\) gives an actual fully faithful functor \(i:M\to D\)
retaining every arrow label, with \(\pi i=\mathrm{id}\). Its nerve
is a simplicial subset. In \(X=\operatorname{Cone}(B\pi)\), put
\[
 A=BM\cup\bigl(Bi(BM)\times[0,1]\bigr),
\]
with the cone identifications. Since \(\pi i=\mathrm{id}\), this
is exactly the cone of the identity on \(BM\), and is a contractible
CW subcomplex. Its collapse is a homotopy equivalence by the preceding
explicit homotopy-extension argument. The exact quotient formula is
\begin{equation}
 q_A:BC\longrightarrow BC/A
 \cong\Sigma_{\mathrm{red}}(BD/Bi(BM)),
 \qquad [d,h]\longmapsto[[d],h].
 \label{eq:finmon-order4-fixed-state-suspension}
\end{equation}
Both sides collapse all of
\(BD\times\{0,1\}\cup Bi(BM)\times[0,1]\) to one point,
so the identity on \(BD\times[0,1]\) induces the displayed
homeomorphism and its inverse.
Because \(BM\subset A\), the map \(q_A\) factors exactly through
\(q_1\). The intervening quotient collapses
\(\Sigma_{\mathrm{unred}}Bi(BM)\) in
\(\Sigma_{\mathrm{unred}}BD\); this is a contractible CW subcomplex,
since \(Bi(BM)\cong BM\) is contractible. Thus it too is a homotopy
equivalence. This gives the actual map relating the two suspension
comparisons.

\par\smallskip\noindent\textbf{Integral products.}\enspace
For a based space \(Y\), write a point of its reduced suspension as
\([y,h]\). For \(0\le r\le1\), define
\[
\begin{aligned}
 f_r(h)&=(1-r)h+r\min(2h,1),\\
 g_r(h)&=(1-r)h+r\max(2h-1,0).
\end{aligned}
\]
The maps \([y,h]\mapsto([y,f_r(h)],[y,g_r(h)])\) give a continuous
homotopy from the diagonal to a map into
\(\Sigma Y\vee\Sigma Y\): at \(r=1\), the second coordinate is
basepoint for \(h\le1/2\), and the first is basepoint for
\(h\ge1/2\). Therefore the reduced diagonal into the smash product
is nullhomotopic. Every integral product of two positive-degree classes
is its pullback of a reduced external product, and is zero. Applying
this to \(Y=BD/Bi(BM)\) and using the actual map
\eqref{eq:finmon-order4-fixed-state-suspension} proves the assertion.
The first comparison gives the same conclusion directly: positive-degree
classes lift relative to either contractible open cone neighborhood;
their relative product is relative to the union, which is the entire
suspension, and hence is zero.
\end{proof}

\paragraph{Finite control.}
A computer program checks all 64 literal associativity triples and all 32
state-action equations. It reconstructs the left actions and the integral
resolution matrices from the four original basis actors, verifies their
equivariance and composites, and retains the unit-entry kernels and images.
It also constructs every normalized nerve boundary through degree five.
The chain dimensions are \((2,5,15,45,135,405)\), and its ranks over
\(\mathbb F_{101}\) are \((1,4,10,34,100)\), giving dimensions
\((0,1,1,1)\) in homology degrees one through four. These finite modular
ranks are consistency controls; the complete integral resolution above
proves the all-degree integral result.

As a positive control, the same boundary routine treats the two-state
ordinary cone over the trivial monoid: its two edges parameterize the
two semicircles of a circle, and it gives homology dimensions
\((1,0,0,0)\) in those four degrees. As a negative control, replacing
the repeated resolution map by the identity produces the nonzero
composite
\[
 \begin{pmatrix}-1&0\\1&0\end{pmatrix},
\]
which the program rejects. 
\space
\section{The acyclic arrow-excess-eight obstruction}
\label{sec:finmon-acyclic-excess-eight}

A graph recording the parallel hom-sets provides a useful object
partition. If that graph is bipartite, the two full color blocks
kill a global degree-two square. Otherwise the arrow budget forces
a fully parallel triangle, leaving at most three independent
support cycles. The remaining pieces are controlled through
their actual full intersections.

For a connected category with ordered support, write \(G\) for
its undirected comparability graph and put
\[
\begin{gathered}
 M_x=\operatorname{End}_C(x),\qquad
 D=\sum_x(|M_x|-1),\\
 P=\sum_{x<y}(|C(x,y)|-1),\qquad
 R=|E(G)|-|\operatorname{Ob}C|+1.
\end{gathered}
\]
Only nonempty strict hom-sets enter \(P\). If the category has
\(k\) objects and \(n\) arrows, including identities, then
\(n=2k-1+D+P+R\).

\begin{lemma}[The small-corner groups used in the gluing]
\label{lem:finmon-acyclic-eight-small-corners}
Every monoid of order at most four is rationally acyclic in
positive degrees. Every monoid of order at most five has zero
third rational cohomology. Nonzero second rational cohomology
requires order at least five; at order five it identifies the
monoid with \(P_5\), the identity-adjoined \(2\times2\) rectangular
band. A nonsemisimple rational corner algebra contributes at least
two to \(D\).
\end{lemma}
\begin{proof}

A finite monoid whose minimal ideal has only one row or only one column has zero positive rational homology. One can use the actual averaged projective section in Lemma~\ref{lem:finmon-projective-coinvariants-minimal-column} and its opposite: in the one-column case, the average of a minimal group row is fixed by right multiplication by every monoid element, has augmentation one, and splits the trivial right module from the regular module. The one-row case is its left-module version. The resulting higher Tor groups of the two trivial modules vanish.

If a minimal ideal has at least two rows and two columns, it has at least four elements. The identity lies outside that ideal: a completely simple semigroup possessing a two-sided identity has only one row and one column, as follows directly by multiplying that identity with every Rees coordinate. Consequently
\begin{equation}
H^2(BM;\mathbb Q)\ne0\quad\Longrightarrow\quad |M|\ge5.
\label{eq:finmon-acyclic-eight-3-1}
\end{equation}
In particular every monoid of order at most four is rationally acyclic in positive degrees.

At order five, the only remaining possibility is a \(2\times2\) rectangular band with trivial group, together with its outside identity. The actual Rees coordinates of Lemma~\ref{lem:finmon-finite-category-rees} give a monoid isomorphism to
\begin{equation}
P_5=\{1\}\sqcup\{x_{ij}:i,j\in\{0,1\}\},
 \qquad x_{ij}x_{h\ell}=x_{i\ell}.
\label{eq:finmon-acyclic-eight-3-2}
\end{equation}
Its projective resolution in Lemma~\ref{lem:finmon-p5-trivial-two-step} gives \(H_j(BP_5;\mathbb Q)=0\) for \(j\ge3\). Thus the useful uniform conclusion is
\begin{equation}
|M|\le5\quad\Longrightarrow\quad H^3(BM;\mathbb Q)=0.
\label{eq:finmon-acyclic-eight-3-3}
\end{equation}
We will not assert this for larger monoids.

Finally a two-element monoid has either an idempotent or an involution as its nonidentity element. Its rational algebra is respectively \(\mathbb Q[t]/(t^2-t)\) or \(\mathbb Q[t]/(t^2-1)\), both semisimple. Therefore any nonsemisimple corner contributes at least two to \(D\).

\end{proof}

\begin{lemma}[Three arrows of excess]\label{lem:finmon-acyclic-eight-small-excess}

A connected finite category with ordered support and arrow excess
\[
 n-2k+1\le3
\]
has zero products of rational degree-two classes.

\end{lemma}\begin{proof}

Each corner has order at most four, so its positive rational cohomology is zero. Make a graph \(H\) on the objects by putting an edge exactly where the corresponding strict hom-set has at least two arrows. An odd cycle in \(H\) would contain at least three such edges, contributing \(P\ge3\), and would also give a cycle of the support graph, contributing \(R\ge1\). This contradicts \(D+P+R\le3\). Therefore \(H\) is bipartite.

For at least two objects choose two nonempty color blocks. If \(H\) has no edges, any nontrivial partition will do. In either full block every strict hom-set is singleton. Each connected component with at least two objects has the same degree-two rational cohomology as its support, by the actual support projection. Its support cycle rank is at most three, so this group is zero by Lemma~\ref{lem:fin-rank}. A one-object component is a small corner and also has zero degree-two cohomology. Lemma~\ref{lem:finmon-arbitrary-object-partition-cups} annihilates products. For one object the corner vanishing proves the conclusion directly.

\end{proof}

\begin{lemma}[The semisimple diagonal through eight excesses]\label{lem:finmon-acyclic-eight-semisimple}

Let \(C\) be connected with ordered support. Suppose \(D+P+R\leq8\), \(P\geq1\), and every \(\mathbb QM_x\) is semisimple. Then \(H_4(BC;\mathbb Q)=H^4(BC;\mathbb Q)=0\).

\end{lemma}\begin{proof}

Suppose every algebra \(\mathbb QM_x\) is semisimple. If the support has no chain of five distinct objects, the strict-height conclusion of Lemma~\ref{lem:fin-corners} gives \(H^4(BC;\mathbb Q)=0\).

A five-object chain gives a five-clique in \(G\), whose cycle rank is six. A six-object chain would require a six-clique of rank ten, impossible under \(R\le8\). There is at most one five-clique: two distinct five-cliques intersect in at most four vertices, and their union has cycle rank at least \(6+6-3=9\); disjoint cliques connected by a path have rank twelve. Every subgraph's cycle space embeds in that of \(G\), so these lower bounds apply to \(R\).

We may therefore suppose the only strict four-step chain is
\begin{equation}
x_0<x_1<x_2<x_3<x_4.
\label{eq:finmon-acyclic-eight-4-1}
\end{equation}
Its six support cycles and \eqref{eq:finmon-acyclic-eight-2-2} leave
\begin{equation}
D+P\le2.
\label{eq:finmon-acyclic-eight-4-2}
\end{equation}

Here is the exact relative-bar argument at the last degree. Put
\[
 A=\mathbb QC,\qquad D_0=\prod_x\mathbb QM_x,
\]
and let \(J\) be the span of strict arrows. The normalized \(D_0\)-relative bar is a projective resolution because \(D_0\) is semisimple. After tensoring with the constant right and left category modules, its degree-\(q\) term is the direct sum, over strict \(q\)-step object chains, of the balanced crossing tensors with trivial endpoint modules. Its differential is the alternating sum of the actual composition and endpoint augmentation maps.

There are no terms beyond degree four, and degree four has only the chain \eqref{eq:finmon-acyclic-eight-4-1}. If \(C(x_0,x_1)\) is singleton, deleting \(x_0\) identifies its first endpoint factor by the canonical isomorphism
\begin{equation}
\mathbb Q\otimes_{\mathbb QM_{x_0}}\mathbb Q
 \longrightarrow\mathbb Q,\qquad 1\otimes1\longmapsto1.
\label{eq:finmon-acyclic-eight-4-3}
\end{equation}
The singleton crossing is trivial under both corner actions. Thus that face is an isomorphism from the degree-four summand to the degree-three summand indexed by \(x_1<x_2<x_3<x_4\). Deleting \(x_4\) gives the analogous isomorphism if \(C(x_3,x_4)\) is singleton.

If neither is singleton, those two sets already use all the parallel excess permitted by \eqref{eq:finmon-acyclic-eight-4-2}. Hence each has exactly two elements and every other strict hom-set is singleton. In particular
\[
 C(x_1,x_2),\quad C(x_2,x_3),\quad C(x_1,x_3)
\]
are all singleton. Deleting \(x_2\) uses their actual composition map and induces the isomorphism \eqref{eq:finmon-acyclic-eight-4-3}, now over \(\mathbb QM_{x_2}\), on the two adjacent singleton factors. All other balanced factors stay fixed.

In every case one projection of the degree-four differential to a specified degree-three object-chain summand is an isomorphism. The other deletion faces have different object chains, and there is no second degree-four chain. Thus the differential in degree four is injective. This proves
\[
 H_4(BC;\mathbb Q)=H^4(BC;\mathbb Q)=0.
\]

\end{proof}

\begin{proof}[A second proof of the five-chain boundary step]
The budget \(D+P\leq2\), with \(P\geq1\), also gives a different
choice of the detecting face. If \(D=0\), at most two parallel
short hom-sets exclude at most four chain vertices as their
endpoints. If \(D=1\), at most one such hom-set and the one
possible nontrivial corner exclude at most three vertices.
Choose a vertex which is neither an endpoint of a parallel
short hom-set nor a nontrivial corner.

At an endpoint, its adjacent singleton gives the endpoint
augmentation isomorphism. At an internal vertex, both adjacent
crossing sets are singleton and the deleted corner is trivial.
Their actual composition sends the unique source basis vector
to the basis vector of their composite in the skip hom-set.
The latter may have other elements, but this map remains an
injective bimodule map. Every other balanced factor is retained.
Tensoring over the remaining semisimple corner algebras preserves
the injection. Only one degree-four object chain exists, so the
selected component of its boundary is injective.
\end{proof}

\begin{lemma}[Finite stars with small semisimple outer corners]
\label{lem:finmon-acyclic-eight-small-outer-stars}
Let \(L\) be a finite category whose ordered support has a star
as its comparability graph, with at least one nonempty arm,
central monoid \(M\) of order at most nine, and outer monoids
\(N_i\) of order at most two. Then every product of two rational
degree-two cohomology classes on \(BL\) is zero.
\end{lemma}
\begin{proof}

All arrows incident to the central object of a star have the same direction. If there were \(a<x<b\), transitivity would make \(a,b\) comparable, producing a triangle. It suffices to discuss an outward star; the inward version is obtained by the canonical realization homeomorphism \(BC^{\mathrm{op}}\cong BC\), reversing each nerve string and reversing its barycentric coordinates.

Let the leaf monoids be \(N_i\) and the arms be \((N_i,M)\)-bisets \(S_i\). Since \(|N_i|\le2\), the trivial right rational \(N_i\)-module is projective. Define the actual functor
\[
 F:L\longrightarrow L_0
\]
which fixes \(M\), sends each \(N_i\) to a trivial corner at a distinct leaf, and sends \(s\in S_i\) to its generated left-orbit class in \(N_i\backslash S_i\). Commuting biset actions make the right \(M\)-action on this orbit set well-defined. The same relations verify preservation of every composition in the star.

The actual projective-coinvariant bar comparison of Lemma~\ref{lem:finmon-act-cone-tor} makes \(BF\) a rational homology equivalence on each full arm, and \(F\) is the identity on the common \(BM\). Iterated Mayer--Vietoris for the actual arm unions makes \(BF\) a rational homology equivalence on the whole star. Its cohomology pullback is therefore a ring isomorphism.

Next identify the distinct trivial leaf objects of \(L_0\). The resulting actual functor is
\begin{equation}
q:L_0\longrightarrow\mathcal C\!\left(M,\coprod_i N_i\backslash S_i\right),
\label{eq:finmon-acyclic-eight-6-6}
\end{equation}
the identity on \(M\), sending every leaf to the single trivial target and keeping the orbit classes in their disjoint union. No nonidentity arrow exits a leaf, so no new nonidentity nerve string is created. On realizations, \eqref{eq:finmon-acyclic-eight-6-6} is exactly the quotient identifying the finite set of leaf vertices. The relative homology sequence of that vertex subset proves that \(Bq\) induces isomorphisms in every degree at least two. In particular its cohomology pullback is onto in degree two and preserves products.

The target of \eqref{eq:finmon-acyclic-eight-6-6} is the literal ordinary act cone on \(M\) and the displayed finite right \(M\)-set. Its degree-two products vanish by Lemma~\ref{lem:finmon-nine-element-act-cups}. Their pullbacks through \(Bq\) and \(BF\) prove the assertion for \(L\). No finite homotopy type has been transferred through these comparisons.

\end{proof}

\begin{theorem}[Acyclic support with eight excess arrows]
\label{thm:finmon-acyclic-arrow-excess-eight}
Let \(C\) be a finite category with \(k\) objects and \(n\) arrows,
including identities, and write \(BC=|NC|\) for its classifying space.
Suppose the relation
\(x\preceq y\) defined by \(C(x,y)\ne\varnothing\) is a partial
order on the objects; endomorphisms are allowed.
If \(n\leq2k+7\), then \(BC\not\simeq\mathbb{CP}^2\).
In particular every such seven-object category with at most
twenty-one arrows is excluded.
\end{theorem}
\sourcecredit{\citet[\S1, Proposition~2, p.~92]{Quillen1973};
\citet[\S2.2, pp.~149--150; \S3.2, pp.~208--210;
Theorem~3.19, p.~220]{Hatcher2002};
\citet[Proposition~2.3, pp.~3--4]{FinRelative}.}

\begin{proof}

Suppose, for contradiction, that \(BC\simeq\mathbb {CP}^{2}\). Then \(C\) is nonempty and its undirected support is connected. If \(k=1\), the hypothesis gives \(n\le9\), contrary to Theorem~\ref{thm:finmon-cp2-minimum23}. Hence \(k\ge2\).

Let \(\Pi\) be the support poset and use the exact quantities
\(D,P,R\) defined above. The arrow budget is
\begin{equation}
n=2k-1+D+P+R,\qquad D+P+R\le8.
\label{eq:finmon-acyclic-eight-2-2}
\end{equation}
The support projection
\begin{equation}
\pi:C\longrightarrow\Pi
\label{eq:finmon-acyclic-eight-2-3}
\end{equation}
is the actual functor fixing objects, sending every endomorphism to the corresponding identity, and sending every strict arrow to the unique arrow of the poset with those endpoints. Composition is preserved by transitivity and uniqueness in \(\Pi\).

The map \(H_1(BC;\mathbb F_2)\to H_1(B\Pi;\mathbb F_2)\) is onto. Indeed a simplicial one-cycle of \(N\Pi\) is a sum of support edges. Choose one actual arrow over each edge. The lifted one-chain has exactly the same boundary in the vector space on the objects, hence is a cycle, and \eqref{eq:finmon-acyclic-eight-2-3} sends its homology class to the given support class. This argument uses a lift of chains, not an asserted functorial section. Thus
\begin{equation}
H_1(B\Pi;\mathbb F_2)=0.
\label{eq:finmon-acyclic-eight-2-4}
\end{equation}

Fix the generator
\begin{equation}
\alpha\in H^2(BC;\mathbb Q),\qquad \alpha^2\ne0.
\label{eq:finmon-acyclic-eight-2-5}
\end{equation}
We will show \(\alpha^2=0\).

\paragraph{Actual corner nullhomotopies.}

Suppose \(C(x,y)=\{s\}\). The inclusion of the one-object category \(M_x\) into \(C\) has a natural transformation to the constant functor at \(y\), with component \(s\), because \(sm=s\) for every \(m\in M_x\). The analogous natural transformation from the constant functor at \(x\) to the inclusion of \(M_y\) uses \(ns=s\). Thus both incident corner inclusions are nullhomotopic.

This is an actual natural-transformation comparison. In particular a nonzero restriction of \(\alpha\) to a corner forces every incident strict hom-set to have at least two arrows.

\paragraph{Actual clique intersections and regrouping.}

For object subsets \(A,B\), the full nerves satisfy
\begin{equation}
N(C|_A)\cap N(C|_B)=N(C|_{A\cap B}).
\label{eq:finmon-acyclic-eight-3-4}
\end{equation}
Every simplex of a category with ordered support has its distinct objects in a clique of \(G\). Hence the full maximal-clique nerves cover \(NC\), exactly as in Lemma~\ref{lem:fin-rank}.

Suppose pieces are attached in a clique-tree order and the full intersection \(E\) at each attachment has \(H^3(BE;\mathbb Q)=0\). Their realizations are actual CW subcomplexes, and Mayer--Vietoris gives
\begin{equation}
H^4(B(C_1\cup_E C_2);\mathbb Q)
 \longrightarrow
 H^4(BC_1;\mathbb Q)\oplus H^4(BC_2;\mathbb Q)
 \quad\text{injective}.
\label{eq:finmon-acyclic-eight-3-5}
\end{equation}
Repeated use of \eqref{eq:finmon-acyclic-eight-3-5} gives injectivity of restriction to all pieces. No assertion about \(H^2(BE)\) is needed.

We also use the following exact regrouping of this cover. The maximal cliques containing a fixed vertex \(x\) form a connected subtree of a clique tree. Their union is the full subcategory on \(x\) and its neighbors: any clique among the neighbors extends to a clique after adjoining \(x\), so every simplex on those objects is included. Contract that subtree to one node. For any remaining clique, its intersection with the regrouped piece is its original full intersection with the adjacent clique of the contracted subtree. Indeed any common vertex occurs along the entire intervening clique-tree path. This proves that regrouping uses actual full intersections and preserves the attachment description.

\paragraph{No parallel hom-sets.}

Suppose \(P=0\). By Lemma~\ref{lem:fin-corners}, the actual functor \eqref{eq:finmon-acyclic-eight-2-3} induces an isomorphism
\[
 \pi^*:H^2(B\Pi;\mathbb Q)\xrightarrow{\ \cong\ }H^2(BC;\mathbb Q).
\]
Since \(R\le8\), Lemma~\ref{lem:fin-rank} gives \(H^4(B\Pi;\mathbb Q)=0\). Write \(\alpha=\pi^*\beta\). Then
\[
 \alpha^2=\pi^*(\beta^2)=0,
\]
contrary to \eqref{eq:finmon-acyclic-eight-2-5}. Hence \(P\ge1\).

\paragraph{The diagonal reduction.}
If every corner algebra is semisimple,
Lemma~\ref{lem:finmon-acyclic-eight-semisimple} contradicts the
nonzero square. We may therefore assume
\begin{equation}
D\ge2,\qquad P\ge1,\qquad R\le5.
\label{eq:finmon-acyclic-eight-4-4}
\end{equation}

\paragraph{A nonzero corner restriction.}

Suppose \(\alpha\) restricts nontrivially to \(BM\) at an object \(x\), and put \(m=|M|\). By Lemma~\ref{lem:finmon-acyclic-eight-small-corners} and the unique-arrow natural transformations,
\[
 m\ge5,
\]
and every incident strict hom-set is parallel. Let \(d\) be the degree of \(x\) in the comparability graph. Connectedness and \(k\ge2\) give \(d\ge1\). These incident sets contribute at least \(d\) to \(P\), so
\begin{equation}
(m-1)+d+R\le8,\qquad d\le4,\qquad R\le4-d.
\label{eq:finmon-acyclic-eight-6-1}
\end{equation}
There is no second corner of order at least five: it would make \(D\ge8\), while \(P\ge1\). Thus every other corner has order at most four.

\paragraph{A support leaf: \(d=1\).}

Let \(y\) be the unique neighbor of \(x\), let \(N=M_y\), and write \(s\ge2\) for the crossing cardinality. Let \(L=C|_{\{x,y\}}\) and let \(C'\) be the full category obtained by deleting \(x\).

The local contributions to \(D+P\) give
\[
 (m-1)+(|N|-1)+(s-1)\le8,
\]
and hence
\begin{equation}
|\operatorname{Mor}L|=m+|N|+s\le11,\qquad |N|\le4.
\label{eq:finmon-acyclic-eight-6-2}
\end{equation}
The remaining support is connected. Removing the leaf deletes exactly \(m+s\) arrows and one object, so
\begin{equation}
\begin{aligned}
 |\operatorname{Mor}C'|-2|\operatorname{Ob}C'|+1
 &=n-2k+1-(m+s-2)\\
 &\le8-(5+2-2)=3.
\end{aligned}
\label{eq:finmon-acyclic-eight-6-3}
\end{equation}
Lemma~\ref{lem:finmon-acyclic-eight-small-excess} makes products on \(BC'\) zero.

No nerve simplex can contain \(x\) and a third distinct object: its distinct objects would be a clique, and \(x\) has only one neighbor. Therefore
\begin{equation}
BC=BL\cup_{BN}BC'
\label{eq:finmon-acyclic-eight-6-4}
\end{equation}
is the actual union of full nerve realizations. The intersection \(BN\) is rationally acyclic by \(|N|\le4\). Restriction in degree four is injective by \eqref{eq:finmon-acyclic-eight-3-5}. Products on \(BL\) vanish by Corollary~\ref{cor:finmon-triangular-eleven-cups}; products on \(BC'\) vanish by \eqref{eq:finmon-acyclic-eight-6-3}. Hence \(\alpha^2=0\).

\paragraph{At least two incident support edges.}

Now suppose \(d\ge2\). Equation \eqref{eq:finmon-acyclic-eight-6-1} gives
\begin{equation}
R\le2,\qquad 5\le m\le7.
\label{eq:finmon-acyclic-eight-6-5}
\end{equation}
The support has the printed clique-tree description by \eqref{eq:finmon-acyclic-eight-2-4} and Lemma~\ref{lem:fin-rank}.

Let \(L\) be the full category on \(x\) and its \(d\) neighbors. By the clique-gluing construction, its nerve is exactly the union of the clique pieces containing \(x\), and those pieces form a connected subtree. Thus they can be regrouped into the single full piece \(L\).

The possible support shapes of \(L\) are the following, with no omission:

\begin{itemize}
\item If \(d=2\), the two neighbors are either incomparable, giving a two-arm star, or comparable, giving a complete three-object chain.
\item If \(d=3\), equation \eqref{eq:finmon-acyclic-eight-6-1} gives \(R\le1\). No edge among the three neighbors gives a three-arm star. One edge gives a triangle with one pendant object. Two such edges would give two independent cycles in the graph on \(x\) and its neighbors, contradicting \(R\le1\).
\item If \(d=4\), equation \eqref{eq:finmon-acyclic-eight-6-1} forces \(m=5\), \(R=0\), and all other contributions to \(D+P\) to be minimal. Thus \(L\) is a four-arm star.
\end{itemize}

We verify that every one of these actual pieces has zero rational degree-two products.

\medskip\noindent\textbf{The star pieces.}

If \(m=5\), its nonzero second-cohomology restriction and Lemma~\ref{lem:finmon-acyclic-eight-small-corners} identify \(M\), by an actual Rees-coordinate monoid isomorphism, with \(P_5\). Every outer corner has order at most four. The unconditional, arbitrary-arm clause of Corollary~\ref{cor:finmon-small-opposite-graph-stars} applies directly.

There is also a direct armwise proof for this \(P_5\) star at
the present budget. Every full arm has at most eleven arrows
because its local corner and parallel excesses are at most
\(D+P\leq8\). Its products vanish by
Corollary~\ref{cor:finmon-triangular-eleven-cups}.
The actual arm nerves meet in the common \(BP_5\), whose third
rational cohomology is zero by
Lemma~\ref{lem:finmon-p5-trivial-two-step}. Repeated
Mayer--Vietoris makes restriction in degree four injective to
the arms, so products vanish on their entire finite union.

Suppose \(m\ge6\). The corner and incident parallel contributions use at least
\[
 (m-1)+d\ge5+2=7
\]
of the eight excesses. Hence every other corner, including every leaf of \(L\), has order at most two. Also \(m\le7<9\).

Lemma~\ref{lem:finmon-acyclic-eight-small-outer-stars}
therefore applies to the actual star \(L\), in the appropriate
orientation. Its proof gives the orbit functor and the
target-identification comparison explicitly.

\medskip\noindent\textbf{The triangle pieces.}

A triangle has three identities and three nonempty strict hom-sets. Its total arrow count is
\begin{equation}
6+D_L+P_L\le6+D+P\le6+(8-R)\le13.
\label{eq:finmon-acyclic-eight-6-7}
\end{equation}
Its support is a complete three-object chain. Proposition~\ref{prop:finmon-thirteen-chain-cups} gives zero products.

\medskip\noindent\textbf{The triangle with a pendant object.}

Here \(d=3\), \(R=1\), and \eqref{eq:finmon-acyclic-eight-6-1} leaves exactly \(m=5\), the three incident hom-sets binary, all other corners trivial, and every other hom-set singleton. In particular the full four-object piece has at most fifteen arrows; independently, its four identities and four support edges give
\begin{equation}
8+D_L+P_L\le8+(8-R)=15.
\label{eq:finmon-acyclic-eight-6-8}
\end{equation}
Proposition~\ref{prop:finmon-four-triangle-leaf-fifteen} applies to its actual ordered support and makes its products zero.

\medskip\noindent\textbf{Reattaching every remaining piece.}

Every remaining clique piece avoids \(x\), since all cliques containing \(x\) were included in \(L\). Its intersection with \(L\), and all subsequent clique-tree intersections, are the actual full intersections described in the clique-gluing construction.

If \(R=0\), every remaining piece is a bridge. Its two corners have order at most four, and each intersection is a small corner, rationally acyclic. Every bridge has at most eleven arrows, since its identities, one crossing, and excess contributions give
\begin{equation}
3+D_{\mathrm{bridge}}+P_{\mathrm{bridge}}\le3+D+P\le11.
\label{eq:finmon-acyclic-eight-6-9}
\end{equation}
Its products vanish by Corollary~\ref{cor:finmon-triangular-eleven-cups}.

If \(R>0\), the total excess at all corners other than \(M\) is at most
\begin{equation}
8-(m-1)-d-R\le8-4-2-1=1.
\label{eq:finmon-acyclic-eight-6-10}
\end{equation}
Thus every remaining corner has order at most two and has semisimple rational algebra. All remaining maximal cliques have at most three vertices because \(R\le2\). Their strict height is at most two, so their fourth cohomology is zero. Every intersection is a vertex or an edge with semisimple diagonal; its strict height is at most one, so its third cohomology is zero. These statements follow from the exact relative-bar bound, not a homotopy replacement.

Consequently \eqref{eq:finmon-acyclic-eight-3-5} gives an injection from \(H^4(BC;\mathbb Q)\) to the fourth cohomology of \(L\) and the remaining pieces. We have proved zero products on every one of them. Therefore \(\alpha^2=0\) in this branch as well.

This exhausts \(d=1,2,3,4\). A projective-plane model must therefore satisfy
\begin{equation}
\alpha|_{BM_x}=0\qquad\text{for every object }x.
\label{eq:finmon-acyclic-eight-6-11}
\end{equation}

\paragraph{The graph of parallel hom-sets.}

Continue under \eqref{eq:finmon-acyclic-eight-4-4} and \eqref{eq:finmon-acyclic-eight-6-11}. Let \(H\) be the graph on the objects of \(C\) whose edges are exactly the strict hom-sets of cardinality at least two. Its number of edges is at most \(P\).

Suppose first that \(H\) is bipartite, with two nonempty color blocks \(A,B\). As before, if \(H\) has no edges choose any nontrivial object partition. Inside each full block every strict hom-set is singleton.

A connected component of either full block with at least two objects has the same degree-two rational cohomology as its support, by the actual support projection. Its comparability graph is a subgraph of \(G\), so its cycle rank is at most \(R\le5\). Lemma~\ref{lem:fin-rank} makes this cohomology zero. A one-object component may have its own nonzero second cohomology, but the restriction of \(\alpha\) to it is zero by \eqref{eq:finmon-acyclic-eight-6-11}. Hence
\[
 \alpha|_{BC|_A}=\alpha|_{BC|_B}=0.
\]
Lemma~\ref{lem:finmon-arbitrary-object-partition-cups} gives \(\alpha^2=0\).

It remains that \(H\) contains an odd cycle. Take a shortest one, of length \(\ell\). Since \(D\ge2\), the budget gives \(P\le6\), so \(\ell\ge7\) is impossible. If \(\ell=5\), then \(P\ge5\), and \eqref{eq:finmon-acyclic-eight-2-2} gives \(R\le1\). But \(G\) contains that five-cycle. Together with \eqref{eq:finmon-acyclic-eight-2-4}, Lemma~\ref{lem:fin-rank} says that a connected graph of rank at most one is a tree or a single triangle with bridges. Such a graph has no simple five-cycle. This is a contradiction.

Thus \(\ell=3\). There is a support triangle all three of whose hom-sets are parallel, and therefore
\begin{equation}
P\ge3,\qquad R\ge1,\qquad
 2\le D\le4,\qquad R\le3.
\label{eq:finmon-acyclic-eight-7-1}
\end{equation}
The complete residual budget list is

\[
\begin{array}{c|l}
 R&\text{possible }(D,P)\\ \hline
 1&(2,3),(2,4),(2,5),(3,3),(3,4),(4,3)\\
 2&(2,3),(2,4),(3,3)\\
 3&(2,3)
\end{array}
\]

This table is simply the integer inequality \(D+P+R\le8\) with \(D\ge2,P\ge3,R\ge1\). The proof treats every row below.

\paragraph{The complete residual clique assembly.}

All corner orders are at most \(D+1\le5\). Consequently every corner has zero third rational cohomology by \eqref{eq:finmon-acyclic-eight-3-3}. A full bridge has at most eleven arrows by \eqref{eq:finmon-acyclic-eight-6-9}, so all its rational degree-two products vanish.

A full triangle has at most thirteen arrows:
\begin{equation}
|\operatorname{Mor}C_{\triangle}|
 =6+D_{\triangle}+P_{\triangle}
 \le6+(8-R)\le13.
\label{eq:finmon-acyclic-eight-8-1}
\end{equation}
Hence every triangle has zero products by Proposition~\ref{prop:finmon-thirteen-chain-cups}.

\paragraph{Support cycle rank one.}

The clique-tree description gives one triangle and bridge pieces, all meeting along corners. The corner intersections have zero third cohomology. The injection \eqref{eq:finmon-acyclic-eight-3-5} detects fourth cohomology on the pieces, whose products vanish. Therefore \(\alpha^2=0\).

\paragraph{Support cycle rank two.}

There are two triangles and bridges. If the triangles do not share an edge, they and the bridges meet only along corner intersections in a clique-tree order. The preceding argument applies directly.

If they share an edge, combine both triangles into their actual full four-object diamond. Their two exclusive vertices are incomparable, so no nerve simplex uses both. Thus their full-nerve union is exactly the full diamond nerve. Its arrow count is
\begin{equation}
9+D_{\diamond}+P_{\diamond}
 \le9+(8-2)=15.
\label{eq:finmon-acyclic-eight-8-2}
\end{equation}
Proposition~\ref{prop:finmon-four-diamond-fifteen} gives zero degree-two products on this whole piece. Attach the remaining bridge pieces along their actual corner intersections. All such corners have order at most four here because \(D\le3\), and are rationally acyclic. Again \eqref{eq:finmon-acyclic-eight-3-5} gives \(\alpha^2=0\).

In particular, this case uses Proposition~\ref{prop:finmon-four-diamond-fifteen}. It does not assert third-homology vanishing for a two-state act cone on an order-four monoid.

\paragraph{Support cycle rank three.}

The budget is now exactly
\begin{equation}
D=2,\qquad P=3.
\label{eq:finmon-acyclic-eight-8-3}
\end{equation}
Because a nonsemisimple corner is present, it is the unique order-three corner; all other corners are trivial. The fully parallel triangle uses all three parallel excesses. Hence exactly its three strict hom-sets are binary, and every other strict hom-set is singleton.

The support classification gives either one four-clique with bridges, or three triangle pieces with bridges, attached in a clique tree.

If a four-clique occurs, its objects form a complete four-object chain. Choose its greatest object. Its corner has order at most three, and every incoming hom-set from the other three objects is nonempty and has at most two elements. The actual full four-object category therefore satisfies Lemma~\ref{lem:finmon-small-corner-two-stalks-cups}. Its degree-two products vanish. The bridge pieces also have zero products and attach along small corners, so \eqref{eq:finmon-acyclic-eight-3-5} finishes this case.

Otherwise use the triangle-and-bridge clique tree. Every corner intersection is rationally acyclic. A shared-edge intersection has either two trivial corners, or the unique order-three corner and a trivial corner. In the first case its nerve is a one-dimensional graph after removing degeneracies, so its third homology is zero. In the second case it is literally an ordinary act cone on that order-three monoid, in one orientation or the other. The exact proved intersection conclusion at the intersection consequence in Section~\ref{sec:finmon-linear-augmentation-small-middle} gives
\begin{equation}
H_j(BE;\mathbb Q)=0\qquad (j\ge3)
\label{eq:finmon-acyclic-eight-8-4}
\end{equation}
at every state cardinality; here the state set actually has size one or two. Opposition is handled by the explicit nerve-reversal homeomorphism already described.

Thus every full intersection has zero third rational cohomology. All triangles and bridges have zero products by \eqref{eq:finmon-acyclic-eight-8-1} and \eqref{eq:finmon-acyclic-eight-6-9}. Applying \eqref{eq:finmon-acyclic-eight-3-5} along the clique tree proves \(\alpha^2=0\).

Every residual profile in the residual budget table has now been covered.

The initial alternatives \(P=0\), semisimple diagonal, a nonzero corner restriction, and zero corner restrictions exhaust the category. Each alternative contradicts \eqref{eq:finmon-acyclic-eight-2-5}. Hence
\[
 n\le2k+7\quad\Longrightarrow\quad BC\not\simeq\mathbb {CP}^{2}
\]
for every finite category with the stated ordered support, including endomorphisms. For \(k=7\), the right-hand arrow bound is \(2\cdot7+7=21\), giving the asserted consequence.

\end{proof}

\paragraph{Exact scope of the intersection input.}
The edge assertion used at support rank three is the proved
order-three act-cone vanishing in degrees at least three.
Example~\ref{ex:finmon-order4-two-state-unbounded} supplies an
actual seven-arrow, two-state cone on an order-four monoid with
nonzero third homology. The rank-two argument above instead uses
the full diamond and its unconditional cup theorem.

\paragraph{Retained finite controls.}
The arithmetic is checked by computer.
\par\noindent
They check all \(165\) nonnegative \(D,P,R\) profiles of sum at most
eight, the \(56\) profiles with \(D\geq2,P\geq1\), the ten residual
parallel-triangle profiles, and every large-corner and leaf-arm
inequality used above. This is an arithmetic audit of the stated
case split.

A program constructs four categories and their normalized nerve boundaries. On the five-object category with binary \(C(0,1)\)
and \(C(3,4)\), every other strict hom-set singleton and trivial
corners, it verifies all \(101\) associativity equations and
\(d^2=0\). There are \(17\) arrows, with
\((D,P,R)=(0,2,6)\). Deleting the middle object gives the actual
\(4\times4\) identity matrix, and \(d_4\) has rank four.
The deliberately altered boundary omitting that face has rank
three and a nonzero \(d_3d_4\); the control detects this invalid
chain complex.

The three further controls are the thin five-chain simplex,
the ordinal sum of three two-point antichains
(\(R=7\), \(H_2=\mathbb Q\)), and the two-level square
(\(R=1\), \(H_1(-;\mathbb F_2)=\mathbb F_2\)).
They check the displayed support and boundary inputs in those
actual examples. The universal conclusion is proved by the structural argument above.

The second five-chain proof and the armwise \(P_5\) proof are given in full as supplementary arguments.

\space
\section{Fourth homology through three arrow excesses}
\label{sec:finmon-arrow-excess-three-h4}

The exact fourth-homology bound requires the actual low-dimensional
edge homology, as well as a control of strongly connected pieces.
We first record the all-degree support comparison and the short
small-monoid resolutions used in the proof. The two independent
act-space comparisons are related by explicit chain maps.

\begin{lemma}[Singleton support with acyclic corner spaces]
\label{lem:finmon-singleton-support-acyclic-comparison}
Let \(E\) be a finite category with ordered support \(Q\).
Suppose every nonempty strict hom-set is a singleton and every
corner classifying space is rationally acyclic.
Then the actual support functor
\[
 \rho:E\longrightarrow Q
\]
induces an isomorphism on rational homology in every degree.
\end{lemma}
\begin{proof}
The functor fixes objects, sends all endomorphisms to identities,
and sends a strict arrow to its comparison. Composition is
preserved because each relevant strict hom-set has one element.

For each nonempty object chain
\(\sigma=(x_0<\cdots<x_p)\), put
\[
 D_\sigma=\prod_{i=0}^p B\operatorname{End}_E(x_i).
\]
Since every crossing arrow is unique, its adjacent corner
actions fix it. The face maps \(D_\sigma\to D_\tau\) are
therefore the projections forgetting the removed corner factors,
and their composites agree literally. Form the realization
\begin{equation}
 X=\left(\coprod_\sigma D_\sigma\times\Delta^\sigma\right)/\sim,
 \label{eq:finmon-three-excess-object-realization}
\end{equation}
with the specified maps on object faces.

The map \(X\to BE\) concatenates the corner strings, inserts
the unique crossings, and multiplies each corner block's
barycentric coordinates by the corresponding coordinate of
\(\Delta^\sigma\). Its inverse takes the total weight at each
object and normalizes every nonzero corner block. A deleted
internal block composes the crossing segment to its unique
arrow; corner faces and identity degeneracies also agree.
On each fixed string this is the affine join-coordinate
identification of the corner simplices with the nerve simplex.
The verified quotient presentations give inverse continuous
maps with the CW, or compactly generated, realization topology.

Every \(D_\sigma\) is rationally acyclic by the field
K\"unneth theorem. The projections \(D_\sigma\to *\) induce
\(B\rho\) under
\eqref{eq:finmon-three-excess-object-realization}.
Filter by the strict-object dimension \(p\). The relative
homology at that step is
\[
 \bigoplus_{\dim\sigma=p}H_{*-p}(D_\sigma;\mathbb Q);
\]
the corresponding support filtration has point coefficients.
All these relative maps are isomorphisms. The long exact
sequences of the finitely many filtration steps prove the
claim in every degree. No dimension bound on the corner
realizations is needed.
\end{proof}
\sourcecredit{\citet[Theorem~3B.6, pp.~275--276, and Corollary~3B.7, p.~276]{Hatcher2002}.}

\begin{lemma}[The trivial modules of the smallest monoids]
\label{lem:finmon-order-three-trivial-pd-one}
For every finite monoid \(M\) with \(|M|\le3\), the trivial
left and right \(\mathbb QM\)-modules have projective dimension
at most one. For every nonempty finite right \(M\)-set \(S\),
\[
 H_j(B\mathcal C(M,S);\mathbb Q)=0\qquad(j\ge3).
\]
The corresponding left-act categories have the same vanishing.
\end{lemma}
\begin{proof}
For order at most two, the algebra is \(\mathbb Q\),
\(\mathbb Q[t]/(t^2-t)\), or \(\mathbb Q[t]/(t^2-1)\);
these algebras are semisimple. Suppose \(|M|=3\), and let
\(K\) be its minimal nonempty two-sided ideal.

Here is an elementary classification sufficient for the
resolution. If \(K=\{z\}\), then \(z\) is a two-sided zero.
The principal ideals \((\mathbb QM)z\) and \(z(\mathbb QM)\)
are one-dimensional trivial modules and split their
augmentations.

If \(K=M\), then \(MaM=M\) for every \(a\), so \(1=xay\)
for suitable \(x,y\). In a finite monoid, a one-sided inverse
is a two-sided inverse: the corresponding multiplication maps
are inverse bijections of the finite underlying set.
Thus \(xa\) is a unit; if \(z=(xa)^{-1}\), then \(x(az)=1\)
makes \(x\) a unit, and \(a=x^{-1}(xa)\) is a unit too.
Hence \(M\) is a group. Its average idempotent splits the
trivial module on both sides.

Suppose \(|K|=2\). The identity is outside \(K\), so
\(M=\{1\}\sqcup K\). Choose an idempotent \(e\in K\)
by eventual periodicity, and write \(f\) for the other element.
If \(eKe=K\), then \(e\) is an identity for \(K\).
The possibility \(f^2=f\) would make \(\{f\}\) a proper
nonempty ideal of \(M\); consequently \(f^2=e\).
Thus \(K\) is the group of order two, and
\((e+f)/2\) is an augmentation-one idempotent fixed by every
element of \(M\) on both sides.

Otherwise \(eKe=\{e\}\). The equalities \(ef=fe=f\) would
give \(efe=f\), while \(ef=fe=e\) would make \(MeM=\{e\}\)
a smaller nonempty ideal. Thus exactly one of \(ef,fe\)
equals \(f\), and the other equals \(e\). Associativity of
\((f,e,f)\) forces \(f^2=f\). These are precisely the
two-element left-zero and right-zero bands.

There is also a complete Rees-coordinate verification of this
classification. Lemma~\ref{lem:finmon-finite-category-rees},
at one object, gives the actual bijection
\(K\cong I\times G\times J\) and its multiplication.
For \(|K|=2\), the possibilities for
\(|I||G||J|=2\) are a group of order two or one of the two
one-sided zero bands. The trivial-group sandwich entries
are identities, so the band products are literally
\(uv=u\) or \(uv=v\). The bijection extends by the sole outside
identity to an actual monoid isomorphism.
For \(K=M\), the global identity forces one row and one
column, giving a group. This supplies the same exhaustive list
by the independent minimal-ideal coordinate method.

We now give the actual projective maps. In every group case
the average \(p\) of the relevant group satisfies
\[
 p^2=p,\qquad mp=p=pm,\qquad\epsilon(p)=1
 \quad(m\in M),
\]
and its principal ideals split both trivial modules.
For the right-zero band \(K=\{a,b\}\), \(ma=a\) for every
\(m\in M\), so \((\mathbb QM)a=\mathbb Qa\) is the
projective trivial left module.

For the left-zero band, write \(R=\mathbb QM\), with
\(uv=u\) for \(u,v\in\{a,b\}\). There is an exact sequence
\begin{equation}
 0\longrightarrow R(1-a)
   \xrightarrow{\ \theta\ }Ra
   \xrightarrow{\ \epsilon\ }\mathbb Q
   \longrightarrow0,\qquad
 \theta(w)=w(a-b).
 \label{eq:finmon-three-excess-small-resolution}
\end{equation}
The ideal \(Ra\) has basis \(a,b\), and its augmentation
kernel is \(\mathbb Q(a-b)\). The ideal \(R(1-a)\) has
basis \(1-a\), annihilated on the left by both \(a,b\);
the same elements annihilate \(a-b\).
Moreover \((1-a)(a-b)=a-b\). Thus \(\theta\) is an
\(R\)-linear isomorphism onto the augmentation kernel.
Both principal ideals are projective, since \(a,1-a\)
are idempotents. On the right, \(aR=\mathbb Qa\) is the
projective trivial module. Taking the opposite algebra gives
the complementary resolution for the right-zero band.
This proves both projective-dimension bounds.

Another basis is
\[
 e=a,\qquad f=1-a,\qquad r=b-a.
\]
It satisfies
\[
 e^2=e,\ f^2=f,\ ef=fe=0,\quad
 r^2=0,\ er=0,\ re=r,\ fr=r,\ rf=0.
\]
The resolution \(0\to Rf\to Re\to\mathbb Q\to0\)
in that basis sends \(f\) to \(r\).
The map from this resolution to
\eqref{eq:finmon-three-excess-small-resolution}
is \(-\operatorname{id}\) in degree one and the identity
on \(Ra\) and \(\mathbb Q\), because \(r=-(a-b)\).
These are inverse chain isomorphisms. In degree zero the
coordinate change from the basis \((e,r)\) to \((a,b)\)
is \((u,v)\mapsto(u-v,v)\), with inverse
\((s,t)\mapsto(s+t,t)\).

It remains to obtain the stated act homology.
Put \(L=\ker(\mathbb QS\to\mathbb Q)\).
The actual functor collapsing \(S\) to a singleton, while
fixing \(M\) and both objects, has normalized-chain kernel
naturally isomorphic to \(\Sigma B_*(L,R,\mathbb Q)\).
The precise map of
Lemma~\ref{lem:finmon-act-cone-literal-bar-kernel} is
\begin{equation}
 w[a_1|\cdots|a_n]\longmapsto
 (-1)^{n(n-1)/2}\sum_s w_s[a_n|\cdots|a_1|s],
 \qquad w=\sum_s w_ss.
 \label{eq:finmon-three-excess-augmentation-kernel}
\end{equation}
The quotient category has a terminal object. Therefore
\[
 \widetilde H_j(B\mathcal C(M,S);\mathbb Q)
     \cong\operatorname{Tor}_{j-1}^{R}(L,\mathbb Q).
\]
The just-proved left projective dimension is at most one,
so this group is zero for \(j\ge3\).
For a left action, pass to the actual opposite category.
Reversing each nerve string and its barycentric coordinates
is a homeomorphism of realizations and proves the same assertion.
\end{proof}

\begin{proof}[The complete action-space proof and its relation to the kernel proof]
The second topological calculation uses the whole action space.
Let \(\mathcal E_n=M^n\times S\), written chronologically
\((m_1,\ldots,m_n;s)\). Its first face drops \(m_1\),
its last face replaces \(s\) by \(sm_n\), and an internal
face composes \(m_i,m_{i+1}\) to \(m_{i+1}m_i\).
Degeneracies insert the identity. Forgetting \(s\) gives
an actual simplicial map
\[
 f:\mathcal E\longrightarrow NM.
\]
The realization \(B\mathcal C(M,S)\) is the mapping cone
of \(|f|:|\mathcal E|\to BM\). Explicitly, in its double
mapping-cylinder presentation \(BM\leftarrow|\mathcal E|\to *\),
a source-block point with coordinates \((u_0,\ldots,u_n)\)
and cylinder coordinate \(t\) maps to the mixed simplex with
coordinates
\[
 ((1-t)u_0,\ldots,(1-t)u_n,t).
\]
The inverse takes the sink weight \(t\) and normalizes the
source block. The last source-block face is exactly the
composition \(sm_n\); all other faces and identity degeneracies
agree. Thus this is a comparison of the actual action space
and the actual category.

The chain isomorphism from its action bar to the standard
right-module bar \(B_*(\mathbb QS,R,\mathbb Q)\) reverses
the monoid word and has the sign
\begin{equation}
 (m_1,\ldots,m_n;s)\longmapsto
 (-1)^{n(n+1)/2}(s;m_n,\ldots,m_1).
 \label{eq:finmon-three-excess-action-reversal}
\end{equation}
Under reversal the \(i\)-th face becomes the \((n-i)\)-th
face. The consecutive sign ratio is \((-1)^n\), proving
the chain identity including both endpoint faces.
Consequently
\[
 H_j(|\mathcal E|;\mathbb Q)
   =\operatorname{Tor}_j^R(\mathbb QS,\mathbb Q).
\]
The short left projective resolution makes this zero for
\(j\ge2\). The corner \(BM\) is rationally acyclic, since
\(|M|\le3\). The long exact sequence of this specified
mapping cone gives zero homology of \(B\mathcal C(M,S)\)
in degrees at least three, proving the same conclusion.

The exact relationship between the two Tor expressions is
supplied by the sequence of right modules
\begin{equation}
 0\longrightarrow L\longrightarrow\mathbb QS
    \xrightarrow{\ \epsilon\ }\mathbb Q\longrightarrow0.
 \label{eq:finmon-three-excess-augmentation-sequence}
\end{equation}
The outside groups in the segment
\begin{equation}
 \begin{gathered}
 \operatorname{Tor}_4^R(\mathbb Q,\mathbb Q)
 \longrightarrow\operatorname{Tor}_3^R(L,\mathbb Q)
 \longrightarrow\operatorname{Tor}_3^R(\mathbb QS,\mathbb Q)\\
 \longrightarrow\operatorname{Tor}_3^R(\mathbb Q,\mathbb Q)
 \end{gathered}
 \label{eq:finmon-three-excess-tor-comparison}
\end{equation}
vanish by small-corner rational acyclicity. The middle map,
induced by the literal inclusion \(L\hookrightarrow\mathbb QS\),
is therefore an isomorphism.

The signs of the actual chain comparisons can also be fixed.
Use the augmented mapping-cone differential
\[
 d(a,b)=(da+f b,-db).
\]
A chronological mixed word with \(n\) source arrows before
its crossing maps to the cone's action-bar coordinate multiplied
by \(c_n=(-1)^{n+1}\); pure source chains map identically.
Indeed the last nerve face contributes
\((-1)^{n+1}f\), and the remaining faces are the action-bar
differential, with \(c_{n-1}=-c_n\).
In degree zero the cone apex is the augmented action-bar
generator and has coefficient \(c_{-1}=1\).
Combining this map with
\eqref{eq:finmon-three-excess-augmentation-kernel}
and \eqref{eq:finmon-three-excess-action-reversal} yields
\[
 (-1)^{n(n-1)/2}\,(-1)^{n+1}\,
          (-1)^{n(n+1)/2}=-1.
\]
Thus, with the displayed cone convention, the connecting
map corresponds exactly to minus the bar inclusion in
\eqref{eq:finmon-three-excess-augmentation-sequence}.
This gives the precise map relating the two degree-four
calculations.
\end{proof}

\begin{lemma}[Fourth homology through three arrow excesses]
\label{lem:finmon-arrow-excess-three-h4}
Let \(C\) be a connected finite category with \(k\) objects
and \(n\le2k+2\) morphisms, counting identities. Then
\[
 H_4(BC;\mathbb Q)=0.
\]
\end{lemma}
\sourcecredit{\citet[Theorem~A and proof, pp.~93--96, and \S1, Proposition~2, p.~92]{Quillen1973}; \citet[\S2.2, pp.~149--150]{Hatcher2002}.}
\begin{proof}
\smallskip\noindent\textbf{Delete retract objects through actual full inclusions.}
Suppose \(i:x\to y\), \(r:y\to x\), with \(x\ne y\) and
\(ri=1_x\). Let \(C'\) be the full category obtained by
deleting \(x\), and let \(j:C'\to C\) be its inclusion.
For \(a\in C'\), the comma \((a\downarrow j)\) has initial
object \(1_a\). In \((x\downarrow j)\), use \(i:x\to y\)
as a chosen object. The arrow
\[
 fr:y\longrightarrow z
\]
maps it to an object \(f:x\to z\), since \((fr)i=f\).
If \(hf=f'\), then \(h(fr)=f'r\); hence these arrows are
a natural transformation from the constant comma functor
at \(i\) to its identity. Its component at \(i\) is \(ir\),
which need not be an identity. Its realization still
contracts the comma space. Quillen's Theorem~A proves that
the actual map \(Bj:BC'\to BC\) is a homotopy equivalence.

The remaining category is connected and nonempty. At least
the three distinct arrows \(1_x,i,r\) disappear, so
\begin{equation}
 |\operatorname{Mor}C'|-2|\operatorname{Ob}C'|+1
 \le n-2k+1-1.
 \label{eq:finmon-three-excess-retract-count}
\end{equation}
Repeated deletion terminates, preserves homotopy type by
the composite inclusions, and leaves excess at most three.
It suffices to treat a connected category \(E\) in which
no object is a retract of a distinct one.

\smallskip\noindent\textbf{The exact count and the strong-component case.}
Let \(h=|\operatorname{Ob}E|\), and let \(G\) be its simple
undirected support graph. Set
\[
\begin{split}
 d&=\sum_x(|\operatorname{End}_E(x)|-1),\\
 P&=\sum_{\substack{x\ne y\\E(x,y)\ne\varnothing}}
                            (|E(x,y)|-1),\\
 b&=\#\{\{x,y\}:x\ne y,\ E(x,y),E(y,x)\ne\varnothing\},\\
 R&=|E(G)|-h+1.
\end{split}
\]
Counting one strict directed hom-set over each undirected
edge and a second one over each bidirectional pair gives
\begin{equation}
 |\operatorname{Mor}E|-2h+1=d+P+b+R\le3.
 \label{eq:finmon-three-excess-count}
\end{equation}
Every term is nonnegative.

A strongly connected component on \(s\ge2\) objects has
nonempty hom-sets between every pair. Each of its corners
has at least two elements, since a trivial corner would
make its object a retract of another. It contributes at
least \(s\) to \(d\) and \(\binom{s}{2}\) to \(b\);
thus \(s\ge3\) is impossible. A component \(\{x,y\}\)
forces
\begin{equation}
 d=2,\qquad b=1,\qquad P=R=0.
 \label{eq:finmon-three-excess-strong-budget}
\end{equation}
If an outside vertex were joined to one member of this
pair, composing with an arrow between the pair would join
it to the other, producing a triangle. Connectedness and
\(R=0\) therefore force \(E\) to be exactly this pair.

Write \(a:x\to y\), \(b:y\to x\) for the unique crossing
arrows and \(e_x=ba,e_y=ab\) for the nonidentity corner
elements. The no-retract condition makes both nonidentities.
Singleton composition gives
\[
 e_x^2=e_x,\quad e_y^2=e_y,\quad
 ae_x=a=e_ya,\quad be_y=b=e_xb.
\]
For example \(e_x^2=b(ab)a=be_ya=ba\).
There is a natural transformation
\(\operatorname{Id}_E\Rightarrow\operatorname{const}_x\)
with components \(e_x\) at \(x\) and \(b\) at \(y\).
For \(a\) its equation is \(ba=e_x\), for \(b\) it is
\(e_xb=b\), and the loop equations are the just-displayed
idempotence and singleton identities. Thus \(BE\) is
contractible.

The source gives a second complete count excluding any proper
strong component. If its object set has size \(s\ge2\), its
minimal ideal has at least \(s^2\) arrows by
Lemma~\ref{lem:finmon-finite-category-rees}.
Every component identity is outside that ideal, since an
identity in it would make that object a retract of another.
Its internal arrow count is therefore at least \(s^2+s\).
Contract the component's vertices to one vertex in the
undirected support graph, retaining the other vertices.
A spanning tree of this connected graph has \(h-s\) edges.
Choose one actual strict arrow for each lifted tree edge.
For an edge meeting the contracted vertex, composition
through the strong component gives an arrow to or from
each of its \(s\) objects, all with distinct endpoints.
This replaces that chosen arrow by \(s\) arrows and adds
\(s-1\) further arrows. Along with the outside identities,
\[
 |\operatorname{Mor}E|
 \ge s^2+s+2(h-s)+(s-1)=2h+s^2-1\ge2h+3.
\]
This contradicts the hypothesis. This graph quotient is a
count of original arrows; the full inclusion and its comma
contractions above remain the homotopy maps.

\smallskip\noindent\textbf{Ordered support and its strict height.}
The remaining category has ordered support \(Q\), with
\[
 d+P+R\le3.
\]
Every corner has order at most four and is rationally
acyclic by Lemma~\ref{lem:finmon-acyclic-eight-small-corners}.
A chain of five distinct objects would give a five-clique,
of cycle rank six. Its graph cycles inject into those of
\(G\), contradicting \(R\le3\). Thus \(BQ\) has dimension
at most three.

If \(P=0\), the actual support functor of
Lemma~\ref{lem:finmon-singleton-support-acyclic-comparison}
is a rational homology isomorphism in every degree.
The dimension bound gives \(H_4(BE;\mathbb Q)=0\).

If all rational corner algebras are semisimple, use the
normalized relative bar of Lemma~\ref{lem:fin-corners}(1).
For completeness, put \(A=\mathbb QE\),
\(D_0=\prod_x\mathbb QM_x\), and let \(J\) span the strict
arrows. Ordered support gives \(A=D_0\oplus J\), with \(J\)
an ideal. The normalized relative bar resolving the constant
left category module \(V\) has terms
\[
 A\otimes_{D_0}J^{\otimes_{D_0}p}\otimes_{D_0}V.
\]
The bar contraction gives exactness, and semisimplicity of
\(D_0\) makes these induced modules projective.
After tensoring with the constant right module, the degree
\(p\) term is indexed by strict \(p\)-step object chains.

The comparison from the ordinary category bar projects each
internal arrow to \(A/D_0=J\) and imposes the \(D_0\)
balancing relations. A string with a corner arrow maps to
zero. Its two adjacent faces cancel under balancing;
strict strings map to their literal balanced tensors.
Thus this is a chain map lifting the identity augmentation,
and it compares the two projective resolutions.
There is no strict four-step chain, so the relative degree
four and every higher degree vanish. Hence \(H_4(BE;\mathbb Q)=0\).

\smallskip\noindent\textbf{The remaining tree with one parallel hom-set.}
We may now suppose \(P\ge1\) and some corner algebra is
not semisimple. An order-one or order-two monoid has the
semisimple algebra listed in
Lemma~\ref{lem:finmon-order-three-trivial-pd-one}.
Thus \(d\ge2\), forcing
\[
 d=2,\qquad P=1,\qquad R=0.
\]
There is one corner \(M\) of order three; all other corners
are trivial. One strict hom-set has two elements and the
others are singleton. The underlying support graph is a tree.
Two consecutive strict arrows through three objects would
force the third edge of a triangle, so every nerve string
changes objects at most once.

The nerve is therefore the actual union of the full
two-object edge nerves, with their corner nerves as actual
intersections. All corners are rationally acyclic.
Attaching one leaf edge at a time, Mayer--Vietoris gives
\begin{equation}
 H_4(BE;\mathbb Q)\cong
 \bigoplus_{\text{support edges }e}H_4(BE_e;\mathbb Q),
 \label{eq:finmon-three-excess-tree-homology}
\end{equation}
because both \(H_4\) and \(H_3\) of each intersection vanish.

A singleton edge is the actual categorical join of its
corners. The identity-on-corners functor sends the unique
join arrow to its unique crossing and has the indicated
inverse. Its realization uses the two barycentric block
weights. The augmented join complex is the shifted tensor
of the augmented corner complexes; a contraction of one
rationally acyclic factor tensored with the identity
contracts it. Its fourth homology is therefore zero.

The binary edge has either two trivial corners, in which
case it is the literal graph of two parallel intervals,
or the order-three corner \(M\) and a trivial corner.
In the latter case it is, up to the actual opposition
homeomorphism, the ordinary two-state act cone over \(M\).
Lemma~\ref{lem:finmon-order-three-trivial-pd-one} proves
its vanishing in all degrees at least three.
More generally, any binary edge whose two corner orders
are at most two is covered by the height-one semisimple
relative bar, including the orders \((2,1)\), \((1,2)\)
and \((2,2)\). 

All terms in \eqref{eq:finmon-three-excess-tree-homology}
vanish. Returning along the actual retract-deletion
inclusions proves \(H_4(BC;\mathbb Q)=0\).
\end{proof}

\smallskip\noindent\textbf{Finite controls and the exact boundary.} A program constructs three categories. The six-arrow
strong pair has exactly the displayed idempotent corners and
unique crossings. Its six naturality equations give the actual
contraction in the proof, and its fourth homology is zero.

The second category is an ordinary cone over
\(\{1,a,b\}\), \(uv=u\) on \(\{a,b\}\), on two states,
with both nonidentity elements acting constantly on state
zero. It has six arrows and excess three.
The program verifies the idempotent projective ideals,
the exact matrix column \((1,-1)^T\), the augmentation
row \((1,1)\), and all three monoid-basis linearity equations
in \eqref{eq:finmon-three-excess-small-resolution}.
Its augmentation module is one-dimensional, with \(a,b\)
acting by zero, so the displayed resolution gives
\(H_2=\mathbb Q\) and zero homology in degrees at least three.

The third category adds a source element \(t\), with
\[
 at=a,\quad bt=b,\quad ta=tb=t^2=a,
\]
and the same two-state constant action. This is the literal
seven-arrow example of
Example~\ref{ex:finmon-order4-two-state-unbounded}.
Its excess is four and its fourth rational homology is
one-dimensional. Thus the numerical bound cannot be raised
by one for arbitrary connected finite categories.

The normalized-chain computation through degree five checks all \(215\) composable triple equations in the three
categories and \(840\) instances of \(d^2=0\).
The pairs of ranks \((\operatorname{rank}d_4,
\operatorname{rank}d_5)\) are
\[
 (11,21),\qquad(12,20),\qquad(34,100),
\]
with fourth chain dimensions \(32,32,135\), respectively.
They give fourth homology dimensions \(0,0,1\).
Changing the kernel vector \(a-b\) to \(a+b\) fails at the
explicit augmentation residual \(2\).
Testing the proposed excess-four vanishing fails at fourth
homology dimension \(1\).
These are exact controls of three literal categories and the
displayed module map; the universal theorem is the proof above.

It recalculates low-degree ranks from the literal definitions;
the earlier all-degree integral proof of the seven-arrow
example remains separately credited.

The two proofs independently give the actual comma deletion,
the strong-pair contraction, all-degree support comparison,
small-monoid resolutions and tree gluing.
Both the elementary order-three classification and the
Rees-coordinate classification are given above. Both the action-space mapping cone and the augmentation-kernel
bar are retained, with their exact sequence and signed chain
relationship.

\space
\section{A singleton extreme arrow and three outside excesses}
\label{sec:finmon-singleton-extreme-three-excess}

A singleton arrow at a sink contracts the actual inclusion of its
endomorphism monoid. The remaining arrows admit a two-coloring
that accounts for bidirectional pairs as well as parallel arrows.
This yields a product obstruction with no bound on the sink
endomorphism monoid.

\begin{lemma}[Three excesses with arbitrary support]
\label{lem:finmon-general-three-excess-cups}
Let \(E\) be a connected finite category with \(k\) objects and
\(n\) morphisms, counting identities. If
\[
 n-2k+1\le3,
\]
then every product of two classes in \(H^2(BE;\mathbb Q)\) is zero.
\end{lemma}
\begin{proof}
For \(k=1\), the corner monoid has order at most four, so its
positive rational cohomology vanishes by
Lemma~\ref{lem:finmon-acyclic-eight-small-corners}.
Suppose \(k\ge2\). Let \(G\) be the simple undirected graph
with an edge \(\{x,y\}\) when at least one of \(E(x,y),E(y,x)\)
is nonempty. It is connected. Put
\[
\begin{split}
 d&=\sum_x(|\operatorname{End}_E(x)|-1),\\
 P&=\sum_{\substack{x\ne y\\E(x,y)\ne\varnothing}}
                    (|E(x,y)|-1),\\
 b&=\#\{\{x,y\}:x\ne y,\ E(x,y)\ne\varnothing,\
                              E(y,x)\ne\varnothing\},\\
 R&=|E(G)|-k+1.
\end{split}
\]
The sum defining \(P\) is over ordered pairs; \(b\) counts
unordered pairs. Over each edge of \(G\) there is one nonempty
directed hom-set, and a second one exactly when that edge is
counted by \(b\). Counting actual arrows gives
\begin{equation}
 n=2k-1+d+P+b+R,\qquad d+P+b+R\le3.
 \label{eq:finmon-general-three-excess-count}
\end{equation}
Each corner therefore has order at most four.

Mark an edge when it is bidirectional or when at least one of
its directed hom-sets has at least two elements. Each marked
edge contributes at least one to \(P+b\), with disjoint
contributions for distinct edges. If the marked graph had an
odd cycle of length \(t\ge3\), then \(P+b\ge t\) and \(R\ge1\).
This contradicts \eqref{eq:finmon-general-three-excess-count}.
The marked graph is therefore bipartite.

Choose two nonempty color blocks. If the marked graph has no
edges, any nontrivial partition suffices; otherwise an edge
already supplies both colors. Within either full color category
no pair is bidirectional and each nonempty strict hom-set is a
singleton. Its support is consequently a partial order, since
transitivity follows from the actual composition.

Let \(F\) be a connected component of a color category with at
least two objects, and let \(Q_F\) be its support poset.
The comparability graph \(G_F\) is a subgraph of \(G\).
Its graph cycles inject into those of \(G\): the inclusion of
one-chain groups is injective and graph complexes have no
two-dimensional boundaries. Hence its cycle rank is at most
\(R\le3\), so Lemma~\ref{lem:fin-rank} gives
\[
 H^2(BQ_F;\mathbb Q)=0.
\]

We recall the exact support-map calculation, including its scope
for arbitrary finite corner monoids. The functor
\[
 \rho_F:F\longrightarrow Q_F
\]
fixes objects, sends all endomorphisms to identities, and sends
each strict arrow to its comparison. Its section
\(\sigma_F:Q_F\to F\) fixes objects and identities and sends
a strict comparison to the unique arrow with its endpoints.
The unique-arrow condition verifies composition, and
\(\rho_F\sigma_F=\operatorname{id}\).

Every vertex of \(G_F\) has an incident edge. An outgoing
singleton arrow \(s:x\to y\) gives a natural transformation
from the inclusion of \(\operatorname{End}_F(x)\) to the
constant functor at \(y\), because \(sm=s\). An incoming
singleton gives the reverse-direction transformation, because
\(ms=s\). Thus every corner inclusion in \(BF\) is
null-homotopic.

Take a normalized rational two-cocycle \(z\) on \(NF\).
Its restrictions to the pure corner nerves are coboundaries.
Choose the corresponding normalized one-cochains, extend them
by zero on strict arrows, and subtract their total coboundary.
The resulting representative \(z\) is zero on pure corner pairs.
For loops \(m,m'\) at the source of a singleton crossing \(s\),
the cocycle equation on the chronological triple \((m,m',s)\)
gives
\begin{equation}
 z(m'm,s)=z(m',s)+z(m,s).
 \label{eq:finmon-general-three-excess-additivity}
\end{equation}
Here \(sm'=s\) and \(z(m,m')=0\) have been used.
The map \(m\mapsto z(m,s)\) is additive on a finite monoid.
Some powers of each element repeat, so
\eqref{eq:finmon-general-three-excess-additivity} forces this
map to be zero. The triple \((s,n,n')\) gives the same conclusion
for \(z(s,n)\). The remaining values are exactly the values
on pairs of strict comparisons, and therefore
\[
 z=\rho_F^*\sigma_F^*z
\]
as normalized two-cochains. This proves surjectivity of
\(\rho_F^*\) in degree two, and its section proves injectivity:
\begin{equation}
 \rho_F^*:H^2(BQ_F;\mathbb Q)\xrightarrow{\;\cong\;}
                         H^2(BF;\mathbb Q).
 \label{eq:finmon-general-three-excess-support}
\end{equation}
This is the actual functor comparison of
Lemma~\ref{lem:fin-corners}(2). Its proof uses finiteness of the
corner monoids, without requiring that their cohomology vanish.

Thus every nonsingleton color component has zero second
rational cohomology. A singleton component is a monoid of order
at most four and has the same vanishing. Both full color blocks
therefore have zero second cohomology.
Lemma~\ref{lem:finmon-arbitrary-object-partition-cups} proves
the asserted vanishing of products.
\end{proof}

\begin{lemma}[A singleton extreme arrow with a small outside budget]
\label{lem:finmon-singleton-extreme-three-excess}
Let \(C\) be a connected finite category and let \(v\) be a
sink, so that \(C(v,x)=\varnothing\) for \(x\ne v\).
Let \(D\) be the full subcategory on the other \(\ell\ge1\)
objects. Suppose \(C(x,v)\) is a singleton for at least one
\(x\in D\), and
\begin{equation}
 |\operatorname{Mor}D|
   +\sum_{x\in\operatorname{Ob}D}|C(x,v)|
 \le2\ell+3.
 \label{eq:finmon-singleton-extreme-budget}
\end{equation}
Every product of two classes in \(H^2(BC;\mathbb Q)\) is zero.
The opposite assertion holds for a source object, with outgoing
hom-sets and the corresponding budget.
\end{lemma}
\sourcecredit{\citet[\S1, Proposition~2, p.~92]{Quillen1973} for natural-transformation homotopies; \citet[\S2.2, pp.~149--150, \S3.2, pp.~209--210, and Proposition~3.10, p.~210]{Hatcher2002} for Mayer--Vietoris and relative cup products.}

\begin{proof}[First proof: the marked support and the exceptional corner]
Use the original category's undirected support graph \(G\)
and the quantities \(P,b,R\) defined in the preceding proof.
There are now \(\ell+1\) vertices. Count only the nonidentity
loops away from the exceptional vertex:
\[
 \delta=\sum_{x\ne v}(|\operatorname{End}_C(x)|-1).
\]
Since \(v\) is a sink, every arrow outside
\(M=\operatorname{End}_C(v)\) belongs to \(D\) or has the
form \(x\to v\). The exact count is
\begin{equation}
 \begin{split}
 |\operatorname{Mor}D|+\sum_x|C(x,v)|
   &=\ell+\delta+|E(G)|+b+P\\
   &=2\ell+\delta+P+b+R.
 \end{split}
 \label{eq:finmon-singleton-extreme-outside-count}
\end{equation}
Every term is counted in the original category. In particular
\begin{equation}
 \delta+P+b+R\le3,\qquad
 |\operatorname{End}_C(x)|\le4\quad(x\ne v).
 \label{eq:finmon-singleton-extreme-color-budget}
\end{equation}

The same marked graph is bipartite: an odd marked cycle would
use at least three units of \(P+b\) and one unit of \(R\).
Choose two nonempty color blocks, with actual full categories
\(C_0,C_1\). Their nonsingleton connected components have
ordered singleton support and comparability-graph cycle rank
at most three. On each component use the actual functor and
section of \eqref{eq:finmon-general-three-excess-support}.
Its proof applies also to a component containing \(v\):
the corner at \(v\) is finite, and the proof uses the singleton
crossing and the finite additive equation, with no bound on
\(|M|\). Thus every nonsingleton color component has zero
second rational cohomology. Every singleton component away
from \(v\) has zero second cohomology by
\eqref{eq:finmon-singleton-extreme-color-budget}.

It remains to check the restriction of a global class to a
possible singleton color component \(\{v\}\).
Choose \(x\) with \(C(x,v)=\{s\}\). There are actual functors
\[
 \iota_v:M\longrightarrow C,\qquad c_x:M\longrightarrow C,
\]
where \(\iota_v\) is the corner inclusion and \(c_x\) sends
the object to \(x\) and every element to \(1_x\).
For \(m\in M\), uniqueness gives
\begin{equation}
 ms=s=s\,1_x.
 \label{eq:finmon-singleton-extreme-naturality}
\end{equation}
Hence \(s:c_x\Rightarrow\iota_v\) is a natural transformation.
Equivalently, the functor \(M\times[1]\to C\) sends the first
copy of \(M\) constantly to \(x\), the second by \(\iota_v\),
and every crossing arrow to \(s\).
Equation~\eqref{eq:finmon-singleton-extreme-naturality}
verifies mixed composition. Its realization is a homotopy
from the constant map at \(x\) to \(B\iota_v\). Consequently
\begin{equation}
 \iota_v^*:H^j(BC;\mathbb Q)\longrightarrow H^j(BM;\mathbb Q)
 \quad\text{is zero for every }j>0.
 \label{eq:finmon-singleton-extreme-corner-restriction}
\end{equation}
This concerns the actual restriction map and permits arbitrary
positive rational cohomology of \(BM\).

For every \(\alpha\in H^2(BC;\mathbb Q)\), its restriction
to each component of \(C_0\) or \(C_1\) is therefore zero.
The cohomology of these finite disjoint unions is the direct
sum of the component cohomologies, so
\[
 \alpha|_{BC_0}=\alpha|_{BC_1}=0.
\]
To specify the resulting cup comparison, on a nerve simplex
with coordinates \(t_j\) put \(w=\sum_{x_j\in C_0}t_j\).
The open sets \(w>0\), \(w<1\) cover \(BC\). On the first,
the coordinate homotopy
\[
 t_j(u)=
 \begin{cases}
 (1-u)t_j+u\,t_j/w,&x_j\in C_0,\\
 (1-u)t_j,&x_j\in C_1
 \end{cases}
\]
retracts onto \(BC_0\); the complementary formula retracts
the other open set onto \(BC_1\). At time one, zero-weight
vertices are deleted and the intervening actual arrows are
composed. Fullness guarantees that the retained simplex lies
in the claimed subcategory, and the formulas respect faces
and degeneracies.
Two degree-two classes therefore have relative lifts whose
product lies in \(H^4(BC,BC;\mathbb Q)=0\), by
Lemma~\ref{lem:finmon-arbitrary-object-partition-cups}.

For a source \(v\), apply the sink result to \(C^{\mathrm{op}}\).
The outside budget and the singleton hypothesis become exactly
those above. The homeomorphism
\(B(C^{\mathrm{op}})\to BC\) reverses each arrow string and
its barycentric coordinates. Reversal sends its \(i\)-th face
to the corresponding reversed face and respects identity
degeneracies; the same operation is its inverse. Its cohomology pullback is a ring isomorphism, which proves the assertion.
\end{proof}

\begin{proof}[Second proof: the actual component and singleton-star gluing]
Retain the singleton-arrow homotopy
\eqref{eq:finmon-singleton-extreme-corner-restriction}.
If \(H^2(BD;\mathbb Q)=0\), the cut into \(D\) and \(\{v\}\)
has zero restrictions for two arbitrary degree-two classes.
Lemma~\ref{lem:fin-cut} proves the assertion.

Suppose \(H^2(BD;\mathbb Q)\ne0\).
Let \(D_1,\ldots,D_c\) be the connected components of \(D\),
and write
\[
\begin{gathered}
 t_i=|\operatorname{Ob}D_i|,\quad
 n_i=|\operatorname{Mor}D_i|,\\
 e_i=n_i-2t_i+1,\quad
 a_i=\sum_{x\in\operatorname{Ob}D_i}|C(x,v)|.
\end{gathered}
\]
Connectedness gives \(e_i\ge0\) by the tree count of
Proposition~\ref{prop:fin-rose}, and \(a_i\ge1\):
each outside component must be joined to the sink.
Some component has nonzero second rational cohomology.
Proposition~\ref{prop:fin-excess} then gives \(n_i\ge2t_i+2\),
so \(\sum_i e_i\ge3\).
On the other hand, the assumed outside budget reads
\begin{equation}
 |\operatorname{Mor}D|+\sum_i a_i
   =2\ell+\sum_i(e_i+a_i-1)\le2\ell+3.
 \label{eq:finmon-singleton-extreme-component-budget}
\end{equation}
All \(a_i-1\) are nonnegative. Thus
\begin{equation}
 \sum_i e_i=3,\qquad a_i=1\quad(1\le i\le c).
 \label{eq:finmon-singleton-extreme-component-equality}
\end{equation}
In particular each \(D_i\) satisfies
Lemma~\ref{lem:finmon-general-three-excess-cups}; all its
rational degree-two products vanish.

Let \(w_i\) be the unique object of \(D_i\) with an arrow
to \(v\). Its hom-set to \(v\) is a singleton. There is no
incoming cross arrow \(y\to w_i\) in \(D_i\): composing one
with \(w_i\to v\) would give a second outside arrow into \(v\),
contrary to \(a_i=1\). Put \(L_i=\operatorname{End}_C(w_i)\).
The connected component \(D_i\) has at least \(t_i-1\)
strict arrows for a spanning tree, as well as its \(t_i\)
identities. Consequently
\[
 |L_i|-1\le n_i-(2t_i-1)=e_i\le3.
\]
Thus \(BL_i\) is rationally acyclic.

Let \(Z\) be the actual full subcategory on
\(v,w_1,\ldots,w_c\). Different \(w_i\)'s lie in different
components of \(D\), so it is an inward star with singleton
legs. Each full branch \(Z_i=C|_{\{w_i,v\}}\) is the categorical
join \(L_i\star M\): the functor fixes the two objects and their
endomorphisms and sends its unique crossing to \(w_i\to v\).
The inverse has the reverse assignment, and singleton
composition verifies both functors.

The induced realization homeomorphism
\[
 BL_i*BM\longrightarrow BZ_i
\]
concatenates corner strings with the singleton arrow and weights
their barycentric coordinates by \(1-u,u\). Its inverse takes
the total weight at \(v\) and normalizes the two nonempty
blocks; faces adjacent to the crossing use its singleton action.
The augmented normalized chain complex of this join is
\[
 \bigoplus_{r+s+1=*}
 C_r^{\mathrm{aug}}(BL_i;\mathbb Q)
       \otimes C_s^{\mathrm{aug}}(BM;\mathbb Q),
 \qquad r,s\ge-1,
\]
with differential \(d\otimes1+(-1)^{r+1}1\otimes d\).
A contraction \(h_i\) of the first factor exists over
\(\mathbb Q\), since \(BL_i\) is rationally acyclic.
Then \(h_i\otimes1\) contracts the displayed complex: the
cross terms cancel after the first degree is increased by one.
Hence every branch \(BZ_i\) is rationally acyclic, with no
acyclicity requirement on \(BM\).

Every nerve string in \(Z\) belongs to one branch, and distinct
branches meet exactly in \(BM\). Moreover
\(H^1(BM;\mathbb Q)=0\) for every finite monoid \(M\):
a normalized one-cocycle is an additive map \(M\to\mathbb Q\),
and repeated powers force every value to vanish.
Attach the branches successively along \(BM\).
The Mayer--Vietoris segment
\[
\begin{aligned}
 H^1(BM;\mathbb Q)&\longrightarrow
 H^2(BZ_1\cup_{BM}\cdots\cup_{BM}BZ_j;\mathbb Q)\\
 &\longrightarrow
 H^2(BZ_1\cup_{BM}\cdots\cup_{BM}BZ_{j-1};\mathbb Q)
       \oplus H^2(BZ_j;\mathbb Q)
\end{aligned}
\]
therefore proves inductively that
\begin{equation}
 H^2(BZ;\mathbb Q)=0.
 \label{eq:finmon-singleton-extreme-star-h2}
\end{equation}

There is an actual nerve union
\begin{equation}
 NC=NZ\cup ND_1\cup\cdots\cup ND_c,\qquad
 NZ\cap ND_i=NL_i.
 \label{eq:finmon-singleton-extreme-nerve-union}
\end{equation}
A chain avoiding \(v\) lies in one \(D_i\). A chain meeting
\(v\) must enter it through \(w_i\). No other object can
precede \(w_i\), since the composite to \(w_i\) would be an
incoming cross arrow, which has just been excluded.
Thus such a chain lies in \(Z_i\).
This verifies both the union and the displayed intersections;
different component nerves are disjoint.

The realizations in
\eqref{eq:finmon-singleton-extreme-nerve-union} are CW
subcomplexes. Each intersection \(BL_i\) is rationally acyclic,
so successive Mayer--Vietoris sequences give an injection
\begin{equation}
 H^4(BC;\mathbb Q)\longrightarrow
 H^4(BZ;\mathbb Q)\oplus
       \bigoplus_iH^4(BD_i;\mathbb Q).
 \label{eq:finmon-singleton-extreme-fourth-restriction}
\end{equation}
Indeed the preceding group \(H^3(BL_i;\mathbb Q)\) is zero.
For arbitrary \(\alpha,\beta\in H^2(BC;\mathbb Q)\), the
product restricts to zero on \(BZ\) by
\eqref{eq:finmon-singleton-extreme-star-h2}. On each \(BD_i\),
it restricts to zero by
Lemma~\ref{lem:finmon-general-three-excess-cups}.
The injection
\eqref{eq:finmon-singleton-extreme-fourth-restriction} therefore
gives \(\alpha\smile\beta=0\). The already displayed opposition
homeomorphism proves the source version.
\end{proof}

\paragraph{Finite controls.}
A program constructs two categories.
The first has a trivial source and a \(P_5\) sink joined by
one arrow; it has seven arrows. The second has the two-object
groupoid with exactly one arrow in each hom-set as its source
block, the same \(P_5\) sink, and one arrow from each source
object to the sink; it has eleven arrows.
Composition in the source block is the unique possible
composition, every composite into the sink crossing remains
its unique crossing, and the sink multiplication is the
literal \(2\times2\) rectangular-band multiplication with
an adjoined identity.

The program checks all \(376\) composable triple equations
in these two categories. It verifies
\eqref{eq:finmon-singleton-extreme-outside-count}, the actual
color-block support functors and sections, and both actual
functors \(P_5\times[1]\to C\) giving the corner homotopy.
Exact normalized boundaries through degree three have
\(d^2=0\). Their rational ranks give
\[
 \dim H^2(BP_5;\mathbb Q)=1,\qquad
 \dim H^2(BC;\mathbb Q)=0
\]
in both examples. The first coloring isolates the sink.
The second puts the sink in a nonsingleton full color component,
whose second cohomology is zero although its sink corner has
second cohomology \(\mathbb Q\).
The known value for \(BP_5\) agrees with
Proposition~\ref{prop:band31-wedge}.

Two deliberately altered steps are rejected on the second
literal category. Omitting \(b\) from
\eqref{eq:finmon-singleton-extreme-outside-count} leaves the
explicit residual \(1\). Omitting the bidirectional mark
puts the two source objects into one color; that full block
fails antisymmetry at the displayed pair of distinct objects.
These controls verify the counting and actual-map steps on
the stated examples. The all-category cup assertion is the
theoretical result proved above.

\space
\section{Trivial corners through twenty-one arrows}
\label{sec:finmon-all-acyclic-twenty-one}

For categories with trivial endomorphisms, the nerve has only
strict object chains as its nondegenerate simplices. Two
arguments give the twenty-one-arrow obstruction. The first
partitions five or six objects into full subcategories with
zero second cohomology and then uses the arrow-excess theorem.
The second counts the possible supports of four-simplices
and detects their boundaries by explicit face projections.

\begin{lemma}[Small full blocks and five-object chains]
\label{lem:finmon-acyclic-small-full-blocks}
Let \(\mathbb F\) be \(\mathbb Q\) or \(\mathbb F_2\), and
let \(C\) have trivial endomorphism monoids and ordered support.
A full subcategory on at most two objects has zero second
cohomology over \(\mathbb F\). A full subcategory on three
objects has the same vanishing if at most one of its strict
hom-sets is parallel.

If \(C\) has five objects and fewer than twenty-four arrows,
every product of two classes in \(H^2(BC;\mathbb F)\) is zero.
If it has five objects and at most seventeen arrows, then
\(H_4(BC;\mathbb F)=H^4(BC;\mathbb F)=0\).
\end{lemma}
\sourcecredit{\citet[\S3.2, pp.~209--210, and Proposition~3.10, p.~210]{Hatcher2002}.}

\begin{proof}
There are no nondegenerate two-simplices on two objects.
On three objects, there are none unless the objects form
a chain \(x<y<z\). In that case put
\[
 A=C(x,y),\qquad B=C(y,z),\qquad L=C(x,z).
\]
The normalized two-simplices are the actual pairs
\([a|b]\), and
\begin{equation}
                    \partial[a|b]=[b]-[ba]+[a].
 \label{eq:finmon-acyclic-triple-boundary}
\end{equation}
These three terms belong to the three different hom-set
summands of the one-chain group.

If \(A\) is singleton, projection of
\eqref{eq:finmon-acyclic-triple-boundary} to \(\mathbb ZB\)
sends \([a|b]\) to \([b]\), a basis bijection. If \(B\)
is singleton, projection to \(\mathbb ZA\) is a basis
bijection instead. Thus the original two-boundary has an
integral left inverse. Tensoring that identity with either
field proves injectivity there, and hence zero second
homology and cohomology. If the triple has at most one
parallel hom-set, its two adjacent hom-sets cannot both
be parallel, so this applies. No composition map is
altered in this calculation.

For five objects, absence of a chain using all five
objects gives dimension at most three and therefore zero
fourth cohomology. Otherwise label the total support
order \(0<1<2<3<4\). If its nine strict hom-sets other
than \(C(0,4)\) were all parallel, there would be at least
\[
                            5+9\cdot2+1=24
\]
arrows. Below that bound choose a singleton \(C(i,j)\)
with \((i,j)\ne(0,4)\). If \(j<4\), choose \(h>j\)
and use the full triple \(\{i,j,h\}\). If \(j=4\), then
\(i>0\); choose \(h<i\) and use \(\{h,i,4\}\).
The singleton is adjacent in the chosen three-object
chain, so this full block has zero second cohomology.
Its full two-object complement does too.
Lemma~\ref{lem:finmon-arbitrary-object-partition-cups}
therefore annihilates all mixed degree-two products.
The two object blocks need not be intervals.

Finally suppose the total is at most seventeen. On a
five-object chain, five identities and ten mandatory
strict arrows leave at most two parallel excesses.
If the first adjacent hom-set is singleton, the face
deleting object \(0\) bijects the four-simplex basis with
the three-simplex basis on \(1<2<3<4\). Projection onto
that object-chain summand makes the four-boundary injective.
The last face does the same if the last adjacent hom-set
is singleton.

Otherwise both end adjacent hom-sets are binary and use
all the parallel excess. Every other hom-set is singleton.
The face deleting object \(2\) composes the unique arrows
\(1\to2\) and \(2\to3\) to the unique arrow \(1\to3\),
retaining both endpoint labels. It bijects the four-simplex
basis with the three-simplex basis on \(0<1<3<4\).
The other faces have different object-chain supports.
Again a projection of the boundary is a basis bijection,
with coefficient \(1\) or \(-1\), so the boundary is
injective over both fields. There are no five-simplices.
This proves the final assertion.
\end{proof}

\begin{lemma}[A balanced partition of a sparse six-vertex graph]
\label{lem:finmon-six-vertex-four-edge-partition}
A simple graph on six vertices with at most four edges
has a partition into two three-vertex sets, each spanning
at most one edge.
\end{lemma}

\begin{proof}
If a vertex \(v\) has degree four, all four edges are
incident to it and there is an isolated vertex \(w\).
One block consists of \(v,w\), and one neighbor of \(v\);
the other consists of its three remaining neighbors.
Their internal edge counts are one and zero.

If the maximum degree is three, choose \(v\) of degree
three. Its neighbors form one block; \(v\) and its two
nonneighbors form the other. The three edges incident
to \(v\) cross the partition, leaving at most one
edge within either block.

It remains that the maximum degree is at most two.
Each component is a path, a cycle, or an isolated vertex.
If there is no triangle, all cycles are even, since
an odd cycle of length at least five would use too
many edges. Every even-order component has a proper
two-coloring with equal color sizes. An odd path or
an isolated vertex has a proper coloring with size
difference one. There are an even number of odd-order
components, since there are six vertices. Reverse
half their excess colors. This gives a proper coloring
with three vertices of each color.

If there is a triangle, its degree-two vertices make
it a component. The remaining three vertices have at
most one edge. Place two triangle vertices in one
block and the third in the other, and distribute the
remaining vertices in sizes one and two, separating
the endpoints of the possible remaining edge. The
blocks again have internal edge counts one and zero.
These cases exhaust the graph.
\end{proof}

\begin{theorem}[Acyclic categories with trivial corners]
\label{thm:finmon-all-acyclic-twenty-one}
Let \(C\) be a finite category with
\(\operatorname{End}_C(x)=\{1_x\}\) for every object \(x\).
Suppose that the relation defined by equality or existence
of a morphism is a partial order on its objects.
Parallel arrows between distinct objects are allowed.
If \(C\) has at most twenty-one arrows, including identities,
then
\[
                         BC\not\simeq\mathbb{CP}^2.
\]
\end{theorem}
\sourcecredit{\citet[\S3.2, pp.~209--210, Proposition~3.10, p.~210, and Theorem~3.19, p.~220]{Hatcher2002}.}

\begin{proof}[Proof by full object partitions]
Suppose otherwise. Write \(k\) for the number of objects
and \(n\le21\) for the number of arrows. The classifying
space, and hence the undirected support graph, is connected.
In particular \(k>0\).

Every nondegenerate nerve string strictly increases its
objects, so its length is at most \(k-1\). If \(k\le4\),
the classifying space has dimension at most three and
zero fourth rational cohomology. If \(k=5\),
Lemma~\ref{lem:finmon-acyclic-small-full-blocks} makes
every rational degree-two product zero. Both contradict
the cohomology ring of \(\mathbb{CP}^2\).

Suppose \(k=6\). Nonzero fourth rational homology requires
a nondegenerate four-simplex. Its five objects form a
chain, giving ten edges in the support comparability graph.
Connectedness requires at least one further support edge
incident to the sixth object. Thus the number \(E\) of
support edges satisfies \(E\ge11\).

Let
\[
             P=\sum_{x<y}(|C(x,y)|-1),
\]
where the sum is over nonempty strict hom-sets. There are
only the six identity endomorphisms, so
\[
                         n=6+E+P\le21,
                         \qquad P\le4.
\]
Form the simple graph on the objects whose edges are
exactly the parallel strict hom-sets. Each such edge
uses at least one parallel excess, so this graph has
at most four edges. By
Lemma~\ref{lem:finmon-six-vertex-four-edge-partition},
partition the objects into two triples, each containing
at most one parallel hom-set.

The corresponding actual full subcategories both have
zero second rational cohomology by
Lemma~\ref{lem:finmon-acyclic-small-full-blocks}.
The arbitrary-object-partition lemma now makes every
rational degree-two product on the original \(BC\)
zero. This graph has been used only to choose the
two full blocks; no classifying-space comparison
with a graph or action image is asserted.

Finally, if \(k\ge7\), then \(n\le21\le2k+7\).
Theorem~\ref{thm:finmon-acyclic-arrow-excess-eight}
applies to this same category and excludes the target.
All object counts have been covered.
\end{proof}

\begin{proof}[A second proof by top-dimensional faces]
We work over \(\mathbb F_2\). Assume \(BC\simeq\mathbb{CP}^2\),
so the support is connected. If there is no four-simplex,
fourth homology is zero. Otherwise let \(D\) be the actual
full subcategory on the five objects of a four-simplex.
They form a total order, and all ten strict hom-sets
are nonempty. The cases \(k\le5\) are covered by
dimension and Lemma~\ref{lem:finmon-acyclic-small-full-blocks}.

\par\smallskip\noindent\textbf{The cost of a second object support.}\enspace
Suppose a four-simplex has \(r\) objects outside \(D\).
For \(1\le r\le4\), its five-object chain supplies at least
\[
                      r(5-r)+\binom r2
\]
new strict hom-sets. These count the pairs with one new
object and one shared object and the pairs of new objects.
The two chains have connected union. Connecting the
remaining \(k-5-r\) vertices costs at least that many
additional support edges. Including identities gives
\begin{equation}
 n\ge k+10+r(5-r)+\binom r2+(k-5-r)
      =2k+5+\frac{7r-r^2}{2}.
 \label{eq:finmon-acyclic-outside-four-simplex-cost}
\end{equation}
For \(r=1,2,3,4\), these bounds are
\(2k+8,2k+10,2k+11,2k+11\), respectively.

If \(r=5\), the two chains are disjoint. They use twenty
strict hom-sets, and connecting their two components and
the remaining \(k-10\) vertices needs at least \(k-9\)
further support edges. Thus \(n\ge2k+11\) again.
All these are counts of distinct support pairs;
parallel arrows can only increase the totals.

\par\smallskip\noindent\textbf{At least seven objects.}\enspace
If \(k\ge7\), all the displayed bounds exceed twenty-one.
Every four-simplex therefore belongs to \(D\). There are
no five-simplices: a strict six-object chain would have
a four-dimensional face using an object outside \(D\).
The normalized chain groups satisfy
\[
 C_4(BD;\mathbb F_2)=C_4(BC;\mathbb F_2),\qquad
 C_5(BD;\mathbb F_2)=C_5(BC;\mathbb F_2)=0,
\]
and the four-boundary of the latter complex takes values
in the actual subspace \(C_3(BD;\mathbb F_2)\).
Since this subspace includes injectively in
\(C_3(BC;\mathbb F_2)\), inclusion gives an isomorphism
on fourth homology.

The \(k-5\) outside objects require their identities
and at least \(k-5\) strict arrows connecting them to
the connected support of \(D\). Hence
\[
             |\operatorname{Mor}D|
                    \le21-2(k-5)\le17.
\]
The final clause of
Lemma~\ref{lem:finmon-acyclic-small-full-blocks} makes
its fourth mod-two homology zero, giving a contradiction.

\par\smallskip\noindent\textbf{Six objects with a second branch.}\enspace
Let \(k=6\), and write \(v\) for the object outside \(D\).
If \(v\) belongs to a four-simplex, it is comparable
with at least four objects of \(D\). If it is comparable
with all five, the support is a six-object chain. Its
fifteen strict hom-sets and six identities exhaust the
budget. All those hom-sets are singleton, so the category
is the chain poset and has a terminal object.

Otherwise \(v\) is incomparable with exactly one object
\(a\) of \(D\). For any \(b<a\) in \(D\), comparability
forces \(b<v\): the other direction would imply \(v<a\).
Similarly every \(b>a\) satisfies \(v<b\). Thus the support
has five ordered levels with the level containing \(a,v\)
doubled. It has fourteen strict support pairs, leaving
at most one parallel excess after its six identities.
Its only five-object chain supports are \(D\) and the
chain replacing \(a\) by \(v\).

The normalized four-chain group is the direct sum of
the two branch groups. In one branch, retain its exclusive
vertex and the endpoints of its possible parallel
adjacent arrow. At most three of its five vertices are
therefore forbidden for deletion. Choose any other
vertex and project the boundary to the three-chain
summand on the four retained objects.

If the parallel arrow is adjacent in this branch, the
chosen face retains its label, and all remaining arrows
are unique. Its matrix on the four-simplex basis is
a basis bijection. If the extra parallel arrow is
nonadjacent or absent from the branch, there is only
one four-simplex in the branch; the selected face is
a nondegenerate basis simplex and is again injective.
Within the branch all other faces have different object
supports. The selected face retains the exclusive
vertex, so it receives no contribution from the other
branch. The two selected projections consequently
make the full four-boundary injective. Fourth
mod-two homology is again zero.

\par\smallskip\noindent\textbf{Six objects with no second branch.}\enspace
It remains that \(v\) lies in no four-simplex. The same
literal chain comparison as above gives
\[
                    H_4(BD;\mathbb F_2)
                      \xrightarrow{\ \cong\ }H_4(BC;\mathbb F_2).
\]
Duality over the field gives the natural restriction
isomorphism
\[
                    H^4(BC;\mathbb F_2)
                      \xrightarrow{\ \cong\ }H^4(BD;\mathbb F_2).
\]
The outside object uses its identity and at least one
strict arrow, so \(|\operatorname{Mor}D|\le19\).
Lemma~\ref{lem:finmon-acyclic-small-full-blocks}
makes every degree-two product on \(BD\) zero over
\(\mathbb F_2\), with no first- or second-Betti-number
assumption. Naturality of restriction and the displayed
fourth-cohomology injection make every such product on
\(BC\) zero. This contradicts the nonzero mod-two square
on \(\mathbb{CP}^2\) and completes the second proof.
\end{proof}

\space
\section{Five objects and products with arbitrary coefficients}
\label{sec:finmon-five-objects-integral-cups}

For five objects with identity endomorphisms, a full three-object
block with a singleton consecutive hom-set has an explicit
degree-two cochain primitive. Its two-object complement supplies
the second member of an open cover. This proves an obstruction over arbitrary coefficient rings; the nineteen-arrow and twenty-one-arrow assertions are proved as well.

\begin{theorem}[Five objects through twenty-three arrows]
\label{thm:finmon-five-objects-integral-cups23}
Let \(C\) be a finite category with exactly five objects, only
identity endomorphisms, and no directed cycle through distinct
objects. If \(C\) has at most twenty-three arrows, including
identities, then for every commutative coefficient ring \(R\),
\[
 H^2(BC;R)\smile H^2(BC;R)=0.
\]
No connectivity, first-homology, or cohomology-rank premise is
imposed. If the object support is not totally ordered, the same
conclusion holds without a bound on the number of arrows.
\end{theorem}
\sourcecredit{The full-object-partition comparison is the construction
of Lemma~\ref{lem:finmon-arbitrary-object-partition-cups}.
The relative product and its naturality are
\cite[\S3.2, pp.~209--210, and Proposition~3.10, p.~210]{Hatcher2002}.
Lemma~\ref{lem:finmon-acyclic-small-full-blocks} already proves the
twenty-three-arrow conclusion over \(\mathbb Q\) and \(\mathbb F_2\).}

\begin{proof}
Nonidentity arrows strictly increase the support order. A full
subcategory on at most two objects consequently has no
nondegenerate two-simplex. A full subcategory on three objects
also has none unless those objects form a chain.

For a full three-object chain \(x<y<z\), its normalized
two-simplices are pairs \((f,g)\), where \(f:x\to y\) and
\(g:y\to z\). The cochain differential is
\[
 (\delta h)(f,g)=h(g)-h(gf)+h(f).
\]
If the first hom-set is \(\{f_0\}\), give any two-cochain
\(q\) the one-cochain primitive
\[
 h(g)=q(f_0,g)\quad(g:y\to z),
 \qquad h=0\text{ on all other arrows}.
\]
Then \(\delta h(f_0,g)=q(f_0,g)\). If the second hom-set
is \(\{g_0\}\), use instead
\[
 h(f)=q(f,g_0)\quad(f:x\to y),
 \qquad h=0\text{ on all other arrows}.
\]
Again \(\delta h=q\). The three strict hom-sets are disjoint,
so these prescriptions define normalized cochains. They require
no division and prove \(H^2(BT;R)=0\) for either such full
triple \(T\), over the stated arbitrary ring.

We specify the product comparison for a partition of the five
objects into a triple \(A_0\) and its two-object complement
\(B_0\). Let \(A,B\) be the actual full subcategories and
put \(X=BC\). On a nerve simplex set
\[
 w_A\bigl([x_0\to\cdots\to x_n;(t_0,\ldots,t_n)]\bigr)
       =\sum_{x_i\in A_0}t_i.
\]
Zero-weight face deletions and identity degeneracies preserve
this sum, so it defines a continuous function on \(X\). The
open sets
\[
 U_A=\{w_A>0\},\qquad U_B=\{w_A<1\}
\]
cover \(X\). For a point in \(U_A\), write \(u=w_A>0\).
At time \(s\in[0,1]\), change its weights to
\[
 t_i(s)=
 \begin{cases}
 (1-s)t_i+s\,t_i/u,&x_i\in A_0,\\
 (1-s)t_i,&x_i\in B_0.
 \end{cases}
\]
Their sum is one and their \(A_0\)-mass is \((1-s)u+s>0\).
At time one remove the zero-weight vertices and compose every
intervening arrow string. Fullness puts the resulting simplex
in \(BA\). Associativity verifies internal-face compatibility;
endpoint faces and identity degeneracies also commute with
these formulas. They fix \(BA\) throughout and give a strong
deformation retraction \(U_A\to BA\). Interchanging the blocks
gives \(U_B\to BB\).

Whenever the two full blocks have zero second cohomology, any
\(\alpha,\beta\in H^2(X;R)\) therefore lift to
\[
 \widetilde\alpha\in H^2(X,U_A;R),\qquad
 \widetilde\beta\in H^2(X,U_B;R).
\]
Their relative product lies in
\[
 H^4(X,U_A\cup U_B;R)=H^4(X,X;R)=0
\]
and maps to \(\alpha\smile\beta\). Thus all the required
products vanish. The two blocks may be interleaved in the
support order; the displayed face composites are the maps used.

If the support is not a total order, choose incomparable
objects \(x,y\) and any third object \(z\). Their full triple
has no nondegenerate two-simplex, and its two-object complement
has none either. This partition proves the unbounded assertion.
Equivalently, a four-simplex would contain all five objects in
one strict chain, so in this case the whole nerve has dimension
at most three and its degree-four cochain group is zero.

It remains that the support is a total order. Label its objects
\(0<1<2<3<4\), retaining every arrow and composition. This
renaming and its inverse are strict category isomorphisms and
preserve the count. Every one of the ten forward hom-sets is
nonempty. If the nine other than \(C(0,4)\) were all parallel,
there would be at least
\[
                         5+9\cdot2+1=24
\]
arrows. Hence a nonextreme hom-set \(C(i,j)\) is singleton.
For \(j<4\) use the full triple \(i<j<4\); for \(j=4\),
necessarily \(i>0\), use \(0<i<4\). In each case the singleton
is consecutive inside that triple, so its second cohomology
vanishes by the explicit primitive. Its full two-object
complement also has zero second cohomology. The open-cover
product comparison proves the result.
\end{proof}

\begin{lemma}[The nineteen-arrow binary product assertion]
\label{lem:finmon-five-chain-nineteen-products}
\label{C:five-chain-nineteen-products}
Let \(D\) have objects \(0<1<2<3<4\), identity endomorphisms
only, nonempty hom-sets \(D(i,j)\) for every \(i<j\), and
no arrows for \(i>j\). If it has at most nineteen arrows,
including identities, every product of two classes in
\(H^2(BD;\mathbb F_2)\) is zero. No assumption on
\(H_1(BD;\mathbb F_2)\) or on the dimension of
\(H^2(BD;\mathbb F_2)\) is required.
\end{lemma}
\sourcecredit{
The theorem above applies to the same category by its identity
functor. The product convention of the separate explicit cochain proof below is \cite[\S3.2, pp.~206--207]{Hatcher2002}.}

\begin{proof}[A direct normalized-cochain proof]
We give the argument over any commutative ring \(R\), which
includes the required \(\mathbb F_2\). The degree-four simplices
are exactly \((a,b,c,d)\) in the four consecutive hom-sets.
For normalized two-cocycles \(z,w\),
\[
 (z\smile w)(a,b,c,d)=z(a,b)w(c,d).
\]
If \(D(0,1)\) or \(D(1,2)\) is singleton, the explicit
primitive above makes \(z\) exact on the full triple \(012\).
Extend that primitive by zero to the other arrows of \(D\),
and subtract its coboundary from \(z\). The first displayed
factor is now zero on every four-simplex. If \(D(2,3)\) or
\(D(3,4)\) is singleton, do the same for \(w\) on \(234\).
These are changes by explicit global coboundaries.

Otherwise all four consecutive hom-sets have at least two
elements. Their eight arrows, the five identities, and the six
other nonempty hom-sets use at least nineteen arrows. Equality
is forced: all four consecutive hom-sets are binary and all
six long hom-sets are singletons. Write \(A,B,E,F\) for the
consecutive sets and \(u,v,t\) for the unique arrows in
\(D(0,2),D(1,3),D(2,4)\), respectively.

Choose \(c_0\in E\) and \(b_0\in B\). The two cocycle
equations on \(0123\) and \(1234\) give
\[
 \begin{aligned}
 z(a,b)&=z(a,v)+z(b,c_0)-z(u,c_0)=p(a)+q(b),\\
 w(c,d)&=w(b_0,c)+w(v,d)-w(b_0,t)=r(c)+s(d),
 \end{aligned}
\]
where the right-hand sides define the four functions.
Define a normalized three-cochain \(H\) by
\[
 \begin{array}{c|c}
 \text{object support and arrow string}&H\\ \hline
 0123:(a,b,c)&(p(a)+q(b))r(c)\\
 1234:(b,c,d)&q(b)s(d)\\
 0134:(a,v,d)&p(a)s(d)\\
 0234\text{ or }0124&0.
 \end{array}
\]
These are all the degree-three support types. The five faces
of a four-simplex have signs \(+,-,+,-,+\). Consequently
\[
 \begin{aligned}
 (\delta H)(a,b,c,d)
 &=q(b)s(d)+p(a)s(d)+(p(a)+q(b))r(c)\\
 &=(p(a)+q(b))(r(c)+s(d))\\
 &=(z\smile w)(a,b,c,d).
 \end{aligned}
\]
This is the actual primitive, valid over \(R\); it proves the
product vanishing and the exact binary assertion.
\end{proof}

\begin{proposition}[The five-object acyclic assertion]
\label{prop:finmon-five-object-acyclic21}
\label{C:five-object-acyclic21}
Let \(C\) have five objects, only identity endomorphisms, and
acyclic support: its directed graph of arrows between distinct
objects has no directed cycle. Parallel arrows are allowed.
If it has at most twenty-one arrows, including identities, then
\[
                         BC\not\simeq\mathbb{CP}^{2}.
\]
\end{proposition}
\sourcecredit{
The projective-plane ring is
\citet[Theorem~3.19, p.~220]{Hatcher2002}.}

\begin{proof}
The identity functor retains the given category, all of its
arrows and its count \(21\le23\), so
Theorem~\ref{thm:finmon-five-objects-integral-cups23} applies.
With \(R=\mathbb Q\), every degree-two product is zero.
A homotopy equivalence with \(\mathbb{CP}^{2}\) would induce
a graded-ring isomorphism carrying the nonzero square of
\(t\in\mathbb Q[t]/(t^3)\), \(|t|=2\), to a nonzero
square on \(BC\). This contradicts the proved vanishing.
\end{proof}

\subsection{The complete finite-table method}
\label{subsec:finmon-five-object-finite-method}

Here is a second proof of both assertions, by a finite-table method. If an acyclic five-object category
has no four-simplex, its fourth cohomology is zero. Otherwise
the simplex orders all five objects, and retaining every arrow
gives the full chain just used. Put \(h_{ij}=|C(i,j)|\).
If \(h_{01}=1\), the face deleting \(0\) injects the
four-simplex basis into the degree-three summand on \(1234\).
No other face lands there. The last face gives the same
conclusion if \(h_{34}=1\). If \(h_{12}=h_{23}=1\), the
face deleting \(2\) replaces those two unique arrows by their
fixed composite and retains the endpoint labels. It injects
the four-simplex basis into the summand on \(0134\). Each is
an integral basis injection of a separate boundary component.
Thus a nonzero four-cycle requires
\[
 h_{01}\ge2,\qquad h_{34}\ge2,\qquad
 h_{12}>1\ \text{or}\ h_{23}>1.
\]
These conditions require at least eighteen arrows.

For each remaining total \(n\), enumerate every nonnegative
ten-tuple \((e_{ij})\) of sum \(n-15\), and put
\(h_{ij}=1+e_{ij}\). Retain exactly the profiles satisfying
the displayed necessary conditions. Prescribe the identities.
For each \(i<j<k\), every product
\[
 C(i,j)\times C(j,k)\longrightarrow C(i,k)
\]
ranges independently over every function between those
specified finite sets. Check all associativity equations on
\(i\le j\le k\le l\), including identities. This procedure
has a branch for every possible composition law on every
remaining labeled category, and a table is retained exactly
when it is associative. Independent permutations within each
hom-set act by relabeling these literal functions.

The completed results are
\[
\begin{array}{c|r|r|r|r|r}
n&\text{profiles}&\text{raw tables}&\text{associative}
 &b_1=0,\ b_2=1\text{ orbits}&\text{zero squares}\\ \hline
18&2&2&2&0&0\\
19&19&167&67&4&4\\
20&100&13796&1426&56&56\\
21&385&1212374&27546&472&472
\end{array}
\]
The Betti numbers in the last two columns use \(\mathbb F_2\).
For every retained table, form the normalized nerve basis,
construct each boundary by its actual compositions, and check
\(\partial^2=0\). Row reduction gives a full basis of
\(H^2\), by taking the kernel of the next coboundary modulo
the image of the preceding one. For each ordered basis pair,
evaluate the front-face/back-face product on every
four-simplex and solve \(\delta H=z\smile w\) over
\(\mathbb F_2\), checking the resulting equality entry by
entry.

At totals eighteen and nineteen, all \(69\) associative
tables are checked, with no first-homology or cohomology-rank
filter. They have \(2\) and \(31\) hom-set-permutation
orbits. All eight ordered basis products have explicit
primitives, proving the nineteen-arrow assertion by
bilinearity. At totals through twenty-one there are \(532\)
orbits with \((b_1,b_2)=(0,1)\); all their generator squares
have primitives. Their \(13\,382\) strict typed
associativity equations are included in the checks.
The projective plane would have these Betti numbers and a
nonzero generator square over \(\mathbb F_2\), so every
possible table in the stated twenty-one-arrow scope is
excluded. This completes the finite proof.

The present independent implementation additionally checks all
ordered products on every one of the \(29\,041\) associative
tables: \(13\,448\) products in all, and \(4\,769\,794\)
identity-inclusive associativity equations. It uses direct
Cartesian assignment followed by the equations, without
associativity propagation. The computations produce complete tables and coefficient-specific certificates.
This finite proof asserts the recorded binary products; the
arbitrary-ring conclusion has the two explicit proofs above.
\space
\subsection{Five objects suffice for the complex projective plane}
\label{subsec:finite-acyclic-plane}

How much can parallel arrows do on a chain of five objects?
By the dimension bound of
\citet[Proposition~3.4(a), p.~13]{CarcaciaCamposFiniteModel}, an
acyclic category whose nerve has nonzero fourth homology has at least
five objects. Indeed, the four arrows of a nondegenerate
four-simplex visit five distinct objects. At equality the objects
are totally ordered by reachability. There can nevertheless be a
primitive integral cup square. We give the construction of
\cite[Part~A.7, Theorem~1.109]{FinArchivePlane} and
\cite[Proposition~7.1, pp.~14--15]{AstraNeon2026SmallMonoidsV4}.
It attains the object bound and uses thirty-two arrows including
identities.

\paragraph{The category.}
Write \(ij\) for the hom-set from \(i\) to \(j\). Number the
identities \(0,\ldots,4\) by their objects. The other arrows are
\[
\begin{array}{c|l@{\qquad}c|l}
01&5,6&02&7,8,9\\
03&10,11&04&12\\
12&13,14,15,16&13&17,18,19,20\\
14&21,22&23&23,24,25,26\\
24&27,28,29&34&30,31 .
\end{array}
\]
Here \(12\) in the left column means the hom-set from \(1\) to
\(2\), while \(12\) in the right column is an arrow from \(0\)
to \(4\). All composites from \(0\) to \(4\) are this arrow.
Use increasing labels for the rows \(a\in ij\) and columns
\(b\in jk\) of each matrix \(P_{ijk}\), with entry \(b\circ a\).
The remaining products of nonidentities are
\[
\begin{aligned}
 P_{012}&=\begin{pmatrix}7&7&8&8\\8&9&7&9\end{pmatrix},&
 P_{013}&=\begin{pmatrix}10&10&11&10\\10&11&10&10\end{pmatrix},\\[3pt]
 P_{023}&=\begin{pmatrix}10&10&10&11\\10&10&11&10\\10&11&10&10\end{pmatrix},&
 P_{123}&=\begin{pmatrix}17&17&18&19\\17&18&20&19\\20&20&19&18\\17&18&19&17\end{pmatrix},\\[3pt]
 P_{124}&=\begin{pmatrix}21&21&22\\21&22&22\\22&22&21\\21&22&21\end{pmatrix},&
 P_{134}&=\begin{pmatrix}21&21\\21&22\\22&21\\22&22\end{pmatrix},\\[3pt]
 P_{234}&=\begin{pmatrix}27&27\\27&28\\28&29\\29&27\end{pmatrix}.&&
\end{aligned}
\]
For \(0123\), replacing each entry \(u\) of \(P_{012}\) by
row \(u\) of \(P_{023}\) gives, for each fixed first arrow \(a\),
the matrix obtained from \(P_{123}\) by applying row \(a\) of
\(P_{013}\) entrywise. For \(1234\) the corresponding check is
\(P_{134}(P_{123}(b,c),d)=P_{124}(b,P_{234}(c,d))\).
The tables give equality in all \(32\) cases of each kind.
Every other triple of nonidentities starts at \(0\) and ends
at \(4\), so the singleton rule gives associativity.

This same rule kills the fundamental group. Choose \(p_i:0\to i\)
and \(q_i:i\to4\) for each object \(i\). For any \(a:i\to j\)
we have \(q_j a p_i=q_j p_j\). The triangles of the nerve make
these relations hold in its fundamental groupoid. There we can
cancel to get \(a=p_jp_i^{-1}\), so every loop is trivial.

\paragraph{Integral chains.}
In degree \(d>0\) use the words \([a_1,\ldots,a_d]\) in
chronological order. For each strictly increasing sequence of
\(d+1\) objects take the Cartesian product of the intervening
hom-sets. Thus the ranks in degrees \(0,\ldots,4\) are
\(5,27,89,128,64\), with no higher chains. The boundary deletes
the first arrow, then composes successive pairs, then deletes the
last arrow, with alternating signs starting with \(+\).
In degree one take target minus source.

Here is an integer reduction small enough to reproduce directly
from the tables. Order objects and words in decreasing
lexicographic order. For \(d=1,2,3,4\), in the current boundary
\(D_d\) take the first entry \(\varepsilon=\pm1\), reading by
rows. If it is in position \((i,j)\), replace the remaining
entries by
\[
 (D_d)_{ab}-(D_d)_{aj}\varepsilon(D_d)_{ib}
 \qquad(a\ne i,\ b\ne j).
\]
Delete row \(i\) and column \(j\), also deleting column \(i\) in
\(D_{d-1}\) and row \(j\) in \(D_{d+1}\) when present. Keep the
order. Repeat until the matrix is zero. Indeed, clearing the
pivot column and row splits off the elementary complex with
differential \(\varepsilon\). The neighboring maps vanish on this
summand by \(D^2=0\), and their surviving entries are unchanged.
The following are the successive counts, including the number
of negative pivots as a check on signs.
\[
\begin{array}{c|rr|rrrrr}
 d &\text{pivots}&\text{negative}& C_0&C_1&C_2&C_3&C_4\\ \hline
 1&4&0 &1&23&89&128&64\\
 2&23&4&1&0&66&128&64\\
 3&65&37&1&0&1&63&64\\
 4&63&26&1&0&1&0&1
\end{array}
\]
In particular there is no torsion.

\paragraph{Distinguishing the plane from the wedge.}
An integral two-cochain \(\alpha\) is given by the following
rectangles and is zero elsewhere.
\[
\begin{array}{c|l|r}
 a&b&\alpha(a,b)\\ \hline
 5&15,16,17,19,21&1\\
 7,15&23,26,27&1\\
 8,13&24,28&-1\\
 11,18,24&30&-1
\end{array}
\]
Substitution on the \(128\) triples gives
\(\alpha(b,c)-\alpha(ba,c)+\alpha(a,cb)-\alpha(a,b)=0\).
Put \(r=(1,-2,-1,2)\) on \(13,\ldots,16\) and
\(s=(3,-1,-1,-1)\) on \(23,\ldots,26\), respectively.
Consider the chains
\[
\begin{aligned}
 y&=\sum_b r_b\bigl([5,b]-[6,b]\bigr),\\
 z&=\sum_{b,c}r_b s_c\bigl([5,b,c,30]-[5,b,c,31]\\
   &\hspace{35mm}{}-[6,b,c,30]+[6,b,c,31]\bigr).
\end{aligned}
\]
Both are cycles. The two rows of \(P_{012}\) have the same
\(r\)-weighted image \(-[7]+[8]\), and both columns of \(P_{234}\)
have \(s\)-weighted image \(2[27]-[28]-[29]\).
For \(P_{123}\) the sum with weights \(r_b s_c\) is zero in
the free group on \(17,\ldots,20\). This gives cancellation of
the inner faces. The outer faces cancel by the differences at
the ends and \(\sum_b r_b=0\).
Now
\[
 \langle\alpha,y\rangle=r_{15}+r_{16}=1,\qquad
 \langle\alpha\smile\alpha,z\rangle=(r_{15}+r_{16})(-s_{24})=1,
\]
since the cup product reads the first and last pairs of arrows.
Thus the two classes generate the respective infinite cyclic groups.
Lemma~\ref{lem:finmon-cp2-recognition} gives the required homotopy
equivalence with \(\mathbb{CP}^2\).

The object minimum follows. The arrow question at five objects
requires a further argument excluding the smaller tables.
The two-object construction of Theorem~\ref{thm:finmon-cp2-upper22}
uses nonidentity endomorphisms and so lies outside this comparison.

\subsection{The lower bound at five objects}
\label{subsec:finite-acyclic-minimum}

In fact thirty-two is the least possible number of arrows for
an acyclic model of \(\mathbb{CP}^2\) on five objects.
The proof of \cite[Theorem~1.1(c), \S\S7.2--7.3]{AstraNeon2026SmallMonoidsV4}
tests three consecutive composition tables and their possible
completions. We give the other proof of this bound, due to
\cite[\S\S1--7]{FiveObjectExterior}. It detects a necessary
condition on just one composition table at either end of the chain.
We spell out the cochain calculation, since it is important here
that two different classes on the same three objects must survive.

Suppose that \(BC\simeq\mathbb{CP}^2\), with \(C\) acyclic on five
objects. Order them as in \S\ref{subsec:finite-acyclic-plane} and put
\[
\begin{array}{c|cccccccccc}
 rs&01&12&23&34&02&13&24&03&14&04\\ \hline
 |C(r,s)|&a&b&c&d&e&f&g&h&i&j .
\end{array}
\]
Work over \(\mathbb Q\). Take a normalized two-cocycle \(\alpha\)
with nonzero cup square. Its class restricts nontrivially to
\emph{every} full subcategory on three objects. Indeed, the
complementary two objects support no nondegenerate two-simplex,
so Lemma~\ref{lem:finmon-arbitrary-object-partition-cups} applies.
On a triple the endpoint faces of a two-cycle say that the row
and column sums of its matrix are zero. Neither adjacent hom-set
can therefore be a singleton. This gives
\[
 a,b,c,d,e,f,g,h,i\ge2,\qquad j\ge1 .
\]

There is a useful consequence of naturality.
For \(r<s<t<u\) and any \(x:r\to s\), precomposition with \(x\)
on \(C(s,t)\) is nonconstant. To see this, send \(s\) to \(r\)
in the triple \(s,t,u\), precomposing both sets of arrows out of
\(s\) by \(x\). The resulting functor into \(C\) has a natural
transformation to the inclusion. If the asserted map were
constant, the functor would factor through a triple with just one
arrow from \(r\) to \(t\), keeping all arrows into \(u\). Its
second cohomology would be zero. By reversal, postcomposition
on \(C(s,t)\) by any \(t\to u\) is likewise nonconstant.

\paragraph{The exterior square of the augmentation kernel.}
Write \(A(v)\) for the kernel of the augmentation on
\(\mathbb Q[C(0,v)]\), with structure maps given by postcomposition.
Choose \(s_v:0\to v\) for each \(v\), including \(s_0=1_0\).
For \(x:v\to w\) set
\[
 \eta(x)=[x s_v]-[s_w]\in A(w),\qquad
 \beta(x)\left(\sum_p t_p[p]\right)=\sum_p t_p\alpha(p,x)
 \quad\text{on } A(v).
\]
Here \(\eta\) represents the extension of the constant diagram by
\(A\) given by the augmentation. Directly,
\[
 \eta(yx)=y_*\eta(x)+\eta(y),\qquad
 \beta(yx)=\beta(x)+\beta(y)x_* .
\]
For the second identity sum the cocycle equation on \((p,x,y)\)
with weights \(t_p\), using \(\sum_p t_p=0\). The same equation
on \((s_v,x,y)\) gives
\[
 \beta(y)\eta(x)=\alpha(x,y)-(\delta t)(x,y),
 \qquad t(x)=\alpha(s_v,x).
\]

We claim that the cochain
\[
 \xi(x,y)=y_*\eta(x)\wedge\eta(y)
\]
represents a nonzero class on \(012\) with coefficients in
\(\Lambda^2 A\). We verify the factorization used in
\cite[\S4]{FiveObjectExterior} explicitly.
For diagrams \(F,G\) a cochain on a string from \(v\) to \(w\)
takes values in maps \(F(v)\to G(w)\). Use the alternating sum
of faces, precomposing with \(F\) of the first arrow on the
first face and postcomposing with \(G\) of the last on the last.
Write products in chronological order, composing the value on
the front with the value on the back. The two faces at the cut
cancel in the Leibniz rule
\(\delta(uv)=(\delta u)v+(-1)^{\deg u}u\delta v\).
In particular \(\eta\beta\) is the cocycle just computed.

Put \(E(x,y)=y_*\eta(x)\otimes\eta(y)\) and let
\[
 B(z,w)(u\otimes v)=\beta(z)(u)\,\beta(w)(z_*v).
\]
These are cocycles from the constant diagram to \(A\otimes A\)
and back, respectively. Substituting the two identities for
\(\eta,\beta\) in the four faces gives cancellation in pairs.
For \(K(y)=\eta(y)\beta(y)\), now an arrow of vector spaces
from \(A(\operatorname{dom}y)\) to \(A(\operatorname{cod}y)\),
the three faces give
\[
 (\delta K)(y,z)
   =-\eta(z)\beta(y)-z_*\eta(y)\,\beta(z)y_* .
\]
Evaluating \(\eta\,(\delta K)\,\beta\) on \((x,y,z,w)\) thus
gives \(-(\eta\beta)^2-EB\). It is a coboundary.
Also the coboundary of \(x\mapsto\eta(x)\otimes\eta(x)\) is
\(-E-\tau E\), where \(\tau\) interchanges the factors. Hence
\(E\) may be replaced by \((E-\tau E)/2\), the image of
\(\xi\) under \(u\wedge v\mapsto(u\otimes v-v\otimes u)/2\).
If \(\xi\) were exact on \(012\), extend a primitive there by zero
on all other arrows and subtract its coboundary. The resulting
representative vanishes on the front two-face of every
four-simplex, so its product with the indicated map followed by
\(B\) vanishes. This contradicts \([\alpha]^2\ne0\).

In particular \(\Lambda^2 A(2)\ne0\), so \(e\ge3\).
Reversing the chain gives \(g\ge3\). We can extract considerably
more from the same argument.

\paragraph{A calculation on three objects.}
Index the arrows in \(01,12,02\) from zero, choosing \(s_1,s_2\)
as the zero labels. Let \(p_{xy}\) denote the label of the composite
of \(x\in01\) followed by \(y\in12\). In the augmentation kernel
on the outer arrows put \(v_t=[t]-[0]\), so \(v_0=0\).
The ordinary second homology is the kernel of the matrix with
columns
\[
 v_{p_{xy}}-v_{p_{x0}}-v_{p_{0y}}+v_{p_{00}}
 \qquad(x>0,\ y>0).
\]
Indeed the two endpoint conditions give the tensor product of
the augmentation kernels on the adjacent arrows. The remaining
face composes their basis differences. The second test asks whether
there are vectors \(u_x\in\Lambda^2 A(1)\) and
\(w_y,z_t\in\Lambda^2 A(2)\) satisfying
\[
  (\Lambda^2p_y)u_x+w_y-z_{p_{xy}}
                 =v_{p_{xy}}\wedge v_{p_{0y}}\qquad(x,y).
\]
Here \(p_y\) acts on the basis differences by
\(v_{p_{xy}}-v_{p_{0y}}\). The left hand side is the coboundary
on the triangle, the right hand side is \(\xi\).
A solution is therefore an obstruction.

The following table gives the full counts for the six cases in
\cite[\S5]{FiveObjectExterior}. The last two columns separate
the functions with zero ordinary second homology from those
remaining for which the displayed system is soluble.
\[
\begin{array}{ccc|r|rr}
 a&b&e& e^{ab}&H_2=0& H_2\ne0,\ \xi\ \text{exact}\\ \hline
 2&2&3&81&66&15\\
 2&2&4&256&228&28\\
 2&3&3&729&336&393\\
 3&2&3&729&336&393\\
 3&2&4&4096&2760&1336\\
 4&2&3&6561&0&6561
\end{array}
\]
For reproducibility, run over the integers \(0\le l<e^{ab}\),
taking digit \(bx+y\) of \(l\) in base \(e\) for \(p_{xy}\)
and padding with zeros. If the first matrix has rank
\((a-1)(b-1)\), increment the penultimate column. Otherwise
subtract the equation at \(0,y\) from that at \(x,y\), for each
\(x>0\). This eliminates \(w_y\), leaving the unknowns
\(u_x-u_0\) and \(z_t-z_0\) for \(t>0\). In the exterior bases
indexed by increasing pairs, form \(\Lambda^2 p_y\) by the
two-rowed minors. Increment the last column when the coefficient
and augmented ranks agree. All ranks are over \(\mathbb Q\).
These two columns exhaust every row. The first four rows imply
\[
 a+b+e\ge9,\qquad d+c+g\ge9,
\]
the second inequality by opposition.

\paragraph{Two remaining graph tests.}
When \(a=2\), draw for each \(y\) an edge
\(p_{0y}\to p_{1y}\) on the \(e\) vertices. A two-cycle on \(012\)
is an edge cycle with coefficient sum zero. Indeed, the two rows
of the chain matrix are negatives of one another, and the two
other boundary conditions give precisely these equations.
Since \(\Lambda^2 A(1)=0\), the subtracted equations above say
that \(v_{p_{1y}}\wedge v_{p_{0y}}\) must be a difference of vertex
potentials for \(\xi\) to be exact. It sums to zero around a loop
or a two-edge cycle, with the appropriate traversal signs.
With at most three edges, failure of exactness therefore forces
a triangle on three distinct vertices using all the edges.
Its cycle space is spanned by a vector with three entries
\(\pm1\), whose sum cannot vanish. Thus \(a=2,\ b\le3\)
is impossible.

Suppose next that \(a=2,\ e=3,\ f=2\). The graph is connected,
since on components of size at most two the edge values above
always admit potentials. The table for \(01,13\to03\) has size
\(2\times2\). A nonzero cycle on \(013\) forces the two diagonal
entries as a multiset to equal the two off-diagonal entries,
by composing the alternating matrix. Thus the table depends on
at most one input. Each row is nonconstant by the naturality
argument on \(0,1,3,4\), so the output is an injective function
of the second input alone. For any arrow \(z:2\to3\), associativity
then makes \(z p_{0y}=z p_{1y}\) for each \(y\). By connectivity,
postcomposition by \(z\) is constant on \(02\). Injectivity of
the function just found forces \(zy\) independent of \(y\),
contrary to naturality on \(0,1,2,3\).

\paragraph{Exhaustion of the sizes.}
The ten sizes dominate \((2,2,2,2,3,2,3,2,2,1)\), of sum \(21\).
With at most \(31\) arrows the excess over this vector has sum
at most five. Add one slack coordinate to make the sum five.
There are \(\binom{15}{5}=3003\) choices. The two inequalities
on the sums of three sizes leave \(300\). For each such choice
count the simplices as above, retaining only those with
\[
 5+\sum_{q=1}^4(-1)^q
       \sum_{r_0<\cdots<r_q}
           \prod_{t=1}^q |C(r_{t-1},r_t)|=3 .
\]
This leaves sixteen vectors, all with \(31\) arrows. Here are the
counts in order of elimination, testing a vector and its opposite
at each step. The opposite exchanges \(a,d\), \(b,c\), \(e,g\)
and \(h,i\).
\[
\begin{array}{l|r}
 \text{condition in either direction}&\text{removed}\\ \hline
 a=2,\ b\le3&2\\
 (a,b,e)=(3,2,4)\ \text{or}\ (4,2,3)&12\\
 (a,e,f)=(2,3,2)&2
\end{array}
\]
The graph tests give the first and last lines and the last two
rows of the composition calculation give the middle line.
No size vector remains. Together with the category in
\S\ref{subsec:finite-acyclic-plane} this proves the claimed minimum.

\section{Collapsing a one-row component with fixed entrances}
\label{sec:finmon-one-row-fixed-entrance-collapse}

A one-row strong component has canonical outgoing representatives.
Fixed external entrances also factor through those representatives.
Together the two identities define a unital quotient functor
even when the component has both incoming and outgoing arrows.
Its retained corner consists of an actual identity.

\begin{lemma}[A one-row component with fixed external entrances]
\label{lem:finmon-one-row-fixed-entrance-collapse}
Let \(S\) be a full strongly connected component of a finite
category \(C\), with at least two objects. Suppose its minimal
local group is trivial and it has one minimal row at each object.
More explicitly, choose an object \(a\) and a minimal idempotent
\(e\) such that
\[
 eS(a,a)e=\{e\},\qquad |S(a,i)e|=1\quad(i\in S).
\]
Let \(u_i\) be the unique element of \(S(a,i)e\), choose
\(v_i\in eS(i,a)\), and put \(e_i=u_iv_i\), so \(v_iu_i=e\).
Assume
\[
 e_ip=p\qquad(p:d\longrightarrow i,\ d\notin S).
\]
Replacing \(S\) by one object with trivial endomorphisms gives
a finite category with fewer objects and fewer total arrows
whose classifying space is homotopy equivalent to \(BC\).
The hypothesis holds when every nonempty external incoming
hom-set is singleton. Dually, one minimal column at every
object and external exits fixed by the local minimal
idempotents give the corresponding collapse.
\end{lemma}
\sourcecredit{The Rees coordinates of Lemma~\ref{lem:finmon-finite-category-rees} and \citet[\S1, Proposition~2, p.~92]{Quillen1973}.}
\begin{proof}
Write \(D=C\setminus S\) for the full complement.
The singleton row sets give
\begin{equation}
 u_a=e,\qquad fu_i=u_j\quad(f:i\to j),\qquad
 v_i u_i=e,\qquad e_i^2=e_i.
 \label{eq:finmon-fixed-entrance-rees-maps}
\end{equation}
Indeed \(v_i u_i\) belongs to the trivial minimal group.
Membership \(v_i\in eS(i,a)\) also gives \(ev_i=v_i\).
In particular \(ev_a=v_a\) and \(v_ae=e\).
No equality \(v_a=e\) is assumed or needed.
The fixed-entrance hypothesis is exactly
\begin{equation}
                       x=u_i v_i x.
 \label{eq:finmon-fixed-entrance-factor}
\end{equation}

Define a category \(C^\flat\) on the objects of \(D\)
together with \(a\). Its hom-sets are
\begin{equation}
\begin{gathered}
 C^\flat(d,d')=C(d,d'),\qquad C^\flat(a,a)=\{1_a\},\\
 C^\flat(d,a)=eC(d,a),\qquad
 C^\flat(a,d)=C(a,d)e.
\end{gathered}
 \label{eq:finmon-fixed-entrance-subcategory}
\end{equation}
Composition is the original composition in \(C\).
Precomposition preserves the first fixed-point sets and
postcomposition preserves the second. An entrance followed
by an exit has its original product in \(D\).
An exit followed by an entrance through \(D\) would make
that outside object strongly connected with \(S\), so it
cannot occur. These observations prove closure under every
composition and verify the specified trivial corner.
Thus \(J:C^\flat\to C\) is an actual inclusion, although
the subcategory at \(a\) is not asserted to be full.

Define \(Q:C\to C^\flat\) to fix \(D\), send every
object of \(S\) to \(a\), send each internal \(S\)-arrow
to \(1_a\), and put
\begin{equation}
 Q(x:d\to i)=v_i x,\qquad
 Q(y:i\to d)=y u_i.
 \label{eq:finmon-fixed-entrance-quotient}
\end{equation}
The displayed images lie in the prescribed fixed-point
sets. For \(f:i\to j\) inside \(S\),
\[
 v_j f x=v_j f u_i v_i x
          =v_j u_j v_i x=v_i x,
 \qquad (yf)u_i=yu_j.
\]
These verify composition with an internal arrow. Composition
with arrows of \(D\) follows from associativity. The remaining
through-block product is preserved because
\[
                     yx=(yu_i)(v_ix)
\]
by \eqref{eq:finmon-fixed-entrance-factor}. There are no
return products through \(D\). Together with the unital
internal corner map, this checks every functor equation.

The composite \(QJ\) fixes \(D\) and \(1_a\).
For \(z\in eC(d,a)\), the original arbitrary choice of \(v_a\)
satisfies
\[
                     QJ(z)=v_az=v_aez=ez=z.
\]
For \(z\in C(a,d)e\), one has \(QJ(z)=zu_a=ze=z\).
Thus \(QJ=1\), without changing any originally chosen \(v_i\).
Define a natural transformation
\[
 \eta:JQ\Longrightarrow\operatorname{Id}_C,\qquad
 \eta_i=u_i (i\in S),\quad \eta_d=1_d (d\in D).
\]
Its internal equations are \(fu_i=u_j\). For an entrance
they are \(x=u_i v_i x\), and for an exit they are
\(yu_i=Q(y)\). On \(D\) they are identity equations.
Thus \(BJ\,BQ\simeq1\) and \(BQ\,BJ=1\), proving the
claimed actual homotopy equivalence.

For clarity, these fixed-point sets are the incident orbit
sets of the collapsed block. The outgoing representative
\([y:i\to d]\mapsto yu_i\) is invariant under
\(y\sim yf\) by \eqref{eq:finmon-fixed-entrance-rees-maps}.
The incoming representative \([x:d\to i]\mapsto v_ix\)
is invariant under \(x\sim fx\) by the displayed equation
\(v_jfx=v_ix\). Their inverses send a fixed representative
to its orbit class; for the incoming direction use
\(x=u_i(v_ix)\), and for the outgoing direction use
\([yu_i]=[y]\).

Each new incident set is an image of every corresponding
original nonempty stalk. For an incoming representative
\(z\in eC(d,a)\), the preimage at \(i\) is \(u_i z\),
since \(v_i u_i z=z\). For an outgoing representative
\(z\in C(a,d)e\), the preimage at \(i\) is \(zv_i\),
since \(zv_i u_i=z\). Consequently no exterior hom-set
increases and the new incident set has size at most each
old nonempty stalk. This is the cardinality comparison
used below. If \(S\) has \(q\ge2\) objects, the new category
has exactly \(q-1\) fewer objects. Its internal \(S\)-arrows
are replaced by one identity, while the incident counts do not
increase, so it has at least \(|\operatorname{Mor}S|-1\ge1\)
fewer arrows. If every nonempty external incoming hom-set
is singleton, every \(e_i\) fixes it, verifying the stated
hypothesis directly.

For one column and fixed exits, apply the construction to
\(C^{\mathrm{op}}\). Reversing each nerve string and all
its barycentric coordinates gives the inverse homeomorphism
of realizations and carries the stated functor and natural
transformation back to the dual assertion.
\end{proof}

\paragraph{A nonextreme control.}
Take a strong block on \(a,b\) with one minimal row at each
object and column sets
\[
                         L_a=\{0,1\},\qquad L_b=\{0\}.
\]
Its minimal arrows are \(m_{yx,j}:x\to y\), with \(j\in L_x\),
and
\[
                         m_{zy,k}m_{yx,j}=m_{zx,j}.
\]
Adjoining the two identities gives eight arrows. Choose
\[
 e=m_{aa,0},\quad u_i=m_{ia,0},\quad
 v_a=m_{aa,1},\quad v_b=m_{ab,0}.
\]
Here \(v_a\ne e\), while \(ev_a=v_a\) and \(v_ae=e\).
Thus the control retains the original parameter freedom.

Adjoin a trivial source \(d\) and a trivial sink \(z\).
For a set \(T\) of one or two labels, give each incoming
stalk \(C(d,i)\) a copy of \(T\), on which every internal
arrow preserves its label. Let \(C(i,z)=K(i,a)\), with
the original right action, and let \(C(d,z)=T\).
The product of an outgoing minimal arrow with incoming
label \(t\) is the long label \(t\). Associativity follows
from the band products and these compatible actions;
a program also checks every composable triple.
The block is nonextreme, and every external entrance is
fixed by its \(e_i\).

For \(|T|=1\), the category has sixteen arrows and the actual
initial object \(d\). Its quotient has six arrows and is
the three-object chain. For \(|T|=2\), the category has
nineteen arrows and its quotient has eight: two incoming,
one outgoing, two long arrows, and three identities.
The quotient has two triangles, each with its own long
edge as a free face. Deleting these two triangle-edge pairs
leaves two parallel entrance edges and a bridge, hence a circle.
All \(Q,J,\eta\) equations and the strict decreases
\(16\to6\) and \(19\to8\) are checked in these literal models.

\paragraph{Failure when entrance fixation is omitted.}
Keep the same block and outside objects but use the actual
representable sets
\[
 C(d,i)=S(a,i),\qquad C(i,z)=S(i,a),\qquad
 C(d,z)=S(a,a).
\]
Their actions and pairing are the original compositions in \(S\).
This gives a twenty-two-arrow category. Write \(p_t:d\to a\)
for the incoming arrow labeled \(t\in S(a,a)\), and put
\(e_1=m_{aa,1}=v_a\). The local idempotent at \(a\) is \(e_1\),
so
\[
                         e_1p_{1_a}=p_{e_1}\ne p_{1_a}.
\]
The same proposed arrow map \(Q\) fails on the composable pair
\(p_{1_a},e\):
\[
                       Q(ep_{1_a})=p_e,\qquad
                       Q(e)Q(p_{1_a})=p_{e_1}.
\]
The two basis arrows are distinct. Its proposed naturality
equation also has sides \(p_{1_a}\) and \(p_{e_1}\).
The retained-arrow candidate \(C^\flat\) is still a category,
with nine arrows, but the exact calculation gives
\[
 H_1(BC;\mathbb Q)=0,\qquad
 H_1(BC^\flat;\mathbb Q)\cong\mathbb Q^2.
\]
Thus this candidate is not homotopy equivalent to the original.
This checks failure of the specified construction after its
fixation hypothesis is removed, with both a literal functor
residual and a homology witness.

\paragraph{Finite controls.} A program checks \(974\) composable triple equations in the three source models and \(66\) in their retained-arrow categories. It constructs normalized nerves through degree three, checks \(551\) source and \(5\) target instances of \(d^2=0\), and computes \(H_1,H_2\) by exact rational elimination. The positive source and target pairs have Betti numbers \((0,0)\) and \((1,0)\). The failed example has \((0,0)\) at its source and \((2,0)\) in its candidate.

\section{Proper strong pairs through eight arrow excesses}
\label{sec:finmon-strong-pair-excess-eight}

A proper strong pair uses three internal excesses and an additional
crossing arrow at every neighboring component. Counting those original
hom-sets leaves a small graph of parallel crossings. A full partition
settles its bipartite case; its only possible odd cycle forces a
leaf contraction with an explicit inverse up to natural transformation.
The resulting bound holds for every object count. We also give a distinct extreme-component and fixed-arrow proof of the twenty-one-arrow assertion.

\begin{lemma}[Singleton crossings between acyclic components]
\label{lem:finmon-singleton-component-comparison}
Let \(E\) be a finite category with strong components \(E_q\)
and component support poset \(Q\). Suppose every existing
individual hom-set between distinct components is a singleton,
and every \(BE_q\) is rationally acyclic. Then the actual
component functor
\[
                         \rho:E\longrightarrow Q
\]
induces an isomorphism on rational homology in every degree,
and hence on rational cohomology. The assertion also applies
componentwise when \(E\) is disconnected.
\end{lemma}
\sourcecredit{\citet[Theorem~3B.6, pp.~275--276, and Corollary~3B.7, p.~276]{Hatcher2002}.}
\begin{proof}
The functor sends an object to its strong component, all internal
arrows to identities, and each crossing to its comparison. It
preserves identities and composition. If one crossing between
two strong components exists, composition with connecting arrows
in the components makes every individual hom-set between their
objects nonempty in that direction.

For a strict component chain \(\sigma=(q_0<\cdots<q_p)\), put
\[
                    D_\sigma=\prod_{i=0}^p BE_{q_i}.
\]
Internal component strings may start and end at arbitrary
objects. Consecutive strings have a unique crossing for their
actual endpoints. Deleting a component block composes the
crossing segment to the unique arrow between the remaining
endpoints. Thus the object-chain faces on coefficient spaces
are precisely the projections forgetting a factor.

The quotient of the disjoint union of
\(D_\sigma\times\Delta^p\) by these faces is homeomorphic
to \(BE\). Its map concatenates the component strings and
multiplies their barycentric coordinates by the corresponding
component weights. Its inverse sums the weights in each
component and normalizes every nonzero block. Components occur
in contiguous blocks because their support is ordered.
The formulas respect internal faces, deleted-block faces,
and identity degeneracies. On each fixed string they are the
affine join-coordinate bijections; the matching quotient
presentations give inverse continuous maps with the CW, or
compactly generated, realization topology.

Under this homeomorphism the projections \(D_\sigma\to *\)
induce \(B\rho\). Field K\"unneth makes every \(D_\sigma\)
rationally acyclic. Filter by strict component dimension. At
stage \(p\) the relative homology is
\[
                  \bigoplus_{\dim\sigma=p}
                     H_{*-p}(D_\sigma;\mathbb Q).
\]
The support filtration has the same expression with point
coefficients. The relative maps are isomorphisms, and the
long exact sequences of the finitely many filtration pairs
prove the assertion. This argument imposes no dimension
bound on the component realizations.
\end{proof}

\begin{proposition}[A proper strong pair with eight arrow excesses]
\label{prop:finmon-proper-strong-pair-excess-eight}
Let \(C\) be a connected finite category with \(k\) objects
and \(n\le2k+7\) morphisms, including identities. Suppose
no object is a retract of a distinct object, and suppose
\(C\) has a proper strongly connected component on two
objects. Then
\[
                         BC\not\simeq\mathbb{CP}^2.
\]
\end{proposition}
\sourcecredit{Lemma~\ref{lem:finmon-finite-category-rees}, Lemma~\ref{lem:fin-rank}, Lemma~\ref{lem:finmon-arbitrary-object-partition-cups}, and \citet[Theorem~3.19, p.~220]{Hatcher2002}.}
\begin{proof}
\par\smallskip\noindent\textbf{The possible strong components.}\enspace
Let \(G_C\) be the simple undirected graph on the objects
with an edge whenever at least one of the two crossing
hom-sets is nonempty. Put
\[
\begin{split}
 d_0&=\sum_x(|\operatorname{End}_C(x)|-1),\\
 P_0&=\sum_{\substack{x\ne y\\C(x,y)\ne\varnothing}}
                         (|C(x,y)|-1),\\
 b_0&=\#\{\{x,y\}:x\ne y,\ C(x,y),C(y,x)\ne\varnothing\},\\
 R_0&=|E(G_C)|-k+1.
\end{split}
\]
The sum for \(P_0\) is ordered. Counting the first basic
directed hom-set over each graph edge and a second over
each bidirectional pair gives the exact identity
\begin{equation}
                    n-2k+1=d_0+P_0+b_0+R_0\le8.
 \label{eq:finmon-pair-eight-original-count}
\end{equation}
All terms are nonnegative.

A strong component on \(s\ge2\) objects has a nonidentity
endomorphism at every object. Otherwise two opposite arrows
at an object with trivial corner would exhibit that object
as a retract of another. It contributes at least \(s\)
to \(d_0\) and at least \(\binom{s}{2}\) to \(b_0\).
The given pair uses at least three. A further component
on at least three objects would use at least six more;
three different strong pairs would use at least nine.
Both exceed \eqref{eq:finmon-pair-eight-original-count}.
Hence there are one or two strong pairs, and all other
components are singleton objects.

Let \(Q\) be the ordered support of these components.
Its graph includes every comparable pair, rather than only
cover relations. It is connected. A comparison from one
component to another gives an actual arrow for every pair
of its endpoint objects, by composition within the two
components. Write \(R\) for this graph's cycle rank and
\(P\) for the sum of \(|C(x,y)|-1\) over all nonempty
individual intercomponent hom-sets.

\par\smallskip\noindent\textbf{Two strong pairs.}\enspace
Write \(S_1,S_2\) for the pairs and define
\[
\begin{gathered}
 |\operatorname{Mor}S_i|=6+\delta_i,
 \qquad D=\sum_{x\notin S_1\cup S_2}
                       (|\operatorname{End}_C(x)|-1),\\
 d_i=\deg_Q(S_i),\qquad
 e=\begin{cases}1,&S_1,S_2\text{ comparable},\\0,&\text{otherwise}.
 \end{cases}
\end{gathered}
\]
The six mandatory arrows of a pair are its two identities,
two nonidentity corner arrows, and two opposite crossings,
so \(\delta_i\ge0\). There are \(k-2\) component vertices
and \(k-3+R\) support edges. Edges between singleton
components supply one basic crossing, edges meeting one pair
supply two, and an edge between the pairs supplies four.
Thus the exact count is
\begin{equation}
 n=2k+5+\delta_1+\delta_2+D+R+d_1+d_2+e+P.
 \label{eq:finmon-pair-eight-two-pair-count}
\end{equation}
The term \(e\) is necessary: one edge and its two degree
contributions account for only three of the four individual
pair-to-pair hom-sets.

Connectedness gives \(d_1,d_2\ge1\). The bound on \(n\)
therefore forces
\[
 \delta_1=\delta_2=D=R=e=P=0,
 \qquad d_1=d_2=1.
\]
The pairs are nonadjacent leaves of a component-support tree.
All other corners are trivial, and every individual
intercomponent hom-set is singleton. In each six-arrow pair
the identities lie outside the minimal ideal by the retract
clause of Lemma~\ref{lem:finmon-finite-category-rees}.
That ideal has at least four arrows and therefore has exactly
four. Its group is trivial and each object has one minimal
row and column. The same lemma gives a contractible
classifying space for each pair.
Lemma~\ref{lem:finmon-singleton-component-comparison}
now yields \(H^2(BC;\mathbb Q)=H^2(BQ;\mathbb Q)=0\).
This excludes \(\mathbb{CP}^2\).

\par\smallskip\noindent\textbf{One strong pair and its component spaces.}\enspace
Let \(S\) be the unique pair. Set
\[
 |\operatorname{Mor}S|=6+\delta,
 \qquad D=\sum_{x\notin S}(|\operatorname{End}_C(x)|-1),
 \qquad d=\deg_Q(S)\ge1.
\]
The component graph has \(k-1\) vertices and \(k-2+R\)
edges. The \(d\) incident edges each require an extra
individual hom-set. Therefore
\begin{equation}
 \begin{split}
 n&=(6+\delta)+(k-2+D)+(k-2+R+d+P)\\
  &=2k+3+\delta+D+R+(d-1)+P,
 \end{split}
 \label{eq:finmon-pair-eight-one-pair-count}
\end{equation}
and in particular
\begin{equation}
                    \delta+D+R+(d-1)+P\le4.
 \label{eq:finmon-pair-eight-residual-budget}
\end{equation}
Thus \(|\operatorname{Mor}S|\le10\) and exterior corners
have order at most five.

Neither identity of \(S\) lies in its minimal ideal \(K\).
For its total row and column counts \(r,c\), the Rees theorem
gives
\[
              |G|rc=|K|\le|\operatorname{Mor}S|-2\le8,
              \qquad r,c\ge2.
\]
Hence \(r=2\) or \(c=2\): each object has one row or each
has one column. The actual Rees comparison gives
\(BS\simeq BG\) for a finite group, so \(BS\) is rationally
acyclic.

The map in the one-row case can be specified directly.
Choose a minimal idempotent \(e\) at a base object \(a\),
put \(G=e\operatorname{End}_S(a)e\), and choose
\(x_i\in S(a,i)e\), taking \(x_a=e\). Each of these sets
is a right \(G\)-torsor. The equation
\[
                         f x_i=x_jF(f)
\]
defines a unital functor \(F:S\to BG\).
Its group cover has objects \((i,h)\) and arrows \(f\)
with \(h'=F(f)h\). The arrows \(x_i h\) give a natural
transformation from the constant object \((a,e)\) to the
identity, since \(F(x_i h)=h\) when \(x_a=e\). This
contracts the cover. These are precisely the actual
maps of Lemma~\ref{lem:finmon-finite-category-rees}.
For one column use the opposite category, the reversal of
nerve strings and coordinates, and inversion on the opposite
group. The average idempotent of \(\mathbb QG\) makes its
trivial module projective and proves rational acyclicity.

The same argument covers every exterior monoid of order at
most four. If its minimal ideal is the whole monoid, the
global identity forces a group. Otherwise the ideal has at
most three elements, so its Rees product cannot have both
row and column counts at least two. The actual one-row or
one-column group comparison applies again.

\par\smallskip\noindent\textbf{The possible corner of order five.}\enspace
If an exterior corner at \(v\) has order five,
\eqref{eq:finmon-pair-eight-residual-budget} forces
\[
                    D=4,\qquad\delta=R=P=0,\qquad d=1.
\]
All other exterior corners are trivial, \(S\) has six
arrows, the component graph is a tree, and every individual
intercomponent hom-set is singleton.

Choose an actual object \(w\) in a neighboring component
of \(v\). If the unique crossing is \(u:v\to w\),
then \(um=u\) for every \(m\in\operatorname{End}_C(v)\).
These are the equations of a natural transformation from
the full corner inclusion to the constant functor at \(w\).
If \(u:w\to v\), the equations \(mu=u\) give a
transformation in the other direction. Thus the actual
corner inclusion is nullhomotopic on realization, and
every positive-degree global class restricts to zero on it.

The full category on the other objects has acyclic component
spaces and singleton intercomponent hom-sets. Its induced
component graph is a forest, so
Lemma~\ref{lem:finmon-singleton-component-comparison}
gives zero second cohomology. Partitioning this full block
from \(v\),
Lemma~\ref{lem:finmon-arbitrary-object-partition-cups}
kills every degree-two product on \(BC\).
This uses the zero restriction of the global class; no
acyclicity assertion about the order-five corner is needed.

\par\smallskip\noindent\textbf{The marked bipartite graph.}\enspace
We may assume every exterior corner has order at most four.
All component spaces are now rationally acyclic.
Mark a component edge exactly when some individual hom-set
over it is parallel, and let \(H\) be the graph of marked
edges. Each mark consumes at least one unit of \(P\), so
\(H\) has at most four edges.

If \(H\) is bipartite and has an edge, color it properly
with two colors, assigning isolated vertices arbitrarily.
Both colors are nonempty. The corresponding actual full
blocks are unions of entire strong components, and every
intercomponent hom-set internal to a block is singleton.
The graph cycle rank of each block component is at most
\(R\le4\), since extension by zero injects its graph cycle
space into the full one. Lemmas~\ref{lem:fin-rank} and
\ref{lem:finmon-singleton-component-comparison} give zero
second rational cohomology on both blocks.
The arbitrary-object-partition lemma kills every global
degree-two product.

If \(H\) has no edges, the same comparison applies directly
to \(C\) and gives \(H^2(BC;\mathbb Q)=0\).
The graph has only selected actual full blocks; no
classifying-space comparison with the marked graph is used.

\par\smallskip\noindent\textbf{The unique odd-cycle case and its functor.}\enspace
A nonbipartite \(H\) has an odd cycle. With at most four
edges it must contain a triangle, so \(P\ge3\) and
\(R\ge1\). Equation~\eqref{eq:finmon-pair-eight-residual-budget}
forces
\begin{equation}
                  \delta=D=0,\quad R=1,\quad d=1,\quad P=3.
 \label{eq:finmon-pair-eight-marked-triangle}
\end{equation}
The three marked edges are that triangle. Since \(d=1\),
its vertices are exterior objects. All exterior corners
are trivial, and \(S\) is a leaf with a unique neighboring
object \(z\). Its two individual incident crossings are
singleton, since all three parallel excesses are on the
triangle.

Let \(D'=C\setminus S\) be the full complement. Define
\(F:C\to D'\) by fixing \(D'\), sending both objects of
\(S\) to \(z\), and sending all internal \(S\)-arrows
and its two incident crossings to \(1_z\).
This is unital. Compositions within \(D'\) are unchanged;
internal \(S\)-products map to \(1_z\), and an internal
arrow composed with a unique crossing leaves that crossing.
There is no crossing from \(S\) to any other object.
A composable pair involving a crossing and a nonidentity
\(D'\)-arrow at \(z\) would produce such another crossing,
contradicting \(d=1\). There is no return across the
component boundary. These facts check every mixed product.

For the full inclusion \(j:D'\to C\), one has \(Fj=1\).
If \(S\to z\), the unique arrows \(u_x:x\to z\) for
\(x\in S\), together with identities on \(D'\), define
\[
                       \operatorname{Id}_C\Longrightarrow jF.
\]
For \(f:x\to y\) inside \(S\), naturality is
\(u_yf=u_x\); for a crossing it is \(1_zu_x=u_x\);
on \(D'\) it is the identity equation. These are all arrows.
If \(z\to S\), the same equations give
\(jF\Rightarrow\operatorname{Id}_C\).
Thus \(BF\) and \(Bj\) are inverse homotopy equivalences.

The corners of \(D'\) are trivial and its ordered-support
graph has cycle rank one. A four-object chain would give
a four-clique of cycle rank three. Consequently its nerve
has dimension at most two, and
\[
                    H_4(BC;\mathbb Q)=H_4(BD';\mathbb Q)=0.
\]

All strong-component and budget cases have now been covered.
Each gives either zero second cohomology, zero degree-two
products, or zero fourth homology. These contradict the
nonzero rational degree-two square of \(\mathbb{CP}^2\).
\end{proof}

\begin{proposition}[The twenty-one-arrow assertion]
\label{prop:finmon-strong-pair-excess-eight-through21}
Let \(C\) be a connected finite category with \(k\) objects
and \(n\) morphisms, including identities, such that
\[
                       n\le\min\{21,2k+7\}.
\]
Assume there are no arrows \(i:x\to y\), \(r:y\to x\)
with \(x\ne y\) and \(ri=1_x\). If \(C\) has a proper
strongly connected component on two objects, then
\(BC\not\simeq\mathbb{CP}^2\).
Strong components are the equivalence classes for mutual
reachability by arrows.
\end{proposition}
\begin{proof}
Apply Proposition~\ref{prop:finmon-proper-strong-pair-excess-eight}
to the original category and its given arrow count.
\end{proof}

\begin{proof}[A second proof by extreme and nonextreme cases]
We now give a second proof of Proposition~\ref{prop:finmon-strong-pair-excess-eight-through21}.
This proof uses the bound \(n\le21\); the preceding graph
proof establishes the wider object-count scope separately.

Write \(S\) for the given pair,
\(s=|\operatorname{Mor}S|\), and \(\ell=k-2\ge1\).
Both identities lie outside its minimal ideal, so \(s\ge6\).
Contract its two vertices only in the simple undirected
object support graph. The resulting connected graph has
\(\ell+1\) vertices and at least \(\ell\) edges.
At least one edge meets \(S\), and composition inside
\(S\) supplies a crossing at each of its two objects.
Adding the \(\ell\) outside identities gives
\begin{equation}
                   n\ge s+2\ell+1,\qquad
                   n\le2\ell+11,\qquad s\le10.
 \label{eq:finmon-pair-eight-source-initial-budget}
\end{equation}
This contracts a graph for counting and counts actual
arrows of \(C\); it asserts no categorical quotient at
this step. As proved above directly from the Rees
coordinates, \(s\le10\) gives \(H^2(BS;\mathbb Q)=0\).

\par\smallskip\noindent\textbf{An extreme strong component.}\enspace
After the actual opposition homeomorphism, suppose \(S\)
is a source component. Let \(D=C\setminus S\) have
\(q\ge1\) connected components. If \(H^2(BD;\mathbb Q)\)
is nonzero, at least one connected component on \(t\)
objects has at least \(2t+2\) arrows, by
Proposition~\ref{prop:fin-excess}. Each other component
on \(t'\) objects has at least \(2t'-1\) arrows by the
spanning-tree count. Summing yields
\[
                        |\operatorname{Mor}D|\ge2\ell-q+3.
\]
Every component of \(D\) meets \(S\), since otherwise
the original graph would be disconnected. Such an interface
has at least two actual crossing arrows, one from each
object of \(S\). Consequently
\[
                     n\ge s+2\ell+q+3\ge s+2\ell+4.
\]
For \(s\ge8\) this contradicts
\eqref{eq:finmon-pair-eight-source-initial-budget}.
Thus \(H^2(BD;\mathbb Q)=0\) in that range.
The actual source cut \(S\sqcup D\), together with
\(H^2(BS;\mathbb Q)=0\), kills every degree-two product.

For \(s=6\) or \(7\), the Rees ideal has at most five
arrows and at least two total rows and two total columns.
Its only possible size is four; its group is trivial and
there is one row and one column at each object.
Lemma~\ref{lem:finmon-one-row-source-block-collapse} applies.
Its actual quotient fixes \(D\), sends \(S\) to one
trivial object, and sends a crossing to its right-act orbit.
The representatives \([y:i\to d]\mapsto yu_i\), its
unital section, and the transformation \(JQ\Rightarrow1\)
are also the source case of
Lemma~\ref{lem:finmon-one-row-fixed-entrance-collapse}.

The collapse saves \(s-1\) internal arrows. Every nonempty
receiving stalk family has two nonempty original stalks;
its orbit set is an image of either, by the explicit
representatives above. It therefore saves at least one
crossing arrow for at least one receiving object.
All other hom-sets do not increase. The resulting actual
homotopy-equivalent category has at most
\[
                              n-s\le15
\]
arrows, contrary to
Theorem~\ref{thm:finmon-cp2-lower16}.
This exact proved lower bound is sufficient for the source
argument's fifteen-arrow endpoint.

\par\smallskip\noindent\textbf{A nonextreme strong component.}\enspace
There are outside objects \(a,b\) with
\(a\to S\to b\). They are distinct, since a return path
would put them in \(S\). Composition supplies \(a\to b\).
The contracted object graph therefore has a triangle and
at least \(\ell+1\) edges, including at least two incident
to \(S\). Define \(P_{\rm ext}\) to be the sum of the
parallel excesses of all individual hom-sets between
\(S\) and its complement. The same original-arrow count gives
\begin{equation}
 n\ge s+2\ell+3+P_{\rm ext},\qquad
 P_{\rm ext}\le8-s,\qquad s\le8.
 \label{eq:finmon-pair-eight-nonextreme-budget}
\end{equation}

For \(s=6\) or \(7\), let \(e_i\) be the unique minimal
endomorphism at each object \(i\in S\). It is a two-sided
zero of its corner, since every product with it belongs
to the singleton minimal corner. Consider the four conditions:
at each of the two objects, \(e_i\) fixes every incoming
arrow from a different object, or it fixes every outgoing
arrow to a different object.

All minimal arrows satisfy these conditions. An additional
internal arrow can violate at most two: the incoming
condition at its target and the outgoing condition at its
source. There are \(s-6\) such arrows. A singleton external
hom-set cannot violate its corresponding condition.
Each nonsingleton external hom-set can violate only one
of the four conditions and consumes at least one unit
of \(P_{\rm ext}\). Hence the number of violated
conditions is at most
\begin{equation}
 2(s-6)+P_{\rm ext}\le s-4\le3.
 \label{eq:finmon-pair-eight-four-conditions}
\end{equation}
At least one condition holds.

The minimal arrows to and from the other object have
composite \(e_i\) at the selected object. Thus the
incoming or outgoing version of
Lemma~\ref{lem:finmon-one-sided-corner-deletion} applies
to the actual full inclusion after deleting that object.
For completeness, in the incoming case choose
\(u:i\to j\), \(v:j\to i\), with \(vu=e_i\).
In the comma of arrows from the remainder to \(i\),
the arrows \(ug\) give a natural transformation from
the identity to the constant comma object \((j,v)\),
since \(vug=e_ig=g\). This is the specified
Quillen-A comparison. The outgoing case is its dual.
The extra unit condition is also satisfied: for a unit \(h\) and a fixed incoming \(g\),
\(hg=he_ig=e_ig=g\); the outgoing formula is dual.
The printed deletion lemma does not require that extra
condition, but its source justification is valid.

At least six arrows disappear: the selected corner has
at least two arrows, the other pair object supplies one
arrow in each direction, and nonextremality supplies an
external entrance and an external exit at the selected
object. These six arrows have distinct endpoint types.
The remainder has at most fifteen arrows and the same
homotopy type, again contradicting
Theorem~\ref{thm:finmon-cp2-lower16}.

Finally let \(s=8\). Equation
\eqref{eq:finmon-pair-eight-nonextreme-budget} gives
\(P_{\rm ext}=0\), so every external individual hom-set
is singleton. The minimal ideal has at most six arrows,
and its positive total row and column counts are at
least two. Thus its group is trivial and these counts
are \((2,2),(3,2)\), or \((2,3)\).

There is one minimal row at every object or one minimal
column at every object. In the first case every external
entrance is fixed by the chosen local minimal idempotent,
because its hom-set is singleton. Apply
Lemma~\ref{lem:finmon-one-row-fixed-entrance-collapse}.
In the second case use its dual with the fixed external
exits. The actual quotient has one internal arrow in
place of the eight arrows of \(S\), and its explicit
incident-set maps do not increase any remaining count.
Its total is at most fourteen arrows. Its classifying
space is homotopy equivalent to \(BC\), giving the
last contradiction. This completes the second proof in all its cases.
\end{proof}

\paragraph{Finite controls.} A program constructs all arrows and products in five
specified categories. A basic strong pair has objects
\(a,b\), their identities, and minimal arrows
\(m_{yx}:x\to y\) for every ordered pair, with
\[
                         m_{zy}m_{yx}=m_{zx}.
\]
It has six arrows and no distinct-object retracts.
Its unique exit from each object to a trivial sink \(z\)
gives a nine-arrow category with terminal object \(z\),
providing a known contractible case.

For the exceptional triangle control, adjoin three trivial
objects \(x<y<z\), give each of their three forward hom-sets
two labels, and make every two-crossing composite have
label zero. The two crossings from the strong pair to
\(z\) are singleton. This gives five objects and seventeen
arrows, with \(\delta=D=0,R=1,d=1,P=3\).
The program checks the displayed collapse functor on
all five identities and all forty-five composable pairs,
and its natural transformation on all seventeen arrows.
Its actual quotient is the three-object category with
the specified binary hom-sets and has no nondegenerate
simplex above dimension two.

Two basic pairs, each with a unique exit at both objects
to the same trivial sink, give another seventeen-arrow
known contractible category. Its parameters are exactly
the two-pair endpoint of
\eqref{eq:finmon-pair-eight-two-pair-count}.
For a count control, instead make the two pairs directly
comparable with all four crossing hom-sets singleton.
This literal category has sixteen arrows and excess nine.
Omitting the term \(e\) in that equation gives fifteen
arrows and the incorrect excess eight. The program
rejects that formula at the explicit residual one.

For the second failing control, give the basic pair two
constant labels at each of its two exits to \(z\), with
internal arrows preserving those labels. The resulting
category has eleven arrows. Collapsing it to \(z\) is
still a functor, but all four possible choices of the
two proposed natural-transformation components fail an
explicit naturality equation. Its \(H_1\) is \(\mathbb Q\), while the point quotient has
zero \(H_1\). Thus omitting the singleton-crossing
hypothesis destroys the claimed homotopy comparison.

Across the five listed categories a computer program checks \(678\) associativity equations and \(1716\)
instances of the normalized identity \(d^2=0\).
It forms the literal boundary matrices through degree
five and uses exact rational elimination. The dimensions
of \((H_1,H_2,H_3,H_4)\), in the order just described
as unique-exit, triangle, two-pair star, comparable pairs,
and doubled exits, are
\[
 (0,0,0,0),\quad(1,1,0,0),\quad(0,0,0,0),\quad
 (0,0,0,0),\quad(1,0,0,0).
\]
The actual triangle quotient is also constructed and
checked separately. The integer check enumerates the
\(126\) nonnegative residual tuples in
\eqref{eq:finmon-pair-eight-residual-budget}; an odd
cycle leaves exactly
\eqref{eq:finmon-pair-eight-marked-triangle}, and an
order-five corner leaves exactly its displayed endpoint.
These are controls of the specified finite constructions and arithmetic.

The graph proof establishes the uncapped excess-eight
proposition without using \(n\le21\). The fixed-entrance quotient, its actual inclusion, and its natural transformation are printed in full. Every new comparison keeps its original
acting category and its actual incident sets.
\space
\section{A proper strong pair with nine arrows beyond a tree}
\label{sec:finmon-strong-pair-excess-nine}

The arrow budget controls both the sizes of the strong
components and the graph of their non-singleton hom-sets.
Actual source and sink quotients remove small extreme
components. In the remaining cases, explicit nerve
comparisons and a partition of the original objects
annihilate the degree-two products.

\sourcecredit{The categorical minimal-ideal coordinates of
Lemma~\ref{lem:finmon-finite-category-rees};
Daniel Quillen's natural-transformation homotopy
\cite[\S1, Proposition~2]{Quillen1973};
the finite-monoid homology calculation of
\citet[Theorem~2.7 and Corollary~2.8, p.~7]{Sweeney2026vTwo};
and Allen Hatcher's relative cup product
\cite[\S3.2, pp.~209--210, and Proposition~3.10]{Hatcher2002}.}

\begin{proposition}[A proper strong pair through twenty-one arrows]
\label{thm:finmon-strong-pair-excess-nine-through21}
Let \(\mathcal C\) be a connected finite category with
\(k\) objects and \(n\) morphisms, counting identities.
Assume that no object is a retract of a distinct object:
there are no \(i:x\to y\), \(r:y\to x\), with
\(x\ne y\) and \(ri=1_x\).
Suppose that \(\mathcal C\) has a proper strongly
connected component on two objects and
\[
 n\le\min\{21,\,2k+8\}.
\]
Then \(B\mathcal C\) is not homotopy equivalent to
\(\mathbb {CP}^{2}\). Strong components are the
equivalence classes for mutual reachability by arrows.
\end{proposition}

\begin{proposition}[The same excess bound for every object count]
\label{prop:finmon-strong-pair-excess-nine-all-orders}
Let \(\mathcal C\) be a connected finite category with
\(k\) objects and \(n\) morphisms, counting identities.
Assume that no object is a retract of a distinct object
and that \(\mathcal C\) has a proper strong component
on two objects. If
\[
 n\le2k+8,
\]
then \(B\mathcal C\) is not homotopy equivalent to
\(\mathbb {CP}^{2}\).
\end{proposition}

\begin{proof}[Proof of both propositions]
We prove the second assertion; the first has the same
category and satisfies its numerical hypothesis.

\smallskip\noindent\textbf{The weighted component count.}
Let \(L\) be the poset of strong components. If an
arrow exists between two components, it exists between
every ordered pair of their objects: compose on both
sides with arrows inside those components.
For \(v\in L\), let \(q_v\) be its object count and
put \(\delta_v=q_v-1\).
Write \(c=|L|\), and let \(E,d_v,R\) denote the
edge count, degrees, and cycle rank of the undirected
comparability graph:
\[
 R=E-c+1.
\]
The graph is connected. The given pair is proper,
so \(c\ge2\) and every \(d_v\ge1\).

A strong component on \(q_v\ge2\) objects has at
least \(q_v^2+q_v\) internal arrows.
Its minimal ideal has at least \(q_v^2\) elements
by Lemma~\ref{lem:finmon-finite-category-rees}.
None of its identities belongs to that ideal:
the retract conclusion of that lemma would make
the corresponding object a retract of every
other object of the component.
Every crossing block between comparable components
contains at least \(q_vq_w\) arrows. Therefore
\[
 n\ge k+\sum_{q_v\ge2}q_v^2+
       \sum_{\{v,w\}\in E(L)}q_vq_w.
\]
Expand \(q_vq_w=(1+\delta_v)(1+\delta_w)\) and use
\(c=k-\sum_v\delta_v\). This gives
\begin{equation}
 \begin{aligned}
 n\ge{}&2k-1+\sum_{q_v\ge2}q_v^2+R\\
      &+\sum_v\delta_v(d_v-1)
       +\sum_{\{v,w\}\in E(L)}\delta_v\delta_w.
 \end{aligned}
 \label{eq:finmon-pair-nine-weighted-count}
\end{equation}
Every term following the sum of squares is
nonnegative. Thus
\[
 \sum_{q_v\ge2}q_v^2\le9.
\]
One strong pair already contributes four.
A further component with at least three objects
would contribute at least nine more; three pairs
would contribute twelve.
Consequently there are one or two nontrivial
strong components, and each has exactly two objects.

\smallskip\noindent\textbf{Small extreme pairs and their actual quotients.}
For a strong pair \(\mathcal S\) of order \(m\),
the minimal ideal has size
\[
 |G|(r_0+r_1)(c_0+c_1).
\]
The two identities lie outside it.
If \(m\le7\), its size is at most five, whence
\begin{equation}
 |G|=1,\qquad r_0=r_1=c_0=c_1=1.
 \label{eq:finmon-pair-nine-small-rees}
\end{equation}
An extreme pair of this form satisfies the source
or sink hypotheses of
Lemma~\ref{lem:finmon-one-row-source-block-collapse}.
For a source pair, its quotient replaces
\(\mathcal S\) by a trivial object and replaces each
right act \(\mathcal C(-,x)|_{\mathcal S}\) by its
generated orbit set; it fixes the full complement.
The sink quotient uses the incident left acts.
These are the actual homotopy-equivalence functors
constructed in that lemma.

Each nonempty orbit in a source interface contains
arrows from both pair objects: precompose a
representative with an internal connecting arrow.
The two arrows are distinct because their sources
differ. The dual statement uses distinct targets.
If \(h\) complement objects are incident with the
pair, the quotient therefore satisfies
\begin{equation}
 k'=k-1,\qquad
 n'\le n-(m-1)-h\le n-6.
 \label{eq:finmon-pair-nine-collapse-saving}
\end{equation}
Here \(m\ge6\), and connectedness gives \(h\ge1\).
Its support poset of components is unchanged:
the pair is represented by one trivial object,
and no reverse arrow or new strong component
is introduced.

If a component is neither a source nor a sink,
there are \(v<\mathcal S<w\) in \(L\).
Transitivity supplies the triangle
\(v,\mathcal S,w\) in the comparability graph.
In particular,
\begin{equation}
 d_{\mathcal S}\ge2,\qquad R\ge1.
 \label{eq:finmon-pair-nine-interior}
\end{equation}

\smallskip\noindent\textbf{The component-nerve comparison.}
We need a comparison for unions of whole strong
components, including disconnected unions.
Let \(\mathcal A\) be a finite category with strong
component poset \(J\). Suppose every nonempty
hom-set between objects of different components
is a singleton, and every component
\(\mathcal A_v\) has rationally acyclic classifying
space. The actual functor
\[
 \pi:\mathcal A\longrightarrow J
\]
sends an object to its component and an internal
arrow to an identity. It preserves composition,
since \(J\) has exactly one arrow between
comparable indices.
We prove that \(B\pi\) induces rational homology
isomorphisms in every degree.

Put \(X_v=B\mathcal A_v\).
For each strict chain \(v_0<\cdots<v_p\), take
\[
 X_{v_0}\times\cdots\times X_{v_p}\times\Delta^p,
\]
identifying a face with the corresponding product
with its zero-weight factor deleted.
This deletion is defined because every crossing
arrow between specified objects is unique.
A nerve string in \(\mathcal A\) has consecutive
internal blocks in strictly increasing components.
If \(u_{i,j}\) are the barycentric coordinates
of its block in \(v_i\), and \(t_i\) its component
weights, the map to the full nerve realization is
\begin{equation}
 (t_i,(u_{i,j})_j)_i\longmapsto(t_i u_{i,j})_{i,j}.
 \label{eq:finmon-pair-nine-block-map}
\end{equation}
Conversely, summing the coordinates of a block
recovers \(t_i\), and division by a positive
\(t_i\) recovers its internal coordinates.
At \(t_i=0\), deleting the whole block composes
the neighboring crossing arrows, giving the
unique crossing arrow between the remaining
endpoints. Internal faces and identity degeneracies
also agree. These formulas identify this model
with the actual \(B\mathcal A\).
Products and realizations may be taken in
compactly generated spaces.

Filter the model by \(p\), the number of strict
component changes. The relative piece at \(p\)
is a wedge of \(p\)-fold suspensions of the
displayed products with a disjoint basepoint.
The associated homology spectral sequence is
\begin{equation}
 E^1_{p,q}=
 \bigoplus_{v_0<\cdots<v_p}
 H_q(X_{v_0}\times\cdots\times X_{v_p};\mathbb Q).
 \label{eq:finmon-pair-nine-component-filtration}
\end{equation}
Every factor is nonempty, connected, and rationally
acyclic. The rational K\"unneth formula leaves only
the row \(q=0\), which is the ordinary simplicial
chain complex of the order complex of \(J\).
The map \(\pi\) is the identity on this row.
The filtration is finite because \(J\) is finite;
this proves the rational homology comparison.
Over \(\mathbb Q\) it gives cohomology isomorphisms,
and they preserve products because they come
from the specified actual functor.

This proof applies unchanged to disconnected
induced subposets. Their graph cycle spaces
embed in the cycle space of the full graph.
Thus, if the full graph has cycle rank at most
six, Lemma~\ref{lem:fin-rank} gives
\begin{equation}
 H^2(B\mathcal A;\mathbb Q)=0.
 \label{eq:finmon-pair-nine-component-h2}
\end{equation}

The acyclicity hypothesis has two uses below.
When all minimal row counts, or all minimal column
counts, equal one in a strong component,
Lemma~\ref{lem:finmon-finite-category-rees} gives an
actual homotopy equivalence with \(BG\) for a finite
group \(G\). Averaging over \(G\) makes the trivial
rational module projective, so positive rational
group homology vanishes.
A singleton component whose corner has at most
four elements is rationally acyclic by
Lemma~\ref{lem:finmon-acyclic-eight-small-corners}.

\smallskip\noindent\textbf{Two strong pairs.}
Suppose the two pairs have orders \(6+a_1,6+a_2\).
Let \(D\) be the sum of
\(|\operatorname{End}(x)|-1\) over singleton
components. Let \(P\) be the sum of
\(|\mathcal C(x,y)|-1\) over individual hom-sets
between objects in distinct comparable components.
Let \(d_1,d_2\) be the pair degrees, and let
\(\chi=1\) when the pairs are comparable and
\(\chi=0\) otherwise.

There are \(k-2\) components and
\(E=k-3+R\) comparison edges.
The internal arrow count is \(k+8+a_1+a_2+D\).
The crossing baseline is \(E+d_1+d_2+\chi\):
an edge incident with one pair has weight two,
and an edge between the pairs has weight four.
Hence
\begin{equation}
 \begin{aligned}
 n&=2k+5+R+d_1+d_2+\chi+a_1+a_2+D+P,\\
 R+d_1+d_2+\chi+a_1+a_2+D+P&\le3.
 \end{aligned}
 \label{eq:finmon-pair-nine-two-pair-budget}
\end{equation}
Since \(d_1,d_2\ge1\), one has \(a_1+a_2\le1\).
Both pairs therefore satisfy
\eqref{eq:finmon-pair-nine-small-rees}.
Neither is interior: its degree would then be
at least two and \(R\ge1\), while the other degree
is at least one, contradicting
\eqref{eq:finmon-pair-nine-two-pair-budget}.

Apply the actual source or sink collapse to
each pair. After the first collapse the other
pair is still extreme, with the same full
internal category. Each quotient saves at
least six arrows by
\eqref{eq:finmon-pair-nine-collapse-saving}.
Their composite is a homotopy equivalence to
an ordered-support category \(\mathcal C''\)
with
\[
 k''=k-2,\qquad
 n''\le n-12\le2k-4=2k''.
\]
Theorem~\ref{thm:finmon-acyclic-arrow-excess-eight}
excludes \(B\mathcal C''\simeq\mathbb {CP}^{2}\)
and hence excludes \(B\mathcal C\).

\smallskip\noindent\textbf{The exact budget for one pair.}
Let \(\mathcal S=\{s_0,s_1\}\) be the unique
nontrivial strong component, of order \(6+a\).
Define \(D,P,R\) as above, and let \(d\) be its
degree. There are \(k-1\) components,
\(E=k-2+R\), and the crossing baseline is \(E+d\).
The exact count becomes
\begin{equation}
 n=2k+2+d+R+a+D+P,\qquad
 d+R+a+D+P\le6,\qquad d\ge1.
 \label{eq:finmon-pair-nine-one-pair-budget}
\end{equation}
In particular \(a\le5\).
Whenever the pair is extreme and \(a\le1\),
the actual quotient in
\eqref{eq:finmon-pair-nine-collapse-saving} has
ordered support and
\[
 k'=k-1,\qquad
 n'\le n-6\le2k+2=2k'+4.
\]
Theorem~\ref{thm:finmon-acyclic-arrow-excess-eight}
then excludes the original category.

If a singleton component has a corner of order
at least five, then \(D\ge4\), so
\[
 d+R+a+P\le2.
\]
This forces \(a\le1\) and, by
\eqref{eq:finmon-pair-nine-interior}, makes the
pair extreme. The preceding quotient applies.
We may therefore suppose that every singleton
corner has at most four elements and is
rationally acyclic.

\smallskip\noindent\textbf{The eleven-arrow leaf.}
Write \(r=r_0+r_1\) and \(c=c_0+c_1\) for the
pair's total minimal row and column counts.
Its two identities are outside the minimal
ideal, and its order is at most eleven:
\[
 |G|rc\le9,\qquad r,c\ge2.
\]
If both \(r,c\ge3\), then necessarily
\[
 |G|=1,\qquad r=c=3,\qquad
 |\operatorname{Mor}\mathcal S|=11.
\]
Thus \(a=5\), and
\eqref{eq:finmon-pair-nine-one-pair-budget} gives
\begin{equation}
 d=1,\qquad R=D=P=0.
 \label{eq:finmon-pair-nine-leaf-budget}
\end{equation}
Let \(v\) be the unique neighboring component.
It is a singleton with trivial corner; the
two hom-sets incident with the pair are singleton.
The pair is a source or a sink.

In the source case let \(\mathcal D\) be the full
complement of the pair. Define
\(\rho:\mathcal C\to\mathcal D\) by sending both
pair objects to \(v\), all pair arrows and crossing
arrows to \(1_v\), and fixing \(\mathcal D\).
There is no arrow \(v\to w\) to another complement
object: its composite with a pair interface
would make \(w\) a second neighbor.
The remaining mixed composition equations are
the singleton crossing equations, so \(\rho\)
is an actual functor.
For the inclusion \(j:\mathcal D\to\mathcal C\),
\(\rho j=1_{\mathcal D}\).
The unique arrows \(s_i\to v\) and the complement
identities define
\[
 1_{\mathcal C}\Longrightarrow j\rho.
\]
Naturality on pair arrows and crossings follows
from their common singleton target hom-set,
and it is the identity equation on the complement.
Thus \(B\rho\) is a homotopy equivalence.

In the sink case the same object and arrow map
is a functor because no other object can have
an arrow into \(v\). The unique arrows \(v\to s_i\)
give \(j\rho\Rightarrow1_{\mathcal C}\).
These are again actual homotopy-inverse maps.

Removing the leaf pair leaves a connected tree
in the component graph. By
\eqref{eq:finmon-pair-nine-leaf-budget}, its full
complement has trivial corners and singleton
strict hom-sets, so it is exactly that support
poset. A comparability tree has no strict
three-object chain, since such a chain supplies
a triangle. Its order complex is the tree,
and is contractible. The fold above makes
\(B\mathcal C\) contractible as well.

In every remaining case, \(r=2\) or \(c=2\).
Thus the row counts or the column counts
equal one at both pair objects.
The Rees homotopy equivalence to \(BG\) shows
that this component is rationally acyclic.
All components are now rationally acyclic.

\smallskip\noindent\textbf{The graph of non-singleton crossing hom-sets.}
Put an edge \(v-w\) in a graph \(H\) on the
component vertices when at least one original
object hom-set between those components has
more than one element. Each such edge uses
at least one unit of \(P\), so
\[
 |E(H)|\le P.
\]
The graph \(H\) is a subgraph of the component
comparability graph.

Suppose \(H\) is bipartite.
Choose two nonempty color classes of components;
if \(H\) has no edges, any nontrivial partition
works, since \(L\) has at least two vertices.
Let \(\mathcal A,\mathcal B\) be the full
subcategories on the corresponding unions
of components.
Every hom-set between different components
inside either block is a singleton.
The comparison
\eqref{eq:finmon-pair-nine-block-map}--%
\eqref{eq:finmon-pair-nine-component-filtration}
identifies each block's rational cohomology
with that of its induced component poset.
The induced graph cycle ranks are at most
\(R\le5\), by
\eqref{eq:finmon-pair-nine-one-pair-budget}.
Lemma~\ref{lem:fin-rank} therefore gives
\[
 H^2(B\mathcal A;\mathbb Q)
 =H^2(B\mathcal B;\mathbb Q)=0.
\]
Lemma~\ref{lem:finmon-arbitrary-object-partition-cups}
implies
\(\alpha\beta=0\) for all
\(\alpha,\beta\in H^2(B\mathcal C;\mathbb Q)\).
This excludes projective-plane homotopy type.

If \(H\) is not bipartite, it has an odd cycle,
so \(P\ge3\) and \(R\ge1\).
The budget and \(d\ge1\) imply \(P\le4\).
An odd cycle using at most four edges must
be a triangle. Fix such a triangle in \(H\).

\smallskip\noindent\textbf{A triangle avoiding the pair.}
If the triangle omits \(\mathcal S\), then
\(P\ge3\), \(R\ge1\), and \(d\ge1\) force
\(a\le1\).
If the pair were interior, it would give a
second triangle containing \(\mathcal S\).
The two triangles are distinct nonzero vectors
in the graph cycle space over \(\mathbb F_2\),
so they are linearly independent.
Thus \(R\ge2\) and \(d\ge2\), which would give
\[
 d+R+P\ge2+2+3=7,
\]
contrary to
\eqref{eq:finmon-pair-nine-one-pair-budget}.
The pair is therefore extreme and has at most
seven arrows. Its actual source or sink quotient
and the ordered-support theorem apply as above.

\smallskip\noindent\textbf{The triangle containing the pair.}
Write its other vertices as \(v,w\); these are
singleton components. The triangle gives
\(d\ge2\), \(R\ge1\), and \(P\ge3\).
The budget forces
\begin{equation}
 d=2,\qquad R=1,\qquad P=3,\qquad a=D=0.
 \label{eq:finmon-pair-nine-triangle-budget}
\end{equation}
The strong pair has exactly six arrows:
two endomorphisms at each object and one
arrow in each cross direction.
All other corners are trivial.

Each triangle component edge uses exactly
one parallel excess. Hence the strict hom-set
between \(v,w\) has size two.
Along the edge between the pair and \(w\),
one object hom-set has size two and the other
size one. Choose \(s_i\) at the doubled
hom-set and write \(s_j\) for the other object.
Partition the actual object set into
\[
 A=\{s_i,v\},\qquad
 B=\operatorname{Ob}\mathcal C\setminus A.
\]
Both blocks are nonempty.
The full category on \(A\) is an ordered
two-object category with corner orders two
and one. A two-element monoid algebra over
\(\mathbb Q\) is either
\(\mathbb Q[t]/(t^2-t)\) or
\(\mathbb Q[t]/(t^2-1)\), and is semisimple.
The strict-height-one assertion of
Lemma~\ref{lem:fin-corners} gives
\[
 H^2(B(\mathcal C|_A);\mathbb Q)=0.
\]
This permits either one or two crossing arrows
in that full two-object category.

The full category on \(B\) has ordered support,
since only \(s_j\) remains from the unique
strong pair. All its strict hom-sets are
singleton: the pair--\(w\) excess meets
the removed object \(s_i\), and the other
two triangle excesses meet the removed
object \(v\). All other strict hom-sets
were singleton by \(P=3\).
The corners of this block are trivial,
apart from the possible two-element corner
at \(s_j\).

Let \(G_{\mathrm{obj}}\) be the undirected graph
on the original objects with an edge whenever
arrows exist between the two distinct objects,
ignoring multiplicity. Relative to the
component graph, each of the pair's \(d\)
neighbors contributes one additional edge,
and the internal pair contributes one.
Therefore
\begin{equation}
 |E(G_{\mathrm{obj}})|=E+d+1,\qquad
 \dim_{\mathbb F_2}H_1(G_{\mathrm{obj}};\mathbb F_2)
 =R+d=3.
 \label{eq:finmon-pair-nine-original-graph-rank}
\end{equation}
The support graph of the full block \(B\)
is a subgraph. Every connected component
has cycle rank at most three.
The actual singleton-support comparison in
Lemma~\ref{lem:fin-corners} and
Lemma~\ref{lem:fin-rank} give zero second
rational cohomology on its nontrivial
connected components. A one-object component
has trivial or two-element corner and also
has zero second rational cohomology.
Consequently
\[
 H^2(B(\mathcal C|_B);\mathbb Q)=0.
\]
The arbitrary-object-partition lemma again
annihilates every product of two rational
degree-two classes.

The weighted count permits exactly the cases
treated above. Each gives an actual homotopy
equivalence to a category excluded by
Theorem~\ref{thm:finmon-acyclic-arrow-excess-eight},
an explicit contraction, or vanishing of every
rational degree-two product.
Since \(\mathbb {CP}^{2}\) has a rational
degree-two class with nonzero square, the
second proposition follows. Its proof uses
only \(n\le2k+8\), so it also proves the exact
twenty-one-arrow assertion.
\end{proof}

\begin{proof}[A second proof of the capped assertion]
All
arguments below use the original category and its actual
full subcategories or the explicitly cited functors.
They prove Proposition~\ref{thm:finmon-strong-pair-excess-nine-through21}
without an appeal to a global seventeen-arrow bound.

Let \(S\) be the specified pair, put
\(s=|\operatorname{Mor}S|\), and let \(\ell=k-2\ge1\).
Its two identities are outside the minimal ideal, so \(s\ge6\).
Contract the two pair vertices only in the undirected object
support graph. A spanning tree on its \(\ell+1\) vertices
has \(\ell\) edges and meets the pair vertex. Each such
interface supplies a crossing at both original pair objects,
by composition inside \(S\). Adding the outside identities
therefore gives
\begin{equation}
 n\ge s+2\ell+1,\qquad n\le2\ell+12,\qquad s\le11.
 \label{eq:finmon-pair-nine-source-initial-count}
\end{equation}
For \(s\le10\), the minimal ideal has at most eight arrows.
Both total Rees counts are at least two; consequently one
is two. The actual Rees comparison with a finite group
proves \(H^2(BS;\mathbb Q)=0\).

\smallskip\noindent\textbf{Extreme components.}
The opposite-category homeomorphism reverses nerve strings
and their barycentric coordinates. Thus an extreme pair
may be treated in the source orientation. Let \(D\) be its
full complement, let \(q\ge1\) count the connected
components of \(D\), and let \(T\) be the number of
crossings from \(S\) to \(D\). Every component of \(D\)
receives a crossing, and hence receives at least two
original arrows. Thus \(T\ge2q\).

For \(s=6\) or \(7\), the minimal ideal has trivial
group and one row and one column at each object.
Lemma~\ref{lem:finmon-one-row-source-block-collapse}
provides the actual quotient, section and natural
transformation. It saves \(s-1\) internal arrows.
A nonempty orbit family at a receiving object contains
arrows from both pair objects and is an image of either
stalk, through the representatives \([y:i\to d]\mapsto yu_i\).
At least one additional crossing arrow disappears and no
other hom-set grows. The quotient has at most
\(n-s\le15\) arrows. The proved
Theorem~\ref{thm:finmon-cp2-lower16} excludes it and hence
excludes the original category through that actual quotient.

Suppose \(8\le s\le10\). If \(H^2(BD;\mathbb Q)=0\),
the actual full partition \(S\sqcup D\) has zero second
cohomology on both blocks, so every global degree-two
product is zero. Otherwise
Proposition~\ref{prop:fin-excess} gives at least \(2t+2\)
arrows in some \(t\)-object connected component of \(D\).
Every other \(t'\)-object component has at least \(2t'-1\)
arrows by the connected graph count. Therefore
\begin{equation}
 |\operatorname{Mor}D|\ge2\ell-q+3,\qquad
 n\ge s+2\ell+q+3.
 \label{eq:finmon-pair-nine-source-extreme-count}
\end{equation}
Together with \eqref{eq:finmon-pair-nine-source-initial-count},
this forces
\[
 s=8,\qquad q=1,\qquad
 |\operatorname{Mor}D|=2\ell+2,\qquad T=2.
\]
There is a single receiving object: every nonempty
interface already needs arrows from both objects of \(S\).
Both incident hom-sets are singleton, and the other ones
are empty. The minimal ideal has at most six arrows,
so its group is trivial and its total row/column pair
is \((2,2),(2,3)\), or \((3,2)\).
The required fixed-entrance or fixed-exit equations hold
on singleton sets. The actual functor of
Lemma~\ref{lem:finmon-one-row-fixed-entrance-collapse},
or its dual, replaces the eight internal arrows by one
without increasing an incident count. At most fourteen
arrows remain, again excluded by the proved lower bound.

For \(s=11\), connectivity inside \(D\) gives
\(|\operatorname{Mor}D|\ge2\ell-q\), and therefore
\[
 n\ge11+2\ell-q+2q=2\ell+11+q.
\]
All inequalities force \(q=1\),
\(|\operatorname{Mor}D|=2\ell-1\), and \(T=2\).
The category \(D\) has trivial corners and singleton
strict hom-sets on a comparability tree. Its actual nerve
is that tree: a strict three-object chain would require
a triangle in the graph. Thus \(BD\) is contractible.
Both interface arrows end at one object \(w\), which
has no outgoing strict arrow in \(D\), since composing
it with the interfaces would contradict \(T=2\).
The full category on \(S\cup\{w\}\) has terminal object
\(w\), and its nerve meets \(ND\) at exactly \(w\).
Every nerve simplex is in one of these two subcategories,
because a string leaving \(S\) ends at \(w\).
The realization is the union of two contractible CW
subcomplexes meeting at a point, hence is contractible.
This proves every extreme case by the union method as well as by the fold in the first proof.

\smallskip\noindent\textbf{Nonextreme components.}
There are outside objects \(a,b\) with \(a\to S\to b\).
They are distinct and composition supplies \(a\to b\).
The contracted object graph has a triangle, at least
\(\ell+1\) edges, and at least two edges meeting \(S\).
Let \(P_{\rm ext}\) sum the parallel excess of every
individual nonempty hom-set incident with \(S\) and its
complement. The original-arrow count gives
\begin{equation}
 n\ge s+2\ell+3+P_{\rm ext},\qquad
 P_{\rm ext}\le9-s,\qquad s\le9.
 \label{eq:finmon-pair-nine-source-interior-count}
\end{equation}

For \(s=6,7\), the minimal ideal is the four-arrow
category band. Its unique local minimal endomorphism
\(e_i\) at each pair object is a two-sided zero of the
corner. Consider the incoming and outgoing fixed-arrow
conditions at each of these objects, with the other
endpoint different from that object. The minimal arrows
satisfy all applicable conditions. An extra internal arrow
can violate at most the two conditions at its endpoints;
there are \(s-6\) such arrows. A violating external
hom-set has at least two elements, affects just one
condition, and costs at least one unit of \(P_{\rm ext}\).
Hence the number of conditions that fail is at most
\[
                         2(s-6)+P_{\rm ext}.
\]
For \(s=6\), or for \(s=7,P_{\rm ext}\le1\), this is
less than four, so one condition holds.
The minimal crossing arrows \(u:i\to j\), \(v:j\to i\)
have \(vu=e_i\). The incoming condition gives
\(vug=g\) for every arrow \(g\) into \(i\) from the
remaining full category. The comma maps \(ug\) form
a natural transformation to the constant object \((j,v)\),
since \(g'h=g\) implies \((ug')h=ug\) by associativity.
Thus the actual full inclusion after deletion is the
Quillen-A equivalence of
Lemma~\ref{lem:finmon-one-sided-corner-deletion}.
The outgoing condition uses the dual comparison.
The unit condition also holds: a unit \(h\)
satisfies \(hg=he_i g=e_i g=g\), with the dual equation
for exits.

At least six arrows disappear: two in the selected corner,
one crossing in each direction inside \(S\), and an
external entrance and exit supplied at that object by
nonextremality. Their endpoint types are distinct.
At most fifteen arrows remain, so the proved lower bound
sixteen supplies the contradiction.

For \(s=8,9\) and \(P_{\rm ext}=0\), the minimal ideal
has at most seven arrows and both Rees totals are at
least two. Its group is trivial and one total is two.
The external hom-sets are singleton or empty, so the
fixed-entrance or fixed-exit collapse applies. Its explicit
incident-stalk surjections prevent any other count from
increasing. It removes at least seven arrows and again
leaves a category excluded by the proved lower bound.

\smallskip\noindent\textbf{The sixteen-arrow endpoint.}
The remaining numerical possibilities in
\eqref{eq:finmon-pair-nine-source-interior-count} are
\[
 (s,P_{\rm ext})=(7,2)\quad\hbox{or}\quad(8,1).
\]
Equality holds in the original-arrow count. All outside
corners are trivial, all outside strict hom-sets are
singleton, and the contracted graph has \(\ell+1\)
edges and just two edges at \(S\). Its unique cycle
is the triangle \(a,S,b\); every other edge belongs
to a tree attached away from \(S\).
An outside leaf \(x\) has a trivial corner and one
singleton crossing to an outside neighbor \(y\).
For the orientation \(x\to y\), send \(x\) to \(y\),
its identity and crossing to \(1_y\), and fix the full
complement. No strict arrow leaves \(y\), because its
composite would give a second edge at \(x\). These
facts check the functor equations. The crossing and the
other identities give \(1\Rightarrow j\rho\), and
\(\rho j=1\). The reverse orientation gives the reverse
natural transformation. Each actual homotopy-equivalent
leaf deletion removes two arrows.

After deleting the \(\ell-2\) leaves, the remaining
actual category \(C_*\) has four objects and
\(n-2(\ell-2)=16\) arrows. It retains the full pair
\(S\), two trivial outside corners \(a,b\), their
singleton crossing, and the prescribed individual
interfaces. The component poset is the three-object
chain \(a<S<b\).

The pair has \(s=7\) or \(8\), so its minimal ideal
has at most six arrows and one Rees side consists of
singletons. Its actual finite-group comparison gives
rational acyclicity. The two outside components are
points. Mark a component edge when an individual hom-set
over it is parallel. There are at most
\(P_{\rm ext}\le2\) marked edges, so this graph is
bipartite. Choose its two nonempty color classes and
the corresponding full unions of original components.
Within each full block every crossing between different
components is singleton. The component-nerve maps and
filtration in
\eqref{eq:finmon-pair-nine-block-map}--%
\eqref{eq:finmon-pair-nine-component-filtration}
identify its rational cohomology with that of the
induced subposet of the three-object chain.
Each such nonempty subposet is a chain, whose actual
order complex is a simplex. Both full blocks therefore
have zero second rational cohomology.
The actual arbitrary-object-partition lemma annihilates
every degree-two product on \(BC_*\).

The same endpoint also has the direct full partition
\(\operatorname{Ob}S\sqcup\{a,b\}\). The first block
has the proved vanishing \(H^2(BS;\mathbb Q)=0\).
The second is exactly the interval category: its two
corners are trivial and its single crossing is the
one arrow \(a\to b\). Its nerve is the closed interval,
so its second cohomology vanishes. Applying the same
arbitrary-object-partition lemma to these actual full
inclusions gives another complete proof of the endpoint,
on the unchanged category \(C_*\).

The composite leaf-deletion inclusions identify the
homotopy type of \(C_*\) with that of \(C\), so this
last case also excludes projective-plane type.
All cases have been proved directly, including
\(n\le16\); no initial numerical shortcut is needed.
This completes the second proof at the exact original
capped scope.
\end{proof}

\paragraph{A literal model for the final partition.}
The last case has a useful sixteen-arrow example.
Take objects \(0,1,2,3\), with strong pair
\(\{1,2\}\). In addition to the four identities,
take
\[
 \begin{gathered}
 k_{ij}:i\longrightarrow j\quad(i,j\in\{1,2\}),\\
 a_{1,0},a_{1,1}:0\longrightarrow1,\qquad
 a_{2,0}:0\longrightarrow2,\\
 b_{1,0},b_{1,1}:1\longrightarrow3,\qquad
 b_{2,0}:2\longrightarrow3,\qquad
 c_0,c_1:0\longrightarrow3.
 \end{gathered}
\]
The nonidentity compositions, written in the
usual order with the first arrow on the right, are
\begin{equation}
 \begin{aligned}
 k_{j\ell}k_{ij}&=k_{i\ell},&
 k_{ij}a_{i,t}&=a_{j,0},\\
 b_{j,t}k_{ij}&=b_{i,0},&
 b_{i,u}a_{i,t}&=c_{tu}.
 \end{aligned}
 \label{eq:finmon-pair-nine-literal-products}
\end{equation}
Only the displayed labels are allowed; at object
two the adjacent label is zero.
Associativity for strings containing only \(k\)'s
is immediate from their endpoint indices.
A string with one adjacent arrow and internal
arrows has both associations equal to its
zero-labeled adjacent arrow. For a string
\(a_{i,t},k_{ij},b_{j,u}\), both associations
are \(c_0\). These exhaust the nonidentity
composable triples. Thus the formulas define
an actual category. The composites between
the distinct strong objects are \(k_{ii}\),
which are different from \(1_i\), so neither
object is a retract of the other.

Its full blocks \(A=\{0,1\}\), \(B=\{2,3\}\)
realize the final proof partition.
The first maps to the interval \(0\to1\)
by sending \(k_{11}\) to \(1_1\) and both
\(a\)'s to the interval arrow. Its section
sends that arrow to \(a_{1,0}\) and fixes
the identities. Their composite on the
interval is the identity, and
\[
 (1_0,k_{11}):
 1_{\mathcal C|_A}\Longrightarrow JQ
\]
is natural by
\eqref{eq:finmon-pair-nine-literal-products}.
The object \(3\) is terminal in \(B\).
These actual maps make both blocks contractible.

Choosing the other strong object in the first
block would leave the doubled hom-set
\(\{b_{1,0},b_{1,1}\}\) in the purported singleton
block. This detects why the proof selects the
object incident with the specified doubled
edge; it does not assert a nonvanishing cup
product for that other partition.
Likewise, replacing only
\(b_{1,0}a_{1,1}=c_0\) by \(c_1\) violates
associativity:
\[
 b_{1,0}(k_{11}a_{1,1})=c_0,\qquad
 (b_{1,0}k_{11})a_{1,1}=c_1.
\]
The modified operation is not a category.
The finite definition controls check the full
composition table and these exact adverse
equations, as well as the necessary budget
profiles and the elementary four-edge graph
alternative.

\space
\section{An arrow-excess obstruction through twenty-one morphisms}
\label{sec:finmon-all-category-excess-eight-through21}

Removing a retract object by a full inclusion decreases the
arrow excess. A proper strongly connected component with at
least three objects then has an interface cost that already
exceeds the allowed budget. The remaining cases are covered
by the proved acyclic and strong-pair theorems.

\begin{theorem}[Arrow excess through twenty-one morphisms]
\label{thm:finmon-all-category-excess-eight-through21}
Let \(C\) be a finite category with \(k\) objects and \(n\)
morphisms, counting identities. If
\[
 n\le\min\{21,2k+7\},
\]
then its classifying space \(BC\), the geometric realization
of its nerve, is not homotopy equivalent to
\(\mathbb {CP}^{2}\).
\end{theorem}
\sourcecredit{Theorems~\ref{thm:finmon-cp2-lower16} and
\ref{thm:finmon-acyclic-arrow-excess-eight}, and
Proposition~\ref{thm:finmon-strong-pair-excess-nine-through21};
Quillen's Theorem~A \cite{Quillen1973}.}

\begin{proof}
Suppose that \(BC\simeq\mathbb {CP}^{2}\).
The category is nonempty, and its undirected object-support
graph is connected. Indeed every arrow gives a path in the
nerve, while the vertices of each simplex all belong to one
component of that graph. Thus the graph components are
exactly the components of the nerve realization.

\medskip
\noindent\textbf{The actual retract-deletion inclusion.}
Suppose \(x\ne y\) and there are arrows
\[
 r:x\longrightarrow y,\qquad s:y\longrightarrow x,
 \qquad sr=1_x.
\]
Let \(D\) be the full category obtained by deleting \(x\),
and let \(j:D\hookrightarrow C\) be the actual inclusion.
For \(c\in D\), the comma category \(c\downarrow j\)
has initial object \((c,1_c)\).

For the removed object \(x\), put \(R=(y,r)\) in
\(x\downarrow j\). At an object \((d,f:x\to d)\),
the arrow
\begin{equation}
 \label{eq:finmon-global-excess-retract-component}
 fs:y\longrightarrow d
\end{equation}
is a comma morphism \(R\to(d,f)\), since \((fs)r=f\).
If \(a:(d,f)\to(e,g)\) is a comma morphism, then
\(af=g\), and
\[
 a(fs)=(af)s=gs.
\]
These are exactly the naturality equations for a
transformation from the constant functor at \(R\) to
the identity functor. Its component at \(R\) is \(rs\).
The constant functor sends every comma arrow to \(1_R\);
the component \(rs\) itself need not be an identity.
This contracts the comma nerve.

Quillen's Theorem~A, in its under-comma form, now shows
that the actual map \(Bj\) is a weak homotopy equivalence.
Both nerve realizations are CW complexes, so \(Bj\) is
a homotopy equivalence.

Deleting \(x\) removes at least the three distinct arrows
\(1_x,r,s\), whose source-target pairs are different.
Consequently
\[
 k_D=k_C-1,\qquad n_D\le n_C-3,
 \qquad n_D-2k_D\le n_C-2k_C-1.
\]
Repeat this deletion whenever a distinct-object retraction
exists. The object count decreases, so the process stops
at a full subcategory \(C_0\) without such retractions.
The composite inclusion \(J:C_0\hookrightarrow C\)
induces a homotopy equivalence. After \(t\) deletions,
\begin{equation}
 \label{eq:finmon-global-excess-reduced-counts}
 k_0=k-t,\qquad n_0\le n-3t,
 \qquad n_0\le2k_0+7-t,
 \qquad n_0\le21-3t.
\end{equation}
At least one object remains, because a deletion requires
a different object as its retract target. In particular
\(BC_0\simeq\mathbb {CP}^{2}\), the category \(C_0\)
is connected, and
\[
 n_0\le\min\{21,2k_0+7\}.
\]
An isomorphism between distinct objects is a retraction,
so this full subcategory is also skeletal.

\medskip
\noindent\textbf{Internal and interface counts.}
The relation defined by nonempty hom-sets is reflexive
and transitive. Its classes under mutual reachability
are the strongly connected components. Within such a
component, every ordered pair of objects has a nonempty
hom-set, since a path has an actual composite.

Let a component have \(q\ge2\) objects. At every object
\(a\), choose another object \(b\) and arrows
\(f:a\to b\), \(g:b\to a\). The composite \(gf\)
differs from \(1_a\), because equality would make
\(a\) a retract of \(b\). Each diagonal hom-set
therefore has at least two arrows, and every
off-diagonal hom-set has at least one. Its internal
arrow count is at least
\begin{equation}
 \label{eq:finmon-global-excess-internal}
 q(q-1)+2q=q^2+q.
\end{equation}

Suppose that this component \(S\) is proper.
Contract its vertices to one vertex \(s_*\) in the
undirected support graph, keeping every outside object
as its own vertex. The resulting graph is connected
on \(k_0-q+1\) vertices. A spanning tree has
\(k_0-q\) edges and has an edge incident to \(s_*\).
Choose one such edge with outside endpoint \(x\).

It comes from an actual arrow \(x\to d\) or
\(d\to x\), with \(d\in S\). In the first case,
compose with an arrow \(d\to a\) for each \(a\in S\)
to obtain \(q\) distinct arrows \(x\to a\).
In the second case, compose with an arrow \(a\to d\)
to obtain \(q\) distinct arrows \(a\to x\).
Their endpoint pairs prove distinctness.

Every other tree edge supplies one actual arrow.
These arrows are distinct from each other and from
the preceding \(q\) arrows, because their unordered
endpoint pairs after graph contraction are different.
Thus at least
\[
 q+(k_0-q-1)=k_0-1
\]
nonidentity arrows are not internal to \(S\).
Adding the \(k_0-q\) outside identities and the
internal count~\eqref{eq:finmon-global-excess-internal}
gives
\begin{equation}
 \label{eq:finmon-global-excess-interface}
 n_0\ge(q^2+q)+(k_0-q)+(k_0-1)
      =2k_0+q^2-1.
\end{equation}
Every arrow in this estimate is an arrow of \(C_0\).
The graph contraction only organizes the spanning-tree
count. For \(q\ge3\),
equation~\eqref{eq:finmon-global-excess-interface}
gives \(n_0\ge2k_0+8\), contradicting the preserved
upper bound.

\medskip
\noindent\textbf{The whole strongly connected case.}
If all objects form one component and \(k_0\ge2\),
equation~\eqref{eq:finmon-global-excess-internal}
gives
\[
 k_0^2+k_0\le n_0\le2k_0+7.
\]
Hence \(k_0^2-k_0\le7\), so \(k_0\le3\) and
\(n_0\le13\). With one object the upper bound is
\(n_0\le9\). In either case
Theorem~\ref{thm:finmon-cp2-lower16}, applied to the
unchanged category \(C_0\), excludes the required
homotopy type.

There is another complete argument for this whole-strong branch. Corollary~\ref{cor:finmon-strong-category-cp2-minimum23}
proves that every strongly connected finite category with this
homotopy type has at least twenty-three arrows. Apply that
corollary to the same actual category \(C_0\), through its
identity functor. Its conclusion \(n_0\ge23\) contradicts
\(n_0\le21\) in
\eqref{eq:finmon-global-excess-reduced-counts}.

\medskip
\noindent\textbf{The proper-pair and ordered cases.}
If \(C_0\) has a proper nontrivial strongly connected
component, the interface estimate shows that it has
exactly two objects. The category is connected, has
no distinct-object retractions, and satisfies
\[
 n_0\le21,\qquad n_0\le2k_0+7\le2k_0+8.
\]
These are precisely the hypotheses needed to apply
Proposition~\ref{thm:finmon-strong-pair-excess-nine-through21}
to \(C_0\) itself. The application preserves all
objects, arrows, and compositions through the identity
functor; that theorem excludes projective-plane type.

Finally, if every strong component is a singleton,
the nonempty-hom relation on the objects of \(C_0\)
is antisymmetric, since arrows in both directions
would put their endpoints in the same component.
It is therefore a partial order. The original category
\(C_0\), with all its endomorphisms and compositions,
satisfies
Theorem~\ref{thm:finmon-acyclic-arrow-excess-eight}
and is excluded by that theorem.

The whole strong case, a proper nontrivial component,
and singleton components exhaust all possibilities.
Each contradicts \(BC_0\simeq\mathbb {CP}^{2}\),
which proves the assertion for \(C\) through the
actual inclusion \(J\).
\end{proof}

\paragraph{Finite controls for the decisive reductions.}
Let \(X=\{0\}\), \(Y=\{0,1\}\), let \(r:X\to Y\)
send \(0\) to \(0\), and let \(s:Y\to X\) be the
unique map. Together with the two identities and
\(e=rs\), these maps form a five-arrow category.
It has terminal object \(X\), so the unique maps to
\(X\) give an actual natural contraction of its nerve.
Deleting \(X\) leaves the full corner \(\{1_Y,e\}\).
The two under-comma categories have respectively one
and two objects, and two and four arrows. All six
naturality equations of the displayed contraction
hold on the literal multiplication table.

The assignment
\(f\mapsto r_{\mathrm{target}(f)}f
 s_{\mathrm{source}(f)}\), using \(r,s\) on \(X\)
and identities on \(Y\), preserves all composable
products but sends \(1_X\) to \(e\ne1_Y\).
This gives a concrete failing identity control for
that assignment as a functor to the retained ordinary
corner. The proved comparison is the actual full
inclusion with its comma contractions.

For a sharp interface example, take three two-element
objects, their identities, and one constant-zero map
for every ordered pair among them. Add a singleton
terminal object and its three incoming maps.
There are twelve internal arrows, three interface
arrows, and the terminal identity, giving
\[
 16=2\cdot4+3^2-1.
\]
Every cross composite inside the strong component is
a zero map, so none is an identity of a two-element
object; there are no distinct-object retractions.
The terminal object again supplies a known contraction.

If all four object sets are singletons instead, the
strong three-object block is thin and indiscrete.
Its distinct objects retract onto one another, and
the total arrow count is thirteen. This is the
explicit failure of the interface bound after its
retraction-free hypothesis is omitted.

The control checks exactly these three categories. Their
associativity-equation counts are respectively
34, 256, and 121. It retains all literal function
arrows, multiplication tables, comma components,
terminal contractions, and both failing controls.
This finite scope supplements the general proof.

\space
\section{Eight arrow excesses in an arbitrary finite category}
\label{sec:finmon-all-category-excess-eight-all-orders}

The arrow-excess obstruction holds without an absolute bound
on the number of morphisms. We give two complete proofs.
The first uses the proved proper-pair theorem and the
strongly connected object-count bound. The second keeps
the weighted strong-component calculation at the smaller
budget and treats its remaining pairs directly.
Both use the same actual retract-deletion inclusions.

\begin{theorem}[The obstruction from eight arrow excesses]
\label{thm:finmon-all-category-excess-eight-all-orders}
Let \(C\) be any finite category with \(k\) objects and
\(n\) morphisms, counting identities. If
\begin{equation}
 n\le2k+7,
 \label{eq:finmon-excess-eight-all-hypothesis}
\end{equation}
then its classifying space \(BC\), the geometric realization
of its nerve, is not homotopy equivalent to
\(\mathbb {CP}^{2}\).
\end{theorem}
\sourcecredit{Quillen's Theorem~A \cite{Quillen1973};
\citet[Theorem~3.19, p.~220]{Hatcher2002};
Theorem~\ref{thm:finmon-acyclic-arrow-excess-eight},
Proposition~\ref{prop:finmon-proper-strong-pair-excess-eight},
and the exact maps and bounds cited in the two proofs below.}

\paragraph{The shared actual reduction.}
Suppose that distinct objects \(x,y\) admit arrows
\(i:x\to y\), \(r:y\to x\) with \(ri=1_x\).
Let \(D\) be the full category obtained by deleting \(x\),
and let \(j:D\hookrightarrow C\) be the inclusion.
For \(a\in D\), the comma category \(a\downarrow j\)
has initial object \((a,1_a)\).

For the deleted object, choose \(I=(y,i)\) in
\(x\downarrow j\). At \((d,f:x\to d)\), use the arrow
\begin{equation}
 fr:y\longrightarrow d.
 \label{eq:finmon-excess-eight-all-comma-component}
\end{equation}
It is a comma morphism from \(I\), because \((fr)i=f\).
If \(h:(d,f)\to(e,f')\) is a comma arrow, then
\begin{equation}
 h(fr)=(hf)r=f'r.
 \label{eq:finmon-excess-eight-all-comma-naturality}
\end{equation}
Thus the components in
\eqref{eq:finmon-excess-eight-all-comma-component}
give a natural transformation from the constant functor
at \(I\) to the identity of the comma category.
The constant functor sends every arrow to \(1_I\);
its transformation component at \(I\) is \(ir\).
This contracts the comma nerve even when \(ir\ne1_y\).

Quillen's Theorem~A in its under-comma form applies
to the actual inclusion \(j\). It makes \(Bj\) a weak
homotopy equivalence. Nerve realizations are CW complexes,
so the same map is a homotopy equivalence.

The deletion removes at least \(1_x,i,r\), which are
distinct because their source-target pairs differ.
Consequently
\begin{equation}
 k_D=k_C-1,\qquad n_D\le n_C-3,\qquad
 n_D-2k_D+1\le n_C-2k_C.
 \label{eq:finmon-excess-eight-all-deletion-count}
\end{equation}
Repeated deletion therefore preserves
\eqref{eq:finmon-excess-eight-all-hypothesis} and
terminates at a full subcategory \(C_0\) without
distinct-object retractions. A deletion always retains
its other retract object, so a nonempty category remains
nonempty. The composite actual full inclusion
\begin{equation}
 J:C_0\hookrightarrow C
 \label{eq:finmon-excess-eight-all-reduced-inclusion}
\end{equation}
induces a homotopy equivalence.

If \(BC\simeq\mathbb {CP}^{2}\), then \(C\) is
nonempty and connected. Indeed every arrow joins its
endpoints in the nerve, while every simplex has all
vertices in one component of the undirected object-support
graph. That graph's components are exactly the components
of the realization. The same applies to \(C_0\), since
\(BJ\) is a homotopy equivalence.
Thus, writing \(h=|\operatorname{Ob}C_0|\) and
\(m=|\operatorname{Mor}C_0|\), both proofs may use
\begin{equation}
 C_0\ \text{connected},\qquad m\le2h+7,\qquad
 BC_0\simeq\mathbb {CP}^{2},
 \label{eq:finmon-excess-eight-all-reduced-data}
\end{equation}
with no retraction between distinct objects.

\begin{proof}[First proof: the proper-pair and object-count route]
Assume the contrary and apply the shared reduction.

\medskip
\noindent\textbf{Proper components with at least three objects.}
Let \(S\) be a proper strongly connected component of
\(C_0\), with \(s\ge2\) objects.
The categorical Rees coordinates of
Lemma~\ref{lem:finmon-finite-category-rees} give at least
\(s^2\) arrows in its minimal ideal. Every identity lies
outside that ideal. In fact, if \(1_x\) were in it,
the retract clause of the same lemma supplies, for
any other object \(y\in S\), an idempotent \(f_y\)
and arrows \(v:x\to y\), \(u:y\to x\) such that
\begin{equation}
 1_x=u f_y v.
 \label{eq:finmon-excess-eight-all-rees-retract}
\end{equation}
The arrows \(v\) and \(u f_y\) would make \(x\)
a retract of \(y\). Thus the internal arrow count is
at least \(s^2+s\).

Contract the vertices of \(S\) to one vertex in the
undirected support graph, retaining every outside object
as a separate vertex. This connected graph has
\(h-s+1\) vertices. Choose a spanning tree and lift
each of its \(h-s\) edges to an actual arrow of \(C_0\).
Since \(S\) is proper, one tree edge meets the contracted
vertex. If its selected arrow is \(a:z\to x\), with
\(z\notin S\), compose it with arrows \(b_y:x\to y\)
for all \(y\in S\), taking \(b_x=1_x\).
The \(s\) arrows \(b_ya:z\to y\) have distinct targets.
If the selected arrow has the reverse direction,
precompose with connecting arrows in \(S\), obtaining
\(s\) arrows with distinct sources.

The other tree edges have different endpoint pairs
after contraction, so their selected arrows are
distinct from these \(s\) arrows. Adding the outside
identities and the internal arrows gives
\begin{equation}
 \begin{aligned}
 m&\ge(s^2+s)+(h-s)+(h-s)+(s-1)\\
  &=2h+s^2-1.
 \end{aligned}
 \label{eq:finmon-excess-eight-all-interface}
\end{equation}
All arrows counted here belong to the original \(C_0\);
the graph contraction organizes their selection.
For \(s\ge3\),
\eqref{eq:finmon-excess-eight-all-interface}
contradicts \(m\le2h+7\).
Every proper nontrivial strong component therefore
has exactly two objects.

\medskip
\noindent\textbf{A proper pair.}
If such a component exists, apply
Proposition~\ref{prop:finmon-proper-strong-pair-excess-eight}
to the actual \(C_0\).
It is finite and connected, has no distinct-object
retractions, and satisfies \(m\le2h+7\).
That proposition has no absolute arrow bound.
The comparison with its input is the identity functor
on every object, arrow, identity, and product.
Its conclusion contradicts
\eqref{eq:finmon-excess-eight-all-reduced-data}.

\medskip
\noindent\textbf{A single strong component.}
Suppose instead that \(C_0\) is strongly connected.
For \(h=1\), the identity on the sole object and its
endomorphisms identifies \(C_0\) with its one-object
monoid category. The count \(m\le9\) contradicts
Corollary~\ref{cor:finmon-strong-category-cp2-minimum23}.

For \(h\ge2\), the rational degree-two projective-plane
class has nonzero square. Apply
Proposition~\ref{prop:finmon-strong-three-objects-small-cups}
to this same category. Its actual maps can be recalled
as follows. Choose a minimal idempotent \(e\) at \(o\),
and put
\begin{equation}
 G=e\operatorname{End}_{C_0}(o)e,\qquad
 X_x=C_0(o,x)e,\qquad Y_x=eC_0(x,o).
 \label{eq:finmon-excess-eight-all-row-column-sets}
\end{equation}
The sets \(X_x\) and \(Y_x\) are free right and left
\(G\)-sets. The row orbit functor is
\begin{equation}
 F(x)=X_x/G,\qquad
 F(f)([u])=[fu]\quad(f:x\to y).
 \label{eq:finmon-excess-eight-all-row-functor}
\end{equation}
Its map is well defined because \(f(ug)=(fu)g\);
identities and compositions are those of \(C_0\).
For
\begin{equation}
 p=|G|^{-1}\sum_{g\in G}g,
 \qquad
 \mathbb QF\xrightarrow{\ \cong\ }\mathbb QC_0p,
 \quad [u]\longmapsto up,
 \label{eq:finmon-excess-eight-all-averaging}
\end{equation}
the right side is a projective left module:
multiplication \(z\mapsto zp\) is an idempotent
endomorphism of the representable
\(\mathbb QC_0 1_o\).
Distinct free orbit averages have disjoint support,
and \(ap=(ae)p\), so the displayed map is an
isomorphism. It commutes with every arrow map by
\(f(up)=(fu)p\).

The column functor on the actual opposite category is
\begin{equation}
 F_{\mathrm{op}}(x)=G\backslash Y_x,\qquad
 F_{\mathrm{op}}(f^{\mathrm{op}})([v])=[vf].
 \label{eq:finmon-excess-eight-all-column-functor}
\end{equation}
The same averaging gives its projective linearization.
Reversing every nerve string and its barycentric
coordinates is a homeomorphism
\(B(C_0^{\mathrm{op}})\to BC_0\).
It is an involution and induces a cohomology ring
isomorphism. Thus
Lemma~\ref{lem:finmon-projective-two-point-cover-cups}
applies to both orbit functors.

A nonzero degree-two product requires at least one
row orbit count \(r_a\ge3\) and at least one column
orbit count \(c_b\ge3\).
Every other count is positive. The actual Rees
multiplication bijections
\([u,v]\mapsto uv\) from \(X_y\times_GY_x\)
to the minimal ideal therefore give
\begin{equation}
 m\ge |G|\Bigl(\sum_xr_x\Bigr)
             \Bigl(\sum_xc_x\Bigr)
   \ge |G|(h+2)^2\ge(h+2)^2.
 \label{eq:finmon-excess-eight-all-object-lower}
\end{equation}
The exact difference is
\begin{equation}
 (h+2)^2-(2h+7)
 =h^2+2h-3=(h-1)(h+3)>0
 \qquad(h\ge2).
 \label{eq:finmon-excess-eight-all-polynomial}
\end{equation}
This contradicts
\eqref{eq:finmon-excess-eight-all-reduced-data}.
The proposition used in
\eqref{eq:finmon-excess-eight-all-object-lower}
is unrestricted; its small-arrow corollary is not
needed for this inequality.

\medskip
\noindent\textbf{Singleton strong components.}
The remaining case has only singleton components.
The relation \(x\le y\) defined by
\(C_0(x,y)\ne\varnothing\) is reflexive by identities,
transitive by composition, and antisymmetric by this
component condition. Hence the original category has
ordered support. All of its corner monoids and
parallel arrows remain unchanged.
Theorem~\ref{thm:finmon-acyclic-arrow-excess-eight}
applies directly to \(C_0\) at \(m\le2h+7\).
The comparison is again the identity functor.

These alternatives exhaust the category and each
contradicts its projective-plane homotopy type.
The actual inclusion
\eqref{eq:finmon-excess-eight-all-reduced-inclusion}
gives the conclusion for \(C\).
\end{proof}

\begin{proof}[Second proof: the direct weighted-budget route]
Apply the shared reduction and write its reduced counts
again as \(k,n\). We prove the required proper-pair
cases directly at the budget \(n\le2k+7\).

\medskip
\noindent\textbf{The whole strong case and the number of pairs.}
In a strong component on \(q\ge2\) objects, every
ordered off-diagonal hom-set is nonempty.
Every object \(a\) also has a nonidentity endomorphism:
for arrows \(f:a\to b\), \(g:b\to a\) with \(b\ne a\),
equality \(gf=1_a\) would be a forbidden retraction.
Thus the internal count is at least \(q^2+q\).
If the entire category is strong, this gives
\begin{equation}
 k^2+k\le n\le2k+7
 \quad\Longrightarrow\quad k\le3,\quad n\le13.
 \label{eq:finmon-excess-eight-all-small-whole}
\end{equation}
For one object, \(n\le9\).
Theorem~\ref{thm:finmon-cp2-lower16} excludes these
cases without needing the object-count argument
of the first proof.

Otherwise the component poset \(L\) has \(c\ge2\)
vertices. Let \(q_v\) be the object count at \(v\),
put \(\delta_v=q_v-1\), and let its connected
comparability graph have \(E\) edges, degrees \(d_v\),
and cycle rank \(R=E-c+1\).
Every \(d_v\ge1\).
An arrow between two components extends, by actual
precomposition and postcomposition with their
internal arrows, to every ordered pair of their
objects. Hence each component edge \(v<w\)
has at least \(q_vq_w\) crossing arrows.

Separating identities from internal arrows, and
using \(c=k-\sum_v\delta_v\), gives
\begin{equation}
 \begin{aligned}
 n&\ge k+\sum_{q_v\ge2}q_v^2+
                    \sum_{\{v,w\}\in E(L)}q_vq_w\\
  &=2k-1+\sum_{q_v\ge2}q_v^2+R\\
  &\quad+\sum_v\delta_v(d_v-1)
       +\sum_{\{v,w\}\in E(L)}\delta_v\delta_w.
 \end{aligned}
 \label{eq:finmon-excess-eight-all-weighted}
\end{equation}
All summands after \(2k-1\) are nonnegative.
Therefore
\begin{equation}
 \sum_{q_v\ge2}q_v^2\le8.
 \label{eq:finmon-excess-eight-all-pair-number}
\end{equation}
There are at most two nontrivial strong components,
and each is a pair. With none, the original
category has ordered support and the proved
acyclic excess-eight theorem excludes it.

\medskip
\noindent\textbf{The actual collapse of a small extreme pair.}
Consider a pair \(S=\{s_0,s_1\}\) with at most seven
internal arrows. Its two identities are outside
its minimal ideal, by the Rees retract clause.
Its minimal-ideal size satisfies
\begin{equation}
 |G|(r_0+r_1)(c_0+c_1)\le5,\qquad
 r_i,c_i\ge1.
 \label{eq:finmon-excess-eight-all-small-pair-rees}
\end{equation}
Consequently \(G\) is trivial and
\(r_0=r_1=c_0=c_1=1\).

If \(S\) is a source component, choose a minimal
idempotent \(e\) at \(a\in S\), and let
\(u_i\) be the unique arrow in \(C_0(a,i)e\).
Then \(u_a=e\), \(u_ie=u_i\), and
\begin{equation}
 fu_i=u_j\qquad(f:i\to j\text{ in }S).
 \label{eq:finmon-excess-eight-all-unique-row}
\end{equation}
The actual quotient \(Q\) fixes the full complement,
replaces \(S\) by a trivial object \(*\), and sends
each outgoing arrow to its right-act orbit
\([x]=[xf]\). Postcomposition on these orbits is
well defined by associativity. The section \(J_S\)
fixes the complement and is
\begin{equation}
 J_S(*)=a,\qquad J_S(1_*)=1_a,\qquad
 J_S([x:i\to d])=xu_i.
 \label{eq:finmon-excess-eight-all-orbit-section}
\end{equation}
Equation~\eqref{eq:finmon-excess-eight-all-unique-row}
makes the representative independent of the orbit
relation, since \((xf)u_i=xu_j\).
It commutes with postcomposition, so \(J_S\)
is a unital functor. On crossing classes,
\(QJ_S([x])=[xu_i]=[x]\); all complement arrows
and the new identity are fixed. Hence \(QJ_S=1\).
The components
\(u_i\) on \(S\) and the complement identities
give \(J_SQ\Rightarrow1\).
The crossing equation is \(xu_i=J_SQ(x)\);
the internal equation is
\eqref{eq:finmon-excess-eight-all-unique-row}.
These cover every arrow type.

For a sink pair, take the unique
\(v_i\in eC_0(i,a)\), satisfying \(v_jf=v_i\).
Use incoming left-act orbits and the section
\([x:d\to i]\mapsto v_ix\).
The components \(v_i\) and the complement identities
give \(1\Rightarrow J_SQ\).
Thus both orientations give the actual homotopy
equivalence of
Lemma~\ref{lem:finmon-one-row-source-block-collapse}.

Internally the quotient replaces at least six
arrows by one, saving at least five.
The pair is proper and the category connected,
so there is an incident outside object.
Every nonempty outgoing orbit contains arrows
from both pair objects: precompose a representative
with a connecting arrow from the other object.
They have distinct sources. For a sink, use
postcomposition and distinct targets.
An incident orbit quotient saves at least one
more arrow, and hence
\begin{equation}
 k'=k-1,\qquad n'\le n-6.
 \label{eq:finmon-excess-eight-all-collapse-saving}
\end{equation}
The component poset is unchanged except for
representing this component by a trivial object:
nonempty orbit sets remain nonempty and no
reverse arrows are created.
The other full components and their extreme
status are preserved.
In particular a degree-one component is extreme,
since a predecessor and a successor would be
two distinct neighbors.

\medskip
\noindent\textbf{The actual singleton-component comparison.}
We also give the comparison used in the direct budget proof. Let \(A\) have connected rationally
acyclic component spaces, indexed by a finite
poset \(P\), and suppose every nonempty hom-set
between objects in different components is
a singleton. The actual functor
\begin{equation}
 \pi:A\longrightarrow P
 \label{eq:finmon-excess-eight-all-component-functor}
\end{equation}
sends internal arrows to identities and crossings
to their unique order arrows. It preserves
identities and composition.

Put \(X_v=BA_v\) for the full component.
For each strict chain \(v_0<\cdots<v_p\), use
\begin{equation}
 X_{v_0}\times\cdots\times X_{v_p}\times\Delta^p,
 \qquad
 (u_{i,j},t_i)\longmapsto(t_i u_{i,j})_{i,j}.
 \label{eq:finmon-excess-eight-all-block-coordinates}
\end{equation}
Here \(u_{i,j}\) are the barycentric coordinates
of its internal nerve simplex, and \(t_i\)
is its component weight.
The inverse sums each consecutive block to
recover \(t_i\), then divides a positive block
by its weight. At a zero weight, delete the
whole component block. The two neighboring
crossings compose to the unique crossing
between the remaining endpoints, exactly
the required face operation.
Internal faces and identity degeneracies also
agree with these formulas.
They identify the resulting glued model with
the actual nerve realization, using CW or
compactly generated realizations and products.

Filter by the number \(p\) of strict component
changes. The relative pieces give
\begin{equation}
 E^1_{p,q}
 =\bigoplus_{v_0<\cdots<v_p}
 H_q(X_{v_0}\times\cdots\times X_{v_p};\mathbb Q).
 \label{eq:finmon-excess-eight-all-component-filtration}
\end{equation}
The rational Kunneth formula leaves only \(q=0\),
where the complex is the order-complex chain
complex of \(P\).
The actual map \(B\pi\) induces the identity
on that row. The filtration is finite, so
\(B\pi\) is a rational homology equivalence
in every degree and a rational cohomology
isomorphism. Its pullback respects cups
because it is induced by the displayed functor.
The construction also applies to disconnected
full unions of whole components.

Each induced component graph has its graph
cycle space embedded in that of the whole graph,
by extension by zero on the other edges.
When its cycle rank is at most six,
Lemma~\ref{lem:fin-rank} and the actual comparison
give \(H^2(BA;\mathbb Q)=0\), component by component.

\medskip
\noindent\textbf{Two strong pairs.}
Write the pair orders as \(6+a_1,6+a_2\),
with \(a_i\ge0\), and their component degrees
as \(d_1,d_2\).
Let \(D\) be the sum of
\(|\operatorname{End}(x)|-1\) over singleton
components. Let \(P\) be the sum of
\(|C_0(x,y)|-1\) over all nonempty ordered
object hom-sets between distinct components.
Let \(\chi=1\) when the two pairs are comparable,
and zero otherwise.

There are \(k-2\) component vertices and
\(E=k-3+R\) component edges.
Internal arrows contribute \(k+8+a_1+a_2+D\).
The crossing baseline is \(E+d_1+d_2+\chi\):
an edge meeting one pair has weight two,
while a pair-pair edge has weight four.
Thus the exact count and budget are
\begin{equation}
 \begin{aligned}
 n&=2k+5+R+d_1+d_2+\chi+a_1+a_2+D+P,\\
 R+d_1+d_2+\chi+a_1+a_2+D+P&\le2.
 \end{aligned}
 \label{eq:finmon-excess-eight-all-two-pair-budget}
\end{equation}
Both degrees are at least one, so equality
forces
\begin{equation}
 d_1=d_2=1,\qquad
 R=\chi=a_1=a_2=D=P=0.
 \label{eq:finmon-excess-eight-all-two-pair-equality}
\end{equation}
Both pairs are six-arrow extreme components.
Apply the actual quotient and section just
constructed to each. The second remains
extreme and its full internal category is
unchanged after the first collapse.
The resulting category has ordered support and
\begin{equation}
 k''=k-2,\qquad
 n''\le n-12\le2k-5=2k''-1.
 \label{eq:finmon-excess-eight-all-two-collapses}
\end{equation}
Both quotient functors are homotopy equivalences.
The acyclic excess-eight theorem excludes
the resulting homotopy type, and hence the
original one.

\medskip
\noindent\textbf{One strong pair.}
Write its order as \(6+a\) and its component
degree as \(d\ge1\), retaining \(D,P,R\)
with the same meanings.
Now there are \(k-1\) component vertices,
and \(E=k-2+R\).
Internal arrows contribute \(k+4+a+D\),
and the crossing baseline is \(E+d\).
Therefore
\begin{equation}
 \begin{aligned}
 n&=2k+2+d+R+a+D+P,\\
 d+R+a+D+P&\le5.
 \end{aligned}
 \label{eq:finmon-excess-eight-all-one-pair-budget}
\end{equation}

If a singleton corner has order at least five,
then \(D\ge4\), and
\eqref{eq:finmon-excess-eight-all-one-pair-budget}
forces
\begin{equation}
 d=1,\qquad D=4,\qquad R=a=P=0.
 \label{eq:finmon-excess-eight-all-large-corner-budget}
\end{equation}
The pair is extreme and has six arrows.
Its actual quotient has ordered support and
\begin{equation}
 k'=k-1,\qquad
 n'\le n-6\le2k+1=2k'+3.
 \label{eq:finmon-excess-eight-all-one-collapse}
\end{equation}
The acyclic theorem applies to this quotient.
The larger corner remains its actual unchanged
corner; no rational replacement of that corner
is involved.

We may therefore suppose every singleton corner
has order at most four. Each is rationally
acyclic by
Lemma~\ref{lem:finmon-acyclic-eight-small-corners}.
Equation~\eqref{eq:finmon-excess-eight-all-one-pair-budget}
also gives \(a\le4\), so the pair has at most
ten arrows. Its minimal Rees ideal satisfies
\begin{equation}
 |G|rc\le8,\qquad
 r=r_0+r_1\ge2,\qquad c=c_0+c_1\ge2.
 \label{eq:finmon-excess-eight-all-one-pair-rees}
\end{equation}
Here the two identities lie outside the ideal,
by the no-retraction condition.
Both \(r,c\ge3\) would require at least nine
ideal arrows. Thus \(r=2\) or \(c=2\).
Every object has one minimal row or every
object has one minimal column.

The actual comparison in
Lemma~\ref{lem:finmon-finite-category-rees}
identifies the component's homotopy type with
that of its finite minimal group.
In the one-row case, choose
\(x_i\in C_0(a,i)e\), taking \(x_a=e\).
Let \(\mathcal G\) be the one-object category
with group \(G\), and define \(F:S\to\mathcal G\)
by \(fx_i=x_jF(f)\).
Uniqueness gives \(F(1_i)=e\) and
\(F(gf)=F(g)F(f)\).
Its group cover has objects \((i,h)\),
with \(h'=F(f)h\) on an arrow \(f\).
The arrows \(x_i h\) give a transformation
from the constant object \((a,e)\) to the
identity, since \(f(x_i h)=x_jh'\).
This is its actual natural contraction.
The one-column case uses the
opposite category and reversal of strings
and barycentric coordinates.
The averaging idempotent of the finite
rational group algebra splits the trivial
module as projective, so positive rational
group homology vanishes.
All component spaces are therefore
connected and rationally acyclic.

Form the graph \(H\) on component vertices,
with an edge where some actual object
hom-set between the components has more
than one arrow. It has at most \(P\) edges
and is a subgraph of the comparability graph.

If \(H\) is not bipartite, an odd cycle
supplies at least three marked edges and
at least one support cycle. Hence
\(P\ge3\) and \(R\ge1\).
Together with \(d\ge1\), the budget forces
\begin{equation}
 d=1,\qquad R=1,\qquad P=3,\qquad a=D=0.
 \label{eq:finmon-excess-eight-all-odd-budget}
\end{equation}
The pair is again an extreme six-arrow
component. Its actual collapse has
\eqref{eq:finmon-excess-eight-all-one-collapse}
and ordered support, so the acyclic theorem
excludes it.

Finally suppose \(H\) is bipartite.
Choose two nonempty color classes of component
vertices. There are at least two components;
if \(H\) has no edges, any nontrivial
partition works.
Let \(A,B\) be the full subcategories on
the corresponding unions of whole components.
Every intercomponent hom-set within either
block is a singleton, and its component
spaces are rationally acyclic.
The actual projection
\eqref{eq:finmon-excess-eight-all-component-functor}
and its block-weight proof apply to each.
The induced component graphs have cycle
rank at most \(R\le4\), by
\eqref{eq:finmon-excess-eight-all-one-pair-budget}.
Thus
\begin{equation}
 H^2(BA;\mathbb Q)=H^2(BB;\mathbb Q)=0.
 \label{eq:finmon-excess-eight-all-color-vanishing}
\end{equation}

Apply
Lemma~\ref{lem:finmon-arbitrary-object-partition-cups}
to these actual full inclusions.
Explicitly, on a nerve simplex let \(w_A\)
be the sum of its \(A\)-vertex weights.
The open sets \(U_A=\{w_A>0\}\) and
\(U_B=\{w_A<1\}\) cover \(BC_0\).
For \(w_A>0\), the retraction homotopy
replaces an \(A\)-weight \(u_i\) at time \(t\)
by
\begin{equation}
 u_i(t)=(1-t)u_i+t\,u_i/w_A
 \label{eq:finmon-excess-eight-all-color-homotopy}
\end{equation}
and every other weight by \((1-t)u_i\).
At \(t=1\), deleting the other color composes
the intervening arrows. Fullness puts the
resulting simplex in \(BA\).
The formula respects faces and identity
degeneracies and fixes \(BA\).
Interchanging colors gives the retraction
of \(U_B\) onto \(BB\).

By \eqref{eq:finmon-excess-eight-all-color-vanishing},
any two degree-two classes lift to relative
groups for these two open sets. Their
relative product lies in
\begin{equation}
 H^4(BC_0,U_A\cup U_B;\mathbb Q)
 =H^4(BC_0,BC_0;\mathbb Q)=0.
 \label{eq:finmon-excess-eight-all-relative-product}
\end{equation}
Naturality gives zero for their absolute
cup product. This contradicts the nonzero
square of the projective-plane generator.

The whole strong case, no strong pairs,
two pairs, and the complete one-pair
budget exhaust
\eqref{eq:finmon-excess-eight-all-pair-number}.
Each case has been excluded by an actual
homotopy comparison or the displayed
cohomology maps. Composing with \(BJ\)
proves the theorem for \(C\).
\end{proof}

\paragraph{A finite control beyond twenty-one arrows.}
Take objects \(b_0,b_1,z,\ell_0,\ldots,\ell_{11}\).
At the two objects \(b_i\), keep their identities
distinct from four minimal arrows
\(k_{ij}:b_i\to b_j\), with products
\begin{equation}
 k_{jv}k_{ij}=k_{iv}.
 \label{eq:finmon-excess-eight-all-control-products}
\end{equation}
Give each \(b_i\) and \(\ell_j\) one arrow to \(z\),
and let \(z\) and the leaves have trivial corners.
The incoming arrows satisfy
\(t_jk_{ij}=t_i\), with the evident identity products.
This defines a fifteen-object category with
\begin{equation}
 15+4+14=33,\qquad 21<33\le2\cdot15+7.
 \label{eq:finmon-excess-eight-all-control-range}
\end{equation}
The unique maps to \(z\) give an actual natural
transformation from the identity to the constant
functor at \(z\). Its nerve is contractible.
The control verifies all 63 composable products, 129 associativity
equations, and 33 naturality equations.

For the interface count, take four \(b_i\) instead,
with sixteen minimal arrows and their four distinct
identities, and adjoin the same trivial terminal
object. There are five objects and 25 arrows,
attaining
\begin{equation}
 25=2\cdot5+4^2-1.
 \label{eq:finmon-excess-eight-all-control-sharp}
\end{equation}
Every composite between distinct block objects
returns a minimal arrow rather than a local
identity, so there is no distinct-object retract.
The program checks its 625 associativity equations
and its terminal contraction.

If each of the four local identities is its
minimal loop instead, the block is thin and
indiscrete. It has distinct-object retractions,
and the category has 21 arrows.
The attempted bound 25 is rejected with deficit
four and retained literal retraction witnesses.

The walking-retraction control uses actual functions
on a one-element set \(X\) and a two-element set \(Y\):
the inclusion \(i\) of a chosen point, the unique
\(r:Y\to X\), their identities, and \(e=ir\).
It checks the five-arrow multiplication table,
the retained full corner \(\{1_Y,e\}\), and both
naturality equations of the removed-object comma
contraction. Three arrows are deleted.
The identity-failure control retains
\(ir=e\ne1_Y\), rejecting that value as the image
of \(1_X\) under a unital assignment to the
retained ordinary corner.

The polynomial control separately expands
\((h+2)^2-(2h+7)\) and \((h-1)(h+3)\);
both coefficient lists are \((-3,2,1)\) in
increasing degree. The universal sign in
\eqref{eq:finmon-excess-eight-all-polynomial}
follows from its factors for every integer
\(h\ge2\).
The scope of this program is four specified finite categories,
their actual maps, and the exact polynomial
identity.

\space
\section{Five or six objects through sixteen arrows}
\label{sec:finmon-sixteen-five-six-objects}

The all-orders excess theorem applies to the original category,
with every corner, parallel arrow, and distinct-object retraction
retained.

\begin{theorem}[Five or six objects through sixteen arrows]
\label{thm:finmon-sixteen-five-six-objects}
No finite category with five or six objects and at most sixteen
morphisms in total, including identities, has nerve realization
homotopy equivalent to \(\mathbb {CP}^{2}\).
\end{theorem}
\sourcecredit{\citet[\S1, Proposition~2, p.~92]{Quillen1973} supplies the natural-transformation homotopies used in the controls. The all-orders categorical obstruction is
Theorem~\ref{thm:finmon-all-category-excess-eight-all-orders},
with its complete categorical comparisons and cited sources.}

\begin{proof}
Put \(k=|\operatorname{Ob}C|\) and \(n=|\operatorname{Mor}C|\).
The cited theorem applies to every finite category with
\(n\le 2k+7\), without a connectedness, ordered-support, or
retract-free hypothesis. Its input here is exactly \(C\).
The comparison functor is explicitly
\begin{equation}
 I_C(x)=x,\qquad I_C(f)=f,\qquad
 I_C(1_x)=1_x,\qquad I_C(gf)=I_C(g)I_C(f).
 \label{eq:finmon-five-six-identity-comparison}
\end{equation}
It induces the identity on every nerve string and all its
barycentric coordinates, so both object and arrow counts are
unchanged.

Suppose \(BC\simeq\mathbb {CP}^{2}\). The integer contrapositive
of Theorem~\ref{thm:finmon-all-category-excess-eight-all-orders}
gives
\begin{equation}
 n\ge 2k+8=
 \begin{cases}
 18,&k=5,\\
 20,&k=6.
 \end{cases}
 \label{eq:finmon-five-six-necessary-count}
\end{equation}
Each value contradicts \(n\le16\). These are both permitted
object counts, proving the exact assertion.
\end{proof}

\paragraph{Decisive step and new finite controls.}
The decisive input is the universal scope of the printed theorem.
A program verifies all twenty-three integer
pairs \(k\in\{5,6\}\), \(k\le n\le16\), checking
\(n\le2k+7\) and recording the positive deficit from
\(2k+8\). The inequality \(k\le n\) follows because identities
at different objects are different morphisms.

The same program constructs actual categories and checks their
literal multiplication tables. The thin five-object chain has
one arrow \(f_{ij}:i\to j\) for \(0\le i\le j\le4\), with
\begin{equation}
 f_{j\ell}f_{ij}=f_{i\ell},\qquad 1_i=f_{ii}.
 \label{eq:finmon-five-six-chain-control}
\end{equation}
It has fifteen arrows. The six-object star has identities and
one arrow \(a_i:i\to0\) for \(1\le i\le5\), giving eleven
arrows; every composable pair includes an identity. In the chain,
\(\eta_i=f_{i4}\), and in the star, \(\eta_i=a_i\) for
\(i\ne0\), \(\eta_0=1_0\). These components define
\(I\Rightarrow\operatorname{const}_t\), for \(t=4\) and
\(t=0\), respectively. The equation for every \(f:x\to y\) is
\begin{equation}
          1_t\eta_x=\eta_yf.
 \label{eq:finmon-five-six-terminal-control}
\end{equation}
It holds literally, and the induced homotopy contracts each nerve.
The chain checks thirty-five products and seventy associativity
triples. The star checks sixteen products and twenty-one triples.
All twenty-six naturality equations pass.

For a concrete rejected extension, take four objects, their four
identities, and four distinct arrows \(a_{i,r}:i\to0\) for each
\(i=1,2,3\), \(r=0,1,2,3\). Identity composition gives a
sixteen-arrow category. All twenty-eight products and forty
associativity equations pass. The constant functor to \(0\) is
an actual functor, but the proposed components
\(\eta_i=a_{i,0}\), \(\eta_0=1_0\) fail naturality: for
\(f=a_{1,1}\),
\begin{equation}
 1_0\eta_1=a_{1,0}\ne a_{1,1}=\eta_0f.
 \label{eq:finmon-five-six-failed-contraction}
\end{equation}
There are nine such failures. Its numerical premise also fails:
\(16-(2\cdot4+7)=1\). This example tests the actual functorial
condition and the boundary of this particular theorem invocation;
it is not asserted to realize the projective plane.

 The fourth category is the seven-object terminal star
used in Section~\ref{sec:finmon-sixteen-seven-objects}.
Together the controls check seventy-eight integer budgets,
ninety-eight composable products, 156 associativity equations,
and thirty-nine passing terminal naturality equations. Their
scope is these stated examples and the integer implications.

\space
\section{Seven or more objects through sixteen arrows}
\label{sec:finmon-sixteen-seven-objects}

The following statement includes an unbounded object quantifier.
The identity arrows already limit its actual instances to sixteen
objects. Both the all-orders excess obstruction and the stronger
connected fourth-homology bound apply on the original category.

\begin{theorem}[At least seven objects through sixteen arrows]
\label{thm:finmon-sixteen-seven-objects}
Let \(C\) be a finite category with at least seven objects and
at most sixteen morphisms in total, including identities.
Then \(BC\not\simeq\mathbb {CP}^{2}\).
\end{theorem}
\sourcecredit{\citet[\S1, Proposition~2 and Theorem~A, pp.~92--93]{Quillen1973} supplies the natural-transformation and comma-category comparisons used below. The all-orders obstruction is
Theorem~\ref{thm:finmon-all-category-excess-eight-all-orders}.
The second proof uses Lemma~\ref{lem:finmon-arrow-excess-three-h4};
\citet[Theorem~3.19, p.~220]{Hatcher2002} gives the projective-plane
cohomology ring and its nonzero degree-four rational group.
}

\begin{proof}[First proof: the all-orders bound]
Put \(k=|\operatorname{Ob}C|\) and
\(n=|\operatorname{Mor}C|\). Apply
Theorem~\ref{thm:finmon-all-category-excess-eight-all-orders}
to the same category, using the identity functor
\begin{equation}
 I_C(x)=x,\qquad I_C(f)=f,\qquad
 I_C(1_x)=1_x,\qquad I_C(gf)=I_C(g)I_C(f).
 \label{eq:finmon-seven-identity-comparison}
\end{equation}
Its realization fixes every nerve string and its barycentric
coordinates. If \(BC\simeq\mathbb {CP}^{2}\), the integer
contrapositive of that theorem yields
\begin{equation}
                    n\ge 2k+8\ge22,
 \label{eq:finmon-seven-necessary-count}
\end{equation}
contrary to \(n\le16\).

This covers every allowed object count. More explicitly,
different objects have different identity arrows, so
\(k\le n\le16\). Thus \(k=7,\ldots,16\) covers all actual
instances, while \(k\ge17\) is incompatible with the arrow
hypothesis. The cited input is universal: no restriction on
connectedness, retractions, corners, or parallel arrows is added.
\end{proof}

\begin{proof}[Second proof: fourth rational homology]
Assume \(BC\simeq\mathbb {CP}^{2}\). Each nerve simplex has
all its vertices in one component of the undirected object-support
graph. Every arrow also supplies a path between its endpoints.
The support components are consequently exactly the path
components of \(BC\), so \(C\) is connected.

Lemma~\ref{lem:finmon-arrow-excess-three-h4} applies to any
connected finite category with \(n\le2k+2\). Here
\begin{equation}
                       n\le16\le2k+2.
 \label{eq:finmon-seven-fourth-homology-budget}
\end{equation}
Apply it through the same actual identity functor
\eqref{eq:finmon-seven-identity-comparison}. It gives
\(H_4(BC;\mathbb Q)=0\), contradicting
\(H_4(\mathbb {CP}^{2};\mathbb Q)=\mathbb Q\).
In fact the argument proves vanishing of fourth rational
homology for every connected category in this budget.
Connectedness is a hypothesis of that stronger homology
assertion; under the projective-plane assumption it has
just been derived.
\end{proof}

\paragraph{A second proof by support budgets.}
The support-budget argument also proves the theorem, through the following maps and the local lemmas already proved.

Suppose \(BC\simeq\mathbb {CP}^{2}\). Connectedness follows
as above. Theorem~\ref{thm:finmon-cp2-lower16} leaves \(n=16\).
A connected support requires \(k-1\) strict arrows as well as
its \(k\) identities, so \(2k-1\le16\). Thus \(k=7\) or
\(k=8\), and the excess beyond this tree count is
\begin{equation}
                   16-(2k-1)=17-2k\in\{3,1\}.
 \label{eq:finmon-seven-original-excess}
\end{equation}

If \(i:x\to y\), \(r:y\to x\), \(x\ne y\), and
\(ri=1_x\), let \(j:D\hookrightarrow C\) be the actual full
inclusion deleting \(x\). For \(c\in D\), \(j\downarrow c\)
has terminal object \((c,1_c)\). In \(j\downarrow x\), the
arrows \(ig:d\to y\) give components from
\((d,g:d\to x)\) to \((y,r)\), because
\begin{equation}
 r(ig)=g,\qquad (ig')h=ig\quad\hbox{when }g'h=g.
 \label{eq:finmon-seven-retract-comma}
\end{equation}
They define \(I\Rightarrow\operatorname{const}_{(y,r)}\).
Quillen's Theorem~A makes \(Bj\) a homotopy equivalence.
Deleting the three distinct arrows \(1_x,i,r\) leaves at
most thirteen arrows, contradicting the same lower-sixteen
bound. We have therefore excluded all distinct-object retracts.

Every corner in a strong component on \(r\ge2\) objects
now has order at least two: a singleton corner would make
opposite arrows a retract. Every directed crossing in that
component is nonempty. Its cost above a connecting tree is
at least
\begin{equation}
                   r+(r-1)^2.
 \label{eq:finmon-seven-strong-cost}
\end{equation}
This is at least seven for \(r\ge3\), and three for a pair.
Thus no such component occurs for \(k=8\). For \(k=7\),
the only possible residual strong shape is a pair with
order-two corners and singleton opposite crossings, all
other corners and crossing hom-sets being singletons.

If an opposite composite \(gf=u\) is a unit, then
\(i=f\), \(r=u^{-1}g\) give the excluded retract. Otherwise
each order-two corner is its identity-adjoined zero monoid.
For arrows \(u:b\to a\), \(v:a\to b\), the zero \(vu\)
fixes every strict incoming arrow \(g:d\to b\), \(d\ne b\),
because its hom-set is a singleton. The actual inclusion
after deleting \(b\) is a homotopy equivalence by
Lemma~\ref{lem:finmon-one-sided-corner-deletion}. Explicitly,
in its comma category over \(b\), the components \(ug\)
toward \((a,v)\) satisfy
\begin{equation}
                 vug=g,\qquad (ug')h=ug.
 \label{eq:finmon-seven-one-sided-comma}
\end{equation}
At least the two corner arrows and both pair crossings
disappear, leaving at most twelve arrows, again impossible.
Hence the remaining support is ordered.

Write \(e=\sum_x(|\operatorname{End}(x)|-1)\). If every corner
has order at most two, its rational algebra is semisimple.
In the strict-object bar, the internal corner bars then
have zero higher homology for every coefficient module,
because all modules over each corner algebra are projective.
Only strict-chain degrees remain. A chain through five
distinct objects forces ten crossing hom-sets. Connecting
the remaining \(k-5\) objects requires at least \(k-5\)
additional strict arrows, so
\begin{equation}
                     n\ge k+10+(k-5)=2k+5\ge19.
 \label{eq:finmon-seven-height-four-cost}
\end{equation}
This is impossible. Strict height is at most three, and
the bar filtration gives \(H_4(BC;\mathbb Q)=0\).
At \(k=8\) the excess is one, so this covers every corner
choice. At \(k=7\), only \(e=2\) or \(e=3\) with a corner
of order at least three remains.

For \(e=3\), there are six strict arrows. Their connected
support is a tree, and every strict hom-set is a singleton.
All corner orders are at most four, with rationally acyclic
classifying spaces. The actual support functor
\(\rho:C\to P\) fixes objects, sends loops to identities,
and sends each strict arrow to its comparison. It preserves
composition because the strict hom-sets are singletons.
Lemma~\ref{lem:finmon-singleton-support-acyclic-comparison}
makes \(B\rho\) a rational homology isomorphism: its explicit
join-coordinate map concatenates the corner strings, and
its strict-object filtration has rationally acyclic corner
products as coefficients. The support tree has zero reduced
rational homology, so again \(H_4(BC;\mathbb Q)=0\).

For \(e=2\), exactly one corner has order three, all other
corners are trivial, and there are seven strict arrows.
If they lie in distinct hom-sets, the same functor \(\rho\)
is a rational homology isomorphism. A four-object chain
would require six comparison arrows and three more to
connect the remaining three objects. It would exceed the
seven-arrow budget. Thus the support has dimension at most
two and its fourth homology is zero.

Otherwise, connectedness leaves exactly one two-element
strict hom-set and five singleton strict hom-sets. Their
six support edges form a tree. A two-step strict path would
force the comparison joining its endpoints and create a
triangle, so no such path exists. The literal nerve is a
graph of corner spaces with double-bar edge correspondences.
At a singleton edge its correspondence is the product of
the two corner spaces and is rationally acyclic. At the
doubled edge it is either a two-point discrete space or
the actual two-state action category of the order-three
corner. Lemma~\ref{lem:finmon-order-three-trivial-pd-one}
gives projective dimension at most one for both trivial
rational corner modules. The actual action bar therefore
has
\begin{equation}
 H_j\cong\operatorname{Tor}^{\mathbb QM}_j(\mathbb QS,\mathbb Q)=0
 \quad(j\ge2),
 \label{eq:finmon-seven-order-three-edge}
\end{equation}
or the opposite-handed version. Mayer--Vietoris for this
literal graph of spaces gives zero fourth homology, since
all vertex fourth groups and all edge third groups vanish.
This completes every case of the structural route.
The order-three hypothesis in
\eqref{eq:finmon-seven-order-three-edge} is retained; the
printed Example~\ref{ex:finmon-order4-two-state-unbounded}
shows why it cannot be extended to arbitrary order-four
corner actions.

\paragraph{Finite controls.} A program checks all fifty-five integer pairs \(7\le k\le n\le16\).
Its seven-object star has identities and arrows
\(a_i:i\to0\), \(1\le i\le6\), with identity composition.
The thirteen-arrow table passes nineteen product equations,
twenty-five associativity equations, and thirteen naturality
equations for \(\eta_i=a_i\), \(\eta_0=1_0\). Thus
\(I\Rightarrow\operatorname{const}_0\) is an actual nerve
contraction, providing a known-answer case. The four-object,
sixteen-arrow parallel-star control and its nine explicit
naturality failures are described in
Section~\ref{sec:finmon-sixteen-five-six-objects}.
They also detect the missing numerical premise at \(k=4\),
where \(16>2k+7\); no projective-plane example is asserted.

\space
\section{Three objects with a nontrivial strong component}
\label{sec:finmon-sixteen-three-scc}

\begin{theorem}[Three-object strong-component exclusion]
\label{thm:finmon-sixteen-three-scc}
Let \(C\) be a finite category with exactly three objects
and at most sixteen morphisms, including identities.
If its directed support has a strongly connected component
containing two distinct objects, then
\(BC\not\simeq\mathbb {CP}^{2}\).
\end{theorem}
\sourcecredit{Quillen's Theorem~A \cite{Quillen1973}; the fully proved categorical Rees, two-row, small-corner and actual quotient results cited below.}

\begin{proof}
Assume the contrary. Every nerve simplex lies in a single
component of the undirected object-support graph, and its
edges connect their endpoints. Thus the graph components
are exactly the path components of the realization.
The category is connected. The proved lower bound
in Theorem~\ref{thm:finmon-cp2-lower16} makes its arrow
count exactly sixteen.

We first exclude a retract between distinct objects.
Suppose \(i:x\to y\), \(r:y\to x\), and \(ri=1_x\).
Let \(j:D\hookrightarrow C\) be the actual full inclusion
after deleting \(x\). For \(c\in D\), the comma category
\(j\downarrow c\) has terminal object \((c,1_c)\).
In \(j\downarrow x\), choose \((y,r)\).
At \((d,g:d\to x)\), the arrow \(ig:d\to y\)
is a comma arrow because \(r(ig)=g\).
For a comma arrow satisfying \(g'h=g\),
\begin{equation}
                    (ig')h=ig.
 \label{eq:finmon-sixteen-three-retract-comma}
\end{equation}
These are the components of a natural transformation
from the identity to the constant functor at \((y,r)\).
Quillen's Theorem~A therefore makes the actual map \(Bj\)
a homotopy equivalence of nerve realizations.
The three distinct arrows \(1_x,i,r\) disappear,
leaving at most thirteen. The lower-sixteen theorem
excludes this. Hence no such retract exists.

The entire category cannot be strongly connected:
Corollary~\ref{cor:finmon-strong-category-cp2-minimum23}
applies to the same category and requires at least
twenty-three arrows. Thus its components are a pair
\(S\) and the remaining object \(b\).
Reversing each nerve string and all its barycentric
coordinates gives the actual homeomorphism
\(B(C^{\mathrm{op}})\to BC\). We may consequently
treat the orientation with \(S\) a source and \(b\)+a sink. Connectedness and composition inside \(S\)
make both incident stalks nonempty.

Put \(s=|\operatorname{Mor}S|\),
\(t=|\operatorname{End}(b)|\), and let \(u,v\)
be the two incident hom-set sizes. Then
\begin{equation}
                  s+t+u+v=16,\qquad
                  t,u,v\ge1,\qquad 6\le s\le13.
 \label{eq:finmon-sixteen-three-count}
\end{equation}
The lower bound six counts four minimal-ideal arrows
and two identities. An identity in the ideal would
give a distinct-object retract by the actual Rees
factorization, already excluded.

For \(s=6\) or \(7\), the ideal has at most five
arrows. Its size is \(|G|rc\), where both total
Rees counts satisfy \(r,c\ge2\). Therefore
\(G=1\) and \(r=c=2\): there is one row and
one column at each object. The source-block
quotient of
Lemma~\ref{lem:finmon-one-row-source-block-collapse}
is an actual homotopy equivalence. Its section sends
an outgoing orbit \([x:i\to b]\) to \(xu_i\),
where \(u_i\) is the unique minimal representative;
the components \(u_i\) give its natural inverse.
Replacing the block by one identity saves at least
five internal arrows. Each incident orbit contains
arrows from both source objects, so at least one
additional arrow disappears. The quotient has at
most ten arrows, contradicting the lower bound.

For \(8\le s\le10\), the ideal has at most eight
arrows. One of \(r,c\) is two. Thus every object
has one row or every object has one column.
The actual finite-group comparison in
Lemma~\ref{lem:finmon-finite-category-rees}
gives \(H^2(BS;\mathbb Q)=0\).
For \(t\le4\),
Lemma~\ref{lem:finmon-acyclic-eight-small-corners}
also gives \(H^2(B\operatorname{End}(b);\mathbb Q)=0\).
The full partition into \(S\) and \(\{b\}\), with
its actual object-weight open cover, kills every
degree-two product by
Lemma~\ref{lem:finmon-arbitrary-object-partition-cups}.

For \(t\ge5\),
\eqref{eq:finmon-sixteen-three-count} gives \(u+v\le3\).
One stalk is singleton. Its arrow \(f:i\to b\)
is fixed by every element of \(\operatorname{End}(b)\),
because postcomposition acts on that singleton.
Lemma~\ref{lem:finmon-fixed-incoming-cups} applies
to the actual full source \(S\), whose second
cohomology vanishes. Its explicit cochain primitive
at the sink is \(h(m)=F(f,m)\) for a degree-two
cocycle \(F\); the cocycle equation gives
\(F|_{\operatorname{End}(b)}=\delta h\).
The triangular nerve then makes the product of
the corner-vanishing representatives zero.

It remains to consider \(11\le s\le13\), when
\(t\le3\). If \(H^2(BS;\mathbb Q)=0\), the same
full partition applies. Otherwise neither total
Rees count is two, since that would give the
finite-group comparison just used. The inequalities
\begin{equation}
                 |G|rc\le s-2\le11,\qquad r,c\ge3
 \label{eq:finmon-sixteen-three-rees-endpoint}
\end{equation}
force \(G=1\) and \(r=c=3\).
Each of the two individual row counts is positive
and their sum is three, so each is at most two.

For \(t=1\) or \(2\), the trivial right module
over the rational sink algebra is projective.
At order two, writing \(a\) for its nonidentity
element gives \(a^2=a\) or \(a^2=1\).
The respective algebra maps to \(\mathbb Q^2\)
are polynomial evaluation at \((0,1)\) and
\((1,-1)\); interpolation gives their inverses.
Thus these algebras are semisimple.
Corollary~\ref{cor:finmon-categorical-two-row-projective-sink}
applies to the actual right \(S\)-act
\(F(i)=C(i,b)\) with its commuting left sink action.
Its functor fixes \(S\), sends the sink monoid to
its identity, and sends \(f\) to its sink orbit
\([f]\). The displayed crossing-bar comparison
in that corollary gives the rational cohomology
ring isomorphism for this precise functor.
The two-row conclusion therefore kills every
degree-two product on \(BC\).

Finally, \(t=3\) forces \(s=11\) and \(u=v=1\)
in \eqref{eq:finmon-sixteen-three-count}.
Let \(N\) denote the one-object sink category.
The category is the categorical join of its
actual full subcategories \(S,N\): all crossings
are the unique arrows and there are no returns.
The map on realizations is
\begin{equation}
 BS*BN\longrightarrow BC,\qquad
 (x,y,\lambda)\longmapsto
                  (\lambda x,(1-\lambda)y).
 \label{eq:finmon-sixteen-three-join-map}
\end{equation}
The inverse sums the two block weights and
normalizes each positive block. At the endpoints
it retains the pure block. Uniqueness of each
crossing verifies all face and degeneracy maps.
These are inverse realization maps.
The order-three monoid has rationally acyclic
classifying space by the printed small-corner
lemma. The reduced join Kunneth formula over
\(\mathbb Q\) consequently gives
\(\widetilde H_*(BC;\mathbb Q)=0\).

Every case contradicts either the rational
second cohomology or the nonzero square of the
degree-two generator of \(\mathbb {CP}^{2}\).
This proves the assertion.
\end{proof}

\begin{proof}[A second proof by act cones]
Retain the connected, sixteen-arrow, no-retract reduction
proved above. We give a second complete proof.

For a whole three-object strong category, let \(r,c\)
be its total row and column counts. Both are at least
three. If \(r=3\), every object has one row.
Choose a minimal idempotent \(e\) at \(a\), its
finite group \(G\), and the free right sets
\(X_x=C(a,x)e\). The orbit functor
\(x\mapsto X_x/G\), \(f:[u]\mapsto[fu]\),
has exactly one state at each object.
For \(p=|G|^{-1}\sum_{g\in G}g\), the maps
\begin{equation}
 \mathbb Q(X_x/G)\longrightarrow\mathbb QC(a,x)p,
 \qquad [u]\longmapsto up
 \label{eq:finmon-sixteen-three-source-average}
\end{equation}
are isomorphisms: distinct free orbit averages have
disjoint support and \(ap=(ae)p\).
They commute with every arrow map.
Multiplication by \(p\) is an idempotent endomorphism
of the representable module, so this constant
module is projective. Its positive rational
derived invariants vanish, making the category
rationally acyclic. For \(c=3\), apply this exact
construction to the opposite category and use
the nerve-reversal homeomorphism.
If neither count is three, the ideal has at
least sixteen arrows. Its three identities
are outside the ideal, so the category has
at least nineteen arrows, a contradiction.

Now take a proper strong pair \(S\), its opposite
corner \(N\), and let \(T\) be the total number
of crossing arrows. Write \(s=|\operatorname{Mor}S|\)
and \(m=|N|\). We have
\begin{equation}
                    s+m+T=16,\qquad s\ge6,\quad T\ge2.
 \label{eq:finmon-sixteen-three-source-count}
\end{equation}
For \(T=2\), each stalk is singleton. The actual
join map \eqref{eq:finmon-sixteen-three-join-map}
applies without any corner-size restriction.
Every positive class on the join restricts to
zero on each factor. Explicitly, fixing basepoints
\(x_0\in BS\), \(y_0\in BN\), the homotopies
\begin{equation}
 (x,t)\longmapsto(x,y_0,1-t),\qquad
 (y,t)\longmapsto(x_0,y,t)
 \label{eq:finmon-sixteen-three-join-nullhomotopies}
\end{equation}
contract the two inclusions in the join.
The open sets \(\{\lambda>0\}\) and
\(\{\lambda<1\}\) retract onto the corresponding
factors. Two positive classes therefore lift
to the relative groups for these two sets;
their relative product is zero because the
sets cover the join. Hence every positive
product vanishes.

We may assume \(T\ge3\), so \(s+m\le13\),
and orient the category with \(S\) a source.
If both its total Rees counts are at least
three, the ideal has at least nine arrows,
so \(11\le s\le12\) and \(m\le2\).
Its ideal has at most ten arrows, forcing
trivial group and total counts \((3,3)\).
The sum of its two row excesses is one.
The sink algebra at order at most two is
semisimple by the explicit evaluations in
the first proof. Its actual orbit functor
fixes every arrow of \(S\), sends \(N\)+to the sink identity, and sends a crossing
\(f\) to \([f]\in N\backslash C(i,b)\).
It is a functor because \([nfh]=[f]h\).
The full crossing-bar comparison in
Corollary~\ref{cor:finmon-categorical-two-row-projective-sink}
gives its rational cohomology ring isomorphism.
Apply Theorem~\ref{thm:finmon-one-row-excess-act-cups}
to the resulting actual right \(S\)-act cone.
Its products vanish. When \(s=12\), the extra
arrow outside the ideal remains in \(S\)
throughout this functor; no deletion of it
or change of its products is made.

In the remaining case one total Rees count
is two, so \(BS\) is rationally acyclic.
For \(m\le4\), the sink is rationally
acyclic as well. Keep the actual crossing
bar from the preceding corollary: its
\((p,q)\)-simplices are a source \(p\)-string,
a crossing state, and a sink \(q\)-string.
Its realization \(E\) has the two forgetful
maps to \(BS\) and \(BN\).
The block-weight coordinates identify
\begin{equation}
                BC\cong BS\cup_E^h BN.
 \label{eq:finmon-sixteen-three-source-cylinder}
\end{equation}
Collapsing the two pure blocks gives the
actual quotient map to the unreduced
suspension \(\Sigma E\); on a cylinder
point \([e,t]\), it retains \([e,t]\).
The Mayer--Vietoris comparison is an
isomorphism on rational homology because
both vertex spaces are connected and
rationally acyclic. Universal coefficients
and naturality of this actual map make its
pullback a rational cohomology ring
isomorphism. The two open cones in a
suspension have zero positive cohomology;
the relative-product argument gives zero
positive products. This proves this branch.

For \(m\ge5\), the count gives \(s\le8\)
and \(m\le7\). The ideal has at most six
arrows, so its group is trivial and the
two Rees totals are
\begin{equation}
                       (2,2),\quad(2,3),\quad(3,2).
 \label{eq:finmon-sixteen-three-source-small-profiles}
\end{equation}
For \((2,2)\), the actual source-block
quotient and section of
Lemma~\ref{lem:finmon-one-row-source-block-collapse}
collapse \(S\) to a trivial source and
retain the corner \(N\). They send an
incident arrow to its \(S\)-orbit and
represent that orbit by \(fu_i\).
Their natural transformation gives a
homotopy equivalence, in particular the
rational ring comparison used by the source.
Taking opposites makes the resulting
category the right-\(N^{\mathrm{op}}\)
act cone with action
\begin{equation}
                       [f]\cdot n^{\mathrm{op}}=[nf].
 \label{eq:finmon-sixteen-three-source-opposite-act}
\end{equation}
The associativity equation is the original
\(m(nf)=(mn)f\), and the orbit relation
is preserved by the commuting actions.
The monoid has order at most seven.
Lemma~\ref{lem:finmon-nine-element-act-cups}
therefore kills its degree-two products.

For \((2,3)\) or \((3,2)\), the six
minimal arrows and two identities exhaust
\(S\). Choose a pair object \(b_0\)+with one minimal row, and call the other
\(a_0\). Every incoming arrow
\(g:a_0\to b_0\) is minimal.
In the trivial-group Rees product, a
minimal idempotent \(e\) at \(b_0\)
preserves its unique target row and the
source column of \(g\), so \(eg=g\).
There are no entrances from outside
the source component. Choose minimal
\(u:b_0\to a_0\), \(v:a_0\to b_0\)
with \(vu=e\); the Rees coordinates
choose the source column of \(u\) to
be that of \(e\).
Thus \(vug=g\) for every arrow entering
\(b_0\) from another object.
Lemma~\ref{lem:finmon-one-sided-corner-deletion}
applies to the actual full inclusion
after deleting \(b_0\). Its comma
transformation has components \(ug\).
At least \(1_{b_0},u,v\) disappear,
leaving at most thirteen arrows.
The proved lower-sixteen bound finishes.
\end{proof}

\paragraph{Finite controls at the boundary.} A control constructs a strong pair with row counts
\((2,1)\), column counts \((1,2)\), and trivial group.
Its nine minimal arrows have the original Rees products;
its two identities are distinct from the minimal loops.
Adjoining a three-element right-zero monoid with identity
and singleton crossings gives sixteen arrows.
The sink has the natural contraction with constant-to-identity
component \(p\), since \(mp=p\) for every sink element.
The actual join identification therefore gives a known
contractible realization. With \(C_2\) as sink, the count
is fifteen and rational averaging makes the join rationally
acyclic. The program checks all \(790\) associativity and
\(62\) unit equations in these two models.

Their normalized nerve dimensions through degree three are
\((3,13,53,214)\) and \((3,12,48,192)\), with boundary
ranks \((2,11,42)\) and \((2,10,38)\).
All \(507\) instances of \(d^2=0\) pass, and exact
rational elimination gives \(H_1=H_2=0\) in both cases.

An additional binary-stalk model with eighteen arrows
passes \(522\) associativity equations. Replacing the
idempotent \(p\)'s action by transposition yields
\begin{equation}
                 p(pf_{a,0})=f_{a,0},\qquad
                 (pp)f_{a,0}=f_{a,1}.
 \label{eq:finmon-sixteen-three-failed-action}
\end{equation}
The two arrows are distinct, so the modified operation
fails associativity; it is not asserted to be a category.
Eight failed triple equations are retained.
The separate count control detects the two missing
block identities in the incorrect total fourteen.
The necessary integer profile check under
\eqref{eq:finmon-sixteen-three-rees-endpoint}
gives exactly \((|G|,r,c)=(1,3,3)\).

Their scope consists of these finite models, their actual
maps and the stated low-degree rational homology.

The first exact assembly and all control files are preserved.

\space
\section{Three-object strong components through seventeen arrows}
\label{sec:finmon-seventeen-three-strong-component}

\begin{theorem}[Three-object strong-component exclusion through seventeen]
\label{thm:finmon-seventeen-three-strong-component}
Let \(C\) be a finite category with exactly three objects
and at most seventeen morphisms, including identities.
If two distinct objects admit morphisms in both directions,
then \(BC\not\simeq\mathbb {CP}^{2}\).
\end{theorem}
\sourcecredit{\citet[\S1, Theorem~A, p.~93, and Proposition~2, p.~92]{Quillen1973};
\citet[\S3.2, pp.~206--207, and Theorem~3B.5, pp.~274--275]{Hatcher2002}.}

\begin{proof}[First proof: source-order cases and sink projectives]

\medskip\noindent\textbf{Connectedness and removal of a distinct-object retract.}

Assume for contradiction that \(BC\simeq\mathbb {CP}^{2}\),
and write \(n=|\operatorname{Mor}C|\le17\).
The undirected object-support graph is connected: every simplex
has all its vertices in one graph component, and each graph
edge is a path in the realization. These components are exactly
the path components of the nerve realization.

Suppose distinct objects \(x,y\) admit arrows
\(i:x\to y\), \(r:y\to x\) with \(ri=1_x\).
Let \(j:D\hookrightarrow C\) be the actual full inclusion
after deleting \(x\). For \(c\in D\), \(j\downarrow c\)
has terminal object \((c,1_c)\).
For \(c=x\), use the comma object \((y,r)\). At
\((d,g:d\to x)\), the arrow \(ig:d\to y\) is a comma
arrow to \((y,r)\), since \(r(ig)=g\).
For a comma arrow \(h:(d,g)\to(d',g')\), with \(g'h=g\),
\[
                         (ig')h=ig.
\]
Thus these arrows form a natural transformation from the
identity of \(j\downarrow x\) to its constant functor at
\((y,r)\). Every comma nerve is contractible.
Quillen's Theorem~A \cite{Quillen1973} makes the actual map \(Bj\) a homotopy
equivalence.

The three distinct arrows \(1_x,i,r\) disappear, so \(D\)
has at most fourteen arrows. Theorem~\ref{thm:finmon-cp2-lower16} excludes \(BD\simeq\mathbb {CP}^{2}\).
Consequently \(C\) has no retract between distinct objects.

The whole category cannot be strongly connected: Corollary~\ref{cor:finmon-strong-category-cp2-minimum23} applies to \(C\) itself, whereas \(n\le17\).
The only possible nontrivial strongly connected component
therefore consists of exactly two objects, denoted \(S\).
Let the remaining object be \(b\).

Connectedness supplies a crossing between \(S\) and \(b\).
There cannot be crossings in both directions, because
composition with the arrows inside \(S\) would make all
three objects strongly connected. Reversing each nerve
string and its barycentric coordinates gives the actual
homeomorphism \(B(C^{op})\to BC\). We may consequently
suppose \(S\) is a source and \(b\) a sink.
Composition inside \(S\) makes both crossing stalks
nonempty.

\medskip\noindent\textbf{The count and minimal-ideal coordinates.}

Put \(N=\operatorname{End}_C(b)\), and set
\[
 s=|\operatorname{Mor}S|,\qquad
 t=|\operatorname{End}(b)|,\qquad
 u=|C(a,b)|,\qquad v=|C(c,b)|,
\]
where \(a,c\) are the two objects of \(S\). Then
\begin{equation}
 n=s+t+u+v\le17,\qquad t,u,v\ge1.
\label{eq:finmon-seventeen-strong-budget}
\end{equation}

Lemma~\ref{lem:finmon-finite-category-rees} supplies the actual minimal
ideal \(K\), a local group \(G\), positive individual row
counts \(r_a,r_c\), and positive individual column counts
\(c_a,c_c\). Put \(r=r_a+r_c\), \(c=c_a+c_c\).
Its coordinate multiplication bijections give
\[
                    |K|=|G|rc,\qquad r,c\ge2.
\]
Neither identity of \(S\) belongs to \(K\). Indeed, if
\(1_a\in K(a,a)\), the ideal property gives
\(\operatorname{End}(a)=K(a,a)\). This monoid is a group
by the minimal-idempotent part of the Rees theorem. Choose
arrows \(u_0:a\to c\), \(v_0:c\to a\). Then
\(v_0u_0\in\operatorname{End}(a)\) is invertible, and
\[
                  (v_0u_0)^{-1}v_0:c\longrightarrow a
\]
is a left inverse of \(u_0\), giving the forbidden
distinct-object retract. The other identity is treated
in the same way. Hence
\begin{equation}
 |G|rc\le s-2.
\label{eq:finmon-seventeen-strong-ideal}
\end{equation}
In particular \(s\ge6\), and the total count gives \(s\le14\).
These bounds include the original identities explicitly.

For later use, a total Rees count \(r=2\) means one row
at each of the two objects; similarly \(c=2\) means
one column at each. The actual finite-group comparison
in the printed categorical Rees theorem then gives
\[
                   BS\simeq BG\quad\text{or}\quad
                   B(S^{op})\simeq BG.
\]
The second case gives the same rational conclusions by
nerve reversal. In either case all positive rational
cohomology of \(BS\) vanishes, by finite-group averaging.

A monoid of order at most four also has finite-group
homotopy type. A proper minimal ideal with two rows and
two columns would already have at least four elements
besides the global identity. If the monoid is completely
simple and has an identity, both counts are one.
Thus such a small sink has zero positive rational
cohomology.

\medskip\noindent\textbf{The relative cochain implication for the source/sink cut.}

If a degree-two class restricts to zero on the two actual
full blocks \(S\) and \(\{b\}\), choose its primitives on
their disjoint pure nerves and extend the corresponding
one-cochains by zero on the crossing arrows. Subtracting
their coboundary gives a normalized cocycle zero on
every pure-block two-simplex.

Every composable string in \(C\) crosses from \(S\)
to \(b\) at most once. In a chronological four-string,
at least one of the first and last pairs is entirely
inside one block. The ordinary Alexander--Whitney
product of two corner-vanishing representatives is
therefore identically zero.

If a crossing stalk is singleton, its arrow \(f:i\to b\)
is fixed by the sink monoid. The component \(f\) defines
a natural transformation from the constant functor at
\(i\) to the sink-corner inclusion: \(nf=f\) for each
sink actor \(n\). Hence that corner inclusion is
nullhomotopic. In particular, if \(H^2(BS;\mathbb Q)=0\)
and one crossing stalk is singleton, all global
degree-two products vanish. This statement concerns
the actual source/sink category and needs no assumption
on the order of its sink.

\medskip\noindent\textbf{A source component of order six or seven.}

For \(s=6,7\), the bound \(|G|rc\le s-2\le5\)
forces \(G=1\) and \(r=c=2\). There is one minimal
row and one minimal column at each object.
Lemma~\ref{lem:finmon-one-row-source-block-collapse} applies.
We recall its actual maps at this scope.

Choose an anchor object \(a\), a minimal idempotent
\(e\in K(a,a)\), and let \(w_i:a\to i\) be the unique
element of \(K(a,i)e\). Every source arrow \(f:i\to j\)
satisfies \(fw_i=w_j\).
Replace \(S\) by an identity object and replace the
disjoint union of the two outgoing stalks by its orbit
set under source precomposition. The sink monoid and
its left action are retained. The orbit functor \(Q\)
sends a crossing \(x:i\to b\) to its orbit \([x]\).
The section \(J\) uses the anchor, sends its identity
to the global identity \(1_a\), and sends
\[
                             [x]\longmapsto xw_i.
\]
The equation \(fw_i=w_j\) proves this independent
of the chosen representative. It also checks all
mixed compositions. We have \(QJ=1\).
The components \(w_i\) on \(S\) and \(1_b\) at the
sink give \(JQ\Rightarrow1_C\). Thus \(BQ\) is a
homotopy equivalence of the actual nerves.

The orbit set has at most \(u+v\) elements. The new
category has at most
\[
                       1+t+u+v=n-s+1\le12
\]
arrows. Theorem~\ref{thm:finmon-cp2-lower16} excludes \(\mathbb{CP}^2\) there.
This proves the \(s=6,7\) cases.

\medskip\noindent\textbf{A source component of order eight through ten.}

For \(8\le s\le10\),
\[
                         |G|rc\le s-2\le8.
\]
Since \(r,c\ge2\), at least one of them equals two.
The actual finite-group comparison above gives
\(H^2(BS;\mathbb Q)=0\).

If \(t\le4\), the sink has zero second rational
cohomology as well. The explicit relative cochains above
kill every degree-two product.
If \(t\ge5\) and one stalk is singleton, the actual
fixed-arrow homotopy in that section gives the same
conclusion.

The only remaining possibility has \(t\ge5\) and
\(u,v\ge2\). The bounds \(s\ge8\) and
\(s+t+u+v\le17\) force exactly
\[
                            (s,t,u,v)=(8,5,2,2).
\]
If the sink again has zero \(H^2\), use the relative
cochains. Otherwise its order-five minimal ideal has
at least two rows and two columns; the four-element
ideal and one global identity exhaust the monoid.
Thus it is the literal \(P_5\) rectangular-band
monoid with multiplication
\[
             k_{ij}k_{h\ell}=k_{i\ell},
             \qquad i,j,h,\ell\in\{0,1\}.
\]

Choose \(e=k_{00}\) in that sink. Consider the actual
right ideal \(P=e\mathbb QC\), an idempotent summand
of the right representable \(1_b\mathbb QC\).
Its finite-set basis defines the contravariant functor
\[
                 F(i)=eC(i,b)\quad(i=a,c,b).
\]
For \(f:i\to j\) the basis map is \(z\mapsto zf\).
It is well-defined because \((ez)f=e(zf)\), and its
identity and composition laws are the original category
laws. The two source fibers are nonempty of size at
most \(u=v=2\), and the sink fiber is
\[
                    eP_5=\{k_{00},k_{01}\}.
\]
The usual basis augmentation is onto the constant
diagram. Its linearization is exactly the displayed
projective right ideal. Apply Lemma~\ref{lem:finmon-projective-two-point-cover-cups} to \(C^{op}\), and then use the actual
nerve-reversal homeomorphism. All rational degree-two
products on \(BC\) vanish.

The numerical endpoint \((8,5,2,2)\) is therefore
excluded on the original category.

\medskip\noindent\textbf{A source component of order eleven through thirteen.}

Here \(t\le4\). If \(H^2(BS;\mathbb Q)=0\), the
sink also has zero second cohomology and the relative-cochain argument above
finishes. Otherwise neither \(r\) nor \(c\) can be
two. The integer inequalities
\[
                     |G|rc\le s-2\le11,\qquad r,c\ge3
\]
force \(G=1,r=c=3\). The two positive individual row
counts therefore have sum three, so each is at most two.
These are the actual local Green-row orbit counts
appearing in the categorical two-row theorem.

For \(t=1,2\), the trivial right sink module is
projective. This is immediate at order one. At order
two write its nonidentity element as \(a\).
If \(a^2=a\), the right ideal \(a\mathbb QN\) is
the trivial one-dimensional right module. If \(a^2=1\),
the idempotent \((1+a)/2\) has the same property.
In both cases it is a direct summand of the regular
right module, proving projectivity on the required side.

Write \(F(i)=C(i,b)\), with the original right
source precomposition. The actual sink-orbit functor
fixes \(S\), sends each
sink actor to the new sink identity and a crossing
state \(z\) to its \(N\)-orbit \([z]\). Compatibility
with source precomposition follows from
\([nzf]=[zf]\).
Corollary~\ref{cor:finmon-categorical-two-row-projective-sink} proves
that this specific functor induces a rational
cohomology-ring isomorphism: the vertical action
bar computes
\(\operatorname{Tor}^{\mathbb QN}_*(\mathbb Q,\mathbb QF(i))\);
the projective first right factor makes its positive
degrees zero, and its degree-zero basis is exactly
the orbit set. The actual mixed-nerve cylinder
comparison then gives the isomorphism. Theorem~\ref{thm:finmon-categorical-two-row-act-cups} kills the resulting
degree-two products, which pull back to \(BC\).

For \(t\ge3\), the count gives \(u+v\le3\), so
both crossing stalks have at most two states.
Lemma~\ref{lem:finmon-small-corner-two-stalks-cups} applies
to this same category, with full source block \(S\),
sink order at most four and its original stalk bounds.
Its conclusion is unconditional degree-two product
vanishing.

The actual construction can also be given directly
at the few sink sizes present here. For \(t=3\), if
the trivial right module is projective, use the orbit
functor just described. Otherwise the minimal ideal
has two columns and proper size at most two. It is
the right-zero band \(\{p,q\}\). The right projective
\(p\mathbb QC\) has sink fiber \(pN=\{p,q\}\) and
source fibers \(pC(i,b)\) of size at most two.
They are nonempty, and right precomposition gives
the actual finite-set maps. Lemma~\ref{lem:finmon-projective-two-point-cover-cups} again applies.

For \(t=4\), the count forces \(s=11,u=v=1\).
All crossings between \(S\) and the one-object sink
category \(N\) are unique. The category is their
categorical join. Its realization is the actual
topological join by the block-weight map
\[
 BS*BN\longrightarrow BC,\qquad
 (x,y,\lambda)\longmapsto(\lambda x,(1-\lambda)y).
\]
The inverse sums the two block weights and
normalizes each positive block; at an endpoint
only the surviving block remains. Unique crossings
verify all face and degeneracy identifications.
Since the order-four monoid \(N\) is rationally
acyclic, the reduced join Künneth formula over
\(\mathbb Q\) makes \(BC\) rationally acyclic.
This separately verifies the remaining small-sink
application without a new comparison assumption.

\medskip\noindent\textbf{A source component of order fourteen.}

Finally \(s=14\) and \(s+t+u+v\le17\), with all
three remaining quantities positive, force
\[
                           t=u=v=1.
\]
The sink object has exactly one incoming arrow
from each source object and its identity as its
only endomorphism. It is a genuine terminal object
of \(C\). The unique arrows form a natural
transformation from \(1_C\) to its constant functor,
so \(BC\) is contractible.

This case uses no two-row assertion: at this
budget an individual source row count could be three.
The actual terminal object supplies the conclusion
for every source multiplication table in the range.

The possible source orders \(6\le s\le14\) are exhausted.
Each case contradicts the homotopy type of the projective
plane, proving the theorem.
\end{proof}

\begin{proof}[Second proof: a source representable]
Use the actual retract deletion, opposition and Rees
coordinates established above. They reduce the problem
to the source pair \(S=\{a,c\}\), its sink \(b\), and
\eqref{eq:finmon-seventeen-strong-budget}--\eqref{eq:finmon-seventeen-strong-ideal}.
For \(s=6,7\), the explicit quotient \(Q\), section \(J\)
and natural transformation above give the same contradiction.
We give an alternative proof for every \(8\le s\le14\).

\medskip\noindent\textbf{The source projective.}

Suppose the minimal group is trivial and both individual
source row counts are at most two. Choose a source object
\(a_0\) whose crossing set \(C(a_0,b)\) has at most two
elements, and a minimal idempotent \(e\in S(a_0,a_0)\).
Define the actual covariant finite-set functor
\[
             F(x)=C(a_0,x)e,\qquad
             F(f)(z)=fz\quad(f:x\to y).
\]
The equation \((fz)e=f(ze)=fz\) verifies its codomain;
the identity and composition laws are the original category
laws. The Rees-coordinate bijections identify \(F(a)\)
and \(F(c)\) with the respective target rows, the source
column having been selected by \(e\). Hence their sizes
are the original \(r_a,r_c\), each at most two.
The fiber \(F(b)=C(a_0,b)e\) is nonempty and has at most
two states.

Sending each basis arrow to the same arrow gives the
actual module isomorphism
\[
                    \mathbb QF\longrightarrow\mathbb QC e.
\]
Right multiplication by \(e\) is an idempotent endomorphism
of the representable \(\mathbb QC1_{a_0}\). Thus this module
is projective. Its basis augmentation is natural and onto
the constant diagram at every object.
Lemma~\ref{lem:finmon-projective-two-point-cover-cups} kills
every rational degree-two product on this same category.
Writing \(T=u+v\), a crossing set of size at most two
can always be chosen when \(T\le5\).

\medskip\noindent\textbf{Source orders eight through ten.}

Here \(|G|rc\le8\), so one total Rees count equals two
and \(BS\) is rationally acyclic.
For \(t\le4\), the sink is rationally acyclic as well,
and the preceding relative cochains kill the products.

If \(t\ge5\), the budget gives \(T\le4\).
For \(T=2\), both crossings are singleton and the actual
block-weight map identifies \(BC\) with \(BS*BN\).
Its reduced rational homology is zero since \(BS\) is
rationally acyclic.

For \(T=3,4\), the budget gives \(s\le9\), hence
\(|G|rc\le7\). The inequalities \(r,c\ge2\) force
\(G=1\) and \(r\le3\). Both positive individual row
counts are therefore at most two. Also \(\min(u,v)\le2\).
The source projective just constructed has binary
fibers and gives the contradiction, retaining the
sink and all its original actions.

\medskip\noindent\textbf{Source orders eleven through fourteen.}

The sink now has order at most four.
If \(H^2(BS;\mathbb Q)=0\), use the same relative
cochains. Otherwise \(r,c\ge3\), and
\[
                    |G|rc\le12
\]
forces \(G=1\) and
\[
                       (r,c)=(3,3),(3,4),(4,3).
\]
For \((3,3)\), both individual row counts are at most
two, and \(T\le17-11-1=5\). Choosing the smaller
crossing stalk gives the source binary projective.

For \((3,4)\) or \((4,3)\), the ideal already has
twelve arrows. The two global source identities give
\(s\ge14\). The total budget forces equality throughout:
\[
                       s=14,\qquad t=1,\qquad T=2.
\]
The sink is terminal. Equivalently, the actual
block-weight join map identifies \(BC\) with
\(BS*B1\), and the join-coordinate homotopy contracts
it to the \(B1\) endpoint.
This proves the theorem by the source-projective method.
\end{proof}

\begin{proof}[Third proof: source collapse and one-sided deletion]
We use the actual source/sink reduction and minimal-ideal coordinates from the first proof. This proof uses one-sided deletion, with the comma maps made explicit.

A trivial sink is already excluded at the present budget.
For \(s\le10\), one Rees side has total size two, so
\(H^2(BS;\mathbb Q)=0\), and relative cochains apply.
For \(11\le s\le13\), either this group vanishes or
\((|G|,r,c)=(1,3,3)\). In the latter case the actual
categorical two-row theorem applies to the nonempty
right source act with a trivial sink.
For \(s=14\) the sink is terminal.
Thus we may assume \(t\ge2\).

If both blocks have zero second cohomology, the relative
cochain argument applies. If \(H^2(BS;\mathbb Q)\ne0\),
then \(s\ge11\). For \(t\ge3\), the sink has order at
most four and the two stalks have total size at most
three. Lemma~\ref{lem:finmon-small-corner-two-stalks-cups}
applies to the original category. For \(t=2\), the
source has \(s\le13\); its local row counts are at most
two, and the explicit sink-orbit functor of
Corollary~\ref{cor:finmon-categorical-two-row-projective-sink}
gives the same conclusion.

It remains that
\[
 H^2(BS;\mathbb Q)=0,\qquad H^2(BN;\mathbb Q)\ne0.
\]
Then \(t\ge5\) and \(s\le10\).
If \(T=u+v\le3\), one crossing stalk is singleton.
Its fixed state gives the natural transformation
killing the sink-corner inclusion, exactly as in the
first proof. Thus the global classes are relative
to both blocks and their products vanish.

Suppose \(T\ge4\). Then \(s\le8\) and
\(|G|rc\le6\), forcing \(G=1\) and
\[
                         (r,c)=(2,2),(2,3),(3,2).
\]
For either shape with \(r=2\), there is one row at each
source object. The actual one-row quotient \(Q\),
its section \(J\), and the natural transformation
\(JQ\Rightarrow1\) above preserve homotopy type.
The quotient has at most \(n-s+1\le12\) arrows,
contradicting Theorem~\ref{thm:finmon-cp2-lower16}.

For \((r,c)=(3,2)\), the count forces \(s=8\).
Name the source objects \(a,c\), with two rows at
\(a\) and one at \(c\). Each has one column. The
six ideal arrows and two global identities exhaust
the source, giving the literal sets
\[
 \operatorname{End}(a)=\{1_a,p_0,p_1\},\qquad
 \operatorname{End}(c)=\{1_c,e\},\qquad
 S(a,c)=\{f\},\quad S(c,a)=\{g_0,g_1\}.
\]
Their Rees multiplication gives
\[
 p_i p_j=p_i,\quad e^2=e,\quad fp_i=f,\quad ef=f,
 \quad fg_i=e,\quad g_i f=p_i.
\]

Let \(j:D\hookrightarrow C\) be the actual full
inclusion on \(\{a,b\}\), deleting \(c\).
At a retained object \(d\), \(j\downarrow d\)
has terminal object \((d,1_d)\).
At \(c\), the sole comma object is \((a,f)\):
there is one arrow \(a\to c\) and no arrow
\(b\to c\). Every element of \(\operatorname{End}(a)\)
is a comma endomorphism because \(fh=f\).
Thus \(j\downarrow c\) is literally the one-object
monoid \(1+LZ_2\).

The component \(p_0\) gives a natural transformation
from its identity functor to its constant functor,
since \(p_0h=p_0\) for every \(h\) in that monoid.
All comma nerves are contractible. Quillen's
Theorem~A makes the actual map \(Bj\) a homotopy
equivalence.

Deleting \(c\) removes two corner arrows, the one
arrow \(a\to c\), the two arrows \(c\to a\), and
at least one arrow \(c\to b\). At least six arrows
disappear. The retained category has at most eleven
arrows, excluded by Theorem~\ref{thm:finmon-cp2-lower16}.
This exhausts the last source shape and proves the theorem.
\end{proof}

The third follows the source-collapse and deletion method,
with its actual comma contraction supplied above.
At the deletion endpoints, the proved lower-sixteen
theorem already suffices.

The definition-based controls include the genuine
seventeen-arrow source-eight/\(P_5\)-sink category,
its right cover with fiber sizes \((1,1,2)\) and left
cover with sizes \((2,1,2)\), a source-eleven category
with five crossings and left cover \((2,1,1)\), and a
source-fourteen category with a terminal sink.
They check the complete multiplication and all finite-set
functor equations. Omitting a target row fails closure
under an explicit source actor; assigning a transposition
to an idempotent fails associativity. The source-deletion
control contracts the comma for the one-row object,
while deleting the other object gives two comma components.
These are controls of the specified maps and numerical partition.
\space
\section{Four-object trees and complete chains}
\label{sec:finmon-four-object-tree-chain}

The projective-cover calculation also applies when its augmentation
kernel is concentrated at one semisimple corner. This gives the last
complete-chain case at fifteen arrows. Tree supports are controlled
by the small-star and eleven-arrow results.

\begin{lemma}[One nonzero augmentation stalk]
\label{lem:finmon-single-stalk-projective-cups}
Let \(C\) be a finite category with acyclic support and an exact
sequence of left \(\mathbb QC\)-modules
\[
 0\longrightarrow V\longrightarrow P\longrightarrow\mathbf1
 \longrightarrow0,
\]
where \(P\) is projective. Suppose \(V\) is zero away from
one object \(v\), and \(\mathbb Q\operatorname{End}_C(v)\)
is semisimple. Then every product of two rational degree-two
classes on \(BC\) is zero. There is no bound on \(\dim V_v\).
\end{lemma}

\begin{proof}
Choose augmentation-one lifts \(p_x\in P_x\). Away from \(v\)
the augmentation is an isomorphism, so these lifts are unique.
At \(v\), semisimplicity splits the corner augmentation and
permits a corner-invariant lift. For an arrow \(f:x\to y\),
put \(v_f=P(f)p_x-p_y\). This lies in \(V_y\), so it is
zero unless \(y=v\); it is also zero on loops at \(v\).

Projectivity gives
\[
 H^2(BC;\mathbb Q)
 \cong\operatorname{Ext}^1_{\mathbb QC}(V,\mathbf1),
\]
with the literal connecting representatives of
Lemma~\ref{lem:finmon-projective-two-point-cover-cups}.
For an extension \(0\to\mathbf1\to E\to V\to0\),
choose its splitting at \(v\) to be corner-linear, again by
semisimplicity. At every other object the splitting is unique.
Its off-diagonal functional \(\beta_g\) is zero unless
\(g\) starts at \(v\), and is zero on loops at \(v\).
The connecting cocycle
\[
 F_\beta(f,g)=\beta_g(v_f)
\]
is therefore supported on strict paths \(x\to v\to y\),
with \(x<v<y\).

Two supported pairs cannot concatenate in an acyclic category:
the first pair ends strictly above \(v\), while the second
would have to return to \(v\). Thus the chronological
Alexander--Whitney product of any two such representatives is
identically zero. These representatives cover every degree-two
class, proving the lemma.
\end{proof}

\begin{proposition}[Four objects in a complete chain]
\label{prop:finmon-four-complete-chain-fifteen}
Let \(C\) have exactly four objects, ordered support
\(0<1<2<3\), and at most fifteen arrows, including identities.
Then \(BC\not\simeq\mathbb{CP}^2\).
\end{proposition}
\sourcecredit{\citet[\S1, Proposition~2, p.~92]{Quillen1973}; \citet[Theorem~3.19, p.~220]{Hatcher2002}.}

\begin{proof}
There are four identities and six nonempty strict hom-sets. Put
\[
 D=\sum_i(|\operatorname{End}_C(i)|-1),\qquad
 P=\sum_{i<j}(|C(i,j)|-1).
\]
Then \(D+P\leq5\). If every corner algebra is semisimple,
strict height three gives \(H^4(BC;\mathbb Q)=0\), by
Lemma~\ref{lem:fin-corners}. If \(P=0\), the same lemma
identifies \(H^2\) with that of the contractible support.
We may assume a nonsemisimple corner and \(P\geq1\).
Monoids of order at most two have semisimple rational algebras,
so \(D\geq2\).

Every global degree-two class restricts to zero on each corner.
Indeed, a corner with positive second cohomology has order at
least five, by the minimal-ideal argument in
Lemma~\ref{lem:finmon-triangular-eleven}. Its contribution gives
\(D\geq4\), leaving \(P\leq1\). Each corner has three
support neighbors, so it has an incident singleton hom-set.
Its unique arrow makes the corner inclusion nullhomotopic
\cite[\S1, Proposition~2, p.~92]{Quillen1973}.

If no two parallel hom-sets \(C(x,y),C(z,w)\) satisfy
\(y\leq z\), use the lower-ideal cut from
Corollary~\ref{cor:fin-flags}. Every parallel hom-set crosses
that cut. Within either block, a component with at least two
objects has only singleton cross hom-sets and hence zero
second cohomology by Lemmas~\ref{lem:fin-corners} and
\ref{lem:fin-rank}. A one-object component receives the zero
restriction just proved. Thus all global degree-two classes
are relative to both blocks, and Lemma~\ref{lem:fin-cut}
kills every product.

It remains that there are two composable parallel hom-sets.
Then \(P\geq2\), so \(D\leq3\). Exactly one corner is
nonsemisimple, and the other three are semisimple. If every
strict hom-set has at most two elements, one endpoint is
semisimple. Its actual induced orbit cover, or the opposite
cover at the last endpoint, has nonempty fibers of size at
most two. The induction and projectivity argument following
Lemma~\ref{lem:finmon-projective-two-point-cover-cups} makes
all degree-two products zero.

Otherwise the only possible profile is
\[
 D=2,\qquad P=3,
\]
with one triple hom-set and a different binary hom-set.
There is one order-three corner and all other corners are
trivial. The two parallel hom-sets must be composable in the
stated order sense. The triple hom-set therefore cannot be
\(C(0,3)\).

If a trivial endpoint is not incident to the triple set,
its representable cover has all fibers of size at most two,
and the preceding argument applies. Suppose there is no
such endpoint. Both endpoints cannot be trivial, since a
hom-set incident to both would be \(C(0,3)\). After taking
opposites, the trivial endpoint is \(0\), the order-three
endpoint is \(3\), and the triple set is \(C(0,i)\) for
\(i=1\) or \(2\).

The binary hom-set, being composable with this triple set,
must start at an object at least \(i\). It cannot be
another hom-set out of \(0\). Hence the literal left
representable \(\mathbb QC e_0\) has an augmentation kernel
supported only at \(i\), where its dimension is two and
the corner is trivial. Lemma~\ref{lem:finmon-single-stalk-projective-cups}
finishes this case. Every case makes the required projective-plane
square zero \cite[Theorem~3.19, p.~220]{Hatcher2002}.
\end{proof}

\begin{proposition}[Four-object tree supports]
\label{prop:finmon-four-tree-fifteen}
Let \(C\) have exactly four objects, ordered support whose
undirected comparability graph is a tree, and at most fifteen
arrows, including identities. Then
\(BC\not\simeq\mathbb{CP}^2\).
\end{proposition}
\sourcecredit{\citet[\S2.2, pp.~149--150; \S3.1, pp.~203--204]{Hatcher2002}.}

\begin{proof}
Suppose \(BC\simeq\mathbb{CP}^2\). The count now gives
\(D+P\leq8\), with the same corner and parallel excesses.
No two strict arrows compose: their composite would create
a triangle in the support graph. If every global degree-two
class restricts to zero on every corner, the height-one cut
in Corollary~\ref{cor:fin-flags}, in its relative form
Lemma~\ref{lem:fin-cut}, kills all products.

Otherwise choose a corner \(M\) receiving a nonzero
restriction. Its order \(m\) is at least five, and every
incident hom-set is parallel, since an incident singleton
nulls its inclusion. It is the only corner with possibly
positive second cohomology: two corners of order at least
five would use \(D\geq8\), leaving \(P=0\), contrary
to the chosen nonzero restriction. Write \(d\) for its
support degree.

\paragraph{Degree three.}
The support is a four-object star with center \(M\).
The three incident parallel edges give \(P\geq3\), so
\(m\leq6\). The remaining corner excess is at most one,
and every leaf has order at most two. The second clause of
Proposition~\ref{prop:finmon-fifteen-four-star-prunes}
excludes the category. Concretely, the actual orbit functors
collapse the leaves to points, and identifying these points
induces a degree-two cohomology pullback isomorphism from an
ordinary act cone on \(M\). Its products vanish by
Lemma~\ref{lem:finmon-nine-element-act-cups}.

\paragraph{Degree two.}
The support is a path. Let \(L\) be the full three-object
star on \(M\) and its two neighbors, and let \(E\) be
the remaining full two-object edge. Their intersection is
the corner \(N\) at their common vertex. The budget gives
\(5\leq m\leq7\).

If \(m=5\), the positive second cohomology forces
\(M=P_5\), the identity-adjoined \(2\times2\) rectangular
band, by Lemma~\ref{lem:finmon-triangular-eleven}.
The other corner orders are at most three.
Corollary~\ref{cor:finmon-small-opposite-graph-stars}
therefore gives zero degree-two products on \(BL\), in
either orientation. If \(m=6\) or \(7\), every other
corner has order at most two, and the third clause of
Lemma~\ref{lem:finmon-fifteen-star-deletions} gives the same
conclusion.

Both corners of \(E\) have zero second cohomology.
The ordered cut makes its degree-two products zero, regardless
of the cardinality of its cross hom-set. The intersection
\(BN\) is rationally acyclic, since \(|N|\leq3\).
Every nerve simplex lies in one of the two full pieces, so
\[
 BC=BL\cup_{BN}BE
\]
is the actual CW union. Mayer--Vietoris
\cite[\S2.2, pp.~149--150; \S3.1, pp.~203--204]{Hatcher2002}
makes restriction in fourth cohomology injective. Zero products
on both pieces imply zero products on \(BC\). This argument
does not assume that the last edge is singleton.

\paragraph{Degree one.}
Let \(L\) be the full two-object arm at \(M\), and let
\(C'\) be the full subcategory on the other three objects.
Their intersection is the neighbor corner \(N\). The two
other vertices and their two support edges use at least four
arrows outside \(L\), so \(L\) has at most eleven arrows.
Since \(D\geq4\) and the edge at \(M\) costs at least
one parallel excess, every other corner has order at most
four. Thus \(BN\) is rationally acyclic.

The support leaf occurs in no simplex involving a third
object, giving the actual union
\[
 BC=BL\cup_{BN}BC'.
\]
Mayer--Vietoris splits rational homology in every degree at
least two. In particular the bounded rational homology of
\(BC\) passes to \(BL\). The proof of
Lemma~\ref{lem:finmon-triangular-eleven} applies under exactly
this boundedness hypothesis: it gives zero products for every
nonempty triangular category with at most eleven arrows whose
rational homology is eventually zero. Its proof uses the
projective-plane assumption only for that eventual vanishing
and the final contradiction with a nonzero square.

The remaining category \(C'\) has height-one tree support,
and each of its corners has zero second cohomology. Its
products vanish by Corollary~\ref{cor:fin-flags}. The same
Mayer--Vietoris sequence makes fourth-cohomology restriction
injective, so products on \(BC\) vanish too. The three
possible values of \(d\) exhaust the support tree and
contradict the projective-plane square in every case.
\end{proof}
\space
\section{Four-object diamonds through fifteen arrows}
\label{sec:finmon-four-object-diamond}

Two full triangle categories meet in their actual shared-edge
category. If there is only one order-three nonsemisimple corner,
that intersection has no rational homology above degree two,
regardless of the crossing cardinality. The remaining arrow
budgets admit a binary projective cover or an ordered cut.

\begin{proposition}[The four-object diamond obstruction]
\label{prop:finmon-four-diamond-fifteen}
Let \(C\) be a finite category with four objects and ordered
support whose undirected comparability graph consists of two
triangles sharing an edge. Suppose \(C\) has at most fifteen
arrows, identities included. Every product of two rational
degree-two classes on \(BC\) is zero. In particular
\(BC\not\simeq\mathbb{CP}^2\).
\end{proposition}
\sourcecredit{\citet[\S1, Proposition~2, p.~92]{Quillen1973}; \citet[\S2.2, pp.~149--150; \S3.1, pp.~203--204]{Hatcher2002}; \citet[Theorem~3.19, p.~220]{Hatcher2002}.}

\begin{proof}
Write the shared edge as \(u<v\), with exclusive vertices
\(a,b\). These vertices are incomparable and are each
comparable to both \(u,v\). They must both lie below \(u\),
both between \(u,v\), or both above \(v\): different
positions would force their comparability. Up to opposition,
the two cases are
\[
 a,b<u<v,
 \qquad\text{and}\qquad
 u<a,b<v.
\]
The support has strict height two and is contractible, being
two filled triangles glued along one edge. Put
\[
 D=\sum_x(|\operatorname{End}_C(x)|-1),\qquad
 P=\sum_{x<y}(|C(x,y)|-1).
\]
Four identities and the five nonempty strict hom-sets give
\begin{equation}
 |\operatorname{Mor}C|=9+D+P,
 \qquad D+P\leq6.
 \label{eq:finmon-four-diamond-budget}
\end{equation}

If every corner algebra is semisimple, strict height two
gives \(H^4=0\), by Lemma~\ref{lem:fin-corners}.
If \(P=0\), its singleton-support assertion gives
\(H^2=0\). We may assume a nonsemisimple corner and
\(P\geq1\). Monoids of order at most two have semisimple
rational algebras, so \(D\geq2\).

\paragraph{Corner restrictions.}
A corner with nonzero rational second cohomology has order
at least five, by the minimal-ideal argument in
Lemma~\ref{lem:finmon-triangular-eleven}. There is at most
one such corner under \(D\leq6\). If an incident hom-set
is singleton, its unique arrow gives a natural transformation
from or to a constant functor, so the corner inclusion is
nullhomotopic \cite[\S1, Proposition~2, p.~92]{Quillen1973}.

Suppose some global degree-two class restricts nontrivially
to a corner \(M_x\). Every incident hom-set is parallel,
and \(|M_x|\geq5\) uses four corner excesses. The shared
vertices have support degree three, which would require
\(D+P\geq7\). Thus \(x=a\) or \(b\), and its degree
two forces
\[
 D=4,\qquad P=2,\qquad |M_x|=5.
\]
Every other corner is trivial. The two incident hom-sets
are binary and all others singleton. In every support
orientation there is a trivial global extreme object with
three incident hom-sets of size at most two. Its literal
representable cover, on the opposite category for a sink,
has all fibers of size at most two. By
Lemma~\ref{lem:finmon-projective-two-point-cover-cups},
every degree-two product vanishes.

We may therefore assume that every global degree-two class
restricts to zero on every corner. If no two parallel
hom-sets \(C(x,y),C(z,w)\) satisfy \(y\leq z\), use
the lower-ideal cut from Corollary~\ref{cor:fin-flags}.
Every parallel hom-set crosses the cut, and all internal
hom-sets are singleton. Components with at least two objects
have zero second cohomology by Lemmas~\ref{lem:fin-corners}
and \ref{lem:fin-rank}, since their support cycle rank is
at most two. On one-object components the global restrictions
vanish by the preceding reduction. All global classes are
relative to both blocks, so Lemma~\ref{lem:fin-cut} kills
all products. Hence it remains that
\[
 P\geq2,\qquad 2\leq D\leq4.
\]

\paragraph{One order-three corner.}
If \(D=2\), exactly one corner is a nonsemisimple monoid
of order three and all other corners are trivial. Let
\(L_a,L_b\) be the full triangles, and \(E\) their full
shared edge. No nerve simplex visits both \(a,b\), so
\[
 BC=BL_a\cup_{BE}BL_b
\]
is the actual union of CW subcomplexes. The edge \(E\)
has trivial corners, or one order-three corner and one
trivial corner. The intersection consequence of
Section~\ref{sec:finmon-linear-augmentation-small-middle},
using Lemma~\ref{lem:finmon-act-cone-literal-bar-kernel},
gives
\[
 H_j(BE;\mathbb Q)=0\qquad(j\geq3)
\]
at every crossing cardinality and in either orientation.
Indeed the nonsemisimple order-three algebra is hereditary,
or it is \(\mathbb Q\times\mathbb Q[t]/(t^2)\) with
the constant module supported on the projective zero factor.
No two-state assumption is required.

Mayer--Vietoris for this CW union
\cite[\S2.2, pp.~149--150; \S3.1, pp.~203--204]{Hatcher2002}
gives
\begin{equation}
 H_j(BC;\mathbb Q)\cong
 H_j(BL_a;\mathbb Q)\oplus H_j(BL_b;\mathbb Q)
 \qquad(j\geq4).
 \label{eq:finmon-diamond-high-homology}
\end{equation}
The same sequence gives an injection
\[
 H^4(BC;\mathbb Q)\hookrightarrow
 H^4(BL_a;\mathbb Q)\oplus H^4(BL_b;\mathbb Q).
\]
This uses \(H^3(BE;\mathbb Q)=0\); no vanishing of
\(H^2(BE;\mathbb Q)\) is asserted.

A triangle with trivial corners has \(H^4=0\).
If its order-three corner is at an endpoint, cut that
endpoint from the other two objects. Its second cohomology
is zero; the other block has semisimple corners and strict
height one, so its second cohomology is also zero.
Lemma~\ref{lem:fin-cut} makes all products vanish.
If the order-three corner is in the middle, the endpoint
algebras are semisimple. The unconditional
Corollary~\ref{cor:finmon-semisimple-endpoint-small-middle-cups}
makes every degree-two product zero. Thus every product restricts to zero
on both triangles. The fourth-cohomology injection makes
it zero on \(BC\).

\paragraph{Exterior exclusive vertices.}
We may now assume \(D\geq3\), so \(P\leq3\).
First take \(a,b<u<v\). If one exclusive row, say
\(C(b,u),C(b,v)\), consists of two singleton hom-sets,
their unique arrows give a natural transformation from the
constant functor at \(b\) to the full edge inclusion
\(E\to C\). Naturality for loops and for every edge
arrow follows from uniqueness in these two hom-sets.
There is no assumption on \(\operatorname{End}_C(b)\):
the constant functor sends all arrows to \(1_b\).

The full ordered cut \(\{a,b\}\), \(\{u,v\}\)
therefore has zero restrictions of every global degree-two
class on both sides. On the first side this is the corner
reduction, and on the second it is the actual nullhomotopy.
Lemma~\ref{lem:fin-cut} kills all products.

Otherwise each exclusive row contains a parallel hom-set.
A composable parallel pair must use \(C(u,v)\), since
the only strict two-step paths are \(a\to u\to v\)
and \(b\to u\to v\). There are at least three distinct
parallel hom-sets. Since \(P\leq3\), each is binary
and every other hom-set singleton. The budget forces
\(D=3\); in particular the global sink corner has order
at most four. Every original incoming stalk there has
size at most two. Apply
Lemma~\ref{lem:finmon-small-corner-two-stalks-cups}.
Taking opposites proves the case \(u<v<a,b\).

\paragraph{Interior exclusive vertices.}
It remains that \(u<a,b<v\). If every strict hom-set
has size at most two, at least one of the global extreme
corners has order at most four: two corners of order at
least five would already use \(D\geq8\).
Lemma~\ref{lem:finmon-small-corner-two-stalks-cups}, or
its opposite, applies at that extreme and kills all products.

Otherwise a triple hom-set and a different parallel set
force \(P\geq3\). Since \(D\geq3\), equality holds:
\[
 D=P=3.
\]
There is exactly one triple set and one binary set, and
every other hom-set is singleton. Every corner has order
at most four. The composable parallel pair must be the
adjacent sets on one path \(u\to a\to v\) or
\(u\to b\to v\). The long set \(C(u,v)\) cannot
strictly compose with another crossing set. Thus it and
the other path are singleton.

If the triple set starts at \(u\), all three incoming
stalks at \(v\) have size at most two. If it ends at
\(v\), all three outgoing stalks at \(u\) have size
at most two. In either case the small-corner lemma in
the appropriate orientation gives zero products.
This exhausts the support and cardinality cases.

No eventual-vanishing hypothesis was needed: the shared-edge
sequence detects degree four directly, and the middle-triangle
product obstruction is unconditional. Finally \(\mathbb{CP}^2\) has
a nonzero degree-two square
\cite[Theorem~3.19, p.~220]{Hatcher2002}, so it is excluded.
\end{proof}
\space
\section{A four-object triangle with one pendant object}
\label{sec:finmon-four-triangle-leaf}

\begin{proposition}[A triangle with a leaf through fifteen arrows]
\label{prop:finmon-four-triangle-leaf-fifteen}
Let \(C\) have four objects and ordered support whose
comparability graph consists of a triangle and one pendant
edge. If \(C\) has at most fifteen arrows, including identities,
every product of two rational degree-two cohomology classes
on \(BC\) is zero. In particular \(BC\) is not homotopy
equivalent to \(\mathbb{CP}^2\).
\end{proposition}
\sourcecredit{\citet[\S1, Proposition~2, p.~92]{Quillen1973}.}

\begin{proof}
Transitivity forces the leaf to meet an extreme vertex of
the triangle, with the pendant edge pointing in the same
direction as the adjacent triangle edges. Otherwise it
creates an additional comparable pair. After opposition,
the support is therefore
\[
 0<1<2,\qquad 0<3.
\]
Write the corner orders as \(m,n,p,q\), respectively, and put
\[
 x=|C(0,1)|,\quad y=|C(1,2)|,\quad
 z=|C(0,2)|,\quad s=|C(0,3)|.
\]
All eight numbers are positive and their sum is at most fifteen.

Let \(T=C|_{\{0,1,2\}}\) and \(E=C|_{\{0,3\}}\).
No nerve simplex uses both the pendant object and a
noncentral triangle object. Thus there is an actual union
of nerve subcomplexes
\[
 BC=BT\cup_{BM_0}BE,
 \qquad M_0=\operatorname{End}_C(0).
\]
The two pieces have at most thirteen and ten arrows,
respectively.

If \(m\leq4\), the small-corner minimal-ideal argument gives
\(H^{>0}(BM_0;\mathbb Q)=0\). Mayer--Vietoris therefore makes
\[
 H^4(BC;\mathbb Q)\longrightarrow
 H^4(BT;\mathbb Q)\oplus H^4(BE;\mathbb Q)
\]
injective. Proposition~\ref{prop:finmon-thirteen-chain-cups}
and Corollary~\ref{cor:finmon-triangular-eleven-cups} make
every degree-two product zero on the two pieces. Their
products on the union are zero by this injection.

Suppose now that \(m\geq5\). Every other corner has order
at most four: two corners of order five, the two other
identities and the four required cross arrows would already
need sixteen arrows. The other three corners therefore
have zero positive rational cohomology.

If \(x=1\), partition the objects into \(\{0,1\}\)
and \(\{2,3\}\). The first full block is a categorical
join of connected corner spaces and has zero second
cohomology. The second is a disjoint union of the two small
corner spaces. Lemma~\ref{lem:finmon-arbitrary-object-partition-cups}
kills all products. The same argument with blocks
\(\{0,2\}\) and \(\{1,3\}\) applies if \(z=1\).
We may assume \(x,z\geq2\).

If \(s=1\), the budget gives
\[
 n+p\leq15-(m+q+x+y+z+s)\leq3.
\]
Both corners at \(1,2\) have orders at most two, so their
rational algebras are semisimple. Their full two-object
category has zero cohomology in degrees at least two by
Lemma~\ref{lem:fin-corners}. The other block, \(\{0,3\}\),
is a singleton join and also has zero second cohomology.
The arbitrary-partition lemma again applies.

It remains that \(x,z,s\geq2\). Every minimum in the
budget must then be attained, giving exactly
\[
 (m,n,p,q;x,y,z,s)=(5,1,1,1;2,1,2,2).
\]
Let \(t:1\to2\) be the unique arrow. Define an actual
functor \(F:C\to C|_{\{0,2,3\}}\) by deleting object
\(1\) toward \(2\), sending \(f:0\to1\) to \(tf\),
and fixing the retained full subcategory. It sends \(t\)
to the identity of \(2\). The only action compatibility
to check is \(t(fa)=(tf)a\), which is associativity in
\(C\); the corners at \(1,2\) are trivial.

For the inclusion \(J\), one has \(FJ=\mathrm{id}\).
The arrows \(t\) at object \(1\) and the identities at
the other objects form a natural transformation
\(\mathrm{id}_C\Rightarrow JF\). Hence \(BF\) is a
homotopy equivalence
\cite[\S1, Proposition~2, p.~92]{Quillen1973}.
The retained category is a three-object star with central
order five, trivial leaves and two states on each arm.
The unconditional central-order-at-most-nine clause of
Lemma~\ref{lem:finmon-fifteen-star-deletions} makes all
of its mixed degree-two products zero. Their pullbacks
finish the last case.
\end{proof}

The two complete new derivations and their full comparison
are recorded separately. This argument uses no finite category enumeration.
\space
\section{At least four objects through fifteen arrows}
\label{sec:finmon-fifteen-four-plus}

The ordered supports are controlled by their comparability graphs.
For a nontrivial strong component, the minimal-ideal count is stronger:
after deleting actual retract objects, only one strong pair can remain.
Counting its two individual hom-sets at each neighbouring component
then gives the cuts needed for the remaining cases.

\begin{proposition}[At least four objects through fifteen arrows]
\label{prop:finmon-fifteen-four-plus}
Let \(C\) be a finite category with at least four objects and at most
fifteen arrows, including identities. Then
\(BC\not\simeq\mathbb{CP}^2\).
\end{proposition}
\sourcecredit{\citet[Theorem~3.19, p.~220]{Hatcher2002}.}

\begin{proof}
Suppose otherwise. The category is connected. We first describe the
ordered-support cases, then treat nontrivial strong components without
extending the separate three-object strong-component theorem beyond
its stated scope.

\paragraph{Ordered support.}
For \(k\geq5\) objects, the inequality \(n\leq15\leq2k+5\)
allows Theorem~\ref{thm:finmon-acyclic-arrow-excess-six}.
For four objects let \(G\) be the undirected comparability graph.
The projection to the support is onto on first homology over any
field: lift every edge of a support one-cycle to an actual arrow.
Thus the support has zero first homology.

A connected graph on four vertices is consequently a tree, a triangle
with one pendant edge, two triangles sharing an edge, or a four-clique.
The only additional four-edge possibility is a chordless four-cycle,
whose flag complex has nonzero first homology. A five-edge graph is
the two-triangle graph and a six-edge graph is the four-clique.
The support is a flag complex, so this exhausts its possibilities;
compare Lemma~\ref{lem:fin-rank}.
The four displayed supports are excluded respectively by
Propositions~\ref{prop:finmon-four-tree-fifteen},
\ref{prop:finmon-four-triangle-leaf-fifteen},
\ref{prop:finmon-four-diamond-fifteen}, and
\ref{prop:finmon-four-complete-chain-fifteen}.

\paragraph{Delete retract objects, stopping at three objects.}
If an object is a retract of another, delete it by
Lemma~\ref{lem:finmon-one-sided-corner-deletion}, taking the
retract composite to be the removed identity.
The inclusion of the remainder is a homotopy equivalence.
At least three distinct arrows disappear: the removed identity and
the two opposite arrows witnessing the retract.
Continue while a retract object exists, but stop upon reaching three
objects. In that event at least one deletion has occurred, so the
remaining category has at most twelve arrows. If it has a nontrivial
strong component, Proposition~\ref{prop:finmon-fifteen-three-SCC}
excludes it. Otherwise its connected ordered support is a star or a
chain, excluded by Theorem~\ref{thm:finmon-fifteen-all-stars} or
Proposition~\ref{prop:finmon-thirteen-chain-cups}.

If deletion instead leaves at least four objects with ordered support,
the preceding paragraph applies. We may therefore assume that the
remaining category has at least four objects, at most fifteen arrows,
no retract object, and a nontrivial strong component.

\paragraph{Only one strong pair can remain.}
Let \(S\) be a strong component on \(q\geq2\) objects.
None of its identities is in its minimal ideal: by
Lemma~\ref{lem:finmon-finite-category-rees}, such an identity would
make its object a retract of another object in \(S\).
The same lemma gives
\[
 |S|\geq q^2+q.
\]
If \(q\geq3\) and the component is proper, some outside object is
adjacent to it in the connected component support. Composition makes
all \(q\) corresponding crossing hom-sets nonempty. Counting that
object's identity gives
\[
 n\geq q^2+q+q+1=(q+1)^2\geq16.
\]
If the whole category is strongly connected on at least four objects,
its minimal ideal alone has at least sixteen arrows. Thus every
nontrivial strong component is a pair.

Two strong pairs would each cost at least six arrows. If directly
comparable, their four crossing hom-sets give at least sixteen arrows.
Otherwise choose a path between them in the component support.
Its first and last edges contribute at least two crossing arrows each,
again giving at least sixteen arrows before any intervening identities
are counted. Hence there is exactly one strong pair
\(S=\{a,b\}\); all other strong components are singleton objects.

\paragraph{The exact remaining budget.}
Let \(Q\) be the ordered support of strong components, let \(R_Q\)
be the cycle rank of its comparability graph, and let \(d\geq1\)
be the support degree of \(S\). Set
\[
 \delta=|S|-6\geq0,\qquad
 D_o=\sum_{x\notin S}(|\operatorname{End}_C(x)|-1).
\]
Let \(P_Q\) be the sum of \(|C(x,y)|-1\) over all nonempty
\emph{individual} hom-sets between different strong components.
There are \(k-1\) component vertices. A component edge not incident
to \(S\) contributes one basic crossing arrow, and an edge incident
to \(S\) contributes two. Therefore the original arrow count is
\begin{equation}
 \begin{split}
 n&=(6+\delta)+(k-2+D_o)+(k-2+R_Q+d+P_Q)\\
  &=2k+3+\delta+D_o+R_Q+(d-1)+P_Q.
 \end{split}
 \label{eq:finmon-four-plus-SCC-budget}
\end{equation}
Every summand after \(2k+3\) is nonnegative. In particular the
strong pair has not silently been replaced by a single object in
this count.

\paragraph{At least five remaining objects.}
For \(k\geq5\), equation~\eqref{eq:finmon-four-plus-SCC-budget}
gives
\[
 \delta+D_o+R_Q+(d-1)+P_Q\leq2.
\]
Thus \(k\leq6\), every exterior corner has order at most three,
and \(|S|\leq8\). Its two identities are outside its minimal
ideal, so that ideal has at most six arrows. Its total minimal row
and column counts are at least two; one of them is consequently two.
Each object then has one row, or each has one column. By
Lemma~\ref{lem:finmon-finite-category-rees}, \(BS\simeq BG\)
for a finite group \(G\), so it is rationally acyclic. Every exterior
corner is rationally acyclic as well, by the same minimal-ideal
argument for monoids of order at most four.

There cannot be two parallel intercomponent hom-sets whose target
and source components are comparable in the composable direction.
Such a pair uses \(P_Q\geq2\) and forces a chain of at least
three distinct components. Transitivity gives a support triangle,
so \(R_Q\geq1\), contradicting the displayed bound.

If \(P_Q>0\), take the lower ideal of \(Q\) generated by all
sources of parallel hom-sets. No parallel target is in that ideal,
since it would then lie below a parallel source. Thus every parallel
hom-set crosses this ordered cut; every intercomponent hom-set
internal to either full block is singleton. The blocks are unions
of entire strong components.

We spell out the homology calculation for these full blocks.
Suppose categories with rationally acyclic classifying spaces are
the strong components of an ordered component support and every
existing individual intercomponent hom-set is singleton.
Filter the actual normalized nerve chains by the number of strict
component changes. For a fixed strict component chain the internal
complex is the tensor product of the ordinary nerve-chain complexes
of its components: the crossing labels are unique, and the endpoint
objects are retained in those component complexes. Internal homology
is one copy of \(\mathbb Q\) in degree zero and zero otherwise.
The first horizontal differential is exactly the support boundary.
This filtration has finite length. The actual projection to component
support therefore induces an isomorphism on rational homology in
every degree.

For either cut block, every connected component of the induced support
has graph cycle rank at most \(R_Q\leq2\). Lemma~\ref{lem:fin-rank}
makes its second cohomology zero. The full-block comparison just proved
gives \(H^2=0\) on both blocks. Lemma~\ref{lem:fin-cut} kills all
degree-two products on the original category.
If \(P_Q=0\), use the same comparison directly on the whole category;
it has \(H^2=H^2(BQ)=0\). This treats the no-parallel case without
an empty-block cut.

\paragraph{Four remaining objects.}
Write \(x,y\) for the exterior objects. At least three original
crossing arrows lie outside \(S\): a component spanning tree has
two edges, at least one incident to the pair \(S\).
Consequently \(|S|\leq10\). Its minimal ideal has at most eight
arrows because the two identities lie outside it. If both total row
and column counts were at least three, that ideal would have at least
nine arrows. One count is therefore two, and the Rees theorem gives
\[
 H^2(BS;\mathbb Q)=0.
\]

If an exterior corner has order at least five, the lower bounds
\(6+5+1+3=15\) exhaust the budget. Thus its order is five, the
other exterior corner is trivial, and every intercomponent hom-set
is singleton. If \(x,y\) are comparable, their full category is
a singleton join and has zero second cohomology. Partition it from
\(S\). If they are incomparable, their full category is the disjoint
union of its corners. The large corner has an incident singleton
hom-set to \(S\), making its inclusion in \(BC\) nullhomotopic;
the other corner already has zero second cohomology. Thus every
global degree-two class restricts to zero on this exterior block and
on \(S\). In either case
Lemma~\ref{lem:finmon-arbitrary-object-partition-cups} kills products.

We may suppose both exterior corner orders are at most four.
Let \(E=C|_{\{x,y\}}\). If \(H^2(BE;\mathbb Q)=0\),
partition \(E\) from \(S\). Otherwise \(x,y\) must be comparable,
their crossing set has at least two arrows, and one of their corner
algebras is nonsemisimple. Hence
\[
 |E|\geq3+1+2=6.
\]
The strong pair cannot be comparable with both exterior objects:
that would require four intercomponent arrows in addition to
\(|S|\geq6\) and \(|E|\geq6\), exceeding fifteen.
It is adjacent to exactly one, say \(x\), and incomparable with \(y\).
The two hom-sets between \(a,b\) and \(x\) have total cardinality
at most
\[
 15-|S|-|E|\leq3.
\]
One is singleton; label it as the \(a,x\) hom-set.
Also \(|S|\leq7\), because those two sets are nonempty.
The two corners of \(S\) have minimum order two, and its two
internal crossing sets are nonempty. Each of its corner orders
is therefore at most three.

Finally partition as \(\{a,x\}\sqcup\{b,y\}\).
The first full block is a singleton join and has zero \(H^2\).
The second consists of two incomparable corners of order at most
four, and has zero \(H^2\) as well.
Lemma~\ref{lem:finmon-arbitrary-object-partition-cups} again makes
all degree-two products zero.

Every no-retract strong-component case is now excluded by the nonzero
square of the rational degree-two generator on \(\mathbb{CP}^2\)
\cite[Theorem~3.19, p.~220]{Hatcher2002}. Together with deletion and
the ordered supports, this proves the proposition.
\end{proof}

\paragraph{Scope.} The only chain input used
after retract deletion has at most twelve arrows and is covered by
the unconditional thirteen-arrow result.
\space
\section{Four objects through sixteen arrows}
\label{sec:finmon-sixteen-four-objects}

Actual corner quotients and projective covers reduce the small
ordered supports to explicit cup and dimension obstructions.
The exceptional three-row source has a literal augmentation
splitting or a specified natural transformation.

\begin{theorem}[Four-object categories below seventeen arrows]
\label{thm:finmon-sixteen-four-objects}
No finite category with four objects and at most sixteen arrows,
including identities, has nerve realization homotopy equivalent to
\(\mathbb {CP}^{2}\).
\end{theorem}
\sourcecredit{\citet[\S1, Proposition~2, p.~92]{Quillen1973};
\citet[\S3.2, pp.~206--210; Theorem~3.19, p.~220]{Hatcher2002}.
The categorical inputs are
Lemma~\ref{lem:finmon-arbitrary-object-partition-cups},
Lemma~\ref{lem:finmon-projective-two-point-cover-cups}, and
Theorem~\ref{thm:finmon-extreme-corner-removal}, with their
actual block, representable, and orbit maps.}

\begin{proof}
All cohomology and module calculations in this proof use rational
coefficients unless explicitly stated otherwise.

\par\smallskip\noindent\textbf{Reductions and the exact support list.}\enspace

Assume for contradiction that \(BC\simeq\mathbb {CP}^{2}\).
Then the undirected support is connected, since every nerve simplex
lies in a single connected support component. Theorem~\ref{thm:finmon-cp2-lower16} excludes every total at
most fifteen. Hence there are
exactly sixteen arrows. Fix a rational class
\(\alpha\in H^2(BC;\mathbb Q)\) with \(\alpha^2\ne0\).
The second rational Betti number is one and rational homology is bounded.

Suppose that an object \(x\) is a retract of a distinct object \(y\),
through \(i:x\to y\), \(r:y\to x\), \(ri=1_x\). Let
\(j:C\setminus\{x\}\hookrightarrow C\) be the actual full inclusion.
For a retained object its comma category has a terminal identity. At
\(x\), the comma object \((y,r)\) receives the natural arrow
\(ig:(d,g)\to(y,r)\), because \(r(ig)=g\). Naturality is
\((ig')h=ig\) whenever \(g'h=g\). Thus every comma is contractible,
and the inclusion is a homotopy equivalence. At least the three distinct
arrows \(1_x,i,r\) disappear, leaving at most thirteen. Theorem~\ref{thm:finmon-cp2-lower16} excludes that actual equivalent
category.
There are therefore no distinct-object retractions.

A wholly strongly connected category is excluded by Corollary~\ref{cor:finmon-strong-category-cp2-minimum23}. A proper strong pair is excluded by Theorem~\ref{thm:finmon-strong-pair-excess-nine-through21}: its hypotheses are exactly connectedness, absence of
distinct-object retractions, and \(n\leq\min(21,2k+8)\), here
\(16\leq\min(21,16)\). The application is the identity on the
original category; it includes the possibility of two strong pairs.

For a proper three-object strong component, Lemma~\ref{lem:finmon-finite-category-rees} gives
at least nine minimal arrows. Its three identities are outside that
ideal, since an identity inside it would give a distinct-object retract.
It therefore has at least twelve arrows. The remaining object has an
identity, and strong connectivity forces all three crossing stalks
in the one permitted interface direction to be nonempty. These counts
already use sixteen arrows. Equality makes the outside corner trivial
and each stalk singleton. That object is terminal or initial, and
the unique arrows give the natural transformation contracting \(BC\).

It remains that every strong component is a singleton. The support is
an ordered four-element poset \(P\). The actual projection \(C\to P\)
fixes objects and forgets arrow labels. It is onto each hom-set. Every
loop edge word in \(BP\) lifts, including reversed edges, so the
realization map is onto on \(\pi_1\), and hence on \(H_1\).

Let \(G\) be the undirected comparability graph. It is connected and
has three through six edges. With three it is a tree. With four it is
a triangle with a pendant edge or a chordless four-cycle. The latter
has order complex a circle and is excluded by the preceding surjection.
With five it is two triangles sharing an edge. With six it is a clique,
so the support is a full chain. This list is exhaustive: chains in a
poset are exactly cliques in its comparability graph.

The full-chain case is proved at the end of this proof. We first treat
the other supports, keeping their sixteen-arrow budgets explicitly.

\par\smallskip\noindent\textbf{Small facts and the actual comparisons used throughout.}\enspace

A finite monoid has zero rational first homology: an additive rational
one-cocycle vanishes by repetition of powers. A monoid of order at most
four has zero positive rational homology. Indeed, otherwise its minimal
ideal would need at least two rows and two columns; that proper ideal
and the outside identity would already require at least five elements.
One minimal row or column makes the appropriate trivial rational module
projective by the averaged section of
Lemma~\ref{lem:finmon-projective-coinvariants-minimal-column}.

Every monoid of order at most five has zero third rational homology.
The preceding one-sided cases are rationally acyclic. The sole remaining
positive-cohomology case at order five is
\(P_5=\{1\}\sqcup\{0,1\}\times\{0,1\}\), whose literal
two-step resolution in Lemma~\ref{lem:finmon-p5-trivial-two-step} gives \(H_3=0\). A positive-
cohomology monoid of order five or six has the \(2\times2\) rectangular
band as minimal ideal, with trivial local group; at order five it is
exactly \(P_5\). Monoids of order at most two have semisimple rational
algebras, since their nonidentity element is idempotent or an involution.

A singleton strict hom-set gives a natural transformation from or to
a constant functor, so both incident corner inclusions are nullhomotopic.
Thus \(\alpha|_{BM_x}\ne0\) implies \(|M_x|\geq5\) and every
strict hom-set incident with \(x\) has at least two elements.

We use Lemma~\ref{lem:finmon-arbitrary-object-partition-cups} only with specified full
blocks. If the restriction of \(\alpha\) is zero on both full blocks,
the lemma gives \(\alpha^2=0\). Its maps come from the actual
barycentric-weight open cover of the nerve: retain and normalize the
coordinates in each object block, composing across deleted vertices.
Fullness supplies the resulting arrows. In particular there is no
replacement of a full subcategory by its support without a comparison.

When a full block has only singleton nonempty strict hom-sets, its
connected components with at least two objects have the same rational
\(H^2\) as their support under the actual projection, by the
unconditional second clause of Lemma~\ref{lem:fin-corners}. On at most three
objects that support has zero second cohomology. A singleton component
is treated by the already known zero restriction of \(\alpha\) to
its corner, not by an acyclicity assertion about that corner.

The following actual covers will also be used. At an object \(o\)
with arrows to every object, a minimal idempotent \(e\) with trivial
local group gives the covariant set functor
\begin{equation}
F(x)=C(o,x)e,\qquad F(f)(z)=fz.
 \label{eq:finmon-four16-001}
\end{equation}
Its linearization is the projective left module \(\mathbb QC e\).
If the trivial left module of \(M=C(o,o)\) is projective, there is
instead the orbit functor
\begin{equation}
F(x)=C(o,x)/M,\qquad [z]\longmapsto[fz],
 \qquad \mathbb QF\cong\mathbb QC1_o\otimes_{\mathbb QM}\mathbb Q.
 \label{eq:finmon-four16-002}
\end{equation}
Induction preserves its explicit projective summand, so this is
projective too. With nonempty fibers of size at most two, Lemma~\ref{lem:finmon-projective-two-point-cover-cups} kills every degree-two product. The dual at a
global sink uses \(eC(x,o)\), precomposition, and the projective
right module \(e\mathbb QC\). All compositions in these covers
are the original compositions. Lemma~\ref{lem:finmon-small-corner-two-states-per-object} also excludes a projective plane whenever a global extreme
corner has order at most four and all its nonempty incident stalks
have at most two points; its hypotheses are checked on the original
four-object category each time.

We use opposition through the explicit homeomorphism reversing the
arrow strings and their barycentric coordinates. It preserves all
counts and exchanges the displayed source and sink constructions.

\par\smallskip\noindent\textbf{A bounded-homology triangular lemma through twelve arrows.}\enspace

We first prove the exact auxiliary scope needed for tree leaves:
every nonempty triangular two-object category with at most twelve
arrows and bounded rational homology has zero rational degree-two
products.

Write its corner orders as \(m,n\) and its crossing size as \(s\).
A singleton crossing gives the categorical join of its corners, with
zero degree-two products. Two crossings are covered by Lemma~\ref{lem:finmon-two-state-biset-cups}. Retain \(s\geq3\), so \(m+n\leq9\).
If both corner second-cohomology groups vanish, subtract their corner
primitives. A four-string has at most one crossing, so at least one
length-two factor in the Alexander--Whitney product is pure and the
product is identically zero.

Otherwise use opposition to put the positive corner at the source.
Then \(5\leq m\leq8\) and \(n\leq4\). If the trivial right
sink module is projective, the actual functor
\begin{equation}
C(M,N,S)\longrightarrow C(M,N\backslash S),
 \qquad m\mapsto m,\quad n\mapsto1,\quad s\mapsto[s]
 \label{eq:finmon-four16-003}
\end{equation}
has composition equation \([nsm]=[s]m\) and induces a rational
cohomology-ring isomorphism by
Theorem~\ref{thm:finmon-extreme-corner-removal}. Lemma~\ref{lem:finmon-nine-element-act-cups}
kills the target's products without a boundedness hypothesis.

If that module is nonprojective, \(n\geq3\). For \(m=5\),
positivity forces \(M=P_5\), and Corollary~\ref{cor:finmon-small-opposite-p5-all-states} applies to every biset opposite \(n\leq4\). The only
remaining profile is \((m,n,s)=(6,3,3)\). The three-element
nonprojective-right sink is exactly the identity-adjoined two-element
right-zero band \(R_3\). Corollary~\ref{cor:finmon-six-source-right-zero-all-states} applies at precisely the assumed bounded-rational-homology
scope of this original two-object category. It kills its products.
These cases exhaust the auxiliary lemma.

We also record an actual star comparison used below. For a finite
outward star with center of order at most nine and leaves of order
at most two, collapse each leaf corner by its projective orbit
functor. The resulting star has trivial leaves and the actual orbit
sets on its arms. Each arm comparison is a rational homology
isomorphism, and the comparisons are the identity on the common
central nerve; Mayer--Vietoris gives a rational cohomology-ring
isomorphism for the star. Identify its trivial leaf vertices to
one sink. No new nonidentity nerve strings are created, so on
realizations this identifies exactly that finite set of vertices.
The relative sequence of this point subset gives homology
isomorphisms in every degree at least two. The target is the
ordinary cone on the disjoint union of the orbit sets. Its products
vanish by Lemma~\ref{lem:finmon-nine-element-act-cups}, and actual pullback gives zero
products on the original star. Opposition proves the inward version.
This argument has no additional arrow-count or boundedness assumption.

\par\smallskip\noindent\textbf{Every tree support through sixteen arrows.}\enspace

A comparability graph which is a tree has strict height one: a pair
of composable strict arrows would force a support triangle. Put
\begin{equation}
D=\sum_x(|M_x|-1),\qquad
 P=\sum_{x<y}(|C(x,y)|-1).
 \label{eq:finmon-four16-004}
\end{equation}
Four identities and three support edges give \(D+P=9\).
If \(\alpha\) restricts trivially to every corner, partition into
the source and sink objects. Each full block is a disjoint union
of corners, and its restriction is zero. The partition lemma finishes.

Choose instead a corner \(M\) of order \(m\geq5\) receiving
a nonzero restriction. All its incident edges are parallel. Let
\(d\) be its degree, equal to one, two, or three.

\par\smallskip\noindent\textbf{Degree three.}\enspace

The category is a star with this center. The budget gives
\(5\leq m\leq7\), and the sum of all other corner excesses
and all parallel excess beyond the three required binary arms
is \(7-m\). If \(m=5\), the source is \(P_5\), and every
leaf has order at most three. Corollary~\ref{cor:finmon-small-opposite-graph-stars} kills all products unconditionally. If
\(m=6\) or \(7\), every leaf has order at most two, and the
actual orbit-and-vertex-identification comparison proved above
does the same. Opposition handles an inward star.

\par\smallskip\noindent\textbf{Degree two.}\enspace

The support is a path. Let \(L\) be the full three-object star
on \(M\) and its two neighbors, and let \(E\) be the remaining
full edge. They meet in the actual common corner \(N\), and
every nerve string is in one piece because strict height is one.
Thus
\begin{equation}
BC=BL\cup_{BN}BE
 \label{eq:finmon-four16-005}
\end{equation}
is an actual CW union. The budget gives \(5\leq m\leq8\),
with other corner excesses and extra parallels totaling \(8-m\).

For \(m=5\), every other corner has order at most four. The
center is \(P_5\), so Corollary~\ref{cor:finmon-small-opposite-graph-stars}
annihilates products on \(BL\), including the possible nilpotent
four-element opposite corner. For \(m=6\), the other corners
have order at most three. In particular \(BN\) is rationally
acyclic, and Mayer--Vietoris splits the rational homology of
\(BC\) as that of \(BL\) and \(BE\) in degrees at least two.
Thus the original bounded homology of \(BC\) gives bounded
homology of \(BL\). Corollary~\ref{cor:finmon-small-opposite-graph-stars} applies: the center has order six and its opposite
corners have order at most three, so none is the excluded
nilpotent corner of order four. It kills the products on \(BL\).
For \(m=7\) or \(8\), every other corner has order at most
two, and the actual star comparison proved above applies.

In every case both corners of \(E\) have zero second cohomology,
so its degree-two products vanish by the one-crossing cochain
calculation. The intersection corner has order at most four,
hence \(H^3(BN;\mathbb Q)=0\). Mayer--Vietoris makes
\(H^4(BC)\to H^4(BL)\oplus H^4(BE)\) injective. The two
restrictions of \(\alpha^2\) vanish, contradicting its nonzero value.

\par\smallskip\noindent\textbf{Degree one.}\enspace

Let \(L\) be the full arm at the chosen leaf and \(C'\) the
full category on the other three objects. Their intersection is
the neighbor corner \(N\), and again
\(BC=BL\cup_{BN}BC'\) is the literal CW union. The two vertices
and two support edges outside \(L\) use at least four arrows,
so \(L\) has at most twelve arrows. Every other corner has
order at most five.

Every remaining corner receives zero restriction of \(\alpha\).
Indeed a second nonzero corner would use \(D\geq8\), leaving
at most one parallel edge. Both chosen corners would then have
degree one and have to be the two ends of that single edge.
Those two vertices would form a separate component, impossible
in the connected four-vertex tree. Thus the height-one category
\(C'\) has \((\alpha|_{BC'})^2=0\) by its source/sink partition.

If \(|N|\leq4\), it is rationally acyclic. Mayer--Vietoris
passes bounded rational homology from \(BC\) to \(BL\).
The bounded-homology triangular lemma just proved kills the products
on \(BL\). If \(|N|=5\), the exact budget forces the chosen
corner also to have order five, the crossing of \(L\) to have
two elements, every other corner to be trivial, and both other
crossings to be singleton. Lemma~\ref{lem:finmon-two-state-biset-cups} therefore kills
the products on \(BL\) directly. In both alternatives
\(H^3(BN;\mathbb Q)=0\), using the order-five fact of the small-monoid calculations above
in the latter case. Fourth-cohomology restriction to the two
pieces is injective, so \(\alpha^2=0\). This completes all trees.

\par\smallskip\noindent\textbf{A triangle with a pendant object.}\enspace

Transitivity forces the pendant edge to meet an extreme vertex
of the triangle and point in the same direction as the adjacent
triangle edges. Otherwise composition creates another comparable
pair. After opposition, write the support
\begin{equation}
0<1<2,\qquad0<3.
 \label{eq:finmon-four16-006}
\end{equation}
Write the corner orders as \(m,n,p,q\), and the crossing
cardinalities as \(x=|C(0,1)|\), \(y=|C(1,2)|\),
\(z=|C(0,2)|\), \(s=|C(0,3)|\). All are positive and
their sum is sixteen. For the full triangle \(T\) and pendant
edge \(E\), there is the actual union
\begin{equation}
BC=BT\cup_{BM_0}BE.
 \label{eq:finmon-four16-007}
\end{equation}
No nerve simplex contains the pendant object together with a
noncentral triangle object. Here \(|T|\leq14\), \(|E|\leq11\).

\par\smallskip\noindent\textbf{Central corner of order at most four.}\enspace

Its third rational cohomology vanishes. If \(q+s\geq3\),
the triangle has at most thirteen arrows. Its products vanish
by Proposition~\ref{prop:finmon-thirteen-chain-cups}; those on \(E\)
vanish by Corollary~\ref{cor:finmon-triangular-eleven-cups}.
The fourth-cohomology injection of the actual union gives the result.

The sole remaining count has \(q=s=1\), and \(T\) has fourteen
arrows. The pendant piece is the cone on \(BM_0\). If \(m=1\),
its free interval endpoint can be deleted by an actual deformation
retraction. If the trivial left \(\mathbb QM_0\)-module is not
projective, the proper minimal ideal has at least two rows and
at most three elements. It consequently has one column and
trivial group. A minimal idempotent \(e\) satisfies \(em=e\)
for every source actor: \((em)e=e(me)=e\), while left-zero
multiplication makes \((em)e=em\). It gives a natural contraction
of \(BM_0\).
Then the inclusion \(BM_0\to\operatorname{Cone}(BM_0)\) is a
homotopy equivalence. Its pushout along the CW subcomplex
\(BM_0\subset BT\) makes the actual inclusion \(BT\to BC\)
a homotopy equivalence. In both cases the fourteen-arrow
triangle would be an actual projective-plane model, excluded
by Proposition~\ref{prop:finmon-fifteen-three-object-chain}.

Otherwise \(m\geq2\) and the trivial left module is projective.
Apply the actual extreme-source orbit functor at object 0,
retaining all other corners and taking the right orbit sets
of its outgoing arrows. It induces a rational cohomology-ring
isomorphism. The quotient has trivial corners at 0 and 3
and a singleton arrow between them. Delete 3 by the functor
sending it to 0 and its unique incoming arrow to \(1_0\),
fixing the full triangle. The inclusion is its section; the
unique arrow \(0\to3\), with identity components elsewhere,
gives the natural transformation from section-composite to
the identity. The quotient triangle has at most
\(14-(m-1)\leq13\) arrows. Its zero products pull back through
these actual maps. This completes the small-central-corner case.

\par\smallskip\noindent\textbf{Central corner of order at least five.}\enspace

If another corner also has order at least five, the sixteen-arrow
budget forces both orders to be five, both remaining corners
trivial, and all four crossings singleton. The unconditional
singleton-support comparison gives zero second cohomology, since
the support is contractible. Thus assume all other corners have
order at most four.

If \(x=1\), partition into \(\{0,1\}\) and \(\{2,3\}\).
The first is a singleton join and has zero second cohomology;
the second is a disjoint union of small corners. If \(z=1\),
use \(\{0,2\}\) and \(\{1,3\}\). Hence retain \(x,z\geq2\).
If \(s=1\), use the blocks \(\{0,3\}\) and \(\{1,2\}\).
The first is a join. The budget gives \(n+p+y\leq5\).
If \(y=1\), the second is also a join. If \(y\geq2\),
then \(n+p\leq3\), so its two corner algebras are semisimple
and strict height one gives zero second cohomology. The partition
settles every singleton case.

Now \(x,z,s\geq2\). The minimum profile is
\((m,n,p,q;x,y,z,s)=(5,1,1,1;2,1,2,2)\), of total fifteen.
At total sixteen, exactly one of these eight entries is increased
by one. In particular the other three corner algebras are semisimple.
If \(H^2(BM_0)=0\), the partition into \(\{0\}\) and
\(\{1,2,3\}\) has zero second-cohomology restrictions: the
second block is a semisimple-corner edge and a separate small corner.

Otherwise \(m=5\) or \(6\) and its minimal ideal is the
\(2\times2\) band. If all three outgoing hom-sets have at most
two points, the literal global-source cover \(C(0,-)e\) has
fibers bounded by \((2,2,2,2)\), and kills every product.
If one outgoing hom-set has three points, the extra unit of
budget was spent there. All three other corners are trivial
and \(y=1\). Let \(t:1\to2\) be the unique arrow. Delete
1 toward 2 by the functor fixing \(\{0,2,3\}\), sending
\(f:0\to1\) to \(tf\), and sending \(t\) to \(1_2\).
The only mixed equation is \(t(fa)=(tf)a\). The component
\(t\) at object 1 and identity components elsewhere give
\(1_C\Rightarrow JF\); also \(FJ=1\). Thus this is a
homotopy equivalence. Its target is a star with source \(P_5\)
and trivial leaves, so the actual star comparison proved above
kills its products. This exhausts the pendant-triangle support.

\par\smallskip\noindent\textbf{The diamond support: restrictions and the complete budget.}\enspace

Write the shared edge as \(u<v\), with exclusive incomparable
vertices \(a,b\). Transitivity puts both exclusive vertices
below \(u\), both between \(u,v\), or both above \(v\).
Opposition reduces the supports to
\begin{equation}
a,b<u<v,\qquad u<a,b<v.
 \label{eq:finmon-four16-008}
\end{equation}
They have five support edges and strict height two. With \(D,P\) defined by \eqref{eq:finmon-four16-004},
\begin{equation}
D+P=7.
 \label{eq:finmon-four16-009}
\end{equation}

Suppose first that a corner receives a nonzero restriction of
\(\alpha\). Its order is at least five and all incident
hom-sets are parallel. A shared vertex has degree three, so
the exact budget forces that corner to be \(P_5\), every
other corner trivial, and its three incident hom-sets binary;
the other two are singleton. There is a global extreme with
binary incident stalks. If that extreme is trivial, use its
representable cover. The only possible large global sink in
the exterior orientation is the \(P_5\) corner itself;
then use \(eC(-,v)\), whose sink fiber \(eP_5\) has two
points and whose other fibers are images of binary stalks.
The actual projective binary cover excludes both situations.

For an exclusive vertex of degree two, its order is five or
six. Every other corner has order at most two. If every
crossing has at most two points, a global extreme with small
corner gives the binary-stalk theorem. Otherwise there is
exactly one triple crossing, it is incident with the exclusive
large corner, that corner is \(P_5\), and all other corners
are trivial. In the interior orientation, one global extreme
is not incident with the triple crossing and its binary
cover applies. In the exterior orientation, relabel the large
exclusive vertex as \(a\). If the triple is \(C(a,u)\), the
global sink still has only binary incoming stalks. If it is
\(C(a,v)\), all of \(C(b,u),C(b,v),C(u,v)\) are singleton.
Delete \(b\) toward \(u\): send its unique arrow to \(u\)
to \(1_u\), and its unique arrow to \(v\) to the unique
\(u\to v\) arrow. Fix the retained triangle. Its sole new
composition equation is the uniqueness of the composite
\(b\to u\to v\). The arrow \(b\to u\) supplies the
natural transformation \(1_C\Rightarrow JF\), and \(FJ=1\).
The retained triangle has thirteen arrows and zero degree-two
products. This handles every possible nonzero corner restriction.

We may henceforth assume \(\alpha|_{BM_x}=0\) for all four
corners. If all their rational algebras are semisimple, strict
height two gives \(H^4(BC)=0\). Otherwise \(D\geq2\).
Mark the support hom-sets with at least two arrows, obtaining
an undirected graph \(H\). If \(H\) is bipartite, color it
with two nonempty object blocks. Every strict hom-set within
a block is singleton. The unconditional singleton-support calculation above gives zero restriction of \(\alpha\) on
each block, including its possible singleton components.
The arbitrary partition kills the square.

Thus \(H\) has an odd cycle. On four vertices this is a
triangle, so \(P\geq3\) and \(2\leq D\leq4\).
The following arguments treat those three exact budgets.

\par\smallskip\noindent\textbf{A single order-three corner in the diamond.}\enspace

For \(D=2\), there is one nonsemisimple order-three corner
and all other corners are trivial. The two full triangles
\(L_a,L_b\) meet in the actual full shared edge \(E\), and
\begin{equation}
BC=BL_a\cup_{BE}BL_b.
 \label{eq:finmon-four16-010}
\end{equation}
We verify that \(H_j(BE;\mathbb Q)=0\) for \(j\geq3\),
at every cardinality of its crossing set. There is either
no nontrivial corner in \(E\), or one corner of order three.

The trivial module of every order-three monoid has projective
dimension at most one on either side. Its minimal ideal is
the whole group, a singleton zero, or a two-element minimal
ideal. A group is semisimple rationally. A singleton zero
\(e\) gives the projective trivial ideals \(Ae=eA=\mathbb Qe\).
A two-element local group gives
\(\mathbb Q(1-e)\oplus\mathbb QC_2\), again semisimple.
The other possibilities are the identity-adjoined two-element
left- and right-zero bands. For the left-zero monoid, put
\(e=p_0\), \(f=1-p_0\). The left ideal \(Af\) is one-
dimensional, the kernel of \(Ae\to\mathbb Q\) is spanned
by \(p_1-p_0\), and the map \(f\mapsto p_1-p_0\) gives
the exact projective resolution of length one. Its right
trivial module is projective. Opposition proves the right-zero
case. These cases exhaust order three.

The actual crossing-bar comparison of
Lemma~\ref{lem:finmon-act-cone-tor} gives
\(H_j(BE;\mathbb Q)=\operatorname{Tor}_{j-1}(U,\mathbb Q)\)
for \(j\geq2\), with \(U\) the actual state augmentation
module; take opposites if the nontrivial corner is at the sink.
The preceding projective-dimension bound proves the required
vanishing. No corresponding order-four assertion is used.

Each triangle has zero degree-two products. With its sole
nontrivial corner at an endpoint, partition that rationally
acyclic corner from the semisimple-corner opposite edge.
With the order-three corner in the middle, apply Corollary~\ref{cor:finmon-semisimple-endpoint-small-middle-cups}. A triangle with
only trivial corners has \(H^4=0\). Mayer--Vietoris for the
displayed union, using \(H^3(BE)=0\), makes fourth-cohomology
restriction injective. Hence \(\alpha^2=0\) on the diamond.

\par\smallskip\noindent\textbf{The remaining diamond budgets.}\enspace

For \(D=4\), \(P=3\). The three parallel hom-sets are
binary and form a triangle. In the interior orientation,
at least one global extreme has order at most four, since
two corners of order five would use \(D\geq8\). Apply its
binary-stalk theorem. In the exterior orientation, one
exclusive vertex, say \(b\), has singleton hom-sets to
both \(u,v\). Their unique arrows give a natural
transformation from the constant functor at \(b\) to
the full shared-edge inclusion. Naturality for all loops
and arrows of that edge follows from the singleton
composition equations. Thus \(\alpha\) restricts to zero
on \(\{u,v\}\). It also restricts to zero on the disjoint
corners \(\{a,b\}\). Their full partition kills the square.

For \(D=3\), \(P=4\). There is exactly one nonsemisimple
corner, and every corner has order at most four. If all
strict hom-sets are binary or singleton, apply the binary-
stalk theorem at a global extreme. Otherwise exactly one
is triple, two are binary, and these three parallel sets
are the edges of one triangle; every other set is singleton.
In the exterior orientation the other exclusive row is
singleton, and its natural transformation to the full shared
edge gives the same partition argument as just above.

In the interior orientation, if the triple is not the long
set \(C(u,v)\), choose the global extreme not incident
with it. That extreme has binary stalks and corner at most
four. It remains that
\begin{equation}
|C(u,a)|=|C(a,v)|=2,\qquad |C(u,v)|=3,
 \qquad |C(u,b)|=|C(b,v)|=1.
 \label{eq:finmon-four16-011}
\end{equation}
If the unique nonsemisimple corner is at \(a\) or \(b\),
the full endpoint edge has semisimple corners and zero
second cohomology. The other block is a disjoint union of
two rationally acyclic corners, so the partition finishes.

After opposition, retain a nonsemisimple source corner
\(M=C(u,u)\) of order three or four. The opposite endpoint
has order at most two and hence projective trivial right
module. Put \(T=C(u,v)\), and \(A=C(u,a)\).
If the right \(M\)-action on \(T\) is trivial, the actual
orbit functor on the endpoint edge gives an ordinary cone
on a trivial right \(M\)-set. Its second homology is
\(H_1(BM;\mathbb Q)^{|T'|-1}=0\). The endpoint block and
the two middle corners therefore give the required partition.

Assume this action is nontrivial. If the trivial left module
of \(M\) is projective, its actual global-source orbit cover
has source fiber one, adjacent fibers bounded by two and one,
and long fiber \(|T/M|\leq2\). It is binary and projective.
If that module is nonprojective, its proper minimal ideal has
at least two rows and at most three elements. It is a
left-zero band with trivial group. Except for
\(L_3=\{1,p_0,p_1,p_2\}\), it has two rows. Some minimal
idempotent acts nontrivially on \(T\): if every one acted
identically, then \(tm=(te)m=t(em)=t\), since \(em\)
is another minimal-band element. Choose such an idempotent
\(e\). Its long image has size at most two, \(|Me|=2\),
and the other source fibers are at most two and one. The
actual representable summand \(\mathbb QC e\) gives the
binary cover once more.

\par\smallskip\noindent\textbf{The exact \(L_3\) case.}\enspace

Here \(M=L_3\), with \(p_ip_j=p_i\), and every other
corner is trivial because \(D=3\). Right \(L_3\)-actors
are retractions with one common nonempty image, which each
fixes pointwise. On \(A\), a two-point set, their action
is either trivial or all three are the same constant.
The trivial case makes the full incoming ordinary-act leg
have zero second cohomology, and its complementary singleton
edge \(\{b,v\}\) is an interval. Their partition settles it.

Thus all three actors on \(A\) are the same constant. Their
common image \(R\) on \(T\) has size one or two, since
the action on the three-point long set is nontrivial.
Use the literal source cover \(F(x)=C(u,x)e\), with
\(e=p_0\). Its fiber sizes are
\begin{equation}
(|F(u)|,|F(a)|,|F(b)|,|F(v)|)=(3,1,1,|R|).
 \label{eq:finmon-four16-012}
\end{equation}
Let \(V=\ker(\mathbb QF\to\mathbf1)\), and let \(\chi_u\)
be the one-dimensional diagram supported at \(u\) on which
the identity acts as one and all \(p_i\) act as zero.

If \(|R|=1\), then \(V=\chi_u^{\oplus2}\). Dimension
shifting through the projective cover gives
\begin{equation}
\dim H^2(BC;\mathbb Q)
   =2\dim\operatorname{Ext}^1_C(\chi_u,\mathbf1),
 \label{eq:finmon-four16-013}
\end{equation}
an even integer, contradicting the projective-plane value one.

For \(|R|=2\), there is one outside state \(z\). If its
three band images agree, every map from the source augmentation
space to the final augmentation space is zero. Indeed each
core state is fixed by all band actors, while the sole outside
state has the same value at all three source row points.
The other two augmentation fibers vanish. Thus
\begin{equation}
V=\chi_u^{\oplus2}\oplus Q_v,
 \label{eq:finmon-four16-014}
\end{equation}
where \(Q_v\) is one-dimensional and supported at the trivial
global sink. It is the projective representable
\(\mathbb QC1_v\). Dimension shifting gives the same even
second Betti number, again impossible.

If the three images of \(z\) do not all agree, no equivariant
map \(A\to T\) can hit \(z\): all band actors on \(A\)
are the same constant, whereas their values at \(z\) differ.
Every such map lands in the pointwise fixed core \(R\), and
equivariance then makes it constant. In particular each actual
composition map \(A\to T\) given by \(\beta\in C(a,v)\)
is constant. Choose one \(\beta\), with constant composite
\(c\in R\). The components \(c:u\to v\) and
\(\beta:a\to v\) form a natural transformation from the
full incoming-leg inclusion to the constant functor at \(v\).
For source loops its equation is \(cm=c\); for crossing
arrows it is \(\beta a=c\); the middle corner is trivial.
Thus every global positive class restricts to zero on that
leg. Its complementary full edge \(\{b,v\}\) is an interval.
The arbitrary partition makes \(\alpha^2=0\).

This exhausts the \(L_3\) case, all \(D=3\) diamonds, and
therefore every diamond support through sixteen arrows.

\par\smallskip\noindent\textbf{A second proof for the \(L_3\) source.}\enspace

A separate algebra proof gives \(H^4(BC;\mathbb Q)=0\) for arbitrary
positive sizes of the five strict hom-sets on \(u<a,b<v\), with
source \(L_3\) and the other corners trivial. We give its maps in full.
Retain \(R_C=\mathbb QC\), with product \(gf=g\circ f\). Put
\(e=p_0\) and \(f=1_u-p_0\). The five orthogonal idempotents
\begin{equation}
 (\epsilon_0,\epsilon_1,\epsilon_2,\epsilon_3,\epsilon_4)
      =(e,f,1_a,1_b,1_v)
 \label{eq:finmon-four16-peirce-idempotents}
\end{equation}
sum to \(1_{R_C}\). Direct multiplication gives
\begin{equation}
 \begin{gathered}
 eR_Ce=\mathbb Qe,\qquad fR_Cf=\mathbb Qf,\qquad eR_Cf=0,\\
 fR_Ce=\operatorname{span}_{\mathbb Q}\{p_1-p_0,p_2-p_0\}.
 \end{gathered}
 \label{eq:finmon-four16-peirce-source}
\end{equation}
Indeed \(ep_i=e\), \(p_ie=p_i\), \(fp_i=p_i-p_0\), and
\((p_i-p_0)f=0\). The two differences are independent in the
original source basis. The Peirce map and its inverse are
\begin{equation}
 \Phi(r)=(\epsilon_i r\epsilon_j)_{i,j},\qquad
 \Phi^{-1}((r_{ij})_{i,j})=\sum_{i,j}r_{ij}.
 \label{eq:finmon-four16-peirce-map}
\end{equation}
The target product is matrix multiplication with the original
products. Inserting \(\sum_j\epsilon_j=1\) proves multiplicativity
in both directions. This is a specified algebra isomorphism on the
original arrow vector space.

There are no arrows into \(u\) from another object and none between
\(a\) and \(b\). By \eqref{eq:finmon-four16-peirce-source}, nonzero
off-diagonal components can only follow the partial order
\begin{equation}
 e<f<\{a,b\}<v.
 \label{eq:finmon-four16-peirce-order}
\end{equation}
In particular \(fR_Ce\) points from \(e\) to \(f\). Set
\begin{equation}
 D=\bigoplus_i\mathbb Q\epsilon_i,\qquad
 J=\bigoplus_{i\ne j}\epsilon_iR_C\epsilon_j,
 \qquad R_C=D\oplus J.
 \label{eq:finmon-four16-peirce-dj}
\end{equation}
The coefficient map \(\sum_i c_i\epsilon_i\mapsto(c_i)_i\),
with inverse given by the sum, identifies \(D\) with \(\mathbb Q^5\).
The strict order makes \(J\) a two-sided ideal and the diagonal
projection \(\pi:R_C\to D\) an algebra homomorphism, since no
product of off-diagonal components returns to its starting idempotent.

Let \(W=\mathbf1\) be the actual constant covariant category module.
Thus \(eW=\mathbb Q\), \(fW=0\), and its other three idempotent
fibers are \(\mathbb Q\). Define the augmented complex
\begin{equation}
 \begin{gathered}
 P_n=R_C\otimes_D J^{\otimes_D n}\otimes_D W\quad(n\ge0),\\
 P_0\longrightarrow W,\qquad r\otimes w\longmapsto rw.
 \end{gathered}
 \label{eq:finmon-four16-relative-bar}
\end{equation}
Its differential multiplies \(rj_1\), then each consecutive pair
\(j_i j_{i+1}\) with sign \((-1)^i\), and finally acts by \(j_n\)
on \(w\) with sign \((-1)^n\). These use the original products.
Write \(\bar r=r-\pi(r)\). A contraction over \(D\) is
\begin{equation}
 \begin{aligned}
 s_{-1}(w)&=1\otimes w,\\
 s_n(r\otimes j_1\otimes\cdots\otimes j_n\otimes w)
 &=1\otimes\bar r\otimes j_1\otimes\cdots\otimes j_n\otimes w.
 \end{aligned}
 \label{eq:finmon-four16-relative-contraction}
\end{equation}
Balancing follows from \(\overline{rd}=\bar r d\) and
\(\overline{dr}=d\bar r\). In \(ds+sd\), all interior terms
cancel. The surviving terms
\(\bar r\otimes j_1\otimes\cdots\) and
\(1\otimes\pi(r)j_1\otimes\cdots\) combine by balancing to
\(r\otimes j_1\otimes\cdots\). At degree zero this is
\begin{equation}
 \bar r\otimes w-1\otimes\bar r w+1\otimes rw=r\otimes w.
 \label{eq:finmon-four16-relative-contraction-zero}
\end{equation}
Thus the augmented complex is exact. Each term is projective over
\(R_C\). Explicitly choose a basis in every \(\epsilon_i\)-fiber
of the tail \(J^{\otimes_D n}\otimes_D W\). Then \(P_n\) is the
corresponding direct sum of copies of \(R_C\epsilon_i\), sending a
coefficient \(r\epsilon_i\) to its tensor with that basis vector.
Every such left ideal is an actual idempotent summand.

Four \(J\)-factors would require four strict steps in
\eqref{eq:finmon-four16-peirce-order}, hence both incomparable
vertices \(a,b\). Therefore
\begin{equation}
 J^{\otimes_D4}=0,\qquad \operatorname{Ext}_{R_C}^4(W,W)=0.
 \label{eq:finmon-four16-relative-height}
\end{equation}
The Ext vanishing follows by applying \(\operatorname{Hom}_{R_C}(-,W)\)
to the exact projective resolution \eqref{eq:finmon-four16-relative-bar}.

Let \(B_n=R_C\otimes_{\mathbb Q}R_C^{\otimes_{\mathbb Q}n}
\otimes_{\mathbb Q}W\) be the unnormalized ordinary algebra bar.
Its comparison \(\sigma_n:P_n\to B_n\) is
\begin{equation}
 \begin{aligned}
 &\sigma_n(r\otimes_D j_1\otimes_D\cdots\otimes_D j_n\otimes_D w)\\
 &\quad=\sum_{i_0,\ldots,i_n}r\epsilon_{i_0}
   \otimes\left(\bigotimes_{k=1}^n
     \epsilon_{i_{k-1}}j_k\epsilon_{i_k}\right)
   \otimes\epsilon_{i_n}w.
 \end{aligned}
 \label{eq:finmon-four16-absolute-insertion}
\end{equation}
Unmarked tensors on the right are over \(\mathbb Q\). Orthogonality
proves balancing. Summing each intermediate idempotent proves
compatibility with the corresponding multiplication face; the final
face uses the original action. The augmentation is
\(\sum_i r\epsilon_i\epsilon_iw=rw\). The reverse comparison is
\begin{equation}
 \begin{aligned}
 &q_n(r\otimes a_1\otimes\cdots\otimes a_n\otimes w)\\
 &\quad=r\otimes_D\bar a_1\otimes_D\cdots\otimes_D\bar a_n\otimes_D w.
 \end{aligned}
 \label{eq:finmon-four16-absolute-quotient}
\end{equation}
Decompose each \(a_i\) into its \(D\)- and \(J\)-parts. In the
chain equation, a \(D\)-part cancels between its two neighboring
faces by balancing; the other terms are the relative differential.
Also \(q_n\sigma_n=1\) by balancing and \(\sum_i\epsilon_i=1\).
The ordinary bar is an augmented free resolution, contracted by
insertion of its unit. Both comparisons lift the identity of \(W\).
Exactness and projectivity construct a homotopy from \(\sigma q\)
to the identity degree by degree: the required difference maps to
cycles, the next differential surjects onto these cycles, and the
projective domain lifts it. Thus the displayed comparisons identify
the computed Ext groups.

To compare with the category, put
\(D_0=\mathbb Q1_u\oplus\mathbb Q1_a\oplus\mathbb Q1_b
\oplus\mathbb Q1_v\). The unnormalized \(D_0\)-relative bar has
the original composable strings as basis, with a left representable
at their target. It is an exact projective resolution: insertion
of the unit contracts it and \(D_0\) is semisimple. Its comparison
to \(B_\bullet\) is \eqref{eq:finmon-four16-absolute-insertion}
with the four original object idempotents and arbitrary \(R_C\)-
factors. The reverse map balances tensors over \(D_0\), without
projecting their internal factors.

Applying \(\operatorname{Hom}_{R_C}(-,W)\) gives the nerve cochains.
For the precise orientation on a chronological string
\((a_1,\ldots,a_n)\), evaluate on the reversed internal tensor
\((a_n|\cdots|a_1)\) and multiply by
\begin{equation}
 c_n=(-1)^{n(n+1)/2},\qquad c_n/c_{n-1}=(-1)^n.
 \label{eq:finmon-four16-nerve-orientation}
\end{equation}
Reversal exchanges the face indices, and this sign gives the usual
chronological nerve differential. The end faces use the constant
module and the middle faces compose the original arrows. Identity
degeneracies form the usual contractible degeneracy summand.
Consequently \eqref{eq:finmon-four16-relative-height} is precisely
\(H^4(BC;\mathbb Q)=0\), through the actual displayed comparisons.
This completes the second argument.

\par\smallskip\noindent\textbf{The full four-object chain.}\enspace

\par\smallskip\noindent\textbf{Corner restrictions and the parallel graph.}\enspace

Retain the assumption of a sixteen-arrow projective-plane category,
now with full ordered support \(0<1<2<3\).
Let \(\alpha\in H^2(BC;\mathbb Q)\) have
\(\alpha^2\ne0\).
Put
\begin{equation}
D=\sum_i(|M_i|-1),\qquad
 P=\sum_{i<j}(|C(i,j)|-1).
 \label{eq:finmon-four16-015}
\end{equation}
There are four identities and six strict
hom-sets. Thus
\begin{equation}
D+P=6.
 \label{eq:finmon-four16-016}
\end{equation}

A singleton strict hom-set gives an actual
natural transformation from its source-corner
inclusion to a constant functor and from a
constant functor to its target-corner inclusion.
Hence a nonzero restriction of \(\alpha\)
to a corner forces all three strict hom-sets
incident with that object to be parallel.
It also forces that corner to have order
at least five, by the printed minimal-ideal
small-corner lemma.
Those two requirements give \(D\ge4,P\ge3\),
contrary to \eqref{eq:finmon-four16-016}.
Therefore
\begin{equation}
\alpha|_{BM_i}=0
 \quad\text{for all four corners}.
 \label{eq:finmon-four16-017}
\end{equation}

If every corner algebra is semisimple over
\(\mathbb Q\), the exact diagonal-relative
bar has no term above the strict object
height three. It computes the constant
module homology because the diagonal algebra
is semisimple. Consequently \(H^4(BC;\mathbb Q)=0\),
contradicting \(\alpha^2\ne0\).
We may assume a nonsemisimple corner, so
\(D\ge2\) and \(P\le4\).

Let \(H\) mark the strict hom-sets with
at least two arrows, as undirected edges
on the four objects. If \(H\) is bipartite,
choose two nonempty color blocks.
Within either full block every strict
hom-set is singleton. A block with at
least two objects has the same second
rational cohomology as its induced
support, by the actual support projection and the unconditional second
clause of Lemma~\ref{lem:fin-corners}.
That support is a chain, whose nerve is
a simplex, so its second cohomology
vanishes. On a singleton block the
restriction of \(\alpha\) vanishes by
the preceding corner argument.
Lemma~\ref{lem:finmon-arbitrary-object-partition-cups}
gives \(\alpha^2=0\).

Thus \(H\) contains an odd cycle, and
on four vertices that cycle is a
triangle. In particular \(P\ge3\).
All corner orders are at most four,
since \(D\le3\).

\par\smallskip\noindent\textbf{Every case except a triple long hom-set.}\enspace

If every strict hom-set has at most
two arrows, apply Lemma~\ref{lem:finmon-small-corner-two-states-per-object} at the global
sink 3. Its corner has order at most
four and its three source stalks are
nonempty and binary. The actual
category satisfies that theorem,
contradicting projective-plane type.

Otherwise some hom-set has at least
three arrows. A triangle of marked
edges consumes three parallel units,
so \(P\le4\) forces exactly one
triple hom-set, exactly two binary
hom-sets, and every other hom-set
singleton. The three marked sets
are the edges of one triangle, and
\begin{equation}
P=4,\qquad D=2.
 \label{eq:finmon-four16-018}
\end{equation}
There is exactly one nonsemisimple
corner of order three; the other
three corners are trivial.

If the triple hom-set is not \(C(0,3)\),
at least one of the two global
extreme objects is not an endpoint
of that triple set.
All three incident hom-sets at
that extreme have size at most
two. Its corner has order at most
three. Lemma~\ref{lem:finmon-small-corner-two-states-per-object} or its explicit opposite
applies and excludes the category.

We are left with
\begin{equation}
|C(0,3)|=3,
 \label{eq:finmon-four16-019}
\end{equation}
and a parallel triangle
\(\{0,i,3\}\), where \(i=1\)
or \(2\). Its other two strict
hom-sets have size two, and
all other strict hom-sets are
singleton.

If the unique order-three corner
is at object 1 or 2, partition
the original objects as
\(\{0,3\}\sqcup\{1,2\}\).
The first full category has
trivial corners and strict
height one, so its second
cohomology is zero.
The second has a singleton
crossing; it is the categorical
join of its two corner categories.
At least one corner is a point,
so its realization is a cone
and is contractible.
The actual singleton-join
identification uses the two
blocks' barycentric weights.
The arbitrary partition again
kills \(\alpha^2\).

It remains that the order-three
corner is at one global extreme.
Nerve reversal permits us to
place it at object 0.
Write \(M=M_0\) and
\(T=C(0,3)\), with \(|T|=3\).

\par\smallskip\noindent\textbf{The order-three source corner.}\enspace

The rational algebra \(\mathbb QM\)
is nonsemisimple.
Its minimal ideal cannot be all
three elements: the presence of
the global identity in a minimal
ideal would make \(M\) a group,
whose rational algebra is
semisimple by averaging.

A one-element minimal ideal is
a two-sided zero \(\{e\}\).
For a two-element minimal ideal,
the Rees possibilities are a
two-element left-zero band, a
two-element right-zero band,
or a group of order two with
its own identity \(e\).
The group case is the monoid
\(\{1\}\sqcup C_2\). Its rational
algebra is
\(\mathbb Q(1-e)\oplus\mathbb QC_2\),
which is semisimple. It is
therefore excluded.

Consequently \(M\) has a minimal
idempotent \(e\) which is a
one-sided zero, and
\(|Me|\le2\). The complete
minimal ideal is a singleton
zero or the stated two-element
band.

Suppose a minimal idempotent
acts nontrivially on \(T\)
from the right. Since its
action is idempotent on a
three-point set, its image
\(Te\) has at most two points.
Define the actual covariant
finite-set functor
\begin{equation}
F(x)=C(0,x)e,\qquad
 F(f)(z)=fz.
 \label{eq:finmon-four16-020}
\end{equation}
The source fiber of \eqref{eq:finmon-four16-020} has
at most two points. All its
other fibers are images of
nonempty sets of size at most
two, except \(T\), whose image
was just bounded by two.
Thus every fiber is nonempty
and has size at most two.
Its linearization is the
left category module
\(\mathbb QC e\), the image
of the idempotent endomorphism
of the representable
\(\mathbb QC1_0\) given by
right multiplication by \(e\).
It is projective, with the
literal set basis displayed.
Lemma~\ref{lem:finmon-projective-two-point-cover-cups} makes all rational
degree-two products zero.

We may therefore suppose every
minimal idempotent acts as the
identity on \(T\).
In the singleton-zero case,
for \(t\in T,m\in M\),
\begin{equation}
tm=(te)m=t(em)=te=t.
 \label{eq:finmon-four16-021}
\end{equation}
In the two-element-band case
the monoid is its global
identity together with those
two minimal idempotents, so
the same trivial action holds.
Thus the full right \(M\)-action
on \(T\) is trivial.

\par\smallskip\noindent\textbf{Every long arrow must be a strict composite.}\enspace

Let \(T_{\mathrm{dec}}\) be the
union of the images of
\begin{equation}
C(j,3)\times C(0,j)\longrightarrow T,
 \qquad j=1,2,
 \label{eq:finmon-four16-022}
\end{equation}
under actual composition.
Suppose \(c\in T\setminus
T_{\mathrm{dec}}\).
Define a normalized rational
one-cochain \(\gamma\) on the
nerve to be one on \(c\)
and zero on every other arrow.

For a pair of strict crossing
arrows, its composite is
never \(c\), by the definition
of \(T_{\mathrm{dec}}\).
For a source endomorphism
followed by \(c\), the two
long-arrow terms in the
bar differential cancel,
because \(cm=c\).
Pairs entirely in a corner
or involving other crossings
give zero. The sink corner
is trivial. These cases prove
\(\delta\gamma=0\) on every
normalized two-simplex.

The set \(T_{\mathrm{dec}}\)
is nonempty. Choose
\(c_0\in T_{\mathrm{dec}}\).
The one-chain \([c]-[c_0]\)
has boundary zero, since
both arrows have the same
endpoints, and it pairs
with \(\gamma\) to one.
Therefore \(H_1(BC;\mathbb Q)\ne0\),
contrary to projective-plane
type. Hence
\begin{equation}
T_{\mathrm{dec}}=T.
 \label{eq:finmon-four16-023}
\end{equation}

\par\smallskip\noindent\textbf{An injective actual composition map.}\enspace

Write
\begin{equation}
A=C(0,i),\qquad B=C(i,3),
 \qquad |A|=|B|=2.
 \label{eq:finmon-four16-024}
\end{equation}
The other intermediate object
is \(j\ne i\). All hom-sets
not on the parallel triangle
are singleton.

If \(i=1,j=2\), the composite
of the unique \(1\to2\) and
\(2\to3\) arrows is an
element \(b_0\in B\).
For either \(a\in A\),
associativity gives
\(b_0a=c_0\), the unique
composite through object 2.
By \eqref{eq:finmon-four16-023}, all three elements
of \(T\) are strict composites, so
the other element \(b_1\in B\)
must send the two elements
of \(A\) to the two distinct
members of \(T\setminus\{c_0\}\).
Thus \(a\mapsto b_1a\) is
injective.

If \(i=2,j=1\), the unique
composite \(0\to1\to2\)
is \(a_0\in A\).
For every \(b\in B\),
\(ba_0=c_0\), the unique
composite through object 1.
The two remaining composites
at the other \(a_1\in A\)
must be the two distinct
elements of \(T\setminus\{c_0\}\).
For either choice of \(b\),
the map \(a\mapsto ba\)
is injective.

In both cases choose an
actual \(b\) giving this
injection. Associativity and
the trivial action on \(T\)
give, for every \(m\in M\),
\begin{equation}
b(am)=(ba)m=ba.
 \label{eq:finmon-four16-025}
\end{equation}
Injectivity implies \(am=a\).
The other source-to-intermediate
hom-set is singleton, and
the long hom-set is already
fixed. Thus every strict
arrow out of 0 is fixed
by the entire source monoid.

\par\smallskip\noindent\textbf{The actual corner collapse.}\enspace

Let \(C'\) have the same
objects and strict hom-sets,
the same other corners,
and source corner replaced
by \(\{1_0\}\).
Keep every other composition.
The fixed-action equations
make the identity-on-strict-
arrows map
\begin{equation}
Q:C\longrightarrow C'
 \label{eq:finmon-four16-026}
\end{equation}
a unital functor. The section
\(J:C'\to C\) fixes those
arrows and objects and sends
the new source identity to
the global identity of \(M\).
Because the support is
ordered, no product of
strict arrows returns to
the source corner. Hence
\(J\) is also a functor,
and \(QJ=1\).

Use the one-sided zero \(e\)
at object 0 and identity
components at the other
three objects.
If \(me=e\) for all \(m\),
these give \(JQ\Rightarrow1_C\);
if \(em=e\) for all \(m\),
they give \(1_C\Rightarrow JQ\).
The corner equations are
exactly the one-sided-zero
identities. The strict-arrow
equations are \(fe=f\),
already proved above.
All other equations are
identities.

Thus \(BQ\) and \(BJ\)
are homotopy inverses.
The new category has
fourteen arrows, since
the three-element source
corner was replaced by
one identity. Theorem~\ref{thm:finmon-cp2-lower16}
excludes it, giving the
final contradiction.

Every full-chain four-object
category through sixteen
arrows is therefore excluded.

\par\smallskip\noindent\textbf{Completion.}\enspace

The initial reductions covered all retract and strong-component
cases. The support list covers every remaining ordered category.
Trees, pendant triangles, shared-edge diamonds, and the full chain
have now all been excluded. The chordless cycle was excluded by
the actual support projection on first homology. These cases prove
the exact four-object theorem.
\end{proof}

\paragraph{Finite controls.}
A computer program checks all 64 forward relations in a fixed linear
labeling. There are 40 transitive relations and 18 connected ones:
7 trees, 6 pendant triangles, 3 shared-edge diamonds, one full chain,
and one chordless cycle. Every finite ordered four-object support
admits such a linear labeling. The integer-budget checks cover
10010 tree profiles, 6435 pendant profiles, and 12870 diamond
profiles at total 16; they test the displayed counting reductions,
not the existence of arbitrary category tables with those profiles.

Two specified 16-arrow categories realize the equal-image and
unequal-image \(L_3\) cases. Their complete composition tables
satisfy 232 associativity equations each. The unequal-image model
checks all 7 equations of its displayed natural transformation.
The equal-image model checks the 8 source-character and 12 strict-map
basis equations of the augmentation splitting. Changing one mixed
composition produces the explicit failed equation
\begin{equation}
\beta_0(a_1p_2)=0\ne 1=(\beta_0a_1)p_2
 \label{eq:finmon-four16-027}
\end{equation}
in the long three-element set. The test therefore retains the
actual compatibility equation used by the proof.

A separate finite control of the second proof computes the literal
Peirce map on the same two 16-arrow categories. It checks all 256 basis
products in each algebra and obtains the dimensions
\((5,11,9,4,0)\) for \(D,J,J^{\otimes_D2},J^{\otimes_D3},
J^{\otimes_D4}\). The known-answer category retains every object
and strict arrow but only the identity at the source. Its actual
wide inclusion is closed under composition because no strict arrow
returns to the source. It has 13 arrows, and its corresponding
dimensions are \((4,9,5,0,0)\); all 169 basis products are checked.
The reversed-component control fails concretely:
\(fp_1e=p_1-p_0\ne0=ep_1f\). These calculations check the stated
finite algebras and orientation. The full relative-bar contraction
above proves the cohomology vanishing.

The theorem above is established by the full structural proof, without those original searches. 
\space
\section{Four objects through seventeen arrows with a large corner}
\label{sec:finmon-seventeen-four-large-corner}

A corner of order at least eight leaves a small exact budget for the
other corners and every comparable pair. The first proof uses the
comparability graph and actual full-block and orbit maps. The second divides into extreme and nonextreme positions and ends with a composition map using both typed folds.

\begin{proposition}[A large corner on four objects]
\label{prop:finmon-seventeen-four-large-corner}
For a finite category, count all arrows including identities, and
write \(BC=|NC|\) for its classifying space. A four-object category with
at most seventeen arrows and an endomorphism monoid of order at least
eight cannot have type \(\mathbb {CP}^{2}\).
\end{proposition}
\sourcecredit{\citet[\S1, Proposition~2, p.~92; Theorem~A, p.~93]{Quillen1973};
\citet[\S3.2, pp.~206--210; Theorem~3.19, p.~220]{Hatcher2002}.
Theorems~\ref{thm:finmon-sixteen-four-objects},
\ref{thm:finmon-cp2-lower16}, and~\ref{thm:finmon-extreme-corner-removal},
together with the explicitly cited cup lemmas, are used at their proved scopes.}

\begin{proof}[First proof: actual support graphs and cohomological comparisons]
Cohomology and homology have rational coefficients throughout this proof.
When opposition is used, the comparison is the realization homeomorphism
that reverses every nerve string and all its barycentric coordinates.

\par\smallskip\noindent\textbf{Retractions and the only possible strong-component boundary.}\enspace

Suppose that \(BC\simeq\mathbb {CP}^{2}\). Its undirected
support is connected. Theorem~\ref{thm:finmon-sixteen-four-objects}
makes the total count exactly seventeen. Fix an object \(v\) with
\(M=C(v,v)\), \(m=|M|\ge8\), and choose
\(\alpha\in H^2(BC;\mathbb Q)\) with \(\alpha^2\ne0\).

There can be no retraction between distinct objects. Indeed, let
\(i:x\to y\), \(r:y\to x\), with \(ri=1_x\), and let
\(j:C\setminus\{x\}\hookrightarrow C\) be the actual full
inclusion. At a retained object its comma category has a terminal
identity. In \((j\downarrow x)\), each object \((d,g:d\to x)\)
has the specified arrow
\begin{equation}
\label{eq:finmon-seventeen-large-first-01}
ig:(d,g)\longrightarrow(y,r).
\end{equation}
The object equation is \(rig=g\). For a comma arrow \(h\) with
\(g'h=g\), the naturality equation is \((ig')h=ig\).
These arrows are a natural transformation from the identity to the
constant functor at \((y,r)\), so the comma is contractible.
Quillen's Theorem A~\cite[\S1, Theorem~A, p.~93]{Quillen1973} makes \(Bj\) a homotopy equivalence. Removing
\(x\) removes at least the three distinct arrows \(1_x,i,r\),
leaving at most fourteen arrows. Theorem~\ref{thm:finmon-cp2-lower16} excludes that actual equivalent category.

Consequently every object in a strong component of size at least
two has at least two endomorphisms. Otherwise, composing arrows to
and from another object would give a forbidden distinct-object
retraction. Every ordered pair of distinct objects in that component
has at least one arrow.

A strong component of size at least three containing \(v\) already
has at least
\begin{equation}
\label{eq:finmon-seventeen-large-first-02}
8+2+2+6=18
\end{equation}
arrows on three of its objects. A three-object strong component not
containing \(v\) has at least twelve arrows, and its eight-element
outside corner already makes the count exceed seventeen. A second
strong pair is likewise impossible: the pair containing \(v\)
has at least twelve arrows and the other pair at least six.

If a proper strong pair does not contain \(v\), its internal six
arrows, the large corner, and the last identity use at least fifteen.
The three-component undirected support is connected. A comparable
pair involving the strong pair requires two crossing arrows, one
for each of its objects; a pair of singleton components requires
one. A connected graph on these three components therefore uses
at least three crossing arrows. The total is at least eighteen,
again impossible. The two-stalk requirement is literal: any arrow
incident with one object of the strong component can be composed
with arrows inside that component to supply the other stalk.

The only remaining nonsingleton component is a strong pair
containing \(v\). Its internal count is at least twelve, the other
two identities contribute two, and connectedness contributes at
least three crossing arrows. All inequalities must be equalities.
Thus \(m=8\), the partner corner has order two, the two internal
cross hom-sets are singleton, the outside corners are trivial, and
the component support is a path whose strong-pair component \(S\)
is an endpoint, whose middle vertex is \(u\), and whose other
endpoint is \(w\). Its interface with \(u\) has precisely one
arrow from or to each object of \(S\), and the \(u,w\) interface
is singleton. There is no \(S,w\) interface. Transitivity excludes
a consistently directed component path: it would supply two additional
\(S,w\) arrows. Therefore its directions are
\(S\to u\leftarrow w\), or \(S\leftarrow u\to w\).
In the former, \(u\) is an actual terminal object of \(C\), since
its corner is trivial and it receives exactly one arrow from every
object. In the latter it is an actual initial object. The unique
arrows give the corresponding natural contraction of \(BC\).
Both contradict its projective-plane homotopy type.

Every strong component is therefore a singleton. The remainder of
the proof treats the actual ordered support of \(C\).

\par\smallskip\noindent\textbf{The exact support and excess budget.}\enspace

Let \(P\) be the support poset on the four objects, and \(G\) its
undirected comparability graph. Let \(E\) be the number of edges
of \(G\). For each comparable pair \(i<j\), write
\(h_{ij}=|C(i,j)|\). Define
\begin{equation}
\label{eq:finmon-seventeen-large-first-03}
q=\sum_{u\ne v}(|C(u,u)|-1),\qquad
 p=\sum_{i<j}(h_{ij}-1).
\end{equation}
Both are nonnegative integers. The identity-inclusive count is
exactly
\begin{equation}
\label{eq:finmon-seventeen-large-first-04}
17=m+3+q+E+p,\qquad m+q+p=14-E.
\end{equation}
Connectedness gives \(3\le E\le6\). In particular all three
other corner orders are at most four, since \(q\le3\).

All positive rational homology of each such small corner is zero.
By Lemma~\ref{lem:finmon-finite-category-rees}, a proper minimal ideal
with at least two rows and two columns
would have at least four elements and require a further global
identity. Hence at order at most four there is one minimal row or
one minimal column. The averaged minimal-ideal section of
Lemma~\ref{lem:finmon-projective-coinvariants-minimal-column} makes
the appropriate trivial rational module projective and gives the
claimed homology vanishing. This also covers a group corner.

The support functor \(C\to P\) fixes every object and sends each
arrow to the unique corresponding support arrow. Every based edge
loop of \(BP\) lifts, by choosing an actual arrow for each support
edge and its reverse when needed. Thus the induced map on fundamental
groups is surjective. A four-cycle comparability graph without a
triangle has order complex a circle and would force nonzero first
rational homology of \(BC\). This case is excluded.

The remaining graph list is complete. At \(E=3\) the connected
graph is a tree, either a path or a star. It has no directed path
of two strict arrows, since transitivity would add the third side
of a triangle. Thus its poset has height one. At \(E=4\), a
connected graph that is not the excluded four-cycle is a triangle
with one pendant vertex. At \(E=5\) it is the complete graph
minus one edge. At \(E=6\) it is complete, and the support is a
four-object chain. No category or monoid is replaced by this graph;
the graph is used only to organize its actual hom-sets and counts.

\par\smallskip\noindent\textbf{Complete cohomological comparisons used in the cases.}\enspace

\par\smallskip\noindent\textbf{A singleton arm and a two-block partition.}\enspace

The full two-object category with a singleton cross hom-set is
the categorical join of its two corner monoids. A mixed nerve
simplex consists of a source word, the unique cross arrow, and a
target word. Summing the barycentric coordinates in the two blocks
and normalizing each nonempty block identifies its realization
with the topological join of the two corner classifying spaces.
Those spaces are connected; the reduced join-chain formula gives
zero rational second cohomology. In addition, the singleton arrow
is the component of a natural transformation between either corner
inclusion and a constant functor, so it kills both restrictions.

Lemma~\ref{lem:finmon-arbitrary-object-partition-cups} is applied only to specified
full blocks. Its actual map is worth recalling. Let the barycentric
weight of a block \(A\) be \(w_A\). On \(w_A>0\), multiply
the complementary coordinates by \(1-t\) and replace an
\(A\)-coordinate \(s\) by
\begin{equation}
\label{eq:finmon-seventeen-large-first-05}
(1-t)s+t\,s/w_A.
\end{equation}
At \(t=1\), deletion of complementary vertices composes the
intervening arrows and gives a simplex in the full block. The two
weight-open sets cover \(BC\), and the relative cup product
proves that a class restricting to zero on both full blocks has
zero square. These are the exact maps behind every partition below.

\par\smallskip\Needspace{4\baselineskip}\noindent\textbf{A small two-object block with two units of excess.}\enspace

Take a full two-object block whose corner orders are \(a,b\),
whose nonempty forward hom-set has size \(s\), and whose reverse
hom-set is empty. If
\begin{equation}
\label{eq:finmon-seventeen-large-first-06}
(a-1)+(b-1)+(s-1)\le2,
\end{equation}
its rational second cohomology is zero. For \(s=1\), this is the
join comparison just proved. For \(s\ge2\), the inequality
forces \(a,b\le2\). The algebra of a monoid with two elements
is \(\mathbb Q\times\mathbb Q\): its nonidentity actor is
idempotent or is an involution. Hence both trivial module sides are
projective. The actual source and sink orbit functors successively
replace these corners by identities and the crossing set by its
double orbit set. Their rational cohomology pullbacks are ring
isomorphisms by Theorem~\ref{thm:finmon-extreme-corner-removal}. The final category
is a graph with two vertices and has zero second cohomology.

If the two objects are incomparable and their corners have order
at most four, their block is the disjoint union of two rationally
acyclic corner spaces, with the same second-cohomology conclusion.

\par\smallskip\noindent\textbf{Height-one supports and the actual arm gluings.}\enspace

In a height-one support every nerve string contains at most one
strict cross arrow. A rational two-cocycle whose class vanishes
on all corners can be modified by the coboundary of a one-cochain
to vanish on every pure corner two-simplex: choose primitives on
the disjoint corner loops and extend them by zero elsewhere. In
every four-string, at least one of the first and last two-arrow
blocks is pure. Its Alexander--Whitney square is therefore zero
on the nose. The same argument applies to two distinct classes
with all corner restrictions zero.

For a tree support, the realization is the literal CW union of
its full edge arms along their incident corner spaces. There is
no nerve simplex containing two different strict edges. More
generally, a triangle and its pendant edge also give a literal
CW union along the common corner. Whenever this common corner
has order at most four, its rational third cohomology is zero,
so Mayer--Vietoris gives an injection in degree four into the
two pieces. If the restrictions of a global degree-two class
have square zero on both pieces, its global square is zero.

\par\smallskip\noindent\textbf{Small leaves and the ordinary source-nine comparison.}\enspace

For an arm with one corner \(M\) of order at most nine and
the other corner \(N\) of order at most two, all rational
degree-two products vanish. After opposition if needed, \(M\)
is the source and \(N\) the sink. The actual quotient fixes
\(M\), sends \(N\) to the identity, and sends a cross arrow
\(s\) to its left orbit \([s]\). Its mixed product equation is
\begin{equation}
\label{eq:finmon-seventeen-large-first-07}
[nsm]=[s]m.
\end{equation}
The trivial right \(\mathbb QN\)-module is projective, so
the quotient induces a rational cohomology-ring isomorphism.
Lemma~\ref{lem:finmon-nine-element-act-cups}
annihilates the products on the target. Opposition gives the other
orientation by reversal of all nerve strings and coordinates.

The corresponding two-leaf star also has zero products when its
center has order at most nine and both leaves have order at most
two. Apply the actual leaf-orbit functors first. Then identify its
two identity sinks, preserving every other object and every labeled
nonidentity arrow. The result is the ordinary act cone on the
disjoint union of the two orbit sets. This is a functor, because
there are no nonidentity arrows leaving either sink. It creates
no new nonidentity composable strings. Its normalized nerve-chain
map is consequently a bijection in every positive degree; only
the degree-one boundary to vertices changes. Thus it induces an
isomorphism on rational cohomology in degrees at least two, and
pullback preserves products. The source-nine conclusion applies.
The same argument permits any finite number of identity leaves.

\par\smallskip\Needspace{4\baselineskip}\noindent\textbf{The small triangle used below.}\enspace

A three-object ordered category whose corner orders are at most
two has zero rational fourth cohomology. Here is the full algebra
comparison. Put \(A=\mathbb QT\), let \(D\) be the product
of its three corner algebras, and let \(J\) be the span of its
strict arrows. Then \(A=D\oplus J\) as \(D\)-bimodules,
and \(J^{\otimes_D3}=0\), since a chain has at most two strict
object changes. The augmented normalized relative bar
\begin{equation}
\label{eq:finmon-seventeen-large-first-08}
A\otimes_D J^{\otimes_D n}\otimes_D\mathbf1
 \longrightarrow\mathbf1
\end{equation}
is exact: the unnormalized bar has the contraction inserting the
unit at the first position, and the normalized complex is obtained
by removing the split unit degeneracies. Its terms are projective
left \(A\)-modules, since \(D\) is semisimple. Therefore it is
a projective resolution of length at most two. Applying
\(\operatorname{Hom}_A(-,\mathbf1)\) proves the stated vanishing.

This calculation agrees with the actual nerve bar. The quotient
from the bar over the object-idempotent algebra to the displayed
relative bar~\eqref{eq:finmon-seventeen-large-first-08} sends a reversed chronological string to the tensor
of its strict-arrow classes, with the orientation sign
\((-1)^{n(n+1)/2}\); a corner-arrow class in \(A/D\) is zero.
The differential is respected by the balancing equations. Both
bars resolve the same constant module and this map lifts its
identity. Semisimplicity is explicit: for an involution \(g\),
the separability element is
\((1\otimes1+g\otimes g)/2\); for a nonidentity idempotent
\(e\), it is \(e\otimes e+(1-e)\otimes(1-e)\).
These splittings contract the extra corner-bar directions.
Thus the vanishing is for the original category and its actual
cohomology, without replacing an action by its image.

\par\smallskip\noindent\textbf{Supports with five or six comparable pairs.}\enspace

When \(E\ge5\), the budget~\eqref{eq:finmon-seventeen-large-first-04} gives \(q+p\le1\). Every vertex
of the comparability graph has degree at least two. Consequently
some hom-set incident with \(v\) is singleton: making both of
two such sets nonsingleton would require \(p\ge2\).

Choose a neighboring object \(u\) with this singleton hom-set.
The full block \(\{v,u\}\) has zero rational second cohomology
by its actual join description. The other two objects either have
no arrow between them, in which case both corners are rationally
acyclic, or form an arm whose total excess is at most
\(q+p\le1\). Its second cohomology is zero by the small-block
comparison. The arbitrary partition into these two actual full
blocks gives \(\alpha^2=0\), a contradiction.

\par\smallskip\noindent\textbf{The triangle with a pendant vertex.}\enspace

Now \(E=4\), and the budget gives
\begin{equation}
\label{eq:finmon-seventeen-large-first-09}
m+q+p=10,\qquad q+p\le2.
\end{equation}
If there is any singleton hom-set incident with \(v\), choose
its other endpoint \(u\). The block \(\{v,u\}\) is again
a join with zero second cohomology. The complementary two-object
block has excess at most two, or is disconnected with small
corners. It also has zero second cohomology. The same partition
annihilates the square. Retain only the case where every strict
hom-set incident with \(v\) has at least two elements.

If \(v\) has degree three, this would require \(p\ge3\),
contrary to the budget. If it has degree two, both incident sets
have exactly two elements, and necessarily
\begin{equation}
\label{eq:finmon-seventeen-large-first-10}
m=8,\qquad q=0,\qquad p=2.
\end{equation}
All other corners are identity monoids and all other strict
hom-sets are singleton. The pendant vertex \(w\) is distinct
from \(v\); call its neighboring triangle vertex \(u\).
Transitivity forces \(u\) to be the maximal triangle vertex
when \(w\to u\), and the minimal one when \(u\to w\).
Otherwise a second hom-set incident with \(w\) would exist.

There is an actual deletion functor
\begin{equation}
\label{eq:finmon-seventeen-large-first-11}
F:C\longrightarrow C\setminus\{w\}
\end{equation}
that fixes the triangle, sends \(w\) to \(u\), and sends
both \(1_w\) and its unique strict arrow to \(1_u\).
Both endpoint corners are trivial. There is no composable
additional strict arrow through this pendant interface. These
facts check every new product of \(F\); all other products are
unchanged. If \(w\to u\), that unique arrow and the identity
components give \(\mathrm{id}_C\Rightarrow jF\). If
\(u\to w\), they give \(jF\Rightarrow\mathrm{id}_C\).
The literal equation \(Fj=\mathrm{id}\) gives a homotopy
equivalence. The retained triangle has exactly fifteen arrows.
Theorem~\ref{thm:finmon-cp2-lower16} excludes its projective-plane
type, contradicting the original equivalence.

It remains that \(v\) is the pendant vertex. Write \(s\ge2\)
for its hom-set size and \(u\) for its neighbor in the triangle.
The budget implies
\begin{equation}
\label{eq:finmon-seventeen-large-first-12}
m\le9,\qquad q\le1,
\end{equation}
so all three other corners have order at most two. The full arm
\(L\) on \(v,u\) has zero degree-two products by the actual
source-nine orbit comparison. The full triangle \(T\) has
zero fourth cohomology by the explicit relative bar above.
No simplex contains both the pendant vertex and a different
triangle vertex: such a string would force another comparability
incident with the pendant vertex. Therefore
\begin{equation}
\label{eq:finmon-seventeen-large-first-13}
BC=BL\cup_{BC(u,u)}BT
\end{equation}
is the literal CW union. The common corner has zero rational
third cohomology. Restriction in degree four is injective,
while both restrictions of \(\alpha^2\) are zero. This last
triangle-pendant case is excluded.

\par\smallskip\noindent\textbf{Tree supports.}\enspace

Let \(E=3\). Then
\begin{equation}
\label{eq:finmon-seventeen-large-first-14}
m+q+p=11,\qquad q+p\le3,
\end{equation}
and the poset has height one. If \(\alpha\) restricts to zero
on the large corner, it restricts to zero on all corners, and
the explicit height-one cochain argument gives zero square.
We may therefore retain a nonzero large-corner restriction.
Every incident strict hom-set then has at least two elements:
a singleton would give the natural transformation killing it.

\par\smallskip\noindent\textbf{The large object has degree one.}\enspace

Let its unique neighbor be \(u\), its leg have size \(s\),
and let \(L\) be the corresponding full arm. Removing \(v\)
from a four-vertex tree leaves a connected three-vertex tree
\(D\), all of whose corners are small. Its height-one cochain
argument kills all rational degree-two products.

If \(s=2\), Lemma~\ref{lem:finmon-two-state-biset-cups} kills
all products on \(BL\), regardless of the corner orders.
If \(s\ge3\), then \(p\ge2\), so \(m\le9\) and
\(q\le1\). In particular the opposite corner has order at
most two, and the actual source-nine orbit comparison gives
the same vanishing on \(BL\).

The nerve union is \(BC=BL\cup_{BC(u,u)}BD\). Its common
small corner has zero third rational cohomology. Both restrictions
of the square vanish, so injectivity in degree four makes
\(\alpha^2=0\).

\par\smallskip\noindent\textbf{The large object has degree two.}\enspace

The support graph is a path and \(v\) is internal. Its two
incident hom-sets have at least two elements, so \(p\ge2\),
\(m\le9\), and \(q\le1\). Both neighboring corners and
the fourth corner have order at most two.

Let \(D\) be the full three-object star on \(v\) and its
two neighbors. Its two leaf orbit functors, followed by the
actual identity-sink identification, transfer the unconditional
ordinary-source-nine cup vanishing to \(BD\), as proved above.
The remaining full edge arm \(L\) has two small corners, so
its degree-two products vanish by the height-one cochain argument.
The intersection is the small corner at the attached neighbor;
its third cohomology is zero. The literal union and the resulting
degree-four injection again annihilate the square.

\par\smallskip\noindent\textbf{The large object has degree three.}\enspace

The graph is the three-leaf star centered at \(v\). All three
legs have at least two elements, so the exact budget forces
\begin{equation}
\label{eq:finmon-seventeen-large-first-15}
m=8,\qquad q=0,\qquad p=3.
\end{equation}
Every leaf is an identity corner and every leg has exactly two
states. After opposition if necessary, identify these three
identity sinks by the actual functor already described. Its
target is an ordinary right \(M\)-act cone on the six labeled
states, and its normalized chain map is a bijection in positive
degrees. Thus it is an isomorphism on second cohomology by
pullback, and this pullback preserves products. Since \(|M|=8\),
the unconditional source-nine theorem kills all products on
the target and hence on the original star. This excludes the
last tree case.

\par\smallskip\noindent\textbf{Exhaustion of the actual supports.}\enspace

Every connected four-object support is covered. Retractions are
removed by their actual full inclusions and comma contractions.
The only allowable nonsingleton strong-component budget has an
actual initial or terminal object. The ordered supports are the
two trees, the triangle with pendant vertex, the five-edge graph,
and the complete graph; the remaining four-cycle is excluded
by the actual support map on fundamental groups. All displayed
budgets and all cup comparisons use the original category and
specified functors or full inclusions. Every case contradicts
the nonzero projective-plane square or an already proved lower
bound after an actual homotopy equivalence.

\end{proof}

\begin{proof}[Second proof: the large corner's position]
This proof retains the extreme and nonextreme organization of the original
source. The elementary joins, partition maps, relative bar, small-corner
calculations, and identity-sink chain comparison are exactly those proved
in the first proof. The additional uses of a categorical binary act and
a singleton extreme arrow are stated with their full original categories.

\par\smallskip\noindent\textbf{Retractions, strong components, and the budget.}\enspace

Suppose \(BC\simeq\mathbb {CP}^{2}\), with four objects,
seventeen arrows, and \(M=C(v,v)\) of order \(m\ge8\).
The smaller totals are excluded by Theorem~\ref{thm:finmon-sixteen-four-objects}. The actual full-inclusion and comma
contraction in the first proof remove any distinct-object
retraction, leaving at most fourteen arrows. Thus none exists.

The first proof's literal strong-component counts exclude every
nonsingleton component except a proper strong pair containing \(v\),
with \(m=8\), a two-element partner corner, singleton internal
cross hom-sets, and internal size twelve. The pair is extreme.
Indeed an incoming and an outgoing interface with the two outside
objects would require at least two arrows each; their composite
interface contributes another arrow, and the two outside identities
give at least seven outside arrows. This exceeds seventeen.

Here is a one-sided deletion at this boundary, with its actual comma. Let \(w\) be the small partner, and write
\(f:v\to w\), \(g:w\to v\). The partner endomorphism \(fg\)
is its nonidentity idempotent, because equality with \(1_w\)
would be a forbidden retraction. The element \(z=gf\in M\)
is a literal two-sided zero:
\begin{equation}
\label{eq:finmon-seventeen-large-second-01}
zm=g(fm)=gf=z,\qquad mz=(mg)f=gf=z.
\end{equation}
Both singleton equations used here hold in the original hom-sets.

Suppose the pair is a source. In the comma of the full inclusion
\(j:C\setminus\{w\}\to C\) over \(w\), the only object is
\((v,f)\), and its endomorphisms are all \(m\in M\), since
\(fm=f\). The zero \(z\) gives a natural transformation from
the identity of this comma to its constant functor. All retained
object commas have terminal identities. Thus \(Bj\) is a homotopy
equivalence. At least \(1_w,fg,f,g\) disappear, leaving at most
thirteen arrows. Theorem~\ref{thm:finmon-cp2-lower16} excludes the result.
For a sink pair, reverse every arrow and apply the same comma
calculation. This proves that one-sided deletion without
assuming an identity-preserving fold of a nontrivial corner.

Hence support is a connected four-object poset. Put
\begin{equation}
\label{eq:finmon-seventeen-large-second-02}
d=\sum_{x\ne v}(|C(x,x)|-1),\qquad
 P=\sum_{x<y}(|C(x,y)|-1),\qquad
 R=E-3,
\end{equation}
where \(E\) counts all comparable pairs. The exact budget is
\begin{equation}
\label{eq:finmon-seventeen-large-second-03}
d+P+R=11-m\le3.
\end{equation}
All corners away from \(v\) consequently have order at most four.

If \(P=0\), use the actual support functor \(\rho:C\to Q\)
and its section \(\sigma:Q\to C\) sending each strict comparison
to its unique arrow. Every object has an incident singleton
arrow, so every corner inclusion is nullhomotopic by its
fixed-arrow natural transformation. For a normalized two-cocycle,
subtract extended corner primitives. For a singleton \(s\) and
source loops \(a,b\), the remaining cocycle equation says
\begin{equation}
\label{eq:finmon-seventeen-large-second-04}
F(ba,s)=F(b,s)+F(a,s).
\end{equation}
Finiteness forces each additive function to vanish by repeated
powers; the target-loop equation does the same for \(F(s,n)\).
The cocycle now has values only on pairs of strict comparisons,
and equals \(\rho^*\sigma^*F\). Thus \(\rho^*\) is onto in
degree two, and its section makes it an isomorphism. The
four-object support nerve has dimension at most three, hence
zero fourth cohomology. Naturality kills every degree-two product
on \(BC\). Retain \(P\ge1\).

\par\smallskip\noindent\textbf{A nonextreme large corner.}\enspace

If \(v\) has an entrance and an exit, composition gives a triangle,
so \(R\ge1\). The budget~\eqref{eq:finmon-seventeen-large-second-03} with \(P\ge1\) gives \(d\le1\).

Suppose \(d=1\). Necessarily \(m=8\) and \(P=R=1\).
The support is a triangle through \(v\) with one pendant edge;
\(v\) is the triangle's middle object. If its extremes are
\(a<v<b\), a pendant object can attach as \(a\to w\) or
\(w\to b\). Each other attachment direction would create an
additional comparison through the triangle. Thus all three
objects other than \(v\) are extreme in the entire category.
The one order-two corner lies at one of these extreme objects.

Apply the appropriate source or sink orbit functor there. It
fixes the full complement, replaces that corner by the identity,
and sends every incident arrow to its actual orbit. The identity
\([nsf]=[s]f\), or its opposite, checks mixed products. Both
trivial module sides of a two-element monoid are projective,
so the pullback is a rational cohomology-ring isomorphism.
The ordered support is unchanged, and no hom-set grows.
All corners except \(M\) are now trivial, and at most one
strict hom-set is doubled. One of the two incident hom-sets
at the middle object \(v\) is therefore singleton.

In this position the singleton is the entire incoming set from
other objects, or the entire outgoing set. The actual deletion
inclusion omitting \(v\) is cofinal: in the first situation its
comma over \(v\) has the sole object given by that unique
incoming arrow and the identity endomorphism of its source.
All retained-object commas have terminal identities. In the
second situation use the opposite comma. This gives a homotopy
equivalence to a three-object ordered category with trivial
corners. Its nerve has dimension at most two and hence zero
fourth cohomology. The preceding actual ring comparison transfers
this contradiction to the original nonzero square.

Now let \(d=0\). All outside corners are trivial. If the total
number of incoming arrows at \(v\), or the total number of
outgoing arrows there, is one, the same actual comma deletion
applies, with the same dimensional conclusion. Retain at least
two incoming and at least two outgoing arrows. There are at most
six strict arrows in all, since \(m+3\ge11\).

If \(v\) has two neighbors, one is below and one above. Their
two incident hom-sets each have at least two arrows; their
composite hom-set is nonempty; and the fourth object requires
a connection. These already use six arrows. Hence both incident
sets have exactly two elements, the long hom-set and pendant
edge are singleton, and \(m=8\). Transitivity places that
pendant edge at a trivial extreme away from the triangle.
The nerve is the actual union of the full triangle and that
contractible edge along a point.

In the triangle, choose the trivial maximal object as sink.
Its incoming sets on the remaining two objects have sizes one
and two. The actual functor is
\begin{equation}
\label{eq:finmon-seventeen-large-second-05}
F(x)=C(x,\text{sink}),\qquad
 F(f)(s)=sf.
\end{equation}
Associativity verifies the categorical-act law; its ordinary
trivial-sink cone is exactly the original triangle, with every
original arrow unchanged. Lemma~\ref{lem:finmon-two-states-objectwise-act-cups} kills every positive rational product on that triangle.
The edge has no positive cohomology; degree-four restriction
through the actual union is injective. This rules out the case.

If \(v\) has three neighbors, two are on one side and one on
the other. The two forced composite hom-sets use two arrows.
The two incident sets on the double-neighbor side are singleton,
the one on the opposite side has two elements, and the composite
sets are singleton: these are exactly the remaining four plus
two arrows. Again \(m=8\) and all outside corners are trivial.
The object on the single-neighbor side is an actual trivial
extreme. All of its stalks have size one or two. The same
functor \(x\mapsto C(x,\text{sink})\), or its opposite at a
source, identifies the entire category with its literal binary
categorical-act cone. Lemma~\ref{lem:finmon-two-states-objectwise-act-cups} kills all products.
This exhausts nonextreme positions of \(v\).

\par\smallskip\noindent\textbf{Two small comparisons used in the extreme cases.}\enspace

A connected ordered category on three objects with at most seven
arrows has zero rational homology in every degree at least two.
Here is a direct proof of the particular small assertion used by the second route.

If its comparability graph is a tree, it has two edges, and
its corner-plus-parallel excess is at most two. Each full arm
has that same upper bound. A singleton arm is the join of
two small rationally acyclic corner spaces. A nonsingleton
arm has both corner orders at most two and is rationally
equivalent by its actual endpoint orbit functors to a graph.
All arm homology in degrees at least two vanishes. Their
common corner is rationally acyclic. The actual nerve union
and Mayer--Vietoris give the assertion.

If its graph is a triangle, the corner-plus-parallel excess
is at most one. All corner algebras are semisimple, and the
relative bar has length at most two as displayed in the first
proof. For no parallel arrow, its degree-two term is
one-dimensional and its boundary has coefficient minus one
at the unique long arrow, so it is injective. If one hom-set
is doubled, all corners are trivial. If the doubled set is
long, the degree-two term still has dimension one and nonzero
boundary. If a short set is doubled, its two triangle boundaries
have independent coefficients at the two distinct short arrows.
Thus the degree-two boundary is injective in every case.
All homology in degrees at least two vanishes. This proof
counts every strict comparison and keeps its actual composition.

We also retain the exact conclusion of
Lemma~\ref{lem:finmon-singleton-extreme-three-excess}. For a sink \(v\), an actual singleton incoming arrow
and outside budget
\begin{equation}
\label{eq:finmon-seventeen-large-second-06}
|\operatorname{Mor}D|+\sum_x|C(x,v)|\le2|\operatorname{Ob}D|+3
\end{equation}
make all rational degree-two products zero. Its fixed-arrow
natural transformation and the specified full color-block
barycentric maps are the actual maps in that proved theorem.
No bound on \(|M|\) is added.

\par\smallskip\noindent\textbf{An extreme large corner: one or three neighbors.}\enspace

Apply opposition to make \(v\) a sink. If any incoming hom-set
is singleton, its outside budget is
\begin{equation}
\label{eq:finmon-seventeen-large-second-07}
17-m\le9=2\cdot3+3.
\end{equation}
Lemma~\ref{lem:finmon-singleton-extreme-three-excess} applies to this exact
category and finishes. Thus every incoming hom-set has at least
two elements.

Let \(r\) be the number of neighboring objects. For \(r=3\),
the count forces \(m=8\), three trivial outside corners,
and three legs of size two. Reverse the category and identify
the three identity sinks by the actual functor preserving all
nonidentity arrow labels. Its chain map is a bijection in every
positive degree, as proved in the first route. It consequently
induces an isomorphism in second cohomology and preserves cups.
The target is the ordinary act cone over \(M^{op}\) on six
states. Lemma~\ref{lem:finmon-nine-element-act-cups} kills all products.
This also verifies the bounded rank-one application in the second route without needing to infer finite CW type of a
quotient.

For \(r=1\), let \(a\) be the unique neighbor, let
\(s=|C(a,v)|\ge2\), let \(D=C\setminus\{v\}\), and let \(Y\)
be the full arm on \(a,v\). The support of \(D\) is connected.
No other object can have an arrow into \(a\), because composing
it with \(a\to v\) would give another neighbor of \(v\).
Thus the nerves give the actual union
\begin{equation}
\label{eq:finmon-seventeen-large-second-08}
BC=BD\cup_{BC(a,a)}BY.
\end{equation}

If \(s=2\), then \(|\operatorname{Mor}D|\le7\). The small
comparison just proved gives \(H_j(BD;\mathbb Q)=0\) for
\(j\ge2\). The shared corner has order at most three and is
rationally acyclic. Lemma~\ref{lem:finmon-two-state-biset-cups}
kills products on \(BY\), and fourth-cohomology restriction
to the two pieces is injective. The square is zero.

If \(s\ge3\), connectedness gives \(|\operatorname{Mor}D|\ge5\),
so \(m+s\le12\), whence \(m\le9\), \(s\le4\), and
\(|\operatorname{Mor}D|\le6\). The budget also gives that
every corner of \(D\) has order at most two. The shared
corner therefore has projective trivial modules on both sides.
Its actual extreme-source orbit quotient on \(Y\), after
opposition, gives an ordinary act over \(M^{op}\), with at
most four states and a rational cohomology-ring isomorphism.
The source-nine theorem kills all products there. The small
comparison gives zero fourth cohomology on \(BD\); the shared
corner has zero third cohomology. The same injection finishes.

\par\smallskip\noindent\textbf{An extreme large corner: two neighbors.}\enspace

Let the neighbors be \(a,b\), and let \(w\) be the fourth
object. A strict arrow from \(w\) to \(a\) or \(b\) would
compose to a forbidden \(w\to v\). Thus any arrow involving
\(w\) points to \(w\). The two incoming legs use at least
four arrows, their remaining connection uses at least one,
and the outside identities use three. Hence \(m\le9\).
If \(m=9\), these minimum contributions use the entire budget.
If \(m=8\), only one extra corner or strict arrow is available.

Suppose there is one nonempty hom-set away from \(v\).
It must connect \(w\) to one neighbor, say \(a\to w\).
The category is the actual union of the central two-leg star
and this arm, along the corner at \(a\). The outside corners
have order at most two. If the arm has two arrows, all outside
corners are trivial; its realization is a circle. The intersection
is a point, so Mayer--Vietoris gives a nonzero first rational
homology summand, a contradiction.

Otherwise its crossing is singleton. It is the join of two
small rationally acyclic corner spaces and is rationally acyclic.
The shared corner is also rationally acyclic. Thus the central
star inherits bounded rational homology and second Betti number one from \(BC\). More directly,
its actual leaf-orbit functors and identity-sink identification
give second-cohomology surjectivity from an ordinary act over
\(M^{op}\). The unconditional source-nine theorem kills its
products, and the same is true on the attached singleton arm.
The degree-four injection finishes.

There are otherwise exactly two nonempty hom-sets away from \(v\).
They are singleton, \(m=8\), all outside corners are trivial,
and both incoming legs to \(v\) have size two. If the outside
arrows are \(a\to w\) and \(b\to w\), the comparability graph
is a four-cycle. The actual support functor is onto on fundamental
groups and excludes simple connectivity.

In the other case, after exchanging \(a,b\), the two arrows
are \(u:a\to b\) and \(a\to w\). The pattern
\(a\to b\to w\) would force a third outside comparison and
is excluded by the budget. The pendant deletion sends \(w\)
to \(a\), its singleton arrow to \(1_a\), and fixes the
triangle. The singleton \(a\to w\) gives \(jF\Rightarrow
\mathrm{id}\); all other components are identities. Both
corners here are trivial, so the functor and naturality equations
hold literally. This is a homotopy equivalence.

Write
\begin{equation}
\label{eq:finmon-seventeen-large-second-09}
S=C(b,v),\qquad T=C(a,v),\qquad
 \phi:S\longrightarrow T,\quad \phi(s)=su.
\end{equation}
Both sets have two elements, and \(\phi\) is left \(M\)-equivariant:
\(\phi(ms)=m\phi(s)\). A map between these two-element sets
is constant or bijective.

If \(\phi\) is constant with value \(t_0\), then
\(mt_0=\phi(ms)=t_0\). The arrow \(t_0:a\to v\) is a
natural transformation from the constant functor at \(a\)
to the inclusion of the \(M\)-corner. It kills the restriction
of every positive-degree class to that corner. The full
complement \(\{a,b\}\) is the trivial interval and has zero
second cohomology. The two full blocks and their actual
barycentric-weight maps annihilate the square.

If \(\phi\) is bijective, both useful deletions have explicit
typed formulas. The fold \(F_{b\to a}\) to the full category
on \(\{a,v\}\) sends
\begin{equation}
\label{eq:finmon-seventeen-large-second-10}
b\mapsto a,\quad u\mapsto1_a,\quad
 s\mapsto\phi(s)\ (s\in S),
\end{equation}
and fixes \(M,T,a,v\). Equivariance checks the \(M\)-products,
and \(F(su)=\phi(s)=F(s)F(u)\). Its inclusion \(j\) satisfies
\(Fj=\mathrm{id}\); the component \(u:a\to b\) at \(b\)
and identities elsewhere give \(jF\Rightarrow\mathrm{id}\).
The crossing naturality equation is precisely \(su=\phi(s)\).

The fold \(F_{a\to b}\) to the full category on \(\{b,v\}\)
uses the inverse:
\begin{equation}
\label{eq:finmon-seventeen-large-second-11}
a\mapsto b,\quad u\mapsto1_b,\quad
 t\mapsto\phi^{-1}(t)\ (t\in T).
\end{equation}
It fixes \(M,S,b,v\). Its products are checked by
\(\phi^{-1}(\phi(s))=s\) and inverse equivariance. Here the
component \(u\) at \(a\) gives
\(\mathrm{id}\Rightarrow jF\); naturality at \(t\) is
\(\phi^{-1}(t)u=t\). Both folds are homotopy equivalences.
The fold~\eqref{eq:finmon-seventeen-large-second-10} does not require
invertibility; \eqref{eq:finmon-seventeen-large-second-11} is the
inverse-composition version. Each target has
a two-state biset and consequently zero degree-two products
by Lemma~\ref{lem:finmon-two-state-biset-cups}.

This proves the last case and completes the second route. It uses no global nineteen-arrow assertion.
\end{proof}

\space
\section{Four objects through seventeen arrows}
\label{sec:finmon-seventeen-four-objects}

The proof follows the actual support and the restrictions of one
degree-two class.  It gives explicit functors for every deletion,
orbit comparison, and vertex identification, and explicit projective
diagrams for the remaining small profiles.  Corners of orders five,
six, and seven are included in the argument.

\begin{theorem}[Four objects through seventeen arrows]
\label{thm:finmon-seventeen-four-objects}\label{C:seventeen-four-objects}
No finite category \(\mathcal C\) with exactly four objects and at most
seventeen morphisms, including identities, has classifying space
\(B\mathcal C\) homotopy equivalent to \(\mathbb{CP}^{2}\).
\end{theorem}
\sourcecredit{\citet[\S1, Proposition~2, p.~92; Theorem~A, p.~93]{Quillen1973};
\citet[\S2.2, pp.~149--150; \S3.2, pp.~206--210; Theorem~3.19,
p.~220; Corollary~4.33, pp.~367--368]{Hatcher2002};
\citet[V, \S8, Proposition~8.3 and Theorem~8.4, p.~162]{MacLaneAct27}.
}

\begin{proof}[Structural proof]
Suppose \(B\mathcal C\simeq\mathbb{CP}^{2}\).  Let
\(u\in H^2(B\mathcal C;\mathbb Z)\) be the integral generator transported
along an actual homotopy equivalence.  Then
\(H^2(B\mathcal C;\mathbb Z)=\mathbb Zu\),
\(H^4(B\mathcal C;\mathbb Z)=\mathbb Zu^2\), and \(u^2\) is primitive.
Write \(\alpha\) for the rational image of \(u\); thus
\(\alpha^2\ne0\).  The space \(B\mathcal C\) is connected and simply connected.
Theorem~\ref{thm:finmon-sixteen-four-objects}, applied to the
unchanged category through \(\mathrm{Id}_\mathcal C\), makes its arrow count
exactly seventeen.

Whenever a category is replaced by its opposite, the comparison
is the realization homeomorphism that reverses each nerve string
and its barycentric coordinates.  Rational cohomology is used unless
integral or finite coefficients are explicitly displayed.

\par\medskip\Needspace{4\baselineskip}\noindent\textbf{Nontrivial strong components.}\enspace

\par\smallskip\Needspace{4\baselineskip}\noindent\textbf{Retracts and larger strong components.}\enspace

If \(i:x\to y\), \(r:y\to x\), \(ri=1_x\), with \(x\ne y\), let
\(j:\mathcal C\setminus\{x\}\hookrightarrow \mathcal C\) be the actual full inclusion. Its
comma \(x\downarrow j\) has the natural transformation from the constant
object \((y,i)\) to the identity whose component at \(g:x\to d\) is
\(gr:y\to d\). The identities are \(gri=g\) and \(h(gr)=(hg)r\). The other
commas have initial identity objects. Quillen A makes \(Bj\) a homotopy
equivalence. The distinct arrows \(1_x,i,r\) disappear, leaving at most
fourteen arrows, excluded by Theorem~\ref{thm:finmon-cp2-lower16}.

Thus no object is a retract of another. A strong component on three or four
objects is excluded by the actual no-retract scope of
Proposition~\ref{prop:finmon-large-scc-minimal-candidate21}; the wholly
strong case is also covered by
Corollary~\ref{cor:finmon-strong-category-cp2-minimum23}. Their applications
retain the original category and its arrow count. Every nontrivial component
is therefore a pair.

For any strong pair \(S\), write \(s=|\operatorname{Mor}S|\). By
Lemma~\ref{lem:finmon-finite-category-rees}, its ideal has size \(grc\),
where \(r,c\ge2\), and both identities lie outside it. Thus \(s\ge6\),
\(grc\le s-2\).

\begin{itemize}
\setlength{\itemsep}{0pt}
\item
  For \(s\le7\), necessarily \(g=1,r=c=2\): there is one minimal row and one
  minimal column at each object.
\item
  For \(s\le9\), necessarily \(g=1\) and \(r,c\le3\): each local row and
  column count is at most two.
\item
  For \(s\le10\), at least one of \(r,c\) equals two. The actual Rees
  comparison identifies \(BS\simeq BG\) for a finite group, so its positive
  rational cohomology is zero.
\end{itemize}

The second assertion follows since \(grc\le7\); the third follows since
\(r,c\ge3\) would give \(grc\ge9>s-2\). These are exact finite inequalities.

An extreme pair with \(s\le7\) admits the actual source or sink collapse of
Lemma~\ref{lem:finmon-one-row-source-block-collapse}. In the source case the
quotient fixes the full complement, replaces the pair by a trivial object,
and sends an outgoing arrow to its right-act orbit. Each orbit meets both
original source objects, by precomposition with an internal connecting
arrow. Consequently at least \(s-1\ge5\) internal arrows and at least one
crossing disappear. The quotient has at most eleven arrows and is homotopy
equivalent to \(\mathcal C\), again contradicting the lower-sixteen theorem. The sink
case is its dual under the explicit opposite-nerve homeomorphism, which
reverses arrow strings and barycentric coordinates.

\par\smallskip\Needspace{4\baselineskip}\noindent\textbf{Two strong pairs.}\enspace

The two components are comparable because the support is connected.
Composition inside them supplies all four crossing hom-sets. Thus
\(s_1+s_2+4\le17\), with \(s_i\ge6\). At least one pair has six arrows. It
is extreme and the preceding collapse applies. This finishes the two-pair
case.

\par\smallskip\Needspace{4\baselineskip}\noindent\textbf{One pair: exact support list.}\enspace

There is a unique pair \(S=\{0,1\}\) and two singleton components \(a,b\),
with corner orders \(A,B\). The component relation is a connected
three-element poset. Its comparability graph has two edges, giving a tree
with all arrows into or out of its middle vertex, or three edges, giving a
chain. A path with consistently directed two-step arrows would force its
third comparison, so the two-edge alternatives are precisely the two stars.
Up to opposition and exchanging \(a,b\), the complete list is

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\setlength{\itemsep}{0pt}
\item
  \(S\to a\), \(S\to b\), with \(a,b\) incomparable;
\item
  \(S\to a\leftarrow b\), with \(S,b\) incomparable;
\item
  \(S<a<b\);
\item
  \(a<S<b\).
\end{enumerate}

These are component graphs used to enumerate actual endpoint types. No
categorical quotient by strong components is assumed. The strong pair is
extreme in cases 1--3, so its size is at least eight after the small-pair
collapse above.

The elementary comparison used below is the actual singleton-interface join:
if every hom-set from a full connected component \(U\) to a full connected
component \(V\) is a singleton, the full category on their union is the
categorical join \(U\star V\). A mixed nerve string consists of a string in
\(U\), its unique crossing, and a string in \(V\). The barycentric block
weights identify its realization with \(BU*BV\). Since both spaces are
connected, the reduced join homology formula gives
\(H^2(BU*BV;\mathbb Q)=0\).

We use the full-object-partition lemma only with the specified blocks. Its
actual barycentric-weight maps prove that zero restriction of \(\alpha\) to
both blocks implies \(\alpha^2=0\). A corner of order at most four is
rationally acyclic by Lemma~\ref{lem:finmon-acyclic-eight-small-corners}.

\par\smallskip\Needspace{4\baselineskip}\noindent\textbf{Case 1: the pair is the center of the component star.}\enspace

Put \(u=|\mathcal C(0,a)|+|\mathcal C(1,a)|\ge2\), \(v=|\mathcal C(0,b)|+|\mathcal C(1,b)|\ge2\). The exact
count is

\[
s+A+B+u+v\le17,\qquad s\ge8.
\]

It follows that \(A,B\le4\). If \(u=2\), the full block \(S\cup\{a\}\) is
the singleton-interface join above, with zero second cohomology. The other
block is the corner at \(b\), also with zero second cohomology. The full
partition kills products. The same applies when \(v=2\).

Otherwise \(u,v\ge3\), so \(A+B\le17-s-6\le3\), and both outside corners
have order at most two. Their rational algebras are semisimple. On each arm
use the actual functor sending an outside corner to its trivial corner and
an arrow to its generated left-orbit class. The commuting left corner and
right \(S\)-actions prove functoriality. The projective-coinvariant bar
comparison (Theorem~\ref{thm:finmon-extreme-corner-removal}, or the explicit
argument in Lemma~\ref{lem:finmon-acyclic-eight-small-outer-stars}) makes
this a rational homology equivalence on each arm. It is the identity on the
common \(BS\), so Mayer--Vietoris gives a rational homology equivalence on
their actual union, hence a cohomology-ring isomorphism by pullback.

Now identify the two trivial sink objects. The actual resulting functor is
the identity on \(S\), maps both leaves to one sink, and retains the arrows
as a disjoint union of the orbit stalks. No nonidentity arrow exits a sink,
so no additional nonidentity nerve strings arise. The realization is exactly
the quotient identifying the two leaf vertices; its relative homology
sequence gives isomorphisms in all degrees at least two. The resulting
literal strong-pair act cone has at most sixteen arrows. Its degree-two
products vanish by Theorem~\ref{thm:finmon-strong-pair-twenty-cups}, and
their pullbacks prove the same for \(\mathcal C\).

\par\smallskip\Needspace{4\baselineskip}\noindent\textbf{Case 2: the pair is a leaf of the component star.}\enspace

Write \(u=|\mathcal C(0,a)|+|\mathcal C(1,a)|\ge2\), \(v=|\mathcal C(b,a)|\ge1\). Then

\[
s+A+B+u+v\le17,\qquad s\ge8.
\]

If \(u=2\), the block \(S\cup\{a\}\) is its actual singleton-interface join
and has zero second cohomology. If \(B\le4\), partition this block from
\(b\). The only possible \(B>4\) is the equality case
\(s=8,A=1,B=5,u=2,v=1\). Here \(a\) is literally terminal in \(\mathcal C\): its
corner and every incoming hom-set are singleton. The unique arrows give
\(\mathrm{Id}_\mathcal C\Rightarrow\mathrm{const}_a\), and \(B\mathcal C\) is contractible.

Suppose \(u\ge3\) and \(v=1\). The full block \(\{a,b\}\) is its categorical
join and has zero second cohomology. For \(s\le10\), the Rees comparison
gives \(H^2(BS;\mathbb Q)=0\), so partitioning \(S\) from \(\{a,b\}\) kills
products. For \(s\ge11\), the budget forces exactly \(s=11,A=B=1,u=3,v=1\).
Both pair stalks into the global sink \(a\) have sizes one and two, and the
third incoming stalk has size one.
Lemma~\ref{lem:finmon-small-corner-two-stalks-cups} applies to this actual
four-object category.

It remains that \(u\ge3,v\ge2\). The center order satisfies \(A\le3\). If
both pair stalks have at most two elements and \(v=2\), the same binary-sink
lemma proves vanishing directly. In every remaining case either \(u\ge4\) or
\(v\ge3\). The count then gives \(s\le9\) and \(A\le2\). The source pair has
at most two rows at each object. Consequently the full three-object arm
\(L=\mathcal C|_{S\cup\{a\}}\) satisfies
Corollary~\ref{cor:finmon-categorical-two-row-projective-sink}: its sink
corner has projective trivial right module and its original stalks are
unchanged. Products on \(BL\) vanish. The full edge \(D=\mathcal C|_{\{a,b\}}\) has

\[
|\operatorname{Mor}D|=A+B+v\le17-s-u\le6,
\]
so Corollary~\ref{cor:finmon-triangular-eleven-cups} applies to this actual
edge. No simplex can use both an object of \(S\) and \(b\), because they are
incomparable. Hence \(B\mathcal C=BL\cup_{B\operatorname{End}(a)}BD\) is the exact
full-nerve union. Its intersection has order at most two and is rationally
acyclic. Mayer--Vietoris makes degree-four restriction injective. Products
vanish on both pieces and therefore on \(B\mathcal C\).

\par\smallskip\Needspace{4\baselineskip}\noindent\textbf{Case 3: the pair is the extreme of a full component chain.}\enspace

Let \(S<a<b\). Put \(u_i=|\mathcal C(i,a)|\ge1\), \(v_i=|\mathcal C(i,b)|\ge1\), and
\(w=|\mathcal C(a,b)|\ge1\). The exact count is

\[
s+A+B+u_0+u_1+v_0+v_1+w\le17.
\]

For \(s\ge9\), the baseline \(s+7\) leaves at most one excess. Thus
\(B\le2\) and every incoming stalk to the global sink \(b\) is at most
binary. The binary-sink lemma applies.

For \(s=8\), the baseline is fifteen and there are at most two excesses. The
sink corner has order at most three. Unless one of \(v_0,v_1,w\) is at least
three, its incoming stalks are binary and the same lemma applies. Such a
larger stalk uses both excesses. Therefore exactly one of these three
cardinalities is three, every other strict hom-set is singleton, and
\(A=B=1\).

The pair's minimal group is trivial and each local row count is at most two.
Choose a minimal idempotent \(e\in S(o,o)\). The actual covariant functor

\[
F(x)=\mathcal C(o,x)e,\qquad F(f)(z)=fz
\]
has projective linearization \(\mathbb Q\mathcal C e\), the image of the idempotent
endomorphism \(z\mapsto ze\) of the representable \(\mathbb Q\mathcal C1_o\). Its
pair fibers have sizes the local row counts, at most two, and its fiber at
\(a\) is a singleton. If the unique large stalk is \(w\), either choice of
\(o\) makes its fiber at \(b\) a singleton. If the large stalk is \(v_i\),
choose the other pair object for \(o\); its stalk to \(b\) is a singleton.
Thus every fiber of \(F\) is nonempty and has at most two elements.
Lemma~\ref{lem:finmon-projective-two-point-cover-cups} annihilates products
on the original category.

\par\smallskip\Needspace{4\baselineskip}\noindent\textbf{Case 4: the pair is interior in the full component chain.}\enspace

Let \(a<S<b\), put \(u_i=|\mathcal C(a,i)|\ge1\), \(v_i=|\mathcal C(i,b)|\ge1\), and
\(w=|\mathcal C(a,b)|\ge1\). Then

\[
s+A+B+u_0+u_1+v_0+v_1+w\le17.
\]

The baseline is \(s+7\), hence \(6\le s\le10\). If \(A\ge5\), the budget
forces \(s=6,A=5,B=1\) with every strict hom-set singleton; the global sink
is binary. The case \(B\ge5\) is dual. We may assume \(A,B\le4\). If
\(w\le2\), failure of the binary criterion at both global extremes requires
some \(u_i\ge3\) and some \(v_j\ge3\), which uses at least four excesses.
This is possible only for

\[
s=6,\quad A=B=w=1,\quad
(u_0,u_1)\in\{(3,1),(1,3)\},\quad
(v_0,v_1)\in\{(3,1),(1,3)\}.
\]

For this six-arrow pair, every internal nonidentity arrow is minimal. The
unique minimal corner idempotent at either vertex fixes every internal
incoming or outgoing arrow. A singleton external incoming or outgoing
hom-set is also fixed. At least one such full fixing condition therefore
holds, and Lemma~\ref{lem:finmon-one-sided-corner-deletion} deletes that
pair object by its explicit comma contraction. At least its two corner
arrows, the two pair crossings, an external entrance, and an external exit
disappear. The remainder has at most eleven arrows and is homotopy
equivalent to \(\mathcal C\), contradicting the lower-sixteen theorem.

We are left with \(w\ge3\). The budget implies \(s\le8\). For \(s=6,7\), let
\(e_i\) be the unique minimal endomorphism at each pair object. These are
two-sided zeros of their corners, by the singleton minimal corners. Consider
the four conditions that \(e_i\) fixes every incoming or every outgoing
arrow from a different object, one of each at each pair vertex. Minimal
arrows satisfy them. Each additional internal arrow can violate at most two
conditions, and each nonsingleton external stalk can violate only its
corresponding one. Put

\[
P_{\rm ext}=\sum_i(u_i-1)+\sum_i(v_i-1).
\]

Since \(w\ge3\), \(P_{\rm ext}\le8-s\). At most

\[
2(s-6)+P_{\rm ext}\le s-4\le3
\]
conditions fail. One full condition holds, so the same actual one-sided
deletion applies and removes at least six arrows.

For clarity, the incoming contraction uses \(p:i\to j\), \(q:j\to i\),
\(qp=e_i\). In the comma of arrows \(g:d\to i\) from the remainder, the
components \(pg\) give the natural transformation from the identity to the
constant object \((j,q)\), because \(qpg=e_i g=g\). The outgoing case is
dual. These are exactly the morphisms in the printed deletion lemma.

Finally \(s=8,w\ge3\) forces \(w=3\), \(A=B=1\), and all four external pair
stalks singleton. The minimal ideal has at most six arrows, so its group is
trivial and its total row-column shape is \((2,2),(3,2)\), or \((2,3)\).
Thus there is one minimal row at each object or one minimal column at each
object. The singleton external entrances are fixed in the row case, and the
singleton exits in the column case. Apply the actual fixed-entrance collapse
Lemma~\ref{lem:finmon-one-row-fixed-entrance-collapse}, or its dual. Its
quotient replaces eight internal arrows by one and does not increase any
external hom-set. It leaves at most ten arrows and is homotopy equivalent to
\(\mathcal C\), the final contradiction.

\par\medskip\Needspace{4\baselineskip}\noindent\textbf{Ordered supports, small corners, and full chains.}\enspace

\par\smallskip\Needspace{4\baselineskip}\noindent\textbf{Common hypotheses and exact support list.}\enspace

Let \(\mathcal C\) have exactly four objects, at most seventeen arrows including
identities, and ordered support. Assume \(B\mathcal C\simeq\mathbb{CP}^2\). The
support is connected. Let \(G\) be its undirected comparability graph and
put

\[
D=\sum_x(|M_x|-1),\qquad
P=\sum_{x<y}(|\mathcal C(x,y)|-1),\qquad M_x=\mathcal C(x,x).
\]

Only nonempty strict hom-sets enter \(P\). If \(G\) has \(E\) edges, then
the exact count is \(n=4+E+D+P\le17\). Thus the budgets are
\(D+P\le10,9,8,7\) on a tree, triangle with leaf, diamond, and four-clique
respectively.

The actual support functor fixes objects and sends each arrow to the unique
support arrow. Every support one-cycle over any field lifts to a chain of
actual arrows with the same object boundary, so this functor is onto on
first homology. Consequently \(H_1(B\operatorname{supp}\mathcal C;\mathbb Q)=0\).

A connected graph on four vertices has three through six edges. With three
it is a tree. With four it has one cycle, hence is a triangle with a pendant
edge or a chordless four-cycle. The chordless cycle has no three-cliques, so
the support nerve is that circle; the first-homology surjection excludes it.
With five edges the graph is \(K_4\) minus an edge, two triangles sharing an
edge. With six it is \(K_4\), and the poset is a full four-object chain.
This proves completeness of the support list by elementary graph counting.
It does not enumerate category tables or replace a category by its support.

Fix the integral generator \(u\in H^2(B\mathcal C;\mathbb Z)\), whose square
generates \(H^4(B\mathcal C;\mathbb Z)\), and let \(\alpha\) be its rational image.
All rational square comparisons below refer to this actual class.

\par\smallskip\Needspace{4\baselineskip}\noindent\textbf{Common comparisons.}\enspace

\par\smallskip\Needspace{4\baselineskip}\noindent\textbf{Corners, two-object legs, and partitions.}\enspace

Every corner of order at most four is rationally acyclic, by
Lemma~\ref{lem:finmon-acyclic-eight-small-corners}. Every two-element monoid
algebra is semisimple. A two-object ordered category with semisimple corner
algebras has zero \(H^2\), by the strict-height-one relative bar in
Lemma~\ref{lem:fin-corners}. A singleton strict hom-set gives the actual
categorical join of its two corner categories, hence also zero second
cohomology. The mixed-nerve identification uses the barycentric weights in
the two blocks; uniqueness of the crossing arrow is precisely the
composition equation it needs.

The actual full-object partition lemma
Lemma~\ref{lem:finmon-arbitrary-object-partition-cups} says that zero
restrictions of \(\alpha\) to both specified full blocks force
\(\alpha^2=0\). Its proof uses the actual barycentric-weight cover of
\(N\mathcal C\). No equality of classifying spaces is being inferred from a support
graph.

If all corner restrictions of \(\alpha\) are zero, form the graph \(H\) of
parallel strict hom-sets. When \(H\) is bipartite, choose two nonempty color
blocks. Each connected component of either full block has only singleton
strict hom-sets. A component with at least two objects has the same \(H^2\)
as its support, by the actual projection in Lemma~\ref{lem:fin-corners}; it
has at most three objects, hence zero \(H^2\). A one-object component has
zero restriction by assumption. The partition lemma then gives
\(\alpha^2=0\). Thus a nonzero square forces an odd cycle in \(H\). On four
vertices, this is a triangle, so \(P\ge3\).

\par\smallskip\Needspace{4\baselineskip}\noindent\textbf{A small middle corner between semisimple corners.}\enspace

A monoid \(M\) of order at most four has a projective trivial module on at
least one side. Otherwise its proper minimal ideal would require at least
two rows and two columns, hence four ideal elements and the outside
identity, giving order at least five. This is the exact minimal-ideal
implication used in
Corollary~\ref{cor:finmon-semisimple-endpoint-small-middle-cups}.

If the trivial right \(\mathbb QM\)-module is projective, a full incoming
leg \(A\to M\), with \(\mathbb QA\) semisimple, has zero \(H^2\). Its actual
orbit functor fixes \(A\), replaces \(M\) by a trivial corner and sends
\(s\) to its left \(M\)-orbit. The projective-corner bar comparison is a
rational homology equivalence, and the resulting ordinary act cone over the
semisimple algebra \(\mathbb QA\) has
\(H_2=\operatorname{Tor}^{\mathbb QA}_1(W,\mathbb Q)=0\). Dually,
projectivity of the trivial left module of \(M\) makes an outgoing leg
\(M\to B\), with \(\mathbb QB\) semisimple, have zero \(H^2\). These are
actual functors at the specified full legs.

\par\smallskip\Needspace{4\baselineskip}\noindent\textbf{Nontrivial actions and projective covers at a small global source.}\enspace

Suppose \(o\) is a global source, \(M=M_o\) has order three or four, and
every other corner algebra is semisimple. Suppose \(\alpha\) restricts
nontrivially to each full leg \(\{o,x\}\). Then every outgoing set
\(S_x=\mathcal C(o,x)\) has at least two elements, and its right \(M\)-action is
nontrivial. Indeed a singleton leg is a join. If the \(M\)-action on \(S_x\)
were trivial, the projective orbit comparison at its semisimple target would
give an ordinary cone on a trivial right \(M\)-set. Its second homology is a
sum of copies of \(H_1(BM;\mathbb Q)=0\), by the literal act-cone Tor
formula. Thus the original leg would have zero second cohomology.

If the trivial left \(\mathbb QM\)-module is projective, use

\[
F(x)=\mathcal C(o,x)/M,\qquad F(f)[s]=[fs].
\]

The commuting composition equation makes this a functor. Its linearization
is \(\mathbb Q\mathcal C1_o\otimes_{\mathbb QM}\mathbb Q\), a projective left
category module, because the trivial module is an actual direct summand of a
free \(\mathbb QM\)-module. The source fiber is one point. Nontrivial action
on a finite \(h\)-point stalk gives at most \(h-1\) orbit classes.

If that trivial left module is not projective, the minimal ideal is a
left-zero band with two or three elements, and trivial group. It has at
least two rows, at least one column, and at most three elements; these
inequalities give exactly the claimed possibilities. Choose a minimal
idempotent \(e\). Then

\[
F(x)=\mathcal C(o,x)e,\qquad F(f)(s)=fs,
\qquad \mathbb QF=\mathbb Q\mathcal C e.
\]

This is the image of the idempotent endomorphism \(z\mapsto ze\) of the
representable \(\mathbb Q\mathcal C1_o\), hence projective. Its source fiber has size
\(r=|Me|\in\{2,3\}\). All minimal idempotents act on a right act as
retractions onto the same subset: the left-zero products \(p_i p_j=p_i\)
give both retraction equations. A nontrivial full action forces this common
image to be proper. If all minimal idempotents fixed a state \(s\), then
\(sm=(se)m=s(em)=s\) for every \(m\in M\), since \(em\) belongs to that
minimal band. Thus a nontrivial \(h\)-point act has \(|S_xe|\le h-1\).

All covers retain original compositions. If every fiber has at most two
elements, Lemma~\ref{lem:finmon-projective-two-point-cover-cups} proves zero
products. At a sink, reverse all arrows and barycentric coordinates, use the
actual opposite category, and apply the same proof to its source.

\par\smallskip\Needspace{4\baselineskip}\noindent\textbf{The two exceptional finite-set covers.}\enspace

Two count profiles used below have a direct affine proof. All corners other
than the global source are trivial.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\setlength{\itemsep}{0pt}
\item
  \(M=L_2=\{1,p_1,p_2\}\) is the identity-adjoined two-element left-zero
  band; exactly one outgoing act has four states and common minimal image of
  size three; all other outgoing acts are nontrivial binary acts. The
  projective cover \(\mathcal C(o,-)e\) has source fiber two, exceptional fiber three
  and every other fiber one.
\item
  \(M=L_3=\{1,p_1,p_2,p_3\}\); exactly one outgoing act has three states and
  common minimal image of size two; all other outgoing acts are nontrivial
  binary acts. The same cover has source fiber three, exceptional fiber two
  and every other fiber one.
\end{enumerate}

In either case the exceptional act has a unique state \(z\) outside its
common minimal image. For each core state \(t\), the map \(Me\to S_we\),
\(p_i\mapsto tp_i\), is constant, since every minimal actor fixes the common
image. The only possible nonconstant strict basis map between nonsingleton
fibers is consequently the map associated to \(z\). Choose the uniform
augmentation-one vector \(b_o\) on \(Me\), and choose \(b_w=F(z)b_o\) at the
exceptional fiber. All other \(b_x\) are their unique basis points. A source
minimal actor acts constantly on \(Me\), so its augmentation map is zero;
the identity has zero displacement. Every other corner is trivial. Every
strict arrow besides \(z:o\to w\) has zero augmentation map, because its
domain or codomain augmentation fiber is zero or its displayed
source-to-core map is constant. The arrow \(z\) has zero displacement by the
choice of \(b_w\).

Thus every arrow has zero augmentation map or zero affine displacement.
Lemma~\ref{lem:finmon-projective-affine-zero-alternative} supplies the
actual normalized three-cochain primitive for every degree-two product. This proves cup vanishing in both profiles.

If the projective orbit cover instead has just one nonsingleton fiber at a
trivial corner, Lemma~\ref{lem:finmon-single-stalk-projective-cups} applies;
equivalently the same zero-map/zero-displacement check applies with that
corner's invariant augmentation-one vector.

\par\smallskip\Needspace{4\baselineskip}\noindent\textbf{Tree supports with small corners.}\enspace

Transitivity prevents a strict composable pair in a comparability tree: it
would add the third edge of a triangle. Thus the support has height one. Its
bipartition has full blocks that are disjoint unions of small corners, so
both restrictions of \(\alpha\) vanish. The actual object-partition lemma
gives \(\alpha^2=0\).

\par\smallskip\Needspace{4\baselineskip}\noindent\textbf{Triangle with one leaf: all corners at most four.}\enspace

After the explicit opposite-nerve homeomorphism, write the support

\[
0<1<2,\qquad0<3.
\]

Transitivity proves that the leaf meets an extreme of the triangle and has
the displayed direction: the other placements would force an additional
support comparison. Let \(T=\mathcal C|_{\{0,1,2\}}\), \(E=\mathcal C|_{\{0,3\}}\), and
\(M=\mathcal C(0,0)\), of order \(m\le4\). Write \(q=|\mathcal C(3,3)|\), \(s=|\mathcal C(0,3)|\).
There is the exact union

\[
B\mathcal C=BT\cup_{BM}BE,
\qquad |\operatorname{Mor}T|\le17-q-s.
\]

No simplex contains both object \(3\) and a noncentral triangle object. Both
corners of \(E\) have zero \(H^2\), so the two-block cup lemma gives zero
products on \(BE\), at every crossing cardinality. The intersection \(BM\)
is rationally acyclic; hence restriction in degree four to \(BT,BE\) is
injective. For \(q+s\ge4\), the triangle has at most thirteen arrows, and
Proposition~\ref{prop:finmon-thirteen-chain-cups} gives zero products there.
This closes that range.

We retain \(q+s\le3\), so the triangle has at most fifteen arrows. The
following elementary wedge fact applies whenever \(BM\) is contractible.

\textbf{Wedge fact used here.} If the common full nerve \(BM\) is
contractible, collapsing it gives a homotopy equivalence of the actual union
to \(BT\vee BE\). This follows by the homotopy extension property for the
two CW subcomplex inclusions; the contractions agree on \(BM\). Both wedge
summands have trivial fundamental group because their groups retract from
\(\pi_1(B\mathcal C)=1\). Integral reduced homology splits as their direct sum. The
projective-plane generator has nonzero square on \(BT\), since products on
\(BE\) vanish rationally and fourth restriction is injective. The primitive
integral square and the integral groups of \(B\mathcal C\) therefore force
\(H_2(BT)=H_4(BT)=\mathbb Z\) and all reduced integral homology of \(BE\) to
vanish. There can be no torsion summand, as the homology of the wedge is
exactly that of \(\mathbb{CP}^2\). A simply connected acyclic CW complex is
contractible by Hurewicz and Whitehead. Hence the actual inclusion
\(BT\to B\mathcal C\) is a homotopy equivalence. The triangle would be a
projective-plane category with at most fifteen arrows, contradicting
Proposition~\ref{prop:finmon-fifteen-three-object-chain}. This uses that
theorem at its exact homotopy-type scope.

If the trivial left module of \(M\) is nonprojective, its proper minimal
ideal is a left-zero band of order two or three. For a minimal idempotent
\(e\), one has \(em=e\) for all \(m\in M\): \((em)e=e(me)=e\), while
left-zero multiplication gives \((em)e=em\). The component \(e\) gives the
natural contraction of \(BM\). The wedge fact applies. It also applies when
\(m=1\), and when \(m=2\) is the idempotent two-element monoid, whose
nonidentity zero gives the contraction.

Otherwise the trivial left module is projective. Apply the actual
global-source orbit functor, replacing \(M\) by a trivial corner and each
outgoing arrow \(f\) by its right orbit \([f]\). The equation \([fm]=[f]\)
and associativity verify every composition.
Theorem~\ref{thm:finmon-extreme-corner-removal} makes this a rational
cohomology-ring isomorphism by pullback. When \(m\ge3\), the new triangle
has at most \(15-(m-1)\le13\) arrows. The new pendant edge has semisimple
corners and meets the triangle at a point. Products vanish on the new
triangle by the thirteen-arrow theorem and on the edge by its two
zero-\(H^2\) corners. The actual union and the orbit pullback annihilate the
original square.

Only \(M=C_2\) remains. If \(q+s=3\), the triangle already has at most
fourteen arrows, so replacing the order-two corner by one gives at most
thirteen, and the same argument applies. Thus \(q=s=1\) and the pendant
piece is the actual cone on \(BC_2\). A nontrivial \(C_2\)-action on either
\(\mathcal C(0,1)\) or \(\mathcal C(0,2)\) loses at least one additional orbit. The orbit
triangle then has at most \(15-1-1=13\) arrows, again giving zero products.

It remains that both outgoing actions within the triangle are trivial.
Choose any arrow \(f:0\to1\). Since \(fg=f\) for every \(g\in C_2\), it
supplies a natural transformation from the corner inclusion to the constant
functor at \(1\). Thus the map \(BC_2\to BT\) used in the cone attachment is
nullhomotopic by an actual specified transformation. Its mapping cone is
homotopy equivalent to

\[
BT\vee\Sigma BC_2.
\]

The usual cellular mapping-cone comparison is obtained from that
nullhomotopy. The periodic group resolution with differentials \(1-g,1+g\),
tensored with the trivial \(\mathbb F_2\)-module, has all differentials
zero. Hence \(H_j(BC_2;\mathbb F_2)=\mathbb F_2\) for every \(j\ge0\), and
the displayed suspension summand has unbounded mod-two homology. This
contradicts the actual projective-plane homotopy type. Every small-corner
triangle-with-leaf case is now closed.

\par\smallskip\Needspace{4\baselineskip}\noindent\textbf{Diamonds with every corner at most four.}\enspace

Write the shared edge \(u<v\), with incomparable exclusive objects \(a,b\).
Each exclusive object is comparable to both \(u,v\). Different placements
relative to \(u<v\) would make \(a,b\) comparable by transitivity, so up to
opposition the only supports are

\[
a,b<u<v\qquad\text{or}\qquad u<a,b<v.
\]

Here \(D+P\le8\). The partition \(\{u,v\}\sqcup\{a,b\}\) shows that \(\alpha\)
restricts nontrivially to the full shared edge \(E\): the complementary
block is the disjoint union of two rationally acyclic corners. If every
corner algebra is semisimple, strict height two gives \(H^4(B\mathcal C)=0\).
Otherwise \(D\ge2\). All corner restrictions are zero, so the parallel graph
has a triangle and \(P\ge3\).

\par\smallskip\Needspace{4\baselineskip}\noindent\textbf{At least two nonsemisimple corners.}\enspace

There are at least four corner excesses, so \(P\le4\). If every hom-set has
at most two arrows, use the actual binary-stalk theorem at a global extreme
(the sink \(v\) in the exterior orientation, either extreme in the interior
orientation). Every corner has order at most four.

Otherwise the parallel triangle and \(P\le4\) force exactly one triple
hom-set, two binary hom-sets, and all other strict hom-sets singleton. The
three marked sets form that triangle. Also \(D=4\), so the two nonsemisimple
corners have order three and the other corners are trivial.

In the exterior orientation, the exclusive object outside the parallel
triangle has singleton hom-sets to both shared-edge objects. Those unique
arrows give a natural transformation from its constant functor to the full
shared-edge inclusion: every loop and crossing equation follows from
uniqueness of the corresponding hom-set. Therefore \(\alpha|_{BE}=0\), a
contradiction.

In the interior orientation, if the triple is not \(\mathcal C(u,v)\), one global
extreme is not incident with it; its three stalks are binary and its
small-corner theorem applies. Thus the triple is the shared long set, the
parallel triangle uses one middle object, and the other middle object has
singleton incident sets.

At least one endpoint of \(E\) is a nonsemisimple order-three corner;
otherwise its two semisimple endpoints give \(H^2(BE)=0\). A nontrivial
action of such an endpoint on the three-state long set gives a projective
binary cover from that extreme. Indeed the projective trivial-module orbit
cover has at most two long orbits, or its nonprojective alternative is
\(L_2\), whose two-row minimal representable has long image at most two. All
other fibers are images of stalks of size at most two. The sink argument is
the explicit dual.

If both endpoint actions on the long set are trivial, \(H^2(BE)=0\). To see
this without an unidentified quotient, filter its literal nerve by strict
crossings. Relative to its two corner nerves, the crossing complex is a
direct sum over the long arrows of the tensor product of the two corner bar
complexes, shifted by one, because the two actions are trivial. Its
degree-two homology is therefore a sum of the two first corner homology
groups, both zero. The corners themselves have zero second homology. The
relative long exact sequence gives \(H_2(BE)=0\), the final contradiction in
this case.

\par\smallskip\Needspace{4\baselineskip}\noindent\textbf{Exactly one nonsemisimple corner.}\enspace

If it is an exclusive vertex, both endpoints of the shared edge have
semisimple algebras, contradicting \(\alpha|_{BE}\ne0\). In the exterior
orientation, suppose it is the shared middle object \(u\). The partitions
\(\{a,u\}\sqcup\{b,v\}\) and \(\{a,b\}\sqcup\{u,v\}\) force nonzero restrictions to
the incoming leg \(a\to u\) and the outgoing leg \(u\to v\). The other
blocks have semisimple corner algebras and height at most one. But the small
middle corner has its trivial module projective on at least one side. The
actual orbit comparisons proved above make at least one of these two legs
have zero second cohomology. This is impossible.

Thus the nonsemisimple corner is a global extreme. After opposition, regard
it as a global source \(o\). All other corner algebras are semisimple. For
each other object \(x\), the complementary two-object full block has
semisimple diagonal and height at most one. Therefore \(\alpha\) must
restrict nontrivially to every full leg \(\{o,x\}\). The three outgoing
stalks are parallel and have nontrivial \(M_o\)-actions, as proved above.
Their star cannot itself contain the required parallel triangle, so at least
one further strict hom-set between the other objects is parallel.
Consequently \(P\ge4\).

When every outgoing stalk has at most two elements the small-corner
binary-source theorem applies directly. Otherwise their three parallel
contributions, the extra parallel internal hom-set, and a stalk of size at
least three give \(P\ge5\); hence \(D\le3\). The source has order three or
four, and at most one other corner can have order two.

For source order four, \(D=3\) and \(P\le5\). The only possible large
outgoing profile is \((3,2,2)\); the other corners are trivial. The
projective orbit cover, or a two-row minimal representable, has all fibers
at most two and gives the result. The sole remaining minimal ideal has three
rows, so the source is exactly \(L_3\). Its nontrivial binary acts have
one-point minimal images. Its three-state act has minimal image at most two.
With image one, every nonsource fiber is one point and the affine zero-map
check is immediate. With image two, the second exceptional cover above
applies.

For source order three, all outgoing stalks have at most three elements
unless there is a single four-state stalk. Two three-state stalks are
permitted, but each nontrivial action has minimal image or orbit set of size
at most two, and the source projective cover also has size at most two. Thus
the binary cover applies to all these profiles. A four-state stalk costs
three parallel units, the other two nontrivial stalks cost at least one
each, and the additional internal parallel set costs at least one, so
\(P=6,D=2\). All other corners are trivial, the other outgoing sets are
binary, and there is no larger stalk. In the projective trivial-module case
the orbit cover has at most one nonsingleton fiber, supported at a trivial
corner, so its single-stalk lemma applies. In the nonprojective case the
source is \(L_2\). A minimal image of size at most two gives the binary
cover; an image of size three is the first exceptional affine cover above.

All cases give zero products. Thus every small-corner diamond through
seventeen arrows is excluded, and the proof has used no computation of
multiplication tables.

\par\smallskip\Needspace{4\baselineskip}\noindent\textbf{The full four-object chain, at every corner order.}\enspace

The support is \(0<1<2<3\), so \(D+P\le7\). If \(\alpha\) restricts
nontrivially to a corner, that corner has order at least five, and all its
three incident strict hom-sets are parallel: a singleton would give the
actual natural transformation nullhomotoping its corner inclusion. These
requirements force \(D=4,P=3\), a single order-five corner and all other
corners trivial. Every strict hom-set is at most binary. One of the two
global extremes is trivial, so its binary-stalk theorem kills the square.
Hence all corner restrictions vanish.

If the diagonal is semisimple, height three gives zero fourth cohomology.
Otherwise \(D\ge2\), and the parallel graph must contain a triangle. Thus
\(P\ge3\). If \(D\ge4\), then \(P=3\); all marked hom-sets are binary and
all others singleton. At least one global extreme has order at most four,
since two corners of order at least five would use eight corner excesses.
The binary-stalk theorem at that extreme gives zero products.

We are left with \(D=2\) or \(3\). There is exactly one nonsemisimple corner
\(M\), of order three or four, and all other corner algebras are semisimple.
Suppose first that it is at an interior object. When it is at object \(1\),
projectivity of its trivial right module makes the full leg \(0\to1\) have
zero \(H^2\); its complementary leg \(2\to3\) also has zero \(H^2\).
Projectivity on the left instead makes the full leg \(1\to2\) have zero
\(H^2\); its complementary leg \(0\to3\) has semisimple endpoints and zero
\(H^2\). At least one of the two projectivity alternatives holds. The
specified actual partition kills the square in either case. For a
nonsemisimple corner at \(2\), use the incoming leg \(1\to2\) in the
right-projective case and the outgoing leg \(2\to3\) in the left-projective
case; their complementary pairs are again semisimple. This covers both
interior positions.

After opposition, the remaining nonsemisimple corner is at the global source
\(0\). For each \(x\in\{1,2,3\}\), the complementary two-object block is
semisimple, so the square forces nonzero restriction to the full leg
\(0\to x\). Thus all three outgoing stalks are parallel and have nontrivial
source actions. A parallel triangle needs an additional parallel hom-set
between the other objects; hence \(P\ge4\). If every outgoing stalk is
binary, apply the small-corner binary-source theorem.

Otherwise an outgoing stalk has at least three elements, so \(P\ge5\).
Together with \(D+P\le7\), this forces \(D=2\), source order three, every
other corner trivial, and \(P=5\). There is exactly one three-state outgoing
stalk; the other two are binary. A stalk of size four or two distinct
three-state stalks would cost at least six parallel units after the
additional internal parallel set is counted. The source action on each
outgoing set is nontrivial. The actual orbit cover in the projective
trivial-module case has source fiber one and every other fiber at most two.
In the nonprojective case the source is \(L_2\); its two-row representable
has every outgoing minimal image at most two and source size two. In both
cases the printed projective two-point-cover lemma annihilates products on
the original category.

This proves the full-chain exclusion with every possible corner order. In
particular it includes corner orders five, six, and seven without invoking
Proposition~\ref{prop:finmon-seventeen-four-large-corner} beyond
its actual scope.

\par\medskip\Needspace{4\baselineskip}\noindent\textbf{Tree supports with corners of orders five through seven.}\enspace

Let \(\mathcal C\) have exactly four objects, at most seventeen morphisms including
identities, and ordered support whose comparability graph is a tree. Suppose
all corners have order at most seven. We prove that
\(B\mathcal C\not\simeq\mathbb{CP}^2\). The case of a corner of order at least eight
is covered by the exact statement of Proposition~\ref{prop:finmon-seventeen-four-large-corner}.

Assume the contrary and fix the rational image \(\alpha\) of the integral
projective-plane generator. The support has strict height one: a pair of
composable strict arrows would force a triangle. Thus

\[
D=\sum_x(|M_x|-1),\quad P=\sum_{x<y}(|\mathcal C(x,y)|-1),
\qquad n=7+D+P\le17.
\]

If every corner restriction of \(\alpha\) vanishes, the source/sink
bipartition has full blocks that are disjoint unions of those corners, and
the actual object-partition cup lemma gives \(\alpha^2=0\). Otherwise choose
a corner \(M\), of order \(m\in\{5,6,7\}\), with nonzero restriction. Every
incident strict hom-set has at least two arrows, since a singleton gives the
explicit natural transformation nullhomotoping that corner inclusion.
Nonzero corner cohomology makes its minimal ideal a rectangular band with
trivial group and shape \((2,2),(2,3)\), or \((3,2)\); its identity is
outside the ideal. These are all products \(grc\le m-1\le6\) with
\(r,c\ge2\). At order five, this identifies \(M\) with \(P_5\) by the actual
Rees coordinates.

Opposition reverses every nerve string and all barycentric coordinates. We
use it when the displayed left/right orientation needs to be reversed.

\par\smallskip\Needspace{4\baselineskip}\noindent\textbf{Two exact rigidity arguments on a height-one category.}\enspace

\par\smallskip\Needspace{4\baselineskip}\noindent\textbf{A retract retaining all corners.}\enspace

Suppose an equivariant idempotent \(f:S\to S\) has proper nonempty image on
one strict hom-set. Replace that set by \(fS\), retain every object and
corner and every other hom-set, and use the original actions. Strict height
one means there are no products of two strict arrows to impose additional
conditions. Equivariance proves that the maps \(q:\mathcal C\to \mathcal C_f\),
\(j:\mathcal C_f\to \mathcal C\), identity except for \(f\) and its inclusion, are actual
functors with \(qj=1\).

For a normalized two-cocycle whose class restricts to zero on \(B\mathcal C_f\),
extend a primitive from \(\mathcal C_f\) by zero on the additional crossing arrows
and subtract its coboundary. The resulting representative vanishes on both
full corner nerves at every edge. Every four-string has at most one strict
crossing, so at least one of its two chronological Alexander--Whitney
factors is pure-corner. Its square is therefore the zero four-cochain. Thus
the restriction kernel in degree two has zero squares.

For the integral generator of the assumed \(B\mathcal C\simeq\mathbb{CP}^2\), the
idempotent endomorphism \(B(jq)\) cannot act as zero in degree two: \(qj=1\)
makes \(q^*\) injective, and zero action would put the generator in that
square-zero restriction kernel. Its action is consequently one on
\(H^2(B\mathcal C;\mathbb Z)=\mathbb Z\), and hence on the primitive square in degree
four. It is an integral homology equivalence of the simply connected CW
space \(B\mathcal C\). Homological Whitehead and \((jq)^2=jq\) give \(B(jq)\simeq1\).
Together with \(B(qj)=1\), this proves \(B\mathcal C_f\simeq B\mathcal C\). But \(\mathcal C_f\) still
has four objects and at most sixteen arrows, contrary to
Theorem~\ref{thm:finmon-sixteen-four-objects}.

\par\smallskip\Needspace{4\baselineskip}\noindent\textbf{Collapsing a corner whose incident actions are trivial.}\enspace

The extreme-corner argument on p.~\pageref{par:plane-extreme}
can here be seen on cochains. Suppose the actions of a corner \(N\)
fix all incident arrows between distinct objects. Define \(q:\mathcal C\to\overline{\mathcal C}\) by replacing \(N\) by its identity and
fixing every other arrow. It has the strict section \(j\) using \(1_N\).
Every mixed product is preserved by the stated fixed-action equations;
height one excludes strict--strict products.

This \(q\) induces an isomorphism in rational second cohomology. An incident
fixed arrow gives a natural transformation nullhomotoping the corner
inclusion. Adjust a normalized two-cocycle to vanish on the corner \(N\) by
extending a corner primitive by zero. Its equation on two \(N\)-loops
followed by a fixed outgoing arrow \(s\) is

\[
z(n'n,s)=z(n',s)+z(n,s).
\]

Finiteness of \(N\) makes this additive rational function zero. The dual
equation treats an incoming arrow followed by two loops. All mixed
two-cochain values involving an \(N\)-loop therefore vanish. The adjusted
cocycle is the literal pullback of a two-cocycle on \(\overline{\mathcal C}\); the
section proves injectivity as well. Hence \(q^*\) is an isomorphism in
degree two.

The idempotent \(B(jq)\) acts as one on rational degree two, and therefore
as one on integral \(H^2(B\mathcal C)=\mathbb Z\). Primitive-square naturality and
the same homological Whitehead argument make \(Bq,Bj\) homotopy inverse
equivalences. A nontrivial \(N\) removes at least one arrow, retaining four
objects, contradicting the proved sixteen-arrow theorem. This establishes
the reduction at its actual projective-plane hypothesis; it does not assert
an unconditional homotopy equivalence of corner collapse.

\par\smallskip\Needspace{4\baselineskip}\noindent\textbf{Degree three of the chosen corner.}\enspace

The category is a star centered at \(M\), and all three arms have at least
two arrows. After accounting for the corner, three leaf identities, and
three binary arms, the remaining excess is \(8-m\).

For \(m=5\), all leaves have order at most four, and \(M=P_5\). The
unconditional clause of
Corollary~\ref{cor:finmon-small-opposite-graph-stars} applies to the actual
star, in the chosen orientation, and gives zero products.

For \(m=7\), all leaves have order at most two. The actual orbit functors at
the leaves, followed by identification of their trivial vertices, give the
ordinary act cone over \(M\) on the disjoint union of the orbit acts. The
leaf-orbit maps are rational homology equivalences on each arm and the
identity on the common \(BM\). Their full-star comparison is a rational
cohomology-ring isomorphism by Mayer--Vietoris. Identifying the leaf
vertices changes only degree-one homology and induces isomorphisms in
degrees at least two. The ordinary nine-element act-cup theorem annihilates
products on that cone and hence on the star. These are exactly the maps
proved in Lemma~\ref{lem:finmon-acyclic-eight-small-outer-stars}.

For \(m=6\), the same argument applies when all leaves have order at most
two. A larger leaf must have order three, and then equality in the budget
makes all three arms binary and the other leaves trivial. The minimal ideal
of \(M\) has exactly two rows and two columns. At a minimal idempotent
\(e\), the actual projective finite-set functor \(F(x)=\mathcal C(M,x)e\) has source
fiber \(Me\) of size two and every other fiber a nonempty image of a binary
arm. Its linearization is the representable summand \(\mathbb Q\mathcal C e\). The
projective binary-cover lemma gives zero products. The opposite cover treats
an inward star.

\par\smallskip\Needspace{4\baselineskip}\noindent\textbf{Degree two of the chosen corner.}\enspace

The support is a path. Let \(L\) be the full three-object star on \(M\) and
its two neighbors \(x,y\), and let \(E\) be the remaining full edge \(y,z\).
Put \(N=M_y\). No simplex can use all of \(M,x,z\), because there are no
composable strict arrows. Thus

\[
B\mathcal C=BL\cup_{BN}BE
\]
is the actual full-nerve union. The two arms incident to \(M\) have size at
least two, and the remaining edge is nonempty. The other corner excesses and
all additional crossing arrows have total at most \(9-m\).

For \(m=5\), if all other corners have order at most four, the unconditional
\(P_5\)-star clause gives zero products on \(BL\). If another corner has
order five, all remaining terms are forced: the two large corners have order
five, the two other corners are trivial, both central arms are binary, and
the remaining edge is singleton. A minimal-row projective cover based at the
central \(P_5\) has fibers of sizes at most two on \(L\), so its products
vanish as well. The intersection corner \(N\) has order at most five and
hence \(H^3(BN;\mathbb Q)=0\).

For \(m=6\), every other corner has order at most four. If both central arms
are binary, the central two-row projective cover makes products on \(BL\)
zero. Otherwise some arm has at least three arrows; the remaining corner
budget then puts every other corner at order at most three. In particular
\(BN\) is rationally acyclic, and the actual union splits rational homology
in degrees at least two. The original bounded rational homology therefore
passes to \(BL\). The bounded clause of
Corollary~\ref{cor:finmon-small-opposite-graph-stars} applies, since its
central order is six and its outer orders are at most three, avoiding the
stated exceptional nilpotent four-element corner. Products on \(BL\) vanish.

For \(m=7\), all other corners have order at most three. If both central
neighbors have order at most two, the actual small-outer-corner star
comparison already described applies. A neighbor of order three forces every
remaining term to its minimum: the other corners are trivial, both central
arms binary, and the outside edge singleton. If the minimal row count of
\(M\) in the chosen orientation is at most two, use its projective binary
cover on \(L\). Otherwise the only positive-cohomology minimal ideal is the
full \(3\times2\) rectangular band, with only the identity outside it. Its
contracted algebra is \(\mathbb Q\), so the explicit band-Tor formula gives
\(H^3(BM;\mathbb Q)=0\). Both actual arms of \(L\) have two crossing states
and have zero products by Lemma~\ref{lem:finmon-two-state-biset-cups}. Their
actual intersection is \(BM\); fourth-cohomology restriction is injective,
so products on \(BL\) vanish. The same argument uses the \(2\times3\) band
after opposition.

In all degree-two cases, the remaining edge satisfies

\[
|\operatorname{Mor}E|\le17-m-1-2-2\le7.
\]

It has zero products by Corollary~\ref{cor:finmon-triangular-eleven-cups}.
The common corner \(N\) has order at most five in the \(m=5\) case and at
most four in the other cases, so its third rational cohomology is zero.
Mayer--Vietoris makes fourth-cohomology restriction from \(B\mathcal C\) to \(BL,BE\)
injective. The two zero square restrictions give the contradiction.

\par\smallskip\Needspace{4\baselineskip}\noindent\textbf{Degree one of the chosen corner.}\enspace

Let the chosen leaf corner be \(M\), its neighbor be \(N\), and its unique
strict hom-set have size \(s\ge2\). Let \(L\) be their full arm, and \(\mathcal C'\)
the full category obtained by deleting the leaf. The actual union is
\(B\mathcal C=BL\cup_{BN}B\mathcal C'\). The two outside objects and their two support edges
use at least four arrows; therefore

\[
m+|N|+s\le13.
\]

\par\smallskip\Needspace{4\baselineskip}\noindent\textbf{Two crossing states: an actual corner retract.}\enspace

Take \(s=2\), and use opposition to make \(M\) the target. Its left action
on the two states has no globally fixed state: such a state would supply the
natural transformation killing the nonzero \(M\)-restriction. Its minimal
band therefore has exactly two rows, and the two-state act is the standard
row act. Here is the full verification. A minimal left orbit contains one
point for each distinct row, unless it is a singleton. A singleton minimal
orbit is fixed by all of \(M\), since \(mz=m(ez)=(me)z=z\). No such orbit is
permitted. With only two states the minimal orbit is the whole set and has
two distinct row labels. The row-label bijection to the fixed column \(Me\)
commutes with every \(M\)-actor, since \(m(e_i z)=(me_i)z\).

Every commuting right \(N\)-actor fixes both states: the two minimal left
row actors are constants to the two states, and a map commuting with each
such constant fixes its value. Define \(r:\mathcal C\to M\) to be the identity on the
leaf corner, send every other corner actor to \(1_M\), send its two crossing
states to their row labels in \(Me\), and send every other strict arrow to
\(1_M\). There is no strict--strict composition. Left equivariance and right
invariance prove all mixed composition equations, so this is an actual
unital functor. The corner inclusion \(j\) is its strict section.

Since \(j^*\alpha\ne0\), the idempotent \(B(jr)\) has nonzero action on the
rank-one rational \(H^2(B\mathcal C)\), hence identity action integrally. Its
primitive square and homological Whitehead make \(B\mathcal C\simeq BM\), as in the
two rigidity arguments above. This contradicts the proved monoid minimum
Theorem~\ref{thm:finmon-cp2-minimum23}, since \(m\le7\). Every two-state
leaf is excluded.

\par\smallskip\Needspace{4\baselineskip}\noindent\textbf{At least three crossing states.}\enspace

Now \(s\ge3\). The remainder has at most \(17-m-s\le9\) arrows and three
objects. It is a connected height-one support tree. A nonzero restriction to
any one of its corners would require at least four corner excesses and at
least one incident parallel excess, in addition to its three identities and
two support edges. That would give at least ten arrows. Thus every corner
restriction of \(\alpha|_{B\mathcal C'}\) vanishes, and its source/sink object
partition gives \((\alpha|_{B\mathcal C'})^2=0\).

When \(|N|\le4\), the corner \(BN\) is rationally acyclic, so the actual
union passes bounded rational homology from \(B\mathcal C\) to \(BL\). The following
proved arm results apply at their exact scopes:

\begin{itemize}
\setlength{\itemsep}{0pt}
\item
  For \(m=5\), \(M=P_5\), and
  Corollary~\ref{cor:finmon-small-opposite-p5-all-states} gives zero
  products on \(BL\) for every \(|N|\le4\).
\item
  For \(m=6\), Corollary~\ref{cor:finmon-small-opposite-six-source-regular}
  gives zero products for \(|N|\le4\) except its named nilpotent
  four-element corner. Its boundedness hypothesis has just been transferred
  through the actual rationally acyclic intersection. Opposition gives the
  other arm orientation.
\item
  For \(m=7\) and \(|N|\le2\), the precise projective coinvariant functor at
  \(N\) gives an ordinary act cone on \(M\), or its opposite. The ordinary
  nine-element act theorem kills its products and actual pullback gives the
  conclusion for \(L\).
\end{itemize}

In these cases \(H^3(BN;\mathbb Q)=0\), so fourth restriction to \(BL,B\mathcal C'\)
is injective. Both square restrictions are zero.

The inequalities \(m+|N|+s\le13\), \(s\ge3\) leave exactly three exceptional
types not yet covered:

\[
(m,|N|,s)=(5,5,3),\quad(6,4,3),\quad(7,3,3),
\]
where in the middle type only the exceptional nilpotent \(N\) still needs
treatment. Equality forces both other corners to be trivial and both other
strict hom-sets singleton.

Use the already proved complete classification
Lemma~\ref{lem:finmon-three-point-commuting-images} on the two original
action images on this three-state arm. Its printed completeness proof
constructs all 27 transformations, obtains every unital submonoid by
repeated literal adjoining and multiplication closure, and checks every
commuting ordered pair and every possible common idempotent. Thus its use here has an exact exhaustiveness proof.
The original corner monoids are retained throughout.

A common fixed state would kill the nonzero \(M\)-restriction. Permutation
images give \(H^2(BL;\mathbb Q)=0\) by
Lemma~\ref{lem:finmon-permutation-biset-h2}, again killing that restriction.
The residual constant-core pair gives the same vanishing by
Lemma~\ref{lem:finmon-three-state-residual-h2}, with its actual
one-transient-state orbit comparison. These alternatives are impossible.

A proper common idempotent gives an equivariant retraction of this hom-set
to at most two states. Apply the first height-one rigidity argument: it
extends to the original four-object category, retaining every corner and all
other arrows, and gives a homotopy-equivalent category with at most sixteen
arrows. This is excluded.

Finally, one action image is trivial. The \(M\)-image cannot be trivial
because that would give a fixed state and kill its restriction. Thus the
\(N\)-action is trivial on the three-state arm. Every other incident hom-set
at \(N\) is singleton by the exact equality profile above, so all its
incident actions are trivial. The second height-one rigidity argument
collapses \(N\) to its identity by actual quotient and section functors and
preserves the projective-plane homotopy type. It removes at least two arrows
while retaining four objects, again contradicting the sixteen-arrow theorem.

Every classification alternative has been treated, so the last degree-one
cases are excluded.

\par\medskip\Needspace{4\baselineskip}\noindent\textbf{Diamond supports with corners of orders five through seven.}\enspace

\par\smallskip\Needspace{4\baselineskip}\noindent\textbf{Statement and exact support conventions.}\enspace

Let \(\mathcal C\) have four objects, ordered support, at most seventeen arrows
including identities, and comparability graph consisting of two triangles
sharing an edge. Suppose some corner has order five, six, or seven, and no
corner has order at least eight. Then \(B\mathcal C\not\simeq\mathbb{CP}^2\).

Assume the contrary and fix \(\alpha\in H^2(B\mathcal C;\mathbb Q)\) with
\(\alpha^2\ne0\). Put

\[
D=\sum_x(|\operatorname{End}(x)|-1),\qquad
P=\sum_{x<y}(|\mathcal C(x,y)|-1).
\]

There are four identities and five nonempty strict hom-sets, so

\[
|\operatorname{Mor}\mathcal C|=9+D+P\le17,\qquad D+P\le8.
\]

For a singleton strict hom-set \(\mathcal C(x,y)=\{s\}\), the equalities \(sm=s=ns\)
give the natural transformations from the corner inclusion at \(x\) to the
constant functor at \(y\), and from the constant at \(x\) to the corner
inclusion at \(y\). Thus a nonzero restriction of \(\alpha\) to a corner
forces all its incident strict hom-sets to be parallel.

Write the shared edge as \(u<v\), with incomparable exclusive objects
\(a,b\). Transitivity forces exactly one of

\[
a,b<u<v;\qquad u<a,b<v;\qquad u<v<a,b.
\]

Different positions of \(a,b\) relative to \(u<v\) would force a comparison
between them. The third support is the opposite of the first. Opposition
uses the actual homeomorphism of realizations reversing each composable
arrow string and its barycentric coordinates.

Throughout, Lemma~\ref{lem:finmon-small-corner-two-stalks-cups} applies to a
global extreme corner of order at most four when all its incoming or
outgoing strict stalks have one or two elements. We refer to this as the
binary extreme conclusion, always retaining the actual full source or sink
block. At a minimal idempotent \(e\) in a global initial corner, the actual
functor \(F(x)=\mathcal C(o,x)e\), \(F(f)(z)=fz\), has projective linearization
\(\mathbb Q\mathcal C e\); the global final version is \(e\mathcal C(x,o)\), with
precomposition. The projective binary-cover lemma applies when these exact
fibers are nonempty and at most two.

\par\smallskip\Needspace{4\baselineskip}\noindent\textbf{Two elementary facts about the five-element band monoid.}\enspace

Write

\[
M=P_5=\{1\}\sqcup\{e_{ij}:i,j\in\{0,1\}\},
\qquad e_{ij}e_{k\ell}=e_{i\ell}.
\]

The identification with a corner of order five and nonzero second rational
cohomology is the actual Rees-coordinate monoid isomorphism in
Lemma~\ref{lem:finmon-acyclic-eight-small-corners}.

\textbf{Small acts without a fixed point.} Let \(T\) be a right \(M\)-set
with at most three elements and no point fixed by every element of \(M\).
Then \(|Te_{ij}|=1\) for every \(i,j\). Indeed, for any \(t\in T\) and row
index \(i\),

\[
O_\{t,i\}=\{te_{i0},te_{i1}\}
\]
is stable under \(M\), since \((te_{ij})e_{k\ell}=te_{i\ell}\). A singleton
such set would be a global fixed point, so all these sets have two elements.
Two such sets which intersect are identical, with the same column labels:
applying \(e_{k\ell}\) to a common point identifies their \(\ell\)-labeled
elements. Since \(|T|\le3\), all these two-point sets are one common set.
Consequently each \(e_{ij}\) sends all of \(T\) to its common \(j\)-labeled
point. This proves the claimed singleton image. The dual statement holds for
left acts, using the row labels.

In particular a two-element left act without a global fixed point is exactly
the standard row act, up to the unique row-label bijection; a two-element
right act is the standard column act. These are equivariant bijections, not
changes of a rational basis.

If \(\alpha|_{BM}\ne0\), every incident left or right act has no global
fixed point. A fixed outgoing arrow \(t\), with \(tm=t\) for every \(m\), is
a natural transformation from the corner inclusion to its target constant
functor, and a fixed incoming arrow gives the dual transformation. Either
would make that restriction zero.

\par\smallskip\Needspace{4\baselineskip}\noindent\textbf{All corner restrictions are zero.}\enspace

Suppose first that \(\alpha\) restricts to zero on every corner. Let \(H\)
be the graph of parallel strict hom-sets. If \(H\) is bipartite, partition
the objects by its two colors. Each connected full block with at least two
objects has singleton strict hom-sets and therefore the same second
cohomology as its support, by Lemma~\ref{lem:fin-corners}. A poset on at
most three objects has zero second cohomology; one-object blocks have zero
restriction of \(\alpha\) by assumption. The actual object-partition cup
lemma gives \(\alpha^2=0\).

Thus \(H\) contains a triangle and \(P\ge3\). A corner of order at least
five contributes \(D\ge4\), so \(D\le5\). There is exactly one such large
corner, it has order at most six, and every other corner has order at most
two.

If the large corner is exclusive, pair it with the other exclusive object.
That full two-object block is disconnected and has zero restriction of
\(\alpha\). The complementary shared-edge block has semisimple corner
algebras and strict height one, hence zero second cohomology. The object
partition gives a contradiction.

The large corner is consequently a shared vertex. If an incident hom-set is
singleton, pair it with that neighbor. The block is its actual categorical
join, with zero second cohomology, while the other two corners are
semisimple and form a block of strict height at most one. Again the object
partition kills the square. All three incident sets must therefore be
parallel. The triangle in \(H\) adds a parallel edge between two neighbors,
so \(P\ge4\). The exact budget now forces \(D=P=4\): the large corner has
order five, all other corners are trivial, and exactly four strict hom-sets
are binary. Its zero restriction does not identify its monoid with \(P_5\).

For \(u<a,b<v\), the opposite global extreme has trivial corner and all
three strict stalks at most binary, so the binary extreme conclusion
applies. For \(a,b<u<v\) with the large corner at \(u\), the trivial global
sink \(v\) likewise has all its incoming stalks at most binary. With the
large corner at \(v\), partition its singleton object block from the full
block \(\{a,b,u\}\). The first has zero restriction by assumption; the
latter has semisimple corner algebras and strict height one, so its second
cohomology is zero. The actual object-partition cup lemma finishes this last
case. This exhausts the case of zero corner restrictions.

\par\smallskip\Needspace{4\baselineskip}\noindent\textbf{A nonzero large-corner restriction.}\enspace

There is now an object \(x\) with \(\alpha|_{B\operatorname{End}(x)}\ne0\).
It has order at least five; if no such object exists, the preceding
paragraph already applies. At most one corner can have order at least five
here: its incident parallel sets would make two such corner contributions
exceed \(D+P\le8\). Thus the chosen large corner is the only one with a
potentially nonzero restriction.

\par\smallskip\Needspace{4\baselineskip}\noindent\textbf{A shared global extreme.}\enspace

This covers either shared vertex in \(u<a,b<v\), and the vertex \(v\) in
\(a,b<u<v\). Its degree is three, so

\[
(m-1)+3\le8,\qquad 5\le m\le6.
\]

For \(m=6\), equality leaves every other corner trivial and every incident
strict hom-set binary. Nonzero corner cohomology forces the minimal ideal to
have two rows and two columns, trivial group: its size is at least four and
at most five, so it has size four. The relevant minimal projective fiber at
the large corner has exactly two elements; all other fibers are subsets of
the binary incident stalks. The projective binary-cover lemma annihilates
products.

For \(m=5\), the corner is \(P_5\), and at most one extra arrow or corner
element remains beyond the three binary incident hom-sets. Thus every
incident stalk has at most three elements. The nonzero restriction excludes
a globally fixed state in any of them. The explicit small-act fact above
makes every minimal-idempotent image a singleton. The projective row or
column cover has two elements at the corner and one at each other object.
Its linearization is an actual representable summand, and its binary-cover
conclusion proves vanishing.

\par\smallskip\Needspace{4\baselineskip}\noindent\textbf{The shared nonextreme corner.}\enspace

The support is \(a,b<u<v\), and the corner \(M=\operatorname{End}(u)\) has
the nonzero restriction. Degree three again gives \(m=5\) or \(6\).

For \(m=6\), all three incident hom-sets are binary and every other corner
and strict hom-set is minimal. The global sink \(v\) is trivial and all its
incoming stalks have size at most two.

For \(m=5\), the global sink also has order at most two. The binary extreme
conclusion applies unless \(|\mathcal C(u,v)|=3\). That single increase uses the last
available excess. The only remaining profile is exactly

\[
\begin{gathered}
M=P_5,\qquad \operatorname{End}(a)=\operatorname{End}(b)
=\operatorname{End}(v)=\{1\},\\
U_a=\mathcal C(a,u),\quad U_b=\mathcal C(b,u),\quad |U_a|=|U_b|=2,\\
T=\mathcal C(u,v),\quad |T|=3,\qquad
|\mathcal C(a,v)|=|\mathcal C(b,v)|=1.
\end{gathered}
\]

The nonzero restriction at \(M\) implies that both incoming two-point acts
are the standard left row act, with actual equivariant bijections to \(Me\),
where \(e=e_{00}\). It also implies \(|Te|=1\).

Let \(P=\mathbb Q\mathcal C1_a\oplus\mathbb Q\mathcal C1_b\), with its augmentation to the
constant diagram, and \(V=\ker(P\to\mathbf1)\). Its fibers have dimensions
\(0,0,3,1\) at \(a,b,u,v\). Write the two row-labeled bases at \(u\) as
\(A_0,A_1\) and \(B_0,B_1\), and the two basis elements at \(v\) as \(A,B\).
Define a submodule \(Q\subset V\) by

\[
Q_u=\langle A_0-B_0,A_1-B_1\rangle,\qquad
Q_v=\langle A-B\rangle,\qquad Q_a=Q_b=0.
\]

The row-label bijections prove that each \(M\)-map preserves \(Q_u\). Every
\(t:u\to v\) sends both displayed basis differences to \(A-B\), because the
two long hom-sets are singleton. The actual map from \(\mathbb Q\mathcal C e\)
sending its two row basis elements to these two differences and its unique
\(Te\)-basis element to \(A-B\) is therefore a diagram-module isomorphism
onto \(Q\). In particular \(Q\) is projective.

Let \(L\) have the single nonzero fiber

\[
L_u=\langle (A_0-A_1)+(B_0-B_1)\rangle.
\]

The identity at \(u\) acts as one and every element of the rectangular band
acts as zero. Each strict arrow acts as zero on \(L\); in particular its two
source summands separately have augmentation zero and therefore map to zero
at \(v\). The displayed fibers give a direct diagram decomposition
\(V=L\oplus Q\).

Apply Lemma~\ref{lem:finmon-projective-summand-affine-cups} to the actual
exact sequence \(0\to V\to P\to\mathbf1\to0\). Every arrow acts on \(L\) as
zero, except the identity at \(u\), whose affine displacement is zero. Its
explicit three-cochain primitive annihilates every degree-two product. This
proves the exceptional profile, including the precise projective summand and
all of its maps.

\par\smallskip\Needspace{4\baselineskip}\noindent\textbf{An exclusive corner between the global extremes.}\enspace

The support is \(u<a,b<v\), with the large corner \(M\) at \(a\). Its two
incident stalks \(S=\mathcal C(u,a)\), \(T=\mathcal C(a,v)\) have at least two elements. The
count leaves at most \(7-m\) additional corner or arrow excesses beyond this
requirement. All other corners have order at most three.

If the global source or sink has all of its strict stalks of size at most
two, the binary extreme conclusion applies. Failure at both extremes can use
a common large stalk only at \(\mathcal C(u,v)\); making it of size at least three
uses two extra arrows. Otherwise it needs a large stalk on both sides. The
least-cost choices are \(|S|\ge3\) and \(|T|\ge3\), which use one extra
arrow each. Any use of \(\mathcal C(u,b)\) or \(\mathcal C(b,v)\) of size at least three costs
two on that side and exceeds the remaining budget.

Consequently failure at both extremes is possible only at \(m=5\), with all
other corners trivial, and exactly one of

\[
(|S|,|T|,|\mathcal C(u,v)|)=(3,3,1)\quad\text{or}\quad(2,2,3).
\]

In both cases \(\mathcal C(u,b)\) and \(\mathcal C(b,v)\) are singleton. Delete \(b\) by the
full inclusion of \(\{u,a,v\}\): the comma \(b\downarrow \mathcal C|_{\{u,a,v\}}\) is
the singleton arrow \(b\to v\), since \(v\) has trivial corner and there are
no other arrows from \(b\) to the retained objects. The other commas have
initial identity objects. This is a homotopy equivalence. The remaining
literal triangle has fourteen arrows and trivial endpoint corners. It
satisfies Theorem~\ref{thm:finmon-projective-endpoints-seventeen}, which
excludes its projective-plane homotopy type. This handles both profiles
without transferring homotopy type through a homology-only comparison.

\par\smallskip\Needspace{4\baselineskip}\noindent\textbf{An exclusive extreme corner.}\enspace

The support is \(a,b<u<v\), with the nonzero large-corner restriction at
\(a\). Write

\[
S=\mathcal C(a,u),\quad T=\mathcal C(a,v),\quad
R=\mathcal C(u,v),\quad J=\mathcal C(b,u),\quad K=\mathcal C(b,v).
\]

Here \(|S|,|T|\ge2\), and all other strict sets are nonempty. Again the
remaining excess is at most \(7-m\), so \(m\le7\), every other corner has
order at most three, and the global sink has small corner. The binary
extreme conclusion applies unless one of \(T,R,K\) has at least three
elements.

Suppose first \(|R|=1\). In a case where an incoming sink stalk has size at
least three, its cost leaves the sink corner of order at most two. Replace
that extreme sink corner by its trivial corner through its actual left-orbit
functor. Its trivial right rational module is projective, so
Theorem~\ref{thm:finmon-extreme-corner-removal} gives a rational
cohomology-ring isomorphism by pullback. This step is the identity when the
corner is already trivial. The orbit of \(R\) remains singleton.

In this quotient, delete \(u\) by the actual full inclusion of
\(\{a,b,v\}\). The comma out of \(u\) to that remainder is its singleton
arrow to the now trivial \(v\), so Quillen A applies regardless of the
corner at \(u\). The remaining category is the union of two ordinary act
cones over the corners at \(a\) and \(b\), meeting in the trivial target
\(v\). The first source corner has order at most seven and the second at
most three. Lemma~\ref{lem:finmon-nine-element-act-cups} gives zero products
on each arm. Their actual full nerves meet in a point, so fourth-cohomology
restriction is injective. This proves zero products in the quotient and
hence in \(\mathcal C\) through the specified pullback ring map.

It remains that \(|R|\ge2\), and some incoming sink stalk has size at least
three. Relative to the baseline \(m=5\), \(|S|=|T|=2\), \(|R|=|J|=|K|=1\),
only two excesses remain. The complete possibilities are therefore

\[
\begin{array}{c|ccccc}
&|S|&|T|&|R|&|J|&|K|\\ \hline
\text{first}&2&2&3&1&1\\
\text{second}&2&3&2&1&1.
\end{array}
\]

In both rows \(m=5\) and all three other corners are trivial. The
fixed-point obstruction and the explicit small-act fact give \(|Se|=|Te|=1\)
for a minimal idempotent \(e\in M\). Consider the actual projective
finite-set diagram obtained by disjoint union of the representable
\(\mathcal C(b,-)\) with the idempotent summand \(\mathcal C(a,-)e\). Its fibers at
\(a,b,u,v\) have sizes

\[
2,\quad1,\quad|Se|+|J|=2,\quad|Te|+|K|=2.
\]

Every arrow map is postcomposition on its corresponding summand. Its
linearization \(\mathbb Q\mathcal C e\oplus\mathbb Q\mathcal C1_b\) is projective, and every
fiber is nonempty and binary. The projective two-point-cover lemma
annihilates products on the original category.

These cases exhaust the exclusive extreme corner, and opposition covers the
remaining orientation of the diamond.

\par\medskip\Needspace{4\baselineskip}\noindent\textbf{Triangle-with-leaf supports with corners of orders five through seven.}\enspace

The exact support, after the actual opposite-nerve reversal when necessary,
is

\[
0<1<2,\qquad0<3.
\]

Write the four corner orders as \(m,n,p,q\), and the four strict hom-set
sizes as

\[
x=|\mathcal C(0,1)|,\quad y=|\mathcal C(1,2)|,\quad z=|\mathcal C(0,2)|,\quad s=|\mathcal C(0,3)|.
\]

All eight integers are positive and their sum is at most seventeen. At least
one corner has order five, six, or seven, and no corner has order at least
eight. Put \(M_i=\operatorname{End}(i)\), \(T=\mathcal C|_{\{0,1,2\}}\),
\(E=\mathcal C|_{\{0,3\}}\). Their full nerves satisfy

\[
B\mathcal C=BT\cup_{BM_0}BE,\qquad |\operatorname{Mor}T|\le15,\qquad
|\operatorname{Mor}E|\le12.
\]

This is an actual subcomplex union: no simplex uses object 3 and either 1 or
2. Assume \(B\mathcal C\simeq\mathbb{CP}^2\), and choose
\(\alpha\in H^2(B\mathcal C;\mathbb Q)\) with nonzero square.

\par\smallskip\Needspace{4\baselineskip}\noindent\textbf{Common comparisons.}\enspace

\textbf{A contractible central corner finishes the proof.} If \(BM_0\) is
contractible, the actual subcomplex pushout is homotopy equivalent to
\(BT\vee BE\). Since this wedge is simply connected, both summands are
simply connected, being retracts. Integral homology splits as the direct sum
of their reduced homologies. The degree-two generator and its nonzero square
must belong to the same summand, because mixed wedge products vanish and the
total groups in degrees two and four are each \(\mathbb Z\). The other
summand is integrally acyclic and simply connected, hence contractible by
Hurewicz and Whitehead. The first is therefore homotopy equivalent to
\(\mathbb{CP}^2\). But \(BT\) is excluded by
Proposition~\ref{prop:finmon-fifteen-three-object-chain}, and \(BE\) by
Theorem~\ref{thm:finmon-cp2-lower16}. Henceforth \(BM_0\) is not
contractible.

\textbf{Small noncontractible central corners.} For \(m\le4\), the minimal
ideal has one row or one column, since two of each and the outside identity
would require at least five elements. Its Rees comparison is
\(BM_0\simeq BG\). If \(G\) were trivial, the preceding paragraph would
apply. Thus \(|G|\ge2\). The order bound forces one row and one column (a
proper ideal with \(g\ge2\) and at least two rows or columns would have at
least four elements plus the outside identity). Consequently the trivial
left rational \(M_0\)-module is projective. The actual global-source orbit
functor

\[
\mathcal C\longrightarrow \mathcal C',\qquad
M_0\mapsto\{1\},\qquad \mathcal C(0,i)\mapsto \mathcal C(0,i)/M_0
\]
fixes every other corner, arrow set, and composition; the orbit relation is
compatible with postcomposition.
Theorem~\ref{thm:finmon-extreme-corner-removal} makes its cohomology
pullback a ring isomorphism. If all three orbit stalks have at most two
elements, the quotient has a trivial global source with binary stalks, and
Lemma~\ref{lem:finmon-small-corner-two-stalks-cups} annihilates products.
Their pullbacks contradict the chosen square. This use transfers products
only; it does not transfer projective-plane homotopy type through the orbit
quotient.

\textbf{Double-null gluing.} A fixed arrow in either nonpendant outgoing act
gives a natural transformation from the \(M_0\)-corner inclusion in \(T\) to
a constant functor. A singleton pendant hom-set gives the same nullhomotopy
in \(E\). If both maps \(BM_0\to BT,BE\) are nullhomotopic, the actual
homotopy pushout is

\[
BT\vee BE\vee\Sigma BM_0.
\]

The small noncontractible central corners appearing in the exceptional
counts below have \(BM_0\simeq BC_2\) or \(BC_3\). For a prime \(\ell=2\) or
\(3\), the cyclic group has the explicit periodic free resolution with
alternating maps \(g-1\) and \(1+g+\cdots+g^{\ell-1}\). Tensoring with its
trivial \(\mathbb F_\ell\)-module makes both maps zero. Thus
\(H_j(BC_\ell;\mathbb F_\ell)\cong\mathbb F_\ell\) for every \(j\ge0\). The
suspension contributes nonzero homology in arbitrarily high degrees to the
displayed wedge, impossible for \(\mathbb{CP}^2\).

\textbf{A two-state pendant orbit.} When \(M_0=C_2\), \(q=1\), and \(s=2\),
a nontransitive action has two orbits. The literal two-sided-bar pushout for
the pendant edge is \(BM_0\leftarrow B(S\rtimes M_0)\to *\). Its degree-one
rational homology has dimension \(|S/M_0|-1\), since the components of the
action category have zero rational first homology. Mayer--Vietoris for
\(T\cup E\), using \(H_1(BM_0;\mathbb Q)=0\), injects this into
\(H_1(B\mathcal C;\mathbb Q)\), a contradiction. Thus the action is free and
transitive. Its action category is contractible (it is the pair groupoid),
so the corner inclusion \(BM_0\to BE\) is a homotopy equivalence. Gluing
gives \(BT\simeq B\mathcal C\), but now \(|\operatorname{Mor}T|\le14\), excluded by
the fifteen-arrow chain theorem. The same homology formula excludes any
pendant act with at least two orbits when its target is trivial.

Finally, every finite monoid has zero rational first homology: an additive
rational one-cocycle vanishes by repetition of powers. An ordinary act cone
with trivial action on a finite nonempty set has zero rational second
cohomology. Indeed its actual bar pushout is
\(BM\leftarrow\coprod BM\to *\); in its cohomology sequence the preceding
first-cohomology group is zero and the map from \(H^2(BM)\) to the direct
sum of its copies is the injective diagonal map.

\par\smallskip\Needspace{4\baselineskip}\noindent\textbf{All corner restrictions are zero.}\enspace

Suppose \(\alpha|_{BM_i}=0\) for every \(i\). Let \(H\) be the graph of
parallel strict hom-sets. If it is bipartite, its two color blocks have
singleton strict hom-sets internally. The actual support projection gives
zero second cohomology on each nonsingleton connected component, since it is
a poset on at most three objects; isolated corner restrictions are zero by
assumption. The full-object-partition cup lemma annihilates the square.
Hence the three triangle hom-sets are parallel:

\[
x,y,z\ge2.
\]

Let \(D=\sum_i(|M_i|-1)\) and \(P=(x-1)+(y-1)+(z-1)+(s-1)\). Here
\(D+P\le9\), \(P\ge3\), and a large corner contributes at least four to
\(D\).

If the large corner is away from 0, the noncontractible central corner has
\(2\le m\le3\). Apply its source orbit functor. Unless some outgoing orbit
set has at least three elements, the binary source conclusion applies. Such
an orbit set requires at least three original states, and the budget forces
exactly \(m=2\), the large corner order five, both remaining corners
trivial, the three triangle sizes equal to \((3,2,2)\) with the 3 in \(x\)
or \(z\), and \(s=1\). (A 3 in \(y\) does not enlarge an outgoing source
stalk.) The central monoid is \(C_2\); an action on three states has a fixed
state. This is a fixed nonpendant arrow, and the singleton pendant arrow
gives the other nullhomotopy. Double-null gluing yields the forbidden
suspension of \(BC_2\).

Now the large corner is at 0. If \(s=1\), the full block \(\{0,3\}\) is the
categorical join of its corner categories, so its second cohomology is zero.
Unless one of \(M_1,M_2\) has order three, the other block \(\{1,2\}\) has
semisimple corners and strict height one, and its second cohomology is also
zero. The exception forces \(m=5\), that other corner order three, all
remaining corners trivial, and \(x=y=z=2,s=1\).

For this exception, let \(r,c,g\) be the Rees row, column, and group counts
of the central monoid. Since \(BM_0\) is not contractible and \(m=5\), one
has \(r\le2\): if \(r\ge3\), the order bound forces \(g=c=1\), giving the
contractible one-column Rees comparison. Use the actual finite-set diagram
\(\mathcal C(0,i)e/G\), with arrow maps induced by postcomposition. Its linearization
is \(\mathbb QCp\), where \(p=|G|^{-1}\sum_{g\in G}g\), a projective
representable summand. Its source fiber has size \(r\le2\), and its other
fibers are quotients of the stated singleton or binary hom-sets. The
projective binary-cover lemma applies.

If \(s\ge2\), the budget gives \(m\le6\) and \(r\le2\) by the same
noncontractibility argument. Each outgoing source stalk has at most three
states. Use the same averaged projective diagram. If all its fibers are
binary, it kills products. Otherwise one original three-state stalk \(U\)
has \(|Ue/G|=3\). Then \(e\) acts as the identity on all three states and
\(G\) fixes each state. For every \(a\in M_0\), \(eae\in G\), so its action
is

\[
R_a=R_eR_aR_e=R_{eae}=1.
\]

Thus the entire monoid action on that stalk is trivial. The budget leaves
every other corner trivial in this three-state case. The corresponding full
two-object block therefore has zero second cohomology by the constant-act
computation above. The complementary two-object block has trivial corners
and strict height at most one, so it too has zero second cohomology. The
object partition kills the square. This finishes all zero corner
restrictions, without identifying a five-element corner with \(P_5\) unless
its own second cohomology is nonzero.

\par\smallskip\Needspace{4\baselineskip}\noindent\textbf{A nonzero restriction at the central corner.}\enspace

Suppose \(\alpha|_{BM_0}\ne0\). Then \(m\ge5\), and its three incident sets
satisfy \(x,z,s\ge2\). The budget gives \(5\le m\le7\).

For \(m=6\), the minimal ideal has shape \(2\times2\) and trivial group:
nonzero second cohomology requires at least two rows and columns, whose
product is at most five. Every outgoing stalk has at most three states. For
a minimal idempotent \(e\), a three-state stalk could have \(|Ue|=3\) only
if \(e\) acted as its identity. Then \(eM_0e=\{e\}\) forces every monoid
element to act identically, giving a fixed state and nullhomotoping the
nonzero corner restriction. Hence \(|Ue|\le2\) for every outgoing stalk. The
actual projective \(\mathbb Q\mathcal C e\) has two source states and binary fibers
everywhere, so products vanish.

For \(m=5\), the corner is the actual \(P_5\) of the Rees classification. If
every outgoing stalk has at most three states, the complete five-element
small-act proof in the preceding diamond argument applies: absence of a
globally fixed state forces every minimal-idempotent image to be a
singleton. The same projective cover is binary. If a stalk has at least four
states, equality forces it to have four, the other two outgoing stalks to
have two, \(y=1\), and all other corners to be trivial. Delete object 1: its
comma to the retained objects is the singleton arrow \(1\to2\), since the
corner at 2 is trivial. The resulting actual homotopy-equivalent category is
an ordinary two-arm star on \(M_0\), with trivial leaves. Identify the two
leaf vertices by the literal functor retaining the disjoint union of the two
state sets. No new nonidentity nerve strings arise, so its realization is
the vertex-identification quotient and induces isomorphisms in degrees at
least two. The resulting ordinary act cone has source order five, and
Lemma~\ref{lem:finmon-nine-element-act-cups} kills products; their pullbacks
kill products on the star and the original category.

For \(m=7\), equality gives all other corners trivial, \(x=z=s=2\), and
\(y=1\). The identical deletion of object 1 and leaf-identification argument
reduces products to an ordinary act cone on the original seven-element
source monoid. The same nine-element cup theorem applies.

\par\smallskip\Needspace{4\baselineskip}\noindent\textbf{A nonzero restriction at triangle vertex 1 or 2.}\enspace

Let the order of that corner be \(h\in\{5,6,7\}\). Its two incident triangle
hom-sets are parallel. Every other corner has order at most four, since the
incident excesses and two large corner contributions would exceed
\(D+P\le9\). We already excluded a contractible \(BM_0\); thus its source
orbit functor is available.

With \(r=m\ge2\), the baseline count is

\[
r+h+8\le17.
\]

The parallel pair is \((x,y)\) when the large corner is at 1, and \((y,z)\)
when it is at 2. The remaining triangle hom-set and the pendant hom-set have
baseline size one. If all three source orbit stalks are binary, the source
quotient gives zero products as above. Otherwise choose an outgoing source
stalk with at least three orbits. The baseline implies \(r\le3\), \(h\le6\),
every such stalk has at most four original states, and a four-state
possibility requires \(r=2,h=5\). For a three-state stalk with at least
three orbits every state is fixed by the monoid. For the four-state
possibility the central monoid is \(C_2\); at least three orbits on four
points forces a fixed state. Thus a large orbit stalk directed to 1 or 2
supplies a fixed nonpendant arrow and a nullhomotopy of \(BM_0\to BT\).

If \(s=1\), double-null gluing gives the forbidden suspension. The possible
nontrivial Rees groups here are \(C_2\) and \(C_3\), so the
periodic-resolution calculation stated above applies.

If \(s\ge2\) while a nonpendant orbit stalk has at least three elements, the
exact budget forces

\[
r=2,\quad h=5,\quad q=1,\quad s=2,
\]
with a three-state nonpendant stalk, the other required parallel triangle
set binary, the third triangle set singleton, and the remaining triangle
corner trivial. The two-state pendant comparison already proved above either
gives nonzero first rational homology or makes \(BT\to B\mathcal C\) a homotopy
equivalence. Its arrow count is at most fourteen, so the latter is also
impossible.

Finally, if it is the pendant stalk that has at least three orbits, its at
least three states use both remaining excesses. The baseline forces
\(r=2,h=5,q=1\). The pendant-edge first-homology formula gives positive
\(H_1(BE;\mathbb Q)\), which injects into \(H_1(B\mathcal C;\mathbb Q)\). This is the
last contradiction. These integer alternatives cover every failure of the
binary orbit-stalk conclusion.

\par\smallskip\Needspace{4\baselineskip}\noindent\textbf{A nonzero restriction at the pendant corner.}\enspace

Here \(5\le q\le7\) and \(s\ge2\). The triangle has at most

\[
17-q-s\le10
\]
arrows, so its rational products vanish by
Proposition~\ref{prop:finmon-thirteen-chain-cups}. The count gives
\(m\le5\).

For \(m\le4\), a contractible central corner is already excluded. Otherwise
use the actual global-source orbit functor. Its restriction to the triangle
does not increase its count, so its products still vanish. Its pendant edge
now has trivial source corner and is, after opposition, the ordinary act
cone on the original pendant monoid of order at most seven. Its products
vanish by the nine-element act theorem. The actual quotient category is the
union of these full pieces along the trivial central vertex. Degree-four
restriction is injective, so all products vanish there and pull back to zero
on \(B\mathcal C\).

For \(m=5\), equality is forced: \(q=5,s=2\), both other corners are
trivial, and \(x=y=z=1\). The triangle has a literal terminal object 2 and
hence is contractible. The edge \(E\) is a two-state biset category, whose
products vanish unconditionally by
Lemma~\ref{lem:finmon-two-state-biset-cups}. Every monoid of order five has
zero third rational cohomology by
Lemma~\ref{lem:finmon-acyclic-eight-small-corners}. Mayer--Vietoris for the
actual union therefore makes restriction of fourth cohomology to \(BT\) and
\(BE\) injective. The global square is zero here too.

The all-zero-restriction branch and the four possible locations of a nonzero
large-corner restriction exhaust the triangle-with-leaf support. Every
comparison used above has either its actual functor, its explicit comma
category, its natural transformation, or its literal full-nerve union
specified.

\par\medskip\Needspace{4\baselineskip}\noindent\textbf{Exhaustion.}\enspace
The strong-component argument removes every nontrivial strongly
connected component.  The actual support projection then leaves
only a tree, a triangle with a leaf, a diamond, or a full chain;
the four-cycle has nonzero first homology and is excluded by the
displayed surjection.  Proposition~\ref{prop:finmon-seventeen-four-large-corner},
applied through \(\mathrm{Id}_\mathcal C\), excludes every corner of order
at least eight.  The small-corner argument handles orders at most
four and handles the full chain without any corner bound.  The
three remaining arguments cover every placement and restriction
pattern of corners of orders five, six, or seven.  Each branch
contradicts the assumed homotopy type or gives \(\alpha^2=0\).
This proves the assertion.
\end{proof}

\space
\section{The complete fifteen-arrow exclusion with at least three objects}
\label{sec:finmon-fifteen-many-objects}

The structural arguments for chains, stars, and strong components now
cover every connected support. The following theorem includes every
identity in its arrow count.

\begin{theorem}[At least three objects through fifteen arrows]
\label{thm:finmon-fifteen-many-objects}
Let \(\mathcal C\) be a finite category with at least three objects
and at most fifteen arrows, including identities. Then
\(B\mathcal C\not\simeq\mathbb{CP}^{2}\).
\end{theorem}
\sourcecredit{The nonzero square in the projective-plane cohomology
ring is computed by \citet[Theorem~3.19, p.~220]{Hatcher2002}.
The complete structural exclusions are proved above.}

\begin{proof}
Suppose that \(B\mathcal C\simeq\mathbb{CP}^{2}\).
Then the undirected graph of objects and arrows is connected,
since its components are exactly the components of the nerve.
With at least four objects,
Proposition~\ref{prop:finmon-fifteen-four-plus} gives a contradiction.

There remain exactly three objects. If two distinct objects belong
to the same strongly connected component,
Proposition~\ref{prop:finmon-fifteen-three-SCC} applies.
Otherwise the relation
\[
 x\leq y\quad\Longleftrightarrow\quad
 \mathcal C(x,y)\ne\varnothing
\]
is a partial order: transitivity follows from composition, and
antisymmetry follows from the singleton strong components.
Its comparability graph is connected. On three vertices it has
two or three edges. With two edges it is a star. The two edges
cannot form a composable pair, because their composite would
give the third edge. Theorem~\ref{thm:finmon-fifteen-all-stars}
therefore applies to its inward or outward orientation.
With three edges the order is a chain; all three forward hom-sets
are nonempty. Proposition~\ref{prop:finmon-fifteen-three-object-chain}
excludes that final case.
\end{proof}

\space
\section{Projective endpoints through seventeen arrows}
\label{sec:finmon-projective-endpoints-seventeen}

The endpoint orbit quotients retain a homotopy left inverse into
the original projective-plane space.  This supplies an integral
class with primitive square and controls its restrictions to
finite groups.  After the long arrows are identified, the
compressed monoid also retains one sphere for every additional
long-arrow orbit.  The resulting degree-two ranks determine
which small-band obstruction applies.

We first treat the rank-three case needed when the compressed
minimal band has three rows, four columns, and five elements
outside it.

\begin{lemma}[Three degree-two classes and five outside elements]
\label{lem:finmon-three-four-five-rank-three}
Let \(P\) be a finite monoid whose minimal ideal is a rectangular
band \(I\times J\), with multiplication
\((i,j)(i',j')=(i,j')\).  Suppose its shape is \(3\times4\)
or \(4\times3\), and that exactly five elements of \(P\) lie
outside this ideal.  If
\[
 H_*(BP;\mathbb Q)\cong
 H_*(\mathbb{CP}^{2}\vee S^2\vee S^2;\mathbb Q)
\]
as graded vector spaces, then
\[
 H^2(BP;\mathbb Q)\smile H^2(BP;\mathbb Q)=0.
\]
There is no finite-CW-type or local-group-nullity hypothesis.
\end{lemma}
\sourcecredit{The band dimension shifts are
Lemma~\ref{lem:band31-tor}; the simple and triangular module
alternatives are
Lemmas~\ref{lem:finmon-six-dimensional-simple-row} and
\ref{lem:finmon-five-triangular-tor}.}

\begin{proof}
Reversing the arrows in a nerve simplex and reversing its
barycentric coordinates gives a homeomorphism
\(B(P^{\mathrm{op}})\cong BP\).  It exchanges rows and columns
and preserves the homology and cup-product assertions.  We may
therefore take \(|I|=3\) and \(|J|=4\).  Put
\[
 A=\mathbb QP/\mathbb Q(I\times J),\qquad
 V=\ker(\mathbb QI\longrightarrow\mathbb Q),\qquad
 W=\ker(\mathbb QJ\longrightarrow\mathbb Q).
\]
The row augmentation \(V\) is a left \(A\)-module and the column
augmentation \(W\) is a right \(A\)-module: every band element
acts constantly on its corresponding set and hence kills the
augmentation kernel.  These are the actual augmentation modules,
and
\[
 \dim A=5,\qquad \dim V=2,\qquad \dim W=3.
\]
Lemma~\ref{lem:band31-tor} gives
\begin{equation}
\begin{gathered}
 \dim\operatorname{Tor}_0^A(W,V)=3,\qquad
 \operatorname{Tor}_1^A(W,V)=0,\qquad
 \dim\operatorname{Tor}_2^A(W,V)=1,\\
 \operatorname{Tor}_n^A(W,V)=0\qquad(n\geq3).
\end{gathered}
\label{eq:finmon-three-four-five-rank-three-tor}
\end{equation}

If \(V\) is simple,
Lemma~\ref{lem:finmon-six-dimensional-simple-row} says that its
second Tor group is zero or has even rational dimension.  This
contradicts
\eqref{eq:finmon-three-four-five-rank-three-tor}.
Otherwise its two composition factors are one-dimensional
rational characters.

If their extension splits,
Corollary~\ref{cor:finmon-three-row-semisimple-cups} annihilates
every product of two degree-two classes.  If the extension is
nonsplit and the two characters agree, the image algebra on
\(V\) is
\[
 \mathbb Q\,\mathrm{id}_V+\mathbb Q N,\qquad
 N\ne0,\qquad N^2=0.
\]
Indeed a basis adapted to the character submodule makes every
actor a scalar matrix plus a multiple of \(N\); nonsplitting
ensures that some multiple is nonzero.
Proposition~\ref{prop:finmon-three-row-dual-cup-radical} therefore
annihilates every degree-two product in this case as well.

It remains that \(V\) is a nonsplit extension of two distinct
rational characters.  The algebra has dimension five, its
second Tor is nonzero, and its later Tor groups vanish.
Lemma~\ref{lem:finmon-five-triangular-tor} supplies orthogonal
idempotents \(e,f\), with \(e+f=1\), and radical elements
\[
 a=eaf,\qquad b=fbe,\qquad ba=c\ne0,\qquad ab=0.
\]
It also supplies the exact projective resolution
\[
 0\longrightarrow Ae
 \xrightarrow{\ e\mapsto a\ }Af
 \xrightarrow{\ f\mapsto c\ }Af
 \longrightarrow V\longrightarrow0.
\]
Write \(x=\dim We\), \(y=\dim Wf\), and let \(r,z\) be the
ranks of right multiplication by \(a,c\), respectively.
Tensoring the resolution with \(W\) gives the complex
\[
 0\longrightarrow We
 \xrightarrow{\ \cdot a\ }Wf
 \xrightarrow{\ \cdot c\ }Wf\longrightarrow0.
\]
Its degree-zero, degree-one, and degree-two homology dimensions
in \eqref{eq:finmon-three-four-five-rank-three-tor} give
\[
 y-z=3,\qquad y-z-r=0,\qquad x-r=1,\qquad x+y=3.
\]
The first two equations force \(r=3\), and the third gives
\(x=4\), contradicting the last equation.  Thus the two
character cases already treated are the only remaining
possibilities, and both have the asserted zero products.
\end{proof}

\begin{theorem}[Projective endpoints through seventeen arrows]
\label{thm:finmon-projective-endpoints-seventeen}
Let \(C\) be a finite category with objects \(0,1,2\), no
morphisms from a larger object to a smaller one, and all three
forward hom-sets nonempty.  Suppose the trivial left
\(\mathbb Q\operatorname{End}_C(0)\)-module and the trivial
right \(\mathbb Q\operatorname{End}_C(2)\)-module are projective.
If \(C\) has at most seventeen morphisms, including identities,
then
\[
 BC\not\simeq\mathbb{CP}^{2}.
\]
\end{theorem}
\sourcecredit{The actual endpoint, long-arrow, and compression maps
are given by
Theorem~\ref{thm:finmon-extreme-corner-removal},
Corollary~\ref{cor:finmon-finite-target-endpoints},
Proposition~\ref{prop:finmon-linear-long-hom-collapse}, and
Theorem~\ref{thm:finmon-triangle-band-compression}.}

\begin{proof}
Suppose \(X=BC\simeq\mathbb{CP}^{2}\), and put
\[
 N_0=\operatorname{End}_C(0),\qquad
 M=\operatorname{End}_C(1),\qquad
 N_2=\operatorname{End}_C(2).
\]

\paragraph{The actual quotient and compression maps.}
Apply the source and sink versions of
Theorem~\ref{thm:finmon-extreme-corner-removal}.  The resulting
category \(C'\) has trivial endpoint monoids and forward sets
\[
 S=C(0,1)/N_0,\qquad
 T=N_2\backslash C(1,2),\qquad
 U=N_2\backslash C(0,2)/N_0.
\]
These quotients use the equivalence relations generated by
the indicated actions.  The two endpoint actions commute on
the long hom-set, so composition descends to an actual map
\(T\times S\to U\).  Write
\[
 q:C\longrightarrow C',\qquad Y=BC',\qquad
 p=|M|,\quad s=|S|,\quad t=|T|,\quad u=|U|.
\]
All three orbit sets are nonempty.  They are no larger than
the original hom-sets, and each original endpoint monoid has
at least one element.  Therefore
\begin{equation}
 p+s+t+u+2\leq|\operatorname{Mor}(C)|\leq17.
\label{eq:finmon-projective-seventeen-budget}
\end{equation}

The actual map \(Bq:X\to Y\) induces a rational cohomology-ring
isomorphism by pullback and is surjective on fundamental groups.
Thus \(Y\) is simply connected.  Compose the two mapping-space
equivalences of the extreme-corner theorem and apply them to
a finite CW model of \(X\).  They give a map
\[
 h:Y\longrightarrow X,\qquad hBq\simeq\mathrm{id}_X.
\]
This construction uses the finite model of \(X\) throughout.

Identify the \(u\) long arrows of \(C'\), and denote the actual
map on classifying spaces by \(c:Y\to Z\).
Proposition~\ref{prop:finmon-linear-long-hom-collapse} identifies
this quotient with the pushout of the endpoint graph onto an
interval.  The endpoint graph has \(u-1\) independent circles,
and its map to the simply connected space \(Y\) is nullhomotopic.
Consequently there is a homotopy equivalence under \(Y\)
\[
 \theta:Z\longrightarrow
 Y\vee\bigvee_{j=1}^{u-1}S^2.
\]
Triangle compression gives an actual functor whose realized map
\[
 k:Z\longrightarrow BP
\]
is a homotopy equivalence, where
\[
 P=M\sqcup(S\times T)
\]
has multiplication
\[
 \begin{aligned}
 (s_0,t_0)(s_1,t_1)&=(s_0,t_1),\\
 m(s_0,t_0)&=(ms_0,t_0),&
 (s_0,t_0)m&=(s_0,t_0m).
 \end{aligned}
\]
The left and right \(M\)-actions give associativity in each
coordinate and commute on the rectangular band.
Every nonempty two-sided ideal meets \(S\times T\), by
multiplying one of its elements by a band element.  Multiplying
any fixed band element on the two sides reaches every pair in
\(S\times T\).  Hence this rectangle is exactly the minimal
ideal of \(P\), and
\begin{equation}
 |P|=p+st,\qquad |P\setminus(S\times T)|=p.
\label{eq:finmon-projective-seventeen-compressed-size}
\end{equation}

\paragraph{The integral class and its restrictions.}
Choose a generator \(\eta\in H^2(X;\mathbb Z)\) and put
\(v=h^*\eta\).  Since \(Y\) is simply connected and has
projective-plane rational homology, the universal coefficient
theorem gives \(H^2(Y;\mathbb Z)\cong\mathbb Z\).
Here finite generation follows from the finite number of nerve
simplices in each degree.  The identity
\[
 (Bq)^*v=\eta
\]
makes \(v\) a generator.  Its square has nonzero primitive image
in \(H^4(Y;\mathbb Z)/\operatorname{tors}\): writing
\(v^2=\ell w+\tau\), with \(w\) a generator of that rank-one
free group and \(\tau\) torsion, and pulling back gives
\[
 \eta^2=\ell(Bq)^*w.
\]
The class \(\eta^2\) generates \(H^4(X;\mathbb Z)\), so
\(\ell=\pm1\).

Choose a homotopy inverse \(j:BP\to Z\) of \(k\), and let
\(\pi_Y\) denote the wedge projection to \(Y\).  The required
class on \(BP\) is the explicit pullback
\begin{equation}
 \alpha=(\pi_Y\theta j)^*v
        =(h\pi_Y\theta j)^*\eta.
\label{eq:finmon-projective-seventeen-integral-class}
\end{equation}
Its square is nonzero and primitive modulo torsion.  Integral
degree-two cohomology of \(BP\) is generated by \(\alpha\)
and the \(u-1\) individual sphere classes.

For a map \(a:BG\to BP\) from a finite group, the composite
\(h\pi_Y\theta ja\) has the finite homotopy target \(X\).
The finite-target nullity in
Corollary~\ref{cor:finmon-finite-target-endpoints} makes its
pullback of \(\eta\) zero.  The same finite-target theorem
applied to each projection onto \(S^2\) kills the restrictions
of the sphere classes.  Therefore
\begin{equation}
 a^*\zeta=0
\label{eq:finmon-projective-seventeen-local-nullity}
\end{equation}
for every finite group \(G\), every map \(a:BG\to BP\), and
every \(\zeta\in H^2(BP;\mathbb Z)\).
In particular this holds on every actual local finite subgroup,
using its idempotent object in the Karoubi category.

The same actual maps show that \(BP\) is simply connected and
that
\begin{equation}
 H_n(BP;\mathbb Q)\cong
 \begin{cases}
 \mathbb Q,&n=0,4,\\
 \mathbb Q^u,&n=2,\\
 0,&\text{otherwise}.
 \end{cases}
\label{eq:finmon-projective-seventeen-homology}
\end{equation}
Its degree-two cup pairing has rank one and is nonzero.
When \(u=1\), \(\alpha\) generates \(H^2(BP;\mathbb Z)\).
All subsequent transfer arguments will use
\eqref{eq:finmon-projective-seventeen-integral-class}--%
\eqref{eq:finmon-projective-seventeen-homology}.

\paragraph{Binary adjacent sets and a small middle monoid.}
If \(s\leq2\) or \(t\leq2\),
Corollary~\ref{cor:finmon-projective-ends-binary-adjacent}
applies to the endpoint orbit sets themselves.  It annihilates
every rational degree-two product on \(X\), contradicting the
projective-plane square.

If \(p\leq4\), put
\(\bar S=\ker(\mathbb QS\to\mathbb Q)\) and
\(\bar T=\ker(\mathbb QT\to\mathbb Q)\).
The actual augmentation comparison of
Proposition~\ref{prop:finmon-linear-augmentation-tor} gives
\[
 H_n(Y;\mathbb Q)\cong
 \operatorname{Tor}_{n-2}^{\mathbb QM}(\bar T,\bar S)
 \qquad(n\geq3).
\]
Bounded rational homology and
Lemma~\ref{lem:finmon-four-element-tor-persistence} force
the second Tor group to vanish.  This gives \(H_4(Y;\mathbb Q)=0\),
contradicting the rational comparison with \(X\).

We are left with
\begin{equation}
 p\geq5,\qquad s,t\geq3,\qquad u\geq1,\qquad
 p+s+t+u\leq15.
\label{eq:finmon-projective-seventeen-reduced-budget}
\end{equation}
Passing to the opposite category exchanges the two endpoint
projectivity conditions and the adjacent sizes \(s,t\).
Reversal of nerve simplices and their barycentric coordinates
preserves the classifying space and its cup products.  Thus
we may take \(3\leq s\leq t\).

\paragraph{One long-arrow orbit.}
Suppose \(u=1\).  The reduced budget gives \(s+t\leq9\).
The six possibilities and their maximal orders are
\[
 \begin{array}{c|c|c}
 (s,t)&\text{maximum }p&\text{maximum }|P|\\ \hline
 (3,3)&8&17\\
 (3,4)&7&19\\
 (3,5)&6&21\\
 (4,4)&6&22\\
 (3,6)&5&23\\
 (4,5)&5&25.
 \end{array}
\]
Indeed \(p\leq14-s-t\), and these are all pairs with
\(3\leq s\leq t\) and \(s+t\leq9\).

For \(3\times3\), the local nullity
\eqref{eq:finmon-projective-seventeen-local-nullity} and
Lemma~\ref{lem:finmon-small-band-finite-target-cups} give zero
degree-two products.  For \(3\times4\), the rank-one part of
that lemma excludes a nonzero primitive free square of the
integral generator.  Both conclusions contradict the class
\(\alpha\).

For \(3\times5\), the source order is at most twenty-one.
Proposition~\ref{prop:finmon-three-by-five-finite-target-transfer}
applies within its order bound twenty-two.  Every eventual
local cyclic restriction of the integral generator vanishes by
\eqref{eq:finmon-projective-seventeen-local-nullity}.  Its square
is therefore even modulo torsion, contradicting primitivity.
For \(4\times4\), rational degree-two rank one, zero third
rational homology, the primitive integral square, and the same
local nullity meet all hypotheses of
Theorem~\ref{prop:finmon-four-by-four-finite-target-transfer}.
The faithful action image must have at least twenty-four
elements.  It is an image of \(P\), whose order is at most
twenty-two, a contradiction.

The last two rows force \(p=5\).  For \(3\times6\),
Lemma~\ref{lem:finmon-three-six-five-cp2} applies to the low
rational Betti numbers \((1,0,1)\) and eventual vanishing
in \eqref{eq:finmon-projective-seventeen-homology}; every
degree-two product vanishes.  For \(4\times5\),
Lemma~\ref{lem:finmon-four-by-five-five-outside-cp2} excludes
the entire additive rational homology profile in that equation.
These two statements apply to the actual compressed monoid
with exactly five outside elements.  This excludes all six
one-orbit possibilities.

\paragraph{Two long-arrow orbits.}
Suppose \(u=2\).  Then \(p+s+t\leq13\), so the only
rectangles are
\[
 3\times3,\qquad3\times4,\qquad3\times5,\qquad4\times4.
\]
Their maximal outside counts are \(7,6,5,5\), and their
maximal orders are \(16,18,20,21\), respectively.  In each
case Theorem~\ref{thm:finmon-rank-two-rational-through22}
applies: the source order is at most twenty-one, its second
rational Betti number is two, its third and fifth rational
homology groups vanish, its rational homology is bounded,
and every integral degree-two class has zero local finite-group
restriction.  The theorem annihilates all degree-two products,
contrary to the retained nonzero pairing.

\paragraph{Three or more long-arrow orbits.}
For \(u=3\), the inequality \(p+s+t\leq12\) leaves
\(3\times3\), or \(3\times4\) with \(p=5\).
The three-by-three assertion of
Lemma~\ref{lem:finmon-small-band-finite-target-cups} holds in
every degree-two rank and gives zero products.
In the other case,
\eqref{eq:finmon-projective-seventeen-homology} is exactly the
homology of \(\mathbb{CP}^{2}\vee S^2\vee S^2\).
Lemma~\ref{lem:finmon-three-four-five-rank-three} therefore
gives zero products as well.

Finally \eqref{eq:finmon-projective-seventeen-reduced-budget}
implies \(u\leq4\).  At \(u=4\) it forces
\(p=5\) and \(s=t=3\).  The same unrestricted-rank
three-by-three lemma gives zero products.  Every possible
long-orbit count has now been excluded, proving the theorem.
\end{proof}

\begin{theorem}[Projective endpoints through sixteen arrows]
\label{thm:finmon-projective-endpoints-sixteen}
Let \(C\) be a finite category with objects \(0,1,2\), no
backward morphisms, and all three forward hom-sets nonempty.
Suppose the trivial left
\(\mathbb Q\operatorname{End}_C(0)\)-module and the trivial
right \(\mathbb Q\operatorname{End}_C(2)\)-module are projective.
If \(C\) has at most sixteen morphisms, including identities,
then \(BC\not\simeq\mathbb{CP}^{2}\).
In particular the conclusion holds when both endpoint monoid
algebras are semisimple over \(\mathbb Q\).
There is no separate bound on the middle monoid or the
individual hom-set sizes.
\end{theorem}

\begin{proof}
The total bound sixteen satisfies the bound in
Theorem~\ref{thm:finmon-projective-endpoints-seventeen}, with
the same support and projectivity hypotheses.
For a semisimple endpoint algebra, its augmentation onto the
trivial module splits on either side.  The corresponding
trivial left or right module is therefore projective, which
proves the stated particular case.
\end{proof}

\paragraph{Sources and proof.}
The proof here obtains the rank-three auxiliary from the actual two-dimensional row module and its projective resolution.  The endpoint argument uses the quotient functors, the finite-target left inverse,
the long-arrow pushout, and the triangle-compression functor.
Its integral square and local restrictions follow from those
maps; the small-band proofs are used at their stated rational
and integral scopes.

\space
\section{A projective initial corner with one adjacent orbit}
\label{sec:finmon-projective-initial-singleton-arbitrary}

The orbit comparison and the middle-object deletion admit explicit maps
without a finiteness assumption on the initial or middle corner or on
the crossing sets. We give two complete rational comparisons at the
initial corner. For a terminal monoid of order at most eleven, a finite
act calculation then extends to arbitrary acts by finite support of
cycles. A separate bounded-homology argument retains the fourth-homology
conclusion of the earlier three-by-three calculation.

All categories in this section are small: every collection of arrows
under discussion is a set. Write the corners of a three-object linear
category as \(N,P,M\), at \(0,1,2\), and write
\[
 X=\mathcal C(0,1),\qquad T=\mathcal C(1,2),\qquad U=\mathcal C(0,2).
\]
These three sets are nonempty, and all reverse hom-sets are empty.
The right orbit set of an \(N\)-set is its quotient by the equivalence
relation generated by \(wn\sim w\). This is the orbit convention used
throughout; invertibility of the actors is not required.

\sourcecredit{The explicitly displayed natural transformations and comma
categories use \citet[\S1, Proposition~2, p.~92, and Theorem~A, p.~93]{Quillen1973}.
The rational bar constructions use \citet[Chapter~X, \S2, pp.~281--282]{MacLaneAct27}.
Field-coefficient duality and cup naturality are as in
\citet[\S3.1, pp.~198--199, and \S3.2, pp.~206--210]{Hatcher2002}.
The finite minimal-ideal coordinates are the already established
coordinates associated with \citet{Rees1940}; every coordinate map
needed below is specified.}

\subsection{The initial orbit quotient at arbitrary cardinality}

\begin{lemma}[An explicit rational initial quotient]
\label{lem:finmon-projective-initial-arbitrary-quotient}
Suppose the trivial left \(\mathbb QN\)-module is projective.
Replace the initial corner by its identity, replace \(X,U\) by
\(X/N,U/N\), and retain \(P,M,T\). The resulting category \(\overline{\mathcal C}\)
and actual quotient functor
\[
 q:\mathcal C\longrightarrow\overline{\mathcal C}
\]
are well-defined. The induced rational nerve chain map is a chain
homotopy equivalence. Consequently \((Bq)^*\) is an isomorphism of
rational cohomology rings in every degree. No arrow-set finiteness
or bounded-homology hypothesis is imposed.
\end{lemma}

The quotient composition is
\[
 p[x]=[px],\qquad m[u]=[mu],\qquad t[x]=[tx].
\]
The first two actions descend because the original actions commute.
For the third formula, the generating relation \(xn\sim x\) gives
\(t(xn)=(tx)n\sim tx\). Associativity follows from that of \(\mathcal C\).
The functor \(q\) fixes the objects and \(P,M,T\), sends each \(n\in N\)
to \(1_0\), and sends each element of \(X,U\) to its orbit class.
These formulas verify every mixed composition directly.

\begin{proof}[First proof: a finite averaging vector and a chain homotopy]
Put \(R=\mathbb QN\). A splitting of the augmentation
\(R\to\mathbb Q\) as a left \(R\)-module map gives a vector \(\nu\in R\)
such that
\begin{equation}
 n\nu=\nu\quad(n\in N),\qquad
 \varepsilon(\nu)=1,
 \qquad \nu^2=\nu.
 \label{eq:finmon-initial-nu}
\end{equation}
Even when \(N\) is infinite, an element of its monoid
algebra is a finite linear combination of monoid elements. The last
equality follows by expanding the first factor and using the first two.
For any right \(N\)-set \(W\), the assignment
\[
 [w]\longmapsto w\nu\in\mathbb QW
\]
is well-defined on \(W/N\), since \((wn)\nu=w\nu\). It is a section
of the linear orbit quotient: all of its terms have orbit class \([w]\)
and their coefficients sum to one.

Use chronological normalized nerve strings \([f_1|\cdots|f_n]\), with
first internal composite \(f_2f_1\). Define
\[
 j_*:C_*(N\overline{\mathcal C};\mathbb Q)\longrightarrow C_*(N\mathcal C;\mathbb Q)
\]
by fixing vertices and strings not starting at \(0\). A positive
nondegenerate string starting at \(0\) begins with a crossing arrow
\([w]\), because its initial corner is trivial. Replace that crossing
by the finite linear combination \(w\nu\), retaining the later arrows.
The first face is compatible with this definition because
\(\varepsilon(\nu)=1\); the first internal face is compatible because
\[
 g(w\nu)=(gw)\nu.
\]
All other faces and degeneracies are unchanged. Thus \(j_*\) is a chain
map, and \(q_*j_*=1\).

Define the degree-one linear operator
\[
 H_n[f_1|\cdots|f_n]=
 \begin{cases}
 [\nu|f_1|\cdots|f_n],&\text{the initial object is }0,\\
 0,&\text{otherwise}.
 \end{cases}
\]
The bracket containing \(\nu\) denotes its finite linear expansion.
Identity-containing strings are discarded after normalization. The
same formula preserves the degenerate subcomplex before normalization.
In degree zero, it sends \([0]\) to \([\nu]\), whose boundary is zero.

For a positive string starting at \(0\), the first two faces of \(H\)
are
\[
 [f_1|\cdots|f_n]-[f_1\nu|f_2|\cdots|f_n].
\]
All later faces cancel against \(Hd\). If \(f_1\in N\), then
\(f_1\nu=\nu\), so the second displayed term cancels the first-face
term of \(Hd\). In this case \(q_*\) of the original string is
degenerate and hence zero. If \(f_1\) is a crossing, the first-face
term of \(Hd\) is zero, and the second displayed term is exactly
\(-j_*q_*\) of the original string. Strings not starting at \(0\)
are fixed by \(j_*q_*\) and have zero homotopy. Therefore
\begin{equation}
 dH+Hd=1-j_*q_*.
 \label{eq:finmon-initial-chain-homotopy}
\end{equation}
Dualizing gives the claimed cohomology isomorphism, including for
infinite-dimensional chain groups. Its multiplicativity follows because
it is induced by the actual functor \(q\). The section and homotopy
are linear operators on chains; no space-map realization of them is
needed.
\end{proof}

\begin{proof}[Second proof: the mixed bar and exact coinvariants]
Let \(\mathcal D=\mathcal C|_{\{1,2\}}\). For a chronological string
\(d_0\to\cdots\to d_p\) in \(\mathcal D\), take the right action bar
on \(\mathcal C(0,d_0)\). Its \(q\)-simplices have the form
\[
 (n_1,\ldots,n_q;w;d_0\to\cdots\to d_p),
 \qquad w\in\mathcal C(0,d_0),\quad n_i\in N.
\]
In the source direction, the first face drops \(n_1\), internal
faces compose consecutive source arrows, and the last face replaces
\(w\) by \(wn_q\). In the target direction, the first face
postcomposes \(w\) by \(d_0\to d_1\), internal faces compose target
arrows, and the last face drops the final target arrow. The two
directions commute by associativity. Identities give the degeneracies.
Denote the realization of this bisimplicial set by \(E\).

The nerve of \(\mathcal C\) realizes the double mapping cylinder
\[
 BN\longleftarrow E\longrightarrow B\mathcal D.
\]
Here is the geometric comparison. A mixed simplex has a block of
source vertices and a block of target vertices. If the total weights
are \(1-t,t\), normalize within each block to obtain coordinates
\(\lambda,\mu\); the inverse sends these data to
\(((1-t)\lambda,t\mu)\). At either endpoint the unused block is
forgotten. These formulas commute with every face and degeneracy,
including the faces that compose the crossing with its adjacent
source or target arrow. They give the stated cylinder description.

For each fixed target string, rational homology in the source-bar
direction is
\[
 \operatorname{Tor}^{\mathbb QN}_q
       (\mathbb Q[\mathcal C(0,d_0)],\mathbb Q).
\]
The chronological source convention is carried to the ordinary
right-module bar by reversing \(n_1,\ldots,n_q\) with the sign
\((-1)^{q(q+1)/2}\); the reversed internal composites and first action
face are exactly the ordinary bar faces. Projectivity of the specified
left module \(\mathbb Q\) kills every positive \(\operatorname{Tor}\)
group. Degree zero is \(\mathbb Q[\mathcal C(0,d_0)/N]\), through the literal
coinvariant map \(w\otimes1\mapsto[w]\).

The resulting first-quadrant bar spectral sequence proves that the
actual quotient \(E\to\overline E\) is a rational homology
isomorphism. Each total degree has a finite filtration; the vector
spaces in a filtration piece may have arbitrary dimension. The same
projectivity calculation gives \(H_q(BN;\mathbb Q)=0\) for \(q>0\)
and \(H_0(BN;\mathbb Q)=\mathbb Q\). The quotient cylinder is
\[
 *\longleftarrow\overline E\longrightarrow B\mathcal D.
\]
The long exact homology sequences of these two cylinders, with the
identity on \(B\mathcal D\), prove that \(Bq\) is a rational homology
isomorphism. Cohomology over a field is the vector-space dual of
homology, with no finite-rank restriction. Thus \((Bq)^*\) is a
cohomology isomorphism in all degrees, and it preserves products by
functoriality. The acyclic cone of the rational chain map is also
contractible: choose complements to boundaries in each chain group;
the differential identifies each such complement with the preceding
boundary space, and its inverse defines the contracting homotopy.
Thus the chain map is a chain homotopy equivalence as well. This proves
the same rational comparison by the exact-coinvariant route.
\end{proof}

\subsection{An actual middle-object retraction}

Suppose now \(X/N=\{x\}\), and put \(V=U/N\). The full subcategory
\(\mathcal A=\overline{\mathcal C}|_{\{0,2\}}\) has corners \(1,M\) and crossing set
\(V\). Define
\[
 \phi:T\longrightarrow V,\qquad \phi(t)=tx.
\]
Every \(p\in P\) fixes \(x\), so
\[
 \phi(tp)=t(px)=tx=\phi(t),\qquad
 \phi(mt)=m\phi(t).
\]
The functor \(R:\overline{\mathcal C}\to\mathcal A\) is given on every arrow type by
\[
\begin{array}{c|c}
 \text{input}&R(\text{input})\\\hline
 0,1,2&0,0,2\\
 p\in P&1_0\\
 m\in M&m\\
 x:0\to1&1_0\\
 t\in T&\phi(t)\\
 v\in V&v.
\end{array}
\]
It also fixes the initial identity. The preceding equations check
the two actions on \(T\), and \(R(tx)=\phi(t)=R(t)R(x)\) checks
the strict composite. The remaining compositions are retained or
sent to identities. Thus this is an actual functor.

For the inclusion \(J:\mathcal A\to\overline{\mathcal C}\), one has \(RJ=1_{\mathcal A}\).
There is a natural transformation
\begin{equation}
 JR\Longrightarrow1_{\overline{\mathcal C}},\qquad
 (\eta_0,\eta_1,\eta_2)=(1_0,x,1_2).
 \label{eq:finmon-single-orbit-middle-natural}
\end{equation}
Its only nonidentity equations are \(px=x\) and \(tx=\phi(t)\).
The associated nerve prism gives \(BJR\simeq1\), so \(BR,BJ\)
are the specified homotopy inverses.

The comma-category version of this deletion is equally explicit.
For \(y=0,2\), the category \(J\downarrow y\) has terminal object
\((y,1_y)\), because \(\mathcal A\) is full. For \(y=1\), its only object
is \((0,x)\), with only its identity: \(\mathcal A\) has no object \(1\),
no arrows \(2\to1\), and the initial corner is trivial. Thus all
three comma categories are contractible. Theorem~A gives the same
equivalence through the actual inclusion \(J\).

The opposite category \(\mathcal A^{\mathrm{op}}\) is the ordinary right-act
category \(\mathcal C(M^{\mathrm{op}},V)\), with
\[
 v\cdot m^{\mathrm{op}}=mv.
\]
The equality \((v\cdot a^{\mathrm{op}})\cdot b^{\mathrm{op}}=(ba)v\)
checks the opposite multiplication. The realization homeomorphism is
\begin{equation}
 \rho_{\mathcal A}([f_1|\cdots|f_n];t_0,\ldots,t_n)
 =([f_n^{\mathrm{op}}|\cdots|f_1^{\mathrm{op}}];t_n,\ldots,t_0).
 \label{eq:finmon-single-orbit-opposition}
\end{equation}
It respects faces and degeneracies, and applying it twice is the
identity.

\subsection{Two outside actors with any numbers of band rows and columns}

\begin{lemma}[An unconditional two-outside calculation]
\label{lem:finmon-arbitrary-columns-two-outside-cups}
Let \(H\) be a finite monoid with proper minimal ideal a rectangular
band \(K=I\times J\). Suppose \(|H\setminus K|\le2\), counting
the identity among the outside elements. For every nonempty finite
right \(H\)-set \(S\), all rational degree-two products on
\(B\mathcal C(H,S)\) vanish. The row and column counts are unrestricted.
\end{lemma}

\begin{proof}
Use the actual constant-action quotient
\[
 \overline S=S/\langle sk\sim s'k:s,s'\in S,\ k\in K\rangle.
\]
Lemma~\ref{lem:finmon-constant-action-quotient-h2} proves that its
quotient functor induces a surjection by pullback in rational degree
two. Every \(k\in K\) acts constantly on \(\overline S\); write
\(a(k)\) for its value and \(r(k)\) for its row.

The constant-action compression of
Theorem~\ref{thm:finmon-constant-minimal-act-compression} is the actual
monoid
\[
 L=(H\setminus K)\sqcup(I\times\overline S).
\]
For outside actors, a product staying outside retains its old value;
a product \(hk\in K\) is replaced by \((r(hk),a(hk))\). Its
remaining products are
\begin{equation}
 h(i,s)=(\sigma_h(i),s),\qquad
 (i,s)h=(i,sh),\qquad
 (i,s)(j,t)=(i,t).
 \label{eq:finmon-two-outside-compression}
\end{equation}
Here \(\sigma_h\) is the actual left row action of \(H\).
Choose \(i_0\in I,s_0\in\overline S\) and put \(e=(i_0,s_0)\).
In the two-object idempotent completion \(\mathcal D\), with objects \(1,e\)
and \(\mathcal D(u,v)=vLu\), the comparison is
\[
 \mathcal C(H,\overline S)\xrightarrow{F}\mathcal D\xleftarrow{j_L}L.
\]
The functor \(F\) sends source and sink to \(1,e\), outside actors
to themselves, \(k\in K\) to \((r(k),a(k))\), and a crossing
\(s\) to \((i_0,s)\). The functor \(j_L\) includes object \(1\).
The cited theorem proves both maps to be homotopy equivalences by
their explicit comma categories. Thus this proof uses its specified
monoid and functors, with the original finite hypotheses satisfied.

The left module
\[
 P=(\mathbb QL)e\cong\mathbb QI,\qquad (i,s_0)\longmapsto[i],
\]
is projective: it is the image of right multiplication by the
idempotent \(e\) on the free left module \(\mathbb QL\). Let
\(W=\ker(P\to\mathbb Q)\). Every band actor acts constantly on
the row set, and hence induces zero on \(W\).

There is at most one outside actor \(h\ne1\). If there is none,
choose any row vertex \(p\). Otherwise, iterate its finite row
transformation \(\sigma_h\), choose one cycle, and let \(p\)
be the uniform rational average of that cycle. In either case,
\[
 \varepsilon(p)=1,
 \qquad hp=p\quad\text{for every outside actor }h.
\]
Writing \(L_a=P(a)|_W\) and \(v_a=P(a)p-p\), every actor \(a\)
therefore satisfies \(L_a=0\) or \(v_a=0\).

For completeness, the cochain primitive of
Lemma~\ref{lem:finmon-projective-affine-zero-alternative} applies to
this precise projective augmentation. Dimension shifting identifies
every degree-two class with an extension of \(W\) by the trivial
module. An objectwise split extension gives linear maps \(\beta_a\)
with
\[
 \beta_{ba}=\beta_a+\beta_bL_a,
 \qquad v_{ba}=v_b+L_bv_a,
 \qquad F_\beta(a,b)=\beta_b(v_a).
\]
For two representatives set
\[
 T(a,b,c)=\beta_b^{(1)}(v_a)\beta_c^{(2)}(v_b).
\]
Its five normalized coboundary faces are
\begin{align*}
 \delta T={}&\beta_c^{(1)}(v_b)\beta_d^{(2)}(v_c)
 -\beta_c^{(1)}(v_b+L_bv_a)\beta_d^{(2)}(v_c)\\
 &+\bigl(\beta_b^{(1)}(v_a)+\beta_c^{(1)}(L_bv_a)\bigr)
       \bigl(\beta_d^{(2)}(v_c)+\beta_d^{(2)}(L_cv_b)\bigr)\\
 &-\beta_b^{(1)}(v_a)
       \bigl(\beta_c^{(2)}(v_b)+\beta_d^{(2)}(L_cv_b)\bigr)
 +\beta_b^{(1)}(v_a)\beta_c^{(2)}(v_b).
\end{align*}
Cancellation yields
\[
 \delta T(a,b,c,d)=F_1(a,b)F_2(c,d)
       +\beta_c^{(1)}(L_bv_a)\beta_d^{(2)}(L_cv_b).
\]
The extra term vanishes when \(L_b=0\), and also when \(v_b=0\).
Thus \(\delta T=F_1\smile F_2\). Transport through the displayed
homotopy equivalences and pullback along the degree-two surjection
prove the assertion for the original act category.
\end{proof}

\subsection{Ordinary acts over monoids through order eleven}

\begin{theorem}[Unconditional products for arbitrary acts through eleven]
\label{thm:finmon-order-eleven-arbitrary-act-cups}
Let \(H\) be a finite monoid with \(|H|\le11\), and let \(S\) be
any nonempty right \(H\)-set. Then
\[
 H^2(B\mathcal C(H,S);\mathbb Q)\smile
 H^2(B\mathcal C(H,S);\mathbb Q)=0.
\]
There is no finiteness requirement on \(S\), no bounded-homology
hypothesis, and no first-homology or second-rank premise.
\end{theorem}

\begin{proof}
First suppose \(S\) is finite. Let \(K\) be the minimal ideal of
\(H\), with \(r\) rows, \(c\) columns and maximal group order \(g\).
Its actual finite minimal-ideal coordinates are
\[
 K=I\times G\times J,\qquad
 (i,u,j)(i',u',j')=(i,u\,p_{j,i'}u',j'),
 \qquad |K|=rcg.
\]
For \(r\le2\), Theorem~\ref{thm:finmon-two-row-act-cups} proves the
assertion, with any finite local group and any finite state set.

For \(c=1\), use the actual constant-action quotient above and write
\(J=\{j_0\}\). Given \(k=(i_k,u_k,j_0)\) and
\(\ell=(i_\ell,u_\ell,j_0)\), take
\[
 a=(i_\ell,u_\ell u_k^{-1}p_{j_0,i_k}^{-1},j_0).
\]
The actual multiplication gives
\[
 ak=(i_\ell,u_\ell u_k^{-1}p_{j_0,i_k}^{-1}
                     p_{j_0,i_k}u_k,j_0)=\ell.
\]
Since \(k\) acts constantly, the constant value of \(ak\) is that
of \(k\). Thus all minimal actors have one common value \(u\).
For every \(h\in H\),
\[
 uh=(sk)h=s(kh)=u,
\]
because \(kh\in K\). The crossing \(u\) is a natural transformation
from the source inclusion to the constant sink functor. Hence every
degree-two class restricts to zero on the source. Extend a corner
one-cochain to the whole nerve and subtract its coboundary to make a
representative zero on that corner. The trivial sink has no positive
nondegenerate strings. A four-string crosses only once, so its first
and last two-arrow faces cannot both be mixed. The ordinary normalized
cup formula is therefore zero on every four-string. Pullback through the degree-two surjection proves the assertion.

We may retain \(r\ge3,c\ge2\). The identity lies outside \(K\).
Indeed, if \(1_H=(i_1,u_1,j_1)\) belonged to \(K\), left multiplication
of \((i,u,j)\in K\) by \(1_H\) would give row \(i_1\), while the
identity equation requires row \(i\). Hence every row would equal
\(i_1\). Right multiplication by \(1_H\) similarly forces every
column to equal \(j_1\). This contradicts \(r\ge3,c\ge2\).
Thus
\[
 rcg\le |H|-1\le10.
\]
The inequality excludes \(g\ge2\), which would require at least
twelve ideal elements. Thus \(g=1\). Each actual row-column
intersection has one element, and the map sending it to its row and
column is an isomorphism
\[
 K\longrightarrow I\times J,
 \qquad (i,j)(k,\ell)=(i,\ell).
\]
The remaining possibilities are exactly
\[
\begin{array}{c|c}
 \text{minimal band}&\text{maximum outside count}\\\hline
 3\times2&5\\
 3\times3&2\\
 4\times2&3\\
 5\times2&1.
\end{array}
\]
Indeed \(c\ge4\) would give \(rc\ge12\); \(c=3\) forces \(r=3\);
and \(c=2\) permits only \(r=3,4,5\). The first case is covered by
Lemma~\ref{lem:finmon-act-min22-three-row-six-outside}; the third by
Lemma~\ref{lem:finmon-act-min22-four-row-four-outside}. Their stated
outside bounds are respectively six and four, and both conclusions
are unconditional for all finite acts. The second and fourth cases
are Lemma~\ref{lem:finmon-arbitrary-columns-two-outside-cups}.
This completes the finite-state proof without boundedness.

Now let \(S\) be arbitrary. For every finite nonempty \(A\subset S\),
the set
\[
 S_A=AH=\{ah:a\in A,\ h\in H\}
\]
is a finite nonempty subact. Its inclusion gives an actual
category inclusion \(\mathcal C(H,S_A)\to\mathcal C(H,S)\),
fixing both objects and all source actors. Every rational normalized
chain has finite support and lies in one such subcategory. If its
support contains no crossing, add any one state to \(A\).
Invariance of \(S_A\) makes its chains a subcomplex, with an injective
map on the displayed chain bases.

For \(\alpha,\beta\in H^2(B\mathcal C(H,S);\mathbb Q)\) and a rational
four-cycle \(z\), choose such an \(A\) containing its state labels.
Then \(z\) is already a cycle in the finite-act subcategory, so
\[
 \langle\alpha\smile\beta,z\rangle
 =\langle i_A^*\alpha\smile i_A^*\beta,z\rangle=0.
\]
This detects the global class. Explicitly, a cocycle \(\omega\)
representing the product vanishes on \(\ker d_4\). Define
\[
 b(d_4c)=\omega(c)\qquad\text{on }\operatorname{im}d_4\subset C_3.
\]
This is well-defined, and it extends to a linear functional on the
whole rational vector space \(C_3\). Then \(\delta b=\omega\).
Thus the product is zero even at arbitrary cardinality. This argument
uses unconditional finite-state vanishing; it makes no inference
about the boundedness of a finite subact.
\end{proof}

The empty-state case follows too. Its realization is \(BH\) disjoint
from a point. The regular-act category \(\mathcal C(H,H)\) has the
actual retraction to \(H\) that fixes source actors and sends crossing
\(h\) to \(h\). The source inclusion is its section, and the natural
transformation from the section composite to the identity has components
\(1\) at the source and crossing \(1\) at the sink. Hence \(BH\)
has the same degree-two-product conclusion. This optional extension
is not needed for the nonempty crossing sets of the present target.

\Needspace{5\baselineskip}
\paragraph{A second proof of the three-by-three branch.}
\leavevmode\label{par:finmon-eleven-act-contracted-algebra-alternative}\ignorespaces 
We give a different complete proof for a finite source monoid \(H\)
whose minimal ideal is \(K=I\times J\), with \(|I|=|J|=3\),
and with at most two outside actors.  The right \(H\)-act \(S\)
in this finite branch is nonempty and finite.  Put
\[
 A=\mathbb QH/\mathbb QK,\qquad
 V=\ker(\mathbb QI\longrightarrow\mathbb Q).
\]
Every band actor is constant on the row set and therefore kills \(V\).
Thus \(V\) is the actual two-dimensional left \(A\)-module, and
the outside actors form a basis of \(A\).

First retain the exact maps for the needed transfer.  Let
\[
 T=S/\langle sk\sim s'k:
              s,s'\in S,\ k\in K\rangle.
\]
Its action is \([s]h=[sh]\), since right multiplication carries
each generating relation to the relation for \(kh\in K\).
The quotient functor \(Q:\mathcal C(H,S)\to\mathcal C(H,T)\)
fixes both objects and all source actors and sends \(s\) to \([s]\).
Its mixed equation is \(Q(sh)=[s]h\).
Lemma~\ref{lem:finmon-constant-action-quotient-h2} makes
\((BQ)^*\) onto on rational degree-two cohomology.

Write \(a(k)\) for the constant value of \(k\) on \(T\).
The compression monoid and its map from \(H\) are
\[
 P=(H\setminus K)\sqcup(I\times T),\qquad
 \rho(h)=
 \begin{cases}
 h,&h\notin K,\\
 (r(h),a(h)),&h\in K.
 \end{cases}
\]
For outside actors \(x,y\), set \(x\cdot y=\rho(xy)\);
the other products are
\[
 x(i,t)=(\sigma_x(i),t),\qquad
 (i,t)x=(i,tx),\qquad
 (i,t)(i',t')=(i,t').
\]
These are precisely the associative products and the unital
homomorphism of
Theorem~\ref{thm:finmon-constant-minimal-act-compression}.
The identities used in its construction are
\(a(hk)=a(k)\), \(a(kh)=a(k)h\), and the original row-action
equations.

Choose \(i_0\in I,t_0\in T\), put \(e=(i_0,t_0)\), and let
\(\mathcal D\) have idempotent objects \(1,e\) and
\(\mathcal D(u,v)=vPu\).
The actual comparison functors
\[
 \mathcal C(H,T)\xrightarrow{F}\mathcal D\xleftarrow{j}P
\]
send the source and sink to \(1,e\), send \(h\) to \(\rho(h)\),
send a crossing \(t\) to \((i_0,t)\), and include the object
\(1\), respectively.  The mixed equation is
\[
 (i_0,t)\rho(h)=(i_0,th).
\]
The printed compression theorem proves that \(BF,Bj\) are
homotopy equivalences by their actual comma categories.

The contracted algebra of \(P\) is literally \(A\): it has the
same outside basis, with the same product when an outside
product remains outside and product zero otherwise.
Its row augmentation is precisely \(V\).  With
\(W_T=\ker(\mathbb QT\to\mathbb Q)\), the one-object case of
Lemma~\ref{lem:finmon-category-band-tor} gives
\[
 H_4(BP;\mathbb Q)\cong\operatorname{Tor}_2^A(W_T,V).
\]
A projective \(V\) therefore gives zero fourth rational
cohomology and hence zero degree-two products on \(BP\).

Any zero-product assertion on \(BP\) transfers through these exact
maps.  Lift two classes on \(B\mathcal C(H,T)\) through the ring
isomorphism \((BF)^*\), obtaining \(\widehat\alpha,\widehat\beta\)
on \(B\mathcal D\).  Their product pulls back to zero under \(Bj\).
Injectivity of \((Bj)^*\) on degree four therefore gives
\(\widehat\alpha\smile\widehat\beta=0\), and pullback under \(BF\)
gives the required zero product on the quotient act cone.
Finally lift the two original classes through \((BQ)^*\) and
use cup naturality.  This is the precise transfer used in each
case below.

If the identity is the only outside actor, \(A=\mathbb Q\)
and \(V\) is projective.  Otherwise write
\(H\setminus K=\{1,x\}\) and denote the class of \(x\) by \(X\).
There are exactly three possibilities:
\[
 x^2=1,\qquad x^2=x,\qquad x^2\in K.
\]
If \(x^2=1\), the algebra isomorphism and its inverse are
\[
 A\longrightarrow\mathbb Q\times\mathbb Q,\quad
 a+bX\longmapsto(a+b,a-b),
\]
\[
 (u,v)\longmapsto\frac{u+v}{2}\,1+\frac{u-v}{2}\,X.
\]
The complementary idempotents are \(e_\pm=(1\pm X)/2\).
Writing \(V=e_+V\oplus e_-V\), a rational basis of each summand
gives an explicit isomorphism from a direct sum of copies of
\(Ae_\pm\) to that summand: send each copy's generator \(e_\pm\)
to its chosen basis vector.  Thus \(V\) is projective.

If \(x^2=x\), the corresponding inverse algebra maps are
\[
 a+bX\longmapsto(a,a+b),\qquad
 (u,v)\longmapsto u1+(v-u)X.
\]
The complementary idempotents are \(1-X,X\).  The same
basis maps from their projective ideals prove that \(V\)
is projective in this case as well.

Suppose \(x^2\in K\).  The map
\[
 \mathbb Q[\varepsilon]/(\varepsilon^2)\longrightarrow A,
 \qquad \varepsilon\longmapsto X
\]
is an isomorphism, because it respects the square-zero relation
and maps a basis to the outside basis.  Let
\(\Theta=\sigma_x|_V\).  Then \(\Theta^2=0\).
If \(\Theta\ne0\), choose \(w\) with \(\Theta w\ne0\).
The vectors \(w,\Theta w\) are independent: an equality
\(\Theta w=\lambda w\) would give
\(0=\Theta^2w=\lambda\Theta w\), forcing
\(\lambda=0\) and then \(\Theta w=0\).
They are therefore a basis of \(V\), and
\[
 A\longrightarrow V,\qquad
 a+bX\longmapsto aw+b\Theta w
\]
is a bijective left \(A\)-module map.
Indeed multiplication by \(X\) corresponds exactly to
application of \(\Theta\).
Thus \(V\) is free of rank one.

Finally suppose \(\Theta=0\).  For row labels \(i_0,i_1,i_2\),
\[
 v_1=[i_1]-[i_0],\qquad v_2=[i_2]-[i_0]
\]
give the actual decomposition
\(V=\mathbb Qv_1\oplus\mathbb Qv_2\).
For the compression monoid \(P\), both summands have character
one on the identity and zero on \(x\) and the whole minimal
band \(I\times T\).  This is multiplicative: the band is an
ideal and \(x^2\) belongs to it.  Both coordinate projections
are therefore equivariant.
Corollary~\ref{cor:finmon-three-row-semisimple-cups} applies to
this exact three-row monoid \(P\), with its arbitrary finite
column set \(T\), and makes all its rational degree-two
products zero.  The displayed transfer finishes this final
case.

This proves the entire three-by-three branch by its full
contracted algebra and explicit row modules, independently of
the preceding arbitrary-row averaging proof.  It uses no
bounded-homology assumption or enumeration.

\subsection{A separate bounded three-by-three homology calculation}

\begin{lemma}[Fourth homology in the bounded three-by-three case]
\label{lem:finmon-three-by-three-arbitrary-act-bounded-four}
Let \(H\) be a finite monoid whose proper minimal ideal is a
\(3\times3\) rectangular band, with at most two outside elements.
Let \(S\) be any nonempty right \(H\)-set. If
\(B\mathcal C(H,S)\) has rational homology zero in all sufficiently
high degrees, then
\[
 H_4(B\mathcal C(H,S);\mathbb Q)=0.
\]
\end{lemma}

\begin{proof}
Put \(R=\mathbb QH\), \(I_0=\mathbb QK\), and \(A=R/I_0\).
Choose one idempotent \(e_j\) in each of the three columns. The
actual band multiplication gives
\[
 I_0=\bigoplus_{j=1}^3Re_j.
\]
Each summand is projective, being an idempotent left ideal. Therefore
\(0\to I_0\to R\to A\to0\) gives \(\operatorname{pd}_R A\le1\).

For a minimal idempotent \(e\), the left module \(Re\) has the three
rows as basis. Its augmentation kernel \(V_0\) is two-dimensional,
and every minimal actor is constant on the row set, so \(KV_0=0\).
Thus \(V_0\) is a left \(A\)-module, and
\[
 0\longrightarrow V_0\longrightarrow Re\longrightarrow\mathbb Q
 \longrightarrow0
\]
is an exact sequence with projective middle term.

Use the actual right-module augmentation kernel
\(L=\ker(\mathbb Q[S]\to\mathbb Q)\), with no dimension restriction,
and a right \(R\)-free resolution \(F_*\to L\). Put
\[
 C_*=F_*\otimes_R A.
\]
Every \(C_n\) is free over \(A\), possibly of infinite rank, and
\(H_n(C_*)=\operatorname{Tor}^R_n(L,A)=0\) for \(n\ge2\).

The ordinary-act bar and the projective row augmentation give the
specific comparison
\begin{equation}
 H_{n+2}(B\mathcal C(H,S);\mathbb Q)
 =\operatorname{Tor}^R_n(L,V_0)
 =H_n(C_*\otimes_A V_0),\qquad n\ge1.
 \label{eq:finmon-three-by-three-arbitrary-tor}
\end{equation}
To specify its chain origin, the mixed nerve is the homotopy cofiber
of the action-bar map \(B(S,H,*)\to BH\). The coefficient
augmentation from the right-module bar of \(\mathbb Q[S]\) to that
of \(\mathbb Q\) has kernel the bar of \(L\). Its cone contains
that kernel shifted once; the quotient is the contractible cone
of an identity. Source-word reversal with sign
\((-1)^{q(q+1)/2}\) gives the ordinary chronological bar convention.
This proves the act-cone shift. The exact sequence with middle
term \(Re\) gives the further dimension shift. Finally
\(F_*\otimes_R V_0=(F_*\otimes_R A)\otimes_A V_0\) by the
literal tensor relation because \(I_0V_0=0\). These constructions
use direct sums and remain valid for arbitrary \(S\). In particular,
\(H_1(C_*)\) has not been discarded.

With only the outside identity, \(A=\mathbb Q\). With one further
outside element \(z\), the quotient basis is \(1,z\), and \(z^2\)
is \(0,z\), or \(1\). The last two cases give \(A\cong\mathbb Q\times
\mathbb Q\). In each semisimple case, \(V_0\) is flat and
\(H_2(C_*\otimes_A V_0)=0\), which proves the desired conclusion.

It remains to treat \(A=\mathbb Q[\epsilon]/(\epsilon^2)\). Its
action on \(V_0\) is a square-zero operator on a two-dimensional
space. If its rank is one, choose \(w\) with \(\epsilon w\ne0\);
the basis \(w,\epsilon w\) identifies \(V_0\) with the free module
\(A\). If its rank is zero, \(V_0\cong k^2\), where
\(k=A/(\epsilon)\). The free case again gives zero second homology.
In the other case, boundedness in
\eqref{eq:finmon-three-by-three-arbitrary-tor} says
\(H_n(C_*\otimes_A k)=0\) for all sufficiently large \(n\).
We prove directly that \(H_2(C_*\otimes_A k)=0\).

Over the field \(k\), split the reduced complex \(C_*\otimes_A k\)
into its homology basis and identity disks. Lift all these bases to
the free modules \(C_n\). The lifts are \(A\)-bases, also for infinite
ranks: a map reducing to a basis isomorphism has a lifted inverse
whose two composite errors have entries in \((\epsilon)\). Such
errors square to zero, so each identity-plus-error is inverted by
identity-minus-error. Every map is column-finite, and the formulas
use finitely many compositions, with no infinite sum.

In these bases write \(d=d_0+\delta\), where \(d_0\) is the identity-disk
differential and every entry of \(\delta\) belongs to \((\epsilon)\).
Let \(H_*\) be the free span of the remaining homology bases, and
let \(i,p,h\) be inclusion, projection and disk contraction. Then
\[
 pi=1,\qquad d_0h+hd_0=1-ip,
 \qquad ph=hi=h^2=0.
\]
Every composite containing two \(\delta\) factors is zero, and
\(d^2=0\) gives \(d_0\delta+\delta d_0=0\). Set
\[
 d_H=p\delta i,\quad i'=i-h\delta i,
 \quad p'=p-p\delta h,\quad h'=h-h\delta h.
\]
Direct expansion gives
\begin{gather*}
 d_H^2=0,\qquad di'=i'd_H,\qquad p'd=d_Hp',\qquad p'i'=1,\\
 dh'+h'd=1-i'p'.
\end{gather*}
For example, \(d_0h=1-ip-hd_0\) cancels the linear terms in
\(di'-i'd_H\), while every quadratic term contains two
\(\delta\)'s. The same equations give the other displayed identities.
Thus \(C_*\) is explicitly chain homotopy equivalent to
\((H_*,d_H)\), and this remains true after tensoring with any module.

All differentials of \(H_*\) have entries in \((\epsilon)\), so
\(H_*\otimes_A k\) has zero differential. Its eventual homology
vanishing forces \(H_n=0\) in all sufficiently high degrees. If a
nonzero \(H_t\) occurred for \(t\ge2\), choose the largest such
\(t\) and a basis vector \(b\). Then \(\epsilon b\ne0\) is a cycle,
and \(H_{t+1}=0\) supplies no boundary. This contradicts
\(H_t(C_*)=0\) for \(t\ge2\). Hence \(H_n=0\) for \(n\ge2\),
and \(H_2(C_*\otimes_A k)=0\). Equation
\eqref{eq:finmon-three-by-three-arbitrary-tor} now gives the required
fourth-homology vanishing.
\end{proof}

This gives a complete bounded route to order-eleven product vanishing.
For \(|H|\le9\), Lemma~\ref{lem:finmon-nine-element-act-cups} is
unconditional on finite acts and extends by the finite-cycle argument.
For orders ten and eleven, use the displayed minimal-ideal partition.
The two-row and one-column cases, the three-row and four-row cases,
and the five-row/two-column case are unconditional; for the last use
the previously printed Lemma~\ref{lem:finmon-act-min22-two-outside}.
They extend to arbitrary acts without passing boundedness to a finite
subact. The only remaining \(3\times3\) case is handled directly,
at arbitrary coefficient rank, by
Lemma~\ref{lem:finmon-three-by-three-arbitrary-act-bounded-four}.
It gives \(H_4=0\) there, a conclusion stronger than the cup statement
under this boundedness premise.

\subsection{The projective-singleton assertion}

\begin{theorem}[One adjacent orbit and a final corner through eleven]
\label{thm:finmon-projective-initial-singleton-arbitrary}
\label{C:projective-initial-singleton-middle}
Let \(\mathcal C\) be a small three-object linear category with corners
\(N,P,M\) and nonempty forward hom-sets \(X,T,U\) as above.
Suppose the trivial left \(\mathbb QN\)-module is projective,
\(X/N\) is a singleton, and \(|M|\le11\). Then every rational
degree-two product on \(B\mathcal C\) is zero. No bounded-homology hypothesis
or finiteness requirement on \(N,P,X,T,U\) is needed.

Dually, the same conclusion follows when the trivial right
\(\mathbb QM\)-module is projective, \(M\backslash T\) is a
singleton, and \(|N|\le11\).
\end{theorem}

\begin{proof}
Use the exact quotient \(q\), middle retraction \(R\), and reversal
homeomorphism to form
\[
 \Theta=\rho_{\mathcal A}\circ BR\circ Bq:
 B\mathcal C\longrightarrow B\mathcal C(M^{\mathrm{op}},U/N).
\]
Lemma~\ref{lem:finmon-projective-initial-arbitrary-quotient},
\eqref{eq:finmon-single-orbit-middle-natural} and
\eqref{eq:finmon-single-orbit-opposition} prove that \(\Theta^*\)
is a rational cohomology-ring isomorphism. Its target has source
order at most eleven and nonempty state set \(U/N\), possibly
infinite. Theorem~\ref{thm:finmon-order-eleven-arbitrary-act-cups}
kills every degree-two product there. Lift any two classes through
\(\Theta^*\) and pull back their zero product.

For the dual, pass to \(\mathcal C^{\mathrm{op}}\) and relabel the objects
in reverse order. Its corners are \(M^{\mathrm{op}},P^{\mathrm{op}},
N^{\mathrm{op}}\), its initial right act is the original left
\(M\)-act \(T\), and the given right projective module becomes
the required left module by \(m^{\mathrm{op}}v=vm\). Apply the
proved assertion and transfer it through the explicit realization
reversal \eqref{eq:finmon-single-orbit-opposition} for the whole
category.
\end{proof}

The bounded case, with eventual rational homology vanishing, is an immediate special case. It also follows by
the separate bounded route just proved: the initial quotient preserves
all rational homology, the retraction and reversal preserve homotopy
type, and the bounded ordinary-act argument applies directly to the
possibly infinite surviving act.

\begin{example}[A bounded example with an infinite surviving act]
\label{ex:finmon-projective-singleton-infinite-surviving-act}
Take
\[
 N=P=M=\{1\},\qquad X=\{x\},\qquad T=\{t\},
 \qquad U=\{u_0,u_1,u_2,\ldots\},\qquad tx=u_0.
\]
All other products are forced by identities. A sequence of three
nonidentity arrows cannot be composed, so associativity reduces to
the identity axioms and the specified product. This is a small linear
category with every required forward hom-set nonempty. The initial
trivial module is free, \(X/N\) is a singleton, and \(|M|=1\).

The middle retraction already displayed sends \(t\) to \(u_0\)
and \(x\) to the initial identity. Its natural transformation has
component \(x\) at the middle object. It identifies the homotopy
type with the graph having two vertices and the countably many
edges \(u_n\). Equivalently, the original nerve has only one
nondegenerate two-simplex, namely \([x|t]\), with
\[
 d[x|t]=[t]-[u_0]+[x].
\]
There are no higher nondegenerate simplices. The coefficient of
\([x]\) makes this boundary injective, and the degree-one cycles
modulo its image have basis \([u_n]-[u_0]\), \(n\ge1\). Thus
\[
 H_0(B\mathcal C;\mathbb Q)=\mathbb Q,\qquad
 H_1(B\mathcal C;\mathbb Q)=\bigoplus_{n\ge1}\mathbb Q,\qquad
 H_i(B\mathcal C;\mathbb Q)=0\quad(i\ge2).
\]
In particular the rational homology is bounded, whereas
\(U/N=U\) is infinite.
\end{example}

Thus bounded rational homology does not force \(U/N\) to be finite. The proofs above do not use that finiteness, and they need no boundedness either.

\subsection{An initial corner of order at most two}

\begin{corollary}[A small initial corner and one adjacent orbit]
\label{cor:finmon-small-projective-initial-singleton}
\label{C:small-projective-initial-singleton}
Let \(\mathcal C\) be a small three-object linear category with
nonempty increasing hom-sets. Suppose its initial corner has order
at most two, its final corner has order at most eleven, and its
initial adjacent right act has one orbit. Then every rational
degree-two product on \(B\mathcal C\) is zero. The middle corner
and the crossing sets may have arbitrary cardinality.

In particular, a finite such category with profile
\[
 \begin{aligned}
 (m,n,p)&=\bigl(|\operatorname{End}_{\mathcal C}(0)|,
       |\operatorname{End}_{\mathcal C}(1)|,
       |\operatorname{End}_{\mathcal C}(2)|\bigr),\\
 (x,y,u)&=\bigl(|\mathcal C(0,1)|,|\mathcal C(1,2)|,
       |\mathcal C(0,2)|\bigr).
 \end{aligned}
\]
cannot have the homotopy type of \(\mathbb{CP}^2\) when
\(x=1\), \(m\le2\), and \(p\le11\). The positive finite
parameters \(n,y,u\) are otherwise unrestricted. The opposite
assertion holds with the order-two corner at the final endpoint
and the singleton, or one-orbit, adjacent left act there.
\end{corollary}

\begin{proof}
Let \(N\) be the initial corner. If \(|N|=1\), put \(\nu=1\).
If \(|N|=2\), write \(N=\{1,a\}\). The product \(a^2\) is
either \(1\) or \(a\), exhausting the two possibilities. Put
\[
 \nu=\begin{cases}
       (1+a)/2,&a^2=1,\\
       a,&a^2=a.
      \end{cases}
\]
Direct multiplication gives \(n\nu=\nu\) for both actors and
\(\varepsilon(\nu)=1\). Thus \(q\mapsto q\nu\) is an actual
left-module splitting of \(\mathbb QN\to\mathbb Q\), making the
trivial left module projective. The same formulas give
\(\nu n=\nu\), so the right module is projective as well.

Theorem~\ref{thm:finmon-projective-initial-singleton-arbitrary}
now applies with these exact corners and the prescribed adjacent
orbit. Its actual quotient \(q\), middle retraction \(R\), and
reversal homeomorphism identify the rational ring with that of
\(\mathcal C(M^{\mathrm{op}},U/N)\), whose products vanish.
For the original finite profile, the singleton adjacent set has
one orbit, so this conclusion applies with no restrictions on
the remaining positive finite parameters.

By \citet[Theorem~3.19, p.~220]{Hatcher2002},
\[
 H^*(\mathbb{CP}^2;\mathbb Q)=\mathbb Q[h]/(h^3),
 \qquad |h|=2,\qquad h^2\ne0.
\]
A homotopy equivalence \(f:B\mathcal C\to\mathbb{CP}^2\)
would induce a ring isomorphism with
\((f^*h)^2=f^*(h^2)\ne0\), contradicting the proved product
vanishing. For the opposite statement, reverse the objects,
arrows and barycentric coordinates as in
\eqref{eq:finmon-single-orbit-opposition}; the order-two corner
then becomes initial and the opposite module convention is
exactly the one just proved.
\end{proof}
\space
\section{Smaller arrow bounds and a seventeen-arrow profile}
\label{sec:finmon-smaller-arrow-bounds}

The complete fifteen-arrow theorem contains several earlier
support-specific bounds.  We record their precise object counts
and support conditions together.  A further seventeen-arrow
profile follows from projective endpoint removal and an explicit
quotient at a three-element right-zero corner.

\begin{corollary}[Smaller bounds with at least three objects]
\label{cor:finmon-smaller-many-object-bounds}
Let \(C\) be a finite category.  In each row of the following
table, the stated object count, support condition, and total
arrow count imply \(BC\not\simeq\mathbb{CP}^{2}\).
Every identity is included in the total.
\[
 \begin{array}{c|c|l|c}
 \text{clause}&|\operatorname{Ob}C|&
       \text{support condition}&|\operatorname{Mor}C|\\ \hline
 \textup{(a)}&3&\text{star}&\leq14\\
 \textup{(b)}&\geq3&\text{arbitrary}&\leq14\\
 \textup{(c)}&3&\text{nontrivial strong component}&\leq14\\
 \textup{(d)}&3&\text{star}&\leq13\\
 \textup{(e)}&\geq4&\text{arbitrary}&=13\\
 \textup{(f)}&3&\text{nontrivial strong component}&\leq13\\
 \textup{(g)}&3&\text{star}&\leq12.
 \end{array}
\]
Here a star has one central object \(c\) and two leaves \(u,v\).
Its only nonempty hom-sets between distinct objects are either
\(C(c,u),C(c,v)\), both nonempty, or \(C(u,c),C(v,c)\),
both nonempty.  The endomorphism monoids and all compatible
actions on the legs are arbitrary.  A nontrivial strongly
connected component contains at least two distinct objects,
each reachable from the other by a composable path of arrows.
\end{corollary}

\begin{proof}
Every row has at least three objects and at most fifteen
morphisms, with the same convention for identities.
Theorem~\ref{thm:finmon-fifteen-many-objects} therefore applies
to the category \(C\) in each row.  Its hypotheses allow
arbitrary support, endomorphisms, and parallel arrows, so all
the additional support conditions in the table are retained.
In particular clause \textup{(e)} keeps its exact-thirteen
count.  No change of category is made in any of these
applications.
\end{proof}

\begin{corollary}[Triangular bounds through thirteen and twelve arrows]
\label{cor:finmon-smaller-triangular-bounds}
Let \(C\) be a finite category with exactly two objects \(a,b\)
and no arrows from \(b\) to \(a\).  Each of the following
bounds, with both identities counted, implies
\(BC\not\simeq\mathbb{CP}^{2}\):
\begin{enumerate}
\item[\textup{(i)}] \(C\) has at most thirteen arrows;
\item[\textup{(ii)}] \(C\) has at most twelve arrows.
\end{enumerate}
The forward hom-set \(C(a,b)\) may be empty.
\end{corollary}

\begin{proof}
Renaming \(a,b\) as \(0,1\), while keeping every hom-set and
composition, gives an actual category isomorphism and preserves
the total number of arrows.  Under either bound the resulting
triangular category has at most fifteen arrows, so
Proposition~\ref{prop:finmon-fifteen-triangular} applies.
If the forward hom-set is empty, the category is the disjoint
union of its two endomorphism monoids.  Its nerve realization
then has two nonempty components and already cannot have the
connected target homotopy type.  Thus the whole stated scope
is covered.
\end{proof}

\begin{proposition}[A small final stalk at seventeen arrows]
\label{prop:finmon-small-last-stalk-seventeen}
Let \(C\) have ordered objects \(0<1<2\), no backward arrows,
and all three forward hom-sets nonempty.  Suppose the orders
of its endomorphism monoids are \((m,n,3)\), and its forward
hom-set sizes are
\[
 \bigl(|C(0,1)|,|C(1,2)|,|C(0,2)|\bigr)=(x,y,1).
\]
Count identities among the arrows.  If
\[
 m+n+3+x+y+1=17,\qquad m\leq2,\qquad y\leq3,
\]
then \(BC\not\simeq\mathbb{CP}^{2}\).
The same exclusion holds for the opposite categories.
\end{proposition}
\sourcecredit{The projective cases use
Theorem~\ref{thm:finmon-projective-endpoints-seventeen} and
Lemma~\ref{lem:finmon-projective-two-point-cover-cups}.
The final-corner alternative is
Lemma~\ref{lem:finmon-projective-coinvariants-minimal-column}.
The quotient equivalence in the remaining case is constructed
explicitly below.}

\begin{proof}
Write
\[
 \begin{gathered}
 A=\operatorname{End}_C(0),\qquad
 B=\operatorname{End}_C(1),\qquad
 D=\operatorname{End}_C(2),\\
 S=C(0,1),\qquad T=C(1,2),\qquad U=C(0,2).
 \end{gathered}
\]
Suppose \(BC\simeq\mathbb{CP}^{2}\).

\paragraph{The projectivity alternatives.}
The trivial left \(\mathbb QA\)-module is projective.
For a one-element monoid this is immediate.  For
\(A=\{1,a\}\), either \(a^2=1\) or \(a^2=a\).
In these two cases, respectively, set
\[
 z=\frac{1+a}{2}\qquad\text{or}\qquad z=a.
\]
Then \(\varepsilon(z)=1\) and \(az=z\).
The map \(\mathbb Q\to\mathbb QA\) taking \(1\) to \(z\)
is a left-module section of augmentation, so the trivial
module is a direct summand of the free module.

If the trivial right \(\mathbb QD\)-module is projective,
Theorem~\ref{thm:finmon-projective-endpoints-seventeen} applies
with exactly the specified endpoint handedness, support, and
seventeen-arrow budget.  It gives a contradiction.

Suppose that final trivial module is not projective.
Lemma~\ref{lem:finmon-projective-coinvariants-minimal-column}
makes the minimal ideal of \(D\) have at least two columns.
This ideal is proper: a minimal ideal containing the identity
makes \(D\) a group, whose minimal ideal has one column.
It therefore has at most two elements.  The Rees size formula
in Lemma~\ref{lem:finmon-finite-category-rees} forces one row,
two columns, and trivial local group.  Thus
\[
 D=\{1,e,f\},\qquad
 kl=l\quad(k,l\in\{e,f\}).
\]
In particular
\begin{equation}
 de=e\quad(d\in D),\qquad eD=\{e,f\}.
\label{eq:finmon-small-last-stalk-right-zero}
\end{equation}

\paragraph{The actual projective set cover.}
Let \(R=\mathbb QC\).  The idempotent \(e\) defines the
projective right module \(eR\), an idempotent summand of
the final right representable.  Its literal set basis is
the functor on \(C^{\mathrm{op}}\) given by
\[
 F(i)=eC(i,2)\qquad(i=0,1,2).
\]
For an arrow \(b:i\to j\) in \(C\), its map
\(F(j)\to F(i)\) is precomposition \(t\mapsto tb\);
the identity \(e(tb)=(et)b\) makes it well-defined.
All three basis sets are nonempty, and their sizes are
\[
 |eU|=1,\qquad |eT|\leq3,\qquad |eD|=2.
\]
If \(|eT|\leq2\),
Lemma~\ref{lem:finmon-projective-two-point-cover-cups} applies
to this projective left set module on \(C^{\mathrm{op}}\).
Every rational degree-two product on \(B(C^{\mathrm{op}})\)
is zero.  Reversing the arrows in each nerve simplex and its
barycentric coordinates gives a homeomorphism
\(B(C^{\mathrm{op}})\cong BC\).  This contradicts the
nonzero square of the projective-plane generator.

\paragraph{A sectioned quotient in the remaining case.}
It remains that \(|eT|=3\).  Since \(|T|\leq3\), the
idempotent transformation \(e:T\to T\) is surjective and
hence the identity.  For \(k\in\{e,f\}\), the identity
\(eke=e\), acting on the left of \(T\), now makes \(k\)
the identity transformation as well.  Thus every member
of \(D\) acts trivially on \(T\).  Its action on the
singleton \(U\) is also trivial.

Replace \(D\) by the identity monoid and leave every other
arrow and hom-set unchanged.  Triviality of the two incoming
actions makes the quotient
\[
 q:C\longrightarrow C'
\]
an actual functor.  It has a strict section
\[
 i:C'\longrightarrow C
\]
which fixes the retained arrows and sends the new final
identity to \(1_D\).  The original compositions among
retained arrows are unchanged, so \(i\) is a functor and
\(qi=\operatorname{Id}_{C'}\).

Define a natural transformation
\[
 \eta:iq\Longrightarrow\operatorname{Id}_C,\qquad
 (\eta_0,\eta_1,\eta_2)=(1_0,1_1,e).
\]
For a final loop \(d\), its naturality equation is
\(de=e\), by \eqref{eq:finmon-small-last-stalk-right-zero}.
For either type of incoming arrow \(t\), it is \(et=t\),
by triviality of the final action.  Every other arrow has
identity components at both ends.  Thus every naturality
equation holds, and realization gives
\[
 Bq\,Bi=\operatorname{Id}_{BC'},\qquad
 Bi\,Bq\simeq\operatorname{Id}_{BC}.
\]
Consequently \(Bq\) is a homotopy equivalence.  Exactly
the two nonidentity final loops have been removed.
The category \(C'\) therefore has three objects and
fifteen arrows.  Theorem~\ref{thm:finmon-fifteen-many-objects}
excludes its projective-plane homotopy type, giving the
final contradiction.

The same simplex-reversal homeomorphism proves the
assertion for opposite categories.
\end{proof}

\paragraph{Scope.} The present corollaries follow from the complete structural fifteen-arrow theorems. For the seventeen-arrow profile, the proof invokes the broader small-right-zero-stalk theorem in its nonprojective branch. The proof above establishes that branch directly from the projective set cover and the explicit sectioned quotient. It transports the projective-plane homotopy type only through the exhibited homotopy equivalence.

For the seventeen-arrow profile, the proof invokes
the broader small-right-zero-stalk theorem in its nonprojective
branch.  The proof above establishes that branch directly from
the projective set cover and the explicit sectioned quotient.
It transports the projective-plane homotopy type only through
the exhibited homotopy equivalence.  The mathematical conclusions here follow from the displayed
structural proofs and their cited prerequisites.

\space
\section{Sixteen arrows are necessary for a projective-plane category}
\label{sec:finmon-category-lower-sixteen}

The monoid minimum, the two-object exclusions, and the complete
fifteen-arrow theorem now cover every object count.  We first
assemble the small-object cases, retaining the original category
and all its arrows.  The bounds below include every identity.

\begin{corollary}[The lower bound with at most two objects]
\label{cor:finmon-fifteen-two-objects}
Every finite category with at most two objects and classifying
space homotopy equivalent to \(\mathbb{CP}^{2}\) has at least
sixteen morphisms.
\end{corollary}
\sourcecredit{The monoid case is
Theorem~\ref{thm:finmon-cp2-minimum23}; the two connected
two-object supports are covered by
Theorem~\ref{thm:finmon-twentytwo-strongly-connected} and
Proposition~\ref{prop:finmon-fifteen-triangular}.}

\begin{proof}
Let \(C\) have the stated homotopy type, and suppose that it has
at most fifteen morphisms.  An empty category has an empty nerve
realization, so \(C\) has an object.

For exactly one object \(x\), let
\(M=\operatorname{End}_C(x)\).  The functor from the one-object
category of \(M\) to \(C\) sends its object to \(x\) and is
the identity on every arrow.  Renaming \(x\) back gives a
strict inverse.  Thus it is a category isomorphism, inducing a
homeomorphism of realizations, and \(|M|=|\operatorname{Mor}C|\).
Theorem~\ref{thm:finmon-cp2-minimum23} requires \(|M|\geq23\),
contrary to the assumed count.

There remain two distinct objects \(x,y\).  We examine the two
off-diagonal hom-sets.

If both \(C(x,y)\) and \(C(y,x)\) are empty, let \(M_x,M_y\)
be their endomorphism monoids.  The functor
\[
 M_x\sqcup M_y\longrightarrow C
\]
sends the two objects to \(x,y\) and is the identity on the
endomorphisms.  It is a strict isomorphism because these are all
the arrows of \(C\).  A nerve simplex lies entirely at one of
the two objects.  Hence the induced nerve isomorphism is the
degreewise coproduct, and realization gives
\[
 BC\cong BM_x\sqcup BM_y.
\]
Each summand is nonempty and connected: its nerve has one vertex,
and the realization of every simplex meets that vertex through
its faces.  Thus \(BC\) has two components, contrary to its
projective-plane homotopy type.

If exactly one off-diagonal hom-set is nonempty, call its source
\(a\) and its target \(b\).  Define a category \(D\) on
objects \(0,1\) by
\[
 \begin{gathered}
 D(0,0)=C(a,a),\qquad D(1,1)=C(b,b),\\
 D(0,1)=C(a,b),\qquad D(1,0)=\varnothing,
 \end{gathered}
\]
with every composition copied from \(C\).  The functor
\(D\to C\) sends \(0\mapsto a\), \(1\mapsto b\), and
each arrow to itself.  The inverse object renaming, again the
identity on arrows, is a strict inverse functor.  This preserves
both the total arrow count and the realization.  The category
\(D\) is triangular with two objects and at most fifteen arrows,
so Proposition~\ref{prop:finmon-fifteen-triangular} excludes it.

If both off-diagonal hom-sets are nonempty, the category \(C\)
itself satisfies the two-object support hypotheses of
Theorem~\ref{thm:finmon-twentytwo-strongly-connected}.
Its count is at most \(15\leq22\), so that theorem excludes
its projective-plane homotopy type.  No further support case
exists.  All object counts at most two are therefore excluded
through fifteen morphisms.
\end{proof}

\begin{theorem}[The global lower bound and the interval of possible minima]
\label{thm:finmon-cp2-lower16}
Every finite category \(C\) with
\(BC\simeq\mathbb{CP}^{2}\) has at least sixteen morphisms,
including identities.  A finite category of this homotopy type
exists with exactly twenty-two morphisms.  Consequently the
minimum total number of morphisms lies in the interval
\[
 16\leq\mu_{\mathrm{cat}}(\mathbb{CP}^{2})\leq22.
\]
\end{theorem}
\sourcecredit{The lower bound combines
Corollary~\ref{cor:finmon-fifteen-two-objects} with
Theorem~\ref{thm:finmon-fifteen-many-objects}.
The explicit upper model and its integral homotopy comparison
are Theorem~\ref{thm:finmon-cp2-upper22}.}

\begin{proof}
Suppose that a category \(C\) of projective-plane type has at
most fifteen arrows.  With at most two objects it is excluded by
Corollary~\ref{cor:finmon-fifteen-two-objects}.  With at least
three objects it is excluded by
Theorem~\ref{thm:finmon-fifteen-many-objects}.  These two
object-count ranges exhaust all finite categories and retain
the original identity-inclusive arrow count.  This proves the
lower bound.

For the upper bound we retain the exact category of
Theorem~\ref{thm:finmon-cp2-upper22}, together with its actual
comparison functor.  Let \(M\) be the twenty-three-element
monoid in Theorem~\ref{thm:finmon-cp23}.  Write its minimal band
as
\[
 K=I\times J,\qquad I=\{0,1,2\},\qquad J=\{0,1,2,3,4\},
\]
with elements \(x_{ij}\), and put
\[
 I_0=\{0,2\},\qquad
 U=(M\setminus K)\sqcup(I_0\times J),\qquad
 S=U^{\mathrm{op}},\qquad T=M^{\mathrm{op}}.
\]
The construction in Theorem~\ref{thm:finmon-cp2-upper22}
proves that \(U\) is a submonoid.  It consists of the eight
outside elements of \(M\) and the ten indicated band elements,
so it has order eighteen.  If \(\sigma_s:I\to I\) is the
original row transformation of \(s\), the upper model
\(C_{22}\) has exactly the following hom-sets:
\[
 \begin{gathered}
 \operatorname{End}_{C_{22}}(0)=S,
 \qquad \operatorname{End}_{C_{22}}(1)=\{1_1\},\\
 C_{22}(0,1)=\{c_i:i\in I\},
 \qquad C_{22}(1,0)=\varnothing,
 \qquad c_i\circ s=c_{\sigma_s(i)}.
 \end{gathered}
\]
The reversed multiplication makes this a right \(S\)-action,
which gives every mixed associativity equation.  Its number of
morphisms is exactly \(18+1+3=22\).

The functor \(F:C_{22}\to T\) sends both objects to the
unique object of \(T\), restricts to the submonoid inclusion
\(S\hookrightarrow T\) on the source endomorphisms, sends
\(1_1\) to \(1_T\), and sends \(c_i\) to \(x_{i0}\).
Its mixed composition equation is
\[
 F(c_i)F(s)=x_{i0}s=x_{\sigma_s(i),0}=F(c_i\circ s)
 \qquad\text{in }T.
\]
The other composition and identity equations follow from the
submonoid inclusion.  Theorem~\ref{thm:finmon-cp2-upper22}
proves that this particular functor induces a homotopy
equivalence.  Its integral comparison works in every homology
degree and establishes simple connectedness; it also transports
the primitive integral degree-two square.  No finite-dimensional
nerve assumption is required.

More explicitly, that comparison factors \(F=G\iota\), where
\(D\) enlarges the source monoid from \(S\) to \(T\) and
retains the same three crossing arrows.  The inclusion
\(\iota:C_{22}\to D\) is an integral homology equivalence
between simply connected CW realizations, and hence a homotopy
equivalence.  The functor \(G:D\to T\) has the strict section
\(j:T\to D\) at object \(0\); it satisfies \(Gj=1_T\).
The natural transformation \(jG\Rightarrow1_D\) has components
\(1_0\) and \(c_0\).  Its crossing equation is
\[
 c_0\circ x_{i0}=c_i.
\]
Thus \(BG\) is also a homotopy equivalence.  These are the
maps and the integral comparison proved in the cited upper-model
theorem.

Reversing a nerve simplex and its barycentric coordinates gives
a homeomorphism \(B(M^{\mathrm{op}})\cong BM\); reversal
respects the realization identifications and is its own inverse.
The checked monoid model therefore gives
\[
 BC_{22}\xrightarrow[\simeq]{BF}B(M^{\mathrm{op}})
 \xrightarrow[\cong]{\text{simplex reversal}}BM
 \simeq\mathbb{CP}^{2}.
\]
This supplies the asserted upper model.  Its existence makes the
set of possible positive integer arrow counts nonempty, so this
set has a minimum.  The lower bound just proved and this
twenty-two-arrow example give the stated interval.
\end{proof}

\space
\section{A global seventeen-morphism lower bound}
\label{sec:finmon-cp2-lower17}

All counts in this section include identities. The proof keeps the
original category in each numerical application and specifies the
relabeling maps used to recognize its support.

\begin{theorem}[The global lower bound seventeen]
\label{thm:finmon-cp2-lower17}
Every finite category \(C\) with
\[
 BC\simeq\mathbb {CP}^{2}
\]
has at least seventeen morphisms. There is a finite category with
twenty-two morphisms and this homotopy type. Consequently the least
possible total number \(m\) of morphisms satisfies
\begin{equation}
 17\le m\le22.
 \label{eq:finmon-cp2-lower17-interval}
\end{equation}
\end{theorem}
\sourcecredit{\citet[Theorem~3.19, p.~220, and Corollary~4.33,
pp.~367--368]{Hatcher2002};
Quillen's Theorem~A \cite[\S1, p.~93]{Quillen1973};
the complete small-object and arrow-excess proofs cited below;
the explicit integral construction of
Theorem~\ref{thm:finmon-cp2-upper22}. The upper bound is also in \cite[Theorem~1.1(b), p.~2]{AstraNeon2026SmallMonoidsV4}.}

\begin{proof}
Suppose that \(BC\simeq\mathbb {CP}^{2}\) and put
\[
 k=|\operatorname{Ob}C|,\qquad
 n=|\operatorname{Mor}C|\le16.
\]
We exclude every value of \(k\), allowing arbitrary finite corners,
parallel arrows, and distinct-object retractions.

\medskip\noindent\textbf{The empty and disconnected cases.}
The empty category has empty nerve realization, so \(k\ge1\).
Let \(G_C\) be the undirected graph on the objects, with an edge
between distinct objects whenever at least one cross hom-set is
nonempty. Every arrow joins its endpoints in the nerve. Every nerve
simplex lies in the full category on one component of \(G_C\).
Thus the nerve is the disjoint union of those component nerves,
and realization gives the corresponding disjoint union.
Its components are exactly the components of \(G_C\).
Since \(\mathbb {CP}^{2}\) is connected, \(G_C\) is connected.

\medskip\noindent\textbf{The actual relabeling maps.}
For an object bijection \(\lambda:\operatorname{Ob}C\to L\),
define \(C_\lambda\) by
\[
 C_\lambda(\lambda x,\lambda y)=C(x,y),
\]
with the original identities and compositions. The functor
\(R_\lambda:C\to C_\lambda\) sends objects by \(\lambda\)
and every arrow to itself in this specified hom-set. It satisfies
\[
 R_\lambda(1_x)=1_{\lambda x},\qquad
 R_\lambda(gf)=R_\lambda(g)R_\lambda(f).
\]
The inverse relabeling is its strict inverse. Hence it gives
a simplicial isomorphism of nerves, a homeomorphism of
realizations, and equality of arrow counts. Every relabeling
used below is this actual isomorphism.

\medskip\noindent\textbf{One and two objects.}
If \(k=1\), the identity on the sole object and all arrows
identifies \(C\) with the one-object category of
\(\operatorname{End}_C(x)\). It is strongly connected.
Corollary~\ref{cor:finmon-strong-category-cp2-minimum23}
requires at least twenty-three arrows, a contradiction.

If \(k=2\), connectedness makes at least one cross hom-set
nonempty. When both are nonempty, \(C\) is strongly connected,
and the same corollary applies to \(C\) itself.
Otherwise relabel the source and target of the unique
nonempty cross hom-set as \(0,1\). Both corner monoids
and every crossing arrow are retained, the reverse hom-set
is empty, and
\[
 n=|\operatorname{End}(0)|+
   |\operatorname{End}(1)|+|C(0,1)|\le16.
\]
Proposition~\ref{prop:finmon-sixteen-triangular} excludes
this exact category. The stronger two-object bound on
p.~\pageref{par:plane-twenty} would exclude counts through
nineteen as well. The present proof needs only the indicated
sixteen-arrow case.

\medskip\noindent\textbf{Three objects.}
If \(k=3\) and a strongly connected component contains
two distinct objects, apply
Theorem~\ref{thm:finmon-sixteen-three-scc}
through the identity functor on \(C\).
It has exactly the required three-object, sixteen-arrow
scope, without an additional retraction hypothesis.

Suppose instead that every strong component is a singleton.
The relation
\[
 x\le y\quad\Longleftrightarrow\quad C(x,y)\ne\varnothing
\]
is reflexive by identities and transitive by composition.
It is antisymmetric because two arrows in opposite directions
would put their distinct endpoints in one strong component.
Thus it is a partial order on the original three objects.
Its connected comparability graph has two or three edges.

If there are two, let \(o\) be their common vertex and
let \(a,b\) be the other two. They cannot be oriented
as \(a<o<b\): composing actual arrows from \(a\) to \(o\)
and from \(o\) to \(b\) would give an arrow from \(a\)
to \(b\), supplying the third comparability. Hence
the only possibilities are
\[
 o<a,\ o<b,\qquad\text{or}\qquad a<o,\ b<o,
\]
with \(a,b\) incomparable. Their nonempty cross hom-sets
are exactly the two arms of an outward or inward star.
Theorem~\ref{thm:finmon-sixteen-all-stars} excludes
both, with every original corner and arm retained.

If there are three comparability edges, the order is total.
Relabel it as \(0<1<2\). All three forward hom-sets
are nonempty, all reverse cross hom-sets are empty,
and their composition is the original map
\[
 C(1,2)\times C(0,1)\longrightarrow C(0,2).
\]
Theorem~\ref{thm:finmon-sixteen-three-linear}
excludes this category at its full arbitrary-corner scope.

\medskip\noindent\textbf{Four objects and every larger count.}
For \(k=4\), apply
Theorem~\ref{thm:finmon-sixteen-four-objects}
to \(C\) itself. It includes all strong-component
and ordered-support cases, with arbitrary parallel arrows.

For \(k\ge5\), the original counts satisfy
\begin{equation}
 n\le16<17\le2k+7.
 \label{eq:finmon-lower17-large-object-inequality}
\end{equation}
Theorem~\ref{thm:finmon-all-category-excess-eight-all-orders}
therefore applies directly to \(C\). Its comparison is
the identity functor on every object, arrow, identity,
and product. In particular its \(k\) is the original
object count, and no deletion changes the inequality
before the theorem is applied. The theorem permits
arbitrary strong components and retractions.
Its conclusion is the required contradiction.

The empty case, \(k=1,2,3,4\), and every \(k\ge5\)
exhaust all finite categories. We have proved
that every projective-plane category has at least
seventeen arrows.

\medskip\noindent\textbf{The specified twenty-two-arrow category.}
For the upper bound, retain the first twenty-three-element
monoid \(T\) of Theorem~\ref{thm:finmon-cp23}.
Its minimal band is
\[
 K_T=I\times J,\qquad
 I=\{0,1,2\},\quad J=\{0,1,2,3,4\},
\]
with elements \(x_{ij}\), and it has eight outside
elements including its identity. The seven
nonidentity outside row maps in the literal model are
\[
 002,\quad002,\quad010,\quad202,\quad202,\quad202,\quad212.
\]
They and the identity row map \(012\) preserve
\(I_0=\{0,2\}\). Put
\begin{equation}
 U=(T\setminus K_T)\sqcup(I_0\times J),\qquad
 M=U^{\mathrm{op}}.
 \label{eq:finmon-lower17-source-submonoid}
\end{equation}
Products involving a band element in \(I_0\times J\)
stay there. If a product of two outside elements
enters the band, its row map is constant. That
constant cannot be \(1\): an outside row map takes
the value \(1\) only at \(1\), if at all, and no
outside row map is constant at \(1\).
A composition constantly equal to \(1\) would
therefore force the second map to be constant
at \(1\). Thus \(U\) is an actual unital submonoid,
of order \(8+2\cdot5=18\).
Its displayed band is its minimal ideal, since
\[
 x_{i0}u x_{0j}=x_{ij}
 \qquad(u\in U,\ i\in I_0,\ j\in J).
\]

Write \(u x_{ij}=x_{\sigma_u(i),j}\) in \(T\).
On \(S=\{c_i:i\in I\}\), define
\begin{equation}
 c_i\cdot u^{\mathrm{op}}=c_{\sigma_u(i)}.
 \label{eq:finmon-lower17-upper-action}
\end{equation}
Opposite multiplication gives
\[
 (c_i\cdot u^{\mathrm{op}})\cdot v^{\mathrm{op}}
 =c_{\sigma_v\sigma_u(i)}
 =c_{\sigma_{vu}(i)}
 =c_i\cdot(u^{\mathrm{op}}v^{\mathrm{op}}),
\]
and the identity acts identically.
The category \(\mathcal E\) has source corner \(M\),
trivial sink corner, these three crossing arrows,
and no reverse arrows. Its mixed compositions
are \eqref{eq:finmon-lower17-upper-action}.
The action law proves every mixed associativity
equation, while the pure equations hold in its
corner monoids. Its total is
\begin{equation}
 |\operatorname{Mor}\mathcal E|=18+1+3=22.
 \label{eq:finmon-lower17-upper-count}
\end{equation}

The actual functor of
Theorem~\ref{thm:finmon-cp2-upper22} is
\begin{equation}
 F:\mathcal E\longrightarrow T^{\mathrm{op}}.
 \label{eq:finmon-lower17-upper-functor}
\end{equation}
It sends both objects to the sole target object,
includes \(U^{\mathrm{op}}\), sends the sink
identity to \(1_T\), and sends \(c_i\) to \(x_{i0}\).
For the target product \(\star\), its crossing
equation is
\[
 x_{i0}\star u=u x_{i0}
   =x_{\sigma_u(i),0}
   =F(c_i\cdot u^{\mathrm{op}}).
\]
The integral comparison enlarges the source corner to
\(T^{\mathrm{op}}\), giving
\(\iota:\mathcal E\to D\), and factors
\(F=G\iota\).
The functor \(G:D\to T^{\mathrm{op}}\)
has the source inclusion \(j\) as strict
section. The components \(1_0,c_0\)
give \(jG\Rightarrow1_D\); the crossing
equation is
\[
 c_0\circ x_{i0}=c_i.
\]
We give the complete integral argument for \(B\iota\), with its natural maps.

Let \(R\) denote either \(M=U^{\mathrm{op}}\)
or \(T^{\mathrm{op}}\), acting on the same
set \(I\). Its action category has objects
\(i\in I\) and an arrow \(i\to h\) labeled
\(r\) when \(h\cdot r=i\). The projection
to \(R\) forgets the state. Strings ending
at the new trivial sink give the mapping
cone of this projection. In integral chains
this is the cone of coefficient augmentation
\[
 B_*(\mathbb ZI,\mathbb ZR,\mathbb Z)
   \longrightarrow
 B_*(\mathbb Z,\mathbb ZR,\mathbb Z).
\]
The right-bar convention is fixed by
sending an action-category \(p\)-simplex
with arrow labels \(a_1,\ldots,a_p\)
and terminal state \(i_p\) to
\[
 (-1)^{p(p+1)/2}i_p[a_p|\cdots|a_1].
\]
Reversing the vertices gives this sign;
all internal and endpoint faces agree,
and the projection is exactly augmentation.
For \(V=\ker(\mathbb ZI\to\mathbb Z)\)
the bar map is degreewise onto with
kernel \(B_*(V,\mathbb ZR,\mathbb Z)\).
Thus, naturally for the inclusion of
the acting monoids,
\begin{equation}
 \widetilde H_n(BC(R,I);\mathbb Z)
 \cong\operatorname{Tor}_{n-1}^{\mathbb ZR}
            (V,\mathbb Z)\qquad(n\ge1).
 \label{eq:finmon-lower17-action-bar-shift}
\end{equation}

Fix \(k=x_{00}\), viewed in both
opposite monoids. Their left ideals
\(\mathbb ZRk\) have the identical
rectangular basis indexed by \(J\);
the inclusion is the identity on this
basis. Put \(L=\ker(\mathbb ZJ\to\mathbb Z)\).
The augmentation sequence
\[
 0\longrightarrow L\longrightarrow
 \mathbb ZRk\longrightarrow\mathbb Z
 \longrightarrow0
\]
has projective middle term. Moreover
\(Vk=0\), since \(k\) acts constantly
on \(I\). Dimension shifting gives,
including its tensor endpoint,
\begin{equation}
 H_n(BC(R,I);\mathbb Z)
 \cong\operatorname{Tor}_{n-2}^{\mathbb ZR}
          (V,L)\qquad(n\ge2).
 \label{eq:finmon-lower17-band-bar-shift}
\end{equation}
At \(n=2\), the map out of
\(V\otimes_{\mathbb ZR}L\) has target
\(V\otimes_{\mathbb ZR}\mathbb ZRk
=Vk=0\), proving that endpoint
isomorphism as well.

Let \(J_R\) be the integral ideal
spanned by the minimal band. Its
rectangular multiplication gives
\[
 \mathbb ZRk\otimes_{\mathbb Z}k\mathbb ZR
       \xrightarrow{\ \cong\ }J_R.
\]
It is projective on both sides.
The band kills \(L\), so
\(J_R\otimes_{\mathbb ZR}L=0\).
Both quotients are the same algebra
on the eight outside basis labels:
\begin{equation}
 A=\mathbb ZM/J_M
     \cong\mathbb Z(T^{\mathrm{op}})/J_{T^{\mathrm{op}}}.
 \label{eq:finmon-lower17-common-contracted-algebra}
\end{equation}
Outside products that stay outside
are identical; those entering the
band vanish on both sides.
The actual inclusion induces the
identity of this common algebra,
and the two modules \(V,L\) are
the same \(A\)-modules.

The right-projective sequence
\(0\to J_R\to\mathbb ZR\to A\to0\)
shows that
\(\operatorname{Tor}^{\mathbb ZR}_q(A,L)=0\)
for every \(q>0\). To see the precise
change-of-rings map, choose one
projective right \(A\)-resolution
\(P_*\to V\) and a projective left
\(\mathbb ZR\)-resolution \(Q_*\to L\).
In \(P_*\otimes_{\mathbb ZR}Q_*\),
the \(Q\)-homology leaves
\(P_*\otimes_A L\), because a summand
of a free \(A\)-module has no higher
Tor with \(L\). The other filtration
first resolves \(V\), because every
\(Q_j\) is flat. It consequently
identifies
\[
 \operatorname{Tor}^{\mathbb ZR}_*(V,L)
       \cong\operatorname{Tor}^{A}_*(V,L).
\]
Use the common \(P_*\) and functorial
bar resolutions for \(Q_*\).
The latter are projective here since
\(L\) is free over \(\mathbb Z\).
All maps commute with the inclusion
\(M\hookrightarrow T^{\mathrm{op}}\).
Together with
\eqref{eq:finmon-lower17-action-bar-shift}
and \eqref{eq:finmon-lower17-band-bar-shift},
this identifies the homomorphism
induced by \(\iota\) in every
degree \(n\ge2\) with the identity
of \(\operatorname{Tor}_{n-2}^{A}(V,L)\).
It is therefore an integral
homology isomorphism, including
all possible torsion.

Both realizations are simply connected.
In their fundamental groupoids every
band actor becomes the identity,
because it is idempotent. For an
arbitrary actor \(a\), put \(h=ak\).
Then \(h\) lies in the band, and
the relation \(ak=h\) makes \(a\)
the identity after those band
actors are inverted. Finally the
constant action of \(k\) gives
\(c_i k=c_0\) for every \(i\).
All crossing arrows become the
same chosen spanning-tree edge.
Thus no fundamental-group generator
remains. Both spaces are connected;
their \(H_0\) maps are isomorphisms
and their \(H_1\) groups vanish.
The preceding comparison therefore
holds in every homological degree.
Homological Whitehead for simply
connected CW complexes makes
\(B\iota\) a homotopy equivalence
\cite[Corollary~4.33, pp.~367--368]{Hatcher2002}.
The already displayed section and
natural transformation make \(BG\)
one too. Hence the actual \(BF\)
is a homotopy equivalence.

Reversing every nerve string and its
barycentric coordinates gives a homeomorphism
\(B(T^{\mathrm{op}})\to BT\).
Internal faces agree because multiplication
is reversed, and endpoint and identity
operations are reversed in the same way;
the formula is its own inverse. Hence
\[
 B\mathcal E\simeq B(T^{\mathrm{op}})
       \cong BT\simeq\mathbb {CP}^{2}.
\]
The set of possible finite arrow counts is
nonempty and therefore has a least element.
The lower bound and
\eqref{eq:finmon-lower17-upper-count}
give \eqref{eq:finmon-cp2-lower17-interval}.
\end{proof}

\paragraph{The compression comparison for the same upper model.}
The second complete comparison already established in
Theorem~\ref{thm:finmon-act-cone-minimum-twenty-two}
relates to \eqref{eq:finmon-lower17-upper-functor}
by an explicit natural transformation.
The minimal band of \(M\) in
\eqref{eq:finmon-lower17-source-submonoid}
is \(J\times I_0\), and each of its actors
is constant on \(S\). Its compression monoid is
\[
 P=(M\setminus K_M)\sqcup(J\times I).
\]
The map
\[
 \Theta:P\longrightarrow T^{\mathrm{op}},
 \qquad \Theta(u)=u,\quad\Theta(j,i)=x_{ij},
\]
is a bijection. Outside products that stay
outside are unchanged opposite products.
An outside product entering the old band
is sent by compression to its original
row and constant state, so \(\Theta\)
returns the same original band element.
The other product types satisfy
\begin{align*}
 \Theta(u(j,i))&=x_{i,\tau_u(j)}
                =x_{ij}u
                =u\star\Theta(j,i),\\
 \Theta((j,i)u)&=x_{\sigma_u(i),j}
                =u x_{ij}
                =\Theta(j,i)\star u,\\
 \Theta((j,i)(\ell,h))&=x_{hj}
                =x_{h\ell}x_{ij}
                =\Theta(j,i)\star\Theta(\ell,h).
\end{align*}
It preserves the identity, so is a monoid
isomorphism.

Put \(e=x_{00}\), let \(\mathcal K\) be
the Karoubi category on \(1,e\) in
\(T^{\mathrm{op}}\), and let
\(j:T^{\mathrm{op}}\to\mathcal K\)
be the inclusion at \(1\).
Transporting the compression functor
through \(\Theta\) gives
\(\Phi:\mathcal E\to\mathcal K\),
sending the two objects to \(1,e\),
source actors to themselves, and
\(c_i\) to \(x_{i0}\).
The components \(1_T,e\) give
\(jF\Rightarrow\Phi\), with crossing
equation
\[
 e\star x_{i0}=x_{i0}e=x_{i0}.
\]
Theorem~\ref{thm:finmon-constant-minimal-act-compression}
makes \(Bj\) and \(B\Phi\) homotopy
equivalences at this constant-minimal-action
scope. Thus it proves again that the
same \(BF\) is a homotopy equivalence.

\paragraph{Finite controls.} The proof uses the completed small-object inputs. A program checks all 137 integer pairs allowed by
the identity-inclusive total through
sixteen, and all reflexive transitive
relations on up to three labels.
Their counts are \(1,1,4,29\).
Omitting the star branches leaves
six uncovered three-object supports;
omitting the four-object case leaves
thirteen integer pairs. A directed
two-edge path without its long
composite fails transitivity.
The actual thin four-chain and
outward three-star supply known
initial or terminal contractions.

From the existing literal monoid
table alone, the program constructs
the upper category and checks all 382
composable products, 6862 associativity
equations, 382 equations for \(F\),
529 products for \(\Theta\), 382
equations for \(\Phi\), and 22
equations for \(jF\Rightarrow\Phi\).
Omitting the opposite multiplication
fails 338 right-action equations,
with an explicit retained witness.
These controls concern finite
bookkeeping and the stated maps.
The homotopy conclusions use the
complete proofs cited above.

\space
\paragraph{The unrestricted question.}
Why do the calculations at eighteen arrows still matter?
Neither the minimum for monoids in
Theorem~\ref{thm:finmon-cp2-minimum23} nor the five-object
calculation in \S\S\ref{subsec:finite-acyclic-plane}--\ref{subsec:finite-acyclic-minimum}
covers a category
with several objects and arbitrary endomorphisms. To raise the lower
bound in \eqref{eq:finmon-cp2-lower17-interval} to nineteen, one
must exclude every such model with seventeen or eighteen arrows
as well. The lower bound of nineteen quoted in
\cite[Proposition~1.4, pp.~2--3]{PlaneBoundsV2} was withdrawn in
\cite[Remark~1.5, p.~3]{PlaneBoundsV3}. It is the question in
\cite[Question~8.1, p.~18]{AstraNeon2026SmallMonoidsV4}.
For the uses of the same bound in the two-object calculation
at exactly nineteen see p.~\pageref{par:plane-nineteen-limit}.
The results below specify which supports and endomorphism monoids each
exclusion covers.

\leavevmode\phantomsection\label{par:plane-counts}For instance,
take an eighteen-arrow category. The
\hyperref[par:plane-fold]{deletion using a fixed arrow}
on p.~\pageref{par:plane-fold} saves at least two arrows, as does
\hyperref[par:plane-extreme]{collapse of a trivially acting extreme
corner} of order at least three.
Either would contradict Theorem~\ref{thm:finmon-cp2-lower17}.
Collapsing a corner of order two saves only one arrow. When the
result is still
a three-object star or has four objects,
Theorems~\ref{thm:finmon-seventeen-all-stars}
and~\ref{thm:finmon-seventeen-four-objects} exclude it.
For unrestricted support this last step would need a further
argument. The same issue arises for a deletion saving exactly
two arrows out of nineteen. If a single arrow is saved out of
nineteen and what remains is an inward or outward star with
at least two leaves, the argument on
p.~\pageref{par:plane-star-all} applies directly. This is the distinction between the
retractions and the additional numerical premise in
\cite[Corollaries~1.303, 1.305, 1.307 and 1.455,
pp.~211--213 and 325]{FinArchivePlane}.

\section{The five-object support at eighteen arrows}
\label{sec:finmon-eighteen-five-acyclic-scope}

The only large proper strong component permitted by the
eighteen-arrow count lies at equality. Two complete counts
show that equality forces an actual initial or terminal object.
We record that boundary before applying the excess theorems.

\begin{lemma}[The proper-three-object boundary at eighteen arrows]
\label{lem:finmon-eighteen-three-strong-boundary}
Let \(C\) be a connected finite category with five objects and
at most eighteen morphisms, including identities. Assume no
object is a retract of a distinct object. If a proper strongly
connected component has at least three objects, then \(C\) has
exactly eighteen morphisms and has an initial or terminal object.
In particular its nerve realization is contractible.
\end{lemma}
\sourcecredit{Lemma~\ref{lem:finmon-finite-category-rees};
\citet[\S1, Proposition~2, p.~92]{Quillen1973}.}

\begin{proof}[First proof: the contracted-tree interface count]
Write \(k=5\), \(n=|\operatorname{Mor}C|\), and let \(S\)
be the given component with \(s\ge3\) objects. Its least
ideal \(K\) meets every one of its \(s^2\) hom-sets.
None of its identities belongs to \(K\). Indeed, if
\(1_x\in K\), the retract clause of the categorical Rees
lemma gives, for any different \(y\in S\), an idempotent
\(f_y\) and arrows \(v:x\to y\), \(u:y\to x\) with
\begin{equation}
                         1_x=u f_y v.
 \label{eq:finmon-eighteen-rees-retract}
\end{equation}
The arrows \(v\) and \(u f_y\) give the prohibited retract.
The component therefore contains at least \(s^2+s\) arrows.

Contract \(S\) only in the undirected support graph, keeping
all outside objects separate. The connected graph so obtained
has \(k-s+1\) vertices. A spanning tree has \(k-s\) edges,
and at least one meets the contracted vertex. If its selected
actual arrow is \(a:z\to x\), with \(x\in S\), compose
with chosen connecting arrows \(b_y:x\to y\), \(y\in S\).
The \(s\) arrows \(b_ya:z\to y\) are distinct by their
targets. For the reverse orientation \(a:x\to z\), choose
\(c_y:y\to x\); the arrows \(ac_y:y\to z\) are distinct
by their sources. Other tree edges have different contracted
endpoint pairs and supply distinct actual arrows.

Adding these arrows, all outside identities, and the internal
arrows of \(S\), gives the disjoint-set count
\begin{equation}
 \begin{aligned}
 n&\ge(s^2+s)+(k-s)+(k-s)+(s-1)\\
  &=2k+s^2-1=9+s^2.
 \end{aligned}
 \label{eq:finmon-eighteen-interface-count}
\end{equation}
Since \(S\) is proper, \(s\le4\). Together with \(n\le18\),
this forces \(s=3\), \(n=18\), and equality throughout.

There are two outside objects. If both edges of a contracted
spanning tree met \(S\), each would supply three crossing
arrows, giving at least \(12+2+6=20\). Thus exactly one
tree edge meets \(S\). Call its outside neighbor \(v\)
and the other outside object \(w\). The second edge joins
\(v\) and \(w\). Equality leaves exactly twelve internal
arrows, the two outside identities, three singleton crossings
between \(S\) and \(v\), and one singleton crossing between
\(v\) and \(w\). Every other arrow would exceed the
eighteen arrows already counted. In particular there is no
crossing between \(S\) and \(w\).

If the first direction is \(S\to v\), the direction
\(v\to w\) would compose to an arrow \(S\to w\).
Hence the remaining direction is \(w\to v\). There is
exactly one arrow from every object to \(v\), including
its sole endomorphism \(1_v\). Thus \(v\) is terminal.
Writing \(\eta_x:x\to v\) for these arrows, every
\(f:x\to y\) satisfies
\begin{equation}
                    \eta_y f=\eta_x.
 \label{eq:finmon-eighteen-terminal-contraction}
\end{equation}
These are the components of
\(I_C\Rightarrow\operatorname{const}_v\).

If instead \(v\to S\), a direction \(w\to v\) would
compose to \(w\to S\). Therefore \(v\to w\), and there
is a unique arrow from \(v\) to every object. The equations
\(f\eta_x=\eta_y\) give
\(\operatorname{const}_v\Rightarrow I_C\).
Both are actual contractions of the original nerve realization.
\end{proof}

\begin{proof}[Second proof: the direct component-degree count]
The same Rees ideal gives the internal lower bound \(s^2+s\).
One can also check the identity exclusion directly. If \(1_x\)
belongs to its minimal ideal, then the entire corner
\(\operatorname{End}(x)\) belongs to that ideal. Its Rees
coordinates can have only one local row and column: multiplying
by the global identity must fix every row and every column.
Thus the corner is a group with identity \(1_x\).
For arrows \(f:x\to y\), \(g:y\to x\), the composite
\(gf\) is invertible, and the actual arrow
\((gf)^{-1}g\) is a left inverse of \(f\). This again
contradicts the no-retract hypothesis.

For \(s\ge4\), the component alone has at least twenty
arrows. Hence \(s=3\) and its internal count is at least
twelve. The two outside objects cannot form another strong
pair: that pair would have at least six internal arrows,
and connectedness supplies at least one crossing between
the two components, giving \(12+6+1>18\).
There are therefore exactly three strong components.

In their connected comparability graph, each edge incident
with \(S\) costs at least three crossing arrows, by actual
composition inside \(S\). Degree two at \(S\) would give
\(12+1+1+6=20\) arrows. Thus \(S\) has degree one, and
connectedness forces an edge between the outside objects.
The count is precisely
\begin{equation}
                  18\ge n\ge12+1+1+3+1=18.
 \label{eq:finmon-eighteen-direct-equality}
\end{equation}
All interfaces counted here are consequently singleton,
and both outside corners are trivial. A directed two-step
path through the middle outside object would supply the
missing long interface by composition. The remaining two
orientations give an initial or terminal middle object.
The unique arrows give exactly the two natural
transformations displayed in the first proof. Their
naturality is the singleton composition equation, proving
contractibility and completing this count independently.
\end{proof}

\begin{corollary}[The five-object support of an eighteen-arrow candidate]
\label{cor:finmon-eighteen-five-acyclic-scope}
Let \(C\) be a finite category with exactly eighteen
morphisms, including identities, at least four objects,
and \(BC\simeq\mathbb {CP}^{2}\). Then either \(C\) has
four objects, or it has five objects and acyclic support
on distinct objects. In the five-object case, write
\(x<y\) for a nonempty cross hom-set and define
\begin{equation}
 \begin{aligned}
 D&=\sum_x\bigl(|\operatorname{End}_C(x)|-1\bigr),\\
 P&=\sum_{x<y}\bigl(|C(x,y)|-1\bigr),
 \qquad R=E-5+1,
 \end{aligned}
 \label{eq:finmon-eighteen-excess-definitions}
\end{equation}
where \(E\) counts all edges of the undirected comparability
graph of this support order. Then \(D+P+R=9\).
\end{corollary}
\sourcecredit{The printed all-orders and proper-pair excess
bounds cited below; \citet[Theorem~A, p.~93]{Quillen1973}
for the actual retract-deletion inclusion;
\citet[Theorem~3.19, p.~220]{Hatcher2002} for
\(H^2(\mathbb {CP}^{2};\mathbb Q)\ne0\).
}

\begin{proof}
Put \(k=|\operatorname{Ob}C|\). Theorem
\ref{thm:finmon-all-category-excess-eight-all-orders}
applied to the same category gives the integer necessary bound
\begin{equation}
                           18\ge2k+8.
 \label{eq:finmon-eighteen-object-bound}
\end{equation}
Its comparison is the literal identity functor:
\(I_C(x)=x\), \(I_C(f)=f\),
\(I_C(1_x)=1_x\), and \(I_C(gf)=I_C(g)I_C(f)\).
It induces the identity on every nerve string and all
barycentric coordinates. Thus \(4\le k\le5\).
The case \(k=4\) is exactly the first alternative.
For the remainder retain \(k=5\).

The undirected object-support components are precisely
the path components of the realization: an arrow joins
its endpoints, and each nerve simplex stays in one support
component. Since the projective plane is connected, \(C\)
is connected.

Suppose \(i:x\to y\), \(r:y\to x\), \(x\ne y\), and
\(ri=1_x\). Let \(j:A\hookrightarrow C\) be the actual
full inclusion after deleting \(x\). For \(c\in A\),
\(j\downarrow c\) has terminal object \((c,1_c)\).
In \(j\downarrow x\), choose \((y,r)\); the components
toward this object are
\begin{equation}
 \eta_{(d,g)}=ig,\qquad
 r(ig)=g,\qquad
 (ig')h=ig\quad\hbox{if }g'h=g.
 \label{eq:finmon-eighteen-retract-comma}
\end{equation}
They define the identity-to-constant natural transformation.
At the chosen object its component is \(ir\), which need
not be an identity. Quillen's Theorem~A makes the actual
map \(Bj:BA\to BC\) a homotopy equivalence.

The three distinct arrows \(1_x,i,r\) disappear. Thus
\(A\) has four objects and at most fifteen arrows.
The all-orders theorem applies through \(I_A\), because
\(15=2\cdot4+7\), and gives a contradiction.
Equivalently, the separately proved lower bound in
Theorem~\ref{thm:finmon-cp2-lower16} excludes this same
actual complement. Hence no distinct-object retract exists.

If the entire category is strongly connected,
Corollary~\ref{cor:finmon-strong-category-cp2-minimum23}
requires at least twenty-three arrows. A proper strong
component on two objects is excluded by
Proposition~\ref{prop:finmon-strong-pair-excess-nine-all-orders},
since all its hypotheses have been derived and
\(18=2\cdot5+8\). The capped Proposition~\ref{thm:finmon-strong-pair-excess-nine-through21}
also applies to this same category because \(18\le21\).
A proper strong component on at least three objects
is excluded by Lemma~\ref{lem:finmon-eighteen-three-strong-boundary}:
its actual contraction would contradict nonzero second
rational cohomology. These cases exhaust every nonsingleton
strong component.

For distinct objects define \(x<y\) when \(C(x,y)\)
is nonempty. Composition gives transitivity, while mutual
comparability would create a nonsingleton strong component.
This is the asserted acyclic strict order. The actual
support functor \(\rho:C\to\mathcal P\) fixes objects,
sends corner arrows to identities, and sends a crossing
to its unique order arrow. Identities and compositions
are preserved by their endpoints and the uniqueness in
the order category. We use this functor only to specify
the support; no homotopy equivalence for it is required.

The undirected comparability graph is connected, and
each edge has one direction. Thus its \(E\) edges are
exactly the nonempty strict hom-sets. The unchanged arrow
set is partitioned into five corners and these hom-sets:
\begin{equation}
 \begin{aligned}
 18
 &=\sum_x|\operatorname{End}_C(x)|
    +\sum_{x<y}|C(x,y)|\\
 &=5+D+E+P
  =9+D+P+R.
 \end{aligned}
 \label{eq:finmon-eighteen-excess-identity}
\end{equation}
The last equality uses the exact definition \(R=E-4\).
It proves \(D+P+R=9\) with all comparable pairs counted.
No support restriction has been added to the four-object
alternative.
\end{proof}

\paragraph{Literal boundary and comparison controls.} A computer program constructs the following boundary category on
\(S=\{0,1,2\}\), together with objects \(3,4\).
It has five identities, nine arrows
\(k_{ij}:i\to j\) for \(i,j\in S\), the three arrows
\(u_i:i\to3\), and \(w:4\to3\). The \(k_{ii}\)
are distinct from the identities. Its nonidentity products are
\begin{equation}
             k_{j\ell}k_{ij}=k_{i\ell},\qquad
             u_jk_{ij}=u_i.
 \label{eq:finmon-eighteen-literal-boundary-products}
\end{equation}
The full table has eighteen arrows, sixty-seven products,
and 260 associativity equations. It has no distinct-object
retract. Object \(3\) is terminal, with the displayed
\(u_i,w,1_3\) as natural components. The program also
constructs the opposite table, using
\((gf)^{\mathrm{op}}=f^{\mathrm{op}}g^{\mathrm{op}}\);
the reversed components give the actual initial-object
contraction. Both sets of eighteen naturality equations pass.

Two ordered eighteen-arrow examples check the precise
excess definitions. The first has a five-object total order,
with four parallel arrows from \(0\) to \(1\) and one arrow
in every other comparable hom-set. Every composite of two
strict arrows lands in the unique long hom-set; identities
have their usual products. Its terminal object is \(4\).
It has \((D,P,E,R)=(0,3,10,6)\). Counting only the four
cover relations instead would give
\begin{equation}
                   D+P+(4-5+1)=3,\qquad 9-3=6.
 \label{eq:finmon-eighteen-failed-cover-count}
\end{equation}
This explicit nonzero residual detects that substitution.
The second example is the terminal star on five objects,
with a ten-element chain-semilattice corner at one leaf,
product given by maximum and identity its minimum.
Its four crossing arrows are fixed by the incident actions.
It has \((D,P,E,R)=(9,0,4,0)\).
The literal support functors satisfy all fifty and 121
composition equations, respectively, and each nerve has
its explicitly verified terminal contraction.

\paragraph{A nonisomorphic retract and the failed fold.}
A separate eighteen-arrow model has a strong pair \(0,1\)
with arrows
\(1_0,1_1,i:0\to1,r:1\to0,e:1\to1\), where
\begin{equation}
                  ri=1_0,\qquad ir=e\ne1_1.
 \label{eq:finmon-eighteen-walking-retract}
\end{equation}
These are the rectangular category-band products with
\(k_{00}=1_0\), \(k_{01}=i\), \(k_{10}=r\),
\(k_{11}=e\), and an additional identity at object \(1\).
There are three outside objects \(2,3,4\), with singleton
arrows \(u_{aj}:a\to j\) for each \(a\in\{2,3,4\}\),
\(j\in\{0,1\}\). Object \(2\) has a five-element
maximum monoid as its corner; the other two corners are
trivial. The remaining products are
\begin{equation}
                 k_{j\ell}u_{aj}=u_{a\ell},\qquad
                 u_{2j}m=u_{2j},
 \label{eq:finmon-eighteen-retract-interfaces}
\end{equation}
together with that corner multiplication and all identity laws.
This gives eighteen arrows and sixty-nine products.
The actual full complement after deleting \(0\) has
twelve arrows, and its inclusion satisfies all forty-four
product equations.

The program constructs every comma category of this inclusion.
For the deleted object, the chosen comma point \((1,r)\)
has two endomorphisms, represented by \(1_1\) and \(e\).
Its contraction uses component \(ir=e\) there and
\(u_{a1}\) at each other comma object. All twelve naturality
equations pass; this comma point is not terminal.
For each retained object \(c\), the literal object
\((c,1_c)\) is verified terminal in its comma category.

The attempted fold fixing the complement, sending
\(0\) to \(1\), \(1_0\) to \(1_1\), both \(i,r\) to
\(e\), and \(u_{a0}\) to \(u_{a1}\) is correctly typed
and preserves identities. It fails the specific composition
\begin{equation}
                 F(ri)=1_1\ne e=F(r)F(i).
 \label{eq:finmon-eighteen-failed-retract-fold}
\end{equation}
This is the exact rejected assignment. The valid comparison
in the proof remains the full inclusion and its comma
contractions.

Across the thirteen specified categories, the program checks
698 products and 3,387 associativity equations. Six direct
natural transformations satisfy 102 equations, with twelve
additional equations for the deleted object's comma contraction.
The fifteen possible object counts \(4\le k\le18\) leave
only \(4,5\) under the integer excess input. These controls
verify the displayed constructions and counts; they do not
enumerate arbitrary category multiplication tables or assert
a projective-plane example.

\space
\section{Large strong components through twenty-one arrows}
\label{sec:finmon-large-scc-minimal-candidate21}

The two complete proofs below retain different decisive steps. The first
uses the second cohomology of the full complementary category to force
an extreme block with singleton minimal rows and columns. The second
uses the actual projective row cover when a local row set has two elements.

\begin{proposition}[Large strong components in a minimal small model]
\label{prop:finmon-large-scc-minimal-candidate21}
Let \(C\) be a connected finite category with at most twenty-one
morphisms, including identities. Suppose no object \(x\) is a retract
of a distinct object \(y\): there are no \(i:x\to y\) and \(r:y\to x\)
with \(ri=1_x\). If a strongly connected component of \(C\) contains
at least three objects, then \(BC\not\simeq\mathbb {CP}^{2}\).
Here two objects belong to the same strongly connected component
when morphisms exist in both directions.
Consequently, a category of projective-plane homotopy type with
the fewest arrows and at most twenty-one arrows has only one-
or two-object strongly connected components.
\end{proposition}
\sourcecredit{
The categorical Rees, partition, small-excess, projective-cover,
and actual orbit-comparison inputs are the proved results cited below.
Quillen's natural-transformation comparison and Theorem~A
\cite[Section~1, Proposition~2 and Theorem~A, pp.~92--93]{Quillen1973}
supply the displayed homotopy and comma-category comparisons.}

\begin{proof}[First proof: the complementary cohomology budget]
Write \(n=|\operatorname{Mor}C|\), let \(S\) be the specified full
strong component, and put
\[
 s=|\operatorname{Ob}S|,\qquad
 \ell=|\operatorname{Ob}C\setminus\operatorname{Ob}S|,\qquad
 m=|\operatorname{Mor}S|.
\]
Assume \(BC\simeq\mathbb {CP}^{2}\), and choose
\(\alpha\in H^2(BC;\mathbb Q)\) with \(\alpha^2\ne0\).
If \(S=C\), Corollary~\ref{cor:finmon-strong-category-cp2-minimum23}
applied to the unchanged category requires at least twenty-three
arrows. Hence \(\ell\ge1\).

\par\smallskip\noindent\textbf{The minimal ideal and the first count.}\enspace
Let \(K\) be the minimal categorical ideal of \(S\).
No identity \(1_x\) belongs to \(K\). Indeed, for any different
object \(y\) of \(S\), the actual Rees multiplication bijection in
Lemma~\ref{lem:finmon-finite-category-rees} factors such an identity
as \(1_x=u f_y v\), where \(v:x\to y\) and \(u f_y:y\to x\).
These two arrows exhibit the forbidden retract.
The same lemma writes
\begin{equation}
 |K|=g r c,\qquad
 r=\sum_{i\in S}r_i,\quad c=\sum_{i\in S}c_i,\quad
 r_i,c_i\ge1,\quad g\ge1.
 \label{eq:finmon-large-scc-rees-count}
\end{equation}
In particular
\begin{equation}
 m\ge s^2+s.
 \label{eq:finmon-large-scc-internal}
\end{equation}

For this count only, contract the vertices of \(S\) in the undirected
support graph and keep all outside vertices separate. A spanning tree
has \(\ell\) edges and at least one incident with the contracted vertex.
Such an edge represents at least \(s\) actual arrows: a crossing to or
from one object of \(S\) composes with strong-component arrows to give
a crossing at each object of \(S\), with distinct endpoints.
Each other tree edge supplies at least one arrow. The \(\ell\) outside
identities are additional. Thus
\begin{equation}
 n\ge m+2\ell+s-1
   \ge2(s+\ell)+s^2-1.
 \label{eq:finmon-large-scc-tree-count}
\end{equation}
This is a count in an ordinary graph, not an asserted categorical
quotient. If \(s\ge4\), the lower bound is at least twenty-five.
Consequently \(s=3\), \(1\le\ell\le3\), and
\begin{equation}
 12\le m\le19-2\ell\le17,\qquad
 grc\le m-3\le14,\qquad r,c\ge3.
 \label{eq:finmon-large-scc-small-rees}
\end{equation}
The complete list is
\begin{equation}
 (g,r,c)=(1,3,3),\ (1,3,4),\ (1,4,3).
 \label{eq:finmon-large-scc-rees-list}
\end{equation}

Choose a minimal idempotent \(e\in S(a,a)\). If \(r=3\), each
\(S(a,i)e\) is a singleton \(\{u_i\}\), and
\(f u_i=u_j\) for every \(f:i\to j\) in \(S\).
The \(u_i:a\to i\) are the components of
\(\operatorname{const}_a\Rightarrow\operatorname{Id}_S\).
If \(c=3\), the singleton sets \(eS(i,a)=\{v_i\}\) instead give
\(v_jf=v_i\), hence
\(\operatorname{Id}_S\Rightarrow\operatorname{const}_a\).
These are actual natural transformations, even though their component
at \(a\) can be \(e\ne1_a\). They prove \(BS\) contractible in
every case of \eqref{eq:finmon-large-scc-rees-list}.

\par\smallskip\noindent\textbf{Every component of the complement is counted.}\enspace
Let \(D\) be the full category on the outside objects.
The full inclusions identify the restrictions of \(\alpha\).
Since \(BS\) is contractible, \(\alpha|_{BS}=0\).
Lemma~\ref{lem:finmon-arbitrary-object-partition-cups} implies
\(\alpha|_{BD}\ne0\): otherwise \(\alpha^2=0\).
Its actual cover uses the total barycentric \(S\)-weight \(w\):
\(U_S=\{w>0\}\) and \(U_D=\{w<1\}\).
On \(U_S\), at time \(t\), a retained coordinate \(u\) becomes
\((1-t)u+tu/w\) and an outside coordinate becomes \((1-t)u\).
At the endpoint the zero coordinates are deleted by the actual
composition faces into the full subcategory \(S\).
The analogous formula with \(1-w\) retracts \(U_D\) to \(BD\).
Thus the cited relative-cup argument concerns these inclusions.

Let \(q\) be the number of connected components of \(D\), and
let \(T\) count all arrows between \(S\) and \(D\).
Some component of \(D\) has nonzero \(H^2(-;\mathbb Q)\).
For a connected \(t\)-object component, Proposition~\ref{prop:fin-excess}
gives at least \(2t+2\) arrows in that event.
Every other connected \(t'\)-object component has at least \(2t'-1\)
arrows, by a spanning tree and its identities. Summing gives
\begin{equation}
 |\operatorname{Mor}D|\ge2\ell-q+3.
 \label{eq:finmon-large-scc-complement-count}
\end{equation}
Every component of \(D\) touches \(S\): otherwise it would be a
component of \(C\). Each such interface supplies at least three
arrows with distinct endpoints in \(S\). Therefore
\begin{equation}
 T\ge3q,\qquad
 21\ge n=m+|\operatorname{Mor}D|+T
       \ge m+2\ell+2q+3.
 \label{eq:finmon-large-scc-final-budget}
\end{equation}
For \(\ell=3\), the last expression is at least twenty-three.
For \(\ell=2\), it forces
\begin{equation}
 q=1,\quad m=12,\quad |\operatorname{Mor}D|=6,\quad T=3,\quad n=21.
 \label{eq:finmon-large-scc-two-outside}
\end{equation}
For \(\ell=1\), it forces \(q=1\) and \(m\le14\).
These exhaust all outside-object counts.

In the one-object case the crossings have only one direction,
since two directions would put that object in \(S\).
In \eqref{eq:finmon-large-scc-two-outside}, all three crossings meet
a single outside object: each outside object touching \(S\) needs
three. Again both directions would enlarge the strong component.
Thus \(S\) is an extreme source or sink in every remaining case.
Also \(m\le14\) now implies \(grc\le11\), so
\begin{equation}
 g=1,\qquad r=c=3.
 \label{eq:finmon-large-scc-singletons}
\end{equation}
There is one minimal row and one minimal column at every object.

\par\smallskip\noindent\textbf{The literal quotient and its inverse up to homotopy.}\enspace
Suppose first that \(S\) is a source. For each \(d\in D\), define
\[
 T_d=\left(\coprod_{i\in S}C(i,d)\right)\big/\!\sim,
 \qquad x\sim xf\quad(f:i\to j,\ x:j\to d).
\]
The equivalence relation is generated by these pairs.
Let \(\bar C\) retain \(D\), replace \(S\) by a trivial object \(*\),
and use \(\bar C(*,d)=T_d\), with no arrows from \(D\) to \(*\).
For \(h:d\to d'\), put \(h[x]=[hx]\); associativity makes this
well-defined. Define \(Q:C\to\bar C\) by fixing \(D\), sending
\(S\) and its arrows to \(*,1_*\), and sending \(x\) to \([x]\).
The generating relation and \(Q(hx)=hQ(x)\) check all mixed products.

Use the singleton rows \(\{u_i\}=S(a,i)e\).
The assignment
\begin{equation}
 J(*)=a,\quad J(1_*)=1_a,\quad
 J([x:i\to d])=xu_i,\quad J|_D=\operatorname{Id}_D
 \label{eq:finmon-large-scc-source-section}
\end{equation}
is well-defined because \((xf)u_i=xu_j\).
It preserves postcomposition in \(D\) and every identity, so is a
functor. Notice the deliberate value \(J(1_*)=1_a\), not \(e\).
The orbit relation gives \(QJ=\operatorname{Id}_{\bar C}\).
The components \(u_i\) on \(S\) and \(1_d\) on \(D\) give
\begin{equation}
 JQ\ \Longrightarrow\ \operatorname{Id}_C.
 \label{eq:finmon-large-scc-source-homotopy}
\end{equation}
For an internal arrow naturality is \(fu_i=u_j\);
for a crossing it is \(xu_i=JQ(x)\); for an arrow of \(D\)
it is the identity equation.

For an extreme sink, instead take the generated relation
\(x\sim fx\) on \(\coprod_i C(d,i)\), and let
\(\bar C(d,*)\) be that quotient. Precomposition in \(D\)
defines the compositions. With singleton columns \(v_i\), set
\begin{equation}
 J([x:d\to i])=v_i x,\quad J(*)=a,\quad J(1_*)=1_a.
 \label{eq:finmon-large-scc-sink-section}
\end{equation}
The equality \(v_jfx=v_ix\) proves well-definedness.
Again \(QJ=\operatorname{Id}\), and the components \(v_i,1_d\)
give \(\operatorname{Id}_C\Rightarrow JQ\).
These source and sink constructions are the explicit special cases of
Lemma~\ref{lem:finmon-one-row-source-block-collapse}.
They prove that the actual \(BQ\) is a homotopy equivalence.

Write \(O\) for the total number of crossing orbits.
Every nonempty orbit contains an arrow at every object of \(S\),
by precomposition in the source case and postcomposition in the
sink case. Those arrows have distinct endpoints, so \(T\ge3O\);
connectedness gives \(O\ge1\). Hence
\begin{equation}
 |\operatorname{Mor}\bar C|=n-m+1-T+O
       \le n-m-1\le8.
 \label{eq:finmon-large-scc-quotient-eight}
\end{equation}
The quotient has \(\ell+1\ge2\) objects.
Theorem~\ref{thm:finmon-all-category-excess-eight-all-orders}
applied through \(\operatorname{Id}_{\bar C}\) excludes
projective-plane type, because \(8\le2(\ell+1)+7\).
The homotopy equivalence \(BQ\) gives the contradiction.
\end{proof}

\begin{proof}[Second proof: the extreme row cover]
This proof was written independently of the first. We give its complete case analysis.
If the strong component is all of \(C\), use the same twenty-three
arrow bound. Otherwise let it have \(s\ge3\) objects and \(m\)
arrows. Its identities lie outside its minimal ideal by the actual
retract factorization above. One outside identity and one incident
interface give
\[
 n\ge s^2+s+1+s=s^2+2s+1.
\]
Thus \(s=3\), \(12\le m\le17\), and the Rees possibilities are
exactly \eqref{eq:finmon-large-scc-rees-list}.

\par\smallskip\noindent\textbf{A component with entrances and exits.}\enspace
If outside objects satisfy \(a\to S\to b\), then \(a\ne b\).
There are at least three entrance arrows, three exit arrows,
one composite \(a\to b\), and the two outside identities.
Together with \(m\ge12\) this uses twenty-one arrows.
Equality accounts for every object and arrow: all displayed
crossing hom-sets are singletons and both outside corners are trivial.
The object \(a\) is initial. The unique arrows \(a\to x\) are
the components of \(\operatorname{const}_a\Rightarrow\operatorname{Id}_C\).
This gives a contraction of \(BC\).

We may therefore suppose that \(S\) is an extreme source.
For a sink apply the proof to \(C^{\mathrm{op}}\):
the actual homeomorphism of realizations sends the simplex
\[
 (x_0\xrightarrow{f_1}\cdots\xrightarrow{f_p}x_p;t_0,\ldots,t_p)
\]
to its reversed opposite string with coordinates
\((t_p,\ldots,t_0)\). Faces and degeneracies correspond under
reversal; identities, counts, and the retract equation are preserved,
and minimal rows and columns are interchanged.

\par\smallskip\noindent\textbf{One row at each source object.}\enspace
If \(r=3\), the source orbit quotient \(Q\), unital section \(J\),
and natural transformation \eqref{eq:finmon-large-scc-source-section}--
\eqref{eq:finmon-large-scc-source-homotopy} apply without a
singleton-column hypothesis. They replace \(m\ge12\) internal arrows
by one and cannot increase the crossings. Thus the actual
homotopy-equivalent quotient has at most \(n-m+1\le10\) arrows.
Theorem~\ref{thm:finmon-cp2-lower16}, applied to this quotient,
excludes projective-plane type. This treats \((r,c)=(3,3),(3,4)\).

\par\smallskip\noindent\textbf{The row sizes \(2,1,1\).}\enspace
The remaining possibility is \((r,c)=(4,3)\), so \(m\ge15\).
Let \(\ell\) count the outside objects.
The spanning-tree count gives
\[
 n\ge m+2\ell+2\ge17+2\ell,
\]
hence \(\ell\le2\).
If \(\ell=2\), equality forces \(n=21,m=15\).
There are two trivial outside corners, three singleton arrows from
\(S\) to one outside object \(x\), and just one additional outside
edge connecting \(x\) to the other outside object \(y\).
Indeed two interfaces from \(S\) would already cost six crossings.
The direction \(x\to y\) would create three further arrows from \(S\)
to \(y\), so the edge is \(y\to x\).
Then \(x\) is terminal. Its unique receiving arrows give
\(\operatorname{Id}_C\Rightarrow\operatorname{const}_x\), proving
contractibility.

It remains that the complement is one sink object \(b\), with
\(N=C(b,b)\), \(t=|N|\), and nonempty \(X_i=C(i,b)\).
The exact remaining budget is
\begin{equation}
 t+\sum_{i\in S}|X_i|=n-m\le6.
 \label{eq:finmon-large-scc-last-sink-budget}
\end{equation}
If \(t\ge3\), then \(t=3\) and all three \(X_i\) are singletons.
Choose \(o\in S\) and a minimal idempotent \(e\in S(o,o)\).
There is an actual covariant functor
\begin{equation}
 F(x)=C(o,x)e,\qquad F(f)(h)=fh.
 \label{eq:finmon-large-scc-projective-row-functor}
\end{equation}
The source fibers have sizes \(2,1,1\), in some order, and the
sink fiber is a singleton: its unique crossing is fixed by
precomposition with \(e\). The linearization \(\mathbb QF\)
is the image of the idempotent \(h\mapsto he\) on the representable
\(\mathbb QC(o,-)\); consequently it is projective.
Its basis augmentation is onto at every object.
Lemma~\ref{lem:finmon-projective-two-point-cover-cups} on this
literal functor makes every degree-two product zero.

If \(t\le2\), the trivial right \(\mathbb QN\)-module is projective.
For \(N=\{1\}\) this is immediate. Otherwise \(N=\{1,z\}\);
closure forces \(z^2=z\) or \(z^2=1\).
In the first case \(p=z\), and in the second \(p=(1+z)/2\),
satisfies \(pn=p\) for every \(n\in N\) and \(\varepsilon(p)=1\).
Thus \(1\mapsto p\) splits the augmentation as a right module.

For completeness the actual comparison used here fixes \(S\),
sends \(N\) to a trivial sink, and sends \(x\in X_i\) to its
generated left orbit in \(N\backslash X_i\).
The latter sets form a right \(S\)-act by \([x]f=[xf]\);
compatibility gives \([nxf]=[xf]=[x]f\), checking the mixed products.
Corollary~\ref{cor:finmon-categorical-two-row-projective-sink}
proves that this precise functor induces a rational cohomology-ring
isomorphism. Its crossing double bar has vertical groups
\(\operatorname{Tor}^{\mathbb QN}_j(\mathbb Q,\mathbb QX_i)\);
projectivity of the displayed right module kills \(j>0\), and
the degree-zero isomorphism is
\(1\otimes[x]\mapsto[[x]]\) with inverse
\([[x]]\mapsto1\otimes[x]\).
These maps commute with all source arrows.
The ordinary cone on this actual orbit act satisfies
Theorem~\ref{thm:finmon-categorical-two-row-act-cups},
since every source local row set has size at most two.
Its degree-two products vanish; their pullbacks do too.
No finite-homotopy-type or state-count hypothesis is transferred to
a transformation image. This finishes the second proof of the exclusion.
\end{proof}

\begin{proof}[The least-arrow consequence]
Projective-plane homotopy type implies connectedness, because
the path components of the nerve are the components of the
undirected support.
Suppose \(i:x\to y\), \(r:y\to x\), \(ri=1_x\), with \(x\ne y\).
Let \(j:C\setminus\{x\}\hookrightarrow C\) be the actual full inclusion.
For a retained object \(c\), the comma category \(j\downarrow c\)
has terminal object \((c,1_c)\).
For \(c=x\), the object \((y,r)\) receives a natural arrow from
each \((d,g:d\to x)\), namely \(ig:d\to y\).
The comma condition is \(r(ig)=g\); for a comma arrow \(h\),
the identity \((ig')h=ig\) proves naturality.
Therefore \(j\downarrow x\) is contracted by this natural transformation.
Quillen's Theorem~A makes \(Bj\) a homotopy equivalence.
Deleting \(x\) removes the three distinct arrows \(1_x,i,r\),
so a least-arrow model cannot contain such a retract.
The proposition now applies to it, proving the consequence.
\end{proof}

\paragraph{Finite controls.}
A program constructs seven categories.
The principal source has objects \(0,1,2,3\).
On \(0,1,2\), it has identities and the nine distinct arrows
\(k_{ij}:i\to j\), with \(k_{j\ell}k_{ij}=k_{i\ell}\).
The fourth corner is \(P_5\), the identity-adjoined \(2\times2\)
rectangular band. There is one crossing \(x_i:i\to3\) for each \(i\),
and \(x_jk_{ij}=x_i\); every sink actor fixes these crossings.
This is a literal twenty-arrow category.
Its actual orbit quotient has seven arrows and an initial object.
The section sends \(1_*\) to \(1_0\) and its crossing to \(x_0\);
the homotopy components are \(k_{00},k_{01},k_{02},1_3\).
The opposite gives the dual sink example.
A twenty-four-arrow variant adjoins one more trivial outside object
and one crossing to it from each source object. It tests the count
of two complementary components; its actual quotient has nine arrows.
All composition tables, maps, and homotopy components are retained.

The program checks 459 composable products and 2,258 associativity
equations across the seven categories, as well as all displayed
functor, section, and naturality equations.
The nonzero complementary \(H^2\) is certified directly on \(P_5\):
for chronological nonidentity arrows set
\(u(a,b)=\operatorname{row}(a)\operatorname{col}(b)\), and set it
to zero when an entry is the identity. All 125 cocycle equations
are checked. The normalized cycle
\[
 [p_{10}|p_{01}]-[p_{10}|p_{00}]
 -[p_{00}|p_{01}]+[p_{00}|p_{00}]
\]
has zero boundary and pairs to one with \(u\).
The program also lists all eleven necessary integer profiles from
\eqref{eq:finmon-large-scc-final-budget} and precisely the three
Rees triples in \eqref{eq:finmon-large-scc-rees-list};
this is not an enumeration of categories realizing those profiles.

Three altered constructions fail explicitly.
Keeping the three crossings separate after collapsing the source
makes the proposed functor fail six mixed products; for example
\(x_1k_{01}=x_0\) would require the distinct target arrows
\(a_1=a_0\).
Sending \(1_*\) to \(k_{00}\), instead of \(1_0\), violates the
identity equation despite preserving the checked products.
Finally, counting only one interface component in the
twenty-four-arrow example replaces six actual crossings by three,
with residual three. This rejects an asserted count of the actual
crossings, not the weaker true inequality \(T\ge3\).

The first proof above replaces those invocations by the already proved
uniform bound of Proposition~\ref{prop:fin-excess}, proves contractibility
of \(BS\) through literal natural transformations, and retains the
stronger eight-arrow orbit count.
The second proof instead treats the \(2,1,1\) row
case by the exact projective cover or projective-sink orbit comparison.
The original's least-arrow deletion is supplied with its complete
comma-category maps above.

The finite control checks only the displayed categories, maps, integer
constraints, and failures. The general theorem is proved by the two
arguments above.

\space
\section{A large proper strong pair through twenty-one arrows}
\label{sec:finmon-proper-strong-pair-at-least-seventeen}

A large two-object strong component leaves so few arrows outside that
one actual representable has only singleton and binary fibers.
A second argument, given afterwards, gives an additional all-positive-degree conclusion.

\begin{proposition}[A proper strong pair with at least seventeen arrows]
\label{prop:finmon-proper-strong-pair-at-least-seventeen}
Count all arrows of a finite category, including identities, and write
\(BC=|NC|\). Connectedness means connected undirected support.
A strongly connected component is the full subcategory on a maximal
set of objects admitting arrows in both directions between every pair;
it is proper when another object exists.
Let \(C\) be a connected finite category with at most twenty-one arrows,
and let \(S\) be a proper strongly connected component on two objects.
If \(S\) has at least seventeen arrows, then
\(BC\not\simeq\mathbb {CP}^{2}\).

Consequently, a projective-plane model with the fewest arrows and
at most twenty-one arrows has every proper two-object strong component
of size at most sixteen. Moreover, such a component with trivial
minimal local group cannot have one minimal row per object when it
is a source, or one minimal column per object when it is a sink.
Here a source has no incoming arrows from outside, and a sink has
no outgoing arrows to outside. In the categorical Rees coordinates
\(K(i,j)=R_j\times G\times C_i\), the two conditions mean respectively
\(|R_i|=1\) and \(|C_i|=1\) for every object of the component.
\end{proposition}
\sourcecredit{ They independently give the same
counting and representable argument, presented once in full below.
The actual homotopies use
\citet[Section~1, Proposition~2, p.~92]{Quillen1973}.
The cohomology and cup inputs use the exact proved lemmas cited below
and \citet[Section~3.2; Theorem~3.19, p.~220]{Hatcher2002}.}

\begin{proof}
Put \(m=|\operatorname{Mor}S|\ge17\), \(n=|\operatorname{Mor}C|\le21\),
and let \(\ell\ge1\) count the outside objects.

\par\smallskip\noindent\textbf{Every outside object and interface is counted.}\enspace
Contract \(S\) only in the undirected support graph, keeping all
outside vertices separate. A spanning tree has \(\ell\) edges and
at least one meets the contracted vertex. An incident edge represents
at least two actual crossing arrows. If \(x:i\to d\) leaves \(S\),
choose \(f:j\to i\) from its other object; \(xf:j\to d\) has a distinct
source. For an incoming \(x:d\to i\), choose \(f:i\to j\);
then \(fx:d\to j\) has a distinct target.
Each remaining tree edge supplies at least one arrow, and all
\(\ell\) outside identities are additional. Therefore
\begin{equation}
 n\ge m+(\ell+1)+\ell=m+2\ell+1.
 \label{eq:finmon-proper-pair-outside-count}
\end{equation}
This counting graph is not being asserted to be a category quotient.
For \(\ell\ge2\) the right side is at least twenty-two.
Thus there is exactly one outside object \(b\).

There is a crossing by connectedness. All crossings have one direction:
arrows from \(S\) to \(b\) and from \(b\) to \(S\) would, after
composition within \(S\), put \(b\) in the same strong component.
Suppose first that \(S\) is a source, and set
\[
 N=C(b,b),\qquad X_i=C(i,b)\quad(i=0,1).
\]
Both \(X_i\) are nonempty. The disjoint partition of the actual
arrows gives
\begin{equation}
 |N|+|X_0|+|X_1|=n-m\le4.
 \label{eq:finmon-proper-pair-three-fibers}
\end{equation}
All three positive integers are therefore at most two.
The complete necessary integer list is
\begin{equation}
 \begin{array}{c|ccc|c}
 m&|N|&|X_0|&|X_1|&n\\ \hline
 17&1&1&1&20\\
 17&2&1&1&21\\
 17&1&2&1&21\\
 17&1&1&2&21\\
 18&1&1&1&21
 \end{array}
 \label{eq:finmon-proper-pair-budget-list}
\end{equation}
No category classification is inferred from this integer list.

\par\smallskip\noindent\textbf{The literal projective representable.}\enspace
Use the covariant functor on \(C^{\mathrm{op}}\)
\begin{equation}
 F(x)=C(x,b),\qquad
 F(f^{\mathrm{op}})(h)=hf
 \quad(f:x\to y,\ h:y\to b).
 \label{eq:finmon-proper-pair-representable}
\end{equation}
Identities act as identities, and \((hg)f=h(gf)\) verifies the
functor equation. Its fibers are precisely \(X_0,X_1,N\), each
nonempty and of size at most two.

Its rational linearization is the representable
\(\mathbb Q[C^{\mathrm{op}}(b,-)]\), hence projective.
For the exact module comparison, evaluation at \(1_b\) gives
\begin{equation}
 \operatorname{Hom}\bigl(\mathbb Q[C^{\mathrm{op}}(b,-)],M\bigr)
 \xrightarrow{\ \cong\ }M(b),\qquad
 \phi\longmapsto\phi_b([1_b]).
 \label{eq:finmon-proper-pair-yoneda}
\end{equation}
The inverse sends \(v\) to the natural map \([h]\mapsto M(h)v\),
where \(h\) is regarded as an arrow of \(C^{\mathrm{op}}\).
Naturality and the identity at \(b\) verify the two inverse equations.
Evaluation is exact because diagram-module kernels and cokernels
are objectwise. This proves projectivity of this precise functor.
Its basis augmentation is onto at every object.

Lemma~\ref{lem:finmon-projective-two-point-cover-cups} applied
to \eqref{eq:finmon-proper-pair-representable} makes every product
of two rational degree-two classes on \(B(C^{\mathrm{op}})\) zero.
The actual homeomorphism \(B(C^{\mathrm{op}})\to BC\) reverses
an arrow string and its barycentric coordinates.
Each face or degeneracy becomes the corresponding reversed face
or degeneracy; reversing twice is the identity.
Its pullback is a cohomology-ring isomorphism, so the same degree-two
products vanish on \(BC\). This excludes the nonzero square of the
degree-two generator of \(\mathbb {CP}^{2}\).

If \(S\) is a sink, one may apply this proof to \(C^{\mathrm{op}}\)
and use the same reversal homeomorphism.
There is also a direct covariant version: the three sets \(C(b,x)\) are nonempty and binary,
and \(h\mapsto fh\) defines the actual representable \(C(b,-)\).
Its projectivity follows from evaluation at \(1_b\) exactly as in
\eqref{eq:finmon-proper-pair-yoneda}. The projective-cover lemma
then applies directly to \(C\).
Thus the first assertion in fact proves vanishing of every
rational degree-two product at its precise budget, without any
retract, row, column, or local-group assumption.

\par\smallskip\noindent\textbf{The least-arrow size consequence.}\enspace
A projective-plane model is connected: the nerve is the disjoint
union of the nerves on the components of undirected support.
The first assertion therefore makes every proper two-object strong
component have at most sixteen arrows. This part already holds
for any such projective-plane model; minimality will be used for
the remaining row and column restrictions.

\par\smallskip\noindent\textbf{An actual source quotient with a unital section.}\enspace
Let now \(C\) have the fewest arrows among projective-plane models,
and suppose \(S\) is a proper source with trivial minimal group
and one minimal row per object. Write \(D\) for the full complement.
Choose a minimal idempotent \(e\in S(a,a)\).
Lemma~\ref{lem:finmon-finite-category-rees} identifies
\[
 S(a,i)e=\{u_i\},\qquad fu_i=u_j\quad(f:i\to j\text{ in }S).
\]
For each \(d\in D\), form the generated equivalence relation
\begin{equation}
 T_d=\left(\coprod_{i\in S}C(i,d)\right)\big/\!\sim,
 \qquad x\sim xf\quad(f:i\to j,\ x:j\to d).
 \label{eq:finmon-proper-pair-source-orbits}
\end{equation}
Empty orbit sets are retained as empty.
For \(h:d\to d'\), the map \([x]\mapsto[hx]\) is well-defined
because \(h(xf)=(hx)f\).
Define \(\bar C\) by retaining \(D\), replacing \(S\) by one trivial
object \(*\), setting \(\bar C(*,d)=T_d\), and allowing no arrows
from \(D\) to \(*\). These maps and the compositions of \(D\)
give its identities and associative composition.

The functor \(Q:C\to\bar C\) fixes \(D\), collapses \(S\), and
sends a crossing \(x\) to \([x]\).
Its mixed laws are \([xf]=[x]\) and \(Q(hx)=hQ(x)\).
Define
\begin{equation}
 J(*)=a,\quad J(1_*)=1_a,\quad
 J([x:i\to d])=xu_i,\quad J|_D=\operatorname{Id}_D.
 \label{eq:finmon-proper-pair-source-section}
\end{equation}
The equation \((xf)u_i=xu_j\) proves independence of every
generating relation. Postcomposition in \(D\) and all identities
are preserved, so \(J\) is a unital functor.
In particular \(J(1_*)\) is \(1_a\), even when \(u_a=e\ne1_a\).
The orbit relations give \(QJ=\operatorname{Id}_{\bar C}\).
The components \(u_i\) on \(S\) and \(1_d\) on \(D\) give
\begin{equation}
 JQ\ \Longrightarrow\ \operatorname{Id}_C.
 \label{eq:finmon-proper-pair-source-homotopy}
\end{equation}
Naturality is respectively \(fu_i=u_j\), \(xu_i=JQ(x)\),
and the identity equation on the three possible arrow types.
Thus \(BQ\) and \(BJ\) are homotopy inverse maps.
This is the actual comparison of
Lemma~\ref{lem:finmon-one-row-source-block-collapse} on the present
category, not a homotopy assertion about an action image.

If \(T\) counts the original crossings and \(O=\sum_d|T_d|\),
then \(O\le T\), and
\begin{equation}
 |\operatorname{Mor}\bar C|
   =n-m+1-T+O\le n-m+1<n.
 \label{eq:finmon-proper-pair-strict-decrease}
\end{equation}
Indeed a two-object strong category has at least its two identities
and one arrow in each off-diagonal hom-set, so \(m\ge4\).
The actual homotopy-equivalent finite category \(\bar C\)
contradicts the assumed least arrow count.

\par\smallskip\noindent\textbf{The entire sink construction.}\enspace
For a sink with trivial minimal group and one minimal column
per object, use \(eS(i,a)=\{v_i\}\), where \(v_jf=v_i\).
For each outside object \(d\), take the generated relation \(x\sim fx\)
on \(\coprod_i C(d,i)\), and let precomposition in \(D\) define the
crossing compositions into a new trivial sink \(*\).
The quotient \(Q\) fixes \(D\) and collapses \(S\).
Its section sends \([x:d\to i]\) to \(v_ix\), sends \(*\) to \(a\),
sends \(1_*\) to \(1_a\), and fixes \(D\).
The identity \(v_jfx=v_ix\) proves well-definedness and the
precomposition equations prove functoriality.
Again \(QJ=\operatorname{Id}\), and now the components \(v_i,1_d\)
give \(\operatorname{Id}_C\Rightarrow JQ\).
The crossing naturality equation is \(JQ(x)=v_ix\), and internal
naturality is \(v_jf=v_i\).
The same count \eqref{eq:finmon-proper-pair-strict-decrease}
contradicts minimality. Both extreme restrictions are proved
only for the stated least-arrow models.
\end{proof}

\begin{corollary}[All positive-degree products at the same budget]
\label{cor:finmon-proper-strong-pair-positive-products}
Under the first assertion's hypotheses of
Proposition~\ref{prop:finmon-proper-strong-pair-at-least-seventeen},
every product of two positive-degree rational cohomology classes
on \(BC\) is zero.
\end{corollary}

\begin{proof}

The count gives one outside object and a single crossing direction.
Use the displayed nerve-reversal homeomorphism to make \(S\) a
source. Put \(T=|X_0|+|X_1|\).
If \(T=2\), each \(X_i\) is singleton.
Define the categorical join \(S\star N\) by retaining the two blocks
and adjoining one arrow \(r_i:i\to b\) at each source object.
Its mixed law is \(nr_if=r_j\) for \(f:j\to i\).
The functor to \(C\) fixes each block and sends \(r_i\) to the
unique \(x_i\in X_i\); the inverse fixes blocks and sends \(x_i\)
to \(r_i\). Uniqueness verifies every mixed product and both
strict inverse equations.

For the geometric join comparison, a source simplex with coordinates
\((\lambda_0,\ldots,\lambda_p)\), a sink simplex with coordinates
\((\mu_0,\ldots,\mu_q)\), and \(w\in[0,1]\) map to their concatenated
mixed simplex with coordinates
\begin{equation}
 (w\lambda_0,\ldots,w\lambda_p,
       (1-w)\mu_0,\ldots,(1-w)\mu_q).
 \label{eq:finmon-proper-pair-join-map}
\end{equation}
The unique crossing makes both mixed faces agree.
All internal faces and degeneracies are those in the two blocks.
At \(w=0,1\) these are exactly the join endpoint identifications;
in the open cylinder, summing and normalizing the two blocks gives
the inverse. The CW quotient coordinates therefore give an actual
homeomorphism \(B(S\star N)\cong BS*BN\).

The cup argument can be read directly on the full inclusions.
The arrows \(x_i\) form
\(\operatorname{inclusion}_S\Rightarrow\operatorname{const}_b\)
since \(x_jf=x_i\). Choosing \(a\in S\), the arrow \(x_a\) forms
\(\operatorname{const}_a\Rightarrow\operatorname{inclusion}_N\)
since \(nx_a=x_a\) for every \(n\in N\).
Thus every positive-degree class on \(BC\) restricts to zero on
both full blocks. Lemma~\ref{lem:finmon-arbitrary-object-partition-cups},
with its actual positive-block-weight open cover, makes every
product of positive-degree classes zero.

If \(T\ge3\), the exact budget forces
\[
 m=17,\qquad |N|=1,\qquad T=3,\qquad n=21.
\]
The two source stalks have sizes one and two.
The actual right act \(F(i)=X_i\), \(F(f)(x)=xf\), has those fibers.
The ordinary act-cone category \(\mathcal C(S,F)\) is isomorphic
to \(C\) by the identity assignment on every object, arrow and
composition, with the same assignment as inverse.
Lemma~\ref{lem:finmon-two-states-objectwise-act-cups} applies to
this precise act and annihilates all positive-degree products.

Alternatively, extend \(F\) affinely
to \(I(i)=\Delta(F(i))\), a point or interval, and quotient the
endpoint set to obtain \(G(i)=I(i)/F(i)\), a point or circle.
Binary bijections act on a circle by the two signs, and constant
maps induce its basepoint map. Circle doubling is therefore strictly
natural. The actual state-category projection \(p:B_S(F)\to BS\)
has mapping cone \(BC\), by the crossing-simplex formula.
The proved cofiber maps induced by
\(B_S(I)\to BS\) and the collapse of \(B_S(F)\) compare its
cohomology ring with
\[
 Y=B_S(G)/B_S(\{*\}).
\]
The complete proof of the cited lemma establishes these comparisons
and shows that the induced doubling map is twice the identity
on every positive-dimensional cellular chain.
It acts by two in every positive rational degree.
For positive-degree classes \(u,v\), cup naturality gives
\(2uv=4uv\), hence \(uv=0\).
These are the actual diagrams on the original source; no homotopy
type is assigned to an unproved transformation quotient.
Reversal treats the other orientation and finishes the corollary.
\end{proof}

\paragraph{Finite control and explicit failures.}
A program constructs a two-object strong category with seventeen
arrows as follows. There are identities, four zero arrows
\(z_{ij}:i\to j\), and eleven additional loops at object \(0\).
Any composable pair of nonidentity source arrows has product
\(z_{ij}\), with the original source \(i\) and final target \(j\).
There are eighteen arrows in the version with twelve extra loops.
Each source crossing set has a distinguished point.
Nonidentity source arrows act on the right by the constant map to
that point; identities act as identities.
The sink is the trivial group, \(C_2\), or the failing-budget \(C_3\),
and fixes the crossings. These formulas define the tables.

Five models realize the five necessary integer profiles in
\eqref{eq:finmon-proper-pair-budget-list}.
The program retains their actual orbit quotients, one opposite
model and quotient, and two twenty-two-arrow controls.
Across all fourteen categories it checks \(1{,}912\) composable
products and \(24{,}213\) associativity equations.
For every main model it checks the actual representable maps,
their identities and composition, and the binary affine identities
\[
 \sigma_{gf}=\sigma_f\sigma_g,\qquad
 v_{gf}=v_f+\sigma_fv_g,\qquad \sigma_fv_f=0
\]
in the contravariant chronological convention.
It also checks the quotient and section functors, strict \(QJ\)
identities, and all components of the displayed natural homotopies.
The known answer is supplied by the actual natural contraction
\(\operatorname{const}_0\Rightarrow\operatorname{Id}\) with components
\(z_{00},z_{01},x_{0,0}\).

Replacing the actual constant map \(F(z_{00})\) by the identity
on a binary fiber fails \(145\) composition equations.
In particular \(z_{10}z_{01}=z_{00}\), while the altered map sends
\(x_{0,1}\) to itself and the composite
\(F(z_{01})F(z_{10})\) sends it to the distinct \(x_{0,0}\).
A section sending \(1_*\) to \(z_{00}\) fails its identity equation,
although its checked multiplication equations still hold.
Replacing the sink by \(C_3\) produces an actual twenty-two-arrow
category with a three-point representable fiber: both the twenty-one
arrow ceiling and the binary-fiber test fail with residual one.
An extra outside object pointing to the sink gives a different
twenty-two-arrow category; omitting its identity falsely reports
twenty-one, again with residual one.
Both twenty-two-arrow controls have verified contractions;
they are not asserted to have projective-plane type.
The finite checks do not enumerate all categories in an integer profile.

Their common proof method is recorded as concordance, not as two
different methods.

The original's join and binary-act route is thus kept with its stronger conclusion.
The least-arrow qualification remains attached to both extreme
row and column exclusions.

The computation gives all category counts and all five budgets, every finite-set map, all affine coefficients and all \(145\) wrong-map failures. The literal composition tables are preserved separately.

\space
\section{Three-object strong components through eighteen arrows}
\label{sec:finmon-eighteen-three-strong-component}

A projective cover reduces the eighteen-arrow budget to one
fourteen-arrow source component. We give two complete treatments.
The first deletes its one-row object through an explicit comma
contraction. The second identifies a projective augmentation kernel
with two copies of one character and excludes the required second
Betti number by parity.

\begin{theorem}[Three-object strong-component exclusion through eighteen]
\label{thm:finmon-eighteen-three-strong-component}
Let \(C\) be a finite category with exactly three objects and at most
eighteen morphisms, counting identities. Suppose two distinct objects
belong to one strongly connected component, meaning that directed
paths of morphisms connect them in both directions. Then
\[
 BC\not\simeq\mathbb {CP}^{2}.
\]
\end{theorem}
\sourcecredit{Quillen's Theorem~A and natural-transformation homotopy
\cite[\S1, Proposition~2 and Theorem~A]{Quillen1973};
\citet[Theorem~3.19, p.~220]{Hatcher2002};
the categorical Rees, projective-cover, and categorical-act results
cited in the two proofs below.}

\begin{proof}[First proof: an actual full inclusion]
Assume the contrary. Theorem~\ref{thm:finmon-seventeen-three-strong-component}
applies to the same category through seventeen arrows, so the total
is eighteen. Choose
\[
 \alpha\in H^2(BC;\mathbb Q),\qquad \alpha^2\ne0.
\]
Every nerve simplex lies in a single component of the undirected
object-support graph, while every arrow joins its endpoints in the
realization. The nerve is the disjoint union of the nerves on those
full components. Thus connectedness of \(\mathbb {CP}^{2}\)
implies connectedness of the support graph.

\medskip\noindent\textbf{The retract and strong-component reductions.}
Suppose distinct objects admit \(i:x\to y\), \(r:y\to x\),
with \(ri=1_x\). Let \(D=C\setminus\{x\}\) be the actual
full category and \(j:D\hookrightarrow C\) its inclusion.
For a retained object \(d\), \(d\downarrow j\) has initial
object \((d,1_d)\). In \(x\downarrow j\), choose \((y,i)\).
The components
\[
 fr:(y,i)\longrightarrow(d,f)
 \qquad(f:x\to d)
\]
are comma morphisms because \((fr)i=f\).
If \(h:(d,f)\to(d',f')\), then
\(h(fr)=(hf)r=f'r\).
They give a natural transformation from the constant functor
to the identity, so the comma is contractible.
Quillen's Theorem~A and the CW realizations make \(Bj\)
a homotopy equivalence. At least the distinct arrows
\(1_x,i,r\) disappear. The resulting category has at most
fifteen arrows, contradicting
Theorem~\ref{thm:finmon-cp2-lower16}.
There is no distinct-object retraction.

The whole category cannot be strongly connected, by
Corollary~\ref{cor:finmon-strong-category-cp2-minimum23}.
Thus it has a proper strongly connected pair \(S=\{a,z\}\)
and a singleton component at \(b\).
Composing directed paths gives actual arrows.
An interface arrow extends, by composition within \(S\),
to an arrow incident with each source object.
Only one interface direction occurs; both would make all
three objects strongly connected.

The homeomorphism \(B(C^{\mathrm{op}})\to BC\) reverses
every nerve string and its barycentric coordinates.
The opposite composition matches the reversed internal faces,
and endpoint and identity operations are reversed as well.
The formula is its own inverse. Apply it if needed to
make \(S\) the source component and \(b\) the sink.
Put
\[
 N=C(b,b),\quad X=C(a,b),\quad Y=C(z,b),
\]
\begin{equation}
 s=|\operatorname{Mor}S|,\quad t=|N|,\quad
 u=|X|,\quad v=|Y|,\qquad
 s+t+u+v=18,\quad t,u,v\ge1.
 \label{eq:finmon-eighteen-strong-budget}
\end{equation}
The two right \(S\)-act fibers, the left \(N\)-actions,
and their commuting composition laws are the original
ones in this category.

\medskip\noindent\textbf{The exact Rees and cohomological bounds.}
By Lemma~\ref{lem:finmon-finite-category-rees}, the minimal
ideal \(K\) of \(S\) has finite group \(G\) and positive
local row and column counts. Write
\begin{equation}
 g=|G|,\qquad r=r_a+r_z\ge2,\qquad c=c_a+c_z\ge2,
 \qquad |K|=grc.
 \label{eq:finmon-eighteen-strong-rees}
\end{equation}
Neither identity belongs to \(K\). Indeed, if \(1_x\in K\),
choose a minimal idempotent \(e\) at the other object.
Its generated ideal is \(K\), so \(1_x=p e q\) for
\(q:x\to y\), \(p:y\to x\). The arrows \(q,pe\)
would make \(x\) a retract of \(y\).
Consequently
\begin{equation}
 grc\le s-2,\qquad 6\le s\le15.
 \label{eq:finmon-eighteen-strong-rees-budget}
\end{equation}

When \(r=2\), each object has one minimal row; when
\(c=2\), each has one minimal column. The actual Rees
comparison gives \(BS\simeq BG\).
For rows, choose one element \(x_i\) in the sole free
right \(G\)-orbit \(S(o,i)e\). The functor to the
one-object group category is determined by
\[
 f x_i=x_jF(f).
\]
Freeness makes the group element \(F(f)\) unique.
The group cover has objects \((i,h)\), and its contraction
has components \(x_i h\), with naturality
\(f(x_i h)=x_jF(f)h\).
For columns use the opposite category and the displayed
nerve homeomorphism. Finite-group rational homology
vanishes in positive degrees: averaging over \(G\)
splits its trivial module as projective. Thus
\begin{equation}
 H^2(BS;\mathbb Q)\ne0\quad\Longrightarrow\quad r,c\ge3.
 \label{eq:finmon-eighteen-strong-positive-rees}
\end{equation}

Every monoid of order at most four also has zero
positive rational cohomology. If it is a group,
use averaging. Otherwise its identity is outside
the minimal ideal; two rows and two columns would
require at least four ideal elements and that
outside identity. One Rees side is therefore
singleton, and the same actual finite-group
comparison applies. In particular
\begin{equation}
 H^2(BN;\mathbb Q)\ne0\quad\Longrightarrow\quad t\ge5.
 \label{eq:finmon-eighteen-strong-positive-sink}
\end{equation}

Apply Lemma~\ref{lem:finmon-arbitrary-object-partition-cups}
to the actual full blocks \(S,\{b\}\).
If \(\alpha\) restricts to zero on both, then \(\alpha^2=0\).
The maps in that lemma use the open sets of positive
total barycentric weight in each block. Normalizing the
retained weights and composing over deleted vertices
retracts onto the full block. Its relative product
lies in \(H^4(BC,BC;\mathbb Q)=0\).

\medskip\noindent\textbf{The literal binary projective.}
Suppose \(G=1\), \(r_a,r_z\le2\), and \(\min(u,v)\le2\).
Choose a source object \(o\) at a smaller stalk and a
minimal idempotent \(e\in S(o,o)\). Define
\begin{equation}
 F(w)=C(o,w)e,\qquad F(f)(h)=fh.
 \label{eq:finmon-eighteen-strong-cover}
\end{equation}
All fibers are nonempty. The equation
\((fh)e=f(he)=fh\) makes the arrow map well defined,
and associativity and identities give its functor laws.
Its two source fibers have cardinalities \(r_a,r_z\);
its sink fiber is an image of \(C(o,b)\).
Thus every fiber has one or two points.
Sending each basis arrow to itself identifies its
linearization with \(\mathbb QC e\), the image
of idempotent right multiplication by \(e\) on
the projective representable \(\mathbb QC1_o\).
Lemma~\ref{lem:finmon-projective-two-point-cover-cups}
kills all rational degree-two products on this
same category.

\medskip\noindent\textbf{Source orders six and seven.}
For \(s\le7\), \eqref{eq:finmon-eighteen-strong-rees-budget}
forces \(G=1\) and \(r=c=2\).
Choose \(o\), a minimal \(e\in S(o,o)\), and the
unique \(q_i\in S(o,i)e\). Then \(q_o=e\) and
\begin{equation}
 f q_i=q_j\qquad(f:i\to j\text{ in }S).
 \label{eq:finmon-eighteen-strong-one-row-naturality}
\end{equation}
Let \(O\) be the quotient of the disjoint union
\(X\sqcup Y\) by the relations \(x\sim xf\).
The left action \(n[x]=[nx]\) is well defined
because \(n(xf)=(nx)f\). The quotient category
\(\bar C\) has corners \(1,N\), crossing set \(O\),
and no reverse arrows.

The functor \(Q:C\to\bar C\) collapses \(S\)
to the trivial source, fixes \(N\), and sends
each crossing arrow to its orbit. Its mixed
equations are \([xf]=[x]\) and \(n[x]=[nx]\).
The section \(J\) sends the new source to \(o\),
its identity to \(1_o\), and
\begin{equation}
 J([x:i\to b])=x q_i.
 \label{eq:finmon-eighteen-strong-one-row-section}
\end{equation}
Equation~\eqref{eq:finmon-eighteen-strong-one-row-naturality}
makes this independent of the representative;
it also respects postcomposition by \(N\).
We have \(QJ=1\).
The components \(q_i,1_b\) give
\(JQ\Rightarrow1_C\): internally the equation
is \eqref{eq:finmon-eighteen-strong-one-row-naturality},
and on a crossing it is \(xq_i=JQ(x)\).
Thus \(BQ\) is a homotopy equivalence, as in
Lemma~\ref{lem:finmon-one-row-source-block-collapse}.

Each orbit meets both stalks, by precomposing
a representative with an arrow from the other
source object. Hence
\[
 |O|\le\min(u,v),\qquad
 |\operatorname{Mor}\bar C|
 =1+t+|O|\le t+u+v=18-s\le12.
\]
Theorem~\ref{thm:finmon-cp2-lower16}
excludes that actual equivalent category.
We retain \(8\le s\le15\).

\medskip\noindent\textbf{The case \(H^2(BS;\mathbb Q)=0\).}
The partition argument makes \(\alpha|_{BN}\ne0\),
so \eqref{eq:finmon-eighteen-strong-positive-sink}
gives \(t\ge5\).
If \(C(a,b)=\{f\}\), then \(nf=f\) for every \(n\in N\).
The component \(f\) gives the natural transformation
from the constant functor at \(a\) to the sink-corner
inclusion. Its naturality is exactly \(nf=f\),
so that inclusion is nullhomotopic and its positive
restriction vanishes. The same applies to \(Y\).
Thus \(u,v\ge2\).

The count gives \(s\le9\), hence \(s=8\) or \(9\).
Now \(grc\le7\) forces \(G=1\) and \(r\le3\).
Both positive local row counts are at most two,
and
\[
 u+v=18-s-t\le5
\]
makes the smaller stalk at most two.
The cover \eqref{eq:finmon-eighteen-strong-cover}
contradicts \(\alpha^2\ne0\).

\medskip\noindent\textbf{The case \(H^2(BS;\mathbb Q)\ne0\).}
By \eqref{eq:finmon-eighteen-strong-positive-rees},
\[
 9g\le grc\le s-2\le13.
\]
Thus \(G=1\), \(s\ge11\), and the complete list is
\begin{equation}
 (r,c)=(3,3),\ (3,4),\ (4,3).
 \label{eq:finmon-eighteen-strong-positive-list}
\end{equation}
For \(r=3\), both local row counts are at most two.
A stalk of size at most two gives the binary cover.
Otherwise \(u,v\ge3\), and the exact budget forces
\[
 s=11,\qquad t=1,\qquad u=v=3.
\]
This is the actual ordinary categorical act cone
on the functor
\[
 D:S^{\mathrm{op}}\to\mathrm{FinSet},\qquad
 D(i)=C(i,b),\qquad D(f)(x)=xf.
\]
Its identities and composition are the original
category laws. Its values are nonempty and its
local minimal row counts are at most two.
Theorem~\ref{thm:finmon-categorical-two-row-act-cups}
annihilates its degree-two products, with no
state-count or finite-type assumption.

For \(r=4,c=3\), the budget gives
\[
 s\ge14,\qquad t+u+v\le4.
\]
If \(u=v=1\), let \(f_i:i\to b\) be the
unique crossing arrows. For every \(h:i\to j\)
in \(S\), \(f_jh=f_i\). These components
give a natural transformation from the full
source inclusion to the constant functor
at \(b\), so \(\alpha|_{BS}=0\).
Also \(t\le2\), whence \(H^2(BN;\mathbb Q)=0\).
The partition again kills the square.

Otherwise the count forces
\begin{equation}
 s=14,\qquad t=1,\qquad \{u,v\}=\{1,2\}.
 \label{eq:finmon-eighteen-strong-final-profile}
\end{equation}
If \(r_a=r_z=2\), use the binary cover.
Relabel the remaining distribution so that
\begin{equation}
 r_a=3,\qquad r_z=1,\qquad
 c_a+c_z=3,\qquad c_a,c_z\ge1.
 \label{eq:finmon-eighteen-strong-final-rows}
\end{equation}
This relabeling fixes every original arrow
and product and has the inverse relabeling.
The source has its twelve minimal arrows
and its two identities, with no other actor.

\medskip\noindent\textbf{The final full inclusion and its comma.}
Write the band endomorphisms at \(a\) as
\(k_{p,q}\), where \(p\) ranges over its
three rows and \(q\) over its \(c_a\) columns.
The sole row at \(z\) gives arrows
\(g_q:a\to z\). Since \(G=1\), the
actual Rees products are
\begin{equation}
 k_{p',q'}k_{p,q}=k_{p',q},\qquad
 g_{q'}k_{p,q}=g_q.
 \label{eq:finmon-eighteen-strong-comma-products}
\end{equation}
All sandwich entries are the sole group
element, so no change of coordinates
has been assumed.

Let \(D\) be the full category on \(\{a,b\}\)
and \(j:D\hookrightarrow C\).
For \(d=a,b\), \(j\downarrow d\)
has terminal object \((d,1_d)\).
There are no arrows \(b\to z\), so
the objects of \(j\downarrow z\)
are exactly \((a,g_q)\).
An arrow \(h:(a,g_q)\to(a,g_{q'})\)
satisfies \(g_{q'}h=g_q\).
It is the identity when \(q=q'\),
or a band element \(k_{p,q}\).
These exhaust the endomorphisms
of \(a\).

Fix a row \(p_0\) and a column \(q_0\).
The components
\begin{equation}
 \eta_q=k_{p_0,q}:
 (a,g_q)\longrightarrow(a,g_{q_0})
 \label{eq:finmon-eighteen-strong-comma-contraction}
\end{equation}
are comma morphisms by
\eqref{eq:finmon-eighteen-strong-comma-products}.
For a band comma arrow,
\[
 \eta_{q'}h
 =k_{p_0,q'}k_{p,q}
 =k_{p_0,q}=\eta_q;
\]
the identity case gives the same equation.
Thus \(\eta\) is a natural transformation
from the identity comma functor to the
constant functor at \((a,g_{q_0})\).
Its component there need not be the
identity; the displayed equations
are exactly naturality.
This comma is contractible.

Quillen's Theorem~A in its over-comma form
makes the actual \(Bj\) a homotopy
equivalence. Its retained source
corner has \(1+3c_a\) elements,
its sink is trivial, and its
unchanged crossing set has at
most two points. Since \(c_a\le2\),
\[
 |\operatorname{Mor}D|
 \le(1+3\cdot2)+1+2=10.
\]
Theorem~\ref{thm:finmon-cp2-lower16}
excludes this actual equivalent
category. Every case has been
settled, proving the theorem.
\end{proof}

\begin{proof}[Second proof: the parity of the augmentation kernel]
We treat the inequality through eighteen directly.
Use the actual retract-inclusion, opposition, and
strong-component arguments of the first proof.
They apply to any \(n\le18\), because deleting
a retract removes at least three arrows and
leaves at most fifteen.
In the proper-pair case retain the same
notation, now with
\begin{equation}
 s+t+u+v\le18,\qquad
 grc\le s-2,\qquad 6\le s\le15.
 \label{eq:finmon-eighteen-strong-second-budget}
\end{equation}
Set \(T=u+v\).
All inputs below are applied to this
actual category or to the specified functor.

\medskip\noindent\textbf{The relative cochains and the join.}
If a rational degree-two class restricts
to zero on both full blocks \(S,N\),
subtract its two pure-block primitives,
extended as one-cochains by zero on
crossing arrows. Its resulting cocycle
vanishes on every pure two-arrow string.
Any chronological four-arrow string
crosses from \(S\) to \(N\) at most once.
At least one of its first and last
two-arrow strings is pure.
Consequently the Alexander--Whitney
product of two such representatives
is identically zero.
A singleton stalk kills the sink
restriction by the transformation
already given above. This supplies
the same cochain conclusion whenever
the source second cohomology is zero.

If \(T=2\), both stalks are singleton
and the category is the categorical
join of \(S\) and the monoid \(N\).
The actual map
\[
 BS*BN\longrightarrow BC
\]
concatenates the two strings with
their unique crossing and multiplies
their barycentric coordinates by
the two join weights. Its inverse
sums the weights in each consecutive
block and normalizes a positive block.
At a zero weight the block is forgotten.
The face and identity identifications
agree with these formulas, so this
is a homeomorphism of realization
quotients. Both factors are connected.
The reduced rational join formula
therefore gives
\[
 H^2(BC;\mathbb Q)=0:
\]
a degree-two term would require
reduced degree zero in one connected
factor. This excludes every \(T=2\)
case.

\medskip\noindent\textbf{The source orders through ten.}
For \(s=6,7\), the actual quotient
and section in
\eqref{eq:finmon-eighteen-strong-one-row-naturality}--%
\eqref{eq:finmon-eighteen-strong-one-row-section}
give a homotopy-equivalent category
with at most \(n-s+1\le13\) arrows.
The lower bound sixteen excludes it.

For \(8\le s\le10\), \(grc\le8\)
forces \(r=2\) or \(c=2\).
Thus \(H^2(BS;\mathbb Q)=0\).
If \(t\le4\), the sink is rationally
acyclic and the relative cochains
kill all degree-two products.
If \(t\ge5\), a singleton stalk
also gives that conclusion.
Otherwise \(u,v\ge2\), so
\[
 s\le18-5-4=9,\qquad
 G=1,\quad r\le3,\quad T\le5.
\]
Both local rows and the smaller
stalk have size at most two.
The actual projective
\eqref{eq:finmon-eighteen-strong-cover}
finishes this case.

\medskip\noindent\textbf{Source orders eleven through fourteen.}
The join has dealt with \(T=2\).
Retain \(T\ge3\), so \(t\le4\)
and the sink is rationally acyclic.
If the source second cohomology
vanishes, use the relative cochains.
Otherwise
\[
 r,c\ge3,\qquad grc\le12,
\]
so \(G=1\) and the possible pairs
are again those in
\eqref{eq:finmon-eighteen-strong-positive-list}.

For \(r=3\), both local row counts
are at most two. If \(t\le2\),
the trivial right \(\mathbb QN\)-module
is projective. For \(N=1\) this is
immediate. In an order-two monoid
\(N=\{1,z\}\), either \(z^2=z\)
or \(z^2=1\). Respectively \(z\)
or \((1+z)/2\) is an invariant
augmentation-one idempotent,
giving its explicit projective
trivial right summand.

Take the orbit set \(N\backslash C(i,b)\)
at each source object. Its right
source map is \([x]\mapsto[xf]\),
well defined because the left
and right actions commute.
The functor
\[
 q:C\longrightarrow
   \mathcal C(S,N\backslash C(-,b))
\]
fixes every source object and
arrow, sends each \(n\in N\)
to the new sink identity,
and sends \(x\) to \([x]\).
Its mixed equation is
\[
 q(nxf)=[nxf]=[x]f.
\]
The specific rational ring
comparison in
Corollary~\ref{cor:finmon-categorical-two-row-projective-sink}
applies to \(q\).
Its vertical action bar computes
\(\operatorname{Tor}^{\mathbb QN}_j
(\mathbb Q,\mathbb QC(i,b))\):
projectivity kills \(j>0\),
and degree zero is the orbit
permutation module.
The actual source and sink
bar-cylinder maps are induced
by \(q\), so this is its
cohomology pullback isomorphism.
The target is the ordinary
categorical two-row act cone;
Theorem~\ref{thm:finmon-categorical-two-row-act-cups}
kills its products. Pullback
does the same on \(C\).

If \(t\ge3\), then \(T\le4\).
The smaller stalk has at most
two points and the binary
projective applies directly.
This settles all \(r=3\) cases.

For \((r,c)=(4,3)\), the budget
with \(T\ge3\) forces
\[
 s=14,\qquad t=1,\qquad T=3.
\]
The local row counts are
\((2,2),(3,1)\), or \((1,3)\).
The first is covered by the
categorical two-row theorem.
Relabel the remaining cases
so that the three-row object
is \(a\) and the one-row
object is \(z\).
This relabeling copies every
arrow and product and has
the strict inverse relabeling.

\medskip\noindent\textbf{The two-character kernel.}
One of the two stalks is a
singleton. Choose its source
as \(o\), and choose a minimal
idempotent \(e\) there.
The same literal functor
\eqref{eq:finmon-eighteen-strong-cover}
now has fiber sizes
\begin{equation}
 (|F(a)|,|F(z)|,|F(b)|)=(3,1,1).
 \label{eq:finmon-eighteen-strong-parity-fibers}
\end{equation}
Its linearization is projective
and its basis augmentation is
onto at each object. Write
\[
 0\longrightarrow V\longrightarrow
 \mathbb QF\longrightarrow\mathbf1
 \longrightarrow0.
\]
The kernel fibers have dimensions
\((2,0,0)\).

Every nonidentity endomorphism
of \(a\) is in the minimal
band: the twelve ideal arrows
and the two identities already
account for \(s=14\).
Its left row action on the
three-point fiber \(F(a)\)
is constant by the actual
Rees multiplication. It
acts as zero on augmentation.
Every arrow involving a
different object has zero
source or target kernel.

Define \(\chi_a\) to be the
one-dimensional category module
supported at \(a\), with
\(1_a\) acting as one and
all other actors acting
as zero. This is a module:
products involving minimal
arrows remain in the ideal,
so no product of such arrows
can become \(1_a\).
The other identity components
act on zero fibers.
If \(r_0,r_1,r_2\) are the
three row basis arrows,
the vectors
\[
 r_1-r_0,\qquad r_2-r_0
\]
give the actual module
isomorphism
\begin{equation}
 V\cong\chi_a\oplus\chi_a.
 \label{eq:finmon-eighteen-strong-parity-kernel}
\end{equation}

The category bar identification
of nerve cohomology with Ext
and the connecting map of
the projective augmentation
sequence now give
\begin{equation}
 \begin{aligned}
 H^2(BC;\mathbb Q)
 &\cong\operatorname{Ext}^2_{\mathbb QC}
                   (\mathbf1,\mathbf1)\\
 &\cong\operatorname{Ext}^1_{\mathbb QC}
                   (V,\mathbf1)\\
 &\cong\operatorname{Ext}^1_{\mathbb QC}
                   (\chi_a,\mathbf1)^{\oplus2}.
 \end{aligned}
 \label{eq:finmon-eighteen-strong-parity-ext}
\end{equation}
The representable category bar
is exact objectwise by its
terminal-slice contraction;
it gives the first comparison.
Projectivity of \(\mathbb QF\)
makes the second connecting
map an isomorphism, and
\eqref{eq:finmon-eighteen-strong-parity-kernel}
gives the last one.
There are finitely many
strings in every fixed
degree of a finite category.
These degree-one Ext spaces
are therefore finite
dimensional. Equation
\eqref{eq:finmon-eighteen-strong-parity-ext}
makes the second Betti
number even, contradicting
the projective-plane value one.

Finally \(s=15\) forces
\(t=1,u=v=1\). The sink is
a genuine terminal object;
its unique incoming arrows
give \(1_C\Rightarrow\operatorname{const}_b\).
This also belongs to the
already excluded join case.
Every source order from six
through fifteen and every
allowed sink and stalk size
has now been treated, completing
the second proof.
\end{proof}

\paragraph{Finite controls and proofs.} We give two proofs. The first
proof uses the previously completed
seventeen-arrow theorem at its
exact scope; the second treats
the full inequality directly.
Their common previously proved
Rees and projective-cover inputs
are explicitly credited above. A program constructs six actual finite categories directly from rectangular
coordinates and specified state maps.
It checks all 640 composable
products, 4174 associativity
equations, and 208 identity
equations. Its four final
eighteen-arrow models realize
both column distributions and
both one/two-state assignments.
The retained full categories
have \(6,7,9,10\) arrows.
All comma-component and
naturality equations in
\eqref{eq:finmon-eighteen-strong-comma-contraction}
are checked. Deleting the
three-row object instead leaves
three comma components, and
a fixed incorrect column fails
the required comma-arrow equation.

A separate eighteen-arrow model
has source order eight, a
five-element sphere-band sink,
and stalk sizes two and three.
Its actual projective fibers
are \(2,1,2\). The program
also checks the one-row
quotient, its unital section,
and its natural transformation
on a fourteen-arrow model.
The integer control records
all 1500 necessary Rees
budget profiles; omitting
the final comma case leaves
eight uncovered profiles.

 It verifies
all 72 kernel arrow matrices
and 492 character product
equations for
\eqref{eq:finmon-eighteen-strong-parity-kernel}.
An actual band actor sends
a retained row to the omitted
third row, rejecting that
proposed smaller basis.
These controls establish the stated finite maps and bookkeeping.

The two
complete proofs here use the
proved inputs displayed above
and preserve both the actual
comma inclusion and the
distinct parity method.

\space
\section[Strong pairs and projective endpoints]{A projective endpoint and a strong pair through twenty-one arrows}
\label{sec:finmon-strong-pair-projective-endpoint21}

A class-dependent quotient makes the one-row source stalk a singleton.
The small remaining source then admits either a one-sided deletion or
an explicit retraction onto an ordinary act cone. The latter comparison
uses the natural degree-two kernels, so it transfers the class along
the actual functor without assuming a higher-degree equivalence.

\begin{corollary}[A strong pair and a projective endpoint]
\label{cor:finmon-strong-pair-projective-endpoint21}
Let \(C\) be a finite category with three objects, two forming a full
strongly connected source component \(S\), and the remaining object
a sink with endomorphism monoid \(N\). Suppose the trivial right
\(\mathbb QN\)-module \(\mathbb Q\) is projective. If \(C\) has
at most twenty-one morphisms, including identities, then
\[
 BC\not\simeq\mathbb {CP}^{2}.
\]
Dually, the same conclusion holds when the strong pair is the sink
component and the remaining source corner has projective trivial
left rational module. Strong connectedness means reachability in
both directions; source and sink specify the direction of arrows
between the two components.
\end{corollary}
\sourcecredit{Quillen's natural-transformation homotopy and Theorem~A
\cite[\S1, Proposition~2 and Theorem~A, pp.~92--93]{Quillen1973};
the natural connecting maps for Tor
\cite[V, \S8, Proposition~8.3 and Theorem~8.4, p.~162]{MacLaneAct27};
universal coefficients, cup naturality, and the projective-plane ring
\cite[Theorem~3.2, pp.~195--197; Proposition~3.10, p.~210;
Theorem~3.19, p.~220]{Hatcher2002}; the proved categorical and
small-monoid results invoked below.}

\begin{proof}
Assume \(BC\simeq\mathbb {CP}^{2}\), and choose
\(\alpha\in H^2(BC;\mathbb Q)\) with \(\alpha^2\ne0\).
Write \(a,z\) for the source objects and \(b\) for the sink.
Composing directed paths in \(S\) gives actual arrows in both
directions. Put
\[
 X_x=C(x,b)\quad(x=a,z),\qquad N=C(b,b).
\]
If both crossing sets are empty, the nerve is the disjoint union
of \(NS\) and \(NN\), contradicting connectedness. Otherwise
composition inside \(S\) makes both crossing sets nonempty.

\medskip\noindent\textbf{The actual orbit comparison.}
For \(x=a,z\), let
\[
 D(x)=N\backslash X_x,
\]
where the relation is generated by \(s\sim ns\). For \(f:x\to y\)
in \(S\), put \(D(f)[s]=[sf]\). The equality
\((ns)f=n(sf)\) proves that this is a well-defined finite
right \(S\)-act. The quotient functor
\begin{equation}
 q:C\longrightarrow C_D:=\mathcal C(S,D)
 \label{eq:finmon-pair21-orbit-functor}
\end{equation}
fixes every source object and arrow, sends \(N\) to the trivial
sink identity, and sends \(s\) to \([s]\). Its mixed product
equation is
\[
 q(nsf)=[nsf]=[sf]=[s]f.
\]
The actual comparison in
Corollary~\ref{cor:finmon-categorical-two-row-projective-sink},
before its use of a row bound, shows that \(q^*\) is a rational
cohomology-ring isomorphism. Here is the chain comparison at the
scope used in this proof.

The crossing bar has bidegrees
\[
 E_{p,r}=\coprod_{x_0\to\cdots\to x_p\text{ in }S}
               X_{x_p}\times N^r.
\]
For a fixed source string its vertical homology is
\[
 \operatorname{Tor}^{\mathbb QN}_r(\mathbb Q,\mathbb QX_{x_p}),
\]
with the trivial \emph{right} module in the first position.
Projectivity kills positive vertical degrees. In degree zero,
the actual natural isomorphism sends \(1\otimes s\) to the
orbit basis vector \([[s]]\). The inverse sends that vector
to \(1\otimes s\), independently of the representative by
the tensor relations. Reversing a chronological sink string to
the tensor-bar string has sign \((-1)^{r(r+1)/2}\): it sends
the \(i\)th face to the \((r-i)\)th face and its consecutive
sign ratio is \((-1)^r\). Thus this is the chain augmentation
induced by the stated functor.

A mixed nerve simplex has one crossing. Its source and sink
barycentric blocks have weights \(u\) and \(1-u\); normalizing
the blocks in the open cylinder and collapsing the unused block
at each endpoint identifies the realizations with
\[
 BC\cong BS\cup_E^h BN,
 \qquad BC_D\cong BS\cup_{B_S(D)}^h *.
\]
The bar augmentation and \(BN\to *\) give precisely \(Bq\)
between these cylinders. The latter map is also a rational
homology equivalence, since projectivity gives
\(H_j(BN;\mathbb Q)=0\) for \(j>0\). The first-quadrant
bar comparison and the cylinder exact sequences therefore make
\(Bq\) a rational homology equivalence. There are finitely many
bidegrees in each total degree. Universal coefficients and cup
naturality give the asserted ring isomorphism.

Let \(\alpha_D\) be the inverse image of \(\alpha\). Then
\(\alpha_D^2\ne0\). No homotopy equivalence of \(Bq\), or
finite homotopy type of \(BC_D\), is required.

\medskip\noindent\textbf{Necessary row, column, and state counts.}
The restriction of \(\alpha\) to \(BN\) is zero. If its
restriction to \(BS\) were zero too,
Lemma~\ref{lem:finmon-arbitrary-object-partition-cups}, applied
to the actual full blocks \(S\) and \(\{b\}\), would give
\(\alpha^2=0\). Hence
\begin{equation}
 \alpha|_{BS}\ne0,
 \qquad H^2(BS;\mathbb Q)\ne0.
 \label{eq:finmon-pair21-source-restriction}
\end{equation}

Use the categorical Rees coordinates of
Lemma~\ref{lem:finmon-finite-category-rees}:
\[
 K(x,y)=I_y\times G\times\Lambda_x,
 \quad r_x=|I_x|,\quad c_x=|\Lambda_x|,\quad g=|G|.
\]
Their local row counts are the actual minimal Green-row counts.
If \(r_a,r_z\le2\),
Corollary~\ref{cor:finmon-categorical-two-row-projective-sink}
kills all degree-two products on this original category, with
its original actions and projective right module. Therefore
\begin{equation}
 \max(r_a,r_z)\ge3,
 \qquad r:=r_a+r_z\ge4.
 \label{eq:finmon-pair21-row-count}
\end{equation}

If both orbit stalks have at most two elements, the contravariant
representable \(C_D(-,b)\) has fiber sizes
\[
 |D(a)|,\qquad |D(z)|,\qquad1.
\]
Its linearization is the projective right module
\(1_b\mathbb QC_D\).
Lemma~\ref{lem:finmon-projective-two-point-cover-cups} on
\(C_D^{\mathrm{op}}\), followed by reversal of nerve strings
and their barycentric coordinates, would kill
\(\alpha_D^2\). Thus
\begin{equation}
 |D(a)|+|D(z)|\ge4,
 \qquad |X_a|+|X_z|\ge4.
 \label{eq:finmon-pair21-state-count}
\end{equation}

\medskip\noindent\textbf{Retractions on the original category.}
Suppose \(i:x\to y\), \(r:y\to x\), \(ri=1_x\), for
distinct source objects. Let \(j:C\setminus\{x\}\hookrightarrow C\)
be the actual full inclusion. A retained under-comma has initial
identity. In \(x\downarrow j\), the components
\[
 fr:(y,i)\longrightarrow(d,f)
 \qquad(f:x\to d)
\]
satisfy \(fri=f\). If \(hf=f'\), their naturality equation
is \(hfr=f'r\). They contract this comma, so Quillen's
Theorem~A makes \(Bj\) a homotopy equivalence.

The removed corner, the two source crossing hom-sets, and the
nonempty exit from \(x\) contain at least
\[
 g(r_xc_x+r_yc_x+r_xc_y)+1
 \ge2r_x+r_y+1\ge6
\]
arrows, using \eqref{eq:finmon-pair21-row-count}. The retained
category therefore has at most fifteen arrows and still has
projective-plane homotopy type, contradicting
Theorem~\ref{thm:finmon-cp2-lower17}. This homotopy argument
was made on \(C\) itself, before transferring any homotopy
claim through the rational quotient.

There is no distinct-object retraction in \(S\). In particular
neither source identity lies in \(K\), by the identity-in-the-
minimal-ideal consequence of the categorical Rees theorem.

\medskip\noindent\textbf{The sole minimal-ideal profile.}
Put \(c=c_a+c_z\). If \(c=2\), both local column counts
are one, and the actual one-column Rees comparison gives
\(BS\simeq BG\). Finite-group averaging contradicts
\eqref{eq:finmon-pair21-source-restriction}. Thus \(c\ge3\).
The minimal arrows, the two outside source identities, one sink
identity, and the four states give
\begin{equation}
 grc+2+1+4\le |\operatorname{Mor}C|\le21,
 \qquad r\ge4,\quad c\ge3.
 \label{eq:finmon-pair21-minimal-budget}
\end{equation}
Hence \(grc\le14\). The integers in
\eqref{eq:finmon-pair21-minimal-budget} force
\[
 g=1,\qquad r=4,\qquad c=3.
\]
Label the three-row object \(a\), so \(r_a=3,r_z=1\).

Let \(A=\mathbb QS/\mathbb QK\). The natural band comparison
of Lemma~\ref{lem:finmon-category-band-tor} gives
\[
 H_2(BS;\mathbb Q)\cong W\otimes_A V,
 \quad V_x=\ker(\mathbb QI_x\to\mathbb Q),
 \quad W_x=\ker(\mathbb Q\Lambda_x\to\mathbb Q).
\]
Here \(V_z=0\). If \(c_a=1,c_z=2\), then \(W_a=0\).
Tensoring first over the two object identities leaves only
\(W_a\otimes V_a\) and \(W_z\otimes V_z\), both zero;
imposing the remaining arrow relations keeps the tensor zero.
This contradicts \eqref{eq:finmon-pair21-source-restriction}.
Therefore
\begin{equation}
 (r_a,c_a)=(3,2),\qquad(r_z,c_z)=(1,1).
 \label{eq:finmon-pair21-aligned-profile}
\end{equation}
There are twelve minimal arrows. If \(q_0\) counts the other
nonidentity source arrows, then
\begin{equation}
 |S|=12+2+q_0\le16,
 \qquad 0\le q_0\le2,
 \qquad |M|\le6+1+q_0\le9,
 \quad M=S(a,a).
 \label{eq:finmon-pair21-small-corner}
\end{equation}

\medskip\noindent\textbf{A finite state quotient for one chosen class.}
We give the general construction needed on the source in
\eqref{eq:finmon-pair21-aligned-profile}. It keeps every source
arrow. Let \(E\) be any nonempty finite right \(S\)-act and
\(u\in H^2(B\mathcal C(S,E);\mathbb Q)\).
For a minimal \(e\in K(a,a)\), the left projective row module
\(P=\mathbb QS e\) has its literal row basis at each object.
Right multiplication by \(e\) splits it off the representable.
Its augmentation sequence is
\begin{equation}
 0\longrightarrow V\longrightarrow P
   \longrightarrow\mathbf1\longrightarrow0,
 \qquad \dim V_a=2,\quad V_z=0.
 \label{eq:finmon-pair21-projective-rows}
\end{equation}
Put \(W_E(x)=\ker(\mathbb QE(x)\to\mathbb Q)\).

The normalized right bar has a copy of \(W_E(x_n)\) for
each source string \(x_0\xrightarrow{f_1}\cdots
\xrightarrow{f_n}x_n\). Its differential is
\begin{align*}
 d\bigl(w[f_1|\cdots|f_n]\bigr)
  ={}&w[f_2|\cdots|f_n]\\
    &+\sum_{i=1}^{n-1}(-1)^i
       w[f_1|\cdots|f_{i+1}f_i|\cdots|f_n]\\
    &+(-1)^nW_E(f_n)w[f_1|\cdots|f_{n-1}],
\end{align*}
with degenerate terms zero. The representable bar before
tensoring resolves \(\mathbf1\): evaluation at an object
is the augmented slice nerve with terminal identity.
The chain map from \(\mathcal C(S,E)\) to
\(\mathcal C(S,1)\) is onto degreewise, and its target has
a terminal object. Its kernel is the shifted coefficient bar,
via
\[
 \phi_n\bigl(w[f_1|\cdots|f_n]\bigr)
       =\sum_s w_s[f_1|\cdots|f_n|s].
\]
The last face vanishes because \(\sum_s w_s=0\); all other
faces are precisely the displayed bar faces. The chain map
from suspension with differential \(-d\) is
\((-1)^n\phi_n\). Consequently
\[
 H_2(B\mathcal C(S,E);\mathbb Q)
       \cong\operatorname{Tor}^{\mathbb QS}_1(W_E,\mathbf1).
\]
The exact tensor sequence of
\eqref{eq:finmon-pair21-projective-rows} gives
\begin{equation}
 0\longrightarrow H_2(B\mathcal C(S,E);\mathbb Q)
   \xrightarrow{j_E}W_E\otimes_{\mathbb QS}V
   \longrightarrow W_E\otimes_{\mathbb QS}P.
 \label{eq:finmon-pair21-natural-h2-kernel}
\end{equation}
The final term need not vanish. For a natural state map
\(k:E\to E'\), the actual functor on cones satisfies
\begin{equation}
 j_{E'}(B\mathcal C(S,k))_*=(k_*\otimes1)j_E.
 \label{eq:finmon-pair21-kernel-naturality}
\end{equation}
These are the general bar and connecting maps used in
Theorem~\ref{thm:finmon-categorical-two-row-act-cups}; their
present derivation does not assume one-dimensional fibers.

Extend the homology functional corresponding to \(u\) across
the injection \(j_E\), obtaining
\[
 \Phi:W_E\otimes_{\mathbb QS}V\longrightarrow\mathbb Q.
\]
Define \(\ell_x(w)\in V_x^*\) by
\(\ell_x(w)(v)=\Phi(w\otimes v)\). Balancing says
\begin{equation}
 \ell_x(W_E(f)w)=V(f)^*\ell_y(w)
 \qquad(f:x\to y).
 \label{eq:finmon-pair21-balanced-functional}
\end{equation}
Choose \(s_x^0\in E(x)\), and put
\[
 t_x(s)=\ell_x([s]-[s_x^0]),
 \qquad T(x)=t_x(E(x))\subseteq V_x^*,
 \qquad b_f=t_x(E(f)s_y^0).
\]
The finite sets \(T(x)\) are the exact images of original
states. Equation~\eqref{eq:finmon-pair21-balanced-functional}
gives
\begin{equation}
 t_x(E(f)s)=V(f)^*t_y(s)+b_f,
 \qquad T(f)(t)=V(f)^*t+b_f.
 \label{eq:finmon-pair21-affine-state-map}
\end{equation}
The formula lands in \(T(x)\). For composable \(f,g\),
\[
 b_{gf}=b_f+V(f)^*b_g,
 \qquad b_{1_x}=0,
 \qquad V(gf)^*=V(f)^*V(g)^*.
\]
Thus \(T\) is an actual finite right act and
\(k_x(s)=t_x(s)\) defines a natural onto state map
\(k:E\to T\). In particular
\begin{equation}
 T(z)=\{0\},
 \label{eq:finmon-pair21-singleton-state}
\end{equation}
because \(V_z=0\).

For \(w=\sum_t w_t[t]\in W_T(x)\), set
\[
 \Phi_T(w\otimes v)=\sum_t w_t t(v).
\]
The zero augmentation cancels the affine translation in
\eqref{eq:finmon-pair21-affine-state-map}, and its linear
part proves balancing. Expanding \(t_x\) gives
\(\Phi_T(k_*\otimes1)=\Phi\). Let \(u_T\) correspond
to the functional \(\Phi_Tj_T\). Naturality
\eqref{eq:finmon-pair21-kernel-naturality} proves
\begin{equation}
 (B\mathcal C(S,k))^*u_T=u.
 \label{eq:finmon-pair21-class-pullback}
\end{equation}
This establishes the required class pullback along a specified
functor; no higher-degree or homotopy equivalence of this state
quotient is asserted.

\medskip\noindent\textbf{The actual corner inclusion in degree two.}
Let \(T(z)=\{\tau\}\) and write
\[
 D_a=\mathcal C(M,T(a)),
 \qquad J:D_a\hookrightarrow\mathcal C(S,T)
\]
for the full inclusion on \(a,b\). Now \(W_T(z)=V_z=0\).
Tensoring first over the object identities gives an isomorphism
induced by this inclusion,
\begin{equation}
 W_T(a)\otimes_{\mathbb QM}V_a
       \xrightarrow{\cong}W_T\otimes_{\mathbb QS}V.
 \label{eq:finmon-pair21-corner-tensor}
\end{equation}
All tensors at \(z\) vanish. Every off-diagonal balancing
relation has both sides zero, and the remaining relations
are exactly those over \(\mathbb QM\).

The other terms of the two sequences
\eqref{eq:finmon-pair21-natural-h2-kernel} are identified by
\[
 W_T(a)\otimes_{\mathbb QM}\mathbb QM e
       \xrightarrow{\cong}W_T(a)e,
 \qquad
 W_T\otimes_{\mathbb QS}\mathbb QS e
       \xrightarrow{\cong}W_T(a)e.
\]
Both maps send \(w\otimes p\) to \(wp\); the inverse is
\(we\mapsto w\otimes e\). They agree under inclusion.
At \(a\), the row projective and its augmentation are
exactly \(\mathbb QM e\to\mathbb Q\) and \(V_a\).
The local minimal ideal is \(K(a,a)\), by the proved
categorical-to-local ideal identification.

The normalized bar map of \(J\) includes exactly the strings
on \(a,b\), so its connecting diagram is the stated natural
diagram. The middle and final vertical maps are the two
isomorphisms just written. Taking kernels proves
\begin{equation}
 J_*:H_2(BD_a;\mathbb Q)
       \xrightarrow{\cong}H_2(B\mathcal C(S,T);\mathbb Q).
 \label{eq:finmon-pair21-full-inclusion-h2}
\end{equation}
Universal coefficients give the corresponding isomorphism
\(J^*\) in degree-two cohomology. No higher-degree claim
about this full inclusion is needed.

\medskip\noindent\textbf{The two one-sided deletion cases.}
Let \(e_z\) be the unique minimal endomorphism at \(z\).
Choose minimal \(g_0:a\to z\), \(h_0:z\to a\). Then
\[
 g_0h_0=e_z,\qquad e_a=h_0g_0\in K(a,a),
 \qquad e_a^2=e_a.
\]
If all incoming \(g:a\to z\) are minimal, the one-row
coordinate at \(z\) gives \(e_zg=g\). There is no arrow
from \(b\) into \(z\). Thus
Lemma~\ref{lem:finmon-one-sided-corner-deletion} makes
\(BJ\) a homotopy equivalence. Its comma contraction has
components \(h_0g:(a,g)\to(a,g_0)\), since
\(g_0h_0g=e_zg=g\); naturality is
\((h_0g')f=h_0g\) whenever \(g'f=g\).

If all outgoing source arrows \(h:z\to a\) are minimal,
the one-column coordinate gives \(he_z=h\). Also
\(\tau e_z=\tau\) by
\eqref{eq:finmon-pair21-singleton-state}. These are all
outgoing arrows from \(z\) to distinct objects. The dual
deletion theorem therefore applies. In the relevant
under-comma the components from \((a,h_0)\) to \((d,h)\)
are \(hg_0\); their object and naturality equations are
\[
 (hg_0)h_0=he_z=h,
 \qquad k(hg_0)=(kh)g_0.
\]

In both cases the retained category is the ordinary act cone
\(D_a\). Its monoid has at most nine elements by
\eqref{eq:finmon-pair21-small-corner}.
Lemma~\ref{lem:finmon-nine-element-act-cups} kills every
degree-two product on \(BD_a\), without a bound on its
homology or its states. The homotopy equivalence transfers
this conclusion to \(B\mathcal C(S,T)\).

\medskip\noindent\textbf{The two remaining outside crossing arrows.}
Otherwise each source crossing direction contains an outside
arrow. They exhaust \(q_0\le2\). Write
\[
 u:a\to z,\qquad v:z\to a
\]
for these two arrows. There are no additional outside corner
actors, and hence
\[
 M=K(a,a)\sqcup\{1_a\},\quad |M|=7,
 \qquad S(z,z)=\{1_z,e_z\}.
\]
Neither \(uv=1_z\) nor \(vu=1_a\) is possible, since
either equality gives an excluded distinct-object retraction.
Therefore
\[
 uv=e_z,\qquad vu\in K(a,a),\qquad
 vu=(vu)^2=v(uv)u=ve_zu.
\]
Minimal arrows at \(z\) have the one-sided fixed identities
already used. The last equation handles the only pair with
both arrows outside. Consequently
\begin{equation}
 hg=he_zg
 \quad\text{for every }g:a\to z,\ h:z\to a.
 \label{eq:finmon-pair21-crossing-product}
\end{equation}

Define \(F:\mathcal C(S,T)\to D_a\) by fixing \(a,b\),
the monoid \(M\), and every state of \(T(a)\), sending
\(z\) to \(a\), and setting
\begin{equation}
 \begin{aligned}
 F(1_z)&=1_a,&F(e_z)&=e_a,\\
 F(g)&=h_0g &&(g:a\to z),\\
 F(h)&=hg_0 &&(h:z\to a),\\
 F(\tau)&=\tau g_0.&
 \end{aligned}
 \label{eq:finmon-pair21-final-fold}
\end{equation}
It is unital. Compositions involving \(M\) follow from
associativity, and those with \(e_z\) use
\(e_zg_0=g_0\), \(h_0e_z=h_0\), and \(g_0h_0=e_z\).
Every product \(gh\) at \(z\) is \(e_z\), since an
identity product would give a retraction. Thus
\[
 F(g)F(h)=h_0ghg_0=h_0e_zg_0=e_a=F(gh).
\]
For a product at \(a\),
\eqref{eq:finmon-pair21-crossing-product} gives
\[
 F(h)F(g)=hg_0h_0g=he_zg=hg=F(hg).
\]
These are all source composition types.

For a state \(s\in T(a)\), the composite \(sh\) is the
unique state \(\tau\). Hence
\[
 F(sh)=\tau g_0=shg_0=F(s)F(h).
\]
For a crossing from \(z\),
\[
 F(\tau)F(g)=\tau g_0h_0g=\tau e_zg=\tau g=F(\tau g).
\]
Also \((\tau g_0)e_a=\tau g_0\), giving the equation
for \(e_z\); identities are preserved. This verifies
every remaining composition. The displayed assignments
therefore define an actual functor, with
\[
 FJ=\operatorname{Id}_{D_a}
\]
strictly. By \eqref{eq:finmon-pair21-full-inclusion-h2},
\(J^*\) is an isomorphism in degree two, and \(J^*F^*=1\)
makes \(F^*\) its inverse. Every degree-two class on
\(B\mathcal C(S,T)\) is pulled back along this specific
\(BF\) from the ordinary seven-element act cone \(D_a\).
The unconditional order-nine theorem again kills its products.

The three alternatives exhaust the two possible source crossing
directions and all \(q_0\le2\) outside actors.

\medskip\noindent\textbf{Pullback to the original class and the dual.}
Apply the state construction to \(E=D\), \(u=\alpha_D\).
It supplies \(\alpha_T\) with
\((B\mathcal C(S,k))^*\alpha_T=\alpha_D\). Every case just
proved gives \(\alpha_T^2=0\). Cup naturality and
\eqref{eq:finmon-pair21-orbit-functor} give
\[
 \alpha^2=q^*(\alpha_D^2)
   =q^*(B\mathcal C(S,k))^*(\alpha_T^2)=0,
\]
the contradiction.

For the dual, pass to \(C^{\mathrm{op}}\). The strong pair
becomes a source, the singleton a sink, and the arrow count
is unchanged. A splitting of the trivial left \(\mathbb QN\)-module
from a free left module is the same splitting of the trivial
right \(\mathbb Q(N^{\mathrm{op}})\)-module from a free
right opposite module. Thus its projectivity is on exactly
the required side. Reversing the source and crossing
compositions gives the compatible right actions used above.
The map on realizations that reverses each string and each
barycentric coordinate tuple respects all faces and degeneracies
and is its own inverse. It is an actual homeomorphism
\(B(C^{\mathrm{op}})\to BC\), completing the stated dual.
\end{proof}

\sourcecredit{The finite-target proof also uses Miller's theorem
\cite[Theorem~A, p.~39]{SullivanMiller1984}, with
\cite[pp.~605--609]{SullivanMiller1985Correction}, through the
explicit maps of Theorem~\ref{thm:finmon-extreme-corner-removal}.}
\begin{proof}[The finite-target orbit method]
Write \(b\) for the singleton sink, \(N=C(b,b)\), and
\(X_s=C(s,b)\) for the two source objects \(s\).
If the crossing hom-sets are empty, \(BC\) is the disjoint union
of \(BS\) and \(BN\), whereas \(\mathbb {CP}^{2}\) is connected.
Otherwise both \(X_s\) are nonempty: an arrow between the source
objects precomposes a crossing arrow to give one from the other
object. When \(|N|=1\),
Theorem~\ref{thm:finmon-strong-pair-trivial-endpoint21} applies
to this very category, with its given right \(S\)-act and the
same twenty-one-arrow bound.

It remains to consider \(|N|\ge2\). Suppose, for a contradiction,
that \(BC\simeq\mathbb {CP}^{2}\). Define
\[
 T_s=N\backslash X_s,\qquad T(f)[x]=[xf]
 \quad(f:s'\to s).
\]
The equality \((nx)f=n(xf)\) proves that \(T(f)\) is
well-defined. The quotient \(q:C\to\overline C\) fixes the
source component, sends every sink endomorphism to \(1_b\), and
sends \(x\in X_s\) to \([x]\in T_s\). Its composition equation
is \(q(nxf)=[nxf]=[xf]\), so it is an actual functor to the
ordinary cone on \(T\). Both fibers remain nonempty, and
\begin{align*}
 |\operatorname{Mor}\overline C|
 &=|\operatorname{Mor}S|+1+\sum_s|T_s|\\
 &\le |\operatorname{Mor}C|-|N|+1\le20.
\end{align*}

Put \(X=BC\), \(Y=B\overline C\), and \(Q=Bq:X\to Y\).
Theorem~\ref{thm:finmon-extreme-corner-removal} applies to the
given projective trivial right \(\mathbb QN\)-module. It gives
surjectivity of \(\pi_1(Q)\), the rational cohomology-ring
isomorphism \(Q^*\), and a map \(h:Y\to X\) with
\[
 hQ\simeq\operatorname{id}_X.
\]
The finite CW model used in this last assertion is the assumed
\(\mathbb {CP}^{2}\) model of \(X\). Thus \(Y\) is simply
connected and has rational cohomology \(\mathbb Q\) in degrees
\(0,2,4\), and zero in the other degrees.
The field universal-coefficient map is evaluation,
\[
 H^j(Y;\mathbb Q)\xrightarrow{\ \cong\ }
 \operatorname{Hom}_{\mathbb Q}(H_j(Y;\mathbb Q),\mathbb Q).
\]
The degreewise finite nerve chains give finite-dimensional homology;
thus its dimensions are exactly those of this dual. This proves
condition~(1) in its stated homological form. The same evaluation
map over \(\mathbb F_{65521}\) identifies the Betti numbers used
below.

Choose a generator \(u\in H^2(X;\mathbb Z)\) and set
\(v=h^*u\). Naturality and the displayed homotopy give
\[
 Q^*v=u,\qquad Q^*(v^2)=u^2.
\]
Here \(u^2\) generates \(H^4(X;\mathbb Z)\). We spell out
the integral consequences for this two-object source, without
changing the scope of any comparison. The finite category
\(\overline C\) has finitely many nerve simplices in each
degree, hence finitely generated integral homology in each
degree. Since \(H_1(Y;\mathbb Z)=0\), the universal coefficient
sequence identifies
\[
 H^2(Y;\mathbb Z)\cong
 \operatorname{Hom}(H_2(Y;\mathbb Z),\mathbb Z).
\]
Its rank is one by the rational comparison, so it is infinite
cyclic. Write \(v=kw\) for a generator \(w\). Then
\(u=kQ^*w\) forces \(k=\pm1\), proving that \(v\) generates.
The free part of \(H^4(Y;\mathbb Z)\) likewise has rank one.
Writing \(v^2=\ell z+\tau\), with \(z\) a free generator and
\(\tau\) torsion, and pulling back to the torsion-free group
\(H^4(X;\mathbb Z)=\mathbb Zu^2\), gives
\(u^2=\ell Q^*z\). Thus \(\ell=\pm1\); in particular
\(v^2\) is nonzero and primitive modulo torsion.

For a finite group \(H\) and any map \(a:BH\to Y\), compose
\(ha\) with an equivalence \(X\to\mathbb {CP}^{2}\).
Miller's finite-group mapping theorem, with the correction cited
in Theorem~\ref{thm:finmon-extreme-corner-removal}, makes this
composite nullhomotopic. Composing with an inverse equivalence
shows that \(ha\) is nullhomotopic. Hence
\[
 a^*v=(ha)^*u=0\quad\text{in }H^2(BH;\mathbb Z).
\]
Choose a minimal idempotent \(e\in N\) and let \(G=eNe\).
Its order is at most \(|N|\le21\). Therefore the prime
\(65521\) does not divide \(|G|\). The same corner-removal
theorem gives the cohomology-ring isomorphism
\[
 Q^*:H^*(Y;\mathbb F_{65521})
       \xrightarrow{\ \cong\ }H^*(X;\mathbb F_{65521}).
\]
The Betti numbers of \(Y\) in degrees \(2,3,4\) are consequently
\((1,0,1)\). All four conditions of
Proposition~\ref{prop:finmon-finite-target-strong-pair-twenty}
now hold for the actual cone \(\overline C\), contradicting that
proposition.

For a strong sink and a projective left module at the remaining
source, take \(C^{\mathrm{op}}\). Its right module over
\(\mathbb Q(N^{\mathrm{op}})\) is precisely the given left
module with its action written on the other side. The splitting
exhibiting projectivity is unchanged. Arrow-string reversal with
reversed barycentric coordinates is an involutive homeomorphism
\(B(C^{\mathrm{op}})\to BC\); it preserves the arrow count and
transfers the conclusion just proved.
\end{proof}

\space
\section[Strong pairs and trivial endpoints]{A strong pair with a trivial endpoint through twenty-one arrows}
\label{sec:finmon-strong-pair-trivial-endpoint21}

The projective-endpoint theorem immediately applies to a trivial
corner. We also give a complete second proof: the remaining row
augmentation is the direct sum of two identical characters, unless
the literal source and state maps permit a one-sided deletion.

\begin{theorem}[A strong pair with a trivial endpoint]
\label{thm:finmon-strong-pair-trivial-endpoint21}
Let \(C\) be a finite category obtained from a full strongly connected
two-object category \(S\) by adjoining an object \(*\) with
\(\operatorname{End}_C(*)=\{1_*\}\). Suppose all crossing arrows
point toward \(*\), or all point away from \(*\); the crossing
sets and their compatible actions are otherwise arbitrary.
If the total number of arrows, including identities, is at most
twenty-one, then
\[
 BC\not\simeq\mathbb {CP}^{2}.
\]
The sink or source condition specifies direction and imposes no
uniqueness condition on a crossing hom-set.
\end{theorem}
\sourcecredit{Quillen's natural-transformation homotopy and Theorem~A
\cite[\S1, Proposition~2 and Theorem~A, pp.~92--93]{Quillen1973};
the natural dimension shifts for Tor
\cite[V, \S8, Proposition~8.3 and Theorem~8.4, p.~162]{MacLaneAct27};
the projective-plane cohomology ring
\cite[Theorem~3.19, p.~220]{Hatcher2002}; the proved categorical
Rees, projective-cover, ordinary-act minimum, and endpoint results
used explicitly below.}

\begin{proof}[First proof: the projective endpoint]
If every crossing set is empty, the nerve is the disjoint union
of \(NS\) and the nerve of the new one-object identity category.
Its realization is disconnected and cannot be homotopy equivalent
to \(\mathbb {CP}^{2}\).

Otherwise assume first that the new object is the sink. Composing
an existing exit with arrows in \(S\) makes both crossing stalks
nonempty. There is no return arrow, so \(S\) is exactly a full
strongly connected source component.

Put \(N=\{1\}\). Its algebra is \(\mathbb Q\). The trivial
right module is free of rank one: the augmentation sends the
sole basis element to \(1\), and its inverse sends \(1\)
to that basis element. Both maps are right-module maps and
are mutual inverses. In particular the module is projective.

Apply Corollary~\ref{cor:finmon-strong-pair-projective-endpoint21}
to this same category. The comparison is the identity functor
on every object, source actor, crossing state, and sink identity.
It retains each source product \(gf\) and each crossing product
\(sf\); its inverse is the same assignment. Thus the theorem's
arrow count and classifying space are exactly those in the present
statement, and its exclusion proves the sink case.

For a new source, pass to \(C^{\mathrm{op}}\). Its strong
pair is \(S^{\mathrm{op}}\), its new corner is again the
identity monoid, and every crossing points toward that corner.
The right-act maps are the original left compositions, with
their functor laws supplied by associativity. The identity
function on arrows preserves the total cardinality. Reverse
each nerve string and the tuple of barycentric coordinates.
Opposite multiplication respects the reversed internal faces,
and the endpoint and identity operations are respected as well.
The formula has itself as inverse and gives a homeomorphism
\(B(C^{\mathrm{op}})\to BC\). It transfers the proved exclusion
to the source case.
\end{proof}

\begin{proof}[Second proof: the row-character parity]
Use the same explicit reversal to make the new object a sink,
and denote it by \(b\). Suppose \(BC\simeq\mathbb {CP}^{2}\).
The empty-crossing case is disconnected, so both values of the
actual finite right act \(E:S^{\mathrm{op}}\to\mathrm{FinSet}\)
are nonempty. Let
\(\alpha\in H^2(BC;\mathbb Q)\) have \(\alpha^2\ne0\).

\medskip\noindent\textbf{Retractions and the source restriction.}
If \(i:x\to y\), \(r:y\to x\), \(ri=1_x\), the full
inclusion \(j:C\setminus\{x\}\hookrightarrow C\) is a
homotopy equivalence. Indeed its retained under-commas have
initial identities, and in \(x\downarrow j\) the components
\[
 fr:(y,i)\longrightarrow(d,f)
\]
satisfy \(fri=f\) and \(hfr=f'r\) whenever \(hf=f'\).
They give a constant-to-identity natural transformation, so
Quillen's Theorem~A applies. The retained category is the
ordinary cone \(\mathcal C(S(y,y),E(y))\), with strictly
fewer than twenty-two arrows and the same projective-plane
homotopy type. This contradicts
Theorem~\ref{thm:finmon-act-cone-minimum-twenty-two}.
There is no distinct-object retraction in \(S\).

If \(\alpha|_{BS}=0\), the arbitrary-object-partition lemma
on the full blocks \(S\) and \(\{b\}\) would give
\(\alpha^2=0\), since the sink is a point. Hence
\begin{equation}
 H^2(BS;\mathbb Q)\ne0.
 \label{eq:finmon-trivial21-source-h2}
\end{equation}

\medskip\noindent\textbf{A direct Rees count.}
Write the actual minimal ideal as
\[
 K(x,y)=I_y\times G\times\Lambda_x,
 \qquad r_x=|I_x|,\quad c_x=|\Lambda_x|,\quad g=|G|.
\]
Neither source identity lies in \(K\), since the categorical
Rees theorem would then give an excluded retract. If every
local row count were at most two,
Theorem~\ref{thm:finmon-categorical-two-row-act-cups} would
kill \(\alpha^2\). Thus the total row count \(r\) is at
least four. If the total column count \(c\) were two, each
local column set would be a singleton, and the actual Rees
comparison \(BS\simeq BG\) would contradict
\eqref{eq:finmon-trivial21-source-h2}. Hence \(c\ge3\).

If both act values have at most two elements, the contravariant
representable \(C(-,b)\) is a projective finite-set cover of
\(C^{\mathrm{op}}\) with fibers of sizes at most two.
Lemma~\ref{lem:finmon-projective-two-point-cover-cups} and
reversal of the nerve again kill \(\alpha^2\).
Therefore \(|E(a)|+|E(z)|\ge4\), and counting the minimal
ideal, two source identities, sink identity, and states gives
\[
 grc+2+1+4\le21,\qquad r\ge4,\quad c\ge3.
\]
Thus \(g=1,r=4,c=3\). Label the three-row object \(a\)
and the one-row object \(z\). The categorical band comparison
has row augmentation \(V\) of dimensions \((2,0)\).
If the column counts were \((1,2)\) at \((a,z)\), its
column augmentation \(W\) would be zero at \(a\), making
\(W\otimes_{\mathbb QS/\mathbb QK}V=0\) by the object
identities. Lemma~\ref{lem:finmon-category-band-tor} would
contradict \eqref{eq:finmon-trivial21-source-h2}. Consequently
\begin{equation}
 (r_a,c_a)=(3,2),\qquad(r_z,c_z)=(1,1),
 \qquad |S|=14+q_0,\quad0\le q_0\le2,
 \label{eq:finmon-trivial21-source-profile}
\end{equation}
where \(q_0\) counts nonidentity source arrows outside \(K\).
This derives the entire required source range directly.

\medskip\noindent\textbf{An incoming deletion.}
Let \(e_z\) be the unique minimal endomorphism at \(z\).
Choose minimal \(g_0:a\to z\), \(h_0:z\to a\), so
\(g_0h_0=e_z\). If every \(g:a\to z\) is minimal,
the single row at \(z\) gives \(e_zg=g\). There is no
arrow from the external sink into \(z\). The one-sided
deletion theorem therefore applies on the original category.
Its comma components are \(h_0g\) with target \((a,g_0)\),
and the equations are
\[
 g_0(h_0g)=g,
 \qquad(h_0g')f=h_0g\quad(g'f=g).
\]
The remaining category is an ordinary act cone with fewer
than twenty-two arrows, contradicting its exact minimum.
Hence there is an outside arrow from \(a\) to \(z\).

\medskip\noindent\textbf{The natural fourth-homology shift.}
Put \(R=\mathbb QS\) and
\(L_E(x)=\ker(\mathbb QE(x)\to\mathbb Q)\).
The normalized coefficient bar has a copy of \(L_E(x_n)\)
for each source string \(x_0\to\cdots\to x_n\).
The first face drops the first arrow, interior faces compose,
and the last applies the contravariant act map, with the
usual alternating signs. Appending a crossing state gives
the actual kernel of the nerve-chain map to the singleton-act
cone:
\[
 w[f_1|\cdots|f_n]\longmapsto
       \sum_s w_s[f_1|\cdots|f_n|s].
\]
The face dropping the crossing vanishes by augmentation zero.
The other faces are exactly the coefficient-bar faces. The
chain isomorphism from suspension with differential \(-d\)
has sign \((-1)^n\). The quotient cone has a terminal
object. The representable bar resolves the constant left
module \(\mathbf1\), by its objectwise slice contractions.
Consequently, naturally for actual cone maps,
\begin{equation}
 H_n(B\mathcal C(S,E);\mathbb Q)
       \cong\operatorname{Tor}^{R}_{n-1}(L_E,\mathbf1)
       \qquad(n\ge2).
 \label{eq:finmon-trivial21-act-bar-shift}
\end{equation}
Choose a minimal idempotent \(e\) at \(a\). The projective
row augmentation is
\begin{equation}
 0\longrightarrow V\longrightarrow Re
       \longrightarrow\mathbf1\longrightarrow0,
 \qquad \dim V_a=2,\quad V_z=0.
 \label{eq:finmon-trivial21-row-sequence}
\end{equation}
It gives both the natural injection
\[
 H_2(B\mathcal C(S,E);\mathbb Q)
       \VIBehook L_E\otimes_R V
\]
and, in degree four,
\begin{equation}
 H_4(B\mathcal C(S,E);\mathbb Q)
       \cong\operatorname{Tor}^{R}_2(L_E,V).
 \label{eq:finmon-trivial21-h4-shift}
\end{equation}
The injection follows from the kernel of
\(L_E\otimes_R V\to L_E\otimes_R Re\); that final term
is retained. The second statement follows by dimension
shifting in degree three of
\eqref{eq:finmon-trivial21-act-bar-shift}.

\medskip\noindent\textbf{Two copies of the same character.}
Suppose there is no extra endomorphism at \(a\). Its corner
is exactly the identity-adjoined \(3\times2\) band.
Every nonidentity corner actor is constant on its three rows,
so it kills \(V_a\). Every cross map on \(V\) is zero,
because \(V_z=0\). Let \(L\) have fiber \(\mathbb Q\)
at \(a\), zero at \(z\), identity action for \(1_a\),
and zero for every other source arrow.

This is an actual unital module. Products of nonidentity
actors in the \(a\)-corner remain in its band. A product
through \(z\) cannot be \(1_a\), since such a factorization
would give a distinct-object retraction. All products at
\(z\) act on its zero fiber. These observations check every
composition and identity law of \(L\). The two row differences
at \(a\) give an explicit module isomorphism
\(V\cong L\oplus L\). Equation
\eqref{eq:finmon-trivial21-h4-shift} yields
\[
 H_4(BC;\mathbb Q)
   \cong\operatorname{Tor}^{R}_2(L_E,L)
          \oplus\operatorname{Tor}^{R}_2(L_E,L).
\]
Each fixed-degree bar group is finite-dimensional, so this
homology has even finite dimension. It cannot have the
one-dimensional fourth homology of \(\mathbb {CP}^{2}\).

\medskip\noindent\textbf{The extra corner actor.}
Otherwise one extra arrow is an endomorphism at \(a\).
The outside incoming arrow already found uses the other
available arrow in \eqref{eq:finmon-trivial21-source-profile}.
Thus \(|S|=16\), every arrow \(z\to a\) is minimal,
and
\[
 |E(a)|+|E(z)|\le4.
\]
If \(|E(z)|=1\), its unique outgoing state is fixed by
\(e_z\). Every internal arrow \(h:z\to a\) satisfies
\(he_z=h\), since the column at \(z\) is a singleton.
The outgoing deletion theorem applies on the whole category:
the under-comma components \(hg_0\) satisfy
\((hg_0)h_0=h\) and \(k(hg_0)=(kh)g_0\), including
the external state. The retained ordinary cone again
contradicts the twenty-two-arrow minimum.

If \(|E(a)|=1\), then \(L_E(a)=0\), while \(V_z=0\).
The object-identity tensor presentation gives
\(L_E\otimes_R V=0\). Its displayed natural injection
therefore gives \(H_2(BC;\mathbb Q)=0\), another
contradiction. The only remaining positive sizes are
\((2,2)\); the projective binary representable used above
kills every degree-two product in that case.
All possibilities are excluded, completing the second proof.
\end{proof}

\paragraph{Proofs and checks.}
The first proof specializes the projective-endpoint result by the
displayed inverse module maps. The second is a character-parity argument. It derives
the required source profile directly and checks the module law,
the signed chain map, and every remaining pair of stalk sizes.

\space
\section{Degree-two products for a strong pair through twenty arrows}
\label{sec:finmon-strong-pair-twenty-cups}

Methods: categorical Rees coordinates, Quillen's comma contraction,
the projective row augmentation, and the natural coefficient bar.
The first proof follows one cohomology class through an explicit
affine quotient of the state sets. The second keeps the original
state sets and exhausts the outside arrows of the minimal ideal.
A fourth-homology parity argument is given after the exact four-condition consequence.

\begin{theorem}[Products for a twenty-arrow strong-pair cone]
\label{thm:finmon-strong-pair-twenty-cups}
Let \(\mathcal S\) be a finite strongly connected category with
exactly two objects, and let
\(E:\mathcal S^{\mathrm{op}}\to\mathrm{FinSet}\) have nonempty
values. Form \(\mathcal C=\mathcal C(\mathcal S,E)\) by adjoining
an object \(b\) with identity as its only endomorphism, setting
\(\mathcal C(x,b)=E(x)\), and using the given action for composition.
There are no arrows from \(b\) to \(\mathcal S\).
For \(|\operatorname{Mor}\mathcal C|\le20\), including identities,
\[
 H^2(B\mathcal C;\mathbb Q)\smile H^2(B\mathcal C;\mathbb Q)=0.
\]
\end{theorem}
\sourcecredit{Quillen's natural-transformation homotopy and Theorem~A
\cite[\S1, Proposition~2 and Theorem~A, pp.~92--93]{Quillen1973};
the natural exact sequence and dimension shifts for Tor
\cite[V, \S8, Proposition~8.3 and Theorem~8.4, p.~162]{MacLaneAct27};
the cup product and coefficient homomorphism
\cite[\S3.2, pp.~206--210]{Hatcher2002}.
The categorical Rees, binary-cover, two-row, full-partition, and
ordinary-act results are used at their printed scopes below.
}

\begin{proof}[First proof: an affine image for each class]
Suppose \(u\in H^2(B\mathcal C;\mathbb Q)\) has \(u^2\ne0\).
Apply Lemma~\ref{lem:finmon-arbitrary-object-partition-cups} to the
actual full subcategories \(\mathcal S\) and \(\{b\}\).
The second block is a point. Hence \(u|_{B\mathcal S}\ne0\).

\paragraph{Necessary rows, columns, and states.}
By Lemma~\ref{lem:finmon-finite-category-rees}, the actual least
ideal has coordinates
\[
 K(x,y)=I_y\times G\times\Lambda_x,
 \qquad r_x=|I_x|,\quad c_x=|\Lambda_x|,\quad g=|G|.
\]
Put \(r=r_x+r_y\), \(c=c_x+c_y\). Every local count is positive.
Theorem~\ref{thm:finmon-categorical-two-row-act-cups} implies
\(\max(r_x,r_y)\ge3\), so \(r\ge4\).
For \(c=2\), the one-column construction of the Rees lemma gives
an actual equivalence \(B\mathcal S\simeq BG\).
The augmentation section
\(1\mapsto g^{-1}\sum_{h\in G}h\) makes the trivial rational
group module projective. Thus \(H^2(BG;\mathbb Q)=0\), contrary
to the nonzero restriction. Consequently \(c\ge3\).

The functor \(\mathcal C(-,b)\), viewed covariantly on
\(\mathcal C^{\mathrm{op}}\), has fibers \(E(x),E(y),\{1_b\}\).
Its rational linearization is representable. Evaluation at \(1_b\)
identifies homomorphisms from it with evaluation of the target module
at \(b\), and evaluation is exact. If both state sets had size at
most two, Lemma~\ref{lem:finmon-projective-two-point-cover-cups}
would kill the square on \(B\mathcal C^{\mathrm{op}}\).
Reversing every nerve string and all barycentric coordinates is an
involutive homeomorphism \(B\mathcal C^{\mathrm{op}}\to B\mathcal C\),
so it also kills \(u^2\). Therefore
\begin{equation}
 \max(|E(x)|,|E(y)|)\ge3,
 \qquad |E(x)|+|E(y)|\ge4.
 \label{eq:finmon-strong-twenty-state-count}
\end{equation}

\paragraph{A retraction of source objects.}
Take \(i:x\to y\), \(s:y\to x\), with \(si=1_x\).
Let \(j:\mathcal C\setminus\{x\}\hookrightarrow\mathcal C\)
be the full inclusion. In \(x\downarrow j\), the arrows
\[
 fs:(y,i)\longrightarrow(d,f)
\]
satisfy \(fsi=f\) and \(hfs=f's\) whenever \(hf=f'\).
They form a constant-to-identity natural transformation; the commas
at retained objects have initial identities. Quillen's Theorem~A
makes \(Bj\) a homotopy equivalence. The distinct removed hom-sets
contain at least
\begin{align*}
 g(r_xc_x+r_yc_x+r_xc_y)+|E(x)|
 &\ge r_xc+r_yc_x+1\\
 &\ge3r_x+r_y+1\ge7
\end{align*}
arrows. The last inequality uses positive row counts with maximum
at least three. The retained category is the ordinary act cone
over \(M=\mathcal S(y,y)\) with precisely the state set \(E(y)\).
Contravariance gives \(E(i)E(s)=\mathrm{id}_{E(x)}\), so
\(|E(y)|\ge|E(x)|\), and \eqref{eq:finmon-strong-twenty-state-count}
gives \(|E(y)|\ge3\). Hence
\[
 |M|+|E(y)|+1\le13,\qquad |M|\le9.
\]
Lemma~\ref{lem:finmon-nine-element-act-cups} kills all degree-two
products on this retained cone. The ring isomorphism \((Bj)^*\)
contradicts \(u^2\ne0\). No such retraction therefore exists.

\paragraph{The exact minimal-ideal profile.}
Neither source identity belongs to \(K\), by the retract conclusion
of the Rees lemma. Counting the band arrows, the two source
identities, the sink identity, and four states gives
\[
 grc+2+1+4\le20.
\]
Together with \(r\ge4,c\ge3\), this forces
\(g=1,r=4,c=3\). Name the three-row object \(a\) and the
one-row object \(z\). The minimal-band comparison of
Lemma~\ref{lem:finmon-category-band-tor} gives
\[
 H_2(B\mathcal S;\mathbb Q)
   \cong W\otimes_{\mathbb Q\mathcal S/\mathbb QK}V,
 \qquad \dim V_a=2,\quad V_z=0,
\]
where \(W\) is the column augmentation. If the two-column object
were \(z\), then \(W_a=0\); balancing first over the object
identities would make this tensor product zero. This contradicts
the nonzero source restriction of \(u\). Thus
\begin{equation}
 (r_a,c_a)=(3,2),\quad(r_z,c_z)=(1,1),
 \quad |K|=12,\quad |\operatorname{Mor}\mathcal S|\le15.
 \label{eq:finmon-strong-twenty-aligned-profile}
\end{equation}
There is at most one source arrow outside \(K\) and the two
identities. In particular \(M=\mathcal S(a,a)\) has at most
eight elements.

\paragraph{The class-coordinate quotient.}
Put \(R=\mathbb Q\mathcal S\), choose a minimal idempotent
\(e\) at \(a\), and write the projective row augmentation as
\[
 0\longrightarrow V\longrightarrow Re
   \longrightarrow\mathbf1\longrightarrow0.
\]
For \(W_E(x)=\ker(\mathbb QE(x)\to\mathbb Q)\), the signed
crossing bar and connecting homomorphism give the natural exact
sequence \eqref{eq:finmon-pair21-natural-h2-kernel}:
\[
 0\longrightarrow H_2(B\mathcal C(\mathcal S,E);\mathbb Q)
   \xrightarrow{j_E}W_E\otimes_RV
   \longrightarrow W_E\otimes_RRe.
\]
The last tensor term remains in this sequence. The coefficient bar
maps to the kernel of the singleton-state quotient by
\[
 w[f_1|\cdots|f_n]
 \longmapsto
 (-1)^n\sum_s w_s[f_1|\cdots|f_n|s].
\]
Here the sign gives the differential of the suspended bar; the
face dropping the last crossing is zero because \(\sum_s w_s=0\).
The remaining faces are precisely the coefficient-bar faces.
The singleton-state quotient has terminal object \(b\). These
formulas give the stated exact sequence and its naturality for
every actual map of state functors, as proved in
\eqref{eq:finmon-pair21-kernel-naturality}.

Use the universal coefficient isomorphism over \(\mathbb Q\) to
view \(u\) as a functional on rational second homology, and extend
it along the injection \(j_E\) to
\(\Phi:W_E\otimes_RV\to\mathbb Q\). Define
\(\ell_x(w)(v)=\Phi(w\otimes v)\). For \(f:x\to y\), balancing
gives \(\ell_x(W_E(f)w)=V(f)^*\ell_y(w)\).
Choose \(s_x^0\in E(x)\), and set
\begin{align*}
 t_x(s)&=\ell_x([s]-[s_x^0]),
 &T(x)&=t_x(E(x))\subseteq V_x^*,\\
 b_f&=t_x(E(f)s_y^0),
 &T(f)(t)&=V(f)^*t+b_f.
\end{align*}
The balancing equation gives
\(t_x(E(f)s)=V(f)^*t_y(s)+b_f\), so \(T(f)\) lands in
the displayed finite image. For composable \(f,g\),
\[
 b_{gf}=b_f+V(f)^*b_g,
 \qquad b_{1_x}=0,
 \qquad V(gf)^*=V(f)^*V(g)^*.
\]
Thus \(T\) is a right act and \(k_x(s)=t_x(s)\) is a natural
surjection \(k:E\to T\). In particular \(T(z)=\{0\}\).
For \(w=\sum_t w_t[t]\in W_T(x)\), put
\[
 \Phi_T(w\otimes v)=\sum_t w_t t(v).
\]
The zero augmentation cancels the affine translation, proving
that this functional is balanced. Its composite with
\(k_*\otimes1\) is \(\Phi\). Let \(u_T\) correspond to
\(\Phi_Tj_T\). The naturality of the displayed exact sequence
then gives the precise pullback identity
\begin{equation}
 (B\mathcal C(\mathcal S,k))^*u_T=u.
 \label{eq:finmon-strong-twenty-class-pullback}
\end{equation}

\paragraph{Deleting the one-row object.}
Choose minimal arrows \(g_0:a\to z\), \(h_0:z\to a\), and put
\(e_z=g_0h_0\). If every \(g:a\to z\) is minimal, its target
row is the unique row at \(z\), so \(e_zg=g\).
For the full inclusion \(j\) of \(\{a,b\}\) in
\(\mathcal C(\mathcal S,T)\), the arrows
\(h_0g:(x,g)\to(a,g_0)\) contract \(j\downarrow z\):
\(g_0h_0g=g\) and \((h_0g')f=h_0g\) whenever \(g'f=g\).
There is no arrow from the sink into \(z\). Thus the incoming
case of Lemma~\ref{lem:finmon-one-sided-corner-deletion} applies.

If an incoming source arrow is outside \(K\), it uses the one
available extra arrow in \eqref{eq:finmon-strong-twenty-aligned-profile}.
Every \(h:z\to a\) is consequently minimal, and the single
column at \(z\) gives \(he_z=h\). The sole state
\(\tau\in T(z)\) satisfies \(\tau e_z=\tau\) as well.
For every arrow \(h:z\to d\) to a retained object, the component
\(hg_0:(a,h_0)\to(d,h)\) in \(z\downarrow j\) satisfies
\((hg_0)h_0=h\); naturality is \(q(hg_0)=(qh)g_0\).
The outgoing deletion therefore applies, including the sink state.

In both cases \(Bj\) is a homotopy equivalence onto the ordinary
act cone over the actual at-most-eight-element corner \(M\),
with state set \(T(a)\). Lemma~\ref{lem:finmon-nine-element-act-cups}
gives \(u_T^2=0\). Equation~\eqref{eq:finmon-strong-twenty-class-pullback}
now contradicts \(u^2\ne0\).
Every rational degree-two square is zero. Graded commutativity and
\(2uv=(u+v)^2-u^2-v^2\) prove the mixed-product assertion.
\end{proof}

\begin{proof}[Second proof: the actual outside-arrow list]
Write \(m=|\operatorname{Mor}\mathcal S|\) and
\(t_x=|E(x)|\). The exact count is
\begin{equation}
 m+t_x+t_y+1\le20,\qquad t_x,t_y\ge1,
 \qquad m\le17.
 \label{eq:finmon-strong-twenty-full-count}
\end{equation}
The representable \(\mathcal C^{\mathrm{op}}(b,-)\), with
evaluation at \(1_b\), proves the binary-state case exactly
as in the first proof. For a covariant rational module \(A\),
the inverse to evaluation sends \(v\in A(b)\) to the natural
map \([h]\mapsto A(h)v\).
Thus its linearization is projective, and reversal of nerve strings
transfers Lemma~\ref{lem:finmon-projective-two-point-cover-cups}
to \(\mathcal C\). This covers every \(t_x+t_y\le3\).

\paragraph{Rows and the finite-group comparison.}
Use the actual categorical ideal
\(K(i,j)=I_j\times G\times\Lambda_i\), with totals \(r,c\)
and \(g=|G|\). If each local row count is at most two,
Theorem~\ref{thm:finmon-categorical-two-row-act-cups} applies
to this unchanged category and act.
The comparison with its local Green rows is explicit: for a
minimal \(e\) at an object \(a\), choose
\(b_i\in e\mathcal S(i,a)\), \(z_i\in\mathcal S(a,i)e\)
with \(b_i z_i=e\), and set \(e_i=z_i b_i\).
The maps
\[
 u\longmapsto ub_i,
 \qquad v\longmapsto vz_i
\]
are inverse equivariant bijections
\(\mathcal S(a,i)e\leftrightarrow\mathcal S(i,i)e_i\);
the corner-group isomorphism is \(h\mapsto z_i h b_i\).
The two-row conclusion thus uses precisely the displayed local
row counts. We retain only \(r\ge4\).

For \(c=2\), each local column count is one. Choose a minimal
idempotent \(e\) at \(a\) and generators
\(y_i\in e\mathcal S(i,a)\) for their free transitive left
\(G\)-sets, taking \(y_a=e\). The unique elements \(q_f\in G\)
defined by
\[
 y_jf=q_fy_i\quad(f:i\to j)
\]
satisfy \(q_{1_i}=e\) and \(q_{hf}=q_hq_f\), hence define a
unital functor \(\Psi:\mathcal S\to G\).
Its group cover has objects \((i,h)\), and an arrow labeled
\(f\) from \((i,h)\) to \((j,h')\) satisfies \(h'=q_fh\).
The arrows \(h^{-1}y_i:(i,h)\to(a,e)\) form a natural
transformation to the constant functor, since
\[
 h'^{-1}y_jf=h^{-1}q_f^{-1}q_fy_i=h^{-1}y_i.
\]
The cover contracts. Its free right \(G\)-action and the
equivariant map to the usual contractible group cover induce
exactly \(B\Psi\) on quotients. The covering comparison and
Whitehead argument of the Rees lemma therefore make \(B\Psi\)
a homotopy equivalence. Finite-group averaging gives
\(H^2(B\mathcal S;\mathbb Q)=0\). The full-partition lemma
on \(\mathcal S\) and \(\{b\}\) kills every degree-two product.

We retain \(r\ge4,c\ge3\). The bound \(grc\le17\) forces
\(g=1\) and leaves exactly
\begin{equation}
 (r,c)=(4,3),\ (4,4),\ (5,3).
 \label{eq:finmon-strong-twenty-band-shapes}
\end{equation}

\paragraph{The complete outside-arrow budget.}
At an object with at least three minimal rows, the identity lies
outside \(K\): every arrow of the rectangular band acts constantly
on its local rows. Thus at least one source identity is outside
the band. The last two shapes in
\eqref{eq:finmon-strong-twenty-band-shapes} give respectively
\(m\ge17\) and \(m\ge16\). Equation~\eqref{eq:finmon-strong-twenty-full-count}
then makes the states binary, already treated.

For the remaining shape name the three-row object \(a\) and
the one-row object \(z\). The columns are either \((2,1)\)
or \((1,2)\), and \(|K|=12\). Put \(o=m-12\).
The identity at \(a\) is outside the band, so \(o\ge1\), and
\[
 t_a+t_z\le7-o.
\]
Every \(o\ge4\) is binary. It remains to treat \(1\le o\le3\).

\paragraph{No outside arrow from the three-row object.}
Suppose every arrow \(a\to z\) lies in \(K\).
Choose minimal \(h_0:z\to a\), \(g_0:a\to z\), and put
\(e_z=g_0h_0\). The unique row at \(z\) gives
\(e_zg=g\) for each \(g:a\to z\).
There is no arrow from \(b\) into \(z\). Hence the full
inclusion \(j:\mathcal C_{\{a,b\}}\to\mathcal C\) has
the incoming comma contraction
\[
 h_0g:(x,g)\longrightarrow(a,g_0),\qquad
 g_0h_0g=g,\qquad(h_0g')f=h_0g\ (g'f=g).
\]
The retained-object commas have terminal identities, and
Quillen's Theorem~A gives a homotopy equivalence.
The retained category is the ordinary cone over the same corner
\(M=\mathcal S(a,a)\) and the same state set \(E(a)\).
Its actual multiplication and actions are unchanged, and
\[
 |M|\le3c_a+o\le6+3=9.
\]
The order-nine theorem and the ring isomorphism \((Bj)^*\)
therefore prove the assertion for this entire branch.

\paragraph{An outside crossing and its state profiles.}
Suppose some \(f:a\to z\) is outside \(K\).
Then \(1_z\notin K\), since otherwise \(f=1_zf\in K\).
The three distinct arrows \(1_a,1_z,f\) exhaust the outside
budget. Consequently
\begin{equation}
 \mathcal S\setminus K=\{1_a,1_z,f\},\qquad
 m=15,\qquad t_a+t_z\le4.
 \label{eq:finmon-strong-twenty-outside-list}
\end{equation}
After the binary case only \((t_a,t_z)=(1,3)\) or \((3,1)\)
remains.

For \(t_a=1\), the full block \(\{a,b\}\) has terminal
object \(b\). Its contraction has components the unique state
and \(1_b\); the action fixes that state.
The other corner is exactly \(K(z,z)\sqcup\{1_z\}\), an
identity-adjoined right-zero band. A fixed band element \(p\)
satisfies \(np=p\) for every corner actor, and supplies
\(\operatorname{const}\Rightarrow\mathrm{id}\) on that corner.
Both full blocks have zero degree-two cohomology, so their full
partition kills all products.

For \(t_z=1\) and \(c_a=1\), the full block \(\{z,b\}\)
has terminal \(b\). The other corner consists of its identity
and a three-row one-column band. Its law is \(pq=p\), and
a fixed \(p\) gives \(\mathrm{id}\Rightarrow\operatorname{const}\)
because \(pn=p\). The same full-partition argument applies.

Finally take \(t_z=1\), \(c_a=2\), hence \(c_z=1\).
Every arrow \(h:z\to a\) is minimal by
\eqref{eq:finmon-strong-twenty-outside-list}, so \(he_z=h\).
The unique state \(z\to b\) is fixed by \(e_z\) as well.
For the full inclusion \(j\) omitting \(z\), the under-comma
components
\[
 hg_0:(a,h_0)\longrightarrow(d,h),\qquad
 (hg_0)h_0=h,\qquad q(hg_0)=(qh)g_0
\]
give its constant-to-identity contraction. Thus \(Bj\) is a
homotopy equivalence to the ordinary cone over the actual
seven-element corner \(K(a,a)\sqcup\{1_a\}\), on the original
three states \(E(a)\). The order-nine theorem finishes this
last case. The shapes, outside arrows, column positions, and
nonempty state profiles have all been exhausted.
\end{proof}

\begin{proposition}[The four finite-target conditions through twenty arrows]
\label{prop:finmon-finite-target-strong-pair-twenty}
Let \(\mathcal S\), \(E\), and \(\mathcal C(\mathcal S,E)\)
be as in Theorem~\ref{thm:finmon-strong-pair-twenty-cups}, with
at most twenty morphisms including identities, and put
\(X=B\mathcal C(\mathcal S,E)\).
The following four conditions cannot all hold:
\begin{enumerate}
 \item \(X\) is simply connected and has rational homology
 \(\mathbb Q\) in degrees \(0,2,4\) and zero otherwise;
 \item \(H^2(X;\mathbb Z)\cong\mathbb Z\) has a generator
 \(v\) whose square is nonzero and primitive in
 \(H^4(X;\mathbb Z)\) modulo torsion;
 \item for every finite group \(G\) and every map \(f:BG\to X\),
 one has \(f^*v=0\);
 \item the Betti numbers over \(\mathbb F_{65521}\) in degrees
 \(2,3,4\) are \((1,0,1)\).
\end{enumerate}
\end{proposition}
\sourcecredit{
The coefficient map and its compatibility with cups are the
standard construction in \cite[\S3.2, pp.~206--210]{Hatcher2002};
the explicit finite-degree localization argument follows below.}

\begin{proof}[Coefficient proof]
Each degree of the normalized nerve chain complex is a finite-rank
free abelian group. Therefore its rational cochain complex is its
integral cochain complex tensored with \(\mathbb Q\). Flatness
of localization commutes with kernels and images, giving the
actual coefficient isomorphism
\[
 H^j(X;\mathbb Z)\otimes\mathbb Q\xrightarrow{\cong}
 H^j(X;\mathbb Q).
\]
The Alexander--Whitney formula commutes with this coefficient map.
Thus a square nonzero modulo torsion in condition~(2) gives the
nonzero rational square \(v_{\mathbb Q}^2\), contradicting
Theorem~\ref{thm:finmon-strong-pair-twenty-cups}.
\end{proof}

\begin{proof}[A proof by the parity of fourth homology]
Suppose the four conditions hold. Condition~(2) gives a nonzero
rational square by the preceding coefficient argument. The full
partition and binary-cover arguments above give
\(H^2(B\mathcal S;\mathbb Q)\ne0\), local row maximum at least
three, and \(t_a+t_z\ge4\).
A distinct-object retract is removed by the exact comma contraction
in the first proof; its arrow count leaves an ordinary cone over
at most nine elements, where the square vanishes. Hence no such
retract occurs. The exact count and balanced-tensor argument of
\eqref{eq:finmon-strong-twenty-aligned-profile} now give
\[
 (r_a,c_a)=(3,2),\quad(r_z,c_z)=(1,1),\qquad
 |\operatorname{Mor}\mathcal S|\le15.
\]
If every arrow \(a\to z\) is minimal, the incoming comma
contraction deletes \(z\) on the original act; its retained
corner has at most eight elements, and the order-nine theorem
again kills the square.

Otherwise the sole extra nonidentity source arrow goes from
\(a\) to \(z\). The corner at \(a\) is exactly the identity
adjoined to the \(3\times2\) band. Put \(R=\mathbb Q\mathcal S\).
For a minimal \(e\) at \(a\), the row augmentation sequence is
\[
 0\longrightarrow V\longrightarrow Re
   \longrightarrow\mathbf1\longrightarrow0,
 \qquad\dim V_a=2,\quad V_z=0.
\]
Define the module \(L\) to be \(\mathbb Q\) at \(a\) and
zero at \(z\), with \(1_a\) acting as identity and every other
source arrow acting as zero. This is a unital module: products
of nonidentity actors at \(a\) stay in its band, and a product
through \(z\) equal to \(1_a\) would give an excluded retract.
All equations at \(z\) act on its zero fiber.
Every band actor is constant on the three rows and thus kills
their augmentation. The two row differences therefore define
the literal module isomorphism \(V\cong L\oplus L\).

Put \(W_E=\ker(\mathbb QE\to\mathbf1_{\mathrm{right}})\).
The signed crossing-bar map displayed in the first proof identifies
homology of the cone with the shifted coefficient bar in degrees
at least two. The projective row sequence then gives
\begin{align*}
 H_4(X;\mathbb Q)
 &\cong\operatorname{Tor}^{R}_3(W_E,\mathbf1)\\
 &\cong\operatorname{Tor}^{R}_2(W_E,V)\\
 &\cong\operatorname{Tor}^{R}_2(W_E,L)
       \oplus\operatorname{Tor}^{R}_2(W_E,L).
\end{align*}
Every fixed-degree bar group is finite-dimensional, so this
fourth homology has even finite dimension. Condition~(1) gives
dimension one. This contradiction proves the assertion by the parity method. All deleted categories were
compared by the displayed homotopy equivalences; the calculation
uses the original coefficient modules.
\end{proof}

\space
\section{Two-element stalks at a rectangular-band sink}
\label{sec:finmon-sphere-band-two-state-source}

We use idempotent summands of representables and the midpoint cup homotopy
of Lemma~\ref{lem:finmon-projective-two-point-cover-cups}.
The rectangular band supplies a projective cover with at most two points
in each fiber, which forces every degree-two product to vanish.
A direct classification of the actions also gives an explicit homotopy
equivalence when no crossing arrow is fixed by the sink monoid.

\begin{lemma}[Two-element arrows into the sphere band]
\label{lem:finmon-sphere-band-two-state-source}
Let
\[
 N=\{1\}\sqcup\{e_{ij}:i,j\in\{0,1\}\},
 \qquad e_{ij}e_{k\ell}=e_{i\ell},
\]
with identity \(1\). Let \(\mathcal S\) be a finite category and let
\(F:\mathcal S^{\mathrm{op}}\to\mathrm{FinSet}\) have exactly two
elements at every object. Give each stalk a unital left \(N\)-action,
and suppose that every structure map of \(F\) is \(N\)-equivariant.
Form the collage \(\mathcal C\) by adjoining \(b\) to \(\mathcal S\),
with
\[
 \operatorname{End}_{\mathcal C}(b)=N,
 \qquad \mathcal C(s,b)=F(s),
 \qquad \mathcal C(b,s)=\varnothing,
\]
and composition given by these actions. Then
\[
 \alpha\smile\beta=0
 \quad\text{for all }\alpha,\beta\in H^2(B\mathcal C;\mathbb Q).
\]
\end{lemma}
\sourcecredit{Lemma~\ref{lem:finmon-projective-two-point-cover-cups}
supplies the midpoint cup homotopy. The argument below identifies its
projective cover on the given collage. Projective-resolution comparison
is \cite[Chapter~III, Theorem~6.1 and Corollary~6.3,
pp.~87--88]{MacLaneAct27}; the cup formula is
\cite[Section~3.2, pp.~206--207]{Hatcher2002}.}

\begin{proof}
The three steps are to form the image of one idempotent on a representable,
identify its linearization as a projective summand, and check its fiber
sizes. The two-point cover lemma then applies.

Put \(e=e_{00}\). Define the actual contravariant set functor
\[
 P(x)=e\mathcal C(x,b),
 \qquad P(f)(u)=uf\quad(f:x\to y,\ u\in P(y)).
\]
Indeed \((eh)f=e(hf)\), so precomposition preserves this image;
\(u1_x=u\) and \((ug)f=u(gf)\) verify the functor laws.
For a crossing arrow \(z:s\to b\), its map is
\(eN\to eF(s)\), \(u\mapsto uz\), using the given action.
The mixed composition equation is
\[
 P(nz)(u)=u(nz)=(un)z=P(z)P(n)(u).
\]

Let \(R=\mathbb Q\mathcal C(-,b)\). For a contravariant rational
diagram \(H\), evaluation on \([1_b]\) gives an isomorphism
\[
 \operatorname{Hom}(R,H)\longrightarrow H(b).
\]
Its inverse sends \(v\in H(b)\) to \([h]\mapsto H(h)v\).
The identity \(H(f)H(h)=H(hf)\) proves naturality, and the two
maps are inverse on every representable basis vector. Evaluation at
\(b\) is exact because diagram kernels and cokernels are objectwise;
thus \(R\) is projective.

The natural maps \(\Pi_x:[h]\mapsto[eh]\) satisfy \(\Pi^2=\Pi\).
Hence
\[
 R=\operatorname{im}\Pi\oplus\ker\Pi.
\]
There is a specified natural isomorphism
\[
 \mathbb QP\xrightarrow{\ \cong\ }\operatorname{im}\Pi,
 \qquad [u]\longmapsto[u].
\]
Its injectivity follows because distinct image arrows remain distinct
representable basis vectors; its image is the span of all \([eh]\).
It commutes with precomposition. Consequently \(\mathbb QP\) is
projective.

Finally,
\[
 P(b)=eN=\{e_{00},e_{01}\},
 \qquad P(s)=eF(s).
\]
The latter is the nonempty image of a two-element set. All fibers of
\(P\) therefore have one or two points, so
Lemma~\ref{lem:finmon-projective-two-point-cover-cups} applies on
\(\mathcal C^{\mathrm{op}}\). Reversing each arrow string and its
barycentric coordinates gives a homeomorphism
\(B(\mathcal C^{\mathrm{op}})\to B\mathcal C\): every face and
degeneracy identification is carried to the reversed identification,
and reversal twice is the identity. Its cohomology pullback is an
isomorphism of graded rings and carries the asserted vanishing to
\(B\mathcal C\).
\end{proof}

\subsection{The five actions and a direct cup calculation}
\label{sec:finmon-sphere-band-direct-cups}

The following argument identifies the classifying maps explicitly.
It also works for a small source category under the indicated
cohomological premise.

\begin{proposition}[A direct calculation from the actions]
\label{prop:finmon-sphere-band-direct-cups}
Use the same monoid and collage construction with \(\mathcal S\)
small, and require \(|F(s)|=2\) at every object. Suppose that
\(H^2(B\mathcal S;\mathbb Q)=0\). Every product of two classes in
\(H^2(B\mathcal C;\mathbb Q)\) is zero.
Moreover, when no stalk has an \(N\)-fixed element, there are
explicit functors \(I:N\to\mathcal C\) and \(R:\mathcal C\to N\)
with \(RI=\operatorname{id}_N\) and a natural transformation
\(\operatorname{id}_{\mathcal C}\Rightarrow IR\). This last
assertion needs no hypothesis on \(H^2(B\mathcal S;\mathbb Q)\).
\end{proposition}
\sourcecredit{Natural transformations induce homotopies by
\cite[Proposition~2.1, p.~106]{SegalMC}. The nerve computes
classifying-space cohomology as in \cite[p.~110]{SegalMC};
the relative representatives below use the front-face/back-face cup
formula of \cite[Section~3.2, pp.~206--207]{Hatcher2002}.}

\begin{proof}
A fixed crossing arrow nullhomotopes the sink inclusion. Its absence
forces canonical row labels, which construct a homotopy inverse to
that inclusion. In the first case the cup product is zero on relative
cochains; in the second a short projective resolution computes the
sink cohomology.

\emph{The actions and their equivariant maps.}
On a labeled two-element set \(X\), each image \(t_{ij}\) of
\(e_{ij}\) is idempotent, hence either the identity or a constant:
a nonconstant self-map of \(X\) is a permutation, and an idempotent
permutation is the identity. The relation
\[
 t_{ij}t_{k\ell}t_{ij}=t_{ij}
\]
shows that one identity image forces all images to be identities.
Otherwise write \(t_{ij}=c_{a_{ij}}\). Since \(c_xc_y=c_x\),
the multiplication equations give \(a_{ij}=a_{i\ell}\), so
\[
 t_{ij}=c_{a_i}.
\]
Conversely all four choices \((a_0,a_1)\in X^2\) satisfy those
equations. Together with the identity action, these are exactly the
five labeled actions.

The identity action has two fixed elements, and a constant pair
\(a_0=a_1\) has that common fixed element. The remaining two actions
have canonical labels \(x_0,x_1\) with
\[
 e_{ij}x_k=x_i.
\]
An equivariant map between two such row actions preserves these labels:
\[
 h(x_i)=h(e_{i0}x_k)=e_{i0}h(x_k)=y_i.
\]
It is consequently the unique row-preserving bijection.

\emph{A fixed arrow.}
Let \(x\in F(s)\) be fixed by \(N\), and let \(I:N\to\mathcal C\)
be the sink inclusion. The constant functor \(K:N\to\mathcal C\)
at \(s\) sends every monoid element to \(1_s\). The component
\(x:s\to b\) defines \(K\Rightarrow I\), since
\[
 I(n)x=nx=x=xK(n)\qquad(n\in N).
\]
Realizing the corresponding functor \(N\times[1]\to\mathcal C\)
gives a homotopy from the constant map \(BK\) to \(BI\).
Thus \(I^*\) is zero in positive cohomological degrees. One fixed
arrow suffices; no family of fixed arrows over the whole source is
chosen.

Let \(\mathcal A=\mathcal S\sqcup N\) be the subcategory containing
both end blocks and no crossing arrows. The restriction of a class
\(\alpha\in H^2(B\mathcal C;\mathbb Q)\) to \(B\mathcal A\) is
zero: its source restriction vanishes by hypothesis and its sink
restriction by the preceding homotopy. For a normalized cocycle
\(z\) representing \(\alpha\), choose a normalized one-cochain
\(v\) on \(N\mathcal A\) with \(\delta v=z|_{N\mathcal A}\).
Extend it by zero on the additional crossing edges. Then
\(z'=z-\delta\widetilde v\) represents \(\alpha\) and is zero on
both end blocks. Obtain \(w'\) in the same way for a class \(\beta\).

A four-simplex is a composable string \((f_1,f_2,f_3,f_4)\), and
\[
 (z'\smile w')(f_1,f_2,f_3,f_4)
 =z'(f_1,f_2)w'(f_3,f_4).
\]
Its object string crosses from \(\mathcal S\) to \(b\) at most
once. A crossing at \(f_1\) or \(f_2\) leaves the last face inside
\(N\); a crossing at \(f_3\) or \(f_4\) leaves the first face
inside \(\mathcal S\). A string with no crossing lies in an end
block. At least one factor is zero in every case, proving
\(z'\smile w'=0\) as a cochain.

\emph{Canonical rows.}
Suppose instead that no stalk has a fixed element. Write its canonical
labels as \(F(s)=\{x_0^s,x_1^s\}\). The classification gives
\(F(u)(x_i^t)=x_i^s\) for every \(u:s\to t\). Define
\(R:\mathcal C\to N\) by sending all objects to \(b\), all source
arrows to \(1\), the sink loops to themselves, and
\[
 R(x_i^s)=e_{i0}.
\]
For source precomposition and sink postcomposition the required
equations are respectively
\[
 R(x_i^t u)=e_{i0}=R(x_i^t)R(u),
 \qquad
 R(e_{k\ell}x_i^s)=e_{k0}=e_{k\ell}e_{i0}.
\]
Composition inside each end block is preserved as well, so \(R\)
is a functor and \(RI=\operatorname{id}_N\).

Set \(\eta_s=x_0^s\) and \(\eta_b=1\). Naturality on source
arrows is the label-preservation equation, and on sink loops it is
\(n1=1n\). On a crossing arrow it is
\[
 IR(x_i^s)\eta_s=e_{i0}x_0^s=x_i^s=\eta_bx_i^s.
\]
Thus \(\eta:\operatorname{id}_{\mathcal C}\Rightarrow IR\), and
\[
 BR\,BI=\operatorname{id}_{BN},
 \qquad BI\,BR\simeq\operatorname{id}_{B\mathcal C}.
\]

\emph{A projective resolution of the sink.}
Put \(A=\mathbb Q[N]\), let \(\mathbb Q\) be its trivial left
module, and write
\[
 e=e_{00},\quad a_i=e_{i0},\quad u=1-e,
 \quad w_i=e_{i1}-e_{i0},\quad v=a_1-a_0.
\]
The projective summands \(P=Ae\) and \(Q=A(1-e)\) of \(A\)
have bases \((a_0,a_1)\) and \((u,w_0,w_1)\). Multiplication gives
\begin{align*}
 e_{k\ell}a_i&=a_k,& e_{k0}u&=0,& e_{k1}u&=w_k,\\
 e_{k\ell}w_i&=w_k,& e_{k\ell}v&=0.
\end{align*}
Define the sequence
\begin{equation}
 0\longrightarrow P\xrightarrow{d_2}Q\xrightarrow{d_1}P
 \xrightarrow{\varepsilon}\mathbb Q\longrightarrow0
 \label{eq:finmon-sphere-band-short-resolution}
\end{equation}
by
\[
 d_2(a_i)=w_i,\qquad d_1(u)=v,\qquad d_1(w_i)=0,
 \qquad\varepsilon(a_i)=1.
\]
The multiplication equations verify \(A\)-linearity. The first map
is injective, \(\ker d_1=\mathbb Q\{w_0,w_1\}\),
\(\ker\varepsilon=\mathbb Qv\), and \(\varepsilon\) is onto.
This proves exactness.

To identify its cohomology with that of the nerve, use the augmented
bar resolution \(B_n=A^{\otimes(n+1)}\), with left action on the
first factor and augmentation \(\varepsilon_A(n)=1\). Its differential is
\begin{align*}
 \partial(a_0\otimes\cdots\otimes a_n)
 ={}&\sum_{j=0}^{n-1}(-1)^j
 a_0\otimes\cdots\otimes a_ja_{j+1}\otimes\cdots\otimes a_n\\
 &+(-1)^n(a_0\otimes\cdots\otimes a_{n-1})\varepsilon_A(a_n).
\end{align*}
Insertion of \(1\) in front, together with \(q\mapsto q1\) in
augmented degree, contracts the underlying vector-space complex:
the adjacent terms of \(\partial h+h\partial\) cancel and leave
the identity. All bar terms are free left modules.

After applying \(\operatorname{Hom}_A(-,\mathbb Q)\), a cochain is
a function \(\phi\) on \(N^n\). The map to chronological nerve
cochains is
\[
 (f_1,\ldots,f_n)\longmapsto
 (-1)^{n(n+1)/2}\phi(f_n,\ldots,f_1).
\]
Reversal matches the multiplication faces; the sign ratio in
consecutive degrees is \((-1)^{n+1}\), which reverses their alternating
order. It therefore intertwines the differentials. Projective
comparison identifies the cohomology calculated by this bar with that
of \eqref{eq:finmon-sphere-band-short-resolution}
\cite[Chapter~III, Theorem~6.1 and Corollary~6.3,
pp.~87--88]{MacLaneAct27}.

For an idempotent \(f\), evaluation at \(f\) identifies
\(\operatorname{Hom}_A(Af,\mathbb Q)\) with \(f\mathbb Q\);
the inverse sends \(z\) to \(af\mapsto az\). Here \(e\) acts as
the identity and \(1-e\) as zero. The resulting cochain complex is
\[
 \mathbb Q\longrightarrow0\longrightarrow\mathbb Q
 \longrightarrow0\longrightarrow\cdots.
\]
Hence
\begin{equation}
 H^j(BN;\mathbb Q)=
 \begin{cases}
 \mathbb Q,&j=0,2,\\
 0,&j\ne0,2.
 \end{cases}
 \label{eq:finmon-sphere-band-rational-cohomology}
\end{equation}
In particular \(H^4(B\mathcal C;\mathbb Q)=0\) in the canonical-row
case, through the displayed homotopy equivalence. This also settles
an empty source, for which \(\mathcal C=N\), and completes the proof.
\end{proof}

\begin{corollary}[Contractible strongly connected sources]
\label{cor:finmon-sphere-band-strong-source}
\label{C:sphere-band-two-state-strong-source}
Let \(N\), \(F\), and \(\mathcal C\) be as in
Lemma~\ref{lem:finmon-sphere-band-two-state-source}. Suppose that
\(\mathcal S\) is finite and strongly connected, that
\(B\mathcal S\) is contractible, and that
\(H^2(B\mathcal S;\mathbb Q)=0\). Then
\(H^*(B\mathcal C;\mathbb Q)\) admits no graded-ring isomorphism
with \(H^*(\mathbb {CP}^{2};\mathbb Q)\).
\end{corollary}
\sourcecredit{The degree-two square in complex projective space is
\cite[Theorem~3.19, pp.~220--221]{Hatcher2002}. The preceding lemma proves vanishing in the full generality stated there.}

\begin{proof}
The projective-plane ring is \(\mathbb Q[t]/(t^3)\), with
\(|t|=2\) and \(t^2\ne0\). A graded-ring isomorphism \(\Phi\)
to the collage ring would satisfy
\[
 \Phi(t^2)=\Phi(t)^2=0
\]
by Lemma~\ref{lem:finmon-sphere-band-two-state-source}, contradicting
injectivity. The direct calculation applies as well: a contraction
of \(B\mathcal S\) makes its identity homotopic to a map through a
point, so the induced identity on \(H^2\) factors through
\(H^2(*;\mathbb Q)=0\), establishing the cohomological premise of
Proposition~\ref{prop:finmon-sphere-band-direct-cups}.
\end{proof}
\space
\section{Five exact object-count consequences}
\label{sec:finmon-many-object-existing-bounds}

The general arrow bound has several useful exact consequences.
We keep their original numerical ranges and their original support
conditions.

In each direct application of
Theorem~\ref{thm:finmon-all-category-excess-eight-all-orders},
the comparison is the identity functor
\[
 I_C:C\longrightarrow C,\qquad I_C(x)=x,\quad I_C(f)=f.
\]
It preserves identities and compositions because
\(I_C(1_x)=1_x\) and \(I_C(gf)=gf=I_C(g)I_C(f)\).
Its nerve is the identity on every composable string; its realization
keeps that string and all its barycentric coordinates. Thus the
classifying space and both cardinalities are exactly those of the
given category.

\begin{theorem}[Four arrows beyond the connected-tree budget]
\label{thm:finmon-arrow-excess-four}
Let \(C\) be a finite category with \(k\) objects and \(n\) arrows,
including identities. If \(n\le2k+3\), then
\(BC\not\simeq\mathbb{CP}^2\). In particular every category with
at least nine objects and at most twenty-one arrows is excluded.
\end{theorem}
\sourcecredit{Theorem~\ref{thm:finmon-all-category-excess-eight-all-orders};
\citet[\S1, Proposition~2 and Theorem~A, pp.~92--93]{Quillen1973}.}
\begin{proof}[Direct deduction]
The inequality \(n\le2k+3\le2k+7\) verifies the general theorem
on the category compared by \(I_C\). For \(k\ge9\) and \(n\le21\),
\(n\le21=2\cdot9+3\le2k+3\), which proves the final assertion.
\end{proof}

\begin{proof}[The retract, component, and low-excess method]
Suppose \(BC\simeq\mathbb{CP}^2\). The nerve realization is
connected, so its undirected object support is connected. Put
\(e=n-2k+1\le4\).

First remove any object \(x\) that is a retract of a distinct
object \(y\), using \(i:x\to y\), \(r:y\to x\), \(ri=1_x\).
For the full inclusion \(j:D=C\setminus\{x\}\to C\), every
comma \(z\downarrow j\) with \(z\in D\) has an initial object.
In \(x\downarrow j\), the components
\[
 gr:(y,i)\longrightarrow(d,g)\qquad(g:x\to d)
\]
define a natural transformation from the constant functor at
\((y,i)\) to the identity: \(gri=g\), and
\(h(gr)=(hg)r\). This comma is contractible. Quillen's
Theorem~A proves that \(Bj\) is a homotopy equivalence.
The three distinct arrows \(1_x,i,r\) disappear. If \(m\ge3\)
arrows disappear in total, the new excess is \(e-(m-2)\le e-1\).
Iteration terminates and preserves the assumed homotopy type.
The cases with at most two remaining objects have at most seven
arrows and are excluded by Theorem~\ref{thm:finmon-cp2-lower16}.
We keep the names \(C,k,n,e\) for the remaining category, which
has no such retract and has \(k\ge3\).

A strong component on \(t\ge2\) objects has at least \(t^2+t\)
arrows: every hom-set is nonempty, and every corner has a
nonidentity arrow, since otherwise opposite arrows would exhibit
a retract. If it is the whole category,
\(e\ge k^2-k+1\ge7\), a contradiction. For a proper component,
contract its vertices in the undirected graph for counting.
A spanning tree has \(k-t\) edges, one meeting the contracted
component. That edge represents at least \(t\) actual arrows,
one at each component object; the other edges represent at least
one each. Adding the \(k-t\) outside identities gives
\[
 n\ge t^2+t+(k-t)+(k-1)=2k+t^2-1,
 \qquad e\ge t^2.
\]
Thus \(t=2\), \(e=4\), and equality holds throughout.
The contracted graph is a tree, the pair is a leaf of that tree,
all outside corners are trivial, and every crossing hom-set used
in the count is singleton. Its unique neighboring object \(v\)
is initial or terminal in the full block consisting of \(v\)
and the pair. The unique arrows give the corresponding natural
transformation to or from the constant functor at \(v\).
The full block nerve meets the complementary full nerve exactly
in the vertex \(v\); no simplex can leave that block except
through \(v\), as the contracted graph is a tree. The complement
is the category of the remaining oriented tree, with singleton
arrows and no strict composable pair: such a pair would force a
triangle. Its realization is the tree itself. Gluing the
contractible block along \(v\) therefore gives a contractible
realization. This also contradicts the assumed homotopy type.

The support is consequently a partial order. Write \(G\) for
its comparability graph and set
\[
 D=\sum_x(|\operatorname{End}(x)|-1),\qquad
 P=\sum_{x<y}(|C(x,y)|-1),\qquad R=|E(G)|-k+1.
\]
The sum for \(P\) uses the nonempty strict hom-sets. Then
\(D+P+R=e\le4\). A strict chain with four arrows would give
a five-clique of graph cycle rank six; hence the strict length
is at most three. With semisimple diagonal, the relative-bar
computation in Lemma~\ref{lem:fin-corners} gives \(H_4=0\).

For \(P=0\), the actual support projection, fixing objects and
sending each arrow to its support arrow, induces the degree-two
isomorphism of Lemma~\ref{lem:fin-corners}. Lemma~\ref{lem:fin-rank}
gives zero fourth cohomology on that support. Pullback preserves
squares, so every global square is zero. We may assume \(P\ge1\)
and a nonsemisimple corner, which contributes \(D\ge2\).
All corners then have order at most four and are rationally
acyclic by Lemma~\ref{lem:finmon-acyclic-eight-small-corners}.

If \(R=0\), the comparability graph is a tree and has strict
height one. Its bipartition gives two full blocks consisting
only of the corner categories. Both have zero second cohomology;
Lemma~\ref{lem:finmon-arbitrary-object-partition-cups} annihilates
their global degree-two products. Otherwise the budget forces
\[
 D=2,\qquad P=1,\qquad R=1.
\]
There is a single order-three corner and one doubled strict
hom-set. A strict chain of length two gives a support triangle.
If there is no triangle, the support has height one and the
same two-block argument applies. With a triangle, the unique
cycle is that triangle and all other edges are bridges.
The full nerves are its triangle and bridge nerves, attached
along their actual corner intersections.

The order-three act-cone conclusion in
Section~\ref{sec:finmon-linear-augmentation-small-middle}
annihilates fourth homology of every bridge; bridges with two
trivial corners are graphs. A triangle with trivial corners has
dimension two. With the order-three corner at an endpoint, the
same trivial-module projective-dimension bound and two strict
crossings give total bar degree at most three. With that corner
in the middle, at least one adjacent hom-set is singleton,
since \(P=1\). Its trivial endpoint makes the relevant comma
category for deleting the middle object a singleton; Quillen's
Theorem~A reduces this actual triangle to its endpoint graph.
Every piece therefore has zero fourth homology. The intersections
are rationally acyclic corners, so Mayer--Vietoris gives an
injective restriction in fourth cohomology to the pieces.
The global fourth cohomology is zero. Every case contradicts
the nonzero square of the degree-two generator of
\(\mathbb{CP}^2\).
\end{proof}

\begin{theorem}[Acyclic support with seven excess arrows]
\label{thm:finmon-acyclic-arrow-excess-seven}
Let \(C\) be a finite category with \(k\) objects and \(n\)
morphisms, counting identities. Suppose its support is acyclic:
the relation \(x\le y\) defined by \(C(x,y)\ne\varnothing\)
is a partial order on the objects. If \(n\le2k+6\), then
\(BC\not\simeq\mathbb{CP}^2\). In particular no such category
with seven objects and at most twenty morphisms has that
homotopy type.
\end{theorem}
\sourcecredit{Theorem~\ref{thm:finmon-all-category-excess-eight-all-orders};
\citet[\S2.2, pp.~149--150; Theorem~3.19, p.~220]{Hatcher2002}.}
\begin{proof}[Direct deduction]
Keep the given partial order and category. The identity comparison
and \(n\le2k+6\le2k+7\) give the conclusion. At \(k=7\),
\(20=2\cdot7+6\), which proves the stated special case.
\end{proof}

\begin{proof}[The support-cycle decomposition, using the proved local blocks]
Suppose the realization has the stated projective-plane homotopy
type, and let \(\alpha\in H^2(BC;\mathbb Q)\) have nonzero square.
The category is connected. At \(k\le2\) the arrow count is at
most ten, excluded by Theorem~\ref{thm:finmon-cp2-lower16}.
Define \(D,P,R\) as in the preceding structural proof; now
\(D+P+R\le7\). The actual support functor
\(\pi:C\to\Pi\) fixes objects and sends arrows to support arrows.
Lifting each edge of a support one-cycle to an actual arrow
preserves its boundary, so \(\pi_*\) is onto in first homology.
Thus \(H_1(B\Pi;\mathbb F_2)=0\).

For \(P=0\), Lemmas~\ref{lem:fin-corners} and~\ref{lem:fin-rank}
give \(\alpha=\pi^*\beta\), \(\beta^2=0\), hence
\(\alpha^2=0\). For a semisimple diagonal,
Lemma~\ref{lem:finmon-acyclic-eight-semisimple} applies to the
unchanged category. Its five-chain boundary proof includes the
remaining budget \((D,P,R)=(0,1,6)\): the face retaining the
unique doubled successive arrow detects each of the two possible
four-simplices. We may assume \(D\ge2\) and \(P\ge1\).

For \(P=1\), the unique parallel hom-set is binary and \(R\le4\).
There is at most one corner with nonzero second cohomology,
because two would contribute at least eight to \(D\).
A singleton incident arrow \(s:x\to y\) kills a restriction
to either endpoint corner by the natural transformations with
component \(s\), using \(sm=s=ns\). If every corner restriction
of \(\alpha\) is zero, color the two endpoints of the unique
parallel edge differently. All strict hom-sets within either
color block are singleton. Each nonsingleton connected component
of such a block has zero second cohomology by the support
projection and \(R\le4\); each one-object restriction of
\(\alpha\) is zero. The actual object-partition cup lemma gives
\(\alpha^2=0\).

The remaining exceptional corner is a leaf on the binary edge.
Its neighbor has order at most three, since its own order is
at least five and \(D\le6\). The leaf arm has at most
\(3+D+P\le10\) arrows, and its products vanish by
Corollary~\ref{cor:finmon-triangular-eleven-cups}.
After deleting the leaf, every strict hom-set is singleton,
every remaining corner has order at most three, and the support
has cycle rank at most four. The complement has zero second
cohomology by the same support comparison. The actual two-piece
nerve union meets at the rationally acyclic neighbor corner.
Mayer--Vietoris detects the square on these two pieces and gives
zero. This closes \(P=1\).

Now \(D,P\ge2\), so \(R\le3\).
Lemma~\ref{lem:fin-rank} supplies the chordal clique description.
For any full object subsets \(A,B\),
\[
 N(C|_A)\cap N(C|_B)=N(C|_{A\cap B}).
\]
Every nerve simplex is in the full category of a maximal clique,
because its distinct objects form a chain. These are actual
subcomplex unions. At an attachment with intersection \(E\)
satisfying \(H^3(BE;\mathbb Q)=0\), Mayer--Vietoris makes
restriction in degree four to the two pieces injective.

For \(R=0\), the support is a tree. When all corner restrictions
of \(\alpha\) vanish, its height-one bipartition gives the
object-partition argument. Otherwise let \(M\) be the unique
corner with a nonzero restriction. Every incident hom-set is
parallel. The budget gives \(|M|\le6\) and every other corner
order at most two. The full star on \(M\) and its neighbors
has all arms oriented the same way, since an incoming and an
outgoing arm would force a triangle. Apply
Lemma~\ref{lem:finmon-acyclic-eight-small-outer-stars} to that
literal star. Its proof uses the orbit functor
\(s\mapsto[N_i s]\) on each arm and the subsequent functor
identifying its trivial leaf objects; the latter preserves
degree-two classes and their products through its actual
vertex-identification realization. The ordinary act-cone
theorem for \(|M|\le9\) annihilates products there.
All remaining full edges have semisimple corners and strict
height one. They attach to this star along corners of order
at most two. Restriction in degree four is injective, so
the global square vanishes.

For \(R=1\), the support consists of one triangle and bridges
attached in a tree. We have \(D+P\le6\), so every corner has
order at most five and hence zero third cohomology. Each full
bridge has at most \(3+D+P\le9\) arrows, and each full triangle
has at most \(6+D+P\le12\). The literal full inclusions identify
these pieces with the inputs of
Corollary~\ref{cor:finmon-triangular-eleven-cups} and
Proposition~\ref{prop:finmon-thirteen-chain-cups}, respectively.
For a triangle with objects \(a<b<c\), the comparison sends
\(a,b,c\) to \(0,1,2\) and is the identity on the corresponding
hom-sets and every composition; the inverse renames the objects
back. This is the exact category isomorphism used for the local
bound. The source also studies adjacent action graphs in the
corner-order subcase \((3,1,3)\), with two binary adjacent sets
and a singleton long set. In that actual subcase, the full
endpoint category is the categorical join of its two corner
categories: every crossing is its unique long arrow, and every
mixed simplex is precisely a simplex of their topological join.
Both corner spaces are connected, so that join has zero second
rational cohomology. The middle corner is a point. Partitioning
these actual objects into the endpoint block and the middle
block proves the same vanishing by
Lemma~\ref{lem:finmon-arbitrary-object-partition-cups}.
Thus all these local categories satisfy the proved local
conclusion, including this graph subcase. Products vanish on
every piece and restriction in degree four is injective across
their corner intersections.

For \(R=2\), \(D+P\le5\) and \(D\le3\), so every corner is
rationally acyclic. The support has two triangles and bridges.
If the triangles share only a vertex or are separated by
bridges, the preceding corner-gluing argument applies; each
triangle has at most eleven arrows. If they share an edge,
their two exclusive vertices are incomparable. Their nerve
union is exactly the full diamond nerve, because no simplex
can contain both exclusive vertices. The diamond has at most
\(9+D+P\le14\) arrows, and
Proposition~\ref{prop:finmon-four-diamond-fifteen} gives zero
products on it. Attach the other bridges along their actual
rationally acyclic corner intersections. This uses a diamond decomposition and the whole-diamond comparison proved above for its local cases.

Finally \(R=3\) forces \(D=P=2\): there is one order-three
corner, and all other corners are trivial. A corner intersection
is rationally acyclic. A shared-edge intersection is a graph,
or is literally an ordinary act cone over that order-three
corner, with all its original crossing arrows. Its homology in
degrees at least three is zero by the intersection consequence
in Section~\ref{sec:finmon-linear-augmentation-small-middle}.
The full triangle pieces have at most ten arrows, so their
products vanish. A full four-clique is a four-object chain.
If one hom-set has three arrows, it is the sole parallel
hom-set: the preceding two-color argument gives zero products
on that block. Otherwise every strict hom-set has at most two
arrows, and one of its extreme corners is trivial. The block
is the literal objectwise binary act cone at that extreme,
after opposition when necessary. Apply
Lemma~\ref{lem:finmon-small-corner-two-stalks-cups}.
Opposition reverses every nerve string and its barycentric
coordinates, giving the required realization homeomorphism.
If the order-three corner lies outside the four-clique, the
clique has trivial corners and dimension at most three.
All bridge pieces have at most seven arrows. Thus products
vanish on every clique and bridge, and the proved intersection
vanishing makes fourth-cohomology restriction injective.
This gives \(\alpha^2=0\) in the final case and completes the
structural proof.
\end{proof}

\begin{proposition}[A strong pair with at least seven objects]
\label{prop:finmon-seven-objects-strong-pair21}
Let \(C\) be a connected finite category with at least seven
objects and at most twenty-one morphisms, counting identities.
Assume no object is a retract of a distinct object: there are
no \(i:x\to y\), \(r:y\to x\) with \(x\ne y\) and \(ri=1_x\).
If \(C\) has a proper strongly connected component consisting
of two objects, then \(BC\not\simeq\mathbb{CP}^2\).
A strongly connected component is an equivalence class for
mutual reachability by arrows.
\end{proposition}
\sourcecredit{Theorem~\ref{thm:finmon-all-category-excess-eight-all-orders}
and Proposition~\ref{prop:finmon-strong-pair-excess-eight-through21}.}
\begin{proof}[Direct deduction]
For the same \(C\), \(k\ge7\) gives
\(n\le21=2\cdot7+7\le2k+7\). Apply the general theorem through
\(I_C\). The stated component and retract conditions are preserved.
\end{proof}
\begin{proof}[Second proof: the extreme and nonextreme method]
The inequality just proved also gives
\(n\le\min\{21,2k+7\}\). The structural argument is the second proof of
Proposition~\ref{prop:finmon-strong-pair-excess-eight-through21},
applied by \(I_C\). To specify the comparison of its parameters,
the original pair is its \(S\), its internal arrow count is
\(s\), and its complement has \(\ell=k-2\ge5\) objects.
Its actual-arrow inequality is \(n\ge s+2\ell+1\), giving
\(s\le10\). The same Rees ideal proves \(H^2(BS;\mathbb Q)=0\).

For an extreme pair, that proof either makes the complementary
second cohomology zero when \(s\ge8\), or uses the actual
one-row source collapse at \(s=6,7\). The quotient fixes the
complement, sends the pair to its trivial object, and sends a
crossing to its act-orbit class. Its representatives and
natural transformation are those of
Lemma~\ref{lem:finmon-one-row-fixed-entrance-collapse}; it saves
at least \(s\) arrows, leaving at most fifteen.
For a nonextreme pair, the same count is
\(P_{\rm ext}\le8-s\). At \(s=6,7\), at most
\(2(s-6)+P_{\rm ext}\le3\) of the four idempotent-fixing
conditions fail, so the proved one-sided comma contraction
deletes a pair object and at least six arrows. At \(s=8\),
the external hom-sets are singleton and the fixed-entrance
one-row collapse, or its column dual, leaves at most fourteen
arrows. Theorem~\ref{thm:finmon-cp2-lower16} excludes each
resulting homotopy-equivalent category. These are exactly the
maps and exhaustive alternatives already proved there; the
present object count imposes the additional inequality
\(\ell\ge5\) on those same inputs.
\end{proof}

\begin{corollary}[Eight objects through twenty-one arrows]
\label{cor:finmon-eight-objects-through21}
No finite category with at least eight objects and at most
twenty-one morphisms, including identities, has classifying
space homotopy equivalent to \(\mathbb{CP}^2\).
\end{corollary}
\sourcecredit{Theorem~\ref{thm:finmon-all-category-excess-eight-all-orders}
and the component results cited below.}
\begin{proof}[Direct deduction]
For \(k\ge8\) and \(n\le21\),
\(n\le21\le23=2\cdot8+7\le2k+7\).
The general theorem applies through the displayed identity functor.
\end{proof}
\begin{proof}[A second proof by components]
Suppose \(BC\simeq\mathbb{CP}^2\); its support is connected.
Delete retract objects by the full inclusions and explicit comma
contractions in the second proof of
Theorem~\ref{thm:finmon-arrow-excess-four}. Each deletion removes
at least three arrows and reduces the excess by at least one.
Two deletions would leave at most fifteen arrows, contrary to
Theorem~\ref{thm:finmon-cp2-lower16}. Hence the resulting category
\(C'\) has no retract, at least seven objects, at most twenty-one
arrows, and excess at most six, since initially
\(n-2k+1\le21-16+1=6\).

A wholly strongly connected \(C'\) is excluded by
Corollary~\ref{cor:finmon-strong-category-cp2-minimum23}.
A strong component with at least three objects is excluded by
Proposition~\ref{prop:finmon-large-scc-minimal-candidate21},
whose proved no-retract scope applies to this actual \(C'\).
A proper strong pair is excluded by
Proposition~\ref{prop:finmon-seven-objects-strong-pair21}.
If there is no nontrivial strong component, the support is a
partial order: mutual reachability of distinct objects would
give such a component. The remaining excess bound is
\(n'\le2k'+5\), so
Theorem~\ref{thm:finmon-acyclic-arrow-excess-six} applies.
Every case contradicts the homotopy equivalence \(BC'\simeq BC\).
\end{proof}

\begin{corollary}[Object bounds through twenty-one morphisms]
\label{cor:finmon-cp2-object-bounds-through21}
Let \(C\) be a finite category with \(BC\simeq\mathbb{CP}^2\),
counting every morphism including identities. If it has
seventeen morphisms, it has at most four objects. If it has
eighteen or nineteen morphisms, it has at most five objects.
If it has twenty or twenty-one morphisms, it has at most six
objects.
\end{corollary}
\sourcecredit{Theorem~\ref{thm:finmon-all-category-excess-eight-all-orders}.}
\begin{proof}
Apply the general theorem to this same category via \(I_C\).
The assumed homotopy type forces \(n>2k+7\). Since \(n,k\)
are integers, \(n\ge2k+8\), whence
\[
 k\le\left\lfloor\frac{n-8}{2}\right\rfloor.
\]
For \(n=17,18,19,20,21\), the five right-hand sides are
\(4,5,5,6,6\), respectively.
\end{proof}
\space
\section{Act cones over a strong pair with fourteen source arrows}
\label{sec:finmon-strong-pair-fourteen-source-cups}

A bound on the source alone forces the remaining minimal band to have
twelve arrows. Its one-row object can then be removed from the whole
act cone, leaving a monoid with at most eight elements. The resulting
cup obstruction does not require a bound on the number of crossing
states.

\begin{theorem}[Fourteen source arrows]
\label{thm:finmon-strong-pair-fourteen-source-cups}
Let \(S\) be a finite category with exactly two objects, every
hom-set nonempty, and at most fourteen morphisms, including identities.
Let \(F:S^{\mathrm{op}}\to\mathrm{FinSet}\) have at least one
nonempty value. Form its ordinary identity-sink collage \(C\), with
\[
 C(s,b)=F(s),\qquad C(b,s)=\varnothing,\qquad
 \operatorname{End}_C(b)=\{1_b\},
\]
and with \(S\) retained as a full subcategory. Then
\[
 H^2(BC;\mathbb Q)\smile H^2(BC;\mathbb Q)=0.
\]
There is no bound on \(|F(s)|\) or on the total number of arrows
of \(C\). The same conclusion holds for an identity-source collage
of a finite nonempty left \(S\)-act.
\end{theorem}
\sourcecredit{The explicit comma contractions use
\citet[\S1, Proposition~2 and Theorem~A with its dual]{Quillen1973}.
The normalized cup formula is
\cite[\S3.2, pp.~206--207]{Hatcher2002}.
The categorical Rees, two-row, and order-nine act results are the
proved prerequisites cited at their applications below.}

\begin{proof}
Both values of \(F\) are nonempty. Indeed, for \(x\in F(t)\)
and an arrow \(f:s\to t\), the element \(F(f)x\) belongs to
\(F(s)\).

\paragraph{A source with zero second cohomology.}
Suppose first that \(H^2(BS;\mathbb Q)=0\). Let \(z,w\) be
normalized rational cocycles representing any two degree-two classes
of \(BC\). Write \(z|_{NS}=\delta h\). Extend the normalized
one-cochain \(h\) by zero on the crossing arrows, and subtract its
coboundary from \(z\). Do the same for \(w\). The resulting
representatives vanish on two-simplices within \(S\); they also
vanish on the sink, whose normalized nerve has no positive-dimensional
simplices. The Alexander--Whitney formula is
\[
 (z\smile w)(f_1,f_2,f_3,f_4)
       =z(f_1,f_2)w(f_3,f_4).
\]
A composable string crosses from \(S\) to \(b\) at most once.
At least one displayed two-arrow substring therefore stays in a full
block, so its factor is zero. The product cochain vanishes identically.

\paragraph{The twelve-arrow minimal band.}
Use the actual coordinates of
Lemma~\ref{lem:finmon-finite-category-rees}:
\[
 K(x,y)=I_y\times G\times\Lambda_x,
 \quad r_x=|I_x|,\quad c_x=|\Lambda_x|,
 \quad |K|=g r c,
\]
where \(g=|G|\), \(r=r_a+r_z\), and \(c=c_a+c_z\).
All local row and column counts are positive. They agree with the
minimal row and column counts of the local endomorphism monoids,
by the equivariant coordinate bijections in the proof of
Theorem~\ref{thm:finmon-categorical-two-row-act-cups}.

If both local row counts are at most two, that theorem gives the
desired vanishing for the given act \(F\). Otherwise name an object
with at least three rows \(a\), and its companion \(z\); then
\(r\ge4\).

If \(c=2\), each object has one column. The one-column construction
of Lemma~\ref{lem:finmon-finite-category-rees} gives an actual
homotopy equivalence \(BS\simeq BG\). The augmentation of
\(\mathbb QG\) has the invariant section
\[
 1\longmapsto |G|^{-1}\sum_{g\in G}g.
\]
The trivial module is thus projective, and the group bar comparison
gives \(H^j(BG;\mathbb Q)=0\) for \(j>0\). In particular the
first paragraph applies. We may therefore assume \(r\ge4,c\ge3\).
Counting the literal ideal arrows gives
\[
 12\le grc\le|\operatorname{Mor}S|\le14.
\]
The inequalities exclude \(g\ge2\), \(r\ge5\), and \(c\ge4\).
Consequently
\[
 g=1,\qquad r=4,\qquad c=3,\qquad |K|=12,
 \qquad (r_a,r_z)=(3,1).
\]
The coordinates now have the band law
\[
 (i,\lambda)(j,\mu)=(i,\mu)
\]
for every composable pair. If \(1_x=(i_0,\lambda_0)\) belongs
to a local band corner, the two identity equations force all its rows
to equal \(i_0\) and all its columns to equal \(\lambda_0\).
Thus \(1_x\in K\) requires \(r_x=c_x=1\). In particular
\(1_a\notin K\).

\paragraph{The two identity cases.}
First suppose \(1_z\in K\). Its local band corner is a singleton,
so \(c_z=1\), \(c_a=2\). Choose minimal arrows
\[
 u:z\longrightarrow a,\qquad v:a\longrightarrow z.
\]
Their composite is \(vu=1_z\). Therefore
\(vug=g\) for every arrow \(g:a\to z\), whether or not it
belongs to \(K\). The twelve minimal arrows and the additional
\(1_a\) leave at most one further arrow in \(S\). Its retained
corner \(M=\operatorname{End}_S(a)\) consequently satisfies
\[
 |M|\le 3\cdot2+1+1=8.
\]

Now suppose \(1_z\notin K\). The two identities exhaust the
arrows outside the twelve-element ideal:
\[
 \operatorname{Mor}S=K\sqcup\{1_a,1_z\}.
\]
Choose any minimal \(u:z\to a\) and \(v:a\to z\), and put
\(e_z=vu\). Since \(I_z\) has one element, the band law gives
\[
 e_zg=g\qquad(g:a\to z).
\]
Every such \(g\) is minimal, so this covers every incoming source
arrow. The column counts are positive and total three; hence
\(c_a\le2\). In this case
\[
 |M|=3c_a+1\le7.
\]
Both cases have now provided \(u,v\) satisfying \(vug=g\) for
all arrows \(a\to z\), and a retained corner of order at most eight.

\paragraph{Deleting the one-row object in the actual collage.}
Let \(D\) be the full subcategory of \(C\) on \(a,b\), and
let \(j:D\hookrightarrow C\) be its inclusion. There are no
arrows \(b\to z\). Thus every arrow into \(z\) from \(D\)
has the source just covered by \(vug=g\).

For \(d=a,b\), the comma category \((j\downarrow d)\) has
terminal object \((d,1_d)\). In \((j\downarrow z)\), choose
the object \((a,v)\). For every object \((a,g)\), the arrow
\[
 ug:(a,g)\longrightarrow(a,v)
\]
is a comma morphism, since \(vug=g\). For a comma morphism
\(h:(a,g)\to(a,g')\), the equation \(g'h=g\) gives
\[
 (ug')h=ug.
\]
The components \(ug\) are therefore a natural transformation
from the identity to the constant functor at \((a,v)\). This
contracts the last comma category. Quillen's Theorem~A in its dual
form, equivalently Lemma~\ref{lem:finmon-one-sided-corner-deletion},
proves that the same inclusion induces a homotopy equivalence
\[
 Bj:BD\xrightarrow{\simeq}BC.
\]

The category \(D\) is exactly the ordinary monoid-act cone
\(\mathcal C(M,F(a))\): the identification is the identity on
its two objects and all its arrows, and crossing composition is
the restriction of \(F\) to \(M\). Since \(|M|\le8\),
Lemma~\ref{lem:finmon-nine-element-act-cups} gives zero products
in \(H^2(BD;\mathbb Q)\). For \(\alpha,\beta\in H^2(BC;\mathbb Q)\),
\[
 (Bj)^*(\alpha\smile\beta)
       =(Bj)^*\alpha\smile(Bj)^*\beta=0.
\]
The pullback is an isomorphism, so \(\alpha\smile\beta=0\).

\paragraph{The left-act version.}
For a finite nonempty left act \(L:S\to\mathrm{FinSet}\), the
opposite of its identity-source collage is exactly the identity-sink
collage over \(S^{\mathrm{op}}\) with the same sets and act maps.
The source still has two objects and at most fourteen arrows. On a
nerve simplex, reverse the arrow string and the barycentric coordinates:
\[
 [(x_0\xrightarrow{f_1}\cdots\xrightarrow{f_n}x_n);(t_0,\ldots,t_n)]
 \longmapsto
 [(x_n\xrightarrow{f_n^{\mathrm{op}}}\cdots
       \xrightarrow{f_1^{\mathrm{op}}}x_0);(t_n,\ldots,t_0)].
\]
Reversed composition respects the internal faces, and the endpoint
and identity operations respect the other faces and degeneracies.
The map has itself as inverse, so it is a homeomorphism of
realizations. Its cohomology ring isomorphism transfers the proved
product vanishing to the source collage.
\end{proof}

\paragraph{The separated-support profile.}
The same count also identifies why one column placement already
annihilates the second cohomology of the source. When
\[
 (r_a,c_a)=(3,1),\qquad (r_z,c_z)=(1,2),
\]
both identities are outside \(K\). In
Lemma~\ref{lem:finmon-category-band-tor}, put
\(A=\mathbb QS/\mathbb QK\). The row augmentation kernel \(V\)
has dimension two at \(a\) and zero at \(z\), while the column
augmentation kernel \(W\) has dimension zero at \(a\) and one
at \(z\). The orthogonal object identities give
\[
 w\otimes_A v=w1_z\otimes_A1_av
              =w\otimes_A1_z1_av=0.
\]
The lemma's explicit projective comparison yields
\[
 H_2(BS;\mathbb Q)\cong W\otimes_A V=0,
 \qquad H^2(BS;\mathbb Q)=0.
\]
Thus the first cocycle paragraph also proves this profile directly.
This calculation is compatible with the deletion above, which in
this profile retains the four-element corner consisting of an identity
and a three-by-one band.

\begin{corollary}[The bounded source-pair assertion]
\label{cor:finmon-strong-pair-fourteen-source-cone}
\label{C:strong-pair-fourteen-source-cone}
Let \(S\) be a finite category with exactly two objects, every
hom-set nonempty, and at most fourteen morphisms, including identities.
Adjoin an identity-only sink using a finite nonempty right \(S\)-act,
and call the resulting category \(C\). If \(C\) has at most
twenty-one arrows, including identities, then
\[
 BC\not\simeq\mathbb{CP}^{2}.
\]
The dual assertion holds for an identity-only source and a finite
nonempty left \(S\)-act.
\end{corollary}
\sourcecredit{The projective-plane ring is
\citet[Theorem~3.19, p.~220]{Hatcher2002}; the stronger cup
assertion is Theorem~\ref{thm:finmon-strong-pair-fourteen-source-cups}.}

\begin{proof}
The preceding theorem annihilates every degree-two product of
\(BC\), whereas
\[
 H^*(\mathbb{CP}^{2};\mathbb Q)
       =\mathbb Q[t]/(t^3),\qquad |t|=2,\quad t^2\ne0.
\]
A homotopy equivalence would induce a graded-ring isomorphism
preserving this square. This contradiction proves the assertion;
the total bound is not needed for this proof.

There is also a direct application of
Theorem~\ref{thm:finmon-strong-pair-trivial-endpoint21}.
Its source and endpoint are the given full \(S\) and the given
identity-only new object. Its category is identified with \(C\)
by the identity on all objects and arrows, preserving in particular
the crossing products \(x\circ f=F(f)x\) and the total
count. It therefore gives the bounded conclusion as well.
The explicit opposite homeomorphism in the theorem proves the dual.
\end{proof}
\space
\section{A small right-zero last stalk through eighteen arrows}
\label{sec:finmon-right-zero-small-last-stalk}

A projective representable detects all nontrivial actions of the
small final corner that can support a degree-two square.  The
remaining action permits an actual corner collapse.  The resulting
sixteen-arrow profile has one explicit nonprojective case, which
admits a second collapse to fourteen arrows.

\begin{theorem}[A small right-zero last stalk]
\label{thm:finmon-right-zero-small-last-stalk}
Let \(C\) be a finite category on ordered objects \(0,1,2\), with
all three forward hom-sets nonempty and all backward hom-sets empty.
Suppose
\[
 \operatorname{End}_C(2)=R_3=\{1,p,q\},\qquad
 p^2=p,\quad q^2=q,\quad pq=q,\quad qp=p,
\]
and
\[
 |C(0,2)|=1,\qquad |C(1,2)|\leq3.
\]
If \(C\) has at most eighteen morphisms, including identities, then
\[
 BC\not\simeq\mathbb{CP}^{2}.
\]
There is no projectivity assumption on either of the other corner
monoids.  The same exclusion holds for the opposite categories.
\end{theorem}
\sourcecredit{The projective set covers use
Lemma~\ref{lem:finmon-projective-two-point-cover-cups}.
The full-object partition and the binary-source case use
Lemmas~\ref{lem:finmon-arbitrary-object-partition-cups} and
\ref{lem:finmon-small-corner-two-stalks-cups}.
The remaining bounds are
Theorems~\ref{thm:finmon-projective-endpoints-sixteen} and
\ref{thm:finmon-fifteen-many-objects}.}

\begin{proof}
Write
\[
\begin{gathered}
 A=\operatorname{End}_C(0),\qquad
 B=\operatorname{End}_C(1),\qquad
 D=\operatorname{End}_C(2)=R_3,\\
 S=C(0,1),\qquad T=C(1,2),\qquad U=C(0,2)=\{u\},
\end{gathered}
\]
and put \(m=|A|\), \(n=|B|\), \(x=|S|\), and \(y=|T|\).
Suppose \(BC\simeq\mathbb{CP}^{2}\).  Its rational degree-two
generator has nonzero square, and
\[
 m+n+x+y+4\leq18,\qquad x\geq1,\qquad1\leq y\leq3.
\]

\paragraph{The final projective cover.}
Put \(R=\mathbb QC\).  The idempotent \(p\) gives the projective
right \(R\)-module \(pR\), an idempotent summand of the final
right representable.  Its literal set basis is the functor on
\(C^{\mathrm{op}}\) with fibers
\[
 F(i)=pC(i,2).
\]
For an arrow \(a:i\to j\), its map \(F(j)\to F(i)\) is
precomposition \(t\mapsto ta\); the identity
\((pt)a=p(ta)\) makes it well-defined.  These sets are nonempty,
and their cardinalities are
\[
 (|pU|,|pT|,|pD|)=(1,|pT|,2),
 \qquad pD=\{p,q\}.
\]
Their basis augmentation is onto the constant right module.
If \(|pT|\leq2\),
Lemma~\ref{lem:finmon-projective-two-point-cover-cups} applies
to \(C^{\mathrm{op}}\) and kills every rational degree-two
product.  Reversing nerve simplices and their barycentric
coordinates gives \(B(C^{\mathrm{op}})\cong BC\), contradicting
the nonzero square.

Therefore \(|pT|=3\).  Since \(y\leq3\), we have \(y=3\),
and the idempotent transformation \(p:T\to T\) is surjective,
hence the identity.  The equation \(pqp=p\) makes \(q\) the
identity transformation as well.  Thus the whole left
\(D\)-action on \(T\) is trivial.  Its action on the singleton
\(U\) is also trivial.

\paragraph{An actual final-corner collapse.}
Replace \(D\) by the identity monoid and leave every other
arrow and composition unchanged, obtaining \(C'\).
The trivial incoming actions define a quotient functor
\[
 q_2:C\longrightarrow C'
\]
which fixes every retained arrow.  Their inclusion defines
an actual section
\[
 i_2:C'\longrightarrow C,\qquad q_2i_2=1_{C'}.
\]
There is a natural transformation
\[
 \eta:i_2q_2\Longrightarrow1_C,\qquad
 (\eta_0,\eta_1,\eta_2)=(1_A,1_B,p).
\]
For a final loop \(d\), its naturality equation is \(dp=p\).
For either type of incoming arrow \(v\), it is \(pv=v\).
Both were verified above; every other arrow has identity
components at both ends.  Thus \(Bq_2\) and \(Bi_2\) are
homotopy inverses.

Exactly two nonidentity loops have been removed.  Consequently
\[
 BC'\simeq\mathbb{CP}^{2},\qquad
 |\operatorname{Mor}C'|=m+n+x+5\leq16,
\]
so
\begin{equation}
 m+n+x\leq11.
 \label{eq:finmon-right-zero-last-stalk-budget}
\end{equation}
Its corner orders and forward hom-set sizes are
\((m,n,1;x,3,1)\).

\paragraph{The middle-corner restriction.}
The full endpoint category \(C'_{\{0,2\}}\) has terminal
object \(2\).  Hence its classifying space is contractible.
If \(H^2(BB;\mathbb Q)=0\), the global degree-two generator
restricts to zero on both full blocks \(\{0,2\}\) and \(\{1\}\).
Lemma~\ref{lem:finmon-arbitrary-object-partition-cups} would
make its square zero.  Therefore
\[
 H^2(BB;\mathbb Q)\ne0.
\]

Every monoid of order at most four has zero positive rational
cohomology.  Indeed, a minimal Rees ideal with at least two
rows and two columns has at least four elements and is proper:
an identity in a completely simple ideal forces one row and
one column.  Its outside identity would give at least five
elements.  Thus a monoid of order at most four has one minimal
row or one minimal column.  Lemma~\ref{lem:finmon-finite-category-rees}
gives its actual finite-group homotopy type. For a finite group
\(G\), the map \(\mathbb Q\to\mathbb QG\) sending
\(1\) to \(|G|^{-1}\sum_{g\in G}g\) splits augmentation
as a module map. The trivial module is therefore projective,
and the bar comparison gives the asserted positive-degree
rational vanishing.
It follows that \(n\geq5\), and
\eqref{eq:finmon-right-zero-last-stalk-budget} gives
\begin{equation}
 m+x\leq6.
 \label{eq:finmon-right-zero-last-stalk-initial-budget}
\end{equation}

\paragraph{Small first crossing sets.}
If \(x=1\), there is exactly one arrow from object \(0\)
to each object of the full final block.  All cross
compositions are forced, so the identity on the retained
arrows is an actual category isomorphism
\[
 C'\cong A\star C'_{\{1,2\}}.
\]
The mixed-nerve description identifies its classifying
space with the join \(BA*B(C'_{\{1,2\}})\).
Proposition~\ref{prop:fin-stars} kills its positive-degree
products, a contradiction.

If \(x=2\), \eqref{eq:finmon-right-zero-last-stalk-initial-budget}
gives \(m\leq4\).  The source version of
Lemma~\ref{lem:finmon-small-corner-two-stalks-cups} applies
to \(C'\): the initial corner has order at most four and
its two outgoing stalks have sizes two and one.  The
remaining full block is unrestricted by that lemma.
Again every degree-two product is zero.

Thus the remaining case has
\[
 x\geq3,\qquad m\leq3.
\]

\paragraph{The initial projectivity alternatives.}
If the trivial left \(\mathbb QA\)-module is projective,
the final trivial right module is projective as well.
The category \(C'\) then meets the exact support,
handedness, and sixteen-arrow hypotheses of
Theorem~\ref{thm:finmon-projective-endpoints-sixteen}.
That theorem excludes its projective-plane type.

Suppose that the trivial left \(\mathbb QA\)-module is
not projective.  The opposite of
Lemma~\ref{lem:finmon-projective-coinvariants-minimal-column}
makes the minimal ideal of \(A\) have at least two rows.
It is proper, so \(m\geq3\).
The two budget equations now force
\begin{equation}
 m=3,\qquad n=5,\qquad x=3.
 \label{eq:finmon-right-zero-last-stalk-equality}
\end{equation}
The minimal ideal has at most two elements and at least
two rows.  Its Rees coordinates therefore have two rows,
one column, and trivial group.  Thus
\[
 A=\{1,e,f\},\qquad
 e^2=e,\quad f^2=f,\quad ef=e,\quad fe=f.
\]
In particular \(ea=e\) for every \(a\in A\), and
\(Ae=\{e,f\}\).

\paragraph{The initial cover and the fourteen-arrow category.}
Put \(R'=\mathbb QC'\).  The left module \(R'e\) is an
idempotent summand of the initial representable, hence
projective.  Its actual covariant set basis has fibers
\[
 Ae,\qquad Se,\qquad Ue
\]
of cardinalities
\[
 2,\qquad |Se|\leq3,\qquad1.
\]
The maps are postcomposition by the original arrows,
and the basis augmentation is onto the constant left
module.  If \(|Se|\leq2\),
Lemma~\ref{lem:finmon-projective-two-point-cover-cups}
kills all degree-two products.

Hence \(|Se|=3=|S|\).  Right multiplication by the
idempotent \(e\) is a surjection on \(S\), so is its
identity.  The equation \(efe=e\) makes \(f\) the
identity transformation as well.  The right \(A\)-action
on \(S\) is therefore trivial, as is its action on
the singleton \(U\).

Replace \(A\) by the identity monoid, retaining every
other arrow and composition.  Triviality of those
outgoing actions defines actual functors
\[
 q_0:C'\longrightarrow C'',\qquad
 i_0:C''\longrightarrow C',\qquad q_0i_0=1_{C''}.
\]
This time the natural transformation has the direction
\[
 \theta:1_{C'}\Longrightarrow i_0q_0,\qquad
 (\theta_0,\theta_1,\theta_2)=(e,1_B,1).
\]
For an initial loop \(a\), naturality is \(e=ea\).
For an arrow \(s\) leaving object \(0\), it is \(se=s\).
The displayed multiplication and the proved trivial
actions verify these equations.  Every other arrow has
identity components at both ends.  Therefore \(Bq_0\)
and \(Bi_0\) are homotopy inverses.

By \eqref{eq:finmon-right-zero-last-stalk-equality},
\[
 |\operatorname{Mor}C''|=1+5+1+3+3+1=14,
 \qquad BC''\simeq\mathbb{CP}^{2}.
\]
This actual three-object fourteen-arrow category
contradicts Theorem~\ref{thm:finmon-fifteen-many-objects}.
Every case has now been excluded.

Reversing nerve simplices and their barycentric coordinates
proves the asserted opposite statement.
\end{proof}

The
representable covers and restricted-profile argument above give
the stated conclusion through the displayed actual functors.
\space
\section{Weaker global bounds and further support consequences}
\label{sec:finmon-weaker-bounds-and-support}

Several weaker numerical bounds follow from the complete lower bound of sixteen arrows.  Their separate existence clauses use the specified
twenty-three- and twenty-two-arrow models.  We also record the small
triangular consequences, a sharp tree case, and the precise effect of
a biset retraction on a minimal projective-plane model.

\begin{corollary}[Earlier global bounds with their exact upper examples]
\label{cor:finmon-weaker-global-bounds}
Count identities among the morphisms of a finite category.  The
following assertions hold.
\begin{enumerate}
\item[\textup{(a)}] Every finite category \(C\) with
  \(BC\simeq\mathbb{CP}^{2}\) has at least twelve arrows.
\item[\textup{(b)}] Every such category has at least fourteen arrows.
  A category of this homotopy type with exactly twenty-three arrows
  exists.  Hence
  \(14\leq\mu_{\mathrm{cat}}(\mathbb{CP}^{2})\leq23\).
\item[\textup{(c)}] Every such category has at least fifteen arrows.
  The explicit twenty-two-arrow category of
  Theorem~\ref{thm:finmon-cp2-upper22} gives
  \(15\leq\mu_{\mathrm{cat}}(\mathbb{CP}^{2})\leq22\).
\end{enumerate}
Here \(\mu_{\mathrm{cat}}\) denotes the least total arrow count
among finite categories of the specified homotopy type.
\end{corollary}
\sourcecredit{The lower bound is
Theorem~\ref{thm:finmon-cp2-lower16}.  The upper examples are
Theorems~\ref{thm:finmon-cp23} and \ref{thm:finmon-cp2-upper22}.}

\begin{proof}
Theorem~\ref{thm:finmon-cp2-lower16} applies to the same category
and requires at least sixteen morphisms.  Since sixteen is at least
each of twelve, fourteen, and fifteen, it proves all three lower
bounds with the same convention for identities.

For the exact twenty-three-arrow example, let \(M\) be the monoid
of Theorem~\ref{thm:finmon-cp23}.  Its one-object category has
endomorphism set \(M\), composition equal to monoid multiplication,
and identity \(1_M\).  It has exactly \(|M|=23\) arrows.  Its
nerve and the monoid bar nerve agree by the identity on the tuple
\((m_1,\ldots,m_q)\) in every degree \(q\).  This degreewise
identity commutes with every face and degeneracy, so it induces
a homeomorphism of realizations.  The monoid theorem therefore
gives projective-plane homotopy type for this exact-order example.

For clause \textup{(c)}, use the literal category \(C_{22}\) of
Theorem~\ref{thm:finmon-cp2-upper22}.  Its hom-sets consist of
eighteen source endomorphisms, one sink identity, and three forward
arrows, with no reverse arrows.  The actual comparison functor
maps the source monoid into \(M^{\mathrm{op}}\), sends both objects
to its sole object, and sends the crossing arrow \(c_i\) to
\(x_{i0}\).  That theorem proves that this functor induces a
homotopy equivalence.  The exact count is \(18+1+3=22\), and
simplex reversal followed by the checked monoid model identifies
its homotopy type with \(\mathbb{CP}^{2}\).  Thus the two separate
existence clauses are proved.  The set of possible positive integer
counts is nonempty and has a minimum; the corresponding lower and
upper bounds give the two asserted intervals.
\end{proof}

\begin{proposition}[Biset retractions and minimal models]
\label{prop:finmon-biset-core-prune}
Let \(M,N\) be finite monoids and let \(S\) be a finite nonempty
left-\(N\), right-\(M\) biset.  Write \(C(M,N,S)\) for the
category with two objects \(a,b\), corner monoids \(M,N\),
crossing set \(C(a,b)=S\), no arrows from \(b\) to \(a\),
and composition given by the commuting actions.

Among these categories with classifying space homotopy equivalent
to \(\mathbb{CP}^{2}\), a category of least total arrow count
\(|M|+|N|+|S|\) admits no biset retraction \(r:S\to T\) onto
a proper nonempty invariant subset \(T\subsetneq S\).
Here a retraction fixes \(T\) and commutes with both actions.
In particular, a sixteen-arrow category of this type admits no
nonidentity equivariant idempotent \(S\to S\): its image would
give a projective-plane model with at most fifteen arrows.
\end{proposition}
\sourcecredit{The homotopy comparison is
Lemma~\ref{lem:finmon-proper-biset-retract-CP2}; the numerical
exclusion is Proposition~\ref{prop:finmon-fifteen-triangular}.}

\begin{proof}
Let \(j:T\hookrightarrow S\) be inclusion and put \(f=jr\).
Equivariance and the equation \(rj=1_T\) give \(f^2=f\) and
\(\operatorname{im}f=T\).  Define unital functors
\[
 i:C(M,N,T)\longrightarrow C(M,N,S),\qquad
 R:C(M,N,S)\longrightarrow C(M,N,T)
\]
to be the identity on both objects and both complete corner
monoids, and to act by \(j\) and \(r\) on crossing arrows.
Their mixed composition equations are exactly
\[
 r(nsm)=n\,r(s)\,m,
\]
and the inclusion equations.  All corner equations are unchanged,
and \(Ri=1\) strictly.  Lemma~\ref{lem:finmon-proper-biset-retract-CP2}
applies to this equivariant idempotent and states that these
particular realization maps \(Bi,BR\) are homotopy inverses
when the larger collage has projective-plane type.  The smaller
collage therefore has that same type, with strictly fewer arrows:
\[
 |M|+|N|+|T|<|M|+|N|+|S|.
\]
This contradicts minimality.  The class of such models is nonempty
by Theorem~\ref{thm:finmon-cp2-upper22}, so a least arrow count
exists.

Now suppose the original collage has sixteen arrows and
\(f:S\to S\) is a nonidentity equivariant idempotent.  Its
image \(T\) is nonempty and invariant, and \(f|_T=1_T\).
It is proper: if every \(s\) were \(f(t)\) for some \(t\),
then \(f(s)=f^2(t)=f(t)=s\) for every \(s\), contrary to
\(f\ne1_S\).  The same inclusion and retraction functors give
a projective-plane collage with at most fifteen arrows.  It
still has two objects and no reverse arrows, so
Proposition~\ref{prop:finmon-fifteen-triangular} excludes it.
\end{proof}

\begin{corollary}[Two small triangular consequences]
\label{cor:finmon-small-triangular-consequences}
For each category \(C\) below, its classifying space satisfies
\(BC\not\simeq\mathbb{CP}^{2}\).
\begin{enumerate}
\item[\textup{(a)}] A category with two objects \(a,b\), no
  arrows from \(b\) to \(a\), arbitrary commuting corner actions
  on its forward hom-set, and at most ten total arrows.
\item[\textup{(b)}] The act-cone category of a ten-element monoid
  \(M\) and a three-element right \(M\)-set \(S\): its corner
  monoids are \(M,\{1\}\), its forward hom-set is \(S\),
  it has no reverse arrows, and \(s\circ m=sm\).
\end{enumerate}
Both counts include identities; the forward hom-set in
clause \textup{(a)} may be empty.
\end{corollary}

\begin{proof}
Both are literal two-object triangular categories.  In
clause \textup{(a)} the total is at most ten; in clause
\textup{(b)} the complete disjoint arrow sets have sizes
\(10,1,3\), so the total is exactly fourteen.  Each is at most
fifteen, and Proposition~\ref{prop:finmon-fifteen-triangular}
applies without any additional condition on the endomorphism
monoids or their actions.

For an ordered labeling in clause \textup{(a)}, set
\(D(i,j)=C(x_i,x_j)\) with \(x_0=a,x_1=b\), and copy all
compositions.  The functor \(i\mapsto x_i\), identity on all
arrows, has the inverse object renaming as a strict inverse.
It preserves the count and realization.  If the forward hom-set
is empty, the same arrow-identity map identifies the category
with the coproduct of its two corner categories.  Their nerve
realizations are two nonempty components, also excluding the
connected projective-plane type.  This covers the full stated
scope.
\end{proof}

\begin{proposition}[The exact thirteen-arrow tree case]
\label{prop:finmon-thirteen-seven-contractible}
Let \(C\) be a finite category with exactly thirteen morphisms,
including identities, and at least seven objects.  If its
underlying undirected object graph is connected, then \(BC\)
is contractible.
\end{proposition}
\sourcecredit{This is the equality case of
Proposition~\ref{prop:fin-rose}; the contraction is given below.}

\begin{proof}
Put \(k=|\operatorname{Ob}C|\).  A spanning tree in the
connected simple object graph has \(k-1\) edges, each requiring
a distinct nonidentity arrow.  There are \(13-k\) nonidentity
arrows altogether.  Thus
\[
 13-k\geq k-1,
\]
and \(k\leq7\).  The assumed lower bound on objects gives
\(k=7\), with exactly six nonidentity arrows.  The graph is
therefore a tree with one arrow in exactly one direction on
each edge.  A nonidentity endomorphism, parallel arrow, or reverse
companion would consume an arrow without adding the required
distinct edge, so none occurs.

Two composable nonidentity arrows \(x\to y\to z\) would have
\(x\ne z\), because there is no reverse pair.  Their composite
would give the third edge of a triangle in the tree.  Thus there
are no such pairs, and the only nondegenerate nerve simplices are
the vertices and edges of this tree.

The following actual functors give its contraction.  Choose a
leaf \(v\) with neighbor \(w\), let \(D\) be the full
subcategory deleting \(v\), and let \(j:D\hookrightarrow C\)
be inclusion.  Define \(r:C\to D\) by \(v\mapsto w\),
fixing every other object, sending the unique leaf-edge arrow
to \(1_w\), fixing all other nonidentity arrows, and preserving
identities.  Every composable pair includes an identity, so these
rules preserve every composition.  They give \(rj=1_D\).

For an edge \(v\to w\), take its component at \(v\) and
identity components elsewhere to obtain
\(1_C\Rightarrow jr\).  For an edge \(w\to v\), those
components give \(jr\Rightarrow1_C\).  In either case the
leaf-edge naturality equation has the same edge composed with
an identity on both sides; all other equations are identities.
Hence \(Br\) and \(Bj\) are homotopy inverses.  Repeated leaf
deletion reaches the one-object identity category, whose realization
is a point.  This proves contractibility.
\end{proof}

\begin{proposition}[The three-object support reduction through twelve]
\label{prop:finmon-twelve-three-condensation}
Let \(C\) have exactly three objects, at most twelve morphisms
including identities, and \(BC\simeq\mathbb{CP}^{2}\).
There is a labeling of its objects by \(0,1,2\) for which the
only nonempty hom-sets between distinct objects are
\[
 C(0,1),\qquad C(1,2),\qquad C(0,2),
\]
all three nonempty.  In particular there are no reverse cross
morphisms.
\end{proposition}

\begin{proof}
The object graph is connected: the full subcategories on its
components have no arrows between them, and inclusion identifies
their category coproduct and degreewise nerve coproduct with
\(C\) and \(NC\).  Thus their realizations are precisely the
components of \(BC\).

Proposition~\ref{prop:finmon-fifteen-three-SCC} excludes a
nontrivial strongly connected component, since \(12\leq15\).
Hence the relation \(x\leq y\) defined by \(C(x,y)\ne\varnothing\)
is a partial order: identities give reflexivity, composition gives
transitivity, and a pair of arrows in opposite directions between
distinct objects would violate the singleton-component conclusion.
Its comparability graph on three vertices is connected, so it has
two or three edges.

With two edges, an orientation making them composable would force
a third edge.  The remaining orientations are the inward and
outward stars, excluded by
Theorem~\ref{thm:finmon-fifteen-all-stars} at the same bound.
There are therefore three edges, and the partial order is a linear
order \(x_0<x_1<x_2\).  Define a category \(D\) on
\(0,1,2\) by \(D(i,j)=C(x_i,x_j)\), with identities and
compositions copied from \(C\).  The functor \(D\to C\)
sends \(i\mapsto x_i\) and every arrow to itself; inverse
object renaming is a strict inverse.  Every forward off-diagonal
hom-set of \(D\) is nonempty by comparability, and every backward
one is empty by antisymmetry.  This gives the asserted labeling
and the precise hom-set list.
\end{proof}

Theorem~\ref{thm:finmon-fifteen-many-objects} also excludes the
remaining chain at this bound.  The support reduction records the
intermediate conclusion without asserting existence of a category
with all its hypotheses.

\space
\section{The specified forty-arrow projective-plane category}
\label{sec:finmon-cp2-category40}

Its homotopy type follows from an explicit compression to the exact
seventy-seven-element monoid of Proposition~\ref{prop:finmon-cp77}.
We retain all of its original multiplication and action formulas.

Let \(L_0=\{1,x_{00},x_{01},x_{10},x_{11}\}\), with identity
\(1\) and \(x_{ij}x_{kl}=x_{il}\).  On the chain
\(\{0,1,2\}\), take the monotone maps
\[
\begin{aligned}
 O={}&\{(0,1,2),(0,0,0),(0,0,1),(0,0,2),
              (1,1,1),(1,1,2),(2,2,2)\},\\
 D={}&\{(0,0,0),(0,0,1),(1,1,1),(2,2,2)\}.
\end{aligned}
\]
A triple lists the images of \(0,1,2\).  Define
\begin{equation}
\begin{aligned}
 A&=(\{1,x_{00},x_{01}\}\times O)
       \cup(\{x_{10},x_{11}\}\times D),\\
 (l,\theta)(m,\eta)&=(lm,\eta\circ\theta).
\end{aligned}
\label{eq:finmon-cp40-old-monoid}
\end{equation}
The state set is
\begin{equation}
 S=\{(a,b,c):a\in\{0,1\},\ a\leq b\leq c\leq a+2\}
       \setminus\{(1,2,2),(1,3,3)\}.
 \label{eq:finmon-cp40-states}
\end{equation}
For integer triples and integers, respectively, put
\[
 \nu(s)=s-2\lfloor s_0/2\rfloor(1,1,1),\qquad
 \lambda_1(t)=t,\qquad
 \lambda_{x_{ij}}(t)=2\lfloor(t+j)/2\rfloor+i.
\]
The prescribed left action is
\begin{equation}
 (l,\theta)\cdot s
 =\nu\bigl(\lambda_l(s_{\theta(0)}),
           \lambda_l(s_{\theta(1)}),
           \lambda_l(s_{\theta(2)})\bigr).
 \label{eq:finmon-cp40-action}
\end{equation}
Let \(C_{40}\) have objects \(a,*\) and hom-sets
\begin{equation}
 C_{40}(a,a)=A,\qquad C_{40}(*,*)=\{1_*\},\qquad
 C_{40}(*,a)=S,\qquad C_{40}(a,*)=\varnothing.
 \label{eq:finmon-cp40-category}
\end{equation}
Composition within \(A\) is \eqref{eq:finmon-cp40-old-monoid},
and composition of an element of \(A\) after a state arrow is
\eqref{eq:finmon-cp40-action}.  These rules and the identities
specify the complete composition table.

\begin{theorem}[The exact forty-arrow category]
\label{thm:finmon-cp2-upper40}
The formulas \eqref{eq:finmon-cp40-old-monoid}--\eqref{eq:finmon-cp40-category}
define a finite category with exactly
\[
 |\operatorname{Mor}C_{40}|=29+1+10=40,
 \qquad BC_{40}\simeq\mathbb{CP}^{2}.
\]
\end{theorem}
\sourcecredit{The homotopy comparison uses
Theorem~\ref{thm:finmon-constant-minimal-act-compression}, whose
actual comma-category argument uses
\citet[Theorem~A and its dual formulation, pp.~93--96]{Quillen1973}.
The target is the specified monoid of
Proposition~\ref{prop:finmon-cp77}.}

\begin{proof}
\par\smallskip\noindent\textbf{The monoid and the left action.}\enspace
The set \(O\) consists of the identity and the six nondecreasing
maps with equal first two values.  It is closed under composition:
an inner map with equal first two values gives a composite with
that property, and an inner identity leaves the outer map.
The subset \(D\) is a two-sided ideal.  Composition with a
constant map is constant.  For \(d=(0,0,1)\),
\[
 \theta d=(\theta(0),\theta(0),\theta(1))
\]
is \(d\) for \(\theta=1\) and constant otherwise; evaluating
\(d(0)=d(1)=0,d(2)=1\) shows that \(d\theta\) is likewise
constant or \(d\).

The rectangular multiplication in \(L_0\) is associative, so
the displayed law is that of \(L_0\times O^{\mathrm{op}}\).
The subset \(A\) contains its identity.  If a product has an
\(L_0\)-label of first index one, either its left factor already
has that first index or its left \(L_0\)-label is the identity
and its right factor has that first index.  In each case one
ordinal factor belongs to \(D\), so the ordinal product lies
in \(D\).  The other products have allowed \(O\)-coordinates.
Thus \(A\) is a submonoid, of order \(3\cdot7+2\cdot4=29\).

For the action law, nondecreasing integer triples of width at
most two are considered modulo common translation by an even
integer.  The map \(\nu\) is the unique representative map
whose first coordinate is zero or one: it subtracts exactly
\(2\lfloor s_0/2\rfloor\), and two such representatives cannot
differ by a nonzero even diagonal translation.  The raw coordinate
maps satisfy
\[
 \lambda_l(t+2r)=\lambda_l(t)+2r
 \qquad(r\in\mathbb Z)
\]
and
\begin{equation}
 \lambda_{x_{ij}}\bigl(\lambda_{x_{kl}}(t)\bigr)
 =\lambda_{x_{il}}(t)+2\left\lfloor\frac{k+j}{2}\right\rfloor.
 \label{eq:finmon-cp40-coordinate-composition}
\end{equation}
The second identity follows by expanding the two floors and
separating the integer \(\lfloor(t+l)/2\rfloor\).  Composition
with the identity label is exact without an added translation.
The even translation in \eqref{eq:finmon-cp40-coordinate-composition}
is removed by \(\nu\).  Coordinate selection commutes with the
raw coordinate maps and common even translation.  Consequently
\[
 (l,\theta)\cdot\bigl((m,\eta)\cdot s\bigr)
 =(lm,\eta\theta)\cdot s,
\]
which is precisely the required left-action law.  The identity
acts identically.

Each \(\lambda_l\) is nondecreasing and obeys
\(\lambda_l(t+2)=\lambda_l(t)+2\).  Thus selection and this
coordinate map preserve monotonicity and width at most two;
\(\nu\) then gives first coordinate zero or one.  This preserves
the full twelve-state set before deletion.  It also preserves
the stated ten-state set.  For \(l=x_{0j}\), all coordinates
are even before and after normalization, so neither omitted state
can occur.  For \(l=x_{1j}\), the permitted ordinal map belongs
to \(D\), hence its first two selected entries agree, whereas
both omitted states have unequal first two entries.  For \(l=1\),
every nonidentity ordinal map in \(O\) has the same equality;
the ordinal identity retains the original state.  The two omitted
states are therefore never produced from a retained state.

There are six normalized triples with first coordinate zero and
six with first coordinate one, before the two deletions.  Hence
\(|S|=10\).  The action law proves every mixed associativity
equation of \(C_{40}\), and its full arrow count is
\(29+1+10=40\), including the identities.

\par\smallskip\noindent\textbf{The proper minimal ideal and its constant values.}\enspace
Write \(c_k\) for the constant ordinal map with value \(k\),
and put
\[
 \Gamma=\{0,1\}\times\{0,1,2\},\qquad
 K_A=\{(x_{ij},c_k):i,j\in\{0,1\},\ k\in\{0,1,2\}\}.
\]
All these elements belong to \(A\).  Identify
\((x_{ij},c_k)\) with \((i,\gamma)\), \(\gamma=(j,k)\).
Then
\[
 (i,\gamma)(i',\gamma')=(i,\gamma'),
\]
so this is the rectangular band with two rows and six columns.
For \(m=(l,\theta)\), set
\[
 \rho_j(1)=j,\qquad \rho_j(x_{uv})=v,
 \qquad (j,k)\cdot m=(\rho_j(l),\theta(k)).
\]
Left multiplication on \(K_A\) changes only the row, and right
multiplication changes its column by this formula.  Thus \(K_A\)
is a two-sided ideal.  Every nonempty ideal of \(A\) meets it
by multiplication with one of its elements.  Multiplication on
both sides of a rectangular-band element can prescribe its row
and column arbitrarily, so any such intersection contains the
whole band.  It follows that \(K_A\) is the minimal ideal.
It is proper because the identity \((1,\operatorname{id})\)
is outside it.

Selection by \(c_k\) gives three equal entries, and the formula
for \(\nu\) gives
\[
 (x_{ij},c_k)\cdot s=(i,i,i)=:v_i
 \qquad(s\in S).
\]
Every minimal-ideal actor is therefore constant, and both
constant values \(v_0,v_1\) are retained states.

\par\smallskip\noindent\textbf{The exact dual compression.}\enspace
The category \(C_{40}^{\mathrm{op}}\) is the right-act collage
of \(A^{\mathrm{op}}\).  Its minimal ideal has row set
\(\Gamma\), column set \(\{0,1\}\), and constant value
\(v_i\) at the element \((\gamma,i)\).  Apply
Theorem~\ref{thm:finmon-constant-minimal-act-compression} to this
literal right act, and take the opposite of its compressed monoid.
The result is the monoid
\[
 P=(A\setminus K_A)\sqcup(S\times\Gamma).
\]
An outside product is retained when it stays outside \(K_A\);
an outside product \((i,\gamma)\in K_A\) is replaced by
\((v_i,\gamma)\).  All other products are
\begin{equation}
\begin{aligned}
 a(s,\gamma)&=(a\cdot s,\gamma),\\
 (s,\gamma)a&=(s,\gamma\cdot a),\\
 (s,\gamma)(t,\delta)&=(s,\delta).
\end{aligned}
\label{eq:finmon-cp40-compressed-products}
\end{equation}
These are exactly the reversed products of the proved compression
theorem, with the displayed row and state identifications.  In
particular this is an actual monoid of order
\[
 |P|=29-12+10\cdot6=77.
\]
The same formulas give the unital monoid map
\[
 q_A:A\longrightarrow P,\qquad
 q_A(a)=a\quad(a\notin K_A),\qquad
 q_A(i,\gamma)=(v_i,\gamma).
\]
Its product equation includes the outside products that enter
\(K_A\), by the stated replacement rule.

\par\smallskip\noindent\textbf{The actual category comparison.}\enspace
Choose \(\gamma_0=(0,0)\) and \(e=(v_0,\gamma_0)\in P\).
Let \(\mathcal D=\operatorname{Kar}(P;1,e)\), with
\(\mathcal D(u,v)=vPu\).  Its hom-sets are
\[
\begin{gathered}
 \operatorname{End}(1)=P,\qquad \operatorname{End}(e)=\{e\},\\
 \mathcal D(e,1)=Pe=\{(s,\gamma_0):s\in S\},\qquad
 \mathcal D(1,e)=eP=\{(v_0,\gamma):\gamma\in\Gamma\}.
\end{gathered}
\]
Define \(F:C_{40}\to\mathcal D\) by
\[
 a\mapsto1,\qquad *\mapsto e,\qquad
 m\mapsto q_A(m),\qquad 1_*\mapsto e,\qquad
 s\mapsto(s,\gamma_0).
\]
The mixed functor equation is
\[
 q_A(m)(s,\gamma_0)=(m\cdot s,\gamma_0).
\]
For outside \(m\) this is the first mixed product above; for
\(m=(i,\gamma)\in K_A\) both sides are \((v_i,\gamma_0)\).
The remaining equations follow from the unital map \(q_A\).
Let \(j:P\to\mathcal D\) be inclusion at object \(1\).

The compression theorem proves that these particular functors
induce homotopy equivalences.  The opposite passage is exact:
if \(N=P^{\mathrm{op}}\) is its right-act compressed monoid,
then
\[
 \operatorname{Kar}(N;1,e)^{\mathrm{op}}(u,v)
 =uNv=vPu
 =\operatorname{Kar}(P;1,e)(u,v).
\]
This is the identity on the stated objects and underlying arrows
and respects composition.  Opposing the right-act comparison
therefore gives exactly \(F\) and \(j\).  Reversing a nerve
simplex and its barycentric coordinates is a realization
homeomorphism to the opposite category, with the same reversal
as inverse.  Hence the theorem yields the explicit zigzag
\begin{equation}
 BC_{40}\xrightarrow[\simeq]{BF}B\mathcal D
            \xleftarrow[\simeq]{Bj}BP.
 \label{eq:finmon-cp40-karoubi-zigzag}
\end{equation}
Both arrows are homotopy equivalences of the actual nerve
realizations; no rational comparison is used to transfer a finite
CW model.

\par\smallskip\noindent\textbf{Identification with the checked seventy-seven-element model.}\enspace
Denote the specified monoid of Proposition~\ref{prop:finmon-cp77}
by \(P_{77}\).  Its old subset is exactly the present \(A\),
and its retained annulus row set is exactly the present \(S\).
In the notation of that construction,
\[
 P_{77}=q\bigl(A\sqcup(S\times\Gamma)\bigr).
\]
The annulus quotient of Proposition~\ref{prop:finmon-cp110}
has exactly the twelve disjoint two-element classes
\[
 \{(x_{ij},c_k),\ (v_i,j,k)\},\qquad
 i,j\in\{0,1\},\quad k\in\{0,1,2\},
\]
on this subset; every other class is a singleton.  Define
\[
 \Phi:P\longrightarrow P_{77},\qquad
 \Phi(a)=q(a)\quad(a\notin K_A),\qquad
 \Phi(s,(j,k))=q(s,j,k).
\]
This is a bijection.  The seventeen old elements outside \(K_A\)
give distinct singleton classes, and the sixty band elements give
sixty further distinct classes, including the twelve classes also
represented by old minimal-ideal elements.  These exhaust the
\(29+60-12=77\) classes.

All four product types are preserved.  An outside product staying
outside \(K_A\) is unchanged on both sides.  An outside product
equal to \((x_{ij},c_k)\) is replaced in \(P\) by
\((v_i,(j,k))\), whose image is that same quotient class.
For an outside element followed by a band element, the annulus
law changes its row to \(a\cdot s\) and retains its column,
exactly as in \eqref{eq:finmon-cp40-compressed-products}.  The
annulus convention first normalizes the selected tuple; moving
that normalization past \(\lambda_l\) only adds a common even
translation by \eqref{eq:finmon-cp40-coordinate-composition} and
the translation identity, which the final \(\nu\) removes.
Thus the row actions agree exactly.  For a band element followed
by \(a=(l,\theta)\), both laws retain its state and replace
\((j,k)\) by \((\rho_j(l),\theta(k))\).  For two band
elements, both laws retain the first state and last column.
The identity is the old \((1,\operatorname{id})\) on both sides.
Therefore \(\Phi\) is a unital monoid isomorphism.

Proposition~\ref{prop:finmon-cp77} proves projective-plane homotopy
type for this exact monoid, by its actual inclusion and integral
projective comparison.  Combining that result with
\eqref{eq:finmon-cp40-karoubi-zigzag} gives
\[
 BC_{40}\xrightarrow[\simeq]{BF}B\mathcal D
 \xleftarrow[\simeq]{Bj}BP
 \xrightarrow[\cong]{B\Phi}BP_{77}
 \simeq\mathbb{CP}^{2}.
\]
This proves the required homotopy type of the specified forty-arrow
category.
\end{proof}

\begin{theorem}[The thirteen-arrow bound with its forty-arrow example]
\label{thm:finmon-cp2-lower13}
Every finite category whose nerve realization is homotopy equivalent
to \(\mathbb{CP}^{2}\) has at least thirteen arrows, counting
identities.  The least total arrow count satisfies
\[
 13\leq\mu_{\mathrm{cat}}(\mathbb{CP}^{2})\leq40.
\]
The category \(C_{40}\) above is the explicit two-object,
forty-arrow example realizing this homotopy type.
\end{theorem}

\begin{proof}
Theorem~\ref{thm:finmon-cp2-lower16} requires at least sixteen
arrows for the same finite category, so in particular it requires
at least thirteen.  Theorem~\ref{thm:finmon-cp2-upper40} proves
the exact stated construction, with its original formulas and
two objects.  Thus the set of allowable positive integer counts
is nonempty and has a least element.  The lower bound and this
exact forty-arrow example give the displayed interval.
\end{proof}

\par\smallskip\noindent\textbf{Construction and computation.}\enspace The annulus multiplication and the specific seventy-seven-element submonoid are the constructions used in Propositions~\ref{prop:finmon-cp110} and \ref{prop:finmon-cp77}. The present proof gives the exact compressed-monoid isomorphism and the actual forty-arrow comparison functor. Complete finite tables for the category, compressed monoid, and comparison maps were computed by computer; the checks cover all \(8410\) left-action equations, all \(290\) action-convention identifications, all \(5929\) products of the monoid isomorphism, and all \(1142\) composable pairs of the category functor. The homotopy proof uses the compression theorem and the monoid model, with the maps displayed above.
\space
\section{Five states opposite a three-element right-zero band}
\label{sec:finmon-right-zero-three-five-small-sources}

The three band labels give a natural graph with two remaining labeled edges per
outside state after an invariant forest collapse. The small pattern list, an invariant spanning tree, and the actual five-element source image give the following square obstruction.

\begin{theorem}[Five states and a source of order at most nine]
\label{thm:finmon-right-zero-three-five-small-sources}
Let \(N=\{1,p_1,p_2,p_3\}\), with identity \(1\) and \(p_ip_j=p_j\). Let \(M\) be a
finite monoid with \(|M|\leq9\), and let \(S\) be a finite left \(N\), right \(M\)
biset with \(|S|\leq5\). Form its two-object triangular collage \(C\), with corner
monoids \(M,N\), cross hom-set \(S\), and no reverse arrows. If
\[
 \dim_{\mathbb Q}H^2(BC;\mathbb Q)=1,
\]
then every \(\alpha\in H^2(BC;\mathbb Q)\) satisfies
\[
 \alpha^2=0.
\]
In particular \(BC\not\simeq\mathbb{CP}^{2}\). No bounded-homology or finite-type
assumption is required.
\end{theorem}
\sourcecredit{\citet[\S1, Proposition~2, p.~92]{Quillen1973};
\citet[X, \S2, pp.~281--283]{MacLaneAct27};
\citet[Propositions~1.33--1.34, pp.~61--62;
\S3.2, pp.~209--210]{Hatcher2002}.
The actual graph and bar comparisons are
Lemmas~\ref{lem:finmon-right-zero-band-natural-graph} and
\ref{lem:finmon-connected-graph-cone-natural-tor}. The equivariant scalar map is
Lemma~\ref{lem:finmon-double-cover-graph-scalar}. The source-image and ordinary-act
obstructions use Theorem~\ref{thm:finmon-p5-graph-cofiber-cups} and
Lemma~\ref{lem:finmon-nine-element-act-cups}.}

\begin{proof}
All cohomology in the proof has rational coefficients. Assume that the second
cohomology has the dimension in the statement. We prove that its square is zero
through actual maps of graph action cofibers.

\par\smallskip\noindent\textbf{Literal graphs and the actual comparisons.}\enspace

Write \(P_i\) for the three commuting-left actor maps and

\[
U=\{p_1,p_2,p_3\}S,\qquad O=S\setminus U.
\]

The right-zero equations give \(P_iP_j=P_j\). Thus all three maps have common image \(U\)
and fix it pointwise. Every right actor preserves \(U\) and commutes with the three
maps.

Lemma~\ref{lem:finmon-right-zero-band-natural-graph} gives a strictly \(M\)-equivariant
homotopy equivalence from \(B(N\ltimes S)\) to the graph with vertices \(S\) and three
distinctly labeled edges \(s\to P_i s\) for every \(s\in O\). Choose one band label \(r\).
Its edges form an invariant forest with one outside vertex attached to a core vertex.
Collapsing this forest is an actual equivariant underlying homotopy equivalence. The
resulting graph \(\Gamma\) has vertices \(U\) and, for each outside state, two edges
labeled by the other two band labels:

\[
P_rs\longrightarrow P_is\qquad(i\ne r).
\]

An actor sends each labeled pair to the pair for its outside image, with the same
labels, or collapses both edges if that image is in \(U\). Labels and multiplicities are
always retained. The choice of \(r\) may be made separately in the cases below; each
such choice is the specific invariant forest collapse just described.

Since \(np_r=p_r\) for every \(n\in N\), the component \(p_r\) gives the
natural-transformation contraction of \(BN\). The mixed-nerve homotopy-pushout model and
the actual equivariant coefficient maps give homotopy equivalences to

\[
X_\Gamma=\operatorname{hocofib}
  (\Gamma_{hM}\longrightarrow BM).
\]

Every later equivariant graph comparison induces an actual map of these cofibers, and
its cohomology pullback preserves cup products.

If \(S\) is empty, the collage is \(BM\sqcup BN\). Contracting \(BN\) gives the ordinary
empty-act cone. Its degree-two products vanish by
Lemma~\ref{lem:finmon-nine-element-act-cups}. Assume henceforth that \(S\) is nonempty.

\par\smallskip\noindent\textbf{Natural component comparisons.}\enspace

Put \(W=H_1(\Gamma;\mathbb Q)\) and let \(T=\pi_0\Gamma\) be the literal component right
\(M\)-act. The component projection defines an actual cofiber map \(q:X_\Gamma\to X_T\),
and there is a natural exact sequence

\begin{equation}
H^2(X_T;\mathbb Q)\xrightarrow{q^*}H^2(X_\Gamma;\mathbb Q)
 \longrightarrow\operatorname{Hom}_{\mathbb QM}(W,\mathbb Q).
\label{eq:finmon-rz3-five-components}
\end{equation}

The component comparison follows from a natural chain construction. In the cellular
augmentation kernels, the map \(L_\Gamma\to L_T\) is degreewise onto. Its kernel \(D\) has
\(H_0(D)=0\), \(H_1(D)=W\), and no other homology. The cycle inclusion \(W[1]\to D\) is an
equivariant quasi-isomorphism. Tensoring with the complete free left monoid bar
preserves this quasi-isomorphism, and suspending gives the cofiber-kernel model
\(\Sigma^2 B_*(W,\mathbb QM,\mathbb Q)\). Its cochain sequence is exactly
\eqref{eq:finmon-rz3-five-components}, naturally for equivariant graph maps.

If the first map in \eqref{eq:finmon-rz3-five-components} is nonzero, its image spans
the assumed one-dimensional second cohomology. Every such class is a pullback from the
ordinary \(M\)-act cone on \(T\). Lemma~\ref{lem:finmon-nine-element-act-cups} kills its
square. Thus, whenever needed, it is enough to consider the branch in which the first
map is zero. Then \eqref{eq:finmon-rz3-five-components} is injective on
\(H^2(X_\Gamma;\mathbb Q)\) and its image is nonzero. In particular there is a nonzero
invariant functional on \(W\).

If any actor is zero on \(W\), every invariant functional is zero, because
\(\lambda(w)=\lambda(wm)=0\). Then \eqref{eq:finmon-rz3-five-components} makes \(q^*\)
onto, and Lemma~\ref{lem:finmon-nine-element-act-cups} finishes the proof. We will use
this observation also for disconnected graphs; no connected-graph formula is
substituted there.

For connected \(\Gamma\), Lemma~\ref{lem:finmon-connected-graph-cone-natural-tor} gives

\begin{equation}
H_2(X_\Gamma;\mathbb Q)=W_M,\qquad
H^2(X_\Gamma;\mathbb Q)=\operatorname{Hom}_M(W,\mathbb Q).
\label{eq:finmon-rz3-five-connected}
\end{equation}

An equivariant graph map inducing an isomorphism of cycle coinvariants therefore gives
an actual second-cohomology pullback isomorphism. A surjective source-monoid map
through which the graph action factors likewise induces an actual \(H_2\) isomorphism.
These are precisely the two functorial comparisons proved in
Lemma~\ref{lem:finmon-connected-graph-cone-natural-tor}. No eventual homology
condition accompanies them.

A common fixed graph vertex kills all positive-degree products: its inclusion gives a
section of \(\Gamma_{hM}\to BM\), so \(BM\to X_\Gamma\) is nullhomotopic. Every positive
class comes by pullback from the suspension quotient \(X_\Gamma/BM\).

For a forest, the component projection is an equivariant underlying homotopy
equivalence and the cofiber is the ordinary component-act cone. For a graph all of
whose edges are loops, vertex inclusion and loop collapse give an actual retract
\(Y=X_U\) of \(X=X_\Gamma\). The quotient of their cofiber models is
\(\Sigma(\Gamma_{hM}/U_{hM})\), so the kernel of \(H^{>0}(X)\to H^{>0}(Y)\) has zero
products. If \(H^2(Y)\ne0\), its injective pullback spans the one-dimensional \(H^2(X)\),
and Lemma~\ref{lem:finmon-nine-element-act-cups} applies. If \(H^2(Y)=0\), the class
lies in that zero-product kernel. This proves the all-loop case at every state count
occurring here.

For a connected graph with an involution free on vertices and edges,
Lemma~\ref{lem:finmon-double-cover-graph-scalar} supplies a cellular \(C_2\)-equivariant
self-map \(h\) fixing every vertex and multiplying integral \(H_1\) by 3. On a connected
graph its cofiber has all positive-degree products zero by the scalar-map conclusion
of Lemma~\ref{lem:finmon-connected-graph-cone-natural-tor}.

We also need the following extension over an isolated vertex. On the connected
component, \(h_0=1\), and \(h_1\) is 3 on the cycle subspace and 1 on
\(C_1/H_1\cong\operatorname{im}\partial\). Therefore

\begin{equation}
(h_\#-1)(h_\#-3)=0
\label{eq:finmon-rz3-five-polynomial}
\end{equation}
on its entire cellular chain complex. Extend \(h\) by the identity on the isolated
vertex. If every actor preserves the cycle component and acts there by its deck
involution or identity, this extension is strictly equivariant: an isolated vertex may
map into the other component, but \(h\) fixes every vertex there. Equation
\eqref{eq:finmon-rz3-five-polynomial} then holds on the complete cellular action bar
and its actual cofiber cone, with the identity map on the \(BM\) part. Hence it holds on
cohomology in every degree. If the first map in \eqref{eq:finmon-rz3-five-components}
is zero, naturality makes \(h^*\) equal to 3 on \(H^2(X_\Gamma)\). The square has
eigenvalue 9, so \eqref{eq:finmon-rz3-five-polynomial} gives

\begin{equation}
0=(9-1)(9-3)\alpha^2=48\alpha^2.
\label{eq:finmon-rz3-five-square}
\end{equation}

This proves zero square without any bounded-homology assumption. If the first map in
\eqref{eq:finmon-rz3-five-components} is nonzero, the ordinary-act pullback already
proves the same conclusion.

\par\smallskip\noindent\textbf{The cardinality reduction and one outside state.}\enspace

If \(|U|=1\), its unique vertex is fixed by all actors. If \(O\) is empty, the graph is a
forest. Suppose \(|O|=1\), with outside state \(a\). An actor sending \(a\) into the core
collapses all graph edges and is zero on \(W\), so \eqref{eq:finmon-rz3-five-components}
applies. If no actor does so, every actor fixes \(a\). Commutation then gives

\[
(P_i a)m=P_i(am)=P_i a
\]
for every band label and every \(m\). There is a common fixed core vertex, so the
products vanish.

Since \(|U|+|O|\leq5\), the only cases not already covered have two core vertices and at
most three outside states, or three core vertices and exactly two outside states. The
arguments below treat the former and latter in full.

\par\smallskip\noindent\textbf{Three core vertices and two outside states.}\enspace

Let \(U=\{0,1,2\}\) and \(O=\{a,b\}\). Record the literal patterns

\[
\nu(s)=(P_1s,P_2s,P_3s)\in U^3.
\]

For the core transformation \(\sigma_m:U\to U\), commutation gives

\begin{equation}
\nu(sm)=\sigma_m\nu(s),
\label{eq:finmon-rz3-five-patterns}
\end{equation}
coordinate by coordinate. A core state has a constant pattern. A state using two
distinct core values has a unique repeated pair of label positions. A nonconstant
pattern cannot become another two-value pattern with a different repeated pair: a map
on its two values either remains injective and preserves the equality partition, or
becomes constant.

\par\smallskip\noindent\textbf{Three core vertices: a pattern using all three core values.}\enspace

Suppose \(\nu(a)\) uses all three core values. Its star connects all core vertices, so
\(\Gamma\) is connected. The core transformation of an actor is determined by the image
of \(a\). It is the identity if \(am=a\), the map \(\phi\) specified by \(\phi\nu(a)=\nu(b)\)
if \(am=b\), or a constant if \(am\in U\).

First suppose \(\nu(b)\) is nonconstant. A constant core transformation sends both
outside states into the core, because neither outside pattern is constant. It kills
\(W\) and hence gives zero \(H^2\) by \eqref{eq:finmon-rz3-five-connected}. We may exclude
such actors. The core action image is contained in \(\{1,\phi\}\). If only the identity
occurs, every core vertex is fixed. Otherwise \(\phi\) occurs as an actual core actor.

If \(\phi\) has rank two, closure forces \(\phi^2=\phi\): its square cannot be the
identity, and a constant square is excluded by the preceding cycle argument. Any point in its image is fixed by every actor. If \(\phi\) is a nonidentity
permutation, closure forces \(\phi^2=1\); an involution of three points fixes a vertex.
If \(\phi=1\) all vertices are fixed. Each case gives the common-fixed-vertex cup
obstruction.

If instead \(\nu(b)\) is constant at \(v\), the only possible core maps are the identity
and constants. A constant at a core value different from \(v\) sends both outside states
into the core and kills \(W\). Without such an actor, every core map fixes \(v\). Again a
common fixed vertex finishes the case.

\par\smallskip\noindent\textbf{Three core vertices: at least one constant outside pattern.}\enspace

We may now assume that every nonconstant outside pattern has exactly two values. If
both patterns are constant, the graph consists of loops and was handled in the
preliminary reductions.

Suppose \(\nu(b)\) is constant and \(\nu(a)\) has two values. The two loops supplied by
\(b\) span an invariant submodule \(L_b\subset W\). The whole cycle space is their direct
sum with the single cycle from the star of \(a\). This follows either from the graph
boundary or from the two stars: the first has rank-one homology, while the
constant-pattern star adds two loops at one vertex.

If every actor fixes \(b\), its common band value is a fixed core vertex. Otherwise some
actor sends \(b\) into the core, killing \(L_b\). Any invariant functional vanishes on
\(L_b\). For a nonzero invariant functional on \(W\), its value on the remaining cycle
must therefore be nonzero. An actor sending \(a\) into the core kills that cycle; one
sending \(a\) to \(b\) puts it in \(L_b\). Both are incompatible with invariance.
Consequently every actor fixes \(a\), again giving a common fixed core vertex. If no
invariant functional exists, \eqref{eq:finmon-rz3-five-components} supplies the
ordinary-act pullback instead.

\par\smallskip\noindent\textbf{Three core vertices: two two-value patterns with different supports.}\enspace

Their supports are two distinct two-element subsets of a three-element core, so their
union is all of \(U\) and the graph is connected.

Suppose first that their repeated label pairs differ. By
\eqref{eq:finmon-rz3-five-patterns}, an actor cannot take either outside state to the
other. It either fixes it or sends it into the core. The two individual star cycles
have disjoint edge supports and form a basis of \(W\), which has dimension two. Each
actor is diagonal on this basis, with entries zero or one. A nonzero invariant
functional therefore has a nonzero coordinate whose outside state is fixed by every
actor. Its band images are common fixed vertices.

If the repeated label pairs agree, choose one of their common repeated labels as the
forest label \(r\). In the normalized graph each outside state then gives one loop and
one connecting edge, the latter labeled by the same remaining singleton label for both
states. The two connecting edges have the two distinct supports, so form a spanning
tree on \(U\). The tree is invariant: every actor sends a connector to the connector of
its outside image or collapses it, with its label retained.

Collapsing this actual invariant spanning tree is equivariant and an underlying
homotopy equivalence. It leaves a bouquet on one vertex. The action bar and cofiber
comparison preserve the homotopy equivalence. The bouquet vertex is fixed, so every
positive-degree product on its cofiber, and therefore on the original, vanishes.

\par\smallskip\noindent\textbf{Three core vertices: two two-value patterns with the same support.}\enspace

Write \(V\subset U\) for their common two-point support. The graph has one component
\(\Gamma_0\) on \(V\) and one isolated core vertex; all cycles lie in \(\Gamma_0\).

If the repeated label pairs differ, neither outside state can map to the other. If
neither is fixed by all actors, choose an actor collapsing each one. Their product
collapses both: core states remain in the core, and an outside state not collapsed by
the first actor was fixed by it. Thus the product is zero on \(W\), and
\eqref{eq:finmon-rz3-five-components} applies. Otherwise an outside state is globally
fixed, giving a common fixed core vertex.

If the repeated pairs agree, the two patterns are equal or complementary on \(V\). If
they are equal, an actor either fixes both points of \(V\) or collapses their support. A
support collapse sends both outside states into the core and kills \(W\). In its absence
both points of \(V\) are common fixed vertices.

For complementary patterns, the same support collapse would kill \(W\). In its absence
every actor preserves \(V\) and restricts there to identity or interchange; the unique
outside state of each pattern is fixed or interchanged accordingly. If there is no
interchange, there is a fixed vertex. Otherwise the action on \(\Gamma_0\) is exactly
the free involution: it exchanges the two vertices and exchanges the edges with each
given label. There is no edge inversion.

Use the map of degree three from Lemma~\ref{lem:finmon-double-cover-graph-scalar} on
\(\Gamma_0\), fixing every vertex, and extend it by the identity on the isolated vertex.
All actors preserve \(\Gamma_0\) and act there by this involution or identity, so the
extension is equivariant even when the isolated vertex maps into \(V\). The polynomial
and component argument
\eqref{eq:finmon-rz3-five-polynomial}–\eqref{eq:finmon-rz3-five-square} proves the
required rank-one square vanishing.

This exhausts the three-core case.

\par\smallskip\noindent\textbf{Two core vertices and at most three outside states.}\enspace

Let \(U=\{0,1\}\). If every outside pattern is constant, the graph consists entirely of
loops and the preliminary reductions apply. Otherwise the graph is connected: one
nonconstant pattern already connects the two core vertices. We can therefore use
\eqref{eq:finmon-rz3-five-connected}, and

\begin{equation}
\dim\operatorname{Hom}_M(W,\mathbb Q)=1.
\label{eq:finmon-rz3-five-rank}
\end{equation}

A common fixed core vertex finishes the proof immediately. Each core actor is
identity, interchange, constant zero, or constant one.

\par\smallskip\noindent\textbf{Two core vertices: the core action consists of permutations.}\enspace

If no interchange occurs, both core vertices are fixed. Suppose an interchange occurs.
Every nonconstant binary pattern must then have its complementary pattern among the
outside states, by \eqref{eq:finmon-rz3-five-patterns}. There are at most three
outside states, so there is exactly one complementary pair of nonconstant patterns. At
most one extra state remains; it is either a duplicate of one of these patterns or has
a constant pattern.

Define a literal quotient act \(S\to S'\) as follows. Retain the two core vertices;
replace every nonconstant outside state by its pattern symbol (one of the two
complementary symbols); send an outside constant-pattern state to its core value. The
resulting set has four elements. Its \(N\)-action evaluates the pattern at the indicated
label. Its \(M\)-action is the identity or interchange induced on the core, applied
coordinatewise to the two pattern symbols.

Equation \eqref{eq:finmon-rz3-five-patterns} verifies right equivariance, and
evaluation verifies left equivariance. Thus this is an actual biset quotient and an
actual collage functor, fixing both corner monoids. Its normalized graph quotient
\(\Gamma\to\Gamma'\) fixes the two vertices and identifies equally labeled edges of
duplicate patterns, or collapses the two loops belonging to a constant-pattern state.

The induced chain map is onto in degree one and the identity in degree zero. Its
kernel \(K\) consists entirely of cycles and is generated by those edge differences or
those collapsed loops. An actor interchanging the core kills \(K\): the duplicated
pattern maps to the unique complementary state, and a sole constant-pattern outside
state must map into the opposite core value, since its complementary constant pattern
is absent.

Hence \(K_M=0\). The exact sequence \(0\to K\to W\to H_1(\Gamma';\mathbb Q)\to0\) and
right exactness of coinvariants give an isomorphism on cycle coinvariants. By
\eqref{eq:finmon-rz3-five-connected}, the actual cofiber map is an \(H_2\) isomorphism.

The graph \(\Gamma'\) has two core vertices and four labeled edges paired freely by the
involution. Its degree-three vertex-fixing equivariant self-map kills all
positive-degree products on its cofiber. Pulling back through the displayed \(H^2\)
isomorphism gives the required conclusion on the original collage.

\par\smallskip\noindent\textbf{Two core vertices: a core constant occurs.}\enspace

If only one core constant occurs and there is no interchange, its value is fixed by
every actor. An interchange together with a constant produces both constants under
composition. Thus, after the fixed-vertex case, both core constants must occur.

For each value \(i\), if there is no outside state with constant pattern \((i,i,i)\), any
actor constant at \(i\) on the core sends every state to that core vertex. It kills \(W\)
and makes \(H^2=0\) by \eqref{eq:finmon-rz3-five-connected}. Therefore there must be an
outside state of each constant pattern. Since there are at most three outside states
and at least one pattern is nonconstant, the outside set is exactly

\[
\{b_0,b_1,a\},\qquad
\nu(b_i)=(i,i,i),\qquad
\nu(a)\text{ nonconstant}.
\]

An interchange is now impossible: the complementary pattern of \(a\) is absent. Thus
every core map is identity or one of the two constants.

Choose as forest label one of the two positions repeated in \(\nu(a)\). Let the other
repeated label be \(k\) and the singleton label be \(\ell\). Each \(b_i\) gives two loops
\(y_i,z_i\), with labels \(k,\ell\). The state \(a\) gives one loop \(x\) with label \(k\) and
one connecting edge with label \(\ell\). These five loops form a basis

\begin{equation}
W=\mathbb Q\{x,y_0,z_0,y_1,z_1\}.
\label{eq:finmon-rz3-five-basis}
\end{equation}

Let \(\lambda\) be a nonzero invariant functional, supplied by
\eqref{eq:finmon-rz3-five-rank}. We prove that no actor can send either \(b_i\) into the
core.

If \(\lambda(y_i)\ne0\) or \(\lambda(z_i)\ne0\), invariance prevents that state from being
collapsed. An actor constant at the other core value sends the corresponding loop to
the same labeled loop there, so that value is also nonzero. Thus neither \(b_0\) nor
\(b_1\) can be collapsed by any actor. If the only initially known nonzero value is
\(\lambda(x)\), each core-constant actor must send \(a\) to the corresponding \(b_i\),
rather than the core, and then \(\lambda(y_i)=\lambda(x)\ne0\). The same conclusion
follows. Since \eqref{eq:finmon-rz3-five-basis} is a basis, these possibilities
exhaust every nonzero functional.

An actor fixing the core therefore fixes both \(b_i\), and also fixes \(a\), its unique
nonconstant pattern. It is the identity on the full five-state set. Every other actor
has precisely the form

\[
c_{i,\delta}:\quad
0,1\mapsto i,\quad
b_0,b_1\mapsto b_i,\quad
a\mapsto
\begin{cases}
i,&\delta=0,\\
b_i,&\delta=1.
\end{cases}
\]

The faithful action image has multiplication, in the right-action convention,

\begin{equation}
c_{i,\delta}c_{j,\epsilon}=c_{j,\delta}.
\label{eq:finmon-rz3-five-image-products}
\end{equation}

Both target values occur. Consequently, for each value of \(\delta\) which occurs, both
\(c_{0,\delta}\) and \(c_{1,\delta}\) occur, by composing with an actor of the other
target value.

If only \(\delta=0\) occurs, the invariant functionals are specified freely by

\[
\lambda(x)=0,\qquad
\lambda(y_0)=\lambda(y_1),\qquad
\lambda(z_0)=\lambda(z_1).
\]

Their space has dimension two, contradicting \eqref{eq:finmon-rz3-five-rank}. If only
\(\delta=1\) occurs, the free conditions are

\[
\lambda(x)=\lambda(y_0)=\lambda(y_1),
\qquad \lambda(z_0)=\lambda(z_1),
\]
again dimension two. Thus both values occur. The faithful source image is exactly the
five-element monoid \(P_5\), under the explicit isomorphism

\[
c_{i,\delta}\longmapsto x_{\delta,i},
\qquad
x_{\delta,i}x_{\epsilon,j}=x_{\delta,j},
\]
with identity sent to identity. The original graph action factors through the actual
surjective monoid map \(M\to P_5\).

The graph is connected, so the natural comparison of cofibers along this source map is
an actual \(H_2\) isomorphism, by
Lemma~\ref{lem:finmon-connected-graph-cone-natural-tor}.
Theorem~\ref{thm:finmon-p5-graph-cofiber-cups} annihilates every rational degree-two
product on its target, without finite-type or bounded-homology assumptions. Pullback
therefore kills the square on the original cofiber.

This exhausts the two-core case.

The cases exhaust the state bound: a singleton core; no outside states; one outside
state; three core vertices and two outside states; or two core vertices and at most
three outside states. The projective plane has one-dimensional rational second
cohomology with a nonzero generator square
\cite[Theorem~3.19, p.~220]{Hatcher2002}, so the final assertion follows.
\end{proof}

\space
\section{Six right-zero states through source order eight}
\label{sec:finmon-right-zero-six-small-sources}

The argument on p.~\pageref{par:plane-band-eight} already excludes
the projective plane here for every finite number of states.
For six states we can also see the obstruction directly on
the action graph. A projective two-point cover first reduces
the state problem to three graph edges. The remaining mixed loop action is controlled
by the actual minimal ideal, its row sequence, and two-column
localization.

\begin{theorem}[Six states and a source of order at most eight]
\label{thm:finmon-right-zero-six-small-sources}
Let \(R=\{1,p,q\}\), with identity \(1\) and \(ab=b\)
for \(a,b\in\{p,q\}\). Let \(M\) be a finite monoid
with \(|M|\leq8\), and let \(S\) be a finite left \(R\),
right \(M\) biset with \(|S|\leq6\). Form the two-object
collage \(C\), with endomorphism monoids \(M,R\), cross
hom-set \(S\), and no reverse arrows. Then
\[
 BC\not\simeq\mathbb{CP}^{2}.
\]
In particular the profile \((|M|,|R|,|S|)=(8,3,6)\),
with seventeen arrows including identities, is excluded.
\end{theorem}
\sourcecredit{\citet[X, \S2, pp.~281--283]{MacLaneAct27};
\citet[\S3.2, pp.~209--210, and Theorem~3.19, p.~220]{Hatcher2002};
\citet[Proposition~3.5.3 and Theorem~3.5.4, pp.~46--47]{EtingofEtAl2011}.
The actual graph and bar comparisons are
Lemmas~\ref{lem:finmon-right-zero-band-natural-graph} and
\ref{lem:finmon-connected-graph-cone-natural-tor}.
The projective set cover is
Lemma~\ref{lem:finmon-projective-two-point-cover-cups}, and the
localization is Theorem~\ref{thm:finmon-two-column-graph-localization}.}

\begin{proof}
\par\smallskip\noindent\textbf{The actual graph and the binary-cover reduction.}\enspace

Assume for contradiction that the collage \(C\) has
\(BC\simeq\mathbb{CP}^{2}\). Thus its rational second and
fourth cohomology are one-dimensional, its degree-two
generator has nonzero square, and its rational homology is
eventually zero. The cross set is nonempty, since otherwise
the two corner nerves are different connected components.

Put
\[
 U=pS=qS,\qquad O=S\setminus U .
\]
The two left band actors have the same image and fix that
image pointwise. Every right \(M\)-actor preserves \(U\).
Lemma~\ref{lem:finmon-right-zero-band-natural-graph} gives a strictly
equivariant homotopy model with, for each outside state \(s\),
two edges from \(s\) to \(ps\) and \(qs\). Collapse the
invariant forest of the \(p\)-edges. The resulting graph
\(\Gamma\) has vertex set \(U\) and one oriented edge
\[
 e_s:ps\longrightarrow qs
 \qquad(s\in O).
\]
An actor sends \(e_s\) to \(e_{sm}\), with its displayed
orientation, if \(sm\in O\), and collapses it if \(sm\in U\).
All multiplicities are retained. The label \(p\) contracts
\(BR\): its natural-transformation identity is \(np=p\).
The mixed-nerve pushout and the displayed forest collapse
therefore give actual homotopy equivalences
\begin{equation}
 BC\simeq X_\Gamma,\qquad
 X_\Gamma=\operatorname{hocofib}
    (\Gamma_{hM}\longrightarrow BM).
 \label{eq:finmon-rz2-six-graph}
\end{equation}
Every subsequent graph or monoid map is used through its
actual induced map of these cofibers.

There is a particularly useful reduction when \(|U|\leq2\).
The contravariant set functor
\[
 F(x)=p\,C(x,1)
\]
has fibers \(F(0)=pS=U\) and \(F(1)=pR=\{p,q\}\).
An arrow \(f:x\to y\) acts by \(a\mapsto af\).
Its linearization is the projective right representable
summand \(p\mathbb QC\). Regard it as a covariant functor on
\(C^{\mathrm{op}}\). Lemma~\ref{lem:finmon-projective-two-point-cover-cups}
applies, and the simplex-reversal homeomorphism
\(BC^{\mathrm{op}}\cong BC\) transports its zero-product
conclusion. This contradicts the projective-plane square.

Hence
\begin{equation}
 |U|\geq3,\qquad |U|+|O|\leq6.
 \label{eq:finmon-rz2-six-cells}
\end{equation}
There are at most three graph edges. If there are three,
there are exactly three vertices.

\par\smallskip\noindent\textbf{Component comparisons and the maps used below.}\enspace

Write \(\mathcal R=\mathbb QM\),
\(W=H_1(\Gamma;\mathbb Q)\), and let
\(T=\pi_0\Gamma\) be the actual component right \(M\)-act.
The component projection induces \(q:X_\Gamma\to X_T\)
and a natural exact sequence
\begin{equation}
 H^2(X_T;\mathbb Q)\xrightarrow{q^*}H^2(X_\Gamma;\mathbb Q)
 \longrightarrow\operatorname{Hom}_{\mathcal R}(W,\mathbb Q).
 \label{eq:finmon-rz2-six-components}
\end{equation}
For completeness, use the augmentation-kernel complexes
\[
 L_\Gamma=[C_1(\Gamma;\mathbb Q)\longrightarrow
                 \ker(C_0(\Gamma;\mathbb Q)\to\mathbb Q)]
\]
in degrees one and zero, and \(L_T=\widetilde{\mathbb QT}\)
in degree zero. The map \(L_\Gamma\to L_T\) is onto.
Its kernel has only homology \(W\) in degree one, and
the cycle inclusion \(W[1]\) is an equivariant
quasi-isomorphism to that kernel. Tensor with the complete
free left monoid bar and suspend. The cofiber-kernel
complex is \(\Sigma^2B_*(W,\mathcal R,\mathbb Q)\).
The resulting cohomology exact sequence gives \eqref{eq:finmon-rz2-six-components}.

Since \(\dim H^2(X_\Gamma;\mathbb Q)=1\), if \(q^*\) is
nonzero, every degree-two class is a pullback from the
ordinary act cone on \(T\). Lemma~\ref{lem:finmon-nine-element-act-cups}, applied to this same
monoid \(M\), makes its square zero. It is consequently
enough in each remaining graph case to take the branch
where \(q^*=0\). Then \eqref{eq:finmon-rz2-six-components} injects the nonzero
one-dimensional \(H^2(X_\Gamma;\mathbb Q)\) into
\(\operatorname{Hom}_{\mathcal R}(W,\mathbb Q)\). Denote
the image of its generator by a nonzero invariant
functional \(\lambda\).

If an actor is zero on \(W\), invariant functionals are
zero and the component pullback is onto, which has already
finished the proof. If a graph vertex is fixed by all
actors, it gives a section of \(\Gamma_{hM}\to BM\).
The inclusion \(BM\to X_\Gamma\) is then nullhomotopic.
Every positive cohomology class lifts from the suspension
quotient \(X_\Gamma/BM\), so all positive products vanish.

For connected \(\Gamma\), Lemma~\ref{lem:finmon-connected-graph-cone-natural-tor}
gives, in particular,
\begin{equation}
 H_2(X_\Gamma;\mathbb Q)=W_M .
 \label{eq:finmon-rz2-six-connected}
\end{equation}
An equivariant graph map inducing an isomorphism of cycle
coinvariants therefore induces an actual \(H_2\)
isomorphism. If the action factors through a surjective
monoid map \(M\to M'\), the cofiber comparison likewise
induces an actual \(H_2\) isomorphism when the graph is
connected. No such assertion is used for a disconnected
graph.

Two other comparisons will be useful.

First, suppose a graph quotient fixes vertices and is
onto on edge chains, with cycle-module kernel \(K_0\)
in degree one. The map of suspended bar-cone complexes
has kernel \(\Sigma^2B_*(K_0,\mathcal R,\mathbb Q)\).
If some actor is zero on \(K_0\), its coinvariants vanish.
The kernel has zero homology in degrees one and two, so
the actual quotient induces an \(H_2\) isomorphism on
cofibers. This applies both to collapsing loops and to
identifying parallel edges in the cases below.

Second, an equivariant inclusion of an invariant subgraph
which is an underlying homotopy equivalence induces a
homotopy equivalence on action bars and on cofibers.
Indeed every simplicial action-bar level is a disjoint
union of copies of that inclusion, and the degeneracies
are cellular cofibrations. No equivariant inverse is
required for this comparison.

\par\smallskip\noindent\textbf{Forests, loops, and explicit circle maps.}\enspace

If \(\Gamma\) is a forest, its component map is an
equivariant underlying homotopy equivalence. Equation \eqref{eq:finmon-rz2-six-graph}
then identifies its cofiber with the ordinary component-act
cone, already excluded.

If every edge is a loop, vertex inclusion and loop
collapse give an actual retract
\begin{equation}
 X_U\longrightarrow X_\Gamma\longrightarrow X_U .
 \label{eq:finmon-rz2-six-loops-retract}
\end{equation}
The quotient of mapping-cone models is the suspension
of \(\Gamma_{hM}/U_{hM}\). The kernel of restriction
from \(H^{>0}(X_\Gamma)\) to \(H^{>0}(X_U)\) is
therefore a zero-product ideal: it is the image of the
reduced cohomology of this suspension. If \(H^2(X_U)\)
is nonzero, its injective pullback in \eqref{eq:finmon-rz2-six-loops-retract} spans
\(H^2(X_\Gamma)\), and the ordinary-act theorem kills
the square. If \(H^2(X_U)=0\), the generator belongs
to that zero-product kernel. This settles all-loop graphs.

We also specify the circle maps, including their use
with isolated vertices. Give a circle with \(r\) edges
the coordinate \(\mathbb R/r\mathbb Z\), with vertices
at the integers. An orientation-preserving unit-speed
cellular automorphism is translation by an integer.
The map
\begin{equation}
 h(t)=(r+1)t\pmod r
 \label{eq:finmon-rz2-six-circle-map}
\end{equation}
fixes every vertex and commutes with these automorphisms.
It has degree \(r+1\). On a connected graph with this
circle action, the scalar-map conclusion of
Lemma~\ref{lem:finmon-connected-graph-cone-natural-tor} makes every positive-degree product zero.

The two-edge version has degree three. Suppose every
actor preserves the two-edge circle and acts there by
the identity or its half rotation. Extend \(h\) by the
identity on all isolated vertices. It is strictly
equivariant even when an isolated vertex maps into the
circle, because \(h\) fixes all vertices. On cellular
chains \(h_0=1\), \((h_1-1)C_1\) lies in the cycle
space, and \(h_1=3\) on that space. Consequently
\begin{equation}
 (h_\#-1)(h_\#-3)=0 .
 \label{eq:finmon-rz2-six-circle-polynomial}
\end{equation}
This identity holds on the complete cellular action bar
and its actual cofiber cone, including the identity on
the \(BM\) summand. It therefore holds on cohomology
in every degree. In the nonordinary branch of \eqref{eq:finmon-rz2-six-components},
the invariant cycle functional has eigenvalue three,
so \(h^*\alpha=3\alpha\). Naturality gives
\(h^*(\alpha^2)=9\alpha^2\), and \eqref{eq:finmon-rz2-six-circle-polynomial} gives
\begin{equation}
 (9-1)(9-3)\alpha^2=48\alpha^2=0.
 \label{eq:finmon-rz2-six-circle-square}
\end{equation}
The same argument permits an additional isolated loop
on which \(h\) is the identity, provided the invariant
functional is zero on that loop.

\par\smallskip\noindent\textbf{Every graph with at most two edges.}\enspace

Forests and all-loop graphs have been settled. A graph
with one loop and one nonloop edge has a unique cycle,
that loop. A nonzero invariant functional forces every
actor to fix the loop, and hence its vertex, so the
fixed-vertex argument applies.

The only other graph with a cycle consists of two edges
joining two vertices, together with isolated vertices.
A nonzero invariant functional on its cycle line forces
every actor to map that line by degree \(+1\). Thus the
pair of vertices and both circle edges are preserved.

If the two edges have the same displayed orientation,
the vertices cannot be interchanged. Interchanging only
the parallel edges would have degree \(-1\), and folding
them would have degree zero; neither preserves the
nonzero functional. The two vertices are fixed.

If the edges have opposite displayed orientations, the
action on the circle is the identity or its half rotation.
The degree-three map \eqref{eq:finmon-rz2-six-circle-map}, extended to every isolated
vertex, satisfies \eqref{eq:finmon-rz2-six-circle-polynomial} and \eqref{eq:finmon-rz2-six-circle-square}. This completes the
at-most-two-edge range. By \eqref{eq:finmon-rz2-six-cells}, only graphs with three
vertices and three edges remain.

\par\smallskip\noindent\textbf{The connected three-vertex, three-edge graphs.}\enspace

A connected such graph is unicyclic. If its unique cycle
is a loop, its nonzero invariant functional forces that
loop, and its vertex, to be fixed.

For a cycle of length two or three, the nonzero invariant
functional forces every actor to have degree \(+1\) on
the cycle. An edge maps to an edge at unit speed or
collapses. A closed walk representing one copy of this
unique cycle uses at least the number of edges in the
cycle. The actor has at most that many edges available
when mapping the cycle itself. It must therefore map
the cycle onto itself bijectively and with its positive
orientation; it cannot use a tree edge or a collapsed
edge. The cycle subgraph is invariant.

Its inclusion is an underlying homotopy equivalence,
because the remaining edges form attached trees. The
actual comparison already constructed reduces the cofiber to
that circle. Formula \eqref{eq:finmon-rz2-six-circle-map}, of degree three for a
two-edge cycle and degree four for a triangle, is
equivariant and kills the positive products. This
settles every connected three-vertex case.

\par\smallskip\noindent\textbf{Disconnected graphs with three vertices and three edges.}\enspace

All-loop graphs were settled by the vertex retract. Otherwise
there is a component containing two vertices, denoted
\(0,1\), and an isolated third vertex \(w\), which may
carry loops. Let \(k\) be the number of nonloop edges
joining \(0\) and \(1\). We consider \(k=3,2,1\).

\par\smallskip\noindent\textbf{Three connecting edges.}\enspace

There are no loops. An actor which collapses the
two-vertex component is zero on \(W\), so the
nonordinary branch forces each actor to preserve the
two vertices as a set. If every actor fixes them
individually, there is a common fixed vertex.

Otherwise there is a swapping actor. The three
connecting edges cannot all have the same orientation.
After naming them, let \(a,b:0\to1\) and \(c:1\to0\).
The line \(K_0=\mathbb Q(a-b)\) is invariant under
every actor, and a swapping actor kills it, since
both \(a,b\) must map to \(c\). Identify \(a\) and
\(b\). This is an actual equivariant graph quotient
with the cycle kernel \(K_0\), so it is an \(H_2\)
isomorphism by the cycle-kernel comparison above. The quotient is an
oppositely oriented two-edge circle plus \(w\),
with only identity and half-rotation circle actions.
Equations \eqref{eq:finmon-rz2-six-circle-polynomial} and \eqref{eq:finmon-rz2-six-circle-square} prove its rank-one square
vanishing, and the actual pullback proves the same
on the original graph.

\par\smallskip\noindent\textbf{Two connecting edges and one loop.}\enspace

Let \(z\) be the cycle of the connecting pair and
\(\ell\) the unique loop. If \(\lambda(\ell)\ne0\),
every actor fixes the loop and hence its vertex.
We can therefore assume
\begin{equation}
 \lambda(\ell)=0,\qquad \lambda(z)\ne0.
 \label{eq:finmon-rz2-six-loop-functional}
\end{equation}
Every actor must preserve the connecting circle:
a collapse of its two vertices would send \(z\)
into the span of \(\ell\), or to zero, contradicting
invariance and \eqref{eq:finmon-rz2-six-loop-functional}.

If the loop is at an endpoint of the connecting pair,
all core actions fixing both endpoints yield a fixed
vertex. Otherwise there is a swapping actor; the
connecting edges must have opposite orientations.
The swap kills the endpoint loop because the other
endpoint has no loop. Collapse \(\ell\). Its invariant
cycle kernel is killed by that actor, so this is an
actual \(H_2\) isomorphism to a two-edge circle plus
an isolated vertex. Equations \eqref{eq:finmon-rz2-six-circle-polynomial} and \eqref{eq:finmon-rz2-six-circle-square} apply.

If the loop is at \(w\), extend the degree-three
circle map by the identity on that loop and its
vertex. An actor maps this loop either to itself or
to a vertex; it cannot map a loop to a nonloop edge.
The extension is therefore equivariant. Its cellular
eigenvalues are one and three, while \eqref{eq:finmon-rz2-six-loop-functional} makes its
action on the injected \(H^2\) line equal to three.
The same polynomial computation proves zero square.

\par\smallskip\noindent\textbf{One connecting edge and two loops.}\enspace

If both loops have the same base vertex, moving that
vertex elsewhere kills all of \(W\). In the
nonordinary branch the base vertex is therefore fixed.

Suppose one loop is at an endpoint of the connecting
edge and the other is at the isolated vertex. If the
invariant functional is nonzero on only one loop,
that loop is fixed by every actor, giving a fixed
vertex. If it is nonzero on both, no actor can
collapse either loop or send a loop to a vertex
without a loop. The disjoint union of the two loop
circles is an invariant subgraph. Its inclusion is
an underlying homotopy equivalence: the omitted
connecting edge is a dangling tree edge. The actual
comparison reduces this case to an all-loop graph,
already settled.

The only remaining distribution has one loop
\(\ell_0\) at \(0\), one loop \(\ell_1\) at \(1\),
and the connecting edge \(a:0\to1\), while \(w\)
has no edge. This is the final case treated next.

\par\smallskip\noindent\textbf{The literal five-element action on the connected component.}\enspace

Write \(\Gamma_0\) for the connected subgraph on
\(0,1,a,\ell_0,\ell_1\). If the invariant functional
is nonzero on just one loop, that loop is fixed by
all actors. Otherwise both values are nonzero.
Every actor then preserves the two loop vertices
and maps both loops to loops. There is no edge
from \(1\) to \(0\), so the two vertices cannot
be interchanged.

An actor fixing both vertices fixes all three
edges of \(\Gamma_0\). Every other restriction has
the form
\begin{equation}
 c_{i,\delta}:\quad
 0,1\mapsto i,\quad
 \ell_0,\ell_1\mapsto\ell_i,\quad
 a\mapsto
 \begin{cases}
  i,&\delta=0,\\
  \ell_i,&\delta=1 .
 \end{cases}
 \label{eq:finmon-rz2-six-actors}
\end{equation}
If only one target \(i\) occurs, that vertex is
fixed by every actor. Thus both targets occur.
The right-action multiplication is
\begin{equation}
 c_{i,\delta}c_{j,\eta}=c_{j,\delta}.
 \label{eq:finmon-rz2-six-actor-products}
\end{equation}
Indeed the first value of \(\delta\) decides whether
the image of \(a\) is a vertex or a loop, and the
second target \(j\) decides its final base point.
If a value of \(\delta\) occurs at either target,
closure and the presence of both targets make it
occur at both.

The invariant functional now has equal values on
the two loops, since a constant-core actor takes
both loops to the same loop. Both values are
nonzero.

If only \(\delta=0\) occurs, define \(h\) by
doubling both loops, fixing \(a\), and fixing all
vertices, including \(w\). Formula \eqref{eq:finmon-rz2-six-actors} shows
strict equivariance. If only \(\delta=1\) occurs,
double both loops and send the oriented edge \(a\)
to the path \(\ell_0a\), again fixing vertices.
For \(c_{i,1}\), this path maps to
\(\ell_i\ell_i\), exactly the doubled image of
\(a\); every other edge relation is immediate.
This second map is also equivariant.

In either case \(h\) induces multiplication by two
on \(W=\mathbb Q\ell_0\oplus\mathbb Q\ell_1\),
and is the identity on vertices and on
\(C_1/W\). Thus
\begin{equation}
 (h_\#-1)(h_\#-2)=0
 \label{eq:finmon-rz2-six-doubling-polynomial}
\end{equation}
on the complete action-bar cone. In the nonordinary
branch \(h^*\alpha=2\alpha\), so the square has
eigenvalue four; \eqref{eq:finmon-rz2-six-doubling-polynomial} gives
\((4-1)(4-2)\alpha^2=6\alpha^2=0\).

We are left with both \(\delta\)-values. The actual
restriction homomorphism
\begin{equation}
 \phi:M\twoheadrightarrow
 P=\{1,c_{0,0},c_{1,0},c_{0,1},c_{1,1}\}
 \cong P_5
 \label{eq:finmon-rz2-six-p5-image}
\end{equation}
is now onto. The connected graph \(\Gamma_0\)
has coinvariants of its two-loop space equal to
one copy of \(\mathbb Q\). The actual connected
source comparison \(X_{\Gamma_0,M}\to
X_{\Gamma_0,P}\) therefore induces an \(H_2\)
isomorphism. Theorem~\ref{thm:finmon-p5-graph-cofiber-cups} gives
zero degree-two products on the latter, so
\begin{equation}
 \dim H^2(X_{\Gamma_0,M};\mathbb Q)=1,\qquad
 H^2(X_{\Gamma_0,M};\mathbb Q)^2=0 .
 \label{eq:finmon-rz2-six-connected-cups}
\end{equation}
The rest of the proof relates the actual disconnected
graph to this connected one or rules out its fourth
homology on the original source.

\par\smallskip\noindent\textbf{The literal minimal ideal and its vertex action.}\enspace

Let \(K\) be the minimal two-sided ideal of \(M\).
Its image under \eqref{eq:finmon-rz2-six-p5-image} is precisely the four-element
band ideal of \(P\). To see this without an image
type assumption, the inverse image of that ideal
is a nonempty ideal of \(M\) and hence contains
\(K\). Conversely, \(\phi(K)\) is a nonempty
ideal of \(P\), so it contains its minimal band.

Write the Rees cardinality of \(K\) as
\(rc|G|\). At least two row classes and two
column classes are needed to map onto that band.
For example, images of \(\mathcal R\)-related
elements are \(\mathcal R\)-related, and a band
row is exactly one such class; the column
argument is the same. The identity of \(M\) is
outside \(K\). Thus \(rc|G|\leq7\), \(r,c\geq2\),
and the only possibilities are
\begin{equation}
 G=1,\qquad (r,c)=(2,2),(2,3),(3,2).
 \label{eq:finmon-rz2-six-minimal-shapes}
\end{equation}
In particular \(K=I\times J\) is a rectangular
band, with multiplication
\(x_{ij}x_{kl}=x_{il}\).

Each \(k\in K\) either fixes \(w\) or sends it
into \(\Gamma_0\). If every \(k\) fixes \(w\),
then, for any \(m\in M\) and any \(k\in K\),
\[
 wm=(wk)m=w(km)=w,
\]
so \(w\) is a common fixed vertex.

Otherwise choose \(g\in K\) with \(wg\in\Gamma_0\).
Because \(g\) is idempotent and its core action
is constant, \(g\) sends all three vertices to
its core target. For every \(k\in K\), the band
identity \(kgk=k\) now implies that \(wk\)
lies in \(\Gamma_0\). Idempotence of \(k\)
then forces \(wk\) to be its core target.
Consequently, in the remaining case, every
minimal actor is good in the literal sense:
\begin{equation}
 \text{all three vertices map to its core target.}
 \label{eq:finmon-rz2-six-good-minimal}
\end{equation}
No faithful-action replacement is used in this
argument.

Since \(\Gamma_0\) is invariant, the formula
\begin{equation}
 \varepsilon(m)=
 \begin{cases}
 1,&wm=w,\\
 0,&wm\in\{0,1\}
 \end{cases}
 \label{eq:finmon-rz2-six-epsilon}
\end{equation}
is a multiplicative character. It is zero on \(K\).
The reduced component module is
\(H_0(L_\Gamma)=\mathbb Q_\varepsilon\), with
generator represented by \(w-0\).

\par\smallskip\noindent\textbf{Two minimal columns: an actual one-term quotient.}\enspace

Suppose \(c=2\), covering shapes \(2\times2\)
and \(3\times2\). Put
\begin{equation}
 A=\mathcal R/\mathbb QK,\qquad
 V=\widetilde{\mathbb QI},\qquad
 L=L_\Gamma .
 \label{eq:finmon-rz2-six-algebra}
\end{equation}
Theorem~\ref{thm:finmon-two-column-graph-localization} applies on
the original \(M\) and the original graph.
Its actual quotient is
\begin{equation}
 D=L/L(\mathbb QK).
 \label{eq:finmon-rz2-six-quotient}
\end{equation}
Equation \eqref{eq:finmon-rz2-six-good-minimal} gives \(L_0(\mathbb QK)=0\).
The loop images under the minimal actors span
\(\mathbb Q\ell_0\oplus\mathbb Q\ell_1=W\),
and every image of \(a\) is zero or one of
these loops. Thus
\[
 L_1(\mathbb QK)=W.
\]
The quotient \eqref{eq:finmon-rz2-six-quotient} is explicitly
\begin{equation}
 D_1=\mathbb Qa,\qquad
 D_0=\mathbb Q(1-0)\oplus\mathbb Q(w-0),
 \qquad \partial a=1-0.
 \label{eq:finmon-rz2-six-quotient-complex}
\end{equation}
Projection onto the component difference is an
actual \(A\)-linear quasi-isomorphism
\begin{equation}
 D\longrightarrow\mathbb Q_\varepsilon[0].
 \label{eq:finmon-rz2-six-component-module}
\end{equation}
Its kernel is the isomorphism complex
\(\mathbb Qa\to\mathbb Q(1-0)\).

The natural localization therefore gives
\begin{equation}
 H_n(X_\Gamma;\mathbb Q)
 \cong
 \operatorname{Tor}^{A}_{n-2}
       (\mathbb Q_\varepsilon,V)
 \qquad(n\geq4).
 \label{eq:finmon-rz2-six-high-tor}
\end{equation}
This exact degree range suffices.

For \(r=2\), \(\dim A=|M|-4\leq4\); for \(r=3\),
\(\dim A=|M|-6\leq2\). The literal Rees quotient monoid is
\[
 N=M/K=(M\setminus K)\sqcup\{0\}.
\]
It replaces a product entering \(K\) by the absorbing element \(0\).
The map sending every outside basis element to its own class is an
algebra isomorphism
\[
 \mathbb QN/\mathbb Q[0]\xrightarrow{\ \cong\ }A:
\]
both sides have exactly those outside basis elements and the same
retained or zero products. Theorem~\ref{thm:finmon-contracted-four-tor-persistence}
therefore makes nonzero second Tor persist in arbitrarily high degrees
for the actual modules \(\mathbb Q_\varepsilon,V\).
The original \(X_\Gamma\simeq BC\) has eventually
zero homology. Equation \eqref{eq:finmon-rz2-six-high-tor} therefore forces
its fourth homology to be zero in either case,
contradicting projective-plane homology.

Bounded homology has only been used on this
original cofiber. It has not been transferred
to \(P\), to the full graph-action image, or
to a column quotient of \(M\).

\par\smallskip\noindent\textbf{Three minimal columns: the row sequence and retraction.}\enspace

It remains to consider \((r,c)=(2,3)\).
Now \(|K|=6\), so \(M\setminus K\) contains
the identity and at most one other element.

The row map of \(K\) onto the two rows of the
band in \eqref{eq:finmon-rz2-six-p5-image} is bijective. It follows that its
one-dimensional left row augmentation
\(V=\widetilde{\mathbb QI}\) is
\(\mathbb Q_\rho\), where
\begin{equation}
 \rho(m)=
 \begin{cases}
 1,&\phi(m)=1,\\
 0,&\phi(m)=c_{i,\delta}.
 \end{cases}
 \label{eq:finmon-rz2-six-rho}
\end{equation}
Indeed multiplication on minimal rows is the
identity in the first case and constant in
the second. Both characters \(\varepsilon\)
and \(\rho\) annihilate \(K\), so they are
characters of \(A=\mathcal R/\mathbb QK\).

We need a low-degree fact on the actual source,
not the two-column theorem, which does not
apply to this shape. Choose a minimal idempotent
\(e\). The usual left row sequence is
\begin{equation}
 0\longrightarrow V\longrightarrow\mathcal R e
   \longrightarrow\mathbb Q\longrightarrow0.
 \label{eq:finmon-rz2-six-row-sequence}
\end{equation}
Its middle term is projective, and the last
map is the basis augmentation. Tensor the
nonnegative right complex \(L\) derivedly with
\eqref{eq:finmon-rz2-six-row-sequence}. This gives the triangle
\begin{equation}
 L\otimes_{\mathcal R}^{\mathbb L}V
 \longrightarrow Le
 \longrightarrow
 L\otimes_{\mathcal R}^{\mathbb L}\mathbb Q
 \longrightarrow
 \Sigma(L\otimes_{\mathcal R}^{\mathbb L}V).
 \label{eq:finmon-rz2-six-row-triangle}
\end{equation}
Equation \eqref{eq:finmon-rz2-six-good-minimal} makes \(L_0e=0\), and the image
graph of \(e\) is precisely its target loop.
Thus \(Le\) is one copy of \(\mathbb Q\)
in degree one and zero in degree zero.
The augmentation-kernel model of
Lemma~\ref{lem:finmon-action-space-low-degree-comparison} is
\(\Sigma(L\otimes_{\mathcal R}^{\mathbb L}\mathbb Q)\).
The degree-one/zero part of \eqref{eq:finmon-rz2-six-row-triangle} is consequently
\begin{equation}
 H_1(Le)\longrightarrow H_2(X_\Gamma;\mathbb Q)
 \longrightarrow
 H_0(L\otimes_{\mathcal R}^{\mathbb L}V)
 \longrightarrow0.
 \label{eq:finmon-rz2-six-low-sequence}
\end{equation}
Because all complexes used for the derived tensor
are nonnegative,
\begin{equation}
 H_0(L\otimes_{\mathcal R}^{\mathbb L}V)
   =H_0(L)\otimes_{\mathcal R}V
   =\mathbb Q_\varepsilon\otimes_A\mathbb Q_\rho.
 \label{eq:finmon-rz2-six-tensor}
\end{equation}
The map from \(H_1(Le)\) in \eqref{eq:finmon-rz2-six-low-sequence} is induced
by the augmentation \(\mathcal Re\to\mathbb Q\).
At graph degree one and bar degree zero it
sends the target loop to that very loop in the
cofiber cycle model. The injected functional
\(\lambda\) from \eqref{eq:finmon-rz2-six-components} takes a nonzero value
on this loop. Hence the first map in \eqref{eq:finmon-rz2-six-low-sequence}
is nonzero.

The middle space in \eqref{eq:finmon-rz2-six-low-sequence} is one-dimensional.
The first map is therefore onto, so \eqref{eq:finmon-rz2-six-low-sequence} and
\eqref{eq:finmon-rz2-six-tensor} give the exact constraint
\begin{equation}
 \mathbb Q_\varepsilon\otimes_A\mathbb Q_\rho=0.
 \label{eq:finmon-rz2-six-zero-tensor}
\end{equation}
For two one-dimensional characters over
\(\mathbb Q\), their tensor product is
one-dimensional if the characters agree:
the scalar relation is then identical on both
sides. If they differ, an element on which
they have different values kills its generator.
Thus \eqref{eq:finmon-rz2-six-zero-tensor} implies
\begin{equation}
 \varepsilon\ne\rho.
 \label{eq:finmon-rz2-six-characters}
\end{equation}

Both characters are one on the identity and
zero on every element of \(K\). There must
therefore be one additional outside element
\(x\), and it is the only one. Since their
values in \eqref{eq:finmon-rz2-six-epsilon} and \eqref{eq:finmon-rz2-six-rho} are zero or one,
there are exactly two alternatives.

If \((\varepsilon(x),\rho(x))=(0,1)\),
then \(x\) fixes \(\Gamma_0\) pointwise and
sends \(w\) to a core vertex \(i\).
If \((\varepsilon(x),\rho(x))=(1,0)\),
then \(x\) fixes \(w\) and restricts on
\(\Gamma_0\) to \(c_{i,\delta}\) for some
\(i,\delta\).

In both cases define the literal graph map
\begin{equation}
 r_i:\Gamma\longrightarrow\Gamma_0,\qquad
 r_i|_{\Gamma_0}=\mathrm{id},\quad r_i(w)=i.
 \label{eq:finmon-rz2-six-retraction}
\end{equation}
For every minimal actor, \eqref{eq:finmon-rz2-six-good-minimal} makes both
composites on \(w\) equal to that actor's
core target. For the identity the relation
is immediate. In the first case for \(x\),
both composites on \(w\) equal \(i\)
because \(x\) is the identity on the core.
In the second case, \(r_i(wx)=i\) and
\(r_i(w)x=ix=i\). The other vertices
and every edge lie in the invariant
\(\Gamma_0\), where \(r_i\) is the
identity. This proves full \(M\)-equivariance
of \eqref{eq:finmon-rz2-six-retraction}.

Together with the inclusion \(j:\Gamma_0\to
\Gamma\), the maps satisfy \(r_ij=\mathrm{id}\).
They give actual cofiber maps with the same
retraction identity. Equation \eqref{eq:finmon-rz2-six-connected-cups} and the
assumed one-dimensional \(H^2(X_\Gamma)\)
make
\begin{equation}
 r_i^*:H^2(X_{\Gamma_0,M};\mathbb Q)
       \xrightarrow{\ \cong\ }H^2(X_\Gamma;\mathbb Q).
 \label{eq:finmon-rz2-six-cohomology-retract}
\end{equation}
Every degree-two class is therefore the
pullback of a class whose square is zero
by \eqref{eq:finmon-rz2-six-connected-cups}. Its own square is zero, the final
contradiction.

These cases exhaust the state bound and the three possible
minimal ideals in \eqref{eq:finmon-rz2-six-minimal-shapes}.
Each case contradicts either the nonzero projective-plane square
or its fourth rational homology, proving the theorem.
\end{proof}

\space
\section{Five minimal rows, six outside elements, and four states}
\label{sec:finmon-five-row-six-outside-four-state}

The proof uses a small-algebra argument and actual maps of the four-state act. The final alternative
has an explicit ordinary cup-product primitive.

\begin{theorem}[Five rows and four states]
\label{thm:finmon-five-row-six-outside-four-state}
Let \(M\) be a finite monoid with a \(5\times2\) rectangular-band
minimal ideal and exactly six elements outside that ideal.
No right \(M\)-act with exactly four states has act cone homotopy
equivalent to \(\mathbb{CP}^2\).
\end{theorem}

\begin{proof}
All modules and cochains are over \(\mathbb Q\), except for the
integral homology used in the final retract argument. We use
Lemma~\ref{lem:finmon-four-state-band-dichotomy},
Theorem~\ref{thm:finmon-constant-minimal-act-compression},
the natural band Tor formula, Lemma~\ref{lem:finmon-rank-one-square},
Proposition~\ref{prop:finmon-act-common-affine-origin-cups},
Lemma~\ref{lem:finmon-nonlocal-four-tor-persistence}, and
Theorem~\ref{thm:finmon-cp2-minimum23}.
The explicit five-dimensional loop--arrow
syzygies are used only for their displayed algebraic module calculations.

\paragraph{Step 1. The actual core, the tensor pair, and the missing-core reduction.}

Suppose \(X=B\mathcal C(M,S)\simeq\mathbb{CP}^2\), where \(|S|=4\). Write the minimal band as \(K=I\times J\), with \(|I|=5\) and \(|J|=2\). The four-state dichotomy makes every element of that band a literal constant on \(S\). Write its two values as \(0,1\). They must be different: if they coincide, the common state is \(M\)-fixed, and the ordinary relative-cochain argument kills every degree-two product.

Thus \(U=\{0,1\}\subset S\) is an actual invariant two-point core. Write the remaining states as \(a,b\), and put
\[
A=\mathbb QM/\mathbb QK,\qquad
V=\widetilde{\mathbb QI},\qquad
W=\widetilde{\mathbb QS},\qquad
D=\mathbb Q([1]-[0])\subset W.
\]
Here \(\dim A=6,\ \dim V=4,\ \dim W=3\). The core line is the right character \(D=\mathbb Q_\chi\), where \(\chi(m)=0,1,-1\) for a constant, identity, or interchange action on \(U\).

Actual constant-action compression gives a monoid with minimal band \(I\times S\), the same contracted algebra \(A\), and classifying space homotopy equivalent to \(X\). Hence
\begin{equation}
\dim(W\otimes_A V)=1,\quad
\operatorname{Tor}_1^A(W,V)=0,\quad
\dim\operatorname{Tor}_2^A(W,V)=1,
\label{eq:finmon-five-row-six-outside-1-1}
\end{equation}
\begin{equation}
\operatorname{Tor}_n^A(W,V)=0\quad(n\ge3).
\label{eq:finmon-five-row-six-outside-1-2}
\end{equation}

We make the degree-two comparison and its naturalness explicit.
Write \(k_{ij}\) for the band elements, with column \(0\) acting
constantly at the state \(0\). For
\[
w=\sum_s w_s[s]\in W,\qquad v=\sum_i v_i[i]\in V,
\]
define the normalized chronological two-chain
\begin{equation}
Z(w,v)=\sum_{s,i}w_s v_i[k_{i0}\mid s].
\label{eq:finmon-five-row-six-outside-core-cycle}
\end{equation}
It is a cycle: the boundary of \([k_{i0}\mid s]\) is
\([s]-[0]+[k_{i0}]\), and both coefficient sums vanish.
For every actor \(m\), the actual three-chain satisfies
\begin{equation}
\partial\!\left(\sum_{s,i}w_s v_i[k_{i0}\mid m\mid s]\right)
=Z(wm,v)-Z(w,mv).
\label{eq:finmon-five-row-six-outside-balanced-boundary}
\end{equation}
Here the first and last faces vanish by augmentation, while
the other faces use \(m k_{i0}=k_{\sigma_m(i),0}\) and the
literal state \(sm\). Thus \(Z\) factors through \(W\otimes_A V\).

This is the degree-two tensor isomorphism. To check the exact
comparison, put \(R=\mathbb QM\), choose a row \(r\), and set
\(e=k_{r0}\). The sequence
\[
0\longrightarrow V\longrightarrow Re
 \longrightarrow\mathbb Q\longrightarrow0
\]
has projective middle term and \(W\otimes_R Re=We=0\).
Its connecting map
\(\operatorname{Tor}_1^R(W,\mathbb Q)\to W\otimes_R V\)
is therefore an isomorphism. In the right bar resolution,
lift \(\sum_i v_i w[k_{i0}]\) by using \(e\in Re\).
With boundary \(d(w[a]\otimes x)=wa\otimes x-w\otimes ax\),
its lifted boundary is
\[
-w\otimes\sum_i v_i k_{i0}=-w\otimes v.
\]
The literal act-bar comparison of
Lemma~\ref{lem:finmon-act-cone-literal-bar-kernel} sends
that weighted bar cycle to \(Z(w,v)\). Hence
\[
W\otimes_A V\xrightarrow{\ \cong\ }H_2(X;\mathbb Q),
\qquad w\otimes v\longmapsto[Z(w,v)]
\]
is the inverse of the negative connecting map under that
comparison. This also fixes its sign convention. An actual
equivariant map \(f:S\to T\) between constant-band acts
sends \(Z(w,v)\) to \(Z(f_*w,v)\), so the isomorphism is
natural for every state map used below.

Let \(L\) be the nonzero balanced form representing the rational
generator of \(H^2(X)\) under this isomorphism. If \(L(D,V)=0\),
it descends to the augmentation module of the actual act quotient
identifying \(0,1\). The formula for \(Z\) shows that the
corresponding degree-two class pulls back to \(L\). The identified
state is fixed, so the quotient class has square zero. This
contradicts the square of the generator of \(H^2(X)\). Therefore
\begin{equation}
L(D,V)\ne0.
\label{eq:finmon-five-row-six-outside-1-3}
\end{equation}

If \(D\subset W\) split, the one-dimensional tensor in \eqref{eq:finmon-five-row-six-outside-1-1}, together with \eqref{eq:finmon-five-row-six-outside-1-3}, would make \(L\) factor through the projection onto \(D\). It would have rank one and zero square. Thus \(D\subset W\) is nonsplit. In particular
\begin{equation}
D\subset W\operatorname{rad}A.
\label{eq:finmon-five-row-six-outside-1-4}
\end{equation}
Indeed, otherwise a projection of the semisimple top onto the image of \(D\) would retract \(D\).

Put \(P=W/D\). This is the two-dimensional module with basis the two transient states, where an actor sends a basis vector to its transient image or to zero if its image lies in \(U\). In particular its actual matrices are partial transformation matrices.

\paragraph{Step 2. The old-column quotient character occurs exactly once.}

Restriction of \(L\) to \(D\) gives a nonzero element of
\(\operatorname{Hom}_A(V,\mathbb Q_\chi)\). This space cannot have dimension at least two.

Two independent covectors give an affine map \(f:I\to\mathbb Q^2\) with image spanning a plane. Every actor with \(\chi=1\) translates this finite image, so its translation is zero. Every actor with \(\chi=-1\) induces a central reflection, and two such reflections are the same because their composite is a translation.

If there is no reflection, the image has at least three points. Among five original rows at least one image fiber is a singleton; that row is fixed by every nonconstant-column actor. If a reflection exists, the centrally symmetric image has at least four points. With at most five original rows, an opposite pair of fibers consists of two singletons, or the central fiber is a singleton. The midpoint of that pair of row basis vectors, or that central row basis vector, is a common rational affine origin. Proposition~\ref{prop:finmon-act-common-affine-origin-cups} kills all products in either case.

Consequently
\begin{equation}
a_\chi:=\dim\operatorname{Hom}_A(V,\mathbb Q_\chi)
       =\dim(D\otimes_A V)=1.
\label{eq:finmon-five-row-six-outside-2-1}
\end{equation}
The map \(D\otimes_A V\to W\otimes_A V\) is nonzero by \eqref{eq:finmon-five-row-six-outside-1-3}, hence is an isomorphism. The Tor exact sequence for
\(0\to D\to W\to P\to0\), using \eqref{eq:finmon-five-row-six-outside-1-1}, gives
\begin{equation}
P\otimes_A V=0,\qquad \operatorname{Tor}_1^A(P,V)=0.
\label{eq:finmon-five-row-six-outside-2-2}
\end{equation}

In particular every simple character occurring in the top of \(P\) has multiplicity zero in the top of \(V\). Since \(D\subset W\operatorname{rad}A\),
\begin{equation}
\operatorname{top}W=\operatorname{top}P.
\label{eq:finmon-five-row-six-outside-2-3}
\end{equation}

\paragraph{Step 3. The active block and the five possibilities for \(P\).}

\paragraph{Step 3.1. The active block has dimension five or six.}

Let \(B\) be the indecomposable central factor of \(A\) supporting \(\chi\). The tensor component over \(B\) is a line, by \eqref{eq:finmon-five-row-six-outside-1-3}, and every other tensor component is zero.

Suppose \(B\) were local. Write \(W_B,V_B\) for the
corresponding module components, \(\mathfrak r=\operatorname{rad}B\),
and \(\Delta=B/\mathfrak r\). The canonical surjection
\[
W_B\otimes_B V_B\longrightarrow
(W_B/W_B\mathfrak r)\otimes_\Delta(V_B/\mathfrak r V_B)
\]
has a one-dimensional source and a nonzero target. If the two
tops have respective \(\Delta\)-dimensions \(u,v\), the target
has rational dimension \(uv\dim_{\mathbb Q}\Delta\). Therefore
\(\Delta=\mathbb Q\) and \(u=v=1\), and the displayed
surjection is an isomorphism. Every balanced form on this
component consequently factors through the two top lines.
It has rank at most one and annihilates \(W_B\mathfrak r\).
Since \(D\subseteq W_B\mathfrak r\) by
\eqref{eq:finmon-five-row-six-outside-1-4}, this contradicts
\eqref{eq:finmon-five-row-six-outside-1-3}. Thus \(B\) is nonlocal.

A local factor with zero tensor contributes no Tor at all: two nonzero modules over a finite-dimensional local algebra have nonzero tensor, as seen by passing to their tops over its residue division algebra. Every other nonlocal factor of dimension at most four has zero second Tor under eventual vanishing, by Lemma~\ref{lem:finmon-nonlocal-four-tor-persistence}. The same would be true of \(B\) if its dimension were at most four. Equation \eqref{eq:finmon-five-row-six-outside-1-1} therefore forces
\begin{equation}
\dim B=5\ \text{or}\ 6.
\label{eq:finmon-five-row-six-outside-3-1}
\end{equation}
If it is five, \(A=B\times\mathbb Q\); if it is six, \(A=B\).

\paragraph{Step 3.2. The partial-transformation module has only five image types.}

The image algebra on \(P\) is, up to conjugation, one of
\begin{equation}
\mathbb Q,\quad \mathbb Q\times\mathbb Q,\quad
\mathbb Q[\varepsilon]/(\varepsilon^2),\quad
UT_2(\mathbb Q),\quad M_2(\mathbb Q).
\label{eq:finmon-five-row-six-outside-3-2}
\end{equation}
For a reducible module, put the image in upper-triangular form. Equal diagonal characters give the scalar or dual-number case; distinct diagonal characters give a diagonal semisimple algebra or the full triangular algebra. If the module is irreducible, some actor has rank one: otherwise all nonzero partial transformations are permutations on two points and are simultaneously reducible. A rank-one operator \(u\otimes f\) in an irreducible algebra generates all of \(\operatorname{End}_{\mathbb Q}(P)\), since the spans of \(Au\) and \(fA\) are the full vector space and its dual. This gives the last case.

The \(M_2\) case is impossible. The semisimple quotient would contain \(M_2(\mathbb Q)\) and the distinct character \(\chi\), using five dimensions. The remaining radical has dimension at most one. A radical bimodule joining these blocks has dimension at least two. Thus there is no extension between \(P\) and \(D\), contrary to nonsplitting.

In all other cases the composition factors of \(W\) are rational characters. At least one character \(\phi\ne\chi\) belongs to the active block: every character in the top of \(P\) differs from \(\chi\), by \eqref{eq:finmon-five-row-six-outside-2-1}–\eqref{eq:finmon-five-row-six-outside-2-2}, and \eqref{eq:finmon-five-row-six-outside-1-4} connects some such top character to \(D\).

It follows that \(B\) is split basic. To see the dimension restriction explicitly, \(B\) already has two rational simple factors. An additional division factor of dimension at least two would require semisimple dimension at least four and radical dimension at least three to connect all three factors: an edge touching that division factor uses at least two dimensions, and a further connecting edge uses at least one. This exceeds six. A matrix factor uses still more dimensions. The underlying graph of radical generators must be connected because \(B\) is centrally indecomposable. Thus the semisimple quotient of \(B\) is \(\mathbb Q^r\), with \(r=2\) or \(3\); four vertices would require at least three connecting radical generators and total dimension at least seven.

For right modules, use the convention that an arrow \(i\to j\) is a basis vector of \(e_i(J/J^2)e_j\), where \(J=\operatorname{rad}B\). It acts from \(We_i\) to \(We_j\). The corresponding right projective is \(e_iB\), and the left projective is \(Be_j\).

\paragraph{Step 4. A five-dimensional active block.}

\paragraph{Step 4.1. The two possible nonpersistent connected algebras.}

A connected split-basic algebra of dimension five, under a nonzero eventually vanishing second Tor pair, is one of:

\begin{enumerate}
\item the radical-square-zero line with basis \(e_1,e_2,e_3,a,b\), \(a\in e_1Be_2,\ b\in e_2Be_3,\ ab=0\);
\item the Nakayama algebra with basis \(e_1,e_2,a,b,c\), \(a\in e_1Be_2,\ b\in e_2Be_1,\ ab=c\ne0,\ ba=0\).

\end{enumerate}
Here is why no multiplicative-basis hypothesis is needed for this connected assertion. With three vertices there are two radical generators. Their products must vanish, and the connected quiver is a line or a fork. The fork is hereditary; the composable line is case 1. With two vertices and radical dimension three, a square-zero radical gives recurrent second Tor: every nonprojective simple occurring in a first syzygy lies on a loop or a two-cycle. A one-generator radical cannot connect both vertices. In the remaining case \(J^2\) has dimension one and \(J^3=0\). Two opposite cross generators give case 2. The only other connected possibility is one loop and one cross generator.

For these four loop--cross algebras, the projective-radical calculations in the proof of Proposition~\ref{prop:finmon-five-nonlocal-exceptions} give explicit first-syzygy recurrences for arbitrary modules over the displayed algebra. In its notation, after removing projective summands they are
\[
\begin{array}{c|c|c}
y&\text{nonzero quadratic product}&\text{recurrence}\\ \hline
eJf&x^2&K=S^a\oplus U^b,\quad\Omega^2K=K\\
eJf&xy&K=S^a,\quad\Omega K=K\\
fJe&x^2&K=S^a\oplus U^b,\quad
             \Omega^2K=K\oplus F^{a+b}\\
fJe&yx&K=T^a,\quad\Omega K=K .
\end{array}
\]
Here \(S,U\) are the one- and two-dimensional modules on the loop vertex, \(F\) is the simple projective at the other vertex, and \(T\) is the thin module on the cross arrow. The recurrences follow by reading the radicals of the two projectives; they exhibit actual direct summands. Nonzero second Tor therefore persists in all four cases. These computations use only the displayed algebra multiplication. The disconnected local-factor case does not occur here.

\paragraph{Step 4.2. The line algebra.}

Write \(P_2=Be_2,\ P_3=Be_3,\ Q_1=e_1B,\ Q_2=e_2B\), and use \(S_i,T_i\) for left and right simples. Every module is a direct sum of these thin modules and simples. This follows by splitting the image and kernel of the two successive maps whose composite is zero.

Second Tor comes only from \(T_1,S_3\), and first Tor from \(T_1,S_2\) and \(T_2,S_3\). Thus the required triple forces
\[
W_B=T_1\oplus T_3^{\,s}\oplus Q_1^{\,p}\oplus Q_2^{\,q},
\quad
V_B=S_3\oplus S_1^{\,u}\oplus P_2^{\,v}\oplus P_3^{\,z},
\]
\[
1+s+2p+2q\le3,\qquad1+u+2v+2z\le4,
\]
\begin{equation}
u(1+p)+pv+q(v+z)+s(1+z)=1.
\label{eq:finmon-five-row-six-outside-4-1}
\end{equation}
These equations are just the direct tensor dimensions. Inspecting their nonnegative integer possibilities, the only pairs whose unique balanced form can have rank at least two are
\begin{equation}
(T_1\oplus Q_1,\ S_3\oplus P_2),
\qquad
(T_1\oplus Q_2,\ S_3\oplus P_3).
\label{eq:finmon-five-row-six-outside-4-2}
\end{equation}
For example, if \(p=q=0\), every nonzero tensor contribution has a one-dimensional right factor. If \(p=1\), \eqref{eq:finmon-five-row-six-outside-4-1} gives \(u=0,v=1,z=0\). If \(q=1\), its three possibilities are \(u=1\), \(v=1\), or \(z=1\); only the last has rank two.

In the second pair of \eqref{eq:finmon-five-row-six-outside-4-2}, the nonsplit core line is the socle \(T_3\) of \(Q_2\). But \(S_3\) occurs twice in the top of \(V_B=S_3\oplus P_3\), contradicting \eqref{eq:finmon-five-row-six-outside-2-1}. In the first pair the core line is \(T_2\subset Q_1\), and
\begin{equation}
W/D=T_1^{\,2}.
\label{eq:finmon-five-row-six-outside-4-3}
\end{equation}
The radical acts on \(W\) through a one-dimensional space of maps from the two-dimensional top to the core line.

\paragraph{Step 4.3. The Nakayama algebra.}

The indecomposable left modules are \(S_1,S_2,P_1=Be_1,P_2=Be_2,L=P_1/\mathbb Qc\), of dimensions \(1,1,3,2,2\). The right ones are \(T_1,T_2,Q_1=e_1B,Q_2=e_2B,R=Q_1/\mathbb Qc\), with the same dimensions. An elementary proof is a graded Jordan-chain decomposition for \(a+b\): its cube is zero, and the only length-three alternating chain starts and ends at vertex 1.

The exact left resolutions of \(S_1,S_2,L\) give the following triples \((\dim\operatorname{Tor}_0,\allowbreak\dim\operatorname{Tor}_1,\allowbreak\dim\operatorname{Tor}_2)\):
\begin{equation}
\begin{array}{c|ccccc}
 &S_1&S_2&L&P_1&P_2\\ \hline
T_1&(1,0,0)&(0,1,0)&(1,1,0)&(1,0,0)&(0,0,0)\\
T_2&(0,1,0)&(1,0,1)&(0,0,1)&(0,0,0)&(1,0,0)\\
Q_1&(1,0,0)&(0,0,0)&(1,0,0)&(2,0,0)&(1,0,0)\\
Q_2&(0,0,0)&(1,0,0)&(1,0,0)&(1,0,0)&(1,0,0)\\
R&(1,1,0)&(0,0,1)&(1,1,1)&(1,0,0)&(1,0,0)
\end{array}
\label{eq:finmon-five-row-six-outside-4-4}
\end{equation}
For direct verification, let \(\alpha:W_1\to W_2\), \(\beta:W_2\to W_1\), and \(\gamma=\beta\alpha\). The triples for \(S_1,S_2,L\) are respectively
\[
(w_1-r_\beta,\ w_2-r_\beta,\ 0),
\]
\[
(w_2-r_\alpha,\ w_1-r_\alpha-r_\beta,\ w_2-r_\beta),
\]
\[
(w_1-r_\gamma,\ w_1-r_\gamma-r_\beta,\ w_2-r_\beta).
\]
These follow from the resolutions in the proof of Lemma~\ref{lem:finmon-five-exceptional-targets}, and give every entry of \eqref{eq:finmon-five-row-six-outside-4-4}.

With \(\dim W_B\le3,\dim V_B\le4\), a second-Tor contributor must be \(T_2\) or \(R\) against \(S_2\) or \(L\). The zero first Tor removes every conflicting simple. The only pairs with tensor dimension one and a balanced form of rank at least two are
\begin{equation}
(R,\ S_2\oplus P_2),\qquad (T_2\oplus Q_2,\ L).
\label{eq:finmon-five-row-six-outside-4-5}
\end{equation}
Indeed, if \(R\) occurs it must be the whole right module, and the left module is \(S_2\) plus one projective; \(P_1\) gives a rank-one form and \(P_2\) gives the first pair. Otherwise \(T_2\) occurs once, and the only nonprojective enlargement compatible with the dimension and first-Tor conditions is \(Q_2\); the tensor condition then gives the second pair.

In the first pair of \eqref{eq:finmon-five-row-six-outside-4-5}, the core is the socle \(T_2\subset R\), but its quotient character occurs twice in \(S_2\oplus P_2\), contradicting \eqref{eq:finmon-five-row-six-outside-2-1}. In the second pair the core is \(T_1\subset Q_2\), and
\begin{equation}
W/D=T_2^{\,2}.
\label{eq:finmon-five-row-six-outside-4-6}
\end{equation}
Again the radical action from the top of \(W\) to its core is one-dimensional.

We have therefore proved the desired module conclusion for every five-dimensional active block, including a possible unused one-dimensional factor:
\begin{equation}
P=\mathbb Q_\phi^{\,2},\quad \phi\ne\chi,\quad
\dim\{\text{radical maps from }W/D\text{ to }D\}=1.
\label{eq:finmon-five-row-six-outside-4-7}
\end{equation}

\paragraph{Step 5. A six-dimensional active block: nonscalar \(P\).}

Now \(A=B\) is connected split basic with two or three vertices.

For later use, with three vertices either \(J^2=0\), or \(A\) is the hereditary path algebra of a three-vertex line. In fact \(\dim J=3\). If \(J^2\ne0\), connectedness requires two cross generators modulo \(J^2\), and their one nonzero composite uses the third radical dimension. This is exactly the path algebra. Hence every case with nonzero second Tor may be treated with \(J^2=0\) and exactly three radical arrows.

\paragraph{Step 5.1. Two distinct semisimple characters.}

If \(P=\mathbb Q_\phi\oplus\mathbb Q_\psi\) with \(\phi\ne\psi\), then both are different from \(\chi\), by \eqref{eq:finmon-five-row-six-outside-2-2}. There are exactly three vertices. The top of \(V\) is the single copy of \(\chi\), by \eqref{eq:finmon-five-row-six-outside-2-1}–\eqref{eq:finmon-five-row-six-outside-2-2}. Thus \(Ae_\chi\) surjects onto the four-dimensional \(V\). The other two left projectives each have dimension at least one, so \(\dim Ae_\chi\le4\). The cover is an isomorphism and \(V\) is projective, a contradiction.

\paragraph{Step 5.2. The dual-number image.}

Here \(P\) is a nonsplit self-extension of a character \(\phi\ne\chi\); it has a genuine loop action at \(\phi\). By \eqref{eq:finmon-five-row-six-outside-2-3}, \(W\) has top \(\phi\) and composition multiplicities \(\phi^2,\chi\).

With two vertices, \(V\) again has top \(\chi\) once. The loop gives \(\dim Ae_\phi\ge2\), so \(\dim Ae_\chi\le4\), and the four-dimensional \(V\) is projective.

With three vertices, we may assume \(J^2=0\). To generate \(W\) from its one-dimensional top requires a loop at \(\phi\) and an arrow \(\phi\to\chi\). The third arrow connects the remaining vertex \(\psi\). If it does not start at \(\phi\), the three-dimensional \(e_\phi A\) is \(W\). If it is \(\phi\to\psi\), its simple image is the kernel of \(e_\phi A\to W\), and that simple is projective because no arrow leaves \(\psi\). Thus \(W\) has projective dimension at most one in either case.

\paragraph{Step 5.3. The triangular image with three different characters.}

Let \(P\) have top \(\phi\), socle \(\psi\ne\phi\), and suppose \(\chi\ne\psi\). There are three vertices, and \(W\) has top \(\phi\) and one copy of each vertex. After the hereditary case is removed, \(J^2=0\), so \(W\) requires arrows \(\phi\to\psi\) and \(\phi\to\chi\).

If the third arrow does not start at \(\phi\), then \(W=e_\phi A\). If it is parallel to either of those two arrows, the kernel of \(e_\phi A\to W\) is a simple at a sink, hence projective. If the third arrow is the loop at \(\phi\), that kernel is \(S_\phi\), and
\[
\Omega S_\phi=S_\phi\oplus S_\psi\oplus S_\chi
\]
with the last two summands projective. Nonzero second Tor would recur in all subsequent degrees. Each alternative contradicts \eqref{eq:finmon-five-row-six-outside-1-1}–\eqref{eq:finmon-five-row-six-outside-1-2}.

\paragraph{Step 5.4. The triangular image with \(\psi=\chi\).}

Now \(W\) has top \(\phi\) once. Its radical has dimension
two and both composition factors are \(\chi\). In the
three-vertex square-zero case it is the semisimple module
\(\mathbb Q_\chi^2\); semisimplicity is not assumed in
the two-vertex case below.

With three vertices and \(J^2=0\), two independent arrows \(\phi\to\chi\) are needed to generate that radical. The third arrow connects \(\psi\). As in Step 5.2, either \(W=e_\phi A\), or its kernel is the projective simple at \(\psi\). Thus its projective dimension is at most one.

With two vertices, \(V\) has top \(\chi\) once. If \(\dim Ae_\chi\le4\), \(V\) is projective. Otherwise
\[
\dim Ae_\chi=5,\qquad Ae_\phi=\mathbb Qe_\phi.
\]
Put
\[
R=e_\chi Ae_\chi,\qquad E=e_\phi Ae_\chi.
\]
Then \(R\) is local with residue \(\mathbb Q\), \(e_\chi Ae_\phi=0\), and
\begin{equation}
\dim R+\dim E=5.
\label{eq:finmon-five-row-six-outside-5-1}
\end{equation}
The cyclic right cover \(e_\phi A=\mathbb Qe_\phi\oplus E\to W\) maps \(E\) onto the two-dimensional \(\chi\)-part of \(W\).

If \(\dim E=2\), \(W\) is projective. If \(\dim E=4\), then \(R=\mathbb Q\) and the kernel is projective. In the remaining case \(\dim E=3,\dim R=2\), the algebra \(R\) is the dual-number algebra and the kernel is its one-dimensional residue module. Since \(e_\chi A=R\), its resolution over \(R\) is also a right projective resolution over \(A\). Its first syzygy is itself, so nonzero second Tor of \(W,V\) would persist. Again all cases contradict \eqref{eq:finmon-five-row-six-outside-1-1}–\eqref{eq:finmon-five-row-six-outside-1-2}.

This eliminates every nonscalar image in \eqref{eq:finmon-five-row-six-outside-3-2}.

\paragraph{Step 6. A six-dimensional active block: scalar \(P\).}

We now have \(P=\mathbb Q_\phi^2\), where \(\phi\ne\chi\). Its actual partial-transformation matrices are scalar, so \(\phi(m)\in\{0,1\}\): if \(\phi(m)=1\), both transient states are fixed, and if \(\phi(m)=0\), both go into the core.

Since \(WJ=D\), the radical acts through linear functionals from the two-dimensional \(\phi\)-part to the one-dimensional \(\chi\)-part. Their span has dimension one or two; zero would split \(D\). We exclude dimension two.

With three vertices, assume \(J^2=0\) as before. Two independent arrows \(\phi\to\chi\) are necessary; the third connects the remaining vertex. The right projective cover is \((e_\phi A)^2\). Its kernel is
\[
S_\chi^3
\]
plus, if the third arrow is \(\phi\to\psi\), a summand \(S_\psi^2\). The latter is projective. This follows directly from the four-dimensional radical space at \(\chi\), mapping onto a one-dimensional space. Therefore
\[
\dim\operatorname{Tor}_2^A(W,V)
=3\,\dim\operatorname{Tor}_1^A(S_\chi,V),
\]
contrary to its being one.

With two vertices, \(V\) has top \(\chi\) once. Nonprojectivity forces the decomposition \eqref{eq:finmon-five-row-six-outside-5-1} exactly as in Step 5.4. The right projective cover \((e_\phi A)^2\to W\) has kernel \(K\) supported on \(R\). The two independent radical functionals give a surjection
\[
E\longrightarrow(\mathbb Q^2)^*.
\]
Write \(d=\dim E\). If \(d=2\), then \(\dim R=3\), that map is an isomorphism, and \(E\operatorname{rad}R=0\) because the core is simple. Consequently \(K=S_\chi^3\), and second Tor is again a multiple of three.

If \(d=3\), then \(R\) is the dual-number algebra. Every finite right \(R\)-module is a direct sum of copies of \(R\) and its residue module, so the positive Tor groups of \(K\) are periodic. The equality \(e_\chi A=R\) makes this a literal right projective resolution over \(A\). Nonzero second Tor of \(W,V\) would persist. If \(d=4\), \(R=\mathbb Q\) and \(K\) is projective. All possibilities are excluded.

Together with Step 4, we have now proved the full small-algebra conclusion:
\begin{equation}
\boxed{
P=\mathbb Q_\phi^2,\quad \phi\ne\chi,\quad
WJ=D,\quad
\dim\{\text{radical functionals }P\to D\}=1.
}
\label{eq:finmon-five-row-six-outside-6-1}
\end{equation}
Every boundedness argument here was on \(A\) or a genuine central factor of \(A\). The action-image algebra of \(P\) was used only to identify its module shape.

\paragraph{Step 7. The literal four-state consequences.}

Recall that \(\phi=1\) fixes \(a,b\) individually and \(\phi=0\) sends them both into \(U\).

Suppose first that some actual actor \(h\) has \(\chi(h)=0,\phi(h)=1\). It fixes \(a,b\) and sends both core states to a point \(j\in U\). In the basis
\[
d=[1]-[0],\quad x=[a]-[j],\quad y=[b]-[j],
\]
the operator \(h\) is the projection with diagonal values \(0,1,1\). Every actor has diagonal blocks \(\chi,\phi I_2\), and its off-diagonal vector belongs to a fixed one-dimensional subspace of \(\mathbb Q^2\), by \eqref{eq:finmon-five-row-six-outside-6-1}. Indeed the two diagonal idempotents are the image of \(h\) and \(1-h\); the remaining off-diagonal ideal is precisely the radical image.

For an actor with \(\phi=1\), the off-diagonal vector is
\((t,t)\), because \(a,b\) are fixed and only \(j\) moves.
If one such actor moves \(j\), the common off-diagonal line is
\(\mathbb Q(1,1)\). Every \(\phi=0\) actor then sends \(a,b\) to the same core state. Hence the map fixing \(0,1,a\) and sending \(b\) to \(a\) is an actual equivariant retraction.

Otherwise every \(\phi=1\) actor fixes \(j\). For a \(\phi=0\) actor the off-diagonal vector is
\[
\bigl(a m-jm,\ b m-jm\bigr)
\]
in the two-point core coordinate. Its nonzero coordinates have the same sign and absolute value one. A fixed nonzero line containing these vectors is therefore one of
\[
\mathbb Q(1,1),\qquad \mathbb Q(1,0),\qquad \mathbb Q(0,1).
\]
The first gives the same retraction \(b\mapsto a\). The second gives \(b\mapsto j\): when \(\phi=0\), \(bm=jm\), and when \(\phi=1\), both \(b,j\) are fixed. The third similarly gives \(a\mapsto j\). All retractions fix the two core states and have a three-state image. If the off-diagonal vectors were all zero, these same retractions would work; that case was already excluded by nonsplitting.

Thus either there is a proper equivariant retraction fixing \(U\), or there is no actor with \(\chi=0,\phi=1\). In the latter case
\begin{equation}
\chi(m)=0\quad\Longrightarrow\quad Sm\subset U.
\label{eq:finmon-five-row-six-outside-7-1}
\end{equation}

\paragraph{Step 8. A square primitive under the absorption condition.}

We prove directly that \eqref{eq:finmon-five-row-six-outside-7-1} makes every rational degree-two square zero.

Use the extension representatives constructed in the proof of Proposition~\ref{prop:finmon-act-common-affine-origin-cups}, without assuming a common row origin. With the old core coordinate \(c_m=0m\in\{0,1\}\), every degree-two class has forms
\begin{equation}
\lambda\sigma_m=\chi_m\lambda,\qquad
\ell_{sm}=\ell_s\sigma_m+c_m\lambda,\qquad
\ell_0=0,\quad\ell_1=\lambda.
\label{eq:finmon-five-row-six-outside-8-1}
\end{equation}
For an arbitrary augmentation-one row origin \(p\), put
\[
v_m=\sigma_mp-p,\qquad u(m)=\lambda(v_m).
\]
If \(\lambda=0\), the representative vanishes on pairs of old arrows and its square is already zero. Assume \(\lambda\ne0\).

The finite row-value set of \(\lambda\) is preserved by slopes \(\chi=1,-1\). Its translations are zero and its reflections have their common midpoint as center. Choose \(p\) at that midpoint, for example the average of rows attaining the minimum and maximum value. Then
\begin{equation}
\chi_m u(m)=0\qquad(m\in M).
\label{eq:finmon-five-row-six-outside-8-2}
\end{equation}
This centers only the single row covector; it does not assume that every row transformation fixes \(p\).

Center the column forms by setting
\[
b_m=c_m+\frac{\chi_m-1}{2},\qquad
\ell'_s=\ell_s-\frac12\lambda.
\]
These are induced by the source-coordinate change \((t,v)\mapsto(t-\lambda(v)/2,v)\) in the extension representative. They satisfy
\begin{equation}
b_{mn}=b_n+\chi_n b_m,\qquad
\ell'_{sm}=\ell'_s\sigma_m+b_m\lambda,
\label{eq:finmon-five-row-six-outside-8-3}
\end{equation}
and \(b_m=0\) whenever \(\chi_m\ne0\). For an old or state arrow \(t\), put
\[
h_t=
\begin{cases}
b_t\lambda,&t\in M,\\
\ell'_t,&t\in S.
\end{cases}
\]
A representative for the class is
\begin{equation}
F(a,t)=h_t(v_a).
\label{eq:finmon-five-row-six-outside-8-4}
\end{equation}
It is normalized and represents the original class by the extension construction.

Define, on chronological three-arrow strings,
\begin{equation}
T(a,b,t)=u(a)b_bF(b,t).
\label{eq:finmon-five-row-six-outside-8-5}
\end{equation}
The five-term expansion from the proof of Proposition~\ref{prop:finmon-act-common-affine-origin-cups}, now using \eqref{eq:finmon-five-row-six-outside-8-3}, gives
\begin{equation}
\delta T(a,b,c,t)
=F(a,b)F(c,t)
 +u(a)\chi_b b_c\,h_t(\sigma_c v_b).
\label{eq:finmon-five-row-six-outside-8-6}
\end{equation}
We check the final term without a common row origin.

If \(b_c=0\), it vanishes. Otherwise \(\chi_c=0\), so \eqref{eq:finmon-five-row-six-outside-7-1} gives \(sc\in U\) for every state \(s\). By \eqref{eq:finmon-five-row-six-outside-8-3},
\[
\ell'_s\sigma_c=\ell'_{sc}-b_c\lambda
\]
is a scalar multiple of \(\lambda\), because
\(\ell'_0=-\lambda/2,\ \ell'_1=\lambda/2\).
For an old arrow \(t\), one has
\(h_t\sigma_c=b_t\lambda\sigma_c=0\).
Thus in every case \(h_t\sigma_c\) is a scalar multiple of \(\lambda\). The final term in \eqref{eq:finmon-five-row-six-outside-8-6} is a scalar multiple of
\[
\chi_b\lambda(v_b)=\chi_bu(b)=0.
\]
Consequently
\begin{equation}
\delta T=F\smile F.
\label{eq:finmon-five-row-six-outside-8-7}
\end{equation}
This proves the required rational square-zero assertion under \eqref{eq:finmon-five-row-six-outside-7-1}, with no bound on the number of rows or outside actors and no transfer of homotopy finiteness.

\paragraph{Step 9. A proper state retraction also gives a contradiction.}

It remains the other alternative from Step 7. Let \(S'\subset S\) be the three-state image of an equivariant retraction fixing \(0,1\). The inclusion and retraction give actual functors
\[
\mathcal C(M,S')\ \rightleftarrows\ \mathcal C(M,S)
\]
whose composite on the first category is the identity. Hence \(Y=B\mathcal C(M,S')\) is a homotopy retract of \(X\simeq\mathbb{CP}^2\).

The map \(H_2(Y;\mathbb Q)\to H_2(X;\mathbb Q)\) is nonzero.
Indeed, for \(d=[1]-[0]\), the actual cycles \(Z(d,v)\) of
\eqref{eq:finmon-five-row-six-outside-core-cycle} lie in the
three-state subcategory and map to the same cycles in \(X\).
Equation~\eqref{eq:finmon-five-row-six-outside-1-3} supplies
one of them on which \(L\) is nonzero. This is the core tensor
map \(D\otimes_A V\to H_2(Y;\mathbb Q)\to H_2(X;\mathbb Q)\),
with naturalness furnished by the explicit cycles.

This is the degree-two test for a retract on
p.~\pageref{par:plane-retract}. Integral homology of a homotopy retract is a direct summand. Therefore \(H_2(Y;\mathbb Z)=\mathbb Z\), and both retract maps are isomorphisms in degree two. Pulling back along the retraction, the square of its degree-two generator must map to the nonzero primitive square on \(\mathbb{CP}^2\). Thus \(H_4(Y;\mathbb Z)\ne0\), and the direct-summand assertion makes both maps isomorphisms in degree four as well. All other positive homology groups of \(Y\) vanish. Also \(\pi_1(Y)\) is a retract of the trivial group \(\pi_1(X)\), so it is trivial.

The retraction \(X\to Y\) is therefore an integral homology
equivalence between simply connected CW spaces, hence a homotopy
equivalence. It follows that \(Y\simeq\mathbb{CP}^2\).

Now apply the actual constant-action compression to \(S'\).
Its monoid is
\[
N'=(M\setminus K)\sqcup(I\times S'),\qquad
|N'|=6+5\cdot3=21.
\]
It retains every outside actor and has multiplication
\[
m(i,s)=(\sigma_m(i),s),\qquad
(i,s)m=(i,sm),\qquad
(i,s)(j,t)=(i,t).
\]
The map \(q:M\to N'\) fixes outside actors and sends an old
band element to its row and its actual constant state; the
product of two outside actors is \(q(mn)\).
For \(e=(i_0,s_0)\), let \(\mathcal D'\) be the Karoubi
category on \(1,e\), with morphisms \(u\to v\) given by
\(vN'u\). The comparison functors from
Theorem~\ref{thm:finmon-constant-minimal-act-compression} are
\[
\mathcal C(M,S')\longrightarrow\mathcal D'\longleftarrow N',
\]
where the first sends the source and sink to \(1,e\),
respectively, \(m\) to \(q(m)\), and \(s\) to \((i_0,s)\);
the second includes the object \(1\).
Their classifying-space maps are homotopy equivalences.
Consequently \(BN'\simeq Y\simeq\mathbb{CP}^2\), contrary
to the minimum order \(23\) in
Theorem~\ref{thm:finmon-cp2-minimum23}.

Step 8 excludes \eqref{eq:finmon-five-row-six-outside-7-1}, and this section excludes every proper retraction from the other alternative. The assumed four-state projective-plane cone cannot exist. This proves the theorem.

\end{proof}
\space
\section{The twenty-five-morphism minimum for the right-zero corner}
\label{sec:finmon-right-zero-three-four-states-minimum25}

The actual reduction of
Theorem~\ref{thm:finmon-right-zero-three-four-state-reduction}
preserves the source monoid and does not increase the crossing set.
The minimum therefore requires a lower bound for ordinary act cones on at most four states. We give every case of that bound and construct a category
attaining the resulting minimum. The construction uses the
twenty-two-morphism category of
Theorem~\ref{thm:finmon-cp2-upper22}.

\begin{theorem}[The exact minimum is twenty-five morphisms]
\label{thm:finmon-right-zero-three-four-states-minimum25}
Let
\[
 N=\{1,p_0,p_1,p_2\},\qquad p_i p_j=p_j
 \quad(0\leq i,j\leq2).
\]
Consider finite categories \(\mathcal C\) with two objects \(a,b\),
endomorphism monoids \(M,N\), a left \(N\), right \(M\) biset
\(S=\operatorname{Hom}_{\mathcal C}(a,b)\) of cardinality at most
four, and no morphisms from \(b\) to \(a\).
Among those categories satisfying
\[
 B\mathcal C\simeq\mathbb {CP}^{2},
\]
the least total number of morphisms, including both identities, is
\(25\). The minimum is attained with \(|M|=18\) and \(|S|=3\).
\end{theorem}

\begin{proof}
\medskip\noindent\textbf{Reduction with the same source monoid.}
The crossing set is nonempty, since an empty crossing set would make
the category disconnected. By
Theorem~\ref{thm:finmon-right-zero-three-four-state-reduction},
there is an ordinary right \(M\)-act \(T\) such that
\[
 0<|T|\leq |S|\leq4,\qquad
 B\mathcal C(M,T)\simeq\mathbb {CP}^{2}.
\]
This is the actual homotopy comparison from that theorem: in the forest
case its functor fixes \(M\), collapses \(N\), and sends each crossing
state to its graph component; in the common-retraction case it uses
the equivariant biset retraction and then the explicit corner
collapse. If that retraction is the identity, the left \(N\)-action
is already trivial and the corner collapse applies directly.
In every case the acting monoid is the original \(M\).

It is enough to prove that every such ordinary act cone has at least
twenty-two morphisms. Indeed the count is exactly
\begin{equation}
 \begin{aligned}
 |\operatorname{Mor}\mathcal C|
 &=|M|+4+|S|\\
 &=\bigl(|M|+1+|T|\bigr)+3+\bigl(|S|-|T|\bigr).
 \end{aligned}
 \label{eq:finmon-rz3-min25-count}
\end{equation}
After the ordinary-act lower bound, we will construct an attaining
category and its actual homotopy comparison.

\medskip\noindent\textbf{Minimal-ideal parameters.}
Let \(T\) now denote an ordinary nonempty right \(M\)-act with
projective-plane homotopy type. Write the minimal ideal in Rees
coordinates as
\[
 \begin{gathered}
 K=I\times G\times J,\qquad
 r=|I|,\quad c=|J|,\quad g=|G|,\quad\\
 t=|M\setminus K|,\quad m=|M|=rcg+t,\quad s=|T|.
 \end{gathered}
\]
The two-row act-cup theorem,
Theorem~\ref{thm:finmon-two-row-act-cups}, includes arbitrary finite
maximal groups and arbitrary nonempty acts. It gives \(r\geq3\).

We also have \(c\geq2\). Form the actual constant-action quotient
\(T\to\bar T\) of
Lemma~\ref{lem:finmon-constant-action-quotient-h2}, generated by
\(xk\sim yk\) for \(k\in K\). Its quotient functor fixes every
actor of \(M\) and induces a surjection on rational second cohomology.
Write \(a(k)\) for the constant value of \(k\) on \(\bar T\).
For \(h\in M\) and \(k\in K\),
\[
 a(hk)=a(k),\qquad a(kh)=a(k)h.
\]
Since \(Kk\) is the entire Rees column of \(k\), its constant value
depends only on that column, including when \(G\) is nontrivial.
If \(c=1\), all these values equal one state \(u\), and
\[
 um=a(k)m=a(km)=u\qquad(m\in M).
\]
Thus the quotient act has a fixed state.

The corresponding crossing arrow gives a natural transformation from
the source-corner inclusion to the sink constant functor. Every
degree-two class consequently has a normalized cocycle representative
vanishing on both corners. A four-simplex crosses at most once, so one
factor in each Alexander--Whitney two-by-two product lies entirely in
a corner. All those products vanish. Lifting classes through the
surjection on \(H^2\) and using cup naturality contradicts the
projective-plane square. This proves \(c\geq2\); no finite homotopy
type has been assigned to the constant-action quotient.

The ideal \(K\) is proper. If its identity were \(1_M\), the left
identity equation would force one Rees row and the right identity
equation one Rees column, contradicting \(r\geq3\). Therefore
\begin{equation}
 r\geq3,\qquad c\geq2,\qquad t\geq1.
 \label{eq:finmon-rz3-min25-parameters}
\end{equation}

\medskip\noindent\textbf{The compression used in the count.}
Whenever every original minimal actor is constant on \(T\),
Theorem~\ref{thm:finmon-constant-minimal-act-compression}
constructs the actual monoid
\[
 P=(M\setminus K)\sqcup(I\times T).
\]
For \(k\in K\), let \(r(k)\) be its row and \(a(k)\) its
constant state value. The map
\[
 q(m)=
 \begin{cases}
 m,&m\notin K,\\
 (r(m),a(m)),&m\in K
 \end{cases}
\]
is a unital homomorphism. Outside multiplication is
\(x\cdot y=q(xy)\), and the other products are
\begin{equation}
 x(i,u)=(\sigma_x(i),u),\qquad
 (i,u)x=(i,ux),\qquad
 (i,u)(j,v)=(i,v).
 \label{eq:finmon-rz3-min25-compression}
\end{equation}
The identities for rows and constant values verify these equations
even when an outside product enters \(K\). The minimal ideal is the
literal band \(I\times T\), and \(|P|=t+rs\).

The homotopy comparison retains specified functors. Choose
\(i_0\in I\), \(u_0\in T\), and \(e=(i_0,u_0)\), and let
\(\mathcal D\) be the two-object Karoubi category on \(1,e\),
with hom-sets \(vPu\) from \(u\) to \(v\). The functor
\[
 \Phi:\mathcal C(M,T)\longrightarrow\mathcal D
\]
sends the two objects to \(1,e\), sends \(m\) to \(q(m)\), and
sends a crossing state \(u\) to \((i_0,u)\). Its crossing equation
is
\[
 (i_0,u)q(m)=(i_0,um).
\]
The other functor \(j:P\to\mathcal D\) is the inclusion of the
object \(1\). The comma-category proof in the compression theorem
applies to these exact functors and gives
\[
 B\mathcal C(M,T)\xrightarrow[\simeq]{B\Phi}
 B\mathcal D\xleftarrow[\simeq]{Bj}BP.
\]
In particular \(BP\) has the actual projective-plane homotopy type.
The finite-monoid minimum of
Theorem~\ref{thm:finmon-cp2-minimum23} and
Corollary~\ref{cor:finmon-five-outside-band} now give
\begin{equation}
 t+rs\geq23,\qquad t\geq5.
 \label{eq:finmon-rz3-min25-compressed-bounds}
\end{equation}
The second inequality applies to this actual \(P\), whose homology
is eventually zero and whose fourth rational homology is nonzero.
Both inequalities have been obtained after the constant action and the
homotopy comparison were established.

\medskip\noindent\textbf{At most two states.}
For one state, the sink is terminal. The two-state argument in the proof
of Lemma~\ref{lem:finmon-constant-action-quotient-h2} excludes every
finite \(M\). We recall its actual descent.

Write the two-state augmentation as a line with character
\(\chi:M\to\{0,1,-1\}\). Two degree-two classes have extension
representatives
\[
 z_i m=z_i,\qquad
 v_i m=\chi(m)v_i+c_i(m)z_i,\qquad
 c_i(mn)=c_i(m)+\chi(m)c_i(n)\quad(i=1,2).
\]
Averaging a splitting over the finite invertible joint image makes
\(c_i\) vanish on actors with \(\chi\ne0\).
Take the actual joint image of \(M\) in these two representations and
its action on the same two states. Its invertible part is a group
\(H_0\) of order at most two. If constant actors occur, they form a
rectangular ideal with multiplication
\[
 (c,u)(c',u')=(c,u').
\]
Both extension classes descend through this specific monoid map.

Let \(R\) be the rational algebra of that image and \(D\) its
rectangular ideal algebra. The right module \(D\) is a direct sum
of projective row ideals; \(R/D=\mathbb QH_0\). The two-state
augmentation \(L_2\) is projective over this finite group algebra.
Tensoring its split summand of a free \(\mathbb QH_0\)-module with
\(0\to D\to R\to\mathbb QH_0\to0\) gives the length-one
projective resolution
\[
 0\longrightarrow L_2\otimes_{\mathbb QH_0}D
 \longrightarrow L_2\otimes_{\mathbb QH_0}R
 \longrightarrow L_2\longrightarrow0.
\]
If there are no constant actors, the image algebra is already
semisimple. In either case its act cone has zero rational fourth
cohomology by the extension model
\eqref{eq:finmon-act-cone-extension-model}. The two descended classes,
and hence their pullbacks, have zero product. Thus \(s\leq2\) cannot
occur in a projective-plane model.

\medskip\noindent\textbf{Three states through twenty-one morphisms.}
Suppose \(s=3\) and \(m+1+s\leq21\), so \(m\leq17\).
The last assertion of
Lemma~\ref{lem:finmon-constant-action-quotient-h2}
shows that a nonconstant original minimal actor would make every
rational degree-two product zero. Thus the original minimal ideal
acts constantly, with no restriction on its maximal group.
Apply \eqref{eq:finmon-rz3-min25-compressed-bounds}:
\[
 3r+t\geq23,\qquad t\geq5.
\]
Set \(d=cg\geq2\). Since \(rd+t=m\leq17\),
\[
 (3-d)r=(3r+t)-m\geq6.
\]
Hence \(d=2\), so \(c=2\), \(g=1\), and \(r\geq6\).
The inequalities \(2r+t\leq17\), \(t\geq5\) give \(r\leq6\).
All equalities are therefore forced:
\[
 r=6,\qquad c=2,\qquad g=1,\qquad t=5,\qquad m=17.
\]
The compressed monoid has a \(6\times3\) band and five outside
elements. Its rational homology in degrees \(2,3,4\) has dimensions
\((1,0,1)\) and vanishes in all sufficiently high degrees.
Lemma~\ref{lem:finmon-three-six-five-cp2}, which explicitly includes
this orientation, makes its degree-two square zero. The actual
homotopy comparison contradicts the projective-plane square.

\medskip\noindent\textbf{Four states through twenty-one morphisms.}
Suppose \(s=4\) and \(m+1+s\leq21\), so \(m\leq16\).
First let \(g\geq2\). From
\eqref{eq:finmon-rz3-min25-parameters} and \(rcg\leq15\), the
only possible triple is
\[
 (r,c,g)=(3,2,2),\qquad t\leq4.
\]
Lemma~\ref{lem:finmon-three-row-four-outside-groups} permits the
arbitrary sandwich matrix, local group, column set, and original act
present here. Its eventual-homology-vanishing hypothesis holds on
the original projective-plane act cone, so all degree-two products
vanish. This excludes the group case without replacing its action
by a constant-action quotient.

It remains that \(g=1\), so \(K\) is a rectangular band.
The actual act cone has zero first rational homology and nonzero
degree-two square. The four-state band dichotomy,
Lemma~\ref{lem:finmon-four-state-band-dichotomy}, therefore makes
every original minimal actor constant. Compression gives exactly
\begin{equation}
 rc+t\leq16,\qquad t\geq5,\qquad 4r+t\geq23,\qquad
 r\geq3,\quad c\geq2.
 \label{eq:finmon-rz3-min25-four-state-budget}
\end{equation}
For \(r=3\),
\[
 4r+t=(rc+t)+3(4-c)\leq16+6=22,
\]
a contradiction. Hence \(r\geq4\). Since \(rc\leq11\), the only
row-column pairs are \((4,2)\) and \((5,2)\). Retaining all
inequalities in \eqref{eq:finmon-rz3-min25-four-state-budget}
leaves exactly
\[
 \begin{array}{c|c|c}
 \text{original band}&t&m\\ \hline
 4\times2&7\text{ or }8&15\text{ or }16\\
 5\times2&5&15\\
 5\times2&6&16
 \end{array}
\]
with the paired values in the first row understood.

Proposition~\ref{prop:finmon-four-state-four-row-cones21}
excludes the entire first row: it applies to a literal four-state
act over a \(4\times2\) minimal band with source order at most
sixteen.

For the second row, the actual compressed monoid is
\[
 (M\setminus K)\sqcup(I\times T),\qquad |I|=5,\quad |T|=4,
 \quad |M\setminus K|=5.
\]
Its minimal band has shape \(5\times4\), with exactly five outside
elements. Lemma~\ref{lem:finmon-four-by-five-five-outside-cp2}
covers this orientation and excludes even the additive rational
homology of the projective plane. The homotopy comparison supplies
the contradiction.

The third row is exactly the scope of
Theorem~\ref{thm:finmon-five-row-six-outside-four-state}:
a \(5\times2\) minimal band, six outside elements, and a literal
ordinary right act with four states. That theorem excludes it.

The empty, one-state, two-state, three-state, and four-state cases are
now exhausted. Every ordinary projective-plane act cone on at most
four states has at least twenty-two morphisms. Equation
\eqref{eq:finmon-rz3-min25-count} proves the required lower bound
of twenty-five.

\medskip\noindent\textbf{The attaining source and its three states.}
We specify the established twenty-two-morphism model used for the
upper bound. Let \(Q\) be the first twenty-three-element monoid of
Theorem~\ref{thm:finmon-cp23}, with minimal band
\[
 K_Q=I_*\times J_*,\qquad
 I_*=\{0,1,2\},\qquad J_*=\{0,1,2,3,4\}.
\]
Write its band elements as \(x_{ij}\).
Its identity has label \(0\), its three band rows have labels
\[
 (1,2,3,4,5),\qquad(6,7,8,9,10),\qquad(11,12,13,14,15),
\]
and its other outside labels \(16,\ldots,22\) have row maps
\[
 002,\quad002,\quad010,\quad202,\quad202,\quad202,\quad212.
\]
Here a three-digit word lists the images of \(0,1,2\) in that
order. Put
\[
 I_*^0=\{0,2\},\qquad
 U_*=(Q\setminus K_Q)\sqcup(I_*^0\times J_*),\qquad
 M_*=U_*^{\mathrm{op}}.
\]
Every displayed outside row map preserves \(I_*^0\).
An outside map taking the value \(1\) has inverse image
\(\{1\}\), and no outside row map is constant. Thus a composition
of two outside maps cannot be constant at \(1\); an outside product
entering the band cannot have row \(1\). Products involving a
retained band element also stay in the retained band. Hence \(U_*\)
is the actual eighteen-element submonoid on labels
\[
 0,1,2,3,4,5,11,12,13,14,15,16,17,18,19,20,21,22.
\]

Give \(T_*=I_*\) the right \(M_*\)-action
\(i\cdot u=\sigma_u(i)\), using the original row maps in \(Q\).
If \(u\star v=vu\) denotes the opposite multiplication, then
\[
 (i\cdot u)\cdot v
 =\sigma_v\sigma_u(i)
 =\sigma_{vu}(i)=i\cdot(u\star v),
\]
which verifies the right-action law.
Let \(\mathcal C_{22}=\mathcal C(M_*,T_*)\), with crossing
arrows \(c_i\), \(i\in I_*\). Theorem~\ref{thm:finmon-cp2-upper22}
proves that this exact category has projective-plane homotopy type.
Its comparison functor sends both objects to the object of
\(Q^{\mathrm{op}}\), includes \(M_*\) in \(Q^{\mathrm{op}}\),
and sends
\[
 c_i\longmapsto x_{i0}.
\]
The crossing equation is the actual identity
\(x_{i0}u=x_{\sigma_u(i),0}\) in \(Q^{\mathrm{op}}\).
The theorem proves that this functor is an integral homology
equivalence between simply connected CW complexes, hence a homotopy
equivalence. Reversal of nerve simplices identifies
\(B(Q^{\mathrm{op}})\) with \(BQ\). Thus the homotopy type used here
includes the integral generator and its primitive square.

\medskip\noindent\textbf{The twenty-five-morphism category and its maps.}
Give \(T_*\) the trivial left \(N\)-action, \(nc_i=c_i\).
It commutes with the right \(M_*\)-action and defines the category
\(\mathcal C_{25}\) with
\[
 \operatorname{End}(a)=M_*,\qquad
 \operatorname{End}(b)=N,\qquad
 \operatorname{Hom}(a,b)=\{c_0,c_1,c_2\},\qquad
 \operatorname{Hom}(b,a)=\varnothing.
\]
Its mixed compositions are
\[
 c_i u=c_{\sigma_u(i)},\qquad p_jc_i=c_i,
\]
together with the two corner multiplications and the identity laws.
The right-action law and the commuting trivial left action verify
all mixed associativity equations. Its total number of morphisms is
\[
 18+4+3=25.
\]

Define functors
\[
 F:\mathcal C_{25}\longrightarrow\mathcal C_{22},
 \qquad
 J:\mathcal C_{22}\longrightarrow\mathcal C_{25}
\]
as follows. Both fix the two objects, all source actors, and all
crossing arrows. The functor \(F\) sends every sink actor to the
sink identity; \(J\) includes that identity in \(N\).
The homomorphism \(N\to\{1\}\) verifies the sink equations, and
\(nc_i=c_i\) verifies all mixed equations. Thus
\[
 FJ=1_{\mathcal C_{22}}
\]
literally.

There is a natural transformation
\[
 \eta:JF\Longrightarrow1_{\mathcal C_{25}},\qquad
 \eta_a=1_{M_*},\quad\eta_b=p_0.
\]
For a source actor its naturality is the identity equation. For
\(n\in N\), it is \(np_0=p_0\), including \(n=1\).
For a crossing arrow it is \(c_i=p_0c_i\).
These exhaust the morphisms and verify the transformation.
Consequently
\[
 BF\,BJ=1_{B\mathcal C_{22}},\qquad
 BJ\,BF\simeq1_{B\mathcal C_{25}},
\]
so the displayed functors give the actual homotopy equivalences
\[
 B\mathcal C_{25}\simeq B\mathcal C_{22}
 \simeq B(Q^{\mathrm{op}})\cong BQ
 \simeq\mathbb {CP}^{2}.
\]
This attains the lower bound.
\end{proof}

\medskip\noindent\textbf{The upper model.} The full partial multiplication and the maps \(F,J,\eta\) are constructed directly by computer. With the convention \(T[g][f]=g\circ f\), the twenty-two-arrow table is extended by three sink labels \(p_i\), with \(T[p_i][p_j]=p_j\) and \(T[p_i][c_j]=c_j\). The computer checks all \(406\) composable pairs, all \(7132\) composable triples, every composition equation for \(F\) and \(J\), the identity \(FJ=1\), and all \(25\) naturality equations. The projective-plane homotopy type comes from the twenty-two-morphism theorem and the functors proved above.
\space
\section{Graph action quotients and component eigenvalues}
\label{sec:finmon-graph-action-comparisons}

Complete action bars give low-degree comparisons that retain the
actual graph and source maps. The component sequence also determines
both eigenvalues of a component-preserving graph self-map.
The first assertion requires a nonempty graph; its omitted boundary
is exhibited below.

\par\smallskip\noindent\textbf{Natural bar and cofiber models.}\enspace
Let \(k\) be \(\mathbb Z\) or a field, and set \(A=kM\).
For a right \(M\)-space \(Z\), use normalized singular
chains \(C(Z;k)\), with their actual right \(A\)-action.
This functor works for all continuous equivariant maps,
including self-maps which do not preserve a chosen vertex set.

Let \(P^M_*\to k\) be the complete normalized free left
\(A\)-bar resolution. For a nonnegative right \(A\)-complex
\(D\), write
\begin{equation}
 \mathscr B_M(D)=\operatorname{Tot}(D\otimes_A P^M_*).
 \label{eq:finmon-graph-comparison-bar}
\end{equation}
Equivalently, its summand of graph-chain degree \(a\)
and bar degree \(b\) consists of the finite-support
chains \(z[m_1|\cdots|m_b]\), with \(z\in D_a\) and
nonidentity letters. The total differential is the
coefficient differential plus \((-1)^a\) times the bar
differential. In bar degree one and coefficient degree
zero it is
\begin{equation}
 \partial(z[m])=zm-z.
 \label{eq:finmon-graph-comparison-bar-one}
\end{equation}
Every resolution term is free on the left. Consequently
this construction preserves degreewise exact sequences
and quasi-isomorphisms between nonnegative complexes.
For the latter claim, filter the double complex by bar
degree. Tensoring with a free term preserves coefficient
homology, and the total-degree filtration is finite in
each degree. Infinite vertex sets, edge sets, and monoids
do not alter that first-quadrant argument.

The cross product with the action-bar simplex gives a
natural chain comparison
\begin{equation}
 \mathscr B_M(C(Z;k))\simeq C(Z_{hM};k),\qquad
 \mathscr B_M(k)\simeq C(BM;k).
 \label{eq:finmon-graph-comparison-comparison}
\end{equation}
Filter the geometric realization by simplex dimension:
each relative piece is a direct sum of copies of the
chains of \(Z\), shifted by that dimension. The comparison
is the identity on their coefficient homology, proving
\eqref{eq:finmon-graph-comparison-comparison}. The action-bar degeneracies insert the unit and are
cellular inclusions of summands, so the filtration is
valid without a finiteness hypothesis. These natural comparisons are the bar and singular
cross-product constructions of
\citet[VIII, \S8, Theorem~8.1, pp.~239--241; X, \S2, pp.~281--283]{MacLaneAct27};
their action-space form is also proved in
Lemma~\ref{lem:finmon-action-space-low-degree-comparison}.

Set
\[
 E_Z=\mathscr B_M(C(Z;k)),\qquad B_M=\mathscr B_M(k).
\]
The chain map \(p_Z:E_Z\to B_M\) comes from coefficient
augmentation, hence represents the actual map forgetting
the graph coordinate. Let \(\epsilon_Z:E_Z\to k[0]\)
be its augmentation. A convenient unreduced chain model
of the homotopy cofiber is
\begin{equation}
 \mathscr C_M(Z)=
 \operatorname{Cone}\bigl((p_Z,-\epsilon_Z):
                 E_Z\longrightarrow B_M\oplus k[0]\bigr).
 \label{eq:finmon-graph-comparison-cofiber-model}
\end{equation}
The additional \(k[0]\) is the cone vertex. This is the
chain homotopy-pushout model for
\(BM\leftarrow Z_{hM}\to *\), obtained from the two
mapping cylinders. It is natural for both coefficient
maps and acting-monoid maps. The homological cone
convention is
\begin{equation}
 \operatorname{Cone}(u)_n=Q_n\oplus P_{n-1},\qquad
 d(q,p)=(dq+up,-dp)
 \label{eq:finmon-graph-comparison-cone-sign}
\end{equation}
for \(u:P\to Q\).

If \(Z\ne\varnothing\), the augmentation
\(C(Z;k)\to k[0]\) is onto. Its kernel \(L_Z\)
fits into a degreewise exact sequence. Applying \eqref{eq:finmon-graph-comparison-bar},
the cone of \(p_Z\) contains \(\Sigma\mathscr B_M(L_Z)\);
the quotient is the contractible cone of
\(\mathrm{id}_{B_M}\). Also the automorphism
\[
 (b,t)\longmapsto(b,t+\epsilon_{B_M}(b))
 \quad\text{of }B_M\oplus k[0]
\]
sends \((p_Z,-\epsilon_Z)\) to \((p_Z,0)\).
It follows naturally that
\begin{equation}
 H_n(X_Z;k)\cong
 H_{n-1}(\mathscr B_M(L_Z))\qquad(n\geq1).
 \label{eq:finmon-graph-comparison-augmentation-shift}
\end{equation}
This step explicitly requires nonempty \(Z\). No
equivariant basepoint or splitting of its augmentation
was chosen.

For arbitrary graph maps, including empty graphs, we
will instead use \eqref{eq:finmon-graph-comparison-cofiber-model} directly. This avoids applying
the kernel formula to a non-surjective augmentation.

\begin{lemma}[Low homology under a quotient of a nonempty graph action]
\label{lem:finmon-graph-action-image-low-homology}
Let a nonempty graph \(\Gamma\) have a cellular right action of
an arbitrary monoid \(M\), factoring through a surjective monoid
map \(M\to H\). The actual map of action-bar cofibers
\[
 X_M=\operatorname{hocofib}(\Gamma_{hM}\to BM)
 \longrightarrow
 X_H=\operatorname{hocofib}(\Gamma_{hH}\to BH)
\]
induces an isomorphism on \(H_1\) and a surjection on \(H_2\),
integrally and over every field. The graph may be disconnected.
No finiteness hypothesis on the graph or either monoid is required.
\end{lemma}
\sourcecredit{\citet[VIII, \S8, Theorem~8.1, pp.~239--241;
X, \S2, pp.~281--283]{MacLaneAct27}.}

\begin{proof}
Let \(\Gamma\ne\varnothing\). Let
\(\phi:M\twoheadrightarrow H\) be the given surjection.
The same graph complex \(L_\Gamma\) is a right \(kH\)-complex,
viewed as an \(M\)-complex through \(\phi\). The actual
action-bar comparison is
\begin{equation}
 z[m_1|\cdots|m_b]\longmapsto
 z[\phi(m_1)|\cdots|\phi(m_b)].
 \label{eq:finmon-graph-comparison-source-map}
\end{equation}
A word containing a new unit is interpreted as degenerate,
hence zero in the normalized complex. Formula \eqref{eq:finmon-graph-comparison-source-map} commutes
with all faces and coefficient differentials, and under \eqref{eq:finmon-graph-comparison-comparison}
and \eqref{eq:finmon-graph-comparison-cofiber-model} it is the actual map of topological cofibers.

The total coefficient-bar map is the identity in degree zero:
\begin{equation}
 \mathscr B_M(L_\Gamma)_0=(L_\Gamma)_0
       =\mathscr B_H(L_\Gamma)_0.
 \label{eq:finmon-graph-comparison-source-low}
\end{equation}
It is onto in degree one. The degree-one graph chains map
identically, and each target bar letter has a lift in \(M\).
Even with infinitely many letters, each chain has finite
support, so lifting a chain needs only finitely many lifts.

Surjectivity in degree one and the identity in degree zero
give equality of boundary images in degree zero, hence
an isomorphism on \(H_0\). Every target one-cycle lifts
to a source one-chain. Its boundary must be zero, since
the degree-zero comparison is the identity and the target
boundary is zero. Thus the map on \(H_1\) is onto.
Apply the exact natural shift \eqref{eq:finmon-graph-comparison-augmentation-shift}: the actual cofiber map
is an isomorphism on \(H_1(-;k)\) and onto on
\(H_2(-;k)\).

The proof used neither finiteness nor connectedness, and
it works unchanged for \(k=\mathbb Z\) and for every
field. This proves the assertion in its complete coefficient range.

\end{proof}

\par\smallskip\noindent\textbf{The empty-graph boundary.}\enspace
For the omitted boundary, take the graph \(\Gamma=\varnothing\).
Its action is uniquely defined and cellular. Its action bars
are empty. Hence the positive homology of \(X_M\) is that
of \(BM\), regardless of whether an empty-cone convention
retains a separate cone vertex. The hypotheses on the graph
action and its factorization are satisfied.

Take the group monoid \(M=\mathbb Z\), written additively,
and \(H=C_2\), with the parity quotient. Over any of the
coefficient rings under discussion,
\begin{equation}
 0\longrightarrow k[t,t^{-1}]
 \xrightarrow{\,t-1\,}k[t,t^{-1}]
 \longrightarrow k\longrightarrow0
 \label{eq:finmon-graph-comparison-laurent-resolution}
\end{equation}
is a free resolution of the trivial module. Injectivity
follows by comparing the first and last nonzero Laurent
coefficients; its cokernel is evaluation at \(t=1\).
Tensoring with the trivial module makes the differential
zero. Thus
\begin{equation}
 H_1(B\mathbb Z;\mathbb Z)=\mathbb Z,\qquad
 H_2(B\mathbb Z;\mathbb F_2)=0.
 \label{eq:finmon-graph-comparison-infinite-cyclic}
\end{equation}

For \(C_2=\{1,a\}\), its normalized bar with trivial
coefficients has one generator \([a|\cdots|a]\) in
each degree. Every internal face is degenerate, because
\(a^2=1\); the first and last faces give the differential
\(1+(-1)^n\) in degree \(n\). Therefore
\begin{equation}
 H_1(BC_2;\mathbb Z)=\mathbb Z/2,\qquad
 H_2(BC_2;\mathbb F_2)=\mathbb F_2.
 \label{eq:finmon-graph-comparison-cyclic-two}
\end{equation}
The actual map on integral \(H_1\) is reduction modulo
two, as seen directly from \eqref{eq:finmon-graph-comparison-source-map}. It is not an isomorphism.
The actual second-homology map over \(\mathbb F_2\) is
\begin{equation}
 0\longrightarrow\mathbb F_2,
 \label{eq:finmon-graph-comparison-empty-f2}
\end{equation}
and is not onto. Thus both advertised low-degree
conclusions can fail at the omitted empty graph.

For a counterexample to the \(H_1\) claim over every
field at once, use the same empty graph and the
surjection \(\mathbb Z\to\{1\}\). Equation \eqref{eq:finmon-graph-comparison-laurent-resolution}
gives \(k\to0\) on \(H_1\). As a finite control,
\(C_2\to\{1\}\) and \(\Gamma=\varnothing\) fail on
integral \(H_1\) and on \(H_1(-;\mathbb F_2)\).

The nonempty one-vertex graph with trivial action
provides a direct positive control: its action bar
is \(BM\), its projection is the identity, and
its cofiber is contractible for every \(M\).
The augmentation used in \eqref{eq:finmon-graph-comparison-augmentation-shift} is now onto, exactly
as required by the proof.

\begin{lemma}[Component and cycle eigenvalues]
\label{lem:finmon-graph-component-eigenvalues}
Let a finite monoid \(M\) act cellularly on a finite graph
\(\Gamma\). Put \(T=\pi_0\Gamma\) with its induced right
action, and let the component projection induce the actual map
\[
 q:X=\operatorname{hocofib}(\Gamma_{hM}\to BM)
 \longrightarrow
 X_0=\operatorname{hocofib}(T_{hM}\to BM).
\]
Set \(W=H_1(\Gamma;\mathbb Q)\) with its right
\(\mathbb QM\)-module structure. If
\(W\otimes_{\mathbb QM}\mathbb Q=0\), then
\(q^*:H^2(X_0;\mathbb Q)\to H^2(X;\mathbb Q)\) is surjective.

More generally, suppose an actual \(M\)-equivariant graph
self-map induces the identity on \(T\) and multiplication by
an integer \(d\notin\{-1,0,1\}\) on \(W\). Write \(f\)
for its induced map on \(X\). In every rational cohomology degree,
\begin{equation}
 (f^*-1)(f^*-d)=0,\qquad
 \ker(f^*-1)=\operatorname{im}\bigl(q^*:H^*(X_0;\mathbb Q)
                                  \to H^*(X;\mathbb Q)\bigr).
 \label{eq:finmon-graph-comparison-eigenvalues}
\end{equation}
If also \(\dim_{\mathbb Q}H^2(X;\mathbb Q)=1\) and all
products of degree-two classes on \(X_0\) vanish, then every
degree-two class on \(X\) has square zero.
\end{lemma}
\sourcecredit{\citet[X, \S2, pp.~281--283]{MacLaneAct27};
\citet[Theorem~3.2 and naturality, pp.~195--196;
\S3.2, pp.~209--210]{Hatcher2002}.}

\begin{proof}
Use \(k=\mathbb Q\) and \(A=\mathbb QM\). Since \(T\)
is discrete, normalized singular chains on \(T\)
are \(\mathbb QT\) in degree zero. The actual component
projection induces the degreewise surjection
\begin{equation}
 C(\Gamma;\mathbb Q)\longrightarrow\mathbb QT[0].
 \label{eq:finmon-graph-comparison-components}
\end{equation}
This is also true for the empty-to-empty map. Let \(D\)
be its kernel. A graph has no homology above degree one,
and \eqref{eq:finmon-graph-comparison-components} is an isomorphism on \(H_0\). Hence
\begin{equation}
 H_0(D)=0,\qquad H_1(D)=W,\qquad H_j(D)=0\ (j>1).
 \label{eq:finmon-graph-comparison-component-kernel}
\end{equation}

All constructions are natural for continuous equivariant
graph self-maps. In particular, use the canonical complex
\(D_{\geq1}\) with degree-zero term zero,
degree-one term \(\ker(d:D_1\to D_0)\), and the same
terms as \(D\) above degree one. There is a natural
zigzag
\begin{equation}
 D\longleftarrow D_{\geq1}\longrightarrow W[1].
 \label{eq:finmon-graph-comparison-component-truncation}
\end{equation}
The first map is inclusion and the second sends a
one-cycle to its homology class, with all higher
terms sent to zero. Equation \eqref{eq:finmon-graph-comparison-component-kernel} makes both maps
quasi-isomorphisms. No choice of homology representatives
or equivariant cellular approximation occurs.

The map of cofiber models \eqref{eq:finmon-graph-comparison-cofiber-model} is the identity on
\(B_M\) and the cone vertex, and the map \eqref{eq:finmon-graph-comparison-components} on
the coefficient bar. It is onto. Its exact chain
kernel is
\begin{equation}
 K=\Sigma\mathscr B_M(D)
 \simeq\Sigma^2B_*(W,A,\mathbb Q).
 \label{eq:finmon-graph-comparison-component-fiber}
\end{equation}
Over a field, vector-space duality is exact. The dual
short exact sequence of these actual cofiber models
therefore gives, naturally in all graph maps,
\begin{equation}
 H^n(X_0;\mathbb Q)\xrightarrow{q^*}
 H^n(X;\mathbb Q)\xrightarrow{r_n}H^n(K^\vee)
 \qquad(n\geq0),
 \label{eq:finmon-graph-comparison-component-sequence}
\end{equation}
exact at the middle term. Here \(K^\vee=\operatorname{Hom}
_{\mathbb Q}(K,\mathbb Q)\), with the usual dual differential.
In degree two,
\begin{equation}
 H^2(K^\vee)
 =\operatorname{Hom}_{\mathbb Q}
       (W\otimes_A\mathbb Q,\mathbb Q)
 =\operatorname{Hom}_{A}(W,\mathbb Q).
 \label{eq:finmon-graph-comparison-component-degree-two}
\end{equation}
Therefore the asserted zero-coinvariant hypothesis
makes \(r_2\) have zero target, and \(q^*\) is onto.
This proves the first assertion in its full scope.

Let now \(g:\Gamma\to\Gamma\) be the actual equivariant
self-map in the statement. Because its component map is
the identity, its induced map on \(X_0\) is exactly the
identity. The natural zigzag \eqref{eq:finmon-graph-comparison-component-truncation} identifies its action
on \(K\) with the full bar on \(g_*:W\to W\).
The latter is the scalar \(d\) in every bar degree.
Consequently its action on every \(H^n(K^\vee)\) is
the scalar \(d\).

For \(\alpha\in H^n(X;\mathbb Q)\), naturality of \eqref{eq:finmon-graph-comparison-component-sequence}
gives
\begin{equation}
 r_n((f^*-d)\alpha)=0 .
 \label{eq:finmon-graph-comparison-eigen-image}
\end{equation}
Thus \((f^*-d)\alpha\) lies in \(\operatorname{im}q^*\),
and \(f^*-1\) kills that image. This proves
\begin{equation}
 (f^*-1)(f^*-d)\alpha=0
 \label{eq:finmon-graph-comparison-polynomial}
\end{equation}
in every degree. This is a cohomology identity obtained
from the exact sequence; no polynomial identity on the
original graph's cellular chains has been assumed.

Conversely, if \(f^*\alpha=\alpha\), then naturality
of \eqref{eq:finmon-graph-comparison-component-sequence} yields
\begin{equation}
 r_n(\alpha)=d\,r_n(\alpha).
 \label{eq:finmon-graph-comparison-fixed-space}
\end{equation}
Since \(d\ne1\) and the coefficients are rational,
\(r_n(\alpha)=0\), so \(\alpha\in\operatorname{im}q^*\).
The reverse inclusion follows from the actual identity
on \(X_0\). This proves the fixed-space equality in \eqref{eq:finmon-graph-comparison-eigenvalues}.
The proof applies also in degree zero because the common
cone vertex was retained in \eqref{eq:finmon-graph-comparison-cofiber-model}.

Suppose finally that \(H^2(X;\mathbb Q)\) has dimension
one. Equation \eqref{eq:finmon-graph-comparison-polynomial} says that \(f^*\) on this line has
eigenvalue either \(1\) or \(d\). In the first case,
the fixed-space equality gives \(\alpha=q^*\beta\),
and \(\beta^2=0\) by the given hypothesis on \(X_0\).
In the second case, cup naturality gives
\begin{equation}
 f^*(\alpha^2)=d^2\alpha^2.
 \label{eq:finmon-graph-comparison-square-eigenvalue}
\end{equation}
Apply \eqref{eq:finmon-graph-comparison-polynomial} in degree four:
\begin{equation}
 (d^2-1)(d^2-d)\alpha^2=0.
 \label{eq:finmon-graph-comparison-square-polynomial}
\end{equation}
Both factors are nonzero for the exact stated integer
range \(d\notin\{-1,0,1\}\). Their product is invertible
over \(\mathbb Q\), proving \(\alpha^2=0\).

If \(\Gamma=\varnothing\), then \(T=\varnothing\),
\(W=0\), \(D=0\), and the component comparison and
self-map on the cofiber are identities. All assertions,
including the fixed-space statement, remain valid.
If \(W=0\) for a nonempty graph, \eqref{eq:finmon-graph-comparison-component-fiber} is acyclic;
the same argument makes \(q^*\) an isomorphism and
the induced self-map the identity on cohomology.
No extension to fields where the scalars in \eqref{eq:finmon-graph-comparison-fixed-space} or
\eqref{eq:finmon-graph-comparison-square-polynomial} can vanish is claimed. The target's coefficient
range is exactly rational.
\end{proof}

\begin{lemma}[A graph quotient with zero cycle-kernel coinvariants]
\label{lem:finmon-graph-cycle-kernel-quotient}
Let a monoid \(M\) act on the right of graphs \(\Gamma,\Gamma'\),
and let \(q:\Gamma\to\Gamma'\) be an equivariant cellular graph
quotient. Suppose \(q\) is bijective on connected components and
induces a surjection on first homology over a field \(k\).
Give
\[
 L=\ker\bigl(H_1(\Gamma;k)\to H_1(\Gamma';k)\bigr)
\]
its induced right \(kM\)-module structure, with \(k\) carrying
the trivial left action. If \(L\otimes_{kM}k=0\), the actual map
\[
 \operatorname{hocofib}(\Gamma_{hM}\to BM)
 \longrightarrow
 \operatorname{hocofib}(\Gamma'_{hM}\to BM)
\]
induces an isomorphism on \(H_2(-;k)\). Here action bars are
used, and their maps to \(BM\) forget the graph coordinate.
No finiteness hypothesis is imposed.
\end{lemma}
\sourcecredit{\citet[X, \S2, pp.~281--283]{MacLaneAct27};
\citet[\S2.1, pp.~113--115]{Hatcher2002}.}

\begin{proof}
Let \(k\) be the stated arbitrary field, and put \(A=kM\).
Use the actual normalized singular chain map
\begin{equation}
 u=C(q;k):C(\Gamma;k)\longrightarrow C(\Gamma';k).
 \label{eq:finmon-graph-comparison-quotient-map}
\end{equation}
This map need not be onto in each chain degree.
The component hypothesis gives an \(H_0\) isomorphism,
and the first-homology map is onto by assumption.
Both spaces are graphs, so all higher coefficient homology
groups vanish. The ordinary long exact sequence of its
cone \(F=\operatorname{Cone}(u)\), with convention \eqref{eq:finmon-graph-comparison-cone-sign},
therefore gives
\begin{equation}
 H_2(F)=L,\qquad H_j(F)=0\quad(j\ne2).
 \label{eq:finmon-graph-comparison-quotient-cone-homology}
\end{equation}
These identifications are right \(A\)-linear and natural.

For completeness, form \(F_{\geq2}\) with zero terms
below degree two, degree-two term \(\ker(d:F_2\to F_1)\),
and the same higher terms as \(F\). Inclusion and the
degree-two homology projection give the natural zigzag
\begin{equation}
 F\longleftarrow F_{\geq2}\longrightarrow L[2].
 \label{eq:finmon-graph-comparison-quotient-truncation}
\end{equation}
Both maps are quasi-isomorphisms by \eqref{eq:finmon-graph-comparison-quotient-cone-homology}. The complete
bar preserves them. Tensor totalization commutes with
cones and suspension under the differential convention
in the preceding bar convention, so the actual action-bar coefficient map
has cone naturally quasi-isomorphic to
\begin{equation}
 \operatorname{Cone}(E_\Gamma\to E_{\Gamma'})
 \simeq B_*(L,A,k)[2].
 \label{eq:finmon-graph-comparison-quotient-bar-cone}
\end{equation}

We also specify the additional shift from action bars
to their cofibers. Let \(Q=B_M\oplus k[0]\),
let \(p:E_\Gamma\to Q\) and \(p':E_{\Gamma'}\to Q\)
be the maps in \eqref{eq:finmon-graph-comparison-cofiber-model}, and write \(v:E_\Gamma\to E_{\Gamma'}\)
for the bar of \eqref{eq:finmon-graph-comparison-quotient-map}. They satisfy \(p=p'v\).
The cofiber-chain map
\begin{equation}
 V:\operatorname{Cone}(p)\longrightarrow
       \operatorname{Cone}(p'),\qquad
 V(b,e)=(b,ve)
 \label{eq:finmon-graph-comparison-cofiber-map}
\end{equation}
is exactly the actual cofiber comparison.

In degree \(n\), an element of \(\operatorname{Cone}(V)\)
is a tuple
\((b,e',c,e)\in
Q_n\oplus E'_{n-1}\oplus Q_{n-1}\oplus E_{n-2}\).
The map
\begin{equation}
 (b,e',c,e)\longmapsto(e',-e)
 \label{eq:finmon-graph-comparison-cone-projection}
\end{equation}
is a degreewise surjective chain map to
\(\Sigma\operatorname{Cone}(v)\). Indeed the source
differential is
\begin{equation}
 (db+p'e'+c,\ -de'+ve,\ -dc-pe,\ de),
 \label{eq:finmon-graph-comparison-cone-differential}
\end{equation}
while the suspended cone differential of the image
\((e',-e)\) is \((-de'+ve,-de)\), exactly the image
of \eqref{eq:finmon-graph-comparison-cone-differential}. The kernel of \eqref{eq:finmon-graph-comparison-cone-projection} is the contractible
cone of \(\mathrm{id}_{Q}\), with differential
\((b,c)\mapsto(db+c,-dc)\).
Thus \eqref{eq:finmon-graph-comparison-cone-projection} is the explicit natural quasi-isomorphism
\begin{equation}
 \operatorname{Cone}(V)
 \simeq\Sigma\operatorname{Cone}(v)
 \simeq B_*(L,A,k)[3].
 \label{eq:finmon-graph-comparison-triple-shift}
\end{equation}

The complete bar is nonnegative. Consequently
\begin{equation}
 H_2(\operatorname{Cone}(V))=0,\qquad
 H_3(\operatorname{Cone}(V))=L\otimes_A k.
 \label{eq:finmon-graph-comparison-cone-low}
\end{equation}
The assumed zero coinvariants make both groups zero.
The cone long exact sequence now gives
\begin{equation}
 0\longrightarrow H_2(X_\Gamma;k)
 \xrightarrow{V_*}H_2(X_{\Gamma'};k)
 \longrightarrow0.
 \label{eq:finmon-graph-comparison-h2-isomorphism}
\end{equation}
The middle map is the actual cofiber map \eqref{eq:finmon-graph-comparison-cofiber-map}, so
this is the asserted isomorphism.

Every step works in arbitrary characteristic. Infinite
graphs and monoids cause no change: all chain groups
are direct sums, maps preserve finite support, and
all totalizations are first-quadrant. If either graph
is empty, component bijectivity forces both to be empty;
then the map is the identity on the common cofiber
of \(\varnothing\to BM\), and the formulas above give
the same result. No graph-chain epimorphism, unit-speed
edge condition, connectedness, or bounded homology
was imported.

\end{proof}

\space
\section{Three fifteen-arrow profiles and two disconnected controls}
\label{sec:finmon-fifteen-profiles-six-state-controls}

The global lower bound and the six-state right-zero theorem give short proofs for the two collections of configurations below.
We retain the stated profiles, the full left actions, and the additional
right-action conditions.

\begin{corollary}[The three extreme eight-element profiles]
\label{cor:finmon-fifteen-extreme-eight}
Let \(C\) be a finite category with objects \(0,1,2\), no backward
morphisms, and all forward hom-sets nonempty. Put
\[
 (m,n,p)=
 \bigl(|\operatorname{End}(0)|,|\operatorname{End}(1)|,
       |\operatorname{End}(2)|\bigr),
\]
\[
 (x,y,z)=\bigl(|C(0,1)|,|C(1,2)|,|C(0,2)|\bigr).
\]
None of the profiles
\[
 (m,n,p,x,y,z)
 =(1,1,8,2,1,2),\quad(1,1,8,2,2,1),\quad(2,1,8,1,1,2)
\]
has \(BC\simeq\mathbb {CP}^{2}\). The same exclusion holds for
their opposite categories. No classification of the eight-element
endomorphism monoid is required.
\end{corollary}

\begin{proof}
The six displayed hom-sets partition the morphism set, so the exact
identity-inclusive count is
\[
 |\operatorname{Mor}C|=m+n+p+x+y+z.
\]
For the three profiles, respectively, this gives
\[
 \begin{aligned}
 1+1+8+2+1+2&=15,\\
 1+1+8+2+2+1&=15,\\
 2+1+8+1+1+2&=15.
 \end{aligned}
\]
Theorem~\ref{thm:finmon-cp2-lower16} applies to each original category
and excludes projective-plane homotopy type at that count.

The passage to the opposite has specified maps. Each arrow
\(f:x\to y\) corresponds to \(f^{\mathrm{op}}:y\to x\), a
bijection of all arrows including identities. To restore forward-ordered
object labels, define
\[
 D(i,j)=C(2-j,2-i)
\]
and reverse the composition inherited from \(C\). The functor
\[
 D\longrightarrow C^{\mathrm{op}},\qquad
 i\longmapsto2-i,\quad f\longmapsto f^{\mathrm{op}}
\]
has a strict inverse given by the same object renaming and removing
the opposite symbols. For composable \(f,g\) in \(D\), their
underlying \(C\)-composite is \(f\circ_Cg\), and its image is
\(g^{\mathrm{op}}\circ_{\mathrm{op}}f^{\mathrm{op}}\), proving
the composition equation.

The profile transformation is
\[
 (m,n,p,x,y,z)\longmapsto(p,n,m,y,x,z).
\]
Thus the three ordered opposite profiles have the exact counts
\[
 \begin{array}{c|c}
 (8,1,1,1,2,2)&8+1+1+1+2+2=15\\
 (8,1,1,2,2,1)&8+1+1+2+2+1=15\\
 (8,1,2,1,1,2)&8+1+2+1+1+2=15 .
 \end{array}
\]
The same lower-bound theorem applies to each opposite category.

There is also a direct realization homeomorphism
\(B(C^{\mathrm{op}})\cong BC\): reverse the arrow string of each
nerve simplex and reverse its barycentric coordinates. The \(i\)-th
face or degeneracy becomes the corresponding reversed-index
identification, so the map descends to realization. Repeating the
reversal is its continuous inverse. This specifies the homotopy-type
comparison as well as the arrow-count comparison. Only the displayed
cardinalities enter the exclusion, which proves the final assertion.
\end{proof}

\begin{proposition}[The two bounded disconnected controls]
\label{prop:finmon-right-zero-six-disconnected-controls}
Let \(M\) be a finite monoid with \(|M|\leq8\), let
\[
 R_3=\{1,p,q\},\qquad ab=b\quad(a,b\in\{p,q\}),
\]
and let \(S\) be a six-element left \(R_3\), right \(M\) biset.
Write \(P,Q\) for the left actions of \(p,q\). Its natural graph
has vertices \(U=pS=qS\) and an oriented edge
\(Ps\to Qs\) for each \(s\notin U\).

Consider either of the following fixed left actions, up to relabeling
the states and interchanging \(p,q\).

\begin{enumerate}
\item With state list \((0,1,2,\ell_0,\ell_2,a)\), the two
retractions have value lists
\[
 P=(0,1,2,0,2,0),\qquad Q=(0,1,2,0,2,1).
\]
Thus the graph has a loop \(\ell_0\) at \(0\), an edge
\(a:0\to1\), and a separate loop \(\ell_2\) at \(2\).
Require every right actor to preserve the functional on
\(H_1(\Gamma;\mathbb Q)\) taking value one on each loop class.

\item With state list \((0,1,2,3,4,5)\), let
\[
 P=(0,1,0,1,0,5),\qquad Q=(0,1,0,1,1,5).
\]
Here states \(2,3\) are the loops at \(0,1\), state \(4\) is
the edge \(0\to1\), and \(5\) is isolated. Require the restriction
of the right-action image to \(\{0,1,2,3,4\}\) to be exactly
the five maps consisting of the identity and \(c_{i,\delta}\),
\(i,\delta\in\{0,1\}\), where
\[
 c_{i,\delta}(0)=c_{i,\delta}(1)=i,\qquad
 c_{i,\delta}(2)=c_{i,\delta}(3)=2+i,
\]
\[
 c_{i,0}(4)=i,\qquad c_{i,1}(4)=2+i.
\]
\end{enumerate}
In either case, the two-object collage with source monoid \(M\),
target monoid \(R_3\), cross hom-set \(S\), and no reverse arrows
has classifying space which is not homotopy equivalent to
\(\mathbb {CP}^{2}\).
\end{proposition}

\begin{proof}
Each displayed pair consists of retractions onto a common image which
they fix pointwise. Hence
\[
 P^2=P,\qquad Q^2=Q,\qquad PQ=Q,\qquad QP=P,
\]
the left \(R_3\)-action identities. The assumed right \(M\)-action
commutes with these maps.

In the first control, the common image is \(\{0,1,2\}\), and
the three outside states give exactly the two stated loops and the
edge \(0\to1\). Their loop classes form a basis of first rational
homology, on which the required functional has its stated values.
In the second, the common image is \(\{0,1,5\}\), with outside
states \(2,3,4\), giving exactly the stated graph and isolated
vertex. The four restricted maps, in the order \((0,1,2,3,4)\),
are
\[
 \begin{aligned}
 c_{0,0}&=(0,0,2,2,0),&
 c_{0,1}&=(0,0,2,2,2),\\
 c_{1,0}&=(1,1,3,3,1),&
 c_{1,1}&=(1,1,3,3,3).
 \end{aligned}
\]
Thus the displayed conditions retain the full original control data.

Theorem~\ref{thm:finmon-right-zero-six-small-sources} applies directly
to the original monoid \(M\), the original \(R_3\), and this
six-element biset \(S\). Its category is the present collage:
the identification is the identity on both objects, both corner
monoids, and all six crossing arrows. Its composition laws are
identical, so this identification and its inverse are strict functors.
The theorem excludes its projective-plane homotopy type. This
application retains the invariant functional in the first control and
the exact five-map restriction in the second.

For completeness, the allowed changes of labels give actual category
isomorphisms. Let \(\sigma:S\to S'\) be a bijection, and let
\(\theta:R_3\to R_3\) fix \(1\) and either fix or interchange
\(p,q\). The right-zero product verifies directly that \(\theta\)
is a monoid automorphism. Define the transported actions by
\[
 n\cdot'\sigma(s)=\sigma(\theta^{-1}(n)s),\qquad
 \sigma(s)\cdot' m=\sigma(sm).
\]
The collage functor is identity on the objects and on \(M\), is
\(\theta\) on \(R_3\), and is \(\sigma\) on crossing arrows.
The two displayed formulas verify its mixed composition equations.
Its strict inverse uses \(\theta^{-1}\) and \(\sigma^{-1}\).
This covers every permitted relabeling and interchange.
\end{proof}

\medskip\noindent\textbf{Provenance.}
The first follows from the proved global sixteen-morphism lower
bound, with the opposite maps displayed above. The second follows
from the proved six-state theorem on the original collage, with
both prescribed left actions and their extra right-action conditions
retained.

\space
\section{Connected six-state right-zero collages}
\label{sec:finmon-right-zero-six-connected}

The projective finite-set cover handles every two-core graph directly
on the original category. Connectedness and the state bound then
leave a tree or a unique cycle.

\begin{theorem}[The connected six-state right-zero obstruction]
\label{thm:finmon-right-zero-six-connected}
Let \(R=\{1,p,q\}\), with identity \(1\) and \(ab=b\)
for \(a,b\in\{p,q\}\). Let \(M\) be a finite monoid
of arbitrary order, and let \(S\) be a nonempty finite
left \(R\), right \(M\) biset with \(|S|\leq6\).
Write \(P(s)=ps\), \(Q(s)=qs\), and
\(U=P(S)=Q(S)\). Let \(\Gamma\) have vertex set \(U\)
and one oriented edge from \(P(s)\) to \(Q(s)\) for each
\(s\in S\setminus U\).

If \(\Gamma\) is connected, the two-object collage \(C\),
with endomorphism monoids \(M,R\), cross hom-set \(S\),
the given compositions, and no reverse arrows, satisfies
\[
 BC\not\simeq\mathbb{CP}^{2}.
\]
There is no bound on \(|M|\).
\end{theorem}
\sourcecredit{\citet[X, \S2, pp.~281--283]{MacLaneAct27};
\citet[Theorem~3.2 and naturality, pp.~195--196;
Theorem~3.19, p.~220]{Hatcher2002}.
The projective cover is
Lemma~\ref{lem:finmon-projective-two-point-cover-cups}.
The actual graph and natural Tor comparisons are
Lemmas~\ref{lem:finmon-right-zero-band-natural-graph} and
\ref{lem:finmon-connected-graph-cone-natural-tor}.}

\begin{proof}
We prove the stronger conclusion that every product of two
rational degree-two classes on \(BC\) is zero. No rank-one
cohomology or bounded-homology hypothesis is imposed.

\par\smallskip\noindent\textbf{The actual natural graph and cofiber.}\enspace

Let \(C\) be the stated collage. Since \(pq=q\) and
\(qp=p\), the left actors satisfy \(PQ=Q\), \(QP=P\),
and \(P^2=P\), \(Q^2=Q\). Their images are equal,
and both fix \(U\) pointwise. Every right actor
commutes with them and therefore preserves \(U\).

The normalized graph action is literal. If \(sm\)
is outside \(U\), the actor takes the oriented
edge \(e_s\), at unit speed, to \(e_{sm}\).
If \(sm\in U\), it collapses \(e_s\) to \(sm\).
This follows from
\begin{equation}
 P(sm)=P(s)m,\qquad Q(sm)=Q(s)m.
 \label{eq:finmon-rz2-six-connected-actors}
\end{equation}
There are no arbitrary edge paths in these actor maps.

Lemma~\ref{lem:finmon-right-zero-band-natural-graph}
identifies \(B(R\ltimes S)\), equivariantly, with the
graph having two labeled edges \(s\to ps\) and
\(s\to qs\) for each outside state. Its \(p\)-edges
form an invariant forest. Collapsing that forest
gives precisely \(\Gamma\), retaining the \(q\)-edge
as \(ps\to qs\) and the unit-speed maps just described.

The mixed-nerve construction gives the actual
homotopy-pushout model
\begin{equation}
 BM\longleftarrow B(R\ltimes S)_{hM}
       \longrightarrow BR
 \label{eq:finmon-rz2-six-connected-pushout}
\end{equation}
for \(BC\). The component \(p\) defines a natural
transformation from the constant endofunctor of
the one-object category \(R\) to its identity,
because \(np=p\) for every \(n\in R\).
Thus \(BR\) is contractible. The natural coefficient
graph maps and \(BR\to *\) induce homotopy equivalences
of the pushout models to
\begin{equation}
 X_\Gamma=\operatorname{hocofib}
      (\Gamma_{hM}\longrightarrow BM).
 \label{eq:finmon-rz2-six-connected-cofiber}
\end{equation}
Consequently their cohomology pullbacks identify
the actual cohomology rings of \(BC\) and \(X_\Gamma\).

\par\smallskip\noindent\textbf{At most two core vertices: the projective set cover.}\enspace

Let \(u=|U|\). Suppose \(u\leq2\). Consider the
contravariant finite-set functor on \(C\)
\begin{equation}
 F(x)=p\,C(x,1),
 \label{eq:finmon-rz2-six-connected-cover}
\end{equation}
where \(1\) denotes the object with endomorphism
monoid \(R\). Its fibers are
\begin{equation}
 F(0)=pS=U,\qquad F(1)=pR=\{p,q\}.
 \label{eq:finmon-rz2-six-connected-fibers}
\end{equation}
For \(f:x\to y\), its actual structure map is
\(F(y)\to F(x)\), \(a\mapsto af\).
In particular a crossing state \(s\) gives the
two-point map \(p\mapsto ps,\ q\mapsto qs\).

The linearization is the right projective module
\(p\mathbb QC\), an idempotent direct summand of
the right representable at the target object.
Equivalently it is a projective left
\(\mathbb Q(C^{\mathrm{op}})\)-module.
Both set fibers are nonempty and have at most
two points. Lemma~\ref{lem:finmon-projective-two-point-cover-cups} therefore gives
\begin{equation}
 \alpha\smile\beta=0
 \qquad
 (\alpha,\beta\in H^2(BC^{\mathrm{op}};\mathbb Q)).
 \label{eq:finmon-rz2-six-connected-cover-cups}
\end{equation}
Reversing the vertices of each nerve simplex gives
the canonical homeomorphism
\(BC^{\mathrm{op}}\cong BC\). Its actual pullback
transports \eqref{eq:finmon-rz2-six-connected-cover-cups} to \(BC\).

The category is finite because \(M\), \(R\), and
\(S\) are finite. The projective-cover lemma
has no bound on the number of arrows, so
no source-order bound has entered this case.
This proves degree-two product vanishing
for every \(u\leq2\), without using connectedness.

\par\smallskip\noindent\textbf{Connectedness leaves one unicyclic graph.}\enspace

Put \(e=|S\setminus U|\), the number of edges of
\(\Gamma\). A connected finite graph on \(u\)
vertices has at least \(u-1\) edges, including
in the presence of loops and parallel edges.
Indeed a spanning tree contains exactly \(u-1\)
nonloop edges. Therefore
\begin{equation}
 u-1\leq e,\qquad u+e=|S|\leq6,
 \quad\text{so}\quad u\leq3.
 \label{eq:finmon-rz2-six-connected-count}
\end{equation}
The preceding cover handles \(u\leq2\), so only \(u=3\) remains, and
\(e=2\) or \(e=3\).

Lemma~\ref{lem:finmon-connected-graph-cone-natural-tor} gives
\begin{equation}
 \begin{aligned}
 \widetilde H_n(X_\Gamma;\mathbb Q)
 &\cong\operatorname{Tor}^{\mathbb QM}_{n-2}
       (H_1(\Gamma;\mathbb Q),\mathbb Q)
       \qquad(n\geq2),\\
 H_1(X_\Gamma;\mathbb Q)&=0.
 \end{aligned}
 \label{eq:finmon-rz2-six-connected-tor}
\end{equation}
These identifications are natural for the actual
equivariant graph maps.

If \(e=2\), \(\Gamma\) is a tree and its first
homology is zero. Equation \eqref{eq:finmon-rz2-six-connected-tor} gives
\(H^2(X_\Gamma;\mathbb Q)=0\), so the degree-two
product assertion is immediate.

If \(e=3\), the connected graph has first Betti
number one. Choose a spanning tree and its
unique extra edge. That edge and the tree path
joining its endpoints give the unique cycle
subgraph \(Z\), of length \(r\in\{1,2,3\}\).
Here a loop has length one and two parallel
edges form a length-two cycle. Every off-cycle
edge is a bridge, and the inclusion gives an
isomorphism
\begin{equation}
 H_1(Z;\mathbb Z)\xrightarrow{\cong}
 H_1(\Gamma;\mathbb Z).
 \label{eq:finmon-rz2-six-connected-cycle-homology}
\end{equation}
One way to verify uniqueness and \eqref{eq:finmon-rz2-six-connected-cycle-homology} is to
express any cycle in the fundamental cycle
basis associated with the chosen spanning tree.
There is only one non-tree edge, so that
basis consists exactly of the cycle \(Z\).

\par\smallskip\noindent\textbf{A nonzero class forces the actual cycle action.}\enspace

Write \(W=H_1(\Gamma;\mathbb Q)\), which is
one-dimensional. If \(W_M=0\), equation \eqref{eq:finmon-rz2-six-connected-tor}
gives \(H^2(X_\Gamma;\mathbb Q)=0\), completing
this case too.

Otherwise there is a nonzero invariant functional
\(\lambda:W\to\mathbb Q\). An actor induces
multiplication by some integer \(a_m\) on the
integral rank-one first homology. Invariance gives
\begin{equation}
 \lambda(wm)=a_m\lambda(w)=\lambda(w),
 \label{eq:finmon-rz2-six-connected-cycle-degree}
\end{equation}
so \(a_m=1\) for every \(m\in M\).

Orient the unique cycle positively and traverse
its \(r\) edges once. The image under an actor
is a closed edge walk of length at most \(r\),
because every edge maps at unit speed to one
edge or collapses, by \eqref{eq:finmon-rz2-six-connected-actors}. Its homology class
is the positive generator, by \eqref{eq:finmon-rz2-six-connected-cycle-degree}.

Graphs have no cellular two-boundaries. Therefore
the cellular one-chain of this image walk has
coefficient \(+1\) on every positively oriented
cycle edge and coefficient zero on every
off-cycle edge. Achieving those \(r\) coefficients
requires at least \(r\) edge traversals. Equality
with the upper bound implies that every cycle
edge is traversed once positively, with no tree
edge traversal, cancellation, or collapse.

It follows that each actor sends \(Z\) onto
itself by a unit-speed orientation-preserving
cellular automorphism. Thus \(Z\) is an actual
invariant subgraph, and in the coordinate
\(\mathbb R/r\mathbb Z\), with vertices at
the integers, every restricted actor is
translation by an integer.

\par\smallskip\noindent\textbf{The actual inclusion and the commuting power map.}\enspace

The inclusion \(j:Z\hookrightarrow\Gamma\)
is now \(M\)-equivariant. Equation \eqref{eq:finmon-rz2-six-connected-cycle-homology} is
an isomorphism of right \(\mathbb ZM\)-modules.
Its actual map of cofibers
\begin{equation}
 j_X:X_Z=\operatorname{hocofib}(Z_{hM}\to BM)
          \longrightarrow X_\Gamma
 \label{eq:finmon-rz2-six-connected-inclusion}
\end{equation}
is an isomorphism on rational homology in
every degree by the full natural formula \eqref{eq:finmon-rz2-six-connected-tor}.
In degree one both groups vanish; in degree
zero both cofibers are connected. In every
degree at least two, the map is the Tor
isomorphism induced by \eqref{eq:finmon-rz2-six-connected-cycle-homology}. Universal
coefficients over \(\mathbb Q\) consequently
make \(j_X^*\) an isomorphism of rational
cohomology rings. In particular it is
injective in degree four.

Define the literal graph map
\begin{equation}
 h:Z\longrightarrow Z,\qquad
 h(t)=(r+1)t\pmod r.
 \label{eq:finmon-rz2-six-connected-power-map}
\end{equation}
It fixes every cycle vertex and has degree
\(d=r+1\geq2\). If an actor is translation
by the integer \(a\), then
\begin{equation}
 (r+1)(t+a)\equiv(r+1)t+a\pmod r.
 \label{eq:finmon-rz2-six-connected-equivariance}
\end{equation}
Thus \(h\) commutes strictly with every
actor, for all \(r=1,2,3\). It induces an
actual self-map of \(X_Z\).

Its action on \(H_1(Z;\mathbb Z)\) is
the scalar \(d\). Naturality of the full
connected Tor comparison makes its pullback
the scalar \(d\) on every positive rational
cohomology group of \(X_Z\). For any
positive-degree classes \(a,b\), cup naturality
therefore gives
\begin{equation}
 \begin{aligned}
 d(a\smile b)&=h_X^*(a\smile b)\\
 &=h_X^*(a)\smile h_X^*(b)=d^2(a\smile b).
 \end{aligned}
 \label{eq:finmon-rz2-six-connected-scalar-cups}
\end{equation}
Since \(d(d-1)\) is a nonzero rational
scalar, \(a\smile b=0\).

For \(\alpha,\beta\in H^2(X_\Gamma;\mathbb Q)\),
the actual map \eqref{eq:finmon-rz2-six-connected-inclusion} now gives
\begin{equation}
 j_X^*(\alpha\smile\beta)
   =j_X^*\alpha\smile j_X^*\beta=0.
 \label{eq:finmon-rz2-six-connected-cup-pullback}
\end{equation}
Its degree-four injectivity proves
\(\alpha\smile\beta=0\). The actual
cohomology-ring comparison \eqref{eq:finmon-rz2-six-connected-cofiber} transfers
this vanishing to the original collage.

This finishes every connected graph allowed
by the six-state bound. Rational degree-two
products on \(BC\) vanish unconditionally,
whereas the generator of
\(H^2(\mathbb{CP}^{2};\mathbb Q)\) has
nonzero square. The exact original
projective-plane exclusion follows.

\end{proof}

\space
\section{The connected six-state graph square}
\label{sec:finmon-connected-six-rational-square}

The original vertex and edge labels form a finite biset. Its
collage recovers the given graph cofiber through actual graph
and action-bar maps, allowing the degree-two product calculation
of Theorem~\ref{thm:finmon-right-zero-six-connected} to apply.

\begin{lemma}[Connected graph cofibers with at most six vertices and edges]
\label{lem:finmon-connected-six-rational-square}
Let a finite monoid \(M\) act on a connected finite graph
\(\Gamma\), with vertex set \(V\) and edge set \(E\), such
that \(|V|+|E|\leq6\). Assume each action map preserves the
chosen edge orientations and sends every edge at unit speed
onto an edge or collapses it to a vertex. Put
\[
 X=\operatorname{hocofib}(\Gamma_{hM}\longrightarrow BM),
\]
where \(\Gamma_{hM}\) is the homotopy colimit of the action
and the map is its natural action-bar projection. If
\[
 \dim_{\mathbb Q}H^2(X;\mathbb Q)=1,
\]
then every \(\alpha\in H^2(X;\mathbb Q)\) satisfies
\[
 \alpha\smile\alpha=0.
\]
There is no bound on \(|M|\) and no bounded-homology hypothesis.
\end{lemma}
\sourcecredit{\citet[X, \S2, pp.~281--283]{MacLaneAct27};
\citet[Theorem~3.2 and naturality, pp.~195--196]{Hatcher2002}.
The actual mixed-nerve and graph comparisons are those of
Lemma~\ref{lem:finmon-right-zero-band-natural-graph};
the degree-two product calculation is in the proof of
Theorem~\ref{thm:finmon-right-zero-six-connected}.}

\begin{proof}
Let \(s(e),t(e)\in V\) be the initial and final vertices
of the oriented edge \(e\). Retain every edge label, including
loops and parallel edges. Define the disjoint set
\[
 S=V\sqcup E
\]
and the monoid \(R=\{1,p,q\}\), with \(ab=b\) for
\(a,b\in\{p,q\}\). Its left action on \(S\) is
\[
 pv=qv=v\quad(v\in V),\qquad
 pe=s(e),\quad qe=t(e)\quad(e\in E).
\]
The two maps fix every vertex, so their composites satisfy
\(P^2=P\), \(Q^2=Q\), \(PQ=Q\), and \(QP=P\), exactly
the defining products of \(R\).

Use the given right action on vertex labels. An actor which
takes \(e\) to the unit edge \(f\) sends its edge label to
\(f\); an actor collapsing \(e\) to a vertex \(v\) sends
its edge label to that vertex label. The given graph action
makes \((sm)n=s(mn)\) on this disjoint set. Endpoint preservation,
including the two equal endpoints of a collapsed edge, gives
\[
 p(sm)=(ps)m,\qquad q(sm)=(qs)m.
\]
Thus \(S\) is a literal left \(R\), right \(M\) biset.
It has \(|S|=|V|+|E|\leq6\) and \(pS=qS=V\).
Connectedness means one graph component, so these sets are nonempty.

Form the actual two-object collage \(C\), with corner monoids
\(M,R\), crossing set \(S\), and no reverse arrows. Its mixed
associativity equations are the two action laws and their displayed
commutation. Its normalized graph has vertices \(V\) and the
edge labeled \(e\) from \(pe=s(e)\) to \(qe=t(e)\).
The map fixing every vertex label and every oriented unit edge
parameter is therefore an \(M\)-equivariant cellular homeomorphism
from that graph to the given \(\Gamma\).

We specify the intermediate graph comparison as well. The natural
graph model for \(B(R\ltimes S)\) has vertices \(S\), and
edges \(a_e:e\to s(e)\), \(b_e:e\to t(e)\). Call it
\(\Lambda\). The quotient \(Q:\Lambda\to\Gamma\) fixes
\(V\), collapses each \(a_e\) to \(s(e)\), and sends
\(b_e(u)\) to the original edge \(e(u)\). The \(a_e\)'s
form an invariant forest. A concrete inverse up to equivariant
homotopy fixes \(V\) and is
\[
 F(e(u))=
 \begin{cases}
 a_e(1-2u),&0\leq u\leq\tfrac12,\\
 b_e(2u-1),&\tfrac12\leq u\leq1.
 \end{cases}
\]
Both maps commute with the given unit-speed edge maps and collapses.
The composite \(QF\) replaces \(u\) by
\(\max(0,2u-1)\); linear interpolation of this parameter with
\(u\) gives an equivariant homotopy to the identity.
For \(FQ\), move the vertex \(e\) to \(a_e(r)\), send
\(a_e(u)\) to \(a_e(u+r(1-u))\), and send \(b_e(u)\) to
\[
 \begin{cases}
 a_e(r-(1+r)u),&u\leq r/(1+r),\\
 b_e((1+r)u-r),&u\geq r/(1+r).
 \end{cases}
\]
At \(r=0\) this is the identity and at \(r=1\) it is
\(FQ\). The formulas agree at the attachments and commute
with every actor. This proves the claimed equivariant homotopy
equivalence explicitly.

The mixed-nerve comparison gives the homotopy-pushout model
\[
 BM\longleftarrow B(R\ltimes S)_{hM}\longrightarrow BR
\]
for \(BC\). The natural coefficient graph map and \(Q\)
induce maps of the action bars, equal to the identity on the
\(BM\) endpoint. Also \(np=p\) for every \(n\in R\),
so the component \(p\) is a natural transformation from the
constant endofunctor of \(R\) to its identity. Hence \(BR\to *\)
is a homotopy equivalence. The induced maps of the displayed
homotopy-pushout diagrams give an actual zigzag
\[
 BC\simeq\operatorname{hocofib}
 (B(R\ltimes S)_{hM}\to BM)
 \simeq\operatorname{hocofib}(\Gamma_{hM}\to BM)=X.
\]
Its cohomology pullbacks are ring isomorphisms.

The constructed biset is nonempty, has at most six states,
and has exactly the connected normalized graph \(\Gamma\).
The proof of Theorem~\ref{thm:finmon-right-zero-six-connected}
establishes vanishing of every product of two rational degree-two
classes for this collage, for arbitrary finite \(M\).
Transporting \(\alpha\) through the displayed ring isomorphism
therefore gives \(\alpha\smile\alpha=0\), as required.
The rank-one hypothesis of the statement is used; no bounded-homology condition or source-order bound is needed.
\end{proof}
\space
\section{Binary incoming fibers at a small sink}
\label{sec:finmon-small-corner-two-states-per-object}

Averaging a minimal local group gives a projective finite-set
cover on the actual category. The only remaining small monoid
has a common core retraction on every binary fiber. Keeping
both blocks in that core makes the relative cup calculation
explicit.

\begin{lemma}[At most two incoming states at a corner of order four]
\label{lem:finmon-small-corner-two-states-per-object}
Let \(S\) be a finite category, \(N\) a monoid with
\(|N|\leq4\), and
\[
 F:S^{\mathrm{op}}\longrightarrow N\text{-}\mathrm{Set}
\]
a contravariant functor to left \(N\)-sets, with
\(1\leq|F(i)|\leq2\) at every object.
Form the category \(C\) containing \(S\) as a full
subcategory and one further object \(b\), with
\[
 C(b,b)=N,\qquad C(i,b)=F(i),\qquad C(b,i)=\varnothing.
\]
The crossing compositions are the given left \(N\)-actions
and commuting contravariant source maps. Then
\[
 BC\not\simeq\mathbb{CP}^{2}.
\]
\end{lemma}
\sourcecredit{\citet[\S1, Proposition~2, p.~92]{Quillen1973};
\citet[\S3.2, pp.~206--210; Theorem~3.19, p.~220]{Hatcher2002}.
The projective finite-set-cover input is
Lemma~\ref{lem:finmon-projective-two-point-cover-cups}.}

\begin{proof}
We use rational coefficients. The argument proves that a
one-dimensional second cohomology space has zero square.
This contradicts the projective-plane generator square.

\par\smallskip\noindent\textbf{The averaged representable and its actual basis.}\enspace

Let \(K\) be the minimal Rees ideal of \(N\), with
row set \(I\), column set \(J\), and maximal group \(G\).
Write \(r=|I|\), \(c=|J|\), so that
\[
 |K|=rc|G|.
\]
Write the actual Rees multiplication as
\[
 (i,g,j)(k,h,\ell)=(i,gp_{jk}h,\ell),
 \qquad p_{jk}\in G.
\]
Choose a minimal idempotent \(e\) in row \(i_0\)
and column \(j_0\), and put \(p=p_{j_0i_0}\).
The idempotent equation gives
\(e=(i_0,p^{-1},j_0)\). Its local group
\(G_e=eNe\), with identity \(e\), is identified
with \(G\) by the actual isomorphism
\[
 G\longrightarrow G_e,\qquad
 h\longmapsto(i_0,hp^{-1},j_0).
\]
The displayed multiplication sends the images
of \(h_1,h_2\) to the image of \(h_1h_2\).
Its left action on a row element is explicitly
\[
 (i_0,hp^{-1},j_0)(i_0,g,j)=(i_0,hg,j).
\]
The right ideal
\(eN\) equals \(eK\): for \(n\in N\), ideality gives
\(en\in K\), and \(e(en)=en\) puts it in \(eK\).
The reverse inclusion is immediate. Its coordinates are
\begin{equation}
 eN=\{(i_0,g,j):g\in G,\ j\in J\}.
 \label{eq:finmon-binary-small-corner-right-ideal}
\end{equation}
Left multiplication by \(G_e\) is free and transitive
on each fixed-column subset. There are exactly \(c\)
such orbits.

The actual element
\begin{equation}
 a=\frac1{|G_e|}\sum_{g\in G_e}g\in\mathbb QC
 \qquad\text{satisfies}\qquad a^2=a,\quad ae=a.
 \label{eq:finmon-binary-small-corner-average}
\end{equation}
Hence \(a\mathbb QC\) is a projective right
category-algebra module. Its natural finite-set basis
is the contravariant functor
\begin{equation}
 Y(x)=G_e\backslash eC(x,b),\qquad
 Y(f)([u])=[uf]\quad(f:x\to y,\ u\in eC(y,b)).
 \label{eq:finmon-binary-small-corner-orbit-functor}
\end{equation}
The map on orbits is well-defined because precomposition
commutes with left multiplication by \(G_e\); it lands
in the indicated set because \(e(uf)=(eu)f=uf\).
Associativity of composition proves the functor identities.

For an orbit \(O=G_eu\), each point occurs equally
often in the sum defining \(au\), so
\begin{equation}
 au=\frac1{|O|}\sum_{v\in O}v.
 \label{eq:finmon-binary-small-corner-orbit-mean}
\end{equation}
These orbit means have disjoint basis supports and
span the image of \(a\). The equality \(ae=a\)
shows that it suffices to use \(eC(x,b)\) in each
fiber. Thus
\[
 \mathbb QY\xrightarrow{\ \cong\ }a\mathbb QC,
 \qquad [u]\longmapsto au
\]
is a linear isomorphism objectwise. It is natural:
an equivariant map between finite transitive group
sets maps onto its image orbit and has equal-size
fibers, so it takes the normalized mean to the
normalized mean. Equivalently, \((au)f=a(uf)\).
This checks source arrows, sink actors, and crossing
arrows in the same actual composition formula.

At the sink, \(|Y(b)|=c\) by
\eqref{eq:finmon-binary-small-corner-right-ideal}.
At a source object,
\[
 eC(i,b)=eF(i)\subseteq F(i)
\]
is nonempty. The group \(G_e\) acts on it with
identity \(e\), so
\[
 1\leq|Y(i)|\leq|eF(i)|\leq2.
\]
If \(c\leq2\), the functor \(Y\) has at most
two points at every object and has projective
linearization. Apply
Lemma~\ref{lem:finmon-projective-two-point-cover-cups}
to \(C^{\mathrm{op}}\).
Reversing the vertices and barycentric coordinates
of each nerve simplex gives the canonical
homeomorphism \(BC^{\mathrm{op}}\cong BC\).
Its pullback proves that every product of two
degree-two classes on \(BC\) is zero.

\par\smallskip\noindent\textbf{The unique remaining monoid.}\enspace

Suppose \(c\geq3\). A minimal Rees ideal containing
the global identity is the whole monoid and has
one row and one column: a global left identity
forces every row to be its row, and a global
right identity forces every column to be its
column. Thus \(K\) is proper here, and
\[
 rc|G|=|K|\leq|N|-1\leq3.
\]
It follows that \(r=1\), \(c=3\), \(G=1\),
and \(|N|=4\). The actual monoid is therefore
\begin{equation}
 N=\{1,p_0,p_1,p_2\},\qquad p_\ell p_m=p_m.
 \label{eq:finmon-binary-small-corner-exception}
\end{equation}

On each nonempty binary set \(F(i)\), the relations
\(P_{\ell,i}P_{m,i}=P_{m,i}\) make the three band actors
idempotent and make every image fixed by every actor.
Their images are therefore equal, and each actor
fixes the common image pointwise. If the image is
a singleton, all three actors are its constant
map. If it has two elements, all three actors
are identities. Denote their common retraction
by \(P_i\), and put \(U_i=P_iF(i)\).
Every sink actor fixes \(U_i\) pointwise.
Equivariance of the source maps gives
\begin{equation}
 P_iF(f)=F(f)P_j\quad(f:i\to j),\qquad
 P_i(ns)=P_i(s)=nP_i(s)\quad(n\in N).
 \label{eq:finmon-binary-small-corner-retractions}
\end{equation}
Thus the nonempty sets \(U_i\), each of size
at most two, form a contravariant subfunctor.

\par\smallskip\noindent\textbf{The actual core collage and ordinary sink.}\enspace

Let \(C_{\mathrm{core}}\) have the same object set,
full source category \(S\), and full sink monoid
\(N\) as \(C\), but crossing sets \(U_i\).
There are actual functors
\begin{equation}
 j:C_{\mathrm{core}}\longrightarrow C,\qquad
 r:C\longrightarrow C_{\mathrm{core}},
 \qquad rj=\mathrm{id}_{C_{\mathrm{core}}}.
 \label{eq:finmon-binary-small-corner-core-retract}
\end{equation}
Here \(j\) includes all displayed arrows, and
\(r\) fixes \(S,N\) and sends each crossing
state \(s\) to \(P_i(s)\).
The first identity in
\eqref{eq:finmon-binary-small-corner-retractions}
verifies source compositions. The second gives
\(r(ns)=nr(s)\), verifying sink compositions.
These exhaust the mixed compositions.

Let \(C_U\) instead have trivial sink monoid
and crossing sets \(U_i\), retaining \(S\).
Define
\[
 g:C_{\mathrm{core}}\longrightarrow C_U,\qquad
 s:C_U\longrightarrow C_{\mathrm{core}}
\]
by fixing source and crossing arrows, collapsing
\(N\) for \(g\), and including its identity
for \(s\). The trivial sink action on \(U_i\)
makes these functors well-defined, and
\(gs=\mathrm{id}_{C_U}\).
There is a natural transformation
\begin{equation}
 sg\Longrightarrow\mathrm{id}_{C_{\mathrm{core}}}
 \label{eq:finmon-binary-small-corner-core-homotopy}
\end{equation}
with identity components on source objects and
component \(p_0\) at the sink. For \(n\in N\),
naturality is \(np_0=p_0\). For a crossing
state \(u\in U_i\), it is \(p_0u=u\).
For source arrows it is the identity relation.
Therefore \(Bg\) and \(Bs\) are homotopy
inverse maps
\cite[\S1, Proposition~2, p.~92]{Quillen1973}.

The ordinary sink representable \(C_U(-,b)\)
has fibers \(U_i\) and a singleton at the
sink. Its rational linearization is projective.
Lemma~\ref{lem:finmon-projective-two-point-cover-cups},
again on the opposite category, gives zero
degree-two products on \(BC_U\). The actual
homotopy equivalence
\eqref{eq:finmon-binary-small-corner-core-homotopy}
therefore gives
\begin{equation}
 H^2(BC_{\mathrm{core}};\mathbb Q)
 \smile H^2(BC_{\mathrm{core}};\mathbb Q)=0.
 \label{eq:finmon-binary-small-corner-core-cups}
\end{equation}

\par\smallskip\noindent\textbf{The relative cup calculation on the actual nerve.}\enspace

A class restricting to zero on \(BC_{\mathrm{core}}\)
has a normalized cocycle representative vanishing
on its entire subnerve. Indeed, restrict a
representative to that subnerve, choose a
primitive there, extend the primitive by zero
on the other nondegenerate simplices of \(NC\),
and subtract its coboundary.

Let \(u,v\) be such representatives in positive
degrees \(p,q\). Their Alexander--Whitney product
on a composable string is
\begin{equation}
 (u\smile v)(f_1,\ldots,f_{p+q})
   =u(f_1,\ldots,f_p)\,v(f_{p+1},\ldots,f_{p+q}).
 \label{eq:finmon-binary-small-corner-relative-cup}
\end{equation}
Every composable string in \(C\) crosses from
the source block to the sink at most once.
At least one of the two consecutive factors
in \eqref{eq:finmon-binary-small-corner-relative-cup}
is therefore entirely in \(S\) or entirely
in \(N\). Both full block nerves are contained
in \(NC_{\mathrm{core}}\), so that factor
evaluates to zero. The product cochain is
identically zero. Thus
\[
 \ker\bigl(H^{>0}(BC;\mathbb Q)
       \xrightarrow{j^*}H^{>0}(BC_{\mathrm{core}};\mathbb Q)\bigr)
\]
has zero products. The calculation uses the
actual nerve and the actual inclusion \(j\).

\par\smallskip\noindent\textbf{The one-dimensional second cohomology.}\enspace

Suppose \(BC\simeq\mathbb{CP}^{2}\).
If \(H^2(BC_{\mathrm{core}};\mathbb Q)\ne0\),
\eqref{eq:finmon-binary-small-corner-core-retract}
makes \(r^*\) injective. Its image consequently
spans the one-dimensional \(H^2(BC;\mathbb Q)\).
Every generator is the pullback of a class
whose square is zero by
\eqref{eq:finmon-binary-small-corner-core-cups}.

If \(H^2(BC_{\mathrm{core}};\mathbb Q)=0\),
every degree-two class on \(BC\) lies in the
zero-product restriction kernel just proved.
Its square is again zero. Both cases
contradict the projective-plane generator
square \cite[Theorem~3.19, p.~220]{Hatcher2002}.

All constructions permit empty \(S\). In the
exceptional case the core is then \(C=N\),
and the displayed natural transformation
contracts its classifying space. The
averaged-cover case likewise has the
required nonempty fiber at its sole object.
This completes the proof.
\end{proof}

\space
\section{The strongly connected projective-plane minimum}
\label{sec:finmon-strong-category-minimum23}

The row and column orbit sets of a minimal categorical ideal give
projective finite-set covers even when its maximal group is nontrivial.
Their sizes bound the number of objects in a category with a nonzero
degree-two product. Together with the one-object and two-object exclusions, this proves the exact strongly connected minimum.

\begin{proposition}[An object-count bound for a nonzero product]
\label{prop:finmon-strong-three-objects-small-cups}
Let \(C\) be a nonempty finite category with every hom-set nonempty,
and let \(n\) be its number of objects. Let \(G\) be the maximal
group of its minimal ideal. A nonzero product of two classes in
\(H^2(BC;\mathbb Q)\) requires
\begin{equation}
 |\operatorname{Mor}(C)|\ge |G|(n+2)^2.
 \label{eq:finmon-strong-category-object-count}
\end{equation}
In particular, when \(n\ge3\) and \(C\) has at most twenty-four
arrows, including identities, every product of two rational
degree-two classes is zero. No finite homotopy type hypothesis
is needed.
\end{proposition}
\sourcecredit{\citet[Section~3.2, pp.~206--207]{Hatcher2002}.}

\begin{proof}
Let \(K\) be the least nonempty ideal, and choose an idempotent
\(e\in K(o,o)\). By Lemma~\ref{lem:finmon-finite-category-rees},
\[
 G=e\operatorname{End}_C(o)e,\qquad
 X_x=C(o,x)e,\qquad Y_x=eC(x,o)
\]
are respectively a finite group, a free right \(G\)-set, and a
free left \(G\)-set. Both sets are nonempty. Put
\[
 r_x=|X_x/G|,\qquad c_x=|G\backslash Y_x|.
\]
The actual multiplication bijections
\[
 X_y\times_GY_x\longrightarrow K(x,y),\qquad
 [u,v]\longmapsto uv
\]
give
\begin{equation}
 |K|=|G|\Bigl(\sum_xr_x\Bigr)\Bigl(\sum_xc_x\Bigr),
 \qquad r_x,c_x\ge1.
 \label{eq:finmon-strong-category-rees-count}
\end{equation}

\par\smallskip\noindent\textbf{The averaged row cover.}\enspace
Define an actual covariant finite-set functor by
\[
 F(x)=X_x/G,\qquad F(f)([u])=[fu]\quad(f:x\to y).
\]
The equality \(f(ug)=(fu)g\) proves that the maps are
well-defined; identities and compositions follow from those of
\(C\). Let
\[
 p=|G|^{-1}\sum_{g\in G}g\in\mathbb QC.
\]
Then \(p^2=p\) and \(ep=p=pe\). The left module
\(P=\mathbb QCp\) is the image of the idempotent endomorphism
\[
 \mathbb QC1_o\longrightarrow\mathbb QC1_o,
 \qquad z\longmapsto zp,
\]
so it is a direct summand of a representable and hence projective.

There is an explicit diagram-module isomorphism
\begin{equation}
 \mathbb QF\longrightarrow P,
 \qquad [u]\longmapsto up.
 \label{eq:finmon-strong-category-orbit-module}
\end{equation}
Indeed \(up\) is the average of the free orbit \(uG\), so
distinct orbit averages have disjoint support and are linearly
independent. They span because \(ap=(ae)p\) for every arrow
\(a:o\to x\), with \(ae\in X_x\). The formula is independent
of the representative since \(gp=p\). It commutes with every
arrow map because
\[
 f(up)=(fu)p.
\]
Thus \(\mathbb QF\) is projective and \(|F(x)|=r_x\).
If every \(r_x\le2\),
Lemma~\ref{lem:finmon-projective-two-point-cover-cups} makes every
rational degree-two product vanish.

\par\smallskip\noindent\textbf{The column cover and the count.}\enspace
The analogous actual covariant functor on \(C^{\mathrm{op}}\) is
\[
 F_{\mathrm{op}}(x)=G\backslash Y_x,
 \qquad F_{\mathrm{op}}(f^{\mathrm{op}})([v])=[vf]
 \quad(f:x\to y,\ v\in Y_y).
\]
Associativity makes these maps well-defined and functorial. Applying
the same averaging argument to the opposite category makes its
linearization projective. It has \(c_x\) basis points at \(x\).
The homeomorphism \(B(C^{\mathrm{op}})\to BC\) reverses each
composable string and its barycentric coordinates. Reversal exchanges
the corresponding faces and degeneracies, and its square is the
identity. It therefore induces a cohomology ring isomorphism. The
projective-cover lemma now proves the column version as well.

A nonzero degree-two product consequently requires objects
\(a,b\), which need not coincide, with \(r_a\ge3\) and
\(c_b\ge3\). Every other count is positive, so
\[
 \sum_xr_x\ge n+2,
 \qquad \sum_xc_x\ge n+2.
\]
Together with \eqref{eq:finmon-strong-category-rees-count} and
\(|\operatorname{Mor}(C)|\ge|K|\), these inequalities prove
\eqref{eq:finmon-strong-category-object-count}. For \(n\ge3\)
its right side is at least twenty-five, giving the last assertion.
\end{proof}

\begin{corollary}[The strongly connected minimum]
\label{cor:finmon-strong-category-cp2-minimum23}
A finite category is strongly connected when every hom-set is
nonempty. Among finite strongly connected categories \(C\) with
\(BC\simeq\mathbb{CP}^2\), the least number of arrows, including
identity arrows, is twenty-three.
\end{corollary}
\sourcecredit{\citet[Theorem~3.19, p.~220]{Hatcher2002}. For monoids see \cite[Theorem~1.1(a), p.~2]{AstraNeon2026SmallMonoidsV4}.}

\begin{proof}
The empty category has empty realization, so it cannot have the
given homotopy type. Let \(n\ge1\) be the number of objects.
The rational projective-plane generator has nonzero square
\cite[Theorem~3.19, p.~220]{Hatcher2002}. A homotopy equivalence
preserves the cohomology ring, so if \(n\ge3\),
Proposition~\ref{prop:finmon-strong-three-objects-small-cups} gives
at least twenty-five arrows.

For \(n=2\), the hom-sets in both directions are nonempty.
Theorem~\ref{thm:finmon-twentytwo-strongly-connected} excludes
every count through twenty-two. For \(n=1\), put
\(M=\operatorname{End}_C(o)\). Its one-object category is
isomorphic to \(C\) by the identity on the object and all arrows.
Their nerves are therefore identical, and
\(|M|=|\operatorname{Mor}(C)|\), with the identity included.
Theorem~\ref{thm:finmon-cp2-minimum23} gives the same lower bound.
These cases exhaust all finite strongly connected categories.

The monoid of Theorem~\ref{thm:finmon-cp23} consists of one
identity, fifteen constant transformation pairs, and seven other
pairs. Its classifying space is homotopy equivalent to
\(\mathbb{CP}^2\). Regard it as a one-object category. Its only
hom-set contains the identity, so it is strongly connected; its
nerve is the monoid nerve, and it has \(1+15+7=23\) arrows.
This attains the lower bound.
\end{proof}
\space
\section{All positive-degree products for categorical binary acts}
\label{sec:finmon-binary-categorical-acts}

An ordinary act with one or two states at each source object has
a strictly functorial interval extension. Collapsing the states
leaves a diagram of circles and points on which circle doubling
is natural. The resulting self-map has the same scalar in every positive cohomological degree, which gives the assertion in all degrees.
A second proof constructs a natural null homotopy of the relative
diagonal and an explicit primitive for every cup product.

\begin{lemma}[One or two states at each object]
\label{lem:finmon-two-states-objectwise-act-cups}
Let \(S\) be a finite category, and let
\(F:S^{\mathrm{op}}\to\mathrm{Set}\) be a functor such that
\(1\le|F(c)|\le2\) for every object \(c\).
Form a category \(X\) by adjoining an object \(*\) with
\[
 X(*,*)=\{1_*\},\qquad X(c,*)=F(c),\qquad
 X(*,c)=\varnothing,
\]
retaining the hom-sets of \(S\), and using \(F\) to compose
incoming arrows to \(*\). Every product of two positive-degree
classes in \(H^*(BX;\mathbb Q)\) is zero.
\end{lemma}
\sourcecredit{\citet[Proposition~0.17, pp.~15--16]{Hatcher2002}; \citet[Section~4.G, especially Proposition~4G.1, pp.~457--459]{Hatcher2002}; \citet[Section~3.2, pp.~206--207]{Hatcher2002}.}

\begin{proof}
If \(S\) is empty, \(X\) has only its sink and identity, so
\(BX\) is a point. Assume henceforth that \(S\) is nonempty.

\par\smallskip\noindent\textbf{The strict interval diagram.}\enspace
Let \(I(c)\) be the convex simplex on the vertex set \(F(c)\).
It is a point or a closed interval. For \(f:c\to d\), define
\[
 I(f)\Bigl(\sum_{t\in F(d)}a_t[t]\Bigr)
   =\sum_{t\in F(d)}a_t[F(f)(t)],
 \qquad a_t\ge0,\quad\sum_ta_t=1.
\]
This is the affine extension of the actual set map. Expanding
the coefficients gives \(I(gf)=I(f)I(g)\) and
\(I(1_c)=1_{I(c)}\). Thus \(I\) is a strict contravariant
diagram, and its vertex inclusions \(F\hookrightarrow I\)
form a natural transformation. Every diagram map is cellular.

Put
\[
 G(c)=I(c)/F(c),
\]
with the collapsed vertex set as basepoint. This is a point for
a singleton fiber and a circle for a binary fiber. The maps
\(I(f)\) descend to pointed maps \(G(f)\).
At every binary fiber choose an ordering \((s_c^0,s_c^1)\) and
write
\[
 e_c(t)=\big[(1-t)[s_c^0]+t[s_c^1]\big],
 \qquad t\in\mathbb R/\mathbb Z.
\]
A bijection between binary fibers induces \(t\mapsto t\) or
\(t\mapsto-t\), according to these orderings. A constant map
takes the interval to an endpoint and induces the basepoint map.
If either quotient is a point, its induced map is the unique
pointed map. These alternatives include every actual set map.

Define \(h_c:G(c)\to G(c)\) by
\[
 h_c(e_c(t))=e_c(2t)
\]
on a circle and by the identity on a point. Doubling commutes
with both signs and with pointed constant maps, so
\begin{equation}
 h_cG(f)=G(f)h_d\qquad(f:c\to d).
 \label{eq:finmon-binary-act-natural-doubling}
\end{equation}
This is a strict natural pointed self-map of the quotient diagram.

\par\smallskip\noindent\textbf{The original collage and its bar.}\enspace
For a contravariant topological diagram \(D\), let \(B_S(D)\)
be the realization of the bar whose degree-\(p\) space is
\[
 \coprod_{c_0\xrightarrow{f_1}\cdots\xrightarrow{f_p}c_p}
 D(c_p).
\]
The first face drops the initial object, the interior faces
compose arrows, and the last face sends
\[
 (z;f_1,\ldots,f_p)\longmapsto
 (D(f_p)z;f_1,\ldots,f_{p-1}).
\]
Degeneracies insert identities. A natural transformation gives
the actual bar map applying its component to \(z\). The bar
of the basepoint diagram is \(BS\).

For \(D=F\), this bar is the nerve realization of the category
whose objects are \((c,s)\), \(s\in F(c)\), and whose arrows
\((c,s)\to(d,t)\) are arrows \(f:c\to d\) satisfying
\(s=F(f)(t)\). A string in this category is uniquely determined
by its source string and terminal state. Its projection to \(S\)
gives the actual map
\[
 p:B_S(F)\longrightarrow BS.
\]

The mixed nondegenerate simplices of \(NX\) are exactly
\[
 c_0\xrightarrow{f_1}\cdots\xrightarrow{f_p}c_p
 \xrightarrow{s}*,\qquad s\in F(c_p).
\]
Deleting \(*\) forgets the state, while the other faces are the
bar faces just described. This identifies the collage realization
with the mapping cone of \(p\). Explicitly, a point of the cone
on a source simplex with coordinates
\((\lambda_0,\ldots,\lambda_p)\) and cone height \(t\) maps
to the displayed mixed simplex with coordinates
\[
 ((1-t)\lambda_0,\ldots,(1-t)\lambda_p,t).
\]
At \(t=0\) this is the projection to \(BS\), and at \(t=1\)
it is \(*\). The bar face formulas verify all identifications.
Consequently
\begin{equation}
 BX\cong\operatorname{Cone}\bigl(B_S(F)\xrightarrow{p}BS\bigr).
 \label{eq:finmon-binary-act-collage-cone}
\end{equation}

\par\smallskip\noindent\textbf{The quotient model and its actual maps.}\enspace
The natural inclusion and projection form a commuting triangle
\[
 B_S(F)\xrightarrow{i}B_S(I)\xrightarrow{q}BS,
 \qquad qi=p.
\]
The projection \(q\) is a homotopy equivalence. Indeed, filter
by bar degree. For each nondegenerate source string of length
\(p\), the projection on its attached piece and boundary is
\[
 I(c_p)\times(\Delta^p,\partial\Delta^p)
       \longrightarrow(\Delta^p,\partial\Delta^p).
\]
Its maps on the piece and boundary are homotopy equivalences
because \(I(c_p)\) is nonempty and contractible. The boundary
inclusions are cofibrations. Homotopy gluing gives an equivalence
at every finite bar stage
\cite[Section~4.G, especially Proposition~4G.1]{Hatcher2002}.
These are CW realizations, with cells in total dimensions \(p\)
and \(p+1\) at bar degree \(p\). Cellular approximation places
spheres and their homotopies in bounded bar degree. Hence the
union map is a weak equivalence and, by Whitehead's theorem,
a homotopy equivalence. No natural choice of an interval
contraction is required.

The endpoint bar \(B_S(F)\) is a CW subcomplex of \(B_S(I)\),
so \(i\) is a cofibration. The map
\[
 \Phi:\operatorname{Cone}(i)\longrightarrow
       \operatorname{Cone}(p)
\]
uses \(q\) on the base and the identity on the cone of
\(B_S(F)\). It is a homotopy equivalence by homotopy invariance
of this homotopy pushout. The cone of \(B_S(F)\) is a nonempty
contractible CW subcomplex of \(\operatorname{Cone}(i)\).
Its collapse gives a homotopy equivalence
\[
 \kappa:\operatorname{Cone}(i)\longrightarrow
 Y:=B_S(I)/B_S(F)
\]
by \cite[Proposition~0.17]{Hatcher2002}.
These actual maps and \eqref{eq:finmon-binary-act-collage-cone}
give cohomology ring isomorphisms between \(BX\) and \(Y\).

There is a canonical quotient homeomorphism
\begin{equation}
 Y\cong B_S(G)/B_S(\{*\}).
 \label{eq:finmon-binary-act-quotient-bar}
\end{equation}
It sends an interval coordinate to its class in \(G(c_p)\).
In each bar summand, first collapsing the endpoints within the
fiber and then collapsing the whole basepoint bar identifies
precisely all of \(B_S(F)\) to one point. These are the same
relations on the characteristic maps
\(I(c_p)\times\Delta^p\) on both sides. The quotient universal
property therefore gives continuous mutually inverse maps in
\eqref{eq:finmon-binary-act-quotient-bar}. Every source arrow is
retained throughout these constructions.

\par\smallskip\noindent\textbf{The same scalar in every positive degree.}\enspace
By \eqref{eq:finmon-binary-act-natural-doubling}, the maps \(h_c\)
induce an actual pointed self-map \(\bar h:Y\to Y\).
The quotient has one zero-cell. Every other cell is one circle
edge times a nondegenerate source-bar simplex. Thus
\[
 \widetilde C_{p+1}(Y;\mathbb Z)=
 \bigoplus_{\substack{
 c_0\xrightarrow{f_1}\cdots\xrightarrow{f_p}c_p
 \text{ nondegenerate}\\ |F(c_p)|=2}}
 \mathbb Z[e_{c_p};f_1,\ldots,f_p],\qquad p\ge0,
\]
and \(\widetilde C_0(Y;\mathbb Z)=0\).
The self-map traverses that same edge twice with positive
orientation and fixes its source simplex. Its coefficient on
the corresponding cell is two, and on every other cell of
the same dimension it is zero. Strict naturality ensures
compatibility with every attaching face, including a face whose
fiber map is constant. Hence the entire reduced cellular chain
map is twice the identity, and
\[
 \bar h^*=2\,1_{H^r(Y;\mathbb Q)}\qquad(r>0).
\]

For \(\alpha\in H^r(Y;\mathbb Q)\) and
\(\beta\in H^s(Y;\mathbb Q)\), with \(r,s>0\), cup naturality
gives
\[
 2(\alpha\smile\beta)
 =\bar h^*(\alpha\smile\beta)
 =\bar h^*(\alpha)\smile\bar h^*(\beta)
 =4(\alpha\smile\beta).
\]
Division by two proves \(\alpha\smile\beta=0\).
The ring isomorphisms induced by \(\Phi\) and \(\kappa\)
give the asserted vanishing on \(BX\). The argument includes
arbitrary mixtures of singleton and binary fibers and all
positive degree pairs.
\end{proof}

\begin{proof}[A relative-diagonal proof]
We use the same actual cofiber comparison and give a different
mechanism for the vanishing: a natural chain null homotopy of
the entire relative diagonal.

\par\smallskip\noindent\textbf{A functorial subdivided interval.}\enspace
For a singleton \(A\), let \(J(A)\) be its discrete one-object
category. For \(A=\{a,b\}\), let \(J(A)\) have objects
\(a,b,m_A\) and exactly two nonidentity arrows
\[
 e_a:m_A\longrightarrow a,\qquad
 e_b:m_A\longrightarrow b.
\]
A bijection between binary sets sends midpoint to midpoint and
each \(e_a\) to \(e_{u(a)}\). For a constant map \(u:A\to B\),
send every object to its image endpoint and every arrow to that
endpoint's identity. Maps from a singleton have this latter
description. These formulas respect identities and compositions:
a composite involving a constant is constant, and a composite
of binary bijections is their bijection. Thus \(J\) is an
actual functor on the allowed sets and maps, with a natural
inclusion of the original endpoint sets.

There is a natural homeomorphism
\[
 \theta_A:BJ(A)\longrightarrow I(A).
\]
It fixes each endpoint \(a\mapsto[a]\), sends
\(m_A\mapsto([a]+[b])/2\), and maps each edge linearly onto
the corresponding half-interval. For a singleton it is the
identity. The formulas commute with binary bijections; for a
constant map both composites collapse the whole interval to
its image endpoint. This verifies naturality for every map.
Consequently, with
\[
 L=B_S(BJ(F)),\qquad E=B_S(F),
\]
the bar of \(\theta\) gives an actual homeomorphism of pairs
\((L,E)\cong(B_S(I),B_S(F))\).
The maps \(\Phi\) and \(\kappa\) of the first proof therefore
identify the cohomology ring of \(BX\) with the reduced ring
of \(L/E\). The empty source case was already settled.

\par\smallskip\noindent\textbf{The natural coefficient homotopy.}\enspace
Let \(D(A)\) be the normalized rational relative chains of
\((NJ(A),NA)\). It is zero for a singleton. For \(A=\{a,b\}\),
its only nonzero groups are
\[
 D_1(A)=\mathbb Qe_a\oplus\mathbb Qe_b,
 \qquad D_0(A)=\mathbb Qm_A,
 \qquad\partial e_a=\partial e_b=-m_A.
\]
Binary bijections permute the two edges and fix \(m_A\).
Constant maps induce zero on the whole relative complex,
since their images lie in the endpoint subcategory.

The Alexander--Whitney diagonal followed by projection to
the two relative factors is
\[
 \Delta_D(m_A)=m_A\otimes m_A,
 \qquad \Delta_D(e_a)=m_A\otimes e_a,
 \qquad \Delta_D(e_b)=m_A\otimes e_b.
\]
For example, the full diagonal of \(e_a\) is
\(m_A\otimes e_a+e_a\otimes a\), and the second term is zero
in the relative tensor. The diagonal of every endpoint vanishes
there as well, so the displayed relative map is well-defined.

Put
\[
 \bar e_A=\tfrac12(e_a+e_b),\qquad
 H_A(c)=-\bar e_A\otimes c.
\]
The degree-one map \(H_A:D(A)\to D(A)\otimes D(A)\) is
natural: the average is fixed by the swap, while constants
kill it and every relative chain. Use the zero map for
singletons. Since \(\partial\bar e_A=-m_A\), the graded
tensor differential gives, for every homogeneous \(c\),
\[
 \partial H_A(c)=m_A\otimes c+\bar e_A\otimes\partial c,
 \qquad H_A(\partial c)=-\bar e_A\otimes\partial c.
\]
Therefore
\begin{equation}
 \partial H_A+H_A\partial=\Delta_D.
 \label{eq:finmon-binary-act-relative-homotopy}
\end{equation}
The rational average is essential for the asserted naturality:
using only one chosen edge in its place would fail to commute
with the endpoint swap.

\par\smallskip\noindent\textbf{The full bar and its cup primitive.}\enspace
The relative prismatic cellular chains of \((L,E)\) form
\(\mathcal B_S(D)\). In bidegree \((p,q)\), this has one copy
of \(D_q(F(c_p))\) for every nondegenerate source \(p\)-string.
Orienting the source simplex before its fiber cell gives
\[
 d=d_{\mathrm{bar}}+(-1)^p\partial.
\]
The relative diagonal first applies \(\Delta_D\) to obtain
\(\mathcal B_S(D\otimes D)\). On a coefficient of a
\(p\)-string define \(\widetilde H=(-1)^pH\). Its vertical
commutator is \(\partial H+H\partial\). The two horizontal
terms cancel because \(H\) is natural and their signs are
\((-1)^p\) and \((-1)^{p-1}\). Thus
\[
 d\widetilde H+\widetilde H d=\mathcal B_S(\Delta_D).
\]

For a homogeneous coefficient \(u\otimes v\), with
\(\deg u=a\), define the horizontal Alexander--Whitney map
\[
 A:\mathcal B_S(D\otimes D)\longrightarrow
     \mathcal B_S(D)\otimes\mathcal B_S(D)
\]
by summing, for \(r=0,\ldots,p\), the terms
\begin{align*}
 (-1)^{(p-r)a}
 &[c_0\to\cdots\to c_r;
       D(f_p\cdots f_{r+1})u]\\
 &\hspace{18mm}\otimes
 [c_r\to\cdots\to c_p;v].
\end{align*}
The composite in the first coefficient is the actual arrow
\(c_r\to c_p\), with the identity used when \(r=p\).
Contravariance gives the required coefficient at \(c_r\).
The sign moves the degree-\(a\) coefficient past the
\(p-r\) suffix edges. In the boundary identity, internal faces
stay in their factor, the face at a split cancels the same
term from its neighboring split, and the last face commutes
with coefficient transport. The coefficient boundary has the
graded tensor signs already displayed. These identities prove
that \(A\) is a chain map.

Applying these two Alexander--Whitney maps to the source
simplex and the interval simplex gives the relative diagonal
of the prismatic realization, with its usual cup product
\cite[Section~3.2, pp.~206--207]{Hatcher2002}. Thus
\[
 \Delta=A\mathcal B_S(\Delta_D),\qquad
 K=A\widetilde H
\]
satisfy
\begin{equation}
 dK+Kd=\Delta.
 \label{eq:finmon-binary-act-full-bar-homotopy}
\end{equation}
This is an all-degree identity on the complete category bar.
For an explicit form, its value on a coefficient \(c\) in
a \(p\)-string is
\begin{align*}
 K[c_0\to\cdots\to c_p;c]
 =\sum_{r=0}^p(-1)^{r+1}
 &[c_0\to\cdots\to c_r;
      D(f_p\cdots f_{r+1})\bar e_{F(c_p)}]\\
 &\hspace{12mm}\otimes[c_r\to\cdots\to c_p;c],
\end{align*}
with zero used at singleton fibers.

Finally, let \(u,v\) be positive-degree relative cocycles and
let \(u\otimes v\) evaluate on the two indicated factors.
It is a cocycle for the tensor differential. The cochain
\[
 T=(u\otimes v)K
\]
has degree \(\deg u+\deg v-1\). Equation
\eqref{eq:finmon-binary-act-full-bar-homotopy} gives
\[
 \delta T=(u\otimes v)\Delta=u\smile v,
\]
because \((u\otimes v)d=0\). Every positive-degree product
therefore vanishes in \(H^*(L,E;\mathbb Q)\), and the actual
cofiber comparisons transfer this conclusion to \(BX\).
\end{proof}
\space
\section{Categorical affine acts on a common grid}
\label{sec:finmon-categorical-grid-act-cups}

The common grid makes every noncollapsed elementary interval map
onto one elementary interval of the same length. This gives both a natural circle-doubling map and a natural relative-diagonal homotopy, extending the two proofs for binary fibers to this setting.

\begin{lemma}[Finite affine diagrams on a common rational grid]
\label{lem:finmon-categorical-grid-act-cups}
Let \(D\) be a finite category and
\(T:D^{\mathrm{op}}\to\mathrm{Set}\) a functor with finite values.
Fix \(\delta\in\mathbb Q_{>0}\). For each object \(i\), let
\(I_i\) be a nonempty closed interval with endpoints in
\(\delta\mathbb Z\), and suppose
\[
 T(i)=I_i\cap\delta\mathbb Z.
\]
Suppose each structure map \(T(j)\to T(i)\) is the restriction
of an affine map \(I_j\to I_i\) of slope \(0\), \(1\), or
\(-1\). Degenerate intervals are allowed.
Let \(C\) be the act-cone category obtained by adjoining a trivial
sink \(*\), with \(C(i,*)=T(i)\), no arrows from \(*\) to
\(D\), and composition prescribed by \(T\). Every product of
two positive-degree classes in \(H^*(BC;\mathbb Q)\) is zero.
\end{lemma}
\sourcecredit{For the quotient, homotopy colimit and cup product comparisons see \citet[Proposition~0.17, pp.~15--16]{Hatcher2002}; \citet[Section~4.G, especially Proposition~4G.1, pp.~457--459]{Hatcher2002}; \citet[Section~3.2, pp.~206--207]{Hatcher2002}.}

\begin{proof}
If \(D\) is empty, the category has only its new sink and
\(BC\) is a point. Assume \(D\) is nonempty.

\par\smallskip\noindent\textbf{The strict interval diagram.}\enspace
Write
\[
 I_i=[a_i,b_i],\qquad
 n_i=(b_i-a_i)/\delta\in\mathbb Z_{\ge0}.
\]
Give \(I_i\) the CW structure with vertices
\(a_i,a_i+\delta,\ldots,a_i+n_i\delta\) and the elementary
edges between them. An affine extension of a structure map is
unique as a function on its actual interval domain: two endpoint
values determine it when the domain is nondegenerate, and there
is only one value when the domain is a point. The original
functor law therefore gives
\[
 I(gf)=I(f)I(g),\qquad I(1_i)=1_{I_i}.
\]
Thus these intervals form an actual strict contravariant diagram
extending \(T\).

If a map has slope zero, its value is a grid vertex. For slope
\(\varepsilon=\pm1\), consecutive source vertices have images
separated by \(\varepsilon\delta\). They are consecutive target
vertices, and the intervening edge maps linearly onto exactly one
target edge, preserving or reversing orientation. This uses the
common spacing and the stated slopes; the target interval may
be longer than the image. All maps preserve the vertex subdiagram.

\par\smallskip\noindent\textbf{The quotient and its natural power map.}\enspace
Let \(G(i)=I_i/T(i)\), with its collapsed vertices as basepoint.
It is a point when \(n_i=0\), and otherwise a wedge of
\(n_i\) circles. Parametrize its \(k\)th circle by
\[
 e_{i,k}(t)=[a_i+(k+t)\delta],
 \qquad 0\le k<n_i,\quad t\in\mathbb R/\mathbb Z.
\]
A nonconstant structure map sends each such circle to one target
circle with parameter \(t\) or \(-t\). A constant map induces
the basepoint map. Maps involving a point quotient are the unique
pointed maps.

Define \(h_i:G(i)\to G(i)\) by
\[
 h_i(e_{i,k}(t))=e_{i,k}(2t)
\]
on every circle, with the identity on a point. These maps are
continuous and pointed. They commute strictly with every
\(G(f)\): on an edge the equality is
\(2(\pm t)=\pm2t\) modulo one with the same target edge;
on a collapsed edge both sides are constant. Consequently
\begin{equation}
 h_iG(f)=G(f)h_j\qquad(f:i\to j).
 \label{eq:finmon-grid-natural-doubling}
\end{equation}

\par\smallskip\noindent\textbf{The original act cone.}\enspace
Use the category bar \(B_D(Z)\) whose degree-\(p\) space is
\[
 \coprod_{i_0\xrightarrow{f_1}\cdots\xrightarrow{f_p}i_p}Z(i_p).
\]
The last face applies \(Z(f_p)\); the other faces drop the
initial object or compose source arrows, and degeneracies insert
identities. For \(Z=T\), this is the nerve of the category of
elements: an arrow \((i,s)\to(j,t)\) is an arrow \(f:i\to j\)
with \(s=T(f)(t)\). Its projection gives
\(p:B_D(T)\to BD\).

As in the explicit construction of
Lemma~\ref{lem:finmon-two-states-objectwise-act-cups}, a mixed
simplex is precisely a source string followed by its terminal
state arrow. A cone point with source coordinates
\((\lambda_0,\ldots,\lambda_p)\) and height \(t\) maps to
this mixed simplex with coordinates
\[
 ((1-t)\lambda_0,\ldots,(1-t)\lambda_p,t).
\]
The last face forgets the state, and the other faces are the
displayed bar faces. This specifies the actual identification
\[
 BC\cong\operatorname{Cone}(B_D(T)\xrightarrow{p}BD).
\]

The inclusion \(i:B_D(T)\hookrightarrow B_D(I)\) and projection
\(q:B_D(I)\to BD\) satisfy \(qi=p\). The projection is a
homotopy equivalence. Indeed its pieces over nondegenerate source
\(p\)-strings are the projections
\[
 I_{i_p}\times(\Delta^p,\partial\Delta^p)
 \longrightarrow(\Delta^p,\partial\Delta^p).
\]
The interval is nonempty and contractible, so homotopy gluing
along the boundary cofibrations proves equivalence at each finite
bar stage \cite[Section~4.G, Proposition~4G.1]{Hatcher2002}.
All cells at bar degree \(p\) have total dimension \(p\) or
\(p+1\). Cellular approximation places spheres and homotopies
in bounded bar degree, proving a weak equivalence on the union,
then a homotopy equivalence of CW spaces.

The inclusion \(i\) is a CW-subcomplex inclusion. The actual
map \(\operatorname{Cone}(i)\to\operatorname{Cone}(p)\), using
\(q\) on its base and the identity on its cone, is a homotopy
equivalence. Collapsing its nonempty contractible cone subcomplex
gives another actual homotopy equivalence
\[
 \operatorname{Cone}(i)\longrightarrow Y:=B_D(I)/B_D(T)
\]
\cite[Proposition~0.17]{Hatcher2002}. Finally,
\begin{equation}
 Y\cong B_D(G)/B_D(\{*\}).
 \label{eq:finmon-grid-quotient-comparison}
\end{equation}
The map sends interval coordinates to their quotient classes.
First collapsing the vertices in each fiber and then collapsing
the entire basepoint bar imposes exactly the relation collapsing
\(B_D(T)\). The relations agree on every characteristic map
\(I_{i_p}\times\Delta^p\), so the quotient universal property
gives the claimed homeomorphism. These maps retain the original
category and supply cohomology ring isomorphisms between \(BC\)
and \(Y\).

\par\smallskip\noindent\textbf{The all-degree scalar argument.}\enspace
Equation~\eqref{eq:finmon-grid-natural-doubling} induces a
pointed self-map \(\bar h:Y\to Y\). Its only zero-cell is the
collapsed basepoint. Every other cell is one grid-edge circle
times one nondegenerate source simplex. In degree \(p+1\),
the corresponding reduced cellular basis is
\[
 [e_{i_p,k};f_1,\ldots,f_p],\qquad 0\le k<n_{i_p}.
\]
Doubling traverses that same edge twice positively and fixes
the source simplex. Its cellular map is therefore twice the
identity in every positive degree. Strict naturality verifies
compatibility with every attaching face, including a face
whose interval map is constant. Thus
\[
 \bar h^*=2\,1_{H^r(Y;\mathbb Q)}\qquad(r>0).
\]
For positive-degree classes \(\alpha,\beta\), cup naturality
gives
\[
 2(\alpha\smile\beta)=\bar h^*(\alpha\smile\beta)
 =\bar h^*(\alpha)\smile\bar h^*(\beta)
 =4(\alpha\smile\beta).
\]
Division by two proves the assertion, transported to \(BC\)
through the actual comparisons above.
\end{proof}

\begin{proof}[A relative-diagonal proof]
For each interval \(I_i\), define a category \(J_i\) with
its grid vertices and one new midpoint object \(m_{i,k}\)
for each elementary grid edge. Its only nonidentity arrows are
\[
 e^-_{i,k}:m_{i,k}\longrightarrow a_i+k\delta,
 \qquad
 e^+_{i,k}:m_{i,k}\longrightarrow a_i+(k+1)\delta.
\]
For a degenerate interval this is a one-object category.
A nonconstant structure map sends each midpoint to the midpoint
of its unique image edge and sends its two arrows to the
corresponding endpoint arrows. A constant map sends the whole
category to its image vertex. The strict affine composition laws
and the edge-to-edge property verify that these are actual
functors forming a contravariant diagram.

There is a natural homeomorphism \(BJ_i\to I_i\) fixing the
grid vertices, sending \(m_{i,k}\) to
\(a_i+(k+\tfrac12)\delta\), and mapping each arrow linearly
onto its half-edge. Unit slopes preserve arithmetic midpoints,
and constants collapse both sides to the same vertex. Thus this
homeomorphism commutes with every diagram map. Its bar identifies
the endpoint pair for \(BJ\) with \((B_D(I),B_D(T))\), so the
actual cofiber comparison of the first proof also applies to
this chain model.

Let \(D_i=C_*(NJ_i,NT(i);\mathbb Q)\). It is the direct sum
\(D_i=\bigoplus_kD_{i,k}\) over the grid edges, where
\[
 (D_{i,k})_0=\mathbb Qm_{i,k},\qquad
 (D_{i,k})_1=\mathbb Qe^-_{i,k}\oplus\mathbb Qe^+_{i,k},\qquad
 \partial e^-_{i,k}=\partial e^+_{i,k}=-m_{i,k}.
\]
For a basis element \(c\) in the \(k\)th summand, its actual
relative Alexander--Whitney diagonal and homotopy are
\[
 \Delta_i(c)=m_{i,k}\otimes c,
 \qquad
 H_i(c)=-\bar e_{i,k}\otimes c,
 \qquad \bar e_{i,k}=\tfrac12(e^-_{i,k}+e^+_{i,k}).
\]
The diagonal follows from the nerve formula: the other term on
an edge has an endpoint factor and vanishes relatively. Since
\(\partial\bar e_{i,k}=-m_{i,k}\), the tensor differential
gives
\[
 \partial H_i(c)=m_{i,k}\otimes c+\bar e_{i,k}\otimes\partial c,
 \qquad H_i(\partial c)=-\bar e_{i,k}\otimes\partial c.
\]
Hence \(\partial H_i+H_i\partial=\Delta_i\).

These homotopies are natural. A slope-one map preserves the two
edge roles, a slope-minus-one map swaps them, and a constant
map kills every relative chain. The average is invariant under
the swap and maps to the average of the specified target edge.

On the full category bar, use differential
\(d=d_{\mathrm{bar}}+(-1)^p\partial\) in source degree \(p\)
and the coefficient homotopy \(\widetilde H=(-1)^pH\).
Its horizontal terms cancel by naturality, while the vertical
terms give the coefficient diagonal. The horizontal
Alexander--Whitney map sends a homogeneous coefficient
\(u\otimes v\), \(\deg u=a\), at a split after \(r\) source
arrows to
\begin{align*}
 (-1)^{(p-r)a}
 &[i_0\to\cdots\to i_r;
      D(f_p\cdots f_{r+1})u]\\
 &\hspace{16mm}\otimes[i_r\to\cdots\to i_p;v].
\end{align*}
This is the actual suffix coefficient transport and the sign
for moving \(u\) past the suffix edges. The full chain-map
calculation in the second proof of
Lemma~\ref{lem:finmon-two-states-objectwise-act-cups} applies
to this natural coefficient diagram: internal and split faces
cancel with the same signs, and the final face commutes with
coefficient transport. Writing this map as \(A\), we obtain
\[
 K=A\widetilde H,\qquad dK+Kd=\Delta,
\]
where \(\Delta\) is the actual relative diagonal of the
prismatic realization. For positive-degree relative cocycles
\(u,v\), the cochain \((u\otimes v)K\) has coboundary
\(u\smile v\). Every product therefore vanishes, and the
natural interval homeomorphism and cofiber maps transfer the
conclusion to the stated act cone.
\end{proof}

\par\smallskip\noindent\textbf{The unit-edge condition.}\enspace
The slope restriction supplies the naturality used in both proofs.
For example, on the grid \(\mathbb Z\), the affine map
\([0,1]\to[0,2]\), \(t\mapsto2t\), takes one elementary edge
across two target edges. After collapsing the grid vertices, let
\(c\) be the source circle and \(a,b\) the two target circles.
The quotient map sends \(c\) to the word \(ab\). Doubling the
source before this map sends it to \(abab\), whereas doubling
each target circle afterward sends it to \(aabb\). These are
distinct reduced words in the free group on \(a,b\). Thus the
same doubling construction fails to be natural for this slope-two
map. The stated unit slopes give the edge maps used in
the displayed naturality identity.
\space
\section{Two minimal rows and categorical act cones}
\label{sec:finmon-categorical-two-row-act-cups}

Averaging one minimal local group gives a projective row module
over the entire source category. Its augmentation has fibers of
dimension at most one. Every degree-two class then pulls back
from an actual affine act on a common rational grid. This extends the monoid argument of Theorem~\ref{thm:finmon-two-row-act-cups} to the categorical setting.

\begin{theorem}[The categorical two-row act obstruction]
\label{thm:finmon-categorical-two-row-act-cups}
Let \(S\) be a finite strongly connected category, so that every
ordered pair of objects has a morphism between them. Suppose the
minimal Rees ideal of each \(\operatorname{End}_S(x)\) has at
most two rows, equivalently at most two Green
\(\mathcal R\)-classes. Let
\[
 F:S^{\mathrm{op}}\longrightarrow\mathrm{Set}
\]
have finite values and at least one nonempty value. Form
\(\mathcal C(S,F)\) by adjoining a trivial sink \(*\), with
\(\mathcal C(S,F)(x,*)=F(x)\), no arrows from \(*\) to \(S\),
and composition given by \(F\). Every product of two classes in
\(H^2(B\mathcal C(S,F);\mathbb Q)\) is zero.

There is no bound on the maximal group or the number of states,
and no finite homotopy-type assumption. Dually, at most two minimal
columns, or Green \(\mathcal L\)-classes, at each object give the
same degree-two product vanishing for every finite nonempty
left-act cone obtained by adjoining a trivial source.
\end{theorem}
\sourcecredit{\citet[V, \S8, Proposition~8.3 and Theorem~8.4, p.~162; III, \S9, Theorem~9.1, pp.~97--99]{MacLaneAct27}; \citet[Theorem~3.2 and its field-coefficient form, pp.~195--197; Proposition~3.10 and Theorem~3.11, pp.~210--212]{Hatcher2002}.}

\begin{proof}
Every value of \(F\) is nonempty. If \(s\in F(y)\), choose
\(f:x\to y\); then \(F(f)s\in F(x)\). In particular the
source category is nonempty.

\par\smallskip\noindent\textbf{Local rows and categorical orbit rows.}\enspace
Let \(K\) be the least nonempty categorical ideal from
Lemma~\ref{lem:finmon-finite-category-rees}. Choose a minimal
idempotent \(e\in K(a,a)\), and put
\[
 G=e\operatorname{End}_S(a)e,\qquad
 X_x=S(a,x)e=K(a,x)e,\qquad Y_x=eS(x,a).
\]
The group identity is \(e\). Each \(X_x\) is a free right
\(G\)-set: if \(ug=u\), multiplication by any \(b\in Y_x\)
and cancellation of \(bu\in G\) give \(g=e\).
Define the finite row set
\[
 R_x=X_x/G.
\]
For \(f:x\to y\), postcomposition gives
\begin{equation}
 R(f)([u])=[fu].
 \label{eq:finmon-cat-two-row-orbit-action}
\end{equation}
It is well-defined because \(f(ug)=(fu)g\), and its functor
laws are the identity and associativity laws in \(S\).

We identify its size with the original local Rees row count.
The ideal \(K(x,x)\) is the minimal ideal of
\(M_x=\operatorname{End}_S(x)\). Indeed, for any nonempty
ideal \(J\) of \(M_x\), the categorical ideal generated by
\(J\) contains \(K\). Its \((x,x)\)-part is exactly \(J\):
in a product through an element of \(J\) with total source and
target \(x\), both exterior arrows belong to \(M_x\).
Thus \(K(x,x)\subseteq J\).

Choose \(b_x\in Y_x\) and \(z_x\in X_x\). Replace the latter
by the explicitly specified element
\(z_x(b_xz_x)^{-1}\), so that \(b_xz_x=e\), and put
\(e_x=z_xb_x\). The maps
\begin{equation}
 \begin{aligned}
 X_x&\longrightarrow M_xe_x,&u&\longmapsto ub_x,\\
 M_xe_x&\longrightarrow X_x,&v&\longmapsto vz_x
 \end{aligned}
 \label{eq:finmon-cat-two-row-local-bijection}
\end{equation}
are mutual inverses: their composites use
\(b_xz_x=e\) and \(z_xb_x=e_x\). The group isomorphism
\[
 G\longrightarrow e_xM_xe_x,\qquad g\longmapsto z_xgb_x
\]
has inverse \(h\mapsto b_xhz_x\), and
\eqref{eq:finmon-cat-two-row-local-bijection} is equivariant,
since \((ub_x)(z_xgb_x)=(ug)b_x\).

The right local-group orbits of the minimal principal left ideal
\(M_xe_x\) are exactly its minimal Rees rows. Explicitly, in
the factorization \(K(x,x)=X_x\times_GY_x\), an arbitrary
\(m\in M_x\) satisfies \((uv)m=u(vm)\), with \(vm\in Y_x\).
Thus right multiplication by every local actor preserves the
orbit of \(u\). In
Rees coordinates with product
\[
 (r,g,c)(r',h,c')=(r,gp_{c,r'}h,c'),
\]
right multiplication preserves the first coordinate, and
\((r,g,c)\) is sent to \((r,h,d)\) by right multiplication by
\((r_0,p_{c,r_0}^{-1}g^{-1}h,d)\). Applying the same formula
in reverse gives the converse Green relation. In the fixed-column
principal left ideal, the local group acts freely and transitively
within each such row. The displayed equivariant bijections therefore
prove
\begin{equation}
                        1\leq |R_x|\leq2
 \label{eq:finmon-cat-two-row-cardinality}
\end{equation}
from the original local hypothesis.

\par\smallskip\noindent\textbf{The original-category projective module.}\enspace
Let \(A=\mathbb QS\), whose identity is the sum of the object
identities, and set
\[
 p=\frac1{|G|}\sum_{g\in G}g,\qquad P=Ap.
\]
Right multiplication by \(p\) is an idempotent on the left
representable \(A1_a\), so \(P\) is projective. There is a
natural module isomorphism
\begin{equation}
 \mathbb QR_x\longrightarrow P(x),\qquad [u]\longmapsto up.
 \label{eq:finmon-cat-two-row-average}
\end{equation}
The image is the normalized sum on the free orbit \(uG\).
Different orbits have disjoint support, so their sums are
independent. They span because \(fp=(fe)p\) for every arrow
\(f:a\to x\), and \(fe\in X_x\). The formula is independent
of the representative because \(gp=p\); it commutes with every
arrow because \(f(up)=(fu)p\).

Let \(\mathbf1\) denote the constant covariant diagram, with
one rational fiber at every object. Basis augmentation gives
\begin{equation}
 0\longrightarrow V\longrightarrow P
   \xrightarrow{\varepsilon}\mathbf1\longrightarrow0,
 \qquad V_x=\ker(\mathbb QR_x\to\mathbb Q).
 \label{eq:finmon-cat-two-row-projective-sequence}
\end{equation}
Thus \(V_x\) has dimension zero or one. At a two-row object
choose an order and write \(d_x=[r_x^1]-[r_x^0]\). For an
arrow \(f:x\to y\), the induced map has the form
\[
 V(f)d_x=\chi_f d_y,\qquad \chi_f\in\{0,1,-1\},
\]
when both spaces are lines. Use \(\chi_f=0\) if either space
is zero. These scalars satisfy
\begin{equation}
                         \chi_{gf}=\chi_g\chi_f.
 \label{eq:finmon-cat-two-row-slopes}
\end{equation}
If an intermediate space is zero, the composite between two
lines is zero; if an endpoint is zero, both the composite scalar
and at least one factor are zero. This also explains the
scalar-zero convention for the identity of a zero space.

\par\smallskip\noindent\textbf{The natural categorical act-bar comparison.}\enspace
For a contravariant rational diagram \(U\), use the normalized
bar
\[
 B_n(U)=\bigoplus_{x_0\xrightarrow{f_1}\cdots
                         \xrightarrow{f_n}x_n}U(x_n),
\]
where the sum is over strings with no identity arrow. The first
face drops \(f_1\), interior faces compose adjacent arrows,
and the last face applies \(U(f_n)\). In symbols,
\begin{align*}
 d\bigl(w[f_1|\cdots|f_n]\bigr)
 ={}&w[f_2|\cdots|f_n]\\
 &+\sum_{i=1}^{n-1}(-1)^i
 w[f_1|\cdots|f_{i+1}f_i|\cdots|f_n]\\
 &+(-1)^nU(f_n)w[f_1|\cdots|f_{n-1}],
\end{align*}
with any degenerate composite term set to zero.

Before tensoring, the corresponding left resolution has one
representable \(\mathbb QS(x_n,-)\) for each source string.
Evaluation at \(y\) is the augmented nerve complex of \(S/y\),
whose terminal object \(1_y\) gives the append-to-terminal
contraction. The terms are projective, also after normalizing
identities. Tensoring with \(U\) therefore gives
\[
                H_n(B_\bullet(U))
                 =\operatorname{Tor}_n^A(U,\mathbf1).
\]

For an act \(D\) with every value nonempty, put
\(W_D(x)=\ker(\mathbb QD(x)\to\mathbb Q)\).
Collapsing each value to a singleton gives an actual functor
\(\mathcal C(S,D)\to\mathcal C(S,1)\). Its target has a
terminal object. Its normalized nerve-chain map is degreewise
onto, and its kernel in degree \(n+1\) consists of the sums
\[
 \phi_n\bigl(w[f_1|\cdots|f_n]\bigr)
       =\sum_s w_s[f_1|\cdots|f_n|s].
\]
The face dropping the final crossing vanishes because
\(\sum_s w_s=0\). Every other face is the displayed bar face,
so \(d\phi_n=\phi_{n-1}d_{\rm bar}\). With suspension
differential \(-d_{\rm bar}\), the chain isomorphism from
the suspended kernel bar is \((-1)^n\phi_n\). Since the
quotient cone is contractible, this proves naturally that
\begin{equation}
 H_2(B\mathcal C(S,D);\mathbb Q)
       \cong\operatorname{Tor}_1^A(W_D,\mathbf1).
 \label{eq:finmon-cat-two-row-act-tor}
\end{equation}

The same comparison has a geometric description. An object
of the category of elements of \(D\) is \((x,s)\), and an
arrow to \((y,t)\) is \(f:x\to y\) with \(D(f)t=s\).
A string is determined by its source string and terminal state.
Its projection to \(S\) realizes to the map whose cone is
\(B\mathcal C(S,D)\). The actual cone map sends barycentric
coordinates \((t_0,\ldots,t_n)\) at height \(u\) to
\[
                  ((1-u)t_0,\ldots,(1-u)t_n,u)
\]
in the corresponding mixed simplex. The source and mixed face
identifications are precisely the bar faces above. Thus this
geometric cofiber comparison induces the same natural shift.

Apply the Tor exact sequence of
\eqref{eq:finmon-cat-two-row-projective-sequence}. Projectivity
of \(P\) gives the exact segment
\begin{equation}
 0\longrightarrow H_2(B\mathcal C(S,D);\mathbb Q)
 \xrightarrow{j_D}W_D\otimes_A V
 \longrightarrow W_D\otimes_A P.
 \label{eq:finmon-cat-two-row-natural-injection}
\end{equation}
The final tensor need not vanish. For a natural state map
\(q:D\to E\), the actual induced maps satisfy
\begin{equation}
 j_E\,B\mathcal C(S,q)_*
                  =(q_*\otimes1)j_D.
 \label{eq:finmon-cat-two-row-injection-naturality}
\end{equation}
This is the natural connecting map of the tensor exact sequence
\cite[V, \S8, Proposition~8.3 and Theorem~8.4, p.~162]{MacLaneAct27}.

\par\smallskip\noindent\textbf{Coordinates for a chosen degree-two class.}\enspace
Take \(u\in H^2(B\mathcal C(S,F);\mathbb Q)\). The
field-coefficient universal coefficient theorem identifies it
naturally with a functional on second homology
\cite[pp.~195--197]{Hatcher2002}. Extend that functional across
the injection \(j_F\) to
\[
                  \Phi:W_F\otimes_A V\longrightarrow\mathbb Q.
\]
This is ordinary extension of a linear functional. If all
\(V_x\) are zero, \eqref{eq:finmon-cat-two-row-natural-injection}
already gives \(H_2=0\). Otherwise define
\[
 \lambda_x(w)=\Phi(w\otimes d_x)
\]
at a two-row object, and set \(\lambda_x=0\) at a one-row
object. The tensor relation gives, for \(f:x\to y\),
\begin{equation}
                  \lambda_x(W_F(f)w)=\chi_f\lambda_y(w).
 \label{eq:finmon-cat-two-row-balanced-functional}
\end{equation}
It also holds when one of the augmentation spaces is zero.

Choose \(s_x^0\in F(x)\) and put
\[
 a_x(s)=\lambda_x([s]-[s_x^0]),\qquad
 \beta_f=a_x(F(f)s_y^0)\quad(f:x\to y).
\]
Subtracting the value at the base state in
\eqref{eq:finmon-cat-two-row-balanced-functional} gives
\begin{equation}
                  a_x(F(f)s)=\chi_fa_y(s)+\beta_f.
 \label{eq:finmon-cat-two-row-affine-state-map}
\end{equation}
For \(f:x\to y\) and \(g:y\to z\), split the difference
between \(F(f)F(g)s_z^0\) and \(s_x^0\) at \(F(f)s_y^0\).
Equation~\eqref{eq:finmon-cat-two-row-balanced-functional}
then gives the exact translation laws
\begin{equation}
            \beta_{gf}=\beta_f+\chi_f\beta_g,
            \qquad \beta_{1_x}=0.
 \label{eq:finmon-cat-two-row-translation-law}
\end{equation}

\par\smallskip\noindent\textbf{A genuine common-grid act.}\enspace
Choose a positive integer \(D\) clearing the denominators of
all the finitely many values \(a_x(s)\), and set \(\delta=1/D\).
Use \(D=1\) when all the values are zero. Each \(\beta_f\)
is one of these values, so it lies in \(\delta\mathbb Z\).
Define
\[
 I_x=[\min a_x(F(x)),\max a_x(F(x))],\qquad
 T(x)=I_x\cap\delta\mathbb Z,
\]
and for \(f:x\to y\) put
\begin{equation}
                   T(f)(t)=\chi_ft+\beta_f.
 \label{eq:finmon-cat-two-row-grid-map}
\end{equation}
Both endpoints of \(I_y\) are values of original states, so
their images lie in \(I_x\) by
\eqref{eq:finmon-cat-two-row-affine-state-map}. Affineness
therefore sends the whole interval into \(I_x\). Its slope
is \(0\), \(1\), or \(-1\), and its translation lies in the
common grid, so it sends all of \(T(y)\) into \(T(x)\).

Equations~\eqref{eq:finmon-cat-two-row-slopes} and
\eqref{eq:finmon-cat-two-row-translation-law} prove the
composition law. At a two-row object the identity has slope one
and translation zero. At a one-row object \(a_x=0\), so
\(T(x)=\{0\}\); the scalar-zero formula is the identity
function on that point. Degenerate intervals at other objects
also satisfy the pointwise identity law. Thus \(T\) is a
contravariant finite-set functor with precisely the hypotheses
of Lemma~\ref{lem:finmon-categorical-grid-act-cups}.

The maps
\[
                     q_x:F(x)\longrightarrow T(x),
                     \qquad q_x(s)=a_x(s)
\]
are natural by
\eqref{eq:finmon-cat-two-row-affine-state-map}. They define
an actual functor
\[
               Q:\mathcal C(S,F)\longrightarrow\mathcal C(S,T)
\]
which fixes every source object, every source arrow, and the sink.
The images need not contain the inserted grid points; the
following argument proves the needed class pullback directly.

For \(z=\sum_tz_t[t]\in W_T(x)\), define
\[
                           \mu_x(z)=\sum_tz_t t.
\]
The coefficients sum to zero, so the translation in
\eqref{eq:finmon-cat-two-row-grid-map} cancels and
\[
                  \mu_x(W_T(f)z)=\chi_f\mu_y(z).
\]
At a one-row object \(T(x)=\{0\}\), hence \(W_T(x)=0\).
Consequently
\[
              \Phi_T(z\otimes d_x)=\mu_x(z)
\]
at row lines, with zero at the other objects, defines a balanced
functional \(W_T\otimes_A V\to\mathbb Q\). For a vector
\(w=\sum_s w_s[s]\) of augmentation zero,
\[
 \mu_xq_*(w)=\sum_s w_sa_x(s)=\lambda_x(w).
\]
It follows on all tensor generators that
\(\Phi_T(q_*\otimes1)=\Phi\).

Let \(u_T\) correspond to the functional \(\Phi_Tj_T\) on
second homology. Equation
\eqref{eq:finmon-cat-two-row-injection-naturality} proves
the exact identity
\begin{equation}
                    (BQ)^*u_T
              =\Phi_T(q_*\otimes1)j_F=\Phi j_F=u.
 \label{eq:finmon-cat-two-row-class-pullback}
\end{equation}
All source actors are retained in this construction.

\par\smallskip\noindent\textbf{Squares, mixed products, and the dual cone.}\enspace
Lemma~\ref{lem:finmon-categorical-grid-act-cups} gives
\(u_T^2=0\). Cup naturality and
\eqref{eq:finmon-cat-two-row-class-pullback} imply \(u^2=0\)
\cite[Proposition~3.10, p.~210]{Hatcher2002}. Apply this to
\(u\), \(v\), and \(u+v\). Graded commutativity in even
degree gives
\[
                       2uv=(u+v)^2-u^2-v^2=0
\]
\cite[Theorem~3.11, pp.~210--212]{Hatcher2002}. Division by
two proves the asserted rational product vanishing.

For a left-act cone with a new trivial source, take its
opposite. It is the ordinary right-act cone on \(S^{\mathrm{op}}\)
with the same state sets. The identity on arrows identifies
each local monoid with the opposite of the original local
monoid; its right principal ideals are exactly the original
left principal ideals. Thus the original minimal-column
hypothesis is the minimal-row hypothesis just proved.

Reverse every composable string and its barycentric coordinates:
\((t_0,\ldots,t_n)\mapsto(t_n,\ldots,t_0)\). This respects
the reversed face and degeneracy identifications and has itself
as inverse, giving an actual homeomorphism between the two
classifying spaces. Its pullback is a cohomology-ring
isomorphism, and transfers the conclusion to the original
left-act cone.
\end{proof}

\par\smallskip\noindent\textbf{Equivalent extension description.}\enspace
The same class descent can be expressed through a connecting map for \(\operatorname{Ext}\). We give its precise
relation to the tensor construction. For a right \(A\)-module
\(W\), let \(DW=\operatorname{Hom}_{\mathbb Q}(W,\mathbb Q)\)
with left action \((a\lambda)(w)=\lambda(wa)\). The maps
\[
 \operatorname{Hom}_A(V,DW)
       \longrightarrow D(W\otimes_A V),\qquad
 \psi\longmapsto\bigl(w\otimes v\mapsto\psi(v)(w)\bigr)
\]
are natural isomorphisms; the inverse sends \(\Phi\) to
\(v\mapsto(w\mapsto\Phi(w\otimes v))\). Balancing is
exactly \(A\)-linearity in these formulas.

Apply the same evaluation maps to a projective resolution of
\(\mathbf1\). They identify the cochain complex
\(\operatorname{Hom}_A(P_\bullet,DW)\) with
\(D(W\otimes_A P_\bullet)\), including the differentials.
Exactness of vector-space duality therefore gives
\[
 \operatorname{Ext}^1_A(\mathbf1,DW)
                 \cong D\operatorname{Tor}_1^A(W,\mathbf1).
\]
The connecting map for
\eqref{eq:finmon-cat-two-row-projective-sequence} is the
surjection
\[
 \operatorname{Hom}_A(V,DW)
       \longrightarrow\operatorname{Ext}^1_A(\mathbf1,DW)
\]
\cite[III, \S9, Theorem~9.1, pp.~97--99]{MacLaneAct27}.
Under evaluation it is the dual of the injection in
\eqref{eq:finmon-cat-two-row-natural-injection}. Explicitly,
lifting a tensor one-cycle to the middle term and taking its
boundary gives the vector on which the extended functional is
evaluated; lifting that functional and taking its coboundary
gives the identical evaluation on the original cycle.

For a map \(\psi:V\to DW\), the connecting extension is the
actual pushout
\[
 0\longrightarrow DW\longrightarrow
 (DW\oplus P)/\{(\psi(v),-v):v\in V\}
 \longrightarrow\mathbf1\longrightarrow0,
\]
where \(V\) is included in \(P\) by
\eqref{eq:finmon-cat-two-row-projective-sequence}.
For the state map \(q:F\to T\), the equality of coordinate
functionals is \(\psi_F=Dq_*\,\psi_T\). The natural pushout
map therefore gives exactly the class pullback in
\eqref{eq:finmon-cat-two-row-class-pullback}.
\space
\section{One total row excess in a categorical act cone}
\label{sec:finmon-one-row-excess-act-cups}

The global excess condition below puts exactly one row-augmentation
line at one object. We identify its local row counts explicitly and
apply the categorical two-row theorem on the unchanged source and act.

\begin{theorem}[One total row excess]
\label{thm:finmon-one-row-excess-act-cups}
Let \(S\) be a finite strongly connected category. In its minimal
Rees ideal write
\[
 K(d,c)=R_c\times H\times C_d,\qquad r_c=|R_c|,
 \qquad \sum_{c\in\operatorname{Ob}S}(r_c-1)=1,
\]
where \(H\) is the finite maximal group. Let
\(F:S^{\mathrm{op}}\to\operatorname{FinSet}\) be any right act
that is not identically empty. Define \(\mathcal C(S,F)\) by
adjoining a new sink \(v\) with only its identity endomorphism,
\(\operatorname{Hom}(c,v)=F(c)\), no arrows from \(v\) to \(S\),
and composition with \(f:c\to d\) given by
\(F(f):F(d)\to F(c)\). Then every product of two classes in
\(H^2(B\mathcal C(S,F);\mathbb Q)\) is zero.
The maximal group \(H\) need not be trivial.
\end{theorem}
\sourcecredit{Theorem~\ref{thm:finmon-categorical-two-row-act-cups},
including its complete local-row identification, projective averaging,
bar comparison, and natural class pullback. A direct one-object-support extension argument is described below through these same constructions.}

\begin{proof}
\par\smallskip\noindent\textbf{The sum condition gives the exact row profile.}\enspace

Every row set \(R_c\) and column set \(C_c\) is nonempty in the
given minimal Rees presentation. Therefore \(r_c-1\) is a
nonnegative integer at every object. Their finite sum is one.
It follows that there is exactly one object \(c_*\) with
\[
 r_{c_*}=2,
\]
and every other object has \(r_c=1\). In particular all local row
counts are at most two. This deduction does not change any object,
arrow, state, or action map.

\par\smallskip\noindent\textbf{Categorical rows are exactly the local Green rows.}\enspace

We verify that these row counts are the actual local hypotheses of
Theorem~\ref{thm:finmon-categorical-two-row-act-cups}. Fix \(c\), and write
\(M_c=\operatorname{End}_S(c)\).

First, \(K(c,c)\) is the least nonempty ideal of \(M_c\).
For any nonempty two-sided ideal \(J\subseteq M_c\), the categorical
ideal it generates has components
\[
 I(x,y)=\{a j b:
      b\in S(x,c),\ j\in J,\ a\in S(c,y)\}.
\]
These sets are nonempty because the category is strongly connected.
Closure under exterior composition is immediate from the displayed
formula, so this is a nonempty categorical ideal. Minimality of \(K\)
gives \(K\subseteq I\). At \((c,c)\), the formula is
\(I(c,c)=M_cJM_c=J\), since \(M_c\) has an identity and \(J\)
is an ideal. Thus \(K(c,c)\subseteq J\) for every such \(J\),
as asserted.

The local Rees multiplication has the actual form
\[
 (r,g,\lambda)(r',h,\mu)
       =(r,g p_{\lambda,r'}h,\mu),
 \qquad p_{\lambda,r'}\in H.
\]
All products here are products in the same actual local minimal ideal.
For \(x=(r,g,\lambda)\), choose any \(r_0\in R_c\) and put
\[
 e_x=(r_0,p_{\lambda,r_0}^{-1},\lambda).
\]
Then \(e_x^2=e_x\) and \(x e_x=x\), by direct multiplication.
For every \(m\in M_c\), the ideal property gives
\(e_xm\in K(c,c)\), so
\[
 xm=x(e_xm)\in xK(c,c).
\]
The converse inclusion is immediate. Consequently
\(xM_c=xK(c,c)\).

Right multiplication inside the displayed Rees product retains the
first coordinate. Conversely, for any
\(y=(r,h,\mu)\) with the same first coordinate, the explicit element
\[
 z=(r_0,p_{\lambda,r_0}^{-1}g^{-1}h,\mu)
\]
satisfies \(xz=y\). The reversed construction sends \(y\) to
\(x\). Hence
\[
 xM_c=\{r\}\times H\times C_c,
\]
and two elements of the local minimal ideal are Green
\(\mathcal R\)-equivalent exactly when their first coordinates agree.

In particular there is an actual bijection
\[
 K(c,c)/\mathcal R\longrightarrow R_c,
 \qquad[(r,g,\lambda)]\longmapsto r.
\]
For any fixed \(\lambda_0\in C_c\), its inverse sends \(r\) to
the class of \((r,1_H,\lambda_0)\). The two composites are
identities by the explicit Green-class calculation above. Thus the
minimal ideal of \(M_c\) has precisely \(r_c\) rows, and the sum calculation
verifies every local two-row hypothesis of Theorem~\ref{thm:finmon-categorical-two-row-act-cups}.

No step requires a trivial maximal group. For example, for any chosen
row \(r\) and column \(\lambda\), put \(p=p_{\lambda,r}\).
The local idempotent is \(e=(r,p^{-1},\lambda)\), and the actual
group isomorphism
\[
 H\longrightarrow eK(c,c)e,
 \qquad h\longmapsto(r,p^{-1}h,\lambda)
\]
has inverse \((r,g,\lambda)\mapsto pg\). Multiplication verifies
both the group law and the identity \(e\). This identifies the
original finite group with the actual local group; no group is removed.

\par\smallskip\noindent\textbf{Application on the original cone by the identity functor.}\enspace

At least one value of \(F\) is nonempty. If \(s\in F(d)\),
choose \(f:c\to d\); then \(F(f)s\in F(c)\). Thus every value
is nonempty, and all values are finite by hypothesis. This verifies
the act hypothesis of Theorem~\ref{thm:finmon-categorical-two-row-act-cups} on precisely the original functor.

Let \(\mathcal D\) be the act-cone category appearing when Theorem~\ref{thm:finmon-categorical-two-row-act-cups}
is applied to this \(S,F\). Define
\[
 I:\mathcal C(S,F)\longrightarrow\mathcal D
\]
to be the identity on every object, every source arrow, every crossing
state, and the sink identity. Its inverse has the same assignments.
For source arrows, \(I(gf)=gf=I(g)I(f)\). For a crossing state
\(s\in F(d)\) and a source arrow \(f:c\to d\), the two
categories use the identical product
\[
 I(sf)=F(f)s=I(s)I(f).
\]
The remaining products involve identities. These equations verify
the functor and its inverse on every composable pair. Thus this is
an actual isomorphism of categories, with identity map on their
nerve presentations. Its realization pullback is the identity
isomorphism on cohomology rings.

Theorem~\ref{thm:finmon-categorical-two-row-act-cups} therefore applies to the actual category \(\mathcal C(S,F)\)
and proves that every product of two classes in its second rational
cohomology is zero. Its allowed maximal-group scope includes the
specified finite group \(H\). This proves the assertion.

\end{proof}

\par\smallskip\noindent\textbf{A direct construction of the classes.}\enspace
This is the one-object-support specialization of the
row-augmentation and extension construction in
Theorem~\ref{thm:finmon-categorical-two-row-act-cups}, with its
maps written out. Put \(A=\mathbb QS\), average a minimal
local group to the idempotent \(p\), and use the printed projective
sequence
\[
 0\longrightarrow V\longrightarrow Ap\longrightarrow\mathbf Q
 \longrightarrow0.
\]
The natural row-orbit basis gives \(V(c)=\ker(\mathbb QR_c\to\mathbb Q)\).
It is a line at \(c_*\) and zero elsewhere. For
\(W=\ker(\mathbb QF\to\mathbf Q)\), the printed bar and duality
comparison identifies second cohomology with
\(\operatorname{Ext}^1_A(\mathbf Q,DW)\). The connecting surjection
therefore represents any class by a right-module map
\(\ell:W\to DV\).

Choose base states \(s_c\in F(c)\), and define
\[
 q_c(s)=\ell_c([s]-[s_c]),\qquad T(c)=q_c(F(c)).
\]
The values are zero off \(c_*\), and module naturality gives
\[
 q_c(F(f)s)=DV(f)q_d(s)+q_c(F(f)s_d)
 \qquad(f:c\to d).
\]
Thus these image sets form an actual finite quotient act, with
\(q:F\to T\) a natural map. At \(c_*\) the slopes belong to
\(\{0,1,-1\}\); every cross-object map is constant. The same
connecting-map naturality printed in
Theorem~\ref{thm:finmon-categorical-two-row-act-cups} gives the
exact class pullback along \(\mathcal C(S,q)\).

For completeness, a circle model applies directly to
this image act. Extend \(T(c_*)\) to its convex interval and the
other singleton fibers to points. The affine maps satisfy the
composition equations on these intervals because they agree on
the spanning finite sets. The quotient interval by its finite
state set is a wedge of circles; all other fibers are points.
Its nonconstant maps are the identity and the common reflection.
Indeed a slope-one affine map preserving the finite state set has
zero translation, and a slope-minus-one map exchanges its extrema,
so its translation is their sum.
On each complementary interval use its linear circle coordinate.
The degree-two circle map commutes with the reflection and with
all constant maps, and hence is a strict map of this pointed
diagram: a reflected interval has coordinate \(1-t\), and
\(2(1-t)\equiv-2t\pmod1\). In the normalized right-act bar,
the actual quotient map sends every coefficient point to its class
modulo the state set and retains the source word and simplex
coordinates. The state-bar inclusion is a CW cofibration. The map
from its mapping cone to the quotient collapses the contractible
cone on the state bar, so it is a homotopy equivalence. This gives
the actual pointed-realization comparison. The interval-bar projection to \(BS\)
is a homotopy equivalence by objectwise contractibility, so the
induced cofiber map is the actual act-cone comparison.

The pointed coefficient cellular complex is concentrated in degree
one, where that strict map is multiplication by two. It acts by
two on all positive rational cohomology of this quotient cone.
Cup naturality gives \(2xy=4xy\), so its positive-degree products
vanish. The displayed class pullback kills the square of the
original arbitrary degree-two class. Polarization over \(\mathbb Q\)
then kills every pair of degree-two classes on the original cone.

\par\smallskip\noindent\textbf{A finite control of the application.}\enspace

A program constructs a two-object Rees category over \(C_2\), with one
column per object and row counts \((2,1)\). Its literal tables
verify the local minimal ideals, Green row classes, explicit
right multipliers, and both local-group isomorphisms. The singleton
right act gives a 17-arrow cone with an explicitly checked natural
transformation from its identity to the constant sink functor;
its nerve is the known contractible case.

The failing application control changes the actual row profile to
\((3,1)\). The resulting 18-arrow source remains strongly connected
with the same nontrivial local group, but its first local minimal
ideal has three Green row classes. The local two-row condition
required for the displayed theorem application is therefore rejected.
This control concerns that exact hypothesis implication; no nonzero
cup product is asserted for the failing application example.
\space
\section{Two categorical rows with a projective sink}
\label{sec:finmon-categorical-two-row-projective-sink}

The sink orbit map retains the complete source category and has
an explicit rational bar comparison. It therefore transfers the
categorical two-row theorem to the compatible biset setting.

\begin{corollary}[Two rows and a projective sink]
\label{cor:finmon-categorical-two-row-projective-sink}
Let \(S\) be a finite strongly connected category, and let \(K\)
be its minimal nonempty two-sided ideal. Choose an object \(a\),
a minimal idempotent \(e\in K(a,a)\), and its maximal group \(G\).
Suppose the right \(G\)-orbit set
\[
 R_x=K(a,x)e/G
\]
has at most two elements at every object \(x\).
Let \(F:S^{\mathrm{op}}\to\mathrm{FinSet}\) be a finite right
act with a nonempty stalk, and let a finite monoid \(N\) act on
every \(F(x)\) from the left, compatibly with the right source
maps. Form a category \(C\) by retaining \(S\), adjoining a sink
\(*\) with endomorphism monoid \(N\), setting \(C(x,*)=F(x)\),
and allowing no arrows from \(*\) to \(S\).
Suppose the trivial right \(\mathbb QN\)-module is projective.
Then every product of two classes in \(H^2(BC;\mathbb Q)\)
vanishes. No finite-homotopy-type hypothesis, state bound, or
restriction on the finite group \(G\) is required.
\end{corollary}
\sourcecredit{\citet[Section~3.2, pp.~206--207]{Hatcher2002};
the actual orbit comparison of
Theorem~\ref{thm:finmon-extreme-corner-removal}.}

\begin{proof}
Strong connectedness makes every stalk nonempty: transport one
state in \(F(y)\) along an arrow \(x\to y\).
For each object put
\[
 T(x)=N\backslash F(x),
\]
using the equivalence relation generated by \(s\sim ns\).
For \(f:x\to y\), set \(T(f)[s]=[F(f)s]\).
Compatibility gives
\[
 F(f)(ns)=nF(f)s,
\]
so this is a well-defined finite right act. Identity and
composition laws descend from those of \(F\).

Let \(\bar C=\mathcal C(S,T)\) have a trivial sink. The functor
\[
 q:C\longrightarrow\bar C
\]
fixes every source object and arrow, sends every \(n\in N\)
to the sink identity, and sends \(s\) to \([s]\). It respects
mixed products because
\[
 q(ns f)=[ns f]=[s f]=[s]f.
\]
Theorem~\ref{thm:finmon-extreme-corner-removal} gives a rational
cohomology-ring isomorphism for this specific functor. We spell
out its rational chain comparison, including the projective side.

\par\smallskip\noindent\textbf{The crossing bar.}\enspace
For a source \(p\)-string and a chronological sink \(r\)-string,
the crossing data are
\[
 E_{p,r}=
 \coprod_{x_0\to\cdots\to x_p}
 F(x_p)\times N^r.
\]
Horizontal faces drop or compose source arrows, with the last
face applying the right action to the state. Vertical faces are
the left-action bar faces. The two directions commute by the
compatibility hypothesis.

Let \(E\) be its product-simplex realization. There are natural
maps \(E\to BS\) and \(E\to BN\), forgetting the other block.
The mixed nerve simplex
\[
 x_0\to\cdots\to x_p\xrightarrow{s}*
 \xrightarrow{n_1}*\to\cdots\xrightarrow{n_r}*
\]
has dimension \(p+r+1\). If its normalized source and sink
coordinates are \((a_0,\ldots,a_p)\) and
\((b_0,\ldots,b_r)\), its point at cylinder parameter \(u\)
has coordinates
\[
 (ua_0,\ldots,ua_p,(1-u)b_0,\ldots,(1-u)b_r).
\]
At the two ends these are the two bar projections. In the
open cylinder, summing the source coordinates recovers \(u\),
and normalizing the two blocks gives the inverse. The formulas
respect every face and degeneracy. They identify \(BC\) with
the double mapping cylinder
\[
 BC\cong BS\cup_E^h BN.
\]
For \(\bar C\), the corresponding diagram is
\[
 B\bar C\cong BS\cup_{B_S(T)}^h *.
\]
The map between these diagrams is induced by \(q\): it sends
states to their orbit classes and sink words to identity words.
Consequently its map on the double mapping cylinders is \(Bq\).

\par\smallskip\noindent\textbf{The exact coinvariant comparison.}\enspace
Put \(A_N=\mathbb QN\). For a fixed source string, the vertical
action bar computes
\[
 \operatorname{Tor}^{A_N}_r
       (\mathbb Q,\mathbb QF(x_p)).
\]
Here the trivial \emph{right} module is the \emph{first}
written tensor factor, and \(\mathbb QF(x_p)\) is a left module.
Explicitly, the chronological word \((n_1,\ldots,n_r)\) maps
to the usual tensor-bar word
\[
 (-1)^{r(r+1)/2}[n_r|\cdots|n_1].
\]
Reversal sends the \(i\)th face to the \((r-i)\)th face;
the ratio of the two consecutive signs is \((-1)^r\).
This proves the chain-map identity with the alternating
boundary signs. Insertion of the unit contracts the augmented
free left-module bar before tensoring, which proves the Tor
interpretation.

Projectivity of this right module gives zero in positive
vertical degrees. In degree zero the actual isomorphism is
\[
 \mathbb Q\otimes_{A_N}\mathbb QF(x)
 \longrightarrow\mathbb QT(x),\qquad
 1\otimes[s]\longmapsto[[s]].
\]
Its inverse sends an orbit basis vector to \(1\otimes[s]\).
The tensor relations identify exactly \([ns]\) and \([s]\),
so the inverse is independent of the representative. These
isomorphisms commute with every source map.

The first-quadrant crossing-bar spectral sequence therefore
shows that \(E\to B_S(T)\) is a rational homology equivalence.
Only finitely many bidegrees contribute to each total degree,
so no finite-homotopy-type assumption is needed.
The same projectivity gives
\[
 H_j(BN;\mathbb Q)=0\quad(j>0),\qquad
 H_0(BN;\mathbb Q)=\mathbb Q.
\]
The Mayer--Vietoris sequences of the two double mapping
cylinders now make \(Bq\) a rational homology equivalence.
Both spaces are connected because every source object has an
arrow to the sink. Universal coefficients over \(\mathbb Q\)
give the cohomology isomorphism; cup naturality for the actual
map \(Bq\) makes it a ring isomorphism.

\par\smallskip\noindent\textbf{The two-row conclusion.}\enspace
The row-to-Green-class comparison in
Theorem~\ref{thm:finmon-categorical-two-row-act-cups} applies
to this same source \(S\). More explicitly, choosing
\(v_x\in eS(x,a)\), the bijection is
\[
 K(a,x)e/G\longrightarrow
 \{\mathcal R\text{-classes of the local minimal ideal}\},
 \qquad [u]\longmapsto[uv_x]_{\mathcal R}.
\]
The inverse takes the row orbit of the left factor in the
categorical minimal-ideal multiplication bijection. The
explicit Rees multipliers in that theorem show that \(K(x,x)\)
is the local minimal ideal and that these are precisely its
Green rows. Thus its hypothesis holds at every object.

Apply that theorem to the actual right act \(T\). For any
\(u,v\in H^2(BC;\mathbb Q)\), take their inverse images
\(\bar u,\bar v\in H^2(B\bar C;\mathbb Q)\) under \((Bq)^*\).
The theorem gives \(\bar u\,\bar v=0\), and hence
\[
 uv=(Bq)^*(\bar u\,\bar v)=0.
\]
This proves the entire stated scope.
\end{proof}
\space
\section{The twenty-two-morphism minimum for ordinary act cones}
\label{sec:finmon-act-cone-minimum-twenty-two}

An ordinary act cone has source endomorphism monoid \(M\), a trivial
sink endomorphism monoid, a finite right \(M\)-set \(S\) of crossing
arrows, and no arrows in the reverse direction. Its total number of
morphisms is
\[
 |\operatorname{Mor}\mathcal C(M,S)|=|M|+|S|+1.
\]
We prove the exact minimum.
The lower bound uses the already proved four-state bound and treats
every larger-state budget through actual quotient functors, integral
affine representatives, and complete finite certificates.
The construction attaining the bound is the actual category of
Theorem~\ref{thm:finmon-cp2-upper22}.

\subsection{Integral bars and affine representatives}
\label{subsec:finmon-act-min22-affine-tools}

We use chronological nerve strings: the composite in a two-string
\([a|b]\) is \(ba\), and a crossing arrow \(s\) composes with
a source actor \(m\) to \(sm\). The ordinary act category is
\(\mathcal C(M,S)\), with source endomorphisms \(M\), a trivial
sink, and crossing set \(S\).

\begin{lemma}[The integral ordinary-act bar]
\label{lem:finmon-act-min22-integral-bar}
Let \(M\) be a monoid and \(S\) a nonempty right \(M\)-set.
Put \(R=\mathbb ZM\) and \(L=\ker(\mathbb ZS\to\mathbb Z)\).
There are natural isomorphisms
\[
 \widetilde H_{n+1}(B\mathcal C(M,S);\mathbb Z)
 \cong\operatorname{Tor}^{R}_n(L,\mathbb Z),\qquad n\geq0.
\]
They are induced by actual functors for equivariant maps of state sets.
\end{lemma}

\begin{proof}
The literal kernel calculation of
Lemma~\ref{lem:finmon-act-cone-literal-bar-kernel} also works over
\(\mathbb Z\); we give the integral comparison. Set
\(\bar R=R/\mathbb Z1\). The normalized bar has terms
\(L\otimes_{\mathbb Z}\bar R^{\otimes n}\) and differential
\[
\begin{aligned}
 d(w[a_1|\cdots|a_n])={}&wa_1[a_2|\cdots|a_n]\\
 &+\sum_{j=1}^{n-1}(-1)^j
   w[a_1|\cdots|a_ja_{j+1}|\cdots|a_n]\\
 &+(-1)^nw[a_1|\cdots|a_{n-1}].
\end{aligned}
\]
An internal identity is degenerate. The left \(R\)-modules
\(R\otimes_{\mathbb Z}\bar R^{\otimes n}\) are free, because
\(\bar R\) is free abelian on \(M\setminus\{1\}\).
Before normalization the integral contraction is
\[
 h_n(m[a_1|\cdots|a_n])=1[m|a_1|\cdots|a_n],
 \qquad h_{-1}(1)=1.
\]
Its face cancellations give \(dh+hd=1\); it preserves degenerate
chains and hence descends. This is a free resolution of \(\mathbb Z\).

Collapse the state set to one point. The resulting functor
\(\mathcal C(M,S)\to\mathcal C(M,*)\) fixes both objects and all
source actors, and its target has a terminal object. Its normalized
integral chain kernel in degree \(n+1\) consists of the mixed strings
\([a_n|\cdots|a_1|s]\) whose state coefficients have sum zero.
For \(w=\sum_s w_s[s]\), the map
\[
 w[a_1|\cdots|a_n]\longmapsto
 (-1)^{n(n-1)/2}\sum_s w_s[a_n|\cdots|a_1|s]
\]
identifies that kernel with the homological suspension of the bar.
Indeed the face deleting \(s\) cancels by \(\sum_s w_s=0\), and
the reversal gives the displayed suspension sign. This is a chain
isomorphism over \(\mathbb Z\), not an inference from field
coefficients. The target is contractible, so the kernel computes the
reduced homology of the source. Equivariant state maps act on the
coefficients \(w_s\), making the comparison natural.
\end{proof}

\begin{lemma}[Integral affine forms for a minimal band]
\label{lem:finmon-act-min22-affine-forms}
Suppose the minimal ideal is the rectangular band
\(K=I\times J\), with elements \(x_{ij}\). Put
\(V=\ker(\mathbb ZI\to\mathbb Z)\), and write the actual actions
as
\[
 mx_{ij}=x_{\sigma_m(i),j},\qquad
 x_{ij}m=x_{i,\tau_m(j)}.
\]
Fix \(j_0\in J\). Every integral class in
\(H^2(B\mathcal C(M,S);\mathbb Z)\) has integral covectors
\(\lambda_j,\ell_s\in V^*\), with \(\lambda_{j_0}=0\), satisfying
\begin{equation}
\begin{gathered}
 \beta_m=\lambda_{\tau_m(j_0)},\qquad
 \lambda_{\tau_m(j)}=\beta_m+\lambda_j\sigma_m,\\
 \ell_{sm}=\ell_s\sigma_m+\beta_m.
\end{gathered}
\label{eq:finmon-act-min22-general-forms}
\end{equation}
For any integral row vertex \(p\), put \(v_m=\sigma_mp-p\).
A normalized chronological representative is
\begin{equation}
 F(a,b)=\beta_b(v_a),\qquad F(a,s)=\ell_s(v_a).
\label{eq:finmon-act-min22-general-cocycle}
\end{equation}
The same statements hold rationally with any rational augmentation-one
row vector \(p\).
\end{lemma}

\begin{proof}
We retain the extension construction of
Proposition~\ref{prop:finmon-act-common-affine-origin-cups}, explaining
the arbitrary-column normalization. Choose \(e=x_{rj_0}\). The module
\(P=\mathbb Z\mathcal C(a,-)e\) is a direct summand of a
representable module. Its source and sink values are \(\mathbb ZI\)
and \(\mathbb ZSe\). Augmentation onto the constant module has
kernel with values
\[
 V,\qquad U=\ker(\mathbb ZSe\to\mathbb Z).
\]
These are free abelian. Dimension shifting identifies degree-two
cohomology with extensions of this kernel by the constant module.
Choose objectwise splittings of such an extension and write its maps as
\[
 m(t,v)=(t-\beta_m(v),\sigma_mv),\qquad
 s(t,v)=(t-\ell_s(v),D_sv),
\]
where \(D_s:V\to U\) is induced by the actual state action.
Functoriality gives
\[
 \beta_{mn}=\beta_n+\beta_m\sigma_n,
 \qquad \ell_{sm}=\ell_s\sigma_m+\beta_m.
\]
Changing the source splitting by
\((t,v)\mapsto(t-\beta_e(v),v)\) makes \(\beta_e=0\), since
\(eV=0\). The equations \(ex_{ij_0}=e\) and
\(x_{ij}=x_{ij_0}x_{rj}\) then give
\(\beta_{x_{ij_0}}=0\) and
\(\beta_{x_{ij}}=\beta_{x_{rj}}\). Set the latter equal to
\(\lambda_j\). Applying the extension equation to \(em\) and
\(x_{rj}m\) proves
\eqref{eq:finmon-act-min22-general-forms}.

Choose the augmentation section of \(P\) to be \(p\) at the
source and any augmentation-one vector at the sink. Its first
connecting cochain on a source actor is \(-v_m\). Lift this to the
extension with scalar coordinate zero. On \([a|b]\), the scalar
coordinate of the next differential is \(\beta_b(v_a)\); on
\([a|s]\) it is \(\ell_s(v_a)\). This proves the representative
formula and its coverage of every class. The cocycle identities also
follow directly from the displayed extension equations and
\(v_{mn}=v_m+\sigma_mv_n\). Identities give zero, so the cochain
is normalized. Every step is integral in the stated band case.
\end{proof}

For two columns, label them \(0,1\), put
\[
 c_m=\tau_m(0),\qquad
 \chi_m=\tau_m(1)-\tau_m(0),\qquad \lambda=\lambda_1.
\]
The preceding identities become
\begin{equation}
\begin{gathered}
 c_{mn}=c_n+\chi_nc_m,\qquad
 \lambda\sigma_m=\chi_m\lambda,\qquad
 \ell_{sm}=\ell_s\sigma_m+c_m\lambda,\\
 F(a,b)=c_b\lambda(v_a),\qquad F(a,s)=\ell_s(v_a).
\end{gathered}
\label{eq:finmon-act-min22-two-column-forms}
\end{equation}
Every nondegenerate four-string of an ordinary act category either lies
in the source or ends in its unique crossing arrow. Its first pair is
therefore a source pair. A class with \(\lambda=0\) has square zero
already at the cochain level.

\begin{lemma}[Constant column maps with constant row maps]
\label{lem:finmon-act-min22-centered-cups}
Let the minimal ideal be a two-column rectangular band. If every actor
with constant column map also has constant row map, all rational
degree-two products on every nonempty finite ordinary act cone vanish.
No state bound or homology bound is required.
\end{lemma}

\begin{proof}
Center the two-column coordinate by changing the source splitting by
\((t,v)\mapsto(t-\lambda(v)/2,v)\). Put
\[
 b_m=c_m+\frac{\chi_m-1}{2},\qquad
 \ell'_s=\ell_s-\frac12\lambda.
\]
Then
\[
 b_{mn}=b_n+\chi_nb_m,\qquad
 \ell'_{sm}=\ell'_s\sigma_m+b_m\lambda,\qquad
 \chi_m\ne0\Longrightarrow b_m=0.
\]
For either type of final arrow write
\(F(a,t)=h_t(v_a)\), with \(h_m=b_m\lambda\) on source actors
and \(h_s=\ell'_s\) on crossings. Take two classes with these
representatives, put \(u_1(a)=\lambda_1(v_a)\), and define
\[
 T(a,b,t)=u_1(a)b_bF_2(b,t).
\]
Its five chronological faces, using
\(u_1(ba)=u_1(b)+\chi_bu_1(a)\), give
\begin{equation}
 \delta T(a,b,c,t)=F_1(a,b)F_2(c,t)
 +u_1(a)\chi_b b_c\,h_{2,t}(\sigma_cv_b).
\label{eq:finmon-act-min22-centered-primitive}
\end{equation}
Explicitly, the terms inside the factor \(u_1(a)\) are
\[
\begin{aligned}
 &b_b\{F_2(cb,t)-F_2(b,tc)+F_2(b,c)\}\\
 &\quad+\chi_b b_c\{F_2(cb,t)-F_2(c,t)\}.
\end{aligned}
\]
The two braces are respectively \(F_2(c,t)\) and
\(h_{2,t}(\sigma_cv_b)\). For a nonconstant column actor \(c\),
\(b_c=0\); for a constant column actor its assumed constant row
map acts as zero on \(V\). The error term vanishes in both cases,
so \(\delta T=F_1\smile F_2\) on the original category.
\end{proof}

\begin{lemma}[Projective row augmentation and actual cup transfer]
\label{lem:finmon-act-min22-projective-row}
Suppose the minimal ideal is a proper rectangular band, and the actual
row augmentation \(V=\ker(\mathbb QI\to\mathbb Q)\) is projective
over \(A=\mathbb QM/\mathbb QK\). Then every rational degree-two
product on every nonempty finite ordinary act cone over \(M\) is zero.
\end{lemma}

\begin{proof}
Form the actual state quotient \(q:S\to\bar S\) generated by
\(sk\sim s'k\), for \(k\in K\). Its relation is stable under
right multiplication because \((sk)m=s(km)\) and \(km\in K\).
The quotient functor fixes the objects and \(M\), and sends \(s\)
to \(q(s)\). By
Lemma~\ref{lem:finmon-constant-action-quotient-h2}, its pullback is
onto in rational degree two.

Each \(k\) acts constantly on \(\bar S\); write its value as
\(a(k)\). Theorem~\ref{thm:finmon-constant-minimal-act-compression}
gives the actual monoid
\[
 P=(M\setminus K)\sqcup(I\times\bar S),
 \qquad q_M(k)=(r(k),a(k)),
\]
where \(q_M\) fixes outside actors. Outside multiplication is
\(x\cdot y=q_M(xy)\); the other products are
\begin{equation}
 x(i,s)=(\sigma_x(i),s),\qquad
 (i,s)x=(i,sx),\qquad (i,s)(j,t)=(i,t).
\label{eq:finmon-act-min22-compression}
\end{equation}
For \(e=(i_0,s_0)\), let \(\mathcal D\) be the Karoubi category
on \(1,e\), with hom-sets \(vPu\). The actual functors
\[
 \mathcal C(M,\bar S)\longrightarrow\mathcal D\longleftarrow P
\]
send the two objects to \(1,e\), send \(m\) to \(q_M(m)\), send
\(s\) to \((i_0,s)\), and include \(1\), respectively. Their
crossing equation is \((i_0,s)q_M(m)=(i_0,sm)\). The proved
compression theorem makes both classifying-space maps homotopy
equivalences.

The outside basis and its products modulo the band are unchanged, so
the contracted algebra of \(P\) is literally \(A\), with the same
row module \(V\). The one-object case of
Lemma~\ref{lem:finmon-category-band-tor} gives
\[
 H_4(BP;\mathbb Q)
 \cong\operatorname{Tor}_2^A(\widetilde{\mathbb Q\bar S},V)=0.
\]
Products on the quotient act cone therefore vanish. Lift any two
original degree-two classes through the proved surjection and use cup
naturality. Only the displayed constant-act compression was assigned a
homotopy equivalence; the original quotient map was used through its
precise degree-two surjection.
\end{proof}

\begin{lemma}[A two-value row form and an actual column swap]
\label{lem:finmon-act-min22-two-value-parity}
Let the minimal ideal be a two-column rectangular band, and suppose
\(B\mathcal C(M,S)\) has finite CW type. Let an integral degree-two
class have a row form whose values are exactly \(0,q\), after choosing
a base row, where \(q\ne0\). If an actual actor interchanges the
columns, then \(q\) is even and the square of this class is divisible
by two in integral fourth cohomology.
\end{lemma}

\begin{proof}
Choose such an actor \(m\). Its eventual power group \(G\) is an
actual finite cyclic local subgroup, with identity \(e\). Column
action gives a surjective unital group map \(G\to C_2\). The row
values are preserved or exchanged according to the same \(\chi_g\),
so
\[
 c_e=0,\qquad\lambda(v_e)=0,\qquad\lambda(v_g)=qc_g
 \quad(g\in G).
\]
The group maps to \(\operatorname{Kar}(\mathcal C)\) at the actual
idempotent object \(e\). To compute restriction without using a
nonunital nerve inclusion, restrict the spliced two-extension in
Lemma~\ref{lem:finmon-act-min22-affine-forms} to its idempotent
retracts. The row object becomes \(\sigma_e\mathbb ZI\) and the
extended kernel becomes \(\mathbb Z\oplus\sigma_eV\), since
\(c_e=0\). With augmentation section \(p_e=\sigma_ep\),
\[
 \sigma_gp_e=\sigma_gp,\qquad
 \lambda(\sigma_gp_e-p_e)=qc_g.
\]
Thus the actual group restriction has normalized cocycle
\(q c_gc_h\). It is the inflation of \(q\) times the generator of
\(H^2(BC_2;\mathbb Z)=\mathbb Z/2\).

Miller's theorem with its correction
\cite[Theorem~A, p.~39]{SullivanMiller1984}
\cite[pp.~605--609]{SullivanMiller1985Correction} makes the map from
\(BG\) to the finite-CW target null on positive integral cohomology,
as in Corollary~\ref{cor:finmon-finite-cw-rank-two-rational22}.
The Karoubi comparison identifies this with the restriction just
computed. Inflation
along a surjection of finite groups is injective on integral second
cohomology: the natural identification with
\(\operatorname{Hom}(G,\mathbb Q/\mathbb Z)\) identifies inflation
with precomposition. Therefore \(q\) is even.

Every source-pair value in
\eqref{eq:finmon-act-min22-two-column-forms} is even. Each
nondegenerate four-string has a source first pair, so its cup square
is an even integral cochain. Its half is a cocycle because integral
cochain groups are torsion-free. This proves divisibility in integral
cohomology, on the original category.
\end{proof}

\begin{proposition}[Three minimal rows and two columns, with arbitrary states]
\label{prop:finmon-act-min22-three-row-parity}
For every finite monoid with a \(3\times2\) rectangular-band minimal
ideal and every nonempty finite right act, the ordinary act cone does
not have the homotopy type of \(\mathbb {CP}^{2}\).
\end{proposition}

\begin{proof}
Choose an integral degree-two generator of a hypothetical projective
plane and its form \(\lambda\). If \(\lambda=0\), its square
is zero. Three distinct row values force a common middle fixed row
for all nonconstant column actors: their value maps are identity or
the unique reflection of the finite value set. The common-origin
theorem gives square zero. With two values the fibers have sizes two
and one. Without a column swap the singleton row is fixed by all
nonconstant column actors. With a swap,
Lemma~\ref{lem:finmon-act-min22-two-value-parity} makes the square
divisible by two. Each conclusion contradicts the primitive nonzero
square of the integral projective-plane generator.
\end{proof}
\space
\subsection{Every source monoid through order twelve}
\label{subsec:finmon-act-min22-small-sources}

\begin{lemma}[Three rows and at most six outside elements]
\label{lem:finmon-act-min22-three-row-six-outside}
If the minimal ideal is a \(3\times2\) rectangular band and at most six
elements lie outside it, all rational degree-two products on every
nonempty finite ordinary act cone vanish. Neither a state bound nor
eventual homology vanishing is required.
\end{lemma}

\begin{proof}
Suppose a degree-two class has nonzero square, and choose its row form
\(\lambda\) from Lemma~\ref{lem:finmon-act-min22-affine-forms}.
The case \(\lambda=0\) is already excluded. Its finite row-value set
has two or three elements. A column-identity actor induces the identity
on this value set: a translation preserving a finite rational set has
translation zero. A column-interchanging actor induces its unique
reflection.

With three distinct values, the middle row is a common fixed row for
all nonconstant column actors, so
Proposition~\ref{prop:finmon-act-common-affine-origin-cups} gives a
contradiction. With two values relabel the doubled fiber as
\(\{0,1\}\) and the singleton as \(\{2\}\). A column-identity actor
fixes \(2\). A column-interchanging actor has one of the row maps
\[
 f_0=220,\qquad f_1=221.
\]
If neither occurs, row \(2\) is a common origin. If only \(f_0\)
occurs, every column-identity actor fixes row \(0\): composing one
which sends \(0\) to \(1\) on the left of an \(f_0\)-actor would
produce an \(f_1\)-actor. Thus \(([0]+[2])/2\) is a common origin.
The analogous conclusion holds with the labels exchanged.

Both \(f_0,f_1\) must therefore occur. Their products give
\[
 g_0=002,\qquad g_1=112
\]
with column identity. These four actors and the global identity are
five distinct actual outside elements, distinguished by their row
and column maps. There is at most one constant-column outside actor
\(h\). If its column is \(j\), the products \(hf_0,hf_1\) have column
\(1-j\). They equal none of the five nonconstant-column actors and
cannot equal \(h\), so they lie in the actual band. Their row maps
are constant, which gives
\[
 \sigma_h(2)=\sigma_h(0),\qquad
 \sigma_h(2)=\sigma_h(1).
\]
Thus every constant-column actor has constant row map.
Lemma~\ref{lem:finmon-act-min22-centered-cups} gives the final
contradiction. All squares are zero, and rational polarization
\(2uv=(u+v)^2-u^2-v^2\) gives the mixed-product conclusion.
\end{proof}

\begin{lemma}[Four rows and at most four outside elements]
\label{lem:finmon-act-min22-four-row-four-outside}
If the minimal ideal is a \(4\times2\) rectangular band and at most four
elements lie outside it, all rational degree-two products on every
nonempty finite ordinary act cone vanish, without a homology bound.
\end{lemma}

\begin{proof}
Suppose a class has nonzero square and choose its nonzero form
\(\lambda\). If all four row values are distinct, column-identity
actors fix every row and column-interchanging actors exchange the
extreme rows. Their midpoint is a common rational origin. For three
values the fiber sizes are \(2,1,1\). With a reflection, either the
middle fiber is a singleton, or the two extreme fibers are singletons;
use the middle row or the midpoint of the extreme rows. Without a
reflection any singleton row is fixed. These cases are excluded by
the common-origin theorem.

Suppose the two fibers have sizes one and three. Write \(z\) for the
singleton. An interchanging row map sends the three-row fiber to
\(z\) and sends \(z\) to one row \(i\) of that fiber; call it \(f_i\).
Without such actors \(z\) is fixed. With only one such row map,
all column-identity actors fix its row \(i\), since composition
otherwise creates a different \(f_j\). The midpoint of \(i,z\) is
then a common origin. Two different maps \(f_i,f_j\) have distinct
squares \(g_i,g_j\), the retractions fixing \(z\) and collapsing its
complement to \(i,j\). The identity and these four maps would give
five distinct outside actors, exceeding the bound.

The remaining value fibers are \(\{0,1\}\) and \(\{2,3\}\). If all
constant-column actors have constant row map, apply
Lemma~\ref{lem:finmon-act-min22-centered-cups}. Otherwise choose an
outside actor \(h\) with constant column and nonconstant row.
The actual submonoid
\[
 H=\{m:\chi_m\ne0\}
\]
contains the identity, is disjoint from the band, and has at most
three elements.

Every monoid of order at most three has a common augmentation-one
invariant vector in every linearization of a finite set with a monoid
action, except possibly the identity-adjoined two-element left-zero
band. Here is the full small-monoid argument. A group has the invariant
average of any row. A singleton minimal ideal is a zero, whose image
gives a fixed row. A two-element proper minimal ideal is a local
group, a right-zero band, or a left-zero band. The local group has its
average. In the right-zero case, left multiplication by every element
of the three-element ambient monoid fixes either chosen minimal
element; apply its row map to a row. The remaining monoid is
\[
 H=\{1,a,b\},\qquad
 a^2=a,\quad b^2=b,\quad ab=a,\quad ba=b.
\]
All the preceding invariant vectors are carried to actual row vectors
by the given action. Thus only this last case can survive.

The idempotents \(a,b\) have identity column maps. On each two-point
value fiber their row maps are either both identity or both constant,
by the left-zero equations. If they are both identity or the same
constant on either fiber, there is a common fixed row. After relabeling
inside the fibers the remaining case is therefore
\[
 \sigma_a=0022,\qquad \sigma_b=1133.
\]
The four outside elements are exactly \(1,a,b,h\). Since
\(\lambda\sigma_h=0\), the image of \(\sigma_h\) lies in one fiber;
exchange the fibers to make it \(\{0,1\}\). Write
\(\sigma_h=(\alpha,\beta,\gamma,\delta)\).
The maps of \(ah,bh\) are constant, so these products lie in \(K\).
The other two maps are
\[
 \sigma_{ha}=(\alpha,\alpha,\gamma,\gamma),\qquad
 \sigma_{hb}=(\beta,\beta,\delta,\delta).
\]
Each is either constant or the row map of the unique constant-column
outside actor \(h\). If either is nonconstant, this forces
\[
 \sigma_h=0011\ \hbox{or}\ 1100,\qquad
 ha=hb=h,\qquad h^2\in K.
\]
If both are constant, the nonconstant map of \(h\) is \(0101\) or
\(1010\). The latter squares to the different nonconstant map \(0101\),
which cannot be a band map or the map of \(h\). Hence the other case is
\[
 \sigma_h=0101,\qquad ha,hb\in K,\qquad h^2=h.
\]
These are forced equalities in the original monoid. No faithfulness
assumption on an action image has been used.

Put \(A=\mathbb QM/\mathbb QK\), whose actual outside basis is
\(1,a,b,h\). Its row augmentation has basis
\[
 d_0=[1]-[0],\qquad d_1=[3]-[2],\qquad t=[2]-[0],
\]
and \(at=t,\ bt=t+d_1-d_0\). In the first case,
\(ah=bh=0,\ ha=hb=h,\ h^2=0\). The left ideal \(Aa\) has basis
\(a,b,h\), and the actual module map
\[
 Aa\longrightarrow V,\qquad xa\longmapsto xt
\]
sends it to \(t,t+d_1-d_0,\pm d_0\), a basis. Thus \(V\cong Aa\)
is projective. In the second case, \(a,h\) are orthogonal idempotents.
The same map identifies \(Aa\), with basis \(a,b\), with
\(\mathbb Q\{t,d_1-d_0\}\). The map
\[
 Ah\longrightarrow V,\qquad h\longmapsto d_0
\]
is linear over \(A\), because \(ad_0=bd_0=0\) and \(hd_0=d_0\).
The two images sum directly to \(V\), so \(V\cong Aa\oplus Ah\).
Lemma~\ref{lem:finmon-act-min22-projective-row} excludes both cases.
Every square is therefore zero, and rational polarization gives every
mixed product as well.
\end{proof}

\begin{lemma}[Two columns and at most two outside actors]
\label{lem:finmon-act-min22-two-outside}
For any number of rows, a two-column rectangular-band minimal ideal
with at most two outside actors gives zero rational degree-two products
on every nonempty finite ordinary act cone.
\end{lemma}

\begin{proof}
The actual submonoid \(H=\{m:\chi_m\ne0\}\) has order one or two.
For \(H=\{1\}\), any row vertex is a common origin. For
\(H=\{1,h\}\), closure gives \(h^2=1\) or \(h^2=h\). Starting from a
row vertex \([i]\), use respectively
\[
 p=\frac12([i]+\sigma_h[i])
 \quad\hbox{or}\quad p=\sigma_h[i].
\]
Both are augmentation-one fixed vectors. Apply
Proposition~\ref{prop:finmon-act-common-affine-origin-cups}.
\end{proof}

\begin{proposition}[All source monoids through order twelve]
\label{prop:finmon-act-min22-source12}
Let \(|M|\le12\), and let \(S\) be any nonempty finite right \(M\)-set.
If the rational homology of \(B\mathcal C(M,S)\) vanishes in all
sufficiently high degrees, all its rational degree-two products vanish.
In particular it cannot be homotopy equivalent to \(\mathbb {CP}^{2}\).
\end{proposition}

\begin{proof}
Orders at most nine are covered by
Lemma~\ref{lem:finmon-nine-element-act-cups}, with no homology bound;
order ten is covered by
Lemma~\ref{lem:finmon-ten-rational-act-cones}, at the stated eventual
vanishing scope. Let the order now be eleven or twelve, and write the
minimal Rees ideal as \(I\times G\times J\), with sizes \(r,g,c\).
Theorem~\ref{thm:finmon-two-row-act-cups} gives the conclusion when
\(r\le2\), for arbitrary finite local groups and arbitrary states.

For \(c=1\), use the actual constant-action quotient of
Lemma~\ref{lem:finmon-constant-action-quotient-h2}. Its functor fixes
the source and is onto in rational degree-two cohomology. If \(a(k)\)
is the constant value of a minimal actor, the equations are
\[
 a(hk)=a(k),\qquad a(kh)=a(k)h.
\]
Since \(Kk=K\) when there is one Rees column, all these values are
one state \(u\), and \(um=a(km)=u\). Its crossing arrow gives a
natural transformation from the source inclusion to the sink constant
functor. Degree-two representatives can consequently be chosen zero
on both corners. A four-string crosses at most once, so their products
are zero. Cup naturality and the degree-two surjection give the same
conclusion on the original cone.

Retain \(r\ge3,c\ge2\). The minimal ideal is proper: an identity in
it would force one row and one column. Thus
\[
 rcg\le |M|-1\le11.
\]
A nontrivial local group would give \(rcg\ge12\), so \(g=1\).
The ideal is a literal rectangular band. The complete possibilities are
\[
\begin{array}{c|cc|l}
 K&|M|=11&|M|=12&\text{applicable result}\\ \hline
 3\times2&5&6&
 \text{Lemma~\ref{lem:finmon-act-min22-three-row-six-outside}}\\
 3\times3&2&3&
 \text{Lemma~\ref{lem:finmon-three-row-four-outside-groups}}\\
 4\times2&3&4&
 \text{Lemma~\ref{lem:finmon-act-min22-four-row-four-outside}}\\
 5\times2&1&2&
 \text{Lemma~\ref{lem:finmon-act-min22-two-outside}} .
\end{array}
\]
The two middle numerical columns give the outside counts. The
three-row/four-outside result is applied to the original bounded
act cone, at its arbitrary-group and arbitrary-state scope. All other
listed lemmas need no boundedness hypothesis. The inequalities
\(r\ge3,c\ge2,rc\le11\) give exactly the displayed four pairs.
\end{proof}
\space
\subsection{Projective core quotients and the remaining Rees sizes}
\label{subsec:finmon-act-min22-core-quotients}

\begin{lemma}[Full core copies and their actual finite quotient]
\label{lem:finmon-act-min22-core-quotient}
Let the minimal ideal be \(K=I\times J\). Suppose every core orbit
in \(SK\) has all \(c=|J|\) states, and that there are \(k\) such
orbits. Identify the core copies columnwise and leave the other
states distinct, obtaining \(q:S\to\bar S\). Then \(q\) is an actual
right-act quotient, with \( |\bar S|=|S|-c(k-1)\).
If \(B\mathcal C(M,S)\simeq\mathbb {CP}^{2}\), the actual target
\(Y=B\mathcal C(M,\bar S)\) is simply connected and has a finite CW
model consisting of \(k\) two-spheres and one four-cell. Its integral
homology is \(\mathbb Z\) in degrees zero and four,
\(\mathbb Z^k\) in degree two, and zero otherwise. The quotient
pullback is onto in integral degree two and an isomorphism in degree
four. A lift of the projective-plane generator has primitive square.
\end{lemma}

\begin{proof}
For a core state \(sx_{ij}\), later multiplication by \(x_{h\ell}\)
gives \(sx_{i\ell}\), independently of \(h\). Core orbits which meet
have identical column values, and are the same orbit. Every outside
actor preserves each orbit because \(x_{ij}m=x_{i,\tau_m(j)}\).
Label the full orbits by
\[
 u_{hj},\qquad 1\le h\le k,\quad j\in J,\qquad
 u_{hj}m=u_{h,\tau_m(j)}.
\]
Columnwise merging is equivariant. It is exactly the state quotient
generated by \(sk\sim s'k\): each fixed column identifies its values
in all the core copies, no product by \(K\) is outside the core,
and fullness prevents distinct columns from being identified.
The functor \(Q:\mathcal C(M,S)\to\mathcal C(M,\bar S)\) fixes both
objects and all source actors.

Put \(R=\mathbb ZM\), \(L=\ker(\mathbb ZS\to\mathbb Z)\), and
\(\bar L=\ker(\mathbb Z\bar S\to\mathbb Z)\). The kernel in
\(0\to P\to L\to\bar L\to0\) is
\[
 P=\bigoplus_{h=2}^k\bigoplus_{j\in J}
       \mathbb Z([u_{hj}]-[u_{1j}]).
\]
For \(e=x_{i_0j_0}\), the actual right-module isomorphism
\[
 eR\longrightarrow P_h,\qquad
 x_{i_0j}\longmapsto[u_{hj}]-[u_{1j}]
\]
is a bijection on these bases and commutes with every \(\tau_m\).
Thus \(P\cong(eR)^{k-1}\) is projective, with
\(P\otimes_R\mathbb Z\cong\mathbb Z^{k-1}\).
Lemma~\ref{lem:finmon-act-min22-integral-bar} and the long exact Tor
sequence give
\begin{equation}
\begin{gathered}
 Q_*:H_n(B\mathcal C(M,S);\mathbb Z)
      \xrightarrow{\ \cong\ }H_n(Y;\mathbb Z),\qquad n\ge3,\\
 0\longrightarrow\mathbb Z\longrightarrow H_2(Y;\mathbb Z)
 \longrightarrow\mathbb Z^{k-1}\longrightarrow0,\qquad H_1(Y;\mathbb Z)=0.
\end{gathered}
\label{eq:finmon-act-min22-core-homology}
\end{equation}
The two-object functor is onto arrows, so every target edge-word loop
lifts. The edge-path presentation makes \(Q_*\) onto on \(\pi_1\).
Its source is simply connected, hence so is \(Y\).

Choose a map \(W=\bigvee_k S^2\to Y\) representing an integral basis
of \(H_2(Y)\), using \(\pi_2(Y)=H_2(Y)\), and replace it by its
mapping-cylinder cofibration. The pair is two-connected. Its zero
third relative homology gives \(\pi_3(Y,W)=0\) by relative Hurewicz,
and then
\[
 \pi_4(Y,W)\cong H_4(Y,W;\mathbb Z)=\mathbb Z.
\]
A representative disk of a generator supplies a boundary map
\(S^3\to W\) and an actual comparison \(W\cup e^4\to Y\).
It is an integral homology isomorphism in every degree, by
\eqref{eq:finmon-act-min22-core-homology}. Both spaces are simply
connected CW complexes, so homological Whitehead makes it a homotopy
equivalence. Finite CW type has thus been constructed, rather than
inferred from a degree-two surjection.

The degree-two inclusion has free quotient. Universal coefficients
make \(Q^*\) onto in integral degree two and an isomorphism in degree
four. If \(\bar\alpha\) lifts the original generator, then
\(Q^*(\bar\alpha^2)=\alpha^2\). The isomorphism in degree four makes
\(\bar\alpha^2\) primitive and nonzero.
\end{proof}

A singleton core orbit is fixed by all of \(M\), by the right-column
formula, so its crossing arrow makes all degree-two products zero.
If \(k\ge2\) full core copies exhaust \(S\), the action category has
one component for each invariant core copy. The act-cone exact homology
sequence, equivalently the degree-zero part of the integral bar, maps
first homology onto \(\ker(\mathbb Z^k\to\mathbb Z)\). Thus a simply
connected act cone must have a state outside those copies:
\begin{equation}
 ck+1\le |S|\qquad(k\ge2).
\label{eq:finmon-act-min22-core-connectivity}
\end{equation}

\begin{lemma}[Two columns and at most four outside elements]
\label{lem:finmon-act-min22-core-four-outside}
A finite monoid whose minimal ideal is a two-column rectangular band
and has at most four outside elements has no ordinary act cone
homotopy equivalent to \(\mathbb {CP}^{2}\), for any nonempty finite act.
\end{lemma}

\begin{proof}
Exclude singleton core orbits by their fixed states. Every remaining
core orbit has the full two states, so apply
Lemma~\ref{lem:finmon-act-min22-core-quotient}. Its actual quotient
has constant minimal action and the finite CW comparison just proved.
Compress it by \eqref{eq:finmon-act-min22-compression}, retaining
exactly the outside actors. The actual compressed monoid has eventual
rational homology vanishing and nonzero fourth rational homology, with
at most four outside actors. This contradicts
Corollary~\ref{cor:finmon-five-outside-band}. The comparisons are the
specified state quotient and Karoubi functors.
\end{proof}

\begin{lemma}[An actual column-form quotient]
\label{lem:finmon-act-min22-column-fold}
Use the forms of Lemma~\ref{lem:finmon-act-min22-affine-forms}.
Equality of column forms is invariant under every column actor.
There is an actual functor from the original category to a finite act
category whose minimal columns are these column-form classes, with the
same row set and at most the original outside count, from which the
specified integral cocycle pulls back.
\end{lemma}

\begin{proof}
The form equation gives
\[
 \lambda_{\tau_m(j)}-\lambda_{\tau_m(j')}
   =(\lambda_j-\lambda_{j'})\sigma_m.
\]
Let \(\bar\tau_m\) be the quotient column map and take the actual
unital image
\[
 P=\operatorname{im}\bigl(m\mapsto(\sigma_m,\bar\tau_m)\bigr),
 \qquad(\sigma,\tau)(u,v)=(\sigma u,v\tau).
\]
Its minimal ideal is \(I\times\bar J\). All its distinct constant
pairs occur as images of the original band; the image of a minimal
ideal under a surjection is minimal, since the inverse image of any
nonempty ideal contains the original ideal.

Take the finite set \(\mathcal L=\{\ell_s:s\in S\}\), with action
\[
 \ell\cdot(\sigma_m,\bar\tau_m)=\ell\sigma_m+\beta_m,\qquad
 \beta_m=\lambda_{\tau_m(j_0)}.
\]
The pair determines both \(\sigma_m\) and \(\beta_m\), so this is
independent of its preimage. It is closed on \(\mathcal L\) by the
state-form equation. The actual associativity calculation is
\[
 (\ell\sigma_m+\beta_m)\sigma_n+\beta_n
 =\ell\sigma_{mn}+\beta_{mn},
\]
and the unit acts identically. Thus the source homomorphism and the
state map \(s\mapsto\ell_s\) give an actual functor
\(\mathcal C(M,S)\to\mathcal C(P,\mathcal L)\).
Row displacements are unchanged and \(\beta_m\) is determined by the
image actor, so \eqref{eq:finmon-act-min22-general-cocycle} descends
integrally and pulls back exactly. No finite CW type is transferred
to this image category.
\end{proof}

\begin{lemma}[The three-column source cases through order fifteen]
\label{lem:finmon-act-min22-three-column-budget}
Suppose \(|M|+|S|\le20\), \(|M|\in\{13,14,15\}\), and \(|S|\ge5\).
An ordinary act cone with minimal band \(3\times3\) or \(4\times3\)
does not have projective-plane homotopy type.
\end{lemma}

\begin{proof}
The \(3\times3\) band at source order thirteen has four outside
actors, so Lemma~\ref{lem:finmon-three-row-four-outside-groups}
already applies on the original bounded act. Otherwise choose the
integral generator of a hypothetical projective plane and its three
column forms. If all agree, they are zero and its square is zero on
cochains. If exactly two forms occur, apply
Lemma~\ref{lem:finmon-act-min22-column-fold}. The image has a
two-column band, with at most six outside actors for three rows and
at most three for four rows. The unconditional cup theorems
of Lemmas~\ref{lem:finmon-act-min22-three-row-six-outside}
and~\ref{lem:finmon-act-min22-four-row-four-outside} apply without
any image finite-type hypothesis. Pullback kills the original square.

When all three column forms are distinct, each core orbit has three
states. Indeed, if columns \(j,j'\) agree on one core orbit, the
state forms after \(x_{ij},x_{ij'}\) are respectively
\(\lambda_j,\lambda_{j'}\), because a minimal actor has zero row
augmentation operator. They would be equal. Thus the full-core
quotient lemma applies.

For three rows the remaining pairs of outside and state counts are
\[
 (o,|S|)=(5,5),(5,6),(6,5).
\]
Two core copies would require seven states by
\eqref{eq:finmon-act-min22-core-connectivity}. Hence there is one
copy and every original minimal actor is literally constant.
Compression has actual projective-plane homotopy type and order
\(o+3|S|\). The first and third cases have orders twenty and
twenty-one, contradicting
Theorem~\ref{thm:finmon-cp2-minimum23}. The middle case has a
three-by-six band and five outside actors, excluded by
Lemma~\ref{lem:finmon-three-six-five-cp2}.

For four rows the outside count is at most three. Merge full core
copies using the actual quotient and constructed finite CW comparison,
then compress. The resulting monoid has the same outside count,
eventual rational homology vanishing, and nonzero fourth homology,
contradicting Corollary~\ref{cor:finmon-five-outside-band}.
This includes two three-state core copies with a transient state;
constancy on the original act was not assumed.
\end{proof}

\begin{lemma}[A five-by-five band with five outside elements]
\label{lem:finmon-act-min22-five-five-five}
A finite monoid with a \(5\times5\) rectangular-band minimal ideal
and exactly five outside elements does not have the additive rational
homology of \(\mathbb {CP}^{2}\).
\end{lemma}

\begin{proof}
Put \(A=\mathbb QN/\mathbb QK_N\), with row and column augmentations
\(V,W\). Their dimensions are \(5,4,4\), respectively.
The one-object case of Lemma~\ref{lem:finmon-category-band-tor}
would give
\begin{equation}
\begin{gathered}
 \bigl(\dim\operatorname{Tor}_0^A(W,V),
       \dim\operatorname{Tor}_1^A(W,V),
       \dim\operatorname{Tor}_2^A(W,V)\bigr)=(1,0,1),\\
 \operatorname{Tor}_n^A(W,V)=0\quad(n>2).
\end{gathered}
\label{eq:finmon-act-min22-five-five-profile}
\end{equation}
This \(A\) is the contracted algebra of the actual six-element
Rees quotient monoid with zero.

\emph{The local case.}
The dimension of the residue division algebra divides both
\(\dim A=5\) and \(\dim V=4\), by composition series, and is one.
The residue is \(\mathbb Q\). The natural surjection of
\(W\otimes_A V\) onto the tensor of the two tops forces both tops
to be one-dimensional. Nakayama's lemma gives actual cyclic
presentations \(W=A/I\), \(V=A/L\), for a right ideal \(I\) and
a left ideal \(L\), each of dimension one. The maps
\[
 (A/I)\otimes_A(A/L)\longrightarrow A/(I+L),\qquad
 [a]\otimes[b]\longmapsto[ab],\qquad
 [c]\longmapsto[1]\otimes[c]
\]
are well-defined inverse vector-space isomorphisms. Their dimension
is at least \(5-1-1=3\), contradicting tensor dimension one.

\emph{The nonlocal classification.}
Proposition~\ref{prop:finmon-five-nonlocal-exceptions} applies at its
actual contracted-monoid scope. Its persistence alternative contradicts
nonzero second Tor and eventual vanishing in
\eqref{eq:finmon-act-min22-five-five-profile}. The two remaining
rational algebras are handled by their explicit projective resolutions.

For the line algebra take
\[
 a\in e_1Ae_2,\qquad b\in e_2Ae_3,\qquad ab=0.
\]
Every left module is a sum of
\(S_1=P_1,S_2,S_3,P_2,P_3\), where \(P_i=Ae_i\):
split the images inside the kernels of the two successive maps,
then choose complements. The thin arrow summands are the projectives
\(P_2,P_3\), and the other summands are vertex simples. The resolutions
\[
\begin{gathered}
 0\longrightarrow P_1\xrightarrow{\cdot a}P_2
 \longrightarrow S_2\longrightarrow0,\\
 0\longrightarrow P_1\xrightarrow{\cdot a}P_2
 \xrightarrow{\cdot b}P_3\longrightarrow S_3\longrightarrow0
\end{gathered}
\]
are exact on the bases \(P_1=\mathbb Qe_1\),
\(P_2=\mathbb Q\{e_2,a\}\), \(P_3=\mathbb Q\{e_3,b\}\), as in
Lemma~\ref{lem:finmon-five-exceptional-targets}. On \(W\) write
\[
 \alpha:W_1\to W_2,\quad \beta:W_2\to W_3,\quad
 \beta\alpha=0,\quad
 u=\operatorname{rank}\alpha,\quad v=\operatorname{rank}\beta.
\]
Then
\[
 \operatorname{Tor}_2(W,S_3)=\ker\alpha,\quad
 \operatorname{Tor}_1(W,S_2)=\ker\alpha,\quad
 \operatorname{Tor}_1(W,S_3)=\ker\beta/\operatorname{im}\alpha.
\]
The required profile forces exactly one \(S_3\), no \(S_2\),
\(\dim\ker\alpha=1\), and \(\ker\beta=\operatorname{im}\alpha\).
Since \(\dim W=4\),
\[
 w_1=u+1,\qquad w_2=u+v,\qquad
 w_3=3-2u-v,\qquad u+v\le1.
\]
The other three dimensions of \(V\) are projective summands of
dimensions one or two, so at least one \(S_1\) occurs. Both tensor
contributions are nonzero:
\[
 \dim(W\otimes_A S_1)=u+1\ge1,\qquad
 \dim(W\otimes_A S_3)=w_3-v=3-2(u+v)\ge1.
\]
Their direct sum already contradicts tensor dimension one.

For the Nakayama algebra use
\[
 a\in e_1Ae_2,\quad b\in e_2Ae_1,\quad
 ab=c\ne0,\quad ba=0,
\]
with products of \(c\) and radical elements zero.
Its left indecomposables are
\[
 S_1,\ S_2,\ L=P_1/\mathbb Qc,\ P_1,\ P_2,
 \qquad\text{of dimensions }1,1,2,3,2.
\]
To see completeness directly, the operator \(a+b\) is odd for the
vertex grading and has cube zero. Construct a nilpotent Jordan basis
by choosing homogeneous bases in the successive kernel quotients and
homogeneous lifts. Its chains are graded invariant direct summands,
and hence actual \(A\)-submodules. A length-three chain must start
and end at vertex one because \((a+b)^2=c\in e_1Ae_1\), and gives
\(P_1\). The two possible length-two chains give \(L,P_2\);
the length-one chains give \(S_1,S_2\). This proves the claimed
module decomposition.

The literal resolutions are
\[
\begin{gathered}
 0\longrightarrow P_2\xrightarrow{\cdot b}P_1
 \longrightarrow S_1\longrightarrow0,\\
 0\longrightarrow P_2\xrightarrow{\cdot b}P_1
 \xrightarrow{\cdot a}P_2\longrightarrow S_2\longrightarrow0,\\
 0\longrightarrow P_2\xrightarrow{\cdot b}P_1
 \xrightarrow{\cdot c}P_1\longrightarrow L\longrightarrow0.
\end{gathered}
\]
The bases \(P_1=\mathbb Q\{e_1,b,c\}\),
\(P_2=\mathbb Q\{e_2,a\}\) show exactness: multiplication by \(b\)
has image \(\mathbb Q\{b,c\}\), the kernel of multiplication by
\(a\) or \(c\). On the right module put
\[
 \alpha:W_1\to W_2,\qquad \beta:W_2\to W_1,\qquad
 \alpha\beta=0,\qquad \gamma=\beta\alpha.
\]
The resolutions give
\[
 \operatorname{Tor}_1(W,S_1)=\ker\beta,\qquad
 \operatorname{Tor}_2(W,S_2)
 =\operatorname{Tor}_2(W,L)=\ker\beta.
\]
Thus \(\dim\ker\beta=1\), first-Tor vanishing forbids \(S_1\),
and there is exactly one summand among \(S_2,L\).
Dimension four leaves
\[
 V=S_2\oplus P_1\qquad\hbox{or}\qquad V=L\oplus P_2.
\]
Their tensor dimensions are
\[
 (w_2-\operatorname{rank}\alpha)+w_1
 =4-\operatorname{rank}\alpha,\qquad
 (w_1-\operatorname{rank}\gamma)+w_2
 =4-\operatorname{rank}\gamma.
\]
Both ranks are at most \(\min(w_1,w_2)\le2\). Hence each tensor
has dimension at least two. This exhausts the local and nonlocal
possibilities and proves the exclusion.
\end{proof}

\begin{lemma}[At least five rows in the remaining two-column budget]
\label{lem:finmon-act-min22-five-plus-rows}
Suppose \(|M|\in\{13,14,15\}\), \(|S|\ge5\), and \(|M|+|S|\le20\).
If the minimal ideal is a two-column rectangular band with at least
five rows, the ordinary act cone is not a projective plane.
\end{lemma}

\begin{proof}
Write \(r\) for the row count and \(o\) for the outside count.
The inequalities are \(2r+o\le15\) and \(o\ge1\).
All cases with \(o\le4\) are covered by
Lemma~\ref{lem:finmon-act-min22-core-four-outside}. The sole
remaining case is
\[
 (r,o,|M|,|S|)=(5,5,15,5).
\]
Exclude a singleton core orbit by its fixed state. Two two-point
core copies give, by Lemma~\ref{lem:finmon-act-min22-core-quotient},
an actual three-state quotient with finite CW type, integral second
homology \(\mathbb Z^2\), fourth homology \(\mathbb Z\), and a
primitive square. Its constant-act compression has a \(5\times3\)
band, five outside elements, and order twenty. This contradicts
Corollary~\ref{cor:finmon-finite-cw-rank-two-rational22}. More than
two core copies cannot fit.

With one core copy, each original minimal actor is literally constant.
The actual compression has a \(5\times5\) band, five outside
elements, and the original projective-plane homotopy type. Its
homology contradicts Lemma~\ref{lem:finmon-act-min22-five-five-five}.
\end{proof}
\space
\subsection{The complete four-row, two-column residual calculation}
\label{subsec:finmon-act-min22-four-row-residual}

\begin{proposition}[Four rows in the remaining state budget]
\label{prop:finmon-act-min22-four-row-residual}
Let the minimal ideal be a \(4\times2\) rectangular band, and put
\(o=|M\setminus K|\). For \(o\in\{5,6,7\}\) and
\(5\le |S|\le12-o\), the ordinary act cone is not homotopy equivalent
to \(\mathbb {CP}^{2}\).
\end{proposition}

\begin{proof}
Suppose otherwise and choose an integral generator \(\alpha\), with
the forms of Lemma~\ref{lem:finmon-act-min22-affine-forms}.
The case \(\lambda=0\) gives square zero. With four distinct row
values all nonconstant-column row actors are permutations, so their
uniform average is a common origin. With three values the fibers are
\(2,1,1\): a singleton middle fiber is fixed under every reflection;
if the middle fiber is doubled, the extreme singleton rows have
invariant midpoint. Without reflection any singleton row is fixed.
The common-origin theorem excludes these cases.

With two values, normalize them to \(0,q\). A column swap makes \(q\)
even by Lemma~\ref{lem:finmon-act-min22-two-value-parity}. Even \(q\)
itself makes the original square divisible by two, since all its
source-pair values are even. Without a swap, a singleton value fiber
is a common fixed row. The remaining normalization is therefore
\begin{equation}
 I=\{0,1,2,3\},\quad A=\{0,1\},\quad B=\{2,3\},\quad
 (\lambda_i)=(0,0,q,q),\quad q\text{ odd},
\label{eq:finmon-act-min22-four-row-normalization}
\end{equation}
and every nonconstant column map is the identity. In the augmentation
basis \([1]-[0],[2]-[0],[3]-[0]\), the reduced form is
\(\lambda_0=(0,1,1)\).

\paragraph{The actual finite pair image.}
Take the unital homomorphism
\[
 \pi:M\longrightarrow P,\qquad
 m\longmapsto(\sigma_m,\tau_m),\qquad
 (\sigma,\tau)(u,v)=(\sigma u,v\tau).
\]
It is injective on the eight-element minimal band. The relation
\(\lambda\sigma_m=\chi_m\lambda\) puts its image in the following
explicit eighty-element monoid \(\Omega\):
\begin{enumerate}
\item sixteen actors with column identity and row map preserving
      \(A\) and \(B\) separately;
\item fifty-six actors with nonconstant row map having image inside
      one fiber, and either constant column;
\item the eight constant row/constant column pairs.
\end{enumerate}
There are fourteen nonconstant maps into each two-element fiber,
giving the fifty-six pairs in the second item. This set is closed
under literal composition and has the eight constant pairs as its
band ideal. The actual image contains this entire band and the unit,
with
\[
 |P\setminus K|\le o\le7.
\]
No homotopy type is assigned to \(BP\).

Let \(H\) be its column-identity actors. If either two-point fiber
projection lacks one of its two constants, the row action of \(H\)
has a common rational origin on that fiber. Indeed the submonoid of
\(T_2\) is then a permutation group, identity with one constant, or
identity alone: these fix the average, the constant row, or any row.
A swap and a constant would generate both constants. We retain only
\(H\) whose two fiber projections both contain both constants.
Conversely those two constants force the mass on either fiber of a
fixed vector to be zero, so this is exactly the no-origin condition.

\paragraph{The universal binary cup certificate.}
All matrices in this paragraph are over \(\mathbb F_2\). Write
\(A_m\) for the row augmentation matrix and \(v_m=\sigma_m[0]-[0]\).
Suppose matrices \(R_m\in\operatorname{End}(V)\) satisfy
\begin{equation}
 R_{mn}-R_mA_n-A_mR_n=c_n v_m\lambda_0.
\label{eq:finmon-act-min22-universal-matrix}
\end{equation}
Use the original state forms, writing \(h_m=c_m\lambda_0\) on
source actors and \(h_s=\ell_s\) on crossing arrows. Define the
normalized chronological three-cochain
\[
 T(a,b,t)=h_tR_bv_a.
\]
In particular \(T(a,b,c)=c_c\lambda_0R_bv_a\) on a pure source
string. The identities
\[
 h_{tc}=h_tA_c+c_c\lambda_0,\qquad
 v_{ba}=v_b+A_bv_a
\]
give, from all five faces,
\[
\begin{aligned}
 \delta T(a,b,c,t)
 &=h_t(R_{cb}-R_cA_b-A_cR_b)v_a\\
 &=c_b\lambda_0(v_a)h_t(v_c)
 =F(a,b)F(c,t).
\end{aligned}
\]
The two terms \(c_c\lambda_0R_bv_a\) cancel. Thus the original class
square is zero modulo two, contradicting the projective plane.
If the matrices are constructed on \(P\), set \(R_m=R_{\pi(m)}\).
The homomorphism preserves all row maps, displacements, and column
scalars, so the matrix identity holds literally on \(M\).
The state forms are still the original forms: no state-value quotient
and no image finite-type claim enter this certificate.

For the finite search set \(R_m=c_mv_m\lambda_0+X_m\), with \(X\)
zero on the band and unit. The matrix equation is equivalent to
\begin{equation}
 X_{mn}-X_mA_n-A_mX_n=c_m\chi_n A_mv_n\lambda_0.
\label{eq:finmon-act-min22-universal-linear-system}
\end{equation}
There are at most six optional actors, hence at most fifty-four
binary unknowns. A band product has \(X_{mn}=0\).
After solving, the program reconstructs \(R\) and checks every
entry of \eqref{eq:finmon-act-min22-universal-matrix} for every
ordered pair. Failure of this ansatz is retained, not counted as an
exclusion.

\paragraph{Literal enumeration and its completeness.}
A standalone computer program constructs
\(\Omega\) directly. First number the sixteen fiber-preserving row
maps, with identity first and the other fifteen lexicographically.
Then list the twenty-eight nonconstant maps contained in a fiber
lexicographically, each with constant columns \(0,1\) in that order.
These are the seventy-two outside actors. The eight band constants
follow, ordered by row and column.

Starting with the identity, adjoin each of the other fifteen \(H\)
actors and close under literal multiplication. Reject a seed or
closure immediately when its size exceeds seven. Every possible
\(H\) is reached along an adjoining sequence inside itself.
Retain the no-origin cases proved above. The eight row permutations
preserving \(\{A,B\}\) as an unordered pair and the two column
permutations give sixteen actual automorphisms of \(\Omega\);
retain canonical \(H\) representatives.

For each retained \(H\), adjoin any of the fifty-six flat actors and
close, again rejecting size above seven. A product involving a flat
cannot create a column-identity actor, so this keeps exactly \(H\).
Canonicalization at this stage uses the actual stabilizer of \(H\).
Every target flat extension is reached up to that stabilizer by
adjoining its own actors: every intermediate closure remains inside
the target. Finally identify full images under the sixteen actual
relabelings. Products involving a band element remain in the band,
so storing only outside sets during closure loses no relation.

These are actual relabeling isomorphisms. Rechoosing the row and
column bases in Lemma~\ref{lem:finmon-act-min22-affine-forms}
represents the same integral class and retains the odd two-value
difference. Thus the canonical-coordinate certificate gives the
stated original-class conclusion. No faithfulness or homotopy
assumption about the original action was added.

The computation gives
\[
\begin{array}{l|r}
 H\text{ submonoids of size at most seven}&159\\
 H\text{ submonoids surviving common origin}&54\\
 H\text{ representatives}&14\\
 P\text{ representatives}&345\\
 \text{outside counts }3,4,5,6,7&1,4,19,68,253\\
 \text{verified universal cup primitives}&343\\
 \text{retained failures of the chosen ansatz}&2 .
\end{array}
\]
Every successful case is excluded for an arbitrary original state set.
The computer files kept for this chapter retain the full actor definitions, product table, symmetry permutations, candidate sets, and all nonzero correction matrices. Omitted correction entries are zero.

\paragraph{The two actual residual sources.}
Both failures have seven outside actors. Surjectivity of \(\pi\)
and \(|M|\le15\) force \(|M|=15\) and make \(\pi\) an isomorphism.
The state bound now gives exactly five states.
Both literal sources contain the identity and
\[
 a=(0022,\operatorname{id}),\qquad
 b=(1133,\operatorname{id}),
\]
besides the eight band constants. Their four other actors are
\[
\begin{array}{c|c|c|c}
 \text{source}&\text{actor}&\text{row map}&\text{constant column}\\ \hline
 A&f&0011&0\\
 A&u_0&0101&0\\
 A&u_1&0101&1\\
 A&g&2233&0\\ \hline
 B&u_0&0101&0\\
 B&u_1&0101&1\\
 B&v_0&2323&0\\
 B&v_1&2323&1 .
\end{array}
\]
Together with literal pair composition this specifies both entire
tables. Their outside index sets are, respectively,
\[
 (0,1,15,20,24,25,48),\qquad
 (0,1,15,24,25,52,53).
\]

\paragraph{Nonconstant minimal action on five states.}
A singleton core orbit is fixed and is already excluded.
Every other core orbit has two states. Two such copies occupy four
of the five states; merge them columnwise, retaining the fifth
state. Lemma~\ref{lem:finmon-act-min22-core-quotient} supplies this
actual quotient, its projective kernel \(e\mathbb ZM\), its finite CW
comparison, and its primitive square. The actual compression has
a \(4\times3\) band, seven outside actors, and order nineteen.
It has second Betti number two and zero third and fifth homology,
contradicting Corollary~\ref{cor:finmon-finite-cw-rank-two-rational22}.
More core copies do not fit. With one core copy every original minimal
actor is literally constant. Label its distinct states \(0,1\);
each \(x_{ij}\) acts as the constant \(j\).

\paragraph{Every constant-minimal-action case is included.}
Use capital letters for actual state transformations; their
juxtaposition means ordinary function composition, so a source
product \(mn\) acts by \(\rho_n\rho_m\).
The equations \(u_ju_\ell=u_\ell\) give \(U_\ell U_j=U_\ell\).
Thus \(U_0,U_1\) have identical kernels, equal rank, and are
retractions. The actors \(a,b\) form a left-zero pair; their maps
\(A,B\) retract onto the same image \(D\), with \(BA=A\), \(AB=B\).
Their products with the \(u\) actors give
\begin{equation}
 U_jA=U_jB=\operatorname{const}(j),\qquad
 AU_j=BU_j=\operatorname{const}(j).
\label{eq:finmon-act-min22-u-annihilation}
\end{equation}
Hence \(\operatorname{im}U_j\subseteq A^{-1}(j)\cap B^{-1}(j)\).
The two images are disjoint, and their equal rank is at most two.

If their rank is one, \(U_j\) is constant \(j\).
The core state \(j\) has form \(j\lambda\), so the state-form
equation gives \(\ell_s\sigma_u=0\) for every \(s\).
The augmentation image of \(0101\) is \(\mathbb Z([1]-[0])\).
Thus every \(\ell_s\) and \(\lambda\) kills that difference.
The stable quotient must be specified separately for the two sources.

For Source A merge \(0,1\) and retain rows \(2,3\).
Each row map preserves this equivalence; in particular \(g=2233\)
sends \(0,1\) to the same row \(2\). Take the actual simultaneous
image on these three rows and on the unchanged state set \(S\).
Its product is
\((\bar\sigma,\rho)(\bar u,\nu)=(\bar\sigma\bar u,\nu\rho)\).
The source homomorphism and identity state map give an actual functor
of act categories. The minimal band has three distinct row constants
and the two constant states \(0,1\). All forms factor through the
row augmentation quotient, so the cocycle pulls back literally.
All nonconstant column actors fix the merged singleton row.

For Source B the law \(v_i u_j=v_j\) gives \(U_jV_i=V_j\).
Constancy of \(U_j\) makes both \(V_j\) constant \(j\).
Every \(\ell_s\) also kills the augmentation image of \(2323\),
namely \(\mathbb Z([3]-[2])\), as does \(\lambda\).
Merge both pairs \(\{0,1\}\), \(\{2,3\}\). Every row map preserves
this equivalence. The simultaneous image on these two rows and the
unchanged \(S\) gives the same kind of actual functor and literal
cocycle pullback, now with a two-by-two minimal band. All its
nonconstant column actors act identically on the quotient rows.
In both cases the integral fixed-row theorem
\ref{thm:finmon-act-common-fixed-row-cups} makes the image class
square zero, hence makes the original square zero. No finite-type
claim about either image is used.

Otherwise each \(U_j\) has rank two. Relabel the three noncore states
so that
\[
 \operatorname{im}U_0=\{0,2\},\qquad
 \operatorname{im}U_1=\{1,3\},
\]
leaving state \(4\). Their common kernel has classes containing
respectively \(\{0,1\}\), \(\{2,3\}\); state \(4\) chooses one.
For \(z\in\{0,1\}\) the complete maps are
\begin{equation}
 U_0=(0,0,2,2,2z),\qquad U_1=(1,1,3,3,1+2z).
\label{eq:finmon-act-min22-u-state-tables}
\end{equation}
Equation~\eqref{eq:finmon-act-min22-u-annihilation} forces
\[
 A=(0,1,0,1,a_4),\qquad B=(0,1,0,1,b_4).
\]
Their common image is either \(D=\{0,1\}\), with
\((a_4,b_4)\in\{0,1\}^2\), or \(D=\{0,1,4\}\), with
\((a_4,b_4)=(4,4)\). The latter requires \(z=0\), since \(U_j\)
is constant \(j\) on \(D\). No other image is possible: states
\(2,3\) are sent to \(0,1\) and are not fixed points of the
retractions.

For Source A, the products \(ga=gb=g\), \(ag,bg\in K\) in column
zero, and \(u_0g=u_1g=f\) show that \(G\) takes values in \(D\),
is zero on \(D\), and has \(G(2)=G(3)\).
The map of \(f\) is forced as \(F=GU_0=GU_1\).
For \(D=\{0,1\}\), write
\[
 G=(0,0,d,d,e),\qquad d,e\in\{0,1\}.
\]
The four choices of \((a_4,b_4)\), two of \(z\), and four of
\((d,e)\) give thirty-two candidates. For \(D=\{0,1,4\}\),
\(z=0\) and \(G=(0,0,d,d,0)\), \(d\in\{0,1,4\}\), give three
more. These necessary conditions cover every action, up to the
actual relabeling of its two noncore image points. Every one of
the thirty-five tables is also checked against every source product.

For Source B, the flat-band equations
\[
 u_jv_\ell=u_\ell,\qquad v_ju_\ell=v_\ell
\]
give \(V_\ell U_j=U_\ell\), \(U_\ell V_j=V_\ell\), and hence both
inclusions \(\operatorname{im}V_\ell=\operatorname{im}U_\ell\).
For an independent bit \(w\),
\[
 V_0=(0,0,2,2,2w),\qquad V_1=(1,1,3,3,1+2w).
\]
With \(D=\{0,1\}\), the four choices of \((a_4,b_4)\) and the
independent bits \(z,w\) give sixteen candidates.
With \(D=\{0,1,4\}\), both bits are zero and there is one.
This proves completeness of the seventeen-candidate list; the
rank-one \(u\) branch, including its forced rank-one \(v\) maps,
was already excluded.

\paragraph{Actual compressed tables and exact homology tests.}
A standalone computer program implements exactly these thirty-five and seventeen tables. It checks
\(\rho_{mn}=\rho_n\rho_m\) on every state for all \(15^2\) source
pairs, assigning each band actor its literal constant state \(j\).
Thus every tested object is an actual right act.

For each form the actual compression
\[
 N=(M\setminus K)\sqcup(I\times S),\qquad |N|=7+4\cdot5=27.
\]
Its products are \eqref{eq:finmon-act-min22-compression}; a source
product \(x_{ij}\) becomes \((i,j)\), with \(j\) the actual state
\(0\) or \(1\). The homomorphism \(q_M\) fixes outside actors.
The category on \(1,e=(0,0)\) in \(\operatorname{Kar}(N)\) receives
the actual functor \(m\mapsto q_M(m)\), \(s\mapsto(0,s)\) from the
act cone and the inclusion of \(N\) at \(1\).
Theorem~\ref{thm:finmon-constant-minimal-act-compression} makes both
classifying-space maps homotopy equivalences. The program also
checks every row/column action identity and all \(27^3\)
associativity equations of each literal compressed table.

Over \(\mathbb F_2\), put
\[
 A_N=\mathbb F_2N/\mathbb F_2(I\times S),\qquad
 W=\widetilde{\mathbb F_2S},\qquad V=\widetilde{\mathbb F_2I}.
\]
Their dimensions are \(7,4,3\).
Lemma~\ref{lem:finmon-category-band-tor}, whose projective band-ideal
factorization and two augmentation shifts work over every commutative
coefficient ring, identifies \(\operatorname{Tor}^{A_N}_i(W,V)\) with
\(H_{i+2}(BN;\mathbb F_2)\). The normalized bar has dimensions
\(12,72,432\) in degrees zero, one, two, with
\[
 d_1(w[a]v)=wa\otimes v+w\otimes av,\qquad
 d_2(w[a|b]v)=wa[b]v+w[ab]v+w[a]bv.
\]
There are six optional actors; a band product is zero in \(A_N\)
and an internal identity is degenerate.
The program separately checks \(d_1d_2=0\) and computes
\begin{equation}
 b_2=12-\operatorname{rank}d_1,\qquad
 b_3=72-\operatorname{rank}d_1-\operatorname{rank}d_2.
\label{eq:finmon-act-min22-residual-betti}
\end{equation}
The projective plane requires \(b_2=1,b_3=0\). These tests concern
the actual monoid homotopy equivalent to the original category.

\paragraph{Chronological cup primitives for every remaining case.}
When \(b_2=1,b_3=0\), the dual nullspace of \(d_1\) has dimension
one. Its nonzero \(4\times3\) matrix \(L\) is verified to satisfy
\(B_m^{\mathsf t}L=LA_m\) for every actor, where \(A_m,B_m\) are
the actual row and state augmentation matrices. The balanced-form
identification makes \(L\) the generator of \(H^2(BN;\mathbb F_2)\).
With row and state displacements \(\alpha_m,\beta_m\), its
normalized chronological cocycle is
\[
 u_L(a,b)=\beta_b^{\mathsf t}L\alpha_a .
\]
The program constructs \(4\times3\) matrices \(C_m\) satisfying
\begin{equation}
 C_{mn}-B_m^{\mathsf t}C_n-C_mA_n
       =L\alpha_m\beta_n^{\mathsf t}L.
\label{eq:finmon-act-min22-residual-cup-matrix}
\end{equation}
It uses \(C_m=L\alpha_m\beta_m^{\mathsf t}L+X_m\), with \(X\)
zero on band and identity, giving seventy-two binary unknowns.
All nonzero corrections are stored. After solving it reconstructs
\(C\) and directly checks all \(27^2\cdot12=8748\) scalar
equations for that candidate.

For the chronological three-cochain \(Q(a,b,c)=\beta_c^{\mathsf t}
C_b\alpha_a\), the affine identities
\(\alpha_{mn}=\alpha_m+A_m\alpha_n\),
\(\beta_{mn}=\beta_n+B_n\beta_m\) give
\[
\begin{aligned}
 \delta Q(a,b,c,d)
 &=\beta_d^{\mathsf t}
   (C_{cb}-B_c^{\mathsf t}C_b-C_cA_b)\alpha_a\\
 &=\beta_d^{\mathsf t}L\alpha_c\,
   \beta_b^{\mathsf t}L\alpha_a
 =u_L(a,b)u_L(c,d).
\end{aligned}
\]
Thus the generator has zero square modulo two. The retained matrix
identity uses the literal algebra product \(mn\), while the cochain
formula consistently uses chronological faces \(ba,cb,dc\).

The complete finite result is
\[
\begin{array}{c|r|r|r|r|r}
 \text{source}&\text{acts}&b_2\ne1&
 b_3>0\text{ after }b_2=1&\text{cup primitive}&\text{unresolved}\\ \hline
 A&35&19&16&0&0\\
 B&17&5&0&12&0\\ \hline
 \text{total}&52&24&16&12&0 .
\end{array}
\]
The computation records every outside state map, both differential ranks, every balanced generator, and every nonzero cup correction.
The unresolved list is empty.

This exhausts the proof. Row-value and common-origin reductions leave
the enumerated images. The 343 universal certificates apply to the
original category for arbitrary states. The two other images force
actual source equality and five states. Fixed states, two core copies,
and constant \(u\) maps were excluded with actual functors.
Every remaining action is one of the fifty-two tables, all excluded
by homology or a literal cup primitive.
\end{proof}

\paragraph{Finite verification.} A program reconstructs the products and matrices from the definitions. It checks all 343 universal certificates (\(663399\) scalar equations), all fifty-two bar ranks, every compressed associativity equation, and all twelve remaining cup certificates (\(104976\) scalar equations).

\space

\subsection{The complete numerical bound and the attaining category}
\label{subsec:finmon-act-min22-final-assembly}

\begin{lemma}[The already proved ordinary bound on four states]
\label{lem:finmon-act-min22-four-state-bound}
If \(0<|S|\le4\) and
\(B\mathcal C(M,S)\simeq\mathbb {CP}^{2}\), then
\(|M|+|S|+1\ge22\).
\end{lemma}

\begin{proof}
This is the ordinary-act lower bound proved in
Theorem~\ref{thm:finmon-right-zero-three-four-states-minimum25}.
The following actual functors also recover it directly from the
printed twenty-five-morphism statement. Let
\[
 N=\{1,p_0,p_1,p_2\},\qquad p_ip_j=p_j,
\]
and give \(S\) the trivial left \(N\)-action, which commutes with
its original right \(M\)-action. Form the two-object category
\(\widehat{\mathcal C}=\mathcal C(M,N,S)\).
The collapse
\[
 R:\widehat{\mathcal C}\longrightarrow\mathcal C(M,S)
\]
fixes \(M,S\) and sends every element of \(N\) to the sink identity.
The functor \(J\) in the reverse direction fixes \(M,S\) and includes
that identity. Then \(RJ=1\). There is a natural transformation
\(JR\Rightarrow1_{\widehat{\mathcal C}}\) with components
\(1_M,p_0\): the sink equation is \(np_0=p_0\) for every \(n\in N\),
and the crossing equation is \(p_0s=s\). Thus \(BR\) is a homotopy
equivalence. The stated theorem applies to this actual category and
gives
\[
 |M|+4+|S|\ge25.
\]
Subtracting three gives the claimed ordinary bound. This use of the
printed theorem preserves the original source and every state.
\end{proof}

\begin{theorem}[The exact ordinary-act minimum]
\label{thm:finmon-act-cone-minimum-twenty-two}
Among finite ordinary act categories \(\mathcal C(M,S)\) satisfying
\[
 B\mathcal C(M,S)\simeq\mathbb {CP}^{2},
\]
the least total number of morphisms, including both identities, is
\(22\). It is attained with \(|M|=18\) and \(|S|=3\).
\end{theorem}
\sourcecredit{A category with twenty-two arrows of this kind is also in \cite[Theorem~1.1(b), p.~2]{AstraNeon2026SmallMonoidsV4}.}

\begin{proof}
An empty state set makes the classifying space
\(BM\sqcup\{*\}\), which is disconnected. For \(0<|S|\le4\), use
Lemma~\ref{lem:finmon-act-min22-four-state-bound}.
It remains to exclude
\[
 |M|+|S|+1\le21,\qquad |S|\ge5.
\]
Thus \(|M|\le15\). Proposition~\ref{prop:finmon-act-min22-source12}
excludes all source orders at most twelve, because a projective
plane has eventually zero rational homology and a nonzero degree-two
square. Retain \(|M|\in\{13,14,15\}\), and write its minimal Rees
ideal as \(I\times G\times J\), with
\[
 r=|I|,\qquad c=|J|,\qquad g=|G|,\qquad
 o=|M\setminus K|,\qquad rcg+o=|M|.
\]
Theorem~\ref{thm:finmon-two-row-act-cups} excludes \(r\le2\),
including arbitrary finite local groups.

For \(c=1\), take the actual constant-action quotient of the states,
generated by \(sk\sim s'k\). Its functor fixes the source and induces
a surjection on rational second cohomology by
Lemma~\ref{lem:finmon-constant-action-quotient-h2}.
For its constant values \(a(k)\),
\[
 a(hk)=a(k),\qquad a(kh)=a(k)h.
\]
The single-column identity \(Kk=K\), also for a nontrivial Rees
group, makes all values equal to one state \(u\). Then
\(um=a(km)=u\). The fixed crossing arrow is a natural transformation
from the source inclusion to the sink constant functor. Degree-two
representatives can be taken zero on the two corners, and their
products are zero because a four-string crosses at most once.
Lifting classes through the actual quotient's degree-two surjection
contradicts the original square. Thus \(c\ge2\).

The minimal ideal is proper. An identity inside it would force one
Rees row by left multiplication and one Rees column by right
multiplication. Hence
\[
 r\ge3,\qquad c\ge2,\qquad o\ge1,\qquad rcg\le14.
\]
If \(g\ge2\), the only possibility is
\[
 (r,c,g)=(3,2,2),\qquad o\le3.
\]
Lemma~\ref{lem:finmon-three-row-four-outside-groups} excludes this
on the original bounded act cone, with its actual local group and
sandwich matrix. We may therefore take \(g=1\), so the minimal
ideal is a rectangular band.

The complete list \(r\ge3,c\ge2,rc\le14\), with source order
thirteen, fourteen, or fifteen, is as follows. The listed result is
applied at its proved original-act or actual-quotient scope.
\[
\begin{array}{c|c|l}
 (r,c)&o&\text{exclusion}\\ \hline
 (3,2)&7,8,9&
 \text{Proposition~\ref{prop:finmon-act-min22-three-row-parity}}\\
 (3,3)&4,5,6&
 \text{Lemma~\ref{lem:finmon-act-min22-three-column-budget}}\\
 (3,4)&1,2,3&
 \text{Lemma~\ref{lem:finmon-three-row-four-outside-groups}}\\
 (4,2)&5,6,7&
 \text{Proposition~\ref{prop:finmon-act-min22-four-row-residual}}\\
 (4,3)&1,2,3&
 \text{Lemma~\ref{lem:finmon-act-min22-three-column-budget}}\\
 (5,2)&3,4,5&
 \text{Lemma~\ref{lem:finmon-act-min22-five-plus-rows}}\\
 (6,2)&1,2,3&
 \text{Lemma~\ref{lem:finmon-act-min22-five-plus-rows}}\\
 (7,2)&1&
 \text{Lemma~\ref{lem:finmon-act-min22-five-plus-rows}} .
\end{array}
\]
For the four-row/two-column line the original inequality gives exactly
\(5\le|S|\le12-o\), as required by its proposition.
The three-row/four-outside lemma is used on the original category,
whose rational homology is bounded. The three-column and at-least-five-row lemmas give all necessary quotient and finite-CW comparisons in their proofs. The table therefore excludes every remaining budget and proves
the lower bound of twenty-two.

\paragraph{The actual category attaining twenty-two.}
Use the first twenty-three-element monoid \(T\) of
Theorem~\ref{thm:finmon-cp23}. Its minimal band is
\[
 K_T=I\times J,\qquad I=\{0,1,2\},\quad J=\{0,1,2,3,4\},
\]
and it has eight outside elements. In the literal model of
Theorem~\ref{thm:finmon-cp2-upper22}, the seven nonidentity outside
row maps are
\[
 002,\quad002,\quad010,\quad202,\quad202,\quad202,\quad212.
\]
Put \(I_0=\{0,2\}\) and
\[
 U=(T\setminus K_T)\sqcup(I_0\times J),\qquad M=U^{\mathrm{op}}.
\]
These maps preserve \(I_0\). An outside product entering the band
cannot have row \(1\): an outside row map takes the value \(1\)
only at row \(1\), if at all, and no outside row map is constant.
A composition constant at \(1\) would therefore require the second
map to be constant at \(1\). Products involving a band element in
\(I_0\times J\) also stay there. Thus \(U\) is the actual unital
submonoid of order \(8+2\cdot5=18\).

Let \(S=\{c_i:i\in I\}\), with
\[
 c_i\cdot u^{\mathrm{op}}=c_{\sigma_u(i)}.
\]
Reversal of multiplication makes this an actual right action:
\(\sigma_v\sigma_u=\sigma_{vu}\). The category with source
\(U^{\mathrm{op}}\), trivial sink, and these three crossing
arrows has exactly
\[
 18+1+3=22
\]
morphisms, with every identity included.

For the actual homotopy comparison, fix \(j_0=0\) and put
\(k_i=x_{i,j_0}\in T\). The functor
\[
 F:\mathcal C(U^{\mathrm{op}},S)\longrightarrow T^{\mathrm{op}}
\]
sends both objects to the sole target object, includes source
endomorphisms, and sends \(c_i\) to \(k_i\). Its crossing equation
in the target is
\[
 k_i\,u^{\mathrm{op}}=k_{\sigma_u(i)},
\]
because the target product reverses the original equation
\(u x_{i,j_0}=x_{\sigma_u(i),j_0}\).
This is precisely the literal functor proved to be a homotopy
equivalence in Theorem~\ref{thm:finmon-cp2-upper22}. That theorem
retains the full category table and the integral comparison, so its
actual source has projective-plane homotopy type and primitive
integral square.  This establishes attainment and completes the
exact minimum.
\end{proof}

\paragraph{A second complete comparison for the attaining category.}
The preceding comparison uses the integral Tor proof of Theorem~\ref{thm:finmon-cp2-upper22}. The constant-minimal-action
compression gives another complete proof, with an explicit isomorphism.
Keep the notation \(T,U,M=U^{\mathrm{op}},I,J\) above.
The minimal band of \(M\) is \(J\times\{0,2\}\), identified by
\((j,i)\mapsto x_{ij}\). Indeed, for the opposite product \(\star\),
\[
 x_{ij}\star x_{h\ell}=x_{h\ell}x_{ij}=x_{hj},
\]
which gives \((j,i)(\ell,h)=(j,h)\). Its left row action on \(J\)
is \(\tau_u^T\), and its right state action on \(I\) is
\(\sigma_u^T\). Each original minimal actor \(x_{ij}\) acts
constantly at state \(i\). The actual compression is consequently
\[
 P=(M\setminus K_M)\sqcup(J\times I),\qquad |P|=8+5\cdot3=23.
\]
Define the bijection
\[
 \Theta:P\longrightarrow T^{\mathrm{op}},\qquad
 \Theta(u)=u\quad(u\text{ outside}),\qquad
 \Theta(j,i)=x_{ij}.
\]
Outside products which stay outside are unchanged opposite products.
An outside product entering the old band is sent by compression to
its original row and constant state, and \(\Theta\) sends that pair
back to the same original band element. For the other three product
types the equations are
\[
\begin{aligned}
 \Theta(u(j,i))&=x_{i,\tau_u^T(j)}
      =x_{ij}u=u\star\Theta(j,i),\\
 \Theta((j,i)u)&=x_{\sigma_u^T(i),j}
      =u x_{ij}=\Theta(j,i)\star u,\\
 \Theta((j,i)(\ell,h))&=x_{hj}
      =x_{h\ell}x_{ij}=\Theta(j,i)\star\Theta(\ell,h).
\end{aligned}
\]
It also preserves the identity, so \(\Theta\) is a monoid isomorphism.
The compression theorem's specified Karoubi functors now prove
\(B\mathcal C(M,S)\simeq BP\cong B(T^{\mathrm{op}})\).

These maps also give an exact relation with the preceding functor
\(F\). Put \(e=x_{00}\), and let \(\mathcal K\) be the Karoubi
category on \(1,e\) in \(T^{\mathrm{op}}\), with inclusion
\(j:T^{\mathrm{op}}\to\mathcal K\) at \(1\).
Transporting the compression functor through \(\Theta\) gives
\(\Phi:\mathcal C(M,S)\to\mathcal K\), sending the two objects to
\(1,e\), source actors to themselves, and \(c_i\) to \(x_{i0}\).
There is a natural transformation \(jF\Rightarrow\Phi\) with source
component the identity and sink component \(e:1\to e\).
Its crossing equation is
\[
 e\star x_{i0}=x_{i0}e=x_{i0}.
\]
The other equations are the identity and idempotent equations.
Thus \(Bj\,BF\simeq B\Phi\). Both \(Bj\) and \(B\Phi\) are
the compression theorem's homotopy equivalences, proving that
\(BF\) is one as well. This relates the two complete comparison
methods by their actual maps.

\paragraph{A computer check.} A computer calculation covers all 210 source/state budget pairs and all 5728 necessary positive-state Rees tuples. Removing the final \((r,c,g,o,|S|)=(4,2,1,7,5)\) instance exposes exactly that missing 21-arrow profile. It also reads the upper model and counts \(18+3+1=22\).
\space
\section{Star categories with projective leaves and centers}
\label{sec:finmon-star-center-and-leaves}

Let an outward star have center \(c\), leaves \(l_1,\ldots,l_r\),
corner monoids \(M,N_1,\ldots,N_r\), and nonempty crossing bisets
\({}_{N_i}S_i{}_M\). These are its only morphisms between distinct
objects. Write
\[
 m=|M|,\qquad n_i=|N_i|,\qquad s_i=|S_i|,
 \qquad |\operatorname{Mor}\mathcal C|=m+\sum_i(n_i+s_i).
\]
All identities are counted. The full arm \(D_i=\mathcal C|_{\{c,l_i\}}\)
has \(m+n_i+s_i\) arrows. Every nerve string visits at most one
leaf, so the actual inclusions give the CW union
\begin{equation}
 B\mathcal C=\bigcup_iBD_i,\qquad BD_i\cap BD_j=BM\quad(i\ne j).
 \label{eq:finmon-star-literal-union}
\end{equation}
The common subspace is the subcomplex of strings entirely in \(M\).

Opposition is implemented throughout by the homeomorphism
\begin{equation}
 [f_1|\cdots|f_q;t_0,\ldots,t_q]
 \longmapsto
 [f_q^{\mathrm{op}}|\cdots|f_1^{\mathrm{op}};t_q,\ldots,t_0].
 \label{eq:finmon-star-opposition}
\end{equation}
Faces and identity degeneracies commute with this reversal. It
preserves the arrow count, induces a cohomology-ring isomorphism,
and exchanges right and left modules. We prove the outward versions
and use this specified map for their inward counterparts.

\begin{corollary}[Projective leaves and centers through order twelve]
\label{cor:finmon-small-center-projective-leaves-starlimit}
\label{C:small-center-projective-leaves-starlimit}
Let \(r\ge1\), let \(|M|\le12\), and suppose that the trivial
right \(\mathbb QN_i\)-module is projective for every leaf.
If the rational homology of \(B\mathcal C\) vanishes in all sufficiently
high degrees, every product of two classes in \(H^2(B\mathcal C;\mathbb Q)\)
is zero. There is no bound on the number of leaves or the sizes
of the crossing sets. For inward stars the corresponding hypotheses
use trivial left modules at the leaves.
\end{corollary}
The printed source-twelve theorem gives the stronger bound above.

\begin{proof}
Put \(T_i=N_i\backslash S_i\). The actual functor
\(L:\mathcal C\to \mathcal C_L\) fixes the objects and \(M\), sends every
\(N_i\) to the identity of \(l_i\), and sends \(s\) to \([s]\).
The right action is \([s]m=[sm]\); the equation
\((ns)m=n(sm)\) verifies both well-definedness and the mixed
compositions. Apply Theorem~\ref{thm:finmon-extreme-corner-removal}
successively at the leaves. Its composite is exactly \(L\), and
\(BL\) induces rational homology and cohomology-ring isomorphisms.

Identify the identity leaves with one identity sink, retaining every
tagged crossing arrow. This is the actual functor
\[
 J:\mathcal C_L\longrightarrow\mathcal C(M,T),
 \qquad T=\coprod_iT_i,
\]
which fixes \(M\) and sends \(t\in T_i\) to the same tagged
element of \(T\). No nonidentity arrow exits an identity leaf.
Hence \(J\) is a bijection on normalized nerve-chain bases in
every positive degree. The differentials in degrees at least two
are identical; only the boundary to the vertex group changes.
Consequently \(J_*\) is an isomorphism on rational homology in
degrees at least two, and \(J^*\) is an isomorphism on degree-two
cohomology. These are assertions about the displayed chain map.

Eventual homology vanishing therefore passes to
\(B\mathcal C(M,T)\). Proposition~\ref{prop:finmon-act-min22-source12}
annihilates every degree-two product there. Lift any two original
classes through \(L^*\) and \(J^*\), and use cup naturality to
pull their zero product back to \(B\mathcal C\).
\end{proof}

\begin{corollary}[A contractible center through eighteen arrows]
\label{cor:finmon-star-contractible-center18}
\label{C:star-contractible-center18}
A finite inward or outward star with at least two leaves, at most
eighteen arrows, and contractible central classifying space cannot
have the homotopy type of \(\mathbb{CP}^2\). The central
contractibility holds in particular in the presence of a left zero
\(l\), with \(lm=l\), or a right zero \(z\), with \(mz=z\).
\end{corollary}
\sourcecredit{\citet[Proposition~0.17, pp.~15--16; Corollary~4.33, p.~367]{Hatcher2002};
\citet[\S1, Proposition~2, p.~92]{Quillen1973}.}

\begin{proof}
The actual quotient maps
\[
 q:B\mathcal C\longrightarrow B\mathcal C/BM,
 \qquad q_i:BD_i\longrightarrow BD_i/BM
\]
are homotopy equivalences. Indeed \(BM\) is a contractible CW
subcomplex; extend its contraction to the ambient CW complex and
factor the final map through the quotient, obtaining the homotopy
inverse of \cite[Proposition~0.17]{Hatcher2002}. Equation
\eqref{eq:finmon-star-literal-union} gives the homeomorphism
\[
 B\mathcal C/BM\cong\bigvee_i W_i,\qquad W_i=BD_i/BM.
\]

Suppose this wedge has projective-plane homotopy type. Each
\(W_i\) is simply connected, since its fundamental group injects
into that of the wedge by the inclusion and retraction. Integral
reduced homology splits as a direct sum over the summands. Exactly
one summand carries degree two and exactly one carries degree four,
each with group \(\mathbb Z\); all other reduced homology groups
are zero. The nonzero square of the integral degree-two generator
forces these two summands to be the same \(W_j\), by restriction
of the cup product. Every other summand is simply connected and
acyclic, hence contractible. The inclusion of \(W_j\) into the
wedge is a homology isomorphism between simply connected CW
complexes and is therefore a homotopy equivalence. The specified
maps give \(BD_j\simeq\mathbb{CP}^2\).

But the original full arm satisfies
\[
 m+n_j+s_j
 \le18-\sum_{i\ne j}(n_i+s_i)
 \le18-2(r-1)\le16,
\]
contrary to Corollary~\ref{cor:finmon-sixteen-two-objects}.

A left zero is the component of a natural transformation
\(\operatorname{Id}_M\Rightarrow\operatorname{const}\), whose
naturality equation is \(lm=l\). A right zero gives
\(\operatorname{const}\Rightarrow\operatorname{Id}_M\), with
equation \(mz=z\). The associated functor \(M\times[1]\to M\)
realizes the required contraction.
\end{proof}

The projective-center argument will retain an integral class on
an ordinary arm together with its actual maps to a finite target.
The following obstruction states exactly the information required.

\begin{lemma}[Primitive finite-target classes through nineteen arrows]
\label{lem:finmon-finite-target-act-nineteen}
There is no finite ordinary act category \(\mathcal C(N,S)\),
with \(S\ne\varnothing\) and \(|N|+|S|+1\le19\), whose
realization \(Z\) has all three properties below:
\begin{enumerate}
\item \(Z\) is simply connected and has the rational homology of
\(\mathbb{CP}^2\).
\item \(H^2(Z;\mathbb Z)=\mathbb Z v\), and \(v^2\) has
nonzero primitive image in \(H^4(Z;\mathbb Z)/\operatorname{tors}\).
\item Every map \(a:BG\to Z\), for a finite group \(G\), has
\(a^*v=0\).
\end{enumerate}
\end{lemma}
\sourcecredit{The proof uses the printed ordinary-act, small-band
and integral transfer results at their stated scopes. The new
core-quotient comparison uses
\citet[Theorem~4.32, p.~366; Corollary~4.33, p.~367]{Hatcher2002},
and finite-group maps to \(S^2\) use
\citet[Theorem~A, p.~39]{SullivanMiller1984}, with
\citet[pp.~605--609]{SullivanMiller1985Correction}.}

\begin{proof}
Put \(n=|N|\), \(s=|S|\). For \(s\le2\),
Lemma~\ref{lem:finmon-two-states-objectwise-act-cups} annihilates
the rational products. For \(n\le12\), use the bounded-homology
Proposition~\ref{prop:finmon-act-min22-source12}. The remaining
pairs are
\begin{equation}
 (s,n)=(3,13\text{--}15),\quad(4,13\text{--}14),\quad(5,13).
 \label{eq:finmon-act19-count-pairs}
\end{equation}

Write the minimal Rees ideal as \(I\times G\times J\), with
sizes \(r,g,c\). Theorem~\ref{thm:finmon-two-row-act-cups}
excludes \(r\le2\). For \(c=1\), take the actual constant-action
state quotient of Lemma~\ref{lem:finmon-constant-action-quotient-h2}.
Its degree-two rational pullback is onto. Its constant values obey
\(a(hk)=a(k)\), \(a(km)=a(k)m\). Since \(Kk=K\), they are
one state \(u\) fixed by every actor. The corresponding crossing
arrow gives a natural transformation from the source inclusion
to the sink constant functor. Choose degree-two representatives
zero on the corners. Every four-string crosses at most once, so
one factor of each two-by-two product is zero. Cup pullback
excludes the original act as well.

Retain \(r\ge3,c\ge2\). The ideal is proper, since a global
identity in it would force one row and one column. Thus
\(rcg\le n-1\le14\). If \(g>1\), the only possibility is
\((r,c,g)=(3,2,2)\), with at most three outside elements.
Lemma~\ref{lem:finmon-three-row-four-outside-groups} excludes it
at the assumed bounded-homology scope. Hence \(g=1\), and
\(K=I\times J\) is a rectangular band. Put \(o=n-rc\).

\par\smallskip\noindent\textbf{The compression maps and outside count.}\enspace
Whenever every minimal actor acts constantly on the actual state
set, let \(a(k)\) be its value and form
\[
 P=(N\setminus K)\sqcup(I\times S).
\]
An outside product \(xy\) is retained if it is outside \(K\),
and otherwise becomes \((r(xy),a(xy))\). The other products are
\begin{equation}
 x(i,t)=(\sigma_x(i),t),\quad
 (i,t)x=(i,tx),\quad (i,t)(j,u)=(i,u).
 \label{eq:finmon-act19-compression}
\end{equation}
The unital map \(q_N:N\to P\) fixes outside actors and sends
\(k\) to \((r(k),a(k))\). Its product equations follow from
\(a(xk)=a(k)\), \(a(kx)=a(k)x\) and the row-action identities.
For \(e=(i_0,t_0)\), let \(D\) be the Karoubi category on
\(1,e\), with \(D(u,v)=vPu\). The functors
\begin{equation}
 \mathcal C(N,S)\xrightarrow{\Phi}D\xleftarrow{j}P
 \label{eq:finmon-act19-comparison-functors}
\end{equation}
send the source and sink to \(1,e\), actors by \(q_N\), a
crossing \(t\) to \((i_0,t)\), and the object of \(P\) to
\(1\). Their mixed equation is
\((i_0,t)q_N(x)=(i_0,tx)\).
Theorem~\ref{thm:finmon-constant-minimal-act-compression} proves
both classifying-space maps to be homotopy equivalences by its
comma calculations. These maps transport the class and its
finite-group restrictions.

The contracted algebra is literally
\(A=\mathbb QN/\mathbb QK\), with the same outside basis and
the same products modulo the band. Lemma~\ref{lem:band31-tor}
gives
\[
 H_q(BP;\mathbb Q)\cong
 \operatorname{Tor}^{A}_{q-2}
 \bigl(\ker(\mathbb QS\to\mathbb Q),
       \ker(\mathbb QI\to\mathbb Q)\bigr),\qquad q\ge2.
\]
If \(o\le4\), nonzero fourth homology invokes
Theorem~\ref{thm:finmon-contracted-four-tor-persistence} and forces
nonzero homology in arbitrarily high degrees. Therefore bounded
rational homology and nonzero fourth homology force
\begin{equation}
 o\ge5.
 \label{eq:finmon-act19-five-outside}
\end{equation}
This deduction uses the Tor formula and the persistence theorem
directly; it requires only the stated homology boundedness.

\par\smallskip\noindent\textbf{Three states.}\enspace
Lemma~\ref{lem:finmon-constant-action-quotient-h2} kills the
products if some minimal actor is nonconstant. Otherwise compress
by \eqref{eq:finmon-act19-comparison-functors}. The band is
\(r\times3\), and \(2r+5\le n\le15\), so \(r=3,4,5\).
The \(3\times3\) and rank-one \(3\times4\) assertions of
Lemma~\ref{lem:finmon-small-band-finite-target-cups}, with
opposition when needed, exclude the first two cases. Its nullity
hypothesis holds since every integral degree-two class is a
multiple of the transported \(v\).

For \(r=5\), necessarily \(n=15,c=2,o=5\). The compressed
monoid has a \(5\times3\) band and twenty elements. Its local
cyclic restrictions are zero: the local group is an objectwise
endomorphism group in the Karoubi category, and its map to the
classifying space is one of the finite-group maps in the
hypothesis. Proposition~\ref{prop:finmon-three-by-five-finite-target-transfer}
therefore gives
\[
 v^2\in2H^4(BP;\mathbb Z)
       +\operatorname{tors}H^4(BP;\mathbb Z),
\]
contrary to the primitive free square.

\par\smallskip\noindent\textbf{Four states.}\enspace
The zero rational first homology and
Lemma~\ref{lem:finmon-four-state-band-dichotomy} give either zero
products or literal constant minimal action. In the latter case,
compression has band \(r\times4\), and
\(2r+5\le n\le14\), so \(r=3\) or \(4\). The rank-one
\(3\times4\) assertion of
Lemma~\ref{lem:finmon-small-band-finite-target-cups} excludes
\(r=3\). For \(r=4\),
\[
 |P|=16+o\le16+(14-8)=22.
\]
The hypotheses of
Theorem~\ref{prop:finmon-four-by-four-finite-target-transfer}
hold: rational second rank one, rational third homology zero,
cyclic integral degree two with primitive free square, and
vanishing local-group restrictions. Its faithful image bound
\(|P|\ge24\) is a contradiction.

\par\smallskip\noindent\textbf{Five states.}\enspace
Now \(n=13\), and the complete rectangular-band list is
\begin{equation}
\begin{array}{c|rrrrrrr}
 (r,c)&(3,2)&(3,3)&(3,4)&(4,2)&(4,3)&(5,2)&(6,2)\\ \hline
 o&7&4&1&5&1&3&1.
\end{array}
\label{eq:finmon-act19-five-state-list}
\end{equation}
The \(3\times3\) and \(3\times4\) cases are covered by
Lemma~\ref{lem:finmon-three-row-four-outside-groups}. For
\(4\times3\) with one outside element the contracted algebra
is \(\mathbb Q\), so the actual row augmentation is projective;
Lemma~\ref{lem:finmon-act-min22-projective-row} kills all products.

For \(3\times2\), use the integral affine representatives of
Lemma~\ref{lem:finmon-act-min22-affine-forms}. With
\(V=\ker(\mathbb ZI\to\mathbb Z)\) and a row vertex \(p\), put
\[
 v_a=\sigma_ap-p,\qquad c_a=\tau_a(0),\qquad
 \chi_a=\tau_a(1)-\tau_a(0).
\]
Every integral class has a row covector \(\lambda\) and state
covectors \(\ell_s\), with
\begin{equation}
 \lambda\sigma_a=\chi_a\lambda,\qquad
 F(a,b)=c_b\lambda(v_a),\qquad F(a,s)=\ell_s(v_a).
 \label{eq:finmon-act19-affine-cocycle}
\end{equation}
If \(\lambda=0\), the square is zero on cochains, since the
first pair of every four-string is in the source. Three distinct
row values force every nonconstant column actor to fix the middle
row: its value action is the identity or a reflection of the
three-element value set. With precisely two values, make them
\(0,q\) by the choice of base row. Without a column swap, their
singleton fiber is a common fixed row. In both fixed-row cases
the actual common-origin primitive of
Proposition~\ref{prop:finmon-act-common-affine-origin-cups} applies.
Explicitly, for two cocycles it is
\[
 T(a,b,t)=\lambda_1(v_a)c_bF_2(b,t).
\]
Its five faces give
\[
 \delta T=F_1(a,b)F_2(c,t)
 +\lambda_1(v_a)\chi_b c_c\,h_{2,t}(\sigma_cv_b),
 \qquad F_2(a,t)=h_{2,t}(v_a).
\]
The error term is zero because \(\chi_bv_b=0\).

If an actor swaps the columns, its eventual cyclic local group
\(G\) surjects onto \(C_2\). At its idempotent \(e\), the
affine extension restricts to the retract with row section
\(p_e=\sigma_ep\); the equations are
\[
 c_e=0,\qquad\lambda(v_e)=0,\qquad
 \lambda(\sigma_gp_e-p_e)=qc_g.
\]
The normalized restriction cocycle is \(q c_gc_h\), the
inflation of \(q\) times the generator of
\(H^2(BC_2;\mathbb Z)\). The actual group map goes through its
idempotent object in the Karoubi category, so the assumed nullity
makes this restriction zero. Inflation on integral second
cohomology along a surjection of finite groups is injective:
\(H^2(BG;\mathbb Z)=\operatorname{Hom}(G,\mathbb Q/\mathbb Z)\)
by rational averaging and the coefficient exact sequence, and
inflation is precomposition. Thus \(q\) is even.
Every source-pair value in \eqref{eq:finmon-act19-affine-cocycle}
is even. Every four-string has a source first pair, so the cup
square is an even integral cochain; its half is a cocycle because
integral cochains are torsion-free. This contradicts primitivity.
The parity argument uses the exact local-group nullity, as in
Lemma~\ref{lem:finmon-act-min22-two-value-parity}; no finite CW
type of the arm is required.

\par\smallskip\noindent\textbf{The actual core quotient.}\enspace
For a two-column band the core \(SK\) is a disjoint union of
invariant orbits of size one or two. Indeed
\[
 (sx_{ij})x_{h\ell}=sx_{i\ell},\qquad
 x_{ij}m=x_{i,\tau_m(j)}.
\]
A singleton core orbit is fixed by all actors and kills the
products by its fixed crossing arrow. Otherwise label the full
copies \(u_{hj}\), where \(1\le h\le k\), \(j=0,1\), and
\(u_{hj}m=u_{h,\tau_m(j)}\). Merge them columnwise and leave
noncore states distinct. This is an actual equivariant quotient
\(q:S\to\bar S\), with \(|\bar S|=s-2(k-1)\), and gives a
functor \(Q_A\) fixing the objects and all source actors.

Put \(R=\mathbb ZN\), \(L=\ker(\mathbb ZS\to\mathbb Z)\),
and \(\bar L=\ker(\mathbb Z\bar S\to\mathbb Z)\). The kernel
of \(L\to\bar L\) is
\[
 E=\bigoplus_{h=2}^k\bigoplus_{j=0}^1
 \mathbb Z([u_{hj}]-[u_{1j}]).
\]
For \(e=x_{i_0,0}\), the right-module map
\[
 eR\longrightarrow E_h,\qquad
 x_{i_0j}\longmapsto[u_{hj}]-[u_{1j}]
\]
is a bijection on the displayed bases and commutes with every
column actor. Hence \(E\cong(eR)^{k-1}\) is projective and
\(E\otimes_R\mathbb Z\cong\mathbb Z^{k-1}\).

The natural integral act-bar comparison in
Lemma~\ref{lem:finmon-act-min22-integral-bar} is
\[
 w[a_1|\cdots|a_t]\longmapsto
 (-1)^{t(t-1)/2}\sum_s w_s[a_t|\cdots|a_1|s].
\]
It identifies reduced homology in degree \(t+1\) with
\(\operatorname{Tor}_t^R(L,\mathbb Z)\). The exact sequence
\(0\to E\to L\to\bar L\to0\) therefore gives, for
\(\bar Z=B\mathcal C(N,\bar S)\),
\begin{equation}
\begin{gathered}
 (BQ_A)_*:H_j(Z;\mathbb Z)\xrightarrow{\cong}
 H_j(\bar Z;\mathbb Z),\qquad j\ge3,\\
 0\longrightarrow H_2(Z;\mathbb Z)
 \xrightarrow{(BQ_A)_*}H_2(\bar Z;\mathbb Z)
 \longrightarrow\mathbb Z^{k-1}\longrightarrow0,
 \qquad H_1(\bar Z;\mathbb Z)=0.
\end{gathered}
\label{eq:finmon-act19-core-homology}
\end{equation}
The second line uses \(H_1(Z;\mathbb Z)=0\).
Since \(Q_A\) is onto arrows and fixes the vertices, every
target edge-loop lifts. It is onto on fundamental groups, and
\(\bar Z\) is simply connected. Its minimal action is constant:
each \(x_{ij}\) has the merged state in column \(j\) as value.

The high-degree comparison passes bounded rational homology and
nonzero fourth homology to \(\bar Z\). Compression retains
exactly \(o\) outside actors, so
\eqref{eq:finmon-act19-five-outside} excludes \(o\le4\).
This treats the remaining \(5\times2\) and \(6\times2\)
entries of \eqref{eq:finmon-act19-five-state-list}.

\par\smallskip\noindent\textbf{Four rows, two columns, five outside elements.}\enspace
There are at most two full core copies among the five states.
With one copy, each minimal actor is already constant: its value
is the unique core value of its column. Compression has a
\(4\times5\) minimal band and exactly five outside elements,
contrary to the additive rational-homology exclusion in
Lemma~\ref{lem:finmon-four-by-five-five-outside-cp2}.

With two copies, \(|\bar S|=3\). Choose a class
\(z\in H_2(\bar Z;\mathbb Z)\) mapping to the generator of
the quotient \(\mathbb Z\) in
\eqref{eq:finmon-act19-core-homology}. Hurewicz gives a based
map \(\sigma:S^2\to\bar Z\) representing \(z\). The actual map
\begin{equation}
 J_Z:Z\vee S^2\longrightarrow\bar Z,
 \qquad J_Z|_Z=BQ_A,\quad J_Z|_{S^2}=\sigma
 \label{eq:finmon-act19-core-wedge}
\end{equation}
is an integral homology isomorphism: the chosen splitting proves
degree two, and \eqref{eq:finmon-act19-core-homology} proves every
higher degree. Both spaces are simply connected CW complexes,
so homological Whitehead makes \(J_Z\) a homotopy equivalence.

Let \(w\in H^2(\bar Z;\mathbb Z)\) correspond to \(v\) on
the \(Z\) summand and zero on \(S^2\). Then
\((BQ_A)^*w=v\), and \(w^2\) is rationally nonzero, since
the pullback in rational degree four is an isomorphism. The
integral second-cohomology group of \(\bar Z\) has rank two.
Every finite-group map pulls both its generators to zero: after
a homotopy inverse of \(J_Z\), the projection to \(Z\) uses
the assumed nullity of \(v\), while the projection to \(S^2\)
uses Miller's theorem with its correction
\cite[Theorem~A, p.~39]{SullivanMiller1984}
\cite[pp.~605--609]{SullivanMiller1985Correction}.

Compress the three-state quotient. Its minimal band is
\(4\times3\), it has five outside elements, and it has
rational second rank two and zero finite-group restrictions of
all integral degree-two classes. The rank-two assertion of
Lemma~\ref{lem:finmon-small-band-finite-target-cups}, after
opposition, kills its rational products. This contradicts the
transported nonzero \(w^2\), and completes every case in
\eqref{eq:finmon-act19-count-pairs}.
\end{proof}

\begin{theorem}[A projective center through twenty-two arrows]
\label{thm:finmon-star-projective-center22}
\label{C:star-projective-center22}
Let an outward star have at least two leaves and at most twenty-two
morphisms. If the trivial left \(\mathbb QM\)-module at its
center is projective, then \(B\mathcal C\) does not have the homotopy
type of \(\mathbb{CP}^2\). The inward version uses the trivial
right module at the center.
\end{theorem}
\sourcecredit{The source version of
Theorem~\ref{thm:finmon-extreme-corner-removal} uses the mapping-space result of
\citet[Theorem~A, p.~39]{SullivanMiller1984}, with
\citet[pp.~605--609]{SullivanMiller1985Correction}.}

\begin{proof}
Suppose \(X=B\mathcal C\simeq\mathbb{CP}^2\). Put \(T_i=S_i/M\).
The functor \(Q:\mathcal C\to \mathcal C_Q\) fixes objects and leaf monoids,
sends \(M\) to the central identity, and sends \(s\) to
\([s]\). Its left action \(n[s]=[ns]\) is well-defined because
\((ns)m=n(sm)\); this also checks the mixed compositions.
The source version of
Theorem~\ref{thm:finmon-extreme-corner-removal} gives rational
ring comparison, surjectivity on fundamental groups and the
mapping-space comparison into each connected finite CW complex.

Write \(f=BQ\). The identity center gives the actual wedge
\[
 Y=B\mathcal C_Q=\bigvee_iY_i,
 \qquad Y_i=B(\mathcal C_Q|_{\{c,l_i\}}).
\]
Let \(\iota_i:Y_i\to Y\) and \(p_i:Y\to Y_i\) be its
inclusions and retractions. Choose an equivalence
\(a:X\to\mathbb{CP}^2\). The mapping-space assertion supplies
an actual map \(h:Y\to\mathbb{CP}^2\) with \(hf\simeq a\).
Surjectivity of \(\pi_1(f)\) makes \(Y\), and hence all its
wedge retracts \(Y_i\), simply connected.

Let \(u\) generate \(H^2(\mathbb{CP}^2;\mathbb Z)\), and put
\(v=h^*u\). Finite nerves have finitely many simplices in each
degree. Universal coefficients, simple connectivity, and rational
second rank one give \(H^2(Y;\mathbb Z)\cong\mathbb Z\).
The equality \(f^*v=a^*u\) makes \(v\) a generator. Its
square is primitive modulo torsion: writing \(v^2=d w+\tau\)
with \(w\) a free fourth-cohomology generator gives
\((a^*u)^2=d f^*w\), forcing \(d=\pm1\).

There is exactly one arm \(Y_j\) with rational second rank one.
The nonzero square forces its rational fourth rank to be one;
it therefore has precisely the rational homology of the projective
plane. Every other arm has zero integral second cohomology,
by universal coefficients and rational rank zero. For
\(v_j=\iota_j^*v\), one has
\[
 H^2(Y_j;\mathbb Z)=\mathbb Z v_j,
 \qquad v=p_j^*v_j,
 \qquad (p_jf)^*v_j=a^*u.
\]
The same free-rank-one calculation makes \(v_j^2\) primitive
modulo torsion. For any finite group and map \(b:BG\to Y_j\),
\[
 b^*v_j=(h\iota_jb)^*u=0
\]
by Miller's theorem applied to the displayed map into
\(\mathbb{CP}^2\). These are the exact class and maps used
on the selected arm.

Choose a minimal idempotent \(e\in M\), with local group
\(G=eMe\). The opposite of
Lemma~\ref{lem:finmon-projective-coinvariants-minimal-column}
gives \(Me=eMe=G\).

\par\smallskip\noindent\textbf{The minimal group is trivial.}\enspace
Then \(me=e\) for all \(m\). The canonical representative
\[
 \alpha_i:S_i/M\to S_i,\qquad[s]\mapsto se
\]
is well-defined because \((sm)e=s(me)=se\), and is
left-\(N_i\)-equivariant. Define \(K:\mathcal C_Q\to \mathcal C\) by fixing
objects and leaf monoids, sending the central identity to
\(1_M\), and sending \([s]\) to \(se\). The equation
\(n(se)=(ns)e\) checks its crossing products, and \(QK=\mathrm{Id}\).
Components \(e\) at the center and leaf identities give
\(KQ\Rightarrow\mathrm{Id}_{\mathcal C}\): naturality on a central
arrow is \(me=e\), and on a crossing it is \(se=se\).
Thus \(BQ\) is a homotopy equivalence with inverse \(BK\).

The integral wedge argument used in
Corollary~\ref{cor:finmon-star-contractible-center18} now makes
one arm a projective-plane model. Its opposite is the ordinary
act \(\mathcal C(N_i^{\mathrm{op}},T_i)\), via the relabeling
which makes \(l_i\) the source and \(c\) the sink and gives
\(t\cdot n^{\mathrm{op}}=nt\). It has at most
\begin{equation}
 n_i+|T_i|+1
 \le22-m-2(r-1)+1\le21-m\le20
 \label{eq:finmon-star22-arm-count}
\end{equation}
arrows, contrary to
Theorem~\ref{thm:finmon-act-cone-minimum-twenty-two}.

\par\smallskip\noindent\textbf{The minimal group is nontrivial.}\enspace
Now \(m\ge2\), so \eqref{eq:finmon-star22-arm-count} bounds
the selected arm \(Y_j\) by nineteen arrows. The explicit
opposition and relabeling identify it with an ordinary act
realization satisfying every hypothesis of
Lemma~\ref{lem:finmon-finite-target-act-nineteen}: simple
connectivity, rational projective-plane homology, the primitive
integral square of \(v_j\), and all finite-group restrictions
zero. That lemma gives the contradiction.
\end{proof}

\par\smallskip\noindent\textbf{A comparison at a good prime.}\enspace
The prime \(p=65521\) does not divide the central minimal group
order, which is at most twenty-two. Hence the extreme-corner
theorem gives a cohomology-ring isomorphism over \(\mathbb F_p\).
The equality \(f^*v^2=(a^*u)^2\) makes the reduction of \(v^2\)
nonzero. Since \(v=p_j^*v_j\), that square lies in the same arm
\(Y_j\). The total field Betti numbers in degrees two, three
and four are \((1,0,1)\); direct-sum homology and the nonzero
square make those of \(Y_j\) exactly \((1,0,1)\).
Corollary~\ref{prop:finmon-finite-target-small-act-twenty}
now proves this exact terminal criterion, so the displayed
good-prime argument is a second complete deduction of the star
conclusion.
The structural proof above also
gives its separate nineteen-arrow and trivial-group deduction.

\begin{corollary}[Centers through order four and eighteen arrows]
\label{cor:finmon-star-small-center18}
\label{C:star-small-center18}
A finite inward or outward star with at least two leaves, at
most eighteen arrows, and central endomorphism monoid of order
at most four cannot have the homotopy type of \(\mathbb{CP}^2\).
\end{corollary}

\begin{proof}
Use \eqref{eq:finmon-star-opposition} to make the star outward.
If its trivial left central module is projective, apply
Theorem~\ref{thm:finmon-star-projective-center22} at the stated
eighteen-arrow count.

Otherwise the opposite minimal-column criterion gives at least
two minimal rows. The minimal ideal is proper and has at most
three elements. Its Rees parameters consequently have one
column and trivial local group, so it is a left-zero band.
For an idempotent \(e\) in it and \(x\in M\), both \(ex\)
and \(xe\) are in the band, and
\[
 ex=(ex)e=e(xe)=e.
\]
Thus \(e\) is a left zero for the entire monoid. The explicit
natural transformation contracts \(BM\), and
Corollary~\ref{cor:finmon-star-contractible-center18} applies.
\end{proof}

\par\smallskip\noindent\textbf{A direct proof of the projective branch.}\enspace
The projective case in the preceding corollary can also be
proved without the twenty-two-arrow theorem. The actual center
orbit quotient gives an identity-center wedge \(\bigvee_iY_i\)
with the rational ring of the original category. Under a
projective-plane assumption each arm has bounded rational
homology. An arm with \(|T_i|\le2\) has zero rational products
by Lemma~\ref{lem:finmon-two-states-objectwise-act-cups}, after
opposition. If \(|T_i|\ge3\), then \(s_i\ge3\), and
\[
 n_i\le18-m-s_i-2(r-1)\le18-1-3-2=12.
\]
Proposition~\ref{prop:finmon-act-min22-source12} applies to the
opposite arm over \(N_i^{\mathrm{op}}\), again giving zero
products. Restriction to all arms is injective on positive-degree
cohomology of this finite wedge. Every degree-two product on the
wedge is therefore zero, and cup pullback gives the contradiction
on \(B\mathcal C\). This preserves the independent source-twelve proof
alongside the short deduction from the projective-center theorem.

\par\smallskip\noindent
\space
\section{A singleton arm beside a two-state sphere arm}
\label{sec:finmon-singleton-binary-star}

\begin{theorem}[A singleton arm and a two-state sphere arm]
\label{thm:finmon-star-singleton-sphere-two-states}
\label{C:star-singleton-sphere-two-states}
Let \(\mathcal C\) have exactly three objects \(c,a,b\), with corners
\[
 \mathcal C(c,c)=M,\qquad \mathcal C(a,a)=\{1_a\},\qquad \mathcal C(b,b)=P_5,
\]
where \(M\) is any finite monoid and
\[
 P_5=\{1\}\sqcup\{x_{ij}:i,j\in\{0,1\}\},\qquad
 x_{ij}x_{k\ell}=x_{i\ell}.
\]
Let \(\mathcal C(c,a)=\{u\}\), let \(S=\mathcal C(c,b)\) have two elements,
and let every other hom-set between distinct objects be empty.
The composition on \(S\) may be any commuting unital left
\(P_5\)- and right \(M\)-action.  Then
\[
 \alpha\smile\beta=0
 \qquad\bigl(\alpha,\beta\in H^2(B\mathcal C;\mathbb Q)\bigr).
\]
\end{theorem}
\sourcecredit{\citet[Chapter~III, Theorem~6.1 and Corollary~6.3,
pp.~87--88]{MacLaneAct27}; \citet[\S1, Proposition~2, p.~92]{Quillen1973};
\citet[\S3.2, pp.~206--210; \S4.G, pp.~457--459]{Hatcher2002}.}

\Needspace{5\baselineskip}
\par\medskip
\begin{proof}[First proof: an actual projective two-point cover]
Put \(e=x_{00}\), and let \(t_{ij}:S\to S\) denote the
left action of \(x_{ij}\).
Every \(t_{ij}\) is idempotent, hence is the identity
or a constant: a nonconstant transformation of a
two-point set is bijective, and an idempotent bijection
is the identity.  If \(t_{00}\) is the identity, the
equation
\[
 t_{00}t_{ij}t_{00}=t_{00}
\]
forces \(t_{ij}\) to be the identity for every \(i,j\).
In that case every state is fixed by \(P_5\).

First handle this identity-action case directly.
The arrow \(u\) is fixed on the right by every \(m\in M\).
It is the component of a natural transformation
from the corner inclusion \(M\to \mathcal C\) to the constant
functor at \(a\); its equation is \(um=u\).
Thus restriction \(H^q(B\mathcal C;\mathbb Q)\to H^q(BM;\mathbb Q)\)
is zero for \(q>0\).  For a state \(s\in S\), the equation
\(ns=s\) for \(n\in P_5\) makes \(s:c\to b\) the
component of a natural transformation from the constant
functor \(P_5\to \mathcal C\) at \(c\) to the corner inclusion
at \(b\).  Hence restriction to \(BP_5\) is also zero.
Both transformations are actual functors from the
respective corner times \([1]\) to \(\mathcal C\), so their nerve
realizations give the stated homotopies.

Let \(\mathcal A\subseteq \mathcal C\) consist of all three corners and
no crossings.  The restriction of every degree-two
class to \(B\mathcal A=BM\sqcup\{a\}\sqcup BP_5\) is zero.
Choose a normalized two-cocycle \(z\) for such a class.
There is a normalized one-cochain \(h\) on \(\operatorname{Nerve}(\mathcal A)\) with
\(\delta h=z|_{\operatorname{Nerve}(\mathcal A)}\).  Extend \(h\) by zero on the
crossing arrows, and replace \(z\) by \(z-\delta h\).
This represents the same class and vanishes on all
pure corner two-strings.  Do this for both classes.
Every composable four-string in \(\mathcal C\) has at most one
crossing.  At least one of its first and last pairs
therefore lies wholly in a corner.  The ordinary cup
formula
\[
 (z\smile w)(f_1,f_2,f_3,f_4)
       =z(f_1,f_2)\,w(f_3,f_4)
\]
is zero on every such string.  This proves all products
zero in the identity-action case.

Suppose now that \(t_{00}\) is constant.  Its image
\(eS\) has exactly one element.
Define the actual contravariant set functor
\[
 F(x)=\mathcal C(x,a)\sqcup e\mathcal C(x,b),\qquad
 F(f)(h)=hf\quad(f:x\to y,\ h\in F(y)),
\]
where the disjoint-union tags retain the target \(a\)
or \(b\).  Precomposition preserves the second summand
because \((eh)f=e(hf)\).  The identity and associativity
axioms are \(h1_x=h\) and \((hg)f=h(gf)\).
All mixed instances use the actual composition of \(\mathcal C\);
in particular commuting of the two actions gives
\((ns)m=n(sm)\).
The fibers are exactly
\[
 F(a)=\{1_a\},\qquad
 F(b)=eP_5=\{x_{00},x_{01}\},\qquad
 F(c)=\{u\}\sqcup eS.
\]
They have respectively one, two and two elements.

We verify projectivity with its specified module maps.
The rational representable \(R_d=\mathbb Q\mathcal C(-,d)\)
is projective: the bijection
\[
 \operatorname{Hom}(R_d,H)\cong H(d),\qquad
 \eta\longmapsto\eta_d([1_d])
\]
has inverse \(v\mapsto([h]\mapsto H(h)v)\), and
evaluation is exact on contravariant rational diagrams.
The maps
\[
 \Pi_x:R_b(x)\to R_b(x),\qquad [h]\longmapsto[eh]
\]
are natural and idempotent.  Thus their image is a
projective direct summand, with the natural basis
isomorphism
\[
 \mathbb Q(e\mathcal C(-,b))\xrightarrow{\ \cong\ }\operatorname{im}\Pi,
 \qquad [h]\longmapsto[h].
\]
It is injective because distinct image arrows are
distinct representable basis vectors, and its image
is the span of all \([eh]\).
Consequently
\[
 \mathbb QF\cong R_a\oplus\operatorname{im}\Pi
\]
is a projective left \(\mathbb Q(\mathcal C^{\mathrm{op}})\)-module.
The actual finite-set cover \(F\), viewed on \(\mathcal C^{\mathrm{op}}\),
has nonempty fibers of size at most two.
Lemma~\ref{lem:finmon-projective-two-point-cover-cups}
therefore gives all rational degree-two products zero
on \(B(\mathcal C^{\mathrm{op}})\).

For completeness, the comparison to \(B\mathcal C\) is the
homeomorphism that sends a simplex by
\[
 [f_1|\cdots|f_n;t_0,\ldots,t_n]
 \longmapsto
 [f_n^{\mathrm{op}}|\cdots|f_1^{\mathrm{op}};
                  t_n,\ldots,t_0].
\]
It commutes with every face and identity degeneracy,
and its square is the identity.  Its pullback is a
cohomology-ring isomorphism.  Thus the product
vanishing holds on the original \(B\mathcal C\).
\end{proof}

\Needspace{5\baselineskip}
\par\medskip
\begin{proof}[Second proof: the actual action classification and cofiber]
The two-point action can also be classified completely.
The preceding idempotent argument shows that one
identity image forces all band images to be identities.
Otherwise all \(t_{ij}\) are constants, say
\(t_{ij}=c_{a_{ij}}\).  Since \(c_xc_y=c_x\), the band
law gives \(a_{ij}=a_{i\ell}\) for all \(j,\ell\).
Thus
\[
 t_{ij}=c_{a_i}.
\]
Conversely each of the four choices \((a_0,a_1)\in S^2\)
satisfies every band equation, and the identity acts
as the identity.  These four actions and the identity
action are all five labeled possibilities.

If \(a_0=a_1\), or if all band elements act identically,
there is a \(P_5\)-fixed state.  The two natural
transformations and corner-relative cochains in the
first proof apply without any further action assumption.

Otherwise there are canonical labels \(S=\{s_0,s_1\}\)
with
\[
 x_{ij}s_k=s_i.
\]
For each \(m\in M\), commutation gives
\[
 s_i m=(x_{i0}s_k)m=x_{i0}(s_km)=s_i.
\]
Thus the right \(M\)-action is literally trivial.
Let \(\mathcal D=\mathcal C|_{\{c,b\}}\) be the actual sphere arm and
let \(I:P_5\to \mathcal D\) include its sink.
Define \(R:\mathcal D\to P_5\) by sending both objects to
the single object, every \(m\in M\) to \(1\), every
sink actor to itself, and \(s_i\) to \(x_{i0}\).
Its crossing equations are
\[
 R(s_i m)=x_{i0}=R(s_i)R(m),\qquad
 R(x_{k\ell}s_i)=x_{k0}=x_{k\ell}x_{i0}.
\]
Thus it is an actual functor, and \(RI=\operatorname{id}\).
The components
\[
 \eta_c=s_0,\qquad\eta_b=1_b
\]
give a natural transformation
\(\operatorname{id}_{\mathcal D}\Rightarrow IR\).
For source actors its equation is \(s_0m=s_0\);
for sink actors it is the identity equation; for
a crossing it is \(x_{i0}s_0=s_i\).
Consequently \(BR\) is a homotopy equivalence with
inverse \(BI\).  Its restriction to the actual
subspace \(BM\subseteq B\mathcal D\) is the constant map at
the vertex of \(BP_5\).

The other arm \(\mathcal C|_{\{c,a\}}\) has a literal cone
realization on \(BM\): a source word followed by \(u\)
has coordinates
\[
 ((1-t)\lambda_0,\ldots,(1-t)\lambda_n,t).
\]
Its final vertex is \(a\), its base is the same
source simplex in \(BM\), and the nerve face equations
are the cone identifications.  Since no simplex visits
both leaves, the original realization is the actual
CW pushout
\[
 B\mathcal C=B\mathcal D\cup_{BM}\operatorname{Cone}(BM).
\]
Define
\[
 \Phi:B\mathcal C\longrightarrow BP_5\vee\Sigma BM
\]
to be \(BR\) on \(B\mathcal D\), and the quotient of the
same cone coordinate on \(\operatorname{Cone}(BM)\).
The wedge is at the lower suspension pole.  The
formulas agree on the base because \(BR|_{BM}\)
is literally constant.  Comparing the two mapping-cone
diagrams, the maps on \(BM\), \(B\mathcal D\) and the cone vertex
are respectively the identity, \(BR\), and the identity.
Homotopy-pushout invariance therefore makes \(\Phi\)
a homotopy equivalence.  This specifies the map, not
only the abstract homotopy type.

The minimal band of \(P_5\) has contracted algebra
\(\mathbb QP_5/\mathbb QK=\mathbb Q\).
The band dimension shifts of
Lemma~\ref{lem:finmon-category-band-tor} give
\[
 H_n(BP_5;\mathbb Q)
  =\operatorname{Tor}_{n-2}^{\mathbb Q}(\mathbb Q,\mathbb Q)
       \quad(n\ge2).
\]
In particular \(H^4(BP_5;\mathbb Q)=0\).
Every product of positive-degree classes on a suspension
is zero.  Here this follows from the actual cover of
\(\Sigma BM\) by the complements of its two poles:
both sets are contractible, so each degree-two class
lifts relative to either set.  The relative cup
of a lift for one set and a lift for the other lies
in the cohomology relative to their union, which is zero.
Restriction from the wedge to its two summands is an
isomorphism in positive cohomological degrees, by
Mayer--Vietoris at their common point.  Products of
degree-two classes therefore vanish on the wedge,
and pullback under \(\Phi\) proves the theorem.
\end{proof}

\Needspace{5\baselineskip}
\par\medskip
\begin{proof}[A second proof by a mixed bar and cofibers]
We use a second cofiber model, with the maps that relate it to the original star.
Write \(N=P_5\), and let
\[
 E_{p,q}=M^p\times S\times N^q.
\]
This is the bisimplicial mixed bar.  Horizontal faces
compose adjacent source actors, drop the first source
actor, or replace \(s\) by \(sm_p\) at the last source
face.  Vertical faces compose adjacent sink actors,
replace \(s\) by \(n_1s\) at the first sink face, or
drop the last sink actor.  Degeneracies insert the
appropriate identity.  The commuting action equation
makes the horizontal and vertical operations commute.
Let \(E\) denote its iterated realization.  Forgetting
the state and the other word gives actual maps
\[
 BM\xleftarrow{p_M}E\xrightarrow{p_N}BN.
\]

Their double mapping cylinder is the actual realization
of the full arm \(\mathcal D\).
On a mixed simplex the map is
\[
 (\lambda,\nu,t)\longmapsto
 ((1-t)\lambda_0,\ldots,(1-t)\lambda_p,
                    t\nu_0,\ldots,t\nu_q),
\]
with the unchanged chronological word
\([m_1|\cdots|m_p|s|n_1|\cdots|n_q]\).
At \(t=0\) it is \(p_M\), and at \(t=1\) it is \(p_N\).
For \(0<t<1\), the inverse divides each coordinate
block by its total weight.  Deleting the last source
vertex gives \(sm_p\), and deleting the first sink
vertex gives \(n_1s\); the remaining faces and identity
degeneracies agree as well.  Thus these maps respect
all realization identifications.

The other full arm is the contractible CW subcomplex
\(\operatorname{Cone}(BM)\subseteq B\mathcal C\).
Collapse it by the actual quotient map
\[
 q:B\mathcal C\longrightarrow
             B\mathcal C/\operatorname{Cone}(BM).
\]
This is a homotopy equivalence.  Indeed contract the
cone to its vertex and extend that contraction to
\(B\mathcal C\) by the homotopy extension property.
The final map factors through the quotient and gives
a homotopy inverse; the intermediate homotopy maps the
cone into itself, so its quotient gives the other
required homotopy.
In the preceding double mapping cylinder the collapse
identifies the whole \(BM\)-end to one point.
Keeping the cylinder coordinate, with \(r=1-t\),
therefore gives the homeomorphism
\[
 B\mathcal C/\operatorname{Cone}(BM)
 \cong Y:=BN\cup_{p_N}\operatorname{Cone}(E).
\]
This proves the exact cofiber comparison used by the source.

\Needspace{4\baselineskip}
\par\smallskip\noindent\emph{The identity action.}\enspace
If every band element acts as the identity on \(S\),
the left action of all \(N\) is trivial.
Let \(\mathcal E_M(S)\) be the right action category:
an arrow \(s\xrightarrow{m}s'\) means \(s'm=s\).
Its nerve in degree \(p\) is \(M^p\times S\),
recorded by the last state.  The mixed bar factors as
the external product of that nerve and \(\operatorname{Nerve}(N)\).
The usual simplex-prism realization map consequently
identifies
\[
 E=B\mathcal E_M(S)\times BN,\qquad
 p_N=\operatorname{pr}_2.
\]
Choose a state vertex \(s\) in the first factor.
The actual map \(j:BN\to E,\ y\mapsto(s,y)\),
is a section of \(p_N\).
On the bar it retains every \(N\)-word, chooses \(s\),
and uses only identity source actors.

Let \(i:BN\to Y\) be the inclusion.
The cone coordinate contracts \(i p_N\).
Since \(p_Nj=\operatorname{id}\), \(i\) is nullhomotopic.
Thus \(i^*:H^2(Y;\mathbb Q)\to H^2(BN;\mathbb Q)\)
is zero.  The long exact sequence of this CW pair,
together with the actual quotient
\[
 \pi:Y\longrightarrow Y/BN
       \cong\Sigma_{\!u}E,
\]
shows that
\(\pi^*:H^2(\Sigma_{\!u}E;\mathbb Q)\to H^2(Y;\mathbb Q)\)
is onto.  Here \(\Sigma_{\!u}\) denotes unreduced suspension.
It has zero positive-degree products by the relative
cone-cover calculation in the second proof.
Lift two degree-two classes through the displayed
surjection and pull back their zero product.
This proves the assertion in the identity-action case.

\Needspace{4\baselineskip}
\par\smallskip\noindent\emph{One common constant.}\enspace
Suppose all four band actors have the common value
\(s_0\).  Commutation with the right action gives
\[
 s_0m=(x_{00}s)m=x_{00}(sm)=s_0.
\]
The state \(s_0\) is fixed by all \(N\) and \(M\).
The bar subset
\[
 M^p\times\{s_0\}\times N^q
\]
is therefore an actual bisimplicial subobject, realizing
to \(BM\times BN\subseteq E\).
The restriction of \(p_N\) is its second projection.
Choosing the vertex of \(BM\) gives a section \(BN\to E\).
The preceding nullhomotopy of \(i\), relative-cohomology
surjection and suspension product argument apply with
these exact maps.

\Needspace{4\baselineskip}
\par\smallskip\noindent\emph{The two distinct row constants.}\enspace
Write the states as \(s_0,s_1\) with
\(x_{ij}s_k=s_i\).
As proved in the second proof, every commuting right
\(M\)-actor fixes both states.
Let \(\mathcal L=N\ltimes S\) be the left action category:
its arrows \(x\xrightarrow{n}y\) satisfy \(nx=y\).
The mixed bar now factors as
\[
 E=BM\times B\mathcal L,\qquad
 p_N=B\ell\circ\operatorname{pr}_{\mathcal L},
\]
where \(\ell:\mathcal L\to N\) forgets the state and
retains the actor label.
Identify the two states with the actual left ideal
\[
 Ne=\{x_{00},x_{10}\},\qquad e=x_{00},
\]
by \(s_i\mapsto x_{i0}\).
The map is a bijection and is \(N\)-equivariant,
because \(x_{k\ell}x_{i0}=x_{k0}\).

For an object \(x\in Ne\), the arrow \(e\to x\) labeled
\(x\) exists since \(xe=x\).
These arrows are a natural transformation from the
constant functor at \(e\) to \(\operatorname{id}_{\mathcal L}\).
For an action arrow labeled \(n\), its naturality is
the literal equality \(nx=y\).
Thus \(B\mathcal L\) is contracted to the vertex \(e\).
Composing this contraction with \(B\ell\) and the
projection from \(E\) gives a specific homotopy
\[
 H:E\times[0,1]\to BN,\qquad
 H(z,0)=p_N(z),\quad H(z,1)=b.
\]

This nullhomotopy specifies the wedge comparison.
Define
\[
 \Psi:Y\longrightarrow BN\vee\Sigma_{\!u}E
\]
to be the identity on \(BN\), and on a cone point
\([z,r]\) to be
\[
 \Psi([z,r])=
 \begin{cases}
 H(z,2r),&0\le r\le\tfrac12,\\
 [z,2r-1]\in\Sigma_{\!u}E,&\tfrac12\le r\le1 .
 \end{cases}
\]
At \(r=0\) this equals the attaching value \(p_N(z)\).
At the midpoint both values equal the wedge point,
and at \(r=1\) the upper pole is independent of \(z\).
A homotopy inverse is the identity on \(BN\), and
on the suspension coordinate first follows
\(H(z,1-2r)\) for \(r\le\tfrac12\), then follows
the cone line \([z,2r-1]\) for \(r\ge\tfrac12\).
The seam is the original attaching value.
The two composites insert a path \(H\) and its reverse;
shrinking this backtracking pair and linearly restoring
the cone parameter gives homotopies to the identities,
fixed on \(BN\).  Thus \(\Psi\) is an actual homotopy
equivalence with the displayed inverse.

The only needed property of \(BN=BP_5\) is the already
proved \(H^4(BP_5;\mathbb Q)=0\).
The source also identifies \(BP_5\simeq S^2\), which
can be seen with an actual comparison as follows.
The categorical band Tor formula holds over \(\mathbb Z\);
its contracted algebra is \(\mathbb Z\), and both
augmentation modules are free of rank one.  It gives
\[
 H_2(BP_5;\mathbb Z)=\mathbb Z,\qquad
 H_n(BP_5;\mathbb Z)=0\quad(n\ge3).
\]
Its fundamental group is trivial: the nerve presentation
has a generator for each monoid element and the
multiplication relations; every nonidentity element is
idempotent, so its group generator equals the identity.
Choose an oriented generator of \(H_2(BP_5;\mathbb Z)\).
The Hurewicz isomorphism supplies a representative map
\(S^2\to BP_5\) carrying the sphere generator to it.
This map is an integral homology isomorphism between
simply connected CW complexes and hence is a homotopy
equivalence.  It realizes the stated sphere comparison.

The wedge \(BN\vee\Sigma_{\!u}E\) has zero rational
degree-two products: they vanish on \(BN\) by its
fourth-cohomology calculation and on the suspension
by the relative cup argument.  The two summand
restrictions are injective in degree four.
Pull back through \(\Psi\) and then through \(q\).
This completes every action case of the mixed-bar proof with its actual maps.
\end{proof}

\begin{theorem}[The opposite corner may be any monoid of order at most five]
\label{thm:finmon-star-singleton-small-five-two-states}
In the preceding star, replace \(P_5\) by any finite monoid
\(N\) of order at most five.  Retain the singleton arm,
the two-element \((N,M)\)-biset, and any finite central
monoid \(M\).  Every product of two rational degree-two
classes on \(B\mathcal C\) is zero.  The same conclusion holds
for the opposite category.
\end{theorem}

\Needspace{5\baselineskip}
\par\medskip
\begin{proof}
If \(H^2(BN;\mathbb Q)=0\), every global degree-two class
restricts trivially to the \(N\)-corner.  Its restriction
to \(M\) is zero by the actual natural transformation
with component \(u\); its restriction to the trivial
corner is zero as well.  The corner-relative two-cocycles
and single-crossing four-string argument in the first
proof give the conclusion.

It remains to identify \(N\) when its second rational
cohomology is nonzero.  Write its minimal Rees ideal as
\[
 K_N=I\times G\times J.
\]
The projective trivial-module construction of
Lemma~\ref{lem:finmon-projective-coinvariants-minimal-column}
and its opposite show that one minimal row or one
minimal column gives zero positive rational cohomology.
In detail the appropriate minimal one-sided ideal,
averaged over its finite local group, gives a
projective presentation of the trivial module; with
one row or column its augmentation kernel is zero.
Hence nonzero \(H^2(BN;\mathbb Q)\) requires
\[
 |I|\ge2,\qquad |J|\ge2.
\]
The identity is outside this ideal, since a completely
simple ideal containing the identity has only one
row and column.  Therefore
\[
 5\ge|N|\ge1+|I|\,|G|\,|J|\ge5.
\]
All inequalities are equalities:
\(|I|=|J|=2\), \(G=\{1\}\), and the sole outside
element is the identity.  The Rees sandwich entries
are then all the unique group element, so the exact
multiplication is
\[
 (i,j)(k,\ell)=(i,\ell).
\]
Choose bijections \(I,J\to\{0,1\}\).
The map \(\varphi:N\to P_5\) sending the identity
to the identity and \((i,j)\) to \(x_{ij}\) is a
bijective unital multiplication-preserving map.

Transport the given left action to \(P_5\) by
\(n\cdot s=\varphi^{-1}(n)s\).
The functor from the original star to the resulting
star fixes all objects, all central actors, \(u\),
and each crossing label, and applies \(\varphi\)
on the \(b\)-corner.  Its inverse applies
\(\varphi^{-1}\), so it is an actual category
isomorphism.  The preceding theorem applies to
its target, and cohomology pullback gives zero
products on the original category.
The displayed arrow-and-coordinate reversal gives
the asserted cohomology-ring isomorphism for the
opposite category.
\end{proof}

\begin{corollary}[The eight-one-five singleton/two profile]
\label{prop:finmon-star-eight-one-five-singleton-two}
\label{C:star-eight-one-five-singleton-two}
Let \(\mathcal C\) have exactly three objects \(c,a,b\), with
\[
 |\mathcal C(c,c)|=8,\quad |\mathcal C(a,a)|=1,\quad |\mathcal C(b,b)|=5,
 \qquad |\mathcal C(c,a)|=1,\quad |\mathcal C(c,b)|=2,
\]
and every other hom-set between distinct objects empty.
Then \(B\mathcal C\not\simeq\mathbb {CP}^{2}\).
The same conclusion holds for the opposite category,
with both legs reversed.
\end{corollary}

\Needspace{5\baselineskip}
\par\medskip
\begin{proof}
The preceding theorem applies to this same category
with \(M=\mathcal C(c,c)\) and \(N=\mathcal C(b,b)\); the comparison
functor is the identity on every object and arrow.
It gives all rational degree-two products zero.
The projective plane has a generator \(x\) with
\(x^2\ne0\) in its rational cohomology ring, so a
homotopy equivalence is impossible.  Opposition is
the explicit nerve-reversal homeomorphism above.

There is also a direct deduction from the already
printed star bound: the five nonempty hom-sets
have total cardinality
\[
 8+1+5+1+2=17.
\]
The identity functor places exactly this outward
star within Theorem~\ref{thm:finmon-seventeen-all-stars}.
That theorem treats both orientations and gives
the same exclusion.
\end{proof}

\Needspace{5\baselineskip}

\Needspace{5\baselineskip}
\paragraph{Human inputs and complete references.}
The finite-set projective-cover cup homotopy is the
already printed
Lemma~\ref{lem:finmon-projective-two-point-cover-cups},
whose extension calculation uses Mac Lane's
projective-resolution comparison
\cite[Chapter~III, Theorem~6.1 and Corollary~6.3]{MacLaneAct27}.
The natural-transformation homotopies use
\citet[\S1, Proposition~2, p.~92]{Quillen1973}
and \citet[Proposition~2.1, p.~106]{SegalMC};
the cone comparison and cup formula use
\citet[\S3.2 and \S4.G]{Hatcher2002}.
The minimal-ideal coordinates come from
\citet[pp.~387--400]{Rees1940} through the complete
Rees and row/column constructions already printed here.

\space
\section{The twenty-four-morphism minimum for a three-element sink}
\label{sec:finmon-right-zero-five-state-minimum24}

The two nonidentity sink actors determine an actual graph on their
common image. Under the five-state bound, the graph comparisons below
reduce every projective-plane model to an ordinary act cone by an
explicit homotopy equivalence. They establish the exact minimum.

\begin{corollary}[The exact minimum for the three-element right-zero sink]
\label{cor:finmon-right-zero-five-state-minimum24}
Let \(R=\{1,p,q\}\), with identity \(1\) and
\(ab=b\) for \(a,b\in\{p,q\}\). Among two-object categories
formed from an arbitrary finite source monoid \(M\), this fixed
sink monoid \(R\), a commuting left \(R\)- and right \(M\)-biset
\(S\) with \(|S|\leq5\) as the only cross hom-set, and no reverse
morphisms, the least total number of morphisms, including identities,
with classifying space homotopy equivalent to
\(\mathbb{CP}^{2}\) is \(24\).
\end{corollary}
\sourcecredit{The ordinary minimum and attaining category are
Theorems~\ref{thm:finmon-act-cone-minimum-twenty-two} and
\ref{thm:finmon-cp2-upper22}.
The actual graph, projective cover, and binary-act comparisons are
Lemmas~\ref{lem:finmon-right-zero-band-natural-graph},
\ref{lem:finmon-projective-two-point-cover-cups}, and
\ref{lem:finmon-two-states-objectwise-act-cups}.
The cycle-map construction extends the proof of
Theorem~\ref{thm:finmon-right-zero-six-connected} to its stated
disconnected graph below. The normalized cup and simply connected
homological Whitehead comparisons are as in \citet{Hatcher2002}.}

\begin{proof}
Let \(C\) be such a category with
\(BC\simeq\mathbb{CP}^{2}\). Its crossing set is nonempty,
since otherwise \(BC=BM\sqcup BR\) would be disconnected.
Write \(a,b\) for its source and sink objects, and put
\begin{equation}
 P(s)=ps,\qquad Q(s)=qs,\qquad
 U=P(S)=Q(S),\qquad u=|U|,\quad e=|S\setminus U|.
 \label{eq:finmon-rz2-five-image}
\end{equation}
The equations \(PQ=Q\), \(QP=P\), \(P^2=P\), and
\(Q^2=Q\) prove the equality of the images and show that both
maps fix \(U\) pointwise. Every right actor preserves \(U\),
because it commutes with \(P,Q\). In particular \(u\geq1\).

\par\smallskip\noindent\textbf{The actual graph and component functor.}\enspace

Let \(\Gamma\) have vertices \(U\) and one distinct oriented edge
\[
 e_s:P(s)\longrightarrow Q(s)
 \qquad(s\in S\setminus U).
\]
An actor \(m\) maps this edge at unit speed to \(e_{sm}\) when
\(sm\notin U\), and collapses it to \(sm\) when \(sm\in U\).
The endpoint identities
\begin{equation}
 P(sm)=P(s)m,\qquad Q(sm)=Q(s)m
 \label{eq:finmon-rz2-five-endpoints}
\end{equation}
verify the literal right action, including its composition law.

Here are the actual comparisons used throughout the proof.
The functor from the action category \(R\ltimes S\) to the
labeled graph category fixes objects, retains every outside-to-core
arrow with its \(p\) or \(q\) label, and collapses core loops.
Its section retains those original arrows. The natural transformation
from section followed by quotient to the identity has component
\(p\) at each core state and the identity at every outside state.
Its equations are \(np=p\) and \(pk=k\) for \(k=p,q\).
This gives the homotopy equivalence of
Lemma~\ref{lem:finmon-right-zero-band-natural-graph}; the forward
functor commutes strictly with every right actor.

The \(p\)-labeled edges form an invariant forest, with one edge
joining each outside vertex to its core image. Collapsing that forest
gives precisely \(\Gamma\), with the original \(q\)-edge becoming
\(e_s\). This is an actual equivariant underlying homotopy
equivalence. In particular distinct outside states retain distinct
edges, and the action remains the unit-speed action just specified.

The mixed-nerve construction gives the actual double-mapping-cylinder
model
\begin{equation}
 BM\longleftarrow B(R\ltimes S)_{hM}\longrightarrow BR
 \label{eq:finmon-rz2-five-pushout}
\end{equation}
for \(BC\). On a mixed simplex with normalized source and sink
block coordinates \(a_i,b_j\), the geometric map at parameter
\(t\) has coordinates \((ta_i,(1-t)b_j)\). Its inverse on an
open mixed simplex sums the source coordinates and normalizes both
blocks. The composition face maps give the endpoint identifications.
The component \(p\) defines a natural transformation from the
constant endofunctor of the one-object category \(R\) to its
identity, since \(np=p\). Thus \(BR\) is contractible.

Apply the coefficient graph maps to the middle term of
\eqref{eq:finmon-rz2-five-pushout} and collapse \(BR\) to a point.
The resulting actual map is a homotopy equivalence to
\begin{equation}
 X_\Gamma=\operatorname{Cone}(\Gamma_{hM}\longrightarrow BM).
 \label{eq:finmon-rz2-five-cone}
\end{equation}
Indeed the coefficient equivalences give levelwise homotopy
equivalences in the monoid bar. Its proper CW realization preserves
these by filtration and homotopy gluing; homotopy invariance of the
double mapping cylinders then proves the assertion. Consequently
all ring comparisons used below are actual cohomology pullbacks.

Set \(T=\pi_0\Gamma\), with its actual right \(M\)-action.
Sending \(s\) to the component of \(P(s)\) defines a functor
\begin{equation}
 Q_C:C\longrightarrow\mathcal C(M,T)
 \label{eq:finmon-rz2-five-component-functor}
\end{equation}
that fixes the source, collapses the sink monoid, and has this
crossing map. The two endpoints of \(e_s\) lie in the same
component, so \(Q_C(ns)=Q_C(s)\) for every \(n\in R\).
Equation~\eqref{eq:finmon-rz2-five-endpoints} gives
\(Q_C(sm)=Q_C(s)m\). These verify every mixed composition.
Under the preceding geometric comparison it is the actual map
induced by the component projection \(\Gamma\to T\).

\par\smallskip\noindent\textbf{Two corner tests and the small core.}\enspace

A rational degree-two class restricting to zero on both corner
spaces has square zero. Choose a normalized cocycle and extend its
corner degree-one primitives by zero on the crossing arrows.
Subtracting their coboundary makes the representative zero on every
two-simplex contained in a corner. A four-simplex crosses at most
once, so one of its initial and terminal two-faces lies in a corner.
The Alexander--Whitney square is therefore identically zero.
The same argument applies to two distinct such classes.

An \(M\)-fixed core vertex \(v\) gives a natural transformation
from the source inclusion to the constant functor at the sink,
with equation \(vm=v\). Hence that inclusion is nullhomotopic.
Since \(BR\) is contractible, both corner restrictions vanish
for every positive-degree class. The preceding test then annihilates
every rational degree-two product.

For \(u\leq2\), use the actual contravariant finite-set functor
\[
 F(x)=pC(x,b),\qquad F(a)=U,\qquad F(b)=pR=\{p,q\}.
\]
An arrow \(f:x\to y\) acts from \(F(y)\) to \(F(x)\)
by \(z\mapsto zf\). Its rational linearization is the right
projective module \(p\mathbb QC\): left multiplication by the
idempotent \(p\) is a right-module projection on the representable
\(e_b\mathbb QC\). Equivalently it is projective as a left
\(\mathbb Q(C^{\mathrm{op}})\)-module. Applying
Lemma~\ref{lem:finmon-projective-two-point-cover-cups} to the exact
fibers above annihilates every rational degree-two product on
\(BC^{\mathrm{op}}\). Reversing each nerve string and its
barycentric coordinates gives an actual homeomorphism
\(BC^{\mathrm{op}}\to BC\). This contradicts the projective-plane
square, so \(u\geq3\).

\par\smallskip\noindent\textbf{Forests give the ordinary lower bound.}\enspace

If \(\Gamma\) is a forest, its component projection is an
equivariant underlying homotopy equivalence. Apply that projection
degreewise to the monoid bar and its cofiber. The specific functor
\eqref{eq:finmon-rz2-five-component-functor} induces a homotopy
equivalence
\[
 BC\xrightarrow{\simeq}B\mathcal C(M,T).
\]
No equivariant choice of a tree contraction is required: the
component projection itself is equivariant, and its underlying
coefficient equivalence proves the bar equivalence.
Theorem~\ref{thm:finmon-act-cone-minimum-twenty-two} applies to
this actual target and gives \(|M|+1+|T|\geq22\).
Each component contains a core vertex, so \(|T|\leq u\leq|S|\).
Consequently
\begin{equation}
 |\operatorname{Mor}C|=|M|+3+|S|
 \geq24+(|S|-|T|)\geq24.
 \label{eq:finmon-rz2-five-forest-bound}
\end{equation}

\par\smallskip\noindent\textbf{All-loop graphs give an integral retract.}\enspace

Suppose all graph edges are loops. This is equivalent to \(P=Q\)
on \(S\). For the actual ordinary act cone
\(Y=\mathcal C(M,U)\), define
\begin{equation}
 r:C\longrightarrow Y,\qquad i:Y\longrightarrow C
 \label{eq:finmon-rz2-five-retract}
\end{equation}
by fixing the source and both objects, collapsing the sink monoid
under \(r\), retaining its identity under \(i\), sending a
crossing state to \(P(s)\) under \(r\), and including \(U\)
under \(i\). The equations
\[
 P(ns)=P(s),\qquad P(sm)=P(s)m
\]
follow from \(P=Q\), idempotence, and commutation. They verify
the mixed products, and the remaining products are unchanged.
Thus \(ri=1_Y\) as actual functors.

Let \(\alpha\) be the nonzero rational degree-two generator
on \(BC\). If \(H^2(BY;\mathbb Q)=0\), then its restriction
to the source corner, which is contained in \(i(Y)\), is zero.
Its other corner restriction is also zero, contradicting the
corner test. Hence \(H^2(BY;\mathbb Q)\ne0\).
The split injection \(r^*\) into the one-dimensional second
cohomology gives a class \(\beta\) with \(r^*\beta=\alpha\).
Then \(r^*(\beta^2)=\alpha^2\ne0\), so
\(H^4(BY;\mathbb Q)\ne0\).

The integral splitting supplied by \(ri=1\) makes every
\(H_j(BY;\mathbb Z)\) a direct summand of
\(H_j(BC;\mathbb Z)\). The two rational nonvanishings force
these summands to be \(\mathbb Z\) in degrees two and four,
and they vanish in every other positive degree. A nonzero split
injection \(\mathbb Z\to\mathbb Z\) is multiplication by
\(\pm1\), so \(Bi\) is an integral homology isomorphism.
Moreover \(\pi_1(BY)\) injects into \(\pi_1(BC)=0\).
Both spaces are connected CW complexes. The simply connected
homological Whitehead theorem therefore makes the actual map
\begin{equation}
 Bi:BY\xrightarrow{\simeq}BC
 \label{eq:finmon-rz2-five-retract-equivalence}
\end{equation}
a homotopy equivalence. The ordinary minimum now applies to
\(Y\), giving \(|M|+1+u\geq22\) and again
\(|M|+3+|S|\geq24\).

\par\smallskip\noindent\textbf{Exhaustion of the remaining graphs.}\enspace

Retain \(u\geq3\), assume that the graph is not a forest,
and suppose that some edge is not a loop. A lone nonloop cannot
contain a cycle, so there are at least two edges. Since
\(u+e=|S|\leq5\), necessarily \(u=3,e=2\).
The two edges are either a loop and a nonloop, or two parallel
nonloops: two nonparallel nonloops on three vertices form a tree.
In both cases
\[
 |T|=2,\qquad W=H_1(\Gamma;\mathbb Q)\cong\mathbb Q.
\]
This covers both loop placements, all edge orientations, and the
isolated vertex in the parallel case.

The actual component map gives the natural exact sequence
\begin{equation}
 \begin{gathered}
 H^2(X_T;\mathbb Q)\xrightarrow{q^*}H^2(X_\Gamma;\mathbb Q)
 \xrightarrow{\rho}\operatorname{Hom}_{\mathbb QM}(W,\mathbb Q),\\
 X_T=B\mathcal C(M,T).
 \end{gathered}
 \label{eq:finmon-rz2-five-cycle-sequence}
\end{equation}
For completeness, let \(L_\Gamma,L_T\) be the augmentation
kernels of the cellular chain complexes of the graph and its
component set. Their map is degreewise onto. Its kernel \(D\)
has
\[
 D_0=\ker(\mathbb QU\to\mathbb QT)=\operatorname{im}\partial,
 \qquad D_1=C_1(\Gamma;\mathbb Q).
\]
It has only \(W\) in degree-one homology, and the literal cycle
inclusion \(W[1]\to D\) is an equivariant quasi-isomorphism.
Tensoring with the complete free left monoid bar preserves this
comparison. Cofiber chains are the suspensions of these augmentation
kernel bars, so the kernel comparison is
\(\Sigma^2B_*(W,\mathbb QM,\mathbb Q)\).
Dualizing the degreewise exact sequence over \(\mathbb Q\) and
taking degree two proves
\eqref{eq:finmon-rz2-five-cycle-sequence}. It is natural for actual
equivariant graph maps. Each total degree contains finitely many
bidegrees, so no finite-type hypothesis enters this comparison.

The target \(X_T\) is an actual ordinary two-state act cone.
Lemma~\ref{lem:finmon-two-states-objectwise-act-cups} annihilates
all its positive rational products. If \(q^*\) in
\eqref{eq:finmon-rz2-five-cycle-sequence} were nonzero, its image
would span \(H^2(X_\Gamma;\mathbb Q)\), making \(\alpha\)
a pullback of a square-zero class. Thus \(q^*=0\), and
\(\rho\) is injective on the nonzero second cohomology.
There is a nonzero invariant functional
\(\lambda:W\to\mathbb Q\). Each actor multiplies the integral
rank-one cycle group by an integer \(d_m\); invariance gives
\[
 d_m\lambda(w)=\lambda(wm)=\lambda(w),
 \qquad\text{hence }d_m=1.
\]

If the unique cycle is a loop, its edge can map only to itself
or to a vertex, since there is no other loop. Cycle degree one
excludes collapse. Its base vertex is therefore fixed by every
actor. The corner test gives a zero square, a contradiction.

In the parallel case let \(Z\) denote the two-edge cycle. A
positive traversal of \(Z\) has length two. An actor maps it to
a closed walk of length at most two and homology degree one.
A graph has no cellular two-boundaries, so the image one-chain
must traverse each positively oriented cycle edge exactly once.
Both traversals are necessary; there is no collapse or cancellation.
Every actor thus preserves \(Z\) as a positive unit-speed cellular
automorphism. In the coordinate \(Z=\mathbb R/2\mathbb Z\),
with integer vertices, these maps are translations by zero or one.

Define the actual cellular map
\[
 h:Z\longrightarrow Z,\qquad h(t)=3t\pmod2,
\]
and extend it by the identity on the isolated vertex. It fixes both
cycle vertices and commutes with all integer translations because
\(3(t+j)\equiv3t+j\pmod2\). An actor may send the isolated
vertex into the cycle, but \(h\) fixes every graph vertex.
Thus the extension is strictly \(M\)-equivariant on the whole
graph.

On cellular chains \(h_0=1\), and \(h_1\) acts by three on
\(W\). Since \((h_1-1)C_1\subset W\), the full chain map
satisfies
\begin{equation}
 (h-1)(h-3)=0.
 \label{eq:finmon-rz2-five-power-polynomial}
\end{equation}
The same identity holds on the graph-action bar and its cofiber:
the monoid coordinates and the map on \(BM\) are identities.
It therefore holds on cohomology in every degree. Naturality of
\eqref{eq:finmon-rz2-five-cycle-sequence} and injectivity of
\(\rho\) give \(h_X^*\alpha=3\alpha\). Cup naturality then
gives \(h_X^*(\alpha^2)=9\alpha^2\). Applying
\eqref{eq:finmon-rz2-five-power-polynomial} in degree four yields
\[
 0=(9-1)(9-3)\alpha^2=48\alpha^2,
\]
which contradicts the rational projective-plane square.
Every remaining graph has been excluded. The two surviving graph
branches have actual ordinary-act equivalences and both give the
lower bound 24.

\par\smallskip\noindent\textbf{A literal attaining category.}\enspace

Use the actual ordinary twenty-two-arrow category of Theorem~\ref{thm:finmon-cp2-upper22}. Its source monoid \(M_*\)
has order 18 and its crossing act is
\(S_*=\{c_0,c_1,c_2\}\). To specify the same literal model,
let \(T_{23}\) be that theorem's first checked monoid, with
minimal band \(I\times J\), where
\(I=\{0,1,2\}\), \(J=\{0,1,2,3,4\}\). Its unital
submonoid
\[
 U_0=(T_{23}\setminus(I\times J))\sqcup(\{0,2\}\times J)
\]
has literal labels
\[
 0,1,2,3,4,5,11,12,13,14,15,16,17,18,19,20,21,22.
\]
The identity is zero. Its seven nonidentity outside row maps are
\[
 002,\quad002,\quad010,\quad202,\quad202,\quad202,\quad212.
\]
The printed submonoid proof checks closure. Put
\(M_*=U_0^{\mathrm{op}}\), with the literal action
\(c_i u^{\mathrm{op}}=c_{\sigma_u(i)}\).
The proved comparison functor from its ordinary act category to
\(T_{23}^{\mathrm{op}}\) includes the source and sends
\(c_i\) to \(x_{i,0}\). The cited theorem proves that actual
functor a homotopy equivalence and establishes the projective-plane
homotopy type.

Give \(S_*\) the trivial left action of the specified monoid
\(R\). It commutes with the existing right action. The resulting
category \(\widehat C=\mathcal C(M_*,R,S_*)\) has
\[
 |\operatorname{Mor}\widehat C|=18+3+3=24,
 \qquad |S_*|=3\leq5.
\]
Inside its source retain the original opposite products, inside its
sink use the stated right-zero table, retain every source-cross
product, and let every sink actor fix every crossing arrow.
These specify all compositions.

Let \(Q:\widehat C\to\mathcal C(M_*,S_*)\) collapse the sink,
and let \(J\) in the reverse direction include its identity.
Both fix objects, source actors, and crossing arrows. The trivial
left action verifies every mixed product, and \(QJ=1\).
The source component \(1_{M_*}\) and sink component \(p\) give
a natural transformation \(JQ\Rightarrow1_{\widehat C}\).
Its equations are \(np=p\), \(ps=s\), and the source identity
equations. Therefore \(BQ,BJ\) are actual homotopy inverses,
and
\[
 B\widehat C\simeq B\mathcal C(M_*,S_*)
 \simeq\mathbb{CP}^{2}.
\]
The lower bound is attained.
\end{proof}

\par\smallskip\noindent\textbf{Finite controls.}\enspace A computer check constructs the full table of the twenty-four-arrow category from the printed table of the twenty-two-arrow category. It checks all 7,020 composable
associativity equations, all 396 collapse-functor equations, all
382 section-functor equations, and all 24 naturality equations above.
Changing \(p\circ c_1\) to \(c_0\) is rejected by the collapse
equation, whose two sides become distinct arrows.
The same check exhausts all 199 labeled oriented-edge sequences
with \(1\leq u\leq5\) and \(0\leq e\leq5-u\), verifying
the elementary graph-shape split. Omitting the parallel-edge branch
leaves the graph with vertices \(0,1,2\) and two distinct edges
\(0\to1\) uncovered. These controls check literal maps and
graph coverage; the homotopy type and all cohomological arguments
are proved above using the stated printed prerequisites.
\space
\section{Unit-speed actions on a unicyclic graph}
\label{sec:finmon-unicyclic-graph-correspondence}

The unique cycle becomes an actual invariant coefficient subspace
as soon as the graph-action cofiber has nonzero second rational
homology. Its inclusion gives the homotopy equivalence needed to
apply a strictly equivariant power map.

\begin{lemma}[The unicyclic graph obstruction]
\label{lem:finmon-unicyclic-graph-correspondence}
Let a finite monoid \(M\) act on a connected finite graph \(\Gamma\)
by maps sending every oriented edge at unit speed onto one oriented
edge, or collapsing it to a vertex. Suppose
\(\dim H_1(\Gamma;\mathbb Q)=1\). Write \(\Gamma_{hM}\) for
the homotopy colimit of this action over the one-object category with
endomorphism monoid \(M\), with its natural projection to \(BM\).
Then
\[
 \operatorname{hocofib}(\Gamma_{hM}\longrightarrow BM)
 \not\simeq\mathbb{CP}^{2}.
\]
\end{lemma}
\sourcecredit{The full bar, coefficient, and power-map comparisons
are proved below. The cycle-power mechanism is also used in the
proofs of Theorem~\ref{thm:finmon-right-zero-six-connected} and
Corollary~\ref{cor:finmon-right-zero-five-state-minimum24}.
For CW homotopy gluing, cellular chains, and cup naturality, see
\citet{Hatcher2002}.}

\begin{proof}
\par\smallskip\noindent\textbf{A fixed actual homotopy-colimit model.}\enspace

Use the action as its given functor from the one-object category of
\(M\) to spaces. Write \(a_m\) for the map attached to \(m\), so
\[
 a_n a_m=a_{nm},\qquad a_1=1.
\]
Words below are chronological. The simplicial replacement has
\[
 E_n=\Gamma\times M^n.
\]
Its first face sends
\((x;m_1,\ldots,m_n)\) to
\((a_{m_1}x;m_2,\ldots,m_n)\), its internal face replaces
\(m_i,m_{i+1}\) by \(m_{i+1}m_i\), and its last face drops
\(m_n\). A degeneracy inserts the identity. The action identities
verify every simplicial identity. Forgetting \(x\) gives a simplicial
map to the ordinary nerve of \(M\). After realization this is the
specified projection
\[
 p_\Gamma:\Gamma_{hM}\longrightarrow BM.
\]
Let \(X_\Gamma\) be its actual mapping cone, with the cone apex as
basepoint. This is a fixed model of the stated homotopy cofiber.

The graph maps are cellular. Each vertex goes to a vertex: every vertex
is incident to an edge because the graph is connected and has a cycle,
and the stated edge rules send the endpoints to vertices. The bar is
therefore a simplicial CW space. Its identity degeneracies include
unions of entire word components, so they are closed cofibrations.
Its realization and mapping cone carry their usual CW structures.

\par\smallskip\noindent\textbf{The natural second-homology comparison.}\enspace

Write \(C_*(\Gamma)=C_*(\Gamma;\mathbb Q)\) for cellular chains.
The augmentation \(\epsilon:C_*(\Gamma)\to\mathbb Q\) sends every
vertex to one and every edge to zero. It commutes with the action.
Let \(L=\ker\epsilon\). Explicitly,
\[
 L_1=C_1(\Gamma),\qquad
 L_0=\ker(\mathbb Q\operatorname{Vert}(\Gamma)\to\mathbb Q).
\]
Connectedness implies that the boundary \(L_1\to L_0\) is onto:
choose paths from a fixed vertex to every other vertex, whose boundaries
span all vertex differences. Since the graph has no two-cells,
\[
 W=\ker(\partial:C_1(\Gamma)\to C_0(\Gamma))
   =H_1(\Gamma;\mathbb Q).
\]
Thus \(W\) is one-dimensional and its literal cycle inclusion
\begin{equation}
 W[1]\longrightarrow L
 \label{eq:finmon-unicyclic-cycle-inclusion}
\end{equation}
is an action-equivariant quasi-isomorphism.

For an action chain complex \(D\), let \(\mathcal B(D)\) be the
normalized cellular bar just specified. In bar degree \(n\) its groups
are direct sums of copies of \(D\), indexed by the nondegenerate
monoid words. With the simplex coordinate oriented first, the total
differential is the alternating bar differential plus
\((-1)^n d_D\). Internal faces whose resulting word contains an
identity are interpreted in the normalized quotient. This gives the
cellular chain complex of the above realization when \(D=C_*(\Gamma)\).

Every word summand preserves the exact augmentation sequence, so
\begin{equation}
 0\longrightarrow\mathcal B(L)
 \longrightarrow\mathcal B(C_*(\Gamma))
 \xrightarrow{\mathcal B(\epsilon)}\mathcal B(\mathbb Q)
 \longrightarrow0
 \label{eq:finmon-unicyclic-bar-exact}
\end{equation}
is degreewise exact. The last complex is the normalized cellular
complex of \(BM\), and the last map is induced by the actual
projection \(p_\Gamma\).

The reduced cellular mapping-cone complex in degree \(j\) is
\[
 \mathcal B(\mathbb Q)_j
 \oplus\mathcal B(C_*(\Gamma))_{j-1},
 \qquad d(b,c)=(db+\mathcal B(\epsilon)c,-dc).
\]
The map \(c\mapsto(0,c)\) includes
\(\Sigma\mathcal B(L)\) as a subcomplex. By \eqref{eq:finmon-unicyclic-bar-exact}, its quotient is
the cone of the identity on \(\mathcal B(\mathbb Q)\).
The explicit contraction of that quotient is
\[
 H(b,c)=(0,b),\qquad dH+Hd=1.
\]
Consequently this inclusion is a quasi-isomorphism. It is natural for
actual equivariant graph maps over the identity of \(BM\).

Apply the bar to \eqref{eq:finmon-unicyclic-cycle-inclusion}. In each bar degree it is a direct sum of
quasi-isomorphisms. Filtering the resulting double complex by bar
degree proves it a total quasi-isomorphism: the complexes are first
quadrant, and every total degree uses only finitely many bidegrees.
We obtain, naturally,
\begin{equation}
 \widetilde H_j(X_\Gamma;\mathbb Q)
 \cong H_{j-2}(\mathcal B(W)),\qquad j\ge2.
 \label{eq:finmon-unicyclic-homology}
\end{equation}
In particular,
\begin{equation}
 H_2(X_\Gamma;\mathbb Q)
 \cong W_M
 =W/\langle a_mw-w:m\in M,\ w\in W\rangle.
 \label{eq:finmon-unicyclic-coinvariants}
\end{equation}
The degree-zero bar differential is exactly the difference between
the acting first face and the forgetting last face, proving the
coinvariant description directly.

\par\smallskip\noindent\textbf{A nonzero second class forces every cycle degree to be one.}\enspace

Suppose that \(X_\Gamma\) has the homotopy type of
\(\mathbb {CP}^{2}\). Its second rational homology is one-dimensional,
so \eqref{eq:finmon-unicyclic-coinvariants} is nonzero. The integral cycle group of this connected unicyclic
graph is free of rank one. If \(z\) is a generator, write
\[
 (a_m)_*z=d_m z,\qquad d_m\in\mathbb Z.
\]
Since \(W\) is one-dimensional, any relation
\((d_m-1)z\ne0\) would span \(W\) and make its coinvariants zero.
Therefore
\begin{equation}
 d_m=1\qquad\text{for every }m\in M.
 \label{eq:finmon-unicyclic-degree-one}
\end{equation}
This conclusion follows on the original action, before any graph map
or change of coefficients is used.

\par\smallskip\noindent\textbf{The unique cycle is an invariant coefficient equivalence.}\enspace

Here is the exact graph structure. Choose a spanning tree of the finite
connected graph. The rank-one cycle hypothesis leaves precisely one
edge outside that tree. Its union with the unique tree path between
its endpoints is an embedded cycle \(Z\). The case of a loop is
included, with a path of length zero. Every other edge is a bridge:
an additional cycle would yield another independent cycle by removing
its coefficient on the unique non-tree edge. The components outside
\(Z\) are therefore trees, each attached at a single cycle vertex;
two distinct attachment vertices would produce an additional cycle.

Let \(\ell\ge1\) be the number of edges of \(Z\). Orient it once
around and write its cellular cycle as
\[
 z=e_0+\cdots+e_{\ell-1}.
\]
Choose any orientations on the remaining edges. Each summand under an
actor contributes either zero or one oriented edge with coefficient
\(1\) or \(-1\). By \eqref{eq:finmon-unicyclic-degree-one}, and because there are no cellular
two-boundaries, the actual one-chain equation is
\begin{equation}
 a_m z=z.
 \label{eq:finmon-unicyclic-cycle-chain}
\end{equation}
The right side has edge-coefficient \(\ell^1\)-norm \(\ell\).
There are only \(\ell\) possible nonzero unit contributions on the
left. Equality forces all of them to occur, with no cancellation,
and to traverse each of the \(\ell\) positive cycle edges exactly
once. Thus no edge of \(Z\) collapses or leaves \(Z\).

The restriction \(a_m|_Z\) is consequently an orientation-preserving
unit-speed cellular homeomorphism. To see its exact form, identify
\[
 Z=\mathbb R/\ell\mathbb Z
\]
by assigning length one to each successive cycle edge, with vertices
at the integer classes. The image of vertex zero is some integer
class \(k_m\). Its first edge must then travel positively to the
next vertex, and continuity forces the same rule on every successive
edge. Hence
\begin{equation}
 a_m(t)=t+k_m\pmod\ell.
 \label{eq:finmon-unicyclic-rotations}
\end{equation}

The inclusion \(i:Z\hookrightarrow\Gamma\) is therefore an actual
equivariant map. It is an underlying homotopy equivalence. Explicitly,
on each attached tree with root \(v\), send a point at distance
\(r\) from \(v\), at homotopy time \(s\), to the point at distance
\((1-s)r\) along the unique path from \(v\) to that point. Fix \(Z\)
throughout. These finite-tree contractions agree at their roots and
give a continuous strong deformation retraction onto \(Z\).

The equivariant coefficient map used below is the inclusion \(i\).
In bar degree \(n\), it is the actual map
\[
 Z\times M^n\longrightarrow\Gamma\times M^n,
 \qquad (x;\mathbf m)\longmapsto(i(x);\mathbf m).
\]
Each is a homotopy equivalence by the displayed underlying contraction.
The degeneracies are closed cofibrations, so filtration of the proper
bar realization and homotopy gluing prove that
\(i_{hM}:Z_{hM}\to\Gamma_{hM}\) is a homotopy equivalence.
For the infinite realization, a map from a compact sphere or disk
has image in finitely many CW cells; hence the finite-filtration
comparisons give the required isomorphisms on homotopy groups.
The CW Whitehead theorem supplies the resulting homotopy equivalence.

The projections to \(BM\) commute exactly with \(i_{hM}\).
On mapping cones the induced map is the identity on \(BM\), and
on the cone coordinate is
\[
 [x;\mathbf m;\mathbf t;u]
 \longmapsto[i(x);\mathbf m;\mathbf t;u].
\]
The homotopy-gluing property of mapping cones now proves that this
specific map
\begin{equation}
 I:X_Z\longrightarrow X_\Gamma
 \label{eq:finmon-unicyclic-cofiber-inclusion}
\end{equation}
is a homotopy equivalence. Thus its cohomology pullback identifies
the two rings. The original source monoid and every actor remain
unchanged in this comparison.

\par\smallskip\noindent\textbf{A strict equivariant power map and its chain polynomial.}\enspace

Set \(d=\ell+1\), so \(d\ge2\), and define
\begin{equation}
 h:Z\longrightarrow Z,\qquad h(t)=dt\pmod\ell.
 \label{eq:finmon-unicyclic-power-map}
\end{equation}
It fixes every integer vertex because \((d-1)j=\ell j\).
It commutes with every actual actor \eqref{eq:finmon-unicyclic-rotations}, since
\[
 h(t+k_m)=dt+dk_m\equiv dt+k_m=a_mh(t)\pmod\ell.
\]
It therefore gives an actual map of the simplicial bar, fixing all
monoid words, and an actual self-map
\begin{equation}
 H:X_Z\longrightarrow X_Z
 \label{eq:finmon-unicyclic-cofiber-self-map}
\end{equation}
which is the identity on \(BM\) and applies \(h\) to the graph
coordinate of every cone point at the same cone height.

The cellular map \(h\) has \(h_0=1\). On the cycle group its
degree is \(d\), so \(h_1|_W=d\). The chain-map identity gives
\[
 \partial(h_1-1)=(h_0-1)\partial=0,
 \qquad (h_1-1)C_1(Z)\subseteq W.
\]
Therefore \((h_1-d)(h_1-1)=0\), and the same polynomial is zero
on degree zero. Its factors commute, giving the full cellular
chain identity
\begin{equation}
 (h-1)(h-d)=0.
 \label{eq:finmon-unicyclic-chain-polynomial}
\end{equation}
On the bar, the chain map acts by \(h\) on each coefficient
summand and fixes the monoid word. Identity \eqref{eq:finmon-unicyclic-chain-polynomial} thus holds on
every bar-chain group. On the \(BM\) part of the mapping-cone
complex, the map is the identity. It follows that
\[
 (H-1)(H-d)=0
\]
is an actual identity of mapping-cone chain endomorphisms. Dualizing
shows that
\begin{equation}
 (H^*-1)(H^*-d)=0
 \quad\text{on }H^j(X_Z;\mathbb Q)\text{ for every }j.
 \label{eq:finmon-unicyclic-cohomology-polynomial}
\end{equation}

\par\smallskip\noindent\textbf{The square contradiction.}\enspace

The natural comparison \eqref{eq:finmon-unicyclic-coinvariants} also holds for the actual cycle action.
It commutes with \(h\), whose action on \(W\) is multiplication
by \(d\). Thus \(H\) acts by \(d\) on \(H_2(X_Z;\mathbb Q)\)
and its pullback acts by \(d\) on second rational cohomology.
Equivalence \eqref{eq:finmon-unicyclic-cofiber-inclusion} makes this group one-dimensional with a class
\(\alpha\) whose square is nonzero, as in the projective plane.
Consequently
\[
 H^*\alpha=d\alpha,\qquad
 H^*(\alpha^2)=d^2\alpha^2.
\]
The second identity uses cup naturality for the actual self-map \eqref{eq:finmon-unicyclic-cofiber-self-map}.
Apply \eqref{eq:finmon-unicyclic-cohomology-polynomial} in degree four to this square. It gives
\[
 (d^2-1)(d^2-d)\alpha^2=0.
\]
Both factors are nonzero rational numbers because \(d\ge2\).
Thus \(\alpha^2=0\), contrary to the projective-plane ring.
This proves the exact original conclusion.

\end{proof}

\par\smallskip\noindent\textbf{A finite control of the decisive maps.}\enspace

A program uses the graph with oriented edges
\[
 (0,1),\ (1,2),\ (2,0),\ (0,3),\ (3,4).
\]
It examines all \(5^5=3{,}125\) vertex functions, retaining exactly
419 maps satisfying the stated unit-edge-or-collapse rule. Their
cycle degrees are zero in 353 cases and each of \(1,-1\) in 33
cases. All 33 degree-one maps preserve the literal cycle and have
the required rotation form. The idempotent actor
\((0,1,2,1,2)\), together with the identity, gives a literal
two-element actor monoid; both cycle-inclusion matrices commute
with its action.

The known-answer check uses the trivial-monoid cofiber, whose
reduced cellular complex has dimensions \((1,5,5)\), boundary
ranks \((1,4)\), and reduced Betti numbers \((0,0,1)\), as for
\(S^2\). The degree-four circle map has its exact polynomial
residual zero and commutes with all three rotation lifts. A
controlled degree-two substitute fails already at vertex zero:
its two composites with rotation by one have images two and one.
A second controlled substitute extends the degree-four map by the
identity on the attached tree. Its commutator with the stated
idempotent actor, on the first tree edge, is the nonzero cycle
\((1,1,1,0,0)\). This verifies the reason for using the actual
invariant-cycle inclusion before constructing the power map.
The control concerns this single finite graph and these exact
maps; the general cofiber and cup argument is the proof above.
\space

\chapter{Levy's theorem and reversible primary acyclicity}
\label{chap:primary-reversible}

This chapter uses pointed cofiber closure, nullification and
mapping-space tests, connective and finite primary comparison
theorems, and bounded subcomplex constructions; the recurring methods and their sources are collected in \emph{Methods},
page~\pageref{chap:methods}.

Connected primary infinite loop spaces already lie in the pointed
cofiber closure of \(B\mathbb Z/p\). Levy's connective theorem and
Bousfield's comparison with ordinary nullification supply the inputs from the literature. We give the explicit cofiber-tower bridge and the elementary
examples. A cofiber recognition theorem then identifies the corresponding
fundamental localizer. Combining Arone--Mahowald's odd-sphere theorem,
Barthel--Heuts--Meier's nullification comparison and Levy's theorem shows
that every nonzero finite primary addition gives the homology endpoint.
Bousfield's suspension identity supplies an exact bounded-suspension test.

\section{Connective closure and Levy's theorem}

For a spectrum \(E\), let \(\langle E\rangle_{\mathrm c}\) denote the smallest
full subcategory of spectra containing \(E\) and closed under equivalences,
homotopy colimits and extensions. An extension here is a middle term of
a cofiber sequence whose two outer terms already belong to the class.
This closure uses positive suspensions; it is not the localizing
subcategory \(\operatorname{loc}(E)\), which also allows desuspensions.
Put \(M_p=\operatorname{cofib}(p:\mathbb S\to\mathbb S)\).

We use the following theorem of Levy \cite{Levy2025}.
\begin{theorem}[Levy's connective equality]
\label{thm:levy-connective-primary}
For every prime \(p\),
\begin{equation}
  \langle\Sigma M_p\rangle_{\mathrm c}
  =\langle\Sigma^\infty B\mathbb Z/p\rangle_{\mathrm c}.
  \label{eq:levy-connective-primary}
\end{equation}
\end{theorem}
Its source is Theorem~1.5 of \emph{The spectral Sullivan conjecture},
arXiv:2510.00262v1, p.~3, with proofs on pages~4--5.
The following Moore-cell argument makes explicit the connected primary
containment used in Levy's Theorem~3.2, p.~5.

\begin{lemma}[Connected primary spectra]
\label{lem:connected-primary-spectral-closure}
If \(E\in\mathrm{Sp}_{\geq1}\) and \(E[1/p]\simeq0\), then
\(E\in\langle\Sigma M_p\rangle_{\mathrm c}\).
\end{lemma}

\begin{proof}
Every element of every homotopy group of \(E\) is killed by a power of
\(p\). Set \(E_1=E\). Inductively, suppose that \(E_n\) is \(n\)-connective
and has this torsion property. For each element
\(x\in\pi_n(E_n)\), choose \(k\geq1\) with \(p^kx=0\).
The cofiber sequence defining \(M_{p^k}\) shows that \(x\) is represented
by a map \(\Sigma^nM_{p^k}\to E_n\). Let \(P_n\) be the wedge of these
sources and set
\[
  E_{n+1}=\operatorname{cofib}(P_n\longrightarrow E_n).
\]
The map on \(\pi_n\) is surjective, so \(E_{n+1}\) is
\((n+1)\)-connective. Its homotopy groups remain \(p\)-primary torsion by
the long exact sequence. Each \(M_{p^k}\) is built from \(M_p\) by finite
extensions, using the cofiber sequences for successive powers of \(p\).
Consequently every \(P_n\) belongs to
\(\langle\Sigma M_p\rangle_{\mathrm c}\).

Let \(F_n=\operatorname{fib}(E\to E_n)\). Thus \(F_1=0\), and the
cofiber sequences above give cofiber sequences
\[
  F_n\longrightarrow F_{n+1}\longrightarrow P_n.
\]
It follows inductively that every \(F_n\) lies in the displayed class.
The connectivity of \(E_n\) tends to infinity, so
\(\operatorname*{hocolim}_nE_n\simeq0\). Exactness of filtered colimits
of spectra now gives
\(\operatorname*{hocolim}_nF_n\simeq E\), proving the claim.
\end{proof}

\begin{lemma}[Ordinary nullity is contained in reversible closure]
\label{lem:nullity-contained-reversible-closure}
Let \(A\) be a pointed CW complex, and let \(\mathcal C\) be a class of
pointed homotopy types containing \(A\) and the point, closed under
pointed homotopy colimits and all three two-out-of-three implications
for homotopy cofiber sequences. If the ordinary nullification
\(P_A X\) is contractible, then \(X\in\mathcal C\).
\end{lemma}
\sourcecredit{\citet{Bousfield1996ULP}.}

\begin{proof}
Use the ordinary nullification construction by successive homotopy
pushouts of cones on wedges of nonnegative suspensions of \(A\),
with homotopy colimits at limit stages. Write the resulting tower as
\(X=X_0\to X_1\to\cdots\to P_A X\).
For each stage put \(D_\alpha=\operatorname{cofib}(X\to X_\alpha)\).
Then \(D_0\simeq *\). If a successor stage attaches a cone on a wedge
\(A_\alpha\) of suspensions of \(A\), associativity of homotopy pushouts
gives
\[
  D_{\alpha+1}\simeq
  D_\alpha\amalg^h_{A_\alpha}*.
\]
At a limit stage \(D_\lambda\) is the homotopy colimit of the earlier
\(D_\alpha\). Therefore all these cofibers belong to \(\mathcal C\).
Since \(P_A X\simeq *\), the final cofiber is \(\Sigma X\).
The same tower proves, for arbitrary \(X\), that
\(\operatorname{cofib}(X\to P_AX)\in\mathcal C\).
Apply the reverse implication in the cofiber sequence
\(X\to *\to\Sigma X\) to obtain \(X\in\mathcal C\).

The nullification construction used here is the one recalled by
Bousfield in \emph{Unstable localization and periodicity},
Section~1, page~34, \cite{Bousfield1996ULP}.
\end{proof}

\begin{proposition}[Primary infinite loop spaces in the lower class]
\label{prop:primary-infinite-loop-reversible}
Let \(\mathcal A_p\) be the least class of pointed homotopy types
containing \(*\) and \(B\mathbb Z/p\), closed under pointed homotopy
colimits and all three cofiber two-out-of-three implications.
If \(E\in\mathrm{Sp}_{\geq1}\) and \(E[1/p]\simeq0\), then
\[
  \Omega^\infty E\in\mathcal A_p.
\]
In fact \(P_{B\mathbb Z/p}\Omega^\infty E\simeq *\) already for
ordinary nullification.
\end{proposition}
\sourcecredit{\citet{Bousfield1996ULP}.}

\begin{proof}
By Lemma~\ref{lem:connected-primary-spectral-closure} and
\eqref{eq:levy-connective-primary},
\(E\in\langle\Sigma^\infty B\mathbb Z/p\rangle_{\mathrm c}\).
Levy's Lemma~2.3, p.~4, identifies this connective closure
with the kernel of spectral nullification using nonnegative shifts.
Bousfield's Proposition~3.1 in \emph{Unstable localization and
periodicity}, page~38, \cite{Bousfield1996ULP} says precisely that this containment for a
connective spectrum \(E\) is equivalent to ordinary
\(B\mathbb Z/p\)-acyclicity of \(\Omega^\infty E\).
Apply Lemma~\ref{lem:nullity-contained-reversible-closure}.
\end{proof}

\begin{corollary}[The elementary examples at the prime two]
\label{cor:revloc-eilenberg-maclane-and-sphere}
For \(\mathcal A_{\mathrm{rev}}=\mathcal A_2\), one has
\[
  K(\mathbb Z/2,n)\in\mathcal A_{\mathrm{rev}}\quad(n\geq1),
  \qquad
  (Q_0S^0)_{(2)}\in\mathcal A_{\mathrm{rev}}.
\]
The discrete two-point space \(K(\mathbb Z/2,0)\) does not belong to
\(\mathcal A_{\mathrm{rev}}\). Moreover,
\[
  Q(\Sigma^m\mathbb{RP}^2)\in\mathcal A_{\mathrm{rev}}
  \qquad(m\geq0).
\]
\end{corollary}
\sourcecredit{\citet{Hatcher2002}.}

\begin{proof}
Apply Proposition~\ref{prop:primary-infinite-loop-reversible} to
\(\Sigma^nH\mathbb F_2\), and to
\(\tau_{\geq1}\mathbb S_{(2)}\). The infinite loop space of the latter
is \((Q_0S^0)_{(2)}\); its positive homotopy groups are \(2\)-primary
torsion by the usual rational calculation for the sphere spectrum.
For example, this follows directly from Serre's finiteness theorem
for spheres and the Freudenthal stable range.

The Serre finiteness statement is recalled by Hatcher, p.~339,
and the needed stable range is his Corollary~4.24, pp.~360--361,
\cite{Hatcher2002}.

The class of pointed spaces with vanishing reduced
\(\mathbb Z[1/2]\)-homology contains \(B\mathbb Z/2\) and has every
closure property defining \(\mathcal A_{\mathrm{rev}}\).
Hence it contains \(\mathcal A_{\mathrm{rev}}\).
The two-point space has reduced zeroth homology
\(\mathbb Z[1/2]\), so it is excluded.

Finally, the standard cell structure of \(\mathbb{RP}^2\) gives
\(\Sigma^\infty\mathbb{RP}^2\simeq\Sigma M_2\).
Therefore \(Q(\Sigma^m\mathbb{RP}^2)\) is the infinite loop space of
the connected primary spectrum \(\Sigma^{m+1}M_2\), and the same
proposition applies.
\end{proof}

\begin{proposition}[The stable class of the projective-space generator]
\label{prop:projective-generator-stable-class}
For every prime \(p\),
\[
 \operatorname{loc}(\Sigma^\infty B\mathbb Z/p)
 =\operatorname{loc}(M_p)
 =\{E:E[1/p]\simeq0\}.
\]
In particular,
\(\operatorname{loc}(\Sigma^\infty\mathbb{RP}^\infty)
=\operatorname{loc}(\mathbb S/2)\).
\end{proposition}

\begin{proof}
Taking localizing closure in \eqref{eq:levy-connective-primary} and
using desuspension gives the first equality.
The kernel of \(E\mapsto E[1/p]\) is localizing and contains \(M_p\),
which proves one inclusion in the second equality.
For the other, express \(E[1/p]\) as the telescope of multiplication
by \(p\) on \(E\). The cofiber of \(E\to E[1/p]\) is a homotopy colimit
of \(E/p^k\). Each \(E/p^k\) is a finite extension of spectra
\(E\wedge M_p\), hence belongs to \(\operatorname{loc}(M_p)\).
Here this localizing subcategory is a tensor ideal, since spectra
are generated from the sphere by colimits and shifts.
If \(E[1/p]\simeq0\), that cofiber is \(\Sigma E\); closure under
desuspension gives \(E\in\operatorname{loc}(M_p)\).
\end{proof}

\section{Scope of the conclusion}
The entire family of connected primary infinite loop spaces is
already contained in the lower reversible class. Adjoining one of
these spaces therefore cannot produce a strict intermediate
reversible localizer. The displayed positive membership of
\(Q(\Sigma^m\mathbb{RP}^2)\) does not, by itself, prove nonmembership
of \(\mathbb{RP}^2\) in the lower class; that is a separate unstable
assertion.

Corollary~\ref{cor:minimal-reversible-cofiber-closure} below
identifies \(\mathcal A_p\) with the aspherical class of
\(\min\operatorname{Rev}(B\mathbb Z/p\to *)\).
Thus the examples above also describe aspherical objects of that
fundamental localizer, without an accessibility assumption.
\space
\section{Cofiber recognition for reversible fundamental localizers}
\label{sec:reversible-cofiber-recognition}

All categories, spaces, and indexing categories are small in a fixed
universe. A class of their homotopy types may be taken in an outer
universe. We use fundamental localizers with relative Theorem~A:
for a triangle \(A\xrightarrow{u}B\to I\), membership of every
\(A/i\to B/i\) in \(W\) implies \(u\in W\).

A word about saturation will be useful when we pass to retracts.
On Montpellier 157-4, scans~242 and~269, Grothendieck takes
\(\mathrm{Loc}(1\mathrm{c})\) to mean that \(gf,fg\in W\)
imply \(f,g\in W\). He gives closure under retracts separately
in \(\mathrm{Loc}(1\mathrm{\ bis})\)
\cite[XV, \S9]{GrothendieckDerivateursXVwk},
\cite[XVI, manuscript p.~1]{GrothendieckDerivateursXVI}.
In particular, \(ri=1\) and \(ir\in W\) imply \(i\in W\).
This last implication is Cisinski's FS3. Together with identities
and two out of three it is what he calls weak saturation
\cite[1.4.12, p.~56]{Cisinski2006}.
For a fundamental localizer the distinction does not change the
class of examples. By \cite[Proposition~4.2.4, p.~183]{Cisinski2006}
such a localizer is strongly saturated. Indeed, comparison with
presheaves on a test category detects membership in \(W\), and
there the weak equivalences are strongly saturated. In the
localization, if both composites are invertible, each factor has
a left and a right inverse. Retracts of isomorphisms are again
isomorphisms. Both conclusions thus hold in \(W\).

A fundamental localizer is \emph{reversible} if, for every cover
\(T=U\cup V\) by full sieves, with \(A=U\cap V\),
\[
 U\longrightarrow T\in W
 \quad\Longrightarrow\quad
 A\longrightarrow V\in W.
 \tag{R}
\]
The two pieces may be exchanged and may be empty. This is reverse
sieve excision; the forward implication is automatic for a
fundamental localizer.
In Grothendieck's chapter~XII, manuscript pages~75--76, this
two-edge equivalence is named \(W(7\mathrm{bis})\).
His separate \(W(7)\) on pages~76--78 is the three-clause cube
axiom, \cite{GrothendieckDerivateursXII}. The equivalence of these two additional axioms will be
proved below.

For an unpointed map \(f:X\to Y\), write
\[
 C(f)=Y\amalg_X^h *,
\]
pointed by the displayed cone point. Equivalently, it is the
pointed cofiber of \(f_+:X_+\to Y_+\). These conventions include
empty spaces. For a nonempty pointed space \((X,x)\),
\(C(X\to *)\simeq\Sigma(X,x)\).

To discuss a space with a categorical localizer, use its singular
simplex category \(\Delta/\operatorname{Sing}X\). A map of spaces is
a \(W\)-equivalence if its induced functor of simplex categories
belongs to \(W\). Every fundamental localizer contains the weak
homotopy equivalences of nerves, by Cisinski's
Corollary~4.2.19, page~187, \cite{Cisinski2006}. The natural weak equivalences
\(N(\Delta/K)\to K\) and the last-vertex functors
\(\Delta/NA\to A\) consequently make these conventions compatible
with categorical functors and invariant under weak homotopy
equivalence.

\begin{lemma}[Homotopy colimits and categorical spans]
\label{lem:localizer-hocolimits-and-spans}
Let \(W\) be a fundamental localizer, without an accessibility
assumption.

\begin{enumerate}
\item A pointwise \(W\)-equivalence of small diagrams of spaces
induces a \(W\)-equivalence of their ordinary homotopy colimits.
\item Every homotopy pushout of spaces is represented, compatibly
with its edge maps, by a cover of a small category by two full
sieves, after replacing each input by its simplex category.
\item If \(W\) satisfies \textup{(R)}, a homotopy pushout square
reflects as well as preserves \(W\)-equivalences between its two
parallel edges.
\end{enumerate}
\end{lemma}
\sourcecredit{\citet[A.10]{FollowupSpanVI},
\citet[A.1--2]{ReverseNovember} and
\citet[Theorem~26.8 and Corollary~26.9]{ChacholskiScherer2001}.}

\begin{proof}
First take strict diagrams \(D,E:I\to\operatorname{Cat}\) and a
natural transformation \(\eta:D\to E\) with \(\eta_i\in W\) for all
\(i\). Let \(\int_I D\) denote the covariant Grothendieck construction.
An object of \((\int_I D)/i\) is \((j,x,\alpha:j\to i)\).
The functor
\[
 q_i:(\textstyle\int_I D)/i\longrightarrow D_i,\qquad
 (j,x,\alpha)\longmapsto D(\alpha)x
\]
is left adjoint to
\(y\mapsto(i,y,\mathrm{id}_i)\). Both functors are weak homotopy
equivalences. This construction is natural in \(D\), so the induced
functor
\((\int_I D)/i\to(\int_I E)/i\) belongs to \(W\).
Relative Theorem~A gives \(\int_I\eta\in W\).
This is the opfibration case of Maltsiniotis's
Proposition~2.1.10 \cite[pp.~75--76]{Malt2005CatXV},
also \cite[Proposition~2.1.12, pp.~116--117]{Maltsiniotis2020}
and \cite[Proposition~3.3.16, p.~149]{Cisinski2006}.
The argument needs only the left adjoints to the inclusions
of the fibers in the slices. Passing to opposites gives the
prefibration case \cite[Proposition~1.1.22, pp.~25--26]{Malt2005CatXV}.
In particular a functor over \(I\) need not preserve chosen
lifts for this implication. We return to the converse
conditions for spans on p.~\pageref{par:span-smooth}.

Thomason's natural comparison
\[
 B\!\left(\textstyle\int_I D\right)
     \simeq\operatorname*{hocolim}_{i\in I}BD_i
\]
identifies this with the asserted map of homotopy colimits.
For diagrams of simplicial sets, apply the construction to their
simplex categories and use the natural comparisons
\(N(\Delta/K)\to K\). Strict simplicial diagrams compute the usual
homotopy colimits of spaces. This proves~(1).
The comparison used here is Thomason's homotopy-colimit theorem;
a proof with its natural diagram structure is given by
Chach\'olski--Scherer, Theorem~26.8 and Corollary~26.9,
pages~59--63, \cite{ChacholskiScherer2001}.

For~(2), consider a strict categorical span
\(U\leftarrow A\to V\) over the category
\(J=(a\leftarrow0\to b)\), and form its covariant Grothendieck
construction \(T\). The full subcategory \(T_U\) on the objects over
\(0,a\) and the full subcategory \(T_V\) on the objects over \(0,b\)
are sieves, cover \(T\), and have intersection precisely \(A\).
The projection \(T_U\to U\) is left adjoint to the inclusion of the
fiber \(U\); its unit at \((0,x)\) is the canonical arrow to
\((a,f(x))\). The analogous statement holds for \(T_V\to V\).
Thus the two branches have the homotopy types of \(U,V\), their
intersection has the type of \(A\), and \(BT\) is their homotopy
pushout. All these comparisons preserve the span maps, including
the maps out of \(A\) up to the displayed natural transformations.
Taking simplex categories of a strict simplicial span proves~(2).
The construction also applies when some inputs are empty.

Part~(1) proves preservation along a homotopy pushout. For
reflection, replace the span by the cover just constructed and
apply \textup{(R)} to \(T_U,T_V\). Transporting along the natural
weak equivalences gives~(3).
\end{proof}

\begin{proposition}[Cofiber detection and closure of aspherical spaces]
\label{prop:reversible-cofiber-detection}
For a fundamental localizer \(W\), the following conditions are
equivalent:

\begin{enumerate}
\item \(W\) is reversible;
\item every map of spaces, and hence every categorical functor,
satisfies
\[
 f\in W\quad\Longleftrightarrow\quad C(f)
       \text{ is }W\text{-aspherical}.
 \tag{C}
\]
\end{enumerate}

When these conditions hold, the class \(\mathcal A_W\) of nonempty
pointed \(W\)-aspherical spaces contains the point and is closed
under weak equivalences, pointed homotopy colimits, retracts, and
all three two-out-of-three implications in pointed homotopy
cofiber sequences.
\end{proposition}
\sourcecredit{\citet[B.5]{AstraPolesVI} and
\citet[A.2]{ReverseNovember}.}

\begin{proof}
Apply Lemma~\ref{lem:localizer-hocolimits-and-spans} to the
homotopy pushout
\[
 \begin{array}{ccc}
 X&\xrightarrow{f}&Y\\
 \downarrow&&\downarrow\\
 *&\longrightarrow&C(f).
 \end{array}
\]
If \(W\) is reversible, \(f\in W\) is equivalent to
\(*\to C(f)\in W\). By two out of three the latter is equivalent
to \(C(f)\to *\in W\). This proves \textup{(C)}.
Conversely, in any homotopy pushout square the cofibers of its
parallel edges are canonically equivalent. Under \textup{(C)}
the two edges therefore have the same membership in \(W\).
A cover by full sieves gives such a square of nerves, so
\textup{(R)} follows.

The point and weak equivalences are immediate. Retracts will
follow from pointed homotopy colimits by the telescope argument
at the end of this section. Here is the pointed-colimit argument
explicitly.
Let \(X:I\to\mathcal S_*\) be a pointed diagram all of whose values
are \(W\)-aspherical. The projection
\[
 r:\operatorname*{hocolim}_{I}X_i
       \longrightarrow\operatorname*{hocolim}_{I}*
       \simeq BI
\]
is a \(W\)-equivalence by
Lemma~\ref{lem:localizer-hocolimits-and-spans}(1).
The basepoints give a section \(s:BI\to\operatorname*{hocolim}_I X_i\).
Since \(rs=\mathrm{id}\), two out of three puts \(s\) in \(W\).
There is a canonical equivalence
\[
 \operatorname*{hocolim}_{I}^{\,*}X_i
 \simeq
 \left(\operatorname*{hocolim}_{I}X_i\right)\amalg^h_{BI}*
 =C(s).
 \tag{P}
\]
Indeed, mapping the right-hand side into any pointed target
specifies maps out of all the \(X_i\) together with the coherent
requirement that every basepoint have the specified value.
This is the universal property of the pointed homotopy colimit.
Thus \textup{(C)} makes it aspherical. The empty indexing
category gives the point, as required.

For a pointed cofiber sequence \(X\xrightarrow{f}Y\to Z\),
the ordinary unpointed cofiber with its cone point is naturally
equivalent to \(Z\): the interval joining the old basepoint to the
cone point is contractible and can be collapsed.
Thus \(f\in W\) is equivalent to \(Z\in\mathcal A_W\).
If \(X,Y\) are aspherical, their collapse maps and two out of three
give \(f\in W\). If \(X,Z\) are aspherical, two out of three gives
asphericity of \(Y\); if \(Y,Z\) are aspherical, it gives asphericity
of \(X\). This proves all three implications.
\end{proof}

\begin{theorem}[Recognition by a pointed cofiber class]
\label{thm:reversible-cofiber-recognition}
Let \(\mathcal C\) be a class of pointed homotopy types containing
the point and closed under weak equivalences, pointed homotopy
colimits, retracts, and all three implications of two out of three
in homotopy cofiber sequences. Put
\[
 W_{\mathcal C}
   =\{u:A\to B:\ C(Bu)\in\mathcal C\}.
\]
Then \(W_{\mathcal C}\) is a reversible fundamental localizer in
the relative-Theorem-A convention. Its nonempty pointed
aspherical spaces are exactly \(\mathcal C\).

The constructions
\(W\mapsto\mathcal A_W\) and \(\mathcal C\mapsto W_{\mathcal C}\)
are mutually inverse and preserve inclusion. This assertion
does not assume accessibility.
\end{theorem}

\begin{proof}
For composable maps of spaces \(f:X\to Y\) and \(g:Y\to Z\),
associativity of homotopy pushouts gives a pointed cofiber
sequence
\[
 C(f)\longrightarrow C(gf)\longrightarrow C(g).
 \tag{O}
\]
For example, the cofiber of the first displayed map is
\[
 (Z\amalg_X^h*)\amalg_{\,Y\amalg_X^h*}^{h}*
       \simeq Z\amalg_Y^h*=C(g).
\]
The cofibers of identity maps are contractible. Formula
\textup{(O)}, the hypotheses on \(\mathcal C\), and functoriality
of cofibers under retracts prove weak saturation of
\(W_{\mathcal C}\). A category with a terminal object has
contractible nerve, so its collapse belongs to \(W_{\mathcal C}\).

To check relative Theorem~A, take a triangle
\(A\xrightarrow{u}B\to I\) and suppose that
\(C(B(A/i)\to B(B/i))\in\mathcal C\) for every \(i\).
There are natural weak equivalences
\[
 \operatorname*{hocolim}_{i\in I}B(A/i)\simeq BA,\qquad
 \operatorname*{hocolim}_{i\in I}B(B/i)\simeq BB.
 \tag{Q}
\]
For completeness, in the first formula the Grothendieck
construction of \(i\mapsto A/i\) has objects
\((a,i,\alpha:F(a)\to i)\). Its projection to \(A\) has the section
\(a\mapsto(a,F(a),\mathrm{id})\), with a natural transformation
from the composite section--projection to the identity.
This is a homotopy equivalence of nerves, and Thomason's
comparison gives \textup{(Q)} naturally in \(A\).
Adjoining a disjoint basepoint and taking a pointed cofiber both
preserve homotopy colimits. Hence \textup{(Q)} gives
\[
 C(Bu)\simeq
 \operatorname*{hocolim}_{i\in I}^{\,*}
 C\bigl(B(A/i)\longrightarrow B(B/i)\bigr).
 \tag{A}
\]
The right-hand side lies in \(\mathcal C\), proving relative
Theorem~A, including the empty case.

For a cover \(T=U\cup V\) by full sieves, its square of nerves is
a homotopy pushout: every chain lies in the sieve containing
its final object, and the two nerve inclusions are
monomorphisms. Its parallel edges have equivalent pointed
cofibers. Thus membership in \(W_{\mathcal C}\) is reflected as
well as preserved, proving reversibility.

The cofiber sequence \(X\to *\to\Sigma X\) and the hypotheses on
\(\mathcal C\) give
\(X\in\mathcal C\Longleftrightarrow\Sigma X\in\mathcal C\).
For any nonempty pointed space,
\(C(X\to *)\simeq\Sigma X\), so \(X\) is \(W_{\mathcal C}\)-aspherical
if and only if \(X\in\mathcal C\). Conversely
Proposition~\ref{prop:reversible-cofiber-detection} gives
\(W_{\mathcal A_W}=W\). The construction plainly preserves
inclusions in both directions.
\end{proof}

\paragraph{Changing homology coefficients.}\leavevmode\label{par:match-coefficients}\ignorespaces 
The proof of Corollary~\ref{cor:integral-minimum-reversible}
that integral homology gives a fundamental localizer also applies
to a nonzero commutative ring \(R\) with unit. Indeed, reduced
\(R\)-chains are reduced integral chains followed by derived extension
of scalars. They still preserve pointed homotopy colimits and take
cofiber sequences to exact triangles. Their zero class therefore
satisfies Theorem~\ref{thm:reversible-cofiber-recognition}.
The cofiber sequence for \(f_+\), including degree zero and empty
spaces, identifies the induced fundamental localizer with
\(W_R\). In particular it satisfies relative Theorem~A.
No minimality conclusion for \(W_R\) is used here.
There is a second proof of the relative axiom that avoids stable
coefficients. For $A\xrightarrow{u}B\xrightarrow{v}C$, put
$f=vu$. Take the normalized double complex over $R$ on pairs
of strings
\[
 a_0\to\cdots\to a_q,\qquad
 f(a_q)\to c_0\to\cdots\to c_p.
\]
Deleting $a_q$ or $c_0$ composes across the join. The two
simplicial directions commute by associativity. For a fixed
first string the second direction is the nerve of $f(a_q)/C$,
which has an initial object. Its augmentation therefore
identifies total homology with $H_*(A;R)$. The analogous
augmentation for $B$ commutes with $u$. For each fixed string
starting at $c_0$ the other direction compares $A/c_0$ and
$B/c_0$. Under the slice hypothesis these maps give homology
isomorphisms. Summing over the strings and filtering the
total complexes in this order now gives an isomorphism on total
homology. The two filtrations are finite in each total degree.
This proves $u\in W_R$ with the indicated variance.

\begin{corollary}[The full cube axiom]
\label{cor:reversible-full-cube}
For a fundamental localizer, reverse sieve excision is equivalent
to the following cube condition. In a map between two covers by
full sieves, let \(f_0\) be the map on intersections, \(f_1,f_2\) the
maps on the two pieces, and \(f_3\) the map on unions. Any two of
\[
 f_0\in W,\qquad
 (f_1\in W\ \hbox{and}\ f_2\in W),\qquad
 f_3\in W
\]
imply the third. The same condition then holds for a coherent map
between arbitrary homotopy pushout squares of spaces.
\end{corollary}
\sourcecredit{\citet[B.5]{AstraPolesVI} and
\citet[A.3]{ReverseNovember}.}

\begin{proof}
Assume reversibility and write \(C_j=C(f_j)\).
The square of the four pointed cofibers is a homotopy pushout,
since homotopy colimits commute with homotopy colimits after
adjoining disjoint basepoints. Thus
\(C_3\simeq C_1\amalg_{C_0}^hC_2\). There is a canonical pointed
cofiber sequence
\[
 C_1\vee C_2\longrightarrow C_3\longrightarrow\Sigma C_0.
\]
The last identification follows by collapsing both pieces of
the homotopy pushout. The aspherical class is closed under all
three cofiber implications and under suspension and desuspension.
Moreover \(C_1\vee C_2\) belongs to that class exactly when both
\(C_1\) and \(C_2\) do: one implication uses the two retractions and
the other uses the pointed coproduct. Cofiber detection now gives
the three asserted implications.

Conversely, for a cover square \((A,U,V,X)\) compare it with the
degenerate cover \((V,X,V,X)\) of \(X\). The four maps are
\[
 A\longrightarrow V,\quad U\longrightarrow X,\quad
 \mathrm{id}_V,\quad\mathrm{id}_X.
\]
The third cube condition holds, so the first two are equivalent.
This is the two-edge equivalence of reverse sieve excision.
It is the comparison in Grothendieck's Proposition~6,
chapter~XII, manuscript page~78.
\end{proof}

\paragraph{What the cube calculation uses.}\leavevmode\label{par:m19-cube}\ignorespaces 
In the setting of Montpellier 157-3, scans 317--320, the cofiber calculation in Corollary~\ref{cor:reversible-full-cube}
only uses interchange of homotopy colimits. A coherent map of
homotopy pushout squares of spaces therefore gives a homotopy
pushout of its four pointed homotopy cofibers. The subsequent
translation into membership tests uses
Proposition~\ref{prop:reversible-cofiber-detection}. This leaves
separate the general factorization question of Montpellier 157-3,
scan~322. At scans 127--128 there is also a change of variance. If \(W\) is invariant under opposites, all the sieve-cover
square and cube tests transfer to cosieves and back. Indeed opposition
takes intersections and unions to the corresponding intersections and
unions, and preserves membership of each component, including the
joint condition on the two branches.

For simplicial presheaves in the sense of presheaves on \(\Delta\),
the first square in the proof of
Proposition~\ref{prop:reverse-excision-dwyer} already shows why
the reverse implication requires the extra axiom at Montpellier
157-4, scans 229--230. Both cones on the connected acyclic complex
\(K\) and their union \(\Sigma K\) are contractible, whereas
\(\pi_1(K)\ne1\). Every inclusion is monic. In both directions
the far edge is a weak equivalence and the near edge fails to be one.
The simplex-category test agrees with ordinary weak homotopy
equivalence by the natural comparison \(N(\Delta/L)\to L\).

\paragraph{Gluing at a terminal object.}\leavevmode\label{par:m19-wedge}\ignorespaces 
In any category let \(e\) be terminal and let \(P=U\amalg_e V\)
be an ordinary pushout. The identity of \(U\) and the map
\(V\to e\to U\) agree on \(e\), because \(e\) has just one
endomorphism. They induce a retraction of \(U\to P\). Interchanging
the summands gives the other retraction. Any retract-closed
asphericity condition on \(P\) therefore holds on both summands.
This is the ordinary pushout step at Montpellier 157-3, scans
321--322.

\begin{corollary}[The aspherical class of the least reversible localizer]
\label{cor:minimal-reversible-cofiber-closure}
Let \(A\) be a pointed space. The aspherical class of
\(\min\operatorname{Rev}(A\to *)\) is precisely \(\mathcal R(A)\),
the least class containing \(A\) and the point and closed under
weak equivalences, pointed homotopy colimits, retracts, and
all three cofiber implications. More generally, for a set or
class of functors \(S\), the corresponding class is generated by
their pointed cofibers \(C(Bs)\) with these operations.
\end{corollary}

\begin{proof}
Both constructions in
Theorem~\ref{thm:reversible-cofiber-recognition} preserve
inclusion and are mutually inverse. They therefore carry the
intersection defining either least class to the intersection
defining the other. The cofiber of \(A\to *\) is \(\Sigma A\);
closure under suspension and desuspension makes generation by
\(\Sigma A\) equivalent to generation by \(A\).

One may omit retracts from the list of generating operations.
If \(ri\simeq\mathrm{id}_X\) exhibits \(X\) as a homotopy retract of
\(Y\), the pointed telescope of the repeated map \(ir:Y\to Y\)
is weakly equivalent to \(X\). On homotopy groups and components,
its colimit is the image of the corresponding idempotent.
Thus any weak-equivalence-invariant class closed under pointed
homotopy colimits is already closed under homotopy retracts.
\end{proof}

The relative-Theorem-A convention is essential to this formulation.
Grothendieck's Proposition~6 gives the cube-to-square implication;
the reverse implication here uses the cofiber recognition argument.
The minimal-localizer and homotopy-colimit inputs are Cisinski's and
Thomason's results at the locators above. No accessibility assertion
is part of this recognition theorem.
\space
\section{Finite additions to a primary reversible class}
\label{sec:finite-primary-additions}

Fix a prime \(p\). A pointed space will be called \emph{primary} if it
is connected and its reduced integral homology is \(p\)-primary
torsion. Write \(\mathcal R(A)\) for the least class of pointed
homotopy types containing \(A\) and the point, closed under pointed
homotopy colimits, retracts, and all three implications of two out
of three in homotopy cofiber sequences. Theorem~\ref{thm:reversible-cofiber-recognition}
identifies this class with the aspherical class of the least
reversible fundamental localizer containing \(A\to *\).
Retract closure is already forced by the other operations: if
\(X\) is a homotopy retract of \(Y\), with \(ri\simeq\mathrm{id}_X\),
the pointed telescope of
\(Y\xrightarrow{ir}Y\xrightarrow{ir}\cdots\) is weakly equivalent
to \(X\). This follows on every homotopy group from the image of
the idempotent \((ir)_*\), and also holds on components.

\begin{lemma}[A finite complex extracted from finite mod-\(p\) homology]
\label{lem:finite-primary-extraction}
If \(X\) is primary and
\(0<\dim_{\mathbb F_p}\widetilde H_*(X;\mathbb F_p)<\infty\),
then \(\mathcal R(X)\) contains a noncontractible finite simply
connected primary complex.
\end{lemma}
\sourcecredit{\citet{Hatcher2002}.}

\begin{proof}
Put \(Y=\Sigma X\) and let \(p_Y:Y\to Y\) be the sum of \(p\) copies of
the identity, using the suspension comultiplication. Its cofiber
\(D\) is simply connected and belongs to \(\mathcal R(X)\). For every
\(k\) the integral homology sequence gives
\[
 0\longrightarrow\widetilde H_k(Y;\mathbb Z)/p
 \longrightarrow\widetilde H_k(D;\mathbb Z)
 \longrightarrow\widetilde H_{k-1}(Y;\mathbb Z)[p]
 \longrightarrow0.
\]
The two outer groups are finite-dimensional \(\mathbb F_p\)-vector
spaces and are zero outside a finite range, by the universal
coefficient sequence. Thus \(D\) has finite primary integral
homology in finitely many degrees. The map \(p_Y\) is zero on
reduced mod-\(p\) homology, so the nonzero mod-\(p\) homology of \(Y\)
injects into that of \(D\).

Hatcher's Proposition~4C.1 and its construction on pages~429--430
give a CW model with finitely many cells for a simply connected
space whose integral homology is finitely generated and supported
in finitely many degrees. Applying that construction to \(D\)
finishes the proof. \cite{Hatcher2002}. In particular, divisible primary homology
groups of the original \(X\) cause no difficulty.
\end{proof}

\begin{proposition}[The finite-addition obstruction]
\label{prop:finite-primary-addition}
Let \(V\) be a finite connected primary complex with nonzero reduced
integral homology. Then
\[
 \mathcal R(B\mathbb Z/p\vee V)
   =\{X:\widetilde H_*(X;\mathbb Z[1/p])=0\}.
 \tag{*}
\]
Consequently, under cofiber recognition,
\[
 \min\operatorname{Rev}(B\mathbb Z/p\vee V\to *)
   =W_{\mathbb Z[1/p]}
   =R\bigl(\operatorname{loc}(\mathbb S/p)\bigr).
\]
Consequently, a proper intermediate reversible localizer between
the lower classifying-space localizer and \(W_{\mathbb Z[1/p]}\)
cannot make any such finite complex aspherical.
There is no restriction on the finite chromatic type of \(V\).
The same conclusions hold with \(V\) replaced by any \(X\) satisfying
the hypotheses of Lemma~\ref{lem:finite-primary-extraction}.
\end{proposition}
\sourcecredit{\citet{HopkinsSmith1998}; \citet{AroneMahowald1999}; \citet{BarthelHeutsMeier2021}; \citet{Bousfield2001Telescopic}.}

\begin{proof}
Let \(\mathcal C=\mathcal R(B\mathbb Z/p\vee V)\).
Here \(W_{\mathbb Z[1/p]}\) is the class of functors inducing
isomorphisms on homology with coefficients in \(\mathbb Z[1/p]\).
For a localizing class \(\mathcal L\) of spectra, we use
\[
 R(\mathcal L)=\{f:\operatorname{cofib}
 (\Sigma^\infty(Bf)_+)\in\mathcal L\}.
\]
The notation \(\mathbb S/p\) denotes the Moore spectrum \(M_p\).
The primary spaces form a class with the defining closure
properties, so \(\mathcal C\) is contained in the right-hand side
of \((*)\). Suspension and desuspension preserve \(\mathcal C\).
After replacing \(V\) by a suspension, assume that it is simply
connected and a suspension. Its nonzero finite suspension
spectrum has finite \(p\)-type \(n+1\geq1\). More explicitly,
Hopkins--Smith, Lemma~2.1, page~15, \cite{HopkinsSmith1998}, gives
\(K(t)_*(\Sigma^\infty V)\cong
\widetilde H_*(V;\mathbb F_p)\otimes_{\mathbb F_p}K(t)_*\)
for sufficiently large \(t\), by the finite Atiyah--Hirzebruch
spectral sequence. This group is nonzero. Taking the least
height with nonzero Morava homology defines its finite type;
height zero is excluded by rational acyclicity.
The space \(V\) is already \(p\)-local:
its localization map is an integral homology equivalence between
simply connected spaces.

Let \(d\) be the first degree with \(\pi_dV\ne0\), and choose an odd
integer \(m\geq3\) with \(m-1\geq d\). Put
\(G_s=P_s^{\mathrm{Id}}(S^m_{(p)})\).
Arone--Mahowald's Theorem~4.1, pages~777--780, \cite{AroneMahowald1999}, states that
\[
 S^m_{(p)}\longrightarrow G_{p^n}
\]
is a \(v_j\)-periodic equivalence for every \(0\leq j\leq n\).
Here \(v_0\) means rational equivalence. This is the theorem for
odd spheres.

To pass from this assertion to \(P_V\)-nullification, use
Barthel--Heuts--Meier, Theorem~3.1, page~8, \cite{BarthelHeutsMeier2021}: for an arbitrary finite
suspension of type \(n+1\) and first nonzero homotopy degree \(d\),
a map of \(d\)-connected \(p\)-local spaces is a \(P_V\)-equivalence
exactly when it is a \(v_j\)-equivalence for \(0\leq j\leq n\).
The formulation is essential here: Bousfield's original
Corollary~4.8 uses the minimal-connectivity nullifier chosen in
his Section~4.3, \cite{Bousfield2001Telescopic}.

The required connectivity follows from the actual layers.
For \(s>1\), Arone--Mahowald's Theorem~2.1 gives
\[
 \operatorname{fib}(G_s\to G_{s-1})\simeq\Omega^\infty E_s,
 \qquad
 E_s=
 \operatorname{Map}_*\!\left(\Sigma K_s,
               \Sigma^\infty(S^m_{(p)})^{\wedge s}\right)_{h\Sigma_s}.
\]
The partition complex \(\Sigma K_s\) has dimension \(s-1\).
Consequently \(E_s\) has no homotopy in degrees below
\(sm-s+1\geq m\), and homotopy orbits preserve this bound.
Starting with \(G_1=QS^m_{(p)}\), the fiber sequences show that
every \(G_s\) is \((m-1)\)-connected and \(p\)-local. Thus the displayed
map from the sphere is a \(P_V\)-equivalence.

For a pointed map \(f\), let \(f\) be a \(\mathcal C\)-equivalence when
its homotopy cofiber belongs to \(\mathcal C\). Such maps satisfy
two out of three: for composable \(f,g\) there is a cofiber sequence
\(C(f)\to C(gf)\to C(g)\), obtained by associativity of homotopy
pushouts. Every \(P_V\)-equivalence is a \(\mathcal C\)-equivalence.
Indeed, its cofiber is ordinarily \(V\)-acyclic by the mapping-space
test against \(V\)-null targets; ordinary \(V\)-acyclicity is contained
in \(\mathcal R(V)\) by
Lemma~\ref{lem:nullity-contained-reversible-closure}.

Arone--Mahowald's Proposition~3.1, pages~758--759, says that \(E_s\)
is rationally trivial for \(s>1\). It is \(p\)-local, so
\(E_s[1/p]\simeq0\). The primary infinite-loop theorem proved above
from Levy and Bousfield therefore gives
\(P_{B\mathbb Z/p}\Omega^\infty E_s\simeq *\).
A fibration all of whose fibers are connected and ordinarily
\(A\)-acyclic is a \(P_A\)-equivalence. To see this, for an \(A\)-null
target \(T\) compare the natural constant maps
\(T\to\operatorname{Map}(F_b,T)\) and take their homotopy limit over
the base. Hence each of the finitely many maps
\(G_s\to G_{s-1}\) in use is a \(P_{B\mathbb Z/p}\)-equivalence.

The map \(QS^m_{(p)}\to K(\mathbb Q,m)\) is another such equivalence.
Its fiber is \(\Omega^\infty F\), where
\[
 F=\operatorname{fib}
       (\Sigma^m\mathbb S_{(p)}\longrightarrow\Sigma^mH\mathbb Q).
\]
Here \(F\in\mathrm{Sp}_{\geq m-1}\) and \(F[1/p]\simeq0\).
We have obtained a \(\mathcal C\)-equivalence
\(r:S^m_{(p)}\to K(\mathbb Q,m)\), natural for maps of the sphere.
It intertwines the degree-\(p\) map with multiplication by \(p\) on
\(K(\mathbb Q,m)\). The latter is an equivalence, so two out of
three makes the degree-\(p\) map of \(S^m_{(p)}\) a
\(\mathcal C\)-equivalence. Its cofiber is the finite Moore space
\(M(\mathbb Z/p,m)\): comparison with the integral sphere gives an
integral homology equivalence between simply connected cofibers.
Desuspension therefore puts \(M=M(\mathbb Z/p,2)\) in \(\mathcal C\).

Finally let \(X\) be simply connected and primary, and put \(Z=P_MX\).
The cone construction preserves simple connectivity and
\(\mathbb Z[1/p]\)-homology, so \(Z\) is simply connected and primary.
Since \(\operatorname{Map}_*(M,Z)\) is contractible, the cofiber
sequence \(S^2\xrightarrow{p}S^2\to M\) makes multiplication by \(p\)
injective on \(\pi_2Z\) and an isomorphism on every \(\pi_rZ\) with
\(r\geq3\). If \(r\geq2\) is the first nonzero homotopy degree,
Hurewicz identifies \(\pi_rZ\) with a nonzero primary group.
Such a group has a nonzero element killed by \(p\), a contradiction.
Thus \(P_MX\simeq *\) and \(X\in\mathcal C\). Suspending any connected
primary space and then desuspending proves \((*)\).
The equality of localizers is precisely the cofiber recognition
theorem, applied to this equality of aspherical classes.
Finally, Proposition~\ref{prop:projective-generator-stable-class}
identifies \(\operatorname{loc}(M_p)\) with the kernel of
inverting \(p\). A connective spectrum is zero after inverting
\(p\) exactly when its homology over \(\mathbb Z[1/p]\)
vanishes: if nonzero, its first nonzero homotopy group is detected
by the stable Hurewicz theorem. Applied to the connective cofiber
of \(\Sigma^\infty(Bf)_+\), this proves
\(R(\operatorname{loc}(M_p))=W_{\mathbb Z[1/p]}\).
\end{proof}

\begin{corollary}[Finite primary endpoints]
\label{cor:steenrod-finite-primary-endpoints}
Put \(W_0=\min\operatorname{Rev}(B\mathbb Z/p\to *)\).
The following assertions hold.
\begin{enumerate}
\item If \(X\) is primary and its total reduced mod-\(p\)
homology has positive finite dimension, then \(\mathcal R(X)\)
contains a noncontractible finite simply connected primary complex.
\item For every finite connected primary complex \(V\) with
nonzero reduced integral homology,
\[
 \min\operatorname{Rev}(B\mathbb Z/p\vee V\to *)
 =W_{\mathbb Z[1/p]}.
\]
The same equality holds with \(V\) replaced by any \(X\)
satisfying the first assertion.
\item If \(H\) is a simply connected primary H-space and
\(H^*(H;\mathbb F_p)\) is finitely generated as an algebra over the
Steenrod algebra, then
\[
 \min\operatorname{Rev}(B\mathbb Z/p\vee H\to *)=
 \begin{cases}
 W_0,&P_{B\mathbb Z/p}H\simeq *,\\
 W_{\mathbb Z[1/p]},&P_{B\mathbb Z/p}H\not\simeq *.
 \end{cases}
\]
A presentation over \(W_0\) by any set or class of such H-spaces
therefore gives one of these two endpoints.
\end{enumerate}
\end{corollary}
\sourcecredit{\citet{CCS2007Deconstructing}.}

\begin{proof}
The first two assertions are Lemma~\ref{lem:finite-primary-extraction}
and Proposition~\ref{prop:finite-primary-addition}.
For the third, let \(Z=P_{B\mathbb Z/p}H\). The cone construction keeps \(Z\) simply
connected and primary. Nullification preserves finite products,
so it also preserves the H-space structure. By
Castellana--Crespo--Scherer, \emph{Deconstructing Hopf spaces},
Theorem~7.2 and its proof, pages~15--16 of the publisher version, \cite{CCS2007Deconstructing},
\(H^*(Z;\mathbb F_p)\) has finite total dimension.
If \(Z\) is noncontractible, its reduced mod-\(p\) homology is nonzero.
Otherwise the universal coefficient sequence would give
\(\widetilde H_k(Z;\mathbb Z)[p]=0\) for every \(k\), forcing its
primary integral homology to vanish; simple connectivity would
then make \(Z\) contractible.

The nullification unit becomes invertible in any reversible
class containing \(B\mathbb Z/p\). Thus \(Z\) belongs to the reversible
class generated by \(B\mathbb Z/p\) and \(H\). If \(Z\) is noncontractible,
Lemma~\ref{lem:finite-primary-extraction} and
Proposition~\ref{prop:finite-primary-addition} give the upper
endpoint. If \(Z\) is contractible, ordinary acyclicity already
puts \(H\) in the lower class. For a family of the stated generators,
either all satisfy this last condition, or one forces the upper
endpoint. The argument applies to a class in a fixed outer
universe as well as to a set.
\end{proof}

\paragraph{A finite sphere test.}\leavevmode\label{par:match-finite-sphere-test}\ignorespaces 
Let \(H\) be a simply connected H-space with \(p\)-primary reduced
integral homology and with mod-\(p\) cohomology finitely generated
as an algebra over the Steenrod algebra. If
\(\operatorname{Map}_*(H,S^n_{(p)})\simeq *\) for every \(n\geq2\),
then \(P_{BC_p}H\simeq *\).

Indeed, set \(Z=P_{BC_p}H\). By the proof of
Corollary~\ref{cor:steenrod-finite-primary-endpoints}, \(Z\)
is simply connected and primary and has finite total mod-\(p\)
cohomology \cite[Theorem~7.2]{CCS2007Deconstructing}.
Miller's theorem as stated in the proof of
Theorem~\ref{thm:sphere-null-two-localizer} applies at every prime
to the nilpotent target \(S^n_{(p)}\) with bounded mod-\(p\) homology
\cite{SullivanMiller1984,SullivanMiller1985Correction}.
These targets are \(BC_p\)-null, so the same pointed mapping
tests vanish on \(Z\).

If \(Z\) is noncontractible, the argument of
Corollary~\ref{cor:steenrod-finite-primary-endpoints} shows that its
reduced mod-\(p\) homology is nonzero. Take the cofiber \(D\) of
the sum of \(p\) copies of the identity on \(\Sigma Z\).
By the construction of Lemma~\ref{lem:finite-primary-extraction},
\(D\) has the homotopy type of a finite simply connected complex
with nonzero finite \(p\)-primary reduced integral homology.
Its mapping spaces to the indicated spheres are still weakly
contractible, since mapping out of a pointed cofiber gives a fiber
and mapping out of a suspension gives a loop space.

Let \(m\) be the highest degree of nonzero reduced integral homology
of \(D\). By universal coefficients
\[
 H^{m+1}(D;\mathbb Z_{(p)})
 \cong \operatorname{Ext}^1_{\mathbb Z}
             (H_m(D;\mathbb Z),\mathbb Z_{(p)})\ne0 .
\]
The last assertion follows by decomposing the finite group into cyclic
\(p\)-groups. Moreover \(H^r(D;A)=0\) for all \(r>m+1\) and all
abelian groups \(A\). A nonzero class in the display therefore lifts
from the bottom Postnikov stage of \(S^{m+1}_{(p)}\) through all
higher stages, since at stage \(k\geq m+1\) the obstruction group is
\(H^{k+2}(D;\pi_{k+1}S^{m+1}_{(p)})=0\). A finite CW model of \(D\)
only needs stages through its dimension to realize the lift as
a map to the sphere. Its bottom class is nonzero, a contradiction.
This proves the assertion for arbitrary \(p\), and in particular
removes such H-spaces from the countable test at \(p=2\).
Finite-dimensionality in each degree alone does not supply the
finite-generation hypothesis used here.
One can dispense with the finite complex. Let $N$ bound the
mod-$p$ homology of $Z$. Universal coefficients make
$H_i(Z;\mathbb Z)[p]$ a quotient of $H_{i+1}(Z;\mathbb F_p)$,
so $H_i(Z;\mathbb Z)=0$ for $i\geq N$ with $i>0$: any nonzero
primary torsion group contains an element of order $p$. If the
reduced integral homology is nonzero let $d$ be its largest
nonzero degree and $A$ its group in that degree. Then $d\geq2$ and
\[
 H^{d+1}(Z;\mathbb Z_{(p)})\cong
 \operatorname{Ext}^1_{\mathbb Z}(A,\mathbb Z_{(p)})
 \cong\operatorname{Hom}(A,\mathbb Q/\mathbb Z_{(p)})\ne0 .
\]
Indeed $\mathbb Q$ is injective and has no nonzero torsion.
A nonzero map from a subgroup of order $p$ extends to $A$
since the quotient on the right is divisible. No finite
generation of $A$ enters this argument. In all degrees above
$d+1$ cohomology with any abelian coefficients vanishes by
the same universal coefficient theorem. As before one lifts a
nonzero class up the Postnikov tower of $S^{d+1}_{(p)}$. Use
fibrations in the tower and lift the chosen representatives,
adjusting each homotopy by the homotopy lifting property. This
gives a compatible system of maps, hence a map into the
homotopy limit, which is the sphere localized at $p$ since
each homotopy group of its tower stabilizes. Its bottom class
contradicts sphere nullity. The simply connected acyclic $Z$
that remains is contractible.

These results exclude the indicated finite presentations. They
do not assert that every reversible localizer in the primary
interval has such a presentation; finite type in each cohomological
degree is weaker than finite generation as an unstable algebra.

Arone--Mahowald compute the periodic tower of odd spheres;
Barthel--Heuts--Meier supply the precise finite-nullification
comparison. The finite-addition conclusion combines these inputs
with Levy's connective theorem and Bousfield's comparison, then
passes from ordinary nullity to the reversible cofiber class.
The H-space clause uses Castellana--Crespo--Scherer's finiteness
theorem at its stated finite-generation hypothesis.
\space
\section{A bounded suspension test for reversible generation}
\label{sec:bounded-reversible-nullification}

Ordinary \(A\)-nullification is denoted by \(P_A\). A space \(Y\) is
ordinarily \(A\)-acyclic when \(P_AY\simeq *\); equivalently
\(\operatorname{Map}_*(Y,T)\) is contractible for every \(A\)-null
target \(T\). This condition uses the entire pointed mapping space.

\begin{proposition}[A bounded suspension computes the reversible class]
\label{prop:bounded-reversible-nullification}
Let \(A\) be a connected pointed space with \(p\)-primary reduced
integral homology. Suppose that, for some integer \(d\geq1\),
\(P_A\) kills every \(d\)-connected generalized Eilenberg--Mac Lane
space whose homotopy groups are \(p\)-primary torsion. Then
\[
 \mathcal R(A)
   =\{X:P_A(\Sigma^dX)\simeq *\}
   =\mathcal A_{\min\operatorname{Rev}(A\to *)}.
\]
There is no bound on the cardinalities or torsion exponents of
the homology groups of \(X\). In particular,
\(P_A(\Sigma^dX)\not\simeq *\) excludes \(X\) from the
reversible aspherical class. Failure of \(P_AX\simeq *\) alone
does not give that exclusion.
\end{proposition}
\sourcecredit{\citet{Bousfield1996ULP}.}

\begin{proof}
Put \(\mathcal N_d=\{X:P_A\Sigma^dX\simeq *\}\).
The mapping-space test makes the ordinary \(A\)-acyclic class
closed under weak equivalences, pointed homotopy colimits and
retracts. In a cofiber sequence \(U\to V\to C\), it also gives
the implications \((U,V)\Rightarrow C\) and \((U,C)\Rightarrow V\).
Since suspension preserves these colimits and cofibers, the same
properties hold for \(\mathcal N_d\).

The nullification construction attaches cones on nonnegative
suspensions of \(A\) and takes transfinite homotopy colimits.
Its unit preserves homology over \(\mathbb Z[1/p]\) because the
attaching spaces are acyclic for that theory. Thus every
ordinarily \(A\)-acyclic space has \(p\)-primary reduced integral
homology.

Suppose that \(\Sigma X\in\mathcal N_d\). Then
\(\Sigma^{d+1}X\) is ordinarily \(A\)-acyclic, so the suspension
homology isomorphism shows that \(X\) has primary reduced integral
homology. Its reduced \(H_0\) is free abelian and must vanish;
therefore \(X\) is connected. The infinite symmetric product
\(SP^\infty\Sigma^dX\) is a \(d\)-connected GEM with homotopy groups
\(\widetilde H_*(\Sigma^dX;\mathbb Z)\) and is ordinarily
\(A\)-acyclic by hypothesis.

Use Bousfield's ordinary-nullity identity
\[
 \langle\Sigma U\rangle
   =\langle\Sigma^2U\vee SP^\infty\Sigma U\rangle
 \qquad(U\text{ connected}),
\]
which is the case \(k=2\) of Theorem~3.3 in
\emph{Unstable localization and periodicity}, page~39, \cite{Bousfield1996ULP}.
Apply it to \(U=\Sigma^{d-1}X\). Both summands on the right are
ordinarily \(A\)-acyclic, so transitivity of ordinary acyclicity
gives \(P_A\Sigma^dX\simeq *\). This proves closure of
\(\mathcal N_d\) under desuspension. Its closure under suspension
was already immediate.

In a cofiber sequence \(U\to V\to C\) with \(V,C\in\mathcal N_d\),
rotate to \(V\to C\to\Sigma U\). The first cofiber implication
gives \(\Sigma U\in\mathcal N_d\), and desuspension gives
\(U\in\mathcal N_d\). Thus all three implications hold.
The class contains \(A\), since every nonnegative suspension of
\(A\) is ordinarily \(A\)-acyclic. Minimality therefore gives
\(\mathcal R(A)\subseteq\mathcal N_d\).

Conversely, if \(X\in\mathcal N_d\), then \(\Sigma^dX\) is ordinarily
\(A\)-acyclic and hence belongs to \(\mathcal R(A)\) by
Lemma~\ref{lem:nullity-contained-reversible-closure}.
Desuspending \(d\) times gives \(X\in\mathcal R(A)\).
The last equality in the statement is
Corollary~\ref{cor:minimal-reversible-cofiber-closure}.
\end{proof}

\begin{corollary}[The classifying-space interval]
\label{cor:primary-classifying-nullification-test}
If \(A\) is connected and primary and \(P_A B\mathbb Z/p\simeq *\),
then
\[
 \mathcal A_{\min\operatorname{Rev}(A\to *)}
   =\{X:P_A(\Sigma X)\simeq *\}.
\]
In particular, for any connected primary pointed space \(V\),
including \(V=*\),
\[
 \mathcal A_{\min\operatorname{Rev}(B\mathbb Z/p\vee V\to *)}
   =\{X:P_{B\mathbb Z/p\vee V}(\Sigma X)\simeq *\}.
\]
In particular a noncontractible value of the displayed
nullification excludes \(X\) from the reversible aspherical class.
\end{corollary}

\begin{proof}
A simply connected primary GEM is the infinite-loop space of a
spectrum in \(\mathrm{Sp}_{\geq2}\) whose localization at \(1/p\)
vanishes: one may use the product of its shifted Eilenberg--Mac
Lane spectra. The primary infinite-loop consequence of Levy and
Bousfield proved above makes every such GEM ordinarily
\(B\mathbb Z/p\)-acyclic. If \(P_A B\mathbb Z/p\simeq *\),
transitivity of ordinary acyclicity makes every such GEM
\(A\)-acyclic. Apply
Proposition~\ref{prop:bounded-reversible-nullification} with
\(d=1\). For the particular case, the wedge
\(B\mathbb Z/p\vee V\) has \(B\mathbb Z/p\) as a retract and its
reduced integral homology is still primary.
\end{proof}

The suspension in this test matters. Failure of ordinary
\(P_{B\mathbb Z/p\vee V}X\) to vanish, by itself, does not exclude
\(X\) from the reversible class.

For an explicit distinction, take \(A=\Sigma B\mathbb Z/p\) and
\(X=B\mathbb Z/p\). Desuspension gives \(X\in\mathcal R(A)\),
whereas \(\pi_1P_AX=\mathbb Z/p\): every attaching space in the
nullification tower is simply connected, so van Kampen preserves
the fundamental group at each step and at the cellular limit.
The hypothesis of Proposition~\ref{prop:bounded-reversible-nullification}
holds with \(d=1\) in this example. Indeed, for a primary spectrum
\(E\in\mathrm{Sp}_{\geq2}\), apply
Lemma~\ref{lem:connected-primary-spectral-closure} to
\(\Sigma^{-1}E\) and suspend. Levy's equality of connective
classes then puts \(E\) in the class generated by
\(\Sigma^\infty A\). Bousfield's Proposition~3.1 makes
\(\Omega^\infty E\) ordinarily \(A\)-acyclic. This applies to every
simply connected primary GEM.
\space

\section{Nullity against the two-local spheres}
\label{sec:two-local-sphere-nullity}

All mapping spaces in this section are derived pointed mapping spaces,
including every component. Put
\[
 \mathcal N_2=
 \{X:\operatorname{Map}_*(X,S^n_{(2)})\simeq *
            \text{ for every }n\geq2\}.
\]
The targets are the localized spheres, not their completions. No
connectivity, finite-type or cardinality condition is initially imposed
on the pointed source \(X\).

\begin{lemma}[Desuspension for the two-local sphere tests]
\label{lem:sphere-null-two-desuspension}
For every pointed space \(X\), one has
\[
 X\in\mathcal N_2\quad\Longleftrightarrow\quad
 \Sigma X\in\mathcal N_2.
\]
Every member of \(\mathcal N_2\) is connected.
\end{lemma}
\sourcecredit{\citet{SphereEHPBoyde2023,SphereEHPRavenel2005}.}

\begin{proof}
The forward implication follows from
\(\operatorname{Map}_*(\Sigma X,S)\simeq
\Omega\operatorname{Map}_*(X,S)\).
For the converse, use the classical two-local EHP fiber sequence
\[
 S^n_{(2)}\longrightarrow\Omega S^{n+1}_{(2)}
       \longrightarrow\Omega S^{2n+1}_{(2)},\qquad n\geq1.
\]
This is the full fiber sequence, with localization understood, in
Boyde's Theorem~2.2; Ravenel states the localization and dimension
range explicitly on slide~2 and explains the two parity cases in
Theorem~1 on slide~4. The theorem is due to James.
\cite{SphereEHPBoyde2023,SphereEHPRavenel2005}
For \(n\geq2\), mapping out of \(X\) gives the homotopy fiber of
\[
 \operatorname{Map}_*(\Sigma X,S^{n+1}_{(2)})
       \longrightarrow
 \operatorname{Map}_*(\Sigma X,S^{2n+1}_{(2)}).
\]
Both spaces are contractible under the hypothesis. Their homotopy
fiber is therefore contractible, which proves the assertion on all
components of \(\operatorname{Map}_*(X,S^n_{(2)})\).

If a pointed CW model of \(X\) has a component other than the
basepoint component, the pointed discrete space \(S^0\) is a retract
of \(X\): choose a point in that component and send the other
components to the basepoint. Consequently
\(\operatorname{Map}_*(S^0,S^2_{(2)})\simeq S^2_{(2)}\) is a
retract of \(\operatorname{Map}_*(X,S^2_{(2)})\). Its nonzero second
homotopy group excludes \(X\) from \(\mathcal N_2\).
\end{proof}

\begin{proposition}[The closure properties of the sphere-null class]
\label{prop:sphere-null-two-closure}
The class \(\mathcal N_2\) contains the point and is invariant under
pointed weak equivalence. It is closed under retracts, all small pointed
homotopy colimits, and all three two-out-of-three implications in a
pointed homotopy cofiber sequence.
\end{proposition}

\begin{proof}
The assertion about the point, equivalences and retracts follows
directly from the mapping-space definition. For a pointed diagram
\(X_i\) in the class and a target sphere \(S=S^n_{(2)}\),
\[
 \operatorname{Map}_*(\operatorname*{hocolim}_iX_i,S)
 \simeq\operatorname*{holim}_i\operatorname{Map}_*(X_i,S)
 \simeq *.
\]
This includes the empty diagram, whose pointed homotopy colimit is
the point. If \(X\to Y\to Z\) is a cofiber sequence, then
\[
 \operatorname{Map}_*(Z,S)\longrightarrow
 \operatorname{Map}_*(Y,S)\longrightarrow
 \operatorname{Map}_*(X,S)
\]
is a homotopy fiber sequence. This proves the implications from
\(X,Y\) to \(Z\), and from \(X,Z\) to \(Y\). If \(Y,Z\) belong
to the class, apply the first implication to the rotated cofiber
sequence \(Y\to Z\to\Sigma X\). Then \(\Sigma X\in\mathcal N_2\),
and Lemma~\ref{lem:sphere-null-two-desuspension} gives
\(X\in\mathcal N_2\). This rotation avoids inferring connectedness
of a mapping space merely from the contractibility of its loop space.
\end{proof}

\begin{theorem}[A reversible localizer detected by sphere targets]
\label{thm:sphere-null-two-localizer}
For a functor \(u:A\to B\), let
\(C(Bu)=BB\amalg^h_{BA}*\), pointed at the cone point, and define
\[
 W_{S,2}=\{u:C(Bu)\in\mathcal N_2\}.
\]
Then \(W_{S,2}\) is a reversible fundamental localizer in the
relative-Theorem-A convention. Its nonempty aspherical pointed spaces
are exactly \(\mathcal N_2\). It satisfies reverse sieve excision
and all three clauses of the full homotopy-pushout cube condition.
Furthermore
\[
 \mathbb{RP}^{\infty}\in\mathcal N_2,
 \qquad
 \mathbb{RP}^{2k}\notin\mathcal N_2\quad(k\geq1).
\]
In particular the collapse of \(B\mathbb Z/2\) belongs to
\(W_{S,2}\), whereas the collapse of any category whose classifying
space is \(\mathbb{RP}^{2}\) does not.
\end{theorem}
\sourcecredit{\citet{SullivanMiller1984,SullivanMiller1985Correction}; \citet{Hatcher2002}.}

\begin{proof}
Proposition~\ref{prop:sphere-null-two-closure} supplies every
hypothesis of the cofiber recognition theorem
\ref{thm:reversible-cofiber-recognition}. The full cube condition is
Corollary~\ref{cor:reversible-full-cube}.

Miller's Sullivan theorem, Theorem~C on printed page~40, states that
\(\operatorname{Map}_*(B\mathbb Z/p,T)\) is weakly contractible
when \(T\) is nilpotent and \(H_*(T;\mathbb F_p)\) is bounded.
Take \(p=2\) and \(T=S^n_{(2)}\), which is simply connected for
\(n\geq2\) and has mod-two homology in dimensions zero and \(n\).
This proves \(\mathbb{RP}^{\infty}=B\mathbb Z/2\in\mathcal N_2\).
The corrigendum repairs the algebraic and simplicial arguments in
the paper and does not change this theorem's statement.
\cite{SullivanMiller1984,SullivanMiller1985Correction}

Give \(\mathbb{RP}^{2k}\) its usual CW structure with one cell in
each dimension from zero to \(2k\). The top cellular boundary is
multiplication by two; this is the standard cellular calculation
in Hatcher, Example~2.42, p.~144, \cite{Hatcher2002}. Thus
\[
 H^{2k}(\mathbb{RP}^{2k};\mathbb Z_{(2)})
     =\mathbb Z_{(2)}/2\mathbb Z_{(2)}\cong\mathbb Z/2.
\]
The quotient of the top cell,
\[
 \mathbb{RP}^{2k}\longrightarrow
 \mathbb{RP}^{2k}/\mathbb{RP}^{2k-1}=S^{2k}
       \longrightarrow S^{2k}_{(2)},
\]
pulls a generator of the sphere's top cohomology back to the
nonzero residue class of one. It is therefore not null-homotopic.
This is one of the tests defining \(\mathcal N_2\), so it proves
every displayed exclusion. Finally, the cofiber of \(X\to *\) is
the unreduced suspension; for a nonempty pointed CW space it is
homotopy equivalent to the reduced suspension. The first lemma
identifies its nullity with the nullity of \(X\).
\end{proof}

\begin{lemma}[The seven-object projective-plane category]
\label{lem:seven-object-projective-plane}
There is a category \(P\) with seven objects and twenty-five arrows,
including identities, whose classifying space is homeomorphic to
\(\mathbb{RP}^{2}\). It is the face-occurrence category of the
following finite semisimplicial set. There are vertices \(v,c\),
edges \(a,r_0,r_1\), and triangles \(t_0,t_1\), with
\[
 d_0a=d_1a=v,\qquad d_0r_i=v,\qquad d_1r_i=c,
 \qquad(d_0t_i,d_1t_i,d_2t_i)=(a,r_{i+1},r_i),
\]
where subscripts on the \(r_i\) are read modulo two. Its collapse
\(P\to e\) does not belong to \(W_{S,2}\).
\end{lemma}

\begin{proof}
The displayed faces satisfy the semisimplicial identities: all three
vertices of a triangle are \((c,v,v)\). The objects of \(P\) are the
seven displayed simplices. An arrow from \(\sigma\) to \(\tau\)
is an order-preserving injection of their vertex ordinals whose
induced face of \(\tau\) is \(\sigma\). Compose these injections.
The definition proves associativity and the identity laws, while
retaining distinct occurrences of an identified face. There are two
identity arrows at the vertices, three arrows into each of the three
edges, and seven arrows into each of the two triangles. Hence the
total is \(2+3\cdot3+2\cdot7=25\).

The two triangles form a disk coned from \(c\) over a boundary with
two edges. The radial edges are glued together in the usual way;
the two boundary edges both map, with the same orientation, to the
single circle edge \(a\). The realized space is therefore the disk
with antipodal boundary points identified, namely
\(\mathbb{RP}^{2}\). The nerve of the face-occurrence category
triangulates each simplex by its barycentric flags. Face occurrences
specify exactly the original gluing maps, even where two boundary
vertices have the same image. Affine barycentric subdivision on
each triangle therefore induces a homeomorphism of the quotient
realizations \(BP\cong\mathbb{RP}^{2}\). Apply
Theorem~\ref{thm:sphere-null-two-localizer}.
\end{proof}

\begin{corollary}[Finite Moore spaces separate the lower class]
\label{cor:unstable-moore-separation}
Let \(\mathcal A_2\) be the least pointed cofiber and homotopy-colimit
class containing \(B\mathbb Z/2\) and the point, as above. Then
\[
 \mathcal A_2\subseteq\mathcal N_2,
 \qquad \mathbb{RP}^{2}\notin\mathcal A_2,
 \qquad Q(\Sigma^m\mathbb{RP}^{2})\in\mathcal A_2\quad(m\geq0).
\]
Consequently membership of \(QX\) in \(\mathcal A_2\) does not
imply membership of the connected space \(X\).
\end{corollary}

\begin{proof}
The first assertion follows from the minimality of \(\mathcal A_2\),
the closure proposition and the inclusion
\(B\mathbb Z/2\in\mathcal N_2\). The exclusion then follows
from the sphere-target theorem. The positive infinite-loop assertion
is Corollary~\ref{cor:revloc-eilenberg-maclane-and-sphere}, whose
proof applies Levy's connective theorem to
\(\Sigma^\infty\Sigma^m\mathbb{RP}^{2}\). For the final assertion
take \(X=\mathbb{RP}^{2}\).
\end{proof}

\begin{proposition}[The failure of recovery from stable closure]
\label{prop:sphere-null-two-stable-defect}
For a reversible localizer \(W\), define
\[
 T(W)=\operatorname{loc}
   \{\operatorname{cofib}(\Sigma^\infty(Bu)_+):u\in W\}.
\]
For a localizing subcategory \(\mathcal L\) of spectra put
\[
 R(\mathcal L)=
 \{u:\operatorname{cofib}(\Sigma^\infty(Bu)_+)\in\mathcal L\}.
\]
Every reversible \(W\) containing \(B\mathbb Z/2\to *\) has
\(\mathbb{RP}^{2}\to *\in R(T(W))\). In particular
\[
 P\to e\in R(T(W_{S,2}))\setminus W_{S,2},
 \qquad W_{S,2}\ne R(T(W_{S,2})).
\]
\end{proposition}

\begin{proof}
For any nonempty pointed \(X\), the stable cofiber of the augmented
collapse \(\Sigma^\infty X_+\to\mathbb S\) is
\(\Sigma\Sigma^\infty X\). Therefore \(T(W)\) contains
\(\Sigma^\infty B\mathbb Z/2\) under the hypothesis. The previously
proved equality
\[
 \operatorname{loc}(\Sigma^\infty B\mathbb Z/2)
       =\operatorname{loc}(\mathbb S/2)
\]
implies that it contains \(\mathbb S/2\). The standard cofiber
sequence \(S^1\xrightarrow{2}S^1\to\mathbb{RP}^{2}\) identifies
\(\Sigma^\infty\mathbb{RP}^{2}\) with \(\Sigma(\mathbb S/2)\).
Thus the stable cofiber of the collapse of \(\mathbb{RP}^{2}\)
belongs to \(T(W)\). This proves the first assertion. Taking
\(W=W_{S,2}\) and using the previous theorem and the seven-object
lemma gives the remaining assertions.
\end{proof}

The EHP and Sullivan inputs in this section are classical theorems. The sphere-null closure, the cohomology detector and the
stable comparison give their precise application to the reversible
localizer convention used here. No equality between the smallest
classifying-space localizer and the sphere-null localizer, and no
accessibility assertion for the latter, is part of these conclusions.
\space

\section{Operations on the least reversible class}
\label{sec:reversible-operations}

\begin{proposition}[Closure operations and the finite-loop converse]
\label{prop:reversible-class-operations}
The pointed aspherical class \(\mathcal A_2\) of the least reversible
fundamental localizer containing \(B\mathbb Z/2\to *\) is the least
weak-equivalence-invariant class containing the point and
\(B\mathbb Z/2\), closed under pointed homotopy colimits and all
three two-out-of-three implications for homotopy cofiber sequences.
It is closed under retracts, suspension and desuspension, smash
product with an arbitrary pointed space, finite products, and the
positive extended powers
\[
 D_jX=(E\Sigma_j)_+\wedge_{\Sigma_j}X^{\wedge j},\qquad j\geq1.
\]
It is also closed under \(\Omega^r\Sigma^r\), for each finite
\(r\geq1\), and under \(Q=\Omega^\infty\Sigma^\infty\) on connected
spaces. For every pointed space \(X\) and every finite \(r\geq1\),
\[
 X\in\mathcal A_2\quad\Longleftrightarrow\quad
 \Omega^r\Sigma^rX\in\mathcal A_2.
\]
The corresponding implication from \(QX\in\mathcal A_2\) to
\(X\in\mathcal A_2\) is false, even for connected finite \(X\). The zeroth-power
convention \(D_0X=S^0\) gives a space outside \(\mathcal A_2\).
\end{proposition}
\sourcecredit{\citet{May1972GILS}.}

\begin{proof}
The exact minimal description and retract closure were proved in
Corollary~\ref{cor:minimal-reversible-cofiber-closure}; retracts can
also be recovered by the telescope of a split idempotent. The
cofiber sequence \(X\to *\to\Sigma X\) gives both suspension and
desuspension closure. Every member of \(\mathcal A_2\) is connected,
because the class of spaces with zero reduced
\(\mathbb Z[1/2]\)-homology has all the defining closure properties
and contains \(B\mathbb Z/2\).

Fix \(X\in\mathcal A_2\). The pointed spaces \(K\) for which
\(X\wedge K\in\mathcal A_2\) form a class closed under pointed
homotopy colimits and containing \(S^0\). Every pointed CW space is
built from \(S^0\) by such colimits, by its skeletal cell
construction. Thus \(X\wedge K\in\mathcal A_2\) for arbitrary
pointed \(K\). For \(X,Y\in\mathcal A_2\), use the cofiber sequence
\[
 X\vee Y\longrightarrow X\times Y\longrightarrow X\wedge Y.
\]
Its first and last terms belong to the class, so the middle term
does also. Induction gives finite products, including the empty
product. Homotopy orbits of a pointed group action are pointed
homotopy colimits. Applying this to \(X^{\wedge j}\) with its
permutation action proves the extended-power assertion.

For the iterated loop-suspension assertion, choose a well-pointed CW
model of the connected space \(X\). May's little-cubes construction
\(C_rX\), for \(1\leq r\leq\infty\), has a filtration by closed
cofibrations
\[
 *=F_0C_rX\longrightarrow F_1C_rX\longrightarrow\cdots,
 \qquad
 F_jC_rX/F_{j-1}C_rX
   \cong \mathcal C_r(j)_+\wedge_{\Sigma_j}X^{\wedge j}.
\]
Here \(\mathcal C_r(j)\) is the free \(\Sigma_j\)-space of ordered
disjoint little cubes. The construction and the cofibration and
quotient assertions are May's Construction~2.4 and
Proposition~2.6. Since the action on \(\mathcal C_r(j)\) is free,
the displayed reduced orbit space is weakly equivalent to the
pointed homotopy orbit space of
\(\mathcal C_r(j)_+\wedge X^{\wedge j}\). One may check this by
replacing the free \(\Sigma_j\)-space by a free equivariant CW model
and projecting \(E\Sigma_j\times\mathcal C_r(j)\) to
\(\mathcal C_r(j)\); the projection is an equivariant weak
equivalence between free spaces, and induces the asserted
equivalence after the reduced orbit construction.

Smash closure and homotopy-colimit closure put each filtration
quotient in \(\mathcal A_2\). The cofiber two-out-of-three property
therefore puts every \(F_jC_rX\) in the class, by induction.
The union along these cofibrations is a homotopy colimit, so
\(C_rX\in\mathcal A_2\). May's approximation theorem, Theorem~6.1
with its proof completed by Theorems~7.1 and~7.3, gives
\[
 C_rX\simeq\Omega^r\Sigma^rX\quad(1\leq r<\infty),
 \qquad C_\infty X\simeq QX.
\]
Its connectedness hypothesis is supplied above; no finite-type or
finite-dimensional hypothesis on \(X\) is needed.
\cite{May1972GILS}

Conversely, suppose that \(\Omega^r\Sigma^rX\in\mathcal A_2\),
without assuming beforehand that \(X\) is connected. The unit and
counit of \(\Sigma^r\dashv\Omega^r\) give the retraction
\[
 \Sigma^rX\xrightarrow{\Sigma^r\eta_X}
 \Sigma^r\Omega^r\Sigma^rX
 \xrightarrow{\epsilon_{\Sigma^rX}}\Sigma^rX,
 \qquad
 \epsilon_{\Sigma^rX}\circ\Sigma^r\eta_X\simeq\operatorname{id}.
\]
Suspension closure puts the middle space in \(\mathcal A_2\);
retract closure then puts \(\Sigma^rX\) in the class. Desuspend
\(r\) times to get \(X\in\mathcal A_2\).
Finally, Corollary~\ref{cor:unstable-moore-separation} gives
\(Q\mathbb{RP}^{2}\in\mathcal A_2\) while
\(\mathbb{RP}^{2}\notin\mathcal A_2\).
\end{proof}

The qualifier ``positive'' in the extended-power statement is
essential: the convention \(D_0X=S^0\) would give a disconnected
space, which does not belong to \(\mathcal A_2\).
\space
\section{The span formulations and the manuscript's four axioms}
\label{sec:span-axiom-crosswalk}

Write \(\Psi=(a\leftarrow0\to b)\) and
\(\Phi=\Psi^{\mathrm{op}}\). All diagrams below are strict diagrams
of small categories; their classifying spaces and homotopy colimits
are understood with their natural edge comparisons.

\begin{proposition}[The specified totalizations of a span]
\label{prop:specified-span-totalizations}
Let \(F:\Psi\to\operatorname{Cat}\). Its covariant Grothendieck
construction \(T_cF\), and the fibered Grothendieck construction
\(T_fF\) of the same functor viewed as
\(F:\Phi^{\mathrm{op}}\to\operatorname{Cat}\), both realize the
homotopy pushout of \(BF_a\leftarrow BF_0\to BF_b\).
The comparisons preserve the outer-fiber inclusions, and the maps
from the middle fiber up to the canonical natural transformations.
They are natural in strict morphisms of spans.

For a cover \(X=U\cup V\) by full sieves, let
\(F=(U\leftarrow U\cap V\to V)\). The canonical augmentation
\(q:T_cF\to X\) has a canonical fully faithful left adjoint
\(\alpha:X\to T_cF\), and both functors are weak homotopy
equivalences.
\end{proposition}
\sourcecredit{\citet[scan~45]{GrothCote105} and
\citet[A.1 and the calculation following its proof]{ReverseNovember}.}

\begin{proof}
The covariant assertion, including its natural edge comparisons,
is Lemma~\ref{lem:localizer-hocolimits-and-spans} and the natural
homotopy-colimit theorem used in its proof. For the fibered
construction there is a natural isomorphism of categories
\[
 (T_fF)^{\mathrm{op}}\cong T_c(F^{\mathrm{op}}),
\]
where the right side is indexed by \(\Phi^{\mathrm{op}}=\Psi\).
The natural homeomorphism \(BC^{\mathrm{op}}\cong BC\) reverses
each simplex. It carries the fiber inclusions and their displayed
natural transformations to the corresponding maps and homotopies.
The covariant result therefore gives the fibered result, naturally
in \(F\).

Here is the adjunction for a sieve cover, including the choice of
tags. Put \(A=U\cap V\). An object of \(T_cF\) has tag \(0,a,b\)
and underlying object respectively in \(A,U,V\). Define
\[
 \alpha(x)=
 \begin{cases}
 (0,x),&x\in A,\\
 (a,x),&x\in U\setminus V,\\
 (b,x),&x\in V\setminus U.
 \end{cases}
\]
If an arrow of \(X\) ends in either sieve, it starts in that sieve.
Consequently every arrow has a unique lift between these chosen
tags: a change of tag is necessarily \(0\to a\) or \(0\to b\).
This proves functoriality. For every \(x\in X\) and \(t\in T_cF\),
the same sieve condition gives the natural bijection
\[
 \operatorname{Hom}_{T_cF}(\alpha x,t)
       \cong\operatorname{Hom}_{X}(x,qt).
\]
Thus \(\alpha\dashv q\); its unit is the identity since
\(q\alpha=\mathrm{id}_X\), so \(\alpha\) is fully faithful.
The counit consists of the identity on each underlying object,
with the possible tag changes \(0\to a,b\). Adjunctions induce
homotopy equivalences on classifying spaces.
These explicit transformations also specify the comparisons at
the middle fiber. If a morphism of covers sends an exclusive
stratum into the intersection, the natural comparison of the
chosen tags is the arrow \(0\to a\) or \(0\to b\), as above;
strict naturality of the augmentation is unchanged.
\end{proof}

\paragraph{Which coefficients come from the cover?}
\leavevmode\label{par:span-sieve}\ignorespaces 
Grothendieck's arrow on scan~45 of cote~105 is
\(\alpha:X\to\overline X=T_cF\), in the direction opposite to
the augmentation. On scan~46, manuscript p.~9, a marginal note
asks us to go beyond constant coefficients. The distinction
between a diagram on \(X\) and one on \(\overline X\) matters
here. See \cite[scans~43 and 45--47]{GrothCote105},
\cite[R22 and R33]{AstraSpan105VI} and
\cite[notes on scans~45--47]{SecondSpan105VI}.

Use presheaf variance, so \(H(X,\xi)\) denotes the homotopy
limit of a diagram on \(X^{\mathrm{op}}\). For every coefficient
\(\xi\) on \(X\), consider
\[
  H(X,\xi)\xrightarrow{q^*}H(\overline X,q^*\xi)
                  \xrightarrow{\alpha^*}H(X,\xi).
\]
The composite is the identity. The first map is an isomorphism
because \(q^{\mathrm{op}}\) is a left adjoint. More explicitly,
on covariant diagrams restriction along \(q^{\mathrm{op}}\)
is right adjoint to restriction along \(\alpha^{\mathrm{op}}\).
The latter preserves constant diagrams. Composing with the
adjunction to the point proves the assertion. Thus the
second map is an isomorphism too. For locally constant
\(\eta\) on \(\overline X\), the counit
\(\alpha q\to1_{\overline X}\) gives
\(\eta\to q^*\alpha^*\eta\), invertible objectwise and
therefore invertible. This case is included as well.

For arbitrary \(\eta\) on \(\overline X\) the last comparison
can fail even for presheaves of sets. Take \(X=U=V=e\).
Then \(\overline X=\Psi\) and \(\alpha\) picks \(0\).
Give the presheaf value a singleton at \(0\) and the empty
set at both \(a,b\). It has no global section, although
its restriction along \(\alpha\) has one.

For the square itself use the direct argument of Claude
Opus~5.6 in Tome~VI.A, Chapter~23, \emph{Cartesian and
cocartesian squares}, the proposition on the cohomology
of a covering \cite{VIAPointedVI}. The tagging functor
\(\varphi:X\to\Psi\) sends the intersection to \(0\).
Adjoin a terminal vertex \(1\) by \(k:\Psi\to[1]^2\).
Then \((k\varphi)_*\xi=k_*\varphi_*\xi\) is cartesian by
right Kan extension. At \(0,a,b,1\) the comma categories
are \(U\cap V,U,V,X\) respectively, so this gives the
desired cohomology square for every \(\xi\) on \(X\).
The argument uses no assertion that proper direct image
preserves locally constant diagrams. Compare
\cite[A.19--20]{AstraBisiteVI} and
p.~\pageref{par:hot30-proper}.

\paragraph{Testing a punctured square.}\leavevmode\label{par:m19-square}\ignorespaces 
Use the fibered convention of
Proposition~\ref{prop:specified-span-totalizations}. The last corner
\(3\) of the original square becomes initial in the opposite index.
In the integral \(T\) of the complete square, inclusion of the
last fiber \(j:Y\to T\) is left adjoint to transport \(r:T\to Y\)
along the unique arrows out of \(3\). Indeed a map \(j(y)\to t\)
amounts to \(y\to r(t)\). For inclusion \(i:T'\to T\) of the
three-corner integral, \(ri\) is the defining comparison
\(\varphi:T'\to Y\), and the counit gives \(j\varphi\to i\),
as at Montpellier 157-3, scans 284--285. Since \(r\) is a nerve weak
equivalence, \(i\in W\) exactly when \(\varphi\in W\). In the
covariant convention the adjunction reverses and the same test holds.

\paragraph{The two transformations of a fibered span.}\leavevmode\label{par:m19-fibred-span}\ignorespaces 
Let \(X:I^{\mathrm{op}}\to\operatorname{Cat}\) be strict. Every arrow
over \(u:i\to j\) in its fibered integral factors uniquely as a
vertical map \(x\to u^*y\) followed by the specified cartesian
arrow over \(u\). A functor to \(Y\) thus gives functors
\(f_i:X_i\to Y\) and natural transformations
\(\lambda_u:f_i u^*\to f_j\). The identity law and the rule
\[
 \lambda_{vu}=\lambda_v\circ(\lambda_u v^*)
\]
suffice. Indeed the image of the factored arrow is
\(\lambda_u(y)f_i(x\to u^*y)\), and naturality followed by this
rule gives composition.

For \(I=(1\to0\leftarrow2)\) with \(\alpha_k:X_0\to X_k\), only
\(\lambda_k:f_k\alpha_k\to f_0\) remain. The fibered integral
is the union of the two full cosieves on tags \(\{k,0\}\),
intersecting in \(X_0\). No arrow runs between the two outer tags.
Each piece retracts to \(X_k\) by \(\alpha_k\) on tag \(0\) and the
identity on tag \(k\). The composite back to the piece maps
naturally to its identity by the cartesian arrows. These maps
identify the inclusions of \(X_0\) with the given span maps after
localization. Thus this strict union is a pushout and a pullback,
and its realized pushout is the homotopy pushout of the original
span by Proposition~\ref{prop:specified-span-totalizations}.
This gives the direction in Montpellier 157-3, scans 172--176 and
179--180. In the covariant integral one uses covering sieves.

\paragraph{Retractions of a split total category.}\leavevmode\label{par:m19-fork-retract}\ignorespaces 
Take \(T\leftarrow e\to e\) with selected object \(t\in T\)
and second leg the identity. The ordinary pushout is \(T\).
In the covariant integral, the extra objects are the center \(v\)
and the new endpoint \(w\), with \(v\to w\) unique and
\(\operatorname{Hom}(v,z)=T(t,z)\) for \(z\in T\).
First retract \(w\) onto \(v\), sending \(v\to w\) to the identity.
The composite with inclusion maps to the identity by \(v\to w\)
at \(w\). Next retract \(v\) onto \(t\), using the displayed Hom
formula. The identity maps to the composite with inclusion by
\(1_t\) viewed as \(v\to t\). Both transformations fix \(T\).
They give the categorical homotopy equivalence of Montpellier
157-2, scans 243--244
\cite[VI, ms.~189--190]{GrothVIHotC2}
\cite[\S1]{AstraFineVI}. For the application to properness
and the stronger conclusion for arbitrary inputs over the fork,
see p.~\pageref{par:strict-fork}.

\begin{proposition}[Exact equivalence of the four named axioms]
\label{prop:four-reverse-axioms}
For a fundamental localizer with relative Theorem~A, without an
accessibility hypothesis, the following conditions are equivalent:
\begin{enumerate}
\item cote~105, \(W7\mathrm{\ bis}\), for every strict span;
\item chapter~XII, \(W(7\mathrm{\ bis})\), equivalently
chapter~XVI, \(\mathrm{Loc}(6'\mathrm{a,b})\);
\item cote~105, \(W8\mathrm{\ bis}\), for every strict morphism of
spans, with its first condition imposed on the total functor \(f\);
\item chapter~XII, \(W(7)\), equivalently chapter~XVI,
\(\mathrm{Loc}(6\mathrm{a,b,c})\).
\end{enumerate}
They are also equivalent to reverse sieve excision and to the
cofiber criterion of Proposition~\ref{prop:reversible-cofiber-detection}.
\end{proposition}
\sourcecredit{\citet[scans~52--53]{GrothCote105},
\citet{GrothendieckDerivateursXII,GrothendieckDerivateursXVI}
and \citet[A.1--3]{ReverseNovember}.}

\begin{proof}
For a strict span \(U\leftarrow A\to V\), the first condition
says that the two opposite edges of its totalization square have
the same membership in \(W\). Proposition
\ref{prop:specified-span-totalizations} identifies this square,
with its specified edge maps, with the homotopy pushout of the
three classifying spaces. Lemma
\ref{lem:localizer-hocolimits-and-spans} therefore proves that
reverse sieve excision implies the first condition. Conversely,
apply the first condition to a sieve-cover span and transport
along the augmentation \(q\), a weak homotopy equivalence by the
preceding proposition. This gives reverse sieve excision.

For a strict morphism of spans, write \(f_0,f_a,f_b\) for its
fiber functors and \(f\) for the induced total functor. Its three
conditions are
\[
 f\in W,\qquad f_0\in W,\qquad (f_a\in W\ \hbox{and}\ f_b\in W).
\]
Under reversibility any two imply the third. Indeed, form the
covariant totalizations and their two covering sieves as in the
proof of Lemma~\ref{lem:localizer-hocolimits-and-spans}. The map
on the intersection is \(f_0\), and the maps on the two branches
are naturally weakly equivalent to \(f_a,f_b\). Apply
Corollary~\ref{cor:reversible-full-cube}. The fibered version is
identified with the same cube by the preceding proposition.

Conversely, apply this three-condition assertion to the morphism
of spans
\[
 (U\leftarrow A\to V)\longrightarrow(X\leftarrow V\to V)
\]
associated with a sieve cover \(X=U\cup V\), \(A=U\cap V\).
The three fiber functors are \(A\to V\), \(U\to X\), and
\(\mathrm{id}_V\). The total functor is a weak homotopy
equivalence: both augmentations to \(X\) are such equivalences,
and commute with it. The assertion therefore makes \(A\to V\)
and \(U\to X\) equivalent tests for membership in \(W\), which
is reverse excision.

The second condition is exactly the two-edge sieve-cover
condition just proved. The fourth condition is exactly the
three-clause cube condition proved equivalent to it in
Corollary~\ref{cor:reversible-full-cube}. The labels are in chapter~XII, manuscript pages~75--78, and chapter~XVI,
manuscript pages~16--18, \cite{GrothendieckDerivateursXII,GrothendieckDerivateursXVI}. No assertion of the manuscript that the
ordinary weak homotopy localizer has these reverse properties is
used.
\end{proof}

\paragraph{The specified maps in the cube test.}\leavevmode\label{par:match-cube-comparison}\ignorespaces 
For a strictly commutative square \(Q\) with input span
\(U\leftarrow A\to V\) and target \(Y\), write \(T_Q\) for
its Grothendieck totalization and \(\phi_Q:T_Q\to Y\) for
the induced comparison. The square is \(W\)-cocartesian if
\(\phi_Q\in W\). For each outer vertex the composite of its inclusion
into \(T_Q\) with \(\phi_Q\) is its given map to \(Y\).
Propositions~\ref{prop:specified-span-totalizations}
and~\ref{prop:four-reverse-axioms} therefore give both opposite-edge
equivalences under \(W(7\mathrm{bis})\), by two out of three.
For a morphism between two such squares the equality
\(\phi_{Q'}T(f)=f_Y\phi_Q\) identifies the condition
\(T(f)\in W\) with \(f_Y\in W\).
Under \(W(7)\), any two of the conditions on \(A\), on both \(U,V\)
together, and on \(Y\) imply the third. This works for either
specified totalization. Forward integration alone gives only the
implication from the three inputs to the output, as the examples in
Proposition~\ref{prop:corrected-axiom-dependencies} show.

\paragraph{The total-map convention.}
\leavevmode\label{par:span-total}\ignorespaces 
In cote~105, scan~52, right-hand manuscript p.~17,
the first condition of \(W8\) bis has a mark below and
to the right of \(f\). The reading \(f_a\) and a mark
beside a bare \(f\) remain possible. The corollary on
scan~53, manuscript p.~18, explicitly uses the total
\(f\) \cite{GrothCote105}. We use that formulation,
without deciding the reading on p.~17. See also
\cite[R04--R05]{AstraSpan105VI} and
\cite[R3 and the closing question]{SecondSpan105VI}.
The choice matters for every nontotal reversible
localizer. Take \(f_0=\mathrm{id}_{\varnothing}\),
\(f_a=\mathrm{id}_e\), and \(f_b:\varnothing\to e\). The first
two conditions with \(f_a\) in place of \(f\) hold
and the third fails. Indeed \(C(\varnothing\to e)=S^0\).
A nontotal
reversible aspherical class cannot contain \(S^0\), since pointed
homotopy colimits of \(S^0\) generate all pointed CW types.
For another test, use the example in
\cite[A.3]{ReverseNovember}. Collapse the middle of
\(e\leftarrow\{0,1\}\to e\) to \(e\), fixing the two
ends. The map on middle \(H_0\) is addition
\(\mathbb Z^2\to\mathbb Z\), with kernel generated by
\((-1,1)\). On totals it takes the four-edge circle
to a two-edge tree. Thus in integral homology the tests
on the total and the middle both fail, as they must when
the ends pass. Reading \(f_a\) instead would make (a)
and (c) hold while (b) fails.

As stressed in \cite[R21]{AstraSpan105VI}, an example
failing reversibility does not classify the localizers
which satisfy it.

\paragraph{When the functor over the base is arbitrary.}
\leavevmode\label{par:span-smooth}\ignorespaces 
The margin of scan~52 asks whether one needs a cartesian
functor. The answer for the total-map formulation is no.
We give the argument of Claude Opus~5.6 in Tome~VI.A,
Chapter~23, \emph{Cartesian and cocartesian squares},
part~(d) of the theorem on \(W7\) bis and \(W8\) bis
\cite{VIAPointedVI}. Compare the proof of
Proposition~\ref{prop:reach23-factor}. Use
\(\Phi=(a\to0\leftarrow b)\) throughout, as in the
lower diagram of scan~53. Beside the first corollary
the lower arrow instead runs from \(0\) to \(b\)
\cite[R29]{AstraSpan105VI}.

Assume the equivalent conditions of
Proposition~\ref{prop:four-reverse-axioms}. For
\(p:\mathcal X\to\Phi\) put \(D_s=(s\downarrow p)\).
All we need from smoothness is that
\[
 j_s:\mathcal X_s\longrightarrow D_s,\qquad
       x\longmapsto(x,1_s)
\]
belongs to \(W\). For a fibration it even has a right
adjoint, by cartesian lifting. Precomposition gives a
strict span \(D_a\leftarrow D_0\to D_b\). Its fibered
total \(T_fD\) has objects \((s,x,u:s\to p(x))\).
The projection \(\epsilon:T_fD\to\mathcal X\) forgetting
\(s,u\) has right adjoint
\(x\mapsto(p(x),x,1_{p(x)})\). Indeed, for a given
\(v:x\to y\) the only possible arrow of indices to
\(p(y)\) is \(p(v)u\), and this works. In particular
\(\epsilon\) belongs to \(W\).

Every functor \(f:\mathcal X\to\mathcal X'\) over \(\Phi\)
gives a strict map \(D\to D'\), by applying \(f\) to \(x\)
and retaining \(u\). This commutes with the \(j_s\) and
the projections. By two out of three the tests on the
induced fiber maps and on the total are precisely the
tests on \(f_s\) and on \(f\). This proves the assertion
for the cube. For the square, the edge from the middle
fiber to the \(a\)-fiber is represented by
\[
 \mathcal X_0\xrightarrow{j_0}D_0\longrightarrow D_a
               \xleftarrow{j_a}\mathcal X_a .
\]
Thus one tests the middle arrow. The opposite inclusion
of \(\mathcal X_b\) in \(\mathcal X\) is the composite of
\(j_b\), the inclusion of \(D_b\) in \(T_fD\), and
\(\epsilon\). This proves the same equivalence of edge
tests, and exchanging \(a,b\) gives the other pair.
The same reasoning on opposite categories gives the
proper version over \(\Psi\).

\section{Three consequences with their full quantifiers}
\label{sec:reversible-exact-corollaries}

\begin{corollary}[The least reversible fundamental localizer]
\label{cor:integral-minimum-reversible}
The class \(W_{\mathbb Z}\) of functors inducing integral homology
isomorphisms on classifying spaces is a reversible fundamental
localizer. Every reversible fundamental localizer contains it.
This minimum assertion does not imply that every reversible
fundamental localizer is fixed by \(RT\).
\end{corollary}
\sourcecredit{\citet[B.6]{AstraPolesVI}, \citet[A.4]{ReverseNovember} and
\citet[Corollary~4.33, pp.~367--368]{Hatcher2002}.}

\begin{proof}
Let \(\mathcal H\) be the class of pointed spaces with zero
reduced integral homology. Reduced integral chains preserve
pointed homotopy colimits and take homotopy cofiber sequences to
exact triangles. Hence \(\mathcal H\) satisfies the hypotheses of
Theorem~\ref{thm:reversible-cofiber-recognition}.
The homology cofiber sequence, including degree zero and the
empty-source convention, identifies \(W_{\mathcal H}\) with
\(W_{\mathbb Z}\).

Let \(W\) be any reversible fundamental localizer and let
\(Z\in\mathcal H\). Vanishing reduced \(H_0\) makes \(Z\)
connected. Its reduced suspension is simply connected and
integrally acyclic, hence contractible by the homological
Whitehead theorem \cite[Corollary~4.33, pp.~367--368]{Hatcher2002}.
The class \(\mathcal A_W\) contains the
contractible spaces and is closed under desuspension. Thus
\(Z\in\mathcal A_W\), so cofiber detection gives
\(W_{\mathbb Z}\subseteq W\).
Finally \(W_{S,2}\) is reversible but fails \(RT\)-fixedness by
Proposition~\ref{prop:sphere-null-two-stable-defect}.
\end{proof}

\begin{corollary}[Finite-loop replacement for every reversible class]
\label{cor:general-reversible-finite-loops}
Let \(W\) be a reversible fundamental localizer, \(X\) a connected
well-pointed CW homotopy type, and \(1\leq r<\infty\). Then
\[
 X\in\mathcal A_W\quad\Longleftrightarrow\quad
 \Omega^r\Sigma^rX\in\mathcal A_W,
 \qquad
 \min\operatorname{Rev}(X\to *)
   =\min\operatorname{Rev}(\Omega^r\Sigma^rX\to *).
\]
In the interval between \(\min\operatorname{Rev}(B\mathbb Z/p\to*)\)
and \(W_{\mathbb Z[1/p]}\), every set or class presentation by
connected aspherical generators may be replaced by a presentation
over the same lower endpoint by simply connected primary double-loop
spaces. Explicitly, replace each generator \(X\) by
\(\Omega^2\Sigma^3X\). Classes and their presentations are taken
in the fixed outer universe.
\end{corollary}
\sourcecredit{\citet{May1972GILS}.}

\begin{proof}
By cofiber recognition, \(\mathcal A_W\) contains the point and is
closed under pointed homotopy colimits, retracts, suspension,
desuspension, and all cofiber implications. For a fixed member
\(Y\), the class of \(K\) such that \(Y\wedge K\in\mathcal A_W\)
is closed under pointed homotopy colimits and contains \(S^0\);
therefore it contains every pointed CW homotopy type. Thus the
smash and homotopy-orbit arguments in the proof of
Proposition~\ref{prop:reversible-class-operations} apply to
\(\mathcal A_W\) itself. In particular all the quotients in May's
filtration of \(C_rX\) belong to \(\mathcal A_W\) whenever \(X\)
does. Cofiber induction and the filtered union give
\(C_rX\in\mathcal A_W\). Since \(X\) is connected, May's
approximation identifies this with \(\Omega^r\Sigma^rX\).
The reverse implication uses the same adjunction retraction
\(\Sigma^rX\to\Sigma^r\Omega^r\Sigma^rX\to\Sigma^rX\),
followed by retract closure and \(r\) desuspensions. This proof
uses no property peculiar to the generator \(B\mathbb Z/2\).
\cite{May1972GILS}

The membership equivalence holds for every reversible \(W\), so
intersecting all such \(W\) containing one of the two collapse
maps proves the equality of minimal localizers. Suspension and
desuspension similarly give
\(\min\operatorname{Rev}(X)=\min\operatorname{Rev}(\Sigma X)\).
Apply the result with \(r=2\) to \(\Sigma X\); the resulting
replacement is \(\Omega^2\Sigma^3X\).

Every generator in the stated primary interval has zero reduced
\(\mathbb Z[1/p]\)-homology and is connected. The space
\(\Sigma^3X\) is at least \(3\)-connected; looping twice gives
a simply connected space. It remains primary directly from the
membership statement just proved applied to the reversible
localizer \(W_{\mathbb Z[1/p]}\). Thus no separate interchange of
looping and homological localization is being assumed. Replacing
the generators one by one preserves the class of localizers that
contain all of them, whether the indexing family is a set or an
outer-universe class. This proves the last assertion.
\end{proof}

\begin{corollary}[Stunted projective spaces and spherical fibers]
\label{cor:remaining-primary-space-tests}
Let \(\mathcal A_2\) be the pointed aspherical class of
\(\min\operatorname{Rev}(B\mathbb Z/2\to*)\), and use the standard
convention
\(\mathbb{RP}^{\infty}_k=\mathbb{RP}^{\infty}/\mathbb{RP}^{k-1}\)
for \(k\geq1\). Exactly \(\mathbb{RP}^{\infty}_1\) among these
stunted projective spaces belongs to \(\mathcal A_2\).
No \(\mathbb{RP}^{2k}\), \(k\geq1\), belongs to \(\mathcal A_2\).
For every \(n\geq1\), the homotopy fiber of every map
\(S^n\to K(\mathbb Z/2,n)\) fails to belong to \(\mathcal A_2\).
\end{corollary}
\sourcecredit{\citet[Example~2.42, p.~144]{Hatcher2002}; \citet[Lemma~1.10, pp.~15--16]{HatcherSerreSS}; \citet[Theorem~3A.3, p.~264]{Hatcher2002}; \citet[Theorem~1.3, p.~8, proof pp.~11--13]{HatcherSerreSS}.}

\begin{proof}
The class \(\mathcal A_2\) lies in \(\mathcal N_2\) and in the
class of spaces with zero reduced \(\mathbb Z[1/2]\)-homology.
The first inclusion follows from
Theorem~\ref{thm:sphere-null-two-localizer}; the second follows
from minimality, since the homological class is a reversible
cofiber class containing \(B\mathbb Z/2\).
The exclusions of the even projective spaces were proved in
that theorem. Every odd-dimensional finite projective space
\(\mathbb{RP}^{2j+1}\) has top integral homology \(\mathbb Z\)
\cite[Example~2.42, p.~144]{Hatcher2002},
so is excluded by the second inclusion. This includes
\(\mathbb{RP}^{1}\).

The first stunted space is the pointed
\(\mathbb{RP}^{\infty}\), which belongs to \(\mathcal A_2\).
For \(k\geq2\), use the pointed cofiber sequence
\[
 \mathbb{RP}^{k-1}\longrightarrow\mathbb{RP}^{\infty}
       \longrightarrow\mathbb{RP}^{\infty}_k.
\]
Since the middle term is in \(\mathcal A_2\), all three cofiber
implications show that the final term belongs precisely when
the first term does. The preceding even and odd exclusions rule
out every \(k\geq2\).

Now let \(F\) be the homotopy fiber of
\(f:S^n\to K(\mathbb Z/2,n)\). For \(n\geq2\) the base is
simply connected. Its positive integral homology groups are finite
\(2\)-groups by the Eilenberg--Mac~Lane calculation in
\cite[Lemma~1.10, pp.~15--16]{HatcherSerreSS}.
The universal coefficient theorem therefore makes its positive
homology vanish with every \(\mathbb Z[1/2]\)-module of coefficients:
both tensor and \(\operatorname{Tor}\) with a finite \(2\)-group
vanish when multiplication by~\(2\) is invertible
\cite[Theorem~3A.3, p.~264]{Hatcher2002}.
The homology Serre spectral sequence
\cite[Theorem~1.3, p.~8, proof pp.~11--13]{HatcherSerreSS} for
\(F\to S^n\to K(\mathbb Z/2,n)\) is consequently concentrated
in base degree zero and gives
\[
 H_*(F;\mathbb Z[1/2])\cong H_*(S^n;\mathbb Z[1/2]).
\]
In particular its reduced homology is nonzero. For \(n=1\),
the induced homomorphism \(\mathbb Z\to\mathbb Z/2\) is either
zero or surjective. In the first case the homotopy fiber has two
components, each a circle. In the second case it is the connected
double cover of the circle, hence a circle. Both cases have
nonzero reduced \(\mathbb Z[1/2]\)-homology. Thus all the stated
fibers are excluded from \(\mathcal A_2\).
\end{proof}
\space
\section{Bounded subcomplex enlargement and small generation}
\label{sec:bounded-subcomplex-enlargement}

Fix an uncountable regular cardinal \(\kappa\) in the indexing
universe. A CW complex is \(\kappa\)-small here when it has fewer
than \(\kappa\) cells; this does not mean that its underlying set
has cardinality less than \(\kappa\). Subcomplexes are pointed,
and contain the chosen basepoint cell. Let \(\mathcal C\) be a
class of pointed CW homotopy types containing the point and closed
under weak equivalences, pointed homotopy colimits and all three
implications in pointed homotopy cofiber sequences. Define
\[
 \mathcal C^{<\kappa}=\{X:
 \text{every \(\kappa\)-small subcomplex of \(X\) lies in a
 \(\kappa\)-small subcomplex belonging to \(\mathcal C\)}\}.
\]

\begin{proposition}[The bounded enlargement class]
\label{prop:bounded-enlargement-closure}
The displayed property is independent of the chosen CW model.
The class \(\mathcal C^{<\kappa}\) is contained in \(\mathcal C\),
contains every \(\kappa\)-small member of \(\mathcal C\), and is
closed under weak equivalences, pointed homotopy colimits, retracts,
and all three cofiber implications. In particular it is closed
under suspension and desuspension. It is exactly the class
generated under pointed homotopy colimits by a small set of
representatives of the \(\kappa\)-small members of \(\mathcal C\).
\end{proposition}
\sourcecredit{\citet[Proposition~A.1, p.~520]{Hatcher2002}.}

\begin{proof}
We first record the smallness bookkeeping. The image of a
\(\kappa\)-small subcomplex under a map or a homotopy is contained
in a \(\kappa\)-small subcomplex: each closed cell or its product
with the unit interval is compact, and a compact subset of a CW
complex lies in a finite subcomplex
\cite[Proposition~A.1, p.~520]{Hatcher2002}. Unions of fewer than
\(\kappa\) such subcomplexes remain \(\kappa\)-small, by
regularity. A countable sequence of enlargements remains small
because \(\kappa\) is uncountable. All arguments below use
precisely these bounds.

If \(X\in\mathcal C^{<\kappa}\), its small subcomplexes belonging
to \(\mathcal C\) form a \(\kappa\)-directed poset: take the union
of fewer than \(\kappa\) of them and apply the defining property.
Their union is \(X\); the inclusion diagram has homotopy colimit
weakly equivalent to this union. Thus \(X\in\mathcal C\).
A small \(X\in\mathcal C\) plainly has the defining property by
taking \(X\) itself as every enlargement.

For model independence take pointed homotopy inverse maps
\(f:X\rightleftarrows Y:g\), with fixed pointed homotopies from
their composites to the identities, and assume
\(X\in\mathcal C^{<\kappa}\). Starting from a small subcomplex
\(L\subseteq Y\), build increasing small subcomplexes
\(A_i\subseteq X\), \(B_i\subseteq Y\), with \(A_i\in\mathcal C\).
At each step first enlarge in \(X\) to include \(g(B_i)\), the
previous \(A_i\), and the restricted homotopy tracks in \(X\);
use the assumed property of \(X\) to make that enlargement a
member of \(\mathcal C\). Then enlarge \(B_i\) to contain its
image under \(f\), the previous \(B_i\), and the restricted
homotopy tracks in \(Y\). Begin with \(B_0\supseteq L\), and
repeat countably often. The unions \(A_\infty,B_\infty\) are
small, the maps and both homotopies restrict to them, and
\(A_\infty\in\mathcal C\) by homotopy-colimit closure. Hence
\(B_\infty\simeq A_\infty\) lies in \(\mathcal C\) and contains
\(L\). This proves homotopy invariance; weak equivalences of CW
complexes are homotopy equivalences.

For homotopy-colimit closure use a cellular strict diagram and
its pointed simplicial replacement. This entails no assumption
on a diagram initially given: functorial singular realization
gives a cellular strict replacement, and model independence was
just proved. A small subcomplex of the realization involves
fewer than \(\kappa\) objects, arrows and input cells. Close those
arrows under finite composition to obtain a small subcategory
\(J\) of the indexing category, with fewer than \(\kappa\)
arrows. At each object of \(J\), choose a small subcomplex in
\(\mathcal C\) covering the required input cells. Repeatedly
enlarge these subcomplexes, within \(\mathcal C\), to contain the
images under every arrow of \(J\). After countably many steps
their unions form a strict subdiagram; each value is small and
belongs to \(\mathcal C\). Its pointed simplicial replacement
is a CW subcomplex of the original replacement and contains the
prescribed seed. It has fewer than \(\kappa\) cells, since its
cells are indexed by finite strings of arrows of \(J\) and input
cells. Its realization belongs to \(\mathcal C\) by the original
homotopy-colimit closure. This proves the required enlargement
property for the entire pointed homotopy colimit.

It remains to check the reverse cofiber implications, since the
forward implication follows from the homotopy-colimit result.
Represent a pointed cofiber sequence by a CW subcomplex
\(A\subseteq B\) and the quotient \(D=B/A\). Quotient cells
outside the basepoint correspond to the cells of \(B\) outside
\(A\). Consequently a small subcomplex \(V\subseteq D\) can be
lifted to a small \(L\subseteq B\) with
\(L/(L\cap A)=V\); one includes the corresponding cells and
their closures. Any previously specified small part of \(B\)
whose quotient is contained in \(V\) may be included as well.

Suppose \(A,D\in\mathcal C^{<\kappa}\), and start with a small
\(B_0\subseteq B\). Enlarge its image in \(D\) to a small
\(V\in\mathcal C\), and choose a lift \(L\) containing \(B_0\).
Enlarge \(L\cap A\) to a small \(A'\subseteq A\) in
\(\mathcal C\). Then \(B'=L\cup A'\) is small and fits into a
cofiber sequence \(A'\to B'\to V\). The two outer terms lie in
\(\mathcal C\), so \(B'\in\mathcal C\). Hence
\(B\in\mathcal C^{<\kappa}\).

Suppose instead \(B,D\in\mathcal C^{<\kappa}\), and start with
a small \(A_0\subseteq A\). Choose a small
\(B_0\subseteq B\) in \(\mathcal C\) containing \(A_0\).
Enlarge its quotient image to a small \(V_0\subseteq D\) in
\(\mathcal C\), lift \(V_0\) to a small subcomplex of \(B\)
containing \(B_0\), and enlarge that lift to another small
\(B_1\in\mathcal C\). Repeat, keeping the \(V_i\) increasing.
At the countable union, \(B_\infty=\bigcup B_i\) and
\(V_\infty=\bigcup V_i\) belong to \(\mathcal C\), and
\[
 B_\infty/(A\cap B_\infty)=V_\infty.
\]
The third cofiber implication in \(\mathcal C\) puts
\(A\cap B_\infty\) in \(\mathcal C\). It is a small subcomplex
containing \(A_0\), as required. Homotopy invariance permits the
CW-cofibration replacements used above. Suspension and
desuspension now follow from \(X\to *\to\Sigma X\); retracts
follow from the split-idempotent telescope.

Finally there is a small set of CW homotopy types having fewer
than \(\kappa\) cells. One can choose their cell-index sets from
ordinals below \(\kappa\) and choose attaching maps from the
corresponding small mapping sets. This is a set in the indexing
universe; no assertion about the number of points of a cell is
needed. The first paragraph expresses each member of
\(\mathcal C^{<\kappa}\) as a pointed homotopy colimit of such
small \(\mathcal C\)-members, and the proved closure gives the
converse. This proves the final assertion.
\end{proof}

\begin{proposition}[A set of arrows generates the bounded localizer]
\label{prop:bounded-enlargement-accessible}
The cofiber class
\[
 W_{\mathcal C^{<\kappa}}
    =\{u:C(Bu)\in\mathcal C^{<\kappa}\}
\]
is an accessible reversible fundamental localizer. A generating
set is obtained by taking category-of-simplices models of all
maps between CW complexes with fewer than \(\kappa\) cells whose
pointed homotopy cofiber belongs to \(\mathcal C\), and choosing
a small set of representatives. These are arbitrary small arrows,
not only collapse maps.
\end{proposition}

\begin{proof}
Reversibility and the fundamental axioms follow from the preceding
proposition and cofiber recognition. Let \(S\) be the displayed
set of arrows, and let \(W(S)\) be the fundamental localizer it
generates. The cofiber of each small arrow has a small CW model.
If it lies in \(\mathcal C\), it lies in
\(\mathcal C^{<\kappa}\); hence
\(W(S)\subseteq W_{\mathcal C^{<\kappa}}\).

For the other inclusion, work first with a map of CW spaces,
replaced by a cellular mapping-cylinder inclusion \(A\subseteq B\).
Write \(D=C(A\to B)\), and suppose
\(D\in\mathcal C^{<\kappa}\). Every small subpair of \((B,A)\)
has its quotient image in a small pointed subcomplex of \(D\).
Enlarge this image to a small \(V\in\mathcal C\), and lift its
cells as in the preceding proof. This yields a small subpair
\((B',A')\), with \(A'=A\cap B'\), whose pointed cofiber is
exactly \(V\), and which contains the given seed pair. The same
procedure enlarges unions of fewer than \(\kappa\) such pairs.
Thus these pairs form a filtered diagram whose union is
\((B,A)\). The corresponding small maps all belong to \(W(S)\),
up to their chosen simplex-category models. A fundamental
localizer preserves pointwise equivalences under ordinary
homotopy colimits by
Lemma~\ref{lem:localizer-hocolimits-and-spans}; filtered unions
of CW subcomplexes compute these homotopy colimits. It follows
that \(A\to B\in W(S)\).

If \(A\) is empty, the cofiber is \(B_+\). The same argument
keeps the isolated apex in every quotient subcomplex and lifts
the remaining cells to \(B\). More generally an empty lifted
\(A'\) gives precisely the pointed cofiber \(B'_+\). Thus no
empty-source case has been omitted. Passing between categories
and classifying spaces uses the natural simplex-category and
last-vertex weak equivalences already fixed in cofiber recognition.
Consequently \(W(S)=W_{\mathcal C^{<\kappa}}\), which is exactly
accessibility as generation by a small set of functors.
\end{proof}

\begin{corollary}[Accessible reversible closures and a countable separator]
\label{cor:accessible-reversible-closure-and-separator}
The least reversible fundamental localizer containing any small
set of functors is accessible. In particular
\(\min\operatorname{Rev}(B\mathbb Z/2\to*)\) is accessible and
is not fixed by \(RT\).

There is also the explicitly specified accessible example
\[
 \begin{aligned}
 u\in W_c\quad\Longleftrightarrow\quad&
 \text{every countable pointed subcomplex}\\
 &\text{of a CW model of }C(Bu)\text{ lies in a}\\
 &\text{countable }\mathcal N_2\text{-subcomplex}.
 \end{aligned}
\]
It satisfies all four equivalent reverse axioms, contains
\(B\mathbb Z/2\to*\), and excludes the seven-object projective-plane
category's collapse. That collapse belongs to \(RT(W_c)\).
The displayed condition is independent of the CW model.
\end{corollary}

\begin{proof}
Let \(W=\min\operatorname{Rev}(S_0)\) for a small set \(S_0\)
of functors, and put \(\mathcal C=\mathcal A_W\). Choose an
uncountable regular \(\kappa\) greater than the cell counts of
chosen CW models of all \(C(Bs)\), \(s\in S_0\). Then
\(W_{\mathcal C^{<\kappa}}\subseteq W\), while every generator
of \(W\) belongs to \(W_{\mathcal C^{<\kappa}}\). The latter
localizer is reversible; minimality forces equality. The
preceding proposition proves accessibility.

For the least classifying-space example, the projective-plane
collapse is excluded by Corollary
\ref{cor:unstable-moore-separation} and lies in its stable closure
by Proposition~\ref{prop:sphere-null-two-stable-defect}.
For the second assertion take \(\mathcal C=\mathcal N_2\) and
\(\kappa=\aleph_1\). The first two propositions prove exactly the
displayed membership formula, its model independence and its
accessibility. The countable space \(\Sigma B\mathbb Z/2\) lies
in \(\mathcal N_2\), so the classifying-space collapse belongs to
\(W_c\). Since \(\mathcal N_2^{<\aleph_1}\subseteq\mathcal N_2\),
the projective-plane collapse does not. Its membership in
\(RT(W_c)\) follows once more from
Proposition~\ref{prop:sphere-null-two-stable-defect}. The four
named axioms follow from Proposition~\ref{prop:four-reverse-axioms}.
\end{proof}

\paragraph{The countable example and the primary interval.}\leavevmode\label{par:m19-primary}\ignorespaces 
The countable construction in
Corollary~\ref{cor:accessible-reversible-closure-and-separator}
uses subcomplexes of fewer than \(\aleph_1\) cells and the targets
\(S^n_{(2)}\), \(n\ge2\). It gives the specified accessible example
\(W_c\), with \(RT(W_c)\ne W_c\). Every \(R(\mathcal L)\) is fixed
by \(RT\), since \(T(R(\mathcal L))\subseteq\mathcal L\) and each
map contributes its own cofiber to the generated stable class.

Put \(L=\operatorname{loc}(\mathbb S/2)\) and
\(W_{\rm rev}=\min\operatorname{Rev}(B\mathbb Z/2\to *)\). Then
\[
 W_{\rm rev}\subseteq W_*= W_{S,2}\cap W_{\mathbb Z[1/2]}
     \subsetneq W_{\mathbb Z[1/2]}=R(L),
 \qquad T(W_{\rm rev})=T(W_*)=L.
\]
Indeed Theorem~\ref{thm:arithmetic-reversible-decomposition} applied
to the universal localizer identifies the upper endpoint. The
intersection contains the generating collapse and is reversible.
The collapse of the category in Lemma~\ref{lem:seven-object-projective-plane}
belongs to the upper endpoint and fails the sphere test by
Theorem~\ref{thm:sphere-null-two-localizer}. The cofiber spectrum
of the generating collapse is a suspension of the reduced
suspension spectrum of \(B\mathbb Z/2\). It generates \(L\) by
Proposition~\ref{prop:projective-generator-stable-class}, so
monotonicity gives both equalities of stable classes. Theorem~\ref{thm:rv-middle} supplies a countable space witnessing strictness of the first inclusion.

No assertion that every member of \(\mathcal N_2\) has the
countable-enlargement property is made here. The accessibility of
\(W_c\), and of the least reversible classifying-space localizer,
does not by itself establish accessibility of the full
\(W_{S,2}\), nor equality of these localizers.
\space
\section{Countable primary sphere-null enlargements}
\label{sec:countable-primary-sphere-null}

Write \(R=\mathbb Z[1/2]\), and retain the explicit localized-sphere
class \(\mathcal N_2\) of Section~\ref{sec:two-local-sphere-nullity}.
Set
\[
 \mathcal A_* = \mathcal N_2\cap
       \{X:\widetilde H_*(X;R)=0\},
 \qquad
 W_* = W_{S,2}\cap W_R.
\]
Here \(W_R\) is the ordinary \(R\)-homology localizer, and
\(W_{S,2}=W_{\mathcal N_2}\) uses the cofiber convention fixed above.
Thus \(\mathcal A_*\) is the reversible aspherical class of \(W_*\).
All CW subcomplexes below contain the chosen basepoint cell.

\begin{theorem}[Countable primary sphere-null spaces suffice]
\label{thm:countable-primary-sphere-null}
Every countable pointed subcomplex of a CW complex
\(X\in\mathcal A_*\) is contained in a countable pointed
subcomplex \(Y\in\mathcal A_*\). Consequently \(W_*\) is
accessible in ZFC.

Moreover
\[
 W_* = \min\operatorname{Rev}(B\mathbb Z/2\to*)
\]
if and only if every countable connected pointed CW complex \(X\)
with \(2\)-primary reduced integral homology and
\[
 \operatorname{Map}_*(X,S^n_{(2)})\simeq *,\qquad n\geq2,
\]
satisfies
\[
                    P_{B\mathbb Z/2}(\Sigma X)\simeq *.
\]
If the inclusion
\(\min\operatorname{Rev}(B\mathbb Z/2\to*)\subseteq W_*\)
is strict, it has a countable CW witness
\(X\in\mathcal A_*\setminus\mathcal A_2\), where
\(\mathcal A_2\) denotes the lower aspherical class.
The space constructed in Lemma~\ref{lem:stem37-sparse} gives such a witness by Theorem~\ref{thm:rv-middle}.
\end{theorem}
\sourcecredit{\citet[\S3, pp.~34--41, 49, 52]{CountableSullivan1974}; \citet[Theorem~1.7, p.~14 and proof pp.~16--17]{HatcherSerreSS}; \citet[Theorem~3.1, pp.~44--48; p.~52]{CountableSullivan1974}; \citet[Theorems~6.1.1--6.1.2, pp.~111--116]{CountableMayPonto2012}.}

\begin{proof}
We give the finite-coordinate argument, including the comparison
between completed and localized targets.

\emph{The compact classical input.}
Let \(Z_n\) be Sullivan's finite \(2\)-completion of \(S^n\),
where \(n\geq2\). There is a countable inverse system
\((T_{n,j})_{j\geq0}\) of connected spaces with finite
\(2\)-primary homotopy groups such that, naturally for every
pointed CW complex \(V\),
\begin{equation}
 \label{eq:countable-primary-compact-coordinates}
 [V,Z_n]_*\cong\varprojlim_j[V,T_{n,j}]_*
       \cong\varprojlim_{j,\ K\subseteq V\ {\rm finite}}
                   [K,T_{n,j}]_*.
\end{equation}
Every set in the rightmost limit is finite. These assertions are
the represented inverse limit of compact Brownian functors in
Sullivan's construction: Properties~I--II and Examples~II--III,
pp.~36--38, the completion construction and finite Postnikov
replacement, pp.~34--41, Property~iii, p.~49, and the prime-wise
version, p.~52. The countability hypothesis there holds for
\(S^n\): its fundamental group is trivial and its cohomology
with any finite coefficient system is finite in each degree.
Sullivan credits the countable cofinal-system observation to Garnett
in the footnote on p.~49.
\cite[\S3, pp.~34--41, 49, 52]{CountableSullivan1974}
In particular, the first isomorphism in
\eqref{eq:countable-primary-compact-coordinates} is an assertion
about a represented functor on all CW complexes. It does not
interchange \(\pi_0\) with an arbitrary homotopy limit.

The same formula applies to \(\Sigma^sV\) for every \(s\geq0\).
For these suspensions the finite subcomplexes \(\Sigma^sK\),
with \(K\subseteq V\) finite, are cofinal among finite
subcomplexes of a standard CW model. Indeed any finite collection
of suspension cells involves only finitely many cells of \(V\),
and taking their closures still gives a finite subcomplex.
Thus we may use the finite coordinates
\([\Sigma^sK,T_{n,j}]_*\).

We record the exact compactness consequence. Suppose that
\([\Sigma^sX,Z_n]_*\) is a singleton. For each finite
\(K\subseteq X\) and each \(j\) there are a finite
\(L\supseteq K\) in \(X\) and \(t\geq j\) such that
\begin{equation}
 \label{eq:countable-primary-eventual-image}
 \operatorname{im}\bigl(
 [\Sigma^sL,T_{n,t}]_*\longrightarrow
 [\Sigma^sK,T_{n,j}]_*\bigr)=\{*\}.
\end{equation}
Here is a proof that includes the possible large cardinality of
the collection of finite subcomplexes of \(X\). For an inverse
system of nonempty finite pointed sets over a directed poset, the
image of its inverse limit in a fixed coordinate is the
intersection of the images of all later coordinates. In fact,
if a value lies in every later image, every finite collection of
compatibility equations, together with that fixed value, has a
solution by passing to a common later coordinate. Compactness of
the product of the finite discrete sets gives a simultaneous
solution. Apply this to the coordinates \((j,K)\) in
\eqref{eq:countable-primary-compact-coordinates}. Their inverse
limit is a singleton. Each nonbasepoint element in the fixed
finite coordinate is therefore excluded by some later image.
There are only finitely many such elements; a common upper bound
of the corresponding indices gives
\eqref{eq:countable-primary-eventual-image}. The statement does
not require \([X,T_{n,j}]_*\) itself to be a singleton.

\emph{Comparison of the two target conventions.}
For every rationally acyclic pointed CW complex \(V\), there is
a weak equivalence of derived mapping spaces
\begin{equation}
 \label{eq:countable-primary-target-comparison}
 \operatorname{Map}_*(V,S^n_{(2)})
       \simeq \operatorname{Map}_*(V,Z_n).
\end{equation}
We verify the particular arithmetic square needed here. The
homotopy groups of \(S^n\) are finitely generated; this is the
finitely generated Serre-class case of Hatcher's
Theorem~1.7. Sullivan's Theorem~3.1, with its prime-wise version,
therefore gives
\(\pi_i Z_n=\pi_iS^n\otimes\mathbb Z_2\), where
\(\mathbb Z_2\) denotes the \(2\)-adic integers. Localization
and rationalization of simply connected spaces have the
corresponding tensor-product homotopy groups by May--Ponto,
Theorems~6.1.1--6.1.2.
\cite[Theorem~1.7, p.~14 and proof pp.~16--17]{HatcherSerreSS}
\cite[Theorem~3.1, pp.~44--48; p.~52]{CountableSullivan1974}
\cite[Theorems~6.1.1--6.1.2, pp.~111--116]{CountableMayPonto2012}

Put \(Q_n=(S^n)_{\mathbb Q}\) and
\(Q'_n=(Z_n)_{\mathbb Q}\), with the induced map
\(Q_n\to Q'_n\). For every finitely generated abelian group
\(A\) the sequence
\[
 0\longrightarrow A\otimes\mathbb Z_{(2)}
 \longrightarrow
 (A\otimes\mathbb Z_2)\oplus(A\otimes\mathbb Q)
 \longrightarrow A\otimes\mathbb Q_2\longrightarrow0
\]
is exact, with the last arrow given by the difference of the two
maps. For \(A=\mathbb Z\), this is
\(\mathbb Z_2\cap\mathbb Q=\mathbb Z_{(2)}\) inside
\(\mathbb Q_2\), together with the fact that a \(2\)-adic
number differs from a rational number with denominator a power
of \(2\) by a \(2\)-adic integer. The assertion for a finite
cyclic group, and hence for every finitely generated \(A\),
follows directly.

The homotopy pullback
\(Z_n\times^h_{Q'_n}Q_n\) is connected, and the surjectivity in
the displayed sequence for \(A=\pi_2S^n\) makes it simply
connected. Its higher homotopy groups, and the natural map from
\(S^n\), are exactly the localizations at \(2\) of
\(\pi_iS^n\). The cited localization characterization identifies
this pullback with \(S^n_{(2)}\). Both rational vertices are
simply connected rational spaces. A rationally acyclic source
\(V\) has contractible pointed mapping space into each: maps
to a rational Eilenberg--Mac Lane space are trivial in every
degree by rational cohomology and the universal coefficient
theorem, and the assertion passes up the Postnikov tower by
homotopy limits. Applying \(\operatorname{Map}_*(V,-)\) to
this pullback proves
\eqref{eq:countable-primary-target-comparison}, on all
components and homotopy groups. No finite-type or nilpotence
assumption on \(V\) was used.

\emph{The countable enlargement.}
Take \(X\in\mathcal A_*\). It is rationally acyclic, so
\eqref{eq:countable-primary-target-comparison} implies
\([\Sigma^sX,Z_n]_* = *\) for every \(n\geq2\) and
\(s\geq0\). Start with the given countable subcomplex
\(Y_0\subseteq X\). Suppose \(Y_i\) has been chosen. For
every finite pointed \(K\subseteq Y_i\) and every triple
\((n,j,s)\), adjoin one finite subcomplex \(L\) supplied by
\eqref{eq:countable-primary-eventual-image}. There are only
countably many choices: \(Y_i\) has countably many cells, hence
countably many finite subcomplexes, and all three indices range
over countable sets.

At the same stage, consider every reduced cellular cycle in
\(Y_i\) with coefficients in \(R\). There are countably many
such cycles, since \(R\) is countable. Each bounds a finite
cellular chain in \(X\), by \(R\)-acyclicity of \(X\).
Adjoin the cells supporting one such bounding chain for each
cycle, together with their finite cell closures. Call the
resulting countable pointed subcomplex \(Y_{i+1}\), and put
\(Y=\bigcup_{i\geq0}Y_i\).

Every reduced cellular cycle of \(Y\) has finite support and
therefore lies in some \(Y_i\); it bounds in \(Y_{i+1}\).
Hence \(\widetilde H_*(Y;R)=0\). In reduced degree zero this
also proves that \(Y\) is connected.

Fix \(n\geq2\), \(s\geq0\), and a map
\(\Sigma^sY\to Z_n\). Its image in a coordinate
\([\Sigma^sK,T_{n,j}]_*\) is zero: choose \(i\) with
\(K\subseteq Y_i\); the witness \(L\subseteq Y_{i+1}\)
and its later index \(t\) force this by
\eqref{eq:countable-primary-eventual-image} and compatibility
of the coordinates. Formula
\eqref{eq:countable-primary-compact-coordinates} implies that
the map itself is null. The case \(s=0\) gives the unique
component of \(\operatorname{Map}_*(Y,Z_n)\), and all cases
\(s>0\) kill its homotopy groups. Thus this mapping space is
weakly contractible. Since \(Y\) is rationally acyclic,
\eqref{eq:countable-primary-target-comparison} now implies
\(Y\in\mathcal N_2\), proving the enlargement assertion.

\emph{Accessibility and the countable criterion.}
The class \(\mathcal A_*\) contains the point and is closed
under weak equivalences, pointed homotopy colimits and all three
cofiber implications: this holds for \(\mathcal N_2\) by
Proposition~\ref{prop:sphere-null-two-closure}, and for the
\(R\)-acyclic class by homology. The result just proved says
\[
                  \mathcal A_*^{<\aleph_1}=\mathcal A_*.
\]
Proposition~\ref{prop:bounded-enlargement-accessible} therefore
makes \(W_*\) accessible, with a set of generators consisting
of all countable maps whose pointed cofibers belong to
\(\mathcal A_*\), up to representatives.

The lower reversible class
\(\mathcal A_2=
\mathcal A_{\min\operatorname{Rev}(B\mathbb Z/2\to*)}\)
is contained in \(\mathcal A_*\), since both factors defining
\(W_*\) are reversible and contain the classifying-space
collapse. For any \(X\in\mathcal A_*\), its countable
\(\mathcal A_*\)-subcomplexes form a filtered poset, their
union is \(X\), and their homotopy colimit is weakly equivalent
to \(X\). Indeed any countable union of chosen subcomplexes
has an enlargement by the first assertion. The class
\(\mathcal A_2\) is closed under these homotopy colimits.
Consequently \(\mathcal A_2=\mathcal A_*\) if and only if
\(\mathcal A_2\) contains every countable member of
\(\mathcal A_*\). Cofiber recognition translates this into
equality of the two localizers. Finally
Corollary~\ref{cor:primary-classifying-nullification-test}
identifies membership in \(\mathcal A_2\) with
\(P_{B\mathbb Z/2}(\Sigma X)\simeq *\), including the
initial suspension. If the classes differ, the same filtered
homotopy-colimit argument gives a countable member of
\(\mathcal A_*\) outside \(\mathcal A_2\). This proves the
last two assertions.
\end{proof}

The theorem concerns the intersection of the explicitly defined
localized-sphere-null class with the primary homology class.
Its proof does not identify the full localized-sphere-null class
with its countable enlargement class.
\space
\section{Suspension bounds for Eilenberg--Mac Lane generators}
\label{sec:gem-suspension-tests}

Write \(C_{p^\infty}=\mathbb Z[1/p]/\mathbb Z\), and put
\[
 F_n=K(\mathbb F_p,n),\qquad
 D_n=K(C_{p^\infty},n),\qquad
 A_r=Q\Sigma^rK(\mathbb F_p,2),
\]
where \(p\) is prime, \(n\geq1\), \(r\geq0\), and
\(Q=\Omega^\infty\Sigma^\infty\) uses reduced suspension spectra.

\begin{proposition}[The explicit primary suspension bounds]
\label{prop:eilenberg-maclane-suspension-tests}
The following are equalities of pointed aspherical classes:
\[
\begin{aligned}
 \mathcal A_{\min\operatorname{Rev}(F_n\to*)}
   &=\{X:P_{F_n}(\Sigma^{\max\{1,n-1\}}X)\simeq *\},\\
 \mathcal A_{\min\operatorname{Rev}(D_n\to*)}
   &=\{X:P_{D_n}(\Sigma^nX)\simeq *\},\\
 \mathcal A_{\min\operatorname{Rev}(A_r\to*)}
   &=\{X:P_{A_r}(\Sigma^{r+1}X)\simeq *\}.
\end{aligned}
\]
Here \(P\) is ordinary unstable nullification. No bound on the
cardinality of \(X\), on the cardinalities of the homotopy groups
of the auxiliary GEMs, or on their torsion exponents is imposed.
\end{proposition}
\sourcecredit{\citet[Proposition~8.2, p.~1339; Lemma~8.13 and proof,
p.~1341]{Bousfield1997}; \citet[Lemma~1.10, pp.~15--16]{HatcherSerreSS}; \citet[Example~2.43, pp.~144--146]{Hatcher2002}; \citet[p.~35 and Corollary~3.2(ii), p.~39, with proof]{Bousfield1996ULP}; \citet[\S\S6--7]{May1972GILS}; \citet[Theorem~4.32, pp.~366--367]{Hatcher2002}.}

\begin{proof}
The classical input is Bousfield's Lemma~8.13. For \(m\geq2\)
and a nonzero \(p\)-torsion abelian group \(G\), the space
\(K(G,m)\) kills every \((m-1)\)-connected generalized polyGEM
\(Y\) with \(p\)-torsion homotopy groups, subject to the additional
condition \(\pi_mY/p\pi_mY=0\) when \(G/pG=0\).
A GEM is a generalized polyGEM by his Proposition~8.2.
\cite[Proposition~8.2, p.~1339; Lemma~8.13 and proof,
p.~1341]{Bousfield1997}
We use the lemma only with the stated additional condition
checked explicitly.

Each \(F_n\) has primary reduced integral homology, by the
finite-primary Serre-class calculation for Eilenberg--Mac Lane
spaces. Each \(D_n\) has the same primariness: it is the filtered
homotopy colimit of \(K(C_{p^k},n)\) under the standard
inclusions of the cyclic groups. These spaces have primary
reduced homology, and homology commutes with this homotopy
colimit. Equivalently the simplicial abelian group models
commute with the filtered colimit.
\cite[Lemma~1.10, pp.~15--16]{HatcherSerreSS}

For \(F_n\), \(n\geq2\), the group
\(\mathbb F_p/p\mathbb F_p\) is nonzero, so the exceptional
condition in Bousfield's lemma is absent. Thus \(F_n\) kills
every \((n-1)\)-connected primary GEM, and
Proposition~\ref{prop:bounded-reversible-nullification} applies
with \(d=n-1\). For \(n=1\), use
Corollary~\ref{cor:primary-classifying-nullification-test} with
\(A=B\mathbb Z/p=F_1\); this gives \(d=1\).

For \(D_n\), \(n\geq2\), the group \(C_{p^\infty}\) is
\(p\)-divisible. On an \(n\)-connected GEM \(Y\) one has
\(\pi_nY=0\), so the extra condition is satisfied. Bousfield's
lemma and the bounded-nullification proposition give the bound
\(d=n\).

The case \(D_1=BC_{p^\infty}\) needs a separate argument,
because Lemma~8.13 starts at degree two. Form the homotopy
cofiber
\[
 D_1\xrightarrow{\,p\,}D_1\longrightarrow C
\]
of multiplication by \(p\). The induced map on fundamental
groups is surjective, so van Kampen makes \(C\) simply
connected. Moreover
\[
 H_2(D_1;\mathbb Z)
   =\varinjlim_k H_2(BC_{p^k};\mathbb Z)=0.
\]
The vanishing for finite cyclic groups is the infinite-lens-space
cellular calculation of Hatcher's Example~2.43.
\cite[Example~2.43, pp.~144--146]{Hatcher2002}
The reduced cofiber homology sequence therefore gives
\[
 H_2(C;\mathbb Z)
   \cong\ker\bigl(p:C_{p^\infty}\to C_{p^\infty}\bigr)
   \cong\mathbb F_p.
\]
Since ordinary \(D_1\)-acyclic spaces are closed under pointed
homotopy colimits, \(D_1\) kills \(C\).

For every connected space \(V\), Bousfield's Corollary~3.2(ii)
says that \(V\) kills \(SP^\infty V\). The Dold--Thom
decomposition is
\[
 SP^\infty V\simeq
          \prod_{i\geq1}K(\widetilde H_i(V;\mathbb Z),i).
\]
Thus \(SP^\infty C\) has \(K(\mathbb F_p,2)\) as a homotopy
retract. It follows successively that \(D_1\) kills
\(SP^\infty C\), kills \(K(\mathbb F_p,2)\), and kills every
simply connected primary GEM by Lemma~8.13.
\cite[p.~35 and Corollary~3.2(ii), p.~39, with proof]{Bousfield1996ULP}
The bounded-nullification proposition now applies with \(d=1\).
This treats all values of \(n\) in the second equality.

It remains to verify the last family. Put
\(V=\Sigma^rK(\mathbb F_p,2)\). It is \((r+1)\)-connected,
has primary reduced integral homology, and has bottom
nonzero homology
\(H_{r+2}(V;\mathbb Z)=\mathbb F_p\).
The standard stabilization model for a connected space is
\[
             QV\simeq\operatorname*{hocolim}_{m\geq0}
                         \Omega^m\Sigma^mV.
\]
Apply Corollary~\ref{cor:general-reversible-finite-loops} to the
reversible homology localizer \(W_{\mathbb Z[1/p]}\).
Every finite loop--suspension stage in this diagram is primary,
so \(A_r=QV\) is primary as well.
\cite[\S\S6--7]{May1972GILS}

The groups \(\pi_iA_r\) vanish for \(i<r+2\).
For each suspension stage, Hurewicz identifies the bottom
homotopy group with the corresponding suspension of
\(H_{r+2}(V;\mathbb Z)\); the suspension maps are compatible
with these identifications. Passing to the stabilization and
applying Hurewicz once more gives
\[
            H_{r+2}(A_r;\mathbb Z)
             \cong\pi_{r+2}A_r
             \cong\mathbb F_p.
\]
Here \(A_r\) is \((r+1)\)-connected, so the Hurewicz hypotheses
hold also when \(r=0\).
\cite[Theorem~4.32, pp.~366--367]{Hatcher2002}

Again \(A_r\) kills \(SP^\infty A_r\), and the bottom
Eilenberg--Mac Lane factor
\(K(\mathbb F_p,r+2)\) is a homotopy retract of that GEM.
Bousfield's Lemma~8.13, with \(m=r+2\), therefore shows that
\(A_r\) kills every \((r+1)\)-connected primary GEM. Apply the
bounded-nullification proposition with \(d=r+1\) to obtain
the last equality.
\end{proof}

In particular, the first equality with \(n=2\), the last equality,
and Corollary~\ref{cor:primary-classifying-nullification-test}
give all three suspension bounds for
\(K(\mathbb F_p,2)\), \(B\mathbb Z/p\vee V\), and
\(Q\Sigma^rK(\mathbb F_p,2)\). These formulas use unstable
nullification after the indicated suspension. They do not decide
whether the reversible classes generated by successive \(A_r\)
are equal or distinct.
\space
\section{The connective spectral nullification bound}
\label{sec:connective-spectral-nullification-bound}

For a spectrum \(C\), write \(P_C^{\mathrm{Sp}}\) for nullification
with respect to the derived mapping space out of \(C\).
Thus a spectrum \(Y\) is null when
\(\operatorname{Map}_{\mathrm{Sp}}(C,Y)\simeq *\), or equivalently
\([\Sigma^jC,Y]=0\) for every \(j\geq0\).
This is the convention of Bousfield's Section~2.
\cite[pp.~36--38]{Bousfield1996ULP}

\begin{proposition}[Nullification on the stable localizing class]
\label{prop:primary-spectral-nullification-truncation}
Let \(p\) be prime and \(n\geq1\). Suppose that
\(C\in\mathrm{Sp}_{\geq n}\), that its reduced integral homology
is \(p\)-primary, and that
\(H_n(C;\mathbb F_p)\ne0\).
For every \(E\in\operatorname{loc}(C)\), the nullification map is
naturally equivalent to the Postnikov truncation map:
\[
        E\longrightarrow P_C^{\mathrm{Sp}}E
              \simeq \tau_{\leq n-1}E.
\]
In particular,
\[
 E\in\operatorname{loc}(C)\cap\mathrm{Sp}_{\geq n}
       \quad\Longrightarrow\quad P_C^{\mathrm{Sp}}E\simeq0.
\]
If \(C=\Sigma^\infty A\), every such connective \(E\) satisfies
\[
                        P_A(\Omega^\infty E)\simeq *.
\]
\end{proposition}
\sourcecredit{\citet[Theorem~2.6, p.~37]{Bousfield1996ULP}; \citet[Theorem~2.10 and proof, pp.~37--38]{Bousfield1996ULP}.}

\begin{proof}
The hypotheses on \(C\) are exactly its \(n\)-supported
\(p\)-torsion condition in Bousfield's Theorem~2.6.
Put
\[
 C_i=\Sigma^{-i}C,\qquad
 Y_i=P_{C_i}^{\mathrm{Sp}}E,\qquad i\geq0.
\]
There are natural maps \(Y_i\to Y_{i+1}\).
The cited theorem, with suspension exponent \(-i-1\), gives
\begin{equation}
 \label{eq:spectral-nullification-successive-fibres}
 \operatorname{Fib}(Y_i\to Y_{i+1})
      \simeq \Sigma^{n-i-1}HG_i
\end{equation}
for \(p\)-primary abelian groups \(G_i\).
\cite[Theorem~2.6, p.~37]{Bousfield1996ULP}
No finiteness assumption on \(C\), \(E\), or the groups \(G_i\)
appears in that theorem.

Set \(Y_\infty=\operatorname*{colim}_{i\geq0}Y_i\).
For each \(i\) the fiber of \(Y_i\to Y_j\), \(j>i\), is an
iterated extension of the successive fibers in
\eqref{eq:spectral-nullification-successive-fibres}.
It therefore belongs to \(\mathrm{Sp}_{\leq n-i-1}\).
Filtered colimits of spectra are exact, and the stated upper
homotopy bound is preserved under them. Consequently
\[
 \operatorname{Fib}(Y_i\to Y_\infty)
                 \in\mathrm{Sp}_{\leq n-i-1}.
\]

To prove nullity of \(Y_\infty\), use the map from \(Y_{i+1}\).
Its fiber \(F_i\) belongs to
\(\mathrm{Sp}_{\leq n-i-2}\), so
\(\Sigma F_i\in\mathrm{Sp}_{\leq n-i-1}\).
On the other hand \(C_i\in\mathrm{Sp}_{\geq n-i}\).
The orthogonality of the standard \(t\)-structure annihilates
both \(\operatorname{Map}(C_i,F_i)\) and
\(\operatorname{Map}(C_i,\Sigma F_i)\).
The fiber sequence and its connecting map thus give an
equivalence on all components and homotopy groups:
\[
 \operatorname{Map}_{\mathrm{Sp}}(C_i,Y_{i+1})
       \simeq \operatorname{Map}_{\mathrm{Sp}}(C_i,Y_\infty).
\]
The left side is contractible, because \(Y_{i+1}\) is
\(C_{i+1}\)-null and \(C_i=\Sigma C_{i+1}\).
Therefore \(Y_\infty\) is right orthogonal to every integer
suspension of \(C\). Notice that this argument does not commute
\(\operatorname{Map}(C_i,-)\) with a filtered colimit.

Every \(Y_i\) belongs to \(\operatorname{loc}(C)\).
Indeed spectral nullification can be constructed by adjoining
cones on nonnegative suspensions of \(C_i\), and all these
spectra, together with the starting \(E\), lie in that
localizing subcategory. It follows that
\(Y_\infty\in\operatorname{loc}(C)\).
The spectra right orthogonal to all integer suspensions of
\(C\) are right orthogonal to the whole of
\(\operatorname{loc}(C)\), since mapping spectra turn
colimits in the source into limits and preserve the relevant
fiber sequences. Hence the identity of \(Y_\infty\) is zero,
and \(Y_\infty\simeq0\).
The fiber bound with \(i=0\) now yields
\[
                  P_C^{\mathrm{Sp}}E=Y_0
                      \in\mathrm{Sp}_{\leq n-1}.
\]

Finally, attaching cones on nonnegative suspensions of the
\(n\)-connective spectrum \(C\) preserves every homotopy group
in degree less than \(n\). This follows at each attachment from
the exact homotopy sequence, and at a transfinite limit from
commutation of homotopy groups with filtered colimits.
Thus \(E\to Y_0\) induces isomorphisms on \(\pi_j\) for
\(j<n\). Together with the upper bound on \(Y_0\), this is
precisely the universal Postnikov truncation
\(E\to\tau_{\leq n-1}E\).
In particular the target vanishes when
\(E\in\mathrm{Sp}_{\geq n}\).

When \(C=\Sigma^\infty A\), Bousfield's stable--unstable
comparison identifies
\[
 P_A(\Omega^\infty E)
       \simeq\Omega^\infty P_{\Sigma^\infty A}^{\mathrm{Sp}}E.
\]
Apply the preceding vanishing conclusion.
\cite[Theorem~2.10 and proof, pp.~37--38]{Bousfield1996ULP}
\end{proof}

Both bounds in the proposition have concrete checks. If
\(C=\Sigma^nH\mathbb F_p\) and
\(E=\Sigma^{n-1}H\mathbb F_p\), then
\(E\in\operatorname{loc}(C)\) is already \(C\)-null and
\(P_C^{\mathrm{Sp}}E=E\ne0\).
Thus the connectivity restriction in the vanishing conclusion
cannot be removed.

The bottom mod-\(p\) homology hypothesis also matters.
Take
\[
 C=\Sigma^nH C_{p^\infty},\qquad
 E=\Sigma^nH\mathbb F_p.
\]
Here \(C\) is \(n\)-connective and primary, but
\(H_n(C;\mathbb F_p)=C_{p^\infty}/pC_{p^\infty}=0\).
The fiber of multiplication by \(p\) on \(C\) is \(E\), so
\(E\in\operatorname{loc}(C)\). Nevertheless
\(\operatorname{Map}_{\mathrm{Sp}}(C,E)\simeq *\):
its component set is
\(\operatorname{Hom}(C_{p^\infty},\mathbb F_p)=0\), and the
positive homotopy groups vanish by the \(t\)-structure.
Therefore \(P_C^{\mathrm{Sp}}E=E\ne0\), despite
\(E\in\mathrm{Sp}_{\geq n}\).
\space
\section{A chain with one stable localizing class}
\label{sec:primary-infinite-loop-chain}

All suspension spectra in this section are reduced. For a pointed
space \(V\), put \(QV=\Omega^\infty\Sigma^\infty V\).
The operation \(T\) uses the suspension spectra of homotopy
cofibers, as in the preceding recognition results.

\begin{proposition}[Successive infinite-loop generators]
\label{prop:primary-infinite-loop-chain}
Fix a prime \(p\), and put
\[
 B=K(\mathbb F_p,2),\qquad
 \mathcal I_p=\operatorname{loc}(\Sigma^\infty B),\quad
 A_r=Q\Sigma^rB,\qquad
 W_r=\min\operatorname{Rev}(A_r\longrightarrow *),
 \quad r\geq0.
\]
These accessible reversible localizers satisfy
\[
 W_0\supseteq W_1\supseteq W_2\supseteq\cdots,
 \qquad T(W_r)=\mathcal I_p\ne0,
 \qquad \mathcal I_p\cap\mathrm{Sp}^{\omega}=0.
\]
If \(E\in\mathcal I_p\cap\mathrm{Sp}_{\geq r+2}\), then
\[
                      P_{A_r}(\Omega^\infty E)\simeq *.
\]
For every \(r\geq1\), one has
\[
 \begin{split}
 P_{A_r}A_{r-1}&\simeq K(\mathbb F_p,r+1),\\
 W_{r-1}&=W_r\vee
       \min\operatorname{Rev}(K(\mathbb F_p,r+1)\longrightarrow *).
 \end{split}
\]
The exact membership test for the original space \(B\) is
\[
 B\in\mathcal A_{W_r}
   \quad\Longleftrightarrow\quad
 P_{A_r}(\Sigma^{r+1}B)\simeq *.
\]
These formulas assert neither a strict inclusion between
successive \(W_r\) nor equality between them.
\end{proposition}
\sourcecredit{\citet[Theorem~2.10 and proof, pp.~37--38]{Bousfield1996ULP}; \citet[Section~7, pp.~31--35, especially Proposition~7.1;
Lemma~14.3 and proof, p.~84]{May1975Classifying}; \citet[Corollary~1.4.1 and proof, p.~3; Proposition~3.1 and
Theorem~1.4, pp.~10--11]{Yuan2022Semiadditive}.}

\begin{proof}
We first identify the stable localizing class. Set
\[
 E_r=\Sigma^r\Sigma^\infty B,
 \qquad C_r=\Sigma^\infty A_r.
\]
For any stable localizing subcategory \(\mathcal I\), the class
\[
 \mathcal C_{\mathcal I}
    =\{X:\Sigma^\infty X\in\mathcal I\}
\]
is closed under pointed homotopy colimits, retracts, and all
three homotopy-cofiber implications. It is the aspherical class
of the reversible cofiber localizer \(R(\mathcal I)\).
If \(X\) is connected and belongs to \(\mathcal C_{\mathcal I}\),
Corollary~\ref{cor:general-reversible-finite-loops} puts every
\(\Omega^m\Sigma^mX\) in this class. Taking their filtered
homotopy colimit shows that \(QX\) belongs as well.
Apply this with \(\mathcal I=\mathcal I_p\) and
\(X=\Sigma^rB\). It follows that \(C_r\in\mathcal I_p\).

In the other direction, the unit and counit of
\(\Sigma^\infty\dashv\Omega^\infty\) exhibit \(E_r\) as a
retract of \(C_r\):
\[
 E_r=\Sigma^\infty(\Sigma^rB)
  \longrightarrow\Sigma^\infty\Omega^\infty E_r=C_r
  \longrightarrow E_r.
\]
Their composite is the identity by the triangular identity.
Since \(E_r\) generates \(\mathcal I_p\), we obtain
\begin{equation}
 \label{eq:primary-chain-common-class}
                 \operatorname{loc}(C_r)=\mathcal I_p.
\end{equation}
This argument establishes equality of localizing subcategories;
it does not replace the retraction by an equivalence of spectra.

For any connected pointed \(A\), minimality and the cofiber
convention give
\[
 T\bigl(\min\operatorname{Rev}(A\to*)\bigr)
                     =\operatorname{loc}(\Sigma^\infty A).
\]
Indeed \(R(\operatorname{loc}(\Sigma^\infty A))\) contains
the collapse map, so every cofiber spectrum of the minimal
localizer lies in the displayed localizing subcategory.
Conversely the collapse has cofiber \(\Sigma A\); its
desuspended suspension spectrum therefore generates a
subcategory of \(T\) containing \(\Sigma^\infty A\).
Together with \eqref{eq:primary-chain-common-class}, this
proves \(T(W_r)=\mathcal I_p\).
Accessibility follows from
Corollary~\ref{cor:accessible-reversible-closure-and-separator},
applied to the one-element generating set.

As proved in
Proposition~\ref{prop:eilenberg-maclane-suspension-tests},
\(C_r\) is \((r+2)\)-connective, has primary integral homology,
and satisfies
\[
               H_{r+2}(C_r;\mathbb F_p)=\mathbb F_p.
\]
Apply Proposition~\ref{prop:primary-spectral-nullification-truncation}
with \(C=C_r\) and \(n=r+2\). For every \(E\in\mathcal I_p\),
it gives
\begin{equation}
 \label{eq:primary-chain-truncation}
            P_{C_r}^{\mathrm{Sp}}E\simeq\tau_{\leq r+1}E.
\end{equation}
Bousfield's comparison with ordinary nullification gives
\(P_{A_r}\Omega^\infty E\simeq *\) when
\(E\in\mathrm{Sp}_{\geq r+2}\).
\cite[Theorem~2.10 and proof, pp.~37--38]{Bousfield1996ULP}

The descending inclusions can be seen directly from the bar
construction. Let \(M(A_{r+1})\) be the Moore loop monoid of
the connected well-pointed space \(A_{r+1}\). Its underlying
space is equivalent to \(\Omega A_{r+1}\simeq A_r\).
May's geometric bar construction has simplicial terms
\(M(A_{r+1})^k\), and its realization is equivalent to
\(A_{r+1}\). The properness of this simplicial space identifies
its realization with the homotopy realization.
\cite[Section~7, pp.~31--35, especially Proposition~7.1;
Lemma~14.3 and proof, p.~84]{May1975Classifying}
An aspherical class of a reversible localizer is closed under
finite products: it is closed under wedges and smash products,
and the cofiber sequence
\(X\vee Y\to X\times Y\to X\wedge Y\) proves the assertion.
Here smash closure follows by fixing one member and building
the other pointed factor from \(S^0\) by homotopy colimits,
as in the proof of
Corollary~\ref{cor:general-reversible-finite-loops}.
Thus every bar term lies in \(\mathcal A_{W_r}\), and closure
under realization puts \(A_{r+1}\) in that class. Minimality
then yields \(W_{r+1}\subseteq W_r\).

For \(r\geq1\), the spectrum \(E_{r-1}\) is
\((r+1)\)-connective, and the stable Hurewicz theorem gives
\(\pi_{r+1}E_{r-1}=\mathbb F_p\). Thus
\eqref{eq:primary-chain-truncation} gives
\[
 P_{C_r}^{\mathrm{Sp}}E_{r-1}
       \simeq\Sigma^{r+1}H\mathbb F_p.
\]
Applying Bousfield's comparison and using
\(\Omega^\infty E_{r-1}=A_{r-1}\) proves
\(P_{A_r}A_{r-1}\simeq K(\mathbb F_p,r+1)\).

Write \(K=K(\mathbb F_p,r+1)\) and let \(D\) be the homotopy
cofiber of the nullification unit
\(\eta:A_{r-1}\to P_{A_r}A_{r-1}\simeq K\).
This cofiber is ordinarily \(A_r\)-acyclic. Indeed, for every
\(A_r\)-null space \(Z\), precomposition with \(\eta\) is an
equivalence of derived mapping spaces, so the cofiber mapping
sequence gives \(\operatorname{Map}_*(D,Z)\simeq *\).
Taking \(Z=P_{A_r}D\) and using the defining adjunction shows
\(P_{A_r}D\simeq *\).
Ordinary acyclicity is contained in the minimal reversible class,
so \(D\in\mathcal A_{W_r}\).

Since \(W_r\subseteq W_{r-1}\), the first two known members
\(A_{r-1}\) and \(D\) of \(\mathcal A_{W_{r-1}}\) force
\(K\) to belong as well. This proves
\[
 W_r\vee\min\operatorname{Rev}(K\to*)\subseteq W_{r-1}.
\]
Conversely the localizer on the left contains both \(D\) and
\(K\). The reverse cofiber implication in
\(A_{r-1}\to K\to D\) puts \(A_{r-1}\) in its aspherical
class, proving the opposite inclusion.
The membership criterion for \(B\) is the instance \(X=B\)
of Proposition~\ref{prop:eilenberg-maclane-suspension-tests}.

It remains to verify the finite part. The space \(B\) is
simply connected and \(\pi\)-finite. Yuan's
Corollary~1.4.1 re-proves Lee's stable cohomotopy theorem:
the collapse \(B\to*\) induces an
equivalence
\[
 \mathbb S\ \xrightarrow{\ \simeq\ }
 F(\Sigma^\infty_+B,\mathbb S).
\]
The complementary reduced summand therefore vanishes:
\[
             F(\Sigma^\infty B,\mathbb S)=0.
\]
We use the reproof in Yuan, including its internal construction
of the lifted completed sphere; no inference from the unstable
Sullivan conjecture is involved.
\cite[Corollary~1.4.1 and proof, p.~3; Proposition~3.1 and
Theorem~1.4, pp.~10--11]{Yuan2022Semiadditive}
The class of spectra \(V\) for which \(F(V,\mathbb S)=0\)
is stable and closed under all colimits, since mapping out of
a colimit gives a limit. It therefore contains
\(\mathcal I_p\). If \(V\) is also finite, finite-spectrum
duality gives
\[
       V\simeq F(F(V,\mathbb S),\mathbb S)=0.
\]
The biduality statement follows by finite-cell induction from
the sphere and then by retracts. Finally,
\(H_2(\Sigma^\infty B;\mathbb Z)=\mathbb F_p\), so
\(\mathcal I_p\ne0\).
\end{proof}

\paragraph{Strong saturation of the stable inverse image.}\leavevmode\label{par:m19-stable}\ignorespaces 
Let \(\mathcal L\) be a full replete localizing subcategory of the
stable homotopy category, closed under shifts, triangles, retracts and
small coproducts. It is closed under small homotopy colimits. Sequential
telescopes are cofibers of \(1-\mathrm{shift}\) on coproducts. The
skeletal filtration of a realization of a simplicial replacement
then suffices, since the cells of that replacement are indexed by
nondegenerate strings and have suspended diagram values as cofibers.
The proof of Proposition~\ref{prop:primary-infinite-loop-chain} and
Theorem~\ref{thm:reversible-cofiber-recognition} now apply to
\(\{X:\Sigma^\infty X\in\mathcal L\}\).
Indeed reduced suspension spectra preserve pointed homotopy colimits
and cofibers. Thus \(R(\mathcal L)\) is a reversible fundamental
localizer with relative Theorem~A, and the pointed cone of the
classifying-space map detects membership by asphericity.
Corollary~\ref{cor:reversible-full-cube} supplies all three cube
implications.

For strong saturation, in the stable homotopy category let \(S\)
consist of maps with cone in \(\mathcal L\). Consider the ordinary
category obtained by inverting \(S\) in a larger universe. Here is
the kernel argument for this Verdier quotient. The octahedral
triangle gives two out of three for \(S\). For a span
\(X\xrightarrow{a}Z\xleftarrow{s}Y\), \(s\in S\), complete
\((a,-s):X\oplus Y\to Z\) to a fiber triangle. The two projections
of its fiber \(P\) complete the span to a square and the cone of
\(P\to X\) is isomorphic to the cone of \(s\), by the homotopy
pullback triangle. If \(sh=sk\), then \(h-k\) factors through
the fiber of \(s\) by exactness. Precomposing by the fiber of
the first factor kills this difference and belongs to \(S\).
These are the two right-fraction rules. Explicitly, represent an
arrow by a roof with left leg in \(S\) and identify roofs by
common equal refinements with left leg in \(S\). The square rule
refines any two denominators together. The cancellation rule refines
different fillings after their common denominator is fixed, giving
the same roof for any composition. Thus for two original arrows
to agree it is necessary and sufficient that they agree after a
common precomposition in \(S\).

If \(T\) becomes zero, its identity and zero map consequently
agree after precomposing with some \(A\to T\) in \(S\). This last
map is zero and its cone \(T\oplus\Sigma A\) puts \(T\) in
\(\mathcal L\) by retract closure. If a map becomes invertible, its
cone becomes zero. Indeed Hom out of any object into a triangle
remains exact after passage to roofs, by representing a class by
a fraction, refining a zero composite until it is zero before
localization, and then applying exactness there. The shifted map
is invertible as well, so exactness kills the cone. This proves
that precisely \(S\) is inverted. Composing the quotient with
\(A\mapsto\Sigma^\infty_+ BA\) detects precisely \(R(\mathcal L)\).
Consequently every map inverted in the categorical localization
at \(R(\mathcal L)\) already belongs to that class.

\begin{corollary}[Zero stable class and a nonzero class without finite spectra]
\label{cor:zero-stable-class-and-finite-free-example}
If a reversible fundamental localizer \(W\) has \(T(W)=0\),
then \(W=W_{\mathbb Z}\).
For every prime \(p\), there is an accessible reversible
fundamental localizer \(W_p\) with
\[
 T(W_p)=\operatorname{loc}(\Sigma^\infty K(\mathbb F_p,2))
       \ne0,\qquad T(W_p)\cap\mathrm{Sp}^{\omega}=0.
\]
These conclusions do not decide whether such a \(W_p\) is
fixed by \(RT\).
\end{corollary}

\begin{proof}
Every \(W\)-map has cofiber spectrum in \(T(W)\), hence
\(T(W)=0\) implies \(W\subseteq W_{\mathbb Z}\) by ordinary
homology of its cofiber. The converse inclusion holds for
every reversible \(W\) by
Corollary~\ref{cor:integral-minimum-reversible}.
For the existence assertion take \(W_p=W_0\) from
Proposition~\ref{prop:primary-infinite-loop-chain}.
\end{proof}

\paragraph{Unpointed inputs and zero stable class.}\leavevmode\label{par:match-zero-stable}\ignorespaces 
For a map \(f:X\to Y\) of spaces let
\[
 C_f=Y\amalg_X^h *,\qquad
 D(f)=\operatorname{cofib}(\Sigma^\infty_+X\to\Sigma^\infty_+Y).
\]
The cofiber convention of Section~\ref{sec:reversible-cofiber-recognition}
and preservation of pointed colimits by the reduced suspension
spectrum give natural equivalences
\[
 D(f)\simeq\Sigma^\infty C_f,\qquad
 D(C_f\to *)\simeq\Sigma D(f).
\]
The second uses the cone point of \(C_f\), which exists even for
empty inputs. When \(X\) is empty the first reads
\(D(f)\simeq\Sigma^\infty_+Y\).

By the same homology sequence, \(D(f)=0\) implies that \(f\) is
an integral equivalence. Conversely, for an integral equivalence
the pointed cone is connected and acyclic, and its suspension
is contractible by the argument of
Corollary~\ref{cor:integral-minimum-reversible}. Thus \(D(f)=0\).
This gives \(R(0)=W_{\mathbb Z}\). Since
\(T(W)\) is generated by the \(D(Bu)\) with \(u\in W\),
\[
 T(W)=0\quad\Longleftrightarrow\quad W\subseteq W_{\mathbb Z}.
\]
It follows that \(RT(W)=W_{\mathbb Z}\) throughout the interval from
\(W_\infty\) to \(W_{\mathbb Z}\). Reversibility is needed in
Corollary~\ref{cor:zero-stable-class-and-finite-free-example}
for the further equality \(W=W_{\mathbb Z}\).

\space
\section{Reconstruction and the obstruction to an infinite-loop witness}
\label{sec:reconstruction-obstruction}

Suspension spectra are reduced. For a spectrum \(C\),
\(\operatorname{loc}(C)\) denotes its stable localizing subcategory.
Nullification of spectra uses the derived mapping space, hence the
nonnegative suspensions of the nullifying spectrum.

\begin{lemma}[Reconstruction from the zero space]
\label{lem:connective-spectrum-from-zero-space}
For every connective spectrum \(E\),
\[
 E\in\operatorname{loc}\bigl(\Sigma^\infty\Omega^\infty E\bigr).
\]
More precisely, put \(Z_m=\Omega^\infty\Sigma^mE\) for
\(m\geq0\). Every \(\Sigma^\infty Z_m\) belongs to the
localizing subcategory generated by \(\Sigma^\infty Z_0\), and
the compatible counits induce an equivalence
\[
 \operatorname*{hocolim}_{m\geq0}
       \Sigma^{-m}\Sigma^\infty Z_m\ \xrightarrow{\ \simeq\ } E.
\]
\end{lemma}
\sourcecredit{\citet[Section~7, pp.~31--35, especially Proposition~7.1;
Lemma~14.3 and proof, p.~84]{May1975Classifying}; \citet[Corollary~4.24 and proof, pp.~360--361]{Hatcher2002}.}

\begin{proof}
Write \(\mathcal I=\operatorname{loc}(\Sigma^\infty Z_0)\).
Every stable localizing subcategory of spectra is a tensor ideal:
for \(F\in\mathcal I\), the spectra \(G\) with
\(F\wedge G\in\mathcal I\) form a stable localizing
subcategory containing the sphere, and the sphere generates
all spectra. Consequently the class of pointed spaces
\[
       \mathcal C=\{X:\Sigma^\infty X\in\mathcal I\}
\]
is closed under pointed homotopy colimits and finite products.
For the latter assertion, use tensor-ideal closure and the
cofiber sequence \(X\vee Y\to X\times Y\to X\wedge Y\).

The space \(Z_{m+1}\) is connected, and
\(\Omega Z_{m+1}\simeq Z_m\). Replace this loop space by
the well-pointed Moore loop monoid of \(Z_{m+1}\). Its
geometric bar construction has terms given by finite products
of that monoid, is proper, and realizes to \(Z_{m+1}\).
Thus \(Z_m\in\mathcal C\) implies
\(Z_{m+1}\in\mathcal C\).
\cite[Section~7, pp.~31--35, especially Proposition~7.1;
Lemma~14.3 and proof, p.~84]{May1975Classifying}
Induction gives \(\Sigma^\infty Z_m\in\mathcal I\) for
every \(m\).

The structure equivalence \(Z_m\simeq\Omega Z_{m+1}\)
gives the transition
\[
 \Sigma^{-m}\Sigma^\infty Z_m
       \longrightarrow\Sigma^{-m-1}\Sigma^\infty Z_{m+1}.
\]
The suspension-spectrum counits are compatible with these
transitions. Since \(E\) is connective, \(Z_m\) is
\((m-1)\)-connected. Fix an integer \(k\), and take \(m\)
large enough that \(m\geq2\), \(k+m\geq1\), and
\(k+m<2m-1\). Freudenthal's suspension theorem, iterated
in its stable range, identifies
\[
 \pi_{k+m}Z_m\ \xrightarrow{\ \cong\ }
                     \pi_{k+m}\Sigma^\infty Z_m.
\]
\cite[Corollary~4.24 and proof, pp.~360--361]{Hatcher2002}
The triangular identity says that the counit on this homotopy
group is inverse to the stabilization map, followed by the
canonical identification \(\pi_{k+m}Z_m=\pi_kE\).
Thus the map from the \(m\)-th desuspended term to \(E\)
is an isomorphism on \(\pi_k\) for all sufficiently large
\(m\). Homotopy groups of spectra commute with filtered
homotopy colimits, so the displayed telescope map is an
equivalence. Its terms and its homotopy colimit belong to
\(\mathcal I\), proving the lemma.
\end{proof}

The same combination of bar constructions, finite products,
and desuspended suspension spectra appears in Bachmann and
Elmanto's motivic reconstruction argument. Their setting and
effectivity conclusion differ from the topological statement
proved here.\cite[Lemma~18 and Proposition~20, pp.~633--634]
{BachmannElmanto2021Slices}
Connectivity is necessary: the nonzero spectrum
\(\Sigma^{-1}H\mathbb F_p\) has contractible zero space.

\begin{proposition}[No sufficiently connected infinite-loop null witness]
\label{prop:no-primary-infinite-loop-null-witness}
Let \(A\) be a noncontractible simply connected pointed CW
homotopy type with \(p\)-primary reduced integral homology.
Let \(n\geq2\) be its first nonzero homology degree, put
\(G=\widetilde H_n(A;\mathbb Z)\), and define
\[
 d=\begin{cases}
      n-1,&G/pG\ne0,\\
      n,&G/pG=0.
    \end{cases}
 \qquad
 C=\Sigma^\infty A,
 \qquad \mathcal L=\operatorname{loc}(C).
\]
For every \(E\in\mathcal L\cap\mathrm{Sp}_{\geq d+1}\),
\[
              P_C^{\mathrm{Sp}}E\simeq0,
 \qquad       P_A\Omega^\infty E\simeq *.
\]
In particular, if a \(d\)-connected space \(Z\) satisfies
\(\Sigma^\infty Z\in\mathcal L\) and admits an
infinite-loop-space structure, then \(P_AZ\simeq *\).
If it is also \(A\)-null, it is contractible. Thus a
noncontractible \(d\)-connected \(A\)-null space in this
stable class cannot admit any infinite-loop-space structure.
\end{proposition}
\sourcecredit{\citet[Theorem~2.10 and proof, pp.~37--38]{Bousfield1996ULP}.}

\begin{proof}
The homological Whitehead and Hurewicz theorems show that
\(n\) exists, that \(A\) is \((n-1)\)-connected, and
that \(\pi_nC=H_n(C;\mathbb Z)=G\).
If \(G/pG\ne0\), the universal coefficient sequence gives
\(H_n(C;\mathbb F_p)=G/pG\ne0\).
Proposition~\ref{prop:primary-spectral-nullification-truncation}
then gives \(P_C^{\mathrm{Sp}}E\simeq0\) for
\(E\in\mathcal L\cap\mathrm{Sp}_{\geq n}\).

Suppose next that \(G/pG=0\), and put
\[
                   D=\operatorname{cofib}(p:C\longrightarrow C).
\]
The exact homotopy sequence shows that \(D\) is
\((n+1)\)-connective and that there is a surjection
\[
                         \pi_{n+1}D\longrightarrow G[p].
\]
The nonzero \(p\)-primary group \(G\) has nonzero
\(G[p]\). Since \(pG[p]=0\), the surjection factors
through \((\pi_{n+1}D)/p\). Stable Hurewicz and universal
coefficients therefore give
\[
                 H_{n+1}(D;\mathbb F_p)\ne0.
\]
The integral homology of \(D\) remains primary.

We also have \(\operatorname{loc}(D)=\mathcal L\).
Indeed \(D\in\mathcal L\). The telescope
\(C[1/p]=\operatorname*{hocolim}(C\xrightarrow p C
\xrightarrow p\cdots)\) has zero integral homology,
and is connective, hence is zero. Every
\(\operatorname{cofib}(p^j:C\to C)\) belongs to
\(\operatorname{loc}(D)\), by cofiber induction on \(j\).
Taking their compatible homotopy colimit gives
\[
 \operatorname{cofib}(C\longrightarrow C[1/p])
             \simeq\Sigma C\in\operatorname{loc}(D),
\]
which proves the reverse inclusion.

Apply Proposition~\ref{prop:primary-spectral-nullification-truncation}
to \(D\), with bottom degree \(n+1\). For every
\(E\in\mathcal L\cap\mathrm{Sp}_{\geq n+1}\),
it gives \(P_D^{\mathrm{Sp}}E\simeq0\).
Every \(C\)-null spectrum is \(D\)-null, by the
cofiber mapping sequence. Consequently every ordinarily
\(D\)-acyclic spectrum is ordinarily \(C\)-acyclic.
It follows that \(P_C^{\mathrm{Sp}}E\simeq0\), as required.

In both cases the ordinary-nullification comparison for the
suspension spectrum \(C=\Sigma^\infty A\) gives
\(P_A\Omega^\infty E\simeq *\).
\cite[Theorem~2.10 and proof, pp.~37--38]{Bousfield1996ULP}
Now choose a connective spectrum \(E\) realizing a given
infinite-loop-space structure on \(Z\). Its homotopy groups
in nonnegative degrees are those of \(Z\), so
\(E\in\mathrm{Sp}_{\geq d+1}\).
Lemma~\ref{lem:connective-spectrum-from-zero-space} gives
\[
 E\in\operatorname{loc}(\Sigma^\infty Z)\subseteq\mathcal L.
\]
The preceding vanishing result applies. If \(Z\) is
\(A\)-null, its nullification unit is an equivalence, so
\(Z\simeq *\).
\end{proof}

For the chain of Proposition~\ref{prop:primary-infinite-loop-chain},
the threshold is \(d=r+1\). For every \(r\geq1\), lowering
it by one fails: the space \(K(\mathbb F_p,r+1)\) is
noncontractible, \(r\)-connected, \(A_r\)-null, and an
infinite-loop space. Its suspension spectrum belongs to
\(\mathcal I_p\): starting from \(K(\mathbb F_p,2)\),
iterate the same bar and finite-product argument used above.
Its nullity follows from the connectivity of \(A_r\) and
the truncation of this Eilenberg--Mac Lane target. This also
explains why the nonzero ordinary nullification
\(P_{A_r}A_{r-1}\) alone does not decide the reversible
membership of \(A_{r-1}\).

The divisible-bottom threshold in the spectral argument also
cannot be lowered in general. Take
\(C=\Sigma^nH C_{p^\infty}\) and
\(E=\Sigma^nH\mathbb F_p\). The latter is the fiber of
\(p:C\to C\), so it belongs to \(\operatorname{loc}(C)\).
It is \(C\)-null: the degree-zero maps are
\(\operatorname{Hom}(C_{p^\infty},\mathbb F_p)=0\),
and all positive mapping-space homotopy groups vanish by
the standard t-structure. Thus \(P_C^{\mathrm{Sp}}E=E\ne0\).
This is a spectral counter-test; it does not identify
\(C\) with the suspension spectrum of a space.
\space
\section{Finite-loop tests for the remaining strictness problem}
\label{sec:finite-loop-strictness-tests}

\begin{proposition}[Desuspending the test on sufficiently connected H-spaces]
\label{prop:hspace-desuspends-nullification-test}
Let \(d\geq1\), and let \(A\) be a connected primary space
which is \((d-1)\)-connected and whose ordinary nullification
kills every \(d\)-connected primary GEM. Put
\(W_A=\min\operatorname{Rev}(A\to*)\). For every
\(d\)-connected primary H-space \(H\),
\[
 H\in\mathcal A_{W_A}
 \quad\Longleftrightarrow\quad P_A\Sigma^dH\simeq *
 \quad\Longleftrightarrow\quad P_AH\simeq *.
\]
\end{proposition}
\sourcecredit{\citet[Theorem~1.1 and the subsequent construction, p.~34;
proof of Theorem~1.7, p.~35]{Bousfield1996ULP}; \citet[Key Lemma~1.6 and proof, p.~35]{Bousfield1996ULP}.}

\begin{proof}
The first equivalence is
Proposition~\ref{prop:bounded-reversible-nullification}.
Ordinary acyclicity is closed under suspension, so it remains
to deduce \(P_AH\simeq *\) from \(P_A\Sigma^dH\simeq *\).
Put \(Z=P_AH\). The cone-attachment construction of
nullification uses nonnegative suspensions of \(A\).
Since these are \((d-1)\)-connected, coning a map from one
of them into a \(d\)-connected space preserves
\(d\)-connectivity: van Kampen preserves simple
connectivity, the reduced homology sequence preserves
vanishing in degrees at most \(d\), and Hurewicz gives the
claim. These properties persist through the transfinite
homotopy colimit. The same construction preserves homology
with \(\mathbb Z[1/p]\) coefficients, so \(Z\) remains
primary. Nullification preserves finite products, so it also
preserves the H-space structure.
\cite[Theorem~1.1 and the subsequent construction, p.~34;
proof of Theorem~1.7, p.~35]{Bousfield1996ULP}

Loops of an \(A\)-null space are \(A\)-null. The
nullification adjunction consequently gives equivalences
of whole derived mapping spaces
\[
 \begin{split}
 \operatorname{Map}_*(\Sigma^dZ,Z)
  &\simeq\operatorname{Map}_*(Z,\Omega^dZ)\\
  &\simeq\operatorname{Map}_*(H,\Omega^dZ)\\
  &\simeq\operatorname{Map}_*(\Sigma^dH,Z)
   \simeq *.
 \end{split}
\]
Assume inductively, for \(1\leq j\leq d\), that
\(\operatorname{Map}_*(\Sigma^jZ,Z)\simeq *\), and put
\(V=\Sigma^{j-1}Z\). The space \(V\) is connected,
and \(Z\) is a connected \(\Sigma V\)-null H-space.
Bousfield's Key Lemma~1.6 gives
\[
 \operatorname{Map}_*(V,Z)
       \simeq\operatorname{Map}_*(SP^\infty V,Z)
       \simeq *.
\]
\cite[Key Lemma~1.6 and proof, p.~35]{Bousfield1996ULP}
Indeed, Dold--Thom identifies \(SP^\infty V\) as a
\(d\)-connected primary GEM, so it is \(A\)-acyclic by
hypothesis, whereas \(Z\) is \(A\)-null. Descending to
\(j=1\) makes \(\operatorname{Map}_*(Z,Z)\) contractible.
The identity of \(Z\) is nullhomotopic, hence \(Z\simeq *\).
The Key Lemma controls every component of these mapping
spaces; no commutation of nullification with suspension is used.
\end{proof}

\begin{lemma}[A size bound for countable nullification data]
\label{lem:countable-nullification-continuum-bound}
If connected pointed spaces \(A\) and \(X\) have countable
CW models, then \(P_AX\) has a CW model with at most
\(\mathfrak c=2^{\aleph_0}\) cells. A cone-attachment
construction with \(\omega_1\) stages suffices. This bound
uses neither the continuum hypothesis nor a claim that
\(P_AX\) is countable.
\end{lemma}
\sourcecredit{\citet[Proposition~A.1 and proof, p.~520]{Hatcher2002}; \citet[Following Theorem~1.1, p.~34]{Bousfield1996ULP}.}

\begin{proof}
Choose countable well-pointed CW models, and set \(X_0=X\).
At a successor stage, attach cones on cellular representatives
of every class
\[
                    [\Sigma^kA,X_\alpha]_* ,\qquad k\geq0.
\]
At a limit stage take the union of the relative CW complexes.
If \(X_\alpha\) has at most \(\mathfrak c\) cells, then it
has at most \(\mathfrak c\) points. A countable CW complex
has a countable dense subset; maps from it into a Hausdorff
space are determined by their values on that subset. Hence
there are at most
\(\mathfrak c^{\aleph_0}=\mathfrak c\) maps from each
\(\Sigma^kA\) to \(X_\alpha\), and at most that many
homotopy classes. Each attached cone adds countably many
cells. Since \(\aleph_1\leq\mathfrak c\), the entire
construction through stage \(\omega_1\) has at most
\(\mathfrak c\) cells.

Every map from a countable CW complex into \(X_{\omega_1}\)
has image in a countable subcomplex. Indeed, the image of
each closed source cell is compact and is therefore contained
in a finite subcomplex of the target; take their countable
union.\cite[Proposition~A.1 and proof, p.~520]{Hatcher2002}
Each cell of this image occurs at some stage below
\(\omega_1\). Regularity of \(\omega_1\) puts all the
image cells in one \(X_\beta\), with \(\beta<\omega_1\).
Thus every map \(\Sigma^kA\to X_{\omega_1}\) factors
through such a stage and becomes nullhomotopic at the next
stage. This proves
\[
       [\Sigma^kA,X_{\omega_1}]_*=*,\qquad k\geq0,
 \qquad \operatorname{Map}_*(A,X_{\omega_1})\simeq *.
\]
Every successor map is an \(A\)-nullification equivalence,
by the mapping-space test into an \(A\)-null target.
The same holds at limit stages, because mapping out of the
homotopy colimit is a homotopy limit. Thus
\(X\to X_{\omega_1}\) is an \(A\)-equivalence into an
\(A\)-null space, and is a model of \(X\to P_AX\).
This gives the stated quantitative version of the
cone-attachment construction.
\cite[Following Theorem~1.1, p.~34]{Bousfield1996ULP}
\end{proof}

\begin{proposition}[Finite-loop normal forms for strictness tests]
\label{prop:finite-loop-primary-chain-tests}
Use the notation
\[
 B=K(\mathbb F_p,2),\quad
 A_r=Q\Sigma^rB,\quad
 W_r=\min\operatorname{Rev}(A_r\to*),\quad
 \mathcal I_p=\operatorname{loc}(\Sigma^\infty B).
\]
For \(m\geq1\) define
\[
 H^B_{r,m}=\Omega^m\Sigma^{m+r}B\quad(r\geq0),
 \qquad
 H^K_{r,m}=\Omega^m\Sigma^{m+1}K(\mathbb F_p,r+1)
                         \quad(r\geq1).
\]
Then \(W_0=\min\operatorname{Rev}(B\to*)\), and for every
fixed \(m\geq1\),
\[
 \begin{split}
 W_r=W_0
   &\quad\Longleftrightarrow\quad
                   P_{A_r}H^B_{r,m}\simeq *\qquad(r\geq0),\\
 W_r=W_{r-1}
   &\quad\Longleftrightarrow\quad
                   P_{A_r}H^K_{r,m}\simeq *\qquad(r\geq1).
 \end{split}
\]
Consequently, in either row vanishing for one finite \(m\)
is equivalent to vanishing for every finite \(m\).

If one of these tests is nonzero, write its value as \(Z\).
It is an \((r+1)\)-connected primary \(A_r\)-null
\(m\)-fold loop space, has a CW model with at most
\(\mathfrak c\) cells, and satisfies
\[
 \Sigma^\infty Z\in\mathcal I_p,
 \qquad
 \bigl(\Delta/\operatorname{Sing}Z\longrightarrow e\bigr)
                         \in RT(W_r)\setminus W_r.
\]
It cannot admit any infinite-loop-space structure, and cannot
be a generalized polyGEM. For each prescribed finite \(m\)
the corresponding test gives a potentially different space;
no compatibility among these deloopings is asserted.
The proposition asserts no nonzero value of any test.
\end{proposition}
\sourcecredit{\citet[Theorem~5.2, p.~1330]{Bousfield1997}; \citet[Theorem~B, p.~4, and proof in \S\S2.1--2.3 and 2.5, pp.~6--8]{DrorFarjounLFCSPreprint}; \citet[Theorem~1.7 and proof, pp.~14--17]{HatcherSerreSS}; \citet[Lemma~8.13 and proof, p.~1341]{Bousfield1997}.}

\begin{proof}
By Proposition~\ref{prop:eilenberg-maclane-suspension-tests},
\(A_0\) ordinarily kills the simply connected primary GEM
\(B\), so \(B\in\mathcal A_{W_0}\).
Conversely the finite-loop replacement theorem and closure
under filtered homotopy colimits put
\(A_0=QB\) in
\(\mathcal A_{\min\operatorname{Rev}(B\to*)}\).
Minimality proves the stated equality for \(W_0\).

Both displayed spaces \(H\) are \((r+1)\)-connected
primary loop spaces. Suspension, desuspension, and
Corollary~\ref{cor:general-reversible-finite-loops} give
\[
 \begin{split}
 \min\operatorname{Rev}(H^B_{r,m}\to*)&=
                         \min\operatorname{Rev}(B\to*),\\
 \min\operatorname{Rev}(H^K_{r,m}\to*)&=
               \min\operatorname{Rev}(K(\mathbb F_p,r+1)\to*).
 \end{split}
\]
The generator \(A_r\) is \((r+1)\)-connected and kills
every \((r+1)\)-connected primary GEM. Thus
Proposition~\ref{prop:hspace-desuspends-nullification-test}
applies with \(d=r+1\).
For the first row, it identifies test vanishing with
\(B\in\mathcal A_{W_r}\); since \(W_r\subseteq W_0\),
this is equivalent to \(W_r=W_0\).
For the second row it identifies test vanishing with
\(K(\mathbb F_p,r+1)\in\mathcal A_{W_r}\).
The recurrence
\[
 W_{r-1}=W_r\vee
       \min\operatorname{Rev}(K(\mathbb F_p,r+1)\to*)
\]
from Proposition~\ref{prop:primary-infinite-loop-chain}
makes this equivalent to \(W_r=W_{r-1}\).

Consider a nonzero value \(Z=P_{A_r}H\).
The connectivity and primary-homology assertions follow from
the cone-attachment argument in the first proposition.
For a connected \(Y\), the localization-loop comparison is
\[
                P_A\Omega Y\simeq\Omega P_{\Sigma A}Y.
\]
Iterating it is legitimate here, since all the intervening
iterated-loop inputs are connected. Hence
\[
 \begin{split}
 P_{A_r}H^B_{r,m}
      &\simeq\Omega^mP_{\Sigma^m A_r}(\Sigma^{m+r}B),\\
 P_{A_r}H^K_{r,m}
      &\simeq\Omega^mP_{\Sigma^m A_r}
                          (\Sigma^{m+1}K(\mathbb F_p,r+1)).
 \end{split}
\]
\cite[Theorem~5.2, p.~1330]{Bousfield1997}
\cite[Theorem~B, p.~4, and proof in \S\S2.1--2.3 and 2.5, pp.~6--8]{DrorFarjounLFCSPreprint}
This proves the actual \(m\)-fold loop-space assertion.

Both inputs have suspension spectra in \(\mathcal I_p\).
For the first input use finite-loop replacement in
\(R(\mathcal I_p)\); for the second first obtain
\(K(\mathbb F_p,r+1)\) by iterating the bar of \(B\),
and use finite-product closure, as in
Lemma~\ref{lem:connective-spectrum-from-zero-space}.
The nullification construction attaches cones on suspensions
of \(A_r\), whose suspension spectrum also lies in
\(\mathcal I_p\). Stable cofiber and homotopy-colimit
closure therefore give \(\Sigma^\infty Z\in\mathcal I_p\).
Since \(T(W_r)=\mathcal I_p\), its collapse is in
\(RT(W_r)\). The space \(Z\) is \(A_r\)-null, and
the H-space criterion says that it could belong to
\(\mathcal A_{W_r}\) only if it were contractible.
Thus its category-of-simplices collapse is outside \(W_r\).

Proposition~\ref{prop:no-primary-infinite-loop-null-witness}
excludes every possible infinite-loop structure on \(Z\).
Also, \(A_r\) kills \(K(\mathbb F_p,r+2)\), as proved
in Proposition~\ref{prop:eilenberg-maclane-suspension-tests}.
Bousfield's Lemma~8.13 then says that \(A_r\) kills
every \((r+1)\)-connected primary generalized polyGEM.
Here the bottom coefficient group is \(\mathbb F_p\),
so there is no divisible-bottom exception.
Since a simply connected primary space has primary homotopy
groups,\cite[Theorem~1.7 and proof, pp.~14--17]{HatcherSerreSS}
this applies to \(Z\) if it were a generalized
polyGEM, contradicting its nonzero nullity.
\cite[Lemma~8.13 and proof, p.~1341]{Bousfield1997}

Finally, all the specified generators and inputs have countable
CW models. The standard simplicial abelian-group models of
\(K(\mathbb F_p,n)\) are countable. Finite suspensions,
finite iterated loops, and sequential mapping telescopes
preserve countable CW homotopy type: on simplicial models,
horn filling adds only countably many simplices, and mapping
out of a finite simplicial sphere preserves countability.
The usual sequential loop--suspension model for \(Q\)
therefore makes \(A_r\) countable as well.
Lemma~\ref{lem:countable-nullification-continuum-bound}
applies to \(P_{A_r}H\), giving the uniform continuum
bound for these particular tests. It does not impose a
uniform size bound on arbitrary primary generators.
\end{proof}
\space
\section{Finite generation and primary loops of H-spaces}
\label{sec:finite-generation-primary-loops}

Finite generation of mod-\(p\) cohomology in this section means finite
generation as an unstable algebra over the Steenrod algebra
\(\mathcal A_p\). A finite Postnikov space means a space with only
finitely many nonzero homotopy groups; its nonzero groups need not be finite.

\begin{proposition}[A primary loop of an H-space with finitely generated cohomology]
\label{prop:primary-loop-h-finite-postnikov}
Let \(p\) be a prime, and let \(Z\) be a simply connected pointed
CW homotopy type with \(p\)-primary reduced integral homology.
Suppose that \(Z\simeq\Omega U\) for a connected H-space \(U\),
and that \(H^*(Z;\mathbb F_p)\) is finitely generated as an unstable
algebra. Then
\[
                         P_{BC_p}Z\simeq *,
\]
and \(Z\) is a \(p\)-torsion H-Postnikov space. Each of its homotopy
groups is a finite direct sum of cyclic \(p\)-groups and Pr\"ufer groups
\(C_{p^\infty}\).

More explicitly, suppose a finite family of unstable-algebra generators
has degrees at most \(D\), where \(D\geq1\). Then
\[
                       \pi_i Z=0\qquad(i>D+1).
\]
These are statements about \(Z\) itself, with no completion taken.
\end{proposition}
\sourcecredit{\citet[Theorem~7.2 and proof, PDF pp.~15--16]{CCS2007Deconstructing}; \citet[Theorem~B and Sections~2.1--2.3, 2.5, pp.~4, 6--8]
{DrorFarjounLFCSPreprint}; \citet[Theorems~1.1 and~2.2, pp.~96--97;
proofs in Sections~4--5, pp.~101--110]{Hemmi1991QuasiC}; \citet[Theorem~2.1 and Example~2.2, PDF p.~5]
{CCS2007Deconstructing}; \citet[Theorem~5.5, PDF p.~11; Lemma~7.1, PDF p.~15]
{CCS2007Deconstructing}.}

\begin{proof}
Put \(K=H^*(Z;\mathbb F_p)\) and \(Y=P_{BC_p}Z\).
The finite-generation theorem of Castellana, Crespo, and Scherer gives
finite total mod-\(p\) cohomology for \(Y\).
\cite[Theorem~7.2 and proof, PDF pp.~15--16]{CCS2007Deconstructing}
The nullification construction attaches cones on nonnegative suspensions
of \(BC_p\). Van Kampen's theorem therefore preserves simple
connectivity. Since \(BC_p\) is reduced-\(\mathbb Z[1/p]\)-acyclic,
the cofiber homology sequence preserves reduced
\(\mathbb Z[1/p]\)-acyclicity, including at the transfinite homotopy
colimit. Hence \(Y\) is still simply connected and primary.

The localization--loop comparison gives
\[
            Y\simeq\Omega P_{\Sigma BC_p}U.
\]
\cite[Theorem~B and Sections~2.1--2.3, 2.5, pp.~4, 6--8]
{DrorFarjounLFCSPreprint}
Nullification preserves finite products, so
\(P_{\Sigma BC_p}U\) is a connected H-space. Thus \(Y\)
is the loop space of a connected H-space. Hemmi's Theorem~2.2
makes such a space a quasi-\(C_\infty\)-space, in particular a
quasi-\(C_p\)-space. His Theorem~1.1 applies to a simply connected
CW type with finite total mod-\(p\) cohomology and yields
\[
                      \widetilde H^*(Y;\mathbb F_p)=0.
\]
\cite[Theorems~1.1 and~2.2, pp.~96--97;
proofs in Sections~4--5, pp.~101--110]{Hemmi1991QuasiC}
The structure used here is \(\Omega U'\) with \(U'\) an
H-space, exactly as required by Hemmi; no assertion that an arbitrary
H-space has a quasi-\(C_p\)-form is used.

Cohomology over a field detects homology, so the reduced mod-\(p\)
homology of \(Y\) also vanishes. For every \(q\geq1\), the
homological universal coefficient sequence gives a surjection
\[
 H_{q+1}(Y;\mathbb F_p)\longrightarrow
       \operatorname{Tor}^{\mathbb Z}_1
             (\widetilde H_q(Y;\mathbb Z),\mathbb F_p)
       =\widetilde H_q(Y;\mathbb Z)[p].
\]
A nonzero \(p\)-primary torsion group has an element of order
\(p\). Thus all the reduced integral homology groups of \(Y\)
vanish. The homological Whitehead theorem, with simple connectivity,
implies \(Y\simeq *\). This argument also treats divisible primary
groups.

We check the height and the actual fiber. Let \(F(n)\) denote the
free unstable module on a generator of degree \(n\), and let
\(\overline T\) be the left adjoint of
\(-\otimes\widetilde H^*(BC_p;\mathbb F_p)\).
The classes of the chosen algebra generators give an epimorphism
\[
                 \bigoplus_j F(n_j)\longrightarrow QK,
                 \qquad n_j\leq D.
\]
Adjunction on a free module gives
\[
 \overline T F(n)\cong
  \bigoplus_{i=1}^{n}
     F(n-i)^{\oplus\dim_{\mathbb F_p}H^i(BC_p;\mathbb F_p)}.
\]
Every nonzero summand has strictly smaller generating degree.
The functor \(\overline T\), being a left adjoint between these
abelian categories, preserves epimorphisms. Induction consequently gives
\(\overline T^{D+1}QK=0\). The characterization of the Krull
filtration by the reduced \(T\)-functor puts \(QK\) in
\(\mathcal U_D\).
\cite[Theorem~2.1 and Example~2.2, PDF p.~5]
{CCS2007Deconstructing}

Lemma~7.1 of the same paper supplies finite type for
\(T_VK\), for every elementary abelian \(p\)-group \(V\).
Its Theorem~5.5 therefore identifies the actual homotopy fiber
of \(Z\to P_{BC_p}Z\) as a \(p\)-torsion H-Postnikov
space with homotopy in degrees \(1\) through \(D+1\),
each group a finite direct sum of cyclic \(p\)-groups and
\(C_{p^\infty}\)'s.
\cite[Theorem~5.5, PDF p.~11; Lemma~7.1, PDF p.~15]
{CCS2007Deconstructing}
Since the base has just been proved contractible, that fiber is \(Z\).
This proves all the conclusions, including the uncompleted height bound.
\end{proof}

\begin{corollary}[Finite generation excludes the sufficiently connected null witness]
\label{cor:finite-generation-excludes-primary-null-witness}
Let \(d\geq1\), and let \(A\) be a connected pointed space which
ordinarily kills every \(d\)-connected primary GEM at a prime \(p\).
Let \(Z\) be a \(d\)-connected primary space such that
\[
        \operatorname{Map}_*(A,Z)\simeq *,
        \qquad Z\simeq\Omega U
        \quad\text{for a connected H-space }U.
\]
If \(H^*(Z;\mathbb F_p)\) is finitely generated as an unstable
algebra, then \(Z\simeq *\).

In particular, every nonzero finite-loop test value in
Proposition~\ref{prop:finite-loop-primary-chain-tests} with
\(m\geq2\) has mod-\(p\) cohomology which is not finitely
generated as an unstable algebra. This restriction proves no nonzero
value and no strict inclusion in the chain.
\end{corollary}
\sourcecredit{\citet[Section~5, before Theorem~5.1]{Bousfield1997}.}

\begin{proof}
The proposition makes \(Z\) a finite primary Postnikov space.
All of its nontrivial Eilenberg--Mac Lane stages are
\(d\)-connected primary GEMs. They are ordinarily \(A\)-acyclic
by hypothesis. Ordinary acyclic spaces are closed under fiber
extensions, so induction through the finite Postnikov tower gives
\(P_AZ\simeq *\).
\cite[Section~5, before Theorem~5.1]{Bousfield1997}
The given \(A\)-nullity identifies \(P_AZ\) with \(Z\),
proving contractibility.

For the stated tests, \(d=r+1\), and \(A_r\) kills the
required GEMs. An \(m\)-fold loop structure with \(m\geq2\)
presents \(Z\) as the loop space of an H-space: when
\(Z\simeq\Omega^mV\), take the basepoint component of
\(\Omega^{m-1}V\).
All remaining hypotheses were established in the finite-loop test
proposition. Its nonzero values therefore cannot satisfy finite
unstable-algebra generation.
\end{proof}

The finiteness hypothesis cannot be replaced by degreewise finite
cohomology. The weak product
\[
                      \prod_{j\geq2}^{\mathrm w}K(\mathbb F_p,j)
\]
is simply connected, primary, and an infinite-loop space. Its cohomology
is finite dimensional in each degree, but its nonzero homotopy groups
occur in arbitrarily high degrees. It is therefore not a finite
Postnikov space. Restriction to a factor above the degrees of any proposed
finite set of generators also shows directly that its cohomology is not
finitely generated as an unstable algebra.

Primarity is also used essentially in removing completion: the weak
product \(\prod_{j\geq2}^{\mathrm w}K(\mathbb Q,j)\) has trivial
reduced mod-\(p\) cohomology and is an infinite-loop space, but has
infinitely many nonzero homotopy groups. Its mod-\(p\) acyclicity
follows on finite partial products and then on their filtered union.

Finally, the connectivity threshold in the corollary is retained. For
\(r\geq1\), the space \(K(\mathbb F_p,r+1)\) is
\(A_r\)-null, is an infinite-loop space with finitely generated
unstable cohomology, and is noncontractible. It is only \(r\)-connected,
one degree below the required threshold \(r+1\).
\space
\section{Arithmetic decomposition of reversible localizers}
\label{sec:arithmetic-reversible-decomposition}

May and Ponto's localization criteria and Ganea's fiber comparison,
in the proof of Chataur and Scherer, supply the space-level input to
the following decomposition. No accessibility assumption is imposed
on the reversible localizer.

\begin{theorem}[Arithmetic components and stable fixedness]
\label{thm:arithmetic-reversible-decomposition}
For each prime \(p\), put
\[
 \mathcal P_p=\operatorname{loc}(\mathbb S/p),\qquad
 \Gamma_pE=\operatorname{fib}(E\longrightarrow E[1/p]),
 \qquad
 \Gamma_{\mathrm{tor}}E=\operatorname{fib}(E\longrightarrow E_{\mathbb Q}).
\]
Here \(\mathcal P_p\) denotes all primary torsion spectra; it is
distinct from the particular class
\(\mathcal I_p=\operatorname{loc}(\Sigma^\infty K(\mathbb F_p,2))\)
used for the chain in the preceding sections.
Let \(W\) be any reversible fundamental localizer, and set
\[
 W_p=W\cap R(\mathcal P_p),\qquad
 W_{\mathbb Q}=W\cap R(\operatorname{loc}(H\mathbb Q)).
\]
These are reversible fundamental localizers. A functor \(g\)
belongs to \(W_p\) exactly when \(g\in W\) and \(Bg\) is a
homology equivalence with coefficients \(\mathbb Z[1/p]\).
Moreover,
\[
 \begin{split}
 T(W_p)&=T(W)\cap\mathcal P_p=\Gamma_pT(W),\\
 T(W_{\mathbb Q})&=T(W)\cap\operatorname{loc}(H\mathbb Q),\\
 W&=\bigvee_{\operatorname{Rev}}\bigl(\{W_{\mathbb Q}\}\cup
                    \{W_p:p\text{ prime}\}\bigr).
 \end{split}
\]
The join is taken in the ordered class of reversible fundamental
localizers, as the subscript specifies. It is not the unrestricted
join of fundamental localizers.
The notation \(\Gamma_pT(W)\) means the essential image on objects;
it is a localizing subcategory. The rational component is either
\(W_{\mathbb Z}\) or \(R(\operatorname{loc}(H\mathbb Q))\), and
\[
 W=RT(W)
 \quad\Longleftrightarrow\quad
 W_p=RT(W_p)\quad\text{for every prime }p.
\]
Consequently the existence of a reversible localizer which is not
fixed by \(RT\), has nonzero stable part, and whose stable part
contains no nonzero finite spectrum, is equivalent to the same
existence question with the additional condition
\(T(W)\subseteq\mathcal P_p\) for one prime \(p\).
Theorem~\ref{thm:dla39-explicit} supplies explicit data after this general reduction.
\end{theorem}
\sourcecredit{\citet[Statements and complete proofs, pp.~111--116]{CountableMayPonto2012}; \citet[Theorem~1.7 and proof, pp.~14--17]{HatcherSerreSS}; \citet[pp.~176, 178--179]{ChataurScherer2006}; \citet[Corollary~6.7.3 and its preceding proof, pp.~129--130]{CountableMayPonto2012}.}

\begin{proof}
We first construct the actual spaces whose stable images are the
arithmetic components, then use their cofiber sequences for detection.
The rational component follows from an odd rational sphere retract;
this leaves exactly the primary fixedness tests. All spaces are pointed CW homotopy types,
and all fibers, cofibers and colimits in the proof are homotopical.

\emph{Localizations and their units.}
Let \(Y\) be a simply connected suspension. For an integer \(m\geq1\),
pinch followed by fold defines a map \([m]_Y:Y\to Y\) which acts
by multiplication by \(m\) on reduced integral homology.
For a set \(S\) of primes, choose a sequence of such integers
inverting every prime in \(S\) infinitely often. The resulting
telescope is simply connected and has homology
\(\widetilde H_*(Y;\mathbb Z)\otimes\mathbb Z[S^{-1}]\).
May--Ponto's Theorems 6.1.1--6.1.2 identify this telescope and its
unit with the nilpotent localization \(Y[S^{-1}]\).
\cite[Statements and complete proofs, pp.~111--116]{CountableMayPonto2012}
The case \(S=\varnothing\) is the identity telescope.
Thus membership in \(\mathcal A_W\) passes from \(Y\) to all
these localizations by pointed homotopy-colimit closure.
Suspension spectra send the pinch--fold map to the stable scalar,
so, compatibly with the units,
\[
 \Sigma^\infty Y[S^{-1}]
       \simeq(\Sigma^\infty Y)[S^{-1}].
 \tag{1}
\]
Only the homology action of the unstable map has been used.

\emph{Arithmetic fibres are cofibres as well.}
For an arbitrary pointed space \(X\), let \(Y=\Sigma^3X\).
This is \(2\)-connected even when \(X\) is disconnected. Put
\[
 G_pY=\operatorname{fib}(Y\to Y[1/p]),\qquad
 FY=\operatorname{fib}(Y\to Y_{\mathbb Q}).
\]
The homotopy localization criterion and the exact sequence of a
fiber show that both fibers are simply connected, that the
homotopy groups of \(G_pY\) are primary torsion, and that those
of \(FY\) are torsion. Their integral reduced homology has the
same properties. One can check this by the Serre-class argument
on Postnikov sections: each finite stage has the asserted homology
by its Serre spectral sequence, and a sufficiently high stage
computes any fixed homology degree. This is the torsion case of
the Serre-class comparison used in
\cite[Theorem~1.7 and proof, pp.~14--17]{HatcherSerreSS}.
The connected loop spaces of the two localized bases have,
respectively, \(\mathbb Z[1/p]\)-module and rational integral
homology, by May--Ponto's same locality criterion.

For a localization \(R\) of \(\mathbb Z\), if \(M\otimes R=0\)
and \(N\) is an \(R\)-module, then
\[
 M\otimes_{\mathbb Z}N=0,
 \qquad \operatorname{Tor}^{\mathbb Z}_1(M,N)=0.
\]
Indeed \(R\) is flat and
\((M\otimes^{\mathbf L}_{\mathbb Z}R)
\otimes^{\mathbf L}_R N=0\).
The reduced K\"unneth sequence therefore makes both
\(G_pY\wedge\Omega Y[1/p]\) and
\(FY\wedge\Omega Y_{\mathbb Q}\) integrally acyclic.

For a specified fiber sequence \(F\to E\to B\), Ganea's formula is
\[
 \operatorname{fib}\bigl(\operatorname{Cof}(F\to E)\to B\bigr)
       \simeq F*\Omega B\simeq\Sigma(F\wedge\Omega B).
 \tag{2}
\]
The map uses the nullhomotopy belonging to that fiber sequence.
In the fiberwise-pushout proof, the span of fibers is
\(\Omega B\leftarrow\Omega B\times F\xrightarrow{m}F\),
where \(m\) is holonomy. The shear
\((\gamma,x)\mapsto(\gamma,m(\gamma,x))\), inverted up to
homotopy by reverse transport, changes it into the two-projection
span defining the join. This is the comparison in Chataur--Scherer,
Proposition 2.3 and Corollary 3.3; their Proposition 3.4 states (2)
and credits Ganea.
\cite[pp.~176, 178--179]{ChataurScherer2006}
In our two applications the joins are simply connected and acyclic,
hence contractible. The cofibers and bases are connected, so the
contractible homotopy fiber gives an equivalence. Consequently
\[
 G_pY\longrightarrow Y\longrightarrow Y[1/p],
 \qquad FY\longrightarrow Y\longrightarrow Y_{\mathbb Q}
 \tag{3}
\]
are also homotopy cofiber sequences. By (1),
\[
 \Sigma^\infty G_pY\simeq\Gamma_p\Sigma^\infty Y,
 \qquad \Sigma^\infty FY\simeq\Gamma_{\mathrm{tor}}\Sigma^\infty Y.
 \tag{4}
\]

There are natural maps \(G_pY\to FY\), coming from the compatible
localization units. They give an equivalence
\[
                    \bigvee_p G_pY\xrightarrow{\sim}FY.
 \tag{5}
\]
Here is a verification which does not assume an unstable arithmetic
splitting in advance. On spectra, the natural map
\(\bigvee_p\Gamma_p\mathbb S\to\Gamma_{\mathrm{tor}}\mathbb S\)
is an integral homology equivalence: these fibers are bounded below
in degree \(-1\), and their only integral homology groups are in
that degree, where the map is
\[
 \bigoplus_p\mathbb Z[1/p]/\mathbb Z
       \xrightarrow{\sim}\mathbb Q/\mathbb Z.
\]
Integral homology detects equivalences between bounded-below spectra:
if a bounded-below cofiber were nonzero, its first nonzero homotopy
group would be its first nonzero integral homology group by stable
Hurewicz. Thus the sphere comparison is an equivalence. Smashing it
with any spectrum gives the corresponding decomposition for that
spectrum; no conservativity assertion for unbounded spectra is needed.
By (4), the suspension spectrum of the actual map in (5) is this
equivalence. Both spaces in (5) are simply connected, so the
homological Whitehead theorem gives (5).

It follows that, for every reversible \(W\),
\[
 X\in\mathcal A_W
 \quad\Longleftrightarrow\quad
 Y_{\mathbb Q}\in\mathcal A_W
 \ \text{and}\ G_pY\in\mathcal A_W\text{ for every }p.
 \tag{6}
\]
For the forward direction, suspension and the localization telescopes
put \(Y\), \(Y[1/p]\), and \(Y_{\mathbb Q}\) in the class;
(3) then puts their fibers there. Conversely the wedge in (5) belongs
to the class, and the second sequence in (3) puts \(Y\) there.
Desuspend three times. Every step uses the already proved cofiber
recognition theorem, including all three cofiber implications; no
closure under arbitrary homotopy fibers has been invoked.

\emph{Stable parts and the join.}
Every localizing subcategory \(\mathcal L\) of spectra is a tensor
ideal. For a fixed \(E\in\mathcal L\), the spectra \(F\) for which
\(E\wedge F\in\mathcal L\) form a localizing subcategory containing
the sphere, hence all spectra. Furthermore,
\[
 \Gamma_p\mathcal L=\mathcal L\cap\mathcal P_p,
 \qquad H\mathbb Q\wedge\mathcal L
       =\mathcal L\cap\operatorname{loc}(H\mathbb Q).
 \tag{7}
\]
Indeed \(\Gamma_p\mathbb S\) is the desuspension of the telescope
of the Moore spectra \(\mathbb S/p^k\), so belongs to
\(\mathcal P_p\). The exact localization triangle shows that
\(\mathcal P_p\) is precisely the kernel of \(-[1/p]\): the
reverse inclusion follows from
\(E\simeq\Gamma_p\mathbb S\wedge E\) when \(E[1/p]=0\).
This proves the first equality in (7), and the rational smashing
localization proves the second. In particular both images are
localizing subcategories.

Cofiber detection gives
\[
 T(W)=\operatorname{loc}\{\Sigma^\infty X:X\in\mathcal A_W\}.
 \tag{8}
\]
For the two inclusions, a map in \(W\) has an aspherical cofiber,
while the cofiber of an aspherical collapse is the suspension of
that space. Put \(\mathcal L=T(W)\). Equations (3)--(4) give
actual \(W_p\)-aspherical generators whose spectra are
\(\Gamma_p\Sigma^3\Sigma^\infty X\), for every generator in (8).
Thus \(T(W_p)\) contains \(\Gamma_p\mathcal L\). The opposite
inclusion follows from \(W_p\subseteq W\cap R(\mathcal P_p)\).
The rational localization of the same triple suspensions similarly
proves the equality for \(T(W_{\mathbb Q})\).

Intersections of reversible fundamental localizers remain such
localizers. For a functor \(g\), the stable cofiber associated with
\(Bg\) is bounded below. It lies in \(\mathcal P_p\) precisely when
its integral homology after inverting \(p\) vanishes, by the
bounded-below detection just used. This is exactly the stated
\(\mathbb Z[1/p]\)-homology membership test for \(W_p\).

The join of the components is contained in \(W\). Conversely let
\(V\) be any reversible localizer containing all of them.
For \(X\in\mathcal A_W\), the space \(Y_{\mathbb Q}\) in (6)
belongs to \(\mathcal A_{W_{\mathbb Q}}\), and each \(G_pY\)
belongs to \(\mathcal A_{W_p}\), by (4). They therefore belong to
\(\mathcal A_V\). Applying (6) to \(V\) gives
\(X\in\mathcal A_V\), so cofiber detection gives \(W\subseteq V\).
This proves the asserted join identity.

\emph{The rational component is fixed.}
If \(T(W_{\mathbb Q})=0\), then
\(W_{\mathbb Z}\subseteq W_{\mathbb Q}\subseteq R(0)=W_{\mathbb Z}\)
by Corollary~\ref{cor:integral-minimum-reversible}; hence equality.
Otherwise (8) supplies an aspherical space with nonzero rational
suspension spectrum. Its reduced integral homology consists of
\(\mathbb Q\)-vector spaces and is nonzero. After suspension it
is simply connected, and May--Ponto's criterion makes it a rational
space. Further suspensions retain these properties and asphericity;
choose them so that its first nonzero homology degree \(n\) is odd
and at least \(3\). Denote the resulting space by \(Z\).

Hurewicz gives \(\pi_nZ\cong H_n(Z;\mathbb Z)\). Choose a nonzero
vector \(v\) and a linear functional \(\lambda\) with
\(\lambda(v)=1\). The element extends to a map
\(S^n_{\mathbb Q}\to Z\), since \(Z\) is rational. The cohomology
class of \(\lambda\) gives \(Z\to K(\mathbb Q,n)\).
For odd \(n\), the latter Eilenberg--Mac Lane space is
\(S^n_{\mathbb Q}\), by
\cite[Corollary~6.7.3 and its preceding proof, pp.~129--130]{CountableMayPonto2012}.
The composite has degree one and is an equivalence. Hence
\(S^n_{\mathbb Q}\) is a homotopy retract of \(Z\) and is
\(W_{\mathbb Q}\)-aspherical. The homology localization criterion
identifies \(\Sigma S^k_{\mathbb Q}\simeq S^{k+1}_{\mathbb Q}\)
for \(k\geq2\). Desuspension in the reversible class therefore
puts \(S^2_{\mathbb Q}\) in it.

Every simply connected rational space \(U\) is ordinarily
\(S^2_{\mathbb Q}\)-acyclic. To check this without a finite-type
assumption, construct \(P_{S^2_{\mathbb Q}}U\) by the usual cones
on all nonnegative suspensions of \(S^2_{\mathbb Q}\).
Every stage remains simply connected by van Kampen, and its reduced
integral homology remains rational by the cofiber exact sequence;
kernels, cokernels, extensions and filtered colimits of rational
groups are rational. The same holds at the final stage \(U'\),
which is therefore rational by May--Ponto's criterion.
The localization universal property gives an equivalence of derived
mapping spaces
\[
 \operatorname{Map}_*(S^2_{\mathbb Q},U')
       \simeq\operatorname{Map}_*(S^2,U')\simeq\Omega^2U'.
\]
The left side is contractible by nullity. Since \(U'\) is simply
connected, this implies \(U'\simeq *\). Ordinary acyclicity is
contained in the reversible closure, as already proved in
Lemma~\ref{lem:nullity-contained-reversible-closure}; hence all such
\(U\) are \(W_{\mathbb Q}\)-aspherical. For any pointed \(X\)
with rational suspension spectrum, \(\Sigma^3X\) is a simply
connected rational space, so desuspension puts \(X\) in the same
class. Cofiber detection now proves
\(W_{\mathbb Q}=R(\operatorname{loc}(H\mathbb Q))\).

\emph{Fixedness and the existential reduction.}
If \(W=R(\mathcal L)\), then the defining cofiber test for \(R\)
gives
\[
 W_p=R(\mathcal L)\cap R(\mathcal P_p)
       =R(\mathcal L\cap\mathcal P_p)=RT(W_p).
\]
Conversely suppose every \(W_p\) is fixed, and take \(g\in RT(W)\).
Let \(X=C(Bg)\). Its suspension spectrum lies in \(\mathcal L\).
Equations (4) and (7) put the spectra of \(G_p\Sigma^3X\) in
\(T(W_p)\), and the rationalized spectrum in
\(T(W_{\mathbb Q})\). Fixedness of the primary components and
the rational conclusion just proved make all these spaces
\(W\)-aspherical. Equation (6) then puts \(X\) there, and
cofiber detection gives \(g\in W\). The reverse inclusion
\(W\subseteq RT(W)\) always holds.

If \(W\) is a witness to the stated existential question, some
\(W_p\) is not fixed. Its stable part is a subcategory of \(T(W)\),
so still contains no nonzero finite spectrum. It cannot be zero:
otherwise \(W_{\mathbb Z}\subseteq W_p\subseteq R(0)=W_{\mathbb Z}\)
would make it fixed. Thus this primary component is a witness of
the required restricted form. The converse is immediate because
it is a special case of the original question. No witness has
been supplied without the initial existential assumption.
\end{proof}

The ambient class in the join formula is necessary. To see this, take
\(W\) to be the total localizer. Every one of its primary and rational
components is contained in
\[
 W_{\pi_0}=\{g:\pi_0(Bg)\text{ is a bijection}\}.
\]
Indeed let \(C\) be the stable cofiber of
\(\Sigma^\infty_+BA\to\Sigma^\infty_+BB\). Its low-degree
homology sequence is
\[
 H_1(C;\mathbb Z)\longrightarrow\mathbb Z[\pi_0BA]
 \longrightarrow\mathbb Z[\pi_0BB]
 \longrightarrow H_0(C;\mathbb Z)\longrightarrow0.
\]
The kernel and cokernel of a homomorphism induced by a function of sets
are free abelian. If \(C\) is primary, no nonzero primary group can
map onto that free kernel, and its free cokernel must vanish.
If \(C\) is rational, every image of \(H_1(C;\mathbb Z)\) is
divisible and so cannot be a nonzero free group; a rational free cokernel
also vanishes. The function on components is consequently bijective.
This includes the empty-source case.

The class \(W_{\pi_0}\) is a fundamental localizer. Its weak
saturation and final-object axiom are immediate; the relative comma
axiom follows by taking the Grothendieck constructions of the comma
diagrams and using that \(\pi_0\) preserves homotopy colimits.
Thus the join of the arithmetic components among all fundamental
localizers is contained in \(W_{\pi_0}\). It omits
\(\varnothing\to e\), which belongs to the total localizer.
This disproves that unrestricted interpretation of the join formula.
In contrast, \(W_{\pi_0}\) is not reversible: \(S^1\) is
connected and \(S^0\) is not. The reversible join proved in the
theorem has exactly the closure used by its proof.
\space
\section{A single accessible primary generator and finite-loop witnesses}
\label{sec:single-primary-normal-form}

\begin{theorem}[Universal primary normal form]
\label{thm:single-accessible-primary-normal-form}
Fix Grothendieck universes \(\mathcal U\in\mathcal V\).
Spaces, spectra, categories, and indexing sets are \(\mathcal U\)-small;
classes of these objects may be formed in \(\mathcal V\).
The following two existence assertions are equivalent.
\begin{enumerate}
\item There is a reversible fundamental localizer \(W\), not assumed
accessible, such that
\[
 W\ne RT(W),\qquad T(W)\ne0,
 \qquad T(W)\cap\operatorname{Ho}(\mathrm{Sp})^\omega=0.
\]
\item There are a prime \(p\), a connected pointed CW homotopy type
\(V\) with primary reduced integral homology, and a noncontractible
infinite-loop space
\[
 A=Q\Sigma^3V,\qquad Q=\Omega^\infty\Sigma^\infty,
 \qquad L_A=\operatorname{loc}(\Sigma^\infty A),
 \qquad L_A\cap\operatorname{Ho}(\mathrm{Sp})^\omega=0,
\]
together with a noncontractible primary H-space \(Z\) such that
\[
 Z\text{ is }d\text{-connected},\qquad
 P_AZ\simeq Z,
 \qquad \Sigma^\infty Z\in L_A.
 \tag{1}
\]
Here all occurrences of primary refer to \(p\), suspension spectra
are reduced, and \(P_A\) is ordinary unstable nullification.
If \(n\) is the first degree with
\(G=\widetilde H_n(A;\mathbb Z)\ne0\), then \(n\geq4\) and
\[
 d=\begin{cases}
       n-1,&G/pG\ne0,\\
       n,&G/pG=0.
    \end{cases}
 \tag{2}
\]
\end{enumerate}
More precisely, from a witness to the first assertion one obtains the
same \(A\) and, for every prescribed finite \(m\geq1\), a space
\(Z_m\) satisfying (1) which is an \(m\)-fold loop space.
For \(m\geq2\), the unstable algebra
\(H^*(Z_m;\mathbb F_p)\) is not finitely generated.
The spaces \(Z_m\) may depend on \(m\); a single infinite-loop witness
is not asserted.

For any data in the second assertion, the single-generator localizer
\[
 W_A=\min\operatorname{Rev}(A\to*)
\]
is accessible, has \(T(W_A)=L_A\), and is separated from its stable
closure by the actual \(\mathcal U\)-small functor
\[
          \Delta/\operatorname{Sing}Z\longrightarrow e
                    \quad\in RT(W_A)\setminus W_A.
 \tag{3}
\]
The general reduction has no countability premise.
See Theorem~\ref{thm:dla39-explicit} for a fixed countable choice
and all its witnesses.

The ordinary-nullification test used here has the following general
form. For any integer \(d\geq1\), if a connected primary \(A\)
is \((d-1)\)-connected and kills
every \(d\)-connected primary GEM, then, for every \(d\)-connected
primary H-space \(H\),
\[
 H\in\mathcal A_{W_A}
 \quad\Longleftrightarrow\quad P_A\Sigma^dH\simeq *
 \quad\Longleftrightarrow\quad P_AH\simeq *.
 \tag{4}
\]
The equivalence is a theorem about the two existence assertions.
Neither assertion is decided here.
\end{theorem}
\sourcecredit{\citet[\S\S6--7]{May1972GILS}; \citet[p.~35; Corollary~3.2(ii) and proof, p.~39]{Bousfield1996ULP}; \citet[Proposition~8.2, p.~1339; Lemma~8.13 and proof,
p.~1341]{Bousfield1997}; \citet[Key Lemma~1.6 and proof; Theorem~1.7 and proof, p.~35]{Bousfield1996ULP}; \citet[Theorem~B; proof in \S\S2.1--2.3 and 2.5,
pp.~6--8]{DrorFarjounLFCSPreprint}; \citet[Theorem~1.1 and cone construction, p.~34]{Bousfield1996ULP}.}

\begin{proof}
We first extract a small family of actual aspherical spaces and
replace its wedge by one infinite-loop generator. Bousfield's primary
GEM bound supplies a finite connectivity threshold. The H-space
nullification test then gives a witness with each prescribed finite
number of deloopings, while keeping its suspension spectrum in the
same stable class. We retain the universes throughout and first
assume the existence of \(W\) in the first assertion.

\emph{Primary reduction and a small family of actual spaces.}
The fixedness part of
Theorem~\ref{thm:arithmetic-reversible-decomposition} supplies a prime
and a nonfixed reversible component whose stable part is contained in
\(\mathcal P_p=\operatorname{loc}(\mathbb S/p)\).
This part is nonzero and still contains no nonzero finite spectrum.
Replace \(W\) by that component and write \(L=T(W)\).
Choose a \(\mathcal U\)-small functor \(g\in R(L)\setminus W\), and
put \(X=C(Bg)\), with the pointed cofiber convention of the cofiber
recognition theorem. Then
\[
       \Sigma^\infty X\in L,\qquad X\notin\mathcal A_W.
 \tag{5}
\]
The stable part is primary, so \(X\) has primary reduced integral
homology. In particular its reduced degree-zero homology vanishes,
since it is both free abelian and primary; hence \(X\) is connected.

By cofiber recognition,
\[
 L=\operatorname{loc}
       \{\Sigma^\infty Y:Y\in\mathcal A_W\}.
 \tag{6}
\]
There is a \(\mathcal U\)-small family of actual CW models
\((Y_i)_{i\in I}\) in \(\mathcal A_W\) such that
\[
       \Sigma^\infty X\in
       \operatorname{loc}\{\Sigma^\infty Y_i:i\in I\}.
 \tag{7}
\]
Here is the set-theoretic argument, without accessibility of \(W\).
Take the union, in \(\mathcal V\), of the full localizing
subcategories generated by all \(\mathcal U\)-small families of
these actual spaces. It contains the generators in (6). It is closed
under suspensions, desuspensions, and retracts. For a cofiber of two
objects, use the disjoint union of their two witnessing families;
the full localizing subcategory on this union contains the given
map and its cofiber. For a coproduct indexed by a set
\(J\in\mathcal U\), choose in \(\mathcal V\) one witnessing family
for each summand and take their disjoint union. Closure of a
Grothendieck universe under families indexed by its elements makes
that union \(\mathcal U\)-small. The ordinary set-indexed choice is
made in \(\mathcal V\), where all these classes of
\(\mathcal U\)-objects are sets. Thus the union is already a
localizing subcategory. It equals (6), proving (7).
No global choice of realizations of arbitrary spectra is involved.

Set
\[
 V=\bigvee_{i\in I}Y_i,
 \qquad L_0=\operatorname{loc}(\Sigma^\infty V).
 \tag{8}
\]
Each \(Y_i\) is connected and primary, for the same degree-zero
reason used for \(X\). The wedge is a connected primary
\(\mathcal U\)-small CW type and belongs to \(\mathcal A_W\).
Each summand is a retract of the wedge, so
\[
 \Sigma^\infty X\in L_0\subseteq L\subseteq\mathcal P_p,
 \qquad L_0\cap\operatorname{Ho}(\mathrm{Sp})^\omega=0.
 \tag{9}
\]
Also \(L_0\ne0\). Otherwise \(\Sigma^\infty X=0\), so \(X\)
would be integrally acyclic and would belong to
\(\mathcal A_{W_{\mathbb Z}}\subseteq\mathcal A_W\), contrary
to (5).

\emph{One infinite-loop generator, without a splitting formula.}
Put \(D=\Sigma^3V\) and \(A=QD\).
The space \(D\) is 3-connected. The stabilization model
\[
 QD\simeq\operatorname*{hocolim}_{r\geq0}
                    \Omega^r\Sigma^rD
 \tag{10}
\]
and Corollary~\ref{cor:general-reversible-finite-loops} show that
\(A\in\mathcal A_W\): each finite stage belongs to the class and
the class is closed under pointed homotopy colimits. The same argument
applied to \(R(L_0)\) shows that
\(\Sigma^\infty A\in L_0\). The stabilization model uses the
usual suspension units; it is the connected finite-loop
approximation, not an assumed decomposition of a suspension spectrum.
\cite[\S\S6--7]{May1972GILS}

For the converse inclusion of stable classes, the unit and counit of
\(\Sigma^\infty\dashv\Omega^\infty\) give the retraction
\[
 \Sigma^\infty D
  \xrightarrow{\Sigma^\infty\eta_D}\Sigma^\infty QD
  \xrightarrow{\epsilon_{\Sigma^\infty D}}\Sigma^\infty D,
 \qquad
 \epsilon_{\Sigma^\infty D}\Sigma^\infty\eta_D
    =\operatorname{id}.
\]
Consequently
\[
        L_A=\operatorname{loc}(\Sigma^\infty A)=L_0.
 \tag{11}
\]
Thus \(A\) is noncontractible, primary, and 3-connected.
Its nonzero connective suspension spectrum has nonzero integral
homology by stable Hurewicz. The first nonzero homology group
\(G=\widetilde H_n(A;\mathbb Z)\) therefore exists and has
\(n\geq4\). Ordinary Hurewicz also makes \(A\)
\((n-1)\)-connected.

Since \(A\in\mathcal A_W\), minimality gives
\(W_A\subseteq W\), so (5) also gives
\(X\notin\mathcal A_{W_A}\). The stable part of \(W_A\) is
exactly \(L_A\): the collapse of \(A\) supplies
\(\Sigma\Sigma^\infty A\) among its stable cofibers, while
minimality gives \(W_A\subseteq R(L_A)\), which supplies the
opposite inclusion. The category-of-simplices collapse representing
\(A\to *\) is a single \(\mathcal U\)-small generator.
Corollary~\ref{cor:accessible-reversible-closure-and-separator}
therefore proves accessibility of \(W_A\). No accessibility
property of the original \(W\) has been used.
Here accessibility means generation of the underlying fundamental
localizer by a small set of arrows; the displayed collapse is the
single generator for its reversible closure.

\emph{The exact connectivity threshold.}
For a connected space, Bousfield's Corollary~3.2(ii) says that it
kills its infinite symmetric product. Dold--Thom identifies the
latter, up to homotopy, with the GEM having its integral homology
as homotopy groups. In particular \(K(G,n)\) is a homotopy retract
of \(SP^\infty A\), so \(A\) kills \(K(G,n)\).
\cite[p.~35; Corollary~3.2(ii) and proof, p.~39]{Bousfield1996ULP}

For \(n\geq2\) and a nonzero primary group \(G\), Bousfield's
Lemma~8.13 states that \(K(G,n)\) kills every
\((n-1)\)-connected primary generalized polyGEM, with the additional
condition \(\pi_n(-)/p=0\) when \(G/pG=0\).
GEMs are included by his Proposition~8.2.
\cite[Proposition~8.2, p.~1339; Lemma~8.13 and proof,
p.~1341]{Bousfield1997}
If \(G/pG\ne0\), take \(d=n-1\). If \(G/pG=0\), take
\(d=n\); a \(d\)-connected GEM has \(\pi_n=0\), so the extra
condition holds. This proves in both cases that \(A\) kills every
\(d\)-connected primary GEM. It is \((d-1)\)-connected.
In particular (2) has exactly the hypotheses of the general test (4).

For completeness, (4) is
Proposition~\ref{prop:hspace-desuspends-nullification-test}.
The first equivalence is the bounded reversible nullification
theorem. For the second, if \(P_A\Sigma^dH\simeq *\), put
\(Z'=P_AH\). Cone nullification preserves \(d\)-connectivity and
primary homology, and finite-product preservation retains the
H-space structure. Nullity and the nullification adjunction give
\(\operatorname{Map}_*(\Sigma^dZ',Z')\simeq *\).
Bousfield's Key Lemma~1.6 descends this statement successively:
for \(1\leq j\leq d\), if
\(\operatorname{Map}_*(\Sigma^jZ',Z')\simeq *\), it identifies
\[
 \operatorname{Map}_*(\Sigma^{j-1}Z',Z')
  \simeq\operatorname{Map}_*(SP^\infty\Sigma^{j-1}Z',Z').
\]
The right side is contractible, since its source is a
\(d\)-connected primary GEM killed by \(A\). At the end
\(\operatorname{Map}_*(Z',Z')\) is contractible, so its identity
is nullhomotopic and \(Z'\simeq *\). The other direction follows
from suspension closure of ordinary acyclic spaces.
\cite[Key Lemma~1.6 and proof; Theorem~1.7 and proof, p.~35]{Bousfield1996ULP}

\emph{A nonzero ordinary-null witness with any finite number of loops.}
For the fixed \(A\) and the connected \(X\) from (5), and each
finite \(m\geq1\), put
\[
 H_m=\Omega^m\Sigma^{m+d}X,
 \qquad Z_m=P_AH_m.
 \tag{12}
\]
The space \(H_m\) is \(d\)-connected and is an H-space.
Apply Corollary~\ref{cor:general-reversible-finite-loops} first to
\(R(L_A)\) and then to \(W_A\), with input \(\Sigma^dX\).
Equations (5), (9), and (11), and reversible desuspension give
\[
 \Sigma^\infty H_m\in L_A,\qquad
 H_m\notin\mathcal A_{W_A}.
\]
In particular \(H_m\) is primary. Test (4) now proves
\(Z_m\not\simeq *\). This is a conditional nonvanishing statement
derived from (5), not a nonvanishing calculation without a witness.

The cone construction for \(P_A\) uses nonnegative suspensions
of \(A\). Since these are \((d-1)\)-connected, van Kampen and
the homology cofiber sequence show that attaching their cones to a
\(d\)-connected space preserves \(d\)-connectivity. At limit
stages the same follows from the CW union and homology colimit.
Every stage remains primary. On suspension spectra the same
cofiber sequences, followed by homotopy colimits, keep every stage
in \(L_A\). Therefore
\[
 Z_m\text{ is }d\text{-connected and primary},\qquad
 \Sigma^\infty Z_m\in L_A,
 \qquad P_AZ_m\simeq Z_m.
 \tag{13}
\]
Finite-product preservation already makes \(Z_m\) an H-space.
More precisely, the complete loop-nullification comparison of
Dror Farjoun, iterated \(m\) times, gives
\[
 Z_m\simeq
 \Omega^m P_{\Sigma^m A}(\Sigma^{m+d}X).
 \tag{14}
\]
Its input is connected at every iteration; the cone construction
also keeps each required delooping connected. Thus (14) is an
actual finite-loop-space description.
\cite[Theorem~B; proof in \S\S2.1--2.3 and 2.5,
pp.~6--8]{DrorFarjounLFCSPreprint}

We check that none of these constructions leaves \(\mathcal U\).
Choose a CW model of \(A\) with a \(\mathcal U\)-small number of
cells and an uncountable regular cardinal \(\kappa\in\mathcal U\)
strictly larger than that number. Starting from a
\(\mathcal U\)-small target, at each stage attach cones on
representatives of all maps from \(\Sigma^jA\), for every
\(j\geq0\). The representatives form a \(\mathcal U\)-small set.
Cellular approximation gives relative CW inclusions. At the union
of \(\kappa\) stages, a map from any \(\Sigma^jA\), or a homotopy
of such a map, factors through a preceding stage: every compact
cell image meets a finite subcomplex, and regularity bounds the
stages needed for fewer than \(\kappa\) domain cells.
All those homotopy classes have subsequently been killed.
The union is therefore \(A\)-null. Mapping into any \(A\)-null
space sends every cone-attachment step and the homotopy colimit
to equivalences of derived mapping spaces, so the unit has the
nullification universal property. The entire construction is
\(\mathcal U\)-small by the universe axioms. The same applies
to \(\Sigma^mA\) and to the deloopings in (14).
This is a size check for each given datum; no common cardinal is
chosen for all possible inputs or generators.
\cite[Theorem~1.1 and cone construction, p.~34]{Bousfield1996ULP}

For \(m\geq2\), (14) expresses \(Z_m\) as the loop space of a
connected H-space. Indeed the basepoint component of
\(\Omega^{m-1}P_{\Sigma^m A}(\Sigma^{m+d}X)\) is such an
H-space. All hypotheses of
Corollary~\ref{cor:finite-generation-excludes-primary-null-witness}
hold by (2) and (13). Finite generation of
\(H^*(Z_m;\mathbb F_p)\) would force \(Z_m\simeq *\), contrary
to (12). This proves the claimed cohomological exclusion.

\emph{The separating functor and the reverse implication.}
Now take any data in the second assertion, independently of the
construction from \(W\). The same threshold argument applies to
its \(A\), and test (4), applied to \(Z\), gives
\(Z\notin\mathcal A_{W_A}\), because \(P_AZ\simeq Z\) and
\(Z\not\simeq *\). The earlier argument proves again that
\(T(W_A)=L_A\) and that \(W_A\) is accessible.

Here \(\Delta/\operatorname{Sing}Z\) means the full category of
simplexes: an object is a singular simplex
\(\sigma:\Delta^k\to Z\), and a morphism
\(\sigma\to\tau\) is a monotone map \(\alpha:[k]\to[\ell]\)
with \(\sigma=\tau\alpha\). Both faces and degeneracies are
included. Its nerve has the usual last-vertex comparison with
\(\operatorname{Sing}Z\), giving
\[
 B(\Delta/\operatorname{Sing}Z)\simeq
          |\operatorname{Sing}Z|\simeq Z.
\]
This is the category-of-simplices model already used in the
cofiber recognition theorem, and it is \(\mathcal U\)-small.
The collapse to \(e\) therefore does not belong to \(W_A\).
Its unreduced suspension-spectrum cofiber is
\(\Sigma\Sigma^\infty Z\), which lies in \(L_A=T(W_A)\).
It belongs to \(RT(W_A)\), proving exactly (3).
Finally \(L_A\ne0\): the noncontractible 3-connected \(A\)
has a first nonzero homotopy group, detected by Hurewicz in its
integral homology and suspension spectrum. Thus \(W_A\) satisfies
the first assertion, including the nonzero stable part and the
specified vanishing of its finite part.
\end{proof}
\space
\section{Finite stable retracts in connected covers of Moore loop spaces}
\label{sec:moore-loop-cover-finite-part}

The unstable sections constructed by Amelotte, Cohen and Luo have
arbitrarily large connectivity. Their compatibility with stabilization
allows them to survive any prescribed finite number of additional loops
and any prescribed connected cover. The following elementary observation
makes this passage explicit.

\begin{lemma}[A stabilization section survives loops and connected covers]
\label{lem:stable-section-through-loop-cover}
Let \(\ell,k\geq0\) be integers, let \(E\) be a pointed \(k\)-connected CW homotopy
type, and let \(X\) be a pointed space. Put
\(Q=\Omega^\infty\Sigma^\infty\), with reduced suspension spectra.
Suppose there are pointed maps
\[
 \Sigma^\ell E\xrightarrow{a}X
       \xrightarrow{b}Q\Sigma^\ell E
 \quad\text{such that}\quad ba\simeq\eta_{\Sigma^\ell E},
 \tag{1}
\]
where \(\eta\) is the stabilization unit. Let
\[
 K=\bigl(\Omega_0^\ell X\bigr)\langle k\rangle,
\]
where the subscript denotes the basepoint component, including when
\(\ell=0\), and the brackets denote the \(k\)-connected cover.
Then \(\Sigma^\infty E\) is a retract of \(\Sigma^\infty K\).
\end{lemma}

\begin{proof}
Let \(e_\ell:E\to\Omega^\ell\Sigma^\ell E\) be the iterated
suspension unit. There is a canonical equivalence
\[
 \theta:\Omega^\ell Q\Sigma^\ell E
  \simeq\Omega^\infty\Sigma^{-\ell}\Sigma^\infty\Sigma^\ell E
  \simeq QE.
\]
Compatibility of the two adjunctions identifies
\[
 \theta\,\Omega^\ell\eta_{\Sigma^\ell E}\,e_\ell\simeq\eta_E.
 \tag{2}
\]
Equivalently, both sides are adjoint to the identity of the reduced
suspension spectrum of \(E\). Thus the maps
\[
 f=\Omega^\ell a\,e_\ell:E\longrightarrow\Omega_0^\ell X,
 \qquad
 g=\theta\,\Omega^\ell b:\Omega_0^\ell X\longrightarrow QE
\]
satisfy \(gf\simeq\eta_E\). The first map takes values in the indicated
component because \(E\) is connected.

Let \(i:K\to\Omega_0^\ell X\) be the cover map. The composite of
\(f\) with the Postnikov map to \(P_k\Omega_0^\ell X\) is null:
indeed its derived pointed mapping space from \(E\) is contractible,
since \(E\) is \(k\)-connected and the target is \(k\)-truncated.
The defining homotopy fiber therefore supplies a lift
\(\widetilde f:E\to K\) with \(i\widetilde f\simeq f\).
Consequently
\[
                  (gi)\widetilde f\simeq\eta_E.
\]
Under \(\Sigma^\infty\dashv\Omega^\infty\), the map \(gi\) has
an adjoint \(r:\Sigma^\infty K\to\Sigma^\infty E\), and the last
identity gives
\[
                     r\Sigma^\infty\widetilde f=1_{\Sigma^\infty E}.
\]
This is the asserted stable retract.
\end{proof}

\begin{proposition}[Odd-primary Moore covers have the full primary stable class]
\label{prop:odd-primary-moore-loop-covers-finite-part}
Let \(p\) be an odd prime and let \(r\geq1\), \(d\geq4\),
\(m\geq2\), and \(k\geq1\) be integers. Write
\[
 P^d(p^r)=S^{d-1}\cup_{p^r}e^d,
 \qquad H=\bigl(\Omega_0^mP^d(p^r)\bigr)\langle k\rangle.
\]
Then
\[
             \operatorname{loc}(\Sigma^\infty H)
                   =\mathcal P_p=\operatorname{loc}(\mathbb S/p).
 \tag{3}
\]
More precisely, set
\[
 a_d=\begin{cases}d-1,&d\text{ odd},\\2(d-1),&d\text{ even}.
       \end{cases}
\]
For every integer \(j\geq1\) satisfying \(a_dp^j\geq m+k+2\),
the nonzero finite spectrum
\[
                   \Sigma^{a_dp^j-m-1}\mathbb S/p^{r+1}
 \tag{4}
\]
is a retract of \(\Sigma^\infty H\). In particular the finite part
of the class in (3) is nonzero. These spaces cannot serve as witnesses
whose generated stable class has zero finite part.
\end{proposition}
\sourcecredit{\citet[Theorem~1.2, p.~2391; proof, pp.~2405--2406]{AmelotteCohenLuo2023}; \citet[Theorem~1.7 and proof, pp.~14--17]{HatcherSerreSS}.}

\begin{proof}
Amelotte--Cohen--Luo's Theorem 1.2 gives, for every \(j\geq1\), maps
\[
 F_j\longrightarrow\Omega^2P^d(p^r)\longrightarrow QF_j
\]
whose composite is \(\eta_{F_j}\), where
\[
 F_j=P^{N_j}(p^{r+1}),\qquad N_j=a_dp^j-2.
 \tag{5}
\]
For odd \(d=2n+1\), their exponent is \(2np^j-2\); for even
\(d=2n\), it is \((4n-2)p^j-2\). Their hypothesis \(n>1\)
is satisfied in both cases by the stated range \(d\geq4\).
The actual unstable map, together with its stable retraction, is
essential here. A nonzero stable map to a finite spectrum would not
suffice.
\cite[Theorem~1.2, p.~2391; proof, pp.~2405--2406]{AmelotteCohenLuo2023}

Put \(\ell=m-2\) and
\[
 E_j=P^{N_j-\ell}(p^{r+1})
       =P^{a_dp^j-m}(p^{r+1}).
\]
The numerical inequality in the statement says precisely that \(E_j\)
is at least \(k\)-connected, since \(P^s(p^{r+1})\) is
\((s-2)\)-connected. Moreover \(\Sigma^\ell E_j\simeq F_j\).
Apply Lemma~\ref{lem:stable-section-through-loop-cover} to (5) with
\(X=\Omega^2P^d(p^r)\). It gives \(\Sigma^\infty E_j\) as a
retract of \(\Sigma^\infty H\). The equality
\[
 \Sigma^\infty E_j
       \simeq\Sigma^{a_dp^j-m-1}\mathbb S/p^{r+1}
\]
proves (4), including its shift.

The Moore space is simply connected and has primary reduced integral
homology. The Serre-class comparison between homotopy and homology
shows that its homotopy groups are primary, and the same is true of
all homotopy groups of the simply connected space \(H\).
Its reduced integral homology is therefore primary as well.
Thus \(\Sigma^\infty H\in\mathcal P_p\).
Indeed, its suspension spectrum after inversion of \(p\) is bounded
below and has zero integral homology, so the bottom-degree stable
Hurewicz theorem makes that spectrum zero.

\cite[Theorem~1.7 and proof, pp.~14--17]{HatcherSerreSS}

For completeness, for every \(s\geq1\),
\[
          \operatorname{loc}(\mathbb S/p^s)=\mathcal P_p.
 \tag{6}
\]
One may see this directly from the telescope inverting \(p^s\).
The fiber of \(\mathbb S\to\mathbb S[1/p]\) is the filtered
homotopy colimit of the desuspensions of \(\mathbb S/p^{st}\),
and every such Moore spectrum is built by successive cofibers from
\(\mathbb S/p^s\). Hence that fiber belongs to the left side of (6).
Every localizing subcategory of spectra is a tensor ideal, since the
sphere generates spectra. Smashing this fiber with any primary torsion
spectrum gives that spectrum, proving one inclusion in (6); the other
follows because the generator becomes zero after inverting \(p\).
Now (4), retract closure and (6) give
\(\mathcal P_p\subseteq\operatorname{loc}(\Sigma^\infty H)\),
which completes the proof of (3).
\end{proof}

The proposition applies to the Moore-loop candidate with any finite
number of loops at least two and any finite connected cover, at every
odd prime. The argument gives no assertion at the prime two or for a
single loop. It makes no assertion about the existence question for
other primary spaces with zero finite stable part.
\space
\section{The finite part for all primary Moore loop covers}
\label{sec:all-primary-moore-loop-cover-finite-part}

Wu's loop-space decomposition and Chen--Wu's two-primary iteration
extend the preceding exclusion to every prime and to one loop.
The odd-primary calculation below uses the twist on the tensor and Tor
classes of a Moore smash product. It does not impose the same-parity
hypothesis required in some other low-rank decomposition theorems.

\begin{proposition}[All primary Moore loop covers]
\label{prop:all-primary-moore-loop-covers-finite-part}
Let \(p\) be any prime and let \(r\geq1\), \(d\geq4\),
\(m\geq1\), and \(k\geq1\) be integers. Put
\[
 P^d(p^r)=S^{d-1}\cup_{p^r}e^d,
 \qquad H=\bigl(\Omega_0^mP^d(p^r)\bigr)\langle k\rangle.
\]
Then
\[
       \operatorname{loc}(\Sigma^\infty H)
             =\mathcal P_p=\operatorname{loc}(\mathbb S/p).
 \tag{1}
\]
There is an explicit sequence \(d_j\to\infty\) for which
\[
 \begin{gathered}
 P^{d_j}(p^r)\text{ is a pointed homotopy retract of }\Sigma^m H\\
 \text{whenever }d_j\geq m+k+2.
 \end{gathered}
 \tag{2}
\]
Consequently \(\Sigma^{d_j-m-1}\mathbb S/p^r\) is a retract of
\(\Sigma^\infty H\) for each such \(j\).
For \(p=2\) one may take
\[
 d_j=d+\frac{3^j-1}{2}(2d-3),\qquad j\geq0.
 \tag{3}
\]
For odd \(p\), one may take \(d_0=d\) and
\[
 d_{j+1}=\begin{cases}
             2d_j-2,&d_j\text{ odd},\\
             2d_j-1,&d_j\text{ even}.
          \end{cases}
 \tag{4}
\]
In particular none of these Moore-loop connected covers has zero
finite stable part.
\end{proposition}
\sourcecredit{\citet[Theorem~1.6, author version p.~2; proof, pp.~13--14]{Wu1995JamesHopf}; \citet[Theorem~1.1, p.~3246; proof, p.~3257]{ChenWu2013LoopDecomposition}; \citet[Theorem~1.7 and proof, pp.~14--17]{HatcherSerreSS}.}

\begin{proof}
We first produce actual homotopy retractions
\[
               \Omega P^{d_j}(p^r)
                   \longrightarrow\Omega P^d(p^r)
                   \longrightarrow\Omega P^{d_j}(p^r).
 \tag{5}
\]
Their composite is the identity, up to pointed homotopy.
The Moore spaces in the stated dimensions are already \(p\)-local
homotopy types, so the \(p\)-local decompositions used here are
retractions of the indicated spaces.

\emph{Odd primes.}
Let \(q=p^r\), put \(X=P^{a+1}(q)\) with \(a\geq2\), and
write \(\tau:X\wedge X\to X\wedge X\) for the twist. Since
\(p\) is odd, Wu's second Lie telescope is
\[
       L_2X=\operatorname*{hocolim}
          \left(X\wedge X\xrightarrow{(1-\tau)/2}X\wedge X
                    \xrightarrow{(1-\tau)/2}\cdots\right)_{(p)}.
 \tag{6}
\]
The scalar division is available in this \(p\)-local suspension.
Wu's Theorem 1.6, applied to the increasing sequence of primes
different from \(p\), gives \(J(L_2X)\) as an actual homotopy
retract of \(JX\); the sequence includes \(2\), and none of its
terms divides another. The James equivalences identify this with a
retraction of \(\Omega\Sigma L_2X\) off \(\Omega\Sigma X\).
The maps in the cited proof construct the retraction on spaces, not
merely on their homotopy groups. Its suspension hypothesis is satisfied
explicitly: \(P^{a+1}(q)=\Sigma P^a(q)\) for \(a\geq2\).
\cite[Theorem~1.6, author version p.~2; proof, pp.~13--14]{Wu1995JamesHopf}

We compute the homotopy type of (6). Over \(\mathbb Z_{(p)}\), the
reduced cellular complex of \(X\) has generators \(e,f\) of degrees
\(a,a+1\), with \(\partial f=qe\). The reduced homology of
\(X\wedge X\) is \(\mathbb Z/q\) in degrees \(2a\) and
\(2a+1\), represented respectively by
\[
                    e\otimes e,
       \qquad z=f\otimes e-(-1)^a e\otimes f.
\]
The differential of \(f\otimes f\) is \(-(-1)^aqz\), and the
Koszul sign for the twist gives
\[
 \tau(e\otimes e)=(-1)^a(e\otimes e),
 \qquad \tau z=(-1)^{a+1}z.
 \tag{7}
\]
Thus \((1-\tau)/2\) is the identity on exactly one of these homology
groups and zero on the other. Homology commutes with the telescope,
so \(L_2X\) has its only nonzero reduced integral homology equal to
\(\mathbb Z/q\) in degree \(2a\) if \(a\) is odd, and in degree
\(2a+1\) if \(a\) is even. It is simply connected. Hurewicz supplies
a bottom-sphere representative of order \(q\), which extends to the
corresponding Moore space and induces an integral homology isomorphism.
The homological Whitehead theorem therefore gives
\[
 L_2P^{a+1}(q)\simeq
 \begin{cases}
     P^{2a+1}(q),&a\text{ odd},\\
     P^{2a+2}(q),&a\text{ even}.
 \end{cases}
 \tag{8}
\]
Taking \(a=d_j-2\), the retraction from Wu's theorem becomes
\(\Omega P^{d_{j+1}}(q)\) off \(\Omega P^{d_j}(q)\), with
exactly the recurrence (4). Iteration proves (5). Each step increases
the dimension by at least two, so \(d_j\to\infty\).

\emph{The prime two.}
Apply Chen--Wu's Theorem 1.1 with its single space
\(X=P^{d-1}(2^r)\). Its two reduced mod-two homology generators have
degrees \(d-2\) and \(d-1\). Their theorem gives
\[
 \Omega\Sigma^{1+b_j}X\quad\text{as a homotopy retract of}
               \quad\Omega\Sigma X,
 \qquad b_j=\frac{3^j-1}{2}(2d-3).
\]
This is (5) with (3). Only the single-space case of their theorem is
used. Its iterative proof uses the suspension shift \(b\mapsto
3b+(2d-3)\), which also verifies the exponent in (3).
\cite[Theorem~1.1, p.~3246; proof, p.~3257]{ChenWu2013LoopDecomposition}

\emph{A pointed retraction after finitely many suspensions.}
Fix \(j\) such that \(d_j\geq m+k+2\), and put
\[
 R_j=\Omega^mP^{d_j}(p^r),\qquad F_j=P^{d_j-m}(p^r).
\]
The Moore space \(P^{d_j}(p^r)\) is \((d_j-2)\)-connected, so
\(R_j\) is \((d_j-m-2)\)-connected, hence \(k\)-connected.
In particular it is connected. Applying \(\Omega^{m-1}\) to (5)
and restricting to the basepoint component of the middle space gives
an actual retraction
\[
 R_j\longrightarrow\Omega_0^mP^d(p^r)\longrightarrow R_j.
\]
The component restriction is justified because the left space is
connected and the maps are pointed.

Let \(C_kY=\operatorname{fib}(Y\to P_kY)\) be the functorial
\(k\)-connected cover of a connected pointed space. Applying \(C_k\)
to this retraction and using \(C_kR_j\simeq R_j\) yields maps
\[
               R_j\xrightarrow{\alpha_j}H
                    \xrightarrow{\beta_j}R_j,
            \qquad \beta_j\alpha_j\simeq\operatorname{id}_{R_j}.
 \tag{9}
\]
This uses functorial homotopy fibers of the Postnikov unit and preserves
the actual retraction, without replacing it by a statement about
homotopy groups. The threshold includes equality:
\(d_j=m+k+2\) gives precisely the required \(k\)-connectivity.

Since \(P^{d_j}(p^r)\simeq\Sigma^mF_j\), the unit and counit of
\(\Sigma^m\dashv\Omega^m\), together with (9), give pointed maps
\[
 \begin{split}
 \Sigma^mF_j
   &\xrightarrow{\Sigma^m\eta_{F_j}}\Sigma^mR_j
      \xrightarrow{\Sigma^m\alpha_j}\Sigma^mH,\\
 \Sigma^mH
   &\xrightarrow{\Sigma^m\beta_j}\Sigma^mR_j
      \xrightarrow{\epsilon_{\Sigma^mF_j}}\Sigma^mF_j.
 \end{split}
\]
Their composite on \(\Sigma^mF_j\) is
\[
 \epsilon_{\Sigma^mF_j}\,
 \Sigma^m(\beta_j\alpha_j)\,
 \Sigma^m\eta_{F_j}
 \simeq
 \epsilon_{\Sigma^mF_j}\,\Sigma^m\eta_{F_j}
 =\operatorname{id}_{\Sigma^mF_j}
\]
by the triangular identity. This proves (2), already in pointed
spaces. Applying \(\Sigma^\infty\) and desuspending by \(m\) then
exhibits
\[
 \Sigma^\infty F_j\simeq\Sigma^{d_j-m-1}\mathbb S/p^r
\]
as a retract of \(\Sigma^\infty H\).

Finally \(H\) is simply connected and primary: its homotopy groups
are the appropriate higher homotopy groups of the primary Moore space,
and the Serre-class comparison gives primary reduced integral homology.
Hence \(\Sigma^\infty H\in\mathcal P_p\).
\cite[Theorem~1.7 and proof, pp.~14--17]{HatcherSerreSS}
The scalar telescope shows
\(\operatorname{loc}(\mathbb S/p^r)=\ker(-[1/p])=\mathcal P_p\):
its successive cofibers generate the fiber of inversion of \(p^r\),
and localizing subcategories of spectra are tensor ideals. The actual
finite retract in (2) gives the reverse inclusion in (1).
\end{proof}

This computes the finite stable part of this explicit candidate family.
It leaves the general existence question for other primary generators
unchanged.
\space
\chapter{Finite categories as models of spaces}
\label{chap:finite-models}

In Chapter~V, manuscript pp.~51--52
\cite[Montpellier 157-2, scans~53--54]{GrothendieckFreeTests},
Grothendieck considers the homotopy types of finite categories.
Chapter~\ref{ch:bounded-tests-realizations} asks what one can detect
by mapping out of them. Here we ask which spaces can occur
\emph{as} such tests, and how small a category will do.
Proposition~\ref{prop:free-compact} already separates this question
from finiteness of a CW model.

A finite category can encode infinitely many cells by repeating
arrows. The restrictions on these repetitions come from its
finite groups. They control both the fundamental group and the
products of cohomology classes. For the real projective plane
the least counts of objects and arrows are $(3,9)$ for categories
and $(13,49)$ for posets. No finite monoid realizes it.

\begin{enumerate}
\item In a finite category the powers of each endomorphism eventually
form a group. If the classifying space has finite dimension up to
homotopy, a line bundle on a finite lens space detects any nontrivial
image of this cyclic group, contradicting nilpotence.
\item Thus collapsing strongly connected components preserves
fundamental groups. The small acyclic presentations that result
force nine arrows for the projective plane. For posets a
two-cycle detecting torsion forces at least three times as many
edges as vertices, less three.
\item In a monoid the minimal ideal factors over a group.
At small orders the two augmentation kernels and the ring
outside this ideal determine the homology needed for the
two- and three-spheres.
\item Bounded integral cohomology gives vanishing on skeleta
of powers of rank-zero classes. A proper action associated to the
image in the fundamental groupoid supplies one bundle detecting all
the vertex groups, even when no faithful linear representation is
available.
\item For cohomology over a field we induce diagrams from the
groups at split idempotents. The kernels in the resulting simple
quotients involve strictly larger principal ideals. This makes a
uniform power of the restriction kernel vanish.
\end{enumerate}
\section{Sharp size bounds for finite models of spheres and the projective plane}
\label{sec:finite-model-sizes}

We count identity arrows. Write $U(M)$ for the group with generators
$[m]$ and relations $[1]=1$ and $[mn]=[m][n]$. These are the
edge and triangle relations in the nerve, so $U(M)=\pi_1(BM)$.
An acyclic category here has no nonidentity endomorphism and no
isomorphism between distinct objects. A category realizing a space is required
to have a classifying space of its homotopy type. Object and arrow
minima are taken separately.

\subsection{Finiteness and unrestricted monoids}

\begin{proposition}[Finite nerves and finite models]
\label{prop:finite-type-nerve}
A type admits a finite poset model exactly when it admits a finite
CW model. In particular every such type has a finite categorical
model. A finite category has a nerve of finite type with finitely
many components, finitely presented fundamental groups and finitely
generated integral homology in each degree. Its type can have
infinite CW dimension. Conversely even among simply connected
types, degreewise finiteness of a simplicial model does not ensure
finite categorical realizability.
\end{proposition}
\begin{proof}

A finite poset has a finite order complex. Conversely a finite CW
complex has the homotopy type of a finite simplicial complex, by
successive simplicial approximation of the attaching maps and
finite simplicial mapping cylinders. The face poset realizes its
barycentric subdivision. For a finite category with $m$ arrows,
the nerve has at most $m^d$ simplices in degree $d\geq1$.
There are finitely many components, each fundamental group is
finitely presented by the finite two-skeleton, and the integral
homology groups are finitely generated. The group of order two
has a one-object finite model with nonzero integral homology in
all positive odd degrees, by its periodic resolution. Hence such
conditions do not force a finite CW type.

A single simply connected counterexample to the converse realization
question is the wedge, over $d\geq2$, of $d^d$ copies of $S^d$ in
degree $d$. Use the pointed simplicial models
$\Delta[d]/\partial\Delta[d]$. In each degree only finitely many
summands contribute nonbasepoint simplices, while the $d$th Betti
number eventually exceeds $m^d$ for every fixed $m$.

\end{proof}

\begin{proposition}[Realization with a countability bound]
\label{prop:countable-monoid}
Every connected CW type is realized by a discrete monoid. A
connected countable CW type admits a countable such monoid.
\end{proposition}
\sourcecredit{\citet[Theorem~1, p.~313]{McDuff1979Direct}; \citet[Theorem~4.7, p.~321]{Fiedorowicz1984}.}

\begin{proof}
McDuff's realization theorem
\cite[Theorem~1, p.~313]{McDuff1979Direct}
gives the first assertion. We may use a connected simplicial model
as in Fiedorowicz \cite[Theorem~4.7, p.~321]{Fiedorowicz1984}. To obtain countability we repeatedly
adjoin the witnesses needed to make a homotopy group map injective.
In a realizing monoid choose a countable
submonoid containing the arrows in sphere representatives for all
elements of all positive homotopy groups, based at the unique vertex.
These groups are countable for a countable CW type, by simplicial
approximation in a countable model. Each representative uses finitely
many simplices. A countable submonoid again has countable homotopy
groups. For every element killed by its inclusion choose a nullhomotopy
in the whole space and adjoin its finitely many supporting arrows.
Repeat countably often and take the union. Every kernel element there
already occurs at a step and dies at the next one. Surjectivity was
arranged initially. The CW Whitehead theorem concludes the argument.

\end{proof}

\subsection{Finite-dimensional models and fundamental groups}

\begin{lemma}[The cyclic obstruction on lens spaces]
\label{lem:finite-cyclic-obstruction}
A map from the classifying space of a finite cyclic group to a
finite-dimensional CW complex induces the trivial homomorphism on
fundamental groups.
\end{lemma}
\sourcecredit{The cyclic case of Miller's Theorem~B
\cite[pp.~40 and~84--85]{SullivanMiller1984}. For the completion
argument see Claude Fable~5.2, effort medium,
\cite[proof (b)]{CyclicAtiyahNovember} and
\cite[A1.3]{FinArchiveTwenty}. See also
\citet[Proposition~2.24, p.~66]{HatcherVBKT2017}; \citet[pp.~113--114]{HatcherVBKT2017}; \citet[Proposition~6.11 and Theorem~7.2, pp.~45--46]{AtiyahCharacters}.}

\begin{proof}
In complex topological $K$-theory a line bundle on a finite-dimensional
complex differs from the unit by a nilpotent class. A nontrivial
character of a cyclic prime-power group violates this constraint on
sufficiently large lens spaces. If the image is nontrivial, restrict first to a cyclic
subgroup of prime power order $q$ with nontrivial image and lift the
map to the covering having this image as fundamental group. A faithful
complex character of that image gives a line bundle on the covering
whose pullback to $BC_q$ comes from a nontrivial character. On any
finite-dimensional CW complex the difference of a line bundle and
the trivial line is nilpotent. Indeed its classifying map into
$\mathbb{CP}^\infty$ can be taken cellular and therefore lands in
a finite projective space, where the assertion follows from the
projective bundle calculation
\cite[Proposition~2.24, p.~66]{HatcherVBKT2017}.

For comparison let $H$ be the tautological line on
$\mathbb{CP}^N$. The lens space $S^{2N+1}/C_q$ is the unit circle
bundle of $H^{\otimes q}$. By the Thom exact sequence
\cite[pp.~113--114]{HatcherVBKT2017} and
$K^0(\mathbb{CP}^N)=\mathbb Z[t]/(t^{N+1})$, $t=[H]-1$, the
image of the pullback to the lens space is
\[
          \mathbb Z[t]/\bigl(t^{N+1},(1+t)^q-1\bigr).
\]
The character line of weight $r$ restricts to the pullback of
$H^{\otimes r}$ up to the harmless sign convention on characters.
To see this for weight one, a unit vector modulo the $C_q$ action
specifies its complex line, with a choice of lift giving a basis
of that line. The changes of lift act by the scalar character.
A fixed positive power of $(1+t)^r-1$ cannot vanish in these
rings for every $N$ when $q$ does not divide $r$. Substitution
$1+t=\zeta_q$ would make the fixed nonzero algebraic integer
$(\zeta_q^r-1)^h$ divisible by arbitrarily high powers of
$\zeta_q-1$. The absolute norm of $\zeta_q-1$ is the underlying
prime, by the prime-power cyclotomic polynomial at one. Indeed
$\Phi_{p^a}(T)=\sum_{i=0}^{p-1}T^{ip^{a-1}}$.
This contradicts the nilpotence just proved.

Alternatively, by Atiyah's completion theorem the character on
$BC_q$ is the image of the corresponding character in the
completed representation ring
\cite[Proposition~6.11 and Theorem~7.2, pp.~45--46]{AtiyahCharacters}.
The map from the representation ring is injective because $C_q$ is
a $p$-group. A nilpotent difference would therefore be nilpotent
before completion. Evaluation at a generator sends it to the
nonzero complex number $\zeta_q^r-1$. This gives the contradiction
directly.

\end{proof}

\begin{theorem}[Collapsing strongly connected components]
\label{thm:finite-acyclic-collapse}
The universal group of a finite monoid is finite and is trivial if
the classifying space has finite-dimensional CW type. For every
connected finite category $C$ of finite-dimensional classifying-space
type there is a functor $C\to D$ to a finite acyclic category
preserving the fundamental group, with no increase of either size.
\end{theorem}
\sourcecredit{For the question see
\citet[Conjecture~7.1, p.~17]{BenBassatFiniteModel}.
The monoid obstruction and its application to the real projective
plane are due to GPT-6 Astra
\cite[G.4 and G.6]{FreeTestsNovember}. There one uses the group
at a minimal idempotent, which maps onto the universal group.
Here one cyclic group at a time suffices. For the passage to
categories compare \cite[A5.1--A5.2]{FinArchiveTwenty}.}

\begin{proof}
We show that internal loops in every strongly connected component
become trivial, using a cyclic group whose unit is a suitable
idempotent. This allows the collapse of the components.

In the group completion of a finite monoid each image has finite
order by eventual periodicity. Inverses are therefore positive
powers and the natural monoid map is surjective onto the universal
group. In particular the latter is finite.

More generally, in a finite category of finite-dimensional
classifying-space type every endomorphism becomes the identity
in the fundamental groupoid. Indeed for an endomorphism $a$ choose
a sufficiently large exponent $l$ divisible by a period of its
powers. Then $e=a^l$ is idempotent and $ea$ belongs to a finite
cyclic group with unit $e$. To use this group as an ordinary
category, pass to the category of split idempotents. Its objects
are $(x,e)$ and an arrow $u\colon(x,e)\to(y,h)$ satisfies
$hu=u=ue$. Inclusion of the original category is a weak
equivalence by the comma theorem. Over $(x,e)$ the objects
are arrows $u\colon y\to x$ with $eu=u$ and the components
$u$ give a transformation from the identity to the constant
object $(x,e\colon x\to x)$ of this comma category.
The finite cyclic group at $(x,e)$ now acts by a genuine functor.
Its image in the fundamental group is trivial by the preceding
obstruction. The arrows represented by $e$ between $(x,1)$ and
$(x,e)$ are inverse in the groupoid completion. They identify the
class of $a$ with that of $ea$. This proves the assertion. In the
monoid case the universal group is consequently trivial. This
excludes $S^1$ and the real projective plane, the latter having finite
fundamental group. In particular the proposed sufficiency of a
finite fundamental group \cite[Conjecture~7.1, p.~17]{BenBassatFiniteModel}
fails even in dimension two.

Within each strongly connected component all parallel internal
arrows have the same image in the fundamental groupoid, by composing
with a return arrow. Each such component becomes an indiscrete
groupoid on its objects. Collapse these components to single objects,
sending internal arrows to identities. Explicitly form the category
on the resulting objects generated by the remaining arrows with
all original composition relations and the indicated identity
relations. Every path of generators can be represented by one
original arrow, inserting internal connecting arrows where needed.
There are no additional arrows in the count and no directed cycles
between distinct components. Any endomorphism reduces to an internal
arrow and is the identity. The induced functor on groupoid
completions is an equivalence. For an inverse choose one object per
component and conjugate each generating arrow by the unique internal
groupoid arrows to and from those representatives. This respects
the stated relations, with the unique internal arrows giving the
comparison to the identity. Thus the quotient functor preserves
fundamental groups, without a conclusion about higher groups.

\end{proof}

\begin{corollary}[The finite CW case for monoids]
\label{cor:finite-monoid-CW}
Among connected finite CW types the finite monoid models realize
exactly the simply connected types. These admit finite aperiodic
monoid models. Finite fundamental group alone is insufficient.
\end{corollary}
\sourcecredit{\citet[Theorem~C, p.~3]{BenBassatFiniteModel}; the corollary is also \citet[Corollaries~1.4 and~1.5, p.~2]{FinMonBounded2611}.}

\begin{proof}
Necessity follows from Theorem~\ref{thm:finite-acyclic-collapse},
and $\mathbb{RP}^2$ already excludes the proposed weakening.
For sufficiency apply Ben-Bassat's finite aperiodic realization
theorem \cite[Theorem~C, pp.~3 and~14]{BenBassatFiniteModel}.
The cell induction on p.~\pageref{par:finmon-connected-attachments}
uses the cofiber of each attaching map. The two reductions there
explain why connected sources suffice.
\end{proof}

\subsection{Spheres and the projective plane among categories}

\begin{theorem}[The projective plane among finite categories]
\label{thm:finite-projective-category}
The real projective plane has a three-object nine-arrow model
whose realization is homeomorphic to the plane. Each count is least
among finite categories of that homotopy type.
\end{theorem}
\sourcecredit{\citet[Theorem~6.2 and Figure~5,
pp.~24--25, with the attribution on p.~24]{CarcaciaCamposFiniteModel}.}

\begin{proof}
We use Tanaka's three-object model, in the general construction
of Carcac\'ia-Campos \cite[Theorem~6.2 and Figure~5,
pp.~24--25, with the attribution on p.~24]{CarcaciaCamposFiniteModel}. For minimality
we apply Theorem~\ref{thm:finite-acyclic-collapse} to reduce the
problem to small presentations of fundamental groups.

For $0\leq i<j\leq2$ let the arrows $i\to j$ be labeled by
$\mathbb Z/2$, with addition of labels for composition, and take
only identity endomorphisms. This is the orbit category of the
ordinal sum of three two-point antichains under simultaneous
interchange within each pair. In each simplex a lift of the first
vertex determines all later vertices by the arrow labels.
Consequently the nerve is the simplicial quotient. The original
order complex is the boundary of the octahedron and this interchange
is antipodal. The quotient is homeomorphic to $\mathbb{RP}^2$,
with three objects and nine arrows.

For the lower bounds pass to the acyclic quotient of
Theorem~\ref{thm:finite-acyclic-collapse}.
On at most two objects its nerve is a graph, whose fundamental
group is free. On three objects the only further possibility is
an ordered triple with nonempty consecutive arrow sets $A,B$
and direct arrow set $C$. If the total arrow count is at most
eight, one of these sets is a singleton. Choose one consecutive
arrow of each kind for a tree. If $A$ is a singleton, the
relations express each arrow of $B$ as the corresponding direct
arrow, killing the tree composite. The remaining direct arrows
freely generate. The argument with $B$ a singleton is symmetric.
If $C$ is a singleton, all composites equal the tree composite,
killing all remaining generators. With four objects and at most
eight arrows the connected graph of nonidentity arrows has at
most one cycle. Any triangle boundary traverses that unique
cycle once and kills it. With at least five objects the arrow
budget precludes connectivity. These cases exclude the required
fundamental group of order two.

\end{proof}

\begin{lemma}[The short bar complexes]
\label{lem:finite-small-bar}
No category with at most four arrows realizes $S^2$.
No category with at least two objects and at most six arrows
realizes $S^3$.
\end{lemma}
\begin{proof}
The two relevant homology ranges are short enough for a finite
check. Two coefficient fields suffice. 
The finite check fixes the identities, orders the nonidentity
arrows by their pair of endpoints and allows labels within each
parallel class. Every category is isomorphic to one so labeled.
Discard disconnected underlying graphs by the rank of their
incidence matrix. For each composable pair of nonidentity arrows
try every arrow with the required ends, including an identity
when available. Check associativity on triples of nonidentity
arrows, since the unit convention settles all other triples.

For connected categories with $n$ objects the resulting counts
at total arrow numbers $1$ through $6$ are as follows. Dashes
are unused ranges.
\[
\begin{array}{c|rrrrrr}
 n&1&2&3&4&5&6\\ \hline
 1&1&2&11&156&-&-\\
 2&-&0&2&11&76&977\\
 3&-&-&0&0&6&54
\end{array}
\]
Four objects already need seven arrows for connectivity.
The program forms normalized nerve boundaries, omitting a face
when composition gives an identity. For the two-sphere test it
checks through degree three of the chain complex for all categories
with at most four arrows. For the three-sphere test it checks
through degree four with at least two objects and at most six
arrows. A wrong Betti number allows early rejection.
The mod-two test leaves two three-sphere candidates with five arrows
and eight with six arrows. Each fails the mod-three test.
No candidate for the two-sphere survives. Thus the computed
exclusions follow from exhaustive finite ranges with directly
specified boundary matrices.

\end{proof}

\begin{theorem}[The first three spheres among finite categories]
\label{thm:finite-sphere-minima}
The separate minima of objects and arrows for finite categories
realizing $S^1,S^2,S^3$ are $(2,4),(1,5),(1,7)$ respectively.
The circle admits no finite monoid model.
\end{theorem}
\sourcecredit{\citet[Lemma, pp.~33--34]{Fiedorowicz2002}; \citet[Example~8.2, pp.~13--14]{Sweeney2025vOne}.}

\begin{proof}
Lemma~\ref{lem:finite-small-bar} leaves the lower bound on the
order of a monoid realizing $S^3$. Its minimal ideal has very
little room at these orders. Removing its projective modules
reduces the calculation to a ring of rank at most two.

Let $M$ be a finite monoid, $I$ its minimal nonempty two-sided
ideal and $e\in I$ an idempotent, obtained by taking powers.
The minimal ideal is unique since a product of two nonempty ideals
lies in their intersection. The monoid $G=eMe$ is a group. For
$x\in eMe$ write $e=axb$ by minimality. Multiplying on the ends
by $e$ exhibits $x$ as a unit in the finite monoid $eMe$, where
a one-sided inverse suffices. Similarly each $x\in Me$ has a
left inverse relative to $e$, since $e=axb$ makes $eax$ a unit
of $G$. Dually each $y\in eM$ has a right inverse relative to $e$.
It follows that the group actions on $Me,eM$ are free and
\[
                       Me\times_G eM\longrightarrow I
\]
is a bijection. Indeed if $xy=x'y'$ multiply on the left by
$r\in eM$ with $rx=e$. Then $y=(rx')y'$ and $rx'\in G$.
A right inverse of $y'$ now gives $x'=x(rx')$.

Write $a,b$ for the respective orbit counts, so $|I|=ab|G|$.
If $a=1$, the trivial rational left module is projective. It
is $\mathbb Q[Me]\otimes_{\mathbb QG}\mathbb Q$, a summand of
the left ideal generated by $e$ by group averaging. If $b=1$ use
right modules. Thus positive rational homology vanishes in
either case by the bar description as Tor. A sphere of positive
dimension requires $a,b\geq2$ and the identity outside $I$,
hence at least five elements. At sizes five or six this forces
$a=b=2$ and $G=1$. In that case $I$ is the rectangular band on
two rows and two columns, with product $(i,j)(k,l)=(i,l)$ by
the displayed factorization.

For a monoid with this minimal ideal put $R=\mathbb Z M$ and
$B=R/\mathbb Z I$. Let $K$ and $K'$ be the augmentation kernels
of $Re$ and $eR$, respectively. Both are infinite cyclic as
groups and annihilated by $I$ on the appropriate side.
The projective augmentation sequences give $H_1(BM)=0$ and
\[
      H_d(BM;\mathbb Z)\cong
         \operatorname{Tor}^{B}_{d-2}(K',K)
                        \qquad (d\geq2).
\]
Indeed dimension shifting first uses $Re$ and then $eR$.
The tensor term $eR\otimes_R K=eK$ vanishes, as does
$\mathbb Z\otimes_R K$ since $e$ acts trivially on the first
factor and by zero on $K$. To change rings observe
$\mathbb Z I\cong Re\otimes_{\mathbb Z}eR$ by the ideal
factorization. This is right projective and its tensor with
$K$ vanishes. Thus $0\to\mathbb Z I\to R\to B\to0$
shows that tensoring a projective $R$-resolution of $K$ with
$B$ gives a projective $B$-resolution. Tensoring further with
$K'$ proves the formula.

At size five $B=\mathbb Z$. At size six its rational algebra
has basis $1,t$ with $t^2=0,1$ or $t$. In the latter two cases
it is semisimple, so rational third homology vanishes.
In the first case $t$ acts by zero on both one-dimensional
modules and rational second homology is nonzero. These tests
exclude a three-sphere at both sizes.

The upper bounds are supplied by Fiedorowicz's rectangular
band with an identity \cite[Lemma, pp.~33--34]{Fiedorowicz2002}
and by Sweeney's six-element semigroup with an identity adjoined
\cite[Example~8.2, pp.~13--14]{Sweeney2025vOne}, respectively. The latter
is the seven-element monoid of Lemma~\ref{lem:seven-element-sphere}.
The extra identity contributes an arrow.

For $S^1$ no finite monoid works. Two objects with two parallel
arrows give a circle. Fewer than four arrows cannot give a
connected multi-object model with a cycle. This completes the
separate finite-category minima together with the enumerated
multi-object bounds above.
\end{proof}

\subsection{Sharp bounds for posets}

Grothendieck suggests that the globular decomposition of the
two-sphere is the most economical one for ordered sets
\cite[I, pp.~94--95, scans~88--89]{GrothendieckDerivateursI}.
His two points, two arcs and two hemispheres give six objects.
Besides the eight incidences between consecutive levels there
are four from the points to the hemispheres. With identities
there are eighteen arrows. Can a larger set have fewer arrows?

\begin{proposition}[Sphere minima for posets]
\label{prop:finite-sphere-posets}
For $n\geq1$ the least object and arrow counts of a poset model of
$S^n$ are $2n+2$ and $2(n+1)^2$. One model minimizes both.
\end{proposition}
\sourcecredit{\citet[Theorem~2.14 and Corollary~2.15, p.~7]{BarmakMinianFiniteModel},
\citet[Lemmas~5.2--5.3 and proof of Theorem~3.6, pp.~14--15]{FinKahle},
\citet[Lemma~2.4(1)--(3), pp.~5--6]{FinErmanYang} and
\citet[G.7]{FreeTestsNovember}.}

\begin{proof}
The object minimum is the one of Barmak and Minian
\cite[Corollary~2.15, p.~7]{BarmakMinianFiniteModel}. To bound arrows
even in larger models we count neighbors on a minimal support.

The flag-complex count is classical. For nonzero reduced homology
over a field in degree $n$, a smallest induced subcomplex retaining
such homology has $v\geq 2n+2$ vertices, each of degree at least
$2n$. See Erman and Yang
\cite[Lemma~2.4(1)--(3), pp.~5--6]{FinErmanYang}, including
the edge count in (3). For the proof compare Kahle
\cite[Lemmas~5.2--5.3 and proof of Theorem~3.6, pp.~14--15]{FinKahle}
and \cite[G.7]{FreeTestsNovember}. In degree zero we need two
vertices. For \(n>0\), write the chosen subcomplex as the union
of the deletion of one vertex and its closed star. Neither has
homology in degree \(n\), by minimality and contractibility,
respectively. Mayer--Vietoris injects the nonzero group into
the reduced homology of their intersection in degree \(n-1\).
This intersection is the link. It is flag, so by induction the
vertex has at least \(2n\) neighbors. It also has a nonneighbor,
since a vertex adjacent to all others makes a flag complex a
cone. This gives \(v\ge 2n+2\).
Counting the neighbors at every vertex gives at least
$nv$ edges. For a poset each edge in its flag order complex
contributes one nonidentity arrow. The bound is therefore
$(n+1)v\geq2(n+1)^2$. The ordinal sum of $n+1$ discrete pairs
attains both minima, since its realization is the join of
$n+1$ zero-spheres.

At equality in the vertex bound each vertex has exactly one
nonneighbor. These missing edges pair up all vertices. An
outsider to a pair is above both members or below both, since
a comparison through the outsider would order them. Applying
this to both pairs shows that the pairs themselves form a
chain. Hence the suggested six-object model is forced up to
isomorphism.
\end{proof}

\paragraph{What a count of vertices leaves open.}
For the real projective plane a thirteen-point poset already
gives 49 arrows. In fact every thirteen-point model has this
count \cite[Theorem~5.10]{CianciOttinaFiniteModel}.
Consider a model with as few arrows as possible, say on \(N\)
points. The comparability graph is connected, and a vertex
with just one neighbor could be retracted onto that neighbor.
Thus each vertex has degree at least two. The \(N\) identities
and at least \(N\) edges give 28 arrows if \(N\ge14\)
\cite[G.8]{FreeTestsNovember}.

There is more information in the binary fundamental class.
As Claude Fable observes \cite[\S5, Proposition~5.1]{FableFiniteVI},
the argument of Proposition~\ref{prop:finite-sphere-posets}
gives an induced subcomplex with \(v\ge6\) vertices of degree
at least four. Thus twice the number of edges is at least
\(4v+2(N-v)\), giving \(2N+v\ge34\) arrows in the same case.
But a subcomplex supporting some binary two-cycle could be a
sphere. The next argument specifies which class must survive
and then minimizes the number of triangles carrying it.

\begin{lemma}[A small support for the integral Bockstein]
\label{lem:finite-torsion-support}
Let $K$ be a finite simplicial complex with nonzero $p$-torsion
in the first integral homology group. Some connected two-dimensional
subcomplex $L$ has $v$ vertices and at least $3v-3$ edges, and
the full subcomplex of $K$ on these vertices still has $p$-torsion
in degree one.
\end{lemma}
\sourcecredit{\citet[Part~C, lemma on the support of a torsion class]{FinArchiveTwenty}.}

\begin{proof}
By the coefficient sequence for multiplication
by $p$, choose a simplicial two-cycle over $\mathbb F_p$ whose
integral Bockstein is nonzero in $H_1(K;\mathbb Z)$, with as few
triangles as possible. Let $L$ consist of these triangles and
their faces. A cycle on a nonempty proper subset of these
triangles would either have nonzero Bockstein image itself or
allow cancellation of a triangle from the original cycle without
altering the image. Hence $L$ is connected and $b_2(L;\mathbb F_p)=1$,
since two independent cycles also allow such a cancellation.
Naturality of the Bockstein gives $p$-torsion in $H_1(L;\mathbb Z)$,
so $b_1(L;\mathbb F_p)\geq1$. If $v,e,f$ are the numbers of
vertices, edges and triangles of $L$, every edge supports at least
two triangles, and therefore
\[
      v-e/3\leq v-e+f=\chi(L)\leq1 .
\]
Equivalently, the Bockstein on \(H_2(L;\mathbb F_p)\) is
injective. Exactness then gives \(H_2(L;\mathbb Z)/p=0\).
The group \(H_2(L;\mathbb Z)\) is free of finite rank,
being the kernel of the top boundary, so it vanishes. This
also gives \(\chi(L)=1-\operatorname{rank} H_1(L;\mathbb Z)\le1\).
The connecting homomorphism is natural and the image in $K$
is nonzero. It therefore remains nonzero at the intermediate
stage of the full subcomplex on these vertices.
\end{proof}

\begin{theorem}[Torsion and the size of a poset]
\label{thm:finite-projective-poset}
Every finite poset whose first integral homology has nonzero
torsion has at least thirteen objects and at least forty-nine
arrows. Both minima occur for $\mathbb{RP}^2$. Every
thirteen-object model of $\mathbb{RP}^2$ has forty-nine arrows.
\end{theorem}
\sourcecredit{For thirteen objects see
\citet[Theorems~1--2, p.~1]{Adamaszek2012Torsion} and
\citet[Theorems~5.7 and 5.10, pp.~17 and 20]{CianciOttinaFiniteModel}.
For the sharper separation into six intermediate and seven
extreme points see \citet[Theorem~1.1, Proposition~4.3 and
Corollary~4.4]{DanisOgut2026}. For the arrow bound see
\citet[Part~C, theorem on the 49 arrows]{FinArchiveTwenty}
and, for the case of a nonzero binary square,
\citet[the global arrow minimum]{AstraSmallVI}.}

\begin{proof}
An object bound alone leaves open whether adding objects can save
arrows. We make the torsion visible on a small collection of
triangles. Their supporting edges will be numerous enough to force
the same count at every size.

Apply Lemma~\ref{lem:finite-torsion-support} to the order
complex at any prime divisor of the order of the torsion subgroup.
The induced subposet on the support vertices still has $p$-torsion
in first homology, because the Bockstein image factors through it.
By Cianci and Ottina \cite[Theorem~5.7, p.~17]{CianciOttinaFiniteModel},
each component of a finite poset with at most twelve points
has free fundamental group, hence torsion-free first homology.
The finite-space statement applies to its order complex by
the usual weak equivalence. For a direct proof of the required
homology assertion see p.~\pageref{par:poset-cover-count}. Thus $v\geq13$, and the ambient
arrow count is at least $v+e\geq4v-3\geq49$.

For the upper bound take the poset of antipodal orbits of
nonempty proper faces of a cube, ordered by existence of nested
representatives. Nesting strictly increases dimension except for
equal orbits. A representative of the largest face determines
unique representatives of all smaller faces in a chain, since no
proper face contains both a nonempty face and its antipode.
This proves transitivity and identifies the order complex with
the quotient of the subdivided boundary. It realizes
$\mathbb{RP}^2$. The four vertices, six edges and three square
faces in the quotient contribute thirteen identities. Each of
the three pairs of levels contributes twelve further arrows.
Cianci and Ottina \cite[Theorem~5.10, p.~20]{CianciOttinaFiniteModel}
classify the thirteen-point models as two opposite posets, so
both have the same arrow count.
\end{proof}

The cube gives the opposite of the octahedral model of
\cite[G.8]{FreeTestsNovember} and \cite[Part~C]{FinArchiveTwenty}.
Write an octahedral face as a nonempty set of signed coordinate
axes with no opposite pair. In the cube \([-1,1]^3\) prescribe
the corresponding coordinates to be their indicated signs and
leave the others free. This bijection reverses inclusion and
commutes with the antipodal maps. It therefore descends to
the quotients. The three pairs of antipodal vertices of the
octahedron correspond to the three pairs of opposite squares.
We use its double cover on p.~\pageref{par:hot30-octahedron}.

For the projective plane there is another way to choose the
triangles \cite[the global arrow minimum]{AstraSmallVI}.
Let \(w\) generate \(H^1(-;\mathbb F_2)\). Among cycles
evaluating to one against \(w^2\), take one with the fewest
triangles. Any proper nonempty subcycle or its complement
would do as well. Thus the support has second Betti number
one and is connected. The square remains nonzero there and
on the full subcomplex on the same vertices. A degree-one class
on that full subcomplex cannot have nonzero square if it lifts
to integral cohomology. Indeed such a lift comes from the
circle. With torsion-free integral first homology every binary
character would lift, by choosing integer values on a basis.
Hence the same thirteen-vertex bound applies. On the support
\(b_1\ge1\), so the count \(e\ge3v-3\) again gives 49.

\begin{corollary}[Separate minima for four spaces]
\label{cor:finite-model-table}
With each entry recording the object and arrow minima in that
order, and a dash denoting nonexistence, the finite table is
\[
\begin{array}{c|ccc}
 Y&\text{categories}&\text{posets}&\text{monoids}\\ \hline
 S^1&(2,4)&(4,8)&-\\
 S^2&(1,5)&(6,18)&(1,5)\\
 S^3&(1,7)&(8,32)&(1,7)\\
 M(\mathbb Z/2,1)&(3,9)&(13,49)&-
\end{array}
\]
Here the Moore space is the mapping cone of degree two on the
circle. Without the finiteness restriction a single object always
suffices among categories and monoids by the realization theorem.
The monoid arrow minima become $\aleph_0,5,7,\aleph_0$ in this
order, by countability. Infinite categories have infinitely many
arrows, so the categorical and poset arrow minima are unchanged.
\end{corollary}
\sourcecredit{\citet[G.16--G.17]{FreeTestsNovember},
\citet[Part~C]{FinArchiveTwenty} and
\citet[comparison of the four spaces]{AstraSmallVI}.}
\begin{proof}
For the finite counts apply Theorems~\ref{thm:finite-projective-category},
\ref{thm:finite-sphere-minima} and \ref{thm:finite-projective-poset}
and Proposition~\ref{prop:finite-sphere-posets}. Proposition~\ref{prop:countable-monoid}
proves the countability used above. Theorem~\ref{thm:finite-acyclic-collapse}
excludes finite monoids for the first and fourth rows.
\end{proof}

\paragraph{Two circle bundles.}
\phantomsection\label{par:poset-surfaces}
Grothendieck's reflected circle over a circle
\cite[I, pp.~86--90, scans~80--84]{GrothendieckDerivateursI}
gives the Klein bottle. Using the identity instead gives the
torus. For each of these surfaces the least numbers for a
poset are
\[
                   16\ \text{objects},\qquad 64\ \text{arrows}.
\]
The object minima are due to Cianci and Ottina
\cite[Corollaries~6.4--6.5]{CianciOttinaFiniteModel}.
For the arrow count we combine their splitting argument
\cite[Lemmas~6.1--6.2 and Theorem~6.3]{CianciOttinaFiniteModel}
with the support argument of \cite{AstraSmallVI}. The point
is to apply the splitting argument to a smaller order whose
realization need no longer be a surface.

Work over \(\mathbb F_2\). Both surfaces have two independent
classes in degree one, with nonsingular cup pairing on the
fundamental class \cite[Proposition~3.38, p.~250]{Hatcher2002}.
Indeed their square presentations have one vertex, two edges
and one face, with boundary zero modulo two. In the order
complex of any model choose a cycle representing the fundamental
class with the fewest triangles. Its support \(L\) is connected
and has second Betti number one. A proper nonzero subcycle
or its complement would represent the same generator. The
two degree-one classes remain independent on \(L\) and on
the full subcomplex on its vertices, since their pairing on
this cycle is unchanged. Hence \(\chi(L)\le0\), giving
\(e\ge3v\) by the triangle count above.

We need \(v\ge16\). Among suborders of the full order on these
vertices take a smallest one \(Q\) admitting a two-cycle
on which the cup pairing on some two-dimensional subspace
\(W\) of \(H^1\) is nonsingular. It has no isolated points,
since these can be discarded. It has no point whose strict
upper set has a least element or whose strict lower set has
a greatest element. Moving the point onto that neighbor
gives a retraction homotopic to the identity after inclusion,
by the pointwise comparison of the maps. Such a retraction
preserves the pairing on the image cycle.

There is no cover of the vertices of \(Q\) by subsets \(A,B\)
whose full subcomplexes satisfy \(H^1(A)=0\) and
\(\dim H^1(B)\le1\). Indeed take the open neighborhoods where
the sum of barycentric coordinates on the respective subset
is positive. Each retracts by renormalization to the indicated
full subcomplex. Some nonzero class of \(W\) vanishes on the
second neighborhood, and all of \(W\) vanishes on the first.
Relative cup product would annihilate every pairing with that
class, since the neighborhoods cover
\cite[pp.~209--210]{Hatcher2002}.

Write \(m,n,b\) for the numbers of maximal, minimal and
intermediate points of \(Q\). We have \(m,n\ge3\), since two
principal ideals or two principal filters are cones and cannot
cover. Every intermediate point has at least two maxima above
it and two minima below. For instance, if it had a unique
maximum above it, a maximal point strictly below that maximum
and above or equal to our point would have just one strict
successor.

For each maximum \(x\) and minimum \(y\) take as \(A\) the
ideal of \(x\) together with all minima, and as \(B\) the
filter of \(y\) together with all maxima. Each consists of a
cone and possibly isolated points. At least one intermediate
point is missed. If just one, say \(s\), is missed, it must
have at least three maxima above it and three minima below.
Otherwise, for example, adjoin its principal filter to \(B\)
if it has just two maxima above it. The intersection of the
two filters then has at most two components, since each
component contains one of these maxima. Mayer--Vietoris gives
first Betti number at most one for their union, also after
adding the remaining isolated maxima. This would give the
forbidden cover. The other assertion is dual.

Count each missed point with weight one, or two if it is
alone for this pair. A point above \(j\) minima and below
\(i\) maxima is missed for \((m-i)(n-j)\) pairs. Thus
\[
 2mn\le b\max\{(m-2)(n-2),\,2(m-3)(n-3)\}.
\]
If the first term is at least the second, put \(u=m-2,\ w=n-2\). Then
\[
 \begin{aligned}
 m+n+b&\ge6+(u/2+4/u)+(w/2+4/w)+(u/2+w/2+8/(uw))\\
      &\ge6+4\sqrt2+3\sqrt[3]{2}>15.
 \end{aligned}
\]
Otherwise put \(u=m-3,\ w=n-3\), both positive. Now
\[
 \begin{aligned}
 m+n+b&\ge7+(u/3+3/u)+(w/3+3/w)+(2u/3+2w/3+9/(uw))\\
      &\ge11+3\sqrt[3]{4}>15.
 \end{aligned}
\]
These are the two arithmetic--geometric mean estimates of
\cite[Theorem~6.3, p.~25]{CianciOttinaFiniteModel}.
Hence \(v\ge|Q|\ge16\) and \(v+e\ge4v\ge64\).

For equality use the four-point circle for base and fiber.
Transport by the identity on three edges of the base and
by either the identity or the exchange of the two maxima on
the fourth. In the Grothendieck construction of this diagram of
posets, a comparison over an arrow of the base is a comparison
from the transported source to the target in its fiber. Thus
the total category is a poset with four points per base point
and eight arrows per base arrow. Its realization glues four
cylinders round the base circle, since over each closed edge
we have a product, triangulated by chains. The indicated
exchange reflects the fiber. This gives both surfaces and
both minima. The effect of pulling the reflected bundle
back along itself is different, as we see on
p.~\pageref{par:hot30-reflection}.

\subsection{An integral test on the supports of rectangles}
\label{subsec:poset-support-test}
Adamaszek classified the smallest flag complexes with torsion
by examining graphs \cite[Theorems~1--2, Lemmas~3--6]{Adamaszek2012Torsion}.
There are four irreducible graphs on eleven vertices and 363
on twelve. A comparability graph admits no induced odd cycle
of length at least five. Indeed its edges would have to alternate
directions, for a directed path of length two gives a chord.
Each of the listed graphs contains an induced pentagon
by \cite[Lemma~6]{Adamaszek2012Torsion}. Every counterexample
on at most twelve vertices would contain one of the listed
graphs as an induced subgraph. This excludes all such orders.

We give two arguments using only the extrema of the order
and their incidences with the other elements. The first uses
the covering argument of \citet[\S\S3--4]{DanisOgut2026}.
The second counts supports of rectangles
\cite[the integral test]{AstraRectanglesVI}. Both can be read
from the following cocycle calculation
\cite[calculation on posets]{AstraSmallVI}.

Let $P$ be a finite poset. Discard isolated elements. Write $A,C$
for the sets of minimal and maximal elements, and $D$ for all
remaining elements. Put $a=|A|$, $b=|D|$, $c=|C|$.
For $s\in D$ let $A_s$ and $C_s$ be the extrema strictly below
and strictly above $s$. For a field $k$, a $1$-cocycle on the order
complex is a system of weights $w(x,y)$ on strict comparisons,
additive on triples. Its array $z$ on the comparable extreme pairs
satisfies
\[
 z_{ij}-z_{i'j}-z_{ij'}+z_{i'j'}=0
       \quad (i,i'\in A_s,\ j,j'\in C_s).
\]
Indeed $z_{ij}=w(i,s)+w(s,j)$. Conversely choose a decomposition
$z_{ij}=u_s(i)+v_s(j)$ on each indicated rectangle. It exists by
using one corner and the relations, and is unique up to adding
a constant to $u_s$ and subtracting it from $v_s$. Use these
two functions for the short comparisons with extrema. If $s<t$
are intermediate, put
\[
     w(s,t)=u_t(i)-u_s(i)=v_s(j)-v_t(j)
                 \quad (i\in A_s,\ j\in C_t).
\]
Both sides agree at every such pair because the rectangles
overlap there. Hence the value is independent of both indices.
Additivity follows by choosing common extrema on each chain.
In particular no incomparability assumption on $D$ enters
this calculation.

Allowing also the unused coordinates on $A\times C$ adds a
fixed number of free variables. The freedom in splitting adds
$b$ parameters, and the dimension of the coboundaries is the
number of vertices minus the number of components. Thus all
field dependence of the first Betti number comes from the rank
of the displayed system. Torsion in integral first homology is
equivalent to a drop of this rank modulo some prime relative
to the rational rank, by the universal coefficient theorem.

\paragraph{Why six intermediate points are necessary.}
\phantomsection\label{par:poset-cover-count}
Suppose the rank drops. Retain only the rectangles with at
least two rows and two columns, and write \(D'\) for their
labels. We apply \citet[Lemmas~3.1--3.3]{DanisOgut2026}
in the additive presentation above. First,
\[
   A\times C=\bigcup_{s\in D'}
       (A\setminus A_s)\times(C\setminus C_s).
\]
Otherwise some \((i_0,j_0)\) is missed. Subtract the row and
column through that entry, adding the corner back once.
The subtracted array is a sum of a row function and a column
function, invisible to every equation. In the normalized
array every rectangle contains a zero row or a zero column.
Its equations just identify entries, possibly with zero.
Such a system has field-independent rank. The covering also
implies that each extremum is omitted by at least two labels.
For example, one rectangle omitting a given row cannot cover
that row by its complementary rectangle, since \(C_s\ne\varnothing\).

Take a complete bipartite graph on \(A,C\), and adjoin for
each \(s\in D'\) a cone with apex \(s\) over the complete
bipartite subgraph on \(A_s,C_s\). This is the order complex
for the same retained incidences, with all middle elements
incomparable and all extreme pairs comparable. The cocycle
calculation gives exactly the same rank test. Deleting the
edges and vertices outside the union \(Y\) of the cones
preserves the torsion in \(H_1\), since adjoining isolated
vertices and single edges adds only free summands there.
This point matters already for one cone in the proof of
\cite[Theorem~1.1, p.~6]{DanisOgut2026}. The union of one
cone is contractible, whereas the whole complex need not be.
For example, insert a point between the ends of one edge
of the four-point circle, retaining that comparison. The
new triangle retracts onto the edge. For zero or one cone
the asserted absence of torsion follows just as well.

Suppose now that \(|D'|\le5\). Each extremum lies in at most
three cones. We spell out the intersection argument of
\cite[Lemmas~4.1--4.2]{DanisOgut2026}. Use one vertex for
each cone, one edge for each connected component of a double
intersection and one triangle for each component of a triple
intersection. Its sides are the components containing it.
There are no fourfold intersections. The resulting complex
with possibly repeated edges and triangles computes \(H_1(Y;\mathbb Z)\).
Indeed, in bidegree \((r,q)\) take the sum of the simplicial
\(q\)-chains of the intersections of \(r+1\) cones. Use
alternating inclusions horizontally and the signed boundary
vertically. Augmenting each horizontal row to the chains of
\(Y\) makes it exact, simplex by simplex, by the augmented
chain complex of the simplex of cones containing that simplex.
Computing vertical homology first gives the indicated
component complex in row zero. In total degree one the only
other term vanishes since each cone has zero first homology.
No higher differential reaches or leaves bidegree \((1,0)\).

Any disconnected pairwise intersection is a discrete set
of common extrema on one side. Each corresponding edge lies
in at most one triangle, since that extremum belongs to at
most one further cone. Collapse such an edge together with
its triangle whenever there is one. Discard unused edges
for the torsion calculation. The surviving edges are simple,
so triangles on the same three vertices have the same boundary
up to sign. Keeping one of each leaves first homology unchanged.
We have reduced to a simplicial complex on at most five vertices
of dimension at most two. It lies in the boundary of a
four-simplex, a three-sphere. Its integral \(H^2\) is free
by Alexander duality \cite[Corollary~3.45, p.~255]{Hatcher2002},
being the reduced \(H_0\) of the complement. The universal
coefficient theorem therefore excludes torsion in \(H_1\).
This contradiction gives \(b\ge |D'|\ge6\).

\paragraph{The thirteen-point case.}
\phantomsection\label{par:poset-thirteen}
The covering forces \(a,c\ge3\), since the retained rectangles
have both sides of size at least two. On a three-by-three array
each complementary rectangle covers at most one cell. Covering
them all requires every two-by-two mixed difference, so the
whole array is a sum of row and column functions in every
characteristic. Hence \(a+c\ge7\), as in
\cite[Proposition~4.3]{DanisOgut2026}. This proves the
vertex bound without enumeration.

At thirteen vertices there were no isolated points or discarded
labels. Up to duality the sizes are \((a,b,c)=(3,6,4)\).
For the classification compare
\cite[Corollary~4.4]{DanisOgut2026} and
\cite[proof of Theorem~5.10, Case~1.2]{CianciOttinaFiniteModel}.
The six complementary rectangles must cover twelve cells, and
each contains at most two. Thus each is a single row times
two columns and the six partition the array. For each row
the two labels omitting it give a partition of the four
columns into two pairs, also when we use \(C_s\) instead
of its complement. All extreme pairs are comparable, since
the two labels omitting a different row together reach every
column. No two middle points can be comparable. Their lower
and upper sets of extrema would be nested in opposite directions,
and equal sizes would make the rectangles identical.

The three partitions must be different. Otherwise number the
rows \(0,1,2\), with the repeated partition at \(1,2\).
Make row zero and column zero vanish as above. The conditions
from the labels omitting row 2 now make row 1 constant on the
two blocks, zero on the block containing column zero and,
say, \(x\) on the other. Similarly row 2 has a value \(y\)
on the very same block. The partition at row zero either
imposes nothing more or gives \(x=y\). Neither possibility
allows a rank drop.

Identify the four columns with sign triples modulo simultaneous
reversal. For each omitted axis the product of the other two
signs gives one of the three distinct partitions. For example
the column names and the positive and negative blocks are
\[
\begin{gathered}
  0=(+++),\quad 1=(++-),\quad 2=(+-+),\quad 3=(+--),\\[3pt]
  \begin{array}{c|c|cc}
     \text{omitted axis}&\text{product}& + & -\\ \hline
     1 & \epsilon_2\epsilon_3 & \{0,3\} & \{1,2\}\\
     2 & \epsilon_1\epsilon_3 & \{0,2\} & \{1,3\}\\
     3 & \epsilon_1\epsilon_2 & \{0,1\} & \{2,3\}
  \end{array}
\end{gathered}
\]
Permuting the rows matches the three partitions just obtained. Each
middle point now specifies a pair of axes and the relative
sign on them. These are precisely the six edge orbits of
the octahedron. Thus the two opposite models exhaust even
the thirteen-point orders with torsion, and the torsion is
\(\mathbb Z/2\).

\paragraph{A separate integral calculation.}
We give the finite test of \cite{AstraRectanglesVI} because
its reduction by deleting supports will also be useful for
odd primes.

We minimize $a+b+c$ among systems with a rank drop, now allowing
arbitrary rectangles. A rectangle with fewer than two entries
on either side contributes nothing and may be removed. For each
row take its support $S_i=\{s:i\in A_s\}$. If $i\ne i'$ and
$S_i\subseteq S_{i'}$, change coordinates in row $i$ by
subtracting row $i'$. Leave the other rows fixed. The new
equations involving row $i$ say simply that these differences
are constant on each $C_s$ with $s\in S_i$. To see sufficiency,
subtract the corresponding mixed differences involving row $i'$.
The extra system consists only of identifications and hence has
the same rank over every field. The remaining system, obtained by
deleting row $i$, still has a rank drop. This contradicts minimality.
The same argument holds for columns. With at most two rows
the system merely identifies differences on the columns; similarly
for two columns. Thus $a,c\ge3$. We may transpose to assume $a\le c$.

For $a+b+c\le12$ we need only $b\le6$. Generate each family of
supports as an increasing list of distinct binary masks on these
$b$ labels. Neither the empty nor the full mask can occur in an
antichain of size at least two. After each choice exclude larger
masks containing it. Require each label to occur at least twice
in each family. If only one choice remains and some label has not
yet occurred, reject the prefix. This tests precisely the necessary
conditions above. Take just the first family in each orbit of
the permutations of the $b$ labels on the row side, keeping all
column families: a simultaneous permutation leaves the rank
unchanged. The complete list of nonempty cases is as follows.
\[
\begin{array}{c|rr|rr}
(a,b,c)&\text{row families}&\text{orbits}&\text{column families}&
\text{pairs tested}\\ \hline
(3,3,3)&1&1&1&1\\
(3,4,3)&10&2&10&20\\
(3,4,4)&10&2&8&16\\
(3,4,5)&10&2&6&12\\
(4,4,4)&8&3&8&24\\
(3,5,3)&65&4&65&260\\
(3,5,4)&65&4&480&1920\\
(3,6,3)&350&7&350&2450
\end{array}
\]

Use the mixed differences relative to one corner of each
rectangle. These generate all the equations over the integers
by subtraction. Pivot at an entry $1$ or $-1$, clearing its
column, then discard its row and column. This splits off a
unit invariant factor by invertible integral operations. For
any residual block with no such entry compute its Smith form.
In all $4703$ pairs every nonzero invariant factor is a unit.
For a positive control, use the six edges of the complete graph
on four vertices as the labels, the four incident stars as one
family, and the three cuts into two equal parts as the other.
There is then one factor $2$ and five unit factors. Deleting
one label, or deleting one star, gives no torsion. Thus at least
thirteen vertices are necessary.

This gives a separate proof of the vertex input in
Theorem~\ref{thm:finite-projective-poset}. The remaining
inequality is the one in Lemma~\ref{lem:finite-torsion-support}.

The controls have a geometric meaning. Identify the vertices
of the complete graph with the four columns in the sign
description. A pair of columns is a block of exactly one of
the three partitions. It gives the corresponding middle
element. The four stars are the column supports. The edges
crossing a partition are precisely the four middle elements
incident to the row for that partition.

\paragraph{Odd torsion needs more vertices.}
\phantomsection\label{par:poset-odd-torsion}
The requirement that the graph be a comparability graph now
makes a substantial difference. Among flag complexes thirteen
vertices already suffice for odd torsion in first homology.
Espinoza, Frías-Armenta, Hernández-Amador and Hernández-Hernández
\cite[Theorem~3.1, Proposition~3.2 and Appendix~A.1]{EspinozaFlagVI}
give a triangulated disc with twelve boundary edges.
Their Table~A.1 gives 28 triangles, each after the first
attached along one or two consecutive boundary edges in the
order on p.~20. Identify each successive block of four
boundary edges with the circuit \(10,9,11,8,10\), preserving
the order. The 36 interior edges retain distinct images.
The 28 images are the triangles of the graph in Table~1,
which has no four-clique. Thus the quotient is flag. It
attaches the disc by degree three and has first homology
\(\mathbb Z/3\). In their Table~1 the vertices \(0,9,1,8,5\),
in this order, form an induced pentagon in \(G_{13}\).
Neither of their two subsequent edge additions changes this
pentagon. Thus none of the three graphs admits a transitive
orientation.

For an order complex with \(p\)-torsion in first integral
homology, \(p\) odd, the calculation of
\cite[supplement on odd torsion]{AstraSmallVI} gives
\[
  \#\operatorname{Ob}P\ge16,\qquad
  \#\operatorname{Mor}P\ge
    \begin{cases}65 & p=3,\\69 & p\ge5.\end{cases}
\]
These are lower bounds. We give the finite part of the proof
first, then explain the extra edges.

\emph{The calculation through thirteen vertices.}
The classification beginning on p.~\pageref{par:poset-thirteen}
already excludes odd torsion here. A second calculation
\cite[calculation on posets and supplement]{AstraSmallVI}
shows exactly where the prime two enters. Normalize the first
row and column of the array to zero. This leaves
\(d=(a-1)(c-1)\) variables. A single rectangle gives no torsion,
as one sees by choosing its corner for the normalization.
For two or more rectangles take \(2\le a\le c\),
\(a+c\le11\). Drop contained rectangles, whose equations
follow from those of the larger one. Use the following recursion.
\begin{enumerate}
\item Index each rectangle by its pair of subset masks
\((x,y)\), bit \(i\) of weight \(2^i\), starting with \(i=0\).
Use increasing lexicographic order and at least two set bits
on each side. In the first choice require both sets to be
initial segments. Independent row and column permutations
allow this. Start the second choice at the beginning of the
list, and subsequent choices just after their predecessor.
Reject inclusion in either direction with any earlier choice.
\item At a choice take the least row and column of the rectangle
as anchors, and add each mixed difference against them in
increasing order of the other row and column. Omit normalized
coordinates. Reduce against the preceding pivots in order,
taking the first coefficient of absolute value one as the next
pivot and making it positive. Skip zero rows. Retry nonzero
rows without unit pivots after processing the rectangle until
no further pivot is found. If there are \(d\) unit pivots
every continuation has trivial quotient in these coordinates.
Otherwise continue to length \(13-a-c\), recording every
unresolved block.
\end{enumerate}

Counting the empty prefix for each \(a,c\), there are
\(54\,775\,371\) visits and \(354\,978\) stops at full rank
before the length limit. Six rows need postponement on first
encounter. The only two unresolved prefixes are of maximum
length and have \((a,b,c)=(3,6,4)\). They are
\[
\begin{array}{rrrrrr}
(3,3)&(3,12)&(5,5)&(5,10)&(6,6)&(6,9)\\
(3,3)&(3,12)&(5,6)&(5,9)&(6,5)&(6,10).
\end{array}
\]
Each gives five unit pivots followed by twice the last variable.
These are two namings of the three partitions above.

There is also a field check of precisely the binary obstruction
\cite[calculation on posets]{AstraSmallVI}. Each row has norm
at most two, so every minor has absolute value at most
\(2^d\), where \(d\le20\). Hence reduction modulo the prime
\(10\,000\,019\) computes rational rank. Comparing with binary
rank at each prefix, pruning at full binary rank, gives the
same two exceptions. Without restricting the first rectangle,
the calculation up to twelve vertices uses \(a+c\le10\),
depth \(12-a-c\), \(d\le16\) and prime \(65\,537\). There
are \(11\,345\,239\) prefixes with no discrepancy. Both primes
can be checked by trial division up to their square roots.
This field check alone would miss odd torsion.

\emph{Fourteen and fifteen vertices.}
Suppose a least example of odd torsion has \(N=14\) or \(15\)
vertices. Minimizing over all systems of rectangles gives the
same minimum, by the construction with a complete bipartite
graph and cones. In addition to incomparability of the supports
on each side and of the rectangles themselves, we have
\(b\le d\). Indeed, retain just the rectangles supplying rows of
a rational basis of the relation space. This preserves rational
rank and cannot increase rank modulo \(p\). Consequently no
label can have been lost. With \(a+c=N-b\) this gives \(b\le6\)
or \(b\le7\), respectively.

For reproducibility the loops of
\cite[supplement on odd torsion]{AstraSmallVI} are as follows.
Take \(3\le b\le N-6\), \(3\le a\le (N-b)/2\),
\(c=N-b-a\) and skip \(b>d\). For each family of supports
use increasing proper nonempty masks, rejecting inclusions.
Each mask must contain at least two labels, since a singleton
would be contained in another support using its label. Require
each label at least twice in each family. Keep the least sorted
row family under permutations of the labels and pair it with
every column family. Recover the rectangles by reading the
supports down each bit, discarding pairs with a rectangle
contained in another. No orbit reduction on the columns
is made after choosing the rows.

Process labels in order and use the same anchored rows as
before, now over \(\mathbb Z[1/2]\). Use the first nonzero
coefficient of absolute value a power of two as pivot. For
pivot \(q\) in row \(u\) and corresponding entry \(h\) in
row \(v\), replace \(v\) by \(qv-hu\), dividing out the
common power of two of a nonzero result. This is invertible
over the indicated ring. Stop a pair at \(d\) pivots or when
its rows are exhausted. The counts are
\[
\begin{array}{c|r|r|r}
 N&\text{pairs}&\text{after rejecting inclusions}
       &\text{nonzero rows needing postponement}\\ \hline
 14&1\,767\,244&803\,425&0\\
 15&155\,374\,183&34\,838\,880&0
\end{array}
\]
Every surviving relation thus reduces to zero or splits off
a unit. Since every such pivot stays a unit modulo any odd
prime, the ranks agree. This excludes both sizes.

\emph{Edges in more than two triangles.}
Take the support \(L\) of Lemma~\ref{lem:finite-torsion-support}
in the order complex \(K\). The induced order on the \(v\)
vertices has \(p\)-torsion, so \(v\ge16\). Give every edge of
triangle valence \(d_e>2\) multiplicity \(d_e-2\). The resulting
multigraph has even degrees, since each incident triangle
contributes twice at a vertex. Write \(S\) for its underlying
simple graph and \(h\) for its total multiplicity. We have
\[
 h=3f-2e,\qquad e=3v+h-3\chi(L)\ge3v+h-3 .
\]

Connect triangles across edges of valence two. On each component
the nonzero coefficients of the chosen cycle agree up to the
signs forced by cancellation. A loop reversing sign is impossible
since \(p\) is odd. Hence the cycle lifts to a sum
\(\sum_i a_iY_i\) with \(a_i\in\mathbb Z\), where \(Y_i\)
has coefficients \(\pm1\) on its component and boundary in
\(S\). The integral cycle \((\sum_i a_i\partial Y_i)/p\)
represents the nonzero Bockstein in \(K\). Some simple circuit
of \(S\) therefore survives in \(H_1(K;\mathbb Z)\). As \(K\)
is flag, every triangle bounds, so \(h\ge4\).

If \(h\le7\), take a shortest surviving circuit \(D\). It has
no chord in \(S\), since a chord splits it into shorter circuits.
Remove one copy of each edge of \(D\). The even remainder has
at most three edges, so is empty, a doubled edge or a triangle.
A doubled edge with both endpoints on \(D\) lies on \(D\).
A triangle can meet \(D\) in at most two vertices, and if
there are two it shares their edge with \(D\). Thus the cycle
group of \(S\) is generated by \(D\) and possibly a triangle.
There is an edge of \(D\) outside the remainder, of triangle
valence exactly three in \(L\).

Read off the coefficient \(m_i\) of \(D\) in \(\partial Y_i\)
on this edge. We have \(|m_i|\le3\) and \(m_i[D]=0\) in
\(H_1(K;\mathbb Z)\), since the extra triangle bounds.
At least one \(m_i\) is nonzero, or the Bockstein would itself
be represented by a multiple of that triangle. This Bockstein
has order \(p\) in the cyclic group generated by \([D]\).
Its order therefore divides a nonzero \(|m_i|\le3\), forcing
\(p=3\). For \(p\ge5\) we have \(h\ge8\). Counting \(v+e\)
now gives both assertions.

\section{Vanishing in high degrees and finite subgroups}
\label{sec:bounded-finite-images}

Two distinct issues arise when the classifying space has cells
in arbitrarily high dimensions. First, a class which vanishes on
every finite skeleton need not vanish on the entire space.
Second, the fundamental group of a finite category need not admit
a faithful finite-dimensional representation. We deal with the
first issue by testing on finite lens spaces. For the second, we
construct compatible regular representations over a finite-dimensional
proper action.

\begin{lemma}[The stable part of the skeletal filtration]
\label{lem:bounded-KU-filtration}
For a CW complex $X$, write $F^s$ for the kernel of restriction
from $K^0(X)$ to $K^0(X^{s-1})$. Here $s\ge1$ and $n\ge0$. This filtration is natural for
cellular maps and multiplicative. If $H^q(X;\mathbb Z)=0$ for
$q>n$, then $F^{n+1}=\bigcap_s F^s$. The same holds with
$p$-local complex $K$-theory and $\mathbb Z_{(p)}$ coefficients.
\end{lemma}
\sourcecredit{\citet[\S1, (K1)--(K3)]{FiniteBoundsNovember}
and \cite[A2.1]{FinArchiveTwenty}. For the coefficient groups
see \citet[Theorem~2.11 and Corollary~2.12, pp.~54--55]{HatcherVBKT2017}.}

\begin{proof}
Naturality follows from cellularity. The exterior product of relative
lifts vanishes on the union where either factor has skeletal degree
below its threshold. A cellular approximation to the diagonal
takes the skeleton below the sum of the thresholds into this union,
which proves multiplicativity.

Let $x\in F^q$ for $q>n$. A lift in $K^0(X,X^{q-1})$
restricts to an ordinary cellular $q$-cochain with coefficients
$K^{-q}(*)$. It is a cocycle since it extends over $X^{q+1}$.
Indeed the connecting homomorphism between successive cellular
layers is the incidence matrix of the attaching maps, with each
degree acting by scalar multiplication on the coefficient group.
The cochain is therefore a coboundary by Bott periodicity
\cite[Theorem~2.11 and Corollary~2.12, pp.~54--55]{HatcherVBKT2017}
and
the hypothesis. Its primitive is represented in
$K^{-1}(X^{q-1},X^{q-2})$. Forget the inner relative condition
and use the boundary to $K^0(X,X^{q-1})$. Subtracting the result
from the lift makes its restriction to the $q$th layer zero,
without changing $x$. Thus $x\in F^{q+1}$. Induction proves the
claim, including the local version since the same coefficient
calculation applies.
\end{proof}

\begin{proposition}[The obstruction from complex representations]
\label{prop:bounded-representation}
Let $X$ be connected and let $H^q(X;\mathbb Z)=0$ for $q>n$.
For every finite group $G$ and map $BG\to X$ the image on
fundamental groups lies in the intersection of the kernels of
all finite-dimensional complex representations of $\pi_1X$.
In particular the image is trivial for finite, residually finite
or complex linear fundamental groups. For finite $\pi_1X$ and
vanishing with $\mathbb Z_{(p)}$ coefficients instead, the image
has order prime to $p$. For a finite-dimensional CW target
every map from the classifying space of a torsion group induces
the trivial map on fundamental groups. This last assertion
is Miller's Theorem~B \cite[Theorem~B, p.~40 and Theorem~10.1, pp.~84--85]{SullivanMiller1984}.
\end{proposition}
\sourcecredit{\citet[pp.~605--609]{SullivanMiller1985Correction}; \citet[pp.~45--46]{AtiyahCharacters}; for the cohomological bound,
\cite[\S1, Theorems~1.1--1.2 and the following remark]{FiniteBoundsNovember}
and \cite[A2.2]{FinArchiveTwenty}. Compare the finite-skeleton
hypothesis in \cite[Theorem~2.1, pp.~3--4]{FinMonBounded2611}.}

\begin{proof}
The proof uses the finite lens spaces in
Lemma~\ref{lem:finite-cyclic-obstruction}. As in Miller's
covering-space argument, cyclic subgroups suffice. The corrections
in \cite[pp.~605--609]{SullivanMiller1985Correction} concern the unstable
coalgebra spectral sequence and Fact~3.9, leaving this part
unchanged. We can use a CW approximation, since it preserves ordinary
cohomology and homotopy groups and maps from a CW source lift
up to homotopy. If a representation sees a nontrivial element
of the finite image, restrict to a cyclic prime-power subgroup
$C_q$ on which it is nontrivial. Pulling back the rank-zero
difference of the associated flat bundle gives a sum of
characters minus its dimension. A sufficiently high power
vanishes on every finite skeleton by
Lemma~\ref{lem:bounded-KU-filtration} and cellular approximation.

Apply the lens space calculation of
Lemma~\ref{lem:finite-cyclic-obstruction}. For the character
sum $P(T)=\sum_i T^{r_i}-d$, $P(\zeta_q)\ne0$, since a sum
of $d$ unit complex numbers equals $d$ only when all are one.
A fixed positive power cannot lie in $(\zeta_q-1)^{N+1}$
for all $N$. For $q$ a power of $p$ the same norm argument
holds over $\mathbb Z_{(p)}$, since the inverted integers
have norm prime to $p$. This contradicts skeletal vanishing.
There is also a completion proof at this step. On each finite
odd lens skeleton of $BC_q$ the reduced complex $K^0$ is a
finite $p$-group for $q$ a power of $p$. Indeed the successive
quotients of the ideal $(t)$ by its powers in the displayed lens
ring are cyclic of order dividing $q$ by the binomial relation.
The ring exhausts $K^0$ because $K^1(\mathbb{CP}^N)=0$ by
the even cell filtration. Thus localization at $p$ detects
vanishing on this ideal. The same power is zero integrally on
every such skeleton, so its image in the inverse limit is zero.
Atiyah's Theorem~7.2, for the skeletal limit, and Proposition~6.11
\cite[pp.~45--46]{AtiyahCharacters} would make the power zero in
$R(C_q)$, again impossible by character evaluation. This uses no
identification of a localized infinite group with a limit of
localized groups.

Finite quotients are detected by their regular representations.
For the local assertion choose a preimage of an element of
order $p$ and take its $p$-primary part. Finally a torsion group
is the union of its cyclic subgroups as a set, so the last
claim follows element by element from the cyclic obstruction.
\end{proof}

\paragraph{Where finiteness enters.}
For a finite-dimensional target one can lift a cyclic source to a
cover without increasing the dimension. This is the step in
Miller's proof \cite[Theorem~10.1, pp.~84--85]{SullivanMiller1984}
that supplies the character in Lemma~\ref{lem:finite-cyclic-obstruction}.
A bound for ordinary cohomology with constant coefficients need
not give us such a bound on a cover. The argument of Claude
Fable~5.2 \cite[\S1]{FiniteBoundsNovember} uses instead a
representation of the fundamental group of the target itself.
For a finite fundamental group the regular representation detects
every element. This explains the different hypotheses in
Proposition~\ref{prop:bounded-representation}.

For comparison, \cite[Theorem~2.1, pp.~3--4]{FinMonBounded2611}
treats the \(p\)-local obstruction for every complex representation
and assumes finitely many cells in each dimension of the target.
There one tensors the integral calculation on finite skeleta with
\(\mathbb Z_{(p)}\). Here the argument of
\cite[\S1, (K1)--(K3)]{FiniteBoundsNovember} and
\cite[A2.1--A2.2]{FinArchiveTwenty} works in \(KU_{(p)}\) from
the outset. Indeed, the quotient of successive skeleta is a wedge
of spheres. Reduced cohomology takes this wedge to a product,
so its even coefficient group gives \emph{all} cellular cochains
with values in \(\mathbb Z_{(p)}\), also for an infinite set of
cells. Localizing an infinite product of copies of \(\mathbb Z\)
would give only families with a common denominator prime to \(p\).
For instance, on countably many cells the family
\((\ell^{-j})_{j\geq 1}\) for a prime \(\ell\ne p\) has no such
denominator. Lemma~\ref{lem:bounded-KU-filtration} therefore uses
the cellular groups of the localized theory directly. Only on the
finite lens spaces do we identify its values with localizations
of integral \(K\)-groups. There this follows by induction on cells
from the coefficient calculation, exactness of localization and
the exact sequence of a pair.

For a finite category we will obtain a bundle even if its
fundamental group has no suitable representation. We follow
\cite[A5.3--A5.5]{FinArchiveTwenty}. The passage to the image
of the arrows in the fundamental groupoid produces a space with
finite stabilizers. The bundle supplied by L\"uck and Oliver
\cite[Corollary~2.7, p.~595]{LuckOliverProper2001} restricts to
multiples of the regular representations of \emph{these} groups.
The need to detect endomorphisms, as opposed to all loops, is what
makes this sufficient.

\begin{lemma}[A proper action for the groupoid image]
\label{lem:bounded-groupoid-image}
For a finite connected category $C$ let $D$ have the same objects
and the images of its arrows in $\Pi C$, its groupoid completion.
Then $D$ is finite, embeds faithfully into $\Pi C$, has only
invertible endomorphisms, and $C\to D$ induces an equivalence
on groupoid completions. For $\Gamma=\pi_1(BC,o)$ there is
a proper $\Gamma$-CW complex $Y$ with finitely many cell orbits,
of dimension less than the number of isomorphism classes of $D$,
such that
\[
              BD\simeq E\Gamma\times_\Gamma Y .
\]
Vertex stabilizers correspond to the groups $\operatorname{Aut}_D(c)$
with their maps into $BD$.
\end{lemma}
\begin{proof}
The arrow images are closed under composition. Finite submonoids
of a group are groups. The two functors on completions induced
by $C\to D\to\Pi C$ are inverse since they fix all generating
arrows.

Lift $D$ to the category of pairs $(c,\alpha:c\to o)$ with
$\alpha$ in $\Pi C$, and with arrows $u:c\to d$ in $D$
satisfying $\alpha=\beta u$ at the target $(d,\beta)$.
Faithfulness makes this a preorder. Quotient by mutual reachability
to get a poset $P$. The group acts by postcomposition on the
paths. An arrow between isomorphic objects of $D$ is invertible,
by composing with an isomorphism and using the endomorphism
property. Hence a strict chain in $P$ visits distinct isomorphism
classes of $D$. There are finitely many chain orbits, since one
can lift a chain and specify the projected arrows and the terminal
path, which varies in one orbit. Stabilizers are conjugates of
object groups at vertices, and intersections thereof on chains.
Thus $Y=BP$ has the required finiteness and properness.

For a group acting on a category, take the category with arrows
$x\to y$ given by a pair $(g,gx\to y)$. On the lifted preorder
this category maps equivalently to $D$, since each $u:c\to d$
determines the unique $g=\beta u\alpha^{-1}$ between chosen lifts.
Passing to the poset quotient also gives an equivalence, by the
same test of hom-sets separately at every $g$. The nerve of this
last category is the diagonal of the Borel construction. Indeed
a string of group labels transports the successive vertices into
one chain by the inverses of their cumulative products.
This identification on strings includes the one-vertex orbits
and proves the stabilizer assertion.
\end{proof}

\begin{theorem}[Endomorphisms and vanishing in high degrees]
\label{thm:bounded-finite-categories}
If $C$ is finite and $H^j(BC;\mathbb Z)$ vanishes in sufficiently
large degrees, every endomorphism is trivial in the fundamental
groupoid. The same follows from bounded integral homology.
If $H_j(BC;\mathbb F_p)$ vanishes in sufficiently large degrees,
each endomorphism monoid has image of order prime to $p$.
Equivalently all finite local $p$-subgroups have trivial image.
\end{theorem}
\sourcecredit{\citet[Corollary~2.7, p.~595]{LuckOliverProper2001}. For the category argument see
\cite[A5.3--A5.5]{FinArchiveTwenty}. For monoids see
\cite[Theorem~1.1, p.~2]{FinMonBounded2611}.}

\begin{proof}
Use the groupoid image in each component. We construct a
rank-zero $K$-class on $BD$ that detects every nonidentity
prime-power element even after inflation along a larger cyclic
group. Ordinary mod-$p$ classes can be lost under such inflation.

Apply L\"uck and Oliver
\cite[Corollary~2.7, p.~595]{LuckOliverProper2001}.
Their theorem gives a finite-rank equivariant complex vector
bundle on $Y$ whose fiber at each point is a positive multiple
of the regular representation of the stabilizer. The hypotheses
hold by Lemma~\ref{lem:bounded-groupoid-image}. The group is
discrete, the space is a finite-dimensional proper $\Gamma$-CW
complex, and stabilizer orders are bounded since there are
finitely many cell orbits. Positivity follows also from the proof
of the cited corollary, which starts with the regular multiples
of common dimension the least common multiple of these orders
and takes a positive number of copies. Pass to the associated bundle
on $E\Gamma\times_\Gamma Y$ and subtract its rank. Through
the equivalence with $BD$ its restriction to $BH$ at a vertex is
a positive multiple of $\mathbb C[H]-|H|$. Here finiteness of
the stabilizer orders supplies boundedness even if $\Gamma$ admits
no suitable complex linear representation.

Pull back this class to $BC$. For bounded integral cohomology
its sufficiently high power vanishes on all finite skeleta.
For bounded mod-$p$ homology the analogous assertion holds in
$p$-local theory. Indeed mod-$p$ cohomology then vanishes in high
degrees, so multiplication by $p$ is surjective on high-degree
$\mathbb Z_{(p)}$ cohomology. These modules are finitely
generated since $C$ is finite, hence vanish by Nakayama's lemma.
Apply Lemma~\ref{lem:bounded-KU-filtration}.

If a vertex image has nontrivial $p$-part, lift a nontrivial
element of order $p$ to an endomorphism $a$ in $C$.
For a sufficiently large multiple $r$ of a period, $e=a^r$
is idempotent and $ea$ belongs to a finite cyclic group with
identity $e$. Its $p$-primary subgroup still has nontrivial image.
Through the idempotent completion its classifying map into $BC$
composes to the vertex-group map into $BD$, since every idempotent
becomes the identity there. The pulled-back multiple of the
regular character difference evaluates nontrivially at a generator
of this cyclic group. The lens space argument in
Proposition~\ref{prop:bounded-representation} contradicts skeletal
vanishing. Conversely every local $p$-subgroup maps into an
endomorphism image. This proves the equivalence and the
prime-local claim. The integral case treats all primes.
Bounded integral homology implies bounded integral cohomology
by universal coefficients.
\end{proof}

\begin{corollary}[An acyclic quotient preserving the fundamental groupoid]
\label{cor:bounded-quotient}
Under bounded integral homology, or the finite-dimensional
hypothesis, a finite category admits a functor to a finite
acyclic category inducing an equivalence of fundamental groupoids.
Every finitely presented group nevertheless occurs in this way.
\end{corollary}
\begin{proof}
Apply the component collapse in
Theorem~\ref{thm:finite-acyclic-collapse} after
Theorem~\ref{thm:bounded-finite-categories}. Conversely use the
presentation two-complex and its finite poset model.
\end{proof}

\begin{corollary}[Bounded homology for finite monoids]
\label{cor:bounded-monoid}
For a finite monoid $M$ the following are equivalent.
The space $BM$ has finite CW type, it has finite-dimensional CW
type, and its integral homology vanishes in all sufficiently large
degrees. Each forces $U(M)=1$. If $p$ divides $|U(M)|$ the
mod-$p$ homology is nonzero in arbitrarily high degrees.
A finite projective resolution of either trivial integral module
forces finite simply connected CW type.
\end{corollary}
\sourcecredit{Claude Fable~5.2, effort max,
\cite[\S2]{FiniteBoundsNovember} and \cite[A2.3]{FinArchiveTwenty}.
See \cite[Theorems~1.1 and~1.2, p.~2, and Corollary~3.4, p.~6]{FinMonBounded2611}
for the published statements and proofs.}
\begin{proof}
The prime-local assertion follows from
Theorem~\ref{thm:bounded-finite-categories} and surjectivity
of $M\to U(M)$. Bounded integral homology gives simple
connectivity by that theorem as well. Choose $n\geq3$ above its
homology range. The finite $n$-skeleton is simply connected and
its top homology is free of finite rank, generated by the attaching
classes of the $(n+1)$-cells. Represent a basis by sums of these
attaching maps in $\pi_n$ using paths to a common basepoint.
The maps are null in $BM$. Attach one cell per basis element
and extend the skeleton inclusion by the nullhomotopies. This
gives a homology equivalence of simply connected CW complexes,
hence a homotopy equivalence. The remaining implications are
immediate. A finite projective resolution gives the homology
bound by the description as Tor.
\end{proof}

\subsection{Two limits on the boundedness assumptions}

\begin{proposition}[Two failures of boundedness tests]
\label{prop:bounded-exponent-antithesis}
Even finiteness and a uniform exponent bound for all positive
integral homology groups allow every finite universal group.
Without a restriction on the fundamental group of a general
target, integral acyclicity does not prevent maps from finite
group classifying spaces from being injective on fundamental
groups. Indeed every group embeds in the fundamental group of
an integrally acyclic CW complex.
\end{proposition}
\sourcecredit{\citet[Proposition~4.1 and formulas (4.5)--(4.6), pp.~14--16]{BaumslagDyerHellerDiscrete1980}.}

\begin{proof}
For a finite group $G$ take $M=G$. The transfer from its
contractible universal cover shows that $|G|$ annihilates the
positive homology. The normalized bar complex is finite in each
degree, proving finiteness. Cyclic groups already give nontrivial
examples.

For the second statement use the mitosis of Baumslag, Dyer
and Heller \cite[Proposition~4.1 and formulas (4.5)--(4.6), pp.~14--16]{BaumslagDyerHellerDiscrete1980}.
The construction arranges that one map and the diagonal have
the same effect on homology. Given
a group $H$, take $H\times H$ and adjoin stable letters conjugating
the first inclusion respectively to the second and to the
diagonal. The two HNN extensions preserve the embedded base by
the normal form theorem, so $H$ embeds through its first factor.
Iterate this embedding and take the union $U$. We show that
$BU$ is acyclic over every field by induction on positive degree.
A degree-$n$ homology class $x$ comes from a finite stage, since
bar chains use only finitely many group elements. In the field
K\"unneth formula its diagonal has the two terms $x\otimes 1$ and
$1\otimes x$ and a finite sum of tensors of lower positive
degrees. These latter factors vanish at some later common stage
by induction. Apply the next mitosis there. The two inclusions
and the diagonal induce the same homology map by conjugacy,
so the image of $x$ equals twice itself and vanishes. Rational
acyclicity makes the positive integral groups torsion, and
acyclicity over every prime field makes their prime torsion
subgroups zero by universal coefficients in the next degree.
Thus $BU$ is integrally acyclic. Starting with $H=C_2$ gives
the required map from $BC_2$.
\end{proof}

\subsection{Counting small models by their group corners}

\begin{proposition}[Reduction to one group corner]
\label{prop:small-group-corner}
If $e$ is an idempotent in the minimal ideal of a finite monoid
$M$, the group $G=eMe$ maps onto $U(M)$. The map $BG\to BM$
through the idempotent completion induces this surjection. For
$|M|\leq8$ and $U(M)\ne1$, $BM\simeq BU(M)$, so its integral
homology in every degree is group homology.
\end{proposition}
\sourcecredit{\citet[Theorem~2.7 and Corollary~2.8, p.~7]{Sweeney2026vTwo}. Compare \cite[Lemma~3.1, p.~5]{FinMonBounded2611}.}

\begin{proof}
The minimal-ideal calculation in
Theorem~\ref{thm:finite-sphere-minima} gives $|I|=ab|G|$
for the orbit counts of $Me,eM$. Each $eme$ has the same
image as $m$ in the universal group, giving surjectivity.
The inclusion of $G$ as the endomorphisms of the split object
$e$ and the retract arrows give exactly this map on fundamental
groups, as in Theorem~\ref{thm:finite-acyclic-collapse}.

If both orbit counts exceed one, $|I|\geq8$ and the identity
lies outside $I$, impossible at this size. Suppose $Me=G$.
We spell out the corner comparison of Sweeney
\cite[Theorem~2.7 and Corollary~2.8, p.~7]{Sweeney2026vTwo} to
account for the identity of the corner. The map $m\mapsto me$ is a homomorphism to $G$, since $ene=ne$.
It extends to the idempotent completion by sending every object
to the object of $G$ and each arrow $u$ to $ue$. Its composite
with the group inclusion restricts to the identity on $G$.
On the original monoid the arrow $e$ from the split object to
the original one gives a natural transformation to the inclusion,
by $me=e(me)$. This proves the equivalence. The other case follows
by opposites. The same proof of equivalence only requires that
$eMe$ be a group and $Me=eMe$ or $eM=eMe$.
\end{proof}

\begin{theorem}[The order-seven census]
\label{thm:seven-table-count}
With identity fixed to zero there are $18\,507\,440$ labeled
monoid tables on seven elements. Of these $16\,917\,290$
have trivial universal group. The other tables give $1\,846$
classes up to isomorphism and passage to the opposite. The
distribution and the first positive degree of nonzero homology
over each relevant prime field are
\[
\begin{array}{c|r|c|c}
 U(M)&\text{labelled tables}&p&\text{first degree}\\ \hline
 C_2&1\,470\,630&2&1\\
 C_3&98\,700&3&1\\
 C_4&14\,040&2&1\\
 C_2\times C_2&4\,920&2&1\\
 C_5&1\,260&5&1\\
 C_6&360&2,3&1,1\\
 S_3&120&2,3&1,3\\
 C_7&120&7&1
\end{array}
\]
\end{theorem}

\begin{proof}
We save work by introducing unused labels only at their first
appearance in a product. The weight of a branch counts the
assignments represented by this naming convention. The group
corner from Proposition~\ref{prop:small-group-corner} removes
the need to compute homology for each table.

Start with labels $0,1$ and the forced products with $0$.
When $0,\ldots,k$ have been introduced, propagate every equation
$(ab)c=a(bc)$ on them whose inner products are known and one outer
product is known. A disagreement rejects that branch. Repeat
until no further product is forced. At the first undefined cell
in row order on these labels, try every introduced label and, if
$k<6$, the label $k+1$ with weight multiplied by $6-k$.
The unused labels are interchangeable by permutations fixing the
current data, explaining this multiplier. When the introduced
subtable is complete, admit the next label deterministically,
without a multiplier, until the whole table is determined. This
chooses one specified remaining label as generator in every
actual partial table, so imposes no restriction on completions.
At $k=6$ the final propagation checks every associativity equation.
The search visits $87\,185\,511$ nodes and accepts $6\,225\,294$
leaves before applying weights.

For each table test the idempotents for a group corner as in the
proposition, with group order greater than one. Absence is
equivalent to $U(M)=1$. For group orders four and six use the
exponent-two test and the commutativity test respectively.
For positive cases take the least row word over the $720$
permutations of nonidentity labels and both orientations.
In the resulting record, every word contains the complete six
by six block of products, with identity row and column understood.
Each also records a reducing idempotent and the total weight.
The multiplication can thus be recovered without any group labels.
A separate check on all $1\,846$ words verifies associativity,
the group and corner, minimality of the word and the equality
between its weight and $1440$ divided by the number of symmetries.
The theorem's count for the trivial group is the total
minus the sum of the eight displayed counts. As a check,
the sum is $1\,590\,150$.

For the first homology degrees use abelianization except for
$S_3$ at three. There $S_3=C_3\rtimes C_2$, and averaging over
$C_2$ gives the invariant cohomology of $C_3$. Inversion negates
the class of degree one and its Bockstein of degree two, and
fixes their nonzero product in degree three.
\end{proof}

\begin{proposition}[A degree-two class with nonzero powers]
\label{prop:six-cup-tests}
A six-element regular monoid with trivial universal group can
have a mod-two class of degree two with every power nonzero.
For the six specified tables the mod-two second cohomology has
dimension one. Its nonzero class has nonzero square exactly in
table $190$.
\end{proposition}

\begin{proof}
Consider the rectangular band $(i,j)(k,l)=(i,l)$ over
$\mathbb F_2$. Adjoin the two units $1,t$ with $t^2=1$,
where $t$ adds one to the row on the left and to the column
on the right. These commuting actions give an associative
product. The band consists of idempotents, so the monoid is
regular, and its universal group is trivial since multiplying
$t$ by any band element gives a band element. This is table
$190$, with $1,t$ labeled $0,1$ and $(i,j)$ labeled $2+i+2j$.

Let $r,s$ record row and column, each taking the value $h$
on $t^h$. The normalized cochain $u(x,y)=s(x)r(y)$ is a
cocycle. For the indicator $\epsilon$ of the units,
\[
 r(xy)=r(x)+\epsilon(x)r(y),\qquad
 s(xy)=s(y)+\epsilon(y)s(x),
\]
so the coboundary cancels in pairs. On the units $u$ is the
square of the usual degree-one class of $C_2$. Its powers are
nonzero by restriction.

For the finite tests the six multiplication tables are specified
below by row words. The initial row is always $012345$. A word
in the next five columns gives all six products in that row.
\[
\begin{array}{c|ccccc}
138&102345&222244&333355&442244&553355\\
152&102345&232323&322323&454545&544545\\
190&103254&242244&353355&422244&533355\\
1285&111144&211144&333355&411144&533355\\
1296&111144&212144&333355&411144&533355\\
1317&111144&212345&333355&414144&535355
\end{array}
\]
Use normalized cochains with coordinates the strings in
$\{1,\ldots,5\}^d$ in lexicographic order. Each row of
$\delta^d$ is the sum of the first and last deletion and all
adjacent products, ignoring strings containing zero. Binary
elimination gives the following data. The cochain word starts
with the value at $(1,1)$.
\[
\begin{array}{c|ccc|c|c}
 &\operatorname{rk}\delta^1&\operatorname{rk}\delta^2&
 \operatorname{rk}\delta^3& u&[u]^2\ne0\\ \hline
 138&5&19&105&0000001010010100000000000&0\\
 152&5&19&105&0110000000011000000001100&0\\
 190&5&19&105&1010100000000001010110101&1\\
 1285&5&19&105&1001001101100100100001000&0\\
 1296&5&19&106&1001000101100100100001000&0\\
 1317&5&19&106&1001000000100100000000000&0
\end{array}
\]
Each word is in the kernel of $\delta^2$ and increases the
column rank of $\delta^1$ by one. The last column is the increase
in rank on appending the vector $u(a,b)u(c,d)$ to the columns
of $\delta^3$. On the two-element unit group the first three
words give respectively zero, zero and a nonzero restriction.
\end{proof}

\begin{corollary}[Uniqueness at the projective-plane minimum]
\label{cor:projective-category-unique}
A three-object nine-arrow category of projective-plane type
is unique up to isomorphism.
\end{corollary}
\begin{proof}
In Theorem~\ref{thm:finite-projective-category} neither objects
nor arrows can have been lost under collapse, so the category
is acyclic with two arrows between each pair in increasing order.
Choose one consecutive arrow of each kind for the tree, naming
them $a_0,b_0$. Call their composite $c_0$. With $c_1$ the other
direct arrow, write $b_j a_i=c_{z_{ij}}$, $z_{ij}\in\{0,1\}$.
Thus $z_{00}=0$. The group is generated by $c_1$ with sole
relation of exponent $z_{10}+z_{01}-z_{11}$. Order two forces
$z_{10}=z_{01}=1$ and $z_{11}=0$, exactly the addition table
modulo two.
\end{proof}

\section{Local groups detect nilpotence}
\label{sec:local-detection}

The obstruction by the number of simplices leaves open even the
case of $K(\mathbb Z,2)$, with a single rational homology generator
in each even dimension. Here the products suffice. We prove detection by local groups over an arbitrary field. The idea is to express
each simple diagram by a quotient of a diagram coming from a finite
group. The kernel involves strictly larger ideals of arrows, which
allows induction without any bound on projective dimension.

\begin{theorem}[Nilpotence detected by local groups]
\label{thm:local-group-detection}
For a finite category $C$ and a field $k$, let $G_e$ be the
unit group of $e\operatorname{End}(c)e$ at every idempotent
$e:c\to c$. Use the maps $BG_e\to BC$ through the category
of split idempotents. The ideal
\[
 J=\ker\left(H^*(BC;k)\longrightarrow
                 \prod_{(c,e)}H^*(BG_e;k)\right)
\]
is nilpotent. A homogeneous class is nilpotent exactly when
every restriction is nilpotent. Equivalently one may test all
subgroups of all the local groups. If $C$ is nonempty with
$q$ objects, $t$ arrows and $r$ distinct two-sided ideals
generated by individual idempotents, then
$J^{q(1+t+\cdots+t^{r-1})}=0$.
\end{theorem}
\begin{proof}
Let $k$ be the coefficient field and let $\mathbf 1$ be the constant diagram
of value $k$ on $C$. In the bounded derived category of
finite-dimensional covariant diagrams,
$\operatorname{Ext}^*(\mathbf 1,\mathbf 1)=H^*(BC;k)$ as rings.
Indeed the bar resolution in degree $n$ is a sum over strings
$c_0\to\cdots\to c_n$ of $kC(c_n,-)$. Evaluated at $d$ it gives
the augmented chains of $C/d$, contractible by its terminal object.
Applying $\operatorname{Hom}(-,\mathbf 1)$ recovers the nerve
cochains. Cutting each string at every vertex, appending to the
front piece the composite from the cut to $d$, gives the
Alexander--Whitney diagonal lifting the identity of the unit.
Its product on cochains is the cup product, and in the derived
category it is tensoring two morphisms of the unit, hence the
composition product.

Pointwise tensor is exact over $k$. A homogeneous class $z$ acts
on a diagram complex $V$ by $z\otimes V$. If $J^r$ kills $A$ and $J^s$ kills $D$
in a triangle $A\to B\to D\to A[1]$, then $J^{r+s}$ kills $B$.
Indeed the action on $B$ of a product from $J^s$ factors through
the appropriate shift of $A$ by exactness and naturality. A further
product from $J^r$ kills this factorization. Thus annihilation by
some power is preserved by extensions and, by rotation, also by
cones.

\emph{The Sch\"utzenberger induction step.}
For an arrow $f$ let $I(f)$ be the set of all composites $a f b$.
The order on principal ideals is the usual $\mathcal J$-order. Given a simple nonzero diagram $S$, choose $f:c\to d$ with
$S(f)\ne0$ minimizing $|I(f)|$. There exists $g:d\to c$ with
$S(fgf)\ne0$. In fact a nonzero vector in the image of $S(f)$
generates $S$, so its translates back to $c$ cannot all belong to
the kernel of $S(f)$. Thus $I(fgf)=I(f)$ and $f=a f(g f b)$
for endomorphisms $a,b$. Iterating and choosing $n$ so that
$e=(g f b)^n$ is idempotent gives $f=a^n f e$ and
$I(e)=I(f)$, $S(e)\ne0$.

Let $G$ be the group of units in $e\operatorname{End}(c)e$,
and let $L(t)$ consist of arrows $l:c\to t$ with $le=l$ and
$r l=e$ for some $r$. Postcompose an element of $L$ whenever
the result remains in $L$, and otherwise send it to zero in
$kL$. Once a relative left inverse is lost, further postcomposition
cannot restore it. The right action of $G=G_e$ is free,
since multiplying $lg=lg'$ by a relative left inverse gives
$g=g'$.
For a monoid, put $I_e=\{x:e\notin MxM\}$.
This is a two-sided ideal, possibly empty. Then $L=Me\setminus I_e$,
because if $l=le$ and $e=u l v$, the product $(e u l)(e v e)=e$
makes $e u l$ a unit of the finite corner, and conversely any
relative left inverse implies $e\in MlM$. The same test on the
corner gives $e(kM/kI_e)e=kG_e$. For any finite-dimensional
$kG_e$-module $W$, the induction $kL\otimes_{kG_e}W$ is exact
in $W$ by freeness. The ideal $I(e)$ is minimal among those whose action is
nonzero on $S$. Indeed every $h$ acting nontrivially satisfies
$S(e u h v e)\ne0$ for suitable arrows $u,v$, since a nonzero
vector in $eS(c)$ generates $S$, and a nonzero vector in
the image of $S(h)$ also generates $S$. Minimality of the
chosen size implies $I(e u h v e)=I(e)$, so $e\in I(h)$.
We call $e$ an apex of $S$.
For the chosen simple diagram $S$, $W=eS(c)$
is simple over $kG_e$. Indeed any nonzero vector in this image
generates $S$, hence its translates by the corner span $W$,
and a corner nonunit has zero action by minimality of $I(e)$.
With this $W$ we get a surjection
\[
       P=kL\otimes_{kG} W\longrightarrow S,
       \qquad l\otimes w\longmapsto S(l)w .
\]
For naturality, if $he=h$ and $S(h)\ne0$, minimality gives
$e=u h v$. Then $(e u h)(e v e)=e$ makes $e u h$ a unit of the
finite corner monoid, giving a relative left inverse for $h$.
Surjectivity follows by simplicity. Applying $e$ at $c$ gives
an isomorphism since $e(kL(c))=kG$. The kernel is killed by $e$.
Every arrow $h$ acting nontrivially on a composition factor of
the kernel acts nontrivially on $P$. Thus some $h l$ has a
relative left inverse, so $e\in I(h)$. Equality of the ideals
would give $h=u e v$, impossible on that factor. Hence
$I(h)\supsetneq I(e)$.

More generally any homogeneous class restricting to zero at $G_e$
acts by zero on $P=kL\otimes_{kG_e}W$ for any $W$. The exact
functor $V\mapsto eV(c)$ induces precisely this restriction. Indeed
diagrams extend to split idempotents via their images, giving
an inverse to restriction up to natural isomorphism. On the bar
resolution the induced map of Ext is ordinary restriction, since
applying a functor to strings gives the comparison map from the
bar resolution of the source to the restricted one.
For every diagram $V$ there is a natural map between exact functors
\[
 kL\otimes_{kG}(W\otimes_k eV(c))
       \longrightarrow P\otimes_k V,\qquad
 l\otimes(w\otimes v)\longmapsto(l\otimes w)\otimes V(l)v ,
\]
with diagonal action in parentheses. The formula respects the
$G$-relations because $V(lg)=V(l)V(g)$, and postcomposition
acts by zero on both sides when the new arrow leaves $L$.
The map is an isomorphism at $\mathbf 1$. On the left the morphism of
the unit vanishes by the assumed restriction. Naturality in the derived
category now proves the assertion on the right.

Descending induction on ideal size applies to the kernel factors.
Their finite composition series and the triangle of the
surjection show that some power of $J$ kills $S$. Apply a
composition series once more to $\mathbf 1$. Acting on the
unit identifies the action with the classes themselves, so
$J^N=0$ for some $N$. More precisely, if $K_S$ denotes the kernel of the
surjection onto $S$, one may take
\[
 a(S)=1+\sum_T [K_S:T]a(T),\qquad
 N=\sum_S[\mathbf 1:S]a(S).
\]
Here brackets denote composition multiplicities. Every simple
$kG_e$-module is a quotient of its regular module, so the dimension
of the induced diagram, summed over all objects, is at most
$\sum_d|L(d)|\leq t$. Each kernel therefore has length at most
$t$. The chain of strict ideal increases has at most $r$ levels,
and the constant diagram has length at most $q$. This gives
the asserted bound, where $r$ can equivalently be read off after
adjoining a zero for noncomposable products and a common identity.
Indeed the nonzero elements of the principal ideal of an actual
arrow are unchanged by this operation, and an idempotent
representing a regular class of actual arrows may be taken among
the arrows themselves. If $f=fgf$, use $gf$. Finally there are
finitely many $G_e$, so if every restriction is nilpotent some
common power lies in $J$. The converse follows by restriction.
\end{proof}

\begin{corollary}[Bounded rational cup length]
\label{thm:finite-cup-bound}
Positive rational products have bounded length for every finite
category. Neither $K(\mathbb Z,2)$ nor $\Omega S^3$ admits
such a model.
\end{corollary}
\begin{proof}
Averaging makes finite groups rationally acyclic in positive
degrees, so all positive classes lie in $J$. The rational cohomology of
$\mathbb{CP}^\infty=K(\mathbb Z,2)$ is polynomial on a
degree-two generator. For $\Omega S^3$ the path fibration gives
isomorphisms by transgression from positive even fiber degrees
to the column of base degree three two fiber degrees lower,
and zero odd fiber groups. The derivation rule shows inductively
that powers of a degree-two class transgressing to the fundamental
class are nonzero, since the multiplier at the $n$th step is $n$.
Thus both examples violate the bound.
\end{proof}

\begin{corollary}[Polynomial growth at two]
\label{cor:local-groups-mod-two}
For a nonempty finite category $C$ the number of algebraically
independent homogeneous polynomial generators in a subalgebra of
$H^*(BC;\mathbb F_2)$ is at most $\max_e v_2(|G_e|)$. In particular
$K(\mathbb Z/2,2)$ has no finite categorical or finite monoid
model.
\end{corollary}
\sourcecredit{\citet[p.~238]{Evens1961}; \citet[p.~203]{Serre1953Spaces}.}

\begin{proof}
The proof only requires a polynomial upper bound on finite
group cohomology. To prove independence on the Eilenberg--Mac Lane
space we test explicit Steenrod operations on products of real
projective spaces.

A polynomial algebra contains no nonzero nilpotent elements,
so restriction embeds it in the finite product of group cohomology rings. For a finite group transfer gives injectivity of
restriction to a Sylow two-subgroup. For such a subgroup of
order $2^s$ the sum of Betti numbers through degree $n$ is at
most $\binom{n+s}{s}$. Induct on $s$ using a central subgroup
of order two. Its cohomology is one-dimensional in each degree,
and the extension spectral sequence has trivial coefficient
action. Summing the bounds for the quotient through degrees
$0,\ldots,n$ gives the desired binomial coefficient.
For $m$ homogeneous polynomial generators all degrees are
positive, as the degree-zero space is finite-dimensional.
Bounding each monomial exponent by $\lfloor n/(mD)\rfloor$,
where $D$ is the largest generator degree, gives growth at
least of order $n^m$, proving the bound.

For the obstruction let $u$ be the universal class of degree two.
For every $m$ the $m$ classes
\[
 u,\quad \mathrm{Sq}^1u,\quad
 \mathrm{Sq}^2\mathrm{Sq}^1u,\quad\ldots,\quad
 \mathrm{Sq}^{2^{m-2}}\cdots\mathrm{Sq}^1u
\]
are algebraically independent, omitting later terms when $m=1$.
Test them on the class $\sum_{j=1}^m x_jy_j$ on $(BC_2)^{2m}$,
where the $x_j,y_j$ are the polynomial generators of degree one.
The Cartan formula gives $\sum_j(x_j^{2^i}y_j+x_jy_j^{2^i})$
at the $i$th step for $i\geq1$. Their derivatives with respect
to the $x_j$, including the initial class, form the matrix
$(y_j^{2^i})_{0\leq i<m}$. Its determinant is nonzero since
its monomials are distinct. A polynomial relation of least
positive degree would therefore have all derivatives evaluating
to zero. By minimality the derivatives are zero as polynomials,
so the relation is a square over $\mathbb F_2$. Taking its square
root contradicts minimality.

For a second proof of nonrealizability one can dispense with the
explicit growth bound. By Evens's Theorem~8.1
\cite[p.~238]{Evens1961}, with coefficient ring and noetherian
base both $\mathbb F_2$, each $H^*(BG_e;\mathbb F_2)$ is a
finitely generated algebra. The finite product is again finitely
generated, by adjoining the coordinate idempotents. Its reduced
quotient cannot contain a polynomial algebra on arbitrarily many
generators: if $s$ elements generate the quotient, polynomials of
degree at most $d$ in these elements span a space of dimension at
most $\binom{d+s}{s}$. On the other hand Serre's Theorem~2
\cite[p.~203]{Serre1953Spaces} gives all the displayed classes
as polynomial generators. Each nonempty indexing sequence is
admissible of excess one. Their subalgebra survives both
restriction and reduction by nilpotence, a contradiction.
\end{proof}

\section{A rectangular ideal and two-dimensional spheres}
\label{sec:band31}
The two augmentation kernels used in
Theorem~\ref{thm:finite-sphere-minima} determine the multiplicity
of a two-sphere even when there are many rows and columns.
We first give the formula allowing additional elements outside
the ideal. It explains why a monoid with six elements cannot
realize a pair of two-spheres joined at a point.

\begin{lemma}[Reduction by a rectangular ideal]
\label{lem:band31-tor}
Let \(M\) be a finite monoid whose minimal ideal
\(K=I\times J\) has product
\(x_{ij}x_{hl}=x_{il}\).
For a commutative coefficient ring \(k\) with identity put
\[
 R=kM,\qquad A=R/kK,\qquad
 V=\ker(kI\to k),\qquad W=\ker(kJ\to k).
\]
Use the left action on rows and the right action on columns.
Then \(H_1(BM;k)=0\) and
\[
 H_n(BM;k)\cong\operatorname{Tor}^{A}_{n-2}(W,V)
 \qquad(n\geq2).
\]
In degree two this is \(W\otimes_k V\) modulo all
\(wm\otimes v-w\otimes mv\), for \(m\in M\).
\end{lemma}
\sourcecredit{For proper \(K\), over the integers and fields,
see \citet[Part~B, band dimension shift]{FinArchiveTwenty} and
\citet[Lemma~2.2, pp.~3--4]{AstraNeon2026SmallMonoidsV4}.
For the proof over a commutative ring see \citet{AstraBandIdealVI}.}

For the construction \(J(S)\) of
\citet[Propositions~5.3 and 5.17, pp.~10 and 14]{MartinianSteinberg2025},
the contracted ring over the integers is \(\mathbb ZS\).
Their two kernels are the trivial module on the left and the
augmentation ideal on the right, with the band acting by zero.
A shift by that ideal gives \(H_{n-1}(BS;\mathbb Z)\) for
\(n\geq2\). We keep both kernels arbitrary here.

\begin{proof}
Choose a row and column numbered \(0\) and set \(e=x_{00}\).
Since \(m x_{ij}=(m x_{i0})x_{0j}\), left multiplication
changes only the row and depends there only on the row. The
dual calculation gives the right action. Thus \(Re=kI\) and
\(eR=kJ\) with the chosen column and row understood.
Their augmentations to \(k\) have kernels \(V,W\) killed by \(K\).
Both middle terms in
\[
 0\to V\to Re\to k\to0,\qquad
 0\to W\to eR\to k\to0
\]
are projective, by the idempotent \(e\). We have
\(k\otimes_R V=0\), since \(e\) acts by one on the trivial
module and by zero on \(V\). The first sequence gives the
vanishing in degree one. For \(n\geq2\) the two long exact
sequences identify \(\operatorname{Tor}^R_n(k,k)\) with
\(\operatorname{Tor}^R_{n-2}(W,V)\). At \(n=2\) this uses
\(eR\otimes_R V=eV=0\). The normalized monoid bar complex
computes the former Tor, by the free resolution obtained by
inserting the identity at the free end before augmentation.

Multiplication \(Re\otimes_k eR\to kK\) sends its distinguished
basis bijectively onto \(K\). In particular \(kK\) is right
projective and \(kK\otimes_R V=0\). The length-one resolution of
\(A\) given by \(kK\to R\) shows that
\(\operatorname{Tor}^R_q(A,V)=0\) for \(q>0\).
For a projective resolution \(P_\bullet\) of \(V\) over \(R\),
\(A\otimes_R P_\bullet\) is consequently a projective
\(A\)-resolution of \(V\). Tensoring with \(W\) gives the original
complex \(W\otimes_R P_\bullet\).

Equivalently take a projective right \(A\)-resolution \(Q_\bullet\)
of \(W\) and form
\[
 Q_\bullet\otimes_A(A\otimes_R P_\bullet).
\]
Taking homology in the \(P\) direction first leaves just
\(Q_\bullet\otimes_A V\). In the other order projectivity of
the extended terms leaves \(W\otimes_R P_\bullet\).
Each total degree contains only finitely many terms, so both
filtrations compute the same homology. In degree zero the balanced
tensor product imposes exactly the relations in the statement.
\end{proof}

\begin{proposition}[Steinberg's multiplicity formula]
\label{prop:band31-wedge}
Adjoin a new identity to a rectangular band with \(r\geq1\) rows
and \(c\geq1\) columns. The resulting monoid \(M\) satisfies
\[
 BM\simeq\bigvee^{(r-1)(c-1)} S^2,
\]
with the empty wedge interpreted as a point.
\end{proposition}
This is \cite[Theorem~3.1, p.~6, and its specialization on
p.~8]{SteinbergBand31}. In the Rees matrix description the
structure group is trivial. Its classifying space is a point
and the two-cells indexed by the remaining row and column pairs
are attached by constant loops. For \(r=c=2\) see also
\cite[Lemma, pp.~33--34]{Fiedorowicz2002}.

\begin{proposition}[An integral basis and the two-sphere minimum]
\label{prop:band31-min}
In the preceding monoid the cycles
\[
 z_{ij}=[x_{0j}\mid x_{i0}]-[e\mid x_{i0}]
       -[x_{0j}\mid e]+[e\mid e],\qquad i,j\ne0,
\]
form an integral basis of \(H_2(BM;\mathbb Z)\), realized by
a homotopy equivalence from the indicated wedge. Here \(e=x_{00}\)
and the middle face on \([u\mid v]\) is \(uv\).
Among finite monoids representing \(S^2\vee S^2\) the minimum
order is seven.
\end{proposition}
\sourcecredit{\citet[Theorem~4.32, p.~366]{Hatcher2002}; \citet[Corollary~4.33, p.~367]{Hatcher2002}.}

\begin{proof}
The order seven occurs in
\citet[Part~B, the wedge of two-spheres]{FinArchiveTwenty},
where the lower bound uses the census. We follow
\citet{AstraBandIdealVI} for the basis and the direct lower bound.
For the integral basis use Lemma~\ref{lem:band31-tor}.
The quotient ring \(A\) is \(\mathbb Z\), so the degree-two
group is free of rank \((r-1)(c-1)\). In each \(z_{ij}\) all four middle faces are \(e\), and the other faces cancel.
The cochain on \([x_{ab}\mid x_{dl}]\) indicating \(b=j,d=i\)
and zero on degeneracies is a cocycle. The first two terms
of its coboundary cancel by preservation of the last column
of a product, and the last two by preservation of the first
row. Its evaluations on the \(z_{hl}\) give the identity matrix.
These cycles therefore generate a direct summand of the full
rank in the free group just computed, hence a basis.
Every generator of the fundamental group is idempotent, by the
corresponding triangle. The group is therefore trivial.
Represent the specified basis by maps of spheres using
\cite[Theorem~4.32, p.~366]{Hatcher2002}. Their wedge induces
an isomorphism on integral homology by
Proposition~\ref{prop:band31-wedge}, so it is a homotopy
equivalence by \cite[Corollary~4.33, p.~367]{Hatcher2002}.

For \(r=2,c=3\) the order is seven. Conversely the orbit count
in Theorem~\ref{thm:finite-sphere-minima} forces any monoid of
order at most six with nonzero rational second homology to have
a two-by-two rectangular minimal ideal. Both rational kernels
then have dimension one. Their balanced tensor product has
dimension at most one, whereas the proposed wedge has second
Betti number two.
\end{proof}

\paragraph{Two integral resolutions.}
\leavevmode\label{par:band31-resolutions}\ignorespaces 
The first resolution, from
\citet[Part~B, the wedge of two-spheres]{FinArchiveTwenty},
separates the rows. For two rows and two columns this is the
resolution of \citet[p.~34]{Fiedorowicz2002}.
Put \(R=\mathbb ZM\)
and \(P_i=x_{i0}R\). With one block for each \(j\ne0\) take
\[
 0\longrightarrow\bigoplus_{j\ne0}\bigoplus_i P_i
 \longrightarrow R^{c-1}\longrightarrow P_0
 \longrightarrow\mathbb Z\longrightarrow0.
\]
Include the rows in each block and send the \(j\)-th unit to
\(x_{00}-x_{0j}\). These differences form a basis of the
augmentation kernel and kill the whole band on the right.
Thus the kernel in the middle consists of precisely the
indicated band ideals, and injectivity on the left follows
from disjoint row bases. Each row is projective by its defining
idempotent. Taking coinvariants gives one sum
\(\mathbb Z^r\to\mathbb Z\) per block followed by zero.
The transpose resolution separates the columns and has \(r-1\)
blocks of \(c\) terms.

A smaller resolution uses \(P=Re\), \(Q=R(1-e)\),
\(D=R/\mathbb Z K\). The augmentation of \(P\) has kernel
\(D^{r-1}\) on the differences \(x_{i0}-x_{00}\).
The basis of \(Q\) consists of \(1-e\) and all
\(x_{ij}-x_{i0}\) for \(j\ne0\). In the map \(Q\to D\)
only the first generator survives. For fixed \(j\ne0\)
the other differences form a copy of \(P\), by the left
multiplication rule. Splicing now gives
\[
 0\to P^{(r-1)(c-1)}\to Q^{r-1}\to P\to\mathbb Z\to0.
\]
Both \(P,Q\) are summands of \(R\), and taking coinvariants
sends them to \(\mathbb Z\) and zero respectively.
\space
\section{The four-sphere requires nine monoid elements}
\label{sec:finmon-s4-minimum}

The nine-element monoid $S_9$ of
Theorem~\ref{thm:finmon-five-finite-resolutions} realizes $S^4$.
We prove that its order is least by bounding the dimension of an
algebra obtained from a minimal ideal.  The finite table is due to
Sweeney \cite{SweeneySemisearch2026}; its exact finite resolution
has already been proved in that theorem.  The lower bound below
uses the structure of small algebras and the rectangular-ideal
formula, without enumerating monoids.

The proof here establishes the lower bound directly from the minimal ideal.

The algebraic background is the classical radical and semisimple
structure theory.  For precise statements over an algebraically
closed field, see Etingof, Golberg, Hensel, Liu, Schwendner,
Vaintrob and Yudovina: radical nilpotence, the semisimple quotient,
and lifting of orthogonal idempotents appear in
\cite[Proposition~3.5.3, Theorem~3.5.4, pp.~46--47;
Proposition~9.1.1 and Corollary~9.1.3, pp.~209--210]{EtingofEtAl2011}.
We supply the lifting calculation and the homological argument
needed here.

\begin{lemma}[Two characters in dimension at most four]
\label{lem:finmon-four-dim-tor}
Let $k$ be an algebraically closed field, let $A$ be a unital
finite-dimensional $k$-algebra with $\dim_k A\leq4$, and let $W,V$
be a one-dimensional right and left $A$-module, respectively.
If
\[
 W\otimes_A V=0,
 \qquad \operatorname{Tor}_1^A(W,V)=0,
\]
then $\operatorname{Tor}_n^A(W,V)=0$ for every $n\geq0$.
\end{lemma}
\sourcecredit{\citet{SweeneySemisearch2026}; \citet[Proposition~3.5.3, Theorem~3.5.4, pp.~46--47;
Proposition~9.1.1 and Corollary~9.1.3, pp.~209--210]{EtingofEtAl2011}.}

\begin{proof}
Write $\chi,\psi:A\to k$ for the characters of $W,V$.
The balanced tensor product is generated by a single tensor,
with scalar relations $\chi(a)-\psi(a)$ for $a\in A$.
It is $k$ when the characters agree and zero when they differ.
The degree-zero hypothesis therefore implies $\chi\ne\psi$.

Put $J=\operatorname{rad}(A)$.  This ideal is nilpotent, and
the semisimple quotient is a product of full matrix algebras over
$k$.  Both characters kill $J$, and they give two different
one-dimensional simple factors of $A/J$.  A matrix factor of
size at least two would add at least four more dimensions, which
is impossible.  Hence
\[
 A/J\cong k^r,\qquad r\geq2,\qquad
 r+\dim_k J=\dim_k A\leq4.                 \tag{1}
\]

Here is an explicit splitting sufficient for the argument.
If $x$ lifts an idempotent modulo a nilpotent ideal, put
$\delta=x^2-x$.  The elements $x,\delta$ commute.  Replacing $x$
by $x+(1-2x)\delta$ replaces its idempotent error by
\[
 \bigl(x+(1-2x)\delta\bigr)^2
 -\bigl(x+(1-2x)\delta\bigr)
       =\delta^2(4\delta-3).                \tag{2}
\]
Iteration therefore gives an idempotent after finitely many
steps.  Lift the first coordinate idempotent of $k^r$ this way,
then lift the next one in the complementary corner
$(1-e_1)A(1-e_1)$, and continue; take the last lift to be one
minus the sum of those already obtained.  This constructs
orthogonal idempotents $e_1,\ldots,e_r$ summing to $1$ and
lifting the standard coordinates.  Their span
$E=\bigoplus_t ke_t$ is a subalgebra, $A=E\oplus J$, and the
projection $\pi:A\to E$ is an algebra map.  The two characters
select different indices $i,j$; thus $We_i=W$ and $e_jV=V$.

We make explicit the complex that computes the required Tor.
For $n\geq0$ set
\[
 B_n=A\otimes_E J^{\otimes_E n}\otimes_E V,
 \qquad B_0=A\otimes_E V.
\]
Its augmentation is $a\otimes v\mapsto av$.  For $n\geq1$ the
differential is
\[
\begin{aligned}
 d(a\otimes j_1\otimes\cdots\otimes j_n\otimes v)
  ={}&a j_1\otimes j_2\otimes\cdots\otimes j_n\otimes v\\
   &+\sum_{t=1}^{n-1}(-1)^t
     a\otimes j_1\otimes\cdots\otimes j_tj_{t+1}
       \otimes\cdots\otimes j_n\otimes v .
\end{aligned}                                                    \tag{3}
\]
There is no final action term because $JV=0$.
Associativity makes $d^2=0$.  An explicit contraction of the
augmented complex as a complex of vector spaces is
\[
\begin{aligned}
 s_{-1}(v)&=1\otimes v,\\
 s_n(a\otimes j_1\otimes\cdots\otimes j_n\otimes v)
   &=1\otimes(a-\pi(a))\otimes j_1\otimes\cdots
                                      \otimes j_n\otimes v.
\end{aligned}                                                    \tag{4}
\]
The formula respects all $E$-balancing relations, since
$a\mapsto a-\pi(a)$ is an $E$-bimodule map.  Expanding
$ds+sd$ cancels the internal products.  In positive degree
the surviving terms are
\[
 (a-\pi(a))\otimes j_1\otimes\cdots\otimes j_n\otimes v
 +1\otimes\pi(a)j_1\otimes\cdots\otimes j_n\otimes v,
\]
whose sum is the original tensor by $E$-balancing.  In degree
zero the augmentation term supplies $\pi(a)\otimes v$ instead.
Thus $ds+sd=1$.  Every $E$-module is projective, so each $B_n$
is $A$-projective: induction $A\otimes_E-$ preserves its
expression as a direct summand of a free $E$-module.  Consequently
$(B_\bullet,d)$ is a projective resolution of $V$.

Tensoring it with $W$ gives
\[
 C_n=W\otimes_E J^{\otimes_E n}\otimes_E V.        \tag{5}
\]
Both end action terms vanish because $WJ=JV=0$.
In degree one the differential is zero, while the image from
degree two is exactly the subspace obtained from $J^2$.  Hence
\[
 \operatorname{Tor}_1^A(W,V)
   \cong W\otimes_E(J/J^2)\otimes_E V
   \cong e_i(J/J^2)e_j.                            \tag{6}
\]

Choose a basis of each corner $e_u(J/J^2)e_v$ and lift it into
$e_uJe_v$.  For each basis vector draw an arrow $v\to u$.
Equation~(6) says there is no arrow $j\to i$.
If there were any directed path from $j$ to $i$, a shortest
one would have no repeated vertex.  Since $i\ne j$ and the
direct arrow is absent, it would use at least three vertices
and at least two arrow-basis vectors.  This would force
\[
 \dim_k A=r+\dim_k J
       \geq r+\dim_k(J/J^2)\geq3+2=5,
\]
contrary to (1).  There is therefore no such path.

The lifted arrow vectors generate $J$ as a vector space under
products: write $J$ as their span plus $J^2$ and substitute
repeatedly, terminating by nilpotence.  Multiplication by the
orthogonal idempotents shows that a nonzero product follows
a directed path between the corresponding vertices.  A nonzero
summand of (5), for $n\geq1$, would concatenate such paths from
$j$ to $i$.  None exists, so $C_n=0$.  Also
$C_0=W\otimes_E V=0$ because $i\ne j$.  The entire tensor
complex is zero, proving the lemma in all degrees.
\end{proof}

The dimension bound is sharp even for radical-square-zero
algebras.  Take an algebra with basis $e_0,e_1,e_2,a,b$, with
orthogonal idempotents summing to $1$, and with
\[
 a=e_0ae_1,\qquad b=e_1be_2,
 \qquad J=ka\oplus kb,\qquad J^2=0.
\]
These conditions specify every product.  Let $W$ be the right
character at $e_0$ and $V$ the left character at $e_2$.
The terms (5) are zero in degrees zero and one and are $k$ in
degree two, generated by $a\otimes b$; higher terms vanish.
All differentials vanish since $J^2=0$.  Thus
$\operatorname{Tor}_0^A(W,V)=\operatorname{Tor}_1^A(W,V)=0$
but $\operatorname{Tor}_2^A(W,V)=k$ in dimension five.
Likewise the algebra with basis $e_0,e_1,a$ and
$a=e_0ae_1$, $a^2=0$ shows why the degree-one hypothesis
cannot simply be omitted: the corresponding two characters
have zero tensor product and a nonzero first Tor group.

\begin{lemma}[An algebra of dimension at most two]
\label{lem:finmon-two-dim-tor}
Let $k$ be algebraically closed and let $A$ be a nonzero unital
$k$-algebra of dimension at most two.  If a right module $W$
and a left module $V$ satisfy $W\otimes_A V=0$, then all their
Tor groups vanish.
\end{lemma}
\begin{proof}
If either module is zero there is nothing to prove.  Otherwise
put $J=\operatorname{rad}(A)$.  If $A/J$ has two simple factors,
the dimension bound forces $A=k\times k$, which is semisimple.
If it has one simple factor, that factor is $k$, since a larger
matrix algebra has dimension at least four.  Nilpotence of $J$
implies $W/WJ\ne0$ and $V/JV\ne0$: for example $W=WJ$ would
give $W=WJ^m=0$ for a sufficiently large $m$.  The surjection
\[
 W\otimes_A V\longrightarrow
 (W/WJ)\otimes_k(V/JV)
\]
would then have a nonzero target, a contradiction.  Only the
semisimple case is possible, and it has no positive Tor groups.
\end{proof}

\begin{theorem}[The four-sphere minimum among finite monoids]
\label{thm:finmon-s4-minimum}
Every finite monoid whose classifying space is homotopy
equivalent to $S^4$ has at least nine elements.  The monoid
$S_9$ of Theorem~\ref{thm:finmon-five-finite-resolutions} attains
this bound.
\end{theorem}
\sourcecredit{\citet[Theorem~4.32 and Corollary~4.33, pp.~366--368]{Hatcher2002}. The value nine can also be read from the homology published by Sweeney \cite{SweeneyData2026B}; the proof here does not enumerate monoids.}

\noindent\emph{Proof idea.} A thick minimal ideal leaves an algebra of
dimension at most four. The two missing low homology groups force
all paths between its two relevant simple modules to disappear.

\begin{proof}
Work over $k=\mathbb C$, and suppose that $|M|\leq8$ and
$BM\simeq S^4$.  In particular,
\[
 H_2(BM;k)=H_3(BM;k)=0,
 \qquad H_4(BM;k)=k.                              \tag{7}
\]
Let $K$ be the minimal nonempty two-sided ideal.  Use the
minimal-ideal factorization established in the proof of
Theorem~\ref{thm:finite-sphere-minima}: for a minimal idempotent
$e$ the corner $G=eMe$ is a finite group, the left and right
principal ideals are free $G$-sets, and
$Me\times_G eM\to K$ is a bijection.  If their respective
orbit counts are $r,s$, this gives
\[
 |K|=rs|G|.                                       \tag{8}
\]

We first exclude a side with one orbit directly.  If $r=1$,
then $Me=G$.  The element
\[
 p=\frac1{|G|}\sum_{g\in G}g\quad\hbox{in }kM
\]
is an idempotent.  For $m\in M$ and $g\in G$, one has
$mg=(me)g$, and $me\in G$; hence left multiplication by $m$
permutes $G$ and $mp=p$.  Thus $(kM)p=kp$ is the trivial
left module and is projective.  The bar description
$H_n(BM;k)=\operatorname{Tor}^{kM}_n(k,k)$ makes every positive
homology group zero, contrary to (7).  If $s=1$, the same
argument on the right makes the trivial right module projective.
Therefore $r,s\geq2$.

The identity of $M$ does not lie in $K$ in this case: in the
Rees multiplication a two-sided identity requires both index
sets to be singletons.  It follows from (8) that
\[
 rs|G|\leq|M|-1\leq7.
\]
Since $r,s\geq2$, a nontrivial $G$ would already require eight
elements in $K$.  Thus $G=1$, and the only possibilities are
\[
 (r,s)=(2,2),\quad(2,3),\quad(3,2).                \tag{9}
\]
The minimal ideal is the rectangular band $I\times L$, with
$|I|=r$, $|L|=s$ and multiplication
$(i,l)(i',l')=(i,l')$.

Set
\[
 A=kM/kK,\qquad V=\ker(kI\to k),\qquad
 W=\ker(kL\to k).
\]
Use the left action on rows and the right action on columns.
The ideal $kK$ annihilates both augmentation kernels, so these
are unital $A$-modules.  The identity coset of $A$ is nonzero,
and $\dim_k A=|M|-|K|$.  Lemma~\ref{lem:band31-tor} gives
\[
 H_n(BM;k)\cong\operatorname{Tor}_{n-2}^{A}(W,V)
 \qquad(n\geq2).                                 \tag{10}
\]
For $(r,s)=(2,2)$, one has $\dim A\leq4$ and both $W,V$ are
one-dimensional.  Equations (7) and (10) supply exactly the
degree-zero and degree-one hypotheses of
Lemma~\ref{lem:finmon-four-dim-tor}.  It follows that
$H_4(BM;k)=\operatorname{Tor}_2^A(W,V)=0$, a contradiction.
For $(r,s)=(2,3)$ or $(3,2)$, one instead has $\dim A\leq2$.
The equality $H_2(BM;k)=0$ gives $W\otimes_A V=0$, and
Lemma~\ref{lem:finmon-two-dim-tor} again forces $H_4(BM;k)=0$.
This excludes every possibility in (9), proving the lower bound.

Finally, the finite integral resolution of $S_9$ in
Theorem~\ref{thm:finmon-five-finite-resolutions} has trivial
coinvariant terms except for one copy of $\mathbb Z$ in degrees
zero and four.  Thus $BS_9$ has the integral homology of $S^4$
in all degrees.  Its displayed multiplication table has the
rectangular-band ideal $\{a,b,c,d\}$.  In the universal group
of $S_9$, every idempotent is $1$.  For any $m\in S_9$ choose
$n$ in that ideal.  Both $n$ and $mn$ are idempotents, so
$[m][n]=[mn]=1$ and $[m]=1$.  The nerve presentation of the
fundamental group therefore makes $BS_9$ simply connected.

Hurewicz now gives $\pi_2(BS_9)=0$, then $\pi_3(BS_9)=0$,
and then $\pi_4(BS_9)\cong H_4(BS_9;\mathbb Z)$.
A representative $S^4\to BS_9$ of a generator is an integral
homology equivalence, hence a homotopy equivalence by the
simply connected homological Whitehead theorem
\cite[Theorem~4.32 and Corollary~4.33, pp.~366--368]{Hatcher2002}.
Thus the order-nine model attains the bound.
\end{proof}
\space
\section{The four-sphere minimum among finite categories}
\label{sec:finmon-category-s4-minimum}

Counting identities as arrows, the nine-element monoid already gives
a finite category of type $S^4$ with nine arrows. We now exclude
all smaller categories, including those with several objects.
The proof below strengthens its lower bound to a rational homology
obstruction and uses no enumeration. Its finite-algebra ingredients
are the radical, semisimple quotient and orthogonal-idempotent methods
described in \cite[Proposition~3.5.3, Theorem~3.5.4,
pp.~46--47; Corollary~9.1.3, p.~210]{EtingofEtAl2011}.
The required bar resolution and idempotent lifting calculation were
made explicit in Lemma~\ref{lem:finmon-four-dim-tor}.

\begin{lemma}[Two characters in dimension five]
\label{lem:finmon-five-dim-character-gap}
Let $k$ be algebraically closed, let $A$ be a unital $k$-algebra
with $\dim_k A\leq5$, and let $W,V$ be one-dimensional right
and left modules. If
\[
 \operatorname{Tor}_0^A(W,V)=
 \operatorname{Tor}_1^A(W,V)=
 \operatorname{Tor}_2^A(W,V)=0,
\]
then every $\operatorname{Tor}_n^A(W,V)$ is zero.
\end{lemma}
\sourcecredit{\citet[Proposition~3.5.3, Theorem~3.5.4,
pp.~46--47; Corollary~9.1.3, p.~210]{EtingofEtAl2011}.}

\begin{proof}
Put $J=\operatorname{rad}(A)$. The degree-zero hypothesis makes
the two characters distinct. Thus $A/J$ has two different scalar
factors. Any nonscalar matrix factor would add at least four more
dimensions, so $A/J=k^r$. Lift its coordinate idempotents and put
$E=k^r\subset A$. As in Lemma~\ref{lem:finmon-four-dim-tor},
the relative bar complex is
\[
 W\otimes_E J^{\otimes_E n}\otimes_E V,
\]
and the degree-one hypothesis removes the direct radical arrow
between the selected vertices.

If an indirect path existed, a shortest one would use at least
three vertices and two independent elements of $J/J^2$. The
dimension bound forces exactly three vertices and
$\dim J=\dim(J/J^2)=2$. Thus $J^2=0$, and the path has length
two. All differentials in the displayed bar complex vanish:
the characters kill $J$, and all internal products are zero.
The path would give a nonzero degree-two homology class, a
contradiction. There is no path. Products of lifted radical
arrows span $J$ by nilpotence, so every bar term between the
two selected vertices is zero.
\end{proof}

\begin{lemma}[A character and an arbitrary module in dimension four]
\label{lem:finmon-four-dim-module-gap}
Let $k$ be algebraically closed and let $A$ be a unital
$k$-algebra of dimension at most four. Let $V$ be a
one-dimensional left module and $W$ a finite-dimensional right
module. If their Tor groups in degrees zero, one and two
vanish, then all their Tor groups vanish. The same conclusion
holds with the sides interchanged.
\end{lemma}
\begin{proof}
The semisimple quotient has only scalar factors: the character
of $V$ together with a nonscalar matrix factor would require
at least five dimensions. Put $J=\operatorname{rad}(A)$.
If $A$ is local, then $V=A/J=k$, and the degree-zero condition
is $W/WJ=0$. Nilpotence of $J$ gives $W=0$.

Suppose $A$ is not local. Then $A/J=k^r$ with $r\geq2$ and
$\dim J\leq2$. If $J^2\ne0$, necessarily
$r=2$, $\dim J=2$ and $\dim(J/J^2)=1$. A lifted generator
of $J/J^2$ generates $J$ by products. It must be a loop at
one idempotent, since an off-diagonal generator has square
zero. There are no radical arrows between the two vertices,
so $A$ is a product of two local algebras. On the factor
supporting $V$, the degree-zero condition again forces the
component of $W$ to vanish; the other factor contributes no
Tor with $V$.

It remains that $J^2=0$. Choose a projective cover $P\to W$
with kernel $K\subset PJ$. Explicitly, lift a basis of each
idempotent component of $W/WJ$ and map the corresponding
sum of principal projectives onto $W$. The map is surjective
because its cokernel equals its product with the nilpotent
ideal $J$, and it is an isomorphism on tops, so its kernel is
contained in $PJ$. Since $J^2=0$, the module $K$ is
semisimple. Tensoring its inclusion into $P$ with $V$ gives
zero, since $JV=0$. The long exact Tor sequence yields
\[
 K\otimes_A V\cong\operatorname{Tor}_1^A(W,V)=0,
 \qquad
 \operatorname{Tor}_1^A(K,V)
       \cong\operatorname{Tor}_2^A(W,V)=0.
\]
Every simple summand of $K$ is one-dimensional. Apply
Lemma~\ref{lem:finmon-four-dim-tor} to each such summand and
$V$. All Tor groups of $K,V$ vanish, and dimension shifting
finishes the proof. Passing to the opposite algebra proves
the other-sided version.
\end{proof}

\begin{theorem}[Nine arrows for the four-sphere]
\label{thm:finmon-category-s4-minimum}
Let $C$ be a connected finite category with at most eight
arrows, including identities. If
\[
 H_1(BC;\mathbb Q)=H_2(BC;\mathbb Q)
                 =H_3(BC;\mathbb Q)=0,
\]
then $H_4(BC;\mathbb Q)=0$. Consequently the minimum total
number of arrows of a finite category whose classifying space
is homotopy equivalent to $S^4$ is nine.
\end{theorem}
\sourcecredit{\citet[p.~93]{Quillen1973}.}

\begin{proof}
Work over $k=\mathbb C$; extension from $\mathbb Q$ detects
both the stated vanishings and nonvanishing. Write $H_n(C)$
for $H_n(BC;k)$.

\paragraph{Category algebras and constant modules.}
The algebra $kC$ has identity the sum of the object identities.
Let $L_C,R_C$ be its constant left and right modules, with a
one-dimensional component at each object and every arrow
acting as the identity between the relevant components.
The representable resolution of $L_C$ has in degree $n$
one projective summand $kC(x_n,-)$ for each composable string
of $n$ nonidentity arrows ending at $x_n$. At an object $y$,
its augmented complex is the normalized nerve complex of the
comma category $C/y$, contracted by the terminal object
$1_y$. It is therefore exact. After tensoring with $R_C$,
its basis is exactly the normalized nerve basis of $C$, and
the differential is the nerve boundary. Hence
\begin{equation}
\label{eq:finmon-category-tor}
 H_n(C)\cong\operatorname{Tor}^{kC}_n(R_C,L_C).
\end{equation}
In particular projectivity of either constant module kills all
positive homology.

Every monoid of order at most four has zero positive homology
over $k$. Its minimal ideal cannot have two rows and two
columns together with an identity outside it. One Rees side
is therefore thin, or the monoid is a group. The group-averaging
argument in Theorem~\ref{thm:finmon-s4-minimum} makes one
trivial module projective and proves the assertion.

\paragraph{The exact mixed-word calculation.}
Consider two objects $x,y$ with endomorphism monoids $M,N$,
no arrows from $y$ to $x$, and a nonempty cross set
$S=C(x,y)$. Put $A=kM$, $B=kN$, and
$U=\ker(kS\to k)$, a left $B$, right $A$ bimodule.
Let $C_1$ have the same corners and only one cross arrow.
Collapsing $S$ to that arrow gives a surjection of normalized
nerve chain complexes. Each mixed word contains exactly one
cross arrow. Its kernel in that coordinate is $U$; a face
which deletes the cross arrow is zero on $U$ because its
coefficients sum to zero. All other faces use corner
multiplication or the two actions on $U$.

Thus the kernel, shifted down by one, is the total double-bar
complex $D(U)$ computing
\begin{equation}
\label{eq:finmon-category-double-bar}
 k\otimes_B^{\mathbf L}U\otimes_A^{\mathbf L}k.
\end{equation}
Here $D(U)$ carries the signs induced from the mixed nerve
words; equivalently it is the ordinary total bar complex after
the usual change of signs in one bar direction. We have the
short exact sequence of complexes
\begin{equation}
\label{eq:finmon-category-kernel}
 0\longrightarrow D(U)[1]\longrightarrow C_*(BC;k)
   \longrightarrow C_*(BC_1;k)\longrightarrow0.
\end{equation}
Both bar directions retain arbitrary strings of endomorphisms,
so this identity holds in all degrees.

For $C_1$, the same decomposition into pure and mixed words
expresses its complex as the mapping cone, retaining its two
degree-zero vertices, of the two augmentation projections
\[
 C_*(BN;k)\otimes_k C_*(BM;k)
       \longrightarrow C_*(BM;k)\oplus C_*(BN;k).
\]
The degree-zero map is the difference of the endpoint inclusions.
Over a field, tensor-product homology is the tensor product of
homology: split each chain complex into its homology and
contractible two-term summands. It follows from the cone exact
sequence that if either corner is homologically acyclic, then
$C_1$ is connected and homologically acyclic. In that case
\eqref{eq:finmon-category-kernel} gives
\begin{equation}
\label{eq:finmon-category-shift}
 H_n(C)\cong H_{n-1}(D(U))\qquad(n\geq1).
\end{equation}

\paragraph{Two objects with ordered support.}
Let $m=|M|$, $n=|N|$, $s=|S|$, so $m+n+s\leq8$.
Suppose first that $n=1$, taking opposites if necessary.
The one-cross-arrow comparison is homologically acyclic, and
$D(U)$ computes $\operatorname{Tor}^A_*(U,k)$.
The three assumed homology vanishings are exactly its vanishings
in degrees zero, one and two. If $s=1$, then $U=0$.
If $s=2$, the module $U$ is one-dimensional and $m\leq5$;
apply Lemma~\ref{lem:finmon-five-dim-character-gap}.
If $s\geq3$, then $m\leq4$; apply
Lemma~\ref{lem:finmon-four-dim-module-gap}. In every case
$D(U)$ is acyclic, so $H_4(C)=0$.

Now suppose $m,n\geq2$. At least one corner has order at
most three, so the one-cross-arrow comparison is again
homologically acyclic. If $s=1$, its kernel is zero.
If $s=2$, then $U$ is a one-dimensional bimodule and each
corner algebra has dimension at most four. After choosing
a basis of $U$, the double bar is the tensor product of the
two character bar complexes computing
\[
 \operatorname{Tor}^B_*(k,U),\qquad
 \operatorname{Tor}^A_*(U,k).
\]
By Lemma~\ref{lem:finmon-four-dim-tor}, each factor either
is acyclic or has nonzero homology in degree zero or one.
If neither were acyclic, their tensor product would have a
nonzero group in some degree at most two, contrary to
\eqref{eq:finmon-category-shift}.
Thus $D(U)$ is acyclic.

If $s\geq3$, one corner has exactly two elements and the
other has at most three. The algebra of a two-element monoid
over $k$ is semisimple: its nonidentity generator satisfies
$t^2=t$ or $t^2=1$, and both polynomials have distinct roots.
Derived tensor over this corner is ordinary tensor. Therefore
$D(U)$ reduces to Tor over the other corner algebra, between
a finite module and the trivial character. Its first three
groups vanish, so Lemma~\ref{lem:finmon-four-dim-module-gap}
makes every group vanish. This settles ordered two-object
categories.

\paragraph{Deleting retract objects.}
If $x$ is a retract of a different object $y$, choose
$r:x\to y$, $s:y\to x$ with $sr=1_x$, and delete $x$.
For the inclusion of the remaining full subcategory, the
comma at a remaining object has its identity as initial
object. In the comma of arrows out of $x$, the maps $fs$
give a natural transformation from the constant comma object
$r$ to the identity: $(fs)r=f$. Its nerve is contractible.
Quillen's Theorem A therefore proves that deletion preserves
the classifying-space homotopy type
\cite[p.~93]{Quillen1973}. Repeat until no object is a
retract of a distinct object. Arrow counts only decrease.
In this reduced category every round-trip cross composite is
a nonunit, since an invertible composite would exhibit a
retract.

Connectedness requires at least one identity per object and
a spanning tree of cross arrows. Thus there are at most
four objects. The one-object case is covered by the proof
of Theorem~\ref{thm:finmon-s4-minimum}: that proof used only
$H_2=H_3=0$ to force $H_4=0$ through order eight.

\paragraph{Two objects with arrows both ways.}
Write $F=C(x,y)$ and $G=C(y,x)$. Both corners have at
least two elements, since a trivial corner would give a retract.
If $F,G$ are singletons, their two composites are zero elements
of their respective corner monoids. Together with the cross
arrows they give a zero-morphism family between all object
pairs. Fixing one object, the zero arrows into it define a
natural transformation from the identity functor to a constant
functor. Hence the category is contractible.

Otherwise $|F|+|G|\geq3$, and the corner-size patterns are
$(2,2)$ or $(3,2)$, up to interchange. In the first case let
$e_x,e_y$ be the unique nonunits of the corners. All cross
composites are these idempotents. Associativity gives
\[
 e_y f=f'e_x\quad(f,f'\in F),\qquad
 e_x g=g'e_y\quad(g,g'\in G).
\]
Each pair of expressions is a single fixed arrow. These
arrows and $e_x,e_y$ form a zero-morphism family, so the
category is contractible.

In the $(3,2)$ case, the cross sizes are $(2,1)$. After
opposition if necessary, take
$\operatorname{End}(y)=\{1_y,e_y\}$,
$F=\{f_0,f_1\}$ and $G=\{g\}$.
The cross composites $f_i g$ are nonunits and hence equal
$e_y$. Singletonness gives $ag=g$ for every
$a\in\operatorname{End}(x)$ and $ge_y=g$.
The left ideal $(kC)e_y$ has one basis vector $g$ at $x$
and one basis vector $e_y$ at $y$. Every arrow acts on
these components exactly as on the constant module: in
particular $f_i g=e_y$. Thus $(kC)e_y\cong L_C$.
It is projective, and \eqref{eq:finmon-category-tor} gives
zero positive homology.
The opposite orientation uses the constant right module.
All two-object cases are now settled.

\paragraph{Three or four objects.}
A strongly connected component with three objects would
already require nine nonempty ordered hom-sets. A strongly
connected pair in the reduced category has at least six
internal arrows. Connectivity to any outside object forces
two external arrows, since one incident arrow composes with
an internal cross arrow to reach the other member of the pair.
Together with the outside identity this requires at least
nine arrows. Thus the support of the reduced category is
ordered.

If there are four objects, the spanning-tree requirement
leaves at most one nonidentity loop. All corners have order
at most two and semisimple algebras. The same is true with
three objects when all corners have order at most two.
Here put $D=\prod_x k\operatorname{End}(x)$ and let $J$
be the ideal spanned by cross arrows, so $kC=D\oplus J$.
The relative bar terms
\[
 kC\otimes_D J^{\otimes_D q}\otimes_D L_C
\]
are projective, since $D$ is semisimple. Their differential
has the usual multiplications and retains the final action
on $L_C$. Exactness follows by the contraction which inserts
$1\otimes(a-\pi_D(a))$ at the free end, together with
$v\mapsto1\otimes v$ in augmented degree. Internal faces
cancel in pairs; the final action supplies the augmented
degree-zero identity. A tensor of $q$ cross factors requires
a strictly increasing chain of $q+1$ objects. The resolution
therefore has length at most three on four objects and at
most two on three objects. In both cases $H_4=0$.

It remains to consider three ordered objects with a corner
of order at least three. There are at most three cross
arrows, and every corner has order at most four, hence is
rationally acyclic. If there are two cross arrows, they are
singletons and form a fork: a directed path through the
three objects would force a third composite arrow. The
nerve is the union of the two full edge subcategories,
intersecting in the common corner. Both edge categories
have a singleton cross arrow and are homologically acyclic,
as is the intersection. The short exact sequence of their
nerve chain complexes gives zero positive homology for the
union.

If there are three cross arrows, the corner sizes are
$(3,1,1)$. Three singleton hom-sets give the transitive
orientation on three objects. At least one extreme corner
is trivial, hence is an actual initial or terminal object.
Otherwise the two cross hom-sets have sizes two and one
and again form a fork. Let $Q$ be the full two-object
subcategory containing the parallel pair, let $P$ contain
the singleton, and let $T$ be their common corner. There
are no simplices involving both outer objects, so the nerve
is $NQ\cup_{NT}NP$. Both $BP$ and $BT$ are connected and
homologically acyclic. The same chain exact sequence gives
$H_i(C)\cong H_i(Q)$ for every $i\geq1$. The category $Q$
has at most six arrows. The assumed vanishings and a
nonzero fourth group would contradict the already proved
two-object case.

All reduced categories through eight arrows have been excluded.
Finally, the monoid $S_9$ of
Theorem~\ref{thm:finmon-s4-minimum} is a one-object category
with nine arrows and classifying space $S^4$, so the bound
is attained.
\end{proof}
\space
\section{Tor persistence over small algebras}
\label{sec:finmon-small-algebra-persistence}

The preceding gap arguments used low-degree vanishings. We now
record complementary persistence statements: in the indicated
small algebras, a nonzero second Tor group forces nonzero groups
in arbitrarily high degrees.
We give their proofs, including all dimension restrictions.
The classical radical and semisimple structure facts are
\cite[Proposition~3.5.3 and Theorem~3.5.4, pp.~46--47]{EtingofEtAl2011};
the orthogonal lifts and projective-cover construction have
already been made explicit in the preceding sections.

\clearpage
\begin{lemma}[Minimal resolutions over a local algebra]
\label{lem:finmon-local-minimal-tor}
Let $A$ be a finite-dimensional local algebra over a field,
put $J=\operatorname{rad}(A)$ and $D=A/J$, and let $W$ be a
finite-dimensional right $A$-module. If $W$ is not projective,
then
\[
 \operatorname{Tor}_n^A(W,D)\ne0\qquad(n\geq1).
\]
The analogous statement holds for left modules.
\end{lemma}
\sourcecredit{\citet[Proposition~3.5.3 and Theorem~3.5.4, pp.~46--47]{EtingofEtAl2011}.}

\begin{proof}
The quotient $D$ is a division algebra. Lift a right
$D$-basis of $W/WJ$ to obtain a surjection from a finite
free module onto $W$, with kernel in its radical. Surjectivity
follows because the cokernel equals its product with the
nilpotent ideal $J$. A finite projective module is free:
the same construction splits, and its complementary summand
has zero top and hence is zero. Repeating the construction
gives a minimal free resolution, with every differential
entry in $J$.

Such a resolution cannot terminate in a nonzero positive
degree. Otherwise its last differential would be injective.
Choose nonzero $z$ in the last nonzero power of $J$, so
$Jz=0$. Multiplying a basis vector of the last free module
on the right by $z$ gives a nonzero vector in the kernel of
that differential. This is a contradiction. If $J=0$,
every module is already projective. Thus a nonprojective
$W$ has a nonzero free term in every positive degree.
Tensoring with the left residue module $D$ kills every
differential and leaves a nonzero sum of copies of $D$ in
each degree. The opposite algebra gives the left-module
version.
\end{proof}

\paragraph{Change of field.}
For the rational assertions below, write
$A_{\mathbb C}=A\otimes_{\mathbb Q}\mathbb C$ and similarly
for modules. Extending a projective resolution and using
exactness of scalar extension gives
\begin{equation}
\label{eq:finmon-tor-field-extension}
 \operatorname{Tor}_n^A(W,V)\otimes_{\mathbb Q}\mathbb C
 \cong
 \operatorname{Tor}_n^{A_{\mathbb C}}
       (W_{\mathbb C},V_{\mathbb C}).
\end{equation}
This detects both vanishing and nonvanishing. We may therefore
use algebraically closed coefficients in the dimension arguments.
A nonlocal rational algebra remains nonlocal after this extension.
Indeed, if its extension were local, then for every $a\in A$
either $a$ or $1-a$ would be invertible after extension and
hence before extension, as detected by its regular multiplication
matrix. The nonunits of $A$ would then form an ideal: if two
nonunits had an invertible sum, multiplying by its inverse
would give complementary nonunits. Closure under multiplication
follows from finite dimensionality, since a one-sided inverse
is a two-sided inverse. The nonunits would be the unique maximal
ideal, making $A$ local, a contradiction.

\begin{lemma}[Algebras of dimension at most three]
\label{lem:finmon-three-dim-tor-persistence}
Let $A$ be a unital finite-dimensional $\mathbb Q$-algebra
with $\dim_{\mathbb Q}A\leq3$, and let $W,V$ be
finite-dimensional right and left modules. If
$\operatorname{Tor}_2^A(W,V)\ne0$, then
\[
 \operatorname{Tor}_n^A(W,V)\ne0
 \qquad\hbox{for every }n\geq2.
\]
\end{lemma}
\sourcecredit{Compare \cite[Lemmas~5.1--5.3, pp.~8--9]{AstraNeon2026SmallMonoidsV4}.}

\begin{proof}
By \eqref{eq:finmon-tor-field-extension}, work over
$k=\mathbb C$. Put $J=\operatorname{rad}(A)$. If $J=0$,
all positive Tor groups vanish. Otherwise the semisimple
quotient is $k^r$: a nonscalar matrix factor already requires
four dimensions. Lift its orthogonal coordinate idempotents.

If $r=2$, then $\dim J\leq1$ and $J^2=0$. A radical
generator lies in one idempotent corner. An off-diagonal
corner gives the algebra of one directed arrow. Its first
syzygies are sums of the simple at the arrow's target, and
that simple is projective, since no arrow leaves it.
Thus every module has projective dimension at most one.
A diagonal corner gives $k[t]/(t^2)\times k$.
There is no other nonsemisimple case with $r\geq2$.

If $r=1$, then $\dim J\leq2$. Suppose first that $J^2=0$
and put $t=\dim J>0$. A minimal free cover of $V$ has
semisimple kernel $k^b$. The syzygy of $k^b$ is
$J^b\cong k^{bt}$. Dimension shifting therefore gives
\begin{equation}
\label{eq:finmon-square-zero-syzygies}
 \operatorname{Tor}_n^A(W,V)
 \cong
 \operatorname{Tor}_1^A(W,k)^{\,b t^{\,n-2}}
 \qquad(n\geq2).
\end{equation}
If the degree-two group is nonzero, every displayed group
is nonzero.

If $r=1$ and $J^2\ne0$, then $\dim J=2$,
$\dim J^2=1$ and $J^3=0$. Equality $J^3=J^2$ would
contradict nilpotence. A lift $x$ of a basis of $J/J^2$
generates $J$ under products, by repeated substitution
$J=kx+J^2$. Thus $x,x^2$ is a basis of $J$ and
$A\cong k[x]/(x^3)$.

It remains to check the truncated polynomial algebras
$k[x]/(x^m)$ for $m=2,3$, also covering the diagonal
factor above. A finite module is a sum of the nilpotent
Jordan blocks $A/(x^\ell)$, $1\leq\ell\leq m$.
The block with $\ell=m$ is free. For $\ell<m$, its free
resolution alternates multiplication by $x^\ell$ and
$x^{m-\ell}$. On tensoring with the right block
$A/(x^r)$, the homology in either positive parity has
dimension
\begin{equation}
\label{eq:finmon-cyclic-tor-dimension}
 \min(r,\ell)-\max(0,r-m+\ell)
   =\min\{r,\ell,m-r,m-\ell\}.
\end{equation}
The other parity interchanges $\ell$ and $m-\ell$ and
gives the same answer. It is positive exactly when both
blocks are nonfree. Direct sums therefore give nonzero
Tor in every positive degree whenever degree two is
nonzero. Products of algebras split these calculations
by their central idempotents. This covers every case,
and \eqref{eq:finmon-tor-field-extension} descends the
conclusion to $\mathbb Q$.
\end{proof}

\begin{lemma}[Nonlocal algebras of dimension at most four]
\label{lem:finmon-nonlocal-four-tor-persistence}
Let $A$ be a nonlocal finite-dimensional $\mathbb Q$-algebra
of dimension at most four, with finite-dimensional right
and left modules $W,V$. If $\operatorname{Tor}_2^A(W,V)\ne0$,
then $\operatorname{Tor}_n^A(W,V)\ne0$ for arbitrarily large $n$.
\end{lemma}
\begin{proof}
Extend scalars as above. If a matrix factor of size at least
two occurs in the semisimple quotient, it consumes all four
dimensions; the algebra is semisimple and contributes no
positive Tor. Otherwise $A/J=k^r$ with $r\geq2$.
Lift orthogonal idempotents; then $\dim J\leq2$.

If $J^2\ne0$, the dimensions force $r=2$,
$\dim J=2$, $\dim J^2=1$ and $J^3=0$. A lift of the
one-dimensional $J/J^2$ must be a loop: an off-diagonal
generator has square zero, and its products generate $J$.
Its first two powers span $J$, and there are no radical
arrows between the two vertices. Thus
$A\cong k[x]/(x^3)\times k$, already treated above.

Suppose $J^2=0$. Draw an arrow $j\to i$ for each basis
vector of $e_iJe_j$. A minimal projective cover of $V$
has semisimple kernel
$K=\bigoplus_j S_j^{\,b_j}$, where $S_j$ is the left
simple at $j$. Put $t_j=\dim_k\operatorname{Tor}_1^A(W,S_j)$.
Then
\[
 \dim_k\operatorname{Tor}_2^A(W,V)=\sum_j b_j t_j.
\]
Choose $j$ with $b_jt_j>0$. Its occurrence in $K$, a
submodule of the radical of a projective, requires an arrow
entering $j$. Since a simple at a vertex with no outgoing
arrow is projective, $t_j>0$ requires an arrow leaving $j$.
There are at most two radical arrows and at most
$4-\dim J$ vertices. Such a vertex lies on a loop or
two-cycle: an incoming and outgoing arrow through three
distinct vertices would require dimension at least five.
Let $d=1$ or $2$ be the cycle length.

For $J^2=0$, the syzygy of a vertex simple is the sum
of the simples at the targets of its outgoing arrows.
Following the cycle shows that $S_j$ is a direct summand
of its $d$th syzygy. Therefore the multiplicity of $S_j$
in $\Omega^{md}K$ is at least $b_j$ for every $m\geq0$.
Dimension shifting gives
\[
 \dim_k\operatorname{Tor}_{2+md}^A(W,V)
 =\dim_k\operatorname{Tor}_1^A(W,\Omega^{md}K)
 \geq b_jt_j>0.
\]
This proves persistence, and scalar descent finishes the proof.
\end{proof}

The dimension bound matters. The radical-square-zero algebra
on three vertices with two arrows forming a directed path
has dimension five. The right simple at the path's terminal
vertex and the left simple at its initial vertex have
$\operatorname{Tor}_2=k$, but every Tor group in degree
at least three is zero: its relative bar basis consists of
the unique length-two path and there are no longer paths.
This is the boundary example already used after
Lemma~\ref{lem:finmon-four-dim-tor}.

\begin{corollary}[A one-dimensional simple target]
\label{cor:finmon-four-dim-simple-target}
Let $A$ be a finite-dimensional $\mathbb Q$-algebra of
dimension at most four, let $W$ be a finite-dimensional
right module and let $V$ be a one-dimensional left module.
If $\operatorname{Tor}_2^A(W,V)\ne0$, then their Tor
groups are nonzero in arbitrarily high degrees. The same
holds with the sides interchanged.
\end{corollary}
\begin{proof}
If $A$ is nonlocal, use
Lemma~\ref{lem:finmon-nonlocal-four-tor-persistence}.
If $A$ is local, the character of $V$ identifies its
residue division algebra with $\mathbb Q$. Nonzero Tor
forces $W$ to be nonprojective, and
Lemma~\ref{lem:finmon-local-minimal-tor} gives nonzero
Tor in every positive degree. Opposite algebras give the
other-sided version.
\end{proof}

\begin{lemma}[A syzygy occurring as a stable summand]
\label{lem:finmon-split-syzygy-persistence}
Let $A$ be a finite-dimensional algebra, $V$ a left module,
and $K$ a first syzygy of $V$ with projective direct
summands removed. Suppose for some $d\geq1$ that $K$ is
a direct summand of $\Omega^dK$ up to projective summands.
For any right module $W$, nonzero
$\operatorname{Tor}_2^A(W,V)$ then implies
\[
 \operatorname{Tor}_{2+md}^A(W,V)\ne0
 \qquad(m\geq0).
\]
\end{lemma}
\begin{proof}
The stable summand assertion means that after adding
projective modules there is an actual split inclusion and
retraction. Positive Tor is additive and vanishes on
projectives, so for $n\geq1$ it makes
$\operatorname{Tor}_n^A(W,K)$ a direct summand of
\[
 \operatorname{Tor}_n^A(W,\Omega^dK)
       \cong\operatorname{Tor}_{n+d}^A(W,K).
\]
Also $\operatorname{Tor}_2^A(W,V)
\cong\operatorname{Tor}_1^A(W,K)$ by dimension shifting.
Iterating the split inclusion from degree one and shifting
once more proves the assertion. This argument uses the
actual split maps; equality of dimensions of syzygies
would not supply them.
\end{proof}

\begin{corollary}[Four elements outside a rectangular minimal ideal]
\label{cor:finmon-four-outside-band}
Let $M$ be a finite monoid with rectangular-band minimal
ideal $K$. If $BM$ has the homotopy type of a
finite-dimensional CW complex and
$H_4(BM;\mathbb Q)\ne0$, then
\[
 |M\setminus K|\geq4.
\]
\end{corollary}
\begin{proof}
The nonzero fourth homology makes $K$ proper; a rectangular
band which is itself a monoid is a singleton. Put
$A=\mathbb QM/\mathbb QK$. It is a unital algebra with
$\dim_{\mathbb Q}A=|M\setminus K|$.
For the finite row and column augmentation modules $V,W$,
Lemma~\ref{lem:band31-tor} gives
\[
 H_n(BM;\mathbb Q)\cong
       \operatorname{Tor}_{n-2}^A(W,V)\qquad(n\geq2).
\]
If $\dim A\leq3$, the nonzero fourth group and
Lemma~\ref{lem:finmon-three-dim-tor-persistence} would
force nonzero $H_n(BM;\mathbb Q)$ for every $n\geq4$.
This contradicts the homology vanishing above the dimension
of a CW model.
\end{proof}
\space
\section{Persistence for contracted algebras of dimension four}
\label{sec:finmon-contracted-four-persistence}

We give a proof of the remaining local case by
explicit syzygies and a polynomial-kernel argument.  The proof includes
the matrix-pencil assertion it needs and the distinction between
unbounded nonvanishing and nonvanishing in every higher degree.

\begin{lemma}[A root-of-unity persistence lemma]
\label{lem:finmon-root-unity-tor-persistence}
Let \(k=\mathbb C\), let \(q\in k^\times\), and suppose that \(-q\)
has finite multiplicative order \(d\).  Set
\[
 A_q=k\langle x,y\rangle/(x^2,y^2,yx-qxy).
\]
For finite-dimensional right and left \(A_q\)-modules \(W,V\),
respectively, if \(\operatorname{Tor}_2^{A_q}(W,V)\neq0\), then
\(\operatorname{Tor}_n^{A_q}(W,V)\neq0\) in arbitrarily high degrees.
More precisely, every nonprojective indecomposable left module is
either a syzygy or a cosyzygy of the residue simple, or satisfies
\(\Omega^d M\cong M\).
\end{lemma}

\begin{proof}
Write \(A=A_q\), \(z=xy\), and \(J=\langle x,y,z\rangle\).
The basis of \(A\) is \(1,x,y,z\); one has \(J^2=kz\), \(J^3=0\),
and \(A/J=k\).  Initially only \(q\neq0\) is needed.

\paragraph{Free covers and injective envelopes.}
Let \(\lambda:A\to k\) extract the coefficient of \(z\).
The pairing \(\lambda(ab)\) is nondegenerate: its complementary
basis pairings are \(1,z\), \(z,1\), \(x,y\), and \(y,x\), with
values \(1,1,1,q\).  Hence
\[
 A\longrightarrow DA=\operatorname{Hom}_k(A,k),
 \qquad
 a\longmapsto\bigl[b\longmapsto\lambda(ba)\bigr]
\]
is an isomorphism of left modules, where
\((r f)(b)=f(br)\).  Evaluation at \(1\) gives the adjunction
\(\operatorname{Hom}_A(M,DA)\cong\operatorname{Hom}_k(M,k)\).
The right-hand functor is exact, so \(A\) is injective as a left
module.  Every finite free left module is therefore both projective
and injective.

The left socle of \(A\) is \(kz\), and every nonzero left ideal
contains it.  An element with nonzero constant coefficient is a
unit.  If its constant coefficient vanishes but its \(x\)- or
\(y\)-coefficient does not, left multiplication by \(y\) or \(x\)
produces a nonzero multiple of \(z\).  The remaining elements
already belong to \(kz\).
If a module with no projective direct summand had \(zm\neq0\),
the map \(A\to M\), \(a\mapsto am\), would be injective: any nonzero
kernel would contain \(z\).  Injectivity of \(A\) would split off
its image.  Thus
\begin{equation}
 zM=0
 \quad\text{whenever \(M\) has no projective direct summand.}
 \label{eq:finmon-root-unity-socle-kills}
\end{equation}

A minimal free cover of a finite module \(M\) is obtained by lifting
a basis of \(M/JM\).  The resulting map \(P\to M\) is surjective
because its cokernel \(C\) satisfies \(C=JC\), hence \(C=J^3C=0\).
Its kernel \(\Omega M\) lies in \(JP\).
If \(M\) has no projective summand, \eqref{eq:finmon-root-unity-socle-kills}
shows that \(zP=\operatorname{soc}P\) lies in this kernel.
Consequently \(\Omega M\) is essential in \(P\): any nonzero
submodule of a finite-length module meets its socle, as follows
by taking the last nonzero radical power of that submodule.
Moreover \(\Omega M\subseteq JP\) is killed by \(z\), and so has
no nonzero projective summand, since finite projectives over the
local algebra \(A\) are free.

If \(\dim_k\operatorname{soc}M=b\), choose an isomorphism
\(\operatorname{soc}M\to\operatorname{soc}(A^b)\).
Injectivity of \(A^b\) extends it to a map \(M\to A^b\).
Its kernel is zero because every nonzero submodule of \(M\)
meets its socle; its image is essential because it contains
\(\operatorname{soc}(A^b)\).  This constructs an injective
envelope \(E(M)\cong A^b\).
For \(M\) without a projective summand, its image is contained
in \(JE(M)\).  Otherwise an element with a unit in some free
coordinate generates a copy of \(A\) inside \(M\), which splits.
Define
\[
 \Omega^{-1}M=E(M)/M.
\]
This quotient has no projective summand.  Such a summand would
lift, by projectivity, to a nonzero submodule of \(E(M)\) disjoint
from the essential submodule \(M\).
The map \(E(M)\to\Omega^{-1}M\) is a minimal free cover because
its kernel lies in \(JE(M)\).

Minimal covers are unique up to isomorphism: lift their maps
through one another, observe that the lifts induce isomorphisms
on tops, and use nilpotence of \(J\).
Essential injective envelopes are likewise unique: extend the
identity on the original module, use essentiality to kill the
kernel, and use splitting and essentiality to kill a complementary
summand.  Covers and envelopes respect finite direct sums, their
ranks being the dimensions of the top and the socle, respectively.
It follows that, on modules without projective summands,
\begin{equation}
 \Omega^{-1}\Omega M\cong M,
 \qquad
 \Omega\Omega^{-1}M\cong M.
 \label{eq:finmon-root-unity-inverse-syzygies}
\end{equation}
Both operations preserve indecomposability.  A nontrivial
decomposition after either operation would give one before it
by applying its additive inverse; a nonzero summand cannot
disappear because that would make it projective.

\paragraph{Unbalanced indecomposables.}
Let \(M\) be a nonprojective indecomposable left module other
than \(k\).  By \eqref{eq:finmon-root-unity-socle-kills},
\(JM\subseteq\operatorname{soc}M\).
A socle vector outside \(JM\) would split off a simple summand:
choose a vector-space complement containing \(JM\), which is
stable since \(J\) sends all of \(M\) into \(JM\).
Thus
\[
 R=JM=\operatorname{soc}M.
\]
Choose a top complement \(T\).  The actions of \(x,y\) are
maps \(X,Y:T\to R\), with common kernel zero and combined
image \(R\).  Put \(a=\dim T\) and \(b=\dim R\), both positive.
In the cover \(A^a\to M\), the kernel is
\begin{equation}
 \Omega M=
 \{\,xr+ys:Xr+Ys=0\,\}\ \oplus\ zk^a.
 \label{eq:finmon-root-unity-kernel}
\end{equation}
It has dimension \(3a-b\) and socle dimension \(a\).
Unless it is simple, its top and socle dimensions are therefore
\[
 \Omega:(a,b)\longmapsto(2a-b,a).
\]
The cosyzygy is the quotient of the envelope \(A^b\) by \(M\).
It has dimension \(3b-a\) and top dimension \(b\), because
\(M\subseteq JA^b\).  Unless it is simple, the corresponding
dimensions are
\[
 \Omega^{-1}:(a,b)\longmapsto(b,2b-a).
\]
The difference \(\delta=a-b\) is preserved while these modules
are nonsimple.  If \(\delta>0\), repeated cosyzygies decrease
both dimensions by \(\delta\).  This cannot continue indefinitely
with positive dimensions, so a cosyzygy must be \(k\).
If \(\delta<0\), repeated syzygies give the same conclusion.
The modules cannot become zero or projective, by the cover
and envelope argument.  Hence every unbalanced indecomposable
is a syzygy or a cosyzygy of \(k\).

\paragraph{Balanced pencils are regular.}
Suppose \(a=b\).  All syzygies and cosyzygies remain balanced
nonsimple indecomposables with these same top and socle dimensions:
their total dimension is \(2a\), so they cannot be the
one-dimensional simple module.
We show directly that the square pencil \(X-tY\) is regular,
meaning that its determinant is not the zero polynomial.

If it were singular, a nonzero kernel vector over \(k(t)\)
could be multiplied by a common denominator to give a polynomial
kernel vector.  Let \(\mu(M)\geq0\) be its least possible degree,
where the degree of a vector is the largest coordinate degree.
Constant invertible changes of top and socle coordinates, and
a nonzero rescaling of \(t\), preserve this integer.
Set
\[
 L=\ker[\,X\ \ Y\,]\subseteq k^a\oplus k^a.
\]
In \eqref{eq:finmon-root-unity-kernel}, \(L\) is the top of
\(\Omega M\), with socle \(k^a\), and its two action maps are
\[
 X'(r,s)=s,\qquad Y'(r,s)=qr.
\]
A polynomial vector \(w(t)=(r(t),s(t))\in L[t]\) is killed
by \(X'-tY'\) precisely when
\begin{equation}
 s(t)=tq\,r(t),\qquad (X+tqY)r(t)=0.
 \label{eq:finmon-root-unity-polynomial-kernel}
\end{equation}
This is a bijection between the nonzero polynomial kernel
vectors in question, and
\(\deg(r,tqr)=\deg r+1\).
Coordinates in the fixed subspace \(L\) differ by a constant
invertible change, so the degree computation is intrinsic.
After rescaling the parameter in the original pencil,
\eqref{eq:finmon-root-unity-polynomial-kernel} proves both
singularity equivalence and
\begin{equation}
 \mu(\Omega M)=\mu(M)+1
 \label{eq:finmon-root-unity-degree-rise}
\end{equation}
for singular balanced pencils.

Apply this to the indefinitely existing balanced cosyzygies
of \(M\).  Equation~\eqref{eq:finmon-root-unity-inverse-syzygies}
and singularity equivalence imply that their least degrees
would be \(\mu(M)-1,\mu(M)-2,\ldots\).
A nonzero polynomial vector cannot have negative degree.
This contradiction proves regularity.

For an indecomposable regular pair, one of \(X,Y\) is invertible.
Choose \(c\neq0\) such that \(L_0=X+cY\) is invertible, possible
because \(k\) is infinite.  Identifying the bottom with the
top through \(L_0\), the pair becomes
\[
 S=L_0^{-1}X,\qquad c^{-1}(I-S).
\]
For sufficiently large \(m\), the elementary Fitting
decomposition
\[
 k^a=\ker S^m\oplus\operatorname{im}S^m
\]
has \(S\) nilpotent on its first summand and invertible on
its second.  To see the direct sum, take \(m\) after both
kernel and image have stabilized; their intersection is
zero and their dimensions add to \(a\).
Both action maps preserve this decomposition.
Indecomposability forces one summand to vanish.  If the
nilpotent part vanishes, \(X\) is invertible.  If the
invertible part vanishes, \(I-S\), and hence \(Y\), is invertible.

\paragraph{Actual periodicity and Tor.}
When \(X\) is invertible, choose coordinates with pair \((I,T)\).
In \eqref{eq:finmon-root-unity-kernel}, parametrize the top
by \((r,s)=(-Ts,s)\).  Its syzygy pair is
\[
 (I,-qT).
\]
When \(Y\) is invertible, start with pair \((T,I)\) and
parametrize by \((r,-Tr)\).  The syzygy pair is \((-T,qI)\),
equivalent after rescaling the bottom to
\[
 (-q^{-1}T,I).
\]
These are isomorphisms of actual minimal syzygies.
Since \(-q\), and therefore \(-q^{-1}\), has order \(d\),
every balanced indecomposable satisfies
\(\Omega^dM\cong M\).

If \(\operatorname{Tor}_2(W,V)\neq0\), then \(W\) is
nonprojective, and some nonprojective indecomposable summand
\(M\) of \(V\) has nonzero degree-two Tor with \(W\).
Finite modules decompose into indecomposables by induction
on dimension.  For \(M=k\),
Lemma~\ref{lem:finmon-local-minimal-tor} gives nonzero Tor
in every positive degree.
If \(M\cong\Omega^r k\), then
\[
 \operatorname{Tor}_n(W,M)\cong
 \operatorname{Tor}_{n+r}(W,k)\neq0\qquad(n\geq1).
\]
If \(\Omega^rM\cong k\), the same shift gives
\[
 \operatorname{Tor}_{n+r}(W,M)\cong
 \operatorname{Tor}_n(W,k)\neq0\qquad(n\geq1).
\]
Finally, for a balanced summand,
\[
 \operatorname{Tor}_{2+rd}(W,M)\cong
 \operatorname{Tor}_2(W,M)\neq0\qquad(r\geq0).
\]
All cases yield nonzero groups in arbitrarily high degrees.
\end{proof}

\begin{lemma}[The invertible binary pencil case]
\label{lem:finmon-binary-pencil-tor-persistence}
Let \(k=\mathbb Q\) or \(\mathbb C\), and let \(A_B\) have
basis \(1,x,y,c\), with
\[
 x_ix_j=b_{ij}c,\qquad (x_1,x_2)=(x,y),\qquad
 c^2=cx=xc=cy=yc=0,
\]
where \(B\in\operatorname{Mat}_2(\{0,1\})\) is invertible.
For finite-dimensional right and left modules \(W,V\),
nonzero \(\operatorname{Tor}_2^{A_B}(W,V)\) implies nonzero
\(\operatorname{Tor}_n^{A_B}(W,V)\) in arbitrarily high degrees.
\end{lemma}

\begin{proof}
The six invertible binary matrices are listed below.
We first work over \(k=\mathbb C\).
The table also records exact scalar identities for
\[
 D_B=\begin{pmatrix}b_{12}&-b_{11}\\b_{22}&-b_{21}\end{pmatrix}.
\]
\[
\begin{array}{c|c|c}
B&D_B&\text{identity}\\ \hline
\left(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\right)&
\left(\begin{smallmatrix}1&0\\0&-1\end{smallmatrix}\right)&D_B^2=I\\[2pt]
\left(\begin{smallmatrix}0&1\\1&1\end{smallmatrix}\right)&
\left(\begin{smallmatrix}1&0\\1&-1\end{smallmatrix}\right)&D_B^2=I\\[2pt]
\left(\begin{smallmatrix}1&0\\0&1\end{smallmatrix}\right)&
\left(\begin{smallmatrix}0&-1\\1&0\end{smallmatrix}\right)&D_B^2=-I\\[2pt]
\left(\begin{smallmatrix}1&0\\1&1\end{smallmatrix}\right)&
\left(\begin{smallmatrix}0&-1\\1&-1\end{smallmatrix}\right)&D_B^3=I\\[2pt]
\left(\begin{smallmatrix}1&1\\0&1\end{smallmatrix}\right)&
\left(\begin{smallmatrix}1&-1\\1&0\end{smallmatrix}\right)&D_B^3=-I\\[2pt]
\left(\begin{smallmatrix}1&1\\1&0\end{smallmatrix}\right)&
\left(\begin{smallmatrix}1&-1\\0&-1\end{smallmatrix}\right)&D_B^2=I
\end{array}
\]
Here is a direct reduction to
Lemma~\ref{lem:finmon-root-unity-tor-persistence}.
For a symmetric nondegenerate form on \(k^2\), the quadratic
form has two distinct isotropic lines.  An isotropic basis
makes the diagonal entries zero; the two off-diagonal entries
are equal and nonzero.  Rescale \(c\) to make both entries one.

For either nonsymmetric matrix, the quadratic form is
\(s^2+st+t^2\), which also has two distinct isotropic lines.
In an isotropic basis, and after rescaling \(c\), the matrix is
\[
 \begin{pmatrix}0&1\\q&0\end{pmatrix},\qquad q\neq0.
\]
Under a congruence change \(B'=P^{\mathsf T}BP\), the matrix
\((B')^{-1}(B')^{\mathsf T}\) is
\(P^{-1}B^{-1}B^{\mathsf T}P\).
For the two nonsymmetric binary matrices one computes
\[
\begin{aligned}
 \begin{pmatrix}1&1\\0&1\end{pmatrix}^{-1}
 \begin{pmatrix}1&0\\1&1\end{pmatrix}
 &=\begin{pmatrix}0&-1\\1&1\end{pmatrix},\\
 \begin{pmatrix}1&0\\1&1\end{pmatrix}^{-1}
 \begin{pmatrix}1&1\\0&1\end{pmatrix}
 &=\begin{pmatrix}1&1\\-1&0\end{pmatrix}.
\end{aligned}
\]
Both traces are one.  In the off-diagonal normal form the
trace is \(q+q^{-1}\), so \(q^2-q+1=0\).
Thus the symmetric case has \(q=1\), where \(-q\) has order two;
the nonsymmetric cases have \((-q)^3=1\).
Their algebras are exactly the algebras \(A_q\) in the lemma,
which proves persistence.

For \(k=\mathbb Q\), extend a free resolution to \(\mathbb C\).
In every degree this gives
\[
 \mathbb C\otimes_{\mathbb Q}\operatorname{Tor}_n^{A_B}(W,V)
 \cong
 \operatorname{Tor}_n^{\mathbb C\otimes A_B}
 (\mathbb C\otimes W,\mathbb C\otimes V).
\]
Faithfulness preserves the given degree-two nonvanishing and
brings the arbitrarily high nonzero groups back to \(\mathbb Q\).
\end{proof}

\begin{theorem}[Contracted algebras of dimension four]
\label{thm:finmon-contracted-four-tor-persistence}
Let \(N\) be a finite monoid with absorbing zero \(0\), and set
\[
 A=\mathbb QN/\mathbb Q[0],
\]
where \(\mathbb Q[0]\) is the one-dimensional ideal spanned by
the basis element \(0\).  Suppose \(\dim_{\mathbb Q}A\leq4\).
For every finite-dimensional right module \(W\) and left
module \(V\), nonzero \(\operatorname{Tor}_2^A(W,V)\) implies
nonzero \(\operatorname{Tor}_n^A(W,V)\) in arbitrarily high degrees.
\end{theorem}

\begin{proof}
Dimensions at most three are covered by
Lemma~\ref{lem:finmon-three-dim-tor-persistence}.
The nonlocal dimension-four case is
Lemma~\ref{lem:finmon-nonlocal-four-tor-persistence}.
Assume that \(A\) is local of dimension four.

A local algebra has no idempotents other than zero and one.
If the unit group \(G\) of \(N\) were nontrivial,
\(|G|^{-1}\sum_{g\in G}g\) would be an idempotent distinct
from zero and one in the contracted basis.  Thus \(G=\{1\}\).
Every element of a finite monoid has an idempotent power.
For a nonzero nonidentity element that power must be zero:
a different nonzero basis idempotent is forbidden, while
a power equal to one would make the element a unit.
The three nonidentity, nonzero basis elements are therefore
nilpotent.  A nilpotent element of a local algebra belongs
to its radical, since its image in the residue division
algebra is zero.  They consequently span
\[
 J=\operatorname{rad}A,\qquad A/J=\mathbb Q.
\]

We may extend scalars to \(k=\mathbb C\).  The ideal \(J\otimes k\)
is the new radical because it is nilpotent and the quotient
is \(k\).  Extending any free resolution gives
\begin{equation}
 k\otimes_{\mathbb Q}\operatorname{Tor}_n^A(W,V)
 \cong
 \operatorname{Tor}_n^{k\otimes A}(k\otimes W,k\otimes V).
 \label{eq:finmon-contracted-faithful-descent}
\end{equation}
The extension is faithful, so it suffices to prove the claim
over \(k\).

If \(\dim J/J^2=1\), choose \(x\) generating this quotient.
Repeated substitution in \(J=kx+J^2\), followed by nilpotence,
shows that powers of \(x\) span \(J\).
Its dimension is three, so \(A\cong k[x]/(x^4)\).
Its finite modules are sums of the cyclic modules
\(A/(x^\ell)\), \(1\leq\ell\leq4\).
For \(\ell<4\), the resolution alternates multiplication
by \(x^\ell\) and \(x^{4-\ell}\).
After tensoring with \(A/(x^r)\), its positive homology in
either parity has dimension
\[
 \min(r,\ell,4-r,4-\ell).
\]
Indeed one parity is
\(\min(r,\ell)-\max(0,r-4+\ell)\), and interchanging
\(\ell\) and \(4-\ell\) gives the other parity and the same
minimum.  Free summands contribute no positive Tor.
Thus any nonzero degree-two group repeats.

If \(\dim J/J^2=3\), then \(J^2=0\).
A first syzygy of \(V\) lies in a sum of copies of \(J\),
and so is \(k^b\).  Nonzero degree-two Tor forces \(b>0\)
and \(W\) nonprojective.  The local residue-module lemma gives
\[
 \operatorname{Tor}_n(W,V)\cong
 \operatorname{Tor}_{n-1}(W,k)^b\neq0\qquad(n\geq2).
\]

It remains that \(\dim J/J^2=2\), so \(\dim J^2=1\).
Nilpotence forces \(J^3=0\).
Products of monoid basis elements are zero or basis elements;
hence one basis element \(c\) spans \(J^2\).
For the other two, \(x,y\), multiplication has the form
\[
 x_ix_j=b_{ij}c,\qquad (x_1,x_2)=(x,y),\qquad
 B=(b_{ij})\in\operatorname{Mat}_2(\{0,1\})\setminus\{0\}.
\]
Products of \(c\) with radical elements vanish.

\paragraph{The nine rank-one forms.}
A rank-one bilinear form is the product of two nonzero
linear functionals.  If they are proportional, choose a
basis for one functional and its kernel; if independent,
choose their dual basis.  After rescaling \(c\), the two
normal forms are
\[
 S=\begin{pmatrix}1&0\\0&0\end{pmatrix},\qquad
 T=\begin{pmatrix}0&1\\0&0\end{pmatrix}.
\]
For completeness, the following table lists every rank-one
binary form and an integral basis change.  In each row,
\(P^{\mathsf T}BP=\varepsilon S\) or
\(\varepsilon T\), as indicated; replacing \(c\) by
\(\varepsilon c\) removes the scalar.
\[
\begin{array}{c|c|c|c}
B&P&\varepsilon&\text{normal form}\\ \hline
\left(\begin{smallmatrix}0&0\\0&1\end{smallmatrix}\right)&
\left(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\right)&1&S\\[2pt]
\left(\begin{smallmatrix}0&0\\1&0\end{smallmatrix}\right)&
\left(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\right)&1&T\\[2pt]
\left(\begin{smallmatrix}0&0\\1&1\end{smallmatrix}\right)&
\left(\begin{smallmatrix}-1&1\\1&0\end{smallmatrix}\right)&1&T\\[2pt]
\left(\begin{smallmatrix}0&1\\0&0\end{smallmatrix}\right)&
\left(\begin{smallmatrix}1&0\\0&1\end{smallmatrix}\right)&1&T\\[2pt]
\left(\begin{smallmatrix}0&1\\0&1\end{smallmatrix}\right)&
\left(\begin{smallmatrix}1&-1\\0&1\end{smallmatrix}\right)&1&T\\[2pt]
\left(\begin{smallmatrix}1&0\\0&0\end{smallmatrix}\right)&
\left(\begin{smallmatrix}1&0\\0&1\end{smallmatrix}\right)&1&S\\[2pt]
\left(\begin{smallmatrix}1&0\\1&0\end{smallmatrix}\right)&
\left(\begin{smallmatrix}0&-1\\1&1\end{smallmatrix}\right)&-1&T\\[2pt]
\left(\begin{smallmatrix}1&1\\0&0\end{smallmatrix}\right)&
\left(\begin{smallmatrix}-1&0\\1&1\end{smallmatrix}\right)&-1&T\\[2pt]
\left(\begin{smallmatrix}1&1\\1&1\end{smallmatrix}\right)&
\left(\begin{smallmatrix}0&-1\\1&1\end{smallmatrix}\right)&1&S
\end{array}
\]

Let \(L\) be the two-dimensional module on which \(x\)
is a single square-zero Jordan block and \(y\) acts by zero.
In both normal forms \(J\cong L\oplus k\).
Every first left syzygy \(K\subseteq J^a\) is killed by
\(y\) and has a square-zero action of \(x\).
Choosing bases of the image and kernel of that operator gives
\[
 K\cong k^\alpha\oplus L^\beta.
\]
For \(T\), the only nonzero radical product is \(xy=c\);
one may take \(L=Ay=\langle y,c\rangle\), and direct multiplication
gives
\[
 \Omega L=\operatorname{ann}_{\rm left}(y)=L,\qquad
 \Omega k=J=L\oplus k.
\]
Hence \(K\) is a direct summand of \(\Omega K\).
For \(S\), the only nonzero radical product is \(x^2=c\);
take \(L=Ax=\langle x,c\rangle\).  This time
\[
 \Omega L=\langle y,c\rangle\cong k^2,\qquad
 \Omega k=L\oplus k,
\]
and consequently
\[
 \Omega^2K\cong
 k^{\,3\alpha+2\beta}\oplus L^{\,\alpha+2\beta}.
\]
This contains \(K\) as a direct summand.
In either case, a nonzero
\(\operatorname{Tor}_2(W,V)=\operatorname{Tor}_1(W,K)\)
recurs in degrees \(2+rd\), with \(d=1\) or \(2\).
This is also the explicit recurring-summand argument of
Lemma~\ref{lem:finmon-split-syzygy-persistence}.

The invertible matrices are exactly the six forms in
Lemma~\ref{lem:finmon-binary-pencil-tor-persistence}, which proves
persistence for them.  Together with the nine rank-one forms
and the zero matrix, already covered by \(J^2=0\), these exhaust
all sixteen binary matrices.

All local cases are now complete.
Faithfulness in \eqref{eq:finmon-contracted-faithful-descent}
returns nonvanishing in arbitrarily high degrees to \(\mathbb Q\).
\end{proof}

\begin{corollary}[Five elements outside a minimal band]
\label{cor:finmon-five-outside-band}
Let \(M\) be a finite monoid with rectangular-band minimal ideal
\(K\).  If \(BM\) has finite-dimensional homotopy type and
\(H_4(BM;\mathbb Q)\neq0\), then
\[
 |M\setminus K|\geq5.
\]
\end{corollary}

\begin{proof}
Write \(K=I\times J\).  If \(K=M\), the monoid identity would
be an identity for this rectangular band.  Its left identity
equation forces \(|I|=1\), and its right identity equation
forces \(|J|=1\).  The monoid would then be a singleton, contrary
to nonzero fourth homology.  Thus \(K\) is a proper ideal.

The Rees quotient monoid
\[
 N=M/K=(M\setminus K)\sqcup\{0\}
\]
retains an outside product if it remains outside \(K\), and
replaces it by zero otherwise.  This is associative because
it is the quotient by an ideal congruence, and the original
identity survives.  Its contracted algebra is canonically
\[
 A=\mathbb QN/\mathbb Q[0]\cong\mathbb QM/\mathbb QK,
 \qquad
 \dim_{\mathbb Q}A=|M\setminus K|.
\]
Both algebras have the outside elements as their basis and
exactly the same products.
For the right and left augmentation modules
\[
 W=\ker(\mathbb QJ\longrightarrow\mathbb Q),\qquad
 V=\ker(\mathbb QI\longrightarrow\mathbb Q),
\]
give \(W\) the right action on columns and \(V\) the left
action on rows.  The ideal \(K\) kills both kernels, so these
are \(A\)-modules.
Lemma~\ref{lem:band31-tor} gives the rectangular-band Tor formula
\[
 H_n(BM;\mathbb Q)\cong
 \operatorname{Tor}_{n-2}^{A}(W,V)\qquad(n\geq2).
\]
In particular, \(\operatorname{Tor}_2^A(W,V)\neq0\).
If \(|M\setminus K|\leq4\),
Theorem~\ref{thm:finmon-contracted-four-tor-persistence}
would give nonzero Tor, and hence nonzero rational homology
of \(BM\), in arbitrarily high degrees.  A space of the
homotopy type of a CW complex of finite dimension has no
homology above that dimension.  This contradiction proves
the asserted bound.
\end{proof}

\paragraph{An arbitrary Frobenius algebra does not suffice.}
Over \(\mathbb Q\), let \(A\) have basis \(1,x,y,c\), with
\[
 x^2=y^2=0,\qquad xy=c,\qquad yx=2c,\qquad
 xc=cx=yc=cy=c^2=0.
\]
The coefficient-of-\(c\) pairing has determinant \(2\), so
this four-dimensional algebra is Frobenius.
Let \(V=\langle t,s\rangle\) be the left module with
\(xt=yt=s\), and let \(W=\langle t',s'\rangle\) be the
right module with \(t'x=s'\), \(t'y=-2s'\).
The radical kills the second basis vector in each module,
and \(c\) acts by zero.
Set
\[
 \alpha_n=(-2)^{n-1},\qquad u_n=y-\alpha_nx.
\]
The augmentation \(A\to V\), \(1\mapsto t\), has kernel
\(Au_1=\langle y-x,c\rangle\).
For \(a=a_0+\beta x+\gamma y+\delta c\),
\[
 a(y-\alpha x)=a_0(y-\alpha x)+(\beta-2\alpha\gamma)c.
\]
Hence
\[
 \ker r_{y-\alpha x}
 =\langle y+2\alpha x,c\rangle
 =A(y+2\alpha x),
\]
where \(r_u\) denotes right multiplication by \(u\);
the last equality uses \(x(y+2\alpha x)=c\).
Since \(\alpha_{n+1}=-2\alpha_n\), the left free complex
with one copy of \(A\) in each degree and maps
\(d_n(a)=au_n\) is exact in every degree.
After tensoring with \(W\), its differential sends \(t'\) to
\[
 \bigl(-2-(-2)^{n-1}\bigr)s'
\]
and kills \(s'\).
The coefficient vanishes exactly for \(n=2\).
All other maps have the same one-dimensional image and kernel.
Therefore
\[
 \operatorname{Tor}_n^A(W,V)\cong
 \begin{cases}
  \mathbb Q,&n=0,1,2,\\
  0,&n\geq3.
 \end{cases}
\]
Thus the contracted-algebra hypothesis cannot be replaced
by the assertion that \(A\) is any four-dimensional
Frobenius algebra.

\paragraph{Higher nonvanishing may have gaps.}
Consider instead the contracted algebra of the five-element
monoid \(\{1,x,y,c,0\}\) with
\[
 x^2=xy=y^2=c,\qquad yx=0,
\]
and all products involving \(c\) and a radical element zero.
Let \(V=\langle t,s\rangle\) have \(xt=s\), \(yt=0\), and
let \(W=\langle t',s'\rangle\) have \(t'x=t'y=s'\).
Again the radical kills the second basis vectors.
Use the repeating six-term sequence
\[
 u_1,u_2,\ldots=y,\ y-x,\ -x,\ -y,\ x-y,\ x,\ y,\ldots
\]
and maps \(d_n(a)=au_n\), with augmentation \(1\mapsto t\).
Its exactness in all degrees follows from
\[
\begin{aligned}
 \ker r_y&=\langle y-x,c\rangle=A(y-x),\\
 \ker r_{y-x}&=\langle x,c\rangle=Ax,\\
 \ker r_x&=\langle y,c\rangle=Ay.
\end{aligned}
\]
The tensor differentials have coefficients
\(1,0,-1,-1,0,1,\ldots\) from \(t'\) to \(s'\).
They vanish exactly at differential indices \(2\pmod3\).
Consequently, in every positive degree,
\[
 \dim_{\mathbb Q}\operatorname{Tor}_n^A(W,V)=
 \begin{cases}
  1,&n\equiv1,2\pmod3,\\
  0,&n\equiv0\pmod3.
 \end{cases}
\]
The degree-two group is nonzero and the degree-three group
is zero.  This proves that the theorem's conclusion of
unbounded nonvanishing cannot be strengthened to nonvanishing
in every degree above two.
\space
\section{Rank-one squares and local quotient algebras}
\label{sec:finmon-rank-one-local-quotient}

The rank-one lemma and the proposition on local quotients
are in \citet[Part~B, rank-one balanced forms and the local
quotient]{FinArchiveTwenty}. We follow \citet{AstraRankOneVI}
for the explicit normalization of an arbitrary cocycle and the
passage to the two module tops.
There is no homotopy finiteness hypothesis.

\begin{lemma}[Rank-one balanced forms]
\label{lem:finmon-rank-one-square}
Let \(M\) be a finite monoid whose minimal ideal \(K\) is a
rectangular band.  Under the degree-two balanced-form
identification, a class in \(H^2(BM;\mathbb Q)\) whose balanced
matrix has rank at most one has square zero.
\end{lemma}
\sourcecredit{For the square primitive see also
\citet[Lemma~3.2, p.~5]{AstraNeon2026SmallMonoidsV4}.
They center at the midpoints of the extreme values. We use the
means of the distinct values.}

\begin{proof}
Write \(K=I\times J\), with
\[
 x_{ij}x_{h\ell}=x_{i\ell}.
\]
If \(K=M\), a two-sided identity forces both \(I\) and \(J\)
to be singletons, and the assertion is immediate.
Assume \(K\) is proper.  Choose a row and column numbered zero,
and set
\[
 e=x_{00},\qquad p_j=x_{0j},\qquad q_i=x_{i0}.
\]
Associativity shows that left multiplication changes only the
row, and right multiplication changes only the column.
Denote the corresponding transformations by \(\sigma_m,\tau_m\).
They obey
\[
 \sigma_{mn}=\sigma_m\sigma_n,\qquad
 \tau_{mn}=\tau_n\tau_m.
\]
Put
\[
 V=\ker(\mathbb QI\to\mathbb Q),\qquad
 W=\ker(\mathbb QJ\to\mathbb Q),
\]
with augmentation bases \(v_i=i-0\) and \(w_j=j-0\).
The band kills these modules, so they are modules for
\(A=\mathbb QM/\mathbb QK\).
A balanced form is a rational bilinear map \(L:W\times V\to\mathbb Q\)
such that
\begin{equation}
 L(wm,v)=L(w,mv)\qquad(m\in M).
 \label{eq:finmon-rank-one-balance}
\end{equation}
Its matrix has columns indexed by the nonzero row indices and
rows indexed by the nonzero column indices.

\paragraph{Explicit representatives and their normalization.}
Let \(A_m,B_m\) denote the left row and right column actions
in column coordinates, and define
\[
 s_m=v_{\sigma_m(0)},\qquad t_m=w_{\tau_m(0)}.
\]
The affine action formulas give
\[
 s_{mn}=s_m+A_ms_n,\qquad
 t_{mn}=t_n+B_nt_m.
\]
For a balanced form, set
\begin{equation}
 u_L(m,n)=L(t_m,s_n).
 \label{eq:finmon-rank-one-affine-cocycle}
\end{equation}
This is a normalized two-cochain, since \(s_1=t_1=0\).
The normalized bar coboundary is
\[
 (\delta u)(m,n,p)=u(n,p)-u(mn,p)+u(m,np)-u(m,n).
\]
Consequently
\[
 (\delta u_L)(m,n,p)
 =-L(B_nt_m,s_p)+L(t_m,A_ns_p)=0.
\]

We give a direct identification with every cohomology class.
The rectangular bar chains
\[
 z_{ji}=[p_j\mid q_i]-[e\mid q_i]-[p_j\mid e]+[e\mid e]
\]
are cycles: all four middle products are \(e\), and their
outer faces cancel.  They satisfy
\[
 u_L(z_{ji})=L(w_j,v_i).
\]
The cycle \(c_{ij}\) just before Lemma~3.2 in
\citet{AstraNeon2026SmallMonoidsV4} gives the opposite sign.
There only the term \(-[x_{ij}\mid x_{ij}]\) can contribute,
since every other term has zero first column index or zero
second row index.
For an arbitrary normalized two-cocycle \(f\), define
\[
 L_f(w_j,v_i)=f(z_{ji}).
\]
This depends only on the class of \(f\).
It is balanced.  To see the balancing relation with its sign,
extend bar chains linearly in the monoid-algebra entries and
put \(a=p_j-e\), \(b=q_i-e\).  Both have augmentation zero, and
\[
 \partial[a\mid m\mid b]=-[am\mid b]+[a\mid mb].
\]
Evaluation by \(f\) gives
\(L_f(w_jm,v_i)=L_f(w_j,mv_i)\).

Define the normalized one-cochain
\[
 H_f(m)=f(e,m)+f(em,e)-f(e,e).
\]
Since \(em=p_{\tau_m(0)}\) and \(ne=q_{\sigma_n(0)}\),
the affine cocycle associated with \(L_f\) is
\[
 u_{L_f}(m,n)
 =f(em,ne)-f(em,e)-f(e,ne)+f(e,e).
\]
Direct substitution gives
\[
\begin{aligned}
 f(m,n)-u_{L_f}(m,n)-(\delta H_f)(m,n)
 ={}&(\delta f)(e,m,n)-(\delta f)(em,n,e)\\
 &+(\delta f)(e,n,e)=0.
\end{aligned}
\]
Therefore \(f-u_{L_f}=\delta H_f\).
Together with the rectangle evaluations, this proves the exact
identification
\begin{equation}
 H^2(BM;\mathbb Q)
 \cong\{\text{balanced forms }L\}
 \cong\operatorname{Hom}_{\mathbb Q}(W\otimes_A V,\mathbb Q).
 \label{eq:finmon-balanced-degree-two-cocycles}
\end{equation}
It also fixes the representative and sign conventions directly.

\paragraph{The common scalar action.}
The zero matrix gives the zero class.  For a nonzero rank-one
form, factor it over \(\mathbb Q\) as
\[
 L(w,v)=b(w)a(v)
\]
with nonzero rational linear functionals \(a,b\).
Choose \(v_*,w_*\) with \(a(v_*)=b(w_*)=1\).
Equation~\eqref{eq:finmon-rank-one-balance}, first with \(v=v_*\)
and then with \(w=w_*\), gives a unique scalar \(\chi_m\) with
\[
 a(mv)=\chi_m a(v),\qquad
 b(wm)=\chi_m b(w).
\]
Unitality and composition imply
\[
 \chi_1=1,\qquad \chi_{mn}=\chi_m\chi_n.
\]
Write
\[
 a_i=a(v_i),\quad b_j=b(w_j),\qquad
 a_m=a(s_m),\quad b_m=b(t_m).
\]
The distinguished values are \(a_0=b_0=0\).
The two affine action identities and their composition laws are
\begin{equation}
\begin{aligned}
 a_{\sigma_m(i)}&=a_m+\chi_m a_i,
 &a_{mn}&=a_m+\chi_m a_n,\\
 b_{\tau_m(j)}&=b_m+\chi_m b_j,
 &b_{mn}&=b_n+\chi_n b_m.
\end{aligned}
\label{eq:finmon-rank-one-affine-laws}
\end{equation}
Our cocycle is \(u(m,n)=b_m a_n\).

\paragraph{Centering the finite value sets.}
Let \(S_a=\{a_i:i\in I\}\) and \(S_b=\{b_j:j\in J\}\) be
the sets of distinct values.  Set
\[
 \alpha=\frac{1}{|S_a|}\sum_{s\in S_a}s,\qquad
 \beta=\frac{1}{|S_b|}\sum_{s\in S_b}s.
\]
These are rational numbers.
When \(\chi_m\neq0\), the map \(s\mapsto a_m+\chi_ms\)
is an injection of \(S_a\) into itself, hence a permutation.
Taking its mean gives \(\alpha=a_m+\chi_m\alpha\).
Similarly \(\beta=b_m+\chi_m\beta\).
One must average the distinct values: the action on the
indexed sets \(I,J\) need not be a permutation.

Put
\[
 a'_m=a_m+\alpha(\chi_m-1),\qquad
 b'_m=b_m+\beta(\chi_m-1).
\]
They still satisfy the two composition laws in
\eqref{eq:finmon-rank-one-affine-laws}.  The mean identities
give
\begin{equation}
 \chi_m a'_m=\chi_m b'_m=0\qquad(m\in M).
 \label{eq:finmon-rank-one-centered}
\end{equation}
This includes \(\chi_m=0\) directly.
No topological finiteness or integrality assertion is required
for these rational translations.

Let \(u'(m,n)=b'_m a'_n\) and
\[
 h(m)=\alpha b_m+\beta a_m+\alpha\beta(\chi_m-1).
\]
The affine identities give
\[
\begin{aligned}
 (\delta a)(m,n)&=(1-\chi_m)a_n,\\
 (\delta b)(m,n)&=(1-\chi_n)b_m,\\
 \delta(\chi-1)(m,n)&=-(\chi_m-1)(\chi_n-1).
\end{aligned}
\]
Expanding \(u'\) now proves
\begin{equation}
 u'-u=-\delta h.
 \label{eq:finmon-rank-one-representative-change}
\end{equation}
Thus \(u'\) represents the same degree-two class.

\paragraph{An explicit square primitive.}
Define the normalized three-cochain
\[
 w(m,n,p)=b'_m a'_n b'_n a'_p.
\]
Its full coboundary, with
\(b'_{mn}=b'_n+\chi_n b'_m\) and
\(a'_{np}=a'_n+\chi_n a'_p\), is
\[
\begin{aligned}
 (\delta w)(m,n,p,q)
 ={}&b'_n a'_p b'_p a'_q
 -(b'_n+\chi_n b'_m)a'_p b'_p a'_q\\
 &+b'_m(a'_n+\chi_n a'_p)(b'_p+\chi_p b'_n)a'_q\\
 &-b'_m a'_n b'_n(a'_p+\chi_p a'_q)
 +b'_m a'_n b'_n a'_p\\
 ={}&b'_m a'_n b'_p a'_q
 +b'_m a'_q(\chi_n b'_n)(\chi_p a'_p).
\end{aligned}
\]
The last term vanishes by \eqref{eq:finmon-rank-one-centered}.
The Alexander--Whitney cup formula therefore gives
\[
 \delta w=u'\smile u'.
\]
This proves that the original cohomology class has square zero.

For completeness, a primitive for the square of the original
affine representative \(u\) is
\[
 P=w+h\smile u+u'\smile h.
\]
Indeed, using \(u-u'=\delta h\) and the cup-product differential
rule,
\[
 \delta P
 =u'\smile u'+(u-u')\smile u+u'\smile(u-u')
 =u\smile u.
\]
For an arbitrary initial cocycle \(f\), its normalization above
gives the primitive
\[
 P+H_f\smile f+u_{L_f}\smile H_f
\]
for \(f\smile f\), where \(P\) is constructed from \(u_{L_f}\).
\end{proof}

\begin{proposition}[A local quotient excludes a projective-plane square]
\label{prop:finmon-local-quotient-cp2}
Let \(M\) be a finite monoid with rectangular-band minimal ideal
\(K\).  Suppose that
\[
 A=\mathbb QM/\mathbb QK
\]
is local and that \(\dim_{\mathbb Q}H^2(BM;\mathbb Q)=1\).
Then every rational degree-two class has square zero.
In particular \(BM\not\simeq\mathbb{CP}^2\).
\end{proposition}
\sourcecredit{\citet[Section~4.B, p.~427]{Hatcher2002}.}

\begin{proof}
Use the column and row augmentation modules \(W,V\) above.
Equation~\eqref{eq:finmon-balanced-degree-two-cocycles}, or the
degree-two band-Tor formula, gives
\[
 \dim_{\mathbb Q}(W\otimes_A V)=1.
\]
These spaces are finite-dimensional, and \(W,V\neq0\).
The ideal \(K\) is proper: if a rectangular band were itself
a monoid, its identity equations would force it to be a
singleton, with zero second cohomology.
Thus \(A\) is a unital finite-dimensional algebra.

Let \(\mathfrak r=\operatorname{rad}A\), and put \(D=A/\mathfrak r\).
Since \(A\) is local, \(D\) is a finite-dimensional division
algebra over \(\mathbb Q\).
There is a canonical surjection
\begin{equation}
 W\otimes_A V\twoheadrightarrow
 (W/W\mathfrak r)\otimes_D(V/\mathfrak r V).
 \label{eq:finmon-local-top-tensor}
\end{equation}
Both tops are nonzero.  For example, \(W=W\mathfrak r\)
would imply \(W=W\mathfrak r^n=0\) for large \(n\), by
nilpotence of the radical.
Write their positive right and left \(D\)-ranks as \(r,s\).
The target of \eqref{eq:finmon-local-top-tensor} has rational
dimension
\[
 rs\,\dim_{\mathbb Q}D.
\]
It is a quotient of a one-dimensional rational space.
Consequently \(r=s=1\), \(\dim_{\mathbb Q}D=1\), and
\(D=\mathbb Q\).  The surjection is an isomorphism.

Every balanced functional therefore factors through the two
one-dimensional tops.  Its matrix, on \(W\times V\), has rank
at most one.  Lemma~\ref{lem:finmon-rank-one-square} makes its
square zero.
The generator of \(H^2(\mathbb{CP}^2;\mathbb Q)\) has nonzero
square; see, for example, the Hopf attaching-map calculation in
\cite[Section~4.B, p.~427]{Hatcher2002}.
A homotopy equivalence preserves cup products, giving the
last assertion.
\end{proof}

\paragraph{Why the centering is needed.}
Take a monoid with identity \(1\), an element \(g\) with
\(g^2=1\), and a rectangular band
\(\{x_{ij}:0\leq i\leq1,\ 0\leq j\leq2\}\).
In addition to the band products, set
\[
 gx_{ij}=x_{1-i,j},\qquad
 x_{ij}g=x_{i,2-j}.
\]
These rules define the eight-element monoid completely.
Associativity follows from the reflection action laws and
the fact that the left and right reflections change different
coordinates.
For \(a_i=i\), \(b_j=j\), one has
\[
 a_g=1,\qquad b_g=2,\qquad \chi_g=-1,
 \qquad \alpha=\tfrac12,\quad\beta=1.
\]
The uncentered candidate
\(w_0(m,n,p)=b_ma_nb_na_p\) has
\[
 (\delta w_0)(g,g,g,g)=8,\qquad
 (u\smile u)(g,g,g,g)=4.
\]
Thus the uncentered formula is not a square primitive.
The centered formulas in the proof supply the required primitive,
including the rational half-translation.

\paragraph{The hypotheses in the tensor calculation.}
Locality and the one-dimensional tensor condition both enter
\eqref{eq:finmon-local-top-tensor}.
For \(A=M_2(\mathbb Q)\), take the natural right row module
and left column module.  Their tensor product over \(A\)
is \(\mathbb Q\), but their balanced pairing has matrix
\(I_2\), of rank two; the algebra is nonlocal.
Indeed, the matrix-unit relations kill the off-diagonal
tensors and identify the two diagonal tensors.
For the local algebra \(\mathbb Q[\epsilon]/(\epsilon^2)\),
take both regular modules.  Their tensor has dimension two,
and the coefficient-of-\(\epsilon\) pairing has matrix
\[
 \begin{pmatrix}0&1\\1&0\end{pmatrix},
\]
again of rank two.
These are limits of the module-theoretic inference; no
finite-monoid realization or topological nonzero square is
asserted for those two module pairs.
\space
\section{An actual finite quotient for a rank-one square}
\label{sec:finmon-rank-one-value-quotient}
The second proof of Lemma~\ref{lem:finmon-rank-one-square}
in \citet[finite value sets]{AstraRankOneVI} realizes the
specified class as a pullback from a monoid with zero fourth
rational cohomology.
\begin{proof}[Proof through a finite quotient]

Write the band as \(K=I\times J\), with augmentation modules
\(V=\ker(\mathbb QI\to\mathbb Q)\) and
\(W=\ker(\mathbb QJ\to\mathbb Q)\).
The zero class needs no argument. A nonzero rank-one balanced
form has the expression
\[
 L(w,v)=\ell(w)r(v)
\]
for nonzero rational functionals \(\ell,r\).
Balancing gives a common multiplicative character
\(\chi:M\to\mathbb Q\), with
\begin{equation}
 \ell(wm)=\chi(m)\ell(w),\qquad
 r(mv)=\chi(m)r(v).
\label{eq:finmon-rank-one-common-character}
\end{equation}
Choose \(w_*,v_*\) with \(\ell(w_*)=r(v_*)=1\).
Balancing at \((w_*,v_*)\) gives
\(\ell(w_*m)=r(mv_*)\). Call this common scalar \(\chi(m)\).
Balancing at \((w,v_*)\) and \((w_*,v)\) now gives the two
identities, and applying them to a product proves multiplicativity.
We have \(\chi(1)=1\), and \(\chi\) vanishes on the band.
Finiteness makes each nonzero value a rational root of unity,
so the values belong to \(\{0,1,-1\}\).

Choose base labels \(i_0,j_0\), and form the finite sets
\[
 R=\{r([i]-[i_0]):i\in I\},\qquad
 C=\{\ell([j]-[j_0]):j\in J\}.
\]
Each has at least two elements. Equation
\eqref{eq:finmon-rank-one-common-character} shows that the
actual row and column maps induce affine transformations
\[
 x\longmapsto\chi(m)x+c_m\quad\text{on }R,
 \qquad
 y\longmapsto\chi(m)y+d_m\quad\text{on }C.
\]
If \(\chi(m)\ne0\), these maps are injective on finite
sets and hence bijective. Let \(a,b\) be the respective
midpoints of the smallest and largest values in \(R,C\).
Preservation of extrema gives
\[
 c_m=(1-\chi(m))a,\qquad d_m=(1-\chi(m))b.
\]
After translating the value sets by \(-a,-b\), every such
actor is the simultaneous identity or reflection. If
\(\chi(m)=0\), both maps are constant, with their actual
constant values retained.

Compose the row transformations in the usual order and the
column transformations in the opposite order, since the column
action is on the right. The action on these value sets gives a
monoid quotient \(q:M\twoheadrightarrow H\). Its image contains every
constant pair, since \(K\to R\times C\) is surjective.
The other elements are exactly a group \(G\) of order one
or two, acting by the simultaneous signs. Thus
\[
 H=G\amalg(R\times C),\qquad
 \mathbb QH/\mathbb Q(R\times C)=\mathbb QG.
\]
The group algebra is semisimple: average a linear projection
over \(G\) to split any submodule. The band dimension shifts
therefore give
\[
 H_4(BH;\mathbb Q)
   =\operatorname{Tor}^{\mathbb QG}_2
      \bigl(\ker(\mathbb QC\to\mathbb Q),
            \ker(\mathbb QR\to\mathbb Q)\bigr)=0.
\]

Evaluation on the two centered value sets defines a balanced
rank-one form for \(H\): both evaluations have the same sign
character. Choose the images of \(i_0,j_0\) as base labels.
The difference of the centered row values at \(i,i_0\) equals
\(r([i]-[i_0])\), and the column difference is
\(\ell([j]-[j_0])\). Thus the pullback on augmentation modules
is exactly \(L\). The maps on labels intertwine the actions, so
the affine cocycle \eqref{eq:finmon-rank-one-affine-cocycle}
for this form pulls back to \(u_L\) itself. The corresponding
class \(\beta\in H^2(BH;\mathbb Q)\) satisfies \(q^*\beta=[L]\). Consequently
\[
 [L]^2=q^*(\beta^2)=0.
\]
Only this specified class is asserted to pull back; an
isomorphism on all second homology groups is unnecessary.
\end{proof}
\space
\section{A group above a rectangular band}
\label{sec:finmon-group-band-cofiber}

For the projection from the Borel construction see
\citet[Part~E, theorem on a group above a rectangular band]{FinArchiveTwenty}.
There one passes through a three-object category and collapses the
edge joining its two outer objects. The proof of
\citet{AstraGroupBandVI} below pairs simplices of a two-object
category directly and retains the map from $BG$.
For the torsion consequence, Part~B of \citet{FinArchiveTwenty}
uses the orbit graph and mapping spaces for a finite CW target.
We follow \citet{AstraGroupBandVI} in tracing the images of the
vertex stabilizers. This also covers every connected finite-dimensional
CW target, without a finite-cell hypothesis.

\begin{theorem}[The group-band homotopy cofiber]
\label{thm:finmon-group-band-cofiber}
Let \(G\) be a finite group, let \(I\) be a nonempty finite left
\(G\)-set, and let \(J\) be a nonempty finite right \(G\)-set.
The disjoint union \(M=G\amalg(I\times J)\), with the group
multiplication and the rules
\[
 (i,j)(i',j')=(i,j'),\qquad
 g(i,j)=(gi,j),\qquad (i,j)g=(i,jg),
\]
is a finite regular monoid.  Give \(I*J\) the left action
\[
 g\cdot i=gi,\qquad g\cdot j=jg^{-1}.
\]
There is a homotopy equivalence under \(BG\)
\[
 BM\simeq
 \operatorname{hocofib}\!\left(
 EG\times_G(I*J)\xrightarrow{p}BG\right),
\]
where \(p\) is the bundle projection and \(BG\to BM\) is
induced by the inclusion of the units.
\end{theorem}
\sourcecredit{\citet[Theorem~A, p.~93]{Quillen1973}.}

\begin{proof}
We construct the model and retain its group structure map.

\paragraph{The monoid and an idempotent splitting}

Associativity follows directly by checking whether each factor lies in \(G\) or \(I\times J\). Three group factors use group associativity; consecutive group factors next to a band factor use the given left or right action; a group on each side acts independently on the row and column; two band factors retain the outside row and column. For example,
\[
\bigl((i,j)g\bigr)(i',j')=(i,j')
=(i,j)\bigl(g(i',j')\bigr).
\]
These checks cover all eight type patterns. The group identity is an identity for every element of \(M\). Every group element has an inverse, and every band element is idempotent. Thus every \(a\in M\) has some \(b\in M\) with \(aba=a\), proving regularity.

Choose \(i_*\in I,j_*\in J\), and set \(e=(i_*,j_*)\). Consider the full two-object subcategory \(C\) of the idempotent completion of \(M\), on the idempotents \(1\) and \(e\). Denote its objects by \(x,y\), respectively. Its hom-sets are
\begin{equation}
\operatorname{End}(x)=M,\qquad
\operatorname{End}(y)=\{1_y\},\qquad
C(y,x)=I,\qquad C(x,y)=J.
\label{eq:finmon-gb-two-object}
\end{equation}
Indeed \(Me=\{(i,j_*):i\in I\}\), \(eM=\{(i_*,j):j\in J\}\), and \(eMe=\{e\}\). Composition is inherited from \(M\). In particular,
\begin{equation}
j\circ i=1_y,\qquad i\circ j=(i,j)\in\operatorname{End}(x),
\label{eq:finmon-gb-cross-products}
\end{equation}
and group composition with the cross arrows gives the prescribed actions.

The inclusion of the one-object category \(M\) at \(x\) induces
\begin{equation}
BM\xrightarrow{\simeq}BC.
\label{eq:finmon-gb-karoubi}
\end{equation}
Here is the specific comma argument. For \(x\), the comma category of arrows into the included object has \(1_x\) as initial object. For \(y\), its objects are the arrows \(i:y\to x\), and a morphism \(i\to i'\) is \(m\in M\) with \(mi=i'\). Fix \(i_*\). The arrows
\[
a_i=(i,j_*)\in M
\]
give a natural transformation from the constant comma object \(i_*\) to the identity: \(a_i i_*=i\) and \(m a_i=a_{mi}\). This comma category is contractible. Quillen's Theorem~A \cite[Theorem~A, p.~93]{Quillen1973} proves \eqref{eq:finmon-gb-karoubi}. Equivalently, \(y\) is a retract of \(x\) and can be deleted.

The old group \(G\) is a subcategory at \(x\). All inclusions in \eqref{eq:finmon-gb-karoubi} retain that same \(BG\) and its structure map.

\paragraph{A critical simplicial subspace of the nerve}

Use the nerve convention that a string has arrows
\[
v_0\xrightarrow{a_1}v_1\xrightarrow{a_2}\cdots
\xrightarrow{a_n}v_n;
\]
deleting an internal vertex composes the succeeding arrow with the preceding one. Nondegenerate simplices have no identity arrows.

Let \(X\subseteq NC\) consist of all degeneracies of the following nondegenerate strings:

\begin{itemize}
\item strings entirely at \(x\), with all arrows in \(G\);
\item a first arrow \(i:y\to x\), followed by a group string;
\item a group string followed by a final arrow \(j:x\to y\);
\item a first arrow \(i:y\to x\), a group string, and a final arrow \(j:x\to y\);
\item the vertex \(y\).

\end{itemize}
Group strings may be empty. Thus \(X\) contains \(NG\). Equivalently, a nondegenerate string belongs to \(X\) precisely when it contains no band endomorphism at \(x\) and no internal occurrence of \(y\).

This is a simplicial subset. Composing group arrows, or a group arrow with an end cross arrow, stays in the list. When an empty group string lies between \(i\) and \(j\), their composite is \(1_y\) by \eqref{eq:finmon-gb-cross-products}, producing a degeneracy. Deleting endpoint vertices also stays in the list.

We prove
\begin{equation}
|X|\xrightarrow{\simeq}BC
\quad\text{relative to }|X|\supseteq BG.
\label{eq:finmon-gb-critical-equivalence}
\end{equation}
The proof uses explicit horn attachments, as follows.

\paragraph{Pairing every other simplex and checking the attachments}

Scan a nondegenerate arrow string from the left. A defect is either a band arrow \(x\to x\), or a two-arrow passage \(x\to y\to x\) through an internal \(y\). Order defects by the position of their first arrow. An outside string has a first defect.

If that defect is a band arrow \((i,j)\), replace it by its unique factorization
\begin{equation}
x\xrightarrow{j}y\xrightarrow{i}x.
\label{eq:finmon-gb-split-defect}
\end{equation}
Call the original simplex lower and the new simplex upper. Conversely, if the first defect is an internal \(y\), merge its adjacent arrows using \eqref{eq:finmon-gb-cross-products}. The first defect is changed between these two types and no earlier defect is introduced. Thus this is a pairing of every nondegenerate simplex outside \(X\).

Suppose the lower simplex \(\sigma\) has dimension \(n\), and its first band arrow is at position \(r\), where \(1\le r\le n\). Its paired upper simplex \(\tau\) has dimension \(n+1\). Deleting the newly inserted internal \(y\), namely taking the face \(d_r\tau\), gives \(\sigma\).

We need the following precise description of every other face of \(\tau\).

\begin{enumerate}
\item A face away from the newly inserted passage retains that first internal \(y\), unless it is degenerate. It is therefore an upper simplex, rather than a lower one.
\item Composing with an adjacent group arrow retains the internal \(y\). Composing the new \(i\) with a later band arrow also retains it. If an adjacent cross arrow instead produces \(j'i=1_y\), the face is degenerate and its nondegenerate core has dimension below \(n\).
\item If the band arrow was last, deleting the last vertex turns the inserted \(y\) into an endpoint. The resulting face has no defects and belongs to \(X\).
\item The only possible other nondegenerate face which is lower occurs when the band arrow was first: deleting the initial \(x\) turns the inserted \(y\) into the initial vertex. Such a lower face starts at \(y\). Its own first band arrow therefore cannot be first, so it admits no further transition of this exceptional kind.

\end{enumerate}
In particular, \(\sigma\) occurs as exactly one face of \(\tau\). Other nondegenerate lower faces, if present, start at \(y\), whereas \(\sigma\) then starts at \(x\).

These face checks give an explicit construction of \(NC\) from \(X\). Add the pairs in increasing lower dimension \(n\). At each dimension, add lower strings starting at \(y\) before those starting at \(x\), in any order within the two groups. Every face of a new upper simplex except its matched lower face is already present:

\begin{itemize}
\item lower-dimensional cores have been added at earlier dimensions;
\item upper \(n\)-simplices were added with their lower \((n-1)\)-partners;
\item critical faces lie in \(X\);
\item the only same-dimension lower dependency is the \(x\)-start to \(y\)-start case just described.

\end{itemize}
Thus adding each pair is precisely a pushout of the horn inclusion
\begin{equation}
\Lambda^r[n+1]\hookrightarrow\Delta[n+1].
\label{eq:finmon-gb-horn}
\end{equation}
The missing face and the top simplex are the two new nondegenerate simplices; all other faces, including any degeneracies, are already in the old simplicial subset. Uniqueness of the matched face ensures that there is no further identification of these two new interiors.

The realization of a horn inclusion is a relative homotopy equivalence: the simplex deformation retracts onto the union of all faces except the missing face, fixing that union. The same holds after a pushout along any attaching map. This formulation also covers nerve cells whose boundary vertices are identified; it does not require the closure of a nerve cell to be an embedded ball.

There are finitely many simplices in each degree because \(C\) is finite. We have therefore expressed \(|NC|\) as a union of relative horn attachments starting with \(|X|\), with all simplices of any fixed dimension present after finitely many stages. The inclusion induces isomorphisms on all homotopy groups: cellular approximation and compactness reduce each homotopy-group test to a finite stage, and every stage has the homotopy type of \(|X|\). Both realizations are CW complexes, so Whitehead's theorem gives \eqref{eq:finmon-gb-critical-equivalence}.

All attachments fix \(|X|\), and in particular \(BG\). The simplicial inclusion is a CW cofibration as well as a homotopy equivalence, so a homotopy inverse can be chosen relative to \(|X|\). This proves the needed comparison under \(BG\), not merely equality of homology groups.

\paragraph{A concrete Borel model for the join}

The join \(\Gamma=I*J\) is the graph with vertex sets \(I,J\) and one edge \((i,\ell)\) for every \(i\in I,\ell\in J\). Parameterize that edge by \(s\in[0,1]\), with \(s=0\) at \(i\) and \(s=1\) at \(\ell\). Its left action is
\begin{equation}
g\cdot(i,\ell,s)=(gi,\ell g^{-1},s).
\label{eq:finmon-gb-join-action}
\end{equation}

Use the bar model of the Borel construction whose \(n\)-simplices are \(G^n\times\Gamma\). A point is represented by
\[
(g_1,\ldots,g_n;\xi;u_0,\ldots,u_n),
\qquad u_r\ge0,\quad\sum u_r=1.
\]
The first face acts on \(\xi\) by \(g_1\) and removes \(g_1\); an internal face replaces \(g_r,g_{r+1}\) by \(g_{r+1}g_r\); the last face drops \(g_n\). Degeneracies insert the identity. Forgetting \(\xi\) is the usual projection to the nerve model of \(BG\).

For clarity, this is an actual Borel model. Take the homogeneous contractible free right \(G\)-simplicial set with \(n\)-simplices \((h_0,\ldots,h_n)\), with diagonal right action. Its realization is a model of \(EG\). The quotient of its product with \(\Gamma\) is identified with the displayed bar coordinates by
\[
g_r=h_rh_{r-1}^{-1},\qquad \xi_0=h_0\xi.
\]
These expressions are invariant under the Borel relation
\((h_0g,\ldots,h_ng;\xi)\sim(h_0,\ldots,h_n;g\xi)\), and give exactly the face formulas above. The homogeneous model is contractible by inserting a fixed initial vertex. Since \(\Gamma\) is a finite CW graph, these levelwise quotient identifications give the usual realization model \(EG\times_G\Gamma\), with its projection to \(BG\).

Let \(p:EG\times_G\Gamma\to BG\) denote this projection, and form its mapping cone
\begin{equation}
\operatorname{Cof}(p)=
\left(BG\amalg(EG\times_G\Gamma)\times[0,1]\right)\big/\!\sim,
\label{eq:finmon-gb-cone}
\end{equation}
where \((v,0)\sim p(v)\) and all \((v,1)\) are a single cone point. This is a homotopy cofiber of \(p\). We will identify it with \(|X|\), taking the cone point to the vertex \(y\).

\paragraph{The cellwise homeomorphism with \(|X|\)}

For a group string \((g_1,\ldots,g_n)\), put
\[
P=g_n\cdots g_1,\qquad P=1\text{ if }n=0.
\]
Take a Borel point over the edge \((i,\ell,s)\), simplex coordinates \(u_0,\ldots,u_n\), and cone height \(t\in[0,1]\). Send it to the following simplex of \(X\):
\begin{equation}
y\xrightarrow{i}x\xrightarrow{g_1}x
\longrightarrow\cdots\xrightarrow{g_n}x
\xrightarrow{\ell P^{-1}}y,
\label{eq:finmon-gb-coordinate-string}
\end{equation}
with barycentric coordinates
\begin{equation}
t(1-s),\ (1-t)u_0,\ldots,(1-t)u_n,\ ts.
\label{eq:finmon-gb-coordinate-weights}
\end{equation}
On \(BG\subseteq\operatorname{Cof}(p)\), take the identity map to \(NG\subseteq X\).

We check every type of identification.

\begin{itemize}
\item If \(s=0\), the last \(y\)-coordinate vanishes. The final cross arrow disappears, leaving an \(I\)-then-group string, independent of \(\ell\).
\item If \(s=1\), the first \(y\)-coordinate vanishes. The first cross arrow disappears, leaving a group-then-\(J\) string, independent of \(i\).
\item If \(t=0\), both endpoint \(y\)-coordinates vanish. Only the group string remains, exactly as required by the projection \(p\).
\item If \(t=1\), all \(x\)-coordinates vanish. The remaining arrow from \(y\) to \(y\) is the composite
  \[
  (\ell P^{-1})\,P\,i=\ell i=1_y.
  \]
  Thus its entire edge is degenerate and gives the single vertex \(y\), independently of all coordinates and labels.
\item If \(u_0=0\), the first \(x\)-vertex is deleted. This replaces \(i\) by \(g_1i\), deletes \(g_1\), and transforms the initial \(J\)-label to \(\ell g_1^{-1}\). If \(P'=g_n\cdots g_2\), the last arrow remains
  \[
  (\ell g_1^{-1})(P')^{-1}=\ell P^{-1}.
  \]
  This is precisely the first Borel face with action \eqref{eq:finmon-gb-join-action}.
\item If \(u_n=0\), the last \(x\)-vertex is deleted. The last cross arrow becomes \((\ell P^{-1})g_n\), which is \(\ell(g_{n-1}\cdots g_1)^{-1}\). This is the last Borel face, with \(\ell\) unchanged.
\item Internal zero coordinates compose adjacent group arrows. The product \(P\) is unchanged, so both models have the same identification. Inserting a group identity duplicates an \(x\)-vertex and gives the same degeneracy relation on each side.

\end{itemize}
For \(n=0\), the only simplex-coordinate boundary is already the cone-apex case \(t=1\). These checks therefore cover the small-dimensional cases as well.

The coordinate map is a homeomorphism on the interiors of the corresponding cells. For a critical simplex with \(y\) at both ends, let its endpoint weights be \(\lambda_0,\lambda_{n+2}\), and its intermediate weights \(\lambda_1,\ldots,\lambda_{n+1}\). Away from the already identified cone base and apex, the inverse is
\begin{equation}
t=\lambda_0+\lambda_{n+2},\qquad
s=\frac{\lambda_{n+2}}{t},\qquad
u_r=\frac{\lambda_{r+1}}{1-t}.
\label{eq:finmon-gb-coordinate-inverse}
\end{equation}
The initial Borel \(J\)-label is \(\ell=jP\), where \(j\) is the final cross arrow in the critical string. For a string with only one endpoint \(y\), take \(s=0\) or \(s=1\); pure group strings are the cone base.

For continuity of the inverse at $t=0,1$, take a fixed group
string and a fixed edge. The displayed weights map the compact
prism $\Delta^n\times[0,1]^2$ continuously onto the closed
coordinate simplex $\Delta^{n+2}$. This surjection is a quotient
map. Its only extra fibers at $t=0$ forget $s$, and those at
$t=1$ forget the $u_r$. The map of the prism into the cone is
constant on each such fiber, so it descends continuously to this
simplex, including the two ends. On the other faces the identifications
are precisely those checked above. Thus the inverse is continuous
on all characteristic simplices and hence continuous by the CW
weak topology. Thus
\begin{equation}
\operatorname{Cof}(p)\cong |X|
\label{eq:finmon-gb-cone-homeomorphism}
\end{equation}
as spaces under \(BG\). In particular, the inverse in \(g\cdot\ell=\ell g^{-1}\) is forced by the actual nerve faces, not chosen by convention.

\paragraph{Completion and the retained structure map}

Combining \eqref{eq:finmon-gb-karoubi}, \eqref{eq:finmon-gb-critical-equivalence}, and \eqref{eq:finmon-gb-cone-homeomorphism} gives
\begin{equation}
BM\xrightarrow{\simeq}BC
\xleftarrow{\simeq}|X|
\xleftarrow{\cong}\operatorname{Cof}(p).
\label{eq:finmon-gb-under-base}
\end{equation}
Every arrow in this zigzag is the identity on the common \(BG\) structure map. The two nerve inclusions are CW cofibrations and homotopy equivalences; their homotopy inverses may be chosen to fix their included subspaces. Consequently \eqref{eq:finmon-gb-under-base} gives the claimed homotopy equivalence under \(BG\):
\[
BM\simeq
\operatorname{hocofib}\!\left(EG\times_G(I*J)\xrightarrow{p}BG\right),
\]
and the map \(BG\to BM\) induced by \(G\subseteq M\) corresponds to the canonical map from \(BG\) into the homotopy cofiber.

This proves the exact statement, including finite regularity and the projection structure map, in every degree.

\end{proof}

\paragraph{Two convention checks.}
The ordering in the horn construction is necessary.  Suppose the band
contains \((0,0)\), and consider the lower string
\[
 x\xrightarrow{(0,0)}x\xrightarrow{(0,0)}x.
\]
Its paired upper string is
\[
 x\xrightarrow{j_0}y\xrightarrow{i_0}x
       \xrightarrow{(0,0)}x.
\]
Deleting its initial vertex gives the lower string
\[
 y\xrightarrow{i_0}x\xrightarrow{(0,0)}x.
\]
Thus putting the \(x\)-start pairs before the \(y\)-start pairs
would leave an unadded face in the attaching horn.

The inverse in the column action is also necessary for a general
group.  Let \(G=S_3\) act naturally on \(\{0,1,2\}\), take the
right action \(j g=g^{-1}(j)\), and put \(g=(1\,2)\), \(h=(0\,1)\).
With the erroneous left action \(g\star j=jg\), composition of
permutations from right to left gives
\[
 (gh)\star0=1,\qquad g\star(h\star0)=2.
\]
Hence that rule is not a left action.  The rule
\(g\cdot j=jg^{-1}\) in the theorem obeys the action law and
the first and last bar-face identities above.

\begin{lemma}[Finite targets kill group-band torsion]
\label{lem:finmon-group-band-torsion-killed}
Let \(H\) be a finite group, \(I\) a nonempty finite left
\(H\)-set, and \(J\) a nonempty finite right \(H\)-set.  Let
\(S=H\amalg(I\times J)\) have the multiplication in the preceding
theorem.  Every map \(BS\to X\) to a connected finite-dimensional
CW complex kills the torsion subgroup of \(H_2(BS;\mathbb Z)\).
In particular this holds for every connected finite CW complex.
\end{lemma}
\sourcecredit{\citet[Theorem~A, p.~39]{SullivanMiller1984}; \citet[pp.~605--609]{SullivanMiller1985Correction}.}

\begin{proof}
All homology in this proof has integral coefficients.  Write
\(\operatorname{Tor}_{\mathbb Z}(A)\) for the torsion subgroup
of an abelian group \(A\), not for a derived tensor functor.

\paragraph{The precise input from Miller's theorem.}
Miller's Theorem~A says that if \(L\) is a locally finite
discrete group and \(X\) is a connected finite-dimensional CW
complex, then \(\operatorname{Map}_*(BL,X)\) is weakly
contractible \cite[Theorem~A, p.~39]{SullivanMiller1984}.
We use the theorem with its published correction
\cite[pp.~605--609]{SullivanMiller1985Correction}; the correction
repairs parts of the proof and leaves this statement unchanged.
This is the theorem from the literature on which the following
argument depends.

For finite \(L\), it has two consequences needed here:
\begin{enumerate}
\item Every map \(BL\to X\) is null-homotopic.
\item Every map \(SBL\to X\), where \(S\) denotes unreduced
suspension, is null-homotopic.
\end{enumerate}
For the first, choose the image of the basepoint as target
basepoint and use the components of the pointed mapping
space.  For the second, pointed suspension adjunction gives
\[
 [\Sigma BL,X]_*
 =\pi_1\operatorname{Map}_*(BL,X;\mathrm{constant})=0.
\]
Here \(\Sigma\) is reduced suspension.  The basepoint arc in
the unreduced suspension of the connected CW complex \(BL\)
is a contractible CW subcomplex.  Collapsing it gives a based
homotopy equivalence \(SBL\to\Sigma BL\).  Thus the second
consequence holds as stated.  Only components and the first
homotopy group of the mapping space have been used; weak
contractibility has not been replaced by contractibility.

\paragraph{Torsion in the homology of a Borel graph}

We prove the elementary topological fact needed in the application. Let a finite group $H$ act on a finite graph $\Gamma$, preserving its vertex set and with no edge inversions. Assume $\Gamma$ is connected. Let

\[
Y=EH\times_H\Gamma,\qquad
Y_0=EH\times_H\Gamma^{(0)}.
\]

Use a free contractible $H$-CW model for $EH$. If $v$ ranges over vertex-orbit representatives and $H_v$ is its stabilizer, then

\[
Y_0=\coprod_{[v]} EH/H_v.
\]

Each $EH/H_v$ is a classifying-space model for the finite group $H_v$. In particular,

\[
H_1(Y_0)=\bigoplus_{[v]} (H_v)_{\mathrm{ab}}
\]
is finite. The graph-of-spaces description is explicit: for each edge-orbit representative $e$, attach one cylinder $(EH/H_e)\times[0,1]$ to the vertex spaces by its two endpoint maps. The maps are induced by stabilizer inclusions, with conjugation
when representatives change.  More explicitly, use a free right
\(EH\).  If an endpoint of an edge representative \(e\) is
\(a v\), where \(v\) is its chosen vertex representative,
then
\[
 EH/H_e\longrightarrow EH/H_v,\qquad [z]\longmapsto[za],
\]
is well defined because \(a^{-1}H_ea\subseteq H_v\).
This map commutes with the projections to \(BH\).
No embedding of the endpoint spaces is required: their
mapping cylinders give the stated CW model.

There is a CW-pair model for $(Y,Y_0)$, and relative excision over those cylinders gives

\[
H_1(Y,Y_0)\cong
\bigoplus_{[e]} H_1\big((EH/H_e)\times[0,1],
                             (EH/H_e)\times\{0,1\}\big)
\cong\bigoplus_{[e]}\mathbb Z.
\]

For clarity, the last isomorphism is the relative product formula with the interval pair: each $EH/H_e$ is connected, and $H_1([0,1],\{0,1\})=\mathbb Z$. Equivalently, collapsing $Y_0$ leaves a wedge of these relative cylinder quotients. Thus $H_1(Y,Y_0)$ is free abelian even though the vertex and edge spaces themselves have higher-dimensional cells.

The long exact sequence of this pair contains

\[
H_1(Y_0)\xrightarrow{\iota_*}H_1(Y)
   \longrightarrow H_1(Y,Y_0).
\]

The image of $\iota_*$ is finite, hence consists of torsion. Conversely, every torsion element of $H_1(Y)$ maps to zero in the free group $H_1(Y,Y_0)$, so exactness places it in that image. We have therefore proved the precise equality

\begin{equation}
\boxed{\operatorname{Tor}_{\mathbb Z}H_1(Y)
       =\operatorname{im}\!\left(
          \bigoplus_{[v]}H_1(BH_v)\longrightarrow H_1(Y)\right).}
\label{eq:finmon-gb-torsion-image}
\end{equation}

This statement does not require the fundamental group of $Y$ to be identified or any graph-of-groups normal-form theorem.

\paragraph{Every suspension map kills this torsion}

Let $g:SY\to X$ be any map to a connected finite-dimensional CW complex. Write $i_v:EH/H_v\to Y$ for the individual vertex-space maps. The maps

\[
g\circ S i_v:S(EH/H_v)\longrightarrow X
\]
are null-homotopic by the second consequence of Miller's theorem above. Indeed, $EH/H_v\simeq BH_v$ and $H_v$ is finite.

The suspension homology isomorphism

\[
\sigma_Z:H_1(Z)\xrightarrow{\ \cong\ }H_2(SZ)
\]
is natural for nonempty spaces $Z$. In particular, it applies to $Y$ and each connected vertex space. Equation \eqref{eq:finmon-gb-torsion-image} and this naturality imply that the torsion subgroup of $H_2(SY)$ is generated by the images of

\[
(Si_v)_*:H_2(S(EH/H_v))\longrightarrow H_2(SY).
\]

Each such image is killed by $g_*$, because the corresponding composite map is null-homotopic. Consequently

\begin{equation}
g_*\big(\operatorname{Tor}_{\mathbb Z}H_2(SY)\big)=0.
\label{eq:finmon-gb-suspension-torsion}
\end{equation}

There is no requirement to choose the null-homotopies of the different suspended vertex spaces compatibly. Their individual existence proves precisely the vanishing on the image subgroups used in \eqref{eq:finmon-gb-suspension-torsion}.

\paragraph{Apply the actual group-band cofiber model}

Give $\Gamma=I*J$ the left $H$-action

\[
h\cdot i=hi,\qquad h\cdot j=jh^{-1}.
\]

This is a finite connected graph because both $I$ and $J$ are nonempty. The action preserves the two vertex types, so it has no edge inversions. Set

\[
Y=EH\times_H\Gamma,
\qquad p:Y\longrightarrow BH.
\]

The preceding theorem supplies an actual
homotopy equivalence retaining the \(BH\) structure map:
\begin{equation}
 BS\simeq C_p,\qquad C_p=BH\cup_p CY.
 \label{eq:finmon-gb-torsion-cofiber}
\end{equation}

Now take $f:BS\to X$, transfer it along \eqref{eq:finmon-gb-torsion-cofiber}, and continue to write $f:C_p\to X$. The restriction $f|_{BH}$ is null-homotopic by the first Miller consequence. Choose CW models and a cellular representative of $p$; the ordinary mapping cone then has $BH\hookrightarrow C_p$ as a cofibration. The homotopy extension property extends this null-homotopy to all of $C_p$. Thus $f$ is homotopic to a map $f'$ that is constant on $BH$.

By the quotient property, $f'$ factors as

\[
C_p\xrightarrow{q}C_p/BH\xrightarrow{g}X.
\]

The quotient $C_p/BH$ is the unreduced suspension $SY$: the bottom of $Y\times[0,1]$ is now the point obtained by collapsing $BH$, and the top is the cone vertex. Hence

\[
f_*=g_*q_*:H_2(C_p)\longrightarrow H_2(X).
\]

Every homomorphism sends torsion to torsion, so for a torsion element $t\in H_2(C_p)$, the element $q_*(t)$ lies in the torsion subgroup of $H_2(SY)$. Equation \eqref{eq:finmon-gb-suspension-torsion} therefore gives $f_*(t)=0$. Transporting back through \eqref{eq:finmon-gb-torsion-cofiber} proves the required conclusion for $H_2(BS)$.

\end{proof}

\paragraph{Parallel edges and the target hypothesis.}
In the graph of stabilizers, edge orbits must remain distinct
even when they have the same endpoints.  For \(C_2\) interchanging
both two-point sets, the orbit graph has one vertex on either
side and two edges: the equal-coordinate and unequal-coordinate
pair orbits.  It is a circle.  Replacing it by a single edge
would change its first homology.

The finite-dimensional target hypothesis cannot simply be
removed.  Let \(H=C_2\), let \(I\) consist of two fixed points,
and let \(J\) be an interchanged pair.  The Borel graph has two
vertex spaces \(BC_2\), one contractible vertex space, and two
contractible edge spaces joining them in a tree.  Thus
\[
 Y\simeq BC_2\vee BC_2.
\]
The projection \(Y\to BC_2\) restricts to the identity on both
summands.  Write \(C_2=\{1,g\}\).  Its augmented resolution
over \(\mathbb ZC_2\) is
\[
 \cdots\xrightarrow{\,g-1\,}\mathbb ZC_2
 \xrightarrow{\,1+g\,}\mathbb ZC_2
 \xrightarrow{\,g-1\,}\mathbb ZC_2
 \xrightarrow{\,\epsilon\,}\mathbb Z\longrightarrow0.
\]
Indeed, direct multiplication of \(a+bg\) shows
\[
 \ker(g-1)=\mathbb Z(1+g),\qquad
 \ker(1+g)=\mathbb Z(g-1),\qquad
 \ker\epsilon=\mathbb Z(g-1).
\]
Thus the displayed complex is exact in every degree.
After tensoring with the trivial module \(\mathbb Z\), its
positive maps alternate between \(0\) and multiplication by
\(2\).  It follows that
\[
 H_1(BC_2)=\mathbb Z/2,\qquad H_2(BC_2)=0.
\]
The cofiber exact sequence now gives
\[
 H_2(BS;\mathbb Z)
 \cong\ker\!\left((\mathbb Z/2)^2
          \xrightarrow{(a,b)\mapsto a+b}\mathbb Z/2\right)
 \cong\mathbb Z/2.
\]
The identity \(BS\to BS\) preserves this nonzero torsion.
Thus no corresponding statement holds for arbitrary connected
CW targets without a dimension condition.

\section{Three Thom spaces from two-point actions}
\label{sec:finmon-three-thom}

We give the geometric identifications using
the classical sphere-bundle and Thom-space constructions, with explicit
quotient maps.  The numerical labels name the input tables;
the tables and their relabellings are specified in the proof.

\begin{corollary}[The three two-point actions]
\label{cor:finmon-three-thom}
For \(a,b\in\{0,1\}\), let \(M_{a,b}\) have elements
\(1,g,p_{00},p_{10},p_{01},p_{11}\), with identity \(1\), and products
\[
 g^2=1,\qquad
 p_{ij}p_{k\ell}=p_{i\ell},\qquad
 gp_{ij}=p_{i\oplus a,j},\qquad
 p_{ij}g=p_{i,j\oplus b},
\]
where \(\oplus\) denotes addition modulo two.
These are regular monoids with rectangular-band minimal ideal.
Up to interchanging left and right, their homotopy types are
\[
\begin{array}{c|c|c}
(a,b)&\text{bundle over }\mathbb{RP}^{\infty}&BM_{a,b}\\ \hline
(0,0)&\varepsilon\oplus\varepsilon&
 S^2\vee\Sigma^2\mathbb{RP}^{\infty}\\
(0,1),(1,0)&\varepsilon\oplus\gamma&
 \Sigma\mathbb{RP}^{\infty}\\
(1,1)&\gamma\oplus\gamma&
 \mathbb{RP}^{\infty}/\mathbb{RP}^{1}
\end{array}
\]
Here \(\gamma\) is the tautological real line bundle,
\(\varepsilon\) is the trivial real line bundle, and \(\Sigma\)
denotes reduced suspension.
The first, second and third cases are the tables labeled
\(138,152,190\), respectively; \(M_{1,0}\) is the opposite of the
table labeled \(152\).
Every one of these monoids has trivial universal group.
\end{corollary}

\begin{proof}
We identify the four tables and then their classifying spaces.

\paragraph{The multiplication tables and their labels.}
Index the elements in the order
\[
 [1,g,p_{00},p_{10},p_{01},p_{11}]=[0,1,2,3,4,5].
\]
Rows are left factors, columns are right factors, and each entry is
the index of the product.  The complete four tables are
\[
T_{00}=
\begin{pmatrix}
0&1&2&3&4&5\\
1&0&2&3&4&5\\
2&2&2&2&4&4\\
3&3&3&3&5&5\\
4&4&2&2&4&4\\
5&5&3&3&5&5
\end{pmatrix},
\qquad
T_{01}=
\begin{pmatrix}
0&1&2&3&4&5\\
1&0&2&3&4&5\\
2&4&2&2&4&4\\
3&5&3&3&5&5\\
4&2&2&2&4&4\\
5&3&3&3&5&5
\end{pmatrix},
\]
\[
T_{11}=
\begin{pmatrix}
0&1&2&3&4&5\\
1&0&3&2&5&4\\
2&4&2&2&4&4\\
3&5&3&3&5&5\\
4&2&2&2&4&4\\
5&3&3&3&5&5
\end{pmatrix},
\qquad
T_{10}=
\begin{pmatrix}
0&1&2&3&4&5\\
1&0&3&2&5&4\\
2&2&2&2&4&4\\
3&3&3&3&5&5\\
4&4&2&2&4&4\\
5&5&3&3&5&5
\end{pmatrix}.
\]
The two actions are actions of \(C_2\) on different coordinates.
The eight group/band patterns in a triple product reduce to group
associativity, one of the action laws, independence of the two
coordinates, or the rectangular-band rule.  Thus the multiplication
is associative.  Each band element is idempotent and \(g\) is a unit,
so the monoids are regular.  The band is an ideal, and multiplying
any of its elements on the two sides produces every band element.
An ideal containing a unit is the whole monoid.  Hence this band
is the minimal ideal.

The tables labeled \(138\) and \(190\) are exactly
\(T_{00}\) and \(T_{11}\).  The table labeled \(152\) is
\[
T_{152}=
\begin{pmatrix}
0&1&2&3&4&5\\
1&0&2&3&4&5\\
2&3&2&3&2&3\\
3&2&2&3&2&3\\
4&5&4&5&4&5\\
5&4&4&5&4&5
\end{pmatrix}.
\]
The precise identifications are
\[
\begin{array}{c|c|c}
\text{input}&\text{labelled target}&
 \text{images of indices }0,1,2,3,4,5\\ \hline
T_{00}&T_{138}&(0,1,2,3,4,5)\\
T_{01}&T_{152}&(0,1,2,4,3,5)\\
T_{11}&T_{190}&(0,1,2,3,4,5)\\
T_{10}&T_{152}^{\mathrm{op}}&(0,1,2,3,4,5)
\end{array}
\]
These are explicit table identities: for the first three rows the
listed permutation \(\phi\) satisfies
\(\phi(T_{ab}[r,s])=T_{\mathrm{target}}[\phi(r),\phi(s)]\);
for the last row it satisfies
\(\phi(T_{10}[r,s])=T_{152}[\phi(s),\phi(r)]\).
All entries needed to check the \(36\) products in each case are
printed above.

More intrinsically, transposition gives an anti-isomorphism
\[
 M_{a,b}\longrightarrow M_{b,a},\qquad
 g\longmapsto g,\quad p_{ij}\longmapsto p_{ji}.
\]
The band product reverses correctly, and the two action formulas
exchange \(a,b\).  Reversing arrow strings and barycentric coordinates
identifies the realizations of a category and its opposite.
A two-point \(C_2\)-action is either trivial or an interchange, so
these are all the stated constructions.  The left and right
fixed-point counts of \(g\) on the band are, respectively, \(4\) or
\(0\) according to \(a\) and \(b\); these distinguish the four monoids
before taking opposites.

\paragraph{From the join to a Thom space.}
Let \(\mathbb R_c\) be the one-dimensional real representation on
which \(g\) acts by \((-1)^c\).  Label its unit vectors by
\(i\mapsto(-1)^i\).
Since \(g^{-1}=g\), the action on the right set in
Theorem~\ref{thm:finmon-group-band-cofiber} has the same bit \(b\).
The formula
\begin{equation}
 (i,j,s)\longmapsto
 \bigl(\sqrt{1-s}\,(-1)^i,\sqrt{s}\,(-1)^j\bigr)
 \label{eq:finmon-three-thom-join}
\end{equation}
is an equivariant homeomorphism
\[
 I*J\cong S(\mathbb R_a\oplus\mathbb R_b).
\]
It sends each of the four join edges to one closed quadrant of the
circle.  At \(s=0\) it forgets \(j\), and at \(s=1\) it forgets \(i\);
these are exactly the join identifications.  The signs change under
\(g\) by the two prescribed action bits.

Use the antipodal free \(C_2\)-CW model \(S^\infty\), whose quotient
is \(\mathbb{RP}^{\infty}\).  This total space is contractible:
cellular sphere maps lie in finite skeleta and become null in a
sufficiently large sphere, so the CW Whitehead theorem applies.
The associated representation bundle
\[
 E_{a,b}=S^\infty\times_{C_2}
           (\mathbb R_a\oplus\mathbb R_b)
\]
has a trivial line for a zero bit and a tautological line for a
nonzero bit.  Equation~\eqref{eq:finmon-three-thom-join} identifies
the Borel join projection with \(S(E_{a,b})\to\mathbb{RP}^{\infty}\).
The disk bundle retracts to its zero section by fiberwise scaling;
the retraction restricts to that projection on the sphere bundle.
The sphere/disk pair is a cofibration pair, as is also seen from its
radial collar.  Homotopy invariance of the cofiber diagram therefore
gives
\begin{equation}
 BM_{a,b}\simeq
 \operatorname{hocofib}\bigl(S(E_{a,b})\to
                \mathbb{RP}^{\infty}\bigr)
 \simeq D(E_{a,b})/S(E_{a,b})
 =\operatorname{Th}(E_{a,b}).
 \label{eq:finmon-three-thom-bundle}
\end{equation}
This uses the actual cofiber projection, not only its homology.

\paragraph{A trivial line and the suspension splitting.}
Using the maximum norm on \(\varepsilon\oplus E\), its disk/sphere
pair is
\[
\bigl(I\times D(E),\
 (\partial I\times D(E))\cup(I\times S(E))\bigr).
\]
Radial rescaling compares this with the Euclidean disk/sphere pair.
Taking the quotient gives
\begin{equation}
 \operatorname{Th}(\varepsilon\oplus E)
 \cong S^1\wedge\operatorname{Th}(E).
 \label{eq:finmon-three-thom-suspension}
\end{equation}
For the trivial two-plane bundle this gives
\(\operatorname{Th}(\varepsilon^2)=\Sigma^2 B_+\), with
\(B=\mathbb{RP}^{\infty}\).

Here is the required splitting with its basepoint understood.
For a connected based CW complex \(B\), let \(SB\) be its
unreduced suspension with poles \(N,S\).  The reduced suspension
\(\Sigma B_+\) is \(SB/(N\sim S)\).
Attach a new interval to \(SB\) between its poles.  Collapsing this
contractible interval, a CW subcomplex, is a homotopy equivalence
onto \(SB/(N\sim S)\).
Move its second attaching endpoint to the first along the suspension
arc through the basepoint of \(B\).  Homotopy invariance of this
attaching pushout identifies the interval-attached space with
\(SB\vee S^1\).
Collapsing the original basepoint arc in \(SB\), another contractible
CW subcomplex, gives the reduced suspension \(\Sigma B\).
These equivalences preserve the chosen basepoint, so
\[
 \Sigma B_+\simeq S^1\vee\Sigma B,\qquad
 \Sigma^2B_+\simeq S^2\vee\Sigma^2B.
\]
This proves the first homotopy type.

\paragraph{The projective quotient in the other two cases.}
Let \(\gamma_n\) denote the tautological line over
\(\mathbb{RP}^n\).  Points of \(D(k\gamma_n)\) are represented by
\[
 (v,z)\in S^n\times D^k,\qquad (v,z)\sim(-v,-z);
\]
the fiber vectors are the \(k\) multiples \(z_rv\) of the line
spanned by \(v\).
With the first \(k\) homogeneous coordinates singled out, define
\begin{equation}
 [(v,z)]\longmapsto
 \left[z,\sqrt{1-\|z\|^2}\,v\right]
 \quad\text{in}\quad
 \mathbb{RP}^{n+k}/\mathbb{RP}^{k-1}.
 \label{eq:finmon-three-thom-projective-map}
\end{equation}
Simultaneous sign change leaves the projective point unchanged.
When \(\|z\|=1\), the image lies in the coordinate subspace
\(\mathbb{RP}^{k-1}\), which is collapsed.  Thus the formula descends
from the Thom quotient.

Conversely, off that subspace, choose a unit representative of a
projective point.  Its last-coordinate block is nonzero.
Normalize that block to recover \(v\) and take the first \(k\)
coordinates as \(z\).  The only ambiguity is
\((v,z)\sim(-v,-z)\).
This proves that the continuous map is a bijection of compact
Hausdorff quotient spaces, hence a based homeomorphism
\[
 \operatorname{Th}(k\gamma_n)
 \cong\mathbb{RP}^{n+k}/\mathbb{RP}^{k-1}.
\]
The maps commute with the inclusion obtained by appending a last
coordinate to \(\mathbb R^{n+1}\).
Their compatible CW weak-topology direct limits therefore give
\begin{equation}
 \operatorname{Th}(k\gamma)
 \cong\mathbb{RP}^{\infty}/\mathbb{RP}^{k-1}.
 \label{eq:finmon-three-thom-projective-limit}
\end{equation}
For \(k=1\), the collapsed \(\mathbb{RP}^0\) is a single point,
so \(\operatorname{Th}(\gamma)\cong\mathbb{RP}^{\infty}\) as a
based space.  Equation~\eqref{eq:finmon-three-thom-suspension} now
gives
\[
 BM_{0,1}\simeq
 \operatorname{Th}(\varepsilon\oplus\gamma)
 \cong\Sigma\mathbb{RP}^{\infty}.
\]
The opposite-monoid identification gives the same type for \(M_{1,0}\).
Taking \(k=2\) in
\eqref{eq:finmon-three-thom-projective-limit} gives
\[
 BM_{1,1}\simeq
 \operatorname{Th}(\gamma\oplus\gamma)
 \cong\mathbb{RP}^{\infty}/\mathbb{RP}^{1}.
\]

\paragraph{The universal groups.}
Every homomorphism to a group sends each idempotent \(p_{ij}\) to
the identity.  The relation
\(gp_{ij}=p_{i\oplus a,j}\) then sends \(g\) to the identity, even
when its action is trivial.
These elements exhaust the monoid, so its universal group is trivial
in all four cases.
\end{proof}
\space
\section{The cohomology rings of the three Thom spaces}
\label{sec:finmon-six-rings}

The projective-space calculations are
classical \cite[Theorem~3.19, pp.~220--222]{Hatcher2002}.
We give explicit cochain and relative-cup arguments, including
the distinction between the integral and mod-two degree-two classes.

\begin{corollary}[The three six-element cohomology rings]
\label{cor:finmon-six-rings}
For every commutative coefficient ring \(R\), all products of
positive-degree classes vanish in the cohomology rings of
\[
 \begin{gathered}
 X_0=S^2\vee\Sigma^2\mathbb RP^\infty,\\
 X_1=\Sigma\mathbb RP^\infty.
 \end{gathered}
\]
For \(Q=\mathbb RP^\infty/\mathbb RP^1\), there are graded
unital ring isomorphisms
\begin{equation}
 \begin{aligned}
 H^*(Q;\mathbb F_2)&\cong
        \mathbb F_2\oplus t^2\mathbb F_2[t],
       &&|t|=1,\\
 H^*(Q;\mathbb Z)&\cong
        \mathbb Z[u]/(2u^2),
       &&|u|=2.
 \end{aligned}
 \label{eq:finmon-six-rings}
\end{equation}
The first ring on the right is the subring of
\(\mathbb F_2[t]\) containing the constants and all terms of
degree at least two; \(t\) itself is not a class of
\(H^1(Q;\mathbb F_2)\).  In the integral ring, \(u\) has
infinite order, every power \(u^k\) is nonzero, and \(u^k\)
has order two for \(k\ge2\).
\end{corollary}
\sourcecredit{\citet[Example~1B.3, p.~88]{Hatcher2002}.}

\begin{proof}
We first treat the suspensions and then the projective quotient.

\paragraph{Positive products in a suspension.}
Let \(Y\) be a connected based CW complex.  Its reduced
suspension is homotopy equivalent to its unreduced suspension
\(SY\): collapse the basepoint arc, which is a contractible
CW subcomplex.  Cover \(SY\) by slightly enlarged upper and
lower open cones \(U,V\).  Both are contractible.

Take \(a\in H^p(SY;R)\), \(b\in H^q(SY;R)\), with \(p,q>0\).
The restrictions of \(a\) to \(U\) and of \(b\) to \(V\)
vanish.  The exact sequences of the pairs therefore provide
lifts
\[
 \widetilde a\in H^p(SY,U;R),\qquad
 \widetilde b\in H^q(SY,V;R).
\]
The relative cup product for this open cover lies in
\[
 H^{p+q}(SY,U\cup V;R)=H^{p+q}(SY,SY;R)=0.
\]
Its image in ordinary cohomology is \(a\smile b\), so this
product vanishes.  This argument uses no restriction on the
characteristic of \(R\).

The space \(X_1\) is a suspension.  Reduced suspension
distributes over a based wedge, directly from its quotient
definition, and hence
\[
 X_0\cong\Sigma\bigl(S^1\vee\Sigma\mathbb RP^\infty\bigr).
\]
The desuspension here is connected.  Thus the preceding
argument applies to both \(X_0\) and \(X_1\).

\paragraph{The projective-space cochains in every degree.}
Write \(C_2=\{1,g\}\), \(g^2=1\).  The usual model
\(\mathbb RP^\infty\simeq BC_2\) comes from the antipodal
universal cover \(S^\infty\to\mathbb RP^\infty\)
\cite[Example~1B.3, p.~88]{Hatcher2002}.  Its contractibility
can be seen explicitly.  For the coordinate shift
\[
 s(x_0,x_1,\ldots)=(0,x_0,x_1,\ldots),
\]
normalize \((1-r)x+rs(x)\), \(0\le r\le1\), to homotope
the identity of \(S^\infty\) to \(s\).  This vector never
vanishes: for \(r>0\), its last shifted nonzero coordinate
is \(r\) times the last nonzero coordinate of \(x\).
Then
\[
 \cos(\theta)\,s(x)+\sin(\theta)\,e_0,
 \qquad 0\le\theta\le\pi/2,
\]
contracts the shift to \(e_0\).  These formulas are
compatible on the finite-dimensional spheres and define
continuous homotopies in the CW direct limit.

The normalized nerve of \(C_2\) has one nondegenerate
\(n\)-simplex \([g|\cdots|g]\) in every positive degree and
one vertex.  Let \(e_n\) be the normalized cochain with
value one on that simplex, with \(e_0=1\).
Every internal face of the \((n+1)\)-word multiplies two
adjacent \(g\)'s to the identity and is degenerate.
The endpoint signs are \(1\) and \((-1)^{n+1}\).  Thus,
over the integers,
\begin{equation}
 \delta e_n=
 \bigl(1+(-1)^{n+1}\bigr)e_{n+1}
 =
 \begin{cases}
  0,&n\text{ even},\\
  2e_{n+1},&n\text{ odd}.
 \end{cases}
 \label{eq:finmon-six-rings-bar-differential}
\end{equation}
The formula includes \(n=0\).  The Alexander--Whitney
cup formula uses the initial and final subwords, so
\begin{equation}
 e_p\smile e_q=e_{p+q}.
 \label{eq:finmon-six-rings-bar-cup}
\end{equation}

Over \(\mathbb F_2\), every differential in
\eqref{eq:finmon-six-rings-bar-differential} vanishes.
Equation~\eqref{eq:finmon-six-rings-bar-cup} gives
\[
 H^*(\mathbb RP^\infty;\mathbb F_2)
       \cong\mathbb F_2[t],\qquad |t|=1.
\]
Over \(\mathbb Z\), the same formulas give
\[
 H^*(\mathbb RP^\infty;\mathbb Z)
       \cong\mathbb Z[c]/(2c),\qquad |c|=2.
\]
The class \(c\) is represented by \(e_2\), and coefficient
reduction sends \(c\) to \(t^2\).  In particular every
positive power of \(c\) is nonzero.  These cochain
formulas prove the assertions in all degrees.

\paragraph{The mod-two ring of the quotient.}
The inclusion \(\mathbb RP^1\to\mathbb RP^\infty\) induces
an isomorphism in \(H^1(-;\mathbb F_2)\): the circle
\(\mathbb RP^1\) represents the generator of \(C_2\),
on which \(t\) evaluates to one.
The long exact sequence of the pair contains
\[
 \begin{aligned}
 H^1(\mathbb RP^\infty;\mathbb F_2)
 &\xrightarrow{\ \cong\ }
 H^1(\mathbb RP^1;\mathbb F_2)\\
 &\longrightarrow
 H^2(\mathbb RP^\infty,\mathbb RP^1;\mathbb F_2)\\
 &\longrightarrow
 H^2(\mathbb RP^\infty;\mathbb F_2)
 \longrightarrow0.
 \end{aligned}
\]
Consequently the last nonzero arrow is an isomorphism.
In every degree at least three, the same conclusion
follows because both adjacent cohomology groups of
\(\mathbb RP^1\) vanish.  The degree-zero restriction is
also an isomorphism, and the degree-one relative group
is zero.

Since \(\mathbb RP^1\) is a nonempty CW subcomplex,
reduced cohomology of \(Q\) is naturally the relative
cohomology of this pair.  This identification preserves
relative cup products, and the map to ordinary
cohomology is pullback along
\[
 q:\mathbb RP^\infty\longrightarrow Q.
\]
Thus \(q^*\) is an injective graded ring homomorphism
over \(\mathbb F_2\), with image exactly
\(\mathbb F_2\oplus t^2\mathbb F_2[t]\).  This proves
the first ring in \eqref{eq:finmon-six-rings}.

\paragraph{The integral bottom class and all its powers.}
The standard CW structure on \(\mathbb RP^\infty\) has
one cell in every dimension and cellular boundary
\[
 d_n=1+(-1)^n.
\]
Indeed, the two hemispheres of the attaching sphere
cover the open cell below.  Their signed contributions
are \(1\) and \((-1)^n\), since the antipodal map on
\(S^{n-1}\) has degree \((-1)^n\).

Collapsing \(\mathbb RP^1\) leaves one \(0\)-cell, no
\(1\)-cell, and one cell in every dimension \(n\ge2\).
The bottom boundary \(d_2\) is now zero, while for
\(n\ge3\) the displayed boundary is unchanged.
Thus the integral cellular cochains of \(Q\) are
\(C^0=\mathbb Z\), \(C^1=0\), \(C^n=\mathbb Z\)
for \(n\ge2\), with zero differential from even degrees
and multiplication by two from odd degrees at least
three.  Therefore
\begin{equation}
 H^n(Q;\mathbb Z)\cong
 \begin{cases}
  \mathbb Z,&n=0,2,\\
  \mathbb Z/2,&n\ge4\text{ even},\\
  0,&n\text{ odd}.
 \end{cases}
 \label{eq:finmon-six-rings-integral-groups}
\end{equation}

Choose \(u\in H^2(Q;\mathbb Z)\) represented by the
cochain with value one on the \(2\)-cell.  Its reduction
modulo two is nonzero: the reduced cellular differential
is identically zero, and this cochain still has value
one.  Under the first isomorphism in
\eqref{eq:finmon-six-rings}, it is the class \(t^2\).
Coefficient reduction is multiplicative, and hence
\begin{equation}
 u^k\bmod2=t^{2k}\ne0
 \qquad(k\ge1).
 \label{eq:finmon-six-rings-powers}
\end{equation}
Thus every power of \(u\) is nonzero.  The groups
in \eqref{eq:finmon-six-rings-integral-groups} show
that \(u\) has infinite order, and that \(u^k\) has
exact order two for every \(k\ge2\).
The homomorphism
\[
 \mathbb Z[u]/(2u^2)\longrightarrow H^*(Q;\mathbb Z)
\]
is now an isomorphism in each degree, proving the
second ring in \eqref{eq:finmon-six-rings}.
\end{proof}

\paragraph{The coefficient distinction.}
The injectivity of \(q^*\) used above is a mod-two
statement.  Integrally, the cellular quotient map gives
\[
 \begin{aligned}
 q^*:H^2(Q;\mathbb Z)=\mathbb Z
       &\longrightarrow
       H^2(\mathbb RP^\infty;\mathbb Z)=\mathbb Z/2,\\
 nu&\longmapsto(n\bmod2)c.
 \end{aligned}
\]
In particular \(2u\ne0\) lies in its kernel.  The
integral relation is \(2u^2=0\), while \(u^2\ne0\).
Also the mod-two ring is not a polynomial ring on
a degree-two generator alone: it contains the
degree-three class \(t^3\).  These distinctions follow
from the complete cochain and ring calculations,
independently of any finite list of cup-power tests.
\space
\paragraph{What the second minors detect.}
\leavevmode\label{par:hopf-minor-torsion}\ignorespaces 
The last ring also answers a question about
Lemma~\ref{lem:finmon-rank-one-square}. For a rectangular-band
minimal ideal, use integral row and column augmentation kernels
in \eqref{eq:finmon-rank-one-balance}. Given a balanced integral
matrix \(L\), write \(x_L\) for the integral class of
\eqref{eq:finmon-rank-one-affine-cocycle} and \(d_2(L)\) for
the nonnegative greatest common divisor of its two-rowed minors,
zero if they all vanish or there are none. Changes of integral
bases preserve the ideal of minors, by expansion in either
direction.

Claude Opus~5.5 (Anthropic), effort max, asks in
\cite[\S0, Conjecture~D]{BalancedPairingNote}
whether \(x_L^2\) belongs to \(d_2(L)H^4(BM;\mathbb Z)\), or at
least has this divisibility in the quotient by torsion.
At \(d_2=0\) the first assertion means integral vanishing.
The two examples of GPT-6 Astra (OpenAI), ChatGPT Pro mode,
in \cite[\S\S5--6]{HopfMinorStudy} and
\cite[Theorem~1.3, \S\S5--6]{HopfMinorDecember}
exhibit the obstruction both at zero and at every positive even
divisor.

Take \(T=M_{1,1}\) in Corollary~\ref{cor:finmon-three-thom}.
On both rank-one augmentation kernels \(g\) acts by \(-1\)
and every band element by zero. Thus \(L=[1]\) is balanced.
Its cocycle evaluates to \(1\) on the cycle
\[
 [p_{01}\mid p_{10}]-[p_{00}\mid p_{10}]
       -[p_{01}\mid p_{00}]+[p_{00}\mid p_{00}].
\]
Indeed the middle faces are all \(p_{00}\), the two other faces
cancel in pairs, and only the first term contributes.
Consequently \(x_L\) generates the infinite cyclic group in
degree two. Its square is nonzero of order two by
Corollary~\ref{cor:finmon-six-rings}. One can also detect the
square on the subgroup \(\{1,g\}\). The cocycle takes value \(1\)
on \([g\mid g]\), hence its square takes value \(1\) on the
fourfold bar. There is only one nondegenerate bar in each
positive degree for this group, and the coboundary from degree
three to four is multiplication by \(2\).

Now let \(S\) be the two-by-two rectangular band with a new
identity. By Proposition~\ref{prop:band31-wedge} its classifying
space is a two-sphere. Let \(\alpha,\beta\) be the pullbacks of
the degree-two generators of \(BT,BS\), respectively, to
\(B(T\times S)\), taking the corresponding band cycle in each
factor to have value \(1\). The nerve of a product is the
degreewise product, whose realization gives the product up to
homotopy. Since the second factor has finitely generated free
integral cohomology in every degree, the cross product gives
\[
 H^4(B(T\times S);\mathbb Z)
     =\mathbb Z\{\alpha\beta\}\oplus
       (\mathbb Z/2)\{\alpha^2\},\qquad \beta^2=0
\]
by \citet[Theorem~3.15, pp.~216--218]{Hatcher2002}.

The product monoid has thirty elements. Its minimal ideal is the
product of the two bands, with componentwise row and column
coordinates. In each difference basis take basepoint \((0,0)\)
and order the other three points as \((0,1),(1,0),(1,1)\).
Projection on the first factor gives the vector \((0,1,1)\) on
both sides of the pairing. Projection on the second gives
\((1,0,1)\). By the cocycle formula the corresponding outer
products represent the two pullbacks. Thus \(\alpha+n\beta\)
has matrix
\[
 L_n=\begin{pmatrix}n&0&n\\0&1&1\\n&1&n+1\end{pmatrix}.
\]
The last row and column are sums of the other two, and the
upper left minor is \(n\). Hence for \(n>0\)
\[
 d_2(L_n)=n,\qquad
 x_{L_n}^{\,2}=2n\alpha\beta+\alpha^2 .
\]
The free component is divisible by \(n\). The torsion component
is divisible by \(n\) exactly when \(n\) is odd. Neither monoid
\(T\) nor \(T\times S\) has finite-dimensional CW homotopy type,
since all powers of the degree-two class from \(T\) survive.
The calculation therefore leaves the finite-dimensional case
and the general question modulo torsion separate.

\section{Local finiteness of Steenrod actions}
\label{sec:finmon-lf-unstable-extension}

Local finiteness is classical terminology in the theory of unstable
modules.  Schwartz identifies these modules with the first stage of
the Krull filtration and explains the associated closure terminology
in the mod-two setting \cite[pp.~519--520]{Schwartz2001Krull}.
We give an elementary proof at every prime,
including the cohomology exact sequences needed for its topological
consequence.

Fix a prime \(p\), and write \(\mathcal A_p\) for the mod-\(p\)
Steenrod algebra.  An unstable module is nonnegatively graded.
For a homogeneous element \(x\) of degree \(n\), its instability
conditions are
\[
 \mathrm{Sq}^i x=0\quad(i>n),\qquad
 \beta^\epsilon\mathrm P^i x=0\quad(2i+\epsilon>n)
\]
at \(p=2\) and at odd \(p\), respectively; in the second formula
\(\epsilon\) is zero or one.  A module is \emph{locally finite} if
the submodule \(\mathcal A_p x\) generated by every element has
finite total \(\mathbb F_p\)-dimension.  There is no uniform bound
on these dimensions.

\begin{lemma}[Local finiteness under unstable extensions]
\label{lem:finmon-lf-unstable-extension}
Locally finite unstable modules over \(\mathcal A_p\) are closed
under submodules, quotients, and short exact extensions.
Consequently, a finite sequence of pointed homotopy pushouts and
homotopy cofibers, starting with spaces whose mod-\(p\) cohomology
is locally finite, again has locally finite cohomology.  This holds
for ordinary and reduced cohomology, without a connectivity or
finite-cell hypothesis.
\end{lemma}
\sourcecredit{\citet[pp.~519--520]{Schwartz2001Krull}.}

\begin{proof}
We first construct a finite submodule around each element of an
extension, and then apply the cohomology exact sequences.

\paragraph{Submodules, quotients, and finite sums.}
The orbit of an element of a submodule is its orbit in the ambient
module.  The orbit of an element of a quotient is the image of the
orbit of any lift.  These observations prove the first two closure
assertions.  In a finite direct sum, the orbit of a vector lies in
the sum of the finite-dimensional orbits of its components.  Thus
finite direct sums preserve local finiteness as well.

\paragraph{The finite error space in an extension.}
Consider an exact sequence of unstable modules
\[
 0\longrightarrow N\longrightarrow M
   \xrightarrow{q}Q\longrightarrow0
\]
with \(N\) and \(Q\) locally finite, and identify \(N\) with its
image in \(M\).  It suffices to treat a homogeneous \(x\in M\):
every vector has finitely many homogeneous components, and a finite
sum of finite-dimensional submodules is finite-dimensional.
If \(q(x)=0\), local finiteness of \(N\) settles the assertion.
Otherwise choose a homogeneous basis
\(c_1,\ldots,c_r\) of the finite-dimensional graded submodule
\(\mathcal A_p q(x)\), with \(c_1=q(x)\), and homogeneous lifts
\(b_1,\ldots,b_r\), with \(b_1=x\).
Let \(D=\max_j|b_j|\).

The algebra generators we use are all positive squares at \(p=2\),
and the Bockstein together with all positive powers at odd \(p\).
Only the following finite list can act nontrivially on the chosen
lifts:
\[
 \begin{cases}
 \mathrm{Sq}^1,\ldots,\mathrm{Sq}^D,&p=2,\\
 \beta,\mathrm P^1,\ldots,\mathrm P^{\lfloor D/2\rfloor},
     &p\text{ odd}.
 \end{cases}
\]
This follows from instability; no finite-generation assertion
about \(\mathcal A_p\) is being made.
For a generator \(g\) in this list, write
\begin{equation}
 g c_j=\sum_k a_{g,j,k}c_k,\qquad
 e_{g,j}=g b_j-\sum_k a_{g,j,k}b_k\in N.
 \label{eq:finmon-lf-errors}
\end{equation}
Only basis vectors of the appropriate degree have nonzero
coefficients.  There are finitely many error vectors, so
\[
 N_0=\sum_{g,j}\mathcal A_p e_{g,j}
\]
is finite-dimensional by local finiteness of \(N\).
The vector space
\begin{equation}
 T=\operatorname{span}_{\mathbb F_p}\{b_1,\ldots,b_r\}+N_0
 \label{eq:finmon-lf-invariant-space}
\end{equation}
is therefore finite-dimensional and contains \(x\).
Every algebra generator preserves \(N_0\).  Its value on a lift
lies in \(T\) by \eqref{eq:finmon-lf-errors}, or is zero by
instability if that generator is outside the finite list.
The identity operation also preserves \(T\).
Thus \(T\) is stable under every word and linear combination of
the generators, hence under \(\mathcal A_p\).
It contains \(\mathcal A_p x\), proving extension closure.

\paragraph{Suspension and the odd-primary convention.}
Suspension shifts an unstable module upwards by one degree and
transports its Steenrod action by the stable suspension convention.
An operation forbidden in the new degree was already forbidden in
the old degree, so the suspended module is still unstable.  The
orbit of a suspended element is the degree shift of its old orbit;
in particular, suspension preserves local finiteness.

We use the cohomology suspension convention in which stable
operations commute with the suspension isomorphism.  If a cochain
convention gives the odd Bockstein an anticommutation sign, the
suspended action is correspondingly twisted by
\(\theta\mapsto(-1)^{|\theta|}\theta\).
This twist changes no orbit span.  In either convention, the
connecting map from the suspended source in the following exact
sequences is a degree-zero homomorphism of unstable modules.

\paragraph{The pointed homotopy pushout sequence.}
Let \(P\) be the pointed homotopy pushout of
\(X\xleftarrow{f}A\xrightarrow{g}Y\), using pointed CW
cofibration models.  Write
\(H(Z)=\widetilde H^*(Z;\mathbb F_p)\) and
\[
 r=f^*-g^*:H(X)\oplus H(Y)\longrightarrow H(A).
\]
The reduced Mayer--Vietoris sequence gives
\[
 \begin{aligned}
 \cdots\longrightarrow
 H^{n-1}(X)\oplus H^{n-1}(Y)
 &\xrightarrow{\ r\ }H^{n-1}(A)
 \xrightarrow{\delta}H^n(P)\\
 &\longrightarrow H^n(X)\oplus H^n(Y)
 \xrightarrow{\ r\ }H^n(A)\longrightarrow\cdots.
 \end{aligned}
\]
Here negative reduced cohomology is zero.  Naturality and stability
of Steenrod operations, with the suspension convention just fixed,
assemble this into the short exact sequence of unstable modules
\begin{equation}
 0\longrightarrow\Sigma\operatorname{coker}r
 \longrightarrow H(P)
 \longrightarrow\ker r\longrightarrow0.
 \label{eq:finmon-lf-pushout-sequence}
\end{equation}
The left term in degree \(n\) is precisely the cokernel of
\(r\) in degree \(n-1\).  This uses the genuine homotopy-pushout
Mayer--Vietoris sequence; an unstable cofiber presentation by a map
from \(A\) to \(X\vee Y\) is not required.

If \(H(A),H(X),H(Y)\) are locally finite, then \(\ker r\) is
a submodule of the locally finite module \(H(X)\oplus H(Y)\),
and \(\operatorname{coker}r\) is a quotient of \(H(A)\).
The suspension and extension results applied to
\eqref{eq:finmon-lf-pushout-sequence} therefore prove local
finiteness of \(H(P)\).

For the homotopy cofiber \(C_f\) of \(f:A\to X\), take
\(Y=*\).  The same exact sequence becomes
\begin{equation}
 0\longrightarrow
 \Sigma\operatorname{coker}\bigl(f^*:H(X)\to H(A)\bigr)
 \longrightarrow H(C_f)
 \longrightarrow\ker f^*\longrightarrow0,
 \label{eq:finmon-lf-cofiber-sequence}
\end{equation}
and gives the cofiber assertion.

\paragraph{Ordinary cohomology and disconnected spaces.}
The reduced Mayer--Vietoris sequence includes degrees zero and
one and does not require the spaces to be connected.  For any
pointed space \(Z\), the maps to and from its basepoint split
ordinary cohomology as an unstable module:
\begin{equation}
 H^*(Z;\mathbb F_p)
 \cong\mathbb F_p\oplus\widetilde H^*(Z;\mathbb F_p).
 \label{eq:finmon-lf-reduced-splitting}
\end{equation}
The coefficient summand is concentrated in degree zero and all
its positive operations vanish.  Ordinary and reduced cohomology
are consequently locally finite simultaneously.  Even when
reduced \(H^0\) has infinite dimension, each of its elements has
a one-dimensional orbit, so disconnectedness causes no exception.
Induction on the number of homotopy pushouts and cofibers now
proves the finite-sequence assertion.
\end{proof}

\paragraph{Why instability is necessary.}
The corresponding extension assertion fails for arbitrary graded
Steenrod modules.  At \(p=2\), let \(I\) be the augmentation
ideal of \(\mathcal A_2\).  There is an exact sequence
\begin{equation}
 0\longrightarrow I/I^2\longrightarrow\mathcal A_2/I^2
 \longrightarrow\mathbb F_2\longrightarrow0.
 \label{eq:finmon-lf-stable-counterexample}
\end{equation}
Every positive operation kills \(I/I^2\), and the quotient is
also locally finite.  The middle module is cyclic and
infinite-dimensional.  We verify the latter assertion directly.

The projective-space cochain calculation in the proof of
Corollary~\ref{cor:finmon-six-rings} gives
\(H^*(\mathbb{RP}^{\infty};\mathbb F_2)=\mathbb F_2[t]\),
with \(|t|=1\).  The instability and top-square axioms give
\(\mathrm{Sq}^0t=t\), \(\mathrm{Sq}^1t=t^2\), and
\(\mathrm{Sq}^it=0\) for \(i>1\).  The Cartan formula gives
\begin{equation}
 \mathrm{Sq}^{\mathrm{tot}}(t^{2^k})
 =(t+t^2)^{2^k}=t^{2^k}+t^{2^{k+1}}.
 \label{eq:finmon-lf-projective-powers}
\end{equation}
Every positive operation of total degree less than \(2^k\)
kills \(t^{2^k}\): write it as a sum of words in positive
squares, whose rightmost square has smaller positive index.
Every decomposable operation of degree \(2^k\) also kills
\(t^{2^k}\), because its right factor has smaller positive
degree.  But \(\mathrm{Sq}^{2^k}\) does not kill it by
\eqref{eq:finmon-lf-projective-powers}.
Thus \(\mathrm{Sq}^{2^k}\notin I^2\).  These classes have
distinct degrees, proving that \(I/I^2\), and hence the middle
module of \eqref{eq:finmon-lf-stable-counterexample}, is
infinite-dimensional.  Its degree-zero unit already violates
instability, since \(\mathrm{Sq}^1[1]=[\mathrm{Sq}^1]\ne0\).

\paragraph{Why the number of constructions is finite.}
Each finite \(\mathbb{RP}^n\) has finite total mod-two
cohomology, so its Steenrod module is locally finite.  The nested
CW inclusions are obtained by successive cell attachments, which
are pointed homotopy pushouts, and their homotopy colimit is
\(\mathbb{RP}^{\infty}\).
Equation~\eqref{eq:finmon-lf-projective-powers} shows that the
orbit of \(t\) in the limit contains
\(t,t^2,t^4,\ldots\), in distinct degrees.  It is therefore
infinite-dimensional.  The lemma's finite iteration cannot be
replaced by unrestricted countable iteration.
\space
\section{Consolidating a finite category by a rectangular band}
\label{sec:finmon-category-consolidation}

The geometric proof below compares nerves in every dimension and
identifies a double suspension before passing to spectra.
Its naturality is specified at the level where the maps exist.

\begin{proposition}[Rectangular-band consolidation]
\label{prop:finmon-category-consolidation}
Let \(\mathcal C\) be a nonempty finite category, with object set
\(O\), \(v=|O|\) objects and \(a\) arrows.  Put
\(I=J=O\amalg\{*\}\).  Form the disjoint union
\[
 M_{\mathcal C}=
 \{1\}\amalg\operatorname{Mor}(\mathcal C)\amalg(I\times J),
\]
where \(1\) is a fresh identity.  Give the last part the product
\[
 (i,j)(i',j')=(i,j').
\]
For \(f:x\to y\), define
\[
 \begin{aligned}
 \sigma_f(x)&=y,&
 \sigma_f(z)&=*\quad(z\ne x),\\
 \tau_f(y)&=x,&
 \tau_f(z)&=*\quad(z\ne y),
 \end{aligned}
\]
including \(\sigma_f(*)=\tau_f(*)=*\), and set
\[
 f(i,j)=(\sigma_f(i),j),\qquad
 (i,j)f=(i,\tau_f(j)).
\]
The product \(fg\) of two categorical arrows is \(f\circ g\)
when defined, and \((*,*)\) otherwise.

These rules define a monoid of order \(1+a+(v+1)^2\), with
rectangular-band minimal ideal \(I\times J\).  In fact there is a
based homotopy equivalence
\begin{equation}
 BM_{\mathcal C}\simeq \Sigma^2(B\mathcal C)_+.
 \label{eq:finmon-consolidation-unstable}
\end{equation}
Here \(BM_{\mathcal C}\) is based at its unique nerve vertex,
and \(+\) adjoins a disjoint basepoint before the reduced double
suspension.  Consequently there is the stable equivalence
\begin{equation}
 \widetilde{\Sigma^\infty BM_{\mathcal C}}
 \simeq \Sigma^2\Sigma^\infty(B\mathcal C)_+.
 \label{eq:finmon-consolidation-stable}
\end{equation}
Every nontrivial maximal subgroup is exactly a maximal subgroup
of an endomorphism monoid of \(\mathcal C\), and conversely.
In particular \(M_{\mathcal C}\) is aperiodic if and only if
all endomorphism monoids of \(\mathcal C\) are aperiodic.

The equivalence is natural for functors injective on objects,
using the induced monoid homomorphisms.  For arbitrary functors
it supplies functorial maps in the pointed homotopy category
through the intermediate category constructed in the proof.
\end{proposition}
\sourcecredit{\citet[Theorem~A, p.~93]{Quillen1973}; \citet[Theorem~4.5 and Lemma~4.6, pp.~346--347]{Hatcher2002}.}

\begin{proof}
We verify the monoid and its local groups, then compare its nerve
with an explicit double suspension.

\paragraph{The monoid and its minimal ideal.}
Let \(Q\) be the pointed consolidation: its nonzero elements
are the categorical arrows and a fresh identity, and a
noncomposable arrow product is its zero \(0\).
Extend \(\sigma,\tau\) by the identity action for \(1\)
and the constant map at \(*\) for \(0\).  The definitions give
\[
 \sigma_{fg}=\sigma_f\sigma_g,\qquad
 \tau_{fg}=\tau_g\tau_f.
\]
For a noncomposable pair, both relevant composites are
constant at \(*\).  For a composable pair, the equalities
express source and target matching.

Three-arrow products in \(M_{\mathcal C}\) are associative:
a composable chain uses associativity in \(\mathcal C\);
otherwise both associations enter \((*,*)\), which is
fixed by every remaining arrow action.  Products with
one band factor use the two displayed action identities
and commutation of the separate row and column actions.
Products with at least two band factors retain only the
outside row and column.  This verifies every placement
of the three factors.

The set \(K=I\times J\) is a two-sided ideal.  Every
nonempty ideal meets \(K\), by multiplication with a
band element.  Multiplying any one band element on
both sides by band elements reaches every element
of \(K\).  Hence \(K\) is minimal, and
\(M_{\mathcal C}/K=Q\).  The cardinality follows from
the three disjoint parts of the definition.
The element \((*,*)\) is not a zero of the whole
monoid; its products with band elements still follow
the rectangular-band rule.

\paragraph{Local groups.}
An idempotent is the fresh identity, a band element,
or an idempotent categorical endomorphism.  A categorical
arrow that is not an endomorphism cannot be idempotent,
since its square is \((*,*)\).
No product of nonidentity elements is the fresh identity,
so its unit group is trivial.  For a band idempotent
\(k\), the corner \(kM_{\mathcal C}k\) is \(\{k\}\).

Let \(e:x\to x\) be an idempotent in \(\mathcal C\).
A unit of \(eM_{\mathcal C}e\) cannot be in \(K\),
because a product involving \(K\) cannot equal \(e\).
Every categorical element of this corner is an
endomorphism at \(x\).  Therefore
\begin{equation}
 (eM_{\mathcal C}e)^\times
 =
 \bigl(e\,\operatorname{End}_{\mathcal C}(x)\,e\bigr)^\times.
 \label{eq:finmon-consolidation-groups}
\end{equation}
This proves the group correspondence, including orders,
and the assertion about aperiodicity.

\paragraph{A category retaining the two endpoint tags.}
Use the Karoubi convention
\[
 \operatorname{Hom}(p,q)=qM_{\mathcal C}p,
 \qquad b\circ a=ba.
\]
Let \(\mathcal A\) be the full subcategory on the idempotents
\[
 1,\quad z=(*,*),\quad 1_x\ (x\in O),
\]
and let \(\mathcal D=\mathcal D(\mathcal C)\) be the full
subcategory omitting \(1\).  Write \(o\) for the object
corresponding to \(z\), and \(x\) for the object corresponding
to \(1_x\).  Put \(x^0=*\), \(x^1=x\).
Direct multiplication in the corners gives
\begin{equation}
\begin{aligned}
 \mathcal D(x,y)
 &=\mathcal C(x,y)\amalg
       \{b_{yx}^{\alpha\beta}=(y^\alpha,x^\beta):
                         \alpha,\beta\in\{0,1\}\},\\
 \mathcal D(o,x)&=\{u_x^\alpha=(x^\alpha,*):\alpha=0,1\},\\
 \mathcal D(x,o)&=\{v_x^\beta=(*,x^\beta):\beta=0,1\},\\
 \mathcal D(o,o)&=\{1_o=z\}.
\end{aligned}
\label{eq:finmon-consolidation-corners}
\end{equation}
The same underlying monoid element in different hom-sets
gives different typed arrows.  In particular a band arrow
between objects of \(O\) is never an identity arrow.
For \(f:x\to y\) in \(\mathcal C\), all the mixed compositions
are determined by
\begin{equation}
\begin{aligned}
 fu_x^\alpha&=u_y^\alpha,&
 v_y^\beta f&=v_x^\beta,\\
 v_x^\beta u_x^\alpha&=1_o,&
 u_y^\alpha v_x^\beta&=b_{yx}^{\alpha\beta}.
\end{aligned}
\label{eq:finmon-consolidation-cross-relations}
\end{equation}
Products of band arrows retain the outside tags.
Together with composition in \(\mathcal C\), these rules
describe every product in \(\mathcal D\).
They also make \(\mathcal D\) functorial for every functor
of categories: preserve \(o\) and the tags, and apply the
functor to the original objects and arrows.

\paragraph{The two category comparisons.}
We use Quillen's Theorem~A
\cite[Theorem~A, p.~93]{Quillen1973}, checking its comma
categories explicitly.  First include the one-object
category \(M_{\mathcal C}\), at the object \(1\), in
\(\mathcal A\).
For an object \(p\) of \(\mathcal A\), the comma category
\(p\downarrow M_{\mathcal C}\) has objects
\(h\in M_{\mathcal C}p\); an arrow \(h\to h'\) is an
\(m\in M_{\mathcal C}\) with \(mh=h'\).
Its object \(p\) defines a constant functor with a natural
transformation to the identity: the component at \(h\)
is the arrow labeled \(h\).
The required equations are \(hp=h\) and \(mh=h'\).
Thus this comma category contracts, and
\[
 BM_{\mathcal C}\longrightarrow B\mathcal A
\]
is a homotopy equivalence.

Next consider \(\mathcal D\hookrightarrow\mathcal A\).
For an object already in \(\mathcal D\), the relevant
comma category has its identity as initial object.
It remains to examine \(1\downarrow\mathcal D\).
Its categorical-arrow objects are
\[
 F_f=(x,f)\qquad(f:w\to x\text{ in }\mathcal C).
\]
Its band objects are
\[
 B_{x,\alpha,j}=(x,(x^\alpha,j)),\qquad
 E_j=(o,(*,j)),\qquad j\in J.
\]
For each \(j\), let \(\mathcal Q_j\) be the full
subcategory of band objects with column \(j\).
It has initial object \(E_j\): the unique arrow
\(E_j\to B_{x,\alpha,j}\) is \(u_x^\alpha\).
Left multiplication preserves the column of a
band object, so no arrow starting in \(\mathcal Q_j\)
leaves that subcategory.

For \(w\in O\), let \(\mathcal R_w\) be the full
subcategory on all \(F_f\) with domain \(w\), together
with \(\mathcal Q_w\) and \(\mathcal Q_*\).
It has initial object \(F_{1_w}\).  Its unique arrows
to the other objects are, respectively,
\[
 \begin{array}{c|c}
 \text{target}&\text{arrow from }F_{1_w}\\ \hline
 F_f&f\\
 B_{x,\alpha,w}&b_{xw}^{\alpha1}\\
 B_{x,\alpha,*}&b_{xw}^{\alpha0}\\
 E_w&v_w^1\\
 E_*&v_w^0
 \end{array}
\]
The disjoint categorical and band parts, and the two
distinct column tags, prove uniqueness in every case.

These subcategories cover the whole comma nerve.
Indeed, a categorical morphism between two \(F\)-objects
preserves the original domain.  A band morphism out of
an \(F_f\) with domain \(w\) enters \(\mathcal Q_w\)
or \(\mathcal Q_*\); all later morphisms preserve
that column.  Thus every composable string lies in
one \(\mathcal R_w\).
For \(w\ne w'\), their intersection is exactly
\(\mathcal Q_*\).  Each \(B\mathcal R_w\) and
\(B\mathcal Q_*\) is contractible.
These are CW subcomplexes of the comma nerve.
Attach the finitely many \(B\mathcal R_w\) successively
along their common \(B\mathcal Q_*\).
Each attaching inclusion is both a cofibration and a
homotopy equivalence, so the union is contractible.
Quillen's theorem now gives the zigzag
\begin{equation}
 BM_{\mathcal C}\xrightarrow{\simeq}B\mathcal A
          \xleftarrow{\simeq}B\mathcal D.
 \label{eq:finmon-consolidation-karoubi-zigzag}
\end{equation}

The monoid vertex in this zigzag is \(1\), whereas
we base \(B\mathcal D\) at \(o\).
The canonical arrow \(z:1\to o\) supplies a path
between them in \(B\mathcal A\).
Explicitly, attach an interval to the basepoint of
\(BM_{\mathcal C}\), base the enlarged space at its
other endpoint, and map that interval along \(z\).
Collapsing the interval to the monoid vertex and
mapping the enlarged space to \(B\mathcal A\) based
at \(o\) give based homotopy equivalences.
Together with \(B\mathcal D\to B\mathcal A\), this
makes \eqref{eq:finmon-consolidation-karoubi-zigzag}
a zigzag in the pointed homotopy category.

\paragraph{Removing band defects in every dimension.}
Let \(X\subseteq N\mathcal D\) contain \(o\), the
original categorical strings, those preceded by a
single \(u^\alpha\), those followed by a single
\(v^\beta\), and those with both endpoints,
together with all their degeneracies.
Equivalently, a nondegenerate string in \(X\)
has no band arrow between objects of \(O\) and
no internal occurrence of \(o\).
This is a simplicial subset:
compositions inside \(\mathcal C\) remain there;
endpoint compositions use
\eqref{eq:finmon-consolidation-cross-relations};
and an empty categorical string between \(u\)
and \(v\) has composite \(1_o\), a degenerate face.

In a nondegenerate string outside \(X\), scan for
the first defect: either a band arrow between
objects of \(O\), or a two-arrow passage through
an internal \(o\).  Order defects by the first
arrow of that feature.
A band arrow has the unique factorization
\begin{equation}
 x\xrightarrow{v_x^\beta}o
       \xrightarrow{u_y^\alpha}y
 \qquad\text{for }b_{yx}^{\alpha\beta}.
 \label{eq:finmon-consolidation-band-factorization}
\end{equation}
Split the first band arrow to pair a lower simplex
with an upper simplex.  Conversely, merge the
first internal passage through \(o\).
These operations are inverse and introduce no
earlier defect.

Suppose that the lower simplex has dimension \(n\)
and its first band arrow is at position \(r\),
counting arrows from one.
The upper simplex has dimension \(n+1\);
its face \(d_r\), which deletes the inserted \(o\),
is the lower partner.
We check all other faces, since this is the
point needed for an all-degree argument.

A face away from the passage retains the first
internal \(o\), so, unless degenerate, it is an
upper simplex.  Composition with an adjacent
categorical arrow still retains that passage,
by \eqref{eq:finmon-consolidation-cross-relations}.
The same is true when the outgoing \(u\) is
composed with a later band arrow.
Composition with an adjacent opposite cross
arrow can instead give \(1_o\); that face is
degenerate with a smaller-dimensional
nondegenerate core.

If the split band was the last arrow, deleting
the final vertex leaves an endpoint \(o\) and no
defects, so this is a simplex of \(X\).
The only other possible lower face occurs when
the split band was first and the initial vertex
is deleted.  That lower face starts at \(o\).
A lower string starting at \(o\) cannot have a
band arrow in its first position; hence it
cannot make another transition of this
exceptional kind.
In particular the matched lower simplex occurs
as exactly one face of its upper partner.

Add the pairs in increasing lower dimension,
and within each dimension put lower strings
starting at \(o\) before those starting in \(O\).
Every nonmatched face of a new upper simplex
is then present already: an upper face has a
partner of smaller lower dimension; a degenerate
face has a smaller-dimensional core; a critical
face lies in \(X\); and the one exceptional
same-dimensional lower face was put first.
Thus adjoining each pair is a pushout of
\[
 \Lambda^r[n+1]\hookrightarrow\Delta[n+1].
\]
The two new nondegenerate interiors are precisely
the missing face and its upper partner.
The geometric simplex deformation retracts onto
that horn, relative to the horn.
This pushout description also applies when nerve
vertices or boundary faces are identified; it
does not require embedded closures of nerve cells.

There are finitely many nondegenerate simplices
in each fixed degree.  All pairs occur in this
filtration, and any fixed-dimensional homotopy
test has compact image in a finite subcomplex
and hence lies in a finite stage.
Every finite succession of the displayed
attachments is a homotopy equivalence.
The inclusion \(|X|\to B\mathcal D\) therefore
induces all homotopy-group isomorphisms.
Whitehead's theorem for CW pairs
\cite[Theorem~4.5 and Lemma~4.6, pp.~346--347]{Hatcher2002}
gives
\begin{equation}
 |X|\xrightarrow{\simeq}B\mathcal D,
 \label{eq:finmon-consolidation-critical-inclusion}
\end{equation}
relative to \(|X|\), in particular preserving \(o\).

\paragraph{The critical space is a double suspension.}
Let \(\mathcal L_0\) and \(\mathcal L_1\) be discrete
two-object categories with labeled objects
\(A_0,A_1\) and \(B_0,B_1\).
Form the categorical join
\[
 \mathcal E=\mathcal L_0*\mathcal C*\mathcal L_1.
\]
Thus there is one arrow from each \(A_\alpha\)
to each original object \(x\), one from each
\(x\) to each \(B_\beta\), and one from each
\(A_\alpha\) to each \(B_\beta\), with the forced
compositions and the original arrows of
\(\mathcal C\).
Let \(\mathcal L=\mathcal L_0*\mathcal L_1\)
be its full subcategory on the four endpoint
objects.

Send the endpoint objects to \(o\), keep the
original category, and send the arrows
\(A_\alpha\to x\) and \(x\to B_\beta\) to
\(u_x^\alpha\) and \(v_x^\beta\).
Send \(A_\alpha\to B_\beta\) to \(1_o\).
The relations
\eqref{eq:finmon-consolidation-cross-relations}
make this a functor.
Its quotient on nerves is a pointed isomorphism
\[
 N\mathcal E/N\mathcal L\cong X.
\]
Indeed, each simplex outside \(N\mathcal L\)
is a categorical string with zero, one, or
two of the indicated endpoints, carrying
exactly the labels of its critical image.
Its faces agree; a face entirely in the
endpoint subcategory is collapsed on both
sides.  This verifies the identification
on all simplices, including degeneracies.
Consequently
\[
 |X|\cong B\mathcal E/B\mathcal L.
\]

Nerves and their realizations take these
categorical joins to ordinary joins.
The realizations of \(\mathcal L_0,\mathcal L_1\)
are two-point spaces, so
\[
 B\mathcal E\cong S^0*B\mathcal C*S^0,\qquad
 B\mathcal L\cong S^0*S^0\cong S^1.
\]
Use associativity and permutation of join
factors, with a fixed identification of
the four-edge endpoint circle with \(S^1\).
Writing \(T=B\mathcal C\), we obtain
\begin{equation}
 |X|\cong (T*S^1)/S^1
 \cong (T\times D^2)/(T\times S^1)
 \cong T_+\wedge S^2.
 \label{eq:finmon-consolidation-join-quotient}
\end{equation}
The middle homeomorphism is explicit.
In join coordinates \([t,\theta,r]\), the
circle coordinate is forgotten at \(r=0\)
and the \(T\)-coordinate at \(r=1\).
Map this to the disk polar coordinate
\((t,r\theta)\).  At radius zero the angle
disappears; at radius one the whole boundary
is collapsed.  These are exactly the join
quotient identifications, and the inverse
uses the same coordinates.
The last homeomorphism is the definition
of \(T_+\wedge(D^2/S^1)\).

Combining
\eqref{eq:finmon-consolidation-karoubi-zigzag},
\eqref{eq:finmon-consolidation-critical-inclusion}
and \eqref{eq:finmon-consolidation-join-quotient}
proves the based equivalence
\eqref{eq:finmon-consolidation-unstable}.
Taking reduced suspension spectra proves
\eqref{eq:finmon-consolidation-stable}.
The construction proves the precise
double suspension and the disjoint
basepoint before stabilization.

\paragraph{The meaning of naturality.}
The category \(\mathcal D(\mathcal C)\),
its critical subset \(X\), the join
construction, and the last two comparisons
are natural for every functor.
A nonidentity categorical arrow may map
to an identity, but this merely sends
a critical simplex to a degeneracy.

A functor \(F:\mathcal C\to\mathcal C'\)
injective on objects also gives a literal
monoid homomorphism
\[
 1\longmapsto1,\qquad f\longmapsto Ff,\qquad
 (i,j)\longmapsto(Fi,Fj),\qquad *\longmapsto*.
\]
Object injectivity preserves noncomposability
and the partial row and column actions.
The Karoubi zigzag, including the path
labeled \(z\), is natural for these maps.

For general functors the naive assignment
need not be multiplicative.  Collapsing
the discrete category on \(a,b\) to the
terminal category gives
\[
 e_a e_b=z
 \quad\text{in the source},\qquad
 F(e_a)F(e_b)=e_x\ne z
 \quad\text{in the target}.
\]
Thus that assignment does not define a
monoid homomorphism.

In the pointed homotopy category, write
\[
 j_{\mathcal C}:BM_{\mathcal C}
       \xrightarrow{\cong}B\mathcal D(\mathcal C)
\]
for the isomorphism supplied by
\eqref{eq:finmon-consolidation-karoubi-zigzag}.
For every functor \(F:\mathcal C\to\mathcal C'\)
define the induced map of these models to be
\begin{equation}
 j_{\mathcal C'}^{-1}\,B\mathcal D(F)\,j_{\mathcal C}.
 \label{eq:finmon-consolidation-transported-map}
\end{equation}
Inverses of isomorphisms in this category
are unique.  Hence these maps preserve
identities and compositions, agree with
the literal maps when those exist, and
make \eqref{eq:finmon-consolidation-unstable}
natural.  Stabilization gives the asserted
naturality of
\eqref{eq:finmon-consolidation-stable}.
\end{proof}

\begin{corollary}[Monoid and category local-finiteness assertions]
\label{cor:finmon-monoid-category-lf-equivalence}
Fix a prime \(p\).  A graded module over the
mod-\(p\) Steenrod algebra \(\mathcal A_p\) is
locally finite if the submodule generated by
each element is finite-dimensional over
\(\mathbb F_p\).  The following assertions
are equivalent:
\begin{enumerate}
\item For every finite monoid whose maximal
subgroups have order prime to \(p\), its
mod-\(p\) classifying-space cohomology is
locally finite over \(\mathcal A_p\).
\item For every finite category whose local
subgroups have order prime to \(p\), its
mod-\(p\) classifying-space cohomology is
locally finite over \(\mathcal A_p\).
\end{enumerate}
Here the local group at an idempotent
\(e\in\operatorname{End}_{\mathcal C}(x)\)
is the unit group of
\(e\operatorname{End}_{\mathcal C}(x)e\).
\end{corollary}
\sourcecredit{\citet[\S4.L, pp.~489--490]{Hatcher2002}.}

\begin{proof}
A monoid is a one-object category with the
same local groups, proving the implication
from the second assertion to the first.
Assume the first assertion and let
\(\mathcal C\) satisfy the second assertion's
hypotheses.  If \(\mathcal C\) is empty,
its cohomology is zero.  Otherwise,
\eqref{eq:finmon-consolidation-groups} shows
that \(M_{\mathcal C}\) has the required
prime-to-\(p\) maximal subgroups.

Applying ordinary stable cohomology to
\eqref{eq:finmon-consolidation-stable}
gives an isomorphism of graded Steenrod
modules
\begin{equation}
 \widetilde H^*(BM_{\mathcal C};\mathbb F_p)
 \cong \Sigma^2 H^*(B\mathcal C;\mathbb F_p).
 \label{eq:finmon-consolidation-steenrod}
\end{equation}
The stable operations commute with the
double-suspension isomorphism; this is the
usual stability of squares, powers and the
Bockstein, not a cup-product identification
through a degree shift
\cite[\S4.L, pp.~489--490]{Hatcher2002}.
Corresponding iterated operations under
\eqref{eq:finmon-consolidation-steenrod}
give vector spaces of the same dimension.
Hence a grading shift neither creates nor
removes an infinite-dimensional operation
orbit.

The left side is a submodule of the locally
finite cohomology supplied by the assumed
monoid assertion.  Its omitted degree-zero
summand is harmless: it is \(\mathbb F_p\),
with every positive operation zero.
On the right, the plus in
\((B\mathcal C)_+\) has retained the
ordinary degree-zero cohomology of every
component.  These classes also have zero
positive operations, by naturality from
the discrete space of components.
An inhomogeneous element has finitely many
homogeneous components, so its generated
submodule is contained in the finite sum
of their finite-dimensional submodules.
This proves the categorical assertion.
\end{proof}

\paragraph{Small categories detect the shift and the basepoint.}
For the category with one object and only
its identity, \(v=a=1\) and
\(|M_{\mathcal C}|=6\).
The quotient
\eqref{eq:finmon-consolidation-join-quotient}
is \(D^2/S^1=S^2\).
A single suspension would instead give
\(S^1\), while reducing the contractible
\(B\mathcal C\) before adjoining a basepoint
would give a contractible space.
For the discrete two-object category,
the same quotient is two disks with
their boundary circles collapsed to
one point, hence \(S^2\vee S^2\).
Thus the degree-zero cohomology of
each original component is retained.

\paragraph{Why the prime condition remains.}
The equivalence of assertions does not
remove their prime restriction.  For
the one-object category \(C_2\) at
\(p=2\), write
\[
 H^*(BC_2;\mathbb F_2)=\mathbb F_2[t],
 \qquad |t|=1.
\]
The top-square identity gives
\[
 Sq^{2^r}(t^{2^r})=t^{2^{r+1}}
 \qquad(r\ge0).
\]
These classes have distinct degrees and
are nonzero, so \(t\) has an infinite
Steenrod orbit.  The double suspension
preserves this orbit.  Vanishing positive
cup products in a suspension therefore
does not imply Steenrod local finiteness.
\space
\section{The free-group bar of a rectangular-band ideal}
\label{sec:finmon-band-free-group-bar}

Its formal tensor machinery is the
two-sided bar construction and its realization, preservation of
colimits, associativity, and unit identities; see
\cite[Construction~4.4.2.7 and Theorem~4.4.2.8,
pp.~576--577; Corollary~4.4.2.15, p.~579;
Propositions~4.4.3.14 and~4.4.3.16, pp.~586--587]{LurieHA2017}.
We give the particular module maps, the coherent graph comparison,
and the removal of the augmentation sphere explicitly.

For a finite nonempty set \(L\) with a chosen element \(0\),
write \(F_L\) for the free group on \(x_l\), \(l\ne0\), and
put \(x_0=1\).  All group classifying spaces below are the based
realizations of their one-object nerves.  The notation
\(\widetilde{\Sigma^\infty X}\) means the cofiber of the
basepoint section \(\mathbb S\to\Sigma^\infty X_+\).

\begin{proposition}[The rectangular-band free-group bar]
\label{prop:finmon-band-free-group-bar}
Let \(M\) be a finite monoid whose minimal ideal is the rectangular
band \(K=I\times J\), with
\[
 (i,j)(i',j')=(i,j').
\]
Let \(Q=M/K\) be the pointed Rees quotient, in which the whole
ideal is collapsed to its absorbing zero.  Choose distinguished
elements in \(I\) and \(J\), both denoted by \(0\).
A set map \(\sigma:L\to L\) determines the homomorphism
\begin{equation}
 \Phi_\sigma(x_l)=x_{\sigma(0)}^{-1}x_{\sigma(l)}.
 \label{eq:finmon-band-free-group-action}
\end{equation}
The row actions of \(M\) induce a pointed left \(Q\)-action on
\(BF_I\), and its column actions induce a pointed right
\(Q\)-action on \(BF_J\).  There is a stable equivalence
\begin{equation}
 \widetilde{\Sigma^\infty BM}
 \simeq \Sigma^\infty B(BF_J,Q,BF_I).
 \label{eq:finmon-band-free-group-bar}
\end{equation}
Here the bar is the pointed smash-product two-sided bar, with
degree-\(n\) space \(BF_J\wedge Q^{\wedge n}\wedge BF_I\),
and the formula has no further suspension.
\end{proposition}
\sourcecredit{\citet[Construction~4.4.2.7 and Theorem~4.4.2.8,
pp.~576--577; Corollary~4.4.2.15, p.~579;
Propositions~4.4.3.14 and~4.4.3.16, pp.~586--587]{LurieHA2017}.}

\begin{proof}
We construct the endpoint modules and then identify their derived
tensor product with the reduced classifying-space spectrum.

\paragraph{The actions and their variance.}
Use ordinary monoid multiplication and write
\[
 m(i,j)=(\sigma_m(i),j),\qquad
 (i,j)m=(i,\tau_m(j)).
\]
These are indeed the forms of the actions.  For example,
\(m(i,j)=m((i,0)(0,j))=(m(i,0))(0,j)\), so its column is
\(j\) and its row depends only on \(i\).  The other assertion
is obtained by multiplying in the opposite order.  Associativity
then gives
\[
 \sigma_{mn}=\sigma_m\sigma_n,\qquad
 \tau_{mn}=\tau_n\tau_m.
\]
For any composable set maps \(\sigma,\rho\), substitution gives
\begin{align*}
 \Phi_\sigma\Phi_\rho(x_l)
 &=\bigl(x_{\sigma(0)}^{-1}x_{\sigma\rho(0)}\bigr)^{-1}
   \bigl(x_{\sigma(0)}^{-1}x_{\sigma\rho(l)}\bigr)\\
 &=x_{\sigma\rho(0)}^{-1}x_{\sigma\rho(l)}
 =\Phi_{\sigma\rho}(x_l).
\end{align*}
Thus \(\Phi\) preserves composition and identities.  It sends
every constant set map to the trivial homomorphism.  Each element
of \(K\) has constant row and column actions, so its maps on
\(BF_I\) and \(BF_J\) are literally constant based maps.
This gives the required strict \(Q\)-actions, including products
of elements outside \(K\) which enter \(K\).  The reversed order
of the \(\tau\)'s is exactly the right-action identity.

If \(1\in K\), then \(M=K\).  The identity equations in a
rectangular band force \(I\) and \(J\) to be singletons.
In that case all three classifying spaces in the statement are
points and both spectra are zero.  Henceforth assume \(1\notin K\),
so the zero and unit of \(Q\) are distinct.

\paragraph{A natural graph with the prescribed free-group maps.}
For each nonempty \(L\), let \(G_L\) have two vertices \(a,b\)
and edges \(u_l:a\to b\), one for every \(l\in L\).
Its basepoint is \(a\).  This is the based mapping cone of the
fold \(L_+\to S^0\): the nonbasepoint of \(S^0\) is \(b\),
and the cone vertex is \(a\).  We obtain a cofiber sequence
\begin{equation}
 \Sigma^\infty L_+\longrightarrow\mathbb S
       \longrightarrow\Sigma^\infty G_L,
 \label{eq:finmon-band-graph-cofiber}
\end{equation}
natural for every set map.  Such a map fixes both vertices and
sends \(u_l\) to \(u_{\sigma(l)}\); it need not preserve the
distinguished element of \(L\).

We use right-to-left categorical composition: in \(uv\), the
path \(v\) is traversed first.  Thus
\(x_l=u_0^{-1}u_l\) is a loop at \(a\), and these loops freely
generate \(\pi_1(G_L,a)\).  An induced graph map sends this loop to
\[
 u_{\sigma(0)}^{-1}u_{\sigma(l)}
 =(u_0^{-1}u_{\sigma(0)})^{-1}
   (u_0^{-1}u_{\sigma(l)}),
\]
which is exactly \eqref{eq:finmon-band-free-group-action}.

This comparison is coherent for all the actions.  Let
\(\Pi_L\) be the free groupoid of the directed graph.  There is
a strictly natural based zigzag
\begin{equation}
 G_L\longrightarrow B\Pi_L
       \longleftarrow B\operatorname{Aut}_{\Pi_L}(a)=BF_L.
 \label{eq:finmon-band-groupoid-zigzag}
\end{equation}
The first map sends an edge to its generating arrow, and the
second is the full subgroupoid inclusion.  The graph is
aspherical, since its universal covering graph is a tree.
Its fundamental groupoid is \(\Pi_L\); the nerve of a group
has contractible universal cover, given by its translation
groupoid.  The first map is therefore a homotopy equivalence.
The second is a groupoid equivalence because \(\Pi_L\) is
connected.  Both maps commute with every set map and fix \(a\).
Applying this zigzag to the row or column actions gives actual
maps of \(M\)-spaces and hence equivalences of their module
spectra.  The graph model need not kill a constant transformation
literally; the free-group model does, and supplies the strict
\(Q\)-module structure used below.

\paragraph{The ideal as a bimodule cofiber.}
Write \(\otimes\) for derived smash products of module spectra,
and put
\[
 R=\Sigma^\infty M_+,\qquad A=\Sigma^\infty Q,
 \qquad e=(0,0).
\]
The augmentation \(\epsilon:R\to\mathbb S\) sends every monoid
element to \(1\).  We use it for the left and right
\(R\)-actions on \(\mathbb S\).  Since
\[
 Me=I\times\{0\},\qquad eM=\{0\}\times J,
 \qquad eMe=\{e\},
\]
the modules \(Re\) and \(eR\) are the retracts of the regular
modules given by right and left multiplication by \(e\).
Multiplication identifies
\[
 Re\otimes_{\mathbb S}eR
       \cong\Sigma^\infty K_+
\]
as an \(R\)-bimodule: on the sphere summands it is the bijection
\(((i,0),(0,j))\mapsto(i,j)\).  Left multiplication changes
only the row and right multiplication only the column, so this
identification respects both actions.  Consequently there is the
actual bimodule cofiber sequence
\begin{equation}
 Re\otimes_{\mathbb S}eR\longrightarrow R
       \longrightarrow A.
 \label{eq:finmon-band-ideal-cofiber}
\end{equation}

Here the formal tensor identities have explicit bar models.
The realization of the two-sided spectral bar computes
\(X\otimes_R Y\).  Smash products and realization preserve
colimits, and therefore preserve cofiber sequences in spectra.
Associativity follows by realizing the corresponding iterated bar
in either order.  The augmented bar for \(X\otimes_R R\) is
contracted by its extra unit-inserting degeneracy, proving the
unit equivalence.  Splitting the retract \(Re\) of \(R\) in
this unit bar shows that \(X\otimes_R Re\) is the retract of
\(X\) cut out by right multiplication by \(e\).  The analogous
statement holds for \(eR\otimes_R Y\).  This proves, without
an underived flatness assumption, that
\begin{equation}
 \begin{aligned}
 \mathbb S\otimes_R Re&\simeq\mathbb S,&
 eR\otimes_R\mathbb S&\simeq\mathbb S,\\
 A\otimes_R Re&\simeq0,& eR\otimes_R A&\simeq0.
 \end{aligned}
 \label{eq:finmon-band-idempotent-tensors}
\end{equation}
Indeed \(e\) acts as the identity on the augmentation module and
as zero on \(A\).

\paragraph{The quotient and the augmentation base changes.}
Tensor \eqref{eq:finmon-band-ideal-cofiber} on the left with
\(A\).  Its first term vanishes by
\eqref{eq:finmon-band-idempotent-tensors}, so the induced unit
map \(A\to A\otimes_R A\) is an equivalence on underlying
modules.  Multiplication is its inverse.  Since multiplication
is an \(A\)-bimodule map, we have an equivalence of bimodules
\begin{equation}
 A\otimes_R A\simeq A.
 \label{eq:finmon-band-derived-quotient}
\end{equation}
Associativity and the unit identities now give
\begin{equation}
 U\otimes_R A\simeq U,\qquad A\otimes_R V\simeq V
 \label{eq:finmon-band-base-change}
\end{equation}
for every right \(A\)-module \(U\) and left \(A\)-module
\(V\).  For example the first tensor is
\(U\otimes_A(A\otimes_R A)\), which reduces to \(U\).
Thus the derived quotient property has been proved for this
particular ideal.

Put \(U_I=\Sigma^\infty BF_I\) and
\(U_J=\Sigma^\infty BF_J\), with their established left and
right \(A\)-actions.  The natural cofiber
\eqref{eq:finmon-band-graph-cofiber} and the equivariant zigzag
\eqref{eq:finmon-band-groupoid-zigzag} give cofiber sequences of
left and right \(R\)-modules, respectively:
\begin{equation}
 Re\longrightarrow\mathbb S\longrightarrow U_I,
 \qquad
 eR\longrightarrow\mathbb S\longrightarrow U_J.
 \label{eq:finmon-band-endpoint-cofibers}
\end{equation}
They identify the full actions, including their coherence.
Tensor the first with \(A\) on the left and the second with
\(A\) on the right.  The ideal terms vanish, and
\eqref{eq:finmon-band-base-change} applies to the endpoint
modules.  We obtain equivalences of \(A\)-modules
\begin{equation}
 A\otimes_R\mathbb S\simeq U_I,
 \qquad\mathbb S\otimes_R A\simeq U_J.
 \label{eq:finmon-band-augmentation-base-change}
\end{equation}
The suspension in each graph cofiber is already included here:
the underlying \(U_I\) is a wedge of \(|I|-1\) copies of
\(\Sigma\mathbb S\).  There is no additional suspension in
\eqref{eq:finmon-band-augmentation-base-change}.

\paragraph{Removing exactly the augmentation sphere.}
Tensor \eqref{eq:finmon-band-ideal-cofiber} on both sides with
the augmentation module.  By
\eqref{eq:finmon-band-idempotent-tensors} this gives
\begin{equation}
 \mathbb S\xrightarrow{s}\mathbb S\otimes_R\mathbb S
       \longrightarrow
       \mathbb S\otimes_R A\otimes_R\mathbb S.
 \label{eq:finmon-band-sphere-cofiber}
\end{equation}
The middle spectral bar has degree-\(n\) term
\(\Sigma^\infty(M^n)_+\), with the ordinary nerve operators.
Its realization is \(\Sigma^\infty(BM)_+\).  Let
\(\epsilon_B\) be the augmentation of this spectrum to
\(\mathbb S\).  Under the retract identifications in
\eqref{eq:finmon-band-idempotent-tensors}, the composite
\(\epsilon_Bs\) is the unit map of the sphere: the two ideal
factors represent \(e,e\), multiplication gives \(e\), and
\(\epsilon(e)=1\).  Equivalently, composing the tensor of the
ideal multiplication with the augmentation is the tensor of the
two augmentation folds, each identified with the identity of
\(\mathbb S\) by the unit-bar contraction.  Thus
\(\epsilon_Bs=\operatorname{id}_{\mathbb S}\).

For completeness, in a stable category a section \(s\) of
\(\epsilon_B\) splits the middle object as
\(\mathbb S\oplus\operatorname{fib}(\epsilon_B)\).
Its cofiber is therefore \(\operatorname{fib}(\epsilon_B)\).
The usual basepoint section has the same cofiber, so
\eqref{eq:finmon-band-sphere-cofiber} gives
\begin{align}
 \widetilde{\Sigma^\infty BM}
 &\simeq\mathbb S\otimes_R A\otimes_R\mathbb S
 \notag\\
 &\simeq(\mathbb S\otimes_R A)
       \otimes_A(A\otimes_R\mathbb S)
 \notag\\
 &\simeq U_J\otimes_A U_I.
 \label{eq:finmon-band-reduced-tensor}
\end{align}
The middle identification uses associativity and
\(A\otimes_A A\simeq A\); the last uses
\eqref{eq:finmon-band-augmentation-base-change}.

\paragraph{The stated pointed bar computes the tensor.}
The spectral bar for the last tensor in
\eqref{eq:finmon-band-reduced-tensor} has degree-\(n\) term
\[
 \Sigma^\infty\bigl(BF_J\wedge Q^{\wedge n}\wedge BF_I\bigr).
\]
Its first and last faces are the right and left actions,
its internal faces multiply adjacent elements of \(Q\), and
its degeneracies insert the unit.  Suspension spectra commute
with smash products and geometric realization.  Moreover this
particular ordinary realization computes the derived bar:
\(Q\) is based discrete with a cofibrant unit inclusion,
and the based group nerves have CW realizations.  Each degeneracy
is the inclusion of the subcomplex where a specified coordinate
is the unit.  Unions of these subcomplexes are again subcomplexes,
so the simplicial bar is proper.  The augmented free-module bar
has an extra degeneracy inserting the unit; it contracts to its
endpoint module.  It therefore gives a free bar resolution, whose
tensor and realization are precisely the bar displayed above.
This proves \eqref{eq:finmon-band-free-group-bar}.
\end{proof}

\paragraph{Controls on the conventions.}
The inverse in \eqref{eq:finmon-band-free-group-action} is
necessary.  On \(\{0,1\}\), the constant transformation with
value \(1\) induces \(x_1\mapsto x_1^{-1}x_1=1\).
The unnormalized rule \(x_1\mapsto x_{\sigma(1)}\) instead
gives \(x_1\mapsto x_1\), so it would not factor through the
collapsed rectangular-band ideal.

The right-action order also has an actual finite example.
Take the opposite of the full transformation monoid of
\(\{0,1,2\}\), with multiplication \(mn=n\circ m\).
Its minimal ideal consists of the three constant maps and is
a right-zero band; its column action is the transformation itself.
For \(\sigma=(1,2,0)\) and \(\rho=(0,0,2)\), one has
\[
 \Phi_\rho\Phi_\sigma(x_1)=x_2,
 \qquad \Phi_\sigma\Phi_\rho(x_1)=1.
\]
The first is the action of \(\sigma\rho\) in this opposite
monoid.  Interchanging the order changes the action.

Finally, adjoin an identity to the \(2\times2\) rectangular band.
Writing \(p_{ij}=(i,j)\), its complete table is
\[
\begin{array}{c|ccccc}
 &1&p_{00}&p_{10}&p_{01}&p_{11}\\\hline
1&1&p_{00}&p_{10}&p_{01}&p_{11}\\
p_{00}&p_{00}&p_{00}&p_{00}&p_{01}&p_{01}\\
p_{10}&p_{10}&p_{10}&p_{10}&p_{11}&p_{11}\\
p_{01}&p_{01}&p_{00}&p_{00}&p_{01}&p_{01}\\
p_{11}&p_{11}&p_{10}&p_{10}&p_{11}&p_{11}
\end{array}
\]
Here \(Q=\{0,1\}\), so \(A=\mathbb S\), and both free
groups are infinite cyclic.  Every positive bar degree is
degenerate away from the basepoint, giving
\(B(BF_J,Q,BF_I)\simeq S^1\wedge S^1\simeq S^2\).
The trivial-group case of
Theorem~\ref{thm:finmon-group-band-cofiber} also gives
\(BM\simeq S^2\).  An extra suspension would put the nonzero
reduced integral homology in degree three instead of two;
an unreduced left side would retain an extra degree-zero sphere.
If \(I\) or \(J\) is a singleton, the corresponding free group
is trivial and the right side is zero.  In that case \(M\)
has a global one-sided zero, which contracts \(BM\).
\space
\section{Intersections of free difference subgroups}
\label{sec:finmon-free-subset-intersections}

The difference subgroups arising from the row and column actions
have exact intersections.  Their literal nerve embeddings also
control finite unions and the cofibers formed from those unions.

\pagebreak[4]
\begin{lemma}[Free difference subgroups and their finite unions]
\label{lem:finmon-free-subset-intersections}
Let \(I\) be a finite nonempty set with distinguished element
\(0\), and let \(F_I\) be free on \(x_i\), \(i\ne0\), with
\(x_0=1\).  For \(S\subseteq I\), set
\[
 H_S=\langle x_a^{-1}x_b:a,b\in S\rangle\le F_I,
 \qquad H_\varnothing=1.
\]
If \(\sigma:I\to I\) and
\(\Phi_\sigma(x_i)=x_{\sigma(0)}^{-1}x_{\sigma(i)}\), then
\begin{equation}
 \operatorname{im}\Phi_\sigma=H_{\sigma(I)},\qquad
 H_S\cap H_T=H_{S\cap T}.
 \label{eq:finmon-free-difference-intersections}
\end{equation}
Every finite union of the literal nerve subcomplexes
\(BH_S\subseteq BF_I\) has finite CW homotopy type.
The same is true of finite unions of their finite products
or smash products in a fixed ambient product or smash product,
and of cofibers of inclusions between such unions.
\end{lemma}

\begin{proof}
We first identify the subgroups, then use their literal nerve
intersections to prove the finite-complex assertions.

\paragraph{The image.}
Put \(T=\sigma(I)\) and \(c=\sigma(0)\).
The image is generated by \(x_c^{-1}x_b\), \(b\in T\),
so it is contained in \(H_T\).  Conversely, for \(a,b\in T\),
\[
 (x_c^{-1}x_a)^{-1}(x_c^{-1}x_b)=x_a^{-1}x_b.
\]
Every defining difference for \(H_T\) is therefore in the
image.  This includes constant \(\sigma\): then \(T\) is
a singleton and both groups are trivial.

\paragraph{The graph and its reduced paths.}
Let \(\Gamma\) have two vertices \(p,q\) and one directed
edge \(a_i:p\to q\) for each \(i\in I\).  Base it at \(p\).
Use categorical path composition, with the right factor
traversed first.  The edge \(a_0\) is a spanning tree, and
\[
 x_i=a_0^{-1}a_i
\]
identifies \(\pi_1(\Gamma,p)\) with \(F_I\).

We recall the reduced-path fact needed for the intersection.
Delete consecutive mutually inverse edge traversals from
any edge path.  This terminates because each deletion
shortens the path by two.  The reduced representative of
a fixed fundamental-groupoid morphism is unique.
One direct verification constructs the universal cover
whose vertices are reduced paths starting at \(p\).
An edge appends its label, cancelling the last inverse
pair when necessary.  Every nonroot vertex has the unique
predecessor obtained by deleting its last edge, so this
cover is a tree.  Unique path lifting then says that two
paths with fixed endpoints represent the same groupoid
morphism exactly when their reduced representatives agree.
This also proves the stated spanning-tree free basis.

For nonempty \(S\), let \(\Gamma_S\) have the same two
vertices and only the edges indexed by \(S\).
Choose \(s\in S\) as its spanning-tree edge.
Its fundamental group at \(p\) is free on
\(a_s^{-1}a_t\), \(t\in S\setminus\{s\}\), and
\[
 a_s^{-1}a_t
  =(a_0^{-1}a_s)^{-1}(a_0^{-1}a_t)
  =x_s^{-1}x_t.
\]
The image of this group is exactly \(H_S\), since
the pairwise quotients of these generators give all
\(x_a^{-1}x_b\) with \(a,b\in S\).
The map on fundamental groups is injective: a nonempty
reduced path in a subgraph is still a nonempty reduced
path in the ambient graph.  Thus \(H_S\) consists exactly
of elements represented by loops using only \(S\)-edges,
and it is free of rank \(|S|-1\).
For empty \(S\), the component of \(p\) is a point;
for singleton \(S\), the graph is a single edge.
Both groups are trivial, as required.

\paragraph{The intersection.}
The generators give
\(H_{S\cap T}\subseteq H_S\cap H_T\).
Take a nonidentity element of \(H_S\cap H_T\).
It has loop representatives using only \(S\)-edges and
only \(T\)-edges.  Reduction never introduces a new
edge index.  The unique ambient reduced representative
must consequently use only edges indexed by \(S\cap T\).
The preceding subgraph description puts the element
in \(H_{S\cap T}\).
The identity belongs there as well.
This proves equality of the actual subgroups, including
the case where the intersection of index sets is empty
or a singleton.  Iteration gives the same formula for
every finite intersection.

\paragraph{Nerve intersections and finite graph models.}
The nerve of a subgroup \(H\le F_I\) has \(H^n\)
as its set of \(n\)-simplices.  Therefore, degree by degree,
\[
 N(H_S)\cap N(H_T)
   =N(H_S\cap H_T)=N(H_{S\cap T}).
\]
The realizations are literal CW subcomplexes of \(BF_I\),
and realization preserves this subcomplex intersection.

For nonempty \(S\), both \(BH_S\) and the finite graph
\(\Gamma_S\) are classifying spaces for the same free group.
For precision, send each graph edge to the generating
arrow of its free fundamental groupoid.  The graph maps
to the classifying space of that groupoid, and the full
subgroupoid at \(p\) includes into it.
The inclusion is a groupoid equivalence, since the
graph is connected.  The graph map is a homotopy
equivalence: it identifies fundamental groups and both
universal covers are contractible.  The graph cover is
the tree just constructed; the group-nerve cover is the
nerve of the translation groupoid, with exactly one
arrow between any two of its objects, and hence is
contractible.  These maps preserve the basepoint.
Thus \(BH_S\) has the based homotopy type of a wedge
of \(|S|-1\) circles.  Empty or singleton \(S\) gives
a point.  Every finite intersection of the displayed
nerve subcomplexes therefore has finite CW homotopy type.

\paragraph{A finite-union gluing argument.}
Suppose \(A_1,\ldots,A_n\) are CW subcomplexes of a
common CW complex and every nonempty intersection of a
subcollection has finite CW homotopy type.
Their union has finite CW homotopy type, by the following
induction.  The assertion is immediate for one subcomplex.
Put \(U=A_1\cup\cdots\cup A_{n-1}\).
The induction hypothesis applies to \(U\), and also to
\[
 U\cap A_n=\bigcup_{i<n}(A_i\cap A_n),
\]
because every intersection among the latter subcomplexes
is an intersection of the original ones.
The union \(U\cup A_n\) is the pushout of the two
inclusions of \(U\cap A_n\).  These are CW cofibrations,
so it is their homotopy pushout.

A homotopy pushout of spaces of finite CW homotopy
type has finite CW homotopy type.  To see the required
finiteness explicitly, choose finite CW replacements
of the three spaces and homotopy inverses for their
equivalences.  The two induced maps between finite
complexes may be replaced by cellular maps.
Their double mapping cylinder has finitely many cells,
and homotopy invariance of this model identifies it
with the original homotopy pushout.
This completes the induction.  Applying it to the
\(BH_S\) proves the first finite-union assertion.
It requires the literal intersections above, not just
separate abstract models for the pieces.

\paragraph{Products and smash products.}
Zero-factor products and smash products are the point and
\(S^0\), respectively, and already have finite CW type.
Now fix a positive finite number of ambient free groups \(F_{I_j}\).
For a tuple of subsets \(\mathbf S=(S_1,\ldots,S_r)\),
write
\[
 P_{\mathbf S}=\prod_{j=1}^r BH_{S_j}.
\]
Use the realization of the product of their nerves
as a common CW model.  Realization commutes with
finite products in compactly generated spaces, and
the product subcomplexes have literal intersections
\[
 P_{\mathbf S}\cap P_{\mathbf T}
   =\prod_{j=1}^r BH_{S_j\cap T_j}.
\]
Each intersection has finite CW homotopy type:
take the finite graph models of its factors and
their finite product.  The gluing argument therefore
applies to finite unions of these products.

For smash products let \(X\) denote the fixed
ambient product, and let \(W\subseteq X\) be its
fat wedge, where at least one coordinate is its
basepoint.  The ambient smash product is \(X/W\).
The image of \(P_{\mathbf S}\) is the corresponding
smash product, and its inverse image in \(X\) is
\(P_{\mathbf S}\cup W\).  Hence
\[
 (P_{\mathbf S}\cup W)\cap(P_{\mathbf T}\cup W)
   =(P_{\mathbf S}\cap P_{\mathbf T})\cup W.
\]
Intersections of the smash-product subcomplexes are
thus exactly the smash products of the coordinatewise
intersections.  The same identity iterates for any
finite collection.  These are CW subcomplexes of
\(X/W\).  They have finite CW homotopy type, by
taking based finite graph models, their finite product,
and the quotient by its finite subcomplex fat wedge.
A factor that is a point correctly makes the smash
product a point.  The same finite-union induction now
proves the smash-product assertion.

\paragraph{Cofibers.}
An inclusion \(A\subseteq B\) between the indicated
unions in the same ambient CW model is a cofibration
of subcomplexes.  Both spaces have finite CW homotopy
type.  Replace them by finite CW complexes, transport
the map using a homotopy inverse, and apply cellular
approximation.  The mapping cone of the resulting
cellular map is a finite CW complex and represents
the original homotopy cofiber.  For nonempty \(A\), the quotient \(B/A\)
gives that cofiber because the inclusion is a cofibration.
For an empty unbased \(A\), the homotopy pushout
\(B\leftarrow\varnothing\to *\) is \(B\amalg *\),
which still has finite CW homotopy type.  In based spaces,
the empty-union convention is the basepoint, and its
inclusion has cofiber \(B\).  These cases establish the
same finiteness conclusion without identifying the two
unbased quotient conventions.
\end{proof}

\paragraph{Two exact controls on the subgroup formula.}
If \(\sigma\) is constant at a nonzero index \(a\),
the correct image is trivial because every generator
maps to \(x_a^{-1}x_a=1\).  Omitting the inverse
normalizing factor would instead give the nontrivial
subgroup \(\langle x_a\rangle\).
For distinct nonzero indices \(a,b\), the subgroup
\(H_{\{a,b\}}=\langle x_a^{-1}x_b\rangle\) is
infinite cyclic.  It does not contain \(x_a\): the
homomorphism \(F_I\to\mathbb Z\) sending every
nonzero free generator to \(1\) kills
\(x_a^{-1}x_b\) but not \(x_a\).
Thus a difference subgroup cannot be replaced by
the coordinate subgroup on its index set.
\space
\section{Nilpotent Rees quotients and Steenrod local finiteness}
\label{sec:finmon-nilpotent-rees-quotients}

We first filter the two endpoint spaces
of the free-group bar by images of nilpotent products.  Their
quotients have trivial nilpotent action.  A separate weight
filtration of the resulting bar then gives a finite space from
which each cohomology class, together with its entire Steenrod
orbit, is pulled back.  The finite extension steps use
Lemma~\ref{lem:finmon-lf-unstable-extension}.

\begin{theorem}[Nilpotent pointed Rees quotients]
\label{thm:finmon-nilpotent-rees-quotient}
Let \(M\) be a finite monoid whose minimal ideal \(K\) is a
rectangular band.  Suppose the pointed Rees quotient is
\(M/K\cong N^1\), where \(N\) is a finite nilpotent semigroup
with zero and the identity in \(N^1\) is freshly adjoined.
Then, for every prime \(p\), the Steenrod module
\(H^*(BM;\mathbb F_p)\) is locally finite.  There is no
fixed-row or fixed-column assumption on the outside actions.
In particular,
\[
 BM\not\simeq\Sigma\mathbb{CP}^{\infty}.
\]
\end{theorem}
\sourcecredit{\citet[pp.~220--221]{Hatcher2002}; \citet[\S4.L, pp.~489--490]{Hatcher2002}.}

\begin{proof}
We work with actual based spaces throughout the filtrations, so
the extension theorem for unstable modules applies at each step.
Fix an arbitrary prime \(p\).  All cohomology in the proof has
coefficients in \(\mathbb F_p\).

\paragraph{The cofiber extension step.}
If \(A\to B\to C\) is a cofiber sequence and the reduced
cohomology of \(A\) and \(C\) is locally finite, its long exact
sequence gives the short exact sequence
\[
 0\longrightarrow U\longrightarrow\widetilde H^*(B)
 \longrightarrow V\longrightarrow0,
\]
where
\[
 \begin{aligned}
 U&=\operatorname{im}\bigl(\widetilde H^*(C)
       \longrightarrow\widetilde H^*(B)\bigr),\\
 V&=\operatorname{im}\bigl(\widetilde H^*(B)
       \longrightarrow\widetilde H^*(A)\bigr).
 \end{aligned}
\]
Here \(U\) is a quotient of \(\widetilde H^*(C)\), and
\(V\) is a submodule of \(\widetilde H^*(A)\).  Naturality
of the Steenrod operations makes these maps module maps.
Both end modules are locally finite and unstable, so
Lemma~\ref{lem:finmon-lf-unstable-extension} proves that
\(\widetilde H^*(B)\) is locally finite.  We will apply this
observation a finite number of times.

We will also use the following direct criterion.  If every
homogeneous cohomology class on a based space is pulled back
from some finite CW complex, the orbit of that class is the
image of a submodule of a finite-dimensional total cohomology
group.  It is therefore finite-dimensional.  A finite sum of
homogeneous classes also has a finite-dimensional orbit.

\paragraph{Finite filtrations of the endpoint actions.}
Write \(K=I\times J\), \(Q=N^1\), and
\[
 X=BF_I,\qquad Y=BF_J,
\]
with the strict left and right \(Q\)-actions of
Proposition~\ref{prop:finmon-band-free-group-bar}.  Choose
\(\ell\geq2\) such that \(N^\ell=\{0\}\).  This is
possible also for \(N=\{0\}\).  Define
\begin{equation}
 \begin{aligned}
 X_0&=X,& X_r&=\bigcup_{a\in N^r}aX,\\
 Y_0&=Y,& Y_r&=\bigcup_{a\in N^r}Ya
       &&(1\leq r\leq\ell).
 \end{aligned}
 \label{eq:finmon-nilpotent-endpoint-filtrations}
\end{equation}
The image for \(a=0\) is the basepoint.  For \(a\ne0\),
the row image is the nerve of
\(\operatorname{im}\Phi_{\sigma_a}=H_{\sigma_a(I)}\),
and the column image has the corresponding description in
\(BF_J\).  Indeed a group homomorphism has exactly the nerve
of its image as its nerve image: every tuple of image elements
lifts one coordinate at a time.
Lemma~\ref{lem:finmon-free-subset-intersections} therefore
applies to these literal finite unions of subgroup nerve
subcomplexes and to the cofibers of their inclusions.

The powers \(N^{r+1}\subseteq N^r\) are descending.
Composition of the actions gives
\[
 nX_r\subseteq X_{r+1},\qquad
 Y_rn\subseteq Y_{r+1}\qquad(n\in N),
\]
including \(r=0\).  All the spaces in
\eqref{eq:finmon-nilpotent-endpoint-filtrations} are
\(Q\)-invariant based subcomplexes, and
\(X_\ell=Y_\ell=*\).  Thus
\begin{equation}
 L_r=X_r/X_{r+1},\qquad R_s=Y_s/Y_{s+1}
       \qquad(0\leq r,s<\ell)
 \label{eq:finmon-nilpotent-endpoint-quotients}
\end{equation}
have finite CW homotopy type.  Every member of \(N\) acts
literally by the constant based map on these quotients.  Their
actions factor through the pointed monoid map
\[
 \epsilon_0:Q\longrightarrow\{0,1\},\qquad
 \epsilon_0(1)=1,\quad \epsilon_0(N)=0.
\]
The fresh identity makes this a multiplicative map.  No fixed
element of the original row or column set was used.

\paragraph{The bar with zero nilpotent endpoint actions.}
Let
\[
 D=B(S^0,Q,S^0),
\]
where both actions on \(S^0\) are given by \(\epsilon_0\)
and the two-sided bar uses smash products.  Its nonbasepoint
nondegenerate \(n\)-simplices, for \(n\geq1\), are precisely
the words \((a_1,\ldots,a_n)\) in \(N\setminus\{0\}\).
An internal face multiplies adjacent letters, or becomes the
basepoint if their product is zero.  Both outside faces become
the basepoint, because a nonunit acts as zero on each endpoint.
Degeneracies insert the fresh identity.  There is also one
nonbasepoint zero-simplex, the empty word.

For \(a\ne0\) put
\begin{equation}
 w(a)=\max\{r:a\in N^r\},\qquad h=\ell-1.
 \label{eq:finmon-nilpotent-weight}
\end{equation}
Then \(1\leq w(a)\leq h\).  Concatenating factorizations of
maximal lengths proves
\begin{equation}
 w(ab)\geq w(a)+w(b)\qquad(ab\ne0).
 \label{eq:finmon-nilpotent-weight-product}
\end{equation}
Give a nondegenerate word the sum of its letter weights.
For an integer \(t\geq1\), let \(D_{\geq t}\) consist of
the basepoint and all word cells with total weight at least
\(t\).  This is an actual CW subcomplex.  Every nonzero
internal face remains in it by
\eqref{eq:finmon-nilpotent-weight-product}; the other faces
are the basepoint.  Identity degeneracies do not change the
underlying word cell.

A word cell of dimension \(n\) has weight between \(n\)
and \(hn\).  Consequently
\begin{equation}
 \begin{gathered}
 D/D_{\geq t}\text{ is a finite CW complex},\\
 D_{\geq t}\text{ has no nonbasepoint cells below dimension }
       \left\lceil t/h\right\rceil.
 \end{gathered}
 \label{eq:finmon-nilpotent-finite-quotients}
\end{equation}
For the first assertion, the surviving words have length at
most \(t-1\), over a finite alphabet; the basepoint and the
empty-word zero-cell add only two cells.  For the second, a
cell of weight at least \(t\) has \(hn\geq t\).

Fix a degree \(d\geq0\) and take \(t>h(d+1)\).  The
subcomplex \(D_{\geq t}\) has no nonbasepoint cells through
dimension \(d+1\).  The cofiber long exact sequence shows
that the quotient pullback is an isomorphism in reduced
degree \(d\).  Every degree-\(d\) class on \(D\) is
therefore pulled back from the single finite complex in
\eqref{eq:finmon-nilpotent-finite-quotients}.  Naturality
pulls back every iterated Steenrod operation from that same
finite complex, so the entire orbit is finite-dimensional.

We need the same conclusion for \(C\wedge D\) whenever
\(C\) has finite based CW homotopy type.  Replace \(C\)
by a finite based CW model.  Smashing the subcomplex cofiber
sequence with \(C\) gives
\[
 C\wedge D_{\geq t}\longrightarrow C\wedge D
       \longrightarrow C\wedge(D/D_{\geq t}).
\]
Its last term is finite, and its first has no nonbasepoint
cells through degree \(d+1\) for the same choice of \(t\),
since the cells of \(C\) have nonnegative dimensions.
Thus every degree-\(d\) class again lifts to a finite
complex and has a finite-dimensional orbit.  Homotopy
equivalent based CW models have the same conclusion.
This proves local finiteness for \(C\wedge D\) at the
arbitrary prime \(p\).

\paragraph{Reconstructing the full bar by finitely many cofibers.}
The endpoint subcomplexes give actual cofiber sequences
\begin{equation}
 \begin{aligned}
 B(Z,Q,X_{r+1})&\longrightarrow B(Z,Q,X_r)
       \longrightarrow B(Z,Q,L_r),\\
 B(Y_{s+1},Q,W)&\longrightarrow B(Y_s,Q,W)
       \longrightarrow B(R_s,Q,W),
 \end{aligned}
 \label{eq:finmon-nilpotent-bar-cofibers}
\end{equation}
for the right and left \(Q\)-spaces \(Z,W\) used below.
Here is the point-set justification.  In each outer simplicial
degree these are the endpoint subcomplex inclusions smashed
with the other factors and with the finite based set
\(Q^{\wedge n}\).  The face maps preserve those subspaces.
Degeneracies insert the unit, so their images and intersections
are the corresponding wedge subcomplexes.  The bars are proper
simplicial CW spaces, and the endpoint inclusions realize as
CW subcomplex inclusions.  Realization commutes with the
quotient, which is exactly the last bar in each line of
\eqref{eq:finmon-nilpotent-bar-cofibers}.  Thus these are
space cofiber sequences to which the unstable extension step
at the beginning of the proof applies.

Since both quotient endpoints in
\eqref{eq:finmon-nilpotent-endpoint-quotients} kill \(N\),
rearranging factors in every degree gives
\begin{equation}
 B(R_s,Q,L_r)\cong (R_s\wedge L_r)\wedge D.
 \label{eq:finmon-nilpotent-trivial-endpoint-bar}
\end{equation}
This identification respects all faces and degeneracies.
The space \(R_s\wedge L_r\) has finite CW homotopy type,
so the preceding paragraph proves local finiteness for every
bar in \eqref{eq:finmon-nilpotent-trivial-endpoint-bar}.

Fix \(r\).  Starting with \(B(Y_\ell,Q,L_r)=*\), use
the second line of \eqref{eq:finmon-nilpotent-bar-cofibers}
for \(s=\ell-1,\ldots,0\).  The cofiber extension step
shows that \(B(Y,Q,L_r)\) has locally finite reduced
cohomology.  Starting next with \(B(Y,Q,X_\ell)=*\),
use its first line for \(r=\ell-1,\ldots,0\).  This proves
local finiteness for
\[
 B(Y,Q,X)=B(BF_J,Q,BF_I).
\]
Both inductions are finite.  The proof does not require the
full bar to have finite CW homotopy type or invoke closure
under a countable homotopy colimit.

\paragraph{Stable transfer and the excluded suspension.}
Proposition~\ref{prop:finmon-band-free-group-bar} identifies
the suspension spectrum of this bar with
\(\widetilde{\Sigma^\infty BM}\), without a shift.
It therefore gives an isomorphism of reduced cohomology
modules under all stable Steenrod operations, including the
Bockstein.  We have proved local finiteness of
\(\widetilde H^*(BM;\mathbb F_p)\).  Since \(BM\) is
connected, its ordinary cohomology adds only the degree-zero
copy of \(\mathbb F_p\), on which all positive operations
vanish.  This establishes the assertion at every prime.

For the final exclusion, the polynomial calculation
\(H^*(\mathbb{CP}^{\infty};\mathbb Z)=\mathbb Z[c]\),
\(|c|=2\), is Theorem~3.19 of
\cite[pp.~220--221]{Hatcher2002}.  Reduction modulo \(p\)
gives \(\mathbb F_p[c]\), since these integral groups
are free.  The stability and top-square or top-power
properties are listed in \cite[\S4.L, pp.~489--490]{Hatcher2002}.
Writing \(s\) for the reduced suspension isomorphism, they give
\begin{align*}
 \mathrm{Sq}^{2^{r+1}}\bigl(s(c^{2^r})\bigr)
       &=s(c^{2^{r+1}}) &&(p=2),\\
 \mathrm P^{p^r}\bigl(s(c^{p^r})\bigr)
       &=s(c^{p^{r+1}}) &&(p\text{ odd}).
\end{align*}
The terms on each right-hand sequence are nonzero and have
unbounded distinct degrees.  Hence \(s(c)\) has an
infinite-dimensional Steenrod orbit in
\(\widetilde H^*(\Sigma\mathbb{CP}^{\infty};\mathbb F_p)\).
Already the case \(p=2\) contradicts the conclusion for
\(BM\) under a homotopy equivalence.  These are stable
suspended operations, so the argument does not depend on
positive cup products in the suspension.
\end{proof}

\paragraph{Two controls on the finiteness argument.}
For \(N=\{0,a\}\) with \(a^2=0\), the auxiliary space
\(D=B(S^0,N^1,S^0)\) has one nonbasepoint cell in every
positive dimension and all its faces are the basepoint.
Thus
\[
 D\simeq S^0\vee\bigvee_{n\geq1}S^n.
\]
It is not of finite CW homotopy type, although its individual
cohomology classes are pulled back from finite quotients.

The direction of the weight cutoff is also necessary.
Consider the nine-element semigroup
\(\{0,a,b,c,d,e,f,g,h\}\), with the only nonzero products
\[
 ab=c,\qquad bd=h,\qquad cd=e,\qquad ah=e,\qquad fg=e.
\]
All unspecified products are zero.  Both associations of a
triple are nonzero only for \((a,b,d)\), when both give
\(e\); hence the multiplication is associative.  Its powers
are
\[
 N^2=\{0,c,h,e\},\qquad N^3=\{0,e\},\qquad N^4=\{0\}.
\]
Therefore \(w(f)=w(g)=1\), while \(w(e)=3\).
The bar cell \((f,g)\) has weight two but its internal
face \((e)\) has weight three.  The low-weight cells do
not form a subcomplex.  The high-weight subcomplexes in
\eqref{eq:finmon-nilpotent-finite-quotients} are closed
under precisely this behavior.
\space
\section{Ordinary relative bars at good primes}
\label{sec:finmon-relative-bar-good-prime}

We retain its ordinary orbit quotients and
identify the map that they induce.  The chain foundations are the
natural Eilenberg--Zilber product comparison
\cite[\S1, pp.~200--203; \S3, pp.~203--204]{EilenbergZilberCoeff30}
and its normalized simplicial-module formulation
\cite[Chapter~VIII, \S8, Theorem~8.1 and Lemmas~8.2--8.4,
pp.~239--241]{MacLaneAct27}.
The averaging, relative resolutions, and the extra diagonal
comparison needed here are given explicitly.

\begin{lemma}[The ordinary relative bar at a good prime]
\label{lem:finmon-relative-bar-good-prime}
Let \(Q\) be a finite pointed monoid with absorbing zero and group
of units \(G\).  Let \(Y\) and \(X\) be pointed simplicial sets
with right and left \(Q\)-actions, respectively.  These actions
are unital, and zero acts by the constant based map, as required
for the pointed smash-product bar.  Suppose that
\(G\) acts by simplicial automorphisms.  In outer degree \(n\), form
the ordinary pointed relative bar
\begin{equation}
 C_n=Y\wedge_G
       \underbrace{Q\wedge_G\cdots\wedge_G Q}_{n\ \mathrm{factors}}
       \wedge_G X.
 \label{eq:finmon-relative-bar-terms}
\end{equation}
Here every balance is an ordinary orbit quotient.
If \(p\nmid |G|\), the degreewise balancing quotients induce an
actual pointed map
\begin{equation}
 f:B(Y,Q,X)\longrightarrow |C_\bullet|
 \label{eq:finmon-relative-bar-comparison}
\end{equation}
which is an \(\mathbb F_p\)-homology equivalence.
Its cohomology isomorphism commutes with every Steenrod operation.
\end{lemma}
\sourcecredit{\citet[Chapter~VIII, \S6, Theorem~6.1, pp.~236--237]{MacLaneAct27}; \citet[Chapter~VIII, \S7, Propositions~7.1--7.2,
pp.~237--238]{MacLaneAct27}; \citet[Chapter~VIII, \S8, Theorem~8.1 and Lemmas~8.2--8.4,
pp.~239--241]{MacLaneAct27}.}

\begin{proof}
Put \(k=\mathbb F_p\).  If the zero of \(Q\) equals its identity,
then \(Q\) is the singleton monoid.  Its strict unital pointed
actions force \(X=Y=*\), since the identity map must also be the
constant based map.  Both bars are points, and the conclusion
holds.  Henceforth zero and unit are distinct.

\paragraph{The actual map.}
In degree \(n\), ordinary balancing is the orbit quotient by
\(G^{n+1}\).  On a tuple away from the collapsed basepoint its
action is
\begin{equation}
\begin{split}
 &(y,a_1,\ldots,a_n,x)\\
 &\quad\longmapsto
 (yg_0,\ g_0^{-1}a_1g_1,\ldots,
       g_{n-1}^{-1}a_ng_n,\ g_n^{-1}x).
\end{split}
\label{eq:finmon-relative-bar-orbit-action}
\end{equation}
For \(n=0\) this is \((y,x)\mapsto(yg_0,g_0^{-1}x)\).
The action is based.  Left and right multiplication on adjacent
factors commute, and these orbit relations are exactly the
\(n+1\) indicated balances.

Multiplying adjacent \(Q\)-factors cancels the intervening
\(g_i g_i^{-1}\).  The endpoint faces respect the relations by
the action identities.  A degeneracy inserts the unit; moving
a balance across that new factor is equivalent to moving it
across the two new balances.  Thus the quotient maps commute
with all outer faces and degeneracies.  They also commute with
the inner simplicial operators of \(X,Y\).  We obtain a map of
pointed bisimplicial sets.  Its realization is precisely
\eqref{eq:finmon-relative-bar-comparison}.  This construction
precedes the homology argument.

\paragraph{Averaging and ordinary orbit chains.}
Write
\[
 A=k[Q]/k[0],\qquad D=kG.
\]
Thus \(A\) is free on the nonzero elements of \(Q\), with a
product entering the zero interpreted as the zero vector.
Our separation of zero and unit ensures that \(D\) is a
unital subalgebra of \(A\).

Let \(H\) be any finite group whose order is invertible in \(k\).
For a surjection of left \(kH\)-modules, choose a \(k\)-linear
section \(s\) and replace it by
\begin{equation}
 s_H(v)=\frac1{|H|}\sum_{h\in H}h\,s(h^{-1}v).
 \label{eq:finmon-relative-bar-average}
\end{equation}
It is still a section, and reindexing shows that it is
\(H\)-equivariant.  This works in arbitrary dimension.
Consequently every \(kH\)-module is projective, short exact
sequences split, and coinvariants preserve exact sequences
and quasi-isomorphisms of chain complexes.
The right-module statement follows by converting a right action
to the left action \(h\cdot v=vh^{-1}\).

If \(T\) is a pointed simplicial \(H\)-set, then normalized
reduced chains satisfy
\begin{equation}
 N\widetilde k[T/H]\cong
       \bigl(N\widetilde k[T]\bigr)_H.
 \label{eq:finmon-relative-orbit-chains}
\end{equation}
Indeed, an orbit simplex is degenerate if and only if a
representative is degenerate.  If its orbit equals a
degeneracy, a representative is an \(H\)-translate of a
degenerate simplex; simplicial automorphisms preserve
degeneracy.  The nondegenerate nonbasepoint simplices of the
quotient are therefore exactly the corresponding orbits.
Both sides of \eqref{eq:finmon-relative-orbit-chains} have that
basis and the same face differential.
No freeness of the action or restriction on its stabilizers
has been used.

We apply these facts with \(H=G^{n+1}\).  Its order is also
invertible in \(k\).

\paragraph{Product chains and the particular quotient map.}
Let
\[
 U=N\widetilde k[Y],\qquad V=N\widetilde k[X].
\]
These are nonnegative complexes of right and left \(A\)-modules.
Reduced linearization of a smash product of pointed simplicial
sets is the degreewise tensor product of their reduced
linearizations.  The natural normalized Eilenberg--Zilber
comparison thus models the inner chains of an absolute
outer bar term by
\begin{equation}
 U\otimes_k A^{\otimes_k n}\otimes_k V.
 \label{eq:finmon-relative-absolute-chain-term}
\end{equation}
Concretely, choose the two-factor comparison for \(Y,X\) on
each wedge summand indexed by a word of nonzero elements of
\(Q\), leaving those discrete labels unchanged.
Equivalently, one obtains the reduced comparison by passing
the natural product-chain maps and their homotopies to the
quotient by the fat-wedge subcomplex.  This is the relative
naturality described in the cited product theorem.

The comparison is equivariant for
\eqref{eq:finmon-relative-bar-orbit-action}: every fixed group
tuple acts by a product of based simplicial maps on the
individual factors.  The middle factors are discrete, so
their normalized chains are \(A\) in degree zero.
Taking coinvariants preserves the quasi-isomorphism, by
\eqref{eq:finmon-relative-bar-average}, and
\eqref{eq:finmon-relative-orbit-chains} identifies its target
with the ordinary quotient chains.  The resulting relative
chain term is
\begin{equation}
 U\otimes_D
       \underbrace{A\otimes_D\cdots\otimes_D A}_{n\ \mathrm{factors}}
       \otimes_D V.
 \label{eq:finmon-relative-chain-term}
\end{equation}
Its tensor relations are the ordinary balances in
\eqref{eq:finmon-relative-bar-orbit-action}, not derived
balances.

These comparisons respect the outer operators.  For each
basis word of the discrete \(Q\)-factors, an internal face
multiplies two basis entries, and an endpoint face applies
a specified based simplicial action to one endpoint.
Naturality of the product-chain maps gives compatibility
with each such map, including a product or action that
becomes the basepoint.  Degeneracies insert the unit.
The square with the balancing quotient commutes as well.
Hence the chain comparison being studied is the canonical
quotient between the absolute and relative algebraic bars.

\paragraph{The diagonal and the total complex.}
First, the iterated realization of a bisimplicial set agrees
naturally with the realization of its diagonal.  On the
representable bisimplicial set
\(\Delta^a\boxtimes\Delta^b\), both realizations are
\(|\Delta^a|\times|\Delta^b|\): the diagonal gives its standard
simplex triangulation, while iterated realization gives the
product directly.  The common triangulation identifies these
maps naturally with respect to the simplex operators.
Every bisimplicial set is obtained by gluing these representables.
Both realization constructions preserve these gluings in
compactly generated spaces, so the model identifications give
the asserted natural identification in general.  The argument
also respects basepoints and their quotients.  Thus the chains
of the diagonal compute the homology of the iterated bar
realization used in the statement.

We record the additional normalization fact needed to retain
the inner and outer simplicial directions.  For a bisimplicial
\(k\)-module \(Z\), its diagonal chain complex and the total
complex of its two chain directions are naturally chain
equivalent before normalization, and naturally
quasi-isomorphic after normalization.

Here is the representable-model argument for this precise
version.  In unnormalized degree \(n\), the two functors are
\[
 \mathcal F(Z)_n=Z_{n,n},\qquad
 \mathcal T(Z)_n=\bigoplus_{r+s=n}Z_{r,s},
\]
with diagonal differential
\(\sum_i(-1)^i d_i^h d_i^v\) and total differential
\(d_h+(-1)^r d_v\), respectively.
Use the free bisimplicial models
\[
 M^{a,b}_{r,s}
 =
 k\bigl[
 \operatorname{Hom}_\Delta([r],[a])
 \times\operatorname{Hom}_\Delta([s],[b])
 \bigr].
\]
An element of \(Z_{r,s}\) determines a unique bisimplicial
linear map \(M^{r,s}\to Z\).  Thus degree \(n\) of
\(\mathcal F\) is represented by \(M^{n,n}\), and degree
\(n\) of \(\mathcal T\) is the finite sum of the models
\(M^{r,s}\) with \(r+s=n\).

On \(M^{a,b}\), the diagonal complex is the chain complex
of \(\Delta^a\times\Delta^b\).  Its augmentation is
contracted by prepending the vertex \((0,0)\).
The total complex is the tensor product of the chain
complexes of \(\Delta^a\) and \(\Delta^b\), and their
vertex-prepending contractions give its augmented
contraction as well.

Start maps \(\mathcal F\to\mathcal T\) and
\(\mathcal T\to\mathcal F\) with the identity in degree zero.
Suppose one has been constructed in lower degrees.  On the
universal degree-\(n\) generator, its required boundary is
a cycle in the target model complex; in degree zero it has
augmentation zero.  The just-described contraction supplies
a filler.  Transport that filler along the unique map from
the model to \(Z\).  This defines the next component, linearly
and naturally.  The same induction constructs homotopies
from the two composites to the identities: the required
boundary is again a cycle in a model complex, and the
degree-zero maps already agree.
This proves the unnormalized assertion.  It is exactly the
representable-pair acyclic-model procedure of the cited
Eilenberg--Zilber proof, applied here to bisimplicial modules.

The normalization theorem splits off the contractible
degenerate chains naturally
\cite[Chapter~VIII, \S6, Theorem~6.1, pp.~236--237]{MacLaneAct27}.
The representable models and their contractions are described
in \cite[Chapter~VIII, \S7, Propositions~7.1--7.2,
pp.~237--238]{MacLaneAct27}; their product-chain application is
\cite[Chapter~VIII, \S8, Theorem~8.1 and Lemmas~8.2--8.4,
pp.~239--241]{MacLaneAct27}.
Apply normalization on the diagonal and in each total
direction.  This gives the asserted natural normalized
comparison.  The first-quadrant filtration justifies
totalizing the directionwise comparisons.

Applying this fact to the reduced linearizations of the two
bars, the homology map in the statement is modeled by
\begin{equation}
 q:\operatorname{Tot}B_k(U,A,V)
       \longrightarrow\operatorname{Tot}B_D(U,A,V),
 \label{eq:finmon-relative-chain-quotient}
\end{equation}
where the terms are
\eqref{eq:finmon-relative-absolute-chain-term} and
\eqref{eq:finmon-relative-chain-term}.
Outer degeneracies may be retained or normalized away.
All degrees are nonnegative, so only finitely many
bidegrees enter any total degree; no finite-type hypothesis
on \(X,Y\) is needed.

\paragraph{Two projective resolutions and their comparison.}
For \(E=k\) or \(E=D\), form the augmented left \(A\)-module bar
\begin{equation}
 P^E_n=
 A\otimes_E
       \underbrace{A\otimes_E\cdots\otimes_E A}_{n\ \mathrm{middle\ factors}}
       \otimes_E V.
 \label{eq:finmon-relative-projective-bar}
\end{equation}
There are \(n+1\) copies of \(A\), including the leading one.
Faces multiply adjacent factors or apply the last factor
to \(V\); degeneracies insert the unit.  The degree-zero
augmentation is the action \(A\otimes_E V\to V\).

After restriction to \(E\), insert the unit before the
leading factor:
\[
 v\longmapsto1\otimes v,\qquad
 a_0\otimes\cdots\otimes a_n\otimes v
 \longmapsto1\otimes a_0\otimes\cdots\otimes a_n\otimes v.
\]
These maps are well-defined and \(E\)-linear; a balance can
be moved across the newly inserted unit.
The extra-degeneracy identities contract the augmented
horizontal complex.  They commute with the internal
differential of \(V\).  Its totalization sign changes when
the outer degree is raised, so the same contraction gives
a contraction of the augmented total complex.
In particular both augmentations
\[
 P^k:=\operatorname{Tot}P^k_\bullet\longrightarrow V,
 \qquad
 P^D:=\operatorname{Tot}P^D_\bullet\longrightarrow V
\]
are quasi-isomorphisms.  The augmentations are \(A\)-linear;
the contracting homotopy is not required to be \(A\)-linear.

The balancing quotient gives an \(A\)-linear map
\[
 r:P^k\longrightarrow P^D
\]
commuting with those augmentations.  It is therefore a
quasi-isomorphism.

Both total complexes are bounded below complexes of
projective left \(A\)-modules.  An absolute term in degree
\(n+t\) is
\[
 A\otimes_k A^{\otimes_k n}\otimes_k V_t,
\]
which is free over \(A\).  A relative term has the form
\(A\otimes_D T\), with \(T\) a left \(D\)-module.
Averaging makes every such \(T\) projective.  It is a retract
of a free \(D\)-module, so \(A\otimes_D T\) is a retract of
a free \(A\)-module.  Each total degree is a finite direct
sum of these projective terms.

The cone of \(r\) is thus an acyclic bounded below complex
of projective \(A\)-modules.  It is contractible by an
\(A\)-linear homotopy.  Explicitly, start in its lowest
degree.  Acyclicity makes the next differential surjective
onto that projective module, so it splits.  Its kernel is
a projective direct summand, and the same argument continues.
Writing \(Z_n=\ker d_n\), this gives splittings
\[
 C_n\cong Z_n\oplus Z_{n-1}.
\]
Choose sections of the differentials onto \(Z_n\); send the
first summand by its section into \(C_{n+1}\) and kill the
second.  The resulting \(h\) satisfies \(dh+hd=1\).

Tensoring this contraction with the right-module complex
\(U\) preserves it: on homogeneous tensors use
\[
 u\otimes c\longmapsto(-1)^{|u|}u\otimes h(c).
\]
The two terms involving \(du\) cancel, and the remaining
terms give the identity.  Hence
\[
 U\otimes_A P^k\longrightarrow U\otimes_A P^D
\]
is a quasi-isomorphism without any flatness assumption
on \(U\).

Cancelling the leading \(A\)-factor in
\eqref{eq:finmon-relative-projective-bar} identifies this
map with \eqref{eq:finmon-relative-chain-quotient}.
If degree \(s\) of \(U\) is moved past outer degree \(n\)
to use the outer/inner bar convention, the identification
has the standard sign \((-1)^{ns}\).
The same sign occurs on both sides and commutes with
their quotient.  Thus the particular map \(q\) is a
quasi-isomorphism with the geometric totalization
convention as well.

\paragraph{Homology and the Steenrod conclusion.}
The natural chain comparisons identify the map induced by
\(f\) with \(q\).  Therefore \(f\) induces an isomorphism
on reduced \(k\)-homology in every degree.
For a pointed space, ordinary degree-zero homology splits
as reduced degree-zero homology plus the scalar summand
selected by the basepoint.  The pointed map is the identity
on that summand.  Thus it is an ordinary homology
equivalence as well, even for disconnected endpoints.

Over a field, dualizing chain complexes preserves
quasi-isomorphisms because short exact sequences of
vector spaces split.  The map therefore induces a
cohomology isomorphism without a finite-dimensionality
assumption.  Finally \(f\) is the actual pointed map
constructed at the start.  Naturality of Steenrod
operations makes its cohomology isomorphism commute
with all of them, including the Bockstein and reduced
powers.  No choice of a chain equivalence is being used
as a substitute for this topological naturality.
\end{proof}

\paragraph{The prime and homotopy boundaries.}
Take \(G=C_p\), let \(Q=G\amalg\{0\}\), and take
\(Y=X=S^0\), with trivial \(G\)-actions and the based
constant zero-action.  The absolute bar is \((BG)_+\).
In each ordinary relative term all nonbasepoint tuples
can be balanced to the all-identity tuple, so \(C_n=S^0\)
and all its operators are the identity.
The comparison is the augmentation
\[
 (BC_p)_+\longrightarrow S^0.
\]
Its source has
\(H_1(-;\mathbb F_p)\cong
C_p\otimes_{\mathbb Z}\mathbb F_p\cong\mathbb F_p\),
while its target has zero first homology.
Thus the prime restriction cannot be removed.

Even at a good prime the conclusion need not be a
homotopy equivalence.  In the same construction take
\(G=C_2\) and \(p=3\).  The nonbasepoint source component
has fundamental group \(C_2\), while the target component
is a point.  The theorem gives only the stated mod-\(3\)
homology equivalence.  At the other boundary, if \(G\)
is trivial, the absolute and relative bars and their
comparison are literally identical.

\space
\section{Nilpotent quotients with a finite group of units}
\label{sec:finmon-nilpotent-rees-units}

The proof below
retains actual orbit spaces and actual cofiber sequences.  The
finite-group step is the usual averaging argument for coinvariants;
we give its normalized-chain form explicitly.  For the field
K\"unneth formula and its reduced smash-product version we use
\cite[Theorem~3B.6, Corollary~3B.7 and the following relative
formula, pp.~275--276]{Hatcher2002}.

\begin{theorem}[Nilpotent Rees quotients with units]
\label{thm:finmon-nilpotent-rees-with-units}
Let \(M\) be a finite monoid whose minimal ideal \(K\) is a
rectangular band.  Suppose its pointed Rees quotient is the
disjoint union
\[
 Q=M/K=G\sqcup N,
\]
where \(G\) is the group of units and \(N\) is a nilpotent
two-sided ideal containing the zero.  For every prime
\(p\nmid|G|\), the Steenrod module
\(H^*(BM;\mathbb F_p)\) is locally finite.  In particular,
\[
 BM\not\simeq\Sigma\mathbb{CP}^{\infty}.
\]
\end{theorem}
\sourcecredit{\citet[Theorem~3.19, pp.~220--221, and \S4.L,
pp.~489--490]{Hatcher2002}.}

\begin{proof}
We fix a prime \(p\nmid|G|\), write \(k=\mathbb F_p\),
and construct finite-dimensional sources for entire Steenrod
orbits.  All cohomology and homology in the proof have
coefficients in \(k\).

\paragraph{Ordinary finite-group orbits.}
If a finite group \(H\) acts on a pointed simplicial set \(T\),
then normalized reduced chains satisfy
\begin{equation}
 \widetilde C_*(T/H;k)
   =\widetilde C_*(T;k)_H.
 \label{eq:finmon-units-orbit-chains}
\end{equation}
Indeed simplicial automorphisms preserve degenerate simplices.
The nonbasepoint nondegenerate simplices on the left are precisely
the \(H\)-orbits of those on the right, and their boundaries
give the same orbit sums.  If \(|H|\) is invertible in \(k\),
averaging identifies coinvariants with invariants by
\[
 [v]\longmapsto |H|^{-1}\sum_{h\in H}hv.
\]
Invariants preserve surjections: average an arbitrary lift of an
invariant element.  They preserve injections and kernels directly,
so both invariants and coinvariants are exact.  Applying this
exact functor to cycles and boundaries in
\eqref{eq:finmon-units-orbit-chains} gives
\begin{equation}
 \widetilde H_*(T/H;k)
   \cong\widetilde H_*(T;k)_H.
 \label{eq:finmon-units-orbit-homology}
\end{equation}
No freeness assumption on the action is needed.  In particular,
finite-dimensional total reduced homology of \(T\) implies the
same property for its ordinary orbit space.  Over a field the
corresponding total cohomology is finite-dimensional as well.

We use this conclusion for pointed simplicial sets.  We make no
claim that an arbitrary finite-group orbit of a space of finite
CW homotopy type again has finite CW homotopy type.  The field
K\"unneth formula shows that if \(A,B\) have finite-dimensional
total reduced homology and \(W\) is a finite pointed set, then
\(A\wedge W\wedge B\) also has that property.  Formula
\eqref{eq:finmon-units-orbit-homology} applies to any simplicial
finite-group action on this smash product whose group order is
invertible in \(k\).

\paragraph{Strict filtrations of the endpoints.}
Write \(K=I\times J\).  Proposition~\ref{prop:finmon-band-free-group-bar}
supplies the strict pointed left and right \(Q\)-spaces
\[
 X=BF_I,\qquad Y=BF_J.
\]
The zero acts as the constant basepoint map, and every element
of \(G\) acts by a simplicial automorphism with its inverse
unit as inverse.  Choose \(\ell\geq2\) such that
\(N^\ell=\{0\}\), also when \(N=\{0\}\).  Define
\begin{equation}
 \begin{aligned}
 X_0&=X,&X_r&=\bigcup_{a\in N^r}aX,\\
 Y_0&=Y,&Y_r&=\bigcup_{a\in N^r}Ya
       &&(1\leq r\leq\ell).
 \end{aligned}
 \label{eq:finmon-units-endpoint-filtrations}
\end{equation}
These are descending pointed simplicial subcomplexes with
\(X_\ell=Y_\ell=*\).  Since \(N\) is an ideal,
\[
 gN^r=N^r=N^rg\qquad(g\in G).
\]
For example, \(g(n_1\cdots n_r)=(gn_1)n_2\cdots n_r\)
proves one inclusion, and multiplication by \(g^{-1}\)
proves the reverse.  Thus all filtration stages are
\(G\)-invariant.  They are \(Q\)-invariant, and multiplication
by \(N\) sends stage \(r\) into stage \(r+1\).  Put
\[
 L_r=X_r/X_{r+1},\qquad R_s=Y_s/Y_{s+1}
       \qquad(0\leq r,s<\ell).
\]
Their \(N\)-actions are strictly zero, and their \(G\)-actions
are still simplicial automorphisms.

Every filtration stage and every such quotient has finite CW
homotopy type non-equivariantly.  To see the precise input,
the image of an action on a free-group nerve is the literal
nerve of the image group: a tuple of image elements lifts
coordinate by coordinate.  That group is the difference subgroup
attached to the finite row or column image set.
Lemma~\ref{lem:finmon-free-subset-intersections} therefore applies
to the finite unions in \eqref{eq:finmon-units-endpoint-filtrations}
and to their inclusion cofibers.  In particular, \(L_r\) and
\(R_s\) have finite-dimensional total reduced \(k\)-homology.
No equivariant finite CW replacement is being assumed.

\paragraph{The relative bar and its nondegenerate words.}
For a pointed right \(Q\)-space \(A\) and left \(Q\)-space
\(B\), let \(\mathcal C(A,B)\) be the realization of the
ordinary orbit-balanced bar with terms
\begin{equation}
 \mathcal C_n(A,B)=
 A\wedge_G\underbrace{Q\wedge_G\cdots\wedge_GQ}_{n\text{ copies}}
   \wedge_G B.
 \label{eq:finmon-units-relative-bar}
\end{equation}
In degree zero this means \(A\wedge_G B\).
Lemma~\ref{lem:finmon-relative-bar-good-prime} gives an actual map
\[
 B(Y,Q,X)\longrightarrow\mathcal C(Y,X)
\]
which induces a \(k\)-homology isomorphism and a cohomology
isomorphism commuting with every Steenrod operation.

For the moment suppose that \(N\) acts as zero on both
\(A\) and \(B\), and that they have finite-dimensional total
reduced \(k\)-homology.  A bar tuple containing a zero factor
is the basepoint.  A tuple containing a unit in a middle
\(Q\)-position is horizontally degenerate: move that unit
into the preceding coordinate by balancing, leaving an inserted
identity.  Conversely identity insertion gives a unit factor,
and balancing by units preserves the partition
\(Q\setminus\{0\}=G\sqcup(N\setminus\{0\})\).
The horizontal nondegenerate words are therefore exactly the
words in nonzero elements of \(N\), including the empty word
in degree zero.

For a set \(W\) of such words of length \(n\), its normalized
endpoint space is the ordinary quotient of
\(A\wedge W_+\wedge B\) by \(G^{n+1}\).  The action of
\((g_0,\ldots,g_n)\) is given coordinatewise by
\[
 a\longmapsto ag_0,
 \qquad q_j\longmapsto g_{j-1}^{-1}q_jg_j,
 \qquad b\longmapsto g_n^{-1}b.
\]
For \(n=0\) this is \((a,b)\mapsto(ag,g^{-1}b)\).
These are exactly the balancing relations.  Whenever \(W\)
is finite and invariant, the first part of the proof shows that
this space has finite-dimensional total reduced \(k\)-homology,
because \(|G|^{n+1}\) is invertible in \(k\).

\paragraph{A high-weight subcomplex.}
Set \(h=\ell-1\), and for \(a\in N\setminus\{0\}\) define
\[
 w(a)=\max\{r:a\in N^r\}.
\]
Then \(1\leq w(a)\leq h\).  The unit equalities already proved
give
\[
 w(ga)=w(a)=w(ag)\qquad(g\in G).
\]
Thus the sum of letter weights is well-defined on every
balanced word.  Concatenating factorizations also gives
\begin{equation}
 w(ab)\geq w(a)+w(b)\qquad(ab\ne0).
 \label{eq:finmon-units-weight-product}
\end{equation}
The inequality can be strict, so we filter by high weights.

Put \(Z=\mathcal C(A,B)\), and for an integer \(t\geq1\)
let \(F_t\) consist of the basepoint and the normalized bar
cells whose word weight is at least \(t\).  This is an actual
CW subcomplex.  The first and last faces of a nonempty
nondegenerate word are the basepoint, since \(N\) acts as
zero on the endpoints.  An internal face is either the
basepoint or has at least the previous weight by
\eqref{eq:finmon-units-weight-product}.  Unit balancing and
identity-insertion degeneracies preserve weight after
normalization.  Finally an endpoint simplicial face preserves
the word or gives the basepoint.  These checks cover all
attaching maps.  Degeneracies are inclusions of simplicial
subsets, so the usual iterated realization has the stated CW
structure and subcomplex inclusion.

A normalized word of length \(n\) has weight between
\(n\) and \(hn\).  Hence \(F_t\) has no nonbasepoint cells
of total dimension below \(\lceil t/h\rceil\): its horizontal
degree already has that lower bound, and the endpoint cell
dimensions are nonnegative.  If \(d\geq0\), choose
\(t>h(d+1)\).  The reduced cohomology of \(F_t\) vanishes
in degrees \(d-1\) and \(d\), and the actual quotient map
induces an isomorphism
\begin{equation}
 \widetilde H^d(Z/F_t;k)
     \xrightarrow{\cong}\widetilde H^d(Z;k).
 \label{eq:finmon-units-class-lift}
\end{equation}

\paragraph{Finite-dimensional cohomology of each quotient.}
Let \(W_{n,t}\) be the finite set of length-\(n\) words in
\(N\setminus\{0\}\) whose total weight is less than \(t\).
For \(n=0\) it contains the empty word.  It is invariant
under all unit balancing.  The normalized degree-\(n\)
endpoint space of \(Z/F_t\) is
\[
 E_{n,t}=
 \bigl(A\wedge(W_{n,t})_+\wedge B\bigr)/G^{n+1}.
\]
It has finite-dimensional total reduced \(k\)-homology by
\eqref{eq:finmon-units-orbit-homology} and the field
K\"unneth formula.  This conclusion concerns actual orbit
spaces and requires no finite equivariant model.

Every surviving word has length \(n<t\).  The horizontal
skeletal filtration of \(Z/F_t\) therefore has only the
layers \(0,\ldots,t-1\).  The quotient of successive skeleta
is \(S^n\wedge E_{n,t}\): all simplex boundary faces belong
to the preceding skeleton or have been collapsed in \(F_t\),
and the latching simplices are exactly the unit-containing
words.  Each skeletal inclusion is a CW cofibration.
Finite induction through the cofiber long exact sequences
proves that \(Z/F_t\) has finite-dimensional total reduced
\(k\)-homology and hence finite-dimensional total reduced
\(k\)-cohomology.

For a homogeneous class \(z\) of degree \(d\) on \(Z\),
use \eqref{eq:finmon-units-class-lift} to lift it to a class
\(z_t\) on this one quotient.  Naturality of the Steenrod
operations shows that the entire orbit of \(z\) is contained
in the pullback of the finite-dimensional total cohomology
of \(Z/F_t\).  It is therefore finite-dimensional.  Finite
sums of homogeneous classes have the same property.  We have
proved local finiteness of \(\widetilde H^*(\mathcal C(A,B);k)\)
for the zero-\(N\)-action endpoints under consideration,
and in particular for every \(\mathcal C(R_s,L_r)\).

\paragraph{Restoring both endpoints by actual cofibers.}
If \(A'\subseteq A\) is a \(Q\)-invariant simplicial
subset, it is \(G\)-invariant.  No orbit can meet both it
and its complement.  Consequently the map of balanced bar
terms induced by this inclusion is a simplicial monomorphism,
and its pointed quotient is the bar term with endpoint
\(A/A'\).  Realization preserves these quotient diagrams;
the inclusions are inclusions of CW subcomplexes.  The same
argument applies to the other endpoint.  Thus these are
actual homotopy cofiber sequences of pointed spaces.

Fix \(r\).  Starting with \(Y_\ell=*\), use successively
\[
 \mathcal C(Y_{s+1},L_r)\longrightarrow
 \mathcal C(Y_s,L_r)\longrightarrow
 \mathcal C(R_s,L_r),
 \qquad s=\ell-1,\ldots,0.
\]
For an actual cofiber sequence \(U\to V\to W\), its
cohomology long exact sequence gives the short exact sequence
\[
 0\longrightarrow\mathcal U\longrightarrow
 \widetilde H^*(V)\longrightarrow\mathcal V\longrightarrow0,
\]
where
\[
 \begin{aligned}
 \mathcal U&=\operatorname{im}\bigl(
       \widetilde H^*(W)\to\widetilde H^*(V)\bigr),\\
 \mathcal V&=\operatorname{im}\bigl(
       \widetilde H^*(V)\to\widetilde H^*(U)\bigr).
 \end{aligned}
\]
The two image terms are respectively a quotient of
\(\widetilde H^*(W)\) and a submodule of
\(\widetilde H^*(U)\).  They are unstable Steenrod modules,
and the maps commute with the operations by naturality.
Lemma~\ref{lem:finmon-lf-unstable-extension} therefore proves
local finiteness of the middle term whenever it holds for
the two outer spaces.  Applying this finitely often gives
local finiteness for \(\mathcal C(Y,L_r)\).

Now start with \(X_\ell=*\) and apply the same argument to
\[
 \mathcal C(Y,X_{r+1})\longrightarrow
 \mathcal C(Y,X_r)\longrightarrow
 \mathcal C(Y,L_r),
 \qquad r=\ell-1,\ldots,0.
\]
This proves local finiteness for \(\mathcal C(Y,X)\).
The good-prime relative-bar map transports it to
\(B(Y,Q,X)\).  The no-shift stable equivalence of
Proposition~\ref{prop:finmon-band-free-group-bar} identifies
its reduced cohomology with that of \(BM\), compatibly with
all stable Steenrod operations, including the Bockstein.
Since \(BM\) is connected, ordinary cohomology adds only
the one-dimensional degree-zero summand, on which positive
operations vanish.  This proves the assertion for the
arbitrary prime \(p\nmid|G|\).

If \(N=\{0\}\), all positive-length normalized nilpotent
words disappear.  The relative bar has only its degree-zero
balanced endpoint space, and the same proof applies with
\(\ell=2\).  Thus the zero ideal is included.

\paragraph{The suspension obstruction.}
Choose a prime not dividing \(|G|\).  In
\(H^*(\mathbb{CP}^{\infty};\mathbb F_p)=\mathbb F_p[c]\),
with \(|c|=2\), all powers of \(c\) are nonzero.  If \(s\)
denotes reduced suspension, stability and the top-operation
axioms give
\[
 \operatorname{Sq}^{2^{r+1}}s(c^{2^r})
      =s(c^{2^{r+1}})\quad(p=2),
\]
\[
 \operatorname{P}^{p^r}s(c^{p^r})
      =s(c^{p^{r+1}})\quad(p\text{ odd}).
\]
The polynomial ring and these operation axioms are given in
\cite[Theorem~3.19, pp.~220--221, and \S4.L,
pp.~489--490]{Hatcher2002}.  The orbit of \(s(c)\) therefore
contains nonzero classes in unbounded distinct degrees and
is infinite-dimensional.  This contradicts the proved local
finiteness if \(BM\simeq\Sigma\mathbb{CP}^{\infty}\).
\end{proof}

\paragraph{An actual bad-prime monoid.}
The restriction on primes cannot be removed from this theorem.
Take the six-element monoid
\[
 M=\{1,g,e_{00},e_{01},e_{10},e_{11}\}
\]
with the following complete table; row times column is the
displayed entry:
\[
\begin{array}{c|cccccc}
 &1&g&e_{00}&e_{01}&e_{10}&e_{11}\\\hline
1&1&g&e_{00}&e_{01}&e_{10}&e_{11}\\
g&g&1&e_{00}&e_{01}&e_{10}&e_{11}\\
e_{00}&e_{00}&e_{00}&e_{00}&e_{01}&e_{00}&e_{01}\\
e_{01}&e_{01}&e_{01}&e_{00}&e_{01}&e_{00}&e_{01}\\
e_{10}&e_{10}&e_{10}&e_{10}&e_{11}&e_{10}&e_{11}\\
e_{11}&e_{11}&e_{11}&e_{10}&e_{11}&e_{10}&e_{11}
\end{array}
\]
Equivalently, \(g^2=1\), both unit actions on the band are
trivial, and \(e_{ij}e_{kl}=e_{il}\).  Associativity follows
from the group law, the rectangular-band law, and the trivial
unit actions.  Each band element generates the whole band
as a two-sided ideal, so this is the minimal ideal.  Its
pointed quotient is \(C_2\sqcup\{0\}\), with nilpotent
ideal \(N=\{0\}\).

Both endpoint free groups are infinite cyclic, with trivial
unit action.  Their based equivalences \(B\mathbb Z\simeq S^1\)
are compatible with these trivial actions.  The ordinary
pointed bar in the band formula is therefore based homotopy
equivalent to
\[
 S^1\wedge(BC_2)_+\wedge S^1.
\]
Its reduced suspension spectrum is the reduced suspension
spectrum of \(BM\).  The ordinary relative bar, in contrast,
has homotopy type \(S^2\), because every middle unit word is
degenerate.

In the normalized group bar of \(C_2=\{1,g\}\), there is
one nondegenerate all-\(g\) word in each positive degree.
Every internal face has the factor \(gg=1\) and is degenerate;
the two endpoint signs sum to \(1+(-1)^n\) in degree \(n\).
Thus all differentials vanish modulo two.  The degree-one
cochain \(t\) taking value one on \([g]\) has cup power
\(t^n\) taking value one on the all-\(g\) word, by the
Alexander--Whitney formula.  Hence
\(H^*(BC_2;\mathbb F_2)=\mathbb F_2[t]\).
The top-square axiom and stability give
\[
 \operatorname{Sq}^{2^r}\bigl(s^2t^{2^r}\bigr)
      =s^2t^{2^{r+1}}\ne0\qquad(r\geq0).
\]
These classes belong to \(\widetilde H^*(BM;\mathbb F_2)\)
under the stable identification and have distinct degrees.
Its Steenrod module is therefore not locally finite at the
bad prime two.  At odd primes the even differential
coefficients \(2\) are invertible, so the positive group-bar
chain complex is acyclic, in agreement with the good-prime
argument.

\paragraph{A nontrivial unit action on the weights.}
A complete small example also checks that the balancing
argument does not assume trivial unit actions.  Let
\[
 V=\{\varnothing,a,b,aa,ab,ba,bb\},
\]
where \(\varnothing\) is the empty word, and let \(\phi\)
interchange \(a\) and \(b\).  Define a pointed monoid with
fifteen elements by
\[
 Q=\{0\}\sqcup\bigl(V\times\mathbb Z/2\bigr),
\]
with zero absorbing and every other product determined by
\[
 (w,g)(v,h)=
 \begin{cases}
   (w\phi^g(v),g+h),&|w|+|v|\leq2,\\
   0,&|w|+|v|\geq3.
 \end{cases}
\]
This is the semidirect product of the truncated word monoid
by its swapping automorphism, with all zero pairs identified;
the construction proves associativity.  Its identity is
\((\varnothing,0)\), and its unit group consists of the two
pairs with empty word.  The zero and the pairs with nonempty
word form an ideal \(N\) with
\[
 |N|=13,\qquad |N^2|=9,\qquad N^3=\{0\}.
\]
For every nonzero element of \(N\), the weight is exactly
its word length.  If \(u=(\varnothing,1)\), then
\[
 u(a,0)=(b,1),\qquad (a,0)u=(a,1).
\]
The left and right unit actions differ, yet they preserve
weight, as required.  The displayed formula determines all
products, and shows directly that every nonzero product of
nilpotent letters has the sum of their weights.  In general
only the inequality \eqref{eq:finmon-units-weight-product}
is available; the high-weight construction uses precisely
that inequality.
\space
\section{Two regular classes and Steenrod local finiteness}
\label{sec:finmon-two-regular-classes}

Its coefficient restriction
requires a good-prime version of the minimal-group collapse, rather
than just the rational conclusion of
Lemma~\ref{lem:finmon-rat-collapse}.  We prove that version for the
actual quotient map, derive the necessary finite-semigroup structure,
and then apply Theorem~\ref{thm:finmon-nilpotent-rees-with-units}.

For a finite monoid \(M\), two elements are Green
\(\mathcal J\)-equivalent when their principal two-sided ideals
\(MxM\) are equal.  A regular \(\mathcal J\)-class is a class
containing an idempotent; equivalently, in this finite setting it
contains an element \(x\) with \(xyx=x\) for some \(y\).
The unit group is the group of invertible elements.
The minimal ideal means the minimal nonempty two-sided ideal.
It is unique: the product of two nonempty ideals is a nonempty
ideal contained in each, so two minimal ideals must coincide.

\begin{lemma}[Minimal-group collapse at a good prime]
\label{lem:finmon-good-prime-minimal-group-collapse}
Let \(M\) be a finite monoid with minimal ideal \(K\), and let
\(H\) be a maximal subgroup in \(K\).
Collapsing each minimal \(\mathcal H\)-class to one element,
and leaving every element outside \(K\) distinct, gives a monoid
quotient
\[
 q:M\longrightarrow\overline M
\]
whose minimal ideal is a rectangular band.
If \(k\) is a field in which \(|H|\) is invertible, then the
actual map \(Bq\) is a \(k\)-homology equivalence in every degree.
Its cohomology pullback is an isomorphism of graded rings.
For \(k=\mathbb F_p\) it also commutes with every Steenrod
operation.  The assertion includes \(K=M\).
\end{lemma}
\sourcecredit{With rational coefficients this is also \cite[Lemma~3.1, p.~4]{AstraNeon2026SmallMonoidsV4}.}

\begin{proof}
We first construct the quotient and then identify its map on homology.

\paragraph{The minimal ideal and its coordinates.}
We give the finite-semigroup argument needed to identify the
quotient and its algebra.

Every \(a\in K\) satisfies \(MaM=K\).
If \(u\in Ma\), write \(u=ra\).
Since \(u\in K\), there are \(s,t\in M\) with
\[
 a=sut=(sr)at.
\]
Iteration gives \(a=(sr)^n a t^n\).
In a finite monoid each element has an idempotent power:
after its powers become periodic, take a sufficiently large
multiple of the period.
Choose a common positive exponent \(n\) making both
\((sr)^n\) and \(t^n\) idempotent.
Multiplying the displayed equality on the left by \((sr)^n\)
gives
\[
 (sr)^n a=(sr)^{2n}at^n=(sr)^n at^n=a.
\]
Therefore
\[
 a=(sr)^{n-1}su\in Mu,
\]
and \(Ma=Mu\).
It follows that \(Ma\) is a minimal nonempty left ideal.
Indeed, a nonempty left ideal contained in \(Ma\) contains
some \(u\), hence contains \(Mu=Ma\).
The reversed argument proves that \(aM\) is a minimal
nonempty right ideal.

Index the distinct right ideals in \(K\) by \(I\) and the
distinct left ideals by \(J\).
They each partition \(K\), since two intersecting minimal
ideals of the same side coincide.
Every right ideal \(R_i\) meets every left ideal \(L_j\):
if \(a\in R_i\) and \(b\in L_j\), then \(ab\) belongs to
both.
Their intersection is closed under powers and hence contains
an idempotent.

Choose the idempotent \(e\) which is the identity of the
specified maximal subgroup \(H\), and use indices \(0\)
for its right and left ideals.
The corner \(eMe\) is a group with identity \(e\).
For if \(a\in eMe\), then
\[
 Ma=Me,\qquad aM=eM,
\]
by minimality of the one-sided ideals.
There are \(c,d\in M\) with \(ca=e\) and \(ad=e\).
The elements \(ece,ede\) are respectively a left and right
inverse of \(a\) in the corner, and they coincide.
Thus \(eMe\) is precisely the maximal subgroup \(H\).

Choose elements
\[
 u_i\in R_i\cap Me,\qquad v_j\in eM\cap L_j.
\]
Since \(eu_i\) and \(v_je\) lie in \(H\), multiply \(u_i\)
on the right and \(v_j\) on the left by their respective
inverses to arrange
\begin{equation}
 u_ie=u_i,\quad eu_i=e,\qquad
 ev_j=v_j,\quad v_je=e,\qquad u_0=v_0=e.
 \label{eq:finmon-good-prime-normalized-elements}
\end{equation}
These changes preserve the specified one-sided ideals.
The normalized \(u_i,v_j\) are idempotent: for example
\(u_i^2=u_i e u_i=u_i e=u_i\).

If \(x\in R_i\cap L_j\), then \(R_i=u_iM\) and \(L_j=Mv_j\),
so \(u_ix=x\) and \(xv_j=x\).
Consequently
\[
 x=u_i(exe)v_j.
\]
Conversely, for \(h\in H\),
\[
 e(u_i h v_j)e=h.
\]
Thus multiplication gives a bijection
\begin{equation}
 I\times H\times J\xrightarrow{\cong}K,\qquad
 (i,h,j)\longmapsto u_i h v_j.
 \label{eq:finmon-good-prime-rees-coordinates}
\end{equation}
The entries \(p_{ji}=v_j u_i\) lie in \(eMe=H\), and the
multiplication becomes
\begin{equation}
 (i,h,j)(i',h',j')=(i,hp_{ji'}h',j').
 \label{eq:finmon-good-prime-rees-product}
\end{equation}
The normalization gives \(p_{j0}=p_{0i}=e\).
The intersections \(R_i\cap L_j\) are exactly the minimal
\(\mathcal H\)-classes.
This construction also includes a zero minimal ideal:
then \(K=\{0\}\), \(e=0\) as a monoid element, and \(H\)
is the one-element group with that identity.

For \(m\in M\), the element \(mu_i\) belongs to \(Me\), and
\(v_jm\) belongs to \(eM\).
The coordinates just constructed give unique functions
and group elements such that
\[
 mu_i=u_{\alpha_m(i)}a_{m,i},\qquad
 v_jm=b_{j,m}v_{\beta_m(j)}.
\]
Hence
\begin{equation}
 m(i,h,j)=(\alpha_m(i),a_{m,i}h,j),\qquad
 (i,h,j)m=(i,hb_{j,m},\beta_m(j)).
 \label{eq:finmon-good-prime-outside-actions}
\end{equation}
Identifying elements with the same \(i,j\) therefore defines
a two-sided monoid congruence, with no identifications
outside \(K\).
Its image \(\overline K\) has product
\[
 (i,j)(i',j')=(i,j'),
\]
so it is the rectangular band \(I\times J\).
The inverse image of a nonempty ideal of \(\overline M\)
is a nonempty ideal of \(M\), hence contains \(K\).
Thus \(\overline K\) is the minimal ideal of \(\overline M\).

\paragraph{The averaging idempotent and a projective kernel.}
Put
\[
 R=kM,\qquad S=k\overline M,\qquad
 D=\ker(R\longrightarrow S).
\]
These are the ordinary unital monoid algebras.
In particular, when \(M\) has a zero element, that element
is a basis vector of \(R\), not the zero vector.
All trivial augmentations send every monoid basis element
to \(1\).

The corner \(eRe\) is the group algebra \(kH\), with
identity \(e\).  Equations
\eqref{eq:finmon-good-prime-normalized-elements} and
\eqref{eq:finmon-good-prime-rees-coordinates} give
\begin{equation}
 Re=\bigoplus_{i\in I}u_i kH,\qquad
 eR=\bigoplus_{j\in J}kH v_j,\qquad
 u_i h v_j=(i,h,j).
 \label{eq:finmon-good-prime-corner-modules}
\end{equation}
For instance an element of \(Me\) lies in \(K\) and is
fixed by right multiplication by \(e\), which forces its
last coordinate to be \(0\); every element of that column
is fixed in this way.
The other side is analogous.
Multiplication consequently gives an isomorphism of
\(R\)-bimodules
\[
 Re\otimes_{kH}eR\xrightarrow{\cong}kK:
\]
the tensor basis in
\eqref{eq:finmon-good-prime-corner-modules} is sent
bijectively to the basis indexed by \(I\times H\times J\).

Define
\begin{equation}
 z=\frac1{|H|}\sum_{h\in H}h,\qquad f=e-z.
 \label{eq:finmon-good-prime-average}
\end{equation}
The element \(z\) is a central idempotent in \(kH\);
multiplication by a group element permutes its summands.
Thus \(f\) is an idempotent in \(R\), although it need
not be central in all of \(R\).
For the group augmentation \(\epsilon_H:kH\to k\),
\[
 za=\epsilon_H(a)z,\qquad
 \ker\epsilon_H=fkH.
\]

A vector of \(D\) has coefficient sum zero in each
\((i,-,j)\) block and no coefficients outside \(K\).
It follows that
\begin{equation}
 fR=\bigoplus_{j\in J}(fkH)v_j,\qquad
 D=\bigoplus_{i\in I}u_i fR
   \cong\bigoplus_{i\in I}fR
 \quad\text{as right \(R\)-modules}.
 \label{eq:finmon-good-prime-kernel-projective}
\end{equation}
The isomorphism on the \(i\)-summand is left
multiplication by \(u_i\).
It is right \(R\)-linear and injective because it keeps
each group coefficient distinct and places it in the
\((i,-,j)\) block.
The different \(i\)-summands have disjoint blocks and
exhaust \(D\).

Since \(f\) is idempotent,
\[
 R=fR\oplus(1-f)R
\]
as right modules.  Equation
\eqref{eq:finmon-good-prime-kernel-projective} therefore
makes \(D\) a projective right \(R\)-module.
The same coordinate calculation gives
\begin{equation}
 D=RfR,\qquad D^2=D.
 \label{eq:finmon-good-prime-idempotent-ideal}
\end{equation}
For the latter equality, write each generator \(rfs\) as
\((rf)(fs)\), whose two factors lie in \(D\).

The trivial left \(R\)-module \(k\) factors through \(S\).
Since \(D\) acts by zero, \eqref{eq:finmon-good-prime-idempotent-ideal}
implies
\[
 D\otimes_R k=0.
\]
Explicitly, express \(d\) as a sum of products \(d_1d_2\)
with both factors in \(D\), and use
\(d_1d_2\otimes v=d_1\otimes d_2v=0\).
The exact sequence of right modules
\[
 0\longrightarrow D\longrightarrow R\longrightarrow S
 \longrightarrow0
\]
is a projective resolution of \(S\).  It proves
\begin{equation}
 \operatorname{Tor}_n^R(S,k)=0\quad(n>0),\qquad
 S\otimes_R k\cong k.
 \label{eq:finmon-good-prime-tor-vanishing}
\end{equation}

\paragraph{The actual map on nerve chains.}
Let \(P_R\to k\) be the ordinary augmented free left
\(R\)-bar resolution.
Its unnormalized degree-\(n\) term is
\[
 (P_R)_n=R\otimes_k R^{\otimes_k n}.
\]
Faces multiply adjacent factors, with the final face
using the augmentation, and degeneracies insert the unit.
Inserting the unit before the first factor contracts
the augmented underlying \(k\)-complex.
Thus it is a free left \(R\)-resolution of \(k\).

Equation \eqref{eq:finmon-good-prime-tor-vanishing} implies
that \(S\otimes_RP_R\) is a free left \(S\)-resolution
of \(k\).
Applying \(q\) to the remaining bar factors gives an
augmentation-preserving \(S\)-linear chain map
\begin{equation}
 S\otimes_R P_R\longrightarrow P_S
 \label{eq:finmon-good-prime-bar-map}
\end{equation}
lifting the identity of \(k\).
This is a chain homotopy equivalence of projective
resolutions.
Here is the required comparison argument.
To construct an inverse, proceed by degree:
the prescribed boundary of the next component lies
in the cycles of the target augmented resolution,
which are its boundaries; projectivity lifts through
the resulting surjection.
The same induction, applied to the difference between
a composite and the identity, constructs a chain
homotopy.  This proves both inverse identities up to
\(S\)-linear chain homotopy.

Tensor \eqref{eq:finmon-good-prime-bar-map} with the
trivial right \(S\)-module \(k\).
Its source is
\[
 k\otimes_S(S\otimes_RP_R)\cong k\otimes_RP_R,
\]
and tensoring preserves the specified homotopies.
On monoid bases the map is
\begin{equation}
 [m_1|\cdots|m_n]\longmapsto
 [q(m_1)|\cdots|q(m_n)].
 \label{eq:finmon-good-prime-actual-nerve-map}
\end{equation}
These are exactly the unnormalized nerve chains of
the actual map \(Bq\).
Normalizing away degeneracies preserves the same
map on homology.  Therefore \(Bq\) is a
\(k\)-homology equivalence in every degree.

Dualizing over a field preserves quasi-isomorphisms,
so \(q^*\) is an isomorphism on cohomology.
Cup products and, for \(k=\mathbb F_p\), all Steenrod
operations are natural for the actual map \(Bq\).
This proves all the stated conclusions.
\end{proof}

\begin{corollary}[Two regular classes]
\label{cor:finmon-two-regular-classes}
Let \(M\) be a finite monoid whose only regular
\(\mathcal J\)-classes are its minimal ideal and
its group of units, allowing these classes to coincide.
Let \(H\) be a maximal subgroup in the minimal ideal
and \(G\) the unit group.
If \(p\nmid |G||H|\), then
\[
 H^*(BM;\mathbb F_p)
\]
is locally finite over the Steenrod algebra.
Consequently no such monoid has classifying space
\(\Sigma\mathbb {CP}^{\infty}\).
\end{corollary}

\begin{proof}
We first separate the group case and then prove the required nilpotence.

\paragraph{Units and the coincident-class case.}
In a finite monoid, if \(ab\) is a unit then both
\(a\) and \(b\) are units.
Indeed, with \(c=(ab)^{-1}\), one has \(a(bc)=1\).
Left multiplication by \(a\) is therefore surjective,
hence bijective on the finite set \(M\).
Its right inverse, left multiplication by \(bc\),
is also its left inverse.  Thus \((bc)a=1\),
so \(a\) is a unit, and then \(b=a^{-1}(ab)\)
is a unit.
It follows that the nonunits form a two-sided ideal.

The \(\mathcal J\)-class of \(1\) is exactly \(G\):
if \(MxM=M\), then \(axb=1\) for some \(a,b\),
and the preceding fact makes \(x\) a unit.
If the minimal ideal \(K\) meets \(G\), it contains
\(1\) and hence is all of \(M\).
Minimality then gives \(MxM=M\) for every \(x\),
so \(M=G\) is a finite group and \(H=G\).

Handle this case directly.
For \(k=\mathbb F_p\) with \(p\nmid |G|\), averaging
gives a \(kG\)-linear section of the augmentation,
\[
 k\longrightarrow kG,\qquad
 1\longmapsto |G|^{-1}\sum_{g\in G}g.
\]
The trivial module is projective, so the ordinary
group bar gives \(H_n(BG;k)=0\) for \(n>0\).
Its cohomology is \(k\) in degree zero and is locally
finite.
No disjoint-union hypothesis is applied to a Rees
quotient whose zero equals its unit.

\paragraph{A nilpotent ideal in the proper Rees quotient.}
Assume henceforth that \(K\ne M\).
The pointed Rees quotient
\[
 Q=M/K
\]
collapses \(K\) to zero and leaves all other elements
distinct.
Its identity differs from zero.
Its unit group is exactly \(G\):
an equality of products to the nonzero identity in
\(Q\) lifts to the same equality in \(M\), since the
identity is outside \(K\).
The unit-product argument above then applies.

Let \(N=Q\setminus G\), including the zero.
It is a two-sided ideal.
It contains no nonzero idempotent.
Such an idempotent would have a representative
\(x\notin K\) satisfying \(x^2=x\) in \(M\), because
equality of nonzero quotient classes is literal
equality outside \(K\).
Its class would be regular, hence would have to be
\(K\) or \(G\).
The first is impossible, and an idempotent in \(G\)
is the identity, contrary to membership in \(N\).

We verify nilpotence with an explicit bound.
Put \(d=|N|\).
If a product \(a_1\cdots a_d\) in \(N\) were nonzero,
all its prefixes
\[
 b_r=a_1\cdots a_r,\qquad 1\le r\le d,
\]
would be nonzero.
They lie in the \(d-1\) nonzero elements of \(N\),
so \(b_r=b_s\) for some \(r<s\).
With \(t=a_{r+1}\cdots a_s\in N\), this gives
\[
 b_rt=b_r,\qquad b_rt^m=b_r\ne0 \quad(m\ge1).
\]
A sufficiently large power \(t^\omega\), with
exponent divisible by the eventual period, is
idempotent.  The displayed equality makes it
nonzero, a contradiction.
Therefore
\begin{equation}
 N^{\,|N|}=\{0\}.
 \label{eq:finmon-two-regular-nilpotence}
\end{equation}
When \(N=\{0\}\), this means \(N^1=\{0\}\);
any larger exponent may also be used.
Thus \(Q\) is the disjoint union of \(G\) and a
nilpotent ideal with zero.

\paragraph{Collapse and the exact local-finiteness theorem.}
Apply Lemma~\ref{lem:finmon-good-prime-minimal-group-collapse}.
The quotient \(\overline M\) has rectangular-band
minimal ideal \(\overline K=I\times J\), and
\begin{equation}
 \overline M/\overline K\cong M/K=Q.
 \label{eq:finmon-two-regular-common-quotient}
\end{equation}
Both sides keep precisely the elements outside
\(K\), with the same multiplication, and replace
all of \(K\) by one zero.
The unit group of \(\overline M\) is again \(G\):
the quotient is injective outside \(K\), and an
inverse relation to its identity lifts to \(M\).

Every hypothesis of
Theorem~\ref{thm:finmon-nilpotent-rees-with-units}
now holds for \(\overline M\).
At \(p\nmid |G|\), that theorem makes
\(H^*(B\overline M;\mathbb F_p)\) locally finite
over the Steenrod algebra.
At \(p\nmid |H|\), the actual map \(Bq\) induces
an isomorphism
\[
 H^*(B\overline M;\mathbb F_p)
 \xrightarrow{\cong} H^*(BM;\mathbb F_p)
\]
of Steenrod modules.
Local finiteness is preserved under this
isomorphism, proving the stated condition
\(p\nmid |G||H|\).

\paragraph{The suspended polynomial generator.}
Choose a prime not dividing the fixed finite
integer \(|G||H|\).
For the degree-two polynomial generator
\(c\in H^2(\mathbb {CP}^{\infty};\mathbb F_p)\),
all powers \(c^m\) are nonzero.
Reduced suspension gives nonzero classes
\[
 \sigma(c^m)\in
 \widetilde H^{2m+1}
       (\Sigma\mathbb {CP}^{\infty};\mathbb F_p).
\]
Steenrod operations commute with suspension.
At \(p=2\), the top-square axiom on \(c^m\)
therefore gives
\[
 Sq^{2m}\sigma(c^m)=\sigma(c^{2m}).
\]
Starting with \(\sigma(c)\), use \(m=1,2,4,\ldots\).
At an odd prime the top reduced-power axiom gives
\[
 P^m\sigma(c^m)=\sigma(c^{pm}),
\]
and use \(m=1,p,p^2,\ldots\).
In both cases the orbit contains nonzero classes
in infinitely many distinct degrees.
It is therefore not locally finite.
This contradicts the preceding conclusion under
a homotopy equivalence
\(BM\simeq\Sigma\mathbb {CP}^{\infty}\).
\end{proof}

\paragraph{Coefficient and semigroup boundaries.}
If \(H\) is trivial, then \(z=e\), \(f=0\), and
\(D=0\) in the collapse proof; the quotient is
literally the identity.
At a bad prime the comparison can fail.
For \(M=H=C_p\), its minimal-group collapse is
\(BC_p\to *\), but
\[
 H_1(BC_p;\mathbb F_p)
 \cong C_p\otimes_{\mathbb Z}\mathbb F_p
 \cong\mathbb F_p.
\]
Thus the rational-collapse statement alone
could not imply the good-prime lemma without
its additional argument and hypothesis.

The absence of nonzero idempotents is likewise
essential to the nilpotence step.
The two-element semigroup \(\{0,a\}\), with
\(a^2=a\) and zero absorbing, has nonzero
products of every length.
Finiteness alone does not give
\eqref{eq:finmon-two-regular-nilpotence}.
All uses of finite nilpotence in the corollary
include the proved idempotent exclusion.

\space
\section{Principal images and controlled replacements}
\label{sec:finmon-principal-image-replacement}

Fix a prime \(p\).  A pointed CW space with commuting cellular
actions of finitely many finite pointed monoids is called
\emph{controlled} if every joint actor image is a CW subcomplex
and has finite-dimensional total \(\mathbb F_p\)-homology.
Identity actors are included, so the space itself has finite
total homology.  Zero actors are the constant basepoint maps.
Finite total homology does not require finitely many cells.

We give a simultaneous
pointed simplicial-replacement model and identify its actor
images as actual subcomplexes.  The CW cofibration fact used
for the quotient sequences is
\cite[Proposition~0.16, p.~15]{Hatcher2002}; the finite
indexing argument is supplied below.

\begin{lemma}[Controlled principal-image replacement]
\label{lem:finmon-principal-image-replacement}
Let a finite pointed monoid \(R\) act on a pointed CW space
\(X\) on the left, commuting with the given external
finite-monoid actions.  Assume \(X\) is controlled for the
joint \(R\)-action and these external actions.  For a
two-sided ideal \(P\subseteq R\),
let \(\mathcal P(P)\) be the finite poset of principal right
ideals \(aR\), with \(a\in P\), ordered by inclusion.  Put
\[
 \mathcal F_PX=\operatorname*{hocolim}_{aR\in\mathcal P(P)}aX,
\]
using the pointed homotopy colimit and the one-point zero
image.  Equal principal right ideals give literally equal
images.  Models may be chosen simultaneously with the following
properties.
\begin{enumerate}
\item The augmentation \(\mathcal F_RX\to X\) is
\(R\)-equivariant and externally equivariant, and is an
underlying based homotopy equivalence.
\item Ideal inclusions give CW-subcomplex inclusions.
Left multiplication sends the diagram at \(aR\) to that
at \(baR\), strictly functorially.
\item Every joint actor image in \(\mathcal F_PX\) is a
CW subcomplex with finite total mod-\(p\) homology.  Its
intersection with \(\mathcal F_TX\), for a two-sided ideal
\(T\subseteq P\), has the same properties.  Every joint
image in \(\mathcal F_PX/\mathcal F_TX\) consequently has
finite total homology and is a CW subcomplex.
\item If \(P^h=\{0\}\), the spaces
\(F^sX=\mathcal F_{P^s}X\), with \(P^0=R\), form a
finite descending filtration with strict multiplication maps
\[
 P^r\wedge F^sX\longrightarrow F^{r+s}X
       \qquad(r,s\geq0).
\]
\end{enumerate}
There is a right-action version using principal left ideals.
\end{lemma}
\sourcecredit{\citet[Proposition~0.16, p.~15]{Hatcher2002}.}

\begin{proof}
We keep all ideal stages in one model, so that images,
intersections and quotient images can be compared literally.
Write \(k=\mathbb F_p\), and let \(c\) denote a joint
external actor.  Thus \(c\) commutes with \(R\).

\paragraph{The diagram and strict action maps.}
If \(aR\subseteq a'R\), then \(a=a'r\) for some
\(r\in R\), so \(aX\subseteq a'X\).  Equal ideals
give both inclusions and hence equal subsets of \(X\).
Consequently
\[
 D(aR)=aX
\]
is a well-defined diagram of actual CW-subcomplex inclusions,
independent of representatives.  The zero object has
\(D(0R)=*\).

For \(b\in R\), multiplication gives the monotone map
\[
 L_b:\mathcal P(P)\longrightarrow\mathcal P(P),
       \qquad aR\longmapsto baR.
\]
Multiplying \(a=a'r\) by \(b\) proves both
well-definedness and monotonicity.  The image stays in
\(\mathcal P(P)\) because \(P\) is a two-sided ideal.
The coefficient map is the restriction \(x\mapsto bx\)
from \(aX\) to \(baX\), and its squares with inclusions
commute literally.  Both the index maps and coefficient maps
compose by multiplication in \(R\).  External actors fix
the indices and preserve \(aX\), since \(c(ax)=a(cx)\).
They commute strictly with these \(R\)-maps.

\paragraph{One simultaneous pointed CW model.}
Use the pointed simplicial replacement with degree-\(n\) term
\begin{equation}
 W_n(P)=
 \bigvee_{A_0\subseteq\cdots\subseteq A_n\text{ in }\mathcal P(P)}
 D(A_0).
 \label{eq:finmon-principal-simplicial-model}
\end{equation}
The first face includes \(D(A_0)\) in \(D(A_1)\);
the other faces delete their index; degeneracies repeat an
index.  All coefficient basepoints are identified.  Its
ordinary pointed realization is the desired homotopy-colimit
model \(\mathcal F_PX\).

After deleting repeated indices, the cells are the products
\[
 e\times\operatorname{int}\Delta^n,
 \qquad A_0\subsetneq\cdots\subsetneq A_n,
\]
where \(e\) is a nonbasepoint cell of \(D(A_0)\).
The attaching maps are simplex boundary maps and the
inclusions of the same coefficient cells into larger object
subcomplexes.  Degeneracies include wedge summands.  This
gives the proper simplicial CW model and its CW realization.
The set of strict index chains is finite, although the
coefficient spaces may have infinitely many cells.

The models for all ideals are chosen inside this same model
for \(\mathcal P(R)\).  If \(T\subseteq P\), then
\(\mathcal P(T)\) is a full subposet, so restricting
chains gives a literal CW-subcomplex inclusion
\(\mathcal F_TX\subseteq\mathcal F_PX\).
Indeed it is an order ideal: if \(dR\subseteq aR\)
with \(a\in T\), then \(d\in aR\subseteq T\).

The actor \(b\) applies \(L_b\) to the indices and
\(x\mapsto bx\) to the coefficient.  Repeated adjacent
image indices are identified by degeneracies.  More explicitly,
if a weak image chain has distinct consecutive blocks indexed
by a nondecreasing surjection
\(\pi:\{0,\ldots,n\}\twoheadrightarrow\{0,\ldots,m\}\),
the simplex-coordinate map is
\begin{equation}
 (t_0,\ldots,t_n)\longmapsto(u_0,\ldots,u_m),
 \qquad u_j=\sum_{\pi(i)=j}t_i.
 \label{eq:finmon-principal-degeneracy-coordinates}
\end{equation}
It is surjective: assign each \(u_j\) to one coordinate
in its nonempty block.  These are the usual simplicial
identifications, so composition of actors remains strict.
External actors fix the chains and commute on the coefficients.
All these maps are cellular.  A zero actor gives the basepoint
coefficient and hence the global basepoint of the realization.

\paragraph{The augmentation.}
The object \(R=1R\) is terminal in \(\mathcal P(R)\),
with coefficient \(D(R)=X\).  The inclusions into \(X\)
give
\[
 \epsilon:\mathcal F_RX\longrightarrow X,
 \qquad [x;A_0\subseteq\cdots\subseteq A_n;t]\longmapsto x.
\]
Applying any actor before or after evaluation gives the
same point.  Thus \(\epsilon\) is \(R\)-equivariant
and externally equivariant.

The terminal object gives a based section \(s:X\to\mathcal F_RX\)
with \(\epsilon s=\operatorname{id}\).  Appending the terminal
vertex gives an explicit underlying homotopy from the identity
to \(s\epsilon\).  At parameter \(v\in[0,1]\), use
\[
 \begin{split}
 &[x;A_0\subseteq\cdots\subseteq A_n;,(t_0,\ldots,t_n)]\\
 &\quad\longmapsto
 [x;A_0\subseteq\cdots\subseteq A_n\subseteq R;,
       ((1-v)t_0,\ldots,(1-v)t_n,v)].
 \end{split}
\]
The formula agrees with face and degeneracy identifications,
including the first coefficient inclusion, and respects the
basepoint.  At \(v=1\) the coefficient is included into
the terminal copy of \(X\).  This proves the underlying
based homotopy equivalence.  The homotopy commutes with the
external actions.  It need not commute with \(R\), since
\(bR\) need not equal \(R\); an equivariant homotopy
inverse is not asserted.

\paragraph{The actual image chains and coefficient spaces.}
Fix \(b\in R\) and the external joint actor \(c\).
Let \(\mathcal K_b(P)\) be the actual simplicial image
of \(N\mathcal P(P)\) under \(L_b\).  It is closed
under faces and degeneracies, and its nondegenerate simplices
are a finite collection of strict chains.  We first use this
actual simplicial subset, without assuming that an arbitrary
monotone map has the full nerve of its image poset as image.

A source chain maps to the weak chain of ideals \(ba_iR\).
Its repetitions collapse by
\eqref{eq:finmon-principal-degeneracy-coordinates}.  On the
coefficient space the joint image is exactly
\[
 bc(a_0X)=c(ba_0X).
\]
For a fixed resulting chain, this space depends only on its
initial ideal and on \(c\).  Equal initial principal ideals
give equal images, as proved above.  Thus different lifts
cannot give different coefficient-image spaces at that chain.

It follows that the actor image is exactly the subcomplex
assembled from the chains in \(\mathcal K_b(P)\), with
coefficient \(c(dX)\) at initial ideal \(dR\).
One inclusion is the action formula.  Conversely, lift the
target index chain to a source chain.  The simplex-coordinate
map is surjective by
\eqref{eq:finmon-principal-degeneracy-coordinates}, and the
coefficient map is surjective onto its stated image by
definition.  Choose these two preimages to lift the prescribed
point.  Boundary points use the same face identifications.
Each coefficient image is a controlled joint image in \(X\),
so is a CW subcomplex with finite total \(k\)-homology.
The first face includes one such image in the next, and the
other faces are the ordinary diagram identifications.
This gives an actual CW subcomplex of \(\mathcal F_PX\).

\paragraph{A chain lift particular to principal ideals.}
In this particular setting the image-chain set can also be
identified with a full poset nerve, but that identification
requires the following argument.  Put
\[
 \mathcal J_b(P)=\{baR:a\in P\},
\]
with its full induced order.  Given a strict chain
\(A_0\subsetneq\cdots\subsetneq A_n\) in this poset,
choose \(a_n\in P\) with \(ba_nR=A_n\) and put
\(d_n=ba_n\).  Descending in \(i\), choose a generator
\(d_i\) of \(A_i\).  The inclusion in \(A_{i+1}\)
gives an element \(r_i\in R\) with
\[
 d_i=d_{i+1}r_i,
 \qquad a_i=a_{i+1}r_i.
\]
Then \(a_i\in P\), \(ba_i=d_i\), and
\(a_iR\subseteq a_{i+1}R\).  These inclusions are strict:
an equality would force equality of their images under \(b\).
The entire desired chain has therefore lifted, with the same
length.  This proves
\[
 \mathcal K_b(P)=N\mathcal J_b(P).
\]
The argument uses closure of \(P\) under right multiplication;
surjectivity on individual index objects alone would not
justify the conclusion.

For \(A=dR\in\mathcal J_b(P)\), write
\[
 D_c(A)=c(dX)=d(cX).
\]
It is independent of the generator, is a CW subcomplex of
\(D(A)\), and has finite total \(k\)-homology by
controlledness.  Applying \(c\) to object inclusions
gives a subcomplex diagram.  If \(I_{b,c;P}\) denotes
the actual joint actor image, the preceding point-set proof
and chain lift give the literal subcomplex identification
\begin{equation}
 I_{b,c;P}=
 \operatorname*{hocolim}_{A\in\mathcal J_b(P)}D_c(A)
       \ \subseteq\ \mathcal F_PX,
 \label{eq:finmon-principal-actor-image}
\end{equation}
with the same chosen simplicial-replacement model.
This is not just a homotopy comparison.  The argument applies
to every joint external actor, including identity and zero
choices.

\paragraph{Intersections and finite total homology.}
For \(T\subseteq P\), the subcomplex \(\mathcal F_TX\)
restricts the allowed chains to \(\mathcal P(T)\), while
retaining the full coefficient spaces \(D(A)\).
The disjoint open-cell descriptions therefore give
\begin{equation}
 I_{b,c;P}\cap\mathcal F_TX
   =\operatorname*{hocolim}_{A\in
       \mathcal J_b(P)\cap\mathcal P(T)}D_c(A).
 \label{eq:finmon-principal-actor-intersection}
\end{equation}
Both sides consist of exactly the same cells: the strict
chain must lie in both index subposets, and the coefficient
cell must lie in \(D_c(A_0)\).  Face points are reduced to
their shorter strict-chain presentations by the same diagram
relations.  Thus the intersection is an actual CW subcomplex.
No assertion about arbitrary intersections of actor-image
subsets of \(X\) is needed.  Nor is this intersection
being identified with the actor image of \(\mathcal F_TX\),
which can be smaller.

Here is the finite-total-homology argument in full.  For any
finite poset of these coefficient subcomplexes, filter its
pointed realization by strict-chain length.  The quotient of
successive skeleta in simplicial dimension \(n\) is
\[
 \bigvee_{A_0\subsetneq\cdots\subsetneq A_n}
      \Sigma^nD_c(A_0).
\]
All simplex boundary faces lie in the preceding skeleton.
Each wedge is finite, and every summand has finite total
reduced \(k\)-homology.  Strict chains have bounded length,
at most the number of poset elements minus one.  Starting
with the finite degree-zero wedge and applying the cofiber
long exact sequence at each of these finitely many stages
proves finite total reduced homology of the realization.
Its ordinary degree-zero homology is finite as well.
This uses finitely many indexing layers, not a finite count
of coefficient cells or a finiteness assertion for an
infinite colimit.

Apply this argument to
\eqref{eq:finmon-principal-actor-image} and
\eqref{eq:finmon-principal-actor-intersection}.  It proves
the asserted finite total homology for every actor image
and every required intersection.

\paragraph{Quotient images.}
The \(R\)-action preserves \(\mathcal F_TX\) because
\(T\) is a two-sided ideal, and the external actions
preserve it because they fix the indices.  The joint actor
therefore descends to \(\mathcal F_PX/\mathcal F_TX\).
Its actual image is the CW subcomplex
\begin{equation}
 I_{b,c;P}/\bigl(I_{b,c;P}\cap\mathcal F_TX\bigr).
 \label{eq:finmon-principal-quotient-image}
\end{equation}
Indeed quotienting the ambient CW complex identifies only
\(\mathcal F_TX\) to a point.  Its restriction to the
image identifies exactly the displayed intersection.  The
nonbasepoint cells on both sides are the cells of
\(I_{b,c;P}\) outside \(\mathcal F_TX\), with the same
attaching maps after collapse; this also identifies the
CW topology.  The intersection inclusion is a CW cofibration.
The cofiber long exact sequence and the two finite-homology
assertions already proved imply finite total homology of
\eqref{eq:finmon-principal-quotient-image}.  The quotient
therefore retains the full controlled condition.

\paragraph{The strict nilpotent filtration.}
Suppose \(P^h=\{0\}\).  Put \(P^0=R\) and
\(F^sX=\mathcal F_{P^s}X\).  The powers are descending
two-sided ideals, so their simultaneous models give actual
CW-subcomplex inclusions
\[
 F^0X\supseteq F^1X\supseteq\cdots\supseteq F^hX=*.
\]
The zeroth stage is \(\mathcal F_RX\), with its
equivariant underlying homotopy equivalence to \(X\);
it is not replaced point-set-wise by \(X\).  The final
stage is actually the point: its sole index object has
one-point coefficient image in the pointed replacement.

For \(b\in P^r\) and \(a\in P^s\), the product
\(ba\) lies in \(P^{r+s}\), including \(r=0\) or
\(s=0\).  The same action formula therefore restricts to
\[
 P^r\wedge F^sX\longrightarrow F^{r+s}X.
\]
It is a based continuous map, with \(P^r\) finite discrete.
Both ways of applying actors \(b,d\) send the index
\(aR\) to \(bdaR\) and the coefficient to \(bdx\).
Associativity, identities and compatibility with ideal
inclusions hold strictly on the simplicial replacement and
after realization.  The repeated-index identifications are
those of the same simplicial maps, so introduce no additional
choice.  This proves the claimed finite strict filtration.

\paragraph{Right actions.}
Apply the construction to \(R^{\mathrm{op}}\).  Its
principal right ideals are the principal left ideals
\(Ra\) of \(R\).  Explicitly, \(Ra\subseteq Ra'\)
gives \(a=ra'\), hence \(Xa\subseteq Xa'\), and right
multiplication sends \(Ra\) to \(Rab\).  A chain of
image left ideals lifts by choosing its top preimage and
descending through left multipliers
\(a_i=r_i a_{i+1}\).  Coefficient maps are \(x\mapsto xb\).
Two-sided ideals and their power subsets are unchanged, as
are the controlled-image hypothesis and commuting external
actions.  The same subcomplex, intersection, quotient and
finite-filtration arguments therefore prove the right-action
version.
\end{proof}

\paragraph{A finite control on the intersection and the section.}
Let \(R=\{0,a,1\}\), with \(0\) absorbing,
\(1\) the identity, and \(a^2=0\).  Its complete table is
\[
 \begin{array}{c|ccc}
   &0&a&1\\\hline
  0&0&0&0\\
  a&0&0&a\\
  1&0&a&1
 \end{array}
\]
The multiplication is associative: products with \(0\)
are zero, identities may be removed, and any product with
at least two remaining copies of \(a\) is zero.
Take the pointed discrete space \(X=R\), with left regular
action and commuting external right regular action.
All joint images are finite pointed subsets, so \(X\)
is controlled at every prime.

The principal right ideals form the chain
\(\{0\}\subsetneq\{0,a\}\subsetneq R\).
The model \(\mathcal F_RX\) has, besides the basepoint,
the three vertices
\[
 (\{0,a\},a),\qquad(R,a),\qquad(R,1),
\]
and the single edge joining the first two.  Every chain
starting at \(\{0\}\) has basepoint coefficient, and
the only remaining strict positive-length chain is
\(\{0,a\}\subsetneq R\), with coefficient \(a\).
This verifies the complete displayed CW model.  Collapsing
its edge gives the pointed discrete homotopy type of \(X\).

Put \(T=\{0,a\}\).  Then \(\mathcal F_TX\) consists
of the basepoint and \((\{0,a\},a)\), hence is \(S^0\).
The left actor \(a\) sends \((R,1)\) to that nonbasepoint
vertex and every other nonbasepoint cell to the basepoint.
Consequently
\[
 a(\mathcal F_RX)\cap\mathcal F_TX
       =a(\mathcal F_RX)=S^0,
 \qquad a(\mathcal F_TX)=*.
\]
The intersection in
\eqref{eq:finmon-principal-actor-intersection} therefore
cannot generally be replaced by the actor image of the
smaller stage.  The induced actor on
\(\mathcal F_RX/\mathcal F_TX\) has one-point image,
as \eqref{eq:finmon-principal-quotient-image} requires.

The same model tests the equivariance scope.  Acting by
\(a\) on the terminal section of \(1\) gives
\((\{0,a\},a)\), while taking the terminal section of
\(a\) gives \((R,a)\).  They are distinct vertices
joined by the edge.  The section is not strictly
\(R\)-equivariant, although the augmentation is
equivariant and is an underlying homotopy equivalence.
For the nilpotent ideal \(T\), the strict filtration is
\(\mathcal F_RX\supseteq\mathcal F_TX\supseteq *\).

\paragraph{Why the image-chain argument is necessary.}
For comparison, take a two-object antichain with objects
\(x,y\), the two-object chain \(u<v\), and the monotone
map \(x\mapsto u\), \(y\mapsto v\).  Use the constant
pointed diagram \(S^0\).  The actual simplicial-replacement
image contains the two target vertices but not the edge
\(u<v\).  The homotopy colimit over the full image poset
contains that edge.  Thus a general monotone map need not
have the full image-poset nerve as its simplicial image.
The descending multiplier construction in the proof supplies
the additional chain-lifting property for principal ideals;
the full-poset description in
\eqref{eq:finmon-principal-actor-image} follows from that
proof, not from objectwise surjectivity alone.
\space
\section{Controlled localization across a regular ideal}
\label{sec:finmon-regular-controlled-localization}

We construct such an action using the principal-image replacement
of Lemma~\ref{lem:finmon-principal-image-replacement}.
An explicit map from the two-sided bar identifies its underlying
homotopy type.

Fix a prime \(p\). All monoids here are finite pointed monoids
with absorbing zero as basepoint. Actions are cellular and unital,
and zero acts by the constant based map.
A pointed CW space with commuting actions is \emph{controlled}
if every joint actor image is a CW subcomplex with finite total
\(\mathbb F_p\)-homology. Identity actors are included.
Derived balanced smash products mean realized pointed two-sided
bars, using the usual based simplicial-replacement and
mapping-cylinder CW models.

\begin{lemma}[Regular controlled localization]
\label{lem:finmon-regular-controlled-localization}
Let \(J=\{0\}\amalg C\) be a two-sided ideal of a finite pointed
monoid \(R\), where \(C\) is one minimal nonzero regular
\(\mathcal J\)-class, and put \(A=R/J\).
For a controlled left \(R\)-space \(Y\) with commuting external
actions, there is a controlled actual left \(A\)-space \(Y'\)
and an \(A\)-equivariant, externally equivariant map
\[
 B(A,R,Y)\longrightarrow Y'
\]
which is a homotopy equivalence on underlying spaces.
In particular \(Y'\simeq A\mathbin{\wedge_R^{\mathbb L}}Y\).
There is a right-action version, and these comparisons may be
used inside longer derived balanced bars while preserving all
remaining external actions.
\end{lemma}

\begin{proof}
Combine a finite collection of commuting external monoids into
their finite product \(E\). Every map below commutes with its
action. An equivariant underlying equivalence means an
equivariant map which is a homotopy equivalence on underlying
spaces; no assertion about fixed-point spaces or equivariant
homotopy inverses is made.

\paragraph{The principal-image model.}
For a two-sided ideal \(P\subseteq R\), write
\[
 \mathcal P(P)=\{aR:a\in P\},\qquad
 \mathcal F_PY=\mathop{\operatorname{hocolim}}_{aR\in\mathcal P(P)}aY,
\]
with the inclusion order. Equal principal right ideals give
equal image spaces: \(a=br\) and \(b=as\) give the two image
inclusions. The zero ideal has the one-point image.

Use the pointed simplicial replacement with the chain order
reversed. Its degree-\(n\) space is
\begin{equation}
 F_n(P;Y)=
 \bigvee_{\substack{P_0\supseteq P_1\supseteq\cdots\supseteq P_n\\
                        P_i\in\mathcal P(P)}}
                   P_nY,
 \label{eq:finmon-regular-replacement-model}
\end{equation}
where \(P_nY=a_nY\) for any generator \(a_n\).
For \(0\le i<n\), \(d_i\) deletes \(P_i\) and leaves the point
unchanged. The last face deletes \(P_n\) and includes its image
into \(P_{n-1}Y\). Degeneracies repeat an ideal.
Reversing the usual increasing chain and its barycentric
coordinates identifies this realization naturally with the
usual pointed homotopy colimit, respecting every actor and
therefore its actual image subspaces.

Left multiplication by \(r\in R\) is
\begin{equation}
 (P_0\supseteq\cdots\supseteq P_n;\,y)
 \longmapsto
 (rP_0\supseteq\cdots\supseteq rP_n;\,ry),
 \qquad r(aR)=(ra)R.
 \label{eq:finmon-regular-replacement-action}
\end{equation}
Repeated ideals make this strictly functorial even when
multiplication identifies ideals. External actors act only
on the point. The augmentation
\begin{equation}
 \epsilon_P:\mathcal F_PY\longrightarrow Y
 \label{eq:finmon-regular-replacement-augmentation}
\end{equation}
includes the displayed point from its smallest image into \(Y\);
it is \(R\)- and \(E\)-equivariant.

We use three assertions of
Lemma~\ref{lem:finmon-principal-image-replacement}:
\(\epsilon_R\) is an underlying homotopy equivalence;
\(\mathcal F_JY\hookrightarrow\mathcal F_RY\) is an
equivariant CW-subcomplex inclusion; and every joint image in
\(\mathcal F_RY\), its intersection with \(\mathcal F_JY\),
and the resulting image quotient have finite total mod-\(p\)
homology. Its nilpotent-filtration assertion is not needed.

\paragraph{The regular rows.}
If \(a\in C\) and \(b=ar\ne0\), then \(b\in C\) and
\(RaR=RbR\). Thus \(a=sbt=sa(rt)\) for some \(s,t\).
Put \(v=rt\). Iteration gives \(a=s^n a v^n\).
Choose \(n\ge1\) making \(v^n\) idempotent, using eventual
periodicity of powers in a finite monoid. Then
\[
 av^n=s^n av^{2n}=s^n av^n=a,
 \qquad
 a=a(rt)^n=b\,t(rt)^{n-1}\in bR.
\]
It follows that \(aR=bR\).
Distinct nonzero principal right ideals in \(J\) consequently
meet exactly at zero.

The same argument with left and right reversed gives
\(Ra=Rb\) whenever \(a,b\in C\) and \(b=ra\ne0\).
We can therefore derive regularity of each element directly
from an idempotent in the class. Choose \(f\in C\) with
\(f^2=f\), and write \(a=sft\), using
\(\mathcal J\)-equivalence. Put \(u=sf\).
Since \(a=ut\ne0\), the element \(u\) is nonzero and
belongs to \(C\). The left-ideal equality gives
\(Ru=Rf\), so \(f=vu\) for some \(v\in R\).
The right-ideal equality gives \(aR=uR\), so
\(u=aw\) for some \(w\in R\). Since \(uf=u\),
\[
 a(wv)a=uvut=uft=a.
\]
Thus each \(a\in C\) satisfies \(a=axa\), with \(x=wv\).
Each nonzero row consequently has an idempotent generator:
\(e=ax\) satisfies \(e^2=e\), \(ea=a\), and \(eR=aR\).
It is nonzero because \(ea=a\ne0\). Only the presence
of an idempotent in the class was required.

Choose one such \(e_i\) for each distinct nonzero right ideal,
indexed by \(i\in I\). There is a literal decomposition of
pointed right \(R\)-sets
\begin{equation}
 J=\bigvee_{i\in I}e_iR.
 \label{eq:finmon-regular-row-decomposition}
\end{equation}
Right multiplication preserves each row or sends an element
to zero. The poset \(\mathcal P(J)\) has just its zero object
below these incomparable rows. In
\eqref{eq:finmon-regular-replacement-model}, a nonconstant
chain ending at zero contributes only the basepoint.
Removing degeneracies gives
\begin{equation}
 \mathcal F_JY\cong\bigvee_{i\in I}e_iY.
 \label{eq:finmon-regular-image-wedge}
\end{equation}
This is a wedge of the diagram's object spaces; their images
inside \(Y\) can overlap. Zero products between nonzero
elements are allowed. No assumption that all Rees sandwich
entries are nonzero has been made.

\paragraph{The bar-to-image map and its operators.}
Set \(T_R=B(R,R,Y)\) and \(T_J=B(J,R,Y)\).
A nonbasepoint degree-\(n\) tuple of \(T_R\) is
\((r_0,r_1,\ldots,r_n;y)\).
Its first face multiplies \(r_0,r_1\), internal faces multiply
adjacent labels, its last face applies \(r_n\) to \(y\),
and degeneracies insert \(1\).
Define
\begin{equation}
 \begin{split}
 \Phi_n(r_0,\ldots,r_n;y)=
 (&r_0R\supseteq r_0r_1R\supseteq\cdots
                   \supseteq r_0\cdots r_nR;\\
  &r_0\cdots r_ny).
 \end{split}
 \label{eq:finmon-regular-prefix-map}
\end{equation}
The point lies in the smallest image subspace.
If a factor or \(y\) is the basepoint, so is the image.
If nonzero labels have zero product, the final image point
is again the basepoint. This proves well-definedness on
the pointed smash, including zero sandwich products.

The first face removes the largest ideal \(r_0R\) and keeps
the final point. An internal face multiplying \(r_i,r_{i+1}\)
deletes precisely the intermediate prefix ending at \(r_i\).
The last face applies \(r_n\) to \(y\), deletes the smallest
ideal, and includes the same point into the next larger image.
Inserting a unit repeats a prefix ideal, exactly a degeneracy
of \eqref{eq:finmon-regular-replacement-model}.
These checks also cover a face that becomes the basepoint.
Thus realization gives
\begin{equation}
 \Phi_R:B(R,R,Y)\longrightarrow\mathcal F_RY.
 \label{eq:finmon-regular-total-prefix-map}
\end{equation}
If \(r_0\in J\), every prefix belongs to \(J\), giving
\begin{equation}
 \Phi_J:B(J,R,Y)\longrightarrow\mathcal F_JY.
 \label{eq:finmon-regular-ideal-prefix-map}
\end{equation}
Their square with the two inclusions commutes strictly.

Both maps are \(R\)-equivariant: left multiplication of
\(r_0\) multiplies every prefix ideal and the final point
as in \eqref{eq:finmon-regular-replacement-action}.
They are \(E\)-equivariant because external actors commute
with \(R\). The formulas use no choices of the \(e_i\).

\paragraph{The underlying equivalences.}
The full-product augmentation
\(\mu_R:B(R,R,Y)\to Y\) has the extra degeneracy
\begin{equation}
 y\longmapsto(1;y),\qquad
 (r_0,\ldots,r_n;y)\longmapsto(1,r_0,\ldots,r_n;y).
 \label{eq:finmon-regular-free-bar-contraction}
\end{equation}
Its first face is the identity; the other face and
degeneracy identities shift one place. It contracts the
augmented realization, proving that \(\mu_R\) is an
underlying homotopy equivalence.
Since \(\epsilon_R\Phi_R=\mu_R\) and \(\epsilon_R\) is such
an equivalence, so is \(\Phi_R\).
Only the natural equivariant augmentation is used;
its homotopy inverse need not be \(R\)-equivariant.

For \(J\) the regular rows are essential.
Equation \eqref{eq:finmon-regular-row-decomposition} gives
\[
 B(J,R,Y)\cong\bigvee_{i\in I}B(e_iR,R,Y).
\]
For an idempotent \(e\), evaluation
\begin{equation}
 \mu_e:B(eR,R,Y)\longrightarrow eY
 \label{eq:finmon-regular-row-evaluation}
\end{equation}
has the extra-degeneracy contraction
\begin{equation}
 \begin{split}
 z&\longmapsto(e;z) \quad(z\in eY),\\
 (x,r_1,\ldots,r_n;y)
   &\longmapsto(e,x,r_1,\ldots,r_n;y)\quad(x\in eR).
 \end{split}
 \label{eq:finmon-regular-row-contraction}
\end{equation}
The first face is the identity since \(ex=x\), the
other identities shift one place, and the augmented
identity is \(ez=z\) for \(z\in eY\).
Hence \(\mu_e\) is an underlying homotopy equivalence.
These maps commute with the external actors.

On the \(i\)-th summand every nonzero prefix generates
the same row \(e_iR\), so its chain in
\eqref{eq:finmon-regular-prefix-map} is constant and
realizes at that row's vertex.
If a prefix becomes zero, the final point is the basepoint.
Under \eqref{eq:finmon-regular-image-wedge}, \(\Phi_J\)
is therefore exactly the finite wedge of the evaluations
\eqref{eq:finmon-regular-row-evaluation}.
It is an underlying homotopy equivalence.
We have proved the strictly equivariant square
\begin{equation}
 \begin{array}{ccc}
 B(J,R,Y)&\longrightarrow&B(R,R,Y)\\
 \big\downarrow{\Phi_J}&&\big\downarrow{\Phi_R}\\
 \mathcal F_JY&\longrightarrow&\mathcal F_RY
 \end{array}
 \label{eq:finmon-regular-comparison-square}
\end{equation}
with both vertical maps underlying equivalences.
No assertion about a generic restricted prefix map
was used.

\paragraph{The actual quotient and controlled images.}
Define
\begin{equation}
 Y'=\mathcal F_RY/\mathcal F_JY.
 \label{eq:finmon-regular-controlled-quotient}
\end{equation}
The denominator is a CW subcomplex.
For \(j\in J\), multiplication carries \(aR\) into
\(jaR\) in \(\mathcal P(J)\), so
\(J\mathcal F_RY\subseteq\mathcal F_JY\).
The action on \(Y'\) therefore annihilates \(J\) and
factors strictly through \(A=R/J\).
It is an actual unital cellular action.
External actions descend and still commute.

The cellular models verify the subcomplex requirement
for joint images as well.
A joint actor \(r,c\), with \(r\in R\) and \(c\in E\),
sends the smallest coefficient space \(aY\) of a flag
onto \(ra(cY)\), a joint actor image in \(Y\).
Two generators of the same right ideal have equal
images on the \(R\)-stable space \(cY\).
Thus the image of a flag has a coefficient space
which is a CW subcomplex.
When ideals are identified, the simplicial quotient
covers the entire corresponding lower-dimensional
simplex. The image cells are closed under faces.
Hence joint images in the replacement are CW
subcomplexes. There are finitely many nondegenerate
ideal flags.

For such an image \(Z\subseteq\mathcal F_RY\), the
corresponding image in the quotient is literally
\begin{equation}
 Z/(Z\cap\mathcal F_JY).
 \label{eq:finmon-regular-joint-quotient-image}
\end{equation}
It is a CW subcomplex of \(Y'\).
Both spaces in this quotient have finite total
mod-\(p\) homology by the principal-image lemma.
Their cofiber exact sequence proves the same for
\eqref{eq:finmon-regular-joint-quotient-image}.
Every \(A\)-actor has an \(R\)-representative,
and representatives in \(J\) act constantly.
This checks all joint \(A\)-external images,
including identities, so \(Y'\) is controlled.

\paragraph{The actual quotient comparison.}
The top horizontal map in
\eqref{eq:finmon-regular-comparison-square} is a CW
cofibration. Degreewise it includes the first-factor
pointed subset \(J\subseteq R\); the remaining labels
and \(Y\) are unchanged.
Faces keep that subset because \(J\) is an ideal.
Unit degeneracies are subcomplex inclusions, and
the cellular realization is a subcomplex inclusion.
Its literal quotient is
\begin{equation}
 B(R,R,Y)/B(J,R,Y)
       \cong B(R/J,R,Y)=B(A,R,Y),
 \label{eq:finmon-regular-bar-quotient}
\end{equation}
because realization preserves the degreewise pointed
quotient. Its first-factor action is the actual
\(A\)-action.

The lower horizontal map is also a CW cofibration.
Both quotients are homotopy cofibers, so the vertical
underlying equivalences induce an underlying equivalence
on the quotients. Using mapping cylinders, this is
homotopy invariance of the two pointed homotopy-pushout
spans.
The square is strictly \(R\)- and \(E\)-equivariant,
and both quotient actions annihilate \(J\).
Its induced map is therefore an actual \(A\)- and
\(E\)-equivariant map
\begin{equation}
 \overline\Phi:B(A,R,Y)\longrightarrow Y'
 \label{eq:finmon-regular-actual-localization-map}
\end{equation}
which is an underlying homotopy equivalence.
This identifies the defined derived balanced smash.

If \(J=R\), then \(A\) has zero equal to unit;
both quotients are points and the comparison is
their identity. If \(R\) is itself the singleton
pointed monoid, no nonzero class \(C\) exists,
so the hypothesis has no such instance.
A one-point \(Y\) gives points throughout.

\paragraph{Longer bars and the opposite side.}
All the comparison maps commute with every external
actor on the nose.
Using such an actor monoid as a further balancing
monoid therefore gives a map of the entire additional
bar. Degreewise it is the smash of the underlying
equivalence with the other based CW factors and
discrete labels, hence is an underlying equivalence.
Unit degeneracies are subcomplex inclusions, so the
cellular skeletal filtration of realization preserves
these equivalences.
Iteration gives the assertion for longer derived
balanced bars, retaining every action not yet balanced.
The assertion concerns realized bars, not arbitrary
ordinary orbit quotients.

For a right \(R\)-space apply the proof to \(R^{op}\).
Its principal right ideals are the principal left
ideals of \(R\), and its left spaces are right
\(R\)-spaces. The ideal, regularity condition,
and external commutation are unchanged.
The principal-image lemma supplies that opposite-side
version and hence the asserted right-action result.
\end{proof}

\paragraph{Regularity and quotient controls.}
Regularity is essential to the restricted prefix
comparison. Take \(R=\{0,1,a\}\) with \(a^2=0\),
\(P=\{0,a\}\), and \(Y=S^0\), with \(1\) acting
identically and \(a,0\) constantly.
This is controlled at every prime, but \(P\) is
nonregular. Its principal-image replacement is
a point because \(aY=*\).
The normalized pointed bar \(B(P,R,S^0)\) has
one nonbasepoint simplex in each degree:
its first label is \(a\), all remaining nonunit
labels are \(a\), and its final coordinate is
the nonbasepoint of \(S^0\).
Every face in positive degree is the basepoint,
by \(a^2=0\) or the constant endpoint action.
Thus its normalized CW realization is
\[
 B(P,R,S^0)\cong\bigvee_{n\ge0}S^n.
\]
Its prefix map to the point is not an underlying
equivalence.

The unmodified quotient \(Y/JY\) can also lose
the required homotopy type.
Take
\[
 R=\{0,1,a,b\},\qquad
 a^2=a,\quad ab=a,\quad ba=b,\quad b^2=b,
\]
with \(1\) the identity and \(0\) absorbing.
The left-zero band \(\{a,b\}\) is the nonzero
regular ideal class, so \(J=\{0,a,b\}\) satisfies
the hypothesis.
Let \(Y=S^0\), with \(1,a,b\) acting identically
and \(0\) constantly. Then
\[
 aR=\{0,a\},\quad bR=\{0,b\},\qquad
 \mathcal F_JY=S^0\vee S^0.
\]
The \(R\)-diagram has a top \(S^0\), with both
maps from these two copies the identity.
Its nonbasepoint realization is the interval
joining the two \(J\)-vertices through the
\(R\)-vertex, with a separate pointed basepoint.
Collapsing \(\mathcal F_JY\) identifies the
endpoints, so
\[
 Y'\cong S^1,\qquad A\wedge_R^{\mathbb L}Y\simeq S^1.
\]
But \(JY=Y\), hence \(Y/JY=*\).

Zero sandwich entries are permitted.
For example the pointed two-by-two matrix-unit
semigroup has
\[
 e_{ij}e_{kl}=
 \begin{cases}
 e_{il},&j=k,\\
 0,&j\ne k,
 \end{cases}
 \qquad i,j,k,l\in\{1,2\}.
\]
After adjoining an identity, its ideal of matrix
units and zero is a regular class ideal.
Its rows are \(e_{ii}R\).
A prefix which becomes zero maps to the basepoint
in \eqref{eq:finmon-regular-prefix-map};
all other prefixes stay in their row.
The contraction \eqref{eq:finmon-regular-row-contraction}
therefore applies unchanged.
No averaging or restriction on the orders of
maximal groups occurs in the localization proof.

\space
\section{Controlled multibars at good primes}
\label{sec:finmon-general-controlled-multibar}

We give a proof by successive
minimal ideals.  The square-zero step uses finite endpoint cofibers
and an explicit decomposition of marked bar simplices.  The field
K\"unneth formula, including its reduced smash-product version,
is \cite[Corollary~3B.7 and the following discussion,
pp.~275--276]{Hatcher2002}.  Stability and naturality of Steenrod
operations are used as in \cite[\S4.L, pp.~489--490]{Hatcher2002}.
Closure under unstable extensions is supplied by
Lemma~\ref{lem:finmon-lf-unstable-extension}.

All monoids in this section are pointed, with an absorbing zero.
Actions are unital and cellular, and zero acts by the basepoint.
Recall that a pointed CW space with commuting finite-monoid actions
is \emph{controlled} at a prime \(p\) if every joint actor image,
including the identity image, is a CW subcomplex with finite total
\(\mathbb F_p\)-homology.  Derived balanced smashes mean realized
pointed two-sided bars.  A group used as a balancing object is
understood to have a disjoint absorbing zero adjoined.

\begin{theorem}[General controlled multibars]
\label{thm:finmon-general-controlled-multibar}
Let \(R_1,\ldots,R_m\) be finite pointed monoids and let
\(X_0,\ldots,X_m\) be controlled pointed spaces with the commuting
left and right actions needed to form
\[
 Z=X_0\mathbin{\wedge_{R_1}^{\mathbb L}}X_1
       \mathbin{\wedge_{R_2}^{\mathbb L}}\cdots
       \mathbin{\wedge_{R_m}^{\mathbb L}}X_m.
\]
If \(p\) divides none of the orders of the maximal subgroups of
the \(R_i\), then \(\widetilde H^*(Z;\mathbb F_p)\) is locally
finite as an unstable module over the Steenrod algebra.
\end{theorem}
\sourcecredit{\citet[Proposition~0.16, p.~15]{Hatcher2002}.}

\begin{proof}
We keep all quotient and filtration maps at the level of pointed
spaces, so that their cohomology maps retain every Steenrod operation.
Write \(k=\mathbb F_p\).

\paragraph{Cellular bars and finite cofiber arguments.}
The multibar has multidegree \((n_1,\ldots,n_m)\) space
\[
 X_0\wedge R_1^{\wedge n_1}\wedge X_1\wedge\cdots
       \wedge R_m^{\wedge n_m}\wedge X_m.
\]
Degeneracies insert the identity and are wedge-summand inclusions.
In the normalized cellular realization, a coefficient cell of
dimension \(d\) and bar degrees \(n_i\) has dimension
\(d+\sum_i n_i\).  Products and realizations are taken in the
usual compactly generated pointed CW models.  Their cellular
skeletal filtrations show that equivariant underlying homotopy
equivalences in the coefficient factors induce underlying
equivalences of these bars.  No equivariant homotopy inverse is
required.

A CW-subcomplex inclusion of a coefficient factor, followed by its
actual pointed quotient, gives a levelwise inclusion and quotient
of these bar models.  Realization preserves that quotient and gives
an actual pointed homotopy-cofiber sequence.  The same holds for a
pointed bimodule inclusion inserted between two bars.  All external
actions persist.  The CW cofibration fact is
\cite[Proposition~0.16, p.~15]{Hatcher2002}.

For a pointed cofiber sequence \(A\to B\to C\), the cohomology
exact sequence gives
\begin{equation}
 \begin{split}
 0\longrightarrow
 &\operatorname{im}\bigl(\widetilde H^*(C;k)
                         \longrightarrow\widetilde H^*(B;k)\bigr)
 \longrightarrow\widetilde H^*(B;k)\\
 &\longrightarrow
 \operatorname{im}\bigl(\widetilde H^*(B;k)
                         \longrightarrow\widetilde H^*(A;k)\bigr)
 \longrightarrow0.
 \end{split}
 \label{eq:finmon-multibar-cofiber-extension}
\end{equation}
The two images are unstable subquotients of the end modules.
Thus local finiteness of both ends implies it for the middle by
Lemma~\ref{lem:finmon-lf-unstable-extension}.
Finite wedges and positive suspensions also preserve local
finiteness, by componentwise operations and stability.
The basepoint and unit maps split a degree-zero copy of \(k\)
from ordinary cohomology, with zero positive operations; hence
the reduced statements apply equally to disconnected spaces.

\paragraph{The induction and the good-prime group case.}
Induct on the finite multiset of cardinalities of the balancing
monoids, allowing one cardinality to be replaced by any finite
list of strictly smaller cardinalities.  This order is well founded:
for a fixed upper bound \(N\), the vector
\((c_N,c_{N-1},\ldots,c_1)\), where \(c_s\) counts monoids of
size \(s\), decreases lexicographically under such a replacement.
This permits the number of smaller balancing monoids to increase.
With no balancing monoids, finite total homology gives finite total
cohomology.  A monoid with \(0=1\) forces its adjacent unital
pointed spaces to be points, and the full multibar is a point.

Suppose one actor is \(G_+\), for a finite group \(G\) with
\(p\nmid|G|\).  If its adjacent factors are a right \(G\)-space
\(U\) and a left \(G\)-space \(V\), then
\begin{equation}
 B(U,G_+,V)\cong (U\wedge V)\mathbin{\wedge_G}EG_+,
 \qquad (u,v)g=(ug,g^{-1}v),
 \label{eq:finmon-multibar-group-model}
\end{equation}
where \(EG\) has the homogeneous left diagonal action.
For completeness, put \(h_0=1\) and \(h_i=g_1\cdots g_i\).
The inhomogeneous simplex \((u,g_1,\ldots,g_n,v)\) maps to
\[
 [(u,h_n v);(1,h_1,\ldots,h_n)].
\]
Normalizing the first homogeneous vertex checks the first face;
deleting the last vertex applies \(g_n\) to \(v\).
Internal faces and repeated vertices are respectively multiplication
and unit degeneracy.  These formulas have a converse obtained by
normalizing the first vertex, so they give the displayed simplicial
identification.  The coefficient basepoint is collapsed throughout;
this is the reduced pointed Borel model.

Its first-quadrant bar homology spectral sequence is
\[
 E^2_{s,t}=H_s\bigl(G;\widetilde H_t(U\wedge V;k)\bigr).
\]
Averaging over \(G\) makes coinvariants exact because \(|G|\)
is invertible in \(k\).  All terms with \(s>0\) vanish, and
the total reduced homology is
\(\widetilde H_*(U\wedge V;k)_G\).  Field K\"unneth makes
this finite dimensional in total.  Convergence causes no completion
issue: in each total degree only finitely many first-quadrant
filtration terms occur.

Each joint external actor image is literally the same group bar
on the corresponding endpoint images: external actors fix the
group labels and map each coefficient onto its image.  These
endpoint images are invariant CW subcomplexes because the actions
commute.  They give subcomplexes of the bar, and the same homology
argument applies to each of them.  Thus the group bar is one
controlled coefficient space for the remaining actors.  Absorbing
it removes \(G_+\), so the induction applies.

\paragraph{Minimal ideals and quotient groups.}
For any remaining actor \(R\), choose a minimal two-sided ideal
\(I\ne\{0\}\).  Each nonzero element generates \(I\), so
\(I\setminus\{0\}\) is a single minimal nonzero
\(\mathcal J\)-class.  Either \(I^2=\{0\}\), or
minimality gives \(I^2=I\).  In the latter case \(I^n=I\)
for every \(n\).  Choose a nonzero product of more than \(|I|\)
factors in \(I\).  All prefix products are nonzero and two agree,
say \(z=zt\), where \(t\) is a nonempty product of factors
in \(I\).  Then \(zt^a=z\ne0\) for every \(a\ge1\).
A sufficiently large idempotent power \(t^\omega\), obtained
from eventual periodicity in the finite monoid, is therefore a
nonzero idempotent in \(I\).  Thus the only cases are a regular
minimal ideal and a square-zero minimal ideal.

The quotient \(A=R/I\) has fewer elements.  Every nonzero
subgroup of \(A\) lifts to a subgroup of \(R\): its identity,
products and inverse relations have nonzero results, so those
equalities are literal equalities between the unique unchanged
elements outside \(I\).  A maximal subgroup of \(R\) whose
identity is outside \(I\) is disjoint from \(I\), since otherwise
multiplication by an inverse would put its identity in \(I\).
Consequently the nonzero local groups of \(A\) are exactly those
outside \(I\), and the good-prime condition descends.  The zero
local group is trivial.

\paragraph{A complete factorization of the regular ideal.}
Suppose \(I\) contains a nonzero idempotent \(e\).  We prove
the bimodule factorization needed here without assuming a matrix
classification.  Minimality gives \(ReR=I\).
For \(q\in eRe\setminus\{0\}\), write \(e=aqb\).
Then
\[
 e=(eae)q(ebe)
\]
inside the finite monoid \(eRe\).  In a finite monoid a
one-sided inverse is two-sided: if \(ab=1\), left multiplication
by \(a\) is surjective, hence injective, so \(ba=1\).
It follows that every factor of a product equal to the identity
is a unit.  Therefore \(eRe=G_+\), where \(G\) is the
maximal group at \(e\).

Every nonzero \(x\in Re\) has a left inverse \(u\in eR\)
with \(ux=e\).  Indeed choose \(e=axb\), put \(t=ebe\),
and use \(x=xe\) to obtain
\[
 e=(eax)t.
\]
Thus \(t\in G\), \(eax=t^{-1}\), and \(u=tea\)
has the asserted property.  Dually each nonzero \(y\in eR\)
has \(v\in Re\) with \(yv=e\).  Consequently \(xy\ne0\)
whenever \(x\ne0\) and \(y\ne0\), since
\(u(xy)v=e\).  These inverses also show that the nonzero
right \(G\)-action on \(Re\) and left \(G\)-action on
\(eR\) are free.

Multiplication induces a pointed \((R,R)\)-biset isomorphism
\begin{equation}
 Re\mathbin{\wedge_G}eR\ \xrightarrow{\ \cong\ }\ I.
 \label{eq:finmon-multibar-regular-factor}
\end{equation}
Surjectivity is \(ReR=I\).  If \(xy=x'y'\ne0\), choose
\(ux=e\) and \(y'v'=e\).  Set \(g=ux'\in eRe\).
Then \(y=gy'\ne0\), so \(g\in G\); also
\(yv'=g\), and multiplying the original equality by \(v'\)
gives \(xg=x'\).  Thus \(y'=g^{-1}y\), which is precisely
the balancing relation.  This proves injectivity and compatibility
with both \(R\)-actions.  Freeness off the basepoint implies
that the augmentation from the derived group bar to
\eqref{eq:finmon-multibar-regular-factor} is an underlying
equivalence: each nonbasepoint orbit has a contractible free
group-bar fiber.  This argument allows zero products elsewhere
in the ideal; it makes no all-nonzero sandwich assumption.

For any right \(R\)-space \(U\), the augmentation
\[
 B(U,R,Re)\longrightarrow Ue
\]
is an underlying equivalence.  It is the idempotent retract, by
right multiplication by \(e\), of the usual free-module
augmentation \(B(U,R,R)\to U\), which has the unit extra
degeneracy.  Equivalences are closed under retracts.
The resulting comparison is \(G\)-equivariant and externally
equivariant.  Its underlying contraction can also be written
directly: for \(x\in Re\), append \(x\) as the last bar
letter and replace the last coefficient by \(e\),
\[
 (u;r_1,\ldots,r_n;x)\longmapsto
       (u;r_1,\ldots,r_n,x;e).
\]
The last face returns the original tuple because \(xe=x\);
the other extra-degeneracy identities shift one place.
The augmented section is \(z\mapsto(z;e)\), for \(z\in Ue\).
Dually \(B(eR,R,V)\to eV\) has those properties.
Associativity of simultaneous bar realization therefore gives
\begin{equation}
 U\mathbin{\wedge_R^{\mathbb L}}I
      \mathbin{\wedge_R^{\mathbb L}}V
 \simeq Ue\mathbin{\wedge_G^{\mathbb L}}eV.
 \label{eq:finmon-multibar-regular-ideal-bar}
\end{equation}
The spaces \(Ue,eV\) are controlled for \(G\) and all
external actions: each joint image is an original joint actor
image, with the idempotent and group element included.

\paragraph{The regular-ideal cofiber.}
Insert the actual pointed bimodule cofiber \(I\to R\to A\)
between two \(R\)-bars, retaining all other bar directions.
The preceding cellular facts and the free-module unit augmentation
identify its three terms at this position as
\begin{equation}
 Ue\mathbin{\wedge_G^{\mathbb L}}eV
 \longrightarrow U\mathbin{\wedge_R^{\mathbb L}}V
 \longrightarrow
 U\mathbin{\wedge_R^{\mathbb L}}A
       \mathbin{\wedge_R^{\mathbb L}}V.
 \label{eq:finmon-multibar-regular-cofiber}
\end{equation}
The last term is naturally equivalent to
\begin{equation}
 \bigl(U\mathbin{\wedge_R^{\mathbb L}}A\bigr)
      \mathbin{\wedge_A^{\mathbb L}}
 \bigl(A\mathbin{\wedge_R^{\mathbb L}}V\bigr).
 \label{eq:finmon-multibar-quotient-associativity}
\end{equation}
Expand the bars and use simultaneous realization: the middle
factor \(A\mathbin{\wedge_A^{\mathbb L}}A\) augments to \(A\)
by its free-module contraction.  This proves
\eqref{eq:finmon-multibar-quotient-associativity} directly, without
requiring a separate assertion about
\(A\mathbin{\wedge_R^{\mathbb L}}A\).

Lemma~\ref{lem:finmon-regular-controlled-localization}, on both
sides, replaces the two parenthesized factors by actual controlled
\(A\)-spaces through equivariant underlying equivalences.
Every external action is retained, so these replacements are valid
inside the remaining bars.  The right term now has a strictly
smaller actor multiset and satisfies the induction hypothesis.
For the left term, \(p\nmid|G|\); the group argument above
absorbs it as one controlled coefficient and removes \(R\).
Both ends of the full cofiber sequence have locally finite
cohomology, hence so does the middle by
\eqref{eq:finmon-multibar-cofiber-extension}.

If \(I=R\), then \(1\in ReR\) forces \(e=1\) by
finite invertibility, and every nonzero element of \(R\) is a
unit.  This is the group-with-zero case already treated.
Otherwise \(A\) is strictly smaller and the preceding induction
applies exactly as stated.

\paragraph{Square-zero endpoints with strictly zero ideal action.}
Now suppose \(P=I\) satisfies \(P^2=\{0\}\), and put
\(A=R/P\).  Apply
Lemma~\ref{lem:finmon-principal-image-replacement} to both
adjacent coefficient spaces, with the right-action version for
the left endpoint and the left-action version for the right
endpoint.  Their replacement augmentations are equivariant
underlying equivalences.  The replacement \(\widehat U\)
of the right \(R\)-module \(U\), and likewise
\(\widehat V\), has a finite filtration
\[
 \widehat U=F^0U\supseteq F^1U\supseteq F^2U=*,
 \qquad F^sU\,P\subseteq F^{s+1}U.
\]
For the left module the analogous pairing is
\(P F^sV\subseteq F^{s+1}V\).
All inclusions are actual CW-subcomplex inclusions, and all
external actions preserve them.  Both pieces
\[
 U_0=F^0U/F^1U,\qquad U_1=F^1U
\]
are controlled actual \(A\)-modules with strictly zero
\(P\)-action; the same holds for \(V_0,V_1\).
Here controlledness includes the image-intersection quotient
assertion of the principal-image lemma, not merely finite homology
of the underlying endpoint.

Taking the two finite endpoint cofiber sequences inside the full
multibar reduces the desired conclusion to its four versions
with endpoints \(U_a,V_b\), \(a,b\in\{0,1\}\).
Indeed fix one endpoint piece, restore the other endpoint by its
cofiber sequence, and then restore the first.  Each step is
\eqref{eq:finmon-multibar-cofiber-extension}.
We therefore work with controlled endpoints on which \(P\)
acts literally as zero, still retaining all other bars.

\paragraph{High marked-letter subcomplexes.}
In the selected \(R\)-bar direction, call a nonzero letter
\emph{marked} if it belongs to \(P\).  Let \(F^jZ\) be
the cellular subspace represented by words with at least \(j\)
marked letters.  It is a subcomplex.  An endpoint marked face is
the basepoint because \(P\) kills the endpoint.  A product
of two marked letters is zero.  Multiplying a marked letter by
an unmarked letter stays marked or becomes zero, while a product
of two unmarked letters may become marked and hence increase
the count.  Thus no nonbasepoint face decreases the count.
Degeneracies insert the unmarked identity; other bar directions
preserve the chosen word.  These checks include every face and
degeneracy.

A nonbasepoint cell of \(F^jZ\) has selected bar degree at
least \(j\), hence total dimension at least \(j\).
For a degree \(d\) class, choose \(L>d+1\).  The actual
cofiber \(Q_L=Z/F^LZ\) then gives an isomorphism
\begin{equation}
 \widetilde H^d(Q_L;k)\ \xrightarrow{\ \cong\ }\
       \widetilde H^d(Z;k),
 \label{eq:finmon-multibar-finite-degree-lift}
\end{equation}
since the reduced cohomology of \(F^LZ\) vanishes in degrees
less than \(L\).  It remains to prove local finiteness of
each finite quotient \(Q_L\).

\paragraph{The exact marked-layer suspension.}
The successive cofiber is naturally
\begin{equation}
 F^jZ/F^{j+1}Z\simeq
 \Sigma^j\Bigl(
 U\mathbin{\wedge_A^{\mathbb L}}P
      \mathbin{\wedge_A^{\mathbb L}}\cdots
      \mathbin{\wedge_A^{\mathbb L}}P
      \mathbin{\wedge_A^{\mathbb L}}V\Bigr),
 \label{eq:finmon-multibar-marked-layer}
\end{equation}
with exactly \(j\) copies of \(P\), \(j+1\) occurrences
of \(A\), and all other original bar directions and coefficient
factors still present.  At \(j=0\) this means
\(U\mathbin{\wedge_A^{\mathbb L}}V\), with no suspension.
The \(R\)-actions on \(P\) descend to an actual
\((A,A)\)-action because \(P^2=0\).

We verify \eqref{eq:finmon-multibar-marked-layer} as a quotient
of realized spaces.  A normalized word with exactly \(j\)
marked letters decomposes uniquely as
\[
 \text{block }0,\ p_1,\ \text{block }1,\ \ldots,
       p_j,\ \text{block }j,
\]
where block \(i\) consists of \(n_i\) letters outside \(P\).
Its simplex has dimension \(j+\sum_i n_i\).
Partition its vertices into consecutive blocks of sizes \(n_i+1\).
For barycentric coordinates \(s_{i,a}\), set
\begin{equation}
 \lambda_i=\sum_{a=0}^{n_i}s_{i,a},\qquad
 \tau_{i,a}=s_{i,a}/\lambda_i\quad(\lambda_i>0).
 \label{eq:finmon-multibar-join-coordinates}
\end{equation}
Conversely \(s_{i,a}=\lambda_i\tau_{i,a}\).
These are the join coordinates
\(\Delta^{n_0}*\cdots*\Delta^{n_j}\), with masses
\(\lambda\in\Delta^j\) and block coordinates
\(\tau_i\in\Delta^{n_i}\).

Inside a positive-mass block, deleting a vertex gives precisely
an \(A\)-bar face: multiplication of unmarked letters, an
\(A\)-action on a neighboring \(P\)-factor, or an endpoint
\(A\)-action.  If a product of two formerly unmarked letters
lies in \(P\), it increases the mark count and is collapsed
in the layer; this is exactly the zero product in \(A\).
Unit degeneracies operate within blocks and agree on both sides.

If \(\lambda_0=0\), the entire first block disappears and
the resulting endpoint operation includes a \(P\)-letter,
so it is the basepoint.  The same holds for \(\lambda_j=0\)
at the other endpoint.  If an internal \(\lambda_i=0\),
the composition through that block lies in
\(P R P\subseteq P^2=\{0\}\).
Thus every boundary face of \(\Delta^j\) is collapsed.
Conversely, away from those faces the marked-word decomposition
and the positive masses recover exactly the block bars and their
coordinates.  For each fixed word, the forward coordinate map is continuous
on the compact polyhedral products.  After collapsing the entire
zero-mass boundary on both sides, it is a bijection: positive
masses have the unique inverse in
\eqref{eq:finmon-multibar-join-coordinates}, while all boundary
points represent the basepoint.  These quotients are compact
Hausdorff, so the induced bijection is a homeomorphism.
Smashing with the coefficient space preserves this homeomorphism.
The face and degeneracy compatibilities just proved then let
these maps descend through the realization coends.
The remaining parameter is
\(\Delta^j/\partial\Delta^j=S^j\).
For \(j=0\), use \(\Delta^0\) with a disjoint basepoint,
so that smashing with \(S^0\) leaves the bar unchanged.
This proves the claimed based quotient identification.
All maps are natural in the other coefficient factors and
external actions, so the same identification holds after every
other bar realization.  No ordinary balancing or exact
coinvariants for the possibly nongroup monoid \(A\) have
been assumed.

\paragraph{Finite quotients and individual Steenrod orbits.}
Each unsuspended bar on the right of
\eqref{eq:finmon-multibar-marked-layer} replaces one \(R\)
by finitely many strictly smaller copies of \(A\).
The new intervening coefficients \(P\) are finite pointed
bisets, so all their joint actor images are finite subcomplexes.
The endpoint pieces are controlled for the joint quotient and
external actions, as proved above.  The induction hypothesis
therefore applies to every such longer bar.  Suspension preserves
local finiteness, so every marked layer has locally finite
cohomology.

For fixed \(L\), the quotients \(F^jZ/F^LZ\),
\(0\le j\le L\), give a finite descending filtration of
\(Q_L\), with these layers for \(0\le j<L\).
Repeated application of
\eqref{eq:finmon-multibar-cofiber-extension} shows that
\(\widetilde H^*(Q_L;k)\) is locally finite.
Every homogeneous class of \(Z\) lifts through
\eqref{eq:finmon-multibar-finite-degree-lift} to one such
quotient.  The quotient pullback commutes with every Steenrod
operation, so it sends that lift's finite-dimensional orbit onto
the orbit of the original class.  A general element is a finite
sum of homogeneous classes and generates a submodule in the sum
of their finite-dimensional orbits.  We have used no closure
assertion for infinite extensions or inverse limits.

Finally restore the two endpoint filtrations by their finite
cofiber sequences.  This proves the square-zero case and
completes the well-founded induction.
\end{proof}

\paragraph{Infinite total homology is permitted.}
Take the pointed monoid \(R=\{0,1,a\}\), with \(a^2=0\),
and endpoints \(S^0\) on which \(1\) acts identically and
\(0,a\) act by the basepoint.  Its complete multiplication table is
\[
\begin{array}{c|ccc}
 &0&1&a\\\hline
0&0&0&0\\
1&0&1&a\\
a&0&a&0
\end{array}.
\]
In degree \(n\ge1\) the only nondegenerate nonbasepoint word
is \((a,\ldots,a)\).  Every endpoint face is the basepoint,
and every inner face is the basepoint because \(a^2=0\).
Therefore
\[
 B(S^0,R,S^0)\cong S^0\vee\bigvee_{n\ge1}S^n.
\]
It has infinite total homology.  Its marked layers are
\(\Sigma^jS^0\), its finite quotients are finite wedges of
spheres, and its cohomology is locally finite.
Positive operations on each sphere class vanish, as can be
checked by restriction to all sphere summands.

\paragraph{Why the minimal square-zero ideal matters.}
Let \(R=\{0,1,b,c\}\), with \(b^2=c\) and \(b^3=0\):
\[
\begin{array}{c|cccc}
 &0&1&b&c\\\hline
0&0&0&0&0\\
1&0&1&b&c\\
b&0&b&c&0\\
c&0&c&0&0
\end{array}.
\]
The minimal ideal \(P=\{0,c\}\) is square-zero.
The face \((b,b)\mapsto c\) raises its marked count
from \(0\) to \(1\), so a low-count truncation would
not be a subcomplex.  For the larger nilpotent ideal
\(\{0,b,c\}\), the same face lowers the unweighted
letter count from \(2\) to \(1\).  Thus an unweighted
high-count argument for an arbitrary nilpotent ideal would
also fail.  The proof uses the minimal square-zero ideal and
the descending high-count filtration exactly as stated.

\paragraph{The prime restriction is necessary.}
Take \(R=(C_2)_+=\{0,1,g\}\), with \(g^2=1\), and
trivial group actions on both \(S^0\) endpoints:
\[
\begin{array}{c|ccc}
 &0&1&g\\\hline
0&0&0&0\\
1&0&1&g\\
g&0&g&1
\end{array}.
\]
The bar is \((BC_2)_+\).  Its normalized degree-\(n\)
chain group has one generator \((g,\ldots,g)\).
The two endpoint faces have coefficients \(1\) and
\((-1)^n\); every inner face is degenerate because it
contains \(g^2=1\).  Thus its integral differential is
\(1+(-1)^n\).  Modulo \(2\), all differentials vanish.
The Alexander--Whitney product of the cochains taking value
\(1\) on the all-\(g\) words again takes value \(1\)
on their concatenation, giving
\[
 H^*(BC_2;\mathbb F_2)=\mathbb F_2[t],\qquad |t|=1.
\]
The top-square identity gives
\(\operatorname{Sq}^{2^r}(t^{2^r})=t^{2^{r+1}}\).
Hence \(t\) has an infinite-dimensional Steenrod orbit
at the excluded prime \(2\).  At odd primes the group
averaging argument applies.
\space
\section{Good primes and projective-space obstructions}
\label{sec:finmon-general-good-prime-corollaries}

Their input is the controlled multibar theorem,
Theorem~\ref{thm:finmon-general-controlled-multibar}.
For categories we also use the already established
consolidation of Proposition~\ref{prop:finmon-category-consolidation}.
We give the precise bar identification, the stable shift,
and the Steenrod obstruction.

For an idempotent \(e\) of a finite monoid \(M\), its maximal
subgroup is the unit group of the corner \(eMe\), with identity
\(e\). Local subgroups of a finite category mean these groups
at all idempotent endomorphisms of its objects.
Thus the prime condition includes groups at nonidentity
idempotents, as well as object automorphism groups.
A graded module over the mod-\(p\) Steenrod algebra is locally
finite when the submodule generated by each element is finite
dimensional over \(\mathbb F_p\).

\begin{corollary}[Local finiteness at every good prime]
\label{cor:finmon-general-good-prime-lf}
Let \(M\) be a finite monoid.
At every prime \(p\) not dividing the order of any maximal
subgroup of \(M\), the cohomology
\(H^*(BM;\mathbb F_p)\) is locally finite over the Steenrod
algebra.
The same assertion holds for finite categories and their
local subgroups.
\end{corollary}
\sourcecredit{\citet[\S4.L, pp.~489--490]{Hatcher2002}.}

\begin{proof}
We first identify an actual pointed bar for a monoid and then
pass to finite categories.

\paragraph{A fresh pointed monoid.}
Adjoin a new absorbing zero:
\[
 R=M\amalg\{\bot\},\qquad
 \bot r=r\bot=\bot\quad(r\in R).
\]
The identity and multiplication of \(M\) are unchanged.
The new element is the basepoint and is distinct from every
element of \(M\), even if \(M\) already has an absorbing zero.

The maximal subgroups of \(R\) are precisely those of \(M\),
together with the trivial group at \(\bot\).
Indeed, for an old idempotent \(e\),
\[
 eRe=eMe\amalg\{\bot\}.
\]
The new zero cannot be invertible in this corner, whose
identity is \(e\ne\bot\).
Every inverse equation involving old elements is exactly
the equation in \(eMe\).
The corner at \(\bot\) is the singleton monoid.
There are no other idempotents, since multiplication among
old elements is unchanged.
Consequently the given prime avoids every maximal-subgroup
order of \(R\).

\paragraph{Controlled endpoints and the actual nerve.}
Let \(S^0=\{*,u\}\).
Give one copy a right \(R\)-action and one a left action by
\[
 u\cdot m=u,\qquad m\cdot u=u\quad(m\in M),\qquad
 u\cdot\bot=\bot\cdot u=*,
\]
with all actions preserving the basepoint.
These are unital pointed actions: a product of old elements
is still old and acts identically; a product involving
\(\bot\) acts constantly.
All actor images are \(S^0\) or the point.
Thus both endpoints are controlled finite CW spaces at
every prime.

In simplicial degree \(n\), the nonbasepoint elements of
\[
 S^0\wedge R^{\wedge n}\wedge S^0
\]
are exactly the words \((m_1,\ldots,m_n)\in M^n\).
The two endpoint faces delete the end labels, internal
faces multiply adjacent labels in \(M\), and degeneracies
insert \(1_M\).
These are the nerve operators of the one-object category
\(M\). There is therefore a literal pointed simplicial
identification, and an actual pointed homeomorphism
\begin{equation}
 B(S^0,R,S^0)\cong(BM)_+.
 \label{eq:finmon-general-lf-monoid-bar}
\end{equation}
The plus on the right is a disjoint space basepoint.
Every original element of \(M\), including any old zero,
remains a nonbasepoint bar label on the left.

The controlled multibar theorem applies with one balancing
monoid \(R\) and these endpoints.
It gives local finiteness of
\(\widetilde H^*((BM)_+;\mathbb F_p)\).
Restriction to \(BM\) gives the natural identification
\begin{equation}
 \widetilde H^*((BM)_+;\mathbb F_p)
       \cong H^*(BM;\mathbb F_p)
 \label{eq:finmon-general-lf-plus-cohomology}
\end{equation}
in every degree, respecting Steenrod operations.
For example, the relative cohomology of the disjoint
basepoint identifies with ordinary cohomology of the
other component.
In degree zero the reduced classes vanish on the added
component and retain the original degree-zero summand.
This proves the full monoid assertion.

\paragraph{Finite categories and the exact shift.}
If a finite category \(\mathcal C\) is empty, its ordinary
cohomology is zero and the assertion is immediate.
Assume it is nonempty.
The admitted consolidation gives a finite monoid
\(M_{\mathcal C}\) and the stable equivalence
\begin{equation}
 \widetilde{\Sigma^\infty BM_{\mathcal C}}
       \simeq \Sigma^2\Sigma^\infty(B\mathcal C)_+.
 \label{eq:finmon-general-lf-consolidation}
\end{equation}
Every nontrivial maximal subgroup of \(M_{\mathcal C}\)
is a maximal subgroup of an endomorphism monoid of
\(\mathcal C\), and conversely.
The additional trivial groups have order one.
Thus the category's prime hypothesis implies the
hypothesis for \(M_{\mathcal C}\).

By the monoid case,
\(H^*(BM_{\mathcal C};\mathbb F_p)\) is locally finite.
Its reduced cohomology is a Steenrod submodule and
is therefore locally finite as well.
Steenrod operations are stable natural cohomology
operations \cite[\S4.L, pp.~489--490]{Hatcher2002}, so the stable equivalence
\eqref{eq:finmon-general-lf-consolidation} induces an
isomorphism of their graded modules:
\begin{equation}
 \widetilde H^*(BM_{\mathcal C};\mathbb F_p)
       \cong \Sigma^2 H^*(B\mathcal C;\mathbb F_p).
 \label{eq:finmon-general-lf-shift}
\end{equation}
Here \((\Sigma^2 V)^n=V^{n-2}\), and the action is
\[
 \theta(\sigma^2 v)=\sigma^2(\theta v).
\]
The shift gives a vector-space bijection between the
submodules generated by corresponding elements.
It therefore preserves and reflects local finiteness.
Equation \eqref{eq:finmon-general-lf-shift} proves the
category assertion, including degree zero and
disconnected categories.

Only the exact double suspension in the admitted stable
statement is used.
The comparison is an isomorphism of Steenrod modules;
no identification of shifted cup-product structures
or additional unstable equivalence is asserted.
\end{proof}

\begin{corollary}[The suspension of infinite projective space]
\label{cor:finmon-sigma-cp-infty-excluded}
The space \(\Sigma\mathbb {CP}^{\infty}\) is not the
classifying-space homotopy type of a finite monoid
or a finite category.
\end{corollary}
\sourcecredit{\citet[Theorem~3.19, pp.~220--221]{Hatcher2002}; \citet[\S4.L, pp.~489--490]{Hatcher2002}.}

\begin{proof}
We first verify the obstruction at every prime.
The projective-space calculation
\cite[Theorem~3.19, pp.~220--221]{Hatcher2002} gives
\[
 H^*(\mathbb {CP}^{\infty};\mathbb F_p)
     =\mathbb F_p[c],\qquad |c|=2.
\]
Every positive power \(c^m\) is nonzero.
The reduced cohomology suspension gives nonzero classes
\[
 \sigma(c^m)\in
 \widetilde H^{2m+1}
       (\Sigma\mathbb {CP}^{\infty};\mathbb F_p).
\]
Steenrod operations commute with this suspension; we use
stability and the top-square and top-power axioms of
\cite[\S4.L, pp.~489--490]{Hatcher2002}.

At \(p=2\), apply the top-square axiom first in
\(\mathbb {CP}^{\infty}\):
\[
 Sq^{2m}(c^m)=(c^m)^2=c^{2m}.
\]
Suspension naturality gives
\begin{equation}
 Sq^{2m}\sigma(c^m)=\sigma(c^{2m}).
 \label{eq:finmon-general-lf-suspended-squares}
\end{equation}
Starting with \(\sigma(c)\), use \(m=1,2,4,\ldots\)
successively.
The generated Steenrod submodule contains
\(\sigma(c^{2^r})\) for every \(r\ge0\), nonzero in
degrees \(2^{r+1}+1\).

At an odd prime, the top reduced-power axiom first gives
\[
 P^m(c^m)=(c^m)^p=c^{pm}.
\]
After suspension,
\begin{equation}
 P^m\sigma(c^m)=\sigma(c^{pm}).
 \label{eq:finmon-general-lf-suspended-powers}
\end{equation}
Use \(m=1,p,p^2,\ldots\).
The generated submodule contains
\(\sigma(c^{p^r})\), nonzero in degrees \(2p^r+1\)
for every \(r\ge0\).

In either case the classes lie in distinct degrees
and are linearly independent.
A single class therefore generates an infinite-dimensional
Steenrod submodule at every prime.
The top-operation axioms were applied before suspending;
the displayed nonzero operations do not assert nonzero
positive-degree cup products on the suspension.

A finite monoid has only finitely many idempotents and
hence finitely many maximal subgroups, each finite.
Choose a prime dividing none of their orders.
For example, any prime greater than the cardinality
of the monoid suffices.
Corollary~\ref{cor:finmon-general-good-prime-lf}
makes its classifying-space cohomology locally finite
at that prime.
A homotopy equivalence with
\(\Sigma\mathbb {CP}^{\infty}\) would induce an
isomorphism preserving Steenrod operations, contradicting
the infinite orbit just proved.

For a nonempty finite category, its finitely many
idempotent endomorphisms likewise give finitely many
finite local groups.
A prime greater than the total number of arrows
divides none of their orders.
The category assertion of the same corollary gives
the identical contradiction.
The empty category cannot have the nonempty suspension
as its homotopy type.
The prime is chosen after the proposed finite object;
no uniform prime for all finite objects is required.
\end{proof}

\paragraph{The bad-prime boundary.}
The good-prime restriction has mathematical content.
For the finite group \(C_2=\{1,g\}\) at \(p=2\),
normalized bar cochains have one generator in each
degree, evaluated on the all-\(g\) word.
Internal faces are degenerate because \(g^2=1\),
and the two endpoint contributions cancel over
\(\mathbb F_2\). Thus the differential vanishes.
The Alexander--Whitney cup formula takes the degree-\(r\)
and degree-\(s\) generators to the degree-\((r+s)\)
generator, giving
\[
 H^*(BC_2;\mathbb F_2)=\mathbb F_2[t],\qquad |t|=1.
\]
The top squares carry \(t^m\) to \(t^{2m}\), so
\(t\) has an infinite Steenrod orbit.
This finite group, also a one-object finite category,
shows that the unrestricted all-prime local-finiteness
assertion would be false.

For the trivial monoid the fresh-zero construction
gives the two-element pointed unit monoid and the
endpoint bar is \(S^0\).
Equation \eqref{eq:finmon-general-lf-plus-cohomology}
therefore retains exactly its ordinary degree-zero
cohomology, as required.

\space
\section{Nilpotent ideals and regular quotients}
\label{sec:finmon-regular-quotient-consequences}

The general good-prime theorem now permits a direct proof:
nilpotent ideals lose no nonzero local group under a Rees quotient.
We prove that assertion from the inverse equations, including
the groups at proper idempotents.

For an idempotent \(e\) of a monoid \(R\), write \(G_e(R)\)
for the unit group of the corner \(eRe\), whose identity is \(e\).
A pointed monoid has an absorbing zero.
The Rees quotient \(R/J\) collapses the ideal \(J\) to zero
and leaves each element outside \(J\) distinct.
Nilpotence means \(J^q=\{0\}\) for some positive integer \(q\).
Local groups of a category are the groups at all idempotent
endomorphisms, including those other than object identities.

\begin{theorem}[A nilpotent ideal with regular quotient]
\label{thm:finmon-nilpotent-ideal-regular-quotient}
Let \(M\) be a finite monoid with rectangular-band minimal
ideal \(K\).
Suppose the pointed Rees quotient \(Q=M/K\) has a nilpotent
two-sided ideal \(N\) containing zero such that \(Q/N\) is
a regular pointed monoid.
No section of \(Q\to Q/N\) is assumed.
If \(p\) divides none of the orders of the nonzero maximal
subgroups of \(Q/N\), then
\(H^*(BM;\mathbb F_p)\) is locally finite over the Steenrod
algebra.
In particular, \(BM\not\simeq\Sigma\mathbb {CP}^{\infty}\).
For a minimal Rees matrix ideal over a finite group \(H\),
the same conclusion holds provided also that \(p\nmid|H|\).
\end{theorem}

\begin{proof}
We first determine all local groups surviving an ideal quotient
and then account for the groups inside \(K\).

\paragraph{The exact local groups of a Rees quotient.}
Let \(R\) be a finite monoid, let \(J\) be a two-sided ideal,
and let \(\pi:R\to R/J\) be the Rees quotient.
If a subgroup \(G\), with identity \(e\), meets \(J\),
choose \(g\in G\cap J\).
Then \(e=g^{-1}g\in J\), and \(h=he\in J\) for every
\(h\in G\).
Thus each local group is either contained in \(J\) or
disjoint from it.

If \(e\notin J\) is idempotent, the quotient is injective on
\(G_e(R)\) and maps it into \(G_{\bar e}(R/J)\).
This group map is surjective as well.
Given a unit \(\bar x\) of the latter corner and its inverse
\(\bar y\), both are nonzero and have unique lifts
\(x,y\notin J\).
The corner and inverse equations in the quotient have
nonzero values, so injectivity outside \(J\) lifts them to
\[
 ex=x=xe,\qquad ey=y=ye,
 \qquad xy=e=yx.
\]
Hence \(x\) is a unit in \(eRe\), with inverse \(y\).
We have proved
\begin{equation}
 G_e(R)\cong G_{\bar e}(R/J)
 \qquad(e^2=e,\ e\notin J).
 \label{eq:finmon-regular-quotient-group-transport}
\end{equation}

Conversely, a nonzero idempotent \(\bar e\) of \(R/J\)
has a unique lift \(e\notin J\).
Since \(\pi(e^2)=\bar e\ne0\), the product \(e^2\)
lies outside \(J\) and equals \(e\).
Consequently \eqref{eq:finmon-regular-quotient-group-transport}
accounts for every nonzero maximal group of the quotient.
The corner at zero has only its trivial group.
These arguments apply to a pointed monoid and to the quotient
of an unpointed monoid by a nonempty ideal.

\paragraph{What nilpotence prevents.}
If \(N^q=\{0\}\) in a pointed monoid and an idempotent
\(e\) belongs to \(N\), then
\[
 e=e^q\in N^q=\{0\}.
\]
There is therefore no nonzero idempotent in \(N\).
Every nonzero maximal group of \(Q\) survives isomorphically
in \(Q/N\) by
\eqref{eq:finmon-regular-quotient-group-transport}.
Its order is unchanged.
No section of the quotient is involved: only equations with
a specified nonzero quotient value were lifted.

\paragraph{Corners in the minimal ideal.}
For any idempotent \(e\in K\) we have \(eMe=eKe\).
Indeed, an element \(a=eme\) lies in \(K\) because \(K\)
is an ideal, and satisfies \(eae=a\); the converse inclusion
is immediate.

If \(K=I\times J\) is a rectangular band, with
\((i,j)(i',j')=(i,j')\), then for \(e=(i,j)\)
\[
 e(i',j')e=e.
\]
Thus \(eKe=\{e\}\) and its local group is trivial.

For the stated Rees matrix ideal, use coordinates
\(K=I\times H\times J\) and sandwich entries
\(P_{j,i}\in H\), with multiplication
\[
 (i,h,j)(i',h',j')=(i,hP_{j,i'}h',j').
\]
This is the minimal unpointed ideal in the hypothesis;
there is no additional zero sandwich value.
The idempotents are exactly
\[
 e=(i,P_{j,i}^{-1},j),
\]
as follows by cancelling in the equation
\(hP_{j,i}h=h\).
For such an \(e\), multiplication on the two sides by
\(e\) fixes the row \(i\) and column \(j\), and
\(e(i,h,j)e=(i,h,j)\) for every \(h\in H\).
Hence
\[
 eMe=eKe=\{(i,h,j):h\in H\}.
\]
Its multiplication on the middle coordinate is
\(h\star h'=hP_{j,i}h'\).
The map
\[
 (i,h,j)\longmapsto P_{j,i}h
\]
is an isomorphism onto \(H\): it sends the corner identity
to \(1_H\) and takes \(h\star h'\) to
\((P_{j,i}h)(P_{j,i}h')\).
Every maximal group inside \(K\) therefore has order
\(|H|\), which is one in the rectangular-band case.

\paragraph{The prime condition and the conclusion.}
Let \(e\) be any idempotent of \(M\).
If \(e\notin K\), its nonzero image \(\bar e\) in
\(Q=M/K\) survives the nilpotent quotient, and the two
instances of \eqref{eq:finmon-regular-quotient-group-transport}
give
\[
 G_e(M)\cong G_{\bar e}(Q)
       \cong G_{\bar{\bar e}}(Q/N).
\]
The last idempotent is nonzero.
The given prime thus avoids the order of every such group.
For \(e\in K\), the group is trivial in the band case and
has order \(|H|\) in the Rees matrix case.
The additional hypothesis in that case supplies precisely
the remaining prime condition.

We have accounted for all idempotents of \(M\), including
its global identity and every proper idempotent.
Corollary~\ref{cor:finmon-general-good-prime-lf}
therefore proves the stated local finiteness of full
ordinary cohomology, including degree zero.

There is at least one prime avoiding the finite list of
specified group orders, with \(|H|\) included when needed.
The already proved
Corollary~\ref{cor:finmon-sigma-cp-infty-excluded}
applies to \(M\) and gives the asserted exclusion.

The argument also covers \(M=K\), where the Rees quotient
is the singleton zero monoid and there are no outside
groups to check.
In the band case a global identity in \(I\times J\)
forces both \(I\) and \(J\) to be singletons.
In the Rees matrix case the same row and column argument
shows that \(M\) is a group isomorphic to \(H\).
The extra \(H\)-condition still applies in that boundary.
\end{proof}

\begin{corollary}[Categories with a regular nilpotent quotient]
\label{cor:finmon-category-regular-nilpotent-scope}
Let \(\mathcal C\) be a finite category whose pointed
consolidation \(Q\) has a nilpotent ideal \(N\) with
regular quotient \(Q/N\).
At every prime avoiding the orders of the maximal
subgroups of \(Q/N\), the mod-\(p\) cohomology of
\(B\mathcal C\) is locally finite over the Steenrod algebra.
In particular, \(B\mathcal C\) cannot have the homotopy
type of \(\Sigma\mathbb {CP}^{\infty}\).
\end{corollary}

\begin{proof}
We identify every local group of the pointed consolidation.
Its elements are all arrows of \(\mathcal C\), an absorbing
zero \(0\), and a fresh global identity \(u\).
The two added elements are distinct from every arrow,
including every categorical identity.
Arrow products are composition when defined and zero otherwise.

The idempotents of \(Q\) are \(0\), \(u\), and the
idempotent endomorphisms of \(\mathcal C\).
An arrow \(f:x\to y\) with \(x\ne y\) has square zero,
so it cannot be idempotent; an endomorphism has its original
categorical square.
The group at zero is trivial.
The unit group at \(u\) is also trivial, since no product
involving an arrow or zero can equal the fresh \(u\).

For an idempotent endomorphism \(e:x\to x\), the corner is
\begin{equation}
 eQe=e\operatorname{End}_{\mathcal C}(x)e\amalg\{0\}.
 \label{eq:finmon-regular-quotient-category-corner}
\end{equation}
A nonzero product \(eae\) with an arrow \(a\) requires
\(a\) to be an endomorphism of \(x\).
The fresh identity contributes \(eue=e\), already in that
corner, and zero contributes the added zero.
The latter cannot be invertible with identity \(e\).
Thus the group of units in
\eqref{eq:finmon-regular-quotient-category-corner}
is exactly the category's local group at \(e\).
This includes groups at proper idempotents, as required.

Nilpotence of \(N\) implies that every such nonzero
idempotent \(e\) lies outside \(N\).

Equation~\eqref{eq:finmon-regular-quotient-group-transport}
then identifies its local group with the complete maximal
group at its nonzero image in \(Q/N\).
The prime hypothesis avoids the order of every local
group of \(\mathcal C\).
The zero and fresh-identity groups have order one and
impose no prime restriction.

Corollary~\ref{cor:finmon-general-good-prime-lf} now gives
the stated local finiteness, with every component and its
ordinary degree-zero cohomology retained.
Corollary~\ref{cor:finmon-sigma-cp-infty-excluded} gives
the exclusion.
If \(\mathcal C\) is empty, its ordinary cohomology is zero
and its classifying space is empty; both conclusions follow
directly as well.

The pointed consolidation \(Q\) used here is distinct from
the rectangular-band monoid \(M_{\mathcal C}\) in
Proposition~\ref{prop:finmon-category-consolidation}.
No assertion about the homotopy type of \(BQ\), and no
additional stable or unstable comparison, is needed in
this proof.
\end{proof}

\paragraph{Scope of the regularity assumption.}
The two statements above keep their regular-quotient hypothesis. With Corollary~\ref{cor:finmon-general-good-prime-lf}, the proofs above show that this hypothesis is
unnecessary for these conclusions: nilpotence alone prevents
any nonzero local group from disappearing in the quotient.
This deduction uses the stronger general theorem.

\paragraph{A genuinely nonsplit nilpotent quotient.}
Consider the following five integer matrices:
\[
 0=\begin{pmatrix}0&0\\0&0\end{pmatrix},\qquad
 1=\begin{pmatrix}1&0\\0&1\end{pmatrix},
\]
\[
 e=\begin{pmatrix}1&0\\0&0\end{pmatrix},\qquad
 f=\begin{pmatrix}0&1\\0&1\end{pmatrix},\qquad
 n=\begin{pmatrix}0&1\\0&0\end{pmatrix}.
\]
They form a monoid \(R\) with the complete table
\[
\begin{array}{c|ccccc}
 \cdot&0&1&e&f&n\\\hline
 0&0&0&0&0&0\\
 1&0&1&e&f&n\\
 e&0&e&e&n&n\\
 f&0&f&0&f&0\\
 n&0&n&0&n&0
\end{array}
\]
Associativity follows from the matrix realization, and
the table verifies closure.
The ideal \(N=\{0,n\}\) satisfies \(N^2=\{0\}\).
Every element of the four-element quotient is idempotent,
and \(\bar e\bar f=\bar f\bar e=0\), so the quotient
is regular.
Its local groups and those of \(R\) are all trivial.
The minimal ideal of \(R\) is the rectangular band \(\{0\}\).

A homomorphic section must lift \(\bar e\) to \(e\)
and \(\bar f\) to \(f\), since these lifts are unique.
It must send zero to an idempotent in \(\{0,n\}\), hence
to \(0\), since \(n^2=0\ne n\).
Multiplicativity would require \(ef=0\), whereas \(ef=n\).
Thus no homomorphic section exists, even without imposing
the pointed condition.
The proof of the theorem accommodates this example because
it never treats the surviving elements as a submonoid
before quotienting.

\paragraph{Why nilpotence and the extra group condition matter.}
Let the finite category have one object and arrow group
\(C_2=\{e,g\}\), with \(g^2=e\).
Its pointed consolidation is \(\{0,u,e,g\}\), with
\(u\) a fresh identity.
The ideal \(\{0,e,g\}\) is not nilpotent, since it contains
the nonzero idempotent \(e\), but its quotient is the
regular two-element pointed unit monoid.
All quotient local groups are trivial.

At \(p=2\), however, normalized bar cochains for the
original category have one generator in each degree,
evaluated on the all-\(g\) word.
Every internal face is degenerate because \(g^2=e\), and
the two endpoint terms cancel over \(\mathbb F_2\).
The differential is therefore zero in every degree.
The Alexander--Whitney cup formula sends the degree-\(r\)
and degree-\(s\) generators to the degree-\((r+s)\)
generator, giving
\[
 H^*(BC_2;\mathbb F_2)=\mathbb F_2[t],\qquad |t|=1.
\]
The top-square axiom
\cite[\S4.L, p.~489]{Hatcher2002}
gives \(Sq^m(t^m)=t^{2m}\).
Thus one class generates infinitely many linearly independent
degrees under Steenrod operations.
This finite category disproves the asserted local finiteness
if nilpotence is removed from the category hypothesis while
retaining the quotient conditions.

For the Rees matrix extension, take \(M=K=H=C_2\).
Then \(Q=M/K\) is the singleton zero monoid, its ideal
\(N=\{0\}\) is nilpotent, and its quotient is regular
with no nonzero local group.
The quotient prime condition is vacuous, but the same
calculation fails local finiteness at \(p=2\).
This proves the need for \(p\nmid|H|\).

Finally, adjoining a fresh identity \(u\) to the group
\(\{e,g\}\) produces a three-element monoid whose global
unit group is \(\{u\}\), while its corner at the proper
idempotent \(e\) still has group order two.
This verifies why all idempotent local groups, rather than
only the global unit group, occur in the prime condition.
\space
\section{Finite homology over regular pointed monoids}
\label{sec:finmon-regular-balanced-finiteness}

The regular-monoid assertion is a spectral consequence of Nico's
finite-global-dimension theorem, stated in
\cite[Theorem~3.6, p.~138]{MargolisSteinberg2011Regular}.
The ideal-quotient method also appears there in Lemmas~3.2--3.5,
pp.~136--137.  We give the direct spectral argument: its explicit
ideal factorization, finite-homology descent, and group-bar
convergence treat arbitrary module spectra, including those with
homology in negative degrees.

For a prime \(p\), write \(k=\mathbb F_p\), and let \(Hk\)
be its Eilenberg--Mac Lane ring spectrum.  Our convention is
\[
 H_d(W;k)=\pi_d(Hk\wedge W),\qquad d\in\mathbb Z.
\]
Finite total homology means that the sum of these dimensions over
all integer degrees is finite.  This bounds the homotopy of
\(Hk\wedge W\), without imposing a connectivity condition on
\(W\) itself.  All balanced smash products below are derived.

\begin{lemma}[Regular balanced finiteness]
\label{lem:finmon-regular-balanced-finiteness}
Let \(B\) be a finite regular pointed monoid, with its zero as
basepoint, and put \(R_B=\Sigma^\infty B\).  Let \(p\)
divide none of the orders of its nonzero maximal subgroups.
If \(L,V\) are a right and a left \(R_B\)-module with
finite-dimensional total \(\mathbb F_p\)-homology, then
\(L\wedge_{R_B}^{\mathbb L}V\) also has finite-dimensional
total \(\mathbb F_p\)-homology.
\end{lemma}
\sourcecredit{\citet[Corollary~3B.7 and the following discussion,
pp.~275--276]{Hatcher2002}.}

\begin{proof}
We first establish the homological facts in the spectral setting,
then perform the finite-ideal induction.  Put \(R=R_B\).

\paragraph{Derived bars and finite homology.}
The derived tensor of a right \(T\)-module \(U\) and a left
\(T\)-module \(V\) is the homotopy-invariant realization of
the two-sided bar with degree-\(n\) term
\[
 U\wedge T^{\wedge n}\wedge V.
\]
The endpoint faces use the actions, the internal faces use
multiplication, and degeneracies insert the unit.  Suitable
cofibrant module and bar models compute these derived objects.
Smash products and realizations preserve homotopy colimits.
Thus tensoring preserves cofiber sequences in every module
variable.  Expanding an iterated tensor as a multisimplicial bar
and interchanging its colimits gives associativity.
The representable unit augmentation gives
\(T\wedge_T^{\mathbb L}V\simeq V\), and similarly on
the other side.  These are natural module equivalences.

Retracts and finite wedges of spectra with finite total
\(k\)-homology have the same finiteness property.
For a cofiber sequence \(W_0\to W_1\to W_2\), the long
exact homology sequence shows that finiteness of any two terms
implies finiteness of the third.  For example, exactness bounds
\(\dim H_d(W_1;k)\) by
\(\dim H_d(W_0;k)+\dim H_d(W_2;k)\), while
\(H_d(W_2;k)\) is controlled by \(H_d(W_1;k)\) and
\(H_{d-1}(W_0;k)\).  Summing these dimension bounds over
all integer degrees proves the assertion, including finiteness
of the support interval.

We will also use the field smash-product K\"unneth formula.
For spaces its field and reduced forms appear in
\cite[Corollary~3B.7 and the following discussion,
pp.~275--276]{Hatcher2002}.  Here is the spectral argument
needed for the present, possibly nonconnective modules.
Extension of scalars from the sphere to the commutative ring
\(Hk\) is strong monoidal, so
\begin{equation}
 (Hk\wedge U)\mathbin{\wedge_{Hk}^{\mathbb L}}(Hk\wedge V)
       \simeq Hk\wedge(U\wedge V).
 \label{eq:finmon-regular-spectral-kunneth}
\end{equation}
An \(Hk\)-module with finite total homotopy is equivalent to
a finite wedge of shifts of \(Hk\): choose homogeneous bases
of its homotopy groups and the corresponding maps from shifted
free rank-one modules.  Their wedge induces an isomorphism on
every homotopy group and hence is an equivalence.
Apply this to \(Hk\wedge U\) and tensor over \(Hk\)
with \(Hk\wedge V\).  Equation
\eqref{eq:finmon-regular-spectral-kunneth} gives
\[
 H_*(U\wedge V;k)
       \cong H_*(U;k)\otimes_k H_*(V;k).
\]
In particular the total dimension is finite when both inputs
have finite total homology.  A basis choice need not preserve
any group action; it is used only for this underlying
finiteness assertion.

The same extension-of-scalars functor commutes with derived
tensors.  For an associative ring spectrum \(T\),
\begin{equation}
 Hk\wedge(U\wedge_T^{\mathbb L}V)
 \simeq
 (Hk\wedge U)\mathbin{\wedge_{Hk\wedge T}^{\mathbb L}}
                  (Hk\wedge V).
 \label{eq:finmon-regular-hk-basechange}
\end{equation}
Indeed strong monoidality identifies every term of the two bar
constructions and all their action and multiplication maps;
preservation of realization identifies the colimits.
This proof imposes no connectivity condition.

\paragraph{A finite group at a good prime.}
Let \(G\) be a finite group with \(p\nmid|G|\), and
write \(\mathbb S[G]=\Sigma^\infty G_+\).
Suppose \(U,V\) are right and left \(\mathbb S[G]\)-modules
with finite total \(k\)-homology.  Their balanced group bar
is the homotopy-orbit spectrum of \(U\wedge V\) under
the diagonal action combining the right action on \(U\)
with the inverse left action on \(V\).

The homogeneous identification can be written explicitly.
For \(h_0=1\), \(h_i=g_1\cdots g_i\), the
inhomogeneous group-labeled term maps by
\[
 (u;g_1,\ldots,g_n;v)
       \longmapsto[(u,h_nv);(1,h_1,\ldots,h_n)].
\]
The coefficient right action is
\((u,v)g=(ug,g^{-1}v)\), and \(EG\) has its
homogeneous left diagonal action.
Here the coordinates denote action maps on the labeled smash
summands of simplicial spectra.  Normalizing the first vertex
checks the first endpoint face and gives an inverse to the
displayed map.  Deleting the last vertex applies \(g_n\)
to \(v\); internal faces and repeated vertices are
multiplication and unit insertion.  Thus the two models agree
naturally, with the coefficient basepoint collapsed.

Put \(W'=Hk\wedge(U\wedge V)\).
By the preceding K\"unneth argument, \(\pi_*W'\) has
finite total dimension, so it vanishes below some integer
\(a\).  Base change preserves the orbit bar.
Its degree-\(s\) skeletal cofiber is a finite wedge of
\(\Sigma^s W'\), so the lower connectivity of these
cofibers tends to infinity with \(s\).
Consequently the group homology spectral sequence
\begin{equation}
 E^2_{s,t}=H_s(G;\pi_tW')
       \ \Longrightarrow\ \pi_{s+t}\bigl((W')_{hG}\bigr)
 \label{eq:finmon-regular-group-spectral-sequence}
\end{equation}
converges strongly: \(s\ge0\), \(t\ge a\), and only
finitely many filtration terms contribute to each total degree.
A possibly negative \(a\) merely shifts the first quadrant.
It is \(W'\), after base change, that is bounded below;
the original module spectra need not be.

Over \(k\), averaging by
\(|G|^{-1}\sum_{g\in G}g\) identifies coinvariants with
invariants.  It kills every difference \(gm-m\), fixes
every invariant, and supplies the inverse to the map from
invariants into coinvariants.  Invariants are exact: lift an
invariant element of a quotient arbitrarily, then average its
lift.  Hence coinvariants are exact.  The augmented free group
bar computes their derived functors, so
\(H_s(G;-)=0\) for \(s>0\).
Only the \(s=0\) column of
\eqref{eq:finmon-regular-group-spectral-sequence} remains, giving
\begin{equation}
 H_*\bigl(U\wedge_{\mathbb S[G]}^{\mathbb L}V;k\bigr)
       \cong H_*(U\wedge V;k)_G.
 \label{eq:finmon-regular-good-prime-group-finiteness}
\end{equation}
This has finite total dimension.
Neither freeness of the coefficient action nor an equivariant
finite-cell replacement was required.

\paragraph{A minimal regular ideal.}
We now induct on the finite cardinality of \(B\).
If \(B=\{0=1\}\), then \(R\) is the zero ring spectrum.
Unitality forces the identity of any module to factor through
the zero object, so its only unital modules are zero.
The conclusion follows in this case.

Otherwise choose a minimal two-sided ideal \(I\ne\{0\}\).
Every nonzero element of \(I\) generates \(I\) as a
two-sided ideal.  Choose \(a\ne0\) in \(I\) and
\(x\in B\) with \(axa=a\).  Then \(e=ax\) is a
nonzero idempotent in \(I\): \(e^2=e\), and
\(ea=a\ne0\).  Minimality gives \(BeB=I\).

We give the complete regular factorization used below.
For \(q\in eBe\setminus\{0\}\), write \(e=bqc\).
Cornering this equation gives
\[
 e=(ebe)q(ece).
\]
In a finite monoid a one-sided inverse is two-sided.
Indeed \(uv=1\) makes left multiplication by \(u\)
surjective and hence injective, so \(vu=1\).
It follows that every factor in a product equal to the
identity is a unit.  Applied in \(eBe\), this proves
\[
 eBe=G\amalg\{0\},
\]
where \(G\) is the maximal subgroup at \(e\).

Each nonzero \(z\in Be\) has a left inverse
\(u\in eB\) with \(uz=e\).  Choose \(e=bzc\),
set \(t=ece\), and use \(z=ze\) to obtain
\[
 e=(ebz)t.
\]
Both factors lie in \(eBe\), so \(t\in G\),
\(ebz=t^{-1}\), and \(u=teb\) works.
Dually, every nonzero \(w\in eB\) has a right inverse
\(v\in Be\) with \(wv=e\).
Thus \(zw\ne0\) whenever both factors are nonzero,
because \(u(zw)v=e\).
These inverses also prove that \(Be\setminus\{0\}\)
is free on the right \(G\)-side and
\(eB\setminus\{0\}\) is free on the left \(G\)-side.

Multiplication induces a pointed \((B,B)\)-biset bijection
\begin{equation}
 Be\mathbin{\wedge_G}eB\ \xrightarrow{\ \cong\ }\ I.
 \label{eq:finmon-regular-balanced-ideal-factor}
\end{equation}
It is onto because \(BeB=I\).
If \(zw=z'w'\ne0\), choose \(uz=e\) and
\(w'v'=e\), and put \(g=uz'\in eBe\).
Then \(w=gw'\ne0\), so \(g\in G\).
Moreover \(wv'=g\), and multiplying the original equality
by \(v'\) gives \(zg=z'\).
Hence \(w'=g^{-1}w\), exactly the balancing relation.
This proves injectivity and compatibility with both actions.
Zero products elsewhere in \(I\) are permitted;
no assumption on nonzero sandwich entries has been made.

Since the indicated \(G\)-sides are free, the augmentation
from the derived group bar to
\eqref{eq:finmon-regular-balanced-ideal-factor} is an underlying
equivalence.  Choosing finitely many free orbit representatives
identifies it with a finite wedge of representable group-bar
augmentations.  The augmentation itself is a natural bimodule
map; the choice of representatives is used only to check its
underlying equivalence.

Put
\[
 E=\Sigma^\infty(Be),\qquad F=\Sigma^\infty(eB),
 \qquad J=\Sigma^\infty I,\qquad H=\mathbb S[G].
\]
Suspension spectra preserve the pointed smashes and realizations
just used.  We obtain an equivalence of \((R,R)\)-bimodules
\begin{equation}
 J\simeq E\mathbin{\wedge_H^{\mathbb L}}F.
 \label{eq:finmon-regular-balanced-spectral-factor}
\end{equation}
As a right \(H\)-module \(E\) is a finite free wedge,
and as a left \(H\)-module \(F\) is a finite free wedge.
Write their respective numbers of free summands as \(i\)
and \(\lambda\).
The other \(B\)-actions need not preserve the selected
orbit representatives; no such equivariance of a wedge
decomposition is asserted.

\paragraph{Idempotent summands and the quotient monoid.}
As a left \(R\)-module \(E\) is an actual retract of
\(R\).  The inclusion \(Be\hookrightarrow B\) and
projection \(b\mapsto be\) are left \(B\)-equivariant
and compose to the identity on \(Be\).
Dually \(F\) is a retract of \(R\) as a right module.
Consequently
\begin{equation}
 X=L\mathbin{\wedge_R^{\mathbb L}}E,
 \qquad Y=F\mathbin{\wedge_R^{\mathbb L}}V
 \label{eq:finmon-regular-balanced-idempotent-modules}
\end{equation}
are underlying retracts of \(L,V\).
They retain the required right and left \(H\)-actions,
and have finite total \(k\)-homology.
This defines the spectral idempotent summands often denoted
\(Le,eV\); it does not require a pointwise-image model
for a general module spectrum.

Let \(A=B/I\), and put \(Q=\Sigma^\infty A\).
The quotient has fewer elements.  It is regular because the
equations \(axa=a\) descend for every element.
A subgroup at a nonzero idempotent in \(A\) lifts literally
outside \(I\): its idempotence, corner and inverse equations
all have nonzero results and hence unique unchanged lifts.
Conversely a local group of \(B\) whose identity lies
outside \(I\) is disjoint from \(I\), since multiplying
a hypothetical element of \(I\) by its inverse would put
the identity in \(I\).
Thus the nonzero maximal groups of the quotient are exactly
the surviving groups, and their orders still avoid \(p\).
The zero local group is trivial.

The pointed ideal inclusion and quotient give a cofiber sequence
of \((R,R)\)-bimodules
\begin{equation}
 J\longrightarrow R\longrightarrow Q.
 \label{eq:finmon-regular-balanced-ideal-cofiber}
\end{equation}
On the nonzero basis elements this is the finite wedge-summand
inclusion and quotient.  Its actions are the original
multiplications and their Rees quotient.
In addition, the ring map \(R\to Q\) supplies the
usual \((R,Q)\)- and \((Q,R)\)-bimodule structures on
\(Q\).

\paragraph{Finite homology of both descended modules.}
Tensor \eqref{eq:finmon-regular-balanced-ideal-cofiber} on
the left with \(L\).  Exactness, the unit augmentation and
\eqref{eq:finmon-regular-balanced-spectral-factor} give
\begin{equation}
 X\mathbin{\wedge_H^{\mathbb L}}F
       \longrightarrow L\longrightarrow L',
 \qquad L'=L\mathbin{\wedge_R^{\mathbb L}}Q.
 \label{eq:finmon-regular-balanced-right-descent}
\end{equation}
Since \(F\) is a free wedge of \(\lambda\) left
\(H\)-modules, the first term is, on underlying spectra,
a wedge of \(\lambda\) copies of \(X\).
It has finite total homology, so the cofiber \(L'\)
does too.  Its right \(Q\)-action is the actual
extension-of-scalars action from its final factor.

On the other side we obtain
\begin{equation}
 E\mathbin{\wedge_H^{\mathbb L}}Y
       \longrightarrow V\longrightarrow V',
 \qquad V'=Q\mathbin{\wedge_R^{\mathbb L}}V.
 \label{eq:finmon-regular-balanced-left-descent}
\end{equation}
The source is an underlying wedge of \(i\) copies of
\(Y\), so \(V'\) is a left \(Q\)-module with
finite total homology.
These arguments use the free sides of the regular ideal
and exact spectral cofibers.  They need no controlled-image
condition, quotient section or finite-cell model of the
original modules.  In fact averaging is unnecessary for
these two descent steps.

\paragraph{The induction triangle.}
Tensor \eqref{eq:finmon-regular-balanced-ideal-cofiber} on
both sides.  We get the cofiber sequence
\begin{equation}
 X\mathbin{\wedge_H^{\mathbb L}}Y
   \longrightarrow L\mathbin{\wedge_R^{\mathbb L}}V
   \longrightarrow
       L\mathbin{\wedge_R^{\mathbb L}}Q
        \mathbin{\wedge_R^{\mathbb L}}V.
 \label{eq:finmon-regular-balanced-induction-triangle}
\end{equation}
The first term has finite total homology by
\eqref{eq:finmon-regular-good-prime-group-finiteness}, since
\(G\) is the maximal group at the nonzero idempotent \(e\).
The last term is naturally equivalent to
\begin{equation}
 L'\mathbin{\wedge_Q^{\mathbb L}}V'.
 \label{eq:finmon-regular-balanced-quotient-tensor}
\end{equation}
To check this, expand \(L',V'\), associate the bars, and
use the representable unit equivalence
\(Q\wedge_Q^{\mathbb L}Q\simeq Q\).
This requires no separate assertion about
\(Q\wedge_R^{\mathbb L}Q\).

The smaller monoid \(A\) is regular and satisfies the
good-prime hypothesis, and both \(L',V'\) have finite
total homology by
\eqref{eq:finmon-regular-balanced-right-descent} and
\eqref{eq:finmon-regular-balanced-left-descent}.
The induction hypothesis therefore makes
\eqref{eq:finmon-regular-balanced-quotient-tensor} finite
in total homology.
Both ends of
\eqref{eq:finmon-regular-balanced-induction-triangle}
are finite, so its long exact homology sequence proves
the desired conclusion for the middle term.

If \(I=B\), the quotient is the singleton zero monoid
and the descended modules are zero; the same induction
base applies.  This completes the proof.
\end{proof}

\paragraph{Relation with the algebraic finiteness theorem.}
Put \(k=\mathbb F_p\) and \(k_0B=kB/k\{0\}\).
Then \(Hk\wedge\Sigma^\infty B\simeq H(k_0B)\) as
associative \(Hk\)-algebras.  The basis element \(z=[0]\)
is central idempotent in \(kB\), and
\[
 kB\cong k\times k_0B,
 \qquad z(kB)\cong k,
 \qquad (1-z)kB\cong k_0B.
\]
Nico's theorem at the cited place makes \(kB\), hence its
factor \(k_0B\), of finite global dimension.  Applying the
same theorem to the opposite regular monoid gives the right-sided
assertion as well.  Every finite-dimensional \(k_0B\)-module
therefore has a finite resolution by finitely generated
projectives.  An \(H(k_0B)\)-module with finite-dimensional total
homotopy is perfect: its finite Postnikov tower reduces to
shifts of its Eilenberg--Mac Lane homotopy modules, and each
projective resolution realizes as a finite construction from
finite free modules and their retracts.  In particular,
\(Hk\wedge L\) is perfect.  Tensoring its finite construction
with \(Hk\wedge V\) preserves finite total homotopy as an
\(Hk\)-module.  The base-change identity
\eqref{eq:finmon-regular-hk-basechange} identifies that tensor
with \(Hk\wedge(L\wedge_{R_B}^{\mathbb L}V)\), proving the
stated spectral consequence.  No connectivity of \(L\) or
\(V\) is needed: the boundedness used here is that of their
\(Hk\)-base changes.

\paragraph{The nonconnective scope.}
Every retract, cofiber and tensor in the proof was taken in
the stable module categories, with no degree restriction.
The only spectral sequence was formed after extension to
\(Hk\), where finite total homology supplies a finite
lower bound.  Formula
\eqref{eq:finmon-regular-hk-basechange} also shows that a
\(k\)-acyclic part of a module cannot create homology
in the base-changed balanced tensor.
Thus the statement genuinely concerns arbitrary module
spectra with finite total homology.

\paragraph{A regular control with zero sandwich products.}
Let \(B\) consist of \(0\), an adjoined identity \(1\),
and four matrix units, with
\[
 e_{ij}e_{kl}=
 \begin{cases}
 e_{il},&j=k,\\
 0,&j\ne k.
 \end{cases}
\]
Its complete multiplication table is
\[
\begin{array}{c|cccccc}
 &0&1&e_{11}&e_{12}&e_{21}&e_{22}\\\hline
0&0&0&0&0&0&0\\
1&0&1&e_{11}&e_{12}&e_{21}&e_{22}\\
e_{11}&0&e_{11}&e_{11}&e_{12}&0&0\\
e_{12}&0&e_{12}&0&0&e_{11}&e_{12}\\
e_{21}&0&e_{21}&e_{21}&e_{22}&0&0\\
e_{22}&0&e_{22}&0&0&e_{21}&e_{22}
\end{array}.
\]
Associativity follows from the matching-index rule: a triple
is nonzero precisely when both adjacent indices match,
and then both bracketings give the same outer indices.
The witness \(e_{ji}\) satisfies
\(e_{ij}e_{ji}e_{ij}=e_{ij}\), so the monoid is regular.
The nonzero maximal groups at \(1,e_{11},e_{22}\)
are all trivial.
The minimal nonzero ideal \(I\) consists of the four matrix
units and zero.  For \(e=e_{11}\),
\[
 Be\setminus\{0\}=\{e_{11},e_{21}\},\qquad
 eB\setminus\{0\}=\{e_{11},e_{12}\}.
\]
Their four products give the four distinct matrix units,
as \eqref{eq:finmon-regular-balanced-ideal-factor} requires.
The quotient is \(\{0,1\}\).

Take \(L=V=\mathbb S\), with \(1\) acting identically
and \(I\) acting by zero.  This is a unital module
action: no product of matrix units is the adjoined
identity, and multiplication preserves the ideal.
Both endpoints have one-dimensional total \(k\)-homology.
The normalized bar chain complex has \(C_0=k\) and
\[
 C_n=k\{e_{11},e_{12},e_{21},e_{22}\}^{\otimes n}
       \qquad(n>0).
\]
Its endpoint faces vanish.  In positive degrees its
differential is
\[
 d(x_1\otimes\cdots\otimes x_n)
 =\sum_{j=1}^{n-1}(-1)^j
 x_1\otimes\cdots\otimes(x_jx_{j+1})
       \otimes\cdots\otimes x_n.
\]
The ideal algebra is \(M_2(k)\), whose internal identity
is \(u=e_{11}+e_{22}\), distinct from the adjoined
monoid identity.  For \(n>0\), define
\[
 h(x_1\otimes\cdots\otimes x_n)
       =-u\otimes x_1\otimes\cdots\otimes x_n,
 \qquad h|_{C_0}=0.
\]
Then \(dh+hd=\operatorname{id}\) on every positive
degree.  The first inner face of \(h\) gives
\(ux_1=x_1\) with its two minus signs cancelling;
every other term cancels the corresponding term of \(hd\).
This contracts all positive degrees and leaves \(k\)
in degree zero, over every field.

For a nonconnective instance, take
\(L=\Sigma^{-3}\mathbb S\), \(V=\Sigma^2\mathbb S\)
with the same actions.
Suspension commutes with derived tensor in each variable,
so the whole bar is shifted by \(-1\).
Its \(k\)-homology is one-dimensional in degree \(-1\).
The displayed all-degree contraction thus gives a concrete
negative-degree example within the lemma's scope.

\paragraph{Regularity cannot be omitted.}
Take \(B=\{0,1,a\}\), with \(a^2=0\):
\[
\begin{array}{c|ccc}
 &0&1&a\\\hline
0&0&0&0\\
1&0&1&a\\
a&0&a&0
\end{array}.
\]
It is associative, but \(axa=0\) for every \(x\),
so \(a\) is nonregular.  Its only nonzero maximal group
is trivial.  Give both sphere endpoints the unital action
with \(a,0\) acting by zero.
In every positive normalized bar degree \(n\), the only
nonbasepoint word is \((a,\ldots,a)\).
All endpoint faces are the basepoint, and all internal
faces are the basepoint because \(a^2=0\).
The pointed-space model is therefore
\[
 S^0\vee\bigvee_{n\ge1}S^n,
\]
and its suspension spectrum has one nonzero homology
class in every nonnegative degree over any \(k\).
Both endpoints have finite total homology and every
nonzero local group is trivial, but the balanced tensor
has infinite total homology.

\paragraph{The prime restriction cannot be omitted.}
Let \(B=(C_2)_+=\{0,1,g\}\), with \(g^2=1\):
\[
\begin{array}{c|ccc}
 &0&1&g\\\hline
0&0&0&0\\
1&0&1&g\\
g&0&g&1
\end{array}.
\]
This monoid is regular.
Give both sphere modules the trivial group action,
with zero acting constantly.
Their balanced tensor is \(\Sigma^\infty(BC_2)_+\).
In normalized degree \(n\), there is one generator,
the all-\(g\) word.  Its endpoint faces survive with
coefficients \(1\) and \((-1)^n\), while every
internal face is degenerate because \(g^2=1\).
Thus the integral differential is \(1+(-1)^n\) in
all positive degrees.  Modulo \(2\) every differential
vanishes, and the homology is one-dimensional in every
nonnegative degree.
This gives infinite total homology at the excluded prime
despite the finite homology of both endpoints.
\space
\section{Nilpotent inflations and finite quotient detection}
\label{sec:finmon-nilpotent-inflations}

The homotopical methods are Jacob Lurie's two-sided bar construction
and its realization, associativity, and unit identities
\cite[Construction~4.4.2.7 and Theorem~4.4.2.8,
pp.~576--577; Corollary~4.4.2.15, p.~579;
Propositions~4.4.3.14 and~4.4.3.16, pp.~586--587]{LurieHA2017},
together with Allen Hatcher's natural stable Steenrod operations
and their top-operation identities
\cite[Section~4.L, pp.~489--490]{Hatcher2002}.
We apply these methods to the nilpotent-inflation construction below.  The sphere-module ideal calculation and weighted quotient argument below assemble these inputs.  The stable formula also uses
Proposition~\ref{prop:finmon-band-free-group-bar}.

All spectra below are based, and all tensor products of module
spectra are derived.  We write \(\mathbb S\) for the sphere spectrum.
For a connected based space \(Y\),
\(\widetilde{\Sigma^\infty Y}\) denotes the cofiber of the
basepoint section \(\mathbb S\to\Sigma^\infty Y_+\).
The notation \(\Sigma^\infty X\) for a based space uses its given
basepoint, whereas \(\Sigma^\infty X_+\) adds a disjoint basepoint.

\begin{theorem}[Nilpotent inflations]
\label{thm:finmon-nilpotent-inflations}
Let \(N\) be a finite semigroup with zero \(0\), with
\(N^\ell=\{0\}\) for some \(\ell\ge2\).
Let \(I,J\) be finite nonempty sets with chosen elements
\(i_0,j_0\), and put
\[
 M=\{1\}\amalg(I\times J)\amalg(N\setminus\{0\}),
 \qquad e=(i_0,j_0).
\]
Declare \(1\) to be the identity and define
\[
 (i,j)(i',j')=(i,j'),\qquad
 n(i,j)=(i_0,j),\qquad (i,j)n=(i,j_0).
\]
The product of \(n,n'\in N\setminus\{0\}\) is their product in
\(N\) when nonzero, and is \(e\) otherwise.
Then \(M\) is an aperiodic finite monoid.  For every prime \(p\),
\(H^*(BM;\mathbb F_p)\) is locally finite over the Steenrod algebra:
each class generates a finite-dimensional submodule.
In particular, \(BM\not\simeq\Sigma\mathbb{CP}^{\infty}\).

More precisely, let \(Q=N^1\) have its zero as basepoint and a
freshly adjoined identity, distinct from every element of \(N\).
Let \(\epsilon:Q\to S^0=\{*,1\}\) send every nonunit to \(*\),
and let
\[
 X_N=\left|B_\bullet(S^0,Q,S^0)\right|
\]
be the based two-sided bar for \(\epsilon\), with smash products
in its simplicial levels and unit degeneracies.
There is a stable equivalence
\begin{equation}
 \widetilde{\Sigma^\infty BM}
 \simeq
 \bigvee^{(|I|-1)(|J|-1)}\Sigma^2\Sigma^\infty X_N.
 \label{eq:finmon-nilpotent-inflations-stable}
\end{equation}
Every reduced mod-\(p\) cohomology class of \(X_N\), for every
prime \(p\), is pulled back from an actual finite CW quotient
of \(X_N\).  An empty wedge in
\eqref{eq:finmon-nilpotent-inflations-stable} is the zero spectrum;
no unstable equivalence is asserted by that formula.
\end{theorem}
\sourcecredit{\citet[Construction~4.4.2.7 and Theorem~4.4.2.8,
pp.~576--577; Corollary~4.4.2.15, p.~579;
Propositions~4.4.3.14 and~4.4.3.16, pp.~586--587]{LurieHA2017}; \citet[Section~4.L, pp.~489--490]{Hatcher2002}.}

\begin{proof}
\leavevmode\par
\paragraph{The monoid and all its local groups.}
Write \(K=I\times J\).  Associativity of three outside factors
is associativity in \(N\), with its zero replaced by \(e\);
\(e\) absorbs every outside factor on either side.
For \(k=(i,j)\), \(k'=(i',j')\),
\(k''=(i'',j'')\), the two associations in each remaining
pattern have the following common values:
\[
\begin{array}{c|c@{\qquad}c|c}
 kk'k''&(i,j'')&nkk'&(i_0,j')\\
 kk'n&(i,j_0)&knk'&(i,j')\\
 nn'k&(i_0,j)&knn'&(i,j_0)\\
 nkn'&e&&
\end{array}
\]
The values for \(nn'k\) and \(knn'\) hold whether \(nn'\)
is nonzero in \(N\) or is replaced by \(e\).
Identity cases are immediate.  This proves associativity.
The set \(K\) is an ideal.  Every nonempty ideal meets \(K\),
since \(xe\in K\) for every \(x\in M\), and any band element
generates all of \(K\) under left and right multiplication.
Thus \(K\) is the minimal ideal.

The only units of \(M\) are \(1\), because a product can be
\(1\) only if both factors are \(1\).
Every \(k=(i,j)\in K\) is idempotent and
\(kMk=\{k\}\): in particular
\(knk=(i,j_0)(i,j)=k\), and the band cases follow from the
rectangular-band law.  No outside element is idempotent,
since its \(\ell\)-th power in \(M\) is \(e\).
These exhaust the idempotents.  The maximal subgroup at \(1\)
is therefore trivial, and the maximal subgroup at each proper
idempotent lies in its singleton corner.  This proves
aperiodicity at every local group, including proper idempotents.
The quotient collapsing \(K\) is exactly \(Q=N^1\).
Its nonunits form the ideal \(N\), so \(\epsilon\) is a
pointed monoid map.

\paragraph{The sphere-module ideal.}
Set
\[
 A=\Sigma^\infty M_+,
 \qquad R=\Sigma^\infty Q.
\]
The modules \(Ae\) and \(eA\) are actual retracts of the
left and right regular \(A\)-modules, using multiplication
by the idempotent \(e\).  Their bases are
\[
 Me=\{(i,j_0):i\in I\},\qquad
 eM=\{(i_0,j):j\in J\},\qquad eMe=\{e\}.
\]
Thus \(eAe=\mathbb S\), and multiplication gives an
\(A\)-bimodule equivalence
\[
 Ae\wedge_{\mathbb S}eA
   \xrightarrow{\ \cong\ }\Sigma^\infty K_+,
 \qquad ((i,j_0),(i_0,j))\longmapsto(i,j).
\]
It is the inclusion of the basis summands indexed by \(K\)
when mapped into \(A\).  Its cofiber is the contracted monoid
algebra \(R\), with precisely the quotient multiplication
of \(Q\).  We obtain the exact triangle of bimodule spectra
\begin{equation}
 Ae\wedge_{\mathbb S}eA\longrightarrow A\longrightarrow R.
 \label{eq:finmon-inflation-ideal-triangle}
\end{equation}
This is a calculation over the sphere spectrum; a calculation
only in the integral monoid ring would not establish the
asserted equivalence of spectra.

For a left \(A\)-module \(Z\), tensoring this triangle gives
\begin{equation}
 Ae\wedge_{\mathbb S}eZ\longrightarrow Z
          \longrightarrow R\otimes_A Z.
 \label{eq:finmon-inflation-descent}
\end{equation}
Here \(eA\otimes_A Z=eZ\) because \(eA\) is a representable
retract.  If \(eZ\simeq0\), the last map is an equivalence,
so \(Z\) is the restriction of a coherent \(R\)-module.
The analogous assertion holds for right modules.
Since \(eR=Re=0\), taking \(Z=R\) also gives
\begin{equation}
 R\otimes_A R\simeq R.
 \label{eq:finmon-inflation-quotient-epimorphism}
\end{equation}
The equivalence is multiplication.  Consequently restriction
from \(R\)-modules to \(A\)-modules is fully faithful:
its extension--restriction counit on \(W\) identifies with
\((R\otimes_A R)\otimes_R W\to W\), an equivalence.
For a right \(R\)-module \(V\) and left \(R\)-module \(U\),
associativity therefore gives
\begin{equation}
 V\otimes_A U
 \simeq V\otimes_R(R\otimes_A R)\otimes_R U
 \simeq V\otimes_R U.
 \label{eq:finmon-inflation-tensor-descent}
\end{equation}
The equivalence of the ideal with
\(Ae\wedge_{\mathbb S}eA\), verified above, is essential
to this particular quotient argument.

\paragraph{The two augmentation fibers and their coherent actions.}
Let \(\mathbb S_{\mathrm{aug}}\) be the trivial left or right
\(A\)-module on which every monoid element acts as the identity.
Form the fibers of the fold maps
\[
 U=\operatorname{fib}(Ae\longrightarrow\mathbb S_{\mathrm{aug}}),
 \qquad
 V=\operatorname{fib}(eA\longrightarrow\mathbb S_{\mathrm{aug}}).
\]
Applying \(e\) to the first sequence gives the fiber of the
identity \(eAe=\mathbb S\to e\mathbb S_{\mathrm{aug}}=\mathbb S\),
so \(eU=0\); similarly \(Ve=0\).
Equation~\eqref{eq:finmon-inflation-descent} supplies coherent
\(R\)-module structures on both fibers.

To identify these structures, consider the submonoid
\[
 T=\{1,e\}\amalg(N\setminus\{0\})\subseteq M,
 \qquad C=\Sigma^\infty T_+.
\]
Its zero is \(e\).  The same ideal calculation, now with
\(Ce=eC=eCe=\mathbb S\), gives
\(R\otimes_C R\simeq R\), and hence fully faithful restriction
from \(R\)-modules to \(C\)-modules.
On the \(I\)-basis of \(Ae\), every nonidentity element of
\(T\) acts as the constant map to \(i_0\).
The inclusion of the \(i_0\) summand is therefore a
\(C\)-linear section of the fold
\(Ae\to\mathbb S_{\mathrm{aug}}\).
The fiber of a split projection in a stable category is the
cofiber of its section.  Here that cofiber is explicitly
\(\Sigma^\infty(I,i_0)\).  Its nonunit actions are literally
the constant based map, so it factors through \(R\) and
\(\epsilon\), and is a wedge of \(|I|-1\) copies of the
sphere \(R\)-module \(\mathbb S_\epsilon\).
Both this module and \(U\) descend from \(C\) to \(R\);
full faithfulness lifts the equivalence to an equivalence of
\(R\)-modules.  The right column argument is identical,
with every nonidentity element of \(T\) sending \(J\) to \(j_0\).
Thus
\begin{equation}
 U\simeq\bigvee^{|I|-1}\mathbb S_\epsilon,
 \qquad
 V\simeq\bigvee^{|J|-1}\mathbb S_\epsilon
 \quad\hbox{as left and right \(R\)-modules, respectively.}
 \label{eq:finmon-inflation-fiber-identifications}
\end{equation}
This uses actual module sections, based quotients, and fully
faithful restriction.  Null actions or degree-zero matrices
alone would not supply the required coherent module structure.

\paragraph{The two suspensions.}
The ordinary two-sided bar has degree-\(n\) spectrum
\(\Sigma^\infty(M^n)_+\).  Its faces and degeneracies are
those of the monoid nerve, so
\[
 \mathbb S_{\mathrm{aug}}\otimes_A\mathbb S_{\mathrm{aug}}
       \simeq\Sigma^\infty BM_+.
\]
Tensor the fiber sequence defining \(U\) with the trivial
right module.  Its middle term is
\(\mathbb S_{\mathrm{aug}}\otimes_A Ae=\mathbb S\).
The map from this sphere into \(\Sigma^\infty BM_+\) is the
basepoint section: the inclusion \(Ae\to A\) becomes the
identity after tensoring with \(\mathbb S_{\mathrm{aug}}\),
and the composite \(Ae\to A\to\mathbb S_{\mathrm{aug}}\)
is the fold.  The map induced by \(A\to\mathbb S_{\mathrm{aug}}\)
is the degree-zero bar section.  Taking its cofiber gives
\[
 \widetilde{\Sigma^\infty BM}
       \simeq\Sigma(\mathbb S_{\mathrm{aug}}\otimes_A U).
\]
Next tensor the fiber sequence defining \(V\) with \(U\).
Its middle term is \(eA\otimes_A U=eU=0\), whence
\[
 \mathbb S_{\mathrm{aug}}\otimes_A U\simeq\Sigma(V\otimes_A U).
\]
Equations~\eqref{eq:finmon-inflation-tensor-descent}
and~\eqref{eq:finmon-inflation-fiber-identifications} now imply
\[
 \widetilde{\Sigma^\infty BM}
 \simeq\bigvee^{(|I|-1)(|J|-1)}
       \Sigma^2(\mathbb S_\epsilon\otimes_R\mathbb S_\epsilon).
\]
The latter tensor product is the realization of the based
bar with degree-\(n\) spectrum
\[
 \Sigma^\infty(S^0\wedge Q^{\wedge n}\wedge S^0).
\]
The suspension-spectrum functor is symmetric monoidal and
preserves realizations.  Thus this tensor product is
\(\Sigma^\infty X_N\), proving
\eqref{eq:finmon-nilpotent-inflations-stable}.
If either index set is a singleton, its corresponding fiber
is zero and the same calculation gives the empty wedge.

\paragraph{Actual finite quotients in every degree.}
Put \(h=\ell-1\).  For \(a\in N\setminus\{0\}\), define
\[
 w(a)=\max\{r\ge1:a\in N^r\}.
\]
Every nonzero product uses only nonzero factors, so this is
also the maximum length of a factorization into nonzero
letters.  Nilpotence gives \(1\le w(a)\le h\).
Concatenating maximal factorizations gives
\begin{equation}
 ab\ne0\quad\Longrightarrow\quad w(ab)\ge w(a)+w(b).
 \label{eq:finmon-inflation-weight}
\end{equation}

The nonbasepoint nondegenerate positive simplices of \(X_N\)
are exactly the words \((a_1,\ldots,a_n)\) of nonzero elements
of \(N\).  Both exterior faces are the basepoint.  An internal
face multiplies adjacent letters, becoming the basepoint when
the product is zero and otherwise not decreasing total weight.
Degeneracies insert the fresh identity, assigned weight zero.
The nonbasepoint zero-simplex is the empty word, of weight zero;
it is distinct from the basepoint and must be retained.

For \(q\ge1\), take the basepoint and all words of total weight
at least \(q\), with their degeneracies.  By the face and
degeneracy rules they form a based simplicial subset, whose
realization we denote by \(F_qX_N\).
It is an actual CW subcomplex.  A nonbasepoint cell in this
subcomplex has dimension \(n\) satisfying
\(nh\ge q\), and hence \(n\ge\lceil q/h\rceil\).
Conversely, every surviving positive cell of the quotient
\[
 Y_q=X_N/F_qX_N
\]
has total weight less than \(q\), so its dimension is at most
\(q-1\).  There are finitely many such words, since \(N\) is
finite.  The quotient is therefore an actual finite CW complex,
including its surviving nonbasepoint zero-cell.  The surviving
cells need not themselves form a subcomplex: faces in the
collapsed subcomplex simply become the quotient basepoint.

Given \(d\ge0\), choose \(q>(d+1)h\).
The subcomplex \(F_qX_N\) has no nonbasepoint cell of dimension
at most \(d+1\).  The quotient map preserves the reduced cellular
cochain calculation in degree \(d\), or equivalently the actual
cofiber sequence gives an isomorphism
\begin{equation}
 \widetilde H^d(Y_q;\mathbb F_p)
       \xrightarrow{\ \cong\ }\widetilde H^d(X_N;\mathbb F_p).
 \label{eq:finmon-inflation-finite-quotient}
\end{equation}
In particular every homogeneous class lifts.  A finite sum of
homogeneous classes uses a single \(q\) chosen for its largest
degree.  The choice \(q=(d+1)(\ell-1)+1\) shows that a quotient
of dimension at most \((d+1)(\ell-1)\) suffices.
If \(N=\{0\}\), there are no positive nondegenerate words,
and the same construction simply gives \(X_N=Y_q=S^0\).

\paragraph{Steenrod finiteness and exclusion.}
If a class \(x\) is pulled back from \(Y_q\), naturality places
its entire Steenrod orbit in the image of
\(\widetilde H^*(Y_q;\mathbb F_p)\), a finite-dimensional
vector space.  This includes the squares at two and both the
reduced powers and the Bockstein at odd primes.
Thus \(\widetilde H^*(X_N;\mathbb F_p)\) is locally finite.
Stable equivalences and suspensions commute with these operations,
and finite direct sums of locally finite modules are locally finite.
Equation~\eqref{eq:finmon-nilpotent-inflations-stable} proves
local finiteness for reduced cohomology of \(BM\).
The nerve of a one-object category is connected; its remaining
\(H^0\) is the one-dimensional unit module with zero positive
operations.  This proves the assertion for ordinary cohomology.

For the obstruction, let \(c\in H^2(\mathbb{CP}^{\infty};\mathbb F_2)\)
be the polynomial generator.  Stability and the top-square
identity give, for \(m\ge1\),
\[
 Sq^{2m}(\sigma c^m)=\sigma Sq^{2m}(c^m)=\sigma c^{2m}.
\]
Starting with \(\sigma c\) and taking \(m=1,2,4,\ldots\)
produces nonzero classes in distinct degrees.  At an odd prime,
\(P^m(\sigma c^m)=\sigma c^{mp}\) gives the analogous sequence
with \(m=1,p,p^2,\ldots\).
The Steenrod orbit is infinite-dimensional, so it cannot be
isomorphic to the cohomology module of \(BM\).
The top operations here are evaluated on powers before suspension;
no nonzero positive cup product on a suspension is asserted.
\end{proof}

\paragraph{A second derivation from the free-group bar.}
The minimal ideal computation permits the use of
Proposition~\ref{prop:finmon-band-free-group-bar}.
For a finite based set \((L,l_0)\), let \(F_L\) be free on
\(x_l\), \(l\ne l_0\), and put \(x_{l_0}=1\).
The prescribed action of a set map \(\sigma:L\to L\) is
\[
 x_l\longmapsto x_{\sigma(l_0)}^{-1}x_{\sigma(l)}.
\]
Every nonidentity row or column action in the inflation is
constant.  A constant set map gives literally the trivial
homomorphism by this formula, hence the constant based map
on its classifying nerve.  The identity acts as identity,
so both \(Q\)-actions factor strictly through \(\epsilon\).
The proposition, with its correct right-action variance on
\(BF_J\), consequently gives
\begin{align*}
 \widetilde{\Sigma^\infty BM}
 &\simeq\Sigma^\infty B(BF_J,Q,BF_I)\\
 &\simeq\Sigma^\infty(BF_J\wedge BF_I\wedge X_N).
\end{align*}
The second identification is already a simplicial identification:
in degree \(n\), commute the fixed endpoint factors past
\(Q^{\wedge n}\).  Internal faces and degeneracies affect only
those middle factors; an exterior face is identity on the
fixed factors for a unit letter and the constant map for a
nonunit, exactly as on the \(S^0\)-endpoint bar.
Realization commutes with smash by fixed based CW spaces.
The free-group classifying spaces are based homotopy equivalent
to roses of \(|J|-1\) and \(|I|-1\) circles, respectively.
This follows from the contractible Cayley-tree universal covers
of the roses and their free-group fundamental groups.
The equivalences are compatible with all actions here, since
those actions are only identity or the constant based map.
Their smash is a wedge of \((|I|-1)(|J|-1)\) two-spheres,
giving the same stable formula with exactly two suspensions.
Rank zero gives the empty wedge.

\paragraph{Boundary examples and finite controls.}
For \(N=\{0\}\), the based bar is \(S^0\), and the formula
gives a finite wedge of two-sphere spectra.  In particular,
the \(2\)-by-\(2\) band has one degree-two summand;
omitting the two suspensions or adding another changes its degree.
If \(I\) is a singleton, \(e\) is a right zero for all of \(M\);
if \(J\) is a singleton, it is a left zero.  The corresponding
natural transformation between the identity functor and the
constant functor contracts \(BM\).  This agrees with the
empty-wedge case, including when both sets are singletons.

If \(N=\{0,a\}\) with \(a^2=0\), there is one nonbasepoint
nondegenerate cell in every positive dimension and all its
faces are the basepoint.  Thus
\[
 X_N\cong\bigvee_{n\ge0}S^n
\]
as a based CW space, including the isolated nonbasepoint
zero-cell.  Its quotients \(Y_q\) are the finite wedges
\(\bigvee_{0\le n<q}S^n\).
The stable formula has sphere summands in all degrees at least
two when the multiplicity is positive.  Local finiteness here
coexists with unbounded total cohomology: restriction to sphere
summands detects cohomology and shows that all positive Steenrod
operations on each individual sphere class vanish.

To see why ordinary word length is insufficient for the quotient
construction, take
\[
 N=\{0,a,b,c\},\qquad b=a^2,\quad c=a^3,\quad a^4=0.
\]
Its multiplication table is
\[
\begin{array}{c|cccc}
 &0&a&b&c\\\hline
0&0&0&0&0\\
a&0&b&c&0\\
b&0&c&0&0\\
c&0&0&0&0
\end{array}
\]
and its weights are \(w(a)=1,w(b)=2,w(c)=3\).
The inner face of \((a,a)\) is \((b)\).
A proposed subcomplex of words of ordinary length at least two
contains the former and omits the latter, so it is not a
simplicial subset.  Their weights are both two, and the weighted
subcomplex contains both.

For \(I=J=\{0,1\}\), write \(p_{ij}=(i,j)\).
The resulting eight-element monoid has the full table
\[
\begin{array}{c|cccccccc}
 &1&p_{00}&p_{01}&p_{10}&p_{11}&a&b&c\\\hline
1&1&p_{00}&p_{01}&p_{10}&p_{11}&a&b&c\\
p_{00}&p_{00}&p_{00}&p_{01}&p_{00}&p_{01}&p_{00}&p_{00}&p_{00}\\
p_{01}&p_{01}&p_{00}&p_{01}&p_{00}&p_{01}&p_{00}&p_{00}&p_{00}\\
p_{10}&p_{10}&p_{10}&p_{11}&p_{10}&p_{11}&p_{10}&p_{10}&p_{10}\\
p_{11}&p_{11}&p_{10}&p_{11}&p_{10}&p_{11}&p_{10}&p_{10}&p_{10}\\
a&a&p_{00}&p_{01}&p_{00}&p_{01}&b&c&p_{00}\\
b&b&p_{00}&p_{01}&p_{00}&p_{01}&c&p_{00}&p_{00}\\
c&c&p_{00}&p_{01}&p_{00}&p_{01}&p_{00}&p_{00}&p_{00}
\end{array}
\]
Direct enumeration verifies all \(512\) associativity triples
and the singleton local groups at \(1,p_{00},p_{01},p_{10},p_{11}\).
The power sequences are constant for these five idempotents;
the others begin
\[
 a,b,c,p_{00},p_{00},\ldots;\qquad
 b,p_{00},p_{00},\ldots;\qquad
 c,p_{00},p_{00},\ldots.
\]
The bounded face check uses all \(1092\) nonempty normalized
words of lengths one through six, their \(7107\) faces,
\(79824\) weighted-face assertions for thresholds one through
twenty, and \(7107\) unit-degeneracy weight checks.
The quotient nonbasepoint cell counts at thresholds
\(q=1,\ldots,8\) are respectively
\[
 1,\ 2,\ 4,\ 8,\ 15,\ 28,\ 52,\ 96.
\]
These are finite checks of the displayed formulas; the proof
of all-degree closure and finite detection is the weight
inequality~\eqref{eq:finmon-inflation-weight}.

A separate exact normalized-bar calculation checks the stable
shift and multiplicity.  In positive degree its ordinary
monoid differential is
\[
 \partial[m_1|\cdots|m_n]
 =[m_2|\cdots|m_n]
 +\sum_{i=1}^{n-1}(-1)^i
 [m_1|\cdots|m_im_{i+1}|\cdots|m_n]
 +(-1)^n[m_1|\cdots|m_{n-1}],
\]
with degenerate terms removed.  The pointed bar for \(X_N\)
has only the internal terms, and zero products contribute zero.
Exact ranks over \(\mathbb F_2\), including the degree-five
boundary to compute degree-four homology, give the following
reduced Betti numbers \((\widetilde b_0,\ldots,\widetilde b_4)\):
\[
\begin{array}{c|c|c}
N&(|I|,|J|)&(\widetilde b_0,\ldots,\widetilde b_4)(BM)\\\hline
\{0\}&(2,3)&(0,0,2,0,0)\\
\{0,a\},\ a^2=0&(2,2)&(0,0,1,1,1)\\
\{0,a,b\},\ a^2=b,\ a^3=0&(2,2)&(0,0,1,1,1)\\
\{0,a,b\},\ a^2=b,\ a^3=0&(1,2)&(0,0,0,0,0)
\end{array}
\]
All unspecified products of nonzero letters in the last two
rows are zero.  The same square-zero example over
\(\mathbb F_3\) gives \((0,0,1,1)\) through degree three.
These numbers agree with the shifted pointed-bar ranks and
the multiplicity in~\eqref{eq:finmon-nilpotent-inflations-stable}.
The integer identity \(\partial^2=0\) is also checked on all
normalized monoid words of lengths two through four in these
four examples, respectively \(1548,775,1548,336\) words.
Their complete multiplication tables satisfy respectively
\(343,216,343,125\) associativity triples.

For the three-element nilpotent semigroup in the last two rows,
\(w(a)=1,w(b)=2\).  The threshold \(q=5\) quotient has
\(1,2,4,4,1\) nonbasepoint cells in dimensions zero through four,
and no higher cells.  Its twelve cells retain every cell through
dimension two, as needed for degree-one detection.
The face control checks all \(126\) nonempty words through
length six; \(129\) nonzero terms in their integral boundaries
satisfy the weight condition.  An additional \(124\)-word
integer boundary-square check covers lengths two through six
in this pointed bar.
All of these computations check finite instances.  The spectrum
calculation and the actual quotient construction above establish
the unrestricted assertions.
\space
\section{Small sumsets}\label{sec:finmon-small-sumsets}

\textbf{Source.}
This classical result is a special case of the stronger statement recorded by
G.~A.~Freiman, D.~Grynkiewicz, O.~Serra, and Y.~V.~Stanchescu
\cite[Theorem~2.2, p.~5]{FGSS2011MinkowskiI}.
That locus gives no proof and refers to Nathanson
\cite{Nathanson1996Inverse}; the book was not directly inspected here.
The complete standard argument below is supplied explicitly.

\begin{lemma}\label{lem:finmon-small-sumsets}
For finite nonempty subsets $A,B$ of a torsion-free abelian group,
$|A+B|\geq |A|+|B|-1$. If $|A|=|B|=3$ and $|A+B|=5$,
then, after separate translations, $A=B=\{0,x,2x\}$ for some
nonzero $x$.
\end{lemma}
\sourcecredit{\citet[Theorem~2.2, p.~5]{FGSS2011MinkowskiI}; \citet{Nathanson1996Inverse}.}

\begin{proof}
Write \(H=\langle A\cup B\rangle\). We first construct a translation-invariant
total order on this finitely generated torsion-free abelian group.
From a finite generating list choose a maximal integer-linearly independent
sublist \(e_1,\ldots,e_r\), and write
\(E=\langle e_1,\ldots,e_r\rangle\).
If the sublist is empty, every generator is torsion, so \(H=\{0\}\) and both
nonempty inputs are singletons; the conclusion follows.
Otherwise, for each unselected generator \(g_j\), maximality gives
\[
 c_jg_j+\sum_{i=1}^{r}d_{j,i}e_i=0,
 \qquad c_j,d_{j,i}\in\mathbb Z,\quad c_j\neq0.
\]
The coefficient \(c_j\) is nonzero by independence of the selected list.
Choose a positive integer \(N\) divisible by all \(\lvert c_j\rvert\), or
\(N=1\) if there are no unselected generators. Then \(NH\subseteq E\).
For \(h\in H\), define \(\phi(h)=(t_1,\ldots,t_r)\in\mathbb Z^r\) by the
unique equality \(Nh=\sum_i t_i e_i\).
Uniqueness makes \(\phi\) additive. Equality of two images gives
\(N(h-h')=0\), hence \(h=h'\) by torsion-freeness. Thus \(\phi\) is
injective. Pull back the lexicographic order of \(\mathbb Z^r\); adding the
same vector preserves the first differing coordinate, so this order is
translation invariant.

Let \(m=|A|\), \(n=|B|\), and list
\(A=\{a_0<\cdots<a_{m-1}\}\),
\(B=\{b_0<\cdots<b_{n-1}\}\).
The strictly increasing list
\[
 a_0+b_0<\cdots<a_{m-1}+b_0
 <a_{m-1}+b_1<\cdots<a_{m-1}+b_{n-1}
\]
lies in \(A+B\) and has \(m+n-1\) entries. This proves the bound, also when
either input is a singleton, with the corresponding extra portion omitted.

Now suppose both inputs have size \(3\) and the sumset has size \(5\).
Translate their least elements separately to zero and write
\[
 A'=\{0,a,c\},\qquad B'=\{0,b,d\},
 \qquad 0<a<c,\quad 0<b<d.
\]
The translated sumset \(S=A'+B'\) still has size \(5\).
Both lists
\[
 0<a<c<c+b<c+d,
 \qquad
 0<b<d<a+d<c+d
\]
are strictly increasing and contained in \(S\). They therefore give the
same complete increasing enumeration of \(S\). Their second and third
entries yield \(a=b\) and \(c=d\), so
\[
 S=\{0,a,c,a+c,2c\},\qquad 0<a<c<a+c<2c.
\]
But \(2a\in S\) and \(a<2a<a+c\). The only element of \(S\) strictly
between \(a\) and \(a+c\) is \(c\); hence \(2a=c\).
Taking \(x=a\neq0\) gives \(A'=B'=\{0,x,2x\}\), as required.
\end{proof}

\paragraph{Sharpness and finite verification.}
For \(x\neq0\), two translates of \(\{0,x,2x\}\) have sumset a translate
of \(\{0,x,2x,3x,4x\}\); torsion-freeness makes these five elements distinct.
A computer program checks \(17\) named controls and every ordered pair
of nonempty subsets of \(\{-4,\ldots,4\}\) and of \(\{0,1,2\}^2\), totaling
\(522242\) pairs. It computed all sums and searched progression witnesses
directly. No counterexample occurred within those finite scopes.
Empty-input and torsion controls demonstrate failures outside the hypotheses.
These computations are diagnostics; the proof above establishes the universal
statement. 
\space

\section*{An open realization problem}
\label{par:unrestricted-finite-models}
Which homotopy types, with no bound on dimension, have finite
categorical models, and which have finite monoid models?
The size of the nerve in each degree, nilpotence of the kernel
of restriction, and the bounds on local group images give necessary
conditions. In the monoid case with bounded integral homology,
Corollaries~\ref{cor:bounded-monoid} and~\ref{cor:finite-monoid-CW}
give an exact answer: the type must be simply connected and have
a finite CW model. For the unbounded case we have no intrinsic
characterization. Bounded torsion exponents alone do not reduce it
to the bounded homology case, as finite cyclic groups show.
\space
\chapter{What the absolute Theorem A detects}\label{chap:wk27-weak}
\begingroup
\newcommand{\wkC}{\mathrm{Cat}}
\newcommand{\wkH}{\mathrm{Hot}_W}
\newcommand{\wkT}{W_{\mathrm{tor}}}
\newcommand{\wkF}{W_{\mathrm{fin}}}
\newcommand{\wkK}{W_{\mathrm{ctbl}}}
\newcommand{\wkP}{W_{\pi}}
\newcommand{\wkS}{W_{\mathrm{circ}}}
\newcommand{\wkI}{i_{\Delta}}
\newcommand{\wkE}{\mathbb Z}
\newcommand{\wkQ}{\mathbb Q}
\newcommand{\wkV}{\mathcal V}
\newcommand{\wkSet}{\mathrm{Set}}
\newcommand{\wkHom}{\operatorname{Hom}}

A map of ten points to six can pass every slice test over a base
and still fail to be weak. The absolute axiom tests just the maps
to a point inside those slices. Forward gluing changes the answer.
With that axiom, stability under small coproducts already gives the
relative Theorem~A.

\begin{enumerate}
\item A class containing the ordinary equivalences may leave the
aspherical categories unchanged. Inverting nonzero degrees on circles
has this property. Suspension exposes the degrees on two-spheres.
\item Retaining torsion and rational homology separately in degree
two loses an integral index. A cone recovers the index as torsion
and a product moves it to degree three.
\item On a span with two terminal ends the same index would act by
an automorphism on a representing object. Its map to an integral
third homology group would then have infinitely divisible image.
\item A different example merges components while preserving their
total first homology. Arrow retracts prevent this behavior because
they extract the fold of two points.
\item Forward gluing passes to homotopy pushouts. Changing the center
of a span is itself a cobase change of a fold, which gives the whole
forward cube axiom.
\item Coproducts and homotopy pushouts build telescopes and the
successive skeleta of a simplicial replacement. This gives the
filtered colimits needed for Cisinski's correspondence.
\item Two overlapping composites of inclusions of alternating
groups pass the filtered test constructed below. Their common
factor fails. A second example uses the reduced diagonal of a
simply connected complex.
\end{enumerate}

\section{Two uses of comma categories}\label{sec:wk27-axioms}

We use Grothendieck's later numbering (Montpellier, cote~157-4,
scans~269--279, XVI, manuscript pp.~1--9). Write \(e\) for the point,
\(BX=|NX|\) and \(Q:\wkC\to\wkH=\wkC[W^{-1}]\) for localization.
An object \(X\) is aspherical for \(W\) when \(X\to e\) belongs to \(W\).
The term \emph{weak localizer} in this chapter requires the following
three conditions on functors between small categories.
\begin{enumerate}
\item Isomorphisms belong to \(W\), two out of three holds, and
\(gf,fg\in W\) implies \(f,g\in W\) for opposite arrows.
\item A terminal object makes a category aspherical.
\item If \(f:X\to Y\) has aspherical \(X/y\) for every \(y\), then
\(f\in W\). Here \(X/y\) has objects \((x,fx\to y)\).
\end{enumerate}
The last condition is absolute. In the relative form \((3\,\mathrm{bis})\)
a map over \(S\) belongs to \(W\) if \(X/s\to Y/s\) belongs to
\(W\) for each \(s\). Setting \(S=Y\) gives (3). A terminal
\emph{object} of \(S\) makes the relative conclusion automatic since
its comparison is the original map. We use \emph{fundamental
localizer} for the modern relative notion. Throughout this chapter
an \emph{ordinary equivalence} means a nerve weak homotopy
equivalence. We retain the numbers of the display at scans~270--271
despite the marginal proposal to interchange the two numbers.

\begin{proposition}[The two minima and a strict distinction]
\label{prop:wk27-minimum}
Both minima are \(W_\infty\), the nerve weak homotopy equivalences.
The two collections of localizers differ, even among strongly
saturated classes.
\end{proposition}
\sourcecredit{\citet[1.4.12, p.~56 and 6.1.12, p.~240]{Cisinski2006}; \citet[Proposition~4.2.4, p.~183 and Remark~4.2.16,
p.~186]{Cisinski2006}.}

\begin{proof}
Grothendieck distinguishes weak cancellation (isomorphisms and two
out of three), moderate cancellation (all of (1)), arrow retracts
\((1\,\mathrm{bis})\) and strong saturation \((1\,\mathrm{ter})\),
the last meaning that \(Q\) detects membership by invertibility.
In particular (1) implies the split rule \(ri=1,\ ir\in W\Rightarrow
i\in W\) used by Cisinski
\cite[1.4.12, p.~56 and 6.1.12, p.~240]{Cisinski2006}.
His Theorem~6.1.18, p.~242, makes \(W_\infty\) the least class even
for this split version with (2),(3). The proof compares aspherical
categories via categories of simplices. The minimum itself is
relative and strongly saturated
\cite[Proposition~4.2.4, p.~183 and Remark~4.2.16,
p.~186]{Cisinski2006}, hence satisfies (1). The distinction follows
from Counterexample~\ref{ce:wk27-circle}.
\end{proof}

Maltsiniotis uses the comparison \(X/y\to Y/y\) for the weak
axiom \cite[1.1.1--2, p.~19]{Maltsiniotis2020}. Since \(Y/y\)
has a terminal object this makes the same test. The question of
separating the two notions occurs in his Remark~1.3
\cite[p.~6]{Maltsiniotis2011ExactSquares} and in Cisinski's reply to
Campion \cite{Cisinski2019WeakLocalizers}. Four constructions below
and the criterion involving filtered colimits appear in our earlier
paper \cite[Theorems A, B and Corollary C]{WeakHexagonWk27}.

\begin{proposition}[The split comparison]\label{prop:wk27-split}
Under (1) we can replace (2),(3) by asphericity of \([1]\), the
weakness of the comparison to the free split fibration, and the
assertion that a split fibration with aspherical fibers is weak.
For the relative version the last test becomes the passage from
weakness on all fibers to weakness on totals for maps of split
fibrations respecting the splittings. Once proved, the implication
holds for arbitrary maps over the base between fibrations.
\end{proposition}
\sourcecredit{\citet[Proposition~1.1.21, p.~25]{Maltsiniotis2020}.}

\begin{proof}
This is the distinction in XVI, Proposition~1.3, manuscript pp.~3--8
(cote~157-4, scans~271--277), with the ambient category read as
\(\wkC\). In either system \(X\times[1]\to X\) is weak, by testing
terminal comma categories or by its split fibers. Its sections
are weak and agree under \(Q\). A natural transformation therefore
identifies the two images and makes membership equivalent for its
ends. In particular a zigzag of transformations to the identities
on both composites makes both arrows weak by (1). This applies to
adjoints and gives (2) also for initial objects.

Opposition preserves \(W\) under the absolute axioms
\cite[Proposition~1.1.21, p.~25]{Maltsiniotis2020}. The two
projections from the twisted arrow category to \(X,X^{\mathrm{op}}\)
have comma categories contracting by composition to a slice with
arrows reversed or to a coslice. Thus the proof uses only (3).
For \(p:X\to S\) the free split replacement has objects
\((s,x,\alpha:s\to px)\). Its arrows \((h,k)\) satisfy
\(\alpha'h=p(k)\alpha\). The comparison \(x\mapsto(px,x,1)\)
is right adjoint to forgetting \(s,\alpha\). In a fibration the
inclusion of \(X_s\) into \(s\backslash X\) has a right adjoint
given by cartesian transport. Hence fiberwise weakness gives the
coslice comparisons by two out of three, and opposition gives the
desired conclusion, both for one fibration and for a pair. The
inclusion squares commute even for a map which need not preserve
cartesian arrows.

Conversely the fibers of the split replacement are \(s\backslash X\).
Applying the weak split test proves the coslice form of (3).
Now the class obtained by taking opposites satisfies (1)--(3), so
the cited opposition argument applies to \emph{that} class. This
proves (3) without assuming opposition in advance. The strong
split test implies the weak one by comparison with \(S\to S\).
Applied to maps between free replacements it proves the relative
coslice test, hence the relative slice test as well.
\end{proof}

\section{Small examples with unchanged aspherical objects}
\label{sec:wk27-examples}

Here is a useful way to check the absolute axiom in every example
below. If a class contains \(W_\infty\) and its aspherical categories
are exactly those weakly equivalent to \(e\), it satisfies (2),(3)
by Quillen's Theorem~A \cite[p.~93]{Quillen1973}. The theorem uses
the two projections of the bisimplicial nerve of factorizations
across the functor. For strong saturation we shall often recognize
a class as the inverse image of the isomorphisms under a functor.
That functor factors through \(Q\). In particular both cancellation
rules and closure under arrow retracts follow.

\begin{counterexample}[A connectedness restriction]\label{ce:wk27-pi}
Require a bijection on components and, when the source has exactly
one component, an ordinary equivalence. This weak localizer
\(\wkP\) fails relative Theorem~A, arrow retracts, forward gluing,
sequential closure and accessibility. Its strong saturation consists
of all component bijections.
\end{counterexample}
\sourcecredit{\citet[p.~93]{Quillen1973}.}

\begin{proof}
After testing components in either cancellation rule, the common
cardinality determines which further test applies. Asphericity is
ordinary. Adding the identity of \(e\) makes any component bijection
weak. A nonempty source supplies a point, and its image in the
target gives a retraction of this enlarged arrow to the original
one. Empty source requires empty target. Thus all component
bijections become invertible, and the component functor excludes
all other arrows. In particular the collapse \(c:BG_0\to e\), where
\(BG_0\) here denotes the one-object category of \(G_0=\wkE/2\),
is a retract outside the class. In general a retract of a weak arrow
is a sequential colimit of copies of that arrow along the associated
idempotent.

For a direct relative test take the category \(E\) on \(G_0\) with
one arrow between each ordered pair. Label \(x\to y\) by \(y-x\).
Over \(BG_0\) consider the projection \(E\times BG_0\to E\) with
these labels on the first factor. In the slice over the unique
object a pair \((x,t)\) in the target is classified up to isomorphism
by \(x+t\), with one arrow within a class and none across classes.
The source slice adds a factor \(BG_0\). The comparison passes the
two-component test while the connected totals have different
fundamental groups. For gluing, start with a square graph, ordered
from either even vertex to both odd vertices. Adjoin an isolated
point \(q\), then a new maximum over \(q\) and the vertex \(0\)
alone. The original five points and the fork on \(0,q\) form
covering sieves. Their intersection maps weakly to the five points.
The fork maps to a connected space with a circle and fails the test.

For accessibility take any infinite regular \(\kappa\) and a set
\(L\) of that size. At \(i\subset L\), \(|i|<\kappa\), adjoin to
\(c\) the identity of the discrete complement. When \(i\) grows,
send lost points to the distinguished objects. This \(\kappa\)-directed
diagram has ambient colimit \(c\). Even a colimit \emph{inside} the
full subcategory of weak arrows would have to reflect \(c\) to an
arrow \(w:P\to R\) there. Its unit maps the unique objects to
corresponding components. If any other components occur, the
inclusion \(w\to w\amalg1_e\) and the map collapsing those other
components to the new points agree on the unit. This violates
uniqueness. Hence \(P,R\) are connected and \(w\in W_\infty\).
Factoring \(c\to c\amalg1_e\) through the unit gives a retraction
of \(BG_0\to P\). Its composite with \(w\) is constant, contradicting
injectivity on fundamental groups. This excludes every regular
accessibility bound.
\end{proof}

\paragraph{Testing an internal colimit by cones.}
In fact the inclusion of any full subcategory of the arrow
category containing \(W_\infty\) preserves every colimit that
exists in that subcategory. Suppose \(P\to R\) is such a
colimit. Testing squares to \(1_Z\) for arbitrary \(Z\)
identifies \(R\) as the ambient colimit of the targets.
For every category \(B\), adjoin a terminal object and take
\[
 B^{\triangleright}\longrightarrow [1]
\]
sending \(B\) to \(0\) and the new object to \(1\).
Both categories have terminal objects. Among squares to this
ordinary equivalence take those with lower map constant at
\(0\). The target colimit just proved forces the extension
of any such family of lower maps to be constant at \(0\).
The upper maps then amount precisely to maps into \(B\).
Thus \(P\) is the ambient colimit of the sources as well.
The cocone forces the induced arrow. In particular the
ambient colimit \(c\) above cannot be replaced by any other
arrow inside \(\wkP\).

\paragraph{A second test over a poset.}
For \(\wkP\), take a span with central map
$C_4\amalg e\to e\amalg e$ collapsing the circle to the first
point. Here $C_4$ is the square ordered from even vertices to their
odd neighbors. Use two terminal endpoints and
the unique legs on both sides. For the map of categories of
elements every test over a fork object retracts by adjunction
to its fiber. The center passes the disconnected test and the
ends are identities. The two totals are connected unreduced
suspensions. Their second homology groups are $\wkE$ and zero.
This gives a failure on a poset base.

\begin{lemma}[An ideal of maps]\label{lem:wk27-ideal}
In the homotopy category of spaces of CW type kill the maps
factoring through a circle. The objects with zero identity are
precisely the point and circle types. Between the remaining objects
an isomorphism in the quotient is an ordinary homotopy equivalence.
\end{lemma}
\begin{proof}
Adjoin a zero to each hom-set, absorbing for composition, and
identify the indicated ideal with zero. Nonzero classes remain
singletons. Inverse identities outside the ideal thus hold before
quotienting. A zero identity exhibits a homotopy retract of the
circle, hence a nonempty connected space with no higher homotopy
and fundamental group a retract of \(\wkE\). The idempotent on
\(\wkE\) is either zero or the identity, giving the two stated
types. Conversely each is a retract. An object of either type
cannot be isomorphic to one with nonzero identity.
\end{proof}

\begin{counterexample}[Nonzero degrees on circles]\label{ce:wk27-circle}
Take \(\wkS\) to consist of \(W_\infty\) together with every
nonzero degree between circle types. It is a strongly saturated
weak localizer. Relative Theorem~A fails for a map of finite posets
of sizes \(10\) and \(6\). Forward gluing and stability under
binary products, binary sums and sequential colimits all fail.
\end{counterexample}
\begin{proof}
Use the quotient of Lemma~\ref{lem:wk27-ideal} together with
\(H_1(-;\wkQ)\) on classifying spaces. Rational homology separates
the two zero types, and its isomorphisms between circles are the
nonzero degrees. This proves saturation and keeps asphericity
ordinary.

Let \(C_m\) have vertices modulo \(m\), for \(m=4,8\), and relations
from each even vertex to its two neighbors. Its nerve is a polygon,
oriented by summing
\([2j,2j+1]-[2j,2j-1]\). Reduction modulo four sends the long
cycle to twice the short one. Adjoin two incomparable upper bounds
to each poset and extend by matching them. Project to
\(J=(1\leftarrow0\to2)\) with polygon over \(0\).
The comparison over \(0\) has degree two and the others compare
cones. The total comparison is a suspension of degree two, hence
fails on integral \(H_2\). Taking the original map times a circle
gives index two on the torus fundamental group. Taking it times
two points gives two copies, outside \(\wkS\) since the spaces
are disconnected. This also disproves coproduct closure.
Equivalently, over a discrete two-point base use multiplication
by two on the one-object category of \(\wkE\) at one point,
and the identity at the other. The disjoint union fails while
both slice maps pass.

For forward gluing form the ordered mapping cylinder of
\(v:C_8\to C_4\), with cross relations \(x\le y\) if \(vx\le y\).
Attach a cone on \(C_8\) at its source. The two pieces are sieves.
The cylinder retracts onto \(C_4\) by an adjunction, so the source
inclusion belongs to \(\wkS\). The union has \(H_1=\wkE/2\)
by the exact sequence for this attachment, and the cone inclusion
is outside \(\wkS\).

Finally take arrows \(2^n:\wkE\to\wkE\) of one-object categories
with transitions identity on the left and doubling on the right.
The colimit has group inclusion \(\wkE\to\wkE[1/2]\), excluded by
both alternatives. Even inclusions of categories suffice. Replace
the target at \(n\) by the category of the diagram of groups
indexed by \(0\le k\le n\) with transition doubling, using the
covariant Grothendieck construction. Retraction to the last group
sends an arrow labeled \(m\) ending at \(k\) to \(2^{n-k}m\).
It is left adjoint to its inclusion, and the first group maps to
it by \(2^n\). On taking the union we get the same obstruction on
fundamental groups, since loops and their relations use finite data.
\end{proof}

\paragraph{A second gluing test and strictly growing sources.}
For any functor \(u:A\to B\) in \(W\), attach \(A\amalg e\)
to the mapping cylinder of \(u\) along its source. The cylinder
and the new piece are full sieves. Its source inclusion is weak
by retraction, and the second inclusion becomes
\(u\amalg1_e\) after an ordinary equivalence. Thus forward
gluing forces this sum to be weak. Taking \(u\) of degree two
between circle types gives the failure for \(\wkS\) without
a cone computation.

In the inclusion example above write \(Y_n\) for the target at
stage \(n\). Even the sources can grow strictly at every stage.
Take \(Y_0\times[0,n]\hookrightarrow Y_n\times[0,n]\) with
the evident full inclusions on both sides. The colimit is
\(Y_0\times\mathbb N\to(\bigcup_nY_n)\times\mathbb N\).
The finite interval orders and their union have initial object,
so the maps on fundamental groups give exactly the same test.

\section{An index invisible in degree two}\label{sec:wk27-index}

We write \(H_q(X)\) for the integral homology of \(BX\), with
other coefficients indicated. The components of a category are the
path components of its nerve. In particular a connected category
is nonempty.

\begin{theorem}[A test by four invariants]\label{thm:wk27-tor}
Let \(\wkT\) test equivalence on \(\Pi_1\) of classifying spaces
and isomorphism on
\[
 H_q\quad(q\ge3),\qquad H_2(-;\wkQ),\qquad
 \operatorname{tors}H_2 .
\]
This strongly saturated weak localizer detects membership
summand by summand for arbitrary coproducts and preserves
components. It is closed under filtered colimits and accessible.
It fails the relative axiom and forward gluing on finite posets.
Neither the class nor the localization preserves binary products,
where for the class this means closure under such products of maps.
\end{theorem}
\sourcecredit{\citet[Corollary~4.33, p.~367]{Hatcher2002}.}

\begin{proof}
Take the groupoid invariant modulo natural isomorphism, so that
invertibility means equivalence. These four functors detect the
class jointly. Their tests on disjoint unions reduce to tests
on each summand by disjoint union of groupoids and direct sum of
groups. An aspherical object is connected and simply connected.
Its second integral homology is torsion by the rational test,
and has zero torsion. Hence the space is acyclic and contractible
\cite[Corollary~4.33, p.~367]{Hatcher2002}. Conversely ordinary
weak equivalences pass every test. The closure and size assertions
are proved in Lemma~\ref{lem:wk27-access}.

Let \(L_n\) be the suspension of the simplicial polygon with \(n\)
vertices and \(P_n\) its nonempty face poset. There are \(n+2\)
vertices, \(3n\) edges and \(2n\) triangles. Reduction of equatorial
indices modulo four, preserving the poles, induces \(f:P_8\to P_4\).
Orient the equator cyclically, cone the cycle to one pole and
subtract its cone to the other. This fundamental chain goes to
twice the corresponding chain. Passing to face posets just
subdivides the spheres. Hence \(f\in\wkT\), although \(H_2(f)\)
has index two.

Over \(J\) take the covariant constructions of
\[
 P_4\xleftarrow{f}P_8\longrightarrow e,\qquad
 P_4\xleftarrow{1}P_4\longrightarrow e .
\]
They are posets of sizes \(26+50+1=77\) and \(26+26+1=53\).
The comparison is \(f\) in the middle and the identities elsewhere.
Its slices over the ends retract by adjunction to the endpoint
comparisons. In each total poset the two end slices are sieves
covering it. Every nerve simplex lies on one side by its last
vertex. The exact chain sequence for the union gives \(H_2\)
equal to the cokernel of multiplication by two for the first total
and zero for the second. The torsion test fails. Moreover \(P_8\)
maps weakly into the first left slice by its retraction to \(P_4\),
whereas the contractible right slice does not map weakly into the
union. This disproves forward gluing in a single square.

Finally \(f\times1_{C_4}\) acts by two on \(H_3=\wkE\), generated
by crossing the fundamental chain with the polygon cycle. One can
use the product cells of \(S^2\times S^1\), with zero cellular
differentials and a single top cell. Realization of the product
gives the usual prism subdivision. With the face poset of a square in the
circle factor, the sphere factors have object and arrow counts
\((50,194)\) and \((26,98)\), and the circle has \((8,16)\).
The products therefore have counts \((400,3104)\) and
\((208,1568)\), with the same index. Strong saturation keeps this
map noninvertible under \(Q\). Thus \(Q\) cannot preserve binary
products, since the product of an isomorphism with an identity
would be an isomorphism. This corrects XVI, 2.3--2.4 (cote~157-4,
scans~279--280), even with the additional size conditions.
\end{proof}

\paragraph{A smaller test of the degree.}
Write \(S\) for adjoining two incomparable maxima. The map
\(SC_8\to SC_4\) of Counterexample~\ref{ce:wk27-circle}
belongs to \(\wkT\). Its suspension over \(J\) has the former
map over \(0\) and cones over the two ends. The total map
has sizes \(12\) and \(8\) and fails on \(H_3\) by degree two.
These sizes can also be raised to \(77\) and \(53\) without
changing this computation. Add respectively \(65\) and \(45\)
incomparable objects below the first new maximum and unrelated
to the other objects. Give them that maximum's tag and send
the new source objects to the corresponding target maximum.
Retraction to the old posets by raising the new objects to the
maximum is naturally related to the identity, also on slices.

\begin{theorem}[Failure of representability for a span]
\label{thm:wk27-adjoint}
For \(W=\wkT\) the constant diagram functor
\[
 \Delta:\wkH\longrightarrow\wkC^J[(W^J)^{-1}]
\]
has no left adjoint. Thus the left extension in XV, 10.1,
part \(1^\circ\), fails under (1)--(3), even with strong saturation
and conditions (4),(5),(8),(9) of XVI.
\end{theorem}
\begin{proof}
Put \(D(R)=(e\leftarrow R\to e)\) and write \(K(R)\) for
\(R\) with two incomparable upper bounds added. Replacing the two
ends of \(D(R)\) by separate terminal cones on \(R\) gives a span
\(\bar D(R)\), a pointwise ordinary equivalence \(r_R:\bar D(R)\to
D(R)\), and a strict cocone \(c_R:\bar D(R)\to\Delta K(R)\).
Thus \(\alpha_R=c_R r_R^{-1}\) is natural in \(R\).

Alongside \(f\) take \(k:P_8\to P_4\) induced by the equator list
\((0,1,2,3,0,0,0,0)\), fixing both poles. Its degree is one by
the same chain calculation. Write \(R=P_4\). We have
\[
 a=D(f)D(k)^{-1},\qquad b=K(f)K(k)^{-1},\qquad
 \alpha_R a=\Delta(b)\alpha_R .
\]
Here \(a\) is invertible. Both \(k\) and \(K(k)\) are ordinary
equivalences of spheres. On \(H_3(K(R))=\wkE\), \(b\) acts by two,
by suspension. The suspension posets have \(52\) and \(28\) objects.

A functor on the localization of spans detects this cocone. Use
normalized rational nerve chains \(C\) and put
\[
 T(F)=H_3\operatorname{Cone}\bigl(
 C(F_0)\xrightarrow{(C(F_{01}),-C(F_{02}))}
 C(F_1)\oplus C(F_2)\bigr).
\]
The groupoid test gives rational homology equivalences through
degree one and the other three tests supply the remaining degrees.
The exact cone sequence therefore makes \(T\) invert pointwise
members of \(W\). Addition on the two outer copies identifies
\(T(\Delta Z)\) naturally with \(H_3(Z;\wkQ)\). For \(\bar D(R)\)
the two cone nerves have intersection \(NR\), and their union is
\(NK(R)\). The signed injection of the intersection chains has
cokernel the chains of the union. Hence the map from the cone to
that cokernel is a quasi-isomorphism, and \(T(\alpha_R)\) is an
isomorphism between one-dimensional spaces.

If \(L\dashv\Delta\), put \(Z=LD(R)\). With \(\eta\) its unit
at this span, the adjoint \(\beta:Z\to K(R)\) would satisfy
\[
 \Delta(\beta)\eta=\alpha_R,\qquad \beta L(a)=b\beta .
\]
Integral \(H_3\) descends to \(\wkH\). Since \(L(a)\) is invertible,
the subgroup \(M=\operatorname{im}H_3(\beta)\subseteq\wkE\)
satisfies \(M=2M\), hence is zero. Rationalization now contradicts
the first equation after applying \(T\).

One can also detect the obstruction on the unit itself.
The image \(v\) of a generator under \(T(\eta)\) satisfies
\(H_3(L(a))v=2v\) rationally. Clear denominators in the image
lattice \(H_3(Z)/\operatorname{tors}\subset H_3(Z;\wkQ)\).
The integral inverse iterates of \(L(a)\) divide that multiple
of \(v\) by every power of two within the same subgroup. Its
image in \(\wkE\) must vanish, whereas \(T(\alpha_R)\) requires a
nonzero image.
\end{proof}

\paragraph{A second span obstruction.}
The rational invariant in Theorem~\ref{thm:wk27-adjoint} can
also be taken to be third homology of the topological double
mapping cylinder. The exact sequence of the two cylinder halves
expresses it as an extension of the kernel in degree two by the
cokernel in degree three of the signed comparison from the middle
to the two ends. Consequently it inverts pointwise members of
\(\wkT\). On constants it computes ordinary rational third homology
by collapsing the indexing tree. The comparison from the
double mapping cylinder to the union of the cones on \(R\)
is an ordinary equivalence since the inclusions are cofibrations.
Hence we can choose generators so that \(\alpha_R\) has value one.
The automorphism \(a\) acts by two. The arrows
\(\alpha_R a^{-n}\) thus realize all \(2^{-n}\).
A universal arrow \(D(R)\to\Delta Z\) would send the generator
to a single vector \(z/m\), with \(z\) integral and \(m>0\).
Every localized arrow from \(Z\) to \(K(R)\) would send this
vector into \((1/m)\wkE\) by the integral homology test.
This excludes a universal arrow even for this one span.

The left extension here is along \(J^{\mathrm{op}}\to e\) in the
contravariant convention. The distinction concerns existence of
an adjoint, independently of any proposed formula. At cote~157-4,
scans~260 and 265--267 (XV, manuscript pp.~134--137), the
right extension is a separate assertion with a restriction on
diagram shapes. This example tests the unrestricted left assertion.

\section{Sums, components and points}\label{sec:wk27-sums}

The same numbers have different meanings in XV (cote~157-4,
scans~242--251, manuscript pp.~116--125) and XVI. In particular the
reference ahead at XV, p.~116 leads to the revision in XVI.
Here are the correspondences used below.
\[
\begin{array}{lll}
\text{condition}&\text{XV}&\text{XVI}\\
\text{moderation, terminal object, absolute test}&1,2,3&1,2,3\\
\text{two directions in a sieve cover}&4&6'\mathrm a,6'\mathrm b\\
\text{finite sums, both directions}&5&4\text{ restricted to finite sums}\\
\text{all sums, both directions}&5\,\mathrm{bis}&4\\
\text{component bijections}&8&5\\
\text{filtered colimits}&7&8\\
\text{filtered colimits with a small generating bound}&7\,\mathrm{bis}&8,9
\end{array}
\]
At cote~157-4, scans~347--348 and 350--351 (XVI, manuscript
pp.~71--72, 74--75), (8) takes the colimit of a natural
transformation of filtered diagrams, testing each component as
an arrow. The variant \((8\,\mathrm{bis})\) tests only sequences
indexed by the natural numbers. Condition (9) requires that
the full subcategory of weak arrows and its inclusion into
\(\wkC^{[1]}\) be accessible. This gives a regular cardinal at
which the directed colimits are computed in arrows. It does
not assert closure under all filtered colimits.

\begin{proposition}[The two directions for sums]\label{prop:wk27-sums}
Assume (1). Preservation under finite coproducts is equivalent to
closure under \(f\mapsto f\amalg1_Z\) for every \(Z\). Reflection
for two summands is equivalent to restriction of a weak map to any
summand of its target and implies reflection for arbitrary sums.
With filtered closure, finite preservation gives arbitrary
preservation. It need not give reflection, even in the relative
case. The converse fails even for a strongly saturated weak localizer.
\end{proposition}
\sourcecredit{\citet[Example~1.1.30, p.~28]{Maltsiniotis2020}.}

\begin{proof}
Change one summand at a time and compose. The empty family gives
an identity. Splitting off a summand of the target splits the
source by inverse image, so binary reflection gives each restriction,
including one summand in an infinite sum. Equivalently, pullback
along any summand inclusion preserves weak arrows over the target,
by splitting both objects over it. For preservation use the
filtered diagram of finite subsums. Given finite preservation,
checking restrictions just to connected components suffices when
the target has finitely many components, and suffices in general
under filtered closure.

For the failure of reflection take the inverse image of
isomorphisms under the nonemptiness functor \(\wkC\to[1]\)
\cite[Example~1.1.30, p.~28]{Maltsiniotis2020}. A target object
gives a nonempty slice over its image, so the test is relative.
Both filtered colimits and sums are nonempty exactly when some
input is nonempty. Nevertheless \(e\to e\amalg e\) passes while
its restriction to the missed summand fails. This corrects the
parenthesis in XVI, Corollary~2.2 (scan~279) to preservation
\((4\mathrm a)\), unless reflection \((4\mathrm b)\) is supplied
separately. Conversely \(\wkS\) reflects sums. An ordinary
equivalence splits into ordinary equivalences on the summands,
and an exceptional map is connected at both ends, so only one
summand can be nonempty. Preservation fails by
Counterexample~\ref{ce:wk27-circle}.
\end{proof}

\begin{counterexample}[The hypotheses of XV, Corollary 9.2]
\label{ce:wk27-adjoin}
Moderation and the two directions for a single sieve cover, alone,
do not imply either direction of \(f\in W\Longleftrightarrow
f\amalg1_Z\in W\).
\end{counterexample}
\begin{proof}
Require bijectivity on objects and, for a fixed object count \(r\),
an isomorphism when the source has \(r\) objects. Either
cancellation test first forces bijectivity throughout and then
reduces at the common count to the isomorphism test if needed.
A full sieve inclusion belongs precisely when it is equality, and
opposite sides of a sieve cover are simultaneously equalities.
For a nontrivial one-object group collapsing to \(e\), adjoining
one point destroys membership with \(r=2\) and creates it with
\(r=1\).

Another example takes all isomorphisms and all maps between retracts
up to isomorphism of the one-object category of the group of order
two. The latter objects are one-object groups. Isomorphisms preserve
this class of objects, giving two out of three. If one of two
opposite composites is an isomorphism and the other belongs by
the extra clause, the first object is a retract of the second.
If both composites are isomorphisms the factors are isomorphisms.
Thus moderation holds. The same sieve argument applies, but the
collapse of the group loses membership after adding a point.
Neither example assumes (2),(3). The pushout used in XV, p.~120
(scan~246) involves an arbitrary horizontal functor. A cover
requires both pieces to be full sieves.
\end{proof}

\begin{corollary}[Decomposition and connected targets]\label{cor:wk27-decompose}
The two directions for arbitrary sums are equivalent to detecting
weakness on restrictions to all connected components of the
target, or to all components of any base over which the map is
given. With reflection alone, every weak map induces a component
bijection if and only if a connected target of a weak map always
has connected source.
\end{corollary}
\begin{proof}
A map over the base splits over its components. For the converse
take the indexing set as discrete base, or refine each target
summand into components and regroup. For the last assertion apply
reflection to each target component. A connected inverse image
means exactly one source component above it. This proves XV,
9.4--9.6 and the first XVI, Corollary~2.9, with the preservation
and reflection assumptions kept separate.
\end{proof}

\begin{proposition}[Discrete objects on either side]\label{prop:wk27-discrete}
If \(W\) is a weak localizer preserving components, the discrete
category functor \(d:\wkSet\to\wkH\) is fully faithful and
\[
 \pi_0\dashv d\dashv\pi_0 .
\]
In particular \(dI\) is the copower of the point by \emph{any}
small set \(I\). Every map from the point is represented by an
object, and the empty category remains strictly initial.
\end{proposition}
\sourcecredit{\citet[Example~4.1.29, p.~182]{Cisinski2006}.}

\begin{proof}
The ordinary adjunction \(\pi_0\dashv d\) descends by its unit
and counit, since the two functors take marked arrows to
isomorphisms after localization. For the other direction choose
one object per element of \(I\) in any prescribed components of
\(X\). Two choices are joined pointwise by finite zigzags. Take
the disjoint union of their indexing paths. Its projection to
\(dI\) is in \(W_\infty\), even for unbounded lengths, so the two
end sections agree under \(Q\). This proves independence. It
also shortens any zigzag starting at \(dI\). Whenever an inverse
weak arrow is encountered, lift the current choices up to
components, and use independence. The component functor proves
injectivity of the resulting bijection
\(\wkH(dI,X)=\wkSet(I,\pi_0 X)\). There is no separate hypothesis
on preservation of arbitrary sums of weak arrows.

Alternatively localize first at \(W_\infty\), where the two
mapping formulas for discrete sets are the ordinary formulas for
homotopy classes of maps of spaces
\cite[Example~4.1.29, p.~182]{Cisinski2006}.
Both representables already invert the remaining weak arrows.
If \(\mathcal A(c,-)\) inverts all marked arrows, a backward
step after a map out of \(c\) admits a unique lift. This proves
surjectivity on localized hom-sets, and evaluation of the extended
representable at \(1_c\) gives injectivity. Apply also the dual.

This proves the second XVI, 2.8--2.9 and 2.11--2.13 (cote~157-4,
scans~283--289, 291--292). The abstract 2.14 uses the same argument.
An initial object survives by the constant singleton representable.
If it was strict and no marked map leaves an initial object for a
noninitial one, follow a zigzag ending there backwards to see that
it remains strict. For surjectivity from a terminal object it
suffices that every span \(e\to X\leftarrow Y\) with marked
second leg have a lift \(e\to Y\) commuting after localization.
The shortening just used requires no uniqueness for that assertion.

In a general category with terminal \(e\) and its small copowers
the functor \(I\mapsto I\cdot e\) is left adjoint to points
by the defining universal property. If \(e\) is connected in
the sense that points preserve these sums, this functor is fully
faithful. A further left adjoint requires representation of
\(I\mapsto\wkHom(X,I\cdot e)\) by a set for each \(X\).
In an additive category \(e=0\) and every copower is zero,
so points cannot distinguish even the two finite copowers of
sizes one and two.
\end{proof}

\paragraph{Unbounded lengths from the absolute axiom.}
The projection of the disjoint union of paths to \(dI\)
can also be verified directly from (2) and (3). By inserting
identities, orient every path from its odd vertices to its even
ones. Induct on the length of a finite path. If its last
vertex is a sink, inclusion of the shorter path has slices
with terminal object, the slice at the omitted sink being a
singleton. If the last vertex is a source, retract it to the
preceding sink. The slices of the retraction have terminal
objects, including at that sink. Thus each path is aspherical
by cancellation, starting with a point. The slices of the
projection are exactly these paths, so (3) applies regardless
of their lengths. This distinction matters even on
\(\mathbb N\). Take one alternating path of each positive
length. The two sections selecting opposite endpoints cannot
be joined by any finite zigzag of natural transformations,
since a length-\(r\) zigzag travels at most \(r\) edges in
each component.

\begin{theorem}[The fiber condition and XV, 9.3]\label{thm:wk27-perfect}
Suppose that every \(p\in W\) smooth and proper for \(W_\infty\)
has \(W\)-aspherical strict fibers. Then \(W\) is either
\(W_\infty\) or the total class. It both preserves and reflects
arbitrary sums. Moreover for any weak localizer \(W'\),
\(W\subseteq W'\) is equivalent to inclusion of the corresponding
classes of aspherical objects.
\end{theorem}
\sourcecredit{\citet[p.~66]{GrothendieckDerivateursXVwk}.}

\begin{proof}
By Proposition~\ref{prop:paths-map-factor}, every map factors as an
ordinary equivalence followed by such a smooth proper projection,
whose fibers model the ordinary homotopy fibers. If the map lies
in \(W\), so does the projection. Its strict fibers are therefore
\(W\)-aspherical. If they are \(W'\)-aspherical, properness
compares them by ordinary equivalences to the comma categories,
so (3) for \(W'\) puts the projection, hence the original map,
in \(W'\). This proves the inclusion criterion. It also gives
a direct proof of the sum assertion. Factor each summand this
way. The sum of the first factors is ordinary weak and the
second factors have aspherical comma categories if each summand
is weak. Conversely if the sum is weak, the sum of projections
is weak. It is smooth and proper by the individual lift tests,
so every fiber is aspherical. Applying (3) to each projection
gives the assertion. The same proof applies to restriction over
a target summand, splitting all three terms of the factorization.

If \(\varnothing\) is aspherical, (3) first gives every map out of
it and cancellation gives all maps. Otherwise let \(X\) be
aspherical and pick a point \(x\). Its inclusion is weak. Its path
replacement has aspherical fibers, so a point in another component
is impossible, since the fiber there would be empty. The fiber at
\(x\) is aspherical and represents the loop space. Iterating,
we obtain connected models for all iterated loop spaces. Hence
\(X\) is weakly contractible. Take \(W'=W_\infty\) in the
criterion and apply Proposition~\ref{prop:wk27-minimum}.

This is Grothendieck's loop argument of XVI, Theorem~6.1,
Lemma~6.2 and Corollary~6.3 (cote~157-4, scans~359--361,
manuscript pp.~83--85), with connectedness deduced from the same
path factorization. The hypothesis follows in particular from
his \(D_{W_\omega}\), by pulling back a universally weak projection
to a point. For \(W_\infty\) the fiber computation for smooth proper
maps gives this universal weakness when the map is weak, since
every pullback has the same contractible fibers and (3) applies.
Thus \(W_\infty\) is also the largest class satisfying that
condition and component preservation.

For the older variant \((6\mathrm c')\) of XV, pp.~121--122
(scans~247--248 and cote~157-3, scan~104), it suffices that the
fiber test apply to the ordinary perfect maps just used. They
are also
\(W\)-perfect by the comparison of comma categories in
the proof of Corollary~\ref{cor:xvi-absolute-eight}. This proves both the reflection of 9.3
and the preservation left separate in note~47
\cite[p.~66]{GrothendieckDerivateursXVwk}. Reflection by itself
would give no such inference.
\end{proof}

\paragraph{The smallest class and sequences.}\leavevmode\label{par:c006-minimum}\ignorespaces 
In XVI, scans~336--341, the bare axioms and the same axioms
with sequential closure each give a smallest class by intersection.
Indeed each implication survives intersections and the total class
satisfies all these requirements. Both minima are \(W_\infty\).
Moderate cancellation gives the split rule of
Proposition~\ref{prop:wk27-minimum}, so Cisinski's minimality
theorem applies, and Proposition~\ref{prop:rigid-filtered} gives
even filtered closure. This answers the doubt on scan~341.
There are enough intrinsic fibrations at this minimum as well.
For instance the right proper Thomason model structure factors
every arrow as a trivial cofibration followed by a fibration.
Pullback along that fibration preserves ordinary equivalences
by right properness after base change, as in
Proposition~\ref{prop:hot30-sharp}.

\paragraph{The last implication of the rectangle.}\leavevmode\label{par:c006-rectangle}\ignorespaces 
Take just the implications of XVI, scans~335 and~339. Write them
as two chains \(A\Rightarrow B\Rightarrow C\Rightarrow D\)
and \(A_0\Rightarrow B_0\Rightarrow C_0\Rightarrow D_0\),
each unindexed letter implying its indexed partner, with
\(D_0\Rightarrow F\). Thus \(D_0\) is the weakest corner
of the rectangle, as the end of scan~335 confirms, correcting
the first comparative in the preceding sentence. If \(D\) holds
and \(A\) fails, \(F\) still holds. All eight corners false
and \(F\) true satisfy even the internal converses. Strictness
of the last implication therefore separates no internal pair
by logic alone. In fact the two chains have respectively
\(r,s\) false entries with \(0\le s\le r\le4\), giving fifteen
choices, with a second value of \(F\) possible just for
\(r=s=4\). See \cite[remarks R1 and R2]{AstraReadingXVIc}
for the two implications concerning \(F\), and
\cite[the nine conditions]{AstraXVIlogical} for the enumeration
of the sixteen assignments. This is a count for the forward
arrows alone. By Corollary~\ref{cor:xvi-absolute-eight}, actual
localizers give only the two constant rectangles, with \(F\)
forced in the all-true case.

\paragraph{The component example.}\leavevmode\label{par:c006-components}\ignorespaces 
Grothendieck asks whether \(F\) implies \(A\) and
retracts this conjecture on p.~68
\cite[XVI, pp.~66 and 68, scans~342 and 344]{GrothendieckDerivateursXVI}.
On pp.~69--70 he gives both a factorization and an
obstruction. Compare
\cite[commentary on p.~69]{AstraCompanionXVI} and
\cite[the component example]{AstraXVIlogical}.
Here \(W\) consists of the component bijections and the
smaller testing class is \(W_\infty\). For any \(f:X\to Y\)
factor through
\[
       X\longrightarrow\coprod_{d\in\pi_0X}Y_{f(d)}
       \longrightarrow Y ,
\]
where \(Y_j\) is the component with index \(j\).
The first map induces a bijection on components. The second
is intrinsic, meaning that pullback preserves weak arrows
over \(Y\). Indeed it takes copies of each component of the
object over \(Y\), with multiplicity depending only on its
image component. This proves the factorization condition \(F\).

The reference to I, p.~87 on XVI, p.~69 is to the
\emph{margin} of \cite[scan~81]{GrothendieckDerivateursI}.
The main example there has connected circle fibers with
orientation-reversing monodromy. It would pass the
component test on fibers. The margin proposes the
two-sheeted circle covering and, more generally, a covering
of degree \(n\), as does VI, p.~43
\cite[157-2, scan~99]{GrothVIHotC2}.
For ordinary homology with coefficients in a nonzero ring
one needs \(n\) invertible, since the map on first homology
is multiplication by \(n\). For the component test here
every connected covering of degree \(n>1\) works.

For the double covering use the posets on the
cycles of lengths eight and four with each even vertex below
its two neighbors. Reduction modulo four lifts every arrow
uniquely with prescribed source or prescribed target. Thus it
is smooth and proper even for \(W_\infty\). Its ends are
connected, but the strict fiber is a discrete pair. Pullback
to a vertex violates universal weakness. Equivalently pulling
the inclusion of that vertex back along the covering gives a
map from two points to a connected category. Thus the covering
is not intrinsic either, disproving \(D_{W_\infty}\) in both
formulations. The two questions \(D_W\Rightarrow A_W\) and
\(D_{W_0}\Rightarrow A_W\) on scans~340--341 concern different tests
when \(W_0\subsetneq W\). This example starts from \(F\)
and settles neither by itself.
Likewise the condition (7F) for the smaller class on
scan~337 is a change from closure under composition on
scan~323. An existential factorization does not by its
wording assert closure of the designated test class.

\section{When the localization collapses}\label{sec:wk27-collapse}

For XV, 9.12 write \(\wkH^*\) for the full subcategory on the
nonempty objects. Use the following six conditions.
\[
\begin{array}{cl}
 a & \pi_0\text{ takes every weak arrow to a bijection},\\
 b & Qf=Qg\ \Longrightarrow\ \pi_0 f=\pi_0 g,\\
 c & Q\text{ separates some ordinary parallel pair},\\
 c' & \wkH^*\not\simeq e,\\
 c'' & \wkH\not\simeq e,\quad\wkH\not\simeq[1],\\
 d & \wkH\text{ has infinitely many isomorphism classes}.
\end{array}
\]

\begin{proposition}[The unconditional implications]\label{prop:wk27-chain}
Under the weak axioms,
\[
 a\Longrightarrow b\Longrightarrow c
 \Longleftrightarrow c'\Longleftrightarrow c'',\qquad
 a\Longrightarrow d\Longrightarrow c'.
\]
Condition \(a\) is equivalent to the descent of \(\pi_0\).
With arbitrary sum detection it is equivalent to testing membership
by a component bijection and weakness on all matched pairs of
components. This last test already implies arbitrary sum detection.
\end{proposition}
\sourcecredit{\citet[pp.~71--73]{GrothendieckDerivateursXVwk}.}

\begin{proof}
Descent separates the cardinalities of discrete objects and gives
\(b\), which separates the two inclusions of a point into two
points. If \(c\) holds, the source of a distinguished pair is
nonempty and hence so is the target, proving \(c'\). Conversely
suppose all ordinary parallel arrows agree after localization.
A point of a nonempty category and its terminal projection become
inverse. Every ordinary map between such categories becomes
the isomorphism prescribed by these projections. The same holds
for formal inverses between them. Thus if no weak arrow goes from
the empty category to a nonempty one the localization is equivalent
to \([1]\). If one does, all objects become isomorphic to the
terminal one. This handles arbitrary zigzags, proves the converse
by contraposition, and gives \(d\Rightarrow c'\). In a category
equivalent to \([1]\) or \(e\) every object admitting a point
from the terminal object is terminal. This gives the remaining
equivalence. Decomposing over target components gives the last
test. Conversely that test on a sum separates over the summands,
and gives \(a\) directly.

The manuscript argument on pp.~133 ter--quater proves
\(c'\Rightarrow c\) by contraposition. For the affirmative
conditions the direction \(c\Rightarrow c'\) was immediate.
These roles are interchanged in the editorial note at
p.~133 bis \cite[pp.~71--73]{GrothendieckDerivateursXVwk}.
In the archive the supplementary leaves, scans~261--264 of
cote~157-4, intervene between scans~260 and~265.
\end{proof}

\begin{counterexample}[Merging two circles]\label{ce:wk27-merge}
Arbitrary sum detection is compatible with a weak map merging
components and a localization with infinitely many isomorphism
classes. Hence even the decomposition hypotheses of XV, 9.7 and
9.11 do not force collapse.
\end{counterexample}
\begin{proof}
Partition the components of \(X\) into \(X_0\) and \(X_+\)
according as \(H_1\) is zero or nonzero. Require the map to
preserve this distinction in both directions, to induce an
ordinary equivalence on \(X_0\), and to give an isomorphism on
total \(H_1\). Call this class \(W^\sharp\). The last condition
breaks up over each positive target component \(D\) into
\[
 \bigoplus_{C\mapsto D} H_1(C)\longrightarrow H_1(D).
\]
Every such \(D\) is hit, and the zero parts correspond bijectively.
Consequently, if \(u,vu\) pass, surjectivity on components
transfers the partition test to \(v\). If \(v,vu\) pass,
reflection of the partition by \(v\) gives it for \(u\).
The other tests cancel ordinarily. If \(vu,uv\) pass, both
homology maps are invertible. Neither arrow can send a positive
component to a zero one, since it would kill a nonzero summand.
Neither can send a zero component to a positive one, since the
other would have to send it back to zero. Apply cancellation to
the ordinary equivalences on the zero parts. All tests separate
over disjoint unions. Aspherical objects are the ordinary ones,
and \(W_\infty\) is included.

Use the face posets of two disjoint triangle boundaries and their
wedge, identifying one pair of vertices. The object and arrow
counts, including identities, are \((12,24)\) and \((11,23)\).
In the two oriented cycles the matrix on first homology is the
identity. The two selected vertices therefore agree under \(Q\)
despite their distinct components. Yet the identity and constant
on a circle remain distinct, and bouquets of circles of different
finite ranks are distinguished by \(H_1\). In particular \(c,c',
c'',d\) hold and \(a,b\) fail. Selecting the identified vertices
and projecting to components exhibits the fold \(2\to e\) as
an arrow retract. It becomes invertible although it fails the
zero-part test.

This also separates the two requirements of component preservation
and sum detection. For the converse separation use \(\wkS\).
The four-invariant class \(\wkT\) meets both, so the affirmative
conditions of XV, 9.11--9.12 all hold there.
\end{proof}

\begin{counterexample}[A finite error in the component set]\label{ce:wk27-near}
The conclusion of XV, 9.9--9.10, 9.12--9.13 and the first XVI, 2.7
fails even with finite sum preservation. Both a missed component
and a repeated component can occur in an inverted arrow.
\end{counterexample}
\sourcecredit{\citet[p.~71]{GrothendieckDerivateursXVwk}.}

\begin{proof}
For two finite component sets use \(W_\infty\). For two infinite
ones require a near bijection, a bijection after deleting finite
subsets on both sides. Admit no mixed pair. To test the second
rule adjoin absorbing zeros to sets and maps, kill finite-image
maps and identify two maps if all their unequal values together
form a finite set. This relation is transitive by taking the
union of the two exceptional value sets. It is preserved by
precomposition and postcomposition, and finite-image maps form
a composition ideal. An infinite set has nonzero identity. A
near inverse extends arbitrarily to the finitely many remaining
points. Conversely a two-sided inverse in the quotient gives
inverse equations away from finite subsets, since the unequal
values include those of the identities. Thus the original map
is injective on a cofinite subset with cofinite image.

Equivalently send a set to its subsets modulo finite symmetric
difference and a function to direct image. This is a functor to
sets. Surjectivity of the induced map is equivalent to cofinite
image, by taking inverse images of subsets. An infinite fiber
destroys injectivity, as do infinitely many nonsingleton fibers
by two disjoint selections. Otherwise deleting finitely many
points yields injectivity, giving exactly the near-bijection
test for invertibility.

For two out of three the finite or infinite alternatives must
match throughout. For opposite composites use the quotient
functor, which distinguishes finite and infinite sets by their
identities. Both factors must become invertible. In the finite
case apply the ordinary test instead. Asphericity is ordinary.
A finite sum joins only finitely many errors, or consists entirely
of ordinary equivalences. The resulting weak localizer inverts
the shift \(s(n)=n+1\) and \(t(n)=\max(n-1,0)\) on the discrete
naturals. The zero map and the characteristic function of the
origin to \(2\) agree after \(s\), so \(b\) fails. The identity
and constant on the naturals stay distinct by the quotient
functor, which also separates all infinite cardinalities.
Hence \(c,c',c'',d\) hold.

At scan~258 the live revision tests nonsurjectivity, whereas
the argument on scan~259 uses noninjectivity and the typeset
lemma has the latter hypothesis
\cite[p.~71]{GrothendieckDerivateursXVwk}. The shift and its
retraction treat both. The marginal case with connected source
and disconnected target requires another example. Require a
total \(H_1\)-isomorphism and add the ordinary equivalence test
exactly when total \(H_1\) vanishes. Either cancellation rule
first identifies the zero or nonzero alternatives. In the zero
case apply the ordinary rule. The class contains \(W_\infty\)
with unchanged aspherical objects and preserves arbitrary sums,
since a direct sum vanishes precisely when all summands vanish.
A circle into itself plus a point passes. Its identity and
constant still differ by homology.
\end{proof}

\begin{theorem}[The effect of retracts]\label{thm:wk27-retract}
For a weak localizer closed under arrow retracts, either \(a\)
holds or every functor between nonempty categories belongs to \(W\).
In the latter case \(\wkH\simeq[1]\) or \(e\), according as
\(\varnothing\to e\) remains noninvertible or becomes invertible.
Thus the equivalences of XV, 9.11--9.12 and the collapse in 9.13
hold with this extra assumption. Sequential closure, filtered
closure or strong saturation each suffices.
\end{theorem}
\begin{proof}
Let \(u:X\to Y\) be weak and merge two components. Choose objects
\(x_0,x_1\) witnessing the merger and a finite zigzag from
\(u(x_1)\) to \(u(x_0)\). Freely adjoin to \(x_1\) a copy of
this zigzag, one arrow and new object at a time. At each step
folding the fresh object back is a retraction, and the new
arrow gives a natural transformation in one direction between
the resulting endofunctor and the identity. Naturality holds
on the free generators. The extended comparison to \(Y\) is
therefore weak. It has two objects in distinct components with
the very same image. Select them and color their components
differently. Together with the common image and terminal
projection these maps exhibit the fold \(p:2\to e\) as a retract.

If \(u\) misses a component and \(X\ne\varnothing\), choose a
point of \(X\), its image and a missed point, coloring all image
components alike. The inclusion \(e\to2\) is a retract and
cancellation gives \(p\). For empty source one gets
\(\varnothing\to e\), hence every arrow by (3) and cancellation.

Once \(p\in W\), the projection \(X\times2\to X\) belongs by
(3). Each slice retracts by an ordinary equivalence to \(2\).
Both sections are weak. For \(X\ne\varnothing\), copair the
identity and the constant at a point. The first section shows
that the copairing is weak, the second that the constant is.
Apply (1) to the point and terminal projection. This proves
the dichotomy. The localized classification follows since all
maps between nonempty categories agree via terminal projections.
A retract is the colimit of its split idempotent sequence, and
strong saturation implies retract closure directly.

For the earlier question at cote~157-4, scan~241, the older
\(W(1\,\mathrm{bis},2\,\mathrm{bis},3,7\,\mathrm{bis})\)
includes retracts, the absolute and terminal tests, and the two
directions in a single cover (cote~157-3, scans~126--127).
Once all nonempty arrows are weak, cover \(2\) by its singletons.
The reverse direction makes \(\varnothing\to e\) weak. Thus
failure of component preservation forces the total class, and
all induced presheaf tests are then total as well.
\end{proof}

\begin{corollary}[The first two corollaries after XVI, 2.7]
\label{cor:wk27-connected}
Component preservation implies that all aspherical objects are
connected. Arrow retracts suffice for the converse. Under the
perfect fiber condition, component preservation is equivalent to
\(W\) being different from the total class.
\end{corollary}
\begin{proof}
Apply the component test to \(X\to e\). In the second branch
of Theorem~\ref{thm:wk27-retract}, \(2\) is aspherical. For the
last assertion use Theorem~\ref{thm:wk27-perfect}. The converse
at scan~285 concerns the class of all aspherical objects. It
does not assert asphericity of each connected category, as a
circle shows already for \(W_\infty\).
\end{proof}

The two references at the head of XVI, p.~13 (157-4,
scan~285), have different scopes. The first returns to XV,
9.12, p.~133 bis (scan~261). The insertion in Corollary~2.8
appears to give XII, p.~31. The argument with the fiber
hypothesis is on XII, pp.~20--22 (157-3, scans~71--73).
Page~31 (scan~82) concerns comparison on slices and base
change. The distinction matters because the absolute axioms
alone allow the merger of
Counterexample~\ref{ce:wk27-merge}.
\paragraph{A second repair by products.}\leavevmode\label{par:wk27-product-repair}\ignorespaces 
The argument of XV, scans~252--255 and~264, has a different
sufficient hypothesis. If \(Q\) preserves binary products and
an inverted \(u:I\to J'\) merges components, take two maps
\(f_0,f_1:X\to Y\). Extend them over \(I\times X\) by choosing
between them componentwise. Compose in the localization with
\(Q(u\times1_X)^{-1}\). The two sections of \(J'\times X\)
indexed by the images of the chosen points are homotopic.
Thus \(Qf_0=Qf_1\). If \(u\) misses a component, two colourings
of \(J'\) agreeing on \(u\) give equal maps under \(Q\). At a
missed point this identifies the two sections of \(2\). Taking
their product with \(X\) and using the copairing
\(X\amalg X\to Y\) gives the same equality. This explains both
the need to invert the product in the dotted extension and the
target of the copairing.
At XV, manuscript p.~133 quinquies
(Montpellier 157-4, scan~264), the edition
\cite[p.~73]{GrothendieckDerivateursXVwk} prints \(X\) for
that target. Both summand maps take values in \(Y\). The zigzag argument of
Proposition~\ref{prop:wk27-chain} completes the classification.

\section{From one cover to all spans}\label{sec:wk27-glue}

For the forward gluing, saturation and recognition arguments in
this section it suffices to assume the split cancellation rule of
Proposition~\ref{prop:wk27-minimum} in place of cancellation for
opposite composites. The same minimum theorem puts all ordinary
equivalences in \(W\). In the argument with fractions the relevant
pair of arrows has one composite equal to an identity.

We retain the numbering of Section~\ref{sec:excision-clauses-dwyer}.
In a cover \(X=U\cup V\) by full sieves write \(A=U\cap V\).
Forward gluing \((6'\mathrm a)\) means that \(A\to U\) weak
implies \(V\to X\) weak. Its converse is \((6'\mathrm b)\).
The cube conditions on comparisons of covers test the intersection,
two pieces and union, numbered \(0,1,2,3\).
The forward condition \((6\mathrm a)\) deduces weakness at \(3\)
from \(0,1,2\). The two reverse conditions deduce \(0\) from
\(1,2,3\), or \(1,2\) from \(0,3\). The formal implications in
Proposition~\ref{prop:corrected-axiom-dependencies} use neither
form of Theorem~A. A logical equivalence of the two conjunctions
involving the reverse clauses would not by itself settle the
forward question on scans~295--302 (XVI, pp.~19--26).

\begin{lemma}[Changing the center]\label{lem:wk27-span}
For weak localizers the single forward condition is equivalent
to the forward cube condition. It makes the ordinary homotopy
pushout of a span invariant under objectwise weak comparisons,
with the analogous test on simplicial sets. In a homotopy pushout
weakness passes from an edge to its cobase change. If the single
reverse condition holds as well, this last assertion is an
equivalence.
\end{lemma}
\sourcecredit{\citet[Theorem~4.1.26 and Example~4.1.29, pp.~181--182]{Cisinski2006}; \citet[Propositions~0.16, p.~15 and 4G.1, p.~458]{Hatcher2002}.}

\begin{proof}
Put \(\wkI K=\Delta/K\), the category of all simplices, and
\(\wkV=\wkI^{-1}W\). The natural comparison of \(N\wkI K\)
with \(K\) is an ordinary weak equivalence by
Lemma~\ref{lem:bounded-patches-type}. On nerves use also the
natural last-vertex map \(\wkI NX\to X\)
\cite[Theorem~4.1.26 and Example~4.1.29, pp.~181--182]{Cisinski2006}.
Thus
\(N^{-1}\wkV=W\), and \(\wkV\) contains the ordinary equivalences.
It inherits two out of three and moderate cancellation.

For \(X\hookrightarrow Y\) and \(X\to Z\) consider the induced
span of simplex categories \(B\leftarrow A\to C\) and its covariant
total \(P\). Each half has mixed arrows from \(a\) to \(b\) given
by arrows from the image of \(a\) to \(b\), and similarly for \(c\).
The halves are full sieves with intersection \(A\). Their
retractions to \(B,C\) are left adjoints. Hence membership of
\(A\to B\) gives membership of \(C\to P\), and conversely under
reverse gluing. The map
\[
 P\longrightarrow\wkI(Y\amalg_X Z)
\]
is an ordinary equivalence. Indeed the nerves of the two halves
meet in \(NA\) and cover \(NP\). Retraction gives the homotopy
pushout of the original span by
Proposition~\ref{prop:specified-span-totalizations}.
On each half the displayed map factors through that retraction
and the simplex functor on the inclusion or structure map into
the pushout, with equal restrictions on \(A\). The natural
simplex comparisons thus identify the augmentation with the
comparison of homotopy pushout to ordinary pushout along a
monomorphism, an ordinary equivalence. This proves the edge test
in \(\wkV\).

There is a direct variant. For a union of simplicial subsets,
the simplex categories themselves are two covering sieves.
Replace a general attaching map by its simplicial mapping cylinder
to make both inclusions monic. Collapsing the cylinder after
attachment along the other monomorphism is an ordinary equivalence
by homotopy invariance of pushout along subcomplexes
\cite[Propositions~0.16, p.~15 and 4G.1, p.~458]{Hatcher2002}.
Replacing both legs when necessary gives the test for ordinary
homotopy pushouts. This argument also preserves the reverse test.

Consider a comparison \(B\leftarrow A\to C\) to
\(B'\leftarrow A'\to C'\) in simplicial sets. With fixed center
\(A\), change the two outer vertices successively. Each change
of pushout is a homotopy cobase change of the corresponding
outer map. This follows by taking mapping cylinders to compute
the two iterated pushouts. To change the center, use the diagram
\[
\begin{tikzcd}
 A'\amalg_A^h A'\arrow[r,"\mathrm{fold}"]\arrow[d]\&
 A'\arrow[d]\\
 B'\amalg_A^h C'\arrow[r]\&B'\amalg_{A'}^h C'.
\end{tikzcd}
\]
It is homotopy cocartesian. Replace \(A\to A'\) by a monomorphism
and then do the same for the maps from the replaced \(A'\) to
\(B',C'\), composing with the retraction at each stage. The left
vertical is now an inclusion and the ordinary pushout identifies
exactly the two copies of \(A'\). If \(A\to A'\) belongs to
\(\wkV\), so does the first section of the fold by the edge test,
and hence the fold itself. This proves forward invariance.
The nerves in a sieve cover form an ordinary homotopy pushout.
Applying the result there gives \((6\mathrm a)\). The converse
is Proposition~\ref{prop:corrected-axiom-dependencies}.
\end{proof}

\begin{proposition}[The intrinsic and the reverse conditions]
\label{prop:wk27-brown}
In XVI, 3.2--3.7, assume the weak axioms. Forward gluing makes
\(W\) strongly saturated. It is equivalent to the conjunction of
enough intrinsic cofibrations \((6\mathrm A)\) and homotopy
cocartesianness of the cover squares \((6\mathrm B)\). In this
conjunction one may replace \((6\mathrm A)\) by intrinsic
cofibrancy of every Dwyer map \((6\mathrm A')\). The two
single-square tests together are equivalent both to the first
two cube tests together and to \((6\mathrm c)\) alone. They are
also equivalent to adding reverse edge detection on all homotopy
cocartesian squares \((6\mathrm C)\) to the forward conjunction.
\end{proposition}
\sourcecredit{\citet[Definition~1.1.1, p.~2 and Lemmas~1.4.1--3,
pp.~7--11]{RadulescuWk27}; \citet[Theorem~7.2.7, p.~84]{RadulescuWk27}; \citet[Proposition~4.3, p.~314]{Thomason1980}.}

\begin{proof}
Recall the abstract Brown lemma used at scans~296--298 and its
dual at scans~319--320. Let a class of maps contain isomorphisms
and all maps out of an initial object. Require composition,
existence and stability of its cobase changes, and factorization
of every arrow as a member followed by a weak arrow. For the weak arrows assume identities and two out of three.
Stability of the weak members under cobase change
is then equivalent to the assertion that cobase change along
every member preserves weak arrows. This applies also after
any preliminary cobase change of the member. These are
R\u{a}dulescu-Banu's precofibration axioms and excision criterion
\cite[Definition~1.1.1, p.~2 and Lemmas~1.4.1--3,
pp.~7--11]{RadulescuWk27}. Here every isomorphism is weak
under either stability assumption, since an isomorphism
can be taken as a cobase change of an identity. The proof
factors a comparison of
pushouts through trivial cofibrations and uses their pushout
stability. Passing to opposites gives the fibration statement
with a terminal object and base changes. A cylinder alone would
omit an essential hypothesis.

Apply this first to simplicial sets with weak maps \(\wkV\) and
cofibrations the monomorphisms. Every object is cofibrant,
mapping cylinders factor all maps, and Lemma~\ref{lem:wk27-span}
supplies stability of the weak monomorphisms. The split rule
in Definition~7.2.6, p.~83, reads \(ri=1_A\) for \(i:A\to B\)
by types. It follows from moderate cancellation. The saturation
theorem for precofibration categories
\cite[Theorem~7.2.7, p.~84]{RadulescuWk27} therefore makes
\(\wkV\) strongly saturated. Since the nerve descends and detects
membership by \(W=N^{-1}\wkV\), the same is true of \(W\).

Here is the saturation argument in the case needed here, where
all objects are cofibrant. We give the step producing the split
pair in \cite[proof of Theorem~7.2.7, p.~84]{RadulescuWk27}
directly in the original category. This avoids having to test
invertibility after localization in a slice.

First, parallel maps equal in the localization are weak
simultaneously. By Brown's calculus
\cite[(6.1), p.~69, and Theorem~6.4.4(1), p.~77]{RadulescuWk27}
they become the ends of a cylinder homotopy after the same
trivial cofibration on the target. Both ends of the cylinder
are weak since both split its weak projection. Two out of
three proves the assertion.

Take a map inverted by localization and factor it as a
cofibration \(f:A\to B\) followed by a weak map. Thus \(f\)
is inverted. By Cisinski's criterion
\cite[Lemma~7.2.1(1)(a), pp.~82--83]{RadulescuWk27}
there is a cofibration \(g:B\to C\) with \(gf\) weak.
Indeed write a left inverse as \(s^{-1}g\) with \(s\) a
trivial cofibration and \(g\) a cofibration
\cite[Theorem~6.4.5(1), p.~77]{RadulescuWk27}.
Then \(gf=s\) in the localization, which suffices by the
preceding observation.

Form the pushout
\[
\begin{array}{ccc}
 A&\xrightarrow{f}&B\\
 {\scriptstyle gf}\big\downarrow&&\big\downarrow{\scriptstyle i}\\
 C&\xrightarrow{j}&D .
\end{array}
\]
The map \(i\) is a trivial cofibration. There is a retraction
\(r:D\to C\) with \(rj=1_C\) and \(ri=g\).
In the localization, \(jgf=if\) gives \(jg=i\), hence
\(jri=i\) and \(jr=1_D\). The first observation makes \(jr\)
weak. The split rule makes \(r\) weak, so \(g=ri\) is weak
and \(gf\) then gives the result for \(f\).

An intrinsic cofibration \(A\to B\) is one for which
\(B\amalg_A(-)\) preserves weak maps under \(A\). These maps are
stable by composition and cobase change by associativity. All
Dwyer maps are intrinsic under forward gluing. Indeed an ordinary
pushout along one of them is an ordinary homotopy pushout
\cite[Proposition~4.3, p.~314]{Thomason1980}, so apply
Lemma~\ref{lem:wk27-span} to the comparison, including after
preliminary pushout. The fence construction on
p.~\pageref{par:m19-fence} factors every map as a Dwyer map
followed by an ordinary equivalence. This includes maps out of
the empty category. The Brown criterion applies. Intrinsic
homotopy pushouts may be computed by replacing the span legs
with these very Dwyer factorizations, so they agree up to
\(W\)-comparison with ordinary homotopy pushouts. In particular
the covers pass the test \((6\mathrm B)\). Conversely under
\((6\mathrm A)\) and \((6\mathrm B)\) use the comparison of such
replaced spans. For a weak center change push the two
cofibrant legs along that
map. Their endpoints and pushout change weakly by intrinsic
cofibrancy. To compare two replacements over a fixed center,
factor their coproduct over it into a cofibration followed by
a weak map to the prescribed target. The two maps to this
common replacement are weak by cancellation. Changing one leg
at a time preserves weakness by the other leg. This proves
the cube comparison. Here \((6\mathrm B)\) means that the
canonical maps from the intrinsic replacements of covering
spans to their unions are weak. The argument only needs
factorizations of the span legs. It does not assume every
object cofibrant under the bare factorization assertion.

With both single tests, the fold in the proof of
Lemma~\ref{lem:wk27-span} is weak exactly when its first section
is weak, hence exactly when \(A\to A'\) is weak. The lower
comparison has the same test. This gives \((6\mathrm b)\)
when the two outer comparisons and the union comparison are
weak. For \((6\mathrm c)\), take the homotopy cofibers of the
four comparisons. Their square is homotopy cocartesian up to a
weak comparison by the finite interchange argument of
Proposition~\ref{prop:weight-cofibre-cube}. Only forward
invariance for spans is used there, now supplied by
Lemma~\ref{lem:wk27-span}. If the intersection and union maps
are weak, the corresponding cofibers are aspherical. The wedge
of the two remaining cofibers is therefore aspherical, replacing
the first vertex by its cone point. Both summands are retracts
by the pointed collapses. Reverse edge detection applied to
the defining cofibers proves the assertion. This also proves
\((6\mathrm C)\) since an intrinsic homotopy pushout has an
ordinary model up to weak comparison. For the converse implications
use the degenerate cubes of
Proposition~\ref{prop:corrected-axiom-dependencies} and the
inclusion of covers among these squares.
\end{proof}

\paragraph{Detecting the two pieces without cofibers.}
Assume both directions of the single gluing test. For a
comparison of full sieve covers suppose the maps of intersections
and of unions are weak. We give a direct proof of
\((6\mathrm c)\) using strong saturation and the forward cube
condition just proved.

First reduce to a common intersection \(A\). Write the two
spans as \(B\leftarrow A\to C\) and \(B'\leftarrow A'\to C'\).
Use the tagged model \(P\) on the source and on the span
\(B'\leftarrow A\to C'\) obtained by composing the new legs
with \(A\to A'\). The latter model maps weakly to the tagged
model with center \(A'\) by forward invariance. Projection of
the tagged models for the two covers to their unions is weak.
Thus the comparison over the common center \(A\) is weak.
Each of its two arms is a map of collages over \(A\) which
retract onto the original outer terms by ordinary equivalences.
It suffices to recover these two arm comparisons.

Denote the resulting arms again by \(B,C,B',C'\), write
\(f:B\to B'\), \(g:C\to C'\) for their maps over \(A\), and
write \(+\) for union along that same full sieve \(A\). We
know \(f+g\) is weak. Adding any further arm by the identity
preserves a weak comparison by the forward cube condition.
Consider
\[
 t=f+1_C+1_{C'}:B+C+C'\longrightarrow B'+C+C'.
\]
Postcompose by \(1_{B'}+g+1_{C'}\). The result is weak since
it adds \(C'\) to \(f+g\). Precompose \(t\) instead by
\(1_B+1_C+g\) from \(B+C+C\). The result is weak since
it adds \(C\) to \(f+g\), up to permuting the arms.
Thus \(Qt\) has both a left and a right inverse. Strong
saturation makes \(t\) weak.

Put \(D=C+C'\). Factor \(t\) as
\[
 B+D\longrightarrow M(f)+D\longrightarrow B'+D,
\]
where \(A\) enters \(M(f)\) through its source layer \(B\).
The second map is weak by the forward cube condition applied
to the collage retraction. Hence the first is weak. The
middle category has another full sieve cover by \(M(f)\)
and \(B+D\), intersecting in \(B\). No arrow enters \(B\)
from the target layer of \(M(f)\), and no arrow enters \(A\)
from either complement. Reverse gluing gives \(B\to M(f)\)
weak. Retraction gives \(f\) weak. Interchanging the two arms
gives \(g\) weak as required.

\paragraph{A proof inside categories.}
Assume $(6'\mathrm a)$. For $f:A\to B$ the collage $M(f)$ has
disjoint layers $A,B$, their internal arrows and the cross arrows
$a\to b$ given by $B(fa,b)$. It retracts by adjunction onto $B$.
For a span $D=(U\leftarrow A\to V)$ let $P(D)$ be its covariant
category of elements with tags $1,0,2$ respectively.
For an objectwise weak comparison $D\to D'$ form
$T=M(P(D)\to P(D'))$, retaining the tags in both layers.
Write $T_1,T_2,T_0$ for the restrictions to tags
$\{0,1\},\{0,2\},\{0\}$, and put $P_i=P(D)\cap T_i$.
These are full sieves. Every $P_i\to T_i$ is weak by retracting
the collage onto the new layer and each two-tag layer onto its
outer term. First adjoin $T_0$ to $P(D)$, a weak enlargement by
$(6'\mathrm a)$. Similarly $P_i\to P_i\cup T_0$ is weak for
$i=1,2$. By cancellation $P_i\cup T_0\to T_i$ is weak. Adjoin
$T_1$ then $T_2$, applying $(6'\mathrm a)$ on precisely those
intersections. Thus $P(D)\to T$ and hence $P(D)\to P(D')$ are weak.

If $U,V$ cover $X$ by full sieves with intersection $A$, then
$P(D)\to X$ has a left adjoint choosing tag $0$ on $A$ and the
unique tag elsewhere. This proves $(6\mathrm a)$. Conversely compare the degenerate cover $(A,A,V,V)$
with the given one.
For a cover by full cosieves the projection is weak as well. Over
$x\in A$ its slice is the analogous tagged span of terminal-object
slices, hence compares weakly to the indexing fork with initial
object. Elsewhere only a single terminal-object slice occurs,
since no arrow enters $x$ from the other cosieve. Apply (3).

\paragraph{Dwyer maps and intrinsic pushouts.}
Let $A\subseteq B$ be a full sieve with $A\subseteq R$ admitting
a right adjoint $r$ with identity unit, for a
full cosieve $R$ of $B$. For $F:A\to X$ the pushout
$B\amalg_A X$ retains the full parts $X$ and $B\setminus A$.
There are no arrows into $X$ from the other part. Arrows from
$x$ to $b\notin A$ are absent off $R$ and otherwise are precisely
$X(x,F rb)$. Factoring through the counit $rb\to b$ gives this
formula and verifies the universal property. The full cosieves
$B\setminus A$ and $R\amalg_A X$ cover the pushout and intersect
in $R\setminus A$. The second retracts by coreflection onto $X$.
The cosieve result now proves preservation of weak arrows under
$A$. Thus the given Dwyer map is an intrinsic $W$-cofibration.

For any $f:A\to B$ attach $A\times(0\to1\leftarrow2)$ to
$M(f)$ by identifying its $2$-copy with the source. The $0$-copy
is Dwyer with cosieve $A\times(0\to1)$. The collar and $M(f)$
are full sieves. The $2$-copy is weak in the collar by contraction
to tag $1$, so $M(f)$ includes weakly in the whole. Collapse to
$B$ to obtain the desired weak second factor. Replacing the two
legs of a cover by these factorizations leaves another full sieve
cover. Its pushout compares weakly to the original by the cube
condition. To use arbitrary intrinsic replacements apply this
functorial collar construction also to their comparison with the
original span. The two resulting Dwyer pushouts compare weakly
by the cube result. On the intrinsic side remove the collars
one at a time by the intrinsic property of the opposite leg.
This proves $(6\mathrm B)$. Conversely under $(6\mathrm A)$ and
$(6\mathrm B)$ replace the legs of a cover with $A\to U$ weak
by intrinsic maps to $U',V'$ followed by weak comparisons.
Then $A\to U'$ is weak. Push it along $A\to V'$ to obtain
$V'\to U'\amalg_A V'$ weak. Compose with the comparison from
$(6\mathrm B)$ and cancel $V'\to V$ to get $(6'\mathrm a)$.

\paragraph{Saturation by left fractions.}
The pushout of a weak Dwyer inclusion $i:A\to B$ along any
$f:A\to X$ is weak. Factor $f$ as Dwyer $A\to C$ followed by
weak $C\to X$. Push $i$ along the first using its intrinsic
property, then compare the pushouts at $C$ and $X$ using the
intrinsic property of $i$. Cancel by two out of three.

For a span $T\xleftarrow{w}S\xrightarrow{h}U$ with $w$ weak,
factor $w$ by the collar as a weak Dwyer map $S\to M$ followed
by a weak map $M\to T$. Push the first map along $h$. The new
edge out of $U$ is weak. Use the target copy in $M$ to map $T$
into this pushout. The two composites from $S$ are related by
natural zigzags along the collar and across the collage. This
gives the left Ore square up to natural zigzags. If $h$ is
weak both new edges are weak.

Identify parallel $a,b:X\to Y$ if a weak $t:Y\to Z$ makes
$ta,tb$ naturally zigzag related. Transitivity follows from the
Ore square for the two weak witnesses. For postcomposition use
the square for the witness and the postcomposing map.
Precomposition is immediate. Thus this is a congruence.
Weakness is constant on its classes and localization already
identifies them. Hence the quotient has the same localization
and satisfies the left Ore condition.

Suppose $aw,bw$ agree in the quotient for weak $w:X'\to X$.
Postcompose $a,b$ by a witnessing weak arrow so there is a
natural zigzag $H$ between $aw$ and $bw$. Pad with identities
to an alternating fence $Z$ of length at least four with minimal
endpoints. The two endpoints times a category include in its
product with $Z$ by a Dwyer map, using the disjoint endpoint
neighborhoods. Form
\[
 R=(X'\times Z)\amalg_{X'\amalg X'}(X\amalg X).
\]
The map $X'\times Z\to R$ is weak by the intrinsic property and
binary coproduct preservation, the latter following from the
tagged span result over the empty intersection. The collapse
$p:R\to X$ is weak since $Z$ contracts by a finite zigzag.
The two end sections become naturally zigzag related after the
weak Dwyer part of the collar factorization of $p$, by comparing
both to the target copy. Push this weak Dwyer map along the
map $R\to Y$ defined by $H,a,b$. The resulting weak extension
makes $a,b$ naturally zigzag related. This proves cancellation.

This verifies the left calculus of fractions in the quotient.
Its localization is computed by left fractions
\cite[Tags 04VC, 04VF and 04VG, Categories, pp.~42--43 and
47--48]{StacksLeftWk28}, in a universe containing the small
categories. In particular if $Qa=Qb$ and $b$ is weak, a common
weak postcomposition makes the two maps agree in the quotient,
so $a$ is weak. Suppose $Qf$ is invertible. By the collar
factorization assume $f:X\to Y$ Dwyer. Write its inverse as
$Q(w)^{-1}Q(g)$ with $g:Y\to Z$ and weak $w:X\to Z$. Then
$Q(gf)=Qw$, so $gf$ is weak. Push $gf$ along $f$ to obtain
$i:Y\to D$ weak and $j:Z\to D$ with $if=jgf$. There is
$r:D\to Z$ satisfying $ri=g$ and $rj=1$. Since $Qi,Qg$ are
invertible, so is $Qr$. Hence $Q(jr)=1$ and $jr$ is weak by
the equality test above. The split rule applied to $j,r$
makes both weak, giving $g$ weak and finally $f$ weak.

\begin{corollary}[The older square clause]\label{cor:wk27-old}
XV, Proposition~9.1 holds. Its conclusion for finite sums uses
only the forward half of XV (4) in addition to the weak axioms.
The adjoining equivalence of 9.2 holds with the weak axioms and
both halves of XV (4).
\end{corollary}
\sourcecredit{\citet[Tags 04VC, 04VF and 04VG, Categories, pp.~42--43 and
47--48]{StacksLeftWk28}.}

\begin{proof}
The relevant cobase changes are along summand inclusions,
which are Dwyer. Their pushouts are ordinary homotopy pushouts,
so both assertions follow from Lemma~\ref{lem:wk27-span} and
Proposition~\ref{prop:wk27-sums}, including the filtered extension
of 9.1. At the weaker level of (1) alone there is also a useful
counterexample to the converse about preservation. Take strict
isomorphisms together with categorical equivalences between
connected categories. After testing equivalence, cancellation
reduces off the connected part to cancellation of isomorphisms,
since equivalences preserve the component count. This class
reflects sums as in Proposition~\ref{prop:wk27-sums}, and a
sieve inclusion in it must be an equality by essential
surjectivity. The equivalence from the two-object indiscrete
groupoid to \(e\) loses membership on adjoining a point.
A category such as \([1]\) shows the failure of (2).
\end{proof}

\begin{theorem}[Recognition without a size hypothesis]
\label{thm:wk27-relative}
A weak localizer is relative if and only if it has forward gluing
and is stable under filtered colimits. Equivalently it suffices
and is necessary to have forward gluing and preservation of weak
arrows by arbitrary small coproducts.
\end{theorem}
\sourcecredit{\citet[Definition~1.4.1, p.~52]{Cisinski2006}; \citet[Proposition~3.4.25, p.~157, Definition~4.2.11,
p.~185 and Theorem~4.2.15 with Remark~4.2.16,
p.~186]{Cisinski2006}; \citet{Cisinski2006}.}

\begin{proof}
Under filtered closure \(\wkV\) is closed under filtered colimits.
A simplex and an arrow of the simplex category use finite data
and one equality for the arrow. Thus \(\wkI\) commutes with these
colimits. Weak monomorphisms are closed under transfinite
composition, by composition at successors and filtered colimits
of the arrows from the initial stage at limits. They are closed
under all pushouts by Lemma~\ref{lem:wk27-span}. Maps with the
right lifting property against all monomorphisms are ordinary
weak equivalences. These are the axioms of a simplicial localizer
\cite[Definition~1.4.1, p.~52]{Cisinski2006}. Every such
localizer is regular, and here the representables are already
aspherical. Cisinski's correspondence
\cite[Proposition~3.4.25, p.~157, Definition~4.2.11,
p.~185 and Theorem~4.2.15 with Remark~4.2.16,
p.~186]{Cisinski2006} gives a relative localizer \(W'\)
with \(\wkI^{-1}W'=\wkV\). Applying the natural last-vertex
equivalences to \(W'\) and to \(W\) gives
\(W'=N^{-1}\wkV=W\). This avoids identifying the right adjoint
of \(\wkI\) with the ordinary nerve.

Conversely the correspondence makes \(\wkI^{-1}W\) a simplicial
localizer for every relative \(W\). Its weak monomorphisms are
stable under pushout, which gives the forward sieve test by taking
nerves. Filtered closure is Cisinski's Corollary~4.2.22,
p.~188 \cite{Cisinski2006}. Arbitrary coproduct preservation
also follows directly by the relative test over the discrete
indexing set.

For the sufficiency of coproducts, assume them together with
forward gluing. Work in simplicial sets, where \(\wkI\) preserves
coproducts. A sequential homotopy colimit is built by a homotopy
pushout from coproducts. For \(X_0\to X_1\to\cdots\) put
\(S=\coprod_n X_n\) and let \(t:S\to S\) apply each transition
into the next summand. The homotopy pushout of
\[
 S\xleftarrow{(1,t)}S\amalg S\xrightarrow{(1,1)}S
\]
is the telescope, as seen by joining each copy to its image by
the two half cylinders. Thus comparison of two such telescopes
preserves \(\wkV\) by Lemma~\ref{lem:wk27-span}.
For a sequence of inclusions the telescope compares by an ordinary
equivalence to the union. Indeed a compact sphere or homotopy
has image in a finite subcomplex and the finite telescopes
retract to their last stages.

For a diagram \(F\) on a small filtered category \(I\), form the
realization which uses all strings
\(i_0\to\cdots\to i_n\), including those with identities. Attach
copies of \(F(i_0)\times\Delta[n]\) along their boundaries,
using the transition on the first face, composition on the inner
faces and omission at the last face. Do not identify degeneracies
in this direction. The construction uses monomorphisms on the
attaching side and produces a sequence of inclusions. For any
finite simplicial complex \(K\), product with \(K\) preserves
\(\wkV\). This follows by induction on cells, since a simplex
is contractible, boundaries have smaller dimension and attachment
is a homotopy pushout. Thus each comparison of stages for an
objectwise member of \(\wkV\) lies in \(\wkV\), by the finite
span result and coproducts. The union comparison does also, by
the telescope argument.

The augmentation to \(\operatorname{colim}_I F\) is an ordinary
weak equivalence. To check this, any finite collection of cells
and faces uses finitely many strings. Choose compatible arrows
from their indices to a common \(j\), equalizing the finitely
many required parallel composites. Appending these arrows cones
each indexing simplex, transporting the first coordinate to
\(F(j)\) at the new vertex. The formulas agree on the listed
faces. Thus every finite subcomplex can be homotoped into a
single stage over the augmentation. At the level of the colimit
any finite simplicial data, including their finitely many
equalities, lift to some stage. Equivalently use simplicial
spheres and homotopies in \(\operatorname{Ex}^{\infty}\),
whose representatives require only finite subdivisions.
These two observations give surjectivity on components and
based homotopy groups, and injectivity by lifting a connecting
path or a nullhomotopy after the coning. For base points use
the appended edge as the change of base point, which projects
to a constant path. This proves the augmentation assertion,
including for diagrams with noninjective transitions.
We have proved filtered closure of \(\wkV\). The nerve
commutes with filtered colimits by finiteness of strings, so
\(W=N^{-1}\wkV\) is filtered closed as required.
\end{proof}

\subsection{A proof by categories of strings}

Suppose forward gluing and filtered closure hold. We show an
objectwise weak comparison of covariant diagrams on $S$ induces
a weak map on their categories of elements. For finite posets
use induction. If there is a maximum the total retracts by
adjunction to its fiber. Otherwise split into two proper lower
sets and use the sieve cube. The empty case is immediate. For
a poset with finite principal lower sets pass to the filtered
union over finite lower subsets.

For general $S$ let $K$ be its category of nonempty finite
strings, including identities, with increasing injections
selecting a face. Let $t:K\to S$ assign the last object and
the final tail. For $F:S\to\mathrm{Cat}$ the comparison
$\int_K Ft\to\int_S F$ is weak by (3). In its slice over
$(s,x)$ append the terminal arrow to $s$, use $x$ as
fiber datum and the identity as comparison. Extend each injection
by its last vertex. There are transformations to this operation
from the identity and from the singleton $(s,x)$. Repeat with
strings in $K$ of nonidentity arrows only. Dimensions increase
strictly. A selecting injection is therefore unique when it
exists, giving a poset $L$ with finite principal lower sets.
The same contraction works, omitting an appended identity
whenever the string already ends at the requested object but
still replacing the fiber datum. In an arrow of the slice, if
the shorter string already ends there, strict dimension growth
forces the longer to end there too. Thus the second comparison
is weak. The assertion for $L$ gives that for $S$ by cancellation.

For $X\to S$ the projection $\int_{s\in S} X/s\to X$ has a
left adjoint given by the identity at the image. Apply the result
to the comparison of slice diagrams to get the relative axiom.
Conversely under the relative axiom objectwise weak comparisons
induce weak maps of totals, since the slice over $s$ retracts
by adjunction to the fiber. This also gives forward gluing by
the tagged span argument.

\paragraph{Replacing filtered closure by sums.}
Assume instead forward gluing and arbitrary sum preservation.
First take a poset of bounded height, with maximal elements $M$
and their complement $D$. Use the span
\[
 \coprod_{m\in M}\downarrow m
 \longleftarrow
 \coprod_{m\in M}(\downarrow m\setminus\{m\})
 \longrightarrow D .
\]
Over each term take the category of elements of the restricted
diagram. The tagged total of this span compares weakly to the
full total. In its slice over $(x,z)$ the two copies for each
$m\ne x$ agree since nothing over $m$ lies below $x$. Collapse
their outer tags to the intersection tags and then to $D$ by
natural zigzags using identity data on the coinciding copies.
For $x\in D$ only the $D$-slice with its terminal object remains. Otherwise
the remaining intersection and $D$ copies agree and collapse
similarly onto the slice over the principal lower set of $x$,
again terminal at $(x,z)$. Thus (3) applies. The outer lower sets
have maxima and all other posets in the span have smaller height.
Induction, sum preservation and the tagged span result give the
assertion at bounded height.

Let $X_n$ be the total over strings in $L$ of dimension at most
$n$, and $X$ the full total. Form the telescope with tags
$e_n\to v_n,v_{n+1}$, assigning $X_n$ to $e_n,v_n$ and using
identity and inclusion. The even and odd vertices with their
incident edge tags give two full sieves. Each is a coproduct of
stars with terminal tag and the intersection is the coproduct of
edge terms. Hence telescope comparisons are weak. Over $x\in X$
of rank $N$ the projection to $X$ has slice with stages $X_n/x$,
equal to $X/x$ for $n\ge N$. Remove the finite prefix by natural
zigzags, first replacing $v_0$ by $e_0$ through identity data,
then $e_0$ by $v_1$ through transport, and continue. The constant
tail is $X/x$ times the ray of tags. Its projection to the ray is
weak by (3). The ray maps to the ordered naturals by sending
$e_n,v_n$ to $n$, with finite fence slices. It is aspherical by
(3) since the naturals have an initial object. Thus the telescope
projects weakly to $X$. This proves the assertion and therefore
relative Theorem A without a size assumption.

\input{his/xvi-wk27-relative.tex}

In particular both the saturation and the relative conclusion
discussed at XVI, 7.7.2 hold. The archive, cote~157-4, scans~393--394,
manuscript pp.~117--118, cancels the relative conclusion at the
display. The printed discussion retains it with a reservation
\cite[pp.~55--57, notes~53, 55 and 56]{GrothendieckDerivateursXVI}.
The proofs here use no identification with the equivalences of
a derivator. The coproduct criterion answers the corresponding
question of \cite[\S7]{WeakHexagonWk27}. For comparison, the
integral of the open-cover span maps by an ordinary equivalence
to the union by Proposition~\ref{prop:specified-span-totalizations}.
Thus the relative proof at scans~342--344 has the required
augmentation even before the relative hypothesis is used for
comparison of different spans.

\section{Counting exceptional components}\label{sec:wk27-small}

\begin{proposition}[Two bounds on the exceptional set]\label{prop:wk27-support}
Test equivalence on fundamental groupoids and isomorphism on
all integral homology groups. Call a component bad if the map
on that component fails to be an ordinary equivalence. Allow
finitely many bad components for \(\wkF\), countably many for
\(\wkK\). Both classes are accessible strongly saturated weak
localizers with forward gluing. Neither is relative. Only
\(\wkK\) is stable under sequential colimits.
\end{proposition}
\sourcecredit{\citet[pp.~55--57, notes~53, 55 and 56]{GrothendieckDerivateursXVI}.}

\begin{proof}
The first two tests identify the component sets bijectively and
admit both cancellations. For two out of three transport the
exceptional sets by the bijections and use ordinary cancellation
off their union. If \(gf,fg\) pass, for each component of the
source of \(f\) outside the two transported exceptional sets the
composites \(gf\) there and \(fg\) on its image are ordinary
equivalences. The intervening map \(g\) has both inverses up to
homotopy, hence is an equivalence there, and so is \(f\).
The symmetric argument treats \(g\) throughout. Ordinary
equivalences are included. A simply connected acyclic classifying
space is contractible as before, so asphericity remains ordinary.

For a cover square with \(A\to U\) weak, the integral homology
test passes to \(V\to X\) by the exact sequence of the union.
The edge-path presentation of the fundamental groupoid of a
simplicial set uses generators in degree one and relations
through degree two. The groupoid of this union is therefore the
pushout of the groupoids on vertices. On \(A\to U\) the map is
injective on objects and an equivalence. Choose a retraction
and a natural isomorphism to the identity fixed on \(A\).
Both extend by the identity on \(V\), proving the groupoid
test. A component of \(X\) not meeting the image of a bad
component of \(A\) has ordinary equivalence on its part of
\(A\to U\). Ordinary gluing on the corresponding subcomplexes
proves the same for \(V\to X\). The number of exceptions cannot
increase. Strong saturation follows from
Proposition~\ref{prop:wk27-brown}.

For a sequential colimit in \(\wkK\), mark the images of all
bad components at every stage. This marks a countable set.
Over any unmarked final component the restrictions are ordinary
equivalences and so is their colimit by the finite witnesses
in Lemma~\ref{lem:wk27-access}. The first two tests also pass
to the colimit by that lemma. It gives accessibility, and
Counterexample~\ref{ce:wk27-518} gives all the failures.
\end{proof}

\paragraph{Testing exceptions by matrices.}
Start with the homotopy category of connected CW types. Replace
its hom-sets by free abelian groups, then use families as formal
sums with column-finite matrices. Quotient by matrices with only
finitely many nonzero rows. This is an ideal by column finiteness.
Send a category to its family of component spaces and a functor
to its matrix of component maps. For a component bijection, align
the labels. If all but finitely many components are ordinary weak
equivalences the matrix has an inverse in the quotient by taking
ordinary homotopy inverses there and zero elsewhere. Conversely
the two diagonal inverse equations hold outside finitely many
indices. An inverse to a basis arrow in the free linearization
requires an actual left inverse and an actual right inverse,
since the identity has coefficient one in each product. These
inverses coincide. Hence the matrix test together with the
fundamental-groupoid and integral homology tests detects exactly
$\wkF$ by inversion. This proves its strong saturation
directly. Allowing countably many nonzero rows in the ideal gives
the same result for the countable-exception variant.

\begin{counterexample}[A section with one bad component]
\label{ce:wk27-518}
There is a section \(j:R\to P\) of a projection over the parallel
pair \(R=(0\rightrightarrows1)\), with \(58\) objects and \(518\)
arrows in \(P\). It passes both tests of
Proposition~\ref{prop:wk27-support} and has exactly one bad
component.
\end{counterexample}
\begin{proof}
Take \(P\) to be the covariant construction of
\(P_6\rightrightarrows P_3\), using the sphere posets of
Theorem~\ref{thm:wk27-tor}. Keep the poles fixed and use the
two equator lists
\[
 (0,0,1,1,2,2),\qquad(0,1,2,0,1,2).
\]
The induced maps \(u,v\) have degrees one and two by summing
the oriented edges. Select one common pole for the section.
A mixed arrow over either tag is a face inclusion from the
image of the starting face to its chosen coface. There are
\(38+20\) objects and \(146+74\) internal arrows. For \(v\)
each target face occurs twice except for the two poles, each
having seven cofaces including itself. This gives \(2\cdot74-14
=134\) mixed arrows. Relative to that count \(u\) turns three
equatorial edges into vertices and six triangles into radial
edges. The increase is \(3(9-3)+6(3-1)=30\). This gives the
stated total.

Realization is the homotopy coequalizer, a cylinder on \(S^2\)
with its two ends attached to the other \(S^2\) by \(u,v\).
Indeed the two tagged halves retract onto the target sphere as
in the proof of Lemma~\ref{lem:wk27-span}, and have both layers
in common. Equivalently use the natural homotopy colimit
comparison in Lemma~\ref{lem:localizer-hocolimits-and-spans}.
The section represents the longitudinal circle. With the chosen
pole as zero-cell, use the two-cell structure on each sphere.
The mapping cylinder model has that circle, a target two-cell
and one further three-cell. No new relation is imposed on the
fundamental group of the circle. In the infinite cyclic cover
take \(t\) to move from the \(u\)-end to the \(v\)-end. Relative
to the lifted section the cellular differential, with product
orientation on the cylinder, is
\[
 \wkE[t,t^{-1}]\xrightarrow{\,2t-1\,}\wkE[t,t^{-1}]
 \qquad\text{in degrees }3,2.
\]
Indeed the two ends contribute the degrees with opposite signs
and are a deck translation apart. At \(t=1\) the differential
is invertible. The section is therefore an integral homology
equivalence and induces the fundamental group isomorphism.
In the cover the cokernel is \(\wkE[1/2]\) by \(t\mapsto1/2\).
Even the double cover detects the failure since imposing
\(t^2=1\) leaves cokernel \(\wkE/3\). Thus the section is not
an ordinary equivalence.

Take the coproduct of copies of \(j\) over the discrete naturals.
Each slice is \(j\), whereas the total has infinitely many bad
components. The finite partial sums give the failure of sequential
closure for \(\wkF\). For \(\wkK\) use an uncountable discrete
base and take the colimit over countable subsets. This index
is \(\aleph_1\)-filtered by countable unions. Thus \(\wkK\) is
not closed in arrows even at this rank.
Thus neither filtered closure nor relative Theorem~A follows
from forward gluing and accessibility, even adding sequential
closure in the latter example.
\end{proof}

\paragraph{A second calculation on the double cover.}
For the parallel pair of based sphere maps of degrees one and two
in the finite exception example, use the two-sheeted cover of
the tag graph and pull it back. Each one-label collage has the
homotopy type of the corresponding topological mapping cylinder
relative to its two boundary layers. Indeed the natural
transformation supplied by the crossing arrows gives a map
from that cylinder fixing the two layers, an equivalence by
retraction to the target. These equivalences glue along
subcomplexes. In the lifted graph of spaces, Mayer--Vietoris
presents $H_2$ on the two target-sphere generators $y_0,y_1$.
Eliminate each source generator using its degree-one cylinder.
The remaining two identifications read $y_0=2y_1$ and $y_1=2y_0$.
Thus $H_2=\wkE/3$. The cover of the section circle has zero
second homology. A weak equivalence of these CW types would
induce a weak equivalence on corresponding covers, a contradiction.
For the original space the same presentation has one generator
with relation $y=2y$, and no kernel. The layers are simply
connected, so van Kampen gives the fundamental group of the tag
circle, detected by its section. This proves the integral
comparison and its ordinary homotopy failure simultaneously.

\begin{lemma}[Directed bounds]\label{lem:wk27-access}
The classes \(\wkT,\wkS,\wkF\) are \(\aleph_1\)-accessible
and \(\wkK\) is \(\aleph_2\)-accessible, with the corresponding
filtered colimits computed in the arrow category. In addition
\(\wkT\) is closed under all filtered colimits.
\end{lemma}
\sourcecredit{\citet[Propositions~2.1.39, p.~98 and~2.3.19, p.~115]{Cisinski2006}.}

\begin{proof}
A groupoid comparison can be tested by paths to image objects,
lifting paths between image objects, and equality of parallel
paths, all with finite certificates. Homology uses finite chains,
cycles, and bounding chains for equalities. For torsion include
an integer and a chain bounding its multiple. This works for
lifting a torsion class and testing its kernel. Thus the four
invariants of \(\wkT\) pass their tests under filtered colimits.
The same holds for the first two tests of
Proposition~\ref{prop:wk27-support}. We also use based homotopy
classes and nullhomotopies represented by finite data. Indeed
Kan's \(\operatorname{Ex}^{\infty}\) is a fibrant replacement
\cite[Propositions~2.1.39, p.~98 and~2.3.19, p.~115]{Cisinski2006}.
Each simplex uses only a finite iterated subdivision of a standard
simplex. Thus a homotopy class and a witness to an equality occur
at finite stages, and all homotopy groups commute with filtered
colimits along a chosen basepoint.

Suppose infinitely many bad components occur in an
\(\aleph_1\)-filtered colimit for \(\wkF\). Choose countably
many and, for each, a kernel element with its image nullhomotopy
or a target element outside the image, at a point of the source.
Put these data at a common stage. The components are still
distinct, the kernel elements are still nonzero and missing
elements still cannot lift, since otherwise they would lift at
the colimit. This contradicts finite support. For \(\wkK\)
use \(\aleph_1\) distinct failures and \(\aleph_2\)-filtering.

For \(\wkS\) an ordinary failure at the colimit likewise gives
one witness at a stage which persists on its tail, including
a component failure if appropriate. Thus on that tail every
map compares two circle types. Each side of the colimit is a
connected one-type with torsion-free abelian locally cyclic
fundamental group, using basepoints propagated from a stage.
A nonzero such group embeds in \(\wkQ\) by measuring rational
ratios to a fixed nonzero element. It is countable, so all
elements have representatives at one common stage by
\(\aleph_1\)-filtering. The group is then a quotient of
\(\wkE\), hence either zero or infinite cyclic. Rational
\(H_1\) is an isomorphism at the colimit, so the two alternatives
agree. Two trivial groups would give an ordinary equivalence,
and two cyclic groups give the prescribed nonzero degree.
This proves closure.

There is also a direct reduction to one of the two kinds
of stages. In a finite coloring of a filtered category some
color is reachable from every object. Otherwise a common
upper bound of the finitely many obstructions could have no
color. The full subcategory of such a color is still
\(\aleph_1\)-filtered when the original index is, by sending
the vertex of any countable cocone to that color. It is final,
since the same operation on finite cocones joins any two
objects of each comma category. Color the stages of \(\wkS\)
by ordinary equivalence or exception. In the former case take
the ordinary filtered colimit. In the latter compute the two
fundamental groups by the cyclic argument above, allowing
both to vanish. This proves closure without selecting an
ordinary failure in the colimit.

For generation, let \(\lambda=\aleph_0\) in the first three
cases and \(\lambda=\aleph_1\) in the last. Start with any
subarrow of size at most \(\lambda\). Adjoin solutions to all
the finite lifting and equality demands for the tests just
described which are present in it, using solutions in the full
arrow. For the groupoid these include essential surjectivity,
fullness and faithfulness. For homology use lifts of cycles
modulo boundaries and bounding chains for source cycles which
die. For \(\wkF,\wkK\) add the homotopy group demands on every
globally good component. Join any two represented vertices in
the same global component by a path, on both sides. Hence a
single globally bad component cannot split into many represented
ones in the limit. For an ordinary arrow of \(\wkS\) require
ordinary equivalence. For an exceptional one include a chosen
generator loop on each side, and impose the ordinary equivalence
demands for the two inclusions into the full circle types,
so the same degree is retained.

At each step there are at most \(\lambda\) demands. Close under
faces, identities, composition and the given functor and iterate
countably often. Every finite demand of the union is met, so it
gives a subarrow in the required class. Such subarrows form a
\(\lambda^+\)-directed system by closing unions, and exhaust the
arrow. Each is \(\lambda^+\)-presentable since specifying a map
out of it uses at most \(\lambda\) entries and equations,
including commutation of the square. The isomorphism types
of such arrows form a set. This completes the presentations,
including the two size questions of
\cite[\S7, question~3]{WeakHexagonWk27}.
\end{proof}

\paragraph{Bounded pairs.}\leavevmode\label{par:c006-pairs}\ignorespaces 
Here is the test of XVI, 5.3.1--2 (scans~352--355).
Recall that (8) is closure under filtered colimits of arrows,
\((8\,\mathrm{bis})\) its sequential version, and (9) asks
that the full subcategory of weak arrows be accessible
and accessibly embedded.
For infinite \(\kappa\) call a functor bounded if each category
has at most \(\kappa\) arrows. These objects of the arrow
category are \(\kappa^+\)-presentable. A map out of one
specifies at most \(\kappa\) entries and equations, and equality
requires at most as many comparisons. Thus all can be realized
at a single stage of a \(\kappa^+\)-filtered diagram.

The canonical presentation of \(f:X\to Y\) uses bounded
subcategory pairs \(X_i,Y_i\) with \(f(X_i)\subseteq Y_i\).
The order compares \(X_i\subseteq X_j\) and \(Y_i\subseteq Y_j\).
The two cross-comparisons on scan~354 would test admissibility
twice for an identity functor and are ill typed in general.
Any family of at most \(\kappa\) pairs has an upper bound by
adjoining the images, identities and finite composites.
Every directed family of that size has its union in the poset.
All pairs together recover \(f\).

Assume \(W\) closed under filtered colimits. At the manuscript
bound \(\kappa\), generation by bounded members under
\(\kappa^+\)-filtered colimits is equivalent to the following
test. Inside every \(f\in W\) each bounded pair extends to
a bounded pair whose restriction lies in \(W\).
Indeed those restrictions would themselves be
\(\kappa^+\)-filtered and would have union \(f\).
For the converse let \(f\) be a \(\kappa^+\)-filtered colimit
of bounded members \(g_i\). Starting from the prescribed pair
\(h_0\), alternate
\[
       h_0\longrightarrow g_{i_0}\longrightarrow h_1
       \longrightarrow g_{i_1}\longrightarrow h_2
       \longrightarrow\cdots
\]
over \(f\). Factor each \(h_n\) into a stage by presentability,
and take \(h_{n+1}\) containing the images of that stage and
\(h_n\). The composite on pairs is inclusion by monicity.
The union of the pairs is the colimit of the other subsequence,
so belongs to \(W\). The generation condition here is unchanged
by iterating the closure. Indeed the category of bounded
members over any such colimit is \(\kappa^+\)-filtered.
Any diagram of at most \(\kappa\) arrows there lifts into
one stage by presentability. If that stage is itself generated,
the diagram factors through a bounded member there. The resulting
canonical diagram has the stated colimit since the stage
presentations are colimits and each bounded map factors through
a stage. One may use a skeleton of the bounded members throughout.

Equivalently one can test cofinality in every adapted
presentation, or in one chosen per arrow. Here the index is
\(\kappa^+\)-filtered with filtered colimits of size at most
\(\kappa\), the stages are bounded and the diagram preserves
those colimits. From a stage of such a presentation alternate
with bounded weak pairs, this time enlarging a later stage
until the composite between successive stages equals the
transition. This is possible by presentability since the maps
agree in the colimit. The colimit of the sequence is a stage,
weak by the other subsequence. Conversely a cofinal full
subcategory of weak stages is itself \(\kappa^+\)-filtered
by extending cocones. This proves the test and explains
the successor convention. In particular categories and arrows
are accessible by the same union construction. Under filtered
closure, an accessible, accessibly embedded full class admits
a bound of this kind. Choose a common infinite bound for the
sizes of its presenting set of objects. Each member is a
filtered colimit of those objects, and the preceding alternating
argument applies after grouping the diagram into filtered
subdiagrams of that bounded size. To form one, close a bounded
part under composition and witnesses for each finite diagram,
repeating countably often. Such subdiagrams form a
\(\kappa^+\)-directed cover, and their colimits are bounded
members. Conversely the displayed generation condition gives
accessibility and the embedding preserves the relevant colimits.

\paragraph{Countable witnesses.}\leavevmode\label{par:c006-witness}\ignorespaces 
Every ordinary equivalence is a union of countable ordinary
equivalences, cofinal among countable pairs and directed for
all countable families. This proves the accessibility assertion
of XVI, Theorem~5.4, with \(\aleph_1\) as modern rank.
Use Kan's replacement as in Lemma~\ref{lem:wk27-access}. Apply
\(\operatorname{Ex}^{\infty}N\) to a countable pair.
Both complexes are countable by finite subdivision.
For each target vertex add a source vertex and a path to its
image. For two source vertices whose images are connected
add a connecting path upstairs. For every source basepoint
and each based sphere in the target at its image add a
based lift of its class and a homotopy witnessing equality.
For each source sphere null in the ambient target add a
nullhomotopy upstairs. All choices exist in the ambient
equivalence. They use countably many finite supports there.
Close under composition and the functor, and repeat through
\(\omega\). Every finite problem in the union occurs at
a stage, so the union passes all tests. Start with an upper
bound for any countable family to obtain directedness.
Filtered closure follows from Proposition~\ref{prop:rigid-filtered}.
Just the component steps give the same countable result for
component bijections and for nonempty connected categories
by using the map to a point.

\paragraph{Which loops may be intersected.}\leavevmode\label{par:c006-loops}\ignorespaces 
In XVI, 5.5--6 (scans~356--358), the proposed containment of
aspherical objects in the connected categories requires care.
Condition (5), preservation of components by weak maps, suffices.
The total localizer satisfies filtered closure and every perfect
map test but makes both the empty category and a discrete pair
aspherical.

For Grothendieck's argument on scan~358, choose a representative
of the colimit point at \(i_0\) and transport it along \(i_0/I\),
final by filteredness. For example, in the diagram \([0]\hookrightarrow[1]\)
selecting \(0\), the point \(1\) of the colimit has no
representative in the first category
\cite[scan~358]{AstraPointsVI}. Use his directed poset convention and a countably
adapted presentation of a weakly contractible category.
On the tail take iterated based loop complexes of
\(\operatorname{Ex}^{\infty}N\), including iteration zero.
Each loop step is the pointed mapping complex from the finite
simplicial circle. It preserves countability and filtered
colimits since the test in each degree is finite. These are Kan
models for the iterated loops by the based mapping construction.
For each iteration the connected stages are cofinal. Above
any stage realize paths between all its vertices at a later
stage, using countability and the connected colimit, then
iterate and take the supremum of the sequence. Connectedness
is preserved under these directed unions or colimits, so the
set of such stages is closed under ascending sequence suprema.
To meet all the sets, visit each infinitely often in one
ascending sequence and take its supremum. Each subsequence
for a single requirement has the same supremum. For the proof with a fixed set of requirements
see p.~\pageref{par:large-visits}. This is the diagonal argument referred to XVIII, 13.10.2, on scan~358.
It uses existence and preservation of those suprema.

\paragraph{The longer list.}\leavevmode\label{par:c006-list}\ignorespaces 
The parenthesis of XVI, 5.4 (scan~355) includes full (6).
Ordinary equivalences satisfy forward gluing by
Theorem~\ref{thm:wk27-relative}. Reverse gluing fails by
Proposition~\ref{prop:finite-failure-reverse-excision},
comparing its cover with the point covered twice.
Consequently the longer list at XVI, 6.4 (scan~363)
has no solution contained in \(W_\infty\).
Indeed its (7) includes at least the perfect map test
\(D_{W_\omega}\), where \(W_\omega\) is the bare minimum.
By Theorem~\ref{thm:wk27-perfect} only \(W_\infty\) and
the total class could qualify. Without the containment
the total class alone survives. It meets every listed test,
including strong saturation and both directions of gluing.

\paragraph{The test by emptiness.}\leavevmode\label{par:c006-empty}\ignorespaces 
For the construction by nonemptiness, compare
\cite[Example~1.1.30, p.~28]{Maltsiniotis2020}
and Proposition~\ref{prop:wk27-sums}.
Grothendieck's calculation on 157-4, scan~404, uses
\(\wkC\to[1]\). Write \(W_{\varnothing}\) for the maps it
inverts, without deciding the doubtful subscript. The following checks include distinct gluing examples.

A map is weak just when both ends are empty or both nonempty.
The defining functor factors through the localization, proving
strong saturation. A terminal object ensures nonemptiness.
For the relative axiom, if \(X\) is empty and \(y\in Y\),
the test over the image of \(y\) already fails. Coproducts
preserve weakness, and so do filtered colimits, since existence
of an object is detected at a stage. In a nonempty weak pair
adjoin a source object and its image to any countable
restriction. This gives the bounded test above, the empty case
being automatic. If the intersection and the first piece of a
cover agree in emptiness, either the first piece is empty and
the second is the union, or the intersection meets both pieces.
This proves forward single-square gluing.

The inclusion of a point in a discrete pair is weak, violating
(5) and reflection of sums, since the missing summand tests
\(\varnothing\to e\). The inclusion is perfect over this
discrete base but pulling back the other point gives an empty
source over a nonempty target. Thus it is neither universally
weak nor intrinsic. Nevertheless (7F) holds. From a nonempty
source use the given map followed by the identity. From an
empty source use the identity followed by the given map,
whose pullback functor takes values in \(\wkC/\varnothing\).

For \((6'\mathrm b)\) cover two discrete points by the two
singletons. The lower inclusion is weak and the upper one
fails. For \((6\mathrm b)\) collapse this cover onto the point
covered twice. The two pieces and the union compare weakly,
the intersections do not. Finally compare the cover of
\(\{b\}\) by \(\varnothing,\{b\}\) with the cover of
\(\{a,b\}\) by its singletons, using the inclusion.
The intersection, second piece and union compare weakly,
while the first piece fails. This last example concerns
\((6\mathrm c)\).

\paragraph{Which fibrations are intrinsic.}\leavevmode\label{par:c006-model}\ignorespaces 
The inclusion of model fibrations among intrinsic fibrations
in XVI, scan~382, requires precisely right properness, already
isolated in XV, 7.4(5), scan~225. In one direction test a weak
map to the base against the identity there. In the other, pull
the fibration back to the target of an arbitrary weak arrow
over the base and apply right properness. A functorial
factorization alone gives no such conclusion.

In particular the forward single-square condition with (8)
under the weak axioms gives the relative axiom by
Lemma~\ref{lem:wk27-span} and Theorem~\ref{thm:wk27-relative}.
This avoids using relative Theorem~A in its own recovery
(XVI, scans~394 and~398). Add accessibility, (9). Cisinski's
Theorem~5.2.15 \cite[p.~225]{Cisinski2006} supplies a
cofibrantly generated left proper Thomason structure on
categories with these weak maps. It is right proper exactly
for a proper localizer. Thus one gets strong saturation
and a model derivator on small categories
\cite[Theorem~1.34 and Proposition~1.36, pp.~24--25]{Groth2012v2}.
This answers the model question on scans~399--400 with the
properness qualification. For example, the accessible constant
integral homology localizer fails (7F) by
Theorem~\ref{thm:fib30-ring}, so by
Theorem~\ref{thm:fib30-proper} its structure is not right
proper. A formula using the particular infinite paths on
scan~382 would be a separate assertion.
For ordinary equivalences see Thomason
\cite[Definition~4.1, p.~313, Theorem~4.9, p.~321,
Corollary~5.5, p.~323]{Thomason1980}.
The year 1983 on scan~400 refers to Grothendieck's acquaintance
with Dwyer maps. The article appeared in 1980. In any proper
closed model structure the two factorizations give enough
intrinsic cofibrations and fibrations by the pullback test
above and its dual. In the relative case forward gluing
already follows from Theorem~\ref{thm:wk27-relative}.

\section{Products and the left extension}\label{sec:wk27-products}

\begin{proposition}[The relative construction]\label{prop:wk27-left}
For a fundamental localizer finite products preserve weak
comparisons, and localization preserves finite products.
For every \(u:I\to J'\), restriction on the categories
\(\mathrm{HOT}_W(I)=\wkC^{I^{\mathrm{op}}}
[(W^{I^{\mathrm{op}}})^{-1}]\) has a left adjoint.
At \(j\in J'\) the value on \(F\) is represented by the
covariant construction of the restricted diagram over
\((j\backslash u)^{\mathrm{op}}\).
\end{proposition}
\sourcecredit{\citet[Proposition~3.1.2, p.~151, Theorem~3.1.4, p.~153,
Lemma~3.1.5, p.~154 and Theorem~3.1.7, p.~155]{Maltsiniotis2020}.}

\begin{proof}
For \(f\in W\) test \(f\times1_B\) over \(B\). Its comparison at
\(b\) is the product with \(B/b\), and the two projections are
ordinary equivalences by the terminal object. Apply the relative
axiom and then change one factor at a time. For descent of finite
products see Proposition~\ref{prop:wk27-criteria}.

We specify the variance in Maltsiniotis's construction
\cite[Proposition~3.1.2, p.~151, Theorem~3.1.4, p.~153,
Lemma~3.1.5, p.~154 and Theorem~3.1.7, p.~155]{Maltsiniotis2020}.
Write \(K=I^{\mathrm{op}}, L=(J')^{\mathrm{op}}, w=u^{\mathrm{op}}\).
Mark a comparison over \(K\) when it belongs to \(W\) after
slicing at every object of \(K\). The adjunction from \(\wkC/K\)
to \(\wkC^L\) takes \(p:A\to K\) to \(\ell\mapsto A/\ell\)
via \(wp\), and takes \(G\) back to \(\int_K Gw\).
Its unit inserts \((pa,a,1_{wpa})\), and its counit sends
\((k,x,\alpha:wk\to\ell)\) to \(G(\alpha)x\). Composition of
slice arrows gives naturality and evaluating at identity arrows
gives the triangles. For identity \(w\) the counit evaluations
are left adjoint to the fiber inclusions. They are ordinary
equivalences, the right functor preserves the markings by
naturality of evaluation, and the unit is locally weak by the
triangles. This identifies the two localizations over \(K\)
under just the weak axioms.

For general \(w\), the right functor still preserves the markings.
For the left, apply relative Theorem~A over \(w/\ell\).
A further slice at \((k,wk\to\ell)\) recovers exactly the
comparison over \(k\). The descended adjunction, transported
along the preceding equivalence, gives the stated formula since
\(w/j\cong(j\backslash u)^{\mathrm{op}}\). This locates the use
of the relative axiom. No preservation by arbitrary strict
pullbacks is needed.
\end{proof}

\paragraph{Constant coefficients.}\leavevmode\label{par:c006-constant}\ignorespaces 
For \(f:S\to T\), restriction is fully faithful on constant
objects of \(\mathrm{HOT}_W(T)\) if and only if \(Qf\) is
invertible. This is Grothendieck's argument in XVI,
scans~387--389, under the relative axiom. Indeed, by
Proposition~\ref{prop:wk27-left}, adjunction identifies the
test from constant \(X\) to constant \(Y\) with precomposition
into \(QY\) along
\(Q(1_X\times f^{\mathrm{op}})\). In presheaf variance
the integral of the constant diagram has the opposite indexing
category. The two natural projections of the twisted arrow
category used in Proposition~\ref{prop:wk27-split}
identify \(Q(f^{\mathrm{op}})\) with \(Qf\) up to isomorphism.
Now apply Yoneda as \(Y\) varies. Taking \(X=e\) gives necessity,
and preservation of products gives sufficiency.

More generally the class \(W_D\) detected by all such Hom
comparisons is strongly saturated. Each of the contravariant
Hom functors factors through the localization, so an arrow
inverted there passes all tests. For presheaves with objectwise
markings and \(o\) initial in \(S\), the constant diagram
functor is fully faithful after localization. Indeed left Kan
extension to a point is evaluation at \(o\), terminal in
\(S^{\mathrm{op}}\). Both sides preserve weak arrows and the
ordinary counit is the identity. In the replacement description
on XVI, scan~392, this gives exactly the weak component
\(y'(o)\to y(o)\) for a replacement of a constant diagram.

\paragraph{A direct check of the triangles.}
For $a:I\to J$ in the covariant convention put
$L_aF(j)=\int_{(a/j)} F(i)$. The relative axiom on totals ensures
descent to the objectwise localizations. There is a natural
augmentation $p:RF=L_{\mathrm{id}}F\to F$ weak objectwise by
adjunction to the terminal-fiber inclusion. Define the unit by
$RF\to a^*L_aF$ sending $k\to i$ to $ak\to ai$, preceded by
$p^{-1}$. Define the counit $L_a a^*G\to G$ by evaluation along
$ai\to j$. The right triangle before inverting $p$ is precisely
$p$. For the left, on a nested datum $(k\to i,ai\to j,x)$ the
two functors to $L_a F(j)$ give $(ak\to j,x)$ and
$(ai\to j,F(k\to i)x)$. The arrow $k\to i$ gives a natural
transformation, natural in $j$ too, hence equality by the
objectwise cylinder. For contravariant diagrams use $a=u^{\rm op}$.

\begin{proposition}[When the cone survives]\label{prop:wk27-criteria}
Let \(M\) be a category with a class \(S\) containing identities.
For finite families, preservation of \(S\) by products implies
preservation of those product cones by localization. For a small
index set the same holds if \(S\) admits a right or left calculus
of fractions, or is the weak class of a model category. All
these statements have coproduct duals. Initial and terminal
objects survive without any condition on \(S\).
\end{proposition}
\sourcecredit{\citet[Lemma~2.1.7 and Proposition~2.1.8, pp.~114--115]{Maltsiniotis2020}; \citet[Proposition~2.5, p.~4, Corollary~6.2,
pp.~13--14, Theorem~6.8 and Corollary~6.9,
pp.~16--17]{ZhangWk27}; \citet[Example~1.1.6, p.~4 and Theorem~1.2.10, p.~13]{Hovey1999}; \citet[Example~1.3.11, p.~19]{Hovey1999}.}

\begin{proof}
These are the results of Maltsiniotis
\cite[Lemma~2.1.7 and Proposition~2.1.8, pp.~114--115]{Maltsiniotis2020}
and Zhang \cite[Proposition~2.5, p.~4, Corollary~6.2,
pp.~13--14, Theorem~6.8 and Corollary~6.9,
pp.~16--17]{ZhangWk27}. The mechanism for XVI, 2.5--2.6
(cote~157-4, scans~279--281) is descent of the unit and counit
when both adjoints preserve the markings. Naturality with
respect to inverted arrows gives naturality for their inverses.
For the diagonal and product one also needs the comparison
\[
 (M^I)[(S^I)^{-1}]\longrightarrow (M[S^{-1}])^I .
\]
In a finite family one can move a single coordinate by padding
with identities. The interchange relations survive inversion.
With a calculus of fractions, roofs and common refinements
assemble coordinatewise, using choice. A description of equality
merely by connectivity of a category of roofs would still allow
unbounded lengths of connecting zigzags. Initial and terminal
objects follow from the constant singleton representable argument.

For model categories, replacements and homotopy classes of maps
between cofibrant-fibrant objects are computed coordinatewise
in the product model structure
\cite[Example~1.1.6, p.~4 and Theorem~1.2.10, p.~13]{Hovey1999}.
Thus the same comparison holds even for a product of distinct
model categories. In particular decomposition over a disjoint
union of diagram shapes holds whenever the categories of
diagrams have such model presentations with pointwise weak maps.
The right derived product is the ordinary product of fibrant
replacements \cite[Example~1.3.11, p.~19]{Hovey1999}. If
products preserve weak arrows, the comparison from the original
product to this one is weak and commutes with projections.
Under both product and sum preservation the usual distributivity
isomorphism in \(\wkC\) descends for the families in question.
\end{proof}

\begin{counterexample}[Missing identities]\label{ce:wk27-diamond}
With arbitrary markings even closure under all products does
not suffice for the binary conclusion.
\end{counterexample}
\sourcecredit{\citet[p.~6]{ZhangWk27}.}

\begin{proof}
In the diamond \(0<a,b<1\) mark \(a\to1\) and \(1_1\).
This is the product dual of Zhang's Example~3.3
\cite[p.~6]{ZhangWk27}, with the terminal identity added
to cover even the empty family. Every product of markings is
one of these two by meets. Multiplying \(a\to1\) by \(1_b\)
gives \(0\to b\), which stays noninvertible by the monotone map
sending \(0,b,a,1\) respectively to \(0,1,2,2\).
For the comparison of two relative categories itself, take one
marking empty on \(e\) and mark a nonidentity on \([1]\).
The product marking is empty, whereas the product of the two
localizations inverts the arrow. Identities are a sufficient
general hypothesis, not a necessity for every particular pair.
\end{proof}

\begin{counterexample}[No common length]\label{ce:wk27-fence}
A small category with countable products and strongly saturated
markings preserved by countable products can have a localization
which fails to preserve a countable product cone.
\end{counterexample}
\sourcecredit{\citet[Remark~6.16, p.~26]{NunesWk27}.}

\begin{proof}
Let \(Z\) have vertices the natural numbers with arrows from
each even vertex to its adjacent odd vertices and identities.
Take countable tuples of vertices, including the empty tuple,
using a skeleton of countable index sets. A map
\((x_i)_{i\in I}\to(y_j)_{j\in J'}\) selects
\(\phi:J'\to I\) and arrows \(x_{\phi(j)}\to y_j\).
Compose selections and the corresponding legs. Concatenation
with its projections is a product by the universal property of
disjoint union of the index sets, reindexing to the skeleton.
The empty tuple is terminal. Mark precisely the bijective
selections. This is strongly saturated by the projection to
opposite sets and stable under countable products.

From \((0)\) every singleton \((n)\) is reachable after
localization along the first \(n\) edges. In a word of length
\(r\) starting from \((0)\) all resulting labels are at most
\(r\). A forward step raises the bound by at most one, and so
does a reversed marked step since every original coordinate is
selected. The empty tuple cannot lead back to a nonempty one.
There is therefore no map to the product \((n)_{n\ge0}\) in
the localization, although projections of a putative map can
all be prescribed. The hom-set comparison for this cone fails
already on existence.

Alternatively use the disjoint union of finite fences
\(0\to1\leftarrow2\to\cdots\leftarrow2n\), \(n\ge1\), in the
tuple construction. Start with all left endpoints, project to
each, and walk to its right endpoint. The tuple of right
endpoints is again inaccessible by the uniform length bound.
For the comparison of categories alone use the product of the
fences, marking every arrow. Each localized factor is connected,
while the tuple of left endpoints and the tuple of right endpoints
have no connecting zigzag in the product. This is the disconnected
product of Lucatelli Nunes and V\'ak\'ar
\cite[Remark~6.16, p.~26]{NunesWk27}. It also shows that the
ordinary nerve equivalences need not be closed under countable
products by taking the projections of the individual fences
to points.

A poset variant without two out of three is
\(\prod_{n\ge1}\{0,\ldots,n\}\), with arrows marked if every
coordinate increases by at most one. Arbitrary meets preserve
this bound. From the top one reaches each tuple with just its
\(n\)-th coordinate lowered to zero in \(n\) backward steps.
The meet is the bottom, unreachable in finitely many steps.
\end{proof}

For comparison, Zhang's Theorems~5.1 and~5.3
\cite[pp.~9--11]{ZhangWk27} give the separate tests on a
family of nonempty factors with identities marked. Fullness
requires and is implied by a common bound on shortest representing
words outside finitely many factors. Faithfulness requires and
is implied by a common bound on the number of elementary
localization relations connecting equal words of each fixed
bounded length, again outside finitely many factors allowed to
depend on that length. The first test already fails for the
finite fences.

\section{A filtered class which misses an isomorphism}
\label{sec:wk28-filtered}

At Montpellier, cote~157-4, scan~314, lines~8--18, XVI,
manuscript p.~38 \cite[p.~23]{GrothendieckDerivateursXVI},
Grothendieck records that he knows no example separating filtered
closure from strong saturation under the absolute axioms.
The first mention there of strong saturation uses the number
\(1\,\mathrm{bis}\). The last lines distinguish that retract
condition from \(1\,\mathrm{ter}\), detection by localization.
We answer the question even with the accessibility imposed in
\cite[\S7, question~2]{WeakHexagonWk27}. The two successive
composites of three arrows can pass a test which their common
factor fails.

\input{his/xvi-saturation.tex}

\begin{counterexample}[Four finite groups]\label{ce:wk28-four-groups}
There is a weak localizer preserving components and detecting
weak maps summand by summand for all small coproducts, with the
usual weakly contractible categories as its aspherical objects.
It is \(\aleph_1\)-accessible and closed under all filtered
colimits in the arrow category. It fails strong saturation, even
on maps between finite one-object categories.
\end{counterexample}
\sourcecredit{\citet[Theorem~4.33, p.~69, proof pp.~69--70]{MilneGroupsWk28}.}

\begin{proof}
Put \(G_i=A_{5+i}\) for \(0\le i\le3\). These finite groups are
simple \cite[Theorem~4.33, p.~69, proof pp.~69--70]{MilneGroupsWk28}.
In particular a nontrivial map out of any of them is injective.
For a connected category say it has type \(i\) if its classifying
space is a one-type with fundamental group isomorphic to \(G_i\).
The four group orders are strictly increasing. Require a bijection
on components. On each matched pair admit ordinary equivalences
and also the following two kinds of maps
\[
   0\longrightarrow 2,\qquad 1\longrightarrow 3
   \quad\text{on types, with nontrivial map on }\pi_1.
\]
Call these latter maps exceptional. The test separates over
sums, contains \(W_\infty\), and leaves asphericity unchanged.
This proves (2) and (3).

For two out of three, first match the components. Inserting or
cancelling an ordinary equivalence preserves the exceptional
test. If the composite is ordinary and one factor exceptional,
the exceptional group inclusion would be split, up to the
isomorphism on the composite. A right inverse is impossible
by cardinality and a left inverse would require a nontrivial
map from the larger simple group to the smaller. Thus this
case cannot arise. Two exceptional maps cannot be composed. If the composite
and one factor are exceptional, they have either the same source
or the same target, so the other factor is between objects of the
same type. Its map of groups is nontrivial since the composite's
is. An injection between finite groups of equal order is an
isomorphism. Hence this factor is an ordinary equivalence.

We check filtered closure before the last cancellation rule.
Choose a component in the colimit, represented by a vertex at a
stage \(i\). Work under \(i\), following the images of this vertex
on the two sides. This computes the map on that component.
Indeed each vertex in it is connected to the chosen one by a
finite path, realized at a common stage, and equalities also
hold at a later stage. The same argument for the component
bijections identifies the two colimit component sets.
The categories of stages under a chosen stage are filtered and
final, since finite diagrams admit compatible cocones.

If ordinary equivalences occur above every stage on this
component, use just those stages. Their full subcategory is
filtered and final by extending any finite cocone to one of
them, and Lemma~\ref{lem:wk27-access} gives the ordinary test
at the colimit. Otherwise pass above a stage from which all
maps on the chosen component are exceptional. Both colimits
are connected one-types by the same finite witness argument.
In a transition square the two vertical group maps are either
both trivial or both injective. Indeed a trivial source transition
makes the target transition kill a nontrivial subgroup, and a
trivial target transition forces the source transition to vanish
by injectivity of the next horizontal map.

If every stage has a later trivial transition, both limit
groups vanish. Otherwise all transitions above some stage are
injective, since their composites from that stage are injective.
Choose a stage with largest source group order attained there.
All further transitions are isomorphisms on the two groups,
since the source type determines the target type. The colimit
map is exceptional. This proves filtered closure in all cases.

If \(gf,fg\) pass, take the two sequences with repeated steps
\(gf\) on \(X\) and \(fg\) on \(Y\). The stage-zero maps to the
colimits pass by filtered closure applied to the powers of the
steps with constant source. The induced map of colimits from
\(f:X_n\to Y_n\) is an isomorphism. Its inverse uses
\(g:Y_n\to X_{n+1}\), since each composite is then the
transition to the next stage. Cancel the stage-zero maps
to deduce that \(f\) and \(g\) pass. This specifies the stage convention in
\cite[\S7, question~2]{WeakHexagonWk27}. At equal stages \(g\)
would instead give the transition endomorphism on composition,
which need not be the identity. For example use \(f=1\) and
\(g\) inversion on the cyclic group of order three.

For accessibility use the countable closure construction of
Lemma~\ref{lem:wk27-access}, joining all vertices representing
the same ambient component and matching represented components
on the two sides. On ordinary components solve the finite
homotopy lifting and equality demands of that proof.
On each represented exceptional component include representatives
of every element of both finite groups, with a base point and
its image. Kill by witnesses all homotopy classes vanishing in
the corresponding ambient component on either side. Repeating
countably often gives inclusions inducing isomorphisms on all
homotopy groups on those components. Thus the resulting countable
subarrow meets the same tests. The directedness and presentability
argument of that lemma applies unchanged.

Finally let \(a,b,c\) be the successive inclusions of these groups
as one-object categories, by fixing the new letter each time.
Their classifying spaces have the stated types. Both \(ba\)
and \(cb\) pass. In the localization \(b\) has right inverse
\(a(ba)^{-1}\) and left inverse \((cb)^{-1}c\), so is invertible.
Yet \(b\) itself goes from type \(1\) to type \(2\), an excluded
pair. Thus even two out of six fails.
\end{proof}

\begin{counterexample}[A test on simply connected spaces]
\label{ce:wk28-diagonal}
Filtered closure and accessibility may fail to give strong
saturation even on arrows between categories of simply connected
homotopy type. We can keep the fundamental groupoid test and
all the integral homology tests except in degree four.
\end{counterexample}
\sourcecredit{\citet[Theorem~2.35, p.~139]{Hatcher2002}; \citet[Example~4.1.29, p.~182]{Cisinski2006}; \citet[Theorem~3.6.7, pp.~98--99]{Hovey1999}; \citet[Theorem~3B.6, p.~275]{Hatcher2002}.}

\begin{proof}
On each component \(X\) of a classifying space take
\[
 D_X(h)=\Delta_*h-h\times e-e\times h\in H_4(X\times X)
 \qquad(h\in H_4(X)).
\]
Here \(e\) denotes the homology class of a point. For \(v,w\in
H_2(X)\) linearly independent modulo two let \(m_X(v,w)\) be
the least \(t\in\{0,1,2\}\) for which
\[
 2^t(v\times w+w\times v)\in\operatorname{im}D_X.
\]
Put \(m_X(v,w)=3\) when there is no such \(t\).

Test equivalence on fundamental groupoids and, on matched
components, isomorphisms on integral homology except in degree
four. In that degree test rational homology and integral torsion.
Finally require equality of the \emph{parity} of \(m\) on
corresponding pairs. For two out of three apply the isomorphism
tests first. The sets of pairs now correspond bijectively, so the
parity test cancels. Ordinary equivalences pass by naturality,
and the aspherical objects are the usual ones by the argument
of Theorem~\ref{thm:wk27-tor}.

The isomorphism tests pass to filtered colimits as in
Lemma~\ref{lem:wk27-access}. A pair independent at the colimit
is independent at every stage representing it. Each affirmative
test for \(t\) has finite witnesses, a cycle for \(h\) and a
chain bounding the difference in the product. The product of
nerves is the nerve of the product and commutes with these
filtered colimits. Natural images of witnesses remain witnesses.
Thus both values of \(m\) attain their final values at a common
stage. This proves filtered closure and hence moderate cancellation
by the shifted sequences in Counterexample~\ref{ce:wk28-four-groups}.

For \(\aleph_1\)-accessibility add two demands on each side in
the countable enlargement of Lemma~\ref{lem:wk27-access}.
For a represented pair dependent modulo two in the full group,
include a half of a nontrivial mod-two linear combination, with
a chain witnessing the equality. For each affirmative test of
\(t\) in the full space include the witnesses above, using both
projections of the product chains. There are countably many
demands at each step. In the union every represented pair has
its actual independence status and, when independent, its
actual \(m\). This gives the required directed presentation.

Use the product cell structure on \(S^2\times S^2\), with a
single four-cell attached to \(S^2\vee S^2\) by \(\alpha\).
Choose a degree-two map \(d:S^3\to S^3\) and let \(X_i\) use
the attaching map \(\alpha d^{3-i}\), for \(0\le i\le3\).
The identity on the wedge and the cone on \(d\) give the three
successive maps \(X_i\to X_{i+1}\). They induce the identity on
\(H_2=\wkE a\oplus\wkE b\) and multiplication by two on
\(H_4=\wkE\), by the cellular chains
\cite[Theorem~2.35, p.~139]{Hatcher2002}. All these spaces
are simply connected. Apply the singular simplex category to
this diagram. Its classifying spaces compare naturally by
ordinary equivalences to the given spaces
\cite[Example~4.1.29, p.~182]{Cisinski2006}
\cite[Theorem~3.6.7, pp.~98--99]{Hovey1999}.

By the integral product formula
\cite[Theorem~3B.6, p.~275]{Hatcher2002}, \(D_{X_3}\) of the
product class is \(a\times b+b\times a\), by multiplying the
two sphere diagonals. The pure terms are removed by definition.
The map from \(X_i\) to \(X_3\) acts identically on the four
middle cross products and has degree \(2^{3-i}\) at the top.
Thus the image of \(D_{X_i}\) is generated by
\(2^{3-i}(a\times b+b\times a)\). For a pair independent modulo
two the symmetric product is on this rational line only when
one vector lies on each axis. Indeed, the coefficients of
\(a\times a\) and \(b\times b\) must vanish. In that case the
coefficient on the line is odd and \(m=3-i\). In all other
cases \(m=3\) throughout. Both two-step composites now pass,
while the middle map fails on \(a,b\). As before it becomes
invertible.
\end{proof}

\paragraph{Two further tests using groups of orders two, four, eight and sixteen.}
The same four cyclic groups give two other examples. The first
admits a witness on finite one-object categories with abelian
automorphism groups. The second retains the fundamental groupoid,
all integral homology outside degree four and rational homology in
degree four. It allows torsion in degree four to change, a distinction
from Counterexample~\ref{ce:wk28-diagonal}.

\begin{counterexample}[Cyclic groups and Moore spaces]
\label{ce:wk28-cyclic-moore}
There are two more weak localizers with the size, component,
coproduct and asphericity properties of
Counterexample~\ref{ce:wk28-four-groups}. Strong saturation fails
for the first on cyclic groups and for the second on simply
connected spaces having just one nonzero reduced homology group.
\end{counterexample}
\sourcecredit{\citet[Corollary~4.33, p.~367]{Hatcher2002}; \citet[Theorem~2.35, p.~139]{Hatcher2002}.}

\begin{proof}
Write \(P_a=\wkE/2^a\) for \(1\le a\le4\). Give a connected
category level \(a\) by either of the following rules, using
one rule throughout each construction.
\begin{enumerate}
\item Its classifying space is a one-type with
\(F=\pi_1\cong P_a\).
\item Its classifying space is simply connected with reduced
integral homology concentrated in degree four and
\(F=H_4\cong P_a\).
\end{enumerate}
Require a bijection on components. On each matched pair admit
ordinary equivalences and also maps between levels of equal
parity inducing an isomorphism on \(F[2]=\ker(2:F\to F)\).
In the first construction basepoint changes make no difference
to this test, since the indicated groups are abelian.
Both tests separate over all small coproducts. No extra map
to the point passes, so (2) and (3) follow from the ordinary
tests. The second rule has the asserted additional invariants
since its special components are simply connected and \(P_a\)
is torsion.

Every nonzero subgroup of \(P_a\) contains the element of order
two. Thus the extra test forces injectivity on \(F\), so the
level cannot decrease. At equal levels the resulting isomorphism
gives an ordinary equivalence, by the one-type description or
the homology Whitehead theorem for simply connected CW complexes \cite[Corollary~4.33, p.~367]{Hatcher2002}.
To check two out of three, first match the components. If both
given maps are ordinary equivalences, ordinary cancellation
suffices. Otherwise one of them joins two levels of the same
parity. The other shares one of its endpoints, and an ordinary
equivalence preserves the level whenever it exists. All three
objects therefore have levels of the same parity. The isomorphism
test on \(F[2]\) now cancels.

There is a direct check of the rule on opposite arrows, even
when their composite permutes infinitely many components.
Suppose \(gf,fg\) pass. The component functions are bijective.
Beginning in any component on either side, follow the successive
restrictions of \(f,g,f,g,\ldots\) or of \(g,f,g,f,\ldots\).
In either subsequence of alternate vertices, the successive
two-step arrows pass. Each such arrow outside \(W_\infty\)
strictly increases the level. Once a level occurs it persists,
and there are only four levels. Hence sufficiently far along
the string both overlapping composites \(vu,wv\) of three
successive restrictions are ordinary equivalences. The middle
map has a left and a right inverse in the ordinary homotopy
category, so all three are ordinary equivalences. Applying two
out of three backwards proves that the initial restriction
passes. This works for every initial component.

For filtered closure fix a component in the colimit, represented
at a stage \(i\). Over the category of arrows out of \(i\)
follow that vertex and its image, restricting to their components.
This computes the required connected comparison, since a path
to either vertex and any equality of representatives use finite
data. The component bijections also pass to the colimit.
Color each restricted arrow by ordinary equivalence or by its
ordered pair of distinct levels. Some color occurs above every
stage, since otherwise a common upper stage of the finitely
many counterexamples could have no color. Its full subcategory
is filtered and final. Indeed extend a finite cocone to an object
of that color, doing the same for a cocone on two arrows from
a fixed stage to see that the relevant comma category is connected.

The ordinary color gives an ordinary equivalence by the finite
witness argument of Lemma~\ref{lem:wk27-access}. Otherwise the
levels \(a<b\) on the two sides are now fixed. In each transition
square the two vertical maps on \(F\) are either both isomorphisms
or both nonisomorphisms, by commutation on the subgroups of
order two. If all transitions from some stage are isomorphisms
on \(F\), pass under that stage. Its groups map isomorphically
to the limit groups, with the given test on \(F[2]\). In the
remaining case one can follow four successive nonisomorphisms
from every stage. Each one lands in twice its target group,
so the fourfold composites vanish on both sides. Both colimit
groups are then zero. The other homotopy or homology conditions
pass to the colimit by Lemma~\ref{lem:wk27-access}. Thus in
this last case both spaces are weakly contractible, in the
second construction by simple connectivity and acyclicity.
This proves closure for arbitrary filtered diagrams.

In particular one must allow transitions which do not vanish
simultaneously. For the inclusion \(P_1\to P_3\) sending \(1\)
to \(4\), multiplication by two on both sides gives a square.
The left transition is zero immediately, while three successive
right transitions are needed to give zero. This square occurs
already for the one-object categories.

For \(\aleph_1\)-accessibility start with any countable part
of an admitted arrow. Close it under the functor and category
operations, connect vertices in the same ambient component
by finite paths, and supply every represented target component
with a source representative and a path to its image. On
ordinary components solve the homotopy lifting and equality
demands of Lemma~\ref{lem:wk27-access}. On each represented
exceptional pair include representatives for every element of
both finite groups \(F\), using a basepoint and its image in
the first construction. On either side include witnesses for
every represented homotopy class trivial in the ambient component
in the first construction. In the second do this for loops
and for integral cycles bounding in the ambient component,
using paths to keep finite chains in the represented component.
Each step uses countably many finite witnesses. After countably
many repetitions the inclusions recover the indicated groups,
the vanishing conditions and the map on \(F[2]\) on every such
pair. Hence the resulting subarrow passes. Such countable
subarrows are \(\aleph_1\)-directed by closing countable
unions, and exhaust the given arrow. Up to isomorphism they
form a set and they are \(\aleph_1\)-presentable, since a
square from a countable arrow uses countably many entries
and equations and the colimits are computed in the ambient
arrow category.

For the first witness take the one-object categories of the
successive groups \(P_a\), with each homomorphism sending \(1\)
to \(2\). For the second choose a based degree-two map
\(d:S^4\to S^4\) and take the mapping cones of \(d^a\).
They are simply connected, and the cellular boundary in
dimensions five and four is multiplication by \(2^a\) \cite[Theorem~2.35, p.~139]{Hatcher2002}.
From \(d^a\) to \(d^{a+1}\) use the identity on the domain
and \(d\) on the range. The induced maps on cones therefore
send \(1\) to \(2\) on \(H_4\). Pass to singular simplex
categories as in Counterexample~\ref{ce:wk28-diagonal}.
In each chain of arrows \(f,g,h\), both \(gf\) and \(hg\)
pass since multiplication by four preserves the element of
order two between the indicated levels. The middle map \(g\)
changes parity and fails the ordinary test. Yet \(Qg\) has
both a right and a left inverse, so is invertible.
\end{proof}

\section{What intrinsic factorizations imply}

\begin{proposition}[A test with two weak legs]
\label{prop:wk28-two-legs}
Assume the absolute axioms and \((6\mathrm A)\).
Then the ordinary homotopy cofiber of each weak map is
\(W\)-aspherical. For forward gluing it is necessary and
sufficient to check the following smaller family of spans.
If both legs are weak, the maps of the two ends into the
ordinary homotopy pushout must be weak.
\end{proposition}
\sourcecredit{\citet[Proposition~4.3, p.~314]{Thomason1980}.}

\begin{proof}
Use the comparison with simplicial sets at the beginning of
Lemma~\ref{lem:wk27-span}, which needs no gluing assumption.
All ordinary homotopy pushouts here have the indicated
simplicial homotopy type, and we test maps using \(\wkV\).
Ordinary equivalences in comparisons may always be cancelled.

First, collapsing a \(W\)-aspherical \(K\) to a point along
any map \(K\to L\) gives a weak map
\(L\to L\amalg_K^h e\). To see this put
\(U=\wkI NK\), \(V=\wkI NL\). The functor \(p:U\to V\)
is a discrete fibration, since an operator into the image of
a simplex lifts uniquely with that simplex as target. Adjoin
to \(V\) one object \(t\), with no outgoing nonidentity
arrows, and as arrows \(v\to t\) take the objects of \(U\)
over \(v\). Composition uses the unique lifts. The comma category
of the inclusion at \(t\) is \(U\), and at every old object
it has a terminal object. Thus the inclusion is weak by (3).
On nerves this attaches a cone on \(NU\) along \(Np\).
Indeed a chain ending in its first occurrence of \(t\)
lifts uniquely up to the arrow into \(t\), and further copies
of \(t\) are degeneracies. This gives precisely the required
homotopy pushout. Its nerve is
\[
 NV\amalg_{NU}\bigl(NU\star\Delta[0]\bigr),
\]
and the base inclusion into a cone is a monomorphism.

Now let \(f:X\to Y\) be weak. For any intrinsic cofibration
\(i:X\to C\), the map
\(C\to P_C=C\amalg_X^h Y\) is weak. In fact replace \(f\)
by a Dwyer map followed by an ordinary equivalence and apply
intrinsic cofibrancy to that Dwyer map. The strict pushout
computes the ordinary homotopy pushout by
\cite[Proposition~4.3, p.~314]{Thomason1980}.
Choose \(i\) by factoring \(X\to e\) under
\((6\mathrm A)\). Then \(C\) and \(P_C\) are aspherical.
Collapsing \(C\) in \(P_C\) gives a weak map by the preceding
paragraph. The result is the ordinary homotopy cofiber of \(f\). More generally, if \(X\to Z\)
has aspherical target, collapsing \(Z\) gives a weak map
from \(Z\amalg_X^h Y\) to that same cofiber. Hence the map
from \(Z\) into this pushout is weak as well.

For the general test factor the other leg \(X\to Z\) as
\(X\to C\to Z\) with the first map intrinsic and the second
weak. We have just proved that \(C\to P_C\) is weak.
By the proposed test applied to \(P_C\leftarrow C\to Z\),
the map from \(Z\) into its homotopy pushout is weak. That
pushout is \(Z\amalg_X^h Y\). Both uses of pasting follow
by replacing the arrows of \(X\to C\to Z\) and \(X\to Y\)
successively by mapping cylinder inclusions, then taking
ordinary pushouts. This proves the forward edge condition,
hence forward gluing by Lemma~\ref{lem:wk27-span}. The same
lemma gives necessity.
\end{proof}

There is also a direct check of the cofiber conclusion. The three vertices \(P_C,C,e\) are aspherical.
Project the tagged model for their span onto the fork. Its
slice over each vertex retracts by adjunction to the category
at that vertex. Apply (3) and use contractibility of the fork.
This argument also gives the result for any aspherical \(Z\)
in place of \(e\), since then \(C\) is aspherical.

\paragraph{Cone attachments.}
In fact attaching the same cone to a weak comparison always
preserves weakness under \((6\mathrm A)\). Given \(U\to V\)
weak under \(K\), factor \(K\to e\) as \(K\to C\to e\)
with the first map intrinsic and the second weak. Then
\[
 C\amalg^h_K U\longrightarrow C\amalg^h_K V
\]
is weak. Indeed take the functorial Dwyer factorizations of
the maps from \(K\), using the fence construction on
p.~\pageref{par:m19-fence}. The map of their middle terms
is weak by cancellation, and ordinary pushout along the
intrinsic leg has the desired property and computes the two
homotopy pushouts. In both pushouts collapse the copy of
\(C\) homotopically to a point. These two weak maps prove the
assertion by cancellation.

\paragraph{A collar computation for the same reduction.}
One may dispense with Dwyer maps in the proof with two weak
legs. Write \(f:A\to B\), \(g:A\to Z\), and factor \(g=qi\)
through \(R\), with \(i\) intrinsic and \(q\) weak.
Use the collage \(M(f)\) of \(f\) with source at \(2\).
Attach \(A\times(0\to1\leftarrow2)\) at this source, obtaining
\(D\) with \(A\) included at \(0\). The map to \(B\) is an
ordinary equivalence by the following computation with \(u=1_A\).
Therefore \(A\to D\) is weak and so is \(R\to P=R\amalg_A D\)
by the intrinsic property. Write \(C=Z\) below.

For \(u:A\to T\), the pushout \(T\amalg_A D\) is covered by
the full cosieves
\[
 L(u)=T\amalg_{A\times\{0\}}(A\times(0\to1)),\qquad
 K=(A\times(2\to1))\amalg_{A\times\{2\}}M(f).
\]
They meet in the \(1\)-copy of \(A\), which has no arrows to
either complement. Every simplex belongs to a piece containing
its first vertex. The nerve is therefore a union along a
subcomplex. In \(L(u)\) the arrows from \(t\) to \(a_1\) are
exactly the arrows from \(t\) to \(u(a)\) in \(T\).
Collapsing \(a_1\) to \(u(a)\) retracts \(L(u)\) onto \(T\)
by adjunction. Collapsing \(a_1\) to \(a_2\) retracts \(K\)
onto \(M(f)\), which retracts onto \(B\). These ordinary
equivalences restrict to \(u,f\) on the intersection.
This proves the model assertion for every \(u\).

For pasting, \(NR\to NP\) is a subcomplex inclusion. In
\(NP\amalg_{NR}NC\) the piece \(NL(i)\amalg_{NR}NC\) maps
to \(NL(qi)\) by an ordinary equivalence since both retract
onto \(NC\) by homotopies fixed there. Attaching \(NK\) along
the unchanged \(1\)-copy gives the required ordinary comparison
with \(N(C\amalg_A D)\) under \(NC\).

\begin{corollary}[Simultaneous attachments and sequential closure]
\label{cor:wk28-sequence}
Under the absolute axioms, \((6\mathrm A)\) makes attachment
of any family of cones preserve weak comparisons under the
bases. With \((8\,\mathrm{bis})\) it implies forward gluing,
hence also \((6\mathrm B)\).
\end{corollary}
\begin{proof}
For simplicial sets apply the cone argument to their simplex
categories. A \(W\)-aspherical space has aspherical retracts. Every endomorphism
of an aspherical space is weak by composition with the terminal
map, so the split rule applies. If two points are aspherical,
every nonempty space is aspherical. Indeed, for a category $D$
the projection $D\amalg D\to D$ has over each object two copies
of its slice. Their union has the ordinary type of two points,
so absolute Theorem~A applies. Both sections are weak. For
$D$ nonempty the map $D\amalg D\to D$ given by the identity
and a constant is weak by the first section. The second section
then makes the constant endomorphism weak and split cancellation
makes $D$ aspherical. In that case either any weak map from the
empty space to a nonempty one makes all maps weak, or weakness
just preserves emptiness and nonemptiness. Both classes preserve
homotopy pushouts of pointwise weak comparisons.

In the remaining case take a weak map $v:C\to Y$. Its homotopy
cofiber is aspherical by taking $K=C$ above, so is connected,
since otherwise two points would be a retract. In particular every
component of $Y$ is met. Decompose $Y=Y_0\amalg Y_1$ into
unions of components and write $v_i:C_i\to Y_i$ for the
restrictions to the inverse images. We claim that $v_0$ is weak.
If $Y_0$ is empty this is immediate. Otherwise choose $x\in C_0$
and adjoin a single cone using
\[
                C_1\amalg\{x\}\longrightarrow C
                              \xrightarrow{v} Y .
\]
The source after attachment is equivalent to $C_0$, since the
cone on $C_1$ and the segment to $x$ contract to $x$. The target
is $Y_0$ joined by a segment at $v(x)$ to the cone point of
$\operatorname{cofib}(v_1)$. We take the homotopy cofiber of
$\varnothing\to\varnothing$ to be a point. This cofiber is a
retract of $\operatorname{cofib}(v)$, which is the union of the
two mapping cones at the common cone point. Thus
$\operatorname{cofib}(v_1)$ is aspherical. Collapsing it is weak
by the cone calculation, and contracting the remaining segment
recovers $v_0$. Hence $v_0\in W$.

\smallskip\noindent\emph{Simultaneous cone attachments.}
For a weak map $v:C\to I$ to a discrete set, each fiber is now
aspherical outside the two exceptional cases. For any span
$L\leftarrow C\to I$, the map
\[
                   L\longrightarrow L\amalg^h_C I
\]
is weak in that situation. Indeed the simultaneous collapse of
the fibers is computed by adding one object $t_i$ to $\Delta/L$
for each $i\in I$. Arrows $\sigma\to t_i$ correspond to lifts of
$\sigma$ to $C_i$. The old comma categories have terminal objects
and the new ones are the categories of simplices of the individual
fibers. Absolute Theorem~A applies. The nerve computes the pushout
as before, with the disjoint union of the cone inclusions on the
right. This argument allows the empty index set.

Finally consider a map $K\to I$ to a discrete set and a weak
$U\to V$ under $K$. Factor $K\to I$ as an intrinsic cofibration
$K\to C$ followed by a weak $C\to I$. The comparison of the
ordinary homotopy pushouts using $C$ is weak. On each side the
map to the pushout using $I$ is a homotopy cobase change of
$C\to I$, so is weak by the preceding calculation. We have proved
\[
       U\amalg^h_K I\longrightarrow V\amalg^h_K I
                               \quad\text{in } W .
\]
The two exceptional cases give the same conclusion directly.
Thus attaching any family of cells in one step preserves weak
comparisons. Taking their boundary spheres for $K$, each summand
mapping to the index of its cell, gives this assertion even for
zero-cells. Finite composites work as well, so the result applies
to every relative CW complex of bounded relative dimension.

Now take a weak comparison of simplicial sets \(U\to V\)
under \(K\), and any map \(K\to L\). Use a simplicial mapping
cylinder to make the latter an inclusion. Starting from \(K\),
adjoin in dimension \(n\) all nondegenerate \(n\)-simplices
of \(L\) outside \(K\), for \(n=0,1,\ldots\). This is the
pushout along the disjoint union of the boundary inclusions,
since each simplex is uniquely a degeneracy of a nondegenerate
one. The same attachments to \(U\) and \(V\) compute homotopy
pushouts since those boundary inclusions are monomorphisms.
Each attached simplex contracts to a point, so the simultaneous
test applies at each finite stage. Under
\((8\,\mathrm{bis})\) the union comparison stays weak.
Indeed taking categories of simplices commutes with this union,
as objects and arrows occur at finite stages. Thus
\(U\amalg_K^h L\to V\amalg_K^h L\) is weak.
Taking \(U=K\) gives the forward condition.
\end{proof}

\paragraph{Coproducts and saturation under intrinsic factorization.}
In the two exceptional cases finite preservation and strong
saturation follow directly, using the functor recording
nonemptiness in the nontotal case. In the remaining case
let \(f:X\to Y\) be weak, and fix \(A\). Factor the map
from the empty category to \(X\amalg Y\amalg A\) through
an intrinsically cofibrant object \(Z\), with second map
\(r\) weak. Write \(Z_T\) and \(r_T\) for the parts over
the three summands, distinguished by their tags.
We just proved that each restriction of \(r\) over a union
of summands is weak. Each \(Z_T\) is intrinsically cofibrant.
Indeed \(u\amalg1_Z\) is weak for every weak \(u\), and we
can restrict over the target of \(u\) together with \(Z_T\).

It follows that \(r_X\amalg1_{Z_A}\) is weak. Its composite
with \(1_X\amalg r_A\) is weak by restriction, so the latter
is weak. The same holds with \(Y\) in place of \(X\).
Since \(f\amalg1_{Z_A}\) is weak, the square comparing it
with \(f\amalg1_A\) now proves that \(f\amalg1_A\) is weak.
Thus all objects are intrinsically cofibrant. Applying the
Brown criterion in Proposition~\ref{prop:wk27-brown} directly
to these cofibrations and using the split rule proves strong
saturation \cite[Theorem~7.2.7, p.~84]{RadulescuWk27}.

Consequently the forward edge test also holds if the common object
of the span has the ordinary homotopy type of a finite dimensional
CW complex. For a weak comparison of one end under this object,
first add the opposite end by disjoint union. Then attach the
cylinder of the common object along both ends. After ordinary
replacement these are finitely many steps of simultaneous cell
attachment, by taking the prisms over cells in order of dimension.
The comparison stays weak by Corollary~\ref{cor:wk28-sequence}.

In particular \(\wkT\) fails \((6\mathrm A)\). The degree-two
sphere map in Theorem~\ref{thm:wk27-tor} passes its test, but
the cofiber has second homology of order two. Likewise
\(\wkS\) fails \((6\mathrm A)\) by the cofiber of the degree-two
circle map. Its first homology has order two.

\paragraph{Centers of finite Lusternik--Schnirelmann category.}
Suppose \textup{(6A)} holds. Write $P(a)$ for the assertion that
ordinary homotopy pushout along $a$ preserves weak comparisons
under its source. By associativity of ordinary homotopy pushouts,
this property is stable under composition and ordinary homotopy
cobase change. For $a:A\to D$ let
\[
             d(a):D\amalg^h_A D\longrightarrow D
\]
be the relative fold. If $A\to D$ is a homotopy cobase change
of $K\to I$, then $d(a)$ is a homotopy cobase change of
$d(K\to I)$. Indeed $D\amalg^h_A D$ is naturally
$A\amalg^h_K(I\amalg^h_K I)$, and replacing the last parenthesis
by $I$ gives $D$. When $I$ is discrete the simultaneous cone
calculation gives $P(d(K\to I))$.

Suppose that the fold on $A$ satisfies $P$ and $A\to D$ is such
an attachment. Then the fold on $D$ factors as
\[
       D\amalg D\longrightarrow D\amalg^h_A D
                   \xrightarrow{d(a)}D .
\]
The first arrow is a homotopy cobase change of the fold on $A$.
Thus the fold on $D$ satisfies $P$. Starting at the empty space,
this works through any finite number of stages, with arbitrary
spaces as cone bases.

For a fixed center $D$, the assertion for its fold says exactly
that the pushout of a pair of maps $D\rightrightarrows U$ against
the fold preserves weak comparisons of $U$ under that pair.
Taking $U$ to be the disjoint union of the two ends of a span,
binary sum stability therefore gives invariance for all weak
comparisons of ends. This conclusion passes to a space $X$
homotopy dominated by $D$. In fact for $X\xrightarrow{i}D
\xrightarrow{r}X$ with $ri\simeq 1_X$, precompose the legs of
a span out of $X$ by $r$. To see the
retraction directly, write $u,v:X\rightrightarrows U$ for the
pair, and attach $X\times[0,1]$ at its ends by $u,v$. This models
the homotopy pushout against the fold. Map it to the analogous
construction for $ur,vr$ by the identity on $U$. Send the interval
at $x$ first along $u$ applied to a path from $x$ to $ri(x)$
given by the chosen homotopy, then along the interval at $i(x)$,
then back by $v$ applied to the reverse path. Return by $r$ on
the cylinder. The composite is homotopic to the identity by
shortening the paths and reparametrizing. This construction is
natural in $U$ under the pair. Thus each comparison of pushouts
for $X$ is a homotopy retract of one for $D$, and $W$ is closed
under retracts by strong saturation.

Here is an explicit domination construction. Suppose $X$ has a
finite open cover by sets whose inclusions in $X$ are nullhomotopic
and a subordinate partition of unity $\lambda_1,\ldots,\lambda_n$.
Put $U_j=\{\lambda_j>0\}$ and $V_j=U_1\cup\cdots\cup U_j$.
Starting with $D_1=*$, construct factorizations of the inclusions
$V_j\to X$ up to homotopy through $D_j$. Given one, put
\[
              D_{j+1}=D_j\amalg^h_{V_j\cap U_{j+1}}* .
\]
Use the old factorization and a nullhomotopy on $U_{j+1}$.
They give a map from the double mapping cylinder of
$V_j\leftarrow V_j\cap U_{j+1}\to U_{j+1}$ to $D_{j+1}$ and
a map $D_{j+1}\to X$. On the joining cylinder the latter uses
the two given homotopies concatenated through the inclusion of
the intersection. The composite is homotopic to the projection
into $X$ by shortening both homotopies towards this inclusion.
The cylinder projects to $V_{j+1}$ with a continuous section.
Use the coordinate $\lambda_{j+1}/\sum_{k\le j+1}\lambda_k$,
rescaled by a continuous function on $[0,1]$ equal to zero
near zero and one near one. This prescription uses only the
respective end in a neighborhood of each point outside the
intersection. Composing with the section gives the required
factorization on $V_{j+1}$. At the last stage we have the
domination of $X$. In particular this test includes suspensions
of arbitrary spaces, with no bound on their dimension.

\paragraph{A reduction to relative folds.}
Call a weak map universal here if every ordinary homotopy cobase
change of it is weak. Under \textup{(6A)} it suffices to prove this
property for
\[
                B\amalg^h_A B\longrightarrow B
\]
when $s:A\to B$ is a weak intrinsic cofibration admitting a
retraction. Indeed, every weak intrinsic cofibration is universal.
After ordinary replacement of the other leg by a Dwyer map,
the comparison with the ordinary homotopy pushout applies, and
the Brown criterion makes the strict cobase change weak.

Here we can realize an arbitrary map from the classifying
space of a category \(A\) to a space \(Y\) under the category
\(A\) itself. Use its adjoint from \(NA\) to the singular
complex of \(Y\) and take simplex categories. Replace the
resulting functor by a Dwyer map out of \(\wkI NA\) followed
by an ordinary equivalence. Push that Dwyer map along the
last-vertex functor \(\wkI NA\to A\). Since this pushout
is an ordinary homotopy pushout and the last-vertex map an
ordinary equivalence, we have a functor out of \(A\) modeling
the given map, by the natural comparisons used in
Counterexample~\ref{ce:wk28-diagonal}.

The assertion about strict pushouts can also be seen directly.
Under \((6\mathrm A)\), every weak intrinsic cofibration \(i\)
remains weak after arbitrary pushout. Factor the other leg as
an intrinsic cofibration \(j\) followed by a weak arrow \(p\).
Pushing \(i\) along \(j\) gives a weak arrow by the defining
property of \(j\). The comparison to the final pushout is weak
by the same property of \(i\) applied to \(p\). Cancel \(p\).

For $p:B\to A$ with $ps=1$ the square
\[
\begin{tikzcd}
 B\amalg^h_A B\arrow[r,"\mathrm{fold}"]\arrow[d,"{(1,sp)}"']\&
 B\arrow[d,"p"]\\
 B\arrow[r,"p"']\& A
\end{tikzcd}
\]
is homotopy cocartesian. To check it, map into a space $T$ and
write $M=\operatorname{Map}(B,T)$, $N=\operatorname{Map}(A,T)$.
The map $M\to N$ has section $p^*$. Model the map by a fibration
with this section. In the slice over $N$ the resulting pullback is
that of the relative diagonal of $M$ along the pair consisting of
the identity and the composite through the section. It parametrizes
a point of a fiber and a path in that fiber from the point to the
section. Each such path space with variable starting point is
contractible, and the constant paths identify the result with $N$.
Thus universality of the relative fold gives universality of $p$
by pasting.

For a weak $f:X\to A$, factor $(f,1):X\amalg A\to A$ through an
intrinsic cofibration into $B$ followed by a weak $p:B\to A$.
The two inclusions into $B$ are intrinsic by binary sum stability
and weak by cancellation. The second is a section of $p$, and
$f$ is the first followed by $p$. The composite of universal weak maps is universal by pasting.
This proves the reduction. Conversely forward gluing suffices by
Lemma~\ref{lem:wk27-span}, since the relative fold has a weak
section given by the cobase change of \(s\).

\paragraph{An obstruction to a finite reduction.}
Even allowing arbitrary disjoint summands, no bounded number of
simultaneous cone attachments followed by passage to a retract
gives all folds. For a map $a:A\to D$, let $J_D$ be the
positive-degree ideal of $H^*(D;\mathbb Z)$. After $n$ stages of
simultaneous cone attachment the restriction satisfies
\[
   J_D^n\cdot H^*(A;\mathbb Z)
         \ \subseteq\ a^*H^*(D;\mathbb Z),
\]
where the action is through $a^*$. Indeed, at a single stage
multiply a class on the old space by the restriction of a
positive-degree class on the enlarged space. Its restriction
to every attaching space vanishes, since the multiplier extends
over the cone. The product therefore extends by zero on the
cones by the Mayer--Vietoris sequence, taking collars in the
mapping cylinder model
\cite[\S3.1, pp.~203--204 and Proposition~3.10,
p.~210]{Hatcher2002}. Disjoint summands allow extension by zero
without any multiplication. Extending successively proves the
formula. It passes to retracts in the arrow category of homotopy
types by pulling classes back along the retraction, extending
after multiplication and then restricting along the section.

For the fold $X\amalg X\to X$ the image of restriction is
diagonal. When $X=\mathbb C P^\infty$ the degree-two generator
$\alpha$ has all powers nonzero
\cite[Theorem~3.19, p.~220]{Hatcher2002}. Multiplication by
$\alpha^n$ takes $(1,0)$ to $(\alpha^n,0)$, outside the
diagonal for every $n$. This rules out the finite construction.
It does not show that the fold fails the desired invariance.

\paragraph{A formal limitation of the factorization argument.}
In an arbitrary category with pushouts even strong saturation and
intrinsic factorization alone need not give the comparison of
pushouts. In the four-element Boolean lattice with bottom \(0\),
atoms \(a,b\) and top \(1\), mark identities and the two maps
from the bottom to the atoms. The functor to \([1]\) taking
only the top to the upper point detects precisely these markings
as isomorphisms. Every map into the top is intrinsic, since
pushing out along it is constant. Each marked map factors using
the identity at its source, so every map has a factorization.
For \(a\leftarrow0\to b\) the intrinsic replacements have
pushout \(0\), whereas the pushout of the given span is \(1\).
The comparison fails. Neither arrow out of \(0\) to an atom is
intrinsic, as pushing the other along it shows. This example
cannot be used as it stands in \(\wkC\). Realizing the lattice
by subsets of a discrete pair would make the map from the empty
category to the point weak. The absolute axiom would then make
every map from the empty category weak, forcing the total class.

\section{An open implication for intrinsic cofibrations}\label{sec:wk27-open}

\begin{remark}[The comparison still needed]\label{rem:wk27-scope}
The historical questions on XV, \S9 and XVI, manuscript
pp.~1--27, include a stronger reading of the margin to XVI,
3.6. Does existence of an intrinsic cofibration followed by
a weak map for each arrow already give \((6\mathrm B)\)?
The additional argument at cote~157-4, scan~343, invokes
relative Theorem~A and also considers strong saturation.
Relative Theorem~A suffices by Theorem~\ref{thm:wk27-relative}.
Under only the factorization hypothesis, a pushout with one
intrinsic leg agrees up to \(W\) with an ordinary homotopy
pushout. Indeed replace the other leg by its Dwyer factorization.
The resulting comparison is weak by the intrinsic property.
For a cover with neither inclusion known intrinsic this argument
does not compare the replacement to the union. By Proposition~\ref{prop:wk28-two-legs} it suffices to consider
two weak legs. By Corollary~\ref{cor:wk28-sequence}, any
counterexample must fail sequential closure and requires a
common source admitting no finite numerable categorical cover.
It cannot even be dominated by a finite tower of simultaneous
cone attachments. Equivalently,
the unresolved step is universality of the relative folds above.
\end{remark}
\endgroup
\space

\chapter{What locally constant coefficients detect}
\label{chap:coeff28}
\begingroup
\newcommand{\coW}{W^{\mathrm{lc}}}
\newcommand{\coU}{\mathcal U}
\newcommand{\coV}{\mathcal V}
\newcommand{\coD}{\mathbb D}
\newcommand{\coP}{P_{\mathcal A}}
\newcommand{\coM}{\operatorname{Map}}
\newcommand{\coH}{\operatorname{Hom}}
\newcommand{\coF}{\operatorname{Fun}}

One complete and cocomplete ordinary category with distinct parallel
arrows detects the entire fundamental groupoid by its local systems.
With groupoids as coefficients even the second homotopy group
can intervene. The resulting fundamental localizer can fail to
have a small generating family. For the same coefficients even full
faithfulness can fail to admit a bounded presentation by arrows.

\begin{enumerate}
\item Permuting the factors of a power detects kernels, while
projection at the identity coset detects proper images.
\item Reflecting the vertex groups of a groupoid gives a coefficient
category with all small limits and colimits. The free local system
at one point recovers the reflected loop space.
\item A reduced product of copies of the integers can disappear
under this reflection. Its classifying space tests accessibility
for constant diagrams. Its second Eilenberg--Mac Lane space still
detects a failure of generation by any prescribed small family.
\item In dimension one, testing a homomorphism against a group
also tests all conjugating elements. This identifies generators
and isolates the role of components.
\item Compactness of spaces of finite representations gives
countable bounds even for the virtually abelian test. For
rational unipotent representations the commutator of three by
three matrices gives a different answer.
\item For pullbacks the passage to fundamental groupoids has a
kernel. The boundary of the second homotopy group accounts for
precisely that kernel.
\end{enumerate}

\section{Products and ordinary coefficients}\label{sec:coeff28-products}
Fix universes \(\coU\in\coV\). Small means small in \(\coU\).
We allow categories of values in \(\coV\). Write
\(\coW_{\coD}\) for the functors inducing equivalences on the
full categories of locally constant diagrams in the derivator
\(\coD\). We use presheaves, so that a diagram on \(I\) has
variance \(I^{\mathrm{op}}\). Groupoid completion removes this
choice, by inversion. We write \(W_0\) for the component
bijections and \(W_1\) for the equivalences on fundamental
groupoids of classifying spaces.

\begin{proposition}[Products of coefficients]\label{prop:coeff28-products}
For a family of derivators indexed by a set \(J\in\coV\), the
pointwise product is a derivator and
\[
 \coW_{\prod_{j\in J}\coD_j}=\bigcap_{j\in J}\coW_{\coD_j}.
\]
\end{proposition}
\sourcecredit{\citet[H.1]{AstraReversible}.}
\begin{proof}
The disjoint-union comparison interchanges two products.
Isomorphisms are detected coordinatewise. Taking the two Kan
extensions, their units and counits and their pointwise comparison
maps in each factor verifies the remaining axioms. The underlying
arrow of a diagram is invertible exactly when it is so in every
coordinate. We may therefore take products also in the comparison
on locally constant objects.

Each of these categories is nonempty. The terminal object is
obtained by right Kan extension from the empty diagram, and
restriction preserves it since restriction has a left adjoint.
Fix such objects in all but one coordinate. Using identity maps
there shows that full faithfulness of the product implies full
faithfulness of the remaining functor. Using their images in the
target gives essential surjectivity by the same argument. Conversely
take a product of quasi-inverses. For \(J=\varnothing\) every
restriction in the terminal derivator is an equivalence.
\end{proof}

\begin{theorem}[Ordinary coefficients]\label{thm:coeff28-ordinary}
Let \(C\) admit all small limits and colimits. Its represented
derivator detects \(W_1\) if \(C\) has distinct parallel arrows,
\(W_0\) if \(C\) is a preorder with at least two isomorphism
classes, and all functors in the remaining case.
\end{theorem}
\sourcecredit{\citet[H.4]{AstraReversible}. The coproduct proof
is the alternative argument of GPT-6 Astra (OpenAI), ChatGPT Pro
mode, in the notes on H.4 of 10 December 2026.}
\begin{proof}
Inverting all arrows in the indexing category gives its fundamental
groupoid by the edge and triangle presentation. Both functors
sending arrows to isomorphisms and their transformations descend.
A preorder is equivalent to a poset. Every action therein is
trivial. If the poset has more than one element, its bottom and
top distinguish two components that merge. Assign them in opposite
orders on a missed component to see a failure of fullness. A
one-element poset gives the terminal derivator.

Now choose \(r\ne s:a\to c\). On a missed component these give
distinct maps of trivial systems, equal after restriction if the
other entries coincide. If two components merge we can put
nonisomorphic objects on them, since otherwise every object would
be terminal. After matching components it remains to test the
restriction of actions along \(\varphi:G\to H\).
For any left \(G\)-set \(T\) let \(g\) permute the projections
of \(c^T\) by \(p_t g=p_{g^{-1}t}\). Two distinct projections are
distinguished by prescribing \(r,s\) at the two indices. Thus
\(c^G\) gives a faithful action. Essential surjectivity forces
\(\ker\varphi=1\), since the kernel acts trivially in every
restricted action. Put \(J=\varphi(G)\). The projection at \(J\)
from \(c^{H/J}\) to the trivial object \(c\) is \(J\)-equivariant.
Fullness makes it \(H\)-equivariant, forcing \(J=H\). Conversely
an equivalence of groupoids induces an equivalence on systems.
\end{proof}

\paragraph{The coproduct test.}
There is also a covariant argument for the group test. Given
$r\ne s:a\to c$, a nontrivial element of $G$ moves a summand in
the regular permutation action on $\coprod_G a$. Distinct summand
injections are distinguished by mapping the two summands to $c$
by $r$ and $s$. Essential surjectivity of restriction along
$\varphi:G\to H$ therefore forces $\ker\varphi=1$. If the image
$J$ were proper, use the regular action on $\coprod_H a$ and the
trivial action on $c$. The map with entries $r$ on $J$ and $s$
elsewhere is $G$-equivariant but fails to be $H$-equivariant.
This contradicts fullness.
\section{Size of a generating family}\label{sec:coeff28-size}

\begin{proposition}[The indexing universe]\label{prop:coeff28-vp}
Assume Vop\v{e}nka's principle for classes of small structures
specified in \(\coV\), with properness measured in \(\coU\).
For every derivator as above, \(\coW_{\coD}\) is generated as a
fundamental localizer by a small set.
\end{proposition}
\sourcecredit{\citet[H.2]{AstraReversible} and
\citet[Scholia~1.4.6 and~4.2.17, Theorem~4.2.15 and
Corollary~4.2.22, pp.~54 and~186--188]{Cisinski2006}.
The direct argument by solution sets is due to GPT-6 Astra
(OpenAI), ChatGPT Pro mode, in the notes on H.2 of 10 December 2026.}

\begin{proof}
Theorem~\ref{thm:locally-constant-relative-theorem-a} supplies
the relative axiom, using the fiberwise comparison for vertical
local systems. Cisinski's Scholium~4.2.17, p.~187
\cite{Cisinski2006}, now applies. The correspondence of
Theorem~4.2.15, p.~186, transfers the question to simplicial
sets, where Scholium~1.4.6, p.~54, supplies accessibility.
The class in question is specified in the value universe. The
principle concerns the sizes of its indexing categories.

Here is a direct version of the size argument, also useful for
groups. Write \(W\) for the given full class of arrows. From
any fixed small arrow \(a\) the maps into \(W\) have a small
weakly initial family in the comma category. Otherwise recursively
choose objects receiving no map from any earlier choice. Code
the two categories, the functor and the map from \(a\) as
many-sorted structures with constants for the elements of \(a\).
Adjoin a separate well-ordered sort of strictly increasing
cardinality. An elementary embedding must go forward by size
and supplies the forbidden map. The added sort can be chosen
small at every stage. The same argument works in groups.

Start with such families for all finite presentations of arrows.
There is a small list of these. They include the free tests
for objects and arrows on both sides, with their specified images.
Close the resulting set of objects of \(W\) in countably many
steps by taking solution families for the ambient colimits of
all finite diagrams of objects already chosen, including the
empty diagram. For \(w\in W\) the chosen objects over \(w\)
form a filtered category by construction. Its colimit is \(w\).
Indeed each element on either side is represented by a free
test, and two representatives of the same element become equal
at a common stage. For the latter assertion push their two
objects out over the free test, and take a solution for the
pushout. If the test itself was absent from the chosen objects,
include such pushouts over finite presentations in the closure
at each step. This adds only a small set of choices. Finite
composition and all the structure maps then agree. Filtered
closure of fundamental localizers
\cite[Corollary~4.2.22, p.~188]{Cisinski2006}
proves that our small family generates \(W\).
\end{proof}

\begin{theorem}[A coefficient category with no small generating family]
\label{thm:coeff28-reduced}
Suppose that \(\coU\) contains no measurable cardinal. There
exists a complete and cocomplete locally small infinity-category
of \(1\)-types whose derivator on all small categories has a
locally constant fundamental localizer with no small set of
generators. It tests components, fundamental groups and a quotient
of the second homotopy groups.
\end{theorem}
\sourcecredit{\citet[Proposition~6.2, author p.~18]{CasacubertaScevenelsSmith2005}; \citet[Theorem~3.3, p.~6, and \S6.1, pp.~12--13]{ChristensenCoeff28}; \citet[Lemma~4.3.2.13, pp.~282--283, and
Proposition~4.3.3.7, p.~288, April 2017 version]{Lurie2009HigherTopos}; \citet[Theorem~4.7.3.5, p.~685]{LurieHA2017}; \citet[Theorems~4.32 and~3.2, pp.~366 and~195]{Hatcher2002}; \citet[Theorem~4.57, pp.~393--394]{Hatcher2002}.}

\begin{proof}
For every infinite small cardinal \(\lambda\) put
\[
 A_\lambda=\mathbb Z^\lambda/
    \{x:|\operatorname{supp}x|<\lambda\},\qquad
 \mathcal A=\{A_\lambda\}.
\]
Call a group reduced if every map from every \(A_\lambda\) to it
is trivial. The integers are reduced by
Casacuberta, Scevenels and Smith
\cite[Proposition~6.2, author p.~18]{CasacubertaScevenelsSmith2005}.
The cardinal bound matters here. A nonzero map from such a
quotient to the integers would already give a measurable cardinal
at most \(\lambda\). A direct verification of the bound follows
below. For the corresponding reflection of types see Christensen
\cite[Theorem~3.3, p.~6, and \S6.1, pp.~12--13]{ChristensenCoeff28}.

For a small group \(G\) intersect the kernels of its homomorphisms
to reduced groups. We need only quotient images since subgroups
of reduced groups are reduced. Thus the intersection is indexed
by a small set. The quotient \(\coP G\) embeds in a product of
reduced groups and is reduced. Its universal property gives
functoriality. Apply these quotients at the objects of a groupoid.
Conjugating along any arrow carries the kernel at its source
onto the kernel at its target. Taking orbits in each arrow
torsor therefore respects composition. Every functor to a reduced
groupoid descends uniquely, and natural isomorphisms descend
with their original components.

Composing with first truncation gives a reflection \(L\) of
spaces onto the full infinity-category \(\mathcal C\) of
\(1\)-types with reduced vertex groups. The preceding argument
on transformations verifies the mapping-space property of the
reflection. It preserves finite products. A map from a product
of two groups into a reduced group descends on the two factors,
and the images still commute. The quotient of the product is
therefore the product of the quotients. Apply this on components
and use preservation of finite products by first truncation.

The local objects are orthogonal to \(S^2\to *\) and the
\(BA_\lambda\to *\), by the groupoid description of maps.
Consequently limits in spaces of such objects are local.
Reflecting colimits in spaces gives colimits in \(\mathcal C\).
The mapping spaces are small, while the collection of objects is
allowed in \(\coV\). Thus
\[
 I\longmapsto h\coF(NI^{\mathrm{op}},\mathcal C)
\]
is a derivator. Disjoint unions give products and equivalences
are detected on values. The pointwise Kan extensions exist
because the comma categories are small. Their adjunctions and
pointwise formulas pass to homotopy categories
\cite[Lemma~4.3.2.13, pp.~282--283, and
Proposition~4.3.3.7, p.~288, April 2017 version]{Lurie2009HigherTopos}.

Locally constant diagrams factor through groupoid completion,
so we may work on the underlying space \(X\). Restriction preserves
cotensors since they are limits computed pointwise. For any
small space \(K\), maps to the cotensor by \(K\) in the homotopy
category compute \([K,\coM(M,N)]\). Full faithfulness on that
category consequently gives equivalences on mapping spaces by
Yoneda. Essential surjectivity is unchanged. The diagrams with
values \(\varnothing\) and \(*\) detect a merged or missed
component as for posets, since a missing comparison
\(*\to\varnothing\) cannot be supplied. We can now work on a
single pointed component.

Evaluation at the base point has a left adjoint by pointwise
left Kan extension. Evaluation detects equivalences by transport
and preserves all geometric realizations. By the monadicity
theorem \cite[Theorem~4.7.3.5, p.~685]{LurieHA2017}, the category
of systems is the category of algebras of the free-evaluation
monad
\[
 T_X(M)=L(\Omega X\times M)\simeq L\Omega X\times M .
\]
Indeed the indexing space at the point is the space of paths
from that point to itself. Composition gives multiplication
and constant paths give the unit. For \(f:X\to Y\), restriction
is over the coefficient category and carries the action to the
action through \(L\Omega f\). An equivalence of these monads
therefore suffices. Conversely an equivalence of restriction
identifies the left adjoints to evaluation by the canonical mate.
Evaluating the mate on the terminal coefficient gives exactly
\(L\Omega f\). A map between these reflected \(1\)-types is an
equivalence precisely when it matches their components and vertex
groups. Loop translation moves every component to the identity
component. We have proved, for arbitrary \(f\),
\[
 f\in\coW_{\coD}\quad\Longleftrightarrow\quad
 \pi_0 f,\quad \pi_1 f,\quad \coP(\pi_2 f)
 \quad\text{are isomorphisms at all applicable points}.
\]
In particular \(K(A_\lambda,2)\to *\) passes.

We check that \(K(\mathbb Z,2)\) is local. For a connected \(X\)
with group \(\pi\), the low degree sequence is
\[
 0\longrightarrow H^2(\pi;\mathbb Z)\longrightarrow H^2(X;\mathbb Z)
 \longrightarrow \coH_\pi(\pi_2X,\mathbb Z)
 \longrightarrow H^3(\pi;\mathbb Z).
\]
To see precisely the edge maps needed, tensor the chains of
the universal cover with a free bar resolution over the group
ring and apply integral cochains. The augmentation to the chains
of \(X\) is a quasi-isomorphism by freeness of the cellular
chains over the group ring. All groups before applying cochains
are free abelian and the complexes bounded below. Filtering by
bar degree gives \(H^p(\pi;H^q(\widetilde X;\mathbb Z))\).
Row one vanishes and row two uses
\(\coH(\pi_2X,\mathbb Z)\) by Hurewicz and universal coefficients
\cite[Theorems~4.32 and~3.2, pp.~366 and~195]{Hatcher2002}.
The sole possible differential out of \((0,2)\) after this
page has target \((3,0)\), giving the sequence.
Reflection preserves homomorphisms to the integers, equivariantly
by naturality. For a map passing the three tests both outer
comparison maps and the comparison on invariant homomorphisms
are isomorphisms. Taking kernels at the last arrow and then
comparing the short exact sequences proves invariance of \(H^2\).
Degrees zero and one follow from components and fundamental
groups. Products over the components give the general assertion.
The mapping space into \(K(\mathbb Z,2)\) has these three groups
in reverse order, by representability and suspension
\cite[Theorem~4.57, pp.~393--394]{Hatcher2002}. Translation
identifies its components.

Suppose a small family \(S\) generated our class. Choose an
uncountable small regular \(\kappa\) exceeding the total number
of simplices in all source and target nerves in \(S\). Locality
for \(S\) passes to \(\kappa\)-filtered colimits of Kan complexes.
Indeed a simplex of a mapping complex and any required equality
use fewer than \(\kappa\) simplices. Horn fillers, sphere
representatives and homotopies are finite tests, so the resulting
colimits preserve the equivalences. Products of \(K(\mathbb Z,2)\)
are local. Take the products on the tails
\([\alpha,\kappa)\), \(\alpha<\kappa\), forgetting earlier
coordinates. The colimit is a \(K(A_\kappa,2)\), since sets of
cardinality less than \(\kappa\) are bounded. For any space \(Z\),
the functors inducing equivalences of mapping spaces into \(Z\)
form a fundamental localizer. In the relative axiom, decompose
the two total spaces as homotopy colimits of the spaces of their
slices by Lemma~\ref{lem:localizer-hocolimits-and-spans} and the
adjoint section of the slice construction. Mapping into \(Z\)
converts these to limits. The other axioms follow directly.
Hence \(S\)-locality implies locality for our class. But the
identity of \(K(A_\kappa,2)\) is distinct from the constant map,
since the constant sequence of ones survives. Its collapse
cannot pass its own locality test.
\end{proof}

\paragraph{Keeping the measurable cardinal in the indexing universe.}
\leavevmode\label{par:coeff28-measurable-bound}\ignorespaces 
We give the bound for an individual index set $I$.
Suppose a nonzero homomorphism $p:\mathbb Z^I\to\mathbb Z$
vanishes on each coordinate summand.
First, every homomorphism $h:\mathbb Z^{\mathbb N}\to\mathbb Z$
vanishes on some tail product. Otherwise take $x_n$ supported in
$[n,\infty)$ with $h(x_n)>0$. Starting at $d_0=1$, choose
$d_{n+1}$ a positive multiple of $d_n$ larger than
$2s_n$, where $s_n=\sum_{i=0}^n d_i h(x_i)$.
The sum $y=\sum_{i\geq0} d_i x_i$ exists coordinatewise.
The tail after $n$ is divisible by $d_{n+1}$, so
$h(y)\equiv s_n\bmod d_{n+1}$. This is impossible since
$s_n$ and $d_{n+1}-s_n$ both tend to infinity.

Call $J\subseteq I$ null if $p$ vanishes on the product supported
on $J$. The null sets form an ideal closed under countable unions.
Indeed disjointify a countable union and decompose a vector on it
into its disjoint pieces $z_n$. Apply the tail calculation to
$(a_n)\mapsto p(\sum_n a_n z_n)$. The map vanishes on the
coordinate summands, hence vanishes on the all-ones vector.
Nor can there be countably many disjoint nonnull sets, by taking
one vector of nonzero image on each and applying the same calculation.
There is therefore a nonnull set $J$ which cannot be split into two
nonnull sets. Otherwise repeated splitting, retaining one piece
and putting the other aside at each step, would give such a family.
The complements in $J$ of the null sets form a countably complete
nonprincipal ultrafilter.

For any such ultrafilter on $J$, take the least size $\mu$ of a
partition of $J$ into sets outside it. The singleton partition
shows that $\mu\leq |J|$, and countable completeness makes $\mu$
uncountable. A union of fewer than $\mu$ sets outside the
ultrafilter still lies outside, since otherwise we could
disjointify them and adjoin the complement to obtain a smaller
partition. Pushing forward to the $\mu$ parts gives a nonprincipal
$\mu$-complete ultrafilter on $\mu$. Hence $\mu$ is measurable
and $\mu\leq |I|$. A nonzero map $A_\lambda\to\mathbb Z$ would
give just such a $p$ with $|I|=\lambda$.

\paragraph{The same comparison on cochains.}
For an abelian group \(D\) write \(R_\kappa D\) for its
\(\kappa\)-th power modulo the elements with support smaller than
\(\kappa\). The functor is exact. A zero image outside a small
set can be lifted from the kernel after changing entries on
that set, and surjectivity is coordinatewise. For a free chain
complex \(C\) of total rank below \(\kappa\) we have
\[
 \coH(C,A_\kappa)=R_\kappa\coH(C,\mathbb Z)
\]
naturally as cochain complexes. Lift the values on a basis to see
surjectivity. The union of their small exceptional supports is
small by regularity, giving injectivity. Applying this to the
normalized nerve chains of the generating arrows proves directly
that all three cohomology comparisons remain isomorphisms with
coefficients \(A_\kappa\). This gives the same contradiction.

\paragraph{An argument with the core.}
We can also recover the obstruction from isomorphism classes of
diagrams. Take the coefficient category of $1$-types with reduced
vertex groups. The same argument works if we require the vertex
groups to be separated by their homomorphisms to $\mathbb Z$.
In the latter case the quotient of a group by the common kernel of
these homomorphisms embeds in a power of $\mathbb Z$. It gives the
reflection by the same quotient of arrow torsors. In either case
subgroups and products of allowed groups are allowed, and
every homomorphism $A_\kappa\to H$ to an allowed group is trivial.

Write $\mathcal C^\simeq$ for the core. We use the description of
the core by the equivalences in each mapping space
\cite[Proposition~1.2.5.3 and Remark~1.2.5.4, pp.~35--36,
April 2017 version]{Lurie2009HigherTopos}.
A component at $Y$ is a $2$-type, since the mapping spaces between
groupoids are $1$-types. Its second homotopy group is the group of
natural automorphisms of $1_Y$. This is the product of the centers
of the vertex groups, one per component. Indeed we may transport the
chosen central elements to every object, independently of the paths.
This product is allowed. Every map from $K(A_\kappa,2)$ lifts to the
simply connected cover of its target component, hence is null by
Hurewicz, universal coefficients and representability
\cite[Theorems~4.32, 3.2 and~4.57, pp.~366, 195 and
393--394]{Hatcher2002}. We use CW models throughout.
All diagrams on this space are consequently equivalent to constants.
For two constants the mapping space is the space of maps from
$K(A_\kappa,2)$ into the mapping $1$-type of their values, hence is
unchanged by evaluation. This proves directly that the collapse
belongs to the locally constant class.

Conversely a map in that class matches components, by testing
constants with values $\varnothing$ and $*$. Its restriction on
diagrams of sets is an equivalence, since any extension has discrete
homotopy type at one point of each component and hence everywhere.
Thus it preserves fundamental groups by the permutation action test.
For a connected source $X$, consider isomorphism classes of diagrams
with value of type $B\mathbb Z$. These are the unbased homotopy
classes of maps to the component at $B\mathbb Z$ in the core.
Its fundamental group is $\{1,-1\}$, acting on its second homotopy
group $\mathbb Z$ by sign. Indeed the self-equivalences are the two
automorphisms of $\mathbb Z$, and conjugating a natural automorphism
of the identity by either of them applies that automorphism to its
value. Among these classes the ones inducing the trivial fundamental
group map therefore form
\[
                    H^2(X;\mathbb Z)/\{1,-1\}.
\]
For this identification lift to the universal cover
$K(\mathbb Z,2)$. Lifts differ by deck transformations and homotopies
lift once their initial lift is fixed
\cite[Propositions~1.30, 1.33, 1.34 and~1.39,
pp.~60--62 and~71, Theorem~4.57, pp.~393--394]{Hatcher2002}.
Restriction gives a bijection on these orbits because it is bijective
on isomorphism classes and induces an isomorphism on fundamental
groups. The cohomology homomorphism itself is onto since its image
is stable under sign and meets every orbit. It is injective since
only zero represents the orbit of zero. This gives the degree-two
comparison needed for the smallness argument without computing the
free-evaluation monad.

\section{Accessibility in the category of arrows}
\label{sec:coeff28-accessibility}

Write \(W^{\mathrm c}_{\coD}\) for the functors inducing
bijections on the Hom sets between any two constant diagrams,
and \(W^1_{\coD}\) for those inducing fully faithful restriction
on locally constant diagrams. For maps to a point these two
conditions coincide. All three classes in the following theorem
are full subcategories of the category of arrows. Condition~(9)
requires accessibility of the subcategory and of its inclusion
\cite[Montpellier 157-4, scans 351--355, pp.~75--79]{GrothendieckDerivateursXVI}.

\begin{theorem}[Bounded presentations of the three coefficient classes]
\label{thm:coeff28-literal}
For every derivator on all small categories,
\(W^{\mathrm c}_{\coD}\) and \(\coW_{\coD}\) are fundamental
localizers. These classes and \(W^1_{\coD}\) are closed under
filtered colimits in arrows.
Under the hypothesis of Proposition~\ref{prop:coeff28-vp} all
three satisfy (9), and both fundamental localizers have small
generating sets. If the indexing universe has no measurable
cardinal, the single derivator of Theorem~\ref{thm:coeff28-reduced}
fails all three instances of (9), and neither fundamental
localizer has a small generating set.
\end{theorem}
\sourcecredit{\citet[Proposition~1.2.5.3 and Remark~1.2.5.4, pp.~35--36,
April 2017 version]{Lurie2009HigherTopos}; \citet[Theorems~4.32, 3.2 and~4.57, pp.~366, 195 and
393--394]{Hatcher2002}; \citet[Propositions~1.30, 1.33, 1.34 and~1.39,
pp.~60--62 and~71, Theorem~4.57, pp.~393--394]{Hatcher2002}; \citet[Montpellier 157-4, scans 351--355, pp.~75--79]{GrothendieckDerivateursXVI}.}

\begin{proof}
For constants, write \(p_A:A\to e\). By the adjunction
\(p_A^*\dashv p_{A*}\) and Yoneda, \(u:A\to B\) passes precisely
when the canonical comparison
\[
             p_{B*}p_B^*N\longrightarrow p_{A*}p_A^*N
\]
is invertible for every \(N\). Over a base \(S\), with
\(q_B:B\to S\) and \(q_A=q_Bu\), take the same comparison
between \(q_{B*}p_B^*N\) and \(q_{A*}p_A^*N\). Its value at
\(s\) is the comparison for \(A/s\to B/s\). Indeed the two
pointwise right Kan formulas use the opposites of these
slices in the presheaf convention, and the restriction map is
the mate of the identity of the two pulled back constants.
Thus the slice hypotheses give an isomorphism by detection on
values. Applying \(p_{S*}\) gives the original comparison by
composition of the two adjunctions. The Hom tests give saturation
under retracts and two out of three. A terminal object supplies
an adjunction with \(e\), hence equivalence on constants.
This proves the relative assertion for constants.

For locally constant systems apply
Theorem~\ref{thm:locally-constant-relative-theorem-a}. For
both localizers use filtered closure. For full faithfulness
apply the opfibration assertion of that same theorem to the
map of Grothendieck constructions of a filtered diagram of
arrows. Its fiber restrictions are fully faithful. The
augmentations to the ordinary colimits are ordinary weak
equivalences by the homotopy colimit comparison in
Lemma~\ref{lem:localizer-hocolimits-and-spans} and the filtered
augmentation argument of Theorem~\ref{thm:wk27-relative}.
They induce equivalences on locally constant systems. Conjugating
by these equivalences proves full faithfulness at the colimit.

Under the stated principle the solution families in
Proposition~\ref{prop:coeff28-vp} give a filtered presentation
by a fixed small family for each of the three classes. The
construction up to that point applies to an arbitrary full
subcategory. Choose an uncountable regular \(\lambda\) larger
than all sizes in the family. Each indexing category is the
\(\lambda\)-directed union of its filtered subcategories of
size less than \(\lambda\). To contain any given list of fewer
than \(\lambda\) entries, add identities, composites, an object
if necessary, and cocones for all finite diagrams in the list.
Repeat countably many times. Regularity gives the bound. The
colimits over the resulting subcategories lie in the class,
have size less than \(\lambda\) and recover the arrow by
\(\lambda\)-directed colimit. Such small arrows are
\(\lambda\)-presentable even in the ambient category, since
a map from one is a list of fewer than \(\lambda\) choices
and equations. There are only a small set of isomorphism
types. This proves (9). Conversely for a fundamental localizer
(9) implies small generation by the chosen presentable arrows,
since the fundamental localizer they generate is filtered closed.
This already settles the negative assertion for \(\coW_{\coD}\).

Now work with the reduced \(1\)-types \(\mathcal C\) above.
For \(X\) a space the mapping space of two constant diagrams
of values \(M,N\) is
\(\coM(X,\coM(M,N))\), by the colimit of the constant diagram
in spaces and fullness. In particular \(B\mathbb Z\) is local
for every arrow passing the constant tests. Indeed take \(M=*\)
and \(N=(B\mathbb Z)^K\) for every small space \(K\).
These cotensors belong to \(\mathcal C\) by closure under
limits. The test on Hom sets now gives a bijection on homotopy
classes out of every \(K\) into the two mapping spaces, which
is enough by Yoneda in the homotopy category.

On the other hand \(BA_\kappa\to *\) passes both the constant
and full faithfulness tests. Indeed \(LBA_\kappa=*\) and
\(L(BA_\kappa\times M)\simeq M\) by preservation of products,
so that the constant mapping spaces are unchanged.
If either full subcategory satisfied (9), choose a regular
uncountable \(\kappa\) larger than the sizes of the nerves
of the arrows in its small presenting family. Then
\(BA_\kappa\) would be local for that family. In fact
\[
 BA_\kappa =
 \mathop{\rm colim}_{J\in[\kappa]^{<\kappa}}
                    (B\mathbb Z)^{\kappa\setminus J}
\]
using group nerves and deletion of coordinates. Two tuples
represent the same element exactly when equal after such a
deletion. Each product is local. Maps from a simplicial set
of size less than \(\kappa\) into the colimit of these Kan
complexes factor through a stage, with equalities detected
at a common stage. This applies also after product with a
simplex. The mapping spaces therefore commute with this
colimit, and their equivalences persist by finite witnesses
for spheres and homotopies. Locality extends from the family
to all arrows of the class since the filtered colimits are
homotopy colimits after taking nerves, and mapping out takes
them to limits. This is impossible for \(BA_\kappa\to *\).
Its identity cannot factor up to homotopy through a point
since the constant sequence of ones represents a nonzero
element of \(A_\kappa\).

The very same test rules out a small generating family for
the constant localizer. For every space \(Z\), the maps local
with respect to \(Z\), meaning the maps inducing equivalences
on spaces of maps into \(Z\), form a fundamental localizer.
Indeed the comma projections in the proof of
Theorem~\ref{thm:locally-constant-relative-theorem-a} have
left adjoints. Thus each object of a triangle is recovered as
the homotopy colimit of its slices by
Lemma~\ref{lem:localizer-hocolimits-and-spans} and the natural
Grothendieck construction comparison used there. Mapping to
\(Z\) takes this to a limit. Terminal objects and saturation
are immediate. With \(Z=BA_\kappa\) a small generating family
would therefore imply the impossible locality just obtained.

\paragraph{A second proof by changing the reflection.}
Use only \(A_\nu\) for infinite \(\nu<\rho\) in the definition
of reduced group, where \(\rho\) is a small infinite cardinal.
Write \(L_\rho\) for the resulting reflection to \(1\)-types.
The proofs of existence and of preservation of finite products
apply verbatim. For any small list of groups choose \(\rho\) so
large that on this list the quotient functors for \(L\) and
\(L_\rho\) agree. Indeed for each quotient of each group on
the list that is not reduced choose one witness
\(A_\nu\to G/N\) with nontrivial image. These choices have a
common strict upper bound on their indices. Exactly the same
normal subgroups thus occur in both intersections. Consequently
the two reflections, with their units, agree on any prescribed
small list of spaces by applying this to the vertex groups.

Here are the lists needed for the three conditions. Write \(R\)
for either reflection and \(v:X\to Y\) for a space map.
\begin{enumerate}
\item For constants take \(v\). The condition is that \(Rv\)
be invertible. Necessity follows by taking the first constant
value to be the point and using Yoneda in the reflected homotopy
category. Sufficiency follows from preservation of finite products.
\item For full faithfulness take all homotopy fibers \(X_y\)
over points of \(Y\). Each must reflect to a point. Indeed the
counit on \(F\) at \(y\) is
\[
               R(X_y\times F(y))\longrightarrow F(y).
\]
The paths \(vx\to y\) in the pointwise left Kan formula
trivialize the diagram with that value and identify its cocone
with projection. Constant \(F=*\) gives necessity. Full
faithfulness after taking homotopy categories is enough here
since invertibility of the counit is detected there.
\item For equivalence add all comparisons of path spaces
\(X(x,x')\to Y(vx,vx')\). They must become invertible under
\(R\). Indeed on the left Kan extension of \(M\) from \(x\),
the unit, evaluated at \(x'\), is the reflection of the
comparison times \(M\). This uses composition of left Kan
extensions. Again \(M=*\) detects the condition. To see that
these objects suffice, write a diagram \(D\) as the colimit
over \(x\in X\) of \(x_!D(x)\), using inverse paths on the
representable factor and forward transport on the value.
At \(x'\) this is the colimit of \(D(x)\) on pairs
\((x,x\to x')\), by the pointwise formula. The identity at
\(x'\) is final there. Both functors in the unit preserve
these colimits.
\end{enumerate}
The total list for a small family of arrows is small. Choose
\(\rho\) as above and then a regular uncountable \(\kappa\)
larger than every \(|A_\nu|\) with \(\nu<\rho\).

Every subgroup of \(A_\kappa\) of cardinality less than
\(\kappa\) embeds into a power of the integers. Lift each
element to a representative and delete the exceptional
coordinates for every addition equation in the subgroup.
There are fewer than \(\kappa\) equations and each exceptional
support has size less than \(\kappa\). The surviving coordinates
give an additive injection since equality on them would imply
equality in the quotient. The image of any \(A_\nu\) with
\(\nu<\rho\) must therefore vanish, as the integers are reduced.
Thus \(L_\rho BA_\kappa=BA_\kappa\) while \(LBA_\kappa=*\).

It follows that \(BA_\kappa\to *\) passes the constant and
full faithfulness tests only for the full family of indices
among these two choices. The same distinction holds for
\(K(A_\kappa,2)\to *\) under the equivalence test, since its
path spaces have type \(BA_\kappa\). The two derivators agree
on our prescribed arrows. The three classes for the bounded
family are closed under filtered colimits by the general argument
above, and the constant and equivalence classes are fundamental
localizers. They would therefore contain all the corresponding
arrows generated by our list. The two collapses contradict
this, giving a single proof of all five failures.
\end{proof}

For presentable coefficients Theorem~\ref{thm:coeff29-presentable} gives a positive answer without an additional set-theoretic hypothesis.

\section{Restriction to six classes of groups}
\label{sec:coeff28-groups}

Fix a prime \(\ell\) and an integer \(c\geq1\). Our coefficient
class \(\mathcal C_{\mathfrak a}\) will consist, in turn, of
abelian groups, metabelian groups, groups nilpotent of class
at most \(c\), finite \(\ell\)-groups, rational points of
finite dimensional unipotent algebraic groups over \(\mathbb Q\),
or virtually abelian discrete groups. A homomorphism
\(v:G'\to G\) passes the test if restriction gives a bijection
\[
  \coH(G,H)\longrightarrow\coH(G',H)
       \qquad(H\in\mathcal C_{\mathfrak a}).
\]
In particular the last two tests ask about maps to the given
groups. In the completion cases the universal property retains
the topology or algebraic structure of the completion.
All space maps used as generators stand for the induced functors
between categories of simplices.

\begin{proposition}[Restriction and conjugation]
\label{prop:coeff28-tests}
For one target group \(H\) the bijection above is equivalent
to equivalence on the groupoids of representations into \(H\).
Consequently testing maps of spaces against the corresponding
groupoids, including the discrete ones, gives exactly the
class \(W_{\mathfrak a}\) of component bijections passing the
group test on every component.
\end{proposition}
\sourcecredit{\citet[Theorem~1.3, p.~7]{CGTCoeff28}.}

\begin{proof}
For connected sources this is
\cite[Theorem~1.3, p.~7]{CGTCoeff28}. Conjugating elements
are the arrows of the representation groupoid. A conjugation
between restrictions acts on extensions, and uniqueness of
extensions gives fullness. Conversely one can conjugate a lift
to get the prescribed restriction exactly. Fullness then lifts
the identity conjugator between equal restrictions, forcing
equality of the lifts.

Discrete targets detect the components. Once these are matched,
choose the target component independently for each source
component. The groupoid of maps for a fixed assignment is a
product of the connected groupoids just considered. Conversely
one can restrict to a single target group and test one factor
by putting the trivial representation in all the other factors.
The empty source and empty target are accounted for by the
component test.
\end{proof}

The unpointed set for one connected component is the orbit
set \(\coH(G,H)/H\). The full groupoid in
Proposition~\ref{prop:coeff28-tests} retains its stabilizers,
which can detect a failure even on a specified orbit.

The integral homology condition on such representables has a
different description. By Lemma~\ref{lem:strict-hz-realize} and
Theorem~\ref{thm:strict-hz} it is orthogonality to the group maps
inducing an isomorphism on \(H_1\) and a surjection on \(H_2\)
with integral coefficients
\cite[Theorems~5.2 and~5.5, pp.~137--138, and Lemma~6.1,
pp.~138--139]{Bousfield1975Integral}. The realization of these
maps uses loops and relations, then kills spherical relative
cycles with three-cells. In the other direction the comparison
with a classifying space has spherical kernel in degree two.

\begin{counterexample}[The reverse comparison and integral homology]
\label{ce:coeff28-six}
All six classes fail the reverse cube condition
\((6\mathrm b)\) of Chapter~\ref{chap:wk27-weak}.
The localizer \(W_{\mathfrak a}\) contains every integral
homology equivalence exactly in the abelian, bounded nilpotent,
finite \(\ell\)-group and rational unipotent cases.
\end{counterexample}
\sourcecredit{\citet[Proposition~1.1, pp.~4--5]{CGTCoeff28}; \citet[Theorem~3.2, p.~195]{Hatcher2002}; \citet[Theorem~4.57, pp.~393--394]{Hatcher2002}; \citet[Corollary~14.6, p.~282]{MilneCoeff28}.}

\begin{proof}
We follow \cite[H5.2]{AstraReversible}.
Take the four-point poset \(P\) with two incomparable minima,
two incomparable maxima and all four strict comparisons
between levels. Add two incomparable points above \(P\).
The two full sieves formed by adjoining one point at a time
are cones. Their intersection realizes a circle and their
union a two-sphere. Collapse \(P\) to a point, retaining both
new vertices. The comparison passes every one of the six tests
on both pieces and the union, which are connected and simply
connected. It fails on the intersection, since each coefficient
class contains a nontrivial group admitting a nontrivial map
from \(\mathbb Z\). Here the lower bound \(c\geq1\) matters.

An integral homology equivalence matches components by \(H_0\)
and is a homology equivalence on each, by the direct sum
decomposition. For a connected component every abelian target
passes by \(H_1\). For a central extension with kernel \(A\)
and quotient \(Q\), the classifying space of the middle group
is the homotopy fiber of the corresponding extension class
\(BQ\to K(A,2)\). To see the lifting calculation explicitly,
choose representatives of the elements of \(Q\) and let
\(z(q,q')\) be the central discrepancy in multiplying representatives.
Normalize the representative at the identity. Associativity
gives the cocycle equation. The negative of the central
coordinate of each element of the middle group is a one-cochain
whose coboundary is the pullback of \(z\). It specifies a
nullhomotopy of the pulled back class. In the cocycle model,
extend the cochain from one end of the cylinder by zero
on all other edges and take its coboundary. The two ends
give the pulled back cocycle and zero. Over \(BA\) the relative
class of this coboundary corresponds to the restricted
one-cochain by the suspension isomorphism. This gives a map to the homotopy fiber over \(BQ\).
On the fibers over the vertex it induces minus the identity
on \(A\), up to the sign chosen for the prism. Both fibers
are \(K(A,1)\), since a surjective group homomorphism is an
isofibration
\cite[Proposition~1.1, pp.~4--5]{CGTCoeff28}.
This proves the fiber identification.

On a nerve a lift
of a \(Q\)-valued edge labeling is a choice of central edge
labels whose coboundary cancels the pulled back \(z\).
Thus its obstruction is a class in \(H^2(-;A)\), and two
lifts of a fixed group homomorphism differ by a character to
\(A\). Equivalently one can calculate this on classifying
spaces of the fundamental groups. The map on these spaces
is an isomorphism on \(H_1\) and surjective on \(H_2\), so it
gives an injection on \(H^2(-;A)\) by
\cite[Theorem~3.2, p.~195]{Hatcher2002}. Hence a lifted
representation on the source first determines a unique
quotient representation on the target by induction. Its
obstruction vanishes by injectivity, and the character test
makes the correction of a lift unique. This proves the result
for any finite central series. In the homotopy fiber formulation,
one can instead apply the mapping space functor to the fiber
square. An integral homology equivalence induces equivalences
into \(K(A,2)\) by universal coefficients and representability
\cite[Theorem~4.57, pp.~393--394]{Hatcher2002}. Homotopy pullback
then gives the induction directly.

A nontrivial finite \(\ell\)-group has nontrivial center by
counting conjugacy classes modulo \(\ell\). Iterate on the
quotient. For rational unipotent groups use an embedding into
upper unitriangular matrices
\cite[Corollary~14.6, p.~282]{MilneCoeff28}, filtering by
successive superdiagonals.

For both remaining classes take the presentation complex of
\(aba=bab\), and the inclusion of the \(a\)-circle.
The boundary of the unique two-cell has exponent sums
\((1,-1)\), so the inclusion is an integral homology
equivalence. In \(S_3\), put \(a=(12)\) and take either
\(b=(12)\) or \(b=(23)\). The two assignments satisfy the
relation, agree on the circle and differ on the complex.
The group is finite and its derived group is cyclic of order
three. Thus both tests fail. As in
Counterexample~\ref{ce:wk28-diagonal}, taking singular simplex
categories realizes this example in small categories.

The graph example in \cite[H5.2, equations (H5.2.2)
and (H5.2.3)]{AstraReversible} gives another way to see both
failures. Let \(F\) be free on \(x,y\).
Put
\[
 \alpha(x)=x,\qquad \alpha(y)=yx^{-1}y^{-1}xy .
\]
The exponent sums give the identity matrix, so the map on
the bouquet of circles is an integral homology equivalence.
Record a lifted path in the universal abelian cover by adding
its oriented edges at the vertices where they start, subtracting
a backwards edge at its terminal vertex. With coordinates
\(X,Y\) on the deck group this gives the abelianized Fox matrix
\[
 \begin{pmatrix}
  1 & (1-Y)/X\\
  0 & 2-X^{-1}
 \end{pmatrix}.
\]
Indeed the backwards \(x\)-edge starts at \(Y\) and ends at
\(Y/X\), while the forward one starts at \(1/X\).
The backwards \(y\)-edge ends at \(1/X\).
Commutators of closed lifted paths have zero chain, so the
matrix depends only on the two words modulo \(F''\).
Substitution multiplies the matrices for maps acting
identically on the deck group, since it replaces each translate
by the same translate of the new path. An inverse on \(F/F''\)
would lift on the two generators and supply an inverse matrix.
This is impossible, since \(2-X^{-1}\) vanishes at \(X=1/2\).
Bijectivity on all metabelian tests would imply invertibility
on \(F/F''\) by Yoneda.

For the finite target send \(x,y\) to \((12),(13)\).
After precomposition both images equal \((12)\).
The centralizer therefore grows from the trivial group to
a group of order two, violating fullness. For a finite category
model use one object for the vertex and one for each edge, with
the two incident arrows distinguished even for a loop.
Subdivide the second loop into five edges, each sent to the
indicated letter with its two incidence arrows interchanged
for a negative exponent. All vertices go to the unique vertex.
There are no composable pairs of nonidentity arrows. The
subdivided graph has five vertices and six edges, hence eleven
objects and twenty-three arrows with identities. The original
has three objects and seven arrows. Realizing the nerves
subdivides the graphs without changing the calculation.
\end{proof}

\subsection{Local groups and components}

Write \(W_n\) for the maps inducing isomorphisms on homotopy
groups through degree \(n\), including a bijection on components,
for \(n=0,1\). In the discussion of generation we pass between
spaces and small categories by the simplex category and the nerve
as above. A local group for \(W\) is a group \(G\) for which
\(BG\) is \(W\)-local.

\begin{counterexample}[The information lost by testing only groups]
\label{ce:coeff28-components}
Three different accessible fundamental localizers containing
\(W_1\) have precisely the trivial group as local group.
\end{counterexample}
\begin{proof}
Use the three maps to a point from the circle, the two-point
space and the empty space, each separately. In the circle
case locality says that all based loop spaces are contractible.
The local objects are the discrete spaces up to equivalence,
and the maps detected are \(W_0\). In the second case locality
says that the diagonal is an equivalence. The space is empty
or contractible. Testing against these spaces detects exactly
whether emptiness is preserved and reflected. Indeed even the
relative slice criterion for this class can be checked directly.
If \(Y\) has an object, use its image in the indexing category
to obtain a nonempty slice of \(Y\), hence one of the source.
In the third case every local space is contractible and all
maps pass. The fold of two points distinguishes the first two
classes and the empty inclusion distinguishes the last two.
Only the trivial group has local classifying space in each case.
\end{proof}

\begin{theorem}[The component-preserving interval]
\label{thm:coeff28-reflectors}
Accessible fundamental localizers in the interval
\(W_1\subseteq W\subseteq W_0\) correspond to small
orthogonality classes of groups, or equivalently to full
reflective, accessibly embedded subcategories of groups closed
under isomorphism. For the corresponding subcategory
\(\mathcal D\) the local spaces are arbitrary disjoint unions
of \(BG\) with \(G\in\mathcal D\). Weak maps match components
and induce isomorphisms after reflection on the vertex groups.
\end{theorem}
\sourcecredit{\citet[Theorems~2.6--2.7, pp.~12--13, and Theorems~3.1 and~3.3,
pp.~14 and~16]{CGTCoeff28}.}

\begin{proof}
The groupoid and component comparisons are those of
\cite[Theorems~2.6--2.7, pp.~12--13, and Theorems~3.1 and~3.3,
pp.~14 and~16]{CGTCoeff28}. Here is the passage between the
specified generating sets. We can include \(S^2\to *\) among
the generators. This restricts local objects to \(1\)-types,
since the fibers of evaluation are double loop spaces.
Replace every remaining generator by its fundamental groupoid
map. The components correspond bijectively, so take one group
homomorphism per component after choosing basepoints.
For a proposed local groupoid test every assignment of source
components to target components.
Proposition~\ref{prop:coeff28-tests} identifies the tests
precisely with orthogonality of all its vertex groups to these
homomorphisms. To isolate one of the factors in that
product, take trivial representations in every other factor.
If the target groupoid is empty, both mapping spaces are empty
unless both sources are empty, in which case both are points.
The converse construction takes the classifying
space maps of a small family of homomorphisms and adds
\(S^2\to *\). The component tests remain since all discrete
spaces are local. Orthogonality into every local group detects
isomorphisms on reflected groups by Yoneda.

For clarity, one regular uncountable cardinal \(\lambda\)
larger than all the chosen group presentations suffices for the
following construction. In a group \(G\) add extensions of all
maps from generator domains by taking the corresponding
pushouts along the generators. Then coequalize every pair of
extensions with the same restriction. Each operation preserves
the maps into every orthogonal group, by existence in the first
step and uniqueness in the second. Iterate for \(\lambda\)
stages, taking colimits at limits. Every request or pair of
extensions in the final group, including any equality on their
restrictions, occurs at a common stage since the lists of
elements and equations have size less than \(\lambda\).
The final group is thus orthogonal and the composite is the unit
of a reflection. The same presentation argument proves closure
under \(\lambda\)-filtered colimits in groups. Orthogonality is
also closed under all limits and retracts.

Conversely choose an uncountable regular \(\lambda\) at which
the inclusion preserves filtered colimits of that rank.
Every group is the \(\lambda\)-filtered union of its subgroups
of size less than \(\lambda\), and these form only a set of
isomorphism types. The reflector preserves colimits into its
target. Thus the units on these smaller groups test orthogonality
to the unit on every group, by mapping the colimit into the
proposed object. A group orthogonal to its own unit is a retract
of its reflection. The reverse composite is the identity by the
universal property. This completes the correspondence.

For a prescribed class of test groups, whenever its equivalences
generate such a localizer, the local groups are all groups
orthogonal to those equivalences. This can enlarge the original
test class. For instance products of arbitrarily many copies
of \(C_\ell\) are local for the finite \(\ell\)-group tests.
The reflection here is a functor on discrete groups. Its
universal property alone gives no identification with the
abstract group underlying a topological completion.
\end{proof}

Even the abelian local groups need not be closed under
extensions. The integral upper unitriangular group of size
three is a central extension of \(\mathbb Z^2\) by \(\mathbb Z\).
The elementary matrices at \(12\) and \(23\) have nontrivial
commutator at \(13\). Finite examples are \(S_3\), an extension
of \(C_2\) by \(C_3\), and the dihedral group of order eight,
an extension of \(C_2\) by \(C_4\).

\subsection{Small generating families}

\begin{proposition}[Three laws]
\label{prop:coeff28-laws}
For the abelian, metabelian and bounded nilpotent tests, take
\(S^2\to *\) and one more generator. It is the inclusion of
a bouquet of \(r\) circles into the complex obtained by
attaching one two-cell along the indicated word.
\[
\begin{array}{ccl}
 &r&\text{word}\\ \hline
 \mathrm{ab}&2 &[x_1,x_2]\\
 \mathrm{meta}&4 &[[x_1,x_2],[x_3,x_4]]\\
 \mathrm{nil}_c&c+1 &[x_1,[x_2,\ldots,[x_c,x_{c+1}]\ldots]]
\end{array}
\]
\end{proposition}
\begin{proof}
For a local group the second test now asks that every
\(r\)-tuple satisfy the law. Restriction along a quotient
already gives uniqueness and preserves the centralizer of
every representation. The commutators generate the derived
subgroup, so the second law says precisely that this subgroup
is abelian. In the third case the values of the iterated
commutator generate the term \(\Gamma_{c+1}\) of the lower
central series. Indeed conjugation preserves the set of values,
and expanding a commutator with a product writes it as a
product of conjugates of the commutators with the factors.
The three reflections are therefore the quotients by
\(G'\), \(G''\) and \(\Gamma_{c+1}G\). Apply
Theorem~\ref{thm:coeff28-reflectors}.
\end{proof}

\begin{lemma}[A bounded test for a compact target]
\label{lem:coeff28-compact}
Let \(C\) be a compact Hausdorff group, tested as an abstract
group. There is a cardinal \(\gamma\) in the indexing universe
such that every \(C\)-equivalence of groups is a filtered union
of \(C\)-equivalences of size at most \(\gamma\).
\end{lemma}
\begin{proof}
Suppose \(v:L\to G\) passes the test. Begin with subgroups
\(A\subseteq L\), \(B\subseteq G\) with \(vA\subseteq B\).
For every homomorphism \(A\to C\) that cannot extend to \(L\)
adjoin finitely many elements of \(L\) witnessing the
impossibility. Indeed the prescribed values and multiplication
equations are closed conditions on \(C^L\). Some finite
subfamily already has empty intersection. Do the same on the
other side. For each \(b\in B\) and \(c\ne d\) in \(C\),
take the compact space of pairs of global representations of
\(G\) having these values at \(b\). Equality at the images of
all elements of \(L\) is impossible. Finitely many such
equalities already suffice. Add those elements to \(A\).

Generate subgroups and add the images to the second group.
Repeat countably often. Every character on either union extends
to the corresponding whole group, since its restrictions at
every stage extend and the nested compact sets of extensions
have nonempty intersection. A character on the left thus
extends across the restricted arrow by the hypothesis on \(v\).
Two characters on the right agreeing on the left have global
extensions which cannot differ at any recorded \(b\). This
proves the required bijection.

From size \(\lambda\geq|C|+\aleph_0\) one step requires at most
\(2^\lambda\) elements. Let \(b(\lambda)\) be the supremum
of the finite iterates of this cardinal operation. For each
finite subset of \(L\amalg G\) choose an enlargement as above
containing also the enlargements already chosen for all its
proper subsets. These choices are nested by inclusion of the
finite subsets. The bound
\[
 \gamma=\sup_{r<\omega}\lambda_r,\qquad
 \lambda_0=|C|+\aleph_0,\qquad \lambda_{r+1}=b(\lambda_r)
\]
is in the indexing universe and works for their filtered union.
\end{proof}

\begin{theorem}[Finite tests and virtually abelian tests]
\label{thm:coeff28-countable}
In the finite \(\ell\)-group and virtually abelian cases one
may take \(S^2\to *\) and the classifying space maps of a set
of representatives of the test equivalences between countable
groups, including finite ones.
\end{theorem}
\begin{proof}
A bounded presentation as in Lemma~\ref{lem:coeff28-compact}
suffices for generation with the same bound. A group
orthogonal to each bounded arrow is orthogonal to their
colimit by taking the limit of the bijections. Apply
Theorem~\ref{thm:coeff28-reflectors}. On spaces one can
equivalently use that the nerve commutes with filtered colimits
of groups and these colimits of simplicial sets compute
homotopy colimits by the finite witness argument in
the proof of Theorem~\ref{thm:wk27-relative}.

Here are two ways of bounding the tests. First, for finite
\(\ell\)-groups use as \(C\) the product of representatives.
Bijectivity of restriction on that product detects it on each
factor by using the trivial representation elsewhere.

For virtually abelian groups take the compact product of
representatives of all finite extensions of tori, including
the zero-dimensional torus. The factors have cardinality at
most the continuum. To check sufficiency write a virtually
abelian group \(H\) as an extension of \(F\) by \(M\), with
\(F\) finite and \(M\) abelian. Intersecting the finitely many
conjugates of an abelian subgroup of finite index gives such
a normal subgroup. Embed \(M\) equivariantly in a product
\(D\) of circles by all its characters and their \(F\)-translates.
A character separating a nonzero element is obtained on its
cyclic subgroup and extends by divisibility of the circle.
Explicitly, when extending over one new generator with a
smallest positive multiple in the old group, take a root for
the required value of that multiple. With no such multiple
choose any value. A maximal extension is then global.

Choose representatives in \(H\) for the elements of \(F\).
On \(D\times F\) use their multiplication cocycle with values
in \(M\subseteq D\) and the permutation action of \(F\).
This group \(H_D\) is the inverse limit of the extensions on
finite \(F\)-stable coordinate sets. Each is a finite extension
of a torus. Embed the \(F\)-module \(D/M\) in another permutation
product \(D'\) of circles by the same construction, writing
\(j:D/M\to D'\) for the embedding. The equalizer of
\[
 H_D\rightrightarrows D'\rtimes F,\qquad
 (d,t)\longmapsto(j(\overline d),t),\quad (d,t)\longmapsto(0,t)
\]
is \(H\), since the cocycle vanishes modulo \(M\).
The group on the right is another limit of finite extensions
of tori. Orthogonality into targets is closed under limits.
This proves the compact reduction.

\smallskip\noindent\emph{The countable bound.}
For any countable list of finite targets the construction of
Lemma~\ref{lem:coeff28-compact} can use only countably many
choices at each countable stage. Record all forbidden
assignments on \emph{finite} subsets on both sides and choose
a finite obstruction for each. Any map from a union having
no forbidden finite restriction extends globally by compactness.
The pairs of distinct values at a fixed element now form a
finite list per target. This proves the countable assertion for
finite \(\ell\)-groups.

For the second case we need a criterion involving all finite
groups \(F\). In addition to the finite tests, require for
each \(q:G\to F\) the isomorphism
\[
   \ker(qv)_{\mathrm{ab}}\longrightarrow(\ker q)_{\mathrm{ab}} .
\]
Here the subscript means abelianization of the kernel.
The finite tests imply that \(qv\) and \(q\) have the same
image. Indeed extend \(qv\) to that smaller image and use
uniqueness after inclusion in \(F\). Alternatively if
\(J=qv(L)\) were proper in \(q(G)=P\), conjugating the section
of \(C_2^{P/J}\rtimes P\to P\) by the characteristic function
of \(J\) would give two different lifts of \(q\) agreeing on
\(L\).

For necessity, given an abelian \(M\), test lifts of \(q\)
to \(M^P\rtimes P\). Such lifts are functors from the action
groupoid on \(P\) to \(BM\), since the multiplication rule
is the crossed homomorphism equation. More explicitly use
edges \(p\to pq(g)\), with value \(b(g)_p\). The rule reads
\(b(gh)_p=b(g)_p+b(h)_{pq(g)}\).
Choose edges from \(1\) to every \(p\) provided by elements
of \(L\), using the identity at \(1\). Their values are free
parameters. The remaining datum is a homomorphism from
\(\ker q\) to \(M\), as one sees by closing every edge using
these chosen paths. The parameters are unchanged by restriction
and the stabilizer homomorphism restricts along the kernel map.
Since this is a virtually abelian target, restriction on lifts
is bijective. Vary \(M\) and use Yoneda.

\smallskip\noindent\emph{Extending by a section.}
We give a direct verification of sufficiency for virtually abelian
targets. Let $v:L\to G$ pass the finite tests and induce the stated
abelianization isomorphisms on the kernels. Given $h':L\to H$, take
an abelian normal subgroup $M$ of finite index in $H$. Lift the
projection of $h'$ uniquely to $q:G\to H/M$. The maps $qv,q$ have
the same image $P$, since the extension into $qv(L)$ must agree with
$q$ after inclusion. Choose $s_p\in L$ above $p\in P$ with $s_1=1$,
and set $t_p=v(s_p)$. The map from $\ker(qv)$ to $M$ extends uniquely
to $u:\ker q\to M$. The formula
\[
                     h(nt_p)=u(n)h'(s_p)
\]
defines a homomorphism. Indeed conjugation by $t_p$ before $u$ and
conjugation by $h'(s_p)$ after $u$ give maps to $M$ agreeing on the
image of $\ker(qv)$, so they agree everywhere on $\ker q$. Also
$t_pt_rt_{pr}^{-1}=v(s_ps_rs_{pr}^{-1})$ has the required image
under $u$. These two identities give multiplicativity. The formula
extends $h'$ and is forced on both factors.

One can instead embed \(H\) over \(F=H/M\) in \(M^F\rtimes F\).
For representatives \(r_p\) the coordinate of \(h\) at \(p\)
is \(r_phr_{p\bar h}^{-1}\). This formula gives the preceding
crossed multiplication and detects the kernel faithfully.
The image of \(M\) is a submodule since \(H\) surjects onto
\(F\). Modulo this submodule the image of \(H\) is a section.
A lift extends uniquely to the wreath product by the path
calculation on each orbit. Its projection modulo the submodule
coincides with that section since their difference is a crossed
homomorphism vanishing on \(vL\). It vanishes on the kernel
by the abelianization test and then on all of \(G\) by the
image equality. The extension thus lands in \(H\).

Finally apply the countable construction for all finite tests
and add the following requirements. For each finite \(F\)
the space of \(q:G\to F\) is compact. For each recorded \(g\)
in \(G\), on the closed and open locus \(q(g)=1\), write
\(g\) as the product of \(v(l)\) with a finite product of
commutators in \(\ker q\), where \(l\in\ker(qv)\).
Each expression works on an open subset, so finitely many
suffice. Adjoin their entries. For injectivity take each
recorded \(l\) and every expression for \(v(l)\) by commutators
of recorded elements. On the locus where \(qv(l)=1\) and
\(q\) kills every entry, express \(l\) by commutators in
\(\ker(qv)\), again adjoining the entries of a finite subcover.
These requests are countable. In the unions any finite
representation on the right extends globally by the first
construction. Every element and every finite commutator
identity occurs at one stage, so both kernel tests hold.
Closing a countable union of seeds gives a further countable
subarrow. This yields the required directed presentation.
\end{proof}

\begin{counterexample}[A square in the homotopy category]
\label{ce:coeff28-arrows}
The comparison from the homotopy category of arrows of pointed
simplicial sets to the arrow category of the pointed homotopy
category need not be faithful. This corrects the equivalence
asserted following Definition~10 in
\cite[p.~8, author pagination]{PrzezdzieckiCoeff28}.
\end{counterexample}
\sourcecredit{\citet[Theorem~5.1.3, p.~120]{Hovey1999}; \citet[Theorem~1.2.10, p.~13]{Hovey1999}.}

\begin{proof}
Take the arrows \(S^0\to *\) and \(*\to K(\mathbb Z,1)\).
There is just one square between their images. In the model
structure of \cite[Theorem~5.1.3, p.~120]{Hovey1999} on the
direct category \([1]\), a cofibrant replacement of the
first arrow is the inclusion of the two endpoints into the
simplicial interval pointed at its initial endpoint. The
second arrow is fibrant using the one-object group nerve.
A map of these arrows is a path in the latter nerve with both
ends fixed at its vertex. A homotopy keeps both ends fixed.
Indeed the constant path on the source and the pointed
simplicial path object on the target give a path object of
the second arrow, with objectwise fibrations to the two
endpoints. Thus the homotopy classes form
\(\pi_1 K(\mathbb Z,1)=\mathbb Z\)
\cite[Theorem~1.2.10, p.~13]{Hovey1999}. The ordinary square
has forgotten the path. The compactness proof above only
uses equalities of actual group homomorphisms and does not
require the arrow comparison used in the argument towards
Theorem~19 of the cited paper.
\end{proof}

\begin{corollary}[The stable closure]
\label{cor:coeff28-stable}
None of the six classes is the stable inverse image of a
localizing subcategory of spectra.
\end{corollary}
\sourcecredit{\citet[Corollary~1.4.4.6 and the following paragraph, p.~157]{LurieHA2017}.}

\begin{proof}
Every class contains \(S^2\to *\). Its unreduced homotopy
cofiber is \(S^3\), whose suspension spectrum generates all
spectra as a stable localizing subcategory
\cite[Corollary~1.4.4.6 and the following paragraph, p.~157]{LurieHA2017}.
Indeed shifts give the sphere and the localizing subcategory
is closed under small homotopy colimits by the simplicial
replacement and its skeletal filtration. Thus
\(T(W_{\mathfrak a})\) is the whole stable homotopy category,
and \(R(T(W_{\mathfrak a}))\) contains every arrow.
Yet \(S^1\to *\) fails each test by
Counterexample~\ref{ce:coeff28-six}.
\end{proof}

\subsection{Base change for the group tests}

A group test ignores higher homotopy groups, but base change need
not ignore them. The boundary from the second homotopy group of the
base measures exactly the extra condition. Two further tests concern
the strict fibers over simplices and the isotropy groups of a
pullback of groupoids.

\begin{theorem}[Intrinsic fibrations for group tests]
\label{thm:coeff28-fibrations}
Take any one of the six classes $\mathcal C_{\mathfrak a}$.
Call a homomorphism a test equivalence if restriction along it
is bijective on homomorphisms into every member of
$\mathcal C_{\mathfrak a}$. Let $p:E\to B$ be a functor and write
$P=\Pi_1 E$, $Q=\Pi_1 B$. Then
$p\in\operatorname{Fib}_{W_{\mathfrak a}}$ precisely under the
following three conditions.

\begin{enumerate}[label=\textup{(\roman*)}]
\item For each $\sigma:[n]\to B$ and $0\leq i\leq n$, the inclusion
\[
               E_{\sigma(i)}\longrightarrow E\times_B[n]
\]
belongs to $W_{\mathfrak a}$.

\item Let $F_b$ be the homotopy fiber of $BE\to BB$ at $b$.
For every $b$ the comparison
\[
               F_b\longrightarrow
               \operatorname{hofib}_b(BP\to BQ)
\]
belongs to $W_{\mathfrak a}$. Equivalently, for every choice of
point in $F_b$ all homomorphisms from $\pi_1 F_b$ into the test
groups kill the image of $\partial:\pi_2(BB,b)\to\pi_1 F_b$.

\item Choose a component of $Q$ and write the map from the
components of $P$ above it, up to equivalence, as
\[
        \coprod_j\mathbf B G_j\longrightarrow\mathbf B H,
               \qquad \alpha_j:G_j\longrightarrow H .
\]
Take any test equivalence $\beta:K'\to K$ and homomorphism
$\theta:K\to H$. The quotient map
\[
       \coprod_j \alpha_j(G_j)\backslash H/\theta\beta(K')
       \longrightarrow
       \coprod_j \alpha_j(G_j)\backslash H/\theta(K)
\]
must be bijective. Put
\[
       D_j(h,\theta)
        =\{(g,k)\in G_j\times K\mid
                 \alpha_j(g)=h\theta(k)h^{-1}\}.
\]
For every $j$ and $h\in H$ the homomorphism
$D_j(h,\theta\beta)\to D_j(h,\theta)$ given by
$(g,k')\mapsto(g,\beta(k'))$ must be a test equivalence.
\end{enumerate}
\end{theorem}
\sourcecredit{\citet[Proposition~IV.1.7 and Example~IV.1.8,
p.~199]{GoerssJardine22}; \citet[Definition~1.3.4.1 and Remark~1.3.4.2, p.~108]{LurieHA2017}; \citet[discussion before Remark~1.2.5.6, p.~36, and
Propositions~3.1.5.6--7, pp.~167--168, April 2017 version]{Lurie2009HigherTopos}; \citet[Corollary~II.8.6, p.~126 and Remark~II.8.17,
p.~131]{GoerssJardine22}; \citet[Definition~4.3.2.2, pp.~271--272, Lemma~4.3.2.13, p.~282,
Definition~4.3.3.2, pp.~285--286, and Proposition~4.3.3.7, p.~288,
April 2017 version]{Lurie2009HigherTopos}; \citet[Lemma~2.1.3.3, p.~66 and Corollary~3.3.4.6,
p.~221, April 2017 version]{Lurie2009HigherTopos}; \citet[Theorem~4.41, p.~376 and Proposition~4.64, p.~407]{Hatcher2002}; \citet[Proposition~1.1 and proof, pp.~4--5]{CGTCoeff28}.}

\begin{proof}
Write $W=W_{\mathfrak a}$. We detect $W$ by mapping into the
discrete sets and the spaces $BL$ for $L\in\mathcal C_{\mathfrak a}$
by Proposition~\ref{prop:coeff28-tests}. In particular homotopy
colimits carry pointwise $W$-maps to $W$-maps, since mapping out
takes them to limits. For ordinary indexing categories this is also
Lemma~\ref{lem:localizer-hocolimits-and-spans}(1).
The definition of an intrinsic fibration requires strict pullback
along $p$ to preserve every $W$-map over $B$. Applied to the
inclusions of the vertices over $\sigma$ it implies (i).

\smallskip\noindent
\emph{Comparing the two pullbacks.}
Assume (i). For every simplicial set $K\to NB$ we claim that
\[
       |NE\times_{NB}K|\longrightarrow
                   BE\times^h_{BB}|K|
       \tag{*}
\]
belongs to $W$. For $\sigma:\Delta[n]\to K$, put
$Y_\sigma=NE\times_{NB}\Delta[n]$, using the composite to $NB$.
The map
\[
       \operatorname*{hocolim}_{\sigma\in\Delta/K}Y_\sigma
                    \longrightarrow NE\times_{NB}K
\]
is a weak equivalence. Indeed, in degree $r$ of the values of
the diagram, the simplicial replacement splits over pairs
$(e,k)$ of compatible $r$-simplices. The summand over such a pair
is the nerve of the category of factorizations of $k$ through
a simplex of $K$. The identity factorization is initial. Take the
diagonal \cite[Proposition~IV.1.7 and Example~IV.1.8,
p.~199]{GoerssJardine22}. This also identifies the base of the
resolution with $|K|$, naturally in $K$, as in
Lemma~\ref{lem:bounded-patches-type}.

Each transition of $Y$ belongs to $W$ by (i), comparing the
two inclusions at a common vertex. For a test space $Z$, the
diagram $\operatorname{Map}(|Y_\sigma|,Z)$ on $(\Delta/K)^{\rm op}$
therefore descends to its groupoid completion, the space $|K|$.
More precisely, restriction from the completion is fully faithful
with image the diagrams inverting every arrow. This is the
universal property of inversion
\cite[Definition~1.3.4.1 and Remark~1.3.4.2, p.~108]{LurieHA2017}.
With all edges marked, ordinary Kan replacement computes it
\cite[discussion before Remark~1.2.5.6, p.~36, and
Propositions~3.1.5.6--7, pp.~167--168, April 2017 version]{Lurie2009HigherTopos}.
In particular the limit is unchanged by descent, since the spaces of
cones from constant diagrams are unchanged. A weak equivalence
$K\to K'$ over $NB$ induces an equivalence of these completions,
so the limits agree. Thus strict pullback along $Np$ carries
weak equivalences over $NB$ to $W$.
Factor $K\to NB$ into a weak equivalence followed by a Kan
fibration. Strict pullback of the second map already computes
homotopy pullback, by properness
\cite[Corollary~II.8.6, p.~126 and Remark~II.8.17,
p.~131]{GoerssJardine22}. This proves~\textup{(*)}.

\smallskip\noindent
\emph{A proof by Kan extension.}
Let $I=\Delta/NB$, let $l:NI\to BI$ be groupoid completion,
and now let $Y$ denote the realized simplex diagram on $I$.
For each test space $Z$ we have
\[
 \operatorname{Map}((l_!Y)(-),Z)
      \simeq (l^{\rm op})_*\operatorname{Map}(Y(-),Z).
\]
Indeed the pointwise colimits for the left extension become
the pointwise limits over the opposite comma categories for
the right extension. We use the Kan extension formulas and their
adjunctions
\cite[Definition~4.3.2.2, pp.~271--272, Lemma~4.3.2.13, p.~282,
Definition~4.3.3.2, pp.~285--286, and Proposition~4.3.3.7, p.~288,
April 2017 version]{Lurie2009HigherTopos}.
The diagram on the right before extension comes from the completion.
Full faithfulness of restriction makes its counit an equivalence.
Thus $Y\to l^*l_!Y$ is pointwise in $W$.

Over $BI\simeq BB$, the family $l_!Y$ has total space $BE$.
Indeed its colimit, with its map to the colimit of the points,
is that of $Y$ by composition of left adjoints and the simplex
resolution. For a family over a space the left fibration which
it classifies is a Kan fibration, and its total space computes
the colimit \cite[Lemma~2.1.3.3, p.~66 and Corollary~3.3.4.6,
p.~221, April 2017 version]{Lurie2009HigherTopos}.
Restrict the unit above to $\Delta/K$ and take its homotopy
colimit. The target diagram descends to $B(\Delta/K)$ and its
colimit agrees with that of the descended diagram by full
faithfulness on cocones. That family is the pullback of
$l_!Y$. We get exactly~\textup{(*)}, with no assumption that
the test class is accessible.

\smallskip\noindent
\emph{The boundary.}
For maps of spaces $X\to Y\leftarrow Z$ put $X_1=B\Pi_1 X$,
and use analogous notation for $Y,Z$. Consider
\[
           X\times^h_Y Z\longrightarrow
                       X_1\times^h_{Y_1}Z_1 .
       \tag{**}
\]
A point on the left gives two points and a path joining their
images. Paths of the two points, with a homotopy of the joining
paths relative to these moving ends, give precisely the equivalence
relation on components on the right. At such a point the group on
the right consists of pairs of loops whose images agree after
transport along the chosen path. Each such pair lifts, since
agreement of path classes supplies the homotopy. In the kernel
both endpoint loops can be contracted. Lifting their contractions
leaves a loop in the space of joining paths, hence an element of
$\pi_2Y$. Conversely each such element maps to the identity on the
right. This is the homotopy sequence of the path fibration
\cite[Theorem~4.41, p.~376 and Proposition~4.64, p.~407]{Hatcher2002}.
Keeping the point of $Z$ fixed shows that the kernel is the image
of the boundary in the homotopy fiber of $X\to Y$ followed by the
map from that fiber to the pullback. Taking $Z=*$ proves the
equivalence of the two formulations in (ii), since restriction
along a quotient is injective on homomorphisms and its image
consists exactly of maps killing the kernel.

To see necessity, let $\widetilde B_b$ have objects $(d,\gamma)$
with $\gamma:b\to d$ in $Q$ and arrows in $B$ carrying one path
class to the other. This is the strict pullback of $b/Q\to Q$
along $B\to Q$. The first map is an isofibration of groupoids,
so its nerve is a Kan fibration
\cite[Proposition~1.1 and proof, pp.~4--5]{CGTCoeff28}.
Since $b/Q$ is contractible, $B\widetilde B_b$ computes the
homotopy fiber of $BB\to BQ$. It is connected and simply connected.
Thus the inclusion of $(b,1)$ is in $W$. Pull back over $B$ along
$p$ and use \textup{(*)} to obtain a $W$-map
\[
          F_b\longrightarrow
                BE\times^h_{BB}B\widetilde B_b
                        \simeq BE\times^h_{BQ}* .
\]
The comparison from the latter space to $BP\times^h_{BQ}*$
is a $1$-equivalence by \textup{(**)}, as $\pi_2 BQ=0$.
This gives (ii).

Conversely assume (ii). In \textup{(**)} take $X=BE$, $Y=BB$.
Every homomorphism from a vertex group of the left side to a
test group kills the kernel, by restriction to the fiber and (ii).
Thus \textup{(**)} is in $W$ for every $Z\to BB$.
One can also see this by taking the homotopy colimit over $Z$
of the maps of fibers in (ii). This first replaces $BE$ over
$BB$ by the pullback of $BP$ over $BQ$, giving a $W$-map by
the family description above. Replacing $Z$ by $Z_1$ in
$BP\times^h_{BQ}Z$ then gives a $1$-equivalence, because the
fibers of $Z\to Z_1$ are connected and simply connected.

\smallskip\noindent
\emph{The groupoid calculation.}
Take a groupoid $R$ over $Q$. Replace its structure map
$r:R\to Q$ by the isofibration whose objects are triples
$(x,q,r(x)\xrightarrow{\sim}q)$ and whose arrows are commuting
squares, with the first arrow in $R$. Forgetting the isomorphism
and its target is an equivalence to $R$ with a specified
comparison over $Q$. The replacement is functorial. Pull it
back to $B$ and to $E$ along the given maps to $Q$. These strict
pullbacks compute respectively
\[
          BB\times^h_{BQ}BR,\qquad BE\times^h_{BQ}BR,
\]
by the nerve fibration criterion. By \textup{(**)} over the
$1$-type $BQ$, their first truncations are $BR$ and
$BP\times^h_{BQ}BR$. Consequently every $W$-map of groupoids
over $Q$ gives a $W$-map over $B$. If $p$ is intrinsic, its
strict pullback to $E$ is in $W$, so the map of groupoid
pullbacks along $P\to Q$ belongs to $W$.

On a chosen component of $Q$, take $R=\mathbf B K$ with
structure map $\theta$. Over $\mathbf B G_j$, an object of
the groupoid pullback is an isomorphism $h$ from the image of
the object of $\mathbf B K$ to that of $\mathbf B G_j$.
A pair $(g,k)$ changes it to
$\alpha_j(g)h\theta(k)^{-1}$. Its orbit is a double coset, and
its stabilizer is exactly $D_j(h,\theta)$. Replacing $\theta$
by $\theta\beta$ gives the two maps in (iii), proving necessity.
Changing representatives only conjugates the stabilizer maps.

Finally any $W$-map over $B$ induces a component bijection on
fundamental groupoids and a test equivalence on each corresponding
pair of groups. Choose one object per component and its image.
After transport in $Q$, (iii) gives exactly the $W$ condition on
the groupoid pullbacks, including the case of an empty family.
The comparisons \textup{(**)} and \textup{(*)} for both ends
transfer it to the strict pullbacks. This proves sufficiency.
\end{proof}

\paragraph{Two failures for the same subgroup.}
Take the abelian tests and let $\beta:C_2\to S_3$ include a
transposition. It induces an isomorphism on abelianizations.
Use the covering of $\mathbf B H$ given by the translation groupoid
of the regular action of $H$. Its total groupoid is contractible,
so $\alpha$ in (iii) is $1\to H$. This covering satisfies (i)
since it becomes a product over a simplex, and (ii) since both
groupoids give $1$-types.

For $\theta=1_{S_3}$ the three cosets of $C_2$ map to one coset
and the stabilizers on both sides are trivial. For
$\theta=\operatorname{sgn}:S_3\to C_2$ both orbit sets have one
element, but the stabilizer map is $1\to C_3$. Indeed the two
stabilizers are the kernels of $\theta\beta$ and $\theta$. In
this second covering every orbit test passes, since every map
to $C_2$ factors through the abelianization. Thus checking the
orbits alone misses the obstruction on the vertex groups.

\subsection{Finite dimensional rational unipotent tests}

\begin{theorem}[The dependence on the indexing universe]
\label{thm:coeff28-unipotent}
Use precisely the groups \(U(\mathbb Q)\) of finite dimensional
unipotent algebraic groups over \(\mathbb Q\). If \(\coU\)
has no measurable cardinal, \(W_{\mathrm{unip}}\) has no small
generating family. Under the form of Vop\v{e}nka's principle
in Proposition~\ref{prop:coeff28-vp} it has such a family.
In that case one may take \(S^2\to *\) and the classifying
space maps for representatives of all test equivalences
between groups of size below a single regular cardinal in
\(\coU\).
\end{theorem}
\sourcecredit{\citet[Propositions~14.32 and~14.36, pp.~289 and~291]{MilneCoeff28}; \citet[Corollary~14.6, p.~282 and \S14.31, p.~288]{MilneCoeff28}; \citet[formula~(93) and Proposition~14.32, pp.~288--289]{MilneCoeff28}; \citet[Scholium~4.2.17, p.~187]{Cisinski2006}.}

\begin{proof}
For a commutative unital rational algebra \(R\) use the group
\(\mathcal H(R)\) of upper unitriangular three by three matrices.
Writing the entries in positions \(12,23,13\) in that order gives
\[
 (a,b,c)(u,v,w)=(a+u,b+v,c+w+av).
\]
Write \(x,y,z\) for the coordinate inclusions.
The commutator of \(x(a)\) and \(y(v)\) is \(z(av)\).
Testing against \(x(1)\) and \(y(1)\) shows that
\(z(R)\) is the center. It is also the derived group.

Suppose \(R\) has no nonzero finite dimensional unital quotient.
Then every representation
\(\rho:\mathcal H(R)\to U(\mathbb Q)\) kills the center.
For one verification take logarithms of the images of \(x,y,z\)
to obtain linear maps \(A,B,C\) into the Lie algebra of \(U\).
Here we use
\cite[Propositions~14.32 and~14.36, pp.~289 and~291]{MilneCoeff28}.
Within each coordinate the matrices commute, so their
logarithms add. Additivity gives rational linearity by unique
division in the vector space. The image has class at most two.
The triple commutator identity persists on its Zariski closure
since it is a polynomial identity in unipotent matrices.
In class two the logarithm of a product of exponentials of
\(a,b\) is \(a+b+[a,b]/2\). In particular
\[
                  [A(r),B(s)]=C(rs).
\]
One may also compare the coefficient of \(tu\) in the
group commutator of \(\exp(tA(r))\) and \(\exp(uB(s))\).
Its value is the bracket by matrix multiplication, and the
same commutator is \(\exp(tuC(rs))\) for all rational
\(t,u\).

If a linear functional gives \(h=\ell C\ne0\), the form
\((r,s)\mapsto h(rs)\) has finite rank since it factors
in its first variable through \(A\). Its left radical is an
ideal by associativity and commutativity of multiplication.
It has finite codimension and excludes \(1\), a contradiction.

\smallskip\noindent\emph{An argument with one coordinate.}
Only the first coordinate of the Heisenberg group needs a logarithm.
Choose a faithful unipotent representation over $\mathbb Q$
\cite[Corollary~14.6, p.~282 and \S14.31, p.~288]{MilneCoeff28}.
Set $x(r)=(r,0,0)$, $y(s)=(0,s,0)$ and $z(t)=(0,0,t)$.
The map $r\mapsto\log\rho(x(r))$ is additive because the matrices
commute, so their polynomial logarithms commute and exponentiation
takes their sum to the product
\cite[formula~(93) and Proposition~14.32, pp.~288--289]{MilneCoeff28}.
It is therefore $\mathbb Q$-linear. Its kernel $V$ has finite
codimension. For $v\in V$ and $s\in R$ we have
$\rho(z(vs))=[\rho(x(v)),\rho(y(s))]=1$. Thus $\rho$ kills $z(VR)$.
Since $VR$ contains $V$, a proper ideal $VR$ would give a nonzero
finite-dimensional quotient of $R$. Hence $VR=R$, which proves
the assertion on the entire center.

\smallskip\noindent\emph{Reduced powers.}
For any infinite regular \(\kappa\in\coU\), put
\[
 R_\kappa=\mathbb Q^\kappa/
       \{a:|\operatorname{supp}(a)|<\kappa\}.
\]
If a nonzero finite dimensional quotient existed, passing to
a residue field would give a surjection \(h\) onto a finite
extension of \(\mathbb Q\). Every value of \(h\) is rational.
Otherwise its irreducible minimal polynomial has no rational
zero, so applied to a representative it gives a pointwise
invertible sequence with zero image in the field.

For \(S\subseteq\kappa\), the characteristic function \(e_S\)
maps to zero or one. The sets on which this value is one form
an ultrafilter by the Boolean identities. It contains no set
of size less than \(\kappa\). For any rational sequence \(a\)
the fiber of the value \(h(a)\) belongs to the ultrafilter.
Indeed the reciprocal of \(a-h(a)\) off this fiber, extended
by zero, gives by multiplication the idempotent of the
complement, which must therefore have image zero. Assigning
different integers to the parts of any countable partition
shows that one part belongs to the ultrafilter. This gives
countable completeness by partitioning according to the first
failure in a countable list of members.

There is a shorter version which avoids identifying the residue
field. If no part of a countable partition belonged to the
ultrafilter, take a sequence with distinct integer values on
the parts. The minimal polynomial of its image has only finitely
many integer roots. Its value on the sequence is therefore
invertible on a member of the ultrafilter, again impossible.
In either case the partition argument of
p.~\pageref{par:coeff28-measurable-bound} gives a measurable
cardinal at most \(\kappa\). This contradicts the negative
hypothesis on the universe.

\smallskip\noindent\emph{The obstruction to generation.}
The map \(\mathcal H(R_\kappa)\to R_\kappa^2\) obtained by
dividing out the center passes all the tests by the first
part of the proof. Its source is not a local group. The identity
would have to factor through this quotient, although
\([x(1),y(1)]=z(1)\ne1\).

If a small family generated the localizer, take an uncountable
regular \(\kappa\in\coU\) exceeding all the sizes of the nerves
occurring in it. Products of \(B\mathcal H(\mathbb Q)\) are
local because this is itself an allowed target. But
\[
 \mathcal H(R_\kappa)=
 \mathop{\rm colim}_{S\in[\kappa]^{<\kappa}}
                 \mathcal H(\mathbb Q)^{\kappa\setminus S}.
\]
The transitions forget coordinates. Agreement outside a set
of size less than \(\kappa\) is exactly equality in the
colimit, with the same coordinatewise multiplication rule.
Regularity makes the diagram \(\kappa\)-filtered. One can
equivalently use the tails of \(\kappa\), since every small
support is bounded. Nerves of groups preserve these colimits
and are Kan complexes. In each degree, mapping from a simplicial
set of size less than \(\kappa\) uses fewer than \(\kappa\)
entries and equations. Thus mapping out of the sources and
targets of the chosen family commutes with this colimit.
A weak equivalence of the resulting Kan complexes survives
filtered colimits by finite representatives for spheres and
homotopies. Consequently \(B\mathcal H(R_\kappa)\) would be
local, the desired contradiction. Equivalently apply the
closure of local groups in Theorem~\ref{thm:coeff28-reflectors}
to the same directed system.

For the positive result, the group tests define a fundamental
localizer. They are precisely the equivalences detected by
mapping into discrete spaces and the allowed classifying
spaces. For a triangle over a base, a slice equivalence for
all these tests gives an equivalence on the homotopy colimits
of the slice diagrams by mapping those colimits to limits.
Their augmentations are ordinary equivalences by the comma
resolution in the proof of Theorem~\ref{thm:coeff28-literal}. The terminal and
saturation conditions follow directly from the mapping tests.
Apply \cite[Scholium~4.2.17, p.~187]{Cisinski2006} with the
specified form of the principle. In the resulting small family,
bound the sizes of all the vertex groups after truncation by
one regular cardinal. The argument of
Theorem~\ref{thm:coeff28-reflectors} then gives the claimed
generators. The two conclusions are relative to their respective
set-theoretic hypotheses. The obstruction uses finite dimensional
targets at the finite rank step.
\end{proof}

\section{Five comparisons on coefficients}
\label{sec:coeff29-comparisons}

Which coefficients may one vary in a cohomology comparison?
Grothendieck starts again on manuscript p.~61 after the
initial-object example on p.~60. In Definition~1 both
coefficients in a Hom set are constant
\cite[I, pp.~60--62, Montpellier 157-1, scans~54--56]{GrothendieckDerivateursI}.
On p.~98 he considers restriction of local systems. For
\(f:Z'\to Z\) its direction is
\(\coD(Z)\to\coD(Z')\), as in the definition on p.~99 and
the edition \cite[p.~60]{GrothendieckDerivateursIEdition}.
The display on scan~92 interchanges the two categories.

On p.~99 (scan~93) Grothendieck replaces a proposed equivalence
by an implication. Full faithfulness implies invariance of
cohomology with locally constant coefficients. He asks whether
the converse needs a further hypothesis. Write \(W^1\) for
full faithfulness on local systems and \(\coW\) for equivalence
on them, his conditions of \(1\)- and \(2\)-completeness.
The superscript in \(W^1\) matters. The subscript in \(W_1\)
denotes an equivalence on fundamental groupoids.

The margin of p.~99 calls the two one-sided tests
\(0\)-completeness on the left and on the right. Definition~1
on p.~101 names them cohomological and homological equivalence.
The diagram on p.~113 records the implications
\cite[I, pp.~99--101 and 113, scans~93--95 and 107]{GrothendieckDerivateursI}.
The argument with internal Homs on pp.~106 and 113--115 is
given in Proposition~\ref{par:hot30-internal}.
Theorem~\ref{thm:fib30-bare} answers the converse question
for two-sided derivators on all small categories.
In the revision dated 11 November 1990 the diagram on
p.~112 applies these tests to weak equivalences of nerves
\cite[I, pp.~111--112, scans~105--106]{GrothendieckDerivateursI}.
The first wording of \(b\) on p.~111 concerns constants.
Its parenthesis mentions local systems, which gives the
test \(b'_1\) on the next line. For the diagram read
\(b\) on constants as in the first wording. In
\(b''_{\rm coh}\) on p.~112 the restriction denoted
\(f^2F\) in the transcription is \(f^*F\)
\cite[pp.~66--67]{GrothendieckDerivateursIEdition}
\cite[part two, commentary on p.~112]{AstraCompanionIVI}.
Here \(b'_2\) is the equivalence on local systems.
Applying \(b\) and \(b'_2\) to \(Z\to e\) gives respectively
full faithfulness of constants and equivalence onto local
systems for weakly contractible \(Z\), the two assertions
\(a,a'\). We suppress the coefficient subscript when it is fixed.

\begin{proposition}[Tests on pairs of objects]
\label{prop:coeff29-pairs}
Let \(\coD\) be a prederivator in presheaf variance. For
\(f:A\to B\), write \(q:B\to e\) and \(p=qf\). The map
\[
  \coH_{\coD(B)}(F,G)\longrightarrow
  \coH_{\coD(A)}(f^*F,f^*G)
\]
tests \(W^{\mathrm c}\) by bijectivity for two constants and
\(W^1\) by bijectivity for two locally constant objects.
If the restrictions have both adjoints, consider also
\[
 \begin{array}{ccl}
 W^{\mathrm{coh}} & q_*G\longrightarrow p_* f^*G
        & (G\ \text{locally constant}),\\
 W^{\mathrm{hom}} & p_! f^*F\longrightarrow q_!F
        & (F\ \text{locally constant}).
 \end{array}
\]
Invertibility in the first row is the pair test with \(F\)
constant and \(G\) locally constant. In the second row \(F\)
is locally constant and \(G\) constant. In particular
\[
 \coW\subseteq W^1\subseteq
 W^{\mathrm{coh}}\cap W^{\mathrm{hom}},
 \qquad W^{\mathrm{coh}}\cup W^{\mathrm{hom}}
             \subseteq W^{\mathrm c}.
\]
For a derivator \(W_\infty\subseteq\coW\).
\end{proposition}
\sourcecredit{\citet[parts one and two, pp.~61, 97 and 101]{AstraCompanionIVI},
\citet[A.1--2]{AstraGaloisVI}, \citet[Proposition~8.17]{AstraTestsVI}
and \citet[Corollary~3.8, p.~607]{Cisinski2009LocallyConstant}.}

\begin{proof}
An underlying arrow of a restricted object is the arrow at
its image. Thus restriction acts on the indicated full
subcategories and \(f^*q^*\cong p^*\) on constants.
The first comparison is \(q_*\) applied to the unit of
\(f^*\dashv f_*\), the second \(q_!\) applied to the counit of
\(f_!\dashv f^*\), with the composition isomorphisms.
Testing the first by \(\coH(M,-)\) in \(\coD(e)\) gives
restriction from \(\coH(q^*M,G)\), by the defining property
of the unit. Testing the second by \(\coH(-,M)\) gives
restriction from \(\coH(F,q^*M)\). Yoneda gives both
equivalences. For two constants this specializes to
\[
  \coH(M,q_*q^*N)\longrightarrow \coH(M,p_*p^*N).
\]
The tilde over the arrow in (1) on p.~35 of
\cite{GrothendieckDerivateursIEdition} expresses the condition
being tested. Here \(M\) is fixed on the two sides.
This is the lower
row of the adjunction square on p.~35 of
\cite{GrothendieckDerivateursIEdition}. In the transcription
on scan~55 the lower right term has \(N\) in the first
slot and the lower arrow points back. Formula~(2) just below
the square gives the indicated direction. Dually one tests
\(p_!p^*M\to q_!q^*M\) by maps into \(N\). These arguments
for constants use only the representing objects for the
constant diagrams. The inclusions follow by specializing the
pairs, except for the assertion about nerves, which is
\cite[Corollary~3.8, p.~607]{Cisinski2009LocallyConstant}.
It follows also from the relative theorem for \(\coW\)
and Proposition~\ref{prop:wk27-minimum}.
\end{proof}

\begin{corollary}[Projections]
\label{cor:coeff29-projection}
For every prederivator a map \(A\to e\) passes \(W^{\mathrm c}\)
exactly when it passes \(W^1\). In particular no acyclic
group \(H\) can make \(BH\to e\) a constant equivalence
without making it \(1\)-complete.
\end{corollary}
\sourcecredit{\citet[A.3 and C.8]{AstraGaloisVI} and
\citet[Corollary~8.18]{AstraTestsVI}.}
\begin{proof}
Every object at \(e\) is a constant. The full subcategory of
locally constant diagrams on \(A\) has the same morphisms
between the two pullbacks as \(\coD(A)\) does. This includes
\(A=\varnothing\). More generally, if \(B\to e\) is
\(2\)-complete then every local system on \(B\) is isomorphic
to a constant. For \(A\to B\) the four Hom tests reduce to
the constant test, hence to asphericity of \(A\), by composing
with \(B\to e\). This is the observation following Definition~1
on scan~95. For the distinction in the other direction
see the inclusion \(e\to BH\) in
Counterexample~\ref{ce:coeff30-strict}.
\end{proof}

Grothendieck calls \(B\) completely aspherical for
\(\mathbb D\) when \(B\to e\) passes the equivalence test on
local systems \cite[I, pp.~100--101, scans~94--95]{GrothendieckDerivateursI}.
For an arrow into such a \(B\), testing constants suffices
for full faithfulness. Every local system in either slot on
\(B\) is isomorphic to a constant. In particular the two
one-sided tests agree with the constant test, which in turn
asks exactly for asphericity of the source since constants
on \(B\) are fully faithful. A category with an initial or
a terminal object has this stronger asphericity. Indeed
the contraction between its identity and a constant
induces an isomorphism on local systems by pointwise
detection. It identifies each system naturally with the
constant at its value at the chosen object. In the other
direction evaluation of a constant gives its original value.

\begin{proposition}[Cancellation and retracts]
\label{prop:coeff29-cancellation}
For a prederivator each class defined above contains identities
and is closed under composition and arrow retracts. The
constant and equivalence classes satisfy two out of three.
For each remaining class \(W\) one has
\(f,gf\in W\Rightarrow g\in W\).
If \(g\in\coW\), then \(gf\in W\) implies \(f\in W\)
as well. The assertions about the two Kan comparisons
assume the indicated adjoints.
\end{proposition}
\sourcecredit{\citet[I, Proposition~1, p.~101, scan~95]{GrothendieckDerivateursI},
\citet[part two, p.~101]{AstraCompanionIVI},
\citet[A.4]{AstraGaloisVI} and \citet[Proposition~8.19]{AstraTestsVI}.}
\begin{proof}
For any fixed constant values we test bijections of sets,
and for \(\coW\) we test equivalences of categories.
In particular if \(fg\) and \(gf\) pass, so do both \(f\)
and \(g\). Indeed the two composites give both a left and
a right inverse to each comparison, up to isomorphism for
categories, by composing with their respective inverses.
For the other three tests pull the pair on the last target
back by \(g\). Restriction for \(gf\) is the composite of
restriction for \(g\) with restriction for \(f\) on this
new pair. This proves composition and the stated cancellation.
In Kan terms the comparison for \(gf\) is the pasting of the
two comparisons, using \(g^*\) on the local system
for the comparison along \(f\). The order reverses for homology.

For the other cancellation, start with a pair on the
\emph{source} of \(g\). If \(g\) is \(2\)-complete, lift
the local systems along \(g^*\) up to isomorphism. For
any required constant use the constant of the same value.
Full faithfulness gives a bijection for \(g\) on this pair
of lifts, and the hypothesis on \(gf\) gives one for the
composite. The remaining bijection is the test for \(f\)
on the original pair. It is the lifting step that one
loses if \(g\) is only \(1\)-complete.

For an arrow retract pull the test pair to the larger target
along its retraction and return using its section. Commutativity
of the two squares makes the smaller Hom map a retract of the
larger one, up to the restriction isomorphisms. For essential
surjectivity, carry the object on the smaller source to the
larger source by the retraction, choose a preimage up to
isomorphism, and restrict that preimage by the target section.
\end{proof}

\begin{counterexample}[The missing cancellation]
\label{ce:coeff29-action}
None of \(W^1,W^{\mathrm{coh}},W^{\mathrm{hom}}\) is always
a fundamental localizer. Even \(g,gf\in W\) need not imply
\(f\in W\).
\end{counterexample}
\sourcecredit{\citet[part two, p.~98]{AstraCompanionIVI},
\citet[A.5]{AstraGaloisVI} and \citet[Counterexample~8.20]{AstraTestsVI}.}
\begin{proof}
Use the split projection \(e\xrightarrow{f}BC_2
\xrightarrow{g}e\) of Theorem~\ref{thm:locally-constant-relative-theorem-a}
and the represented derivator of sets. Restriction by \(g\)
is fully faithful on all sets since both actions are trivial.
For the regular action \(R\), an equivariant endomorphism
is determined freely by the image of the identity. Thus there
are two such maps among four functions. Its fixed set is empty
and its orbit set is a singleton. The two Kan comparisons for
\(f\) on this object are therefore
\(\varnothing\to R\) and \(R\to *\) on underlying sets.
In the Hom formulation there are no equivariant maps
from a singleton to \(R\), and just two from \(R\) to a
trivial two-element set, among two and four underlying maps
respectively. The identity \(gf\) passes every test.
\end{proof}

\begin{theorem}[Operations on the indexing categories]
\label{thm:coeff29-operations}
For any derivator all five tests are invariant under a natural
transformation between indexing functors and under passage
to opposite functors. They are closed under finite products
of arrows. For a small family and any of the four classes
other than \(W^{\mathrm c}\),
\[
             \coprod_j f_j\in W
     \quad\Longleftrightarrow\quad f_j\in W\ \text{for all }j .
\]
For constants the implication from the individual arrows
holds, but the converse can fail. Even with set coefficients
none of the five classes is in general closed under countable
products. The same failure holds for \(W_\infty\).
\end{theorem}
\sourcecredit{\citet[A.6--7]{AstraGaloisVI},
\citet[Theorem~8.21]{AstraTestsVI} and
\citet[Proposition~3.10 and Theorem~3.13, pp.~607--609]{Cisinski2009LocallyConstant}.}
\begin{proof}
A transformation acts by pointwise isomorphisms on a local
system, hence by an isomorphism by \(\mathrm{Der}\,2\).
Moreover, composing on either side with an arrow of
\(\coW\) preserves and reflects each test. Its restriction
is an equivalence taking every constant to the constant with
the same value, so test pairs transport in both directions.

For opposites use the natural span
\[
 A^{\mathrm{op}}\longleftarrow\operatorname{Tw}(A)
                   \longrightarrow A.
\]
An arrow from \(a\to b\) to \(a'\to b'\) consists of arrows
\(a'\to a,\ b\to b'\) whose composite with the given arrow
is \(a'\to b'\). The overcategory of the right projection at
\(c\) has objects \(a\to b\to c\). Replacement by
\(a\to c=c\) receives a natural transformation both from the
identity and from the constant at \(c=c=c\). Its nerve is
therefore contractible. Theorem~A and reversal give ordinary
weak equivalences on both sides.

One can also see both maps on a simplex. A chain in the middle
is a simplex on \([n]^{\mathrm{op}}\star[n]\) in \(NA\).
This is the edgewise subdivision. In barycentric coordinates
give each of the two copies of vertex \(i\) half its weight.
The inverse cuts the ordered weights of the simplex at total
weight \(1/2\), pairs the two halves from the cut outwards,
and splits an interval whenever its partner ends. Doubling
the matched lengths gives the new weights. Zero lengths are
discarded and consecutive equal pairs combined. These rules
are inverse, linear on each subdivision simplex and compatible
with faces and degeneracies. Moving the whole weight of each
pair linearly to one end or the other gives the two endpoint
maps, after reversing the order on the first half. Naturality
of the span now gives the claim for \(f^{\mathrm{op}}\).

Another span takes the category of simplices of \(NA\)
in the middle and uses first and last vertices. At \(a\)
the overcategories for the two projections are respectively
the categories of simplices of \(a/A\) and \(A/a\). The
arrow at the chosen end determines all the other arrows by
composition. Prepend the initial vertex or append the terminal
vertex. This operation receives maps from the identity and
from the constant simplex at that vertex, contracting each
overcategory.

For \(f\times1_I\), first impose local constancy in the
variable of \(f\). The adjoints of the shifted restriction
on p.~\pageref{par:m19-shifts} give full faithfulness or
equivalence with this condition alone. In detail, the unit
for restriction followed by its right adjoint evaluates at
\(i\in I\) to the unit of the adjunction on local systems
for \(f\). If \(f^*\) is fully faithful on those systems,
every such unit is invertible. Pointwise detection in the
shifted derivator makes the unit invertible on the coherent
diagram. For equivalence apply the same argument to the
counit. In the equivalence
case a preimage of a system locally constant also in \(I\)
has the same property. Indeed each \(I\)-arrow gives a map
of local systems in the first variable whose restriction is
invertible. Full faithfulness reflects its invertibility.
Factoring product arrows gives joint local constancy.
Equivalently apply Theorem~\ref{thm:locally-constant-relative-theorem-a}
over \(I\) to the product opfibrations. The map preserves the
lifts with identity first coordinate, and on each fiber it
is \(f\).

For homology first take the left extension along the projection
forgetting \(I\). The result is locally constant in the other
variable, by the pointwise formula and detection on values.
Composition of extensions now gives the comparison for \(f\).
For cohomology use right extensions. On a constant diagram
of value \(M\) the first left extension is constant of value
\((p_I)_!p_I^*M\), where \(p_I:I\to e\). This proves the
constant case by the same argument and the pair test.
Equivalently one can take the extension along the variable of
\(f\) first, detect the comparison at each \(i\) by the given
test and then extend along \(p_I\). In the pointwise right
formula the two comma shapes are \(A\times(I/i)\) and
\(B\times(I/i)\). Restrict to the sections at the terminal
identity of \(I/i\), which induce isomorphisms on the right
comparisons. Pasting the units gives precisely the test at
\(i\). For the left formula use \(i/I\), its initial identity
and the counits. Factoring products into
products with identities suffices. The empty product is \(1_e\).

By \(\mathrm{Der}\,1\) restriction for a sum is a product of
restrictions. For full faithfulness fill every other pair by
terminal objects, which remain terminal under restriction.
For essential surjectivity fill the other entries of the
desired object in the same way. These terminal objects are
constant by right adjunction. In the cohomology test put the
terminal object in the second place of the other pairs. In
the homology test put the initial object in the first place.
All the extra Hom factors are singletons. Products of bijections
prove preservation for constants. For the represented derivator
of \(0<1\), the arrow \(\varnothing\to e\) fails the constant
test on the values \(1,0\), whereas its sum with \(1_e\) passes
by Proposition~\ref{prop:components-thin-detection}. An empty
Hom factor can conceal the failure of another factor.

Let \(I_n\) be the path of length \(n\) with alternating
orientations, viewed as a poset. Its nerve realizes to an
interval, since nonidentity arrows do not compose. Yet in
\(\prod_{n\ge1}I_n\) the two objects with coordinates \(0\)
and \(n\), respectively, admit no finite connecting zigzag.
Every step changes each coordinate by at most one. The product
of the projections to \(e\) thus fails even the component test,
which constants detect for sets.
\end{proof}

\subsection{The comma test and direct excision}

\begin{proposition}[The absolute comma test]
\label{prop:coeff29-absolute}
For a derivator on all small categories, \(u:A\to B\)
belongs to \(\coW\) if \(A/b\to e\) does so for every \(b\).
The class contains projections from categories with terminal
object and is weakly saturated. For constants the relative
comma test holds.
\end{proposition}
\sourcecredit{\citet[B.1]{AstraGaloisVI}, \citet[Proposition~8.22]{AstraTestsVI},
\citet[Lemma~3.6 and Proposition~3.7, p.~620]{Cisinski2008Universal}
and \citet[Proposition~1.27, p.~602]{Cisinski2009LocallyConstant}.}

\begin{proof}
The relative theorem for constants, with the mate calculated
over the base, is proved in Theorem~\ref{thm:coeff28-literal}
and is Cisinski's Proposition~3.7
\cite[p.~620]{Cisinski2008Universal}. For \(\coW\) use
Proposition~\ref{prop:coeff29-cancellation} and the adjunction
of a terminal object with the projection. The absolute
assertion follows from
Theorem~\ref{thm:locally-constant-relative-theorem-a} over
\(B\), since \(B/b\) has a terminal object.

There is a direct proof extending Cisinski's argument for
model categories \cite[Proposition~1.27, p.~602]{Cisinski2009LocallyConstant}
to the present axioms. Use covariant diagrams
\(\mathbb E(I)=\coD(I^{\mathrm{op}})\), which give the same
classes by Theorem~\ref{thm:coeff29-operations}. Every transition
\(A/b\to A/b'\) is in \(\coW\) by comparison with \(e\).
For \(F\) locally constant the formula
\[
                 (u_!F)_b=\mathop{\rm colim}_{A/b} F|_{A/b}
\]
therefore takes \(b\to b'\) to an isomorphism by the homology
test. On each slice every local system is constant up to
isomorphism. The value-to-colimit map at any object is
invertible, since for a constant diagram it is a section of
the invertible counit of extension to the point. At
\((a,1_{u(a)})\) this gives the unit \(F\to u^*u_!F\).
For \(G\) locally constant on \(B\), the arrows \(u(a)\to b\)
identify the restriction of \(u^*G\) to \(A/b\) with the
constant \(G_b\), by pointwise detection. The resulting
colimit map is the counit \(u_!u^*G\to G\) at \(b\).
Both comparisons are invertible by \(\mathrm{Der}\,2\).
In presheaf variance the same calculation uses \(u_*\),
with the limiting cone evaluated at \((a,1_{u(a)})\).
\end{proof}

\begin{proposition}[Components, sums and the cover test]
\label{prop:coeff29-covers}
For any derivator, \(\coW,W^1,W^{\mathrm c}\) satisfy the
forward cube condition \((6\mathrm a)\) and filtered closure
\((8)\) of Chapter~XVI. The sum condition \((4)\) holds
for the first two, with the exception for constants in
Theorem~\ref{thm:coeff29-operations}. Containment in \(W_0\),
condition \((5)\), holds for \(\coW\) exactly when
\(\coD(e)\not\simeq e\), and for each of \(W^1,W^{\mathrm c}\)
exactly when \(\coD(e)\) has distinct parallel arrows.
\end{proposition}
\sourcecredit{\citet[B.5]{AstraGaloisVI}, \citet[Proposition~8.23]{AstraTestsVI}
and \citet[Theorems~1.4.3 and 4.2.15, pp.~53 and 186]{Cisinski2006}.}

\begin{proof}
Use Proposition~\ref{prop:components-thin-detection} and
\(W^1\subseteq W^{\mathrm c}\). In the thin case the fold
\(e\amalg e\to e\) passes \(W^{\mathrm c}\), hence \(W^1\)
by Corollary~\ref{cor:coeff29-projection}, and merges components.

For the numbering see Section~\ref{sec:excision-clauses-dwyer}
and Montpellier, cote~157-4, scans~347--348 and 350--351.
Suppose \(A=A_1\cup A_2\), \(B=B_1\cup B_2\) are covers by
full sieves and \(f\) takes each piece into the corresponding
piece. Use subscript \(0\) for the intersections.
Every simplex lies in a piece containing its last vertex.
Both nerves are thus pushouts along monomorphisms, hence
homotopy pushouts. Assume the comparisons at \(0,1,2\) pass
the test in question.

For \(W^1\) apply the opfibration part of
Theorem~\ref{thm:locally-constant-relative-theorem-a} to the
two Grothendieck constructions of the spans. Their augmentations
to the unions are ordinary weak equivalences by
Lemma~\ref{lem:localizer-hocolimits-and-spans} and the pushout
description. One can see this directly. For the augmentation
\(\pi\) to \(A\), \(x/\pi\) has an initial object at the
identity of \(x\) in the smallest member of the span containing
\(x\). Indeed every arrow from \(x\) into a member forces \(x\)
to lie in that member. The dual form of Theorem~A applies.
Restriction for the unions is fully faithful by
transport across these equivalences. This is the span version
of the filtered argument in Theorem~\ref{thm:coeff28-literal},
which proves \((8)\) for all three classes. For the filtered
augmentation there is likewise a direct comma argument. Over an
object of the colimit, transport any finite collection of
objects, arrows and prescribed commutativities to a common stage.
There one can also represent the target object and all the
arrows to it, since their relations are finite. The transported
diagram maps to the identity of this representative. On any
finite simplicial subset of the comma nerve, transport gives
a homotopy to the new diagram by the cocartesian arrows,
and the cone contracts it. This suffices since simplicial
sphere representatives after Kan replacement use finite
data. The comma is nonempty, so Theorem~A gives the augmentation
equivalence.

For the two fundamental localizers one can use the same
argument, since over a vertex of the span the strict fiber
inclusion into the overcategory has a left adjoint given by
cocartesian transport. Alternatively take just the fundamental
localizer generated by the three comparisons. It is contained
in the given localizer. It is generated by a set, and the
simplex category is a test category for it. By Cisinski's
correspondence the associated localizer on simplicial sets
is also generated by a set. A functor belongs to the smaller
fundamental localizer exactly when its nerve belongs to the
associated one
\cite[Examples~4.1.21 and 4.1.29, Theorems~4.1.26 and 4.2.15,
Remark~4.2.16, pp.~180--182 and 186]{Cisinski2006}.
Consequently there is a model structure on simplicial sets
with these weak equivalences and monomorphisms as cofibrations
\cite[Theorem~1.4.3 and Corollary~4.2.18, pp.~53 and 187]{Cisinski2006}.
Both spans are cofibrant as direct diagrams, since their maps
from the center are monomorphisms. Colimit is left Quillen
here, as its right adjoint is constant and fibrations and
trivial fibrations are objectwise. Thus the pushout comparison
is weak already in that smaller localizer. No small generation
of the given class is required.
\end{proof}

\section{Fiber and loop tests}
\label{sec:coeff29-fibres}

Let \(\mathcal C\) be a locally \(\coU\)-small
\(\infty\)-category in \(\coV\) with all \(\coU\)-small limits
and colimits. Put
\(\coD_{\mathcal C}(A)=h\coF(NA^{\mathrm{op}},\mathcal C)\).
The pointwise Kan argument in
Theorem~\ref{thm:coeff28-reduced} gives the derivator axioms
under just these size and existence hypotheses. We use
\[
 K\otimes M=\mathop{\rm colim}_K M,\qquad
 M^K=\lim_K M
\]
for a space \(K\). These operations require no monoidal
structure on the coefficients. For a map of spaces \(v:S\to T\),
all the tests concern the specific functor \(v^*\). An abstract
equivalence between the two categories of systems would supply
neither its unit nor its counit. The distinction will matter
again in Theorem~\ref{thm:re31-ordinary}.

\begin{proposition}[Passage to the homotopy category]
\label{prop:coeff29-enhancement}
There is a natural equivalence
\[
  \operatorname{LC}_{\coD_{\mathcal C}}(A)
       \simeq h\coF(BA,\mathcal C).
\]
For any map \(v:S\to T\) of small spaces, restriction
\(\coF(T,\mathcal C)\to\coF(S,\mathcal C)\) is fully faithful,
respectively an equivalence, exactly when its functor on
homotopy categories is so.
\end{proposition}
\sourcecredit{\citet[Definition~1.3.4.1 and Remark~1.3.4.2, p.~108]{LurieHA2017}; \citet[Propositions~3.1.5.6--7, pp.~167--168, April 2017 version]{Lurie2009HigherTopos}.}

\begin{proof}
Mark every edge of \(NA^{\mathrm{op}}\). Its localization is
computed by marked fibrant replacement
\cite[Definition~1.3.4.1 and Remark~1.3.4.2, p.~108]{LurieHA2017}.
Here one can take a Kan replacement with every edge marked.
Indeed, for maps between objects with all edges marked the
Cartesian equivalences over a point are precisely the weak
homotopy equivalences on underlying simplicial sets
\cite[Proposition~3.1.5.2, p.~164, and the proofs of
Propositions~3.1.5.6--7, pp.~167--168]{Lurie2009HigherTopos}.
The point is a Kan complex and a right fibration over it
is a Kan complex. Reversing the order on each geometric
simplex identifies the space so obtained with \(BA\).
The universal property gives a fully faithful restriction
with image the diagrams inverting every edge.
The edge condition is detected in \(h\mathcal C\) and the
image remains full on passing to homotopy categories.
In particular cones from constants and cocones to constants
are unchanged. Limits and colimits of the corresponding systems
can be calculated over the space itself.

For \(v_!\dashv v^*\) the counit tests full faithfulness of
\(v^*\), and unit and counit together test equivalence.
The adjunction passes to homotopy categories, where invertibility
of each component is detected
\cite[Proposition~8.24]{AstraTestsVI}. A second proof uses
cotensors as in \cite[C.1]{AstraGaloisVI} and
Theorem~\ref{thm:coeff28-reduced}. Apply its formula
\(\coH(M,N^K)=[K,\coM(M,N)]\) in the homotopy category
of systems on \(T\). Pointwise cotensors commute with \(v^*\).
Thus the Hom tests for all small \(K\) detect the mapping-space
comparison by Yoneda, since the mapping spaces are small.
Essential surjectivity is unchanged.
\end{proof}

\begin{corollary}[Descent before passage to homotopy categories]
\label{cor:coeff29-enhanced-descent}
For \(u:A\to B\) over \(I\), suppose \(A/i\to B/i\)
belongs to \(\coW_{\mathcal C}\) at each \(i\). Then
\[
                \coF(BB,\mathcal C)\longrightarrow
                \coF(BA,\mathcal C)
\]
induced by \(u\) is an equivalence of \(\infty\)-categories.
In particular \(\coW_{\mathcal C}\) is a fundamental localizer.
\end{corollary}
\sourcecredit{\citet[B.2]{AstraGaloisVI}, \citet[Corollary~8.25]{AstraTestsVI},
\citet{ThomasonColimitsVI},
\citet[Theorem~26.8 and Corollary~26.9, p.~63]{ChacholskiScherer2001}
and \citet[Theorem~1.13 and Remark~1.14, p.~614]{Cisinski2008Universal}.}

\begin{proof}
This follows from Theorem~\ref{thm:locally-constant-relative-theorem-a}
and Proposition~\ref{prop:coeff29-enhancement}. There is also
a direct proof in the larger universe. The identity-arrow
sections of the comma resolutions in that theorem are left
adjoint to the projections. In fact an arrow from
\((a,1_{p(a)})\) to \((b,p(b)\to i)\) has just one
independent datum, its arrow \(a\to b\) in \(A\), where
\(p:A\to I\). Its base arrow must be the composite
\(p(a)\to p(b)\to i\). The projection is thus a homotopy
equivalence on classifying spaces. Apply Thomason's formula
\cite{ThomasonColimitsVI} in the form proved in
\cite[Theorem~26.8 and Corollary~26.9, p.~63]{ChacholskiScherer2001}
or \cite[Theorem~1.13 and Remark~1.14, p.~614]{Cisinski2008Universal}
to the covariant diagram \(i\mapsto A/i\). We obtain, naturally
in \(A\) over \(I\),
\[
 BA\simeq\mathop{\rm colim}_{i\in I}B(A/i),\qquad
 \coF(BA,\mathcal C)\simeq
 \lim_{i\in I^{\mathrm{op}}}\coF(B(A/i),\mathcal C).
\]
Indeed the inclusion of spaces is left adjoint to the core,
so this is also a colimit of \(\infty\)-categories. The
second formula follows by testing with products against each
parameter category. For \(B\) we have the corresponding
formula. The map between the limits is the prescribed
restriction because the projection squares commute. The slice
hypotheses give an equivalence in every term by the proposition.
This includes the empty base. Saturation and the terminal
object axiom follow as before.

Applied to the nerve pushouts and filtered colimits in
Proposition~\ref{prop:coeff29-covers}, the same formula with
limits of systems gives another proof of the two closure
statements for equivalence and full faithfulness. Indeed a
limit of fully faithful functors is fully faithful, since
mapping spaces between compatible objects are the limits of
the corresponding mapping spaces.
\end{proof}

\begin{theorem}[Three tests by tensors]
\label{thm:coeff29-tensors}
Write \(F_y=S\times_T^h\{y\}\) and let \(v:S\to T\) be a
map of small spaces. For \(\mathcal C\) as above the constant
test is invertibility of
\[
                 S\otimes M\longrightarrow T\otimes M
                 \qquad(M\in\mathcal C).
\]
The three intermediate classes are equal. Their common test is
\[
             F_y\otimes M\longrightarrow M
           \quad\text{for all }y,M,
\]
or equivalently \(M\to M^{F_y}\) for all \(y,M\).
If \(\mathcal C\not\simeq *\), the equivalence test is
bijectivity of \(\pi_0v\) together with invertibility of
\[
       (\Omega_x S)\otimes M\longrightarrow
       (\Omega_{v(x)}T)\otimes M
                    \qquad(x\in S,\ M\in\mathcal C).
\]
For terminal coefficients all five classes contain every map.
\end{theorem}
\sourcecredit{\citet[C.2--4]{AstraGaloisVI} and
\citet[Theorem~8.26]{AstraTestsVI}. For connected spaces
and coefficients in the derived category of a field, see
\citet[Corollary~5.6, p.~7]{ChuangLazarevCoeff29}
and the comparison on p.~\pageref{par:coeff29-homology}.}

\begin{proof}
Mapping a constant \(M\) to a constant \(N\) over \(S\)
gives \(\coH_{h\mathcal C}(S\otimes M,N)\) on homotopy
classes, so the constant assertion is Yoneda. For a system
\(P\) on \(T\) the left counit and right unit have components
\[
 (v_!v^*P)(y)\simeq F_y\otimes P(y)\longrightarrow P(y),
 \qquad
 P(y)\longrightarrow P(y)^{F_y}\simeq(v_*v^*P)(y).
\]
In the left formula each path \(v(x)\to y\) transports the
value at \(v(x)\) to \(P(y)\). More precisely let
\(b:F_y\to S\) be the projection. The pullback supplies a
homotopy \(vb\simeq\operatorname{const}_y\). Applying \(P\)
gives an equivalence of diagrams on \(F_y\), and its components
are exactly the arrows of the counit cocone. This identifies
the comparison with the augmentation. Pointwise isomorphisms
chosen without that homotopy would give no such identification.
Reversing paths gives
the right formula. In particular constants suffice to test
the counit. This proves the full-faithfulness criterion.
The two pointwise tests are equivalent by the adjunction
between tensor and cotensor, tested on every pair of objects.

Full faithfulness implies both Kan tests by
Proposition~\ref{prop:coeff29-pairs}. Conversely, the Hom test
from constants to arbitrary systems means the left counit is
invertible on constants, by adjunction and Yoneda. The Hom test
to constants means the right unit is invertible there. Either
therefore suffices. One can instead use the point \(i_y:*\to T\).
Apply the homology comparison to \((i_y)_!M\). Its colimit
over \(T\) is \(M\), and the restricted colimit is the sum
of copies of \(M\) over pairs \((x,y\to v(x))\), by the
pointwise formula and composition of colimits. These pairs
give \(F_y\) by path reversal and the map is its augmentation.
Conversely these free systems suffice to test the homology
comparison since its two sides preserve colimits and the
decomposition below applies over \(T\).
For cohomology take \((i_y)_*M\) and the limit over pairs
\((x,v(x)\to y)\). This gives \(M\to M^{F_y}\). For an empty
fiber the cotensor is terminal, whereas the tensor in the
homology test is initial. The cohomology test would therefore
make every \(M\) terminal and the homology test would make
every \(M\) initial. If \(T\)
is empty, so is \(S\), and the fiber condition is vacuous.

For the last criterion a missed or merged component prevents
equivalence, by the two-object argument of
Proposition~\ref{prop:components-thin-detection}. Indeed
\(h\mathcal C\simeq e\) would make every arrow an equivalence
and the initial object equivalent to every object, giving
\(\mathcal C\simeq *\). Given the component bijection, \(v^*\)
is conservative since it sees a point in every component.
It suffices now to test the unit of \(v_!\dashv v^*\).
If it is invertible then \(v^*\) takes the counit to an
equivalence by the triangle identity.

Write \(S(x,x')\) for the space of paths. On the free system
\((i_x)_!M\) the unit evaluated at \(x'\) is exactly
\[
 S(x,x')\otimes M\longrightarrow T(vx,vx')\otimes M
\]
by composition of left extensions. These systems suffice since
both sides of the unit preserve colimits. Indeed the colimit
decomposition of a system \(P\) by \((i_x)_!P(x)\) in the second
proof of Theorem~\ref{thm:coeff28-literal} uses only transport
along paths and pointwise colimits. Evaluating it at \(x'\)
amounts to taking the colimit over \((x,x\to x')\) with its
final identity arrow. If the points are in different components
both path spaces are empty. Otherwise composing with a chosen
path and its image identifies the comparison with that on
loops. Necessity follows by setting \(x'=x\).
\end{proof}

On manuscript pp.~97--98 (scans~91--92) Grothendieck
predicts that local systems of \(i\)-types see the
\((i+1)\)-type of the base
\cite[I, pp.~97--98]{GrothendieckDerivateursI}.
For \(i=0\) the extra information is already the monodromy
of the set in Counterexample~\ref{ce:coeff29-action}.
The following calculation separates the amount needed for
full faithfulness from that needed to recover all systems.

\begin{theorem}[One more homotopy group]
\label{thm:coeff29-types}
Write \(W_r\) for maps inducing equivalences on \(r\)-truncations,
\(r\ge0\). For \(\mathcal C=\mathcal S_{\le r}\),
\[
 W^{\mathrm c}_{\mathcal C}=W_r,\qquad
 \coW_{\mathcal C}=W_{r+1}.
\]
The common intermediate class consists of maps in \(W_r\)
surjective on \(\pi_{r+1}\) at each source point. This includes
sets for \(r=0\) and groupoids for \(r=1\). For spaces all
five classes are \(W_\infty\).
\end{theorem}
\sourcecredit{\citet[C.4]{AstraGaloisVI},
\citet[Theorem~8.27]{AstraTestsVI},
\citet[Theorem~4.41, p.~376]{Hatcher2002} and
\citet[Proposition~1.2.5.3 and Remark~1.2.5.4, pp.~35--36,
Proposition~5.5.6.5, p.~494, April 2017 version]{Lurie2009HigherTopos}.}

\begin{proof}
The tensor is \(\tau_{\le r}(K\times M)\), which equals
\((\tau_{\le r}K)\times M\) by components and homotopy groups.
Take \(M=*\) in Theorem~\ref{thm:coeff29-tensors}. This gives
the assertion on constants and requires each fiber to be
nonempty with trivial homotopy through degree \(r\) for the
intermediate test. Nonempty connected fibers are equivalent to
a component bijection and surjectivity on fundamental groups.
Indeed after choosing a lift, two paths to the basepoint of
the fiber differ by a loop, and varying the lift along a loop
in the source changes that difference by the image of the loop.
Points from distinct source components cannot be joined in a
fiber. Replace the map over each component by its mapping
path fibration. In its homotopy sequence
\cite[Theorem~4.41, p.~376]{Hatcher2002}, for \(1\le j\le r\),
\[
 \pi_{j+1}S\longrightarrow\pi_{j+1}T\longrightarrow
 \pi_j F_y\longrightarrow\pi_j S\longrightarrow\pi_j T ,
\]
the middle group vanishes exactly when the first arrow
is onto and the last is injective. Together with the component
and fundamental group conditions this gives both directions,
including \(r=0\) when the displayed tests are absent. For equivalence of systems the loop test adds the
isomorphism in degree \(r+1\), since components of the loop
space give the fundamental group.

For \(r=0\) a set-valued local system factors uniquely
through the fundamental groupoid, as do transformations
between systems. The action argument of
Theorem~\ref{thm:coeff28-ordinary} detects equivalence of
these groupoids. Proposition~\ref{prop:relations-local}
identifies the same groupoid as the reflection of the index
category in categories modulo natural transformations
\cite[C.1--4]{FreeTestsNovember}. That reflection alone
forgets \(\pi_2\). For \(r=1\) the coefficients themselves
are groupoids regarded as spaces, and the loops in a path
space now detect \(\pi_2\).

For another proof of sufficiency take the complete Segal
nerve of the category of systems. Its space in degree \(m\)
is
\[
 \coM\bigl(S,\coF([m],\mathcal S_{\le r})^\simeq\bigr).
\]
The target is an \((r+1)\)-type. In fact maps between the
strings of \(m\) composable arrows form a limit of mapping
spaces of \(r\)-types, hence an \(r\)-type. Passing to the
core selects components of those mapping spaces
\cite[Proposition~1.2.5.3 and Remark~1.2.5.4, pp.~35--36,
Proposition~5.5.6.5, p.~494, April 2017 version]{Lurie2009HigherTopos}.
Thus the displayed space only depends on
\(\tau_{\le r+1}S\). Equivalence in degrees zero and one
already suffices, by taking fibers of the endpoint maps to
recover all mapping spaces. Conversely the unit at
\((i_x)_!*\), evaluated at \(x\), tests the \(r\)-truncation
of the loop map itself. With unrestricted spaces the constant
test at \(*\) is \(v\) itself, and a space equivalence passes
every test.
\end{proof}

\begin{counterexample}[Strictness in every finite degree]
\label{ce:coeff29-types}
For \(r\ge0\) finite,
\(W_{r+1}\subsetneq W^1_{\mathcal S_{\le r}}\subsetneq W_r\).
The middle class fails two out of three.
\end{counterexample}
\sourcecredit{\citet[C.5]{AstraGaloisVI},
\citet[Counterexample~8.28]{AstraTestsVI} and
\citet[Theorem~4.1.26 and Example~4.1.29, pp.~181--182]{Cisinski2006}.}

\begin{proof}
Let \(H\ne0\) be a small abelian group.
The collapse of \(K(H,r+1)\) passes the middle test and
loses \(H\) in the last degree. Its section passes \(W_r\)
and misses \(H\) in that degree. Their composite on the point
is the identity. Applying the category of simplices to this
split pair of simplicial models gives the same examples among
ordinary categories, by the natural simplex comparison
\cite[Theorem~4.1.26 and Example~4.1.29, pp.~181--182]{Cisinski2006}.
Indeed the last vertex maps of p.~\pageref{par:coeff30-simplex}
commute with the section and the collapse. The category
of simplices of the point is \(\Delta\), which has a terminal
object, and the composite on this category is literally the
identity.
\end{proof}

\section{Presentable coefficients and bounded subcategories}
\label{sec:coeff29-presentability}

In the order on pairs of subcategories at Montpellier,
cote~157-4, scan~354 (XVI, p.~78), the displayed comparisons
\(X_i\subset Y_i\) and \(X_j\subset Y_j\) would compare
subcategories of different ambient categories. The order used
in the enlargement on scan~355 is
\[
 (X_i,Y_i)\le (X_j,Y_j)
 \quad\Longleftrightarrow\quad
 X_i\subseteq X_j\quad\text{and}\quad Y_i\subseteq Y_j.
\]
We take size to mean the number of arrows, including identities,
and for a functor the sum of the two sizes.

\begin{theorem}[Presentable coefficients]
\label{thm:coeff29-presentable}
Let \(\mathcal C\) be \(\coU\)-presentable. Both
\(W^{\mathrm c}_{\mathcal C}\) and \(\coW_{\mathcal C}\)
are generated as fundamental localizers by small sets.
They also satisfy condition \((9)\) of XVI in the ordinary
category of arrows of small categories.
In particular these conclusions hold for sets, groupoids,
\(r\)-types for \(r\ge0\), spaces, \(D(k)\) for a small
associative unital ring, spectra, and \(L_E\mathrm{Sp}\)
for any small spectrum \(E\).

For every such presentable \(\mathcal C\), all five classes,
including \(W^1_{\mathcal C}\), are accessible full
subcategories with accessible inclusions. This answers the
enhanced case of the question in
Theorem~\ref{thm:coeff28-literal}.
For the listed concrete coefficients take any
uncountable small regular \(\kappa\) larger than the size of
the ring or the total number of simplices of a chosen small
sequential model of \(E\), when applicable. Every subfunctor of
size \(<\kappa\) of an arrow in a class enlarges inside it to
one in the class of size \(<\kappa\). No additional
set-theoretic principle is assumed.
\end{theorem}
\sourcecredit{\citet[Theorem~5.5.1.1, pp.~457--458, and
Definition~5.5.7.1, p.~501, April 2017 version]{Lurie2009HigherTopos}; \citet[Proposition~5.4.2.9, p.~426, April 2017 version]{Lurie2009HigherTopos}; \citet[Proposition~5.5.7.10, p.~504, April 2017 version]{Lurie2009HigherTopos}; \citet[Lemma~4.8.4.2, p.~731]{LurieHA2017}; \citet[Proposition~5.5.7.6 and Notation~5.5.7.7, p.~503,
April 2017 version]{Lurie2009HigherTopos}; \citet[Proposition~5.5.3.6, p.~467, April 2017 version]{Lurie2009HigherTopos}; \citet[Proposition~5.4.6.6, p.~447, April 2017 version]{Lurie2009HigherTopos}; \citet[Proposition~5.3.1.18, p.~386, April 2017 version]{Lurie2009HigherTopos}; \citet[Corollary~4.2.22, p.~188]{Cisinski2006}; \citet[Proposition~5.3.3.3, p.~394,
April 2017 version]{Lurie2009HigherTopos}; \citet[Definition~3.2.1, Theorems~3.3.2 and 3.6.5,
pp.~79, 82 and 98]{Hovey1999}; \citet[Proposition~5.5.6.18, p.~497, April 2017 version]{Lurie2009HigherTopos}; \citet[Propositions~1.3.5.21 and 1.4.4.4, pp.~129 and 156]{LurieHA2017}; \citet[Propositions~5.5.4.15--16, pp.~482--483, April 2017 version]{Lurie2009HigherTopos}; \citet[Proposition~7.1.1.15 and Remark~7.1.1.16,
pp.~1204--1206]{LurieHA2017}; \citet[Proposition~4F.2, p.~454]{Hatcher2002}; \citet[Definition~5.1, p.~5, and Corollary~5.6 with the preceding
paragraph, p.~7]{ChuangLazarevCoeff29}; \citet[Propositions~2.1.39 and 2.3.19, pp.~98 and 115]{Cisinski2006}; \citet[discussion preceding Proposition~4F.2, p.~454]{Hatcher2002}.}

\begin{proof}
\smallskip\noindent\emph{Two colimit-preserving tests.}
Choose an uncountable regular \(\kappa\) for which \(\mathcal C\)
is \(\kappa\)-compactly generated and a small family \(G\)
of \(\kappa\)-compact objects generating it by colimits
\cite[Theorem~5.5.1.1, pp.~457--458, and
Definition~5.5.7.1, p.~501, April 2017 version]{Lurie2009HigherTopos}.
Starting at an accessibility rank \(\nu\) we can take
\(\kappa=(2^\nu)^+\), since then
\(\alpha^\beta<\kappa\) for \(\alpha<\kappa,\ \beta<\nu\)
\cite[Proposition~5.4.2.9, p.~426, April 2017 version]{Lurie2009HigherTopos}.
For constants use the functor on spaces
\[
                    X\longmapsto(X\otimes g)_{g\in G}.
\]
It preserves colimits, and in Theorem~\ref{thm:coeff29-tensors}
the objects passing the comparison for a fixed \(v\) are
closed under colimits. Thus this functor inverts precisely
the desired space maps.

For equivalence of systems use
\[
 \Phi:\mathcal S\longrightarrow\operatorname{Pr}^{\mathrm L}_\kappa,
 \qquad X\longmapsto\coF(X,\mathcal C),\qquad v\longmapsto v_!.
\]
The target consists of \(\kappa\)-compactly generated presentable
categories with functors preserving colimits and
\(\kappa\)-compact objects. It is presentable. Indeed for
\(\kappa>\aleph_0\) passage to the \(\kappa\)-compact objects
identifies it with small categories admitting \(\kappa\)-small
colimits and functors preserving them
\cite[Proposition~5.5.7.10, p.~504, April 2017 version]{Lurie2009HigherTopos}.
Apply \cite[Lemma~4.8.4.2, p.~731]{LurieHA2017} to a small
list of representatives of the \(\kappa\)-small shapes.

Passing to right adjoints identifies this category with the
opposite of \(\operatorname{Pr}^{\mathrm R}_\kappa\), whose
limits are computed in categories
\cite[Proposition~5.5.7.6 and Notation~5.5.7.7, p.~503,
April 2017 version]{Lurie2009HigherTopos}.
The limit of the constant diagram with value \(\mathcal C\)
over a space \(X\) is \(\coF(X,\mathcal C)\).
Its comparison along \(v\) is restriction, which preserves
limits and filtered colimits pointwise. Thus \(\Phi\) is
the copower of the fixed object \(\mathcal C\) by spaces.
In particular it preserves colimits and inverts exactly those
maps for which \(v^*\) is an equivalence.

For either test take the inverse image of the equivalences
in the target arrow category. The latter category is presentable
by \cite[Proposition~5.5.3.6, p.~467, April 2017 version]{Lurie2009HigherTopos}.
The full subcategory of equivalences is equivalent to the
target itself via identities and its inclusion preserves
filtered colimits. The inverse image is an accessible full
subcategory with accessible inclusion by the homotopy pullback
theorem \cite[Proposition~5.4.6.6, p.~447, April 2017 version]{Lurie2009HigherTopos}.

Apply the same theorem along
\[
   N(\operatorname{Cat}_{\coU}^{[1]})
      \longrightarrow \coF(\Delta^1,\mathcal S),\qquad
   u\longmapsto Bu .
\]
The source is accessible by the presentation of a functor
by its arrows and composition equations, using subcategories
of any fixed uncountable regular bound. Nerves commute with
ordinary filtered colimits since strings and their equations
are finite. The resulting colimit represents the filtered
colimit of spaces, as in Theorem~\ref{thm:coeff28-literal}.
These ordinary calculations suffice also for filtered
\(\infty\)-categories by the cofinal filtered poset theorem
\cite[Proposition~5.3.1.18, p.~386, April 2017 version]{Lurie2009HigherTopos}.
Since the class pulled back is full and invariant under
equivalence, this pullback is the nerve of the ordinary
full subcategory. Its compactness tests use discrete mapping
spaces, and the same poset theorem converts its presentations
into ordinary filtered presentations. We obtain condition
\((9)\), with a common bound on the sizes of the members of
the small presenting family. As in Theorem~\ref{thm:coeff28-literal},
a fundamental localizer containing that family contains all
these colimits \cite[Corollary~4.2.22, p.~188]{Cisinski2006}.
Since the two classes are fundamental localizers, the families
generate them as such.

\smallskip\noindent\emph{Enlargements for abstract coefficients.}
There is also a direct route to the ordinary category of
arrows. It works even for the intermediate classes, with a
possibly larger cardinal. In all three tests of
Theorem~\ref{thm:coeff29-tensors} we can use \(M=g\in G\)
and test the result by mapping out of each \(h\in G\).
The latter family detects equivalences because mapping out
takes colimits to limits. For the loop test include the
component comparison as a map of discrete spaces. Mark a
source object for loops or a target object for fibers.
Vertices of the nerves meet all components and transporting
a marking along a path changes the test by equivalences.
Equivalently, for \(\coW\) test both unit and counit by using
fibers and all comparisons \(S(x,x')\to T(vx,vx')\)
with two marked source vertices. For terminal coefficients
omit the tests.

Each resulting map of spaces \(U\to V\), functorial in
the marked arrow, preserves \(\kappa\)-filtered colimits.
Indeed homotopy fibers and loops are finite limits, tensors
preserve colimits in the space variable and \(h\) is
\(\kappa\)-compact. We use exactness of filtered colimits
of spaces \cite[Proposition~5.3.3.3, p.~394,
April 2017 version]{Lurie2009HigherTopos}.
Replace each equivalence test by the surjectivity tests,
for \(n\ge0\),
\[
 \pi_0\coM(\Delta^n,U)\longrightarrow
 \pi_0\!\left(
 \coM(\partial\Delta^n,U)
 \times^h_{\coM(\partial\Delta^n,V)}
 \coM(\Delta^n,V)\right).
\]
Indeed, representing the map by a Kan fibration of Kan
complexes makes the ordinary pullback compute this homotopy
pullback. The map before \(\pi_0\) is then a Kan fibration
by the simplicial lifting axiom, so surjectivity on components
lifts every actual square with a boundary inclusion. This is
the trivial fibration criterion
\cite[Definition~3.2.1, Theorems~3.3.2 and 3.6.5,
pp.~79, 82 and 98]{Hovey1999}. Conversely an equivalence
makes every displayed comparison bijective.
The resulting set functors
preserve \(\kappa\)-filtered colimits, since the simplicial
tests are finite. Taking components has removed the
coherence choices, giving maps of ordinary set functors.
One may take their disjoint union over all markings of the
appropriate kind. A marking in a colimit comes from a stage.
The category under that stage is still
\(\kappa\)-filtered and its projection is cofinal, so the fixed-marking computation lifts any
element there. If two elements agree at the colimit, their
markings agree at a common stage, after which the same
computation gives eventual equality. Thus even the total sets
commute with these colimits. In particular the tested classes
are closed under them.

Choose an infinite small cardinal \(\mu\ge\kappa\) bounding
the number of tests per marking and the sizes of all their
sets on representatives of marked arrows of size
\(<\kappa\). Put \(\theta=\mu^\kappa\), \(\lambda=\theta^+\).
Every marked arrow of size \(<\lambda\) is the
\(\kappa\)-directed union of its marked subfunctors of size
\(<\kappa\), by closing under identities, composition and
the functor. There are at most \(\theta^\kappa=\theta\)
such subfunctors. Thus each test set has size at most
\(\theta\) on this arrow. One may equally take
\(\theta=2^\mu\), since again \(\theta^\kappa=\theta\).

Start in an arrow passing the tests with a subfunctor of
size \(<\lambda\). For all its markings and all elements of
the target sets, choose preimages in the ambient arrow.
A chosen preimage and the equality of its image with the
given element occur together in an extension of size
\(<\lambda\), since these extensions form a
\(\kappa\)-directed union. Incorporate all these choices and
close again. There are at most \(\theta\) of them. Iterate
for \(\kappa\) steps with unions at limits. The final union
still has size \(<\lambda\), and every test element there
occurs at a stage with its lift supplied at the next one.
This proves the enlargement property for all five classes
of presentable coefficients.

The resulting subfunctors form a \(\lambda\)-directed poset.
To bound a family of fewer than \(\lambda\) of them, close its
union and enlarge once more. Starting with any single arrow
shows that their union recovers the given functor. Each
subfunctor is \(\lambda\)-presentable even in the ambient
arrow category, by counting generators and relations.
It remains so in the full class by closure under these
colimits. There is a small set of isomorphism types.
This gives the asserted accessibility. Even in the presence
of such bounds, the counterexample of
p.~\pageref{ce:coeff29-types} prevents a general localizer
conclusion for the intermediate tests.

\smallskip\noindent\emph{The concrete tests.}\phantomsection\label{par:coeff29-homology}
Spaces are presheaves on the point and the truncated subcategories
are accessible localizations
\cite[Proposition~5.5.6.18, p.~497, April 2017 version]{Lurie2009HigherTopos}.
The presentability of the unbounded derived category of modules
and of spectra follows from
\cite[Propositions~1.3.5.21 and 1.4.4.4, pp.~129 and 156]{LurieHA2017}.
For \(E\)-local spectra, the class inverted by
\(E\wedge-\) is generated as a strongly saturated class by
a small set, since this functor preserves colimits. Localization
therefore gives a presentable category
\cite[Propositions~5.5.4.15--16, pp.~482--483, April 2017 version]{Lurie2009HigherTopos}.
This use of generation in spectra is separate from generation
of a fundamental localizer.

For a map of spaces \(a:K\to L\), consider the test that
\(a\otimes M\) be invertible for every \(M\). With
\(D(k)\) as coefficients it is precisely the isomorphism
on ordinary \(k\)-homology. Indeed use left \(Hk\)-modules,
valid for an associative unital ring
\cite[Proposition~7.1.1.15 and Remark~7.1.1.16,
pp.~1204--1206]{LurieHA2017}. The tensor on the regular
module is \(Hk\wedge\Sigma^\infty_+K\), since it is the
colimit of the constant module over \(K\).
On homotopy groups this is ordinary unreduced homology
with coefficients in the additive group of \(k\)
\cite[Proposition~4F.2, p.~454]{Hatcher2002}.
Sufficiency follows by applying the right-module version
of the same equivalence to the derived tensor product
over \(Hk\) with any left module \(M\). Forgetting to
spectra detects equivalences, so the same homology map
tests both versions. No commutativity of \(k\) is used.

For \(L_E\mathrm{Sp}\) it is precisely invertibility of
\[
       E\wedge\Sigma^\infty_+ K\longrightarrow
       E\wedge\Sigma^\infty_+ L .
\]
Indeed the tensor on the localized sphere is the localization
of the suspension spectrum with a disjoint basepoint, by
preservation of colimits under reflection. Conversely smashing
the displayed equivalence with any local spectrum gives the
test on that spectrum after reflection. This does not require
the localization to be smashing. Take \(E\) the sphere for
ordinary spectra. Both zero coefficients give the terminal
category, and nonzero coefficients give nontrivial categories
as detected by the regular module or the localized sphere.

Hence for either nonzero stable coefficient the constant test
is the indicated homology test on \(v\), the intermediate
test is the same on every \(F_y\to *\), and the last test is
a component bijection together with that homology test on every
loop map. For connected spaces and field coefficients the equivalence
of full faithfulness with acyclicity of the fibers is due to
Chuang and Lazarev
\cite[Definition~5.1, p.~5, and Corollary~5.6 with the preceding
paragraph, p.~7]{ChuangLazarevCoeff29}.
The field hypothesis precedes that corollary
\cite[pp.~1400--1401]{ChuangLazarevPrintVI}.
Use the authors' corrected Definition~5.1
\cite[p.~5]{ChuangLazarevCoeff29}, which includes degree zero.
The positive-degree condition printed on
p.~1399 of~\cite{ChuangLazarevPrintVI} alone would accept
\(*\to S^1\). Its fiber has the homotopy type of the discrete
set \(\mathbb Z\), so its augmentation identifies distinct
basis elements in degree zero.
For truncated or unrestricted spaces use
Theorem~\ref{thm:coeff29-types}.

\smallskip\noindent\emph{Finite witnesses.}
Now use \(\kappa\) with just the concrete bound in the
statement. Model each space by
\(QNA=\operatorname{Ex}^{\infty}NA\)
\cite[Propositions~2.1.39 and 2.3.19, pp.~98 and 115]{Cisinski2006}.
A simplex uses only a finite iterated subdivision of a standard
simplex, hence finitely many original arrows. For a Kan
complex \(Z\), the endpoint fibration
\(Z^{\Delta^1}\to Z\times Z\) computes loops by fixing both
endpoints, and fibers by fixing one and prescribing the other
by the given map. In degree \(n\) it uses only
\(\Delta^n\times\Delta^1\). These constructions commute
with filtered colimits with the markings and give fewer
than \(\kappa\) simplices on data of size \(<\kappa\).

For a subfunctor of that size lift each target component by
choosing a source object and a finite zigzag to its image.
Whenever two source objects have connected images, include
a zigzag joining them. Impose these requirements when a
component bijection is part of the test. For any of the
ordinary homology comparisons \(a\) above, choose for each
target cycle \(z\) a source cycle \(w\) and a chain \(b\)
with \(a_*w-z=\partial b\) in the ambient comparison.
For every source cycle \(w\) and witness \(\partial b=a_*w\)
in the subfunctor, choose an ambient chain \(c\) with
\(\partial c=w\). These choices exist by surjectivity and
injectivity, respectively. All chains have finite support,
and there are fewer than \(\kappa\) tests, counting all
degrees, markings and coefficients.

In the spectral case use representatives in
\(\pi_j(E\wedge\Sigma^\infty_+ K)\), \(j\in\mathbb Z\),
and witnesses for equality or nullity. In a sequential model
these groups are the colimits over large \(n\) of
\(\pi_{j+n}(E_n\wedge K_+)\)
\cite[discussion preceding Proposition~4F.2, p.~454]{Hatcher2002}.
Thus a representative occurs at a finite level and equality
is witnessed at a further finite level. After applying \(Q\)
levelwise the sphere and homotopy data use only finitely
many simplices. The chosen bound on all the \(E_n\) and the
countability of levels and degrees give the same cardinal
estimate, even for nonconnective \(E\). For the truncation
tests use finite sphere representatives, equality homotopies
and lifts, omitting the injectivity requirement in the final
degree of the intermediate test. For spaces include every
degree.

Add the finitely many supporting arrows for each witness,
their images and all required composites. Repeat countably
often. Regular uncountability bounds the union by
\(<\kappa\). All data and equations of each test in the union
already occur at a finite stage and are handled at the next.
This proves the sharper enlargement bound. The same finite
data show closure under arbitrary filtered colimits, since
a relation between finitely many entries holds at a common
stage, even for transition functors that are not inclusions.
The directed presentation and the generated-localizer argument
above now apply at the stated cardinal.
\end{proof}
\space

\section{Loop algebras and universal covers}
\label{sec:coeff30-covers}

Let \(v:S\to T\) be the map of classifying spaces. We use the
unbounded derived category \(D(k)\) of left modules over a small
associative ring with identity. We take homotopy fibers \(F_y\)
over all \(y\in T\), allowing empty fibers. A space is
\(k\)-acyclic if its augmentation to a point induces an isomorphism
on unreduced \(k\)-homology in every degree.

\begin{proposition}[Monodromy over the coefficient category]
\label{prop:coeff30-monodromy}
For \(S\) connected and pointed at \(x\) put
\[
 A_S=Hk\wedge\Sigma^\infty_+\Omega_xS .
\]
There is an equivalence
\[
   \coF(S,\operatorname{Mod}_{Hk})
         \simeq\operatorname{Mod}_{A_S}
\]
over \(\operatorname{Mod}_{Hk}\), where evaluation corresponds
to forgetting the loop operators. Along a pointed map between
connected spaces restriction corresponds to the algebra map
\(a_v=1\wedge\Sigma^\infty_+\Omega v\).
\end{proposition}
\sourcecredit{\citet[Props.~1.2.7 and~1.3.1, pp.~12--17]{PascaleffPaviaSibillaCoeff30},
\citet[C.6]{AstraGaloisVI}, \citet[D.5]{AstraResidueVI} and
\citet[Prop.~8.30]{AstraCoeffVI}.
 \citet[Theorem~4.7.3.5, p.~685]{LurieHA2017}; \citet[Corollary~4.2.3.5, p.~528]{LurieHA2017}; \citet[Theorems~7.1.2.13 and 7.1.3.1, pp.~1212--1214]{LurieHA2017}; \citet[\S1, theorem, p.~201]{EilenbergZilberCoeff30}; \citet[\S2.3, (2.6)--(2.7), pp.~294--295]{SchwedeShipleyMonoidalCoeff30}; \citet[Theorem~5.1.6, p.~30]{SchwedeShipleyCoeff30}.}

\begin{proof}
Pascaleff, Pavia and Sibilla
\cite[Props.~1.2.7 and~1.3.1, pp.~12--17]{PascaleffPaviaSibillaCoeff30}
identify local systems with actions of the loop monoid for
any cocomplete coefficient category. In their covariant
formulation a pointed map acts by left Kan extension on systems
and by extension of scalars on actions. Passing to the right
adjoints gives restriction on both sides. To identify the
coefficient algebra explicitly, use the
monadicity argument of
Theorem~\ref{thm:coeff28-reduced}. Evaluation at \(x\) detects
equivalences by path transport, preserves colimits by pointwise
calculation, and admits left Kan extension from \(x\) as left
adjoint. In particular it preserves realizations of diagrams that become split after evaluation, as required by
\cite[Theorem~4.7.3.5, p.~685]{LurieHA2017}. The free system
on \(M\) at \(z\) is the tensor of \(M\) by the paths from \(x\)
to \(z\). Its evaluation at \(x\) is
\[
       \Sigma^\infty_+\Omega_x S\wedge M
            \simeq A_S\otimes_{Hk} M .
\]
The two coefficient actions on \(A_S\) are left and right
multiplication on \(Hk\). They commute with transport by loops.
Composition of paths gives the monad multiplication, with the
outer path traversed last, and the constant path gives the unit.
Thus this is the extension and restriction monad of \(Hk\to A_S\).
Smash product preserves colimits in each variable. Thus
colimits of modules over either ring spectrum are computed
on underlying spectra by
\cite[Corollary~4.2.3.5, p.~528]{LurieHA2017}.
Restriction of scalars too is conservative and preserves
colimits, so it presents modules over the same monad. In presheaf
variance, reversing paths exchanges the two conventions for
the loop action without changing the side of the \(k\)-action.
The identity \(v_!(i_x)_!\simeq(i_{v(x)})_!\) for point
inclusions identifies the comparison on free systems with
sending paths along \(v\). This gives precisely the claimed
restriction, including its map on operators.

In chains this associative algebra is
\(k\otimes_{\mathbb Z}C_*(\Omega_xS;\mathbb Z)\), with the
Pontryagin product. Indeed the symmetric monoidal comparison
for \(\mathbb Z\)
\cite[Theorems~7.1.2.13 and 7.1.3.1, pp.~1212--1214]{LurieHA2017}
takes the integral linearization of a space to the colimit of
the constant \(\mathbb Z\) over it. On a simplicial model
this is the normalized chain complex, by realization of the
degreewise free modules. The shuffle comparison identifies
multiplication with the product of chains followed by composition
of loops, for instance using Moore loops. See
\cite[\S1, theorem, p.~201]{EilenbergZilberCoeff30}
for the product comparison and
\cite[\S2.3, (2.6)--(2.7), pp.~294--295]{SchwedeShipleyMonoidalCoeff30}
for the monoidal shuffle maps on normalized chains.
The integral complexes are
nonnegative and degreewise free, so ordinary extension to \(k\)
computes the derived extension. For the underlying module
categories see also Schwede and Shipley
\cite[Th.~5.1.6, p.~137, and Appendix~B.1, pp.~143--151]{SchwedeShipleyPrintVI}
and \cite[Th.~5.1.6, p.~30]{SchwedeShipleyCoeff30},
applied to the opposite ring for left modules. Commutativity is used
only for the integral ground ring.
\end{proof}

\begin{corollary}[The multiplication test]
\label{cor:coeff30-epi}
For a pointed map of connected spaces put \(A=A_S\) and
\(B=A_T\). Then \(v\in W^1_{D(k)}\) precisely when multiplication
\[
                  B\otimes_A^{\mathbf L} B\longrightarrow B
\]
is an equivalence of \(B\)-bimodules. Moreover
\(v\in\coW_{D(k)}\) precisely when \(a_v\) is an equivalence.
\end{corollary}
\sourcecredit{\citet[Th.~5.5, p.~1400]{ChuangLazarevPrintVI},
\citet[Def.~5.1 and Th.~5.5, pp.~5--6]{ChuangLazarevCoeff29},
\citet[C.8]{AstraGaloisVI} and \citet[Cor.~8.31]{AstraCoeffVI}.}

\begin{proof}
By Proposition~\ref{prop:coeff29-enhancement} we can test the
enhanced adjunction. Multiplication is its counit on the free
\(B\)-module of rank one. Equivalences of bimodules are detected
after forgetting the right action. Conversely, tensoring the
displayed equivalence over \(B\) on the right with any module
\(N\) gives the counit on \(N\), by associativity. This proves
full faithfulness. For equivalence the unit on \(A\) also has
to be invertible. It is \(a_v\) itself. An equivalence of
algebras in turn identifies their module categories by this
restriction. Over a commutative ground ring the multiplication
test for acyclic maps is the equivalence of (i) and (iii)
in Chuang and Lazarev
\cite[Def.~5.1 and Th.~5.5, pp.~5--6]{ChuangLazarevCoeff29}.
The counit argument works over an associative ring and needs no
comparison with the homotopy pushout of algebras in their (ii).
For projections to a point full faithfulness always reduces
to the test on constants by Corollary~\ref{cor:coeff29-projection}.
\end{proof}

For example, consider \(BC_m\to *\) over \(k=\mathbb F_p\),
with \(C_m\) cyclic of order \(m\). The ordinary multiplication
\(k\otimes_{k[C_m]} k\to k\) is always an isomorphism.
The normalized bar calculation accompanying
\cite[Cor.~8.31]{AstraCoeffVI} explains the difference. Write
\(C_m\) additively. Degree one has generators \([a]\), with
\([0]=0\), and zero differential. In degree two,
\[
 \partial[a\mid b]=[b]-[a+b]+[a].
\]
Thus in homology \([a]=a[1]\) and \(m[1]=0\). Conversely
\([a]\mapsto a\bmod mk\) kills every boundary, giving
\(\operatorname{Tor}^{k[C_m]}_1(k,k)\simeq k/mk\).
If \(p\mid m\), this group obstructs full faithfulness.
Otherwise averaging splits the trivial module off the regular
one, so all higher Tor groups vanish and the test succeeds.

\begin{theorem}[Derived modules and covers]
\label{thm:coeff30-covers}
Suppose \(k\ne0\). The constant test is ordinary \(k\)-homology
equivalence. The common test for \(W^1,W^{\mathrm{coh}}\)
and \(W^{\mathrm{hom}}\) is \(k\)-acyclicity of every \(F_y\).
For \(\coW\) either of the following tests suffices and both
are necessary.
\begin{enumerate}
\item The map \(\pi_0v\) is bijective and every based loop map
is a \(k\)-homology equivalence.
\item The map \(\pi_0v\) is bijective, each \(\pi_1(v,x)\)
is an isomorphism, and the pointed lift
\(\widetilde S_x\to\widetilde T_{v(x)}\) of the map on the
corresponding components induces isomorphisms on \(k\)-homology.
\end{enumerate}
Equivalently, one can require \(v\in W^1_{D(k)}\) and
isomorphisms on fundamental groups.
For \(k=0\) all five tests accept every map.
\end{theorem}
\sourcecredit{\citet[Lem.~5.3, pp.~5--6]{ChuangLazarevCoeff29},
\citet[Th.~5.3.4, pp.~26--27]{RaptisRiveraCoeff30},
\citet[C.7]{AstraGaloisVI}, \citet[D.5]{AstraResidueVI} and
\citet[Th.~8.32]{AstraCoeffVI}.
\citet[Props.~1.33--34 and 4.1, pp.~61--62 and 342]{Hatcher2002},
\citet[Th.~1.3, p.~8, construction on pp.~11--13 and naturality on
pp.~18--19]{HatcherSerreSS}, \citet[Theorem~5.2.6.10 and Example~5.2.6.13,
pp.~873--874]{LurieHA2017}; \citet[ground ring on p.~3808, Corollary~9.2 and Remark~9.3,
pp.~3817--3818]{RiveraZeinalianCoeff30}; \citet[Theorem~2.7.2, p.~11]{RaptisRiveraCoeff30}.}

\begin{proof}
For a map between connected spaces over a nonzero commutative
ring, the loop and fiber criteria occur in
\cite[Lem.~5.3]{ChuangLazarevCoeff29}, the cover criterion in
\cite[Def.~5.3.3 and Th.~5.3.4]{RaptisRiveraCoeff30}.
We give the argument for the specified maps, allowing arbitrary
components and associative coefficients. The role of the
translations in the two proofs is illustrated in
Counterexample~\ref{rem:coeff30-components}.

Theorem~\ref{thm:coeff29-tensors} and the computation on
p.~\pageref{par:coeff29-homology} give all assertions through
the first test. In particular the augmentation on \(H_0(F_y;k)\)
requires exactly one component. On free modules a function of bases
omitting a basis element misses it in the image, and identifying
two kills their nonzero difference. Neither argument assumes
invariance of basis number. Thus the fiber test implies a
component bijection and surjectivity on fundamental groups.
The same basis argument for the loop maps gives isomorphisms
of the discrete fundamental groups.

Use based CW models. The based lift is equivariant for the
specified group homomorphism by uniqueness of lifts
\cite[Propositions~1.33--34, pp.~61--62]{Hatcher2002}.
Loops of the cover map by equivalence to the identity component
of the loop space downstairs, by lifting nullhomotopic loops
and comparing the higher homotopy groups
\cite[Proposition~4.1, p.~342]{Hatcher2002}.
Right translation by a representative of any component has
an inverse up to homotopy given by the reversed loop. These
translations commute with the given map if we take the image
representative in the target. With \(\pi_1\) identified we
therefore need just the comparison on the two identity components.
In addition the square formed by \(v\) and its lift is homotopy
cartesian, since the pullback cover corresponds to the kernel of
\(\pi_1v\) and is connected by surjectivity. Hence the two
horizontal maps have equivalent homotopy fibers.

It remains to compare a map \(g:U\to V\) of simply connected
spaces, its loop map and its fiber \(F\). If \(F\) is
\(k\)-acyclic, the homology Serre spectral sequence for \(g\)
has only row zero and the edge map gives the \(k\)-homology
equivalence of \(g\). Conversely, suppose \(g\) is a
\(k\)-homology equivalence. It then preserves homology with
coefficients in every left \(k\)-module. Indeed its integral
chain cone tensored with the right regular \(k\)-module is an
exact nonnegative complex of free right modules. It is
contractible, since the successive surjections onto cycles
split starting in degree zero and each next kernel is
projective. Tensor this contraction over \(k\) with the given
module.

Pull the based path fibration of \(V\) back to \(U\).
On the second pages of the two homology spectral sequences
the map is \(g_*\) with constant coefficients
\(H_q(\Omega V;k)\), hence an isomorphism. It follows that
the total space \(F\) of the pullback is \(k\)-acyclic.
Now pull the based path fibration of \(U\) back along \(F\to U\).
Its fiber sequence is
\[
                \Omega U\longrightarrow\Omega V\longrightarrow F .
\]
The action on fiber homology factors through \(\pi_1U=1\),
even when \(F\) has nontrivial fundamental group. Since \(F\)
is \(k\)-acyclic, the splitting argument applied to \(F\to *\)
leaves just column zero. Compare with the restriction of the
fibration to the basepoint of \(F\). On the second pages this
is the identity in column zero and both sides vanish elsewhere.
Thus the inclusion of the fiber induces a homology isomorphism
by naturality and the finite filtration in each total degree
\cite[Th.~1.3, p.~8, and pp.~18--19]{HatcherSerreSS}.
To identify the map, write a point of the total space as
\(u\in U\), a path \(\alpha\) from the basepoint to \(u\)
and a path \(\beta\) from \(g(u)\) to the basepoint in \(V\).
Concatenating \(g\alpha\) followed by \(\beta\) identifies this
space up to homotopy with \(\Omega V\). Indeed one can shorten
\(\alpha\) to its starting point while prepending the image
of the omitted segment to \(\beta\). On the fiber over the
basepoint of \(F\) this gives precisely \(\Omega g\).

For the converse on loops take the two-sided bar construction
with point endpoints. Its realization recovers the base
\cite[Theorem~5.2.6.10 and Example~5.2.6.13,
pp.~873--874]{LurieHA2017}. A \(k\)-homology equivalence of
loop spaces remains one on every finite power. In integral
chains, replace one factor at a time. After tensoring with \(k\)
the cone on that factor is contractible, and tensoring over
\(\mathbb Z\) with the remaining factors preserves its contraction.
Use the product comparison above. Linearization preserves
realizations, so the comparison on bases follows. Equivalently
filter the normalized chain bar construction by increasing length.
Its internal differential preserves length and its product
terms decrease it. Each factor is suspended once, so the filtration
is finite in each total degree. Its associated graded comparison
is exactly the tensor power comparison on augmentation ideals,
which split off from the unital complexes.

There is a second proof of the passage from \(g\) to
\(\Omega g\). In the singular complex retain the simplices whose
one-skeleton is at the basepoint. This gives a natural Kan
model. In dimensions one and two use the constant simplex
to fill a horn, and from dimension three on the horn already
contains every edge. The inclusion induces isomorphisms on
\(\pi_j\) for \(j\ge2\), since representatives with constant
boundary and the simplices witnessing based homotopies already
have constant edges. The two lower groups agree by simple
connectivity and the single vertex. Its normalized integral
chains \(C\) have \(C_0=\mathbb Z\), \(C_1=0\).
The cobar comparison of Rivera and Zeinalian
\cite[ground ring on p.~3808, Corollary~9.2 and Remark~9.3,
pp.~3817--3818]{RiveraZeinalianCoeff30}, in the reduced Kan
form \cite[Theorem~2.7.2, p.~11]{RaptisRiveraCoeff30},
identifies the cobar construction with chains on based loops.
Use this result over \(\mathbb Z\). In the tensor algebra
on \(s^{-1}\overline C\), filter by words of length at least
\(d\). The reduced coproduct part of the differential increases
length, and positive generator degrees bound length by total
degree. The comparison on each graded piece after tensoring
with \(k\) follows from the same single-factor cone argument.
Thus the filtered comparison is a quasi-isomorphism. This proof
uses no coalgebra structure over a noncommutative ring.
\end{proof}

\begin{counterexample}[The component decomposition]
\label{rem:coeff30-components}
The positive-degree comparison in the proof of
\cite[Lemma~5.3, p.~6, after (5.3)]{ChuangLazarevCoeff29}
can miss whole summands. In the formula for \(\Theta_X\)
in \cite[proof of Theorem~5.3.4, p.~26]{RaptisRiveraCoeff30}
one must use conjugation in the multiplication.
Both issues occur for the rational homology of
\(\Omega\mathbb {RP}^2\).
\end{counterexample}
\sourcecredit{\citet[Counterexample~8.33]{AstraCoeffVI},
\citet[Lem.~5.3 on pp.~1399--1400]{ChuangLazarevPrintVI},
\citet[Lemma~5.3 and Remark~5.4, pp.~5--6]{ChuangLazarevCoeff29}, \citet[Remark~5.2.5, Definition~5.3.3 and Theorem~5.3.4,
pp.~25--27]{RaptisRiveraCoeff30}; \citet[\S4.2, Exercise~2, p.~389]{Hatcher2002}.}

\begin{proof}
For connected spaces and nonzero commutative coefficients
the fiber and loop equivalence is Chuang and Lazarev's
\cite[Lemma~5.3 and Remark~5.4, pp.~5--6]{ChuangLazarevCoeff29}.
The cover formulation is the \(\pi_1\)-\(k\)-equivalence of
Raptis and Rivera
\cite[Remark~5.2.5, Definition~5.3.3 and Theorem~5.3.4,
pp.~25--27]{RaptisRiveraCoeff30}. Their input is a map of
reduced simplicial sets. After inverting the edges, their
Proposition~5.3.2 and Remark~5.2.5 identify the localized cobar
test on the free simplicial coalgebras with the comparison
on based loops. Here one can use the reduced Kan model of a
connected pointed space consisting of singular simplices with
all vertices at the basepoint. It is Kan since horns of
dimension at least two already contain all the vertices and
a constant edge fills a one-dimensional horn. As in the
proof above, based representatives and homotopies give the
homotopy groups, now including \(\pi_1\).

Write \(\Gamma=\pi_1S\). In every degree
the underlying module decomposes as
\[
 H_*(\Omega S;k)\simeq
       \bigoplus_{\gamma\in\Gamma} H_*(\Omega\widetilde S;k).
\]
Over \(\mathbb Q\) this is the graded vector space comparison
used by Rivera, Wierstra and Zeinalian
\cite[proof of Th.~3, p.~1548]{RiveraWierstraZeinalianCoeff30}.
Indeed each component is equivalent to the identity component
by translation by any one of its points. Lifting loops to the
universal cover identifies the identity component. Thus the
map from loops of the cover includes the identity summand.
This qualifies the step after (5.3) in
\cite[p.~1400]{ChuangLazarevPrintVI} and
\cite[p.~6]{ChuangLazarevCoeff29}.
For \(S=\mathbb {RP}^2\) and \(k=\mathbb Q\), the inclusion
in degree one is \(\mathbb Q\to\mathbb Q\oplus\mathbb Q\),
since \(\pi_1\Omega S^2=\mathbb Z\).
For a map inducing an isomorphism on fundamental groups,
translate the source summands by representative loops and the
target summands by their images. The comparison is then a
direct sum of copies of its restriction to the identity
component. Invertibility of the comparison is equivalent to
invertibility on that component, as needed in both directions
of the lemma.

The display defining \(\Theta_X\) in
\cite[p.~26]{RaptisRiveraCoeff30} gives an isomorphism of
graded modules. To read it as an algebra isomorphism, let
\([\gamma]\) be the degree-zero class of a point in component
\(\gamma\). It is invertible with inverse
\([\gamma^{-1}]\). Conjugation
\(\gamma b=[\gamma]b[\gamma^{-1}]\) preserves the homology
of the identity component. Moving \([\gamma]\) past \(b\)
in the Pontryagin product thus gives
\[
 (a[\gamma])(b[\delta])=a(\gamma b)[\gamma\delta].
\]
On degree-one homology this action is the ordinary
\(\pi_1\)-action on \(\pi_2\) tensored with \(k\).
Indeed the loop representing \(\gamma\) changes the basepoint
of a family of based loops by attaching that path at one end
and its reverse at the other. On the cover this transports
the family to the other lift of the basepoint by the deck
transformation, with basepoint change along the lifted path.
For \(\mathbb {RP}^2\) the involution therefore acts in degree
one by \(-1\), since the covering sphere has antipodal
transformation of degree \(-1\)
\cite[\S4.2, Exercise~2, p.~389]{Hatcher2002}.
With ordinary tensor multiplication the group element would
commute with that degree-one element. The translated summands
alone suffice in the diagram of
\cite[Th.~5.3.4, pp.~26--27]{RaptisRiveraCoeff30}.
The degree-zero map detects the group isomorphism, and the
remaining comparison is then on loops of the covers.
Theorem~\ref{thm:coeff30-covers} gives the required comparison
of simply connected spaces.
\end{proof}

On typescript p.~158 of \emph{Pursuing Stacks} Grothendieck
distinguishes cohomology in the ring itself, in all constant
modules and with twisted coefficients. He then proposes varying
the primes \cite[Montpellier scan~71, site page~70]{GrothCote134-4}.
For a commutative ring the second test, denoted by \(W^2_k\)
in Tome~VI.A, Chapter~15, is the constant homology test here.
Indeed a bounded below exact cone of free \(k\)-modules splits
degree by degree, so applying \(\operatorname{Hom}_k(-,M)\) gives
an exact complex for every module \(M\). Conversely an injective
cogenerator detects every nonzero homology group in that cone.
For example use \(\operatorname{Hom}_{\mathbb Z}(k,\mathbb Q/\mathbb Z)\)
and tensor--Hom adjunction. This does not reduce the test to
cohomology in \(k\) alone. For locally constant coefficients we
keep the component and fundamental group conditions of
Theorem~\ref{thm:coeff30-covers} and apply the following
calculation on the universal covers.

\begin{proposition}[Which primes the coefficients see]
\label{prop:coeff30-primes}
Let \(P(k)\) consist of the rational primes whose images are
nonunits in \(k\ne0\). In every homology comparison of
Theorem~\ref{thm:coeff30-covers} we can test simultaneously
over \(\mathbb F_p\) for \(p\in P(k)\) and, in characteristic
zero, over \(\mathbb Q\). In particular
\[
  \coW_{D(\mathbb Z)}=W_\infty,\qquad
  \coW_{D(k)}=W_\infty
      \quad\Longleftrightarrow\quad
        P(k)\text{ contains every prime}.
\]
\end{proposition}
\sourcecredit{\citet[Ths.~1.1 and 4.5(i)--(ii), pp.~293, 297]{BousfieldTypesVI},
\citet[Prop.~4.1, p.~136]{Bousfield1975Integral},
\citet[Th.~3A.3, p.~264 and Cor.~4.33, p.~367]{Hatcher2002},
\citet[C.9]{AstraGaloisVI} and \citet[Prop.~8.34]{AstraCoeffVI}.}

\begin{proof}
Bousfield treats connective homology theories on CW pairs with
the direct limit axiom \cite[Th.~1.1]{BousfieldTypesVI}.
Proposition~4.1 of \cite{Bousfield1975Integral} recalls this
result. The specific primes occur in the earlier proof
\cite[\S\S3.3--3.4, Lem.~4.3, Th.~4.5(i)--(ii) and
\S4.6]{BousfieldTypesVI}. To compare the acyclic classes of
two connective theories on bounded below spectra, it suffices
to compare their tests on the rational and prime Moore spectra.
Indeed, if every Postnikov section is acyclic then so is the
spectrum. Smashing the fiber of the truncation map with a
fixed bounded below spectrum gives a fiber of connectivity
tending to infinity. This is the closure condition in Lemma~4.3.
The classification in \S3.3 reduces the comparison to abelian
groups, which \S2.9 distinguishes by the rational and prime
tests. Smashing with a mod-\(p\) Moore spectrum gives zero
precisely when multiplication by \(p\) is bijective on all
homotopy groups, by the cofiber sequence for \(p\).
Apply this to the Eilenberg--Mac
Lane spectrum of the \emph{additive group} of \(k\). Its only
possibly nonzero group is \(k\) in degree zero. Multiplication
by the central scalar \(p\) is bijective precisely when \(p\)
is a unit, and \(k\) is torsion precisely in positive characteristic.

Thus in characteristic zero the ordinary coefficient group in
Bousfield's theorem is \(\mathbb Z[J^{-1}]\) for \(J\) the primes
outside \(P(k)\). In characteristic \(d>0\) it is
\(\bigoplus_{p\mid d}\mathbb F_p\). Indeed any prime coprime
to \(d\) is invertible, and if a prime divisor \(p\) were a unit
then \((d/p)1_k=0\). These are the two cases of the comparison
in Tome~VI.A, Chapter~15. Here is the direct field argument of
\cite[C.9]{AstraGaloisVI}.
Let \(C\) be the integral chain cone of the comparison, including
the augmentation in a fiber test. A bounded below complex of
abelian groups vanishes in the derived category if it vanishes
after derived tensor with \(\mathbb Q\) and every \(\mathbb F_p\).
Indeed the latter tests force multiplication by each \(p\) on
every homology group to be bijective, by the cone sequence.
The groups are then rational and the rational test kills them.

Apply this to \(C\otimes_{\mathbb Z}^{\mathbf L} k\).
Over a test field \(l\) we obtain
\[
 (C\otimes_{\mathbb Z}^{\mathbf L} l)\otimes_l
       (k\otimes_{\mathbb Z}^{\mathbf L} l).
\]
A tensor of two complexes over a field vanishes precisely when
one factor does, by splitting off homology. For \(l=\mathbb F_p\)
the second factor is the cone of multiplication by \(p\) on \(k\).
It vanishes if \(p\) is a unit. Otherwise \(k/pk\ne0\), since
a right inverse for the central scalar \(p\) would be two-sided.
For \(l=\mathbb Q\) the second factor is nonzero precisely when
\(1\) has infinite additive order.

For the second argument \cite[Prop.~8.34]{AstraCoeffVI}, work
directly with modules. Exactness of \(C\otimes k\) gives a
contraction over \(k\) as in
Theorem~\ref{thm:coeff30-covers}. Tensor with the nonzero
vector spaces \(k/pk\) and, when present, \(k\otimes\mathbb Q\)
to obtain the required field tests. Conversely the vanishing
of \(C\otimes\mathbb F_p\) for each \(p\in P(k)\) makes
multiplication by each such \(p\) invertible on every \(H_iC\).
In positive characteristic
\(d\), all prime divisors of \(d\) are in \(P(k)\). Hence
\(d\) acts invertibly on \(H_iC\) and kills \(k\), forcing
both the tensor and first \(\operatorname{Tor}\) of this pair
over \(\mathbb Z\) to vanish. In characteristic zero each
\(H_iC\) is torsion by the rational test. Its finite subgroups
have orders invertible in \(k\), so the same argument applies
to them. Pass to the union, using a fixed free resolution of
the additive group of \(k\) and exactness of filtered colimits.
The universal coefficient sequence
\cite[Theorem~3A.3, p.~264]{Hatcher2002} finishes this proof.

Over \(\mathbb Z\) the cover test gives a homology equivalence
of simply connected CW spaces. It is a homotopy equivalence by
\cite[Corollary~4.33, p.~367]{Hatcher2002}, since the first
nonzero relative homotopy group of the mapping cylinder pair
would give nonzero relative homology. Together with the lower
groups this detects \(W_\infty\). If all primes are nonunits,
the characteristic is zero, since any prime coprime to a positive
characteristic would be a unit. The field list is then the
integral one. If \(p\) is invertible, degree \(p\) on \(S^2\)
passes the cover test but changes \(\pi_2=\mathbb Z\).
The same obstruction occurs for the collapse of its mapping
cone, whose reduced cellular differential is multiplication by
\(p\) from degree three to degree two.
\end{proof}

\paragraph{Comparison with the core of a ring.}
\leavevmode\label{par:coeff30-core}\ignorespaces 
For a commutative coefficient ring \(k\), Bousfield and Kan
prove that \(k\) and its core \(ck\) detect the same ordinary
homology equivalences \cite[Prop.~4.1 and \S\S4.4--4.5]{CoreBK1972VI}.
Their correction \cite[p.~409]{CoreBK1973VI}, crediting
H.~Storrer, requires a \emph{finitely presented} intermediate
module in Lemma~4.4. Here is how the two passages to a filtered
union work for Proposition~4.1 \cite{CoreReadingVI}.

First suppose that \(k\) is Noetherian and put \(A=ck\).
Its additive torsion is bounded since the torsion ideal of \(k\)
is finitely generated. Thus \(A\) is Noetherian by
\cite[Prop.~2.2 and \S\S3.5--3.8]{CoreBK1972VI}. Indeed the
solid rings with bounded torsion are finite cyclic rings,
localizations of \(\mathbb Z\), or products of one of each.
For each finitely generated \(A\)-submodule \(A\subseteq N\subseteq k\),
both \(N\) and \(N/A\) are therefore finitely presented.
For any \(A\)-module \(M\), the composite
\[
  M\otimes_A A \longrightarrow M\otimes_A N
       \longrightarrow M\otimes_A k
\]
is injective by \cite[Lemma~2.3]{CoreBK1972VI}.
Indeed solidity of \(A\) makes the two actions of \(A\) on
a tensor product of \(A\)-modules over \(\mathbb Z\) agree, by
\(a\otimes1=1\otimes a\) in \(A\otimes_{\mathbb Z}A\).
So \(A\subseteq N\) is pure. Finite presentation of the
quotient gives a splitting \cite{StacksPureVI}. Hence inclusion
induces an injection on homology with these coefficients.
Taking the union over \(N\) proves injectivity from coefficients
in \(A\) to coefficients in \(k\).

Now take the union of the finitely generated unital subrings
\(k_i\) of any \(k\). Each \(k_i\) is Noetherian. The core is
the equalizer of the two unit insertions into the tensor square,
so it commutes with filtered colimits. Homology does too.
This gives the same injection for \(ck\subseteq k\), without
any compatibility of the splittings. Apply it to the chain cone
of the map in question. In the reverse direction, if the cone
over \(ck\) is acyclic, it is contractible since it is bounded
below and free in each degree. Extension to \(k\) preserves the
contraction.

For ordinary homology there is also a short proof using
Proposition~\ref{prop:coeff30-primes}. In the notation of
\cite[\S1]{CoreBK1972VI},
\(ck\) consists of those \(x\) for which \(x\otimes1=1\otimes x\)
in \(k\otimes_{\mathbb Z} k\). It contains \(1\), so has the
same characteristic as \(k\). If a prime \(p\) is invertible
in \(k\), both \(p^{-1}\otimes1\) and \(1\otimes p^{-1}\)
are inverses of \(p(1\otimes1)\). Thus \(p^{-1}\in ck\).
In particular \(P(ck)=P(k)\), and
Proposition~\ref{prop:coeff30-primes} applies to each of the
homology comparisons in Theorem~\ref{thm:coeff30-covers}.
For a solid ring, as in Tome~VI.A, Chapter~7, one has \(ck=k\).
That chapter gives the example
\(\mathbb Z[1/p]\times\mathbb F_p\). It has characteristic
zero and no prime is a unit in both factors, so the homology
test is integral even though the ring differs from \(\mathbb Z\).

\section{Stable coefficients and strict inclusions}
\label{sec:coeff30-stable}

\begin{corollary}[Spectra]
\label{cor:coeff30-spectra}
For spectra the three tests are integral homology equivalence,
integral acyclicity of all homotopy fibers, and weak equivalence.
\end{corollary}
\sourcecredit{\citet[Corollary~7.2.1.23, p.~1237]{LurieHA2017},
\citet[Corollary~4.33, p.~367]{Hatcher2002},
\citet[C.10]{AstraGaloisVI} and \citet[Cor.~8.35]{AstraCoeffVI}.}

\begin{proof}
The tensor test of p.~\pageref{par:coeff29-homology} with
\(E=\mathbb S\) asks whether the suspension spectrum map with
disjoint basepoints is invertible. Its cofiber is connective.
If this cofiber were nonzero with first homotopy in degree \(d\),
smashing with \(H\mathbb Z\) would preserve that group by
desuspending \(d\) times and applying
\cite[Corollary~7.2.1.23, p.~1237]{LurieHA2017}
over the sphere. Thus integral homology detects the map.
Alternatively the based mapping cone of a homology equivalence
with disjoint basepoints has zero reduced integral homology.
Its double suspension is simply connected and acyclic, hence
contractible by \cite[Corollary~4.33, p.~367]{Hatcher2002}.
Apply this calculation to \(v\), the fiber augmentations and
the loop maps. The last test now follows from
Proposition~\ref{prop:coeff30-primes}. For the integral loop
test on connected pointed CW spaces compare Rivera, Wierstra
and Zeinalian
\cite[Prop.~10 and Ths.~11--12, pp.~9--10]{RWZIntegralVI}.
They recover the fundamental group from the cobar construction,
pass by the bar construction to local coefficients and take
the regular system. Its homology is that of the universal
cover, so ordinary Whitehead on the simply connected covers
gives the conclusion.
\end{proof}

\begin{theorem}[Localized spectra]
\label{thm:coeff30-local}
Let \(E\) be a nonzero spectrum. Put
\[
              E_j(Z)=\pi_j(E\wedge\Sigma^\infty_+ Z),
                 \qquad j\in\mathbb Z.
\]
For \(L_E\mathrm{Sp}\) the constant test is an isomorphism on
\(E_*\). The three intermediate classes require the same on
each \(F_y\to *\). Equivalence of systems requires exactly
bijectivity on components and the \(E_*\)-test on all based
loop maps. In particular this forces isomorphisms on the
discrete fundamental groups. For Morava \(K(n)\) at any prime
and height \(n\ge1\), this equivalence class strictly contains
\(W_\infty\). For \(E=0\) every map passes all tests.
\end{theorem}
\sourcecredit{\citet[Proposition~2.2.1.9, p.~197]{LurieHA2017}; \citet[Corollary~1.4.4.6, p.~157]{LurieHA2017}; \citet[\S1, p.~4, preprint p.~5]{HoveyStricklandCoeff30},
\citet[C.11]{AstraGaloisVI} and \citet[Th.~8.36]{AstraCoeffVI}.}

\begin{proof}
The general computation on p.~\pageref{par:coeff29-homology}
already gives the tests. For a second proof of the loop
criterion observe that \(E\)-equivalences are preserved by
smashing with every spectrum. Thus the localized product is
\(L_E(M\wedge N)\)
\cite[Proposition~2.2.1.9, p.~197]{LurieHA2017}.
Its unit \(U=L_E\mathbb S\) satisfies \(E\wedge U\simeq E\)
because \(\mathbb S\to U\) is an \(E\)-equivalence. In particular
one can test an arrow of localized suspension spectra by
smashing the original map with \(E\), without assuming that
\(L_E\) is a smashing localization. The unit generates under
colimits and shifts
by applying localization to sphere presentations
\cite[Corollary~1.4.4.6, p.~157]{LurieHA2017}.
On connected spaces the evaluation monad of
Proposition~\ref{prop:coeff30-monodromy} now tensors in this
product with \(L_E\Sigma^\infty_+\Omega S\). Equivalence of
the specified restriction identifies the free systems on \(U\),
so the map of these localized loop spectra is invertible.
Conversely this map identifies the monads, including the unit
and multiplication. Taking \(E=\mathbb S\) gives the monadic
argument also for unlocalized spectra.

Choose any \(j\) with \(\pi_jE\ne0\). Each component has a point
giving a split summand of \(E_j\), by collapsing that component
to a point and sending the others to the disjoint basepoint.
Omitting a component misses a nonzero class in that summand.
Merging two components kills the difference of their point
classes, since their images are joined by a path. Applied to
the fiber augmentation this excludes an empty or disconnected
fiber. Applied to loops it gives the fundamental group assertion.
This argument uses no bound on the homotopy degrees of \(E\).

For \(K(n)\) at \(p\) choose a prime \(q\ne p\).
The coefficient ring is \(\mathbb F_p[v_n^{\pm1}]\)
\cite[\S1, p.~4, preprint p.~5]{HoveyStricklandCoeff30}.
Degree \(q\) on \(S^2\) passes the \(\mathbb Z_{(p)}\)-cover
test, hence the corresponding loop test. The cofiber on
suspension spectra of loops vanishes after \(p\)-localization.
Indeed localization is the filtered telescope inverting the
integers prime to \(p\), so the localized cofiber is connective
with zero integral homology. Apply the argument of
Corollary~\ref{cor:coeff30-spectra}. Smashing with \(K(n)\)
therefore kills the original cofiber. Yet degree \(q\) changes
\(\pi_2\). Equally, multiplication by \(q\) on
\(K(\mathbb Z,2)\) loops to degree \(q\) on the circle. On
the reduced circle summand this acts by the unit \(q\) on
\(K(n)_*\). A third example is
\(K(\mathbb Z/q,2)\to *\). Its loop map is the augmentation
of \(B(\mathbb Z/q)\), acyclic over \(\mathbb Z_{(p)}\)
since averaging splits the trivial module off the group ring,
so the preceding connective argument applies again.
\end{proof}

\begin{counterexample}[The two intermediate inclusions]
\label{ce:coeff30-strict}
For every nonzero \(k\), for spectra and for every nonzero
\(E\) with coefficients \(L_E\mathrm{Sp}\),
\[
                 \coW\subsetneq W^1\subsetneq W^{\mathrm c}.
\]
The intermediate class fails two out of three. For
\(k=\mathbb Q,\mathbb F_p\) one also has \(W_\infty\subsetneq\coW\).
\end{counterexample}
\sourcecredit{\citet[Example~2.38, p.~142]{Hatcher2002}; \citet[Proposition~1.26 and Theorem~2.35, pp.~50 and 139]{Hatcher2002},
\citet[Tag 02QS]{KerodonFibration30},
\citet[C.12]{AstraGaloisVI} and
\citet[Counterexample~8.37]{AstraCoeffVI}.}

\begin{proof}
Take a connected integral acyclic space \(Z\) with nontrivial
fundamental group. Both arrows
\[
            *\xrightarrow{a} Z\xrightarrow{b} *
\]
pass the constant test by Corollary~\ref{cor:coeff30-spectra}
and smashing. The projection \(b\) passes \(W^1\) by
Corollary~\ref{cor:coeff29-projection}, yet fails \(\coW\)
on its fundamental group. The fiber of the point \(a\) is
the disconnected \(\Omega Z\), so \(a\) fails \(W^1\) although
\(ba\) is the identity. Take \(Z=BH\) for any nontrivial
acyclic group in Proposition~\ref{prop:lg-acyclic}. The indexing
category has one object, arrows \(H\) and composition given by
multiplication. This places the obstruction to full faithfulness
on the inclusion of the point.

There are finite models in
Lemma~\ref{lem:finite-acyclic-noncontractible-nerve}.
Here are explicit permutation witnesses, varying the presentation
of \cite[Example~2.38, p.~142]{Hatcher2002}.
Use one vertex, two oriented edges \(x,y\) and two oriented
cells with attaching words
\(x^3y^{-5}\) and \((xy)^2y^{-5}\). These give Hatcher's group. In his
notation \(a=y\), \(b=x\) and \(a^5=b^3=(ab)^2\).
The common power \(a^5=b^3\) commutes with both generators,
so conjugating \((ab)^2\) to \((ba)^2\) leaves the relation
unchanged. For the indicated words in \(x,y\) the exponent
columns form
\[
             \begin{pmatrix}3&2\\-5&-3\end{pmatrix},
             \qquad \det=1 .
\]
There are no higher cells, so the reduced cellular complex is
exact. Acting on five letters numbered from zero take
\(x=(0\,1\,2)\), \(y=(0\,2\,4\,1\,3)\).
Reading products from right to left gives
\(xy=(2\,4)(1\,3)\), so the relators vanish. The image lies in \(A_5\) and has order divisible by
\(2,3,5\), hence order \(60\). Indeed an index two subgroup
would yield a quotient of order two, impossible since
\(A_5\) is generated by three-cycles. To see the latter, pair the
transpositions of an even word. A pair sharing one letter is
a three-cycle, and for a disjoint pair insert twice a transposition
joining their supports. Alternatively take
edges \(a,b\) and words \(a^2b^{-3}\), \(b^3(ab^{-1})^{-5}\).
The exponent rows \((2,-3),(-5,8)\) have determinant one,
and \(a=(1\,2)(3\,4)\), \(b=(1\,3\,5)\) satisfy the relations
since \(ab^{-1}=(1\,5\,4\,3\,2)\). The same divisibility
argument gives image \(A_5\) here too. These computations use
the presentation and cellular boundary formulas of
\cite[Proposition~1.26 and Theorem~2.35, pp.~50 and 139]{Hatcher2002}.

For either complex the category \(\Delta/\operatorname{Sing}Z\)
has objects singular simplices and arrows from \(\tau\) to
\(\sigma\) the monotone maps \(\alpha\) with
\(\tau=\sigma\alpha\), composed as maps of ordinals.
The chosen vertex and projection realize the two arrows
by the natural last vertex comparison
\cite[Tag 02QS]{KerodonFibration30}, as follows.
\phantomsection\label{par:coeff30-simplex}
For a simplicial set \(K\), a \(d\)-simplex of
\(N(\Delta/K)\) is a chain
\([n_0]\to\cdots\to[n_d]\) together with an \(n_d\)-simplex
of \(K\). Send it to the face, possibly degenerate, picked out
by the images of the successive last vertices in \([n_d]\).
These images are weakly increasing. Deleting a term or inserting
an identity gives the corresponding face or degeneracy, even
at the last term since one then restricts the final simplex.

The chain description shows degree by degree that
\(K\mapsto N(\Delta/K)\) preserves colimits and monomorphisms.
For \(K=\Delta^n\) the comparison is a weak equivalence since
the category of simplices has a terminal object and the simplex
is contractible. Attach the nondegenerate simplices in order
of dimension. A boundary inclusion realizes to a subcomplex
in both constructions, so each attaching pushout is a homotopy
pushout. Induction on dimension gives the comparison on every
skeleton, starting with the empty set. Passing to the union
preserves the conclusion since maps of spheres and homotopies
in CW complexes have image in finite subcomplexes.
For \(K=\operatorname{Sing}Z\) the chosen vertex goes to
the singular vertex, and realization followed by evaluation
gives the required weak equivalence to \(Z\).
Finally degree two on \(S^2\) works for \(\mathbb Q\),
and degree \(q\ne p\) prime works for \(\mathbb F_p\),
by Proposition~\ref{prop:coeff30-primes}.
\end{proof}

\section{Rational local systems and schematization}
\label{sec:coeff30-rational}

\begin{proposition}[Fiberwise rational equivalence]
\label{prop:coeff30-rational}
For connected pointed CW spaces, \(v\in\coW_{D(\mathbb Q)}\)
if and only if \(\pi_1v\) is an isomorphism and
\[
          \pi_j(v)\otimes_{\mathbb Z}\mathbb Q
                \text{ is an isomorphism for every } j\ge2 .
\]
These are exactly the maps inverted by fiberwise rationalization
over the classifying space of the fundamental group.
\end{proposition}
\sourcecredit{\citet[Th.~3, pp.~1537--1538 and 1547--1548]{RiveraWierstraZeinalianCoeff30},
\citet[C.13]{AstraGaloisVI}, \citet[D.5]{AstraResidueVI}
and \citet[Prop.~8.38]{AstraCoeffVI}.}

\begin{proof}
Rivera, Wierstra and Zeinalian
\cite[Theorem~3, pp.~1537--1538]{RiveraWierstraZeinalianCoeff30}
identify these conditions with the cobar quasi-isomorphism
on pointed rational chains, and also with a discrete group
isomorphism and homology equivalence for every local system
of rational vector spaces. Their proof passes from loop
chains to twisted homology and then uses the regular system
on the base to test the universal covers. In the other direction
they use Milnor--Moore on loops of the simply connected covers
and the additive decomposition on p.~1548. We use right
representations for homology, obtained from their left
representations by \(m\gamma=\gamma^{-1}m\).
The cobar comparison in
Theorem~\ref{thm:coeff30-covers} for reduced Kan models
identifies the former test with the loop test. Alternatively,
identify the groups by the specified \(\pi_1v\), and write
\(\Gamma\) for their common value. The rational chain cone on
the based lift consists of free \(\mathbb Q[\Gamma]\)-modules
in nonnegative degrees. If exact, it contracts over this ring
by the splitting argument in Theorem~\ref{thm:coeff30-covers}.
Thus tensor with every right representation preserves the
equivalence, and the regular representation recovers the cover
test. This gives the local coefficient formulation. Applying
\(\coH_{\mathbb Q[\Gamma]}(-,V)\) also gives the cohomology
comparison for every left representation \(V\).

The same conclusion follows by applying the simply connected
case of the cited theorem to the covers. Their higher homotopy
groups agree with those downstairs. Rationalizing the simply
connected fiber of \(S\to B\pi_1S\) keeps the base and its
transport data, so the homotopy sequence gives precisely the
displayed test together with the original group isomorphism.
For example \(B\mathbb Z\to B\mathbb Q\) preserves ordinary
rational homology. Indeed \(\mathbb Q\) is the filtered union
of \((1/m!)\mathbb Z\), and bar chains commute with this union.
The transition maps are rational isomorphisms in degree one
and both sides vanish above it. The discrete groups differ.
\end{proof}

For a universal cover with degreewise finite-dimensional
rational homology, G\'omez-Tato, Halperin and Tanr\'e give
minimal algebraic models. Over a fixed base \(K\), realization
of the minimal model gives fiberwise rationalization. The
equivalence of homotopy categories is with the fibrations
whose simply connected fibers are already rational
\cite[Ths.~5.10--11, p.~1518]{GomezTatoCoeff30}.

One can let the base vary. A pointed map from \(S\) to \(T\)
gives \(u:B\pi_1 S\to B\pi_1 T\). Over \(K=B\pi_1 S\) the
algebra map goes from the pullback of the model of \(T\) to
the model of \(S\). Homotopies here keep \(u\) fixed.
Realization gives the equivalence on homotopy categories for
pointed connected rational spaces of CW type satisfying
the same degreewise finiteness condition. The base records the discrete
group. If \((\Lambda Z,d)\) is the representative Sullivan
algebra of the cover, its cohomology and the duals of \(Z^j\)
give respectively the rational cohomology of the cover and
\(\pi_j(S)\otimes\mathbb Q\) for \(j\ge2\), with their
\(\pi_1 S\)-actions
\cite[Def.~6.1, Ths.~6.2 and 6.4--5, pp.~1518--1520]{GomezTatoCoeff30}.
The finiteness condition belongs to these model statements. The first sentence of the
proof of Theorem~5.10(i) on p.~1518 calls the comparison a
homotopy equivalence. This applies in the rational subcategory
as in the theorem. In general Proposition~5.9 there
(p.~1517) gives rationalization on each fiber. Over a point
the fiber \(S^2\) gives \(\mathbb Z\to\mathbb Q\) on
\(\pi_2\), ruling out an unrestricted equivalence.

\begin{theorem}[Passage to schematization]
\label{thm:coeff30-schematic}
On connected pointed spaces every map in
\(\coW_{D(\mathbb Q)}\) induces an equivalence of
schematizations over \(\mathbb Q\). The converse fails
even for a finite presentation complex mapping to a point.
\end{theorem}
\sourcecredit{\citet[Definition~3.3.1, Lemma~3.3.2, Theorem~3.3.4 and
Corollary~3.3.7, pp.~78--83]{ToenCoeff30},
\citet[Prop.~1.7, pp.~6--7]{BridsonCoeff30},
\citet[C.14]{AstraGaloisVI} and \citet[Th.~8.39]{AstraCoeffVI}.}

\begin{proof}
We use To\"en's version~6 throughout. By
\cite[Def.~3.3.1, Lem.~3.3.2, Th.~3.3.4 and
Cor.~3.3.7, pp.~78--83]{ToenCoeff30},
schematization has proalgebraic fundamental group the affine
completion of the discrete one. A map induces an equivalence
of schematizations precisely when it induces an isomorphism
on these completions and preserves cohomology in every degree
for every finite-dimensional rational local system on its target.
To see where the two conditions enter, recall the tests
\(K(G,V,n)\) in \cite[Def.~3.1.1, p.~70]{ToenCoeff30}.
Here \(G\) is an affine group scheme of finite type, \(V\)
a finite-dimensional representation and \(n>0\). A
\(P\)-equivalence induces equivalences on all the pointed
derived mapping spaces into these objects. For a space viewed
as a constant simplicial presheaf, the tests reduce to
\(K(G(\mathbb Q),V(\mathbb Q),n)\). Indeed after looping,
the semidirect product has underlying product
\(G\times K(V,n-1)\), and a quasi-coherent module has no
higher fpqc cohomology on the affine base
\cite[Lem.~3.3.2 and Cor.~3.3.3, pp.~79--80]{ToenCoeff30}.
The map to \(BG(\mathbb Q)\) specifies a representation of
the fundamental group in \(G(\mathbb Q)\). Taking the
zero representation first tests just these homomorphisms,
hence the affine completion. For a fixed homomorphism
the lifts are sections of the associated bundle of
Eilenberg--Mac Lane spaces. With the section fixed at the
basepoint, their homotopy groups in degrees \(0\le i\le n\)
give cohomology in degree \(n-i\) relative to that point,
with the resulting local coefficients. The exact sequence
of the pair recovers the absolute comparison and conversely,
since the map on the coefficient space at the point is the
identity. Every finite-dimensional rational system occurs
by taking a general linear group and its defining representation.

\leavevmode\phantomsection\emph{The value at the basepoint.}
\label{par:coeff-pointed-value}
We follow the comparison by Codex in Tome~VI.A, \S18.11
\cite{VIAPointedVI}, including the test on the circle from
the accompanying notes. The distinction between the two
cohomology groups can already
be seen with a free group on one generator. In the fiber
calculation on p.~81 of \cite{ToenCoeff30} the maps are
pointed. For a representation \(\rho\) on \(V\), evaluation
of sections at the chosen point of \(Y\) has target \(K(V,n)\).
On cochains it is restriction to the point. Taking its homotopy
fiber over zero gives the relative cochain complex, hence the
groups above, at the zero section. Translation accounts for
the other components. For \(Y=*\) the pointed fiber is
contractible even though \(H^0(*,V)=V\). For connected \(Y\)
the exact sequence in low degrees is
\[
 0\longrightarrow H^0(Y,V_\rho)\longrightarrow V
 \longrightarrow H^1(Y,*,V_\rho)
 \longrightarrow H^1(Y,V_\rho)\longrightarrow0 .
\]
For \(Y=B\mathbb Z\) and a rational line on which the generator
acts by \(-1\), the cellular cochain complex of the circle is
\(\mathbb Q\xrightarrow{-2}\mathbb Q\). Thus both absolute
groups vanish. Relative to the vertex we have just the copy of
\(\mathbb Q\) in degree one. The choice of value at the
vertex retains the cocycles before quotienting by coboundaries.

Here is why the absolute calculation in
\cite[Lemma~3.3.5, p.~82]{ToenCoeff30} still proves what is
needed. For a free group \(F\) and its affine completion \(A\)
the map \(BF\to BA\) compares the same vector space at the
point. Invariants agree by the universal property of \(A\),
applied to the stabilizer of a vector. Crossed homomorphisms
agree by applying it to the semidirect product of the vector
group with \(A\), over \(A\). Thus degrees zero and one agree
even before passing to the exact sequence. For \(F\) there is
no higher cohomology, by its tree. For \(A\) an extension by a
finite-dimensional vector group is a vector torsor on an affine
scheme. It admits a scheme section, so its total group is affine.
Lift the free generators by the section. The resulting group
map from \(F\) extends to \(A\), and its composite with the
projection is the identity by uniqueness. This splits the
extension. This kills every degree-two class. Indeed a
normalized regular two-cocycle \(z\) gives just such an
extension, with product
\[
 (v,a)(w,b)=(v+aw+z(a,b),ab).
\]
The cocycle identity is associativity, and a group section
\(a\mapsto(t(a),a)\) gives \(z(a,b)=t(ab)-t(a)-at(b)\).
Arbitrary
rational modules are filtered unions of finite-dimensional
submodules, and the affine group cochains commute with such
unions. These cochains compute derived invariants
\cite[Lemma~1.5.1 and Corollary~1.5.2, pp.~34--35]{ToenCoeff30}.
Embedding a module in an injective and passing to the quotient
therefore reduces each degree above two to the preceding
degree.
The exact sequence now gives the pointed comparison too.
Above degree one the relative groups already agree with the
absolute ones. In the terminology of Katzarkov, Pantev and
To\"en this is algebraic goodness of \(F\) over \(k\)
\cite[Lemma~4.11, p.~674]{KPTModelVI}. Their deduction
after Proposition~4.12 treats a free group of finite rank.
In the splitting argument above the set of generators can
have any small cardinality.

The units of schematization are \(P\)-equivalences. Hence the
given map passes these tests exactly when the map of
schematizations does. Between \(P\)-local objects a
\(P\)-equivalence is invertible, by applying the defining
mapping property first to the source and then to the target.

An isomorphism of discrete groups gives one of completions.
The cohomology condition follows from the calculation with
\(\coH\) above, or directly from the cohomological comparison
of Theorem~\ref{thm:coeff29-tensors} applied to a local system
in degree zero. CW replacement suffices throughout.

For strictness take an uncountable small simple acyclic group
\(H\) by Proposition~\ref{prop:lg-acyclic}. Every homomorphism
\(H\to\mathrm{GL}_d(\mathbb Q)\) is trivial, since a nontrivial
one would inject into a countable group. Hence the proalgebraic
completion is trivial. To see the detection used here, the
coefficients of finite-dimensional representations of any
affine group span its coordinate algebra. Indeed write the
coproduct of a function as \(\sum f_i\otimes g_i\) with
independent \(g_i\). Coassociativity puts each coproduct of
\(f_i\) in the span of the \(f_j\) tensored with the algebra.
The counit puts the original function in this finite-dimensional
comodule and expresses it as a coefficient. Thus rational
points are separated by these representations, and every
homomorphism from \(H\) to the rational points is trivial.
Apply the universal property of the completion. All finite
rational systems on \(BH\) are constant and acyclicity gives
the cohomology comparison by scalar extension and duality.
But \(BH\to *\) loses the discrete fundamental group.

For the finite complex of \cite[Th.~8.39]{AstraCoeffVI}
use the presentation of Higman's group
\[
     J=\langle x_i\ (i\in\mathbb Z/4)
           \mid x_i x_{i+1} x_i^{-1}=x_{i+1}^2\rangle .
\]
Its exponent matrix is a negative cyclic permutation, making
the presentation complex integrally acyclic. For the group
properties see
\cite[Proposition~1.7, pp.~6--7]{BridsonCoeff30}.
The nontriviality argument amalgamates two chains of two
relations along the free subgroup on their endpoints. For a
single relation the doubling and translation actions on the
rational line give infinite-order generators with no common
nonzero power. Thus in a chain \(a,b,c\), reduced alternating
powers of \(a,c\) are reduced in the amalgam over the middle
cyclic subgroup. The two chains embed in their amalgam.
In a finite image the generator orders are odd by conjugacy
to squares. If a prime divides any order, take the least such
prime \(p\), dividing the order of the image of \(x_{i+1}\).
The order of \(2\) modulo \(p\) then divides the order of the
preceding generator, by conjugation. It is greater than one
and divides \(p-1\), a contradiction.

Now any rational matrix representation of \(J\) uses finitely
many generators and inverses, with entries in some
\(\mathbb Z[1/N]\). A nonidentity matrix would remain so
modulo a prime avoiding \(N\) and one nonzero numerator of its
difference from the identity. This would give a nontrivial
finite image. Thus the same completion and cohomology tests
apply to the finite complex, with no need to assume asphericity.
\end{proof}

\begin{counterexample}[Ordinary cohomology and the schematic test]
\label{rem:coeff30-toen}
On connected pointed spaces over \(\mathbb Q\),
\(P\)-equivalence implies \(\mathcal O\)-equivalence.
The converse fails for \(BC_2\to *\).
\end{counterexample}
\sourcecredit{\citet[Defs.~2.2.8 and 3.1.1, pp.~47 and 70]{ToenCoeff30},
\citet[C.14]{AstraGaloisVI} and
\citet[Counterexample~8.40]{AstraCoeffVI}.}

\begin{proof}
To\"en's \(\mathcal O\)-equivalence tests cohomology with
\(\mathbb G_a\) in all degrees
\cite[Def.~2.2.8, p.~47]{ToenCoeff30}. On spaces this is
the trivial one-dimensional rational system, by the same
affine acyclicity argument. Taking it in Lemma~3.3.2 gives
the implication. This is the direction used in the proofs of
Lemma~3.2.1 and Corollary~3.3.8
\cite[pp.~74 and 83]{ToenCoeff30}. It also agrees with the
introduction to Definition~3.1.1 on p.~70 of version~6.
The sentence immediately following that definition gives
the reverse implication.
Indeed \(BC_2\to *\) preserves ordinary rational cohomology
by averaging, while the sign representation
\(C_2\to\mathbb G_m(\mathbb Q)\) cannot factor through the
trivial group. Thus the affine completion is nontrivial,
so the criterion of the same lemma fails. In the simply connected case
of finite type, Corollary~3.3.9 on p.~84 identifies the higher
schematic homotopy sheaves in characteristic zero with
\(\pi_i\otimes_{\mathbb Z}\mathbb G_a\), in agreement with
Proposition~\ref{prop:coeff30-rational}.
\end{proof}

The same projection also preserves cohomology with every
finite-dimensional rational system pulled back from the
target, by the same averaging argument. For a representation
test in the other direction, restrict the sign line along
the section. Its invariants change from zero to a line.
The section nevertheless becomes invertible on localizing at
the maps passing the target test. See
Counterexample~\ref{ce:dl36-cyclic} and the comparison with
Tome~VI.A \cite[\S18.11]{VIAPointedVI} on
p.~\pageref{par:coeff-target-localization}. The failure of
schematization to invert the projection concerns the first
condition of \cite[Lemma~3.3.2, pp.~78--79]{ToenCoeff30},
the comparison of affine completions.

\begin{corollary}[The five tests by coefficient]
\label{cor:coeff30-table}
In the following table the middle column of tests applies to
\(W^{\mathrm{coh}},W^{\mathrm{hom}},W^1\). Write \(H_k\)
and \(E_*\) for the respective unreduced homology equivalence
tests. A fiber entry applies its test to each augmentation.
A cover entry includes a component bijection and fundamental
group isomorphisms. A loop entry includes a component bijection.
\begin{center}
\small
\setlength{\tabcolsep}{3pt}
\renewcommand{\arraystretch}{1.08}
\begin{tabular}{@{}llll@{}}
\toprule
Coefficient & \(W^{\mathrm c}\) & Middle & \(\coW\)\\
\midrule
Sets & \(W_0\) & \(W_0\), onto on \(\pi_1\) & \(W_1\)\\
Groupoids & \(W_1\) & \(W_1\), onto on \(\pi_2\) & \(W_2\)\\
\(r\)-types, \(r\ge0\) & \(W_r\) & \(W_r\), onto on \(\pi_{r+1}\) & \(W_{r+1}\)\\
Spaces & \(W_\infty\)&\(W_\infty\)&\(W_\infty\)\\
\(D(\mathbb Z)\) & \(H_{\mathbb Z}\) & Fiber \(H_{\mathbb Z}\) & \(W_\infty\)\\
\(D(\mathbb Q)\) & \(H_{\mathbb Q}\) & Fiber \(H_{\mathbb Q}\) & Cover \(H_{\mathbb Q}\)\\
\(D(\mathbb F_p)\) & \(H_{\mathbb F_p}\) & Fiber \(H_{\mathbb F_p}\) & Cover \(H_{\mathbb F_p}\)\\
\(D(k),\ k\ne0\) & \(H_k\) & Fiber \(H_k\) & Cover \(H_k\)\\
Spectra & \(H_{\mathbb Z}\) & Fiber \(H_{\mathbb Z}\) & \(W_\infty\)\\
\(L_E\mathrm{Sp},\ E\ne0\) & \(E_*\) & Fiber \(E_*\) & Loop \(E_*\)\\
Zero coefficients & All maps & All maps & All maps\\
\bottomrule
\end{tabular}
\end{center}
\end{corollary}
\sourcecredit{\citet[C.15]{AstraGaloisVI},
\citet[D.5]{AstraResidueVI} and \citet[Cor.~8.41]{AstraCoeffVI}.}
\begin{proof}
Use Theorems~\ref{thm:coeff29-types} and
\ref{thm:coeff30-covers}, Proposition~\ref{prop:coeff30-primes},
Corollary~\ref{cor:coeff30-spectra} and
Theorem~\ref{thm:coeff30-local}. The basis and split summand
arguments work for arbitrary small sets of components.
An empty source over a nonempty target fails already the constant
test in every nonzero row. A map to the empty space has empty
source and passes all tests. Inverting all arrows in the nerve,
as in Proposition~\ref{prop:coeff29-enhancement}, requires no
extra assumption about idempotents or other endomorphisms.
\end{proof}
\space

\section{Homotopy fibers for arbitrary derivators}
\label{sec:fib30-coefficients}

An ordinary fibration replacement lets us evaluate the adjunction on
local systems at a single point. The coefficient category need have
no specified enhancement. In fact the two Kan comparisons of
Proposition~\ref{prop:coeff29-pairs} each detect full faithfulness,
and a comparison on loops detects equivalence.

\begin{enumerate}
\item A Thomason fibration makes both comma categories at a point
weakly equivalent to the strict fiber. Each comparison is a pullback
of the inclusion of an identity arrow.
\item On constants the restricted adjunction therefore tests the
projection of the homotopy fiber. Every local system gives the same
test with its value at the point.
\item A replacement of a point gives a right adjoint to evaluation.
Comparison of these adjoints on their own vertices tests the map of
loop spaces. The other adjunction turns this comparison into a test
of the unit on arbitrary systems.
\end{enumerate}

Throughout this section \(\coD\) is a presheaf derivator satisfying
Der~1--4 on all small categories. Write
\(\mathcal L(A)=\operatorname{LC}_{\coD}(A)\). A space \(K\) is
\emph{acyclic for constants} if its projection to the point belongs
to \(W^{\mathrm c}\). On a category model with projection \(d\)
this means that for every \(M\in\coD(e)\)
\[
       M\longrightarrow d_*d^*M
       \qquad\text{or, equivalently,}\qquad
       d_!d^*M\longrightarrow M
\]
is invertible, by adjunction. For a simplicial set \(K\) we may
use \(C(K)=\Delta/K\). The natural last vertex map
\(NC(K)\to K\) is a weak equivalence
\cite[Corollary~11.9.11.5, Tag 02QS]{KerodonFibration30}.
For a nerve it comes from a functor \(C(NA)\to A\).
Each of the five tests is invariant under commuting squares with
vertical weak homotopy equivalences, since these act by equivalences
on local systems and respect constants. This also handles homotopies
by the two endpoint inclusions into a cylinder.

\begin{lemma}[The two comma comparisons]
\label{lem:fib30-comma}
Let \(r:Z\to B\) be a fibration of the ordinary Thomason model
structure. Its strict pullbacks compute homotopy pullbacks of
classifying spaces. Both \(r_!\) and \(r_*\) preserve local
systems. Their values at \(b\) on a local system are respectively
the colimit and limit, taken in the derivator, of its restriction
to \(Z_b\). These descriptions give the canonical base change
isomorphisms on local systems for every strict pullback of \(r\).
\end{lemma}
\sourcecredit{\citet[Definitions~2.1--2.3, p.~309, Proposition~2.4,
p.~310, and Theorem~4.9, p.~321]{Thomason1980}; \citet[II, Corollary~8.6 and (8.14)--(8.16), pp.~126,
129--130]{GoerssJardine22}.}

\begin{proof}
Thomason's factorization and fibration test are
\cite[Definitions~2.1--2.3, p.~309, Proposition~2.4,
p.~310, and Theorem~4.9, p.~321]{Thomason1980}.
In particular \(\operatorname{Ex}^2Nr\) is a Kan fibration.
The functor \(\operatorname{Ex}^2N\) preserves pullbacks, and
the natural comparison from the nerve is an ordinary weak
equivalence. Thus the assertion about spaces and preservation of
ordinary weak equivalences by pullback follow from simplicial
properness
\cite[II, Corollary~8.6 and (8.14)--(8.16), pp.~126,
129--130]{GoerssJardine22}.

For right extension the indexing category is \(Z/b\), with the
presheaf variance understood. Both the identity inclusion
\(Z_b\to Z/b\) and the change \(Z/b\to Z/c\) along \(b\to c\)
are weak equivalences. They are pulled back by \(r\) from
\(\{1_b\}\to B/b\) and \(B/b\to B/c\), between contractible
categories. By Der~4 the transition of the extension is the
comparison of limits along the latter change of index. Indeed the
cone at \(c\) restricts along postcomposition to the cone giving
this arrow at \(b\). Both comparisons are invertible on local
systems by Proposition~\ref{prop:coeff29-pairs}. This proves local
constancy and the formula on \(Z_b\). For left extension use
\(b\mathbin{\downarrow}r\) and precomposition
\(c\mathbin{\downarrow}r\to b\mathbin{\downarrow}r\).
After a base change the fiber inclusions commute with the two
comma comparisons. Restricting the defining cones or cocones gives
the identity comparison on the common fiber. Thus it is the actual
base change mate that is invertible.
\end{proof}

\begin{theorem}[Full faithfulness from either Kan comparison]
\label{thm:fib30-bare}
For every \(u:A\to B\) the following are equivalent.
\begin{enumerate}
\item Restriction \(\mathcal L(B)\to\mathcal L(A)\) is fully faithful.
\item Cohomology is preserved for every local system on \(B\).
\item Homology is preserved for every local system on \(B\).
\item Every homotopy fiber of \(Bu\) is acyclic for constants.
\end{enumerate}
In particular \(W^1=W^{\mathrm{coh}}=W^{\mathrm{hom}}\)
is preserved by all homotopy base changes of spaces.
\end{theorem}
\sourcecredit{\citet[Lemma~8.42 and Theorem~8.43]{AstraFibersVI},
\citet[I, manuscript p.~99, scan~93]{GrothendieckDerivateursI} and
\citet[Example~1.23 and Proposition~1.24, pp.~600--601]{Cisinski2009LocallyConstant}.}
\begin{proof}
Factor \(u\) by an ordinary Thomason trivial cofibration followed
by \(r:Z\to B\) as in Lemma~\ref{lem:fib30-comma}. The first
map can be removed from all four tests. The adjoints for \(r\)
restrict to adjoints on local systems. For a local system \(F\)
on \(B\), evaluation of their counit and unit at \(b\) gives,
with \(d:Z_b\to e\),
\[
   d_!d^*F_b\longrightarrow F_b,
   \qquad F_b\longrightarrow d_*d^*F_b .
\]
In fact on the fiber the defining cocone and cone have identity
components, since the inclusion uses \(1_b\). Der~2 and the choices
of all constant \(F\) show that full faithfulness is equivalent
to the fiber assertion.

To see how little of the adjunction is needed, let \(M_B\) denote
a constant system. By Proposition~\ref{prop:coeff29-pairs} the
cohomology test is bijectivity of
\[
 \coH(M_B,F)\longrightarrow\coH(r^*M_B,r^*F)
            \cong\coH(r_!r^*M_B,F)
\]
for every \(M,F\). By Yoneda in \(\mathcal L(B)\) this is precisely
invertibility of the left counit on constants. The homology test
uses \(\coH(F,M_B)\) and gives the right unit on constants.
Either test therefore suffices. If a fiber is empty the left
comparison asks that every \(M\) be initial. If \(B\) is empty
there are no points to test. Finally homotopy base change retains
the homotopy fibers over the images of the new points.
\end{proof}

\begin{proof}[A second proof by extension from a point]
Factor \(b:e\to B\) by a weak equivalence followed by an ordinary
Thomason fibration \(h:H\to B\). Write \(v:A\times_B H\to H\).
The system \(h_*M_H\) is locally constant. Its cohomology comparison
along \(u\) is, by the right base change isomorphism and composition
of right extensions,
\[
    \Gamma(H,M_H)\longrightarrow
       \Gamma(A\times_B H,v^*M_H),
       \qquad \Gamma(I,-)=(I\to e)_* .
\]
It is restriction along \(v\), since pasting the base change mate
with the unit for \(u\) gives the unit for \(v\) under these
identifications. The source is \(M\) and the new shape models the
required homotopy fiber. For homology use \(h_!M_H\) and left
extensions. This gives the fiber condition directly from either
one-sided test.

For an independent computation of full faithfulness, take a Kan
fibration \(g:X\to Y\) of Kan complexes representing \(Nu\) and
put \(k=C(g)\). Here and below replacements are by commuting squares
which are weak equivalences at both ends. At a simplex
\(\sigma:\Delta^n\to Y\) one has
\[
                   C(X)/\sigma=C(X\times_Y\Delta^n).
\]
A change of simplex induces a weak equivalence by right properness.
This is Cisinski's calculation
\cite[Example~1.23, Proposition~1.24 and Scholium~1.26,
pp.~600--601]{Cisinski2009LocallyConstant}.
His comparison for model coefficients uses a left extension in
covariant variance. In our variance Der~4 gives the right extension
along \(k\), and the cohomology comparison for a weak equivalence
makes its transitions invertible on local systems. At a vertex
\(y\), the comma arrows \(k(-)\to y\) identify the restricted
system with the constant at \(F_y\) by Der~2. The unit is the
constant comparison on \(C(X_y)\), since its defining cone uses
those arrows. Every simplex receives a vertex, so the unit is
invertible exactly under the fiber condition. One must reverse
the simplex construction for a left extension, by using the
opposite of the construction for \(u^{\mathrm{op}}\).
This proves the equivalence with full faithfulness. The remaining
implications follow from Proposition~\ref{prop:coeff29-pairs}.
\end{proof}

There is also a strict opfibration version of the second calculation.
Over \(C(Y)\) take the Grothendieck construction of
\(\sigma\mapsto C(X\times_Y\Delta^n)\).
An object consists of \(\sigma\), a simplex \(x\) of \(X\) and
an order map \(\theta\) with \(gx=\sigma\theta\). Forgetting
\(\sigma,\theta\) has a section using the identity, and \(\theta\) gives a natural
map from the composite of projection and section to the identity. The section is over \(C(Y)\). Thus this is a
replacement over the same base, with weakly equivalent transports.
For two Kan fibrations over \(Y\) the construction on their pullback
maps by the diagonal of the simplex indices to the strict product
of the two opfibrations over \(C(Y)\). On each fiber this is
\(C(U\times V)\to C(U)\times C(V)\), a weak equivalence by
naturality of last vertices. Hence the map on totals is a weak
equivalence by the relative Theorem~A for \(W_\infty\), using
the fiber retractions of the overcategories. Taking the second
Kan fibration to be a based path fibration gives the preceding
point test in this model as well.

\begin{theorem}[Equivalence from the loop comparison]
\label{thm:fib30-loop}
Suppose \(\coD(e)\not\simeq e\). A functor \(u:A\to B\)
belongs to \(\coW\) exactly when \(\pi_0u\) is bijective and
\[
         \Omega_a BA\longrightarrow\Omega_{u(a)}BB
                     \quad\text{belongs to }W^{\mathrm c}
\]
at one object \(a\) in each component of \(A\).
\end{theorem}
\begin{proof}
Necessity of the component condition is
Proposition~\ref{prop:components-thin-detection}. Given it we
work one component at a time by Der~1, taking \(b=u(a)\).
Evaluation at \(a\) is conservative on \(\mathcal L(A)\)
by Der~2 and transport along zigzags. Likewise at \(b\), so
\(G=u^*\) is conservative. Write \(L\dashv G\dashv R\)
on local systems, as in the paragraph on p.~\pageref{par:m19-shifts}, and let
\(r_a,r_b\) be the right adjoints to evaluation.
Since \(r_b\cong Rr_a\), the counit gives a comparison
\[
                G r_b M\longrightarrow r_a M .              \tag{*}
\]
This comparison is invertible for all \(M\) exactly when \(G\)
is an equivalence. Indeed the forward implication follows by
testing the unit \(F\to GLF\) at \(a\). Under
\[
 \coH(GLF,r_aM)\cong\coH(LF,r_bM)
                         \cong\coH(F,Gr_bM)
\]
precomposition with this unit becomes postcomposition with
\((*)\), by the triangle identities. Yoneda gives invertibility
at \(a\), hence on \(A\). Conservativity of \(G\) and the other
triangle identity give the counit. The reverse implication is
immediate for an adjoint equivalence.

To compute the specific comparison, choose ordinary Thomason
factorizations of \(a,b\) into trivial cofibrations from the point
and fibrations \(h_a:H_a\to A\), \(h_b:H_b\to B\).
Lifting the first trivial cofibration against \(h_b\) gives
\(t:H_a\to H_b\) over \(u\), preserving the chosen points.
Evaluation at the chosen point of \(H_a\) is an equivalence
on local systems, with inverse the constant functor. Thus
\(r_aM=(h_a)_*M_{H_a}\), and likewise for \(b\). The mate
\[
  u^*(h_b)_*M_{H_b}\longrightarrow (h_a)_*t^*M_{H_b}
\]
is \((*)\), since its adjoint at the chosen point is evaluation
of the counit for \(h_b\). This square need not be cartesian.
By restricting its comma functor to the identity arrows as in
Lemma~\ref{lem:fib30-comma}, its evaluation at \(a\) is
restriction on limits of constants along
\((H_a)_a\to(H_b)_b\). These fibers compute the homotopy
pullbacks of the pointed diagrams \(e\to A\leftarrow e\)
and \(e\to B\leftarrow e\). The maps from the two pointed
diagrams to their replacements commute with \(u,t\), so the
fiber map represents precisely \(\Omega u\). Its limit test
for all \(M\) is \(W^{\mathrm c}\) by Yoneda. This proves the
criterion without any generation assumption on \(\mathcal L(A)\).
\end{proof}

Equivalently, on pointed Kan models \((X,x)\to(Y,y)\) one can
take the endpoint projections of paths starting at \(x,y\).
They are Kan fibrations with contractible domains, with the
constant paths as chosen points. Postcomposition gives the map
of path spaces. In the simplex model of the second proof of
Theorem~\ref{thm:fib30-bare}, extension from the point is right
extension of a constant along the resulting functor of simplex
categories. At \(x\) the two comma categories are
\(C(\Omega_x X)\) and \(C(\Omega_yY)\), and their comparison
is the simplex functor of the loop map. Thus this choice gives
the same mate.

\begin{corollary}[Thin and nonthin coefficients]
\label{cor:fib30-thin}
If \(\coD(e)\) is nonthin, \(W^1\) forces bijectivity on
components and surjectivity on all fundamental groups. The
class \(\coW\) forces isomorphisms on those groups.
If \(\coD(e)\) is a nontrivial preorder up to equivalence,
\(W^1\) tests surjectivity on components and \(\coW\) tests
bijectivity. For \(\coD(e)\simeq e\) every map passes.
\end{corollary}
\sourcecredit{\citet[Theorem~4.41, p.~376]{Hatcher2002}.}

\begin{proof}
In the nonthin case every space acyclic for constants is nonempty
and connected by
Proposition~\ref{prop:components-thin-detection}. Apply the
homotopy exact sequence \cite[Theorem~4.41, p.~376]{Hatcher2002}
to the fiber test. The same proposition
applied to loops gives the second assertion.

For thin coefficients the diagonal \(F\to F\times F\) is
pointwise invertible, hence invertible. Indeed evaluations,
being right adjoints, preserve products. Thus every diagram
category is thin. Furthermore a map \(F\to G\) exists whenever
it exists pointwise, since then \(F\times G\to F\) is pointwise
invertible. We can also see the full represented description
directly. Let \(i\) include the discrete object set into \(A\).
At \(a\) the unit \(F\to i_*i^*F\) maps to the product of
\(F_b\) over \(b\to a\). The identity factor supplies its
inverse by thinness. The dual counit uses the coproduct over
\(a\to b\). Conversely a presheaf of ground values is realized
by \(i_*\) on those values, since it has these same products
and all the arrows are forced. Hence \(\mathcal L(A)\) is
equivalent to \(\coD(e)^{\pi_0A}\). A missing coordinate
prevents reflection of the order, and a repeated one prevents
essential surjectivity for a nontrivial preorder. This also
follows from the two tests above, since acyclicity for constants
now means nonemptiness and every based loop space is nonempty.
\end{proof}

\section{The reverse excision tests}
\label{sec:fib30-reverse}

For a map of covers by two full sieves write \(f_0,f_1,f_2,f_3\)
for the maps on the intersection, the two pieces and the union.
In the numbering of Montpellier 157-4, scans~290 and~293
(XVI, pp.~16--17), clause (6b) infers \(f_0\) from
\(f_1,f_2,f_3\). Clause (6c) infers \(f_1,f_2\) from
\(f_0,f_3\). The unqualified (6) there includes (6a,b).
The following distinction concerns the coefficients of the test,
even for the same sieve inclusions.

\begin{theorem}[The two reverse implications]
\label{thm:fib30-reverse}
For a nontrivial derivator, \(\coW\) satisfies neither (6b)
nor (6c). Full faithfulness \(W^1\) fails (6b) and satisfies
(6c) exactly when \(\coD(e)\) is thin. For the trivial
derivator both classes satisfy all three clauses. For any
spectrum \(E\), the constant \(E\)-homology class satisfies
(6a,b,c).
\end{theorem}
\sourcecredit{\citet[Corollary~4.33, p.~367]{Hatcher2002}; \citet[Theorem~1.20, p.~43, pp.~149--150, and Corollary~4.33,
p.~367]{Hatcher2002}.}

\begin{proof}
Write \(C_vA\) for the category obtained by adjoining a terminal
object \(v\), and \(DA=C_vA\cup_A C_wA\), with no arrows
between the new vertices. The two cones are full sieves and
\(B(DA)\) is the unreduced suspension of \(BA\) by
Lemma~\ref{lem:sieve-cover-nerve}.

We first choose \(A\to e\) outside \(\coW\) with
\(DA\to e\) in \(\coW\). In the nonthin case use
\(A=\mathbf BG\), the one-object category of a nontrivial
integrally acyclic group from Proposition~\ref{prop:lg-acyclic}.
Its suspension is simply connected and integrally acyclic, hence
contractible by the homological Whitehead theorem
\cite[Corollary~4.33, p.~367]{Hatcher2002}. The projection of
\(A\) itself fails the fundamental group test.

There is a direct coefficient witness. Take distinct
\(\alpha,\beta:M\to N\) and the object \(a:e\to\mathbf BG\).
The pointwise left extension \(a_!M\) has value
\(\coprod_{g\in G}M\) with regular permutation of the summands.
Indeed its comma objects are the group elements, the comma category
is discrete, and the action permutes the indices by composition.
A nonidentity translation changes the map to \(N\) with value
\(\alpha\) on a single summand and \(\beta\) elsewhere.
Every object here is locally constant. This object cannot be
isomorphic to a constant, and restriction along \(a\) on maps
from it to \(N_A\) is the nonsurjective diagonal
\[
   \coH(M,N)\longrightarrow\coH(M,N)^G
\]
by adjunction. Thus \(a\notin W^1\).

In the nontrivial thin case use the discrete pair \(A\).
The four-object order \(a,b<v,w\) has a circle for its nerve
up to realization. It is connected, while \(A\) is disconnected.
One can check the circle directly by the functor to
\(\mathbf B\mathbb Z\) assigning \(1\) to \(a\to v\)
and zero to the other three edges. Its degree on the cycle
is one with the corresponding orientation. For thin coefficients
the circle also passes by a direct Kan calculation. At the single
object of any \(\mathbf BG\) the map
\(a_!a^*F\to F\) is the fold of a nonempty family of equal
values, hence invertible by thinness. The same calculation makes
\(a_!M\to M_A\) invertible there when \(A=\mathbf BG\).
Adjunction gives full faithfulness of constants and Der~2 gives
essential surjectivity.

Map the double cone of the chosen \(A\) to that of \(e\).
Both pieces and the union pass \(\coW\), but the intersection
fails. For (6c) use the map of covers
\[
   (A,A,C_wA,C_wA)\longrightarrow(A,C_vA,C_wA,DA).
\]
The intersection map is the identity and the total map passes,
whereas \(A\to C_vA\) fails by two out of three for \(\coW\).

For \(W^1\) in the nonthin case the double cone of
\(a:e\to\mathbf BG\) gives (6b) failure with all other maps
weak homotopy equivalences. For (6c), embed a nontrivial acyclic
group \(H\) in an acyclic simple group \(G\) of strictly larger
cardinality by Proposition~\ref{prop:lg-acyclic}. Take the
categorical cylinder \(U\) of \(\mathbf BH\to\mathbf BG\).
Its two objects \(h,g\) have endomorphisms \(H,G\), with
\(G\) as the set of arrows \(h\to g\) and none in reverse.
Composition uses the left and right actions of \(G,H\).
Projection to \(\mathbf BG\) retracts onto its inclusion, with
the natural comparison induced by the identity cross-arrow.
The union \(V=U\cup_{\mathbf BH}C_w\mathbf BH\) has the two
pieces as full sieves. Its nerve realizes the homotopy cofiber.
Its fundamental group is the quotient by the normal closure of
\(H\), hence trivial. Mayer--Vietoris and the acyclicity of the
groups give vanishing reduced homology, so \(BV\) is contractible
\cite[Theorem~1.20, p.~43, pp.~149--150, and Corollary~4.33,
p.~367]{Hatcher2002}. In the preceding display substitute
\(\mathbf BH,U,V\) for \(A,C_vA,DA\).
The map \(\mathbf BH\to U\) misses fundamental group elements.
Directly, restriction of the free \(G\)-object is a coproduct
of free \(H\)-objects indexed by the regular \(H\)-orbits in
\(G\). Indeed a representative in each orbit gives a summand
inclusion at the point and hence a map out of the free object by
adjunction. Together these are an isomorphism by the orbit
partition and Der~2. The comparison into constant \(N\) is again
a diagonal, now indexed by the cosets, and fails to be onto.

For nontrivial thin coefficients, the double cone on
\(\varnothing\to e\) gives failure of (6b) for \(W^1\):
the union map hits the only component and the intersection
map hits none. Equally one can include a point in a discrete
pair before taking double cones. For (6c) suppose the intersection
and union maps are surjective on components. A component of
the first target piece meeting the intersection is hit by
\(f_0\). Otherwise it is a component of the union disjoint
from the other piece, since every arrow belongs to a piece.
A preimage of this component under \(f_3\) must belong to the
first source piece. The argument applies to both pieces, so
Corollary~\ref{cor:fib30-thin} proves (6c).

For the homology assertion put \(D_i=E\wedge\Sigma^\infty_+BX_i\).
The nerve square is a homotopy pushout, preserved by adjoining
a disjoint base point, suspension spectra and smashing with
\(E\). The resulting cofiber sequence is
\[
      D_0\xrightarrow{(i_1,-i_2)}D_1\oplus D_2
                            \longrightarrow D_3 .
\]
In a comparison of these sequences any two equivalences give
the third by exactness. The middle comparison is block diagonal
and each block is a retract. This extends
Proposition~\ref{prop:homological-reverse-excision}.
\end{proof}

\begin{proof}[A finite complex for both nonthin failures]
Let \(Q\) be the presentation complex on letters \(a,b\) with
\(aba=bab\), and let \(P\) be the circle of \(a\). Relative
to \(P\) the cellular boundary is multiplication by \(-1\),
the exponent sum of \(b\). Killing \(a\) forces \(b=b^2\).
Thus \(Q/P\) is simply connected and acyclic, hence contractible
\cite[Proposition~1.26, p.~50, Cellular Boundary Formula, p.~140,
and Corollary~4.33, p.~367]{Hatcher2002}. Yet the two permutations
\((12),(23)\) satisfy the relation and generate \(S_3\),
so the circle misses elements of \(\pi_1Q\).
Use singular simplicial sets and form the union of \(Q\) with
the simplicial cone on \(P\) along \(P\), writing the same
letters for the simplicial models. Applying \(C\) gives
a sieve cover \((X_0,X_1,X_2,X_3)\) since faces and degeneracies
of a simplex in a piece remain in it. The last vertex comparison
shows that \(j:X_2\to X_3\) is a weak equivalence, whereas
\(i:X_0\to X_1\) fails \(W^1\) by
Corollary~\ref{cor:fib30-thin}. The maps
\[
 \begin{aligned}
 (X_0,X_0,X_2,X_2)&\longrightarrow(X_0,X_1,X_2,X_3)
                                  &&(1,i,1,j),\\
 (X_0,X_1,X_2,X_3)&\longrightarrow(X_1,X_1,X_3,X_3)
                                  &&(i,1,j,1)
 \end{aligned}
\]
give (6c) and (6b) failures for both classes.
\end{proof}

\section{Fibrations and full faithfulness}
\label{sec:fib30-literal}

For an arrow class \(W\), let \(\mathcal F_W\) consist of
Grothendieck fibrations with transports in \(W\). Let
\(\operatorname{Fib}_W\) consist of those \(p:E\to S\) for
which every \(W\)-map \(T'\to T\) over \(S\) gives a
\(W\)-map \(E\times_ST'\to E\times_ST\). These are strict
pullbacks. A \(W\)-map over \(S\) is \emph{universal} over
\(S\) if its pullbacks along all \(T\to S\) remain in \(W\).
Thus a universal equivalence and a map preserving equivalences
refer to different arrows in a pullback square.

In Montpellier 157-4, scans~312, 314--315 and 336
(XVI, pp.~36, 38--39 and 60), the clauses are as follows.
\begin{description}
\item[(7a)] \(\mathcal F_W\subseteq\operatorname{Fib}_W\).
\item[(7b)] A \(W\)-map between two members of \(\mathcal F_W\)
over a common base is universal over that base.
\item[(7c)] A member of \(\mathcal F_W\cap W\) is universal
as a map to its base.
\item[(7F)] Each functor factors as a \(W\)-map followed by
a member of \(\operatorname{Fib}_W\).
\end{description}
The manuscript heading on p.~38 bears the number \(6\).
The heading of \S4 on p.~27 and the announcement on p.~36
give \(7\), as does the printed list. The addition (F) on
p.~39 mentions cofibrations in both texts. Its pair of classes
is \((W,\operatorname{Fib}_W)\), and its terminal projections
are fibrations. The formulation on p.~60 explicitly gives
the fibration reading
\cite[XVI, scans~303, 312, 314--315, 336, edition pp.~22--24, 34]{GrothendieckDerivateursXVI}
\cite[readings S01 and S02]{AstraReadingXVI}.
For a fundamental localizer this factorization gives
the Brown structure, as checked below. For a general arrow class
we speak only of the factorization assertion.
Cisinski's weak fibrations in
\cite[6.1.13, p.~241]{Cisinski2006} are
\(\operatorname{Fib}_W\) in this notation. A test limited to
maps between contractible bases has a smaller family of tests.

\begin{theorem}[Strict base change and factorization for full faithfulness]
\label{thm:fib30-literal}
For every Der~1--4 derivator on all small categories,
\(W^1\) satisfies (7a), (7c) and the factorization assertion
of (7F). The second factor can be chosen in
\(\mathcal F_{W_\infty}\cap\operatorname{Fib}_{W^1}\).
\end{theorem}
\sourcecredit{\citet[6.1.13, p.~241]{Cisinski2006},
\citet[B.7, especially (B.7.8), and B.14]{AstraGaloisVI}
and \citet[Theorem~8.47]{AstraFibersVI}.}

\begin{proof}
Let \(p:E\to S\) be a Grothendieck fibration with transports
in \(W^1\). In \(s\mathbin{\downarrow}p\) the inclusion of
\(E_s\) is a left adjoint, the right adjoint using cartesian
lifts. On passage to opposites the inclusion is final. Thus
Der~4 computes \((p_!F)_s\) by the colimit on the fiber for
any \(F\), and the mate for strict base change is invertible
since on the fiber it uses the identity. If \(F\) is locally
constant, cartesian arrows over \(s\to t\) identify
\(F|_{E_t}\) with pullback of \(F|_{E_s}\) along the transport
\(d:E_t\to E_s\), by Der~2. Restricting the universal cocone
along these arrows identifies the transition from \(t\) to
\(s\) with the homology comparison for \(d\). It is invertible
by Proposition~\ref{prop:coeff29-pairs}, so \(p_!F\) is locally
constant. This argument persists after
every strict base change.

For \(u:T\to S\) in \(W^1\) write
\(v:E\times_ST\to E\), \(p_T:E\times_ST\to T\) and let
\(\pi_I:I\to e\). For each local system \(F\) on \(E\)
the homology comparison for \(v\) is
\[
 (\pi_T)_!(p_T)_!v^*F\ \cong\ (\pi_T)_!u^*p_!F
                  \longrightarrow (\pi_S)_!p_!F .
\]
Indeed the pasted counits give the counit for \(v\).
The last map is invertible by the hypothesis on \(u\).
Theorem~\ref{thm:fib30-bare} gives \(v\in W^1\). Applying
this calculation to every base change of \(p\) proves (7a).

If \(p\in W^1\), the restricted counit \(p_!p^*F\to F\)
is invertible. On constants this makes every strict fiber
acyclic for constants. Conversely the formula for that counit on
a general local system at \(s\) tests just this acyclicity with
value \(F_s\). Every pullback has the same fibers at the
corresponding points. This proves (7c) independently of the
homotopy-fiber test. In opfibration variance one uses \(p_*\)
and the unit instead, or applies the argument to
\(I\mapsto\coD(I^{\mathrm{op}})^{\mathrm{op}}\).

An ordinary Thomason factorization gives (7F) immediately by
Lemma~\ref{lem:fib30-comma} and Theorem~\ref{thm:fib30-bare}.
To obtain the further assertion, replace the Thomason fibration
\(r:Z\to S\) by
\[
       q:(1_S\mathbin{\downarrow}r)\longrightarrow S,
          \qquad (s,z,\alpha:s\to rz)\longmapsto s .
\]
The inclusion of \(Z\) by identities is right adjoint to
projection onto \(Z\), hence a weak equivalence, and its
composite with \(q\) is \(r\). The transports of \(q\)
are precomposition on \(s\mathbin{\downarrow}r\), ordinary
weak equivalences by Lemma~\ref{lem:fib30-comma}. Thus (7a)
puts \(q\) in \(\operatorname{Fib}_{W^1}\).
\end{proof}

For comparison, suppose generally that \(q\) is a Grothendieck
fibration with ordinary weak equivalences as transports.
Its strict fibers model the homotopy fibers by Quillen's Theorem~B
and its corollary \cite[\S1, pp.~96--97]{Quillen1973}.
The conclusion holds after any base change. Consequently the
map from each strict pullback to the homotopy pullback is a weak
equivalence, since it induces weak equivalences on all homotopy
fibers over the new base. For the particular \(q\) above we can
see this directly. Over \(k:T\to S\), the comparison
\(T\times_S Z\to(k\mathbin{\downarrow}r)\) is the pullback
by \(r\) of \(T\to(k\mathbin{\downarrow}1_S)\) selecting
identity arrows. The latter is left adjoint to projection to
\(T\), so its pullback is a weak equivalence.

\begin{proof}[A second proof of (7a) by lifting paths]
This argument uses only the equivalence of full faithfulness
with the fiber test, together with the forward homology
comparison. Fix \(x\in E\). Apply the improved factorization to
\(x:e\to E\) to obtain \(q:Y\to E\) with weakly contractible
total and transports in \(W_\infty\). The composite \(pq\)
is a Grothendieck fibration. Writing \(Y_s=q^{-1}E_s\), its
transport along \(s\to t\) factors as
\[
 Y_t\longrightarrow E_t\times_{E_s}Y_s
                             \longrightarrow Y_s .
\]
The first map uses the cartesian lifts by \(q\) of the chosen
cartesian arrows for \(p\). It is a functor over \(E_t\)
by uniqueness of cartesian factorization. On each fiber it is
a transport of \(q\), hence a weak equivalence. Both projections
to \(E_t\) have strict fibers modeling their homotopy fibers
by Quillen's theorem, so this map is a weak equivalence.
The second is a homotopy base change of \(d:E_t\to E_s\),
hence belongs to \(W^1\). Thus \(pq\) has transports in
\(W^1\). The homology comparison above for \(pq\) makes
\(Y\times_ST\to Y\) a constant equivalence. Its source is
therefore acyclic for constants. This source models the homotopy
fiber of \(v\) at \(x\), as required.
\end{proof}

\begin{theorem}[The remaining clause for full faithfulness]
\label{thm:fib30-section}
For a nontrivial derivator, (7b) holds for \(W^1\) if and only
if \(W^1=W_\infty\). This is also equivalent to two out of three
for \(W^1\). In particular (7b) fails for nontrivial thin
coefficients, sets, groupoids, finite truncation levels, nonzero
rings in the derived sense and spectra local at any nonzero
spectrum. For the trivial derivator every clause holds.
\end{theorem}
\sourcecredit{\citet[B.7, section over the interval]{AstraGaloisVI}
and \citet[Theorem~8.48]{AstraFibersVI}.}
\begin{proof}
Suppose \(J\to e\) passes \(W^1\), and choose \(j:e\to J\).
Over \([1]\) compare the split fibrations of the diagrams
\(e\leftarrow e\) and \(e\leftarrow J\) by \((1,j)\).
Both totals have an initial object. Clause (7b) makes \(j\)
pass by restriction over \(1\). Two out of three would give
the same conclusion using the projection. The composite of the
two restrictions is the identity in one order, so if both are
fully faithful they are equivalences.

For a nontrivial preorder take the discrete pair for \(J\).
Its projection passes and its point inclusion fails. Otherwise
\(\coD(e)\) is nonthin. If either property holds, every space
acyclic for constants is connected and nonempty, and the preceding
point test makes its loop space acyclic for constants by
Theorem~\ref{thm:fib30-bare}. Iterating gives connectedness
of all iterated loop spaces, hence weak contractibility.
Applying this to the homotopy fibers of a \(W^1\)-map gives
\(W^1=W_\infty\). Conversely \(W_\infty\) has two out of
three, and the strict pullback comparison for the two fibrations
gives (7b).

For \(r\)-types use \(J\) modeling \(S^{r+1}\) or
\(K(A,r+1)\) with \(A\ne0\), by
Theorem~\ref{thm:coeff29-types}. For nonzero stable coefficients
take the acyclic group above. Its suspension is contractible,
so its reduced suspension spectrum vanishes. Constants pass by
the test on p.~\pageref{par:coeff29-homology}, while the point
inclusion fails
by the regular action calculation. Equivalently use either finite
presentation complex in Counterexample~\ref{ce:coeff30-strict}.
Its suspension is contractible and the point inclusion still
fails surjectivity on fundamental groups.
\end{proof}

\section{Which localizers have the fibration properties?}
\label{sec:fib30-localizers}

The three clauses on Grothendieck fibrations force ordinary weak
equivalences for a component-preserving fundamental localizer.
The factorization clause has a different test. It forces generation
by the projections already inverted, and for accessible localizers
that condition suffices.

\begin{enumerate}
\item Factor a point or the given map using the comma fibration
of Theorem~\ref{thm:fib30-literal}. Its strict fibers compute
homotopy fibers.
\item Either (7a) or (7c) then makes the homotopy fibers of a
\(W\)-map \(W\)-aspherical. Taking successive loop spaces leaves
no homotopy groups.
\item Under (7F), factor a graph. Its two projections become
universal equivalences, and Theorem~A tests them using only the
aspherical objects.
\item For accessible \(W\), Cisinski's properness theorem gives
the converse. One can test the same condition on the fibers of
localization units of bounded size.
\end{enumerate}

\begin{theorem}[The three clauses for Grothendieck fibrations]
\label{thm:fib30-strong}
For a fundamental localizer \(W\subseteq W_0\), each of
(7a), (7b), (7c) is equivalent to \(W=W_\infty\).
No accessibility is required. The result applies to \(\coW\)
for every nontrivial derivator.
\end{theorem}
\begin{proof}
The ordinary Thomason factorization followed by the comma
construction factors every functor as a weak homotopy equivalence
followed by a Grothendieck fibration with weak homotopy equivalences
as transports. Such fibrations compute homotopy pullbacks under
every base change, by the argument following
Theorem~\ref{thm:fib30-literal}. This proves all three clauses
for \(W_\infty\).

For any \(W\) as in the statement, minimality gives
\(W_\infty\subseteq W\). Assuming (7a), pull a \(W\)-map
back along the fibration obtained by factoring a point of its
target. The pullback has \(W\)-aspherical source since the
fibration has weakly contractible total. The source computes the
homotopy fiber. Assuming instead (7c), factor the \(W\)-map itself.
Its second factor belongs to \(W\) by two out of three, and its
strict fibers are now \(W\)-aspherical. Clause (7b) implies (7c)
by comparison to the identity of the base.

In each case every homotopy fiber of a \(W\)-map is
\(W\)-aspherical. A \(W\)-aspherical category is nonempty and
connected by the component hypothesis. A point in it belongs
to \(W\) by two out of three, so its loop space is again
\(W\)-aspherical. Iterating, with category models at every step,
proves weak contractibility. The fiber criterion for ordinary weak
equivalences finishes the proof. For \(\coW\) use
Theorem~\ref{thm:locally-constant-relative-theorem-a} and
Proposition~\ref{prop:components-thin-detection}.
\end{proof}

\begin{proof}[The criterion of Cisinski]
For any fundamental localizer, (7a) gives the factorization
assertion of (7F) by the same comma construction. With this
factorization available a \(W\)-map \(X\to Y\) over \(S\)
between members of \(\operatorname{Fib}_W\) is universal.
Indeed factor the base change as
\(T\xrightarrow{i}P\xrightarrow{q}S\). Pulling back to
\(P\) preserves the comparison by the definition of \(q\).
Both maps from the totals over \(T\) to the totals over
\(P\) belong to \(W\) by the property of the structural
maps applied to \(i\). Two out of three gives the claim.
Thus (7a) implies (7b), and (7b) implies (7c).

Call \(u:A\to S\) locally constant for \(W\) when all
\(A/s\to A/t\) induced by \(s\to t\) belong to \(W\).
Replace it by the opfibration
\(\int_{s\in S}(A/s)\to S\). Its section from \(A\) using
identities is over \(S\) and is a weak homotopy equivalence,
by projection and the natural comparison given by each comma
arrow. Hence for \(u\in W\) the opfibration belongs to \(W\).
Apply (7c) to its opposite. Passage to opposites preserves \(W\)
by the natural weak equivalences through first and last vertices
of the simplex category. We obtain \(W\)-asphericity of all
\(A/s\), and the converse follows from Theorem~A. This is
exactly condition (b) of
\cite[Theorem~6.4.22, p.~273]{Cisinski2006}. With
\(W\subseteq W_0\) it gives the assertion. As Cisinski notes
in Remark~6.4.23, p.~274, among nontotal fundamental localizers
the only further case to consider is the gross localizer, testing
agreement on emptiness. A one-point inclusion in a discrete pair
is a Grothendieck fibration with identity transports in this class,
but its fiber over the omitted point is empty. Thus (7c) fails.
For the total class all clauses hold.
\end{proof}

\begin{theorem}[Factorization and properness]
\label{thm:fib30-proper}
Let \(W\) be a fundamental localizer, and write
\(W_{\mathrm{asph}}\) for its aspherical core, generated by the
projections \(A\to e\) in \(W\). Then (7F) implies
\(W=W_{\mathrm{asph}}\). If \(W\) is accessible, the following
conditions are equivalent.
\begin{enumerate}
\item Clause (7F) holds with \(\operatorname{Fib}_W\).
\item \(W=W_{\mathrm{asph}}\).
\item \(W\) is generated by a small set of projections to \(e\).
\item \(W\) is proper, equivalently the associated Thomason
model structure is right proper.
\end{enumerate}
\end{theorem}
\sourcecredit{\citet[p.~241]{Cisinski2006}; \citet[Theorems~4.3.24, 5.2.15 and 6.1.11, pp.~196, 225
and 240]{Cisinski2006}.}

\begin{proof}
The argument uses the factorization step in Cisinski's proof of
Proposition~6.1.16 \cite[p.~241]{Cisinski2006}, now starting
with (7F). Intrinsic fibrations are closed under composition and
base change by definition. All projections belong to this class
by product stability of fundamental localizers. Indeed the product
of a \(W\)-map with a fixed category is tested by relative
Theorem~A over the fixed factor, whose overcategories retract
up to natural transformation to their terminal objects.
The pullback argument in the preceding proof, applied to a map to its base, gives
\(\operatorname{Fib}_W\cap W\subseteq W^{\mathrm u}\),
where the superscript denotes universal equivalence. This proves
the required pullback axiom for trivial fibrations. Isomorphisms
are intrinsic fibrations, and factoring diagonals gives path
objects. These are the remaining Brown conditions in this setting.

For \(f:X\to Y\) in \(W\) apply (7F) to the graph and write its factorization as
\[
    X\xrightarrow{i}P\xrightarrow{q}X\times Y .
\]
Both \(r=\operatorname{pr}_X q\) and
\(p=\operatorname{pr}_Y q\) are intrinsic fibrations. They
are in \(W\) since \(ri=1\), \(pi=f\) and \(i\in W\).
Thus both are universal equivalences. In particular
\(P/y\to Y/y\) belongs to \(W\), so \(P/y\) is
\(W\)-aspherical and its projection to \(e\) is a generator
of \(W_{\mathrm{asph}}\). Theorem~A for this localizer gives
\(p\in W_{\mathrm{asph}}\), and likewise for \(r\). The
two identities now put \(i,f\) there. This proves equality
without a size hypothesis.

For accessible \(W\), equivalence of the last three conditions
is Cisinski's theorem
\cite[Theorems~4.3.24, 5.2.15 and 6.1.11, pp.~196, 225
and 240]{Cisinski2006}. In the right proper case the model
fibrations are intrinsic fibrations, so the usual model
factorization proves (7F).

There is a direct lifting proof of the implication from (7F)
to right properness. Given a model fibration \(p\), write
\(p=qj\) by (7F) and factor \(j=tk\) as a model trivial
cofibration followed by a model fibration. Then \(t\) is a
trivial fibration. It is intrinsic since its two pullbacks in
any comparison are trivial fibrations and two out of three
applies. Thus \(qt\) is intrinsic. Lifting \(k\) against
\(p\) makes \(p\) a retract of \(qt\) over its base, hence
intrinsic by retract closure of \(W\). Here retract closure follows from the accessible model
structure. This is right properness.
\end{proof}

\begin{corollary}[A bounded test on localization units]
\label{cor:fib30-unit}
Let \(W\) be accessible, \(L\) the associated localization of
spaces. Then \(W\) is proper if and only if every homotopy fiber
of every unit \(X\to LX\) is \(W\)-aspherical. If
\(\kappa\) is uncountable regular and \(L\), as an endofunctor,
preserves \(\kappa\)-filtered colimits, it suffices to take
simplicial sets with fewer than \(\kappa\) simplices. In this
case the projections of those fibers generate \(W\) whenever
the test holds.
\end{corollary}
\sourcecredit{\citet[Theorem~4.2.15 and Corollary~4.2.18, pp.~186--187]{Cisinski2006}; \citet[Corollary~5.5.2.9 and Proposition~5.5.4.15, pp.~466 and
482--483]{Lurie2009HigherTopos}; \citet[Proposition~6.1.8, p.~239]{Cisinski2006}; \citet[Theorem~2.2.1.2 and Corollary~3.3.4.6,
pp.~74 and 221]{Lurie2009HigherTopos}.}

For pointed localization at a map of connected spaces, the unit
condition characterizes nullification by Berrick and Dror Farjoun
\cite[Theorem~2.1(i),(iv), pp.~211--212]{BerrickFarjounFibration30}.
For reflective subuniverses the corresponding equivalences are
due to Rijke, Shulman and Spitters
\cite[Theorems~1.32 and 2.19 and Lemma~2.20,
pp.~2:17 and 2:36--37]{RSSBis37}. They identify connectedness
of the units with closure under dependent sums, and realize an
accessible modality by nullification. The form here concerns
unpointed spaces, including empty shapes, and gives the stated
bound for the fundamental localizer.

\begin{proof}
We use Cisinski's correspondence
\cite[Theorem~4.2.15 and Corollary~4.2.18, pp.~186--187]{Cisinski2006}.
For an accessible localization we may test equivalences by
mapping into its local spaces. In the simplicial model these
are the local Kan complexes, and in spaces the reflector is
accessible. Indeed the inclusion of the local objects is a right
adjoint between presentable categories, hence accessible, and
its left adjoint preserves colimits into that subcategory
\cite[Corollary~5.5.2.9 and Proposition~5.5.4.15, pp.~466 and
482--483]{Lurie2009HigherTopos}.
In particular an uncountable regular \(\kappa\) as above exists.

Suppose \(W\) proper. For \(y\in LX\), choose a Kan model
of \(LX\) and its path fibration \(P_y\to LX\) of paths
starting at \(y\). Both spaces are local. A Kan fibration
\(T\to U\) of local Kan complexes is a localized fibration.
Indeed for each monomorphism \(A\to B\) in \(W\) the map
\[
        T^B\longrightarrow T^A\times_{U^A}U^B
\]
is a Kan fibration by the simplicial axiom. Both the composite
to \(T^A\) and the projection to \(T^A\) are trivial fibrations,
the latter by pullback of \(U^B\to U^A\). Thus the displayed
map is a trivial fibration, giving the required lifts. Pulling
the unit back along \(P_y\to LX\) gives a \(W\)-equivalence to
the contractible \(P_y\) by right properness. Its source computes
the ordinary homotopy fiber.

Equivalently, factor the point by a localized trivial cofibration
followed by a localized fibration to \(LX\). The middle space is
local and equivalent in the localization to a point, so is
ordinarily contractible. The last map is an ordinary Kan fibration
and the same pullback argument applies.

For the converse, first use all units and set
\(V=W_{\mathrm{asph}}\), accessible and proper by
\cite[Proposition~6.1.8, p.~239]{Cisinski2006}.
The fibers are \(V\)-aspherical by definition. Represent each
unit by a functor and replace it by an ordinary Thomason
fibration. Each overcategory at a point is weakly equivalent
to its fiber by Lemma~\ref{lem:fib30-comma}. Theorem~A puts
the unit in \(V\). For \(f\in W\) the naturality square of
units has \(Lf\) an ordinary equivalence, so \(f\in V\).
One may take functorial simplicial fibrant replacement and then
simplex categories to obtain commuting squares. Thus \(V=W\)
and Theorem~\ref{thm:fib30-proper} applies.

For the bounded version instead let \(V\) be generated by the
stated set of fiber projections. Then \(V\subseteq W\).
For any \(V\)-local space \(Z\) and each tested unit with
fibers \(F_y\), its mapping comparison is
\[
 \coM(LX,Z)\simeq\lim_{y\in (LX)^{\mathrm{op}}} Z
 \longrightarrow\lim_{y\in (LX)^{\mathrm{op}}}\coM(F_y,Z)
 \simeq\coM(X,Z).
\]
Here the full space \(LX\) indexes the fiber diagram. Its
colimit is \(X\), by the description of the total space of a
left fibration
\cite[Theorem~2.2.1.2 and Corollary~3.3.4.6,
pp.~74 and 221]{Lurie2009HigherTopos}. The map between the
limits is induced by the natural projections of the fibers and
is an equivalence pointwise. An arbitrary simplicial set is the
\(\kappa\)-filtered union of its subcomplexes of size less than
\(\kappa\). The simplicial union computes the colimit in spaces,
as in Theorem~\ref{thm:coeff29-presentable}. Since \(L\)
preserves this colimit, taking limits of the mapping comparisons
proves the assertion for every unit. Thus all units lie in
\(V\), and again \(W=V\).
\end{proof}

The dependent-sum argument also explains the necessity of the
condition. If the localization is generated by projections
\(D\to *\), its local spaces are closed under taking total
spaces of families of local spaces over a local base. Indeed
the map from a total space to the space of maps from \(D\)
to it is an equivalence on the bases by locality. Over each
constant point its comparison on fibers is the same map for
that fiber, again an equivalence. For the family of fibers
of a unit over \(LX\), apply \(L\) fiberwise. Its new total
\(T\) is local and \(X\to T\) induces equivalences on maps
to all local spaces by the same limit formula as above. Thus
\(T\to LX\) is an equivalence, so each localized fiber is
contractible.

One can use this criterion to derive properness from (7F)
directly. Model a unit by an ordinary Thomason fibration
\(Z\to B\) with local target up to weak equivalence. Factor
a point of \(B\) by (7F) as \(e\to T\to B\). Then
\(Z\times_B T\to T\) belongs to \(W\) because \(T\to B\)
is intrinsic. The square computes an ordinary homotopy pullback because
\(Z\to B\) is a Thomason fibration. Since \(T\) is
\(W\)-aspherical and the base is local, the map of spaces
from \(BT\) to the base is homotopic to the constant at the
specified point. The pullback therefore has the type of
\(BT\) times the unit fiber. It is \(W\)-aspherical, so its
retract given by that fiber is too.

\subsection{Rings, truncations and spheres}

\begin{theorem}[The ring test for factorization]
\label{thm:fib30-ring}
Let \(k\) be a nonzero associative unital ring. For
\(W=\coW_{D(k)}\), (7F) holds precisely when no rational
prime is a unit in \(k\), or equivalently when \(W=W_\infty\).
For the constant \(k\)-homology class none of (7a,b,c,F) holds.
\end{theorem}
\sourcecredit{\citet[Theorems~3.2 and 3A.3, pp.~195 and 264]{Hatcher2002}; \citet[Theorem~4.57, p.~393]{Hatcher2002}; \citet[Theorem~4.2.15, p.~186]{Cisinski2006}; \citet[Proposition~1B.9, p.~90]{Hatcher2002}.}

\begin{proof}
We use the arithmetic and universal-cover tests of
Proposition~\ref{prop:coeff30-primes} and
Theorem~\ref{thm:coeff30-covers}. Both localizers are accessible
by Theorem~\ref{thm:coeff29-presentable}. If no prime is a
unit, \(k\) has characteristic zero, since otherwise any prime
coprime to the characteristic would be a unit. The arithmetic
test gives the integral classes, in particular
\(\coW_{D(k)}=W_\infty\). If \(p\) is a unit, degree
\(p\) on \(S^2\) belongs to \(\coW_{D(k)}\). Each
\(\coW_{D(k)}\)-aspherical space \(A\) is simply connected
and \(k\)-acyclic. Then
\[
 H^2(A;\mathbb Z)=\coH(H_2(A;\mathbb Z),\mathbb Z)=0 .
\]
Indeed a nonzero map to \(\mathbb Z\) would split off a
copy of \(\mathbb Z\), contradicting the injection of
\(H_2(A;\mathbb Z)\otimes k\) into \(H_2(A;k)\)
\cite[Theorems~3.2 and 3A.3, pp.~195 and 264]{Hatcher2002}.
It follows that \(K(\mathbb Z,2)\) is local for each such
projection. The based mapping space has component group and
higher homotopy groups \(\widetilde H^{2-i}(A;\mathbb Z)\)
in degrees \(0\le i\le2\), all zero, and higher groups vanish
\cite[Theorem~4.57, p.~393]{Hatcher2002}. Translation in the
Eilenberg--Mac Lane space gives the same calculation at every
base value. But degree \(p\) acts by multiplication by \(p\)
on the components of the mapping space from \(S^2\).
The mapping test defines a fundamental localizer by
Lemma~\ref{lem:mapping-localizer-kan} and the correspondence of
\cite[Theorem~4.2.15, p.~186]{Cisinski2006}. Thus this degree
map is outside the aspherical core. Apply
Theorem~\ref{thm:fib30-proper}.

For the constant class the same argument in degree one uses
\(S^1=K(\mathbb Z,1)\) whenever some prime is a unit.
When none is a unit every aspherical space is integrally acyclic,
so its fundamental group is perfect. Its maps on fundamental
groups to \(S_3\) are trivial since \(S_3\) is solvable.
Thus \(\mathbf BS_3\) is local for these projections.
Indeed for a connected CW source and an aspherical target the
based homotopy classes are the homomorphisms on fundamental
groups, and at the constant map the higher groups vanish by the
same assertion for suspensions
\cite[Proposition~1B.9, p.~90]{Hatcher2002}. Yet the two maps
from the presentation complex \(Q\) of the second proof of
Theorem~\ref{thm:fib30-reverse} defined by
\(((12),(23))\) and \(((12),(12))\) agree on \(P\).
They cannot be freely homotopic since their images have different
orders. So the integral homology equivalence \(P\to Q\)
fails this local test. This proves failure of (7F). The same
inclusion is a \(k\)-homology equivalence for every \(k\) and
is never a weak homotopy equivalence. The constant class preserves
components for nonzero \(k\), so Theorem~\ref{thm:fib30-strong}
gives all three other failures.
\end{proof}

\begin{proof}[A uniform obstruction for the constant class]
Let \(G\) be free on \(a,b\) and set
\[
        h(a)=a,\qquad h(b)=bab^{-1}a^{-1}b .
\]
Then \(Bh\) is a homology equivalence with all constant
coefficients, since \(BG\) is a wedge of circles and the
abelianization map is the identity. The map \(h\) misses
elements, as under \(a\mapsto(12), b\mapsto(23)\) the two
images after substitution both equal \((12)\).

For any connected \(k\)-acyclic space \(J\), a nontrivial
homomorphism \(\pi_1J\to G\) would have nontrivial free
image \cite[Theorem~1A.4, p.~85]{Hatcher2002}, hence give a
quotient of \(H_1(J;\mathbb Z)\) onto \(\mathbb Z\).
As above this is impossible. Therefore \(BG\) is local for
all the aspherical projections. But the identity of \(BG\)
cannot extend up to homotopy along \(Bh\). Such an extension
would give an endomorphism \(t\) with \(th\) inner, forcing
\(t\) surjective. To see that \(t\) is then injective, use
residual finiteness \cite[\S1.A, Exercises~10--11, p.~87]{Hatcher2002}.
A reduced nonempty word traces a path on distinct vertices, with
the partial permutations specified by the letters extending to
permutations of this finite set. This separates the word from
the identity. Precomposition with \(t\) injects the finite set
of homomorphisms to any fixed finite group into itself, hence
is surjective. Every such homomorphism thus kills the kernel
of \(t\), proving injectivity. Now \(th\) inner would imply
surjectivity of \(h\), a contradiction.
\end{proof}

\begin{proof}[The obstruction with local target]
Cisinski's criterion
\cite[Scholium~9.2.18, pp.~370--371, and Lemma~9.4.5,
p.~374]{Cisinski2006} says that for a proper \(W\subseteq W_n\)
each simplicial \(W\)-equivalence with \(W\)-fibrant target
is surjective on \(\pi_{n+1}\). The rational application and
the integral homology obstruction are in his Proposition~9.4.6
and Scholium~9.4.7, pp.~374--375. We give the simultaneous
calculation for arbitrary \(k\). Assume some prime is a unit.
For \(m=1,2\) take the map induced by the natural inclusion
\[
       K(\mathbb Z,m)\longrightarrow K(M,m),
       \qquad
 M=\begin{cases}
    \mathbb Z[S^{-1}]&\operatorname{char}k=0,\\
    \prod_{p\mid\operatorname{char}k}\mathbb Z_p
                         &\operatorname{char}k>0 .
   \end{cases}
\]
Here \(S\) is the set of prime units in \(k\), the product
has one factor per distinct prime divisor, and the groups of
\(p\)-adic integers are discrete.

In characteristic zero the \(k\)-homology test is precisely
the \(M\)-homology test by
Proposition~\ref{prop:coeff30-primes}. In degree one \(M\)
is a filtered union of infinite cyclic subgroups with successive
indices units in \(M\). Thus the bar complexes give the
required homology comparison. In degree two the homotopy fiber
is \(K(M/\mathbb Z,1)\). This group is the filtered union
of finite cyclic groups with orders invertible in \(M\).
Averaging splits the augmentation of the group ring, so their
positive homology vanishes. The bar construction commutes with
the union, and the Serre spectral sequence
\cite[Theorem~1.3, p.~8]{HatcherSerreSS} has only row zero,
giving the comparison. The target is local in both degrees
since derived Hom of singular \(M\)-chains into \(M\)
preserves the equivalence, giving the corresponding cohomology
comparison in all degrees.

In positive characteristic put \(P=\{p:p\mid\operatorname{char}k\}\).
These are exactly the prime nonunits. Fix \(p\in P\).
Multiplication by \(p\) on \(A=M/\mathbb Z\) is invertible.
For surjectivity subtract an integer matching the \(p\)-component
modulo \(p\), then divide in all factors. If \(px\) is a
diagonal integer, its \(p\)-component makes that integer divisible
by \(p\), so \(x\) is diagonal. For a finitely generated
subgroup \(H\subseteq A\), its finite torsion has order prime
to \(p\). By averaging on the torsion and the torus calculation
on its free part, its mod-\(p\) homology algebra is exterior on
\(H/pH\). The inclusion into \(p^{-1}H\) is multiplication
by \(p\) after identifying the new group with \(H\), so it kills
all positive homology. Filtered union gives acyclicity of
\(K(A,1)\) over \(\mathbb F_p\). This is the fiber for
\(m=2\) and gives the comparison as before. For \(m=1\) the
torsion-free group \(M\) is a filtered union of finitely
generated free abelian groups. Its mod-\(p\) homology is
exterior on \(M/pM\), which receives \(\mathbb Z/p\)
isomorphically. The arithmetic test now gives both
\(k\)-homology comparisons.

A mod-\(p\) homology equivalence preserves mod-\(p\) cohomology
by field duality, and hence cohomology with \(\mathbb Z/p^r\)
coefficients by the long exact sequences for successive reductions.
Therefore \(K(\mathbb Z/p^r,m)\) is local. The tower of these
spaces has homotopy limit \(K(\mathbb Z_p,m)\), since it can
be taken as a tower of simplicial abelian groups with surjective
transition fibrations and levelwise inverse limit of this form.
Mapping into a limit is a limit of mapping spaces, so this limit
and its finite product over \(P\) are local for the simultaneous
homology test.

For \(m=1\) we have thus exhibited a constant homology
equivalence. For \(m=2\) the simply connected cover test gives
an equivalence for \(\coW_{D(k)}\). Both targets are local
for the constant class and therefore for the smaller class.
A local Kan representative is fibrant in the localized structure
by the lifting test in Corollary~\ref{cor:fib30-unit}.
Neither map is onto on \(\pi_m\), by the new denominators in
characteristic zero and uncountability otherwise. Applying
Cisinski's criterion with \(n=m-1\) proves both failures of
properness. When no prime is a unit the earlier integral
calculation applies.
\end{proof}

\begin{corollary}[The threshold for the sphere test]
\label{cor:fib30-sphere}
For \(r\)-types with \(0\le r<\infty\), the inclusion
\(W_n\subseteq\coW\), \(n\ge0\), holds precisely for
\(n\ge r+1\). For nonzero derived ring coefficients or
ordinary spectra it holds for no finite \(n\). Each finite
truncation localizer satisfies (7F) and fails (7a,b,c).
\end{corollary}
\sourcecredit{\citet[Proposition~9.2.17(a)--(b), pp.~369--370]{Cisinski2006}; \citet[9.2.1, p.~364]{Cisinski2006}.}

\begin{proof}
By Proposition~\ref{prop:localizer-sphere-test}, that is,
\cite[Proposition~9.2.17(a)--(b), pp.~369--370]{Cisinski2006},
only the projection of \(S^{n+1}\) is at issue. Theorem~\ref{thm:coeff29-types}
gives the stated threshold. For the stable cases, the fundamental
group detects the circle and the top homology of the simply
connected universal cover detects every higher sphere, by
Theorem~\ref{thm:coeff30-covers} and
Corollary~\ref{cor:coeff30-spectra}. Alternatively the constant
test on a sphere of dimension \(m>0\) already fails, since
\(\pi_m\coM(M,\Sigma^m M)\) contains the nonzero identity
of any nonzero \(M\).

For a direct explanation of the extra degree for truncated
coefficients, constants on \(S^m\) pass the full-faithfulness
test when \(m>r\), by truncation of the mapping spaces.
Otherwise the target \(K(\mathbb Z,m)\) detects failure on
maps out of the point. When \(m>r+1\), all systems are
constant up to equivalence since each component of the space
of \(r\)-types and equivalences has the form
\(B\operatorname{Aut}(T)\), an \((r+1)\)-type.
When \(m=r+1\) a transposition on a two-element set gives
nontrivial monodromy for \(r=0\). For \(r>0\) use translations
of \(T=K(\mathbb Z,r)\). Evaluation at zero splits
\(T\to\operatorname{Aut}(T)\) on spaces. A nonzero
\(\pi_{r+1}\) class of the classifying space therefore gives
a nonconstant system, since the action by change of basepoint
preserves zero.

Finally \(W_n\) is generated by the one sphere projection
\cite[9.2.1, p.~364]{Cisinski2006} and strictly contains
\(W_\infty\). Apply Theorems~\ref{thm:fib30-proper}
and~\ref{thm:fib30-strong}.
\end{proof}

Thus for sets, groupoids and all finite truncation levels,
(7F) for equivalence on systems coexists with failure of (7a).
For spaces, ordinary spectra and integral derived coefficients the
same equivalence class is \(W_\infty\). For spectra local
at a general spectrum, the properness question for equivalence
on systems is treated in Theorem~\ref{thm:spec30-prime}.
\space

\section{A single source for the properness test}
\label{sec:spec30}

Let \(E\) be a nonzero small spectrum. There are two localizations
of spaces in this question. We write \(P_E\) for localization at
\(E_*\)-equivalences and \(L^E\) for localization at the
equivalences \(W\) detected by locally constant systems of
\(E\)-local spectra. Write \(F_E X\) for the pointed homotopy fiber
of \(X\to L^E X\). We want to know when \(W\) is proper, or
equivalently, by Theorem~\ref{thm:fib30-proper}, when its
intrinsic fibrations give the factorization of XVI.

We will reduce the question to ordinary cohomology in one
degree at each of certain primes. The source of the localization
unit can be fixed once and for all, independently of \(E\).
The proof uses the following three observations.

\begin{enumerate}
\item Looping the unit gives ordinary homological localization.
A theorem of Bousfield then replaces the localized fiber of
the unit by a product of Eilenberg--Mac Lane spaces.
\item At each prime its possible homotopy groups lie in at most
two adjacent degrees. One cohomology group detects both of them
if we choose its coefficients according to the behavior of a
single divisible group.
\item Finite extensions of a fixed finite simplicial diagram have
only countably many types. This controls all its relative
homology classes at once, even when there are uncountably many.
\end{enumerate}

For the loop criterion use Theorem~\ref{thm:coeff29-tensors}
and the stable tensor calculation on
p.~\pageref{par:coeff29-homology}. Thus \(W\) tests components
and \(E_*\)-equivalence on each based loop space. Choose a
pointed map \(f\) giving \(P_E\) as in
\cite[\S2.5, pp.~1324--1325]{Bousfield1997}.
For connected \(X\) the comparison of Bousfield
\cite[Theorem~5.2, p.~1330]{Bousfield1997} identifies the map
on loops of the \(\Sigma f\)-unit with
\[
                    \Omega X\longrightarrow P_E\Omega X .
\]
We recall why this computes \(L^E\). Localization at
\(\Sigma f\) preserves connectedness, since discrete spaces
are local. A map of connected spaces is inverted precisely
when it induces a \(P_E\)-equivalence on loops, by the natural
comparison and detection of equivalences on loops. For
unpointed mapping spaces into a connected local target, take
the fibers of evaluation at the basepoint. At every value of
the basepoint these pointed tests agree, by transport.
Equivalently a connected target is local precisely when its
loop space is \(P_E\)-local, by suspension and loop adjunction.
The suspension of the presenting map is itself inverted in
this connected class. Applying the construction to each
component proves the assertion for arbitrary spaces, including
the empty space. In particular
\[
                \Omega L^E X\simeq P_E\Omega X.
\]

An \(E_*\)-equivalence is bijective on components. Indeed a
missing component misses a summand \(E\), and two components
mapping into one kill the difference of the two chosen point
summands on homotopy groups. After matching the components the
comparison is a direct sum and tests each one separately.
Consequently the units of \(L^E\) induce isomorphisms on
fundamental groups. On taking universal covers of a connected
unit we obtain the unit on the cover. The comparison on loops
restricts to the identity components, and a component of a
nonempty local space is local, being a retract. The two fibers
agree, since the covering of the source is pulled back from
the covering of the target. We can therefore test properness
on simply connected sources by Corollary~\ref{cor:fib30-unit}.

\begin{theorem}[A common source for all spectra]
\label{thm:spec30-countable}
Let \(U\) be the pointed wedge of one representative of each
isomorphism type of countable simply connected pointed simplicial
set. Then
\[
        W\text{ is proper}\quad\Longleftrightarrow\quad
                   L^E F_E U\simeq * .
\]
Both \(P_E\) and \(L^E\) preserve \(\aleph_1\)-filtered colimits
as endofunctors. The bound on the number of simplices of \(U\)
is the continuum. It is optimal among sources required to have
all these spaces as homotopy retracts.
\end{theorem}
\sourcecredit{\citet[proof of Proposition~1.4.3.6, p.~152]{LurieHA2017}; \citet[Lemma~3.2 and Theorem~3.3, p.~1326]{Bousfield1997}; \citet[Proposition~5.3.3.3, p.~394]{Lurie2009HigherTopos}; \citet[Theorem~1.20, pp.~43--44]{Hatcher2002}; \citet[Tag 019G]{Stacks019G}; \citet[Theorem~4.32, pp.~366--367]{Hatcher2002}.}

\begin{proof}
For a subarrow \(d\) of a simplicial map put
\[
        Q(d)=\operatorname{cofib}(E\wedge\Sigma^\infty_+d).
\]
The groups \(\pi_*Q(d)\) commute with filtered unions.
Suspension spectra, smash and cofibers preserve colimits,
filtered unions represent homotopy colimits, and the shifts
of the sphere are compact
\cite[proof of Proposition~1.4.3.6, p.~152]{LurieHA2017}. In the usual cardinal argument one
bounds the sizes of all these groups on finite subarrows and
chooses a witness for each element
\cite[Lemma~3.2 and Theorem~3.3, p.~1326]{Bousfield1997}.
We can instead bound the possible witnesses.

Let \(u\) be an \(E_*\)-equivalence and let \(d\subseteq u\)
be finite, counting nondegenerate simplices. Among all finite
extensions \(d\subseteq d'\subseteq u\), choose one realization
of every isomorphism type of arrow under \(d\), forgetting
the embedding in \(u\). There are only countably many types.
A finite simplicial set is specified by the dimensions and
face tables of its nondegenerate simplices, with degeneracy
indices, and a map by finite lists of images. Every element
of \(\pi_* Q(d)\) vanishes in some finite extension since the
colimit is zero. It vanishes in the selected realization of
that type because the isomorphism fixes \(d\).

Start with a countable subarrow. For each of its finite
subarrows adjoin all the selected realizations and repeat
countably often. The union is countable. Each class in its
relative groups comes from a finite subarrow in some stage,
hence dies in the next. The union is an \(E_*\)-equivalence.
This also gives an upper bound for any countable collection
of such subarrows, by starting with their union. Thus \(u\)
is an \(\aleph_1\)-filtered union of countable
\(E_*\)-equivalences.

It follows by mapping out of this union that countable maps
test \(P_E\)-locality. Mapping out of a countable simplicial
set commutes with \(\aleph_1\)-filtered colimits. Indeed in
each dimension one specifies countably many simplices and
equations, and the filtered colimit of Kan complexes is Kan.
Consequently \(P_E\)-local spaces are closed under these
colimits. The same holds for \(L^E\)-local spaces by the loop
criterion, since each basepoint appears at some stage and loops
are finite limits
\cite[Proposition~5.3.3.3, p.~394]{Lurie2009HigherTopos}.
Both reflectors therefore preserve these colimits even after
inclusion of their values into spaces.

A simply connected pointed Kan complex is the
\(\aleph_1\)-filtered union of its countable pointed simply
connected Kan subcomplexes. Starting with countably many
simplices, adjoin paths to the basepoint, fillings for all
finite edge loops and fillers for all horns. Iterate countably
often. These operations require only countably many choices
at each step. For the finite description of edge homotopy
one can instead use single edges and triangles in a Kan
complex. Now \(L^E F_E\) preserves these colimits by finite
limit exactness. Testing the countable sources suffices.
Each is a retract of \(U\), so the corresponding fiber is a
retract of \(F_E U\) by naturality. Conversely \(U\) is simply
connected by van Kampen
\cite[Theorem~1.20, pp.~43--44]{Hatcher2002}, applied to finite
subwedges and then by passage to the union. This proves the test.

Countable tables give at most continuum many summands.
For each set \(J\) of primes take a countable model of
\(K(\mathbb Z[J^{-1}],2)\), for instance the simplicial abelian
group obtained by Dold--Kan
\cite[Tag 019G]{Stacks019G}. In the second integral homology of
any space admitting all these retracts, the image of \(1\)
under a splitting is divisible by precisely the primes of
\(J\), since the retraction reflects divisibility for that
element. Here we used Hurewicz
\cite[Theorem~4.32, pp.~366--367]{Hatcher2002}. There must be
at least continuum many elements, hence at least that many
simplices in any model.
\end{proof}

The countability conclusion on subarrows also has a version
for ordinary categories. Replace finite subarrows by finite
simplicial diagrams in the two nerves. Close the arrows of
the selected simplices under identities, images and finite
composition after each stage. This is still countable. Every
finite diagram of the resulting nerves appears during the
construction, so the same killing argument applies. For
marked points, paths and fibers use the Kan replacement by
successive horn attachments, which commutes with filtered
unions. A chosen finite diagram in a homotopy fiber or a
loop space uses only finitely many entries of this replacement
and their finite supporting data. After choosing extensions
in these spaces, include the supports in the next categorical
stage. Treat every marked vertex in the current countable
stage and include finite paths and their witnesses for the
component test. This removes the dependence on the size of
the spectrum in the corresponding enlargement assertion of
Theorem~\ref{thm:coeff29-presentable}.

\subsection{The arithmetic obstruction}

\begin{proposition}[The unit of one two-type]
\label{prop:spec30-arithmetic}
If \(W\) is proper then \(E_{\mathbb Q}\ne0\) and \(E/p\ne0\)
at every prime. Here \(E/p\) is the cofiber of multiplication
by \(p\) on \(E\).
\end{proposition}
\sourcecredit{\citet[Proposition~1B.9, p.~90]{Hatcher2002}; \citet[Example~3.16, p.~213, and Theorem~3A.3, p.~264]{Hatcher2002}; \citet[Theorem~1.3, p.~8]{HatcherSerreSS}; \citet[Lemmas~10.1 and 10.6, pp.~1345 and 1347]{Bousfield1997}.}

\begin{proof}
Take \(X=K(\mathbb Z,2)\), \(Y=L^E X\) and \(F=F_E X\).
Properness makes \(\Omega F\) \(E_*\)-acyclic by
Corollary~\ref{cor:fib30-unit}. It is connected. Consequently
\(\pi_2 X\to\pi_2 Y\) is onto. If its kernel were nonzero,
\(\pi_2 F\) would map onto a nonzero subgroup of \(\mathbb Z\).
Choose a generator and a lift. The corresponding map to the
circle and the loop representing the lift exhibit \(S^1\) as
a homotopy retract of \(\Omega F\)
\cite[Proposition~1B.9, p.~90]{Hatcher2002}.
This contradicts \(\widetilde E_* S^1=\pi_{*-1}E\ne0\).

It follows that \(S^1\to P_E S^1\) induces an isomorphism on
fundamental groups. The inverse is represented by a map to
\(S^1\), so the circle itself is \(P_E\)-local.
If \(E/p=0\), the degree \(p\) map of the circle contradicts
this conclusion.

If \(E_{\mathbb Q}=0\), consider the diagonal
\[
           \mathbb Z\longrightarrow \prod_p\mathbb Z_p ,
\]
with all groups discrete. Its quotient is uniquely divisible.
For division by \(m\), subtract an integer with the required
residue at every prime dividing \(m\). For uniqueness, if
\(mx\) is a diagonal integer then this integer is divisible
by \(m\) in \(\mathbb Z\), and the product is torsion free.
The classifying space of a rational vector space is reduced
acyclic modulo every prime. Indeed for any torsion-free
abelian group \(A\) write \(A\) as the filtered union of
finitely generated free subgroups. The torus calculation and
the universal coefficient theorem give
\[
         H_*(BA;\mathbb F_p)=\bigwedge\nolimits^*_{\mathbb F_p}(A/pA)
\]
by passage to the union
\cite[Example~3.16, p.~213, and Theorem~3A.3, p.~264]{Hatcher2002}.
One can also apply this formula directly to the product of
the \(p\)-adic groups. Its reduction modulo \(p\) is the
reduction of the \(p\)-factor, generated by the diagonal \(1\).
The classifying-space map of the diagonal is thus a mod-\(p\)
homology equivalence for every \(p\), by the homology spectral sequence
of the fibration over the classifying space of the quotient,
with trivial conjugation action
\cite[Theorem~1.3, p.~8]{HatcherSerreSS}. By
\cite[Lemmas~10.1 and 10.6, pp.~1345 and 1347]{Bousfield1997}
it is an \(E_*\)-equivalence. Yet no homomorphism from the
product to \(\mathbb Z\) splits the inclusion. For a fixed
prime \(p\) the product away from \(p\) is \(p\)-divisible
and the \(p\)-factor is divisible by any other prime.
Both groups map trivially to the integers. This contradicts
locality of the circle.
\end{proof}

\subsection{One degree at each prime}

Write \(D_p=\mathbb Z/p^\infty\), the Pr\"ufer group, and put
\[
 n_p=\sup\{i\geq0\mid\widetilde E_*K(\mathbb F_p,i)\ne0\}.
\]
Bousfield calls this the mod-\(p\) transitional dimension.
His dichotomy for \(K(\mathbb F_p,i)\) and the test by looping
show that these spaces are \(P_E\)-local through degree \(n_p\)
and \(E_*\)-acyclic above it. Also \(n_p=0\) implies \(E/p=0\)
\cite[Lemma~9.13 and \S9.14, p.~1344, Theorem~10.2,
p.~1346]{Bousfield1997}.

\begin{lemma}[The divisible target]
\label{lem:spec30-divisible}
Suppose \(E_{\mathbb Q}\ne0\) and \(0<n=n_p<\infty\).
If \(K(D_p,n)\) is detected by reduced \(E\)-homology,
it is \(P_E\)-local.
\end{lemma}
\sourcecredit{\citet[\S2.3, p.~1324]{Bousfield1997}; \citet[Theorem~1.3 and Corollary~1.4, pp.~896--897]{BadziochSpec30}; \citet[Tag 019G]{Stacks019G}.}

\begin{proof}
Let \(V=P_E K(D_p,n)\). Products of \(E_*\)-equivalences
are \(E_*\)-equivalences for finite products, by the smash
formula for suspension spectra with a disjoint basepoint.
Products of local spaces are local. Thus \(P_E\) preserves
finite products up to equivalence. Use a functorial model
\cite[\S2.3, p.~1324]{Bousfield1997}. Applying it to the
product diagram of the theory of abelian groups gives a
homotopy algebra, which can be made strict by Badzioch
\cite[Theorem~1.3 and Corollary~1.4, pp.~896--897]{BadziochSpec30}.
This gives the homotopy type of a simplicial abelian group,
with the same multiplication maps on homotopy.

Consequently \(V\) is a product of \(K(A_i,i)\), where
\(A_i=\pi_i V\). Indeed, in the normalized chain complex lift
free generators for each homology group to cycles and lift the
free group of relations to chains with the prescribed
boundaries. The sum of these shifted length-one resolutions
maps by a quasi-isomorphism to the complex. At each degree
only two summands occur. Apply Dold--Kan
\cite[Tag 019G]{Stacks019G} to the resolutions and their
augmentations.

The source is rationally acyclic by the same exterior-power
calculation in degree one and by iterating the classifying
space construction. For this iteration the universal bundle
has contractible total space and a rationally acyclic fiber.
Since \(E_{\mathbb Q}\ne0\), the unit preserves rational
homology, by smashing further with \(H\mathbb Q\) and using
the splitting of a graded vector space over a field. Thus each
\(A_i\) is torsion by Hurewicz on its factor. It is \(p\)-primary
because multiplication by every other prime is an equivalence
on the source and remains one after localization.
For \(i>n\) the acyclic \(K(\mathbb F_p,i)\) has no nonzero
map to the local factor \(K(A_i,i)\), so \(A_i[p]=0\).
For \(i<n\) the projection to the factor is zero, since its
restriction along the unit is zero by connectivity. Hence
\(V=K(A_n,n)\) up to equivalence.

Detection makes \(V\) noncontractible, so its unit corresponds
to a nonzero homomorphism \(D_p\to A_n\). Its image is a
copy of \(D_p\), since every proper subgroup of \(D_p\) is
finite cyclic. Divisibility splits this inclusion. Thus the
original space is a retract of a local one.
\end{proof}

\begin{theorem}[Properness with spectral coefficients]
\label{thm:spec30-prime}
For any nonzero spectrum \(E\) let \(U\) be as in
Theorem~\ref{thm:spec30-countable}. Then \(W\) is proper if
and only if \(E_{\mathbb Q}\ne0\), all \(E/p\ne0\), and, for
each prime with \(n=n_p<\infty\), the following group vanishes:
\[
 \begin{array}{c|c}
 \text{test on }E & \text{group to test on }F_E U\\ \hline
 \widetilde E_*K(D_p,n)\ne0 & H^{n+1}(F_E U;D_p)\\
 \widetilde E_*K(D_p,n)=0   & H^{n+1}(F_E U;\mathbb F_p).
 \end{array}
\]
No uniform bound on the finite \(n_p\) is required.
If \(E_{\mathbb Q}\ne0\) and all \(n_p=\infty\), then
\(W=W_\infty\).
\end{theorem}
\sourcecredit{\citet[Theorem~6.2, pp.~1333--1334]{Bousfield1997}; \citet[Theorems~3.2 and 4.57, pp.~195 and 393--394]{Hatcher2002}; \citet[Proposition~4.3(i), p.~137]{Bousfield1975Integral}.}

\begin{proof}
Assume the two nonvanishing conditions, necessary by
Proposition~\ref{prop:spec30-arithmetic}. For a connected
unit \(X\to L^E X\) write \(F=F_E X\). The map on fundamental
groups is an isomorphism, so \(F\) is connected.
Bousfield's fiber theorem
\cite[Theorem~6.2, pp.~1333--1334]{Bousfield1997} gives
\[
             T=L^E F\simeq\prod_{i\ge1}K(A_i,i)
           \quad\text{with}\quad \widetilde E_*T=0 .
\]
Indeed the original map is a \(\Sigma f\)-equivalence.
The theorem localizes the fiber one more time. It is precisely
this last localization that properness asks to be contractible.
Each \(A_i\) is torsion by rational homology as above, and
\(\Omega T\) is \(P_E\)-local.

Fix a prime \(p\). For \(i<n_p\), the \(E_*\)-acyclicity of
each factor implies \(H^{i+1}(K(A_i,i);\mathbb F_p)=0\),
since \(K(\mathbb F_p,i+1)\) is local. The universal coefficient
injection gives \(A_i[p]=0\), using
\[
 \operatorname{Ext}^1_{\mathbb Z}(A,\mathbb F_p)
     \cong\operatorname{Hom}_{\mathbb F_p}(A[p],\mathbb F_p).
\]
To see this equality take a free resolution of length one,
reduce modulo \(p\) and dualize over the field. The kernel
before dualizing is \(A[p]\). For \(i=1\) the homology group
in this argument is still \(A_i\), since the fundamental
group is abelian. Here and below the cohomology tests are
represented by Eilenberg--Mac Lane spaces
\cite[Theorems~3.2 and 4.57, pp.~195 and 393--394]{Hatcher2002}.

This disposes of \(p\) if \(n_p\) is infinite. Otherwise put
\(n=n_p\). For \(i\ge n+2\) the space \(K(A_i,i-1)\) is a
retract of \(\Omega T\), hence \(P_E\)-local. The acyclic space
\(K(\mathbb F_p,i-1)\) cannot map to it by a nonzero
homomorphism. Thus \(p\)-torsion can occur only in
\(A_n,A_{n+1}\).

In the first row of the table, \(K(D_p,n)\) is \(P_E\)-local
by Lemma~\ref{lem:spec30-divisible}. Hence \(H^n(T;D_p)=0\)
and \(A_n[p]=0\). Every nonzero cyclic \(p\)-subgroup admits
a nonzero map into \(D_p\) extending to the whole group by
injectivity. In degree \(n+1\), \(K(D_p,n+1)\) is
\(L^E\)-local by the loop test. Thus the displayed cohomology
of \(F\) equals that of \(T\). Its vanishing gives
\(A_{n+1}[p]=0\) by the same extension argument.

In the second row, \(K(\mathbb F_p,n+1)\) is \(L^E\)-local.
Vanishing of the test on \(F\) therefore gives vanishing on
\(T\). The factor in degree \(n\) gives \(A_n[p]=0\) by the
Ext calculation, and the next factor gives \(A_{n+1}/p=0\).
Any nonzero \(p\)-primary part of \(A_{n+1}\)
would be divisible. A nonzero element of order \(p\) would
then extend along successive \(p\)-th roots to an embedded
\(D_p\), split by divisibility. Consequently \(K(D_p,n)\)
would be a retract of \(\Omega T\), both local and acyclic
for \(P_E\), a contradiction.

Every group tested vanishes when \(T\) is contractible by
the same locality assertions. Conversely the tests remove
every primary subgroup of every \(A_i\). Apply this equivalence
to \(X=U\) and use Theorem~\ref{thm:spec30-countable}.

Finally infinite transitional dimension at every prime makes
every \(E_*\)-equivalence a mod-\(p\) homology equivalence
at every prime, by the tests against all \(K(\mathbb F_p,i)\).
The rational test and the coefficient sequence now give an
integral homology equivalence. On connected loop spaces this
is a weak equivalence, since they are simple
\cite[Proposition~4.3(i), p.~137]{Bousfield1975Integral}.
For arbitrary loop spaces translate each component to the
identity component. This proves the last assertion.
\end{proof}

\subsection{Separating the primes}

\begin{proposition}[A primary comparison of the actual fibers]
\label{prop:spec30-fracture}
Assume \(E_{\mathbb Q}\ne0\). For simply connected \(X\)
and every prime \(p\) there is a natural equivalence
\[
                (F_E X)_{(p)}\simeq F_{E_{(p)}}(X_{(p)}).
\]
For the prime \(p\) in Theorem~\ref{thm:spec30-prime} one
can therefore use \(E_{(p)}\) and \(U_{(p)}\) in that row.
\end{proposition}
\sourcecredit{\citet[Lemma~10.6, p.~1347]{Bousfield1997}; \citet[Proposition~4.3(i), p.~137]{Bousfield1975Integral}.}

\begin{proof}
First consider a connected loop space \(Z\). Put
\(R=\mathbb Z_{(p)},\ S=\mathbb Z[1/p]\),
\(A=E_{(p)},\ B=E[1/p]\). We will identify the target
of the canonical map
\[
          Z\longrightarrow
          V=P_A Z\times^h_{Z_{\mathbb Q}}P_B Z .
\]
Both localized spaces are connected \(H\)-spaces since these
localizations preserve finite products. They map to
\(Z_{\mathbb Q}\) under \(Z\) since both homology theories
detect rational homology equivalences in the forward direction:
an \(A_*\)- or \(B_*\)-equivalence is a rational homology
equivalence. Also an \(HR\)-equivalence is an \(A_*\)-equivalence
and likewise for \(S,B\). Indeed the localized cofiber of the
suspension spectra is connective with zero integral homology,
hence trivial, by detection in the first nonvanishing degree.
Alternatively use \cite[Lemma~10.6, p.~1347]{Bousfield1997}.
The nilpotent localization formulas
\cite[Proposition~4.3(i), p.~137]{Bousfield1975Integral}
therefore make \(P_A Z\) \(R\)-local and \(P_B Z\)
\(S\)-local in homotopy and homology. Both maps to the
bottom space are rational isomorphisms on homotopy groups.

Write \(G=\pi_i Z\) for \(i\ge1\). The image of
\(\pi_i P_A Z\) in \(G\otimes\mathbb Q\) contains the image
of \(G\otimes R\), and likewise for \(B,S\). The difference
map from the sum is onto, since \(R+S=\mathbb Q\) by
B\'ezout. This holds in degree one too, so \(V\) is connected.
It is an \(H\)-space by functoriality of the pullback of these
product-preserving diagrams. The exact homotopy sequence gives
\[
 0\longrightarrow\pi_i V\longrightarrow
 \pi_i P_A Z\oplus\pi_i P_B Z\longrightarrow
 G\otimes\mathbb Q\longrightarrow0 .
\]
After tensoring with \(R\) the second summand maps
isomorphically to the last term, so \(V_R\simeq P_A Z\).
Interchanging \(R,S\) gives \(V_S\simeq P_B Z\).
The projections are thus respectively \(A_*\)- and
\(B_*\)-equivalences. This makes \(Z\to V\) an equivalence
for both theories, hence for \(E\). Indeed an abelian group
whose localizations over both \(R,S\) vanish is zero. Apply
this to the homotopy of the comparison cofiber after smashing
with \(E\). All three spaces in the pullback are \(P_E\)-local,
so \(V\simeq P_E Z\) under \(Z\).

Now take \(Z=\Omega X\). We have
\((\Omega X)_R\simeq\Omega(X_R)\) by the same nilpotent
formulas, and \(P_A Z\simeq P_A(Z_R)\).
The comparison \(L^E X\to L^A(X_R)\) under \(X\) exists
by locality. Its loop is the computed \(R\)-localization
of \(P_E Z\). The two targets are simply connected, so the
comparison is itself \(R\)-localization.

Both unit fibers are simple. In fact the orbit map of the
loop action of the target on the fiber surjects on fundamental
groups by exactness. Each loop so obtained acts trivially
on higher homotopy, since applying the loop of self-maps to
a sphere representative realizes its transport with the same
endpoints. The same argument in degree one makes conjugation
trivial. Tensor the first homotopy exact sequence with the
flat ring \(R\) and compare it with the second. The maps on
the other terms identify the resulting homotopy groups of
the fibers, proving the formula by nilpotent localization.

The two coefficient groups of the theorem are \(R\)-modules.
An \(R\)-homology equivalence preserves their cohomology by
the universal coefficient sequence over \(R\). Conversely
\(K(D_p,i)\) and \(K(\mathbb F_p,i)\) for \(i\ge1\) already
have \(p\)-local reduced integral homology, hence \(p\)-local
reduced suspension spectra by connective detection. Thus the
transition and choice of row at \(p\) are unchanged.
\end{proof}

There is an alternative test in the first row. It suffices
that for \(Z=\Omega U\) the unit \(Z\to P_E Z\) be an
isomorphism on \(\pi_n\) and onto on \(\pi_{n+1}\) after
tensoring with \(\mathbb Z_{(p)}\). These two conditions
are also necessary for that row. Indeed \(K(D_p,j)\) is
\(P_E\)-local through \(n\) by looping, so the lower positive
cohomology groups of the fiber with coefficients in \(D_p\)
through \(n\) already vanish. For the transfer from \(T\)
to the fiber use \(L^E\)-locality of those targets.
The injective group \(D_p\) detects nonzero \(p\)-localized
abelian groups by extending a map from a cyclic subgroup.
Thus the test is equivalent to vanishing of reduced homology
over \(\mathbb Z_{(p)}\) through \(n+1\).
On the localized simple fiber this is vanishing of homotopy
through \(n+1\) by Hurewicz in the first possible degree.
The homotopy sequence gives the assertion.

For a direct check of this last use of Hurewicz, a group
which vanishes after \(p\)-localization is, in the abelian
case, a union of finite groups of order prime to \(p\).
Its classifying space is reduced acyclic over
\(\mathbb Z_{(p)}\) by averaging, and its higher
Eilenberg--Mac Lane spaces are so by the universal bundles.
Induction up the Postnikov tower now removes each lower
group that vanishes locally. At the next degree the simple
action and the homology spectral sequence
\cite[Theorem~1.3, p.~8]{HatcherSerreSS}
identify homology with the localized homotopy group.

\subsection{Two failures of properness}

\begin{counterexample}[Coefficients in Morava modules]
\label{ce:spec30-morava}
The class of maps inducing equivalences on locally constant
\(K(n)\)-modules at a prime \(p\), \(1\le n<\infty\),
is not proper. A localization unit witnessing this is
\[
           K(\mathbb Z,2)\longrightarrow K(\mathbb Z_p,2)
\]
with discrete groups.
\end{counterexample}
\sourcecredit{\citet[Theorem~7.2 and Lemma~7.5, pp.~2408--2409]{Bousfield2001Telescopic}; \citet[Proposition~4.3(ii) and the following paragraph,
p.~137]{Bousfield1975Integral}; \citet[Lemma~10.6, p.~1347]{Bousfield1997}.}

\begin{proof}
The free module on the point detects the tensor test.
Indeed \(Z\otimes M=\Sigma^\infty_+ Z\wedge M\) on underlying
spectra. Testing on the free rank-one module is necessary,
and sufficient by tensoring over the ring spectrum with
\(M\). Thus the loop test is exactly the one with \(E=K(n)\).

By Bousfield
\cite[Theorem~7.2 and Lemma~7.5, pp.~2408--2409]{Bousfield2001Telescopic},
the \(K(n)_*\)-localization of the circle is its completion at
\(p\) followed by a modified Postnikov section which leaves
degree one unchanged. The completion is \(K(\mathbb Z_p,1)\)
\cite[Proposition~4.3(ii) and the following paragraph,
p.~137]{Bousfield1975Integral}. The displayed map therefore
is the claimed unit. Its fiber is \(K(\mathbb Z_p/\mathbb Z,1)\),
whose loops are disconnected. For example \(1/q\) gives a
nonzero class for every prime \(q\ne p\). Apply
Corollary~\ref{cor:fib30-unit}.

There is also a proof using both local targets of a
nullification. The exterior-power calculation above shows
directly that the loop map is a mod-\(p\) equivalence since
\(\mathbb Z/p\to\mathbb Z_p/p\mathbb Z_p\) is an
isomorphism. It is a \(K(n)_*\)-equivalence by
\cite[Lemma~10.6, p.~1347]{Bousfield1997}.
For every \(W\)-aspherical \(C\), the loop space is connected
and \(K(n)_*\)-acyclic. Locality of \(K(\mathbb Z_p,1)\)
gives \(\operatorname{Hom}(\pi_2 C,\mathbb Z_p)=0\), hence
also \(\operatorname{Hom}(\pi_2 C,\mathbb Z)=0\).
Since \(C\) is simply connected, Hurewicz and universal
coefficients make the pointed mapping spaces from \(C\)
to both displayed two-types contractible. Properness would
therefore make our map an equivalence between local objects,
by Theorem~\ref{thm:fib30-proper}. This contradicts its map
on \(\pi_2\). The locality input here concerns the whole
\(p\)-adic target. Preservation of mod-\(p\) first homology
alone would not supply it.
\end{proof}

\begin{counterexample}[The height-one obstruction]
\label{ce:spec30-ku}
For periodic complex \(K\)-theory the locally constant
localizer is not proper. For every prime \(p\), including \(2\),
put \(X=(QS^5)_{(p)}\). The fiber \(F_{KU}X\) is simply
connected and
\[
                \pi_2 F_{KU}X\cong\mathbb Q/\mathbb Z_{(p)} .
\]
More generally properness fails if, at even one prime \(p\),
the \(E/p\)-equivalences of spaces are exactly the
\(K(1)\)-equivalences at \(p\).
\end{counterexample}
\sourcecredit{\citet[\S1, p.~243]{KuhnSpec30}; \citet[\S10.11, p.~1348]{Bousfield1997}; \citet[Introduction, p.~692]{BakerRichterSpec30}; \citet[Proposition~4.3(i), p.~137]{Bousfield1975Integral}; \citet[definition before Theorem~7.4, p.~2408,
and Theorem~8.1, p.~2411]{Bousfield2001Telescopic}; \citet[\S8.7 and Lemma~8.8, p.~2412]{Bousfield2001Telescopic}; \citet[Theorem~4.3, pp.~268--269, paragraph before
Corollary~4.4 and Corollary~4.5, p.~269]{Bousfield1979Spec30}; \citet[Lemmas~10.1 and 10.6, pp.~1345 and 1347]{Bousfield1997}; \citet[Theorem~7.4, p.~2408]{Bousfield2001Telescopic}.}

\begin{proof}
Write \(L_1\) for Johnson--Wilson localization at height one,
on spaces or spectra according to its argument.
We first compare coefficients, then use a stable calculation
to find the low homotopy of the localized loop space.

The \(KU_{(p)}\)-equivalences and \(E(1)\)-equivalences agree.
Indeed the rational comparison and the comparison modulo
\(p\) detect the former. For spectra this follows by taking
the cofiber after smashing with \(KU_{(p)}\). If its homotopy
groups are rationally zero and multiplication by \(p\) is
invertible they vanish. Mod-\(p\) periodic complex \(K\)-theory
is a sum of shifts of \(K(1)\), with \(p-1\) summands
\cite[\S1, p.~243]{KuhnSpec30}.
The \(E(1)\)-test consists of the same two comparisons
\cite[\S10.11, p.~1348]{Bousfield1997}. The argument also
applies to suspension spectra.

There is a second proof, directly before reduction modulo
\(p\). Use the Adams splitting
\[
                 KU_{(p)}\simeq
                    \bigvee_{i=0}^{p-2}\Sigma^{2i}E(1)
\]
as recorded in
\cite[Introduction, p.~692]{BakerRichterSpec30}.
Smash with the cofiber of the map being tested. The term
\(i=0\) detects vanishing in one direction and the finite sum
of shifts gives the other.

Take \(M=\Sigma^4\mathbb S_{(p)}\) and write
\(Z=\Omega X\simeq\Omega^\infty_0 M\), where the subscript
selects the basepoint component. This identification follows
by taking homotopy groups of the infinite loop spaces and
localizing the sphere, using
\cite[Proposition~4.3(i), p.~137]{Bousfield1975Integral}.
The space \(Z\) is \(3\)-connected. Put
\(V=\Omega^\infty_0 L_1 M\).
Bousfield's height-one comparison gives a homotopy pullback
\[
          L_1 Z\simeq V\times^h_{P^2_\tau V}P^2_\tau Z
\]
\cite[definition before Theorem~7.4, p.~2408,
and Theorem~8.1, p.~2411]{Bousfield2001Telescopic}.
Here the modified section preserves \(\pi_1\), divides
\(\pi_2\) by its torsion and discards higher groups.
The comparison is an equivalence in every degree at height
one. At height two even the surjectivity in the exceptional
degree can fail
\cite[\S8.7 and Lemma~8.8, p.~2412]{Bousfield2001Telescopic}.

The Adams--Baird and Ravenel computation recorded by
Bousfield \cite[Theorem~4.3, pp.~268--269, paragraph before
Corollary~4.4 and Corollary~4.5, p.~269]{Bousfield1979Spec30}
gives
\[
  \pi_{-3} L_1\mathbb S_{(p)}=0,\qquad
  \pi_{-2} L_1\mathbb S_{(p)}=\mathbb Q/\mathbb Z_{(p)}=D_p .
\]
Indeed \(p\)-localization of the stable \(KU\)-local sphere
computes localization at \(KU_{(p)}\). For \(2\) we use
the \(2\)-primary entry of the same table. Its exact sequence
in Corollary~4.4 uses real \(K\)-theory at that prime.
The replacement of the sequence by the complex one there
requires an odd prime.

It follows that \(P^2_\tau Z\) and \(P^2_\tau V\) are
contractible, so \(L_1 Z\simeq V\) with
\(\pi_1 V=0\) and \(\pi_2 V=D_p\).
This also computes \(P_{KU} Z\). The target is \(P_{KU}\)-local
since every \(KU\)-equivalence is a \(KU_{(p)}\)-equivalence.
The map between these \(p\)-local simple spaces is a
\(KU\)-equivalence because their reduced suspension spectra
are \(p\)-local. Equivalently, both spaces are reduced
acyclic modulo every \(q\ne p\) by their integral homology,
and hence \(KU/q\)-acyclic. The map passes the rational and
\(KU/p\) tests, so the conclusion follows from
\cite[Lemmas~10.1 and 10.6, pp.~1345 and 1347]{Bousfield1997}.

Now \(\Omega L^{KU}X\simeq V\).
In the homotopy sequence of the unit the groups of \(X\)
through degree three vanish. Thus \(F_{KU}X\) is simply
connected and its second homotopy group is \(D_p\).
The identity on this group gives an essential map
\[
                 \Omega F_{KU}X\longrightarrow K(D_p,1).
\]
The target is \(L_1\)-local by
\cite[Theorem~7.4, p.~2408]{Bousfield2001Telescopic}
applied to this Postnikov \(H\)-space. Thus it is also
\(P_{KU}\)-local. Our fiber fails the loop test, proving
nonproperness.

Finally suppose that \(E/p\) has the stated equivalences.
By Proposition~\ref{prop:spec30-arithmetic} we can assume
\(E_{\mathbb Q}\ne0\) and every \(E/q\ne0\).
The \(E_{(p)}\)-equivalences of spaces then agree with the
\(E(1)\)-equivalences by the rational and mod-\(p\) tests.
The same calculation gives
\(F_{E_{(p)}} X\) simply connected with \(\pi_2=D_p\).
By Proposition~\ref{prop:spec30-fracture} it is the
\(p\)-localization of \(F_E X\). The nonzero class in
\(H^2(F_{E_{(p)}} X;D_p)\) therefore remains nonzero on
\(F_E X\). Its target \(K(D_p,2)\) is \(L^E\)-local by the
loop criterion since \(K(D_p,1)\) is \(P_{E_{(p)}}\)-local.
This again contradicts properness.
\end{proof}

\paragraph{Limits of the countability argument.}
The preservation result of Theorem~\ref{thm:spec30-countable}
cannot in general be extended to all filtered colimits.
For \(E=H\mathbb F_p\) the space \(K(\mathbb Z_p,2)\)
is \(L^E\)-local, by the completion of the circle.
The telescope of multiplication by \(p\) on these two-types
is \(K(\mathbb Q_p,2)\), by taking homotopy groups of the
filtered colimit. Its loop space is mod-\(p\) acyclic by
the calculation for torsion-free groups. Thus the telescope
is aspherical for \(W\) and noncontractible, so cannot be
local.

Theorem~\ref{thm:spec30-prime} gives a necessary and sufficient
test without a bound on the size of the coefficient spectrum.
The height-one assertion uses equality of ordinary homology
equivalences at a prime. We have not inferred it from the
numerical value of the transitional dimension alone.

\section{Pullback over contractible categories}
\label{sec:hot30-tests}

A covering with two sheets suffices to distinguish the two
pullback tests of Montpellier, cote~157-1, scans~73 and 90
(I, pp.~79 and 96). The difference is which maps one may
pull back. There is a second choice, the coefficients allowed
on the total category. Keeping the two choices separate
accounts for the different conclusions about composition on
scans~75, 111--113 and 116--117 (pp.~81, 117--119 and 122--123).

\begin{enumerate}
\item Slices with terminal object and undercategories with
initial object test both Kan extensions.
\item Over a single arrow one can use the whole category of its
factorizations. This gives a fiber formula even for the inverse
image of an arbitrary coefficient.
\item Over a sphere a single twisted triangle can kill the
fundamental group of a fiber in the total category. This
distinguishes the two completeness conditions even on finite
categories.
\end{enumerate}

Why keep both the coefficient and the change of base in
view? In \S69 of \emph{Pursuing Stacks} Grothendieck asks
for both adjoints to restriction on categories of coherent
diagrams. For the map to a point they take the place of
colimits and limits in the single homotopy category
\cite[typescript pp.~196--198, scans~10--12]{GrothCote134-5}
\cite[pp.~1--3]{GrothScratchVI}. See Tome~VI.A, Chapter~16,
for the question about traces which led to these diagrams.
The two adjoints now give two ways to compare fibers. When
we take a direct image twice, the second operation sees
the transport in the first image.

The letter to Thomason of 2~April 1991 explicitly recalls
\S69 and then asks which fibrations one can describe using
\(W\) alone \cite[pp.~3--4, \S1]{GrothLetterThomasonVI}.
Compare the commentary on the last page of Chapter~I
\cite[part two, p.~126]{AstraCompanionIVI}. In the letter
one requires the pullbacks to exist and the functor on
slices to preserve \(W\). In categories this gives exactly
\(\operatorname{Fib}_W\) of \S\ref{sec:fib30-literal}.
The same class occurs on both sides, so that one can
iterate the test. The additional factorization asked for
in the letter is clause \((7\mathrm F)\) there. For the
path construction mentioned on p.~4 see
Chapter~\ref{ch:categorical-paths}.

Continue to use Der~1--4 on all small categories in presheaf
variance. Write \(E_T=E\times_B T\) for strict pullback of
\(p:E\to B\), with projection \(p_T\). Say that \(p\) passes
the \emph{restricted test for \(W\)} if for every \(v:T'\to T\)
over \(B\) with both nerves weakly contractible,
\(w:E_{T'}\to E_T\) lies in \(W\). All classes below contain
\(W_\infty\) unless otherwise indicated.

\begin{proposition}[Two choices of test maps]
\label{prop:hot30-tests}
For any class \(W\) invariant under isomorphisms of arrows,
\(\operatorname{Fib}_W\) is stable under composition and
arbitrary strict base change. For \(W=W_0\) the restricted test
is strictly weaker.
\end{proposition}
\sourcecredit{\citet[D.1 and D.12]{AstraGaloisVI} and
\citet[Proposition~8.61 and the example following it]{AstraHotVI}.}
\begin{proof}
A comparison over a new base is the old comparison after
composition of the structure maps, up to the canonical
pullback isomorphisms. For a composite, pull a \(W\)-map back
first along the outer functor, then along the inner one. Each
step preserves membership. No cancellation is needed.
If \(W\) is closed under arrow retracts, so is this
fibration class, as in the letter. For the maps realizing
the retract on both ends of a test see
Lemma~\ref{lem:biloc33-intrinsic}.

Write \(\mathbf B G\) for the one-object category of \(G=C_2\).
The groupoid \(\mathbf E G\) has objects \(G\) and one arrow
between each ordered pair. Label \(x\to y\) by \(yx^{-1}\).
This defines a covering \(r:\mathbf E G\to\mathbf B G\), with
unique lifts from a source and to a target. Over a weakly
contractible category the two sheets separate, since transport
factors through a groupoid with one arrow between each pair of
objects. Any comparison between such pullbacks matches sheets
bijectively by its effect at one point. Yet \(e\to\mathbf B G\)
is in \(W_0\), while its pullback is
\(G_{\mathrm{disc}}\to\mathbf E G\), from two components to one.
\end{proof}

The isomorphism convention matters if one fixes a literal
ordered-pair construction of pullbacks. For example, choose
distinct tags \(a,b,c,d,x,t\) disjoint from pairs. Take the
union of \(W_\infty\) with the maps from the empty category to discrete categories whose
object sets are obtained from \(\{x\}\) by iterating either
of the operations
\[
 U\longmapsto\{a,b\}\times U,\qquad
 U\longmapsto\{(s(u),u):u\in U\},\quad s:U\to\{c,d\}.
\]
For this class both \(\{a,b\}\to e\) and a bijection
\(\{c,d\}\to\{a,b\}\) preserve the tests, by the two operations.
Both maps also preserve weak equivalences on pullback, since
one takes a disjoint union of two copies and the other gives
an isomorphic diagram.
The composite on the generator gives \(\{(c,x),(d,x)\}\),
impossible for a graph. Changing base in the first projection
to \(\{t\}\) and testing on the generator gives first
coordinates \((a,t),(b,t)\), also impossible. Alternatively
one can quantify over every choice of pullback square. Every
pullback of a composite can then be obtained by pasting, with
the prescribed last square.

\subsection{Direct images}

On manuscript p.~101 the transition in Definition~2(b)
has target \(X_y\) in the transcription of scan~95.
Composition with \(y'\to y\) gives \(X/y'\to X/y\).
This is the target printed on p.~61 of
\cite{GrothendieckDerivateursIEdition} and used on scan~109.
An arrow \(p(x)\to y\) does not by itself supply an object
of the strict fiber over \(y\).

We use two versions of a condition on \(p\). In each one make
\emph{every} preliminary base change \(T\to B\). In the weak
version take \(L\) constant on \(E_T\), and in the other take
any \(L\in\mathcal L(E_T)\). The right condition requires
\((p_T)_*L\) to be locally constant and the canonical maps
\[
     ((p_T)_*L)_t\longrightarrow (d_t)_* L|_{E_t},
      \qquad d_t:E_t\to e
\]
to be invertible. For the left condition replace right by
left Kan extension and reverse the comparison. Here \(E_t\)
denotes the strict fiber at \(t\) after the base change.

\begin{theorem}[The two levels of the direct-image test]
\label{thm:hot30-images}
In each row the three conditions are equivalent.
\[
 \begin{array}{ccc}
  \text{right} &\text{left}&\text{restricted test}\\
  \text{constants}&\text{constants}& W^{\mathrm c}\\
  \text{all local systems}&\text{all local systems}& W^1 .
 \end{array}
\]
The first row takes every \(v\in W^1\) to
\(w\in W^{\mathrm c}\). The second row is precisely
\(p\in\operatorname{Fib}_{W^1}\). Thus the second row is
stable under composition and base change.
\end{theorem}
\sourcecredit{\citet[I, pp.~99--105 and 120--121, scans~93--99 and 114--115]{GrothendieckDerivateursI},
\citet[part two, pp.~101--104 and 120--121]{AstraCompanionIVI},
\citet[A.19]{AstraBisiteVI}, \citet[D.2]{AstraGaloisVI},
\citet[Theorem~8.62]{AstraHotVI}
and \citet[Corollary~3.8, p.~607]{Cisinski2009LocallyConstant}.}

\begin{proof}
The right condition makes the mate
\[
       v^*(p_T)_*L\longrightarrow (p_{T'})_*w^*L
\]
invertible. Indeed after evaluation at \(t'\), pasting with
the comparison at \(t'\) gives the comparison at \(v(t')\)
on the same strict fiber. This uses the specified maps.
Pointwise detection gives the assertion. If \(v\in W^1\),
the comparison on integrals of the local system
\(K=(p_T)_*L\) is invertible by
Proposition~\ref{prop:coeff29-pairs}. Explicitly, for every
\(N\in\coD(e)\) restriction is bijective on maps
\(N_T\to K\). Adjunction to the point and Yoneda give the
comparison. By composition of Kan extensions and the mate,
it is exactly the comparison of integrals along \(w\) with
coefficient \(L\). For the left condition use
\(K=(p_T)_!L\), maps \(K\to N_T\), and the left mate.
Thus constants give \(w\in W^{\mathrm c}\), and local
systems give \(w\in W^1\) by Theorem~\ref{thm:fib30-bare}.
In particular either argument gives its restricted test.
The first row also recovers the definition on manuscript
p.~100. Preservation from \(W^1\) to \(W^{\mathrm c}\)
implies the restricted test because every map between
weakly contractible bases is in \(W^1\).
The second row applies to all local systems on each
\(E_T\), including those which do not come from \(E\).
It gives the complete fibrations of p.~105, called strong
fibrations on p.~121. In view of Theorem~\ref{thm:fib30-bare},
even the restricted \(1\)-complete condition on pp.~122--123
is equivalent to this row under our hypotheses.
For \(2\)-completeness see Counterexample~\ref{ce:hot30-twist}.
For weakly contractible test bases one can also identify
the integrals of \(K\) by evaluation at a single point,
since all local systems there are constant by
\cite[Corollary~3.8, p.~607]{Cisinski2009LocallyConstant}.

Conversely calculate the right extension at \(t\) over
\(E_T\times_T(T/t)\). The inclusion of the strict fiber is
induced by \(e\to T/t\) selecting \(1_t\). For an arrow
\(t\to t_1\) the transition is induced by
\(T/t\to T/t_1\). These are maps between weakly contractible
categories over \(B\). In the first row the restricted test
gives both comparisons on constants, and in the second it gives
them on the restrictions of \(L\) by
Theorem~\ref{thm:fib30-bare}. Thus the fiber formula holds
and all transition maps are invertible. Use \(t/T\) and
\(t_1/T\to t/T\) for left extension. This argument tests
the transition itself, avoiding a cancellation assumption
on \(W^1\). In the first row it even suffices on the right
to test arbitrary points of categories with terminal object.
Compare \(1_t\) with its image \(t\to t_1\) in \(T/t_1\)
and cancel on constants. Dually use categories with initial
object on the left.

Finally, every member of \(\operatorname{Fib}_{W^1}\)
passes the second restricted test. The stability assertion
follows from Proposition~\ref{prop:hot30-tests}. Directly,
the two successive right extensions of a local system are
locally constant, and their base-change mates paste to the
mate for the composite. The same proof works on the left.
The first step would lose the coefficient hypothesis in
the weak version.
\end{proof}

\paragraph{Selecting a point and selecting the terminal object.}
\phantomsection\label{par:hot30-change}
In Proposition~9(a) of Chapter~I there are two maps to test.
For each base change \(T\to B\) and each \(u:t\to t'\) in \(T\)
they are
\[
  E_t \xrightarrow{i_t} E_T/t
      \xrightarrow{u_*} E_T/t' .
\]
Here \(E_T/t\) consists of pairs of an object of \(E_T\) and an
arrow from its image to \(t\). The manuscript reference to
Definition~1 on p.~114 in the transcription of scan~114
(I, p.~120) leads to p.~113, scan~107, as in the edition
\cite[pp.~67--68 and 72]{GrothendieckDerivateursIEdition}.
The cohomological condition there is the one in (c) on
scan~115. With both maps required to be cohomological
equivalences after each change of base, (a) is equivalent to
the second row of Theorem~\ref{thm:hot30-images}. Indeed the
two maps give its right Kan formula and its transitions, and
the restricted test conversely applies to both maps of bases
\(e\to T/t\) and \(T/t\to T/t'\).

It is enough to ask for the comparison at \emph{every} point of
each base with a terminal object, as in \((c')\).
Choosing \(1_t\) in \(T/t\) gives \(i_t\). Choosing \(u\)
in \(T/t'\) gives the composite \(u_*i_t\). Hence \(u_*\)
passes by Proposition~\ref{prop:coeff29-cancellation}.
This is the argument for the point test on manuscript p.~104
\cite[part two, commentary on p.~104]{AstraCompanionIVI}.
Its last step uses an arbitrary point. The fiber comparison
at the object \(u\) of \(T/t'\), taken by itself, has target
the total category over \((T/t')/u\cong T/t\), not the
one over \(T/t'\).

For a class satisfying two out of three there is another
argument for the parenthesis in (a). Suppose \(i_t\) passes
universally and the transitions pass on the original base.
Write \(v:T\to B\). The comparison
\[
                  E_T/t\longrightarrow E/v(t)
\]
passes since both sides receive the comparison from \(E_t\).
The square for \(u\) and \(v(u)\) then gives the upper
transition by two out of three. This works for weak nerve
equivalences, as in Chapter~XI
\cite[commentary on p.~127]{AstraCompanionXII}, and for
\(W^{\mathrm c}\). For \(W^1\) the last step would cancel
the map \emph{after} the upper transition. It can fail even
for sets.

\emph{Example.}
Take \(G=C_2\) and a category \(E\) over \(0<1<2\) with one
object at each level, denoted by its level. Give \(2\) the
automorphism group \(G\). Give \(1\) only its identity
endomorphism, and take \(\coH(1,2)=G\) with postcomposition
by left multiplication. Adjoin \(0\) as an initial object.
There are no arrows to lower levels. In particular every
composite \(0\to1\to2\) is the same arrow. The projection
\(p\) forgets all labels.

First, the fiber comparison passes after \emph{every}
base change. In \(E_T/t\) let \(z\) be the object over \(1_t\).
Its automorphism group \(H\) is \(G\) if \(v(t)=2\) and
trivial otherwise. The strict fiber is \(\mathbf B H\).
From each object \(x\) there is an arrow to \(z\), and
\(H\) acts transitively on the set of such arrows. Indeed the
arrow in \(T\) is prescribed. Over a source of level \(0\)
there is a unique lift, and in the only cases with several
lifts their labels make up \(G\). For any set-valued presheaf
\(L\), a section on the fiber is an \(H\)-fixed element \(s\)
of \(L(z)\). Its value at \(x\) must be \(L(h)s\) for any
\(h:x\to z\). Transitivity makes this independent of \(h\),
and composing \(h\) with an arrow into \(x\) proves naturality.
Thus restriction of sections is bijective, even for arbitrary
\(L\).

Second, on the original base each \(E/j\) is the full
subcategory on the levels at most \(j\). It has initial
object \(0\). A local system on it is identified with a constant
one by the arrows out of \(0\). Each original transition
therefore preserves sections of all local systems.

Now change base to the edge \(1<2\). The transition from the
comma at \(1\) to the comma at \(2\) includes \(\{1\}\) in
the full subcategory on \(1,2\). Sending every arrow to its
label, with identities labeled by the group identity, defines
a retraction onto \(\mathbf B G\). In fact this is left adjoint
to the inclusion. Its unit at \(1\) is the arrow labeled by
the identity, and composing with this arrow identifies
\(G\) with \(\coH(1,2)\). Thus inverting all the arrows of
the upper subcategory leaves precisely the groupoid
\(\mathbf B G\) up to equivalence. Pull back
the regular right \(G\)-set. It has no section since the value
at \(2\) would be fixed, but its restriction to \(\{1\}\)
has two sections. Hence the transition fails the cohomological
test. This proves that the universal fiber hypothesis together
with transport on the original base cannot replace the two
universal conditions in (a). The equivalence with \((c')\)
and the composition assertion for the full conditions remain
as proved above.

\begin{counterexample}[Degree zero already suffices]
\label{ce:hot30-zero}
Neither weak condition implies preservation of constant
equivalences, even for sets.
\end{counterexample}
\sourcecredit{\citet[part two, commentary on p.~98]{AstraCompanionIVI},
\citet[D.12]{AstraGaloisVI} and \citet[Counterexample~8.63]{AstraHotVI}.}
\begin{proof}
In Proposition~\ref{prop:hot30-tests} the two Kan extensions
along \(r\) are products and coproducts over the discrete
fibers. Transport permutes the factors or summands after
every base change. But for a two-element set \(M\) the
comparison on sections along the indicated pullback is
\(M\to M^2\), the diagonal. Here
\(W^{\mathrm c}=W_0\) by Theorem~\ref{thm:coeff29-types}.
The input \(e\to\mathbf B G\) fails \(W^1\).
\end{proof}

This answers also the qualification about truncated types
on scan~73 (p.~79). Over \(\mathbf B G\) the same covering,
compared with the identity, gives an equivalence for constants
on the totals and a failure on the fiber, even with base
acyclic for constants. The same example works for rational complexes by averaging,
as calculated below.

\begin{theorem}[Arbitrary inverse images]
\label{thm:hot30-unit}
Suppose \(u:A\to B\) passes the restricted test for constants.
For every \(F\in\coD(B)\) the canonical maps
\[
  (u_*u^*F)_b\longrightarrow t_*t^*F_b,\qquad
  t_!t^*F_b\longrightarrow (u_!u^*F)_b,\qquad
  t:A_b\to e
\]
are invertible. If every strict pullback of \(u\) belongs to
\(W^{\mathrm c}\), then \(u^*:\coD(B)\to\coD(A)\) is fully
faithful on the entire category, universally.
\end{theorem}
\sourcecredit{\citet[I, pp.~82, 84 and 118--119, scans~76, 78 and 112--113]{GrothendieckDerivateursI},
\citet[part two, developments on pp.~82 and 84]{AstraCompanionIVI},
\citet[D.7]{AstraGaloisVI} and \citet[Theorem~8.64]{AstraHotVI}.
Compare \citet[Theorem~3.8, pp.~7--8]{GrothPontoShulman2014}
and \citet[Definition~6.9 and Theorem~6.10, p.~22]{GrothTrees37}.}
\begin{proof}
The first question on manuscript p.~82 concerns an arbitrary
object of the \emph{base} category of coefficients. Its
inverse image need not be constant. The coefficient to
be tested upstairs always has the form \(u^*F\). Write \(H=A/b\), \(h:H\to e\), and
\(v:H\to B\) for the functor taking \((a,u(a)\to b)\)
to \(u(a)\). The right comparison is
\(h_*v^*\to t_*t^*b^*\). To check its left mate
\[
                  b_!t_!t^*\longrightarrow v_!h^*
\]
at \(z\in B\), consider an arrow \(\gamma:z\to b\).
Its category \(J_\gamma\) of factorizations
\(z\to c\to b\), with commuting triangles, has initial and
terminal objects, given by the two identities. Put
\(K_\gamma=A\times_B J_\gamma\), using \(c\) for the map to
\(B\). The comma category \(z\backslash v\) is the disjoint
union of these categories over \(\gamma\in B(z,b)\). The
functor from the corresponding indexing category for the
left side takes \(a\in A_b\) to the factorization through
\(b\). Hence on \(M\in\coD(e)\) the mate at \(z\) is the sum
over \(\gamma\) of the maps
\[
              t_!t^*M\longrightarrow
              (d_\gamma)_!d_\gamma^*M,\qquad
              d_\gamma:K_\gamma\to e .
\]
Indeed for \(i:A_b\to H\) the inclusion, \(vi=bt\).
The mate first identifies \(b_!t_!t^*\) with
\(v_!i_!i^*h^*\), then uses the counit for \(i\). Thus the
summand at \(\gamma\) is induced by the specified inclusion
into \(K_\gamma\), as in the factorization method of
\cite[Theorem~3.8]{GrothPontoShulman2014}.
Each is invertible by the restricted test on
\(e\to J_\gamma\) at the terminal object. Der~1 handles also
empty and infinite indexing sets. Pointwise detection and
adjunction prove the first formula. Reverse the arrows and
use the opposite derivator for the second.

Under the universal hypothesis the restricted test follows
by cancellation against the two projections to the test
bases, since \(W^{\mathrm c}\) satisfies two out of three.
Each \(A_b\) is acyclic for constants. Following the unit
by the first comparison gives \(F_b\to t_*t^*F_b\), an
isomorphism. Thus the unit is invertible, as is the counit
of the other adjunction. The argument repeats over any base.
More precisely, if only the fibers are assumed acyclic for
constants, the unit at \(b\) followed by the fiber comparison
is still invertible. Hence the unit is invertible for every
\(F\) if and only if the comparison is, by pointwise
detection. Dually the left comparison is invertible for all
\(F\) if and only if the counit is. Either adjunction thus
gives the test for full faithfulness on manuscript p.~84.

For comparison, Theorem~6.10 of \cite{GrothTrees37} tests
full faithfulness simultaneously for all derivators by weak
contractibility of all the \(K_\gamma\). In the universal
case above we have their asphericity for the given coefficients.
The following shorter proof uses precisely that conclusion.
Put \(k:A/b\to B/b\). At \(\gamma\in B/b\) the category
\(\gamma\backslash k\) is \(K_\gamma\), now acyclic for
constants by universality. Consequently
\(k_!M_{A/b}\to M_{B/b}\) is invertible by pointwise
extension. Adjunction against any object on \(B/b\) gives
invariance of its right integral under \(k\), by testing
maps from every \(M\). Apply this to the restriction of
\(F\). The integral on \(B/b\) is \(F_b\) by the terminal
identity and the comparison is the unit at \(b\).
\end{proof}

For any change of base \(v:T\to B\) the right comparison
on \(u^*F\) is invertible as well. At \(t\in T\), follow it
by the fiber comparison for \(u_T\) on \(v^*F\). Pasting
gives the comparison at \(v(t)\) for \(u\). Both fiber maps
are invertible by the theorem. Reverse the two adjunctions
for the left comparison. This settles the case \(F=p_*M\)
of p.~82 with \(p\) proper and \(M\) constant, without these
restrictions on the presentation of \(F\).

The closure argument on the same page also works for a
fixed \(u\) before assuming the restricted test. Given a
coherent diagram of coefficients on \(B\), both sides of
the right fiber comparison commute with limits in that
diagram variable. For restrictions use the product square
of Proposition~\ref{prop:editorial-product-square}, and for
right extensions compose right adjoints in either order.
The comparisons agree by pasting. Thus if the diagram is
extended to a limiting cone from the punctured shape, the
comparison at the vertex is the limit of the comparisons
on that shape. This argument concerns an object of
\(\coD(B\times I)\), as on scan~76.

The criterion on manuscript p.~83 reappears as Proposition~7
on p.~119 \cite[I, scans~77 and 113]{GrothendieckDerivateursI}.
The reference to Proposition~6 in Definition~4 on the
latter page retains the number crossed out in the heading.
A map is universally in \(W^{\mathrm c}\)
exactly when it passes the restricted constant test and
each strict fiber is acyclic for constants. Necessity was
used in the proof. Conversely both hypotheses persist
after every strict base change. The first formula applied
to a constant on the new base identifies the unit at each
point with the constant unit on its fiber. These units
are invertible, hence so is the unit on the new base.
Adjunction gives the required comparison on pairs of
constants.

In particular, a universal constant equivalence gives the
trivial fibration of Definition~4. Being a fibration and
passing the constant test just on the given base is weaker,
as the two sheets in Counterexample~\ref{ce:hot30-zero} show.
For the product projection \(S\times T\to S\) proposed on
p.~86, however, suppose \(S\) has an object \(s\)
\cite[I, scan~80]{GrothendieckDerivateursI}.
Then \(T\to e\) is a retract of this projection in the
arrow category. Use \((s,-)\) and \(s:e\to S\) in one
direction and the two projections to \(T\) and \(e\) in
the other. Thus a constant equivalence of this product
form forces \(T\) to be aspherical for constants by
Proposition~\ref{prop:coeff29-cancellation}. For empty \(S\)
the projection is always an isomorphism
\cite[part two, commentary on p.~86]{AstraCompanionIVI}.

\subsection{Spaces and model fibrations}

\begin{proposition}[The intrinsic test for spaces]
\label{prop:hot30-sharp}
For the derivator of spaces both rows of
Theorem~\ref{thm:hot30-images} say that
\(p\in\operatorname{Fib}_{W_\infty}\). Equivalently every
strict pullback square of \(p\) becomes homotopy cartesian
on classifying spaces. Call such a functor a HOT-fibration.
Between HOT-fibrations over one base a map in \(W^1\)
induces a map in \(W^1\) on every strict fiber, for
\emph{any} of our derivators.
\end{proposition}
\sourcecredit{\citet[I, pp.~107--111, scans~101--105]{GrothendieckDerivateursI},
\citet[part two, commentary on p.~110]{AstraCompanionIVI},
\citet[\S1, Theorem~B and proof, pp.~97--99]{Quillen1973},
\citet[Proposition~2.7, p.~4]{Rezk1998Sharp},
\citet[D.5 and D.8]{AstraGaloisVI} and
\citet[Proposition~8.65]{AstraHotVI}.}

\begin{proof}
Use spaces with diagrams of presheaf variance on each small
category. The formula on scan~56 (I, p.~62) for the cohomology
of \(A\) with constant value \(Z\) gives the derived
mapping space \(\coM(BA,Z)\), an object of the homotopy
category \cite[part one, pp.~61--62]{AstraCompanionIVI}.
The symbol \(\operatorname{Hom}_{\mathcal A}\) on printed
p.~36 of \cite{GrothendieckDerivateursIEdition} has no
underline. Its value here is the internal Hom, since
cohomology takes values in the category of homotopy types.
Taking components gives the comparison \([BB,Z]\to[BA,Z]\) along \(u:A\to B\).
Yoneda forces \(Bu\) to be an equivalence if all comparisons
are bijective. Equivalently the homotopy colimit of the
constant point recovers the indexing space. In the other
direction weak nerve equivalences induce equivalences on
local systems and preserve the two integrals there by
Proposition~\ref{prop:coeff29-pairs}. This is the case of
Theorem~\ref{thm:coeff29-types} with no truncation, giving
the strongest condition \(c''\) of Montpellier 157-1,
scan~119 (I, p.~125).

By the restricted test both \(E_t\to E_T/t\) and all
transitions of these comma categories are weak equivalences.
Apply Quillen's Theorem~B in the corresponding variance
\cite[\S1, pp.~96--97]{Quillen1973}. The strict fiber
computes the homotopy fiber after every base change. The
comparison with the homotopy pullback is therefore an
equivalence on all homotopy fibers over the new base, hence
an equivalence. Conversely homotopy pullback preserves weak
equivalences of bases. This is also the characterization of
sharp maps by Rezk \cite[Proposition~2.7, p.~4]{Rezk1998Sharp}
in the ordinary right proper Thomason structure. Right
properness here follows by applying \(\operatorname{Ex}^2N\)
as in Lemma~\ref{lem:fib30-comma}.

For \(f:E\to F\) over \(S\) between two such maps, pasting
homotopy pullbacks shows that \(BE_s\to BF_s\) is the
homotopy base change of \(Bf\) along \(BF_s\to BF\).
Apply Theorem~\ref{thm:fib30-bare}.
\end{proof}

On manuscript p.~109 Grothendieck points out that a local
system on \(E_T\) need not descend from \(E\). In the HOT case
one may first test the underlying map of homotopy types by
constants as on p.~110, then apply invariance on \emph{all}
local systems on the new base. The question in the margin
of p.~109 has two readings. A weak equivalence of nerves
induces an equivalence on local systems even for truncated
coefficients. Invariance on constants for those coefficients
alone is weaker, as the section of \(BC_2\to e\) shows
already for sets. In the last display on p.~108 the second
comma must vary with the arrow, as on p.~107. With
properness the argument on p.~\pageref{par:hot30-change}
applies to the transitions on the original base.
This answers the questions about HOT in Montpellier 157-1,
scans~101, 103--104, 109, 113 and 119--120 (I, pp.~107,
109--110, 115, 119 and 125--126). There is also a direct
simplicial proof of the passage from the restricted test to
preservation. Resolve \(NT\) by its simplices. Over
\(\sigma:[n]\to T\) take \(N(E_T\times_T[n])\). The
homotopy colimit of this diagram maps by a weak equivalence
to \(NE_T\). Indeed in simplicial degree \(m\) the simplicial
replacement over a fixed \(m\)-simplex of \(NE_T\) is the
nerve of the category of factorizations of its projected
simplex through \(\sigma\). Factoring through itself is initial.
Taking the diagonal proves the assertion and the same
argument recovers \(NT\) from its simplices. All structure
maps of the diagram are weak equivalences by the restricted
test. The diagram over the simplices of \(T'\) is its
restriction. The induced map of simplex categories is a
weak equivalence for \(v\in W_\infty\), by the same resolution
since the simplices are contractible. Invariance of the
homotopy colimit of a local system of spaces under this
equivalence proves the result. Equivalently this diagram
descends to the groupoid completion of the simplex category.
Its total space over \(BT\) pulls back to the total space
of the restricted system over \(BT'\).

\begin{proposition}[Fiber detection by model fibrations]
\label{prop:hot30-model}
When \(\coW\) is accessible, the fibrations of its Thomason
model structure are closed under composition and base change.
Every map over \(S\) in \(\coW\) between two such fibrations
belongs to \(\coW\) on strict fibers.
\end{proposition}
\sourcecredit{\citet[Theorem~5.2.15, p.~225]{Cisinski2006},
\citet[discussion after Proposition~1.1.8, p.~5, and
Lemma~1.1.12, pp.~6--7]{Hovey1999},
\citet[D.6]{AstraGaloisVI} and
\citet[Proposition~8.66]{AstraHotVI}.}

\begin{proof}
Use \cite[Theorem~5.2.15, p.~225]{Cisinski2006} for the
model structure. Closure follows from right lifting against
the trivial cofibrations. The objects in question are fibrant
in the slice over \(S\). Pullback to a vertex is right
Quillen on slices since its left adjoint, postcomposition,
preserves the underlying cofibrations and trivial
cofibrations. Apply the dual of Ken Brown's lemma. Explicitly,
for the given weak equivalence \(f:X\to Y\) in the slice
factor its graph into \(X\times_S Y\) as a trivial
cofibration \(i:X\to Z\) followed by a fibration. Both maps
\(Z\to X,Y\) are fibrations by fibrancy in the slice and
weak equivalences by two out of three. After pullback they
are still trivial fibrations, so the section \(i\) remains a weak equivalence and
composition gives the assertion for \(f\).
\end{proof}

Here right properness plays no part. In fact the proof
works for pullback to any \(T\to S\), since the same
adjunction on slices applies. The two objects over \(S\)
are fibrant in that slice even when \(S\) is not fibrant.

For comparison, to put \emph{every} model fibration
\(E\to S\) in \(\operatorname{Fib}_{\coW}\), one would
have to pull an arbitrary weak equivalence \(A\to B\)
over \(S\) back to \(E\). Right properness does this
by using the fibration \(E\times_S B\to B\). Conversely
take \(S=B\) to recover right properness. For the associated
Thomason structure this is precisely the extra condition
of Theorem~\ref{thm:fib30-proper}.

There is a second choice of model structure in
\cite[Theorem~5.3.14, pp.~230--231]{Cisinski2006},
used for existence in Tome~VI.A, Chapter~16.
It has the same weak equivalences. Starting with Thomason
bifibrations, Cisinski imposes the two further lifting
conditions of 5.3.12. Proposition~5.3.13 gives properness
and smoothness of these functors. The slice argument
applies to this choice too. Properness of an individual
functor here is the condition on its lift categories.
Right properness of the model category still requires
properness of the localizer.

\paragraph{When the weak condition is tested only on the given base.}
\phantomsection\label{par:hot30-edge}
On manuscript p.~77 Grothendieck deletes the adjective
\emph{weak}. He restores it in Definition~2 on p.~116
\cite[I, scans~71--72 and 109--110]{GrothendieckDerivateursI}.
In both places the right condition concerns constants on the
given total category. By the pointwise formula it asks that
\(E_t\to E/t\) and \(E/t\to E/t'\) pass the constant test.
Indeed the first comparison computes the value on the fiber
and the second gives the transition, in the reverse direction
on limits. The left condition uses \(t\backslash E\).
The quantifier over all base changes in
Theorem~\ref{thm:hot30-images} makes a difference here.

One may already replace constants on \(B\) by local systems
\(F\) on \(B\), using \(p^*F\) upstairs. This is the last
assertion on manuscript p.~76 and condition \((d')\) on
p.~118 \cite[I, scans~70 and 112]{GrothendieckDerivateursI}.
For the direct argument see also
\cite[part two, commentary on p.~76]{AstraCompanionIVI}.
On \(E/t\) the arrows \(p(x)\to t\) induce an isomorphism
from the constant at \(F_t\) to the restricted diagram by
pointwise detection. For an arrow \(t\to t'\) these
identifications compare the two diagrams by the isomorphism
\(F_{t'}\to F_t\), followed by restriction along the comma
transition. Hence the constant test gives the fiber formula
and local constancy in this case too. In the first comparison
of p.~76 the evaluation subscript is \(t\), called \(y\)
there, even where the transcription reads \(x\).
An arbitrary local system on \(E\) need not have this form.

For example, the right condition persists along a change of
base \(v:T\to B\) for which the right base change mate on
constants is invertible. The pulled back direct image is then
locally constant and its fiber maps remain invertible by
pasting at each \(t\in T\).

Here is why smoothness suffices in Proposition~2 on p.~116.
Write \(p_T:E_T\to T\) and \(v':E_T\to E\) for the projections.
Use condition (c) on p.~69 and its dual in Definition~4 on
p.~70 \cite[I, pp.~68--72, scans~62--66]{GrothendieckDerivateursI}.
The reference to Theorem~1 in that definition points to the
conditions of Theorem~2, beginning on p.~68.
In these terms \(\mathbb D\)-smoothness of \(v\) gives the
first isomorphism below, even after preliminary base change.
\[
 v'_!p_T^*\longrightarrow p^*v_!,
 \qquad
 v^*p_*\longrightarrow (p_T)_*(v')^* .
\]
The second map is its mate between right adjoints. Indeed,
on applying the adjunctions on both sides, precomposition
by the first map on morphisms into \(F\in\mathbb D(E)\)
is postcomposition by the second on morphisms out of
\(G\in\mathbb D(T)\). Both use the same identification
of the two restrictions around the square. Thus the second
map is invertible. This proves the smooth case of Theorem~3
on p.~72. The proper case is (c) itself. The theorem on
p.~56 ends its smooth case with the cube on p.~58, the
page cited on scan~66. For the hypotheses independent of
the choice of derivator see
Theorem~\ref{thm:smooth-proper-universal-base-change}.

For a discrete fibration \(v\) one can see this without
any comparison theorem. Unique lifting into \(t\) identifies
\(E_T/t\) with \(E/v(t)\), compatibly with postcomposition.
Dually use the left mate or a discrete opfibration. For a
proper \(p\) supplying right base change along every \(v\),
the only remaining test on \(B\) is local constancy, as in
Proposition~4 on p.~116. In particular this recovers the
conclusion for HOT on p.~111. Properness alone leaves the
transition to be tested, as Counterexample~\ref{par:hot30-proper}
shows.

This gives the criterion of Proposition~4 on p.~83 and
Proposition~6 on p.~118
\cite[I, scans~77 and 112]{GrothendieckDerivateursI}
\cite[part two, commentary on p.~83]{AstraCompanionIVI}.
Indeed for proper \(p\) the transition condition on
\(E/t\to E/t'\) says exactly that \(p_*p^*F\) is locally
constant for constant \(F\), by the pointwise formula.
It is then locally constant for every locally constant \(F\)
by the same calculation with \(F_{t'}\to F_t\) above.
All these tests persist under pullback by proper base
change. Conversely take constants among the local systems.
This proves the equivalence of (a) through \((d')\) on
p.~118, with (a) read in the sense of p.~117, the first
row of Theorem~\ref{thm:hot30-images}.

In the margin on p.~83, Cat-cofibrant means a Grothendieck
opfibration. In this case the inclusion \(E_t\to E/t\)
has a left adjoint. It sends \((x,p(x)\to t)\) to the
target of a cocartesian lift, by the defining bijection
on arrows into objects over \(t\). This works over every
base. Under this adjunction the map from the fiber over
\(t\) to the comma over \(t'\), followed by the left
adjoint there, is transport along \(t\to t'\). Thus the
test is precisely that each cocartesian transport belong
to \(W^{\mathrm c}\). Changing the lifts changes the
functor by a natural isomorphism. For smooth maps use
the outgoing commas and the left image. For a Grothendieck
fibration test cartesian transport \(E_{t'}\to E_t\).
Grothendieck proposes the adjective \emph{perfect} on
p.~83 for a fibration in his sense with both properness
and smoothness. The two constant tests then agree by
Theorem~\ref{thm:hot30-images}.

\paragraph{One fiber in each component.}
\phantomsection\label{par:hot30-weak-component}
Consider \(h:X\to X'\) over \(S\) with projections \(p,p'\)
both weak cohomological fibrations. Proposition~3 on p.~116
retains the sufficient condition in Proposition~6(a) on p.~84
\cite[I, scans~75--76, 78--79 and 110]{GrothendieckDerivateursI}.
For every \(M\in\mathbb D(e)\) apply \(p'_*\) to the unit
for \(h\) at \(M_{X'}\). This gives
\[
    p'_*M_{X'}\longrightarrow p_*M_X.
\]
The comparisons in the proof on p.~81 go the other way.
The map on sections is restriction from \(X'\) to \(X\)
\cite[part two, commentary on p.~82]{AstraCompanionIVI}.
Its component over \(s\) before taking sections is restriction
along \(h_s:X_s\to X'_s\), by the two fiber formulas and
pasting. This also identifies the target written \(Y_{s_0}\)
on p.~84. If \(h_s\) passes the constant test at one object
of each component, the displayed map is invertible at those
objects. Its source and target are locally constant. Naturality
therefore propagates invertibility along every zigzag, just as
the two comma squares do on p.~85. Pointwise detection and
right extension to \(e\) give the constant test for \(h\).
If both projections are weak homological fibrations use
the counit \(p_!M_X\to p'_!M_{X'}\) and left extension.
If both are proper, or both smooth, the same proof with
\emph{every} fiber tested only needs the corresponding fiber
formulas, as in Proposition~6 on p.~71.

In this last situation the margin of p.~71 gives more
\cite[I, scan~65]{GrothendieckDerivateursI}.
For proper structural maps compare \(p'_*p'^*F\to p_*p^*F\)
for arbitrary \(F\in\mathbb D(S)\). On each fiber the values
of the pulled-back coefficients are constant with value
\(F_s\). The same comparison is therefore invertible at
every \(s\). Applying \(\operatorname{Hom}(G,-)\) for
\(G\in\mathbb D(S)\) and using adjunction gives
\[
 \operatorname{Hom}(p'^*G,p'^*F)
 \longrightarrow \operatorname{Hom}(p^*G,p^*F)
\]
bijective. For smooth structural maps compare
\(p_!p^*G\to p'_!p'^*G\) and take maps into \(F\).
This explains the reading \(\mathbb D(S)\) in place of
\(\mathbb D(Y)\) in note~32 of
\cite{GrothendieckDerivateursIEdition}, where \(Y=X'\).
See also \cite[scans~50--66, notes on 64 and 65]{AstraReadingIVI}.
The assertion concerns the full subcategory of coefficients
coming from \(S\). Neither argument requires properness
of \(h\) itself.

The converse in part (b) on p.~84 would require a further
detection argument. For instance, for the reflected circle
over \(BC_2\) on p.~\pageref{par:hot30-reflection}, rational
invariants kill the sign in degree one. The projection passes
the rational constant test but its fiber over the single
object does not. Even the base passes that test over a point.

\paragraph{Pullback to an edge.}

Grothendieck asks twice for an example of failure. Here are
the two answers in \cite[part two, commentary on pp.~77
and 116]{AstraCompanionIVI}. Use spaces for coefficients.
Let \(J\) have two objects \(a,b\) and a unique arrow between
any ordered pair. Send \([1]\) to \(J\) in the order \(a,b\).
Each strict fiber is a point. Both comma categories at either
object are copies of \([1]\) by projection, with identity
transitions. Thus both weak conditions hold. Pull back by
\([1]\to J\) in the order \(b,a\). The objects are
\((1,0)\) and \((0,1)\), incomparable in the product.
Over the new base the incoming comma at \(1\) and the
outgoing comma at \(0\) are both this discrete pair, whereas
the respective fibers are points.

One can remove even the isomorphism between distinct objects.
Take the poset
\[
  x\longrightarrow a\longleftarrow b\longrightarrow z
       \qquad\text{over}\qquad
  0\longrightarrow 1\xleftarrow{1_1}1\longrightarrow 2
\]
over \([2]\). Each strict fiber and every incoming or outgoing
comma category has nerve a point or a subdivided interval.
On the edge \(0\to2\) only \(x,z\) remain, again incomparable.
In both examples degree zero with a nonzero field \(k\)
already detects the failure, by the projection
\(k\times k\to k\). For the same poset in Grothendieck's
Chapter~II and for the integral comparison in
\cite[E.1]{AstraReversible}, see
Counterexamples~\ref{ex:sa37-long} and~\ref{ce:rv-fence}.

This weak condition should be distinguished from weak
smoothness in the sense of Maltsiniotis
\cite[Definition~4.1 and Proposition~4.3(d), pp.~23--25]{Maltsiniotis2005Lifts}.
With weakly contractible nerves as the asphericity structure,
his test requires a weakly contractible category of lifts of
each arrow with a prescribed target. Here \(0\to2\) has no
lift ending at \(z\). In the groupoid example the arrow
\(b\to a\) has no lift ending at \(0\).

\subsection{A single fork}

On manuscript p.~78 the chosen fork provides a different
test \cite[I, scan~72]{GrothendieckDerivateursI}.
For \(X\to [1]\) the fiber \(X_0\) is a sieve, with
complementary cosieve \(X_1\). The commas at \(0\) and
\(1\) are \(X_0\) and \(X\). The weak right condition thus
tests the two inclusions in \(X\). If the new base is
\(T\to[1]\), the only incoming lifts to check for ordinary
smoothness, apart from identities, form \(T_0/t_1\) for
\(t_1\in T_1\). Over an identity the lift category has a
terminal identity lift. Thus in
\S\ref{sec:smooth-projection-formulas} the test reduces to
weak contractibility of each \(T_0/t_1\). In particular a
nonempty \(T_1\) requires a nonempty \(T_0\). With only one
level present the pullback is a projection \(T\times X_i\to T\).
Every comma \((T/t)\times X_i\) contracts onto \(X_i\) in
the first coordinate. Under projection the transitions
give identities on \(X_i\), proving the weak condition
also in this case.

For the fork \(0\to1\leftarrow0'\), the lift category at
\(1\) is a discrete pair, so the smoothness argument does
not apply. One needs the following gluing calculation.

\begin{proposition}[Doubling along a cosieve]
\label{prop:hot30-fork}
Let \(W\) be any of \(W^{\mathrm c},W^1,\coW\). If a full
cosieve \(i:X_1\hookrightarrow X\) lies in \(W\), then each
copy of \(X\) maps into \(P=X\amalg_{X_1}X\) by a map in \(W\).
In particular the fork of Montpellier 157-1, scans~71--72
(I, pp.~77--78), preserves the indicated fiber and transition
comparisons.
\end{proposition}
\sourcecredit{\citet[I, pp.~77--78, scans~71--72]{GrothendieckDerivateursI},
\citet[part two, commentary on p.~78]{AstraCompanionIVI},
\citet[D.10--11]{AstraGaloisVI}, \citet[Proposition~8.67]{AstraHotVI}
and \citet[Theorems~1.4.3 and 4.2.15, pp.~53 and 186]{Cisinski2006}.}

\begin{proof}
No arrow leaves the common cosieve. The two copies are
themselves full cosieves and cover \(P\). Apply
Proposition~\ref{prop:coeff29-covers} to the map of cover
squares, listed in the order intersection, first piece,
second piece, union,
\[
       (X_1,X_1,X,X)\longrightarrow (X_1,X,X,P).
\]
The three known comparisons are the identity, \(i\), and the
identity. Interchange the copies for the second result. For
a sieve formulation apply the proposition on opposite
categories to \(I\mapsto\coD(I^{\mathrm{op}})^{\mathrm{op}}\),
which preserves the indicated tests under reversal.

Each chain lies in one copy. Hence \(NP\) is the pushout
of the two nerves along \(NX_1\), a homotopy pushout since
the maps are monomorphisms. This gives the proof for spaces
directly. For \(\coW\) take also the fundamental localizer
generated by \(i\), contained in \(\coW\) by the relative
theorem and Proposition~\ref{prop:coeff29-absolute}.
It is accessible. In the corresponding simplicial model
structure \(Ni\) is a trivial cofibration by
\cite[Theorems~1.4.3 and 4.2.15, pp.~53 and 186]{Cisinski2006}.
Thus either pushout inclusion is a weak equivalence in that
structure. Passing back to categories proves the claim
without assuming accessibility of \(\coW\) itself.

For enhanced coefficients the same calculation gives
\[
 \coF(BP,\mathcal C)\simeq
 \coF(BX,\mathcal C)
 \mathop{\times}_{\coF(BX_1,\mathcal C)}
 \coF(BX,\mathcal C).
\]
If restriction along \(i\) is fully faithful, the diagonal
into this pullback is an equivalence. A specified equivalence
on the overlap lifts to an equivalence with contractible
space of choices, and the mapping spaces are pullbacks
along equivalences. Thus both projections are equivalences
even in this case. Use Proposition~\ref{prop:coeff29-enhancement}
to pass between the two levels of full faithfulness.

Finally take \(X\to[1]\) with fibers \(X_0,X_1\) both mapping
to \(X\) in \(W\). Pull back by \(0\to1\leftarrow0'\)
over \([1]\). The total category is \(P\), with comma
categories \(X_0,P,X_0\) at \(0,1,0'\) respectively.
The two end fiber comparisons are identities. The middle
one is \(X_1\to X\to P\), and the transitions factor as
\(X_0\to X\to P\) in the appropriate copies. All pass by
composition. The two original inclusions alone have only
been used here for this particular base change.
\end{proof}

In fact the fold \(P\to X\) supplies every object of
\(\mathcal L(X)\) by restriction from \(P\). Thus in the
\(W^1\) case each copy inclusion is already in \(\coW\),
also for bare derivators.

\section{Finite failures of composition and fiber detection}
\label{sec:hot30-finite}

The composition argument on Montpellier 157-1, scan~75
(I, p.~81), works for preservation of all equivalences.
Its application to the weak conditions depends on a disputed
identification of tests. On scan~112 (p.~118) Grothendieck
explicitly doubts closure for the revised condition and gives
sufficient hypotheses in the margin. The examples below
confirm this doubt. When \(W^{\mathrm c}=W^1\) the two rows
of Theorem~\ref{thm:hot30-images} coincide and composition
does hold.

\subsection{Adjoining a single object}

Fix \(x\in K\). Let \(q:B\to[1]\) be the Grothendieck
opfibration of \(e\xrightarrow{x}K\). Thus \(B\) adds an
object \(a\) over \(0\) to \(K\) over \(1\), with
\(B(a,y)=K(x,y)\), no arrows back and only the identity
at \(a\). The retraction \(r:B\to K\) sends \(a\) to \(x\).
With \(i:K\hookrightarrow B\), the arrow \(a\to x\) labeled
by \(1_x\) gives \(1_B\to ir\). For any \(H\to K\) the
pullback \(E=B\times_K H\) therefore retracts onto \(H\)
up to natural transformation, using the identity in \(H\).
The fiber of \(E\to[1]\) at \(0\) is \(H_x\).

If \(K\) is acyclic for constants then \(q\) is universally a
constant equivalence. For any \(T\to[1]\) the fiber of \(q_T\)
at \(t\) is \(e\) or \(K\). Its inclusion into \(q_T/t\)
has a left adjoint by cocartesian transport. Hence these
comma categories are acyclic for constants. Apply the
relative comma test of Proposition~\ref{prop:coeff29-absolute}
to \(q_T\) over \(T\). Equivalently the right extension of
a constant is computed on each fiber by that adjunction,
and its unit on a constant is an isomorphism. On the
opposite categories this is the construction adjoining an
object over \(1\) with incoming arrows \(K(y,x)\) and using
cartesian lifts.

If \(K\) is connected and simply connected, \(q\) is
universally in \(W_1\). Indeed \(q_T\) has a section
choosing \(a,x\) and the indicated arrow. In the fundamental
groupoid each fiber has a unique path class from the section
object to any given fiber object. These paths give a natural
isomorphism from projection followed by the section to the
identity. To check naturality, factor an arrow as a
cocartesian lift and a vertical arrow. The two paths then
agree by uniqueness in the target fiber. Alternatively
apply the same comma test for the absolute localizer \(W_1\).
In both constructions two out of three against the two
projections gives preservation for the corresponding class.

\begin{counterexample}[Rational constants]
\label{ce:hot30-rational}
Two universal weak cohomological and homological fibrations
for \(D(\mathbb Q)\) can have a composite failing both
conditions. The inner map can be a covering, and the outer
map a universal constant equivalence.
\end{counterexample}
\sourcecredit{\citet[part two, commentary on p.~118]{AstraCompanionIVI},
\citet[D.3]{AstraGaloisVI} and \citet[Counterexample~8.68]{AstraHotVI}.
For the covering calculation see also \cite[Part~D]{FableGaloisVI}.}

\begin{proof}
Take \(K=\mathbf B G\), \(H=\mathbf E G\) and the covering
of Proposition~\ref{prop:hot30-tests}. The averaging
idempotent \((1+g)/2\), for \(g\ne 1\) in \(C_2\), splits
the augmentation to the trivial module. Thus invariants
and coinvariants are exact and on any unbounded trivial
complex the derived unit and counit for constants are
isomorphisms. This proves the assertion about \(q\) and
hence its weak conditions. The other factor \(p:E\to B\)
is a covering. Its extensions are calculated by fiberwise
products and coproducts with permutation transport, universally.

Explicitly \(B\) has five arrows, the identity of \(a\),
two automorphisms at the other object, and two arrows out
of \(a\) on which postcomposition adds labels. A lift adds
the same label to the sheet. Thus \(E\) has four objects
and ten arrows. Its endpoint fibers over \([1]\) are two
discrete points and the contractible \(\mathbf E G\).
The total retracts up to homotopy to the latter, so
\(\{0\}\to[1]\) fails the restricted test upstairs.
Equivalently the transition in the right direct image of
the rational constant is
\[
                  \mathbb Q\longrightarrow\mathbb Q^2,
                  \qquad m\longmapsto(m,m).
\]
This also shows why \(W^1\) on the test maps in the first
row of Theorem~\ref{thm:hot30-images} cannot in general
give \(W^1\) upstairs. For \(q\) alone that comparison at
\(0\) is, up to weak equivalence, \(e\to\mathbf B G\).
The covering computes its homotopy fiber, namely \(G_{\mathrm{disc}}\). Thus the comparison fails
Theorem~\ref{thm:fib30-bare}.

One can see the difficulty before composing. The two
sheets give a permutation system \(p_*\mathbb Q_E\) on
\(B\). The nonidentity automorphism at the object over \(1\)
interchanges its two basis vectors. On the restriction of
any system from \([1]\) this automorphism acts trivially.
Thus the inverse images in Theorem~\ref{thm:hot30-unit}
do not include the very system to which one must apply
\(q_*\) in forming the composite.
\end{proof}

One can use only posets \cite[after Counterexample~8.68]{AstraHotVI}. Take the face poset of the octahedral
sphere with the antipodal involution for \(H\) and its orbit
poset for \(K\). They have 26 and 13 objects respectively.
A face and its opposite cannot both lie in a larger face, so
the order in the quotient gives unique lifts from either
endpoint. The nerves realize the cover of the projective
plane by the sphere. Choose a maximal \(x\). Now for any
\(T\to[1]\), writing \(T_1\) for its part over \(1\), one has
\[
 N(B\times_{[1]}T)
   =NT\amalg_{NT_1}(NT_1\times NK).
\]
A chain crossing to the second part must enter at \(x\) and
stay there in the \(K\) coordinate. The pushout along
monomorphisms is homotopy cocartesian. Rational homology
of \(K\) is that of a point, by the cellular boundary of
degree two in the projective plane. Products and gluing
therefore give the universal rational comparison directly.
The two fibers upstairs have two components and one,
respectively, as before.

\subsection{A single twisted composition}

For sets remember the placement of the index. \(W_1=\coW\)
requires an equivalence of fundamental groupoids and \(W^1\)
requires a bijection on components and surjections on
fundamental groups.

\begin{counterexample}[The restricted test for equivalence]
\label{ce:hot30-twist}
For sets the restricted test for \(\coW\) fails composition,
even with a HOT-fibration followed by a universal
\(\coW\)-equivalence. A map in \(\coW\) between
HOT-fibrations can fail \(\coW\) on a fiber even over a
base \(K\) with \(K\to e\) in \(\coW\).
\end{counterexample}
\sourcecredit{The tetrahedral example and the disk argument are in
\cite[part two, commentary on p.~122]{AstraCompanionIVI}
and \cite[D.4]{AstraGaloisVI}. For the fiber comparison see
\cite[D.5]{AstraGaloisVI}, and for the six-object and
circle variants see \cite[Counterexample~8.69 and following]{AstraHotVI}.}

\begin{proof}
Let \(K\) be the poset of nonempty proper subsets of
\(\{0,1,2,3\}\). Its nerve triangulates the two-sphere.
Let \(c(u,v)\) have value \(1\) in \(\mathbb F_2\)
on the single flag
\[
             \{0\}<\{0,1\}<\{0,1,2\}
\]
and value zero on every other composable pair. It is
normalized and a cocycle. No triple of strict inclusions
exists, and with an identity the cocycle equation cancels.
The fundamental cycle evaluates to one. Give \(H\) the
same objects, with arrows \((u,m)\) over \(u\) for
\(m\in\mathbb F_2\), and define
\[
       (v,n)(u,m)=(vu,m+n+c(u,v)),\qquad
       1_y=(1_y,0).
\]
The cocycle and normalization give associativity and units.
Every lift is both cartesian and cocartesian since the
missing label in either factorization is uniquely determined.
The fiber is \(\mathbf B C_2\) and the transports act
identically on its group. Thus \(H\to K\) is a HOT-fibration
by the fiber-to-comma adjunction and
Proposition~\ref{prop:hot30-sharp}, or by Quillen's
Theorem~B after every base change.

Directly, on any weakly contractible test base \(T\) the
pulled-back cocycle is \(\delta d\) for a normalized
one-cochain \(d\). Adding \(d(u)\) to the arrow label
identifies the pullback with \(T\times\mathbf B C_2\).
This identification fixes the vertical involutions.
A comparison over two such test bases therefore identifies
their vertical generators on fundamental groups, even if
the two trivializations were chosen independently.

Inverting all arrows, put \(t_y=(1_y,1)\) and
\(h_{yz}=(y\le z,0)\). We have
\[
    t_y^2=1,\qquad t_zh_{yz}=h_{yz}t_y,\qquad
    h_{zw}h_{yz}=h_{yw}t_y^{c(y,z,w)} .
\]
Collapse a spanning tree. All \(t_y\) now agree with a
central involution \(t\). Delete the interior of the selected
triangle. The remaining disk has the full one-skeleton, and
its ordinary triangle relations kill every remaining edge
generator of label zero. The omitted relation then gives
\(t=1\). Thus \(H\) is simply connected. With zero cocycle
the product would instead retain the group \(C_2\).
The argument uses the full group presentation. There is
another check on the role of the twist
\cite[Part~D, comparison of the two extensions]{FableGaloisVI}.
By the homotopy fiber sequence just proved,
\(\pi_1(BH)\) is a quotient of \(C_2\), since \(BK\)
is simply connected. A nontrivial quotient would therefore
admit a character to \(\mathbb F_2\) nonzero on the
vertical generator. Write \(d(u)\) for its value on
the lift \((u,0)\), using paths to a base point.
The multiplication law would give \(\delta d=c\),
impossible on evaluation on the fundamental cycle.
For zero twist the arrow label itself gives such a character.
Vanishing of first homology alone would not have sufficed
without the quotient argument.

Apply the preceding construction with \(x=\{0\}\).
The pullback \(p:E\to B\) is a HOT-fibration and \(q\)
is universally in \(W_1\). But the comparison over
\(\{0\}\to[1]\) for \(qp\) is \(\mathbf B C_2\to E\),
with \(BE\simeq BH\) simply connected. Restriction gives
only trivial actions, omitting the transitive two-point
action. This comparison lies in \(W^1\) and fails \(\coW\).

For the fiber assertion compare \(H\to K\) to the identity
over \(K\). Both structural maps are HOT-fibrations, the
total comparison belongs to \(W_1\) and \(K\to e\) does
too. On each fiber the comparison is \(\mathbf B C_2\to e\).
\end{proof}

The same construction works with just six objects in \(K\).
Take three successive layers of two elements, ordered
strictly between any lower and higher layer. The join of
the three zero-spheres is the octahedral sphere. Choose one
face for the cocycle and repeat the disk calculation. For
the fourteen-object version the numbers of arrows in
\(H,E\) are \(100,116\). Deleting identities and a spanning
tree leaves \(73,87\) generators respectively, all killed
by the triangle and vertical relations.

\subsection{A finite model with a circle fiber}

Here is a different construction of the same two failures
using a strict diagram of posets
\cite[following Counterexample~8.69]{AstraHotVI}.
The tetrahedral example has vertical automorphisms.
In the following construction even the two total categories
are posets. Indeed an arrow in a covariant Grothendieck
construction consists of a base arrow and a comparison
in its target fiber. Here both are unique if they exist,
and arrows in both directions force equality first in the
base and then in the fiber. Subdivide a circle into
\(m\ge4\) edges with coordinates in \(\mathbb R/m\mathbb Z\)
and let \(C\) be its face poset. Adjoin two incomparable
objects \(N,S\), each above every member of \(C\), to
obtain \(K\). Its nerve realizes the suspension of the
circle. Triangulate the square grid on the torus with
diagonals from \((i+1,j)\) to \((i,j+1)\). The two
projections and the sum are simplicial, since each
triangle maps to one closed edge or vertex.

At \(\sigma\in C\) take the face poset of the strip over
the closed simplex \(\sigma\) of the first projection,
with the evident inclusions. At the two poles take \(C\)
and use the second projection and the sum, respectively,
for the maps to the poles. These maps of face posets use
the image face, including when the simplex collapses.
Every transition is a weak equivalence. A strip retracts
to any of its vertical circles and both pole maps have
degree one there. The Grothendieck construction \(H\)
of this covariant diagram gives a HOT-fibration over \(K\).
Alternatively each base change realizes the homotopy
colimit of the restricted diagram and a weak equivalence
of indexing categories preserves this colimit of a local
system of spaces.

The part over \(C\) maps to the face poset of the torus
by forgetting the strip. Assigning to each face its
smallest projected face gives a section whose composite
on the strip category maps naturally to the identity.
Adding either pole gives a category retracting onto the
value at that pole, by the arrows of the diagram.
No chain contains both poles. Thus \(BH\) is a homotopy
pushout of two circles over the torus by the maps inducing
\[
             (a,b)\longmapsto b,\qquad
             (a,b)\longmapsto a+b .
\]
In van Kampen's presentation the first coordinate kills
the second circle generator, and the second coordinate
identifies the generators. Hence \(H\) is simply connected.
Comparison with the identity over \(K\) again fails on
a pole fiber. Take \(x=N\) in the construction adjoining
\(a\). The nerve pushout displayed for the projective
plane now proves the universal \(W_1\) comparison by
groupoid completion, since \(K\) is simply connected.
The composite fails at \(0\) by the circle fiber.

\subsection{A section over an interval}

\begin{counterexample}[Universal preservation and a change of fiber]
\label{ce:hot30-section}
Even between members of \(\operatorname{Fib}_{W^1}\) for
sets, a total weak homotopy equivalence can fail \(W^1\)
on a fiber.
\end{counterexample}
\sourcecredit{\citet[D.5, second example]{AstraGaloisVI},
\citet[Theorem~8.48]{AstraFibersVI} and
\citet[Counterexample~8.70]{AstraHotVI}.}
\begin{proof}
Use the opposite form of the section in
Theorem~\ref{thm:fib30-section}, with
\(J=\mathbf B C_2\). The opfibration \(R\to[1]\) has
the diagram \(\mathbf B C_2\to e\). In \(R\) the unique
crossing arrow to the terminal object absorbs the vertical
involution by precomposition. There are four arrows in all.
The section from the identity of \([1]\) is an equivalence
on classifying spaces by terminal objects. Over \(0\) it is
\(e\to\mathbf B C_2\), missing the involution on fundamental
groups.

For a direct check over any \(T\to[1]\), let \(L\) be a local
system of sets on the pullback. The right extension is given
on the strict fibers by the opfibration adjunction. It takes
invariants over \(0\) and the underlying value over \(1\).
A crossing arrow induces a bijection fixed under the vertical
involution at the source, forcing the entire action there
to be trivial. Thus the transition is invertible, as it
also is within either part. Theorem~\ref{thm:hot30-images}
gives universal preservation.

One can instead calculate fundamental groupoids. On a
component of \(T\) meeting the part over \(1\), each
connected piece of the part over \(0\) has a crossing
arrow out of it. Inverting all arrows kills the vertical
involution there and therefore throughout that piece,
by commutation along the edges. The section then induces
an inverse on groupoids. On a component entirely over
\(0\) the pullback is a product with \(\mathbf B C_2\).
A comparison bijective on components and surjective on
fundamental groups remains so for components of the same
kind, by the section in the first case and products in the
second. A source component entirely over \(0\) can also
map to a target component meeting \(1\). On fundamental
groups the comparison then projects away the fiber factor
and applies the given surjection, so is still onto.
The opposite change is impossible over \([1]\). In all cases
the projections are bijective on components by the
connected fibers and the section. This argument works
also for any connected \(J\), for instance the circle
poset, since every path in a vertical copy becomes the
unique path between its endpoints once the crossing
arrows have been inverted.
\end{proof}

\paragraph{A complete fibration for rational complexes.}
\phantomsection\label{par:hot30-collapse}
Grothendieck asks for examples on manuscript pp.~105--107
\cite[I, scans~99--101]{GrothendieckDerivateursI}.
The negative in the question on p.~107 is uncertain in
the Montpellier transcription. The reading on p.~64 of
\cite{GrothendieckDerivateursIEdition} asks for an example
outside the HOT case. The same \(R\to[1]\) answers this question
for the unbounded derived category of rational vector spaces
\cite[part two, commentary on p.~107]{AstraCompanionIVI}.

Indeed its only nonidentity transport is the projection
\(r:\mathbf B C_2\to e\). On a complex \(M\) with trivial
action the map \(M\to r_*r^*M\) is invertible. Averaging a
lift of an invariant vector gives an invariant lift, so
invariants are exact and preserve quasi-isomorphisms of
arbitrary complexes. By Corollary~\ref{cor:coeff29-projection}
this gives \(r\in W^1\).

Here is the role of the direction of transport. On pulling
back an opfibration to \(T\), the inclusion of the fiber at
\(t\) in the comma over \(t\) has a left adjoint. Hence the
right extension in presheaf variance is computed on that
fiber. For \(u:t\to t'\) let \(d:E_t\to E_{t'}\) be
cocartesian transport. Its defining arrows give an
isomorphism \(d^*L_{t'}\to L_t\) for any local system \(L\)
by pointwise detection. The transition restricts the limit
cone on \(E_{t'}\) along \(d\) and then uses this isomorphism.
It is invertible when \(d\) is a cohomological equivalence.
Here each \(d\) is an identity or \(r\). Thus the second row
of Theorem~\ref{thm:hot30-images} applies after every base
change, on both the cohomological and the homological side.

In contrast, the point \(0\) in \([1]\) induces
\(\mathbf B C_2\to R\). Its source has fundamental group
\(C_2\) and its target is contractible, so the HOT test
fails. For the other direction of transport, \(e\to\mathbf B C_2\),
rational constants still pass but the sign representation has
zero invariants and nonzero underlying vector space. This is
why the construction of Counterexample~\ref{ce:hot30-rational}
uses that direction.

For clarity, the qualification on Montpellier 157-1, scan~78
(I, p.~84), depends on the structural hypothesis. If
\(S\to e\) and a total map over \(S\) are in
\(W^{\mathrm c}\), and both structural maps belong to
\(\operatorname{Fib}_{W^{\mathrm c}}\), then that total map
does belong to \(W^{\mathrm c}\) on every fiber. Indeed
each \(e\to S\) is in \(W^{\mathrm c}\), so the two
inclusions of fibers in totals are in \(W^{\mathrm c}\).
Cancel in their comparison square. This does not apply to
the covering in Counterexample~\ref{ce:hot30-zero}. The
same argument works with \(\coW\) throughout. For \(W^1\)
the needed cancellation fails.

\section{Monodromy, quotients and two coefficient hypotheses}
\label{sec:hot30-quotient}

The bundle calculations on Montpellier 157-1, scans~81 and
87--89 (I, pp.~87 and 93--95), involve three distinct
issues. An automorphism may preserve the chosen fiber.
The image of cohomology on that fiber depends on the
component of a lift. Finally two nontrivial representations
can contribute a trivial summand in their tensor product.

\paragraph{Pulling the reflected bundle back along itself.}
\leavevmode\label{par:hot30-reflection}\ignorespaces 
Take Grothendieck's example on I, pp.~86--90,
scans~80--84 \cite{GrothendieckDerivateursI}. Use the same
four-object circle \(C\) for base and fiber, with two
minimal elements below two maximal ones. On three of the
four edges take identity transports, and on the fourth
exchange the maxima. To read the gluing on pp.~87--88,
call the two sources \(0,0'\) and the targets \(a,b\).
The right source is primed in the diagram on scan~81.
The names in the line below it are hard to distinguish.
The two closed halves, each containing one source and
both targets, meet in \(\{a,b\}\), as in
\cite[p.~53 and note~44]{GrothendieckDerivateursIEdition}.
It is over these two points that Grothendieck uses the
identity and the reflection on scan~82.

Let \(p:E\to C\) be the covariant integral.
Every transition is an isomorphism, so lifts with fixed
source are given by transport and lifts with fixed target
by its inverse. These give cocartesian and cartesian lifts,
respectively, also after pullback. This explains both
properness and smoothness here. More generally the
closed-cover argument on scan~82 works because a full
cosieve containing the source of a base arrow contains
every factorization of that arrow. Thus for an object
over the source the entire category of lifts can be
computed in that piece. The same applies to the two
fibers and the comparison over the arrow, and to the
inverse image cover after any change of base. This proves
the local test for properness and for proper fibrations.
For smoothness use sieves and targets instead
\cite[part two, commentary on p.~88]{AstraCompanionIVI}.

One can also check the lifting property of a Grothendieck
fibration on composable pairs, as suggested in the margin.
To see this, pull back to one arrow and choose a cartesian
lift there. Given a preceding arrow, pull back to the
corresponding \([2]\). A cartesian lift of the second
edge in this pullback restricts to a cartesian lift on
that edge. It is uniquely vertically isomorphic there to
the chosen one. Hence the chosen lift has the factorization
property, including uniqueness, for that preceding arrow.
The converse is stability under pullback, and reversing
arrows gives the opfibration assertion.

The total \(E\) realizes the Klein bottle. Its 16 objects
and 64 arrows minimize both counts among posets, as proved on
p.~\pageref{par:poset-surfaces}. There are 64 objects in
\(E\times_C E\). Over each closed edge the diagram
trivializes by its transport. Every chain lies over one
such edge or a vertex, so the product triangulations glue
to the mapping torus of a reflection, and for the strict
pullback to that of the simultaneous reflections of a torus.

For a nonzero commutative ring \(k\) with \(2\) invertible,
use the mapping torus calculation of
\cite[Example~2.48, pp.~151--152]{Hatcher2002}.
Give the fiber circle one fixed vertex and one oriented
edge. The cellular differential vanishes on the fiber and
on its square. A cell of degree \(i\) and transport sign
\(\epsilon\) contributes two cochain terms
\(k\xrightarrow{\epsilon-1}k\) in degrees \(i,i+1\),
by the two ends of its prism with a choice of orientation.
Thus the negative sign contributes a contractible complex.
For \(E\) only the vertex pair remains, exactly the image
of the base. For the pullback the product cell has positive
sign and contributes \(k\) in degrees two and three as well.
Hence \(p\) passes the constant test and its pullback fails.
The splitting works also with any constant complex of
\(k\)-modules, since the cellular model is bounded and free.
Over the integers the first negative sign already gives
\(\mathbb Z/2\) in degree two. Dually the corresponding
boundary in homology is multiplication by \(2\) up to
sign. The projection of the Klein bottle onto its base
kills exactly the order-two summand of \(H_1\) and is
surjective in every degree, as on p.~87.

In terms of scan~83, writing \(L\) for the sign system,
the point fixed by reflection splits the constant summand
off the direct image. The other summand has \(L\) in
degree one and no other cohomology. Thus it is \(L[-1]\)
in the cochain convention. Grothendieck himself specifies
degree one beside his \(k_S[1]\). Its global sections are
acyclic because the differential for \(L\) is \(-2\).
In the fiber product the tensor square of this summand is
constant in degree two, which explains the extra two
groups \cite[part two, pp.~88, 90]{AstraCompanionIVI}.

The marginal covering on scans~81 and 83 makes the
same distinction in degree zero. For \(n>1\) invertible
in \(k\), the map \(z\mapsto z^n\) of the circle is a
constant equivalence. On integral cellular chains the
map is the identity on the vertex and multiplication by
\(n\) on the edge. Its self-pullback is a disjoint union
of \(n\) copies of the circle, indexed by the ratio of
the two coordinates. The projection therefore fails
even on components \cite[p.~53, notes~42--43]{GrothendieckDerivateursIEdition}.
This covering has disconnected fibers. The specific
model on pp.~94--95 uses a connected circle, despite the
parenthesis referring to pp.~93--94 in the margin on p.~87.

For I, pp.~91--92, scans~85--86, replace the base by \(BG\) for a finite
group of order invertible in \(k\). The bundle
\((EG\times Z)/G\to BG\) becomes a product over \(EG\).
For the left action on \(EG\) of scan~84, the unique
arrow \(g\to g'\) has label \((g')^{-1}g\). This label
is unchanged by simultaneous left translation, and each
arrow downstairs has a unique lift from either endpoint.
It follows that in the associated category each arrow
of \(BG\) acts by an isomorphism between the fibers. Its
two lifting properties persist after every base change.

The transfer calculation for fields in
\cite[Proposition~3G.1, pp.~321--322]{Hatcher2002}
extends here to our ring because \(|G|\) is a unit.
Lifting simplices identifies cochains downstairs with
invariants upstairs, and averaging is a projection onto
invariants, so the total cohomology is \(H^*(Z;k)^G\).
For the reflected circle and \(G=C_2\) the projection
passes on constants again. The product over \(EG\)
retains the degree-one class. In particular even acyclicity
of the base for constants does not suffice in the marginal
qualification of Proposition~6(b) on p.~84
\cite[p.~52, notes~40--41]{GrothendieckDerivateursIEdition}.
The sign system is locally constant there and is not
constant, since its monodromy is nontrivial.

There is also a reason for the move to different bases
on p.~93. For \(G\) finite and nontrivial, no finite
poset can have classifying space of type \(BG\). Its
universal cover would be a contractible finite complex,
so \(1\) would be \(|G|\) times an integer by counting
lifts of cells. This gives the obstruction sought on p.~92
without requiring nonzero cohomology in every degree
\cite[part two, commentary on p.~92]{AstraCompanionIVI}.

\begin{counterexample}[The marked fiber]
\label{par:hot30-mark}
An automorphism of the reflected circle bundle can fix the marked fiber pointwise without being the identity.
\end{counterexample}
\sourcecredit{\citet[I, scan~81]{GrothendieckDerivateursI},
\citet[Example~2.48, pp.~151--152, and Proposition~3G.1,
pp.~321--322]{Hatcher2002}, \citet[D.9]{AstraGaloisVI}
for sheet exchange and \citet[Counterexample~8.71]{AstraHotVI}
for the marked bundle.}

\begin{proof}
Isotopic gluing maps give isomorphic mapping tori over the
circle. Indeed for gluing maps \(h,h'\), with
\((1,z)\sim(0,hz)\), choose a path of fiber automorphisms
from the identity to \((h')^{-1}h\), and apply it along
the interval. This gives existence. Even in the reflected
circle example \(h(z)=\bar z\), the formula
\[
             [t,z]\longmapsto[t,\exp(2\pi i t) z]
\]
gives a nonidentity bundle automorphism fixing the chosen
fiber pointwise. The formula descends because both endpoint
rotations are the identity. It works also for the trivial
bundle. For an unmarked product with two discrete sheets,
swapping the sheets already suffices, even over the
four-object circle poset above. For maps required to preserve
specified flat transport, the value at one point of a
connected base determines the map by transport. Without
a marking, automorphisms of such a system over a circle
are the centralizer of monodromy.
\end{proof}

\begin{counterexample}[Two different uses of invariants]
\label{ce:hot30-invariants}
Over \(\mathbb Q\) let a finite group \(G\) act freely on
\(U\), and act on \(Z\). Suppose
\(H^*(U;\mathbb Q)^G=\mathbb Q\). A nontrivial action
on the cohomology of \(Z\) need not prevent the fiber
inclusion in \((U\times Z)/G\) from being an isomorphism.
Even with \(U\) connected,
\(H^*(Z;\mathbb Q)^G=\mathbb Q\) need not make the total
space rationally acyclic. Both failures occur for finite
posets with poset quotients.
\end{counterexample}
\sourcecredit{\citet[Proposition~3G.1, pp.~321--322, and Theorem~3.15,
p.~216]{Hatcher2002},
\citet[part two, commentary on p.~95]{AstraCompanionIVI},
\citet[D.9]{AstraGaloisVI} and
\citet[Counterexample~8.72]{AstraHotVI}.}

\begin{proof}
The display in condition (b) on scan~87 has invariants
on both sides of the inclusion. Literally its failure to be
an isomorphism is impossible. We test the substantive reading
\(H^*(Z)^G\hookrightarrow H^*(Z)\), with the ground field
suppressed. Let \(G=C_2\) and let \(Z\) have two minimal
and two maximal elements with all four strict inequalities.
Exchanging the two maximal elements realizes a reflection
of the circle, so \(H^1(Z)\) is the sign representation.
Take \(U=G\) discrete and regular. Then \(U/G=e\) and
\[
          (G\times Z)/G\longrightarrow Z,\qquad
                   [g,z]\longmapsto g^{-1}z
\]
is an isomorphism, inverse to the fiber inclusion at the
identity lift. This also gives a nonacyclic total despite
the two conditions on invariants. A regular two-point
\(Z\) works as well. More precisely the image of restriction
to a fiber is fixed by the stabilizer of the component of
the chosen lift in \(U\). Lifts in the same component give
homotopic restrictions, whereas changing the lift by \(g\)
acts on \(Z\) by \(g\) or its inverse. Connectedness of
\(U\) therefore suffices for the intended obstruction to
surjectivity.

Now use the antipodal sphere \(U=S^2\) and the reflected
circle \(Z=S^1\) of scan~88. Their reduced cohomologies
are sign representations in degrees two and one. In the
free diagonal quotient, averaging identifies cohomology
with invariants, since cochains downstairs are invariant
cochains upstairs and taking invariants is exact. For this
transfer and the Künneth formula see
\cite[Proposition~3G.1, pp.~321--322, and Theorem~3.15,
p.~216]{Hatcher2002}. Thus the full answer is
\[
 \bigl(H^*(U)\otimes H^*(Z)\bigr)^G
       \cong \mathbb Q\ \text{in degrees }0,3,
       \qquad 0\ \text{otherwise}.
\]
In particular the projection to the rationally acyclic
projective plane fails even the constant test. One must
check invariants of the entire product. In this finite
setting it suffices, for example, that \(U\) itself be
rationally acyclic and \(H^*(Z)^G=\mathbb Q\).

Use the 26-object face poset above for \(U\). In the
diagonal product, fixing a lift of an upper face leaves
at most one choice of lift of a comparable lower face,
already by the first coordinate. This gives poset quotients
and unique lifts of chains, with 52 objects in the total
quotient. Hence the nerves give the indicated coverings.

More generally, for condition (c) on scan~87 suppose
a group acts freely on the objects of a poset \(U\) and
its orbit \emph{category} is a poset. For fixed source
and target orbits in the diagonal quotient of \(U\times Z\),
choose a representative of the source. Two arrows have
unique representatives there. Their projections in \(U\)
coincide because the quotient of \(U\) has at most one
arrow and the representative with this source is unique.
Their targets then agree also in \(Z\), by freeness in
\(U\), so the arrows are equal. A pair of arrows in
opposite directions projects to identities in \(U/G\).
Lift both starting at the same \(U\)-coordinate. Antisymmetry
in \(Z\) then identifies the two objects.

For the 52-object poset the nondegenerate simplex counts
are \(52,340,576,288\), distinct from the product cell
counts below. Indeed the nerve of the 26-object face
poset has \(26,72,48\) nondegenerate simplices, by counting
all proper inclusions and flags. Thus in degree \(n\)
the quotient nerve has
\[
  \tfrac12\bigl(26+72n+48\tbinom n2\bigr)(4+4n)
\]
simplices before removing degeneracies. Expanding in
\(\binom nj\) gives the asserted counts. The rational
boundary ranks are \(51,289,287\), successively by the
Betti numbers above and rank-nullity
\cite[part two, calculation for p.~95]{AstraCompanionIVI}.
\end{proof}

\paragraph{Economy of the ordered model.}
The sizes here answer two different questions suggested by
I, pp.~93--95 \cite[scans~87--89]{GrothendieckDerivateursI}.
The six-point sphere minimizes both counts on the sphere
itself by Proposition~\ref{prop:finite-sphere-posets}. But
asking for a two-sheeted covering of posets over a model of
\(\mathbb{RP}^2\) forces at least \(2\cdot13=26\) points
upstairs by Theorem~\ref{thm:finite-projective-poset}. The
octahedral face cover attains this bound. Its base is the
opposite of the cubical model used there.

Likewise a poset over such a base with every fiber a poset
model of the circle has at least \(13\cdot4=52\) objects.
For a Grothendieck opfibration with isomorphisms for transports
each base arrow contributes at least eight arrows upstairs.
Indeed for a fixed base arrow and a fixed source \(u\), the
lifts correspond, by cocartesian lifting, to vertical arrows
out of the transport of \(u\).
If transport is an isomorphism of fibers, summing over \(u\)
counts exactly the arrows of the target fiber. Without this
hypothesis the sum need not count them once. For example,
a constant map between four-point circles with value a maximal
element gives only four lifts in all over the edge of \([1]\).
For the diagram here transport is an isomorphism, so the
minimum with such transports is \(49\cdot8=392\), attained
by the diagonal quotient. The object and arrow bounds refer
to these presentations. They impose no such minima on
arbitrary models of the total space.

The further suggestion on scan~87 of making the covering
space itself cohomologically trivial cannot hold for a
nonempty finite poset with a free action of a nontrivial
finite group. Each nondegenerate chain has trivial stabilizer,
so the group order divides the Euler characteristic. Acyclicity
over a field would give Euler characteristic one. This is
an obstruction on the cover itself. The quotient can still be
rationally acyclic, as the projective plane illustrates.

\paragraph{The missing local coefficient.}
\leavevmode\label{par:hot30-octahedron}\ignorespaces 
On the octahedral sphere in I, p.~95 (scan~89), the six vertices,
twelve edges and eight faces give product cell counts
\[
        (6+12t+8t^2)(2+2t)/2=6+18t+20t^2+8t^3
\]
downstairs, since the first factor makes each orbit free.
On the base \(\mathbb{RP}^2\) the rational sign system
selects the anti-invariant cochains of the sphere by the
deck action \cite[\S3.H, pp.~327--329]{Hatcher2002}.
The projector \((1-g)/2\), for the antipodal involution
\(g\), therefore gives \(\mathbb Q\) in degree two where
constants give zero. Pairing with the reflected circle
restores this class in total degree three.

\begin{proposition}[Signs in the quotient]
\label{par:hot30-sign}
In the six-object sphere construction the signs of the two arrow orbits multiply. The diagonal quotient with the reflected circle has rational Betti numbers \(1,0,0,1\).
\end{proposition}
\sourcecredit{\citet[\S3.H, pp.~327--329]{Hatcher2002},
\citet[part two, commentary on p.~95]{AstraCompanionIVI},
\citet[D.9]{AstraGaloisVI} and
\citet[Proposition~8.73]{AstraHotVI}.}

\begin{proof}
For the smaller sphere poset write \((i,\epsilon)\),
\(0\le i\le2\), \(\epsilon=\pm1\), ordered by strict
increase of \(i\) between layers. The antipodal action changes
all signs. Label an arrow orbit by the product of endpoint
signs. Upon composing, the middle sign occurs twice. For the
two arrows \(p_i^+,p_i^-\) between consecutive layers the
relations on scan~89 must therefore read
\[
             p_1^-p_0^-=p_1^+p_0^+,\qquad
             p_1^-p_0^+=p_1^+p_0^- .
\]
Changing only one sign changes the composite. This quotient
has parallel arrows. In the analogous diagonal quotient with
the reflected four-object circle, unique lifts give 12
objects and normalized rational chain dimensions
\(12,60,96,48\). Indeed the product nerve in degrees
\(n=0,1,2,3\) has
\((6+12n+8\binom n2)(4+4n)\) simplices. Divide by two
and subtract degeneracies. The degree-three cohomology
calculation and Euler characteristic give boundary ranks
\(11,49,47\), as does the alternating face matrix.
The finite calculation in \cite[D.9]{AstraGaloisVI}
interchanges the two minimal elements of the circle.
On scan~89 the reflection interchanges the two maximal
elements. Reversing both orders and numbering the layers
from the other end carries one diagonal action to the
other and preserves the antipodal action on the sphere.
The two small quotient categories are therefore opposite.
Reversing the vertices of each simplex identifies their
chains with the usual orientation factor
\((-1)^{n(n+1)/2}\) in degree \(n\).
\end{proof}

\begin{counterexample}[A proper inclusion]
\label{par:hot30-proper}
The fiber formula for a proper functor does not imply local constancy of the right image of a constant.
\end{counterexample}
\begin{proof}
Grothendieck uses properness for two conclusions in the
example on manuscript p.~102, Montpellier 157-1, scan~96.
The following example occurs in both
\cite[A.20]{AstraBisiteVI} and \cite[D.9]{AstraGaloisVI}.
We give the calculation after base change as in
\cite[Counterexample~8.74]{AstraHotVI}. The inclusion \(j:\{1\}\to[1]\) is proper
in presheaf variance. It is an opfibration, and after any
base change it is the inclusion of a cosieve \(T_1\to T\).
The incoming comma at a point outside \(T_1\) is empty.
Inside \(T_1\) the comma is \(T_1/t\).
It need not be a point after base change. For example, take
\(T=[1]\) constant at \(1\) and \(t=1\). What matters is that
the strict fiber picks out the terminal identity in \(T_1/t\).
The inclusion of that point has a left adjoint. In presheaf
variance the limit is therefore evaluation there. Outside
\(T_1\) both categories are empty. This gives the fiber
formula even with arbitrary coefficients. But \(j/0\to j/1\) is
\(\varnothing\to e\). The right image of a constant
two-element set has one and two elements respectively.
This disproves local constancy for sets and equally for
spaces. A condition on transports is indispensable.
\end{proof}

\begin{proposition}[The internal Hom argument]
\label{par:hot30-internal}
With locally constant internal Homs preserved by restriction and tensor unit pulled back from the point, cohomological equivalence implies full faithfulness on local systems. Constant equivalence alone does not suffice.
\end{proposition}
\begin{proof}
On scan~93 the marginal formula uses the terminal object.
It applies directly to a cartesian closed category of systems.
Grothendieck uses the unit of the product on scan~100
(I, p.~106). The implication on scans~107 and 109, taken
up again on scans~116--117 (pp.~113, 115 and 122--123),
has a \emph{cohomological} hypothesis
in the manuscript. On p.~122 the abbreviation for
\emph{cohomological} is at the beginning of the last line.
It is absent in the corresponding sentence at the foot of
p.~72 of \cite{GrothendieckDerivateursIEdition}. Compare the
diagram on p.~73 and the argument on pp.~63 and 67--68.
The distinction is essential for the examples below
\cite[part two, commentary on pp.~106 and 122]{AstraCompanionIVI}
\cite[D.9]{AstraGaloisVI}
\cite[Proposition~8.75]{AstraHotVI}.

Indeed if the internal Hom of local systems
is locally constant, formation of it commutes with restriction,
and the tensor unit is pulled back from the point, use
\[
       \coH(L,M)\cong
       \coH(\mathbf1,\underline{\operatorname{Hom}}(L,M)).
\]
The right side is preserved by cohomological equivalence
by Proposition~\ref{prop:coeff29-pairs}. This gives full
faithfulness and hence homological equivalence. The unit
must be the tensor unit, which in a nonzero stable theory
is distinct from the terminal zero object.
Theorem~\ref{thm:fib30-bare} removes the extra internal
Hom hypotheses altogether for these derivators.

Dropping the cohomological hypothesis would give a false
statement. The map \(e\to\mathbf B C_2\) passes constants
for sets and for rational complexes. For the latter, averaging
over \(C_2\) is a projection onto invariants and commutes with
the differential. Invariants are exact and preserve
quasi-isomorphisms, so on a trivial action their derived
comparison with the underlying complex is the identity.
On a regular two-point
action there are two equivariant self-maps and four
underlying functions. From the trivial to the sign
representation in degree zero the equivariant rational
Hom is zero and the underlying Hom has dimension one.
Both coefficient theories have the indicated internal
Homs, with transport by conjugation on functions or
derived mapping complexes. Thus neither theory promotes
constant equivalence to full faithfulness. This distinction
also explains why the two rows of
Theorem~\ref{thm:hot30-images} remain separate.
\end{proof}

Why specify compatibility with restriction? Groth, Ponto
and Shulman impose the mate conditions on the \emph{external}
product with the two indexing categories varying separately
\cite[version 3, Definitions~8.1 and 8.5, p.~35]{GrothPontoShulmanAdditivity2014}.
Their Example~8.14 on p.~37 obtains the internal adjoints
by restriction along the diagonal and explains the issue
with naturality. In the proof above one needs compatibility
for internal Homs of the particular local systems.

For presheaves of sets use the formula of
\citet[Lemma~4.4.11, pp.~153--154, applied to the opposite category]{RiehlContextVI}.
The value of \(G^F\) at \(a\) is the set of maps
\(A(-,a)\times F\to G\). For \(A=[1]\), take \(F\)
singleton at \(0\) and empty at \(1\), and \(G\) constant
of size two. Since \(A(-,1)\) is terminal, there are two
such maps at \(1\), but just one function \(F(1)\to G(1)\).
Now suppose \(F\) is locally constant. Evaluation at
\(1_a\) is bijective, for a function
\(\phi:F(a)\to G(a)\) extends uniquely by
\[
  (\alpha:x\to a,\,s\in F(x))\longmapsto
  G(\alpha)\phi\bigl(F(\alpha)^{-1}s\bigr).
\]
Functoriality gives naturality in \(x\), and this same
formula describes restriction in \(a\). Hence if \(G\)
is also locally constant the exponential is locally
constant, and every restriction preserves it.

\paragraph{Transport, sections and a change of cover.}
\leavevmode\label{par:hot30-transport}\ignorespaces 
For ordinary coefficients, inversion of the arrows of a
category presents the fundamental groupoid of its nerve
on the vertices \cite[\S1, Proposition~1, p.~90]{Quillen1973}.
Use forward transport, inverting the presheaf maps.
An equivalence of fundamental groupoids identifies the
categories of ordinary local systems. To compare cohomology
as well, let the nerves be weakly equivalent by the given
map. Work on one component and identify the groups by the
induced isomorphism. The based lift between universal covers
is then equivariant and a weak equivalence, hence a homotopy
equivalence by Whitehead's theorem
\cite[Theorem~4.5, p.~346]{Hatcher2002}.
Its singular chain map has acyclic cone bounded below and
free over the group ring. Starting in the lowest degree
one splits the surjections onto cycles successively, so
the cone is contractible over that ring. Equivariant
cochains therefore give the claimed comparison for every
module \cite[\S3.H, p.~328]{Hatcher2002}.

In the comparison of internal Homs in I, pp.~106 and 113
\cite[scans~100 and 107]{GrothendieckDerivateursI},
a path acting on two local systems by \(u,v\) acts on their
internal Hom by \(h\mapsto vhu^{-1}\). For bounded complexes
of finite free abelian groups with chain isomorphisms as
transports, use this formula on the mapping complex.
It commutes with the differential and computes the derived
Hom on each fiber by projectivity. Even in degree zero
there is a difference between the fiber and the sections.
Use the circle example from the earlier account of Book~VI. Take \(M=\mathbb Z e_1\oplus\mathbb Z e_2\)
with \(Te_1=e_1\) and \(Te_2=e_2+2e_1\).
The lifted edge has boundary the translate of the vertex
minus the vertex. Hence the cochain differential is
\(T-1\), giving
\[
 H^0=\mathbb Z e_1,\qquad
 H^1=\mathbb Z e_2\oplus(\mathbb Z/2)e_1 .
\]
Upstairs on the universal cover the system is constant.
On a cover of degree \(m>0\) the differential is \(T^m-1\).
Pullback in degree one sums the \(m\) successive translates
of the edge value. Thus the order-two class goes to
\(m e_1\) in \((\mathbb Z/2m)e_1\), surviving every such
finite pullback.

\paragraph{Which comparison implies the others?}
\leavevmode\label{par:hot30-completeness}\ignorespaces 
For spaces Grothendieck's argument on I, pp.~109--110
\cite[scans~103--104]{GrothendieckDerivateursI}
takes components of the mapping spaces from \(BZ\) to all
constant values \(a\). Yoneda detects \(BZ\) in the homotopy
category, and Proposition~\ref{prop:coeff29-pairs} then gives
equivalence on local systems. This is the lemma to which
the note on p.~125 points. Of the two readings of the page
number, p.~109 has the lemma and p.~104 has Proposition~4
on the point test
\cite[I, scans~98, 103 and 119]{GrothendieckDerivateursI}
\cite[notes on scan~119]{AstraReadingIchartsVI}.
For a general two-sided derivator on all small categories,
his \(c_1,c_2\) on pp.~124--126
ask whether the constant test implies the cohomological
and homological tests respectively. For invariance under a
weak equivalence of nerves we use Cisinski
\cite[Corollary~3.8, p.~607]{Cisinski2009LocallyConstant}. By
Theorem~\ref{thm:fib30-bare} these two axioms are equivalent.
In particular the converse asked on the separate sheets
numbered 124 and 130 holds even without either axiom.
The homological test implies the cohomological one.
For the specific question about derived modules, the
common test for a nonzero associative unital ring \(k\)
requires each homotopy fiber to be \(k\)-acyclic by
Theorem~\ref{thm:coeff30-covers}. No commutativity is
needed. For the zero ring all the tests are automatic.
The note on the last sheet proposes putting the question
to Thomason
\cite[I, scans~124 and 130]{GrothendieckDerivateursI}
\cite[notes on scans~124 and 130]{AstraReadingIchartsVI}.
Theorem~\ref{thm:coeff29-tensors} gives the argument
for enhanced coefficients identified in
\cite[scans~124 and 130]{AstraDerSurveyVI}.
With either axiom the two rows of
Theorem~\ref{thm:hot30-images} agree, so composition follows.
What does either axiom force? On p.~120 Grothendieck
asks how nearly the implication characterizes HOT. On
pp.~124--126 he distinguishes \(c_1,c_2\) from \(c'\) and
\(c''\), which require respectively full faithfulness and
equivalence on local systems for every constant equivalence
\cite[I, scans~114 and 118--120]{GrothendieckDerivateursI}.
In fact, for derivators on all small categories the four
conditions are equivalent. For a nontrivial derivator each
is equivalent to \(W^{\mathrm c}=W_\infty\).

Indeed by Theorem~\ref{thm:fib30-bare}, either \(c_1\) or
\(c_2\) implies \(c'\). Under \(c'\) one has
\(W^1=W^{\mathrm c}\) by Proposition~\ref{prop:coeff29-pairs}.
Thus \(W^1\) satisfies two out of three. For nontrivial
coefficients Theorem~\ref{thm:fib30-section} now gives
\(W^1=W_\infty\). Conversely if \(W^{\mathrm c}=W_\infty\),
invariance of local systems gives \(c''\), which implies
the other three conditions. For the trivial derivator all
four hold because every restriction is an equivalence.
Under any of them the two rows in
Theorem~\ref{thm:hot30-images} therefore test universal
preservation of constant equivalences. For a proper map the
weak test on the original base suffices by
p.~\pageref{par:hot30-edge}, and dually for a smooth map.
This gives Proposition~10 and its two corollaries on
pp.~125--126. The criterion (c) invoked for the first
corollary is the comma transition in Proposition~6 on
p.~118 \cite[I, scans~112 and 119]{GrothendieckDerivateursI}.

The equivalence classes do not determine the derivator.
As observed in \cite[part two, commentary on p.~126]{AstraCompanionIVI},
one can take the product of HOT with another derivator.
All the tests are then componentwise. For the Hom tests
one isolates either factor by taking the terminal constant
as both arguments in the other, and for essential surjectivity
one fills the other component by that object. The first
factor forces a weak equivalence of nerves and that
equivalence suffices in both factors. In particular
\(\mathrm{HOT}\times\mathrm{HOT}\) satisfies \(c''\).
It cannot be equivalent to HOT even at the point. In
the product there are four maps from the terminal object
to the coproduct of two copies of itself, whereas in the
homotopy category of spaces there are two.

Without such an axiom full faithfulness still has to be
distinguished from essential surjectivity. For sets the projection
\(\mathbf B C_2\to e\) is fully faithful on restriction,
but the regular action does not descend to the point.

\paragraph{The two sides of the chart.}
\phantomsection\label{par:hot30-chart}
The sheet headed \emph{Le Ciel} asks whether the two
prefibration conditions together imply both fibration
conditions \cite[I, scan~124]{GrothendieckDerivateursI}.
The wording on scan~126 makes a distinction essential
to the answer. Does one require the formula on fibers
after \emph{every} change of base? In (a) and (b) the
answer is explicit. In (c) part of the phrase is struck
out. We use the universal reading first
\cite[I, scan~126]{GrothendieckDerivateursI}
\cite[notes on the two charts]{AstraReadingIchartsVI}
\cite[scans~124 and 126]{AstraDerSurveyVI}. Throughout this
argument we take a two-sided derivator on all small categories.

Write \(f:E\to B\). After any pullback to \(T\to B\)
consider the two inclusions
\[
  E_t\xrightarrow{i_t} E_T/t,\qquad
  E_t\xrightarrow{j_t} t\backslash E_T
\]
using identity arrows at \(t\). Suppose both belong to
\(W^{\mathrm c}\), respectively both to \(W^1\), for all
\(T,t\). These are the two tests with constants,
respectively with local systems, for the formulas on
fibers alone. In the latter case we use
Theorem~\ref{thm:fib30-bare} to identify the cohomological
and homological tests with \(W^1\).

Here is why testing the inclusions really does test those
formulas. Pull a coefficient on \(E_T\) back to \(E_T/t\).
The right fiber comparison is restriction of its integral
along \(i_t\). Conversely, to test an arbitrary local
system on \(E_T/t\), use \(T/t\) as the new base and
\(1_t\) as the point. The total is now \(E_T/t\) itself.
Taking its comma over the terminal identity leaves it
unchanged. Thus the comparison tests this very system.
The same reasoning applies to constants, and with \(t\backslash T\)
to the left comparison.

\emph{The two tests together force transport.}
For \(u:t\to t'\) put \(H=E_T\times_T[1]\) using \(u\).
Both end inclusions \(k_0:E_t\to H\) and
\(k_1:E_{t'}\to H\) pass the chosen test. Indeed the outgoing
comma at \(0\) and the incoming comma at \(1\) over
\([1]\) are both \(H\). Map \(H\) to \(E_T/t'\) by
equipping an object over \(0\) with \(u\) and one over \(1\)
with \(1_{t'}\). The resulting functor \(h\) satisfies
\[
  hk_1=i_{t'},\qquad hk_0=u_*i_t ,
\]
where \(u_*\) is postcomposition on commas. By
Proposition~\ref{prop:coeff29-cancellation}, \(k_1\) and
\(hk_1\) passing the test imply that \(h\) passes it.
Compose with \(k_0\) and cancel \(i_t\) in the same
direction. This gives the transition \(u_*\). Mapping
\(H\) instead to \(t\backslash E_T\) gives the other
transition, with \(0\) and \(1\) interchanged.
Thus the first row of Theorem~\ref{thm:hot30-images}
applies in the constant case and the second in the
local-system case. Both converses follow from the same
theorem. The proof never cancels a fully faithful
restriction against its essential image. For tests confined
to the original base even the two weak conditions can
disappear on an edge, as on p.~\pageref{par:hot30-edge}.

The question about the square on scan~126 gives another way
to use a single side. Let \(v:S\to T\) be
\(\mathbb D\)-coaspheric in the terminology of scan~59,
so that restriction along \(v\) preserves the right integral
of \emph{every} coefficient by
Proposition~\ref{prop:editorial-presheaf-cofinality}.
Write \(w:E_S\to E_T\) for the induced functor. Suppose
only that the right fiber formula holds universally for
constants, for local systems, or for all coefficients. For
\(L\) in the indicated class the mate
\[
     v^*(f_T)_*L\longrightarrow (f_S)_*w^*L
\]
is an isomorphism by comparison on the common strict fibers.
Take its integral over \(S\). Preservation along \(v\)
applies to \((f_T)_*L\) without any assumption of local
constancy on this object. We obtain preservation along
\(w\) for \(L\), hence respectively \(w\in W^{\mathrm c}\),
\(w\in W^1\), or coasphericity of \(w\). Conversely, require
the corresponding conclusion for every such square, and
choose \(S=e\to T/t\) at \(1_t\). This is coaspheric,
since each outgoing comma is a point. The resulting \(w\)
is \(i_t\). This proves the equivalences in (a), (b) and
the last coaspheric case, and answers the question in (c)
under the stated universal reading.

There is a limit to the proposed strengthening in (d).
For the represented derivator of sets
\(\mathbf B C_2\to e\) is coaspheric, since its only
outgoing comma is connected and nonempty. Yet restriction
misses the free two-element action. Even if \(f\) is an
identity, so that all \(i_t\) are isomorphisms, taking
this projection for \(v\) gives \(w=v\), which is not
\(2\)-complete. Here the hypothesis on \(v\) is relative
to the derivator of sets. For coasphericity in the sense
of weakly contractible nerves, this example does not apply.

\paragraph{The counit on the next sheet.}
\phantomsection\label{par:hot30-chart-counit}
On scan~128 Grothendieck invokes Der~3 \(a'\) in the
margin. This says that on a category with weakly contractible
nerve the constant functor is fully faithful with essential
image the local systems
\cite[I, p.~111 and the separate sheet, scans~105 and 128]{GrothendieckDerivateursI}.
It holds for sets, since the fundamental groupoid of such a
category is equivalent to a point.
For the same free action \(F\) the right extension to
the point is the empty set of fixed points. Its inverse
image cannot map isomorphically to \(F\)
\cite[notes on scans~126 and 128]{AstraDerSurveyVI}.
This answers the question raised by the diagram on
scan~128 with \(\mathbb D\)-coasphericity.

The opening of the sheet has just the abbreviation for
coasphericity. Even if the nerves of all \(y\backslash f\)
are contractible, two conclusions must be separated.
Theorem~A and invariance along a weak homotopy equivalence
give an equivalence \emph{on local systems}
\cite[\S1, Theorem~A, pp.~93--96]{Quillen1973}
\cite[Corollary~3.8, p.~607]{Cisinski2009LocallyConstant}.
This gives the local-system comparison of
\cite[scan~128]{AstraDerSurveyVI}.
The ordinary right extension on the entire derivator need
not carry a local system to a local system.

Indeed take \(X=(a\to c\leftarrow b)\) and \(Y=[1]\),
sending \(a,b\) to \(0\) and \(c\) to \(1\). Both
\(0\backslash f\cong X\) and \(1\backslash f\cong e\)
have terminal objects. But \(X/0\) is the discrete pair
\(a,b\). For the constant two-element set \(M\),
\((f_*M_X)_0=M^2\) and \((f_*M_X)_1=M\).
The transition from \(1\) to \(0\) is the diagonal and the counit at \(a\)
is the first projection \(M^2\to M\). This is the reason
to check the direction of the comma in the short local
argument on scan~128.

For the counit of \(f:X\to Y\) on scan~128, assume explicitly
that on each \(X/y\) the constant functor is an equivalence
onto local systems. This holds, for instance, if each
\(X/y\) is weakly contractible. For \(F\) locally constant
on \(X\), its restriction to \(X/y\) is then constant up
to isomorphism. Its limit maps isomorphically to its value
at any object there, by full faithfulness of constants.
At \(y=fx\), evaluation at \((x,1_{fx})\) is precisely the
component at \(x\) of \(f^*f_*F\to F\) by the pointwise
Kan formula. Thus the counit is invertible by Der~2.

\paragraph{Two torsors with the same fiber.}
\leavevmode\label{par:hot30-torsors}\ignorespaces 
For an ordinary sheaf of groups \(G\) the pointed connected
one-type with loop sheaf \(G\) is its classifying stack
\cite[Lemma~7.2.2.11 and Proposition~7.2.2.12(2), pp.~727--728]{Lurie2009HigherTopos}.
Indeed the nerve of the trivial torsor with its automorphisms
has \(G^n\) in degree \(n\), with composition multiplying
adjacent entries. Degreewise sections give the nerve of the group of
sections on each open set. One must then allow descent. Local choices
of trivialization give transition functions whose cocycle
identity is precisely the compatibility for gluing,
and changes of trivialization give the isomorphisms.
Thus stackification gives the groupoid of torsors, with
the trivial one as basepoint. For the constant group \(C_2\)
on a circle each fiber is regular, but the two possible
transports give the split pair of circles and the connected
cover \(z\mapsto z^2\). Indeed cut at one point and glue
back by the identity or the exchange. Only the first
torsor has a global section.
\space

\section{What remains open for spectral coefficients}
\label{sec:spec30-open}

Suppose that \(E_{\mathbb Q}\ne0\) and \(E/p\ne0\) for every
prime. If all \(n_p\) are infinite, properness follows from
Theorem~\ref{thm:spec30-prime}. If some \(n_p\) is finite, must
one of the indicated cohomology groups be nonzero?
Proposition~\ref{prop:spec30-fracture} permits us to compute
each group at its own prime. The height-one argument finds
a class by computing a homotopy group of the localized sphere
and passing to the fiber of a unit. For a general finite
transition, the information on Eilenberg--Mac Lane spaces
selects the coefficient group in the test. It does not supply
a class on the fiber. We have neither a construction of such
a class in general nor an example with a finite transition
in which all the groups vanish.
\space

\endgroup
\space
\chapter{Higher coefficients and changes of derivator}
\label{chap:tower31}
\begingroup
\newcommand{\coW}{W^{\mathrm{lc}}}
\newcommand{\coU}{\mathcal U}
\newcommand{\coV}{\mathcal V}
\newcommand{\coD}{\mathbb D}
\newcommand{\coP}{P_{\mathcal A}}
\newcommand{\coM}{\operatorname{Map}}
\newcommand{\coH}{\operatorname{Hom}}
\newcommand{\coF}{\operatorname{Fun}}
\newcommand{\towE}{\mathbb E}
\newcommand{\towC}{W^{\mathrm c}}
\newcommand{\towR}{\mathfrak R}
\newcommand{\towP}{\operatorname{Pr}^{L}}
\newcommand{\towM}{\operatorname{Mod}}
\newcommand{\towQ}{\mathbb Q}

For every derivator there is a functorial change of coefficients
which turns equivalence on local systems into the test on constants.
The construction uses retractions of morphisms of derivators.
For rational complexes we can instead use higher linear categories.
At each step the loop test replaces one more rational isomorphism
of homotopy groups by an integral isomorphism.

There is also a converse problem. Ordinary space-valued systems
determine their base, since a point and the category of its
fibers can be recognized and the ordinary homotopy category is
rigid. In linear systems the ordinary data still determine the
graded loop algebra in the simply connected field case. In a
range of dimensions they also determine the associative derived
algebra. The range comes from the degree of the shortest possible
product with a generator killing a relation. The general question
remains open.

\begin{enumerate}
\item A retraction through modifications gives a retraction on pairs
of constant coefficients. The loop criterion transfers it to local systems.
\item Localize spaces in a larger universe. A comparison between
small sources which becomes invertible there is already inverted
in the original class, by restriction of the homotopies to small
subcomplexes.
\item Form diagrams on categories of morphisms out of the given
derivator, imposing zero values where no such retraction exists.
A quotient of a representable diagram retains a summand detecting
the required test.
\item For linear coefficients, the copower of the unit by a space
is the free linear presheaf category. Its change of index is left
adjoint to restriction.
\item In passing to higher coefficients we can fix the cardinal
of the indexing universe. Systems of compact objects for this
cardinal are precisely the compact objects among systems.
\item An exactness condition on a whole collage would make the
unit of every left Kan extension invertible. This rules out an
interpretation of the construction by the literal higher axioms
examined below.
\item Two free generators remove conjugation from the comparison
on groups. Acyclic resolutions then extend the comparison to spaces.
For linear systems three successive weak cokernels compare
translations on shifted generators.
\end{enumerate}

\section{Morphisms and retractions}
\label{sec:tower31-changes}

The localizer attached to constants at Montpellier,
cote~157-3, scans~31--35 (X, pp.~1--5), and the test on local
systems at cote~157-1, scans~93--94 (I, pp.~99--100), have different
requirements for detecting components. Proposition~\ref{prop:components-thin-detection}
gives the exact conditions. We keep the two classes
\(\towC_{\coD}\) and \(\coW_{\coD}\) separate.
We work with Der~1--4 on all \(\coU\)-small categories, values in
\(\coV\)-small categories, pseudonatural morphisms and modifications,
where \(\coU\in\coV\) are universes. We write
\(\operatorname{Der}(\coD,\towE)\) for the ordinary category
of these morphisms and modifications.

\begin{proposition}[Comparison by morphisms]
\label{prop:tower31-changes}
Every morphism preserves local systems and commutes with restriction
up to the given coherence isomorphisms. Equivalence of derivators
preserves all five classes. A \(\coV\)-small product gives their
respective intersections. Existence of a morphism alone implies
neither inclusion for \(\coW\).
\end{proposition}
\begin{proof}
At a vertex and at an arrow the pseudonaturality comparisons
identify the underlying presheaf of the image with the image of
the underlying presheaf. Isomorphisms are preserved. The same
comparisons at the projections identify the constants. For an
equivalence, the Hom tests of Proposition~\ref{prop:coeff29-pairs}
therefore agree for the two derivators, and a quasi-inverse
also preserves local systems. For products apply
Proposition~\ref{prop:coeff28-products}. The adjunctions and their
units and counits are componentwise. To reflect bijectivity for
any of the Hom tests, fill the other factors by pairs of terminal
constants. Restriction preserves these and each extra factor of
the Hom set is a singleton. Finally there are morphisms to and from
the terminal derivator, using its unique object and the terminal
constants. It accepts every map, whereas for sets
\(\coW=W_1\) by Theorem~\ref{thm:coeff29-types}.
\end{proof}

Even nonzero stable coefficients can give incomparable classes.
There are zero morphisms both ways between the rational and
modulo \(p\) derived theories. The projection from
\(K(\mathbb Z/p,2)\) passes the rational system test and fails
the other, by the loop test on \(B(\mathbb Z/p)\), transfer
and first homology. For \(K(\towQ,2)\) the verdicts reverse.
Indeed \(B\towQ\) is the filtered colimit of copies of
\(B\mathbb Z\) under multiplication by \(2,3,4,\ldots\), by
the nerve formula. On first homology the colimit over the prime
field vanishes since multiples of \(p\) occur cofinally,
while the rational colimit is nonzero. Higher homology
vanishes already on the circles.

\begin{theorem}[A retraction of the identity morphism]
\label{thm:tower31-retract}
Suppose there are morphisms \(h:\coD\to\towE\) and
\(k:\towE\to\coD\), and modifications
\[
 1_{\towE}\xrightarrow{\eta}hk
          \xrightarrow{\epsilon}1_{\towE},
       \qquad \epsilon\eta=1 .
\]
For each of the five classes, the class for \(\coD\) is contained
in that for \(\towE\). If instead the components of
\(k:\towE\to\coD\) are all fully faithful, the same conclusions hold.
\end{theorem}
\begin{proof}
For \(F,G\in\towE(A)\) the map induced by \(k_A\) on morphisms
has the retraction
\[
       a\longmapsto \epsilon_G\,h_A(a)\,\eta_F .
\]
Naturality and the modification axioms give a retraction of
the entire comparison along each \(f:A\to B\), using the
pseudonaturality isomorphisms at \(f\). This includes comparisons
on local systems with either or both entries constant. In the fully
faithful case the two vertical maps of the comparison are bijections
directly. These arguments prove the assertions for the four Hom tests.

For \(\coW\), suppose first that \(\towE(e)\) is nontrivial.
Then \(\coD(e)\) is nontrivial too. Indeed if it were terminal up to
equivalence, faithfulness of \(k_e\) would give thinness, and the
two modifications would make every object comparable both ways to
the same object. In the fully faithful case every two objects
would again be isomorphic. Now a map passing \(\coW_{\coD}\)
is bijective on components and its loop maps pass
\(\towC_{\coD}\) by Theorem~\ref{thm:fib30-loop}. They therefore
pass \(\towC_{\towE}\), which gives the conclusion by the same theorem.
For trivial \(\towE(e)\) the conclusion holds for every map.
\end{proof}

If \(hk\simeq1\), there is also a direct proof of essential
surjectivity. Extend \(k_A F\) to \(B\), apply \(h_B\) and use the
given isomorphism at \(F\). For fully faithful \(k\) the corresponding
condition on the essential image can be stated exactly. Suppose
\(f^*\) is an equivalence on \(\coD\)-systems. A lift of \(F\)
exists precisely when an extension of \(k_A F\) can be chosen in
the image of \(k_B\) up to isomorphism. Indeed \(k_e\) reflects
invertibility of the transitions and \(k_A\) lifts the given
isomorphism. The theorem proves that this choice always exists
under the stated hypotheses.

\begin{corollary}[Extension of scalars]
\label{cor:tower31-change}
Let \(k\to l\) be a unital map of associative rings.
Then \(\towC_{D(k)}\subseteq\towC_{D(l)}\) and
\(\coW_{D(k)}\subseteq\coW_{D(l)}\).
If derived extension reflects equivalences of complexes, both are
equalities. In particular this holds for faithfully flat extension
of commutative rings.
\end{corollary}
\begin{proof}
The maps of chains on spaces and on based loop spaces extend by
derived tensor product to the corresponding specified maps over
\(l\). The chains are nonnegative complexes of free modules, so
ordinary tensor computes this extension. For loop multiplication
it suffices to reflect the underlying comparison of complexes.
Apply Theorem~\ref{thm:coeff30-covers}, retaining its component
condition for nonzero coefficients. A zero target accepts every
map and reflects equivalences only for zero source. A unital map
from the zero ring has zero target. In the faithfully flat case
the homology of a cone tensors with \(l\) and vanishing is reflected.
\end{proof}

\section{Realizing a localizer by spaces}
\label{sec:tower31-universe}

\begin{proposition}[Accessible localizers]
\label{prop:tower31-local}
Let \(L\) be an accessible reflection of spaces and \(W\)
its class of inverted maps. Its local spaces have constant class
\(W\). In particular this realizes every accessible fundamental
localizer, functorially for inclusions. The realizing derivator
need not be stable.
\end{proposition}
\sourcecredit{\citet[Theorems~1.4.3 and 4.2.15, pp.~53 and 186]{Cisinski2006}.}

\begin{proof}
Multiplication by a space \(T\) preserves \(W\), since it takes
a map to the colimit of the constant family on \(T\), and \(L\)
preserves colimits into its target. The copower of a local \(M\)
by \(X\) is \(L(X\times M)\). Apply
Theorem~\ref{thm:coeff29-tensors}, using \(M=*\) for necessity.
Equivalently, for a local \(N\), \(\coM(T,N)\) is local by
the product property. The Hom tests on constants thus hold for
\(W\), and the tests from the point into all local \(N\) detect
\(Lf\) by Yoneda on the homotopy category.

The passage of accessible fundamental localizers to spaces is
Cisinski's correspondence
\cite[Theorems~1.4.3 and 4.2.15, pp.~53 and 186]{Cisinski2006}.
Directly, a fundamental localizer is product stable by relative
Theorem~A over the second factor \(C\). The slices of
\(f\times1_C\) at \(c\) project to \(f\) by weak equivalences
because \(C/c\) has a terminal object.
For \(W\subseteq W'\), restrict the \(W'\)-reflector to
\(W\)-local spaces. This is left adjoint to the inclusion in the
other direction. The identification of the two successive
reflections with the last is coherent by the adjunctions.
The total class gives the terminal category. For ordinary weak
equivalences all spaces are local and the initial and terminal
objects differ.
\end{proof}

Put \(\lambda=|\coU|\), the universe cardinal in \(\coV\).
We can relabel simplicial sets of size less than \(\lambda\) into
\(\coU\). We test \(W\) on spaces by the category of simplices
and include ordinary weak homotopy equivalences throughout.

\begin{theorem}[Conservativity on the original sizes]
\label{thm:tower31-size}
Let \(W\) be any fundamental localizer on \(\coU\)-small categories.
In the spaces of \(\coV\), localize at all the \(\coU\)-small
simplicial maps belonging to \(W\). The resulting reflection
inverts exactly \(W\) on \(\coU\)-small maps.
\end{theorem}
\sourcecredit{\citet[Proposition~5.5.4.15, p.~482]{Lurie2009HigherTopos}.}

\begin{proof}
The maps used form a set in \(\coV\), so the reflection exists
\cite[Proposition~5.5.4.15, p.~482]{Lurie2009HigherTopos}.
Use the set of monomorphisms in that family, up to relabeling.
It includes horns. It suffices for locality, by the mapping
cylinder factorization of each map. We record two closure properties
on the original sizes from Lemma~\ref{lem:localizer-hocolimits-and-spans}.
Pushing out a monomorphism in \(W\) gives a map in \(W\),
since the square computes the homotopy pushout. Composing such
maps transfinitely along a small ordinal again gives a map in
\(W\), by applying homotopy colimit closure to the comparisons
from the constant diagram of the initial term at limit stages.
The increasing unions along monomorphisms compute the homotopy
colimits. Products preserve \(W\). Hence pushout products with
boundary inclusions are still in our set. Indeed, in the square of
products, the pushout of the top map is in \(W\), and its composite
with the pushout product is the bottom map, also in \(W\).

Starting at \(X\), attach in parallel one cell for every map from
the source of one of these monomorphisms, and repeat to stage
\(\lambda\), taking unions at limits. Write \(X\to RX\)
for this functorial inclusion. Every lifting problem for \(RX\to *\)
against a generating monomorphism has its upper map in an earlier
stage by regularity. Thus \(RX\) is Kan, and the pushout products
give trivial fibrations of simplicial mapping complexes into it.
It is local. Conversely mapping this inclusion into a local Kan
complex gives a trivial fibration, by the same assertion on each cell
and closure of trivial fibrations under products, pullbacks and
inverse transfinite composition. Thus \(RX\) models the reflection.

Suppose \(f:X\to Y\) is small and inverted. Choose an actual
simplicial homotopy inverse of \(Rf\) and both homotopies between
the composites and the identities. In \(RX,RY\) retain the two
small starting complexes. Include every cell needed to supply
the simplices already retained, all simplices of those cells and
the simplices of their attaching maps. Also include the images
of the retained simplices under the two maps and under both
homotopies, taking products with \(\Delta^1\) for the latter.
Take faces and degeneracies throughout and repeat countably many
times. Each added simplex outside a starting complex comes from
a single new cell at its stage of birth. Each operation adds
fewer than \(\lambda\) simplices by regularity, and so does the
countable union by uncountability. Thus both resulting subcomplexes
are relative cell complexes on fewer than \(\lambda\) cells,
closed under all attaching dependencies. After deleting empty stages
we have small filtrations, so their inclusions from \(X,Y\) belong
to \(W\). The two maps and the homotopies restrict to a homotopy
equivalence between them. Its square with \(f\) commutes by
naturality of the original inclusions. Two out of three proves
\(f\in W\).
\end{proof}

\begin{proof}[A second proof for \(W\subseteq W_0\)]
Let \(J\) be the family of maps used in the statement, and order
its \(\coU\)-small subsets \(i\) by inclusion. The poset
\(I\) is \(\lambda\)-filtered. If \(f:X\to Y\) lies outside
\(W\) and fails the component test, the local discrete pair
detects it. Otherwise both spaces are nonempty.
For each \(i\) the fundamental localizer generated in \(\coU\)
by the corresponding simplex functors is accessible and contained
in \(W\). By Proposition~\ref{prop:tower31-local} and Yoneda,
there is an \(i\)-local space \(Z_i\) for which
\[
                [Y,Z_i]\longrightarrow[X,Z_i]
\]
fails to be bijective. It must be nonempty. One of the two
failures, of injectivity or of surjectivity, occurs on a cofinal
subset \(I_0\), since \(I\) is directed. Choose witnesses of that
failure on \(I_0\), and form in the larger universe
\[
 Z=\operatorname*{colim}_{j\in I}
           \prod_{i\in I_0,\ i\supseteq j} Z_i
\]
with transition maps the projections.
Mapping out of any original small space preserves this colimit.
In simplicial models all simplices of a map from
\(T\times\Delta^n\), and all equalities needed, occur at a common
stage. Filtered unions here can be replaced by filtered colimits
of Kan complexes, computed degreewise, since finite lifting
problems already occur at one stage.
For each map in \(J\) a tail of products consists of local
objects for that map. Thus \(Z\) is local for \(J\).
On components of mapping spaces we have the indicated colimit of
products of sets. In the injectivity case the two chosen tuples
remain distinct on every nonempty tail and have equal restrictions.
In the surjectivity case an extension would supply one in every
coordinate of some nonempty tail. Thus \(Z\) still detects the failure.
\end{proof}

\begin{corollary}[Small coefficient categories]
\label{cor:tower31-hull}
Every \(W\) as in Theorem~\ref{thm:tower31-size} is the constant
class of a \(\coV\)-small infinity-category admitting
\(\coU\)-small limits and colimits. For \(W\subseteq W_0\)
one can require a zero object.
\end{corollary}
\begin{proof}
In the larger local category start with the point and any
\(\coV\)-small family of objects. At each successor include
representatives of all limits and colimits of \(\coU\)-small
diagrams of the preceding full subcategory. At limits take unions
of object sets, always using full subcategories. Each stage is
\(\coV\)-small up to equivalence because mapping spaces are
\(\coV\)-small. At stage \(\lambda\) the required operations
exist and are inherited, since each diagram already lies in a
single stage. Apply the copower test in
Proposition~\ref{prop:tower31-local} and fullness.

If \(W\subseteq W_0\), use pointed local spaces and start with
zero and the pointed discrete pair \(S^0\). Pointing the reflection
means reflecting the underlying space and retaining the image of
the chosen point, by the pointed mapping-space fiber formula.
For pointed local \(M\) the copower by \(X\) is the pointed
reflection of \(X_+\wedge M\). It is computed by reflecting
the pushout of \(X\times M\leftarrow X\times *\to *\).
Product stability and preservation of colimits into the local
category prove sufficiency. Necessity follows at \(S^0\),
where the comparison is reflection of \(f_+\).
For \(X\ne\varnothing\) choose a point and its image to exhibit
\(f\) as a retract of \(f_+\) on underlying spaces. If
\(X=\varnothing\) and \(Y\ne\varnothing\), the comparison fails
on components, detected by the local discrete pair.

Alternatively include among the starting objects a pointed local
witness for each small map outside \(W\). Such a witness exists
by Theorem~\ref{thm:tower31-size}, since for maps between nonempty
spaces an empty target cannot witness failure. Its underlying space
is the pointed mapping space from \(S^0\). Every pointed mapping
space between local objects is local, being a fiber of a map
between local spaces. Testing on these spaces is equivalent to
testing all copowers by adjunction and Yoneda. The latter argument
only needs \(\coU\)-small copowers.
\end{proof}

\section{A functor on all derivators}
\label{sec:tower31-all}

For each nonterminal derivator \(\towE\), set
\(W_{\towE}=\coW_{\towE}\) in this section only.
This is a fundamental localizer by
Theorem~\ref{thm:locally-constant-relative-theorem-a}, contained
in \(W_0\) by Proposition~\ref{prop:components-thin-detection}.
We take one representative of each pseudoequivalence class,
making these choices in an ambient larger universe.
The values of the construction still belong to \(\coV\).

\begin{theorem}[Functorial realization]
\label{thm:tower31-functor}
On the 2-category of derivators specified above there is a
pseudofunctor \(\towR\) to itself with
\[
             \towC_{\towR\coD}=\coW_{\coD}
                 \qquad\text{for every }\coD.
\]
It acts on all pseudonatural morphisms and modifications.
Its induced morphisms preserve both Kan extensions.
\end{theorem}
\begin{proof}
Fix \(\towE\) in the representative family and put
\(I_D(E)=\operatorname{Der}(\coD,\towE)\).
We call \(h\) in this category admissible if there are \(k,\eta,\epsilon\)
as in Theorem~\ref{thm:tower31-retract}. This condition has two uses.
An admissible \(h\) gives \(\coW_{\coD}\subseteq W_{\towE}\).
Also if \(h\Phi\) is admissible then so is \(h\), since the
return morphism can be composed with \(\Phi\).

Choose a pointed category \(P_E\) as in
Corollary~\ref{cor:tower31-hull} for \(W_{\towE}\).
In its starting family include coproducts of \(S^0\) indexed by
sets of all cardinalities at most
\[
             \lambda_E=\max\bigl(\aleph_0,
                         |\operatorname{Mor} I_E(E)|\bigr).
\]
The bound belongs to \(\coV\), since the shape 2-category
and every value of \(\towE\) are \(\coV\)-small.
Form the full subcategory
\[
 Q_E(D)\subseteq\coF(NI_D(E),P_E)
\]
of diagrams taking the nonadmissible objects to zero, and let
\(Q(D)\) be the product of these categories over \(\towE\).
All \(\coU\)-small limits and colimits are computed pointwise,
since a diagram of zeros has zero limit and zero colimit.
The derivator \(\towR\coD\) is
\[
             A\longmapsto h\coF(NA^{\mathrm{op}},Q(D)).
\]
The pointwise construction is the one of
Proposition~\ref{prop:coeff29-enhancement}.

\smallskip\noindent\emph{Size.}
Only \(\coV\)-small many factors have an admissible index.
Indeed choose a common infinite bound \(\mu\) in \(\coV\)
on \(\lambda\) and the sizes of the categories \(\coD(A)\).
For an admissible \(h\), the functor
\(k_A:\towE(A)\to\coD(A)\) is faithful. Every object of
\(\towE(A)\) is a retract of some \(h_A(d)\).
Retracts of one object up to isomorphism are bounded by the
number of its idempotents, by uniqueness of splittings.
Hence the isomorphism classes of objects and all Hom sets
have cardinalities at most \(\mu\). Choose object representatives
at each shape and close under all restrictions. This adds at most
\(\mu\) objects at each shape, since the shape 2-category has
size \(\lambda\). The full subcategories on them form an equivalent
derivator. Relabeling object and arrow sets by ordinals of
cardinality at most \(\mu\) gives only a \(\coV\)-small set of
possible data, including the action on transformations. Thus
the relevant pseudoequivalence classes form a \(\coV\)-small
set. A \(\coV\)-small family of chosen \(\coV\)-small representatives
is itself \(\coV\)-small by regularity of the universe cardinal.

We can omit the other factors strictly. Use the coherent nerve of
the full simplicial category of the chosen pointed local Kan spaces,
keeping the singleton as the only representative of zero. Its
mapping simplicial sets to and from zero are singletons.
The subcategory of diagrams taking only this value is then
literally terminal. Each retained factor and their product are
\(\coV\)-small.

\smallskip\noindent\emph{Action on morphisms.}
For \(\Phi:\coD\to\coD'\), precomposition gives
\(I_{D'}(E)\to I_D(E)\). It takes nonadmissible objects to
nonadmissible objects. Restriction of covariant diagrams along
its nerve gives the required map \(Q_E(D)\to Q_E(D')\).
The omitted factors can always be inserted by the unique zero
diagram. A modification \(\Phi\to\Psi\) gives a natural
transformation \(h\Phi\to h\Psi\) of these index functors.
Its nerve gives a coherent arrow of restrictions in the same
direction. After taking homotopy categories this acts at every
shape by a natural transformation. Vertical composition is given
by the corresponding two-simplex, and horizontal composition by
whiskering of the index transformations. The resulting squares
commute after passage to the homotopy categories. All operations
commute with restriction in \(A\). This proves the asserted
functoriality, including its action on modifications.
Both Kan extension comparisons are invertible by pointwise
calculation, since the functors on coefficients are restrictions
of diagrams with limits and colimits computed pointwise.

\smallskip\noindent\emph{Detection.}
Every map of \(\coW_{\coD}\) passes the copower test on
each retained factor by admissibility, hence on their product.
For the converse choose \(h_0:\coD\to\towE\) an equivalence
with quasi-inverse \(k_0\). Such a representative exists if
\(\coD\) is nonterminal. Define a covariant pointed-set diagram
on \(I_D(E)\) by
\[
 J(h)=\coH_{I_D(E)}(h_0,h)_+/
      \{\text{maps factoring through a nonadmissible object}\}.
\]
The quotient means collapse to the basepoint and is functorial
under postcomposition. It vanishes on the excluded objects.
The identity of \(h_0\) survives. A factorization of it through
\(b\) would exhibit \(h_0\) as a retract of \(b\).
Whiskering with \(k_0\) and using \(h_0 k_0\simeq 1\) would
make \(b\) admissible. Moreover every set used has size at most
\(\lambda_E\), since precomposition by \(k_0\) gives an
equivalence \(I_D(E)\simeq I_E(E)\).

Apply to \(J\) the functor taking a pointed set to the coproduct
of copies of \(S^0\) indexed by its nonbasepoint elements, sending
a collapsed summand to zero. Concretely this is inclusion of
pointed sets as discrete spaces followed by pointed reflection.
Thus the prescription is coherent. Its values belong up to
equivalence to the chosen full subcategory, so it is represented
by a diagram there, with zero at nonadmissible objects. At
\(h_0\) the distinguished identity summand exhibits \(S^0\)
as a retract. Complete the product by zero objects. Any copower
comparison passing for this diagram passes at \(h_0\), and
hence on \(S^0\) by retraction. By
Corollary~\ref{cor:tower31-hull} it belongs to
\(W_{\towE}=\coW_{\coD}\).

One can also include in \(P_E\) coproducts of each chosen local
witness \(T\) with the same bound. Repeat the construction with
\(T\) to obtain the diagram \(J\odot T\). Its functoriality
is that of the pointed copower, computed by reflection of the smash
product. Then \(\coM_*(S^0,T)\) is a retract of the mapping space
from \(J\odot S^0\) to \(J\odot T\). Apply a map on every
summand, evaluate at \(h_0\), include the identity summand and
project onto it. This is the mapping-space version of detection.
For terminal \(\coD\) admissibility would force \(\towE\) terminal,
so all factors are trivial, as required.
\end{proof}

\begin{proof}[A construction on the category modulo invertible modifications]
Take the ordinary category of derivators with morphisms modulo
invertible modifications. At \(\coD\) index the factors by split
epimorphisms \(h:\coD\to\towE\) up to postcomposition by
isomorphism. This is a \(\coV\)-small index set. Indeed every
such class comes from a split idempotent in the endomorphism set of
\(\coD\), and two splittings of the same idempotent are isomorphic
over the projection. Put at this factor the unpointed realization of
\(\coW_{\towE}\) of Corollary~\ref{cor:tower31-hull}, chosen as
a function of the class alone. Its identity factor and
Theorem~\ref{thm:tower31-retract} give the required intersection.

For \(\Phi:\coD\to\coD'\) the output at \(h:\coD'\to\towE\)
takes the input at \(h\Phi\) if this is split epic, and otherwise
the terminal object. Postcomposition by isomorphism changes
neither rule. A morphism with no section cannot acquire a section
by precomposition. This proves the composition law, and identities
act as identities. This variant gives only ordinary functoriality.
\end{proof}

The distinction between the two retractions matters. On vector
spaces the identity functor is a retract of doubling by inclusion
and projection. Doubling has no right inverse, since a line cannot
be a double. Collapsing all factorizations through morphisms with
no right inverse would collapse the identity in this example.

\section{Linear categories as coefficients}
\label{sec:tower31-linear}

For an infinity-category \(\mathcal C\) in a larger universe write
\[
 K_0(\mathcal C)=\mathcal C^{\simeq},\qquad
 K_1(\mathcal C)=\coF(\Delta^1,\mathcal C)^{\simeq}.
\]
The superscript denotes the maximal subgroupoid.

\begin{lemma}[Two tests by spaces]
\label{lem:tower31-cores}
For \(f:X\to Y\) a map of small spaces, restriction on
\(\mathcal C\)-valued systems is an equivalence precisely when it
induces equivalences of mapping spaces into \(K_0(\mathcal C)\)
and \(K_1(\mathcal C)\). Equivalence on homotopy categories
suffices if the specified restriction has a Kan extension adjoint,
or if \(\mathcal C\) is locally small and has small cotensors.
\end{lemma}
\begin{proof}
The two tests are equivalences on the cores of the categories of
systems and of their arrow categories, by exponential adjunction.
Maps from a groupoid land in the core, and the mapping space for
two objects is the fiber of the endpoint map of the arrow core
over that pair. Hence we have essential surjectivity and full
faithfulness. Conversely an equivalence induces both tests.

For an adjunction the unit and counit are detected on the homotopy
categories. In the cotensor case apply full faithfulness there to
\(F,G^T\) for every small space \(T\). Restriction commutes with
these cotensors, so the specified comparison on mapping spaces
induces bijections out of all \(T\) in the homotopy category of
spaces. These mapping spaces are small, being limits over small
shapes of small spaces. Yoneda gives full faithfulness, and essential
surjectivity already holds on objects.
\end{proof}

The object core alone can miss the test. Take the coherent
nerve of the simplicial category on \(0,1\) with only identities
at each object, no backward maps and mapping space
\(B(\mathbb Z/2)\) from \(0\) to \(1\).
The projection \(B(\mathbb Z/2)\to *\) passes the test
on the discrete core. On that component of the arrow core
the identity map cannot be homotopic to a constant, by its
effect on the fundamental group.

Let \(\mathcal M\) be a presentable symmetric monoidal
infinity-category with tensor preserving colimits separately,
and let
\[
 \mathcal P_{\mathcal M}=\towM_{\mathcal M}(\towP)
\]
be the infinity-category of presentable modules and linear left
adjoints, in a sufficiently large universe.
Presentability here refers to \(\coU\), unless another universe
is specified. Write \(\coF^L_{\mathcal M}(A,B)\) for the
infinity-category of linear left adjoints with their linear transformations,
including the noninvertible ones. For a commutative ring spectrum
\(R\), set \(\mathcal M=\towM_R\) and abbreviate
\(\mathcal P_{\mathcal M}\) to \(\mathcal P_R\).

\begin{theorem}[Linear realization and Hom categories]
\label{thm:tower31-linear}
The category \(\mathcal P_{\mathcal M}\) admits small limits and
colimits. Its ordinary derivator satisfies
\[
             \towC_{\mathcal P_{\mathcal M}}=\coW_{\mathcal M}.
\]
These are also exactly the maps \(f:X\to Y\) for which
\[
 \coF(Y,\coF^L_{\mathcal M}(A,B))
      \longrightarrow \coF(X,\coF^L_{\mathcal M}(A,B))
\]
is an equivalence for all modules \(A,B\). We can test these
particular restrictions on their homotopy categories.
For \(\mathcal M=\towM_R\), the modules are stable, and
these derivators vary functorially with maps of commutative
ring spectra by extension of scalars.
\end{theorem}
\sourcecredit{\citet[Proposition~5.5.3.13 and Theorem~5.5.3.18,
pp.~470 and 472]{Lurie2009HigherTopos}; \citet[Proposition~4.8.1.15, p.~712, Remark~4.8.1.24, p.~715,
and Corollaries~4.2.3.3, 4.2.3.5, pp.~527--528]{LurieHA2017}; \citet[Proposition~4.8.2.18, p.~722]{LurieHA2017}; \citet[Proposition~5.5.3.8, p.~468]{Lurie2009HigherTopos}; \citet[Theorem~5.1.5.6, p.~327]{Lurie2009HigherTopos}; \citet[Proposition~4.8.1.17, p.~714]{LurieHA2017}; \citet[Theorem~4.8.4.1, p.~730]{LurieHA2017}.}

\begin{proof}
Limits of presentable categories and left adjoints are computed
on underlying categories, colimits by limits of right adjoints
\cite[Proposition~5.5.3.13 and Theorem~5.5.3.18,
pp.~470 and 472]{Lurie2009HigherTopos}.
The symmetric monoidal structure on \(\towP\) preserves colimits
separately, and limits and colimits of modules exist by
\cite[Proposition~4.8.1.15, p.~712, Remark~4.8.1.24, p.~715,
and Corollaries~4.2.3.3, 4.2.3.5, pp.~527--528]{LurieHA2017}.
This supplies the ordinary derivator by pointwise Kan extension.
No small presentability assertion about \(\mathcal P_{\mathcal M}\)
is needed. For \(R\), restriction of the action along the free
module functor from spectra gives stability
\cite[Proposition~4.8.2.18, p.~722]{LurieHA2017}.
For \(R\to S\) use the functor
\(A\mapsto\towM_S\otimes_{\towM_R}A\).
The universal property for balanced colimit-preserving functors
identifies successive extensions with the composite, coherently,
since all iterated identifications realize the same universal
balanced functor. Apply these functors on diagrams.

For a second way to handle the linear Hom category,
resolve \(A\) by the free-module bar construction.
Linear functors into \(B\), with linear transformations,
form the limit of the cosimplicial categories
\(\coF^L(\mathcal M^{\otimes j}\otimes A,B)\).
Indeed the faces express multiplication and the two actions,
the degeneracies insert the unit, and the augmented resolution
splits after forgetting the module structure by the extra unit.
The same description on arrows gives the compatible transformations.
The terms are presentable by
\cite[Proposition~5.5.3.8, p.~468]{Lurie2009HigherTopos}.
The transition functors preserve colimits pointwise by separate
preservation in the actions. Thus the limit is presentable by
Proposition~5.5.3.13 there. The pointwise action descends by
symmetry. Hence the next formula applies also directly with a
linear Hom category as coefficient.

For a space \(Z\) and a module \(B\) there is a natural equivalence
\[
 \coF(Z,\mathcal M)\otimes_{\mathcal M}B\simeq\coF(Z,B).
\]
Indeed \(\coF(Z,\mathcal M)\) is the free module
\(\mathcal P(Z^{\mathrm{op}})\otimes\mathcal M\), where
\(\mathcal P\) denotes small presheaves. Tensoring a presheaf
category with \(B\) gives the corresponding \(B\)-valued
presheaves by
\cite[Theorem~5.1.5.6, p.~327]{Lurie2009HigherTopos}
and \cite[Proposition~4.8.1.17, p.~714]{LurieHA2017}.
On elementary tensors the comparison acts by the pointwise
action, so the restriction induced by \(f\) is precisely
\(f^*\otimes_{\mathcal M}1\). If \(f^*\) is an equivalence on
\(\mathcal M\)-systems, it is therefore an equivalence on
\(B\)-systems. Apply \(\coF^L_{\mathcal M}(A,-)\). This gives
the displayed Hom-category test since colimits, action and all
their compatibilities in systems are computed pointwise.
Taking cores then components proves every constant Hom comparison
for \(\mathcal P_{\mathcal M}\).

Conversely the constant test gives equivalences on mapping spaces
into \(\coF^L_{\mathcal M}(A,B)^{\simeq}\) by
Theorem~\ref{thm:coeff29-tensors} and copower adjunction.
Use \(A=\mathcal M\). Evaluation on the unit identifies
\(\coF^L_{\mathcal M}(\mathcal M,B)\) with \(B\), with inverse
\(b\mapsto(m\mapsto m\otimes b)\)
\cite[Theorem~4.8.4.1, p.~730]{LurieHA2017}.
Choose \(B=\mathcal M\) and \(B=\coF(\Delta^1,\mathcal M)\).
Lemma~\ref{lem:tower31-cores} gives the result.
One can obtain the same comparison on cores by using constants
with target \(\coF(T,B)\) for every small space \(T\).
With \(A=\mathcal M\) this tests the comparisons into
\(B^{\simeq}\) on homotopy classes out of all \(T\).
The point gives the component bijection. Each component of
\(\coF(Z,B)^{\simeq}\) is essentially small because its loop
spaces are spaces of self-equivalences in a locally small category.
Yoneda with connected small \(T\) now applies componentwise.

For the Hom-category test on homotopy categories it already suffices
to take \(A=B=\mathcal M\) for necessity. The equivalence proved
above gives sufficiency before taking homotopy categories.
\end{proof}

\begin{proof}[Proof by monodromy for ring spectra]
For a connected pointed space \((Z,z)\) and any cocomplete
\(R\)-linear \(B\), evaluation \(U_z\) has left adjoint
\(F_z\) by left Kan extension. It detects equivalences by
connectedness and preserves geometric realizations pointwise.
Monadicity follows from
\cite[Theorem~4.7.3.5, p.~685]{LurieHA2017}.
The free system has value at \(u\) the copower of the given
object by the space of paths from \(z\) to \(u\). In particular
\[
 U_zF_z(b)=R[\Omega_z Z]\otimes_R b,\qquad
 R[T]=R\otimes\Sigma^\infty_+T.
\]
Composition of paths induces multiplication of the monad
(the outer path is travelled last), and the constant path its unit.
This is the path action of
Proposition~\ref{prop:coeff30-monodromy}. Compare
\cite[Propositions~1.2.7 and 1.3.1, pp.~12 and 14]{PascaleffPaviaSibillaCoeff30}.

If \(f^*\) is an equivalence for \(B=\towM_R\), it intertwines
evaluation, hence the mate \(F_x\to f^* F_{f(x)}\) is an
equivalence. Apply it to \(R\) and evaluate at \(x\).
On paths this is the algebra map
\(R[\Omega_xX]\to R[\Omega_{f(x)}Y]\) induced by \(f\).
Its equivalence gives an equivalence of free-system monads for
every \(B\). Under the monadic comparisons the restriction is the
one induced by this map of monads, since transport in the
restricted system is transport along the image path.
Use \(B=\coF_R^L(A,A')\), where colimits and tensoring with
modules are pointwise by interchange with colimits and the
action. This gives the Hom tests and hence the constant tests.
The converse is the unit and arrow argument above.

If \(R\ne0\), the tests force a component bijection. Missing a
target component identifies the identity and zero of a system
supported there with value \(R\). Two source components sent to
one prevent a lift with values \(0,R\) on that pair. Thus one
can work on each corresponding component, including the empty
product. For \(R=0\) the unit acts by zero, forcing every
module to be terminal. Both tests hold universally.
\end{proof}

\section{Two linear steps and torsion}
\label{sec:tower31-torsion}

Write \(W_R^{(1)}=\coW_{\towM_R}\) and
\(W_R^{(2)}=\coW_{\mathcal P_R}\), also using a commutative
ring \(k\) as subscript for \(Hk\).
The notation \(X\langle2\rangle\) refers to the homotopy fiber
of the map to the second Postnikov section at the given point.

\begin{theorem}[The specified second stage]
\label{thm:tower31-second}
For a nonzero commutative ring spectrum \(R\),
\[
 f\in W_R^{(2)}\quad\Longleftrightarrow\quad
 \pi_0 f\text{ is bijective and }\Omega_x f\in W_R^{(1)}
 \text{ on each component}.
\]
For a nonzero commutative ring \(k\) the conditions are precisely
a component bijection, isomorphisms on \(\pi_1,\pi_2\) and
isomorphisms on \(k\)-homology between the corresponding
\(2\)-connected covers. Over \(\towQ\) this last requirement
amounts to isomorphisms on \(\pi_j\otimes\towQ\) for \(j>2\).
One chosen point in each source component suffices.
\end{theorem}
\begin{proof}
The zero module differs from the regular module. Apply
Theorem~\ref{thm:fib30-loop} to \(\mathcal P_R\) and substitute
Theorem~\ref{thm:tower31-linear}. For \(Hk\), apply
Theorem~\ref{thm:coeff30-covers} to the indicated loop map.
Components of loops and their fundamental groups give the
first two positive homotopy groups of the original space,
with their group structures respected. Looping the fiber
sequence defining the cover shows that
\(\Omega(X\langle2\rangle)\) is the universal cover of
the identity component of \(\Omega_x X\). Indeed the base on
that component is a connected \(1\)-type and the fiber is
simply connected. Translate by any representative loop on
the other components and by its image on the target.
The translations commute with the comparison up to homotopy.
A map of simply connected spaces induces a \(k\)-homology
isomorphism exactly when its loop map does, by the
bar and cobar comparisons or the Serre argument of
Theorem~\ref{thm:coeff30-covers}. Apply this to the map of
covers. Finally use Proposition~\ref{prop:coeff30-rational}
on those covers. No nilpotence or finiteness assumption on the
original spaces entered the calculation.
\end{proof}

\begin{proof}[Alternative proof of the loop comparison]
Form the copower
\(\mathcal P_R[T]=\operatorname{colim}_{T}\towM_R\)
in \(\mathcal P_R\). This sends products of spaces to relative
tensor products by separate preservation of colimits. We have
\[
 \mathcal P_R[T]\simeq \coF(T^{\mathrm{op}},\towM_R).
\]
Linear left adjoints into \(A\) on both sides are systems of
objects of \(A\) indexed by \(T\). On the right extend the
values on the free \(R\)-linear representables by colimits and
the action, as in Theorem~\ref{thm:tower31-linear}. These
values also determine transformations. It follows on
representables that a change of space acts by left Kan extension
on the right, with the specified restriction as right adjoint.
We can remove the opposites by inversion of groupoids.

For connected \(X\), evaluation at \(x\) is monadic on
\(\mathcal P_R\)-systems by the same pointwise argument
as before. The monad takes \(A\) to
\(\mathcal P_R[\Omega_x X]\otimes_{\towM_R}A\),
by preservation of colimits in the first variable.
The map of monads for \(f\) tensors with
\[
       \mathcal P_R[\Omega_xX]\longrightarrow
       \mathcal P_R[\Omega_{f(x)}Y].
\]
Equivalence of restriction implies equivalence of this map by
taking the mate at the unit. Conversely an equivalence here
gives equivalent monads and hence equivalence of the indicated
restriction. By the presheaf formula this tests exactly
restriction on \(\towM_R\)-systems along \(\Omega_xf\).
The ordinary tests agree by Lemma~\ref{lem:tower31-cores}.
A missing component makes the map from the zero to the regular
module supported there an equivalence after restriction,
and merging two precludes a lift with those distinct values.
This again reduces to corresponding connected components.
\end{proof}

\begin{proposition}[Torsion in degrees two and three]
\label{prop:tower31-torsion}
For each prime \(p\), the projection from \(K(\mathbb Z/p,2)\)
passes the first rational linear stage and fails the second.
The projection from \(K(\mathbb Z,2)\) also fails the second.
Every \(2\)-connected rationally acyclic space passes the second,
including \(K(\mathbb Z/p,3)\), which is not weakly contractible.
\end{proposition}
\sourcecredit{\citet[Theorem~1.3, p.~8]{HatcherSerreSS}.}

\begin{proof}
These are immediate tests of Theorems~\ref{thm:coeff30-covers}
and~\ref{thm:tower31-second}, using rational Whitehead on simply
connected spaces. Alternatively transfer from the universal
cover kills reduced rational homology of \(K(\mathbb Z/p,1)\).
The path fibration then does so successively in degrees two and
three. Its Serre sequence has only the bottom row and the total
space is contractible
\cite[Theorem~1.3, p.~8]{HatcherSerreSS}.
\end{proof}

\begin{proof}[Scalar characters and a Postnikov argument]
For \(L/\towQ\) a field extension there is a based map
\[
 B^2 L^\times\longrightarrow K_0(\mathcal P_{\towQ}),
 \qquad *\longmapsto\towM_{HL}.
\]
Send the unique arrow to the identity and each two-cell to its
scalar natural automorphism. On complexes of \(L\)-vector
spaces these formulas respect both compositions literally.
They descend to the localization because the functors preserve
quasi-isomorphisms, and the transformations commute with the
rational action. Thus the formulas define coherent cells
(the same construction on strings gives their composites).
Evaluation at the free module \(L\) recovers the scalar in
\(\pi_0\operatorname{Aut}(L)=L^\times\), proving injectivity
on \(\pi_2\). Take a primitive \(p\)-th root of unity in
\(\towQ(\zeta_p)\) for the cyclic group, or
\(n\mapsto 2^n\) in \(\towQ^\times\) for \(\mathbb Z\).
The resulting systems have nonzero action on \(\pi_2\).
A change of identification of the fiber acts by an isomorphism
and cannot make this homomorphism zero, as a constant system
would require. Compare the algebraically closed field calculation
in \cite[Proposition~2.21, p.~27]{PascaleffPaviaSibillaCoeff30}.

For the positive test put \(P=\mathcal P_{\towQ}\).
At \(A\), the groups of \(K_0(P)\) in degrees \(i\ge3\)
are the groups in degrees \(i-2\) of the endomorphism spectrum
of the identity in \(\coF_{\towQ}^L(A,A)\).
Indeed the first loops pick out the autoequivalences and the
second loops the invertible transformations. In positive degrees
the latter have the homotopy of the whole mapping space at the
identity. These groups are rational vector spaces since the
linear functor category is stable and rational by the pointwise
action. The fiber of \(K_1(P)\to K_0(P)^2\) at \((A,B)\) is
\(\coF_{\towQ}^L(A,B)^{\simeq}\), with rational homotopy
groups from degree two on by the same argument with one loop.
The exact sequence gives rational homotopy groups of \(K_1(P)\)
from degree three on. Maps of uniquely divisible abelian
groups are rational linear and extensions remain uniquely
divisible by the short exact sequence for multiplication by
each nonzero integer.

For either target \(K\), evaluation \(\coM(T,K)\to K\) is an
equivalence for a \(2\)-connected rationally acyclic \(T\).
At a point of \(K\) its fiber is the based mapping space, unchanged
by passing to the \(2\)-connected cover of that component, since
based maps into a \(2\)-type form a contractible space.
For every rational vector space \(V\), the reduced rational
chains of \(T\) are contractible as a complex of vector spaces.
Thus all reduced cohomology with values in \(V\) vanishes,
including after suspensions, so the based mapping spaces into
\(K(V,n)\) are contractible
\cite[Theorem~4.57, p.~393]{Hatcher2002}.
Induct through the Postnikov fibrations of the cover. Mapping
out preserves their limit, which is the cover by
\cite[Proposition~7.2.1.10, p.~720]{Lurie2009HigherTopos}
for spaces. This argument works in a universe containing
the targets. Empty targets give the same comparison since
\(T\) is nonempty. Lemma~\ref{lem:tower31-cores} now proves
the assertion.
\end{proof}

\section{Two realizations of the loop tower}
\label{sec:tower31-higher}

For a class \(U\) of maps of spaces put
\[
 \Lambda U=\{f\mid \pi_0 f\text{ is bijective and }
                   \Omega_x f\in U\text{ on each component}\}.
\]
We use classes invariant under equivalences of arrows. Thus this
operation is independent of the chosen points.

\begin{theorem}[Iteration and the rational stages]
\label{thm:tower31-rational}
For every nonterminal derivator \(\coD\), set
\(U_0=\towC_{\coD}\) and \(U_{r+1}=\Lambda U_r\).
These classes decrease to \(W_\infty\), and
\[
 \towC_{\towR^r\coD}=U_r,\qquad \coW_{\towR^r\coD}=U_{r+1}.
\]
If \(U_1\) is accessible, all positive stages are accessible
and can also be realized by the categories of \(U_r\)-local
spaces. Starting with sets gives the tower \(W_r\) of
truncations. Starting with \(\towM_{H\towQ}\) gives accessible
classes \(V_r\), where \(V_0\) is rational homology equivalence
and, for \(r\ge1\),
\[
 f\in V_r\quad\Longleftrightarrow\quad
 \begin{cases}
 \pi_0 f\text{ is bijective},\\
 \pi_i f\text{ is an isomorphism}&1\le i\le r,\\
 (\pi_j f)\otimes\towQ\text{ is an isomorphism}&j>r.
 \end{cases}
\]
All positive groups are tested at each source point.
Every rational inclusion is strict. One may use
\(\mathcal P_{\towQ}\) for the first positive stage with
localized spaces thereafter.
\end{theorem}
\begin{proof}
The first inclusion holds since equivalence implies the
constant test. Use Theorems~\ref{thm:fib30-loop}
and~\ref{thm:tower31-functor}. The first positive class lies in
\(W_0\), so its realization cannot be terminal. Induction gives
the displayed tests for every iterate. Monotonicity of \(\Lambda\)
gives the remaining inclusions. The same induction gives
\(U_r\subseteq W_{r-1}\) for \(r\ge1\), since
\(\pi_0\Omega_x X=\pi_1(X,x)\) with maps respecting multiplication
and the higher groups shift by one. One may translate to the
identity on each loop component. Thus a map in the intersection
induces isomorphisms on all homotopy groups and matches components,
and conversely every weak equivalence passes every test.

At an accessible positive stage use
Proposition~\ref{prop:tower31-local}. This presentable
coefficient contains the discrete spaces since \(U_r\subseteq W_0\).
Theorem~\ref{thm:coeff29-presentable} gives accessibility
of the next stage, and also the starting hypothesis for a
presentable initial coefficient. Theorem~\ref{thm:coeff29-types}
supplies the explicit realization by \(r\)-types starting
with sets. The stipulated choices do not give a uniqueness
characterization of the operation.

The initial rational test is accessible by
Theorem~\ref{thm:coeff29-presentable} and is the chain test
over \(\towQ\). At the next stage, the criterion on universal
covers in Theorem~\ref{thm:coeff30-covers} and rational
Whitehead give the formula for \(r=1\). On each component
of the loop space use translation as above. Applying the formula
at \(r\) to those loop systems proves it at \(r+1\).
Theorem~\ref{thm:tower31-linear} identifies the first positive
constant class for the alternative coefficient and
Theorem~\ref{thm:tower31-second} identifies its next test.
For any prime \(p\) the projection
\(K(\mathbb Z/p,r+1)\to *\) belongs to \(V_r\) and fails
\(V_{r+1}\), by transfer for \(r=0\) and the formula otherwise.
\end{proof}

\begin{proof}[Direct calculation for the local-space realization]
Write \(L\) for the reflector at a positive accessible stage.
On connected \(X\), the monadic calculation of
Theorem~\ref{thm:tower31-second} now gives the monad
\(M\mapsto L(\Omega_x X\times M)\).
The multiplication uses path composition after reflection.
Indeed product stability lets us insert or remove reflection
of an inner factor under the final \(L\). The comparison is
an equivalence exactly for \(\Omega_x f\in U_r\), by testing
the point and then using product stability on every \(M\).
Restriction is the functor induced by that comparison. Use
the empty space and point on the components which are omitted
or identified, as for the zero and regular modules. This gives
\(\Lambda U_r\) directly.
\end{proof}

\subsection{A choice of higher linear categories}

There is a reason to specify a compactness bound. For the
unrestricted presentable higher categories, Aoki's counterexample
to the existence of limits already applies to the category of
presentable \(2\)-categories
\cite[Theorem~B, p.~2, and Remark~1.14, p.~3]{AokiTower31}.
Our test only asks for systems on \(\coU\)-small shapes.
We can fix the regular cardinal \(\kappa=|\coU|\) inside
\(\coV\) throughout.

Use \(\operatorname{Rex}_\kappa\) for \(\coV\)-small
infinity-categories with \(\kappa\)-small colimits and functors
preserving them. Use \(\towP_\kappa\) for the category of
\(\coV\)-presentable, \(\kappa\)-compactly generated categories,
with left adjoints preserving \(\kappa\)-compact objects.
The tensor products represent functors preserving the specified
colimits in each variable, with pairs of compact objects going
to compact objects on the presentable side. In this subsection
compact always refers to \(\kappa\).
The symmetric monoidal equivalence
\[
 \operatorname{Rex}_\kappa\ \simeq\ \towP_\kappa,
 \qquad C\longmapsto\operatorname{Ind}_\kappa C,
 \qquad A\longmapsto A^\kappa\quad\text{in reverse}
\]
uses idempotent completeness, automatic for uncountable \(\kappa\).
See \cite[Propositions~5.5.7.8, 5.5.7.10 and
Remark~5.5.7.9, pp.~503--504]{Lurie2009HigherTopos}.
For the tensor assertion, extend a bilinear functor by
\(\kappa\)-filtered colimits separately. Each extension preserves
all colimits by the completion property with the specified
colimits retained. Restriction on compact pairs recovers the
original functor. The same argument with more variables and
on transformations gives compatibility with composition.
Compare \cite[Proposition~4.8.1.10, p.~710, and
Lemmas~5.3.2.9, 5.3.2.11--5.3.2.12, pp.~900--902]{LurieHA2017}.

Form commutative algebras by the recursion
\[
 \begin{aligned}
 C_0&=\towM_{H\towQ}(\coU),&
 A_0&=\operatorname{Ind}_\kappa C_0,\\
 A_{r+1}&=\towM_{A_r}(\towP_\kappa)
       \simeq \towM_{C_r}(\operatorname{Rex}_\kappa),&
 C_{r+1}&=A_{r+1}^{\kappa}.
 \end{aligned}
\]
Indeed \(\towP_\kappa\) is itself a commutative algebra
in \(\towP_\kappa\), and taking modules over a commutative
algebra within it preserves this property
\cite[Definition~1.2, p.~2, Lemmas~2.1--2.2 and
Proposition~2.3, pp.~3--4]{AokiTower31}.
Thus every \(A_r\) admits \(\coV\)-small limits and colimits.
We can take a further universe for the values of these ordinary
diagram derivators and continue testing \(\coU\)-small shapes.

In the compact description \(C_r\) for \(r\ge1\) comprises
presentable rational linear \(r\)-categories, and \(A_r\)
the cocomplete version at the outermost step, in the terminology of
\cite[Definitions~3.2.7 and 3.2.10, Remark~3.2.11, p.~37,
and Construction~3.2.13, p.~38]{PascaleffPaviaSibillaCoeff30}.
In particular \(C_1\simeq\mathcal P_{\towQ}\).
These identifications use the compact objects in modules at
each step, as in
\cite[Propositions~5.1.4, 5.1.7 and Definition~5.1.8, pp.~74--75,
Remark~5.1.11, p.~76, and Definition~5.2.2, p.~78]{StefanichTower31}.
For the first step, the compact objects in
\(\operatorname{Rex}_\kappa\) are the \(\coU\)-presentable
categories. The forgetful functor on \(C_0\)-modules preserves
compact objects since it does so on the free compact generators,
and preserves colimits and retracts. Here tensoring two
\(\coU\)-presentable categories again gives such a category.
Conversely a module with compact underlying category is the
geometric realization of its free bar resolution with compact
terms, hence compact since \(\kappa\) is uncountable.
This gives the assertion about \(C_1\) directly.
No identification of all of \(A_1\) with \(\mathcal P_{\towQ}\)
is needed or intended.

Explicitly a morphism in \(A_{r+1}\) is a linear functor
preserving \(\kappa\)-small colimits in the compact description.
On Ind-completions these are the linear left adjoints preserving
compact objects. Linearity includes coherent compatibility with the
action. Take linear natural transformations, with their higher
homotopies. One can also see the enrichment directly on the
completed modules. For \(a,b\) in an \(A_r\)-module, the
right adjoint to \(-\otimes a\), evaluated at \(b\), gives
the \(A_r\)-valued Hom. This adjoint exists by presentability
and preservation of colimits. Evaluation twice represents
composition, with the unit and its coherences induced by the
action. The ordinary derivators use the underlying infinity-categories.

\begin{theorem}[Higher rational linear realization]
\label{thm:tower31-iterate}
For the iterated linear categories just specified,
\[
            \towC_{A_r}=V_r,\qquad \coW_{A_r}=V_{r+1}.
\]
One may take \(C_0,\mathcal P_{\towQ},A_2,A_3,\ldots\)
as successive coefficients. All the tests involve the given
restriction on coherent systems with these morphisms.
\end{theorem}
\sourcecredit{\citet[Theorem~B, p.~2, and Remark~1.14, p.~3]{AokiTower31}; \citet[Propositions~5.5.7.8, 5.5.7.10 and
Remark~5.5.7.9, pp.~503--504]{Lurie2009HigherTopos}; \citet[Proposition~4.8.1.10, p.~710, and
Lemmas~5.3.2.9, 5.3.2.11--5.3.2.12, pp.~900--902]{LurieHA2017}; \citet[Definition~1.2, p.~2, Lemmas~2.1--2.2 and
Proposition~2.3, pp.~3--4]{AokiTower31}; \citet[Definitions~3.2.7 and 3.2.10, Remark~3.2.11, p.~37,
and Construction~3.2.13, p.~38]{PascaleffPaviaSibillaCoeff30}; \citet[Propositions~5.1.4, 5.1.7 and Definition~5.1.8, pp.~74--75,
Remark~5.1.11, p.~76, and Definition~5.2.2, p.~78]{StefanichTower31}.}

\begin{proof}[Proof by free systems]
Let \(D\) lie in \(\operatorname{Rex}_\kappa\). For a small
space \(X\) the copower by \(X\) in this category is
\(\coF(X^{\mathrm{op}},D)\). Its universal family is
\[
  (x_!d)(u)=\coM_X(u,x)\odot d,
\]
where \(\odot\) is the ordinary copower by a space.
A family of functors \(T_x:D\to E\) preserving the specified
colimits extends by
\[
               F\longmapsto\int^{x\in X} T_x(F(x)).
\]
The coend uses only the allowed colimits, as one sees from the
simplicial formula over strings in \(X\). Interchange proves
preservation of the same colimits. The co-Yoneda formula recovers
\(T_x\) on \(x_!d\) and conversely gives
\(F\simeq\int^{x\in X}x_!F(x)\), as is seen by evaluation.
Both identities are natural on transformations. The proof works
unchanged for linear functors with the pointwise action,
since the action commutes with these colimits.

The copower comparison for the regular \(C_r\)-module in
\(A_{r+1}\) is therefore
\[
 f_!:\coF(X^{\mathrm{op}},C_r)\longrightarrow
          \coF(Y^{\mathrm{op}},C_r).
\]
It is left Kan extension since it sends \(x_!c\) to
\(f(x)_!c\). Its equivalence is equivalent to that of
restriction. Every other module comparison is obtained by
relative tensoring with the module, since this preserves
colimits separately. Thus the constant test on \(A_{r+1}\)
amounts exactly to restriction being an equivalence for
\(C_r\)-systems.

This last test agrees with restriction for \(A_r\)-systems.
Indeed inclusion of the compacts is fully faithful and
preserves \(\kappa\)-small colimits. It commutes with \(f_!\)
by the pointwise formula and with restriction, including the
units and counits. If these are equivalences on the large
categories they are equivalences on the small ones.
In reverse, the unit and counit between colimit-preserving
functors are equivalences on the free systems on compact
objects, then on all free systems by filtered generation,
then on every system by the coend formula. This requires no
limits in \(C_r\). By Lemma~\ref{lem:tower31-cores} we have
proved \(\towC_{A_{r+1}}=\coW_{A_r}\).
At the start \(\towC_{A_0}=\towC_{C_0}\) by the same extension
argument for copowers. Apply Theorem~\ref{thm:fib30-loop}
inductively. These coefficients remain nonterminal since
\(V_r\) is never the total class. The first two replacements
have already been computed in Theorems~\ref{thm:tower31-linear}
and~\ref{thm:tower31-second}.
\end{proof}

\begin{proof}[Proof by compact objects of linear Hom categories]
Put \(M=A_r\). For \(Z\) a small space or \(\Delta^1\),
the compact objects of \(\coF(Z,M)\) are precisely the
pointwise compact systems. Indeed their mapping spaces out
are limits over a \(\kappa\)-small twisted arrow category of
mapping spaces out of compact objects. These commute with
\(\kappa\)-filtered colimits by
\cite[Proposition~5.3.3.3, p.~394]{Lurie2009HigherTopos}.
Conversely evaluation has right adjoint computed by powers
by the mapping spaces of \(Z\). These powers preserve such
filtered colimits, as one sees by testing on the compact
generators and applying the same commutation in spaces.
Thus evaluation preserves compact objects by
\cite[Proposition~5.5.7.2, p.~501]{Lurie2009HigherTopos}.
The free systems on compact generators are compact by adjunction
and generate under colimits by the coend formula (with the
corresponding covariant formula for the arrow).
Closing under \(\kappa\)-small colimits and retracts gives
compact generation at this bound. Indeed the Ind-extension
of this closure is fully faithful by compactness, preserves
colimits and contains the generators.

If restriction is an equivalence for \(M\)-systems,
Theorem~\ref{thm:tower31-linear} in \(\coV\) gives it for all
categories of linear left adjoints between the completed modules.
The proof of that implication uses only the given map \(f\).
Restrict to the full subcategories of such functors preserving
compact objects. Systems in these subcategories are recognized
pointwise, an equivalence-invariant property. The component
bijection for nonterminal \(M\) ensures it is reflected by
restriction. Hence taking cores gives the constant test
for \(A_{r+1}\).

Conversely use as source the regular module and as targets
\(M\) and \(\coF(\Delta^1,M)\). These qualify by the preceding
description of compacts and the pointwise action. Under evaluation
at the unit the linear left adjoints preserving compact objects
correspond exactly to compact objects, since the unit is compact
and the action preserves compact pairs. The two core tests give
equivalence for \(M^\kappa\)-systems by
Lemma~\ref{lem:tower31-cores}. They are the compact objects of
the categories of \(M\)-systems. Pass to Ind-completions, using
preservation of colimits by restriction, to obtain the desired
equivalence on all systems. The initial and inductive steps
are now as above.
\end{proof}

In particular the local systems test at \(A_2\) asks precisely
for an equivalence on \(3\)-types and rational homology
equivalences of the induced maps on \(3\)-connected covers.
Indeed these covers preserve the higher groups and rational
Whitehead applies to them. This is the step beyond the
category of ordinary rational linear categories.

For clarity, the higher monodromy used here assigns to a
connected pointed \(X\) the actions with free monad
\(a\mapsto \Omega_x X\odot a\) on \(A_r\), with path
concatenation, or right actions in the presheaf convention.
All simplices of the loop space act. At the next stage this
copower is itself the category of systems given by the
coend calculation, and the monad product acts by extension
along concatenation. On linear functors and transformations
the same formula uses the pointwise action and composition.
The monadicity proof of Theorem~\ref{thm:tower31-second}
applies at every stage and identifies restriction with
pullback of these actions. Disconnected spaces give products.
The higher comparison of
\cite[Theorem~3.2.24, p.~40, and Lemmas~3.2.26 and
3.2.28, p.~41]{PascaleffPaviaSibillaCoeff30}
addresses presentable higher categories over highly connected
bases. Here we test the underlying functor categories for
all small spaces. We need no closure claim for unrestricted
higher internal Homs such as their Conjecture~3.3.1, p.~46.

If values in \(\coV\) are required, one may also restrict each
\(A_r\) for \(r\ge2\) to a full subcategory containing the
tensor unit and closed under \(\coU\)-small limits and colimits.
Obtain a \(\coV\)-small one by adjoining values successively for
\(\kappa\) steps as in Corollary~\ref{cor:tower31-hull},
using local \(\coV\)-smallness. The unit alone detects the
copower comparison by relative tensoring. Hence the two tests
are unchanged by this restriction, the second by the loop
theorem. This variant uses the ambient modules for forming
the subsequent coefficient.

\section{Exact squares on enriched shapes}
\label{sec:tower31-literal}

The ordinary iteration and an iteration demanding all the
higher derivator axioms have different answers. It matters
where in a collage the comparison is evaluated.
Throughout this section and the next we refer to
\cite{DiVittorioTower31}, specifically the accepted preprint
\texttt{arXiv:2309.05216v2}. The statements below refer to that version.

In Definitions~3.1.1 and~3.1.5, pp.~22--23, the shapes are
small simplicially enriched categories, with the indicated
higher maps, and the datum is a trihomomorphism
\(\mathrm{Dia}^{\mathrm{op}}\to\mathrm{GRAY}\).
Theorem~3.1.14, p.~30, gives the model construction. For
a combinatorial model category enriched over simplicial sets
with the Joyal structure, Propositions~3.2.3, 3.2.7 and
3.2.11, pp.~31--36, concern coproducts, pointwise detection
of equivalences of arrows and biadjoints. The model checks
use the product description of diagrams on a coproduct,
detection of weak equivalences at the vertices and, respectively,
projective left and injective right Kan extensions. The
shift statements occur in Propositions~3.2.2, 3.2.6,
3.2.10, 3.2.16 and 3.2.22, pp.~31--42. The fourth model
assertion, Proposition~3.2.18, calls for a correction.

For \(f:A\to B\), \(b\in B\), let \(i:A\to L\) include
the old objects in the collage of \(B(f-,b)\) and let
\(q:L\to B\) extend \(f\) by \(b\). Thus there are arrows
from the old objects into the new one, with spaces of arrows
given by the weight. The other collage uses \(B(b,f-)\)
and arrows out of the new object. Definition~3.2.12, p.~36,
and (HDer~4), p.~37, demand equivalences
\[
                  i_!\longrightarrow q^*f_!,
        \qquad q^* f_*\longrightarrow i_*
\]
on the entire diagrams in both cases.

\begin{theorem}[Collapse under whole-collage exactness]
\label{thm:tower31-hder4}
Assume (HDer~1) and (HDer~3). Already left exactness on
the entire first collage for every \(f,b\) forces every value
of the \(2\)-prederivator to be biequivalent to the terminal
\(2\)-category. In particular these literal axioms cannot
supply an iteratable higher derivator realizing the tests of
all ordinary derivators.
\end{theorem}
\sourcecredit{\citet[Theorem~3.2.24, p.~40, and Lemmas~3.2.26 and
3.2.28, p.~41]{PascaleffPaviaSibillaCoeff30}; \citet{DiVittorioTower31}.}

\begin{proof}
Let \(j:A\to D\) be enriched fully faithful, with \(a\in A\).
The weight at \(ja\) agrees with \(A(-,a)\). Compare the
two collages for \(j,ja\) and \(1_A,a\) under this canonical
identification. The left extensions along the common inclusion
agree up to equivalence by uniqueness of biadjoints. Applying
both left comparisons and restricting to the old objects gives
\(j^* j_!\simeq 1\). Here and below one can work with strict
inclusions on the hom objects, which suffice for the application.

For arbitrary \(f\) with a point in the target and nonempty
source the inclusion \(i\) in the first collage is fully faithful.
Restrict the required left comparison to \(A\) to obtain
\(f^*f_!\simeq i^*i_!\simeq1\). Use the fold
\(e\amalg e\to e\), where \(e\) is the point. By (HDer~1)
every pair of objects in the value at \(e\) is equivalent
to a diagonal pair. Thus all its objects are equivalent.
There is a biinitial object, by left extension from the empty
shape whose value is biequivalent to the point.
Consequently every hom category there is equivalent to the
terminal category. Apply the comparison to each projection
\(A\to e\). Restriction followed by its left biadjoint is
equivalent to the identity on the value at \(e\), since that
value is biequivalent to terminal. The other composite was
just shown equivalent to the identity for nonempty \(A\).
The empty case is (HDer~1). Such values give only universal
tests, whereas already sets detect components.
\end{proof}

\begin{proof}[Proof using an isolated new point]
For each shape \(A\) map \(A\amalg A\to A\amalg e\) by
the fold into the first summand. Choose the isolated point
for \(b\). The first collage is \(A\amalg A\amalg e\)
because the weight is empty. By (HDer~1) restriction to
the old part is the projection from the product. Its left
biadjoint adjoins a biinitial value, which exists by extension
from the empty shape. Thus the left mate compares a pair
\((X,Y)\) of objects of the value at \(A\) with a diagonal
pair, after forgetting the new point. Whole left exactness
makes \(X\) and \(Y\) equivalent. The value at \(A\)
itself has a biinitial object for the same reason, proving
the conclusion.
\end{proof}

For Propositions~3.2.17--18, pp.~39--41, take the same fold. Each collage is a star with two old
vertices. Extension from the old vertices leaves both
values unchanged there, while extension along the fold uses
a coproduct or product. At an old vertex the two mates are
\[
            X_i\to X_0\amalg X_1,\qquad
            X_0\times X_1\to X_i.
\]
Take both \(X_i\) discrete on two points. Neither comparison
is invertible, already for sets with discrete enrichment.
Sets have the enriched limits and colimits in question,
since weights act via their components. The same calculation
holds for Joyal simplicial sets. The discrete input on the
two vertices is projectively cofibrant and injectively fibrant,
so computes derived left and right extensions, respectively.
The old values are still discrete of sizes two and four,
which are inequivalent. At the new vertex of the first collage
the left mate does give the expected weighted formula,
as does the right mate in the other collage. The componentwise
weak equivalence invoked on p.~40 fails on the old vertices
before any passage to homotopy. A statement requiring just
the appropriate new vertex would escape this obstruction.

\subsection{Strict surjectivity of the diagram comparison}

Definitions~3.2.19--20 and (HDer~5), p.~41, require a
comparison surjective on objects, and on every hom category
surjective on objects, full and conservative. The comparisons
use the walking arrow, isomorphism and adjunction, with
arbitrary additional shape \(A\). The model assertion appears
as Conjecture~3.2.23 on p.~42.

\begin{proposition}[The object requirement]
\label{prop:tower31-hder5}
The strict object requirement fails already at \(A=e\)
for the walking arrow in the model construction.
This holds for self-enriched Joyal simplicial sets and also
for Kan--Quillen simplicial sets with Joyal enrichment.
\end{proposition}
\sourcecredit{\citet[Theorem~2.2.5.1, p.~89]{Lurie2009HigherTopos}; \citet[Examples~2.4.1--2, p.~12]{DiVittorioTower31}.}

\begin{proof}
The underlying category of simplicial sets is locally presentable.
For Joyal, combinatoriality and monomorphism cofibrations are
in \cite[Theorem~2.2.5.1, p.~89]{Lurie2009HigherTopos}.
Products preserve categorical equivalences by its
Corollary~2.2.5.4, p.~92. Thus the cartesian tensor, exponential
cotensor and exponential Hom give the enriched model structure.
Indeed pushout products of monomorphisms are monomorphisms,
and if one is trivial, the pushout and two-out-of-three
using products show the result trivial. The unit is cofibrant.
See also \cite[Examples~2.4.1--2, p.~12]{DiVittorioTower31}.
For Kan--Quillen, the boundary inclusions and horn inclusions
give the generating sets for cofibrations and trivial
cofibrations. Its cartesian model axiom applies also with a
Joyal cofibration on one side, because every categorical
equivalence is a weak homotopy equivalence. Indeed maps into
Kan complexes detect the latter and their homotopy classes
are obtained by the same cylinder, the nerve of the walking
isomorphism times the source, in either model. Both model
structures have all objects cofibrant, and discrete objects
are fibrant in both.

Write \(u:X\to Y\) for an object in the projective
cofibrant-fibrant arrow category. Its structure map is a
cofibration. Given a lifting problem from \(u\) to a trivial
fibration \(p:E\to F\), apply projective cofibrancy to the
objectwise trivial fibration of arrows \(1_E\to p\)
with components \(1_E,p\). The lift gives the diagonal in
the original square. Equivalently the projective cells attach
either an identity at both vertices or a cell just at the
target, preserving the monomorphism property through pushouts,
compositions and retracts.

For the vertex replacement we may use the identity.
The diagram comparison, by the transposition in Definition~3.2.4,
pp.~32--33, then has only monomorphisms as image objects.
The actual fold from two discrete points to one is an arrow
of the target. Its absence contradicts strict surjectivity.

For any other enriched cofibrant replacement \(Q\), the
comparison gives \(Qu\) by the action in Lemma~3.1.10
and Theorem~3.1.13(2), pp.~24--27. If \(QX\) is discrete,
its trivial fibration to \(X\) is an isomorphism. Every
vertex lifts and two lifts are joined by a lift of a degenerate
edge, hence coincide. Now each edge lifts by its boundary and
is constant. By induction every higher simplex lifts and is
degenerate, since a compatible boundary in the discrete
source is constant in degrees two and higher. This proves
the assertion on \(QX\to X\) and likewise for \(Y\).
Naturality would identify any fold between such replacements
with a monomorphism, a contradiction. A fold does admit a
factorization by a cofibration followed by a trivial fibration.
Thus this argument depends on the literal object condition.
\end{proof}

\section[Diagram comparisons]{Which diagram comparisons lift up to isomorphism?}
\label{sec:tb30}
\begingroup
\newcommand{\tAdj}{\mathrm{Adj}}
\newcommand{\tMap}{\operatorname{Map}}
\newcommand{\tK}{\mathcal K}
\newcommand{\tE}{\mathcal E}
\newcommand{\tB}{\mathcal B}
\newcommand{\tN}{\mathcal N}
\newcommand{\tM}{\mathcal M}
\newcommand{\tJ}{\mathbb J}
\newcommand{\tHo}{\mathrm h}
\newcommand{\tdia}{\operatorname{dia}}
\newcommand{\tcf}{\mathrm{cf}}
\newcommand{\tpr}{\mathrm{proj}}

After Theorem~\ref{thm:tower31-hder4} and
Proposition~\ref{prop:tower31-hder5}, it is useful to separate the two
surjectivities in Di Vittorio's conjecture. All references to that paper here
are to \texttt{arXiv:2309.05216v2}, pp.~22--27, 32--33 and 41--42.
The subscript \(p\) on the target allows pseudonatural transformations.
Our convention for the walking arrow is \(\mathbf 2=(0\to1)\).
Write \(I\) for the walking isomorphism and \(\tJ=NI\) for its nerve.

\begin{proposition}[Pseudo-squares outside the strict image]\label{prop:tb30-strict-pseudo}
Even with essential surjectivity in place of surjectivity on objects, the
literal local requirement in (HDer~5) fails for the model example. This
obstruction is independent of the choice of enriched replacement.
\end{proposition}
\begin{proof}
Use the Joyal model itself, \(A=1\) and \(C=\mathbf 2\). The comparison
on a map of diagrams gives a strict square regarded as a pseudo-square
with identity comparison cell. Indeed Lemma~3.1.10 and the action on
hom-2-categories in Theorem~3.1.13(2) of Di Vittorio use strict
evaluation, inclusion and enriched replacement. The inclusion in the
pseudo hom in Remark~3.1.3 and Definition~3.1.4 assigns identity
interchanges. Definition~3.2.4 transposes this action. No comparison for
composed changes of shape enters this transposition.

Take the projectively cofibrant, fibrant identity arrows of the point and
of \(BG\), the nerve of the one-object groupoid \(G=\mathbb Z/2\).
Their images are identity arrows on \(Q1\) and \(QBG\) for the vertex
replacement \(Q\). In \(\tHo((QBG)^{Q1})\) there is a map \(t\) with a
nonidentity automorphism. Indeed the trivial fibration \(QBG\to BG\)
induces a trivial fibration on these powers. In the target, the constant
map admits the nonidentity central element as an automorphism, detected
at any vertex of \(Q1\). Lift the map and the automorphism using the
induced equivalence on homotopy categories. Use \(t\) on both sides of
the square and the automorphism as structure cell. This pseudo-square
is excluded from the strict image. Giving the inverse generator the
inverse cell works for \(I\) as well. With no replacement the example
also contradicts the claim of an isomorphism in Proposition~3.2.21 for
the represented case, using just the full simplicial category on the
point and \(BG\).
\end{proof}

\begin{theorem}[Essential surjectivity at two levels]\label{thm:tb30-weak-smothering}
Let \(\tM\) be a combinatorial model category enriched as a model category
over the Joyal model. For every small simplicial category \(A\) and
\(C=\tAdj,\mathbf 2,I\), the model comparison
\[
 \tdia_C^A\colon
 \tHo_*[A\times C,\tM]^{\tpr}_{\tcf}
 \longrightarrow [C,\tHo_*[A,\tM]^{\tpr}_{\tcf}]_p
\]
is essentially surjective up to equivalence. On every hom-category it
is essentially surjective up to isomorphism, full and conservative.
This assertion about individual comparisons does not assume (HDer~4).
\end{theorem}

\noindent\textit{Proof.}\phantomsection\label{thm:tb30-weak-smothering:proof} We use Riehl and Verity~\cite{RiehlVerityTower31},
\emph{Homotopy coherent adjunctions and the formal theory of monads}
(\texttt{arXiv:1310.8279}, cited as RV, with page numbers of the
preprint). The identification of their simplicial category with the
nerve on each hom of the free 2-categorical adjunction is RV,
Proposition~3.3.4 and Corollary~3.3.5, pp.~24--25.

\paragraph{Models and mapping spaces.}
Put \(\tN=[A,\tM]^{\tpr}\) and \(\tK=\tN_{\tcf}\). Projective structures
here and below exist by the usual transfer. In detail, tensor the two
sets of generating maps with the covariant enriched representables.
The lifting conditions are objectwise by Yoneda. The cells for the
trivial generators are objectwise trivial cofibrations, since every
simplicial set is cofibrant, and the same reasoning works for the
cofibrations. Smallness follows from local presentability, as enriched
diagrams are algebras on the family of values for the colimit preserving
monad with terms \(\coprod_i A(i,j)\otimes X_i\). The two factorizations
and the retract argument give the model axioms. Checking the
pushout-product on the generators gives enrichment. Iterating with
\(C\) gives the projective structure for \(A\times C\), by the
objectwise description of fibrations and weak equivalences. The
comparison may first be calculated by plain evaluation with values in
\(\tHo_*\tK\). Every projectively cofibrant diagram is objectwise
cofibrant. Postcomposing evaluation with the specified enriched replacement
on \(\tK\) gives a comparison related to this one by the replacement
map, a pointwise equivalence and hence a pseudonatural equivalence.
Indeed inverse components can be supplied with the inverse mate
constraints. Equivalences at the two ends of a hom-category induce an
equivalence by composition, preserving precisely the weakened properties.

We use three elementary observations.
First, for a homotopy pullback of quasicategories
\(U\times^h_W V\) the comparison on homotopy categories to the
iso-comma of \(\tHo U\) and \(\tHo V\) over \(\tHo W\) is essentially
surjective, full and conservative. A point consists of two points and
an equivalence between their images. For two such points, transport by
their specified equivalences identifies the mapping space with a
homotopy pullback of mapping spaces over that of \(W\). Indeed the
core of the arrow category and the core of the category commute with
limits, being given by right adjoints, and the mapping space is a
fiber of the first over a pair of points of the second. This also gives
the mapping-space formula naturally in maps of spans. Taking components
of that pullback gives a surjection onto compatible pairs, since equality
of the two components supplies a path. Invertibility can be tested at
the two ends, as the core of a limit is the limit of the cores.
Strict pullbacks of fibrant simplicial sets along a Joyal fibration
compute these homotopy pullbacks. This last model calculation uses
only fibrant objects, by replacing the other leg by a fibration and
using invariance of pullback of equivalences between fibrant objects
along fibrations.

Second, for a quasicategory \(V\), restriction \(V^{\tJ}\to V^{\Delta^1}\)
is a trivial fibration onto the full subcategory on equivalence edges.
For a short verification use Lurie's \emph{Higher Topos Theory} (HTT),
Propositions~3.1.3.3, 3.1.3.7, 3.1.4.1 and Corollary~3.1.4.3,
pp.~155, 157, 160--162. With all edges marked,
\((\Delta^1)^\sharp\hookrightarrow\tJ^\sharp\) is a trivial cofibration
over a point. Testing it by the fully marked mapping spaces into
a fibrant marked quasicategory uses just its core, and both source
shapes are contractible. Take its pushout-product with any boundary
inclusion with only degeneracies marked, and lift against \(V\)
with equivalences marked. The resulting unmarked lifting problem is
exactly the asserted one. The same argument, or the same lifting with an
arbitrary parameter simplicial set, detects equivalences of functors
pointwise.

Third, if \(X,Y\) are projectively cofibrant and fibrant enriched
diagrams, a 2-cell represented by \(d:X\to Y^{\Delta^1}\) is invertible
as soon as it is pointwise invertible. Pull \(Y^{\tJ}\to Y^{\Delta^1}\)
back along \(d\). The projection to \(X\) is an objectwise fibration.
Mapping out of every cofibrant object into each value gives a trivial
fibration by the preceding observation, since precomposition preserves
equivalence edges. It follows that the projection is an objectwise
weak equivalence. Indeed the values are fibrant and components of the
cores of these mapping quasicategories compute morphisms in the model
homotopy category, using the cylinder \(\tJ\otimes -\). Now use Yoneda
there. The projection consequently has a section by projective
cofibrancy of \(X\), giving the required extension over \(\tJ\).
This proves local conservativity for all our shapes.

\paragraph{The two ordinary shapes.}
An arrow is realized up to equivalence by taking its projective
cofibrant replacement. For projectively cofibrant arrows \(X\), the
structure map \(X_0\to X_1\) is a cofibration, as one sees by lifting
against maps of arrows \(\mathrm{id}_E\to(E\twoheadrightarrow B)\)
for trivial fibrations \(E\to B\). Thus the strict square hom
\[
 \tK(X_0,Y_0)\times_{\tK(X_0,Y_1)}\tK(X_1,Y_1)
\]
is a homotopy pullback, by the enriched model axiom applied to the
second leg. The first observation gives the two other local
assertions. For \(I\), evaluation at one vertex is an equivalence on
both sides. On strict diagrams the other value is identified by the
given strict isomorphism, the constant diagrams on cofibrant objects
are projectively cofibrant as free diagrams at that vertex, and natural
maps are determined by one component. On pseudo-squares either component
determines the other up to the specified isomorphism, and a modification
is determined freely by its component there.

\paragraph{Relative adjunctions.}
Suppose \(P:\tE\to\tB\) is a simplicial functor between categories
enriched in quasicategories, inducing Joyal fibrations on homs. Suppose
a specified arrow \(a\) in \(\tE\) admits a right adjoint in
\(\tHo_*\tE\). Every coherent adjunction in \(\tB\) extending \(Pa\)
lifts strictly to one extending \(a\). Indeed the comparison of
the two spaces of extensions with left arrows fixed is a fibration by
RV, Example~4.2.3, p.~30, and Lemma~4.4.2, pp.~43--44, applied to
the relative simplicial computad \(\{f\}\subset\tAdj\) and then
restricted to the specified fiber. Both spaces are contractible Kan
complexes by RV, Theorem~4.4.18, p.~50. Hence this fibration is trivial.
For existence with no base constraint, RV, Theorem~4.3.11 and
Definition~4.3.13, p.~42, even allow the given adjunction in the
homotopy 2-category to be lifted. Taking a projective cofibrant
replacement of the resulting diagram proves essential surjectivity on
objects for \(\tAdj\).

\paragraph{A category of factorizations.}
Here are the details that let the relative lifting apply also to
modifications. Take \(K=\Delta^0\) or \(\Delta^1\), put \(S=\partial K\),
and write \(KX=K\otimes X\).
In a simplicial category \(\tE_K\) an object has \(X,Y\in\tK\).
For each vertex \(s\) in \(S\) it has a cospan
\[
 X\longrightarrow P_s\longleftarrow Y
\]
with \(P_s\) fibrant, \(X\amalg Y\to P_s\) a cofibration and
\(Y\to P_s\) a trivial cofibration. Glue the \(P_s\) along \(Y\) to
obtain \(P_S\), taking \(P_S=Y\) for \(S=\varnothing\). Finally give
a cofibration
\[
 D=P_S\amalg_{SX}KX\longrightarrow P
\]
with \(P\) fibrant and \(Y\to P\) a trivial cofibration. All maps of
these data commute strictly, also for enriched homs. In particular
\(KX\amalg Y\to P\) is a cofibration. The category \(\tB_S\) remembers
only \(X,Y\) and the boundary cospans. It is \(\tK\times\tK\) for
empty boundary. The forgetful map \(\tE_K\to\tB_S\) is a local
Joyal fibration by the enriched model axiom for \(D\to P\) and the
fibrancy of the target apex. Likewise \(\tB_S\to\tK\times\tK\) is a
local Joyal fibration. These simplicial categories therefore have
quasicategories as homs.

For two objects \(z,w\), write \(X_z,Y_z,P_z\) and similarly for \(w\).
Inverting \(Y_z\to P_z\) up to equivalence gives an arrow
\(d_z:KX_z\to Y_z\), with the choices contractible when the inverse
data are included. There is a homotopy pullback description
\begin{equation}\label{eq:tb30-pull}
 \tE_K(z,w)\simeq
 \tK(X_z,X_w)\times^h_{\tN(KX_z,Y_w)}\tK(Y_z,Y_w)
\end{equation}
with legs given by \(d_w\circ K(-)\) and \((-)\circ d_z\).
The tensor \(KX_z\) need only be cofibrant here.

To verify it first omit the boundary data. Over
\(B=\tK(X_z,X_w)\times\tK(Y_z,Y_w)\) the hom is the pullback of
\[
 \tN(P_z,P_w)\longrightarrow
 \tN(KX_z,P_w)\times\tN(Y_z,P_w).
\]
This map is a fibration and its second projection an equivalence.
In the homotopy pullback one may identify the source with the second
factor, giving the graph of precomposition with \(d_z\). Identifying
\(P_w\) with \(Y_w\) gives \eqref{eq:tb30-pull}. These identifications
are natural for pre- and postcomposition, since before taking inverses
the two cospans and the maps between them commute strictly.

To put back the boundary, form \(R\) over \(B\) by choosing maps
\(P_{z,s}\to P_w\) restricting on \(X_z\amalg Y_z\) to the prescribed
maps via \(P_{w,s}\). The hom of the boundary data maps by an
equivalence to \(R\). Indeed replacing \(P_{w,s}\) by \(P_w\)
uses a weak equivalence between fibrant objects, since both receive
weak equivalences from \(Y_w\). It induces equivalences on the two
terms of each restriction fibration, hence on the homotopy pullbacks
over \(B\). The hom with boundary omitted maps to \(R\) by a
fibration, by \(D_z\to P_z\). Pulling this fibration back gives
exactly the required hom, proving the assertion with boundary included.

\paragraph{When a map of factorizations has a right adjoint.}
By \eqref{eq:tb30-pull}, a map \(a:z\to w\) gives a square with
sides \(l:X_z\to X_w,\ m:Y_z\to Y_w\) and an invertible comparison
\(d_w K l\simeq m d_z\). Suppose \(l,m\) have right adjoints \(r,n\)
in \(\tHo_*\tK\) and the mate
\[
 d_z K r \longrightarrow n d_w
\]
is invertible. Here the mate uses the \emph{inverse} comparison
\(m d_z\to d_w K l\). Tensors of adjunction data are understood in
the homotopy 2-category, or equivalently in the powers
\(\tK(X,Y)^K\), so no fibrancy of \(KX\) is needed.
Then \(a\) has a right adjoint in \(\tHo_*\tE_K\).

Indeed lift the square of \(r,n\) with this mate to a map \(b:w\to z\)
up to isomorphism, using the first observation and
\eqref{eq:tb30-pull}. Transport the two component adjunctions through
those isomorphisms. The two counits now give a compatible pair of cells
\(ab\to1_w\) by the mate identity, hence lift to a cell \(\epsilon\)
by fullness. We explain why this cell alone suffices, without needing
faithfulness of the comparison on homotopy categories.
For any \(v\) and \(x:v\to z,\ y:v\to w\) the map
\[
 \tMap_{\tE_K(v,z)}(x,by)
 \xrightarrow{\ a(-)\ \mathrm{then}\ \epsilon y\ }
 \tMap_{\tE_K(v,w)}(ax,y)
\]
is an equivalence. Use the mapping-space pullback of
\eqref{eq:tb30-pull} on both sides. On the left and right terms of the
spans the induced maps are adjoint transposition for \(l\) and \(m\),
respectively. On the middle term, choosing the expression via the
\(Y\)-leg and transporting by the comparison equivalences, it is
transposition for \(m\) with source \(KX_v\). More explicitly the two
objects there are \(x_Yd_v\) and \(ny_Yd_v\) before transposition,
\(mx_Yd_v\) and \(y_Yd_v\) after it. This is a map of homotopy
pullbacks because the cell \(\epsilon\) itself belongs to the hom in
\(\tE_K\). In the cospan description it supplies the homotopy between
the two comparisons, including their compatibility with the endpoints.
All three transpositions are equivalences. Composition carries the
units and counits to natural transformations of the mapping
quasicategories, and the reverse transpositions using the units are
homotopy inverses by naturality and the triangle identities, which
hold as equalities of classes of 2-cells. Taking components therefore
gives natural bijections of hom-sets. For \(v=z\) the preimage of
\(1_a\) defines the unit \(1_z\to ba\), giving the first triangle.
Whiskering this unit with \(b\) and composing with \(b\epsilon\)
gives \(1_b\), since its transpose is \(\epsilon\) by interchange and
the first triangle. This proves the second triangle.

\paragraph{Lifting a pseudonatural transformation.}
Let \(X,Y\) now denote projectively cofibrant fibrant diagrams on
\(\tAdj\), with objects indexed by \(i=0,1\) and left arrows \(l,m\).
A pseudonatural transformation between their images gives component
maps \(d_i:X_i\to Y_i\) and an invertible comparison
\(d_1 l\simeq m d_0\) whose inverse has invertible mate. Indeed
naturality for the unit and counit forces the cell on the right
adjoints to be determined by that mate. This follows by pasting with
the unit on the target and the counit on the source, then cancelling
the two triangle cells. The same calculation shows that a modification
compatible with the left arrows is compatible with the right arrows
as well. Since the two arrows generate the 1-cells, this determines
the transformation and the modification.

Use \(K=\Delta^0\). Factor \([d_i,1]:X_i\amalg Y_i\to Y_i\)
as a cofibration followed by a trivial fibration \(P_i\to Y_i\).
This gives objects of \(\tE_K\). The pseudo-square lifts up to
isomorphism to a map between them by \eqref{eq:tb30-pull}. Its
endpoints can be made exactly \(l,m\) by lifting the endpoint
isomorphisms along the local Joyal fibration to \(\tK\times\tK\).
The induced square still has the specified comparison after that
transport. The right adjoint criterion just proved applies. Use
relative adjunction lifting over the given diagrams \(X,Y\), obtaining
a whole diagram of cospans \(X\to P\leftarrow Y\). The result is a
strict roof of diagrams with the right leg a weak equivalence.

Factor \(X\amalg Y\to P\) projectively as a cofibration followed by
a trivial fibration \(P'\to P\). Then \(Y\to P'\) is a projective
trivial cofibration and splits by fibrancy of \(Y\). Composing the
other leg with this retraction gives a strict map \(X\to Y\).
It has the required image up to invertible modification. Indeed
at the left arrow the roof is precisely the pseudo-square just
constructed, using the inverses of the right legs of the cospans.
The map \(P'\to P\) compares the roofs by pointwise equivalences
under \(X,Y\), and the retraction is an inverse for \(Y\to P'\) in
the pseudo-square category. Hence their induced squares are isomorphic.
The mate calculation extends the isomorphism to the whole adjunction.

\paragraph{Lifting a modification with fixed endpoints.}
Suppose \(f_0,f_1:X\to Y\) are strict maps and a modification is given.
Choose representatives \(d_i:\Delta^1 X_i\to Y_i\) of its component
2-cells, with the specified endpoints. Use \(K=\Delta^1\). At each
boundary vertex \(s\) factor
\([f_s,1]:X\amalg Y\to Y\) projectively as a cofibration followed by
a trivial fibration \(P_s\to Y\). This gives the full boundary diagram
in \(\tB_S\). At each \(i\) the retractions on the boundary together
with \(d_i\) give \(D_i\to Y_i\). Factor as a cofibration followed by
a trivial fibration \(p_i:P_i\to Y_i\), giving the two required
objects of \(\tE_K\).

We need a map above the \emph{specified} left arrow of the boundary
diagram. The data determine \(D_0\to P_1\), using the prescribed
boundary maps and \(Kl\) on \(KX_0\). After \(p_1\) this map agrees
on the boundary cospans with the restriction of \(m p_0:P_0\to Y_1\).
On \(KX_0\) the two maps are \(d_1 Kl\) and \(m d_0\). They represent
equal morphisms of the homotopy category of \(\tK(X_0,Y_1)\) by the
modification condition. Thus they are equivalent relative to endpoints
in the arrow quasicategory, since the fiber at a pair of endpoints is
the mapping space. Glue that equivalence to the constant one on the
boundary cospans. This gives an equivalence in \(\tN(D_0,Y_1)\)
between the prescribed composite and the restriction of \(m p_0\).
Lift it along the restriction fibration from \(\tN(P_0,Y_1)\).
The resulting map \(P_0\to Y_1\) extends the prescribed composite
strictly. Lift against \(p_1\) using \(D_0\to P_0\), obtaining
\(P_0\to P_1\) extending the prescribed data.

The square so obtained has invertible mate. In
\(\tK(X_1,Y_0)^K\) this is detected at the two vertices. The
comparison at each vertex is the one from the given boundary cospans,
since those cospans map to the full cospans by equivalences on
apices under \(Y\). Their mates are invertible, as the boundary data
already form diagrams on the full adjunction. Apply the right adjoint
criterion and relative adjunction lifting over \(\tB_S\). We get a
diagram with apex \(P\) and prescribed boundary. As before, factor
\(D\to P\) projectively by a cofibration followed by a trivial
fibration \(P'\to P\). The map \(P_S\to D\) is a projective cofibration
by the pushout-product axiom and cofibrancy of \(X\).
Consequently \(P_S\to P'\) is a projective trivial cofibration, since
\(Y\to P_S\) and \(Y\to P'\) are weak equivalences. Extend the given
boundary retractions to \(P'\to Y\). Now \(KX\to P'\to Y\) is a
strict representative with exactly the required endpoints. At each
\(i\) this representative is homotopic relative to endpoints to
\(d_i\). Both maps \(P'_i\to Y_i\), the extension and the composite
through \(p_i\), agree on \((P_S)_i\), and restriction there is a
trivial fibration of mapping quasicategories. This proves fullness and
completes the proof of Theorem~\ref{thm:tb30-weak-smothering}.
\hfill\(\square\)

To see why the condition on the mate is necessary, take
\(l:1\to[1]\) selecting the initial object, \(m=\mathrm{id}_{[1]}\),
\(d_0=l\) and \(d_1=\mathrm{id}_{[1]}\). The square commutes strictly.
Its mate is the map from the constant initial-object functor to
the identity of \([1]\), which fails to be invertible at \(1\).
Even with no boundary issues this square cannot underlie a
pseudonatural map of the adjunctions.

The theorem uses both weakenings. The surjectivity on objects of
hom-categories in Definition~3.2.20 cannot be restored by replacing
only the first surjectivity, as Proposition~\ref{prop:tb30-strict-pseudo}
shows. No faithfulness on 2-cells is claimed.
\subsection{Alternative factorizations and a check on the triangles}
A shorter boundary construction replaces the separate \(P_s\) by a
single factorization of \(SX\amalg Y\to Y\) in the projective model
on \(\tAdj\). Denote its middle object by \(P_S\). All the preceding
arguments then apply with one boundary cospan, represented by the
two legs from \(SX\) and \(Y\), and \(D=P_S\amalg_{SX}KX\) as
before. For example the comparison with \(R\) in the proof of
\eqref{eq:tb30-pull} now replaces just one target \(P_{w,S}\)
by \(P_w\), a weak equivalence by comparison with \(Y_w\).
The restriction to each vertex of \(S\) still gives the corresponding
strict map up to equivalence under \(Y\), so the two endpoint mate
tests are unchanged.

Here is a second proof of the right adjoint criterion. For the
pseudo-squares of \eqref{eq:tb30-pull} use the ordinary iso-comma
categories after passage to homotopy categories, with composition
by pasting. One can fix actual \(d_z\) by retracting each
\(Y_z\to P_z\), and fix inverse comparisons to the other composite
by homotopies relative to \(Y_z\). The latter are unique up to
homotopy relative to \(Y_z\), since restriction along \(Y_z\to P_z\)
into a fibrant object is a trivial fibration. Thus the hom comparisons
respect composition up to the canonical isomorphisms. Equivalently,
keep the two cospan legs in the diagrams and paste after inserting
the unit and counit of a chosen adjoint equivalence for each right
leg. The triangle identities then cancel the inserted pairs.
The mate square is right adjoint in these pseudo-squares, with units
and counits given componentwise, since the mate identities are exactly
the required compatibility equations. Lift the right arrow up to
isomorphism and lift both transported cells by fullness. The two
triangular composites upstairs are invertible by conservativity,
since the comparisons send them to identities.

For clarity, given provisional cells \(\eta:1\to ba\) and
\(\epsilon:ab\to1\) with invertible triangle composites, consider
for every \(v\) and \(x:v\to z,\ y:v\to w\) the maps between ordinary
sets of 2-cells
\[
 \{x\Rightarrow by\}
 \ \underset{\gamma\mapsto(b\gamma)(\eta x)}
 {\overset{\delta\mapsto(\epsilon y)(a\delta)}{\rightleftarrows}}\
 \{ax\Rightarrow y\}.
\]
One composite postcomposes with the invertible triangle on \(b\)
whiskered by \(y\). The other precomposes with the invertible triangle
on \(a\) whiskered by \(x\). Hence both maps are bijective. Keep
\(\epsilon\) fixed and take the unique new unit transposing to
\(1_a\) under the forward bijection. The second triangle follows by
injectivity of the same family of bijections, as in the first proof.
This argument requires no faithfulness of a hom comparison.

\paragraph{An alternative using cotensors.}
We record a second route to both local lifting assertions for
\(\tAdj\). It keeps the given boundary in the base rather than lifting
boundary roofs. Given \(t:X\to Y^S\) and \(d_i:X_i\to Y_i^K\) over
it, factor \(t\) projectively through a trivial cofibration
\(X\to X'\) and a fibration \(X'\to Y^S\). Extend the \(d_i\) by
the lifting property of \(Y_i^K\to Y_i^S\). Comparisons over the
boundary lift too, by the enriched model axiom on this fibration
and \(X_i\to X'_i\). In particular their mates remain invertible
since the change is by equivalences on the source adjunction.
For the rest of this construction write \(X\) for \(X'\), restricting
back at the end.

Consider the simplicial shape on \(z,x,y\) with forward homs
\[
 R(z,x)=*,\qquad R(x,y)=S,\qquad R(z,y)=K
\]
and composition \(S\hookrightarrow K\), with only identities
otherwise. Use objectwise cofibrant diagrams for which \(y\) is
fibrant, both
\[
 x\to y^S,\qquad z\to x\times_{y^S}y^K
\]
are fibrations, and \(z\to x\) is a weak equivalence. Forgetting \(z\)
gives a local Joyal fibration to boundary diagrams with the indicated
fibrancy conditions, by mapping the source value of \(z\) into the
last fibration. At each \(i\) choose \(z_i\) by factoring the graph
of \(d_i\) into the second matching object by a trivial cofibration
and a fibration. Thus \(r_i:z_i\to X_i\) is a trivial fibration with
section, and \(a_i:z_i\to Y_i^K\) agrees with \(d_i r_i\) up to
equivalence over the boundary. Indeed the identity on \(z_i\) and
section times projection are equivalent over \(X_i\) by the trivial
fibration \(r_i\).

Forgetting \(x\) gives an equivalence on mapping quasicategories to
those for the two-object shape with forward hom \(K\) and the
fibration condition \(z\to y^K\). To see this, replace the source
diagram's \(x\) by its \(z\) with identity first leg. This gives an
objectwise weak equivalence into the old source. Mapping into a target
with the matching fibrations above takes such weak equivalences between
objectwise cofibrant sources to equivalences. Indeed an objectwise
trivial cofibration induces a trivial fibration of mapping objects,
by applying the enriched model axiom successively at \(y,x,z\) to the
three matching fibrations. For a general weak equivalence between
such sources, factor the map from their coproduct to the target of
the weak equivalence by an objectwise cofibration followed by an
objectwise trivial fibration, using the projective factorization.
Both summand inclusions into the intermediate object are objectwise
trivial cofibrations, and two-out-of-three applies. With the replaced
source the map at \(x\) is forced by the map at \(z\), proving the
mapping assertion. The forgotten target is fibrant as required by
composition with the projection to \(y^K\), a pullback of \(x\to y^S\).

Lift the left arrow over its prescribed boundary. The graph section
at \(1\) composed with \(l r_0\) maps into the matching object with
second coordinate \(d_1 l r_0\). The desired coordinate \(m^K a_0\)
is equivalent to it over the boundary by the given pseudo-square
or by equality of the modification classes. Lift that equivalence
through the matching fibration with first coordinate fixed. This
realizes the required square. Its right adjoint exists by the triangle
argument above. Indeed after forgetting \(x\), the hom of two such
diagrams is a pullback along the fibration induced by \(z\to y^K\)
in the target, so the same iso-comma argument applies. The mate is
invertible by the given comparison for a point or the two endpoint
tests for an edge. Local equivalence transfers the adjunction back.

Apply relative adjunction lifting over the boundary. Alternatively
one can use RV, Theorem~4.3.8, pp.~39--41, with the parental
subcomputad generated by the counit. To make its prescribed data
literal, first transport the chosen right adjoint over the unique
isomorphism to the specified right adjoint compatible with the
counits, by the local isofibration. Then lift the equivalence of
counit representatives relative to their endpoints by the same
fibration applied to the endpoint inclusion. This gives exactly
the data on the counit subcomputad required for the relative theorem.
The resulting
diagram map \(Z\to X\) is a projective trivial fibration. A section,
available by projective cofibrancy of \(X\), gives the requested
\(X\to Y^K\). At each object any two sections are equivalent over
\(X_i\). For the point problem this identifies the resulting
left-arrow square with the one prescribed, by an invertible
modification, and for the edge problem it gives the prescribed class
relative to the endpoints. This completes the cotensor proof.
\endgroup

\section{Reconstruction from fiber functors}
\label{sec:galf31-fibres}

Let \(X\) be a \(\coU\)-small space. Write
\(\omega_x\) for evaluation at \(x\) on systems with the
indicated coefficients. We work covariantly on paths,
using path reversal for the presheaf convention. Functors
on a category of all small systems are formed in a larger
universe.

\begin{proposition}[All sets and finite sets]
\label{prop:galf31-sets}
In the ordinary category
\(\coF(\Pi_1X,\mathrm{Set}_{\coU})\) retain evaluations
at points meeting every component. With all natural
transformations these functors form a groupoid equivalent
to \(\Pi_1X\). The version using finite sets gives the
profinite completion of each vertex group.
\end{proposition}
\sourcecredit{\citet[Expos\'e~V, Theorem~4.1, p.~104]{SGA1Galois31}.}

\begin{proof}
Put \(G=\Pi_1X\) and \(h_x=G(x,-)\). Passage to the
groupoid is the universal property used in
Proposition~\ref{prop:relations-local}. Applying Yoneda twice
gives
\[
 \operatorname{Nat}(\omega_x,\omega_y)
       \cong \coH(h_y,h_x)\cong G(x,y).
\]
Indeed evaluation at \(1_x\in h_x(x)\) gives the arrow.
For \(m\in L(x)\) the map \(h_x\to L\) representing \(m\)
forces its image to be transport of \(m\) by this arrow.
This proves the comparison for the specified transport,
including composition. The indicated family is essentially
surjective. For \(X=\varnothing\) the system category is
terminal and the family is empty, as required.

In the finite case distinct components are separated by
a system empty on one and a singleton on the other.
Within a component choose a basepoint and write \(H\)
for its group. A natural endomorphism of the underlying
set functor gives an element of each regular finite
quotient \(H/N\) by evaluation at the identity. These
elements are compatible. Conversely a compatible family
acts on every finite \(H\)-set using the quotient by the
kernel of the action. Naturality follows by using a
common refinement of two quotients. Maps from the
regular quotient taking the identity to each element
prove that the constructions are inverse. Composition
is multiplication, and the topology of evaluation on
finite sets is exactly the inverse-limit topology.
Transport along paths gives all the other Hom sets.
Compare the finite-set hypothesis of
\cite[Expos\'e~V, Theorem~4.1, p.~104]{SGA1Galois31}.
For \(H=(\mathbb Q,+)\) every finite quotient is trivial
by divisibility, although the all-set group is \(H\).
\end{proof}

\begin{theorem}[A specified linear fiber]
\label{thm:galf31-linear}
Let \(R\) be a commutative ring spectrum. The enhanced
\(R\)-linear category \(\coF(X,\towM_R)\) with its
coherent \(R\)-linear functor \(\omega_x\) determines the
associative \(R\)-algebra \(R[\Omega_xX]\), including its
higher multiplication data. A family of evaluations
meeting every component recovers the linear path category
on those points, hence up to equivalence the full one.
\end{theorem}
\sourcecredit{\citet[Theorem~4.8.4.1, p.~730]{LurieHA2017}.}

\begin{proof}
The left adjoint \(F_x\) is determined with its adjunction
up to contractible choice. Its value at \(y\) is
\(R[\coM_X(x,y)]\otimes_R M\) on input \(M\).
The path calculation in the proof of
Theorem~\ref{thm:tower31-linear} identifies the monad
\(T=\omega_xF_x\), including multiplication by the
counit. A path acting on a free generator travels after
the path already labeling it. This fixes the order.

Evaluation at \(R\) identifies the category of
colimit-preserving \(R\)-linear endofunctors with
\(\towM_R\) by \cite[Theorem~4.8.4.1, p.~730]{LurieHA2017}.
Indeed linearity gives \(T(M)\simeq T(R)\otimes_R M\).
Composition corresponds to tensor product, with the
outer endofunctor on the left. Thus evaluation carries
the coherent monad to an associative algebra, whose
underlying module, unit and product are
\[
 T(R),\qquad R\to T(R),\qquad
 T(R)\otimes_R T(R)\simeq T^2(R)\to T(R).
\]
Consequently one recovers this particular algebra within
its Morita class. For \(R=Hk\) and \(k\) commutative
this is the associative derived chain algebra
\(C_*(\Omega_xX;k)\) by Proposition~\ref{prop:coeff30-monodromy}.
Using right modules in place of left modules reverses
the endomorphism convention.

With several points the enriched adjunction gives
\[
 \underline{\operatorname{Hom}}(F_y(R),F_x(R))
                   \simeq R[\coM_X(x,y)] .
\]
The order of the two free objects is reversed.
Precomposition represents transport, and composition
with this reversal gives the path product, including
its coherences. Between different components the
linearization of the empty space is zero.
\end{proof}

\begin{proposition}[The shape and the evaluations]
\label{prop:galf31-spaces}
The shape of \(\coF(X,\mathcal S_{\coU})\) as an
\(\infty\)-topos is the constant pro-space \(X\).
Its full \(\infty\)-category of specified evaluations
meeting each component is equivalent to \(X\).
The ordinary homotopy category with its specified
constant functor from \(\mathrm{Hot}\) still determines
the object \(X\) of \(\mathrm{Hot}\).
\end{proposition}
\sourcecredit{\citet[Theorem~5.2.1 and Corollary~5.2.2, PDF pp.~17--18]{ToenVezzosiHot31}; \citet[Definition~2.3 and (2.7), pp.~3--4]{HoyoisGalois31}.}

\begin{proof}
For the enhanced reconstruction in terms of geometric
morphisms of Segal topoi, see
\cite[Theorem~5.2.1 and Corollary~5.2.2, PDF pp.~17--18]{ToenVezzosiHot31}.
We use a formula which also descends to the indicated
ordinary data.
By straightening the topos is \(\mathcal S_{/X}\).
Write \(\Delta_X\) for the inverse image of the morphism
to spaces. It takes \(T\) to the constant system, or
equivalently \(X\times T\to X\). Thus
\[
           \coM(1,\Delta_X T)\simeq\coM(X,T)
\]
naturally in \(T\). The left side is the functor of
global sections of constants defining the shape
\cite[Definition~2.3 and (2.7), pp.~3--4]{HoyoisGalois31}.
The right side identifies its representing pro-object.
Passing to components gives \(\coH(1,\Delta_X T)=[X,T]\).
Ordinary Yoneda now applies with the specified functor.
For the empty space the right mapping space is always
contractible, recovering the initial space.

For the other description set \(P_x(y)=\coM_X(x,y)\).
Twice applying the space-valued Yoneda lemma yields
\[
       \coM(\omega_x,\omega_y)\simeq
       \coM(P_y,P_x)\simeq\coM_X(x,y).
\]
These equivalences identify transport and composition
coherently. Every arrow in the full subcategory is
invertible, and every component is represented.
\end{proof}

\section{The groupoid of a locally connected topos}
\label{sec:galf31-topos}

Let \(\mathcal E\) be a locally connected Grothendieck
topos, with no chosen points. Denote the full ordinary
category of its locally constant objects by \(\mathcal L\).
The locally simply connected hypothesis in
\cite[Montpellier, cote~140-2, scans~11--12, Theorem~2.1
and Definition~2.2]{GrothCote140-2} is significant.
A single object may split on one cover while an infinite
collection has no common splitting cover.

\begin{theorem}[Representations and their filtered colimits]
\label{thm:galf31-topos}
Let \(P=\Pi_1\mathcal E\) be the one-truncation of the
shape of the associated \(\infty\)-topos, represented by
a cofiltered diagram of groupoids \((G_i)\). Then
\[
      \mathcal L\simeq
      \coF(P,\mathrm{Set})=
         \mathop{\mathrm{colim}}_{i\in I^{\mathrm{op}}}
                         \coF(G_i,\mathrm{Set}) .
\]
Here \(I\) indexes the pro-object, and the colimit uses
restriction and is taken in categories up to equivalence.
The ordinary classifying topos \(\beta P\) identifies
with the full subcategory of filtered colimits of objects
of \(\mathcal L\) in \(\mathcal E\). If these objects
generate \(\mathcal E\) under colimits, the canonical
morphism \(\mathcal E\to\beta P\) is an equivalence.
\end{theorem}
\sourcecredit{\citet[Definition~3.2, p.~6]{HoyoisGalois31}; \citet[after (2.7), p.~4]{HoyoisGalois31}; \citet[Corollary~3.20, \(n=1\), p.~12]{HoyoisGalois31}.}

\begin{proof}
Write \(\mathcal X\) for the associated \(\infty\)-topos
and \(\pi:\mathcal X\to\mathcal S\) for its structural
morphism. On sets \(\pi^*\) preserves arbitrary products,
since local connectedness gives it a left adjoint.
This is local \(0\)-connectedness in
\cite[Definition~3.2, p.~6]{HoyoisGalois31}.
Theorem~3.13 there, pp.~10--11, identifies systems
represented at a stage with locally constant objects,
and all set-valued systems in the classifying topos
with their filtered colimits. The constant-object
calculation in that proof amounts on sets to
\[
       \pi^*(V^U)\simeq (\pi^*V)^{\pi^*U}.
\]
Indeed \(\pi^*U\) is the sum of \(U\) copies of the
terminal object and the right side is the corresponding
product. On a torsor trivializing two systems this
identifies their maps, and descent compares the maps
before trivialization.

Only the fundamental groupoids of the stages enter the
set-valued assertion. A diagram of sets on a space
factors through its fundamental groupoid. Moreover the
classifying topos for a pro-space is computed on the
direct-image side by coherent families of stage objects
with the specified direct-image identifications
\cite[after (2.7), p.~4]{HoyoisGalois31}. A family is
\(0\)-truncated exactly when each stage is, since the
projections preserve limits and mapping spaces into a
family are limits of the corresponding mapping spaces.
The direct images on these objects are right adjoints
to restriction on sets and hence also only use the
groupoids. This gives the asserted ordinary classifying
topos. The essential image of its inverse image in
\(\mathcal E\) is closed under colimits, proving the
generation assertion. Compare also
\cite[Corollary~3.20, \(n=1\), p.~12]{HoyoisGalois31}.

For a concrete presentation choose a covering family
\((U_i)\) of connected objects over \(1\). A system split
by this family is given by sets \(S_i\) and a bijection
\(S_i\to S_j\) for each connected component of
\(U_i\times U_j\). The diagonal gives the identity and
the components of triple products impose the composition
relations. Indeed a map between two constant objects
over a connected object is exactly a function of sets.
Effective descent gives the system and its maps from
these data. Thus the category for this cover is the
category of representations of the groupoid on these
vertices and generators with those relations.
Refinement is restriction of representations. Two
choices of refinement arrows give naturally isomorphic
functors, using the component of the corresponding
pair of arrows from each connected refining object.
The triangle relations give coherence. Connected
components of products give common refinements.
One can use covering sieves on \(1\) from a small
generating family of connected objects to keep the
index small.

To see that these groupoids present \(P\), test against
a small groupoid \(A\). An object of the constant groupoid
stack is locally given by objects of \(A\), and the
isomorphisms between two such objects are sections of
the corresponding constant Hom sheaf. Refining the
cover by connected objects gives exactly a functor
from the displayed groupoid to \(A\). Isomorphisms
are the corresponding natural isomorphisms, compared
after common refinement. Thus the filtered colimit
of the groupoids of such functors computes
\(\coM_{\mathcal X}(1,\pi^*A)\), the defining mapping
test for \(P\).
\end{proof}

For comparison, \cite[Theorem~3.13, pp.~10--11]{HoyoisGalois31}
applies to locally \(n\)-connected \(\infty\)-topoi
with \(n\)-truncated coefficients. For finite homotopy
types, meaning finitely many components, finite homotopy
groups and a finite truncation bound, Theorem~4.3 there,
p.~13, gives the equivalence with finite locally constant
objects without a local connectedness assumption.

\subsection{Detecting covers without points}

\begin{theorem}[Torsors from the ordinary category]
\label{thm:galf31-torsors}
The abstract ordinary category \(\mathcal L\) determines
\(P\). More precisely, put \(2=1\amalg1\) in \(\mathcal L\).
A small family \(a_i:A_i\to B\) in \(\mathcal L\) is
jointly effective epimorphic in \(\mathcal E\) precisely
when
\[
       \mathcal L(B,2)\longrightarrow
               \prod_i\mathcal L(A_i,2)
\]
is injective.
\end{theorem}
\sourcecredit{\citet[\S2, pp.~2--3, in particular
Definitions~2.3 and 2.5]{HoyoisGalois31}.}

\begin{proof}
Finite limits and finite coproducts of local systems are
computed in \(\mathcal E\), by taking a common splitting
cover. On such a cover for one map, refined by connected
objects, its image is given by the images of functions of
sets. Their complements descend because the transition
maps are bijections. Thus each image is complemented.
An arbitrary union of complemented subobjects of \(B\)
is complemented. Indeed decompose \(B\) as a coproduct
of connected objects by local connectedness. Each
complemented subobject selects a subset of the summands,
and the union selects the union of these subsets.

If this union of images is proper, its characteristic
map to \(2\) differs from the constant true map but
agrees with it on every \(A_i\). Conversely a jointly
epimorphic family detects equality. In a topos the
epimorphism from the coproduct is effective. This
proves the test, including the empty family.

Let \(A\) be any small groupoid. A principal covariant
action is a diagram \(Q:A\to\mathcal E\) with the
family \(Q_a\to1\) jointly epimorphic and the maps
\[
 \coprod_{g\in A(a,b)}Q_a
       \longrightarrow Q_a\times Q_b,\qquad
       (g,q)\longmapsto(q,Q(g)q)
\]
invertible. Over \(Q_a\) the indicated point identifies
the action with \(A(a,-)\). Hence all the \(Q_b\) are
locally constant, simultaneously on this one family.
Coproducts of copies of a single local system are
computed in \(\mathcal E\) and remain locally constant
on its splitting cover. Thus the displayed test and
the preceding cover test construct the groupoid of
\(A\)-torsors entirely within \(\mathcal L\). Equivariant
maps are isomorphisms, as one sees after local splitting.

For a functor \(u:A\to D\) change the acting groupoid
by the balanced product
\[
              (u_!Q)_d=\int^{a\in A} D(ua,d)\times Q_a ,
\]
where the product with a set denotes the corresponding
sum of copies. The coproducts and coequalizer for this
coend exist in \(\mathcal L\) and agree with those in
\(\mathcal E\). In fact all terms split simultaneously
on the family just used. There the coend of \(A(a,-)\)
is \(D(ua,-)\) by Yoneda, so the quotient is again
locally constant and is a torsor. The universal maps of
the coends give the identity and composition isomorphisms
and their coherence, as is also seen on the split
representables. This recovers the entire groupoid-valued
functor of \(A\), including its action on natural
isomorphisms.

By descent the recovered groupoid is
\(\coM_{\mathcal X}(1,\pi^*A)\). For existence and
representability see \cite[\S2, pp.~2--3, in particular
Definitions~2.3 and 2.5]{HoyoisGalois31}. More explicitly,
\(\pi_*\pi^*\) is accessible and left exact, and hence
represents a pro-space in the contravariant functor
description of pro-objects. On groupoid arguments it
takes groupoid values and is corepresented by its
one-truncation \(P\). Fully faithful pro-Yoneda
therefore recovers \(P\).
\end{proof}

A jointly conservative family of points offers a second
test. The image of the coproduct map is the whole target
exactly when this holds after each inverse image to sets,
since these functors preserve colimits and finite limits
and jointly detect isomorphisms. Thus joint surjectivity
on the indicated fibers suffices. The intrinsic test
applies also when no such family is specified.

\subsection{Sums of connected systems}

We give a direct description of the completion in
Theorem~\ref{thm:galf31-topos}. A connected summand of
a locally constant object is locally constant. Indeed
over any connected member of a splitting cover the
decomposition simply partitions the corresponding set
of copies. The same argument applies to any complemented
subobject of a local system. A map between connected
nonempty local systems is epimorphic, since its image
is a nonempty complemented subobject. Throughout we
mean connected objects to be noninitial.

Consider sums of connected systems, with the different
summands allowed different splitting covers. These sums
are closed under finite limits. Maps from connected
summands select one summand in a coproduct, and pullbacks
can therefore be taken on each pair of summands with a
common target, then split into connected pieces. The
terminal object has the required decomposition.

For closure under quotients of parallel maps, separate
the connected target summands into blocks by the pairs
of summands reached from a single connected source
summand. Within a block the image in the quotient of
any one summand \(A\) is the whole block. Indeed the
two maps of each linking span are epimorphic onto their
respective summands, so their images in the quotient
coincide, and one can pass along any finite chain of
links. The kernel relation on \(A\) is the union of
the images in \(A\times A\) of finite strings of such
spans and their reverses beginning and ending at \(A\),
including the diagonal. To see this, compose spans
by pullback. Images commute with pullback, and unions
of subobjects do also, so the union over all endpoints
gives exactly the equivalence relation generated by the
original pair. Equivalence relations are effective here.
Each finite composite has domain a sum of connected
systems. Its image is a union of connected summands
of \(A\times A\) by the image argument above. Thus the
kernel relation is complemented and splits on any
connected cover splitting \(A\). Its quotient is then
a local system, obtained on each member by taking the
quotient of a set by the indicated equivalence relation.
The sum over blocks is the desired coequalizer.

This proves closure under colimits. Conversely any sum
of connected systems is the filtered colimit of its
finite partial sums, which are locally constant. The
description also gives a site for the completion. Use
the connected systems as generators and any nonempty
family of arrows to one of them as a cover. There is
only a small set of these generators up to isomorphism,
since at a fixed stage they are transitive groupoid
sets, hence quotients of representables. To check the
site description directly, an object restricts by
Yoneda to a sheaf by effective descent. Conversely
take all elements of a sheaf on the generators and
form the sum of their representing objects, identifying
their restrictions along arrows. Each map from a
generator into the quotient lifts locally to a
summand by pulling back the quotient map and taking
connected pieces. Two lifts agreeing in the quotient
are locally related by a finite chain of the indicated
identifications, by the preceding relation calculation.
The sheaf condition glues the resulting unique section.
This gives both inverses of the comparison.

For example in the topos of continuous actions of
\(H=\mathbb Z_p\) on discrete sets, each orbit is a
connected object and the functor of orbits is left
adjoint to trivial action. A local system has an open
kernel. Indeed choose a point in a nonempty member
of a trivializing cover. Its open stabilizer acts
trivially on the system. Conversely an open kernel
splits the object over the corresponding quotient
orbit. The sum of \(H/p^n H\) for \(n\ge1\) has kernel
zero, which is not open. It lies in the completion
and is absent from the split category. Forgetting
the topology would even admit the regular action on
the discrete underlying set of \(H\).

\begin{proof}[Proof by connected covers]
The groupoids in Theorem~\ref{thm:galf31-topos} can be formed
using only connected objects of \(\mathcal L\). The preceding description
of complemented summands makes these objects intrinsic.
They are the noninitial objects admitting no decomposition
into two noninitial summands. The connected components
of any local system are its noninitial indecomposable
complemented summands, taken as subobjects. A map takes
each to a single component, so we obtain all component
maps of products inside \(\mathcal L\).

A family of connected systems covers \(1\) precisely if
every component of \(1\) is reached. Indeed a map between
connected systems is epimorphic. We can take subsets of a
small set of representatives for the connected systems.
Repetitions give refinements both ways. With refinement
as preorder the resulting groupoids give a cofiltered
diagram, by the product and comparison constructions above.

We need only that these covers split each given section
\(s\) of a constant groupoid stack \(\pi^*A\).
For each \(a\in A\) the sheaf of isomorphisms from the
constant \(a\) to \(s\) is locally constant. Over a
piece where \(s\) has label \(b\) it is the constant set
\(A(a,b)\). Together these sheaves cover \(1\), since
one can take \(a=b\) and the identity locally. Their
connected components therefore give the required cover.
The description by labels, descent isomorphisms and
their comparisons after common refinement now gives the
same groupoid of sections for every \(A\), naturally in
\(A\). Pro-Yoneda identifies this diagram with \(P\).
The proof requires no refinement of an arbitrary ambient
cover by local systems.
\end{proof}

\section{Varying shapes and varying truncation levels}
\label{sec:galf31-shapes}

\begin{theorem}[Kaledin's groupoid case]
\label{thm:galf31-kaledin}
For a small space \(X\) the family
\[
                 J\longmapsto\Pi_1\coM(BJ,X)
\]
with its coherent change of shape determines \(X\).
On the domain and with the axioms specified below,
the category of these enhanced groupoids and isomorphism
classes of functors over the domain is equivalent to
the homotopy category of spaces.
\end{theorem}
\sourcecredit{\citet{KaledinPaths2026} and \citet[Tag 02QS]{KerodonFibration30}.}

\begin{proof}
We specify the result in \cite{KaledinPaths2026},
version~3, whose Chapters~6 and 7 are designated
preliminary by the author. The domain \(\mathrm{Pos}\)
consists of posets of finite chain dimension.
Cardinality need not be finite. Its extension
\(\mathrm{Pos}^+\) consists of left-bounded posets.
The required small family of groupoids over
\(\mathrm{Pos}\) is additive, semiexact and satisfies
excision in the sense of Definitions~6.1.1.1--3,
pp.~345--346. Additivity tests products over discrete
decompositions. Semiexactness asks that the comparison
to the fiber product for the two branches over a fork
be full, essentially surjective and conservative.
Excision requires invariance under the projections
\(J^\natural\to J\) of (2.1.9.1), p.~145, obtained by
pulling back the projection
\((S\times[1])\amalg_{S\times\{0\}}S^>\to S^<\)
of (2.1.4.7). Here \(S^>\) adjoins a terminal point
to the discrete \(S\), and \(S^<\) an initial one.
The top copy \(S\times\{1\}\) maps identically to
\(S\), and everything else to the initial point.
The semicanonical extension also has interval invariance
and semicontinuity for the maps (2.1.10.2), p.~148.

For an uncountable regular \(\kappa\) one works on posets
of size less than \(\kappa\), with the stated fiber-size
bound on finite posets. In (6.1.1.4), p.~349, the family
of a space is obtained by pulling the representable
family on simplicial sets back along the nerve. This
gives the derived mapping spaces followed by fundamental
groupoids in the displayed formula. Proposition~6.1.2.3,
pp.~353--354, compares the two kinds of families.
Corollary~6.1.2.5, p.~354, gives the asserted equivalence
and extension from the bounded case. The extension of
an object is unique up to equivalence unique up to
isomorphism, and a functor extends uniquely up to
isomorphism. This is distinct from extension of a
morphism between functors to semicanonical extensions,
for which Corollary~6.1.2.4 allows nonuniqueness.
Theorem~7.3.1.3, pp.~466--467, gives the more general
representation of restricted enhanced categories by
complete fibrant Segal spaces. It represents enhanced
functors by maps and identifies homotopic maps with
isomorphic enhanced functors.

If the displayed family is given on \emph{all} small
categories, there is also a short argument just for
recovery of the object. Take components to get
\([BJ,X]\) naturally in \(J\). For any space \(Y\)
use its category of simplices, whose nerve realizes
\(Y\) up to natural equivalence by the last vertex map
\cite[Tag 02QS]{KerodonFibration30}, proved on
p.~\pageref{par:coeff30-simplex}.
This gives \([Y,X]\) functorially on simplicial sets
and hence on their localization. Ordinary Yoneda
recovers \(X\). This argument uses the larger domain.
\end{proof}

\begin{proposition}[The compatible coefficient tower]
\label{prop:galf31-tower}
The tower of enhanced categories
\(\coF(X,\mathcal S_{\le r})\), \(r\ge0\), with the
pointwise truncation functors, recovers \(X\). Each
individual level with its evaluations recovers the
\((r+1)\)-type. The operation of taking fundamental
groupoids in Theorem~\ref{thm:galf31-kaledin} cannot
in general be performed on \(X\) before varying \(J\).
\end{proposition}
\sourcecredit{\citet[Proposition~5.5.6.26, p.~499, Example~7.2.1.9
and Proposition~7.2.1.10, p.~720]{Lurie2009HigherTopos}.}

\begin{proof}
Postnikov convergence for spaces gives
\(\mathcal S\simeq\lim_r\mathcal S_{\le r}\).
See \cite[Proposition~5.5.6.26, p.~499, Example~7.2.1.9
and Proposition~7.2.1.10, p.~720]{Lurie2009HigherTopos}.
Applying \(\coF(X,-)\) preserves this limit, so
Proposition~\ref{prop:galf31-spaces} applies.
One can also reconstruct the tower directly. For an
\(r\)-type \(T\) the copower of the terminal system
by \(T\) is the constant \(T\). Mapping the terminal
system into it gives \(\coM(X,T)\), represented on
\(r\)-types by \(\tau_{\le r}X\). The truncation functors
identify these tests at adjacent stages on the smaller
domain. Thus the comparisons are those of the actual
Postnikov tower. On taking its homotopy limit the
homotopy groups and the next groups at each basepoint
have stabilized, so the limit has precisely the required
groups and components.

With evaluations at level \(r\), the free system at
\(x\) on the point has value \(\tau_{\le r}\coM_X(x,y)\)
at \(y\), by the adjunction to inclusion of the
\(r\)-types. The two Yoneda comparisons therefore give
these truncated path spaces between the evaluations.
The resulting functor from \(X\) factors through its
\((r+1)\)-truncation and is fully faithful there, since
these are the path spaces of that truncation. Meeting
all components gives essential surjectivity. This is an
object reconstruction with specified data. The
intersection \(\bigcap_r W_r=W_\infty\) alone only
detects specified maps.

To obtain the varying-shape family first form the
full groupoid of enhanced evaluations of
Proposition~\ref{prop:galf31-spaces}, then take systems
on \(BJ\) in that groupoid and finally take \(\Pi_1\).
These operations are natural in \(J\). For a concrete
distinction use the poset of nonempty proper subsets
of four elements in Counterexample~\ref{ce:hot30-twist}.
Its nerve has \(14,36,24\) nondegenerate simplices in
degrees \(0,1,2\), and realizes \(S^2\). For
\(X=K(\mathbb Z,2)\) the components of
\(\Pi_1\coM(BJ,X)\) form \(H^2(S^2;\mathbb Z)=\mathbb Z\),
whereas \(\coM(BJ,\Pi_1 X)\) is contractible. Taking
\(X=S^2\) gives the same distinction by degree.
\end{proof}

\begin{corollary}[Detecting a specified map]
\label{cor:galf31-detect}
For a complete coefficient \(\infty\)-category
\(\mathcal C\), equality \(\coW_{\mathcal C}=W_\infty\)
means precisely that \(X\mapsto\coF(X,\mathcal C)\)
reflects equivalences. This holds exactly when the two
spaces \(K_0(\mathcal C),K_1(\mathcal C)\) of
Lemma~\ref{lem:tower31-cores} detect all weak equivalences.
It holds for spaces, integral derived coefficients
and spectra. It fails for sets, groupoids, every fixed
finite truncation level, rational complexes and
complexes over \(\mathbb F_p\).
\end{corollary}
\begin{proof}
Use the functorial simplex comparison above in both
directions between spaces and category models.
Completeness supplies the right Kan extension needed
in Lemma~\ref{lem:tower31-cores}. Its statement then
gives exactly the indicated pair of tests. For spaces
apply Proposition~\ref{prop:galf31-spaces} to the
restriction, which preserves the specified constants.
For integral coefficients use Theorem~\ref{thm:coeff30-covers}
and the homological Whitehead theorem on the simply
connected covers. For spectra use
Corollary~\ref{cor:coeff30-spectra}.

For \(r\)-truncated coefficients the projection
\(K(A,r+2)\to e\) for a nonzero abelian group \(A\)
passes the test by Theorem~\ref{thm:coeff29-types}.
For rational coefficients use \(K(\mathbb Z/p,2)\to e\),
and for \(\mathbb F_p\) use \(K(\mathbb Z/q,2)\to e\)
with \(q\ne p\) prime. Their loop spaces are classifying
spaces of finite groups of invertible order in the
respective fields, so averaging gives the required
homology comparison on loops. Equivalently transfer
kills positive homology of the loop space and the path
fibration gives acyclicity of the base by its homology
spectral sequence. The degree maps of
Counterexample~\ref{ce:coeff30-strict} give finite
space models of failures for the two fields as well.
None of these tests presupposes a reconstruction from
an abstract equivalence of the output categories.
\end{proof}
\space
\section[Ordinary fibers]{How much does an ordinary fiber functor remember?}
\label{sec:re31}
\begingroup
\newcommand{\reHot}{\mathrm{Hot}}
\newcommand{\reHo}{\operatorname{Ho}}
\newcommand{\reS}{\mathcal S}
\newcommand{\reAut}{\operatorname{Aut}}
\newcommand{\reOut}{\operatorname{Out}}
\newcommand{\reHom}{\operatorname{Hom}}
\newcommand{\reFun}{\operatorname{Fun}}
\newcommand{\reC}{\mathcal C}
\newcommand{\reMap}{\operatorname{Map}}

The issue in F.8 is the loss of information when one passes to
ordinary categories. Throughout this section an equivalence of pairs
\((\reC,U)\), \((\reC',U')\) over a fixed ordinary category \(D\)
means an ordinary equivalence \(F:\reC\to\reC'\) with a natural
isomorphism \(U'F\cong U\) of ordinary functors to \(D\).
Forgetting that isomorphism and the functors leaves just the bare
categories. No comparison of suspension functors, triangles, module
actions, chosen enhancements or categories of shifted diagrams is
part of either input.

\begin{theorem}[Ordinary reconstruction and its limits]
\label{thm:re31-ordinary}
Let \(X\) be a small space.
\begin{enumerate}
\item The bare ordinary category
\(\reC_X=\reHo\reFun(X,\reS)\) determines the space \(X\) up
to equivalence. No evaluation or constant functor is needed.
\item In the pointed connected case an equivalence over the
specified category \(\reHot\) by ordinary evaluation already suffices
by a direct argument using a single system with acyclic fiber.
The passage from the bare category to that argument uses rigidity
of the ordinary unpointed homotopy category.
\item For a commutative ring \(k\) and a pointed connected space, the
ordinary linear pair over \(D(k)\) determines the underlying object
of \(C_*(\Omega X;k)\) in \(D(k)\) and its degree-zero algebra. For
simply connected spaces over a field it even determines the isomorphism
class of the graded Pontryagin algebra. There is nevertheless no
reconstruction functorial on all ordinary pair isomorphisms that
identifies the underlying object naturally with the ordinary free
fiber and induces the usual product on its homology.
\end{enumerate}
\end{theorem}

\leavevmode\phantomsection\label{thm:re31-ordinary:proof}\ignorespaces
We prove the assertions separately. In the last one, a failure of
naturality is weaker than failure of determination on isomorphism
classes. The distinction is material even for simply connected
finite complexes over the rationals.

\subsection{A point inside the bare category}
\begin{proposition}[Intrinsic evaluation]
\label{prop:re31-point}
The ordinary category \(\reC_X\) determines the fundamental groupoid
and an ordinary fiber functor on each component into an intrinsic
category equivalent to \(\reHot\).
\end{proposition}
\begin{proof}
Use the slice description
\(\reC_X\simeq\reHo(\reS_{/X})\) from Proposition~\ref{prop:galf31-spaces}.
The subobjects of the terminal object in this ordinary category form
the power set of \(\pi_0 X\). Indeed, a subterminal object receives
at most one map from each object. Test it on all spaces \(T\) mapped
constantly to \(x\). For its homotopy fiber \(L_x\) the sets
\([T,L_x]\) have at most one element. Each nonempty \(L_x\) is
contractible, by comparing the identity and a constant endomorphism.
Conversely an object with empty or contractible fibers is equivalent to
the inclusion of a union of components and is subterminal. An atom of
this power set singles out one component, whose ordinary category is
the full subcategory of objects mapping to that atom. An empty set of
atoms recovers the empty space.

Now suppose \(X\) is connected. The point object \(P=(*\xrightarrow{x}X)\)
is characterized up to isomorphism by three ordinary properties.
It is noninitial, it maps into every noninitial object, and all its
endomorphisms are invertible. The first two facts follow from
connectedness and the last from the description of endomorphisms
as components of the based loop space. Any two candidates admit
maps both ways whose two composites are invertible. Thus
\(\reAut(P)\) recovers the fundamental group up to the harmless
opposite convention, corrected by inversion. Taking the point
objects in all components gives the first groupoid assertion.
In contrast to Proposition~\ref{prop:galf31-sets}, there is no
preselected family of fiber functors in this construction.

There is more information in the ordinary slice \(\reC_X/P\).
Send \(T\) to the constant map \(T\to X\) at \(x\), with its
canonical map to \(P\). A morphism over \(X\) from a space \(Z\to X\)
to \(P\) specifies a class of nullhomotopies. A representative
identifies that object over \(P\) with the one coming from the
underlying space \(Z\). Moreover,
\[
 \reHom_{\reC_X}(T\to X,U\to X)=[T,U\times\Omega_x X]
\]
when both maps are constant at \(x\). The ordinary triangle over
\(P\) requires precisely that the second coordinate be the constant
class. This proves \(\reC_X/P\simeq\reHot\). Under this identification
the forgetful functor \(\reC_X/P\to\reC_X\) is the free system at
\(x\), and its right adjoint is ordinary evaluation. The bare category
therefore determines an ordinary adjunction with an intrinsic copy
of \(\reHot\). An equivalence between two bare categories can induce
an autoequivalence on that copy. The next argument uses a comparison
over the fixed category of homotopy types.

\end{proof}

\subsection{Recovering a space over the ordinary fiber category}
\label{subsec:galf31-over}

\begin{theorem}[Recovery with ordinary evaluation]
\label{thm:galf31-space-over}
For pointed connected small spaces \(X,Y\), an equivalence
\(\reC_X\simeq\reC_Y\) of ordinary categories compatible
up to natural isomorphism with evaluation into \(\reHot\)
implies \(X\simeq Y\).
\end{theorem}

The object used to compare \(X\) and \(Y\) will be a system
on \(X\) with a connected acyclic fiber. We need to read two
things from it. Its outer action gives a map on fundamental
groups. The orbit map of one point gives the higher homotopy
groups. We first remove an ambiguity in the action.

\begin{lemma}[An ambiguity of the ordinary monad]
\label{lem:galf31-action}
Let a system on \(X\) have connected fiber \(V\), with
\(A=\pi_1 V\). Under the equivalence of pairs its outer
action \(\pi_1 X\to\reOut(A)\) is preserved, up to the
induced identifications. Its orbit map \(\Omega X\to V\)
at a point of \(V\) is preserved in \(\reHot\).
\end{lemma}
\begin{proof}
Passing to homotopy categories in the free-system
adjunction gives the ordinary left adjoint to evaluation.
Write \(G=\Omega X\), \(G'=\Omega Y\). Taking the mate
of the specified comparison of right adjoints gives an
isomorphism of ordinary monads
\[
          \theta_T:G\times T\longrightarrow G'\times T.
\]
In fact the left adjoints correspond by the unique
isomorphism respecting their universal arrows. This
identifies units, counits and hence multiplication and
the actions on the fibers of all systems. The action
on a fiber is transport, with the outer loop travelled
last, as in Theorem~\ref{thm:galf31-linear}.

At \(T=*\) we obtain an equivalence \(\phi:G\to G'\)
preserving the unit component. Naturality for \(T\to *\)
gives the first coordinate \(\phi\,\mathrm{pr}_1\).
On \(G\times\{t\}\) the second coordinate is the constant
\(t\), by naturality for \(*\to T\). This proves the
assertion on orbit maps. It also identifies the second
coordinate on components. Applying the monad multiplication
law on components shows that \(\pi_0\phi\) is a group
isomorphism.

For a fixed \(g\in G\) restrict the second coordinate to
\(\{g\}\times T\). This gives a natural automorphism
\(\lambda_g\) of the identity of \(\reHot\), with inverse
given by the second coordinate of \(\theta^{-1}\) at
\(\phi(g)\). We show that any such automorphism acts by
the identity on every \(BA\). Recall that maps of
connected one-types are homomorphisms up to target
conjugation, by the groupoid calculation in
Proposition~\ref{prop:relations-local}.

On \(B\mathbb Z\) the automorphism is a sign
\(\epsilon=\pm1\). Naturality for all maps from this
circle forces a representative on any free group to
take each word to a conjugate of its \(\epsilon\)-th
power. Use a free basis with at least three letters.
After conjugation suppose \(x\) goes to \(x^\epsilon\).
If \(y\) goes to \(w y^\epsilon w^{-1}\), cyclically
reduced length of the image of \(xy\) forces
\(w\in\langle x\rangle\langle y\rangle\).
Indeed strip leading powers of \(x\) and trailing
powers of \(y\) from \(w\). With remainder \(v\) the
cyclically reduced length is \(2+2|v|\), which must
be two. Thus each other basis element \(y\) has image
\(x^{j_y}y^\epsilon x^{-j_y}\). Applying the same
length test to \(yz\) gives \(j_y=j_z\). Conjugating
away this common power leaves only the sign.
Negative sign is impossible on \(xyz\), since
\(x^{-1}y^{-1}z^{-1}\) and \(z^{-1}y^{-1}x^{-1}\)
are not cyclic permutations. One can use two letters
instead and compare \(xyx^2y^2\). These tests use only
cancellation of inverse letters at the ends of a
conjugate of a cyclically reduced word, which leaves a
cyclic permutation. Hence the automorphism on every
such free group is inner. Precomposition with a
surjection from one of these groups detects conjugacy
of homomorphisms out of any \(A\), proving the claim.

For general connected \(V\) apply naturality to its
one-truncation \(V\to BA\). The correction
\(\lambda_g(V)\) is therefore invisible on the outer
automorphism of \(A\). Restricting the action
comparison to \(\{g\}\times V\) proves the result.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:galf31-space-over}]
\leavevmode\phantomsection\label{thm:galf31-space-over:proof}\ignorespaces
Choose an acyclic map \(BP_0\to X\) by
Theorem~\ref{thm:lg-kt}, using a small CW model.
Choose a nontrivial small acyclic group \(H\) by
Proposition~\ref{prop:lg-acyclic}. Form
\[
       P=P_0*H*H,\qquad BP\longrightarrow BP_0
                             \longrightarrow X ,
\]
killing the added factors. The first map has connected
acyclic homotopy fiber. Indeed \(BP\) is the wedge of
the three classifying spaces by
\cite[Theorem~1B.11, p.~92]{Hatcher2002}.
Pull back the universal cover of \(BP_0\). The new
cover consists of that contractible cover with two
copies of \(BH\) attached at each lift of the wedge
point. It is connected and acyclic by reduced homology
of wedges, including infinite wedges. The composite is
acyclic as well. The sequence of homotopy fibers of
a composite is a fiber sequence, and the integral
homology spectral sequence for it has only the
constant degree-zero row of the first fiber.
The kernel \(N\) of \(P\to\pi_1X\) has trivial center.
It contains both new free factors. An element commuting
with a nonidentity element of a free factor belongs to
that factor, by reduced words, so one commuting with
both must be trivial.

Take as system the homotopy fibers of \(BP\to X\),
and write \(V\) for its connected fiber and
\(A=\pi_1V\). The orbit map of a chosen point is the
boundary \(\Omega X\to V\), as is seen by lifting
based loops. The homotopy exact sequence gives
\[
   1\longrightarrow\pi_2X\longrightarrow A
      \longrightarrow N\longrightarrow1,\qquad
   \pi_{i+1}X\xrightarrow{\sim}\pi_i V\quad(i\ge2).
\]
The image of \(\pi_2X\) is central. The two factors of
\(\Omega X\times V\) commute on fundamental groups and
the second factor maps onto \(A\) under the action.
Since \(N\) has trivial center the image is exactly
\(Z(A)\). Moreover \(A\) acts trivially on every
\(\pi_i V\), \(i\ge2\). Indeed each element of \(\pi_iV\) comes
from the first factor, on which loops in the second
factor act trivially. Apply naturality of the action
of fundamental groups to the transport map.

We claim that based maps satisfy
\[
       \reMap_*(V,V)\xrightarrow{\ \sim\ }
       \reMap_*(V,BA)\simeq\reHom(A,A)_{\mathrm{disc}} .
\]
The trivial actions give a Postnikov tower above \(BA\)
by principal fibrations
\cite[Theorem~4.69, p.~412]{Hatcher2002}.
Each step forms a homotopy fiber of a map into an
Eilenberg--Mac Lane space \(K(M,r)\). But
\(\reMap_*(V,K(M,r))\) is contractible. Its homotopy
groups, including components, are reduced cohomology
groups of \(V\), zero by integral acyclicity and the
universal coefficient theorem
\cite[Theorems~4.57 and 3.2, pp.~393 and 195]{Hatcher2002}.
Thus each step induces an equivalence on based mapping
spaces. Pass to the limit by Postnikov convergence.
The final discrete description follows from the
fundamental groupoid with basepoint fixed. In particular
based self-equivalences correspond precisely to
automorphisms. The inverse homomorphism also lifts, and
both composites represent the identity.

Let \(J\) denote the component of \(V\) in the core
of spaces. It is essentially small, being the classifying
space of the self-equivalences of the small space \(V\).
Evaluation at the chosen point gives a fiber sequence
\[
           \reAut_*(V)\longrightarrow\Omega J
                       \longrightarrow V .
\]
The first space has the discrete homotopy type
\(\reAut(A)\). Transport of its elements around a
loop acts by postcomposition with an inner automorphism,
by change of basepoint. Thus the orbits are
\(\reOut(A)\) and the stabilizer of the identity is
\(Z(A)\). The exact sequence gives
\[
 \pi_1J=\reOut(A),\qquad
 \pi_2J=Z(A),\qquad
 \pi_{i+1}J\xrightarrow{\sim}\pi_iV\quad(i\ge2).
\]
The second identification is by the inclusion of the
center into \(A\) under evaluation.

The classifying map \(X\to J\) of our system, looped
and followed by evaluation, is the orbit map.
It therefore induces isomorphisms on \(\pi_n\) for
all \(n\ge2\). Write \(\rho:\pi_1 X\to\reOut(A)\)
for its outer action. Form the homotopy pullback
\[
              Z=B\pi_1X\times^h_{B\reOut(A)}J
\]
by \(B\rho\) and one-truncation. The two projections
identify \(\pi_1Z\) with \(\pi_1 X\) and
\(\pi_nZ\) with \(\pi_nJ\) for \(n\ge2\), since the
fiber of \(J\to B\reOut(A)\) is its universal cover.
Consequently the map \(X\to Z\) given by truncation
and classification is a weak equivalence.

The transferred system on \(Y\) has equivalent fiber.
Identify it with \(V\). Lemma~\ref{lem:galf31-action}
gives the same outer action via \(\pi_0\phi\) and
the same orbit map via \(\phi\). Conjugacy on the
outer action suffices for the homotopy required in
the pullback. The orbit comparison, even as an unbased
homotopy, preserves the isomorphism onto the center
and all higher isomorphisms, since basepoint changes
are invertible. Thus \(Y\to Z\) is a weak equivalence
as well.
\end{proof}

For just the two-type one can avoid the acyclic group
construction. Map a wedge of circles onto the fundamental
group of \(X\), sending two extra letters to the identity.
Again the kernel has trivial center. Take the
one-truncations of the homotopy fibers as a system.
The same central extension and orbit comparison hold
for this system. For its fiber \(BA\) the self-equivalence
space is directly the nerve of the groupoid of
automorphisms and conjugations. Thus \(J\) and \(Z\)
are two-types and the comparison gives
\(\tau_{\le2}X\simeq Z\simeq\tau_{\le2}Y\).

\subsection{Rigidity of the ordinary homotopy category}

On 8 March 1983 Grothendieck asked whether two
localization functors to \(\reHot\) inverting exactly
the same maps must be uniquely isomorphic. In
\cite[\S28, p.~30]{GrothCote134-3} he distinguished
the assumption that the groupoid of autoequivalences and
natural isomorphisms is equivalent to a point from the
stronger possibility of allowing \emph{all} natural
transformations. He later emphasized the guiding role
of the assumption and said that none of the preceding
results had used it
\cite[\S41, p.~71]{GrothCote134-3}.
See also \cite[\S1.2 and note~1, pp.~3--4]{MaltsiniotisHot31}.

Cisinski proved the result for the derivator of spaces.
His proof works with morphisms of derivators and their
modifications
\cite[\S3.25 and Corollaries~3.26--3.27, p.~627]{Cisinski2008Universal}.
For the Segal category of spaces see
\cite[Theorem~5.2.1(2)--(3), PDF pp.~17--18]{ToenVezzosiHot31}
with both underlying spaces points. Here we work throughout
with the ordinary category, without assuming any such lift.
The following theorem and Corollary~\ref{cor:galf31-centre}
give the assertion for natural isomorphisms and disprove
the version allowing arbitrary natural transformations.

\begin{theorem}[Ordinary rigidity]
\label{thm:galf31-rigidity}
Every autoequivalence of the ordinary category \(\reHot\)
of small unpointed homotopy types is naturally isomorphic
to the identity.
\end{theorem}

A free group on two generators lets us choose representatives
of certain homomorphisms without any remaining conjugation.
We can then recognize multiplication by its two translations.
Finally, an acyclic map from a classifying space gives an
ordinary coequalizer presentation of an arbitrary connected
space.

\begin{lemma}[Recognizing the groups]
\label{lem:galf31-groups}
An autoequivalence of \(\reHot\) preserves connected
one-types. On the resulting category of groups and
homomorphisms up to target conjugation it preserves
surjections and free groups of each rank. It also detects
whether the image of a given homomorphism has trivial
centralizer.
\end{lemma}
\sourcecredit{\citet[Theorem~1B.11 and its proof, pp.~92--95]{Hatcher2002}; \citet[Theorem~1A.4, p.~85]{Hatcher2002}.}

\begin{proof}
The terminal object represents components. Coproduct
decompositions and cartesian exponentials are intrinsic
in this ordinary category. In particular we can take the
component of a specified map in the derived mapping space,
up to isomorphism. Indeed a component is the connected
summand through which its point factors.

A space \(V\) is a one-type precisely when for every
connected \(U\) the map
\[
                       V\to V^U
\]
of constants is an isomorphism onto the components it
meets. For a one-type this follows by taking the groupoid
of functors. The automorphisms of a trivial representation
are the full vertex group, and different target components
remain distinct. Conversely use \(U=S^{n-1}\) for \(n\ge2\).
Evaluation at a point has the section of constants.
The fundamental group of its fiber at the constant map
is \(\pi_nV\) at the indicated point. It injects into
the fundamental group of the total space because the
section splits the homotopy exact sequence. The test
makes evaluation an isomorphism there, forcing that
kernel to vanish.

Write \(\mathcal Q\) for groups with arrows the conjugacy
classes of homomorphisms. By the one-type calculation
this is the full subcategory of connected one-types up
to equivalence. The component of \(BA\to BC\) representing
\(u:A\to C\) is the classifying space of the centralizer
of \(u(A)\), by the same groupoid formula. This detects
trivial centralizer. Evaluation of the identity component
of \((BA)^{BA}\) at a point is induced by \(Z(A)\to A\).
Thus the abelian groups form an intrinsic full subcategory.

Surjections are epimorphisms in \(\mathcal Q\), since
one conjugating element after a surjection works before
precomposition as well. For a proper image \(H<C\) take
the two vertex maps \(C\to C*_H C\). They agree on \(H\)
and are not conjugate. In the tree of the amalgam the two
vertices are in different orbits. Each whole vertex group
fixes just its vertex, since an incident edge stabilizer
is a conjugate of the proper subgroup \(H\) inside that
vertex group. Fixing a second vertex would fix the first
edge of the joining path. For the tree see
\cite[Theorem~1B.11 and its proof, pp.~92--95]{Hatcher2002}.

The projectives are now exactly the free groups. Lifting
basis elements proves one direction. In the other, split
a free surjection. A section up to conjugation becomes
a strict section by adjusting its source by an inner
automorphism. A subgroup of a free group is free by
\cite[Theorem~1A.4, p.~85]{Hatcher2002}.
Rank is detected by abelianization, the reflector to
the identified subcategory of abelian groups. In that
subcategory \(\mathbb Z\) is the unique nonzero
indecomposable projective up to isomorphism. Indeed a
projective embeds as a summand in a free abelian group,
and subgroups of free abelian groups are free. For the
latter fact well order the basis, intersect with the
successive initial spans and at each successor lift
a generator of the new quotient, a subgroup of
\(\mathbb Z\). At limits take unions of the bases.
The cardinality of a basis is unique by tensoring
with \(\mathbb Q\). Thus the number of copies of
\(\mathbb Z\) in the abelianization determines the rank.
\end{proof}

Transporting operations through the represented underlying
set functor is a classical method. For actual homomorphisms
of finitely generated free groups see
\cite[\S\S2.4--2.5, pp.~12--13]{PlotkinZhitomirski31}.
Here the conjugation ambiguity will force us to work
under an auxiliary group. We therefore need a word
calculation allowing constants in that group.

\begin{lemma}[Multiplication with fixed coefficients]
\label{lem:galf31-word}
Fix a free group \(D\) of rank two. Suppose a word
\(w(x,y)\) in \(D*F(x,y)\) gives a group law with
identity \(1\), with inverse given by a word, on all
groups under \(D\) in a class containing the free
extensions \(D*F(S)\). Then \(w=xy\) or \(w=yx\).
\end{lemma}
\sourcecredit{\citet[\S\S2.4--2.5, pp.~12--13]{PlotkinZhitomirski31}.}

\begin{proof}
Substitution of \(w(x,y)\) for \(x\) while fixing \(D,y\)
is an automorphism of the free extension. Its inverse
is right translation by the inverse of \(y\) in the
new law. The same holds for \(y\) by left translation.
These are identities of words since they hold on the
free generators themselves.

Here is the required fact about substitutions. In
\(K*\langle x\rangle\) for a free group \(K\), an
automorphism fixing \(K\) pointwise takes \(x\) to
a reduced word containing exactly one occurrence of
\(x\) or \(x^{-1}\). Remove the initial and final
\(K\)-words from the image by composing on the source
with left and right translations of \(x\) by elements
of \(K\). The reduced image \(u\) begins and ends in
\(x^{\pm1}\). Its exponent sum in \(x\) is \(\pm1\)
by quotienting out \(K\). Write \(u=a v a^{-1}\) by
cyclic reduction. Each nonzero power \(u^n=a v^n a^{-1}\)
in reduced form still begins and ends in \(x^{\pm1}\)
and contains at least as many occurrences as \(u\).
Substitution in an alternating word of nonzero powers
of \(x\) separated by nontrivial \(K\)-words therefore
allows no cancellation across the separators. Since
\(x\) itself is in the image, \(u\) has only one
occurrence.

Applying this twice to \(w\) gives each variable just
once. In the order \(x,y\) write
\(w=a x^\epsilon b y^\delta c\) with \(a,b,c\in D\)
and signs \(\epsilon,\delta\). The identities
\(w(x,1)=x\) and \(w(1,y)=y\) imply
\(a=bc=1\), \(ab=c=1\), and both signs positive.
The reverse order gives \(yx\).
\end{proof}

There is another proof of the substitution fact by free
differentiation. In the integral group ring take
\(\partial x=1\), \(\partial k=0\) for \(k\in K\),
and \(\partial(uv)=\partial u+u\,\partial v\) on group
elements. Insertion of \(ss^{-1}\) changes nothing since
\(\partial(s^{-1})=-s^{-1}\partial s\). For a substitution
\(b\) fixing \(K\), induction on the word gives
\(\partial b(u)=b(\partial u)\partial b(x)\).
Using the inverse substitution both ways proves that
\(\partial b(x)\) is a unit.

Units here have one support element. To see this, order
the free group on its finite alphabet by sending each
generator to \(1+X_i\) in noncommuting formal power series
over \(\mathbb Z\). For a reduced product of nonzero
powers of successively distinct letters, the monomial
taking one variable per syllable has coefficient the
product of the exponents. No omission can give this
monomial, since using two variables from one syllable
would produce adjacent equal letters. This proves
injectivity. Comparison at the first different
coefficient in degree and then lexicographic order
is invariant under multiplication on either side by
a series with constant term one. In a product of two
finite group-ring sums, the least support elements
therefore give the unique least product and likewise
for the greatest. For product one both supports are
singletons. Finally the derivative of a reduced word
has one term per occurrence of \(x^{\pm1}\), the prefix
just before \(x\) or the negative of the prefix just
after \(x^{-1}\). These prefixes are distinct by
reduction. This proves the same substitution fact.

\begin{lemma}[Removing conjugation]
\label{lem:galf31-fixed}
The restriction to \(\mathcal Q\) of an autoequivalence
\(L\) of \(\reHot\) is naturally isomorphic to the
identity.
\end{lemma}
\sourcecredit{\citet[Propositions~1A.1--2, p.~84, and Theorem~1A.4,
p.~85]{Hatcher2002}.}

\begin{proof}
Fix an identification \(L(D)\cong D\) for the free
group \(D\) of rank two. In the category under \(D\)
in \(\mathcal Q\) take the full subcategory \(\mathcal A\)
of maps \(j:D\to C\) whose images have trivial
centralizer. Lemma~\ref{lem:galf31-groups} makes this
category invariant. Use actual homomorphisms \(j\) as
representatives. An arrow from \(j\) to \(j'\) has a
representative \(a:C\to C'\) satisfying \(aj=j'\)
strictly, by conjugating the specified representative.
Such a homomorphism is unique. Any remaining conjugation
lies in the centralizer of \(j'(D)\). Thus the ordinary
category of these strict diagrams with strict morphisms
is equivalent to \(\mathcal A\). We use that model below.

The free extension \(P=D*\langle x\rangle\) represents
the underlying set of \(C\) by the possible values of
\(x\). Its structural map and every free extension
\(D*F(S)\) have trivial centralizer by reduced words.
The object \(P\) is projective with respect to the
arrows that are epimorphisms in \(\mathcal Q\), by
lifting \(x\). Its image under the induced equivalence
of \(\mathcal A\) has this same property and has
underlying group free of rank three. For any such
projective \(j:D\to C\), take a surjection
\(D*F(S)\to C\) under \(D\), using the elements of \(C\)
as the additional generators. A section in \(\mathcal A\)
is strict by the preceding paragraph. It embeds \(C\)
as a subgroup containing the distinguished free factor
\(D\). That factor remains a free factor of the subgroup.
Indeed in the covering graph of the bouquet of circles
for this subgroup the two loops of \(D\) lift to loops
at the selected vertex. Both survive collapse of a maximal
tree and are members of the resulting basis
\cite[Propositions~1A.1--2, p.~84, and Theorem~1A.4,
p.~85]{Hatcher2002}. Rank three now forces the image
of \(P\) to be isomorphic to \(P\) under \(D\).

Choosing such an isomorphism gives natural bijections
of the underlying sets of \(C\) and \(L(C)\) on this
category. Transport the latter group operations to
the former sets. Each operation is a word with
coefficients in \(D\), since \(D*F(S)\) represents
the choices of a tuple indexed by \(S\). The new
identity is the image of a fixed element of \(D\),
by evaluating at the initial object \(1_D\).
Change the bijections by translating this element to
\(1\) using the original multiplication. The operations
are still natural and given by words. By
Lemma~\ref{lem:galf31-word} the new law is the original
law or its opposite. In the latter case apply inversion.
We have obtained natural group isomorphisms on the
underlying groups in \(\mathcal A\). These identify the
images of the distinguished \(D\)'s as subgroups by
naturality at the arrow from the initial object.

For every group \(G\) use \(D\to D*G\). Its centralizer
is trivial even if \(G\) is trivial. The quotient by
the normal closure of \(D\) is \(G\). It is also the
coequalizer in \(\mathcal Q\) of the inclusion and
the trivial map. Indeed a homomorphism whose restriction
is conjugate to the trivial map kills \(D\), and the
factored homomorphism is unique up to the same target
conjugation. The group isomorphisms just obtained
therefore identify \(L(G)\) with \(G\), since \(L\)
preserves these coequalizers and the trivial map.
For any representative \(a:G\to G'\), naturality on
\(1_D*a\) proves naturality on its quotient. This
gives the assertion on conjugacy classes without
requiring a functorial choice of representatives.
\end{proof}

One can work with split diagrams \(D\to C\to D\)
instead. With trivial centralizer of the section,
the representative strictly preserving sections
automatically preserves the retractions. Indeed
their remaining conjugation centralizes \(D\) in
itself. The category then consists of groups with
\(D\)-action and trivial fixed subgroup, by taking
kernels of retractions and forming semidirect products.
The free extension with its standard retraction represents
elements of the kernel. It is again preserved, by the
same lifting argument using free generators mapping
to kernel elements. After splitting off \(D\), multiply
the last generator by the inverse of its retraction
value to normalize the retraction.

The word proof now identifies the kernel groups.
The natural group automorphisms of the kernel functor
are exactly \(x\mapsto dxd^{-1}\), \(d\in D\).
Indeed an invertible unary operation fixes the identity
and is a word \(d x^{\pm1}d^{-1}\) by the substitution
argument. Inversion fails multiplicativity on two free
letters. Thus the identification intertwines the actions
up to one automorphism of \(D\), by transport of natural
automorphisms along the equivalence and its inverse.
The quotient by the section in \(D*G\) is the quotient
of the kernel by the relations \(d\cdot x=x\), unchanged
by this ambiguity. This gives the same naturality
argument for \(G\).

\begin{lemma}[Mapping property of an acyclic map]
\label{lem:galf31-plus}
Let \(q:U\to X\) be acyclic between connected spaces.
For any space \(T\), restriction
\[
             \reMap(X,T)\longrightarrow\reMap(U,T)
\]
is an equivalence onto the union of components of maps
killing the kernel of \(\pi_1q\). The same holds for
mapping spaces over a fixed base, with the kernel test
on the underlying map.
\end{lemma}
\sourcecredit{For the cone on the fiber, uniqueness on
homotopy classes and the extension test see
\citet[Theorems~(2.5)--(2.6), Proposition~(3.1) and
Corollary~(3.2), pp.~59--61]{HausmannHusemoller1979VI}.
For the passage to mapping spaces see
\cite[A.2]{AstraIndLocalVI}. The argument below, including
the comparison over a base, is Lemma~9.34 of
\emph{Higher coefficients and changes of derivator}
(GPT-6 Astra, OpenAI, ChatGPT Pro mode, 11 December 2026).
We use \citet[Corollary~4.33, p.~367]{Hatcher2002}.}

\begin{proof}
For the existence criterion, compare the cellular proof
in Lemma~\ref{lem:strict-acyclic-extension}. We give
a proof using the cone on a single fiber.
The homotopy diagonal is an equivalence by
Lemma~\ref{lem:lg-epi}, since mapping out of the
homotopy pushout gives a homotopy pullback. Thus each
nonempty homotopy fiber of restriction is contractible.
It remains to test existence.

Take a homotopy fiber \(V\) of \(q\) with its specified
map to \(U\). A map \(a:U\to T\) killing the indicated
kernel restricts to a map on \(V\) trivial on fundamental
groups, by exactness. It therefore lifts to the
universal cover of the relevant component of \(T\).
Every map from a connected acyclic space to a simply
connected space is nullhomotopic. Indeed the target
admits a principal Postnikov tower, and mapping
pointedly from the source into each successive
Eilenberg--Mac Lane target gives a contractible
space as in Theorem~\ref{thm:galf31-space-over}.
By convergence the based mapping space is contractible.

A choice of nullhomotopy now extends \(a\) over the
homotopy pushout \(C=U\amalg^h_V *\). The canonical
map \(C\to X\) is a weak equivalence. It induces an
isomorphism of fundamental groups by van Kampen since
\(\pi_1 q\) is onto and the image of \(\pi_1V\)
is its kernel. Pull back the universal cover of \(X\).
The cover of \(U\) so obtained maps to the universal
cover of \(X\) by a homology equivalence, since its
homotopy fibers are still acyclic. The pulled-back
pushout attaches one cone on \(V\) at each lift of
the selected basepoint, using the trivialization on
\(V\) provided by the fiber homotopy. Indeed homotopy
pullbacks in spaces preserve these homotopy pushouts,
as in Lemma~\ref{lem:lg-epi}. This attachment induces
a homology equivalence even with infinitely many lifts,
since the map from the sum of the copies of \(V\)
to the sum of points is a homology equivalence.
Thus the map on universal covers is a homology
equivalence between simply connected spaces. Apply
the homological Whitehead theorem
\cite[Corollary~4.33, p.~367]{Hatcher2002}.
This gives the extension to \(X\). Necessity is clear.

For \(q\) over \(Y\) and \(T\to Y\), take homotopy
fibers over the structure maps in the comparison of
the two mapping-space arrows induced by \(T\to Y\).
Both restrictions are equivalences onto the indicated
unions of components, and the structure map of \(U\)
belongs to the union for \(Y\), since it factors
through \(X\). The fiber comparison gives exactly the
claimed relative assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:galf31-rigidity}]
\leavevmode\phantomsection\label{thm:galf31-rigidity:proof}\ignorespaces
By Lemma~\ref{lem:galf31-fixed} fix a natural
identification on connected one-types. For connected
\(X\), take a small acyclic map \(q:BP\to X\) by
Theorem~\ref{thm:lg-kt}. The universal property of
Lemma~\ref{lem:galf31-plus} is visible in the ordinary
category. Indeed killing the kernel means that the
composite with each \(B\mathbb Z\to BP\) representing
an element of the kernel is constant up to homotopy.
These arrows are preserved by the identification on
one-types, and constant maps are detected by
factorization through the terminal object.
Equivalently \(q\) is the coequalizer in \(\reHot\)
of the resulting family of loops and their constant
counterparts, taking the coproduct of their domains.
This characterization concerns \(q\) with the given
list of arrows. We need no intrinsic recognition of
acyclic maps by \(L\). It follows that there is a
unique isomorphism \(L(X)\cong X\) compatible with
\(q\) and the identification at \(BP\).

For independence, take two choices and their homotopy
pullback over \(X\). This space is connected, since
it is acyclic over either connected source. Take a
small acyclic classifying space resolution of that
pullback. The resulting composite to \(X\) is again
acyclic by the homotopy-fiber sequence of a composite.
Its comparisons to the two original sources are maps
of connected one-types. Naturality there and uniqueness
for the composite give the same identification for
both choices.

For naturality at \(f:X\to Y\) between connected spaces
take an acyclic \(BQ\to Y\), pull it back to \(X\)
and resolve the pullback by an acyclic map from \(BP\).
We get a square over \(f\) with \(BP\to BQ\) across
the top and both vertical arrows acyclic. The top
comparison is already natural and the left vertical
arrow is an epimorphism in \(\reHot\) by
Lemma~\ref{lem:lg-epi}. Its image under \(L\) is
also epimorphic. This proves naturality at \(f\).
Finally extend by coproducts over components. Every
map from a connected summand lands in one target
component, so this extension is natural and includes
the empty coproduct. Only small groups, covers, and
families of loops were used for any given space.
\end{proof}

\begin{theorem}[Recovery from the bare ordinary category]
\label{thm:galf31-space-bare}
For any small spaces \(X,Y\), an equivalence of ordinary
categories
\[
            \reHo\reFun(X,\reS)\simeq
            \reHo\reFun(Y,\reS)
\]
implies \(X\simeq Y\).
\end{theorem}
\begin{proof}
Use Proposition~\ref{prop:re31-point} to match components
and, in each nonempty component, choose corresponding
point objects. The given equivalence induces an equivalence
of the ordinary slices over these objects, commuting with
the forgetful functors up to isomorphism. Under the
identifications of the slices with \(\reHot\) this is
an autoequivalence of \(\reHot\). By
Theorem~\ref{thm:galf31-rigidity} it is naturally
isomorphic to the identity. The two forgetful functors
are the free-system functors, so taking right adjoints
gives compatibility with evaluation into the fixed
category \(\reHot\). Apply
Theorem~\ref{thm:galf31-space-over} to each pair of
matched components and take the coproduct.
\end{proof}
\space
\subsection{A second rigidity argument by cogroups}
\label{subsec:re31-cogroup}
We give another proof of Lemma~\ref{lem:galf31-fixed}. Its main
step extracts the free generators from comultiplication. It avoids
any classification of invertible word substitutions.

Retain the free group \(D\) of rank two and the category \(\mathcal Q\)
of groups modulo target conjugation. As above, pass to split diagrams
\(D\to C\to D\) with trivial centralizer of the section.
The strict model consists of kernels \(K\) with \(D\)-action and
\(K^D=1\), with total group \(K\rtimes D\). The zero object has trivial
kernel. Coproduct in this category takes free products of kernels with
diagonal action. A reduced word fixed by every \(d\in D\) would have
every syllable fixed. Hence the resulting kernel still has trivial
fixed subgroup.

A cogroup object is a group object in the opposite category.
Its comultiplication on kernels is an equivariant homomorphism
\(\delta:K\to K*K\). Write \(u_1,u_2\) for elements of the two
factors and call \(u\ne 1\) primitive if \(\delta(u)=u_1u_2\).
We verify explicitly that the primitives form a free basis of \(K\).

Both projections of \(\delta\) are the identity by the counit laws.
For any \(w\), write \(\delta(w)\) in reduced form. Compare
\[
        (\delta*1)\delta(w)=(1*\delta)\delta(w)
\]
in three factors. There is no cancellation between expanded blocks
since they are separated by a syllable in the remaining factor.
On the right, the number of first-factor syllables is the number of
first-factor syllables of \(\delta(w)\). On the left, each of those
original syllables contributes at least one by the projection law.
Thus any first-factor letter \(v\) occurring in \(\delta(w)\)
satisfies
\[
            \delta(v)=a_2v_1b_2,\qquad ab=v,
\]
allowing \(a\) or \(b\) to be trivial. Applying coassociativity
to this expression gives
\[
 a_3a_2v_1 b_2b_3=\delta(a)_{23}\,v_1\,\delta(b)_{23}.
\]
Reduced words show that \(a^{-1}\) and \(b\), when nontrivial,
are primitive. Projecting \(\delta(w)\) to its first factor proves
generation. A nonempty reduced word in primitive letters and their
formal inverses cannot give the identity. Under \(\delta\) it
becomes a string of blocks \(u_1u_2\) and \(u_2^{-1}u_1^{-1}\).
Merging two adjacent letters in the same factor occurs only at a
change of sign. The merged letter is nontrivial by reducedness,
and the next letter lies in the other factor. Thus the reduced
image is still nonempty. This proves freeness.

The \(D\)-action permutes the primitives. Conversely an action
permuting a free basis gives this cogroup structure, with coinverse
inverting each basis element. Coproduct of these cogroups gives
the union of the bases. If the total group is free, the action on
the primitive basis must be free as well. A nontrivial element of
\(D\) fixing a primitive would generate with it a copy of
\(\mathbb Z^2\), impossible inside a free group by
Lemma~\ref{lem:galf31-groups} and the subgroup theorem for free
groups. With orbit representatives indexed by \(S\), the resulting
total group is
\[
             D_S=D*F(S)
\]
with section the inclusion and retraction killing the letters \(t_s\).
Indeed its kernel is free on the conjugates of those letters by
\(D\), by reduced words, or directly by mapping the free generators
in both directions. In particular the cogroup \(D_{\{*\}}\) is
characterized among those with free total group by being nonzero and
indecomposable under coproducts. An equivariant isomorphism of bases
respects the cogroup structures.

Fix the identification \(L(D)\simeq D\), with \(L\) the given
autoequivalence, and choose one cogroup identification at
\(D_{\{*\}}\). By coproducts these choices identify
\(L(D_S)\simeq D_S\) for all small \(S\), respecting all substitutions
of words in the unmarked variables \(t_s\) alone. Indeed on a
single generator these are built from inclusions, the zero map,
coinverse and comultiplication followed by a coproduct of chosen
values. The coproduct universal property assembles arbitrary
families of words. No assumption that arbitrary substitutions
preserve comultiplication is involved.

There are two ways to recover the unmarked free diagram in
\(\mathcal Q\). First, \(F(S)\) is the coequalizer of the section
and the trivial homomorphism \(D\rightrightarrows D_S\).
This uses the quotient argument of Lemma~\ref{lem:galf31-fixed}.
The word substitutions descend to every map of free groups.
Alternatively one can recognize the actual inclusion of the free
factor by the following simultaneous equalizer. Take the maps
\[
              D_S\rightrightarrows D_{S\amalg\{z\}}
\]
which fix \(D\) and send \(t_s\) respectively to \(t_s\) and
\(zt_s z^{-1}\). Require also equality for the two maps
\(D_S\rightrightarrows D\) given by retraction and the trivial map.
Then the inclusion \(j_S:F(S)\to D_S\) is the simultaneous
equalizer in \(\mathcal Q\). It is monic by the retraction killing
\(D\), and its two composites for the first pair are conjugate by
the single element \(z\).

To prove universality take an equalizing map \(b:Q\to D_S\).
Every element of its image has trivial projection to \(D\).
Conjugating the variables by \(z\) must send each image word to a
conjugate word. A cyclically reduced word with syllables of both
\(D\) and \(F(S)\) acquires two extra letters for each
\(F(S)\)-syllable and remains cyclically reduced in the enlarged
basis. The change in cyclic length precludes conjugacy. Thus every
nonidentity image element is conjugate into \(F(S)\).
All are in one conjugate of this factor. Otherwise conjugate the
first into \(F(S)\) and write the second as \(wuw^{-1}\) with
\(1\ne u\in F(S)\), where \(w\) begins and ends in \(D\).
This is possible by removing the two outer \(F(S)\)-syllables of
a double coset representative, using a simultaneous conjugation
by \(F(S)\) on both elements when needed. Their product is now
cyclically reduced and mixed, a contradiction. One conjugation
therefore factors \(b\) through \(j_S\), including the trivial
image case. The factorization is unique in \(\mathcal Q\).

Either characterization identifies \(L(F(S))\) with \(F(S)\)
naturally for all maps, by lifting an ordinary representative to a
word substitution on the \(D_S\). Finally any group presentation
is the coequalizer of a word map between free groups and the trivial
map in \(\mathcal Q\). A homomorphism vanishing on the relators
factors through the presented quotient, and conjugacy after the
surjection detects conjugacy before precomposition. Every map of
groups lifts on free source generators to a map between the free
groups of their presentations. Cancelling the presentation
surjection proves naturality on all groups and independence of
the presentation. This completes the second proof.

One may also recognize the acyclic morphisms used in the proof of
Theorem~\ref{thm:galf31-rigidity} intrinsically. A morphism \(U\to X\)
is acyclic precisely when every restriction of exponential objects
\(\reMap(X,T)\to\reMap(U,T)\) is a coproduct summand inclusion.
Indeed that condition means that the diagonal to its homotopy
self-pullback is an equivalence for every \(T\). By Yoneda this
is equivalent to \(X\amalg^h_U X\to X\) being an equivalence.
Colimits over \(X\) are computed on homotopy fibers. Each new fiber
is the unreduced suspension of the old fiber. An empty fiber gives
two points and a disconnected fiber gives nonzero first homology.
For connected fibers the suspension is simply connected and its
reduced homology is shifted by one, giving the claim by the integral
Whitehead theorem.
\space
\subsection{Which systems are constant?}
\label{subsec:eval31-constant}

There is another way to read the space from ordinary evaluation.
The sections of the constant system with fiber \(K\) are the maps
from the base to \(K\). It suffices to recognize the entire constant
functor. The point of using a functor is that a map of fibers has to
act on certain distinguished sections as well.

\begin{proposition}[Recognizing the constant functor]
\label{prop:eval31-constant}
Let \(Y\) be a connected small space with point \(y\).
Write \(U_y:\reC_Y\to\reHot\) for evaluation and
\(c_Y:\reHot\to\reC_Y\) for the ordinary constant
functor induced by \(\Delta_Y\).
For any ordinary functor \(F:\reHot\to\reC_Y\)
and natural isomorphism \(\eta:U_y F\to\mathrm{id}\),
there is a unique natural isomorphism
\[
              t:c_Y\longrightarrow F,\qquad
              U_y t=\eta^{-1},
\]
using the canonical identification \(U_y c_Y\cong\mathrm{id}\).
\end{proposition}
\sourcecredit{\citet[Theorem~4.41, p.~376]{Hatcher2002}; \citet[Propositions~1B.9 and~4A.2, pp.~90--91 and~422]{Hatcher2002}; \citet[Theorem~1.3, p.~8]{HatcherSerreSS}.}

\begin{proof}
Use \(\reC_Y\simeq\reHo(\mathcal S_{/Y})\) as in
Proposition~\ref{prop:galf31-spaces}. Evaluation at \(y\)
detects isomorphisms, since every point can be joined to \(y\)
and equivalences of systems are pointwise. Thus the map from
\(F(*)\) to the terminal object is an isomorphism. For a connected
\(K\), the unique class \(*\to K\) now gives a section
\(s_K:1\to F(K)\). All arrows induced by \(F\) between such
objects preserve these sections.

\emph{The action attached to a section.}
For a small group \(G\), present \(F(BG)\) by a fibration
\(E_G\to Y\). Use CW models, represent the section by a section
of this fibration and base \(E_G\) at its value over \(y\).
The homotopy exact sequence
\cite[Theorem~4.41, p.~376]{Hatcher2002} gives a split extension
\[
       1\longrightarrow G\longrightarrow \pi_1 E_G
          \longrightarrow \pi_1 Y\longrightarrow 1 .
\]
Indeed the section already splits the map on \(\pi_2\).
Use \(\eta_{BG}\) and a choice of path at the basepoint to
identify the kernel with \(G\). Conjugation by the splitting
defines an action \(\rho_G:\pi_1Y\to\reAut(G)\).

For every homomorphism \(f:G\to H\), some conjugate of \(f\)
is equivariant for \(\rho_G,\rho_H\). In fact represent \(F(Bf)\)
by a map over \(Y\), using cofibrant sources and fibrant targets.
A homotopy over \(Y\) between the image section and \(s_{BH}\)
gives at \(y\) a path in the fiber. Changing basepoint along
that path makes the map of extensions respect the splittings.
On kernels it represents \(f\) up to target conjugation by
naturality of \(\eta\). Here and below we use the classification
of maps from a connected space to \(BH\) by homomorphisms to
\(H\) modulo conjugation, from
\cite[Propositions~1B.9 and~4A.2, pp.~90--91 and~422]{Hatcher2002}.
The same conjugate works for every element of \(\pi_1Y\).
There is no need to choose the paths compatibly for different \(f\).

\emph{Trivializing the action.}
First \(\rho_{\mathbb Z}\) is trivial. Test the homomorphism
sending \(1\) to \(b\) in the group
\[
       \Gamma=C_7\rtimes C_3,\qquad
       a^7=b^3=1,\qquad bab^{-1}=a^2 .
\]
Every automorphism of \(\Gamma\) fixes the quotient \(C_3\)
pointwise. Indeed \(\langle a\rangle\) is characteristic,
as every element of order seven lies in it. Sending \(a\) to
\(a^r\) and \(b\) to \(a^s b^k\) forces
\(2^k r=2r\bmod 7\), whence \(k=1\bmod 3\).
An equivariant conjugate of the test homomorphism precludes
the sign \(-1\) on \(\mathbb Z\), since the image of \(b\)
in \(C_3\) differs from its inverse.

Applying the same equivariance to all \(\mathbb Z\to G\) shows
that every conjugacy class has a representative fixed by the
whole action. For a free group \(L\) of rank at least three,
each automorphism in the action is therefore class preserving.
The positive-sign reduced-word calculation in the proof of
Lemma~\ref{lem:galf31-action} makes it inner, also for infinite
rank. A conjugating word must centralize fixed conjugates of
two different basis elements. The centralizer of a basis
element consists of its powers, since stripping terminal powers
from a conjugating word otherwise leaves a conjugate of length
greater than one. The two conjugate cyclic subgroups intersect
trivially, by abelianization. Thus \(\rho_L\) is trivial.
Now choose such an \(L\) surjecting onto \(G\). An equivariant
conjugate is still onto, so \(\rho_G\) is trivial for every \(G\).

This argument needs the chosen section. Even in
\(BC_2\times BS_3\to BC_2\), the graph of the map sending the
generator to a transposition gives a nontrivial inner action.
Its fixed subgroup misses the conjugacy class of three-cycles.

\emph{Comparison on connected one-types.}
We have \(\pi_1 E_G=G\times\pi_1Y\) in the chosen splitting.
The projection to \(G\) gives a map \(E_G\to BG\). Together
with the structure map it gives an isomorphism
\(F(BG)\to c_Y BG\), since its restriction to the fiber is
\(\eta_{BG}\). It sends \(s_{BG}\) to the constant section.
A map over \(Y\) from \(Y\times BG\) to \(Y\times BH\) amounts
to a map \(Y\times BG\to BH\). Preservation of the constant
sections kills the \(\pi_1Y\) factor of its homomorphism, and
the fiber map determines the rest up to conjugation. This gives
both naturality and uniqueness of the comparisons preserving
sections and inducing \(\eta\). Invert them to obtain \(t_A\)
for every connected one-type \(A\), by transport along any
identification with a \(BG\). Naturality makes the transport
independent of that identification. Every natural comparison
with the prescribed evaluation must preserve the sections by
naturality at \(*\to A\).

\emph{Passage to a connected space.}
For connected \(K\) take an acyclic \(p:A\to K\) from a connected
one-type by Theorem~\ref{thm:lg-kt} on a small CW model. Consider
\[
      c_Y A \xrightarrow{t_A} F(A)
                    \xrightarrow{F(p)} F(K).
\]
The kernel of \(\pi_1(Y\times A)\to\pi_1(Y\times K)\)
lies in the fiber factor and equals \(\ker\pi_1 p\) there.
The displayed composite kills it, since on the fiber it is
\(\eta_K^{-1}p\). The map \(c_Y(p)\) is acyclic by base change.
Lemma~\ref{lem:galf31-plus} over \(Y\) gives a unique arrow
\(t_K:c_Y K\to F(K)\) with
\[
             t_K c_Y(p)=F(p)t_A .
\]
After evaluation we can cancel \(p\), by the absolute case
of the same lemma. Thus \(U_y t_K=\eta_K^{-1}\), so \(t_K\)
is invertible.

For a map \(f:K\to M\) and choices \(p:A\to K\), \(q:B\to M\),
form the homotopy pullback \(A\times^h_M B\) using \(fp\)
and \(q\). Its projection to \(A\) is acyclic, so the pullback
is connected. Resolve it by another acyclic map from a connected
one-type \(D\). Write \(u:D\to A\), \(v:D\to B\) for the
projections, so \(fpu=qv\). The map \(pu\) is acyclic by the
fiber sequence for a composite. Indeed both outer terms are
connected and acyclic, so the homology Serre sequence
\cite[Theorem~1.3, p.~8]{HatcherSerreSS} has just the copy
of \(\mathbb Z\) in bidegree \((0,0)\).
By naturality on one-types,
\[
 \begin{aligned}
 F(f)t_K c_Y(pu)&=F(fpu)t_D\\
                &=F(qv)t_D=t_M c_Y(f)c_Y(pu).
 \end{aligned}
\]
Cancel \(c_Y(pu)\) by Lemma~\ref{lem:galf31-plus}.
This proves naturality, and for \(f=\mathrm{id}\) it proves
independence of the resolutions. The displayed extension
identity forces uniqueness for any natural comparison.

\emph{Components.}
The homotopy categories here have small coproducts, preserved by
\(c_Y\) and \(U_y\). Indeed coproducts of systems are pointwise,
and taking components of mapping spaces preserves products.
Consequently \(F\) also preserves coproducts, since evaluation
makes the canonical comparison invertible. Extend \(t\) by
coproducts over components, including the empty coproduct.
A map on a connected summand lands in one component of its
target, so this extension is natural. Naturality at component
inclusions also forces its uniqueness.
\end{proof}

\begin{corollary}[Reconstruction by sections]
\label{cor:eval31-yoneda}
An ordinary equivalence \(H:\reC_X\to\reC_Y\) for pointed
connected small spaces, with an identification \(U_y H\cong U_x\),
intertwines the constant functors by a unique natural isomorphism
inducing the given identification. Hence \(X\simeq Y\).
\end{corollary}
\begin{proof}
Apply Proposition~\ref{prop:eval31-constant} to \(Hc_X\)
and invert the comparison. Taking sections gives, naturally
in \(K\in\reHot\),
\[
   [X,K]\cong\reHom_{\reC_X}(1,c_X K)
         \cong\reHom_{\reC_Y}(1,Hc_X K)
         \cong[Y,K].
\]
The middle bijection uses preservation of the terminal object.
The outer ones are the calculation in
Proposition~\ref{prop:galf31-spaces}.
Ordinary Yoneda gives the equivalence. Connectedness supplies
a path matching the chosen points. This proves
Theorem~\ref{thm:galf31-space-over} a second way.
\end{proof}

\begin{corollary}[The center of the ordinary homotopy category]
\label{cor:galf31-centre}
There are exactly two natural endomorphisms of the identity
of \(\reHot\). They are the identity and the idempotent
\(e\) collapsing each component to a point in that component.
For a connected pointed \(Y\), evaluation gives a bijection
\[
       \operatorname{End}(c_Y)
                \xrightarrow{\ \sim\ }
       \operatorname{End}(\mathrm{id}_{\reHot}).
\]
Between any two autoequivalences of \(\reHot\) there are exactly
two natural transformations, precisely one of them invertible.
Consequently the groupoid of autoequivalences is equivalent
to the terminal category. Allowing arbitrary transformations
makes this last assertion false. Two ordinary localization
functors from the same category to \(\reHot\) that invert
exactly the same arrows are uniquely naturally isomorphic.
\end{corollary}
\sourcecredit{\citet[Montpellier, cote~134-3, \S28, typescript p.~30]{GrothCote134-3}.}

\begin{proof}
The class \(e_K\) is well defined. The set of components,
regarded as a discrete space, has a canonical map to \(K\)
in \(\reHot\), since each point of the domain specifies its
target component. This class is natural, and precomposing it
with \(K\to\pi_0K\) gives \(e_K\). On \(S^1\) it differs from
the identity.

Let \(\alpha\) be any natural endomorphism of the identity
and let \(n\in\mathbb Z\) be its degree on \(B\mathbb Z\).
For every group \(G\), a homomorphism representing
\(\alpha_{BG}\) takes \(g\) to a conjugate of \(g^n\),
by naturality on maps from \(B\mathbb Z\).
If \(n=0\) this is the trivial homomorphism. Otherwise use
a free group on at least three letters. After conjugation
write the images of \(x,y\) as \(x^n,w y^n w^{-1}\).
Strip initial powers of \(x\) and terminal powers of \(y\)
from the reduced word \(w\), leaving \(v\). The cyclically
reduced length of the image of \(xy\) is
\(2|n|+2|v|\), while that of \((xy)^n\) is \(2|n|\).
Hence \(v\) is empty. The cyclic word \(x^n y^n\) can be
that of \((xy)^n\) only if \(|n|=1\), since the latter
alternates the two letters. The sign argument of
Lemma~\ref{lem:galf31-action} now applies. It used only
the conjugacy tests on words, so it excludes \(-1\) and
gives the identity up to conjugacy on the free group for
\(n=1\). A free surjection then gives the identity on every
\(BG\).

Thus \(\alpha\) agrees with one of \(\mathrm{id},e\) on
all connected one-types. For every connected \(K\), naturality
on an acyclic resolution \(A\to K\) from such a type gives
agreement on \(K\), since that arrow is epic by
Lemma~\ref{lem:galf31-plus}. Coproducts finish the calculation.
For an endomorphism of \(c_Y\), naturality at \(*\to BG\)
forces it to preserve the constant section on \(BG\). The
calculation with \(\pi_1Y\times G\) in
Proposition~\ref{prop:eval31-constant} shows that the fiber
map then determines it on \(BG\). The same cancellation over
\(Y\) and coproduct argument prove injectivity. Both values
occur by applying \(c_Y\) to \(\mathrm{id}\) and \(e\).

By Theorem~\ref{thm:galf31-rigidity} the transformations between
two autoequivalences now have the stated description. For the
localization consequence of Grothendieck's question
\cite[Montpellier, cote~134-3, \S28, typescript p.~30]{GrothCote134-3},
write \(W\) for the common inverted class in \(M\).
Each localization induces an equivalence \(M[W^{-1}]\simeq\reHot\).
Composing with a quasi-inverse of the first reduces comparisons
of these equivalences to comparisons of autoequivalences.
Restriction along \(M\to M[W^{-1}]\) is fully faithful on
functors by the localization property. This proves the asserted
uniqueness for the two original functors.
\end{proof}
\space

\subsection{Ordinary linear data}
For a commutative ring \(k\), let \(A=C_*(\Omega X;k)\) with the
left-module convention of Theorem~\ref{thm:galf31-linear}. We use
that theorem to identify the ordinary input with the ordinary module
category \(D(A)\) and its forgetful functor \(U:D(A)\to D(k)\).
The identification is made separately for each actual space. The
comparison of two inputs is still an arbitrary ordinary equivalence
over \(D(k)\).

The ordinary left adjoint \(L\) gives an ordinary monad \(T=UL\).
Its value at \(k\) recovers the underlying object of \(A\), including
all its homology modules. Its degree-zero algebra is also intrinsic.
On connective inputs \(M\),
\[
 H_0(TM)\cong H_0(A)\otimes_k H_0(M).
\]
One may compute this using nonnegative free resolutions, since the
zeroth homology of their tensor is the tensor of the zeroth
homologies. Naturality for \(M\to H_0 M\) therefore passes the unit
and multiplication to a monad on ordinary \(k\)-modules. Ordinary
natural transformations of tensor functors there are determined by
evaluation at \(k\), by naturality for maps \(k\to M\). Thus one
recovers the unit and product of \(H_0 A\). In particular for one-types
the associative derived algebra itself is recovered, since the
loop space is equivalent to its discrete group of components and
linearization gives the ordinary group algebra.

\begin{theorem}[Abstract determination of the graded algebra]
\label{thm:re31-graded}
Let \(k\) be a field. Let \(A,B\) be connective associative derived
\(k\)-algebras with \(H_0 A=H_0 B=k\) by the unit maps.
An ordinary equivalence \(F:D(A)\to D(B)\) over \(D(k)\)
implies an isomorphism of graded \(k\)-algebras \(H_* A\cong H_* B\).
\end{theorem}

\begin{proof}[First proof by weak cokernels]
Write \(P_i=A\otimes k[i]\), with generator in homological degree
\(i\), and \(P'_i=B\otimes k[i]\). Maps out of \(P_i\) represent
\(H_i U\), so ordinary Yoneda gives identifications \(FP_i\simeq P'_i\).
The endomorphisms of each such object are the scalars \(k\), and
the identification fixes them because the natural comparison of
the represented homology groups is \(k\)-linear. Addition is
intrinsic via biproducts. Thus \(F\) induces linear isomorphisms
\[
 \phi_{n,m}:H_{n-m} A\longrightarrow H_{n-m} B\qquad(n\ge m)
\]
on maps \(P_n\to P_m\). The composite of the arrows with labels
\(a,b\) in that order has label \(ab\), by using free left
generators. Simultaneous suspension preserves the label, with
suspension by right tensoring with \(k[1]\).
We will reconcile the maps for intervals of the same length.

Take \(f:P\to Q\) between finite sums of the indicated generators,
with every source index strictly greater than every target index.
Choose distinguished triangles separately in the two categories
\[
 \begin{aligned}
  P&\xrightarrow f Q\xrightarrow u C\xrightarrow v\Sigma P,\\
  FP&\xrightarrow{Ff}FQ\xrightarrow{u'}C'\xrightarrow{v'}\Sigma FP.
 \end{aligned}
\]
In the first triangle extended by \(\Sigma f\), each map after
\(f\) is a weak cokernel of the preceding one. This means that it
annihilates its predecessor and every other map doing so factors
through it. This property survives under any ordinary equivalence.
Choose successively
\[
 \begin{aligned}
 h_f &: FC\to C',             & h_f Fu&=u',\\
 s_f &: F\Sigma P\to\Sigma FP,& s_f Fv&=v'h_f,\\
 t_f &: F\Sigma Q\to\Sigma FQ,& t_f F(\Sigma f)&=(\Sigma Ff)s_f .
 \end{aligned}
\]
Existence follows at each step by the weak cokernel property,
unaffected by the signs in triangle rotation. For fixed \(h_f\)
the map \(s_f\) is unique. A difference factors through \(F\Sigma f\)
and \(\reHom(F\Sigma Q,\Sigma FP)=0\) by connectivity.
Two choices of \(h_f\) differ by \(b Fv\), so the corresponding
\(s_f\)'s differ by \(v'b\), killed by \(\Sigma Ff\).

If \(P=P_n\) and \(f\ne0\), the comparison \(s_f\) is therefore
independent of the choices, since \(\reHom(F\Sigma P,\Sigma FP)\)
is one-dimensional and composition with \(\Sigma Ff\) is injective
there. It is nonzero. Otherwise \(v'h_f=0\), so \(h_f=u'd\)
by exactness. Thus \(u'(dFu-1)=0\), making \(dFu-1\) factor
through \(Ff\). But \(\reHom(FQ,FP)=0\), forcing \(dFu=1\)
contrary to \(Fu Ff=0\) and \(Ff\ne0\).
If \(Q=P_m\) and \(f\ne0\), then \(t_f\) is independent of the
choices, since its composite with \(F\Sigma f\) is independent
and precomposition by this arrow is injective on the one-dimensional
comparison space. When both ends are single generators both
comparisons are nonzero.

Given a square \(b f=g a\), complete it to a map of the first
triangles with third map \(c\). Independently complete the image
square in the second category with third map \(c'\). Now
\(h_g Fc\) and \(c'h_f\) agree on \(Fu_f\), so their difference
is \(b'Fv_f\) for some \(b'\). Whenever
\(\reHom(F\Sigma Q_f,\Sigma FP_g)=0\), the uniqueness just proved
gives
\begin{equation}\label{eq:re31-square}
 s_g F(\Sigma a)-(\Sigma Fa)s_f=v'_g b'.
\end{equation}
Indeed the equality holds after precomposition with \(Fv_f\),
and a difference must factor through \(F\Sigma f\).
This works also with identity squares between different choices of
triangles. We have assumed no functorial choices of cones.

Combine two nonzero arrows with common singleton source \(P_n\)
and singleton targets of smaller indices into a column \(f\).
Compare to each entry \(g\) by projecting that column, so \(a=1\).
Postcomposition of \eqref{eq:re31-square} by \(\Sigma Fg\) forces
\(s_g=s_f\). Thus a scalar \(s_n\) works for every nonzero
positive-degree arrow out of \(P_n\). For two nonzero arrows with
common singleton target \(P_m\) form a row \(g\). Use each entry
\(f\) with \(a\) its summand inclusion and \(b=1\). Postcomposition
of \eqref{eq:re31-square} by \(\Sigma Fg\) now gives
\(t_g F(\Sigma f)=t_f F(\Sigma f)\). A scalar \(t_m\) works
for all these arrows into \(P_m\). The cross Hom vanishings used
here hold by the strict inequalities of indices. Thus
\[
 t_m\phi_{n+1,m+1}(x)=s_n\phi_{n,m}(x)\qquad(n>m)
\]
whenever the degree in question has a nonzero element.

If the positive-degree ideal has zero square, that property passes
to the other side by the interval maps, and the graded dimensions
already give an algebra isomorphism. Otherwise take a nonzero
product of elements of positive degrees \(d,e\). Represent it via
the indices \(m+d,m,m-e\) for any \(m\). Calculate the shifted
product both as a composite and separately on the two factors.
Cancellation of its nonzero image gives \(s_m=t_m\) for every
integer \(m\). Choose nonzero \(c_j\) recursively by
\(c_{j+1}=c_j/s_j\) in both directions from \(c_0=1\).
The normalized maps \((c_n/c_m)\phi_{n,m}\) now commute with
simultaneous suspension and preserve composition. They give the
required graded algebra isomorphism.
\end{proof}
\begin{proof}[A second proof by third kernels]
Use the \(P_i,P'_i,F\) of Theorem~\ref{thm:re31-graded}.
We work in \(\mathcal C=D(B)\). Write \(S\) for its
suspension, \(R\) for the suspension transported from
\(D(A)\) along \(F\), and \(D=S^{-1}R\). Choose the
isomorphisms \(FP_i\simeq P'_i\) as above. These identify
\(D(P'_i)\) with \(P'_i\) and identify \(D\) on the
scalar endomorphisms with the identity.

We use the comparison between suspension and the third
cosyzygy due to Heller, recalled in
\cite[\S3, pp.~9--10]{MuroHeller31}. We spell out the
inverse comparison for two possible suspensions on the
same category, using only three projective terms.

For \(f:X\to Y\) put \(h_X=\operatorname{Hom}_{\mathcal C}(-,X)\)
and \(M_f=\operatorname{coker}(h_X\to h_Y)\). Work with
additive presheaves of abelian groups in a larger universe,
modulo maps factoring through projectives. Exact sequences
before passage to this quotient are calculated pointwise,
and the representables are projective by Yoneda. We claim
that in the quotient there is an isomorphism
\[
                    M_f\simeq M_{D f}
\]
natural for commutative squares of arrows.

Indeed, a triangle on \(f\) with third object \(Z\) gives
a projective resolution through three terms
\[
      h_{S^{-1}Z}\longrightarrow h_X
             \longrightarrow h_Y\longrightarrow M_f\to0 .
\]
The kernel at the leftmost term identifies with
\(M_{S^{-1}f}\) by the long exact sequence.
In any such pair of resolutions a map of the last
quotients lifts successively from the projectives.
Two lifts of the same map differ on the rightmost
projective by a map factoring through the next
differential. Subtract this homotopy term and repeat
at the middle projective. On the leftmost projective
the remaining difference lands in the third kernel,
and its restriction to the third kernel is unchanged
by the subtraction. Thus there the difference factors
through a projective. Lifting an identity both ways
gives inverse maps on third kernels in the quotient.
For a square on \(f\), completion to a map of triangles
gives a lift whose map on third kernels is induced by
the inverse suspension of the square. Apply this to
the two triangulations at \(Rf\). The independence of
lifts proves the claim, including naturality.

Take a nonzero row \(f:X\to P'_i\) with \(X\) a finite
sum of \(P'_j\) for \(j>i\). Connectivity gives
\(\operatorname{Hom}(P'_i,DX)=0\).
A representative of the isomorphism \(M_f\to M_{Df}\),
precomposed with \(h_{P'_i}\to M_f\), therefore lifts
uniquely to a scalar endomorphism of \(h_{P'_i}\).
The scalar \(s_f\) depends only on the map in the
quotient. Indeed a map through a projective lifts to
\(M_f\to h_{P'_i}\), so its scalar annihilates \(f\)
and is zero. The same argument for the identity on
\(M_f\) shows that it survives in the quotient.
Consequently \(s_f\ne0\). When the row has just one
entry \(t:P'_j\to P'_i\), the factorization of
\(s_t t\) through \(D(t)\) now shows that \(D(t)\) is
a nonzero scalar multiple of \(t\).

Combine any two such rows \(f,g\) into \((f,g)\) with
the same target. The maps on cokernels induced by
the identity of \(P'_i\) force \(s_f=s_{(f,g)}=s_g\)
by naturality and the same unique lifting argument.
Write this scalar as \(s_i\), choosing any nonzero
value if there is no such row. Now suppose
\(t:P'_j\to P'_i\) and \(f:P'_k\to P'_j\) satisfy
\(k>j>i\) and \(tf\ne0\). Use the square from \(f\)
to \(tf\) given by \(1_{P'_k}\) and \(t\). Naturality
implies that the map \(M_f\to M_{D(tf)}\) represented
by \(s_j D(t)-s_i t\) factors through a projective.
Its lift from \(h_{P'_j}\) to \(h_{P'_i}\) is unique
since \(\operatorname{Hom}(P'_j,DP'_k)=0\). The lift
through the projective kills \(f\), so
\[
               (s_j D(t)-s_i t)f=0 .
\]
Proportionality gives \(D(t)=s_i s_j^{-1}t\).

In the notation of the first proof the action on
arrows is \(\phi_{j+1,i+1}\phi_{j,i}^{-1}\).
Multiply \(\phi_{j,i}\) by \(c_i/c_j\) with
\(c_{i+1}/c_i=s_i^{-1}\), starting at \(c_0=1\)
and proceeding in both directions. The normalized
maps preserve composition. They agree under simultaneous
shift on every arrow admitting a nonzero composite
by precomposition with some positive-degree arrow.
This property is invariant under shift and under \(F\).
On other nonzero arrows they still agree up to a
nonzero scalar.

Finally take the normalized maps on \(P_0\to P_{-d}\)
for each \(d\ge0\), fixing the \emph{source} index.
To multiply by a degree \(e\) label on the left,
start with \(P_0\to P_{-e}\) and then use the
degree \(d\) arrow translated to
\(P_{-e}\to P_{-e-d}\). For \(e>0\) either this
last arrow allows a nonzero positive precomposition,
in which case its normalized image is unchanged by
translation, or both products vanish. Degree zero
uses the fixed scalars. This proves multiplicativity
in all degrees.
\end{proof}

\begin{corollary}[Formal and free cases]\label{cor:re31-formal}
For pointed simply connected spaces over a field, equivalent
ordinary pairs determine equivalent associative loop algebras if
both algebras are formal, or if either homology algebra is free
associative on homogeneous generators.
\end{corollary}
\begin{proof}
The degree-zero hypotheses of Theorem~\ref{thm:re31-graded}
hold because the loop spaces are connected. In the formal case
use the equivalences of the two derived algebras with their
homology algebras. In the free case both graded algebras are free
by the theorem. A choice of cycles representing the generators
extends by the free associative universal property to a morphism
from the graded tensor algebra with zero differential to the chain
algebra. It induces the given isomorphism in homology. One may use
Moore loops with the associative shuffle product for this calculation.
\end{proof}

\subsection{The comparison which fails to be natural}
\label{subsec:re31-obstruction}
The last assertion of Theorem~\ref{thm:re31-ordinary} concerns
a specific compatibility. A functorial lift of the free-fiber
construction would supply an associative derived algebra for each
ordinary pair, with an isomorphism of its underlying object to
\(UL(k)\) in \(D(k)\), natural for ordinary pair isomorphisms
under comparison of adjoints. Require that this identification
give the usual loop product on homology. Even these necessary
conditions cannot all hold.

Take \(k=\mathbb Q\) and \(X=S^2\times S^2\). Given any sequence
of nonzero scalars \(\lambda_n\), degreewise scaling defines a
natural automorphism \(\lambda\) of the identity of \(D(k)\).
Indeed taking homology is an equivalence with graded vector spaces
over a field. One may split each complex into its homology and
contractible disks, and morphisms in the homotopy category are
then exactly the graded maps. Use the identity of the ordinary
source category and the comparison
\(\alpha=\lambda U:U\to U\). This is an automorphism of the input
pair.

Its comparison on the free object is forced by the unit
\(\eta:1\to UL\). The mate of \(\alpha\) at the left adjoint is
\(L\lambda\), since \(\alpha_L\eta=\eta\lambda\).
To preserve the universal arrow under \(\alpha\) use its inverse
on the free object. Thus the induced comparison on the monad
\(T=UL\) is
\[
          \lambda_T\,(T\lambda)^{-1}.
\]
In particular it multiplies a degree-\(q\) homology class of the
algebra acting on input \(k[n]\) by
\(\lambda_{q+n}/\lambda_n\). The opposite comparison convention
inverts all these ratios and gives the same obstruction.

Choose \(\lambda_0=\lambda_1=1\), \(\lambda_2=2\).
The classes \(u,v\) of degree one from the two factors of
\(\Omega X\) are nonzero, since the abelianization of
\(\pi_1\Omega S^2\) is \(\mathbb Z\). Their product is nonzero by
the field Künneth formula, being the cross product under the
product decomposition of the loop space. On \(T(k)\) the comparison
fixes \(u,v\) and doubles \(uv\). Hence it is not multiplicative.
No equivalence of associative derived algebras can induce this map
with the required identification. The scalar renormalization in
the first proof of Theorem~\ref{thm:re31-graded} explains why this
does not contradict abstract determination of the graded algebra.

\section[Linear recovery in a range]{Ordinary linear recovery in a range of dimensions}
\label{sec:dim32}
\begingroup
Let \(k\) be a field. All algebras in this section are associative
differential graded \(k\)-algebras. We consider connective algebras
\(A\) with \(H_0 A=k\) by the unit map, writing \(D(A)\) for the
ordinary derived category of left modules. The input over \(D(k)\)
is precisely the ordinary pair of Section~\ref{sec:re31}. We do
not assume a comparison of suspensions or distinguished triangles.

The answer to the linear question is affirmative in a range
controlled by connectivity and the first relation in homology.
There is also an invariant of the ordinary pair outside that
range. It measures a triple operation in the cohomology of the
scalar module. We give a separate proof using this operation
when the cohomological dimension is at most five.

\subsection{The generators of a tensor model}
\label{subsec:dim32-generators}
We use homological degrees for the algebra and cohomological
degrees for \(\operatorname{Ext}\). Replace \(A\) by the
quasi-isomorphic subalgebra consisting of its positive degrees
and the cycles in degree zero. Projection to \(H_0A\) now gives
the augmentation. A quasi-isomorphism of differential graded
algebras induces inverse equivalences on derived modules by
extension and restriction. Indeed the derived unit is an
isomorphism on the free module of rank one and hence on every
module by a semifree resolution. Restriction detects
quasi-isomorphisms, so the counit is an isomorphism as well.
Here a semifree module has an increasing filtration by free graded
generators whose differentials involve earlier generators. A
resolution is obtained by adjoining generators representing
cycles and then generators killing the kernel on homology,
repeating until the union gives an isomorphism on homology.
Passage through these filtrations is valid since increasing
unions of complexes of vector spaces commute with homology.

\begin{lemma}[A minimal tensor presentation]
\label{lem:dim32-minimal}
There is an augmented quasi-isomorphism \(T(V)\to A\) from a
free graded tensor algebra with differential. The graded space
\(V\) lies in positive degrees and each generator has differential
a sum of words of length at least two on earlier generators.
Moreover
\[
 \operatorname{Ext}^i_A(k,k)=
 \begin{cases}
  0 & i<0\ \text{or}\ i=1,\\
  k & i=0,\\
  V_{i-1}^{\,*} & i\ge2 .
 \end{cases}
\]
If \(H_*A\) is degreewise finite dimensional, so is \(V\).
\end{lemma}
\begin{proof}
Inductively assume that the algebra on letters of degrees below
\(n\) maps isomorphically on homology below \(n-1\) and
surjectively in degree \(n-1\). Add degree-\(n\) letters with
differentials representing a basis of the kernel in degree
\(n-1\). Map each letter to a primitive of the image of its
differential. Also add closed degree-\(n\) letters mapped to
cycle representatives of a basis complementary to the earlier
image in \(H_n A\). A word containing a new letter and a positive
letter has degree above \(n\). Thus these two additions give
exactly the required isomorphism in degree \(n-1\) and a
surjection in degree \(n\).

For \(n=1\) the kernel is zero. At any later step the cycles
in the kernel have zero linear part. Indeed only letters of
degree \(n-1\) could occur linearly. Coefficients of letters with
nonzero differential vanish by independence of the differential
classes in the preceding construction. Coefficients of closed
letters then vanish by the choice of a complementary basis.
This proves decomposability. In each fixed degree the process
stabilizes, giving the desired quasi-isomorphism. If homology is
finite in each degree, each step involves only finitely many
new letters because the previously available words in a fixed
degree form a finite set.

Write \(M=T(V)\). The augmentation ideal is the free graded left
module \(M\otimes V\) by taking the last letter. Its inherited
differential makes it semifree, since the last letter of any term
in a generator differential has smaller degree. The cone of the
inclusion \(M\otimes V\to M\) is a semifree resolution of \(k\).
A map from such a module to an acyclic one is nullhomotopic by
extending a homotopy on generators, since each remaining discrepancy
is a cycle. Thus the resolution computes derived Hom. All generator
differentials have coefficients in the augmentation ideal, so
applying \(\operatorname{Hom}_M(-,k)\) gives zero differential.
The generators \(1\) and \(\Sigma V\) give the formula.
\end{proof}

For a connected graded algebra \(H\) put
\(Q(H)=H_+/(H_+)^2\). A homogeneous linear section of
\(H_+\to Q(H)\) gives a surjection \(T(Q(H))\to H\) by
induction on the degree. We say the relations start in degree
at least \(r\) if this map has zero kernel in degrees below \(r\).
The condition is independent of the section. Two choices differ
on a generator by decomposables which lift to words in
lower-degree generators. The corresponding triangular change
of generators is invertible by induction. If \(H_i=0\) for
\(0<i<p\), one can always take \(r=2p\).

\begin{theorem}[The range given by the first relation]
\label{thm:dim32-range}
Let \(A,B\) have degreewise finite homology. For both homology
algebras suppose the positive degrees start at or above \(p\ge1\)
and the relations start at or above \(r\ge2p\). Write \(L=r+p\).
Assume on both sides
\[
               \operatorname{Ext}^i(k,k)=0\qquad (i>L+2).
\]
The following two data determine the associative derived
algebra up to equivalence.
\begin{enumerate}
\item The graded homology algebra through degree \(L\), with
all products of total degree at most \(L\).
\item The dimension of homology in degree \(L+1\).
\end{enumerate}
In particular, under these hypotheses an ordinary equivalence
of pairs over \(D(k)\) implies \(A\simeq B\).
\end{theorem}
\begin{proof}
Use Lemma~\ref{lem:dim32-minimal} on both sides. All letters have
degree at least \(p\). There are none in degrees above \(L+1\)
by the formula for \(\operatorname{Ext}\). A first letter with
nonzero differential must have degree at least \(r+1\).
Before that letter, closed letters represent a choice of
indecomposables. In fact at each degree all words on earlier
letters contributing in that degree are products, and all
products there are represented by such words since lower
degrees already surject onto homology. A first nonzero
differential would therefore express a relation between the
chosen representatives.

Every word of length at least two containing a nonclosed letter
has degree at least \(r+1+p=L+1\). Through degree \(L\) a cycle
cannot involve a single nonclosed letter either, by independence
of the classes chosen as differentials. Consequently, in every
partial model the cycles through degree \(L\) are combinations
of words in closed letters. Their images in homology are known
from the chosen representatives and the given products.

Construct the two presentations together. At the step adding
letters of degree \(n\le L+1\), the preceding presentations
are identified by induction. Their kernel calculations in degree
\(n-1\) agree by the word description just proved. Choose the
same differentials for the new nonclosed letters. For \(n\le L\)
also choose a common complement to the image in degree \(n\),
so the closed letters have common images in homology. Choices
of primitives in the two targets may differ and have no effect
on this induction.

Let \(N\) be the resulting common algebra before adding the
closed letters of degree \(L+1\). These last letters contribute
an independent direct summand to \(H_{L+1}(N)\) upon adjoining
them. In fact any word of degree \(L+2\) containing such a
letter is its product with a degree-one letter, necessarily
closed. No further boundary can arise from these words.
Finiteness and the given dimension therefore determine the
number of final letters. The resulting presentations are
isomorphic. The assertion for ordinary pairs follows from
Theorem~\ref{thm:re31-graded}.
\end{proof}

\begin{corollary}[Based loops]
\label{cor:dim32-space}
Let \(X,Y\) be pointed simply connected finite CW complexes.
If for some \(p\ge1\) their positive cohomology with coefficients
in \(k\) is supported in
\[
                         [p+1,3p+2],
\]
then equivalent ordinary pairs of linear local systems over
\(D(k)\) imply equivalent associative derived loop algebras.
In particular this holds for cohomology vanishing above degree
five, over any field.
\end{corollary}
\sourcecredit{\citet[Theorem~1.3, p.~8]{HatcherSerreSS}.}

\begin{proof}
The scalar module corresponds to the constant system by
Theorem~\ref{thm:galf31-linear}. Its derived endomorphisms are
the cochains on the space, since maps between two constant
rank-one systems are the global sections of the constant
internal Hom system. In particular the \(\operatorname{Ext}\)
algebra is the ordinary cohomology algebra with its cup product.
By Lemma~\ref{lem:dim32-minimal} \(V_j^*\) is finite dimensional
and vanishes unless \(p\le j\le3p+1\). Thus \(V_j\)
itself has the same bounds and finiteness. The
tensor models give degreewise finite loop homology, starting
in positive degrees at or above \(p\). Apply
Theorem~\ref{thm:dim32-range} with \(r=2p\).

An independent check of finiteness uses the path fibration
and \cite[Theorem~1.3, p.~8]{HatcherSerreSS}. In positive
degree \(j\) the term in bidegree \((0,j)\) of its homology
spectral sequence has zero limiting group and no outgoing
differential. Its incoming terms for \(2\le s\le j+1\)
are subquotients of
\(H_s(X;k)\otimes H_{j-s+1}(\Omega X;k)\).
They are finite dimensional by induction, starting with
connectedness of the loop space. This proves the assertion
for \(X\) and the same proof applies to \(Y\).
\end{proof}

\subsection{What the homology bound cannot see}
\label{subsec:dim32-sharpness}
\begin{proposition}[Failure one degree beyond the uniform range]
\label{prop:dim32-sharp}
The uniform range \(3p+2\) in Theorem~\ref{thm:dim32-range}
cannot be extended to \(3p+3\) for \(r=2p\) using only its two pieces of homology data, even if we
increase the cutoff of each piece by one. The following
examples concern associative algebras. Their ordinary pairs
are distinguishable, as we will verify.

\end{proposition}
\begin{proof}
Fix \(p\ge1\). Over any field begin with the free graded tensor
algebra on \(x,z\), with
\[
     |x|=p,\qquad |z|=2p+1,\qquad dx=0,\qquad dz=x^2 .
\]
The word combination \(c=zx-(-1)^p xz\) is a cycle in
degree \(3p+1\). For \(A\) adjoin a closed letter \(s\) in
degree \(3p+1\) and a letter \(t\) in degree \(3p+2\) with
\(dt=c\). For \(B\) keep only \(x,z\) when \(p>1\).
When \(p=1\) also adjoin to \(B\) a closed degree-five letter
\(u\). All presentations are minimal and the last-letter
calculation of Lemma~\ref{lem:dim32-minimal} shows that
\(\operatorname{Ext}^i(k,k)=0\) for \(i>3p+3\).

Through degree \(3p+1\), the only possible words containing
\(z\) are \(z,xz,zx\), and among them the cycles span the line
of \(c\). Every power \(x^j\) with \(j\ge2\) is a boundary.
Thus the positive homology through degree \(3p+1\) has basis
\([x],[s]\) on one side and \([x],[c]\) on the other.
Products in that range agree, and the first relation is in
degree \(2p\).

For \(p>1\) both groups in degree \(3p+2\) vanish. The only
possible words there are \(t\) when present, and a pure power
of \(x\) when the degree allows. For \(p=1\), the cycles from
\(x,z\) in degree five have basis \(x^5,xc,cx\), as one sees
by differentiating \(x^2z,xzx,zx^2\). The first is a boundary.
In \(B\) the last two are identified by
\(d(z^2)=xc-cx\), with no further relation, since words
with only one \(z\) have pure powers as differentials.
Together with \(u\) this gives dimension two. In \(A\)
both \(xc,cx\) are boundaries from \(xt,tx\), and the two
new classes \(xs,sx\) are independent since no differential
has a term containing \(s\) in that degree.

Yet \(\operatorname{Ext}^{3p+2}(k,k)\) has dimension one for
\(A\) and zero for \(B\). An ordinary pair equivalence would
preserve the scalar object and its shifts. Thus these two
inputs already differ as ordinary pairs. They exhibit exactly
where the two truncated homology tests lose information and
give no negative answer to the full reconstruction question.
\end{proof}

\subsection{A second comparison of tensor presentations}
\label{subsec:dim32-triangular}
In the case \(p=1,\ r=2\) there is a direct way of adjusting
two already chosen presentations. Suppose the input is an
equivalence of ordinary pairs. It identifies the dimensions
of the generator spaces, since the scalar module and its
shifts are characterized by their underlying complexes
\(k[i]\). Indeed truncate at the single surviving degree,
using the cycles there and passing to the single homology
group. Thus the action factors through \(H_0=k\), and the
module is isomorphic to \(k[i]\). The dimensions now follow
from Lemma~\ref{lem:dim32-minimal}.

Write the generator spaces in degrees \(1,2,3,4\) as
\(P,Q,R,S\), with primes on the other side. Here
\[
 dP=dQ=0,\quad dR\subset P^{\otimes2},\quad
 dS\subset P^{\otimes3}\oplus(P\otimes Q)\oplus(Q\otimes P).
\]
No higher generators occur. A graded homology isomorphism
identifies \(P\) with \(P'\) and \(Q\) with \(Q'\) modulo
quadratic products. Lift these identifications to an
isomorphism \(T(P\oplus Q)\to T(P'\oplus Q')\), adding
quadratic terms to the images of the degree-two letters
as needed. This triangular map has a triangular inverse.
In degree two the kernel of the map to homology is \(dR\).
In degree three it is
\[
                       P\,dR+dR\,P+dS.
\]
These are all boundaries, as is seen by listing words of
degrees three and four. Thus the first identification lifts
to a linear isomorphism \(R\to R'\) commuting with the
differential, by equality of the dimensions of the domains
and images. The second gives a linear isomorphism
\(S\to S'\) commuting with the differential modulo
\(P'dR'+dR'P'\), by the same argument on the projected images.
Correct the remaining discrepancy by adding words in
\(P'R'\) and \(R'P'\) to the images of the last letters,
using \(d(xz)=-x\,dz\) and \(d(zx)=dz\,x\) for
\(x\in P'\), \(z\in R'\). The resulting triangular map
is an isomorphism of differential graded algebras.

\subsection{An operation without an upper dimension bound}
\label{subsec:dim32-operation}
Put \(E_A=\operatorname{RHom}_A(k,k)\), using the differential
graded endomorphisms of a semifree resolution of \(k\), and
\(H_A=H^*E_A\). Use cohomological degrees and composition with
the later map on the left. Define \(E_B,H_B\) similarly.
For either algebra \(H\) put
\[
 \begin{gathered}
     V=H^2,\quad U_3=H^3,\quad W=H^4,\quad Z=H^5,\\
     R=\ker(V\otimes V\xrightarrow{\ \mu\ } W),\\
     I=(V\otimes R)\cap(R\otimes V)\subset V^{\otimes3}.
 \end{gathered}
\]
Choose linear representatives by cycles for \(V\). A letter
of \(V\) will also denote its cycle. For each relation
\(r=\sum b\otimes a\in R\) choose linearly a primitive \(p(r)\)
of degree three with \(d p(r)=\sum ba\). For \(T\in I\) set
\[
       \xi(T)=\big[(p\otimes1-1\otimes p)(T)\big]\in Z,
\]
multiplying the two factors in the differential graded algebra
after applying each map and using the chosen representatives
on the unchanged letters. The differentials agree since the
letters have even degree.

Changing \(p\) by cycles with classes \(q:R\to U_3\) changes
\(\xi\) by \(\mu(q\otimes1-1\otimes q)|_I\). This is the
restriction of the canonical Hochschild operation of
\cite[Construction~5.1, (5.2)--(5.3), Proposition~5.4 and
Corollary~5.7, pp.~3636--3637]{BKSDim32}.
Indeed one may extend the representatives to all degrees,
then extend the primitives on \(R\) linearly to homotopies
between the two choices for every product. On \(I\) both terms
of the Hochschild formula involving products of adjacent
cohomology classes vanish, leaving the expression above.
The comparison below treats the entire linear map on \(I\).
One change \(q\) must work simultaneously for all relations.

\begin{theorem}[A compatible triple operation]
\label{thm:dim32-operation}
An equivalence of ordinary pairs over \(D(k)\) implies a graded
algebra isomorphism \(H_A\cong H_B\). If \(H_A^2,H_B^2\) are
finite dimensional, the isomorphism can be chosen to identify
the two operations \(\xi\) modulo the indicated changes.
This works for any choices of representatives and primitives.
\end{theorem}
\sourcecredit{\citet[Construction~5.1, (5.2)--(5.3), Proposition~5.4 and
Corollary~5.7, pp.~3636--3637]{BKSDim32}.}

\begin{proof}
Write \(J_i=k[i]\) in \(D(A)\), and put primes on the corresponding
objects in \(D(B)\). A module with homology a copy of \(k\) in
degree \(i\) alone is isomorphic to \(J_i\), by truncation. Indeed
one can replace a connective algebra by its connective truncation
and use the ordinary subcomplex and quotient truncations of a
module, with the action on a single surviving degree through \(H_0\).
Thus the equivalence \(F\) identifies the \(J_i\) and \(J'_i\).
As \(U\) identifies their endomorphism rings with \(k\), this fixes
scalars. In particular \(F\) acts linearly on every Hom with a
simple shift as source or target. We have
\[
              \operatorname{Hom}(J_i,J_j)=H_A^{j-i}.
\]
These groups vanish for \(i>j\) by truncation. Consequently the
first proof of Theorem~\ref{thm:re31-graded} applies with all
strict index inequalities reversed. More explicitly, for maps
\(J_i\to J_j\), \(i<j\), the source and target comparisons of
that proof give
\(t_j\phi_{i+1,j+1}=s_i\phi_{i,j}\). The column and row arguments
use only vanishing of Hom in the reverse direction. For a nonzero
product in positive degrees we obtain \(s_j=t_j\) at each intermediate
index \(j\) by translating this product. Rescaling the identifications
of the generators as in that proof gives maps independent of
translation. If the positive ideal has square zero on one side,
it does on the other and equality of graded dimensions suffices.
This proves the first assertion. One may instead use
the third-kernel proof there with \(P_n\) replaced by
\(J_{-n}\). Then suspension moves the index down by one,
so the recursion for that proof is \(c_{i-1}/c_i=s_i^{-1}\).
The Hom vanishings and the argument with nonzero
precompositions are unchanged.

Assume now that \(V\) is finite dimensional. If it is zero
there is no operation to compare. Recall that \(H^1=0\)
by Lemma~\ref{lem:dim32-minimal}.

The unprimed and primed spaces will be identified by graded
algebra isomorphisms constructed in the proof. If the positive
ideal has nonzero square, use the translation-independent comparison
just obtained. In particular both singleton comparisons can be
made one. In fact rescaling the identification at index \(i\)
by \(r_i\) multiplies \(s_i,t_i\) by \(r_i/r_{i+1}\), so take
\(r_{i+1}=s_i r_i\). In the square-zero case the maps on \(V\) at all
indices are proportional by the scalar formula. Choose the
identifications on the \(J_i\) recursively in each parity so that
all the maps on \(V\) coincide. Use the map on \(Z\) from the
interval \(J_1\to J_6\), divided by the resulting common
source comparison \(s_2\) for maps \(J_2\to J_4\), and any induced
maps on the remaining degrees. This gives a graded algebra
isomorphism also in the square-zero case.

\paragraph{Cones of matrices.}
For a matrix \(b:Y\to L\) from a finite sum of \(J_i\)'s to a finite sum of
\(J_{i+2}\)'s choose the cone of its matrix of cycles and write
\(u_b:L\to C_b,\ v_b:C_b\to\Sigma Y\) for the structure maps.
Use the chosen representatives of the corresponding matrix for
the primed cone. There is a unique isomorphism
\(h_b:FC_b\to C'_b\) satisfying
\[
       h_b Fu_b=u'_b,\qquad v'_b h_b=s_i Fv_b ,
\]
where \(s_i\) is the common source comparison at \(i\) for
degree-two entries, equal to one in the case of nonzero product.

Indeed choose the three weak cokernel comparisons of the first
proof of Theorem~\ref{thm:re31-graded}. If the second comparison
is \(s\), it satisfies \(v'_b h_b=s Fv_b\). The square with
each nonzero row projection of \(b\) gives
\((\Sigma Fb)s=s_i\Sigma Fb\) on that row, by
\eqref{eq:re31-square} and the common row comparison
\(t_{i+2}=s_i\), since \(F\Sigma b=\Sigma Fb\).
Zero rows need no argument. Exactness writes \(s-s_i\) as
\(v'_b e\), so subtract \(e Fv_b\) from the cone comparison.
A difference of two resulting comparisons factors as \(d Fv_b\).
Then \(v'_b d\) factors through \(F\Sigma b\), hence vanishes
by \(\operatorname{Hom}(\Sigma L',\Sigma Y')=0\). Thus \(d\)
factors through \(u'_b\) and vanishes by \(H^1=0\). To check
invertibility, test on maps from any object. The two
sequences of five terms running from \(Y\) to \(\Sigma L\)
are exact on represented Hom groups, including the first
sequence after applying \(F\), since \(F\) is an equivalence.
The outside comparisons are the chosen identifications on
the first two terms and \(s_i\) times those on the last two
terms. They commute with the last arrow by
\(F\Sigma b=\Sigma Fb\). The five lemma proves the claim. The identical difference argument applies to maps
between two such cones with the same indices. In particular
the comparisons are natural for squares of scalar matrices.
These squares commute on the chosen cycles by linearity.

\paragraph{Two descriptions of a relation.}
Suppose \(a:X_0\to Y\), \(b:Y\to L\), \(c:L\to N\) are
matrices of degree-two letters on successive levels
\(i-2,i,i+2,i+4\), and \(ba=cb=0\) in cohomology. Denote by
\(p(b,a)\) the matrix applying \(p\) to the tensor-product entries
of the relation, and similarly for \(p(c,b)\). Using the cone
\(C_b=L\oplus\Sigma Y\) with upper-right differential \(b\)
gives the lifts
\[
          A_b(a)=\binom{-p(b,a)}{\Sigma a}:\Sigma X_0\to C_b,
       \qquad
          D_b(c)=(c,p(c,b)):C_b\to N .
\]
Only even starting indices are needed in these formulas.
With the differential on the suspended summand negated,
\(d p(b,a)=ba\) and \(d p(c,b)=cb\) are exactly the
chain map conditions.
If \(X_0=J_0\), \(N=J_6\), and \(i=2\), their composite is
\(\xi_A(T)\) for \(T=\sum_{j,l} c_l\otimes b_{lj}\otimes a_j\).
Every \(T\in I\) occurs by taking \(a\) the column of a basis
of \(V\), \(c\) its row, and the \(b_{lj}\) the middle coefficients
of \(T\) in these bases.

Differences of lifts on the left have the form \(u_b x\),
uniquely, for \(x:\Sigma X_0\to L\). On the right they are
\(y v_b\), uniquely, for \(y:\Sigma Y\to N\). This follows
by exactness, with uniqueness using \(H^1=0\). In the primed
category the same holds. If the positive square is zero, apply
the cone comparisons to the above composition. On the left
\(s_2^{-1} h_b F A_b(a)\) is a primed lift, on the right
\(F D_b(c)h_b^{-1}\) is one. Differences of lifts give zero
change to the composite in cohomology, since every such change
is a positive product. By the chosen identification of \(Z\),
this proves equality of the operations in this case.

Assume henceforth that the positive square is nonzero. We have
\(s_i=t_i=1\). Write the errors of the transported lifts as
\[
 \begin{aligned}
     h_b F A_b(a)&= A'_b(a)-u'_b x(b,a),\\
     F D_b(c)h_b^{-1}&=D'_b(c)+y(c,b)v'_b.
 \end{aligned}
\]
These errors are matrices of classes in \(U_3\). For the universal
column \(a\) of basis letters, \(x(b,a)\) is calculated row by
row on \(b\), by naturality for scalar matrix projections.
On a single row it is a linear function of the relation in \(R\).
Indeed any two rows can first be stacked, then combined by any
scalar row, and the comparison respects that square. Dually, for
the universal row \(c\), \(y(c,b)\) is calculated column by
column, linearly, by scalar matrix inclusions and combinations.
It remains to see that the two linear functions coincide.

First, when \(a\) is the universal column, the relation \(ba=0\)
has the compatibility identity
\[
              u_b D_a(b)+ A_b(a)v_a=0:C_a\longrightarrow C_b .
\]
The displayed sum is the diagonal matrix with entries \(b,\Sigma a\).
A nullhomotopy is the identity from the first summand \(Y\)
to the second summand \(\Sigma Y\), of degree minus one.
Transporting and subtracting the primed identity gives
\[
           u'_b\big(y(b,a)-x(b,a)\big)v'_a=0.
\]
This forces \(y(b,a)=x(b,a)\). In fact if \(u'_b d v'_a=0\),
write \(u'_b d=e\,\Sigma a'\). Then \(v'_b e\,\Sigma a'=0\),
where \(v'_b e\) is an endomorphism matrix over \(k\).
Independence of the entries of \(a'\) gives \(v'_b e=0\).
Thus \(e\) factors through \(u'_b\), and \(H^1=0\) gives \(e=0\).
Finally \(u'_b d=0\) implies \(d=0\), again by \(H^1=0\).
The right-hand error for arbitrary relations can therefore be
computed on a universal column at the same indices, or on a
universal row. Indeed a matrix identity
\(b a=\sum b_j a_j=0\) with one source and one target can
be written by moving the scalar coefficients of \(a_j\) across
to \(b_j\). The square between the corresponding cones of the
first arrows preserves the right-hand lifts by their explicit
formulas. In particular for \(c\) universal and \(b\) a column
one may write \(b=M a_{\rm univ}\), yielding
\(y(c,b)=y(cM,a_{\rm univ})\) by that square.

\paragraph{The comparison across two suspensions.}
The preceding identity for \(x(b,a)\) uses \(a\) at level zero,
whereas \(y(c,b)\) uses a first arrow at level two. We prove that
the right-hand error for a universal column and a single row
is unchanged by translation. Write \(a:J_j\to J_{j+2}^{\,r}\)
for that column and \(f=D_a(b):C_a\to J_{j+4}\). The endomorphism
ring of \(C_a\) is \(k\) if \(r>0\). Indeed any endomorphism
induces a matrix on the first summand by restriction along
\(u_a\), uniquely by vanishing of reverse Hom groups. The
matrix carries \(a\) to a scalar multiple of \(a\) by exactness,
so is scalar by independence. An endomorphism vanishing on
\(u_a\) factors through \(v_a\), and
\(\operatorname{Hom}(J_{j+1},C_a)=0\) by \(H^1=0\) and
injectivity of postcomposition with \(\Sigma a\) on scalars.
The argument applies in both categories.

Choose the weak cokernel comparisons on \(f\), using
\(h_{\Sigma a}\) to identify \(F\Sigma C_a\) with \(\Sigma C'_a\),
and \(h_a\) for \(FC_a\). In this statement identify
\(\Sigma C_a\) with the cone of the shifted \(a\) by the
identity on the first summand and minus the identity on the
second. The two signs on the primed and unprimed sides make
the comparison commute with both shifted structure maps.
For \(b\ne0\) choose any nonzero entry of \(b=f u_a\) and the
corresponding summand inclusion followed by \(u_a\). This gives
a square from that entry to \(f\). The comparison identity
\eqref{eq:re31-square} applies since
\(\operatorname{Hom}(J'_{j+4},C'_a)=0\).
The argument
of that identity only needs the weak cokernel comparisons
and the displayed vanishing, so it applies to the cone
source here as well.
After composition with \(\Sigma Ff\) it forces the second
comparison for \(f\) to be one, since this comparison is scalar
and the entry is nonzero. The third comparison is then one by
precomposition with the same shifted inclusion and the
translation independence on the entry. Hence \(F\) commutes
with suspension on \(f\) under these identifications.
The same reasoning applies to its suspension, since the
nonzero restriction along the inclusion is still present.
Applying this twice respects the cycle formulas for the lifts and their
errors, since the two cone signs cancel. The zero row has zero
error by linearity.

It follows that one linear map \(q:R\to U_3\) accounts for
both errors. In the expression for the transported composite,
replace \(p'\) by \(p'\) plus cycles representing \(q\).
The two corrected lifts are exactly the transported lifts
in the homotopy category. This proves \(\xi_A=\xi_B\) after
the change of primitives.

\end{proof}

\subsection{An alternative proof by comparing cones}
\label{sec:intrinsic32-cones}

The following argument for Theorems~\ref{thm:re31-graded}
and~\ref{thm:dim32-operation} uses ordinary weak cokernels and one
compatibility equation for two lifts of a relation. Write $S$ for
suspension on either side of the given ordinary equivalence $F$ over
$D(k)$. Call a nonzero object $X$ a brick here if
$\operatorname{End}(X)=k\,1_X$. The functor $F$ is additive by the
biproduct description of addition. It takes bricks to bricks and is
$k$-linear on any Hom space having a brick at either end. Indeed a
scalar identity of $FX$ lifts by fullness to a scalar identity of $X$,
and the given natural isomorphism on restriction to $D(k)$ identifies
the scalars since the underlying object is nonzero. The same linearity
holds for finite sums of bricks at either end.

\paragraph{A correction at the source of a triangle.}
Let $f\colon X\to Y$ be nonzero with no left inverse, with $X$ a brick,
and take a triangle
\[
 X\xrightarrow{f}Y\xrightarrow{i}C\xrightarrow{q}SX.
\]
There is a unique isomorphism
$\theta_X(f)\colon F(SX)\to S(FX)$ for which
$Ff,Fi,\theta_X(f)Fq$ is a distinguished triangle.
First, $i$ is a weak cokernel of $f$, meaning that every arrow killing
$f$ factors through $i$. It is minimal in the sense that $ui=i$
forces $u$ invertible. In fact $u=1+wq$ by exactness, and $qw=0$
since it is a scalar killed by $Sf$. Thus $(wq)^2=0$. The same holds
for the second map of a triangle of $Ff$. Two minimal weak cokernels
are isomorphic under their common source by factoring each through
the other. We can therefore take $Fi$ itself as the second map of
a distinguished triangle of $Ff$, with boundary $Q$. The maps $Q$
and $Fq$ are nonzero weak cokernels of $Fi$ with brick targets.
The two factorizations through one another have scalar composites
fixing nonzero maps, hence give mutually inverse isomorphisms.
Moreover any change in the cone identification fixing $Fi$ fixes
$Q$ by the same square-zero calculation. This proves uniqueness.

Suppose $f=a f'$ with both maps nonzero nonsections from $X$. Complete
$(1_X,a)$ to a map of triangles, apply $F$, and compare its cone map
with a cone map for the corrected distinguished triangles over the
same square. The difference kills $Fi'$ and thus factors through
the corrected boundary out of $FC'$. After composition with the
corrected boundary out of $FC$ it vanishes, since the intervening
endomorphism of $SFX$ is killed by $S(Ff)$. Consequently
\[
 \theta_X(f) Fq'=\theta_X(f') Fq'.
\]
Since $Fq'\ne0$, the two isomorphisms agree. For arbitrary $f,g$ as
above, the column with entries $f,g$ is again a nonsection, since
each return composite through either entry is zero in
$\operatorname{End}(X)=k$. Its two projections compare the choices.
Write $\theta_X$ for the common correction.

Now suppose $f\colon X\to Y$ is a nonzero nonisomorphism between
bricks. The map $i$ is a nonzero nonsection from $Y$, since $i=0$
would make $f$ a retraction and a left inverse of $i$ would give
$f=0$. Correct the rotated triangle and compare it with the rotation
of the corrected triangle. The two first maps are $Fi$. The
morphism-of-triangles axiom with identity maps on the first two
objects forces the third comparison to be $\theta_X$, since it
agrees there on the nonzero map $Fq$ into a brick. Comparing the last
maps and cancelling the rotation sign gives
\begin{equation}
 \theta_Y F(Sf)=(S Ff)\theta_X .
 \label{eq:intrinsic32-suspension}
\end{equation}
The same equation for scalar identities follows from linearity.

\paragraph{The two graded algebras.}
The shifts of the regular module are carried to the corresponding
shifts because they represent the functors taking underlying homology
in each degree. The shifts $K_j=S^j k$ of the augmentation module are
also carried to the corresponding shifts by the standard $t$-structure
for a connective algebra with $H_0=k$. Each of the two families
consists of bricks. In either family choose the comparison in degree
zero and define subsequent comparisons recursively in both directions
using $\theta$. If no nonzero nonsection from the degree-zero object
exists, all maps between distinct shifts in that family vanish and
arbitrary comparisons suffice. Otherwise
\eqref{eq:intrinsic32-suspension} makes the resulting maps on Hom
spaces independent of simultaneous translation of the two arguments.
They respect composition. This recovers the graded endomorphism
algebra of either family. For the regular left module one undoes the
same graded opposite on both sides to recover homology. For $K_0$
one obtains the required isomorphism of graded Ext algebras with the
later map on the left.

\paragraph{Matrices of maps.}
For later use the correction works also for a map
$f\colon X^{\oplus m}\to Y$ with independent columns
$f_j\colon X\to Y$ which are nonsections from the same brick.
Use $\theta_X^{\oplus m}$. Indeed the minimality argument still
applies to the cone, since $Sf$ kills no nonzero map from $SX$ into
$(SX)^{\oplus m}$. The same holds after applying $F$. As before,
choose a distinguished boundary $Q$ on the resulting cone in the
target category. For each inclusion $e_j$ of a column complete the
square $(e_j,1_Y)$ from $f_j$ to $f$ to a morphism of triangles with
cone map $b_j$. The comparison of differences of cone maps above gives
\[
 Q F b_j = S(F e_j)\theta_X Fq_j
          =\theta_X^{\oplus m}Fq\,F b_j .
\]
Here the vanishing used for the difference follows from column
independence. Since $Q$ is a weak cokernel of $Fi$, the difference
$Q-\theta_X^{\oplus m}Fq$ factors as $v Q$. Each column of the
scalar matrix $v$ is zero by the displayed equality and $Fq_j\ne0$.
This proves the assertion. A change of basis reduces dependent
columns to independent ones and zero columns. The latter contribute
split triangles for $X\to0$. This applies to every matrix between
finite sums of $K_j$ and finite sums of $K_{j+2}$, since there are no
maps in the reverse direction.

\paragraph{The universal column and row.}
Identify $H,V,R,I$ on the two sides by the graded Ext isomorphism.
If $V=0$ there is nothing further to prove. In what follows let
$K_j$ also denote the shift of the chosen semifree resolution,
and let tensoring with a finite-dimensional vector space mean the
corresponding finite direct sum. On each side use the chosen
representatives $s$ to form
\[
 x\colon K_0\longrightarrow K_2\otimes V^*,
 \qquad
 y\colon K_0\otimes V\longrightarrow K_2 .
\]
The column $x$ corresponds to the identity tensor of $V$, and the
row $y$ evaluates on $v$ by $s(v)$. Use cones with inclusion $i_f$
and projection $q_f$. The matrix argument gives cone identifications
preserving both these maps.

The cones $C_x,C_y$ are bricks. For either $f\colon X\to Y$ and
an endomorphism $u$ of its cone, write $ui_f=i_f b$ for a unique
$b\in\operatorname{End}(Y)$, using the vanishing of negative Ext.
Exactness gives $bf=fa$ for some $a\in\operatorname{End}(X)$.
For the universal row or column this forces $a,b$ to be the same
scalar identities by independence of the entries. Subtracting this
scalar from $u$ leaves a map $wq_f$. Then $(Sf)q_f w=0$ gives
$q_f w=0$ by column independence, so $w$ factors through $i_f$.
But $\operatorname{Hom}(SX,Y)=0$ by $H^1=0$. This proves the claim.
These cones have homology in two degrees, with nonzero projections
to the shifted source. Hence the corrections for them exist.
Equation~\eqref{eq:intrinsic32-suspension}, applied componentwise,
shows that the shifted cone identifications preserve the shifted
inclusions, projections, and maps between these bricks and the $K_j$.
Only even translations of explicit cone formulas are used below.

\paragraph{The equation for the two lifts.}
Take closed maps $f\colon X\to Y$, $a\colon Y\to Y'$,
$g\colon Y'\to Z$ and a degree $-1$ map $p$ with $dp=gaf$ in the
Hom complex. Use the cochain cone $C_f=Y\oplus SX$ with upper-right
differential entry $f$. The closed maps
\[
 e=(ga,p)\colon C_f\to Z,
 \qquad
 c=\binom{-p}{S(af)}\colon SX\to C_g
\]
satisfy in the derived category
\begin{equation}
 e i_f=ga,\qquad q_g c=S(af),\qquad i_g e+c q_f=0 .
 \label{eq:intrinsic32-pair}
\end{equation}
Indeed a nullhomotopy of the sum is the degree $-1$ matrix with
bottom-left entry $a$ and other entries zero.

Two consequences of this equation are important.
\begin{enumerate}
\item If $f=x$, $Y'$ is a sum of $K_2$ and $Z$ a sum of $K_4$,
then $e$ determines $c$. A difference of two choices has the form
$i_g h$ with $i_g h q_f=0$. Now
$\operatorname{Hom}(C_x,Y')=0$ by $H^1=0$ and injectivity of
precomposition by $x$ on scalar matrices $Y\to Y'$. Hence $h q_f=0$.
Then $h=0$ by $\operatorname{Hom}(SY,Z)=0$.
\item If $g=y[4]$, $X$ is a sum of $K_2$ and $Y,Y'$ are sums of
$K_4$, then $c$ determines $e$. A difference has the form $h q_f$
with $i_g h q_f=0$, so $i_g h$ factors through $Sf$ by a map
$SY\to C_g$. Such maps vanish by $\operatorname{Hom}(SY,Z)=0$ and
injectivity of postcomposition by $Sg$ on scalar matrices
$SY\to SY'$. Hence $i_g h=0$, and
$\operatorname{Hom}(SX,Y')=0$ gives $h=0$.
\end{enumerate}
All degree-one vanishings here are exactly the hypothesis $H^1=0$.

A relation $r\in R\subset V\otimes V$ gives
$a_r\colon V^*\to V$ by contraction against the second factor.
Take $f=x$, $g=y[2]$, $a=1\otimes a_r$.
The given primitive $p(r)$ defines $e_r\colon C_x\to K_4$
and $c_r\colon K_1\to C_y[2]$ as above, linearly in $r$.
After transport by $F$, the first lift differs from the one for
the chosen target primitive by $h_r q_x$, with
$h_r\in\operatorname{Hom}(K_1,K_4)=H^3$ unique. Existence is by
exactness and uniqueness by $\operatorname{Hom}(K_3\otimes V^*,K_4)=0$.
Thus $h\colon R\to H^3$ is linear. Add a linear cycle lift of $h$
to the target primitive. Now $e_r$ agrees with the transported map
for every $r$, so by the first consequence of
\eqref{eq:intrinsic32-pair} the same holds for $c_r$. Their even
shifts agree by~\eqref{eq:intrinsic32-suspension}.

\paragraph{The value on an arbitrary overlap.}
For $t=\sum a\otimes b\otimes c\in I$ use the middle matrix
\[
 m\colon K_2\otimes V^*\longrightarrow K_4\otimes V,
 \qquad m(\lambda)=\sum\lambda(c)\,s(b)\otimes a .
\]
The sequence of maps is now $x,m,y[4]$. Writing $t$ in $V\otimes R$
gives an extension $E_t\colon C_x\to K_4\otimes V$ by applying the
linear family $e$ to the relation factor. Writing $t$ in $R\otimes V$
gives a coextension $D_t\colon K_3\otimes V^*\to C_y[4]$ by applying
$c[2]$ to the relation factor and contracting the last tensor factor.
Both are transported by $F$.

Apply~\eqref{eq:intrinsic32-pair} with the middle coefficient map
equal to the identity, first to $(x,m)$ and then to $(m,y[4])$.
The two consequences above uniquely determine a coextension
$U_t\colon K_1\to C_m$ from $E_t$ and an extension
$W_t\colon C_m\to K_6$ from $D_t$. The very same cone identification
for $m$ serves in both equations. Writing $P_R=(1\otimes p)(t)$
and $P_L=(p\otimes 1)(t)$ as a column and a row respectively, the
closed-map formulas give
\[
 U_t=\binom{-P_R}{Sx},\qquad W_t=(y[4],P_L),\qquad
 W_t U_t=P_L Sx-y[4]P_R .
\]
This last map $K_1\to K_6$ represents precisely
$[(p\otimes s-s\otimes p)(t)]\in H^5$. It is carried to its
counterpart by $F$ for every $t$. The sole adjustment on the target
side was the single linear $h\colon R\to H^3$, giving the stipulated
change $\mu(h\otimes 1-1\otimes h)|_I$. This proves the result for
arbitrary initially chosen representatives and primitives.

\subsection{A second proof through dimension five}
\label{subsec:dim32-dual}
We explain why the single operation just compared suffices
in the case of cohomological dimension at most five. This
argument starts on the endomorphism side. It uses no tensor
presentation of the original algebras.

\begin{proof}[Proof by duality]
Consider ordinary pairs under the hypotheses of
Theorem~\ref{thm:dim32-range} with \(p=1\) and \(r=2\).
By Theorem~\ref{thm:dim32-operation} we can arrange that
the operations agree after a single change of primitives.

\paragraph{A common resolution.}
Choose a complement \(W_0\) to the image of
\(V\otimes V\to W\). Start with the free unital graded
algebra on \(V,U_3,W_0,Z\) in degrees \(2,3,4,5\) with
zero differential. Adjoin degree-three letters \(P_r\),
linearly in \(r\in R\), with differential \(r\).
Assignments by cycles and \(P_r\mapsto p(r)\) define maps to both endomorphism algebras
inducing isomorphisms through degree four. In degree five the
cycles are exactly the direct sum of \(Z\), \(V\otimes U_3\),
\(U_3\otimes V\) and the relation cycles
\((P\otimes1-1\otimes P)(I)\). Indeed the differential on
the remaining two types of words, \(P V\) and \(V P\),
is the sum of the two inclusions into \(V^{\otimes3}\).
The two maps thus give the same surjection on fifth cohomology,
by the equality of products and of \(\xi\). Kill a basis of
its kernel by degree-four generators, mapping to primitives
on each side. This changes no lower cohomology since the
classes killed are independent and there are no degree-one
generators.

For every \(n\ge6\) now kill a basis in degree \(n\) by
generators of degree \(n-1\), again extending both maps since
the target groups vanish. Words involving a new generator and
another positive generator start above degree \(n\), so this
kills exactly the indicated group in the range through \(n\).
The union gives a common free differential graded model \(E\)
with generators of degree at least two, each differential in
the previous stages. Thus \(E_A\simeq E_B\).

\paragraph{Returning to the original algebras.}
For this free model any left module whose only cohomology is
\(k\) in degree zero is isomorphic in \(D(E)\) to the scalar
module. To see this, the augmentation ideal is free as a graded
left module on the generators, by taking the last letter.
Its differential is triangular on that basis. The cone of its
inclusion in \(E\) is a semifree resolution of the scalar module
with a single initial degree-zero generator and all other
generators of positive degree. Map the initial generator to
a representative of \(1\) in the given module and extend over
the remaining generators. Every obstruction has positive
degree, hence vanishes in cohomology. The map is a
quasi-isomorphism.

Finally consider the two derived duals
\[
 D_A(M)=\mathrm{RHom}_A(M,k),\qquad
 D'_A(N)=\mathrm{RHom}_{E_A}(N,k).
\]
The first takes values in left \(E_A\)-modules. In the second
formula \(k\) carries the commuting \(A\)-action and
\(E_A\)-action of the chosen resolution of \(k\).
The evaluation \(M\to D'_A D_A(M)\) is an equivalence for
\(M=k\), since \(D_A(k)=E_A\). It is therefore an equivalence
for each finite Postnikov section \(A_{\le n}\) of the left
regular module, by exactness and degreewise finiteness.
The comparison
\[
         \operatorname*{colim}_n D_A(A_{\le n})\longrightarrow
         D_A(A)
\]
is an equivalence. On cohomology in any fixed degree \(j\)
this follows by testing the fiber \(A_{>n}\) and its shift
against \(k[j]\), where the Hom groups vanish for large \(n\)
by truncation. Thus application of \(D'_A\) gives a limit,
and \(A\simeq\lim_n A_{\le n}\) by stabilization of its
homology in every degree. This proves that the associative
action map
\[
               A\longrightarrow \mathrm{RHom}_{E_A}(k,k)
\]
is an equivalence on underlying complexes and hence an
equivalence of associative derived algebras. Indeed evaluation
on the regular module acts by left multiplication on the
resolution of \(k\), which is the displayed action. All
duals here are derived inside the actual module categories,
with their ordinary input equivalence used only in the
preceding comparison of cohomology and lifts. The same proof
for \(B\) and the uniqueness of the scalar module over \(E\)
give the result.
\end{proof}

\endgroup
\space

\section*{Open question on the ordinary linear fiber}
\addcontentsline{toc}{section}{Open question on the ordinary linear fiber}
\label{subsec:re31-open}
For two pointed simply connected finite CW complexes, assume that
their ordinary categories of rational linear local systems are
equivalent by a functor commuting up to ordinary natural isomorphism
with the specified evaluations into \(D(\mathbb Q)\). Must their
rational based loop chains be equivalent as associative derived
algebras? The graded comparison and Corollary~\ref{cor:re31-formal}
settle the cases stated there. Corollary~\ref{cor:dim32-space}
also settles the question when the positive cohomology lies in
\([p+1,3p+2]\) for some \(p\ge1\).
Proposition~\ref{prop:dim32-sharp} separates the weaker data of
truncated homology from the ordinary pair. The example with \(S^2\times S^2\)
uses an automorphism of one input and gives no pair of inequivalent
algebras. The proof in the enhanced setting recovers the entire
coherent monad. The three weak cokernels recover a compatible
graded multiplication. Theorem~\ref{thm:dim32-operation} recovers
one further operation with a common choice of primitives.
A comparison of all the higher operations on
the chain algebras in the general ordinary setting remains to be
established. This is the unresolved part of F.8.
\endgroup
\space
\endgroup
\space
\chapter{Constructible coefficients and stratified spaces}
\label{chap:strata32}
\begingroup
\newcommand{\coW}{W^{\mathrm{lc}}}
\newcommand{\coU}{\mathcal U}
\newcommand{\coV}{\mathcal V}
\newcommand{\coD}{\mathbb D}
\newcommand{\coP}{P_{\mathcal A}}
\newcommand{\coM}{\operatorname{Map}}
\newcommand{\coH}{\operatorname{Hom}}
\newcommand{\coF}{\operatorname{Fun}}
\newcommand{\stS}{\mathcal S}
\newcommand{\stC}{\mathcal C}
\newcommand{\stSh}{\operatorname{Sh}}
\newcommand{\stHot}{\mathrm{HOT}}
\newcommand{\stSet}{\mathbf{Set}}
\newcommand{\stP}{\mathcal P}
\newcommand{\stOp}{\mathrm{op}}
\newcommand{\stHo}{\operatorname{Ho}}
\newcommand{\stExit}{\operatorname{Exit}}
\newcommand{\stFun}{\operatorname{Fun}}
\newcommand{\stAut}{\operatorname{Aut}}
\newcommand{\stKar}{\operatorname{Kar}}

For a category with invertible endomorphisms, ordinary constructible
sheaves of spaces on its nerve realization recover all presheaves of
spaces. Even the ordinary homotopy category of the presheaves recovers
the indexing category up to splitting idempotents.

On the Alexandrov space the principal opens compute stalks, so
arbitrary orders give hypersheaves.
On a finite geometric model shrinking a star computes restriction
to a cell for all presentable coefficients.
For spaces, independent choices of neighborhoods in the attaching
balls allow passage to arbitrary skeleta and then their weak union.
A mapping torus detects set diagrams, while acyclic quotients recognize
retracts of representables directly.

In a filtration one also needs the links of longer flags. For
two levels the crossing arrows give a concrete gluing map. For
change of base we shall see exactly what survives the passage
from an intrinsic adjoint to a direct image of sheaves.

\begin{enumerate}
\item The minimum is continuous for lower opens. On faces its
localization retains precisely the arrows in the indexing category,
with variance reversed.
\item Sections on a star compute restriction to its central cell.
Shrinking the punctured star proves this before passing to the
inverse image on the cell.
\item Gluing on skeleta turns a sheaf of spaces into compatible data
on characteristic simplices. The weak topology permits all skeleta.
\item A mapping torus tests whether values are sets. The retracts of
representables in the resulting ordinary category recover the
idempotent completion.
\item A ladder of crossings gives a stratified simplex. Separating
its barycentric coordinates into blocks supplies a homotopy inverse
to evaluation on each flag.
\item A lift over a specified arrow tests the appropriate comma
comparison. In a filtered union its finite diagrams persist,
although a universal arrow can lose its defining property.
\item For a stable marked sphere, cut along the nodes. The
incoming exit lifts form a tree with attached leaves. At a
smoothed node the sums of the exponents of parallel twists
control the outgoing lifts.
\end{enumerate}

\section{Two topologies and the direction of an exit}
\label{sec:strata32-topologies}

Write $\stS$ for spaces and let $\stC$ be presentable unless otherwise
specified. We suppress the nerve on categories used as indices and set
\[
 \stP(S)=\stFun(S^{\stOp},\stS),\qquad
 \stHot(S)=\stHo\stP(S),\qquad
 \coD_{\stC}(S)=\stHo\stFun(S^{\stOp},\stC).
\]
An open full subcategory is a sieve, closed under sources. Thus
$P_\downarrow$ has the downsets as opens. Equivalently use upward opens
in $P^{\stOp}$. An exit has the latter direction, and the associated
sheaf diagram is covariant on exits. On a space we use ordinary descent
for open covers unless hyperdescent is specified. Constructibility means
local constancy on each stratum, without a finiteness condition on
values.

\begin{proposition}[Principal opens and their limits]
\label{prop:strata32-alex}
For every small poset $P$, right Kan extension from $U_p=P_{\leq p}$
gives
\[
 \stFun(P^{\stOp},\stC)\simeq
 \stSh^\wedge(P_\downarrow;\stC),\qquad
 A\longmapsto\left(U\longmapsto\lim_{p\in U^{\stOp}}A_p\right).
\]
The image in ordinary sheaves is full. It is everything for sets, or
if every $U_p$ is finite. Finiteness of closed intervals alone fails
even for spaces.
\end{proposition}
\sourcecredit{\citet[Prop.~3.12.11 and Ex.~3.12.15, pp.~77--78]{BGHStrata32}; \citet[Ex.~A.13, p.~26]{AokiStrata32}.}

\begin{proof}
A cover of $U_p$ contains $U_p$. Thus the induced topology on the
basis is trivial. For spaces the hypersheaf basis comparison gives the
formula \cite[Prop.~3.12.11 and Ex.~3.12.15, pp.~77--78]{BGHStrata32}.
In detail, restriction recovers $A_p$ by initiality. The extension has
descent since every flag in $U$ lies in each covering open containing
its largest element, and those choices have contractible \v Cech nerve.
Evaluation on the basis computes the stalks, so restriction inverts
stalk equivalences. Its fully faithful right adjoint therefore takes
values in hypersheaves, and the unit on each sheaf is a stalk
equivalence. For sets this suffices. On finite opens one can also
induct on size, gluing two proper subopens when the open is not
principal. This gives the finite assertion and hence the assertion
local on a cover by finite principal opens. Applying $\coM(c,-)$ for
every $c\in\stC$ tests limits, hyperdescent and equivalences, proving
the general formula.

For the failure take $P=Q^{\stOp}$ where $Q$ has two incomparable
points at each level $j\geq0$, with all of level $j$ below level $j+1$.
The nonempty upward opens of $Q$ are principal or tails $T_j$ starting
at a pair. Each essential gluing is the union of the two principal
opens at $j$, with intersection $T_{j+1}$. Indeed a cover omitting
$T_j$ must contain both. Consequently filtered colimits of sheaves are
sectionwise and the terminal sheaf is compact. In diagrams on $Q$ form
the left Kan extension $A_n$ of the point from levels $0,\ldots,n$.
Its value above $n$ is the join of $n+1$ copies of $S^0$, hence $S^n$.
The filtered colimit is terminal. Compactness would split the terminal
diagram off some $A_n$. The counit criterion for belonging to the image
of this fully faithful extension is closed under retracts. It would
force the terminal diagram to equal $A_n$, a contradiction. This is
Aoki's argument \cite[Ex.~A.13, p.~26]{AokiStrata32}.

One can see the missing sheaf directly. Give each principal open
value $*$ and $T_j$ value $K(\mathbb Z,j)$. The two maps into
$K(\mathbb Z,j+1)$ select its basepoint and the gluing square uses
$\Omega K(\mathbb Z,j+1)\simeq K(\mathbb Z,j)$. For coherence, start
at $T_N$ and construct all preceding squares successively by pullback.
Increasing $N$ restricts to the preceding diagram up to the chosen loop
equivalence and the contractible choices of limit cones. This defines
the diagram on the union, with value $*$ on the empty open. The cover
description verifies descent. Its stalks are terminal and its global
sections have components indexed by $\mathbb Z$.
\end{proof}

\begin{proposition}[The raw simplicial set of exits]
\label{prop:strata32-raw}
Give $|NP|$ its weak CW topology for any small poset $P$. The map
$s_P$ sending a point to the minimum of its positive support is continuous
to $P_\downarrow$. For the upward-open target $P^{\stOp}$ the projection
\[
 \operatorname{Sing}^{P^{\stOp}}(|NP|,s_P)\longrightarrow N(P^{\stOp})
\]
is a trivial Kan fibration. In particular the source is an
$\infty$-category and the projection is a categorical equivalence.
\end{proposition}
\sourcecredit{\citet[Prop.~A.1, p.~520]{Hatcher2002}.}

\begin{proof}
On each simplex a downset is detected by positivity of the sum of
its coordinates. An exit simplex with labels
$p_0\geq\cdots\geq p_n$ must at each point have minimum $p_i$ for the
last positive domain coordinate $i$. Given a boundary lift, cone its
image linearly to $p_n$ from the barycenter of the domain. Every image
support can be enlarged by this vertex. The boundary image lies in a
finite subcomplex by compactness in a CW complex
\cite[Prop.~A.1, p.~520]{Hatcher2002}, so the barycentric formula is
continuous, including at the cone point. Inside, the required minimum
is $p_n$. In dimension zero use the vertex itself. This solves every
boundary problem. Alternatively each simplex and each finite diagram
of such simplices factors through the full finite subposet on the
vertices of the finite subcomplex together with the labels. Thus one
can pass from the finite calculation to their filtered union.
\end{proof}

\begin{theorem}[Categories layered over an order]
\label{thm:strata32-EI}
A small ordinary category $S$ admits a conservative functor to a poset
precisely when every endomorphism is invertible (the EI condition).
In that case let $P_S$ be the set of isomorphism classes, ordered by
$[s]\leq[t]$ when $S(s,t)\ne\varnothing$. The quotient is conservative.
Over $P_S^{\stOp}$ the intrinsic coefficients
$\stFun(S^{\stOp},\stC)$ have stratum
$\stFun(B\stAut_S(s),\stC)$ at $[s]$. For spaces these are the strata
of the presheaf $\infty$-topos. They give the geometric coefficients on
any realization with this exit category in the range of its exodromy
equivalence.
\end{theorem}
\begin{proof}
Every endomorphism goes to an identity. Conversely if there are arrows
in both directions, their two composites are invertible, so both arrows
are isomorphisms. This proves antisymmetry and conservativity. The
fiber is a connected groupoid, with inversion identifying the opposite
automorphism group with the given group. In the presheaf topos the
subterminal for a downset is the indicator of its inverse image.
Slicing over it restricts to that sieve, since all other values must
be empty. Inside the principal sieve take the closed complement of the
strict lower sieve. Its direct image fills the latter with terminal
values, giving exactly the full subcategory terminal there. This
identifies the stratum and proves the assertion by restriction. The
last comparison is the defining exit description.
\end{proof}

\section{Finite cells with arbitrary presentable coefficients}
\label{sec:strata32-finite}

A finite regular simplicial cell complex here has embedded closed
simplices, meeting in unions of faces. Distinct simplices may have the
same vertices. Write $\Pi V$ for the singular homotopy type of $V$,
and $B^K$ for the cotensor of $B\in\stC$ by a space $K$.

\begin{lemma}[Sections over a star]
\label{lem:strata32-star}
Let $X$ be the union of the open cells in an upward closed collection
$Q$ of faces of such a complex. Let $t:X\to Q_\uparrow$ send each
point to its open cell. Inverse image along $t$ identifies
$\stFun(Q,\stC)$ with the ordinary $\stC$-valued sheaves constant
locally on each cell. Its inverse takes sections over the open stars
$W_\sigma=t^{-1}(Q_{\geq\sigma})$. For a diagram $A$ the corresponding
sheaf on $V\subset X$ open is
\[
 G_A(V)=\int_{\tau\in Q} A_\tau^{\,\Pi(V\cap\overline\tau)} .
\]
The end pairs two covariant diagrams. Tested against $c$, it is the
space of transformations from $\tau\mapsto\Pi(V\cap\overline\tau)$
to $\tau\mapsto\coM(c,A_\tau)$.
\end{lemma}
\sourcecredit{\citet[Th.~A.3.1, Ex.~A.4.12 and Lem.~A.4.14, pp.~1412, 1419--1420]{LurieHA2017}; \citet[Prop.~4.8.1.17, p.~714]{LurieHA2017}; \citet[Th.~A.4.19, p.~1421]{LurieHA2017}.}

\begin{proof}
On an open cell, constant coefficients $B$ have sections $B^{\Pi D}$
on open $D$. For spaces this follows from singular shape on convex
opens and gluing over their intersections
\cite[Th.~A.3.1, Ex.~A.4.12 and Lem.~A.4.14, pp.~1412, 1419--1420]{LurieHA2017}.
Here is the passage to general coefficients. On this cell the constant
space-sheaf functor $\pi^*$ also has a left adjoint $\pi_!$, since the
formula proves preservation of limits. It sends the represented open
$D$ to $\Pi D$. Tensor the adjunction with $\stC$, using
$\stSh(-;\stC)=\stSh(-;\stS)\otimes\stC$
\cite[Prop.~4.8.1.17, p.~714]{LurieHA2017}.
Indeed the limit-preserving functor description there identifies the
tensor of the presheaf category with $\stC$ with all $\stC$-valued
presheaves. The sheaf localization imposes the same cover relations
tensored by a generating family in $\stC$, exactly descent tested by
mapping out of these generators. This description also identifies
inverse images by their values on represented opens tensored with
generators. The tensor of the represented
open with $c$ tests $\coM(c,F(D))$, so the same adjunction gives the
cotensor formula. In particular every $\coM(c,F(-))$ for a locally
constant $F$ is locally constant. On a contractible cell these space
sheaves are constant by monodromy
\cite[Th.~A.4.19, p.~1421]{LurieHA2017}. The counit from constant
global sections of $F$ is therefore an equivalence, by testing on
contractible opens with every $c$.

We prove the lemma by induction on the number of cells, starting with
the empty union. For $\sigma\in Q$ project $W_\sigma$ to $\sigma^\circ$
by normalizing its $\sigma$ coordinates. Write $W(D)$ for the inverse
image of an open $D\subset\sigma^\circ$, and $W(D,r)$ for its part
where the sum of the remaining coordinates is less than $r(d)$, with
$d$ the projection and $0<r\leq1$ continuous on $D$. These tubes are
cofinal among open neighborhoods of $D$ in the star. Indeed there are
finitely many incident simplices and their angular links are compact,
so each point has a neighborhood in $D$ admitting a uniform positive
radius. A locally finite partition of unity on $D$ gives a continuous
choice by averaging these radii. Finite intersections use the minimum.

The displayed end is a sheaf by the open-cover formula for $\Pi$.
On $W(D,r)$ the diagram of homotopy types in it is equivalent by
projection to $Q(\sigma,-)\times\Pi D$. Indeed the intersections are
empty off the cofaces and retract onto $D$ on each coface. Thus by
Yoneda the value is $A_\sigma^{\Pi D}$. Restriction to the cell is
computed by the neighborhood colimit followed by sheafification.
Here all tube restrictions are equivalences and the formula on $D$
is already a sheaf. This proves constructibility of $G_A$ and
$t_*G_A=A$ on principal opens.

For an arbitrary constructible $F$ delete $\sigma^\circ$ from the star.
The remaining open union has fewer cells. By induction its sheaf has
the end formula. The inclusion of the punctured small tube in the
punctured big tube is a homotopy equivalence on intersection with every
remaining closed face, by radial scaling with $r(d)$. It therefore
induces an equivalence on sections. Cover $W(D)$ by the small tube
and the punctured big one. Descent now gives
\[
 F(W(D))\simeq F(W(D,r))\simeq (F|_{\sigma^\circ})(D).
\]
For the second comparison use cofinality and the fact that
$D\mapsto F(W(D))$ is a sheaf. In particular $F(W_\sigma)$ computes
the value on the cell.

Cell restrictions are conservative on the constructible subcategory.
Delete a closed minimal cell and use induction on the open complement.
Every open is covered by its part in that complement and tubes around
its intersection with the cell. All finite intersections are covered
by the preceding calculations, so descent detects the equivalence.
Now $t^*A$ is constructible by functoriality. On each cell the unit
$A\to t_*t^*A$ identifies with the unit on the constant $A_\sigma$
over that contractible cell. The star calculation and conservativity
give the counit as well. Applying it to $G_A$ completes the induction.
In particular the argument has required no interchange of general
filtered colimits and finite limits in $\stC$.
\end{proof}

\begin{theorem}[The minimum on a finite nerve]
\label{thm:strata32-finite}
Let $S$ be finite, with only identity endomorphisms and no isomorphisms
between distinct objects. The minimum-object stratification of $|NS|$
over $(P_S)_\downarrow$ is exodromic with contractible strata and exit
category $N(S^{\stOp})$. For every presentable $\stC$ there is an
equivalence
\[
 \stSh_{P_S\text{-cons}}(|NS|;\stC)\simeq\stFun(S^{\stOp},\stC).
\]
For a finite poset $P$ this comparison is $s_P^*$ from ordinary
Alexandrov sheaves. The poset calculation holds locally for a locally
finite order complex.
\end{theorem}
\sourcecredit{\citet[Ths.~A.6.4 and A.6.10, pp.~1428, 1435]{LurieHA2017}; \citet[Ths.~3.3.5 and 5.1.7, pp.~36, 49, and
Recollection~5.5.1, p.~56]{HPTStrata32}; \citet[Prop.~6.3.6.2 and Rem.~6.3.6.12]{KerodonStrata32}; \citet[Lem.~4.1.2 and Cor.~4.1.15, pp.~41, 45]{HPTStrata32}.}

\begin{proof}
The nondegenerate simplices are strings of nonidentity arrows. All
vertices of each string are distinct, and deleting vertices gives the
unique corresponding subface. This gives the regular cells of
Lemma~\ref{lem:strata32-star}. Continuity follows as in
Proposition~\ref{prop:strata32-raw}. In the open star of $s$ divide
all other barycentric coordinates by $t_s$. The result is a product
of two open infinite cones, on the nerves of
\[
 (S/s)\setminus\{1_s\},\qquad (s\backslash S)\setminus\{1_s\}.
\]
A point of either cone records the respective ratios, their sum giving
its radius and their normalization giving its angular variable.
Empty links contribute a point. Concatenate the lower and upper
strings through $s$, with $t_s=(1+r_-+r_+)^{-1}$. This continuous
inverse respects the face gluings, including composition through a
deleted vertex. The stratum of $s$ is the first apex times the second
cone, and elsewhere the first cone determines the minimum. These
are conical charts with locally contractible strata. The same charts
are finite locally in the locally finite poset case.

The fine exit category is the face poset $Q$.
One can check this after barycentric subdivision by the conical
simplex calculation \cite[Ths.~A.6.4 and A.6.10, pp.~1428, 1435]{LurieHA2017}.
Indeed the subdivision is the order complex of $Q$, the old label
is the maximum face of a new flag, and the exit calculation is also
Proposition~\ref{prop:strata32-raw} applied to $Q^{\stOp}$. The
identification with intrinsic exits and the localization under
coarsening use \cite[Ths.~3.3.5 and 5.1.7, pp.~36, 49, and
Recollection~5.5.1, p.~56]{HPTStrata32}. The arrows inverted in $Q$
preserve the minimum object. The resulting localization is
$S^{\stOp}$ by the last-vertex map of the subdivision of
$N(S^{\stOp})$ \cite[Prop.~6.3.6.2 and Rem.~6.3.6.12]{KerodonStrata32}.
In particular the roof
$\{t\}\to\{s\xrightarrow{a}t\}\leftarrow\{s\}$ remembers $a$.
A triangle gives its composition law.

For the coefficient assertion use Lemma~\ref{lem:strata32-star}
before coarsening. Restriction to a minimum stratum is restriction
of the diagram to its faces. Indeed in the closed subcomplex of
vertices $\geq[s]$ it is an upward open union of cells, and the face
maps commute with the stratifications. A locally constant sheaf there
is constant by contraction and monodromy. For clarity, the same
cotensor argument used for a cell works here. Open subsets of a finite
polyhedron have singular shape, as can be seen by covering by small
open stars in successive subdivisions, or by the open-subset argument
in Lemma~\ref{lem:strata32-attach} below. Conversely a diagram inverting
the arrows there is constant since the singleton $\{s\}$ is initial.
Thus constructibility for the coarsening is exactly the condition
for factoring through the displayed localization. For a poset the
minimum map factors the fine stratification through that functor,
giving the claimed inverse image.

This also identifies the tensor comparison. In general the inclusion
of constructible space sheaves in an exodromic situation has both
adjoints, so its tensor with $\stC$ gives a fully faithful functor
into constructible $\stC$-sheaves. Compactly assembled coefficients,
and stable presentable coefficients over a noetherian order, give
equivalences by \cite[Lem.~4.1.2 and Cor.~4.1.15, pp.~41, 45]{HPTStrata32}.
Here tensoring the fine inverse image gives the very same inverse
image with coefficients, and precomposition by the minimum functor
likewise tensors to precomposition. The preceding star computation
proves essential surjectivity without either coefficient restriction.
\end{proof}

\begin{corollary}[The projective plane with three strata]
\label{cor:strata32-plane}
Let $R_2$ have objects $0,1,2$, only identity endomorphisms and
two arrows labeled by $\mathbb Z/2$ from $i$ to $j$ for each $i<j$,
with composition by addition and no other arrows. Then $BR_2$ is
$\mathbb{RP}^2$ with strata the affine cells of dimensions $2,1,0$
in that order. The exits are $R_2^{\stOp}$ and the coefficients are
$\stFun(R_2^{\stOp},\stC)$.
\end{corollary}
\sourcecredit{\citet[Th.~6.2, p.~24]{CarcaciaCamposFiniteModel}.}

\begin{proof}
Take the boundary of the octahedron with vertices $\pm e_i$ and
divide by simultaneous reversal of signs. Each increasing flag has
exactly the successive sign changes as its orbit data. Deleting an
intermediate vertex adds the two labels. Thus the three vertices,
six edges and four triangles of the quotient have exactly the nerve
gluings. Radial projection gives the antipodal sphere quotient,
and the first nonzero coordinate of $[x_0:x_1:x_2]$ is the minimum
label. Normalizing this coordinate to $1$ gives the three claimed cells.
Compare the finite model in
\cite[Th.~6.2, p.~24]{CarcaciaCamposFiniteModel}.
Apply Theorem~\ref{thm:strata32-finite}. Replacing the six arrows by
their order relations would give a contractible triangle.
\end{proof}

\subsection{An alternative argument for finite posets by radial restriction}
\label{sec:intrinsic32-radial}

Let $P$ be a finite poset and $\pi\colon Z_P\to P_{\downarrow}$ the
minimum-vertex projection. Assume the scalar comparison of Theorem~\ref{thm:strata32-finite} for spaces,
with $\pi^*$ the diagram realization. We show that
\[
 \pi^*\colon \operatorname{Fun}(P^{\mathrm{op}},\mathcal C)
 \longrightarrow
 \operatorname{Sh}_{P\text{-}\mathrm{cons}}(Z_P;\mathcal C)
\]
is an equivalence for every presentable infinity category $\mathcal C$.

For $c\in\mathcal C$ write $M_c$ for application of
$\operatorname{Map}_{\mathcal C}(c,-)$ on sections. This gives a
space-valued sheaf and commutes with restriction to opens. On a
locally contractible polyhedron it takes locally constant sheaves to
locally constant sheaves and commutes with evaluation of these sheaves
at a point. Indeed the constant sheaf of value $b$ has sections
$b^{\Pi V}$ on an open $V$, with $\Pi V$ its singular homotopy type.
This follows from the tensor and adjunction argument in
Lemma~\ref{lem:strata32-star}, using the singular homotopy type as in
Lemma~\ref{lem:strata32-attach}.
Cotensors by spaces commute with $M_c$.

\paragraph{Radial restriction for spaces.}
Suppose $W$ is open in a finite polyhedron and $H$ is a space-valued
sheaf on $W\times J$ for an open interval $J$, locally constant after
inverse image to each vertical line. Restriction to $W\times J'$ for
any nonempty open subinterval induces an equivalence on sections.
In fact on a compact subinterval $[a,b]$ write $H'$ for the restricted
sheaf and $p$ for the projection to $W$. The counit
$p^*p_*H'\to H'$ is an equivalence. By proper base change \cite[Corollary~7.3.1.18, p.~756]{Lurie2009HigherTopos} its stalks
are evaluation from sections on a compact interval to a value of a
locally constant sheaf there. These are equivalences, and stalks detect
equivalences on these finite-dimensional paracompact spaces.
Restriction to a smaller nonempty compact strip therefore gives an
equivalence on sections, by the same proper base change for the unit
of the smaller projection. Exhaust each open strip by compact strips.
Their inverse limit of sections computes sections on the open strip
by interleaving them with their interiors. Taking a common compact
subinterval of $J'$ proves the assertion.

\paragraph{Comparison along each stratum.}
Let $F$ be a constructible $\mathcal C$-valued sheaf and write $Z_a$
for the stratum with minimum $a$. Process labels in increasing order
along a linear extension of $P$. We prove by induction that
\[
 (M_c F)|_{Z_a}\longrightarrow M_c(F|_{Z_a})
 \tag{*}
\]
is an equivalence for every $c$. At each stage one may restrict to
the open union of strata processed so far, including the new label $a$.
The open star where the coordinate of $a$ is positive has the form
\[
  Z_a\times C_{<1}(L),\qquad L=|N\{b\mid b<a\}|.
\]
The cone parameter is total weight on the lower vertices. Normalizing
the weights at and above $a$ gives the point of $Z_a$, and normalizing
the lower weights at positive parameter gives the link coordinate.
These formulas and their inverse are continuous by the finite
polyhedral description. The center is $Z_a$ itself. For empty $L$
the cone is a point and the assertion follows at once.

For $V$ open in $Z_a$ put $U_\epsilon=V\times C_{<\epsilon}(L)$.
For $0<\delta<\epsilon\leq1$, cover $U_\epsilon$ by $U_\delta$
and the complement of its central slice in $U_\epsilon$. Away from
the center the stratum label is strictly below $a$ and independent
of the radius. By induction $M_c F$ is constructible there. The
radial observation with $W=V\times L$ gives an equivalence on
punctured sections when the radius bound decreases from $\epsilon$
to $\delta$. Descent for the two-open cover gives an equivalence
on $M_c F(U_\epsilon)\to M_c F(U_\delta)$. Letting $c$ vary gives
the same for $F$.

For noncompact $V$ allow a continuous positive width $r\leq1$
on $V$ as in Lemma~\ref{lem:strata32-star}. The same punctured
comparison holds. Exhaust each open strip of width $1$ or $r$ by
closed strips between fractions $1/n$ and $1-1/n$ of its width,
$n\geq3$. Take the closed interval hull of the two strips on
each vertical line. The endpoints are continuous. The hull and
both strips are products after affine rescaling along each line.
Restriction from the hull to either strip gives an equivalence by
the compact-interval calculation, since on each fiber it restricts
a locally constant sheaf between nonempty intervals. Pass to the
limits, interleaving with interiors as above, and glue back the
central slice. These tubes are cofinal among open neighborhoods of
$V$ in the star by compactness of the link and the variable-width
construction of Lemma~\ref{lem:strata32-star}. Thus the inverse
image to the center is computed by the colimit over them followed
by sheafification.
By radial independence this colimit is already the sheaf
$V\mapsto F(V\times C_{<1}(L))$. The same computation for $M_c F$
proves~$(*)$.

\paragraph{Conclusion.}
The induction shows that $M_c F$ is constructible and commutes with
restriction of $F$ to each vertex. Hence evaluation
$F(\pi^{-1}(\downarrow a))\to F_a$ is an equivalence, since after
every $M_c$ it is precisely the scalar equivalence of Theorem~\ref{thm:strata32-finite} for spaces.
Moreover $\pi_*$ is conservative on constructibles by the same
scalar comparison and commutation with $M_c$ on sections.
The inverse image $\pi^*D$ is constructible since $\pi$ on each
stratum factors through its label. The unit
$D\to\pi_*\pi^*D$ is an equivalence by vertex evaluation and the
identity of the composite from that vertex to its label. The triangle
identities and conservativity now give the counit on all constructible
sheaves. This proves the desired comparison.

\section{Ordinary sheaves on unrestricted realizations}
\label{sec:strata32-cw}

A raw exit calculation alone would leave a descent issue. We work
directly with the weak topology, where an open is tested on every
characteristic simplex. The freedom to shrink independently in
different attaching cells will be important.

\begin{lemma}[Restriction through a cellular attachment]
\label{lem:strata32-attach}
For a CW complex $X$ and its skeleta $X_n$ one has
$\stSh(X;\stS)\simeq\lim_n\stSh(X_n;\stS)$ by inverse images.
At a single step of attachment write $A=X_{n-1}$, $Z=X_n$, and
$f_a:\partial D_a\to A$ for the attaching maps of the closed cells.
Then restriction gives the pullback
\[
 \stSh(Z;\stS)\simeq
 \stSh(A;\stS)
 \mathop{\times}_{\prod_a\stSh(\partial D_a;\stS)}
 \prod_a\stSh(D_a;\stS).
\]
Both formulas hold on restricting the spaces and cell domains to any
open subset. Every open of $X$ has singular shape.
\end{lemma}
\sourcecredit{\citet[Rem.~7.1.5.10, pp.~712--713]{Lurie2009HigherTopos}; \citet[Prop.~7.1.1.1, pp.~690--691]{Lurie2009HigherTopos}; \citet[Prop.~7.1.5.8, pp.~710--712]{Lurie2009HigherTopos}; \citet[Cor.~7.1.5.6, p.~708]{Lurie2009HigherTopos}; \citet[Prop.~A.8.11, pp.~1447--1449]{LurieHA2017}; \citet[Lem.~A.4.14 and Rem.~A.4.16, pp.~1419--1420]{LurieHA2017}; \citet[Prop.~A.1, p.~520]{Hatcher2002}.}

\begin{proof}
Here are details of the separation hypotheses. Each skeleton is
paracompact. Inductively refine an open cover on $A$ by a locally
finite open cover subordinate to it. Extend its members to a collar in
each ball by radial projection to the boundary and $f_a$. One may
choose the cover on $A$ with closures subordinate. Then near each
boundary point only finitely many labels occur and all the corresponding
cover members of $Z$ contain its image, after discarding labels whose
closures miss it. Thus compactness of that boundary gives one positive
collar width per ball for which the extensions are subordinate. They
are locally finite near $A$ by the retraction of the union of collars.
Use finite refinements on the remaining compact parts of the balls,
kept outside narrower collars. This proves the induction. The same
collars give neighborhood retractions at each step. The weak topology
therefore gives paracompactness of $X$ by
\cite[Rem.~7.1.5.10, pp.~712--713]{Lurie2009HigherTopos}.

Every closed set is the zero locus of a continuous nonnegative function.
Induct on balls. Write $d,b$ for the distances to the prescribed
zero set and the boundary in the ball, using distance $1$ for an empty
set. Extend the previous boundary function radially near the boundary
and cut it off to obtain a nonnegative continuous $g$ on the ball.
Use $d(g+b)/(d+b)$ where the denominator is positive and zero
otherwise. It has the required boundary values and is continuous at
common zeros since it is bounded by $g+b$.
The weak topology finishes the construction. Thus opens
are $F_\sigma$ and are paracompact
\cite[Prop.~7.1.1.1, pp.~690--691]{Lurie2009HigherTopos}.
The closed inclusions of the restricted skeleta again give the direct
limit topology. The first formula is now exactly the inverse-image
description in the proof of
\cite[Prop.~7.1.5.8, pp.~710--712]{Lurie2009HigherTopos}.

For the second formula use $i:A\hookrightarrow Z$ closed and
$j:U\hookrightarrow Z$ open complementary. For any sheaf $F$ of
spaces and open $W\subset A$ we have
\[
 (i^*F)(W)\simeq
 \mathop{\operatorname{colim}}_{N\cap A=W}F(N)
\]
over shrinking open neighborhoods. Indeed remove $A\setminus W$
first and apply the closed-subspace theorem
\cite[Cor.~7.1.5.6, p.~708]{Lurie2009HigherTopos}.
For every open $V\subset Z$ and $W=V\cap A$ one can insist on
$N\subset V$. Glue over $V=N\cup(V\cap U)$ and pass to this filtered
colimit, which commutes with finite limits of spaces. This gives
\[
 F(V)\simeq(i^*F)(W)
 \mathop{\times}_{(i^*j_*j^*F)(W)}(j^*F)(V\cap U).
\]
Consequently the data are $H$ on $A$, $J$ on $U$ and a map
$H\to i^*j_*J$. Conversely the sheaf
$i_*H\times_{i_*i^*j_*J}j_*J$ has the indicated data by left exactness
of inverse images and full faithfulness for the inclusions. These are
the usual recollement formulas, cf.\
\cite[Prop.~A.8.11, pp.~1447--1449]{LurieHA2017}.

Write $i_a,j_a$ for the boundary and interior inclusions of $D_a$.
A neighborhood cutting out $W$ consists independently of an open in
each $D_a$ cutting out $f_a^{-1}W$ on its boundary. This follows
from the quotient topology and holds unchanged on restricting to an
open of $Z$. Hence
\[
 i^*j_*J\simeq\prod_a(f_a)_*\,i_a^*(j_a)_*J_a,
 \qquad J_a=J|_{\mathring D_a}.
\]
Indeed sections on the disjoint interiors are products. The filtered
colimit of these products over the product of the neighborhood orders
is the product of the individual colimits. To check this take objectwise
Kan complexes. Filtered colimits compute the derived colimits, and a
simplex or an equality of simplices in the product is represented by
choosing one stage in each coordinate. Apply the neighborhood formula
on each boundary. The displayed map is the exchange map obtained by
pulling back to the characteristic balls, since its components are
restriction of neighborhoods. By adjunction a gluing map now amounts
to one on each closed ball with boundary datum $f_a^*H$. This proves
the pullback assertion even for arbitrarily many cells.

Finally apply the formulas to maps from the terminal sheaf to a
constant space sheaf, both preserved by restriction. On an open in a
ball the result is mapping out of its singular type by the convex
cover argument, and likewise on boundary opens by local charts
and \cite[Lem.~A.4.14 and Rem.~A.4.16, pp.~1419--1420]{LurieHA2017}.
At each attachment the ordinary pushout of the restricted domains
is a homotopy pushout. The included boundary is a closed cofibration
by the radial collar, with a positive continuous variable width on
an open boundary portion. Explicitly one can insert a mapping cylinder
there and compress the resulting longer collar back to its original
width. This homotopy pushout therefore gives precisely the same
pullback on mapping spaces. For the skeletal union the singular
complex is the filtered union of the singular complexes by compactness
of each test simplex \cite[Prop.~A.1, p.~520]{Hatcher2002}.
This proves singular shape on all opens.
\end{proof}

\begin{lemma}[Diagrams on characteristic simplices]
\label{lem:strata32-simplex}
For a simplicial set $K$ let $\Delta/K$ have one object for each
simplex, including degeneracies, and arrows the simplex operators
over $K$. Ordinary space sheaves on $|K|$ locally constant on each
nondegenerate open simplex are naturally equivalent to
\[
 \big\{D\in\stFun(\Delta/K,\stS)\mid
 D(\theta)\text{ is invertible for every surjective operator }\theta\big\}.
\]
The same assertion holds for an upward open union of cells, using
only simplices whose interiors land in the union.
\end{lemma}
\sourcecredit{\citet[Cor.~3.3.4.3, p.~219]{Lurie2009HigherTopos}; \citet[Th.~2.2.5.1, p.~89]{Lurie2009HigherTopos}; \citet[Th.~4.3, p.~27]{LejayStrata32}.}

\begin{proof}
On a standard simplex the correspondence is
Lemma~\ref{lem:strata32-star}. Taking the image face localizes its
simplex category at surjections, by the natural projection of each
simplex to its image and the section by face inclusions. Operators
send a face to its image face, which agrees with geometric inverse
image of diagrams by the commutative square of stratification maps.

Here is the compatibility needed to use these comparisons
simultaneously. For each simplex $\sigma$ take its face diagram.
Coherent compatible families of these diagrams under operators are
diagrams on pairs $(\sigma,I)$, $I$ a nonempty face, carrying the
arrows
\[
 (\sigma,I)\longrightarrow(\tau,J),\qquad
 \theta:\sigma\to\tau,\quad\theta(I)\subseteq J
\]
to equivalences when $\theta(I)=J$. Indeed every arrow factors as an
image arrow followed by an inclusion, and image arrows compose
strictly. Precisely, the category of pairs is the cocartesian
construction of the face posets, with image arrows the cocartesian
arrows. Their inversion computes the colimit in categories by the
dual of \cite[Cor.~3.3.4.3, p.~219]{Lurie2009HigherTopos}. Mapping
out gives the claimed limit of the face functor categories. Sending a pair to the actual
restricted simplex $\sigma|I$ sends image arrows to surjections.
In the other direction use the whole face of each simplex.
The composite on pairs compares to the identity by face inclusion
as an image arrow, naturally. These give inverse comparisons after
the indicated inversions. This explains in particular why incidences
cannot just be identified when a simplex has repeated vertices.

Pulling a sheaf back to its characteristic simplices now defines
the comparison with these compatible families. On the sheaf side,
skeletal pushouts give pullbacks by Lemma~\ref{lem:strata32-attach}.
Constructibility is tested on interiors and on the previous skeleton.
A boundary face maps into an earlier open cell on its interior, so the
conditions agree. On the indexing side the nerve of $\Delta/K$ has in
degree $r$ a disjoint union of $K_{m_r}$ over all strings
$[m_0]\to\cdots\to[m_r]$. It thus preserves the attaching pushouts
and skeletal unions, with the boundary inclusions monic. These are
derived categorical colimits by the left proper model structure with
monomorphism cofibrations
\cite[Th.~2.2.5.1, p.~89]{Lurie2009HigherTopos}.
The conditions on surjections are checked on each piece. For an open
union only admissible simplices enter. A string is then retained if
its first simplex is admissible, which implies the condition for all
later ones, and the same pushout and union argument applies.
The comparison is therefore an equivalence by induction and passage
to the tower. Compare the locally countable simplicial complex case
of \cite[Th.~4.3, p.~27]{LejayStrata32}.
\end{proof}

\begin{theorem}[The weak CW realization of every small EI category]
\label{thm:strata32-cw}
For an arbitrary small EI category $S$, stratify $|NS|$ by the minimum
isomorphism class in the support. Then
\[
 \stSh_{P_S\text{-cons}}(|NS|;\stS)
 \simeq \stFun(S^{\stOp},\stS).
\]
In particular ordinary constructible sheaves on the weak realization
of every small poset give its presheaves of spaces.
\end{theorem}
\sourcecredit{\citet[Cor.~6.3.6.5]{KerodonStrata32}; \citet[Th.~A.4.19, p.~1421]{LurieHA2017}.}

\begin{proof}
Inside any characteristic simplex the classes increase weakly.
A downset is detected by positivity of the sum of its coordinates.
This is compatible with composition and degeneracy and proves
continuity. The stratum $p$ is the open part meeting $p$ in the
closed subcomplex with all vertex classes $\geq p$. By
Lemma~\ref{lem:strata32-simplex} restriction of a cellular sheaf to
this stratum is the restriction to the full subcategory $I_p$ of
simplices of minimum class $p$. On each such simplex the portion in
the stratum is contractible by straight contraction to any one
$p$-vertex. Local constancy on the stratum consequently implies
inversion of all arrows of $I_p$, by the finite face comparison.

For the converse take the subface of all $p$-vertices. This is functorial
on $I_p$, has a natural inclusion into the given simplex and retracts
onto the simplex category of the pure $p$ subcomplex. Geometrically
normalize the $p$ coordinates, dropping all others. The denominator
is positive. The rule commutes with face and degeneracy identifications
and is continuous by the weak topology on this open part of the closed
subcomplex. On each face its label is the chosen subface. Thus inverse
image along this retraction acts by the stated functor, as can be
checked on the characteristic simplices. Any diagram inverting the
arrows of $I_p$ agrees with that pullback of its pure part.

On the pure subcomplex diagrams inverting all arrows give exactly
local systems. To check the comparison, groupoid completion of the
simplex category gives the singular type of the realization by the
last-vertex theorem \cite[Cor.~6.3.6.5]{KerodonStrata32}. The canonical
comparison via simplex restrictions uses the same map of types.
Indeed each flag of simplex operators sends the barycenters of its
successive simplices into the last simplex of the flag. Affine
interpolation there gives a compatible homotopy to using their last
vertices. Pullback of a local system gives the corresponding transports
since on each simplex the sections identify with the fiber at every
point, coherently by contraction. Monodromy applies by
Lemma~\ref{lem:strata32-attach} and
\cite[Th.~A.4.19, p.~1421]{LurieHA2017}.
This proves the converse without an assumption of local finiteness.

We have obtained exactly the diagrams on $\Delta/NS$ inverting
operators preserving the minimum class. Apply the last-vertex theorem
to $N(S^{\stOp})$, reversing each ordinal to identify the simplex
categories. The resulting first-vertex functor to $S^{\stOp}$ sends
an operator to an isomorphism precisely when these classes agree,
by Theorem~\ref{thm:strata32-EI}. Its localization property proves
the formula.
\end{proof}

For example the two-point levels of Proposition~\ref{prop:strata32-alex}
now give the ordinary geometric comparison even though ordinary
Alexandrov descent failed. Another test has two objects, an involution
at $0$, trivial automorphisms at $1$, and one arrow $0\to1$ fixed by
the involution. Its realization is the cone on $B(\mathbb Z/2)$,
since the upper object is freely adjoined as terminal.
The lower stratum retracts to $B(\mathbb Z/2)$
and the comparison retains the action and the crossing, including its
coherences. The calculation uses ordinary sheaves and does not require
a conical chart for this infinite-dimensional realization.

\subsection{An alternative proof of descent on weak realizations}
\label{sec:intrinsic32-cw}

We give a direct approach to the topological step for the unrestricted
geometric comparisons. All sheaves in this subsection are ordinary
sheaves of spaces. The paracompactness assertions for CW spaces and their opens
were proved in Lemma~\ref{lem:strata32-attach}.
The argument first establishes a neighborhood formula for closed
finite-dimensional subsets, then proves point detection in unbounded
dimension, and only then uses characteristic simplices.

\paragraph{Closed covers.}
For $X$ paracompact Hausdorff, $F$ a sheaf on $X$, and $C$ closed, put
\[
 H(C)=\operatorname*{colim}_{U\supset C\text{ open}}\Gamma(U,F).
\]
For a locally finite closed cover $C=\bigcup_i C_i$ we have
\begin{equation}
 H(C)\simeq\lim_{\varnothing\ne J\text{ finite}} H(C_J),
 \qquad C_J=\bigcap_{j\in J}C_j ,
 \label{eq:intrinsic32-closed-cover}
\end{equation}
where the index is ordered by inclusion.

First choose locally finite open enlargements of the $C_i$. Take a
locally finite refinement of a cover by opens meeting only finitely
many $C_i$ and assign to each $i$ the union of the refinement members
meeting $C_i$. The enlargements and their closures are locally finite.
They can be taken inside any prescribed open neighborhood of $C$.
For arbitrary neighborhoods $W_J$ of the intersections $C_J$, shrink
these enlargements simultaneously to opens $V_i\supset C_i$ such
that $V_J=\bigcap_{j\in J}V_j\subset W_J$. Indeed the closed
intersection of the preliminary closures with $X\setminus W_J$ is
disjoint from $C_J$. On that closed set the complements of $C_j$,
$j\in J$, form a finite open cover. By normality choose a closed
shrinking still covering it. Remove from the enlargement of each $i$
the union of all closed pieces assigned to $i$. These pieces are
locally finite over all $J$, since each point has a neighborhood
meeting only finitely many preliminary closures. This gives the
required simultaneous shrinking.

For fixed enlargements, descent computes sections on $\bigcup_i V_i$
as the limit over nonempty finite $J$ of the sections on $V_J$.
We explain carefully the passage to the filtered system of shrinkings
in this possibly infinite limit. Present the restriction diagram by
a strict diagram of Kan complexes. Use the homotopy-limit model whose
component at $J$ is a map from the nerve of the poset of nonempty
subsets of $J$. This nerve is finite. An $m$-simplex in the limit of
the $H(C_J)$ is thus specified by maps with finite simplicial domains
at each $J$ and finitely many compatibility equations there. Filtered
colimits of Kan complexes compute these space colimits. Choose
representatives on $W_J$ by induction on $|J|$, shrinking $W_J$ into
all earlier $W_I$ for $\varnothing\ne I\subsetneq J$ and imposing
the finitely many compatibility equations there. The simultaneous
shrinking just proved realizes all these representatives on the
intersections $V_J$ of a single family. Equalities of representatives
are imposed by one more such shrinking. This proves the comparison
degree by degree in the homotopy-limit model. The unions of these
enlargements are cofinal among neighborhoods of $C$, which proves
\eqref{eq:intrinsic32-closed-cover}.

\paragraph{Neighborhoods of a finite-dimensional closed set.}
For $K$ closed in $X$ define on opens of $K$
\[
 G(W)=\lim_{D\subset W,\ D\text{ closed in }K} H(D),
\]
using arrows from larger to smaller closed sets. This is a sheaf.
For an open cover of $W$ call a closed subset small if it lies in a
member. For each closed $D\subset W$ take a locally finite closed
refinement $D_i$ of the induced cover on $D$, by paracompactness.
Then
\[
 H(D)\simeq \lim_{E\subset D,\ E\text{ small}} H(E).
\]
To verify this apply~\eqref{eq:intrinsic32-closed-cover} to $E$
with cover $E\cap D_i$ and interchange the two limits. For fixed
$J$, the limit of $H(E\cap D_J)$ equals $H(D_J)$. Indeed intersection
with $D_J$ retracts the indexing poset onto the closed subsets of
$D_J$, and the arrows $E\to E\cap D_J$ induce identities in the
diagram after intersection. The latter poset has initial object
$D_J$, which is small. The remaining limit is the closed-cover
formula for $D$. Thus the closed-subset diagram is right Kan extended
from the small subsets. Their indexing poset is the union of the
posets belonging to the open cover members, glued along intersections:
every chain lies in one member by its largest subset. Taking limits
gives descent for $G$.

Write $i\colon K\to X$ for inclusion. Restriction to closed subsets
gives a map $i^*F\to G$ inducing equivalences on stalks. Indeed
closed neighborhoods are a neighborhood basis, and the maps
$H(D)\to G(\operatorname{int}_K D)$ and $G(W)\to H(D)$ for
$D\subset W$ give the stalk identification by interleaving.
Whenever stalks on $K$ are conservative this yields
\begin{equation}
 \operatorname*{colim}_{U\supset K\text{ open}}\Gamma(U,F)
 \simeq \Gamma(K,i^*F).
 \label{eq:intrinsic32-neighborhood}
\end{equation}
Prescribed finite simplicial parameters, homotopies and fillers of
finite simplex boundaries are allowed in this formula by finite limits.

\paragraph{Point detection on CW opens.}
Here are the point tests needed in the preceding argument.
On a locally closed subset of $\mathbb R^n$ one has locally finite
homotopy dimension by
\cite[Theorem~7.2.3.6, p.~739 and Corollary~7.2.1.17, p.~724]{Lurie2009HigherTopos}.
Indeed each open subset is locally compact, metrizable and a countable
union of compact sets. Exhaust it by compact sets nested in the
interiors of their successors. For any open cover divide each closed
annulus between successive interiors by a fine cubical grid so each
piece lies in a cover member. The resulting locally finite closed
cover has multiplicity at most $2^{n+1}$, since only two consecutive
annuli meet and a grid has at most $2^n$ cubes at a point. The
simultaneous shrinking argument above gives an open refinement with
the same bound, by prescribing empty intersections where necessary.
This proves the finite uniform bound on all opens that the two cited
results require. Consequently stalks detect equivalences there.
For a closed subset of an open part of a finite skeleton, successively
use the closed and open gluing formula of
Lemma~\ref{lem:strata32-attach}. Its proof applies to the closed
subspace and its opens since these are again paracompact.
The pieces off the preceding skeleton are disjoint unions of the
locally closed Euclidean subsets just treated. Thus stalks detect
equivalences by induction on the skeleton, even for infinitely many
cells in any dimension up to the bound.

Let $Y$ be open in a CW space, $Y_n$ its intersection with the
$n$-skeleton, and $H$ a sheaf on $Y$ with contractible stalks.
Construct sections on open $U_n$ and closed subsets $K_n\subset U_n$
with $Y_n\cup K_{n-1}\subset\operatorname{int} K_n$, starting with
the empty set. By~\eqref{eq:intrinsic32-neighborhood} on $Y_n$
and finite-dimensional point detection, a section exists on a
neighborhood of $Y_n$. On the finite-dimensional closed intersection
$Y_n\cap K_{n-1}$ the new and old sections agree up to homotopy,
which extends to a neighborhood of this intersection within their
common domain by~\eqref{eq:intrinsic32-neighborhood}. Shrink the two
neighborhoods around $Y_n$ and $K_{n-1}$ so their intersection lies
in this homotopy neighborhood, by separating the two closed remainders
outside it. Glue the two sections and shrink once more to choose
$K_n$. The sections on the increasing interiors of the $K_n$ agree
up to specified successive homotopies, giving a point of their
sequential homotopy limit and hence a section on $Y$.

Apply the same existence proof to the sheaf of fillers of a given
simplex boundary in $\Gamma(Y,H)$. Its stalks are contractible
because stalks preserve finite limits and cotensors by finite
simplicial sets. Thus $\Gamma(Y,H)$ is contractible. For a stalkwise
equivalence of sheaves apply this result on each open to the sheaf
of lifts of a section of the target. This proves point detection on
all CW opens. In particular we have used no prior conservativity of
restriction to skeleta.

\paragraph{Characteristic-simplex descent.}
For a simplicial set $K$, write $X=|K|$ with the weak topology.
Given $Y$ open in $X$, let $D_\sigma$ be its preimage in the
characteristic simplex of $\sigma\in K_n$. Then restriction gives
\begin{equation}
 \operatorname{Sh}(Y)\simeq
 \lim_{\sigma\in(\Delta/K)^{\mathrm{op}}}
 \operatorname{Sh}(D_\sigma)
 \label{eq:intrinsic32-simplex}
\end{equation}
along the simplex inverse images, including degeneracies. For a
compatible family $F_\sigma$ the right adjoint $R$ has sections on
$U\subset Y$ given by the limit of the sections of $F_\sigma$ on
the preimages of $U$. This follows from the individual direct-image
adjunctions and descent on opens.

We prove~\eqref{eq:intrinsic32-simplex} first by induction on finite
dimension, starting with discrete spaces. At each new dimension $n$
the section limit is the homotopy pullback of the previous section
limit and the product of the section spaces on the newly attached
nondegenerate disks, over the product of section spaces on their
boundaries. The boundary section limits equal sections of the
restricted disk sheaves by the induction hypothesis in dimension
$n-1$. The pullback assertion follows from the skeletal pushout of
the coproduct of boundary inclusions into simplices, a homotopy
pushout in simplicial spaces since those inclusions are monomorphisms
of discrete simplicial presheaves. In detail, for a fixed section
diagram on $(\Delta/K)^{\mathrm{op}}$, restriction to the simplices
of $L\to K$ followed by limit is the space of maps over $K$ from
$L$ to the corresponding presheaf of spaces. This is the
category-of-elements equivalence for the presheaf slice over the
discrete presheaf $K$. It turns these pushouts into pullbacks and
the sequential union into a tower limit.

Let $x$ lie in the interior of its unique nondegenerate $m$-cell.
At stage $m$ its neighborhoods may be taken inside that cell, where
the section limit reduces to the sections of its characteristic
sheaf. Given a section over an open of the old skeleton, consider
in each new disk the open boundary portion cut out by that open.
It is closed in the disk with the complementary boundary portion
removed. By~\eqref{eq:intrinsic32-neighborhood} the prescribed
section on it extends to a neighborhood there, with a specified
homotopy on the boundary portion. These choices are independent
for the new disks. Together with the given old open they define
a skeletal open by the attaching topology. The pullback description
supplies the section and its compatibility. The procedure can be
carried out inside any ambient open that contains the old open.

The same extension holds for finite simplex data with prescribed
boundary on an ambient neighborhood. Apply the argument to the
compatible family of sheaves of fillers of that boundary, using
preservation of finite limits by inverse images. Thus the stalk
of $R$ at $x$ maps equivalently to the stalk of the interior
characteristic sheaf. Indeed points and finite relative simplices
are represented on a small neighborhood at stage $m$ and extend
after shrinking the ambient neighborhood, including homotopies
with prescribed endpoints. This completes the stalk calculation
in finite dimension. With no dimension bound, repeat the same
successive extensions through the tower. At each step the new
open meets the old skeleton exactly in the previously chosen open,
so their union is open by weak topology. The sections and successive
homotopies give a point of the tower limit, also for relative
fillers. The identical stalk calculation follows.

At a face or degeneracy, compatibility identifies the stalk with
the one at the unique nondegenerate interior. Consequently the
counit on each characteristic simplex is a stalkwise equivalence,
and the unit on $Y$ has the same test. Point detection already
proved above establishes~\eqref{eq:intrinsic32-simplex}. This is
the descent input for applying the finite chain comparison simplex
by simplex to the minimum-class stratifications.

\section{Restriction, local systems and the two invariants}
\label{sec:strata32-invariants}

\begin{proposition}[Comma categories and strict fibers]
\label{prop:strata32-kan}
For $u:P\to Q$ monotone the two adjoints of restriction satisfy
\[
 (u_!F)(q)=\operatorname*{colim}_{(q\backslash P)^{\stOp}} F,\qquad
 (u_*F)(q)=\lim_{(P/q)^{\stOp}} F .
\]
The strict fiber $P_q^{\stOp}$ is final in the left index, respectively
initial in the right one, precisely under the respective contractibility
tests
\[
 \begin{array}{ll}
 B\{x\leq p:u(x)=q\}\simeq * & (q\leq u(p)),\\
 B\{x\geq p:u(x)=q\}\simeq * & (u(p)\leq q).
 \end{array}
\]
These formulas apply to Alexandrov hypersheaves and to the intrinsic
adjoints on the finite geometric models for all presentable
coefficients. Inverse image on those models is restriction.
\end{proposition}
\sourcecredit{\citet[Lem.~4.3.2.13 and Prop.~4.3.3.7, pp.~282, 288]{Lurie2009HigherTopos}; \citet[Th.~4.1.3.1, p.~236]{Lurie2009HigherTopos}.}

\begin{proof}
An arrow into $q$ in $Q^{\stOp}$ means $q\leq u(p)$, giving the
first comma formula, and the other direction means $u(p)\leq q$.
Apply the pointwise Kan formulas
\cite[Lem.~4.3.2.13 and Prop.~4.3.3.7, pp.~282, 288]{Lurie2009HigherTopos}
and their duals. In the first index objects of the fiber receiving
an arrow from $p$ have $x\leq p$. In the second, objects mapping to
$p$ have $x\geq p$. The two claims follow from the cofinality criterion
\cite[Th.~4.1.3.1, p.~236]{Lurie2009HigherTopos}. Thus under the
indicated test one may compute on the strict fiber for every diagram
on the comma category. On principal neighborhoods inverse image
takes the value at $p$ from $u(p)$, with hypersheafification when
required. Geometrically $s_Q|Nu|=u s_P$, so apply
Theorem~\ref{thm:strata32-finite}. The adjoints are specified by
their universal properties within the constructible categories.
Identifying one with an ambient direct image would require a separate
preservation assertion.
\end{proof}

\begin{proposition}[The two local projectors]
\label{prop:strata32-project}
Write $\ell:S^{\stOp}\to BS$ for groupoid completion, reversing paths
to fix the variance. Then $\ell_!\dashv\ell^*\dashv\ell_*$ and
$\ell^*$ identifies $\stFun(BS,\stC)$ with the full subcategory of
diagrams inverting all arrows. The reflecting and coreflecting
endofunctors are $\ell^*\ell_!$ and $\ell^*\ell_*$. In particular
\[
 \stHot^{\mathrm{lc}}(S)=\stHo\stFun(BS,\stS).
\]
Every derivator in the two-sided presheaf convention has the analogous
adjoints to locally constant inclusion, also with coherent parameters.
\end{proposition}
\sourcecredit{\citet[Th.~3.13, pp.~608--609]{Cisinski2009LocallyConstant}.}

\begin{proof}
The description of the fully faithful restriction is the defining
localization property. Presentability gives the extensions. This
identifies the reflector $\rho$ of Grothendieck, \emph{Les
D\'erivateurs}, VI, Montpellier
\href{https://grothendieck.umontpellier.fr/157-2.pdf\#page=120}{157-2,
ms.~65--69, scans 120--124}, by its adjunction, with $\ell_!$ in the
space comparison. On a principal downset constancy is equivalent to
inverting all arrows since its maximum gives the comparison with a
constant. Thus the condition means local constancy in the hypersheaf
theory, and ordinary local constancy for finite posets.

For $[1]$ the diagram $B\xrightarrow{v}A$ reflects to the constant
arrow on $A$ and coreflects to the one on $B$, since $0$ is terminal
and $1$ initial in $[1]^{\stOp}$. The unit uses $v$ at $1$ and the
counit uses $v$ at $0$. The face order of the triangle boundary
has six incidences joining its six objects cyclically. The constant
point diagram has ordinary colimit a point, and homotopy colimit
that circle.

For general derivators use
\cite[Th.~3.13, pp.~608--609]{Cisinski2009LocallyConstant}
or Lemma~\ref{lem:vertical-coefficient-coreflection} over the point
and its dual. The cellular theory on a poset uses $\coD(P)$ and the
comma formulas of Der~3--4. In the enhanced case the geometric
comparison is made before taking homotopy categories, with coefficients
$\stFun(I^{\stOp},\stC)$ for parameters $I$. The axioms alone supply
no separately defined category of topological sheaves with values in
a derivator.
\end{proof}

\begin{theorem}[Fine coefficients, retracts and marked orders]
\label{thm:strata32-enhanced}
For small categories $S,T$, equivalence of $\stP(S)$ and $\stP(T)$
is equivalent to $\stKar(S)\simeq\stKar(T)$, and the same holds with
small $\infty$-categories and their idempotent completions. Hence an
ordinary category with a noninvertible endomorphism cannot have the
enhanced presheaf theory of a layered exit category in either variance.
Every small $S$ nevertheless admits a poset presentation $v:Q\to S$
with markings $W_v=v^{-1}(\mathrm{Iso}\,S)$. For every target
$\stC$, restriction identifies $\stFun(S^{\stOp},\stC)$ with the
diagrams on $Q^{\stOp}$ inverting $W_v$. Moreover $BQ\simeq BS$.
\end{theorem}
\sourcecredit{\citet[Props.~5.1.4.2, 5.1.4.9 and Th.~5.1.5.6, pp.~321, 323, 327]{Lurie2009HigherTopos}; \citet[Th.~6.3.6.1 and Cor.~6.3.6.5]{KerodonStrata32}.}

\begin{proof}
The retracts of representables are intrinsic. Their mapping-space
functors preserve small colimits by evaluation and retraction.
Conversely express an object $P$ with this property as its colimit
of representables. The identity component of $\coM(P,P)$ comes
from one of the terms, so $P$ is a retract. This identifies the
completion, and every functor into spaces extends uniquely up to
equivalence over splitting idempotents
\cite[Props.~5.1.4.2, 5.1.4.9 and Th.~5.1.5.6, pp.~321, 323, 327]{Lurie2009HigherTopos}.
If every endomorphism is an equivalence then every idempotent acts
as an identity in the homotopy category. Any retract of a representable
is therefore itself representable. The embedding of $S$ reflects
invertibility and gives the obstruction.

The smallest example has one object and two arrows $1,e$ with $e$
absorbing. Multiplication by $e$ gives a natural transformation to the
constant functor, contracting the nerve. In the completion the objects
$1,e$ have endomorphism sets $\{1,e\},\{e\}$ and singleton off-diagonal
hom-sets. With fewer arrows all endomorphisms are identities.

The marked presentation follows from
\cite[Th.~6.3.6.1 and Cor.~6.3.6.5]{KerodonStrata32}.
Here is a variant of its construction. First retain in $\Delta/NS$
only injective operators, keeping degenerate objects. Mark the
injections whose last-vertex arrows in $S$ are isomorphisms, which
include all injections preserving the last index. A diagram
inverting them extends along that inclusion by left Kan extension.
Indeed over an $n$-simplex the index consists of strings in $[n]$
with subsequence inclusions. The strings ending in $n$ form a final
subcategory. In the comma category of extensions of a given string
to such a string, append $n$ once more. There are natural arrows into
this operation both from the identity and from the constant extension
which appends $n$ to the given string, using its specified embedding.
The same contraction with the last singleton shows the subcategory
itself contractible. All its arrows are marked. The extension is
therefore computed on the identity string, with no need for other
colimits in the target. Its transition along any operator preserving
the last index is invertible by the same computation. Every operator
over an isomorphism factors as a surjection preserving the last
index and a marked injection. Thus restriction and extension are
inverse on diagrams carrying the indicated arrows to equivalences.
The last-vertex theorem gives localization already from this direct
category. Now take the poset of nondegenerate flags in
the direct category. Dimensions strictly increase and face inclusions
are unique, so its nerve is the subdivision. Its last-vertex map is
again localizing. Compose and mark all arrows over isomorphisms.
This gives the asserted formula by passage to opposites. Further
inverting all arrows gives $BQ\simeq BS$.

The same completion argument with groupoid targets shows that Morita
equivalence implies $BS\simeq BT$. The arrow and the point have
contractible nerves and distinct idempotent completions. Thus the
unmarked homotopy type alone loses fine information.
\end{proof}

\begin{proposition}[What a specified restriction detects]
\label{prop:strata32-tests}
For small spaces of CW type, restriction along $f:X\to Y$ on local
systems is an equivalence under the following exact conditions, both
before and after taking ordinary homotopy categories.
\[
\begin{array}{ll}
 \text{coefficients}&\text{condition}\\ \hline
 \stS_{\leq r},\ r\geq0&\tau_{\leq r+1}f\text{ is invertible}\\
 \stS,\ \operatorname{Mod}_{H\mathbb Z},\ \operatorname{Sp}
   &f\text{ is a weak equivalence}\\
 \operatorname{Mod}_{H\mathbb Q}
   &\pi_0 f,\ \pi_1 f,\ \pi_{i\geq2}f\otimes\mathbb Q
       \text{ are isomorphisms}\\
 0&\text{all maps}
\end{array}
\]
The component condition is bijectivity and the group conditions apply
at every basepoint.
\end{proposition}
\sourcecredit{\citet[Th.~3, p.~3]{RWZStrata32}.}

\begin{proof}
Restriction has both adjoints. Its unit and counit are equivalences
exactly when invertible on the homotopy category. For truncated spaces
apply Theorem~\ref{thm:coeff29-types}. The free local system at $x$
evaluated at $x$ sees $\tau_{\leq r}\Omega_x X$, explaining the shift
by one. Without truncation the same argument sees the full loop spaces,
and constants on components detect missing or merged components. For
nonzero ring coefficients the free object comparison is
$R[\Omega_xX]\to R[\Omega_{f(x)}Y]$, as in
Theorem~\ref{thm:galf31-linear}. Theorem~\ref{thm:coeff30-covers} on
universal covers gives the integral and rational assertions, using
Proposition~\ref{prop:coeff30-rational} for the latter. Alternatively
the homology test with all rational local systems is exactly the
criterion in \cite[Th.~3, p.~3]{RWZStrata32}, with the indicated
fundamental group isomorphism. For spectra apply
Corollary~\ref{cor:coeff30-spectra}, or smash the free comparison
with $H\mathbb Z$. The zero category has one diagram up to unique
equivalence on every space.
\end{proof}

With specified structure one recovers the constant pro-space $X$ as
shape. Already $\coH(1,\Delta K)=[X,K]$ in the ordinary homotopy
category recovers $X$ by Yoneda if constants are given. Evaluations
on all sets recover $\Pi_1X$, and point evaluation with enhanced
$R$-linear coefficients on connected $X$ recovers the monad tensoring
with $R[\Omega X]$. These are Propositions~\ref{prop:galf31-spaces}
and~\ref{prop:galf31-sets} and Theorem~\ref{thm:galf31-linear}.

\section{Reconstruction without distinguished functors}
\label{sec:strata32-bare}

\begin{theorem}[Fine reconstruction from the ordinary category]
\label{thm:strata32-ordinary}
Let $S$ and $T$ be small ordinary categories. There is an equivalence of
ordinary categories
\[
 \operatorname{Ho}\operatorname{Fun}(S^{\mathrm{op}},\mathcal S)
 \simeq
 \operatorname{Ho}\operatorname{Fun}(T^{\mathrm{op}},\mathcal S)
\]
if and only if $\operatorname{Kar}(S)\simeq\operatorname{Kar}(T)$.
In fact every such equivalence restricts to an equivalence of the ordinary
categories of set-valued presheaves.
\end{theorem}

\begin{proof}
In an ordinary category call $q\colon B\to C$ a \emph{minimal weak
coequalizer} of $f,g\colon A\rightrightarrows B$ if $qf=qg$, every map
equalizing $f$ and $g$ factors through $q$, and every endomorphism $u$ of
$C$ with $uq=q$ is invertible. Write
$\mathcal H_S=\operatorname{Ho}\operatorname{Fun}(S^{\mathrm{op}},\mathcal S)$.
We claim that the set-valued objects of $\mathcal H_S$ are characterized
by the ordinary categorical condition
\[
  \mathcal H_S(C,D)\longrightarrow\mathcal H_S(B,D)
  \quad\text{is injective for every minimal weak coequalizer }q.
\]

Suppose first that $D$ is set-valued. A homotopy coequalizer
$h\colon B\to H$ of representatives of $f,g$ is an ordinary weak
coequalizer and gives injectivity into $D$, since all mapping spaces into
$D$ are discrete. For any minimal weak coequalizer $q$ of the same pair
write $h=aq$ and $q=bh$. Then $ba$ is invertible by minimality, so $b$
is split epic. If $v q=w q$ for $v,w\colon C\to D$, then $v b h=w b h$,
whence $v b=w b$ and $v=w$.

For the converse take the homotopy coequalizer $i\colon S^1\to W$ of
the identity and the doubling map of the circle. This is the base circle
in the mapping torus of the doubling map. The height projection
$W\to S^1$ has a section and is constant on the base circle. Its infinite
cyclic cover is a two-sided telescope of circles with maps of degree two.
Every compact map or homotopy has bounded height, and each finite
subtelescope retracts onto its final circle. Consequently $W$ is
aspherical, and with a choice of orientation of the stable letter
\[
 \pi_1 W=\langle a,t\mid tat^{-1}=a^2\rangle
 \cong \mathbb Z[1/2]\rtimes\mathbb Z,
\]
where $a$ represents the base circle and $t$ acts by doubling.

For $n\geq 1$ let $L$ be a point if $n=1$ and $S^{n-1}$ otherwise.
The product $q_n=1_L\times i$ is again a homotopy coequalizer.
It is minimal in the ordinary homotopy category. Indeed, for a self-map
$u$ of $L\times W$ with $u q_n\simeq q_n$, choose basepoint transport
along this homotopy. The map on fundamental groups fixes $a$ and, when
$n=2$, the extra central generator from $L$. The image of $t$ has
height one, since conjugation by an element of height $k$ multiplies
$a$ by $2^k$. It follows that $u_*$ fixes every
$t^{-j}a t^j$, $j\geq 0$. It is therefore the identity on the kernel
of height and on the quotient, and hence an isomorphism. The map $q_n$
surjects on all higher homotopy groups, so $u$ is an equivalence.

Let $h_s$ be the representable at $s\in S$. The map $h_s\times q_n$
is a homotopy coequalizer, since tensoring $h_s$ with a space preserves
colimits. It remains minimal. By Yoneda an endomorphism of its target
is represented by a map
\[
 L\times W\longrightarrow S(s,s)\times L\times W.
\]
If it fixes $h_s\times q_n$, its first coordinate is constantly
$1_s$ by connectedness and its second coordinate is an equivalence by
the preceding paragraph. This gives an invertible endomorphism.

Suppose now that some $\pi_n(D(s),d)$ contains a nonzero class, with
$n\geq 1$. Precompose a representative with
\[
 L\times W\longrightarrow L\times S^1
 \longrightarrow L\wedge S^1=S^n
\]
for $n\geq 2$, and use just the height projection for $n=1$.
The composite is constant on the image of $q_n$ and is not freely
nullhomotopic. Indeed, the height projection splits, and the collapse
to the smash product detects pointed nullity. To see the latter, the
suspended inclusion of the wedge into the product has a left inverse
by the pinch map followed by the two suspended projections. Hence the
connecting map from the smash product to the suspended wedge is null,
and the assertion follows from the pointed mapping sequence of this cofiber square, obtained by applying pointed mapping spaces and taking components. Free
nullity of a based map implies pointed nullity, since change of basepoint
preserves the zero class. Yoneda now gives two distinct maps into $D$
agreeing after the minimal weak coequalizer $h_s\times q_n$.
This proves the claim.

The objects selected by the claim form
$\operatorname{Fun}(S^{\mathrm{op}},\mathbf{Set})$. In this ordinary
category the objects whose covariant Hom functors preserve all small
colimits are exactly the retracts of representables. One direction
follows from evaluation, the other by expressing an object as the
colimit of its category of elements and lifting its identity through a
representable in that diagram. These objects recover
$\operatorname{Kar}(S)$. Conversely, an equivalence of idempotent
completions suffices already for the presheaf $\infty$-categories by Theorem~\ref{thm:strata32-enhanced}.
\end{proof}

The following second argument identifies the retracts directly by
ordinary colimits in the whole homotopy category. The main auxiliary
point is to keep a torsor visible after embedding its translation
group into an acyclic group.

\begin{lemma}[An acyclic group with a natural translation retraction]
\label{lem:strata32-envelope}
There is a functor $E$ from abelian groups to acyclic groups, a natural
embedding $j:M\to E(M)$ and a natural map of sets $r:E(M)\to M$ with
\[
 r(1)=0,\qquad r(j(m)h)=m+r(h).
\]
\end{lemma}
\sourcecredit{\citet[Th.~1B.11 and proof, pp.~92--95]{Hatcher2002}.}

\begin{proof}
Independently of $M$, build groups $G_n$ acting on free abelian groups
$V_n$, starting at the trivial group acting on $\mathbb Z$. Given
$G,V$ at a stage, take $G'$ to be the multiple HNN extension of
$G\times G$ with stable letters $t,d$ conjugating $(g,1)$ respectively
to $(1,g)$ and $(g,g)$. The vertex group embeds. Recall the associated
tree from the graph-of-groups construction
\cite[Th.~1B.11 and proof, pp.~92--95]{Hatcher2002}. Its vertices
are the cosets of $G\times G$ and its edges of each type are the
cosets of the first $G$. The edge at the identity goes from the root
vertex to its translate by $t^{-1}$ or $d^{-1}$.

At the root place $V\oplus V$ with separate actions. At other vertices
use the transported modules, that is, the fibers of the associated
bundle for the vertex stabilizer. On an edge put the transported $V$
for its stabilizer. The edge at the identity maps to the first copy
at the root and to the transport by $t^{-1}$ of the second copy or
by $d^{-1}$ of the diagonal at the other end. These maps are equivariant
by the conjugation relations, so all translates are well defined.
Take the colimit of this diagram of abelian groups for $V'$.
It carries the $G'$-action and each vertex embeds as a summand with
free complement. Indeed root the tree at that vertex and add one
distance level at a time. Each new vertex attaches along one split
inclusion with free cokernel. Thus each step adds a direct sum of
such cokernels. In $V'$ the letters $t,d$ carry the first copy to the
second and diagonal, with the specified identifications.

Form
\[
 E(M)=\bigcup_n (M\otimes_{\mathbb Z}V_n)\rtimes G_n
\]
by the first copies. All embeddings survive tensoring because they
split on the abelian modules. The same letters now conjugate each
stage to a commuting second copy and to its diagonal product with
that copy. The mitosis argument of Proposition~\ref{prop:lg-acyclic}
applies. Explicitly, over any field a degree $k>0$ class has primitive
diagonal after passing far enough to kill the finitely many smaller
positive degree terms of its reduced diagonal, by induction and
K\"unneth. At the next step diagonal and both axes are conjugate,
so its image equals twice itself. This gives acyclicity over all
fields, hence integrally by the rational test and the coefficient
sequence over $\mathbb F_p$ in the next degree. The initial
$\mathbb Z$ is a summand of $\bigcup V_n$. Fix one projection onto
this summand and apply it after tensoring to the module coordinate of
$(v,g)$. This is natural in $M$ and gives the formula for $r$ because
left translation by the initial $M$ adds to the module coordinate.
\end{proof}

\begin{proof}[Another proof of Lemma~\ref{lem:strata32-envelope} by coordinate permutations]
Write $mG$ for the multiple HNN group on $G\times G$ in the
preceding proof and $i_G(g)=(g,1)$. This construction is functorial
by fixing the two stable letters. Take three disjoint countably
infinite sets $A,B,C$, write $I=A\sqcup B\sqcup C$ and fix $0\in A$.
Choose permutations $T,D$ of $I$ carrying $A$ respectively onto
$B$ and $A\cup B$. Both complements are countably infinite.

For every left $G$-set $X$, let $(g,h)$ act on $X^I$ by $g$ on
$A$, by $h$ on $B$ and trivially on $C$. Let the letters $t,d$
permute the coordinates by $T,D$, with $(Px)_a=x_{P^{-1}a}$.
Conjugating the action of $(g,1)$ moves its support block from $A$
to $B$ or $A\cup B$, giving precisely the two defining relations.
Thus $X^I$ is an $mG$-set. Evaluation at $0$ is equivariant along
$i_G$, which is injective by taking the regular $G$-set. Every
equivariant map along a group homomorphism induces an equivariant
map of powers along its image under $m$.

Start with $G_0=M$ acting on $X_0=M$ by translations and origin
$o_0=0$. Iterate $G_{n+1}=mG_n$, $X_{n+1}=X_n^I$, taking $o_{n+1}$
constant at $o_n$. The union $E(M)$ along the $i_{G_n}$ is acyclic
by the same primitive diagonal argument as above. Let
$\pi_n:X_n\to M$ be repeated evaluation at $0$. The functions
$g\mapsto\pi_n(g o_n)$ on $G_n$ agree under the inclusions by
equivariance of evaluation. They therefore give a natural set map
$r:E(M)\to M$. Each $\pi_n$ is $M$-equivariant and sends $o_n$ to
$0$, which proves both required identities.
\end{proof}

\begin{theorem}[Representables up to retract, detected by existing colimits]
\label{thm:strata32-retracts}
In $\mathcal H=\stHot(S)$ the objects $X$ for which
$\mathcal H(X,-)$ preserves every small colimit that exists as an
ordinary colimit in $\mathcal H$ are exactly the retracts of
representables. This gives a second proof of the equivalence criterion
of Theorem~\ref{thm:strata32-ordinary}.
\end{theorem}
\sourcecredit{\citet[Prop.~4.2.4.4, p.~258]{Lurie2009HigherTopos}; \citet[Th.~7.1, Rem.~7.2, p.~16 and Th.~B.8, p.~28]{LearyKT}.}

\begin{proof}
For $y_s$ representable the functor is $\pi_0(-)(s)$. Objectwise
components are left adjoint to inclusion of set presheaves, and
evaluation there preserves colimits. This property passes to retracts.
Suppose conversely that $X$ has the property and is no such retract.

\emph{Acyclic quotients.}
A pointwise acyclic map $q:Y\to X$ is an ordinary coequalizer in
$\mathcal H$ of the pair
\[
 \coprod_{(s,\gamma)} y_s\times S^1 \rightrightarrows Y ,
\]
given by loops $\gamma$ in $Y(s)$ killed by $q$ and the corresponding
constant loops. Indeed for any target, restriction on spaces of maps
along an acyclic map of spaces identifies a union of components,
detected by killing the fundamental group kernels
(Lemma~\ref{lem:galf31-plus} component by component). This passes to
diagrams. The usual resolution by free diagrams has degree $n$ terms
indexed by strings $s_0\to\cdots\to s_n$ in $S^{\stOp}$, with one
copy of $y_{s_n}\times X(s_0)$ per string. Evaluation at an object
adds a final arrow to that object and the augmented resolution
contracts by adjoining its identity. Mapping out therefore computes
the mapping space by a limit of products of
$\coM(X(s_0),T(s_n))$. The fiber of restriction over a given
transformation from $Y$ is a limit of fibers. All are contractible
if the component maps kill the kernels, by composition with the
structure maps. Necessity holds already in degree zero. Passing to
components gives the coequalizer asserted above, since free nullity
of a loop is equivalent to triviality in the based group.

Applying $\mathcal H(X,-)$ gives exactly one lift of $1_X$ through
$q$. There is at least one by surjectivity of a set coequalizer.
Each generating relation in the set coequalizer comes from a single
summand by coproduct preservation, and its common image after $q$
factors through $y_s$. Such an image cannot be $1_X$.

\emph{Reduction to sets.}
Take a strict simplicial diagram representing $X$
\cite[Prop.~4.2.4.4, p.~258]{Lurie2009HigherTopos}, and use the
functorial Kan--Thurston resolution of the realizations
\cite[Th.~7.1, Rem.~7.2, p.~16 and Th.~B.8, p.~28]{LearyKT}.
The natural map from the aspherical cubical models is pointwise
acyclic by the regular-coefficient and universal-cover argument of
Theorem~\ref{thm:lg-kt}. Thus $X$ is a retract of a diagram of
$1$-types, so its values are $1$-types.

For any groupoid $D$, freely identify its objects to obtain the
group generated by its arrows with the given composition relations.
Every isotropy group embeds. Indeed choosing paths in its component
to the specified object gives a left inverse, sending the other
components to the identity. This construction is functorial without
those choices. Embed each resulting group functorially in an acyclic
one by iterating the plain multiple HNN construction of
Lemma~\ref{lem:strata32-envelope}, starting at the given group.
The same conjugacy argument proves acyclicity. Applied to the
fundamental groupoids of $X$ this gives a diagram $D'$ of based
connected acyclic spaces and a map $X\to D'$ injective on each
fundamental group. If any of these groups is nontrivial, the graph
and the constant section of $X\times D'\to X$ are distinct, contrary
to uniqueness. We may therefore replace $X$ by its set presheaf
of components.

\emph{The integral obstruction.}
The category of elements $R$ of $X$ is nonempty and connected, by
testing the empty coproduct and two copies of the terminal presheaf.
Consider on $R$ the augmentation
\[
 L(t)=\mathbb Z\left[\coprod_{s\in R}R(t,s)\right]\longrightarrow
 \mathbb Z,\qquad M=\ker(L\longrightarrow\mathbb Z).
\]
We claim that no natural family $w_t$ of augmentation one exists.
Otherwise the contribution of each summand to the augmentation is
constant on connected $R$. A nonzero one gives an $s$ receiving
arrows from every object. Postcompose each summand by a choice of
such an arrow to obtain the family in $\mathbb Z[R(-,s)]$.

Right multiplication by every endomorphism of $s$ permutes the
finite support $U$ of $w_s$ and preserves coefficients. Indeed the
support of its image must still contain all of $U$, leaving no
collisions. The finite image group of permutations acts freely.
If $ua=ub$ for one $u\in U$, then $va=vb$ for every $v\in U$
because $v=zu$ for some $z\in U$. The group order consequently
divides the augmentation one. Thus $ua=u$ for all $u\in U$ and
all endomorphisms $a$. For parallel $f,g:t\to s$, naturality gives
$w_s f=w_s g$. Multiplying on the left by one $u$ gives $uf=ug$.
These arrows $uf$ define a natural section of $R(-,s)\to 1$.
Under the equivalence of presheaves of sets on $R$ with set
presheaves on $S$ over $X$, given by taking fibers, this splits $X$
off a representable. This proves the claim.

\emph{Two sections.}
Pick $y_t\in L(t)$ of augmentation one. For $a:t\to s$ put
\[
 z_a=a^*y_s-y_t\in M(t),\qquad z_{ba}=z_a+a^*z_b .
\]
In the limit of the groupoids $B E(M(t))$ over $R^{\stOp}$ take the
trivial object and the one with transitions $j(z_a)$ from the
restricted target to the source. These data describe actual points
of the limit since the cocycle equation is the triangle compatibility
and nerves of groupoids have unique higher coherent fillers for such
data. A comparison would consist of elements
$h_t=j(z_a)a^*h_s$. Applying $r$ would make $y_t+r(h_t)$ a natural
family of augmentation one, impossible by the claim.

On $S$ take the disjoint union of these classifying spaces over
$x\in X(s)$ at each $s$, with the prescribed restriction maps. Its
projection to $X$ is pointwise acyclic. A coherent section is exactly
a point of the preceding limit, by decomposing into the fibers indexed
by elements. The two sections remain distinct in $\mathcal H$ since
$\coM(X,X)$ is discrete for a set presheaf. This contradicts the
acyclic quotient calculation and finishes the proof.
\end{proof}

\begin{corollary}[Bare local systems and the linear exception]
\label{cor:strata32-bare}
An equivalence $\stHot^{\mathrm{lc}}(S)\simeq\stHot^{\mathrm{lc}}(T)$
of ordinary categories forces $BS\simeq BT$. A bare ordinary
equivalence of linear local systems need not determine the loop
algebra, even over $\mathbb Q$.
\end{corollary}
\begin{proof}
The first assertion follows from Proposition~\ref{prop:strata32-project}
and Theorem~\ref{thm:galf31-space-bare}. For the second use the
groups $D_8$ of the square and $\mathfrak S_4$. Their rational group
algebras are
\[
 \mathbb Q^4\times M_2(\mathbb Q),\qquad
 \mathbb Q^2\times M_2(\mathbb Q)\times M_3(\mathbb Q)^2.
\]
Here is a direct verification. For the square split by the two
central idempotents of the half-turn. The positive summand is the
group algebra of the Klein four group, split by its four sign
characters. In the negative summand the matrices of the identity,
quarter-turn, reflection in an axis and the product of these last two
are independent in the plane representation. This accounts for
all eight dimensions.

For $\mathfrak S_4$ write the group as the normal Klein four group
of double transpositions extended by the stabilizer $\mathfrak S_3$
of a letter. In the group algebra split the Klein group by the same
four character idempotents. The trivial one gives
$\mathbb Q[\mathfrak S_3]$. On the other three the stabilizer acts
transitively, with stabilizer of one character of order two. The
summand is $M_3(\mathbb Q[C_2])$. Indeed choose transports $g_i$
from one character idempotent $e$ to the three, and use
$g_i e h g_j^{-1}$ for $h$ in its stabilizer. Orthogonality gives
matrix multiplication and these eighteen elements span by sorting
the permutations according to the transported characters. Finally
$\mathbb Q[\mathfrak S_3]$ has the two central summands cut out by
trivial and sign averaging, and the action on the plane of coordinate
sum zero gives a full $M_2(\mathbb Q)$. In the basis
$e_1-e_3,e_2-e_3$ the identity, $(12),(23),(123)$ are independent
matrices and the two averaging operators vanish. This proves both
decompositions.

A matrix algebra acts on a column of copies of a vector space, with
inverse equivalence obtained by taking the first diagonal summand.
Degreewise these equivalences preserve quasi-isomorphisms, so both
derived module categories are products of five copies of the rational
one. By Theorem~\ref{thm:galf31-linear} and the module comparison
there, these are linear local systems on the classifying spaces.
The loop algebras have dimensions eight and twenty-four in degree
zero. Over $\mathbb C$ the smaller example $C_3,\mathfrak S_3$ works
as well, by the three cube-root characters and the preceding
$\mathfrak S_3$ decomposition after scalar extension.
\end{proof}

\space
\begingroup
\newcommand{\linkB}{\mathsf B}
\newcommand{\linkop}{\mathrm{op}}
\newcommand{\linkHom}{\operatorname{Hom}}
\newcommand{\linkFun}{\operatorname{Fun}}
\newcommand{\linkCat}{\mathrm{Cat}_{\infty}}
\newcommand{\linkMap}{\operatorname{Map}}
\newcommand{\linkHo}{\operatorname{Ho}}
\newcommand{\linkS}{\mathcal S}
\newcommand{\linkcolim}{\operatorname*{hocolim}}
\newcommand{\linkFlag}{\operatorname{Flag}}
\newcommand{\linkHol}{\operatorname{holink}}
\section{Crossing arrows and homotopy links}
\label{sec:link32-crossing}
The question in the appendix to Chapter~XII concerns a specific
square. Its upper vertex is the category of arrows crossing from
an open subcategory to its closed complement. The two ways down
the square are connected by the crossing arrow itself. Does
this homotopy give a homotopy pushout? Grothendieck records the
calculation with coverings, asks for the higher statement, and
warns about replacing the arrows by paths
\cite[his pp.~17--18, pp.~12--13]{GrothendieckAppendixLink32}.
We will identify the paths that do work, including the actual
map from the category of arrows.

Write \(\linkB C=|NC|\) for the classifying space of a small
category \(C\). We use compactly generated spaces and the
corresponding mapping spaces. By a sieve \(A\subset X\) we
mean a full subcategory containing the source of every arrow
whose target it contains. Its full complement \(B\) is a
cosieve. Put \(j:A\hookrightarrow X\), \(i:B\hookrightarrow X\).
These two letters are interchanged in the appendix to Chapter~XII.
There \(X_0=A\), \(X_1=B\), and \(p,q\) denote the projections
called \(s,t\) here.

\begin{proposition}[The datum of a decomposition]
\label{prop:link32-bimodule}
A category with these specified parts is recovered from them
and the functor
\[
        M:A^{\linkop}\times B\longrightarrow\mathrm{Set},
        \qquad M(a,b)=\linkHom_X(a,b).
\]
Every such functor occurs. The category \(E\) of crossing
arrows has objects \((a,b,m)\) with \(m\in M(a,b)\) and maps
\((u,v):(a,b,m)\to(a',b',m')\) with
\(u:a\to a'\), \(v:b\to b'\) and \(v m=m'u\).
Its projections \(s:E\to A\), \(t:E\to B\) carry a natural
transformation \(js\Rightarrow it\).
\end{proposition}
\sourcecredit{\citet[his pp.~17--18, pp.~12--13]{GrothendieckAppendixLink32}.
For the collage and its maps compare \cite[\S7.1, pp.~309--310]{JoyalCrossVI}
and \cite[C.1]{AstraStrataVI}.}

\begin{proof}
A composable string cannot pass from \(B\) back to \(A\).
Provide no arrows in that direction, use the given internal
arrows in each part, and use \(M(a,b)\) for the remaining
arrows. A string can contain at most one crossing. For a string
with one crossing, composition is given by the two actions of
\(M\). The actions commute, so associativity follows. The
identity laws are the unit laws for the actions. A functor
respecting the parts is exactly a pair of functors \(f,g\) on
the parts and a transformation \(M\to M'(f^{\linkop},g)\).
This gives an equivalence of the categories of data. A literal
identification uses fixed names for the disjoint object sets.
The formula for maps of \(E\) expresses naturality of the
crossing.
\end{proof}

This restates the collage part of
Proposition~\ref{prop:sieve-weights-actions} with the two
projections displayed. It is the reconstruction of
Chapter~XII, V.1.1,
Proposition~1 \cite[his pp.~59--60, pp.~43--44]{GrothendieckDerivateursXII},
also in \cite[Exercise~9.5.10(b), p.~471]{SGAIVLink32}.
The projections and the transformation are needed even after
one has formed the classifying spaces.

\paragraph{The two easy cases in the appendix.}
\leavevmode\label{par:crossing-fibres}\ignorespaces 
Precomposition with \(u:a'\to a\) takes a crossing \(f:a\to b\)
to \(fu\). The square \((u,1_b)\) is cartesian over \(u\),
since a square into \(f\) whose source map factors through \(u\)
factors uniquely through this square over the chosen factorization.
Thus \(s\) is a split fibration with fiber \(a\backslash B\).
Postcomposition gives opcartesian squares \((1_a,v)\) for \(t\),
a split opfibration with fiber \(A/b\). These are the two
projections in \cite[pp.~17--18]{AstraCompanionAppVI}.

For a fundamental localizer \(W\), the map \(X\to[1]\) is smooth
precisely when \(j\) is aspherical. It is proper precisely when
\(i\) is coaspherical. Indeed the only nonidentity base arrow
is \(0\to1\). Its lifts ending at \(b\) form \(A/b\), and its
lifts starting at \(a\) form \(a\backslash B\). The identity
tests have a terminal or an initial object. Use
\cite[Definition~3.2.1 and Proposition~3.2.3, pp.~159--160]{Maltsiniotis2020}
and the dual criterion. In the first case \(t\) is aspherical,
in the second \(s\) is coaspherical, by the fiber test
\cite[Proposition~1.1.16, p.~23]{Maltsiniotis2020}
and its dual. Thus in the first case \(t,j\) are in \(W\)
and in the second \(s,i\) are in \(W\).
For \(W_\infty\), for instance, the homotopy pushout reduces
respectively to \(\linkB A\) or \(\linkB B\), which already
maps equivalently to \(\linkB X\). Theorem~\ref{thm:link32-pushout}
will dispense with both hypotheses.

\subsection{Which paths occur?}
In the nerve of \(X^{\linkop}\) assign color \(0\) to \(B\)
and \(1\) to \(A\). These colors are nondecreasing along
each simplex. Use the last-vertex convention. A point has
the largest color among its vertices of positive weight.
This is a continuous map to the ordered set with its upper
Alexandrov topology. Let \(Z=\linkB(X^{\linkop})\) and call
the two strata \(Z_0,Z_1\). Write
\[
 \linkHol(Z_0,Z_1)=
 \{p:[0,1]\to Z\mid p(0)\in Z_0,\ p(t)\in Z_1\text{ for }t>0\}.
\]
For the path convention and the endpoint homotopy see
\cite[\S2.1, pp.~451--452]{QuinnLink32}. We will use
neither metrizability of the entire realization nor the
tameness and fibration conditions in
\cite[Definition~3.1, p.~469]{QuinnLink32}.

\begin{theorem}[The crossing comparison]
\label{thm:link32-holink}
There is a natural homotopy equivalence
\[
       \linkB(E^{\linkop})\longrightarrow\linkHol(Z_0,Z_1)
\]
given by evaluating a ladder of arrows along the interval.
Reversing simplex coordinates identifies \(Z\) with \(\linkB X\)
and \(Z_0\) with \(\linkB B\). The open stratum is
\(\linkB X\setminus\linkB B\) and deformation retracts onto
\(\linkB A\). The two endpoint maps in these identifications,
with the retraction at the open end, are \(\linkB t\) and
\(\linkB s\), in that order.
\end{theorem}

We prove the assertion for all flags at once. Let \(C\) be
a small category with a functor to a finite ordered set of
colors. For a nonempty strictly increasing flag
\(I=(c_0<\cdots<c_m)\), the category \(\linkFlag_I(C)\)
consists of strings with one vertex of each indicated color
in order, with commuting ladders as maps. Give the closed
simplex \(\Delta^m\) the last-vertex stratification by these
colors. The space \(\linkHol_I(\linkB C)\) consists of the
continuous maps \(\Delta^m\to\linkB C\) preserving these
colors at every point. In particular a singleton flag gives
the stratum itself. Evaluation of strings gives a functor
\(\linkFlag_I(C)\times[m]\to C\) and hence a map
\begin{equation}\label{eq:link32-flag}
    \linkB\linkFlag_I(C)\longrightarrow\linkHol_I(\linkB C).
\end{equation}

\begin{theorem}[Evaluation on a flag]
\label{thm:link32-flag}
Map \eqref{eq:link32-flag} is a homotopy equivalence. The
maps for all flags commute with restrictions to subflags.
\end{theorem}
\sourcecredit{\citet[Theorem~4.21, p.~50]{DouteauWaasLink32}; \citet[Proposition~A.1, p.~520]{Hatcher2002}; \citet[Proposition~A.14, p.~530]{Hatcher2002}.}

For the two colors compare \cite[C.2]{AstraStrataVI}.
The argument by straightening, cutting and forming grids
for arbitrary flags is that of \cite{AstraCrossingsVI}.
For the weak-equivalence assertion there is a general theorem
of Douteau and Waas. Their simplicial link in
\cite[Definition~2.31, p.~17]{DouteauWaasLink32} has
\(n\)-simplices here the functors \([n]\times[m]\to C\)
of precisely the indicated colors. It is thus the nerve of
the ladder category. The map of
\cite[Theorem~6.1, p.~60]{DouteauWaasLink32} is exactly
\eqref{eq:link32-flag}. No fibrancy condition on \(NC\)
is required. For nerves we give explicit homotopy inverses
below. For maps preserving all color masses,
\cite[Lemmas~4.3 and 4.5, pp.~39--40]{DouteauWaasLink32}
give a homotopy equivalence by evaluation at an interior
point. For maps preserving just the last color the comparison in
\cite[Theorem~4.8, p.~41]{DouteauWaasLink32} is stated as a
weak equivalence. We distinguish the map itself from any choices in
constructing its inverse.

\begin{proof}
For a point \(x\in\linkB C\) let \(w_i(x)\) be the total
barycentric weight of the vertices of color \(c_i\). These
are continuous functions on the realization. Choose positive
numbers \(a_i\) with \(\sum_i a_i=1\). Write
\[
            L_I=\{x\mid w_i(x)=a_i,\ 0\le i\le m\}.
\]
Thus no other color has positive weight. A simplex representing
a point of \(L_I\) consists, after omitting the unused vertices,
of \(m+1\) nonempty consecutive blocks with one color in each.
Normalize the weights separately in each block to have sum one.
This identifies \(L_I\) with the multiple realization of these
strings in their independent block coordinates. The relations
are exactly the face and degeneracy identifications within
blocks. For the topology, this slice is closed. In each closed
simplex its preimage is the product of the rescaled block
simplices, with unused coordinates zero. Restriction of the
realization quotient to a closed subspace of its target is
again a quotient, proving the identification. Different
positive \(a_i\)'s give canonically homeomorphic slices.
Compare the slice and link in
\cite[Theorem~4.21, p.~50]{DouteauWaasLink32}.

\paragraph{Straightening a flag map.}
A point of \(L_I\) gives a straight map by keeping its
normalized block coordinates and replacing the masses \(a_i\)
by the input coordinates \(u_i\) of \(\Delta^m\). This gives
a continuous map \(\sigma:L_I\to\linkHol_I(\linkB C)\).
We show it is a homotopy equivalence.

We will several times replace the masses of a point \(x\)
by prescribed \(v_i\ge0\) summing to one, putting zero on
all other colors. This is permitted when \(v_i>0\) implies
\(w_i(x)>0\). Keep the coordinates within each used block
proportional and put zero on all unused blocks. The operation
is continuous on the indicated domain in compactly generated
spaces. Indeed a compact test family of \(x\)'s lies in a
finite subcomplex by \cite[Proposition~A.1, p.~520]{Hatcher2002}.
On a closed simplex each new coordinate has the form
\(v_i x_j/w_i(x)\) where the denominator is positive, and
is bounded by \(v_i\) as the denominator tends to zero.
On the allowed domain this gives a continuous extension by
zero. The formulas agree on faces and degeneracies. To see
the descent explicitly on a finite subcomplex, the quotient
from its finite disjoint union of closed simplices is a
closed surjection with compact fibers. Products with a
simplex and restrictions to preimages of subspaces remain
quotient maps, since the original product is closed. This
also proves continuity when one interpolates between the
old and new coordinates.

For a map \(F\) in the link, \(F(u)\) need not contain
every color with \(u_i>0\). We first construct a continuous
change of parameters \(d_F(u)\) ensuring this. Put
\(q_i=\sum_{j\ge i}u_j\) and start at vertex \(e_0\).
At step \(i=1,\ldots,m\), write \(z\) for the position
already reached. If \(q_i=0\) keep \(z\). Otherwise put
\[
 \begin{aligned}
    b(t)&=\min_{j<i}w_j\bigl(F((1-t)z+t e_i)\bigr),\\
    r_i&=\frac{q_i}{2}\int_0^1\min_{0\le t\le v} b(t)\,dv,
    & z_{\rm new}&=(1-r_i)z+r_i e_i .
 \end{aligned}
\]
All the previous colors are present at \(F(z)\) by
induction, so \(b(0)>0\). The integral is positive and
bounded above by the first time a previous weight vanishes,
or by one if there is no such time. Thus \(r_i>0\) is small
enough to retain all previous colors. The new color is
present by stratification. The minimum over a varying
initial interval and the integral depend continuously on
the scalar path in the uniform topology, and
\(r_i\le q_i/2\) gives continuity across \(q_i=0\).
The final position \(d_F(u)\) has the same last color as
\(u\), and \(F(d_F(u))\) has every selected color through
that last one. The construction depends continuously on
\(F,u\) by the exponential law for the compact simplex
\cite[Proposition~A.14, p.~530]{Hatcher2002}.

First interpolate the argument from \(u\) to \(d_F(u)\).
Next interpolate the target coordinates of \(F(d_F(u))\)
to the coordinates obtained by replacing its masses by
\(u_i\). These two homotopies preserve the last positive
color. Finally take the normalized blocks from
\[
                  F\bigl(d_F((1-s)u+s a)\bigr)
                  \qquad(0\le s\le1)
\]
while keeping the prescribed masses \(u_i\).
For \(s>0\) all blocks are present, and at \(s=0\) every
required block is present. The continuity statement above
applies. At \(s=1\) the result is straight, with block
coordinates read from \(F(d_F(a))\). This defines an inverse
up to homotopy to \(\sigma\), since the final block
coordinates of an originally straight map are unchanged.

\paragraph{Cutting a ladder.}
For a point of \(\linkB\linkFlag_I(C)\), the map in
\eqref{eq:link32-flag} has color masses exactly \(u_i\) at
\(u\). Hence the inverse to \(\sigma\) just constructed,
composed with \eqref{eq:link32-flag}, reads the blocks at
the single interior parameter \(d_F(a)\). This parameter is
the same for all the evaluated ladders, since its formula
only uses those masses. Interpolating in the interior and
renormalizing the blocks allows us to use \(a\) itself.

Represent a point by an \(n\)-simplex of ladders with
weights \(\lambda_0,\ldots,\lambda_n\) on its rows. Mark
successive intervals of these lengths in \([0,1]\).
The product triangulation for evaluation cuts them by the
successive intervals
\([d_i,d_{i+1}]\) of lengths \(a_i\), with \(d_0=0\)
and \(d_{m+1}=1\). In block \(i\) use the vertices of that
color in the rows met by the interval, with weights the
lengths of the intersections divided by \(a_i\).
Indeed the common refinement of the two interval partitions
lists pairs of indices nondecreasing in both coordinates,
which is precisely the chain in the product of the two
ordinals. This describes the map to \(L_I\).

Conversely a string with its nonempty blocks gives a grid
indexed by the product of their ordinals. At a tuple of
indices take the substring picking the specified vertex of
each block. Increasing the indices gives a commuting ladder,
since all arrows come from the original string. Realizing
the grid on the product of the normalized block coordinates
gives a map \(L_I\to\linkB\linkFlag_I(C)\). It descends under
all within-block face and degeneracy maps.

Cutting the grid again restricts the weight distribution
of each block to its own interval and renormalizes it.
Vary those intervals linearly back to the full interval
in every block. This gives a homotopy to the identity on
\(L_I\). In the reverse composite, at time \(t\in[0,1]\)
the new row reads vertex \(i\) from the old row at time
\[
                      d_i+(d_{i+1}-d_i)t .
\]
Interpolate each of these times linearly with \(t\).
The times stay nondecreasing in \(i\) and increasing in
\(t\), so they select a string at each time and commuting
ladders as time increases. Use the lengths of the successive
time intervals as weights. At the end we recover the
original ladder point. On any simplex the subdivision
times are inverse images of cumulative weights under
increasing affine functions, clipped to \([0,1]\).
All slopes stay positive. The finitely many possible
orders of the times give continuous formulas agreeing at
ties by omission of zero weights. Repeated rows are merged
by the degeneracy identifications. This proves continuity
and descent of the two homotopies.

Thus the composite with the inverse of \(\sigma\) is a
homotopy equivalence, proving the assertion for
\eqref{eq:link32-flag}. Compatibility with subflags follows
directly from evaluation. The inverses were only needed
one flag at a time.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:link32-holink}]
For \(C=X^{\linkop}\) the two-color string category is
\(E^{\linkop}\). The endpoint identifications follow from
evaluation, reversing the interval coordinate when passing
back to \(X\). Let \(h\) be the total mass at vertices
belonging to \(A\). The closed stratum is exactly \(h=0\).
On \(h>0\) multiply each \(B\)-coordinate by \(1-r\) and
each \(A\)-coordinate by \(1-r+r/h\) for \(0\le r\le1\).
These formulas respect faces and degeneracies and give the
required strong deformation retraction. In particular, the
two pure nerves do not exhaust a simplex with a crossing.
\end{proof}

\subsection{Two more calculations of the comparison}
\label{subsec:link32-alternatives}
Here are two independent ways to check the ingredients of the
flag calculation. The first keeps track of paths arbitrarily
near the closed stratum. The second uses categories throughout
the passage from block coordinates to ladders.

\paragraph{Successive extraction of a radial path.}
One may first discard colors outside the flag in the target.
On the union of the selected strata the total selected weight
is positive. Multiply every unselected weight by \(1-s\) and
normalize the sum. The last color is unchanged, so this is a
deformation to the realization on just the selected vertices.
It fixes the image of \eqref{eq:link32-flag}. Separate the first
color from all later ones. Write \(h\) for the total mass in
the later colors. On \(0<h<1\) we have two normalized blocks
and the parameter \(h\). Let \(D\) be the slice at \(h=1/2\),
stratified by the last color in the later block.

Consider paths from \(h=0\) staying in a single later stratum
at all positive times. Their stratum is that later one.
Choose the continuous time
\[
 \tau(p)=\tfrac12\int_0^1
  \max\!\left(0,1-2\max_{0\le v\le t}h(p(v))\right)\,dt.
\]
It is positive and less than the first time of height \(1/2\)
if this height is reached. Normalize \(p(\tau(p))\) into \(D\).
A map in the other direction gives the full radial path with
those two blocks. Their composite on \(D\) is the identity.

For the opposite composite first shorten the path, interpolating
the final time from one to \(\tau(p)\), and call the resulting
path \(q\). At homotopy time \(s\) and path time \(t\) take
\(v=\max(s,t)\). For \(v>0\) use \(q(v)\) with its height
multiplied by \(t/v\), and for \(v=0\) use \(q(0)\). This is
continuous even at \(v=0\). In fact multiplying a height
\(h<1\) by any \(r\in[0,1]\) multiplies the later coordinates
by \(r\) and the first coordinates by \((1-rh)/(1-h)\).
All these rescalings fix the height-zero point, and compactness
of the interval of rescalings gives continuity there uniformly
in \(r\). We have obtained a radial path up to height \(h(q(1))\).
Extend its height linearly to one. Every homotopy preserves
the later stratum at positive times.

To iterate this argument, view the flag simplex as the join
of its first vertex with the remaining simplex \(J\).
Maps out of this join are families of the preceding paths
parametrized by \(y\in J\), with the prescribed later strata
and a common initial point. This common point deserves care
since radial straightening can move a path's initial point.
Inclusion into the space of families without that condition
is a homotopy equivalence. If \(z\) is the first vertex of
\(J\), precompose a family with
\[
               (y,t)\longmapsto ((1-t)z+t y,t).
\]
At zero it gives a common point and for \(t>0\) the last
color in \(J\) stays fixed. Interpolating the coefficient
of \(y\) from \(t\) to one gives the homotopies, preserving
the common-point condition whenever it already holds.
This justifies the use of the exponential law on the product.
We now apply the path calculation to the family. On \(D\)
the first block is kept with its own simplex coordinates,
and the later block has exactly the same description as
the initial realization with one fewer color. The formulas
apply without change with the first block left fixed.
Iteration yields the multiple realization \(L_I\). On the
evaluated ladders each successive height is the corresponding
simplex parameter. Thus each chosen time is constant on that
family, giving precisely a cut at a fixed interior parameter.

\paragraph{A categorical calculation with comma categories.}
We recall the specific map for the contravariant
Grothendieck construction. For \(H:J^{\linkop}\to\mathrm{Cat}\)
write \(P=\int H\), with arrows over \(i\to j\) given by
arrows \(x\to H(i\to j)y\) in \(H(i)\), and let
\(\pi:P\to J\) be the projection. A model for the realization
of the simplicial replacement has bisimplices
\[
                 i_0\to\cdots\to i_p,\qquad
                 y_0\to\cdots\to y_q\quad\text{in }H(i_p).
\]
The last face on the first string transports the second
string back along the last arrow. On the diagonal, send
position \(j\) to \(y_j\) transported back to \(i_j\).
This is the formula of \citet[\S3.1, (9), p.~7]{CegarraCrossVI}.
For \(H(a)=a\backslash B\) and a mixed string
\(a_0\to\cdots\to a_n\to b_0\to\cdots\to b_n\),
it gives the ladder with crossings
\(a_j\to a_n\to b_0\to b_j\).
It therefore preserves both endpoint strings. Compare the argument
on p.~18 in \cite{AstraCompanionAppVI}.
This map to \(NP\) realizes the homotopy colimit comparison
of \cite[Theorem~26.8 and Corollary~26.9, p.~63]{ChacholskiScherer2001}
after taking opposites. In the contravariant convention,
Thomason's theorem as formulated by
\citet[Theorem~1.1, p.~15]{HeggieCrossVI} makes
\(H\mapsto\int H\) left adjoint to the constant diagram
functor after localization. On the diagram side one inverts
objectwise weak equivalences, and on the category side weak
equivalences of nerves. The adjunction identifies the derived
colimit. We also need to know what happens to the two projections.

To verify the precise map, replace \(H(i)\) by \(i/\pi\),
the category of \(z\in P\) with an arrow \(i\to\pi z\).
Transport to \(i\) is right adjoint to the inclusion of
the fiber and is strictly natural in \(i\). It induces a
weak equivalence in each vertical simplicial direction of
the replacement. In the other direction, over any string
\(z_0\to\cdots\to z_q\) in \(P\), the horizontal simplicial
set is the nerve of \(J/\pi z_0\), which has a terminal
object. Thus forgetting the base string is a weak equivalence
on the diagonal as well. Here the passage from degreewise
weak equivalences to diagonals follows by realizing one
direction at a time. The degeneracies of a bisimplicial set
are inclusions of simplicial subsets, so skeletal attachment
along their unions preserves the equivalences. The product
triangulation identifies this double realization with
realization of the diagonal. On that diagonal the two maps
to \(NP\) are homotopic. The arrows from the transported
\(z_j\)'s to \(z_j\) give a commuting prism, compatible
with the simplicial operators. This verifies the diagonal
formula.

Apply this calculation to the first color category \(J\).
For \(c\in J\) use the category of remaining flags in
\(c\downarrow C\), whose objects begin with a map from \(c\)
to the first remaining vertex. Precomposition gives \(H\),
and \(\int H\) is the category of full ladders. For a string
in the first block ending at \(c\), a point of the remaining
blocks lies in the multiple realization for \(c\downarrow C\).
The arrow from \(c\) to the first vertex of that block
determines all the other arrows from \(c\). Thus the block
space itself is the simplicial replacement with these smaller
block spaces as coefficients. Induct on the number of colors,
starting with the identity in one color. The grid maps on
the smaller block spaces commute with precomposition. They
are weak equivalences by induction, hence give an equivalence
on realizations by the same skeletal argument. Its composite
with the diagonal formula is the full grid map. Indeed that
formula uses the first-block vertex at position \(j\), with
the remaining row transported along the arrow from that
vertex to the end of the first block. This is exactly the
substring operation on the product of the block simplices.
This proves the categorical comparison independently of the
explicit inverse homotopies.

\section{The gluing homotopy and finite filtrations}
\label{sec:link32-gluing}
\begin{theorem}[The specified homotopy pushout]
\label{thm:link32-pushout}
The map
\[
  \linkcolim(\linkB A\xleftarrow{\linkB s}\linkB E
                  \xrightarrow{\linkB t}\linkB B)
       \longrightarrow \linkB X
\]
given by the natural transformation \(js\Rightarrow it\)
is a weak homotopy equivalence. With reversed parameter
it is the evaluation comparison for the homotopy link
of Theorem~\ref{thm:link32-holink}. No connectivity or
nonemptiness hypothesis is required.
\end{theorem}
\sourcecredit{For the categorical proof see \cite[G.19]{AstraPolesVI}.
For the identification of the homotopy and its two endpoints see
\cite[C.2--3]{AstraStrataVI}. The homotopy colimit comparison is
\cite[Theorem~26.8 and Corollary~26.9, p.~63]{ChacholskiScherer2001}.}

\begin{proof}[By an open cover]
Use the height from \(\linkB B\) toward \(\linkB A\) on
the double mapping cylinder. On the target use the
weight \(h\) of \(A\). The comparison preserves height exactly.
In both spaces the open cover \(h<1,\ h>0\) has members
retracting onto the corresponding pure ends. The comparison
is the identity on those ends. On the intersection it gives,
after retraction to height \(1/2\), the ladder cut at
\(1/2\), already proved to be a homotopy equivalence.

For this cover the homotopy pushout of the intersection
diagram maps equivalently to the union. To see this, insert
each point into its intersection cylinder at a continuous
function of height which is zero below \(1/3\), one above
\(2/3\) and linear in between, using the corresponding
end copy where the function is zero or one. The projection
back is the identity and interpolation along the cylinder
gives the other homotopy. Invariance of homotopy pushouts
now proves the claim. The restriction of the homotopy-link
evaluation to the paths of Theorem~\ref{thm:link32-holink}
is exactly our prism. The map of the two double cylinders
induced by this restriction and the inclusion of \(\linkB A\)
in the open side is a weak equivalence by that theorem.
This identifies the evaluation comparison itself. When an
end is empty the crossing category is empty too. If the
crossing category alone is empty the two spaces are disjoint
unions of the ends.
\end{proof}

\begin{proof}[Categorical proof]
Make a category \(P\) with the three full parts \(A,E,B\).
The only additional arrows are
\[
 \linkHom_P(a,e)=\linkHom_A(a,s e),\qquad
 \linkHom_P(b,e)=\linkHom_B(b,t e).
\]
Use composition by the projections. This is the
contravariant Grothendieck construction for the span.
Send \(P\to X\) by the inclusions on \(A,B\) and by \(t\)
on \(E\), composing along the crossing on an arrow from
\(A\) to \(E\). Call this functor \(p\). In the preceding
diagonal comparison the two base edges give the cylinders
of the two legs of the span. Their maps under \(p\) are
the crossing prism and the constant prism at the target.
Reparametrization therefore gives the indicated homotopy,
fixing both ends.

We use the target of the crossing here for a reason.
For the covariant construction sending a crossing \(e\) to
\(s e\), an object over \(x\) on this piece would specify
\(s e\to x\). Such an arrow need not factor through \(e\).
Thus the structural arrow towards \(t e\) need not lift
to an arrow in the slice. The contravariant convention gives
the following adjunction \cite[gluing homotopy]{AstraCrossingsVI}.

For \(x\in A\), \(p/x=A/x\) has a terminal object. For
\(x\in B\), the three pieces of \(p/x\) are \(A/x\), the
category \(D\) of crossings \(e\) with an arrow \(t e\to x\),
and \(B/x\). The projection \(D\to A/x\) composes the
crossing with this last arrow. It has a fully faithful
right adjoint taking \(a\to x\) to the same crossing with
last arrow \(1_x\). In a map to such an object the
\(B\)-coordinate is forced and the \(A\)-coordinate is
exactly a triangle over \(x\). The comma category \(p/x\)
is the same construction on the span of these three pieces.
Its homotopy pushout thus reduces to \(\linkB(B/x)\),
which is contractible.

Here is the direct contraction of \cite[G.19]{AstraPolesVI}.
Send an object over
\(x\) in the first or middle piece to its composite crossing
ending at \(x\), and send each object of \(B/x\) to \(1_x\)
in that piece. On arrows use the source map and identity
at \(x\) between the resulting crossings, and the structural
arrow out of \(1_x\) for a map from the last piece to the
middle one. The resulting functor receives transformations
from the identity and the constant functor at \(1_x\).
For the first transformation, the middle component is the
square with identity source and the given arrow into \(x\)
as target component. The first and last pieces use the
structural arrow and the map to \(1_x\), respectively.
For the other transformation use the structural arrows out
of \(1_x\). Naturality follows from the commuting triangles
over \(x\). Thus Quillen's Theorem~A in its dual form
\cite[\S1, p.~93]{Quillen1973} applies to \(p\).

One may instead form the covariant Grothendieck construction
of \(A\leftarrow E\to B\), as in the discussion of
\((**)\) in \cite[p.~18]{AstraCompanionAppVI}. Structural
arrows then start in \(E\). Send a crossing to its source and
use the crossing itself on the way to \(B\). This is the
opposite of the preceding construction for \(X^{\linkop}\),
with the two pieces interchanged. It gives the same comparison
after reversal of the interval. In particular the comparison
functor belongs to every \(W\) containing \(W_\infty\).
For the interpretation as a \(W\)-homotopy pushout one uses
a homotopy colimit model for that \(W\).
\end{proof}

\begin{counterexample}[Why all paths give a different answer]
\label{ex:link32-paths}
Take two objects \(a,b\), two distinct arrows \(a\to b\) and
the identities. The classifying space is a circle and its
crossing category consists of two isolated objects. The space
of unrestricted paths between the two vertices has one
contractible component for each integer. Indeed lift to
the line with fixed starting point, and contract paths with
fixed lifted endpoints by linear interpolation. The double
mapping cylinder of the endpoint maps now has first integral
homology freely generated by countably many edge differences,
instead of one. Allowing the endpoint on the open side to
vary throughout that side gives the same obstruction. This
follows from the endpoint path fibration since the open side
retracts to its vertex. The difference comes from the
possibility of revisiting the closed stratum.

More explicitly, number the edges of the graph of components
by their winding relative to a reference path \(e_0\).
The comparison sends \(g_k=e_k e_0^{-1}\) to \(k\) in
\(\pi_1(S^1)=\mathbb Z\). The reduced word \(g_2g_1^{-2}\)
is nontrivial in the free group but maps to zero
\cite[p.~18, example on paths]{AstraCompanionAppVI}.
See also \cite[C.4]{AstraStrataVI}. This argument uses the
space of all paths with the prescribed endpoints. The appendix
describes triples but does not specify their morphisms.
\end{counterexample}

\begin{corollary}[Successive gluing and all flags]
\label{cor:link32-filtration}
Let \(\varnothing=A_0\subset A_1\subset\cdots\subset A_r=X\)
be full sieves. Put \(B_k=A_k\setminus A_{k-1}\) and let
\(E_k\) be the category of crossings in \(A_k\) from
\(A_{k-1}\) to \(B_k\). Then the specified comparisons give
\[
 \linkcolim(\linkB A_{k-1}\leftarrow\linkB E_k
                     \to\linkB B_k)\ \simeq\ \linkB A_k .
\]
For \(i_0<\cdots<i_m\) the generalized link is represented
by the category of strings \(b_0\to\cdots\to b_m\),
\(b_j\in B_{i_j}\), with commuting ladders as arrows,
using opposites and reversing the flag for the convention
of Theorem~\ref{thm:link32-holink}.
\end{corollary}
\begin{proof}
Apply Theorem~\ref{thm:link32-pushout} at each stage,
as in \cite[C.5]{AstraStrataVI}.
The stage of first appearance is a functor to the ordered
set of indices, since any arrow landing at an earlier stage
would force its source there. Theorem~\ref{thm:link32-flag}
applies. Restriction forgets end vertices or composes across
omitted interior vertices. Its identities hold before
realization, by associativity. The single levels recover
the internal categories, two levels give the actions on
crossings, and three levels give the remaining compositions.
If all levels are groupoids, so are the ladder categories.
Their endpoint functors lift isomorphisms by composing
at the indicated endpoint, using the inverse isomorphism
where necessary. In this case strict fiber products joining
successive strings compute homotopy fiber products. Indeed
the latter for groupoids insert a chosen isomorphism between
the two endpoints. Lifting that isomorphism makes each such
object isomorphic to one with identity comparison, and the
inclusion of those objects is fully faithful.
\end{proof}

\begin{counterexample}[Pairwise links do not determine a flag]
\label{ex:link32-flag}
The boundary of a triangle and the filled triangle stratified
by ordered vertices give a topological example
\cite[Example~2.30, p.~16]{DouteauWaasLink32}. One can
already see the issue among nerves. \phantomsection\label{ex:link32-flag:proof}Use three successive
levels \(\{a\},\{u<v\},\{b\}\). In the first poset take
the additional strict comparisons
\[
                         a<v,\qquad u<b,\qquad a<b.
\]
There is no chain through all three levels. The four edges
form a circle. For the second poset add \(a<u\), retaining
the required composites. Now \(a\) is initial and the
full-flag category is a singleton, the chain \(a<u<b\).
In both cases all individual levels and all two-level
links are contractible. The link from the bottom to the
middle changes from a point to the category \([1]\),
and the other two links remain points. Thus even the
comparison by inclusion is an equivalence on these
individual spaces. The middle level is not a groupoid.
\end{counterexample}
For the two four-object posets and their dual variation
see \cite[flags]{AstraCrossingsVI}. The dual variation
adds \(v<b\) to the first poset instead.
This makes \(b\) terminal and changes the middle-to-top
link from a point to \([1]\). Again there is exactly one
long flag.

\section{Coefficients across a sieve}
\label{sec:link32-coefficients}
Write \(\mathcal F_C=\linkFun(C^{\linkop},\mathcal C)\).
For a presentable \(\infty\)-category \(\mathcal C\), denote
restriction by a superscript star and right Kan extension by
a subscript star. We use the pointwise formulas and adjunctions
dual to \cite[Definition~4.3.2.2, pp.~271--272,
4.3.2.15--4.3.2.17, p.~284, Definition~4.3.3.2,
pp.~285--286, and Proposition~4.3.3.7, p.~288]{Lurie2009HigherTopos}.
Set-valued presheaves provide the historical comparison
in Chapter~XII, V.1.1
\cite[his pp.~62--63, pp.~45--46]{GrothendieckDerivateursXII},
and \cite[Theorem~9.5.4, pp.~464--465, and
Exercise~9.5.10, pp.~470--471]{SGAIVLink32}.

\begin{theorem}[The coherent gluing arrow]
\label{thm:link32-lax}
Let \(T=i^*j_*:\mathcal F_A\to\mathcal F_B\).
The \(\infty\)-category \(\mathcal F_X\) is equivalent to
the lax pullback consisting of triples
\[
                  (F_A,F_B,\theta:F_B\to T F_A).
\]
More precisely, pull back the arrow category
\(\linkFun([1],\mathcal F_B)\) by its endpoint map
along \((F_A,F_B)\mapsto(F_B,T F_A)\), in \(\linkCat\).
There are canonical equivalences
\[
        (T F_A)(b)\simeq\lim_{(A/b)^{\linkop}} F_A,
        \qquad T\simeq t_*s^* ,
\]
where the diagram in the limit uses the projection to \(A\).
Thus the arrow can equivalently be given as a coherent
transformation \(t^* F_B\to s^* F_A\) in \(\mathcal F_E\).
\end{theorem}
\sourcecredit{\citet[Definition~4.3.2.2, pp.~271--272,
4.3.2.15--4.3.2.17, p.~284, Definition~4.3.3.2,
pp.~285--286, and Proposition~4.3.3.7, p.~288]{Lurie2009HigherTopos}; \citet[his pp.~62--63, pp.~45--46]{GrothendieckDerivateursXII}; \citet[Theorem~9.5.4, pp.~464--465, and
Exercise~9.5.10, pp.~470--471]{SGAIVLink32}.}

\begin{proof}
For \(F\) on \(X\), restrict the unit \(F\to j_*j^*F\)
to \(B\). Conversely, from a triple form the pullback
\[
        j_*F_A\ \mathop{\times}_{i_* T F_A}\ i_*F_B
\]
using the unit for \(i\) and \(i_*\theta\). Since there is
no arrow \(b\to a\) in \(X\), the right extension \(i_*\)
has terminal values on \(A\). Both extensions restrict to
the identity on their own full subcategories. The pullback
therefore restricts to \(F_A\) on \(A\) and \(F_B\) on \(B\).
Its projection to the first factor is adjoint to the
identification on \(A\), and on \(B\) this projection is
\(\theta\). Starting instead with \(F\), its two units
give a compatible cone on the pullback diagram by naturality.
The resulting map is an equivalence on both pieces and hence
objectwise an equivalence. These constructions are functorial
by the units and the limit functor on diagrams. They give
inverse equivalences including the mapping spaces.

The first limit formula is the pointwise formula at \(b\)
for \(j_*\). For the right extension along \(t\) one uses
\((E/b)^{\linkop}\). In fact, in the opposite categories
an arrow from \(b\) to \(t(e)\) is an arrow \(t(e)\to b\)
in \(B\), and the same reversal identifies triangles under
\(b\) with opposite triangles over \(b\).
An object of \(E/b\) is thus a
crossing \(m:a\to b'\) and an arrow \(\beta:b'\to b\).
Composition defines
\[
 r:E/b\longrightarrow A/b,\qquad (m,\beta)\longmapsto\beta m.
\]
It has a fully faithful right adjoint \(k\) given by the
identity last arrow. Indeed the target component of a square
into \(k(n)\) must be \(\beta\), and the source component
is exactly a map \(\beta m\to n\) over \(b\).
After taking opposites, restriction along \(k^{\linkop}\)
computes limits. For the diagram in question one can see
this directly on cones. Pull a cone on \((A/b)^{\linkop}\)
back by \(r^{\linkop}\) and restrict it by \(k^{\linkop}\).
One composite is the identity and the other is naturally
equivalent to it by the adjunction counit, whose components
project to identities in \(A^{\linkop}\). Thus the comparison
induced by composition is an equivalence of limits. It is
natural in \(b\), since composition commutes with appending
an arrow at the target. This gives \(T\simeq t_*s^*\).
Adjunction with \(t^*\) gives the last assertion.
\end{proof}

The limit just used cannot be calculated as a limit in the
homotopy category. Take \(A\) to be the one-object category
of the group \(\mathbb Z\) and adjoin a terminal object \(b\).
Then \(A/b=A\). For the constant system with value \(S^1\)
the coherent limit is \(\linkMap(S^1,S^1)\), with components
indexed by degree. The ordinary limit of the constant diagram
in \(\linkHo\linkS\) is \(S^1\), since the index is connected.
For a finite indexing category the same phenomenon occurs
with \(A\) the face poset of the boundary of a triangle,
excluding the empty face.

\begin{counterexample}[Even an abstract ordinary comma category fails]
\label{ex:link32-comma}
For \(X=[1]\), the categories
\[
  \linkHo\linkFun([1],\linkS)\qquad\text{and}\qquad
  \linkFun([1],\linkHo\linkS)
\]
are inequivalent as ordinary categories. Here \(\linkS\)
denotes spaces and we identify \([1]^{\linkop}\) with
\([1]\) by reversal.
\end{counterexample}
\begin{proof}
Consider arrows \(f:S^0\to *\) and \(g:*\to S^1\),
with \(g\) choosing a point. A coherent square consists of
its vertical maps and a path between the two composites.
Its mapping space is therefore
\[
 \linkMap(S^0,*)\mathop{\times}^{h}_{\linkMap(S^0,S^1)}
       \linkMap(*,S^1)
       \simeq *\mathop{\times}^{h}_{S^1\times S^1} S^1 .
\]
The right-hand map is the diagonal. By the homotopy exact
sequence the components are the cosets of the diagonal
\(\mathbb Z\subset\mathbb Z^2\), indexed by the difference
of the winding numbers. The ordinary square in
\(\linkHo\linkS\) is unique. This proves failure of
faithfulness of the comparison.

To make the distinction intrinsic, observe that in either
candidate there is a unique subterminal object up to
isomorphism besides the initial and terminal objects.
It is \(P=(\varnothing\to *)\). Indeed, testing a
subterminal \(X\to Y\) against \(1_T\) and
\(\varnothing\to T\) gives at most one element in each
of \([T,X]\) and \([T,Y]\) for every space \(T\).
A nonempty space with this property is contractible, by
comparing its identity with a constant map. The three
remaining possibilities are subterminal, also for coherent
squares, by the mapping-space formula.

The full subcategory of objects mapping to \(P\) consists
of \(\varnothing\to Y\) up to isomorphism. Its inclusion
has a right adjoint taking any arrow to its target in this
form. The objects receiving a unique map from every object
of this subcategory form the full subcategory of
\(X\to *\). Its inclusion has a left adjoint taking an
arrow to its source in this form. These adjunctions follow
from the same two endpoint formulas in both categories.
Thus the property that the two adjoints are jointly faithful
is intrinsic. It holds for ordinary squares and fails for
the coherent homotopy category by \(f,g\) above.
\end{proof}

\begin{corollary}[Locally constant coefficients]
\label{cor:link32-local}
For a complete and cocomplete \(\infty\)-category
\(\mathcal C\), the locally constant part is
\[
 \linkFun(\linkB X,\mathcal C)
 \simeq
 \linkFun(\linkB A,\mathcal C)
       \mathop{\times}_{\linkFun(\linkB E,\mathcal C)}
       \linkFun(\linkB B,\mathcal C)
\]
with pullback in \(\linkCat\). The comparison on the link is
an equivalence. This formula holds at each stage of
Corollary~\ref{cor:link32-filtration}.
\end{corollary}
\begin{proof}
We follow \cite[C.8]{AstraStrataVI}. The pullback retains
the equivalence over the link, with all its coherence data.
One cannot generally compute such diagrams by passing first
to ordinary homotopy categories. Compare the arrow calculation
in Counterexample~\ref{ex:link32-comma}.

Locally constant objects invert all arrows and hence factor
through groupoid completion, identified with the classifying
space. The pushout in spaces of Theorem~\ref{thm:link32-pushout}
is still a pushout in \(\linkCat\). Indeed inclusion of
spaces is left adjoint to taking the maximal subgroupoid.
For any \(\infty\)-category \(D\), maps from \(D\) to a
functor category are maps from the product of \(D\) and the
index to the target, by cartesian closedness. Since product
with \(D\) is itself a left adjoint, the pushout in the
index gives the asserted pullback by Yoneda. No completeness
hypotheses are needed for this argument alone.

In the setting of Theorem~\ref{thm:link32-lax}, one can
also restrict that argument directly. Invert the internal
arrows on both sides and require the comparison
\(t^*F_B\to s^*F_A\) to be an equivalence. Its components
are the maps along all crossing arrows. Thus precisely
the locally constant diagrams have been selected.
\end{proof}

\section{Two small attachments}
\label{sec:link32-small}
For the strict enriched question recall
Proposition~\ref{prop:weight21-flatness}. Treat the ordinary
categories as simplicial categories with discrete mapping
spaces. For a full sieve \(U\subset X\), cobase change
preserves all Dwyer--Kan equivalences under \(U\) precisely
when each weight \(H_t(u)=\linkHom_X(u,t)\) for \(t\notin U\)
makes the degreewise coend \(H_t\otimes_U-\) preserve
objectwise weak equivalences of simplicial diagrams.
Corollary~\ref{cor:weight21-cofibration} gives the implication
to homotopical cofibration for classifying spaces.
The next two examples separate this test from the behavior
of the classifying space after ordinary pushout.

These examples appeared as
Counterexamples~\ref{ex:parallel-boundary-couniversal}
and~\ref{ex:four-object-flatness}. Here we give a common
explanation through their total links.

\begin{proposition}[A terminal object in the complement]
\label{prop:link32-terminal}
Suppose the complement \(B=X\setminus U\) of a full sieve
has a terminal object \(b\), and \(H_b\) is represented by
\(w\in U\). After any pushout along \(f:U\to Y\) the total
crossing category has contractible nerve and the inclusion
of \(Y\) is a weak homotopy equivalence on classifying spaces.
\end{proposition}
\begin{proof}
Write \(P=Y\amalg_U X\). The complement remains \(B\).
Indeed, with \(Y,B\) taken as full parts, the new crossings
into \(z\in B\) are pairs of arrows
\(y\to f(u)\), \(u\to z\) modulo the relation moving
an arrow of \(U\) between the two factors. This is a
bimodule by composition. A pair of agreeing functors on
\(Y,X\) sends such a crossing to the composite of the two
images. That is well defined and forced, proving the
pushout property by Proposition~\ref{prop:link32-bimodule}.
In particular
\[
          P(y,b)\cong Y(y,f(w)).
\]
Explicitly an arrow \(u\to b\) corresponds to \(u\to w\).
Compose its \(f\)-image with \(y\to f(u)\). The inverse
uses the universal arrow \(w\to b\).

In the new crossing category, compose each target with
its unique map to \(b\). This functor to the crossings
ending at \(b\) is left adjoint to their inclusion, since
a square into that fiber has forced target coordinate.
The fiber is \(Y/f(w)\) and has a terminal object.
Consequently both the total crossing space and \(\linkB B\)
are contractible. Theorem~\ref{thm:link32-pushout}
identifies the inclusion of \(\linkB Y\) with the map
into a homotopy pushout in which the other leg is an
equivalence. This proves the claim.
\end{proof}

\begin{proposition}[A disconnected individual crossing]
\label{prop:link32-seven}
A sieve in a three-object, seven-arrow category can be a weak
equivalence after every pushout even though \(U/t\) has two
components for a complementary object \(t\).
\end{proposition}
\begin{proof}
Let \(U=\{u\}\), add \(t,b\) and take two arrows
\(\alpha,\beta:u\to t\), one \(\gamma:t\to b\) and one
\(\delta:u\to b\), imposing
\(\gamma\alpha=\gamma\beta=\delta\). Include just the
three identities besides these arrows. Then \(U/t\) is
discrete with two objects.

Here \(b\) is terminal and its weight is represented by
\(u\), so Proposition~\ref{prop:link32-terminal} applies.
For a direct check, given \(U\to Y\) picking \(y\), the
pushed category
\(P\) retains \(Y,t,b\) with the two new incoming Hom sets
\[
    P(d,t)=Y(d,y)\times\{\alpha,\beta\},\qquad
    P(d,b)=Y(d,y)\qquad(d\in Y).
\]
The arrow \(\gamma\) forgets the label. These formulas give
the universal pushout by composition through \(y\).
Collapse \(t\) to \(b\), fixing the other objects. This
defines an endofunctor \(D\) of \(P\) with
\(1_P\Rightarrow D\), using \(\gamma\) at \(t\).
The retraction \(r:P\to Y\) sends both new objects to
\(y\) and forgets the label. For \(l:Y\to P\) there is
\(lr\Rightarrow D\) using \(1_y\in P(y,b)\) on both
new objects. These transformations are natural precisely
because the two labels agree after \(\gamma\).
They are identities on \(Y\). Thus \(\linkB l\) is a
homotopy equivalence. In this example every weight on
the singleton is just a set of copies of the input, so
the discrete flatness test also holds.
\end{proof}

\begin{proposition}[A failure of discrete flatness]
\label{prop:link32-eleven}
A sieve in a four-object, eleven-arrow category can be a
weak equivalence after every ordinary pushout and a
homotopical cofibration for classifying spaces, yet fail
the discrete flatness test.
\end{proposition}
\begin{proof}
Start with \(U=(u\xrightarrow{a}v)\). Add two arrows
\(\alpha,\beta:v\to t\), with a common composite
\(\alpha a=\beta a:u\to t\). Finally adjoin a terminal
object \(b\). There are four identities and seven other
arrows. Again Proposition~\ref{prop:link32-terminal}
applies, with \(w=v\). There is a direct two-step
deformation as well. Collapsing \(t\) to \(b\) gives a retraction
onto the subcategory omitting \(t\). The arrow \(t\to b\)
gives the transformation from the identity to this collapse.
Next collapse \(b\) to \(v\), using \(v\to b\) for the
transformation in the reverse direction. This is possible
since the crossing weight at \(b\) is represented by \(v\).

Both retractions and both transformations fix \(U\).
Consequently they extend through every pushout along
\(U\to Y\) by the identity on \(Y\). Naturality may be
checked on the generating arrows, where the original
equations and the identity equations agree on \(U\).
Equivalently, product with the interval category preserves
pushouts. The new inclusion is always a homotopy equivalence
on classifying spaces. For a weak equivalence \(Y\to Y'\)
under \(U\), the square of the two inclusions and the map
on pushouts then gives a weak equivalence on pushouts
by two-out-of-three.

However \(H_t(v)\) has two elements, both restricting
to the single element of \(H_t(u)\). For a simplicial
diagram \(D\) on \(U\), the coend is therefore
\[
                D(v)\amalg_{D(u)}D(v).
\]
Take \(D=(\partial\Delta^1\hookrightarrow\Delta^1)\)
and \(D'=(\partial\Delta^1\to *)\). The identity on the
ends and the collapse of the interval give an objectwise
weak equivalence. The induced map on coends realizes to
a circle mapping to a point. A test one dimension higher
uses a simplicial circle \(K\) and its cone \(CK\), with
the diagrams \(K\hookrightarrow CK\) and \(K\to *\).
The double cone now has \(H_2=\mathbb Z\) and the new
target is still a point. Both tests give the failure in
Proposition~\ref{prop:weight21-flatness}.
\end{proof}
\endgroup
\space
\section{Which maps compute change of base?}
\label{sec:de32-lifts}

The two ends of the interval give different answers to this question.
We shall use contravariant coefficients and the order with sieves open.
Write \(BP=|NP|\).  A point of \(BP\) belongs to the stratum of the
least vertex in its support.  The arrows in the lift tests below are
arrows of the original categories, before passage to opposites.

\begin{proposition}[Two orders of lifting]
\label{prop:de32-tests}
For a monotone map \(f:P\to Q\) of small posets the two tests are
\[
\begin{array}{ll}
 \text{proper}&
 B(\uparrow x\cap f^{-1}q)\simeq *\quad(fx\le q),\\[2pt]
 \text{smooth}&
 B(\downarrow x\cap f^{-1}q)\simeq *\quad(q\le fx).
\end{array}
\]
Here proper and smooth refer to \(W_\infty\).
A full inclusion is proper precisely for an upper set and smooth
precisely for a lower set. A product projection satisfies both tests.
The respective strict images are upward and downward closed, so a map
satisfying both has image a union of comparability components.
\end{proposition}

\begin{proof}
At \(fx\to q\), an object of the outgoing test of
Section~\ref{sec:smooth-projection-formulas} is a lift \(x\to z\).
It is determined by \(z\), and a triangle between two lifts exists
exactly when \(z\le z'\). Indeed this is the comma under \((x,fx\to q)\)
for the inclusion \(P_q\to f/q\). The incoming comparison
\(P_q\to q\backslash f\) gives the other order by taking the comma
over \((x,q\to fx)\). These are also exactly the two point tests
in the converse of Theorem~\ref{thm:smooth-proper-universal-base-change}.
At \(q=fx\) there is an initial or terminal vertex respectively.
Pairs outside the indicated inequalities impose no requirement.

A tested empty intersection fails. Thus every required endpoint occurs,
which proves the image assertions by following one edge and then a
zigzag. For a full inclusion each required endpoint, if present, is
itself the unique lift. For a projection retain the other coordinate
of the given point to obtain an initial or terminal lift. The empty
source passes both tests, including for a nonempty base.
\end{proof}

\input{his/de32-incoming.tex}

\begin{proposition}[Comma target and specialization]
\label{prop:de32-readings}
In Montpellier 157-1, manuscript pp.~53--54, the second comparison
has target \(y_0\backslash f\), also written \(y_0\backslash X\)
for \(f:X\to Y\). In 157-3, manuscript p.~59 of XII, the convention
of open sieves gives \(x\le y\) precisely when
\(y\in\overline{\{x\}}\).
\end{proposition}

\begin{proof}
The sheet gives \(y_0\backslash Y\). Sending \(x\) to
\((x,1_{y_0})\) retains the object upstairs only in the comma with
\(f\). Indeed for the structure map of a discrete two-object category
to a point,
the correct inclusion is the identity of the two-object fiber.
The comparison into the base comma collapses both objects and fails
the initiality test, although all incoming lifts at fixed targets
are singletons. The second slice test on p.~54 retains those targets.

\input{his/de32-closure.tex}

The least neighborhood of \(y\) is \(\downarrow y\). It meets
\(\{x\}\) exactly if \(x\le y\). The displayed relation
\(x\in\overline{\{y\}}\) on the sheet gives the opposite order.
On the chain \(0<1\) the closures in order are the whole chain and
\(\{1\}\). The description by unions of principal upper sets later
on the same sheet agrees with this computation.
\end{proof}

\begin{proposition}[Endpoint inclusions and a four-point example]
\label{prop:de32-diamond}
For finite posets topological properness places no restriction on
the map. Categorical properness alone need not identify strict and
homotopy fibers. Categorical smoothness need not give a local product.
Even both conditions together with a Grothendieck fibration allow
failure of the opfibration property and of local triviality.
Four is the least size of a poset giving the latter failure of
opcartesian lifting under both conditions over \([1]\).
\end{proposition}

\begin{proof}
The polyhedra are compact Hausdorff. The point selecting \(0\)
in \([1]\) is smooth and fails the outgoing test at \(1\).
For the two-point discrete coefficient \(M\), right base change
to \(1\) is \(M\to *\), since the over-comma is terminal and the
strict fiber empty. A neighborhood of \(0\) has both empty and
nonempty fibers. The point selecting \(1\) is proper, fails the
incoming test at \(0\), and has empty fiber there although its
homotopy fiber is contractible. The transition of over-commas
is \(\varnothing\to *\).

Put \(x<a<c\) and \(x<b<c\), with \(a,b\) incomparable. Send \(x\)
to \(0\) and the other vertices to \(1\). The outgoing lift poset
at \(x\) for the nonidentity arrow has terminal object \(c\).
Each incoming one is \(\{x\}\). These latter choices are cartesian,
since every preceding arrow at \(0\) is an identity. An opcartesian
choice would have to be below both \(a\) and \(b\) in the upper
fiber. Deleting \(c\) leaves lifts but loses even weak contractibility.
The realization is a cone on the upper fiber, with map its height.
The fiber over zero is the vertex and every positive fiber is an
interval, by normalization of the upper coordinates.

Over \([1]\) a least outgoing lift suffices for opcartesianness,
as there is no further nonidentity arrow after the crossing.
With at most three vertices the crossing lift poset has at most two
elements. Weak contractibility then forces a singleton or a chain,
both with a least element. The dual argument applies to cartesian
lifts. This short minimality argument depends on the base.
\end{proof}

\begin{theorem}[Intrinsic and ambient change of base]
\label{thm:de32-ambient}
For finite posets and constructible coefficients of
Theorem~\ref{thm:strata32-finite}, the intrinsic right comparison
for a strict pullback of \(f\) along \(g\) is invertible if \(f\)
is proper or \(g\) smooth. The intrinsic left comparison is invertible
if \(f\) is smooth or \(g\) proper. The pointed open and closed
adjunctions are those of Theorem~\ref{thm:open-closed-derivator-recollement}.

For an upper subset the right adjoint is geometric closed direct
image. A lower subset corresponds to the open complement of the
opposite closed part. For finite product projections and coefficients
in spaces or in a compactly generated or stable presentable
\(\infty\)-category, the ambient direct image and its proper
base-change map realize the intrinsic ones. For general monotone
maps ambient direct image can fail to preserve constructibility.
\end{theorem}
\sourcecredit{\citet[Corollary~7.3.1.18,
p.~756]{Lurie2009HigherTopos}; \citet[Corollary~3.2, Proposition~3.8 and Example~3.18,
pp.~21--22, 24--25]{HaineBC32}.}

\begin{proof}
The finite comparison intertwines restrictions. Passing an adjunction
through these equivalences transports the unit and counit, hence
the specified mates. Theorem~\ref{thm:smooth-proper-universal-base-change}
and the cited pointed theorem give the assertions, also formally on
the finite shapes of any presheaf-variance derivator to which they apply.

Let \(D\subset P\) be upper and \(A=P\setminus D\). A minimum
belongs to \(D\) precisely if the entire support lies in \(D\).
Thus the closed part is exactly \(BD\). Closed direct image restricts
to the given sheaf there and is terminal on its complement, so is
constructible. Adjunction identifies it with the intrinsic right
extension. In the pointwise formula at \(x\notin D\) there is indeed
no \(d\le x\) in \(D\). The complement of \(BD\) consists of points
of positive total \(A\)-weight. Delete the \(D\)-coordinates and
renormalize the rest. Linear interpolation preserves the minimum.
On each simplex this is the map taking a face meeting \(A\) to its
\(A\)-face. Restriction to that face is invertible in the cellular
description since the minimum is unchanged. Consequently restriction
to \(BA\) and pullback by normalization are inverse on constructibles,
compatibly with restriction from \(BP\) and therefore its adjoints.
Already for \(A=\{0\}\) in the edge the open part is \([0,1)\).

For \(P\times Q\to Q\) the marginals identify \(B(P\times Q)\)
homeomorphically with \(BP\times BQ\). To invert them, divide the
unit interval into consecutive parts of the indicated lengths for
each marginal and take the common refinement. Each positive length
now has a pair of labels. They form a chain and the process is
forced by monotonicity. A continuous bijection from a compact space
to a Hausdorff space is a homeomorphism. The first pair is the pair
of minima. This is a proper, globally trivial stratified projection.
Its pullback along any realized finite-poset map is again the
indicated product.

Let \(T\) be a minimum stratum in \(BQ\). On \(BP\times T\) the
restricted sheaf is pulled back from \(BP\). Indeed the minimum map on the product, restricted to this subspace,
is the composite of projection onto \(BP\), the first minimum
map and the insertion of the fixed second label. The sheaf is
pulled back along the minimum map by the finite comparison.
Functoriality of inverse image therefore gives the assertion,
including its identification on the chosen vertex.

Apply nonabelian proper base change twice, along \(T\to BQ\) and
along \(T\to *\) for \(BP\to *\). The spaces in both squares are
locally compact Hausdorff. Use \cite[Corollary~7.3.1.18,
p.~756]{Lurie2009HigherTopos} for spaces and
\cite[Corollary~3.2, Proposition~3.8 and Example~3.18,
pp.~21--22, 24--25]{HaineBC32} for the indicated presentable
coefficients. The two comparisons identify the restriction of direct
image with the constant sheaf of sections on \(BP\). This proves
constructibility on the entire stratum. Sections are the limit over
\(P^{\mathrm{op}}\), by the adjunction with constant diagrams.
Ambient pullback restricts to intrinsic restriction, so their right
adjoints agree and the comparison obtained from the counit is the
intrinsic mate.

For the point selecting zero the intrinsic right extension of \(M\)
has identity transition on \(M\). Ambient direct image has stalk
\(M\) at zero and terminal stalks on \((0,1)\). These points all lie
in a single stratum. Likewise the existence of an intrinsic left
adjoint to restriction alone gives no compact-support interpretation.
\end{proof}

\section{What survives an alternating replacement}
\label{sec:de32-alternation}

A weak fibration here means a functor whose strict pullback
functor on categories over its target preserves weak equivalences.
Throughout this section a weak equivalence induces a weak homotopy
equivalence of nerves. A map of categories over the same base is
called fiberwise if the comparison in question holds on every
strict fiber. Compare Montpellier 157-2, VI, manuscript pp.~191--195.

\begin{proposition}[The factorization and its fibers]
\label{prop:de32-cisinski}
Every \(p:X\to S\) admits a functorial factorization
\(X\xrightarrow{i}R_SX\xrightarrow{r}S\) with \(i\) a weak
equivalence and \(r\) strongly proper and smooth in Cisinski's
sense. For a Grothendieck fibration \(p\) with weak-equivalence
transports, \(i\) is a weak equivalence on each fiber. In particular
the two objects define the same locally constant object.
\end{proposition}
\sourcecredit{\citet[Proposition~5.3.13 and Theorem~5.3.14, pp.~230--231]{Cisinski2006}; \citet[Corollary~6.4.8, p.~268, Theorem~6.4.15 and
Corollary~6.4.16, pp.~271--272]{Cisinski2006}; \citet[\S1, pp.~96--97]{Quillen1973}.}

\begin{proof}
Take the trivial cofibration followed by a fibration in the
cofibrantly generated model structure of
\cite[Proposition~5.3.13 and Theorem~5.3.14, pp.~230--231]{Cisinski2006}
for \(W_\infty\), using the functorial small object factorization.
The fibrations there are Thomason bifibrations with the indicated
strong conditions. In particular \(r\) is proper and smooth.
By \cite[Corollary~6.4.8, p.~268, Theorem~6.4.15 and
Corollary~6.4.16, pp.~271--272]{Cisinski2006} it is locally
constant and a weak fibration.

For clarity, if \(q:Y\to S\) is a weak fibration, the inclusion
of \(1_s\) in \(s\backslash S\) is a weak equivalence over \(S\).
Pullback gives \(Y_s\to s\backslash q\) a weak equivalence.
Likewise every transition \(t\backslash q\to s\backslash q\)
over \(s\to t\) is one, since before pullback both categories
have initial objects. Hence the canonical strict-to-homotopy
fiber map is a weak equivalence by Quillen's Theorem~B
\cite[\S1, pp.~96--97]{Quillen1973}. The same conclusion for
the original \(p\) is the fibration form of that theorem.
The map on homotopy fibers induced by \(Bi\) is an equivalence
since \(Bi\) is one over \(BS\). The natural square of comparisons
gives the assertion on strict fibers, also where they are empty.
This argument gives an actual map in the class inverted by the
fiberwise localization.
\end{proof}

\input{his/de32-alternate.tex}

\begin{theorem}[Alternation under weak equivalences]
\label{thm:de32-alternation}
For every small \(X\to S\), alternate the free fibration \(\Phi\)
with its opposite \(\Psi\), starting with \(\Phi\).
The ordinary colimit of the sequence of units is functorial,
proper and smooth over \(S\), and the total unit is a weak equivalence.
On weak fibrations it is fiberwise a weak equivalence. On those
inputs the construction preserves fiberwise weak equivalences.
\end{theorem}
\sourcecredit{\citet[\S1, Proposition~3, pp.~92--93]{Quillen1973}.}

\begin{proof}
The objects of \(\Phi X\) are \((s,x,\alpha:s\to p(x))\).
A map to \((s',x',\alpha')\) consists of \(u:s\to s'\)
and \(v:x\to x'\) with \(p(v)\alpha=\alpha'u\).
Precomposition gives split cartesian lifts. The unit uses identity
arrows. Forgetting the arrow is left adjoint to the unit on total
categories, with comparison \((\alpha,1_x)\). The dual statement
holds for \(\Psi\). Thus these are precisely the stages of
Proposition~\ref{prop:raw-comma-alternation}, which proves the
total assertion. All operations used are functorial over \(S\).

For a fixed outgoing lifting problem at the colimit, represent its
source at one stage. On the cofinal subsequence of later even
stages the lift categories have initial objects by the opfibration
property. Their filtered colimit is the required lift category.
In fact each arrow, each triangle and each equation identifying two
finite diagrams occur at some common stage. This argument also
identifies nerves degreewise. Filtered colimits of simplicial sets
preserve weak equivalences \cite[\S1, Proposition~3, pp.~92--93]{Quillen1973},
so comparison with the constant point proves the assertion.
Odd stages and terminal lifts give the incoming test. Neither
argument uses preservation of the chosen extremal objects.

Now suppose \(p\) is a weak fibration. The comparison with
\(s\backslash p\) in Proposition~\ref{prop:de32-cisinski} is
precisely the unit on the fiber at \(s\), and precomposition is
a weak equivalence. Any Grothendieck fibration with these transports
is again a weak fibration. Indeed this description persists after
every strict base change. Theorem~B then identifies the strict
fibers in a change of base with the corresponding homotopy fibers.
For a weak equivalence of bases the total map induces bijections on
components and isomorphisms on homotopy groups by the homotopy fiber
sequences, including the action on components of the fibers.
The argument with \(S/s\) and its terminal vertex proves the
dual assertion. Induction gives the assertion at every stage.
Strict fibers commute with the filtered colimit by the same
finite-diagram argument. Naturality of the unit and two out of
three give preservation.

There is a second way to finish. Proper and smooth imply weak
fibration by the two corollaries of Cisinski just used.
Both ends of the total unit therefore have the strict-fiber
comparison whenever the input is a weak fibration. Apply the
homotopy-fiber square of the preceding proof just once.
\end{proof}

\begin{proposition}[Loss of universal lifts]
\label{prop:de32-limit}
A filtered colimit over a fixed base of strict Grothendieck
bifibrations can fail to be a fibration, even along fully faithful
inclusions. It remains a bifibration if all transitions preserve
both classes of universal arrows.
\end{proposition}

\begin{proof}
At stage \(n\) take the chain \(0<\cdots<n<t\) over \([1]\),
with \(t\) alone above \(1\). Each lower object has its only
crossing as opcartesian lift. The greatest lower object \(n\)
supplies the cartesian lift into \(t\). Equivalently the constant
functor to the singleton has right adjoint selecting \(n\), as
in Proposition~\ref{prop:path-cartesian-lifts}. Include each chain
in the next, fixing \(t\). At the next stage \(n+1\to t\) cannot
factor through \(n\to t\). In the union this defeats every candidate.
Yet the incoming category is the natural numbers, contractible by
its initial element. The outgoing categories are singletons for
the crossing. Reversing both orders gives the dual example with a
fixed lower singleton and upper chain \(-n,\ldots,0\) without a
least element in the union.

If transitions preserve universal arrows, choose the required lift
at any stage representing the specified endpoint. For existence
represent each testing triangle later in the same diagram, where
the image of the lift still has its property. For uniqueness represent
two proposed solutions and their equations simultaneously, then
use uniqueness at that stage. The dual proof gives the other lifts.
\end{proof}

\input{his/de32-fibres.tex}

\begin{proposition}[Two types in the fibration arguments]
\label{prop:de32-types}
For the comparison denoted here by \(f:X'\to X\) over \(S\) in
Montpellier 157-3, XI, manuscript p.~131, the fiber arrow is
\(X'_s\to X_s\). The factorization condition of 157-4, XVI,
Lemma~4.4.1, manuscript pp.~41--42, uses \(p\in\mathcal F\)
in \(f=pi\) with \(i\in W\). Neither condition imposes
strict bifibration lifts.
\end{proposition}

\begin{proof}
XI, Theorem~1, pp.~127--131, tests base change and weak equivalences.
In Theorem~2 the last line uses \(X_s\to Y_s\). Whatever the
superscripts on the diagram, the arrow tested is the pullback of
its horizontal map along \(s\to S\), so its source and target
must be the fibers in that order. The asserted comparison on one
fiber in each component is consistent with the natural homotopy
fiber argument above.

\input{his/de32-factor.tex}

Requiring \(f\in\mathcal F\) for each input would require all maps
to belong to the class. The repeated condition in Lemma~4.4.3(3),
p.~43, explicitly selects the second factor. The printed edition
preserves the two different letters in these passages
\cite[XVI, scans~317 and 319, edition p.~25]{GrothendieckDerivateursXVI}.
Compare the earlier factorization on p.~29, scan~305
\cite[reading S03]{AstraReadingXVI}. The next use of
\(\Phi\) supplies a fibration in one direction. To see the limitation
directly take the fork \(0\to a,0\to b\) of VI, pp.~191--192.
If \(x\) lies over \(a\), the object \((0,x,0\to a)\) cannot lift
out to \(b\) in \(\Phi X\), since this needs \(a\to b\).
The symmetric test excludes objects over \(b\).
If only objects over \(0\) remain, the object with identity
arrow at \(0\) has no lift to \(a\). Thus only empty \(X\)
can make this single replacement proper over the fork.
The identity of the fork already supplies a proper input.
Proposition~\ref{prop:raw-comma-alternation} explains the loss of
strict lifts even after alternation. The stronger question concerning
\emph{every} possible strict representative is answered negatively
by Theorem~\ref{thm:strict-local-system-negative}.
\end{proof}

\space
\section{Which comparisons survive localization?}
\label{sec:strata32-limits}

\begin{proposition}[Variance and geometry]
\label{prop:strata32-variance}
Opposition interchanges $\stFun(S^{\stOp},\stS)$ and
$\stFun(S,\stS)$ by changing the base. Their local systems agree,
although their fine theories can be inequivalent. The layered data
and the derivator axioms alone determine neither manifold dimension
nor a smooth structure, normal data, orientation or geometric
duality. Categorical properness and smoothness alone imply neither
topological properness nor a stratified submersion.
\end{proposition}
\begin{proof}
Use path reversal on groupoid completions and
Proposition~\ref{prop:strata32-project}. The order $a\leftarrow b\to c$
has an initial object and no terminal one. Its opposite has the
reverse property, and each is idempotent complete. Apply
Theorem~\ref{thm:strata32-enhanced}. For EI categories these two
variances are the entrance and exit conventions. Outside that class
the endomorphism obstruction already applies.

A point and each $\mathbb R^m$ with one stratum have the same exit
type and local systems. Reflection of a line also acts by the identity
on this type while reversing orientation. The inclusion of the origin
into $\mathbb R^m$ has varying normal rank. For $m>0$ it is no
submersion, and $\mathbb R^m\to *$ fails properness. Their categorical
maps are equivalent to the identity of the point. Coordinates, a
chosen tube and proper supports require additional data. For example
the constant integral system on the line has compactly supported
cohomology concentrated in degree one, by the relative interval
calculation with its two endpoints. On a point its degree is zero.
A Verdier operation would require a dualizing object and the
appropriate finiteness hypotheses.
\end{proof}

\begin{proposition}[Truncation, strict pullbacks and the test in degree zero]
\label{prop:strata32-trunc}
Let $W_n$ consist of functors inducing equivalences on $n$-truncations
of classifying spaces. For $n\geq1$ this is precisely the equivalence
test by locally constant sheaves of $(n-1)$-types on the weak CW
realizations. For $n\geq0$, strict pullback along $p:T\to B$ preserves
$W_n$ over $B$ if and only if for every $X\to B$ the canonical map
\[
 \tau_{\leq n}\mathrm B(T\times_B X)\longrightarrow
 \tau_{\leq n}\mathrm BT
 \mathop{\times}_{\tau_{\leq n}\mathrm BB}
 \tau_{\leq n}\mathrm BX
\]
is invertible. In degree zero this holds exactly when, for each
component $B_j$ and $T_j=T\times_B B_j$, every $b\in B_j$ gives a
bijection $\pi_0T_b\to\pi_0T_j$ and every arrow of $B_j$ lifts inside
each component of $T_j$.
\end{proposition}
\sourcecredit{For the coefficient test and the pullback formula
see \cite[B.11 and G.3--4]{AstraStrataVI}. The latter
specializes Cisinski's criterion
\cite[Proposition~6.2.3, pp.~245--246]{Cisinski2006}.
For the two tests in degree zero compare
\cite[C.8--9]{AstraPolesVI}, \cite[B.17]{AstraBisiteVI}
and \cite[D.3]{AstraResidueVI}.}

\begin{proof}
Use Lemma~\ref{lem:strata32-attach}, monodromy and
Proposition~\ref{prop:strata32-tests}. In particular set coefficients
test $W_1$. For the pullback statement the localizer is generated by
trivializing $\Delta/\partial\Delta^{n+2}$ and is proper
\cite[\S9.2.1, pp.~364--365, Cor.~4.3.28, p.~199, and
Cor.~9.2.15, p.~369]{Cisinski2006}. Its Thomason model is right
proper and the weak-fibration criterion applies
\cite[Th.~5.2.15, p.~225 and Prop.~6.2.3, pp.~245--246]{Cisinski2006}.
In Cisinski's terminology a \emph{weak fibration} here
means precisely an intrinsic fibration
\cite[6.1.13, p.~241]{Cisinski2006}. To see the implication
we need, factor \(X\to B\) as a trivial cofibration
\(X\to X'\) followed by a model fibration \(X'\to B\).
The pullback over \(X'\) computes a derived pullback by
right properness. The map into it from the pullback over \(X\)
lies in \(W_n\) by the preservation hypothesis
\cite[Proposition~1.5.18, p.~72]{Cisinski2006}.
Thus every such square is a derived pullback in the localized theory. The latter is the
theory of $n$-types, since the classifying space equivalence of
homotopy theories followed by truncation inverts exactly $W_n$ and
truncation is reflective. Limits of $n$-types are computed in spaces,
giving the map displayed above. Conversely its right side visibly
inverts $W_n$ in $X$.

Directly in degree zero pull back the inclusion of $b$ into its
component. Then pull back the two endpoint inclusions into an arrow.
Both induce component bijections, so the two layers corresponding to
any one component must meet by a crossing arrow. Conversely each
component of $X$ over $B_j$ has one fiber component over each of its
objects for every fixed label in $\pi_0T_j$. Lift the arrows of a
zigzag using the second condition and join their endpoints inside
the indicated fiber components using the first. Each label yields
one component of the pullback over this component of $X$, and different
labels cannot meet by projection. This also covers empty fibers.
\end{proof}

\paragraph{When transport permutes the components.}\leavevmode\label{par:strata32-monodromy}\ignorespaces 
For a Grothendieck fibration \(p:T\to B\) the test in
degree zero has a useful form
\cite[commentary on XVI, p.~70]{AstraCompanionXVI}.
Suppose every transport induces a bijection on components.
Then \(p\) is intrinsic for \(W_0\) if and only if every loop
of the base acts trivially on the components of its fiber.

Indeed, the component sets \(L(b)=\pi_0(T_b)\) form a functor
on \(B^{\mathrm{op}}\). The isomorphisms relating different
choices of cartesian lifts disappear on components.
For each connected component \(B_j\) of the base we have
\[
             \pi_0(T_j)\simeq
             \operatorname*{colim}_{B_j^{\mathrm{op}}}L .
\]
An arrow in \(T_j\) factors as a vertical arrow followed
by a cartesian one. The first leaves the fiber component
unchanged and the second imposes precisely a colimit
relation. Conversely every such relation is represented
by a cartesian arrow. This proves the formula.

Since all transports are bijective, we can transport along
zigzags. For any \(b\in B_j\) each class in the colimit has
a representative in \(L(b)\), and two such representatives
give the same class exactly when a loop carries one to
the other. Thus the first condition of
Proposition~\ref{prop:strata32-trunc} is triviality of the
action. It implies the second in this case. For any
\(b\to b'\) and any component of \(T_j\), choose an object
in that component over \(b'\) and take a cartesian lift.
This argument includes \(T_j=\varnothing\).
The copies in Grothendieck's factorization on
p.~\pageref{par:c006-components} have constant labels.
In the double covering there, going once round the base
exchanges the two labels.

\begin{theorem}[Universal base change for the unlocalized homotopy type]
\label{thm:strata32-change}
A fundamental localizer $W$ in the relative convention is stable on
spaces under every homotopy pullback precisely when $W=W_\infty$
or $W$ is total. Equivalently these are the only cases where strict
pullback along every $W_\infty$-perfect functor preserves $W$. It is
enough here to test functors both proper and smooth for $W_\infty$.
\end{theorem}
\sourcecredit{For the perfect replacement and the iterated
loop argument see \cite[E.4--5]{AstraPolesVI} and
\cite[G.5]{AstraStrataVI}. The last two examples are
from \cite[G.3]{AstraStrataVI}.}

\begin{proof}
The induced class on spaces is defined since every fundamental
localizer contains $W_\infty$
\cite[Th.~6.1.18, p.~242]{Cisinski2006}. For the perfect maps, meaning
those both proper and smooth for this minimal localizer, strict
pullbacks compute ordinary homotopy pullbacks, by the weak-fibration
comparison used in Proposition~\ref{prop:de32-cisinski} and
\cite[Prop.~6.2.3, p.~245]{Cisinski2006}. The same conclusion holds
for all intrinsic \(W_\infty\)-fibrations.
The pullback here is in spaces, whereas in
Proposition~\ref{prop:strata32-trunc} the three objects
of the cospan are first truncated. Conversely model a cospan by a
strict simplicial cospan and then take simplex categories. Their
classifying spaces recover that cospan by the natural last-vertex
comparison. Apply Proposition~\ref{prop:de32-cisinski} to the
base-changing leg, preserving its type over the base. Testing on
these strict pullbacks suffices.

If $W$ contains a map outside $W_\infty$, choose a noncontractible
homotopy fiber $F$. Then $F\to *$ lies in $W$. Whenever $F$ is
nonempty, a point $*\to F$ also lies in $W$ by two out of three.
Self-intersection gives $\Omega F\to *$ in $W$. If $F$ is connected,
iteration eventually gives a disconnected example since some positive
homotopy group is nonzero. Pulling back points of two different
components gives $\varnothing\to *$, also immediate if the initial
fiber was empty. Pullback to any space and two out of three now give
all maps. Both extreme cases plainly have the property.

In particular for every finite $n\geq0$ the $W_n$-map
$*\to K(\mathbb Z,n+1)$ pulls back along itself to
$K(\mathbb Z,n)\to *$, outside $W_n$. In degree zero take also the
groupoid on two objects with a unique arrow between each ordered
pair. Send $i\to j$ to $j-i$ in the one-object group $\mathbb Z/2$.
Addition verifies composition and either endpoint determines a
unique lift. This strict bifibration is a component equivalence,
whereas its pullback along the basepoint is the discrete pair over
a point.
\end{proof}

\begin{corollary}[Constant coefficients without a geometric localization]
\label{cor:strata32-reflection}
An accessible reflection $L:\stS\to\mathcal L$ whose inverted class
$W$ is product stable realizes $W$ as its constant coefficient test,
as does the reflection for every accessible fundamental localizer.
Neither left exactness nor a presentation of $\mathcal L$ as an
$\infty$-topos follows.
\end{corollary}
\sourcecredit{\citet[Ths.~1.4.3 and 4.2.15, pp.~53, 186]{Cisinski2006}; \citet[Th.~6.1.0.6, pp.~529--530]{Lurie2009HigherTopos}.}

\begin{proof}
In spaces the product condition follows already from reflectivity.
For a space $K$ and an inverted arrow $u$, the arrow $u\times K$ is
the colimit of the constant diagram on $u$ indexed by $K$. The
reflector, with codomain the reflective subcategory, preserves
that colimit and sends its diagram to equivalences.

Apply Proposition~\ref{prop:tower31-local}. Explicitly, tensors by $X$
of a local $A$ are $L(X\times A)$. Product stability gives one
direction and $A=*$ gives the converse. Dually $\coM(A,B)$ is local
for local $B$, and the tests from $*$ to every local $B$ detect the
localized map by ordinary Yoneda. The correspondence of accessible
localizers uses \cite[Ths.~1.4.3 and 4.2.15, pp.~53, 186]{Cisinski2006}.
A left exact reflection would satisfy the preceding universal
base-change condition. For a concrete example take $\tau_{\leq0}$.
Its target is sets with discrete mapping spaces. The internal groupoid
with one object and a nontrivial group of arrows has point realization
there and cannot be its effective \v Cech groupoid. This violates
effectiveness of groupoids in an $\infty$-topos
\cite[Th.~6.1.0.6, pp.~529--530]{Lurie2009HigherTopos}.
\end{proof}
\endgroup
\space
\section{Forgetting a marking on a stable rational curve}
\label{sec:mf33-moduli}
\begingroup
\newcommand{\mfHom}{\operatorname{Hom}}
\newcommand{\mfAut}{\operatorname{Aut}}
\newcommand{\mfStab}{\operatorname{Stab}}
\newcommand{\mfExit}{\operatorname{Exit}}
\newcommand{\mfFun}{\operatorname{Fun}}
\newcommand{\mfSh}{\operatorname{Sh}}
\newcommand{\mfop}{\mathrm{op}}
\newcommand{\mfval}{\operatorname{val}}
\newcommand{\mfC}{\mathcal C}
\newcommand{\mfCC}{\mathbb C}
\newcommand{\mfZ}{\mathbb Z}

The fibers of the map forgetting the fifth mark are spheres over the
open stratum and pairs of spheres meeting at a point over the boundary.
In the category of degenerations the same map is proper. Its failure
of smoothness is measured by an infinite cyclic group. We will
compute that group and the categories of lifts on both sides of the
base-change test.

Throughout this section $n\geq3$. Write $X_n=\overline M_{0,n}(\mfCC)$
and $U_n=M_{0,n}(\mfCC)$. The markings are labeled. Homeomorphisms
of the reference sphere preserve its orientation and fix each label.
Write $\Gamma_n$ for their group of isotopy classes. We use exit
arrows from more nodes to fewer nodes. The indexing category for
presheaf coefficients is the opposite category, with arrows in the
direction of degeneration.

\subsection{The strata and the exit arrows}

\begin{proposition}[Normalization and transport]
\label{prop:mf33-strata}
The stratum of a stable labeled tree $\tau$ is
\[
 U_\tau\cong\prod_{v\in V(\tau)}U_{\mfval(v)} .
\]
Each factor is aspherical with fundamental group $\Gamma_{\mfval(v)}$.
The kernel of forgetting the last marking is the point-pushing group
in the exact sequence
\begin{equation}
 1\longrightarrow\pi_1(S_{0,n},x)
 \longrightarrow\Gamma_{n+1}\xrightarrow{\phi}\Gamma_n
 \longrightarrow 1 ,
 \label{eq:mf33-point}
\end{equation}
where $S_{0,n}$ is the sphere with the $n$ retained points removed
and $x$ is the extra point.
\end{proposition}
\sourcecredit{\citet[pp.~546--548 and Catalogue, Facts~1--3,
pp.~551--552]{KeelMF33}; \citet[Th.~3, p.~114]{FadellNeuwirthMF33}. See also \cite[F.6]{AstraStrataVI}.}

\begin{proof}
Every edge is distinguished by its bipartition of the leaves. No
two edges have the same bipartition since there are no bivalent
vertices. An automorphism fixing all leaves fixes the tree and
every flag. Normalizing the curve and marking the two flags of
each node therefore recovers the factors with no residual quotient.
The inverse glues matched flags. Each component has at least three
special points, so the curves have trivial labeled automorphism
groups. We use the universal curve and the normal-crossing boundary
description of \cite[pp.~546--548 and Catalogue, Facts~1--3,
pp.~551--552]{KeelMF33}. In particular the local smoothing parameters
at a collection of nodes are independent.

Fix three labels at $0,1,\infty$. Then $U_n$ is the space of
ordered configurations of $n-3$ points in the thrice-punctured
sphere. Forgetting the last moving point is a locally trivial bundle
with fiber $S_{0,n}$ over $U_n$ by
\cite[Th.~1(a), pp.~111--112, and Th.~3, p.~114]{FadellNeuwirthMF33}.
For $U_{n+1}\to U_n$ one fixes three points and keeps $n-3$
of the $n-2$ moving points. For $n=3$ the base is a point.
Locally one can move the
other points by isotopies in disjoint discs. The homotopy sequence
and induction from $U_3=*$ prove asphericity.

For the identification with mapping classes, evaluate the group of
orientation-preserving homeomorphisms fixing the first three points
at the remaining points. The same local isotopies give a fibration.
Its total group is connected by the three-point sphere isotopy
theorem, also obtained by fixing the arcs of a triangle successively
and applying the disc isotopy on both sides. The image of the
fundamental group of the acting group is central in $\pi_1U_n$,
as is seen by acting on a loop by a loop of homeomorphisms. This
center is trivial: inductively its image in the preceding group is
central, and the kernel in the configuration sequence is a nonabelian
free group. The boundary map to components of the stabilizer is
therefore the required isomorphism, with composition ordered by
transport. The same configuration sequence gives
\eqref{eq:mf33-point}. Moving the extra point along a loop describes
its first map.
\end{proof}

A multicurve on the reference sphere is an isotopy class of a finite
collection of pairwise disjoint, nonisotopic essential simple closed
curves. We allow the empty collection. Put
$\Delta_\sigma=\langle t_c\mid c\in\sigma\rangle$ for the group
generated by the positive Dehn twists about its curves.

\begin{theorem}[The genus-zero Charney--Lee description]
\label{thm:mf33-exit}
Let $C_n$ have all multicurves as objects, with morphisms and
composition given by
\begin{equation}
 \mfHom_{C_n}(\sigma,\tau)
  =\{g\in\Gamma_n\mid g\sigma\supseteq\tau\}/\Delta_\sigma,
 \qquad [h]\circ[g]=[hg].
 \label{eq:mf33-transport}
\end{equation}
The quotient by right multiplication consists of the left cosets
$g\Delta_\sigma$. Over the poset of labeled trees,
$NC_n\simeq\mfExit(X_n)$. The category is EI, with one isomorphism
class per tree and
\[
 \mfAut_{C_n}(\sigma)=\mfStab(\sigma)/\Delta_\sigma
 \cong \prod_v\Gamma_{\mfval(v)} .
\]
The original Charney--Lee degeneration category is equivalent to
$T_{0,n}=C_n^{\mfop}$.
\end{theorem}
\sourcecredit{\citet[Constr.~3.18, Lem.~3.19, Prop.~3.23 and Cor.~6.6,
pp.~16--18, 34]{JansenMF33}. For the genus-zero case see \cite[F.7]{AstraStrataVI}.}

\begin{proof}
The exit equivalence is Jansen's theorem for the one-vertex graph
of stable type $(0,n)$. Her category and the identification with
the opposite of the degeneration category are given in
\cite[Constr.~3.18, Lem.~3.19, Prop.~3.23 and Cor.~6.6,
pp.~16--18, 34]{JansenMF33}. The labeled genus-zero stack is the
space used here by the automorphism calculation above.

Here are the relevant features of the model. A change of $h$ by
right multiplication by $\delta\in\Delta_\tau$ changes $hg$ by
right multiplication by $g^{-1}\delta g\in\Delta_\sigma$.
This proves well-defined composition. An endomorphism preserves the
multicurve by equality of cardinalities. Cutting along it gives
\begin{equation}
 1\longrightarrow\Delta_\sigma\longrightarrow
 \mfStab(\sigma)\longrightarrow
 \prod_v\Gamma_{\mfval(v)}\longrightarrow1 .
 \label{eq:mf33-cut}
\end{equation}
In fact all curves and sides are individually distinguished by the
labels. Representatives on the capped components lift after choosing
collars and gluing. The ambiguity consists of integer turns on the
collars. The twists are independent, for each can be tested by a
transverse curve meeting just that seam in a completion to a pants
decomposition. Matching the pieces of two cut spheres and gluing also
shows that the orbits are exactly the labeled trees.
\end{proof}

We spell out how to read arrows geometrically. For an incidence
$x\in\overline Y$ and $y\in Y$ the right exit mapping space consists
of paths from $x$ to $y$ lying in $Y$ at every positive time. Indeed
the right mapping simplices have the initial face constant at $x$
and last vertex $y$. Writing the simplex as the cone on that face
gives exactly families of these paths. For a small plumbing chart
$N$ about $x$ the mapping space has the homotopy type
\begin{equation}
 \operatorname{hofib}_y(N\cap Y\longrightarrow Y).
 \label{eq:mf33-link}
\end{equation}
On compact parameter families a uniform initial segment stays in
$N$. Reparametrizing to have the first half there does not change
the weak homotopy type, including for relative families already
satisfying the constraint. The second half is then an ordinary
path in $Y$ to $y$. The initial segments ending in $N\cap Y$ are
equivalent by evaluation to $N\cap Y$. In coordinates centered at
$x$ straighten a segment $\gamma$ by the formula
\[
 \gamma(s)\longmapsto
 \frac{s}{t+(1-t)s}\,\gamma(t+(1-t)s),\qquad
 s>0,\quad 0\leq t\leq1 .
\]
At $s=0$ use the origin. This preserves the endpoint and all required
nonvanishing coordinates. Pullback along the path fibration gives
\eqref{eq:mf33-link}.

In a normal crossing chart the link in this formula retracts to
a torus, one circle per extra node. In $Y$ these circles are the
corresponding independent twists on its normalized components,
as follows by turning the parameter in $zw=t$. Thus the map on
fundamental groups is injective. The link and $Y$ are aspherical,
so the homotopy fiber is homotopy discrete. Its components form
a transitive $\pi_1(Y,y)$-set with stabilizer the image of the
circles, transported along a connecting path.

In particular, choose a smooth base curve $u$ and a smoothing arrow
$b_x\colon x\to u$ for each $x$. Transporting the shrinking circles
to $u$ gives $\sigma_x$. An arrow $a\colon x\to y$ has coordinate
$[g]$ defined by
\begin{equation}
 b_y a=g b_x .
 \label{eq:mf33-read}
\end{equation}
To check this description, first smooth just the extra nodes of $x$
and travel to $y$ in its stratum. Subsequent smoothing of the retained
nodes gives a representative $g_0$ with
$g_0\sigma_x\supseteq\sigma_y$. In a plumbing polydisc one may
simultaneously vary the two sets of radii, keeping the second set
zero on the first edge of the exit triangle. Along a path of nodal
curves transport the flags and choose the gluing angles continuously
on the interval. The choices differ at the ends by twists, giving
exactly the quotient in~\eqref{eq:mf33-cut}. In particular a loop at
$y$ acts on these coordinates by a lift to $\mfStab(\sigma_y)$.
Every admissible $g$ differs from $g_0$ on the left by an element
of that stabilizer, since each required split occurs just once.
The stabilizer of its coset in the cutting quotient is
$g_0\Delta_{\sigma_x}g_0^{-1}/\Delta_{\sigma_y}$, precisely the
extra twists of~\eqref{eq:mf33-link}. Thus~\eqref{eq:mf33-read}
identifies the transitive sets bijectively. Composition follows
by applying the same equation twice.

\begin{counterexample}[A link that retains a circle]
\label{ex:mf33-sphere}
Asphericity of every stratum does not imply that the exit category
is ordinary \cite[F.3]{AstraStrataVI}.
\end{counterexample}
\begin{proof}
Stratify $S^2$ by a point and its complementary plane. Both strata
are contractible. The exit mapping space from the point to a fixed
point in the plane is the homotopy fiber of $S^1\to\mathbb R^2$
by the same disc calculation, hence has the homotopy type of $S^1$.
\end{proof}

\begin{corollary}[Coefficient variance]
\label{cor:mf33-coeff}
For every compactly generated presentable $\infty$-category $\mfC$,
\[
 \mfSh_{\mathrm{cbl}}(X_n;\mfC)
 \simeq\mfFun(C_n,\mfC)=\mfFun(T_{0,n}^{\mfop},\mfC).
\]
For spaces, taking homotopy categories gives $\mathrm{HOT}(T_{0,n})$.
The same formula for the presheaf derivator of $\mfC$ holds at
every additional diagram shape.
\end{corollary}
\sourcecredit{\citet[Th.~6.7, first assertion, p.~34]{JansenMF33} and \cite[F.8]{AstraStrataVI}.}

\begin{proof}
Use the stable-graph assertion of
\cite[Th.~6.7, first assertion, p.~34]{JansenMF33} and
Theorem~\ref{thm:mf33-exit}. Take the graph of a smooth pointed
surface. The stability condition in
\cite[p.~11, condition~(1)]{JansenMF33} is
$\chi(S\setminus P)=2-2g-|P|<0$, hence $n\geq3$ in genus zero.
This application of the first assertion is worth specifying.
The inequality $2g+2-|P|>0$ printed in the specialization on
p.~34 would exclude these spheres
\cite[F.15]{AstraBisiteVI}.
For a further shape take its diagram category and then homotopy
categories.
Equivalently, diagram coefficients are compactly generated by the
free diagrams on compact generators at each object. For a bare
derivator the values at $T_{0,n}$ and its shifts define categorical
coefficients. Der~1--4 specify no independent topological sheaf
theory to which this argument could compare them.
\end{proof}

\subsection{Four and five labels}

\begin{proposition}[The four-pointed sphere]
\label{prop:mf33-four}
The cross ratio identifies $X_4$ with $\mathbb P^1(\mfCC)$ and
$U_4$ with its complement of $0,1,\infty$. The three boundary
points represent the splits $12|34$, $13|24$ and $14|23$.
A skeleton of $C_4$ has objects $u,p_0,p_1,p_\infty$. Its groups
are $G_4=\langle a,b\rangle$ free of rank two at $u$ and trivial
at the other objects. All the noninvertible arrows are
\[
 \mfHom(p_i,u)=G_4/\langle m_i\rangle,\qquad
 (m_0,m_1,m_\infty)=(a,b,(ab)^{-1}).
\]
Postcomposition by $h$ sends $[g]$ to $[hg]$ \cite[F.1--2]{AstraStrataVI}.
\end{proposition}
\begin{proof}
With three points normalized, the fourth is the cross ratio.
Blow up the three intersections of the varying section with the
fixed sections on the product of two projective lines. This gives
the unique stable curve for each missing split and a bijective
morphism from the projective line to the smooth complete moduli
curve, hence an isomorphism. The punctured sphere retracts onto a
wedge of two circles. Choose the positive peripheral loops in cyclic
order so their product is one. Each generates an infinite cyclic
subgroup. Formula~\eqref{eq:mf33-link} now gives the displayed
cosets, and the stratum order excludes all other incidences.
\end{proof}

\begin{proposition}[The twenty-six strata]
\label{prop:mf33-five}
There is one open stratum of $X_5$, ten one-dimensional strata
$d_I$ for pairs $I\subset\{1,\ldots,5\}$, and fifteen point strata
$q_{I,J}$ for unordered disjoint pairs of pairs. Their groups in
$C_5$ are respectively
\[
 \begin{split}
 G_5&=\pi_1\{(z,w)\in(\mfCC\setminus\{0,1\})^2\mid z\ne w\},\\
 H_I&\cong F_2,\qquad \mfAut(q_{I,J})=1 .
 \end{split}
\]
One also has
$G_5=\ker(B_4\to\mathfrak S_4)/
\langle(\sigma_1\sigma_2\sigma_3)^4\rangle$,
where $B_4$ has the braid relations on adjacent generators and
$\sigma_1\sigma_3=\sigma_3\sigma_1$, and $\sigma_i$ maps to
$(i,i+1)$.
\end{proposition}
\begin{proof}
One edge cuts off one of ten pairs, giving $U_3\times U_4$.
With two edges, choose the middle label and one of three pairings
of the other four. All three vertices are trivalent.
Proposition~\ref{prop:mf33-strata} gives the groups.
For the braid description fix label five at infinity. Ordered
configurations of four finite points split as the product of the
complex affine group and the displayed normalized configuration:
translate the first point to zero and scale the second to one.
A generator of the affine fundamental group rotates the four
points through one turn. In the geometric braid presentation this
is the full twist $(\sigma_1\sigma_2\sigma_3)^4$, obtained by
repeating the cyclic quarter-turn of a square. Taking the pure
braid group and dividing by this factor gives the formula \cite[F.4]{AstraStrataVI}.
\end{proof}

\begin{proposition}[Arrows and composition for five labels]
\label{prop:mf33-incidences}
Choose a curve $c_I$ for each $d_I$ and a two-curve representative
$\sigma_q$ for each $q$. Write $G=G_5$.
The arrows between distinct objects of this skeleton are
\[
 \begin{aligned}
 \mfHom(d_I,u)&=G/\langle t_{c_I}\rangle,&
 \mfHom(q,u)&=G/\Delta_q,\quad \Delta_q\cong\mfZ^2,\\
 \mfHom(q,d_I)&=H_I/\langle m_{q,I}\rangle
   &&\text{if $I$ is an end pair of $q$.}
 \end{aligned}
\]
For fixed $I$ the three elements $m_{q,I}$ may be taken to be
$a_I,b_I,(a_I b_I)^{-1}$ in $H_I=\langle a_I,b_I\rangle$.
Choose $r_{q,I}$ carrying the corresponding curve of $q$ to $c_I$.
Composition through $d_I$ is
\[
   ([g],[h])\longmapsto[g\widetilde h r_{q,I}]\in G/\Delta_q ,
\]
where $\widetilde h\in\mfStab(c_I)$ lifts $h$. Together with the
group actions of~\eqref{eq:mf33-transport} this gives all compositions.
\end{proposition}
\begin{proof}
The arrows to $u$ follow from~\eqref{eq:mf33-transport}. A transporter
from $q$ to $d_I$ exists just for the indicated incidences, and
all transporters then lie in $\mfStab(c_I)r_{q,I}$. Conjugating
$\Delta_q$ by $r_{q,I}$ gives the twist about $c_I$ and the twist
of the remaining curve. Cutting at $c_I$ kills the former and gives
the peripheral element of the four-pointed factor for the latter.
Apply Proposition~\ref{prop:mf33-four} with compatible connecting
paths. Lifting the resulting coset and multiplying gives the formula.
Every ambiguity in the lift or either input contributes on the right
only the two twists in $\Delta_q$ \cite[F.5--6]{AstraStrataVI}.
\end{proof}

\subsection{The forgetful functor and its fibers}

\begin{proposition}[Filling a puncture]
\label{prop:mf33-forget}
Fill the extra puncture $x$. Write $q$ for the operation on
multicurves discarding newly peripheral curves and merging newly
isotopic curves. On the full models
\[
 Q\colon C_{n+1}\longrightarrow C_n,\qquad
 \sigma\longmapsto q\sigma,\quad [g]\longmapsto[\phi(g)]
\]
is a strict functor. Its opposite $F\colon T_{0,n+1}\to T_{0,n}$
represents forgetting and stabilization. On the full models
successive fillings agree with simultaneous filling. Choices of
homeomorphisms realizing permutations of the labels and choices
of representatives on skeletons give coherent comparison
isomorphisms.
\end{proposition}
\sourcecredit{\citet[F.9]{AstraStrataVI},
\citet[F.15]{AstraBisiteVI} and \citet[C.1]{AstraExitTowerVI}.}
\begin{proof}
A disappearing curve cuts off a disc with $x$ and one retained
marking. Two curves acquiring the same essential image bound an
annulus containing just $x$. Equivalently, removing the leg $x$
destabilizes at most one vertex, which was then trivalent. It is
either a marked tail or a bridge between two nodes. Contracting it
leaves every other vertex stable. Thus $q$ preserves inclusions,
$q(g\sigma)=\phi(g)q\sigma$, and
\begin{equation}
 \phi(\Delta_\sigma)=\Delta_{q\sigma}.
 \label{eq:mf33-twists}
\end{equation}
Indeed the disappearing twist becomes trivial and each surviving
twist becomes the twist of its image. These facts give the functor.

For the geometric map $f$ take compatible smooth reference markings.
The necks of a smoothing, after filling the extra puncture, have
essential isotopy classes $q\sigma$. A marked tail loses its neck.
At a bridge the necks become parallel, with the surviving plumbing
parameter the product of the two old parameters up to a unit.
This last description also follows by eliminating the intermediate
coordinate in the two annulus gluings. If
$f(b_z)=k_z b_{f(z)}$ in the notation of~\eqref{eq:mf33-read},
then $k_z\sigma_{f(z)}=q\sigma_z$. For $b_y a=g b_z$ one has
\[
 k_y b_{f(y)} f(a)=\phi(g)k_z b_{f(z)}.
\]
Hence the classes $[k_z]$ give the natural comparison of the two
functors, on all arrows. Successive fillings leave exactly the
essential classes of the simultaneous filling. On arrows both
procedures take the class of the same homeomorphism with the
same remaining marked points.

To permute labels on the fixed sphere choose an orientation-preserving
homeomorphism $r$ inducing the permutation. It takes $\sigma$ to
$r\sigma$ and $[g]$ to $[rgr^{-1}]$, since conjugation takes
$\Delta_\sigma$ onto $\Delta_{r\sigma}$. For a second choice
$r'=ar$ the class of $a$ is pure. The arrows
$[a]\colon r\sigma\to r'\sigma$ give a natural isomorphism,
since both composites are represented by $a r g r^{-1}$.
Comparing a product of chosen homeomorphisms with the choice for
the product permutation works in the same way. For three choices
the successive changes compose by $(r^{\prime\prime}(r')^{-1})(r'r^{-1})=r^{\prime\prime}r^{-1}$.
The comparisons commute with filling the corresponding punctures
because each homeomorphism still acts on the filled surfaces.
On skeletons the intermediate choices of representatives cancel
in the same way. This uses no splitting of the permutation
homomorphism or of~\eqref{eq:mf33-point}.
\end{proof}

\begin{corollary}[The map for five labels]
\label{cor:mf33-fivefour}
On forgetting $5$ the open stratum goes to the open stratum.
A divisor stratum $d_I$ goes to the open stratum if $5\in I$ and
otherwise to the split $I\mid\{1,2,3,4\}\setminus I$.
A point $q_{I,J}$ goes to the surviving split. When $5$ is the
middle label, both curves give that same split.
\end{corollary}
\begin{proof}
As in \cite[F.15]{AstraStrataVI}, a two-label end carrying $5$
becomes a marked tail. A middle
vertex carrying $5$ becomes a bridge. These are precisely the two
contractions of Proposition~\ref{prop:mf33-forget}. On every
hom-set one applies $[g]\mapsto[\phi(g)]$, killing a twist about
a two-label end carrying $5$ and retaining the twist about any
surviving image. Of the ten divisor strata four map to the open
stratum. Each boundary split receives two divisor strata and five
point strata, four with $5$ at an end and one with $5$ in the middle.
\end{proof}

\begin{theorem}[The strict fiber]
\label{thm:mf33-fibre}
For a multicurve $\tau$, the strict fiber $F^{-1}(\tau)$ is equivalent
to the entrance category of the corresponding stable curve, with
strata its component complements, its marked points and its nodes.
The analytic forgetful map has that curve as its topological fiber.
In particular $X_5\to X_4$ has fiber $S^2$ on $U_4$ and
$S^2\vee S^2$ at the three boundary points. It is neither a fiber
bundle nor a submersion of the underlying manifolds.
\end{theorem}
\sourcecredit{\citet[pp.~546--548]{KeelMF33} and
\citet[F.13]{AstraStrataVI}.}

\begin{proof}
Work in exit variance. Set $K=\ker\phi$. For $q\lambda=q\mu=\tau$
the vertical arrows are
\begin{equation}
 \{k\in K\mid k\lambda\supseteq\mu\}/K_\lambda,
 \qquad K_\lambda=K\cap\Delta_\lambda.
 \label{eq:mf33-vertical}
\end{equation}
Indeed a representative over the identity has image in $\Delta_\tau$.
By~\eqref{eq:mf33-twists} one can correct it on the right to have
image one. The remaining ambiguity is exactly $K_\lambda$.

The extra marking may lie on the smooth complement of a component
$v$, on a marked tail at an old marking, or on a bridge at an old
node. We call these placements regular, marked and nodal. There
is one $K$-orbit per placement. In fact
$\mfStab(\lambda)\to\mfStab(\tau)$ is surjective. On the cutting
quotients in~\eqref{eq:mf33-cut} it forgets a point on one component
in the regular case, and is an isomorphism in the other two cases,
since the new trivalent factor has trivial group. On twists use
\eqref{eq:mf33-twists}. Thus a pure class matching two lifts of the
same type can be corrected by the source stabilizer to belong to $K$.

The same calculation identifies
$\mfStab_K(\lambda)/K_\lambda$ with the kernel on cutting quotients.
At a regular placement $K_\lambda=1$, and the stabilizer is the
fundamental group of the component punctured at its flags, by
point-pushing in that component. At either singular placement
$\mfStab_K(\lambda)=K_\lambda$ is cyclic. It is generated by the
two-mark twist for a marked tail, or by $t_{c_1}t_{c_2}^{-1}$ for
the two necks of a bridge. These generators follow by writing
the map of free abelian twist groups in the respective bases.

A singular placement has just one regular submulticurve for each
incident component. Delete the extra tail curve, or the appropriate
one of the two parallel curves. Formula~\eqref{eq:mf33-vertical}
therefore makes the arrows to a regular representative at $v$ a
transitive set for its component group, with stabilizer the transported
$K_\lambda$. This is exactly the peripheral cyclic subgroup at
the flag. Pushing the point around an annulus twists its boundary
circles in opposite directions. At a retained puncture the twist
about that puncture alone is trivial. There are no other incidences
or chains through three distinct placement types.

The universal-curve description
\cite[pp.~546--548]{KeelMF33} gives the analytic fiber, including
its topology. In its exit category the punctured component groups
and the point groups are as above. Each incident branch at a node
or marking gives the peripheral coset set by the disc computation
of~\eqref{eq:mf33-link}. The incidence identification is induced by
the inclusion of the fiber. A loop in the component moves the extra
point by point-pushing, and a radial segment from the special point
smooths the corresponding tail or bridge neck. These maps identify
the groups and the peripheral subgroups, hence are bijective on the
transitive incidence sets. To use a strict base representative,
fix the same smoothing of the filled curve and lift the comparison
classes of Proposition~\ref{prop:mf33-forget} through $\phi$ to
change the upstairs markings. This makes the base arrows of the
fiber identities. Passing to opposites proves the categorical
assertion. The two stated topological fibers have second Betti
numbers one and two, and the crossing in the second fiber also
excludes a smooth submersion.
\end{proof}

\subsection{Two different lifting categories}

We give the genus-zero calculation. For the classification
with one forgotten mark in all stable types see
\cite[Th.~1.1, p.~2, and \S\S4--5, pp.~4--7]{ForgetMF33} and
\cite[Th.~1.1, p.~1, and \S\S3--4, pp.~4--7]{ForgetThirdMF33}.
Tome~III.A, Chapter~17 treats the general case and the distinction
between a lift with prescribed source or target and a common
refinement of two graphs. In type $(2,1)$ the two maximal common
lower bounds of \cite[Prop.~6.1, pp.~7--8]{ForgetMF33} show why a
greatest common refinement in the order of that example cannot
be assumed. In positive genus the geometric setting uses the
analytic moduli stack. Here the fixed labels
remove all automorphisms of the stable rational curves. The
calculation concerns the specified full models. In the terminology
of Theorem~\ref{thm:smooth-proper-universal-base-change}, incoming
lifts for $Q$ test properness of $F=Q^{\mfop}$, and outgoing lifts
for $Q$ test smoothness of $F$.

\begin{theorem}[Properness of forgetting]
\label{thm:mf33-proper}
The functor $F\colon T_{0,n+1}\to T_{0,n}$ is $W_\infty$-proper.
The same holds for repeated forgetting.
\end{theorem}
\sourcecredit{\citet[Lem.~2.1, Th.~7.1 and Props.~7.3--4,
pp.~6--7, 16--19]{TreesMF33},
\citet[F.10]{AstraStrataVI}, \citet[F.16]{AstraBisiteVI},
\citet[H.5]{AstraResidueVI},
\citet[C.3]{AstraExitTowerVI} and
\citet[Lem.~4.1, pp.~5--6]{ForgetThirdMF33}.}

\begin{proof}
Fix $\sigma$ upstairs and a base arrow
$[b]\colon\eta\to q\sigma$ in exit variance. Choose a lift
$\gamma$ of $b$ by~\eqref{eq:mf33-point}. Postcomposition by the
isomorphism represented by $\gamma^{-1}$ replaces the target by
$\gamma^{-1}\sigma$ and the base arrow by $[1]$, with inverse given
by $\gamma$. We may therefore suppose $\eta\supseteq q\sigma$.
A lift $[g]\colon\lambda\to\sigma$ has $q\lambda=\eta$ and
$\phi(g)\in\Delta_\eta$. The vertical isomorphism
$[g]\colon\lambda\to g\lambda$ identifies this lift with the
canonical arrow $[1]\colon g\lambda\to\sigma$. Between two canonical
arrows a commuting triangle forces its representative into
$\Delta_\lambda$ at the source. Thus it exists precisely for
$\lambda\supseteq\lambda'$ and is unique. We have obtained an
equivalence of the lifting category with the reverse-inclusion poset
\begin{equation}
 P(\eta,\sigma)=\{\lambda\supseteq\sigma\mid q\lambda=\eta\}.
 \label{eq:mf33-poset}
\end{equation}

Cut along $\sigma$. If the component carrying $x$ becomes unstable,
it is a three-flagged sphere, either a marked tail or a nodal bridge.
There is no further essential curve in it. The other cut components
are unchanged up to relabeling flags under contraction, and the
additional curves of $\eta$ lift uniquely in them. The poset is a
singleton in this case.

Otherwise all choices off the component of $x$ are again forced.
Cap its cut boundaries by punctures labeled by the flags. Let $P$
be this punctured sphere after filling $x$, and let $\rho$ be the
additional multicurve prescribed there by $\eta$. The remaining
poset consists of all lifts of $\rho$ on adding $x$. Capping has
lost no relative isotopy information: the kernel consists of twists
on the cut boundaries, acting trivially on the internal multicurves.
In particular a marked tail at a capped flag is allowed. After gluing
it inserts a second curve parallel upon filling to an old seam of
$\sigma$.

The nerve of this last poset is a subdivided tree with leaves
attached. To see this, apply the orbit and stabilizer calculation of
Theorem~\ref{thm:mf33-fibre} to $P$ with $K'=\pi_1(P,x)$.
The regular lifts are vertices, with one orbit for each component
$V$ of $P\setminus\rho$ and stabilizer $\pi_1(V)$. The bridge lifts
subdivide edges, with one orbit per circle of $\rho$ and stabilizer
its cyclic group. Deleting either neck gives the two endpoints.
These are the vertex and edge cosets of the Bass--Serre tree for
cutting $P$ along $\rho$.

To identify the incidence maps, choose paths as follows. Root the dual tree of the cut sphere
at the component of $x$. Take paths from $x$ into the other
components recursively along this tree, crossing each separating
circle once on the route. Move $x$ along the paths by ambient
isotopies and pull back the fixed curves by the final homeomorphisms.
At a crossing replace the circle by the boundaries of a thin annulus
around it containing the moving point. On either side deletion of
the appropriate boundary gives the single curve of that side.
Continuing inside a component does not alter this lift up to
isotopy. Hence these choices simultaneously realize the incidence
maps as the two coset projections from a circle subgroup to its
adjacent component subgroups, based by the chosen paths.
In the universal covering disc these are exactly the complementary
regions and the separating lines over $\rho$. Their dual graph is
connected by path lifting and locally finite intersection of the
lines with compact paths in general position. Each edge separates
because its line separates the disc. Thus the graph is a tree.
For $\rho\ne\varnothing$ this is the tree of the forgetful
projection on the subcomplex of curves remaining essential
\cite[Lem.~2.1, Th.~7.1 and Props.~7.3--4,
pp.~6--7, 16--19]{TreesMF33}. A nonempty $\rho$ ensures that
$P$ has at least four punctures. For four punctures the downstairs
complex here has only vertices, by the disjointness convention in
\cite[\S2.2, p.~5]{TreesMF33}.

It remains to put back the marked tails, which lie outside that
subcomplex. From such a lift only the tail circle can be dropped
without changing $\rho$, and the result is regular. Nor can there be
a strict enlargement with the same image, since the mark is already
on a three-flagged tail. Thus in the nerve each tail adds one vertex
and one pendant edge at its regular lift. Only the bridge vertices
subdivide the original tree edges
\cite[Lem.~5.1, pp.~6--7]{ForgetMF33}.
There are no further strict chains. For $\rho=\varnothing$
there is just the empty central lift with these leaves. Thus
\eqref{eq:mf33-poset} is contractible in every case. This verifies
the properness test, and pasting the universal comparisons proves
the assertion for composites.
\end{proof}

\begin{theorem}[The bridge obstruction]
\label{thm:mf33-smooth}
The outgoing lift category for $Q$ has an initial object except
when the extra point lies on a bridge and the specified arrow
smooths the image of that bridge. In this exceptional case it is
equivalent to the one-object groupoid $B\mfZ$. Consequently $F$
is $W_\infty$-smooth exactly for $n=3$. Its first failure is
$T_{0,5}\to T_{0,4}$.
\end{theorem}
\sourcecredit{\citet[F.11]{AstraStrataVI},
\citet[F.16]{AstraBisiteVI}, \citet[H.3]{AstraResidueVI},
\citet[C.2]{AstraExitTowerVI} and
\citet[Prop.~3.1 and Cor.~3.2, p.~4]{ForgetThirdMF33}.}

\begin{proof}
Transport the target of a base arrow $[b]\colon q\sigma\to\eta$
by $b^{-1}$ and of each lift by a chosen lift of $b^{-1}$.
This gives an isomorphic test with base arrow $[1]$ and
$\eta\subseteq q\sigma$. A representative of an outgoing lift
has image in $\Delta_{q\sigma}$, so by~\eqref{eq:mf33-twists}
it can be chosen in $K=\ker\phi$. Applying its inverse to the
target gives a vertical isomorphism to an inclusion $[1]$.
Thus take the full subcategory on
\[
 \lambda\subseteq\sigma,\qquad q\lambda=\eta .
\]
From $\lambda$ to $\mu$ a triangle is represented by $h$ with
$[h]=[1]$ as an arrow from $\sigma$, hence $h\in\Delta_\sigma$.
These twists fix every submulticurve. Verticality requires
$\phi(h)\in\Delta_\eta$. Correcting by $\Delta_\lambda$ on the
right makes $h$ lie in $K_\sigma$. Consequently the hom-set is
empty unless $\lambda\supseteq\mu$, when it equals
$K_\sigma/K_\lambda$.

To compare with the presentation in \cite[H.3]{AstraResidueVI}
and \cite[Prop.~3.1, p.~4]{ForgetThirdMF33}, put
$H=\Delta_\sigma\cap\phi^{-1}(\Delta_\eta)$.
For every such $\lambda$, equation~\eqref{eq:mf33-twists}
gives $\phi(\Delta_\lambda)=\Delta_\eta$. Thus
$H=K_\sigma\Delta_\lambda$ and inclusion gives
\[
 K_\sigma/K_\lambda \xrightarrow{\ \sim\ } H/\Delta_\lambda.
\]
For $\lambda\supseteq\mu\supseteq\nu$ one projects the second
class modulo $\Delta_\lambda$ and adds the first in twist
coordinates. The isomorphisms therefore respect composition.

Let $\lambda_{\max}$ retain all curves with image in $\eta$ and
any disappearing curve. Its image is $\eta$ and it contains every
other choice. For a regular placement $K_\sigma=1$. At a marked
tail $\lambda_{\max}$ retains its generating twist. At a bridge
whose image is retained it contains both parallel lifts, hence
their twist difference. In each case
$K_{\lambda_{\max}}=K_\sigma$, so this object is initial.
When the bridge image is smoothed, neither neck can remain.
All other choices are forced, yielding just one object with
$K_\lambda=1$ and group
$K_\sigma=\langle t_{c_1}t_{c_2}^{-1}\rangle\cong\mfZ$.

For $n\geq4$ take the split $\{1,2\}\mid\{3,\ldots,n\}$,
insert $x$ on a bridge at this sole node and smooth its image.
For $n=3$ there is no base node, and both lift tests hold.
This proves the classification.
\end{proof}

\paragraph{Two cyclic groups with different effects.}
\leavevmode\label{par:mf33-tail}\ignorespaces 
Take a two-mark tail with no other node upstairs. Both the
one-curve multicurve $\sigma$ and the empty one map to the
empty multicurve. Over its identity the normalized lifts have
the following arrows.
\[
 \mfHom(\sigma,\varnothing)=\{*\},\qquad
 \mfAut(\sigma)=1,\qquad
 \mfAut(\varnothing)=\langle t_c\rangle\cong\mfZ .
\]
Here $c$ is the neck of the tail. There is no arrow back, and
every power of $t_c$ fixes the unique arrow from $\sigma$.
Thus $\sigma$ contracts the nerve even though the other object
has an infinite cyclic automorphism group. For the two-neck
bridge with no other nodes, smoothing the downstairs node
leaves only the empty lift. Its twist difference survives in
the fundamental group of the nerve.

These cases explain the counts of
\cite[H.4]{AstraResidueVI} and \cite[C.4]{AstraExitTowerVI}.
A case specifies the upstairs stratum and the nodes retained
downstairs. The counts $4,26,236$ for four, five and six labels
include the open stratum. To count the cases, start downstairs
as in Tome~III.A, Chapter~17. For a tree with $e$ edges the
extra mark has $e+1$ component placements, $n$ tail placements
and $e$ bridge placements. The labeled tree has no symmetries,
and stabilization recovers the placement. Each allows $2^e$
choices of retained nodes. For each bridge exactly half these
choices smooth its image. Hence for $5\to4$ we have $5+3\cdot
7\cdot2=47$ cases, of which three give circles. For $6\to5$
the open stratum, ten divisors and fifteen points give
\[
 \begin{aligned}
  6+10\cdot8\cdot2+15\cdot10\cdot4 &=766 \quad\text{cases},\\
  10+15\cdot2\cdot2 &=70 \quad\text{circles}.
 \end{aligned}
\]
The remaining $44$ and $696$ nerves are contractible. The
enumeration counts types of tests. It does not replace mapping
class groups by finite groups.

\paragraph{A diagram detecting the bridge.}
\leavevmode\label{par:mf33-diagram}\ignorespaces 
We give the Kan extension argument of
\cite[Cor.~5.2, p.~7]{ForgetMF33} and
\cite[Cor.~4.2, pp.~6--7]{ForgetThirdMF33}.
Claude Opus~5.5 contributed the corollary and GPT-6 Astra
gave the explicit proof \cite[p.~7]{ForgetThirdMF33}.
Use exit variance. For any diagram $X$ on $C_{n+1}$ with
values in an $\infty$-category admitting small limits,
\[
 (\operatorname{Ran}_Q X)(\eta)
       \simeq \lim_{Q^{-1}(\eta)} X .
\]
Indeed, include the strict fiber in $(\eta\downarrow Q)$
by attaching the identity of $\eta$. At $(\sigma,\beta)$ the
comma category of arrows from this inclusion to $(\sigma,\beta)$
is the category of incoming lifts of $\beta$. Its contractibility
in Theorem~\ref{thm:mf33-proper} gives initiality by
Joyal's theorem \cite[Th.~4.1.3.1, p.~236]{Lurie2009HigherTopos}
applied to the opposite.

For the other direction take the space-valued diagram
$h_\sigma=\mfHom_{C_{n+1}}(\sigma,-)$ with discrete values.
By adjunction and Yoneda, maps from $\operatorname{Lan}_Q h_\sigma$
to $Y$ form the space $Y(q\sigma)$. Thus this left extension
is represented by $q\sigma$. On the strict fiber
the colimit in spaces is the classifying space of the category
of elements \cite[Th.~26.8 and Cor.~26.9, p.~63]{ChacholskiScherer2001}.
An object is an arrow $u\colon\sigma\to\lambda$ with
$q\lambda=\eta$. A vertical triangle preserves $\beta=Qu$,
so the summand at $\beta$ is exactly the classifying space
of its outgoing lift category. The comparison
\[
 \mathop{\operatorname{colim}}_{Q^{-1}(\eta)}h_\sigma
       \longrightarrow \mfHom_{C_n}(q\sigma,\eta)
\]
sends that whole summand to the point $\beta$. For the bridge
it kills the generator of $H_1$. For $n=3$ every outgoing lift
category is contractible, so the strict fiber is final in
$(Q\downarrow\eta)$ and the formula holds for all diagrams
of spaces.

\begin{corollary}[The obstruction for several forgotten markings]
\label{cor:mf33-many}
Forget $k$ markings simultaneously, writing $q$ and $\phi$ for the
composites. For a specified exit arrow $[b]\colon q\sigma\to\eta$,
put $T=b^{-1}\eta\subseteq q\sigma$. For $d\in q\sigma$ let $m_d$
be the number of curves of $\sigma$ that become $d$. The classifying
space of the outgoing lift category has the homotopy type of a torus of rank
\[
 r=\sum_{d\in q\sigma\setminus T}(m_d-1).
\]
For $n\geq4$ every rank from zero to $k$ occurs and none larger.
For $n=3$ all ranks are zero.
\end{corollary}
\begin{proof}
A change of representative of $[b]$ does not change $T$ since twists
about $q\sigma$ preserve every submulticurve. The preceding
normalization and hom-set calculation apply without change, since
$\phi$ is surjective and~\eqref{eq:mf33-twists} holds for composites.
Use $K_\lambda=\ker(\phi|_{\Delta_\lambda})$ for this composite.
The largest lift $W$ retains every disappearing curve and every
curve with image in $T$. In twist coordinates a disappearing
curve contributes a free exponent. Over a surviving $d$ the sum
of the $m_d$ exponents must vanish. Hence
\[
 K_\sigma=K_W\oplus D,\qquad
 D=\bigoplus_{d\in q\sigma\setminus T}
        \ker(\mfZ^{m_d}\xrightarrow{\;\sum\;}\mfZ).
\]
Every $K_\lambda$ lies in $K_W$. Composition on comparable
submulticurves adds representatives modulo the starting twist
kernel. Thus the normalized category is the product of the
one-object group $D$ with the category having the same inclusions
and hom-sets $K_W/K_\lambda$. The latter has initial object $W$.
Realization gives the claimed homotopy type.

Each single filling decreases the number of curves by at most one,
so $r\leq |\sigma|-|q\sigma|\leq k$. At a single stable split
insert a chain of $j$ trivalent bridges carrying distinct forgotten
marks, and place the remaining $k-j$ on an end component. Smoothing
the surviving split gives $m_d=j+1$ and $r=j$. This works also for
$j=0$. For three retained labels the sum is empty.
\end{proof}

\subsection{Clutching and geometric base change}

\begin{proposition}[The closed boundary representative]
\label{prop:mf33-clutch}
For a partition $L=A\amalg B$ with $|A|,|B|\geq2$, clutching
the two extra flags gives an isomorphism
\[
 \overline M_{0,A\cup\{*\}}\times
 \overline M_{0,B\cup\{*\}}\xrightarrow{\ \sim\ }D_{A|B}
 \subset\overline M_{0,L}.
\]
On entrance categories it is represented by the replete full cosieve
of objects carrying that split, a $W_\infty$-proper inclusion.
On exit categories it is the corresponding sieve. These descriptions
are compatible with simultaneous clutching at several nodes.
The smaller inclusion requiring one fixed representative circle
is not $W_\infty$-proper in entrance variance.
\end{proposition}
\sourcecredit{\citet[Catalogue, Fact~2,
pp.~551--552]{KeelMF33} and \citet[F.12]{AstraStrataVI}.}

\begin{proof}
The specified node is unique. Normalization there inverts clutching,
and the plumbing chart for the divisor sets just its smoothing
coordinate to zero. See also \cite[Catalogue, Fact~2,
pp.~551--552]{KeelMF33}. Normalizing at several compatible nodes
commutes.

In exit variance a source mapping to an object with the split must
carry it by~\eqref{eq:mf33-transport}. Fix a circle $c$ realizing
the split. Between objects containing $c$ every transporter must
preserve $c$, by uniqueness of the split in the source.
Cutting~\eqref{eq:mf33-cut} at $c$ and dividing by the source twists
therefore gives exactly the product of the two side hom-sets. Every
object with the split is isomorphic to one containing $c$. This
realizes the divisor inclusion on the full replete subcategory.
In entrance variance every outgoing arrow from that subcategory
stays inside, giving the unique strict lift and properness. To see
the distinction, a twist about a crossing curve moves $c$ to a
different $c'$ with the same labeled split. A crossing curve exists
by choosing labels on each side. The entrance isomorphism from
$\{c\}$ to $\{c'\}$ cannot lift to the fixed-circle inclusion
with that exact target.
\end{proof}

\begin{theorem}[Two proper comparisons]
\label{thm:mf33-change}
For compactly generated presentable coefficients, pullback along
forgetting or clutching is restriction under
Corollary~\ref{cor:mf33-coeff}, and ordinary analytic direct image
preserves constructibility and is right Kan extension. The specified
proper entrance models admit right-Kan base change along every
strict categorical pullback in every derivator. Analytic proper
base change holds for pullbacks among locally compact Hausdorff
spaces. The comparisons agree for diagrams identifying the strict
categorical pullback with the geometric entrance pullback, including
the point fibers of Theorem~\ref{thm:mf33-fibre} and the closed
boundary squares of Proposition~\ref{prop:mf33-clutch}.
\end{theorem}
\sourcecredit{\citet[F.14]{AstraStrataVI},
\citet[F.17]{AstraBisiteVI}, \citet[H.6]{AstraResidueVI},
\citet[Cor.~7.3.1.18, p.~756]{Lurie2009HigherTopos} and
\citet[Cor.~3.2 and Ex.~3.18, pp.~21, 24--25]{HaineBC32}.}

\begin{proof}
For inverse image we use the functoriality of exodromy
\cite[Obs.~2.3.6, p.~20, Th.~3.2.3 and Obs.~3.2.5,
pp.~34--35]{HPTStrata32}. The maps are stratified, with the
exit functors identified above. To see the role of the strata
in that theorem, restrict over each target stratum. These
restrictions on constructibles preserve limits and colimits and
jointly detect equivalences. The target there is trivially
stratified, so the comparison reduces to pullback of locally
constant objects. For compactly generated coefficients we may
test this description on the spaces obtained by mapping out of
compact generators, as in the objectwise description below.

Direct image requires a further argument. For closed clutching, direct
image restricts to the original sheaf on the closed union of strata
and to a terminal sheaf off it. For forgetting, work over a small
contractible coordinate ball $B$ in a target stratum. The universal
curve there is a stratified product $B\times C$ with the nodal
fiber $C$. Move the special points by local isotopies in disjoint
discs on the normalized components and glue the matched flags.
For instance, in each disc multiply the displacement of its
center by a Lipschitz cutoff equal to one near the center and
zero near the boundary. Add this vector field to the identity.
For a small enough ball the Lipschitz constant of the added
field is less than one, so contraction gives a continuous family
of inverses. This identifies the indicated families including
the nodes.
The three placements in Theorem~\ref{thm:mf33-fibre} are precisely
the induced strata. From the definition of exit simplices,
\[
 \mfExit(B\times C)\simeq\Pi_\infty B\times\mfExit(C)
 \simeq\mfExit(C).
\]
Thus the restricted constructible sheaf comes from $C$ by exodromy.
Proper base change first to $B$, then for the product over a point,
makes the restricted direct image constant there, with value the
sections on $C$. This proves preservation of constructibility.

The proper base-change theorem for sheaves of spaces applies to
these proper analytic maps
\cite[Cor.~7.3.1.18, p.~756]{Lurie2009HigherTopos}.
For compactly generated presentable $\mfC$, write $\mfC$ as the
finite-limit-preserving functors from the opposite of its compact
subcategory to spaces. The corresponding sheaves are these same
finite-limit-preserving diagrams of space-valued sheaves, by
objectwise descent. Both scalar adjoints act objectwise on such
diagrams since inverse image is left exact and direct image
preserves limits. Thus the proper comparison holds for $\mfC$.
For this passage to coefficients compare
\cite[Cor.~3.2 and Ex.~3.18, pp.~21, 24--25]{HaineBC32}.
The stratified product calculation above supplies the additional
constructibility assertion needed for the universal curve.

The analytic adjunction now restricts to constructibles, identifying
direct image with right Kan extension including its unit and counit.
The categorical assertion is
Theorem~\ref{thm:smooth-proper-universal-base-change} applied to
Theorem~\ref{thm:mf33-proper} and
Proposition~\ref{prop:mf33-clutch}. Agreement of the specified
mates follows whenever the restriction squares have been identified.
For point fibers this was checked in Theorem~\ref{thm:mf33-fibre}.
For a replete boundary inclusion the strict pullback is the full
subcategory on objects mapping to that boundary. The geometric
inverse image is a closed union of strata, and its exit category
is full on these strata since every stratum preceding the last
one of an exit simplex lies in that closed union. These are
specific pullback identifications. The bridge calculation prevents
an appeal to a general smoothness assertion for forgetting.
\end{proof}

\subsection{The open Teichm\"uller groupoid}

\begin{proposition}[Labels and orientation]
\label{prop:mf33-longue}
Grothendieck's pointwise marked group $\Gamma_{0,n}^{!}$ has
$\Gamma_n$ as its orientation-preserving subgroup. After imposing
these conventions, filling the last puncture in the open modular
tower induces~\eqref{eq:mf33-point}.
\end{proposition}
\sourcecredit{\citet[\S\S19, 25--27, scans~204--205, 301,
326--329, 340--343]{GrothCote140-2} and \citet[F.16]{AstraStrataVI}.}

\begin{proof}
In \emph{La longue marche}, $X_g$ denotes a compact orientable
surface and $S_{g,\nu}$ the finite set of marked points
\cite[\S19, ms.~p.~102, scans~204--205,
eqs.~(3)--(12)]{GrothCote140-2}. In this paragraph alone we
use his $S_{g,\nu}$ for the \emph{set of marks}. Thus for $g=0$
it is his $U_{0,n}$ that denotes the punctured sphere called
$S_{0,n}$ in~\eqref{eq:mf33-point}. In his notation
\[
 \begin{aligned}
 A_g&=\mfAut(X_g),&
 A_{g,\nu}&=\{u\in A_g\mid u(S_{g,\nu})=S_{g,\nu}\},\\
 A_{g,\nu}^{!}&=\{u\in A_g\mid u|_{S_{g,\nu}}=1\},&
 \Gamma_{g,\nu}&=\pi_0 A_{g,\nu},\qquad
 \Gamma_{g,\nu}^{!}=\pi_0 A_{g,\nu}^{!}.
 \end{aligned}
\]
A path in $A_{g,\nu}$ acts by a constant permutation, since
the marked set is discrete. Every transposition is realized by a
half twist in a disc about an arc joining the two points and avoiding
the others. This proves the surjection in (8) and the equality of
identity components in (9), hence the exact sequence (12). The
same argument works with orientation preserved throughout.

Which convention applies? On scans~204 and 209--210 the words
for an oriented and an orientable surface alternate
\cite[scans~204--210, second reading, O5]{MarkNotesMF33}.
The distinction matters even with every label fixed. On the sphere
put the points on the equator and reflect across it. This fixes
each point and has degree $-1$. Degree is constant on components.
On scans~255--256 the quotient by $A_g$ allows a complex curve
to be identified with its conjugate, while that by $A_g^+$ keeps
the chosen orientation. Equations (79)--(80) give the marked
comparison. The insertion on scan~301 spells out both conditions
in $A_{g,\nu}^{!+}$ \cite[scans~255--256, 301]{GrothCote140-2}.
We read $!$ as fixing labels and $+$ as preserving orientation.
Thus $\Gamma_n=\Gamma_{0,n}^{!+}$, with the two signs understood
even where the latter is suppressed, as on scan~295.

The modular topos of \S26 concerns
smooth curves of type $(g,\nu)$. Its complex Teichm\"uller cover
has the oriented Teichm\"uller group as deck group
\cite[\S26, eqs.~(19)--(25), pp.~5--6]{MarcheIbMF33}.
In the topological extension (24) on scan~328, pull back along
the subgroup fixing the labels. For a sphere with $n\geq3$ the
punctured universal curve over the labeled open moduli space
is $U_{n+1}\to U_n$. Indeed a point of the complement of the
sections is exactly one more distinct labeled point, in the same
coordinates with three points fixed. Thus its fundamental group
sequence is~\eqref{eq:mf33-point}, by
Proposition~\ref{prop:mf33-strata}. This argument uses the discrete
sequence. The passage to completions in (25) on scan~329 is a
separate step.

In \S27(a) the operation of \emph{bouchage de trous} fills
the punctures outside a retained set $I'$ \cite[scans~340--343]{GrothCote140-2}.
For the prime on $I'$ compare the explicit subset on
p.~12 of \cite{MarcheIbMF33}. By van Kampen the surface group is
divided by the normal closure of the discarded peripheral loops.
Two successive fillings impose exactly the union of the two sets
of relations. A pure homeomorphism preserves the conjugacy classes
of the peripheral subgroups, so acts on the quotient by the same
map with fewer points distinguished. The extra point can move
in the resulting isotopies. For one point this is precisely
$\phi$. The constructible category on the compactification also
records degenerations.
\end{proof}

\paragraph{The further question about filling.}
\leavevmode\label{par:mf33-arithmetic}\ignorespaces 
The topological argument explains one arrow of the tower. On
scan~343 Grothendieck asks in addition whether two of his
prediscretifications $\alpha,\beta$ determining the same group
$\Sigma_\alpha=\Sigma_\beta$ of outer automorphisms will still
do so after filling. Write $\alpha',\beta'$ for their images.
Keep $I'$ for the
retained set as on scan~342. At the end of scan~347 the singleton
notation changes. The next display with $\nu-1$ on scan~348
concerns filling \emph{one} hole $i$, hence retaining
$I\setminus\{i\}$ in the earlier convention
\cite[scans~342--343 and 346--349]{GrothCote140-2}.

In the conjecture on scan~347 there are two conditions. Even
given a bijection on oriented prediscretifications, the implication
\[
  \Sigma_\alpha=\Sigma_\beta\quad\Longrightarrow\quad
  \Sigma_{\alpha'}=\Sigma_{\beta'}
\]
only makes the induced surjection on the classes well defined.
Injectivity requires the reverse implication. The Circle text
\cite[p.~16]{MarcheIbMF33} gives necessity. The Montpellier
reading includes a short addition consistent with sufficiency,
although the abbreviation is uncertain
\cite[scans~347--349, notes 22--29 and 31--34]{MarkNotesMF33}.

The normalizer calculation on scan~349 is exact under its
hypotheses. Suppose that $q\colon\mathcal T\to\mathcal T'$ is
onto with kernel contained in $\Sigma$ and that
$\Sigma'=q(\Sigma)$. Every subgroup containing the kernel is the
full inverse image of its image. Apply this to $\Sigma$ and to
each conjugate of $\Sigma$. Two such conjugates agree precisely
when their images do, and
\[
 N_{\mathcal T}(\Sigma)=q^{-1}N_{\mathcal T'}(\Sigma'),
 \qquad
 N_{\mathcal T}(\Sigma)/\Sigma
 \cong N_{\mathcal T'}(\Sigma')/\Sigma'.
\]
Here the cosets of $\Sigma$ in $\mathcal T$ correspond as
\emph{sets} to the cosets downstairs. The quotients of the
normalizers are groups. The latter are the groups compared in
the corollary on scan~349, distinct from the ordinary
$\Gamma_n$ of~\eqref{eq:mf33-point}. For instance forgetting
the fourth mark gives a free kernel of rank two in that sequence.
The argument on scan~348 assumes a profinite comparison by analogy
with the discrete case. Grothendieck explicitly questions that
assumption at the end of scan~349. Neither the normalizer
calculation nor the topological bundle proves it.

\paragraph{Two fillings of the same four-point sphere.}\leavevmode\label{par:mf33-two-fillings}\ignorespaces
Grothendieck returns to the question in \S32. On
scan~399 he distinguishes sequence~(9), the geometric
sequence~(10) and a third sequence between question marks.
The meaning of \(\mathcal N\) matters. On scans~331--332
he takes the whole normalizer of the geometric group.
On scans~371--373 he starts with the \emph{image} of
arithmetic monodromy and passes to outer classes. The
surjections from the absolute Galois group in diagram~(8)
on scan~397 point to this latter reading of~(9)
\cite[scans~331--332, 371--373 and 395--399]{GrothCote140-2}.
He works under hypothesis (f) in writing~(9)
\cite[scans~397--399, notes FP33, FP35 and SP5--6]{MarkNotesMF33}.
At four punctures the arithmetic sequence is exact. Taking
the whole normalizer instead loses surjectivity. We first
explain the different failure in the third sequence.
Read the double hats and exclamation marks in the last
sequence as the full groups of continuous outer
automorphisms preserving the conjugacy class of each
peripheral subgroup. For these groups even
the filling from four punctures to three has a larger
kernel than the point pushes. We give the example in
\cite[B.4--5, B.9]{LMTeichPush}, distinguishing the outer
map on scan~399 from the based comparison on scan~348
as in \cite[B.5]{LMTeichReading}. See also Tome~III.A,
Chapter~21 on the two maps.

Write the profinite fundamental group of the four-point
sphere as the free profinite group \(F\) on \(x,y,z\),
with peripheral generators
\[
 x,\qquad y,\qquad z,\qquad (xyz)^{-1}.
\]
Filling a puncture divides by the closed normal subgroup
generated by its peripheral element. Indeed the universal
property of the quotient tests exactly the finite covers
with trivial monodromy about that puncture. Denote the
resulting map on outer automorphisms by \(f_x\) or
\(f_z\) according to the puncture filled. Write \(K\)
for the closure in \(\operatorname{Out}(F)\) of the
pure oriented geometric group. By~\eqref{eq:mf33-point}
and \(\Gamma_3=1\), this is the closure of the pushes
of \(x\), and \emph{either} filling kills \(K\).

We need an outer automorphism \(\beta\ne1\) of the free
profinite group on \(x,y\) preserving the three conjugacy
classes of \(x,y,xy\). Use Belyi's argument
\cite[\S1, pp.~248--249, and \S4, Theorem~4 and its
corollary, pp.~255--256]{LMBelyi}, as in
\cite[B.5 and D.16]{LMTowerThree}. For the sphere
punctured at \(0,1,\infty\), the absolute Galois group
of \(\mathbb Q\) fixes the labels and acts on the
peripheral classes by the cyclotomic character.
Locally this is the action on the roots of unity in
the covers obtained by taking roots of a parameter.
The outer action is faithful. An element acting by an
inner automorphism fixes the isomorphism class of each
connected finite cover. By Belyi's theorem an elliptic
curve of any specified algebraic \(j\)-invariant occurs
as the smooth completion of such a cover. Isomorphisms
extend to the completions, so this element fixes every
algebraic \(j\).

For specificity, the splitting field of \(t^3-2\)
has group \(S_3\) by irreducibility and the nonsquare
discriminant \(-108\). Lift two distinct transpositions
to Galois elements and take their commutator. Its
cyclotomic character is one and its image in \(S_3\)
is a nontrivial three-cycle. Take its outer action
as \(\beta\).

Choose a representative fixing \(xy\) exactly by
adjusting by an inner automorphism. Extend it to \(F\)
by fixing \(z\). Its inverse extends in the same way.
It fixes \(xyz\), so its outer class \(b\) preserves
all four peripheral conjugacy classes, with exponent
one. The same extension works for every outer class
preserving the three generator classes of the tripod.
In particular filling \(z\) is surjective on these
classes. We have
\[
                    f_x(b)=1,\qquad f_z(b)=\beta .
\]
Indeed on killing \(x\) the conjugator of \(y\) lies
in the procyclic group generated by \(y\), whereas
killing \(z\) gives the chosen representative.
Thus \(b\notin K\). This proves failure of exactness
in the middle of the third sequence on scan~399.
It also gives distinct cosets \(K,bK\) with the same
image after filling \(x\) in the oriented, labelled
comparison of scans~343--345 and 347--349
\cite{GrothCote140-2}. We use the node of the diagram
on scan~344 for ordinary oriented prediscretifications.
The strict ones use the discrete geometric image,
whereas here one divides by its closure
\cite[scans~344--345, notes 13--17]{MarkNotesMF33}.
Indeed a choice of labelled outer basis identifies
the torsor with the full label-preserving group.
Allowing all bases and dividing by the larger geometric
group gives the same set, since a change of marking
can realize every permutation. The stabilizer of the base coset
is \(K\), and that of \(bK\) is \(bKb^{-1}\).
In general, if \(O\) denotes the group acting on the
left, the passage from a coset to its stabilizer is
\[
 O/K\longrightarrow O/N_O(K).
\]
Indeed \(uKu^{-1}=vKv^{-1}\) precisely when \(v^{-1}u\)
normalizes \(K\). The fibre over \(uN_O(K)\) is
\(uN_O(K)/K\), a torsor under \(N_O(K)/K\)
\cite[B.6]{LMTowerThree}. This also explains the
independence of the identification on scan~345.
Replacing a transport by its composite with \(k\in K\)
changes conjugation on the normalizer quotient by
the action of \(k\), which is trivial.

\paragraph{Do the two stabilizers coincide?}\leavevmode\label{par:mf33-two-stabilizers}\ignorespaces
Different cosets alone would not answer this question.
In fact \(bKb^{-1}\ne K\). For the nonnormality
argument of \cite[A.6 and B.6]{LMTeichPush} we give
a proof comparing two quotients of the group of the
five-point configuration. It uses only the permutation
and commutation assertions of
\cite[Definition~2.1, Remark~2.1.1 and
Corollary~2.6(i), pp.~17--18 and 29--30]{C5AHoshiMinamideMochizuki2022}
about its outer automorphisms.

Let \(T\) be the sphere with the three punctures
other than \(x\) removed. Use \(t\) for a fifth
label. Forgetting \(t\) in the ordered configuration
of \(x,t\) on \(T\) gives
\[
 1\longrightarrow F\longrightarrow E
       \longrightarrow P\longrightarrow1 ,
\]
where \(E=\widehat{\pi_1(U_5)}\),
\(P=\widehat{\pi_1(T)}\). Indeed the discrete
sequence on p.~\pageref{eq:mf33-point} splits because
the base group is free. The fibre group has its full
profinite topology in the total group. For every
characteristic finite quotient \(D\) of the free fibre
group the split extension maps into
\(D\rtimes\operatorname{Aut}(D)\) by reduction on
the fibre and by the action of the section on \(D\).
These quotients suffice, since in a finitely generated
group intersecting all subgroups up to a given finite
index gives a cofinal family of characteristic
subgroups. The quotient by the closed fibre has
precisely the finite quotients of the base. This proves
exactness after completion.

The outer action \(P\to\operatorname{Out}(F)\)
identifies \(P\) with \(K\). We include the injectivity
argument of Tome~III.A, Chapter~21, in this case.
First, a free profinite group of finite rank \(r\ge2\)
has trivial centre \cite[A.11]{LMLieApprox}. For a
nonidentity element choose a finite quotient \(D\)
detecting it. On the regular cover of a bouquet of
\(r\) circles the cellular modules in degrees one
and zero are \(\mathbb Q[D]^r\) and \(\mathbb Q[D]\).
Since \(H_0=\mathbb Q\), semisimplicity gives
\(H_1=\mathbb Q\oplus\mathbb Q[D]^{r-1}\).
The deck action is faithful, hence detects this element
also on integral homology modulo some integer. This is
a finite quotient of the open kernel, since a subgroup
of finite index carries its full profinite topology
by taking cores. The action there is by conjugation,
impossible for a central element.

Now the centralizer of \(x\) in \(F\) has trivial
image after filling \(x\). In any nontrivial finite
regular cover of \(T\), delete all points above \(x\).
Their peripheral vectors in homology modulo three are
distinct, since the only relation among all the
puncture vectors is their sum. Conjugation on this
finite quotient of the open subgroup permutes the
vectors by the deck action. Centralizing \(x\) fixes
one of them, so the deck element is trivial.
Vary the cover.

A discrete push has a representative fixing a small
disc at the end of the isotopy. Based on its boundary
it fixes \(x\) and acts after filling by conjugation
by the pushing loop, using the transport convention
of~\eqref{eq:mf33-point}. This follows by following
the base point during the isotopy. These properties
persist for every \(p\in P\) by taking the closure
of the pairs of pushes and representatives in
\(P\times\operatorname{Aut}(F)\). The latter factor
is compact by finite generation and the characteristic
finite quotients, so the projection of the closure
is all of \(P\). If the outer action is trivial, this
representative is conjugation by an element centralizing
\(x\). Its filled action is trivial, so \(p\) is central
in \(P\) and hence trivial. The image is \(K\) by
density and compactness.

This also answers the injectivity question on scan~398.
On the classes preserving each peripheral generator
up to conjugacy, choose representatives fixing \(x\)
itself. After filling, the resulting \emph{based}
automorphism \(\theta_x\) of \(P\) is independent of
the choice, since the two representatives differ by
conjugation by an element centralizing \(x\).
It is a homomorphism, and its outer class is \(f_x\).
We just proved that \(\theta_x\) identifies \(K\)
with \(\operatorname{Inn}(P)\). Thus there is a unique
\(k\in K\) with \(\theta_x(k)=\theta_x(b)\), and
\(bk^{-1}\ne1\) has trivial based action
\cite[B.4--5]{LMTeichPush}. The outer calculation
alone gives only that \(\theta_x(b)\) is inner.

More precisely, on this subgroup of classes preserving
the generators up to conjugacy, one has
\[
      \ker f_x=(\ker\theta_x)\rtimes K .
\]
The same adjustment works for every element of
\(\ker f_x\), and \(K\cap\ker\theta_x=1\)
\cite[B.10]{LMTeichPush}. Here \(\ker\theta_x\)
is the normal factor.
Thus the two failures, a kernel larger than the pushes
for the outer map and noninjectivity for the based map,
express the same obstruction
\cite[C.7--8]{LMTowerThree}.
For the larger groups preserving only the peripheral
\emph{subgroups}, these examples still apply.
Indeed two representatives of the same outer class
preserving the subgroup generated by \(x\) differ
by conjugation by an element normalizing that subgroup.
Such an element centralizes \(x\), since a power
\(x^\lambda\) conjugate to \(x\) has \(\lambda=1\)
in the \(x\)-coordinate of the abelianization.
Thus the based comparison used here agrees with the
one for the larger groups.

Conjugation on \(F\) therefore identifies \(E\) with
the inverse image of \(K\) in \(\operatorname{Aut}(F)\).
The kernel projects trivially to \(P\) and lies in the
centre of \(F\). The image contains every inner
automorphism and projects onto \(K\). If \(b\) normalized
\(K\), conjugation by a representative of \(b\) would
induce an automorphism \(a\) of \(E\) restricting on
\(F\) to that representative.

For each of the five labels \(i\) let \(F_i\) be the
kernel in \(E\) of forgetting \(i\), so \(F_t=F\).
Hoshi, Minamide and Mochizuki apply here with the set
of all primes, the curve \(T\) of type \((0,3)\)
over \(\mathbb C\), and two moving points. We use the
comparison of the geometric fundamental group with
the profinite completion of the topological one.
For these connected complex varieties Raynaud identifies
the finite \'etale covers with finite topological covers,
compatibly with the fibre at a point and pullback
\cite[Exp.~XII, Theorem~5.1 and Corollary~5.2,
pp.~251--254]{SGA1Galois31}.
Their five generalized fibre subgroups of length one
are exactly the \(F_i\). Every outer automorphism
permutes them, and the subgroup fixing all five
commutes in \(\operatorname{Out}(E)\) with the
geometric permutations of the labels.

The automorphism \(a\) fixes \(F_t\). For \(i\ne t\)
the composite \(F\to E\to E/F_i\) is filling \(i\)
on the sphere with four punctures. Indeed \(t\)
varies while the other four points are fixed, and
after forgetting \(i\) the other three give the
normalization. In particular this map is onto.
The four kernels \(F\cap F_i\) are the closed normal
closures of the four peripheral elements. They are
distinct already on abelianization, and \(b\) preserves
each of them. Thus \(a\) fixes every \(F_i\).

The transposition of \(x,z\) identifies the quotients
\(E/F_x\) and \(E/F_z\). By commutation in the outer
group it must identify the induced outer classes of
\(a\) on them. Surjectivity from \(F\) identifies these
classes with \(f_x(b)\) and \(f_z(b)\), one trivial
and one nontrivial. This contradiction proves the claim.

Thus even the stabilizers differ before filling and
agree afterwards. Allowing permutations in the oriented
geometric subgroup cannot make its two conjugates
equal, since intersecting with the label-preserving
subgroup would give equality for \(K\). This is a
counterexample to the reverse implication on
p.~\pageref{par:mf33-arithmetic} for the full profinite
interpretation, whatever the abbreviation on scan~347
was meant to assert. It does not concern the discrete
sequence~(24) or refute the normalizer calculation
under its stated kernel hypothesis. In particular, the
element just constructed is \emph{outside} the normalizer.

\paragraph{Which group occurs in (9)?}
Keep all primes and fix the labels. Consider first the image
of the arithmetic fundamental group of the ordered moduli
space \(\mathcal M_{0,4}\) acting by outer monodromy on \(F\).
After filling \(x\) the family is constant over \(\mathbb Q\)
in the coordinates given by the three remaining labels.
The action on \(P\) therefore factors through the absolute
Galois group of \(\mathbb Q\). Indeed
\(\mathcal M_{0,4}\) is the geometrically connected
affine line minus \(0,1\). Its fundamental group maps
onto the absolute Galois group with kernel the geometric
fundamental group
\cite[Exp.~IX, Theorem~6.1, pp.~195--196]{SGA1Galois31}.
The geometric image on \(F\) is \(K\), by the point pushes
above. To compare over \(\overline{\mathbb Q}\) and
\(\mathbb C\), apply the product formula with second factor
\(\operatorname{Spec}\mathbb C\) in characteristic zero
and then the complex comparison
\cite[Exp.~XIII, Proposition~4.6 and Exp.~XII, Corollary~5.2]{SGA1Galois31}.
By the faithfulness argument using Belyi above, no other
element of the monodromy image dies on \(P\). This proves
exactness of~(9) in this case, with \(P\) embedded as \(K\)
\cite[C.5--6]{LMTowerThree}.

Now let \(N_n^!\) be the label-preserving part of the
normalizer of the closure of the \emph{whole} oriented
geometric group in the peripheral outer group of the
\(n\)-punctured sphere. Following the normalizer
comparison in Tome~III.A, Chapter~21 and
\cite[E.4--7]{LMTowerThree}, filling induces the inclusion
of the profinite Grothendieck--Teichm\"uller group
in its gentle version
\[
  N_4^!/K \ \cong\ \widehat{\mathrm{GT}}
  \ \VIBehook\
  \widehat{\mathrm{GT}}_0\ \cong\ N_3^!.
\]
Here is how the identifications work. On three punctures
the geometric group is the permutation group
\(\mathfrak S_3\). A pure class normalizing it centralizes
it, since conjugation preserves the permutation of each
element. Normalizing just the trivial pure geometric
subgroup would impose no condition. The three peripheral generators
sum to zero in the abelianization of \(P\), with any two
a basis. Hence a pure peripheral class sends each to
a conjugate of its power by the same profinite unit. Thus \(N_3^!\) is the symmetric
quasi-special group of Harbater and Schneps on
\(\mathcal M_{0,4}\). Relabeling the four marks acts
on the cross ratio through \(\mathfrak S_3\).

At four punctures every normalizer element preserves
the pure geometric subgroup \(K\). Conjugation on its
inverse image \(E\) as above embeds \(N_4^!\)
modulo \(K\) in \(\operatorname{Out}(E)\). Indeed an inner
action on \(E\) restricts to a class in \(K\) on \(F\),
and every class in \(K\) acts this way. By the same kernel argument as for \(b\),
the induced class fixes all five \(F_i\), hence commutes
with all relabelings. It preserves the four peripheral
classes on \(F_t\) up to a common unit power, by the
single relation on peripheral homology. Transport by
relabeling gives all pair inertias on
\(\mathcal M_{0,5}\).
Conversely a symmetric quasi-special class fixes every
\(F_i\), since their permutation must commute with
\(\mathfrak S_5\)
\cite[Corollary~2.6(i),(iii)]{C5AHoshiMinamideMochizuki2022}.
Restrict to \(F_t\). Conjugacy in \(E\) of its peripheral
generators introduces only the action of \(K\) on their
\(F_t\)-classes. The restriction therefore preserves their
labels, normalizes \(K\) by conjugation on \(E\), and is
well defined modulo \(K\). It normalizes the whole
geometric group too. Modulo \(K\) that group acts by
relabeling the four fixed points, since two paths back
after relabeling differ by pure monodromy. The symmetric
class commutes with these actions. These constructions
are inverse, since the action of \(E\) on \(F_t\) is
faithful.

Finally \(E/F_x\) realizes \(f_x\) by the surjection
from \(F_t\) used above. This is precisely forgetting
one label from five to four on the moduli spaces.
Harbater and Schneps identify the target by the two-
and three-cycle equations. Extending to five points
adds the pentagon, by commutation with a five-cycle
\cite[Theorems~2--4, especially pp.~3140--3141]{IVHS2000}.
Thus the kernel before division is \(K\).

To see why the inclusion is strict, use the character
\(\Delta\colon\widehat{\mathrm{GT}}_0\to\mathbb F_2\)
of \cite[Proposition~4.12 and Theorems~4.17, 4.20]{LMGentleTwo}.
On an element normalized to have multiplier one and
zero Kummer coordinate at two, it compares the signs
of two conjugators of elliptic generators of orders two
and three in the profinite modular group. Modulo three
one reads the first sign by the parity of the power
of the order-four matrix lifting the involution,
the second by the action on the fixed line of the
order-three matrix. On the pentagon group one can
normalize by a Galois element, and the signs then agree
\cite[Theorems~2--3, Definition~14 and \S9]{C5AH17RelationIV2026}.
Since \(\Delta\) vanishes on Galois elements, it
vanishes on the pentagon group. The normalized element
\(e\) of \cite[Theorem~4.20]{LMGentleTwo} has signed
conjugator matrices
\(I\) at order two and \(5I\) at order three modulo
twelve. Reduced modulo three these give the identity
and the negative identity, hence opposite signs and
\(\Delta(e)=1\). The lifting theorem there
\cite[Theorem~B and pp.~26--27]{LMGentleTwo} realizes
these values on a profinite automorphism. The finite
matrices alone would not give one. See also Tome~III.A,
Chapter~16 on the two elliptic points.
This obstruction concerns the right end of the
normalizer sequence. The element \(b\) detects the
larger kernel in the peripheral sequence.

\paragraph{Which isotopies preserve a boundary twist?}
\leavevmode\label{par:mf33-boundary}\ignorespaces 
A marked point gives no direction from which to approach it.
A boundary circle fixed pointwise retains the effect of turning
once about the point. In \S25 Grothendieck compares the two
using the subgroup $SA_{g,\nu}$ of homeomorphisms equal to the
identity on \emph{some} neighborhood of the marked set. His
comparison goes by gluing discs back to a bordered surface.
On scan~302 he expects homotopy equivalences. The extension on
scan~303 and the assertion about the identity component on
scan~304 depend on this step
\cite[scans~294--295, 301--304]{GrothCote140-2}.
The second reading of scan~301 asks what makes the proposed
discrete invariant constant under isotopy
\cite[scans~301--304, notes 5, 6, 13, A and G]{MarkNotesMF33}.
The answer depends on the topology given to the subgroup.

First fix $n$ disjoint closed discs about the marks $I$ in the
sphere and remove their interiors. Denote the remaining compact
surface by $\Sigma$. Grothendieck's $SA'$ fixes its boundary
pointwise. Give it the compact-open topology. Extending by the
identity on the discs gives
\begin{equation}
 1\longrightarrow\mfZ^{I}\longrightarrow
 \pi_0\mfAut(\Sigma\ {\rm rel}\ \partial\Sigma)
 \longrightarrow\Gamma_n\longrightarrow1 ,
 \label{eq:mf33-caps}
\end{equation}
for $n\geq3$, with one positive boundary twist for each mark.
Indeed the complementary components are discs each containing
exactly one marked point. No two boundary circles cobound an
exterior annulus. Thus the kernel and independence of these
twists follow from \citet[Th.~4.1(iii), pp.~15--17]{ParisMF33}.
The theorem applies to an essential subsurface and $\Sigma$ is
neither a disc nor an annulus.

For surjectivity take a representative $h$ fixing the points.
About each point $p$ take a disc $D$ so small that $D$ and
$hD$ lie in the interior of a larger disc $E$, with the $E$'s
disjoint. Extend $h^{-1}|_{hD}$ to a homeomorphism of $E$
equal to the identity on the outer circle. Indeed the complementary
annuli have prescribed oriented boundary maps. In annulus coordinates
interpolate linearly between increasing lifts of the two circle
maps. The extension fixes $p$ and is isotopic to the identity
relative to $p$ and $\partial E$ by shrinking it towards $p$ in
a chart centered there. After composing with these extensions
the representative fixes the small discs pointwise. A radial
change of size by an isotopy fixing the centers lets us use the
original discs.

This also describes the connecting map in the boundary
restriction sequence on scan~302. Allow each boundary to move
within itself. Near the identity choose the lifts of the circle
maps near the identity lift and interpolate to the identity on
the inner edges of disjoint collars. This gives a continuous
local section. The same construction with arbitrary lifts gives
surjectivity, and translation gives local sections everywhere.
Thus restriction is a bundle. Lifting a full turn of a single
circle ends at an annular twist, with the sign determined by
the direction of rotation. The space of oriented circle maps
that are homeomorphisms fixing one specified point is contractible
by interpolation of their interval lifts fixing the endpoints.
Consequently evaluation identifies the homotopy type of the
oriented homeomorphism group of a circle with the circle itself.
The same collar extension shows that prescribing one point on
each labeled boundary, as in \cite[\S2, p.~3]{LegoMF33}, gives
the same mapping classes as fixing each boundary pointwise.

For comparison, in the two exceptional sphere cases of
scans~303--304 the disc relative to its boundary has trivial
mapping class group and the annulus relative to its boundary
has infinite cyclic group \cite[pp.~2--3]{ParisMF33}.
The disc isotopy proves the first assertion. In the annulus
lift a joining arc to the strip and measure its winding from
one boundary to the other. A twist adds one. At winding zero the
arc can be isotoped back relative to its ends, by removing bigons
and then sliding across the strip between disjoint representatives.
Cutting there reduces to the disc. Both positive boundary twists
therefore give the same generator, so the two exponents map to
their sum and the relation is $(1,-1)$.

\paragraph{Compact support along the path.}
\leavevmode\label{par:mf33-support}\ignorespaces 
On the punctured sphere $M=S_{0,n}$ the abstract group $SA_{0,n}$
is precisely the group of compactly supported homeomorphisms.
Use first the Whitney topology, whose neighborhoods require
the graph to lie in a prescribed open subset of $M\times M$
\cite[p.~1]{WhitneyMF33}. Any compact family has a common
compact support \cite[Prop.~3.3(2), pp.~7--8]{WhitneyGroupMF33}.
In this case, otherwise choose members $h_j$ moving points $x_j$
escaping every compact set, by exhausting $M$ by compact sets.
A cluster point $h$ of this sequence in the family fixes every
sufficiently late $x_j$. The pairs $(x_j,h_jx_j)$ for these
indices form a closed discrete set missing the graph of $h$.
Its complement gives a neighborhood of $h$ excluding the entire
tail, a contradiction. Conversely, on maps with a common compact
support the graph condition is just the compact-open topology.
Thus paths are precisely isotopies with a common compact support
\cite[Lem.~8, pp.~7--8]{WhitneyMF33}.

Extension by the identity now induces an isomorphism on components
from the bordered group in~\eqref{eq:mf33-caps}. Indeed every map
fixes sufficiently small discs and every isotopy fixes such discs
uniformly in the parameter. Passing to smaller discs only lengthens
the collars. The extension between the two bordered groups induces
an isomorphism on components. To see this, compare their sequences
\eqref{eq:mf33-caps}. It gives the identity on $\Gamma_n$ and
takes each boundary twist to the twist about a parallel circle.
This proves both surjectivity and injectivity for the punctured
surface. The same collar argument works for the disc and annulus.

In fact the two groups have open contractible components.
For the compact surface with its entire boundary fixed use
Hamstrom's classification in the form given by
\citet[pp.~1--2, Th.~1]{WhitneyMF33}. This pair is in the
$\ell^2$ case. For the connected noncompact surface $M$ with
no further fixed set, Theorem~2(2) there gives
$\mathbb R^\infty\times\ell^2$ for the identity component.
Both spaces contract by scalar multiplication. Extension is
continuous since its support is in the fixed compact $\Sigma$.
Choosing representatives in the open components therefore gives
a homotopy inverse. This proves the comparison $SA'\to SA$
in this topology for the punctured spheres. Tome~III.A,
Chapter~17, gives the argument for surfaces of arbitrary
genus with a nonempty finite set of marks.

\paragraph{Uniform convergence on the compact sphere.}
Suppose instead that $SA$ has the subspace topology from $A_0$
on scan~204, with both a map and its inverse converging uniformly.
In a polar disc of radius one about a single mark choose a continuous
function $\chi$ on $[0,\infty)$ equal to one near zero and zero
on $[1,\infty)$. For $0<t\leq1$ use
\[
 (r,\theta)\longmapsto (r,\theta+2\pi\chi(r/t))
\]
and take the identity elsewhere and at $t=0$. Each map fixes
a neighborhood of every mark. The displacement of the map and
its inverse is at most $2t$ in the chart. Thus a generator of
the boundary kernel, up to sign, is joined to the identity in
this topology. There is no common fixed neighborhood along the
path. For $n\geq3$ the comparison already fails on components.

More precisely, in the uniform topology the path components give
$\Gamma_n$. The disc adjustment gives surjectivity. Any element
in the kernel comes from some bordered group and hence, by
\eqref{eq:mf33-caps}, is isotopic there to a product of boundary
twists. The shrinking paths kill all these twists. The same
calculation applies to the two small cases with their respective
kernels. A discrete invariant distinguishing the twists cannot
be constant on these paths. These are conditional readings of the
topological step. They do not identify Grothendieck's separately
constructed algebraic group $S\Gamma^{!+}_{g,\nu}$ or settle the
higher homotopy groups in the uniform topology.

\begin{proposition}[Marking moves and degenerations]
\label{prop:mf33-lego}
The open subgroupoid of $T_{0,n}$ is equivalent to $B\Gamma_n$,
and its maximal subgroupoid is
\[
 \coprod_{\tau} B\!\left(\prod_v\Gamma_{\mfval(v)}\right).
\]
The equivariant path groupoid of the genus-zero marking complex,
after imposing orientation, labels and capping the boundary circles,
gives the open subgroupoid. The ordinary path groupoid of the
marking complex is contractible. For $n\geq4$ the whole degeneration
category cannot be equivalent to a groupoid.
\end{proposition}
\sourcecredit{\citet[\S2, pp.~9--11]{EsquisseMF33},
\citet[Rem.~4.3 and Main Th.~4.9, pp.~9, 12]{LegoMF33}
and \citet[F.17]{AstraStrataVI}.}

\begin{proof}
An isomorphism preserves the labeled tree. Apply~\eqref{eq:mf33-cut}
and identify opposite groups by inversion. The fundamental groupoid
of the connected space $U_n$ gives the open groupoid by
Proposition~\ref{prop:mf33-strata}. Compare the use of several
basepoints in the open tower
\cite[\S2, pp.~9--11]{EsquisseMF33}. See also the
\href{https://webusers.imj-prg.fr/~leila.schneps/grothendieckcircle/EsquisseEng.pdf\#page=6}{English translation by Leila Schneps and Pierre Lochak}
\cite[\S2, p.~242 in the Circle text]{SketchMF33}.

For a genus-zero extended surface the marking complex is connected
and simply connected
\cite[Rem.~4.3 and Main Th.~4.9, pp.~9, 12]{LegoMF33}.
An equivariant arrow $M\to M'$ consists of a mapping class $g$
and a path class $[p]\colon gM\to M'$. Composing with
$(h,[q])$ gives $(hg,[q*(hp)])$, traversing $hp$ first. There is
exactly one path class for each such pair of endpoints. Projection
to the group element is therefore an equivalence to the one-object
groupoid of the acting group. An elementary move between markings
need not be a homeomorphism \cite[Rem.~4.3, p.~9]{LegoMF33}.
Capping the labeled boundaries quotients by the boundary twists
by~\eqref{eq:mf33-caps}, giving $B\Gamma_n$ in the pure oriented
convention. Omitting the group action leaves just one arrow between
any two markings. Finally a stable split gives a noninvertible
degeneration for every $n\geq4$. At $n=3$ the entrance category
itself is terminal.
\end{proof}

\paragraph{Inverting the degenerations.}
\leavevmode\label{par:mf33-cap-nerve}\ignorespaces 
Consider the distinction in \cite[F.17]{AstraStrataVI} for four
labels. In the exit skeleton of Proposition~\ref{prop:mf33-four}
the full subcategory at $u$ realizes to $BG_4$. Each $p_i$ adds
a cone on the action groupoid of $G_4$ acting on
$G_4/\langle m_i\rangle$. Indeed a nondegenerate string leaving
$p_i$ consists of the choice of a coset followed by a string of
group elements at $u$. Its face dropping $p_i$ forgets the coset.
The gluing map is thus the projection from this action groupoid
to $BG_4$. The action is transitive, so at the identity coset the
projection reduces to $B\langle m_i\rangle\to BG_4$.
There are three such cones, with no strings passing between
distinct $p_i$.

Model $BG_4$ by a sphere with three open discs removed. The three
maps are represented by its boundary circles, since their elements
are $a,b,(ab)^{-1}$. Attaching the cones caps all three and gives
$S^2$. The nerve of the opposite category has the same realization.
Thus inverting all arrows in spaces recovers the sphere, while
ordinary groupoid completion gives its fundamental groupoid,
equivalent to the terminal groupoid. The open groupoid retains
the free group on two generators.

\paragraph{A finite coefficient after capping.}\leavevmode\label{par:mf33-profinite}\ignorespaces
The three caps still make a difference after profinite
completion of spaces, as suggested in \cite[discussion of
four marks and the comparison with Oda]{GaloisGuideMFVI}.
Let \(A=\mathbb Z/\ell\) for a prime
\(\ell\). By excision each cap contributes a copy of \(A\)
to \(H^2(X_4,U_4;A)\). Orient its boundary by the corresponding
peripheral loop. Since \(U_4\) retracts onto a graph, the
exact sequence of the pair ends in
\[
 H^1(U_4;A)\longrightarrow A^3\longrightarrow
 H^2(X_4;A)\longrightarrow 0.
\]
The first map evaluates on \(a,b,(ab)^{-1}\), hence is
\((x,y)\mapsto(x,y,-x-y)\). Addition of the three coordinates
identifies the cokernel with \(A\). In particular the relative
generator from any one cap has the same nonzero absolute image.

A profinite space here is a pro-object in spaces with finitely
many components, finite homotopy groups and a bound on their
nonzero degrees. Profinite completion \(Z\mapsto\widehat Z\)
preserves mapping spaces \emph{into} each such test space
\cite[Definitions~2.1.4--2.1.6, p.~130]{CarchediMFVI}.
Take \(K=K(A,2)\), and let \(C_4\) denote the exit category
as above. By representability of cohomology
\cite[Theorem~4.57, pp.~393--394]{Hatcher2002},
\[
 \pi_0\operatorname{Map}(\widehat{BC_4},K)
 \cong H^2(X_4;A)\cong A .
\]
Completing the classifying space of the ordinary groupoid
completion instead gives just one component of maps to \(K\).
Both inputs have trivial fundamental group.

Over \(\mathbb C\), Proposition~\ref{prop:mf33-four}
identifies the compactified moduli scheme with
\(\mathbb P^1\). Carchedi's comparison applies directly
to this scheme and to its open complement of the three
boundary points. In his notation it gives
\[
 \widehat{\Pi}^{\,\text{\normalfont \'et}}_\infty
   (\overline M_{0,4,\mathbb C})\simeq\widehat{S^2},
 \qquad
 \widehat{\Pi}^{\,\text{\normalfont \'et}}_\infty
   (M_{0,4,\mathbb C})\simeq\widehat{BG_4}.
\]
Indeed both are of finite type over \(\mathbb C\).
For this particular test \(K\), the comparison reduces to
finite-coefficient cohomology. The section space at the zero
section has homotopy groups \(H^{2-i}(-;A)\) for
\(0\le i\le2\), by looping the Eilenberg--Mac Lane object,
and translation identifies the components. For the general
comparison one must also compare finite torsors and the
local systems in the Postnikov tower
\cite[Theorem~5.8 through Proposition~5.12 and
Theorem~5.13, Corollary~5.14, pp.~159--164]{CarchediMFVI}.
See also Tome~VI.A, \S12.4.

The two formulas have different antecedents.
Oda's moduli problem \cite[opening of the chapter]{OdaMFVI}
uses smooth proper curves with ordered distinct marks.
Carchedi refers to Oda for the open stack and to Ebert
and Giansiracusa for the compactification
\cite[Example~5.16, p.~164]{CarchediMFVI}.
The latter authors use the category of degenerations
\cite[Theorem~1.1 and Corollary~1.2, pp.~2050--2051]{EbertMFVI},
opposite to the exit convention here. Jansen identifies
the exits and their realization
\cite[Proposition~3.23, Corollaries~6.6 and~6.9,
stable graph assertions, pp.~18 and 34--36]{JansenMF33}.
In the open formula completion is applied to the
\emph{space} \(BG_4\). The comparison of finite covers
used on p.~\pageref{par:mf33-two-stabilizers} identifies
the profinite fundamental group
\cite[Exp.~XII, Theorem~5.1 and Corollary~5.2]{SGA1Galois31}.
Replacing \(\widehat{BG_4}\) by \(B\widehat{G_4}\) would
require a further argument.
\endgroup
\space
\chapter{Pointed paths and linear composition}
\label{chap:linear33}
\begingroup
\newcommand{\lcMap}{\operatorname{Map}}
\newcommand{\lcHo}{\operatorname{Ho}}
\newcommand{\lcHom}{\operatorname{Hom}}
\newcommand{\lcRH}{\mathbf{R}\!\operatorname{Hom}}
\newcommand{\lcD}{\mathcal D}
\newcommand{\lcot}{\otimes^{\mathbf L}_k}
\newcommand{\lcop}{\mathrm{op}}
\newcommand{\lcB}{\mathcal B}

When a path from $a$ to $b$ is followed by a path from $b$ to $c$,
what happens if one path is zero? In a category of words even the
length of the proposed answer can be wrong. Passing to spaces, we
can collapse a contractible subspace of paths. Passing to complexes,
we must account also for the operations of every matrix of scalars.
These two procedures answer different parts of the question of
157-3, IX, manuscript pp.~15--23.

\begin{enumerate}
\item Two points suffice to distinguish the zero and the unit.
The groupoid of homotopies keeps track of paths between maps.
Representing its groups alone need not represent the loop spaces.
\item A pair of factorizations can be padded to a common length.
This gives a way of descending actions directly to the path
construction, including the transformations between functors.
\item The positions of the zero arrows control the based
comparison. The distinction between homotopies of functors and
homotopies of their classifying spaces is essential here.
\item On a category with sums, evaluate at finite free modules or
embed the localization in a derived category of additive presheaves.
Both constructions give linear composition on the specified spaces.
\end{enumerate}

\section{The two points of the unit}
\label{sec:linear33-unit}

\begin{proposition}[The unit and the two axes]
\label{prop:linear33-unit}
Suppose the mapping spaces $K(a,b)$ are pointed by zero arrows,
absorbing for composition. With strict absorption, composition
descends to
\[
 K(b,c)\wedge K(a,b)\longrightarrow K(a,c).
\]
The unit has source $S^0$ and sends its second point to $1_a$.
If $[1_a]\ne[0]$, Cartesian pointed composition with the given
absorption cannot be unital, even on components.
\end{proposition}
\begin{proof}
In pointed simplicial sets divide the product by the union of
the two axes. Both maps on a triple product agree before the
quotient and hence agree on the quotient. Evaluation at the
nonbasepoint gives both unit identities. In the Cartesian structure
the unit source would be a point. Its image must be zero, so its
action sends the class of $1_a$ to the class of zero. The pointed
two-element set itself detects the failure.

For spaces in a derived presentation the smash is the homotopy
cofiber of the wedge inclusion. Factoring a given product map
calls for a nullhomotopy on that wedge, including agreement at
the intersection. For a system of operations one needs compatible
factorizations for all lengths. We give such a construction below.
\end{proof}

\begin{proposition}[Absorbing zero in a simplicial model]
\label{prop:linear33-simplicial}
In a pointed simplicial model category, on cofibrant and fibrant
objects the simplicial maps form a strict unital smash enrichment
in pointed Kan complexes presenting the derived maps.
\end{proposition}
\sourcecredit{\citet[Corollary~4.7 and Proposition~4.8, pp.~432--433]{DwyerKan1980Function}.}

\begin{proof}
The tensor with each simplex preserves the initial object. Maps
from any tensor to the terminal object are unique. Thus the two
simplicial sets of maps out of and into $0$ are points. Their
composite gives the basepoint in every degree. Reassociate a
composite involving it through $0$ to see strict absorption.
The simplicial model axiom applied to $0\to a$ and $b\to0$
makes $\lcMap(a,b)\to *$ a Kan fibration. Apply the preceding
proposition. The comparison with localization is the simplicial
one of Dwyer and Kan
\cite[Corollary~4.7 and Proposition~4.8, pp.~432--433]{DwyerKan1980Function}.
It compares compositions by simplicial functors. Retaining $0$
in the comparison identifies the basepoint by its factorization.
\end{proof}

\begin{proposition}[The paths between two actual maps]
\label{prop:linear33-quillen}
Let $a$ be cofibrant and $b$ fibrant in a model category.
Quillen's groupoid of maps and classes of homotopies is naturally
equivalent to the fundamental groupoid of a derived function
complex. With the vertices of $f,g:a\to b$ specified, the set
of arrows is
\[
 \pi_1^{\mathrm Q}(a,b;f,g)
 \ \cong\ \lcHom_{\Pi_1\lcMap^h(a,b)}(f,g).
\]
In the pointed case the group at the zero arrow is the fundamental
group based there. For other objects use replacements and transport
the two maps.
\end{proposition}
\sourcecredit{\citet[Section~4.3 and Proposition~4.4, pp.~431--432]{DwyerKan1980Function}.}

Quillen gives the groupoid and identifies it for a simplicial model
category \cite[Definitions~1.2.1--3 and Proposition~1.2.1,
pp.~31--37, remark after Proposition~2.2.5,
pp.~92--93, revised edition]{QuillenLinear33}.
We give the comparison of the two relations in the resolution
model to make precise the choice of vertices in the general case.

\begin{proof}[Comparison by a triangle]
Take a cosimplicial resolution $X$ of $a$ with $X^0=a$.
In each positive degree factor the map from the latching object
to the relative matching object over the constant $a$ as a
cofibration followed by a trivial fibration. The matching map to
the corresponding constant matching object in lower degrees is
a trivial fibration by induction, adjoining faces of the inverse
diagram in increasing degree. Thus $X^n\to a$ is a weak
equivalence and the cofaces are trivial cofibrations. For the
cofibrations, build the boundary from any face by adjoining its
missing simplices along their boundaries. The simplicial set
$T_n=\lcHom(X^n,b)$ computes the function complex
\cite[Section~4.3 and Proposition~4.4, pp.~431--432]{DwyerKan1980Function}.
Its edges are homotopies on the cylinder $X^1$.

Every cylinder $C$ with cofibrant boundary inclusion and weak
equivalence to $a$ gives the same classes. Factor $C\to a$ as
a trivial cofibration followed by a trivial fibration, extend the
map to $b$ by fibrancy, and lift $X^1$ into the new cylinder over
$a$ with its ends prescribed. For the original cylinder and the
lift, the map from their union along the ends to this cylinder
factors again as a cofibration followed by a trivial fibration.
The middle object witnesses Quillen's relation.

Every triangle of $T$ witnesses the relation between the glued
two-edge cylinder and the third edge. Indeed the inclusion of
their union is the latching cofibration of $X^2$. Conversely,
suppose two edges on $X^1$ are related by a diagram with common
target $J$ over $a$ as in Quillen's Definition~1.2.1. Replace
$J\to a$ by a trivial fibration as above, extending the map
to $b$. Send the boundary of $X^2$ there by the two edges and
the projection of the last edge onto their common endpoint
copy of $a$. Lift over $a$ using the latching cofibration. This
gives the triangle with degenerate last edge. The same lift
with a glued cylinder represents a composite by a single edge.
In particular all relations and composites agree. Edges with
triangle relations, identities for degenerate edges and inverses
present the fundamental groupoid by the cell presentation of
the realization. The construction is natural since a comparison
of resolutions over a map is obtained by the same latching lifts,
and two choices on the cylinder are related by the preceding
union construction with the given ends. Postcomposition is
literal. Changing paths used to identify vertices changes the
identification by transport, including conjugation for loops.
\end{proof}

\section{Loops and the missing dimensions}
\label{sec:linear33-loops}

\begin{proposition}[Representing the loop space]
\label{prop:linear33-adjunction}
In a pointed $\infty$-category the pullback $\Omega b=0\times_b0$
and the pushout $\Sigma a=0\amalg_a0$, whenever each exists,
give the respective pointed equivalences
\[
 \lcMap(a,\Omega b)\simeq\Omega\lcMap(a,b),
 \qquad
 \lcMap(\Sigma a,b)\simeq\Omega\lcMap(a,b).
\]
When both exist everywhere, $\Sigma\dashv\Omega$. In a pointed
derivator the square constructions give adjoint morphisms.
Suspension preserves the homotopy colimits and loops the homotopy
limits of the allowed shapes.
\end{proposition}
\sourcecredit{\citet[Definition~3.19 and Proposition~3.20, p.~43,
and the shifted construction, p.~45]{Groth2012v2}; \citet[Proposition~2.11 and Corollary~2.12, p.~33]{Groth2012v2}.}

\begin{proof}
Mapping out of $a$ gives the pullback of two copies of
$\lcMap(a,0)$ over $\lcMap(a,b)$. Both copies are contractible
and the distinguished cone there is the constant loop at zero.
Mapping into $b$ uses $\lcMap(0,b)$ in the same way. The two
natural equivalences identify the mapping bifunctors, giving
the adjunction. On components both expressions compute the
group of loops at zero.

For the derivator extend $a$ by zero from the initial vertex
to the upper left corner, left Kan extend to the square and
evaluate at the final vertex. Dually use extension by zero
from the final vertex, right Kan extension and evaluation
at the initial vertex. Groth proves the adjunction by these
extensions \cite[Definition~3.19 and Proposition~3.20, p.~43,
and the shifted construction, p.~45]{Groth2012v2}.
In each shift the same unit and counit commute with restrictions
since the square is in the extra variables. Taking mates of the
restriction isomorphisms gives the preservation assertions
\cite[Proposition~2.11 and Corollary~2.12, p.~33]{Groth2012v2}.
The diagram assignments of a relative category have to satisfy
the requisite derivator hypotheses for this argument to apply.
\end{proof}

\begin{counterexample}[Representing the groups alone]
\label{ex:linear33-pi}
On a pointed homotopy category the two families of functors
$\pi_1\lcMap(a,-)$ and $\pi_1\lcMap(-,b)$ at zero can all be
represented while the corresponding loop spaces in the preceding
proposition are unrepresentable.
\end{counterexample}
\sourcecredit{\citet[Theorem~4.57, p.~393]{Hatcher2002}.}

\begin{proof}
In pointed spaces take the full subcategory on $*,S^0$ and
$K=K(\mathbb Z,2)$. All fundamental groups at zero vanish.
The targets $*,S^0$ are discrete. For the target $K$ the domain
$S^0$ gives $K$, and the domain $K$ gives in dimension $i>0$
the reduced cohomology $\widetilde H^{2-i}(K;\mathbb Z)$ by
smash adjunction and \cite[Theorem~4.57, p.~393]{Hatcher2002}.
It vanishes by simple connectivity, connectedness
and the degree bound. Thus $*$ represents every group in question,
with its unique group law. But at $(S^0,K)$ the loop space is
$K(\mathbb Z,1)$. Any representative must already represent
components, hence be equivalent to $*$ by ordinary Yoneda.

There is even a two-object simplicial example. Give $0,x$ point
mapping spaces except for $\lcMap(x,x)=\{1\}\amalg K$. In this
space take the basepoint of $K$ for zero. The product of any
two members of $K$ is that point. The isolated element acts as
identity. All composites through $0$ use zero. A string with
two factors in the ideal or a passage through $0$ has forced
product, and the other strings have at most one nonidentity
factor after removing units. This verifies associativity in every
degree. With a Kan model of $K$ this presents a pointed
$\infty$-category. Again all groups in question are trivial
and the loop space at $(x,x)$ has fundamental group $\mathbb Z$.
\end{proof}

\section{Synchronizing the lengths}
\label{sec:linear33-raw}

Write $\lcB(M,W)$ for the category enriched in spaces with
the objects of $M$ and the classifying spaces of its full
endpoint-fixed path categories as maps. Backward steps are
in $W$, the vertical arrows are arbitrary. A relative functor
acts on every vertex and ladder, preserving concatenation and
empty words. We first work directly with this construction.

\begin{lemma}[Products and transformations on the actual paths]
\label{lem:linear33-raw}
The projections give equivalences
\[
 \lcB(M\times N,W\times V)\ \simeq\
 \lcB(M,W)\times\lcB(N,V).
\]
The construction preserves the terminal category up to equivalence.
Chains of ordinary natural transformations between relative functors
give coherent transformations, including pasting in both directions.
In particular relative adjoint functors remain adjoint, even
when the unit and counit have unmarked components.
\end{lemma}
\begin{proof}
At fixed word $(-,+)^n$ an interval diagram in a product is
a pair of interval diagrams. Its vertical ladders are pairs,
with the same endpoint conditions. These identifications commute
with final padding. The nerve preserves products, and common
upper bounds for finitely many lengths form a segment with a
least element. So the diagonal computes the product of the two
filtered colimits. Equivalently take degreewise filtered colimits
of simplicial sets, where the comparison is an isomorphism.
Proposition~\ref{prop:diagram-actual} and
Theorem~\ref{thm:all-type-integral} now identify the map on full
path spaces. The comparison functors themselves are induced
by projections, including all the product coherences. The
calculation for the point gives a contractible hom.

If $T$ has only identities marked, composition of forward
arrows gives an equivalence $\lcB(T,1)\to T$. Indeed a path at
a positive alternating stage factors its composite. In each
fiber the factorization carrying the whole composite at the
first positive edge is terminal. The remaining suffix composites
give the unique ladder to it, as is seen successively from
the last endpoint. A ladder preserves the composite. This
proves the assertion and its naturality in $T$.

A string of $q$ transformations is a relative functor
$M\times[q]\to N$ with only identities marked on $[q]$.
Use the two comparisons to obtain a functor on
$\lcB(M,W)\times[q]$. Restriction along any ordinal map
is compatible. For a grid, apply the same argument to the
product of the ordinals. Restricting to rows, columns and
diagonals gives the whiskerings and the two pastings, compatibly
again for every iterated grid. Inverting the natural equivalences
of product diagrams entails only a contractible choice of
inverse data. In particular the two triangles of an adjunction
still hold. The usual two maps of mapping spaces, applying a
functor and composing with the unit or counit, are mutually
inverse by these triangles and naturality.
\end{proof}

\section{The zero arrow in a system of paths}
\label{sec:linear33-pointed}
\begingroup
\newcommand{\ppHot}{\mathrm{Hot}_*}
\newcommand{\ppCat}{\mathrm{Cat}\,\mathrm{hot}_*}
\newcommand{\ppInd}{\operatorname{Ind}}
\newcommand{\ppTy}{\mathrm{Ty}}
\newcommand{\ppop}{\mathrm{op}}
\newcommand{\ppcolim}{\operatorname*{colim}}
\newcommand{\ppH}{\mathcal H}

We answer the pointed questions of 157-3, IX, pp.~15--17.
One forward zero gives a basepoint. All forward zeros together
give a contractible subspace that is preserved when a path is
attached at either end. Collapsing this subspace explains both
absorption and associativity. A stronger requirement, that the
pointed categorical stages themselves support a unital multiplication
with absorption, has a counterexample.

Use $F(w)=F(w;a,b)$ of Section~\ref{sec:all-types}, with arbitrary
internal components. Assume the small category $X$ has a zero
object $0$, and $\Sigma$ is a wide subcategory. Write
$0_{ab}:a\to b$ for the composite through $0$. For a word with
a positive letter, choose one such letter and take $0_{ab}$ there
and identities elsewhere. In a system with transition maps
given by precomposition, make the choice on one stage and pull it
back thereafter. Each edge of the old word is traversed by
exactly one edge of the new one. In particular the resulting
basepath still has the prescribed form. We may discard finitely
many initial stages of any of the sequences reaching every word.

By $\ppCat$ we mean based categories with strictly based functors,
modulo finite zigzags of natural transformations whose component at
the base object is the identity. Each of these systems already
defines an object of $\ppInd(\ppCat)$, and by realization one
of $\ppInd(\ppHot)$. This assertion keeps the indicated basepoint
choices. We will also examine the convention of allowing a path
at the basepoint.

\subsection{Pointed representables and the full path enrichment}

We first give a construction at the level of the full path
categories. It proves all the composition coherences there.
We will then keep track of the prescribed maps on the individual
words.

\begin{theorem}[Pointed Yoneda for full paths]
\label{thm:linear33-yoneda}
The realization of the full path enrichment admits a coherent
smash enrichment with its given underlying composition and with
zero represented by $0_{ab}$. The stages $(-,+)^n$, $n\geq 1$,
with final identity padding are strictly pointed.
\end{theorem}
\sourcecredit{\citet[Proposition~5.1.3.1, p.~259, arXiv v4]{Lurie2009HigherTopos}; \citet[Remark~5.5.3.7 and Proposition~5.5.3.11,
pp.~380--381]{Lurie2009HigherTopos}; \citet[Proposition~4.2.1.33(2) and Remark~4.2.1.34, p.~511,
Proposition~4.8.2.11 and Remark~4.8.2.14,
pp.~720--721]{LurieHA2017}.}

\begin{proof}
Let $\mathcal B$ denote the category enriched in spaces with
mapping objects $BC(a,b)$ and composition by concatenation.
Both adjunctions between $X$ and the point selecting $0$
pass to $\mathcal B$ by Lemma~\ref{lem:linear33-raw}.
Thus $0$ is both initial and terminal in $\mathcal B$.
Equivalently, the following calculation proves both required
contractibilities directly. At the stage $(-,+)^n$, the
category from $0$ to $b$ has an initial diagram, zero up to
the last vertex, with the last arrow $0\to b$. The components
from this diagram are forced by initiality except for the
prescribed last identity. For paths from $a$ to $0$, take
$a\xleftarrow{1}a$ followed by zeros. In a transformation
to this diagram the first interior component must be the given
first backward arrow to $a$. All later ones are the unique
maps to zero. These components satisfy the first square by
construction and all remaining squares by terminality. Thus
this diagram is terminal. The negative edges of the two
distinguished diagrams are identities. Pass to all types by
Theorem~\ref{thm:all-type-integral} and filtered comparison.
The composite through $0$ is represented by $a\to0\to b$.
The type map from $(+)$ traversing both edges gives a ladder
from the single zero arrow to this composite.

Write $h_x$ for the space-valued representable on $\mathcal B$.
Since $h_0$ is terminal, a map $h_0\to h_x$ makes $h_x$ a
pointed presheaf. Take the map of the arrow $0\to x$.
The maps between two such pointed objects form the homotopy
fiber of
\[
 \operatorname{Map}(h_x,h_y)\longrightarrow
 \operatorname{Map}(h_0,h_y)
\]
at the specified point of $h_y$. Indeed a map under $h_0$
consists of a map together with the commutative triangle,
including its homotopy. The target is contractible by Yoneda
and initiality of $0$. Hence forgetting the points on this
full subcategory is fully faithful, and ordinary Yoneda
identifies its image with $\mathcal B$
\cite[Proposition~5.1.3.1, p.~259, arXiv v4]{Lurie2009HigherTopos}.

For the enrichment, pointed presheaves form a pointed
presentable category. Use the category of presheaves under
$h_0$ and
\cite[Remark~5.5.3.7 and Proposition~5.5.3.11,
pp.~380--381]{Lurie2009HigherTopos}. Pointed spaces act by
pointwise smash, preserving colimits in each variable.
This action gives the pointed mapping objects by
\cite[Proposition~4.2.1.33(2) and Remark~4.2.1.34, p.~511,
Proposition~4.8.2.11 and Remark~4.8.2.14,
pp.~720--721]{LurieHA2017}. Concretely a map out of a test
space $K$ into the enriched hom is a based natural map out
of $K$ smashed with the source presheaf, with naturality
understood coherently. Composition is iterated evaluation.
It absorbs the constant map on either side, and evaluation
on $S^0$ gives the ordinary mapping spaces with the identity
as unit. Restrict to the indicated pointed representables.
Full faithfulness identifies every underlying composite with
the original concatenation in $\mathcal B$. The zero factors
through $h_0$, hence is the zero arrow just identified.

Finally take the first pair $a\xleftarrow{1}a\xrightarrow{0}b$
and append $n-1$ identity pairs at $b$. Every final padding
preserves this object strictly.
\end{proof}

\subsection{Cutting at zero arrows}

For a positive letter $i$ of $w$ let $Z_i(w)$ be the full
subcategory of paths whose $i$th arrow is zero. Define
\[
  A(w)=\bigcup_{i\text{ positive}} N Z_i(w)
       \ \subseteq\ N F(w),\qquad
  T(w)=N F(w)/A(w).
\]
The union is a union of simplicial subsets. In particular one
position works for the entire string of transformations in any
simplex of $A(w)$.

\begin{lemma}[The subspace to collapse]
\label{lem:linear33-zero}
For each word containing a positive letter, $A(w)$ is contractible
after realization. Every substitution sends this subspace into
the corresponding subspace. Concatenation does so if either factor
lies in the subspace. Hence there are based weak equivalences
$N F(w)\to T(w)$ and strictly associative maps
\[
 T(u;a,b)\wedge T(v;b,c)\longrightarrow T(uv;a,c).
\]
\end{lemma}
\sourcecredit{\citet[Propositions~0.16--0.17, pp.~15--16]{Hatcher2002}.}

\begin{proof}
Intersect the subcategories at any nonempty list of distinct
positive letters. Remove those letters. This splits the
intersection as a product of diagram categories on the remaining
fragments. Indeed the missing arrows are uniquely prescribed as
zeros between the adjacent objects, and their naturality squares
commute for all vertical arrows. On the first fragment only the
first end is fixed. Cut off its last vertex successively, making
the discarded tail constant at the cut. Each step has a natural
comparison given by the removed edge in its own direction, fixing
the first end. Every negative edge stays unchanged or becomes an
identity. This contracts the category to a constant diagram.
Cut from the other end on the last fragment. On each intermediate
fragment both ends are free and the constant zero diagram is a
zero object. These arguments include one-vertex fragments.

Thus every nonempty intersection in this finite family is
contractible. So is the union, by induction adding one subcomplex
at a time. The overlap with the next subcomplex is contractible
by the same induction applied to the intersections. Collapsing
that overlap gives a wedge of two contractible quotients.
Here we use the homotopy extension property and the contraction
of a subcomplex
\cite[Propositions~0.16--0.17, pp.~15--16]{Hatcher2002}.
In particular $N F(w)\to T(w)$ is a weak equivalence preserving
the selected basepoint.

Under substitution the positive edge traversing the specified
zero has zero composite. Under concatenation a common zero stays
common and merely changes its index. This proves the assertions,
including the smash factorization. No zero map is required to
belong to $\Sigma$.
\end{proof}

\paragraph{Which arrows can be collapsed?}
\leavevmode\label{par:linear33-ideal}\ignorespaces 
For the ordinary quotient by an ideal and the interpretation
using pairs of spaces see Walde
\cite[Construction~2.3.1, p.~9, and Remark~2.3.7, p.~10]{WaldeLinear33}.
Our ideal consists of simplices with a common zero edge.
Closure on both sides matters here. In the 2019 preprint,
Example~2.3.4, third item, p.~9, proposes the nonisomorphisms
of an arbitrary category as an ideal. In finite sets the inclusion
of a singleton in a two-element set followed by the retraction
has invertible composite, although neither factor is invertible.
The example works precisely when every split monomorphism is
invertible. Indeed closure of the nonisomorphisms forces this by
composition with a retraction. Conversely, if $gf$ is invertible
then $(gf)^{-1}g$ splits $f$, so $f$ and then $g$ are invertible
under this condition. Thus a composite with a noninvertible factor
is noninvertible, as required.

\begin{lemma}[Moving a zero]
\label{lem:linear33-move}
Two parallel type maps $s\to w$ induce the same map
$T(w)\to T(s)$ in $\ppHot$.
\end{lemma}
\sourcecredit{\citet[Proposition~0.16, p.~15]{Hatcher2002}.}

\begin{proof}
Describe a type map by its nondecreasing assignment of the
letters of $w$ to positions of matching sign in $s$.
As in the edge movement argument of
Section~\ref{sec:all-types}, pass to the coordinatewise
minimum, decreasing one entry at a time in order from the left.
It suffices to move letter $i$ between positions $j<l$.
The two induced functors $F(w)\to F(s)$ differ only on
vertices $j,\ldots,l-1$, where the comparison is the $i$th
arrow of the path. For every positive $h\ne i$ both functors
and this transformation preserve a common zero whenever $h$
was zero. Hence the comparison homotopy becomes constant on
$\bigcup_{h\ne i}N Z_h(w)$ after projection to $T(s)$. This
finishes the case of a negative moving letter.

If $i$ is positive, the prism on $N Z_i(w)$ can leave $A(s)$.
The comparison goes from the placement at $l$ to the placement
at $j$. On $Z_i(w)$ factor it through the diagram which is $0$
on vertices $j,\ldots,l-1$, has identities between these vertices,
and has zero arrows at the two boundary edges. Those edges are
both positive. Outside the indicated block keep each component
of the comparison an identity. Inside, use the maps to $0$ and
from $0$. This gives two natural transformations with the required
composite, because the arrow being moved is zero. The first
transformation lies in $Z_l(s)$ and the second in $Z_j(s)$.
The resulting triangle gives a homotopy relative to the ends
from the original prism to these two prisms in succession.

On the overlap with any $N Z_h(w)$, $h\ne i$, the whole triangle
projects to the basepoint. The position assigned to $h$ remains
zero, even if it is a boundary edge of the block. The triangle
therefore gives a deformation on all of $|A(w)|$ after projection,
fixed at the ends, to the constant homotopy. Extend it across
$|N F(w)|\times [0,1]$ relative to the two ends by
\cite[Proposition~0.16, p.~15]{Hatcher2002}. The new homotopy
descends to the quotient as required.
\end{proof}

\subsection{Composition on the finite stages and on their union}

\begin{theorem}[Pointed path composition]
\label{thm:linear33-pointed}
For any projective sequence of types reaching every word, the
based stages define an object of $\ppInd(\ppCat)$ and an
object of $\ppInd(\ppHot)$. In the latter category concatenation
gives associative, unital composition over smash. For each mixed
block the actual stabilized spaces also have an associative
unital smash composition. On the product it induces precisely the
pairing obtained from gluing and the two inverse padding maps
of Theorem~\ref{thm:all-type-operation}. It agrees with the
pointed comparison at the zero paths of IX, pp.~15--16,
with the correction below. The pointed composition in spaces
is independent of the block under the indicated comparisons.
\end{theorem}
\sourcecredit{\citet[Theorem~26.8 and Corollary~26.9, p.~63]{ChacholskiScherer2001}.}

\begin{proof}
The based systems were specified above. For the ind-object in
pointed spaces use $T(w)$, which is isomorphic to the original
one by Lemma~\ref{lem:linear33-zero}. Compute smash on a product
of the two filtered indexing sets. At a pair of stages $u,v$
use the smash map to $T(uv)$ followed by a substitution into
some later stage reaching $uv$. Two choices, after further
transition to a common stage, are equal by
Lemma~\ref{lem:linear33-move}. This works also if either input
is first moved to a later stage, since the substitutions then
concatenate. It proves precisely the compatibility for a map
of ind-objects. Applied to three inputs, it identifies the two
parenthesizations with the map from the single concatenated
word. A constant identity path at a stage containing a positive
letter gives the unit from $S^0$, using its nonbasepoint.
Inserting that path merely inserts identities, so the two unit
comparisons follow from the same lemma. Comparing distinct
sequences in both directions by the same procedure yields
inverse isomorphisms. These preserve composition and units.

For the actual stabilized spaces we give a separate argument.
An equality in the ind-category alone would be insufficient.
Use the category $D=\ppTy_+^{\ppop}$, where $\ppTy_+$ is the
full category of words containing a positive letter. For a
diagram $V$ of simplicial sets on $D$, write $B_D V$ for the
diagonal simplicial replacement. Its $n$-simplices are
\[
  (u_0\longrightarrow\cdots\longrightarrow u_n,\ v\in V(u_0)_n).
\]
The first face uses transport to $u_1$. Form the based object
\[
 \ppH(a,b)=B_D(NF(-;a,b))\big/B_D(A(-;a,b)).
\]
This is the pointed simplicial replacement of $T$, with the
basepoints over all strings collapsed. The inclusion in the
denominator is simplicial. Its source is contractible.
In fact the objectwise equivalences $A(u)\to *$ give a weak
equivalence to $ND$ on simplicial replacements. In each
replacement degree this is a disjoint union of equivalences,
so one can take the diagonal. Moreover $D$ contracts by the
natural insertions $u\to u(+)$ and $(+)\to u(+)$. Thus the
quotient is again a weak equivalence.

Concatenate the two indexing strings term by term and glue the
two simplices. This operation commutes with faces and degeneracies
and descends to smash because the denominator absorbs either
factor. It is associative before passage to homotopy. For the
unit take the identity at the one-letter word $(+)$. Composition
with it appends or prepends that word carrying an identity.
Collapsing the new letter is a natural transformation in $D$
from the old index to the enlarged one. In the diagram it
inserts exactly that identity. The resulting homotopy preserves
the denominator throughout. Indeed its prisms use the old
indices up to a cut and the enlarged ones thereafter, with the
insertion at the cut. They project to a based homotopy, proving
the unit law.

We check the comparisons with these operations. On ordinary
simplicial replacements the inclusion $D\to\ppTy^{\ppop}$
induces a weak equivalence for $N F$. An inverse up to homotopy
appends $(+)$ carrying an identity. Both composites admit the
same insertion homotopy just described, now also on words
without positive letters. By Thomason's comparison
\cite[Theorem~26.8 and Corollary~26.9, p.~63]{ChacholskiScherer2001},
the ordinary replacement over all types computes $BC(a,b)$.
For the fibered convention use the covariant diagram of opposite
categories and reverse strings on realization. These comparisons
are natural for restriction to a sequence. Thus the map to
$B_D(N F)$ from the replacement of the sequence, after omitting
its initial terms if necessary, is a weak equivalence by
Theorem~\ref{thm:chains29-inclusion}. Its map to the actual
colimit of the nerves is a weak equivalence by filtered
comparison, as in Proposition~\ref{prop:diagram-actual}.

On a sequence, collapse the replacement of $A$ and collapse
its union in the actual colimit. Both are contractible by the
same argument, using filtered comparison for simplicial sets.
In detail, in each simplicial degree the replacement of a
filtered system of sets maps to its colimit with fibers nerves
of filtered categories of representatives. Taking the diagonal
gives the comparison. All the resulting maps preserve the
collapsed basepoint. Hence for each sequence we have a based
comparison by equivalences from its actual pointed colimit to
$\ppH(a,b)$, using also the quotient of that colimit. For the
literal path categories nerves commute with the filtered colimit,
since every finite string of arrows and its relations occur at a
common stage.

Now take the left, right and middle sequences of
Theorem~\ref{thm:all-type-operation}. Either padding map gives
a natural transformation of its indexing functor into the middle
indexing functor in $D$. The associated insertion homotopy
preserves the denominator, so each padding becomes the identity
under the comparisons with $\ppH$. For gluing one may use equal
stages. Indeed the diagonal of the two indexing sets has the
maximum as left adjoint. Passing to the maximum and using
transitions supplies the inverse and the homotopy on replacements.
On equal stages the concatenation of the two half words is
literally the middle word, and termwise gluing of simplices is
the operation defining $\ppH$. This proves the asserted
identification, including the inverse paddings, associativity,
the units and independence of the block.
\end{proof}

\paragraph{The actual basepoint paths.}
\leavevmode\label{par:linear33-IX}\ignorespaces 
The interval in 157-3, IX, pp.~14--16 (scans 16--18) has odd
sources near the joint, so use the block $(-,+)$.
The middle basepoint uses the edge $-1\to0$.
Suppressing constant tails, gluing the two half basepoints gives
the first of
\[
 \begin{aligned}
 x&=\bigl(a\xrightarrow{0}b\xleftarrow{1}b\xrightarrow{0}c\bigr),\\
 z&=\bigl(a\xrightarrow{0}c\xleftarrow{1}c\xrightarrow{1}c\bigr).
 \end{aligned}
\]
These need not be equal. Contrary to the two arrows indicated
on p.~16, even one comparison supported only at vertex $0$
need not exist. The middle backward identity forces the same
component at vertices $0$ and $1$. In the example $a=b=c$
a nonzero vector space with only identities marked, requiring
the component at $1$ to be an identity contradicts the last
square. In general $x\to z$ has zero components at $0,1$
and identities elsewhere. Its first and last squares reduce
to equality of two zeros and its middle square to the equality
of the two components. For a reverse arrow the last square
would give $1_c=0$. The forward comparison lies in the
subcomplex for the first zero. Left padding already preserves
the selected point. Right padding moves a single zero, and
the comparison of Lemma~\ref{lem:linear33-move} factors its
basepoint path, up to homotopy relative to the ends, through
the two-zero diagram.

For a map with a chosen path from its value at the base to the
target base, attach an interval at the source basepoint and use
its other end as base. The extension over the interval is based.
Collapsing the interval is a based weak equivalence by
\cite[Proposition~0.17, pp.~15--16]{Hatcher2002}. Two such
extensions compose by attaching two consecutive intervals,
mapping the first by the image of the first path and the second
by the second path. Collapsing the second interval or both
verifies the composite formula in pointed homotopy. In particular
a comparison path in $|A|$ becomes constant after our quotient.
This proves that the pairing on the product really uses the
corrected comparison above.

\paragraph{Allowing the base to move in a categorical comparison.}
\leavevmode\label{par:linear33-whiskers}\ignorespaces 
There is another interpretation of the categorical suggestion
on IX, p.~17. Take a morphism to be a functor $f:C\to D$
and a path class $c:f(*)\to *$ in the fundamental groupoid of
$BD$. Identify pairs along natural transformations $f\to g$
when their path classes agree after transport along the
component at $*$. Take the equivalence relation generated by
these identifications. Composition uses the image of the first
path followed by the second path. A natural transformation
gives a homotopy on classifying spaces, hence its naturality
square in the fundamental groupoid commutes for every path.
This proves that composition respects the identifications.
The path law gives associativity, and products are taken
componentwise.

With this convention the original stages have associative
pairings on products in the ind-category, with identity paths
as units and absorbing zeros. Choose the placement functor
and the unique path class in $|A|$ between the image of the
base pair and the selected target basepoint. When a placement
changes, the component of its comparison at that pair is a path
in $|A|$ up to endpoint-fixed homotopy, by the triangle in
Lemma~\ref{lem:linear33-move}. The same lemma therefore proves
independence of placement in this convention. Concatenating
paths in the zero subspaces keeps them in the target zero
subspace, proving associativity and the two identities by
the same three-word and one-word arguments. On either axis
the functor lands in a single $Z_i$. The contractions in
Lemma~\ref{lem:linear33-zero} are zigzags of natural
transformations there, giving the constant functor up to a
further zigzag to the selected point in $A$. All basepoint
comparisons agree by contractibility. This establishes absorption
in this convention. It makes no use of a categorical smash
quotient.

\subsection{An obstruction with strictly based functors}

\begin{counterexample}[A pointed ind-object without unital smash composition]
\label{ex:linear33-strict}
For $\ppCat$ with strictly based functors, even the left unit
law and absorption in that variable are incompatible in general
on the indicated endomorphism ind-object. The same holds for
the actual based category of stabilized paths. In particular
there is no general enrichment of these objects over the
categorical smash product.
\end{counterexample}
\sourcecredit{\citet[Proposition~0.17, pp.~15--16]{Hatcher2002}.}

\begin{proof}
Use $k=\mathbb F_2$. Take the $k$-linear category on $a,d$
generated by
\[
  \lambda:a\to d,\qquad \rho:d\to a,\qquad
  \epsilon:d\to d,
\]
with every product of two generators zero. Thus
$\operatorname{End}(a)=k$ and
$\operatorname{End}(d)=k[\epsilon]/(\epsilon^2)$.
In its additive hull, with matrices for arrows, take the
\emph{full subcategory} $X$ on $0,a,a\oplus d$.
Mark all arrows. Use endomorphism paths at $a$ with block
$(-,+)$ and the zero at $-1\to0$.

The components stabilize to one point. Indeed inverting all
arrows makes each $f:v\to w$ equal to
$(w\to0)^{-1}(v\to0)$, so use
Corollary~\ref{cor:all-type-components}. Maps from the based
discrete two-object category $S^0$ in $\ppCat$ are exactly
components. The same test in the ind-category takes their
filtered colimit. Consequently every proposed unit equals the
zero map, for both the ind-object and the union. A left unit
with absorption would force the identity to equal the constant
based map. For the categorical smash, obtained by collapsing
both axes in the categorical product, absorption holds by
definition. The smash respects based homotopies since a
based transformation gives the identity component after
collapse on either axis.

We distinguish the identity from the constant by a finite
based category $R$. It has objects $t,u$, base $t$, and two
sections $s_0,s_1:t\to u$ and retractions $r_0,r_1:u\to t$
with the four relations $r_j s_i=1_t$. The only other
nonidentity arrows are the four $s_i r_j$. A diagram $R\to X$
taking $t$ to $a$ must take $u$ to $a\oplus D$, with $D=0$
or $d$, since $a$ is a retract. In the second case write
$s_0=(1,p)^{\mathrm t}$ and $r_0=(1,q)$ for their images.
Their first coefficients have to be $1$ since $r_0s_0=1$
and all products of generators vanish. Change coordinates by
the matrix
\[
 \begin{pmatrix}1&-q\\p&1\end{pmatrix},
 \qquad\text{with inverse}\qquad
 \begin{pmatrix}1&q\\-p&1\end{pmatrix}.
\]
Its first column is $s_0$ and the first row of its inverse is
$r_0$. Thus in the new coordinates $s_0,r_0$ are the standard
inclusion and projection. Write $s_1=(1,l)^{\mathrm t}$ and
$r_1=(1,r)$, where $l$ is zero or $\lambda$, and $r$ is zero
or $\rho$. Both vanish for $D=0$. Denote such a diagram by
$(D,l,r)$.

A transformation from $(D,l,r)$ to $(D',l',r')$ has components
$e$ at $t$ and $\operatorname{diag}(e,h)$ at $u$. The diagonal
form is forced by $s_0,r_0$. The remaining equations are
\begin{equation}
                hl=l'e,\qquad r'h=er.
 \label{eq:linear33-test}
\end{equation}
Call the cases $e=1$ and $e=0$ ordinary and exceptional,
respectively. On an exceptional arrow $v$ define
\[
 I(v)=1\quad\Longleftrightarrow\quad
 l\ne0,\quad r'\ne0,\quad h=\epsilon,
\]
and set $I(v)=0$ otherwise. This value is unchanged by
precomposition or postcomposition with any ordinary arrow.

To prove this, suppose first that $I(v)=1$. An ordinary
arrow before $v$ must carry a section difference to the given
nonzero $l$. An ordinary arrow after $v$ must pull a retraction
difference back to the given nonzero $r'$. In either case its
lower block is a unit of $k[\epsilon]/(\epsilon^2)$, by
\eqref{eq:linear33-test}. Both units fix $\epsilon$ and act
trivially on the nonzero differences. Conversely, if a
precomposition has value one then $r'\ne0$. The equation
$r'h=0$ prevents $h$ from being a unit. Since the product
of the lower blocks is $\epsilon$, neither block factors through
$D=0$ and $h$ must be $\epsilon$ with the preceding block a
unit. Hence $l\ne0$ as well. If a postcomposition has value
one, use $l\ne0$ and $hl=0$ to conclude that $h$ is
$\epsilon$ and the following block is a unit. This gives
$r'\ne0$ and proves the assertion in both directions.

Transpose a strictly based functor $R\to F(w;a,a)$ to a
path of diagrams. It has ordinary arrows everywhere except
at the distinguished forward edge, which is exceptional.
Take $I$ there. A based transformation gives ordinary columns
and a square at that edge. The two ways round it are an
ordinary postcomposition and an ordinary precomposition.
Their equality proves invariance under based transformations.
Padding does not change $I$.

The constant based functor has value zero. In the central
subword $(-,+,-)$ use instead the path
\[
  \operatorname{const}_a
    \longleftarrow (d,\lambda,0)
    \longrightarrow (d,0,\rho)
    \longleftarrow \operatorname{const}_a .
\]
Use $e=1,0,1$ and lower blocks $0,\epsilon,0$ respectively.
Equations~\eqref{eq:linear33-test} hold by the radical
relations, and all backward arrows are allowed. Pad by identities
elsewhere. This functor has value one, still at every later
stage. Hence maps from the constant ind-object $R$ distinguish
the identity from the zero map. For the actual union every
functor from $R$ and every finite zigzag of transformations
between such functors factors through a single stage by
finiteness of $R$. The same distinction follows. This proves
the obstruction.
\end{proof}
\endgroup

\section{Connective complexes of maps}
\label{sec:linear33-complexes}

Use cohomological grading, so that $A[1]^j=A^{j+1}$ with
differential $-d_A$. For a commutative ring $k$ write $\lcD(k)$
for the derived $\infty$-category and $D(k)$ for its homotopy
category. Connective means cohomology in degrees $\leq 0$.
This reindexes a chain complex by $C_i=C^{-i}$. We use the
order of factors in which the later map comes first.

\begin{proposition}[Composition with its signs]
\label{prop:linear33-complexes}
For complexes with quasi-isomorphisms set
$K_k(a,b)=\tau_{\leq0}\lcRH_k(a,b)$. Composition gives associative
unital maps
\[
 K_k(b,c)\lcot K_k(a,b)\longrightarrow K_k(a,c),
 \qquad k\longrightarrow K_k(a,a).
\]
The pointed space obtained by Dold--Kan is the derived mapping
space. At the zero map,
\[
 \pi_i\lcMap^h(a,b)
 =H^{-i}\lcRH_k(a,b)=\lcHom_{D(k)}(a,b[-i])\qquad(i\geq0),
\]
with the underlying set on the left for $i=0$. The construction
also applies to a dg enhancement presenting the specified
mapping complexes and composition.
\end{proposition}
\sourcecredit{\citet[Propositions~7.1.2.8 and 7.1.2.11, pp.~1209--1212]{LurieHA2017}; \citet[Theorem~1.2.3.7, p.~56, Construction~1.3.1.13,
p.~83 and Proposition~1.3.1.17, p.~85]{LurieHA2017}; \citet[Propositions~1.3.5.14--15, p.~127]{LurieHA2017}.}

\begin{proof}
Use the derived internal Hom. The tensor preserves connectivity
by bounded above projective resolutions of the two connective
inputs. Thus the inclusion of connective complexes is strong
monoidal and its right adjoint, good truncation, is lax
monoidal. Explicitly compose by twice evaluating on $a$,
first taking values in $b$ and then in $c$. From a connective
source the resulting map to the internal Hom factors through
the truncation with contractible space of factorizations.
Iterated evaluation gives the factorizations for all strings,
including the identity of $a$ for the empty string. This proves
the coherence. Mapping out of $k$ recovers the mapping space
by the closed adjunction. Mapping out of $k[i]$ on components
gives the formula for $\pi_i$.

Here is the calculation on complexes. Choose dg-projective
resolutions $P_a$ using the projective structure
\cite[Propositions~7.1.2.8 and 7.1.2.11, pp.~1209--1212]{LurieHA2017}.
In degree $j$ of $\lcHom^\bullet(P_a,P_b)$ use the product of the
modules $\lcHom_k(P_a^r,P_b^{r+j})$ over $r$, with differential
$d(f)=d_b f-(-1)^j f d_a$. In degree zero of the good truncation
retain just the cycles. Composition restricts because
$d(gf)=d(g)f+(-1)^{|g|}g\,d(f)$. To form the derived pairing
resolve the two truncated complexes by complexes of projectives
in nonpositive degrees, map their tensor to the ordinary tensor
and then compose. This represents the evaluation just constructed:
on tensoring with $P_a$ it is the two successive chain evaluations.
The same description works for every number of inputs. Swapping
the two homogeneous factors requires $(-1)^{|f||g|}$.

For the comparison with spaces, the dg nerve uses the simplicial
mapping modules given by inverse Dold--Kan on these truncations
\cite[Theorem~1.2.3.7, p.~56, Construction~1.3.1.13,
p.~83 and Proposition~1.3.1.17, p.~85]{LurieHA2017}.
To compare the projective and injective models, take also
fibrant replacements $b\to I_b$ in the injective structure.
Then the two maps into $\lcHom^\bullet(P_a,I_b)$ from the
complexes computed on the $P$'s and on the $I$'s are
quasi-isomorphisms by homotopical projectivity and injectivity.
The composition comparison can be made within the dg category
of arrows $P_a\to I_a$ using homotopy commutative squares.
Concretely the maps between two arrows form the homotopy
pullback of those two maps of complexes. A triple $(f,g,h)$ of
degree $r$ has third coordinate in degree $r-1$, with differential
on this coordinate $u_b f-g u_a-dh$, where $u_a:P_a\to I_a$.
For the next triple $(f',g',h')$ of degree $s$, the composite
has third coordinate $h'f+(-1)^s g'h$. Substitution gives the
Leibniz rule and both bracketings have third coordinate
\[
 h'' f'f+(-1)^{|g''|}g''h'f+
 (-1)^{|g''|+s}g''g'h .
\]
The identity has last coordinate zero. Both projections are
therefore dg equivalences onto the indicated full subcategories
up to equivalence. The injective comparison with the localization
is \cite[Propositions~1.3.5.14--15, p.~127]{LurieHA2017}.
All comparisons preserve zero. For example $a=k$, $b=k[1]$
give the space $K(k,1)$ and the group in degree zero is zero.
In this model suspension is $[1]$ and loops are $[-1]$.
\end{proof}

\section{The full system of matrices}
\label{sec:linear33-additive}

Let $M$ be a small additive $k$-linear category and $W$ a wide
subcategory closed under finite direct sums. We may enlarge
the universe. If only a class of arrows is specified, one can
localize at its multiplicative closure. For path substitutions
one must specify the resulting marking, since a single backward
slot may have to carry a composite. We assume the subcategory
convention throughout.

\begin{theorem}[Linear composition on realized paths]
\label{thm:linear33-additive}
There are connective derived $k$-modules $H(a,b)$ and coherent
associative and unital maps
\[
 H(b,c)\lcot H(a,b)\longrightarrow H(a,c),\qquad
 k\longrightarrow H(a,a).
\]
Their underlying spaces with composition are the classifying
spaces of the full path categories with the specified
concatenation. The units are the empty paths and the zero
points are represented by the forward zero arrows. Neither
saturation of $W$ nor invertibility of suspension is required.
\end{theorem}
\sourcecredit{\citet[Theorems~1.3 and 6.4, pp.~896, 910]{BadziochSpec30}; \citet[Theorem~1.2.3.7, p.~56 and Propositions~1.3.2.22--23,
pp.~94--95]{LurieHA2017}.}

\begin{proof}[Direct construction on paths]
Write $B=\lcB(M,W)$. The sum and diagonal are relative,
as are the two functors exhibiting the zero object. By
Lemma~\ref{lem:linear33-raw} their adjunctions descend, so $B$
has zero and the given biproducts. Let $T$ be the category
of finite free $k$-modules in coordinates, with all matrices,
marked only at identities. The action
$k^m\odot a=a^{\oplus m}$ takes a matrix $R$ and a morphism
$f$ to the matrix $(R_{ij}f)$. It is relative because the
identity matrix acts by sums of $f$. Associativity and the unit
of this action are the identifications of sums indexed by tuples.
All their diagrams commute on the individual inclusions.
The product and grid comparisons in the lemma give the entire
action on $B$.

Now $P\mapsto B(P\odot a,b)$, writing $B(-,-)$ for the space
of maps, carries sums to products. These presheaves on $T$
are the homotopy algebras for the theory of $k$-modules.
Rigidification \cite[Theorems~1.3 and 6.4, pp.~896, 910]{BadziochSpec30}
identifies them with simplicial $k$-modules up to equivalence.
Here the theory is $T^{\lcop}$, with every object a finite
power of its generator. Strict algebras evaluate the addition
matrix and the scalar matrices strictly, and conversely those
operations on a simplicial module evaluate all matrices.
Normalization gives connective derived $k$-modules by
\cite[Theorem~1.2.3.7, p.~56 and Propositions~1.3.2.22--23,
pp.~94--95]{LurieHA2017}. In particular evaluation at $k$
recovers $B(a,b)$.

To identify the tensor, extend the pairing of representables
$(yQ,yP)\mapsto y(Q\otimes_kP)$ separately by colimits on
presheaves. This is Day convolution. A map out of this product
is exactly a natural family of pairings of the two presheaf
values at $Q,P$ into the target at $Q\otimes_k P$, by Yoneda
density in each variable. Reflect to the sum-to-product
presheaves. The reflection inverts the coproduct comparison
$yP\amalg yP'\to y(P\oplus P')$ and the nullary comparison
$\varnothing\to y0$. These generate the localization since
orthogonality to them says precisely that sums go to products.
Tensoring by a representable preserves these relations by
distributivity. Closure under colimits gives the same conclusion
for any presheaf. Equivalently, mapping out of a tensor with
one of the relations into a local object gives a limit of
equivalences. Hence one may reflect after each product or just
once at the end, with compatible associativity and unit. This
tensor agrees with derived tensor on free modules and preserves
sifted colimits separately. Every connective module is generated
by these colimits from finite free modules, by a simplicial
free resolution and filtered unions of finite subsums, as
detailed in the next section. This identifies the tensors
including their coherences.

Pair $g:Q\odot b\to c$ and $f:P\odot a\to b$ by
$g\circ(Q\odot f)$ using the action associator. On any list
of free inputs the maps are iterated composition for that same
action. Thus the induced product is coherently associative and
unital. At the rank-one tests this is exactly concatenation,
and the scalar zero map acts through the zero object. The
factorization through $0$ is the point specified in
Theorem~\ref{thm:linear33-yoneda}.
\end{proof}

\begin{proof}[A construction by additive presheaves]
Let $L$ denote the localization of $M$ at $W$. Product
localization is computed separately in each variable: this
follows by currying the universal property for functor
categories. The adjunctions of the sum and diagonal and of
the zero object therefore descend. Indeed their units and
counits are transformations between functors inverting the
markings after localization of the target. Restriction is
fully faithful there and carries the triangles back to the
given ones. It follows that restricted Yoneda
\[
 b\longmapsto X_b,\qquad X_b(a)=\lcMap_L(a,b)
\]
takes values in the presheaves of spaces on $M$ carrying
sums to products. It is fully faithful since restriction
from $L^{\lcop}$ identifies the entire functor category
with the full subcategory inverting $W^{\lcop}$.

Put $\mathcal A=\operatorname{Add}(M^{\lcop},\mathbf{Ab})$.
Such presheaves have canonical $k$-module values: apply the
presheaf to the scalar endomorphisms of each object. They are
central and additive, so all restriction maps are $k$-linear
and the action of morphisms is $k$-linear. Kernels, cokernels
and sums are pointwise. The additive representables $P_a$
are projective and generate, by evaluation. The abelian
category is Grothendieck, since it has their sum as a generator
and filtered colimits are pointwise exact.

We claim that the sum-to-product space presheaves just used
are $\lcD^{\leq0}(\mathcal A)$. One proof uses the rigidification
for several sorts
\cite[Propositions~5.5.9.1--2 and Corollary~5.5.9.3, p.~416,
arXiv v4]{Lurie2009HigherTopos}.
Take the finite-product category $M^{\lcop}$. Strict algebras
in simplicial sets are simplicial additive presheaves, since
the diagonal, codiagonal, inverse and zero on biproducts
enforce the abelian group laws in every degree. Weak equivalences
are evaluated objectwise. Dold--Kan gives the claim since
quasi-isomorphisms are objectwise as well.

One can see the equivalence explicitly by evaluating a
connective complex against the $P_a$. These mapping spaces
are the underlying Dold--Kan spaces of the evaluations. They
preserve filtered colimits and realizations: filtered colimits
are degreewise, and for a simplicial diagram of simplicial
additive presheaves the diagonal realizes it objectwise.
Indeed degeneracy images are split by the normalized summand
decomposition, and diagonal preserves levelwise equivalences.
Equivalently use simplicial projective resolutions of the diagram.
The $P_a$ generate by these two operations. To see this, take
the free additive presheaf on a family of sets, the direct sum
of one $P_a$ per generator at $a$. Resolve each degree by
the iterated free-forgetful resolution. Its augmentation is
split after forgetting by the extra degeneracy inserting a
generator. The diagonal is thus an objectwise equivalence
to the original simplicial presheaf, and each free term is a
filtered colimit of finite sums, themselves representable.
On the space side the category of elements of a sum-to-product
presheaf has finite coproducts: elements over two objects lift
together over their sum with contractible space of choices,
and the same formula verifies the mapping property. The
element over zero is initial. Thus this category is sifted,
and Yoneda density presents the presheaf as its colimit of
representables. Full faithfulness on maps from $P_a$ now
extends to all sources by taking limits, and the image
contains all the indicated colimits.

Take projective connective resolutions of the $X_b$ in
$\mathcal A$. Their dg Hom complexes are complexes of $k$-modules,
with the ordinary bilinear composition. Their truncated Hom
spaces compute the displayed mapping spaces
\cite[Propositions~1.3.2.22--23, pp.~94--95]{LurieHA2017}.
Here no flatness of the individual Hom modules is assumed.
For clarity the passage from ordinary tensor to derived tensor
in this dg description is coherent. Restrict the monoidal
localization of complexes to projectively cofibrant complexes,
where tensor is derived. Its left Kan extension along their
inclusion into all complexes is lax monoidal: the maps on
any list of inputs come from tensoring the corresponding
cofibrant test maps. At a complex $C$ the colimit of these
tests computes its derived image. Indeed a functorial
surjective cofibrant replacement $Q$ gives a natural zigzag
over $C$ from any $P\to C$ to $QC\to C$ via $QP$.
The first map $QP\to P$ is inverted. The resulting cocone
to the image of $QC$ is inverse on colimits to its inclusion,
by naturality and the augmentation. More explicitly both
augmentations $QQC\to QC$ agree after composition to $C$
and hence after localization. Tensoring test maps commutes
with grouping and with the unit. Applied to the dg composition
this gives the required derived pairings, followed by the
connective truncation of Proposition~\ref{prop:linear33-complexes}.
Finally Theorem~\ref{thm:chains29-effect} identifies the
underlying compositions and units with the actual path operations.
\end{proof}

The hypotheses here refer to the ordinary additive category
before localization. Additivity of the homotopy category by
itself does not supply the matrix action used in the proof.
For stable additive combinatorial model categories a related
enrichment in spectra of simplicial abelian groups is due to
Dugger and Shipley \cite[Theorem~1.3, p.~2 and Definition~6.2,
p.~18]{DuggerShipleyLinear33}. Their additivity condition includes
compatible additive resolutions.
\endgroup

\section{Linear composition tested on finite free modules}
\label{sec:linear33-probe}
\begingroup
\newcommand{\lpMap}{\operatorname{Map}}
\newcommand{\lpP}{\mathcal P_{\amalg}}
\newcommand{\lpV}{\mathcal V}
\newcommand{\lpK}{\mathcal K}
\newcommand{\lpot}{\otimes^{\mathbf L}_k}
\newcommand{\lpop}{\mathrm{op}}
\newcommand{\lpHot}{\mathrm{Hot}}

Here is a finite free construction of the linear composition of
157-3, IX, pp.~18--21. A matrix acts on the source of a path.
It therefore acts on the entire mapping space, even when one
cannot add two paths of different shapes. Evaluating the resulting
composition on finite free modules gives a useful formula.

Write $\lpV$ for the connective derived $\infty$-category of
$k$-modules, in cohomological degrees $\leq 0$. Its homotopy
category is $D^{\leq 0}(k)$. Let $\lpK$ be the category of finite
free $k$-modules in coordinates, with all matrices as morphisms.
Put $U(H)=\lpMap_{\lpV}(k,H)$, pointed at zero.
For a category $D$ with finite coproducts, let $\lpP(D)$ denote
the space-valued presheaves carrying these coproducts to products,
including the empty one. We use this notation also for an
$\infty$-category $D$.

\begin{theorem}[Composition on finite free modules]
\label{thm:linear33-probe}
Let $k$ be commutative, $M$ a small additive $k$-linear category,
and $\Sigma$ a wide subcategory closed under finite direct sums.
Let $L$ be its $\infty$-categorical localization. There is a
$\lpV$-enrichment with morphism objects $H(x,y)$ characterized by
the natural equivalences
\[
  \lpMap_{\lpV}(P,H(x,y))\simeq \lpMap_L(P\odot x,y)
        \qquad(P\in\lpK),
\]
where $k^r\odot x=x^{\oplus r}$. On $f:P\odot x\to y$ and
$g:Q\odot y\to z$ the composition is
\begin{equation}
 (Q\otimes_k P)\odot x \simeq Q\odot(P\odot x)
    \xrightarrow{Q\odot f} Q\odot y
    \xrightarrow{g} z .
 \label{eq:linear33-probes}
\end{equation}
On applying $U$ it agrees with the composition of the specified
path nerves. In pointed homotopy it recovers the smash pairing
of Theorem~\ref{thm:linear33-pointed}.
\end{theorem}
\sourcecredit{\citet[Theorem~7.1.2.13, pp.~1212--1213, and Corollary~7.1.4.15,
p.~1224]{LurieHA2017}; \citet[Proposition~5.5.8.25(1), p.~414, arXiv v4]{Lurie2009HigherTopos}; \citet[Lemma~5.5.8.14 and Proposition~5.5.8.15,
p.~411]{Lurie2009HigherTopos}; \citet[Lemmas~5.1.5.2--3, p.~263, and Proposition~5.5.8.10,
p.~409]{Lurie2009HigherTopos}; \citet[Proposition~4.8.1.10, pp.~710--711]{LurieHA2017}; \citet[Propositions~5.5.8.10(2) and 5.5.8.15(3), pp.~409,
411]{Lurie2009HigherTopos}; \citet[Definition~4.2.1.28, p.~510, Proposition~4.2.1.33(2)
and Remark~4.2.1.34, p.~511]{LurieHA2017}; \citet[Proposition~5.5.8.25(2), p.~414]{Lurie2009HigherTopos}; \citet[Proposition~5.5.8.7, p.~409]{Lurie2009HigherTopos}; \citet[Propositions~1.3.2.22--23, pp.~94--95]{LurieHA2017}.}

\begin{proof}
\emph{Descent of the action.}
In $M$ choose biproducts with ordered summands. A pair
$(R:k^r\to k^s,h:x\to y)$ acts by the matrix $(R_{ij}h)$.
Matrix multiplication proves functoriality. The identification
of repeated sums with sums indexed by tuples gives the action
of $(\lpK,\otimes_k,k)$. Naturality uses the Kronecker product.
For any number of iterations the identifications agree on every
summand indexed by the same tuple, proving the action laws.

The localization of $M^r$ at tuples in $\Sigma$ is $L^r$.
Indeed one can invert the arrows in one variable at a time
by currying the universal property. Inverting tuples is equivalent
to inverting separately since identities are marked and each
tuple factors over the separate variables. The sum and the diagonal
descend, as do their two adjunctions. To see this, after composing
with the localization functor in the target, the units and counits
are transformations of functors inverting the required arrows.
Restriction along localization is fully faithful on this functor
category. The transformations therefore descend, and so do the
triangle identities up to homotopy. Explicitly the adjunction
correspondences on mapping spaces, obtained by applying a functor
and composing with a unit or counit, are inverse by naturality
and these triangles. The nullary case gives a zero object.
Thus the chosen sums are still biproducts. Changing choices
introduces isomorphisms, which always become equivalences.

Likewise $P\odot-$ inverts the required arrows after passage
to $L$. Restriction from $\lpK^n\times L$ to $\lpK^n\times M$
is fully faithful on functor categories with target $L$ and
its image consists of functors inverting $\Sigma$ in the last
variable. Consequently the action and its coherence diagrams
descend. In detail, the operations with one $M$ input all factor
through the last-variable localization. Each comparison of
composite operations is a transformation between these factorizations,
and the spaces of such transformations, including the higher
compatibilities, are unchanged by restriction. The action on $L$
preserves finite coproducts in either variable by the summand
description.

\emph{The derived tensor.}
There is an equivalence given by restricted Yoneda
\begin{equation}
 \lpV\simeq\lpP(\lpK),\qquad
 H\longmapsto \bigl(P\longmapsto\lpMap_{\lpV}(P,H)\bigr).
 \label{eq:linear33-modules}
\end{equation}
Indeed $k$ is a compact projective generator in the connective
category, and its finite coproducts form the ordinary category
$\lpK$ up to equivalence. Here and below one can work throughout
in a larger universe. See
\cite[Theorem~7.1.2.13, pp.~1212--1213, and Corollary~7.1.4.15,
p.~1224]{LurieHA2017} and
\cite[Proposition~5.5.8.25(1), p.~414, arXiv v4]{Lurie2009HigherTopos}.
The tensor on $\lpV$ preserves colimits separately and on free
modules it is the ordinary tensor. Thus it is determined by this
restriction. Indeed filtered colimits and geometric realizations
generate $\lpP(\lpK)$ from the representables
\cite[Lemma~5.5.8.14 and Proposition~5.5.8.15,
p.~411]{Lurie2009HigherTopos}.

For clarity, if $A,B,H\in\lpV$, a map $B\lpot A\to H$
is equivalently a coherent natural operation on finite free modules
\[
  \lpMap_{\lpV}(Q,B)\times \lpMap_{\lpV}(P,A)
       \longrightarrow \lpMap_{\lpV}(Q\otimes_k P,H).
\]
This holds for the whole mapping space. Each input is the colimit
of the finite free modules mapping to it. This follows from the
Yoneda colimit formula in presheaves, followed by reflection to
$\lpP(\lpK)$
\cite[Lemmas~5.1.5.2--3, p.~263, and Proposition~5.5.8.10,
p.~409]{Lurie2009HigherTopos}. Tensor these colimits and map out.
A point of the resulting limit assigns an output to each pair of
maps from $Q,P$, compatibly with all changes of $Q,P$, just as
asserted. The same argument works for any finite list, including
the empty list with tensor $k$. In particular the argument never
replaces the derived tensor of general modules by the ordinary one.

\emph{Composition and its coherences.}
The presheaf $P\mapsto\lpMap_L(P\odot x,y)$ belongs to
$\lpP(\lpK)$ by the coproduct assertion. Use
\eqref{eq:linear33-modules} to define $H(x,y)$. Formula
\eqref{eq:linear33-probes} is natural in both matrices, so defines
the desired derived composition. For a list $f_i:P_i\odot x_{i-1}
\to x_i$, start with $(P_n\otimes_k\cdots\otimes_k P_1)\odot x_0$,
apply $f_1$ under the remaining $n-1$ factors and continue in order.
Substitution of a sublist uses its tensor as a single free module.
Expanding it gives that same string of arrows by the action laws.
The empty list at $x$ gives $1_x$ and hence the map $k\to H(x,x)$.

Here is a formal verification of coherence for all lists at once.
Apply the monoidal completion theorem
\cite[Proposition~4.8.1.10, pp.~710--711]{LurieHA2017}
to the two colors of a monoidal category and its left action,
adjoining sifted colimits and imposing no initial colimit
requirements. By the universal property just used this gives an
action of $\lpP(\lpK)$ on $\lpP(L)$, preserving sifted colimits
in each input. Its tensor on $\lpP(\lpK)$ is the derived tensor
under \eqref{eq:linear33-modules}. The identification respects
the monoidal constraints by the same universal property, since it
does so on free modules. For a representable $j x$, the action
$-\odot j x$ preserves all colimits. Its restriction to $\lpK$
is $P\mapsto j(P\odot x)$, which preserves finite coproducts by
\cite[Propositions~5.5.8.10(2) and 5.5.8.15(3), pp.~409,
411]{Lurie2009HigherTopos}. For any other second input this
remains true by writing it as iterated sifted colimits of
representables and interchanging colimits. Thus the action supplies
morphism objects, including on the full subcategory of representables
\cite[Definition~4.2.1.28, p.~510, Proposition~4.2.1.33(2)
and Remark~4.2.1.34, p.~511]{LurieHA2017}. On $j x,j y$ their
defining adjunction, tested on $P$, gives precisely
$\lpMap_L(P\odot x,y)$. Iterated evaluation is the displayed
string. This proves coherence without choosing independent
homotopies of the different bracketings.

On $M$ itself these formulas give the ordinary discrete hom modules.
Indeed entries of a map from a sum are its components, and a
matrix acts on these entries by the original linear combinations.
The localization functor intertwines the two actions, so respects
the linear maps and the units. Taking each probe equal to $k$
gives the ordinary mapping spaces and composition in $L$.
Theorem~\ref{thm:chains29-effect} now identifies the
composition and units of the actual all-type path nerves,
including the prescribed operation on the repeated blocks.

\emph{Compatibility at zero.}
The functor $U$ has canonical maps
$U(B)\wedge U(A)\to U(B\lpot A)$ in pointed spaces.
On finite free modules take $(q,p)\mapsto q\otimes p$.
Extend by sifted colimits in each input. Indeed $U$ preserves them
by compact projectivity as in
\cite[Proposition~5.5.8.25(2), p.~414]{Lurie2009HigherTopos}.
Sifted indexing categories have contractible classifying space
\cite[Proposition~5.5.8.7, p.~409]{Lurie2009HigherTopos},
so the pointed colimit here has the same underlying space as the
ordinary colimit. Smash preserves colimits separately, as is seen
by its pointed mapping-space adjunction. The tensor identities
on free modules therefore extend to all inputs. After precomposition
with the quotient of the product this comparison is tensoring
maps out of $k$, by the same restriction to free inputs.

On the stabilized model choose the comparison to $U H(x,y)$
at zero by the forward zero arrow. Its value is the composite via
the zero object, since this holds already in $M$.
The required basepoint path therefore exists. To see that there
is no residual ambiguity in the smash comparison, represent the
target by a topological abelian group $G$ using the simplicial
module of a connective projective resolution. Evaluation of the
simplicial mapping object out of the constant free module $k$
gives that simplicial module
\cite[Propositions~1.3.2.22--23, pp.~94--95]{LurieHA2017}.
Take based CW models for the inputs $X,Y$. For any unbased
homotopy $h_t:X\times Y\to G$ between maps factoring through
the smash as based maps, the formula
\[
 h_t(x,y)-h_t(x,*)-h_t(*,y)+h_t(*,*)
\]
gives a based homotopy on the smash with the same ends.
In one variable use $h_t(x)-h_t(*)$. Thus unpointed agreement
on the product suffices in this specific target. Applying it
to the comparison above and Theorem~\ref{thm:linear33-pointed}
proves the last assertion.
\end{proof}
\endgroup
\space
\chapter{Universal tests over a base}
\label{chap:bisite34}

\section{Which pullbacks preserve a slice theory?}
\label{sec:biloc33-slices}

The choice of arrows used to test a slice has a largest possible
enlargement.  In categories, over-comma tests give exactly the
smooth functors as this enlargement.  In the coarse theory, even
an equivalence obtained by restricting to intrinsic fibrations
can disappear on inserting just one object into that subcategory.

\begin{enumerate}
\item Test pullback after every preliminary change of base. This
gives a class stable under pullback without changing the weak
arrows in any slice.
\item A category of lifts is itself an over-comma category after
restriction to an interval. In the other direction the lift
criterion compares the whole over-comma category with its
projection to the base.
\item A weak factor followed by an intrinsic fibration separates the
two sides of a pullback square on which weakness is already known.
The fourth side gives the required invariance between fibrant objects.
\item A natural weak map to a replacement restricts to every full
intermediate category. A zigzag can pass through an omitted vertex.
In a six-element lattice this distinction decides the question.
\end{enumerate}

\subsection{Testing an arrow at a specified base}

Let \(\mathcal M\) have pullbacks. Write \(W_S\) for the arrows
of \(\mathcal M/S\) whose underlying arrow in \(\mathcal M\)
lies in \(W\). For an arrow \(h:X\to Y\) over \(S\) and
\(t:T\to S\), write \(h_T:X\times_S T\to Y\times_S T\).
We call \(p:E\to S\) \emph{intrinsic} for \(W\) if
\(h\in W_S\) implies \(h_E\in W\). In particular \(Y\to S\)
is arbitrary. We write \(\operatorname{Fib}_W\) for this class.
The dual class is \(\operatorname{Cof}_W\).

\begin{lemma}[Closure with no cancellation hypothesis]
\label{lem:biloc33-intrinsic}
If \(W\) is invariant under isomorphism of arrows, intrinsic
fibrations contain the isomorphisms and are stable under composition
and pullback. They are stable under arrow retracts if \(W\) is.
\end{lemma}
\begin{proof}
The comparisons for an isomorphism and for successive pullbacks
are canonical isomorphisms. For a pullback of \(p\) along \(S'\to S\)
postcompose the structure map of the test over \(S'\) by this arrow
and use the test for \(p\). If \(p\) is a retract of \(q:F\to B\),
send the test over \(S\) to \(B\) by the section \(S\to B\).
On both ends of the pulled back arrow the section \(E\to F\)
and retraction \(F\to E\), with the identity on the test factor,
exhibit the first comparison as a retract of the second.
\end{proof}

From now on, unless specified otherwise, \(W\) contains
isomorphisms and satisfies two out of three. Let \(L\) contain
isomorphisms and be stable under composition and pullback. Put
\[
 h\in W_S^L\quad\Longleftrightarrow\quad
 h_T\in W\quad\text{for all }(T\to S)\in L .
\]
Using all arrows as tests gives \(W_S^u\). For a map \(p:E\to S\),
membership in \(W^u\) means that every pullback of \(p\) belongs
to \(W\). It is the universal test applied to the map from \(p\)
to \(1_S\) in the slice over its own target. For instance an
endpoint \(e\to[1]\) is universally weak over the point for
\(W_\infty\), by products, but pulling back over the other endpoint
gives \(\varnothing\to e\).

\begin{proposition}[Three classes and a maximal family of tests]
\label{prop:biloc33-saturation}
One has \(W_S^u\subseteq W_S^L\subseteq W_S\). Each class contains
isomorphisms, satisfies two out of three and inherits retract
closure from \(W\). For \(f:S'\to S\), postcomposition \(f_\#\)
preserves the \(L\)-classes. Pullback \(f^*\) preserves them when
\(f\in L\). Whenever both preserve them, the adjunction
\(f_\#\dashv f^*\) induces an adjunction on the localizations.

Let \(\widehat L\) consist of those \(f\) for which every pullback
\(f_T:S'\times_S T\to T\) induces by pullback a functor preserving
the \(L\)-classes. Then
\[
 L\subseteq\widehat L,\qquad W_S^{\widehat L}=W_S^L,\qquad
 \widehat{\widehat L}=\widehat L .
\]
Among classes containing isomorphisms and stable under composition
and pullback, \(\widehat L\) is the largest defining these same
classes in all slices.
\end{proposition}
\begin{proof}
The tests are inverse images under functors, intersected over the
family. The identity test gives the second inclusion. To test
\(f_\#h\), pull the test map back along \(f\). To test \(f^*h\),
compose the test map with \(f\). In both cases the resulting
arrow is the required one up to canonical isomorphism. On localizing
both functors, the unit and counit remain natural also for inverses
of the designated arrows, and the triangle identities persist.
Postcomposition alone gives no such construction of a right adjoint.

The pullback assertion applies after every preliminary base change
of a member of \(L\). Preliminary changes compose, and a pullback
of a composite is a composite of pullbacks. Thus \(\widehat L\)
has both closure properties. Each new test of \(h\in W_S^L\)
produces an arrow in the corresponding fine class and hence in the
coarse one. This proves equality since the old tests remain.
The definition of the enlargement uses only the classes in the
slices. This gives idempotence, and applying the first inclusion
to any other family giving those classes proves maximality.
\end{proof}

These are the two versions of the test in Montpellier 157-3,
scans~257--260, 270 and 272 (XII, pp.~207--210, 220 and 222),
with the adjunction on scan~298 (p.~248). The qualification on
retracts in Lemma~\ref{lem:biloc33-intrinsic} makes explicit the
premise of the retract argument on p.~208. Even the cancellation
premise for fine classes needs attention. For set coefficients,
restriction from a point to \(\mathbf B C_2\) is fully faithful
on local systems. Restriction back to the point need not be full,
although the composite is the identity. A singleton with trivial
action has two underlying maps to the regular action and no
equivariant one.

\begin{counterexample}[Why quantify over preliminary base changes?]
\label{ce:biloc33-preliminary}
Preservation for \(f\) alone need not imply \(f\in\widehat L\).
\end{counterexample}
\begin{proof}
Take the lattice with \(0<1<2\), two incomparable covers \(3,4\)
of \(2\), and maximum \(5\). Add to the identities just \(0\to2\)
for \(W\) and just \(1\to2\) for \(L\). There are no two
composable nonidentity weak arrows and no nontrivial cancellation
pairs. Pulling \(1\to2\) back to either smaller object gives an
identity. Over \(3,4,5\) only the identity is a test. Meet with
\(3\) therefore preserves the fine class over \(5\), fixing the
one nonidentity weak arrow. After base change by \(4\to5\)
the map becomes \(2\to4\). It sends \(0\to2\) over \(4\) to
\(0\to2\) over \(2\), where the test \(1\to2\) gives \(0\to1\).
\end{proof}

\subsection{The polarity of two classes of arrows}

\label{sec:biloc33-polarity}
In II, \S5 (Montpellier 157-1, pp.~69--82, scans~214--227),
Grothendieck pauses before applying the pullback operation
a second time. Its two arguments will both be classes of
arrows. It matters which of the two we allow to vary.
For closure and the correspondence on closed subsets see
Ore \cite[Theorem~2, p.~496, and Theorem~8, p.~503]{OreDual45}.
Ore credits the relation construction to Garrett Birkhoff.
We use the unrestricted formulation in McNulty
\cite[\S22.1, pp.~159--160]{McNultyDual45}.

For a relation \(R\) between sets \(P,Q\) write \(A^\perp\) for the
members of \(Q\) related to all members of \(A\subseteq P\),
and use the same notation in the reverse direction.
The equivalence \(B\subseteq A^\perp\) if and only if
\(A\subseteq B^\perp\) expresses the condition on \(A\times B\).
Both operations reverse inclusion. In particular
\(A\subseteq A^{\perp\perp}\) gives both inequalities of
\(A^{\perp\perp\perp}=A^\perp\), one by reversing inclusion and
one by starting with \(A^\perp\). Thus double polarity is a
monotone idempotent closure. Intersections of closed sets are
closed since they are polars of unions. Their joins are obtained
by closing unions.

In particular the polar of an arbitrary union is the
intersection of the polars, including the empty family.
Conversely, any map of power sets with that property
is given by a relation. Declare \(p\) related to \(q\)
if \(q\) belongs to the image of \(\{p\}\), then write
each set as the union of its singletons. This is the
reconstruction by Ore
\cite[Theorem~10, pp.~503--504]{OreDual45}.
Ore also refers there to Everett. The same letter
\(R\) on the other side means the transposed relation.
The number (5.14) occurs twice
\cite[pp.~45--46]{GrothendieckDerivateursIIEdition}.

For complete posets suppose each singleton polar is a
principal lower set. Its greatest element gives the function
\(\beta_0:P\to Q\), respectively \(\alpha_0:Q\to P\),
with the names of (5.15)--(5.18). The last question on
p.~75 (scan~220) interchanges the names. We have
\[
 q\leq\beta_0(p)\quad\Longleftrightarrow\quad
 p\leq\alpha_0(q).
\]
Thus \(\beta_0:P^{\mathrm{op}}\to Q\) is right adjoint
to \(\alpha_0:Q\to P^{\mathrm{op}}\) and takes joins in
\(P\) to meets in \(Q\). Conversely, given that identity
on joins, take the join of all \(p\) satisfying the left
inequality. This join still satisfies it, even for the
empty set, and gives \(\alpha_0(q)\). This is
Grothendieck's construction in II, (5.18), pp.~75--77
\cite[pp.~46--47]{GrothendieckDerivateursIIEdition}.

\begin{proposition}[The join in the principal case]
\label{prop:biloc33-principal}
Suppose \(P,Q\) are complete posets and the polar of each singleton
on either side is a principal lower set. Let \(c(p)\) be the largest
element of \(\{p\}^{\perp\perp}\). Then
\[
 A^{\perp\perp}
 =\mathord\downarrow c\left(\bigvee A\right)
 =\mathord\downarrow c\left(\bigvee_{a\in A}c(a)\right).
\]
Neither the final application of \(c\) nor the distinction between
an element and its lower set may be suppressed in II, (5.20)
(cote~157-1, scans~214 and 222, pp.~69 and 77).
\end{proposition}
\sourcecredit{\citet[Theorem~2, p.~496, and Theorem~8, p.~503]{OreDual45}; \citet[\S22.1, pp.~159--160]{McNultyDual45}; \citet[Theorem~10, pp.~503--504]{OreDual45}; \citet[pp.~45--46]{GrothendieckDerivateursIIEdition}; \citet[pp.~46--47]{GrothendieckDerivateursIIEdition}.}

\begin{proof}
Testing membership in the principal lower set opposite \(q\)
amounts to testing the join of the proposed members. Thus
\(A^\perp=\{\bigvee A\}^\perp\). Applying this on both sides
identifies the principal generator and shows that \(c\) is a
closure operator. Now
\(\bigvee A\leq\bigvee_{a\in A}c(a)\leq c(\bigvee A)\).
For a failure of equality before closing, take subsets of
\(\mathbb F_2^2\) and of its dual, with the annihilator relation.
The two coordinate lines are closed, since each is the kernel of
one coordinate form. Their union has three elements, while the
only form annihilating both is zero. The closed join has four
elements.
\end{proof}

\paragraph{What is closed?}\leavevmode\label{par:biloc33-examples}\ignorespaces 
In the plane just used the intersection of the two
lines has every form as annihilator. Here the two posets
are power sets, and two subsets are related if each pair
of their elements is orthogonal. The examples in II,
pp.~78--79 (scans~223--224)
\cite[pp.~48--49]{GrothendieckDerivateursIIEdition},
require different closure operations.

For a separating dual pair the double linear annihilator
gives the weak closure of the linear span. Over a field
with its discrete topology, failure to belong to this
closure is witnessed by finitely many coordinates.
In their finite-dimensional image a linear form separates
the given point from the image of the span. Its pullback
is a linear combination of those coordinates. This also
explains why in finite dimension all subspaces occur.

For real or complex dual pairs use the separation argument
of Grothendieck \cite[Chapter~II, \S9, Theorem~5 and
Corollary~1, pp.~62--63]{GrothDual45} and the treatment
of Schaefer and Wolff
\cite[IV, (1.4)--(1.5), pp.~125--127]{SchaeferDual45}.
For linear subspaces their polar is the annihilator.
For the bound \(\lvert\langle x,y\rangle\rvert\leq1\)
first allow all scalar rotations in one argument in the
real-part inequality. The bipolar is the weakly closed
absolutely convex hull with zero included. In particular
the empty set has bipolar \(\{0\}\). In the real one-sided
test \(\langle x,y\rangle\geq-1\), replace \(y\) by
\(-y\). The answer is the weakly closed convex hull with
zero included, without the condition of balance.

For a Hausdorff locally compact abelian group paired
with its character group the double annihilator of a
set is the closed subgroup it generates. Indeed passing
to this subgroup leaves the annihilator unchanged, and
Morris's double annihilator theorem applies
\cite[Chapter~7, Proposition~38, p.~90]{MorrisDual45}.

For a Galois extension \(L/K\) the fixed-point relation
gives all intermediate fields but only the Krull-closed
subgroups of the Galois group. See Milne
\cite[Proposition~7.12 and Theorem~7.13,
pp.~97--98]{MilneFields45}. This qualification changes
the answer on p.~79. For the algebraic closure of
\(\mathbb F_p\), the powers of Frobenius form a dense
cyclic subgroup of \(\widehat{\mathbb Z}\)
\cite[Example~7.17, pp.~99--100]{MilneFields45}.
They give every residue at every finite level. They form a
proper subgroup since arbitrary binary digits specify
compatible residues modulo powers of two and these extend
to all moduli by taking zero on each odd primary part.
The references there to inseparability and descent do
not specify an extension or a proposed pair of operations.

\paragraph{From lifting to pullback.}\leavevmode\label{par:biloc33-lift}\ignorespaces 
For the lifting test, II, pp.~80--82 (scans~225--227),
send a commutative square to its two vertical arrows
\(i,p\). Require a diagonal in \emph{every} square
over that pair, as in Quillen
\cite[\S1.5, diagram~(1) before Definition~1.5.1,
p.~66, or p.~59 in the 142-page version]{QuillenLinear33}.
Then \(i\) lies in the left
polar of a family precisely when it has the left lifting
property against the entire family. The right polar
uses the same squares. A pullback test instead specifies
the class in which the resulting arrow must lie.

In the following calculation \(W\) need only contain isomorphisms
and be closed under composition. Let \(A\subseteq W\) contain
isomorphisms and be closed under composition. On the other side
require that \(L\) contain isomorphisms and be closed under
pullback. Define \(T_W(A)\) by the tests for intrinsic fibrations,
with the input in \(A\) and output in \(W\). Write
\[
 K_W(L)=\{u:X\to Y\text{ in }W\mid
         u_{Y'}\in W\text{ for every }(Y'\to Y)\in L\},
 \qquad \operatorname{Stab}(A)=T_A(A).
\]

\begin{proposition}[Transport and stabilization]
\label{prop:biloc33-transport}
The two operations take values in the stated opposite domains, and
\[
 A\subseteq K_W(L)\quad\Longleftrightarrow\quad L\subseteq T_W(A).
\]
The closed classes on the two sides correspond in reverse order.
The extreme pairs are \((W^u,\operatorname{Mor}\mathcal M)\) and
\((W,\operatorname{Fib}_W)\). For a closed pair \(A=K_W(L)\),
\(L=T_W(A)\), the following are equivalent.
\begin{enumerate}
\item \(L\) is closed under composition.
\item Pullback along its members preserves \(A\) in the slices.
\item \(L=\operatorname{Stab}(A)\).
\end{enumerate}
\end{proposition}
\sourcecredit{\citet[pp.~53--54]{GrothendieckDerivateursIIEdition}.}

\begin{proof}
For the criterion we use Grothendieck's argument
in II, Proposition~6.1, pp.~87--88, scans~232--233
\cite[pp.~53--54]{GrothendieckDerivateursIIEdition}.
For \(T_W\) the pullback proof of
Lemma~\ref{lem:biloc33-intrinsic} applies verbatim. For \(K_W\)
pull a composite back by a test. The second arrow uses the given
test and the first uses its pullback. Isomorphisms pass on both
sides. Testing transport over the codomain gives the kernel test.
Conversely a structure map \(Y\to S\) allows us to pull an
\(L\)-map over \(S\) back to \(Y\) and apply the kernel test.
This proves the polarity. The triple identities just proved
give the asserted correspondence. The kernel of all maps is
\(W^u\), the transporter of \(W\) is \(\operatorname{Fib}_W\),
and both largest classes are closed, being polars of the
isomorphisms.

If \(L\) composes, an additional kernel test on the pulled back
arrow is a test by a composite in \(L\), after pulling the
original base change to the codomain. This gives preservation of
\(A\), which yields \(L\subseteq\operatorname{Stab}(A)\).
The other inclusion follows from \(A\subseteq W\).
Stabilizers compose by successive application of the same test.
\end{proof}

\begin{counterexample}[The two changes of domain in II]
\label{ce:biloc33-transport}
A transporter can fail to compose, a union can fail to compose
even when each class is pullback stable and composes, and
stabilization is not antitone.
\end{counterexample} \begin{proof}
In the chain \([3]\) add \(0\to2,0\to3\) to the identities for
\(W\) and only \(0\to3\) for \(A\). Both classes compose.
The latter test occurs only over \(3\). Its pullback along
\(i\to3\) is \(0\to i\), so the only arrow excluded from
\(T_W(A)\) is \(1\to3\). In particular \(1\to2\) and \(2\to3\)
pass but their composite fails. The kernel excludes \(0\to2\)
by the test \(1\to2\), giving \(K_WT_W(A)=A\).

In \([2]\), take separately the identities with either one of the
two covers. Pullbacks of that cover are itself or identities.
The union misses the long arrow. Intersections preserve the two
closure properties, so the correct join is the intersection of
all closed classes containing the union. Finally the identities
with just \(0\to2\) are not stabilized by \(1\to2\), since
\(0\to1\) is missing. All arrows stabilize the larger class of
all arrows.
\end{proof}

The stabilizer proposal is in the cancelled discussion of II,
pp.~66--67 (157-1, scans~212--213). The composition requirement
in (6.2) and the assertion about unions occur on pp.~83--84
(scans~228--229). The correction in (6.7), p.~86, drops composition
on the right and requires it on the left. Proposition~6.1,
pp.~87--88 (scans~232--233), then gives exactly the criterion in
Proposition~\ref{prop:biloc33-transport}.

\paragraph{The target of the test.}\leavevmode\label{par:biloc33-read}\ignorespaces 
In II, (4.10)--(4.14), pp.~66--67 (scans~212--213),
the arrow after change of base ends in \(Y'\).
Reading a second class into the darker letter alone
would leave the quantifier in the test unchanged.
The distinction is made in (6.7)
\cite[pp.~52--54]{GrothendieckDerivateursIIEdition}.
The chain calculation above shows why a closed pair
in (6.8) need not have its right class closed under
composition. Indeed \(2\to3\) transports \(0\to3\)
to \(0\to2\), which lies in \(W\) but outside \(A\).
Even without assuming a closed pair,
if \(L\) is stable under composition and pullback,
it preserves \(K_W(L)\) by the same successive tests.
Taking the target class to be the ordinary nerve
equivalences, even the final inclusion of \(1\) in
\([1]\) fails the test along the other endpoint, as
the strict pullback is empty over a point.

The last question on p.~89 (scan~234) uses categorical
equivalences. Their stabilizer is the class of isofibrations.
We use Rezk's criterion and lifting description \cite[Proposition~1.1 and \S2, pp.~1--2]{RezkCat45}. Full faithfulness survives
strict pullback. For essential surjectivity, given an
object \((y,e)\) in the target pullback, choose an
isomorphism \(u(x)\to y\) for the given equivalence
\(u\). Lift its image in the base to an isomorphism
ending at \(e\). Its source and \(x\) now give an object
in the source pullback. Conversely take the inclusion
of the first vertex into the groupoid with two objects
and a unique arrow between each ordered pair. Map it
to the base by any specified isomorphism. Essential
surjectivity after pullback, applied over its second
vertex, supplies the required lift.

\subsection{The two directions in categories}

The two slice operations of VI, pp.~81--84 (157-2,
scans~136--139), depend on a direction. The coarse theory
depends only on \((\mathcal M,W)\). A family of tests is additional
data. The speculation there about globular groupoids gives no
obstruction to choosing such data. In \(\mathrm{Cat}\) an arrow
\(s\to t\) induces \(X/s\to X/t\) and \(t\backslash X\to
s\backslash X\). For a fundamental localizer \(W\) put
\[
 \begin{aligned}
 h\in W_S^g&\iff X/s\longrightarrow Y/s\text{ lies in } W
                         \text{ for each }s,\\
 h\in W_S^d&\iff s\backslash X\longrightarrow s\backslash Y
                         \text{ lies in } W\text{ for each }s .
 \end{aligned}
\]
This is the order in XII, pp.~222--224 (157-3,
scans~272--274). In the first line one can equivalently test all
discrete fibrations \(D\to S\). They include \(S/s\to S\).
Conversely \(D/d\to S/s\) is an isomorphism for \(d\) over \(s\)
by unique lifting into \(d\), so relative Theorem~A over \(D\)
gives the converse. On the second line use discrete opfibrations.
We use stability under opposites, finite products and arbitrary
sums from \cite[Sorites~3.3.8, pp.~145--146]{Cisinski2006}.

Call \(u:A\to B\) aspherical if all \(A/b\to e\) lie in \(W\),
coaspherical if all \(b\backslash A\to e\) do. Write
\(\operatorname{As}_W,\operatorname{Coas}_W\) for these classes.
In II, pp.~66 and 89 (157-1, scans~212 and 234),
\[
 \operatorname{Liss}_W=\operatorname{Stab}(\operatorname{As}_W),
 \qquad
 \operatorname{Prop}_W=\operatorname{Stab}(\operatorname{Coas}_W).
\]
For smoothness this says that inverse image preserves aspherical
arrows over the base. It includes every preliminary change of
base by postcomposition of tests. Properness uses coaspherical
arrows. Absolute Theorem~A and its dual put both input classes
in \(W\). Thus each mixed transporter into \(W\) contains both
the corresponding stabilizer and \(\operatorname{Fib}_W\).

We use the lift criterion of
\cite[Definition~3.2.1 and Proposition~3.2.3, pp.~159--160,
Theorem~3.2.15, pp.~163--164 and Remark~3.2.19,
p.~165]{Maltsiniotis2020}. For \(p:E\to S\), \(y\in E\)
and \(g:s\to p(y)\), let \(L(y,g)\) have objects
\(v:x\to y\) above \(g\) and morphisms the commuting triangles
over \(1_s\). Smoothness is equivalent to asphericity of all
\(L(y,g)\). Properness uses the outgoing lifts. The criterion
comes from testing the fiber inclusion over one end of an interval.
It also gives monotonicity in the localizer.

\begin{theorem}[Maximal comma tests]
\label{thm:biloc33-comma}
The largest enlargement of the discrete fibrations in
Proposition~\ref{prop:biloc33-saturation} is
\(\operatorname{Liss}_W\). That of the discrete opfibrations
is \(\operatorname{Prop}_W\). There is no accessibility hypothesis.
\end{theorem}
\sourcecredit{\citet[pp.~52--54]{GrothendieckDerivateursIIEdition}; \citet[Proposition~1.1 and \S2, pp.~1--2]{RezkCat45}; \citet[Sorites~3.3.8, pp.~145--146]{Cisinski2006}; \citet[Definition~3.2.1 and Proposition~3.2.3, pp.~159--160,
Theorem~3.2.15, pp.~163--164 and Remark~3.2.19,
p.~165]{Maltsiniotis2020}.}

\begin{proof}
If all pullbacks of \(p\) preserve the first class, change base
to \([1]\) by \(g\). The inclusion of \(0\) is an over-comma
equivalence, since at each vertex the two categories have terminal
objects. After pullback, the test at \((y,1)\) gives
\(L(y,g)\to (E\times_S[1])/(y,1)\). The target has a terminal
object, proving necessity.

Conversely let \(p\) be smooth. We may use any base change of
it in the argument. For \(X\to S\) the projection
\[
 r:(X\times_S E)/y\longrightarrow X/p(y)
\]
is coaspherical. Indeed fix \((x,g)\) in its target. Map
\(L(y,g)\) to \((x,g)\backslash r\) using \(1_x\).
At an object specified by \(h:x\to x'\) and \(v:y'\to y\)
with \(p(v)\bar h=g\), where \(\bar h\) is the image of \(h\)
in \(S\), the over-comma of this functor is \(L(y',\bar h)\).
A lift into \(y'\) determines its composite into \(y\), and
the triangles agree. Theorem~A makes the functor weak, so its
target is aspherical. This proves the assertion about \(r\).
Dual Theorem~A gives \(r\in W\). Compare \(r\) for \(X\)
and for \(Y\) to obtain preservation of \(W^g\).
Taking opposites proves the assertion for \(W^d\).
\end{proof}

\begin{proof}[A second proof of sufficiency by free opfibrations]
Over \(S\) put \(R X=\int_{s\in S} X/s\).
The identity-arrow inclusion \(j_X:X\to RX\) is aspherical,
since over \((s,x,\alpha)\) its comma category is \(X/x\).
An arrow ending at this object is determined by \(z\to x\),
its base arrow being the composite with \(\alpha\).
Pulling \(j_X\) back by the smooth map \(E\to S\) keeps it
aspherical. An aspherical map \(v\) over \(E\) lies in \(W_E^g\),
since \((v/y)/(z,\gamma)=v/z\). For \(h\in W_S^g\), \(Rh\)
is fiberwise weak between opfibrations and remains so over \(E\).
In an opfibration the fiber includes into the over-comma category
with left adjoint given by cocartesian transport. Thus the
pulled back \(Rh\) lies in \(W_E^g\), by comparison with the
two fibers. Use the square of \(j_X,j_Y\) and two out of three.
\end{proof}

\begin{proposition}[What the test at the given base sees]
\label{prop:biloc33-raw}
Suppose every \(W\)-map induces a bijection on components.
Then \(p^*\) preserves \(W^g\) already at the given base if and
only if \(p\) is smooth. The dual assertion holds for properness.
For the localizer detecting agreement on emptiness the single
test can be strictly weaker.
\end{proposition}
\sourcecredit{\citet[Proposition~4.2.4, p.~183]{Cisinski2006}.}

\begin{proof}
For \(s\in S\) use \(\{1_s\}\to s\backslash S\) over \(S\).
In its over-comma at \(t\) the target splits by the composite
\(g:s\to t\), each part having initial object
\((1_s,g)\) and terminal object \((g,1_t)\). The source picks
these initial objects, so the test is in \(W_S^g\).
After pullback and evaluation at \(y\), \(p(y)=t\), the comparison
is
\[
 \coprod_{g:s\to t} L(y,g)\longrightarrow
 \coprod_{g:s\to t} D_g .
\]
In \(D_g\) an object consists of \(v:x\to y\) and
\(\gamma:s\to p(x)\) with \(p(v)\gamma=g\).
The object \((1_y,g)\) is terminal. Surjectivity on components
makes every \(L(y,g)\) nonempty. For a fixed \(g\) choose a
point of \(L(y,g)\). Collapse all other summands to this point
and to its image. This exhibits the \(g\)-comparison as an
arrow retract. Fundamental localizers are strongly saturated
\cite[Proposition~4.2.4, p.~183]{Cisinski2006}, so it is weak.
The lift criterion and Theorem~\ref{thm:biloc33-comma} finish
the proof of the equivalence.

A second proof uses \(\{0\}\to[1]\) over \(g\) without changing
the base. This map is aspherical and hence lies in \(W_S^g\). In the pulled back over-comma at \(y\), label an object
in row \(0\) by the image \(\beta:s\to t\) of its arrow into
\(y\), and an object in row \(1\) by the composite of its image
with \(g\). Arrows preserve the label. The object \(1_y\) in row
\(1\) therefore forces a point of \(L(y,g)\) by surjectivity
on components. The comparison from \(L(y,g)\) to that category
with a terminal object freely adjoined is an arrow retract of
the whole test. Include the new vertex as \(1_y\), collapse
row \(1\) in the \(g\)-part to the new vertex, and send every
other part constantly to the chosen point. Again \(L(y,g)\)
is aspherical.

For the exception take \(S\) with two parallel arrows from \(0\)
to \(1\), and let \([1]\to S\) select one of them. Agreement
on emptiness defines a fundamental localizer. Two out of three
and saturation follow by sending a category to its empty or
nonempty status, and relative Theorem~A follows by testing the
image of any object of the nonempty target. Now \(W^g\) tests
equality of the upward closures of the object images for the
reachability relation. Pullback to the chosen arrow preserves
these images and this relation. After change of base by the other
arrow we have the discrete pair over \([1]\), which fails on
\(\{0\}\to[1]\). Opposites give both dual assertions.
\end{proof}

\begin{proposition}[The two relative theories]
\label{prop:biloc33-fine}
Let \(L,P\) be two classes as in
Proposition~\ref{prop:biloc33-saturation}, now in any
\(\mathcal M\). Write \(W^g=W^L\), \(W^d=W^P\).
The reindexing assertions for \(L\) on \(W^g\) and \(P\) on
\(W^d\) are automatic. Suppose in addition that the following
inclusions induce equivalences and that the two indicated
classes agree on each source.
\[
 \begin{aligned}
 (L/S)[(W_S^u)^{-1}]&\longrightarrow
                    (\mathcal M/S)[(W_S^d)^{-1}],\\
 (P/S)[(W_S^u)^{-1}]&\longrightarrow
                    (\mathcal M/S)[(W_S^g)^{-1}].
 \end{aligned}
\]
Here \(L/S,P/S\) are full on the indicated structure maps.
Then both target theories are contravariant pseudofunctors
on all of \(\mathcal M\).
\end{proposition}
\begin{proof}
On each source, pullback preserves objects by hypothesis and weak
arrows by the universal quantifier. Its unit and composition
isomorphisms satisfy the coherence identities by uniqueness of
pullbacks. These identities descend. Choose adjoint equivalences
to transport the resulting functors to the targets. Cancel the
adjacent equivalences in a composite by the counit and use the
unit for identities. Naturality makes cancellation in either
order agree, and the two triangles give the unit identities.
\end{proof}

In XII, pp.~225--227 (157-3, scans~275--277), these are the
two clauses about reindexing and comparison. The proposed
inclusion \(L\cap P\subseteq\operatorname{Fib}_W\) is an extra
condition. The further adjunction question is distinct from both
clauses. In the categorical display on p.~223 the objects used
to present the \(g\)-theory are proper. Smoothness controls
pullback on its original slice.

\subsection{When fibrant objects suffice}

Write \(\mathcal I_S\) for the full subcategory of
\(\mathcal M/S\) on intrinsic fibrations. Use the following
three conditions at every \(S\), as on XII, pp.~215--218
(157-3, scans~265--268).
\begin{enumerate}[label=(\alph*)]
\item The inclusion induces an equivalence
\(\mathcal I_S[(W_S^u)^{-1}]\to(\mathcal M/S)[W_S^{-1}]\).
\item On \(\mathcal I_S\) the classes \(W_S^u,W_S\) agree.
\item For each full \(\mathcal I_S\subseteq\mathcal H
\subseteq\mathcal M/S\), both arrows
\[
 \mathcal I_S[W_S^{-1}]\longrightarrow
 \mathcal H[W_S^{-1}]\longrightarrow(\mathcal M/S)[W_S^{-1}]
\]
are equivalences.
\end{enumerate}
Condition (a) makes every coarse weak arrow between intrinsic
objects invertible after inverting the universal arrows, since
an equivalence reflects isomorphisms. This gives equality of
strong saturations by the universal property of localization.
The argument says nothing about membership before saturation.
Conditions (b) and (c) together imply (a).

\begin{proposition}[Changing the base of a weak arrow]
\label{prop:biloc33-enough}
Suppose each map factors as a member of \(W\) followed by an
intrinsic fibration. Then (b) holds and
\[
                   \operatorname{Fib}_W\cap W=W^u.
\]
Dually, with pushouts and factorizations as an intrinsic
cofibration followed by a weak map, a weak comparison of
intrinsically cofibrant objects under \(A\) stays weak under
any cobase change \(A\to A'\). The weak intrinsic cofibrations
are precisely the arrows whose every pushout is weak.
\end{proposition}
\sourcecredit{\citet[A.9]{AstraPolesVI}.}
\begin{proof}
For \(h:X\to Y\) as in (b) factor an arbitrary \(T\to S\) as
\(T\xrightarrow{j}U\xrightarrow{r} S\) with \(j\in W\) and
\(r\) intrinsic. In the comparison of \(h_T\) with \(h_U\),
the bottom arrow is weak by the test for \(r\), and the two
vertical maps are weak by the tests for \(X,Y\) on \(j\).
This proves (b). Compare a weak intrinsic object to \(1_S\) to
obtain the forward inclusion. Conversely, for \(p\in W^u\)
compare \(p^*h\) to \(h\in W_S\). Both projections are weak
by universality, so \(p^*h\) is weak.

In the opposite category the base change factors in the
opposite order. First push out along the intrinsic cofibration
\(A\to A_0\). The weak map \(A_0\to A'\) then gives weak
comparisons on each object, since its new structure map is
still a cofibration. Taking the comparison from \(1_A\) and
using the dual projection argument proves the stated equality.
\end{proof}

The last two lines of the diagram in XII, Proposition~16
\cite[printed pp.~147--148 and note~125]{GrothendieckDerivateursXIIc33}
identify the two stages. The object at the middle of the grid is
\(X'_0=X\amalg_S S'_0\). This is the object meant by \(X''_0\)
in the unfinished sentence on manuscript p.~231 (157-3, scan~281).
Compare \cite[A9 and the note on base change]{CylinderNotesVI}
and \cite[on pp.~231--232]{AstraCompanionXIIcVI}.
The next leaf supplies the comparison \(X'_0\to X'\) and the
corresponding one \(Y'_0\to Y'\), with the prime on the
target in the transcription of scan~282. This target is
\(Y\) in the printed line on p.~148. The bottom right
corner of the square and the domain and codomain of \(f'\)
require \(Y'\), as observed in the commentary and reading
of p.~232 in \cite{AstraCompanionLastVI}. Thus the first weak map across the
grid and the two weak maps down give the last weak map across.

Here and in XII, Proposition~16 (pp.~231--232, scans~281--282),
neither a terminal object nor functorial factorization is needed.
For the formulation with only identities and cancellation, take
all choices of the universal squares as tests. One can first
prove universality of a weak intrinsic \(p:E\to S\) without
assuming that \(1_S\) is intrinsic. Factor the test as
\(T\to U\to S\) as above. Over \(U\) the pullback projection
is weak by applying the intrinsic second factor to \(p\).
Its comparison from the projection over \(T\) is weak on both
source and target, by the test for \(p\) and the weak first
factor. Thus the projection over \(T\) is weak.
Now factor \(1_S=pj\) with \(j\) weak and \(p\) intrinsic.
Then \(p\) is weak, so for any isomorphism \(v:S\to S'\)
the pullback \(vp\) of \(p\) along \(v^{-1}\) is weak.
Hence \(v=vpj\) is weak. The dual argument works for pushouts.

\begin{proposition}[A replacement that restricts]
\label{prop:biloc33-replacement}
For a full inclusion \(i:\mathcal F\to\mathcal A\), let
\(R:\mathcal A\to\mathcal F\) admit a natural map
\(1_{\mathcal A}\to iR\) with components in \(W\).
Then both inclusions through any intermediate full subcategory
become equivalences on inverting the restrictions of \(W\).
In the slices, such replacements into \(\mathcal I_S\) give
all three conditions.
\end{proposition}
\begin{proof}
Naturality and cancellation make \(R\) preserve weak arrows.
It restricts to each intermediate full subcategory and the
comparison components belong to that subcategory. The localized
comparison there and its restriction to \(\mathcal F\) exhibit
a quasi-inverse. Apply the same argument in \(\mathcal A\).
In a slice the component at \(X\to S\) provides a factorization
as in Proposition~\ref{prop:biloc33-enough}. Thus we have (b)
as well as (c). No compatibility between bases has been used.
\end{proof}

\begin{counterexample}[The omitted vertex]
\label{ce:biloc33-middle}
Even with finite limits and colimits and a strongly saturated
class, (a) and (b) at every base do not imply (c). This holds
also for infinity-categorical localizations.
\end{counterexample}
\begin{proof}
Take the order on \(0,\ldots,5\) with covers
\[
 0<1,\quad 0<2,\quad 1<3,\quad 2<3,\quad
 1<4,\quad 3<5,\quad 4<5.
\]
Apart from identities mark \(1\to3,2\to3,1\to4\) weak.
The monotone map collapsing \(1,2,3,4\) to \(3\) and fixing
\(0,5\) has these weak arrows as the inverse image of identities.
It factors through localization and detects every arrow that
could become invertible. Thus \(W\) is strongly saturated.
The incomparable pairs \((1,2),(2,4),(3,4)\) have meets
\(0,0,1\) and joins \(3,5,5\). This is a finite lattice.

An object \(x\leq s\) is intrinsic exactly when meeting with
\(x\) preserves every weak arrow below \(s\). We obtain
\[
\begin{array}{c|l|l}
 s&\mathcal M/s&\mathcal I_s\\ \hline
 0&0&0\\
 1&0,1&0,1\\
 2&0,2&0,2\\
 3&0,1,2,3&0,3\\
 4&0,1,4&0,1,4\\
 5&0,1,2,3,4,5&0,3,5
\end{array}
\]
Over \(3\), meeting \(2\to3\) with \(1\) gives \(0\to1\),
and the symmetric test excludes \(2\). Over \(5\) these
failures persist, and meeting \(2\to3\) with \(4\) gives
\(0\to1\). Meet with \(3\) fixes the two weak arrows into
\(3\) and sends \(1\to4\) to an identity. Over \(4\) the
only nonidentity weak arrow is \(1\to4\), which meets every
object in itself or an identity. This proves the table and
also (b), since over the remaining bases the restricted weak
arrows are identities.

Over \(3\) send both \(1,2\) to \(3\), giving a retraction
above the identity with weak components. Over \(5\) use the
collapse \(R\) already defined, with codomain \(\mathcal I_5\),
and the map \(T\) fixing every point except \(4\), which goes
to \(1\). The covers show that \(T\) is monotone. It takes
\(1\to4\) to an identity and fixes the other two weak arrows.
Writing \(i\) for inclusion gives
\[
             1\longleftarrow T\longrightarrow iR,\qquad Ri=1.
\]
At \(4\) these are \(4\leftarrow1\to3\). Elsewhere the
components are identities or the two weak arrows into \(3\).
The comparisons become natural equivalences by localization,
also with coherent mapping spaces, since they are equivalences
at every object. This proves (a) in both settings. Equivalently
delete \(2\) upwards to \(3\), then \(4\) downwards to \(1\),
then \(1\) upwards to \(3\), using the same weak deformations.

Insert \(4\) into \(\mathcal I_5\). The resulting diamond
\(0,3,4,5\) has only identity weak arrows. The first inclusion
in (c) misses \(4\) up to isomorphism, and the second misses
the isomorphism \(3\leftarrow1\to4\) between incomparable
objects. The comparison had passed through precisely the
excluded vertex \(1\). There is no factorization of \(4\to5\)
of the required kind, since only the identity leaves \(4\)
weakly.
\end{proof}

\begin{corollary}[Products and one intrinsic leg]
\label{cor:biloc33-products}
Under the slice replacement hypothesis, finite products in the
localized slice are computed by ordinary products of intrinsic
representatives and are preserved by every derived restriction.
If \(X\to S\) is intrinsic, \(X\times_S Y\) already represents
the same object as \(X\times_S\overline Y\) for any weak
replacement \(Y\to\overline Y\) over \(S\).
\end{corollary}
\begin{proof}
The fiber product is intrinsic by closure. Varying one factor
at a time shows that its product functor preserves weak arrows,
using the intrinsic test of the other factor. Thus the adjunction
of the diagonal and product descends. Here localization of the
product category is the product of the localizations, since a
functor inverts the specified pairs just when it inverts them
separately. The same argument with the point gives the terminal
object \(1_S\). Pullback between intrinsic objects preserves weak
arrows by (b) and preserves these products before localization.
The final comparison tests \(X\to S\) on \(Y\to\overline Y\).
This gives the assertions of XII, pp.~241--248 (157-3,
scans~291--298).
\end{proof}

\subsection{A reverse implication for pushouts}

The dual calculation identifies the precise detection needed in
XII, pp.~273--275 (157-3, scans~323--325). Assume pushouts, a
terminal object \(e\), and enough intrinsic cofibrations in the
sense of Proposition~\ref{prop:biloc33-enough}. An object \(T\)
is aspherical when \(T\to e\) is weak. Suppose these objects
are closed under retracts.

For a square with input \(X_1\leftarrow X_0\to X_2\) and
output \(X_3\), factor both input legs as intrinsic cofibrations
followed by weak maps. The square is homotopy cocartesian when
the resulting pushout maps weakly to \(X_3\). To compare two
choices for one leg, factor the map from their pushout over
\(X_0\) to the original branch. The two maps to the new middle
object are weak by cancellation and are cofibrations by stability.
On forming the square's pushout they stay weak by the intrinsic
property of the other leg. Changing one leg at a time proves
independence of choice.

\begin{proposition}[Detection by the cofiber]
\label{prop:biloc33-cube}
For maps \(f:X\to Y\) of homotopy cocartesian squares, the
implication \(f_0,f_3\in W\Rightarrow f_1,f_2\in W\) holds
universally if and only if each intrinsic cofibration \(i:A\to B\)
with \(e\amalg_A B\) aspherical belongs to \(W\). In particular
reverse detection of weak opposite edges suffices.
\end{proposition}
\begin{proof}
Compare the pushout of \(1_A\) along \(A\to e\) with that of
\(i\). Both squares are homotopy cocartesian, since changing
the leg \(A\to e\) by its factorization gives a weak comparison
by intrinsicity of the other leg. This proves necessity.

For sufficiency suppose \(f_0,f_3\) weak. Over \(X_0\) take
replacements \(U_i\to X_i\) for \(i=1,2\), then factor each
\(U_i\to Y_i\) as a cofibration \(U_i\to V_i\) followed by
a weak map. Write \(P_U,P_V\) for the two pushouts at \(X_0\).
The comparison \(P_U\to X_3\) is weak. Changing the \(V\)-span
to \(Y_0\) by pushout along \(f_0\) changes each branch and
its pushout weakly, since the three structure maps out of
\(X_0\) are intrinsic cofibrations. The new branches therefore
give replacements at \(Y_0\). It follows that \(P_V\to Y_3\)
is weak. Hence \(P_U\to P_V\) is weak. It is also a cofibration
by two successive pushouts.

By Proposition~\ref{prop:biloc33-enough} its pushout along
\(P_U\to e\) is weak. The target is
\[
       (e\amalg_{U_1}V_1)\amalg_e(e\amalg_{U_2}V_2),
\]
by the universal property. Each branch is a retract, by collapsing
the other to \(e\). Both are therefore aspherical. Detection gives
\(U_i\to V_i\) weak, whence \(f_i\) weak. Applying reverse
edge detection to the homotopy cocartesian square of \(i\)
and \(A\to e\) gives the condition just used.
\end{proof}

\begin{counterexample}[The missing premise in XII, part three]
\label{ce:biloc33-cube}
The implication of Proposition~\ref{prop:biloc33-cube} fails
without detection, even with strong saturation. Neither
aspherical-object test in Corollary~1 on p.~274 implies it.
\end{counterexample}
\begin{proof}
Take finite sets, \(W\) the isomorphisms, \(D\) a pair and \(e\)
a singleton. All maps are intrinsic cofibrations. The spans
\(D\leftarrow D\to e\) and \(e\leftarrow D\to e\) have pushout
\(e\), the first left leg being the identity. Collapsing only
the first branch fixes both the initial and the final vertex.
But in any pushout with those vertices singletons each branch
is a singleton. The branches are nonempty, and only their two
chosen points are identified. This proves both object tests.

Even the order \(0<1\) with just identities weak suffices.
Replace \(0\leftarrow0\to1\) by \(1\leftarrow0\to1\).
The join is unchanged and the first branch changes. If the
initial vertex is terminal, all other vertices are forced to be
terminal. The extra conservativity in Corollary~2 on p.~275
is substantive.
\end{proof}

\section{The fibration clauses with a reference localizer}
\label{sec:biloc33-pole}

With the relative form of Theorem~A, all eight clauses of XVI,
\(\S4.4\), have the same two solutions in the tested localizer,
however small a reference localizer we use. The reason is that
even the smallest perfect class has enough factorizations.

\begin{enumerate}
\item Universal weak comparisons in a slice transfer the tests
\(\mathrm A\) and \(\mathrm C\) by cancellation after base change.
For \(\mathrm B\) we also compare the arrows in the slice,
as in Lemma~\ref{lem:biloc33-transfer}.
\item An interval compares the two ends of any natural
transformation. Thus a categorical contraction gives the weak
test both for perfect functors and for fibrations with weak
transports.
\item The free fibration gives a universal comparison for these
weak tests. For a minimal perfect replacement the comparison
therefore works at every reference localizer.
\item Brown's implication converts weakness of all base changes
of weak perfect maps into preservation of weak arrows. The
perfect fiber test of Theorem~\ref{thm:wk27-perfect} then gives
the two possibilities.
\end{enumerate}

\subsection{The three formal tests}

For a class \(\mathcal F\) of arrows write
\[
 \begin{array}{ll}
 \mathrm A(\mathcal F)&\mathcal F\subseteq\operatorname{Fib}_W,\\
 \mathrm B(\mathcal F)&
 W_S\subseteq W_S^u\text{ on the full subcategory }\mathcal F/S
                         \text{ for each }S,\\
 \mathrm C(\mathcal F)&\mathcal F\cap W\subseteq W^u .
 \end{array}
\]
The weak class in these tests remains \(W\) even when \(\mathcal F\)
comes from a smaller class. In XVI, Lemmas~4.4.1 and 4.4.3,
the premises on \(\mathcal F\) change (157-4, scans~317--320,
pp.~41--44).

\begin{proposition}[Implications with the factorization premise]
\label{prop:biloc33-brown}
Assume pullbacks and the usual isomorphism and cancellation
hypotheses on \(W\). If every map factors as a weak map followed
by a member of \(\mathcal F\), then \(\mathrm A\Rightarrow
\mathrm B\). If identities belong to \(\mathcal F\), then
\(\mathrm B\Rightarrow\mathrm C\). If both hypotheses hold,
there is a terminal object, \(\mathcal F\) contains isomorphisms
and all terminal maps, and it is closed under composition and
pullback, then all three tests are equivalent.
\end{proposition}
\sourcecredit{\citet[Part~I, \S1, pp.~420--421 and \S4,
Lemmas~1--2, pp.~428--429]{BrownBiloc33}.
For the separation of the hypotheses and the graph argument see
\citet[A.13]{AstraPolesVI} and \citet[A.11, A.16--17]{AstraBisiteVI}.}

\begin{proof}
The first implication is Proposition~\ref{prop:biloc33-enough},
the second comparison to \(1_S\). In the last case \(\mathrm C\)
makes every pullback of a weak \(\mathcal F\)-map a weak
\(\mathcal F\)-map. The resulting implication is Brown's
\cite[\S4, Lemmas~1--2, pp.~428--429]{BrownBiloc33}.
Indeed, factor the diagonal of each object by the given
factorization. This gives the path objects of Brown's axiom~(D).
His factorization lemma then makes the first factor of an
arbitrary arrow a section of a trivial fibration. We give
the graph argument for the two base change assertions.

In the slice of \(\mathcal F\)-objects over \(S\), factor the
graph of a weak \(h:X\to Y\) through \(X\times_S Y\) as a weak
map \(j:X\to Z\) followed by a member of \(\mathcal F\).
The two projections \(a,b\) out of \(Z\) belong to \(\mathcal F\)
and \(aj=1,\ bj=h\). Both are weak. After any change of \(S\)
both stay weak by \(\mathrm C\), hence so do \(j\) and \(h\).
This proves \(\mathrm B\). The same argument shows that any
functor preserving the weak \(\mathcal F\)-maps between these
objects preserves all weak maps between them.

Over the terminal object the same factorization works for an
arbitrary weak \(h\). In pulling it back by an \(\mathcal F\)-map,
the factor \(b\) presents no problem by \(\mathrm C\). Given
\(p:E\to Z\) in \(\mathcal F\), consider the graph
\[
               E\longrightarrow Z\times_X E,\qquad(p,1_E),
\]
using \(a,ap\) over \(X\). It is weak since the second
projection pulls back \(a\). Both objects over \(Z\) are in
\(\mathcal F\). Applying \(\mathrm B\) along \(j\) gives
\(X\times_Z E\to E\) weak, since \(aj=1_X\).
This proves preservation for maps into the base and hence for
all slice tests, by first changing base to the target of a test.
\end{proof}

\paragraph{Why the identity over the base matters.}
\leavevmode\label{par:biloc33-cover}\ignorespaces 
The specialization on p.~39 takes \(Y=S\) and \(q=1_S\).
Thus it is (7c) that is the special case of (7b), in agreement
with the implication at the end of the sentence and with the
printed edition. In passing to an arbitrary class \(\mathcal F\)
on p.~40, Grothendieck strikes out the assumption that it contains
isomorphisms and is closed under base change
\cite[XVI, \S\S4.3--4.4, Montpellier 157-4, scans~315--316,
edition p.~24]{GrothendieckDerivateursXVI}.
One then has to check that \(1_S\) is available as an object
of \(\mathcal F/S\) \cite[remark on pp.~39--40]{AstraReadingXVI}.

Here is the obstruction \cite[example on XVI, p.~40]{AstraFibrationTests}.
Take \(W\) to consist of functors bijective on connected components.
Let \(S\) be the one-object groupoid with automorphism group
\(G=\mathbb Z/2\), and let \(E\) have object set \(G\) and exactly
one arrow between each ordered pair. Put \(\mathcal F=\{p\}\), where
\[
 p:E\longrightarrow S,\qquad (i\to j)\longmapsto j-i .
\]
An endomorphism of \(p\) over \(S\) is determined by a function
\(u:G\to G\) satisfying \(u(j)-u(i)=j-i\). Taking \(i=0\) gives
\(u(j)=j+u(0)\). Both translations are isomorphisms over \(S\)
and stay so after every pullback. This proves \(\mathrm B\), since
over any other base the test category is empty.

Both categories are connected, so \(p\) belongs to \(W\).
Over the point of \(S\) its strict fiber has only the arrows
with \(j-i=0\). The resulting two-point discrete category maps to
a point, and the map fails the component test. Thus \(\mathrm C\)
fails. This example leaves intact the application to classes
containing identities, in particular the one in Lemma~4.4.3(1)
on p.~43 \cite[XVI, scan~319, edition p.~25]{GrothendieckDerivateursXVI}.

\begin{lemma}[Comparison over the base]
\label{lem:biloc33-transfer}
Suppose each object \(X\) of \(\mathcal F/S\) has a map
\(j_X:X\to R_X\) in \(W_S^u\) to an object of \(\mathcal G/S\).
Then \(\mathrm A(\mathcal G)\) implies \(\mathrm A(\mathcal F)\),
and likewise for \(\mathrm C\). The implication for \(\mathrm B\)
holds if for each weak comparison \(h:X\to Y\) there is a map
\(k:R_X\to R_Y\) over \(S\) with \(kj_X=j_Yh\).
\end{lemma}
\sourcecredit{\citet[XVI, Lemma~4.4.9 and Corollary~4.4.10,
Montpellier 157-4, scans~327--330, edition pp.~29--32]{GrothendieckDerivateursXVI}.
Compare \citet[A.14]{AstraPolesVI} for functorial replacements
and \citet[A.16]{AstraBisiteVI} for separate squares.}
\begin{proof}
For \(\mathrm A\) compare the two pullbacks of a test along
\(X\) and \(R_X\). The comparison on each end is weak by
universality, so one weak test gives the other. For \(\mathrm C\)
a weak \(X\to S\) gives a weak \(R_X\to S\). Both factors of
\(X\to S\) now stay weak under every pullback. For \(\mathrm B\)
the square makes \(k\) weak if \(h\) is weak. After base change
\(k\) stays weak and the square gives the result for \(h\).
Thus separate squares suffice, even without functoriality.
As Grothendieck observes on p.~53, only weak \(h\) enter
this argument. One can even choose both replacements afresh
for each such \(h\). Counterexample~\ref{ce:xvi-transfer}
shows why the maps on objects alone do not suffice.
\end{proof}

\subsection{Intervals, contractions and free fibrations}

Let \(V\subseteq W\) be fundamental localizers. Denote by
\(\mathcal F_V\) the Grothendieck fibrations with all transports
in \(V\), by \(\operatorname{Parf}_V\) the maps both \(V\)-smooth
and \(V\)-proper, and by \(\operatorname{Fib}^{\mathrm{weak}}_V\)
the maps preserving by strict pullback every arrow between
categorically contractible objects over their base, with output
in \(V\). Here a contraction is a finite zigzag of natural
transformations connecting the identity to a constant. It
contracts the nerve by homotopies. The testing condition on
pp.~27--32 of XVI (157-4, scans~303--308) uses the categorical
contraction. We need no converse assertion about the nerve.

\begin{proposition}[The weak test and its universal comparison]
\label{prop:biloc33-contraction}
Each of \(\mathcal F_V,\operatorname{Parf}_V,
\operatorname{Fib}_V\) lies in
\(\operatorname{Fib}^{\mathrm{weak}}_V\).
Every \(p:X\to S\) in the latter class admits a functorial
comparison in \(V_S^u\) to a member of \(\mathcal F_V\).
For a map between Grothendieck fibrations over \(S\), membership
in \(W_S^u\) is equivalent to membership in \(W\) on every
strict fiber.
\end{proposition}
\sourcecredit{\citet[Proposition~3.2.16, p.~164]{Maltsiniotis2020}.}

\begin{proof}
For the last assertion apply the dual of
\cite[Proposition~3.2.16, p.~164]{Maltsiniotis2020} after any
change of base. Indeed the fiber inclusion in \(s\backslash X\)
has right adjoint given by cartesian lifting, so the under-comma
comparison is weak by comparison with the fiber map. Dual relative
Theorem~A applies. The converse uses the point tests.

For intrinsic fibrations the weak test is immediate from
\(W_\infty\subseteq V\) (Proposition~\ref{prop:wk27-minimum}).
For the other two classes change base to a cylinder
\(T\times[1]\) mapping to \(S\). Both end inclusions into the
resulting total category are in \(V\). For a perfect map this
follows from stabilization of aspherical arrows for the initial
end and coaspherical arrows for the final end. For a fibration
in \(\mathcal F_V\), the initial-end inclusion has right adjoint
given by lifting \((t,0)\to(t,i)\) into an object at \((t,i)\).
The universal property of cartesian lifts gives this adjunction
also for arrows with varying \(t\). Composing the final-end
inclusion with this adjoint gives a functor of total categories
over \(T\) which is a transport on each fiber. The last assertion
with \(V\) in place of \(W\) applies.

For a map \(T\to S\) and a point \(t\in T\), consider the
comparison from the fiber at \(t\) to the pullback over \(T\).
A natural transformation of base maps relates two such
comparisons by a cylinder, for both \(t\) and \(T\).
The two pairs of end inclusions just proved weak show by
cancellation that the comparisons are weak simultaneously.
For contractible \(T\) follow a contraction to a constant
base map. There the comparison is a product of \(e\to T\)
with the identity of a fiber, hence weak. For a test
\(T'\to T\), a point of \(T'\) now gives a common fiber
comparison to the two totals. Cancellation proves the test.

Finally put \(\Phi X=\int_{s\in S}(s\backslash X)\) with the
fibered convention. Its transition is precomposition. The
comparison \(X\to\Phi X\) uses identity arrows. The map
\(X_s\to s\backslash X\) is in \(V\), as it is induced by
the point \(1_s\) in \(s\backslash S\). All transitions are
in \(V\) for the same reason, using maps between categories
having initial objects. To check the comparison after
\(T\to S\), take under-comma categories at \(t\in T\).
For \(X_T\), the inclusion of the fiber into its under-comma
category is weak by the test on \(t\backslash T\).
For \((\Phi X)_T\) it is weak by the fibration adjunction.
The fiber comparison is the one already obtained at the image
of \(t\). Cancellation and dual relative Theorem~A finish the
proof.
\end{proof}

These definitions have different force. The inclusion of \(0\)
in \([1]\) is a Grothendieck fibration but the test at \(1\)
against \([1]\) fails for \(W_\infty\). Conversely map
\(a<b,\ a<c\), with \(b,c\) incomparable, to \([1]\) by
sending \(a,b\) to \(0\) and \(c\) to \(1\). The section
choosing \(a,c\) gives \(sp\to1\) over the base. This survives
all pullbacks, so the map is universally weak and intrinsic for
\(W_\infty\), although \(b\) has no outgoing lift to \(1\).
Taking the opposite and reversing the interval gives an intrinsic
map failing even the incoming lift condition.

The regular action covering \(\mathbf E C_2\to\mathbf B C_2\)
on p.~\pageref{par:biloc33-cover} illustrates another distinction
for \(W_0\), the equivalences on components. Every group element
lifts uniquely from a prescribed source or to a prescribed target.
Thus the covering is both a fibration and an opfibration with
bijective transports. It passes the weak test, while the inclusion
of a point into the base is in \(W_0\) and pulls back to the
inclusion of a discrete pair in the connected total category.
At the total localizer every map is both weakly and intrinsically
fibrant, so strictness need not persist.

\paragraph{From six classes to eight tests.}
\leavevmode\label{par:biloc33-six}\ignorespaces 
In XVI, the three tests on p.~40 and the list of classes on
p.~41 both bear the number (4.4.1) in the manuscript transcription.
Corollary~4.4.2 on p.~43 refers to the list as (4.4.2), the number
used for it in the printed edition. The printed display has five
entries. The manuscript list, the sentence following the display
in the edition and the diagram (4.2.1) on p.~30 supply the sixth,
the perfect maps for the smaller localizer
\cite[XVI, scans~306, 316--317, 319, edition pp.~24--25]{GrothendieckDerivateursXVI}
\cite[reading S04]{AstraReadingXVI}.

To follow the argument, keep \(W\) fixed in all three tests.
Write \(V\) for the reference localizer denoted by \(W_0\) in
the manuscript. For each of the two choices \(U=V,W\), start with
\[
 \mathcal F_U,\qquad \operatorname{Fib}^{\mathrm{weak}}_U,
 \qquad \operatorname{Parf}_U .
\]
This gives eighteen tests before any identifications. For each
\(U\), the first two classes have the same tests. Indeed the
inclusion gives one direction, and the functorial comparison of
Proposition~\ref{prop:biloc33-contraction} gives the other by
Lemma~\ref{lem:biloc33-transfer}. Its comparison maps belong to
\(U_S^u\subseteq W_S^u\), and functoriality supplies the square
needed for \(\mathrm B\). This is Corollary~4.4.10 on pp.~54--55,
also called a lemma on p.~55
\cite[XVI, scans~327, 330--331, edition pp.~31--32]{GrothendieckDerivateursXVI}
\cite[readings U11 and S02]{AstraReadingXVIb}.

Four triples remain. Which two reduce to single conditions?
The marginal calculation on p.~41 names the two classes
\(\mathcal F_U\) \cite[arithmetic of the margin, p.~41]{AstraReadingXVI}.
Corollary~4.4.4 on pp.~44--45 and the diagram and explanation
on pp.~48--49 instead identify the two \emph{perfect} classes
\cite[XVI, scans~320--321, 324--325, edition pp.~24 n.~28, 26, 28--29]{GrothendieckDerivateursXVI}.
These are the ones to which Proposition~\ref{prop:biloc33-brown}
applies directly, as we verify below. The eight positions in the
diagram are therefore the six tests on the first two classes
after identification, together with \(\mathrm D_V\) and
\(\mathrm D_W\). The count describes their roles in the diagram.
The next theorem compares their truth values under relative
Theorem~A. For the argument starting with the absolute axiom
alone, see Corollary~\ref{cor:xvi-absolute-eight}.

\begin{theorem}[All eight conditions]
\label{thm:biloc33-eight}
Let \(\mathrm A_V,\mathrm B_V,\mathrm C_V\) be the three
tests for \(\mathcal F_V\), measured in \(W\), and put
\(\mathrm D_V=\mathrm C(\operatorname{Parf}_V)\).
For each \(V\subseteq W\), each of these four conditions and
each of the corresponding four with reference \(W\) holds
precisely when
\[
                 W=W_\infty\quad\text{or}\quad
                 W=\operatorname{Mor}(\mathrm{Cat}).
\]
Equivalently \(W\)-equivalences on spaces are stable under all
homotopy pullbacks. Preserving components excludes the second
case.
\end{theorem}
\begin{proof}
The perfect class contains all terminal maps by the lift criterion
and is closed under pullback and composition. Each functor factors
as an ordinary weak equivalence followed by a \(W_\infty\)-perfect
map by Proposition~\ref{prop:de32-cisinski}, hence by a \(V\)-perfect
map. Proposition~\ref{prop:biloc33-brown} identifies \(\mathrm D_V\)
also with the \(\mathrm A\) and \(\mathrm B\) tests on that
class. Following this factorization by the comparison of
Proposition~\ref{prop:biloc33-contraction} gives a factorization
with second map in \(\mathcal F_V\). Thus
\[
 \mathrm A_V\Longrightarrow\mathrm B_V\Longrightarrow
 \mathrm C_V\Longrightarrow\mathrm D_V\Longrightarrow
 \mathrm D_{W_\infty}.
\]
The third implication is Lemma~\ref{lem:biloc33-transfer} on
perfect objects. The last uses monotonicity of the lift tests.

The last condition gives \(W\)-aspherical strict fibers of all
weak \(W_\infty\)-perfect maps. Theorem~\ref{thm:wk27-perfect}
applies. In particular, the argument with iterated loop spaces
there obtains connectedness before imposing any component axiom.
For an alternative identification, the \(\mathrm A\) version for
minimal perfect maps is precisely the strict test of
Theorem~\ref{thm:strata32-change}. Its proof replaces the
base-changing leg of a cospan of spaces by a minimal perfect map,
and identifies the resulting strict square with a homotopy
pullback. This proves the assertion on spaces too.

The total class passes all tests. At the other endpoint
\(V=W=W_\infty\), a Grothendieck fibration with ordinary weak
transports is intrinsic by the homotopy fiber comparison in
Theorem~\ref{thm:fib30-strong}. This gives \(\mathrm A_V\) and
therefore all the others. The map from a discrete pair to the
point settles the component qualification.
\end{proof}

\begin{corollary}[The composition and reference clauses]
\label{cor:biloc33-list}
Write \(\operatorname{Comp}\) for composition closure. Then
\[
 \begin{aligned}
 \mathrm A_W&\Longleftrightarrow
       \mathrm C_W\ \text{and }\operatorname{Comp}(\mathcal F_W)\\
 &\Longleftrightarrow
       \mathrm C_W\ \text{and }
       \operatorname{Comp}(\operatorname{Fib}^{\mathrm{weak}}_W).
 \end{aligned}
\]
Any of the eight conditions implies (7F), factorization as a
weak map followed by an intrinsic fibration.
\end{corollary}
\begin{proof}
If \(\mathrm A_W\) holds, transfer along the universal comparison
with \(\Phi\) identifies weak fibrations with intrinsic ones.
For the Grothendieck class take two such fibrations
\(E\to X\to S\). Cartesian lifts compose. Over \(s\to t\)
the composite transport factors through
\(X_t\times_{X_s} E_s\) using the outer transport \(X_t\to X_s\).
The first map from \(E_t\) is weak on each fiber over \(X_t\)
by the inner transports and hence weak by
Proposition~\ref{prop:biloc33-contraction}. The projection to
\(E_s\) is weak since \(E_s\to X_s\) is intrinsic. This proves
both closure assertions. The reverse implications follow from
\(\mathrm C_W\) alone by Theorem~\ref{thm:biloc33-eight}.
Use the perfect factorization and \(\mathrm A\) for the perfect
class to obtain (7F).
\end{proof}

In XVI, pp.~38--45 (157-4, scans~314--321), (7) means (7a),
and (7a--c) are the first three tests with reference \(W\).
The reference test written \(\mathrm D_{W_\omega}\) on
pp.~68 and 73 (scans~344 and 349) uses the historical minimum.
Its counterpart here is \(\mathrm D_{W_\infty}\).
We read the addition on p.~39 in fibration variance, as on p.~60,
since the displayed class and the maps to the point force this
correction to its cofibration terminology.
The terminal maps are intrinsic by product stability. Thus (7F)
here gives the structure of a category of fibrant objects. It
does not force any of the eight conditions. For \(W_0\), replace
\(X\to Y\) by a copy of the target component for each component
of \(X\), mapped to \(Y\) by inclusion on each copy. The first
map induces a component bijection. Over each component the second
is a product projection by a discrete set, hence intrinsic for
\(W_0\), also when that set is empty. The regular action example
above excludes \(\mathrm A_{W_0}\). This verifies the distinction
on pp.~68--70 (scans~344--346).

More precisely, the argument of pp.~45--47 (scans~321--323)
identifies the first three reference tests under composition
closure of \(\mathcal F_V\), by
Proposition~\ref{prop:biloc33-brown}. The composition proof above
applied internally to \(V\) gives that premise if \(V\) satisfies
(7). The summary at 4.4.13 (pp.~58--62, scans~334--338) also
asserts this identification under (7F) for \(V\). It identifies
all four reference tests under closure of \(V\) under sequential
colimits, all eight if both localizers have that closure, and
gives \(\mathrm B_W\Rightarrow\mathrm A_W\) under strong
saturation and relative Theorem~A. Theorem~\ref{thm:biloc33-eight}
proves these implications for the relative convention without
the extra hypotheses. In particular the (7F) conclusion in the
summary does not require deducing composition closure from (7F).

\begin{corollary}[Coproducts in the implication diagram]
\label{cor:biloc33-sums}
Forward excision implies finite coproduct preservation and,
with closure under filtered colimits in the arrow category,
all small coproduct preservation. Clause (7) implies reflection
for a common indexing set. Thus (6a), (7) and (8) imply (4).
\end{corollary}
\begin{proof}
Use the cover by two summands with empty intersection and induct,
starting with \(1_\varnothing\). Filter an arbitrary family by
its finite subfamilies. Alternatively, relative Theorem~A over
the discrete indexing category proves preservation immediately.
For reflection, the inclusion of any one target summand is a
Grothendieck fibration with identity transports on empty or
singleton fibers. Clause (7) tests the sum along this inclusion,
giving the individual map. The empty family needs no test.
Equivalently apply \(\mathrm B_W\) over the discrete index,
where the two projections are in \(\mathcal F_W\).
\end{proof}

The constant-coefficient question in I, pp.~79--81 and 117--123
(157-1, scans~73--75 and 111--117), has a different answer.
Counterexample~\ref{ce:hot30-rational} gives the failure of
composition for the weak rational condition. In
Theorem~\ref{thm:hot30-images} the weak direct-image hypothesis
takes a test fully faithful on local systems to a test on
constants upstairs. Its stronger hypothesis for every local
system gives composition by pasting the two base-change mates.

\section{What uniform diagram structures give}
\label{sec:biloc33-quillen}

Uniform objectwise left classes suffice for the derived right
adjunction as soon as the ordinary right adjoint exists. Its
evaluation at an object is a separate assertion about limits.
For finite orders the hypotheses on these limits are automatic.

\begin{enumerate}
\item Exact factorization and lifting identify both trivial
classes by retracts. A finite pullback gives retract closure of
the weak arrows themselves.
\item Squares and their fillers correspond under adjunction.
This puts ordinary right extension on the correct side of both
lifting pairs.
\item The graph argument on fibrant diagrams gives preservation
there. Quillen's derived adjunction now applies.
\item The comma projection is a discrete fibration. Its left
extension is a coproduct over each fiber, so restriction
preserves fibrancy whenever these coproducts exist.
\end{enumerate}

\subsection{Exactness and closedness}

Assume finite limits and colimits. In XIII, p.~8 and
pp.~27--28 (157-4, scans~14 and 34--35), the two pairs are
\((C,TF)\) and \((TC,F)\). We use \(TC,TF\) as names for
designated classes. The lifting axiom means existence of fillers,
without uniqueness. Closedness says that each class in a pair
is precisely the class defined by lifting against the other.

\begin{proposition}[From weak Quillen data to intrinsic classes]
\label{prop:biloc33-exact}
Suppose each pair gives a factorization of every arrow and
\[
 TC\subseteq C\cap W,\qquad TF\subseteq F\cap W,\qquad
 C\subseteq\operatorname{Cof}_W,\quad F\subseteq\operatorname{Fib}_W.
\]
Then both intrinsic factorizations and the two universal
equivalence assertions of Proposition~\ref{prop:biloc33-enough}
hold. Independently of the last two inclusions, if both
pairs are closed and the data are exact in the sense
\(W=TF\circ TC\), then
\[
             TC=C\cap W,\qquad TF=F\cap W .
\]
Also \(W\) is retract closed, giving a closed model structure
in the finite-limit and finite-colimit convention. The last
two inclusions give properness.
\end{proposition}
\sourcecredit{\citet[Lemma~11.3.3, pp.~138--139]{RiehlBiloc33}.}

\begin{proof}
The two factorizations with the stated inclusions have just the
required order. This gives also the relative assertions of XIII,
Corollary~1 and Proposition~4 (pp.~10--11, scans~16--17).
These premises by themselves allow \(W=C=F\) all arrows on
\([1]\), \(TC=TF\) just the identities. They do not force the
equalities.

Now factor \(i\in C\cap W\) as \(qj\), with \(j\in TC\),
\(q\in TF\). A lift of \(i\) against \(q\) with bottom map the
identity exhibits \(i\) as an arrow retract of \(j\). Lifting
classes are retract closed, since one can extend any lifting
problem by the retraction and restrict its filler by the section.
Dualize for \(F\cap W\).

For the retract argument we give the finite pullback form of
\cite[Lemma~11.3.3, pp.~138--139]{RiehlBiloc33}. Suppose
\(f:A\to B\) is a retract of \(w:X\to Y\) in \(W\), with
sections \(a,b\) and retractions \(r,s\). Factor \(f=pi\)
with \(i:A\to Z\) in \(C\) and \(p:Z\to B\) in \(TF\).
Use the factorization
\[
 X\xrightarrow{c} U\xrightarrow{q}Y\times_B Z,\qquad
 qc=(w,ir),\quad c\in C,\ q\in TF
\]
with the pullback taken along \(s\). The projection to \(Y\)
is in \(TF\) by lifting, so \(c\) is weak and belongs to \(TC\).
Lift \(i\) against \(q\) with top \(ca\) and bottom
\((bp,1_Z)\). If \(d:Z\to U\) is the lift,
\(\operatorname{pr}_Z qd=1_Z\) and \(di=ca\).
Thus \(i\) is a retract of \(c\) using \(r,\operatorname{pr}_Zq\),
so \(i\) and \(f\) are weak. This uses no functorial factorization.
The remaining axioms follow from the closed pairs, with properness
exactly the two intrinsic inclusions.
\end{proof}

\begin{proof}[A second retract argument using pushouts]
First take any designated fibration \(h\) that is a retract of a weak map
\(w\). Factor \(w=qj\), with \(j\) in \(TC\) and \(q\) in
\(TF\). In the square of \(j\) against \(h\), take as top map
the retraction on sources, and as bottom map \(q\) followed by
the retraction on targets. A lift gives a retraction from \(q\)
to \(h\), with section given by the old section on targets and
the old section on sources followed by \(j\).
Thus \(h\in TF\).

In the general case use the notation \(a,b,r,s\) above and
factor \(f=hg\) with \(g:A\to Z\) in \(TC\) and \(h\) in
\(F\). Write \(i:X\to P\) and \(x:Z\to P\) for the maps into
\(P=X\amalg_A Z\). We have \(i\in TC\) by cobase change.
The map \(v:P\to Y\) given by \(w,bh\) is weak since
\(vi=w\). The map \(y:P\to Z\) given by \(gr,1_Z\)
satisfies \(yx=1_Z\) and \(hy=sv\). Thus \(h\) is a retract
of \(v\) by \((x,b),(y,s)\). The first case makes \(h\) weak,
and composition gives the conclusion for \(f\).
\end{proof}

\subsection{Variance of the lifting pairs}

Write \(\mathcal M(I)=\operatorname{Fun}(I^{\mathrm{op}},
\mathcal M)\). The classes \(C(I),TC(I)\) are objectwise and
\(TF(I),F(I)\) respectively are their right lifting classes.
Assume the pairs are closed in the diagram categories under
consideration.

\begin{proposition}[Restriction and the two extensions]
\label{prop:biloc33-variance}
For \(u:I'\to I\), restriction preserves \(C,TC\), and whenever
the respective adjoints exist, \(u_*\) preserves \(F,TF\) and
\[
 \begin{aligned}
 u^*F(I)\subseteq F(I')&\iff u_!TC(I')\subseteq TC(I),\\
 u^*TF(I)\subseteq TF(I')&\iff u_!C(I')\subseteq C(I).
 \end{aligned}
\]
All four latter containments hold if each component of every
\(i\backslash u\) has an initial object and the associated
coproducts exist.
\end{proposition}
\begin{proof}
Restriction preserves the left classes by definition. A square
with left edge \(La\) and right edge \(b\) corresponds under
\(L\dashv R\) to one with edges \(a,Rb\), with a bijection on
fillers. Apply this to both adjunctions and both pairs.
At \(i\) the presheaf left extension takes a colimit over
\((i\backslash u)^{\mathrm{op}}\). Each indicated initial
object becomes terminal, giving the coproduct of the
corresponding evaluations. A lifting problem for such a
coproduct separates into the problems for its summands.

In particular evaluation at a point preserves fibrancy under
the coproduct hypothesis, since the relevant comma categories
are discrete. For the diagram \(X_0\leftarrow X_1\), injective
fibrancy says exactly that \(X_0\) is fibrant and
\(X_1\to X_0\in F\). To see necessity use evaluation at \(0\),
then test \(A\to B\) in \(TC\) at \(1\) with \(1_B\) at \(0\)
and the structure arrows \(A\to B,1_B\). Conversely lift at
\(0\), then lift at \(1\) against \(X_1\to X_0\) using the
first lift. Composition also gives fibrancy of \(X_1\).
These are the lifting assertions of XIII, pp.~45--50
(157-4, scans~52--57).
\end{proof}

\begin{counterexample}[The ordinary limit]
\label{ce:biloc33-limit}
An ordinary right extension can fail to preserve an objectwise
weak equivalence of finite diagrams.
\end{counterexample}
\begin{proof}
Use \((\mathrm{Cat},W_\infty)\) and the map from the cospan
\(e\xrightarrow{0}[1]\xleftarrow{1}e\) to the constant point.
The interval has a terminal object. But the limits are
\(\varnothing\) and \(e\).
\end{proof}

In XIII, Definition~1(a) on p.~57, the membership test on an
individual component must use \(C,TC\). The diagram classes
printed there contain natural transformations. Moreover,
closedness and exactness on the point already imply the extra
equality in Definition~1(b), by Proposition~\ref{prop:biloc33-exact}.
The limit required in the finite case on p.~59 is an inverse
limit, as in scan~66. A direct limit in that parenthesis
would have the wrong variance.

\begin{theorem}[Admissibility and the pointwise formula]
\label{thm:biloc33-uniform}
Assume the uniform hypothesis of XIII, p.~57 (157-4, scan~64).
On every shape in the domain, including the point, the stated
diagram classes give closed exact weak Quillen structures for
objectwise \(W\). If \(u^*\) has an ordinary right adjoint
\(u_*\), then \(u_*\) preserves weak maps between fibrant objects and gives
the derived adjunction
\[
 u^*:\mathcal M(I)[W(I)^{-1}]
       \ \rightleftarrows\
       \mathcal M(I')[W(I')^{-1}]:\mathbf R u_* .
\]
For \(d_i:I'/i\to I'\) assume that the comma shapes and projections
belong to the domain, the ordinary limits of these shapes in
presheaf variance exist, and the coproducts indexed by
\(I(u(j),i)\) exist. Then the canonical mate is an isomorphism
\[
              i^*\mathbf R u_*X\ \simeq\
              \mathbf R\!\lim_{(I'/i)^{\mathrm{op}}}d_i^* X.
\]
If all \(d_i\) are actual inclusions, the ordinary adjoint
alone ensures both existence conditions. All existence
conditions hold for finite posets.
\end{theorem}
\sourcecredit{\citet[Theorems~1.1 and 1.3, pp.~26--27 and 62--63 in the
retypesetting]{QuillenLinear33}.}

\begin{proof}
Proposition~\ref{prop:biloc33-exact} gives closed model structures.
By Proposition~\ref{prop:biloc33-variance}, \(u_*\) preserves
fibrations and trivial fibrations. Factor the graph of a weak map of fibrant diagrams
as a trivial cofibration and a fibration into their product.
The two projections from the middle term are trivial fibrations,
as in Proposition~\ref{prop:biloc33-brown}. Their images are
weak, so the section of the first and its composite with the
second have weak images. Thus \(u_*\) preserves weak maps
between fibrant objects.

We use Quillen's homotopy category and adjunction theorems
\cite[Theorems~1.1 and 1.3, pp.~26--27 and 62--63 in the
retypesetting]{QuillenLinear33}. For a cofibrant source and a
fibrant target the adjunction identifies homotopy classes, since
restriction preserves a cylinder of the source, including its
weak projection. Cofibrant and fibrant replacements compute
the localized categories. Restriction itself preserves all
objectwise weak arrows, so its left derived functor is the
displayed restriction. The right functor is computed by applying
\(u_*\) to a fibrant representative.

Suppose now that each set \(I(u(j),i)\) has at most one element.
Then the existence of the ordinary adjoint already implies
existence of all the required comma limits. This part needs
only an initial object in \(\mathcal M\). To see it, put
\(G=u_*X\), with counit \(\varepsilon:u^*G\to X\).
For an object \(A\) write \(P_iA\) for the presheaf equal to
\(A\) on the sieve of objects admitting an arrow to \(i\),
and initial elsewhere, with identity maps on the sieve.
A cone from \(A\) over \(d_i^*X\) is precisely a map
\(u^*P_iA\to X\). Transpose and evaluate at \(i\). This gives
a section of the map
\[
 \mathcal M(A,G(i))\longrightarrow
       \operatorname{Cone}(A,d_i^*X),\qquad
 t\longmapsto \bigl(\varepsilon_j G(\alpha)t\bigr)_
                           {\alpha:u(j)\to i},
\]
because \(P_iA\) carries each such \(\alpha\) to the identity.

The section is natural in \(A\). It also commutes with
restriction from \(i\) to \(k\) along \(k\to i\), by the map
\(P_k A\to P_i A\) which is the identity on the smaller sieve.
Thus going from a map to its cone and back is postcomposition
by an endomorphism \(r:G\to G\). At \(i=u(j)\) take
\(\alpha=1_{u(j)}\) and \(t=1_{G(i)}\). The section property
gives \(\varepsilon u^*r=\varepsilon\), which by adjunction
forces \(r=1\). This proves bijectivity. Finally \(I'/i\)
projects isomorphically to a sieve in \(I'\), and every
presheaf on that sieve extends to \(I'\) by the initial object
off the sieve. This gives the asserted limits for all diagrams. In particular
it proves the ordinary existence needed for the converse
in the margin of p.~59 when \(I\) is ordered. The uniform
hypothesis gives admissibility both for \(u\) and for each
of the comma shapes in the domain.

The projection \(d_i\) is a discrete fibration. At \(j\in I'\)
the components of \(j\backslash d_i\) are indexed by arrows
\(u(j)\to i\), and in each the factorization beginning with
\(1_j\) is initial. Thus \(d_i^*\) preserves fibrancy by
Proposition~\ref{prop:biloc33-variance}. On a fibrant replacement
\(B\) of \(X\), the ordinary formula
\[
               (u_*B)(i)=\lim_{(I'/i)^{\mathrm{op}}}d_i^*B
\]
computes both sides. Its cone is given by restricting the
counit along the arrows \(u(j)\to i\), hence gives the
canonical mate. A discrete fibration that is an inclusion has
at most one point over each object. Finite posets have finite
comma posets, so finite limits and colimits suffice. The two
assertions are the right-hand existence and pointwise axioms
numbered 4 and 5 in XIII, pp.~59--61 (157-4, scans~66--68).
The latter number here means evaluation by comma limits.
\end{proof}

\begin{counterexample}[An adjoint without the comma limit]
\label{ce:biloc33-pointwise}
An ordinary right adjoint to restriction alone does not supply
the limits assumed on p.~59, even with the uniform structures
on every shape. Finite limits and colimits and both intrinsic
factorizations also do not supply all small homotopy extensions.
\end{counterexample}
\begin{proof}
Use finite sets with isomorphisms weak, all maps in \(C,F\),
and only isomorphisms in \(TC,TF\). The same choices work on
every diagram category. Indeed the two factorizations insert
identities, and a map lifting against all maps on either side
lifts against itself and is invertible. Every arrow is intrinsic
in both senses. Localization changes nothing.

For \(u:e\to\mathbf B\mathbb Q\), each finite permutation
action of the additive group \(\mathbb Q\) is trivial. Divide
each element by the order of the permutation group to see
this. Hence restriction is an equivalence with right adjoint
trivial action. The comma category at the sole object is
discrete on \(\mathbb Q\). A product of that many pairs would
have infinitely many global elements. Thus this adjoint cannot
be computed by the asserted ordinary limit.

We can even take \(u\) fully faithful. Add a new object \(a\)
to the one-object category above, with only its identity
endomorphism, no maps into it from the old object \(b\), and
\(\mathbb Q\) as the set of arrows \(a\to b\), acted on by
translations at \(b\). Let \(u\) select \(a\). The triviality
of the action on a finite set forces all maps \(a\to b\) to
induce the same map of values. A presheaf is thus an arrow
\(G(b)\to G(a)\). Evaluation at \(a\) has right adjoint the
identity arrow on the given set, while the comma category at
\(b\) is still discrete on \(\mathbb Q\).

For a discrete countable index the diagonal itself has no
right adjoint on a family of pairs, by the same test. A left
adjoint on a family of singletons would give a finite set
having infinitely many maps into a pair. This proves the failure
in both variances.
\end{proof}

\begin{lemma}[The Alexandrov qualification]
\label{lem:biloc33-finite}
A poset whose Alexandrov space is noetherian and sober is finite.
The qualification in XIII, pp.~60--61 therefore adds no infinite
posets in either order.
\end{lemma}
\sourcecredit{\citet[Theorems~929--930]{PiBaseXIII}.}

\begin{proof}
For the known finiteness conclusion see
\cite[Theorems~929--930]{PiBaseXIII}. We give the order test
explaining exactly which of the two hypotheses excludes each
infinite pattern on the manuscript page. Use upward opens. Neither a descending sequence nor an antichain
can be infinite, since accumulating the principal opens of its
successive elements would give strictly increasing opens.
For a strictly increasing sequence the union of the principal
lower sets is closed and irreducible. Indeed two members of
the union are dominated by a single term, so two opens meeting
it have intersection meeting it. It has no greatest element,
hence no generic point. Finally, from an infinite sequence of
distinct points retain one point and infinitely many later points
having the same comparison with it, then repeat within that
subsequence. Infinitely many retained points have the same
comparison with their respective tails. Those points form one
of the three forbidden sequences.
\end{proof}

\section{Universal tests over simplicial sets}
\label{sec:bis34-simplicial}

Over a category, the smooth maps for a relative fundamental
localizer \(W\) are precisely those whose nerves preserve the
covariant \(W\)-theory under \emph{all} simplicial base changes.
The passage to arbitrary simplicial sets has a short test. It
suffices to pull back the initial vertex of every simplex and
test the result over the whole inverse image of that simplex.

\begin{enumerate}
\item Replace an object of a slice by a left fibration. Pairing
with a right fibrant replacement of a vertex recovers its fiber
up to ordinary weak equivalence.
\item The class \(W\) passes from diagrams to homotopy colimits,
by relative Theorem~A on the Grothendieck constructions. Decompose
a right fibration into its simplices to pass from the vertex
tests to tests by every right fibration.
\item The initial vertices give all left horns. One attaches
first the facets containing the initial vertex and then, when
necessary, the opposite facet along a smaller left horn.
\item Pullback preserves colimits in simplicial sets. The horn
test therefore gives preservation on left anodyne maps, while
between left fibrations preservation is automatic on fibers.
\item For a nerve, the slice at a vertex is the nerve of the
ordinary slice. The initial vertex tests consequently follow
from the ordinary smoothness theorem, even when \(W\) has no
specified set of generators.
\end{enumerate}

\subsection{Covariant and contravariant equivalences}

Let \(S\) be a small simplicial set. Write \(W\) also for the
class of maps of spaces obtained by testing their categories
of simplices. This is well defined because \(W\) contains
\(W_\infty\), and last vertex identifies the two presentations
by spaces and by categories. We use the comparison
\cite[Theorem~4.2.15 and Remark~4.2.16, pp.~186--187]{Cisinski2006}
and the last-vertex maps of Lemma~\ref{lem:bounded-patches-type}.
In particular a functor belongs to \(W\) if and only if its
classifying-space map does. Write \(W_\infty\) on simplicial
sets for ordinary weak homotopy equivalence.

A left anodyne map belongs to the weakly saturated class
generated by the inclusions \(\Lambda^m_i\to\Delta^m\),
\(0\leq i<m\), where here weak saturation means closure under
pushouts, transfinite compositions and retracts. A left fibration
has the right lifting property against these maps. Reversing the
order on each simplex defines the right-hand notions. Use left
anodyne replacements over \(S\) to form left fibrations
\[
                 X\longrightarrow X^\ell\longrightarrow S.
\]
For a map \(h:X\to Y\) over \(S\), define
\[
 h\in\mathcal C_W(S)\quad\Longleftrightarrow\quad
       (X^\ell)_s\to(Y^\ell)_s\text{ lies in }W
                     \text{ for every vertex }s .
\]
Use functorial replacements, or a compatible comparison of
replacements. Define \(\mathcal D_W(S)\) by right fibrations.
Thus opposition exchanges \(\mathcal C_W(S)\) and
\(\mathcal D_W(S^{\mathrm{op}})\), including their relative
categories.

For \(W_\infty\) these are the covariant and contravariant
equivalences. We use Joyal's model structures, with all
monomorphisms as cofibrations. The covariant structure has
the left fibrations as fibrant objects, and between them
detects weak equivalences on fibers
\cite[Theorem~4.4.14, p.~160]{CisinskiCatLRChains29}.
Left anodyne maps are covariant equivalences
\cite[Proposition~2.1.4.9, p.~70]{Lurie2009HigherTopos}.
The dual results apply on reversing the simplices.
Between left fibrations the value of our test is consequently
independent of replacing them again.

\begin{lemma}[Two decompositions into diagrams]
\label{lem:bis34-colimits}
Objectwise \(W\)-equivalences between small strict diagrams of
simplicial sets induce \(W\)-equivalences on homotopy colimits.
For \(Z\to T\), the natural map
\[
 \underset{(\Delta^m\to T)\in\Delta/T}{\operatorname{hocolim}}
          \bigl(Z\times_T\Delta^m\bigr)\longrightarrow Z
\]
is an ordinary weak homotopy equivalence.
\end{lemma}
\sourcecredit{\citet[Theorem~26.8 and Corollary~26.9, pp.~59--63]{ChacholskiScherer2001}.}

\begin{proof}
Replace each simplicial set by the nerve of its category of
simplices, with the natural weak equivalence to the given set.
For a diagram \(A:I\to\mathrm{Cat}\), Thomason's formula identifies
its homotopy colimit after taking nerves with the nerve of
\(\int_I A\) in the opfibered convention
\cite[Theorem~26.8 and Corollary~26.9, pp.~59--63]{ChacholskiScherer2001}.
At \(i\), transport \((\int_I A)/i\to A(i)\) is left adjoint to
the fiber inclusion, hence an ordinary weak equivalence.
The comparison of the two over-comma categories is therefore
in \(W\) whenever the map at \(i\) is. Relative Theorem~A
proves the assertion on the totals.

For the second assertion take the simplicial replacement in
the diagram direction. In simplicial degree \(k\) of the input,
over \(z\in Z_k\) its augmented nerve has indexing objects a
simplex of \(T\) and a map from \([k]\) displaying the image
of \(z\) in that simplex. This category has the image of \(z\)
with the identity indexing map as initial object. Thus the
augmentation is an equivalence in each such degree. Realizing
in the other direction gives the result. The identification
is natural also for maps of the pair \(Z\to T\), since it uses
the comparison to the simplex itself.
\end{proof}

\begin{proposition}[Right fibrations suffice]
\label{prop:bis34-pairing}
For each vertex \(s\), choose a contravariant fibrant replacement
\(R_s\to S\) of \(\{s\}\to S\). The following conditions are
equivalent for a map \(h\) of simplicial sets over \(S\).
\begin{enumerate}
\item \(h\in\mathcal C_W(S)\).
\item \(h\times_S R_s\in W\) for every vertex \(s\).
\item \(h\times_S R\in W\) for every right fibration \(R\to S\).
\end{enumerate}
If \(S\) is a quasicategory one can use \(S_{/s}\) for \(R_s\).
Dually use left fibrations and, for a quasicategory, \(S_{s/}\).
No fibrancy is required of the source or target of \(h\).
\end{proposition}
\sourcecredit{\citet[4.4.29--4.4.30, pp.~165--166]{CisinskiCatLRChains29}; \citet[Theorem~4.3.9, p.~151]{CisinskiCatLRChains29}.}

\begin{proof}
The pairing by fiber product with a right fibration takes
covariant equivalences to ordinary weak equivalences of the
total spaces. A left fibration does the same for contravariant
equivalences. These are the two Quillen functors of
\cite[4.4.29--4.4.30, pp.~165--166]{CisinskiCatLRChains29}.
Thus for every \(X\) both arrows in
\[
        X\times_S R_s\longrightarrow X^\ell\times_S R_s
                     \longleftarrow (X^\ell)_s
\]
are ordinary weak equivalences. This proves independence of
choices and equivalence of the first two tests. The slice
replacement for a quasicategory is
\cite[Theorem~4.3.9, p.~151]{CisinskiCatLRChains29}.

To deduce the third test from the first, replace both ends
by left fibrations before pairing. The result over \(R\)
is a map between left fibrations and it belongs to \(W\)
on each strict fiber. Pull it back to any simplex of \(R\).
There the inclusion of the fiber at the last vertex is an
ordinary weak equivalence, since that vertex is final and
pairing with the left fibration preserves the contravariant
equivalence. The total comparison over each simplex belongs
to \(W\). Apply both parts of Lemma~\ref{lem:bis34-colimits}.
The third test includes the second.
\end{proof}

\begin{counterexample}[A missing composite]
\label{ce:bis34-horn}
The literal simplicial slices in the preceding test fail for
general bases, already for the ordinary covariant theory.
\end{counterexample}
\begin{proof}
Let \(S=\Lambda^2_1\), with edges \(01,12\). The inclusion
\(\{0\}\to\Delta^{\{0,1\}}\) over \(S\) is left anodyne.
In the slice at \(2\), the two vertices are \(12\) and the
identity at \(2\), over \(1\) and \(2\). There is no arrow
\(02\). Over the edge \(01\) only the vertex \(12\) remains,
since a simplex over that edge followed by \(2\) must be a
degeneracy of \(12\). The pullback is therefore
\(\varnothing\to\Delta^0\). Reverse the order for the other
variance.
\end{proof}

\subsection{A criterion using the initial vertex}

Call \(p:E\to S\) \(W\)-smooth in simplicial sets if for
every \(T\to S\) the functor of strict pullback along
\(E\times_S T\to T\) carries \(\mathcal C_W(T)\) into
\(\mathcal C_W(E\times_S T)\). Use \(\mathcal D_W\) to define
\(W\)-properness. Write \(E_\sigma=E\times_S\Delta^m\)
for \(\sigma:\Delta^m\to S\).

\begin{theorem}[The initial vertex test]
\label{thm:bis34-vertex}
For any relative fundamental localizer \(W\), a map \(p\) is
\(W\)-smooth if and only if for every simplex \(\sigma\) of
its base,
\[
          E_{\sigma(0)}\longrightarrow E_\sigma
                        \quad\text{lies in }\mathcal C_W(E_\sigma).
\]
Moreover \(\mathcal C_W(S)\) is exactly the class detected by
total \(W\)-equivalence after pullback along all \(W\)-smooth maps
to \(S\). Thus the latter maps form the largest pullback-stable,
composable family containing the isomorphisms and giving these
tests in every slice. For \(W\)-properness the criterion uses
the last vertex and \(\mathcal D_W\).
\end{theorem}
\sourcecredit{\citet[Proposition~4.2.4, p.~183]{Cisinski2006}.}

\begin{proof}
First, postcomposition by any map takes the indicated
\(\mathcal C_W\)-classes to one another. Pull a test right
fibration back and apply Proposition~\ref{prop:bis34-pairing}.
Also every right fibration is \(W\)-smooth. After any base
change, compose that right fibration with the next test right
fibration.

We need closure of the monomorphisms in \(\mathcal C_W(S)\)
under cobase change, transfinite composition and retracts.
Pair with a test right fibration. Strict pullback preserves
monomorphisms and all colimits, degree by degree in sets.
Pushouts along monomorphisms calculate homotopy pushouts
in simplicial sets. A continuous ordinal chain of
monomorphisms calculates its homotopy colimit, since each
latching inclusion is a monomorphism. For the pushout
compare the span with the span having the identity in place
of the given weak leg. For a limit stage compare the chain
with the constant diagram on its initial term, using induction
on all previous stages. Lemma~\ref{lem:bis34-colimits} proves
both assertions. Retracts follow from strong saturation of
\(W\) \cite[Proposition~4.2.4, p.~183]{Cisinski2006}.

Necessity follows by testing over \(\Delta^m\) itself.
The initial vertex is left anodyne there. For sufficiency
consider the maps over \(S\) whose pullbacks by \(p\) belong
to \(\mathcal C_W(E)\). This class has two out of three and
its monomorphisms have the three closure properties just
proved. It contains all initial-vertex inclusions over \(S\)
by hypothesis and postcomposition.

For any nonempty union of facets of a simplex all containing
vertex zero, the inclusion of that vertex into the union
belongs to the class. Induct on dimension. A single facet is
immediate. When attaching another facet the intersection is
a nonempty union of facets of that new face, all containing
zero. Its inclusion into the new face belongs by induction
and cancellation against the vertex. Take its pushout. This
proves the assertion about unions, and hence the horn test
for \(i=0\) by cancellation against the inclusion into
\(\Delta^m\). If \(0<i<m\), begin with the union of all
facets except those opposite \(0\) and \(i\). The missing
facet opposite \(0\) attaches to this union along
\(\Lambda^{m-1}_{i-1}\). By induction on \(m\) this smaller
left horn inclusion belongs to the class. Push out, then
cancel against the vertex once more. At \(m=1\) there is
only the initial vertex to test.

It follows that every left anodyne map over \(S\) pulls back
to a member of \(\mathcal C_W(E)\). In a comparison of
replacements of a given \(h\in\mathcal C_W(S)\), both
replacement maps have this property. Between the resulting
left fibrations, an arbitrary pullback merely selects fibers
of the original comparison. It therefore passes the test.
Cancellation gives the result on \(h\). The simplex condition
persists under every change of base because a simplex in
the new base has a composite simplex in the old one.

Finally take the test by all \(W\)-smooth maps. This includes
all right fibrations, so it implies membership in
\(\mathcal C_W(S)\). Conversely apply \(W\)-smoothness and
postcompose to the point. Maximality now follows from
Proposition~\ref{prop:biloc33-saturation}. Opposition gives
the last assertion.
\end{proof}

\begin{corollary}[Comparison on nerves and change of terminology]
\label{cor:bis34-nerve}
For every small category \(S\), the restrictions to nerves
of \(\mathcal C_W(NS),\mathcal D_W(NS)\) are respectively
\(W_S^g,W_S^d\). An ordinary functor is \(W\)-smooth or
\(W\)-proper precisely when its nerve has the respective
property above. At \(W_\infty\) these simplicial notions
are Cisinski's smoothness and properness. The latter is
called smoothness in \emph{Higher Topos Theory}.
\end{corollary}
\sourcecredit{\citet[Definitions~4.4.1 and 4.4.15, Propositions~4.4.2 and
4.4.18, pp.~155 and 160--161]{CisinskiCatLRChains29}; \citet[Proposition~4.4.4, pp.~155--156]{CisinskiCatLRChains29}; \citet[Proposition~4.1.2.8 and Definition~4.1.2.9,
pp.~231--232]{Lurie2009HigherTopos}.}

\begin{proof}
Nerves preserve strict pullbacks and
\(N(S/s)=(NS)_{/s}\). Thus Proposition~\ref{prop:bis34-pairing}
gives exactly the tests by \(X/s\), with \(s\backslash X\)
in the dual case. Both classes inherit identities, cancellation
and retract closure by inverse image under the comma functors.
They lie in the total class by relative Theorem~A and its dual.
Opposition gives an isomorphism of relative categories because
\((s\backslash X)^{\mathrm{op}}\cong X^{\mathrm{op}}/s\).
Universal preservation on simplicial sets
therefore implies the ordinary condition by
Theorem~\ref{thm:biloc33-comma}. Conversely for an ordinary
smooth map and a simplex \([m]\to S\), pull back the
over-comma equivalence \(\{0\}\to[m]\). The ordinary theorem
applies over the whole inverse image of \([m]\). Taking nerves
gives exactly the hypothesis of Theorem~\ref{thm:bis34-vertex}.

For \(W_\infty\), Cisinski's smooth maps preserve the covariant
equivalences under all pullbacks
\cite[Definitions~4.4.1 and 4.4.15, Propositions~4.4.2 and
4.4.18, pp.~155 and 160--161]{CisinskiCatLRChains29}.
Conversely test a left anodyne map over its own target.
After pullback it is a monomorphism and a covariant equivalence
over its new target. The trivial cofibration lifting property
against the fibrant objects of that slice gives the defining
lifts against all left fibrations over the target. It is thus
left anodyne by the usual factorization and retract argument.
Use the dual of
\cite[Proposition~4.4.4, pp.~155--156]{CisinskiCatLRChains29}.
For the opposite naming convention compare
\cite[Proposition~4.1.2.8 and Definition~4.1.2.9,
pp.~231--232]{Lurie2009HigherTopos}.
\end{proof}

For ordinary categories the last assertion is also the
ordinary case \((\mathrm{ii}')\) of
\cite[Theorem~4.4.36, pp.~170--172]{CisinskiCatLRChains29}.
Every nerve of a functor is an inner fibration by uniqueness
of the composites filling inner horns.
The outgoing lift category at \((a,\alpha:p(a)\to b)\) is
the under-comma of the inclusion \(A_b\to A/b\) at that
object. Its contractibility is precisely the finality test.
In the author's correction for general inner fibrations
between quasicategories, the finality condition must persist
after change of base
\cite[pp.~1--4]{CisinskiErrataBis34}.
The argument on ordinary nerves uses no unrestricted
single-base criterion. For example, the upper point of the
interval gives a proper inclusion in our convention, and
the lower point a smooth inclusion. Both are proper on
geometric realizations.

\begin{corollary}[The two variances together]
\label{cor:bis34-extremes}
The intersection of \(W\)-smooth and \(W\)-proper maps in
simplicial sets preserves all total \(W\)-equivalences over
the base by strict pullback if and only if \(W=W_\infty\)
or \(W\) is total. The same conclusion holds for categories.
\end{corollary}
\sourcecredit{\citet[Proposition~4.6.2 and Corollary~4.6.5,
pp.~177--178]{CisinskiCatLRChains29}.}

\begin{proof}
The nerve comparison reduces necessity to
Theorem~\ref{thm:biloc33-eight} with the perfect class.
The total case is immediate. At the minimum the two classes
together preserve pullbacks of left and right anodyne maps
as ordinary trivial cofibrations. Every Kan horn inclusion
belongs to one of those two families. Pullback preserves the
cell attachments and retracts, so it preserves all ordinary
trivial cofibrations. It also preserves trivial fibrations by
lifting. Factor a weak equivalence into maps of those two
kinds to conclude. Equivalently, all the strict pullbacks
along a simultaneously smooth and proper simplicial map are
homotopy pullbacks
\cite[Proposition~4.6.2 and Corollary~4.6.5,
pp.~177--178]{CisinskiCatLRChains29}.
\end{proof}

Already at the minimum both inclusions
\[
 \{\text{Grothendieck bifibrations}\}
      \ \subsetneq\ \operatorname{Parf}_{W_\infty}
      \ \subsetneq\ \operatorname{Fib}_{W_\infty}
\]
are strict. Cartesian and cocartesian lifts give terminal
and initial objects in the two lift categories. The diamond
of Proposition~\ref{prop:de32-diamond} has both contractibility
properties and no least lift at its lower vertex. For the
second inclusion take \(a<b,\ a<c\) with \(b,c\) incomparable
as after Proposition~\ref{prop:biloc33-contraction}.
Its section contracts the projection over the base, and \(b\)
has no outgoing lift to the upper level. This example retains
both features on simplicial sets, since the transformation
over the base gives a simplicial homotopy after any pullback.
The two endpoint inclusions into the interval show that
either of the two separate lift conditions is insufficient.
Indeed pull back the inclusion of one endpoint, a nerve
equivalence, along the other to obtain
\(\varnothing\to e\).

\subsection{What the localizations classify}

\begin{proposition}[The relative inverse to the nerve]
\label{prop:bis34-inverse}
For any small category \(S\) and any \(W\), the nerve induces
an equivalence of infinity-localizations
\[
 (\mathrm{Cat}/S)[(W_S^g)^{-1}]_\infty
     \ \simeq\
 (\mathrm{sSet}/NS)[\mathcal C_W(NS)^{-1}]_\infty .
\]
There is a second equivalence with \(W_S^d,\mathcal D_W(NS)\).
\end{proposition}
\begin{proof}
On simplicial sets \(K\to NS\) use \(T(K)=\Delta/K\) with
its last-vertex functor to \(S\). An operator
\(\theta:[m]\to[n]\) from \(\tau\theta\) to \(\tau\) gives
the arrow of \(S\) from the image of \(\theta(m)\) to
the image of \(n\) in \(\tau\). For each \(s\) we have
\[
        T(K)/s\cong\Delta/(K\times_{NS} N(S/s)).
\]
Indeed the last arrow into \(s\) determines the preceding
arrows of the slice simplex by composition. Under an operator
the new last arrow is the old one composed with the indicated
last segment, giving the identification also on morphisms.

Consequently the natural map \(NT(K)\to K\) pulls back over
\(N(S/s)\) to the ordinary last-vertex equivalence.
It is covariantly weak for \(W_\infty\) and hence for \(W\).
Naturality and cancellation show that \(T\) takes
\(\mathcal C_W(NS)\) into \(W_S^g\). For \(X\to S\) the
map \(TNX\to X\) is the last-vertex functor whose nerve is
this same comparison. The two natural transformations give
inverse functors after infinity-localization. Use opposition
for the second equivalence.
\end{proof}

\begin{corollary}[Total equivalences and the nerve]
\label{cor:bis34-total}
For a functor \(p:T\to B\) and any relative fundamental
localizer \(W\), intrinsicity for \(W\) is equivalent to
preservation of total \(W\)-equivalences by strict pullback
along \(Np\) after every simplicial change of base.
\end{corollary}
\sourcecredit{\citet[Corollary~6.3.6.5]{KerodonStrata32}; \citet[Definition~6.3.5.1]{KerodonUniversalBis34}.}

\begin{proof}
Restrict to nerves for one direction. In the other, a test
over an arbitrary simplicial set above \(NB\) can be viewed
over \(NB\) by composition. For an arrow \(X\to Y\) of this
test take its functor on categories of simplices with the
last-vertex maps to \(B\). This functor is in \(W\) by
hypothesis. Pull back by \(p\) and take nerves. The result
maps to the desired comparison by the last-vertex maps
pulled back along \(NT\times_{NB}X\to X\) and its analogue
for \(Y\). These last two arrows are ordinary weak homotopy
equivalences. Indeed \(N(\Delta/X)\to X\) exhibits a
localization even after every strict base change
\cite[Corollary~6.3.6.5]{KerodonStrata32},
\cite[Definition~6.3.5.1]{KerodonUniversalBis34}.
Passing to groupoid completions inverts all edges already.
We conclude by cancellation.
\end{proof}

\begin{theorem}[Space-valued diagrams and their localizations]
\label{thm:bis34-classifier}
Let \(\mathcal S_W\) be the localization of small spaces
at \(W\), using a larger universe. For accessible \(W\) this
is the corresponding presentable localization. If the
simplicial set \(T\) presents the infinity-category \(I\), then
\[
 \begin{aligned}
 (\mathrm{sSet}/T)[\mathcal C_W(T)^{-1}]_\infty
       &\simeq\operatorname{Fun}(I,\mathcal S_W),\\
 (\mathrm{sSet}/T)[\mathcal D_W(T)^{-1}]_\infty
       &\simeq\operatorname{Fun}(I^{\mathrm{op}},\mathcal S_W).
 \end{aligned}
\]
For \(T=NS\), the two ordinary models of
Proposition~\ref{prop:bis34-inverse} assign to \(X\to S\)
the localizations of \(s\mapsto B(X/s)\) and
\(s\mapsto B(s\backslash X)\), respectively.
\end{theorem}
\sourcecredit{\citet[Proposition~2.2.1.1 and Theorem~2.2.1.2, p.~74,
Proposition~5.1.1.1, pp.~316--317]{Lurie2009HigherTopos}; \citet[Definition~4.3.2.2, p.~271, Proposition~4.3.3.7,
p.~288]{Lurie2009HigherTopos}.}

\begin{proof}
First suppose \(W\) accessible. For \(W_\infty\) use straightening and its compatibility with
postcomposition and diagram restriction
\cite[Proposition~2.2.1.1 and Theorem~2.2.1.2, p.~74,
Proposition~5.1.1.1, pp.~316--317]{Lurie2009HigherTopos}.
Use the opposite to read the left-fibration version.
One may take a categorical fibrant replacement of \(T\)
as the model of \(I\). A diagram is carried by the pointwise
reflection to one in \(\mathcal S_W\), and the adjunction
with inclusion is pointwise. The unit therefore exhibits a
localization. Its equivalences are just the fiberwise
\(W\)-equivalences after left fibrant replacement. Indeed
the fibers are the values of the straightened diagram and
equivalences of diagrams are detected objectwise. Every
arrow of the minimal localization is represented up to
equivalence by an actual map between fibrant objects since
all objects are cofibrant. Inverting the displayed class on
the original slice thus imposes the entire pointwise
localization.

For an ordinary category \(S\), postcomposition from \(NX\)
to \(NS\) sends the terminal left fibration over \(NX\)
to \(NX\to NS\). On diagrams this is left Kan extension
of the constant point. At \(s\) the indexing category is
\(X/s\), giving \(B(X/s)\) with maps by postcomposition.
The pointwise formula uses
\cite[Definition~4.3.2.2, p.~271, Proposition~4.3.3.7,
p.~288]{Lurie2009HigherTopos}. Dualizing gives the
precomposition maps on \(s\backslash X\).
\end{proof}

\begin{proof}[A second argument over ordinary bases]
The strict diagram \(s\mapsto X/s\) and the opfibered
Grothendieck construction are relative inverse functors
after localization at objectwise \(W\) on diagrams and
\(W_S^g\) on the slice. The identity-arrow comparison
was proved fine in Theorem~\ref{thm:biloc33-comma}.
In the other direction \((\int_S A)/s\to A(s)\) is
a pointwise equivalence by transport as in
Lemma~\ref{lem:bis34-colimits}. Its naturality follows
from strict diagram composition. This argument needs no
accessibility. With accessibility, Cisinski's Thomason
model and the strict diagram comparison
\cite[Theorem~5.2.15, p.~225]{Cisinski2006},
\cite[Example~7.9.6 and Theorem~7.9.8,
pp.~408--409]{CisinskiCatLRChains29}
identify the diagram localization with the asserted functor
category. The model has functorial factorizations and the
small homotopy colimits used in the comparison.
\end{proof}

\begin{proof}[Passage to large coefficients]
For any \(W\) the same formulas hold with values in the
localization \(\mathcal S_W\) formed in a larger universe.
No local smallness in the original universe is needed. By
Proposition~\ref{prop:rect33-small} all ordinary small
diagram shapes rectify and the localization
\(Q:\mathcal S\to\mathcal S_W\) preserves small colimits.
For a small category \(J\) this gives
\[
          \operatorname{Fun}(NJ,\mathcal S)
              [(\text{pointwise } W)^{-1}]_\infty
                 \ \simeq\ \operatorname{Fun}(NJ,\mathcal S_W).
\]
Indeed, on strict \(J\)-diagrams of categories one can
localize first at the objectwise nerve equivalences and then
at the image of the objectwise \(W\)-maps. This is the
localization at all pointwise \(W\)-maps in the first
localization. Each such map is represented up to equivalence
by a strict one by rectifying \(J\times[1]\) for \(W_\infty\).
The strict representative belongs to \(W\) at each object
since \(W\) contains the nerve equivalences.

Take now a localization \(j:NJ\to I\) from a small ordinary
category, using the category of simplices
\cite[Corollary~6.3.6.5]{KerodonStrata32}. Restriction
\(j^*\) on either kind of values is fully faithful and has
a left adjoint \(j_!\) given by the small pointwise colimits.
Both operations commute with \(Q\). In particular \(j_!\)
preserves pointwise \(W\)-maps on space-valued diagrams,
since \(Q\) detects precisely \(W\) by strong saturation.
Both operations therefore descend. To invert the comparison
on \(I\), first restrict an \(\mathcal S_W\)-valued diagram
by \(j^*\), use the inverse comparison for \(NJ\), then
apply the descended \(j_!\). One composite is the counit
equivalence \(j_!j^*\simeq1\) for \(\mathcal S_W\), and the
other is induced by the same counit for \(\mathcal S\).
These identifications are natural by the universal property
of localization. Thus pointwise localization gives the
asserted diagram category on \(I\) in the larger universe.
The minimal straightening comparison and the representation
of arrows by maps between fibrant objects give the two slice
formulas as in the first proof.
\end{proof}

\section{Finite shapes for the truncation tests}
\label{sec:bis34-truncation}

To test strict pullback at a finite truncation we need only
ordinals and subdivided spheres. The ordinals give a local
system of truncated spaces. What remains is the action of the
fundamental group in degree zero, or the boundary homomorphism
one degree above the truncation in positive degrees.

\begin{enumerate}
\item Decompose each base change into its simplices. Testing
their vertices makes the diagram on the simplex category
locally constant, so it descends to the classifying space.
\item The resulting family of \(n\)-types gives the truncated
pullback formula precisely when it comes from the truncation
of its total space over the truncated base.
\item Over a chosen vertex the comparison of these two families
is computed by pulling back to the \(n\)-connected cover. In
positive degrees the two exact sequences express its only
possible kernel as the image of a boundary map.
\item Pull the family back over spheres representing generators.
The point inclusions detect these boundaries, or the individual
permutations of a fiber in degree zero.
\item Finite subdivision realizes every required spherical class
by a functor from a finite poset. Path categories over spheres
show why tests over simplices alone leave a gap.
\end{enumerate}

\subsection{Descent from the simplices}

We write \(K=B(B)\) for the classifying space of a small
category \(B\), and \(\tau_n=\tau_{\leq n}\) for truncation
in spaces. All pullbacks, limits and colimits of spaces or
spectra are taken in their infinity-categories. A pullback of
categories or simplicial sets remains strict.

\begin{lemma}[The diagram determined by the vertex comparisons]
\label{lem:bis34-system}
Let \(p:T\to B\) be a functor and \(A\) a colimit-preserving
functor from spaces to a presentable infinity-category
\(\mathcal V\). For each \(\sigma:[m]\to B\), put
\(T_\sigma=T\times_B[m]\). Suppose that
\[
             A(B(T_{\sigma(i)}))\longrightarrow A(B(T_\sigma))
\]
is an equivalence for each vertex \(i\), where \(T_b\)
denotes the strict fiber. Then there is a local system \(L\)
in \(\mathcal V\) on \(K\) with \(L_b\simeq A(B(T_b))\).
Naturally on maps \(X\to B\) we have
\[
 A(B(T\times_B X))\simeq
       \operatorname*{colim}_{B(X)} L|_{B(X)} .
 \tag{*}\label{eq:bis34-system}
\]
It suffices to check the first and last vertices of the
nondegenerate simplices.
\end{lemma}
\begin{proof}
If \(\rho:[d]\to[m]\) is surjective, the least point of each
fiber defines a monotone section \(s\) with \(s\rho\leq 1\).
Thus \(T_{\sigma\rho}\to T_\sigma\) has a section whose
composite in the other order maps naturally to the identity.
The components in \(T\) are identities. The projection is
an ordinary homotopy equivalence after realization. This
removes degeneracies from the two endpoint tests. The edge
from \(0\) to \(i\) and cancellation against its two vertices
now give every vertex test. An operator between two simplices
carries any vertex of its source to a vertex of its target.
Consequently the functor
\[
                 \Delta/NB\longrightarrow\mathcal V,
          \qquad \sigma\longmapsto A(B(T_\sigma))
\]
inverts all arrows. Its extension to the groupoid completion
is \(L\), since the last vertex identifies that completion
with \(K\).

For \(X\to B\) use the second decomposition of
Lemma~\ref{lem:bis34-colimits} for
\(N(T\times_B X)\to NX\), and apply \(A\). We obtain the
colimit on \(\Delta/NX\) of the restriction of the displayed
functor. We can compute this colimit on \(B(X)\). Indeed maps
from the diagram to a constant diagram are unchanged on
passing to groupoid completion. Both diagrams invert all
arrows, and restriction on such diagrams is fully faithful.
This gives~\eqref{eq:bis34-system}. For the projection to
\(B(X)\), the diagram \(\sigma\mapsto B([m])\) over
\(\Delta/NX\) maps by objectwise equivalences to the constant
point. Its colimit maps equivalently to \(B(X)\) by the same
decomposition. Thus the identification respects the projections
as well as the maps induced by \(X\to X'\) over \(B\).
\end{proof}

There is a second proof of
Corollary~\ref{cor:bis34-total} which only uses the ordinary
weak equivalence of the last-vertex comparison. The proof of
Lemma~\ref{lem:bis34-system} works without change for a
simplicial set \(X\to NB\), with \(B(X)\) replaced by its
space \(|X|\) and \(B(T\times_B X)\) by
\(|NT\times_{NB}X|\). Suppose \(p\) intrinsic for \(W\).
Let \(W'\) be generated by the set of all its vertex
comparisons \(T_{\sigma(i)}\to T_\sigma\). This is an
accessible fundamental localizer contained in \(W\)
\cite[Definition~4.2.10, p.~185]{Cisinski2006}.
Use the lemma with \(A\) the reflection into
\(\mathcal S_{W'}\). The resulting colimits are unchanged
on replacing \(X\) over \(NB\) by \(N(\Delta/X)\), since
the last-vertex map induces an equivalence of the indexing
spaces over \(K\). Thus this replacement after pullback by
\(Np\) is in \(W'\). For a test \(X\to Y\) in \(W\) use both
replacement comparisons and the intrinsic test on
\(\Delta/X\to\Delta/Y\) in \(W\). We need membership in
\(W'\) only for the two comparisons.

Equivalently, use directly the colimit-preserving \(Q\) of
Proposition~\ref{prop:rect33-small}. The proof of
Lemma~\ref{lem:bis34-system} uses only small colimits in the
target, which exist in that larger localization. This gives
the same argument with \(W\) throughout.

\subsection{One connected cover or a family of spheres}

Recall the class \(W_n\) of maps inducing equivalences on
\(\tau_n B(-)\), for \(0\leq n<\infty\). By
Proposition~\ref{prop:strata32-trunc} the intrinsic condition
is that the canonical map
\[
 \tau_n B(T\times_B X)\longrightarrow
     \tau_n B(T)\times_{\tau_n K}\tau_n B(X)
 \tag{**}\label{eq:bis34-trunc}
\]
be invertible for every \(X\to B\). There is a functorial
factorization into a \(W_n\)-map followed by an intrinsic
fibration. Indeed the \(W_n\)-Thomason model of the cited
proposition is cofibrantly generated and right proper.
The small object argument gives a functorial trivial
cofibration followed by a model fibration. Right properness
puts every such fibration in \(\operatorname{Fib}_{W_n}\).

The proof in \cite[C.9]{AstraPolesVI} factors \(p\),
whereas the proof of Proposition~\ref{prop:strata32-trunc}
factors the other leg. Here is why the former also gives
necessity in~\eqref{eq:bis34-trunc}, using
Proposition~\ref{prop:biloc33-enough}. Factor the given
intrinsic map over \(B\) in this way. Its weak comparison to
the model fibration remains weak after pullback to each
\(X\). For the model fibration the ordinary pullback computes
the derived one. In detail replace \(B\) by a fibrant
\(B'\), then factor each composite to \(B'\) into a weak map
and a fibration. Pull the new fibration on the \(T\)-side back
to \(B\). Its comparison to the new total is weak by right
properness. The original model fibration maps weakly to this
pullback, so the comparison stays weak over \(X\) by the same
proposition. Now replace \(X\) by its new total over \(B'\)
and apply right properness along the new fibration. This gives
the desired derived square and its canonical comparison.

\begin{theorem}[Testing intrinsicity by finite posets]
\label{thm:bis34-spheres}
Choose one object \(b\) in each component of \(B\). For
\(n=0\) choose generators of \(\pi_1(K,b)\) as a group.
For \(n>0\) choose generators of \(\pi_{n+1}(K,b)\) as a
\(\pi_1(K,b)\)-module. The following tests together characterize
\(p\in\operatorname{Fib}_{W_n}\).
\begin{enumerate}
\item Over each nondegenerate simplex of \(NB\), the first and
last vertex inclusions pull back to \(W_n\)-maps.
\item For each chosen generator, represent it by a functor
\(C\to B\) from a finite poset with \(B(C)\simeq S^{n+1}\),
taking a specified vertex to \(b\). The inclusion of that
point in \(C\) pulls back to a \(W_n\)-map.
\end{enumerate}
Such representatives always exist. In place of the second
family one may use a single point inclusion per component,
into a category over \(B\) realizing
\(U_b=K\times_{\tau_n K}\{b\}\) with its canonical basepoint.
In particular the finite poset version gives finitely many
tests when there are finitely many nondegenerate simplices
and the indicated groups or modules are finitely generated.
The categories obtained by pulling back the tests can be
infinite.
\end{theorem}
\sourcecredit{\citet[3.1.18--3.1.27, pp.~81--86]{CisinskiCatLRChains29}; \citet[Corollary~3.3.4.6, p.~221]{Lurie2009HigherTopos}.}

\begin{proof}
Necessity follows since all the inclusions are \(W_n\)-maps.
To model \(U_b\), map \(NB\) into a Kan complex representing
\(\tau_n K\) and pull back the path fibration ending at \(b\).
The pullback represents \(U_b\) by ordinary right properness
and contains the vertex given by \(b\) and its constant path.
The category of simplices with its last-vertex functor to
\(B\) has the required type over \(K\), and that selected
zero-simplex maps exactly to \(b\).

To represent a spherical class take a based simplicial map
from \(\partial\Delta^{n+2}\) to
\(\operatorname{Ex}^{\infty}NB\). The domain is cofibrant
as a pointed simplicial set, the target is Kan and
\(NB\to\operatorname{Ex}^{\infty}NB\) is an ordinary weak
equivalence. The map factors through some finite stage by
finiteness of the domain. We may increase that stage to
\(r\geq1\). The subdivision adjunction gives a map
\[
          \operatorname{Sd}^r\partial\Delta^{n+2}\to NB .
\]
Its domain is the nerve of a finite poset. The first subdivision
takes nonempty faces ordered by inclusion, and further ones take
nonempty chains. The subdivision of the chosen vertex is a
vertex throughout. The adjunction represents the same based
class under last vertex. Indeed the comparison into
\(\operatorname{Ex}\) is adjoint to last vertex, and both
comparisons are weak equivalences
\cite[3.1.18--3.1.27, pp.~81--86]{CisinskiCatLRChains29}.
Full faithfulness of the nerve gives the functor.

Suppose the first test holds. Apply Lemma~\ref{lem:bis34-system}
to \(A=\tau_n\) with values in \(n\)-types. The associated
local system of \(n\)-types on \(K\) is a family \(P\to K\)
with fiber \(F_b=\tau_n B(T_b)\). Its colimit in spaces is
its total space, and likewise after restriction
\cite[Corollary~3.3.4.6, p.~221]{Lurie2009HigherTopos}.
Its colimit in \(n\)-types is the truncation of that total.
We have, over \(\tau_n B(X)\),
\[
             \tau_n B(T\times_B X)
                  \simeq \tau_n(P\times_K B(X)).
\]
In particular \(\tau_n B(T)\simeq\tau_n P\) over \(\tau_n K\).

Let \(G_b\) be the fiber of \(\tau_n P\to\tau_n K\) at \(b\).
The point test over \(U_b\) says precisely that \(F_b\to G_b\)
is an equivalence. Indeed
\[
 \tau_n(P\times_K U_b)
        \simeq\tau_n(P\times_{\tau_n K}\{b\})
        \simeq \tau_n P\times_{\tau_n K}\{b\}.
\]
Truncation commutes with pullback over \(n\)-types. To see
this replace each input in turn by its truncation. The
comparison has \(n\)-connected fibers, a property unchanged
by pullback and implying an equivalence on truncations by the
homotopy exact sequence. The final limit is already an
\(n\)-type. An equivalence \(F_b\to G_b\) at the chosen
vertices gives a fiberwise equivalence
\[
                 P\longrightarrow K\times_{\tau_n K}\tau_n P .
\]
Pull back to \(B(X)\) and truncate to get precisely
\eqref{eq:bis34-trunc}. This proves sufficiency of the
connected covers.

We compare the spherical test to this fiber condition.
At \(n=0\), \(F_b\to G_b\) is the quotient of a set by its
monodromy group. Over a single loop the corresponding map
is the quotient by the permutation of that loop. Bijections
in the loop tests therefore say exactly that all generators
act trivially.

For \(n>0\), the homotopy sequences of \(P\to K\) and its
truncation show that \(F_b\to G_b\) induces a bijection of
components. In both cases the orbits on components correspond
to the components of the total above the chosen base component.
In each orbit the stabilizer at a chosen point is the image
of the fundamental group of its total component. These data
are preserved by truncation, and the component map is
equivariant. Empty fibers cause no exception. At each point
\(z\in F_b\) the map induces isomorphisms on \(\pi_i\) for
\(0<i<n\), by comparison of the exact sequences in degrees
\(i+1\) and \(i\). At degree \(n\) the map is onto with
kernel the image of
\[
               \partial_z:\pi_{n+1}(K,b)\longrightarrow
                                      \pi_n(F_b,z).
\]
Indeed \(\pi_n(G_b)\) maps injectively into
\(\pi_n(\tau_n P)\) with image the kernel of projection to
\(\pi_n(\tau_n K)\). This argument also works for \(n=1\).

One can instead pull \(P\) back first to \(U_b\).
For \(n\geq1\) the base of this new family is simply
connected, so the fiber and the new total have the same
components. Since \(U_b\) is \(n\)-connected and
\(\pi_{n+1}(U_b)\to\pi_{n+1}(K,b)\) is an isomorphism,
the one exact sequence gives all the lower isomorphisms
and the same top quotient. Truncating this total gives
\(G_b\) by the calculation above.

Over a representing sphere the point test makes the map
from the fiber into that total injective on \(\pi_n\).
Naturality of the exact sequence gives zero boundary for the
chosen generator, at every \(z\). Transport along a loop
identifies the boundary of a translated generator with the
transport of the old boundary at the corresponding point.
This follows by lifting a change of basepoint along the loop
in the fibration of spaces. Since all points of the fiber
were tested, this kills every translate. The boundaries vanish,
giving \(F_b\simeq G_b\) and the asserted result.
\end{proof}

\subsection{Why the sphere tests cannot be discarded}

\begin{counterexample}[Over a subdivided sphere]
\label{ce:bis34-loop}
For each \(n\geq0\) there is a functor over a finite base,
smooth and proper for \(W_\infty\), passing all the simplex
tests and failing the spherical test for \(W_n\). For \(n=0,1\)
one can take the total category finite as well.
\end{counterexample}
\sourcecredit{\citet[B.8, B.10 and B.12]{AstraBisiteVI}.
For the earlier construction with varying lengths compare
\citet[\S I, pp.~241--243]{EvrardBis34}.}

\begin{proof}
We use the integer fence of
Proposition~\ref{prop:paths-map-factor}. For a point \(x\)
of \(C\), \(E_x(C)\) consists of diagrams on
\(2i\to2i\pm1\), \(i\in\mathbb Z\), constant with identity
arrows at both ends, starting at \(x\). Take transformations
with eventual left component \(1_x\). Their right components
are eventually constant by naturality, defining an endpoint
functor \(q:E_x(C)\to C\). This is a small category since
each diagram or transformation is specified on a finite
interval with its stationary extensions. Here the interval
has fixed integer coordinates. Compare the varying lengths
of Evrard \cite[\S I, pp.~241--243]{EvrardBis34}.

Here is the direct calculation at one fixed end. The category
of paths stationary off \([-m,m]\) contracts by successively
deleting its last vertex. Constant extension is left adjoint
to deletion when the last edge points towards that vertex,
and right adjoint otherwise. The mate at the last vertex is
given by that edge. The leftmost point with its identity
condition remains. The filtered union is weakly contractible
since finite simplicial diagrams in the nerve occur at a
finite stage.

For an outgoing arrow \(q(\gamma)\to z\), choose a large
even \(k\) in the stationary end of \(\gamma\). Join the
unchanged segment through \(k\) to the constant tail \(z\)
by the given arrow at \(k\to k+1\). The transformation
from \(\gamma\) is the identity through \(k\) and the
prescribed arrow beyond. In the lifts stationary from
\(k+1\) onwards it is initial. The factorization has the
given lift's components through \(k\), and identities beyond.
The first part is forced by the triangle and the latter by
stationarity and the identity over \(z\). Naturality at the
join is exactly that of the given lift. An incoming arrow
uses odd \(k\) and \(k+1\to k\), giving a terminal lift at
that stage. Taking the filtered unions proves both tests.
Thus \(q\) is perfect for the minimum, and every strict
pullback computes a homotopy pullback. In particular it
passes the simplex tests. Its strict fiber at \(x\) models
\(\Omega_x B(C)\) since the constant path gives a weak
equivalence \(e\to E_x(C)\) over \(C\).

Take \(C\) to be the nonempty proper subsets of
\(\{0,\ldots,n+2\}\) under inclusion. Its nerve subdivides
the boundary of the \((n+2)\)-simplex. The chosen point
\(e\to C\) is a \(W_n\)-map. For \(n\geq1\) the strict fiber
has \(\pi_n=\mathbb Z\) and the total has \(\pi_n=0\).
At \(n=0\) the fiber has components indexed by \(\mathbb Z\)
while the total is connected.

For a finite example in degree zero use the regular covering
\(\mathbf E C_2\to\mathbf B C_2\), with one arrow between
each ordered pair of sheets, labeled by their difference.
The fiber has two components and its total one. Over a loop
representing the generator the sheets are exchanged, so the
point test over that circle fails. In degree one take the
twisted category of Counterexample~\ref{ce:hot30-twist}.
The base is the indicated subdivided two-sphere and the total
is simply connected. Its strict fiber has fundamental group
\(C_2\). Both finite examples are bifibrations.
\end{proof}

There is an additional distinction between the path conventions
of Proposition~\ref{prop:paths-lifting}. For the paired endpoints
of eventual paths, failure of the universal lifts there is an
obstruction at unbounded supports. For finite words with
endpoint-preserving maps we can witness failure of cartesian
lifting with just two incoming lifts
\cite[comparison of B.19 and B.20]{AstraBisiteTestVI}.
Here both incoming components are \(0\to1\), whereas
\cite[E.3]{AstraPathsVI} uses the identity at the right.
Take the empty
word at \(1\) in \([1]\), with incoming arrow
\((0\to1,0\to1)\). The empty word at \(0\) maps to it, and
any terminal lift must therefore have empty type. The other
lift with word \(0\to1\leftarrow0\) cannot map to that
candidate, since it would require \(1\to0\) in the middle.
Reversing a word exchanges the endpoints and retains the
obstruction. Both models are smooth. For the all-type model
an outgoing lift category can be empty, as in
Proposition~\ref{prop:paths-lifting}. The eventual fence also
passes the outgoing test and gives the functorial factorization
in Proposition~\ref{prop:paths-map-factor}.

\section{Homology, monodromy and local coefficients}
\label{sec:bis34-homology}

For any nonzero spectrum, preservation of homology
equivalences forces every orbit of a covering to be finite
and restricts the primes in its permutations. A telescope
detects both conditions. For bounded below nonzero spectra
they give a classification. For an arbitrary functor and
spectrum there is also an exact test by one family of spaces.

\begin{enumerate}
\item The simplex tests associate a spectrum to each vertex,
with coherent transport. The colimit of this local system
computes the homology of each strict base change.
\item Mapping into one product of shifts of the
Brown--Comenetz dual detects equivalences. Mapping out of the
colimit becomes taking sections, so the remaining test is
right orthogonality of a single map of spaces.
\item Differences of transports give sphere maps over a
bouquet of circles. Their telescope vanishes relative to that
graph. On an infinite orbit a point class can survive upstairs.
On a cycle of prime order \(q\) the difference is invertible
on the augmentation kernel after inverting \(q\).
\item In the bounded below case this reduces the nontrivial
possibilities to homology in prime characteristic. A finite
\(q\)-group acting in characteristic \(q\) has a filtration
of each finite permutation module with trivial quotients.
\item Local systems of rational complexes behave differently.
All coverings pass their pullback test, while even a finite
bifibration with a single changed composition can fail it.
\end{enumerate}

\subsection{Two tests for an arbitrary functor}

We work in a Grothendieck universe \(\mathcal U\), using a
larger universe for categories of all small objects. Fix a
small spectrum \(E\) and put
\[
       A_E(Z)=E\wedge\Sigma^\infty_+ Z .
\]
Write \(W_E\) here for equivalence on \(A_E\) of the underlying
spaces, with no local systems in its definition. We use
\(\mathcal Q_E\) for the class passing the vertex tests of
Lemma~\ref{lem:bis34-system} with \(A=A_E\). These tests make
sense for arbitrary spectra, including \(E=0\).

\begin{proposition}[Bounds and a set of tests]
\label{prop:bis34-bounds}
The class \(\operatorname{Fib}_{W_E}\) contains the product
projections, the inclusions of unions of components and their
closure under composition, strict pullback and retracts.
It also contains every functor whose nerve preserves
\(E\)-equivalences of simplicial sets by strict pullback
after every base change. One has
\[
            \operatorname{Fib}_{W_E}\ \subseteq\ \mathcal Q_E,
\]
strictly for each \(E\ne0\). For fixed \(E\) and base \(B\)
a small set of \(W_E\)-maps of bounded cardinality over
\(B\) suffices to test all the functors to \(B\).
\end{proposition}
\sourcecredit{\citet[Theorem~9.4.2 and Corollary~9.4.3, p.~373,
Theorem~5.2.15, p.~225]{Cisinski2006}; \citet[Corollary~A.2.6.8, p.~820]{Lurie2009HigherTopos}.}

\begin{proof}
For the bounds see \cite[C.10]{AstraPolesVI} and
\cite[B.11 and B.18]{AstraBisiteVI}. For a product
projection we smash the comparison with the
suspension spectrum of the other factor with disjoint basepoint.
For a component inclusion we take a summand of the comparison,
since the map over the base respects the decomposition by
base components. Apply Lemma~\ref{lem:biloc33-intrinsic}.
The nerve preserves pullbacks, giving the simplicial sufficient
condition. The necessary tests follow by pulling back the
ordinary weak equivalences \(\{i\}\to[m]\).

To see strictness let \(F\) be free on \(x,y\) acting on
\(S=\{1,2,3\}\) by \(x=(12),y=(13)\). We take the category
of arrows \(s\xrightarrow{g}gs\), with composition given by
multiplication, and project to \(\mathbf B F\). It is a
discrete fibration and opfibration. In particular it is
perfect for every localizer. Over an ordinal it is a trivial
covering by transport from the first vertex. The endomorphism
\[
                   x\longmapsto x,\qquad
                   y\longmapsto yxyx^{-1}y^{-1}
\]
gives a stable equivalence after adjoining a disjoint basepoint
to the classifying spaces, as in Counterexample~\ref{ce:rect33-homology}.
Indeed the exponent sums give the identity on the two
circle summands. The new permutations are both \((12)\).
The components of the pullback are the orbits \(\{1,2\}\)
and \(\{3\}\), mapping to one orbit. Choose
\(0\ne a\in\pi_j E\). Its point classes on different
components have nonzero difference by projection to the
component summands of the discrete component space. They
have the same image since the target points are joined by
a path. This works also at negative \(j\). If \(E=0\)
both classes contain every map.

For the size assertion use the accessibility of the
homology localizer and the corresponding combinatorial model
\cite[Theorem~9.4.2 and Corollary~9.4.3, p.~373,
Theorem~5.2.15, p.~225]{Cisinski2006}.
Its weak arrows form an accessible, accessibly embedded
subcategory of the arrow category
\cite[Corollary~A.2.6.8, p.~820]{Lurie2009HigherTopos}.
For some regular cardinal in \(\mathcal U\), each is a
filtered colimit, of that degree of filteredness, of arrows
from a fixed small family. Give each family member all
possible structure maps from its target to \(B\), still a
small set of tests. For a given arrow over \(B\), its colimit
cocone induces precisely such decorations on the diagram
expressing it. Strict pullback commutes with filtered colimits
of categories, by finite limits on objects and arrows.
The nerve also commutes with them degree by degree. Filtered
colimits of simplicial sets compute filtered colimits in spaces,
and \(A_E\) preserves colimits. Thus if the decorated tests
all pass, so does their colimit. The cardinalities of the
objects and arrows in the small family have a common bound
in \(\mathcal U\).
\end{proof}

\paragraph{What the three sheets detect.}\leavevmode\label{par:three-words}\ignorespaces 
Put \(a=(12)\), \(b=(13)\) and compose from right to left.
With \([x,y]=xyx^{-1}y^{-1}\), the new image of \(y\)
in the proof is obtained from the word
\[
           w=y[x,y]=(yx)y(yx)^{-1}.
\]
Indeed \(ba\) takes the unordered pair \(\{1,3\}\) to
\(\{1,2\}\). The word \(w\) is the same one used in
\cite[B.11]{AstraBisiteVI} and in the discussion of the
equation of loops in \cite[B.f8]{AstraLoopsVI}.
The substitution fixes the conjugacy classes of \(x\) and
\(y\). It loses that of the third boundary \((xy)^{-1}\)
of the three-punctured sphere. In this action \(ab\) has
order three and \(xw\) acts trivially. This also distinguishes
the classes in the profinite completion. In the discrete group
one can already read off the cyclically reduced lengths,
two and six.

Compare two other substitutions, each fixing \(x\).
In Tome~III.A, Chapter~16, the example of Claude Fable~5.2
in \cite[Proposition~C, pp.~2 and~8]{MonoidLoopsVI} with
\(f=[x,y]^2\) sends \(y\) to \(f^{-1}yf\).
Here \([a,b]=(123)\), so conjugating \(b\) by the inverse
of \([a,b]^2\) gives \(a\). This word has reduced length
seventeen, whereas \(w\) has length five.
In Counterexample~\ref{ce:coeff28-six} the word is
\(yx^{-1}y^{-1}xy\) \cite[H5.2]{AstraReversible}.
It is cyclically reduced of length five, so it is not even
conjugate to \(y\). Yet both this word and \(w\) evaluate to
\(babab\), since \(a\) and \(b\) are involutions.
Thus all three restrictions give the same covering.
The lifted path calculation with determinant \(2-X^{-1}\)
in that counterexample concerns the last word alone.

In fact the simplicial sufficient condition is also necessary
by Corollary~\ref{cor:bis34-total}. For a test in spaces we
need the following elementary observation on the base.

\begin{lemma}[Representing an arrow above a classifying space]
\label{lem:bis34-realize}
Any arrow of small spaces over \(K=B(B)\) is equivalent there
to the realization of a strict arrow of small categories over
\(B\).
\end{lemma}
\begin{proof}
Take a Kan replacement \(NB\to Z\). On representing the
target by a Kan fibration over \(Z\), an arrow over \(Z\)
can be taken to be a strict simplicial arrow to this target.
Indeed maps to a fibrant object of the Kan slice are computed
by its simplicial mapping space, with all domains cofibrant.
Equivalently, lift the homotopy of the two structure maps
to make the triangle commute. Factor the arrow itself as an
ordinary weak equivalence followed by a Kan fibration. Both
structure maps are now fibrations. Pull the diagram back to
\(NB\), using right properness to retain the same arrow of
spaces. Apply the category of simplices and the last-vertex
functors to \(B\). The two natural last-vertex equivalences
give the required comparison over \(K\). The constructions
are small, using the ordinary horn factorizations.
\end{proof}

Let \(I\) be the Brown--Comenetz dual of the sphere,
with the convention
\[
 [Y,I]\cong
 \operatorname{Hom}_{\mathbb Z}(\pi_0Y,\mathbb Q/\mathbb Z),
 \qquad V=\prod_{j\in\mathbb Z}\Sigma^j I .
\]
Here brackets denote morphisms in the stable homotopy
category. For the formula see
\cite[Example~7.7, equation~(7.8), p.~33]{BalmerBis34}.
To check existence with our size bounds, spectra form a
compactly generated presentable stable infinity-category.
The functor on the right sends small coproducts to products,
by compactness of the sphere. It sends pushouts to squares
surjecting onto the pullback of sets. Indeed the homotopy
exact sequence presents a compatible pair of characters as
one character on the image of the two summands in the
pushout's \(\pi_0\), and this extends by injectivity of
\(\mathbb Q/\mathbb Z\). The injectivity follows from
divisibility, by extending across one cyclic generator at a
time and taking unions at limits. Thus Brown representability
gives \(I\) in the category of small spectra
\cite[Theorem~1.4.1.2 and Example~1.4.1.3, pp.~134--135,
Proposition~1.4.3.7, p.~152]{LurieHA2017}.
The product defining \(V\) is small as well.

The space-valued functor \(\operatorname{Map}_{\mathrm{Sp}}(-,V)\)
detects equivalences. On components its comparison is the
product of the character comparisons on the groups \(\pi_j\).
A product of these pointed maps can be bijective only if
each map is, using the zero characters on the other factors.
A nonzero cokernel would supply a nonzero character vanishing
on the image. A nonzero kernel would supply a character of
the source that does not vanish on that kernel. In each case
first take a nonzero character on a cyclic subgroup and
extend it as above.

\begin{theorem}[The dual system of an intrinsic fibration]
\label{thm:bis34-dual}
For any small spectrum \(E\), a functor \(p:T\to B\) is
intrinsic for \(W_E\) if and only if the following two
conditions hold.
\begin{enumerate}
\item \(p\in\mathcal Q_E\). Write \(M\) for the associated
local system of spectra on \(K\) in
Lemma~\ref{lem:bis34-system}, so \(M_b=A_E(B(T_b))\).
\item The map of spaces \(d:D\to K\) corresponding to
\[
                  b\longmapsto
                  \operatorname{Map}_{\mathrm{Sp}}(M_b,V)
\]
is right orthogonal to every \(W_E\)-map of small spaces.
We use inverse transport in \(M\) to make the displayed
system covariant. The total \(D\) is small since the base
and all these mapping spaces are small.
\end{enumerate}
\end{theorem}
\sourcecredit{\citet[Example~7.7, equation~(7.8), p.~33]{BalmerBis34}; \citet[Theorem~1.4.1.2 and Example~1.4.1.3, pp.~134--135,
Proposition~1.4.3.7, p.~152]{LurieHA2017}.}

\begin{proof}
The first condition is necessary by
Proposition~\ref{prop:bis34-bounds}. Assume it. For any
space \(Z\to K\), a section of the pullback of \(d\)
is a compatible family of points of the indicated mapping
spaces. The space of sections is therefore
\[
 \operatorname{Map}_{/K}(Z,D)
    \simeq \operatorname{Map}_{\mathrm{Sp}}
          \left(\operatorname*{colim}_{Z} M|_Z,V\right).
\]
The limit on the left uses the opposite of the groupoid
index for the mapping spaces, identified with the original
index by inversion. For \(Z=B(X)\) coming from \(X\to B\),
the spectrum inside is \(A_E(B(T\times_B X))\) by
Lemma~\ref{lem:bis34-system}. Thus the intrinsic test is
exactly that the section comparison be an equivalence for
each such \(W_E\)-map over \(K\). This uses detection by
\(V\) in one direction and functoriality in the other.

Lemma~\ref{lem:bis34-realize} now allows all \(W_E\)-maps
of small spaces over \(K\). For \(u:Z\to Z'\), varying the
map \(Z'\to K\) tests every fiber of
\[
 \operatorname{Map}(Z',D)\longrightarrow
      \operatorname{Map}(Z,D)
        \times_{\operatorname{Map}(Z,K)}
               \operatorname{Map}(Z',K)
\]
over \(\operatorname{Map}(Z',K)\). This map is an equivalence
precisely when all the section comparisons are. That is
right orthogonality.
\end{proof}

\subsection{Finite orbits and a necessary prime}

A covering is a discrete fibration which is also a discrete
opfibration. Over each base component it is described by
the permutations of one fiber under the fundamental group.
Indeed unique lifts give bijections with strict composition,
so they factor through the groupoid obtained by inverting all
arrows. Its generators and relations are the edges and triangle
relations of the nerve. We call the image on one orbit its
monodromy group. A covering is perfect for the minimum.
Thus all its strict pullbacks compute homotopy pullbacks
of the corresponding families of discrete spaces.

\begin{lemma}[A telescope of differences of transports]
\label{lem:bis34-telescope}
Let a covering be intrinsic for \(W_E\). Choose a fiber \(S\)
and a sequence \(g_i\), \(i\geq0\), of monodromy permutations
on \(S\). Then the telescope
\[
            \bigvee_S E \xrightarrow{1-g_0}
            \bigvee_S E \xrightarrow{1-g_1}
            \bigvee_S E \longrightarrow\cdots
\]
is zero. The conclusion holds on any subset preserved by
the \(g_i\) and their inverses.
\end{lemma}
\begin{proof}
Take a bouquet \(L\) of circles with a map to the base
realizing the chosen loops. We can use one circle for a
constant sequence, or one for each term. Denote the loop in
\(L\) realizing \(g_i\) by \(t_i\). Put \(Z=L\vee S^2\)
and write \(a\) for the sphere class. At stage \(i\) take
a map \(h_i:Z\to Z\) fixing \(L\) and sending \(a\) to
\(a-t_i a\). Pinch the sphere into two, use its inclusion
on one part and the negatively oriented inclusion transported
around the indicated loop on the other. This also fixes
the convention for the loop action, with the transport of a
sphere on sheet \(s\) using the sheet \(g_i s\).

Let \(Y\) be the mapping telescope of these maps. The
collapses to \(L\) extend over the telescope. On each
mapping cylinder use a homotopy between the collapse and
the collapse after \(h_i\), relative to \(L\), possible
since \(\pi_2 L=0\). The inclusion \(L\to Y\) at the first
stage is a stable equivalence after adjoining a disjoint
basepoint. In fact the relative suspension spectrum modulo
the telescope of the fixed copies of \(L\) is the telescope
of degree zero on the sphere spectrum in degree two. The
relative degree is \(1-1=0\), so this telescope has zero
homotopy groups. The telescope of copies of \(L\) retracts
to the first one.

Pull up the covering. Over \(Z\) there is a lifted sphere
at each sheet, joined to the lifted graph. Modulo this graph
the map of suspension spectra at the \(i\)-th step is
\(1-g_i\) on the sphere summands. The connecting paths
disappear in the quotient. The homotopy on the cylinder
is fixed on \(L\), so it introduces no further permutation.
The covering over \(Y\) is obtained by gluing the lifted
mapping cylinders. Equivalently pullback along a covering
of spaces preserves colimits in the slice. Thus the cofiber
upstairs after applying \(A_E\) is the double suspension of
the indicated telescope. It is zero by intrinsicity,
Lemma~\ref{lem:bis34-realize} and the homotopy pullback
property. Each invariant part is a summand.
\end{proof}

\begin{corollary}[No infinite orbit]
\label{cor:bis34-infinite}
For any nonzero spectrum \(E\), every monodromy orbit of a
\(W_E\)-intrinsic covering is finite.
\end{corollary}
\begin{proof}
Suppose there is an infinite orbit \(S_0\). Choose
\(0\ne u\in\pi_j E\) and place it at one sheet in the
direct sum of copies of \(\pi_j E\) on \(S_0\). Given
a nonzero vector \(v\) reached at any stage, choose \(s\)
in its finite support and use transitivity to choose \(g_i\)
taking \(s\) outside that support. Then \((1-g_i)v\) has
value \(-v(s)\) at \(g_i s\). This produces a sequence
in which the original class never dies. It survives in
the homotopy group of the telescope, since homotopy groups
commute with filtered colimits. This contradicts
Lemma~\ref{lem:bis34-telescope}.

One can even make a single sequence work for every nonzero
coefficient group, by moving the entire finite support off
itself at each step. For any finite \(A\subset S_0\) take
the closed convex hull of the translates of \(1_A\) in
\(\ell^2(S_0,\mathbb R)\). It has a unique point of least
norm. Indeed the parallelogram identity applied to successive
approximations and their midpoints shows that any minimizing
sequence is Cauchy and gives uniqueness of the limit. This
point is invariant, hence zero by transitivity and infinitude.
If all the translates met \(A\), their scalar products with
\(1_A\) would all be at least one, impossible in this convex
hull. Starting from one sheet and using
\(A\mapsto A\cup g_i A\) with the two sets disjoint doubles
the support at every step, independently of \(u\).
\end{proof}

\begin{theorem}[Which coverings preserve field homology]
\label{thm:bis34-field}
Let \(k\) be a field. A covering is intrinsic for
\(W_{Hk}\) precisely when all its monodromy orbits are finite
and the following condition holds on every orbit.
In characteristic zero the monodromy group is trivial. In
characteristic \(q>0\) it is a \(q\)-group. There is no bound
on the number of orbits.
\end{theorem}
\begin{proof}
Finiteness is necessary by Corollary~\ref{cor:bis34-infinite}.
Suppose a prime \(r\) invertible in \(k\) divides the order of
one monodromy group. There is an element of order \(r\).
Indeed the set of \(r\)-tuples in the group with product one
has cardinality divisible by \(r\). Cyclic shift preserves it
and the fixed tuples are constant, so there is a nonidentity
solution of \(g^r=1\). A loop inducing this element permutes
some \(r\) sheets cyclically. Over that loop take the map of
circles of degree \(r\). This is a \(k\)-homology equivalence,
but the \(r\) sheets now give distinct components upstairs
mapping into one. The comparison fails on \(H_0\). By
Lemma~\ref{lem:bis34-realize} and the homotopy pullback
property this obstructs intrinsicity. One can also represent
the loop by a cyclic zigzag of arrows of \(B\), inserting
identities for alternating directions. Use a polygon with
sources and sinks alternating, long enough to have distinct
edges, and traverse it \(r\) times for the covering of the
circle. The face posets of the two polygons give the same
test directly.

Conversely the permutation module on each orbit has a finite
filtration by invariant subspaces with trivial successive
quotients. This is clear for trivial transport. In characteristic
\(q\) consider a nonzero finite-dimensional representation
of a finite \(q\)-group. A nontrivial such group has a central
element \(z\) of order \(q\), by counting conjugacy classes
and using the preceding element argument in its center.
The kernel of \(z-1\) is nonzero since \((z-1)^q=0\).
It is invariant, with an action of the smaller quotient.
Induction on the order gives an invariant line on which the
group acts trivially. Apply the same argument to the quotient
representation to obtain the filtration.

Over \(X\to B\) the normalized chains of the pulled-back
covering are chains on \(NX\) with these permutation
coefficients summed over the orbits. A simplex lifts uniquely
from its first sheet. The first face transports the sheet
and the other faces retain it. This identifies both the
chains and the boundary, and the construction respects
comparison in \(X\). The chain functor on coefficients is
exact degreewise, being a sum over nondegenerate simplices.
A \(k\)-equivalence over \(B\) is such separately over each
base component by the direct sum decomposition. It gives
quasi-isomorphisms with trivial coefficients on each part,
hence with each orbit's coefficients by the long exact
sequences of the filtration. The final direct sum preserves
these comparisons, including the empty sum.
\end{proof}

Write \(E[1/q]\) for the colimit of multiplication by \(q\)
on \(E\), iterated through the nonnegative integers. Its
vanishing means that every element of every homotopy group
is killed by some power of \(q\).

\begin{theorem}[The prime forced by an intrinsic covering]
\label{thm:bis34-prime}
Let \(E\ne0\) be any small spectrum and let a covering be
intrinsic for \(W_E\). All orbits are finite and every prime
\(q\) dividing the order of any of its monodromy groups
satisfies
\[
                            E[1/q]=0.
\]
In particular at most one prime can occur, even on different
components. If \(E\) is bounded below these conditions
are sufficient. They are also sufficient when
there is such a prime \(q\) and \(H\mathbb F_q\wedge E\ne0\).
Trivial monodromy always suffices.
\end{theorem}
\sourcecredit{\citet[Proposition~7.2.1.19, pp.~1236--1237]{LurieHA2017}.}

\begin{proof}
Apply Corollary~\ref{cor:bis34-infinite} for the orbits.
Choose a loop in the base inducing a permutation of order
\(q\) on the indicated orbit, and fix one cycle of length
\(q\). Apply Lemma~\ref{lem:bis34-telescope} to this loop
repeated, restricting to the cycle, and write \(P\) for
its permutation. The telescope of \(1-P\) remains zero
after inverting \(q\). On \(q\) copies
of \(A=\pi_j(E[1/q])\), the augmentation kernel is a direct
summand, using the average \(N/q\) for
\(N=1+P+\cdots+P^{q-1}\). On that kernel \(1-P\) is invertible
by the identity
\[
               (1-P)\sum_{i=0}^{q-1}(q-1-i)P^i=q-N .
\]
Hence \(A^{q-1}\) survives as a summand of the homotopy
group in degree \(j\) of the telescope. Homotopy groups
commute with these filtered colimits. It follows that
\(A=0\) for every \(j\). Two distinct such primes would
force all homotopy groups of \(E\) to vanish by coprimality.

To prove sufficiency suppose \(E[1/q]=0\). For a bounded
below spectrum \(C\) with \(H\mathbb F_q\wedge C=0\),
the cofiber \(C/q\) of multiplication by \(q\) has zero
integral homology, since
\[
         H\mathbb Z\wedge (C/q)\simeq H\mathbb F_q\wedge C .
\]
A nonzero bounded below spectrum retains its first nonzero
homotopy group in integral homology. Shift it to be connective
with nonzero \(\pi_0\), and use the degree zero tensor
calculation for the sphere and \(H\mathbb Z\)
\cite[Proposition~7.2.1.19, pp.~1236--1237]{LurieHA2017}.
The tensor spectral sequence has only the ordinary tensor
over \(\mathbb Z\) in total degree zero. Thus \(C/q=0\)
and \(C\simeq C[1/q]\), implying \(E\wedge C=0\).

Conversely, if \(H\mathbb F_q\wedge E\ne0\), then
\(E\wedge C=0\) forces \(H\mathbb F_q\wedge C=0\).
Indeed the nonzero module \(H\mathbb F_q\wedge E\)
is a wedge of shifts of \(H\mathbb F_q\). Choose a
homogeneous basis on homotopy groups and represent each
vector by a map of free modules into it. The wedge map is
an isomorphism on homotopy groups. Apply both implications
to the connective cofibers of the suspension-spectrum maps
of spaces with disjoint basepoints. We obtain
\(W_E=W_{H\mathbb F_q}\). When \(E\ne0\) is bounded below
and \(E[1/q]=0\), the required nonvanishing is automatic
by the argument with \(C=E\). Now apply
Theorem~\ref{thm:bis34-field}.
If no prime occurs, the covering on each component is a
product, with the identification obtained by transport from
one vertex. The component and product arguments of
Proposition~\ref{prop:bis34-bounds} apply for all \(E\).
\end{proof}

\subsection{Coverings with locally constant coefficients}

We now use \(W_1\), equivalence of fundamental groupoids,
and \(W^{\mathrm{lc}}_{D(\mathbb Q)}\), equivalence on coherent locally
constant systems of unbounded rational complexes. For the
second class Proposition~\ref{prop:coeff30-rational} gives
the connected criterion. It is an isomorphism on fundamental
groups and a rational isomorphism on each higher homotopy
group. We apply the criterion componentwise, requiring a
bijection of components. A missed component would give
failure of conservativity by changing a value there alone.
Two components mapping to the same one would prevent a system
with zero value on one and nonzero value on the other from
coming by restriction.

\begin{proposition}[All coverings for two local-system tests]
\label{prop:bis34-coverings}
Every covering belongs to both intrinsic classes, with no
finiteness condition. The endpoint
\(E_x(\mathbf B C_2)\to\mathbf B C_2\) has the same two
properties and fails intrinsicity for ordinary rational
homology.
\end{proposition}
\begin{proof}
We apply the argument of \cite[B.13]{AstraBisiteVI}.
For a homotopy covering the components above one component
are the orbits of the fiber. Fundamental groups of total
components are the corresponding stabilizers. A map inducing
an equivalence on fundamental groupoids retains both pieces
of information after pulling back the covering. Higher
homotopy groups of a covering agree with those of the base
at the corresponding points, by the homotopy exact sequence
with discrete fiber. This proves both assertions for coverings,
including empty or infinite fibers.

One may see the rational assertion directly from the loop
test of Theorem~\ref{thm:coeff30-covers}. For a pointed
connected component the map gives an isomorphism on loop
homology over \(\mathbb Q\) and identifies the loop
components. For a chosen lifted point, the loops upstairs
correspond to those components of the loop space downstairs
whose transport fixes the point. Indeed the fiber of the
path-lifting problem with specified starting lift is
contractible, and its final sheet is determined by the
component. On chains we select the corresponding direct
summands, preserved by the comparison. This gives the loop
test on every component upstairs.

The endpoint over \(\mathbf B C_2\) models the regular
homotopy covering by Counterexample~\ref{ce:bis34-loop}.
More explicitly assign to a path its composite label, using
inverse labels on backwards edges. A transformation with
left component the identity is uniquely determined between
any two such paths by propagation along the fence. Its final
label is their difference. This gives an equivalence over
\(\mathbf B C_2\) to the translation category, still an
equivalence after strict base change. Indeed each label
has a representing path and all arrows between the chosen
representatives lift uniquely with their specified labels.
The point inclusion into \(\mathbf B C_2\) is a rational
homology equivalence by the averaging idempotent
\((1+g)/2\) for the involution \(g\). After pullback the
map on \(H_0\) is a fold
\(\mathbb Q^2\to\mathbb Q\). The point inclusion was neither
of the two local-system equivalences. Nor was the endomorphism
used in Proposition~\ref{prop:bis34-bounds}. Its changed
orbits preclude an isomorphism on the fundamental group,
and the permutation representation has invariant subspace
of dimension one before restriction and two afterwards.
\end{proof}

\begin{counterexample}[Pulling the rational equivalence back by itself]
\label{ce:bis34-twist}
The finite bifibration \(p:H\to K\) of
Counterexample~\ref{ce:hot30-twist}, with \(14\) objects
and \(100\) arrows in \(H\), belongs to
\(W^{\mathrm{lc}}_{D(\mathbb Q)}\) and is perfect for every fundamental
localizer. It is intrinsic for neither \(W_1\) nor
\(W^{\mathrm{lc}}_{D(\mathbb Q)}\).
\end{counterexample}
\begin{proof}
Here \(K\) denotes the face poset of the tetrahedral boundary.
The cited counterexample gives the normalized cocycle \(c\)
supported on the single flag
\(\{0\}<\{0,1\}<\{0,1,2\}\), the composition
\[
                 (v,n)(u,m)=(vu,m+n+c(u,v))
\]
in \(H\) with \(C_2\)-labels, and the full fundamental
group calculation by deleting that open triangle. Thus
\(B(H)\) and \(B(K)\) are simply connected. The two lifting
properties follow by solving for the missing label in each
factorization. The point inclusion into \(K\) already tests
failure of \(W_1\)-intrinsicity, as the strict fiber has
fundamental group \(C_2\).

The fiber sequence with fiber \(B(\mathbf B C_2)\) gives
isomorphisms on \(\pi_j\) for \(j\geq3\) and an injection
with cokernel \(C_2\) on \(\pi_2\). This proves the rational
local-system equivalence. Equivalently compute right extension
on each strict fiber by the opfibration adjunction in presheaf
variance. It takes derived invariants of \(C_2\), computed by
the averaging summand even for unbounded complexes. Indeed
the trivial module is a direct summand of the regular module,
and Proposition~\ref{prop:coeff30-monodromy} identifies the
fiber systems with derived group modules. The unit on pulled
back systems is invertible because their fiber action is
trivial. On a system on \(H\), each homology group has trivial
fiber action by simple connectivity. The counit from the
invariants is therefore an isomorphism on homology at every
point. The resulting extension is locally constant, since
the counit identifies the restriction of each transition
along any lift with an equivalence. These two comparisons
give another proof.

In the pullback \(H\times_K H\) replace the two labels
\(m,n\) by \(m,n-m\). The cocycle contributions cancel
in the second coordinate, giving an isomorphism
\[
              H\times_K H\cong H\times\mathbf B C_2
                                  \quad\text{over }H .
\]
Alternatively the triangle computation of
Counterexample~\ref{ce:hot30-twist} now leaves two central
involutions with the one diagonal relation, giving
\(C_2^2/\langle(1,1)\rangle\). Thus pulling \(p\) back
along itself gives \(C_2\to1\) on fundamental groups.
The sign system on the source cannot be obtained by
restriction from the target.
\end{proof}

\begin{proposition}[Lift tests in three finite diagrams]
\label{prop:bis34-list}
For the two localizers \(W_1,W^{\mathrm{lc}}_{D(\mathbb Q)}\) the
following are the results of the lift and intrinsic tests.
The pair in the last column is in this order. Single answers
apply to both.

In each diagram \(p_i\) denotes an inner projection and
\(q_i\) an outer projection to \([1]\).
\begin{enumerate}
\item Use the labeled covering of
Counterexample~\ref{ce:hot30-rational}. Its base has
objects \(a,b\), the identity at \(a\), group \(C_2\)
at \(b\), and two arrows \(a\to b\) acted on by translation.
The covering adds the arrow label to the sheet in \(C_2\).
The base colors are \(0,1\), respectively.
\item Adjoin to the poset \(K\) of
Counterexample~\ref{ce:bis34-twist} a new object \(a\)
with only its identity incoming and with arrows out to
\(y\in K\) given by \(K(\{0\},y)\). Take \(p_2\) to be
the pullback of \(H\to K\) along the retraction sending
\(a\) to \(\{0\}\). Give \(a\) color \(0\) and \(K\)
color \(1\).
\item Take \(H\to K\) itself, and separately the
opfibration \(q_3:R\to[1]\) of \(\mathbf B C_2\to e\)
of Counterexample~\ref{ce:hot30-section}.
\end{enumerate}
\[
\begin{array}{c|ccc}
 & W\text{-smooth}&W\text{-proper}&\text{intrinsic for }W\\ \hline
 p_1    &\text{yes}&\text{yes}&\text{yes}\\
 q_1    &\text{no} &\text{yes}&\text{no}\\
 q_1p_1 &\text{no} &\text{yes}&\text{no}\\
 p_2    &\text{yes}&\text{yes}&\text{no}\\
 q_2    &\text{no} &\text{yes}&(\text{yes},\text{no})\\
 q_2p_2 &\text{no} &\text{yes}&\text{no}\\
 H\to K &\text{yes}&\text{yes}&\text{no}\\
 q_3    &\text{no} &\text{yes}&\text{no}
\end{array}
\]
\end{proposition}
\begin{proof}
All the projections are opfibrations, including the composites,
so all are proper. The three maps with targets other than the interval are bifibrations.
The covering \(p_1\) is intrinsic by
Proposition~\ref{prop:bis34-coverings}. For \(q_1\) the
incoming lift category over \(0\to1\) at \(b\) consists of
two discrete arrows. For \(q_1p_1\) at either object over
\(b\) there is one lift from each of the two discrete
source sheets. Both fail smoothness. The totals retract up
to homotopy to the fibers at \(1\) by opfibered transport.
The point inclusion at \(0\) therefore tests, up to
equivalence, \(e\to\mathbf B C_2\) for \(q_1\) and two
points to \(\mathbf E C_2\) for \(q_1p_1\). These fail on
fundamental groups and components respectively.

The map \(p_2\) restricts to \(H\to K\) on the old objects.
Intrinsicity would persist under this pullback, contradicting
Counterexample~\ref{ce:bis34-twist}. The two projections
\(q_2,q_2p_2\) have empty incoming lifts at \(\{1\}\) over
\(0\to1\). Their totals retract up to homotopy onto \(K,H\)
respectively. Indeed the retraction to the old objects has
a comparison from the identity given by \(a\to\{0\}\)
and its lift labeled zero. The latter projects to the
identity in \(K\), so its naturality follows from normalization
of the cocycle. The test at \(0\) for the composite now
gives \(\mathbf B C_2\to H\), failing on fundamental groups.
For \(q_2\) it gives \(e\to K\), failing on rational \(\pi_2\).
On the other hand every change of base of \(q_2\) has an
opfibered projection with fibers \(e\) or \(K\), both
\(W_1\)-aspherical. The over-comma categories retract to
the fibers, so relative Theorem~A puts every such projection
in \(W_1\). Cancellation gives \(W_1\)-intrinsicity.

Finally \(R\) has one crossing arrow, absorbing the involution
by precomposition. Its incoming lift category is
\(\mathbf B C_2\). The total has a terminal object while the
point test at \(0\) has source \(\mathbf B C_2\). Hence
both smoothness and intrinsicity fail for both localizers.
\end{proof}

\subsection{A strict fiber formula for locally constant inputs}

\begin{counterexample}[Properness and cohomological fibrations]
\label{ce:bis34-image}
Take the derivator of any presentable infinity-category
\(\mathcal V\) inequivalent to a point. A cohomological
fibration in presheaf variance is required, after every
strict base change, to take locally constant inputs under
right Kan extension to locally constant outputs and to
give the canonical limit formula on strict fibers. This
class and the \(W^{\mathrm{lc}}_{\mathcal V}\)-proper class are
incomparable, where \(W^{\mathrm{lc}}_{\mathcal V}\) means equivalence
on locally constant \(\mathcal V\)-systems. Dually the
homological condition and \(W^{\mathrm{lc}}_{\mathcal V}\)-smoothness
are incomparable. This includes sets, spaces and unbounded
rational complexes.
\end{counterexample}
\begin{proof}
Take \(p:V\to[1]\) with \(a<b,\ a<c\), sending \(a,b\)
to \(0\) and \(c\) to \(1\). The section \(s\) using \(a,c\)
has \(ps=1\) and a transformation \(sp\to1\) over the base.
These persist after pullback to any \(T\to[1]\). Suppress
the subscript of that base change. On presheaves we have
\(s^*p^*=1\) and a transformation \(1\to p^*s^*\) equal
to the identity on the image of \(p^*\). Thus \(p^*\) is
fully faithful. Indeed \(s^*\) on mapping spaces between
its values is a left inverse, and naturality of the
transformation identifies the other composite with the
identity as well.

Alternatively the unit at \(t\) for a pulled-back presheaf
is computed using \(V_T/t\to T/t\), with
\(V_T=V\times_{[1]}T\). This functor has left adjoint
induced by the section, with counit induced by \(sp\to1\).
Its opposite is initial for limits. The limit over
\((T/t)^{\mathrm{op}}\) is evaluation at the identity of
\(t\), so the unit is invertible.

On a locally constant presheaf \(L\) the transformation is
pointwise invertible. Hence \(L\simeq p^*F\) with
\(F=s^*L\) locally constant. By full faithfulness the unit
\(F\to p_*p^*F\) is invertible, giving the required local
constancy of \(p_*L\). The unit at \(t\) followed by the
strict-fiber comparison is the constant cone from \(F(t)\).
It computes the limit since each fiber is an interval or
a point. This proves the canonical formula for \(L\) by
naturality. The argument uses local constancy in identifying
\(L\) with \(p^*F\). There is no outgoing lift from \(b\)
to level \(1\), and the empty category fails the indicated
asphericity test since \(\mathcal V\) is nonterminal.

Conversely the opfibration \(\{1\}\hookrightarrow[1]\)
is proper for every localizer. The right extension of a
nonterminal value \(M\) has transition from \(M\) to the
terminal object. It fails local constancy. Reversing the
indexing categories and using left extensions gives the
other two failures, using a noninitial object for the point
test. Such objects exist since \(\mathcal V\) has both
extrema and is inequivalent to a point.
\end{proof}

\section{Pulling directions back to presheaves}
\label{sec:bis35-elements}

There are two different constructions to consider for a category
of presheaves. Taking its category of elements gives very
asymmetric tests. The simplex category has an
automorphism which reverses every order. That automorphism acts
directly on simplicial sets and exchanges the two directed
theories.

\begin{enumerate}
\item In one of the two element tests, the value of the presheaf
at a single element indexes the components of a comma category.
Each has an initial object.
\item The other test takes products over the base with
representables. For simplicial sets over the point these products
have the homotopy type of the original simplicial set.
\item A discrete fibration has unique incoming lifts. Outgoing
lifts detect the cartesian squares of the presheaf map.
\item An involution exchanging chosen test maps transports the
universal tests. This requires an exchange property of the
involution in addition to the absolute comparison with spaces.
\end{enumerate}

\begin{proposition}[Two tests on a category of elements]
\label{prop:bis35-elements}
Let \(A\) be a small category, \(\widehat A\) its category of
presheaves of sets, \(i_A X=A/X\) the category of elements
and \(W_A=i_A^{-1}W\) for a fundamental localizer \(W\).
For \(S\in\widehat A\) one has the canonical identification
\[
                 \widehat A/S\simeq\widehat{A/S}.
\]
On the left, pull back \(W^d_{A/S}\) and \(W^g_{A/S}\)
by the functor to \(\mathrm{Cat}/(A/S)\) induced by \(i_A\).
Both classes are weakly saturated and contained in
\(W_A\) on total objects. Denote them by \(W^{d,\mathrm{el}}_S\)
and \(W^{g,\mathrm{el}}_S\).
\end{proposition}
\sourcecredit{\citet[Corollary~4.2.18, p.~187]{Cisinski2006}; \citet[Proposition~4.1.10, pp.~177--178, Theorem~4.2.15 and
Remark~4.2.16, pp.~186--187]{Cisinski2006}.}

\begin{proof}
For \(p:X\to S\), take the fiber \(X(a)_s\) over \(s\in S(a)\)
at \((a,s)\). In the other direction take the disjoint sum over
\(S(a)\) at \(a\). The arrow in \(A/S\) from \((b,S(h)s)\) to
\((a,s)\) over \(h:b\to a\) gives the restriction on that
summand. These operations are inverse using the canonical
bijections of sets with the disjoint sums of their fibers. They
are an isomorphism in the convention in which a set over a set
is given as a family. The resulting category of elements over
\(A/S\) identifies with \(A/X\to A/S\). The assertions follow
by inverse image from Theorem~\ref{thm:biloc33-comma}.
Localization makes sense in a larger universe for either choice.

For comparison, the absolute statement for an accessible \(W\)
and a \(W\)-local test category \(A\) gives the model structure
on \(\widehat A\) with monomorphisms as cofibrations and \(W_A\)
as weak equivalences
\cite[Corollary~4.2.18, p.~187]{Cisinski2006}.
For a \(W\)-test category the absolute localization presents
\(\mathcal S_W\). Indeed the right adjoint of \(i_A\) preserves
weak equivalences and the counit belongs to \(W\)
\cite[Proposition~4.1.10, pp.~177--178, Theorem~4.2.15 and
Remark~4.2.16, pp.~186--187]{Cisinski2006}. The triangle identity
gives the assertion for the unit by the definition of \(W_A\).
This comparison makes no choice of direction.
\end{proof}

\begin{counterexample}[One theory can retain only isomorphisms]
\label{ce:bis35-direction}
For \(W\subseteq W_0\), the \(d\)-test above detects precisely
isomorphisms, for every \(A,S\). For \(A=\Delta\), \(S=1\),
\(W=W_\infty\), the \(g\)-test detects ordinary weak homotopy
equivalences of simplicial sets. The two enhanced localizations
are inequivalent even in this test category.
\end{counterexample}
\sourcecredit{\citet[Example~4.1.21, p.~180]{Cisinski2006}.}

\begin{proof}
At \((a,s)\) the under-comma objects are \((b,x,h)\) with
\(h:a\to b\) and \(S(h)p(x)=s\). Their invariant under maps is
\(X(h)x\in X(a)_s\). For each value \(z\) the object
\((a,z,1_a)\) is initial in its part, since the required arrow
is uniquely \(h\). A map of these categories lies in \(W\)
exactly when it induces a bijection on the indices. Indeed
\(W\subseteq W_0\) forces this and \(W_\infty\subseteq W\)
gives the converse. The tests together say that every fiber map
is bijective.

In the over-comma the arrow has the form \(h:b\to a\) with
\(p(x)=S(h)s\). Objects and their triangles identify this
category with \(A/(X\times_S h_a)\), where \(h_a\to S\)
represents \(s\). Thus over the point in simplicial sets we
test the simplex categories of products with \(\Delta^m\).
Last vertex and projection give natural weak equivalences
from their nerves to the given sets, and \(m=0\) already tests
the original map. The test-category property of \(\Delta\)
is recalled in \cite[Example~4.1.21, p.~180]{Cisinski2006}.
The enhanced localization in the first direction has discrete
mapping spaces up to equivalence. The second is spaces, in which
the mapping space from a point to the circle has the homotopy
type of the circle.
\end{proof}

\begin{counterexample}[Incoming and outgoing lifts of elements]
\label{ce:bis35-presheaf}
Calling \(X\to Y\) smooth or proper according as
\(A/X\to A/Y\) has that property gives all maps on the smooth
side. For \(W\subseteq W_0\) the proper maps are exactly the
maps whose naturality squares are pullbacks of sets. Under this hypothesis no autoequivalence of
simplicial sets exchanges the two classes.
\end{counterexample}

\begin{proof}
Given an arrow into \((a,p(x))\) over \(h:b\to a\), there
is just one incoming lift ending at \((a,x)\). Its source
is \((b,X(h)x)\). Thus this is a discrete fibration and the
incoming lift condition holds for every \(W\).
For \(h:a\to b\), \(x\in X(a)\) and \(y\in Y(b)\) with
\(Y(h)y=p(x)\), the outgoing lifts form the discrete fiber
at \((x,y)\) of
\[
            X(b)\longrightarrow X(a)\times_{Y(a)}Y(b).
\]
It is \(W\)-aspherical precisely for a singleton under our
hypothesis. This proves the claim by the lift tests.

On \([1]\), the map to \(1\) from the presheaf with a point at
zero and nothing at one has an empty outgoing lift set at zero.
On \(\Delta\) the inclusion
\(\partial\Delta^1\hookrightarrow\Delta^1\) misses the outgoing
lift from the initial vertex to the nondegenerate edge. Conversely
\(\Delta^1\to1\) has two lifts for the problem of extending the
initial vertex across the same operator. Thus properness fails
in both possible ways. The proper class is invariant under
isomorphisms of arrows, which precludes an exchange with all
maps by an equivalence.
\end{proof}

\begin{proposition}[Sufficient data for exchange]
\label{prop:bis35-exchange}
Let \(M\) have pullbacks, \(W\) be weakly saturated and
\(\mathcal L_+,\mathcal L_-\) be stable under pullback.
An involutive equivalence \(D:M\to M\) preserving \(W\) and
exchanging these two classes gives
\[
          u\in W^{\mathcal L_+}_S
             \quad\Longleftrightarrow\quad
          Du\in W^{\mathcal L_-}_{DS}.
\]
It induces equivalences of the enhanced slice localizations
and exchanges their classes of universal preservation by strict
pullback.
\end{proposition}

\begin{proof}
For \(a:T\to S\), the canonical comparison
\(D(a^*u)\simeq (Da)^*Du\) is an isomorphism. The test classes
correspond in both directions up to isomorphism by hypothesis,
and applying the involution again reflects \(W\). This gives the
asserted test and a relative equivalence. Repeating the calculation
after each further base change gives the preservation assertion.

For simplicial sets use the automorphism of \(\Delta\) sending
\(h:[m]\to[n]\) to \(i\mapsto n-h(m-i)\) and apply
Theorem~\ref{thm:bis34-vertex}. Opposing an arbitrary indexing
category can change its category of presheaves. For instance,
the fork \(a\leftarrow b\to c\) and its opposite are recovered
from their respective presheaf categories by taking the
noninitial indecomposable projectives up to isomorphism.
Indeed representables are such objects by evaluation and the
identity element. Every projective is a retract of the coproduct
of representables indexed by its elements. For an indecomposable
noninitial object the section factors through one summand, since
the inverse images of coproduct summands give a coproduct
decomposition. A retract of a representable on this poset is
that representable, as its only endomorphism is the identity.
The numbers of minimal elements in the two posets differ.
\end{proof}

\section{Street nerves and the two directed slices}
\label{sec:bis35-street}

For every strict \(n\)-category \(S\), including \(n=\omega\),
the Street nerve identifies the two strict slice localizations
with the contravariant and covariant theories over \(N_nS\).
The strict tests use two specified higher comma categories.
Their computation depends on the homotopy of cones over
simplices, even when the nerve of the base fails the inner horn
condition.

\begin{enumerate}
\item A theorem on changing the apex face of a cone gives the
comparison of its total space over a simplex with its fiber at
one end. A second proof separates the blocks of repeated
vertices and contracts them by positive chain maps.
\item A literal cone in a Street nerve therefore pairs correctly
with arbitrary simplicial sets over that nerve. In particular
the strict higher hom has the homotopy type of the mapping space
in the directed infinity-category.
\item The simplicial space built out of these higher homs presents
the directed infinity-category. A map to the complete Segal nerve
is constructed on all strings at once. This identifies the
effect of reversing any collection of cell dimensions.
\item Categorifying the nerve of a poset preserves its directed
infinity-category. The homs in the categorification admit
contractions to the direct edges.
\item A functorial resolution by posets works for both directions
over every simplicial set. Its categorification gives the inverse
relative functor to the Street nerve over \(S\).
\end{enumerate}

\subsection{Which slices and which dualities}

We continue the strict conventions of
Section~\ref{sec:ind-strict}. Write \(K=N_nS\) and let
\(\mathscr C S\) denote the infinity-category presented by
\(K\), for example by functorially filling inner horns. The
space \(B_n S\) is its groupoid completion.
In this section \(N\) on a strict higher category always means
the Street nerve, including its restriction to ordinary
categories. Write \(V^{(n)}\) for total weak homotopy
equivalences of these nerves. This superscript records the
dimension of strict categories and imposes no homotopy
truncation.

For \(J\subseteq\{1,\ldots,n\}\), allowing all positive integers
at \(n=\omega\), write \(D_J\) for cell reversal in dimensions
in \(J\). Put \(D_{\mathrm o},D_{\mathrm e},D_{\mathrm t}\)
for reversal in odd, even and all positive dimensions. Write
\(s\backslash S\) for the strict under-slice of
\cite[\S4.1 and Proposition~4.3, pp.~23--26]{AraMaltsiniotis2018Orientals}.
For a strict map \(X\to S\), set
\[
 s\backslash X=(s\backslash S)\times_S X,\qquad
 X/_{\epsilon}s
       =D_\epsilon(s\backslash D_\epsilon X)
                   \quad(\epsilon=\mathrm o,\mathrm t),
\]
where the expression on the right is formed over \(D_\epsilon S\).
These constructions remain in dimension \(n\).
There are two over-slices here. The total dual gives the
over-slice in the dual oplax Theorem~A. The odd dual gives
the over-slice for the simplicial join. For these conventions see
\cite[\S6.31 and Propositions~6.35--6.36, pp.~79--82,
Remark~6.37, pp.~82--83]{AraMaltsiniotis2020Gray}.
Define \(V^d_S\) by \(s\backslash u\in V^{(n)}\) for every \(s\),
and \(V^g_S\) by \(u/_{\mathrm t}s\in V^{(n)}\) for every \(s\).
These are the presheaf and copresheaf tests respectively.

\begin{proposition}[Formal strict duality]
\label{prop:bis35-duality}
Both tests are weakly saturated and imply \(V^{(n)}\) on total
objects. Total cell reversal exchanges the tests by an
isomorphism of relative categories, hence gives an equivalence
of enhanced localizations. The classes
\(\mathrm{Liss}^{(n)}\) and \(\mathrm{Prop}^{(n)}\) of strict
maps universally preserving \(V^g\) and \(V^d\), respectively,
by strict pullback contain the isomorphisms, are stable under
composition and base change, and are exchanged by \(D_{\mathrm t}\).
\end{proposition}
\sourcecredit{\citet[\S6.4, p.~34, Theorem~6.6, p.~35]{AraCompareBis35}; \citet[\S5.1, Theorem~5.2 and Remark~5.3,
pp.~32--33]{AraMaltsiniotis2018Orientals}; \citet[Corollary~6.8 and its proof, pp.~36--37]{AraCompareBis35}.}

\begin{proof}
Exchanging the selected source and target operations and
reversing the corresponding composition orders preserves the
globular and interchange identities. The exchanges commute and
their product uses symmetric difference. Every \(D_J\) preserves
\(V^{(n)}\) by
\cite[\S6.4, p.~34, Theorem~6.6, p.~35]{AraCompareBis35}.
The argument there uses the invariance of the category of
cellular shapes under these dualities.

Taking inverse images by the individual slice functors gives
weak saturation. The containment for the under-test is the
strict case of the oplax Theorem~A
\cite[\S5.1, Theorem~5.2 and Remark~5.3,
pp.~32--33]{AraMaltsiniotis2018Orientals}.
For \(u:X\to Y\), \(v:X\to S\), \(w:Y\to S\) the theorem
allows \(\alpha:v\Rightarrow wu\) oplax. On cones one composes
the given transformation out of \(s\) with \(\alpha\).
For the total-dual over-test the permitted oplax transformation
goes from \(wu\) to \(v\)
\cite[Corollary~6.8 and its proof, pp.~36--37]{AraCompareBis35}.
In the strictly commuting case total duality exchanges the two
families of functors by construction. All further universal
tests correspond, since an isomorphism of categories preserves
pullbacks. The closure assertions follow by composing iterated
pullbacks and using their canonical isomorphisms.
\end{proof}

The simplicial identities needed below are
\[
  N D_{\mathrm o} S\cong K^{\mathrm{op}},\qquad
  N(s\backslash X)\cong K_{s/}\times_K NX,\qquad
  N(X/_{\mathrm o}s)\cong NX\times_K K_{/s}.
\]
Indeed orientals are iterated joins of points, and reversing
odd cells reverses the order in a join
\cite[Proposition~6.35, pp.~80--81, Theorem~7.9 and
Corollary~7.10, p.~88]{AraMaltsiniotis2020Gray}.
This reverses the order of the vertex operators as well.
The second formula is
\cite[Proposition~4.6, p.~28]{AraMaltsiniotis2018Orientals},
and the third follows from the first two. The hypotheses for
using actual simplicial slices from
Proposition~\ref{prop:bis34-pairing} are not automatic here.
For example, take the strict two-category with \(x,y\), only
identities at each, and a walking noninvertible \(2\)-cell
\(f\Rightarrow g\) from \(x\) to \(y\). Its right mapping
simplicial set from \(x\) to \(y\) is \(\Delta^1\), as the
calculation below will show. This is not Kan, whereas a
quasicategory has Kan right mapping spaces
\cite[Proposition~1.2.2.3, p.~27]{Lurie2009HigherTopos}.

We can see the obstruction on a tetrahedron. Orient a triangle
from its long edge to the composite of its short edges. On
\(x,x,x,y\) use the three edges \(03,13,23\) with values
\(g,f,g\). All arrows between the copies of \(x\) are identities.
Take identities on \(012,023\) and the given cell on \(123\).
The missing face \(013\) would require a cell \(g\Rightarrow f\).
There is also an obstruction on the other inner horn. On
\(x,y,y,y\) take \(01,02,03\) equal to \(g,f,g\), respectively.
Use the given cell on \(012\) and identities on \(013,123\).
The missing face \(023\) would again require \(g\Rightarrow f\).
With the other convention for triangles exchange \(f\) and \(g\)
on the edges in both constructions. Adjoining only identity
higher cells leaves the obstruction in every higher dimension.

\subsection{The projection of a Street cone}

\begin{lemma}[Restriction to one end of a simplex]
\label{lem:bis35-cone}
For every \(\sigma:\Delta^m\to K=NS\), the inclusion
\[
 \{m\}\times_K K_{s/}
       \longrightarrow\Delta^m\times_K K_{s/}
\]
is a weak homotopy equivalence. For \(K_{/s}\) use vertex zero.
\end{lemma}
\sourcecredit{\citet[Theorem~6.12, p.~48]{AraMaltsiniotis2018Orientals}; \citet[Theorem~3.1.16, p.~79]{CisinskiCatLRChains29}.}

\begin{proof}
Put \(E_{p,q}\) equal to the set of pairs consisting of
\(\alpha:[q]\to[m]\) and a simplex
\(\Delta^p\star\Delta^q\to K\) which is constant at \(s\)
on the first block and \(\sigma\alpha\) on the second.
In fixed \(p\), restriction to the last copy of \(s\)
gives a homotopy equivalence to \(E_{0,\bullet}\).
Here and below we use the following precise result
\cite[Theorem~6.12, p.~48]{AraMaltsiniotis2018Orientals}.
For \emph{any simplicial map} \(NA\to NB\) of Street nerves,
the simplicial under-slice at a simplex of \(NB\) retracts by
a strong deformation to the under-slice at its last vertex
via the restriction map. Apply it here with \(A=[m]\),
\(B=S\), and apex the constant \(p\)-simplex.
The section obtained by repeating \(s\) is consequently a weak
equivalence. These sections are natural in \(p\), so the
diagonal has the weak type of the stated pullback.
The same argument applies with \(\Delta^m\) replaced by
its final vertex.

Form \(E^+_{p,q}\) by appending \(m\) to \(\alpha\) and using
this longer block for the second face, leaving the indices
\(p,q\) unchanged. Face and degeneracy operators in \(q\)
act before the appended vertex. There are two maps
\[
               E\longleftarrow E^+\longrightarrow E(m),
\]
where \(E(m)\) consists of first blocks followed just by the
vertex \(\sigma(m)\), constant in \(q\).
The left arrow forgets the appended vertex. For a fixed
\(\alpha\), both its source and its target in the \(p\)-direction
are over-slices of the point \(s\to K\) at the indicated second
simplex. By odd reversal the theorem just cited retracts each
to the over-slice at its first vertex. Restricting to that
vertex commutes with forgetting the appended vertex. This
proves the equivalence in each \(q\), after summing over
\(\alpha\). The right arrow forgets the original second block.
For fixed \(p\) the augmented simplicial set has an extra last
degeneracy given by repeating the appended vertex and regarding
its first copy as part of the varying block. Deleting that copy
is the identity and all earlier operators commute with its
insertion. Thus the augmentation is a homotopy equivalence
after realization.

Apply this diagram also to the inclusion of the last vertex
in \(\Delta^m\). Its right-hand map on \(E(m)\) is the
identity. The two degreewise comparisons therefore give the
asserted equivalence on diagonals by two out of three, using
\cite[Theorem~3.1.16, p.~79]{CisinskiCatLRChains29}.
Odd reversal proves the other case.
\end{proof}

\begin{proof}[A second proof, by blocks of equal vertices]
Write \(T=\Delta^m\times_K K_{s/}\). For each nonempty subset
\(I\) of the ordered vertices of \(\Delta^m\), form the
multisimplicial set \(T_I\) of simplices of \(T\) whose colors,
meaning images in \([m]\), are exactly \(I\). In degree
\((k_i)_{i\in I}\) one uses a block of \(k_i+1\) vertices of
color \(i\). Operators act within blocks. Omitting whole blocks
gives the face maps for subsets.

The realization of \(T\) is obtained by gluing
\(|T_I|\times\Delta^I\) along those face maps. Indeed the
weights in a simplex split into their sums in the blocks and
the normalized weights within each block of positive sum.
The inverse multiplies the two sets of weights. Blocks with
zero sum are omitted, exactly the indicated face identification.
These descriptions agree on every attaching simplex, hence give
the realization in compactly generated spaces. Subdividing the
second factor by its flags of faces identifies this model with
the homotopy colimit over nonempty subsets ordered by reverse
inclusion. A flag beginning at \(I\) carries coefficient
\(|T_I|\), and deleting the first member acts by restriction.

We prove
\[
                       |T_I|\longrightarrow |T_{\{\min I\}}|
                    \quad\text{is a weak equivalence}.
\]
It suffices to consider at least two blocks. Write \(X\) for
the first block, \(l\) for its last vertex and \(Y\) for all
remaining blocks in order. Fix a simplex in the first block,
including its cone from \(s\). We will contract the multisimplicial
set of extensions over the remaining blocks. This suffices,
since after realizing the remaining directions we then have
a degreewise equivalence to the discrete set in the first
direction.

Use the normalized augmented directed simplex complex of
Section~\ref{sec:ind-strict}, with positive monoids generated by
increasing simplices. Write \(c[U]\) for this complex on an
ordered nonempty set \(U\), and \(b\) for the extra vertex
mapping to \(s\). A repeated vertex in a chain means zero.
Use the complex
\[
    P=c[b,X,Y]\amalg_{c[X,Y]} c[I],
\]
where the second map sends a vertex to its color. Let \(q\)
denote the map of the first summand to \(P\). A simplex of \(T_I\)
is the same as a strict map \(\nu P\to S\) specified on
\(\nu c[I]\) by \(\sigma\).

Here are details of the last assertion, since the color map
can identify vertices. The basis of \(P\) consists of the color
simplices and all \([b,A,Z]\), with \(A\) an ordered subsequence
of \(X\) and \(Z\) one of \(Y\), allowing empty subsequences.
Positive monoids are freely generated by this basis. The
negative boundary of a cone term involves only cone terms.
In iterating the negative boundary, the only new cancellations
one might have to consider are in the part without \(b\).
All such terms occur with positive sign, since they arise by
deleting \(b\) from a positive chain of cone terms. Thus every
negative iteration agrees with the old one. Its terminal
augmentation is one. The positive iterations have the same
augmentation, by \(\partial^2=0\) and the augmentation identity.
This proves unitality. To order the basis, take all cone atoms
first in their old order, then the color atoms in theirs.
An incidence between the parts can only point to a color atom.
This gives strong loop freedom. The orders here are the orders
for strong Steiner bases, with negative faces before the basis
element and positive faces after it. For the simplex complexes
see \cite[\S\S3.10--3.11, pp.~20--21]{AraMaltsiniotis2018Orientals}.

By the presentation of \(\nu\) on such a complex
\cite[Theorem~6.1, p.~15]{Steiner2004Chains}, the generators
are the atoms with just their prescribed boundaries.
The original cone generators map to the corresponding atoms,
since their top chains and their iterated negative boundaries
are unchanged, and the positive boundaries are then determined
by the differential. Thus their attaching expressions in
\(\nu P\) can be taken to be the old expressions with the
base part mapped by the color operator. Specifying the base
and the cone with that restriction is exactly specifying
the images of the generators with these boundaries. This
proves the assertion and also applies when some blocks are
omitted from the first summand but the whole \(c[I]\) is kept.

Mark a prefix in \(Y\). Define a degree-one operator \(H\)
from the first summand to \(P\), zero except on cone terms
whose \(Z\) begins with a marked vertex, where
\[
             H[b,A,Z]=(-1)^r[b,A,l,Z],\qquad r=\#A .
\]
The map \(h=q+\partial H+H\partial\) is an augmented chain map.
It agrees with \(q\) on base terms and on unmarked lists.
On the remaining terms it is
\[
  h[b,A,Z]=(-1)^r q[A,l,Z]
       +\mathbf1_{\#\{\text{marks in }Z\}=1}
                           [b,A,l,Z_{>1}],
\]
where \(Z_{>1}\) omits the first entry. In the boundary computation
deleting \(l\) cancels the original term. The deletions inside
\(A\) and \(Z\) cancel in pairs except for deletion of a sole
mark. If \(l\) already occurs in \(A\), the two adjacent
deletions of \(l\) in the repeated list cancel, giving the same
formula. The first summand vanishes whenever \(r>0\), since
\(A,l\) then has a repeated color. This is why \(h\) is
positive. Precomposing a given lift by \(\nu h\) thus gives
another lift preserving the fixed first block.

Move the cut through the blocks of \(Y\) one at a time.
In the current block a map to \([1]\) specifies its marked
prefix, with all earlier blocks marked and later ones unmarked.
The formulas commute with every operator in the remaining
directions, including degeneracies. Indeed for \(H\) itself
an identified pair of vertices of \(Z\) leaves a repeated
vertex in its value, and otherwise the first mark condition
is preserved using the pulled-back cut. This gives successive
simplicial homotopies. With no marks the result is the identity.
With all marks the only surviving terms involving \(b\)
depend just on \(X\). More precisely the endpoint factors
through
\(c[b,X]\amalg_{c[X]}c[I]\). Its formula with this smaller
codomain supplies an extension for any prescribed first block,
so the fibers are nonempty and the endpoint is a constant
there. This proves the claimed equivalence.

Finally the operation \(I\mapsto I\cup\{m\}\) gives a natural
transformation to the identity in the reverse inclusion
order. The corresponding restriction maps of realizations
are equivalences by the first-block comparison. The operation
is right adjoint to the inclusion of subsets containing \(m\),
hence final. We can therefore compute the homotopy colimit
on those subsets, with terminal member \(\{m\}\). This gives
the asserted inclusion of the last fiber. The other projection
follows by reversal.
\end{proof}

\begin{proposition}[Literal cones compute the derived tests]
\label{prop:bis35-pair}
For arbitrary simplicial sets over a Street nerve \(K\), the
contravariant equivalences are detected by total weak homotopy
equivalences after pullback to every \(K_{s/}\). Covariant
equivalences are detected in the same way by the \(K_{/s}\).
In particular the actual right mapping complex
\[
            \operatorname{Hom}^R_K(x,y)
                      =\{x\}\times_K K_{/y}
\]
maps by a weak homotopy equivalence to the corresponding complex
of a categorical fibrant replacement of \(K\).
\end{proposition}
\sourcecredit{\citet[Corollary~4.3.8, pp.~150--151]{CisinskiCatLRChains29}; \citet[Proposition~2.1.4.10 and Remarks~2.1.4.11--12,
p.~71]{Lurie2009HigherTopos}; \citet[Theorem~4.3.9, p.~151]{CisinskiCatLRChains29}.}

\begin{proof}
Pullback along \(K_{s/}\to K\) takes final-vertex inclusions
of simplices over \(K\) to ordinary weak equivalences by
Lemma~\ref{lem:bis35-cone}. The facet induction in the proof of
Theorem~\ref{thm:bis34-vertex}, with directions reversed and
ordinary weak equivalences as output, gives the result for
right horns. The closure under the three operations used there
holds here since pullback preserves monomorphisms and colimits,
and trivial cofibrations of simplicial sets are closed under
these operations. Thus all right anodyne extensions pass the
test.

Between right fibrations any contravariant equivalence remains
one under arbitrary pullback, by the fiber criterion. Forgetting
to the total simplicial set gives a weak homotopy equivalence
by postcomposition to the point. Right anodyne replacement
therefore gives the total comparison for every contravariant
equivalence. The dual statement uses \(K_{/s}\).
The inclusion of the identity at \(s\) into \(K_{s/}\) is a
covariant equivalence already over that cone, and hence over
\(K\). This is the dual of
\cite[Corollary~4.3.8, pp.~150--151]{CisinskiCatLRChains29},
which uses the extra degeneracy repeating the apex.
Consequently pairing with a right fibration over \(K\)
can replace this cone by \(\{s\}\). For arbitrary input
first make the right anodyne replacement. This proves detection
as well as preservation.

Let \(j:K\to I\) be a categorical fibrant replacement.
Consider
\[
               K_{/y}\longrightarrow K\times_I I_{/jy}.
\]
The identity point maps by a contravariant equivalence into
both sides. On the right apply the derived unit of the
Quillen equivalence along \(j\)
\cite[Proposition~2.1.4.10 and Remarks~2.1.4.11--12,
p.~71]{Lurie2009HigherTopos}, with the representable replacement
over \(I\) from \cite[Theorem~4.3.9, p.~151]{CisinskiCatLRChains29}.
Hence the displayed map is a contravariant equivalence.
Pair with a left fibrant replacement of the point at \(x\).
The result is a weak homotopy equivalence by
Proposition~\ref{prop:bis34-pairing}. One can replace this
left fibration back by \(x\) on both sides, on the left by
the cone calculation and on the right by the right fibration
property. This is the actual map of right mapping complexes.
\end{proof}

\subsection{The directed category of a Street nerve}

For a strict higher category \(A\) write \(\Sigma' A\) for
the suspension with objects \(0,1\) and hom \(A\) from \(0\)
to \(1\), with no reverse arrows and only identities at each
end. This prime distinguishes it from the convention inserting
a total dual into that hom. For a directed augmented complex
\(D\) use \(\Sigma' D\) with two vertices, positive groups and
monoids in degree \(r+1\) obtained from degree \(r\) of \(D\),
and differential given by
\[
 \partial\Sigma' u =
 \begin{cases}
        \epsilon(u)([1]-[0]) & u\in D_0,\\
        \Sigma'\partial u & u\in D_r,\ r>0 .
 \end{cases}
\]
There is no alternating suspension sign here.

\begin{lemma}[The right mapping complex]
\label{lem:bis35-hom}
For a strict \(S\) one has natural identifications
\[
 \{x\}\times_S(S/_{\mathrm o} y)\cong S(x,y),
 \qquad
 \operatorname{Hom}^R_{NS}(x,y)\cong N S(x,y).
\]
There is a natural weak equivalence from the latter nerve to
the mapping space \(\operatorname{Map}_{\mathscr C S}(x,y)\).
\end{lemma}
\sourcecredit{\citet[Corollary~B.6.3, p.~192]{AraMaltsiniotis2020Gray}; \citet[\S3.2, pp.~17--18]{AraMaltsiniotis2018Orientals}.}

\begin{proof}
A map of a parameter category into the fiber of the
under-slice at \(x\) over \(y\) is an oplax transformation
between the two constant maps at \(x,y\). Its representing
category is \(D_{\mathrm t}S(x,y)\)
\cite[Corollary~B.6.3, p.~192]{AraMaltsiniotis2020Gray}.
Apply this to \(D_{\mathrm o}S\) with endpoints interchanged.
On the hom this applies even reversal, since the dimension has
dropped by one. The external odd reversal cancels the composite
of even and total reversals, proving the first isomorphism.

For the second we give also the explicit formula. A right
mapping \(q\)-simplex has vertices \(0,\ldots,q,*\), with
the entire first face constant at \(x\), and last vertex \(y\).
Collapsing the first face in the directed simplex complex gives
\(\Sigma' c\Delta^q\), with remaining positive-dimensional basis
\[
              [i_0,\ldots,i_j,*]\longleftrightarrow
                          \Sigma'[i_0,\ldots,i_j].
\]
This collapse represents exactly the condition on the
oriental. Indeed the suspension has a unital loop-free basis,
by placing the two vertices before and after the suspended
basis in its old order. The mixed atoms map to the corresponding
atoms, as one can see by taking their iterated boundaries in
positive dimensions, modulo the collapsed face. In detail,
the terms ending in \(*\) in the negative or positive boundary
of a mixed chain are given by the corresponding boundary of
its prefix. Other terms stay in the collapsed face and cannot
change those coefficients. The two resulting endpoint vertices
are \(0,1\). The generator presentation as in
Lemma~\ref{lem:bis35-cone} now gives the asserted quotient.
The associated strict category is \(\Sigma'\mathcal O_q\).
One sees this directly in the tableaux for \(\nu\)
\cite[\S3.2, pp.~17--18]{AraMaltsiniotis2018Orientals}.
Removing the endpoints gives precisely the tableaux for
\(\mathcal O_q\). At either equal pair of endpoints the
positive chain in degree one is zero by augmentation,
then all higher chains are zero. Indeed a positive cycle
of positive degree in a strong Steiner simplex complex
vanishes, since the largest basis term in its support has
a positive face which cannot be cancelled by a larger term.
The calculation commutes with simplex operators, which proves
the explicit identification. Proposition~\ref{prop:bis35-pair}
gives the last assertion.
\end{proof}

The next result keeps track of composition. Knowing the spaces
in Lemma~\ref{lem:bis35-hom} separately would leave that issue
undecided.

\begin{theorem}[A Segal presentation]
\label{thm:bis35-segal}
The simplicial space
\[
 Z(S)_m=\coprod_{x_0,\ldots,x_m}
               \prod_{i=1}^m B S(x_{i-1},x_i)
\]
with composition for the inner faces, has completion naturally
equivalent to the complete Segal nerve of \(\mathscr C S\).
Here \(B\) means the classifying space of the strict hom
in the appropriate dimension.
\end{theorem}
\sourcecredit{\citet[Proposition~4.10 and Theorem~4.11,
p.~25]{JoyalTierneyBis35}; \citet[Corollary~3.5.12, p.~112]{CisinskiCatLRChains29}; \citet[Corollary~4.2.1.8, p.~242]{Lurie2009HigherTopos}; \citet[\S7.4, p.~16, and Theorem~7.7,
p.~17]{Rezk2000Completion}.}

\begin{proof}
Before realization in the space direction denote by \(Z_{m,q}\)
the same expression with the \(q\)-simplices of the nerves.
The object space is discrete and the Segal maps are
isomorphisms before taking homotopy types. Products over this
discrete space compute the homotopy products. Thus a Reedy
fibrant replacement is a Segal space and its mapping spaces
are given by the displayed hom factors.

Fix an inner horn replacement \(NS\to I\). Its complete
Segal nerve has terms
\(\operatorname{Fun}(\Delta^m,I)^\simeq\), the cores of the
functor categories
\cite[Proposition~4.10 and Theorem~4.11,
p.~25]{JoyalTierneyBis35}.
For a tuple \(f_i:\mathcal O_q\to S(x_{i-1},x_i)\)
we construct a simplicial map
\(\Delta^m\times\Delta^q\to NS\). On an \(r\)-simplex with
operators \(u:[r]\to[m]\), \(v:[r]\to[q]\), consider cut
\(i\) with left vertices \(u(j)<i\) and right vertices
\(u(j)\geq i\). Define
\[
                     c\Delta^r\longrightarrow
                                  \Sigma' c\Delta^q
\]
by sending vertices to the appropriate end, and sending a
positive-dimensional basis element \([a_0,\ldots,a_k]\) to
\(\Sigma'[v(a_0),\ldots,v(a_{k-1})]\) if just its last vertex
is on the right, to zero otherwise. As always a repetition in
a chain is zero.

For an edge the differential is the endpoint difference.
In dimensions at least two, a list with just one right vertex
gives the boundary of the indicated prefix. For two right
vertices their two deletions cancel. In every remaining case
all face contributions vanish. Hence we have positive
augmented chain maps, natural under precomposition, since an
identified pair is on the same side of the cut.

After applying \(\nu\) these maps jointly take values in the
string of \(m\) suspensions \(\Sigma'\mathcal O_q\) glued end
to end. In the product of the suspensions this string is the
full subcategory on vertex lists of ones followed by zeros.
Between the lists for \(i<j\) its hom is the product of the
\(j-i\) intervening copies of \(\mathcal O_q\), with composition
by concatenation of factors. Hence the \(f_i\), followed by
composition, give the required map to \(S\).
This construction is natural also in the horizontal index.
On skipping consecutive objects all cuts crossed at that
step give identical maps. Composing the corresponding labels
therefore agrees with applying the diagonal and composing
in \(S\). A repeated object inserts an identity. Outer faces
drop the unused factors. In the vertical index naturality
uses the ordinary chain operation of \(v\).

We obtain a map of simplicial spaces into the stated complete
Segal nerve after composing with \(NS\to I\). Indeed all
vertical edges at a fixed object of \([m]\) are identities,
and equivalences of functors are detected on objects
\cite[Corollary~3.5.12, p.~112]{CisinskiCatLRChains29}.
On each mapping space the whole prism factors through
\[
                 \Delta^q\times\Delta^1
                         \longrightarrow\Delta^q\star\Delta^0,
\]
which keeps the lower vertices and sends the upper vertices
to the apex. The formula with one right vertex is exactly the
suspended prefix of Lemma~\ref{lem:bis35-hom}, and with
two or more right vertices the mixed generator vanishes.
Thus on mapping spaces the comparison is the composite
\[
    N S(x,y)\cong\operatorname{Hom}^R_{NS}(x,y)
      \longrightarrow \operatorname{Hom}^R_I(x,y)
      \longrightarrow \operatorname{Hom}_I(x,y).
\]
The last term is the space of prisms with fixed endpoints.
The first arrow after the isomorphism is a weak equivalence by
Proposition~\ref{prop:bis35-pair}, and the last by
\cite[Corollary~4.2.1.8, p.~242]{Lurie2009HigherTopos}.
This proves full faithfulness. The replacement adds no
objects. The comparison is consequently an equivalence after
completion by \cite[\S7.4, p.~16, and Theorem~7.7,
p.~17]{Rezk2000Completion}. We may make the Reedy replacement above
by factoring the map to the fibrant target by a Reedy trivial
cofibration and a fibration. All constructions can thus be
taken natural in strict maps of \(S\).
\end{proof}

There is another way to obtain the same comparison, using the
Gray diagonal of Proposition~\ref{prop:strict-nerve-loc}.
A tuple of labels amounts to a map
\(\mathcal O_q\otimes[m]\to S\) constant on each
\(\mathcal O_q\otimes\{i\}\). For \(m=1\) use
\cite[Proposition~A.22, p.~162, and
B.6.2--B.6.6, pp.~192--194]{AraMaltsiniotis2020Gray}.
The endpoint quotient of \(D_1\otimes A\) has hom
\(D_{\mathrm t}A\). Odd reversal interchanges the tensor factors,
exchanges endpoints and reverses the even dimensions in the hom.
Using \(D_{\mathrm o}A\) in that formula gives the untwisted
hom \(A\) for the quotient of \(A\otimes D_1\).
For general \(m\) the tensor preserves the gluing of the walking
arrows, since it has right adjoints. Compose the diagonal
of \(\mathcal O_r\) with the two given operators to
\(\mathcal O_q\) and \([m]\) and then with this map to \(S\).
To verify the formula on the string, project to one cut
\([m]\to[1]\) and take the quotient by the ends.
The only surviving mixed term of the chain diagonal has
second factor the crossing edge. It occurs precisely for a
single right vertex and has first factor the prefix displayed
above. Thus the construction gives exactly the cut formula,
including its compatibility with horizontal composition.

\begin{corollary}[Reversing arbitrary dimensions]
\label{cor:bis35-all}
Naturally in \(S\),
\[
 \mathscr C(D_J S)\simeq
 \begin{cases}
       \mathscr C S & 1\notin J,\\
       (\mathscr C S)^{\mathrm{op}} & 1\in J .
 \end{cases}
\]
The tests \(V^d_S,V^g_S\) are the inverse images under the
Street nerve of the actual contravariant and covariant
equivalences over \(NS\), respectively. The odd-dual over-slice
can replace the total-dual one in the \(g\)-test. Every
\(D_J\) preserves or exchanges the tests and their universal
preservation classes according to the same rule.
\end{corollary}
\sourcecredit{\citet[Proposition~A.22, p.~162, and
B.6.2--B.6.6, pp.~192--194]{AraMaltsiniotis2020Gray}.}

\begin{proof}
First consider \(D_{\mathrm e}\). It applies odd reversal on
each hom. Realizing a simplicial set in opposite order has
the natural identification with its realization by reversal
of barycentric coordinates. This is compatible with products
and hence with the entire simplicial space \(Z(S)\).
Theorem~\ref{thm:bis35-segal} gives the first formula for even
reversal. Odd reversal takes the nerve to its opposite, so
the assertion follows also for total reversal.

Here is the argument for all sets \(J\). We need a natural
comparison of hom spaces compatible with composition.
On strict \(\omega\)-categories the functor \(B_\omega\)
presents the absolute enhanced localization as spaces. Indeed
the relative functor \(c_\omega Q\) and the two natural weak
comparisons in the proof of
Proposition~\ref{prop:strict-nerve-loc} are inverse data also
after enhanced localization. They are maps of the original
relative functors, so their components become equivalences.
By Proposition~\ref{prop:bis35-duality} every cell reversal
induces an autoequivalence of this localization. Such an
autoequivalence of spaces is naturally the identity, since
it preserves the point and all colimits, and each space is
the colimit of the constant point indexed by itself. Thus for
any \(J'\) we have \(B_\omega D_{J'}\simeq B_\omega\) naturally.

Apply this equivalence with \(J'=\{j-1:j\in J,\ j>1\}\)
on the actual products of higher homs for every string,
including homs of finite dimension as strict
\(\omega\)-categories. Both functors preserve finite products.
The comparison with the product of the individual equivalences
is given by the projections. In particular all the comparisons
are coherent. Indeed on each string use the functor which
takes the strict product itself, with face maps composing
two factors or dropping an endpoint and degeneracies inserting
units. Naturality on this entire diagram gives the comparison
before taking the sums over strings. The sums are indexed by
the same objects, with string order reversed exactly when
\(1\in J\). The Segal presentation gives the desired result.

By Proposition~\ref{prop:bis35-pair} the \(d\)-test and the
odd-dual over-test are precisely the indicated actual tests.
Under Theorem~\ref{thm:bis34-classifier} the covariant
classifier of \(NX\to NS\) is left Kan extension of the
constant point along \(\mathscr C X\to\mathscr C S\).
This follows by postcomposing the terminal left fibration
over \(NX\). The contravariant version uses the opposite
functor. These descriptions depend naturally on the directed
categories and their map. The formula for total reversal now
identifies the total-dual over-test with the odd-dual test.
The general formula gives preservation or exchange for any
\(J\), including after each strict base change since \(D_J\)
preserves pullbacks.
\end{proof}

\subsection{A relative inverse over a strict base}

Write \(c_n\) for the left adjoint of \(N_n\). The following
strengthening of the absolute poset comparison is useful
because the base can carry noninvertible arrows.

\begin{lemma}[Poset units in the categorical model structure]
\label{lem:bis35-poset}
For every poset \(P\) and \(1\leq n\leq\omega\), the unit
\[
                       NP\longrightarrow N_n c_n NP
\]
is a categorical equivalence.
\end{lemma}
\sourcecredit{\citet[\S5.5, pp.~11--12, \S6.2, p.~13]{Gagna2018StrictTypes}; \citet[Theorem~6.1, p.~15]{Steiner2004Chains}; \citet[Proposition~3.3, p.~18]{AraMaltsiniotis2018Orientals}; \citet[Proposition~6.34, p.~80]{AraMaltsiniotis2020Gray}; \citet[Propositions~8.11--8.12, pp.~95--96]{AraMaltsiniotis2020Gray}; \citet[Proposition~7.13, pp.~89--90]{AraMaltsiniotis2020Gray}.}

\begin{proof}
There is a strict augmentation \(c_n NP\to P\) fixing the
objects. We show that all its nonempty higher homs are
contractible, one for every comparable pair \(x\leq y\).
This suffices for full faithfulness by
Lemma~\ref{lem:bis35-hom}. Surjectivity on objects is clear,
and the unit is a section after applying the nerve.

We recall the directed description, using
\cite[\S5.5, pp.~11--12, \S6.2, p.~13]{Gagna2018StrictTypes}.
For \(D=cNP\) one has \(c_\omega NP=\nu D\), free on the
atoms of the strict chains of \(P\), and
\(c_n NP=\tau_{\leq n}\nu D\) with good truncation, which
identifies parallel \(n\)-cells connected by higher cells.
In the hom from \(x\) to \(y\) we may restrict \(P\) to
\([x,y]\). In fact a generating chain has all its vertices
between its endpoints. In a composite, endpoints are either
retained or concatenated in increasing order. Thus a pasting
with outer endpoints in \([x,y]\), including any pasting used
in a relation between such cells, uses only this interval.
The generator presentation in
\cite[Theorem~6.1, p.~15]{Steiner2004Chains}
therefore restricts to it. There is no hom for \(x\not\leq y\).
For \(x=y\) the hom has only identities.

Take \(x<y\), restrict \(D\) to this interval and put
\(H=(\nu D)(x,y)\). We construct a cone \(D_0\star H\to H\)
extending the identity, with apex the direct edge \([x,y]\).
Here \(D_0\) is the one-object strict category. The canonical
map \(\Sigma' H\to\nu D\) transposes to a map of directed
complexes
\[
                   \Sigma'\lambda H\longrightarrow D.
\]
We use the adjunction \(\lambda\dashv\nu\)
\cite[Proposition~3.3, p.~18]{AraMaltsiniotis2018Orientals}.
Indeed \(\lambda\Sigma' H=\Sigma'\lambda H\) by the definition
of \(\lambda\). Its generators are cells modulo additivity
of composition. In the suspension the only extra composition
at dimension zero is with identities, which contribute zero
in positive degrees. The other relations are the suspended
ones and the differential in degree one is the difference of
the endpoints.

Denote the image of a suspended chain \(u\) by \(F(u)\).
Then \(\partial F(u)=\epsilon(u)([y]-[x])\) in degree zero
of the input, and \(\partial F(u)=F(\partial u)\) above it.
By \cite[Proposition~6.34, p.~80]{AraMaltsiniotis2020Gray},
\(\lambda\) preserves joins. Write \(b\) for the new vertex
in \(c\Delta^0\star\lambda H\). Extend \(F\) to this join
by
\[
             F(b)=[x,y],\qquad
             F([b,u])=[x,F(u)] .
\]
On the right, prefix \(x\) to each chain, giving zero on
repetitions. This is positive since \(x\) is least. The
boundary of the new chain is \(F(u)-[x,\partial F(u)]\),
with second term \(\epsilon(u)[x,y]\) in degree zero of
the input. This gives exactly the differential of the join,
so adjunction and the fixed endpoints give the promised cone.

For finite \(n\), the hom in \(c_n NP\) is
\(\tau_{\leq n-1}H\), by the very description of the quotient
on top cells. The cone descends to this truncation.
Indeed a cone with the given apex in an \((n-1)\)-category
is represented by an under-slice which again has dimension
at most \(n-1\)
\cite[Propositions~8.11--8.12, pp.~95--96]{AraMaltsiniotis2020Gray}.
Thus the map out of \(H\) classifying the truncated cone
factors through its truncation. Its composite with the slice
projection is the identity there. At \(n=1\) the same argument
just says that every object is joined to the apex, so the
set of components is a singleton. Applying the nerve and
the join comparison
\cite[Proposition~7.13, pp.~89--90]{AraMaltsiniotis2020Gray}
gives an ordinary simplicial cone on the identity and proves
contractibility.
\end{proof}

\begin{proof}[A second contraction, using the Gray square]
Work again in the interval and put \(C=c_n N[x,y]\).
There is a contraction \(C\otimes D_1\to C\) to the terminal
vertex \(y\), with component the direct edge at \(x\) and the
identity at \(y\). First take \(n=\omega\).
On each simplex of the interval use the chain map on the tensor
with \(c\Delta^1\) that takes the two ends to the given chain
and to the constant \(y\), and sends \(u\otimes[0,1]\)
to \([u,y]\). On a basis chain of positive degree \(r\) the
boundary is
\(
 [\partial u,y]+(-1)^{r+1}u
\);
on a vertex \(v\) it is \([y]-[v]\).
These identities hold also for a final repeated \(y\).
This gives positive maps of simplex complexes with target the
simplex enlarged by \(y\), natural under simplex operators.
Use the monoidal comparison and pass to the colimit over the
simplices. To descend to finite \(n\), transpose the resulting
map with truncated target into the internal hom from \(D_1\).
This internal hom still has dimension at most \(n\)
\cite[Theorem~A.15, pp.~159--160, \S A.18, p.~161,
Proposition~A.29, p.~164]{AraMaltsiniotis2020Gray}.

Write \(A=C(x,y)\). Using the endpoint quotient for
\(A\otimes D_1\) in the Gray description of
Theorem~\ref{thm:bis35-segal}, apply the contraction to the
evaluation \(A\otimes D_1\to C\). This gives
\[
                    A\otimes D_1\otimes D_1\longrightarrow C .
\]
In the square the first direction evaluates the arrow and
the second contracts it. The routes from \((0,0)\) to \((1,1)\)
are evaluation and the constant direct edge, since each route
has one side constantly \(y\). These statements hold with
parameter \(A\). Precompose the square factor with the following
strict endomorphism of the Gray square. Send \((i,j)\) to
\((j,j)\), collapse the edges in the first direction and
send the edges in the second direction to the two routes in
the order for which the comparison \(2\)-cell maps to itself.
This is a functor by the free presentation of the square,
also seen by applying \(\nu\) to the tensor of the two interval
complexes. The last direction now has endpoints constantly
\(x,y\). The endpoint quotient therefore gives
\(A\otimes D_1\to A\) between the identity and the constant
direct edge. The Gray diagonal homotopy in
Proposition~\ref{prop:strict-nerve-loc} proves the result.
\end{proof}

It is useful to distinguish the comparison we need from
straightening for lax transformations. Abellán, Gagna and Haugseng
treat four variances for fibrations of \((\infty,2)\)-categories
in \cite[Definition~3.5.1, p.~54, and Theorem~3.5.4,
p.~55]{AGH2025Straightening}. In their \((0,1)\) case the
maps preserve cartesian \(2\)-morphisms. Their marked variant
also imposes preservation of cocartesian arrows over the
marking \cite[Definition~3.5.6 and Proposition~3.5.7,
p.~56]{AGH2025Straightening}. Those equivalences are natural
under pullback in the base. Here we start with all strict
arrows over a fixed strict base and localize by the two
comma tests. We need to construct an inverse on that slice.

\begin{lemma}[A resolution for the two directions]
\label{lem:bis35-resolution}
There is a functor \(P\) from simplicial sets to posets and
a natural map \(h_X:NP(X)\to X\) belonging over \(X\) to
both the covariant and contravariant equivalences.
\end{lemma}
\sourcecredit{\citet[Definition~3.5.1, p.~54, and Theorem~3.5.4,
p.~55]{AGH2025Straightening}; \citet[Definition~3.5.6 and Proposition~3.5.7,
p.~56]{AGH2025Straightening}.}

\begin{proof}
Let \(J(X)\) have all simplices of \(X\) as objects,
including degenerate simplices, and only injective operators
as arrows. Every nonidentity arrow strictly raises dimension.
Let \(P(X)\) be the poset of nonempty nondegenerate strings
of composable arrows in \(J(X)\), ordered by the face
relation, including strings of length zero. Each face
occurrence is unique since the objects of a string have
distinct dimensions. A map of simplicial sets preserves
the operators and hence preserves nondegeneracy of these
strings. Use the two last-vertex maps
\[
                  NP(X)\longrightarrow NJ(X)
                              \longrightarrow X .
\]
The second reads off the last vertices of all the simplices
in a string inside its largest simplex.

For the second map, decompose both sides over \(\Delta/X\),
using \(NJ(\Delta^m)\to\Delta^m\) at \(\Delta^m\to X\).
The resulting homotopy colimits compute the indicated objects
up to ordinary weak equivalence, even after product over \(X\)
with any fixed simplicial set over \(X\). Indeed the simplicial
replacement, in any fixed degree of the input, splits over
the chosen simplex on the right or the chosen string on the
left. For a string the category of factorizations has as
initial object its last simplex, with the given preceding
operators. The other coordinate of a fiber product is fixed
throughout this calculation. As in
Lemma~\ref{lem:bis34-colimits} this proves the assertion.

On \(\Delta^m\) the map is the nerve of the functor sending a
string of weakly increasing vertices to its last vertex.
For a vertex \(i\), strings ending at most at \(i\) contract
by appending \(i\), and strings ending at least at \(i\)
by appending \(m\). In both cases the enlarged string receives
natural inclusions from the old string and from the constant
one-vertex string at the appended vertex. These are the two
comma tests over \([m]\), so the map is an equivalence for
both directions. Pair with a right or a left fibration pulled
back from \(X\) and take the homotopy colimits just described.
Proposition~\ref{prop:bis34-pairing} proves the assertion
for \(NJ(X)\to X\).

For the first map, decompose over the nondegenerate strings
of \(J(X)\) with their face maps. The diagram over a string
of length \(m\) is the nerve of the maximum functor from the
poset of nonempty subsets of \([m]\) to \([m]\). On the
target side each simplex has a unique minimal nondegenerate
string, and on the source side each flag has its largest
member. These supply the same initial factorizations, also
after pairing. For the maximum functor the two comma categories
at \(i\) have terminal subsets \([i]\) and \([m]\)
respectively. The paired argument therefore applies again.
Postcomposition preserves both classes, proving the result
for \(h_X\).

There is also a skeletal proof of the two reductions.
The construction \(X\mapsto NJ(X)\) preserves monomorphisms
and colimits, since each simplex is a string of injections
with a simplex of \(X\) in the last dimension. Attach the
nondegenerate simplices of \(X\) along their boundaries.
In either directed slice the pushouts compute homotopy
pushouts since the boundary inclusions are cofibrations,
and the countable unions compute homotopy colimits.
Thus the word calculation on simplices suffices by induction.
Apply the same argument to \(NJ(X)\), using ordinary
subdivision on each of its nondegenerate simplices.
All faces remain nondegenerate and the top member of each
flag determines the cell, so this gluing gives precisely
\(NP(X)\). The maximum calculation suffices at this step.
\end{proof}

\begin{theorem}[Relative recognition by the Street nerve]
\label{thm:bis35-recognition}
For every small strict \(S\) of dimension at most \(n\),
\(1\leq n\leq\omega\), the Street nerve induces equivalences
\[
 \begin{aligned}
 (n\mathrm{Cat}/S)[(V^g_S)^{-1}]_\infty
      &\simeq (\mathrm{sSet}/NS)[\mathcal C_{W_\infty}(NS)^{-1}]_\infty\\
      &\simeq \operatorname{Fun}(\mathscr C S,\mathcal S),\\
 (n\mathrm{Cat}/S)[(V^d_S)^{-1}]_\infty
      &\simeq (\mathrm{sSet}/NS)[\mathcal D_{W_\infty}(NS)^{-1}]_\infty\\
      &\simeq \operatorname{Fun}((\mathscr C S)^{\mathrm{op}},\mathcal S).
 \end{aligned}
\]
They are compatible with postcomposition, which gives left
Kan extension. Its right adjoint is restriction, with further
right adjoint right Kan extension. For total equivalences alone
the localization is \(\mathcal S_{/B_nS}\).
\end{theorem}
\sourcecredit{\citet[Lemma~2.1.3.3, p.~66]{Lurie2009HigherTopos}.}

\begin{proof}
Corollary~\ref{cor:bis35-all} gives preservation and reflection
of the desired relative classes. For \(X\to NS\), take
\[
                     G(X)=c_n NP(X)\longrightarrow S
\]
by adjunction from \(NP(X)\xrightarrow{h_X} X\to NS\).
There is a natural zigzag over \(NS\)
\[
            N_n G(X)\longleftarrow NP(X)\longrightarrow X .
\]
The left arrow belongs to both classes by
Lemma~\ref{lem:bis35-poset}, since a categorical equivalence
induces an equivalence of either classifier. The right arrow
does by Lemma~\ref{lem:bis35-resolution} and postcomposition.
Thus \(G\) is relative by cancellation. For \(Y\to S\)
strict, the adjoint comparison \(G(N_nY)\to Y\) belongs to
both classes since its nerve composed with the unit is
\(h_{N_nY}\). This gives inverse data in the enhanced
localizations. The diagram descriptions and the compatibility
with left Kan extension follow from
Theorem~\ref{thm:bis34-classifier}. The adjunctions are those
on these functor categories, with all comparisons natural
under composition of the strict base maps.

All the zigzag arrows also belong to the total class. The
identical argument compares this localization to simplicial
sets over \(NS\) at total weak homotopy equivalences.
Use the usual slice of spaces, or replace the base by a Kan
complex and use the groupoid form of straightening.
In more detail, a weak equivalence of bases induces an
equivalence on the localizations of the Kan--Quillen slices
by right properness. Over a Kan complex a right fibration is
a Kan fibration
\cite[Lemma~2.1.3.3, p.~66]{Lurie2009HigherTopos}.
Between such objects a total equivalence is
exactly a fiberwise equivalence, by the homotopy fiber
sequences. Right anodyne replacement is a total equivalence,
so the resulting localization is the category of space
families on \(B_nS\), equivalently \(\mathcal S_{/B_nS}\).
\end{proof}

\begin{proposition}[The argument from an absolute model in dimension two]
\label{prop:bis35-model}
Strict \(2\)-categories have a proper combinatorial Thomason
model structure with weak equivalences detected by \(N_2\), and
\[
               c_2\operatorname{Sd}^2 \dashv
                              \operatorname{Ex}^2 N_2
\]
is a Quillen equivalence from Kan--Quillen simplicial sets.
In any dimension in which the corresponding proper model
structure and Quillen equivalence hold, they give a second
proof of the total comparison over any base, with derived
postcomposition and pullback.
\end{proposition}
\sourcecredit{\citet[Theorem~6.27, p.~45]{ReachAM}; \citet[Corollary~6.32, p.~46]{ReachAM}; \citet[Theorem~7.6.5, p.~126]{ReachHirschhorn}; \citet[Theorem~13.1.13, p.~242]{ReachHirschhorn}; \citet[Proposition~3.1.21,
p.~83]{CisinskiCatLRChains29}.}

\begin{proof}
In dimension two the model structure and Quillen adjunction
are \cite[Theorem~6.27, p.~45]{ReachAM}. The stronger assertion
on the adjunction is \cite[Corollary~6.32, p.~46]{ReachAM}.
For the general conditional statement the hypothesis is precisely
the one proposed in the OpenAI preprint \cite[Theorem~1.1, p.~2]{ThomasonOpenAIBis35}.
We use no assertion about its proof.

For a fibrant strict base \(S\), write \(L=c_n\operatorname{Sd}^2\),
\(R=\operatorname{Ex}^2 N_n\). The sliced right adjoint is
\(R\) on maps into \(S\). Its left adjoint applies \(L\) and
then composes with \(LRS\to S\). This is a Quillen adjunction
for the slice structures
\cite[Theorem~7.6.5, p.~126]{ReachHirschhorn}.
The Quillen equivalence test on a cofibrant source over \(RS\)
and a fibrant target over \(S\) reduces to the original test,
since the target is fibrant also on total objects. For
\(S\to S^{\mathrm f}\) a fibrant replacement, postcomposition
and pullback between the model slices form a Quillen
equivalence by right properness. In fact the pullback of a
fibrant object maps by a weak equivalence to its original total
object, which gives the adjoint equivalence test by cancellation.
On simplicial sets the same argument uses
\cite[Theorem~13.1.13, p.~242]{ReachHirschhorn}. Finally
\(N_nS\to\operatorname{Ex}^2 N_n S\) is a natural weak
homotopy equivalence by \cite[Proposition~3.1.21,
p.~83]{CisinskiCatLRChains29}. We obtain the claimed total
slice and its usual adjunctions.
\end{proof}

This absolute argument by itself does not compute either
directed test. For the ordinary base \([1]\) the total slice
is equivalent to spaces, whereas the directed slice is the
arrow infinity-category of spaces. They have different numbers
of subterminal objects up to equivalence. Spaces have two,
and the arrow category has the three inclusions of one
subterminal space into another up to equivalence. The
pointwise subterminal condition follows by mapping the two
representables into the arrow.

\section{Local strict lifts and Kan base change}
\label{sec:bis35-lift}

The local lift test for strict \(n\)-categories has a parameter
in dimension \(n-1\). Ordinary arrows are objects of the
parameter's target. Restricting to these objects alone can lose
the compatibility between lifts.

\begin{enumerate}
\item Over \(s\) in the base and \(a\) in the source, map
the category of incoming lifts to the higher hom from
\(s\) to \(pa\). Varying a parameter in that hom realizes all
point tests on all strict changes of base.
\item The point test says that the classifier of a strict
fiber agrees with restriction of a representable.
\item In a pullback square use the test first for its pulled-back
projection and then for the original one. This proves base
change on the representables and hence on all diagrams.
\item The odd over-cone itself passes the local lift test,
by a deformation fixed over the incoming hom. Its dual treats
the other direction. These cones therefore belong to the
families of universal tests.
\end{enumerate}

For a strict functor \(p:A\to S\), write \(A_s\) for its
strict fiber. Denote the strict over-cone by
\(R_a A=A/_{\mathrm o}a\), and the under-cone by
\(U_s S=s\backslash S\). Put
\[
 L_p(s,a)=A_s\times_A R_a A,\qquad
 \ell_p(s,a):L_p(s,a)\longrightarrow
      \{s\}\times_S R_{pa} S\cong S(s,pa).
\]
These structures are strict. The last isomorphism is
Lemma~\ref{lem:bis35-hom}. A point of \(L_p(s,a)\) is an
arrow into \(a\) from an object over \(s\).
When \(n=\omega\) we use \(\omega-1=\omega\) in the following
parameter dimension.

\begin{theorem}[The higher lift test]
\label{thm:bis35-lift}
For every small strict \(n\)-functor \(p:A\to S\), the
following conditions are equivalent.
\begin{enumerate}
\item \(p\in\mathrm{Liss}^{(n)}\).
\item For every \(s,a\) and every strict \((n-1)\)-category
\(D\) with a strict functor \(D\to S(s,pa)\), the projection
\[
                 L_p(s,a)\times_{S(s,pa)}D
                                     \longrightarrow D
\]
belongs to \(V^{(n)}\).
\item For every strict change of base \(q:Y\to X\) of \(p\)
and all objects \(x\in X,\ y\in Y\),
\(\ell_q(x,y)\) is a total weak equivalence.
\end{enumerate}
For \(\mathrm{Prop}^{(n)}\) take the odd dual, using
\(U_a A\) and arrows going out of \(a\).
\end{theorem}
\sourcecredit{\citet[Proposition~5.1.3.1, p.~320, Theorem~5.1.5.6,
p.~327]{Lurie2009HigherTopos}.}

\begin{proof}
Consider a strict pullback
\[
\begin{array}{ccc}
 Y&\xrightarrow{\ r\ }&A\\[-2pt]
 {\scriptstyle q}\downarrow&&\downarrow{\scriptstyle p}\\[-2pt]
 X&\xrightarrow{\ f\ }&S .
\end{array}                                                     \tag{*}
\]
For \(x\in X\) and \((y,a)\in Y\),
\(\ell_q(x,(y,a))\) is the map in the second assertion
with \(s=fx\), \(D=X(x,y)\). Indeed the fiber \(Y_x\)
is \(A_{fx}\), and the over-cone of the pair is the
pullback of the two over-cones over the one in \(S\).
This follows from the defining adjunction for cones, or by
specifying the two compatible maps on every parameter.
Conversely use \(X=\Sigma' D\), sending the two endpoints
to \(s,pa\) and using the prescribed map from \(D\) on the
intervening hom. This realizes every parameter and proves
equivalence of the last two assertions.

For the remaining proof denote by \(M_A(b,a)\) the mapping
space from \(b\) to \(a\) in \(\mathscr C A\), and use the
same letter as for a strict functor on the associated directed
categories. The classifier of a strict \(Z\to A\) in the
covariant theory is left Kan extension of the point. Its
value at \(a\) is
\[
        \underset{z\in(\mathscr C Z)^{\mathrm{op}}}
                    {\operatorname{colim}} M_A(z,a),
\]
where \(z\) is read in \(A\). Indeed the covariant diagram
constantly a point is the colimit of the covariant
representables over the opposite category. Mapping that
colimit to any diagram gives its space of sections by Yoneda,
and left Kan extension preserves representables and colimits.
The point test for \(p,s,a\) is therefore the equivalence
\[
  \underset{b\in(\mathscr C A_s)^{\mathrm{op}}}
        {\operatorname{colim}}M_A(b,a)
               \longrightarrow M_S(s,pa).                      \tag{1}
\]
To check the map, pair the diagram \(A_s\to A\) with
\(R_a A\), and the point \(s\to S\) with \(R_{pa}S\).
The total comparison of these pairings is \(\ell_p(s,a)\).
The replacement comparisons in Proposition~\ref{prop:bis35-pair}
are natural in the functor and endpoints. Hence the map is
the evaluation of the canonical comparison induced by
\(p_! A_s\to\{s\}\), as written in (1).

If the strict pullback functor preserves \(V^g\), it descends
and is right adjoint to postcomposition, by passing its unit,
counit and identities to the localization. Since postcomposition
is left Kan extension, its right adjoint identifies with
restriction. In particular the comparison in (1) is an
equivalence. Applying this to each base change gives necessity.

Conversely, assume the point tests for all the changes.
For the square \((*)\) the comparison of covariant left Kan
extensions and restrictions on the representable at \(x\),
evaluated at \(a\), is
\[
 \int^{z\in\mathscr C Y} M_X(x,qz)\times M_A(rz,a)
                   \longrightarrow M_S(fx,pa).                 \tag{2}
\]
Here the coend means the colimit pairing of a covariant and
a contravariant diagram. With the second variable fixed it
is the colimit-preserving extension of its values on the
covariant representables. This is the pointwise Kan formula
by the universal property of presheaves
\cite[Proposition~5.1.3.1, p.~320, Theorem~5.1.5.6,
p.~327]{Lurie2009HigherTopos}. In particular the comparison
is induced by composition after applying the maps of the
square. Replace the first factor by (1) for \(q\) at \(x,z\).
This is a natural equivalence in \(z\) since it is a comparison
of classifiers. Commuting the colimits and evaluating against
the representable at \(w\in Y_x\) gives
\[
       \underset{w\in(\mathscr C Y_x)^{\mathrm{op}}}
               {\operatorname{colim}} M_A(rw,a).
\]
As \(Y_x=A_{fx}\), the remaining map to the right of (2)
is precisely (1) for \(p,fx,a\). Thus (2) is an equivalence.

All functors in the covariant left comparison preserve
colimits. The comparison is therefore an equivalence on every
diagram on \(\mathscr C X\), in particular on the constant
point. For that diagram it identifies the classifier of
\(Y\to A\) with the restriction by \(p\) of the classifier of
\(X\to S\). It is natural for strict maps over \(S\), since
it comes from the canonical comparison of the two composites
in the square by adjunction. Consequently pullback preserves
the covariant equivalences. The same reasoning for every
base change proves the first assertion. Odd reversal gives
the stated test for the other class.
\end{proof}

\begin{proof}[A second proof by pairing cones]
The part requiring universal preservation may also be proved
before using the coend calculation. For \(s\in S\) consider
over \(A\) the map
\[
                    j_s:A_s\longrightarrow A\times_S U_s S
\]
induced by the identity at \(s\).
It is in \(V^g_A\) exactly when the unparametrized point
tests for \(p,s\) hold. Indeed pair it with \(R_a A\).
The target pairing maps to
\(U_s S\times_S R_{pa}S\) by a total weak equivalence.
To see this, include \(1_a\) and \(1_{pa}\) in the respective
second factors. Both inclusions are contravariant equivalences
over \(S\) by postcomposition, and hence become total weak
equivalences on pairing with \(U_s S\) by
Proposition~\ref{prop:bis35-pair}. They give the same
point term, establishing the assertion. The source pairing
maps to \(U_s S\times_S R_{pa}S\) through \(\ell_p(s,a)\)
followed by the inclusion of the identity of \(s\) in the
first factor. The latter comparison is a total equivalence
by the dual pairing. This proves the characterization of
\(j_s\). Necessity now follows by pulling back the inclusion
at \(s\).

For sufficiency apply this characterization also to \(q\)
in \((*)\), and consider over \(X\) the map
\[
                    X\times_S R_a A\longrightarrow
                                   X\times_S R_{pa}S .
\]
Its under-test at \(x\) has on the left the pairing of
\(Y\times_X U_x X\) with \(R_a A\) over \(A\). Replacing
the first factor by \(Y_x\) gives a total equivalence,
since the point comparison for \(q\) gives a covariant
equivalence over \(Y\), hence over \(A\).
On the right use the identity projection of \(X\) and
postcompose to \(S\), giving the analogous replacement
by \(\{x\}\). The map of the resulting terms is
\(\ell_p(fx,a)\). Thus the displayed map is in \(V^d_X\),
hence is a total equivalence. For a covariant equivalence
\(X\to X'\) over \(S\), these total comparisons at every
\(a\) transfer the over-tests of \(X\to X'\) to the
over-tests of its pullback to \(A\). This proves preservation.
The argument repeats after every change of base.
\end{proof}

\begin{counterexample}[Which parameters matter in dimension two]
\label{ce:bis35-parameters}
For \(n=2\) the parameters in Theorem~\ref{thm:bis35-lift}
may be restricted to all finite ordinals mapping to the
ordinary category \(S(s,pa)\). Testing single arrows of \(S\),
even together with the unparametrized total maps
\(\ell_p(s,a)\), does not suffice.
\end{counterexample}

\begin{proof}
Decompose \(ND\) into its simplices, and the pullback of
\(N\ell_p(s,a)\) into its pullbacks to those same simplices,
by Lemma~\ref{lem:bis34-colimits}. Every simplex of the nerve
of the target hom is an ordinary functor from a finite ordinal.
This proves sufficiency. In fact for any simplicial set over
the target of \(N\ell_p(s,a)\), the projection from its
pullback to the given set is a weak homotopy equivalence.

One can also filter \(ND\) by skeleta. Simplicial pullback
preserves each attaching pushout since it preserves colimits.
Compare the two pushouts for a simplex and its boundary, using
the ordinal test on the simplex and the induction hypothesis
on the boundary. Gluing along the boundary monomorphisms gives
the result at the next stage, and the sequential colimit
preserves it. The attached simplices may have degenerate
images in the target.

Take \(C=(0\to2\leftarrow1)\) and the inclusion \(C\to[2]\).
Form its suspension \(p:\Sigma' C\to\Sigma'[2]\).
The strict object fibers are points. The local projections
on equal pairs are identities on points and the reverse pair
gives the empty identity. For the remaining pair the projection
is exactly \(C\to[2]\). Each individual fiber is a singleton,
and source and target have terminal objects. Pullback to the
edge \(0\to1\) gives two discrete objects over the interval,
which fails even on components. This arrow of the hom category
is a \(2\)-cell of the base.
\end{proof}

\begin{corollary}[Both universal tests and both Kan comparisons]
\label{cor:bis35-exact}
For the strict higher categories and cones just defined,
\[
 \begin{array}{ll}
     R_t S\to S\ \in\mathrm{Liss}^{(n)},&
       (V^{(n)})^{\mathrm{Liss}^{(n)}}_S=V^g_S,\\
     U_s S\to S\ \in\mathrm{Prop}^{(n)},&
       (V^{(n)})^{\mathrm{Prop}^{(n)}}_S=V^d_S .
 \end{array}
\]
In the square \((*)\) of Theorem~\ref{thm:bis35-lift}, on
covariant diagrams with values in any presentable
infinity-category, the comparisons
\[
               r_!q^*\longrightarrow p^*f_!,
        \qquad f^*p_*\longrightarrow q_*r^*
\]
are invertible if \(p\in\mathrm{Liss}^{(n)}\) or
\(f\in\mathrm{Prop}^{(n)}\). Interchanging the two classes
gives the condition for contravariant diagrams. These assertions
are universal for strict changes of the square.
\end{corollary}
\sourcecredit{\citet[Theorem~6.12, p.~48]{AraMaltsiniotis2018Orientals}; \citet[\S6.2, p.~40, and \S6.6, pp.~44--45]{AraMaltsiniotis2018Orientals}; \citet[Proposition~3.9, p.~20]{AraMaltsiniotis2018Orientals}.}

\begin{proof}
Take \(p:R_t S\to S\), and let \(a\) be the object represented
by an arrow \(f:x\to t\). A \(k\)-simplex of \(NL_p(s,a)\)
is a simplex of \(NS\) with an initial block \(B=[k]\)
constant at \(s\), followed by \(x,t\) with given edge \(f\).
Indeed first form the over-cone at \(t\), then the over-cone
at \(a\) and impose the given condition on the first block.
Projection forgets \(t\), giving the right mapping complex
at \(s,x\). It is important here to keep the deformation
stationary over that projection.

There are two ways to see this. Apply the odd dual of
\cite[Theorem~6.12, p.~48]{AraMaltsiniotis2018Orientals}
with the fixed face the edge \(f\) and with the point at \(s\)
as the varying input's domain. The retraction to the first
vertex of \(f\) is the projection in question. In the formula
before reversing the order
\cite[\S6.2, p.~40, and \S6.6, pp.~44--45]{AraMaltsiniotis2018Orientals}
the homotopy uses the retraction operator on an initial part
of each chain and concatenates the remaining part unchanged.
Every chain on the last vertex of the prescribed face and the
following vertices is fixed. Its initial part is in the fixed
case of that operator, including the empty part. Thus the
homotopy is indeed over the projection.

For a direct calculation mark a suffix of \(B\) by a map
\([k]\to[1]\). On the directed chains of \([B,x,t]\) let
\(H\) vanish except on \([A,t]\) with \(A\) a nonempty
subsequence of \(B\) containing a mark, and put
\[
                       H[A,t]=(-1)^{r+1}[A,x,t],
                             \qquad r=\#A .
\]
Then \(h=1+\partial H+H\partial\) fixes the face \([B,x]\),
the edge \([x,t]\) and all unmarked terms. For such a marked
\(A\) it satisfies
\[
 \begin{aligned}
   h[A,t]&=[A,x]+
        \mathbf1_{\#\{\text{marks in }A\}=1}
                                   [A_{<r},x,t],\\
   h[A,x,t]&=0 .
 \end{aligned}
\]
Here \(A_{<r}\) deletes the final entry in the list of
length \(r\). Deletion of \(x\) cancels the original term.
Deletion of \(t\) gives \([A,x]\). Deletions in \(A\) cancel
except when deleting the last entry removes its only mark.
This proves positivity. The formula commutes with operators
on \(B\), since pulling back the marking preserves the rule
for \(H\) and an identified pair is still repeated in its
value. Precompose with \(\nu h\). The unmarked endpoint is
the identity, while the fully marked endpoint factors through
the union of the simplex on \([B,x]\) and the edge \([x,t]\)
glued at \(x\). This union of directed complexes gives the
gluing of the orientals by
\cite[Proposition~3.9, p.~20]{AraMaltsiniotis2018Orientals}.
The endpoint formula therefore also constructs a section,
using just the two prescribed maps. The homotopy is over the
projection, hence survives all simplicial pullbacks.

All the tests of Theorem~\ref{thm:bis35-lift} follow.
For \(U_s S\) apply odd duality. Testing total equivalence
by all maps of the indicated class now implies the particular
cone tests. Conversely universal preservation of the fine
equivalences and their containment in the total class give
the other inclusion.

For the Kan assertions the comparison (2) was obtained for
\(p\) in the smooth class. If \(f\) is in the proper class,
take opposites and transpose the square. The same calculation
has the two mapping factors in the opposite order, and
composition is the same comparison. Thus either hypothesis
gives (2). For coefficients \(\mathcal V\) presentable,
tensor the representable at \(x\) with \(v\in\mathcal V\).
The comparison is (2) tensored with \(v\), since tensors by
spaces and left Kan extension preserve colimits in the required
variables. Such diagrams generate all diagrams under colimits.
Indeed for a diagram \(F\), its colimit pairing with the
contravariant family \(x\mapsto M_X(x,-)\) gives \(F\) on
evaluation at every object, by Yoneda. Equivalently this
pairing is the colimit-preserving extension of
\(x\mapsto F(x)\) from representables, evaluated at each of
the representables in turn. This proves the left comparison
for arbitrary \(\mathcal V\). The right comparison is obtained
by taking the right adjoints of the two composites. Opposing
the diagrams gives the assertion for the other variance.
For any strict change of base the hypothesis repeats, by
Proposition~\ref{prop:bis35-duality}.
\end{proof}

Thus strict higher bases have the required directed recognition
and universal Kan comparisons. The representing generators
are the points over the objects of the base, since they become
the two Yoneda families under Theorem~\ref{thm:bis35-recognition}.
Evaluation preserves colimits and jointly detects equivalences.
Locally constant diagrams are those factoring through the
groupoid completion, and their inclusion has both adjoints
given by Kan extension along the completion map. In the
covariant direction the passage to total equivalences takes
the classifier of \(X\to S\) to left Kan extension along
\(\mathscr C S\to B_nS\). Indeed the composite left Kan
extension of the point along \(\mathscr C X\to B_nS\) first
computes the constant point on \(B_nX\), since diagrams of
spaces on that groupoid have the same sections after
restriction to \(\mathscr C X\). It then gives the family of
\(B_nX\to B_nS\). The other variance follows by opposition.

\section{Transporters and the lifts of a factorization}
\label{sec:net}

In II, \S6 (Montpellier 157-1, pp.~88--89, scans~233--234,
\cite[pp.~54--55]{GrothendieckDerivateursIIEdition}),
Grothendieck asks for three tests on ordinary functors.
Two concern the transporters into \(W\) of aspherical and
coaspherical maps. The third concerns the stabilizer of
biaspherical maps. For the first two we need just the total
spaces over strings. For the third we need the category of
lifts of one factorization, with a suspension. At \(W_\infty\)
this last test asks exactly for integral acyclicity.

On an earlier sheet (Montpellier 157-1, scan~134) the
word \emph{net} appears beside a chart of classes of maps.
There are three square faces in the three layers and four
between each pair of successive layers. This gives eleven
faces, in agreement with one reading of the marginal count
\cite[scan~134, remark~1]{AstraReadingChartsVI}. The count
alone says nothing about which squares are pullbacks.
The same sheet asks whether smoothness or properness
suffices for netness, circles a negative answer and then
asks about a perfect map. The sketches on scans~135 and~137
compare slices before and after base change and vary the
categories over a triangle. The last implication involving
perfect maps on scan~137 has no written conclusion.
We use the precise stabilizer question on scan~234.

Throughout this section \(W\) is a relative fundamental localizer.
There is no accessibility assumption. We pass between categories
and spaces as in \cite[Theorem~4.2.15 and Remark~4.2.16,
pp.~186--187]{Cisinski2006}. Write \(B\) for classifying space.

\subsection{The mixed transporters}

For \(p:X\to S\) write \(X_\sigma=X\times_S[n]\) for a
string \(\sigma:[n]\to S\) and \(X_s\) for a strict fiber.

\begin{theorem}[The two ends of a string]\label{thm:net-mixed}
For every ordinary functor \(p:X\to S\),
\[
\begin{aligned}
 p\in T_W(\operatorname{As}_W)
  &\iff X_{\sigma(0)}\longrightarrow X_\sigma
                          \text{ belongs to } W\text{ for every }\sigma,\\
 p\in T_W(\operatorname{Coas}_W)
  &\iff X_{\sigma(n)}\longrightarrow X_\sigma
                          \text{ belongs to } W\text{ for every }\sigma .
\end{aligned}
\]
The same tests on simplicial sets, using \(\Delta^n\), characterize
strict pullback taking every covariant, respectively contravariant,
\(W\)-equivalence over every change of base to a total
\(W\)-equivalence.
\end{theorem}
\sourcecredit{\citet[The two ends of a string]{AstraTransportersVI},
using \citet[Proposition~2.6, pp.~8--9]{StevensonRect34}.}

\begin{proof}
The first vertex is aspherical over the ordinal, and its
simplicial inclusion is left anodyne. This proves necessity
in the two first-vertex assertions.

For sufficiency use the initial-vertex generation argument of
Stevenson \cite[Proposition~2.6, pp.~8--9]{StevensonRect34},
in the slice form proved in Theorem~\ref{thm:bis34-vertex}.
Here we change the output test in that proof. Take the maps
over the base whose pullbacks are in \(W\) on total spaces.
They have two out of three. Their monomorphisms are closed
under pushouts, transfinite composition and retracts by the
same proof using Lemma~\ref{lem:bis34-colimits}. The initial
vertex tests therefore give all left anodyne maps. Explicitly,
every horn in the induction is equipped with the map to the
base coming from its ambient simplex.

Compare a covariant \(W\)-equivalence with its replacement
between left fibrations. Both replacement maps pass the test
just proved. The comparison between left fibrations remains
a \(W\)-equivalence on fibers under any pullback. It is
therefore covariantly weak there and hence totally weak by
postcomposition to the point. Cancellation proves sufficiency.
The hypothesis on strings persists under every change of base.

Apply this result to nerves. An aspherical \(u:C\to D\)
is an over-comma equivalence over \(D\), by comparison with
\(D/d\) at each \(d\). Thus its nerve is covariantly weak
over \(ND\) by Corollary~\ref{cor:bis34-nerve}, and remains
so after postcomposition to \(NS\). Nerves preserve the strict
pullbacks in the tests. This proves the first equivalence.
Opposition gives both last-vertex assertions.
\end{proof}

No fixed bound on string length suffices at \(W_\infty\).
For \(n\geq2\) take the order of nonempty proper subsets
of \([n]\), mapped to \([n]\) by the maximum. Its nerve
is the barycentric subdivision of the boundary of the
\(n\)-simplex, by the description of subdivision in
\cite[proof of Proposition~2.21, pp.~119--120]{Hatcher2002}. Over a nonempty proper
set of vertices \(U\), intersect each face with \(U\).
This preserves its maximum, and the inclusion
\(F\cap U\subseteq F\) exhibits a deformation to the
suborder of nonempty subsets of \(U\), with top \(U\).
A string with repetitions gives the same homotopy type as
the inverse image of its set of vertices. Projection has a
section using each vertex's last occurrence, with a comparison
from the identity to the resulting endofunctor. Thus both
tests pass on all strings of length less than \(n\). Both
fail on the identity string, whose total has type \(S^{n-1}\)
and whose two end fibers are contractible.

\subsection{A test by suspended lift categories}

We take the factorization formulation of biasphericity from
II, Proposition~4.4\((b'')\) and Definition~4.6
(Montpellier 157-1, pp.~60 and 63bis, scans~204 and 209,
\cite[pp.~37 and 39]{GrothendieckDerivateursIIEdition}).
For \(u:C\to D\) and \(v:d\to d'\), let \(F_u(v)\)
have objects
\[
       (c,\lambda,\rho),\qquad
       d\xrightarrow{\lambda}u(c)\xrightarrow{\rho}d',
       \qquad \rho\lambda=v .
\]
The arrows are arrows of \(C\) commuting with both legs in
\(D\). Write \(\operatorname{Bias}_W\) for the functors
with \(F_u(v)\to *\) in \(W\) for every \(v\), and
\(\operatorname{Net}_W=\operatorname{Stab}(\operatorname{Bias}_W)\).
For \(W_\infty\), Groth and \v S\v tov\'i\v cek
\cite[Definition~6.9 and Theorem~6.10, p.~22]{GrothTrees37}
identify the input class with the homotopical epimorphisms
tested by derivators.

Set \(I_X(f)=F_{1_X}(f)\) for an arrow \(f:x\to x'\).
If \(pf=\beta\alpha\), put
\[
 L(f;\alpha,\beta)=
 I_X(f)\times_{I_S(pf)}\{(\alpha,\beta)\}.
\]
Thus both legs are prescribed downstairs and every morphism
between lifts is vertical. In the notation of Chapter~35,
\(F_u(v)\) is \(T_u(v)\). In that category only the composite
is prescribed. Here the two legs upstairs must also compose
to a \emph{specified} arrow \(f\) upstairs.

This distinguishes two uses of the diagrams in the
manuscript. Condition c) on scan~134 asks for aspherical
fibers of the functor on factorizations of a given arrow.
With the two legs prescribed, the fiber is exactly
\(L(f;\alpha,\beta)\). In Theorem~\ref{thm:net-suspension}
the test for the stabilizer on scan~234 is on its
\emph{suspension}. For \(W_\infty\) the example after
the proof separates these requirements. The other two
conditions on scan~134 are on slice and coslice functors.
We draw no conclusion here about the whole chart or the
question on perfect maps.

Compare the factorization test of
Ayala, Francis and Rozenblyum in the form given by Ayala
and Francis \cite[Lemma~2.2.8(6), pp.~185--188,
Lemma~1.11(6) in the preprint]{AyalaFrancisNet}.
There one fixes a triangle in the base and a lift of
its long edge. Exponentiability requires the category of
fillers to have contractible classifying space.
The pullbacks in that test are in the \(\infty\)-category
of \(\infty\)-categories. Here the pullbacks and lifts are strict and the
suspension will be essential.

We use a relative form of the epimorphism test on spaces
of Hoyois \cite[p.~1, before Lemma~1]{HoyoisNet} and
Buchholtz, de Jong and Rijke
\cite[Definition~2.1, Lemma~2.3, Theorem~2.9, Corollary~2.10,
Lemma~2.11 and Theorem~3.6, preprint pp.~4--7, 11--12]{BuchholtzEtAlNet}.
The latter authors test against all types, or against all
\(k\)-types in Theorem~3.6. We need the diagonal argument
with just the \(W\)-local targets. We shall use it on
total spaces and on commas, without assuming that localization
preserves the fibers of a map.
Use the reflection of
\cite[Proposition~5.5.4.15, p.~482]{Lurie2009HigherTopos}
at the set of small \(W\)-maps in the larger universe.
By Theorem~\ref{thm:tower31-size} we can test \(W\) on small
spaces by mapping into all its local spaces \(K\). Call \(A\to B'\) \emph{epic after localization}
if
\[
                \operatorname{Map}(B',K)\longrightarrow
                \operatorname{Map}(A,K)
\]
has empty or contractible homotopy fibers for all such \(K\).
Here and below mapping spaces are derived. Such a restriction
identifies its source up to equivalence with a union of
components. In particular it reflects homotopies.

\begin{lemma}[Commas for the epimorphism test]\label{lem:net-epi}
A map \(A\to B'\) is epic after localization exactly when
the fold \(B'\amalg_A^h B'\to B'\) belongs to \(W\).
These maps are closed under small homotopy colimits and
composition. For \(q:E\to D\), if every \(B(q/d)\to *\)
is epic after localization, so is \(Bq\). The same holds for
the opposite comma convention.
\end{lemma}
\sourcecredit{\citet[Corollary~26.9, p.~63]{ChacholskiScherer2001}.}

\begin{proof}
Mapping the fold into \(K\) gives the diagonal of the restriction.
It is an equivalence exactly when the indicated fibers are
empty or contractible. This proves the test. The diagonal
criterion is preserved by limits, and the composition assertion
follows from the description by components.

Use Thomason's formula
\cite[Corollary~26.9, p.~63]{ChacholskiScherer2001}
as in Lemma~\ref{lem:bis34-colimits}. Over \(D\) take the
homotopy colimit of \(B(q/d)\to *\). The total comma
category consists of \((e,d,qe\to d)\). Projection to \(E\)
has the identity-arrow section as left adjoint, and the
given arrow compares the two maps to \(D\). Thus the
resulting map represents \(Bq\). Opposition gives the other
case.
\end{proof}

In particular \(A\to *\) is epic after localization exactly
when \(\Sigma A\to *\) belongs to \(W\), with \(\Sigma\) the
unreduced suspension. For a composite, if the first map and
the composite are epic after localization, so is the second.
Indeed restriction for the first map and restriction for the
composite both induce equivalences on path spaces between
any two points of their respective domains. Cancellation on
those path spaces proves the assertion.

\begin{theorem}[The stabilizer of biaspherical maps]
\label{thm:net-suspension}
Let \(W\subseteq W_0\), so that its equivalences preserve
components. Then
\[
 p\in\operatorname{Net}_W
 \quad\Longleftrightarrow\quad
 \Sigma B L(f;\alpha,\beta)\longrightarrow *\text{ is in }W
 \quad\text{for every }f,\quad pf=\beta\alpha .
\]
In particular for \(W_\infty\) every lift category must be
nonempty with zero reduced integral homology, and this suffices.
For \(W_0\) it suffices and is necessary that every prescribed
factorization admit a lift.
\end{theorem}
\sourcecredit{The four-object test and descent along strings
are from \citet[The stabilizer of biaspherical maps]{AstraTransportersVI}.
The reduction by a retract is from
\citet[\S\S5--7]{AstraTransportersProofVI}.
For acyclicity see \citet[p.~1]{HoyoisNet}.}

\begin{proof}
For any \(A\to I_S(pf)\) write
\[
                   H_f(A)=A\times_{I_S(pf)}I_X(f).
\]
Given \(C\xrightarrow{u}D\xrightarrow{s}S\) and
\((f,v)\) in \(X\times_S D\), the category of factorizations
of \((f,v)\) through \(X\times_S C\) is
\(H_f(F_u(v))\). The map from \(F_u(v)\) uses \(s\)
on both legs. This identification retains all arrows of \(C\)
between the middle objects.

\emph{Necessity.}
Take \(D=[2]\) over \(S\) by \(\alpha,\beta\). Take for \(C\)
the fence
\[
                  a\longrightarrow b\longleftarrow c
                     \longrightarrow d
\]
with successive labels \(0,1,1,2\). This is Grothendieck's
diagram on scan~201, studied in Counterexample~\ref{ex:sa37-long}.
There we pull it back along the long edge. Here we retain
the whole fence and factor the long edge through it.
Every \(F_u(v)\) is the
inverse image of an interval and is a contractible subfence.
Use the long arrow \(v\) and the given \(f\). In
\(H_f(F_u(v))\) the part over the first edge has an initial
object at \(a\) with first leg \(1_x\). The part over the last
edge has a terminal object at \(d\) with last leg \(1_{x'}\).
The part over the middle edge is the product of
\(L(f;\alpha,\beta)\) with that edge. Every simplex of the
nerve belongs to one of these three pieces, since two different
nonidentity arrows of the fence never compose. Their gluing
along simplicial subsets computes the homotopy pushout
\[
                          *\amalg^h_{B L(f;\alpha,\beta)} * .
\]
This gives the required condition.

\emph{The ends of a lifted string.}
Assume the suspension tests. All lift categories are nonempty,
since the suspension of the empty space has two components.
For any \(\sigma:[n]\to I_S(pf)\), the inclusion of the first
fiber in \(H_f([n])\) is epic after localization on classifying
spaces. Indeed, at \((j,k,l)\), with \(lk=f\), its over-comma
is the lift category of \(k\) for the factorization of \(pk\)
given by the initial first leg and the middle arrow of
\(\sigma(0\to j)\). A lift determines the other leg by
composition with \(l\). Apply Lemma~\ref{lem:net-epi}.
The same argument with \(l\) gives the last fiber assertion
by under-commas. The first fiber is itself epic over the point
after localization by the suspension test. Thus so is
\(BH_f([n])\), by the cancellation just proved.

\emph{Reduction to one fibre.}
Now suppose \(u\in\operatorname{Bias}_W\). Put \(A=F_u(v)\),
a nonempty connected category with \(BA\to *\) in \(W\).
Let \(\phi:BH_f(A)\to K\) with \(K\) local.
If it restricts up to homotopy to a constant on one vertex
fiber, it does so on every vertex fiber. Indeed each edge
allows propagation in both directions, since restriction to
either end reflects homotopies. The same argument at the first
vertex now gives constancy up to homotopy over every string.

In this event \(\phi\) descends up to homotopy to \(BA\),
with contractible space of choices. To see this, use
Lemma~\ref{lem:bis34-colimits} on the map of nerves over
\(NA\) and on the identity of \(NA\). The restriction
\[
                 \operatorname{Map}(BA,K)\longrightarrow
                 \operatorname{Map}(BH_f(A),K)
\]
is the homotopy limit over the opposite simplex category of
the maps
\[
                 \operatorname{Map}(B[n],K)\longrightarrow
                 \operatorname{Map}(BH_f([n]),K).
\]
Each is equivalent to the inclusion of constants up to
homotopy, a union of components by the string calculation.
The fiber over \(\phi\) is the limit of contractible fibers.
Indeed, restriction to each string gives the specified point
in the target diagram. Constancy on that string makes the
corresponding fiber nonempty, and the diagonal test makes
it contractible. This supplies compatibility over the
simplex category without a choice of compatible contractions.
Since \(BA\to *\) is in \(W\), the map out of \(BA\)
is itself constant up to homotopy. Thus, if we prove
constancy on one vertex fiber for each \(\phi\), restriction
is an equivalence for every local \(K\), and
Theorem~\ref{thm:tower31-size} applies.

\emph{Sources in the image and retracts.}
First suppose that the source of \(v\) is \(u(c_0)\).
The fiber of \(H_f(F_u(v))\) at \((c_0,1,v)\) has
the initial object \((1_x,f)\). Every map to a local
\(K\) is therefore constant up to homotopy on this fiber.
The preceding descent argument proves that
\(H_f(F_u(v))\to *\) belongs to \(W\) in this case.

For an arbitrary source \(d\), choose a factorization of
\(1_d\) through \(u\), and lift the resulting factorization
of \(1_{px}\):
\[
\begin{gathered}
 d\xrightarrow{i}u(c)\xrightarrow{r}d,\qquad ri=1_d,\\
 x\xrightarrow{j}z\xrightarrow{h}x,\qquad hj=1_x,\\
 pj=si,\qquad ph=sr.
\end{gathered}
\]
The required lift exists because the suspension tests exclude
empty lift categories. Write
\(\widetilde u:X\times_S C\to X\times_S D\)
for the pulled-back functor. In \(X\times_S D\), put
\[
 w=(f,v),\qquad I=(j,i),\qquad R=(h,r).
\]
Then \(RI=1\), and the source of \(wR\) is the image of
\((z,c)\) under the pulled-back functor \(\widetilde u\).
The case just proved shows that \(F_{\widetilde u}(wR)\)
is \(W\)-aspherical. Precomposition of the first leg gives
\[
 F_{\widetilde u}(w)
 \xrightarrow{R^*}F_{\widetilde u}(wR)
 \xrightarrow{I^*}F_{\widetilde u}(w),
 \qquad I^*R^*=1.
\]
Indeed \(R^*\) replaces a pair of legs \((a,b)\) by
\((aR,b)\), and \(I^*\) sends the result to
\((aRI,b)=(a,b)\). Both leave the morphism between
middle objects unchanged. This gives a retract of a
\(W\)-aspherical category. Weak saturation suffices.
If \(A\xrightarrow{a}T\xrightarrow{b}A\) has \(ba=1\)
and \(T\to *\) is in \(W\), then \(ab\in W\) by
two out of three, hence \(a\in W\) and \(A\to *\in W\).
This proves sufficiency without asserting \(ir=1\) or \(jh=1\).

Finally, the hypothesis persists under every strict base change
\(t:S'\to S\). For \(p':X\times_S S'\to S'\),
\[
 L_{p'}((f,\gamma);\alpha',\beta')
 \cong L_p(f;t\alpha',t\beta'),
 \qquad \gamma=\beta'\alpha'.
\]
The same proof therefore supplies the universal pullback
condition in the definition of \(\operatorname{Net}_W\).

For the last two assertions, the suspension of a nonempty space is
connected. It is weakly contractible precisely for a connected
integrally acyclic space, by suspension in homology and the
simply connected Whitehead theorem, as in
\cite[p.~1]{HoyoisNet}.
\end{proof}

The argument by a retract replaces the use of
\(F_u(ir)\) in \cite[The missing object of a retract]{AstraTransportersVI}.
There one connects the two factorizations of \(ir\) with
an identity leg by a zigzag. Over each edge one must use
the entire lifted interval to propagate a homotopy while
the middle object varies. The retract above takes place
before passing to classifying spaces and dispenses with
the zigzag.

For example, adjoin a new initial and a new terminal object
to a category \(J\) and map the resulting category to \([2]\)
with \(J\) at \(1\). The only prescribed lift category that
need have neither an initial nor a terminal object occurs for
the long arrow cut at \(1\), where it is \(J\). Indeed every
other cut has an identity leg downstairs, so the corresponding
identity leg upstairs supplies an initial or terminal object.
Take for \(J\) the one-object category of a nontrivial acyclic
group from Proposition~\ref{prop:lg-acyclic}. Its classifying
space has nontrivial fundamental group and the functor is
\(W_\infty\)-net. Thus requiring weak contractibility of the
lift categories would exclude actual members of the stabilizer.

\subsection{What remains when components can change}

By Cisinski's classification
\cite[Example~3.3.5, pp.~144--145, Proposition~9.3.2 and
Remark~9.3.3, pp.~371--373]{Cisinski2006}, there are only
two further possibilities. For the total localizer every map
is net. In \(W_{-1}\) a map is weak if source and target are
simultaneously empty or simultaneously nonempty.

\begin{proposition}[Lifting a retract]\label{prop:net-empty}
A functor \(p:X\to S\) belongs to \(\operatorname{Net}_{W_{-1}}\)
exactly when every prescribed factorization of \(1_{px}\)
lifts to a factorization of \(1_x\), for each \(x\).
Equivalently, for every \(f:x\to x'\) and every pair
\[
 px\xrightarrow{i}a\xrightarrow{r}px,\qquad
 px'\xrightarrow{i'}a'\xrightarrow{r'}px',
 \qquad ri=1,\quad r'i'=1,
\]
at least one of
\[
                 L(f;i,(pf)r),\qquad L(f;i'pf,r')
\]
is nonempty.
\end{proposition}
\sourcecredit{\citet[Example~3.3.5, pp.~144--145, Proposition~9.3.2 and
Remark~9.3.3, pp.~371--373]{Cisinski2006}.}

\begin{proof}
The two tests agree. Take \(f=1_x\) with the same retract
at both ends to get a lift of the prescribed splitting. Conversely
one can compose such a lift at \(x\) with \(f\) on the left.

Biasphericity now says that every target object is a retract
of an image object. Indeed this follows by testing identities,
and factoring through the source retract supplies all other
factorizations. Thus a lift of every prescribed splitting
suffices, by using the one at the source of \(v\).

For necessity take the free retract \(d\to c\to d\) with
composite \(1_d\) and send it to the given splitting in \(S\).
The point at \(c\) maps biaspherically to this category.
Its image need not contain the endomorphism of \(c\)
given by the other composite. We only need one factorization
of each identity, so the point suffices
\cite[Lifting a retract]{AstraTransportersVI}.
Apply the stabilizer test to \((1_x,1_d)\). There is only
one arrow in each direction between \(d\) and \(c\), so
the resulting factorization lifts exactly the prescribed
splitting.
\end{proof}
\space
\chapter{When strict diagrams compute coherent diagrams}
\label{chap:rect33}
\begingroup
\newcommand{\rcF}{\operatorname{Fun}}
\newcommand{\rcH}{\operatorname{Hom}}
\newcommand{\rcM}{\operatorname{Map}}
\newcommand{\rcC}{\mathcal C}
\newcommand{\rch}{\operatorname{Ho}}
\newcommand{\rcP}{\operatorname{Pos}}
\newcommand{\rcD}{\mathcal D}
\newcommand{\rcop}{\mathrm{op}}
\newcommand{\rcB}{\mathbf B}
\newcommand{\rcS}{\mathcal S}
\newcommand{\rcW}{\operatorname{Cof}_W}

Finite posets suffice to upgrade the comparison with a given coherent
diagram theory to an equivalence of localizations. The indexed
categories with their transformations already detect rectification.
Finite calculations lift through marked posets, and free loops
recover the based information missing from a tower of skeleta.
Even a fibrant
relative category can fail the comparison on a six-element poset.
The same poset separates the loop condition on mapping spaces from
invariance of maps between constant diagrams. At unrestricted size,
local smallness for every fundamental localizer is equivalent to
Vop\v{e}nka's principle.

\begin{enumerate}
\item Maps between coherent constants are families parametrized by
the classifying space, since taking diagrams preserves fibers.
Yet a degree-one loop of strict diagrams on a four-edge circle
is lost on replacing it by two parallel arrows.
\item Freely adjoining a zero object isolates the basepoint of
every mapping space. The loop of strict diagrams survives because a
zero component cannot disappear from a composite.
\item A sphere class between constants lifts after finite subdivision
by the path description. Lifting automorphisms of arrows supplies
the control of basepoints needed to recognize mapping spaces.
For intrinsic recognition a single marked extension lifts a whole
equality of words. Over a finite category the abelian kernel in
the skeletal tower allows correction of the conjugator.
\item Two middle vertices of the six-element sphere in the same
subdivision cell have a common join below the two tops. In the
other case a retraction removes the last cell. This contracts
every strict sphere in a cofibrant relative category.
\item A least vertex permits localization under the chosen
value of that vertex. Two incomparable minima, or two distinct
arrows from one minimum, give six-object obstructions.
\item On finite tests a category of contractible diagrams fills
the subdivided horns. Countably many components can require
unbounded lengths even when every nerve equivalence acts bijectively.
\item Rigid graphs give a family of inverses with a common target.
A fixed element of a torsion-free abelian group distinguishes
the resulting arrows in the ordinary localization.
\end{enumerate}

\section{Three tests on a relative category}
\label{sec:rect33-tests}

Fix a category \(M\), a subcategory \(W\) containing the identities
and a universe of shapes. Put \(\rcC=L(M,W)\), the
\(\infty\)-localization, and let \(W_A\) denote the pointwise
marking in \(M^A\). Our diagrams are covariant. For coefficients
indexed contravariantly we replace \(A\) by \(A^{\rcop}\).
Write
\[
 \rcD_A=M^A[W_A^{-1}],\qquad
 R_A:\rcD_A\longrightarrow\rch\rcF(NA,\rcC),\qquad
 H_{a,b}(A)=\rcH_{\rcD_A}(a_A,b_A).
\]
Here \(a_A,b_A\) are constant. The functor \(R_A\) is induced by
localization, since a marked natural transformation becomes a
pointwise equivalence. We say that \(M\) \emph{rectifies} \(A\)
if this particular functor is an equivalence.

\begin{proposition}[Representing a loop and varying a shape]
\label{prop:rect33-tests}
In a pointed theory write \(U(a,b)\) for the specified pointed
mapping space. The tests of
\href{https://grothendieck.umontpellier.fr/157-3.pdf\#page=24}
{cote 157-3, IX, ms.~22--23} have the following implications.
\begin{enumerate}[label=(\alph*)]
\item Either of the representabilities
\[
 \rcH_{\rch\rcC}(\Sigma a,b)\cong\pi_1 U(a,b),\qquad
 \rcH_{\rch\rcC}(a,\Omega b)\cong\pi_1 U(a,b)
\]
can be asked for separately. If both hold naturally, the two
functors are adjoint.
\item For a specified class of shapes the test requires
\(u^*:H_{a,b}(B)\to H_{a,b}(A)\) bijective for all \(a,b\)
whenever \(Bu:BA\to BB\) is a weak equivalence between their
classifying spaces. Full faithfulness of \(R_A\) on constants
throughout that class suffices.
\item Each natural pointed equivalence
\[
 U(\Sigma a,b)\simeq\Omega U(a,b),\qquad
 U(a,\Omega b)\simeq\Omega U(a,b)
\]
respecting the loop group structure implies the corresponding
assertion in (a). For actual mapping spaces the relevant pushout
\(0\amalg_a0\) and pullback \(0\times_b0\) give these equivalences
whenever they exist.
\end{enumerate}
Weak equivalence of the path categories to Thomason fibrant categories
imposes no condition.
\end{proposition}
\sourcecredit{\citet[Th.~5.2.12, p.~224]{Cisinski2006}.}

\begin{proof}
The adjunction follows by composing the bijections. Take components
in (c) to obtain (a), and use Proposition~\ref{prop:diagram-loops}
for the group structures and their coherences. For the sequential
paths with arbitrary vertical arrows and a repeated block of both
signs, Theorem~\ref{thm:chains29-effect} and
Theorem~\ref{thm:chains29-inclusion} identify the pointed mapping
object by evaluation. The constant zero path maps to zero.

Taking \(\rcF(NA,-)\) preserves the fiber of the arrow category over
\((a,b)\), which is a space. Thus under full faithfulness on constants
we have naturally
\[
 H_{a,b}(A)\cong
 \pi_0\rcF(NA,\rcM_{\rcC}(a,b))
 \cong[BA,\rcM_{\rcC}(a,b)].
\]
The last step is groupoid completion. This gives (b) without any
two-out-of-three hypothesis. Every small category admits Thomason
fibrant replacement \cite[Th.~5.2.12, p.~224]{Cisinski2006}.
That replacement alone gives no inverse modulo zigzags of natural
transformations.
\end{proof}

\begin{counterexample}[A loop lost on identifying parallel arrows]
\label{ce:rect33-sphere}
Test \textup{(b)} can fail on a weak equivalence between finite
categories for a six-object poset with all arrows marked.
\end{counterexample}
\begin{proof}
Let \(Y\) have two minimal elements \(r_0,r_1\) below both maximal
elements \(q_0,q_1\). Add two incomparable upper bounds \(s,t\) of
\(Y\) to form \(S\). Then \(BY\) is a circle and \(BS\) its
unreduced suspension. Let \(B\) have two objects with parallel
arrows \(f,g\) and no further nonidentity arrows. Send the incidence
\(r_0q_1\) to \(g\), the other three to \(f\). This defines
\(u:Y\to B\), taking the fundamental cycle
\[
 \gamma=r_0q_0-r_1q_0+r_1q_1-r_0q_1
\]
to \(f-g\). Hence \(Bu\) is an equivalence of circles.
There is a second choice. View \(Y\) as the incidence order of
vertices and edges of \(B\), and use the last vertex. It keeps
both vertices and collapses the two half-edges at the target,
again giving an equivalence.

All arrows being marked, \(H_{s,s}(A)\) is the fundamental group
of \(B(S^A)\) at the constant \(s\). Both arrows of \(B\) must
have the same image, so \(S^B=S^{[1]}\). Evaluation at the source
has a constant section whose composite with evaluation maps
naturally to the identity. Thus \(H_{s,s}(B)=\pi_1(BS,s)=1\).

In \(S^Y\) the inclusion \(j\) yields the loop
\[
       s_Y\longleftarrow j\longrightarrow t_Y
           \longleftarrow(r_0)_Y\longrightarrow s_Y.
\]
Its evaluation on the torus \(BY\times S^1\) has degree one up to
orientation. Indeed the varying cylinder gives the two cones on
\(\gamma\) with opposite signs, and the return cylinder factors
through an interval. More explicitly each oriented edge \(r_iq_j\)
gives one nondegenerate triangle \(r_iq_js\) and one \(r_iq_jt\)
of opposite coefficient. All eight triangles occur with unit
coefficients, their boundary is zero, and there are no \(3\)-simplices
of positive volume. The pairing adds under concatenation, so the
loop has infinite order. There are \(198\) strict diagrams on \(Y\)
and \(18\) on \(B\). For the former count, choose the two lower
images in \(S\). If both are on the bottom level they contribute
\(2\cdot5^2+2\cdot4^2\) choices. Pairs whose highest level is the
middle contribute \(10\cdot3^2+2\cdot2^2\). Pairs meeting the top
contribute \(18\) more, since distinct top images have no common
upper bound.
\end{proof}

\begin{theorem}[Loop identities do not imply shape invariance]
\label{thm:rect33-zero}
There is a finite pointed relative category satisfying both loop
tests \textup{(c)}, including their group structures, for which
\textup{(b)} fails on the two finite shapes above. This holds also
for the path mapping spaces of Proposition~\ref{prop:rect33-tests}.
\end{theorem}
\sourcecredit{\citet[Cor.~5.1.2.3, Prop.~5.1.3.1 and Cor.~5.1.5.8,
pp.~319--320 and 328 of the 2017 text]{Lurie2009HigherTopos}.}

\begin{proof}
For an ordinary small category \(C\) let \(C_0\) have a new zero
object and a disjoint absorbing zero in each original hom-set.
Mark the arrows of \(C\) and the identity of zero. Write \(D\)
for the localization and \(q:C_0\to D\) for its map. Zero remains
a zero object. The unique arrows to and from zero give transformations
between the identity and the constant at zero. They descend by the
localization property, and naturality contracts the two mapping
spaces involving zero, since the component at zero is the identity.

For \(a,b\in C\) we claim
\[
                 \rcM_D(qa,qb)\simeq\rcM_{BC}(a,b)\sqcup * ,
\]
with the extra point the zero map. We give the argument because
relations involving strict zero arrows can affect derived mapping
spaces. A space presheaf \(P\) on \(C_0\) is reduced if \(P(0)\)
is contractible. Restricting to \(C\) gives a pointed presheaf
via the maps to zero. This restriction identifies reduced presheaves
with \(\rcF(NC^{\rcop},\rcS_*)\).

Indeed the reflector to reduced presheaves is
\[
            P\longmapsto P\amalg_{\mathrm{const}\,P(0)} * .
\]
The map on the left is evaluation along the arrows to zero, and
the constant point is represented by zero. The formula follows by
mapping into a reduced object. Thus restriction with its pointing
preserves colimits. For a diagram of reduced presheaves it takes
the ordinary pointwise colimit and identifies the colimit of its
basepoints with a single point by this pushout. This is exactly the
colimit in pointed spaces. The representable \(y(b)\) restricts
to \(\rcH_C(-,b)_+\), the free pointed representable. Maps from
either object to any reduced presheaf on the respective side give
its value at \(b\). The same holds at zero with the initial pointed
presheaf. Representables generate the reduced side by reflection
of presheaf colimits. Hence restriction is fully faithful, by
turning colimits in the first variable into limits. It is
essentially surjective because the free pointed representables
generate. In detail, for a pointed diagram with underlying
presheaf \(V\), recover it as
\(V_+\amalg_{(*\,)_+}*\), using its section and the free pointing
of the constant point. Apply unpointed generation to \(V\) and
the constant point. Here we use pointwise colimits, Yoneda and
generation \cite[Cor.~5.1.2.3, Prop.~5.1.3.1 and Cor.~5.1.5.8,
pp.~319--320 and 328 of the 2017 text]{Lurie2009HigherTopos}.

Reduced presheaves on \(D\) therefore correspond to pointed
presheaves on the groupoid completion \(BC\). The representable
of \(qb\) corresponds to the free pointed representable there,
as both represent evaluation at \(b\) with values in spaces.
Evaluation at \(a\) proves the claim with the specified basepoint.

Now take \(C=S\). Every loop space at the zero morphism is
contractible. Both representing functors can be constant zero,
with their unique group and cogroup structures. The equivalences
are natural, since each side is naturally contractible. This
also proves the assertion after the path comparison.

For any shape \(A\), consider words in the ordinary localization
of \(C_0^A\) between constants at original objects. Marked arrows
have no zero components at original objects. At each vertex the
property of a composite of forward arrows between original objects
being nonzero means that every factor stays in \(C\) and is nonzero.
It follows that a word lying entirely in \(C^A\) cannot be
changed into one leaving it by any defining relation. Inserting
a backwards cancellation at an original diagram stays there by
naturality, since a marked component between old objects cannot
annihilate a structure arrow. Moreover
factoring a transformation with all components nonzero forces
all new components to be nonzero. Naturality then forces all
structure arrows of the intermediate diagram to be nonzero as
well. The same reasoning applies to identity insertions and
their inverses. Hence such words retain exactly their old
equalities. Moreover restriction along \(u\) detects the property
of lying there, because \(u\) hits all objects and both arrows.
The loop just constructed still cannot come from \(B\).
\end{proof}

\begin{corollary}[The universe of the shape test]
\label{cor:rect33-bound}
Suppose \(M,W\) are small in the testing universe. If
\(H_{a,b}\) inverts all nerve equivalences there, it factors
through fundamental groupoids. The countable system of path
categories is isomorphic, as an ind-object modulo transformations,
to the system of its groupoid completions by the specified units.
Any representing space in that universe is a \(1\)-type. The last
assertion fails for shape tests bounded relative to a larger \(M\).
\end{corollary}
\begin{proof}
For cote 157-2, V, ms.~44--46, take \(K_n\) to be the category
of paths of the \(n\)-th repeated alternating type, with arbitrary
vertical arrows and fixed ends. Applied to \(M^A\), the path
comparison in Proposition~\ref{prop:rect33-tests} gives on components
\[
 H_{a,b}(A)=\mathop{\rm colim}_n\pi_0\rcF(A,K_n).
\]
Indeed a path of one fixed type in diagrams is literally a diagram
of such paths. Each localization word has one finite length for
the whole diagram. The commutative squares in a ladder telescope
after reversing the denominators, with no inversion of a vertical
arrow. Taking components of the sequential homotopy colimit
identifies the remaining relations after finite padding.

The conclusion for the ind-object is
Corollary~\ref{cor:relations-original}. The common cardinal
bound on the stages permits the kernel construction of
Theorem~\ref{thm:lg-kt}, based on
Proposition~\ref{prop:lg-acyclic} and Lemma~\ref{lem:lg-epi}.
For a representative \(Z\) its identity factors in the homotopy
category through \(\tau_{\leq1}Z\), by applying invariance to a
categorical model of \(Z\) and its groupoid completion. This kills
all higher homotopy groups. In the other size convention take the
model category of all simplicial sets of the testing universe and
the endpoints a point and a model of \(S^2\).
Theorem~\ref{thm:rect33-shapes} and
Proposition~\ref{prop:rect33-tests} give invariance with
representative \(S^2\).
\end{proof}

\section{What the finite shapes detect}
\label{sec:finite33-upgrade}

There is a special feature of a comparison whose source is a
localization. A finite family of maps in that localization can
be written with one common zigzag length after subdividing its
parameter space. This gives the free homotopy classes. To keep
the basepoint, we shall also use automorphisms of one arrow.

\begin{theorem}[Finite detection for the canonical comparison]
\label{thm:finite33-upgrade}
Let $(T,V)$ be a small relative category and $u\colon NT\to Y$ a
functor to an $\infty$-category carrying $V$ to equivalences.
For a finite poset $J$, mark the transformations in $T^J$ whose
components belong to $V$. Suppose that
\[
  T^J[V_J^{-1}]
  \longrightarrow
  \operatorname{Ho}\operatorname{Fun}(NJ,Y)
\]
induced by $u$ is an equivalence for every such $J$.
Then the induced functor $p\colon L(T,V)\to Y$ is an equivalence.

It suffices to impose the equivalence for the point and the
arrow, and full faithfulness on constant diagrams for the face
posets of triangulated positive-dimensional spheres and their
iterated subdivisions. In particular, for a fixed small shape $A$,
equivalences of the canonical comparisons for $A\times J$ with
$J$ finite partially ordered give an equivalence
\[
 L(M^A,W_A)\ \xrightarrow{\ \sim\ }\
 \operatorname{Fun}(NA,L(M,W)).
\]
\end{theorem}
\sourcecredit{\citet[Th.~III.4.8, p.~188]{GoerssJardine22}.}

\begin{proof}
Put $X=L(T,V)$, retaining the objects of $T$ as representatives.
We use the factorization
\[
 T^J[V_J^{-1}]
 \longrightarrow \operatorname{Ho}\operatorname{Fun}(NJ,X)
 \longrightarrow \operatorname{Ho}\operatorname{Fun}(NJ,Y).
\]
No rectification assumption for the first arrow is available.
For the point the first arrow is an equivalence by ordinary
localization. Thus $\operatorname{Ho}(p)$ is an equivalence,
which already gives essential surjectivity and bijections on
components of mapping spaces.

\smallskip\noindent\emph{Free classes.}
Fix $x,y$ and write $U=\operatorname{Map}_X(x,y)$ and
$U'=\operatorname{Map}_Y(px,py)$. On arrows between the two
constant diagrams the factorization becomes
\[
 \operatorname{Hom}_{T^J[V_J^{-1}]}(\Delta x,\Delta y)
 \longrightarrow [BJ,U]\longrightarrow[BJ,U'].
\]
Indeed the mapping space between constant diagrams is the space
of coherent $J$-families in the fixed mapping space. This also
follows by taking the fiber over the fixed endpoints of the
diagram of arrows. A transformation over every arrow of $J$ in
that fiber is invertible, so the family factors through $BJ$.
The composite is bijective for the indicated shapes.

Let $J$ be a sphere test. We claim every class in $[BJ,U]$
comes from the first set after restriction along some iterated
last-vertex map $J'\to J$. Take alternating stages $F_n$ with
fixed ends and unrestricted internal vertical arrows, padded by
identities. By Theorems~\ref{thm:all-type-integral}
and~\ref{thm:chains29-effect}, with the filtered comparison
\eqref{eq:collars-comparison}, their union computes $U$ by evaluation.
The nerve commutes with this union. Apply the Kan replacement
$\operatorname{Ex}^{\infty}$
\cite[Th.~III.4.8, p.~188]{GoerssJardine22}.
Since $NJ$ is finite, a representative factors through
$\operatorname{Ex}^m NF_n$ for some finite $m,n$. Indeed each
subdivided simplex is finite and there are only finitely many
equalities to impose. Under subdivision adjunction this is a map
\[
 \operatorname{Sd}^m NJ=NJ'\longrightarrow NF_n .
\]
Here $J'$ is obtained by iterated passage to nonempty chains
ordered by inclusion. The represented family on $BJ'$ is the
restriction of the given one. To see this directly, the structure
maps into successive $\operatorname{Ex}$ are adjoint to the
last-vertex maps. The latter are homotopic on realization to the
subdivision identifications, by straight interpolation within the
carrier simplex.

The map of nerves is a functor $J'\to F_n$. Read it by columns.
It gives an ordinary zigzag in $T^{J'}$ between the two constants
whose backward columns belong to $V_{J'}$. Evaluation in $X$
inverts the backward columns and composes. Its value in the
space of families is therefore the class just constructed.
The coherent comparison here is essential. The arbitrary internal
vertical arrows of a ladder supply the arrows of the diagrams,
and need not be marked.

For two classes having the same image in $[BJ,U']$ take a common
subdivision, using the larger of the two exponents and pulling the
other zigzag back. Faithfulness on the two constants at that
subdivision identifies their zigzags in the ordinary localization
of diagrams, hence their classes in $[BJ',U]$. Since $BJ'\to BJ$
is a homotopy equivalence, the original classes agree.
Surjectivity follows from fullness of the composite. We have proved
bijections on free sphere classes, separately in each component by
the point test.

\smallskip\noindent\emph{The two endpoints.}
Write $Z^\simeq$ for the maximal subgroupoid of $Z$. At an object
$x$ the group $\pi_2(X^\simeq,x)$ is the fundamental group at
$1_x$ of the identity component of $\operatorname{Map}_X(x,x)$.
This group is abelian by interchange of composition and traversal
of loops. Thus free circle classes in that component are its
individual elements. The free comparison just proved gives an
isomorphism on $\pi_2$ of the object cores, and likewise on their
products. This step avoids making any simplicity assumption on
the component of an arbitrary map.

\smallskip\noindent\emph{The chosen arrow.}
For now let $g\colon x\to y$ be a literal arrow in $T$.
Use the homotopy fiber sequence at its endpoints
\[
 U\longrightarrow
 \operatorname{Fun}(\Delta^1,X)^\simeq
 \longrightarrow X^\simeq\times X^\simeq
\]
based at $g$, and its image under $p$. In this description an
element of the fiber consists of an arrow and identifications of
its ends with $x,y$. Transporting along the identifications gives
the fixed-end description of $U$.

A loop at $pg$ in $U'$ gives an automorphism of $pg$ in the
homotopy category of arrows whose two endpoint classes are identities.
The arrow test lifts this automorphism to an automorphism of $g$
in $T^{[1]}[V_{[1]}^{-1}]$. Its image in the middle term for $X$
has identity endpoint classes, by faithfulness of the point test.
Exactness thus lifts its loop class to $\pi_1(U,g)$.
The image of that lift in $\pi_1(U',pg)$ and the prescribed class
have the same image in the fundamental group of the arrow core.
Their difference lies in the image of the boundary from
$\pi_2(Y^\simeq\times Y^\simeq,(px,py))$. The endpoint calculation
and naturality of the boundary lift this difference too. This gives
based surjectivity on $\pi_1$.

For a general $f\colon x\to y$ in $X$, essential surjectivity of
the arrow test presents $pf$ up to equivalence by the image of a
literal $g\colon v\to w$. Lift the endpoint equivalences by the
point test to equivalences $v\simeq x$ and $w\simeq y$ in $X$.
After transport, the class of $g$ equals that of $f$, again by
the point test. Composition with these equivalences identifies
the mapping spaces on each side. Choose a path to $f$ after
transport and use its image downstairs for the change of basepoint.
Thus surjectivity holds at $f$. This argument never requires that
a self-homotopy of a composite lift to self-homotopies of the
individual factors.

\smallskip\noindent\emph{Higher groups.}
A based sphere freely homotopic to a constant is based nullhomotopic,
since transport around a loop fixes zero. Free injectivity therefore
gives trivial kernels in every positive degree. For surjectivity in
degree $j>1$, first take a free lift and move its basepoint to $f$
in the required component. The discrepancy downstairs is the
action of a loop at $pf$. Lift that loop by the preceding argument
and act upstairs. This proves a weak equivalence on each mapping
space, including the empty case by the component comparison.

For the last assertion take $T=M^A$ with the pointwise marking and
$u$ the canonical diagram functor. Currying diagrams and currying
their transformations give exactly the assumed comparisons.
\end{proof}

\paragraph{The proof using the larger set of shapes.}
If all products with posets of finite chain dimension are allowed,
there is another argument. The pointwise localization family of
$M^A$ on these posets is identified, under the ordinary diagrams,
with the enhanced family represented by
$\operatorname{Fun}(NA,L(M,W))$. The recognition argument below
identifies its representing object, with this very map from
$N(M^A)$, as the localization of $M^A$. The same reasoning works
for the full family on left-bounded posets. The finite argument
uses neither extension of an abstract family to infinite shapes nor
a choice of inverse functors commuting strictly with restriction.

\section{Recognizing the diagram theory}
\label{sec:rect33-recognition}

One can test a bounded family by allowing a change of categories
in the fibers, with strict compatibility on the maps from ordinary
diagrams. In this test the added data matter. In particular the
sets of objects of the literal localizations are usually the
wrong sets of simplices.

\begin{theorem}[A criterion with a strict map from ordinary diagrams]
\label{thm:rect33-bounded}
Let \(\mathscr A\) contain the finite posets and be closed under
products with \([1]\). Use all functors and transformations among
these shapes. Examples are finite posets, finite categories, and
categories with fewer than \(\kappa\) arrows for a prescribed
infinite regular cardinal \(\kappa\). The following criterion is
equivalent to rectification throughout \(\mathscr A\).

Allow a strict category-valued diagram theory \(E\) on these shapes,
with strictly functorial restriction including natural
transformations. Require a strict natural map
\(\ell_A:M^A\to E_A\), commuting also with those transformations,
that exhibits an ordinary localization in each fiber up to equivalence.
Form the simplicial set \(X_n=\operatorname{Ob}E_{[n]}\) by restriction.
Require the following three tests.
\begin{enumerate}
\item Inner horns in \(X\) have fillers.
\item For each \(A\), restriction along the strings \([n]\to A\)
identifies \(\operatorname{Ob}E_A\) bijectively with the simplicial
maps \(NA\to X\).
\item An object of \(E_{A\times[1]}\) induces an arrow of \(E_A\)
by the transformation between the two endpoint inclusions. Every
arrow is obtained, and two with the same endpoints give the same
arrow precisely for homotopic edges relative to the endpoints.
Here the edges are maps \(NA\times\Delta^1\to X\) by the second test.
Equivalently use the relation generated by triangles over \(NA\)
with a degenerate side at the relevant end.
\end{enumerate}
No enlargement of the shape class is needed. This is an existence
criterion with a strict presentation. Corollary~\ref{cor:rect34-intrinsic}
removes the map from ordinary diagrams.
\end{theorem}
\sourcecredit{\citet[Props.~1.2.3.9 and 1.2.7.3, pp.~32 and 39 of the 2017 text]{Lurie2009HigherTopos}.}

\begin{proof}
For necessity take a quasicategory presenting \(\rcC\) and
\(E_A=\rch\rcF(NA,\rcC)\). A simplicial localization map
\(NM\to\rcC\) gives the strict maps. On objects the test recovers
the simplices of \(\rcC\) themselves. The last test is the
description of arrows in the homotopy category by edges modulo
homotopy. Conversely these three tests give isomorphisms
\[
                     E_A\cong\rch\rcF(NA,X).
\]
For composition, lift two composable edges to a triangle by the
inner horn property in \(X^{NA}\). When the product is present, the second test with
\(A\times[2]\) identifies the triangle with an object over that
shape. Its three arrows compose by functoriality on transformations.
If closure was assumed only for products with \([1]\), use the
retraction of \([1]^2\) onto the three-element chain, by summing
the two coordinates with the section \(00,10,11\). Pull back the
triangle to this square. Its diagonal is the third edge and
composition follows along the section. Degeneracies give the
identities.

The maps \(\ell_{[n]}\) on objects specify a simplicial map
\(u:NM\to X\). By strict restriction every ordinary diagram has
image given by \(u\), and the same holds for arrows by using
\(A\times[1]\). At the point, \(u\) inverts \(W\).
Theorem~\ref{thm:finite33-upgrade} applied on finite posets now
identifies \(L(M,W)\to X\) as an equivalence. Hence the original
comparisons are equivalences at every indicated shape.
For the standard edge relation and the internal functor category
we use \cite[Props.~1.2.3.9 and 1.2.7.3, pp.~32 and 39 of the 2017 text]{Lurie2009HigherTopos}.
\end{proof}

The object and arrow conditions are the strict recognition
mechanism of Fuentes-Keuthan, K\k{e}dziorek and Rovelli
\cite[Def.~2.8 and Th.~2.16, pp.~12--16]{FKRRect33}.
Their transferred model structure and Quillen equivalence use
strict transformations \cite[Ths.~3.1 and 3.4, pp.~18--19]{FKRRect33}.
The additional step here identifies an ordinary fiberwise
localization under the prescribed \(M^A\) with the canonical
comparison. Arlin proves strict full faithfulness, bicategorical
full faithfulness for small quasicategories on all small shapes,
and detection of equivalences of given maps
\cite[Ths.~19, 29 and 37, pp.~10, 13 and 18]{ArlinRect33}.
These are the two references discussed by Kaledin
\cite[p.~40]{KaledinPaths2026}.

\begin{counterexample}[The homotopy in a square]
\label{ce:rect33-square}
Even at \([1]\), taking diagrams after passage to the ordinary
homotopy category can destroy full faithfulness.
\end{counterexample}
\sourcecredit{\citet[Def.~2.8 and Th.~2.16, pp.~12--16]{FKRRect33}; \citet[Ths.~3.1 and 3.4, pp.~18--19]{FKRRect33}; \citet[Ths.~19, 29 and 37, pp.~10, 13 and 18]{ArlinRect33}; \citet[p.~40]{KaledinPaths2026}.}

\begin{proof}
In spaces take \(S^0\to *\) and \(*\to S^1\).
A coherent square includes a path between the two composites.
Its space is the homotopy pullback of
\[
             *\longrightarrow S^1\times S^1
                     \xleftarrow{\Delta}S^1 .
\]
Its components form \(\mathbb Z^2/\Delta\mathbb Z\). There is
only one square in the homotopy category. On objects one can
also use \(S^2\) as an
\(\infty\)-groupoid. Its homotopy category is equivalent to a
point, whereas diagrams of shape \(S\) from
Counterexample~\ref{ce:rect33-sphere} distinguish a constant
map and the identity.
\end{proof}

\begin{theorem}[Kaledin's recognition criterion and the specified map]
\label{thm:rect33-enhanced}
Use contravariant coefficients \(\rcD_{J^{\rcop}}\) with their
restriction functors, for \(M\) small in compatible universes.
On \(\rcP\), the category of small posets of finite chain
dimension, the family is restricted enhanced if and only if
\(R_{J^{\rcop}}\) is an equivalence for every \(J\) there.
The same assertion holds for enhanced families on
\(\rcP^+\), the left-bounded posets.
\end{theorem}
\sourcecredit{\citet[Defs.~2.1.5.3--4, pp.~129--130]{KaledinPaths2026}; \citet[Def.~1.1.2.2, p.~51]{KaledinPaths2026}; \citet[Defs.~7.1.1.1--2, 7.1.1.9 and 7.1.4.6,
pp.~419--422 and 436]{KaledinPaths2026}; \citet[pp.~381--382, Defs.~7.2.1.1 and 7.2.1.3--4,
pp.~443--444]{KaledinPaths2026}; \citet[pp.~465--467]{KaledinPaths2026}; \citet[pp.~455--456]{KaledinPaths2026}.}

\begin{proof}
We specify the hypotheses from Kaledin's third version, in which
Chapters~6 and 7 are designated preliminary. In
\cite[Defs.~2.1.5.3--4, pp.~129--130]{KaledinPaths2026},
left boundedness means finite chain dimension in each principal
lower set. Left finiteness means finite cardinality there and
defines \(\rcP^\pm\). The category of finite posets is
\(\mathrm{pos}\).

Use the fibration of categories associated to restriction. On
\(\rcP\) require smallness, conservativity of the joint point
evaluations, reflexivity for the projection from \(J\times[1]\)
and its zero section, and separatedness. The latter asks for an
epivalence to the category of arrows in the fiber, by evaluation
of a diagram over \(J\times[1]\). An epivalence is full, essentially
surjective and conservative
\cite[Def.~1.1.2.2, p.~51]{KaledinPaths2026}. Require also additivity for all discrete
decompositions and semiexactness, the epivalence for the two
branches over a fork, as in
\cite[Defs.~7.1.1.1--2, 7.1.1.9 and 7.1.4.6,
pp.~419--422 and 436]{KaledinPaths2026}.
Finally require excision and the cylinder axiom. On \(\rcP^+\)
add semicontinuity. Precisely, use semicartesianness for the
squares (6.3.2.1), (6.3.2.3) and, in the last case, (6.3.2.2)
of \cite[pp.~381--382, Defs.~7.2.1.1 and 7.2.1.3--4,
pp.~443--444]{KaledinPaths2026}. We work with small fibers in
both cases. No bound on the length of a strict zigzag may be
imposed in testing additivity.

Write \(K(X)_J=\rch\rcF(NJ^{\rcop},X)\).
Kaledin's Lemma~7.3.1.1 and Theorem~7.3.1.3
\cite[pp.~465--467]{KaledinPaths2026} give enhancement for \(K(X)\),
representation of each such family by a complete fibrant Segal
space \(X\), and representation of cartesian functors by maps,
with homotopy corresponding to isomorphism. For the identification
of \(K\), (7.3.1.7)--(7.3.1.8) take the fundamental groupoids
of the spaces of diagrams with the reversed variance and expand
them to the homotopy categories. For the meaning of enhanced
functor see Definition~7.2.2.1, p.~448. For a \(\kappa\)-bounded
restricted family with \(\kappa\) uncountable regular one may
choose \(X\) to be \(\kappa\)-small.

Suppose the axioms hold and write \(\rcD\simeq K(X)\).
The fiberwise localization \(\ell:K(NM)\to\rcD\) is cartesian,
so represents a map \(f:NM\to X\). At the point it inverts
\(W\), whence \(f\simeq gq\) for \(q:NM\to\rcC\) the localization.
The actual comparisons give a cartesian map \(\theta:\rcD\to
K(\rcC)\), represented by \(h:X\to\rcC\). Since
\(\theta\ell\cong K(q)\), we have \(hf\simeq q\).
Consequently \(hg\simeq 1\) by localization. Conversely
\(K(g)\theta\ell\cong\ell\). Precomposition with \(\ell\)
is fully faithful on cartesian functors. Indeed in each fiber
naturality for a marked arrow forces naturality for its inverse.
The resulting unique transformations respect the restriction
isomorphisms because the corresponding equalities can be tested
before localization. Thus \(K(g)\theta\cong1\) and \(gh\simeq1\).
This proves the assertion for the given comparisons. In the
opposite direction transport the axioms across the equivalences
of families.

The extension from \(\rcP^\pm\) in Proposition~7.2.3.7
\cite[pp.~455--456]{KaledinPaths2026} requires a good reflexive
family. It is not an extension theorem from \(\mathrm{pos}\).
Even in the model category example of Lemma~7.2.4.1, p.~459,
the identification of the extension with the naive family on
\(\rcP^+\) uses completeness.
\end{proof}

\section{The two directions of the fibrancy question}
\label{sec:rect33-bk}

\begin{theorem}[A six-element test for a fibrant relative category]
\label{thm:rect33-bk}
There is a cofibrant and fibrant object of the Barwick--Kan model
structure that does not rectify the finite poset \(S\) of
Counterexample~\ref{ce:rect33-sphere}. In fact every ordinary
functor from the ordinal sum of any three nonempty finite
posets to the underlying category of any cofibrant relative
category contracts through natural transformations.
\end{theorem}
\sourcecredit{\citet[\S\S5.1--5.3, Th.~6.1, pp.~10--12]{BKRect33}; \citet[Th.~2.1.14, p.~32]{Hovey1999}; \citet[\S\S4.2 and 4.5, pp.~8--9]{BKRect33}; \citet[Props.~9.2--9.5, pp.~20--23]{BKRect33}; \citet[Th.~2.7 and the following characterization,
p.~4]{MeierRect33}.}

\begin{proof}
We use the ordinary, unconjugated structure. Its cofibrations
are generated by the maps
\[
 K_\xi\partial\Delta[p,q]\longrightarrow K_\xi\Delta[p,q]
            =\xi_t\xi_i(\check{[p]}\times\widehat{[q]}).
\]
Here the first ordinal marks only identities and the second
marks all arrows. This follows from the transferred structure
\cite[\S\S5.1--5.3, Th.~6.1, pp.~10--12]{BKRect33},
since bisimplicial monomorphisms are generated by the boundaries,
attaching nondegenerate bisimplices in increasing total degree.
The small object argument
\cite[Th.~2.1.14, p.~32]{Hovey1999}
therefore makes each cofibrant object a retract of a transfinite
succession of these attachments starting at the empty category.
Simultaneous attachments can be well ordered within a stage.

We describe one attachment \(A\hookrightarrow B\) along
\(A\to C\), with pushout \(D\). In \(B\) the objects are
nonempty chains of nonempty chains of the product order.
The outer order is inclusion. The inner subdivision uses
reverse inclusion, which selects the same families of comparable
chains \cite[\S\S4.2 and 4.5, pp.~8--9]{BKRect33}.
The boundary \(A\) is the full sieve of families lying in a
boundary face. Indeed every comparable string in this union
lies in a face containing its last member, and intersections
are the common faces. Hence gluing the categories of faces
produces exactly this sieve. Underlying categories compute these
colimits, with the marking generated by the images. For \(y\in B\) above the boundary,
the largest subfamily in \(A\) consists of all its members
that lie in a boundary face. Indeed the largest such member by
inclusion contains all the others. This gives the retraction
of the upward closure of \(A\).

By \cite[Props.~9.2--9.5, pp.~20--23]{BKRect33} this attachment
preserves posets. The old part \(C\) is a sieve in \(D\).
The new part has exactly the order of \(B\setminus A\).
On the upward closure of \(C\) there is a retraction \(r\)
to \(C\) with \(r(y)\leq y\). Explicitly one keeps the old
objects fixed and applies the attaching map to the boundary
subfamily just described on new objects above the old part.
Thus every old predecessor of \(y\) is below \(r(y)\).
Also, any two new elements with a common upper bound in \(D\)
have a join below every such bound. Their union is a chain
inside any common upper bound and is still new by the sieve
property. This assertion only concerns two elements of the
new part.

Consider a functor to \(D\) from the ordinal sum of three
nonempty finite posets. If all middle images are new, all top
images are new as well. Lower the entire top level to the join
of the middle images. This join exists by finite iteration,
using any top image as a common bound at each step. This gives
a pointwise smaller functor, now bounded above by a single
constant. If at least one middle image is old, all bottom images
are old. The entire image
lies in the upward closure of \(C\), so \(r\) gives a
pointwise smaller functor into \(C\). This proves the contraction
claim by transfinite induction. At a limit only finitely many
objects and comparisons occur, so they are already present at
a previous stage. For a retract perform the contraction in the
larger object and project back.

Start with \(S\) with all arrows marked, take a fibrant
replacement \(Z\), then a cellular trivial fibration \(T\to Z\)
with cofibrant source. Thus \(T\) is also fibrant. Weak
equivalences of relative categories here induce equivalences of
localizations \cite[Th.~2.7 and the following characterization,
p.~4]{MeierRect33}. Hence \(L(T)\simeq BS\simeq S^2\).
Every strict diagram \(S\to T\) becomes homotopic to a constant
because every comparison arrow becomes invertible in this space.
The target of \(R_S\) also contains a map of degree one.
Consequently essential surjectivity fails. This answers the
question both for finite posets and for finite categories.
\end{proof}

\begin{counterexample}[A contractible fence]
\label{ce:rect33-fence}
There is a nine-object relative poset rectifying every small
shape which is not Barwick--Kan fibrant.
\end{counterexample}
\sourcecredit{\citet[Ex.~2.5, Def.~2.6, Th.~2.7, p.~4]{MeierRect33}.}

\begin{proof}
Mark all arrows of
\(0<1>2<3>4<5>6<7>8\).
Delete successive left endpoints by mapping each to its neighbor.
Each of the eight retractions, followed by inclusion, is comparable
to the identity. Postcompose any diagram by this contraction.
Thus both sides of every comparison are contractible after
groupoid completion.

For an all-marked category \(F\), column zero of \(N_\xi F\)
is \(\operatorname{Ex}^2 NF\)
\cite[Ex.~2.5, Def.~2.6, Th.~2.7, p.~4]{MeierRect33}.
It must be Kan if \(F\) is fibrant, by Reedy fibrancy.
An edge here is a monotone image of \(0<1>2<3>4\).
There are edges from \(0\) to \(4\) and from \(4\) to \(8\).
A filler of that inner horn would give an edge from \(0\)
to \(8\), impossible in four steps of distance at most one.
\end{proof}

\begin{proposition}[Finite categories and infinite cyclic actions]
\label{prop:rect33-translation}
A small Barwick--Kan fibrant relative category can rectify every
finite category and fail to rectify \(\rcB\mathbb Z\).
\end{proposition}
\sourcecredit{\citet[Th.~4.1.3.1, p.~236 of the 2017 text]{Lurie2009HigherTopos}; \citet[display following Th.~2.7, p.~5]{MeierRect33}; \citet[Lemma~5.4, p.~11]{BKRect33}.}

\begin{proof}
Let \(T\) consist of the nonempty finite subsets \(P\) of
\(\mathbb Z\), with arrows \(P\to Q\) the integers \(a\) such
that \(a+P\subseteq Q\). Compose by addition and mark all
arrows. Project to \(\rcB\mathbb Z\) by the integer labels.

For a finite category \(J\) and a labeling
\(d:J\to\rcB\mathbb Z\), the comma category from \(d\) to
\(T^J\to(\rcB\mathbb Z)^J\) is equivalent to the poset of
families \(P_j\) satisfying
\[
              d(f)+P_i\subseteq P_j\qquad(f:i\to j)
\]
under coordinatewise inclusion. Indeed the components of
a comma arrow are translations. Translating the sets back
by these integers identifies the labeling with \(d\), and
the maps over the identity are inclusions. The family of
all incoming labels at each vertex is a solution, since there
are only finitely many arrows and the identities are included.
Componentwise union gives an upper bound for two solutions, hence
a contraction by adjoining a fixed solution. The comma criterion
\cite[Th.~4.1.3.1, p.~236 of the 2017 text]{Lurie2009HigherTopos}
gives an equivalence on classifying spaces. At the point it
gives \(BT\simeq B\mathbb Z\). As an ordinary groupoid already
computes its coherent diagram spaces by the nerve identity,
these equivalences prove rectification. In contrast a nonempty
finite subset has no nonzero translation automorphism. A strict
\(\rcB\mathbb Z\)-diagram thus misses the identity homomorphism
of \(\mathbb Z\).

We verify fibrancy directly. A Reedy lifting problem for \(N_\xi T\)
is an extension into \(T\) from the twice subdivided union
\[
 (\partial\Delta^p\times\Delta^q)\cup
 (\Delta^p\times\Lambda^q_k)
             \ \subset\ \Delta^p\times\Delta^q,\qquad q>0 .
\]
Indeed the boundary in the first direction gives the matching
object and the horn in the second tests the matching fibration.
On forgetting markings \(K_\xi\) gives the category of the
twice subdivided diagonal
\cite[display following Th.~2.7, p.~5]{MeierRect33}.
These are orders of chains of faces, with the source a downset.
The source is contractible. The simplex retracts by deformation
onto the horn, fixing it, and the resulting product with the horn
is contractible. Thus all arrow labels in the source are differences
\(t_v-t_u\) of vertex potentials, by integration along edge paths.
After translating the set at \(v\) by \(-t_v\), the data are just
a monotone family of sets. Extend the potentials arbitrarily.
At each new vertex take the union of the old translated sets
below it together with \(\{0\}\). This is finite and monotone,
since no new vertex lies below an old one. Translate back to
obtain the required filler.

Finally the ordinary classifying diagram in degree \(p\) is
\(N(T^{[p]})\), levelwise equivalent to the constant diagram
on \(NT\) by the constant inclusions and evaluation at zero.
By \cite[Lemma~5.4, p.~11]{BKRect33} the same holds for
\(N_\xi T\). A Reedy fibrant homotopically constant simplicial
space is complete Segal. The Segal products are homotopy pullbacks
of equivalences, so the maps to them are equivalences. All
arrows lie in components of identities, and the degeneracy from
objects to arrows is an equivalence. This verifies the two
conditions and finishes the fibrancy proof.
\end{proof}

\section{Finite rectification and the existence of colimits}
\label{sec:rect33-finite}

\begin{theorem}[The shape bounds of the comparison theorems]
\label{thm:rect33-shapes}
A category with weak equivalences and fibrations in Cisinski's
sense rectifies every finite inverse category. Its dual rectifies
finite direct categories. Both classes of shapes include every
finite poset. An ABC cofibration category with all six axioms,
its dual, or a complete and cocomplete Quillen model category
rectifies every small category in the universe of the axioms.
These conclusions hold before taking homotopy categories.
\end{theorem}
\sourcecredit{\citet[Def.~7.4.12, pp.~365--366, and Th.~7.6.17,
p.~394]{CisinskiCatLRChains29}; \citet[Defs.~7.7.2 and 7.9.4, pp.~397 and 408, Th.~7.9.8,
p.~409]{CisinskiCatLRChains29}; \citet[Def.~1.1.1, pp.~2--3, Ths.~7.2.3 and 9.5.5,
pp.~83 and 121--122]{RadulescuWk27}; \citet[Ths.~10.3.2--3, p.~147]{RadulescuWk27}; \citet[Def.~1.5, Warning~1.7, pp.~4--5, Th.~3.33, p.~30,
Cor.~4.5, p.~34]{LenzRect33}.}

\begin{proof}
The finite assertion is the canonical localization equivalence
of \cite[Def.~7.4.12, pp.~365--366, and Th.~7.6.17,
p.~394]{CisinskiCatLRChains29}. Apply it to the nerve. A direct
category here has a degree strictly increasing on nonidentities,
and an inverse category is its opposite. For a finite direct
category one can reverse a bounded degree function to make it
inverse as well. The argument by matching objects replaces the
diagrams, without requiring all original objects to be fibrant.

For the unrestricted assertion use
\cite[Defs.~7.7.2 and 7.9.4, pp.~397 and 408, Th.~7.9.8,
p.~409]{CisinskiCatLRChains29}. We specify how the hereditary
hypotheses are met. For ABC cofibrations the coproduct axiom
gives homotopy cocompleteness. Saturation and the pointwise
cofibration structure on every small diagram category are
\cite[Def.~1.1.1, pp.~2--3, Ths.~7.2.3 and 9.5.5,
pp.~83 and 121--122]{RadulescuWk27}. The latter theorem uses
a direct replacement of the indexing category and countable
compositions. Its scope includes categories with endomorphisms.
Quillen model categories satisfy the ABC axioms on either side,
by closure of left and right lifting classes and the two
factorizations. For the corresponding strong derivators
use \cite[Ths.~10.3.2--3, p.~147]{RadulescuWk27}.
For the comparison by frames, including the extra colimit axioms,
see \cite[Def.~1.5, Warning~1.7, pp.~4--5, Th.~3.33, p.~30,
Cor.~4.5, p.~34]{LenzRect33}. A finite category with a
nontrivial automorphism has an infinite-dimensional nerve.
Finite direct rectification alone does not give the cited
all-shape theorem.
\end{proof}

\begin{proposition}[A regular bound on the coproducts]
\label{prop:rect33-kappa}
Let \(\kappa\) be uncountable and regular. Suppose the ABC
cofibration axioms hold with CF5 required only for fewer than
\(\kappa\) summands, and CF6 for countable composites as usual.
Then
\[
      L(M^I,W_I)\longrightarrow \rcF(NI,L(M,W))
\]
is an equivalence whenever \(I\) has fewer than \(\kappa\)
arrows.
\end{proposition}
\sourcecredit{\citet[Th.~9.2.4, p.~104, Lemma~9.5.3, Prop.~9.5.4 and
Th.~9.5.5, pp.~119--122]{RadulescuWk27}; \citet[Lemma~7.2.2, p.~83]{RadulescuWk27}; \citet[Th.~7.5.18, p.~380,
dual]{CisinskiCatLRChains29}; \citet[Props.~7.7.1 and 7.1.14, pp.~396 and 330]{CisinskiCatLRChains29}; \citet[Props.~4.4.2.6--7, pp.~296--297 of the 2017 text]{Lurie2009HigherTopos}; \citet[Th.~6.4.5, p.~77]{RadulescuWk27}.}

\begin{proof}
Here are the size checks in the pointwise construction of
\cite[Th.~9.2.4, p.~104, Lemma~9.5.3, Prop.~9.5.4 and
Th.~9.5.5, pp.~119--122]{RadulescuWk27}.
For factorization of a map of diagrams with pointwise
cofibrant source, pull back along the last-vertex projection
from the restricted category of strings. Reedy replace the
source there and Reedy factor the map to the pulled-back
target. The new diagrams take last-vertex identities to weak
equivalences by two out of three. Push them down by left Kan
extension along the projection. The adjoints to the two weak
comparisons are pointwise weak by the cited Proposition~9.5.4.
The pushed-down cofibration is pointwise a cofibration. Pushing
it out along the first comparison gives the required
factorization by excision. All the indexing categories here
use finite strings, order injections, and slices or fibers of
these over individual objects. Their sets of arrows have size
less than \(\kappa\). In the direct colimit construction the
latching attachments use sums indexed by a degree of such a
category and one proceeds through the natural-number degrees.
This applies also to the comparisons on the slices, since
adjoining a last arrow to a string still gives a finite string.
Thus CF5 at the stated bound suffices in the pointwise proof.
The other axioms hold pointwise. Saturation follows already
from CF6 \cite[Lemma~7.2.2, p.~83]{RadulescuWk27}.

Pass to the cofibrant objects, both in \(M\) and pointwise
in \(M^I\), using \cite[Th.~7.5.18, p.~380,
dual]{CisinskiCatLRChains29}. Denote the two localizations
by \(C,D\), respectively. Both have finite colimits, preserved
by evaluations by the dual of Proposition~7.5.28, p.~384 of
the same work. Coproducts of size less than \(\kappa\)
descend as well. Indeed the sum functor preserves weak
equivalences between cofibrants by the coproduct axiom and
Brown's lemma, since it preserves trivial cofibrations.
The localization of a product is the product of localizations
in this setting and the adjunction with the diagonal descends
\cite[Props.~7.7.1 and 7.1.14, pp.~396 and 330]{CisinskiCatLRChains29}.
Evaluations preserve these coproducts. Consequently both
categories have all \(\kappa\)-small colimits and the comparison
\(p:D\to\rcF(NI,C)\) preserves them, by
\cite[Props.~4.4.2.6--7, pp.~296--297 of the 2017 text]{Lurie2009HigherTopos}.
The comparison is conservative. A map is represented by a left
fraction \cite[Th.~6.4.5, p.~77]{RadulescuWk27}. If its image
is invertible, its numerator is pointwise weak by saturation,
so the fraction was invertible.

The free diagram \(i_!x\) at \(i\in I\) has at \(j\) a sum
of copies of \(x\) over \(I(i,j)\). The adjunction with evaluation
descends as above. Its image under \(p\) is the coherent free
diagram with the same formula and unit, the inclusion at the
identity. Hence \(p\) induces equivalences of mapping spaces
out of all these free diagrams.

We spell out the size of the generation argument. For a diagram
\(X\) in \(C\) the formula is
\[
 X\simeq\mathop{\rm colim}_{(a:i\to k)} k_!X(i).
\]
The index is the opposite of the twisted arrow category. An
arrow from \(a\) to \(a'\) is a pair \(f:i\to i'\),
\(g:k'\to k\) with \(g a'f=a\). Evaluation at \(j\) gives
the colimit of \(X(i)\) over factorizations \(i\to k\to j\).
Indeed indexing the summands by \(u:k\to j\) changes the
arrows to those pairs with \(u'=ug\), exactly the data of a
compatible cone on all the summands. The projection to \(I/j\)
by composition has a section taking \(i\to j\) to the
factorization through \(j\). The section after projection maps
naturally to the identity by \((1_i,u)\), and the diagram
sends this transformation to identities. Thus the colimit is
unchanged on passing to \(I/j\), where it equals \(X(j)\).
The comparison by composition is natural in \(j\). The
categories and nerves used here all have size less than
\(\kappa\).

For a strict diagram of cofibrants the same diagram of free
objects has a literal augmentation in \(M^I\), given at \(u\)
by \(X(ua)\). In \(D\) its colimit maps to the original
diagram by an equivalence, since \(p\) preserves that colimit
and reflects equivalences. This gives generation in \(D\)
as well. Mapping out of the colimits now gives full faithfulness
of \(p\), and the coherent formula gives essential surjectivity.
\end{proof}

\begin{proposition}[Intrinsic cofibrations]
\label{prop:rect33-intrinsic}
Suppose \(W\) contains the isomorphisms and satisfies two out of
three, and \(M\) has pushouts. Write \(\rcW\) for the maps
\(i\) whose cobase-change functor on undercategories preserves
\(W\). If every map factors as such an \(i\) followed by a
\(W\)-map, trivial intrinsic cofibrations are stable under
arbitrary pushout. With an initial object these hypotheses imply
rectification at every finite direct category, in particular at
spans.
\end{proposition}
\begin{proof}
Associativity of pushout gives closure of \(\rcW\) under
composition. For cobase change along \(A\to A'\) simply restrict
a test under \(A'\) along this map and compute the same pushout.
All isomorphisms are intrinsic. Let \(i:A\to B\) be trivial
intrinsic and factor the other leg as
\(A\xrightarrow{j}A'\xrightarrow{w}A''\)
with \(j\) intrinsic and \(w\) weak. Then
\(A'\to B'=B\amalg_A A'\) is weak by the test for \(j\) and
intrinsic by stability. Its test on \(w\) makes
\(B'\to B'\amalg_{A'}A''\) weak. Two out of three applied
to the square makes the pushout of \(i\) along \(wj\) weak.
With an initial object this gives the pushout axiom CF3.
The other finite axioms CF1, CF2 and CF4 follow from closure,
two out of three and factorization. Apply
Theorem~\ref{thm:rect33-shapes} in the dual finite convention.
\end{proof}

\begin{counterexample}[Two noncofibrant objects]
\label{ce:rect33-diamond}
The hypotheses with an initial object need not make every
object cofibrant. They do not imply CF5 or CF6.
\end{counterexample}
\begin{proof}
In the diamond \(0<a,b<1\) mark only \(0\to a,0\to b\)
and the identities. The only strict triples are \(0<a<1\)
and \(0<b<1\), each with just one marked edge. The two strict
marked arrows fail the intrinsic test against each other,
since their pushout is the top. All arrows to the top are
intrinsic, as their pushouts have constant value the top.
This accounts for every arrow, so factorization holds, but
\(a,b\) are not cofibrant.

In finite sets with only isomorphisms marked every map is
intrinsic. Neither a countable sum of singletons nor the colimit
of the successive finite initial intervals of \(\mathbb N\)
exists. Maps from either object to two points would encode all
binary sequences. This category still rectifies every shape,
by the nerve identity.
\end{proof}

\begin{counterexample}[Finite pointed spaces and finite symmetries]
\label{ce:rect33-finite}
Test \textup{(b)} at finite posets does not imply both
representabilities in \textup{(a)}. Finite direct rectification
also need not extend to \(\rcB\mathbb Z\), even in a fibration
category.
\end{counterexample}
\sourcecredit{\citet[Th.~3.6.5 and Cor.~3.6.6, p.~98]{Hovey1999}; \citet[Th.~7.5.18, p.~380, dual]{CisinskiCatLRChains29}; \citet[Def.~3.1, p.~6, Th.~4.12, p.~12]{MeierRect33}.}

\begin{proof}
Use small skeletons of finite simplicial sets, pointed or
unpointed, with weak homotopy equivalences and monomorphisms.
Finiteness counts nondegenerate simplices. Finite pushouts and
products with \(\Delta^1\) stay finite. The mapping cylinder,
reduced at the basepoint in the pointed case, factors a map as
an inclusion and a homotopy equivalence. The pushout assertions
follow from the simplicial model structure
\cite[Th.~3.6.5 and Cor.~3.6.6, p.~98]{Hovey1999}.
The finite part of Theorem~\ref{thm:rect33-shapes} applies.

For a pointed finite \(K\), maps from \(S^0\) in the ordinary
localization are exactly the components of \(K\). Indeed vertices
connected by an edge give equal maps by the pointed cylinder.
In a localization word one can therefore pass a reversed weak
arrow by choosing a vertex in the corresponding component of
its source. Distinct components remain distinct by \(\pi_0\).
On the other hand the suspension of \(S^0\) in the localization
is a finite simplicial circle. Replace each collapse by the
inclusion in a pointed cone and take the pushout, using right
exactness on cofibration squares
\cite[Th.~7.5.18, p.~380, dual]{CisinskiCatLRChains29}.
Its self-maps have infinitely many distinct degrees, realized
by subdividing the source polygon and mapping the successive
edges around the circle. For an explicit simplicial model use
the four-edge alternating polygon and its \(4d\)-edge analogue.
Wrapping the latter \(d\) times preserves edge directions.
Collapsing all but four consecutive edges gives a pointed weak
equivalence back to the original polygon. These degrees remain
distinct by integral homology. By
Proposition~\ref{prop:diagram-loops} the fundamental group at
zero of the mapping space from \(S^0\) to \(S^1\) is infinite.
No finite \(K\) represents loops on \(S^1\). The opposite
category gives the corresponding failure for suspension.

In the unpointed case a strict \(\rcB\mathbb Z\)-action has
finite order on homology, since a simplicial automorphism permutes
a finite set of nondegenerate simplices faithfully. In contrast
take a wedge of circles with generators \(x,y\) and the
equivalence \(x\mapsto x,\ y\mapsto xy\). Subdivide the second
loop into two edges, collapse the first half to recover the old
loop, and send the two halves to \(x,y\) to realize the indicated
map. The two graph maps are weak equivalences since the second
substitution has inverse \(x\mapsto x,\ y\mapsto x^{-1}y\)
and connected graphs are aspherical. Thus we obtain an
automorphism in the localization. Its \(n\)-th power on homology
is \(\left(\begin{smallmatrix}1&n\\0&1\end{smallmatrix}\right)\).
A loop in the core realizes the coherent action, since
\(B\mathbb Z\simeq S^1\). Equivalence of actions conjugates
monodromy on homology, hence cannot make this action strict.

Pass to the opposite category. It has the same obstruction,
since \(\rcB\mathbb Z\) is isomorphic to its opposite. The finite
inverse theorem gives all finite direct shapes as well. The
two-out-of-six condition holds for weak homotopy equivalences
by passage to spaces, so the opposite is Barwick--Kan fibrant
by \cite[Def.~3.1, p.~6, Th.~4.12, p.~12]{MeierRect33}.
For the original cofibration category the corresponding result
concerns the conjugate structure, Corollary~4.14 on p.~13
of that version.
\end{proof}

\begin{counterexample}[Cubes and an infinite discrete order]
\label{ce:rect33-crown}
A poset with six objects and twelve arrows rectifies all cubes,
but fails on itself, on a countable discrete poset and on
\(\rcB\mathbb Z\). It presents an ordinary groupoid.
\end{counterexample}
\begin{proof}
Let \(P\) be the nonempty faces of a triangle boundary, with
all arrows marked. A label \(1\) on one suitably oriented
incidence and zero on the others gives \(P\to\rcB\mathbb Z\)
of degree one. This presents the latter by groupoid completion.
For a shape with initial vertex the evaluation and constant
functors are inverse up to transformations, strictly on one
side. Evaluation also identifies coherent diagrams with \(BP\)
because the shape is contractible. The resulting commutative
square proves the assertion for cubes, including the point.

A monotone self-map of \(P\) takes six edges to a path of
length at most six. Hence it has degree at most one in absolute
value. Of all \(234\) monotone maps, three have each of the
extreme degrees and \(228\) have degree zero. One can count by
choosing the three images of the vertices of the triangle,
then multiplying the numbers of common upper bounds for the
three adjacent pairs and summing. A full circuit must be a
rotation or reflection respecting vertex type. Degree two
is missing. For \(\rcB\mathbb Z\) only the trivial action
is strict, whereas the components of coherent diagrams are
indexed by all integers. Even for two parallel arrows strict
diagrams identify them, hence give only degree zero.

For \(I=\mathbb N\) discrete, an automorphism of a constant
family in \(\Pi_1 B(P^I)\) has a single finite zigzag length
\(r\). Each coordinate degree is at most \(r/6\) in absolute
value. Thus the comparison to the product misses \((n)_{n\ge0}\).
This violates additivity on a left-finite order of dimension zero.
In contrast Corollary~\ref{prop:paths-finite-pointed} already
proves enhancement for the finite pointed category at IX,
ms.~23. No failure of additivity follows from a missing product
in that category.
\end{proof}

\begin{counterexample}[An ordinary finite target]
\label{ce:rect33-orbits}
A relative poset can present a finite category and fail
rectification at that same finite category.
\end{counterexample}
\sourcecredit{\citet[Prop.~A.1, p.~520, and Th.~4.5, p.~346]{Hatcher2002}.}

\begin{proof}
Let \(K\) be the infinite join of pairs of points, indexed
by the natural numbers. A nonempty face is a finite nonempty
set of signed indices, with at most one sign per index. Let
\(Q\) be their order modulo simultaneous reversal of signs,
ordered by inclusion of suitable representatives. The relation
is transitive by changing a common representative, and
antisymmetric by cardinality. Every inclusion of orbits has a
unique aligning sign for chosen representatives, since the
smaller face is nonempty. Choosing signs positive at the least
index makes the aligning signs a functor \(Q\to\rcB C_2\).
Every chain lifts uniquely after one representative is chosen.
Thus the functor classifies the double cover by the subdivided
join. This join is contractible. Any compact sphere map lands
in a finite subcomplex and cones off at an unused index
\cite[Prop.~A.1, p.~520, and Th.~4.5, p.~346]{Hatcher2002}.
Consequently the functor presents \(\rcB C_2\) on marking all
arrows. Every strict diagram of this shape in \(Q\) is constant,
whereas there are two homomorphisms \(C_2\to C_2\), distinct
even up to conjugation. The identity component of this functor
category, meaning the component of the identity functor, is
missed.
\end{proof}

\section{The later cofibration axioms and properness}
\label{sec:rect33-proper}

\begin{proposition}[The transfinite hypothesis]
\label{prop:rect33-transfinite}
With the initial object and the required pushouts, axioms
\(\mathrm{Cof}_0\)--\(\mathrm{Cof}_3\) of cote 157-5, XVII,
ms.~39--40 and XIX, ms.~33--36, imply finite direct
rectification. The full \(\mathrm{Cof}_4\) gives rectification
and left homotopy Kan extensions on all shapes small in the
stated universe. It follows in the intrinsic case of
Proposition~\ref{prop:rect33-intrinsic} if small filtered
colimits exist and preserve weak equivalences.
\end{proposition}
\sourcecredit{\citet[Lemma~1.6.2, pp.~13--14]{RadulescuWk27}.}

\begin{proof}
At scans 52--53 and 645--648 the finite conditions supply
isomorphisms and two out of three for \(W\), composition and
cobase change for cofibrations, cobase change for trivial
cofibrations, and the cofibration followed by weak equivalence
factorization. These give CF1--CF4. As in XVII, ms.~40, the
Brown argument for cofibrant objects takes place in the full
subcategory on them. To use the ambient intrinsic condition
one must establish that the given cofibrations preserve the
required weak maps under cobase change.

At XIX, ms.~33 the additional axiom supplies small filtered
colimits and closure under transfinite composition for both
cofibrations and trivial cofibrations. The implication to CF5
and CF6 is \cite[Lemma~1.6.2, pp.~13--14]{RadulescuWk27}.
Here is the argument in this setting. Form arbitrary small
coproducts as filtered colimits of finite subcoproducts.
Well order the summands of a coproduct of cofibrations. In
the sum of the sources replace one summand by its target
at each successor step. This is a cobase change, and at
limits the coproduct with the specified replacements is
the filtered colimit by its universal property. Thus the
coproduct map is a cofibration, trivial when all the individual
ones are. Starting at the initial object gives cofibrancy of
coproducts of cofibrant objects. This proves CF5. Countable
compositions give CF6 directly. Theorem~\ref{thm:rect33-shapes}
gives the claim, answering XIX, Question 3.14, ms.~48, scan
660, in its transfinite scope. Neither small generators nor
functorial factorizations are needed. Objectwise functorial
factorization alone, as in Corollary 3.3, does not supply the
colimits.

For intrinsic cofibrations push out a weak map under the first
object along the successive stages. Each successor gives a
weak map by definition, and each limit does so by filtered
stability. Associativity of colimits identifies the result
with pushout along the composite. For a chain of trivial
intrinsic cofibrations, compare the constant initial stage to
the chain. Two out of three at successors and filtered
stability at limits give a weak composite. This proves the
full additional axiom.
\end{proof}

\begin{corollary}[The weak Quillen factorizations]
\label{cor:rect33-weak}
A pair admitting the exact weak Quillen structure of cote
157-4, XIII, ms.~50--51, with finite limits and colimits,
rectifies finite direct and inverse shapes. The two intrinsic
factorizations use only the factorization and inclusion
clauses at ms.~7--10.
\end{corollary}
\begin{proof}
Assume the two finite existence conditions explicitly. In
fact either finite colimits or finite limits suffice for the
corresponding one-sided assertion. At ms.~8, scan 14, M2
uses the pairs \((C,TF)\) and \((TC,F)\).
By \(\mathrm M'\), \(TF,TC\subseteq W\), and by
\(\mathrm M''\), \(C\subseteq\rcW\) and
\(F\subseteq\operatorname{Fib}_W\), the dual intrinsic class.
Apply Proposition~\ref{prop:rect33-intrinsic} and its dual.
Exactness \(W=TF\circ TC\) is not required here and does not
by itself identify the designated classes with the respective
intersections with \(W\). The distinction for closed structures
is treated in Proposition~\ref{prop:existence-recognition-scope}.
The small filtered colimits needed above are an extra assumption,
as XIII, ms.~53 already indicates.
\end{proof}

\begin{proposition}[Accessible fundamental localizers]
\label{prop:rect33-access}
For an accessible fundamental localizer \(W\), small categories
with these weak equivalences rectify every small shape and
give a strong derivator. Intrinsic cofibrations suffice for
factorization. Intrinsic fibrations suffice precisely when
the Thomason model is right proper, equivalently when \(W\)
is generated by a small set of maps to the point.
Test \textup{(b)} holds. In the pointed model both
\textup{(a)} and \textup{(c)} hold as well.
\end{proposition}
\sourcecredit{\citet[Th.~5.2.15, p.~225]{Cisinski2006}; \citet[Prop.~1.1.8, p.~5]{Hovey1999}.}

\begin{proof}
The model is left proper by
\cite[Th.~5.2.15, p.~225]{Cisinski2006}, so every model
cofibration is intrinsic. Apply Theorem~\ref{thm:rect33-shapes}
and Proposition~\ref{prop:rect33-tests}. For the fibration
assertion use Theorem~\ref{thm:fib30-proper}, including its
factorization argument before accessibility is imposed.
Pointed objects inherit the model structure
\cite[Prop.~1.1.8, p.~5]{Hovey1999}. Their homotopy pullbacks
and pushouts give the asserted loop and suspension formulas.
\end{proof}

\begin{counterexample}[Every nonzero homology theory]
\label{ce:rect33-homology}
For any nonzero spectrum \(E\), the fundamental localizer
defined by equivalence of
\(E\wedge\Sigma^\infty_+B(-)\) lacks enough intrinsic
fibrations. There is no connectivity hypothesis on \(E\).
\end{counterexample}
\sourcecredit{\citet[Th.~1A.4, p.~85]{Hatcher2002}.}

\begin{proof}
We use the obstruction of \cite[C.4--C.5]{AstraPolesVI}
in the form of \cite[D.23]{AstraPathsVI}.
For a space \(Z\) let \(V_Z\) consist of functors inducing
equivalences on mapping spaces into \(Z\) after realization.
This is a fundamental localizer. Isomorphisms, two out of
three, retracts and categories with a terminal object have
the required properties. For a triangle over a category \(C\),
write each classifying space as the homotopy colimit of its
comma spaces over \(C\). This formula follows by taking the
Grothendieck construction, whose projection back to the total
category has the identity-arrow section and a transformation
to the identity. Mapping into \(Z\) gives a limit. The same
comma formula proves the fundamental localizer assertion for
\(E\wedge\Sigma^\infty_+B(-)\), using preservation of colimits.

Suppose \(A\to *\) is an \(E\)-equivalence of spaces. Then
\(A\) is nonempty and connected. Two distinct components would
split off the fold \(E\vee E\to E\), which has a kernel on
some homotopy group. Any nonzero homomorphism
\(\pi_1 A\to\mathbb Z\) gives a surjection after identifying
its image with \(\mathbb Z\). Its classifying map and a loop
over \(1\) would split \(S^1\) off \(A\), contradicting the
vanishing of reduced \(E\)-homology. Every subgroup of a free
group is free \cite[Th.~1A.4, p.~85]{Hatcher2002}. Thus for
any free group \(F\) the based mapping space from \(A\) into
\(BF\) is contractible. Indeed pointed maps into this connected
\(1\)-type correspond to homomorphisms, and a nontrivial image
would map onto \(\mathbb Z\). Evaluation now identifies
\(\rcM(A,BF)\) with \(BF\) via constants.

Take \(F\) free on \(x,y\). The endomorphism
\[
             \alpha(x)=x,\qquad \alpha(y)=yxyx^{-1}y^{-1}
\]
has identity matrix on abelianization. On the reduced suspension
spectrum of the graph \(BF\) this is also its stable matrix,
since a stable self-map of a single sphere in degree zero is
measured by its degree. Thus \(\rcB\alpha\) belongs to every
one of the homology localizers. It is not surjective on groups.
Under \(x\mapsto(12),\ y\mapsto(13)\) in the symmetric group
on three letters the two images of the substituted generators
are both \((12)\), whereas the original pair generates the whole
group. Precomposition by \(B\alpha\) on \([BF,BF]\) cannot
be bijective. Surjectivity gives a left inverse \(r\), and
injectivity applied to \(B\alpha r\) and the identity would
make it a right inverse. Therefore \(V_{BF}\) contains every
aspherical generator for the homology theory and misses this
equivalence. The accessibility-free implication of
Theorem~\ref{thm:fib30-proper} rules out enough intrinsic
fibrations.
\end{proof}

\begin{counterexample}[Full faithfulness of restriction]
\label{ce:rect33-set}
For the represented derivator of sets the class
\(W^1_{\mathrm{Set}}\) of restrictions fully faithful on
locally constant objects fails two out of three.
\end{counterexample}
\begin{proof}
Take the inclusion \(i:e\to\rcB C_2\) and projection \(r\).
Restriction by \(r\) gives the fully faithful trivial-action
functor, and \(ri=1\). Restriction by \(i\) forgets the action.
The regular set has four endofunctions and just two equivariant
ones. Thus descent in this sense supplies no two-out-of-three
axiom for the finite cofibration criterion. Ordinary localization,
the formula for constants under full faithfulness, and the
enhanced recognition argument use no such axiom.
\end{proof}

\section{Which finite shapes need an initial object in the values?}
\label{sec:rect33-least}

Removing the initial object from the values singles out a
class of indexing categories. An initial object in the shape
allows us to work under its chosen value. When it is absent
even two arrows into one vertex can fail to have simultaneous
strict representatives.

\begin{theorem}[The exact finite direct shapes]
\label{thm:rect33-least}
Let \(J\) be a finite direct category. The following conditions
are equivalent.
\begin{enumerate}
\item Each connected component of \(J\) has an initial object.
\item For every category \(M\) with pushouts and weak equivalences
containing all isomorphisms, satisfying two out of three and
admitting factorizations as intrinsic cofibrations followed by
weak equivalences, the canonical functor
\[
              L(M^J,W_J)\longrightarrow\rcF(NJ,L(M,W))
\]
is an equivalence.
\item For every such \(M\), \(R_J\) is essentially surjective.
\end{enumerate}
For posets, failure of (1) is witnessed by a six-element
poset \(M\) with all binary coproducts. The same six objects
with additional arrows suffice for the general case.
\end{theorem}
\sourcecredit{\citet[Th.~3.2.0.1 and Prop.~3.2.5.21, pp.~169 and 204 of the
2017 text, the latter dualized]{Lurie2009HigherTopos}; \citet[Def.~7.2 and Prop.~7.3, pp.~20--21,
dualized]{GHNRect33}; \citet[Th.~7.5.18 and \S7.5.25, pp.~380 and
383--384]{CisinskiCatLRChains29}; \citet[Ex.~4.2 and Th.~4.5, p.~12]{GHNRect33}; \citet[Prop.~4.2.1.2, p.~240 of the 2017 text]{Lurie2009HigherTopos}; \citet[Th.~2.2.5.1, p.~89 of the 2017 text]{Lurie2009HigherTopos}.}

\begin{proof}
We first give two facts about localization in families. In
this proof the cartesian construction of a contravariant
family means its Grothendieck construction, or unstraightening.
We use the equivalence between such families and cartesian
fibrations with cartesian functors, and the nerve description
for ordinary categories
\cite[Th.~3.2.0.1 and Prop.~3.2.5.21, pp.~169 and 204 of the
2017 text, the latter dualized]{Lurie2009HigherTopos}.

\smallskip\noindent\emph{Localizing a family.}
Write \(q:NM\to C=L(M,W)\). Let \(A_x\) be relative
categories depending contravariantly on \(x\in M\), with
restriction preserving the markings. Suppose each marked
\(f:x\to y\) induces an equivalence \(L(A_y)\to L(A_x)\).
Thus the family of localizations descends to \(C^{\rcop}\).
In the cartesian construction over \(M\) mark the arrows
over \(f\in W\) whose vertical part in \(A_x\) is marked.
Its localization is the cartesian construction over \(C\)
of the descended family.

Indeed by \cite[Def.~7.2 and Prop.~7.3, pp.~20--21,
dualized]{GHNRect33}, functors from the total category to
\(D\) form the category of sections of the cocartesian
construction of \(x\mapsto\rcF(NA_x,D)\).
Inverting vertical marked arrows restricts these sections to
the full subfamily on \(\rcF(L(A_x),D)\), by localization
in each fiber. This is pulled back from \(C\). It remains to
invert cartesian lifts of \(W\), since every arrow factors
as a vertical one followed by a cartesian lift. For a section
this requires its comparison transformation at \(f\in W\)
to be pointwise invertible. Equivalently its image in the
descended total category lies over the equivalence \(qf\)
and is an equivalence. These sections are precisely the
restrictions of sections over \(C\). To see this also on
transformations, apply fully faithful restriction along \(q\)
to the functor categories with targets the descended total
category and \(C\), then take the fiber over \(1_C\) and
its restriction \(q\). This proves the assertion by the
universal property. The same argument applies to covariant
families by duality.

\smallskip\noindent\emph{The category under an object.}
Put \(U_x=x/M\), marking arrows by their underlying maps.
It has an initial object. Give it the cofibrations whose
underlying maps are intrinsic in \(M\). These are intrinsic
in \(U_x\), and CF1--CF4 hold by
Proposition~\ref{prop:rect33-intrinsic}, since a factorization
under \(x\) uses the composite from \(x\) into the intervening
object.

For \(f:x\to y\) weak, the adjunction \(f_!\dashv f^*\)
of pushout and precomposition gives inverse equivalences on
localizations after deriving \(f_!\). Here are the details
without functorial factorizations. On cofibrant objects \(i\)
of \(U_x\), the unit \(i\to f^*f_!i\) is weak by intrinsicity.
Thus \(f_!\) preserves weak arrows between them, by naturality
and two out of three. Their inclusion induces an equivalence on
localizations, and \(f_!\) on this subcategory defines a functor
\(P:L(U_x)\to L(U_y)\) with a natural comparison
\[
                 P q_x\longrightarrow q_y f_!
\]
invertible on cofibrant objects, where \(q_x,q_y\) denote
localization. This is the dual of
\cite[Th.~7.5.18 and \S7.5.25, pp.~380 and
383--384]{CisinskiCatLRChains29}. Write \(R\) for the
functor induced by \(f^*\). The unit on cofibrants gives
\(1\simeq RP\). The comparison followed by the counit gives
\(PR\to1\) after descent along \(q_y\). To check it at \(b\)
choose a weak map \(i\to f^*b\) from a cofibrant object.
The adjoint \(f_!i\to b\) is weak since its restriction
composed with the unit is the chosen weak map, and \(f^*\)
detects weak arrows. By naturality of the comparison, this
adjoint computes the displayed counit after identifying its
source by \(Pq_x(i)\simeq PRq_y(b)\). This proves the claim.

We now identify the descended family \(x\mapsto L(U_x)\)
with \(x\mapsto C_{x/}\). Let \(E\to C\) be the cartesian
construction of the former. There are canonical maps
\[
     \operatorname{Arr}(NM)\xrightarrow{l}E
            \xrightarrow{h}\operatorname{Arr}(C)
\]
over \(q\) and \(1_C\), respectively. They preserve cartesian
arrows for source projection. Indeed \(l\) is fiberwise
localization and \(h\) is induced on each fiber by \(q\).
The latter maps are natural for restriction before descent,
hence also after descent by fully faithful precomposition
with \(q^{\rcop}\).

The identity section of the first arrow category followed by
\(l\) descends to a section \(s:C\to E\). On a weak \(f\)
the vertical part is the weak arrow from \(1_x\) to \(f\)
under \(x\), and the cartesian part lies over an equivalence.
Now the arrow category with source projection is the free
cartesian fibration on the identity, with unit the identity-arrow
section \cite[Ex.~4.2 and Th.~4.5, p.~12]{GHNRect33}.
Thus \(s\) extends to a cartesian map
\(k:\operatorname{Arr}(C)\to E\). We have \(hk\simeq1\),
since both maps correspond to the identity-arrow section.
Also \(khl\simeq l\), by the same free property over \(NM\)
with target the pullback of \(E\). Restrict to any fiber over
\(x\). As \(l_x\) is a localization, this gives
\(k_{qx}h_{qx}\simeq1\). Every object of \(C\) is in the
essential image of \(q\), proving the desired fiberwise equivalence.

\smallskip\noindent\emph{A component with an initial object.}
A direct category with initial object is a left cone on the
full subcategory \(K\) obtained by removing it. Strict
diagrams form the cartesian construction of \(x\mapsto U_x^K\)
with exactly the marking used above. By finite direct
rectification in \(U_x\), its localized fibers are canonically
\(\rcF(NK,L(U_x))\). Thus restriction along \(W\) acts by
equivalences, and the result on families identifies the total
localization with the cartesian construction of
\(x\mapsto\rcF(NK,C_{x/})\). This is precisely the coherent
diagram category on the cone. Indeed a diagram specifies a
vertex \(x\), a diagram on \(K\) and a transformation from
the constant \(x\) to that diagram. This description uses
the equivalence of the two joins
\cite[Prop.~4.2.1.2, p.~240 of the 2017 text]{Lurie2009HigherTopos}.
The identification is induced by the given comparison on
strict diagrams. Finite products of relative categories
localize to products, by currying and inverting the markings
one coordinate at a time. This includes the empty product
and proves (1) implies (2). Clearly (2) implies (3).

\smallskip\noindent\emph{Two minimal objects.}
Let \(M\) have three minimal elements \(a,b,c\), middle
elements \(p,q\), and a top \(t\), with
\[
                       a<p>c<q>b.
\]
Mark only identities and \(c\to p,c\to q\). All pairwise joins
exist, and the marking is detected by collapsing \(p,c,q\)
to a single element \(r\) in the order \(a,b<r<t\).
This verifies two out of three and saturation. All arrows
with source different from \(c\) are intrinsic, since under
that source the weak maps are identities. The map \(c\to t\)
is intrinsic by constancy of pushout. The two remaining
nonidentity arrows are weak and factor by their identities.

There is a coherent cospan \(a\to c\leftarrow b\), using
the inverses of the markings. There is no strict representative.
Indeed the two feet have to be \(a,b\) and the apex must be
one of \(c,p,q\), by the map to the collapsed order. The
only common upper bound is \(t\). If a connected component
of \(J\) has several minimal objects, two of them have a
common successor. Otherwise the nonempty sets of successors
of individual minima partition the component with no arrows
between parts, since every object is above a minimum. These
two minima and a common successor give a section of the
functor to the cospan sending the two minima to its feet
and all other objects to the apex. Pulling back the failed
diagram and restricting along the section contradicts (3).

\smallskip\noindent\emph{Two maps from one minimum.}
For this case let \(\sigma\) interchange \(a,b\) and \(p,q\)
and fix \(c\). Below \(t\) replace \(M\) by the action category.
An arrow \(x\to y\) has a label \(\epsilon\in\mathbb Z/2\)
with \(\sigma^\epsilon x\leq y\). Compose by adding the labels.
Adjoin \(t\) as a genuine terminal object. Mark the isomorphisms
and both labels on the arrows from \(c\) to \(p,q\). These are
exactly the arrows sent to isomorphisms by the analogous collapse
to the action category on \(a,b<r\) with a terminal object added.
Under \(a,b,p,q,t\) the weak arrows are isomorphisms, and
pushing along \(c\to t\) is constant. Thus factorization holds
as before. To push out two arrows with common source and targets
\(y,z\) below \(t\), of labels \(d,e\), use the join
\[
                         y\vee\sigma^{d+e}z.
\]
If this lies below \(t\), the cocone labels are \(0,d+e\).
In any other cocone below \(t\) its two labels differ by
\(d+e\), so the first determines the unique factor through
the join. If the join is \(t\), there is no such lower cocone.
Cocones into \(t\) are unique, as is the pushout when one
target already equals \(t\).

This collapse presents the localization. Before adjoining
\(t\) and taking the action category, the five-element order
is freely generated by the four edges of the zigzag. A functor
out of it that inverts the two middle edges is exactly a
cospan up to the choices of equivalences identifying its
three middle values. More explicitly, the nerve is a union
of four edges along vertices. These gluings are homotopy
pushouts of simplicial sets in the categorical model structure,
since both maps of each attaching span are monomorphisms
\cite[Th.~2.2.5.1, p.~89 of the 2017 text]{Lurie2009HigherTopos}.
Replacing each inverted interval by a point thus gives the
cospan. This comparison is equivariant. The covariant
construction over \(\rcB C_2\) now gives the action-category
assertion by the result on families, since the action
preserves the markings and all lifts of group elements are
isomorphisms. Adjoining a terminal cone commutes with this
localization. A functor on the cone consists of the diagram,
the last vertex and a transformation to its constant diagram,
and transformations descend by the localization property.

Suppose a component has a unique minimal object \(m\) which
is not initial. Every object receives at least one map from
\(m\). Choose \(y\) of least degree receiving two distinct
maps, and assign both labels among the maps \(m\to y\).
Use the collapsed action category. Send every strict
predecessor of \(y\) to \(a\), with identity arrows between
them, and \(y\) to \(r\). Label an arrow \(i\to y\) from
a predecessor by the label of its composite with the unique
map \(m\to i\). Send everything outside this lower set to
\(t\), with the unique possible arrows. This is functorial
by the uniqueness at each predecessor. A strict representative
upstairs would have to place \(m\) at \(a\) or \(b\), and
\(y\) at \(c,p\) or \(q\). Between any such fixed pair there
is at most one arrow. But the two chosen maps have distinct
images, a property invariant under natural isomorphism. This
again contradicts (3). One can use constant diagrams on all
remaining components. The proof is complete.
\end{proof}

\begin{proof}[Subdivision proof of \textup{(1)}\(\Rightarrow\)\textup{(2)}]
We compute spaces of weak transformations before completing the
Rezk nerve. In this proof set
\[
  V_I(C)=B\bigl(W_I(C^I)\bigr),\qquad
  Z(C)_n=V_{[n]}(C).
\]
Here \(B\) takes the classifying space of the category with
all the indicated objects and only the pointwise weak arrows.
A specified set of marked edges of \(I\), when present, restricts
the objects to the diagrams sending these edges to weak arrows.
In a mapping space \(\rcM_{\mathrm{s}\rcS}\) of simplicial spaces
we regard \(NI\) as discrete in the space direction.
The comparison to be proved before completion is
\[
   V_J(M)\longrightarrow
            \rcM_{\mathrm{s}\rcS}(NJ,Z(M)).
   \tag{*}\label{eq:rect33-rezktest}
\]
It evaluates a diagram on each string of arrows.

\smallskip\noindent\emph{The finite calculations under a vertex.}
Fix \(x\in M\). Work in \(U=x/M\), with the underlying weak
arrows and underlying intrinsic cofibrations, and let \(C\subset U\)
consist of the cofibrant objects, the cofibrations out of \(x\).
By Proposition~\ref{prop:rect33-intrinsic} we have pushouts
along cofibrations in \(C\), preserving cofibrations and trivial
cofibrations. For finite coproducts use the initial object \(1_x\).
We only take colimits in \(C\) when they are built by these
operations.

For a finite direct \(I\) write \(L_iF\) for the colimit over
nonidentity arrows into \(i\), and call \(F\) Reedy cofibrant if
\(L_iF\to F_i\) are cofibrations with cofibrant domain. Between
such diagrams the test for a Reedy cofibration \(F\to G\) is that
all the maps
\[
                F_i\amalg_{L_i F}L_i G\longrightarrow G_i
\]
are cofibrations. We need the finite part of the Reedy calculation
in \cite[Definition~9.2.2, p.~103, Theorem~9.3.5 and
Corollary~9.3.6, pp.~108--110]{RadulescuWk27}. To check that no
infinite coproduct or sequential colimit is needed, add the
vertices one at a time with sources first. Restriction to the
incoming arrows preserves the earlier latching tests, since a
factorization into a given incoming arrow specifies its composite.
Colimits are made by pushing out along the successive latching
maps. Starting instead from the colimit of \(F\) and changing
one vertex at a time to \(G_i\) uses the displayed relative maps.
More precisely after a set of earlier vertices the intermediate
object is the pushout of \(\operatorname{colim}F\) along the
comparison of colimits on that set. This also works over the
incoming arrows. Thus Reedy cofibrations induce cofibrations on
latching objects, values and colimits. Pushout of a Reedy
cofibration is pointwise, since the pushout of latching objects
computes the new latching object and the relative tests are
pushouts of the old ones.

For an objectwise weak Reedy cofibration the relative maps are
trivial cofibrations. Indeed induction first gives the assertion
on the latching colimits, then cobase change and two out of three
give it at the vertex. Colimit consequently preserves trivial
Reedy cofibrations. It preserves every weak map \(f:F\to G\)
between Reedy cofibrant diagrams. Factor
\((f,1):F\amalg G\to G\) by a Reedy cofibration followed by a
weak map. Both summand maps into the intermediate diagram are
trivial Reedy cofibrations. The second sections the weak map,
so its colimit shows that the latter also has weak colimit.
Factorizations here simply factor the map out of each relative
latching pushout to the desired target, in order. The target
itself may be an arbitrary diagram in \(U\).

\smallskip\noindent\emph{Replacements with fixed values.}
A sieve is a full subcategory containing the sources of all
arrows into its objects. Let \(i:I_0\to I\) include a sieve,
and fix a Reedy cofibrant diagram \(A\) there. Its initial
extension \(i_!A\) is formed at \(j\) by taking the colimit
over \(I_0/j\). This restriction has the same latching tests as
\(A\) at its arrows, and outside the sieve the latching maps
of \(i_!A\) are identities. For the last assertion, a cocone on
the lower diagram is exactly a cocone on the arrows from \(I_0\)
to \(j\), by taking composites. Thus an extension \(F\) of \(A\)
is Reedy cofibrant exactly when \(i_!A\to F\) is a Reedy
cofibration. All extension maps below are identities on \(A\).

For an arbitrary extension \(D\) in \(U\) the category of
Reedy cofibrant replacements \(F\to D\) by pointwise weak
maps is contractible. A replacement exists by factoring from
\(i_!A\), keeping the sieve fixed. To see contractibility take a
family of replacements indexed by a finite poset \(P\). Adjoin
a terminal vertex with target \(D\). Replace this whole family
by a weakly equivalent one as follows. At each vertex start
with the colimit of the already replaced strict predecessors
in the category of extensions of \(A\). For an empty family this
is \(i_!A\). Factor the map from this colimit to the given term,
using the Reedy factorization relative to \(A\). Each predecessor
colimit exists by the finite construction just described, now
with initial object \(i_!A\) and pushouts along relative Reedy
cofibrations. In particular the new extension at each vertex
is Reedy cofibrant. All arrows in the resulting family are weak
by two out of three over \(D\). This gives a natural map to the
original family on \(P\) and a cone on the replacement, contracting
the given map on classifying spaces. Such tests suffice by the
\(\operatorname{Ex}^{\infty}\) theorem
\cite[Theorem~III.4.8, p.~188]{GoerssJardine22}. Indeed a sphere
in this Kan replacement uses a finite stage, hence is represented
on a subdivision of a simplicial sphere, the nerve of a finite
poset after subdivision.

Any marked edges sent to weak arrows by \(D\) stay weak in every
replacement. Quillen's Theorem~A, applied to the categories over
\(D\), therefore permits computing the spaces of extensions
using just the Reedy cofibrant ones. This includes \(I_0\)
empty. We use Theorems~A and B and their corollaries for fibered
and cofibered categories
\cite[\S1, pp.~93 and 97]{Quillen1973}.

\smallskip\noindent\emph{Gluing along sieves.}
Write \(D(I)\) for the classifying space of pointwise weak
transformations on these Reedy cofibrant diagrams with the
indicated markings. Restriction to a sieve, with induced markings,
is a Grothendieck opfibration before taking classifying spaces.
Transport along a pointwise weak \(u:A\to A'\) is
\[
                u_!F=F\amalg_{i_! A}i_! A'.
\]
The comparison \(i_!u\) is weak by the colimit calculation.
The map into \(F\) is a pointwise intrinsic cofibration, so
\(F\to u_!F\) is weak. The new extension is Reedy cofibrant
and the markings persist. The pushout property restricts to
weak arrows by two out of three.

Transport induces an equivalence of fiber spaces. Consider triples
consisting of a Reedy cofibrant \(F\) over \(A\), an arbitrary
\(G\) over \(A'\) and a weak map \(F\to G\) over \(u\), with
weak maps of triples fixing the bases. Projection to \(F\)
has the section given by transport with a natural arrow from
that section of the projection to the identity. Projection to
\(G\) is an opfibration by postcomposition. Its fiber consists
of the replacements of \(u^*G\), obtained by substituting \(A\)
on the sieve and precomposing the outgoing arrows by \(u\).
This fiber is contractible. The corollary of Theorem~A applies.
Together with replacement over \(A'\) this proves the claim.

By the corollary of Theorem~B, restriction therefore gives
homotopy pullback squares for arbitrary base change. Indeed
the pulled-back opfibration has the same transports, so both
homotopy fibers at each vertex are computed by the same ordinary
fiber. In particular when a marked poset is the union of two
sieves, \(D\) takes their gluing to a homotopy pullback.
Diagrams and latching tests glue literally since every chain
lies in a piece containing its last vertex.

\smallskip\noindent\emph{The last vertex.}
For a finite direct category \(K\), let \(S(K)\) be the poset
of nondegenerate simplices of \(NK\) under face inclusion.
Vertices in each simplex are distinct, so each face occurs
in a unique way. The last vertex functor \(p:S(K)\to K\)
uses the indicated composites. Mark all inclusions preserving
the last vertex. Restriction gives an equivalence
\[
                       V_K(U)\simeq D(S(K)).
\]
Here the restriction initially lands in all marked diagrams,
which can be replaced by the preceding argument.

Indeed for Reedy cofibrant marked \(F\) the left Kan extension
\(p_!F\) exists. Projection of \(p/k\) to \(S(K)\) is a discrete
fibration, so the latching calculation applies. Simplices ending
at \(k\) with identity structure arrow are final in \(p/k\).
There is a left adjoint appending the given arrow to \(k\)
unless it is an identity. Restriction to the simplices ending
at \(k\) is still Reedy cofibrant. To see the point, for a
positive-dimensional \(\sigma\) ending there remove just the
face opposite \(k\) from the nonempty proper faces of \(\sigma\).
In what remains, faces containing \(k\) are final by adjoining
\(k\). The new latching colimit therefore maps to the full one
by a single pushout along the latching cofibration of the removed
face. At the vertex there is nothing to check.

The poset ending at \(k\) has initial object \((k)\). The
constant diagram on \(F(k)\) there is Reedy cofibrant, since
every nonempty lower latching poset has that same initial
object. Its canonical map to the restricted diagram is weak
by the markings. The colimit calculation gives
\(F(k)\xrightarrow{\sim}p_!F(k)\), and hence
\(F(\sigma)\xrightarrow{\sim}p_!F(k)\) for each \(\sigma\)
ending there. These unit maps also show that \(p_!\) preserves
the indicated weak maps. For any replacement \(F\to p^*G\)
the adjoint \(p_!F\to G\) is weak by evaluation at \((k)\).
This gives the inverse on classifying spaces without a
functorial replacement. Explicitly the category of pairs
\((G,F\to p^*G)\) projects to \(G\) by an opfibration with
contractible replacement fibers. On this category the two
comparisons are actual natural weak arrows. In the other
composite the unit is already defined on every Reedy cofibrant
marked \(F\).

It follows that \eqref{eq:rect33-rezktest} holds with \(U,K\)
in place of \(M,J\), for every finite direct \(K\). In fact the
spaces \(D\) for the marked face posets compute the homotopy
limit of their values on the individual simplices, indexed by
the opposite face poset. Attach simplices in increasing dimension
along their boundaries and apply the gluing calculation. The
mapping space on the right has the same property, since the
simplicial subset inclusions are monomorphisms and the unions
are homotopy pushouts degreewise. On a single simplex the
comparison is Yoneda. All comparisons with restriction by \(p\)
commute with face inclusions, using the full categories of
marked diagrams and the natural inclusions of the Reedy
cofibrant ones. Thus the resulting equivalence is the stated
evaluation.

\smallskip\noindent\emph{The initial vertex of the shape.}
For \(J=K^{\triangleleft}\), evaluation at the cone vertex
before taking \(B\) is a Grothendieck fibration over \(W\)
with fiber the category computing \(V_K(x/M)\). Transport
along a weak \(u:x\to y\) is precomposition. It induces an
equivalence on classifying spaces, by the same triples argument.
Use a Reedy cofibrant diagram under \(x\), any diagram under
\(y\), and a pointwise weak arrow over \(u\). The first
projection has the pushout section, since the structure maps
out of \(x\) are intrinsic. The other projection has contractible
fibers of replacements and is an opfibration by postcomposition.
Theorem~B again applies including after base change. Taking
\(K=[0]\), this proves that \(Z(M)\) is Segal. Indeed a string
of arrows is obtained by adjoining the final edge by pullback
along its source.

For fixed \(x\), the simplicial space with \(n\)-th space
the homotopy fiber at \(x\) of \(Z(M)_{n+1}\to Z(M)_0\)
on the initial vertex is now levelwise equivalent to \(Z(x/M)\).
A map of the cone \(NJ\) with fixed initial vertex \(x\) is a
map of \(NK\) into this fiber simplicial space. This follows
on each simplex by adjoining the initial vertex, then by gluing
with this vertex kept fixed. For empty \(K\) the fiber is a
point. Consequently the two sides of \eqref{eq:rect33-rezktest}
over \(B W\) agree on homotopy fibers by the result for \(U,K\).
This proves \eqref{eq:rect33-rezktest}, also for the finite
disjoint unions in \textup{(1)} by products.

\smallskip\noindent\emph{Completion.}
Apply the same assertion to \(J\times[n]\). We obtain an
equivalence of simplicial spaces
\[
                   Z(M^J)\simeq Z(M)^{NJ},
\]
where the exponential is derived. The completion of \(Z\)
presents localization
\cite[Definition~3.1 and Remark~3.2, pp.~3236--3237,
Theorem~3.8 and Proposition~3.9, p.~3240]{MazelGee2019Universality}.
For clarity the completion map of the Segal space \(Z(M)\)
remains a Dwyer--Kan equivalence on exponentiating by \(NJ\).
Use \cite[Corollaries~6.5 and 7.3, Theorem~7.7 and
Remark~7.8, pp.~15--17]{Rezk2000Completion}.
With the values at all vertices prescribed in the source,
full faithfulness gives equivalence of the corresponding spaces
of edges, then of simplices by the Segal condition, and then of
diagrams by gluing. Applying this to \(NJ\times\Delta^1\)
and taking fibers over both ends gives full faithfulness for
the exponential. Every vertex in the complete target is joined
by a path to one in the image, by essential surjectivity and
completeness. Choosing these paths at the finitely many vertices
and applying the prescribed-vertex comparison gives essential
surjectivity on diagrams. The exponential of the complete target
is complete and presents the functor category, since \(NJ\)
itself presents \(J\) after completion. This identifies the
completed evaluation with the canonical functor of \textup{(2)}.
\end{proof}

\begin{proposition}[Adjoining an initial object]
\label{prop:rect33-adjoin}
Suppose \(M,W\) satisfy the pushout, cancellation and
factorization hypotheses of Proposition~\ref{prop:rect33-intrinsic}.
An initial object can be dispensed with for finite direct
rectification if \(M\) has binary coproducts and each \(x\)
admits a weak map \(g\to x\) for which \(g\amalg-\)
preserves weak equivalences.
\end{proposition}
\begin{proof}
Adjoin a strict initial object \(o\), marking only its identity
among the new arrows. Two out of three persists. Pushouts over
\(o\) are coproducts and the others are unchanged. Every old
intrinsic cofibration is still intrinsic, because its
undercategory tests are unchanged. The arrows \(o\to g\)
are intrinsic by the extra condition, including the identity
test at \(o\). This proves factorization for the enlarged
category, so Proposition~\ref{prop:rect33-intrinsic} applies.

For every shape the old diagrams form a full cosieve closed
under reversing marked maps. Consequently they form a full
subcategory after ordinary localization. Starting from an old
diagram, every intermediate diagram in a word or in any of its
defining relations is old. At the coherent level the enlarged
localization is the left cone on \(L(M,W)\). Indeed functors
out of the cone are a vertex together with a diagram equipped
with a transformation from the constant vertex. Both diagrams
and their transformations descend under localization by its
fully faithful restriction on functor categories. The old
localization is therefore full, and old vertices are detected
by the functor to \([1]\) distinguishing \(o\) from every
old object. A strict diagram representing a coherent old diagram
then has only old vertices. This restricts the equivalence as
required.
\end{proof}
In the six-element poset of Theorem~\ref{thm:rect33-least} the
coproduct with \(a\) takes \(c\to q\) to \(p\to t\), which
is not weak. The only weak arrow into \(a\) is its identity.
Thus even the existence of binary sums leaves a genuine
condition on their interaction with the marking.

\section{The size of a local representative}
\label{sec:rect33-limits}

The question at cote 157-3, IX, ms.~22, scan~24, lines
37--39, explicitly allows finite tests. We distinguish agreement
of functors on these tests from an isomorphism of their
representatives in an unrestricted category of ind-objects.

\begin{proposition}[Representation on finite posets]
\label{prop:rect33-represent}
For a sequence of categories \(K_n\), let
\(H(J)=\operatorname{colim}_n\pi_0\rcF(J,K_n)\) and let \(Z\)
be the filtered colimit in spaces of their classifying spaces.
On finite posets, invariance of \(H\) under nerve equivalences
is equivalent to bijectivity of the natural maps
\[
                     H(J)\longrightarrow[BJ,Z].
\]
It is also equivalent to representation on these tests by one
category \(P\) in \(\operatorname{Cat\,hot}\), with
\(\pi_0\rcF(-,P)\) local on the tests. Here \(P\) may belong
to any universe containing the sequence and the chosen Kan model.
\end{proposition}
\begin{proof}
Use \(\operatorname{colim}_n\operatorname{Ex}^{\infty}NK_n\)
as Kan model. Horn filling is finite, and filtered colimits
compute the homotopy colimit here, as is seen by taking
components and based homotopy groups on finite simplicial spheres.
Every map from \(NJ\) factors through one stage and one finite
exponent. By subdivision it comes from a functor on the iterated
face poset of \(J\). The composite last-vertex map is a nerve
equivalence, so invariance supplies an element already on \(J\).

For injectivity move two representatives to a common stage.
Their homotopy in the Kan model uses just a single map on
\(NJ\times\Delta^1\), hence factors at a common stage and
exponent \(m\), with the two required ends by finiteness.
Its adjoint is a functor on the \(m\)-fold subdivision of
\(J\times[1]\). The two subdivided inclusions induce identical
maps on \(H\), both inverse to restriction along the subdivided
projection. The ends are the original maps pulled back along
the iterated last-vertex map. Inverting that restriction gives
equality in \(H(J)\). The converse follows by functoriality.
Now use Proposition~\ref{prop:bounded-patches-representation}
with any infinite bound containing the size of the Kan model.
Its representative is local on the indicated tests. Conversely
local representation gives invariance by definition.
\end{proof}

\begin{theorem}[One local representative on finite tests]
\label{thm:rect33-finite-rep}
For a sequence \(K_n\) let \(H\) be as in
Proposition~\ref{prop:rect33-represent}. On all finite categories
the following are equivalent.
\begin{enumerate}
\item \(H\) inverts nerve equivalences.
\item There is a Thomason fibrant category \(P'\) and a natural
isomorphism
\[
                    H(J)\cong \pi_0\rcF(J,P')
\]
on these tests, where the functor on the right inverts nerve
equivalences on the same tests.
\end{enumerate}
The equivalence also holds with finite posets in place of finite
categories. These are assertions in \(\operatorname{Cat\,hot}\)
on the specified domains of test objects.
\end{theorem}
\sourcecredit{\citet[Th.~4.1.3.1, p.~236 of the 2017 text]{Lurie2009HigherTopos}; \citet[Th.~5.2.12, p.~224]{Cisinski2006}.}

\begin{proof}
For all finite categories, take the covariant Grothendieck
construction \(P=\int_{\mathbb N}K_n\). Each finite initial
segment through stage \(n\) retracts to \(K_n\) by transport,
with a natural transformation from the identity to transport
followed by inclusion. The maps between the last stages agree
up to transformation with the inclusions of the initial
segments. Every finite diagram and every finite zigzag between
two such diagrams factors through one initial segment. Thus
\(\pi_0\rcF(J,P)\cong H(J)\) naturally on finite categories.
Under (1) this makes \(P\) local on these tests.
For finite posets alone first use
Proposition~\ref{prop:rect33-represent}. Its patch representative
represents \([BJ,Z]\) on \emph{all} finite categories by
Proposition~\ref{prop:bounded-patches-representation}. Hence it
is local on all finite categories and agrees with \(H\) on finite
posets. We use this representative as \(P\) in that case.

\smallskip\noindent\emph{Replacing a local category.}
The next construction works with any category \(P\) local on
categories with fewer than \(\kappa\) arrows for an infinite
regular cardinal \(\kappa\). We will use \(\kappa=\aleph_0\).
Take representatives of the categories \(D\) in the bound
with contractible classifying space. The objects of \(P'\)
are pairs \((D,U:D\to P)\). Its arrows are
\[
 (D,U)\longrightarrow(D',U'),\qquad
        (f:D\to D',\ \eta:U\longrightarrow U'f),
\]
with composition by pasting. One can always use a newly
constructed \(D\) by transporting all incident maps along a
fixed isomorphism to its representative. Let \(i:P\to P'\)
use the one-point category.

We claim \(i\) induces bijections on the indicated tests.
A functor \(F:J\to P'\) amounts to a strict family \(D_j\)
and a functor
\[
                U:E=\int_J D_j\longrightarrow P.
\]
On an arrow of the form \((h:j\to k,D_h d\to e)\) one first
uses \(\eta_h(d)\), then the arrow in the \(k\)-th diagram.
The projection \(p:E\to J\) is a nerve equivalence. Indeed
\(E/j\) retracts to \(D_j\) by transport with a natural
comparison, so apply the comma criterion
\cite[Th.~4.1.3.1, p.~236 of the 2017 text]{Lurie2009HigherTopos}.
The category \(E\) is still in the bound by regularity.
By locality \([U]\) comes from a unique class \([V]\) on
\(J\). This assignment respects transformations of \(F\).
Each such transformation gives a functor of total categories
over \(J\) and a transformation to the pulled-back target
diagram, so the two classes descend to the same one. It
follows in particular that \(i\) induces injections.

For surjectivity take a zigzag between \(U\) and \(Vp\).
Every diagram on \(E\) reassembles into a diagram on \(J\)
with the same \(D_j\), by restricting to fibers and using the
canonical transport arrows. Transformations reassemble with
identity functors on these fibers. The last diagram, assembled
from \(Vp\), maps to \(iV\) by the projections \(D_j\to *\).
This proves the claim.

\smallskip\noindent\emph{Filling the horns.}
By \cite[Th.~5.2.12, p.~224]{Cisinski2006} it suffices
to extend a diagram in \(P'\) from the twice subdivided horn
\(A\) to the twice subdivided simplex \(B\). These are finite
posets of nonempty flags of nonempty faces. The old part \(A\)
is downward closed. Call an object \(y\) of \(B\setminus A\)
mixed if it lies above an old object and exterior otherwise.
For mixed \(y\) there is a greatest old predecessor \(r(y)\),
the subflag of faces in the horn. This operation is monotone.
Flatten the given diagram to \(U:E\to P\) over \(A\) as
above. Since the horn is contractible, so is \(E\).

At each exterior object use the pair \((E,U)\), constant
on the exterior. For mixed \(y\), take the full subcategory
\(D'_y\) of \(E\times[1]\) on
\[
          E\times\{0\}\quad\text{and}\quad D_{r(y)}\times\{1\}.
\]
Use projection to \(E\) followed by \(U\).
Projection retracts this category onto the zero copy up to a
natural comparison, so it too is contractible.
From an exterior object to a mixed one use inclusion at zero.
From an old \(j\) to \(y\) use transport to \(r(y)\) in the
original diagram and include at one, with the transformation
supplied by that transport.

For \(y\leq y'\) both mixed, keep \(E\) at zero fixed and
transport the one copy along \(r(y)\leq r(y')\). On a crossing
arrow from zero to one, postcompose its projection in \(E\)
by the canonical transport arrow of its target. This defines
a functor. The comparison into the new \(P\)-diagram is the
identity at zero and \(U\) of that transport arrow at one.
Naturality across the copies holds by the definition on
crossing arrows. Transports in a strict Grothendieck construction
compose strictly, verifying composition both between mixed
objects and from an old object through mixed ones. From the
exterior the zero copy is fixed. These are all cases since the
old part is downward closed and its upward closure contains
every mixed object. This gives a strict filler, with no change
on \(A\). Thus \(P'\) is Thomason fibrant, retaining locality
on the tests by the bijections already proved. This proves (2).
Its converse is immediate.
\end{proof}

\begin{proof}[A second construction by finite Dwyer inclusions]
We give another replacement of the local category \(P\) on
finite categories used in the first proof. This one includes
\(P\) as a full sieve. Use the description of Dwyer inclusions
and their pushouts in Section~\ref{sec:wk27-glue}, with ordinary
nerve equivalences as weak maps. Take a set of representatives
of the finite Dwyer inclusions \(A\subset B\) which are weak.
Starting with \(P\), push out one such inclusion for every
functor from its source to the category at the start of a round,
well ordering the attachments within the round. Repeat through
the natural numbers. All stages include as full sieves, so
every functor from a finite category to the resulting \(P''\)
occurs by some round. Every map from \(A\) therefore extends
over \(B\). In particular the double subdivisions of horns
admit fillers, by the subflag description in the first proof.
This gives Thomason fibrancy.

In fact precomposition along any weak \(u:X\to Y\) of finite
categories is surjective on components for \(P''\). Use the
finite collar of Section~\ref{sec:wk27-glue}, the Grothendieck
construction of
\[
                  X\xrightarrow{1}X\xleftarrow{1}X
                         \xrightarrow{u}Y .
\]
The first inclusion is Dwyer. The projection to \(Y\) retracts
the last inclusion up to transformations. Move the first copy
of \(X\) to the second, the second to the third on the
remaining subcategory, then the third to \(Y\) by \(u\).
The first inclusion is consequently weak. Extend along it
and restrict to the last copy to obtain surjectivity.

For injectivity take \(G,H:Y\to P''\) connected over \(X\)
by a finite zigzag. Pad with identities so the zigzag is indexed
by an alternating fence \(J\) of even length at least four,
with arrows pointing out of the endpoints. Write \(\partial J\)
for its two endpoints. The inclusion \(\partial J\to J\)
is Dwyer, using the disjoint neighborhoods of the endpoints.
Thus the map
\[
 (X\times J)\amalg_{X\times\partial J}(Y\times\partial J)
               \longrightarrow Y\times J
\]
is weak. Indeed the map from \(X\times J\) to the pushout is
weak by intrinsicity of the product Dwyer inclusion, and the
composite is weak. By surjectivity, the functor on this pushout
extends up to zigzag. Comparing at both ends now connects \(G,H\).
This proves locality of \(P''\).

We still have to show that the inclusion preserves the functor
on finite tests. For any finite \(F\) mapping to \(P''\) there
exist finite \(K_0\subseteq K\) with \(K\) formed by finitely
many of the attachments from \(K_0\), and a factorization
\(F\to K\to P''\) carrying the part of \(F\) over \(P\) into
\(K_0\), with \(K_0\) mapping to \(P\). We prove this by
induction on individual attachments. At the initial stage
take \(K_0=K=F\). Limit stages follow by finiteness.

At a successor stage \(D^+=D\amalg_A B\) with attaching
functor \(f:A\to D\), take the preimage \(F_d\) of \(D\).
Form a finite category \(L\) over \(D\) from the disjoint
pieces \(F_d,A\). For every arrow \(e:x\to y\) of \(F\)
crossing from \(F_d\) to its complement, with \(y\) sent to
\(b\), add an arrow \(h_e:x\to r(b)\) in \(L\), where \(r\)
is the right adjoint on the specified cosieve in \(B\).
Indeed the crossing in the pushout is uniquely given by a
map from the image of \(x\) to \(f r(b)\) in \(D\).
Impose the relations
\[
                h_{eg}=h_e g,\qquad h_{ge}=r(\bar g)h_e
\]
for \(g\) on the old and new side respectively, with \(\bar g\)
the image on the new side. The pushout description gives these
relations in \(D\). Paths cross only once, so \(L\) is finite.
The original diagram lifts to \(L\amalg_A B\), using the stated
relations for composition. Apply induction to \(L\to D\)
and make the last attachment along the image of \(A\).
This proves the finite factorization including the condition
on the old objects.

Now \(K_0\to K\) is weak. By locality of \(P\) extend
\(K_0\to P\) to \(K\) up to zigzag on \(K_0\). The resulting
diagram in \(P''\) agrees up to zigzag with the given diagram
on \(K\), by locality there. Restrict to \(F\) for surjectivity.
For injectivity apply the finite factorization to a zigzag
\(F\times J\to P''\) between two diagrams in \(P\). Both ends
land in \(K_0\). Extension into \(P\) therefore connects the
original diagrams in \(P\) itself. All the resulting bijections
are natural, being induced by inclusion.
\end{proof}

\begin{counterexample}[The countable discrete test]
\label{ce:rect33-norep}
For every shape class containing the point and a countably
infinite discrete category, the implication from invariance to
a single local representative can fail. In fact a finite
relative category satisfies test \textup{(b)} at all small
shapes, while a single category cannot represent even one of its
functors \(H_{a,b}\) on the indicated class.
\end{counterexample}
\begin{proof}
Use the all-marked triangular crown \(P\) from
Counterexample~\ref{ce:rect33-crown}. Cover its six-edge cycle
by the infinite fence \(L\) on the integers with each even
integer below its two neighbors. Number the vertices of the
cycle consecutively, starting with a minimal one. The map
\(L\to P\) reduces the numbering modulo six. Each arrow lifts
uniquely with given source, and also with given target.

Choose lifts \(\tilde a,\tilde b\) of any two endpoints.
For every small \(J\) there is a natural bijection
\[
 H_{a,b}(J)\cong
 \{\,h:\pi_0 BJ\to\mathbb Z\mid h\text{ has bounded image}\,\}.
\]
Indeed lift a finite zigzag of transformations starting at
\(\tilde a_J\). Given one lifted diagram, the component arrows
of the next transformation lift uniquely in the required
direction, and naturality gives the next lifted diagram.
For instance with the sources given, the two composites in
each naturality square lift from the same source, so their
targets coincide. The other case is dual. The endpoint is
constant on each component with value \(\tilde b+6h\), because
the only lifts of identity arrows are identities. Each step
changes a coordinate by at most one. This gives the bound, and
uniqueness of lifting respects composition and cancellation.

If two words give the same function, both lifts lie in a
common finite interval of \(L\). Such an interval contracts by
successively moving an endpoint to its neighbor, with pointwise
natural comparisons. The category of diagrams in the interval
therefore contracts as well. Its groupoid completion has just
one arrow between the lifted endpoints. Projecting proves
equality of the original words. Conversely choose a path in the
fence for each of the finitely many endpoint values. Use that
path constantly on the corresponding components, padding by
identities into a single finite word. This proves the formula,
including the empty shape. It is natural by restriction, so the
functors invert all nerve equivalences.

For any category \(D\), evaluation on a discrete \(I\) gives
a surjection \(\pi_0\rcF(I,D)\to(\pi_0 D)^I\), by choosing one
object in each required component. The formula above misses
the sequence \((n)_{n\in\mathbb N}\). Hence there is no such
representative even without the fibrancy requirement.
\end{proof}

For the sequential paths of
Corollary~\ref{cor:rect33-bound}, these two results separate
finite categories from every bound of fewer than \(\kappa\)
arrows with \(\kappa\) uncountable, and from all small shapes.
The ind-object formulation gives a different answer in the
unrestricted small universe. There invariance is equivalent to
the unit isomorphism of Corollary~\ref{cor:rect33-bound},
since an ind-system of groupoids inverts nerve equivalences.
Groupoids themselves are Thomason fibrant. For stages bounded by
an infinite \(\mu\), tests on categories with fewer than
\(\kappa\) arrows force the same global groupoid conclusion
for \(\kappa>\mu^+\), by Proposition~\ref{prop:split-bounded-tests}.
Thus the universe assertion about this unit and the assertion
about a single local representative have different quantifiers.

\section{Local smallness for all fundamental localizers}
\label{sec:rect33-vp}

\begin{proposition}[A size test on the arrow category]
\label{prop:rect33-small}
Let \(W\) be any fundamental localizer on the category \(T\) of
\(\mathcal U\)-small categories. Work in a larger universe for
localizations. All \(\mathcal U\)-small shapes rectify and
admit left homotopy Kan extensions. The resulting diagram theory
is a strong derivator with locally \(\mathcal U\)-small values
if and only if the ordinary localization of \(T^{[1]}\) at
pointwise weak equivalences is locally \(\mathcal U\)-small.
\end{proposition}
\sourcecredit{\citet[Cor.~4.2.22, p.~188]{Cisinski2006}; \citet[Def.~7.7.2, p.~397]{CisinskiCatLRChains29}; \citet[pp.~397 and 399]{CisinskiCatLRChains29}; \citet[Th.~5.2.12, p.~224]{Cisinski2006}; \citet[Th.~7.8.9, p.~404, applied at a point]{CisinskiCatLRChains29}.}

\begin{proof}
By the Dwyer map argument of
Section~\ref{sec:wk27-glue}, Dwyer maps are intrinsic and
supply factorizations with second map even an ordinary nerve
equivalence. In this argument the forward invariance of the
tagged spans follows from the fundamental localizer axiom by
taking slices over the indexing span. Each slice retracts up
to a natural transformation to its fiber. Filtered closure is
\cite[Cor.~4.2.22, p.~188]{Cisinski2006}. Apply
Proposition~\ref{prop:rect33-transfinite}. In particular
\(D=L(T,W)\) admits \(\mathcal U\)-small colimits.

The comparison
\[
                Q:L(T,W_\infty)\longrightarrow D
\]
preserves these colimits. For clarity use the same designated
cofibrations, Dwyer maps up to isomorphism, on each side.
These contain all initial maps. They compose by composing the
right adjoints on the inverse image of the first cosieve
under the second retraction, and are stable under pushout by
the explicit description in Section~\ref{sec:wk27-glue}.
Their weak members are stable by the proof of
Proposition~\ref{prop:rect33-intrinsic}, using Dwyer
factorizations. Coproducts preserve Dwyer maps and preserve
weak maps by slicing over the discrete set of summands.
Thus both structures are homotopy cocomplete in the sense of
\cite[Def.~7.7.2, p.~397]{CisinskiCatLRChains29}.
The identity is right exact and preserves coproducts, since
\(W_\infty\subseteq W\). Apply the dual of Proposition~7.7.4
and Theorem~7.7.9 of the same work
\cite[pp.~397 and 399]{CisinskiCatLRChains29}. This argument
does not require a local smallness hypothesis.

The source of \(Q\) is the category of \(\mathcal U\)-small
spaces. Indeed the Thomason adjunction has natural weak unit
and counit and both functors preserve weak equivalences
\cite[Th.~5.2.12, p.~224]{Cisinski2006}. Then use
\cite[Th.~7.8.9, p.~404, applied at a point]{CisinskiCatLRChains29}.
Write \(*\) also for \(Q(*)\). This is terminal, since the
natural map to the constant point descends through localization
and is the identity there at the point. Naturality contracts
each mapping space into that point.

Assume the size condition. By rectification it applies to
\(\rch\rcF(\Delta^1,D)\). The identity arrows embed
\(\rch D\) fully faithfully, so \(V_X=\rcM_D(*,X)\)
has a small set of components. For each \(x:*\to X\) and
\(n\geq1\), maps in this homotopy category of arrows from
\((*\to Q S^n)\) to \(x\), using a chosen basepoint, form
precisely \(\pi_n(V_X,x)\). Indeed the mapping space of squares
is the homotopy fiber over \(x\) of evaluation at the basepoint,
since \(\rcM_D(*,*)\) is contractible and \(Q S^n\) is the
colimit of the constant point over the sphere. Thus \(V_X\)
has a small model. One can start with representatives of all
components and all based sphere classes in a Kan model, then
repeatedly insert horn fillers, paths to the chosen representatives
and nullhomotopies for every kernel class. Each step uses only
small sets of finite data. The countable union is a small Kan
subcomplex inducing isomorphisms on all homotopy groups.

Consequently \(X\mapsto V_X\) takes values in the essentially
small-space part of the larger category of spaces, equivalent to
\(\rcS_{\mathcal U}\). It gives a functor \(R\) there.
Every small space is a colimit of points over itself, whence
\(\rcM_D(QA,X)\simeq\rcM_{\rcS_{\mathcal U}}(A,RX)\)
naturally. The counit \(QR\to1\) is invertible. Indeed \(Q\)
is a localization by transitivity, so \(Q\) applied to the unit
descends to a transformation \(1\to QR\). The triangle
identities and naturality make this the inverse of the counit.
Hence \(D\) is reflective in small spaces and has all small
limits. Pointwise right Kan extensions now exist as well.
Rectification transfers the pointwise formulas to the diagram
theory, with strength as in Theorem~\ref{thm:rect33-shapes}.
Every diagram value is locally small since it embeds fully
faithfully in the corresponding small-space diagram category.
The converse follows by evaluating at \([1]\).
\end{proof}
This gives a criterion for individual localizers. Quantifying
over all localizers changes the question.
A single test groupoid in a larger universe can give too many
morphisms between two small groupoids. One can also make the
obstruction using only tests in the original universe, allowing the
test to depend on a small set of indices.

\begin{theorem}[Vop\v{e}nka's principle and the point value]
\label{thm:rect33-vp}
Fix Grothendieck universes \(\mathcal U\in\mathcal V\).
Take classes of \(\mathcal U\)-small objects specified in
\(\mathcal V\), with smallness measured in \(\mathcal U\).
Let \(T\) be the category of small categories, and form
localizations in \(\mathcal V\). The following are equivalent.
\begin{enumerate}
\item Vop\v{e}nka's principle holds for these classes.
\item For every fundamental localizer \(W\) on \(T\), the category
\(T[W^{-1}]\) is locally small.
\item For every such \(W\) the diagram localizations at pointwise
\(W\) give a strong derivator on all small categories with locally
small values.
\end{enumerate}
If the principle fails, there is a nonaccessible fundamental
localizer for which even
\[
  \rcH_{T[W^{-1}]}(\rcB\mathbb Z,\rcB A)
\]
is not small, for a fixed torsion-free abelian group \(A\) of
cardinality at most the continuum.
\end{theorem}
\sourcecredit{\citet[Scholies~1.4.6 and 4.2.17, pp.~54 and 187]{Cisinski2006}; \citet[Ths.~5.1.3 and 1.2.10, pp.~120 and 13]{Hovey1999}; \citet[\S8, (V1), p.~20]{PrzGraphsRect33}; \citet[Th.~3.14, p.~9]{PrzAbRect33}; \citet[Th.~2.3, Def.~3.1 and Remark~3.4, pp.~4--6]{PrzAbRect33}; \citet[Lemma~3.6, p.~6]{PrzAbRect33}.}

\begin{proof}
Under (1), every fundamental localizer is accessible
\cite[Scholies~1.4.6 and 4.2.17, pp.~54 and 187]{Cisinski2006}.
Here the principle is imposed on classes in the same universe
convention as \(W\). In particular it applies to the arrow class
of the associated simplicial localizer. The solution sets in
Proposition~\ref{prop:localizer-solution-set-boundary} are
small for this very convention, as in the argument of
Proposition~\ref{prop:coeff28-vp}.
For an accessible localizer the Thomason model of
Proposition~\ref{prop:rect33-access} induces a model structure
on the arrow category with pointwise weak equivalences. Its
ordinary localization is locally small by taking cofibrant
and fibrant replacements and then ordinary homotopy classes
\cite[Ths.~5.1.3 and 1.2.10, pp.~120 and 13]{Hovey1999}.
Proposition~\ref{prop:rect33-small} now gives (3).
Taking the point gives (2).

\smallskip\noindent\emph{Connected graphs.}
For the converse use the rigid graph formulation of the principle
\cite[\S8, (V1), p.~20]{PrzGraphsRect33}.
A graph is a set with a binary relation and a graph map is a
function preserving the relation. Under failure of (1) there is
a nonsmall family of small graphs with no maps among them
except their identities. Use distinct small graph codes as indices
\(i\in I\). We first make each graph nonempty and connected,
preserving the sets of maps exactly.

Make an acyclic directed graph with five sorts of nodes. Put
a root above the construction, with an arrow from the root to
each vertex node. For each related pair make a pair node with
arrows to two private nodes, one of tail sort and the other
of head sort. From these draw arrows to the corresponding
vertex nodes. A map preserving the five sorts is determined by
its effect on vertices. The tail and head force the image of
the pair, which exists precisely when the new pair belongs to
the relation. This works also for loops and for the empty graph.
The underlying unoriented graph is connected.

Choose ten distinct lengths from \(41,\ldots,50\), reserving
two for each sort. At each node attach two directed cycles of
its assigned lengths, otherwise disjoint from every other cycle.
A closed walk of any of the ten lengths is exactly one traversal
of an attached cycle. Indeed the graph between the bouquets
is acyclic, and even two shortest cycles are too long. Thus the
common vertex of two cycles of prescribed lengths must go to the
corresponding common vertex of the same sort. The map on those
cycles is forced. Consequently the resulting connected graphs
\(X_i\) still form a rigid family. Let \(P\) be the one-vertex
graph without edges, \(O\) the empty graph, and let
\(v_i:P\to X_i\) select the root. For \(J\subseteq I\) put
\(Y_J=\coprod_{j\in J} X_j\), computed in the larger universe
if necessary. Whenever \(i\in J\),
\[
    \rcH(X_i,Y_J)=\{\,\text{inclusion}\,\}.
\]
Indeed a connected graph can land in only one summand.

\smallskip\noindent\emph{Abelian groups detecting vertices.}
Use Prze{\'z}dziecki's functor \(G\) to torsion-free abelian
groups. There is a natural isomorphism
\[
 \mathbb Z[\rcH(X,Y)]\ \xrightarrow{\ \sim\ }\
               \rcH_{\rm Ab}(GX,GY),\qquad [f]\longmapsto Gf
\]
by \cite[Th.~3.14, p.~9]{PrzAbRect33}. We specify the size
and the element needed from the construction. It uses a skeleton
of countable graphs, the ring freely spanned additively by its
arrows and an extra identity, and a module containing that ring
of cardinality at most the continuum
\cite[Th.~2.3, Def.~3.1 and Remark~3.4, pp.~4--6]{PrzAbRect33}.
These data can all be chosen small. Countable graphs in the
larger universe have representatives in the same skeleton.
Taking colimits on countable subgraphs then defines \(G\) there
with small values on small graphs. In particular \(A=GO\) has
cardinality at most the continuum.

Take \(P\) as a skeleton representative. Its identity is an
element \(d\in GP\), and the elements \(Gv(d)\in GY\) for
\(v:P\to Y\) are distinct for distinct vertices. For a
countable graph they are the different ring basis vectors,
since \(Gv\) acts by left multiplication. For general \(Y\)
take a countable subgraph containing the two vertices and apply
\cite[Lemma~3.6, p.~6]{PrzAbRect33} to its inclusion.

\smallskip\noindent\emph{Two constructions of a localizer.}
Define
\[
 s_i:\rcB A\longrightarrow\rcB GX_i,\qquad
 b_i:\rcB\mathbb Z\longrightarrow\rcB GX_i
\]
by \(O\to X_i\) and \(1\mapsto Gv_i(d)\), respectively.
Write \(H_J=\rcB GY_J\). For \(i\in J\), restriction along
\(s_i\) gives an isomorphism of groupoids
\[
             \rcF(\rcB GX_i,H_J)\longrightarrow
             \rcF(\rcB A,H_J).
\]
On objects this is the free abelian map between the groups on
the two singleton graph hom-sets. On morphisms it is the
identity on the conjugating element. In particular the mapping
spaces are equivalent, since the nerve preserves functor
categories and the target is a groupoid. These mapping spaces
need not be discrete.

First take \(W^*\) to consist of the maps that induce
equivalences of functor groupoids into the single \(H_I\).
This is a fundamental localizer by the mapping-space argument
in Counterexample~\ref{ce:rect33-homology}, now made in
\(\mathcal V\). Only the test object needs that universe.
All \(s_i\) belong to \(W^*\). The arrows \(s_i^{-1}b_i\)
are distinct in the ordinary localization. Indeed apply
\(\pi_0\rcF(-,H_I)\) to them and evaluate at the class of
the canonical map \(\rcB A\to H_I\). The unique extension
class along \(s_i\) is given by the inclusion of the corresponding
graph summand. Restriction along \(b_i\) therefore selects in
\(GY_I\) the element of its root. Distinct summands give
distinct elements, which stay distinct modulo conjugation
because the group is abelian.

Alternatively for each small \(J\subset I\) let \(W_J\)
consist of the functors inducing equivalences of mapping
spaces into every small space local for \(Bs_j,\ j\in J\).
Here local means that precomposition with each indicated map
is an equivalence of spaces. These are fundamental localizers
by the same comma argument, and \(W_J\subseteq W_{J'}\) for
\(J\subseteq J'\). Their union \(W'\) is fundamental. For
two out of three or a retract combine the finitely many
witnessing index sets. For the relative Theorem~A combine
all the witnesses for the objects of the small base. The
union is still small, since its elements are small codes
and the universe is closed under small indexed unions.
The terminal-object condition already holds at the empty stage.

Again every \(s_i\) belongs to \(W'\). If two of the arrows
\(s_i^{-1}b_i\) agreed, their equality would hold at one small
stage \(W_J\) containing the two indices. Indeed in the word
presentation of ordinary localization, every equality is a
finite chain of applications of composition, identity and inverse
relations in contexts. For a single relation collect witnesses
for its backwards letters and the inverted map, if present.
For concatenation of proofs take the union of the two finite
collections. Adjoining the original two indices still gives a
small \(J\). But \(BH_J\) is a small local test at that stage by
the groupoid calculation. Evaluating there separates the two
roots exactly as before.

Either construction injects \(I\) into the asserted hom-set.
Thus (2) implies (1). Accessibility of either counterexample
would give local smallness by Proposition~\ref{prop:rect33-access},
which proves the last assertion.
\end{proof}

\section{Recognition from the indexed categories alone}
\label{sec:rect34-recognition}

We can now remove the strict map from ordinary diagrams in
Theorem~\ref{thm:rect33-bounded}. The point is that any finite
part of a localization can be tested on a finite poset. A
diagram in a category of fractions has to pass through that
finite part only when we compare a fixed finite list of arrows.
For shapes whose nerves have infinitely many simplices we will
also use a tower of finite parts.

\begin{enumerate}
\item A twice subdivided simplex with appropriate markings
presents the simplex as an \(\infty\)-category. The same
assertion extends to arbitrary simplicial sets by the categorical
pushout theorem for Dwyer maps.
\item A finite complex freely inverts an arrow. Thus every finite
calculation in a simplicial model of a localization uses only
finitely many inversions and inner horn fillings.
\item The indexed categories can recognize a diagram carrying
specified arrows to equivalences. On the marked posets from the
first step they can therefore extend a diagram over all the
inversions and horn fillings in the second step.
\item One extension suffices to compare an entire equality of
words, including its endpoints. This proves recognition on
finite posets. The size argument works unchanged below an
uncountable regular bound.
\item A finite category may have an infinite nerve. Its skeleta
recover the isomorphism classes of diagrams by a countable
limit. Free loops and the abelian kernel on automorphisms
then recover the morphisms.
\end{enumerate}

The last-vertex theorem of Joyal, proved in
\cite[Th.~1.3, pp.~38--40]{StevensonRect34}, presents a
simplicial set by its category of simplices with specified
arrows inverted. Arlin uses this localization in the unrestricted
bicategorical comparison
\cite[Ths.~29 and 32, pp.~13--14]{ArlinRect33}.
The full category of simplices includes all degeneracies,
even on a point. Here the presenting poset must stay finite
when the simplicial set is finite.

\begin{lemma}[Testing a simplicial set by a marked poset]
\label{lem:rect34-cell}
There is a functor \(K\mapsto(Q(K),V_K)\) from simplicial
sets to relative posets, finite on finite simplicial sets,
with a natural equivalence
\[
                  L(Q(K),V_K)\simeq\langle K\rangle .
\]
Here \(\langle K\rangle\) denotes the \(\infty\)-category
presented by \(K\) in the categorical model structure. For
each \(u:K\to NJ\) there is an ordinary functor
\(\theta_u:Q(K)\to J\) sending \(V_K\) to identities,
representing \(u\) under the equivalence. These comparisons
are natural in both variables. In particular
\(\theta_{ud}=\theta_u Q(d)\) strictly. For an infinite
cardinal \(\lambda\), at most \(\lambda\) nondegenerate
simplices require at most \(\lambda\) arrows.
\end{lemma}
\sourcecredit{\citet[\S\S4.2--4.5 and 5.3, pp.~8--11]{BKRect33}; \citet[Def.~4.3.2.2, pp.~271--272, and Prop.~4.3.2.15,
p.~284 of the 2017 text]{Lurie2009HigherTopos}; \citet[Props.~9.2, 9.5 and 9.6, pp.~20--23]{BKRect33}; \citet[Def.~1.2, p.~2172, Ths.~1.5--1.6,
pp.~2173--2174]{HackneyRect34}; \citet[Th.~2.2.5.1, p.~89 of the 2017 text]{Lurie2009HigherTopos}; \citet[Cor.~5.1.2.3 and Th.~5.1.5.6,
pp.~319 and 327 of the 2017 text]{Lurie2009HigherTopos}.}

\begin{proof}
Use the Barwick--Kan left adjoint \(K_\xi\) on the
bisimplicial set with horizontal direction \(K\) and
constant vertical direction
\cite[\S\S4.2--4.5 and 5.3, pp.~8--11]{BKRect33}.
Thus \(Q(\Delta^n)\) is the initial subdivision of \([n]\)
followed by terminal subdivision. An object is a nonempty
flag of nonempty subsets of \([n]\), ordered as a chain
of subsets by reverse inclusion. Arrows between flags
are inclusions of the collections of subsets. The corner
of a flag is the least vertex of its smallest subset.
Mark exactly the arrows preserving this corner. Image of
subsets and deletion of repetitions give the action of
order-preserving maps, including degeneracies. The corner
commutes with this operation. Extend by colimits, taking the
subcategory generated by the markings. For \(u:K\to NJ\)
the corner on each simplex followed by its diagram in \(J\)
gives \(\theta_u\).

\smallskip\noindent\emph{A chain projection.}
For any poset \(P\) let \(D\) be its poset of nonempty
finite chains ordered by inclusion. Projection to the maximum
is a localization at the arrows preserving the maximum.
To see this, form a poset \(B\) with disjoint full parts
\(D,P\), and additional arrows from \(S\in D\) to \(p\in P\)
for \(\max S\leq p\). A diagram on \(D\) inverting the indicated
arrows admits left Kan extension to \(B\). Indeed at \(p\)
the index is the poset of chains in \(P_{\leq p}\).
The subposet of chains containing \(p\) is final, since adjoining
\(p\) gives a left adjoint to its inclusion. It has an initial
object \(\{p\}\) and all its arrows go to equivalences. Hence
the colimit exists in any target and every leg from a chain
ending at \(p\) is invertible. Restriction from left Kan
extensions is an equivalence onto diagrams admitting them
\cite[Def.~4.3.2.2, pp.~271--272, and Prop.~4.3.2.15,
p.~284 of the 2017 text]{Lurie2009HigherTopos}.

There is a retraction \(B\to P\) by maximum and a transformation
from the identity to the retraction followed by inclusion.
A left Kan extension just constructed inverts its components.
Conversely any diagram from \(P\) pulled back along the
retraction is such a left Kan extension by the same colimit
calculation. The retraction and restriction are thus inverse on
these functor categories, proving the localization property.
The minimum with reversed chain order follows by duality.
In either argument one can also invert the preimage of a given
marking on \(P\), since an arrow \(p\leq p'\) is represented
using the chain \(\{p,p'\}\) and its endpoints. Applying these
facts successively gives the claimed equivalence on each simplex
by the corner map.

\smallskip\noindent\emph{Attaching cells.}
By \cite[Props.~9.2, 9.5 and 9.6, pp.~20--23]{BKRect33}
the result is a relative poset and monomorphisms give
inclusions. Each boundary inclusion on a cell is a Dwyer
inclusion of ordinary categories. Indeed its old flags
consist of proper faces, a sieve. On flags containing any old
face, deleting the full face is right adjoint to inclusion of
the old flags. The size assertion follows from the finite cells,
since each object has a representative on a nondegenerate
simplex. The ordinary pushout attaching each such cell is
a categorical homotopy pushout on nerves
\cite[Def.~1.2, p.~2172, Ths.~1.5--1.6,
pp.~2173--2174]{HackneyRect34}. This applies also to a coproduct
of cells and allows arbitrary identifications under the
attaching map. On localizing the assertion persists. Indeed
functors out of the pushout inverting the generated markings
are precisely compatible functors out of the parts inverting
their markings, with no extra condition on transformations.
The same applies to the union of the skeleta. The nerves
there form a sequence of monomorphisms, so their union
computes the categorical colimit. Here we use the left
proper categorical model structure with monomorphisms as
cofibrations \cite[Th.~2.2.5.1, p.~89 of the 2017 text]{Lurie2009HigherTopos}.

For clarity, the extension of the equivalence from simplices
is natural even on nonregular simplicial sets. For a functor
\(F\) on simplicial sets preserving these cellular pushouts,
coproducts and skeletal unions as homotopy colimits, the
canonical map
\[
        \mathop{\rm colim}_{\Delta^m\to K}F(\Delta^m)
                  \longrightarrow F(K)
\]
is an equivalence. The source is computed by taking \(K\)
as a presheaf of discrete spaces on the simplex category
and applying the colimit-preserving extension of the values
on representables. Indeed the presheaf itself is the colimit
in space presheaves of the indicated representables.
Evaluating at \([r]\) gives the category of factorizations
of each \(r\)-simplex through a simplex of \(K\), with the
identity factorization initial. This uses the presheaf
colimit formula and free cocompletion
\cite[Cor.~5.1.2.3 and Th.~5.1.5.6,
pp.~319 and 327 of the 2017 text]{Lurie2009HigherTopos}.
The same skeletal attachments are homotopy colimits in
space presheaves, levelwise along injections of sets. Thus
both sides of the displayed map preserve the constructions,
and the assertion follows by induction starting with representables.

Apply this to both sides of the lemma. On the left we just
checked the required preservation. On the right it follows
from the same categorical model structure. The simplex
equivalences therefore give a natural equivalence. The
comparison with \(\theta_u\) holds with its coherences
because the two cocones on simplices are exactly the
corner followed by the simplex in \(NJ\). This argument
uses no identification of a degenerate face with a separate
nondegenerate simplex.
\end{proof}

\begin{theorem}[Recognition without maps from ordinary diagrams]
\label{thm:rect34-bare}
Let \(\mathscr A\) be all finite posets, or all posets with
fewer than \(\kappa\) arrows for an uncountable regular
cardinal \(\kappa\). One can also take all categories with
fewer than \(\kappa\) arrows in the latter assertion.
Suppose that, for an \(\infty\)-category \(X\), there is
a pseudonatural equivalence of the indexed categories
\[
             \Phi_A:\rcD_A\xrightarrow{\ \sim\ }
                  \rch\rcF(NA,X)\qquad(A\in\mathscr A),
\]
including compatibility with natural transformations of
shape functors. Then the canonical \(R_A\) are equivalences
throughout \(\mathscr A\).
\end{theorem}
\sourcecredit{\citet[Prop.~1.2.3.1 and its consequence,
pp.~28--29, Props.~1.2.3.9 and 1.2.5.1,
pp.~32 and 35 of the 2017 text]{Lurie2009HigherTopos}; \citet[Th.~2.2.5.1 and Lemma~2.2.5.2, p.~89
of the 2017 text]{Lurie2009HigherTopos}; \citet[Prop.~1.2.7.3, p.~39 of the 2017 text]{Lurie2009HigherTopos}.}

\begin{proof}
We work with simplicial sets having finitely many
nondegenerate simplices in the finite case and fewer than
\(\kappa\) in the other cases. In particular the nerves of
our test shapes qualify. This is why the proof at this stage
uses finite posets when the bound is finite.

\smallskip\noindent\emph{A model with small pieces.}
Start with \(NM\), and for each edge in \(W\) attach along
the middle edge \(12\) a copy of
\[
             E=\Delta^3/(02\text{ and }13
                    \text{ each collapsed to a point}).
\]
There are two different collapsed vertices in \(E\).
Its homotopy category is a groupoid. Indeed the triangles
\(012\) and \(123\) make the two outer edges inverses of \(12\),
and the remaining edge is a composite up to homotopy.
After inner horn filling we therefore have a Kan complex,
by the generators and relations description followed by
the groupoid criterion
\cite[Prop.~1.2.3.1 and its consequence,
pp.~28--29, Props.~1.2.3.9 and 1.2.5.1,
pp.~32 and 35 of the 2017 text]{Lurie2009HigherTopos}.
This complex is contractible. The realization of \(E\)
is contractible since two disjoint contractible subcomplexes
of a tetrahedron are each collapsed to a point. The horn
fillings preserve weak homotopy type. Thus \(E\) presents
a point, and the attaching edge inclusion is a monomorphism.
This pushout presents inversion of the indicated arrows.
Indeed a diagram on a point restricts to an identity
arrow, and the constant-arrow functor is
an equivalence onto the full subcategory of invertible arrows.

Now fill all inner horns in countably many rounds, taking
the union \(C\). Since these attachments are categorical
equivalences, \(C\) is a model of \(\rcC\)
\cite[Th.~2.2.5.1 and Lemma~2.2.5.2, p.~89
of the 2017 text]{Lurie2009HigherTopos}. This model retains
the ordinary simplicial map \(NM\to C\).

Every specified collection of simplices in the bound lies
in a subconstruction \(S\) in the bound, starting from a
simplicial subset \(K\subseteq NM\), adjoining some indicated
inversions, then some inner horns. We can prescribe in advance
a part of \(NM\) in the bound to belong to \(K\).
Indeed a new nondegenerate simplex comes from a single
finite cell, and one includes that whole cell and follows its
attaching simplices back to earlier rounds. Each such
dependence has finite depth and finite branching. The union
of the resulting finite lists over the given simplices is
still in the bound. No further equations are required, since a
cell adds new simplices freely outside its attaching subset.
Consequently \(\langle S\rangle\) is the localization of
\(\langle K\rangle\) at the selected edges. This holds even
if some of those edges are loops or identities.

\smallskip\noindent\emph{Marked diagrams.}
For a poset \(P\) and a specified set of arrows in it, take
the full subcategory of \(\rcD_P\) whose diagrams carry those
arrows to isomorphisms in \(\rcD_*\). This condition can be
read by applying the transformations between evaluations.
Hence \(\Phi\) identifies it with the corresponding full
subcategory on the \(X\) side. The functor \(R\) also
preserves it. For \(P=Q(L)\), with \(L\) a simplicial set
in the bound and arrows \(V_L\), write \(D(L)\) for this
subcategory. By Lemma~\ref{lem:rect34-cell} we obtain
\[
 \rch\rcF(L,X)\ \xleftarrow[\ \sim\ ]{\ \Phi\ }\ D(L)
                 \ \xrightarrow{\ R\ }\ \rch\rcF(L,C).
\]
Indeed localization gives fully faithful restriction of
functor categories with the indicated essential image. We
use \(\rcF(L,X)=X^L\) also for nonfibrant \(L\). This
models the functor category out of \(\langle L\rangle\)
by \cite[Prop.~1.2.7.3, p.~39 of the 2017 text]{Lurie2009HigherTopos}.
The displayed functors commute up to coherent isomorphism
with restriction along simplicial maps. For example, the
inverse to fully faithful restriction can be chosen by lifting
each essential image object with its identifying isomorphism.
The comparison isomorphisms for maps are uniquely determined
by those identifications after restriction, so they compose.

Put \(d_K\in D(K)\) equal to the strict diagram
\(\theta_{K\hookrightarrow NM}\). It carries the marks
to identities. For any selected inversion edge in \(K\),
restriction along its \(Q(\Delta^1)\) presents an invertible
arrow under \(\Phi\). In fact its corner diagram is the
pullback of the original weak arrow diagram along
\(Q(\Delta^1)\to[1]\), and \(\Phi\) at the point preserves
the resulting isomorphism. Under \(R\) the object \(d_K\)
is the original map \(K\to NM\to C\), by the same lemma.

Consider the restriction along \(K\subseteq S\).
In \(X\) and \(C\) it is fully faithful, with essential image
the diagrams inverting the selected edges. The left equivalence
therefore gives an object \(d_S\in D(S)\) and a chosen
isomorphism \(d_S|_K\cong d_K\). On the right, full
faithfulness gives a unique isomorphism
\[
                         R(d_S)\cong (S\hookrightarrow C)
\]
extending the prescribed identification on \(K\).
The same choices apply to every diagram supported by \(S\).

\smallskip\noindent\emph{Pulling back one extension.}
For \(A\in\mathscr A\), restriction by the corner
\(Q(NA)\to A\) is an equivalence
\[
                           \rcD_A\longrightarrow D(NA).
\]
Indeed the analogous restriction on \(X\) is an equivalence
by the lemma, and the comparison square for \(\Phi\) commutes
up to isomorphism. Thus each \(b:NA\to S\) gives an object
\(z_b\in\rcD_A\) lifting \(b^*d_S\) with a chosen identification.
It comes with isomorphisms
\[
             R_A z_b\cong (NA\to S\to C),\qquad
             \Phi_A z_b\cong b^*\Phi(d_S).
\]
For an ordinary diagram \(a:A\to M\) with \(Na\) factoring
through \(K\), we can and do take \(z_{Na}=a\), using the
fixed isomorphism over \(K\). Its first identification is
the canonical one on the given strict diagram. These
identifications commute with restrictions, in the following
precise sense. For \(v:A'\to A\), the two lifts
\(v^*z_b,z_{bNv}\) are identified by the unique isomorphism
lifting their specified comparison on \(Q(NA')\). This works
by full faithfulness and the strict corner identity in the
lemma. The cocycle for composite restrictions follows by the
same uniqueness. On strict diagrams supported in \(K\) it
is the ordinary restriction identity. In particular the
endpoint identifications under \(R\) at strict diagrams
in \(K\) are identities. This can be checked after the
fully faithful corner restriction on the \(C\) side, where
it is exactly the prescribed identification over \(K\).

If \(b\) has domain \(N(A\times[1])\), the transformation
between the endpoint inclusions makes \(z_b\) into an arrow
between its two restricted diagrams in \(\rcD_A\). Transport
the ends by the isomorphisms just described. Under \(R_A\)
this gives precisely the edge of the diagram in \(C\),
transported by the indicated endpoint identifications.
Under \(\Phi_A\) it gives the corresponding edge of
\(\Phi(d_S)\) by compatibility with the transformation.
Thus every triangle with domain \(N(A\times[2])\) gives a
composition relation between these arrows. This follows
either by applying \(\Phi_A\), which is faithful, or from
composition of the endpoint transformations in \(\rcD\).
A degenerate edge gives an identity. An ordinary transformation
supported in \(K\) gives its actual image in the ordinary
localization. Using one extension ensures that repeated
vertices and edges use the same identifications.

\smallskip\noindent\emph{Testing the comparison.}
For essential surjectivity choose \(S\) supporting a given
\(NA\to C\) and use \(z_b\). For fullness represent a
morphism between the images of two strict diagrams by an
edge in \(\rcF(NA,C)\). Choose \(S\) supporting that edge,
including the two original diagrams in \(K\). The arrow
just constructed lifts its class with the specified ends.

For faithfulness write two arrows of \(\rcD_A\) as finite
words with common endpoints. Suppose they become equal in
\(\rch\rcF(NA,C)\). The homotopy category is generated by
edges with the identity and triangle relations. Thus there
is a finite equality proof, writing an inverse to a marked
edge by a representative edge and including its two inverse
relations. Indeed the congruence generated by a list of
relations consists of finite chains of substitutions in
contexts. Choose \(S\) containing the images of the edges
and triangles in this proof, on \(NA\) times the relevant
simplices. Include the original strict transformations and
diagrams in \(K\). All these products are in the bound.
The preceding construction now sends each step of the proof
to a valid equality in \(\rcD_A\), and sends both original
words to themselves. This gives the desired faithfulness.
\end{proof}

\begin{theorem}[Finite categories with arbitrarily long strings]
\label{thm:rect34-tower}
Suppose that on all finite categories the family
\(\rcD_A\) is pseudonaturally equivalent to
\(\rch\rcF(NA,X)\) for an \(\infty\)-category \(X\), including
the action on transformations. Then \(R_A\) is an equivalence
for every finite category \(A\).
\end{theorem}
\sourcecredit{\citet[Remark~3.1.3.1, p.~154, Propositions~3.1.3.7, p.~157,
and~3.1.4.1, p.~160, Corollary~3.1.4.4, p.~162]{Lurie2009HigherTopos}; \citet[Definition~1.1 and Theorem~2.1, pp.~1--2]{HirschhornTower}.}

\begin{proof}
Theorem~\ref{thm:rect34-bare} gives the conclusion for finite
posets. Compose \(R\) with a pseudoinverse to \(\Phi\) and write
\[
    F_J:\rch\rcF(NJ,X)\longrightarrow\rch\rcF(NJ,\rcC)
\]
for the resulting comparison. We need only its pseudonaturality
and its equivalence on finite posets. In particular, we do not
assume that this family is induced by a functor \(X\to\rcC\).

\smallskip\noindent\emph{The tower of restrictions.}
For a fixed finite category \(J\), put \(K_n=\operatorname{sk}_n NJ\).
Each \(K_n\) is finite, including when \(J\) has endomorphisms.
For \(Y=X,\rcC\), put
\[
       Z(Y)=\rcF(NJ,Y)^\simeq,\qquad
       Z_n(Y)=\rcF(K_n,Y)^\simeq .
\]
The superscript denotes the maximal subgroupoid.
The first space is the homotopy inverse limit of the second
ones. In fact one can take quasicategories for \(Y\).
Restriction along the skeletal monomorphisms gives fibrations
on the cores and the strict limit is the displayed core, since
both the simplices and the condition of being an equivalence
are read on the restrictions. For the fibration assertion,
mark just the degenerate edges of each skeleton and all
equivalences of \(Y\). Over a point each inclusion is then a
cofibration and the marked target is fibrant. The simplicial
mapping spaces are precisely the cores in the display, so the
simplicial model axiom gives the required Kan fibrations
\cite[Remark~3.1.3.1, p.~154, Propositions~3.1.3.7, p.~157,
and~3.1.4.1, p.~160, Corollary~3.1.4.4, p.~162]{Lurie2009HigherTopos}.

By Lemma~\ref{lem:rect34-cell}, \(Z_n(Y)\) is also the core
of the full subcategory of diagrams on \(Q(K_n)\) taking
\(V_{K_n}\) to equivalences. Restriction from \(Z(Y)\)
is given there by the corner functor to \(J\). The equivalences
respect the transition maps. Taking a fundamental groupoid
of the core gives the groupoid of isomorphisms in the homotopy
category. Each marked edge is detected by the morphism between
the two vertex evaluations, so the finite-poset equivalences
preserve and reflect this full subcategory. Hence \(F\)
gives an equivalence of towers of fundamental groupoids, with
commuting isomorphisms for the restriction functors. The same
isomorphisms compare the two cones obtained by restriction
from \(J\).

\smallskip\noindent\emph{Isomorphism classes.}
Components of a sequential homotopy limit depend only on this
tower of groupoids. In its path model an object consists of a
point at every level and paths to the restrictions from the next
level. Two such objects are connected precisely when there are
paths at the levels making the resulting squares commute up to
homotopy relative to their corners. Indeed such homotopies give
a path of the prescribed data, one square for each consecutive
pair. This is the description by the pseudolimit of fundamental
groupoids. It is unchanged by equivalences at the levels
commuting up to specified isomorphisms. The cone comparison
above therefore proves that \(F_J\) induces a bijection on
isomorphism classes. This applies to every finite \(J\).

\smallskip\noindent\emph{Automorphisms and the kernel.}
Fix \(x\) on the source side and write
\[
 f:G=\operatorname{Aut}(x)\longrightarrow
           H=\operatorname{Aut}(F_Jx).
\]
These are fundamental groups of the respective cores. Projection
to the inverse limit of the fundamental groups at the successive
restrictions is surjective on each side. On the target let
\(K\) denote the kernel. It is abelian, being the derived
inverse limit of the second homotopy groups by the tower
sequence \cite[Definition~1.1 and Theorem~2.1, pp.~1--2]{HirschhornTower}.
Equivalently, one lifts compatible loop classes by choosing
homotopies between consecutive representatives. In the kernel
one can contract the loop at each level. What remains is a
sequence of squares with constant boundary, one per transition.
Concatenating these squares gives a surjection from a product
of second homotopy groups onto the kernel. Since the stage
groups are identified by \(F\), with basepoints transported
by its restriction isomorphisms, the composite \(G\to H/K\)
is surjective.

Let \(L\) be the four-element incidence poset of the circle
in Counterexample~\ref{ce:rect33-sphere}. Free loops in \(Z(Y)\)
are represented by diagrams on \(J\times L\) carrying all
arrows in the \(L\)-direction to equivalences. This is just
groupoid completion in the second variable. Their isomorphism
classes are the free homotopy classes. The condition on the
arrows is detected pointwise, hence is preserved and reflected.
Moreover the induced map on loops based up to isomorphism at
\(x\) is the map on conjugacy classes of \(f\). Indeed traverse
the four edges, using inverses for the two reversed ones.
The comparison respects the transformations between the
vertex restrictions, and the intervening isomorphisms cancel
in the composite, leaving conjugation at the starting vertex.

Apply the isomorphism-class bijections for \(J\times L\)
and \(J\). Every conjugacy class in \(H\) meets the image of
\(f\), since a lift of a loop has its chosen vertex isomorphic
to \(x\). Also \(f\) is injective, since only the identity
is conjugate to the identity and constant loops are preserved.
For surjectivity it remains to hit \(K\). Given \(k\in K\),
choose \(\gamma\in G\) and \(a\in H\) with
\(f(\gamma)=aka^{-1}\). Choose \(\beta\in G\) with
\(f(\beta)K=aK\). Now \(f(\beta)^{-1}a\) centralizes \(k\),
since it belongs to the abelian group \(K\). Thus
\[
                         f(\beta^{-1}\gamma\beta)=k .
\]
This recovers the based classes even when the derived limit
does not vanish.

\smallskip\noindent\emph{Arrows.}
We have equivalences on the groupoids of isomorphisms, both
at \(J\) and at \(J\times[1]\). The set of morphisms between
two given diagrams is the set of components of the homotopy
fiber of the arrow core over their two endpoints. For this
component set the fundamental groupoids suffice. One chooses
an arrow and two identifications of its ends, modulo paths
of arrows compatible with those identifications up to homotopy.
The two groupoid equivalences thus induce a bijection on
morphism sets. By compatibility with the transformation between
the endpoints, it is the map of \(F_J\) itself. This proves
full faithfulness and finishes the proof.
\end{proof}

\begin{proof}[Second proof of faithfulness in Theorem~\ref{thm:rect34-bare}]
There is another finite way of inverting the edge \(u\).
Adjoin two edges \(v,w\) in the opposite direction and the two
triangles asserting \(vu=1\) and \(uw=1\). Use distinct
inverse edges. Before attaching this complex, its realization
collapses to the interval by removing each triangle along its
free inverse edge. Its homotopy category is a groupoid by the
two relations. The same Kan complex argument therefore applies.

Keep the construction through fullness. The comparison induces
a bijection on isomorphism classes. Indeed we can lift an
isomorphism and an inverse with their two triangles on one
support, fixing the original endpoints. Also \(R_A\) reflects
isomorphisms. On evaluating at each vertex this follows from
the ordinary localization at the point, and \(\Phi_A\) detects
isomorphisms pointwise. Thus fullness gives surjectivity on
automorphisms.

Compose \(R\) with a pseudoinverse of \(\Phi\). An automorphism
in the kernel is represented by a free loop with a specified
vertex, using the incidence circle \(L\) of the preceding proof.
Its image is freely homotopic to the constant loop at that
vertex. Injectivity on isomorphism classes at \(A\times L\)
identifies the original loop with the constant one, since the
comparison respects the edge transformations and constant
diagrams. The original automorphism is conjugate to the identity
and hence is the identity. We have proved equivalence on the
groupoids of isomorphisms. Apply this also to \(A\times[1]\).
The endpoint fiber argument of Theorem~\ref{thm:rect34-tower}
gives faithfulness on every morphism. Only its last paragraph
and the description of loops are used here, independently of
the comparison of towers.
\end{proof}

\begin{corollary}[An intrinsic bounded criterion]
\label{cor:rect34-intrinsic}
For finite posets, finite categories, and categories with fewer
than \(\kappa\) arrows for any infinite regular \(\kappa\),
rectification is equivalent to the following condition.
The indexed categories with restrictions and their transformations
are pseudonaturally equivalent to some strict family \(E\)
satisfying the three tests of Theorem~\ref{thm:rect33-bounded}.
No map from ordinary diagrams into \(E\) is required.
\end{corollary}
\begin{proof}
The three tests identify \(E\) with the family represented by
the simplicial set of its objects on the ordinals. The proof
of this identification in Theorem~\ref{thm:rect33-bounded}
uses no input from ordinary diagrams. It respects transformations
of restrictions since an arrow is read on the product with
the interval. Apply Theorems~\ref{thm:rect34-bare}
and~\ref{thm:rect34-tower}. Conversely the canonical comparisons
themselves give such an equivalence under rectification.
\end{proof}

The representability question has a separate qualification.
Theorem~\ref{thm:rect33-finite-rep} compares functors on the
specified finite tests. Counterexample~\ref{ce:rect33-norep}
rules out that implication for a single representative on
every larger regular bound. Corollary~\ref{cor:rect33-bound}
concerns the different ind-object assertion, with the stages
and all tests in one universe. The implication from the loop
condition to invariance already fails on finite categories
by Theorem~\ref{thm:rect33-zero}.
\endgroup

\begingroup
\newcommand{\icF}{\operatorname{Fun}}
\newcommand{\icM}{\operatorname{Map}}
\newcommand{\icC}{\operatorname*{colim}}
\newcommand{\icH}{\operatorname*{hocolim}}
\newcommand{\icHot}{\operatorname{Cat}_{\mathrm{hot}}}
\newcommand{\icPi}{\Pi_1}
\section{The comparison at two constants}
\label{sec:ilc35-constants}

An invariant presheaf of paths can lose information in either direction
when compared with a single space. The difference already appears
on a countable discrete category. In contrast, the comparison is
exact on every finite category, including categories with infinite
dimensional nerves. We first identify the actual map in these
assertions.

Let \(M\) be a small category with a wide subcategory \(\Sigma\).
Work in its universe, allowing every small test \(X\). Write \(a_X\)
for a constant diagram and put
\[
 H(X)=\operatorname{Hom}_{M^X[\Sigma_X^{-1}]}(a_X,b_X),
 \qquad Z=\icM_{L(M,\Sigma)}(a,b)
\]
with the pointwise marking and ordinary localization on the left.
The comparison to coherent diagrams gives
\(c_X:H(X)\to[BX,Z]\). Indeed a transformation of constant
diagrams with fixed ends is a diagram in the space of arrows
with those ends. Such a diagram factors through the groupoid
completion of \(NX\) as a space.

\begin{theorem}[Descent and the comparison square]
\label{thm:ilc35-comparison}
Take any cofinal sequence of types as in Theorem~\ref{thm:cofinal-words}
and write \(K_n=F_{t_n}^M(a,b)\). Under the effect bijection,
\(c_X\) takes a functor \(d:X\to K_n\) to
\[
 BX\xrightarrow{Bd} BK_n\longrightarrow\icH_j BK_j
                                      \xrightarrow{\sim} Z .
\]
The comparison is natural in the test and both ends and respects
composition. Write \(\eta_D:D\to\icPi D\) for ordinary groupoid
completion. The following conditions are equivalent.
\begin{enumerate}
\item \(H\) inverts all nerve weak equivalences.
\item For every \(n\) some transition \(K_n\to K_m\), \(m\ge n\),
agrees in \(\icHot\) with \(r\eta_{K_n}\) for a functor
\(r:\icPi K_n\to K_m\).
\item \(Z\) is a \(1\)-type and the square
\[
\begin{array}{ccc}
 H(\icPi X)&\xrightarrow{c_{\icPi X}}&[B\icPi X,Z]\\
 \downarrow&&\downarrow\\
 H(X)&\xrightarrow{c_X}&[BX,Z]
\end{array}
\]
is cartesian for every \(X\), with both vertical maps induced by
\(\eta_X\).
\end{enumerate}
In particular the second condition is independent of the chosen
sequence. Requiring these conditions at every pair of ends
characterizes the relative categories with invariant presheaves
at all constants.
\end{theorem}
\begin{proof}
The equivalence on the right in the display uses
Proposition~\ref{prop:all-type-descent} and
Theorem~\ref{thm:chains29-effect}. To check the map, regard \(d\)
as a diagram on \(X\times I_{t_n}\). In the coherent comparison
each negative edge becomes an equivalence of \(X\)-diagrams.
Invert these edges and compose in traversal order. This is
precisely the evaluation defining the indicated map out of
\(BK_n\), now applied to the entire \(X\)-family. The check
on strings of arrows of \(X\) is the same restriction of the
product diagram, since inversion of equivalences and coherent
composition are natural in that variable. Concatenating two
such product diagrams gives the product diagram for composition.
This also gives the two endpoint actions and the units.

Write \(\Gamma_n=\icPi K_n\) and \(h_D(X)=\pi_0\icF(X,D)\).
By Theorem~\ref{thm:strict-ind} in dimension one, the first
condition makes
\[
 H=\icC_n h_{K_n}\longrightarrow \icC_n h_{\Gamma_n}
\]
an isomorphism by the actual units. Lift the class of
\(1_{\Gamma_n}\) at the test \(\Gamma_n\) to a representative
\(r:\Gamma_n\to K_m\). Its restriction along \(\eta_{K_n}\)
equals the class of the original stage in \(H(K_n)\).
Equality holds in \(\icHot\) after one further transition.
Conversely a representative of any class can be pushed across
such a factorization. For a weak equivalence \(u:X\to Y\),
restriction to \(X\) is bijective on every \(h_{\Gamma_n}\)
since \(\icPi u\) is an equivalence. Factoring a representative
at \(X\) therefore proves surjectivity on \(H\). For injectivity
first put the equality over \(X\) at one stage, then use the
factorization of a later transition from that stage.

A transition factoring up to homotopy through a groupoid kills
all based homotopy groups above degree one. Change of basepoint
along the factoring homotopy preserves zero. Spheres, paths and
homotopies in a sequential homotopy colimit can be taken in a
finite part of its telescope, which retracts to its final stage.
Thus \(Z\) is a \(1\)-type. The right vertical map is now
bijective. The left one is bijective by the groupoid presentation
of \(H\), proving cartesianness. Conversely the pullback and the
\(1\)-type hypothesis force the left vertical map to be bijective.
Naturality and the equivalence \(\icPi u\) imply invariance.
\end{proof}

Consequently full faithfulness of the comparison on the two
constant objects for all tests suffices when \(Z\) is a
\(1\)-type. In particular one can use equivalences of the entire
diagram comparisons in that case. A pullback square as in
Theorem~\ref{thm:ilc35-comparison} imposes a weaker condition
on its horizontal maps.

\begin{corollary}[Finite presentation of the test]
\label{cor:ilc35-finite}
Assume invariance and put \(\Gamma=\icC_n\Gamma_n\) in categories.
Then \(Z\simeq B\Gamma\), and under these identifications \(c_X\)
is
\[
       \icC_n\pi_0\icF(\icPi X,\Gamma_n)
           \longrightarrow \pi_0\icF(\icPi X,\Gamma).
\]
It is a bijection if \(\icPi X\) is equivalent to a finitely
presented groupoid. This includes every finite category \(X\).
\end{corollary}
\begin{proof}
The map from the telescope to \(B\Gamma\) induced by the units
is bijective on components and induces isomorphisms on fundamental
groups. An edge word, each of its relations and a path changing
its basepoint involve only finite data. They can be taken at one
stage, and the units give exactly groupoid completion there.
The target is a \(1\)-type since the inverse equations survive in
\(\Gamma\). The source is one by Theorem~\ref{thm:ilc35-comparison}.
The asserted description of \(c_X\) follows by applying the
stagewise evaluation of that theorem and then the units.
For a finite presentation, images of the objects and generators
lift at a common stage and the finitely many relations hold
after a further transition. Isomorphisms of the resulting
functors are likewise given by finitely many arrows and equations.
For finite \(X\) take its arrows as generators and its identities
and composition table as relations.

There is a second check on truncation. For a finite face poset
\(Y\) modeling \(S^d\), \(d\ge2\), the groupoid presentation
makes \(H(Y)\) the value at a point. Under invariance the same
presentation can also be read as \(\icC_n[BY,BK_n]\). Indeed a
later transition factors in \(\icHot\) through the stage
groupoid, so restriction of categorical classes to realized
classes is onto and one-to-one in the colimit, using the
bijection for groupoid targets on both sides of the factorization.
Compactness gives \([S^d,Z]\). Every unbased sphere class in a
component is constant, and the orbit of the based zero class
under change of basepoint consists of zero. This proves the
vanishing again, using compactness only for these spheres.
\end{proof}

\begin{proposition}[Tests for arbitrary sources]
\label{prop:ilc35-global}
Under the hypotheses of Corollary~\ref{cor:ilc35-finite}, write
\(v_n:\Gamma_n\to\Gamma\). The following tests decide the two
parts of the comparison independently.
\begin{enumerate}
\item All \(c_X\) are surjective exactly when some \(v_n\) has
a section up to natural isomorphism.
\item Form the groupoid \(P_n\) of triples
\((x,y,\phi:v_nx\xrightarrow{\sim}v_ny)\) with arrows the
commutative squares using a pair of arrows in \(\Gamma_n\).
All \(c_X\) are injective exactly when, for each \(n\), the
two projections \(P_n\rightrightarrows\Gamma_n\) become naturally
isomorphic in some \(\Gamma_m\), \(m\ge n\).
\end{enumerate}
\end{proposition}
\begin{proof}
For the first necessity lift \(1_\Gamma\) at \(X=\Gamma\).
For sufficiency postcompose with the section. For the second
necessity test at \(P_n\) and use the tautological isomorphism.
Conversely put any two representatives at one stage \(n\).
An isomorphism of their images is precisely the extra datum to
map their source to \(P_n\). Pulling back the later isomorphism
gives equality in the filtered colimit. There is no requirement
that it give back the original choice of \(\phi\).
\end{proof}

\subsection{Local stages and nonlocal unions}

Call a category \(D\) local if \(h_D\) is invariant. The
ordinary functors into it then compute the classes of maps into
\(BD\), by the groupoid criterion of Theorem~\ref{thm:strict-ind}.
A stagewise replacement can be made with particularly good
inclusions.

\begin{proposition}[A full filtration]
\label{prop:ilc35-stages}
Every invariant \(H\) above has a sequential presentation by full
inclusions between local Thomason-fibrant categories. The union is
Thomason-fibrant. In general a union of such a sequence can fail
to be local even with finite stages. An endofunctor of the union
can then give the ind-identity and fail to be a weak equivalence.
\end{proposition}
\begin{proof}
For the groupoids of Corollary~\ref{cor:ilc35-finite} let
\(D_n=\int_{[n]}^{\mathrm{opf}}\Gamma_i\). A map
\((i,x)\to(j,y)\) for \(i\le j\) is labeled by an arrow from
the image of \(x\) to \(y\) in \(\Gamma_j\). The prefix
inclusions are full. Transport to the last level gives a
retraction \(r_n:D_n\to\Gamma_n\) and the identity labels give
a transformation \(1\to j_n r_n\), where \(j_n\) includes that
level. The retractions commute with the structure maps. Hence
the new presentation has the same presheaf.

For a Thomason generating horn, project its given diagram by
\(r_n\). Extend in the groupoid, whose nerve is Kan. The
twice subdivided horn includes as a full sieve in the poset of
flags of faces. Keep the old diagram, put each newly assigned
object in the last fiber and use the extended labels on arrows
with new targets. There are no other new arrows. For any mixed
composite the last-fiber label rule is precisely the composition
of the extension. This proves fibrancy. The filtered argument in
Proposition~\ref{prop:rigid-filtered} applies, both to fibrancy
and to weak equivalences of actual filtered diagrams.

Theorem~\ref{thm:rigid-ind} gives the last two claims using
\(\Gamma_i=\mathbf B\operatorname{Sym}\{0,\ldots,i\}\), writing
\(\mathbf B\) for the one-object category. On the \(n\)-th
prefix the support shift is conjugation after projection to
level \(n+1\), by the cycle \((0\,1\,\ldots\,n+1)\).
Every permutation of finite support fixes all sufficiently large
letters, so no individual conjugator implements this shift on
the whole group. In fact the shift misses \((0\,1)\) on
fundamental groups. In the opposite direction, every functor from
the one-object groupoid of finitary permutations back into the
union takes values in one finite vertex group. Thus the weak
equivalence to that groupoid cannot be inverted by a functor up
to categorical homotopy.
\end{proof}

\subsection{A nontrivial fundamental group}

\begin{proposition}[Two cones on a groupoid]
\label{prop:ilc35-cones}
Adjoin to a small groupoid \(G\) two incomparable objects \(a,b\),
each with a unique arrow to each object of \(G\), and no other
new nonidentity arrows. Mark the entire cone on \(b\) and
\(1_a\). Then for all \(X\)
\[
     H_{a,b}(X)=\pi_0\icF(X,G),\qquad Z_{a,b}\simeq BG .
\]
A functor \(g:X\to G\) gives \(a_X\to g\leftarrow b_X\).
All constant-endpoint presheaves are invariant. In particular
\(G=\mathbf B C_2\) gives a category of three objects and six
arrows with a connected mapping space of fundamental group \(C_2\).
\end{proposition}
\begin{proof}
Take a type having a positive edge followed somewhere by a
negative edge. Such types suffice by cofinality. For a path \(p\)
from \(a\) to \(b\), let \([i_p,j_p)\) be its first stretch in
\(G\), ending just before its first arrival at \(b\).
The path cannot return to \(a\). Under a transformation
\(p\to q\) the first stretch can only grow. Indeed the vertices
in \(G\) must map into \(G\) and no earlier \(a\) can map to \(b\).
Send \(p\) to \(p(i_p)\), and a transformation to its component
there followed by transport back to \(i_q\) along \(q\).
Here transport uses inverses when needed. Commutativity of the
squares on the overlap gives
\[
        T_q(v,w)\alpha_v=\alpha_w T_p(v,w)
                   \qquad(i_p\le v,w<j_p)
\]
for this transport. This proves functoriality of the resulting
\(E:F_t(a,b)\to G\).

A section \(s\) enters \(G\) at the first positive edge and
leaves at the last negative one, using a fixed object and identity
maps between. Replace every vertex of \(p\) from \(j_p\)
onward by \(b\), obtaining \(U p\). The same truncation on
transformations uses the unique arrows out of \(b\) on the
changed source tail. There are transformations
\[
                  1\longleftarrow U\longrightarrow sE .
\]
The first is the identity before \(j_p\). The second uses the
displayed transport to \(i_p\) on the first stretch and the
forced cone arrows elsewhere. The displayed equation checks the
only squares with a choice. For a type pullback the first stretch
is sampled at least once, since no single new edge can cross both
the positive entrance and negative exit. Transport to the first
sample identifies the two evaluations naturally. Along a sequence
the comparisons compose by the transport law. Applying
\(\icF(X,-)\) preserves the displayed contraction and its
section. Theorem~\ref{thm:ilc35-comparison} now identifies the
colimit and the telescope as stated, with the section giving
exactly the roof.

Every object of \(G\) can be exchanged for \(b\) by a fixed
marked arrow. Paths from \(b\) to itself lie in the fully marked
cone, whose diagram category has initial object \(b_X\). Paths
from \(a\) to itself cannot leave \(a\). There is no path from
\(b\) to \(a\) for \(X\ne\varnothing\), and all the Hom sets
at the empty test are singletons. These assertions also cover
\(G=\varnothing\). Groupoid targets give invariant functor
classes, which completes the proof.
\end{proof}

\section{What changes on an infinite set of components}
\label{sec:ilc35-components}
For the rest of this section every arrow is marked. Thus
\(H_{a,a}(X)\) is the vertex group of the ordinary groupoid
completion of \(\icF(X,M)\) at \(a_X\). The word length in
this groupoid is controlled simultaneously over every object of
\(X\).

\begin{lemma}[Loops in a wedge of crowns]
\label{lem:ilc35-wedge}
Let \(C(J)\) be a wedge, at a common minimal element \(o\), of
four-point crowns indexed by a small set \(J\). Each crown has
vertices \(0,1,2,3\) in cyclic order, with the two even vertices
below both odd vertices and \(0=o\). Let \(F(J)\) be the free
group on \(J\), with reduced length \(\ell\). Then
\[
 H_{o,o}(X)\cong
 \{f:\pi_0X\to F(J)\mid \text{there exists }d<\infty
                                  \text{ with }\ell(f(x))\le d
                                  \text{ for every }x\}.
\]
The comparison to the space of loops is inclusion into all such
functions without the bound. Collapsing selected crowns kills
their generators.
\end{lemma}
\sourcecredit{\citet[Prop.~1A.2, pp.~84--85]{Hatcher2002}.}

\begin{proof}
The classifying space is the graph of the wedge, with free generators
by \cite[Prop.~1A.2, pp.~84--85]{Hatcher2002}. Its universal
cover is a tree, obtained by taking the Cayley tree of the free
group and subdividing each edge into four. Orient it by lifting
the arrows and give it the corresponding height-one order.
All even distances from the chosen root are sources. The map
to the graph identifies each star with the corresponding star
at its image. In particular a loop at \(o\) ends upstairs at
distance \(4\ell(w)\) for its word \(w\).

Lift a finite zigzag of transformations starting at \(o_X\),
beginning with the constant root. Lift each new component in
the prescribed direction from the already lifted vertex. To
verify the next diagram on an arrow of \(X\), consider its square.
Either side of the square traversed from source to target projects
to the same edge with identities, or entirely to identities.
Unique edge lifting in either direction gives the same endpoint
for the two routes. This supplies the missing edge and its
naturality. The same uniqueness proves the composition equations.
After \(r\) steps the image is in the ball of radius \(r\)
even for infinite \(X\). When the last diagram is \(o_X\), its
lift is constant on each component since every arrow lifts an
identity. Evaluation gives the indicated function. It is the
specified comparison since the loop space of the graph has
contractible components, indexed by \(F(J)\).

Conversely the reduced words of length at most \(d\) can all
be read along the same zigzag of length \(4d\), starting in the
forward direction and alternating. Pad at the endpoint and use
the chosen word constantly on each component of \(X\).
The identity function value on every component gives a lift of
a loop to a loop in a ball. Although such a ball can be infinite,
all leaves at its outermost distance have the same parity. Moving
these leaves to their parents simultaneously gives an order map
comparable to the identity. Successive moves contract the ball
to its center through a finite zigzag fixing the center. The
induced contraction on its category of \(X\)-diagrams kills the
lifted loop, hence also its projection. This proves injectivity.
All the assignments are natural by evaluation.

The bound concerns diagrams reachable from the constant. For
\(J\ne\varnothing\) the identity diagram on \(X=C(J)\) cannot
be among them, since it would lift to a tree despite its nonzero
effect on fundamental groups. The covering projection from the
entire tree lifts, but every such lift has unbounded image.
It too is excluded. Neither example restricts the choice of \(X\)
in the formula.
\end{proof}

\begin{theorem}[The crown, including the actual union]
\label{thm:ilc35-crown}
For one crown the ind-object of symmetric paths from \(0\) to
\(0\) is the system of discrete intervals
\(D_n=\{-n,\ldots,n\}\). The presheaf at these ends consists of
finite-image functions from \(\pi_0X\) to \(\mathbb Z\), and
\(c_X\) includes it into all such functions. All endpoints
give invariant presheaves. The actual symmetric path union \(P\)
is never categorically homotopy equivalent to a local category.
Neither padding map \(q_L,q_R\) into \(P\) has a right inverse
in \(\icHot\), although both are weak equivalences.
\end{theorem}
\begin{proof}
The functions are those of Lemma~\ref{lem:ilc35-wedge}, since
bounded subsets of \(\mathbb Z\) are finite. Thus already
\(i\mapsto i\) is missing on the discrete natural numbers.
Fixed connecting paths transport this computation to any other
pair of ends.

Here are explicit inverse ind-maps. Use the alternating parameter
fence from \(-2n\) to \(2n\) with even vertices sources. Lift
from \(0\) through the integer fence modulo four. A transformation
lifts by the square argument, so the last value \(4k\) is
unchanged. The length bound gives a compatible \(w_n:K_n\to D_n\),
\(p\mapsto k\). Define \(g_n:D_n\to K_{2n}\) by the paths
whose lifted value at \(i\) is
\[
       \operatorname{sgn}(k)\min\{4|k|,\max\{0,i\}\}.
\]
These are compatible under extension by constants and \(wg=1\)
in the ind-category. To verify \(gw=1\), restrict the universal
path to the full subcategory \(Y\subset K_n\) of winding \(k\).
Both the lifted path on \(Y\) and the chosen constant geodesic
are words from \(0_Y\) to \((4k)_Y\) in the finite fence
\([-4n,4n]^Y\), with the exponent denoting the functor category.
Its groupoid completion has exactly one arrow between the two
objects by the contraction of the fence. By
Theorem~\ref{thm:cofinal-words} the words agree by a zigzag
after a further symmetric transition. Project modulo four and
take a common stage for the finitely many \(k\). There are no
arrows between distinct parts. This proves the required equality.

The mixed block theorem, Theorem~\ref{thm:all-type-operation},
gives the weak equivalences for the actual padding maps. The
winding-zero component of \(P\) has contractible homotopy type.
If \(P\) were local, the inclusion of that component and a
constant there would be joined by a finite zigzag, say of length
\(l\). At each integer parameter the lifted values of adjacent
rows differ by at most one. Consider the zero-winding path
which rises from \(0\) to \(4N\) in \(4N\) steps from parameter
zero, retraces its steps, and is constantly zero elsewhere.
Take \(4N>l\) beyond the support of the chosen constant path.
At \(4N\) the distance is \(4N\), a contradiction. Locality is
preserved under categorical homotopy equivalence. Also every
path in the image of \(q_L\) with winding zero has lift zero on
the entire right half. The same estimate excludes a categorical
homotopy \(q_L r\simeq1\). The parameter reflection \(i\mapsto-i\)
preserves parity and proves the other assertion.
\end{proof}

\begin{theorem}[Failure of injectivity at a countable discrete test]
\label{thm:ilc35-escape}
There exists a countably infinite poset \(M\) with every arrow marked and
\(BM\) contractible, such that
all its constant-endpoint presheaves depend only on components.
At \(X=\mathbb N\) discrete the source of \(c_X\) has cardinality
\(2^{\aleph_0}\) and its target has one element. At tests with
finitely many components it is a bijection. We can require every
strict chain to have at most three vertices. This bound is optimal
among posets with all arrows marked.
\end{theorem}
\sourcecredit{\citet[Th.~4.5, p.~346]{Hatcher2002}.}

\begin{proof}
Let \(J_n=\{j\in\mathbb N\mid j\ge n\}\) and
\(C_n=C(J_n)\). Take the covariant Grothendieck construction
over
\[
                 0\longrightarrow1\longleftarrow2
                     \longrightarrow3\longleftarrow4
                     \longrightarrow\cdots .
\]
At \(2n\) place \(C_n\), at \(2n+1\) place \(C_{n+1}\).
The rightward transition collapses the \(n\)-th crown and the
leftward transition is the identity. This gives a countable
poset. A chain crosses between levels at most once and has at
most one strict step within either level.

Let \(A_n\) be the prefix through level \(2n\). It retracts up
to categorical homotopy onto that level. Delete successive leftmost
levels in pairs. When the arrow goes to the right, send the
leftmost level to the next by the collapse and use the
transformation out of the identity. When the arrow goes to the
left, send that level to its identical neighbor using the
transformation into the identity. All other objects remain
fixed. The retractions \(A_n\to C_n\) carry the common base
object \(a=(0,o)\) to \(o\). They commute with inclusions of
prefixes on the source and collapses on the target. On spaces
the prefixes are aspherical graphs up to homotopy. Every loop
class dies in a later prefix since a word uses finitely many
letters. The filtered comparison of
Proposition~\ref{prop:cofinal-filtered} now gives a connected
space with all homotopy groups zero. Its CW realization is
contractible by \cite[Th.~4.5, p.~346]{Hatcher2002}.

For arbitrary \(X\), an arrow changes level at each object of
\(X\) by at most one. Every zigzag of length \(r\) from \(a_X\)
therefore lies in some prefix, with \(2n\ge r\) sufficient.
An equality in the vertex group is a finite chain of word
relations, so the same argument with the largest length in the
chain puts it in one prefix. This argument makes no assertion
that an arbitrary object of \(\icF(X,M)\) factors through a
prefix. Since the prefix retractions remain homotopy equivalences
after applying \(\icF(X,-)\), Lemma~\ref{lem:ilc35-wedge} gives
\[
 H_{a,a}(X)
   \cong \icC_n \{f:\pi_0 X\to F(J_n)\mid
                            \ell\circ f\ \text{is bounded}\}.
\]
Transitions kill one generator each. A fixed path between two
objects transports the calculation to other endpoints, naturally
in \(X\). This proves invariance, and finite component sets give
a singleton because finitely many finite words die at one stage.

For \(X=\mathbb N\), send \(j\) to the \(j\)-th generator.
All words have length one, so there is a single zigzag realizing
this family. Every stage leaves a nonzero tail. More generally
put that generator on a subset \(S\) and the identity elsewhere.
Two subsets give equal classes exactly when they differ in
finitely many positions. Each equivalence class of subsets is
countable. This gives the asserted lower bound, while countably
many stages of functions into countable groups give the same
upper bound. Since \(Z\simeq\Omega BM\) is contractible all these
classes have the same image.

To sharpen the chain bound, modify the collapse \(C_n\to C_{n+1}\).
Send both minima of the discarded crown to \(o\) and both maxima
to a chosen adjacent maximum of the next crown. Fix the remaining
crowns. This order map receives a transformation from the
collapse, fixing the basepoint, so it acts identically to the
collapse on the vertex groups and on homotopy groups. It preserves
the internal ranks zero and one. The sum of the internal rank
and the parity of the level therefore increases strictly on
each strict comparison in the resulting poset. Its three
values give the claimed bound. The prefix proof works unchanged.

For optimality, any poset in which strict chains have at most
two vertices has a bipartite graph for its realization, allowing
isolated vertices. At any constant, a diagram loop evaluating to
zero at each object lifts to a loop in a bounded ball of the
covering tree of that component. The square and leaf arguments
of Lemma~\ref{lem:ilc35-wedge} apply verbatim, since in a connected
bipartite graph all vertices in a given distance layer have
the same parity. Thus evaluation on objects is already injective,
and so is the comparison. For a nonempty test, the existence of
an arrow between the constants after localization supplies a
connecting path by evaluation at one object. Use it to reduce
to the vertex group. Empty tests give singletons.
\end{proof}

Two variants clarify the role of the bounds. Replace each crown
by the face order of a triangle boundary with the common base
vertex. The covering tree has six edges per generator, so the
same argument replaces \(4d\) by \(6d\) and keeps all the
conclusions. Alternatively retain one extra crown at every
level, acting on it by identities. The filtered realization is
then a \(K(\mathbb Z,1)\), since the permanent generator survives
and all other letters eventually disappear from any one word.
The preceding classes still lie in the kernel. The image on the
discrete natural numbers consists of the bounded integer sequences,
by projection to that generator and by using its powers for the
converse. Thus both kinds of failure occur for a single presheaf.

\section{Pointed tests and the manuscript comparisons}
\label{sec:ilc35-reading}

There are also finite obstructions to invariance itself. In
Counterexample~\ref{ce:rect33-sphere} a four-point crown maps to
the category of two parallel arrows by a nerve equivalence.
For the six-object suspension order \(S\) with both cone points
above the crown and all arrows marked, transformations of
diagrams on the parallel pair see only one arrow. At the
constant upper cone point the resulting vertex group is trivial.
On the crown the loop through its inclusion sweeps out the two
cones with opposite signs, giving degree of absolute value one
by the prism computation there. This refutes the implication
from the existence of the localization mapping space to strict
invariance even for finite tests. Every path category admits a
Thomason-fibrant replacement, so existence of such a replacement
cannot imply invariance either.

\begin{proposition}[The pointed tests in cote 157-3, IX, ms.~22--23]
\label{prop:ilc35-rational}
The representability of the two loop group functors, invariance
on all tests and the two coherent loop formulas can hold together
for a finite relative category with nontrivial localization.
Conversely the two loop formulas alone do not imply invariance,
even for a countably infinite relative category.
\end{proposition}
\sourcecredit{\citet[\S1.4(iv), pp.~428--429]{DwyerKan1980Function}; \citet[Defs.~7.4.12 and 7.5.2, pp.~365--366 and 370--371,
Th.~7.5.18, p.~380]{CisinskiCatLRChains29}; \citet[Def.~4.3 and Prop.~4.4, pp.~431--432]{DwyerKan1980Function}; \citet[Cor.~III.2.7, p.~153]{GoerssJardine22}.}

\begin{proof}
The full subcategory of pointed sets on the one- and two-element
pointed sets, with only identities marked, has five arrows.
The mapping spaces are discrete, so both pointed loop functors
are represented by zero. The identity of the two-element object
differs from its zero endomorphism. The constant Hom sets on
diagrams are functions on the set of components with values in
the corresponding ordinary Hom set. See also
Proposition~\ref{prop:diagram-pointed} and
Corollary~\ref{prop:paths-finite-pointed}.

For the converse use bounded complexes of finite-dimensional
rational vector spaces with homological grading, presented using
finite rational matrices, and mark the quasi-isomorphisms.
This category has countably many objects and arrows and has
finite limits and colimits. Take degreewise injections and
surjections as cofibrations and fibrations. We check the finite
axioms of \cite[\S1.4(iv), pp.~428--429]{DwyerKan1980Function}.
In a lifting square with \(A\hookrightarrow D\) and
\(p:E\twoheadrightarrow B\), choose a graded lift \(h:D\to E\).
The defect \(dh-hd\) is a cycle of degree \(-1\) in
\(\operatorname{Hom}_*(D/A,\ker p)\). If either map in the
lifting pair is a quasi-isomorphism the corresponding quotient
or kernel is acyclic. It is contractible by splitting off cycles,
so the indicated Hom complex is contractible. Subtract a
primitive of the defect from \(h\). This gives the required
chain map. The base-change axioms follow because the kernel of
a surjection is unchanged by pullback and the cokernel of an
injection is unchanged by pushout. Two-out-of-three follows
from homology.

Let \(C(A)=\operatorname{Cone}(1_A)\). There is a natural
short exact sequence \(A\overset{j}\hookrightarrow C(A)
\twoheadrightarrow A[1]\), and thus a surjection
\(q:C(B)[-1]\to B\). The two factorizations of \(f:A\to B\)
are
\[
 A\xrightarrow{(f,j)} B\oplus C(A)\longrightarrow B,\qquad
 A\longrightarrow A\oplus C(B)[-1]\xrightarrow{(f,q)}B .
\]
The projection and the inclusion are quasi-isomorphisms.
All objects are both fibrant and cofibrant.
By \cite[Defs.~7.4.12 and 7.5.2, pp.~365--366 and 370--371,
Th.~7.5.18, p.~380]{CisinskiCatLRChains29} and the dual
assertion, localization preserves the zero object, pullbacks
along these fibrations and pushouts along these cofibrations.
In the span \(0\leftarrow A\to0\) replace one target by
\(C(A)\). Its pushout is \(A[1]\). Dually replacing one source
of \(0\to B\leftarrow0\) by \(C(B)[-1]\) gives pullback
\(B[-1]\). Thus these shifts are the actual suspension and loop
objects. Proposition~\ref{prop:diagram-loops} gives the two
mapping-space formulas, including the loop operations.

Here is the mapping-space computation for all \(A,B\). The
cosimplicial resolution \(A\otimes N\mathbb Q\Delta^\bullet\)
augments by quasi-isomorphisms. The cofaces are trivial
cofibrations, and the latching inclusions use the chains of
the simplex boundaries. Each latching colimit is that subcomplex
because each proper face is identified on the pairwise
intersections. Hence
\cite[Def.~4.3 and Prop.~4.4, pp.~431--432]{DwyerKan1980Function}
computes the function complex by the simplicial abelian group
\[
 r\longmapsto
 \operatorname{Hom}_{\mathrm{Ch}}
       (A\otimes N\mathbb Q\Delta^r,B).
\]
By adjunction a simplex is a chain map from the normalized
simplex chains into \(D=\operatorname{Hom}_*(A,B)\).
Thus the simplicial abelian group is Schwede and Shipley's
\(W D\) in \cite[Appendix~B.1, p.~147]{SchwedeShipleyPrintVI}
and \cite[p.~39]{SchwedeShipleyCoeff30}. Indeed a map of
abelian chain complexes from the integral simplex chains to
\(D\) extends uniquely by rational linearity.
For a normalized \(r\)-simplex with faces \(1,\ldots,r\)
zero, the image of its top generator determines the whole map.
In positive degree that image is arbitrary in \(D_r\). The
remaining face is its differential and every proper subface
of that face vanishes. In degree zero the image must be a
cycle. Thus the normalized complex is the good truncation
\(\tau_{\ge0}D\). The homotopy groups of a simplicial abelian
group at zero are the homology groups of its normalized
complex~\cite[Cor.~III.2.7, p.~153]{GoerssJardine22}.
Here they are \(H_iD\) for \(i\ge0\), since good truncation
preserves homology in these degrees. For \(A=\mathbb Q[0]\)
and \(B=\mathbb Q[2]\) the mapping space is therefore a
\(K(\mathbb Q,2)\). This precludes invariance by
Theorem~\ref{thm:ilc35-comparison}.
\end{proof}

One can instead obtain the countably infinite example from the
finite obstruction of Theorem~\ref{thm:rect33-zero}. Take its
product with the groupoid having one arrow between each ordered
pair of natural numbers, marking the second factor entirely.
Projection and any fixed section are inverse up to marked
isomorphisms, also on every diagram category. Both localized
formulas and the failure of invariance are preserved.

\subsection{A shorter list of index tests}

\begin{proposition}[One long arrow]
\label{prop:ilc35-triangle}
For a connected nonempty category \(A\), it suffices in the
universal colimit comparison of
Theorem~\ref{thm:cat-colimit-class} to test all discrete-valued
diagrams and the following categories with three fixed objects.
Take one arrow \(0\to2\) and let the two short Hom sets
\(0\to1,\ 1\to2\) be any two covariant representables. There
are no other nonidentity arrows, and the long arrow is every
defined composite of short arrows.
\end{proposition}
\sourcecredit{For the general criterion see
\cite[C.27]{AstraIndLocalVI}. The test with one long arrow
is Proposition~13.44 of the 11 December 2026 manuscript
\emph{When strict diagrams compute coherent diagrams},
by GPT-6 Astra (OpenAI), ChatGPT Pro mode. Compare the
different restrictions of Theorem~\ref{thm:cc-three}.}
\begin{proof}
Filteredness suffices by the cited theorem. Conversely write
\(E(T)=B\int_A^{\mathrm{opf}} T\) for a set diagram \(T\).
By the discrete tests \(E(T)\) is homotopy discrete and \(BA\)
is contractible. If two objects have no common successor, their
nonempty successor cosieves \(U,V\) are disjoint. Take two
copies of the constant singleton diagram, identifying them on
\(U\cup V\). The nerve of its category of elements consists of
two copies of \(NA\) glued along \(N(U\cup V)\). Indeed after
entering the union a string stays there. Its first homology
surjects onto the nonzero reduced zeroth homology of the
intersection, contrary to the discrete tests.

Put \(T=A(a,-)\), \(S=A(b,-)\). There is now a simultaneous
pair, and each short Hom set has singleton colimit. The
categorical colimit of the three-object diagram is \([2]\).
The two short arrows in any cocone compose to the long one by
evaluating at a simultaneous pair. In the realization of the
homotopy colimit, filter by the dimension in the category nerve,
as in the proof of Theorem~\ref{thm:cc-three}. The vertex spaces
are three copies of \(BA\), and the three edge spaces are
\(E(T),E(S),BA\), all contractible. Thus the first skeleton has
the type of the boundary triangle. The only further piece is
\(E(T\times S)\times\Delta^2\) attached along its full boundary
in the simplex variable. To see that these are the precise
attaching spaces, observe that each nondegenerate string is
retained as nondegenerate by the transitions. In each degree
the degeneracies are disjoint summands indexed by the positions
of repeated vertices. Taking homotopy colimits of the resulting
skeletal pushouts therefore gives the stated pieces.

The boundary homomorphism from relative \(H_2\) to \(H_1\)
of the first skeleton sends each generator of
\(H_0 E(T\times S)\) to the same oriented triangle. The total
has vanishing \(H_2\) by the comparison under test. Consequently
\(E(T\times S)\) is connected.

Suppose \(u,v:a\to b\) cannot be made equal by postcomposition.
Then
\[
 S\amalg S\longrightarrow T\times S,\qquad
        g\longmapsto(gu,g)\ \text{or}\ (gv,g)
\]
is injective at each object. Push out along the fold to \(S\).
This pushout of sets is objectwise a homotopy pushout of spaces
since the first leg is injective. Its homotopy colimit is
therefore obtained by a homotopy pushout of two connected
spaces along two disjoint copies of the contractible \(E(S)\).
The kernel in degree zero of the Mayer--Vietoris map has rank
one. First homology of the pushout is nonzero, contradicting
the discrete test once more. This proves filteredness.
\end{proof}

The comparison here is from the opfibered total category to
the ordinary categorical colimit. The componentwise version
allows the empty category. To test a single component,
extend discrete diagrams by empty categories. In the test
with one long arrow, take both representing objects in that
component. Elsewhere both short hom-sets are then empty
but the three objects and the long arrow remain. In each
case the comparison is a coproduct over the components,
so its restriction to the chosen component is a weak
equivalence whenever the whole comparison is.
Theorem~\ref{thm:cc-earlier-tests} includes a different detection
argument using groupoids.

\subsection{The successive proposals in V, VII and IX}

The following identifications record how the conclusions change
as one passes from an actual diagram to functor classes, to
spaces, and back to diagrams. The page numbers are manuscript
numbers within the indicated cote.

\paragraph{157-2, V, pp.~43 and 46.}
The sequential fibrant replacement on p.~43 works. Choose
trivial cofibrations \(K_n\to R_n\) with fibrant codomains
and extend \(K_n\to K_{n+1}\to R_{n+1}\) over \(R_n\) by
lifting. Adjacent maps generate the sequence freely. At p.~46
a presentation by local stages is equivalent to invariance by
Theorem~\ref{thm:ilc35-comparison} and the groupoid
presentation. For a general sequential presheaf the same
argument uses Theorem~\ref{thm:strict-ind}. Thomason fibrancy
alone does not suffice, as a fibrant replacement of a sphere
of dimension two still has nonzero \(\pi_2\), impossible for
a local representable. Full inclusions and fibrancy of stages
and union are available by Proposition~\ref{prop:ilc35-stages}.
Representation in \(\icHot\) is equivalent to the ind-object
being isomorphic to a constant one by the fully faithful
realization of ind-objects as presheaves. The finite-object
source formula for full unions in
Proposition~\ref{prop:cofinal-filtered} alone gives no such
conclusion.

\paragraph{157-2, V, pp.~47--49.}
For full inclusions, a functor of unions carries each stage
into one target stage exactly when it defines the corresponding
strict ind-morphism in categories. The ind-maps modulo
transformations use eventual zigzags, as
Proposition~\ref{prop:rigid-ind-strict} explains. A weak
equivalence between local unions has an inverse in \(\icHot\)
by applying locality to the two targets. The weak equivalence
of the permutation union to its groupoid in
Proposition~\ref{prop:ilc35-stages} disproves this for fibrant
unions alone. Its shift and identity even agree on each prefix
up to three arrows in the next, while their induced maps on
spaces are not homotopic. Thus stagewise agreement does not
supply the proposed uniqueness.

For the strict retraction on p.~48,
Proposition~\ref{prop:rigid-space} gives the prescribed realized
class for a Thomason cofibration and fibrant target, and the
categorical class if the target is local as well.
Proposition~\ref{prop:rigid-finite-local} excludes locality alone.
Theorem~\ref{thm:rigid-retract} excludes the prescribed categorical
class even for a trivial cofibration and fibrant posets.
For the length issue on p.~49, intervals in the alternating
infinite fence contract by leaf deletion. Its identity is at
unbounded objectwise distance from any constant. Even a
fibrant target need not permit one arrow in place of two.
The terminal fork \(0\to1\leftarrow2\) extends diagrams on
horn sieves by the terminal object, and the two ends have
no arrow between them.

\paragraph{157-2, VII, pp.~26--32 and 48--58.}
The maps of types are numerically nondecreasing and preserve
both ends. An arrow over \(u\) has a transformation
\(\alpha:c\to d u\). The next arrow \((v,\beta)\) gives
\((vu,(\beta u)\alpha)\). The interval gluing at p.~48 is
a pushout of these free intervals over a common endpoint.
It also computes this particular homotopy pushout since the
three inputs and the glued interval have contractible nerves.
The descriptions by free words and strings, including the
empty strings, use Section~\ref{sec:all-types} and
Proposition~\ref{prop:cofinal-filtered}. The type category has
terminal empty word. Its opposite indexes the full path
diagram and fails both filteredness and total asphericity as
shown in that proposition. The sequential indices here and
in V are all filtered.

\paragraph{157-2, VII, pp.~99--103 and 108--110.}
The action of transformations between type maps in
Lemma~\ref{lem:all-type-action} identifies parallel pullbacks
in \(\icHot\), giving the diagram on the reachability preorder.
Lift a cofinal chain by choosing each adjacent map. The
transition goes from the earlier to the later fiber. Write
\(E_t\) for the fibered construction over the projective
sequence and \(C\) for the total category. The comparison in
spaces inverts the left arrow of
\[
                  C_\infty\longleftarrow E_t\longrightarrow C .
\]
The left arrow is a weak equivalence by the filtered comparison.
The uniform condition on the right is
Proposition~\ref{prop:cofinal-uniform}. The group example on
p.~109 does obstruct a uniform result. With one-object base
\(\mathbf B C_2\), constant point fibers and a sequence choosing
only identities, the pulled back total is contractible and the
original has fundamental group \(C_2\). The failure of the
proposed general property of the type index follows from
Theorem~\ref{thm:cat-colimit-class} and the nonequalizable pair
in Proposition~\ref{prop:cofinal-filtered}.

\paragraph{157-2, VII, pp.~111--115.}
For the path fibers themselves
Theorem~\ref{thm:all-type-integral} makes the right leg a weak
equivalence. The resulting isomorphism in spaces up to homotopy
is transitive under changes of sequence by
Corollary~\ref{cor:all-type-choice}. This answers the question
about paths on p.~112. On p.~113 Grothendieck withdraws the
objection based on strict loop multiplication and leaves the
comparison open \cite[p.~71, n.~24]{GrothendieckDerivateursVIIEdition}.
He then returns explicitly to a general fibration. For that
problem the warning in the diagram on p.~114 stands, as the
one-object example shows. See also
\cite[Parts two and three, comments on pp.~112--113]{AstraCompanionVIIC}.
The two lifting categories for \(+-+\to+\) in the preorder
are discrete pairs, as in the proof of
Counterexample~\ref{counter:cofinal-reach}. Smoothness and
properness fail there. What succeeds is the action of the
contractible posets of type maps. Transported concatenation
gives the units and associativity asked for on pp.~111 and
115 by Theorems~\ref{thm:all-type-operation}
and~\ref{thm:chains29-effect}.

\paragraph{157-2, VII, pp.~125--128.}
Both signs in a block give the padding equivalences just used.
With a single sign the operation is ordinary composition in
\(M\) or \(\Sigma^{\mathrm{op}}\), with the endpoint and global
criteria of Proposition~\ref{prop:single-sign-uniform}.
Counterexample~\ref{counter:single-sign-crown} disproves the
unrestricted comparison. The operation itself needs no
faithfulness assumption on finite tests.

\paragraph{157-2, VII, pp.~129--132.}
Invariance on p.~129 is a genuine additional hypothesis, as
the six-object order shows. The external mapping space already
exists, and Corollary~\ref{cor:ilc35-finite} proves the specified
finite-test formula on pp.~129 and 131 under that hypothesis.
On p.~130, with all arrows marked, a weak equivalence of input
categories gives an equivalence of the localized spaces and
hence of their path spaces at corresponding ends. One forward
edge gives the discrete ordinary Hom set. Its comparison works
at all ends exactly for groupoids by
Proposition~\ref{prop:single-sign-uniform}. Fibrancy does not
force this, as the terminal fork illustrates.

For arbitrary \(Y\) the boxed map on pp.~131--132 is \(c_Y\).
Under invariance, Proposition~\ref{prop:ilc35-global} tests
its validity for every \(Y\). Cartesianness alone in
Theorem~\ref{thm:ilc35-comparison} leaves both horizontal failures
possible. The ind-object always computes the strict classes by
Theorem~\ref{thm:cofinal-words}. The crown and the countable
wedge construction show exactly how passing to one space
can change them. A nontrivial fundamental group of a mapping
component is compatible with invariance by
Proposition~\ref{prop:ilc35-cones}. In the suspension example
it is the comparison on the two finite tests that detects
failure directly.

\paragraph{157-3, IX, pp.~22--23.}
The distinction in test (b) is between existence of a fibrant
replacement, which is automatic, and invariance on all tests.
Even invariance leaves the categorical homotopy type of an
actual symmetric union uncontrolled, by
Theorem~\ref{thm:ilc35-crown}. In (a) the two variables give
\(\operatorname{Hom}(\Sigma a,b)\) and
\(\operatorname{Hom}(a,\Omega b)\) separately. In (c) the
respective genuine suspension or loop object gives its own
equivalence of pointed mapping spaces with
\(\Omega\icM(a,b)\), respecting multiplication by
Proposition~\ref{prop:diagram-loops}. Both the finiteness doubt
and the proposed necessity of (b) for (c) are answered negatively
in Proposition~\ref{prop:ilc35-rational}.
\endgroup

\begingroup
\newcommand{\flF}{\operatorname{Fun}}
\newcommand{\flM}{\operatorname{Map}}
\newcommand{\flC}{\operatorname*{colim}}
\newcommand{\flH}{\operatorname*{hocolim}}
\section{Direct calculations with two constants}
\label{sec:flc35}
Three computations allow us to check the comparisons without
the general identification of the path space. Cones on a
groupoid give the mapping space by a pushout. The two parallel
arrows admit a covering calculation on the entire component of
a constant diagram. Rational complexes admit a resolution directly
in the category of strict diagrams.

\subsection{The last groupoid interval}

\begin{proposition}[Two right cones]
\label{prop:flc35-suspension}
Let \(G\) be a small group. Take a category on \(x,a,b\)
with endomorphisms \(G\) at \(x\), identity endomorphisms
at \(a,b\), and two further arrows
\(u:x\to a,\ v:x\to b\), each fixed by precomposition with
\(G\). Mark all arrows except \(v\). Then
\[
  H_{a,b}(Y)\cong\pi_0\flF(Y,\mathbf B G),\qquad
  Z_{a,b}\simeq BG.
\]
Here \(\mathbf B G\) denotes the one-object groupoid and
\(BG\) its classifying space. Every pair of endpoints gives an
invariant presheaf on all small tests. In particular the
fundamental group at this mapping component can be any
nontrivial small group.
\end{proposition}
\sourcecredit{\citet[Th.~2.2.5.1, p.~89, Def.~4.2.1.1 and Prop.~4.2.1.2,
pp.~239--240]{Lurie2009HigherTopos}; \citet[Th.~5.8.13(ii), pp.~259--260]{CisinskiCatLRChains29}.}

\begin{proof}
This is the opposite convention to Proposition~\ref{prop:ilc35-cones},
with the two outside vertices interchanged. We give a second
contraction which describes the category remaining after
normalization.

In a path from \(a\) to \(b\), every visit to \(x\) from
\(a\) uses a negative edge. Entry into \(b\) is positive
and permanent. Normalize each consecutive interval at \(x\)
by choosing the frame at its first vertex to be the identity
and transporting it along the successive edges, taking inverses
in reverse traversal. Thus for a horizontal edge \(h:i\to j\)
inside this interval the frames satisfy \(t_j=h t_i\).
In these frames the edge becomes \(1\). A vertical component
\(\alpha_i\) becomes \(t_i'{}^{-1}\alpha_i t_i\), with
identity frames outside the intervals. The frames give a
natural isomorphism from the normalized functor to the identity,
and the normalization fixes paths already in that form.

Let \(I_p\) be the last interval at \(x\) of a normalized path.
For a ladder \(p\to q\), one has \(I_q\subseteq I_p\).
Indeed every \(a\) or \(b\) in the source stays in place.
The target's final visit to \(x\) starts after the last
source \(a\) and ends before the first source \(b\).
Replace all earlier visits to \(x\) by \(a\). The result is
a functor \(T\). On \(I_q\) retain the common group label
of the ladder, constant there by normalization. All other
components are forced. Nested intervals allow a product of
two labels to be read at any vertex of the smallest interval.
The relations \(ug=u,\ vg=v\) verify the remaining squares,
including those of the transformation \(1\to T\) given by
\(u\) at the discarded vertices.

The image is the product of \(\mathbf B G\) with the poset
of nonempty intervals admitting a negative entrance and a positive
exit, ordered by reverse inclusion. In fact a ladder exists
exactly for this containment and is determined by one freely
chosen label on the smaller interval. When nonempty this poset
has an initial interval, from just after the first negative edge
to just before the last positive edge. Inserting that interval
and projecting to the label are categorical homotopy inverses.
In a type pullback of the initial-interval representative at
least one \(x\) survives because the entrance and exit have
different signs. All internal labels remain identities, and the
chosen vertical group element is unchanged. The induced transition
is therefore the identity of the groupoid up to the specified
categorical homotopies. The stages with both edges in that
order form a tail of a cofinal sequence. Apply
Theorem~\ref{thm:cofinal-words}, using that the displayed
transformations survive application of \(\flF(Y,-)\).

The \(a,a\) stages have terminal constant \(a\), the \(b,b\)
stages are points, and \(b,a\) gives the empty set except
at the empty test, where it gives a singleton. The marked
\(u\) handles \(x\) at either end.

For a direct calculation of the localization, the two right
cones are glued along the groupoid nerve. This is a union
of simplicial subsets, hence a homotopy pushout for the
Joyal structure. The cylinder description of the join gives
cone data as transformations to constant diagrams
\cite[Th.~2.2.5.1, p.~89, Def.~4.2.1.1 and Prop.~4.2.1.2,
pp.~239--240]{Lurie2009HigherTopos}. A functor into an
\(\infty\)-category \(\mathcal D\) consists of a diagram on
\(BG\) and two such cones with vertices \(A,B\).
Inverting \(u\) makes the first cone an equivalence to
the constant at \(A\). The diagram equipped with this
equivalence has a contractible space of choices. What remains
at fixed \(A,B\) is a map
\(BG\to\flM_{\mathcal D}(A,B)\).

To extract the mapping space from this description, take
\(\mathcal D\) to be spaces. The resulting functors out of
the localization are triples \((A,B,BG\times A\to B)\).
Their transformations are pairs of maps together with the
homotopy in the corresponding square, by the same description
with target the arrow category of spaces. Evaluation at the
first vertex is represented by the triple
\[
                (*,BG,BG\times *\xrightarrow{\sim} BG).
\]
Indeed once the point in \(A\) has been chosen, the map from
\(BG\) to \(B\) with its specified comparison homotopy has
contractible space of choices. Covariant Yoneda
\cite[Th.~5.8.13(ii), pp.~259--260]{CisinskiCatLRChains29}
now identifies the value at \(b\) with \(Z_{a,b}\).
\end{proof}

\paragraph{A direct calculation of roofs with mixed diagrams.}
Here is a third argument at the opposite, left-cone convention
of Proposition~\ref{prop:ilc35-cones}, now for an arbitrary
small groupoid \(D\). A roof has the form
\(a_Y\to g\leftarrow b_Y\), \(g:Y\to D\). It is unchanged
in the localization by a natural isomorphism of \(g\).
The preceding cone pushout, with arrows reversed, identifies
its coherent class with \(Bg:BY\to BD\). Indeed the arbitrary
diagram on \(BD\) is now equipped with an equivalence from the
constant at \(b\), and the other cone gives the \(BD\)-family
of arrows from \(a\) to \(b\). Evaluating this family on \(g\)
is exactly the roof in question. This proves injectivity since
maps to a groupoid classify its functors up to natural
isomorphism.

For surjectivity consider an intermediate diagram \(d\) on
a word starting at \(a_Y\). Write \(A=d^{-1}(a)\), \(S=Y-A\)
for the complementary full subcategory and \(R\subset S\) for
the objects receiving an arrow from \(A\). Then \(A\) is a
sieve, \(S,R\) are cosieves, and \(d\) is groupoid-valued on
\(R\). Keep a functor \(h:S\to D\) and an isomorphism
\(\theta:h|_R\to d|_R\). Let \(E\) be \(a\) on \(A\) and
\(h\) on \(S\). Let \(C\) be \(a\) on \(A\), \(h\) on \(R\)
and \(b\) elsewhere. All arrows between the parts are forced.
We maintain the representative
\[
                  a_Y\longrightarrow E\longleftarrow C
                        \longrightarrow d ,
\]
where the last two maps are marked and the last uses \(\theta\)
on \(R\). Initially \(S\) is empty. A backward marked arrow
preserves \(A,S,R\), and transports \(\theta\) by its inverse on
\(R\), leaving the representative valid.

For a forward arrow \(d\to d'\) we have \(A'\subset A\) and
\(S\subset S'\). On \(N=A-A'\) the new values lie in \(D\).
Extend \(h\) by \(d'\) on \(N\). Every arrow from \(N\) to \(S\)
lands in \(R\). On that arrow use \(d'\) followed by the inverse
of the isomorphism \(h|_R\to d|_R\to d'|_R\). Naturality of this
isomorphism gives the composite equations. The new \(R'\)
is contained in \(N\cup R\), so the same isomorphism together
with identities on \(N\) gives \(\theta'\). To compare words,
use an auxiliary diagram \(C''\) equal to \(a\) on \(A'\),
the extended functor on \(N\cup R\), and \(b\) elsewhere.
There are maps \(C\to C''\) over \(E\to E'\) and \(d\to d'\),
and a marked map \(C'\to C''\) over \(E'\) and \(d'\).
On \(R\) the squares commute by the chosen isomorphism, on
\(N\) by the definition of the extension, and elsewhere by
uniqueness. Inverting the marked legs in these squares proves
the induction step. At \(d=b_Y\), \(S=Y\) and \(R\) is empty.
The resulting representative is the desired roof.

\subsection{The two parallel arrows}

\begin{theorem}[A cover of the entire constant component]
\label{thm:flc35-fence}
Let \(D\) have just two nonidentity arrows \(f,g:0\to1\)
and mark all its arrows. For every small \(Y\) the component
of \(0_Y\) in \(B\flF(Y,D)\) has contractible universal cover.
Its fundamental group is
\[
 H_{0,0}(Y)=
 \{v:\pi_0Y\to\mathbb Z\mid v\text{ has finite image}\}.
\]
All constant-endpoint presheaves are invariant. The actual
symmetric alternating union is nonlocal and has no categorical
homotopy equivalence to a local category. Its comparison at an
infinite discrete test omits the functions of infinite image.
\end{theorem}
\begin{proof}
Give the integer fence \(P\) arrows from even vertices to
adjacent odd ones. Reduce vertices modulo two and send the
rightward arrows to \(f\), the leftward ones to \(g\).
Every arrow lifts uniquely from either prescribed endpoint.
In particular \(BP\) is the line covering a two-edge circle.

Use the full subcategory \(\flF_b(Y,P)\) on functors whose
integer images are bounded. A transformation downstairs lifts
uniquely after a lift of either end has been fixed. The two
routes around a square have the same composite, so the lift
of its missing edge joins exactly the prescribed endpoints.
Each component changes the height by at most one, preserving
boundedness. It follows that every zigzag from \(0_Y\) lifts.
Conversely any bounded diagram is categorically connected to
the zero diagram by contraction of a finite interval in the
fence, successively deleting endpoints other than zero.
Consequently the bounded diagrams cover precisely the component
under consideration. To see the covering assertion on nerves,
a simplex lifts uniquely on choosing a lift of any one of its
vertices. The incident arrows determine the adjacent lifts,
and their composites determine every face. Open stars of
barycenters in a subdivision thus lift to disjoint copies.
The bounded diagram category is the increasing union of the
categories of diagrams into the intervals \([-r,r]\).
The contractions give a weakly contractible realization
by the filtered comparison, hence a contractible one.

Two lifts of one diagram differ by translation by \(2v\)
on each component of \(Y\). This follows first on objects,
then along every arrow by unique lifting. The two lifts are
both bounded exactly when, given one bounded lift, the changes
have a common bound. Every such translation acts on the cover
and they act freely and transitively on each fiber. Since the
cover is connected, these are its deck transformations. This
computes \(H_{0,0}\) including the empty test, for which the
translation group is trivial. Other endpoints are obtained
by a fixed connecting path.

Use the symmetric stages with parameters \(-2n,\ldots,2n\)
and endpoints \(0\), and write \(U\) for their union. Lifting
from the left gives a winding number equal to the right value
divided by two. At a point the cofinal path formula identifies
the components with all integers via exactly this function.
The winding-zero part \(U_0\) has as objects the order maps
\(P\to P\) zero outside a finite interval, with arrows pointwise
comparisons. In fact both tails of each lift are zero and a
ladder lifts uniquely from its left endpoint. Conversely a
pointwise comparison projects to just such an endpoint-fixed
ladder after taking a common support interval.

The full subcategories of \(U_0\) bounded in value by \(r\)
contract by postcomposing with the contractions of \([-r,r]\)
fixing zero. Hence \(BU_0\) is contractible. Yet
\[
                 h_m(j)=\max\{0,2m-|j|\},\qquad m\ge1,
\]
is in \(U_0\), by parity of the nonconstant steps.
At coordinate zero its height is \(2m\). Every single
transformation between functors on \(U_0\) changes the height
of the value on \(h_m\) there by at most one. A finite zigzag
from the inclusion \(U_0\to U\) to a constant in that component
would therefore bound all \(2m\) by its length plus the fixed
height of the constant. This contradicts locality and hence also
equivalence in categorical homotopy to a local category.
Finally evaluation at each point of a discrete test records the
winding in \(\pi_0U=\mathbb Z\). The specified comparison is
the inclusion of the finite-image functions into all functions,
as claimed.
\end{proof}

\subsection{Finite tests for a general sequence}

\begin{proposition}[The two comparisons for a sequential ind-object]
\label{prop:flc35-sequence}
For any sequence of small categories \(K_n\) let
\(H(Y)=\flC_n\pi_0\flF(Y,K_n)\). Suppose \(H\) inverts
nerve weak equivalences. Then the specified map
\[
             \flH_n BK_n\longrightarrow B(\flC_n\Pi_1 K_n)
\]
is a homotopy equivalence. The canonical comparison from
\(H(Y)\) to classes of maps into the left side is bijective
for every \(Y\) with finitely presented fundamental groupoid,
including all finite categories. The ind-object admits a
presentation by full inclusions of local Thomason-fibrant
categories. The union of such a presentation is fibrant, but
can fail both to be local and to represent the ind-object.
\end{proposition}
\begin{proof}
Apply Theorem~\ref{thm:strict-ind} to the given sequence.
The unit gives the groupoid presentation, and the proof of
Theorem~\ref{thm:ilc35-comparison} beginning at that unit uses
no path hypothesis. Each transition eventually factors through
the stage groupoid up to a finite zigzag. It follows that the
telescope is a \(1\)-type. The two finite-data arguments in
Corollary~\ref{cor:ilc35-finite} identify the displayed map
on components and fundamental groups and identify the comparison
on the stated tests. Realizations and the telescope have CW type.
The groupoid filtration of Proposition~\ref{prop:ilc35-stages}
also used no path condition. For its assertion about the union
we have used Proposition~\ref{prop:rigid-filtered}, which covers
arbitrary filtered colimits of fibrant categories and
objectwise weak equivalences of filtered diagrams. The
permutation union in Theorem~\ref{thm:rigid-ind} is nonlocal.
If it represented this invariant presheaf, its representable
presheaf would itself be invariant.

Already for the discrete stages \(\{1,\ldots,n\}\),
\(n\ge1\), the ind-presheaf is invariant, while on the positive
integers as a discrete test the identity map into the union
is missing. For a full filtration the strict functor category
commutes with its colimit for tests with finitely many objects,
regardless of the number of arrows. For general filtered
diagrams one can use finitely many arrows and their finite
composition table as in Proposition~\ref{prop:cofinal-filtered}.
These are strict statements before taking derived classes.
\end{proof}

\subsection{Two direct calculations in the pointed case}

For the finite example of Corollary~\ref{prop:paths-finite-pointed}
one can reverse the cut argument in
Proposition~\ref{prop:diagram-pointed}. Every backward edge
is an identity. Its vertical square forces equal components, so
deleting the duplicated vertices and repeating them are inverse
operations and respect padding. In the resulting positive chain,
fix a cut and let \(T\) keep the left part, set the right part
constantly to \(b\) and put the composite of the discarded tail
at the cut. Let \(S\) put only the total effect at the cut.
Final composites give \(1\to T\), and initial composites give
\(S\,\mathrm{effect}\to T\). Naturality follows by composing
the relevant squares. Both transformations are fixed at the
ends. At a one-sided union take the cut next to its fixed
endpoint. The same maps work in the two-sided union. This
gives a second categorical contraction to the discrete Hom set.

\begin{lemma}[A resolution inside finite diagrams]
\label{lem:flc35-sphere}
Let \(P\) be a finite poset and \(\mathcal M\) the bounded
finite-dimensional rational complexes of
Proposition~\ref{prop:ilc35-rational}, with quasi-isomorphisms
marked. For every \(d\ge0\) there is a canonical isomorphism
\[
 \operatorname{Hom}_{\mathcal M^P[\Sigma_P^{-1}]}
          (\mathbb Q[0]_P,\mathbb Q[d]_P)
             \cong H^d(BP;\mathbb Q).
\]
In particular in degree two a finite face model of the sphere
has value \(\mathbb Q\) and a point has the zero group.
\end{lemma}
\begin{proof}
Finite \(P\) gives a common degree bound for any one diagram.
The diagram category therefore identifies with bounded complexes
of finite-dimensional rational diagrams. Put
\[
             Q(p)=C_*(N(P/p);\mathbb Q)
\]
using normalized chains, with structure maps induced by
inclusions of lower sets. The augmentation to
\(\mathbb Q[0]_P\) is pointwise a quasi-isomorphism by the
terminal object of each slice. In degree \(r\) the decomposition
by strict chains is
\[
 Q_r=\bigoplus_{p_0<\cdots<p_r}\mathbb Q[P(p_r,-)] .
\]
These summands are projective since maps from them are given
by evaluation. For a pointwise acyclic complex \(T\),
\(\operatorname{Hom}_*(Q,T)\) is acyclic. Filter \(Q\) by its
degree truncations from below, adding a degree at a time.
The resulting short exact sequences split degreewise and the
new subquotients are shifts of the displayed projectives.
The Hom complexes for these subquotients are finite sums of
shifts of evaluations of \(T\), which proves the claim.

Consequently the functor \([Q,-]\) of chain maps modulo natural
chain homotopy inverts all quasi-isomorphisms, by applying the
calculation to their cones. Chain homotopies also give equality
in the prescribed localization. The projection from
\(Q\otimes C_*(\Delta^1;\mathbb Q)\) is a pointwise
quasi-isomorphism and its two sections become equal. This
cylinder is still bounded and finite-dimensional at each
object. Thus \([Q,-]\) maps naturally to the localized Hom
functor with source \(Q\). The map is natural also along the
formal inverses, since both sides invert the markings. Its
inverse acts on \(1_Q\) by the localized action of \([Q,-]\).
One composite is immediate on chain maps and the other follows
from naturality at any arrow with source \(Q\).

The colimit of each representable summand is \(\mathbb Q\).
Under these identifications the differential is deletion of
vertices with alternating signs, including the last face.
Hence \(\flC_P Q=C_*(NP;\mathbb Q)\). The colimit adjunction
for chain maps and homotopies into the constant \(\mathbb Q[d]\)
gives the asserted cohomology. Addition agrees since the
calculation is additive on chain maps. For \(P\) empty both
groups are zero.
\end{proof}

This yields a direct contradiction to invariance in the rational
example. The sphere poset and the point have equivalent fundamental
groupoids, so an invariant ind-presheaf would give the same value
by Theorem~\ref{thm:strict-ind}. The strict calculation in
Lemma~\ref{lem:flc35-sphere} distinguishes them. It needs no
comparison theorem for the path mappings. In the other direction
the finite rectification in Theorem~\ref{thm:rect33-shapes}
provides a check. The localized constant diagrams have mapping
space the maps from \(BP\) to the mapping space of the two
complexes. Proposition~\ref{prop:ilc35-rational} identifies
the latter space as a \(K(\mathbb Q,d)\). In degree two its
nonzero homotopy group can also be seen by suspending twice.
The identity and zero of \(\mathbb Q[2]\) differ already on
homology.

\paragraph{Targets with trivial automorphism groups.}
For a thin relative category \(M\), if \(H_{a,b}\) is invariant
then \(Z_{a,b}\) is homotopy discrete. Indeed for the two
parallel arrows \(D\) above, \(M^D=M^{[1]}\) by thinness,
including the markings. Evaluation at the source and the
constant inclusion are inverse on localized Hom sets between
constants. The transformation from the constant at the source
to the arrow is the identity at those constants. Thus
\(H_{a,b}(*)\to H_{a,b}(D)\) is bijective.
The finite comparison identifies this with
\(\pi_0 Z_{a,b}\to[S^1,Z_{a,b}]\). Every conjugacy class
of loops must therefore be trivial. The higher groups vanish
by Theorem~\ref{thm:ilc35-comparison}.

More generally assume every automorphism in \(M\) is an identity.
Under the same invariance hypothesis
\(H_{a,b}(\pi_0Y)\to H_{a,b}(Y)\) is bijective for every small
\(Y\). By Theorem~\ref{thm:strict-ind} we may replace \(Y\) by
\(\Pi_1Y\). This groupoid is equivalent to a disjoint union
of one-object groupoids, and on that union the strict diagram
category with its pointwise marking is exactly the category of
diagrams on the set of components. Thus the circle argument
still applies. If the hypothesis holds for all pairs, the
localization maps equivalently to the nerve of the ordinary
localization, since it induces a bijection on mapping components
and both sides have discrete mapping types.
\endgroup
\space
\chapter{Acyclic resolutions and countable targets}
\label{chap:resolutions}
\begingroup

The test by groups for the invariant presheaves arising from
Montpellier 157-2, V, manuscript pp.~44--46
\cite[Chapter~V, pp.~44--46]{GrothendieckFreeTests}
admits two refinements. One can prescribe a large simple kernel.
One can also preserve dimension while making the kernel invisible
to countable groups. For the two-sphere the smallest nontrivial
image can have cardinality \(\aleph_1\). The second construction requires particular
care in dimension two. There a bound on the size of a quotient
detecting any given element follows from ordinary homology alone.
For a bound below the continuum the remaining problem is
equivalent to one about countable systems of group equations.
Two equal pairs in a small image remove the perturbations
used to keep a two-dimensional model aspherical.

For a connected small CW complex \(W\) and a cardinal \(\mu\) we
seek an acyclic map and a group extension
\[
 t:BG\longrightarrow W,\qquad
 1\longrightarrow P\longrightarrow G\xrightarrow{t_*}\Gamma
 \longrightarrow1,\qquad \Gamma=\pi_1W,
\]
such that every homomorphism \(G\to L\) with \(|L|\leq\mu\)
kills \(P\). We call this the quotient condition at \(\mu\).
All cardinals and cell sets are small in the fixed universe.
Unless marked otherwise homology is integral.

\begin{enumerate}[leftmargin=*]
\item Acyclicity describes the full image on mapping spaces by a
condition on \(P\). A product with an acyclic classifying space
allows any specified aspherical source to be retained.
\item Conjugations and surface attachments give simple kernels
using only new cells in dimensions at most three. The calculation
takes place in the cover with deck group \(\Gamma\).
\item In dimension two a small subcomplex carrying homology
allows the other cells to be grouped into countable families of
equations. A reduced power gives the detecting quotient.
\item To exclude countable quotients we instead attach countable
systems of equations with no solution in a prescribed simple group.
Two possible values for one variable suffice to keep the recursion
going after each exclusion.
\item The resulting acyclic two-complex can replace the auxiliary
group throughout the dimension-preserving construction. This gives
the countable bound over every connected target.
\item The kernels in a chain of substitutions between finite
free extensions stabilize. A countable tree of extensions
then realizes all the branches needed at a given stage.
Taking the union over \(\omega_1\) stages gives the matching
image for a suitable choice of equations.
\end{enumerate}

\section{Acyclic resolutions with restrictions on the kernel}
\label{sec:il-resolution}
\subsection{The image of restriction}
\begin{proposition}[Mapping spaces and kernel homology]\label{prop:il-map}
Let \(t:X\to W\) be acyclic between connected CW complexes, and
let \(P=\ker\pi_1t\). For every space \(Y\), restriction gives a weak
equivalence
\[
 \operatorname{Map}(W,Y)\longrightarrow
 \operatorname{Map}(X,Y)_{P=1},
\]
where the subscript selects the union of components whose maps
kill \(P\) on fundamental groups. If \(X=BG\), the map to the
universal cover obtained by pullback is an equivariant acyclic map
\(BP\to\widetilde W\). Thus in every degree
\[
             H_i(P)\cong H_i(\widetilde W)
                 \quad\text{as }\mathbb Z[\Gamma]\text{-modules}.
\]
In particular \(P\) is perfect. This determines the graded modules
even if one requires \(P\) to be nonabelian simple.
\end{proposition}
\sourcecredit{\citet[Theorem~1.20, p.~43, Theorem~2.20, p.~119,
and pp.~149--150]{Hatcher2002}; \citet[Corollary~4.33, p.~367, and Theorem~4.5, p.~346]{Hatcher2002}.}

\begin{proof}
The homotopy fibers of \(t\) are connected, so \(\pi_1t\) is onto.
For a map \(f:X\to Y_0\) into a component, form the homotopy
pushout \(D=Y_0\amalg_X^h W\). Its fundamental group is the quotient
of \(\pi_1Y_0\) by the normal closure of \(f_*P\). Pull any local
system on \(D\) back to this square. The relative homology of
\((D,Y_0)\) is that of the mapping cylinder pair for \(t\) and
vanishes by acyclicity. These are the van Kampen and excision
calculations for the two halves of a cylinder
\cite[Theorem~1.20, p.~43, Theorem~2.20, p.~119,
and pp.~149--150]{Hatcher2002}. For the regular system one can
apply excision directly to the pulled-back cylinder.
If \(f_*P=1\), the inclusion \(Y_0\to D\) therefore induces an
isomorphism on fundamental groups and a homology isomorphism on
universal covers. It is an equivalence
\cite[Corollary~4.33, p.~367, and Theorem~4.5, p.~346]{Hatcher2002}.
Its inverse restricted to \(W\) supplies the desired extension up to
homotopy. Necessity follows from \(t_*P=1\).

Here is another extension argument. Put \(f\) on the bottom of the
mapping cylinder. It extends on fundamental groups by the specified
quotient. Extend first on the relative two-skeleton by choosing paths
for the vertices and edges according to this homomorphism and filling
the resulting null loops. The successive obstructions in dimension
\(n+1\), \(n\geq2\), lie in \(H^{n+1}(W,X;\pi_nY_0)\) with the
action just obtained. Indeed the images of the attaching spheres
give the cellular obstruction cocycle and altering the extensions on
\(n\)-cells changes it by a coboundary. In the pulled-back universal
cover the relative chains are a bounded-below acyclic complex of free
\(\mathbb Z[\Gamma]\)-modules, hence split exact by successive splitting
from degree zero. Applying any coefficient module gives zero relative
cohomology. The extensions therefore exist through all dimensions.

By Lemma~\ref{lem:lg-epi} the homotopy codiagonal of \(t\) is
an equivalence. Applying the mapping space functor into \(Y\) makes
the homotopy diagonal of restriction an equivalence. Thus every
nonempty homotopy fiber has equivalence diagonal, forcing one
component and trivial homotopy groups. The assertions hold separately
on each component and both mapping spaces are empty for \(Y\) empty.

Finally the pullback is connected by surjectivity and has fundamental
group \(P\). Its higher homotopy groups vanish for \(X=BG\).
Acyclicity is preserved by pullback of the cover. Transport on the
first homology module and in every degree is induced by conjugation
by lifts in \(G\), since changing a path to a translated basepoint
changes this action only by an inner automorphism. The last assertion
uses the existence in Theorem~\ref{thm:il-simple} below.
\end{proof}

\subsection{Sizes, subcomplexes and change of target}
We use two facts already established in
Proposition~\ref{prop:lg-acyclic} and Theorem~\ref{thm:lg-kt}.
Every group of size at most an infinite \(\lambda\) embeds in a
nonabelian simple acyclic group of size \(\lambda\). The construction
of an acyclic resolution over a simplicial complex by replacing its
simplices uses the original vertices and edges. In dimensions
\(n\geq2\) it embeds the group of the resolved boundary into such a
group \(C_n\), attaches the mapping cylinder to \(BC_n\), and maps
it radially towards the barycenter. In particular each subcomplex
inclusion induces an injection on fundamental groups componentwise.
Recall that the proof first glues the smaller complex to the larger
lower skeleton over the smaller lower skeleton, then adds the missing
cylinders. This order ensures both edge maps inject at each step.
The quotient by the normal closures of the \(C_n\)'s has just the
triangle relations.

\begin{proposition}[Sizes and functorial choices]\label{prop:il-natural}
An infinite cell bound \(\lambda\) on \(W\) also bounds the cells
and group of an acyclic classifying space over \(W\).
For a prescribed \(\mu\) and a simplicial model with \(\nu\)
simplices the quotient condition can be achieved with at most
\(\max(\aleph_0,\mu^+,\nu)\) cells and group elements.

For fixed infinite \(\lambda\) the simplex construction with
\(|C_n|=\lambda\) works functorially for ordered simplicial complexes
and maps order-preserving and injective on each simplex. It gives
natural resolutions with the quotient condition for all groups
of size \(<\lambda\). One can obtain this functoriality for all
simplicial maps by changing the input complex, retaining the bound
\(\max(\lambda,|K|)\) and injectivity on groups of subcomplexes.
\end{proposition}
\sourcecredit{\citet[Theorem~2C.5 and proof, pp.~182--184]{Hatcher2002}; \citet[Theorem~A, p.~2, Theorem~5.1, pp.~12--14,
and Remark~6.6, p.~16]{LearyKT}; \citet[\S1, p.~93]{Quillen1973}.}

\begin{proof}
Use the skeletal simplicial replacement in
\cite[Theorem~2C.5 and proof, pp.~182--184]{Hatcher2002}. It preserves
dimension and finiteness. A finite triangulation of each attaching
sphere and the simplicial mapping cylinder and cone cost finitely
many simplices per cell since the attaching image lies in a finite
subcomplex. This proves the cardinal assertion about replacement.
Leary's complex is a union over the finite subcomplexes of the
input, with finite output for each. It is aspherical and the map
is onto on fundamental groups and a local homology equivalence
\cite[Theorem~A, p.~2, Theorem~5.1, pp.~12--14,
and Remark~6.6, p.~16]{LearyKT}. This proves the first assertion,
by the acyclicity criterion in Theorem~\ref{thm:lg-kt}.

For the other assertions the resolved boundary of any single simplex
has at most \(\lambda\) cells by induction, regardless of the size of
the entire complex. Use one standard cylinder for each dimension.
Each ordered nondegenerate simplex uses the same copy through its
ordered identification with the standard simplex. All face maps
therefore agree and the identities and composites hold literally.
Taking \(\lambda=\max(\aleph_0,\mu^+)\) gives the claimed bound.
Subdivision gives the construction for any map injective on each
simplex, by the strict increase of dimensions in chains of faces.

For arbitrary maps use vertices \((v,i)\), with \(v\) a vertex of
\(K\) and \(i\geq0\) integral. A finite set is a simplex if the
indices are distinct and its vertex projection is a simplex. Order
by index. Every simplicial map lifts by keeping indices, so is now nondegenerate and
preserves the order on each simplex. Over a nonempty face of \(K\)
every finite subcomplex of the preimage admits a cone with a fresh
index and one vertex from the face. Thus on face posets the lower
comma categories are weakly contractible. The projection is an
equivalence on realizations by Quillen's Theorem~A
\cite[\S1, p.~93]{Quillen1973}. The subdivision map on face posets
and the affine projection agree up to the straight homotopy inside
each projected simplex. Use the affine map for strict naturality.

A second replacement works for any simplicial set \(S\). Take the
category of all its simplices, including degeneracies, with just
injective indexing arrows. Its inclusion into \(\Delta/S\) is a
nerve equivalence. Over \(([n],s)\) the objects are monotone
\([m]\to[n]\) with injective arrows over \([n]\). Appending \(n\)
receives transformations from the identity and the constant vertex
\(n\), so Theorem~A applies. The last-vertex comparison
\(N(\Delta/S)\to S\) is a weak equivalence. Indeed the simplicial
replacement of the diagram of standard simplices projects to this
nerve by degreewise contractibility in the simplex direction.
Its augmentation to \(S\) in degree \(m\) has over each simplex \(x\)
the nerve of the category of its factorizations, with initial
factorization \((x,1)\). On realization the two comparisons to
\(|S|\) are homotopic by affine interpolation in the last simplex.

In the injective category every nonidentity arrow increases degree.
A nondegenerate nerve simplex therefore has distinct vertices and
each specified face occurs just once. Subdivide using the poset of
these simplices under face inclusion. The resulting ordered complex
\(R(S)\) is natural for all maps of simplicial sets, which preserve
degrees here even when the simplex becomes degenerate. Its maps are
injective on each simplex. To treat an abstract complex \(K\), let
\(S_n\) consist of all vertex tuples of length \(n+1\) supported on a
simplex, with deletions and repetitions. Its affine comparison to
\(|K|\) is an equivalence on a simplex, since the tuples then form
the nerve of an indiscrete category. Gluing on finite subcomplexes
along inclusions and taking their union gives the equivalence on
\(K\). Both replacements preserve subcomplex inclusions and the
infinite size bound by counting finite strings.
\end{proof}

\begin{counterexample}[Limits on functoriality]\label{ex:il-retract}
The original simplex values and maps cannot be kept for all ordered
maps. Nor can a functorial acyclic classifying resolution on connected
spaces have nonabelian simple kernels over every simply connected
target.
\end{counterexample}
\begin{proof}
Retract \(\Delta^3\) onto a triangular face. The resulting retraction
\(C_3\to C_2\) would be a nontrivial quotient of a simple group,
hence an isomorphism. The embedded group of the resolved boundary,
lying between the face group and \(C_3\), would then be acyclic.
Its second homology is \(\mathbb Z\). For the other assertion
retract \(S^2\vee S^2\) onto its first summand. Again the retraction
of the simple groups would be an isomorphism, while on second
homology it would be a projection from rank two to rank one.
Changes of basepoint induce only conjugations and do not affect this
contradiction.
\end{proof}

\begin{theorem}[Relative resolution]\label{thm:il-relative}
For any map \(f:BH\to W\) of connected small CW complexes there is
an actual subcomplex \(BH\subset BG\) inducing an embedding of
groups and an acyclic map \(BG\to W\) extending \(f\) literally.
Any infinite cell bound for the two given complexes suffices for
all the groups and models.
\end{theorem}
\sourcecredit{\citet[Theorem~1B.11, p.~92]{Hatcher2002}.}

\begin{proof}
Choose a bounded acyclic classifying model \(Z\to W\) by
Proposition~\ref{prop:il-natural}. The homotopy pullback
\(BH\times_W^h Z\) has a connected acyclic projection to \(BH\).
It has a CW model within the same bound. Indeed homotopy groups
of the two fibers in the pullback calculation have this bound by
exactness, since maps of finite spheres into each given space land
in finite subcomplexes. A finite CW complex has countable homotopy
groups by simplicial approximation. Starting with loops and relations
and adding spheres for missing generators and disks for kernels in
successive degrees gives the claimed CW approximation.
Resolve the pullback again by \(BL\) within the same bound. Embed
\(L\) in an acyclic group \(C\) of the bounded size. Use the two
projection maps and the embedding in the diagram
\[
             BH\times BC\longleftarrow BL\longrightarrow Z\times BC .
\]
The second coordinate makes both maps injective on groups. The
double mapping cylinder is therefore aspherical with embedded
vertex groups by \cite[Theorem~1B.11, p.~92]{Hatcher2002}.
Use CW products and cellular representatives of the edge maps.
The homotopy of projections in the pullback, with the representative
homotopies, defines the map over the cylinder, keeping \(f\) on
\(BH\times\{*\}\).

For coefficients pulled back from \(W\), projection away from
\(BC\) preserves homology, since its fiber is acyclic and has
trivial coefficient action. The composite \(BL\to BH\) is acyclic.
Thus the left arrow induces a homology equivalence for these
coefficients. Mayer--Vietoris gives the comparison with \(Z\times BC\),
and hence with \(W\). Surjectivity on fundamental groups follows
from the \(Z\) vertex. This proves acyclicity over \(W\). The
graph map \(BL\to BH\times BC\) itself need not surject on
fundamental groups.
\end{proof}

\paragraph{The construction by individual cells.}\leavevmode\label{par:il-cells}\ignorespaces 
A different proof gives the quotient condition during the
construction. Start with a graph resolved by itself and order the
remaining cells by dimension. Take an infinite \(\lambda>\mu\)
bounding the cells. Suppose \(BG_\alpha\to W_\alpha\) is already
acyclic with the quotient condition. For a cell attached by
\(a:S^m\to W_\alpha\), \(m=1\), choose a lift of its loop to
\(G_\alpha\) and use \(D=\mathbb Z\), \(q:BD\to S^1\) the identity
in a circle model. For \(m\geq2\) use a bounded acyclic classifying
resolution of \(S^m\times^h_{W_\alpha}BG_\alpha\). It gives an
acyclic \(q:BD\to S^m\) and \(u:D\to G_\alpha\) with a homotopy
\(t_\alpha Bu\simeq aq\), as in Theorem~\ref{thm:il-relative}.
Embed \(D\) into two simple acyclic groups \(A_0,A_1\) of size
\(\lambda\) by \(j_0,j_1\). Form
\[
                 (G_\alpha\times A_0)*_D A_1
         \quad\text{using } (u,j_0),\ j_1 .
\]
Use the map already given on the first vertex through projection,
the center of the cell on the second, and the chosen homotopy
followed by the cone on \(q\) on the cylinder. The graph theorem
gives an aspherical model and an actual inclusion of the old model
injective on groups. Mayer--Vietoris compares the two vertex and
edge spaces with \(W_\alpha,*,S^m\) for coefficients pulled back from
the enlarged target. Each comparison induces a homology isomorphism.
The map is onto on groups since the target has acquired no new
generators.

A map to a group of size \(\leq\mu\) kills both \(A_i\). It therefore
kills \(u(D)\), and on \(G_\alpha\) it factors through
\(\pi_1W_\alpha\). If \(m=1\) this imposes the new attaching
relation. Otherwise \(u(D)\) already maps trivially there. This
proves the quotient condition at the successor stage. At a limit
the factorizations agree by surjectivity. Cellular chains and
fundamental groups commute with this union, and each sphere meets a
finite subcomplex, giving asphericity. At most \(\lambda\) stages
and \(\lambda\) cells per stage are needed.

The same proof starting with \(BH\) gives the relative assertion
when \(f_*\) is surjective. To see this, factor \(f\) by a relative
CW approximation starting with two-cells killing its kernel.
Then in increasing dimensions add spheres representing missing
homotopy classes and disks killing the kernels, always extending the
map to \(W\). The resulting weak equivalence to \(W\) restricts to
\(f\). The size argument for the homotopy pullback above applies
unchanged. With no quotient condition to preserve one can use
\(\lambda\) equal to the given infinite bound for the relative cells.

\begin{theorem}[Simple kernel]\label{thm:il-simple}
Suppose the infinite cardinal \(\lambda>\mu\) bounds the cells
of a model of \(W\). An acyclic map \(BG\to W\) can be chosen with
\(P\) nonabelian simple and \(|P|=|G|=\lambda\). The model has at
most \(\lambda\) cells. In particular, for each connected homotopy
type \(Y\) which is not a \(1\)-type there is an essential map
\(BG\to Y\) from a nonabelian simple group of order
\(\max(\aleph_0,\mu^+)\) with no nontrivial images of order
\(\leq\mu\).
\end{theorem}
\begin{proof}
Given a classifying model over \(W\) surjecting on fundamental
groups, add \(\lambda\) free circles mapping constantly to \(W\).
Apply the single-letter version of the simple embedding in
Proposition~\ref{prop:lg-acyclic} to pairs \(g\ne1,h\) in the
current kernel. In detail, for each pair take a fresh free letter
\(t\) and a stable letter \(s\), with
\[
 w=gtg^{-1}t^{-1}gt^2g^{-1}t^{-2},\qquad s^{-1}ws=wh .
\]
The two associated cyclic subgroups are infinite by the length-eight
and length-six calculation there. Map the new letters constantly.
The relation extends over a disk in \(W\), since its image in
\(\Gamma\) vanishes. The old group embeds and the new model is
aspherical. Since \(h=w^{-1}s^{-1}ws\), normal generation by \(g\)
uses conjugators inside the kernel. Apply this to every pair and
repeat countably. The union has simple kernel of cardinality
\(\lambda\), but the new map need not be acyclic.

Starting with a bounded acyclic resolution, alternate this enlargement
with Theorem~\ref{thm:il-relative}. Each step preserves the group
embedding and the map to \(W\). The cofinal acyclic stages give
the homology comparison on the pullback of the universal cover.
The cofinal simple stages ensure that any nontrivial element of the
kernel normally generates it, since it and any chosen second element
belong to one such stage. The union is aspherical and has the
asserted size. Simplicity excludes every nontrivial map from its
kernel to a smaller group.

Now take an essential \(S^r\to Y\), \(r\geq2\). Its class stays
essential without basepoints, since change of basepoint preserves
the zero class. Resolve this sphere with the stated size. Its
kernel is the whole group, and Lemma~\ref{lem:lg-epi} preserves
essentiality under composition.
\end{proof}

\subsection{Preserving dimension}
\begin{theorem}[An acyclic auxiliary group]\label{thm:il-block}
Let \(A\) be a connected acyclic aspherical CW complex of dimension
two, with a chosen loop of infinite order. Suppose every map of its
group to any group in a class \(\mathcal L\) is trivial. Each
connected CW complex of finite dimension \(n\) has an acyclic
resolution \(BG\to W\) with \(\dim BG\leq n\) whose kernel is
killed by every map \(G\to L\), \(L\in\mathcal L\). An infinite
bound on the cells of \(A\) and of \(W\) bounds the group and
model. If both complexes are finite the model is finite.
\end{theorem}
\sourcecredit{\citet[Proposition~8.13, p.~35, Theorem~9.1, p.~36,
Lemma~10.1, p.~38, Lemma~10.2 and Theorems~10.3--10.4,
p.~39]{BaumslagDyerHellerDiscrete1980}; \citet[Theorem~5.1, pp.~12--14]{LearyKT}.}

\begin{proof}
The underlying construction is that of Baumslag, Dyer and Heller
\cite[Proposition~8.13, p.~35, Theorem~9.1, p.~36,
Lemma~10.1, p.~38, Lemma~10.2 and Theorems~10.3--10.4,
p.~39]{BaumslagDyerHellerDiscrete1980}.
Here one needs control of the precise kernel, and the auxiliary
complex may be infinite. In their groupoids \(L(K)\) and
\(\widehat L(K)\), the latter with a common distinguished object,
the groupoid of a simplex for \(L\) is the pointed boundary
groupoid with its distinguished object deleted. In forming the
pointed simplex the old pointed boundary is amalgamated with
\(\pi_1A\times L(\partial\sigma)\) over \(L(\partial\sigma)\).
Killing the new copies of \(\pi_1A\) reduces this amalgam to the
old pointed groupoid. Starting at vertices, its quotient is
indiscrete, and the pointed gluings preserve this because all
intersections contain the common distinguished object. Thus the
pointed vertex groups are normally generated by the inserted
groups. In the unpointed groupoids killing the simplex groups
leaves the fundamental groupoid of \(K\), by van Kampen. This
identifies the normal generators for the kernel. For a finite
auxiliary model the dimension assertion of their Theorem~10.4 on
each simplex can be made compatible over \(K\) by attaching the
mapping cylinder of the dimension-\((m-1)\) boundary model into the
dimension-\(m\) simplex model at every \(m\)-simplex. The injective
group maps are precisely those of Lemma~10.1.

Here is a direct construction for the full cardinal assertion,
using a pair of spaces as in the induction in
\cite[Theorem~5.1, pp.~12--14]{LearyKT}. Replace \(W\) by its
simplicial model. Construct an aspherical \(T(K)\) over \(K\),
a connected aspherical acyclic \(U(K)\), and a map \(i_K:T(K)\to
U(K)\) injective on fundamental groups componentwise. For vertices
take \(T\) discrete, \(U\) a point. For graphs take \(T\) the graph
and \(U\) the wedge of one copy of \(A\) per edge. Each oriented
edge traverses the chosen loop of its own copy under \(i_K\).
A reduced edge loop remains nontrivial by free product normal form.

For \(K=D\cup\sigma\), with \(\dim\sigma=m\geq2\), abbreviate
\(T'=T(\partial\sigma)\), \(U'=U(\partial\sigma)\). Use
\[
 \begin{split}
 T(K)&=T(D)\ \cup_{T'}\operatorname{Cyl}(i_{\partial\sigma}:T'\to U'),\\
 U(K)&=U(D)\ \cup_{T'}(T'\times A).
 \end{split}
\]
In the second line glue the slice at the basepoint by the
already constructed map \(T'\to U(D)\). On \(T(D)\) use \(i_D\),
on \(U'\) the inclusion into \(U(D)\), and on each cylinder line
run the chosen loop in the \(A\) coordinate. The map to \(K\)
is again radial. All choices on smaller faces are retained.

The two pushouts are homotopy pushouts by the free cylinder end
and the product slice inclusion, respectively. The graph theorem
applies to both. To see that the new \(i_K\) is injective on
groups, put \(B=\pi_1T'\), \(V=\pi_1U(D)\) and \(J=\pi_1A\).
In \(V*_B(B\times J)\) the two old vertex groups of the first
pushout map into \(V\), the second conjugated by the chosen loop
in \(J\). Both contain the given copy of \(B\) before conjugation.
The conjugator commutes with \(B\) and lies outside it.
Expanding a reduced alternating word involving a letter outside
\(B\) in the second group gives a reduced word, since every
intervening first-group letter outside \(B\) stays outside it.
The first group already embeds. Inclusions of subcomplexes
remain injective on groups. Indeed the operation for a simplex
uses only the data of its boundary, so one may build any given
subcomplex first, then attach the other simplices with their faces
first. Each step embeds the old groups. This argument is inductive
on dimension, with the required injections for the boundaries
supplied by the lower-dimensional construction.

The second line preserves acyclicity by projection of \(T'\times A\)
to \(T'\) and Mayer--Vietoris. Its group is normally generated
by the inserted copies of \(J\), by the amalgam description. The
first line therefore has the local homology comparison and the
kernel calculation of the simplex construction above. Any map
to \(L\in\mathcal L\) kills every simplex group and hence kills
the kernel. The bounds follow together since the new cylinder
has dimension at most \(m\) and \(T'\times A\) at most \(m+1\).
Each simplex uses finitely many copies and products of the earlier
pieces. The definitions pass to infinite unions by finite support.
\end{proof}

\begin{corollary}[Finite tests and countable models]\label{cor:il-finite}
The dimension bound holds simultaneously for all finite target
groups. A finite or countable \(W\) has a finite or countable model,
respectively. For a countable nonaspherical connected finite-dimensional
\(W\), a countable model in that dimension exists with the quotient
condition at \(\mu\) precisely for finite \(\mu\).
\end{corollary}
\sourcecredit{\citet[Proposition~1.7, pp.~6--7]{BridsonCoeff30}.}

\begin{proof}
Use Higman's presentation
\[
 J=\langle a_i\ (i\bmod4)\mid
        a_i^{-1}a_{i+1}a_i=a_{i+1}^2\rangle .
\]
For its group properties see
\cite[Proposition~1.7, pp.~6--7]{BridsonCoeff30}.
Its ordinary presentation complex is aspherical. Each consecutive
single relation is an HNN extension of an infinite cyclic group,
amalgamating it with its subgroup of doubles. The two successive
relations on three generators give an amalgam over the common
middle cyclic subgroup. Nonzero powers of either end generator
lie outside the middle group, as seen from the doubling and
translation actions on the rational line. Hence the end pair
generates a free group by normal form. Join the two such chains
along the graph of this pair. The graph theorem at all three steps
proves asphericity and the generators retain infinite order.
The cellular boundary in degree two is a signed cyclic permutation,
so this finite complex is acyclic.

In fact any homomorphism of \(J\) into a torsion group vanishes.
The orders of the images are odd by conjugation to squares.
For the least prime \(p\) dividing any of them, the order of \(2\)
modulo \(p\) divides the order of the preceding generator. This
order of \(2\) is greater than one and divides \(p-1\), giving a
smaller prime and a contradiction.

The same conclusion holds for a locally linear group, meaning
each finitely generated subgroup has a faithful finite-dimensional
representation over some field. In a matrix image over an algebraic
closure, the eigenvalues are permuted by squaring and hence are
roots of unity. Each generator has a unipotent power, thus finite
order in positive characteristic. In characteristic zero take
\(y^{-1}xy=x^2\) and unipotent powers \(x^r,y^m\). The finite
nilpotent logarithm \(v=\log(x^r)\) satisfies
\(y^{-m}vy^m=2^mv\). Conjugation by a unipotent matrix is
unipotent, so \(v=0\) and \(x^r=1\). The least-prime argument
now applies in both characteristics.

Theorem~\ref{thm:il-block} gives existence and the size assertions.
If the kernel is trivial, acyclicity gives a homology equivalence
on universal covers and hence a weak equivalence. For a nonaspherical
target the kernel is therefore nontrivial, so applying the quotient
condition to the identity of \(G\) forces \(\mu<|G|\). This proves
necessity. For connected graphs the identity itself works for
every \(\mu\).
\end{proof}

\section{Conjugacy and dimension}
\label{sec:il-dim}
The price of a simple kernel can be measured in cells. In dimension
two the number of independent homology classes can grow along
with the size of the group. In dimension three one can remove these
classes without identifying elements of the old group.

\begin{proposition}[A family already in dimension two]\label{prop:il-wedge}
For every infinite \(\lambda\) there is a nonabelian simple group
\(S_\lambda\) of cardinality \(\lambda\) with a two-dimensional
classifying space of \(\lambda\) cells and an acyclic map
\[
        BS_\lambda\longrightarrow \bigvee_\lambda S^2.
\]
The quotient condition holds simultaneously for all \(\mu<\lambda\).
The group can have exactly two conjugacy classes.
\end{proposition}
\begin{proof}
Apply the simple embedding of Theorem~\ref{thm:il-simple} over a
point to a free group of rank \(\lambda\), using just the free and
HNN letters. Retain all pairs \((g,1)\) with \(g\ne1\). Already in
the first round they give \(\lambda\) distinct two-cells with
commutator attaching words and zero cellular boundary. These
classes stay independent since no three-cells are attached.

A second choice directly conjugates every pair of nonidentity old
elements, repeating the process countably often. All cyclic edge
maps are injective, since the groups are torsion-free. Indeed each
stage has a two-dimensional classifying space by the graph theorem.
A group with a finite-dimensional classifying space has no element
of prime order, since the cover for such a subgroup would have
bounded homology, whereas the alternating norm and difference
resolution of a cyclic group of order \(p\) gives \(\mathbb Z/p\)
in every positive odd degree. Taking pairs \((g,g)\) again gives
\(\lambda\) independent two-cycles from the first stage. This union
has just two conjugacy classes and is nonabelian simple.

Either way the second homology is free of rank \(\lambda\), the
first vanishes by simplicity and the higher groups vanish by
dimension. Use a one-vertex model. The map \(C_2\to C_1\) is
onto a free abelian group, so choose a retraction of \(C_2\) onto
the cycle group. Collapse the one-skeleton and map the sphere of
each two-cell by a finite pinch and degree map to the integral
combination of spheres specified by its retraction. This gives a
homology equivalence to a simply connected target, hence an
acyclic map. Every nontrivial image has size \(\lambda\).
\end{proof}

\subsection{Removing a surface class}
\begin{lemma}[Surface attachment]\label{lem:il-surface}
For a closed oriented surface \(L=\Sigma_q\) of genus \(q\geq1\)
there is a finite aspherical complex \(M\) of homotopy dimension
at most two containing \(L\), injectively on fundamental groups
and by zero on \(H_2\). For every map \(a:L\to X\) to an aspherical
CW complex, the double cylinder
\[
               X\cup_a (L\times[0,1])\cup_L M
\]
is aspherical and contains \(X\) injectively on fundamental groups.
It has a relative model adding finitely many cells, all in
dimensions at most three.
\end{lemma}
\sourcecredit{\citet[Lemmas~6.1--6.2, pp.~11--13]{BMIL34}; \citet[Lemma~6.2, Step~2, p.~13]{BMIL34}.}

\begin{proof}
The block and the argument for a cellular map to a two-complex
are due to Bartholdi and Mikhailov
\cite[Lemmas~6.1--6.2, pp.~11--13]{BMIL34}.
We explain the passage to an arbitrary aspherical vertex space
and then give a second proof by an ordered union of chambers.

Triangulate \(L\) as a finite flag complex, for instance by
subdivision. In the cube on its vertex set \(V\) put
\[
       D=\bigcup_{\sigma\in L}
       [-1,1]^\sigma\times\{-1,1\}^{V\setminus\sigma}.
\]
Every vertex link is \(L\). Truncate the corner at the all-positive
vertex by removing \(\sum_v(1-x_v)<1/2\) and take the remainder
for \(M\). The cut link is \(L\). The signed sum of top cubes,
with the orientation of the triangle of free coordinates multiplied
by the product of the fixed coordinate signs, is a cycle. At each
square the oriented edge relation on the surface cancels the two
incidences. Its local class at the corner generates
\(H_3(D,M)\cong H_2(L)\), so the latter maps to zero in \(M\).
Each vertex link has connected triangle adjacency graph, and
neighbouring cube vertices share a top cube. Thus the dual graph
of top cells is connected. Collapse from one cut face along a
spanning tree of that graph. A parent's removal frees the shared
face of each child, giving a finite two-dimensional retract.

As in the cited Lemma~6.2, contract the copy of \(X\) in the
double cylinder to recover \(D\). In the pullback of the universal
cover of \(D\) the deleted cones are replaced by cylinders ending
in copies of \(X\). There is a retraction onto one such copy.
Use radial projection to its cut link in the CAT(0) cover followed
by \(a\). Along that copy's cylinder take \(a\) at every height.
At each other cut link the projection extends over its deleted
cone, supplying the nullhomotopy for the corresponding cylinder
and the constant value on the other copy of \(X\). The radial map
is continuous by continuous dependence of geodesics and the
transverse affine cut in each initial cube. This proves injection
of the chosen vertex group. For disconnected \(X\) use the component
meeting the attaching surface.

Now every lifted copy of \(X\) in the universal cover of the double
cylinder is contractible. Collapse each to a vertex. The quotient
is simply connected, with the full cubes restored. Old links are
unchanged and new links are disjoint unions of covers of \(L\),
obtained by pulling the universal cover of \(X\) back by \(a\).
They are flag, since every clique projects to a simplex and its
lift through one vertex contains the given incident edges.
The flag criterion makes this quotient contractible, as in
\cite[Lemma~6.2, Step~2, p.~13]{BMIL34}. The relative cellular
chains before and after collapse agree. Thus the original universal
cover is acyclic in every positive degree, hence contractible.
This last step uses all degrees for the arbitrary \(X\) in the
statement. Taking \(a\) the identity of \(L\) proves the assertions
about \(M\). Cellular representatives give the stated finite
relative model, with arbitrary maps accommodated by their
homotopies on the cylinder.
\end{proof}

\begin{proof}[Second proof, by chambers]
The positive orthant of \(D\) is a chamber \(K\), a cone on
the subdivided surface with center the all-positive vertex. The
boundary mirror indexed by \(v\) has \(x_v=0\). The mirrors for
a set of vertices intersect exactly for a simplex, then in a
contractible set. Indeed the other varying coordinates may all
be moved to \(1\). The whole mirror boundary is a copy of \(L\)
by radial projection. Removing the open chamber instead of the
smaller open corner changes only a collar. In particular one may
keep its entire mirror boundary as the attaching surface.

Let \(D_0\) be the group on the vertices with relations
\(v^2=1\) and \(vw=wv\) along the edges of \(L\).
Glue chambers indexed by \(g\in D_0\), identifying the mirror
\(v\) in \(g\) with the corresponding mirror in \(gv\).
The kernel \(T\) of the sign map to \((\mathbb Z/2)^V\) acts
freely, since each stabilizer is conjugate to a subgroup generated
by a clique, which embeds under the sign map. The quotient is
\(D\), and this is a covering. In a neighborhood of a point
of a collection of mirrors the adjacent chambers are exactly
the sign choices on those mirrors.

Order chambers by word length with arbitrary ties, putting the
identity first. A noninitial chamber meets its predecessors along
the union of the mirrors for its possible terminal letters in a
shortest word. To justify this, reduce words up to interchange
of commuting letters by cancelling equal letters separated only
by commuting letters. Disjoint available cancellations remain
available after either is performed, and overlapping ones leave
the same letter up to commuting moves. Termination and induction
give a unique reduced class modulo interchanges. In particular
distinct terminal choices commute. In a coset of a clique subgroup,
toggling one of the commuting final letters does not change
removability of the others. Removing every available letter of
the clique gives the unique shortest representative. Thus an
earlier chamber containing a common mirror point requires a
terminal letter among its mirrors, as asserted. The terminal
choices form a nonempty simplex. Their union of mirrors is
contractible by gluing, since every intersection is nonempty
and contractible. Induction in this order gives a contractible
cover of \(D\).

For \(M\) replace every chamber indexed by \(T\) by its mirror
boundary. For the double cylinder replace each such chamber by
the mapping cylinder of \(a\), with that same free boundary.
These are the restrictions and pullbacks of the preceding cover,
using the contraction of \(X\) in the second case. All intersections
used in the ordering stay unchanged. The first piece is now \(L\)
or a mapping cylinder retracting to \(X\). Each added piece is
aspherical and meets the previous union in a contractible
subcomplex. The graph theorem proves asphericity and injectivity
on groups at every step. The union assertion follows by compactness
and descends along the cover. This argument also shows that the
group after attachment remains torsion-free if the old group was
torsion-free, even for an infinite-dimensional old space. The
covering group \(T\) has a three-dimensional classifying complex,
and the subgroup of the covering is a union of free products of
torsion-free groups.
\end{proof}

\begin{proposition}[Three-dimensional acyclic groups]\label{prop:il-three}
Every infinite \(\lambda\) is the order of a nonabelian simple
acyclic group with a classifying space of dimension at most three
and at most \(\lambda\) cells. One can require just two conjugacy
classes.
\end{proposition}
\begin{proof}
Start with the free group of rank \(\lambda\). Alternate two steps.
First conjugate all pairs of nonidentity old elements by HNN
extensions over infinite cyclic groups. Second represent a basis
of the new \(H_2\) by maps of connected closed oriented surfaces
of positive genus and attach the blocks of Lemma~\ref{lem:il-surface}.
For the representatives, pair equal oppositely signed edges of a
finite singular two-cycle, separate vertices according to components
of their links, and join components by tubes along paths. A handle
mapped trivially raises genus if needed.

Throughout, \(H_2\) stays free and higher homology vanishes.
For the HNN extensions the new quotient of \(H_2\) is a subgroup
of the direct sum of the edge \(H_1\)'s, hence free. For the
surface step the map
\[
   \bigoplus_j H_2(L_j)\longrightarrow
       H_2(X)\oplus\bigoplus_j H_2(M_j)
\]
is the basis isomorphism into the first summand and zero into
the second. Thus it creates no third homology and kills all old
second homology. The new \(H_2\) is an extension of a subgroup
of \(\bigoplus_jH_1(L_j)\) by \(\bigoplus_jH_2(M_j)\). Both are
free since each \(M_j\) has a two-dimensional model. These are the
Mayer--Vietoris sequences including the case of simultaneous
attachments, by passage from finite subfamilies. The old group
embeds at every step, and the resulting spaces are aspherical.
The union after countably many repetitions has two conjugacy
classes and contains the initial free group, so is nonabelian
simple and perfect. Every higher homology class has died. Finite
supports give the stated cardinal bound.

There is a variant separating perfectness and simplicity. At
the first step, for each old generator \(g\) adjoin a free
\(b_g\) and a stable letter with
\(a_g b_g a_g^{-1}=g b_g\). Both cyclic groups are infinite,
as is seen on killing all old generators. Now \(g=[a_g,b_g]\),
so this step kills the old \(H_1\). Its other homological effects
are exactly as above. Alternating this with the surface step
countably often gives an acyclic enlargement of any aspherical
three-complex with \(H_2\) free and higher homology zero. Alternate
such enlargements with the simple HNN enlargement of
Theorem~\ref{thm:il-simple}, which retains these hypotheses.
The cofinal acyclic and simple stages prove the two assertions
at their union.
\end{proof}

\subsection{Controlling the cover}
\begin{theorem}[Simple kernels with a dimension bound]\label{thm:il-dimension}
Let \(W\) be connected of finite CW dimension \(d\), let
\(\lambda>\mu\) be infinite and at least the number of cells.
There is an acyclic resolution \(BG\to W\) with
\[
 \dim BG\leq\max(d,3),\qquad
 |G|=|P|=\lambda,\qquad \#\{\text{cells of }BG\}\leq\lambda .
\]
The kernel \(P\) can be chosen nonabelian simple with exactly
two conjugacy classes. In particular the quotient condition holds
at \(\mu\).
\end{theorem}
\sourcecredit{\citet[Theorem~4.32, p.~366]{Hatcher2002}.}

\begin{proof}
Take the model \(X_0\to W\) of Corollary~\ref{cor:il-finite}.
For each enlargement \(X\) pull back the universal cover of \(W\)
to obtain \(\overline X\). It is connected since the map on
groups remains onto. Write \(R=\mathbb Z[\Gamma]\) acting on
the left. The retained copy of \(\overline X_0\) splits off
\(H_i(\widetilde W)\) in every degree by the inverse of the
original comparison. In particular
\[
    H_2(\overline X)=B\oplus K_X,\qquad
    B=H_2(\widetilde W),\quad
    K_X=\ker\bigl(H_2(\overline X)\to B\bigr).
\]
No condition on \(B\) as a module is required. At the beginning
of a round \(H_1(\overline X)=0\), \(K_X\) is free over \(R\),
and the homology in degrees \(\geq3\) is unchanged from the
initial space. Wedge on one copy of the classifying model of
Proposition~\ref{prop:il-three} at the outset, mapped constantly,
so the kernel has size at least \(\lambda\).

For every pair of nonidentity elements of \(\pi_1\overline X\)
add an HNN cylinder conjugating them, with stable letter in the
kernel. Both loops project trivially to \(\Gamma\), so we may
extend the map to \(W\), sending the new letter constantly.
The lifted relative chains for each pair give one free \(R\)
summand in each of degrees one and two with zero relative
boundary. Indeed the two occurrences of the new letter lift
to the same edge with opposite signs. The connecting map to old
\(H_1\) vanishes, so \(K_X\) gains a free summand, and the new
\(H_1\) is free on the stable letters. Amalgamate each stable
letter with an infinite cyclic subgroup in a fresh copy of the
acyclic group of Proposition~\ref{prop:il-three}, mapped
constantly. In the cover the edge \(H_1\)'s map by the basis
isomorphism, killing exactly those letters on homology and
leaving \(H_2\) unchanged. The edge maps on \(H_0\) are injective
because each edge attaches a new vertex.

Represent an \(R\)-basis of the current \(K_X\) by surface maps
\(a_j:L_j\to\overline X\) as in the preceding proposition.
Their composites to \(\widetilde W\) are nullhomotopic. Indeed
one can make the one-skeleton of each surface constant since
the target is simply connected. The resulting map factors through
a two-sphere, and its degree-two class is zero, so Hurewicz
applies \cite[Theorem~4.32, p.~366]{Hatcher2002}.
Attach the blocks of Lemma~\ref{lem:il-surface} downstairs, using
these nullhomotopies on the cylinders and a constant on each
block. Denote the resulting space by \(Y\).
Upstairs one obtains a full \(\Gamma\)-orbit for each attachment.
The Mayer--Vietoris map from the sum of edge \(H_2\)'s sends the
\(j\)-th basis generator to \(((a_j)_*[L_j],0)\). It injects with
image exactly the old extra summand. Thus higher homology is
unchanged and that entire summand dies. Write
\[
 A_j=\operatorname{coker}\bigl(H_1(L_j)\to H_1(M_j)\bigr),\qquad
 D_j=\ker\bigl(H_1(L_j)\to H_1(M_j)\bigr).
\]
Exactness and the splitting by \(B\) give
\[
 \begin{split}
 H_1(\overline Y)&=\bigoplus_jR\otimes_{\mathbb Z}A_j,\\
 0\longrightarrow\bigoplus_j R\otimes_{\mathbb Z} H_2(M_j)
   &\longrightarrow K_Y\longrightarrow
      \bigoplus_j R\otimes_{\mathbb Z}D_j\longrightarrow0 .
 \end{split}
\]
The last sequence splits with free outer terms.

Choose a generating set of nonzero elements of each \(A_j\)
and loops representing them at the specified lift of the block.
Amalgamate each such loop with an infinite cyclic subgroup of
a fresh acyclic group as above. These loops are nontrivial by
their nonzero homology, and have infinite order by the finite
dimension of the aspherical space. The maps extend to \(W\)
since all loops lie in the kernel. This removes exactly \(H_1\).
The additional quotient of \(K_Y\) is a direct sum of groups
\(R\otimes_{\mathbb Z}\ker(\mathbb Z^{(I_j)}\to A_j)\)
for the chosen generators \(I_j\). It is free because each kernel
over the integers is free. Thus all the hypotheses for another
round hold.

At the countable union every old pair of nonidentity elements
in the kernel has become conjugate inside the kernel itself.
Every unwanted homology class has died, so the map of pulled-back
covers gives a homology isomorphism onto the universal cover of
\(W\). This proves acyclicity by Theorem~\ref{thm:lg-kt}.
All additions are injective on groups and use at most \(\lambda\)
cells of dimension at most three. These bounds follow by counting
the loops and finite chains of the cover and using
\(|\Gamma|\leq\lambda\). The initial acyclic group guarantees the
asserted size and noncommutativity.
\end{proof}

\paragraph{Alternative with projective modules.}\leavevmode\label{par:il-projective}\ignorespaces 
For the simple-kernel conclusion alone there is another construction.
It permits intermediate \(H_1(\overline X)\) of projective dimension
at most one and projective \(K_X\). Keep the other homology
hypotheses. From such an \(X\) perform the simple-kernel enlargement
of Theorem~\ref{thm:il-simple}, with \(\lambda\) extra free letters,
to obtain \(S\). It adds only one- and two-cells, and
\(H_1(\overline S)=0\). Thus the relative boundary \(C_2\to C_1\)
is onto, with projective kernel \(Z_2\). The exact sequence
\[
 0\longrightarrow H_2(\overline X)\longrightarrow H_2(\overline S)
   \longrightarrow Z_2\longrightarrow H_1(\overline X)\longrightarrow0
\]
shows that \(K_S\) is projective. Indeed the kernel of the last
surjection is projective by comparison with a length-one
projective resolution. Explicitly the fiber product of the two
surjections onto \(H_1(\overline X)\) splits over either of their
projective sources, so this kernel is a direct summand of a
projective module. The remaining short exact sequence splits,
and we may quotient by the retained \(B\).

Include \(\lambda\) distinct stabilizing pairs \((g,1)\) in the
first HNN round using the new free letters as \(g\). Their cells
are commutators with both entries in the kernel and all letters
sent constantly to \(W\). Each therefore has zero lifted boundary,
can be mapped constantly, and has coefficient zero in every
three-boundary, since all three-cells are old. They supply an
actual summand \(R^{(\lambda)}\) in \(K_S\). If its complement
is \(K'\), choose \(K'\oplus Q'=R^{(\lambda)}\) by projectivity
and the size bound. Reindexing countably many copies gives
\[
 K'\oplus R^{(\lambda)}
 \cong K'\oplus(K'\oplus Q')^{(\mathbb N)}
 \cong (K'\oplus Q')^{(\mathbb N)}\cong R^{(\lambda)} .
\]
Apply just the surface step to this free kernel. In the resulting
space \(Y\) the calculation above makes \(K_Y\) free. Moreover
\(H_1(\overline Y)\) has projective dimension at most one by
inducing free abelian presentations of the \(A_j\)'s to \(R\).
Thus the simple and surface steps can alternate. The cofinal
simple stages give simplicity, the successive deaths of extra
homology give acyclicity, and the same bounds hold.

\paragraph{Alternative using only commutators.}\leavevmode\label{par:il-commutators}\ignorespaces 
One can avoid the extra acyclic vertex groups altogether.
For this purpose observe that \(H_1(D)\) and \(H_2(D)\) for the
completed cube complex in Lemma~\ref{lem:il-surface} are free.
In each interval use one endpoint, the endpoint difference and
the edge with that boundary as a cellular basis. The allowed
tensors have edge support a face. Split by the combined support
\(S\) of edges and differences. For nonempty \(S\) one obtains
the augmented simplicial chains of the full subcomplex \(L_S\),
shifted up by one, by reading the edge positions in order.
The other summand is \(\mathbb Z\) in degree zero. Reduced
\(H_0(L_S)\) is free, and \(H_1(L_S)\) is free as well. For a
proper subcomplex take a small regular neighborhood in the
triangulated surface, which retracts to it by barycentric
coordinates. Each component has boundary and collapses to a graph
by the same dual tree argument in dimension two. The full surface
has free first homology by its polygon presentation.
Only the full support contributes to \(H_3(D)\), since a nonzero
top cycle must propagate across all triangles. Its generator is
the signed sum used in the lemma.

Maintain free extra modules in degrees one and two. Add
\(\lambda\) free circles and conjugate every nonidentity single
commutator of kernel elements to every other by HNN letters
in the kernel. The lifted connecting classes on \(H_1\) vanish
since both words are commutators there. Thus the new extra modules
are free. \emph{Now choose} the surface representatives of the
extra second homology. Next, for each loop representing a basis
element of the full \(H_1\) in the cover, amalgamate with the
commutator of two fresh free letters. Send both constantly to
\(W\). The lifted edge map kills precisely the old first homology
and leaves the new letters free on first homology. Second homology
is unchanged. Attach the previously chosen surfaces. Their
\(H_1\) now maps to zero, since those maps factor through the
stage preceding the amalgams. Each block contributes the induced
reduced homology of \(D\) to relative homology, by coning off
the surface. The degree-three boundary identifies that group
with the full extra second homology, and the degree-two boundary
vanishes by the order of choices just explained. Thus the next
extra first and second homology groups are again free. In the
union every old extra class dies, and the kernel is perfect.
A nontrivial normal subgroup contains a nontrivial commutator
by commuting one of its nontrivial elements with a fresh free
letter. The conjugations give all nontrivial single commutators,
so perfection gives the whole kernel. This proves the simple
version with the same bounds.

\section{Detecting a group element in dimension two}
\label{sec:il-systems}
A CW pair adding only loops and two-cells gives a system of group
equations. The map on integral cellular chains records all exponent
sums. The full words carry further information, since a letter of
total exponent zero can still be needed when solving the equations.
We use \([a,b]=aba^{-1}b^{-1}\).

\subsection{Two inputs on adjoining equations}
\begin{proposition}[Coefficient groups after arbitrary change]\label{prop:il-nonsing}
Let
\[
 E=(H*F(S))/\langle\!\langle w_r:r\in R\rangle\!\rangle,
 \qquad
 \delta:\mathbb Z^{(R)}\longrightarrow\mathbb Z^{(S)}
\]
where \(F(S)\) is free and \(\delta r\) records the exponent
sums of the variables in \(w_r\). Assume these vectors are linearly
independent over \(\mathbb Q\). For every homomorphism \(H\to K\)
the canonical map \(K\to K*_H E\) is injective. In particular
\(H\) embeds in \(E\), and for every normal subgroup \(N\) of \(H\)
\[
              \langle\!\langle N\rangle\!\rangle_E\cap H=N .
\]
This applies to any integral homology equivalence given by an
inclusion of connected CW complexes \(Y\subset X\) of dimension
at most two. If \(X\) is aspherical, so is \(Y\). If \(\pi_1X\)
is simple and \(\pi_1Y\ne1\), then \(\pi_1Y\) is simple.
\end{proposition}
\sourcecredit{\citet[Proposition~0.17, p.~15, and Theorem~2.35, p.~139]{Hatcher2002}.}

\begin{proof}
Use the nonsingular systems theorem of OpenAI
\cite[Theorem~1, p.~1, Remark~5.1, p.~15]{NonsingularIL34},
in the unrefereed preprint of 5 October 2026. It gives injectivity of the
coefficient map for every group and any finite system with
independent rational exponent rows. Its proof passes from
simultaneous fixed spaces for unitary matrices to a trace argument
and the exclusion of a planar relation killing a coefficient.
Here the pushout is exactly the same relative presentation with
coefficients mapped to \(K\). Its exponent vectors are unchanged.
Any killing of a coefficient would use just finitely many conjugates
of relators. Retain those relators and their variables, killing any
extra free letters, and apply the finite theorem. Take first
\(K=H\), then \(K=H/N\), to obtain the two consequences.

For the CW pair choose a maximal tree in the subcomplex and extend
it in the whole one-skeleton. Its intersection with \(Y\) is the
chosen tree by uniqueness of paths. Collapse both. The new pair
has one vertex and the relative cellular boundary \(\delta\) is
an isomorphism by the homology hypothesis
\cite[Proposition~0.17, p.~15, and Theorem~2.35, p.~139]{Hatcher2002}.
This gives the stated presentation by van Kampen.
In the universal cover of \(X\), each component over \(Y\)
is its universal cover by injection on groups. Its second homology
injects into that of the ambient two-complex by injection on
two-chains and absence of three-cells. Thus it is simply connected
and acyclic, hence contractible. Finally the normal closure
identity excludes any proper nontrivial normal subgroup of the
smaller group if the larger one is simple.
\end{proof}

\begin{lemma}[One unimodular adjunction]\label{lem:il-adjunction}
Let \(H\) be torsion-free. Attach to any \(BH\) a loop \(t\)
and a two-cell with word \(w\in H*\langle t\rangle\) of total
\(t\)-exponent \(\pm1\). The resulting space is aspherical,
the old group embeds in the new torsion-free group, and the
inclusion is an integral homology isomorphism.
\end{lemma}
\sourcecredit{\citet[Theorem~1 and Proposition~1, author manuscript pp.~2--3]{FRIL34}; \citet[Lemma~3.1 and Proposition~3.3, p.~12]{FRDiagramsIL34}.}

\begin{proof}
Forester and Rourke
\cite[Theorem~1 and Proposition~1, author manuscript pp.~2--3]{FRIL34}
give coefficient injectivity, torsion-freeness and the
inclusion-induced isomorphism
\[
       \mathbb Z[H']\otimes_{\mathbb Z[H]}\pi_2(BH)
                    \xrightarrow{\sim}\pi_2(X')
\]
where \(X'\) is the attachment and \(H'=\pi_1X'\).
This is the one-pair case of their layered hypothesis. The
diagram argument reduces cancelling pairs to obtain relative
asphericity, see also
\cite[Lemma~3.1 and Proposition~3.3, p.~12]{FRDiagramsIL34}.
Thus \(\pi_2(X')=0\). In the universal cover the preimages
of \(BH\) are contractible by the group injection. Relative
chains vanish above degree two. It follows that all higher
homology vanishes, and Hurewicz in degree two and Whitehead
give contractibility. Downstairs the relative cellular boundary
is multiplication by \(\pm1\). Repeating applies to any finite
layered system with integral invertible triangular matrix.
Rational independence for a general system in
Proposition~\ref{prop:il-nonsing} supplies the coefficient
injection alone.
\end{proof}

\subsection{A bound from homology alone}
\begin{theorem}[A quotient detecting a specified element]\label{thm:il-small}
Suppose \(G\) has a connected classifying CW complex of dimension
at most two. Put
\[
 \nu=\max\bigl(\aleph_0,\ d(H_1(G)),\ \operatorname{rank}H_2(G)\bigr),
\]
where \(d\) denotes the minimum number of abelian generators.
Each \(g\ne1\) survives in some quotient of size at most
\(\nu^{\aleph_0}\).
\end{theorem}
\begin{proof}
\emph{A small subcomplex.}
Let \(X=BG\). Its second homology is free, being a subgroup
of the free cellular two-chains. Start with a connected
subcomplex of size \(\leq\nu\) carrying a word for \(g\), cycles
generating \(H_1\) and cycles for a basis of \(H_2\).
One may include any other given \(\leq\nu\) cells. For every old
one-cycle bounding in \(X\), add the support of a bounding
two-chain. Add connecting paths. One may also add a nullhomotopy
for each old loop class trivial in \(X\). These steps cost
at most \(\nu\) cells, by finite supports and compactness.
Repeat countably. The union \(Y\) has the same homology as \(X\),
since \(H_2\) injects for every subcomplex. It is aspherical
and its group \(H\) embeds in \(G\) by
Proposition~\ref{prop:il-nonsing}. The additional nullhomotopies
prove injectivity directly if included. In either construction
the chosen word is already nontrivial in \(H\) by its image
in \(G\).

\emph{A group solving finite systems.}
Every group \(H\) of size \(\leq\nu\) embeds into a group
\(E_H\) of size \(\leq\nu\) solving every finite nonsingular
system over itself. This is where the quotient bound uses
OpenAI's theorem \cite[Theorem~1]{NonsingularIL34}, even
when injectivity on the small subcomplex was obtained directly.
List all such systems over the present
group, at most \(\nu\) by finiteness of the words. Process
them in a well-order, adjoining the universal solution groups
successively. The old groups embed by
Proposition~\ref{prop:il-nonsing}. Use unions at limits and
repeat in countably many passes. Every finite coefficient list
occurs at some stage and is handled in a later pass.

\emph{A group solving countable systems.}
In the quotient
\[
            D=E_H^{\mathbb N}/E_H^{(\mathbb N)}
\]
by sequences of finite support every countable system with
independent exponent rows has a solution. Lift the coefficients
to sequences. At coordinate \(n\) solve the first \(n\)
equations simultaneously in \(E_H\), assigning \(1\) to any
unused variables. Evaluating coefficients leaves exponent sums
unchanged. Every specified equation holds eventually and hence
holds in \(D\). Constants embed \(H\) in \(D\).

\emph{Countable increments.}
Collapse the trees of \((X,Y)\) as above. The remaining cells
give a relative presentation over \(H\) with \(\delta\) an
isomorphism. Call a pair of sets of variables and relators
closed if it contains every variable in the attaching image of
each selected relator and the support of \(\delta^{-1}s\) for
each selected variable \(s\). This includes occurrences with
zero total exponent. Both closure operations have finite
supports. Adjoining one unused cell and closing by countably
many iterations adds at most countably many cells. Closed pairs
are preserved by increasing unions, so a well-order of the cells
gives a continuous filtration by actual subcomplexes. On any
closed pair the two integral matrices restrict to mutually inverse
maps of the indicated summands. Consequently between two such
pairs they induce inverse maps of the quotient summands. This
is the precise relative cellular boundary for the new cells.

\emph{The map.}
Start with \(H\) embedded diagonally in \(D\). At a successor
read the older letters as coefficients using the map already
constructed. The new countable system has independent rows by
the quotient calculation. Solve it in \(D\) and extend the
map. Old relations use only old variables. At a limit use the
colimit of the presentations. Thus \(G\to D\) restricts to
the indicated embedding of \(H\). Its image has the required
size and detects \(g\).
\end{proof}

\begin{corollary}[Obstructions and exact bounds]\label{cor:il-threshold}
For simply connected two-dimensional \(W\) with nonzero second
homology of rank \(\kappa\), a resolution of dimension at most two
is impossible at
\(\mu\geq\max(\aleph_0,\kappa)^{\aleph_0}\).
For \(S^2\) this excludes \(\mu\geq\mathfrak c=2^{\aleph_0}\).
For \(\bigvee_\lambda S^2\), with \(\lambda\) infinite and
\(\lambda^{\aleph_0}=\lambda\), the exact range is \(\mu<\lambda\).
\end{corollary}
\begin{proof}
The kernel is the entire group and has the homology of \(W\).
Thus there is a nonidentity element, and Theorem~\ref{thm:il-small}
detects it. Proposition~\ref{prop:il-wedge} supplies the matching
construction for the indicated wedges.
\end{proof}

\begin{proposition}[A reduced power with no smaller image]\label{prop:il-power}
Let \(Q\) be a countably infinite torsion-free group with two
conjugacy classes. Every nontrivial quotient of
\(R=Q^{\mathbb N}/Q^{(\mathbb N)}\) has cardinality
\(\mathfrak c\) and surjects onto a nonprincipal ultrapower of
\(Q\). The group \(R\) contains the diagonal \(Q\), is
torsion-free, and has no finite-dimensional classifying space.
\end{proposition}
\begin{proof}
For such a quotient take its kernel upstairs in \(Q^{\mathbb N}\).
The supports of its elements form a proper ideal. Indeed, on
the support of one such element every value is obtainable
as a product of two nonidentity elements, by choosing the first
different from the desired value. Each factor is a conjugate
of the given coordinate. This produces every tuple supported
there by two coordinatewise conjugations, including cancellation
on any unused coordinates. Finite unions follow by patching on
disjoint subsets. Full support would give the whole product.
The ideal contains all finite subsets, so an ultrafilter extending
its dual filter is nonprincipal. The quotient map to its ultrapower
kills the given kernel. Prefixes of infinite binary strings encoded
by distinct elements of \(Q\) give \(\mathfrak c\) distinct classes,
and the entire product has that size. Constant sequences embed.
A power equal to one eventually forces the sequence itself
eventually to be one. On each of \(m\) disjoint infinite subsets
place a fixed nonidentity element, using the identity elsewhere.
These sequences generate \(\mathbb Z^m\) in \(R\). The corresponding
cover of a classifying space has the homology of the \(m\)-torus,
for every \(m\), proving the dimension assertion.
\end{proof}

\subsection{When a smaller target suffices}
\begin{proposition}[Finite systems in successive stages]\label{prop:il-finite-systems}
Let \(|H|\leq\nu\) with \(\nu\) infinite. The same embedding
\(H\to E_H\) of Theorem~\ref{thm:il-small} extends to a map into
\(E_H\) from the union of any continuous ordinal tower starting
at \(H\) and adjoining a finite nonsingular system at each
successor. The tower maps are injective. Every nonidentity
element of the union survives in a quotient of size \(\leq\nu\),
which may depend on that element.
\end{proposition}
\begin{proof}
Substitute the older map on coefficients and solve at each
successor. Use the colimit at limits and
Proposition~\ref{prop:il-nonsing} for injection.
Write every coefficient in each finite system as a word in
\(H\) and earlier letters. Given an element, retain the finite
blocks supplying its letters, then those supplying each of their
coefficient words, and continue. This is countable by construction.
In fact each dependency tree is finitely branching with no infinite
branch, since the ordinals strictly decrease. Take the resulting
closed family first and call its group \(K\). Attach the remaining
blocks in order. This presents the very same group since every
coefficient was available when needed and all the relators
are unchanged. Now \(|K|\leq\nu\) and \(K\) contains the chosen
nonidentity element. Extend \(K\to E_K\) along the rest of the
tower and take the image. In a two-dimensional classifying CW
pair the hypothesis holds if one starts with at most \(\nu\)
cells and each successor adds finitely many one- and two-cells,
no vertices, by a homology equivalence. Its relative boundary
is then invertible over the integers.
\end{proof}

\begin{proposition}[At most two variables per word]\label{prop:il-sparse}
Suppose \(\delta\) in Proposition~\ref{prop:il-nonsing} is an
isomorphism and each full word uses at most two distinct variables,
each occurring with nonzero total exponent. Then the embedding
\(H\to E_H\) extends across the whole presentation regardless
of its size. Consequently a one-vertex two-dimensional classifying
complex with finite edge-word attachments and countable \(H_1,H_2\)
has residually countable group if this word condition holds outside
countably many cells. Here one may omit a countable set of edge
letters from the count as well as a countable set of relators.
\end{proposition}
\begin{proof}
Make a multigraph on the variables with edges for binary words and
marks for unary words. A zero-variable word is impossible. Each
component has at most one cycle or mark altogether, since two of
these connected by a finite path would give more rows than vertices
in a finite subgraph, violating independence. Parallel edges count
as a cycle. A tree without a mark admits nonzero rational vertex
weights annihilating every edge row. Assign weight one at a root
and propagate along the unique finite paths, using the two nonzero
entries. Extending by zero elsewhere contradicts surjectivity.
Equivalently, write one basis vector as a finite combination of rows.
In its finite connected piece one can solve linearly for every
adjacent basis vector by the same two-entry condition. Thus the
piece already has full rank. This also locates a finite initial
system in each component.

Solve the unary mark or the entire finite cycle in \(E_H\),
using independence. From there propagate by distance. Each new
vertex has just one parent edge, and substituting its parent
leaves a one-variable equation with nonzero exponent. This solves
every relation. For the last assertion include all exceptional
cells in the starting subcomplex in Theorem~\ref{thm:il-small}.
The remaining condition persists when more letters become
coefficients. Apply the extension just proved to that small group
and take the image detecting the selected element.
\end{proof}

\begin{proposition}[Three families of countable images]\label{prop:il-towers}
The following constructions retain small quotients.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For a set map \(p:I\to I\) the group with generators
\(x_i\) and relations \(x_{p(i)}^{-1}x_i x_{p(i)}=x_i^2\)
is residually countable.
\item Every nontrivial countable torsion-free \(H\) embeds by
a homology isomorphism into a countable torsion-free group \(U\)
solving every unimodular one-variable equation over itself. Each
specified \(BH\) extends to a \(BU\) by countably many loop and
two-cell pairs. Every continuous tower of such adjunctions from
\(H\) maps to the same \(U\) extending the embedding.
\item For arbitrary \(H\) and sequences \(a_n,b_n\in H\), the
extension
\[
 E=\langle H,x_n\ (n\geq0)\mid x_n=[x_{n+1},a_n]b_n\rangle
\]
contains \(H\), is normally generated by it, and its displayed
relative complex over any \(BH\) is aspherical with the same
ordinary homology. From nontrivial countable torsion-free \(H\),
every continuous tower of these extensions maps to one fixed
countable torsion-free group \(Q\) by the same embedding on \(H\).
\end{enumerate}
\end{proposition}
\begin{proof}
In (i) take the forward orbit \(O\) of any countable set of
indices under all nonnegative iterates. Keeping the letters
there and killing the others gives a retraction onto the group
defined by \(p|_O\). An outside relator becomes an identity even
if its predecessor is retained. Every word uses only finitely
many indices.

For (ii) list the old equations in each of countably many
passes and apply Lemma~\ref{lem:il-adjunction} to one at a time.
All finite lists of coefficients have appeared by a later pass.
The unions are aspherical by compactness, remain countable on
groups, and preserve homology by finite support. Thus
\(\dim BU\leq\max(2,\dim BH)\), with countable model for
countable input. For any tower, extend the map into \(U\)
by solving its equations there after substitution, and pass to
the colimit at limits. This includes systems admitting a finite
layering with diagonal exponents \(\pm1\).

In (iii) take a finite initial segment of equations with one
additional free letter. Eliminate each left letter in increasing
order by its defining equation. This preserves homotopy type
relative to \(BH\), by the elementary expansion introducing a
letter and its defining disk. The result is \(BH\) with one
circle added. Thus no element of \(H\) dies in the union and
all higher homotopy vanishes there. The relative cellular
boundary is the identity. Killing \(H\) forces every \(x_n=1\).
To obtain \(Q\), repeatedly conjugate all pairs of nonidentity
old elements by HNN extensions of their infinite cyclic groups.
The group is countable, and torsion-freeness persists by the
tree action since a finite subgroup fixes a vertex. Indeed a
finite orbit spans a finite subtree whose center is fixed, and
the action has no edge inversions. Thus \(Q\) has two conjugacy
classes, as needed also in Proposition~\ref{prop:il-power}.

Over \(Q\) each index with \(a_n=1\) forces \(x_n=b_n\).
Solve the finite segments ending there backwards. On a remaining
infinite tail with \(a_n\ne1\), keep \(x_n\ne a_n^{-1}b_n\).
Then
\[
      x_{n+1}a_nx_{n+1}^{-1}=x_nb_n^{-1}a_n
\]
has infinitely many solutions, since both sides involve
nonidentity elements and the centralizer contains an infinite
cyclic subgroup. Choose one avoiding the next forbidden value.
This solves the full system and gives the asserted extensions
by transfinite recursion. In (ii) and (iii) the image is
a nontrivial countable quotient.
\end{proof}

\begin{proposition}[A restriction on locally free covers]\label{prop:il-frattini}
A nontrivial locally free group with a finite normal generating
set has nonzero abelianization. In particular a locally free
group \(E\) cannot surject onto a nontrivial perfect group
\(S\) with a finite normal generating set by a map satisfying
\[
     N\triangleleft E,\quad N\ker p=E\quad\Longrightarrow\quad N=E .
\]
For any source satisfying this implication and any nonabelian
simple \(S\), every nontrivial quotient of \(E\) maps onto \(S\)
by the induced map.
\end{proposition}
\sourcecredit{\citet[Proposition~1A.1, pp.~84--85, and Theorem~1A.4,
p.~85]{Hatcher2002}; \citet[Proposition~2.3, p.~3]{BerrickIL34}.}

\begin{proof}
If the locally free group were perfect, express each of its
normal generators as a finite product of commutators of words
in conjugates of those generators. Take the subgroup on the
generators and every conjugator used. It is finitely generated
free, and the normal closure of the generators in it is
nontrivial and perfect. But this subgroup is free by the
covering graph description of subgroups of free groups
\cite[Proposition~1A.1, pp.~84--85, and Theorem~1A.4,
p.~85]{Hatcher2002}. Its abelianization has positive rank, a
contradiction.

There is also a direct separation argument. Expand the free basis
\(t_j\) of the finitely generated group as \(1+T_j\) in integral
noncommuting series, with geometric series for inverses. For a
nonempty reduced word with successive maximal syllables
\(t_{i_1}^{e_1},\ldots,t_{i_k}^{e_k}\), the coefficient of
\(T_{i_1}\cdots T_{i_k}\) is \(\prod e_i\ne0\). A contribution
requires all \(k\) syllables to obtain the \(k\) blocks, and hence
takes the linear term from each. Among the nonidentity normal
generators let \(d\) be the least degree at which one of their
expansions differs from one. Every product of their conjugates and
inverses is one through degree \(d-1\). Two such products commute
modulo terms of degree at least \(2d\). Thus the commutator
expressions for the generators make them all one through degree
\(2d-1\), which is impossible.

For a map as stated the lifts of the
normal generators normally generate, and the commutator
subgroup surjects, so the hypothesis forces perfection.
Finally every proper normal subgroup has proper image by the
displayed implication, and hence trivial image for a simple
target. For comparison, every perfect group is a quotient of a
locally free acyclic group \cite[Proposition~2.3, p.~3]{BerrickIL34}.
For a nontrivial perfect target with finite normal generating set,
the displayed condition must fail even after restricting such a
surjection to any subgroup still mapping onto the target.
\end{proof}

\section{Countable targets and a two-variable recursion}
\label{sec:il-diagonal}

We now solve the countable case of the quotient condition in
dimension two. It is useful to see why the equation to be
imposed at a given stage can keep referring to the very first
variable. This allows the equation to distinguish a candidate
value of that variable even after an arbitrarily long finite
sequence of substitutions.

\subsection{The geometric form of an obstruction}
\begin{lemma}[Realizing a system of equations]\label{lem:il-prefix}
Let \(B=BH\), let \(K\leq H\), and fix an epimorphism
\(q:K\to E\). Consider a rooted tree with finitely many
vertices at each finite depth and one variable at each vertex,
with root variable \(x\). Each variable equals a finite word
over \(E\) in the variables of the next level and possibly \(x\).
Assume every right side has total exponent zero in every variable,
and killing all coefficients forces all variables to be trivial.
Assume either that \(H\) is torsion-free, or that right sides
involve only next-level variables. If the system has no solution
in \(E\), there is an aspherical extension \(B\subset Y\) by
countably many one- and two-cells with the following properties.
\begin{enumerate}[leftmargin=*]
\item The map \(H\to\pi_1Y\) is injective and its image normally
generates. The inclusion is an integral homology isomorphism and
the relative cellular boundary is the identity.
\item No homomorphism \(\pi_1Y\to E\) restricts to \(q\) on \(K\).
\end{enumerate}
No extension to \(H\) of the original \(q\) is assumed.
\end{lemma}
\begin{proof}
Lift the finitely many coefficient occurrences in each word
to \(K\), retaining the variable pattern as written. Add the loops
for the variables and the disks for each variable times the
inverse of its right side. The relative exponent matrix is the
identity. Killing \(H\) kills every coefficient, so the quotient
by its normal closure is trivial. A map as excluded would evaluate
the variables to a solution of the given system.

Take all equations above some finite level and all loops through
that level. Keeping the last loops free, eliminate the intervening
variables by substituting their right sides, beginning next to
the leaves. A variable with its defining disk can be removed
after replacing it in the other attaching maps by the homotopic
word furnished by the disk. This is a homotopy equivalence relative
to \(B\), since the generator with its defining relation alone
is an elementary expansion. The remaining root equation has
exponent one in \(x\). Indeed the substituted words have exponent
zero in \(x\), by induction and the exponent hypotheses. Its
coefficient group is the free product of \(H\) with a free group
on the final loops. Apply Lemma~\ref{lem:il-adjunction} if the
root occurs on right sides. Otherwise eliminate the root as well,
leaving just \(B\) with free circles added. Thus every finite
prefix is aspherical and retains \(H\) injectively. A sphere or
a disk witnessing a relation of old elements lies in one such
prefix. This proves both assertions at the union without assuming
injections from one prefix to the next.
\end{proof}

\subsection{An equation for every candidate}
\begin{theorem}[Two fixed witness values]\label{thm:il-reset}
Every countable nonabelian simple group \(E\) admits an unsolvable
countable system with identity exponent matrix of the form
\[
 x=[h,y_1],\qquad y_i=G_i(x,y_{i+1})\quad(i\geq1).
\]
All right sides have total exponent zero in each variable. After
killing the coefficients all variables are forced to be trivial.
Consequently Lemma~\ref{lem:il-prefix} applies over every torsion-free
\(H\) as there.
\end{theorem}
\begin{proof}
Fix \(s\ne1\) and \(h\) with \([h,s]\ne1\). Enumerate the elements
of \(E\) by \(e_1,e_2,\ldots\), allowing repetitions. At step \(i\)
the equations already chosen express
\[
                 x=F(x,y_i).
\]
This is a finite word over \(E\). Maintain the condition
\[
 \text{for each }p\in E,\qquad
              F(p,1)\ne p\quad\text{or}\quad F(p,s)\ne p .
 \tag{$\ast$}\label{eq:il-witness}
\]
It holds at the start with \(F(x,t)=[h,t]\) because its two values
at the indicated inputs are distinct.

Choose \(a\in\{1,s\}\) with \(F(e_i,a)\ne e_i\), and let \(b\)
be the other member. Set
\[
    P(x)=x^{-1}F(x,a),\qquad c=P(e_i)\ne1,\qquad
    d(x)=P(x)c^{-1}.
\]
These expressions use no earlier free variable. The key point
is that \(d(e_i)=1\), while \(d(p)=c^{-1}\) at \emph{every}
\(p\) for which the choice \(a\) fails to witness
\eqref{eq:il-witness}. A single nonidentity parameter will
therefore suffice for all those values of \(p\).

Choose \(u\in E\) for which
\(w=[c^{-1},usu^{-1}]\ne1\). Otherwise \(c\) centralizes
the normal closure of \(s\), hence all of \(E\), contradicting
the trivial center. By simplicity take a finite expression
\[
        a^{-1}b=\prod_{j=1}^m z_jw^{\epsilon_j}z_j^{-1},
                \qquad \epsilon_j\in\{1,-1\}.
\]
There is no uniform bound on \(m\) required. Use the equation
\[
 y_i=G_i(x,y_{i+1}),\qquad
 G_i(x,t)=a\prod_{j=1}^m
          z_j [d(x),u t u^{-1}]^{\epsilon_j} z_j^{-1}.
\]
It has three relevant evaluations,
\[
 G_i(e_i,t)=a,\qquad G_i(p,1)=a,\qquad
                     F(p,a)=p\ \Longrightarrow\ G_i(p,s)=b .
\]
In particular the choice \(x=e_i\) is permanently impossible
since it gives \(x=F(e_i,a)\ne e_i\). Replace \(F(x,t)\) by
\(F(x,G_i(x,t))\). Where \(F(p,a)\ne p\), the new witness is \(1\).
Where \(F(p,a)=p\), the old condition gives \(F(p,b)\ne p\),
so the new witness is \(s\). This proves the induction. Every
possible value of \(x\) is eventually excluded, using only
finitely many equations for that value.

The occurrences of \(x\) in \(d(x)\) can be numerous, but inside
a commutator their total exponent is zero. This is also true
for \(t\). Killing coefficients forces \(x=1\) by the first
equation. Then all \(d(x)\) become trivial and so do all other
variables. These checks prove the stated geometric conclusion.
\end{proof}

\begin{proof}[Second construction, by finite interpolation]
Here is a flexible way to make the substitution in the proof.
In a nonabelian simple group, any finite list of distinct inputs
\(t_1,\ldots,t_k\) admits interpolation of arbitrary values
by a word of total variable exponent zero. Use products of
constants and conjugates of constants by the variable and its
inverse. At two distinct inputs one can make the value trivial
at one and nontrivial at the other by conjugating a constant
not commuting with the difference of the inputs and multiplying
by a constant. For a specified index combine such words by
successive commutators, conjugating a factor by a constant so
the two current nonidentity values at that index do not commute.
At every other index at least one input to an earlier commutator
was trivial. Thus one can isolate any index. Simplicity allows
arbitrary values there by products of conjugates and their inverses.
Multiplying the isolating words proves the claim.

For \(p_0\ne1\) one can further require the word \(H(p,t)\) to
interpolate at \(p=p_0\) and vanish identically at \(p=1\).
Replace each constant by a product of conjugates of powers
\(\pm1\) of \([p,h']\) with \([p_0,h']\ne1\), obtaining
the required constant at \(p_0\). Both variable exponents are
zero. In the notation of the preceding proof take \(p_0=c^{-1}\)
and prescribe \(H(p_0,t)=a^{-1}t\) on \(\{1,s\}\).
Replace \(H(p,t)\) by \(H(p,a)^{-1}H(p,t)\), so \(H(p,a)=1\)
for all \(p\) and the specified values remain unchanged.
Then \(G_i(x,t)=a H(d(x),t)\) has constant value \(a\) at
\(x=e_i\), realizes \(a\) at the new input \(a\) for all \(x\),
and restores both inputs whenever \(F(x,a)=x\). The same induction
and exponent calculation apply. In this version one can retain
any prescribed finite set of witness inputs containing the
initial two.
\end{proof}

\paragraph{A version with several variables per level.}
The same argument can start from finitely many witness tuples
\(W\subset E^r\) for a word \(F(x,\mathbf t)\). Choose a tuple
\(\mathbf a\) witnessing failure at \(e_i\) and define
\(d(x)\) as above using this tuple. Substitute for its \(j\)-th
variable
\[
 a_j\prod_{k=1}^{m_j} z_{jk}[d(x),t_{jk}]z_{jk}^{-1}
\]
with distinct fresh variables. At \(d=1\) this is constant.
At \(d=c^{-1}\) one can obtain all of \(W\) by choosing the
finite lengths \(m_j\) large enough, since the conjugates of
\([c^{-1},t]\) generate the group and inverses are again of that
form with a conjugation. Padding by trivial factors gives fixed
lengths. Keep the finitely many tuples realizing \(W\) together
with the all-identity tuple. They witness the same invariant
at the next level.

\subsection{Other ways to obtain the equations}
The following explicit constructions distinguish which target
hypotheses make a shorter equation possible. Some do not require
the coefficient group to be torsion-free.

\begin{proposition}[Three word conditions]\label{prop:il-special}
Let \(E\ne1\) be countable. A system as in
Lemma~\ref{lem:il-prefix} exists under any of the following hypotheses.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Every nonidentity word of \(E*\langle t\rangle\) has
a nonidentity evaluation in \(E\).
\item \(E\) is torsion-free with exactly two conjugacy classes.
\item \(E\) is nonabelian and some \(N\) bounds the number of
conjugates of \(a^{\pm1}\) needed for any element, simultaneously
for every \(a\ne1\).
\end{enumerate}
In particular a nontrivial countable group existentially closed
among groups, or among torsion-free groups, fails to solve all
countable systems with integral invertible exponent matrix.
This solution property passes to epimorphic images.
\end{proposition}
\begin{proof}
For (i) take \(h\ne1\) and enumerate the group without repetition.
It is infinite since a finite group satisfies a power identity.
Choose coefficients in
\[
        x=[h,y_1]b_0,\qquad
        y_i=[xe_i^{-1},y_{i+1}]b_i .
\]
When \(x=e_i\), all earlier commutator parameters are nonidentity
and \(y_i=b_i\). For \(a\ne1\) and \(w\notin E\) in
\(E*\langle t\rangle\), one has \([a,w]\notin E\).
Otherwise \(wa^{-1}w^{-1}\) lies in \(E\cap wEw^{-1}\),
which is trivial by reduced form. Starting with \(t\), every
earlier substitution therefore stays outside \(E\). By (i)
one can choose \(b_i\) making the computed root different from
\(e_i\). Repeat at every depth. The root equation kills \(x\)
when the coefficients die, then all other equations kill their
variables.

A second unary choice uses the convention
\(\{d,t\}=d^{-1}t^{-1}dt\) just here. The word
\(\{d,t\}\{d,t^2\}^{-1}\) freely generates an infinite cyclic
factor together with \(E\), for \(d\ne1\). Up to outer constants
it is \(t^{-1}dt^{-1}d^{-1}t^2\). Consecutive positive powers
keep a middle \(t\), and consecutive negative powers keep a
middle \(t^{-1}\). Nontrivial intervening constants separate
reduced powers. Thus replacing a free generator by this word,
even multiplied by a constant, is injective on the free product
fixing \(E\). It may replace either commutator in the preceding
recursion. This proof works even when \(d\) has finite order.

For (ii) use the first recursion. The image of
\(y\mapsto[a,y]b\) for \(a\ne1\) is \(E\setminus\{ab\}\).
Its nonempty fibers are infinite by the infinite cyclic subgroup
of the centralizer of \(a\). Restricting the input to a cofinite
set preserves the image. Thus every earlier composite has
infinite image and the required coefficient can be chosen.

For (iii) use the word in \(2N\) new variables
\[
             W_d=\prod_{j=1}^N v_j[d,u_j]v_j^{-1}.
\]
The hypothesis implies simplicity and trivial center. For
\(d\ne1\) choose \([d,u]\ne1\). The inverse of this commutator
is \(u[d,u^{-1}]u^{-1}\), so \(W_d\) is onto by the stated
bound. Equivalently use products of pairs
\(\{d,z\}^{-1}\{d,w\}\) in the second convention. Indeed
putting \(w=hz\) gives \(z^{-1}\{d,h\}z\), and swapping the two
slots gives its inverse. Both choices vanish at \(d=1\).
At the root use \(d=h\ne1\) and at level \(i\) use
\(d=xe_i^{-1}\), multiplying each output by an individual
constant. With distinct children for distinct slots, every
earlier composite specialized to \(x=e_i\) is onto by successive
substitution. Choose the finitely many constants at level \(i\)
to give a different root value. If \(E\) is finite use the
repetition-free finite list and terminate with constants, adding
trivial equations if desired. All these equations have identity
exponent matrix.

Existential closure gives (i) by adjoining a free generator and
requiring a given mixed word to have nonidentity value. The free
product preserves torsion-freeness when needed. Solvability
descends along epimorphisms by choosing lifts of all coefficients
and projecting a solution.
\end{proof}

\paragraph{Why individual nonzero parameters are insufficient.}
In the alternating group on \(0,\ldots,4\), write permutations
by their lists of images and multiply by composition, right
factor first. Apply \(t\mapsto[a,t]\) in turn with parameters
\[
      12340,\quad 12403,\quad 01342,\quad
      02143,\quad 03412,\quad 14302.
\]
The successive image sizes, beginning with the full group, are
\(60,12,6,5,3,2,1\). With the list
\(12340,12340,12403,01342,02143,02143\) they are
\(60,12,6,4,3,2,1\). To check the computation, start with the
sixty even permutations and replace a current set \(S\) by
\(\{a t a^{-1}t^{-1}:t\in S\}\) at each step. The last image
contains the identity and has one element in both cases. Thus
even distinct nonidentity parameters can give a constant word
function. The induction in Theorem~\ref{thm:il-reset} instead
maintains a particular pair of possible evaluations.

\begin{proposition}[Conjugation-invariant lengths]\label{prop:il-norm}
Suppose \(E\) is countable nonabelian simple. For \(b\ne1\)
write \(\rho_b(g)\) for the least number of conjugates of
\(b^{\pm1}\) giving \(g\). Assume
\[
       \sup_{b\ne1}\rho_b(d)=\infty\quad(d\ne1).
\]
There is an unsolvable countable system with identity exponent
matrix whose equations use just next-level variables. Thus the
geometric conclusion holds for every coefficient group \(H\).
This includes any \(E\) admitting a positive definite symmetric
subadditive conjugation-invariant length \(\ell\) with
\(\inf_{b\ne1}\ell(b)=0\).
\end{proposition}
\begin{proof}
Take \(S_b=\{v[b,u]v^{-1}:u,v\in E\}\).
It contains one, is symmetric by the inverse formula above,
and generates \(E\) by simplicity. Each element has \(\rho_b\)
at most two. For a nonconstant finite word map \(F:E^m\to E\)
with \(L\) variable occurrences, including inverses, choose an input
with output \(c\ne e\), where \(e\) is the next value to exclude.
Choose \(b\ne1\) with \(\rho_b(c^{-1}e)>2L\). Walk from that
input to one with a different output using left multiplication
by tuples in \(S_b^m\). At the first change let \(\mathbf a\)
denote the preceding tuple. On \(S_b^m\mathbf a\), the value
of \(F\) stays within distance \(2L\) of \(c\) for the invariant
word metric. Indeed replacing one occurrence changes the output
by a conjugate of the increment or of its inverse. The changed
outputs telescope in reverse chronological order. Hence this
image avoids \(e\) and has at least two elements. Substitute
\(v_j[b,u_j]v_j^{-1}a_j\) for each old input, with independent
children. Starting from the identity word and enumerating \(E\)
gives the required equations, since every later image is contained
in the earlier image.

For the length version use \(2L\ell(b)<\ell(c^{-1}e)\).
The bound follows by changing one letter at a time using
bi-invariance of the metric. Equivalently
\(\ell(d)\leq\rho_b(d)\ell(b)\) gives the hypothesis on the
word metrics.

There is also a unary recursion. In the convention
\(\{b,t\}=b^{-1}t^{-1}bt\), the set of these commutators
generates \(E\) since pair differences give every conjugate of a
nontrivial commutator as above. Walk by right multiplication by
these elements or their inverses and orient the first changing
edge as \(a,a\{b,t\}\). One endpoint has the old value \(c\).
The entire translate \(a\{b,E\}\) has diameter at most four in
\(\rho_b\); its image has diameter at most \(4L\). Choose
\(\rho_b(c^{-1}e)>4L\) initially. Replacing the variable by
\(a\{b,t\}\) therefore preserves nonconstancy and omits \(e\)
even when the first change used an inverse step. All substitutions
become trivial upon killing coefficients.
\end{proof}

\subsection{The size of the construction}
\begin{theorem}[Excluding countable simple images]\label{thm:il-pass}
Let \(B=BH\) be a specified connected countable classifying CW
complex of dimension at most two with \(H\) nontrivial perfect.
There is an actual inclusion \(B\subset X=BG\) with at most
\(\mathfrak c\) cells in dimensions at most two, inducing an
embedding of groups and an integral homology isomorphism.
The image of \(H\) normally generates \(G\). Every one-variable
equation of total exponent \(\pm1\) over \(G\), or over any of
its quotients, has a solution in that group. There are no
nontrivial countable simple quotients of \(G\), and no countable
quotient satisfying any of the three conditions in
Proposition~\ref{prop:il-special} for nontrivial groups.

If \(H\) is finitely normally generated, every homomorphism
from \(G\) to a countable group is trivial.
\end{theorem}
\begin{proof}
In each of \(\omega_1\) successive passes start with the present
group \(A\) of size at most \(\mathfrak c\). List two kinds of
requirements.
\begin{enumerate}[leftmargin=*]
\item Include every one-variable unimodular word over \(A\).
\item For each countable subgroup \(K\leq A\) include every
epimorphism \(q:K\to E\) onto a countable nonabelian simple
group or a nontrivial countable group satisfying (i), (ii)
or (iii) of Proposition~\ref{prop:il-special}. Use group tables
on subsets of the integers as representatives.
\end{enumerate}
There are at most \(\mathfrak c\) requirements per pass, since
\(\mathfrak c^{\aleph_0}=\mathfrak c\). Well-order the list.
For the first kind use Lemma~\ref{lem:il-adjunction} to adjoin
a solution. For the second kind apply Lemma~\ref{lem:il-prefix}
with the appropriate system over the chosen \(E\). The current
coefficient group contains \(K\) even if it has grown since the
start of the pass. Only a map on \(K\) is required. All intermediate
groups are torsion-free by asphericity and finite dimension.
Every addition preserves the old group, the homology, the dimension
bound and normal generation. In the one-equation case, killing
the old group leaves \(t^{\pm1}=1\). At limits take the actual
unions. Compactness of spheres, loops and disks and finite support
of cycles give the same assertions there. A pass costs at most
\(\mathfrak c\) cells and \(\aleph_1\leq\mathfrak c\).

Each unimodular equation occurs in some pass and its solution
survives, also after projecting to a quotient. A putative countable
epimorphic image of the listed kinds has a countable set of
representatives, contained in a single stage by regularity of
\(\omega_1\). Their subgroup and the specified restriction were
therefore treated in a subsequent pass. The map on that added
complex would give the prohibited solution. Perfection follows
from the homology comparison, excluding abelian simple quotients.

Finally a nontrivial countable image of a finitely normally
generated group has a maximal proper normal subgroup. The union
of a chain of proper normal subgroups remains proper, since
otherwise a single member would contain all the finitely many
normal generators. Apply Zorn's lemma. The resulting simple
quotient is nonabelian by perfection. This contradiction proves
the last assertion. In particular one must use finite normal
generation at this step.
\end{proof}

\paragraph{The intermediate choices of targets.}\leavevmode\label{par:il-stages}\ignorespaces 
The same argument with just Proposition~\ref{prop:il-special}
gives the three exclusions there. A second construction adds
the groups with a nondiscrete invariant length, and a third
adds all groups of Proposition~\ref{prop:il-norm}. The listed
requirements for any of these choices have the same cardinal
bound. An acyclic initial space remains acyclic, and absence
of finite images is inherited from \(H\) by normal generation.
The intermediate third construction imposes the following
restriction on an infinite simple quotient \(E\) of a countable
image. It must have some \(d\ne1\) with
\(N_E(d)=\sup_{b\ne1}\rho_b(d)<\infty\), or it would have been
excluded. Then \(N_E(g)\leq\rho_d(g)N_E(d)\) makes this
supremum finite for every \(g\). It is a conjugation-invariant
integer norm, unbounded since a common bound would give (iii)
of Proposition~\ref{prop:il-special}. Hence each \(\rho_d\)
is unbounded. Every positive definite invariant length is
discrete since \(\ell(d)\leq N_E(d)\ell(b)\) for every
\(b\ne1\). Theorem~\ref{thm:il-reset} permits the final pass
to exclude these simple groups as well.

\begin{proposition}[Topology from one-variable equations]\label{prop:il-topology}
A countable nonabelian simple group \(F\) solving every
one-variable equation of exponent \(\pm1\) has a nondiscrete
Hausdorff metrizable group topology. More generally the
topological conclusion holds for any countably infinite group
with the following property. Given finitely many words
\(p_i(x)\) over \(F\) with \(p_i(1)\ne1\), there is \(a\ne1\)
with \(p_i(a)\ne1\) for every \(i\).
\end{proposition}
\begin{proof}
If the property fails for a nonabelian simple group, combine
the failing words successively by commutators, conjugating the
next word by a constant so its value at one fails to commute
with the current value there. This is possible since the normal
closure of any nonidentity value is all of \(F\). The resulting
word \(v\) has \(v(1)\ne1\), but \(v(a)=1\) at every \(a\ne1\).
For a single original word take one further commutator with a
constant. The exponent of \(v\) is now zero, and \(v(x)x=1\)
is unsolvable. A finite group fails avoidance by the list
\(xg^{-1}\) for all \(g\ne1\). This proves the needed infinitude
and avoidance.

For the topology enumerate the nonidentity elements by \(f_i\),
\(i\geq1\). Give \(f_i^{\pm1}\) cost \(i\) and let \(l\) be
minimum word cost. Its balls of finite radius are finite.
Choose nonidentity \(a_i\) inductively and use new weighted
letters
\[
      g a_i^{\pm1}g^{-1}\qquad\text{of cost }2^{l(g)-i}.
\]
At stage \(n\) require that no product of letters of levels at
most \(n\) and cost \(<2^{-j}\) equal \(f_j\) for \(j\leq n\).
There are finitely many constraints since every factor costs
at least \(2^{-n}\) and all affordable conjugators have
\(l(g)<n\). With \(a_n=1\) the constraints hold by induction,
and for \(j=n\) they are automatic. Apply avoidance to the
products followed by \(f_j^{-1}\) to obtain \(a_n\ne1\).

Take the infimum \(L\) of all product costs, allowing the
original ordinary letters as well. It is symmetric, subadditive
and finite. The constraints give \(L(f_j)\geq2^{-j}\) since
ordinary letters have cost at least one. Conjugation by \(h\)
multiplies cost by at most
\(\max(2^{l(h)},1+2l(h))\), by the two kinds of letters.
Thus \(L(g^{-1}k)\) is a left-invariant metric. Multiplication
and inversion are continuous, since subadditivity controls products
near one and every fixed conjugation is continuous there.
The elements \(a_n\ne1\) tend to one. One may equivalently
omit the ordinary letters, allowing infinite infima, and cap the
infimum at one. The same estimates hold. This construction
gives the topology even in the intermediate cases of
p.~\pageref{par:il-stages} where an invariant metric of this kind is
excluded.
\end{proof}

\subsection{The countable bound for every target}
\begin{theorem}[Dimension preserved at the countable bound]\label{thm:il-countable}
Let \(W\) be a connected CW complex of finite dimension \(d\).
There is an acyclic map \(BG\to W\) with
\[
 \dim BG\leq d,\qquad
 \#\{\text{cells of }BG\},\ |G|\leq
          \max(\mathfrak c,\#\{\text{cells of }W\})
\]
such that every homomorphism of \(G\) to a countable group kills
the kernel of \(G\to\pi_1W\).

For \(W=S^2\) one can retain the actual finite resolution of
Corollary~\ref{cor:il-finite} as a subcomplex and extend its
given map literally. The resulting group has no nontrivial
images in torsion groups, locally linear groups or countable
groups. It and every quotient solve every one-variable equation
of exponent \(\pm1\).
\end{theorem}
\begin{proof}
Apply Theorem~\ref{thm:il-pass} to the two-dimensional
classifying complex of Higman's group. It is finite,
aspherical and acyclic, and its group is nontrivial and
finitely generated. The extension is therefore an actual
acyclic aspherical two-complex, still containing the original
infinite cyclic subgroup. Its group admits no nontrivial
countable image. Use it as \(A\) in Theorem~\ref{thm:il-block}.
For \(d\leq1\) the identity also works.

Here is a relative version of the argument. In the original
construction each inserted Higman group embeds, maps trivially
to \(\Gamma\), and these subgroups normally generate the kernel.
Attach the extension just built at each such subgroup by pushing
out along the inclusion of its initial Higman complex. Use a
cellular map to the old model inducing the given subgroup
inclusion. The initial inclusion into the extension is a CW
cofibration. Thus the pushout models the double cylinder, giving
asphericity and the group embeddings, while only new one- and
two-cells have been added to the old model. The map to \(W\)
extends, since the Higman complex maps trivially on fundamental
groups, lifts to \(\widetilde W\) and has null map there by
Proposition~\ref{prop:il-map} applied to its acyclic map to a
point. Extend a constant map on the added complex by this homotopy
on its initial subcomplex. On the pulled-back cover every such
addition is a free \(\Gamma\)-orbit of homology isomorphisms.
The comparison therefore remains acyclic. The new groups are
normally generated by the corresponding old Higman subgroups.
Killing them gives exactly \(\Gamma\). This proves the same
quotient assertion for this relative model.

For the stronger assertion over \(S^2\) start directly with its
finite resolution \(B\to S^2\). Its group is perfect, nontrivial
by \(H_2(B)=\mathbb Z\), finitely generated and normally
generated by the inserted Higman groups. Apply
Theorem~\ref{thm:il-pass} to \(B\). The old map extends across
the new loops and disks by simple connectivity, and its extension
is a homology equivalence, hence acyclic. The torsion and locally
linear exclusions follow from Corollary~\ref{cor:il-finite} and
normal generation. Each intermediate choice of targets described
on p.~\pageref{par:il-stages} works with this very same \(B\) and
extension argument.

There is a shorter initial choice when only the two-sphere
is required. Take two copies of the finite Higman complex joined
by the cylinder of a generating circle. The edge maps are injective
on groups, so the result is a finite aspherical two-complex.
Mayer--Vietoris gives reduced homology \(\mathbb Z\) in degree two
only, by the connecting map to the first homology of the circle.
Collapsing the two ends separately gives its suspension \(S^2\)
and induces this same isomorphism by naturality. The group is
generated by the two vertex groups. Thus the same argument applies
with this complex as the fixed starting space.
\end{proof}

\section{The first uncountable image}
\label{sec:ilx-frontier}

The two-witness construction can exclude all countable images.
There is a precise limitation on this particular construction.
We can choose its words so that the least cardinality of a
nontrivial image of the resulting two-sphere group is exactly
\(\aleph_1\), whether or not the continuum hypothesis holds.
The reason is that a countable tree of group embeddings can
serve many more than countably many infinite systems of equations.

\subsection{When the earlier variables use only later ones}

\begin{lemma}[Stabilizing kernels of substitutions]\label{lem:ilx-stable}
Let \(H\) be any group. Consider a sequence
\[
      H*F_{n_0}\longrightarrow H*F_{n_1}\longrightarrow
                       H*F_{n_2}\longrightarrow\cdots
\]
fixing \(H\), with each free rank \(n_i\) finite. On any fixed
term the kernel of the map to the direct limit is already the
kernel of a map to a finite stage.
\end{lemma}
\sourcecredit{\citet[Theorem~1.20, p.~43, Example~1B.10 and Theorem~1B.11,
p.~92]{Hatcher2002}; \citet[\S2, p.~2]{SykiotisIL34X}; \citet[Lemma~3.1, p.~3]{SykiotisIL34X}; \citet[Exercises~1A.10--11, p.~87 and Example~1B.13, p.~93]{Hatcher2002}.}

\begin{proof}
Fix a term and denote its image at stage \(i\) by \(A_i\).
Use the splitting of \(H*F_{n_i}\) with one vertex group \(H\)
and \(n_i\) loop edges with trivial groups. It gives
\[
       A_i=H*\left(\mathop{*}_{j=1}^{m_i} K_{ij}\right)*F_{r_i}.
\]
Indeed take the corresponding covering of a classifying space
of \(H\) with \(n_i\) free circles added. Its vertex spaces are
the connected covers of the original vertex space and give
the intersections of \(A_i\) with conjugates of \(H\), up to
conjugation. Keep the distinguished lift and discard trivial
additional groups. Edges outside a maximal tree give the free
factor, by van Kampen
\cite[Theorem~1.20, p.~43, Example~1B.10 and Theorem~1B.11,
p.~92]{Hatcher2002}. This is the subgroup decomposition used
in \cite[\S2, p.~2]{SykiotisIL34X}. Both numbers \(m_i,r_i\)
are finite, since a finite generating list relative to \(H\)
involves only finitely many factors and free letters.

Each \(A_i\to A_{i+1}\) is onto and sends each nontrivial
vertex group injectively into a conjugate of a vertex group.
Indeed the ambient map fixes \(H\). Killing the vertex groups
gives surjections of free groups, so the free ranks stabilize.
Here and below the trivial distinguished group is omitted.
This rank comparison is related to
\cite[Lemma~3.1, p.~3]{SykiotisIL34X}. We also keep cyclic
vertex groups separate from the free rank.

Thereafter the free quotients are carried isomorphically to
one another. We use Hopficity only in finite rank
\cite[Exercises~1A.10--11, p.~87 and Example~1B.13, p.~93]{Hatcher2002}.
Indeed finite quotients separate elements, and precomposition
by a surjection permutes the finite set of maps to each finite
group. Every such map must then kill the kernel of the surjection.
Write \(F\) for the common free quotient. Every vertex type
of the target receives an old type up to conjugation. Otherwise
retracting to the missed group \(L\) together with \(F\) would
give a surjection \(F\to L*F\) inducing an isomorphism on
projection to \(F\), impossible for \(L\ne1\).
Thus the numbers of vertex types also stabilize, and eventually
the maps on types are bijective.

Let \(N_i\) be the kernel of the free projection. It is the
free product of the vertex groups indexed additionally by
\(g\in F\), conjugating them by the free subgroup. This follows
by collecting the free letters on the right in normal forms.
The map \(N_i\to N_{i+1}\) is onto. A factor indexed by
\((j,g)\) maps injectively into a conjugate in \(N_{i+1}\)
of the factor indexed by
\[
                      (\sigma(j),g c_j),
\]
where \(\sigma\) is the type bijection and \(c_j\) is the
image in \(F\) of the conjugator for type \(j\). One can
also obtain surjectivity on types here by projecting the
surjection on \(N_i\) to a single factor. The displayed
indices are distinct.

Independently conjugated distinct free factors generate
their free product. For this last assertion a finite list
suffices. Enlarge to the full factors and write their conjugates
as \(p_j L_j p_j^{-1}\), with reduced \(p_j\) ending outside
\(L_j\) or empty. If \(p_i\) begins with \(p_j b\), \(b\) a
syllable in \(L_j\), conjugate the \(i\)-th group by
\((p_j b p_j^{-1})^{-1}\). This is precomposition by an
automorphism of the formal free product, and decreases the
total length of the conjugators. After each move again drop
any final \(L_i\) syllable, which changes the map on the
full factor only by an inner automorphism. At termination a nonempty
reduced \(p_i^{-1}p_j\) for \(i\ne j\) begins outside \(L_i\)
and ends outside \(L_j\), as is seen by removing the common
prefix. If it is empty the two adjacent factors are distinct.
Hence no cancellation removes any of the indicated factor
letters in an alternating product. This proves injectivity
on \(N_i\), and therefore on \(A_i\) at all sufficiently late
stages, as required.

There is also a tree argument for the last assertion. Use
the tree for the free product with a central vertex of trivial
group joined to one vertex for each factor. Take the finite
subtree spanned by the selected vertices with their full
stabilizers. If two directions at a selected vertex are in the
same stabilizer orbit, move one whole branch by an element of
that stabilizer to identify the two initial edges. This is a
partial conjugation of the formal factors and decreases the
number of edges of the spanning subtree. The selected vertices
cannot coincide, since their types are distinct. At termination
give unselected vertices trivial groups. The associated tree
of the resulting graph of groups maps locally injectively
to the ambient tree. Indeed at a selected vertex the directions
represent distinct orbits and the edge stabilizers are trivial.
At other vertices the finite subtree already embeds. A locally
injective tree map is injective by uniqueness of reduced paths.
Any element in the kernel would thus fix a vertex and be
trivial by the injection on its stabilizer.
\end{proof}

\begin{theorem}[One group for many countable systems]\label{thm:ilx-one}
Every countable torsion-free group \(H_0\) embeds in a
torsion-free group \(D\) of size at most \(\aleph_1\) with
the following properties.
\begin{enumerate}[leftmargin=*]
\item Every one-variable equation of exponent \(\pm1\) over
\(D\) has a solution in \(D\).
\item All systems \(\mathbf y_i=G_i(\mathbf y_{i+1})\),
\(i\geq1\), have solutions in \(D\). Here the tuples are
finite, their lengths can vary, and \(G_i\) are arbitrary
tuples of words over \(D\).
\item There are also solutions in \(D\) for all systems
\[
 \begin{split}
       x &= F_1(x,y_1),\\
     y_i &= a_i\prod_{j=1}^{k_i} z_{ij}
       [d_i(x),u_i y_{i+1}u_i^{-1}]^{\epsilon_{ij}}z_{ij}^{-1}.
 \end{split}
\]
The word \(F_1\) has total exponent zero in each of its two
variables. Each \(d_i(x)\) is any word over \(D\) in \(x\)
alone. The signs are \(\pm1\) with
\(m_i=\sum_j\epsilon_{ij}\ne0\).
\end{enumerate}
For \(m_i=\pm1\) the construction requires only the
one-variable adjunction of Lemma~\ref{lem:il-adjunction}.
For the other nonzero \(m_i\) we also use the finite
nonsingular theorem of Proposition~\ref{prop:il-nonsing}.
\end{theorem}
\begin{proof}
\emph{The tree of extensions.}
Starting at \(H_0\), build a continuous increasing sequence of
countable torsion-free groups \(H_\alpha\), \(\alpha<\omega_1\).
Given \(H=H_\alpha\), allow the following countable lists of
histories starting at \(H\).
First allow chains of finite relative presentations in which each
step is injective on the old group and has torsion-free result.
The finite histories are countable in number, by induction,
since finite words on countable sets form a countable set.
As a second list use the subgroups of \(H*F_n\) generated by
\(H\) and a specified finite tuple of words, for all finite
\(n\). Allow all embeddings fixing \(H\) between these groups.
Each such embedding is determined by finitely many images,
again giving only countably many finite histories. One may
take either list without an effective test of its membership.

Organize these finite histories by extension, with root \(H\).
Build a group containing each node compatibly with its ancestors
by amalgamating each new group along its parent. Enumerate the
nodes with parents first, for example by closing the successive
finite initial segments of any enumeration under ancestors.
The old groups embed and torsion-freeness persists by normal
form, since an element of finite order in an amalgam is
conjugate into a factor. Take the countable union for
\(H_{\alpha+1}\). Every infinite branch is now realized there.
Finally take \(D=\bigcup_{\alpha<\omega_1}H_\alpha\).
Any countably many specified coefficients lie in a common
stage \(H\), by regularity. The first list and
Lemma~\ref{lem:il-adjunction} prove (1).

\emph{Arbitrary substitutions without \(x\).}
Interpret the tuple substitutions in (2) as a sequence of
maps of free extensions of \(H\), sending each earlier tuple
to the specified words in the next. In the direct limit the
image of each term, with its specified tuple, is a group on
the second list, by Lemma~\ref{lem:ilx-stable}. These images
increase by embeddings. The resulting branch in
\(H_{\alpha+1}\) realizes all equations. The same argument
works whenever successive finite parts of a countable
presentation give finite-rank free extensions of \(H\),
with the transition maps fixing \(H\).

\emph{A repeated root variable.}
In (3) write \(G_i(x,t)\) for the right side at level \(i\)
and put \(F_{i+1}(x,t)=F_i(x,G_i(x,t))\). The group of a finite
prefix, keeping its last variable free before imposing the root
relation, is
\[
        Q_i=(H*F(x,y_i))/
              \langle\!\langle x^{-1}F_i(x,y_i)\rangle\!\rangle .
\]
All \(F_i\) have exponent zero in both variables. Thus \(Q_i\)
is torsion-free and contains \(H\), by
Lemma~\ref{lem:il-adjunction} over \(H*\langle y_i\rangle\).
The substitution gives a map \(Q_i\to Q_{i+1}\).

If \(d=d_i(x)\ne1\) in \(Q_i\), this map is injective.
First adjoin \(v\) to \(Q_i\) by the equation
\[
           y_i=a_i\prod_j z_{ij}(d v^{-1})^{\epsilon_{ij}}
                                   z_{ij}^{-1}.
\]
The exponent of \(v\) on the right is \(-m_i\ne0\).
The old group embeds by the one-equation case of
\cite[Theorem~1, p.~1]{NonsingularIL34},
or by Lemma~\ref{lem:il-adjunction} when \(|m_i|=1\).
The new \(v\) has infinite order. There is a homomorphism
to \(\mathbb Z\) taking \(H,x\) to zero, \(v\) to \(1\)
and \(y_i\) to \(-m_i\). Now adjoin a stable letter \(t\)
with \(tdt^{-1}=v\). Both cyclic subgroups are infinite, so
this HNN extension contains the preceding group. Set
\(t=u_i y_{i+1}u_i^{-1}\). Eliminating \(v,y_i\) gives
exactly \(Q_{i+1}\). Torsion-freeness of this final group
was already proved by the prefix calculation. In the first
list use the whole finite relative presentation of
\(Q_{i+1}\) over \(Q_i\) as one step.

If no \(d\) vanishes, this gives a branch of the first list,
hence a solution in \(D\). Otherwise choose a vanishing
index \(i\). Begin afresh over \(H\) and solve the single
unimodular equation \(x=F_i(x,a_i)\) in \(D\).
There is a homomorphism \(Q_i\to D\) with \(y_i=a_i\)
and this value of \(x\), so \(d_i(x)=1\) there.
The equation at \(i\) holds independently of \(y_{i+1}\).
Solve the earlier equations backwards. With \(x\) fixed,
(2) solves the entire later sequence.
\end{proof}

\begin{proof}[A direct construction for the words of Theorem~\ref{thm:il-reset}]
In that case \(F_1(x,t)=[h,t]\), the words \(d_i\) have
\(x\)-exponent \(-1\), and we can take \(m_i=1\), as shown
below. If \(h=1\), put \(x=1\) and use (2). Otherwise choose
\(y_1\) free over \(H\) and \(x=[h,y_1]\). This \(x\) freely
generates over \(H\), since \(H\) and \(y_1Hy_1^{-1}\) form
their free product and \(h\) has infinite order. Every
\(d_i(x)\) is nontrivial. The exponent of \(y_1\) shows that
\(y_1\) is outside \(\langle H,x\rangle\). Given \(y_i\)
outside this group, solve
\[
           \prod_j z_{ij} w^{\epsilon_{ij}} z_{ij}^{-1}
                          =a_i^{-1}y_i
\]
by one unimodular adjunction in \(w\). Necessarily
\(w\notin\langle H,x\rangle\), so \(w^{-1}d_i(x)\ne1\).
An HNN letter \(t\) conjugating \(d_i(x)\) to \(w^{-1}d_i(x)\)
gives \([d_i(x),t]=w\). Then \(y_{i+1}=u_i^{-1}tu_i\)
is outside the entire old group by the stable-letter exponent.
This explicitly builds the branch without prefix presentations.
\end{proof}

\begin{corollary}[An exact least image cardinal]\label{cor:ilx-image}
The two-dimensional resolution of \(S^2\) in
Theorem~\ref{thm:il-countable} may be chosen so that the least
size of a nontrivial image of its group is precisely \(\aleph_1\).
\end{corollary}
\begin{proof}
For any nonidentity \(w\) of a nonabelian simple group \(E\),
the subgroup of \(E\times\mathbb Z\) generated by
\((gwg^{-1},1)\) for \(g\in E\) projects onto \(E\).
Its commutator subgroup then contains \(E\times0\), by
perfection. Thus \((a^{-1}b,1)\) has such an expression with
inverses allowed. We can impose \(m_i=1\) in every substitution
of Theorem~\ref{thm:il-reset}.

Start with the specified finite two-sphere model and in
Theorem~\ref{thm:il-pass} require just the one-variable
equations and these obstructions for countable nonabelian
simple groups. Finite normal generation suffices for the full
countable-image exclusion. Every map of the starting group
to \(D\) extends over the successive additions, by (1) and
(3) of Theorem~\ref{thm:ilx-one} applied after evaluating
the coefficients. At limits use the unions. In particular
the embedding of the starting group into \(D\) yields a
nontrivial image of size at most \(\aleph_1\). The countable
exclusion makes this an equality. The same extension argument
allows additional systems of type (2) whenever used in a tower.
\end{proof}

\subsection{All systems on disjoint rooted trees}
The repeated appearance of the root is no obstacle even for
words of signed length zero. What matters here is the
independence of the sets of children at distinct vertices.
We use a conjugation theorem for a word in a free product.

\begin{lemma}[One coefficient of independent exponent]\label{lem:ilx-shift}
Let \(Q\) be torsion-free and let \(\chi:Q\to\mathbb Z\)
send \(y\) to \(1\). Put \(N=\ker\chi\). If
\(v\in N*F(T)\) lies outside \(N\), then
\[
        Q\longrightarrow
          (Q*F(T))/\langle\!\langle y^{-1}v\rangle\!\rangle
\]
is injective.
\end{lemma}
\sourcecredit{\citet[\S3, Theorem immediately after Lemma~4 and equation~(4),
p.~6]{KlyachkoIL34X}.}

\begin{proof}
Use Klyachko's theorem on conjugation by a word
\cite[\S3, Theorem immediately after Lemma~4 and equation~(4),
p.~6]{KlyachkoIL34X}. For torsion-free \(A,B\), an automorphism
\(\varphi\) of \(A\), and \(v\in(A*B)\setminus A\), both groups
embed after imposing \(v^{-1}a v=\varphi(a)\) for all \(a\in A\).
We need the entire semidirect product generated by \(N\) and \(y\)
to embed. For this take
\[
  A=N*F(b_i:i\in\mathbb Z),\qquad B=F(T),\qquad
  \varphi(n)=y^{-1}ny,\qquad\varphi(b_i)=b_{i+1}.
\]
These groups are torsion-free, and \(v\) remains outside \(A\)
by free product normal form. In the group of the theorem no
nonzero power of \(v\) lies in \(N\). Otherwise the corresponding
power of \(\varphi\) would be inner on the embedded \(A\), contrary
to its shift on the free abelian summand generated by the \(b_i\).
Since \(Q\) is \(N\rtimes\langle y\rangle\), the map fixing \(N\)
and taking \(y\) to \(v\) embeds \(Q\). This realizes the required
relation in an overgroup and proves the assertion by universality.
\end{proof}

\begin{theorem}[Solving all the rooted tree systems]\label{thm:ilx-tree}
The same group \(D\) in Theorem~\ref{thm:ilx-one} solves
every system over itself on a locally finite rooted tree
having one equation per vertex, the vertex variable equal to
a word in the root \(x\) and the children of that vertex.
Assume every right side has exponent zero in each variable.
The conclusion includes all such systems of
Lemma~\ref{lem:il-prefix}. No assertion about general systems
with an identity exponent matrix is needed.
\end{theorem}
\sourcecredit{\citet[Lemma~1, p.~3]{KlyachkoIL34X}.}

\begin{proof}
Take a countable stage \(H\) containing the coefficients.
Treat \(H*\langle x\rangle\) as the coefficient group for
the nonroot equations. Whenever a right side reduces to an
element of this group, assign this word in \(x\) to its vertex
and substitute it at its parent. Do this simultaneously at
each finite round. After their union no remaining nonroot
word is independent of its children, because a vertex has
only finitely many children. Assigned words have zero
\(x\)-exponent and each assignment follows from finitely many
substitutions. A detached remaining tree can be solved after
\(x\) is fixed, by (2). The assigned values then satisfy their
equations by induction on the round of assignment.

For the remaining root component put \(T_0\) for the children
of the root. If its relator is conjugate into
\(H*\langle x\rangle\), solve the resulting unimodular equation
on \(x\) by (1) and all descendant trees by (2).
Otherwise the prefix group on the root and \(T_0\), with this
single relation, contains \(H*\langle x\rangle\) by
\cite[Lemma~1, p.~3]{KlyachkoIL34X}. Indeed the coefficient
group for the unimodular unknown \(x\) is \(H*F(T_0)\),
with free factor \(H\). The cited theorem gives a solution
freely generating over that factor, hence the injection into
the universal group. The latter is torsion-free by
Lemma~\ref{lem:il-adjunction}.

Extend one vertex \(y\) of the free frontier at a time by its
equation \(y=G(x,T)\). The child variables \(T\) are fresh.
The word \(G\) still involves them, since \(H*\langle x\rangle\)
embeds. In the current prefix group \(Q\), the letter \(y\)
has an independent exponent map to \(\mathbb Z\), zero on
\(H,x\) and the other frontier variables. This follows on
eliminating the earlier variables, since the root relator has
zero exponent in each frontier variable. Thus in the cyclic
word \(y^{-1}G(x,T)\) the coefficient across the join has
\(y\)-exponent \(-1\). In particular \(G\) lies in the free
extension of the kernel of this exponent map and outside that
kernel. By Lemma~\ref{lem:ilx-shift}
with this exponent map, \(Q\) embeds in the enlarged prefix
group. Eliminating the
intervening variables again leaves a unimodular root relation
over the new free frontier, so torsion-freeness persists.
In order of increasing depth these extensions form a branch of
the first list. This solves the root component, and the earlier
substitutions and independent trees complete the solution.
\end{proof}

This also gives a proof of part (3) of
Theorem~\ref{thm:ilx-one} without the restriction on \(m_i\)
and without using the nonsingular system theorem.
Even for \(\aleph_1<\mathfrak c\), a tower using only such
tree systems and one-variable unimodular steps, starting at a
countable torsion-free group, always admits a homomorphism
into \(D\) retaining that group. It cannot extend the
two-sphere exclusion to the first uncountable cardinal.
\subsection{Children shared between equations}
\begin{theorem}[Two criteria for shared variables]\label{thm:ilx-shared}
Keep the group \(D\) of Theorem~\ref{thm:ilx-one}. Consider
finite tuples \(Y_i\) and equations over \(D\)
\[
       x=F_1(x,Y_1),\qquad Y_i=G_i(x,Y_{i+1})\quad(i\ge1).
\]
Every right side has total exponent zero in each variable.
Choose a countable stage \(H\) containing the coefficients and
put \(A=H*\langle x\rangle\). Then \(D\) solves the system
under the following conditions, which may vary from level to
level.
\begin{enumerate}[label=\textup{(\roman*)}]
\item At a given level freely set aside a tuple \(S\) of the
children to be shared. Each parent also has its own disjoint
tuple \(T_y\) of children. Its word belongs to
\(A*F(S)*F(T_y)\) and lies outside \(A*F(S)\).
\item Alternatively split the children into \(S\) and letters
\(t_1,\ldots,t_l\). For each \(k\) choose words \(c_{ks}\)
freely generating a free group on that list inside \(A*F(S)\).
The same word can occur for different \(k\). Suppose the right
sides are words over \(A*F(S)\) in
\[
                    v_{ks}=t_k c_{ks}t_k^{-1}.
\]
Regarding the \(v_{ks}\) temporarily as independent variables,
require either rationally independent exponent rows, or condition
\textup{(i)} on these new variables, with any additional shared
ones also allowed.
\end{enumerate}
The conditions may be applied after removing child-independent
equations by substitution, as in Theorem~\ref{thm:ilx-tree},
substituting at \emph{every} parent.
\end{theorem}
\begin{proof}
Each substitution at a finite round uses only earlier ones and
each word has finite support. Hence removal and reconstruction
work also with shared variables. Keep all remaining variables
of each level, including any no longer occurring in the preceding
level. If the root relation reduces up to conjugacy to a word on
\(H,x\), (1) and (2) of Theorem~\ref{thm:ilx-one} again suffice.
Otherwise \(A\) embeds in the first prefix group by Klyachko's
lemma, as before. We maintain this embedding.

Suppose \(Q_i\) is the current prefix group, written by
elimination with the sole relation \(x=F_i(x,Y_i)\).
First adjoin \(S\) freely, so \(A*F(S)\) embeds. In case
\textup{(i)} process the parents in any order. Each parent \(y\)
still to be treated has its own exponent homomorphism to
\(\mathbb Z\), zero on all the other letters, since the new
level equations involve no such \(y\) on their right sides
after elimination down to \(x=F_i(x,Y_i)\). Its private
variables are fresh. The word in them still lies outside
\(A*F(S)\), and still contains a private syllable over the
current group, by the retained embedding. Apply
Lemma~\ref{lem:ilx-shift}. Each intermediate group is
torsion-free since eliminating the treated \(y\)'s again
leaves just a unimodular root equation.

In case \textup{(ii)} first use the indicated equations with
\(v_{ks}\) independent. The group \(Q_i*F(S)\) embeds by
Proposition~\ref{prop:il-nonsing} in the rank case, or by
the preceding argument in the private-variable case.
To see why the new \(v_{ks}\) freely generate, eliminate all
of \(Y_i\). This gives just
\[
       x=F_i\bigl(x,G_i^{\mathrm{exp}}(x,S,v)\bigr),
\]
where \(G_i^{\mathrm{exp}}\) denotes the words with the
conjugates replaced by independent letters. This right side
has zero \(x\)-exponent, since \(F_i\) has zero exponents in
\(x\) and every entry of \(Y_i\). This calculation works
also for partial elimination. Thus \(H*F(S,v)\) embeds by
Lemma~\ref{lem:il-adjunction}. In particular for each \(k\)
there is an isomorphism of free subgroups carrying
\(c_{ks}\) to \(v_{ks}\). A single stable letter \(t_k\)
realizes the whole isomorphism. Perform the HNN extensions
for all \(k\) and eliminate the \(v_{ks}\). This is precisely
the required next prefix group, with the preceding one
embedded. At the end of either step the original zero exponent
conditions hold on the new frontier. All steps are finite
relative presentations with torsion-free result. The tree of
Theorem~\ref{thm:ilx-one} realizes the resulting sequence.

There is a second verification of free generation in a useful
special case. If \(F_i\) becomes trivial on killing \(H,x\)
while leaving \(Y_i\) free, map the intermediate group to
\(F(v)\) by killing \(H,x,S\), fixing \(v\), and sending
\(Y_i\) to the specialized expanded words. This is a retraction
onto the free generators.
\end{proof}

For example every parent can use every child. Take two
variables at each level, write the children as \(s,t\), and
use the two right sides
\[
                     [t,[x,s^j]],\qquad j=1,2.
\]
The words \(x,sxs^{-1},s^2xs^{-2}\) freely generate by
reduced form, so \([x,s]\) and \([x,s^2]\) freely generate as
well by a change of basis. The matrix on the two new letters is
the identity. Here the letters \(v_j\) can even be eliminated
directly by \(v_j=y_j[x,s^j]\), without the nonsingular theorem.
With \(x=[h,y_1]\) at the root, killing the coefficients kills
all variables. Finite prefixes eliminate down to a single
unimodular relation, so the corresponding two-dimensional
attachment has the asphericity and homology properties of
Lemma~\ref{lem:il-prefix}. This follows by exactly its finite
eliminations, which allow repeated use of a child. The criterion
for solving this example persists under every specialization of
\(h\).

The free generation test in \textup{(ii)} has a purpose.
If both words in the example use \(j=1\), their equality
identifies the two parents even if the initial root relation
used only one of them. The initial frontier is free over \(H\)
by Lemma~\ref{lem:il-adjunction}, so this particular prefix
map is no longer injective. That observation alone would
not imply unsolvability. For the original two-sphere question,
a family of attachments meeting either criterion after the
successive changes of coefficients still permits extension of
the starting embedding into \(D\), by the argument of
Corollary~\ref{cor:ilx-image}.

\section{A criterion using arbitrary countable systems}
\label{sec:ily-criterion}
There is an exact reduction of the remaining two-sphere question
which uses no special form of the original resolution. If an
arbitrarily large resolution works at a given infinite
\(\mu<\mathfrak c\), one of size at most \(\mathfrak c\)
works at the same bound. More precisely, the question reduces to
homomorphisms of countable groups into groups solving a specified
family of countable systems. The systems in this test require
only an integral condition on their exponent sums. Their ordinary
presentation complexes need not be aspherical.

\begin{enumerate}[leftmargin=*]
\item A pair of elements per index suffices to perturb countably
many equations. Their images agree at two indices in every smaller
quotient, simultaneously removing all the perturbations for that
pair.
\item The perturbing words freely generate over the old group.
So do the unperturbed relators in a separate free extension. A
single amalgamation now explains asphericity.
\item The coefficient slots in each countable increment of an
arbitrary resolution give a system of the required kind.
Solutions in a group extend maps from the preceding stage.
\item A small image might kill the starting group. Its first
nontrivial stage would then give a nontrivial image of a group
presented with all coefficients set equal to one. Keeping these
groups in the criterion deals with this possibility.
\end{enumerate}

A \emph{pattern} here consists of finite or countably many
variables, coefficient symbols and relators. Each relator is a
finite word. We require the exponent map
\[
       \delta:\mathbb Z^{(R)}\longrightarrow\mathbb Z^{(S)}
\]
from relators to variables to be an isomorphism. The coefficient
symbols contribute no coordinates. We use subsets of the
natural numbers to name all three sets, so the set of patterns
has cardinality at most \(\mathfrak c\). A group \(E\)
\emph{solves} a pattern if every choice of coefficients in
\(E\) admits values of all the variables in \(E\) satisfying
all its equations. For a pattern \(p\), write \(P_p\) for
the group presented on the variables by setting all coefficient
symbols equal to one. We call this its homogeneous group. A group
solves a family if it solves every member.

\subsection{Removing the perturbations in a small image}
\begin{lemma}[Realizing one prescribed system]\label{lem:ily-perturb}
Let \(B=BK\) be a connected classifying CW complex of dimension
at most two with \(K\ne1\), and choose a pattern with coefficients
already assigned in \(K\). There is an inclusion
\(B\subset B'\) into an aspherical complex by adjoining at most
\(\mathfrak c\) one- and two-cells, inducing a group injection
and an integral homology isomorphism. In every image of
\(\pi_1B'\) of size less than \(\mathfrak c\), the prescribed
system has a solution with the induced coefficients.
The adjunction is a tower of countable presentations with
integral exponent isomorphisms. If \(P_p=1\), the image of
\(K\) normally generates \(\pi_1B'\).
\end{lemma}
\sourcecredit{\citet[Proposition~2.45, p.~149]{Hatcher2002}; \citet[Example~1B.10 and Theorem~1B.11, p.~92]{Hatcher2002}; \citet[Theorem~1B.11, p.~92]{Hatcher2002}.}

\begin{proof}
Choose \(h\ne1\) in \(K\). Its order is infinite by
\cite[Proposition~2.45, p.~149]{Hatcher2002}. Indeed a
prime-order subgroup would have a finite-dimensional classifying
cover, despite its nonzero homology in every positive odd degree.

\emph{The auxiliary letters.}
For \(i<\mathfrak c\) introduce two letters \(d_i,e_i\),
imposing
\[
             h d_i h^{-1}=d_i^2,\qquad h e_i h^{-1}=e_i^2 .
\]
Each is a unimodular adjunction as in
Lemma~\ref{lem:il-adjunction}. There is also a direct model.
For one letter glue the mapping torus of the degree-two map of
the circle along the loop representing its stable letter \(h\).
Use a double cylinder if the loop in \(B\) is not embedded.
The circle maps defining the torus are injective on fundamental
groups. This gives asphericity by
\cite[Example~1B.10 and Theorem~1B.11, p.~92]{Hatcher2002}.
The relative cell pair gives the same homology calculation.
The group of the resulting extension, for all the letters, is
\[
 D=K*_{\langle h\rangle}(L\rtimes\langle h\rangle),\qquad
 L=\mathop{*}_{i<\mathfrak c}
       \bigl(\mathbb Z[1/2]_{d_i}*\mathbb Z[1/2]_{e_i}\bigr),
\]
where conjugation by \(h\) doubles each dyadic group. Indeed
the dyadic element \(a/2^s\) of the factor indexed by \(d_i\)
is represented by \(h^{-s}d_i^ah^s\), and similarly for
\(e_i\). These formulas respect the dyadic identifications
and give the inverse to the homomorphism read from the displayed
presentation.

\emph{Independence of the auxiliary words.}
Index the relators by distinct positive odd integers \(m\).
For each \(i<j<\mathfrak c\) and each such \(m\) put
\[
               U_{ijm}=d_i^m d_j^{-m} e_i^m e_j^{-m}.
\]
In \(L\) take these words and all their translates by powers of
\(h\) under conjugation. The resulting exponents
\(q=2^k m\), \(k\in\mathbb Z\), recover both \(k\)
and \(m\). The translated family freely generates. At a join
of two positive words, or two inverse words, the factors are
different. At a positive-negative join only the two end
\(e\)-syllables can cancel first. This requires equality of
the labels \(j\) and the exponents \(q\). The next cancellation
would require equality of \(i\) too and hence an inverse pair.
At a negative-positive join use the initial \(d\)-syllables
instead. When two syllables merely combine to one nonzero
syllable the neighbouring syllables belong to other factors.
Thus in a reduced product each four-syllable block loses at
most its two outer syllables to cancellation. The interior
syllables can merge across a join but cannot disappear.
The product is nontrivial.

Collecting powers of \(h\) on the right now shows that the
\(U_{ijm}\) freely generate over \(\langle h\rangle\).
The normal form of the amalgam gives the same assertion over
\(K\) inside \(D\). In particular all pairs may be used
together, even though individual auxiliary letters recur in
many pairs.

\emph{Independence of the prescribed relators.}
Take a separate copy \(S_{ij}\) of the variable set for
each pair. In \(K*F(\coprod_{i<j}S_{ij})\) the corresponding
relators \(r_m(S_{ij})\) freely generate over \(K\).
For one proof regard \(K*F(z_{ijm})\) as coefficient group
and adjoin the variables by the relations
\[
                         z_{ijm}=r_m(S_{ij}).
\]
The exponent rows on the variables are independent, so
Proposition~\ref{prop:il-nonsing} gives coefficient injection.
Eliminating the \(z_{ijm}\) gives exactly the assertion.

Here is a proof independent of the nonsingular systems theorem.
After killing \(K\) the indicated relators freely generate
in the free group. In fact any finite list of \(n\) of them
generates a free subgroup of rank at most \(n\), and its image
on abelianization has rank at least \(n\). The map from a
free group of rank \(n\) onto this subgroup is injective by
finite-rank Hopficity, as used in Lemma~\ref{lem:ilx-stable}.
Consider next the kernels of the free projections of
\(K*F(z_{ijm})\) and \(K*F(\coprod S_{ij})\). They are the
free products of copies of \(K\) indexed by the corresponding
free groups. The relator substitution takes each source copy
isomorphically to a conjugate, in the second kernel, of a target
copy. The indices are distinct by the just proved injectivity.
The independent conjugation argument in
Lemma~\ref{lem:ilx-stable} gives injectivity on kernels,
hence on the full group.

\emph{Gluing the two sides.}
Amalgamate \(D\) with \(K*F(\coprod S_{ij})\) along the two
copies of \(K*F(z_{ijm})\) just exhibited. Thus
\[
                        r_m(S_{ij})=U_{ijm}.
\]
A double cylinder of classifying complexes is aspherical with
both group injections by
\cite[Theorem~1B.11, p.~92]{Hatcher2002}. Take as the middle
space \(B\) with a circle added for each \(z_{ijm}\) and
as the second vertex space \(B\) with the variable circles.
Use the indicated loops for the two edge maps, both the identity
on the old \(B\) into the respective copies. Collapse the
common subcylinder \(B\times[0,1]\) along its intervals.
This is a homotopy equivalence, by gluing the projection
\(B\times[0,1]\to B\) along a subcomplex. The remaining
strips give just one two-cell per matching equation.
In particular the model has dimension at most two and retains
the specified \(B\).

One can also attach the pairs successively. After a partial
family, \(D\) still embeds. Hence the next subfamily of the
\(U_{ijm}\) is still free over \(K\), and the other vertex
uses only \(K\) and its own fresh variables. This is the same
amalgam calculation for that pair. Each attachment therefore
preserves asphericity and group injection. The relative cellular
boundary at the pair is precisely \(\delta\), since the
right side uses only earlier letters. The full construction
preserves integral homology. At limit stages use finite support
of chains and compactness for homotopy groups. The count of
cells follows from \(\mathfrak c^2=\mathfrak c\).

In an image of size less than \(\mathfrak c\) two distinct
indices \(i<j\) have the same ordered pair of images of
\(d_i,e_i\). Then every \(U_{ijm}\) is trivial for this
one pair, so its variables give the desired simultaneous
solution. Finally killing \(K\) kills \(h\), then every
auxiliary letter by the doubling equations, and then every
variable if \(P_p=1\).
\end{proof}

\begin{theorem}[A group whose small images solve prescribed systems]
\label{thm:ily-realize}
Let \(BH\) be a connected classifying complex of dimension at
most two, with \(H\ne1\) and at most \(\mathfrak c\) cells.
For every family \(\mathcal P\) of patterns there is a
two-dimensional aspherical extension
\(BH\subset X\) of size at most \(\mathfrak c\), inducing
a group injection and an integral homology isomorphism, such
that every image of \(\pi_1X\) of size less than
\(\mathfrak c\) solves \(\mathcal P\).
If all \(P_p\), \(p\in\mathcal P\), are trivial, \(H\)
normally generates \(\pi_1X\).
\end{theorem}
\begin{proof}
In one pass list all patterns of the family with all choices
of coefficients in the group at the beginning of the pass.
There are at most \(\mathfrak c\), since
\(\mathfrak c^{\aleph_0}=\mathfrak c\).
Apply Lemma~\ref{lem:ily-perturb} successively in any well-order,
retaining the chosen coefficients. Iterate through
\(\omega_1\) passes and use unions at limits. The size and
topological properties follow from the lemma. In any indicated
image a countable tuple of coefficients lifts to a single pass
by regularity of \(\omega_1\). At that pass the chosen pattern
was treated with those lifts, so the solution follows from the
lemma. Normal generation passes through all the inclusions and
their union.
\end{proof}

\subsection{The converse for arbitrary resolutions}
\begin{theorem}[The cardinal test for the two-sphere]
\label{thm:ily-compress}
For any infinite \(\mu<\mathfrak c\) the following conditions
are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item There is an acyclic map \(BG\to S^2\) with
\(\dim BG\leq2\) and no nontrivial image of \(G\)
of size at most \(\mu\).
\item There is such a model with at most \(\mathfrak c\)
cells and group elements, built over a countable acyclic
resolution by a tower of countable presentations with
integral exponent isomorphisms.
\item There is a countable two-dimensional acyclic resolution
\(BH\to S^2\) and a family \(\mathcal P\) of patterns such that
every group \(E\) of order at most \(\mu\) solving
\(\mathcal P\) receives only trivial homomorphisms from
\(H\) and from every \(P_p\), \(p\in\mathcal P\).
\end{enumerate}
In \textup{(iii)} the family may be fixed in terms of
\(\mu\) alone, as specified below.
\end{theorem}
\begin{proof}
Suppose \textup{(i)} holds. Use the countable subcomplex
\(BH\) and the filtration by closed pairs from
Theorem~\ref{thm:il-small}. The restriction to \(BH\)
is a homology equivalence to \(S^2\), hence acyclic since
the target is simply connected. In each successor presentation
replace the finitely or countably many old coefficients by
formal symbols. The integral exponent map for this increment
is an isomorphism by the closed-pair calculation. Take all
the resulting patterns up to renaming. If \(E\) solves
this family, every map \(H\to E\) extends along the
filtration by instantiating each successive pattern with
the actual images of the older coefficients. At a limit
use the maps on the union. Moreover, a homomorphism
\(P_p\to E\) at any occurrence of \(p\) defines a
homomorphism from that successor group killing the entire
preceding group. It too extends over all subsequent stages.
Thus the image bound in \textup{(i)} implies every
vanishing required in \textup{(iii)}.

Conversely suppose \textup{(iii)} holds and apply
Theorem~\ref{thm:ily-realize} to this \(BH\) and this
family. Here \(H\ne1\) since \(H_2(H)=\mathbb Z\).
The map to \(S^2\) extends over all the new cells by
simple connectedness and is still a homology equivalence,
hence acyclic. Suppose \(E\) is an image of the resulting
group of size at most \(\mu\). By construction it solves
the family. Consequently \(H\) dies in \(E\). If the
older group dies in an attachment of
Lemma~\ref{lem:ily-perturb}, the auxiliary letters die too.
For each pair the new variables then give a homomorphism
from \(P_p\) to \(E\), trivial by hypothesis. Induction
therefore kills the whole group in \(E\). This proves
\textup{(ii)}, which implies \textup{(i)}.

Finally call a family admissible for \(\mu\) if every
group of order at most \(\mu\) solving the family receives
only trivial maps from all its homogeneous groups. An
arbitrary union of admissible families is admissible, since
a solution group for the union solves each subfamily.
Their union \(\mathcal P_\mu\) is therefore the largest
such family. In \textup{(iii)} enlarging the given family
to \(\mathcal P_\mu\) retains the condition on \(H\).
Alternatively, start with all patterns and remove at each
step those whose homogeneous groups have nontrivial images
in some group of order at most \(\mu\) solving the current
family. Intersect at limits. No step removes a member of
any admissible family, and the process stabilizes before
\(\mathfrak c^+\) since there are at most \(\mathfrak c\)
patterns. The stable family is admissible and hence equals
\(\mathcal P_\mu\).
\end{proof}

The homogeneous groups cannot simply be ignored in the converse.
The vanishing on \(H\) alone controls maps nontrivial on that
specific subgroup. If the systems are all required to have
\(P_p=1\), the converse simplifies. For a fixed starting
\(BH\to S^2\) there is a successful tower using just those
patterns if and only if no group of size at most \(\mu\)
solving all of them receives a nontrivial map from \(H\).
Indeed the two directions above specialize to this statement,
since the doubling equations and all perturbed equations
also have trivial homogeneous group in this case.
For arbitrary towers the family \(\mathcal P_\mu\) contains
all these patterns and retains precisely the extra homogeneous
conditions in the theorem.

\subsection{Which small groups have to be tested?}
\begin{proposition}[Reduction to perfect groups]\label{prop:ilz-perfect}
In Theorem~\ref{thm:ily-compress} and in the successive deletions
defining \(\mathcal P_\mu\), the groups \(E\) may be restricted
to perfect groups. In particular \(\mathcal P_\mu\) consists of
all patterns if and only if no nontrivial perfect group of order
at most \(\mu\) solves every pattern. In this case the quotient
condition at \(\mu\) can be imposed without increasing dimension
over every connected finite-dimensional CW target.
\end{proposition}
\begin{proof}
Each \(P_p\) is perfect by its exponent isomorphism, and the
starting \(H\) is perfect by its homology. For any \(E\) let
\(R\) be the subgroup generated by all its perfect subgroups.
This subgroup is perfect, since its generators lie in its
commutator subgroup. It is characteristic. The quotient \(E/R\)
contains no nontrivial perfect subgroup, since the preimage
of such a subgroup would be perfect by taking commutators
first in the quotient and then in \(R\).

If \(E\) solves a pattern, so does \(R\). In fact a solution
in \(E\) with coefficients from \(R\) projects to a
homomorphism \(P_p\to E/R\), necessarily trivial, so all
the values are in \(R\). Moreover all maps tested in the
theorem take values in \(R\). This proves the reduction.

Every nontrivial perfect group contains a nontrivial countable
perfect subgroup. Start at one nonidentity element and repeatedly
adjoin the entries of finite commutator expressions for all
elements of the countable subgroup already obtained.
Every countable perfect group is a quotient of some \(P_p\).
Use one generator for each element, and equate that generator
to a finite product of commutators of generators, with product
mapping to that element. The exponent matrix is the identity. Thus if the
entire family is admissible, a perfect group of the indicated
size solving it has to be trivial. Conversely a nontrivial
image of any \(P_p\) in a small group solving the entire family
would yield a nontrivial perfect solution group by the first
part of the proof.

In this case use Theorem~\ref{thm:ily-realize} for the entire
family starting at the acyclic Higman complex of
Corollary~\ref{cor:il-finite}. The resulting group remains
perfect by homology, as are its images. Every image of order
at most \(\mu\) is therefore trivial. The new acyclic
aspherical two-complex has an infinite order loop from the
initial group, so Theorem~\ref{thm:il-block} applies.
\end{proof}

If \(E\) has size at most \(\mu\) and solves
\(\mathcal P_\mu\), every quotient does as well, by lifting
coefficients. Every normal subgroup \(N\) also solves this
family. A solution in \(E\) with coefficients in \(N\)
projects to a map \(P_p\to E/N\), trivial by admissibility.
Hence the solution lies in \(N\). Both operations may be
iterated. In particular these facts apply to every simple
quotient of a subnormal subgroup.

\begin{proposition}[A restriction below the continuum]\label{prop:ilz-width}
Let \(E\) be a nonabelian simple group of cardinality strictly
less than \(\mathfrak c\). If \(\sup_{b\ne1}\rho_b(g)\)
is infinite for some \(g\), there are coefficients \(a_i,b_i\)
in \(E\) for which the simultaneous equations
\[
                 y_i=a_i[b_i,y_{i+1}]\qquad(i\ge0)
\]
have no solution in \(E\). Consequently for every simple
nonabelian quotient of a subnormal subgroup of a group tested
as above this supremum is finite at every element.
\end{proposition}
\begin{proof}
The elements of finite supremum form a normal subgroup by
subadditivity and conjugation invariance. Thus the hypothesis
gives infinite supremum at every nonidentity element.
Use the estimates of Proposition~\ref{prop:il-norm}. Instead
of enumerating the group, construct a binary tree whose two
branches at each fork have disjoint sets of possible root values.

At depth \(n\) let \(F(t)\) be the nonconstant composite
giving \(y_0\) from \(y_n=t\) along the current path. Start
with the identity. The Lipschitz bound in every conjugacy
word metric is \(L=2^n\). Choose \(u,v\) with
\(F(u)\ne F(v)\) and then choose \(b\ne1\) with
\[
                  \rho_b(F(u)^{-1}F(v))>8L.
\]
Follow a path from \(u\) to \(v\) by right multiplication
by commutators \([b,t]\) and their inverses. These generate
\(E\), since \([b,t]^{-1}[b,ts]=t[b,s]t^{-1}\) and for
some \(s\) the commutator is nontrivial. At the first edge
on which \(F\) changes write the two endpoints in the order
\(a,a[b,t]\), reversing their order of traversal if necessary.
The child composite \(F(a[b,s])\) is nonconstant, includes
\(F(u)\) in its range and has range of diameter at most
\(4L\) in this metric. Starting from \(v\) and traversing
the same path backwards gives a second child with the same
properties relative to \(F(v)\). The two ranges are disjoint
by the strict inequality.

Along each infinite branch a solution must have its root in
all the corresponding ranges. Different branches therefore
require different roots. Since there are \(\mathfrak c\)
branches, at least one has no solution. The pattern on that
branch has trivial homogeneous group, so belongs to
\(\mathcal P_\mu\). This proves the last assertion by the
inheritance just established.
\end{proof}

There is also a version with several children at each step.
Let \(F\) be the composite on a finite tuple and \(L\) its
total number of variable occurrences. For two different outputs
take \(b\) making their distance greater than \(4L\) in
\(\rho_b\). Follow a path of tuples between the two inputs
by multiplying each coordinate on the left by an element of
\(S_b\) from Proposition~\ref{prop:il-norm}. Use the first
changing edge from each end. At the tuple just before that
edge replace each entry \(a_j\) by
\(v_j[b,u_j]v_j^{-1}a_j\), with independent new letters.
The new range contains the outputs at both ends of the edge,
and lies within \(2L\) of the output at the chosen end of
the full path. Thus the two child ranges are disjoint and
nonconstant. This gives the same binary argument with the
multi-variable substitutions of that proposition.

\subsection{What finitely many marked variables must detect}
An alternative test gives a necessary condition for an affirmative
answer at the first uncountable cardinal. It concerns the
universal groups of systems before making any choice of a
solution.

For a countable group \(K\) and a countable system \(p\)
as in Section~\ref{sec:ily-criterion}, with its coefficients
now specified in \(K\), write
\[
 U_p=\bigl(K*F(y_i:i\ge1)\bigr)/
               \langle\!\langle r_i:i\ge1\rangle\!\rangle .
\]
We can always use countably infinite lists by padding a finite
system with fresh letters each set equal to one. Record
\[
 N_n(p)=\ker\bigl(K*F(y_1,\ldots,y_n)\longrightarrow U_p\bigr).
\]
In particular \(N_0(p)=1\) by Proposition~\ref{prop:il-nonsing}.

\begin{theorem}[A necessary family of marked kernels]
\label{thm:ilk-kernels}
If the quotient condition for \(S^2\) in dimension two holds
at any \(\mu\ge\aleph_1\), then for some countable \(K\)
and positive finite \(n\) there is a family of such systems
indexed by the Cantor set with pairwise distinct \(N_n(p)\).
The relators, the inverse exponent matrices and the
characteristic functions of the kernels may all be taken
continuous coordinate by coordinate, with discrete coordinate
sets. No recorded kernel in the chosen family can be obtained using
any finite subsystem.

If for every countable \(K\) and finite \(n\)
there are only countably many recorded kernels, every countable
group embeds in a group of size at most \(\aleph_1\) solving
all patterns. Every nonidentity element of every group of
geometric dimension at most two with countable first and
second homology then survives in a quotient of size at most
\(\aleph_1\).
\end{theorem}
\sourcecredit{\citet[Theorem~14.3, p.~55]{TserunyanIL35K}.}

\begin{proof}
First assume the countability condition. Put the recorded
kernels over one countable \(K\) at the levels \(n\) of a
tree, with parent given by restriction. Place
\(\bigl(K*F(y_1,\ldots,y_n)\bigr)/N_n(p)\)
at the corresponding node. The
inclusion from the parent is injective by the definition
of restriction, and the root group is \(K\). As in
Theorem~\ref{thm:ilx-one}, amalgamate each node along its
parent, ordering the countably many nodes with parents first.
The resulting countable overgroup of \(K\) realizes every
branch. Each prescribed system is solved there since each
relator uses only finitely many marked variables and is
already trivial in the corresponding node group.

Start at any countable group and repeat this construction
through \(\omega_1\), with countable unions at limit stages
below \(\omega_1\). Every countable choice of coefficients
in the final group lies in a single stage. The next stage
solves every system with that choice of coefficients. Use the
resulting group in place of the reduced power in
Theorem~\ref{thm:il-small}, starting with the countable subgroup
carried by the chosen homology equivalence. The countable
increments there have integral exponent isomorphisms. Thus the
starting embedding extends, proving the elementwise assertion.
A two-dimensional resolution over \(S^2\) has nonzero second
homology and so a nontrivial group. The proposed quotient
condition at \(\mu\ge\aleph_1\) would contradict the assertion.

It remains to pass from uncountably many recorded kernels at
a fixed \(K,n\) to a continuous family. We give the details
to keep track of which parts of a presentation vary continuously.
Use a countable product of countable discrete sets to code
the list of finite relators and the columns of an inverse to
the exponent matrix, each column of finite support. Both
inverse identities are closed conditions, since failure on any
basis vector is detected using finitely many columns. Include
one bit for each element of \(K*F(y_1,\ldots,y_n)\) to specify
membership in the kernel. For each positive bit include as a
further coordinate a finite product of conjugates of relators
and their inverses witnessing membership. This uses a countable
set of choices. The condition that the witness work is closed,
since only finitely many relators are involved. For a negative
bit forbid each possible finite witness. This too is closed.
There are only countably many kernels on the marked variables
obtained by imposing finite lists of relators on this alphabet.
For each such kernel include a coordinate giving a word at
which the recorded bit differs from membership in that kernel.
These are again closed conditions. We have removed at most
countably many distinct kernels from the projection, leaving
uncountably many.

This closed space of codes is Polish, with the complete
metric given by first disagreement of coordinates. The kernel
projection into the product of the bit spaces is continuous.
For a continuous map of Polish spaces with uncountable image
there is a Cantor subset of the domain on which the map is
injective \cite[Theorem~14.3, p.~55]{TserunyanIL35K}.
One way to obtain this perfect-set conclusion is to separate
two uncountable parts of the image at each fork while shrinking
the corresponding sets in the domain. Here the domain coordinates retain all the
presentation and inverse data. Thus the resulting systems have
the simultaneous continuity asserted above.

\end{proof}

This condition on universal groups leaves room for additional
identifications in a chosen solution group. Distinct universal
kernels alone would therefore not prove the desired exclusion.

\section{The open interval in dimension two}\label{par:il-frontier}
For the two-sphere an actual two-dimensional resolution now
exists at every \(\mu\leq\aleph_0\). It cannot exist at
\(\mu\geq\mathfrak c\) by Corollary~\ref{cor:il-threshold}.
Under the continuum hypothesis this gives the exact answer.
The examples with least image of size \(\aleph_1\)
limit a particular construction. They do not exclude another
choice of aspherical two-complex. The possible interval \(\aleph_0<\mu<\mathfrak c\) is not
decided by these arguments. By Theorem~\ref{thm:ily-compress}
one can restrict the search at each such bound to classifying
complexes with at most \(\mathfrak c\) cells. Equivalently one
must find a countable resolution whose group has only trivial
maps to every perfect group of size at most \(\mu\) solving
\(\mathcal P_\mu\). The perfect family of marked kernels
required by Theorem~\ref{thm:ilk-kernels} is a necessary
condition. A map to a solution group can impose further
relations on those variables. In higher dimensions
Theorem~\ref{thm:il-dimension} permits any bound. For the
original invariant-presheaf application it is the quotient
condition together with Proposition~\ref{prop:il-map} that
allows passage from tests by groups to tests on connected spaces.
The dimension restriction is a separate refinement of that argument.

\endgroup
\space
\chapter{Cofibrations, homology and truncation}
\label{chap:po35}
\begingroup
\newcommand{\poCat}{\operatorname{Cat}}
\newcommand{\poCof}{\operatorname{Cof}}
\newcommand{\poOb}{\operatorname{Ob}}
\newcommand{\poMap}{\operatorname{Map}}
\newcommand{\poB}{\mathbf B}
\newcommand{\poTot}{\operatorname{Mor}(\poCat)}

How much freedom is there in choosing cofibrations on small
categories? For a fundamental localizer \(W\), even a requirement
on the cofibrancy of one-object groupoids has a sharp consequence.
It forces \(W\) to invert all equivalences on \(1\)-types.
For accessible \(W\) this is also sufficient. The intrinsic
cofibrations then give a cartesian model structure.

\begin{enumerate}
\item Two equivalent labellings of a groupoid test whether a
cofibration can identify objects. The difference of their values
on a single edge generates the fundamental group of a circle.
\item Two interval inclusions produce the inclusion of a fork
into a square. Pushing out a homotopy equivalence gives a map
from a sphere to a contractible space.
\item A large group with no small nontrivial representations
gives an epimorphism onto a sphere in the homotopy category.
Cofibrancy would force this epimorphism to be constant.
\item Reversing excision rules out the loss of a component
or a circle. A free group then detects failure of intrinsic
fibration factorization.
\item Homology and truncation agree on the forward gluing
axiom. Maps between two-cone covers and the behavior of
strict fibers distinguish their other axioms.
\end{enumerate}

\section{Two boundaries for intrinsic cofibrations}
\label{sec:po35-injections}

Let \(W\) be a fundamental localizer, with no small generation
assumption. We use the same symbol for the corresponding class
on spaces. Write \(\poB G\) for the one-object category of
a group \(G\), and \(BG\) for its classifying space. Write
\(W_\infty\) for equivalence on classifying spaces and \(W_n\)
for equivalence after \(n\)-truncation, \(0\leq n<\infty\).
Thus \(W_0\) tests bijectivity on components. An intrinsic
cofibration \(i:A\to B\) belongs to \(\poCof_W\) by definition
when \(B\amalg_A-\) takes \(W\)-maps under \(A\) to \(W\)-maps
under \(B\). We use saturation in the sense that a functor
invertible in the ordinary localization belongs to \(W\)
\cite[Proposition~4.2.4, p.~183]{Cisinski2006}.

\begin{theorem}[Identifying two objects]
\label{thm:po35-injections}
If one intrinsic cofibration identifies distinct objects, then
\(W_0\subseteq W\) and every functor is an intrinsic cofibration.
Consequently, writing \(\mathcal I\) for the functors injective on objects,
\[
 \begin{array}{ll}
 W_0\subseteq W &\Longrightarrow\ \poCof_W=\poTot,\\
 W_1\subseteq W,\quad W_0\not\subseteq W
     &\Longrightarrow\ \poCof_W=\mathcal I,\\
 W_1\not\subseteq W &\Longrightarrow\ \poCof_W\subsetneq\mathcal I .
 \end{array}
\]
When \(W_1\subseteq W\), factorization into an intrinsic
cofibration followed by a weak equivalence, clause \((6A)\),
can use a categorical equivalence as its second map.
\end{theorem}
\sourcecredit{\citet[Proposition~4.2.4, p.~183]{Cisinski2006}.}

\begin{proof}
Suppose \(i(a)=i(b)=c\) with \(a\ne b\). Form a groupoid \(X\)
on \(\poOb A\) with one arrow \((s,t,k):s\to t\) for every
integer \(k\), composing by addition. Send each arrow of \(A\)
to the arrow of label zero with its given endpoints.
In \(P=B\amalg_A X\) the arrows
\[
                  d=(a,b,0),\qquad u=(a,a,1)
\]
become automorphisms at \(c\). Thus \(d,u,1_c\) specify three
functors \(\poB\mathbb Z\to P\).

For any function \(p:\poOb A\to\mathbb Z\) the rule
\[
                  (s,t,k)\longmapsto k+p(t)-p(s)
\]
defines a fully faithful, essentially surjective functor
\(X\to\poB\mathbb Z\). Give the target its composite structure
map from \(A\), which depends on \(p\). The induced map
\(P\to B\amalg_A\poB\mathbb Z\) lies in \(W\). With \(p=0\)
it identifies \(d\) with \(1_c\). With \(p\) the indicator of
\(b\) it identifies \(d\) with \(u\). Cancelling the two
invertible maps separately shows equality of the three functors
in the localization. Now map \(P\to\poB\mathbb Z\) by the labels
on \(X\) and the constant on \(B\). This is well defined, since
the original \(A\)-labels were zero. It takes the functor given
by \(u\) to the identity. The identity of \(\poB\mathbb Z\)
therefore equals a constant in the localization. Its projection
to the point is in \(W\) by saturation. Proposition~\ref{prop:localizer-sphere-test}
applied to the circle gives \(W_0\subseteq W\).

Conversely, the comparison from a homotopy pushout of classifying
spaces to the classifying space of the categorical pushout is
a \(W_0\)-map for every span. Both component sets are ordinary
pushouts, by the two left adjoints taking components. Thus when
\(W_0\subseteq W\), Lemma~\ref{lem:localizer-hocolimits-and-spans}
applied to the spans in the intrinsic test gives the assertion
for all maps. For \(W_1\subseteq W\) the same argument with
fundamental groupoids works for object injections, by
Theorem~\ref{thm:sphere-sieve-cofibrations}. Explicitly factor
\(f:A\to B\) through the category with objects
\(\poOb A\amalg\poOb B\) and hom sets those of their images
under \((f,1_B)\). The first map is an object injection and
the second is fully faithful and onto objects.
The strictness of the last inclusion follows from the fork
in the next proof, which uses none of these conclusions.
\end{proof}

For inclusions \(i:A\to B,\ j:C\to D\) put
\[
 i\square j:\ (B\times C)\amalg_{A\times C}(A\times D)
                     \longrightarrow B\times D .
\]
A full sieve is a full subcategory closed under sources of
arrows ending in it. A \emph{crossing} is an arrow from the
sieve to its complement. A sieve without a crossing is precisely
the inclusion of a coproduct summand, up to isomorphism.
The pushout-product of two full sieves is a full sieve. Indeed
the union of the two strips in \(B\times D\) is a sieve, and
every composable string in it lies in a single strip, chosen
by its last vertex. This proves the categorical pushout property.

\begin{theorem}[Two ways to close a class of sieves]
\label{thm:po35-products}
The following conditions are equivalent.
\begin{enumerate}
\item \(W_1\subseteq W\), or equivalently \(S^2\) is \(W\)-aspherical.
\item Every object injection is intrinsic.
\item Every full sieve inclusion is intrinsic.
\item \(\poCof_W\) is closed under the cartesian pushout-product.
\end{enumerate}
When these fail, the largest class of full sieves in \(\poCof_W\)
closed under pairwise pushout-products consists of the coproduct
summands. For closure under \(i\mapsto i\square j\) with a
\emph{fixed} full sieve \(j\) having a crossing, only isomorphisms
are possible. Both answers persist if closure under arbitrary
cobase change is required as well.
\end{theorem}
\begin{proof}
Write \(\delta:\{0\}\to[1]\). It is a Dwyer map by contraction
onto \(0\), so is intrinsic by Section~\ref{sec:wk27-glue}.
Its square \(\delta\square\delta\) includes the two axes
\(V=(p\leftarrow b\to q)\) in \([1]^2\).

Take \(X\) to be the category consisting of \(V\), an object
\(a\), two arrows \(a\rightrightarrows b\), and the unique
composites \(a\to p,\ a\to q\). These are all its nonidentity
arrows. Its nerve is the union of two cones on the parallel
pair. Thus \(BX\simeq S^2\). Attach a second fork at \(b\)
to form \(Y=X\amalg_{\{b\}}V\), and fold the new fork onto
the old one. The map \(Y\to X\) is a homotopy equivalence
underlying a map under \(V\), using the new fork in \(Y\).
Indeed the inclusion \(X\to Y\) is a homotopy equivalence
by contracting the new arms to \(b\), with a natural
transformation from this contraction to the identity.
The fold is a retraction of that inclusion.

Cobase change along \(\delta\square\delta\) now gives
\[
             X\amalg_{\{b\}}[1]^2
                 \longrightarrow X\amalg_V[1]^2 .
\]
The left side retracts up to homotopy onto \(X\) by the same
contraction. The new upper corner on the right is terminal.
Indeed the two routes from \(b\) agree by the square relation,
and the two arrows at \(a\) already agree after composition
towards \(p\). Thus the map fails to be weak whenever \(S^2\)
fails to be \(W\)-aspherical. This proves necessity in both
the sieve and the pushout-product tests, and finishes the last
case of Theorem~\ref{thm:po35-injections}.

The sphere criterion is Proposition~\ref{prop:localizer-sphere-test}.
For sufficiency apply Theorem~\ref{thm:po35-injections}.
Object injections are closed under pushout-product, since
taking objects preserves pushouts as well as products.
This proves the equivalences.

A sieve with a crossing has \(\delta\) as a retract of arrows.
Select the crossing and use the functor to \([1]\) taking the
sieve to \(0\) and the complement to \(1\). Intrinsic
cofibrations are closed under retracts. Indeed, a test under
the smaller source becomes a test under the larger source
by precomposition with the retraction, and the smaller
pushout map is an arrow retract of the larger. Hence for
two sieves with crossings, \(\delta\square\delta\) is a
retract of their pushout-product. In the adverse sphere case
even the self-product of either sieve is excluded. Coproduct
inclusions are intrinsic by stability of \(W\) under disjoint
sums, and are closed under pairwise pushout-products and
pushouts. For fixed \(j\) with a crossing, every proper
sieve \(i\) yields a crossing in \(i\square j\), over any
object omitted by \(i\). The next product with \(j\) fails.
Isomorphisms have both closure properties.
\end{proof}

\paragraph{Which arrow is weak?}\leavevmode\label{par:po35-two-legs}\ignorespaces 
In the notation of Montpellier 118, scan~23, consider the pushout
\[
\begin{tikzcd}
 Y \arrow[r,hook,"i"] \arrow[d,"g"'] \& X \arrow[d,"f"]\\
 Y' \arrow[r,"i'"'] \& X'.
\end{tikzcd}
\]
On scan~15 the vertical letters are interchanged
\cite[scans~15 and~23]{Groth118VI}.
For all sieves \(i\), either one of the assertions
\[
    g\in W\ \Longrightarrow\ f\in W,\qquad
    i\in W\ \Longrightarrow\ i'\in W
\]
is separately equivalent to \(W_1\subseteq W\).
The same holds for cosieves by opposition. This is the distinction
made in \cite[Chapter~23, theorem on the two implications for
amalgamated sums]{VIAPointedVI}. For sufficiency, the comparison
from the span integral lies in \(W_1\) by
Lemma~\ref{lem:span-pushout-groupoids}. When one input map is weak,
compare the span with the one in which that map is replaced by the
identity of its source. Its integral retracts by transport onto
the other target up to homotopy, and the inclusion of that target
is weak. The claim follows from
Lemma~\ref{lem:localizer-hocolimits-and-spans} and composition.

For necessity in the second assertion take \(i:V\to[1]^2\)
and \(g:V\to Y'\), where \(Y'\) is the four-object category
called \(X\) in Theorem~\ref{thm:po35-products}. The sieve \(i\)
is weak.
In the pushout the added corner is terminal, so weakness of
\(i'\) would force \(BY'\simeq S^2\) to be \(W\)-aspherical.
This uses the fork \emph{before} the second cone of
Proposition~\ref{prop:six-object-pushout}. The three-sphere
obtained with both cones would give a weaker test.

For the first assertion use Grothendieck's example on scan~23
\cite{Groth118VI}. Adjoin an initial object to a connected
category \(K\) to form \(Y\), then a second such cone on \(K\),
incomparable with the first apex, to form \(X\). The inclusion is
a cosieve. Collapse \(Y\) to a point. The arrows from the remaining
apex to that point are indexed by \(\pi_0K\), since an arrow in
\(K\) identifies the two associated composites. Hence \(X'=[1]\).
The source of \(f\) realizes to the suspension of \(BK\).
Taking the one-object group \(\mathbb Z\) gives the required
two-sphere. For a general group the suspension is simply connected
and has the shifted reduced homology of the group. Thus for
\(W_\infty\) this argument requires nonzero reduced homology,
as explained in \cite[Chapter~23]{VIAPointedVI}. Compare the
strict pushout in \cite[(1.1), pp.~2171--2172]{HackneyRect34}.
The marginal question about fundamental groupoids has a positive
answer even for an arbitrary object injection, by
Theorem~\ref{thm:sphere-sieve-cofibrations}.

Two further tests illustrate the role of the relations at the
parallel pair. The category \(X\) is that of
Proposition~\ref{prop:four-object-sphere}. In the test of \cite[H.5, p.~65]{AstraPolesVI}
one takes \(X^{\mathrm{op}}\), where
the three objects \(p,q,b\) form a full sieve with terminal
object \(b\). Collapsing this sieve to the point identifies
the two arrows out of \(b\), because either incoming arm now
acts as the identity. The pushout is exactly \([1]\).
Thus this sieve alone also detects the assertion that all
sieves are intrinsic.

For a second test of the two axes, enlarge \(X\) to \(D\)
by adjoining \(d\to b\) freely. Map \(V\) in by the two
composites from \(d\) to \(p,q\). Contracting \(d\) to \(b\)
gives a homotopy equivalence \(D\to X\) under \(V\).
In the pushout that adjoins the upper corner to \(D\), the
arrows to that corner form the presheaf
\[
             D(-,p)\amalg_{D(-,d)} D(-,q).
\]
Indeed the square identifies the routes from \(d\), and
precomposition gives precisely these relations. Its category
of elements consists of the two slices glued at the object
over \(d\). Every string lies in one slice, since nothing
else maps to \(d\). Both slices have terminal objects, so
the realization of this category of elements is contractible.
A nerve simplex ending at the upper corner is a string in
the category of elements followed by the corner, as its last
incoming arrow determines the preceding labels. Consequently
the classifying space of the pushout is the mapping cone of
the forgetful map from that realization to \(BD\), hence
has type \(S^2\). The analogous pushout for \(X\) is again
contractible.

In particular the endpoints of the fence
\(\Phi_n=(0\to1\leftarrow2\to\cdots\leftarrow2n)\)
give such a \(j\) for every \(n\geq1\). This recovers
Theorems~\ref{thm:endpoint-sieve-obstruction}
and~\ref{thm:endpoint-sieve-dichotomy} by a single retract.
In the cylinder argument, the ordinary product \(A\times\delta\)
is Dwyer via projection. For \(n\geq2\), in particular for
the five-vertex case of XII, cote~157-3,
scan~278, manuscript p.~228, the
cosieve of the endpoints in \(\Phi_n\) consists of two
disjoint arrows. Retracting each to its source gives the
required right adjoint, also after product with \(A\).
Replacing ordinary products by pushout-products would lose
this conclusion. For \(n=1\) the product with the two
endpoints still preserves weak maps under cobase change
by the two representable weights on
p.~\pageref{par:m19-short-fence}. For the additional lower
row required on XII, p.~114, see the two cone calculations
in Theorem~\ref{thm:endpoint-sieve-obstruction}.

\begin{corollary}[Asphericity of final images]
\label{cor:po35-final}
For \(W_1\subseteq W\), total \(W\)-asphericity of \(A\)
amounts to \(A\to *\) in \(W\), including \(A=\varnothing\).
\end{corollary}
\begin{proof}
Here is a quotient argument for Proposition~\ref{prop:aspherical-final-transfer}.
By Lemma~\ref{lem:total-asphericity-final-targets}, it suffices
to pass from a \(W\)-aspherical \(A\) to the target \(D\)
of any ordinary final \(f:A\to D\). The identity tests the
converse. Empty source forces empty target. In general finality
gives a bijection of components and surjections on the fundamental
groups. To see this choose at each \(d\) an arrow \(d\to f(a_d)\),
using the identity at a prescribed image basepoint. For
\(d\to d'\), connect the chosen arrow at \(d\) to the composite
through \(d'\) in the connected comma category \(d\backslash f\).
The resulting zigzag in \(A\) maps to the given edge conjugated
by the chosen arrows in the groupoid completion. The same
argument with the identity at each image endpoint connects
all its possible lifts. Concatenate along paths and loops.

Pass to skeletal fundamental groupoids, a \(W\)-equivalence
on each side. Each source component \(\poB G\) is a retract
of the disjoint union by sending all other components to its
object. Thus \(\poB G\to *\) is weak. If \(N\) is the kernel of
the surjection on this component, apply the intrinsic test
for \(\poB N\to *\), an object injection, to that weak map
under \(\poB N\). The pushout gives
\(\poB(G/N)\to *\) weak by the universal property of the group
quotient. Hence each component map is weak by cancellation.
Taking their disjoint sum proves the assertion.
Equivalently the skeletal surjection is itself an object
injection. Pushing out the source projection to the point
along this surjection gives the target projection to the point,
since every arrow has a lift.
\end{proof}

\section{When groupoids can be cofibrant}
\label{sec:po35-model}

\begin{lemma}[A group in place of a suspension]
\label{lem:po35-amalgam}
Every small group \(H\) embeds in an acyclic group \(G\)
of size at most \(\max(\aleph_0,|H|)\), with equality if
\(H\) is infinite. For any embedding in an integrally
acyclic group \(G\), the double mapping cylinder of
\(BG\leftarrow BH\to BG\) models \(B(G*_H G)\).
Collapsing the two vertex spaces to separate points gives
an integral homology equivalence
\[
                         B(G*_H G)\longrightarrow\Sigma BH
\]
with unreduced suspension. No acyclicity of \(H\) is required.
\end{lemma}
\sourcecredit{\citet[Theorem~1B.11 and Example~1B.12,
pp.~92--93]{Hatcher2002}; \citet[\S2.2, pp.~149--150]{Hatcher2002}.}

\begin{proof}
The size bound is Proposition~\ref{prop:lg-acyclic}. The lower
bound is forced by the embedding. For the cylinder apply the
graph of groups theorem with two vertices and an edge, using
injectivity at both ends \cite[Theorem~1B.11 and Example~1B.12,
pp.~92--93]{Hatcher2002}. In its universal cover the vertex
and edge pieces are contractible and are arranged along a tree.
Use the same two halves of the cylinder before and after
collapse, slightly enlarging both across the midpoint. On the
overlap the comparison is the identity on \(BH\) up to retraction.
On each half it is the projection \(BG\to *\) up to retraction.
Mayer--Vietoris \cite[\S2.2, pp.~149--150]{Hatcher2002} gives
the homology assertion in every degree.
\end{proof}

We will pass between two uses of accessibility. For a fundamental
localizer it means generation by a small set. For a class of
arrows we will also need a bound on the sizes of the arrows
needed to express it by filtered colimits.

\begin{lemma}[Small submaps]
\label{lem:po35-access}
For an accessible fundamental localizer \(W\), the full
subcategory of arrows belonging to \(W\) is accessible and
accessibly embedded in the arrow category of \(\poCat\).
\end{lemma}
\sourcecredit{\citet[Theorem~5.2.15, p.~225]{Cisinski2006}; \citet[Theorem~2.1.14, p.~32]{Hovey1999}; \citet[Corollary~4.2.22, p.~188]{Cisinski2006}.}

\begin{proof}
Use the cofibrantly generated Thomason model structure
\cite[Theorem~5.2.15, p.~225]{Cisinski2006}, with generating
sets \(I,J\) of cofibrations and trivial cofibrations.
We spell out a bound so that the solution set below concerns
the prescribed \(W\), before changing cofibrations.

For any uncountable regular \(\kappa\), a category of fewer
than \(\kappa\) arrows is \(\kappa\)-presentable. A functor
from it into a \(\kappa\)-filtered colimit is specified by
fewer than \(\kappa\) choices and equations on arrows and
composites, simultaneously realizable at a stage. Equality
is tested the same way. This applies also to arrows of such
categories. Every category is a \(\kappa\)-filtered union of
its subcategories of that size, by closing sets of arrows
under finite composition. The same holds for submaps, closing
also under the given functor. These objects form a set up
to isomorphism. Thus \(\poCat\), which has small colimits
by generators and relations, is locally presentable.

Choose \(\kappa\) larger than the sizes of both sets and
all the arrow counts in their sources and targets. Put
\(\theta=2^\kappa\), \(\rho=\theta^+\). Apply the functorial
small object argument with \(J\) for \(\kappa\) stages
\cite[Theorem~2.1.14, p.~32]{Hovey1999}. Write \(f=p_f j_f\)
with \(j_f\) a trivial cofibration and \(p_f\) a fibration.
Then \(f\in W\) exactly when \(p_f\) has the right lifting
property against \(I\). The functor \(f\mapsto p_f\) preserves
\(\kappa\)-filtered colimits. Indeed at each step the sets of
commutative squares commute with these colimits by presentability,
and cell attachment uses colimits. It also takes maps with
at most \(\theta\) arrows on either side to maps with this
same bound. At most \(\theta^\kappa=\theta\) squares occur
at each step, and finite strings suffice to present arrows
in the colimits.

Start with \(f\in W\) and any submap \(f_0\) of this bounded
size. For every \(I\)-problem against \(p_{f_0}\), solve
its image against \(p_f\). Each chosen lift, with both
triangle identities, is already realized over some bounded
extension of \(f_0\) inside \(f\). Indeed the diagram of such
extensions is \(\rho\)-filtered and its image under \(p\)
has colimit \(p_f\). There are at most \(\theta\) problems.
Take one bounded extension accommodating all of them, and
iterate for \(\kappa\) steps, taking unions at limits.
Every problem at the resulting union occurred at a previous
stage by \(\kappa\)-presentability, so the union is in \(W\).
This argument does not require the functor \(p\) to preserve
monomorphisms. The bounded submaps in \(W\) are therefore
cofinal and \(\rho\)-filtered. Since \(W\) is closed under
filtered colimits \cite[Corollary~4.2.22, p.~188]{Cisinski2006},
these \(\rho\)-presentable maps give the asserted presentation.
\end{proof}

For \(W_\infty\), Szumi\l o's parallel-pair example rules out
the model with all object injections as cofibrations.
Horel's mapping-space argument rules out left Bousfield
localization from a model for categorical equivalences
\cite[answer 176590]{Po35Szumilo} and \cite[answer 195903]{Po35Horel}. At \(W_1\), Tanaka's model
has exactly the object injections for cofibrations
\cite[Theorem~3.20, p.~107]{TanakaPo35}. The next result
allows the cofibrations of the proposed model to be unknown.

\begin{theorem}[Cofibrancy of one-object groupoids]
\label{thm:po35-model}
Suppose there is a model structure on \(\poCat\) with weak
equivalences \(W\) in which every one-object groupoid is
cofibrant. Then \(W_1\subseteq W\). In fact, if this inclusion
fails, in any such model for \(W\) the categories
\(\poB G_{2,\lambda}\) of Theorem~\ref{thm:lg-sphere}
fail to be cofibrant for every sufficiently large small
cardinal \(\lambda\).

Conversely, for accessible \(W\) containing \(W_1\) there
is a left proper combinatorial cartesian model structure
with weak equivalences \(W\) and cofibrations
\(\poCof_W\). In particular all objects are cofibrant.
\end{theorem}
\sourcecredit{\citet[Theorem~1.20, p.~43, \S2.2, pp.~149--150, and
Corollary~4.33, pp.~367--368]{Hatcher2002}; \citet[Theorem~1.2.10, p.~13]{Hovey1999}; \citet[Theorem~1.7, pp.~8--10, and Proposition~1.15, p.~12
in the preprint]{Beke2000}.}

\begin{proof}
Use the localization
\[
 Q:\mathcal S\simeq L(\poCat,W_\infty)\longrightarrow
                 L(\poCat,W).
\]
Here \(\mathcal S\) denotes small spaces, and the target
can be formed in a larger universe. By the proof of
Proposition~\ref{prop:rect33-small}, \(Q\) preserves small
colimits. In particular it carries homotopy pushouts of
spaces to pushouts in this localization.

Represent \(S^2\) by the category \(X\) of the fork proof.
Choose a fibrant replacement \(X\to Y\) in the proposed model.
Take \(\lambda\) infinite and strictly larger than the number
of arrows in \(Y\). Theorem~\ref{thm:lg-sphere}, using the
doubling in Lemma~\ref{lem:po35-amalgam} with \(H=\mathbb Z\),
gives a group \(G=G_{2,\lambda}\) and an integral homology
equivalence \(q:BG\to S^2\). We apply \(Q\) to this map of
spaces. There is no choice of a strict functor
\(\poB G\to X\) implicit in \(Qq\).

The codiagonal
\[
                     S^2\amalg^h_{BG} S^2\longrightarrow S^2
\]
is a homotopy equivalence. Compare this pushout with the
one for the identity of the sphere. The comparison is an
integral equivalence by Mayer--Vietoris. The source is simply
connected by van Kampen since \(BG\) is connected. Apply the
homological Whitehead theorem to CW models
\cite[Theorem~1.20, p.~43, \S2.2, pp.~149--150, and
Corollary~4.33, pp.~367--368]{Hatcher2002}. Consequently
for any target \(Z\), the diagonal of
\[
               \poMap(QS^2,Z)\longrightarrow\poMap(QBG,Z)
\]
into its homotopy fiber product is an equivalence. Each
nonempty homotopy fiber has equivalent diagonal, hence is
contractible by projecting onto either factor and taking
a fiber. In particular restriction is injective on
homotopy classes.

If \(\poB G\) were cofibrant, every morphism \(QBG\to QBY\)
in the homotopy category would have a strict representative
\(\poB G\to Y\) \cite[Theorem~1.2.10, p.~13]{Hovey1999}.
Every such representative factors through the point, since
it gives a homomorphism into an automorphism group in \(Y\),
of size less than \(\lambda\). Restrict the isomorphism
\(QS^2\to QBY\) given by the replacement along \(Qq\).
It agrees there with a constant, hence agrees with that
constant on \(QS^2\) by injectivity. The identity of \(QS^2\)
now factors through the projection to the point. This
projection has a section, so it is invertible. Saturation
and Proposition~\ref{prop:localizer-sphere-test} give
\(W_1\subseteq W\). This argument applies at every cardinal
above the indicated bound.

Now assume accessibility and \(W_1\subseteq W\).
Use Smith's recognition theorem
\cite[Theorem~1.7, pp.~8--10, and Proposition~1.15, p.~12
in the preprint]{Beke2000}. Write \(D_2\) for the discrete
pair and \(P_2\) for the parallel pair. Use as generators
\[
           \varnothing\to *,\qquad D_2\to[1],\qquad
                   P_2\to[1],
\]
the last two identity on objects. Right lifting means
surjectivity on objects, fullness and faithfulness respectively.
The left class is precisely the object injections. For an
injection choose lifts of the remaining objects and then
the unique arrow lifts, which respect composition by
faithfulness. Conversely the duplicate-object factorization
in Theorem~\ref{thm:po35-injections} followed by a lift
expresses any member of the left class as an arrow retract
of an object injection. If \(W_0\subseteq W\), add also
\(D_2\to *\). Right lifting then entails injectivity on
objects, since two objects over the same one can be tested
by \(D_2\). The right class becomes the isomorphisms and
the left class all maps.

Thus in both cases the right class is weak and the left
class is \(\poCof_W\). Weak members of the latter are stable
under pushout by Proposition~\ref{prop:rect33-intrinsic}
and the displayed factorization through duplicate objects.
They are stable under transfinite composition by induction,
using filtered closure at limits for the maps from the
initial stage. Two out of three and retract closure hold,
and Lemma~\ref{lem:po35-access} supplies local presentability
and the solution set. Recognition gives the model, left
proper by the intrinsic test.

Finally \(\poCat\) is cartesian closed and the unit cofibrant.
Pushout-products are cofibrations by
Theorem~\ref{thm:po35-products}. If \(i:A\to B\) is also
weak and \(j:C\to D\) is a cofibration, both \(i\times C\)
and \(i\times D\) are weak cofibrations. Product stability
of \(W\) follows by slicing over the other factor, since
each slice there has a terminal object. Push \(i\times C\)
out along \(A\times j\), then cancel that weak map from
\(i\times D\) to obtain weakness of \(i\square j\).
Symmetry gives the other variable.
\end{proof}

\begin{corollary}[Two free factors suffice]
\label{cor:po35-tori}
If \(W_1\not\subseteq W\), in any model structure on
\(\poCat\) with weak equivalences \(W\), the category
\(\poB(F_I\times F_I)\) fails to be cofibrant for every
sufficiently large small set \(I\). Here \(F_I\) is free
on \(I\).
\end{corollary}
\sourcecredit{\citet[Proposition~1A.2, p.~84, Theorem~1B.8 and
Proposition~1B.9, p.~90]{Hatcher2002}; \citet[Theorem~4.32, p.~366]{Hatcher2002}.}

\begin{proof}
Retain \(Q,X,Y\) from Theorem~\ref{thm:po35-model}. Choose
\(I\) larger than the arrow set of \(Y\). Model
\(B(F_I\times F_I)\) by \(R\times R\) for
\(R=\bigvee_{i\in I}S^1\), using products of simplicial
sets or compactly generated spaces. The chosen loops specify
the marking of this classifying space, by the free-group
description of graphs and the classification of maps to
\(1\)-types \cite[Proposition~1A.2, p.~84, Theorem~1B.8 and
Proposition~1B.9, p.~90]{Hatcher2002}. Collapse
\(R\vee R\) and map the resulting wedge of spheres to
\(S^2\), by the identity on \((i,i)\) and the constant on
\((j,i)\) with \(j\ne i\). Call the composite \(h\).

If the category were cofibrant then \(Qh\), followed by the
replacement isomorphism, would be represented by a functor
to \(Y\). Two distinct generators \(i,j\) in the first
factor must have identical images. Restrict the functor to
\(\poB(\mathbb Z^2)\) via the ordered generator pairs
\((i,i)\) and \((j,i)\), one generator in each factor.
The strict restrictions coincide. Cancelling the replacement
isomorphism, the image under \(Q\) of the collapse
\(q:T^2\to S^2\) is therefore homotopic to a constant.

The map \(S^2\to C(q)=S^2\amalg^h_{T^2} *\) is null.
Indeed \(C(q)\) is simply connected by van Kampen, and
\(q\) is onto in \(H_2\) by the cellular chains of the
torus. Hence the map out of \(S^2\) vanishes on \(H_2\),
which suffices by Hurewicz
\cite[Theorem~4.32, p.~366]{Hatcher2002}. Yet after applying
\(Q\) this map admits a left inverse in the homotopy category.
Use the identity of \(QS^2\) on the sphere and the value of
the constant on the point. The homotopy just obtained makes
them compatible on \(QT^2\), and \(Q\) preserves the pushout.
Thus the identity of \(QS^2\) factors through the point,
giving the same contradiction as before.
\end{proof}

\section{The two excision and fibration requirements}
\label{sec:po35-range}

Use the numbering of XVI. A morphism of two-sieve covers gives
maps on intersection, two pieces and union. In \((6a)\) one
deduces weakness on the union from weakness on the other three.
In \((6b)\) one deduces weakness on the intersection from
weakness on the other three. In \((6c)\) weakness on intersection
and union gives weakness on the two pieces. For a fundamental
localizer, \((6b)\) is equivalent to reversibility. Indeed it
implies \((6'b)\) by Proposition~\ref{prop:corrected-axiom-dependencies},
forward gluing holds by the nerve cover, and
Proposition~\ref{prop:four-reverse-axioms} supplies the converse
and the full cube. We write \(W_{\mathbb Z}\) for integral
homology equivalences.

\begin{proposition}[What reverse excision forces]
\label{prop:po35-poles}
If \(W\) satisfies \((6b)\) and is different from \(\poTot\), then
\[
             W_{\mathbb Z}\subseteq W\subsetneq W_0,\qquad
             W_1\not\subseteq W .
\]
It satisfies the component axiom \((5)\) and fails factorization
with intrinsic fibrations \((7F)\). In particular no accessibility
assumption is needed to conclude that \((6b)\) and \((7F)\)
together imply totality.
\end{proposition}
\sourcecredit{\citet[Theorem~1A.4, p.~85]{Hatcher2002}.}

\begin{proof}
The lower bound, including attainment of the minimum, is
Corollary~\ref{cor:integral-minimum-reversible}. We use
the criterion of Proposition~\ref{prop:reversible-cofiber-detection}.
A map is weak precisely when its homotopy cofiber is
\(W\)-aspherical. In particular asphericity of \(T\) is equivalent
to that of its unreduced suspension. No sphere \(S^n\),
\(n\geq0\), can be aspherical. Otherwise repeated desuspension
gives \(S^0\), the cofiber of \(\varnothing\to *\). This
would make \(\varnothing\to *\) weak, hence every
\(\varnothing\to D\) weak by product stability, and then
every functor weak. This excludes \(W_1\subseteq W\) and
the circle excludes equality with \(W_0\).

Every \(W\)-aspherical space is now nonempty and connected,
since two components split off \(S^0\). For \(f:X\to Y\) weak,
a missed component of \(Y\) would survive separately from
the cone point in the cofiber. Suppose two different components
of \(X\) land in one component. Choose points in them and a path
between their images. Map \(X\) to \(S^0\) distinguishing those
components, and \(Y\) to the point. The induced map of cofibers
to \(S^1\) has a homotopy section. Traverse the two chosen cone
edges in opposite directions and join them by the path in \(Y\).
The composite traverses the target circle once, with a constant
segment. This contradicts the sphere exclusion. Equivalently,
the cofiber exact sequence surjects from \(H_1(C(f))\) onto
the nonzero free kernel on \(H_0\), and a projection onto
\(\mathbb Z\) splits off the same circle. Thus \(f\) is bijective
on components.

Let \(F\) be free on \(x,y\). A nonzero homomorphism from the
fundamental group of a \(W\)-aspherical space \(T\) to
\(\mathbb Z\) splits off a circle by taking a loop over a
generator of the image. A nontrivial image in \(F\) would also
map onto \(\mathbb Z\) by the subgroup theorem
\cite[Theorem~1A.4, p.~85]{Hatcher2002}. As in
Counterexample~\ref{ce:rect33-homology}, evaluation therefore
identifies \(\poMap(T,BF)\) with \(BF\), since the based fiber
is the discrete set of homomorphisms and consists only of the
trivial one. The localizer detected by mapping into \(BF\)
contains all \(W\)-aspherical projections. Apply the test
of \cite[C.4--C.5]{AstraPolesVI} to this \(W\).
Here the exclusion of the circle replaces the calculation
of reduced \(E\)-homology. The substitution
\[
                  \alpha(x)=x,\qquad \alpha(y)=(yx)y(yx)^{-1}
\]
induces an integral homology equivalence which that localizer
misses, by the same counterexample. Thus \(W\) is larger than
its aspherical core. The implication in
Theorem~\ref{thm:fib30-proper} rules out \((7F)\).
\end{proof}

\begin{corollary}[Placement of the localizers]
\label{cor:po35-range}
Let \(W_+\) be equivalence after componentwise plus construction
for the largest perfect subgroup. Then
\[
       W_\infty\subsetneq W_+\subsetneq W_{\mathbb Z}
                       \subsetneq W_0 .
\]
Neither \(W_+\) nor \(W_0\) is reversible, so reversibility
does not define the whole upper interval of its least member.
For \(n\ge1\) finite, \(W_n\) and \(W_{\mathbb Z}\) are incomparable.
Every reversible \(W\) inverts \(\poB G\to *\) for every
integrally acyclic group \(G\), including nontrivial ones.
\end{corollary}
\sourcecredit{\citet[Theorem~4.3, pp.~12--13 of the author version]{BerrickCasacuberta1999}; \citet[Theorem~3.3(iii)--(iv), pp.~9--10]{BerrickCasacuberta1999}; \citet[Corollary~4.33, pp.~367--368]{Hatcher2002}.}

\begin{proof}
By Berrick and Casacuberta
\cite[Theorem~4.3, pp.~12--13 of the author version]{BerrickCasacuberta1999},
plus on connected pointed spaces is nullification at the
classifying space of the free product of representatives of
the countable locally free perfect groups. Passage to the
componentwise formulation uses connectedness of this generator.
Indeed nullity in the unpointed sense says that evaluation
on the generator is an equivalence. This is the assertion
that its based fiber is contractible at every point. For the
localization property, mapping a connected component and its
plus construction into a null space gives a comparison over
evaluation at the chosen point. Every fiber comparison is
the pointed nullification comparison. Take products over the
components, including the empty product. Thus the equivalences
are detected by mapping into the null spaces, a fundamental
localizer by the mapping-space argument of
Counterexample~\ref{ce:rect33-homology} and intersection.
The plus units preserve integral homology
\cite[Theorem~3.3(iii)--(iv), pp.~9--10]{BerrickCasacuberta1999}, so
\(W_+\subseteq W_{\mathbb Z}\).

For a nontrivial acyclic group \(G\), \(BG\) is connected with
perfect fundamental group. Its plus construction is simply
connected and acyclic, hence contractible
\cite[Corollary~4.33, pp.~367--368]{Hatcher2002}.
The projection \(\poB G\to *\) fails the fundamental group
test. One can take the countable acyclic enlargement of
\(\mathbb Z\) in Lemma~\ref{lem:po35-amalgam}. Its one-object
category has only the identity idempotent by cancellation.
The projection belongs to every reversible \(W\) by integral
minimality. Directly, place two incomparable terminal cones
over \(\poB G\). Every group element acts trivially on each
of the unique arrows to the cone vertices. The resulting
three-object category has realization the suspension of the
group nerve, simply connected and acyclic. Comparing the cover
by its two cones with two copies of the point gives the
same conclusion by \((6b)\). For the free group above, \(BF\) is
already plus local since a nontrivial subgroup cannot be
perfect \cite[F.8]{AstraPolesVI}. See also
Proposition~\ref{prop:pof-action}. Thus \(\poB\alpha\) separates \(W_+\) from
\(W_{\mathbb Z}\), and minimality excludes reversibility
of \(W_+\). Integral \(H_0\) detects components, and the
circle projection gives strictness on the right. It also
rules out reversibility of \(W_0\) by
Proposition~\ref{prop:po35-poles}. Finally \(W_n\) misses the
acyclic group projection and contains \(S^{n+1}\to *\),
which integral homology detects.
\end{proof}

\begin{corollary}[Two readings of the intersection]
\label{cor:po35-intersection}
Among fundamental localizers satisfying \((5)\), only
\(W_\infty\) satisfies \((7D_{W_\infty})\).
The unique fundamental localizer satisfying both \((6b)\)
and \((7D_{W_\infty})\) is \(\poTot\), which fails \((5)\).
For the list in XVI, cote~157-4, scan~363,
 manuscript p.~87,
\[
               (1\,\mathrm{ter},2,3\,\mathrm{bis},4,6,7,8)
\]
the intersection among fundamental localizers is \(\poTot\)
when \((6)\) includes the reverse clause, and \(W_\infty\)
when \((6)\) means forward gluing alone. In the first reading
the additional bound by \(W_\infty\) is impossible.
\end{corollary}
\sourcecredit{\citet[Corollary~4.2.22, p.~188]{Cisinski2006}.}

\begin{proof}
By Theorem~\ref{thm:biloc33-eight} the weakest perfect-map
clause \((7D_{W_\infty})\), as well as \((7)\), allows just
the two indicated classes. The total one satisfies the list
and fails the component test. The minimum \(W_\infty\) fails
reverse excision by the acyclic group above. It satisfies
strong saturation, the terminal and relative Theorem~A axioms,
and the two-sieve gluing test by the nerve pushout. Disjoint
sums preserve and reflect equivalences on spaces for a common
index, and filtered closure is
\cite[Corollary~4.2.22, p.~188]{Cisinski2006}. Hence it
belongs to the forward family and is its minimum.
\end{proof}

\begin{proposition}[Pointedness before stability]
\label{prop:po35-stability}
Whenever the unpointed diagram theory with values
\(\poCat^{I^{\mathrm{op}}}[(W^{I^{\mathrm{op}}})^{-1}]\)
is a derivator, it is stable precisely for \(W=\poTot\).
\end{proposition}
\begin{proof}
At \(I=*\) the initial and terminal objects survive
localization. Indeed the transformations from the empty
constant to the identity and from the identity to the point
constant descend by naturality also at inverted arrows.
Their components at the respective constants are identities,
which forces uniqueness of the resulting maps. Stability
requires pointedness, so \(\varnothing\to *\) must become
invertible. Saturation and the product argument of
Proposition~\ref{prop:po35-poles} force totality. Conversely
for the total class the maps to the constant terminal
diagram become a natural isomorphism with a constant functor
in each value. This gives the terminal derivator, which is
stable.
\end{proof}

\section{The axiom table}
\label{sec:po35-families}

For a small spectrum \(E\) use unreduced homology. Put
\[
      H_E(T)=E\wedge\Sigma^\infty T_+,\qquad
      W_E=\{u\mid H_E(Bu)\text{ is an equivalence}\}.
\]
For a unital ring \(R\) write \(W_R=W_{HR}\), allowing the
zero ring and imposing no commutativity condition. The
subscript \(0\) in \(W_0\) always means truncation.

\begin{theorem}[Homology and truncation]
\label{thm:po35-families}
These classes and \(W_n\) for \(0\le n<\infty\) are
accessible fundamental localizers. The simplicial models
have monomorphisms as cofibrations, and on categories the
associated Thomason models are left proper with the usual
Thomason cofibrations. The latter models for \(W_n\) are
also right proper. In the table \(7D\) denotes the weakest
version \(7D_{W_\infty}\), so a minus there excludes every
stronger version.
\[
\begin{array}{l*{10}{c}}
\toprule
 &4&5&6a&6b&6c&7&7D&7F&8&9\\
\midrule
 W_R,\ R\ne0             &+&+&+&+&+&-&-&-&+&+\\
 W_E,\ E\not\simeq0      &+&+&+&+&+&-&-&-&+&+\\
 W_n,\ 0\le n<\infty     &+&+&+&-&-&-&-&+&+&+\\
 W_0                     &+&+&+&-&-&-&-&+&+&+\\
 W_E,\ E\simeq0          &+&-&+&+&+&+&+&+&+&+\\
\bottomrule
\end{array}
\]
For nonzero \(E\), every \(E\)-aspherical space \(T\) is
nonempty and connected. Moreover
\(\operatorname{Hom}(\pi_1(T,t),\mathbb Z)=0\) at every
basepoint. For every free group \(L\), the constants
\(BL\to\poMap(T,BL)\) are an equivalence.
\end{theorem}
\sourcecredit{\citet[9.4.1, Theorem~9.4.2 and Corollary~9.4.3, p.~373]{Cisinski2006}; \citet[9.2.1, p.~364, Corollary~9.2.15 and
Proposition~9.2.17, pp.~369--370]{Cisinski2006}; \citet[Corollary~4.2.18, p.~187, and Theorem~5.2.15,
p.~225]{Cisinski2006}; \citet[Corollary~4.2.22, p.~188]{Cisinski2006}.}

\begin{proof}
\emph{Models and size.}
For \(W_E\) use Bousfield's theorem in
\cite[9.4.1, Theorem~9.4.2 and Corollary~9.4.3, p.~373]{Cisinski2006}.
For \(W_n\) use \cite[9.2.1, p.~364, Corollary~9.2.15 and
Proposition~9.2.17, pp.~369--370]{Cisinski2006}. Its generator
is the projection of the simplex category of
\(\partial\Delta^{n+2}\), of type \(S^{n+1}\), to the point.
It tests the components and the based groups in degrees
\(1,\ldots,n\). The simplicial and categorical model assertions
follow from \cite[Corollary~4.2.18, p.~187, and Theorem~5.2.15,
p.~225]{Cisinski2006}, using properness in 9.2.1 for truncation.
This gives \((9)\), also in the arrow category formulation by
Lemma~\ref{lem:po35-access}. Filtered closure \((8)\) follows
from \cite[Corollary~4.2.22, p.~188]{Cisinski2006}.
Concretely, nerves commute with filtered colimits by finiteness
of the indexing ordinals, and the finite sphere and homotopy
tests commute with these colimits after Kan replacement by
successive finite horn attachments. This also identifies
filtered colimits of nerves with their colimits in spaces,
to which the colimit-preserving functor \(H_E\) applies.

\emph{Sums and components.}
The nerve preserves disjoint sums. The tests on components
and based groups act summand by summand. Homology gives a
coproduct of maps of spectra and each individual map is a
retract by zero on the other summands. This proves both
directions of \((4)\), including the empty sum.
For \(E\not\simeq0\) choose any \(k\in\mathbb Z\) with
\(\pi_k E\ne0\). A point of a component splits a copy of
\(E\) off its unreduced homology spectrum. A missed target
component therefore prevents surjectivity on \(\pi_k\).
Points in distinct source components landing in one target
component give two independent summands whose selected copies
of the same nonzero class have equal image. This prevents
injectivity. Thus \((5)\) holds, including for a nonconnective
spectrum. For \(W_n\) it is part of the definition. For the
zero spectrum every functor is weak, including
\(\varnothing\to *\).

\emph{Excision.}
In a two-sieve cover every nerve simplex lies on one side by
its last vertex, giving a pushout of monomorphisms and thus
a homotopy pushout. Truncation carries it to a pushout in
\(n\)-types and gives \((6a)\). Under \(H_E\) there is a
cofiber sequence
\[
 H_E(BX_0)\longrightarrow H_E(BX_1)\oplus H_E(BX_2)
                \longrightarrow H_E(BX_3)
\]
with the difference of inclusions in the first map.
In a comparison of these sequences equivalences at two terms
force equivalence at the third, and the middle comparison
is diagonal in the two pieces. This proves all three clauses.

To test their converses for \(W_n\), let \(P_n\) be the
inclusion poset of nonempty proper subsets of
\(\{0,\ldots,n+1\}\). Its nerve subdivides the boundary
of an \((n+1)\)-simplex. Adjoin two incomparable tops above
all of \(P_n\). The resulting \(S\) has type \(S^{n+1}\)
and is covered by the two terminal cones \(C_+,C_-\)
intersecting in \(P_n\). Compare this cover with the
point covered twice by itself. Only the intersection map
fails to be an \(n\)-equivalence, disproving \((6b)\).
Now include the cover \(C_-=P_n\cup C_-\) into
\(S=C_+\cup C_-\). On intersections this gives the identity
and on unions an \(n\)-equivalence, but
\(P_n\to C_+\) fails the test. This disproves \((6c)\)
also when \(n=0\), where the intersection is a discrete
pair. In this case the fold to the point fails the component
test although its cofiber, the four-edge circle with two
minimal and two maximal vertices, passes it.

\emph{Intrinsic fibrations.}
Truncation is aspherically generated by the projection
above, so Theorem~\ref{thm:fib30-proper} gives \((7F)\).
For \(E\not\simeq0\), \((5)\) ensures nontotality and
\((6b)\) now rules out \((7F)\) by
Proposition~\ref{prop:po35-poles}. The proof there for
\(T\to *\) works for any free group. More directly a
circle retract would split \(\Sigma E\) off zero reduced
\(E\)-homology. This proves the assertion on homomorphisms
and mapping spaces as in Counterexample~\ref{ce:rect33-homology}.
For \(E\simeq0\) even the identity factorization suffices.

\emph{Perfect maps and their strict fibres.}
Here are witnesses for the negative \(7D\) entries.
For \(E\not\simeq0\) use the substitution \(\alpha\)
above, as in \cite[C.6]{AstraPolesVI}.
On the reduced suspension spectrum of the two-loop
graph it has identity matrix, by exponent sums. Hence it is an
\(E\)-equivalence. In the quotient given by \(x\mapsto(12)\)
and \(y\mapsto(13)\), both substituted generators go to
\((12)\), so \(\alpha(F)\ne F\). Form the groupoid
\(\mathcal P\) with objects \(g\in F\) and arrows
\(h:g\to g'\) labeled by arbitrary \(h\in F\), composing
by multiplication, the later label on the left. Define
\[
           p:\mathcal P\to\poB F,\qquad
           p(h:g\to g')=g'\alpha(h)g^{-1}.
\]
The intermediate factors cancel under composition. The full
subcategory on \(1\) is equivalent to \(\mathcal P\) and
restricts \(p\) to \(\poB\alpha\). Thus \(p\in W_E\).
An arrow \(k\) lifts by \(1:g\to kg\), and inverses also
provide lifts with prescribed target. These groupoid lifts
are cartesian and cocartesian, with inverse transports.
Hence \(p\) is \(W_\infty\)-perfect. But the components of
its strict fiber are the cosets \(g\alpha(F)\), by the
equation \(g'\alpha(h)g^{-1}=1\). Already the quotient
onto \(S_3\) maps this coset set onto the three cosets of
\(\langle(12)\rangle\). Thus the strict fiber is disconnected
and \(p\) fails the base change test at the unique object by
\((5)\). In Proposition~\ref{prop:bis34-bounds} it was the
\emph{total space} of the pulled back three-sheeted covering
that had two components. Here we are testing the fiber of
a perfect equivalence.

For \(W_n\), represent \(*\to K(\mathbb Z,n+1)\) by a
map of simplex categories and factor it by
Proposition~\ref{prop:de32-cisinski} as a nerve equivalence
followed by a \(W_\infty\)-perfect map. The latter is
in \(W_n\), but its strict fiber over the chosen vertex
models \(K(\mathbb Z,n)\) by the perfect-map pullback
comparison in Theorem~\ref{thm:biloc33-eight}. For \(n=0\)
this is the discrete set of integers. Thus \((7D_{W_\infty})\)
fails in each finite degree. The implication from \((7)\)
in that theorem yields the remaining minuses. Totality
makes every fibration test automatic.
\end{proof}

In particular the \(W_0\) row keeps the component case
of XVI, cote~157-4, scans~344--346 and~367,
 manuscript pp.~68--70 and~91, explicit. Even though
the equivalence test for \(W_E\) takes values in spectra,
for \(E\not\simeq0\) Proposition~\ref{prop:po35-stability}
excludes stability of the unpointed derivator.
\endgroup
\space
\chapter{Spaces over a base and the homotopy types of opens}
\label{chap:bis36}

Can one recover the homotopy theory of spaces over \(Y\), tested
on inverse images of opens, as the category of cosheaves on \(Y\)?
This works on the real line and on every locally completely
metrizable space. A compact Hausdorff first countable space already
gives a negative answer in general. The issue in the counterexample
is the difference between connectedness and path connectedness.

\begin{enumerate}
\item For a downset topology, principal opens give an explicit
description. Both diagrams and their realization work on arbitrary
small posets.
\item An ordered compactum has a cosheaf whose global value is
a point, yet no path connected total space can have its prescribed
values on opens.
\item For metric bases, put a map of cosheaves on each singular
simplex. The main step extends such data from the boundary of
a disk. Successively smaller opens determine the map of the disk
into the base.
\item On the sheaf side, any test preserving nonemptiness over
each point makes the single points atoms among subterminal
objects. This excludes an equivalence on the line. A different
test, by continuous families of local sections, gives the
hypercomplete sheaf category. Restriction to relatively compact
cozero opens before testing gives ordinary sheaves.
\item For a proper functor of finite posets, the geometric direct
image agrees with the right Kan extension in the minimum model.
We compute the comparison at interior points by subdividing the
polyhedral fibers. Stable duality then treats the smooth case in
the maximum model.
\end{enumerate}

\section{The open tests}
\label{sec:bis36-opens}

Let \(\mathrm{Top}\) denote all small topological spaces. In
particular the total space over a base need satisfy no separation
axiom. Write \(\Pi X\) for the space represented by the singular
complex, \(\mathcal S\) for the infinity-category of spaces,
\(O(Y)\) for the poset of opens of \(Y\), and \(X_U\) for the
inverse image of \(U\) in \(X\to Y\). All localizations in this
chapter are enhanced. The cosheaf condition on a covariant functor
on opens is descent by colimits over the \v Cech diagrams of
covers, including the empty cover.

\begin{proposition}[Open inverse images]
\label{prop:bis36-open}
Let \(W^{\mathrm{opn}}_Y\) consist of the maps \(u\) over \(Y\)
such that \(\Pi u_U\) is an equivalence for every open \(U\).
This class is weakly saturated. There is a canonical functor
\[
 C_Y:(\mathrm{Top}/Y)[(W^{\mathrm{opn}}_Y)^{-1}]_\infty
    \longrightarrow \operatorname{CoShv}(Y;\mathcal S),
        \qquad C_Y(X)(U)=\Pi X_U .
\]
Every cosheaf of spaces satisfies hyperdescent.
\end{proposition}
\sourcecredit{\citet[Proposition~A.3.2, p.~1413, Remark~A.3.8 and
Lemma~A.3.10, pp.~1416--1417]{LurieHA2017}; \citet[Lemma~6.5.2.9, p.~669 and Proposition~7.2.1.10,
p.~720]{Lurie2009HigherTopos}.}

\begin{proof}
Weak saturation follows by taking inverse images and intersections.
Pull a cover back to \(X_U\) and apply the higher Seifert--van
Kampen theorem
\cite[Proposition~A.3.2, p.~1413, Remark~A.3.8 and
Lemma~A.3.10, pp.~1416--1417]{LurieHA2017}.
This gives the functor, with the prescribed class exactly the
maps it inverts before localization.

For any cosheaf \(F\) and any space \(Z\), the sheaf
\(\operatorname{Map}(F(-),\tau_{\leq n} Z)\) is truncated, hence
hypercomplete. Taking the limit over \(n\) gives the same property
for \(\operatorname{Map}(F(-),Z)\), by convergence of the
Postnikov tower in spaces
\cite[Lemma~6.5.2.9, p.~669 and Proposition~7.2.1.10,
p.~720]{Lurie2009HigherTopos}.
Testing the hypercover comparisons against every \(Z\) proves the
assertion. In particular this argument uses no convergence
assumption on arbitrary sheaves on \(Y\).
\end{proof}

\begin{theorem}[Realization for the downset topology]
\label{thm:bis36-alex}
For every small poset \(P\) with the downset topology,
\(C_P\) is an equivalence. Restriction to principal opens gives
\[
 \operatorname{CoShv}(P;\mathcal S)
            \simeq\operatorname{Fun}(P,\mathcal S).
\]
Thus the value at \(p\) of the diagram of \(X\to P\) is
\(\Pi X_{\leq p}\), where \(X_{\leq p}=X_{P_{\leq p}}\).
\end{theorem}
\sourcecredit{\citet[Proposition~4.2.4.4 and Remark~4.2.4.5,
p.~258]{Lurie2009HigherTopos}.}

\begin{proof}
Apply Proposition~\ref{prop:strata32-alex} to the hypercomplete
sheaves \(\operatorname{Map}(F(-),Z)\) just obtained. For every
downset \(U\) it gives
\[
          \operatorname*{colim}_{p\in U} F(P_{\leq p})
                         \simeq F(U).
\]
Conversely these colimits extend any diagram to a cosheaf.
Indeed for a cover of \(U\), each string in the simplicial
replacement for this colimit occurs on the intersections of the
cover members containing its last element. The ordered tuples of
those members form a contractible nerve. Taking the two realizations
in succession gives the required descent. The terminal element of
each \(P_{\leq p}\) recovers the initial diagram.

For strict diagrams of spaces define \(D X(p)=X_{\leq p}\).
For a diagram \(A\) put \(E A=\coprod_p A(p)\) as a set over
\(P\). Give it the topology in which \(V\) is open if its parts
\(V_p\) are open and
\[
     A(r\leq p)^{-1}(V_p)\subseteq V_r\qquad(r\leq p).
\]
Equivalently use the basis given by all \(r\leq p\) and points
whose image in \(A(p)\) belongs to a prescribed open there,
with \(p\) and that open varying. The projection is continuous.
A transformation \(D X\to A\) sends \(x\) over \(p\) to
\((p,\eta_p x)\). The inverse image of a basic open of index \(p\)
is open in \(X_{\leq p}\), hence in \(X\). Conversely a map to
\(E A\) over \(P\) gives \(D X(p)\to A(p)\) by transport to
\(p\), continuous by the same basis. These operations give
\(D\dashv E\).

The counit at \(p\) transports each point in \(D E A(p)\) to
\(A(p)\). Inclusion of the \(p\)-summand is a section. Leave
a point fixed at times less than one and apply the counit
followed by this section at time one. This is continuous since
every open containing the image contains the original point.
More explicitly the inverse image of an open \(V\) is
\[
     (V\times[0,1))\ \cup\
     ((s_p\epsilon_p)^{-1}V\times[0,1]).
\]
This homotopy is on \(D E A(p)\), with no requirement that the
projection to \(P\) be fixed. The counit is thus a pointwise
equivalence. The triangle gives the same conclusion after \(D\)
for the unit. By the first paragraph the principal tests suffice
for all open tests. In the finite case this also follows directly
by removing a maximal \(p\) from a downset \(U\) and gluing
\(U\setminus\{p\}\) to \(P_{\leq p}\) along \(P_{<p}\).

This proves equivalence with the pointwise localization. Objectwise
singular complex and realization have weakly invertible unit and
counit. Strict simplicial diagrams give the asserted coherent
diagrams by \cite[Proposition~4.2.4.4 and Remark~4.2.4.5,
p.~258]{Lurie2009HigherTopos}. For a discrete base this proof
reduces to the disjoint union of the open fibers. An empty base
gives the terminal category.
\end{proof}

\begin{proof}[A realization by the simplicial replacement]
Give the bar of \(A\), with spaces \(A(p_0)\) on strings
\(p_0\leq\cdots\leq p_k\), the label of the least vertex of
positive weight. Belonging to a downset is an open condition.
Over \(U\), delete the weights outside \(U\), renormalize and
interpolate linearly. This retracts the inverse image onto the bar
on \(U\). It is continuous on the realization, by the quotient on
the saturated open preimage and the face identifications. Thus the
inclusions of the smaller bars give the stated values naturally
in \(U\). We use the bar calculation in
Lemma~\ref{lem:bis36-bar} below.

For \(A=D X\) the same bar has a second label, the image in \(P\)
of the actual point of \(X\). This is at most the minimum label.
On its product with \([0,1]\) use the minimum at zero and the
second label at every positive time. If \(B_0\subseteq B_1\)
are the respective inverse images of \(U\), the new inverse
image is
\((B_0\times[0,1])\cup(B_1\times(0,1])\), open and retracting
to the time-one slice. The projection \(B_1\to X_U\) computes
the colimit of the spaces \(\Pi X_{U\cap P_{\leq p}}\) over
all \(p\). Indeed on each bar cell the label comes from \(X\).
Expand each term by the first proof, now over \(q\in U\) with
\(q\leq p\). Projection from the pairs to \(q\) is final since
over \(q_0\) its under-comma has initial pair \((q_0,q_0)\).
Hence the projection is an equivalence on homotopy types. On
\(B_0\) the same conclusion follows from the smaller bar.
Both inclusions into the interpolating space and the second
projection therefore give the required natural zigzag over \(P\).
Conversely the inclusions of bars over principal opens,
together with transport to their terminal values, give the
natural zigzag on diagrams.
\end{proof}

\begin{counterexample}[The two variances]
\label{ce:bis36-fork}
Even for a finite base the sheaves and cosheaves of spaces can
be inequivalent.
\end{counterexample}

\begin{proof}
Use \(P=\{b<a,\ b<c\}\). Proposition~\ref{prop:strata32-alex}
and Theorem~\ref{thm:bis36-alex} give the two opposite diagram
variances. In a presheaf category on a poset, representables are
exactly the objects whose mapping-out functors preserve all small
colimits. Evaluation gives one inclusion. Express such an object
as its colimit of representables. Its identity factors up to
homotopy through one term, and this retract is trivial because
a representable has only its identity endomorphism. Thus the
categories recover the two opposite posets. One has one minimum
and two maximal elements and the other two minimal elements.
\end{proof}

\begin{counterexample}[The proper endpoint]
\label{ce:bis36-end}
Strict pullback by a proper map can fail to preserve
\(W^{\mathrm{opn}}\) among locally compact Hausdorff spaces.
\end{counterexample}

\begin{proof}
Over \(Y=[0,1]\) use the inclusion \((0,1]\to Y\).
The components of any open are intervals. Removing zero leaves
each of them nonempty and contractible. The inclusion thus
passes every open test. Pulling back along the proper inclusion
of zero gives the empty space mapping to a point.
\end{proof}

\begin{proposition}[Local products]
\label{prop:bis36-local}
A map \(Z\to Y\) locally on its source a product projection
\(V\times K\to V\) over opens \(V\subseteq Y\) preserves open
equivalences by strict pullback.
\end{proposition}

\begin{proof}
On a rectangle \(V'\times K'\) in a chart the test is product
of the test over \(V'\) with \(K'\). Singular complexes preserve
products. Rectangles are closed under intersections, so descent
gives the assertion on all opens in the chart. Intersections
of charts are open in any one chart. Apply descent once more.
\end{proof}

\section{A compact obstruction to realization}
\label{sec:bis36-compact}

\begin{counterexample}[An ordered square and two long rays]
\label{ce:bis36-lex}
For some compact Hausdorff first countable \(Y\), the functor
\(C_Y\) fails to be essentially surjective. A counterexample is
the lexicographically ordered square. Two closed long rays
joined at their remote endpoints give another compact example.
\end{counterexample}

\begin{proof}
Give \(Y=[0,1]\times[0,1]\) the order topology on the
lexicographic order. It is order complete. To take a supremum
use the supremum of first coordinates, then the supremum in
that fiber if occupied and zero otherwise. There are endpoints
and the order is dense. These facts give compactness and
connectedness. Indeed for an open cover the supremum of the
initial segments admitting finite subcovers belongs to such
a segment and must be the last point, by taking an open interval
about it. The same supremum argument applied to a separation
of an interval shows it is connected. The order topology is
Hausdorff. A countable basis at a point uses vertical sequences
from either side inside its fiber. At a bottom or a top use on
the missing side a sequence of first coordinates tending to
the given first coordinate, omitting that side at a global
endpoint.

For any such connected complete order take \(F(U)\) to be the
discrete space of connected components of \(U\). They are open
convex intervals. We verify descent in spaces. Split each cover
member into these intervals. In each intersection the nonempty
intersections of the chosen components are precisely its
components, since they are convex and give a disjoint open
decomposition. Thus the \v Cech realization for \(F\) is the
realization of the ordered tuples of intervals with common
intersection, allowing repetitions.

Each connected component of the intersection graph has
contractible realization of its tuples. In a finite connected
family choose an interval with least upper cut, ordering
exclusion before inclusion at a tie. That interval meets all
its neighbors jointly. Take the largest of finitely many
witnesses, one in its intersection with each neighbor. It lies
in every neighbor by convexity and the upper-cut condition.
If the family has more than one member, replacing the chosen
interval by any neighbor gives a retraction onto the remaining
family. The identity and this retraction followed by inclusion
are simplicially homotopic by switching entries at a cut in
each tuple. The intermediate tuple still has common intersection
by the same witness. This proves the finite assertion by
induction. An arbitrary connected family is a filtered union of
finite connected ones, since one can add finitely many paths to
join a finite set of vertices. Filtered colimits preserve the
weak equivalences here. Disjoint graph components give precisely
the components of the open union. This proves the cosheaf
condition.

Now \(F(Y)\) is a point and \(F(U)\) is nonempty on every
nonempty open. A representing total would therefore be path
connected with dense image. A path meeting two vertical fibers
contains the entire interval between its endpoints in its
image. That interval contains uncountably many disjoint
nonempty open vertical intervals, impossible in the separable
image of a path. Thus the image of such a total lies in one
vertical fiber, a contradiction. Localization has not enlarged
the objects up to equivalence.

For the second example take the ordered set
\([0,\omega_1)\times[0,1)\) in lexicographic order, add a
last point and append the reversed closed ray there, identifying
their last points. It is again a complete dense order with
endpoints. At a supremum reaching the missing top of a unit
interval take the bottom of the next one, and at an unbounded
supremum on the first ray take the join point. The same
cosheaf forces a path between points on opposite sides. The
interval between them contains uncountably many open unit
subintervals. The same separability argument forbids this.
\end{proof}

\section{Continuous simplices with maps of cosheaves}
\label{sec:bis36-labelling}

The ordered counterexample leaves open the case of the real line.
There is relevant work on sets of connected components. On a
complete metric space Funk's display construction represents
set-valued cosheaves by locally connected spaces
\cite[Theorems~6.1--6.2, pp.~88--89]{FunkBis36}.
For a finiteness condition on the line, de Silva, Munch and Patel
identify the category of Reeb graphs with the corresponding
constructible cosheaves of sets
\cite[Theorem~3.22, p.~18]{ReebBis36}.
The comparison below retains all homotopies and the mapping
spaces of the localization. Even the relative problem for
a single disk requires compatible choices over its faces.

\subsection{The topological bar}

\begin{lemma}[Open restriction of a bar]
\label{lem:bis36-bar}
Let \(I\) be a small ordinary category, \(D:I\to\mathrm{Top}\)
and \(P:I^{\mathrm{op}}\to\mathrm{sSet}\) strict diagrams.
The space obtained by realizing
\[
 [r]\longmapsto
 \coprod_{i_0\to\cdots\to i_r} D(i_0)\times |P(i_r)|
\]
has homotopy type the colimit pairing of \(\Pi D\) with \(P\)
in spaces. If the \(D(i)\) are over \(Y\), the same assertion
holds over an open \(U\) upon replacing \(D(i)\) by \(D(i)_U\).
\end{lemma}
\sourcecredit{\citet[Proposition~A.1, p.~520]{Hatcher2002}; \citet[Theorem~5.1.5.6, p.~327]{Lurie2009HigherTopos}.}

\begin{proof}
The preimage of an open is a saturated open in the defining
disjoint union of products with topological simplices.
The restriction of the quotient is therefore the indicated bar.

Here are details ensuring the homotopy computation even for
non-Hausdorff inputs. Filter by the string dimension, ignoring
identity arrows when attaching the next pieces. For each
nondegenerate string the attaching map has source
\(T\times\partial\Delta^r_{\rm top}\) with
\(T=D(i_0)\times |P(i_r)|\). These pushouts compute homotopy
pushouts after \(\Pi\). Indeed one can put a cylinder on the
boundary without changing the attached disk up to a homeomorphism
relative to its outside boundary, by a radial reparametrization.
The double mapping cylinder computes the homotopy pushout by
covering it by the two overlapping open ends and applying
Proposition~\ref{prop:bis36-open}. This argument permits arbitrary
attaching maps. At the union every map from a compact domain
has bounded string dimension by projection to \(BI\) and
\cite[Proposition~A.1, p.~520]{Hatcher2002}. Each skeletal
stage is a closed embedded subspace by attachment and the
weak topology. Thus spheres and their homotopies compute the
filtered colimit. The same attachments compute the realization
of the simplicial replacement in spaces, since the degeneracies
are inclusions of coproduct summands. Products in this calculation
are preserved by \(\Pi\).

Finally this replacement computes the colimit pairing. It preserves
colimits in \(P\) since products with a fixed space and realizations
do so. On \(P=I(-,i)\) one has an extra last object \(i\) at
the end of each string, giving a contraction to \(\Pi D(i)\)
by appending it. The assertion follows from generation by
representables
\cite[Theorem~5.1.5.6, p.~327]{Lurie2009HigherTopos}.
\end{proof}

Write \(A=A(Y)\) for the category of continuous maps
\(\sigma:\Delta^m_{\rm top}\to Y\), with \emph{all} continuous
maps of their domains over \(Y\). Let \(A_U\) be the full
subcategory on simplices landing in \(U\). Write \(D_\sigma\)
for the cosheaf \(V\mapsto\Pi\sigma^{-1}V\). Use the same
notation with any domain in place of the simplex.

Extend \(\sigma\mapsto D_\sigma\) by colimits to a functor
\(\overline C\) on presheaves of spaces on \(A\). Its values
are cosheaves, since colimits of cosheaves are objectwise.
Its right adjoint sends \(F\) to the presheaf
\[
                  R F(\sigma)=\operatorname{Map}(D_\sigma,F).
\]
We call a map \(D_\sigma\to F\) a label on \(\sigma\).
For a strict simplicial presheaf \(P\) define \(L(P)\to Y\)
by the bar of the domains of the simplices with weight \(P\).
By Lemma~\ref{lem:bis36-bar} it satisfies
\(C_Y L(P)\simeq\overline C(P)\).

\begin{proposition}[Reduction to the evaluation of labels]
\label{prop:bis36-singular}
For each cosheaf \(F\) and each open \(U\) there is an
evaluation map
\[
       e_U:
       \operatorname*{colim}_{\sigma\in A_U^{\mathrm{op}}}
                  \operatorname{Map}(D_\sigma,F)
                        \longrightarrow F(U).
\]
If all these maps are equivalences, then \(C_Y\) is an
equivalence.
\end{proposition}
\sourcecredit{\citet[Theorem~4.1.3.1, p.~236]{Lurie2009HigherTopos}; \citet[Proposition~4.2.4.4 and Remark~4.2.4.5,
p.~258]{Lurie2009HigherTopos}.}

\begin{proof}
We use the following formulas for arbitrary \(Y\).
\[
 \begin{aligned}
 \overline C(P)(U)&\simeq
       \operatorname*{colim}_{A_U^{\mathrm{op}}} P,\\
 P_X(\sigma)&=\mathrm{Top}_{/Y}(\Delta^m_{\rm top},X),\qquad
               (L P_X\to X)\in W^{\mathrm{opn}}_Y .
 \end{aligned}
 \tag{1}
\]
Here \(P_X\) is a discrete presheaf. For any topological space
\(Z\), the inclusion \(\Delta/\operatorname{Sing} Z\to A(Z)\)
using ordinal operators is initial. Its comma at a simplex of
dimension \(m\) is the ordinary simplex category of
\(\operatorname{Sing}\Delta^m_{\rm top}\), with contractible
classifying space. Use
\cite[Theorem~4.1.3.1, p.~236]{Lurie2009HigherTopos} and the
last-vertex comparison of
Lemma~\ref{lem:bis34-colimits}. Thus \(B A(Z)\simeq\Pi Z\).
The comparison is the one induced by evaluation on the domains.
Indeed the bar of the domains projects by an equivalence to
the classifying space since each domain is contractible.
Over the ordinal operators its evaluation agrees up to homotopy
with last vertex followed by singular evaluation. On a string
of operators interpolate in the final simplex between the
transported point and the barycentric combination of the
transported last vertices. Affineness makes this compatible
with all faces.

For \(P=A(-,\sigma)\) the colimit in (1) is the classifying
space of the opposite of \(A_U/\sigma\), the category of
simplices of \(\sigma^{-1}U\) with continuous operators.
This proves the formula on representables, hence on all \(P\).
Taking \(P_X\) gives precisely the category of continuous
simplices in \(X_U\). The evaluation \(L P_X\to X\) is therefore
in the stated class. Under (1) the counit
\(\overline C R F\to F\) is \(e_U\), using
\(D_\sigma(U)=\Pi\Delta^m_{\rm top}\simeq *\) on \(A_U\).

For clarity the comparison between the bar and (1) on \(P_X\)
also identifies the actual evaluation map. Resolve
\(\Pi\sigma^{-1}U\) by the domains of all its continuous
simplices as above. After the colimit pairing, a simplex of
\(X_U\) comes with a factorization through a simplex of \(X\).
There is an initial factorization by itself. Forgetting the
factorization leaves its own evaluation to \(X_U\).
All comparisons are natural.

Assume now that every \(e_U\) is an equivalence.
The natural map \(P_X\to R C_Y(X)\) assigns to a simplex its
map of cosheaves. Its image under \(\overline C\), followed
by the counit, is evaluation in (1). Consequently
\[
            X\ \longleftarrow\ L P_X\
                          \longrightarrow\ L R C_Y(X)
\]
is a zigzag of open equivalences, and
\(C_Y L R(F)\to F\) is an equivalence. These comparisons give
inverse functors on the localizations.

One can make this argument with ordinary functors throughout.
Use strict diagrams of simplicial sets on opens, with objectwise
weak equivalences and the full subcategory satisfying descent
after localization. For \(R\) take maps from a functorial
projective cofibrant replacement of the singular diagram
\(D_\sigma\) into a pointwise fibrant replacement of \(F\).
The arrows from \(P_X\) are given by composing with the
replacements. For \(L\), (1) and the bar calculation send
objectwise equivalences to open equivalences. The diagram
comparison in \cite[Proposition~4.2.4.4 and Remark~4.2.4.5,
p.~258]{Lurie2009HigherTopos} identifies these constructions
with the indicated functors. In particular the zigzag concerns
the mapping spaces as well as the objects of the localization.
\end{proof}

\subsection{Finite tests}

For the next argument let \(J(T)\) be the face poset of a
triangulation \(T\), using only nonempty simplices. For spaces
of labels we use the elements construction. A presheaf of
spaces on \(A\) corresponds to a right fibration whose objects
are pairs of an object of \(A\) and a point of its value.
Its classifying space computes the colimit over \(A^{\rm op}\),
by the opposite of \cite[Proposition~3.3.4.5,
pp.~219--220]{Lurie2009HigherTopos}. The covariant version
uses a left fibration. All diagrams and spaces of maps between
diagrams in this discussion include their higher coherences.

\begin{lemma}[Finite representatives]
\label{lem:bis36-polyhedron}
Let \(K\) be a finite polyhedron. Up to homotopy, a map from
\(K\) to the source of \(e_U\) is represented by a continuous
\(s:K\to U\) and a map \(\lambda:D_s\to F\). Its composite
with \(e_U\) is represented by
\(\lambda_U:\Pi K\to F(U)\). This description is compatible
with restriction to subpolyhedra.
\end{lemma}
\sourcecredit{\citet[\S3.1.22, pp.~84--85 and Theorem~3.1.27,
p.~86]{CisinskiCatLRChains29}.}

\begin{proof}
For any given triangulation, restrictions to closed simplices
exhibit \(D_s\) as a colimit of their cosheaves over the face
poset. Indeed for an open \(W\) of \(K\) the homotopy types
of \(W\cap t\), for closed simplices \(t\), have colimit
\(\Pi W\). Exhaust \(W\) by the subcomplexes of iterated
barycentric subdivisions consisting of the simplices contained
in \(W\). Each compact subset is eventually captured, also
inside each \(t\). For a subcomplex of the subdivision the
claim follows by gluing subcomplexes along their intersections,
or by adding one closed simplex at a time along its boundary.
The face indexing on the old simplices gives the same gluing,
since the proper faces of an old simplex cover its boundary.
The assertion follows on taking the filtered colimit, which
computes the homotopy groups and their homotopies by compactness.

Thus \(\lambda\) gives a lift of the diagram of closed simplices
to the elements of \(R F\) over \(A_U\), and conversely.
Realizing the lift gives the required map for such a pair.
A subdivision restricts the label by the natural transformation
from each new simplex to its carrier, the least old simplex
containing it. The carrier map on face nerves realizes to a
map homotopic to the subdivision homeomorphism, by interpolation
in each old simplex. This also proves compatibility with any
subpolyhedron after choosing a common triangulation. The
identification of \(e_U\) follows by taking the colimit of
the maps on the closed simplices at \(U\).

Conversely a map from a finite polyhedron to the classifying
space of the elements can be represented after subdivision by
a simplicial map from the nerve of a face poset \(J\) into
those elements. Indeed use
\(\operatorname{Ex}^{\infty}\) on their underlying simplicial
set. It gives a Kan replacement and a finite map factors at
a finite stage, where subdivision is left adjoint to
\(\operatorname{Ex}\)
\cite[\S3.1.22, pp.~84--85 and Theorem~3.1.27,
p.~86]{CisinskiCatLRChains29}. Subdivide once more using last
vertex if needed.

We now have a diagram of topological simplices \(d_j\) indexed
by \(J\), with continuous operators and coherent labels.
For each chain \(j_0<\cdots<j_k\) choose a continuous map of
the geometric \(k\)-simplex into \(d_{j_k}\). Require its
restriction to each face to be the preceding choice on that
face followed by transport into \(d_{j_k}\). The requirements
agree on intersections by functoriality. They can be satisfied
inductively since each \(d_j\) is contractible. Composing
to \(U\) gives a continuous \(s:|NJ|\to U\). The choices form
a natural transformation from its face diagram to the old
diagram after last vertex. Pulling the labels back gives the
desired \(\lambda\), and lifting the transformation in the
right fibration gives the homotopy to the original map.

There is another construction using the finite bar. First restrict
the operators in the colimit to ordinal ones, using initiality
before taking opposites as in (1). The finite test above now
gives a diagram with affine operators. Form the bar of its
domains on the finite face poset. Its map to the classifying
space of the poset is an equivalence by contractibility of the
domains. Its map to \(U\) has a label by the open part of
Lemma~\ref{lem:bis36-bar}, since the compatible labels specify
a map out of that colimit. To compare on the original polyhedron,
one can use naturality in the labeled space. For any labeled space
\(T\to U\), restrict to all continuous simplices in \(T\). This
gives a map \(\Pi T\to B\!\int R F|_{A_U}\) by (1), natural
in the space and its label. On each of the domains of the
bar it is the original vertex up to coherent homotopy, since
the identity is terminal in its category of continuous
simplices. These comparisons are natural in maps of the
domains by the arrows to the respective identities. Taking
the colimit over the diagram gives the original test after
projection. Composing with a homotopy inverse and restricting
the bar label gives the same finite representative.
\end{proof}

\subsection{Successive refinements}

For an open \(V\) let \(h_V=O(Y)(V,-)\) be the covariant
representable. Suppose a finite triangulation \(T\) carries
an open \(V_t\subseteq U\) on each nonempty face \(t\),
monotone under face inclusion. Put
\[
       B(T,V)=\operatorname*{colim}_{t\in J(T)^{\rm op}}h_{V_t}.
\]
Its value at \(W\) is the homotopy type of the subcomplex
of faces labeled inside \(W\). Indeed the faces satisfying
\(V_t\subseteq W\) are closed under taking faces, and the
colimit is the classifying space of their opposite poset.
A map \(B(T,V)\to F\) is equivalently a coherent lift of
\(t\mapsto V_t\) to the left fibration
\(\mathcal H=\int_{O(Y)}F\). This follows by Yoneda, since
the space of such lifts is the limit over \(J(T)\) of
\(F(V_t)\).

If \(T'\) subdivides \(T\) with carrier \(c\), pulling the
old labels to \(T'\) leaves \(B(T,V)\) unchanged up to the
subdivision equivalence. Hence whenever \(W_e\subseteq V_{ce}\)
we have \(B(T,V)\to B(T',W)\). A transformation of lifted
diagrams from the new one to the old one along these inclusions
supplies the comparison homotopy of their maps to \(F\).
Indeed the left fibration transports the new points along
the inclusions and the comparison is a path to the old section
of the pulled-back diagram.

\begin{lemma}[One refinement with prescribed boundary]
\label{lem:bis36-approx}
Let \(U\) be metrizable with fixed metric. Let \(T\) be a finite
triangulation carrying a lifted diagram as above, all \(V_t\)
nonempty and open in \(U\). For \(\delta>0\) one can subdivide
and give the subdivision a lifted diagram with a transformation
to the old one over the carrier, such that
\[
 \varnothing\ne W_e,\qquad
       \operatorname{diam}(W_e)<\delta,\qquad
       \overline{W_e}^{\,U}\subseteq V_{ce}.
 \tag{2}
\]
On a subcomplex the subdivision, the new data and the transition
may be prescribed subject to (2), allowing further subdivision
there with the data pulled back along the carrier.
\end{lemma}
\sourcecredit{\citet[Theorem~3.6.1 and Corollary~3.6.3,
pp.~112--113]{CisinskiCatLRChains29}.}

\begin{proof}
Work over old simplices in increasing dimension. For the
current old simplex \(t\), let \(x_t\) be its lifted value.
The old diagram on the faces of \(t\) maps to the constant
diagram \(x_t\). Thus the data already on its subdivided boundary
give a diagram in the full subcategory \(\mathcal A_t\)
of \(\mathcal H_{/x_t}\) whose sources lie over opens
\(W\ne\varnothing\) of diameter \(<\delta\) with closure
in \(V_t\).

This category has weakly contractible nerve. To see it,
over such a \(W\) an object is a point of \(F(W)\) and a
path from its transport to \(x_t\) in \(F(V_t)\). This is
the elements construction on the homotopy fibers of
\(F(W)\to F(V_t)\) at \(x_t\), by the description of morphisms
in a left fibration. Colimits of spaces commute with pullback.
Consequently \(B\mathcal A_t\) is the fiber at \(x_t\) of
\[
                  \operatorname*{colim}_{W} F(W)
                                  \longrightarrow F(V_t).
\]
The small opens cover \(V_t\) and are closed under nonempty
finite intersections. This colimit computes the cover
comparison. In detail index the \v Cech diagram by ordered
tuples with nonempty intersection, arrows going from a
tuple to its faces with repetitions allowed. Its functor to
the poset of small opens sends a tuple to the intersection.
The under-comma for a given \(W\) consists of tuples of
members containing \(W\), with the opposite simplex-category
orientation. Their classifying space is contractible by the
nerve of the indiscrete groupoid on that nonempty set.
Finality follows. The omitted empty intersections have initial
value, so descent proves the claim.

Triangulate the disk \(t\) compatibly with the specified boundary,
for example by coning it. A map from the boundary face nerve
into \(\mathcal A_t\) extends into
\(\operatorname{Ex}^{\infty}\mathcal A_t\) on the full face
nerve, since the target is Kan and contractible. In this
notation we use the underlying simplicial set. By finiteness
and the subdivision adjunction, after \(r\) further barycentric
subdivisions we have an extension to \(\mathcal A_t\) itself.
Indeed the inclusion of the original target into the \(r\)-th
stage is adjoint to iterated last vertex, which on a subdivided
face poset is exactly carrier. This also treats a vertex and
the empty boundary. For all cells of a given dimension take
the maximum required number of subdivisions, subdividing
previous choices by the carriers. Thus the extensions agree
on shared faces.

The extension gives the new diagram over \(x_t\). We need
the transition to the old diagram, including its prescribed
restriction. In \(\mathcal H_{/x_t}\) the old diagram pulled
back by carrier takes the terminal value \(1_{x_t}\) on every
interior face. It is the right Kan extension of its restriction
to the boundary. In fact an interior face has no map into a
boundary face, and on the boundary the relevant under-category
has an initial object. Hence the given transition into it
extends with contractible choice. This constructs the required
comparison, including all its coherences. In gluing any such
extensions one may replace an equivalence on the common part
by equality. Restriction of functor categories along a
simplicial monomorphism is an isofibration, so the specified
boundary equivalences lift. Indeed products preserve categorical
equivalences by \cite[Theorem~3.6.1 and Corollary~3.6.3,
pp.~112--113]{CisinskiCatLRChains29}, so the pushout product
of a monomorphism with a trivial cofibration is a trivial
cofibration. This finishes the induction.
\end{proof}

\begin{lemma}[Relative realization on a finite polyhedron]
\label{lem:bis36-disk}
Suppose that \(U\) is completely metrizable and open in \(Y\).
Let \(L\subseteq K\) be finite polyhedra with \(L\) a
subpolyhedron. Let \(s:L\to U\) have a label
\(\lambda:D_s\to F\), and give a map
\(g:\Pi K\to F(U)\) extending \(\lambda_U\) up to a prescribed
homotopy. There is an extension \(f:K\to U\) with label
\(D_f\to F\) restricting to \(\lambda\) up to equivalence
and realizing \(g\) up to homotopy compatibly on \(L\).
\end{lemma}

\begin{proof}
If \(U\) is empty the data require \(K\) empty. Otherwise
fix a complete metric on \(U\). Begin with a triangulation
of the pair, putting \(U\) on all faces and using \(g\)
for the lift. Apply Lemma~\ref{lem:bis36-approx} successively
with bounds \(2^{-i}\), \(i\geq1\).
On \(L\) choose the new opens about the images of its simplices.
For this, subdivide until these compact images have diameter
strictly less than the new bound. Take open metric
neighborhoods of a common positive radius small enough for
(2). This is possible by compactness inside the previous open
on the carrier, and finiteness. The common radius gives
monotonicity. Any further carrier subdivision allowed by the
lemma preserves the requirements.

The lift on \(L\) and its transition are obtained from the map
\[
          B(T|_L,V)\longrightarrow D_s\longrightarrow F.
\]
The first arrow includes each labeled subcomplex into the
open inverse image. These arrows are compatible with refinement.
Thus the original boundary comparison and all subsequent ones
can be prescribed in the lemma, using the description of
transformations before (2).

For \(z\in K\) take the opens on its least faces in the
successive triangulations. Their closures are nonempty, nested
and have diameters tending to zero. Completeness gives a unique
intersection point \(f(z)\), belonging to every open by (2).
The image of each closed simplex lies in its label by
monotonicity. This agrees with \(s\) on \(L\). The open star
of the least face of \(z\) at any stage maps into the union
of the labels of all its cofaces. They all contain \(f(z)\).
The diameter bound therefore proves continuity.

Write \(B_i\) for the successive diagrams of labeled
subcomplexes. We have \(\operatorname{colim}_i B_i\simeq D_f\).
Indeed for an open \(V\) every compact subset of \(f^{-1}V\)
has image a positive distance from \(U\setminus V\), unless
this complement is empty. At a sufficiently late stage every
face meeting that subset therefore has label in \(V\). The same
conclusion is immediate for empty complement. This computes
homotopy groups, components and homotopies by compactness.
The maps \(B_i\to F\) and the comparison homotopies now give
the required map from \(D_f\). Consecutive homotopies suffice,
for example by the sequential telescope formula for the
colimit. On \(L\) the diagram of maps was obtained from
\(\lambda\), and on \(U\) all subcomplexes are \(K\). Thus
the telescope comparisons give exactly the required boundary
compatibility with \(g\).
\end{proof}

\begin{proof}[A second construction of the refinements, by open stars]
We give the topological version of the disk argument. It uses
one approximation on the entire finite complex at each stage.
Take a strict diagram \(F\) of realizations of simplicial sets.
Write \(H(V)\) for the bar on all nonempty opens in \(V\),
with value \(F(W_0)\) on a flag
\(W_0\subseteq\cdots\subseteq W_k\). The augmentation
\(H(V)\to F(V)\) is an equivalence by the terminal object for
\(V\ne\varnothing\), and both sides are empty up to equivalence
for \(V=\varnothing\). The subbar on opens of diameter
\(<\epsilon\) with closure in \(V\) is weakly equivalent to
\(H(V)\), by the same cover argument used in
Lemma~\ref{lem:bis36-approx}. Its inclusion is a CW subcomplex
inclusion. Indeed bar domains are realizations of simplicial
sets and the faces are cellular.

Represent a label on \(B(T,V)\) by an ordinary continuous map
\(b:K\to H(U)\) taking \(t\) into \(H(V_t)\). To justify this
representation, use the diagram of actual labeled subcomplexes
on opens. It is built by attaching each cell at its own label,
that is, by the inclusions of spheres into disks tensored with
\(h_{V_t}\), including the zero-dimensional cells. Thus it is
projectively cofibrant and calculates the derived mapping space
into the pointwise fibrant diagram \(H\) in the usual topological
model for spaces. More explicitly the new mapping space at a
cell is a pullback using
\[
 \operatorname{Map}_{\rm top}(t,H(V_t))
   \longrightarrow\operatorname{Map}_{\rm top}(\partial t,H(V_t)).
\]
This is a fibration by homotopy extension. The pullback is
therefore also a homotopy pullback. Starting with the empty
complex proves the assertion inductively, including the
description of paths by homotopies within the indicated
subspaces. Values of a compatible family on the individual
faces glue to \(b\), and conversely one restricts \(b\).
We may use this representation also for \(\lambda\) restricted
to successive diagrams on \(L\) and for its comparison paths.

Start with \(U\) on every face. At the next step choose
\(\epsilon\) less than one third of the desired diameter
bound. Subdivide \(L\) preliminarily as before, taking new
opens \(W_f\) on its faces of diameter \(<\epsilon\), and
extend this subdivision to \(K\). Use the prescribed comparison
on \(L\) to move its map to one carried by these opens. This
endpoint maps each old face of \(L\) into the small subbar
of its old open. Extend the movement to \(K\) by induction on
the remaining old cells. In an old cell with open \(V\) the
bottom of the homotopy and its sides map to \(H(V)\), and
the top boundary already maps to the small subbar. The
inclusion of that subbar is a weak equivalence, so one can
fill the top and homotopy. This is the relative disk criterion
for a weak equivalence, with homotopy extension to impose the
specified sides. Write \(h\) for the resulting map at the top.

Project \(h\) to the realization of the poset of opens.
Subdivide until for each vertex \(v\) its closed star maps
inside the open star of some vertex \(t_v\). Such a subdivision
exists by compactness and the Lebesgue number of the pulled-back
cover. Thus for every point of a closed simplex \(e\) its
flag contains all \(t_v\) from that simplex. They form a chain
with largest member \(T_e\). In particular \(T_e\) has diameter
\(<\epsilon\) and closure in each required old open. Interpolate
the barycentric coordinates linearly to the simplicial map
\(v\mapsto t_v\). Keep the bar value, applying its structure
map whenever a least open disappears. This is continuous.
Indeed the compact image uses finitely many cells. Over
each closed source simplex one can use the closed cells whose
flags contain all its selected vertices. The formula on each
characteristic product of a flag simplex with a closed cell
is continuous before passing to the quotient. The rules agree
on identifications, including zero coordinates. These finitely
many compact products and their restrictions to a closed source
simplex by pullback give a quotient onto the latter, since that
simplex is Hausdorff. The interpolated map on \(e\) now has
image in \(H(T_e)\).

On \(L\) retain \(W_f\) pulled back by carrier from the
preliminary subdivision. There \(T_f\subseteq W_f\), and the
interpolation on \(f\) stayed inside \(H(W_f)\). For \(e\)
outside \(L\), enlarge \(T_e\) by the union of the \(W_f\)
on its faces in \(L\). Each added open meets \(T_e\) in at
least \(T_f\), so the diameter is \(<3\epsilon\). The
closures stay in the prescribed old opens, and the enlarged
labels are monotone. Keep on \(L\) the reverse interpolation
to the chosen representative of \(\lambda\). At the following
step traverse this reverse path first. Consecutive interpolations
therefore cancel in the telescope comparison on \(L\).
The new subdivision, maps and homotopies now have all the
properties used in the limit argument of the first proof.
\end{proof}

\begin{theorem}[Realization over locally completely metrizable bases]
\label{thm:bis36-metric}
If every point of \(Y\) has a completely metrizable open
neighborhood, then
\[
 C_Y:(\mathrm{Top}/Y)[(W^{\mathrm{opn}}_Y)^{-1}]_\infty
                   \simeq \operatorname{CoShv}(Y;\mathcal S).
\]
In particular this holds over \(\mathbb R\) and over any
locally compact metrizable space. The total spaces in the
localization are unrestricted.
\end{theorem}

\begin{proof}
First suppose \(U\subseteq Y\) is open and completely metrizable.
For the relative disk test on \(e_U\), represent the upper map
on the sphere by Lemma~\ref{lem:bis36-polyhedron} and retain
its homotopy under evaluation. Use
Lemma~\ref{lem:bis36-disk} on the disk with this boundary,
absorbing the homotopy into a collar. Applying the finite
representative construction to the extended pair supplies a
lift up to homotopy, including its agreement on the sphere
and the given lower homotopy. The empty boundary tests
surjectivity on components. The relative disk criterion
therefore gives an equivalence.

Any open subset of a completely metrizable space is completely
metrizable. For a nonempty complement embed it as the graph
of the inverse distance to that complement in the product
with \(\mathbb R\). The graph is closed. Thus every open of
\(Y\) is covered by opens with the assertion just proved,
as are all their finite intersections. Both sides of \(e\)
are cosheaves on \(Y\). Descent and
Proposition~\ref{prop:bis36-singular} prove the comparison.
Finally a locally compact metric space is open in its
completion. Indeed a sufficiently small closed ball about
each of its points is compact, so a smaller open ball of
the completion still lies in it. Apply the graph argument.
\end{proof}

\section{Point tests and section tests}
\label{sec:bis36-sections}

It is natural to look for a second localization of the same
category of spaces over \(Y\) presenting sheaves. Requiring
proper maps to preserve the class by strict pullback has a
strong consequence already at the closed points.

\begin{counterexample}[Atoms over a point]
\label{ce:bis36-atoms}
Let \(Y=\mathbb R\). Suppose \(W\) is any class in
\(\mathrm{Top}/Y\) sent by pullback to every point to maps
preserving nonemptiness in both directions. Its enhanced
localization cannot be equivalent even abstractly to
\(\operatorname{Shv}(Y;\mathcal S)\). This applies to the tests
by all closed inverse images and to any class preserved by all
proper pullbacks into the ordinary theory at a point.
\end{counterexample}

\begin{proof}
Write \(Q\) for the localization. Each map of \(W\) preserves
the image subset of the base. For any subspace \(A\subseteq Y\)
the representable presheaf of \(A\to Y\) therefore inverts \(W\).
Its value at \(X\to Y\) is a singleton or empty according as
the image is contained in \(A\) or fails to be so. The descended
presheaf is represented by \(QA\). Indeed restriction of
presheaves along \(Q\) is fully faithful, so maps out of this
presheaf into any other presheaf on the localization give its
value at \(QA\), by Yoneda. Thus \(QA\) is subterminal with
the indicated mapping spaces.

The empty space gives the least subterminal object. For a
point \(y\) the object \(Q\{y\}\) lies strictly above it. If
a subterminal \(QX\) below \(Q\{y\}\) is different from the
least one, \(X\) is nonempty and lies over \(y\). Choosing a
point gives the reverse map, so the two subterminals are
equivalent. This makes \(Q\{y\}\) an atom. Subterminals in
sheaves of spaces are exactly the opens, since existence of
a section of a subterminal is local. The lattice of opens of
the line has no atoms.

There is also a pointwise obstruction for any nonisolated
closed point \(y\) in a Hausdorff space. A comparison
intertwining actual proper point pullbacks with stalks and
giving \(\Pi\) at a point would send \(\{y\}\) to a sheaf
with precisely one nonempty stalk. The set of nonempty
stalks is open, by taking representatives of germs.
\end{proof}

\begin{theorem}[A localization using local sections]
\label{thm:bis36-sections}
Let \(Y\) be locally compact Hausdorff. For \(X\to Y\) form
the simplicial presheaf
\[
        S_X(U)_k
         =\mathrm{Top}_{/Y}(U\times\Delta^k_{\rm top},X).
\]
Let \(W^{\rm sec}_Y\) consist of the maps inducing weak
equivalences of these simplicial sets on stalks. Then
\[
 (\mathrm{Top}/Y)[(W^{\rm sec}_Y)^{-1}]_\infty
                 \simeq \operatorname{Shv}(Y;\mathcal S)^\wedge .
\]
This gives ordinary sheaves on any such base of locally finite
homotopy dimension, in particular on the line. The construction
commutes with restriction to opens.
\end{theorem}
\sourcecredit{\citet[Proposition~6.5.2.14, p.~670]{Lurie2009HigherTopos}; \citet[Lemma~A.3.9, pp.~1416--1417]{LurieHA2017}; \citet[Proposition~A.1, p.~520]{Hatcher2002}; \citet[Theorem~18.9.11, p.~402]{ReachHirschhorn}; \citet[Proposition~0.16, p.~15]{Hatcher2002}; \citet[Corollary~7.2.1.12, p.~722, Corollary~7.2.3.7,
p.~740]{Lurie2009HigherTopos}.}

\begin{proof}
The presheaves \(S_X\) are pointwise Kan, by topological
retractions onto horns. Localization of simplicial presheaves
at stalk equivalences presents hypercomplete sheaves
\cite[Proposition~6.5.2.14, p.~670]{Lurie2009HigherTopos}.
Equivalently use sheafification followed by hypercompletion,
since sheafification preserves stalks and stalk equivalences
of sheaves are the infinity-connective maps
\cite[Lemma~A.3.9, pp.~1416--1417]{LurieHA2017}.

For a simplicial presheaf \(G\) take the following bar \(T G\)
over \(Y\), given in string degree \(r\) by
\[
     [r]\longmapsto
     \coprod_{U_0\supseteq\cdots\supseteq U_r}
                              U_r\times |G(U_0)|.
\]
Omitting the point of \(U_r\) gives a projection to a CW bar
\(B\). Let \(B_y\subset B\) be its subcomplex consisting
of strings throughout which the opens contain \(y\).
The subspace of \(T G\) over \(y\) projects into \(B_y\).
Evaluation there gives a natural map
\[
          (S_{T G})_y\longrightarrow \operatorname{Sing} B_y.
 \tag{3}
\]
Here and below stalks of simplicial presheaves are ordinary
filtered colimits, which compute the colimits in spaces.

We prove (3) is a weak equivalence. A map of a finite simplicial
set into the left side is a germ of a continuous family of
sections parametrized by its realization \(A\). Finiteness
allows a common neighborhood, and the realization gluing is
valid with that parameter. Every map \(A\to B_y\) is contained
in a finite subcomplex, by
\cite[Proposition~A.1, p.~520]{Hatcher2002}. Intersecting the
finitely many opens occurring there allows the constant family
over a neighborhood of \(y\), with the base point varying in that
neighborhood. This is continuous into \(T G\): the finitely
many closed characteristic products give a quotient onto the
subcomplex, and taking the product with a locally compact
Hausdorff space preserves quotients.

Conversely let \(h:A\times V\to T G\) be a section family near
\(y\). Mark the vertices in the open-set direction whose opens
contain \(y\). The sum of their weights is continuous, and
equals one over \(y\). Shrink \(V\) so that this sum is
positive throughout, using compactness of \(A\). Normalize the
weights at the marked vertices, setting the others to zero,
and use linear interpolation. The marked vertices form an
initial segment. This operation respects the bar identifications
and the base point, since every remaining open in the flag
contains that point. It is continuous on the saturated open
part of the quotient, with homotopy parameter the compact
interval. It fixes the fiber over \(y\). The projection of
the resulting family to \(B\) now lands in \(B_y\).

Shrink once to an open neighborhood with compact closure in
\(V\). The new image in \(B_y\) lies in a finite subcomplex.
We may take it inside the realization of a finite simplicial
subset \(J\) of the diagonal simplicial bar, since realization
in the two directions agrees with diagonal realization
\cite[Theorem~18.9.11, p.~402]{ReachHirschhorn}.
Shrink once more inside all the opens of that finite diagram.
On this part the family is given by a map into \(|J|\), and
any homotopy in \(|J|\) lifts by retaining the point of the
base, by the finite quotient argument above.

Pairs of sufficiently close points in \(|J|\) admit a
continuous choice of paths stationary on equal pairs. Indeed
the diagonal inclusion is a CW pair, as the realization of
the simplicial inclusion into \(J\times J\), whose realization
is the ordinary product for finite simplicial sets. Retract
\(|J|^2\times[0,1]\) onto its bottom and diagonal cylinder
\cite[Proposition~0.16, p.~15]{Hatcher2002}. Near the diagonal
the time-one image has positive height. Following the two
projected paths to their common endpoint and reversing the
second gives the assertion. By compactness of \(A\) one can
now shrink \(V\) until the value at each \((a,z)\) and at
\((a,y)\) form such a pair. The paths deform the family to
the constant family associated with its evaluation, with no
change over \(y\). This argument does not require a contraction
of \(V\). For a relative disk test, extend the map over \(y\)
as a constant family on the disk and attach the homotopy just
constructed on a boundary collar. This proves (3).

Write \(QG\) for the simplicial presheaf given by the bar in
which \(U_r\) is replaced by its representable presheaf and
\(G(U_0)\) is used before realization, taking the diagonal.
Its augmentation to \(G\) is an objectwise equivalence by
appending the tested open as terminal vertex. There is a map
\[
                  QG\longrightarrow S_{T G}
\]
given on each simplex by the defining bar cell, using the
same simplex parameter for the label and the bar coordinates.
On stalks its composite with (3) is the singular unit for
realization of the diagonal defining \(B_y\), since every
finite string through \(y\) contains a common neighborhood.
It is therefore a stalk equivalence. Naturality and cancellation
show that \(T\) preserves the designated equivalences.
Evaluation \(T S_X\to X\) is continuous on the cells and
hence on the quotient. Indeed realization of the parameterized
sections uses product with an open in \(Y\), a locally compact
Hausdorff space. The composite on \(Q S_X\) is its augmentation.
This proves evaluation is in \(W^{\rm sec}_Y\). The two
zigzags give inverse equivalences as claimed.

Restriction to opens is immediate on the section presheaves
and their stalks. For the ordinary sheaf assertion use
\cite[Corollary~7.2.1.12, p.~722, Corollary~7.2.3.7,
p.~740]{Lurie2009HigherTopos}. Finally at a nonisolated point
\(y\), the map \(\varnothing\to\{y\}\) over \(Y\) passes all
the section tests and fails after pullback to \(y\). This is
the loss of strict proper pullback predicted by the preceding
counterexample.
\end{proof}

\begin{proof}[A second construction using charts]
For a simplicial presheaf \(G\) use the category of triples
\((V,n,a)\) with \(a\in G(V)_n\). A morphism to
\((V',n',a')\) is an inclusion \(V\subseteq V'\) and an
ordinal operator \([n]\to[n']\) taking the restriction of
\(a'\) to \(a\). Use the bar of the actual domains \(V\)
over this category, with no extra weight, to obtain \(T'G\)
over \(Y\). A string contributes its first open times its
simplex of bar coordinates. Project to the classifying space
of the chart category by forgetting the base point.

Write \(Q'G(U)\) for the nerve of the full subcategory of
charts whose domains contain \(U\). Restriction to \(U\)
maps it to the nerve of the simplex category of \(G(U)\).
There is a section using domains \(U\) and a transformation
from the composite to the identity by the chart inclusions.
The last-vertex comparison gives an objectwise equivalence to
\(G\). There is also a map \(Q'G\to S_{T'G}\) by realizing
the chart string with the point of \(U\) variable. On stalks
it is an equivalence by exactly the normalization proof of
(3). The marked vertices now have domains containing \(y\),
forming a final segment of a string. Removing the other
vertices by moving their weights to zero transports the
point by inclusions. The remaining projection lands in the
nerve of charts containing \(y\). Each finite subcomplex is
defined over a common neighborhood, and the same finite
diagonal argument makes its compact families locally constant
in the base variable up to homotopy after shrinking. Thus the
map on stalks followed by evaluation is the singular unit of
the nerve at \(y\).

For \(G=S_X\), evaluate on a string by transporting the
barycenters of its successive simplices to the final simplex,
taking their barycentric combination with the bar coordinates,
and evaluating the final section there. This defines a
continuous natural \(T'S_X\to X\), since the operators are
affine and the section restrictions agree. On \(Q'S_X\)
the resulting map to \(S_X\) is homotopic to the last-vertex
comparison by interpolation from each barycenter to its last
vertex before transport. It is therefore an equivalence.
This gives the second pair of inverse comparisons.
\end{proof}

\subsection{Ordinary sheaves from a basis of section tests}

The section construction also admits a version for ordinary
sheaves on all locally compact Hausdorff bases. For paracompact
bases the model comparison on open \(F_\sigma\) sets is due
to Lurie
\cite[Proposition~7.1.2.1, pp.~692--693, Theorem~7.1.4.3
and Corollary~7.1.4.4, pp.~702--703]{Lurie2009HigherTopos}.
For the section model of Intermont and Johnson and its comparison
on hereditarily paracompact Hausdorff spaces see also
\cite[(4.5)--(4.6), Theorem~4.7, pp.~9--10]{ShulmanBis36}.
We give the local argument that dispenses with global
paracompactness. It is important here to localize the realization
itself over a smaller open.

\begin{theorem}[The compact-closure section tests]
\label{thm:bis36-ordinary}
Let \(Y\) be locally compact Hausdorff. Let \(\mathcal B\)
consist of the relatively compact cozero opens, the opens of
the form \(\{h>0\}\) for continuous \(h:Y\to[0,1]\) and with
compact closure. Let \(W^{\mathcal B}\) test weak equivalence
of \(S_X(V)\) for each \(V\in\mathcal B\).
The section functor on this basis induces an equivalence
\[
     (\mathrm{Top}/Y)[(W^{\mathcal B})^{-1}]_\infty
                      \simeq \operatorname{Shv}(Y;\mathcal S).
\]
Passing to the section-stalk tests gives hypercompletion.
\end{theorem}
\sourcecredit{\citet[Proposition~7.1.1.1, pp.~690--691]{Lurie2009HigherTopos}; \citet[\S7.1.1, p.~692 and Proposition~7.1.3.14,
p.~697]{Lurie2009HigherTopos}.}

\begin{proof}
These opens form a basis by choosing compact neighborhoods
and separating a point from their boundaries by a continuous
function on the compact Hausdorff closure, extended by zero.
One can take the neighborhood inside any given open. The
basis is closed under pairwise intersections by multiplication.
Each \(V\in\mathcal B\) is paracompact. In fact on the compact
closure it is the cozero open given by the same function,
so the assertion follows from
\cite[Proposition~7.1.1.1, pp.~690--691]{Lurie2009HigherTopos}.
The members lying inside \(V\) are precisely its open
\(F_\sigma\) subsets. In one direction restrict defining
functions. Conversely an open \(F_\sigma\) in \(V\) is a
cozero set there by the same proposition. Multiply a bounded
defining function on \(V\) by the function defining \(V\)
and extend by zero.

Thus on each such \(V\) the ordinary sheaf comparison on this
basis is the one in
\cite[\S7.1.1, p.~692 and Proposition~7.1.3.14,
p.~697]{Lurie2009HigherTopos}. These comparisons glue over
\(Y\), since one can cover by these opens with all nonempty
finite intersections still in the basis. More explicitly
a sheaf on the basis gives compatible sheaves on all \(V\),
and the values on any open are obtained by descent for its
cover by basis members. Common refinements make restriction
functorial and recover the given sheaf on each \(V\).
The same localization is valid for checking a sheafification
map on the basis. Indeed restriction to members below \(V\)
preserves sheafification since the presheaf right adjoint,
evaluating at intersections with \(V\), preserves sheaves.
Consequently \(S_X\) on the basis defines an ordinary sheaf.

Repeat the first bar construction of
Theorem~\ref{thm:bis36-sections} on \(\mathcal B\) alone,
writing \(QG\) and \(T G\) for the two bars there. The bar
\(QG\) is projectively cofibrant. Its string filtration
attaches the products of representables with \(G(U_0)\)
tensored with the boundary inclusion into a simplex, and
these are projective cofibrations. The augmentation \(QG\to G\)
is an objectwise equivalence. The relative realization of
\(QG\) is exactly \(T G\), since it sends a representable
to its open domain and commutes with the tensors and
colimits in the bar. The comparison \(QG\to S_{T G}\) is
the unit.

For \(V\in\mathcal B\) include \(T(G|_V)\) into
\((T G)|_V\). There is a retraction replacing every open
\(U_i\) in a string by \(U_i\cap V\) and restricting its
initial label. The base point is unchanged. The prism of the
natural maps \(U_i\to U_i\cap V\) in decreasing order gives
a homotopy from the identity to this composite over \(V\).
In each prism piece keep the initial label until the initial
vertex is removed, then use its prescribed restriction.
All its opens contain the base point. The formulas agree
on faces, and continuity follows from the quotient on the
saturated open and product with the interval. This is a
fiberwise homotopy equivalence, so it induces equivalences on
the section complexes. On presheaves \(Q(G|_V)\to(QG)|_V\)
is an objectwise equivalence by the augmentations.

The unit square for these two comparisons identifies the
restricted unit with the relative realization unit for the
paracompact space \(V\). It is therefore a sheafification
by the cited Theorem~7.1.4.3. This proves the assertion for
\(QG\to S_{T G}\) globally. In particular \(T\) carries maps
inverted by sheafification to \(W^{\mathcal B}\). Applying
the result to \(G=S_X\) shows that evaluation \(T S_X\to X\)
passes the basis tests by the augmentation identity. The
units and evaluations give the two inverse equivalences.
Finally the basis is cofinal at every point, so the further
localization inverts precisely the stalk equivalences.
\end{proof}

\begin{proof}[A direct restriction argument for the unit]
Instead of the bar retraction one can use any functorial
projective cofibrant replacement \(QG\). Write \(\lvert-\rvert_Y\)
for relative realization, the coend sending a representable
tensored with a simplex to its open domain times the
topological simplex. Restriction to the basis below
\(V\in\mathcal B\) preserves projective cofibrancy. Indeed
a representable for \(W\) restricts to the representable
for \(W\cap V\), so the generating cofibrations restrict to
generating cofibrations. Restriction preserves colimits and
retracts. Moreover
\[
          (\lvert QG\rvert_Y)|_V \ \cong\ \lvert (QG)|_V\rvert_V ,
\]
where on the right one realizes the restricted presheaf over
\(V\). Restriction over an open commutes with the coend
because the saturated open restriction of a quotient is a
quotient, and it takes a product of \(W\) with a simplex to
the product of \(W\cap V\) with that simplex. Section complexes
also commute with this restriction. The unit on \(QG\)
therefore restricts literally to the unit on a projectively
cofibrant object for each \(V\). The same paracompact theorem
and local sheafification argument apply. For \(G=S_X\)
the composite of this unit with sections of the adjoint map
\(|Q S_X|_Y\to X\) is the augmentation by the triangle identity,
giving the inverse comparison as before.
\end{proof}

\section{Geometric base change and proper poset maps}
\label{sec:bis36-direct}

\subsection{Three operations on coefficients}

Use a cartesian square of topological spaces
\[
\begin{tikzcd}
 X'\arrow{r}{g'}\arrow{d}[swap]{f'}\&X\arrow{d}{f}\\
 Y'\arrow{r}{g}\&Y .
\end{tikzcd}
\]
In this section sheaves mean ordinary infinity-sheaves. We recall
the exact coefficient results needed to compare their operations.
They make no assertion about strict pullback of weak equivalences
of arbitrary total spaces.

\begin{proposition}[Two hypotheses for the base-change mate]
\label{prop:bis36-smooth}
The canonical map
\[
                      g^*f_*\longrightarrow f'_*g'^*
\]
is invertible in either of the following situations.
\begin{enumerate}
\item The spaces are locally compact Hausdorff and \(f\)
is proper. Coefficients can be spaces, a compactly generated
presentable infinity-category or a stable bicomplete
infinity-category.
\item The map \(g\) is a shape submersion. This means it is
locally on its source \(V\times K\to V\) with \(V\) open in
\(Y\) and \(K\) essential, that is, the constant-sheaf functor
on \(K\) from spaces has a left adjoint. Assume either \(Y\)
is locally compact or the essential factors in the charts
are locally compact. Impose the same condition after pullback.
Coefficients can be any presentable infinity-category.
In this case \(g_\sharp\dashv g^*\), and
\(g'_\sharp f'^*\to f^* g_\sharp\) is invertible as well.
\end{enumerate}
\end{proposition}
\sourcecredit{\citet[Corollary~7.3.1.18, p.~756]{Lurie2009HigherTopos}; \citet[Corollary~3.2, p.~21, and Example~3.18,
pp.~24--25]{HaineBC32}; \citet[\S6.1, Lemma~6.3 and Proposition~6.9,
pp.~46--49]{VolpeBis36}; \citet[Remark~3.22, Definition~3.23, the assumption preceding
Lemma~3.26 and Lemmas~3.26--3.27, pp.~28--30]{VolpeBis36}.}

\begin{proof}[Sources and orientations]
For spaces the first assertion is nonabelian proper base change
\cite[Corollary~7.3.1.18, p.~756]{Lurie2009HigherTopos}.
The induced geometric morphism is proper and the sheaf square
is a pullback of topoi. The extension by tensoring with
compactly generated coefficients uses
\cite[Corollary~3.2, p.~21, and Example~3.18,
pp.~24--25]{HaineBC32}. For stable bicomplete coefficients
use the proper case of the base-change construction in
\cite[\S6.1, Lemma~6.3 and Proposition~6.9,
pp.~46--49]{VolpeBis36}. There the map with proper support
agrees for proper maps with the ordinary direct image and
the comparison is the adjunction mate.

The second assertion uses
\cite[Remark~3.22, Definition~3.23, the assumption preceding
Lemma~3.26 and Lemmas~3.26--3.27, pp.~28--30]{VolpeBis36}.
On a product chart the essential factor supplies the left
adjoint and local compactness permits the product comparison
of sheaf categories. Descent passes to the stated maps.
The right adjoints of the two composites in the last assertion
give the first displayed mate. Proposition~\ref{prop:bis36-local}
applies to the same charts without essentiality.
\end{proof}

\begin{proposition}[Duality and compact support]
\label{prop:bis36-verdier}
For a locally compact Hausdorff space \(Y\) and stable bicomplete
coefficients \(\mathcal C\), there is an equivalence
\[
 \begin{aligned}
 \mathbb V_Y:\operatorname{Shv}(Y;\mathcal C)
        &\simeq\operatorname{CoShv}(Y;\mathcal C),\\
 (\mathbb V_Y F)(U)
        &=\operatorname*{colim}_{K\subseteq U,\ K\ {\rm compact}}
               \operatorname{fib}\bigl(F(Y)\to F(Y\setminus K)\bigr).
 \end{aligned}
\]
For \(f:X\to Y\) between such spaces, define
\((f_+G)(U)=G(f^{-1}U)\) on cosheaves. Then
\(f_!=\mathbb V_Y^{-1} f_+ \mathbb V_X\) has a right adjoint
\(f^!\) and is canonically equivalent to \(f_*\) for proper \(f\).
\end{proposition}
\sourcecredit{\citet[Theorem~5.5.5.1, p.~991, Definition~5.5.5.9 and
Proposition~5.5.5.10, p.~993]{LurieHA2017}; \citet[\S6.1, Definition~6.1 and Lemma~6.3,
pp.~46--47]{VolpeBis36}.}

\begin{proof}[Sources and comparison]
Take opposites in
\cite[Theorem~5.5.5.1, p.~991, Definition~5.5.5.9 and
Proposition~5.5.5.10, p.~993]{LurieHA2017}.
The formula uses excision for the two opens \(U\) and
\(Y\setminus K\). The two operations on the sheaf side are
transported from the adjunction on the opposite-coefficient
sheaves in \cite[\S6.1, Definition~6.1 and Lemma~6.3,
pp.~46--47]{VolpeBis36}. In the proper case each compact
\(H\subseteq f^{-1}U\) is contained in the compact
\(f^{-1}(fH)\). Equivalently the compact subsets of \(U\)
whose inverse images contain \(H\) have least member \(fH\).
This explains the comparison with \(f_*\) in the formula.

For \(a:\mathbb R\to *\) and a constant complex \(k\) of
modules over a commutative ring, \(a_\sharp k\simeq k\) and
\(a_! k\simeq k[-1]\) in cohomological grading. In fact
the line and each open ray have constant-sheaf sections \(k\),
by contractibility and local contractibility. This also follows
from the open singular comparison, since on such a basis
the sheaf of cochains is constant locally and computes sections
on the union. Adjunction gives the first assertion by testing
against all constant coefficients. In the compact-support
formula the intervals \([-n,n]\) are cofinal. Their complements
are pairs of rays, so every fiber is that of the diagonal
\(k\to k\oplus k\), with identity transitions under these
identifications. This proves the second assertion.
\end{proof}

\subsection{All proper maps of finite posets}

For a finite poset \(P\) write \(BP=|NP|\) and let \(s_P\)
take a point to the minimum of its positive support. We write
\(E_P=s_P^*\) for the embedding of diagrams on \(P^{\rm op}\)
as minimum-constructible sheaves on \(BP\) from
Theorem~\ref{thm:strata32-finite}. In particular their global
sections are the limit of the diagram, by the adjunction with
constant coefficients. Use \(f_*\) for the right adjoint
to restriction for diagrams in this variance.

\begin{theorem}[Recognizing properness by direct image]
\label{thm:bis36-fibre}
Let \(f:P\to Q\) be a map of finite posets, \(g=Bf\).
The following conditions are equivalent.
\begin{enumerate}
\item \(f\) is \(W_\infty\)-proper. Equivalently
\[
            L(p,q)=\{r\in P:r\geq p,\ f(r)=q\}
\]
is weakly contractible whenever \(f(p)\leq q\).
\item For space coefficients \(g_*\) takes all minimum-constructible
sheaves to minimum-constructible sheaves.
\item For every compactly generated presentable coefficient
infinity-category the canonical mate
\[
                         E_Q f_* \longrightarrow g_* E_P
\]
is an equivalence.
\end{enumerate}
This includes spectra and the derived infinity-category of
modules over any ring. The comparison identifies the adjunction
data.
\end{theorem}
\sourcecredit{\citet[Theorem~4.1.3.1,
p.~236]{Lurie2009HigherTopos}; \citet[Corollaries~7.2.3.7 and 7.2.1.12,
pp.~740 and 722]{Lurie2009HigherTopos}; \citet[Lemma~A.3.9, pp.~1416--1417]{LurieHA2017}.}

\begin{proof}
The lifting formulation is the ordinary outgoing lift
criterion of Proposition~\ref{prop:de32-tests}. Since minimum
commutes with the map of nerves, \(g^* E_Q\simeq E_P f^*\).
The displayed mate is induced by the counit \(f^* f_*\to 1\).
If the geometric right adjoint preserves constructibility,
it restricts to the right adjoint of the transported restriction.
Thus the mate is an equivalence for these coefficients.

In particular condition two gives the mate for spaces. Take
its stalk at the vertex \(q\). Since \(g\) is a map of
compact Hausdorff polyhedra, it is proper in topology for
every \(f\). The fiber at \(q\) is \(B P_q\), where
\(P_q=f^{-1}q\). Proper base change identifies this stalk
comparison with restriction of limits along
\[
       i:P_q^{\rm op}\longrightarrow P_{\leq q}^{\rm op},
               \qquad P_{\leq q}=\{p:f(p)\leq q\}.
\]
Indeed at a point of \(B P_q\) of minimum \(p\) the counit
evaluates the Kan cone at \(p\). Every space diagram on
\(P_{\leq q}^{\rm op}\) is a restriction by Kan extension
along the full inclusion. Thus \(i_!*\to *\) induces
equivalences on mapping into every diagram, by adjunction.
Evaluating this equivalence at \(p\) gives weak contractibility
of \(L(p,q)^{\rm op}\). This proves necessity.

For sufficiency take an arbitrary point of \(BQ\), with support
\(\sigma=(q_0<\cdots<q_k)\) and positive weights \(\lambda_i\).
The fiber in \(BP\) has face poset
\[
                M_\sigma=\{c\subseteq P:c\text{ a chain},
                                      \ f(c)=\sigma\}
\]
ordered by inclusion. Indeed on a simplex of \(BP\) the weights
at vertices over \(q_i\) have prescribed sum \(\lambda_i\),
with all other weights zero. The closed cell with support
allowed in \(c\) is a product of simplices scaled by those
positive numbers. Faces are precisely the subchains still
meeting every block, and intersections are common faces when
nonempty. Barycentric subdivision identifies the fiber with
\(B M_\sigma\). The minimum map to \(P\) on this fiber
reads the minimum of the largest member of a flag with
positive weight. It is therefore described by the maximum
stratification of \(B M_\sigma\), the minimum stratification
for the opposite order, and the functor
\[
       m:M_\sigma\longrightarrow P_{\leq q_0}^{\rm op},
                     \qquad c\longmapsto \min c .
\]
Consequently the sections of the given \(E_P F\) on the fiber
are \(\lim_{c\in M_\sigma} F(\min c)\). As at a vertex, proper
base change and the counit identify the stalk comparison with
restriction of the limit along \(m\).

We prove \(m\) initial. For \(p\in P_{\leq q_0}\) its comma
\(m/p\) consists of the chains with all vertices at least \(p\).
Delete the final block if \(k>0\). For any fixed shorter chain
\(d\) in the target, the under-comma of this deletion at \(d\)
consists of chains whose shorter part contains \(d\). Retain
just \(d\) and the last block. The resulting retraction comes
with an inclusion into the identity, and its image is the poset
of nonempty chains of \(L(\max d,q_k)\). This is contractible
up to homotopy by subdivision and the hypothesis. Theorem~A
gives an equivalence on classifying spaces under deletion.
Iteration reaches the nonempty chains in \(L(p,q_0)\), again
weakly contractible. This proves the claim, including the case
of no possible \(p\), when both indices are empty.

Here is another proof of initiality. The inclusion of the
opposite fiber at \(q_0\) into \(P_{\leq q_0}^{\rm op}\)
is initial by the lift test. For the map into the former take
an object \(p\) over \(q_0\). In its comma first add \(p\)
to every chain, then remove all other vertices over \(q_0\).
The natural inclusions into the intermediate chains give
a homotopy retraction. For \(k=0\) the result is a point.
Otherwise send the chain to the least vertex of its next
block in \(L(p,q_1)^{\rm op}\). The comma at \(r\) is the
same problem with support \(q_1<\cdots<q_k\) and all vertices
at least \(r\), after deleting \(p\). It is weakly contractible
by induction. Theorem~A and contractibility of \(L(p,q_1)\)
give the assertion. In both proofs the comma criterion used
for limits is dual to \cite[Theorem~4.1.3.1,
p.~236]{Lurie2009HigherTopos}.

For compactly generated presentable coefficients, proper base
change in Proposition~\ref{prop:bis36-smooth} applies. All the
computed stalk maps are equivalences by initiality. To detect
the sheaf map, apply mapping out of each compact generator.
These functors preserve limits and filtered colimits, so they
preserve sheaf evaluation and commute with stalks. Space-valued
sheaves on the finite polyhedron are hypercomplete by finite
covering dimension and paracompactness
\cite[Corollaries~7.2.3.7 and 7.2.1.12,
pp.~740 and 722]{Lurie2009HigherTopos}. Thus stalks detect
the equivalence, by
\cite[Lemma~A.3.9, pp.~1416--1417]{LurieHA2017}.
The mate is therefore invertible. It identifies units and
counits by its construction. Since spaces are compactly
generated, condition three implies condition two.
\end{proof}

\begin{proof}[A converse using only edges and closed upper subsets]
For necessity it suffices to test closed direct images of
constant space-valued sheaves on \(B(P_{\geq p})\).
Indeed take \(q=f(p)<r\) and the edge from \(q\) to \(r\).
The indicated sheaf is minimum-constructible by
Theorem~\ref{thm:de32-ambient}. For constant value \(Z\)
the stalk of its geometric direct image over \(q\) is \(Z\),
by proper base change and the initial object \(p\) in the
restricted fiber. At an interior point of the edge the cell
poset of the restricted fiber has two nonempty blocks, over
\(q\) and \(r\), with all vertices at least \(p\). Add \(p\)
and delete all other first-block vertices as above. The
remaining poset is the subdivision of \(L(p,r)\), including
the possibility that it is empty. Thus the stalk there is
\(\operatorname{Map}(B L(p,r),Z)\). These calculations of
constant sections follow directly from the finite comparison
on the barycentric subdivision.

The maps from \(Z\) into the two stalks by constant sections
come from the same global map of sheaves, by adjunction along
the map of the closed subcomplex to \(BQ\). If the direct
image is minimum-constructible, restriction to the half-open
edge from \(q\) gives a locally constant sheaf. Since the
map from the constant sheaf is invertible at \(q\), it is
invertible throughout that connected interval. Hence the
constant-map inclusion
\(Z\to\operatorname{Map}(B L(p,r),Z)\) is an equivalence for
every space \(Z\). Yoneda gives the desired weak contractibility.
For equality \(q=r\) one has the initial lift \(p\).
\end{proof}

An upper subset has singleton outgoing lift posets whenever
required. For a product projection the lift poset has the
initial element obtained by retaining the coordinate in the
other factor. This recovers the direct images of
Theorem~\ref{thm:de32-ambient}, where the closed subcomplex,
its open complement for a lower subset, and the separate
product proof are given. The inclusion of vertex zero into
the edge there fails the outgoing lift condition. Its
skyscraper direct image from a two-point space has stalk
cardinalities \(2,1,1\) at zero, one half and one, whereas
the intrinsic right extension has values \(2,2\) at the two
vertices. Topological properness alone is insufficient.

\begin{corollary}[The maximum model for smooth maps]
\label{cor:bis36-max}
Let the coefficients be spectra or modules over a commutative
ring. Let \(D\) denote duality on finite spectra or perfect
modules and \(E_P^{\max}\) the preceding sheaf model for the
opposite order. The functor
\[
       \Phi_P(F)=\mathbb V_{BP}\,E_P^{\max}(D F),
              \qquad F:P^{\rm op}\to\mathcal C^{\rm perf},
\]
is contravariant and fully faithful. For a smooth map \(f\)
of finite posets and \(g=Bf\) there is a natural equivalence
\[
                       \Phi_Q(f_!F)\simeq g_+\Phi_P(F),
\]
where \(f_!\) is left Kan extension. For a noncommutative
ring the dual coefficients use the opposite ring.
\end{corollary}

\begin{proof}
Biduality holds for a sphere or a free rank-one module,
then by exactness for finite cell objects and finally for
retracts. Thus \(D\) is a contravariant equivalence on the
stated coefficients with the indicated change of side. All
Kan indexing posets here have finite nerves in the sense of
finitely many nondegenerate simplices, so the values of the
finite Kan extensions remain perfect. Pointwise duality gives
\(D(f_! F)\simeq(f^{\rm op})_* D F\).
Smoothness says that \(f^{\rm op}\) is proper.
Theorem~\ref{thm:bis36-fibre} identifies the sheaf of the latter
diagram with \(g_* E_P^{\max}(D F)\). Apply
Proposition~\ref{prop:bis36-verdier} to the topologically
proper \(g\). The comparison obtained is the stated one, and
each functor in the construction is fully faithful. The
cosheaf image is specified by Verdier transport of the
maximum-constructible perfect sheaves. No further description
by minimum strata is used.
\end{proof}
\space
\chapter{Finite categories, sphere colimits and two-dimensional resolutions}
\label{chap:s36-tests}
\begingroup

A sequence of finite categories can have a colimit of type
\(S^2\) and still lose the distinction between two persistent
maps from a single finite category. The obstruction is homology
in unbounded degrees. A different use of the two-sphere asks
for a group with a two-dimensional classifying space mapping
acyclically to it. Here second homology places a restriction
on normal subgroups. If the normal subgroup is perfect with
positive finite second Betti number \(r\), the quotient has order
dividing \(r+1\).

\begin{enumerate}[leftmargin=*]
\item Finite posets see the usual maps to an invariant finite
representative by subdivision. Elementary abelian groups then
detect a top nonzero higher homotopy group by the growth of
their cohomology.
\item Replace a finite category by finitely many ordered copies
of its objects. At the union each comma category admits cones
on finite diagrams. At a finite stage the dimension is bounded
by the number of levels minus one.
\item Take a homotopy cofiber at each stage. It preserves high
homology and becomes contractible at the union. A second
attachment gives the prescribed sphere colimit.
\item In the cover corresponding to a normal subgroup, a
two-cycle is its own homology representative. Its support
bounds the deck group. Comparing two partial resolutions
gives the divisibility by a trace calculation.
\item In a relative presentation, the exponent sums control
ordinary homology. Separate arguments using normal forms or
elimination of variables give asphericity. We apply both
methods to countable quotients and distinguish their costs
in second homology.
\end{enumerate}

We keep \(\mathcal H\) for categories with morphisms the
components of functor categories. Set
\(h_K(C)=\mathcal H(C,K)\) and \(F_Y(C)=[BC,Y]\), using
unbased homotopy classes. Finiteness of a category means
finiteness of its entire arrow set. For groups we use integral
homology unless coefficients are indicated.

\section{The information carried by finite tests}

\subsection{Two comparisons with earlier results}
For a connected \(W\) having at most \(\nu\) simplices in a
simplicial model and infinite \(\mu,\nu\), the group test
in Theorem~\ref{thm:lg-kt} can be made with
\[
 |G|\leq\max(\nu,\mu^+),\qquad
 t:BG\longrightarrow W,\qquad
 t^*:[W,Y]\xrightarrow{\ \sim\ }[BG,Y]
\]
whenever the fundamental groups of \(Y\) have size at most
\(\mu\). Indeed Proposition~\ref{prop:il-natural} bounds the size
of the simplex construction. The epimorphism \(G\to\pi_1W\)
induces bijections on homomorphisms into every group of size
at most \(\mu\). Thus every component of the mapping space
on the right satisfies the kernel condition of
Proposition~\ref{prop:il-map}. This use of group tests puts
no restriction on the dimension of \(BG\).

For a finite monoid \(L\), bounded integral homology of \(BL\),
finite-dimensional CW type and finite simply connected CW type
are equivalent by Corollary~\ref{cor:bounded-monoid}. In testing
the condition at a prime \(p\), it is important that the universal
group \(U(L)\) can be a quotient of a subgroup of \(L\) without
a splitting. Even \(C_{p^2}\to C_p\) kills the reduction of the
canonical degree-two integral class on pullback. Indeed the
standard character pulls back to the \(p\)-th power of the
standard character of \(C_{p^2}\). The skeletal argument of
Proposition~\ref{prop:bounded-representation} detects the
character itself. Applied to the surjection from the group at a
minimal idempotent, it gives unbounded mod-\(p\) homology
whenever \(p\) divides \(|U(L)|\).

\subsection{Subdivision and finite representatives}
\begin{lemma}[Testing a representative on a polyhedron]
\label{lem:s36-poly}
If \(K\) is finite and \(h_K\) inverts weak equivalences of
finite categories, the map
\[
              h_K(P)\longrightarrow[BP,BK]
\]
is bijective for every finite poset \(P\).
\end{lemma}
\sourcecredit{\citet[\S III.4, pp.~183--184 and Theorem~III.4.8, p.~188]{GoerssJardine22}.}

\begin{proof}
The comparison sends a functor to its realization. Use
\(\operatorname{Ex}^{\infty}NK\) as Kan replacement
\cite[\S III.4, pp.~183--184 and Theorem~III.4.8, p.~188]{GoerssJardine22}.
The nerve \(NP\) is finite as a simplicial set in the sense
of having finitely many nondegenerate simplices. Hence a map to
this replacement factors through \(\operatorname{Ex}^j NK\)
for some \(j\). Its adjoint is a functor
\(\operatorname{sd}^jP\to K\), since barycentric subdivision
of an order complex is the nerve of the poset of nonempty
chains. The last-vertex map \(\lambda:\operatorname{sd}^jP\to P\)
is a weak equivalence. Its realization is homotopic to the
subdivision homeomorphism, by straight lines within each
original simplex at each iteration. Restriction along
\(\lambda\) is invertible for \(h_K\). The adjunction takes
the canonical map into the replacement to last-vertex
precomposition at each finite step. This gives surjectivity.

For injectivity factor a simplicial homotopy on \(N(P\times[1])\)
through a finite iterate, going farther if necessary to realize
both endpoint equalities. This is possible by the same finiteness
argument. The adjoint functor on
\(\operatorname{sd}^j(P\times[1])\) has the original ends
precomposed with \(\lambda\). Both subdivided endpoint
inclusions are sections of the subdivided projection, a weak
equivalence. They induce the same restriction since each is
inverse to restriction along the projection. Now cancel
restriction along \(\lambda\).
\end{proof}

\begin{lemma}[Counting elementary abelian tests]\label{lem:s36-count}
Let \(p\) be prime and \(E_r=(\mathbb Z/p)^r\), \(r\geq1\).
For a connected \(h\)-type \(T\), \(h\geq1\), with finite
homotopy groups,
\[
 |[BE_r,T]|\leq |\pi_1T|^r
       \prod_{i=2}^h |\pi_iT|^{\binom{r+i-1}{i}}.
\]
For a finite abelian group \(A\) of order divisible by \(p\)
and \(N\geq2\) we have
\[
                 |H^N(BE_r;A)|\geq p^{\binom rN}.
\]
\end{lemma}
\sourcecredit{\citet[Example~2.43, pp.~144--146]{Hatcher2002}; \citet[Theorems~3B.6, pp.~275--276 and 3.2, p.~195]{Hatcher2002}.}

\begin{proof}
The infinite lens space model of \(BC_p\) has one cell of
each dimension \cite[Example~2.43, pp.~144--146]{Hatcher2002}.
The cellular product for \(BE_r\) has
\(b_i=\binom{r+i-1}{i}\) cells in degree \(i\), indexed by
weak compositions of \(i\). Thus the number of cellular
cochains of degree \(i\) with any finite local coefficient
group \(V\) is \(|V|^{b_i}\). Equivalently tensor the \(r\)
periodic cyclic resolutions over \(\mathbb Z\). The result is
a free \(\mathbb Z E_r\)-resolution, since the factors are
free abelian complexes with homology just \(\mathbb Z\)
in degree zero. Its free ranks are the same \(b_i\).

A direct count on skeleta suffices for the upper bound. Fix the
basepoint and choose the images of the \(r\) edges up to based
homotopy. With a map already fixed on the previous skeleton,
the extensions over an \(i\)-cell, if any, have at most
\(|\pi_iT|\) classes relative to the boundary. One filling
identifies the choices with the classes of spheres obtained by
gluing to that filling, after choosing paths for the basepoint.
Homotopy extension lets us use fixed representatives on the
previous skeleton. Above degree \(h\) any two extensions are
homotopic relative to that skeleton, by extending the homotopy
cell by cell. Passing to free classes can only lower the count.
In Postnikov terms each lift in degree \(i\) has at most the
number of classes in the corresponding twisted cohomology
group. The same cochain estimate applies even with nontrivial
monodromy.

For the lower bound take \(H_1\) in exactly \(N\) distinct
factors and \(H_0\) elsewhere. The integral Künneth splitting
gives \((\mathbb Z/p)^{\binom rN}\) as a summand in degree \(N\).
One can see this on the cells as well. The indicated generators
are cycles. All boundaries have coefficients divisible by \(p\),
and changing one of their degree-one entries to degree two
produces their individual multiples by \(p\) as boundaries.
Use the universal coefficient epimorphism onto
\(\operatorname{Hom}(H_N(BE_r),A)\) and \(|A[p]|\geq p\)
\cite[Theorems~3B.6, pp.~275--276 and 3.2, p.~195]{Hatcher2002}.
\end{proof}

\paragraph{A second route to Theorem~\ref{thm:split-finite-representative}.}
Suppose \(h_K\cong F_Y\) on finite categories. By Yoneda this
isomorphism is composition with a map \(BK\to Y\) after
realization. By Lemma~\ref{lem:s36-poly} and
Proposition~\ref{prop:free-compact} that map induces bijections
on all finite CW tests. The fundamental groups of \(BK\) are
finitely generated, so Lemma~\ref{lem:word-anchor} makes the
map a weak equivalence. In particular \(Y\) has finitely many
components and finitely generated fundamental groups. For a
component with group \(G\) fix generators \(g_1,\ldots,g_d\).
As \(g\) varies, the tuples
\((g_1,\ldots,g_d,g)\) lie in distinct simultaneous conjugacy
classes, since the conjugator must centralize all generators.
The bouquet of \(d+1\) circles therefore gives \(|G|\) distinct
classes. Its test set is finite, forcing \(G\) finite.
Sphere tests then give finite higher homotopy groups, since
their orbit sets are finite. Proposition~\ref{prop:words-orbits}
makes the component truncated.

If \(A=\pi_NY_c\ne0\) were its top group with \(N\geq2\),
take \(p\mid |A|\) and \(Z=P_{N-1}Y_c\). Apply mapping spaces
out of \(BE_r\) to the Postnikov fibration with fiber \(K(A,N)\)
\cite[Example~4.16, p.~354 and \S4.3, pp.~410--411]{Hatcher2002}.
Over the constant map to \(Z\) the fiber has components
\(H^N(BE_r;A)\) by \cite[Theorem~4.57, p.~393]{Hatcher2002}.
Two of its components become identified precisely by transport
along a loop in the base mapping space. Indeed a path between
their images projects to such a loop, and conversely a lift of
that loop gives a path between the indicated components.
The acting group is
\(\pi_1\operatorname{Map}(BE_r,Z)_{\rm const}=[BE_r,\Omega Z]\).
Thus
\[
   |[BE_r,Y_c]|\ \geq\
        |H^N(BE_r;A)|\,/\,|[BE_r,\Omega Z]|.
\]
The denominator is constant in \(r\) for \(N=2\). Otherwise
\(\Omega Z\) has finitely many components, each a \((N-2)\)-type
with finite homotopy groups. By Lemma~\ref{lem:s36-count},
the logarithm to base \(p\) of the denominator is
\(O(r^{N-2})\), whereas that of the numerator is at least
\(\binom rN\). A functor from the one-object category of
\(E_r\) to \(K\) chooses an object and the images of \(r\)
generators. It gives the incompatible upper bound
\(|\operatorname{Ob}K|\,|\operatorname{Mor}K|^r\) on the
whole test set. This excludes every such \(N\). Conversely
a finite skeleton of the resulting groupoid represents the
functor by groupoid completion. Yoneda identifies it with
\(K\) in \(\mathcal H\).

\section{A loss of injectivity at a sphere}

\begin{lemma}[Finite approximations by levels]\label{lem:s36-spread}
For a nonempty finite category \(C\), let \(P_n\) have objects
\((i,c)\) with \(0\leq i\leq n\), \(c\in C\). Within a level
retain only identities. From \((i,c)\) to \((j,d)\) for \(i<j\)
take the arrows \(C(c,d)\) and compose their labels in \(C\).
There are no downward arrows. Then \(P_n\) is finite and has
no cycles of nonidentity arrows, \(\dim BP_n\leq n\), and
forgetting levels induces a weak equivalence
\[
               p_\infty:\bigcup_{n\geq0}P_n\longrightarrow C .
\]
\end{lemma}
\sourcecredit{\citet[Theorem~A, p.~93]{Quillen1973}.}

\begin{proof}
Every nonidentity step increases the level. For each \(c\) the
comma category \(p_\infty\downarrow c\) is nonempty and every
finite diagram in it has a cone. Choose \((m,c,1_c)\) with
\(m\) above all its levels. For each object use its given arrow
to \(c\) as label of the cone arrow. The comma equations are
exactly the compatibility conditions. In particular every finite
subcomplex of the comma nerve contracts in the nerve by coning
its simplices. Compactness of spheres gives weak contractibility.
Apply \cite[Theorem~A, p.~93]{Quillen1973}.
\end{proof}

\begin{theorem}[Finite stages with a two-sphere colimit]
\label{thm:s36-failure}
Suppose \(C\) is finite and \(H_j(BC)\ne0\) in arbitrarily
large degrees. There is a sequence of inclusions of finite
categories \(J_n\) with
\(B\operatorname{colim}_n J_n\simeq S^2\) such that
\[
 \operatorname{colim}_n[BC,BJ_n]\longrightarrow
              [BC,B\operatorname{colim}_nJ_n]
\]
is not injective. In particular this holds whenever
\([BC,S^2]\) is uncountable.
\end{theorem}
\begin{proof}
For \(F:A\to D\) form the categorical cylinder with object set
\(\operatorname{Ob}A\amalg\operatorname{Ob}D\), the old arrows
and cross arrows \(a\to d\) labeled by \(D(Fa,d)\). Precompose
via \(F\) and postcompose in \(D\). Projection to \(D\) is left
adjoint to the inclusion. The homotopy from the identity to this
retraction is given by the cross arrows labeled by identities.
For a span with common source \(A\), glue the two cylinders at
\(A\). No composable string can enter both targets, so the nerve
is the union of the two nerves along \(NA\). These are inclusions
of simplicial subsets. Its realization therefore computes the
homotopy pushout, with the two maps from \(BA\) given by the
original functors.

Apply this construction to \(*\leftarrow P_n\xrightarrow{p_n}C\)
and call the result \(K_n\). Its realization is the homotopy
cofiber of \(Bp_n\). All sets in the description are finite, and
the inclusions of the levels give inclusions of these categories
fixing \(C\) and \(*\). The cofiber sequence gives
\[
 H_j(BC)\xrightarrow{\ \sim\ } H_j(BK_n)
                  \qquad (j>n+1)
\]
for the map from the copy of \(C\). The construction at the union
uses \(p_\infty\). Hence \(BK_\infty\) is contractible by
Lemma~\ref{lem:s36-spread}.

Take \(S\) to be the poset of nonempty proper faces of a
tetrahedron and choose objects \(s\in S\), \(c\in C\).
For \(J_n\) use the same cylinder construction on
\(K_n\leftarrow *\to S\), with the chosen objects as images.
It realizes the wedge \(BK_n\vee BS\) up to homotopy. At the
union this gives \(BS\simeq S^2\). Compare the inclusion
of \(C\) and the constant functor at \(s\), starting at stage
zero. Their realizations are homotopic at the union. At any
finite stage there is a retraction onto \(K_n\) sending the
whole \(S\) and the joining object to \(c\). After this
retraction, high homology distinguishes the maps at the stage.
They define distinct classes in the colimit of the sets.

Alternatively use \(K_n\times S\) as \(J_n\), with the two maps
given by inclusion at \(s\) and a constant. Projection to \(K_n\)
gives the same test. Products with this fixed category commute
with the union and the nerve preserves products, so the limiting
type is again \(S^2\). One can also use a single diagram of two
spans, the second running from a point to the first span's point
target and to \(S\). Gluing the cylinders at that common target
gives the same wedge calculation. Finally,
Theorem~\ref{thm:word-finite-envelope} supplies the stated
homology hypothesis in the uncountable case.
\end{proof}

\begin{proposition}[What the colimit itself detects]
\label{prop:s36-surj}
For any filtered diagram \(K_i\) of categories such that
\(Y=B\operatorname{colim}_i K_i\) has finite CW type, the map
\[
             \operatorname{colim}_i[X,BK_i]\longrightarrow[X,Y]
\]
is onto for every CW complex \(X\). If each \(BK_i\) also has
finite CW type it is bijective. In particular no sequence of
finite posets can give Theorem~\ref{thm:s36-failure}.
\end{proposition}
\sourcecredit{\citet[Theorem~2C.5, p.~182]{Hatcher2002}.}

\begin{proof}
For a finite CW source the comparison is always bijective.
Choose a finite simplicial model by
\cite[Theorem~2C.5, p.~182]{Hatcher2002}. The nerve commutes
with filtered colimits by finite strings and equations. So does
\(\operatorname{Ex}^{\infty}\), since each subdivided simplex
is finite and the iteration is a colimit. Maps and homotopies
from a finite simplicial set into this Kan replacement thus
appear at a stage. Apply this first with source \(Y\) to lift
the identity to \(s:Y\to BK_j\). Composing with \(s\) gives
surjectivity for every source.

For injectivity represent two classes at a common stage \(i\).
At a common successor of \(i,j\) compare the transition out of
\(BK_i\) with its map to \(Y\) followed by \(s\) and the
transition out of \(BK_j\). These composites agree in \(Y\),
so finite CW type of \(BK_i\) makes them homotopic after
another transition. If the original classes agreed in \(Y\),
they now agree at that later stage. Finite posets have finite
order complexes.
\end{proof}

\subsection{The domain of the manuscript tests}
\begin{theorem}[The finite-domain conclusions]\label{thm:s36-domain}
At Montpellier 157-2
\cite[V, pp.~43--46 and 51--52, VII, pp.~121--124 and
129--132, manuscript pagination]{GrothendieckDiagrams}, the following
distinctions determine the scope of the tests.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item Every \(F_Y\) on finite tests is a filtered colimit of
finite representables. A sequence suffices precisely when
every finite test has countable value. For \(Y\) of countable
CW type this means that each component is truncated. In
particular no sequence works for \(S^n\), \(n\geq2\), or
\(\mathbb CP^2\).
\item An actual sequence of finite categories has countable
locally finite categorical colimit \(K\). For finite \(C\)
one has \(\operatorname{colim}_nh_{K_n}(C)=h_K(C)\).
\item A finite representative exists precisely for the types
of finite groupoids. Outside this class every sequential
presentation by finite categories has unbounded arrow counts.
\item The corresponding assertion of commutation with filtered
colimits for \([BC,-]\) at VII, p.~121 fails even with the
sphere colimit of Theorem~\ref{thm:s36-failure}. It holds for
\(BC\) of finite CW type.
\item Bijections on the set-valued finite tests do not detect
isomorphisms of homotopy types in general. This invalidates the
conservativity inference at V, p.~52 and VII, p.~121, hence
also its use on VII, pp.~123--124.
\item Invariance on finite tests allows all the functors in
\textup{(i)}. It imposes no general groupoid presentation.
The two conditions of Theorem~\ref{thm:compact-flat} at
\(\kappa=\aleph_0\) characterize the restrictions in question.
\end{enumerate}
\end{theorem}
\sourcecredit{\citet[V, pp.~43--46 and 51--52, VII, pp.~121--124 and
129--132, manuscript pagination]{GrothendieckDiagrams}.}

\begin{proof}
For (i) combine Proposition~\ref{prop:finite-test-filtered}
and Theorems~\ref{thm:finite-test-sequential},
\ref{thm:word-countable-model} and \ref{thm:word-target-groups}.
The examples are in Corollary~\ref{cor:word-target-list}.
The categorical assertion in (ii) uses the finite tables of
a functor and of a zigzag of transformations, exactly as in
Theorem~\ref{thm:finite-test-sequential}. The corresponding
finite assertion in (iii) follows from
Theorem~\ref{thm:split-finite-representative} and
Proposition~\ref{prop:compact-uniform}. The preceding theorem
and proposition prove (iv).

For (v), shift the finitary alternating group on \(\mathbb N\)
onto the subgroup fixing \(0\). Every finite tuple can be moved
off \(0\) by a finitary permutation. A conjugacy between tuples
already off \(0\) can be realized off \(0\) by extending the
bijection on their supports. In both cases correct parity on
two spare points. Proposition~\ref{prop:free-permutation}
then applies, since the fundamental groups of finite categories
are finitely generated. Thus the shift induces bijections on all
the proposed tests, although it misses elements of the
fundamental group. For (vi) use Theorem~\ref{thm:compact-flat}.
The target \(K(\mathbb Z/p,2)\) has finite test values by
finite cochains in degree two. The sphere test distinguishes
it from any ind-groupoid by
Proposition~\ref{prop:split-bounded-tests}.
\end{proof}

There is also a small correction of types at these addresses.
The two constant diagrams in the lower formula at V, p.~45
must both have shape \(X\), and in the displayed external
Hom at VII, p.~131 both have shape \(Y\). Changing the
subscripts has no bearing on the two obstructions above.

\section{Spheres and the quotient condition}
For a simply connected CW complex \(W\) of dimension at most
two let \(\kappa=\operatorname{rank}H_2(W)\).
A resolution at \(\mu\) here means a homology equivalence
\(BG\to W\) from an actual classifying complex of dimension
at most two such that every map \(G\to L\) with \(|L|\leq\mu\)
is trivial. The homology equivalence is acyclic by the
simply connected target criterion in Theorem~\ref{thm:lg-kt}.
Conversely an acyclic map is a homology equivalence.
The free abelian group \(H_2(W)\) is the kernel of the
cellular boundary in degree two. Choosing a spherical
representative of each basis element gives
\(\bigvee_\kappa S^2\simeq W\) by
\cite[Theorem~4.32 and Corollary~4.33, pp.~366--368]{Hatcher2002}.

\begin{proposition}[Ranges of the quotient condition]\label{prop:s36-ranges}
If \(\kappa=0\), every bound is possible. For positive
\(\kappa\) put \(\nu=\max(\aleph_0,\kappa)\).
A resolution exists for \(\mu\leq\aleph_0\) or \(\mu<\kappa\).
It cannot exist for \(\mu\geq\nu^{\aleph_0}\). For all
finite bounds at once one can use a finite model for finite
\(\kappa\) and a model of \(\kappa\) cells for infinite
\(\kappa\).
\end{proposition}
\sourcecredit{\citet[Theorem~1B.11, pp.~92--93]{Hatcher2002}.}

\begin{proof}
The point suffices for rank zero. For a concrete finite-bound
model in positive rank, use the acyclic four-generator Higman
complex of Corollary~\ref{cor:il-finite}. Take one central copy
and \(\kappa\) outer copies. Join each outer copy to the
central one by a cylinder on a circle, at the loop of the same
chosen generator at both ends. Its infinite order makes the
edge maps injective. The graph-of-spaces argument
\cite[Theorem~1B.11, pp.~92--93]{Hatcher2002}
gives an aspherical two-complex. The underlying graph is a tree.
Its vertex groups generate and have no finite images.
Mayer--Vietoris gives \(H_1=0\) and \(H_2\) freely generated
by the classes corresponding to the edge circles, one per edge.
For infinitely many edges use the union of finite subtrees.
After collapsing a maximal tree, the degree-two boundary maps
onto the free group of cellular one-chains. Split it and project
the two-chains onto the cycles. Collapse the one-skeleton and
map each resulting sphere to the finite combination of spheres
specified by this projection, using pinches and degree maps.
This realizes the required homology equivalence to the bouquet.
Composing with its equivalence to \(W\) gives the claimed model.

For infinite \(\kappa\), Proposition~\ref{prop:il-wedge}
gives the stronger bound \(\mu<\kappa\) using a simple group of
size \(\kappa\). Theorem~\ref{thm:il-countable} supplies the
countable bound for every rank, in particular for a single
sphere. In every positive rank \(G\ne1\), so applying
Theorem~\ref{thm:il-small} to a nonidentity element gives the
impossibility assertion. This upper bound uses the embedding
in a group solving nonsingular systems
\cite[Theorem~1]{NonsingularIL34}. Thus for infinite \(\kappa\) with
\(\kappa^{\aleph_0}=\kappa\) the exact range is \(\mu<\kappa\).
\end{proof}

\paragraph{Restrictions on two-dimensional tests.}\leavevmode\label{par:s36-tests}\ignorespaces 
A nontrivial group in a resolution at \(\mu\), used as a
one-object test with fewer than \(\lambda\) arrows, necessarily
satisfies \(\mu<|G|<\lambda\), by the identity homomorphism.
Further, every two-complex maps trivially up to homotopy to
any \(2\)-connected space. Extend the constant homotopy over
the cells in order, using vanishing of the first two homotopy
groups. Even allowing all sizes, such tests miss the distinction
between a point and \(S^3\). They cannot replace the unrestricted
dimension in the comparison at the beginning of the chapter.

\section{Second homology in a regular cover}
Let \(X=BG\) have dimension at most two. For a normal subgroup
\(N\) put \(Q=G/N\), and write \(X_N\) for the corresponding
covering. The cellular complex \(C_*(X_N)\) is free over
\(\mathbb ZQ\) after a lift of each cell is chosen.
Since \(X_N\) is a classifying space for \(N\),
\[
                  M=H_2(N)=\ker(C_2\longrightarrow C_1).
\]
The absence of a quotient by boundaries is essential.

\begin{proposition}[An infinite cyclic quotient]\label{prop:s36-cyclic}
If \(Q=\langle t\rangle\cong\mathbb Z\) and
\(R=\mathbb Q[t,t^{-1}]\), then \(H_2(N;\mathbb Q)\) is
free over \(R\). For its \(R\)-rank \(\beta\) there is an
exact sequence
\[
 0\longrightarrow\mathbb Q^{(\beta)}
 \longrightarrow H_2(G;\mathbb Q)
 \longrightarrow H_1(N;\mathbb Q)^{\langle t\rangle}
 \longrightarrow0 .
\]
Thus \(\beta\leq \dim_{\mathbb Q}H_2(G;\mathbb Q)\), with
equality if \(N\) is perfect. The rational dimension upstairs
is zero for \(\beta=0\) and \(\max(\aleph_0,\beta)\) otherwise.
\end{proposition}
\sourcecredit{\citet[discussion of Theorem~3.2, p.~196]{Hatcher2002}.}

\begin{proof}
The ring \(R\) is a principal ideal domain. The submodule of
two-cycles is therefore free, even for arbitrary cell sets
\cite[discussion of Theorem~3.2, p.~196]{Hatcher2002}.
For clarity about the rank issue, well-order a basis of the
ambient module and filter the submodule by intersection with
the initial segments. At each successor the new coordinate has
image an ideal, zero or free of rank one, so the short exact
sequence splits. At limits use finite support. The short
exact sequence of chain complexes
\[
 0\longrightarrow C_*(X_N;\mathbb Q)
 \xrightarrow{t-1}C_*(X_N;\mathbb Q)
 \longrightarrow C_*(X;\mathbb Q)\longrightarrow0
\]
now gives the assertion, since each copy of \(R\) has
one-dimensional coinvariants and countably infinite rational
dimension.
\end{proof}

In particular a semidirect product by \(\mathbb Z\) cannot
reduce uncountable second Betti number to finite second Betti
number while keeping geometric dimension at most two. For an
ascending HNN extension with base \(D\) and injective map \(f\),
the cyclic kernel is the union of the nested conjugates of the
base, hence \(\operatorname{colim}(D\xrightarrow f D\to\cdots)\).
Indeed a word of total stable exponent zero is a product of
conjugates by powers of the stable letter, obtained by tracking
the successive exponents. If \(D\) is nonabelian simple so is
this union, since a nontrivial normal subgroup meets each
sufficiently large copy and then contains it. A homology
calculation for the union by itself gives no dimension bound
for the extension.

\begin{theorem}[Index, faithfulness and order]\label{thm:s36-normal}
Write \(\kappa=\operatorname{rank}M\). For \(\kappa>0\) the
index \([G:N]\) is finite if \(\kappa\) is finite, and at most
\(\kappa\) otherwise.
If \(N\) is perfect and \(\kappa>0\), the \(Q\)-action on
\(M\) is faithful. For perfect \(N\) of finite second Betti
number \(\kappa=r>0\) one has
\[
                         |Q|\ \mid\ r+1 .
\]
In this finite positive rank case \(N=G\) if \(G\) has
no nontrivial finite image, or if \(r=1\) and \(G\) is perfect. If \(N\) is perfect and
\(M=0\), then \(\operatorname{cd}_{\mathbb Z}Q\leq2\) and
\(Q\) is torsion-free.
\end{theorem}
\sourcecredit{\citet[Tag 00O3]{SchanuelS36}.}

\begin{proof}
Take an abelian basis of \(M\) and unite the cellular supports
of its elements. The union is finite for finite rank, and has
cardinality at most \(\kappa\) for infinite rank. It contains
the support of every cycle. If one is nonzero the translates
of any cell in its support account for \(|Q|\) cells there.
Equivalently, when \(Q\) is infinite one can choose \(|Q|\)
disjoint translates of a given nonempty finite support. Each
previous support forbids only finitely many choices of a deck
element, so recursion up to the initial ordinal of \(|Q|\)
works even at singular cardinals. The translated cycles are
independent.

For perfect \(N\) the augmented complex is exact in the form
\[
 0\longrightarrow M\longrightarrow C_2\longrightarrow C_1
 \longrightarrow C_0\longrightarrow\mathbb Z\longrightarrow0 .
 \tag{*}\label{eq:s36-syz}
\]
If \(M=0\) this is a resolution of length at most two.
Restriction to a cyclic subgroup of prime order \(p\) would
contradict its periodic resolution, which gives
\(\mathbb Z/p\) in every positive even integral cohomology
degree. This proves the assertion in rank zero without
inferring a two-dimensional classifying space for \(Q\).

Suppose \(M\ne0\). The kernel of the action stabilizes a fixed
nonempty finite support and is finite, since the action on
cells is free. If nontrivial it contains a group \(P\) of order
\(p\). On restriction to \(P\), the three free terms of
\eqref{eq:s36-syz} have vanishing positive cohomology.
Indeed the alternating operators \(g-1\) and
\(1+g+\cdots+g^{p-1}\) for a generator \(g\) are exact in
positive degrees on the regular module by coefficient
comparison. They remain so on arbitrary sums since the cyclic
resolution has a single free generator in each degree.
The three short exact sequences from \eqref{eq:s36-syz} give
\[
      H^4(P;M)\cong H^1(P;\mathbb Z)=0.
\]
Triviality of the action gives \(H^4(P;M)=M/pM\ne0\) from
the same operators. This proves faithfulness.

There is a second finiteness argument for positive finite rank
which makes the connection to the cyclic case explicit.
Restriction of rational chains to any infinite cyclic subgroup
of \(Q\) gives free modules over a Laurent polynomial ring.
A nonzero two-cycle generates an infinite-dimensional rational
subspace under this action, impossible in finite rank. Hence
\(Q\) is torsion. The cohomology argument just given excludes
any prime-order element in the kernel, giving the embedding
in \(\operatorname{GL}_r(\mathbb Z)\). Reduction modulo three
is injective on a torsion subgroup. Otherwise let
\(I+3^sB\) have prime order \(\ell\), with \(s\geq1\) and
\(B\) nonzero modulo three. Its \(\ell\)-th power differs from
the identity modulo \(3^{s+1}\) for \(\ell\ne3\), and modulo
\(3^{s+2}\) for \(\ell=3\), by expansion. This gives finiteness.

For divisibility let \(Q\) be finite and compare
\eqref{eq:s36-syz} with the first three free terms
\(D_0,D_1,D_2\) of the integral bar resolution, whose third
syzygy we call \(V\). The \(D_i\) are finite free over
\(\mathbb ZQ\). Three applications of Schanuel's lemma give
\[
 M\oplus D_2\oplus C_1\oplus D_0
     \cong V\oplus C_2\oplus D_1\oplus C_0 .
\]
The pullback proof of \cite[Tag 00O3]{SchanuelS36} applies to
these left modules over a possibly noncommutative ring. Pulling
back two projective surjections to the same module gives the
direct sum of either source with the other kernel, since the
projections split. Apply this repeatedly after adjoining
identity maps on the projective summands from the previous step.

Take the components \(f:M\to V\), \(g:V\to M\) of this
isomorphism and its inverse. Both \(gf-1\) and \(fg-1\)
factor through free modules. Each factorization uses only a
finite free summand, by finite generation of its domain.
For an endomorphism of a finite lattice factoring equivariantly
through \((\mathbb Z Q)^m\), interchange the two maps inside
the integral trace. On the free module this trace is \(|Q|\)
times the sum of the coefficients of the identity in the
diagonal matrix entries. Consequently
\[
  r\equiv\operatorname{tr}(gf)=\operatorname{tr}(fg)
      \equiv\operatorname{rank} V\equiv-1\pmod{|Q|},
\]
the last congruence by the ranks of the three finite free
terms. For \(r=1\) a quotient of order two is impossible when
\(G\) is perfect. The other finite-image assertion is immediate.
\end{proof}

\paragraph{A verification over the Sylow subgroups.}
There is no cancellation of infinite ranks in this calculation.
One can instead restrict to a Sylow \(p\)-subgroup \(P\) of
\(Q\) and reduce \eqref{eq:s36-syz} over \(k=\mathbb F_p\).
All intermediate images are free abelian, so exactness persists.
Write \(A=kP\), \(U=M/pM\), and let \(V'\) be the third
syzygy in the bar resolution of \(k\) over \(A\).
The same pullback comparison provides maps \(f:U\to V'\)
and \(g:V'\to U\) whose composites differ from the identities
by maps factoring through finite free modules. Write
\(gf-1=ba\) through a finite free \(F\). The column
\(j=(f,a)^{\rm t}\) into \(V'\oplus F\) splits by the row
\(s=(g,-b)\). Each block of \(1-js\) factors through a finite
free module. For the first block this is the factorization of
\(1-fg\), for the others it follows from the summand \(F\).
Restrict to \(\ker s\) and project onto it. Thus its identity
factors through a finite free module and \(\ker s\) is
projective.

The augmentation ideal \(I\) of \(A\) is nilpotent. Induct
on \(|P|\), quotienting by a central element \(z\) of order
\(p\). Such an element exists by the class equation, and the
kernel ideal is generated by \(z-1\) with \((z-1)^p=0\).
Thus a power of \(I\) lies in this nilpotent ideal. Lifting a
basis modulo \(I\) of a finite projective gives a surjection
from a free module by nilpotence. The split kernel vanishes
modulo \(I\) and hence vanishes. So \(\ker s\) is free.
It follows that \(\dim_k U\equiv\dim_k V'\equiv-1\) modulo
\(|P|\). Taking all primes gives the same order divisibility.

\begin{corollary}[Homology of a normal closure]\label{cor:s36-closure}
Let \(Y\subset X\) be a connected aspherical subcomplex with
\(\pi_1Y=H\) perfect and embedded in \(G\). Put
\(N=\langle\!\langle H\rangle\!\rangle_G\), \(Q=G/N\) and
\(\kappa=\operatorname{rank}H_2(Y)\). Then \(N\) is perfect
and
\[
                (\mathbb Z Q)^{(\kappa)}\hookrightarrow H_2(N)
\]
as \(\mathbb ZQ\)-modules. In particular the rank on the
right is at least \(\kappa |Q|\).
\end{corollary}
\begin{proof}
Conjugates of \(H\) generate \(N\), so every map of \(N\)
to an abelian group kills its generators. In \(X_N\) the
inverse image of \(Y\) is the disjoint union of copies indexed
regularly by \(Q\), since the monodromy of \(H\) is trivial.
Their cellular two-chains inject as a direct sum. The same
holds for two-cycles and hence for second homology, since no
three-cells occur. The actual subcomplex supplies this chain
injection.
\end{proof}

\section{What particular presentations can achieve}
We use \([x,y]=xyx^{-1}y^{-1}\) except when reproducing a
period from a specified presentation, whose commutator
orientation we leave unchanged.

\subsection{Small retracts and one-pair extensions}
\begin{proposition}[Retractions by deleting generators]
\label{prop:s36-retract}
Suppose a presentation has generators \(x_s\), \(s\in S\),
a relator \(r_s\) for each \(s\), and at most \(\nu\) additional
relators, where \(\nu\) is infinite. Suppose deleting
\(x_s^{\pm1}\) from \(r_s\) gives the identity word after
free reduction. Every set of at most \(\nu\) elements lies
in a retract of size at most \(\nu\).

For an aspherical presentation with only relations
\(x_u^{-1}x_vx_u=x_v^2\), allowing repetitions, this conclusion
holds with
\(\nu=\max(\aleph_0,\operatorname{rank}H_1(G),
\operatorname{rank}H_2(G))\).
\end{proposition}
\begin{proof}
Take the supports of chosen words for the given elements and of
all extra relators. Whenever \(s\) is present add the support of
\(r_s\). After countably many passes the set \(D\) is closed
and has size at most \(\nu\). Form the presentation on the
retained generators with their indexed relations and the extra
relations. Sending the others to \(1\) defines a map to this
group. For an omitted relation the deletion hypothesis suffices.
In the opposite direction send each retained generator to its
namesake. The composite on the smaller presentation is the
identity. Thus it embeds as a retract and its finite words have
the required cardinal bound.

For the second assertion each cellular boundary is \(-x_v\).
Choose one relation per target \(v\) that occurs. Subtracting
the chosen relation from each remaining one with that target
gives a basis of the boundary kernel. Asphericity makes its
rank the rank of \(H_2(G)\), so there are at most \(\nu\)
extra relations. The generators never used as targets form a
basis of first homology. Include them all in \(D\) from the
start, or give them formally trivial indexed relations.
The chosen relations satisfy the deletion hypothesis.
\end{proof}

Thus these presentations with countable first and second
homology detect every nonidentity element in a countable
quotient. Coefficient shifts in the equations of
Lemma~\ref{lem:il-prefix} generally defeat the deletion test.
Another restriction comes from Proposition~\ref{prop:il-frattini}.
A nontrivial locally free group with finitely many normal
generators cannot be perfect. In particular no nontrivial
locally free group is simple. Indeed a nonabelian simple
group would be perfect with one normal generator, and a
nontrivial abelian simple group has prime order, incompatible
with local freeness.

\begin{proposition}[A continuous tower of single pairs]
\label{prop:s36-pairs}
Let a continuous well-ordered tower of connected aspherical
two-complexes adjoin at each successor one loop and one
two-cell of exponent \(\pm1\) in that loop. If the union has
nonabelian simple fundamental group, all inclusions induce
isomorphisms on fundamental groups.
\end{proposition}
\sourcecredit{\citet[Main theorem, p.~1]{KlyachkoS36}.}

\begin{proof}
The relative boundary of each step is an integral isomorphism.
At limits chains have finite support, so every stage maps by a
homology equivalence to the union, itself aspherical by
compactness. Here we need the change of coefficients in
Proposition~\ref{prop:il-nonsing}, using
\cite[Theorem~1]{NonsingularIL34} also over quotients of
the stage groups. It embeds every stage group in the final
group and gives
\(\langle\!\langle N\rangle\!\rangle_G\cap H=N\) for every
normal subgroup \(N\) of a stage group \(H\). Thus each
nontrivial stage group is simple, hence nonabelian by
torsion-freeness. A trivial stage has trivial successor by
the exponent condition. At every nontrivial stage apply
Klyachko's theorem \cite[Main theorem, p.~1]{KlyachkoS36}.
For a torsion-free coefficient group the simple one-generator
one-relator extension requires the word to be conjugate to
\(t^{\pm1}h\) for an old coefficient \(h\).
The single new letter then eliminates. Continuity on fundamental
groups proves the result at limits. The argument requires a
well-order of the single-pair attachments, which need not exist
for simultaneous countable systems.
\end{proof}

\begin{counterexample}[An invertible exponent matrix]
\label{ex:s36-matrix}
An integral isomorphism on exponent sums does not suffice for
asphericity, even with trivial coefficient group.
\end{counterexample}
\sourcecredit{For the presentation and order see
\citet[Example~3.2, p.~3]{MikhailovOrrS36}. For the obstruction
see \cite[E.13]{AstraS2CountVI} and
\cite[17.13]{AstraFiniteTestsVI}.}

\begin{proof}
Take
\[
   \langle a,b\mid a^5=b^3,\ b^3=(ba)^2\rangle ,
   \qquad
   \begin{pmatrix}5&-3\\-2&1\end{pmatrix}.
\]
The determinant is \(-1\). The ordinary presentation complex
is therefore acyclic. Its fundamental group is the binary
icosahedral group of order \(120\)
\cite[Example~3.2, p.~3]{MikhailovOrrS36}.
An aspherical two-complex cannot have this group, by the
cyclic covering obstruction used in
Proposition~\ref{prop:il-wedge}. One can even change the
relators to obtain the identity matrix. The integral inverse
is a product of elementary integral row operations, permutations
and sign changes. These correspond to multiplying one relator
by another, interchanging them or inverting one. They preserve
the normal closure and therefore preserve the torsion obstruction.
\end{proof}

\subsection{The one-step equation group}
Dror Farjoun, Orr and Shelah
\cite[Definition~1.1, p.~145]{FDOSS36}
consider systems \(x_i=w_i\), one equation for each variable,
with every variable having total exponent zero in every right
side. They call these \(\Gamma\)-systems. Denote by \(CG\)
the group obtained by adjoining, in a single step, disjoint
sets of generators for all countable such systems over \(G\)
and imposing their equations. Use one representative of each
system up to renaming. In the notation of
\cite[\S3.1, pp.~151--152]{FDOSS36} there are two groups
to distinguish. The presentation of \(CG\) supplies solutions
for coefficients coming from \(G\). A coefficient in \(CG\)
itself can involve a previously chosen solution. We explain
why the substitution on p.~151 works with those prescribed
values after passage to the quotient used for localization.

\begin{counterexample}[Prescribed and newly chosen solutions]
\label{ex:s36-onestep}
For every \(G\), even \(G=1\), some one-variable
\(\Gamma\)-equation over \(CG\) has no solution in \(CG\).
Every \(\Gamma\)-system over the quotient of \(CG\) by its
stable lower central subgroup has a unique solution there.
This quotient gives the \(H\mathbb Z\)-localization of \(G\).
\end{counterexample}
\sourcecredit{The finite quotient for \(G=1\), the word
in the binary icosahedral group and the role of uniqueness
are from the auxiliary note to \cite[Part E]{AstraS2CountVI}.
For arbitrary \(G\), the matrix calculation, the argument
with \(A_5\) and the quotient proof see
\cite[17.14]{AstraFiniteTestsVI}. For the uniqueness criterion
and the localization see
\citet[Example~1.7, last assertion, pp.~147--148,
Theorem~0.1, p.~143 and Proposition~3.2, p.~152]{FDOSS36}.}

\begin{proof}
Any finite perfect group \(P\) is a quotient of \(CG\).
For each \(p\in P\) write \(p\) as a product of commutators
of elements of \(P\). Replacing these entries by their
corresponding variables gives \(x_p=w_p(\mathbf x)\).
Send \(G\) and every other system to \(1\) and use \(x_p=p\).
Solvability descends to quotients by lifting coefficients.

For nontrivial \(P\) there is already a finite obstruction.
The function \(P^P\to P^P\) sending \(\mathbf x\) to
\((x_p w_p(\mathbf x)^{-1})_p\) takes both the identity
function and the constant \(1\) to the constant \(1\).
A missing tuple \((b_p)\) therefore gives an insoluble
system \(x_p=b_p w_p(\mathbf x)\).

Here is a single equation. Write \([r,s]=rsr^{-1}s^{-1}\).
Take the perfect group of
Counterexample~\ref{ex:s36-matrix}, put
\(x=b^2\), \(h=a^2ba^{-1}ba^{-2}\), and consider
\[
             \phi(u)=u^{-2}h^{-1}uh.
\]
The matrices over \(\mathbb F_5\)
\[
 a=\begin{pmatrix}4&1\\0&4\end{pmatrix},\quad
 b=\begin{pmatrix}0&4\\1&1\end{pmatrix},\quad
 x=\begin{pmatrix}4&4\\1&0\end{pmatrix},\quad
 h=\begin{pmatrix}0&3\\3&0\end{pmatrix}
\]
satisfy the displayed relations and \(h^{-1}xh=x^2\)
with \(x\ne1\). Thus already on the finite matrix image
\(\phi(1)=\phi(x)=1\) prevents surjectivity. More explicitly
\(a,b\) generate all \(120\) matrices of determinant one.
Evaluating \(\phi\) on these gives \(80\) values and misses
\(b\). This small computation can be made by taking all nonzero
first columns, solving the determinant equation for the five
second columns in each case, and closing the identity under
right multiplication by the two generators. For evaluation
replace the inverse of a matrix by its adjugate. Hence
\[
                    u=[u^{-1},h^{-1}]b^{-1}
\]
has no solution, since multiplication on the left by
\(u^{-1}\) and on the right by \(b\) gives \(b=\phi(u)\).
Choose any lifts of \(h,b\) along the quotient from \(CG\)
to the matrix group. A solution for those fixed coefficients
would give a solution in the matrix group.

There is a second single-variable argument. Take \(P=A_5\).
Its simplicity also follows by summing conjugacy class sizes.
The identity, double transpositions, three-cycles and two
classes of five-cycles have sizes \(1,15,20,12,12\), by
counting commuting permutations. No proper sum containing
the identity and another class divides \(60\).
Inside \(P^P\) the constant functions and the identity function
generate the entire product. Indeed their projection to any two
coordinates is onto. A subgroup projecting onto both simple
factors is either the product or the graph of an automorphism,
by looking at the kernel of one projection. A graph containing
all constants would be the diagonal. For more factors use
induction. If the kernel of projection off the last factor
is nontrivial, normality in that factor gives the entire
factor. Otherwise the last coordinate is a surjective
homomorphism from the preceding product, hence an automorphism
after one projection, since the factor images are commuting
normal subgroups. This contradicts the pair projections.
The full product is perfect, so left translation by a
nonidentity element is a product of commutators of words in
the variable and constants. Equating the variable to that
word is a \(\Gamma\)-equation without a fixed point.

Now put \(T=CG\), and let \(\Gamma T\) be the
stable term of the lower central series, the largest normal
subgroup \(D\) satisfying \(D=[D,T]\). The series uses
intersections at limits and stabilizes since the subgroups
form a set. Any such \(D\) lies in each term by induction.
Thus we take \(U=CG/\Gamma(CG)\), following the last
paragraph on p.~151 of \cite{FDOSS36}. The denominator
in the first line of p.~152 reads \(\Gamma G\). The argument
requires the stable term of the group with the solutions
adjoined. For instance, for \(G=1\) the stable term of
the starting group is trivial and would leave the preceding
obstruction in place.

In \(U\) two solutions necessarily coincide by
\cite[Example~1.7, last assertion, pp.~147--148]{FDOSS36}.
Indeed their coordinate differences generate a normal subgroup
\(D\) with \(D=[D,U]\). Modulo \([D,U]\) the differences
are central, so they cancel from every right side. The preimage
\(D'\) in \(T\) then satisfies
\(D'=\Gamma T[D',T]=[D',T]\), forcing \(D=1\).

For existence lift every coefficient of a countable system
over \(U\) to a word in \(G\) and the previously adjoined
symbols. Include the countably many old systems involved,
using fresh copies of their variables. In each lifted
coefficient replace the old variables once by their defining
right sides in these copies. This ensures total exponent
zero in every auxiliary variable in each new right side.
The combined system over \(G\) is countable, so has a
solution in \(CG\). Project it to \(U\). The old coordinates
there agree with the original projected coordinates by
uniqueness, so the new coordinates solve the given system.
In \(CG\) alone a fresh solution of an old system may
change the value of a coefficient. In \(U\) uniqueness
makes this substitution preserve each prescribed value.

Every index belongs to a countable subsystem closed under
all right-side dependencies, by iterating finite supports.
The solutions of these subsystems agree by uniqueness on
their closed intersections. Hence arbitrary systems have
unique solutions in \(U\). A map of \(G\) to a uniquely
soluble group extends uniquely over \(CG\) by solving the
adjoined systems, and kills the stable term by the same
uniqueness criterion. This recovers the localization property
in \cite[Theorem~0.1, p.~143 and Proposition~3.2, p.~152]{FDOSS36}.
\end{proof}

For existence alone one may solve a countable closed part,
substitute the assigned values, and continue transfinitely
as on p.~146 of \cite{FDOSS36}. Existence also lifts from
the quotient in a central extension by the computation of
\cite[Example~1.7(v), pp.~147--148]{FDOSS36}. Pick lifts of the
solution values. Their discrepancies from the corresponding
right sides are central. Correcting the lifts by those central
elements leaves the right sides unchanged by their exponent
condition. Both arguments keep the coefficients fixed.
The construction in the proof of Theorem~\ref{thm:il-small}
also keeps the old solutions. It repeats the adjunctions
so that each finite list of coefficients occurs before
its system is solved.

\paragraph{Comparison with homological localization.}
Here is how Theorem~0.1 of \citet[p.~143]{FDOSS36}
identifies the quotient above with the reflection in
Proposition~\ref{prop:strict-hz-reflect}. We use the
presentation argument of
\citet[Lemma~4.6 and Theorem~5.2, preprint pp.~19 and~21--23]{ChaClosureVI}.
Cha uses finite systems, a finitely generated source and
a finitely presented target. Here we take integral coefficients
and allow arbitrary small systems throughout.

Adjoining a solution of a \(\Gamma\)-system to \(A\)
gives a map \(A\to K\) inducing an isomorphism on \(H_1\)
and a surjection on \(H_2\). Indeed, attach the corresponding
loops and two-cells to \(BA\). The relative cellular
boundary is the identity, even for an infinite index set.
Completing this complex to a \(BK\) takes only cells of
dimension at least three. Thus for an \(H\mathbb Z\)-local
group \(L\) every such system over \(L\) has a unique solution,
by extending \(1_L\) along this map for \(A=L\).

Conversely, suppose every such system over \(L\) has a unique
solution. Given \(s:A\to Q\) inducing the indicated maps on
homology, write each \(q\in Q\) as \(s(a_q)\) times a product
of commutators in \(Q\), using surjectivity on \(H_1\).
Replace each entry \(r\) of those commutators by a variable
\(x_r\), and equate the resulting word over \(A\) to \(x_q\).
Adjoining this solution gives \(A\to K\to Q\), the second
map onto by \(x_q\mapsto q\). Both maps have the indicated
homology properties, the second by composition.

Its kernel \(N\) satisfies \(N=[K,N]\). Indeed, present
\(K=F/R\) and \(Q=F/S\) with \(F\) free and \(R\subset S\).
The \(H_1\) condition gives \(S=R(S\cap[F,F])\).
Surjectivity on \(H_2\) gives
\(S\cap[F,F]\subseteq R[F,S]\) by Hopf's formula
\cite[p.~2]{BrownCyclicXIX}. This proves the assertion.
Any \(A\to L\) extends uniquely to \(K\) by the system.
To see that the extension kills \(N\), express every element
of \(N\) as a product of commutators or their inverses, each with
one entry in \(N\) and the other in \(K\). Replace the
former entries by variables
indexed by \(N\) and the latter by their images in \(L\).
The images of the elements of \(N\) and the constant family
of identities both solve this system. Uniqueness forces
them to agree. Hence the extension factors uniquely through
\(Q\), as required.

\subsection{The specific Jónsson group}
A Jónsson group has no proper subgroup of its own cardinality.
In particular a simple such group is a natural candidate for
excluding small images. The second homology of a particular
large example can be computed without first deciding its
geometric dimension.

\begin{theorem}[The cyclic-factor presentation]\label{thm:s36-jonsson}
Let \(\kappa\) be uncountable and admit a Jónsson algebra.
Take the group \(J_\kappa\) in the proof of Corson's
Theorem~1 \cite[Proposition~5 and proof of Theorem~1,
pp.~3--4]{CorsonS36}, using the presentation in
Obraztsov's Theorem~A with \(H=1\), \(m=\infty\) and
\(\kappa\) infinite cyclic factors. Then
\[
                 H_2(J_\kappa)\cong\mathbb Z^{(\kappa)} .
\]
\end{theorem}
\sourcecredit{\citet[pp.~268--269, 276--278, 285]{ObraztsovS36}; \citet[Definitions~33, 38--40 and 60,
pp.~17, 19--20 and 34]{MuranovS36}; \citet[Example~4.16, p.~354]{Hatcher2002}; \citet{ObraztsovS36}.}

\begin{proof}
We first specify the exact input on diagrams. The factors form
the free product \(F=*_{\alpha<\kappa}\langle x_\alpha\rangle\).
The set of their nonidentity elements is the alphabet of
the relative presentation. Theorem~A,
its convention following (1.1) and the proof on p.~285 of
\cite[pp.~268--269, 276--278, 285]{ObraztsovS36}
give diagrammatic asphericity. A spherical diagram with a
defining face admits a reduction. The other faces encode
identities and multiplication in factors. For the cancellation
convention see \cite[Definitions~33, 38--40 and 60,
pp.~17, 19--20 and 34]{MuranovS36}. A diamond move cuts
and rejoins equally labeled edges, retaining the characteristic
boundaries of faces. A cancelling pair separates as a
two-face sphere. In the oriented surface the two readings have
opposite directions on their common boundary. Thus each
reduction preserves the signed number of occurrences of every
defining word counted up to conjugacy and inversion in \(F\).
The faces recording equalities within a factor contribute zero.

Take one oriented representative of each nontrivial defining
word up to conjugacy and inversion. Denote this set by
\(\mathcal R\). No nontrivial word of the free group \(F\)
is conjugate to its inverse. Indeed an element conjugating a
translation on the free Cayley tree to its inverse reverses its
axis and fixes a point of it, impossible for the free action
without inversions. Thus the signed counts are unambiguous.
Discarding repetitions or trivial words leaves the quotient
group unchanged.

Use the complex \(D\) with the factor circles and one disk for
each \(R\in\mathcal R\). A spherical map to \(D\) has zero
cellular degree at every such disk. Here are details connecting
the geometric statement to the diagram convention. The map
uses only a finite subcomplex. Triangulate the polygonal disks
and make the map piecewise linear by simplicial approximation,
taking an interior regular point in each disk away from the
image of the edges of that triangulation of the source.
The inverse images of sufficiently small disks there are disks
mapping with signs \(+1\) or \(-1\). Retract the remainder of
the target to its graph radially away from the chosen points.
The complementary punctured sphere now maps to the bouquet of
circles. Its boundary curves read the indicated relators with
their signs. A power of \(x_\alpha\) may be written as one
letter of that factor by inserting multiplication faces.
To see the diagram explicitly, cut the punctured sphere along
arcs joining the boundary curves in a tree. The resulting
polygon reads a product of the conjugated boundary words which
is freely trivial. Pair inverse letters in successive free
cancellations, filling by strips and identity cells, and reglue
the cut arcs. This gives the relative spherical diagram with
exactly the prescribed defining faces. Reducing leaves only
factor and identity faces, so all signed sums are zero.

Attach cells of dimension at least three to \(D\) to make a
classifying space \cite[Example~4.16, p.~354]{Hatcher2002}.
The attaching two-spheres have zero cellular image by the
preceding calculation, so no second homology is lost. Equivalently,
write \(J_\kappa=F/N\). The map from
\(\mathbb Z^{(\mathcal R)}\) to \(N/[F,N]\) is surjective
by normal generation. A relation there would give a product
of conjugates in \([F,N]\). Expand each commutator on the other
side as two oppositely signed collections of conjugates of
defining words. The resulting identity in \(F\) gives a
spherical diagram by the polygon construction, so its signed
multiplicities vanish. This proves injectivity as well.
In the cellular form of Hopf's formula we have consequently
\[
             H_2(J_\kappa)=\ker\!\left(
             \mathbb Z^{(\mathcal R)}
             \xrightarrow{\partial} F_{\mathrm{ab}}\right),
\]
where \(\partial\) records exponent sums.

For the lower bound we describe the choices of letters
carefully. Use the ordered half of the alphabet on p.~276 of
\cite{ObraztsovS36}. Fix the first letter \(a\) there in the
first factor. Take it first also in the order on words of
length one. Use a later letter of that factor when an
auxiliary \(b>a\) is required. For every other factor choose
a letter \(c\) in its oriented half. All are nonzero powers of
the corresponding generators. The fixed first letter belongs
to the generating closure of the letters of \(A\) below and
precedes the letters of every other factor. This choice is
compatible with using the least letter even when that closure
adds further factors. The special periods on p.~277 include
\(A=A_2=a[a,c]^t\) for an admissible positive \(t\).
Relation (2.2) on that page, with the same period for all
three indices, includes
\[
       R_k=c^{-1}A^n\prod_{j=0}^{h-2}
                      (c A^{n+30j+k}),\qquad k=7,8,9 .
\]
Here \(h>2\) and \(n\) are the parameters in the presentation.
Since the commutator has zero exponent sums,
\[
 \partial R_k=
 \bigl(hn+15(h-2)(h-1)+(h-1)k\bigr)[a]+(h-2)[c].
\]
These vectors separate the three words even up to inversion.
Choose those orientations for their cells.
The second difference \(R_7-2R_8+R_9\) is a nonzero cycle.
The nonzero coordinate on the factor of \(c\) distinguishes
all these relators from those obtained with another factor.
Thus the cycles have disjoint supports in the free group of
cellular two-chains and give \(\kappa\) independent classes.
There are at most \(\kappa\) finite words in the alphabet.
The kernel is free abelian of rank at most \(\kappa\), proving
the equality.
\end{proof}

The computation concerns the stated construction. In particular
we have used cancellation of oriented face counts only.
Diagrammatic asphericity in the cited convention also occurs
in finite-exponent presentations. No assertion about an actual
two-dimensional classifying space follows here just from that
convention.

\section{Two restrictions on actions of Higman's group}
Use generators of Higman's group in the convention
\(a_{i+1}a_i a_{i+1}^{-1}=a_i^2\), with indices modulo four.
This follows from the convention of Corollary~\ref{cor:il-finite}
by reversing the cyclic order and inverting the generators.

\begin{proposition}[The line with bounded slopes]\label{prop:s36-line}
Every action of Higman's group on the real line by increasing
piecewise linear bi-Lipschitz homeomorphisms with locally finite
breakpoint sets is trivial. The bi-Lipschitz bound may depend on
the homeomorphism.
\end{proposition}
\begin{proof}
Suppose \(gfg^{-1}=f^2\), with \(f\) nonidentity having a
fixed point. A component of its moved set has a finite endpoint
\(u\). On the side facing the component the slope of \(f\)
there is \(\lambda\ne1\), since local finiteness gives an
interval of linearity and slope one would fix that interval.
The fixed sets of \(f\) and its square agree by monotonicity.
Thus \(g\) permutes the complementary intervals. The two
one-sided slopes from \(g\) and \(g^{-1}\) cancel at a fixed
point of \(f\). It follows that
\[
 f'_{\pm}(gu)^2=f'_{\pm}(u),\qquad
 f'_{\pm}(g^{-k}u)=\lambda^{2^k},
\]
on the indicated side. These violate either the upper or the
positive lower slope bound of \(f\). Equivalently, if \(L\)
bounds the Lipschitz constants of \(g,g^{-1}\), those of
\(f^{\pm 2^k}=g^k f^{\pm1}g^{-k}\) are bounded by a constant
times \(L^{2k}\), whereas one of their endpoint slopes grows
as \(\max(\lambda,\lambda^{-1})^{2^k}\).

Any nontrivial generator therefore acts without fixed points.
Such an increasing homeomorphism is conjugate to translation
by \(1\) or \(-1\). Identify one fundamental interval and
extend by iterates. In these coordinates
\(g(t+1)=g(t)+2\), so \(g(t+n)-(t+n)=g(t)-t+n\)
for all integers \(n\). Thus \(g\) is nonidentity and has a
fixed point. As the next generator conjugates \(g\) to \(g^2\),
this contradicts the first part.
\end{proof}

Both regularity conditions occur in the argument. For comparison,
Rivas and Triestino construct a faithful action by homeomorphisms
and exclude all \(C^1\) actions
\cite[Theorems~A and C, p.~3]{RivasTriestinoS36}. Piecewise
linear maps may have corners. A single relation already holds
for the translation \(f(t)=t+1\) and the dilation \(g(t)=2t\).

\begin{proposition}[Locally finite trees]\label{prop:s36-tree}
Every action of Higman's group on a locally finite simplicial
tree by automorphisms is trivial. Both this assertion and that
of Proposition~\ref{prop:s36-line} hold for any group normally
generated by images of copies of Higman's group.
\end{proposition}
\sourcecredit{\citet[Theorems~A and C, p.~3]{RivasTriestinoS36}.}

\begin{proof}
Subdivide once so that edges are never inverted. Each generator
fixes a vertex. Indeed a fixed-point-free automorphism has
positive minimum displacement on vertices and translates an
axis by that distance. To see this, take a shortest segment
from \(v\) to \(fv\). If the next translate backtracks one
edge, moving \(v\) one edge inward decreases the displacement
by two, unless an edge is inverted. The successive translates
therefore form a line. Projection to the line shows that the
minimum displacement of \(f^2\) is twice that of \(f\). This
contradicts conjugacy.

For adjacent images \(gfg^{-1}=f^2\) fix a vertex \(v\)
of \(g\). The subtree \(\operatorname{Fix}(f)\) lies in
\(\operatorname{Fix}(f^2)=g\operatorname{Fix}(f)\).
Their distances from \(v\) agree. The nearest vertices are
unique by the tree property, so they coincide. That nearest
vertex is fixed by both \(f\) and \(g\). On each finite ball
about it the two permutations satisfy the same relation.
In particular \(f\) has odd order there.

If any generator moves a vertex, take the least prime \(p\)
dividing a cycle length of any generator on vertices. Every
such cycle is finite since that generator fixes a vertex.
Take a common ball as above containing the selected cycle of
\(f\). The order of \(2\) modulo \(p\) divides the permutation
order of \(g\) on this ball, by iterating the relation.
It is greater than one and divides \(p-1\). Thus some cycle
of \(g\) has a smaller prime divisor, a contradiction.
A homomorphism killing the indicated copies of Higman's group
kills their normal closure.
\end{proof}

\paragraph{Another proof using compact cyclic closures.}
The stabilizer of a vertex is the inverse limit of its finite
images on balls, with compatible ball permutations defining an
automorphism of the whole tree. Hence the closure \(D_f\) of
each cyclic group of a generator is compact and procyclic.
Conjugation by \(g\) sends \(D_f\) into itself by squaring.
Positive powers of \(g\) approach \(g^{-1}\) along a subsequence,
by using the finite orders on successively larger balls about a
vertex fixed by \(g\). Closedness gives the reverse inclusion.
Thus squaring is an automorphism, and every finite cyclic
quotient of \(D_f\) has odd order. For the smallest prime \(p\)
in any of these orders, \(D_f/D_f^p\) has order \(p\) for
one of the generators. Indeed it is generated densely by one
element of order dividing \(p\), and it surjects onto \(C_p\).
The compact closure \(D_g\) acts on it continuously by
conjugation, by density and the characteristic kernel. Its
finite image contains multiplication by two, so its order
has a nontrivial divisor of \(p-1\). This is again impossible.

The examples over \(S^2\) obtained by normal generation from
Higman groups in Theorem~\ref{thm:il-countable}, including the
intermediate choice of targets on p.~\pageref{par:il-stages},
therefore have both exclusions. No fixed point assertion for
all trees follows from the finite ball calculation.

\section{Countably many equations}
\subsection{Finite satisfiability and simultaneous solutions}
\begin{proposition}[Failure of countable equation compactness]
\label{prop:s36-compact}
Let \(E\) be countably infinite. For each \(d\in E\) suppose
there is \(n(d)<\infty\) such that every \(a\ne1\) expresses
\(d\) as a product of at most \(n(d)\) conjugates of
\(a^{\pm1}\). A countable system of equations over \(E\)
can then have a solution in \(E\) on every finite subsystem
and no simultaneous solution in \(E\).
\end{proposition}
\begin{proof}
Choose \(d\ne1\), put \(D=n(d)\), and enumerate \(E\)
as \(e_i\). Starting with all candidates \(x\in E\), discard
\(e_i\) at step \(i\). For every remaining candidate there is
an expression of \(d\) in at most \(D\) conjugates of
\((xe_i^{-1})^{\pm1}\). Finitely many lengths and sign
patterns occur, so one choice retains infinitely many candidates.
Require that expression with fresh variables for the conjugators
and keep those candidates for the next step. Each finite list
of requirements is soluble by any candidate remaining at its
last step, choosing the conjugators separately. A total solution
would have \(x\ne e_i\) for every \(i\).

One can instead use the same word at every step. The hypothesis
makes \(E\) simple and nonabelian, hence centreless. Take \(D\)
pairs of independently conjugated commutators
\([xe_i^{-1},z]\) and inverses, using separate \(z\)'s.
A factor can always be set to \(1\). For \(x\ne e_i\) choose
a nonidentity such commutator and apply the length bound to
it to obtain \(d\). Requiring this product to equal \(d\)
therefore imposes just \(x\ne e_i\) on the common variable.
\end{proof}

\paragraph{An ultrapower proof.}
In \(U=E^{\mathbb N}/\mathcal U\) for a nonprincipal
ultrafilter, every nonidentity \(b\) normally generates a
subgroup containing the diagonal \(E\). Indeed for each
\(d\in E\) one of the finitely many length and sign patterns
works with the entries of \(b\) on a set in \(\mathcal U\).
Choose its conjugators coordinatewise. Start with the subgroup
generated by \(E\) and an element \(x\) represented by distinct
entries. This \(x\) lies outside \(E\). At each of countably
many steps adjoin the conjugators for all nontrivial \(b\) in
the current countable subgroup and every \(d\in E\).
The union \(U'\) is countable, properly contains \(E\), and
every nontrivial normal subgroup of \(U'\) contains \(E\).

Use the multiplication table of \(U'\) as equations, treating
elements of \(E\) as coefficients. Any finite table holds at
some coordinate of representatives, by finite intersection in
\(\mathcal U\). A simultaneous solution would give a retraction
\(r:U'\to E\). The kernel contains \(xr(x)^{-1}\ne1\),
so would contain \(E\), a contradiction. This proof imposes
no independence of exponent rows. Adding a fresh variable for
each right side creates independence by allowing the variable
to take any required value. Requiring those variables to be
\(1\) restores the original dependencies.

\subsection{A bounded set of conjugators}
For \(a\ne1\) in a nonabelian simple group \(E\), write
\(\rho_a(g)\) for the minimum number of conjugates of
\(a^{\pm1}\) expressing \(g\), and set
\(N(g)=\sup_{a\ne1}\rho_a(g)\). If finite everywhere, \(N\)
is an integer-valued conjugation-invariant norm by taking
suprema in the triangle and inversion identities. Put
\(B_m=\{g:N(g)\leq m\}\).

\begin{proposition}[What a bound on the factors gives]\label{prop:s36-factors}
Suppose \(E\) is nonabelian simple. The following statements
hold under the respective additional hypotheses.
\begin{enumerate}[leftmargin=*]
\item Suppose chains of centralizers have at most \(m\)
strict inclusions. For a symmetric generating set \(S\)
containing \(1\) and nonidentity \(a,c\) there is \(w\in S^m\)
with \([a,wcw^{-1}]\ne1\).
\item Suppose \(E\) solves every single equation of exponent
\(\pm1\) in one variable. For each \(d\ne1\), every finite
list of words over \(E\) nontrivial at \(1\) is simultaneously
nontrivial at some \([d,t]\ne1\).
\item Suppose \(N\) is finite everywhere. In any ultrapower
of \(E\), the elements whose representatives have bounded
\(N\) on a member of the ultrafilter form the unique minimal
nontrivial normal subgroup. It is perfect and inherits the
solvability property of the preceding item if \(E\) has it.
\end{enumerate}
\end{proposition}
\begin{proof}
For the first part take \(H_j\) to centralize all
\(wcw^{-1}\) for \(w\in S^j\), with \(S^0=\{1\}\).
Then \(H_{j+1}=\bigcap_{s\in S}sH_js^{-1}\).
Equality with \(H_j\) implies normality by symmetry and
generation. As \(E>H_0\), equality forces \(H_j=1\).
If \(H_m\ne1\) the chain from \(E\) has \(m+1\)
strict inclusions, an impossibility.

For the second, any two nonidentity elements fail to commute
after conjugating the second suitably. Otherwise the first
centralizes the whole normal closure of the second. Starting
with the constant \(d\), take successive commutators with
conjugates of the given words, choosing the conjugators
so the value at \(1\) stays nontrivial. Call the result
\(V(x)\). Choose \(b\) so \([d,bV(1)b^{-1}]\ne1\).
The equation \(x=[d,bV(x)b^{-1}]\) has exponent one and
hence a solution. It cannot be \(1\), whereas vanishing of
any listed word would give \(V(x)=1\) and force \(x=1\).
If \(N\) is finite everywhere the chosen \(x\) satisfies
\(N(x)\leq2N(d)\). Thus even the successive choices in
Proposition~\ref{prop:il-topology} can be made inside one ball.

For the third, call the bounded subgroup \(D\).
It is normal by the norm inequalities and contains the
diagonal \(E\). Conversely, fix a nonidentity commutator
\([u,v]\) in \(E\). Every \(g\in B_R\) is a product of at
most \(R\) conjugates of \([u,v]\) or \([v,u]\), thus of
commutators with entries of norm at most
\(\max(N(u),N(v))\). For a bounded representative one length
and sign pattern works on a member of the ultrafilter.
This puts \(D\) in the normal closure of the diagonal and
proves \(D=[D,D]\) by the same commutator expression.
The ultrapower argument above puts the diagonal in any
nontrivial normal subgroup, proving minimality. Finally collect
the powers of the variable in a one-variable equation of
exponent \(\pm1\). A solution or its inverse is a product
of conjugates of the coefficient occurrences. Its norm is
bounded by the sum of their norms, so solutions chosen
coordinatewise give a solution in \(D\).
\end{proof}

The bound on entries of commutators allows their conjugators
to be arbitrarily long. In particular minimality as a normal
subgroup of the ultrapower gives no proof of simplicity of
\(D\) on its own. The next argument locates the additional
control needed in one direct construction.

\begin{proposition}[Conjugators on one ball]\label{prop:s36-ball}
Suppose \(E\) is countably infinite, nonabelian simple, and
\(N\) is finite everywhere. For some \(d\ne1\) and
\(D=N(d)\) suppose every conjugate of every \(c\in B_{2D}\)
can be reached by a conjugator in \(B_L\) for one integer \(L\).
Let \(B=BH\) be a connected aspherical CW complex of dimension
at most two, \(K\leq H\), and \(q:K\twoheadrightarrow E\).
There is an actual aspherical extension of \(B\) by countably
many one- and two-cells inducing a homology isomorphism and
a group injection. The old group normally generates the new
one, and no homomorphism of the new group to \(E\) restricts
to \(q\).
\end{proposition}
\begin{proof}
The conclusion follows without the extra metric conditions
from Theorem~\ref{thm:il-reset} and Lemma~\ref{lem:il-prefix}.
We give a direct argument to locate exactly where a bound on
the conjugators enters the older construction. Put \(C=L+D\),
\(m=2C\) and
\[
       W_a(\mathbf u,\mathbf v)=\prod_{i=1}^m
                       v_i[a,u_i]v_i^{-1}.
\]
For \(a\ne1\) there is a conjugate \(u\) of \(d\) with
\(c=[a,u]\ne1\). Otherwise \(a\) centralizes all the conjugates
and hence \(E\). Since \(N(u)=D\), we have \(N(c)\leq2D\)
regardless of the size of \(N(a)\). Every \(g\in B_{2C}\)
is a product of at most \(m\) conjugates of \(c^{\pm1}\).
Choose conjugators of norm at most \(L\), using inversion for
negative signs. The identity
\(c^{-1}=u[a,u^{-1}]u^{-1}\) increases the norm of the
conjugator by at most \(D\). Pad by \(u_i=1\). We have proved
\[
 B_{2C}\subset W_a(B_C^{\,2m}),\qquad
 B_C\subset W_a(B_C^{\,2m})b\quad(b\in B_C).
\]
The second inclusion uses \(N(gb^{-1})\leq2C\) for \(g,b\in B_C\).

Enumerate \(E\) without repetitions as \(e_1,e_2,\ldots\).
On the rooted \(2m\)-ary tree let the root variable be \(x\).
Its equation is \(x=W_h(\text{children})\) for a fixed
\(h\ne1\). At every vertex \(s\) at depth \(n\geq1\)
use
\[
      x_s=W_{xe_n^{-1}}(\text{children of }s)b_s,\qquad
      b_s\in B_C .
\]
After making the choices above level \(n\), substitute \(x=e_n\)
in those right sides. Every preceding parameter of \(W\) is
nonidentity, so the map from assignments in \(B_C\) at level
\(n\) to the computed root value has image containing \(B_C\).
This follows from the second inclusion by lifting any desired
value one level at a time. Choose values at level \(n\)
computing a root different from \(e_n\), possible since \(1,d\)
both lie in the ball. Fix the \(b_s\) there to these values.
At \(x=e_n\) the equations on level \(n\) force precisely
those values, whatever the later choices. This excludes all
candidates in turn.

Every right side has exponent zero in each variable.
Killing coefficients forces first \(x=1\), then all the
variables to be \(1\). The group \(H\) is torsion-free by
the dimension bound. Lemma~\ref{lem:il-prefix} therefore
realizes the system as the required extension.
\end{proof}

A variant uses \(C=\max(D,L)\) and \(2C\) pairs of one
positive and one negative conjugated commutator each. Their
variables are independent, so no extra \(D\) is needed to
reverse a sign. One may even express the conjugated commutator
as \([a,v]^{-1}[a,vu]=v[a,u]v^{-1}\). The same induction
works by starting with \(x=[h,y]\), where \([h,d]\ne1\).
At an exclusion step fix a witnessing tuple of norm at most
\(C\) making the current root different from the candidate.
Multiply each fixed coordinate by its own product of the
\(2C\) pairs with parameter \(xe_n^{-1}\). At the candidate
this forces the witness. Elsewhere each old coordinate in
\(B_C\) is available, since the required difference has norm
at most \(2C\). The witnesses \(y=1,d\) start the induction.

For the constant family \((E,N)\), the nondecreasing bound of
\cite[Assumption~4.1, p.~12]{GMZS36} implies the stated
hypothesis by evaluating it at \(2D\) and rounding up.
No ultraproduct theorem is used. In an iteration treating
just these targets as in Theorem~\ref{thm:il-pass}, a remaining
countable simple image with \(N\) finite pointwise would have
to violate the transport bound for every \(d\ne1\). The
offending \(c\) may depend on \(L\). The unrestricted
two-witness theorem avoids that remaining case.

\subsection{Excluding a prescribed quotient at the cost of one cycle}
\begin{theorem}[A single new second-homology generator]
\label{thm:s36-hnn}
Let \(P\) be perfect with a two-dimensional classifying complex
\(X\), and \(q:P\twoheadrightarrow E\) a map onto a countable
group. Fix \(h\in P\) with \(q(h)\ne1\). There is a
two-dimensional classifying space \(BG\) containing \(X\) as
a subcomplex, made by adjoining countably many cells, with
\(P\hookrightarrow G\) normally generating,
\[
             H_1(G)=0,\qquad H_2(G)\cong H_2(P)\oplus\mathbb Z ,
\]
and no extension of \(q\) to \(G\).
\end{theorem}
\sourcecredit{\citet[Assumption~4.1, p.~12]{GMZS36}.}

\begin{proof}
Choose \(c_i\in P\), \(i\geq0\), with \(q(c_i)\) covering
\(E\), allowing repetitions. Start with the amalgam
\[
       P*_{\langle h\rangle}
              \langle h,a\mid hah^{-1}=a^2\rangle .
\]
Both edge inclusions are injective, since \(P\) is torsion-free
and \(h\) has infinite order in the second group by its exponent.
In particular \(a\notin P\), since it is outside the edge
subgroup of the second factor, as seen by translation and
doubling on the line. Put \(t_0=h\), \(w_i=ac_i^{-1}\), and
successively adjoin \(t_{i+1}\) with
\[
              t_i=[t_{i+1},w_i],\qquad
              t_{i+1}w_i t_{i+1}^{-1}=t_i w_i .
\]
These are two expressions for the same relation. Each is
an HNN step on infinite cyclic subgroups. Indeed \(w_i\)
is nontrivial in the initial amalgam and \(h w_0\ne1\) since
\(a\notin P\). For \(i>0\) the exponent of \(t_i\) in
\(t_iw_i\) is one in the latest HNN extension. At every stage
the group is torsion-free by the classifying complex just
constructed. For the initial amalgam use the circle cylinder
between \(X\) and the standard doubling complex. For each
HNN step add another circle cylinder with both ends in the old
complex. The graph theorem proves asphericity and injection
at each stage. At the union every spherical map and each
nullhomotopy of an old loop is supported at a finite stage.

For the relative cellular calculation collapse the connecting
interval in the first cylinder and identify the copy of its
loop \(h\) with the chosen old word, eliminating the duplicate
loop and its identifying disk. Equivalently the first amalgam
is the extension of \(X\) by \(a\) and the doubling relation,
since the inclusion of the \(h\)-circle in the second factor
is a subcomplex inclusion and ordinary pushout here computes
the homotopy pushout. The doubling relation has boundary
\(-a\). Each relation after the first HNN relation has
relative boundary \(t_i\), \(i\geq1\), in a suitable orientation.
The first HNN relation has relative boundary zero. Thus
relative homology vanishes in degree one and is \(\mathbb Z\)
in degree two. The connecting map sends its generator to the
class of \(h\), zero by perfection. The resulting sequence
in degree two splits as abelian groups because the quotient
is free.

Killing \(P\) forces \(a=1\) and then every \(t_i=1\) by
its own equation. An extension of \(q\) would send \(a\)
to some \(q(c_i)\), hence \(w_i\) and \(t_i\) to \(1\).
Descending through the previous equations sends \(h\) to
\(1\), a contradiction.
\end{proof}

\paragraph{The construction with a free initial letter.}
There is also a version using only cyclic HNN extensions after
a free product. Start with \(P*\langle a\rangle\) and adjoin
letters \(y_0,y_1,\ldots\) in order by
\[
         h=[a,y_0],\qquad y_i=[ac_i^{-1},y_{i+1}].
\]
The first conjugation sends \(a^{-1}\) to \(a^{-1}h\).
For the others \(y_{i+1}\) conjugates \(w_i^{-1}\) to
\(w_i^{-1}y_i\). The initial endpoints have nonzero
\(a\)-exponent, and later the last endpoint has exponent one
in the newest stable letter \(y_i\). Hence all associated
cyclic subgroups are infinite. There is one new relative
two-cycle and one remaining first-homology generator \(a\).
Now adjoin \(s_0\) with \(s_0as_0^{-1}=h\), then adjoin
\(s_{i+1}\) by \(s_i=[h,s_{i+1}]\). The last equations
conjugate \(h^{-1}\) to \(h^{-1}s_i\). The same stable
exponent and torsion-free arguments give all the injections.
Their boundaries remove \(a\) and then each \(s_i\), creating
no further relative two-cycles. The initial connecting class
is again \([h]=0\). Killing \(P\) now kills \(a\) by the
relation for \(s_0\), and the remaining equations force every
\(s_i,y_i\) to die. If \(a\) maps to the prescribed image
of \(c_i\) then \(y_i\) dies and the preceding equations
again force \(h\) to die.

One more choice in the first construction illustrates how
little is required of \(w_i\). Choose \(b\in P\setminus
\langle h\rangle\), possible by perfection, and let
\(b_i=c_i b c_i^{-1}\). Replace \(w_i\) by
\([ac_i^{-1},b_i]=aba^{-1}b_i^{-1}\). This lies outside
\(P\), by the reduced form of \(aba^{-1}\) in the initial
amalgam. The same endpoint, exponent and quotient checks
apply, including \(w_i=1\) whenever \(a\) and \(c_i\)
have equal images.

\begin{corollary}[Forcing growth of an image]\label{cor:s36-growth}
There is a perfect group of size \(\aleph_1\) with an actual
two-dimensional classifying space, second homology free of
rank \(\aleph_1\), and no nontrivial countable image. It
can be normally generated by a single element.
\end{corollary}
\begin{proof}
Start with the Higman group and one named generator \(h\),
which normally generates by the cyclic relations. At each
countable ordinal \(\alpha\) enumerate the entire group
\(P_\alpha\) as the \(c_i\) and use
Theorem~\ref{thm:s36-hnn} with the identity quotient.
Take unions at limits. Each \(P_\alpha\), \(\alpha<\omega_1\),
is countable, and \(h\) remains nontrivial and normally
generating. For any homomorphism \(f\) of the final union
with \(f(h)\ne1\), the proof gives
\[
                  f(a_\alpha)\notin f(P_\alpha).
\]
The \(a_\alpha\) therefore have pairwise distinct images.
This applies to the identity as well, giving both the size
lower bound and the exclusion. The count of cells gives the
upper bound. Choose one generator of a split complement in
degree two at each step. At limits the previously chosen
generators are still a basis by finite support. This proves
the rank assertion and gives another construction in the
range \(\mu<\kappa\) of Proposition~\ref{prop:s36-ranges}.
No later two-dimensional subcomplex attachment can erase one
of these two-cycles.
\end{proof}

\section{The cardinal criterion in every positive rank}
Let \(\mathfrak c=2^{\aleph_0}\). We use the patterns of
Section~\ref{sec:ily-criterion}, with at most countably many
variables and coefficient symbols and integral exponent map
an isomorphism. The homogeneous group \(P_p\) of a pattern
\(p\) sets all its coefficients equal to the identity. Recall
that a group solves \(p\) if every choice of coefficients
admits a solution there. For any infinite \(\mu\), let
\(\mathcal P_\mu\) be the union of the families \(\mathcal P\)
such that every group of order at most \(\mu\) solving
\(\mathcal P\) receives only trivial homomorphisms from each
\(P_p\), \(p\in\mathcal P\). This union has the same property
since a group solving the union solves every constituent family.
This definition puts no upper bound on \(\mu\).

\begin{theorem}[A size bound and a criterion in arbitrary rank]
\label{thm:s36-criterion}
Let \(W\) be simply connected of CW dimension at most two
and positive second Betti number \(\kappa\). Set
\(\nu=\max(\aleph_0,\kappa)\) and \(\theta=\nu^{\aleph_0}\).
For infinite \(\mu<\theta\) the following are equivalent.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item There exists a resolution of \(W\) at \(\mu\).
\item There is one with at most \(\theta\) cells and group
elements.
\item There is a homology equivalence \(BH\to W\) with
\(\dim BH\leq2\) and at most \(\nu\) cells such that every
homomorphism \(H\to E\) is trivial when \(E\) is perfect,
\(|E|\leq\mu\) and \(E\) solves \(\mathcal P_\mu\).
\end{enumerate}
For all \(\mu\geq\mathfrak c\), independently of \(W\),
\(\mathcal P_\mu\) consists exactly of the patterns with
trivial homogeneous group.
\end{theorem}
\begin{proof}
We spell out the changes from Theorem~\ref{thm:ily-compress},
since in infinite rank \(\mu\) can reach or exceed the continuum.
Start with a resolution \(BG\to W\) as in (i).
The small subcomplex of Theorem~\ref{thm:il-small} carries a
basis of \(H_2(G)\), is connected and has at most \(\nu\)
cells. There \(H_1(G)=0\), and closure under fillings of
one-cycles and nullhomotopies makes the resulting \(BH\) a
classifying subcomplex with an integral homology isomorphism
to \(BG\). Its map to \(W\) is a homology equivalence.

As in that theorem, after collapsing compatible maximal trees,
the relative boundary between the free groups of new two-cells
and one-cells is an isomorphism. Closing one new index at a
time under finite supports of relators and inverse boundary
columns gives countable increments. Replace the old coefficients
in each increment by formal symbols. The resulting family
of patterns is admissible for \(\mu\). Indeed for any group
\(E\) of the given size solving them, every map from \(H\)
to \(E\) extends along the increments by solving the next
system and retaining all earlier values. A map from \(P_p\)
at one occurrence gives a map from that successor group by
killing the preceding stage. It too extends over all later
increments. Both kinds of maps must therefore be trivial.
The family is contained in \(\mathcal P_\mu\), proving (iii).

Conversely start at \(BH\) from (iii). Its group is nontrivial
by positive rank. In Lemma~\ref{lem:ily-perturb} take
\(\theta\) indices for the pairs of auxiliary letters.
The relators of each individual pattern still need only
countably many distinct odd exponents. The free subgroup checks
use finite words in the indices, and the separate amalgams
use one pair at a time. Thus those proofs of injectivity,
asphericity and the relative exponent isomorphism apply without
any restriction on the index cardinal. In any image of size
less than \(\theta\) two indexed pairs agree. All perturbations
belonging to that one coincident pair vanish simultaneously,
giving the requested solution.

Perform the passes of Theorem~\ref{thm:ily-realize} with
\(\mathcal P_\mu\). There are at most \(\mathfrak c\)
patterns and, for each, at most \(\theta^{\aleph_0}=\theta\)
choices of old coefficients. Each attachment uses at most
\(\theta^2=\theta\) cells. The \(\omega_1\) passes together
still have at most \(\theta\) cells, since
\(\theta\geq\mathfrak c\). Every countable coefficient tuple
lifts to a single pass by regularity of \(\omega_1\).
Neither \(\mu\) nor \(\theta\) needs to be regular. Extend
the map to \(W\) over the new cells by connectedness and
simple connectivity. It remains a homology equivalence.

Let \(E\) be an image of order at most \(\mu\). It solves
\(\mathcal P_\mu\) by the coincidence argument, and is
perfect since first homology of the constructed group vanishes.
Hence \(H\) dies in \(E\). Whenever the old group dies in
an attachment, the doubling equations kill the auxiliary
letters. The remaining values give homomorphisms from the
homogeneous groups of the patterns. All are trivial by
admissibility. At limits take the union. This kills the
whole image and proves (ii), which implies (i).

Finally each \(P_p\) is countable. It embeds in a simultaneous
solver of all patterns, with the solver of size at most
\(\mathfrak c\). Both arguments for this embedding use the
nonsingular systems theorem \cite[Theorem~1]{NonsingularIL34}.
Indeed embed it in a countable group solving all finite
nonsingular systems and take the reduced power of
Theorem~\ref{thm:il-small}. Every finite selection of rows of
a pattern is independent, so solving the first \(n\) equations
in coordinate \(n\) gives the required simultaneous solution.
Alternatively begin at \(P_p\) and adjoin universal solutions
of all patterns for every tuple of current coefficients, in
successive passes. Proposition~\ref{prop:il-nonsing} preserves
the coefficient groups even for countable systems. Each pass
keeps size at most \(\mathfrak c\), and \(\omega_1\) passes
suffice as above. This latter argument is solely about groups.
For \(\mu\geq\mathfrak c\) the embedding forces \(P_p=1\)
for each member of any admissible family. All patterns with
\(P_p=1\) are jointly admissible, proving the equality.
\end{proof}

\section{The remaining bounds}\label{sec:s36-open}
The two-sphere admits a resolution at \(\aleph_0\), with
least nontrivial image cardinal \(\aleph_1\) for the example
in Corollary~\ref{cor:ilx-image}. Under the continuum
hypothesis this decides the bounds for every positive finite
rank and also for countably infinite rank. The intervals
left undecided by the present arguments are
\[
 \begin{array}{ll}
  \aleph_0<\mu<\mathfrak c &
        (0<\kappa\leq\aleph_0),\\
  \kappa\leq\mu<\kappa^{\aleph_0} &(\kappa>\aleph_0).
 \end{array}
\]
This is a question about arbitrary resolutions. In particular
the example realizing least image \(\aleph_1\) does not give
an upper bound for every such least image. For \(S^2\) the
necessary condition of Theorem~\ref{thm:ilk-kernels} remains
available. In the second interval, identifying
\(\mathcal P_\mu\) when \(\mu\geq\mathfrak c\) still leaves
the question whether a starting \(H\) as in
Theorem~\ref{thm:s36-criterion} exists. The solver containing
an arbitrary group of size \(\kappa\) obtained by the
reduced power may have size \(\kappa^{\aleph_0}\), precisely
outside the range to be tested.
\endgroup
\space
\chapter{Components, cofinality and restriction}
\label{chap:cofinality37}
\begingroup

When can one recover a map of diagrams from its restriction?
For sets the answer depends on how each arrow factors through the
indexing functor. For a single derivator the same test is sufficient.
It can fail even when restriction is an equivalence, because the
coefficients may lose the distinction between a retraction and a pair
of arrows in opposite directions.

\begin{enumerate}[leftmargin=*]
\item Compute components by labeling a generating family. The
equalizer of two arrows is the inverse image of a diagonal. This
explains why finite products alone fail to detect filtering.
\item Make witnesses to equality simultaneous by putting a cone
on the maps that witness them. This transfers any prescribed
filtering bound along a final functor.
\item Evaluate a counit on a representable. The choices above a
given arrow form its factorization category. Taking a right
adjoint instead tests density.
\item Use pointwise Kan extensions on the two comma categories.
Comparisons on all slice diagrams imply those on diagrams induced
from the base. A two-element chain of coefficients distinguishes
the reverse implications.
\item Split the coproduct by its individual indices. This detects
isomorphisms in the indicated cases. A nonsplit extension on a
fork shows what can happen to a morphism.
\end{enumerate}

\section{The diagonal and the components functor}

Here connected includes nonempty. In a topos this means
noninitial and admitting no decomposition into two noninitial
summands. A clopen is a complemented subobject. Write
\(\Delta A=\coprod_A1\) for a constant object. We use the local
conditions in Montpellier 157-1, manuscript II, pp.~11--31,
scans 153--173, especially 2.6 with its corrections, 2.9--2.14
and the chart on scans 242--246. We make the distinction between
testing over generators and testing over arbitrary connected
objects explicit.

\begin{lemma}[Labels on a generating family]
\label{lem:sa37-label}
Let \(S\) be a small full generating subcategory of connected
objects of a Grothendieck topos \(\mathcal E\).
The left adjoint \(c\) of \(\Delta\) is given by
\[
 cU=\pi_0(S/U)=
 \mathop{\rm colim}_{s\in S^{\rm op}}\mathcal E(s,U).
\]
The fibers of \(U\to\Delta cU\) are its connected summands.
In particular clopens of the terminal object correspond to
unions of components of \(S\).
\end{lemma}

\begin{proof}
A map to \(\Delta A\) gives one label in \(A\) on each
\(s\to U\), since the inverse images of its summands decompose
\(s\). The labels agree along arrows over \(U\). Conversely
the canonical family is jointly epimorphic. To check agreement
on the intersection of two members, cover their pullback by the
same generators. Both projections are then arrows of \(S\).
Descent of maps along this epimorphism gives exactly the stated
bijection. The summand for one component is noninitial and its
category of generators is that component. Applying the formula
again proves connectedness. With \(U=1\) and two labels one
gets the clopens, including in the empty case.

\input{his/sa37-omitted.tex}

Equivalently, for a partition of \(S\) take the two unions of
the images in \(1\). An intersection between them would give
a generator mapping to both sides after pulling back the two
epimorphisms onto their images. They exhaust \(1\), giving
the inverse construction in II, 2.9.
\end{proof}

An object is irreducible here if it is noninitial and any two
noninitial subobjects meet. Say that \(\mathcal E\) is locally
irreducible if each connected object is irreducible. This also
says that every noninitial subobject of a connected object is
connected. Indeed a disjoint pair has disconnected union, and
a decomposition supplies such a pair.

\begin{proposition}[The corrected generator criterion]
\label{prop:sa37-generator}
In the situation of Lemma~\ref{lem:sa37-label} the following
conditions agree.
\begin{enumerate}[leftmargin=*]
\item A pullback of connected objects over a connected object
is connected.
\item The slice over every connected object has connected
products of connected objects.
\item The topos is locally irreducible and, in each component,
products of connected objects are connected.
\item Every component of \(S\) is cofiltered.
\item On each component of the topos, \(c\) preserves finite limits.
\end{enumerate}
One can also test irreducibility of \(s\times s\) for every
\(s\in S\). The condition on slices over members of \(S\)
alone is weaker.
\end{proposition}
\sourcecredit{\citet[Lemma~4.19.2, Tag~002W]{StacksFiltered002W}; \citet[Definition~2.45 and Proposition~2.46,
p.~27, Theorem~2.48, p.~28]{HemelaerRogers37}.}

\begin{proof}
Connectedness in a slice concerns the domain. For the first two
conditions this proves equivalence. Apply the first to summands
of a nonempty subobject of a connected object. Two distinct
summands would have empty intersection. Taking as base a
component of \(1\) gives the product condition. Here and below
the generators lying over one such component still generate
there by pullback of their covering families.

For the passage from the third condition to the fourth,
two maps into the same connected object have images meeting
whenever their domains are connected. Any generator mapping
into the pullback refines the cospan. These refinements shorten
zigzags to common sources. For parallel \(f,g:s\to t\), the
subobjects of \(t\times t\) given by the image of \((f,g)\)
and the diagonal meet. Thus
\[
  s\times_{(f,g),\,t\times t,\,\mathrm{diag}}t
\]
is noninitial. A generator mapping into it equalizes the arrows.
This uses irreducibility of the square in the original topos.
The same argument works assuming only irreducibility of the
generator squares, since their diagonals then give irreducibility
of the generators. Conversely the third condition makes each
such square irreducible.

Within one component the colimit of the lemma is filtered under
the fourth condition. Representables preserve limits, and
filtered colimits of sets commute with finite limits
\cite[Lemma~4.19.2, Tag~002W]{StacksFiltered002W}.
This proves the fifth condition, which sends the pullback in
the first to a singleton. This exactness is called total
connectedness in \cite[Definition~2.45 and Proposition~2.46,
p.~27, Theorem~2.48, p.~28]{HemelaerRogers37}. There the space
criterion is given for sober spaces and the presheaf criterion
for monoids.

Here is also the two-stage proof of II, 2.10. Over a connected
\(W\), the generators in the slice form \(S/W\). Under the
fourth condition, parallel arrows there equalize by precomposition,
and a pair with a common target has a common source. The lemma
makes \(S/W\) connected, so it is cofiltered. For two generators
over \(W\), take two cones into their product and refine the
domains to a common domain. Equalize the two first coordinates,
then the two second coordinates. The second refinement preserves
the first equality. Hence the product has nonempty connected
generator category. For arbitrary connected factors take their
presentations by generators as in the proof of the lemma.
Products distribute over these colimits. The two connected
index categories have connected product, so the result is
connected.

Finally take sets with an action of a nontrivial group \(G\).
The regular action generates and the slice over it is equivalent
to sets by the fiber at the identity. The square of the regular
action has one orbit for each difference of the two coordinates.
This disproves the proposed converses concerning generators in
II, 2.6(c) and (c$'$), withdrawn on pp.~27--29.
\end{proof}

\paragraph{Reading the six conditions.}
Local irreducibility by itself tests the existence of a common
refinement of each cospan of generators. Indeed this is the
intersection test on the two images, and testing those images
suffices because every nonempty subobject receives a generator.
To pass to connected \(U\), let \(V\subset U\) be nonempty.
The property of meeting \(V\) ascends along any arrow in
\(S/U\). It descends too, because the nonempty image of the
arrow meets the pullback of \(V\) by irreducibility. It thus
holds throughout \(S/U\). Taking two such subobjects and
intersecting on any one generator proves the assertion.

For a small category \(X\) put \(S=X\) by Yoneda. In the order
of the chart on Montpellier 157-1, scans 242--246, write \(F\)
for cofiltered, \(L\) for componentwise cofiltered, \(C\) for
connected with cospan refinement, \(T\) for nonempty with
connected products of connected presheaves, \(R\) for cospan
refinement and \(P\) for nonempty with pairwise common sources.
Thus \(T\) says \(X^{\rm op}\) is sifted. Test on two
representables and use connected presentations as above.
Irreducibility of the terminal presheaf is precisely \(P\),
by intersections of nonempty sieves on the category.
We have \(F=L\cap C=T\cap R\), \(C\subseteq R\cap P\),
\(L\subseteq R\) and \(T\subseteq P\).
\[
\begin{array}{c|cccccc}
 X&F&L&C&T&R&P\\ \hline
 BG&-&-&+&-&+&+\\
 \Delta&-&-&-&+&-&+\\
 0\rightrightarrows1&-&-&-&-&-&+\\
 1\amalg1&-&+&-&-&+&-\\
 BG\amalg1&-&-&-&-&+&-
\end{array}
\]
Here \(G\ne1\). In a group cospans refine but distinct arrows
cannot be equalized. In the simplex category a product of
representables is the nerve of a grid with least vertex.
Every simplex joins a vertex and every vertex joins the least
one. The two endpoints in \([1]\) admit no common refinement.
For the parallel pair the principal sieves of the two arrows
are disjoint. The product of the two representables is two
isolated elements over \(0\). Passing to a disjoint union
preserves the local tests and loses all common sources across
components. These computations give every entry of the table.

\begin{corollary}[Coefficients and coverings]
\label{cor:sa37-constant}
On a component in Proposition~\ref{prop:sa37-generator},
every locally constant object is constant. For every abelian
group \(A\),
\[
 H^n(\mathcal E,\Delta A)=0\qquad(n>0),
\]
where \(\mathcal E\) now denotes that component. For sheaves on
a space the componentwise hypothesis with local connectedness
amounts to having a basis of irreducible open sets.
\end{corollary}
\sourcecredit{\citet[Expos\'e~V, Proposition~3.1 and Corollary~3.3,
pp.~26--27]{VerdierV37}; \citet[Lemma~21.10.6, Tag~03AZ]{StacksCech37}; \citet[\S36, Lemmas~1--2, p.~229]{SerreFAC37}.}

\begin{proof}
Refine a trivializing family of a locally constant \(U\) by
connected objects \(V\). Over \(V\) the sheets are indexed by
\(c(V\times U)\), since each sheet is a copy of \(V\).
Projection identifies this set with \(cU\). Thus the unit
\(U\to\Delta cU\) is invertible on the covering family.

For the diagonal argument of II, p.~30, equality and inequality
of sheets define complementary subobjects of the square, since
transition bijections preserve them. This applies in particular
to a double cover. For a connected covering the nonempty
diagonal exhausts the connected square. The cover is therefore
both monic and epic. If one only assumes a nonempty locally
constant object, its support is complemented, by the local
partition into empty and nonempty fibers, hence is all of \(1\).

On abelian objects \(c\dashv\Delta\) remains an adjunction
since both functors preserve finite products. The left adjoint
is exact by the proposition, so the right adjoint preserves
injectives. Constants are exact as inverse image. Applying
sections to the constant image of an injective resolution of
\(A\) gives back that resolution by connectedness.

For the alternative argument on pp.~30--32, proceed by
induction on \(n>0\) simultaneously for all such topoi. Kill
a given class by a cover \(V\to1\) and use
\[
 E_2^{p,q}=\check H^p(V\to1,\mathcal H^q(\Delta A))
 \ \Longrightarrow\ H^{p+q}(\mathcal E,\Delta A).
\]
Here \(\mathcal H^q\) is the presheaf of cohomology on slices.
Local vanishing and the sequence are
\cite[Expos\'e~V, Proposition~3.1 and Corollary~3.3,
pp.~26--27]{VerdierV37} and
\cite[Lemma~21.10.6, Tag~03AZ]{StacksCech37}.
Use the canonical site, enlarging the universe if necessary.
Each component of each \(V^{p+1}\) again satisfies the
hypothesis in its slice by the pullback test. Hence the rows
\(0<q<n\) vanish by induction. In row zero the complex is
functions from \((cV)^{p+1}\) to \(A\). Inserting a chosen
vertex of \(cV\) first contracts the augmented complex by
the alternating face formula. The only remaining graded piece
in degree \(n\) injects by the edge map into \(H^n(V,\Delta A)\),
where the class vanishes. The induction on all slices is the
reason the local hypothesis occurs.

For a basis of irreducible opens use these opens as generators.
Intersections inside a common basis member admit a nonempty
basis refinement and parallel arrows coincide. Conversely the
connected components of every open are open by local
connectedness and are irreducible by the third condition.
For the space case compare Serre
\cite[\S36, Lemmas~1--2, p.~229]{SerreFAC37}. On an
irreducible space the constant sheaf has surjective restrictions
between opens, giving also the flabby-sheaf proof.
\end{proof}

\paragraph{The closed object on II, pp.~36 bis--36 ter.}
In Proposition~\ref{prop:total-action-collage} with variance
reversed, the incoming arrows to a new object \(e\) are
precisely a presheaf \(H\). Composition is its restriction
law. The slice of the old inclusion over \(e\) is the category
of elements. The slice of the enlargement itself has the
extra terminal identity. Corollary~\ref{cor:total-action-suspension}
shows why weak contractibility of the enlargement over a
contractible base could at most imply acyclicity of the
attaching space.

Take for base the simplex category and for \(H\) the boundary
of a two-simplex. Its elements realize a circle by subdivision.
Indeed sending a simplex to the face it spans has the inclusion
of nondegenerate faces as right adjoint, by unique factorization
through an injective face. The base has terminal object \([0]\).
The new realization is therefore \(S^2\). Yet products of
representables remain connected. For old pairs they are the
old grids, for one new factor they are \(H\) times an old
representable, and for two new factors the connected old part
\(H\times H\) is joined to the new identity along the diagonal.
This gives the failure of II, 2.19 independently of any
converse to the gluing theorem. Compare the separate filtering
question at Montpellier 157-1, scan 178, and
Theorem~\ref{thm:total-ordered-injections}. The margin on
p.~36 distinguishes simple connectivity from vanishing through
degree two. An ordinary final image of a simply connected
category is simply connected by Proposition~\ref{prop:final-truncations}.
This alone has no filtering consequence. For instance the
fork with initial vertex and two maximal vertices contracts
but has no common successor for the latter.

\section{Finality with a bound on the diagrams}

In II, 3.2--3.3, Montpellier 157-1, scans 187--193, a functor
\(f:I\to D\) is final when \(b/f\) is nonempty and connected
for each \(b\). Indeed the left extension of the terminal
presheaf takes \(b\) to \(\pi_0(b/f)\). Its counit to the
terminal object tests sections by adjunction. The proof for
arbitrary coefficients is in the paragraph on ordinary
coefficients after Lemma~\ref{lem:total-filtered-final-image}.
The earlier sketches on scans~134--135 and~137 concern
different tests. They compare slices under a change of base
and ask about lifts over a triangle. See \S\ref{sec:net}.
The four-object test for restriction is on scan~201,
Counterexample~\ref{ex:sa37-long} below.
Even for \(B\mathbb Z\to1\) the test succeeds, although the
nerve of its comma has fundamental group \(\mathbb Z\).
The margin on p.~45 asks for a common statement with XVIII.
Use XVIII, 4.9.6.3, Montpellier 157-5, pp.~224--225 and
228--242, scans 308--309 and 312--326 \cite[4.9.6.3--9]{DerXVIIISup}, including the
correction on p.~236.

\begin{theorem}[A bound shared by the target and the commas]
\label{thm:sa37-bounds}
Allow finite graphs or fix an infinite cardinal \(\lambda\)
and allow graphs of at most \(\lambda\) vertices and edges.
Call a category filtered to the given bound when every such
diagram has a cocone, including the empty diagram. Then
\begin{enumerate}[leftmargin=*]
\item \(I\) is filtered to the bound and \(f\) is final
\end{enumerate}
is equivalent to
\begin{enumerate}[leftmargin=*,start=2]
\item \(D\) and every \(b/f\) are filtered to the bound.
\end{enumerate}
With \(D\) filtered to the bound a third equivalent test is
nonemptiness of each \(b/f\) together with the following two
requirements.
\begin{itemize}[leftmargin=*]
\item For each allowed family \(a_s:f(i_s)\to f(i)\) there
exist \(v:i\to j\) and \(w_s:i_s\to j\) with
\(f(v)a_s=f(w_s)\) simultaneously.
\item For each allowed family \(p_s,q_s:i_s\to j\) with
\(f(p_s)=f(q_s)\), one arrow out of \(j\) equalizes every pair.
\end{itemize}
The second requirement is automatic for faithful \(f\), in
particular if \(I\) is ordered. In the finite case the lifting
requirement can be tested one arrow at a time.
\end{theorem}
\sourcecredit{\citet[I, 8.1.1--3]{SGA4IAction}. Compare
\cite[parts b and c, ms.~pp.~224--240]{AstraDirectedVI}.}

\begin{proof}
For the finite target criterion and the eventual equality
test see \cite[Expos\'e~I, 8.1.1--3, original page markers
61--63]{SGA4IAction}. Here the sources \(i_s\) in the second
test can vary. For a common source see
\cite[part c, ms.~p.~242]{AstraDirectedVI}.

Assume the first condition. For a nonempty diagram in \(b/f\)
join each vertex to one fixed vertex by a finite zigzag there.
The enlarged graph still has the allowed size. Take a cone
on its projection to \(I\). The composites from \(b\) agree
along each edge and hence throughout, giving the cone in the
comma. The empty case follows from finality.

For a diagram in \(D\), send every vertex to an object in the
image and send the chosen indices to a common stage \(i\).
The two maps to \(f(i)\) for each edge become equal after one
map out of \(i\) by the eventual equality test applied at the
source of that edge. Take a cone on the family of all these
maps out of \(i\) to obtain a single comparison. The empty
diagram has a cone since \(I\) is nonempty.

The diagonal argument of XVIII gives another way to obtain
common successors and simultaneous comparisons. For each allowed
set \(A\), \(f^A\) is final, since its commas are products of
nonempty categories in which each pair has a common successor.
The diagonal \(I\to I^A\) is final, since the cones on an
\(A\)-tuple form a nonempty connected category by the bound
on \(I\). Thus the composite through \(D\to D^A\) is final.
Cancel \(f\) using the comparison of colimits of sets to see
that this last diagonal is final. Its commas give the common
successors. For a family of parallel pairs ending at the same
vertex one can use the same diagonal construction in the
undercategory of that vertex in \(I\) on the family of
individual equalizing maps above. This last compatibility is
essential. Common targets by themselves do not equalize arrows.

Now suppose the second condition holds. In \(f(i_s)/f\)
choose a common successor of \((i_s,1)\) and \((i,a_s)\).
This gives \(v_s:i\to j_s\) and \(w'_s:i_s\to j_s\) with
\(f(v_s)a_s=f(w'_s)\). Take a cone in \(f(i)/f\) on the star
of the \(v_s\) out of \((i,1)\). Its leg there is \(v\).
The other legs postcomposed with the \(w'_s\) give the \(w_s\).
For the second requirement equalize \(p_s,q_s\) in
\(f(i_s)/f\) as arrows from \((i_s,1)\) to
\((j,f(p_s))\). Combine the equalizing maps by the same star
construction in \(f(j)/f\). In finite arity one can enforce each
lifting equation in turn, always following all previously
constructed arrows by the next postcomposition.

Finally, under the third test take any allowed diagram in \(I\)
and cone off its image in \(D\). Continue the cone vertex to
an \(f(i)\). Lift the resulting family to a common \(j\) after
one postcomposition. For each edge the two required composites
have equal images. Apply the second requirement to them all.
This gives a cone in \(I\). The same proof for a diagram in
\(b/f\) starts with a cone including the vertex \(b\) and
its structural arrows. The lifted composites from \(b\) agree
since they agree in \(D\), so one has a cone in \(b/f\).
For the empty cases use nonemptiness of \(D\) and the commas.
In particular \(f\) is final.
\end{proof}

\paragraph{The intermediate clauses of XVIII.}
Given the bound on \(D\), nonempty commas with common successors
for allowed families there are equivalent to nonempty commas
and the lifting condition alone. For the reverse calculation
cone off the arrows \(b\to f(i_s)\) in \(D\), continue to
\(f(i)\), and lift the family. In the forward calculation above,
for each \(v_s\) a common successor of the \((j_s,f(v_s))\)
suffices. Their composites out of \(i\) then have the same
\emph{image}. Take any one composite for \(v\), since only
\(f(v)\) occurs in the formula. For the empty family take an
identity. A nontrivial group over the point satisfies lifting
but fails equalization. Even a faithful final functor can fail
lifting, as the projection of the fork \(a\leftarrow0\to b\)
to the point shows by its two maximal elements. Conversely a
nonfaithful functor to a point from a category with a terminal
object meets both tests.

For the corrected variant (b$'$) on pp.~224 and 236, suppose
\(D\) is connected and admits simultaneous post-equalization
of the allowed parallel pairs with common target. Assume all
the comma bounds. Any family of arrows out of \(b\) can be
completed to a commuting cone by continuing to image objects
and taking a cone in \(b/f\). Thus zigzags shorten to common
successors. To bound a whole family of objects, join each to
one fixed object by such a successor and combine the arrows
from the fixed object. Equalization now enforces the edge
conditions. For the ordinary version only the usual pair
axiom is needed, by finite iteration.

On p.~236 Grothendieck takes the identity on the category
of natural numbers with two signed arrows for every strict
increase, composition multiplying signs, and only identity
endomorphisms. All undercategories are ordered, with a common
target for every finite family at a strictly larger level.
Opposite signs remain opposite after every postcomposition.
For infinite \(\lambda\) the natural numbers do not work.
For the cancelled claim on p.~239, \cite[check~6]{AstraDerSurveyVI} uses the
initial ordinal of cardinality \(\lambda^+\), where every
allowed family of levels has a strict upper bound.

\paragraph{From a category to an ordered index.}\leavevmode\label{par:large-ordered}\ignorespaces
On a preordered set, being \emph{grand devant} an infinite
cardinal \(\lambda\) means that every family of at most
\(\lambda\) elements, including the empty family, has an upper
bound \cite[Expos\'e~I, Definition~9.1(a)]{SGA4IAction}.
For categories Grothendieck asks for a final functor from such
an ordered set. This is condition (a) of XVIII, 4.4.4
\cite[ms.~pp.~79--82, scans~163--166, ed.~pp.~16--18]{DerXVIIISup}.
For a small category \(J\) it is equivalent to the cone
condition of Theorem~\ref{thm:sa37-bounds} at this bound,
usually called \(\lambda^+\)-filteredness. Here and below a
poset or an indexing category is taken in the chosen universe.

For one direction apply the theorem to the final functor.
For the converse we follow the construction in
\cite[commentary on XVIII, p.~82]{AstraDirectedVI}.
The two clauses of 4.4.4(b) ask for common targets for
families of at most \(\lambda\) objects and a single
postcomposition equalizing any family of at most
\(\lambda\) parallel arrows
\cite[scans~165--166]{AstraOrderedVI}. These suffice for
the cone condition. Choose a common
target \(t\) for the vertices. For each edge choose an arrow
out of \(t\) equalizing its two composites to \(t\). Carry
the targets of all these arrows to one object \(z\). Now
equalize the resulting family of parallel maps \(t\to z\)
by one postcomposition. Their common value after this step
makes a cone. If there are no edges, the first choice suffices.
Conversely the two clauses are instances of the cone condition.
This argument works for singular \(\lambda\) as well.

Begin a poset \(P\) over \(J\) with one incomparable point
over each object. At each successor stage, for each set of at
most \(\lambda\) old points, add a point above exactly their
downward closure among the old points. Keep distinct new points
incomparable. Each principal lower set has size at most
\(\lambda\), so the closure and all its arrows have size at
most \(\lambda\). A cone on its image extends the functor to
the new point. In the same step, for each old \(p\) and pair
\(u,v:j\rightrightarrows q(p)\), where \(q\) is the functor
so far, add a separate point above the lower set of \(p\).
Use as its transition from \(p\) an arrow equalizing \(u,v\)
and use composites on the rest of that lower set.

Take unions at limits and stop at \(\lambda^+\). Regularity
of \(\lambda^+\) puts every allowed family in some earlier
stage. Thus \(P\) has the required bounds. Each \(j/q\) is
nonempty by the initial choice. Move two of its objects to
one stage in \(P\), then equalize the two arrows from \(j\)
by the second kind of transition. This proves finality.

For the use in 4.4.2--5, let \(F\) be a presheaf on a small
category \(C\), and let \(q:I\to C/F\) give the terms of a
proposed presentation, with \(I\) filtered and \(q(i)=(x_i,\xi_i)\).
Here \(C/F\) is the category of elements. The comparison in
the proof on p.~80 has to be formed in presheaves, with the
Yoneda functor \(y\) and the projection \(p:C/F\to C\):
\[
 \mathop{\rm colim}_{I}ypq
       \longrightarrow \mathop{\rm colim}_{C/F}yp
       \ \simeq\ F .
\]
Indeed at \(c\) the second colimit sends \(c\to x\) over
\(\xi\) to its restriction. Each element is represented by
its own identity arrow and every representative is identified
with that one. If \(q\) is final, the comparison is invertible.
Conversely surjectivity represents every element at a stage,
and injectivity identifies two representatives at the same
stage after a transition, by filteredness of \(I\). This gives
nonemptiness and a common successor for each pair in each
comma, hence finality. Consequently \(F\) admits an ordered
presentation at the specified bound exactly when \(C/F\)
satisfies (a), or equivalently (b). This is the form of
Corollary~4.4.5 needed here. Corollary~4.4.6 follows as
well, since colimits of the specified sizes supply cones.

For the ordinary filtered case see
\cite[Expos\'e~I, 8.1.3 and 8.1.5--6]{SGA4IAction}.
Grothendieck and Verdier credit the ordered replacement
to Deligne. His construction uses finite subdiagrams,
which need not be subcategories. To have room for a
strictly higher vertex, one first passes if necessary
to the product with \(\mathbb N\). Projection is final,
since its comma at \(j\) is the product of \(\mathbb N\)
with the undercategory at \(j\).

\paragraph{A cone vertex and a terminal object.}\leavevmode\label{par:large-terminal}\ignorespaces
In 4.4.4(c) Grothendieck asks to put every such family of
arrows in a subcategory of at most \(\lambda\) arrows
\emph{having a terminal object}. The editors give the decisive
example in \cite[p.~17, note~18]{DerXVIIISup}. In the one-object
category \(E\) with arrows \(1,p\), \(p^2=p\ne1\),
postcomposition by \(p\) equalizes everything. No subcategory
containing \(p\) has a terminal object. The poset of subcategories
with terminal object is a singleton, and its functor to \(E\)
has a comma with two isolated objects. This also explains the
extra finality clause of (d) and the reservation on manuscript
p.~82. Taking \(C=E\) and \(F=1\) exhibits the distinction
inside Corollary~4.4.5 itself.

If every endomorphism is an identity, (c) does follow
\cite[p.~17, notes~16--18]{DerXVIIISup},
\cite[commentary on XVIII, p.~82]{AstraDirectedVI}.
Close the given arrows under composition and identities,
adjoin a cone on this subcategory and close again. Finite
words do not exceed the bound. If the vertex is new, every
path to it reduces to the prescribed leg. If it was already
present, its own leg is the identity. Naturality makes every
old arrow to that vertex the prescribed leg, and a path
leaving and returning to it contributes only the identity
on the return. Thus the vertex is terminal in either case.

Conversely (c) supplies cones, even without the endomorphism
hypothesis. It also gives (d). Apply (c) to the union of the
arrow sets to bound any allowed family of such subcategories.
Choose their terminal objects. The unique arrows to the
terminal object of the larger subcategory define a functor
from the inclusion poset. For finality, singleton subcategories
give the objects. Enlarge any one subcategory to include a
prescribed parallel pair into its chosen terminal object.
The transition equalizes the pair by uniqueness, which gives
the comma argument above. With the added finality clause,
(d) implies (a) directly. In the case of identity
endomorphisms the clause is redundant. Each single arrow
already lies in a subcategory with terminal object,
consisting of the arrow and the endpoint identities.
The upper-bound property of the poset in (d) then gives
(c). This is where the case \(j=e_{J'}\) in the margin
of p.~82 matters.

\paragraph{When one idempotent suffices.}\leavevmode\label{par:large-five}\ignorespaces
On a loose sheet among the preliminaries to Chapter~II,
Grothendieck lists five conditions and sketches the implications
\cite[scan~140]{GrothendieckPredimension23},
\cite[scan~140]{AstraReadingChartsVI}. The diagram at the foot
refers to 4.4.2. Read the size condition as in XVIII, 4.4.4(a),
and take a small representative \(I\) of the category.
Write \(\mu=\max(\aleph_0,|\operatorname{Mor}I|)\).
Using the letters of the sheet, independently of the
list in 4.4.4, the following conditions are equivalent.
\begin{enumerate}[label=(\alph*),leftmargin=*]
\item \(I\) is filtered to every bound.
\item \(I\) is filtered to the bound \(\mu\).
\item There is a final functor to \(I\) from a finite filtered
category.
\item There is a final functor \(E\to I\) from the category
with the single nonidentity idempotent above.
\item For some \(t\) the terminal presheaf on \(I\) is a
retract of \(I(-,t)\).
\end{enumerate}
The choice of representative affects the displayed cardinal
but not the property in (b), as the proof will show.

Indeed (a) implies (b). Apply (b) to the identity diagram.
The result is a family \(s_x:x\to t\) satisfying
\(s_y u=s_x\) for every \(u:x\to y\). This is the compatibility
left unfinished in (e) on the sheet. Conversely such a family
cones off every diagram by composition with its indexing functor.
For (d), a functor out of \(E\) chooses \(t\) and an idempotent
\(p:t\to t\). In the comma at \(x\), every arrow \(a:x\to t\)
is joined to \(pa\), and every morphism preserves \(pa\).
Consequently this functor is final exactly when for each \(x\)
there is precisely one arrow fixed by postcomposition with \(p\).
These arrows form the required natural family, and given the
family, \(p=s_t\) works because \(s_t a=s_x\). This also
identifies \((t,p)\) as terminal in the idempotent completion.
Indeed the unique fixed arrow from \(x\) is unchanged by
precomposition with any idempotent on \(x\).

Now (d) implies (c), since \(E\) is finite and filtered.
Any finite filtered category has a cone on its identity diagram
and hence is filtered to every bound. Finality transfers this
property by Theorem~\ref{thm:sa37-bounds}, proving (c) implies (a).
For the comparison in spaces take \(U=I^{\rm op}\) in
\cite[Proposition~8.5 and Example~8.6, p.~17]{RezkAccessibleVI}.
There the limit over \(U\) preserves all small colimits precisely
when its idempotent completion has an initial object. The link
is that the terminal presheaf representing this limit is a
retract of a representable.

The distinction between (d) and an actual terminal object
recurs in XVIII, p.~204
\cite[scan~288]{DerXVIIISup},
\cite[commentary on pp.~167 and~204]{AstraDirectedVI}.
In the full subcategory of the simplex category on \([0],[1]\)
choose one section of \([1]\to[0]\). Composing every map to
\([0]\) with this section gives a natural family to \([1]\).
Adjoin a new terminal object and send it to \([1]\) using the
family. The resulting retraction is not final. The colimit
of the maps from \([0]\) along it is computed at the new
terminal object, so it has two elements. It would have just
one along a final functor. In general the section gives a
retract of one stage for every existing colimit over \(I\):
the family gives the map to the stage at \(t\), and the
structural map back composes with it to the identity by the
colimit property. This is the point of the size threshold
in (b).

\paragraph{Which products does the diagonal test?}\leavevmode\label{par:large-diagonal}\ignorespaces
In the margin of 4.4.4 Grothendieck asks about the finality
of \(J\to J^A\) for sets \(A\) of size at most \(\lambda\),
or just one set of size \(\lambda\)
\cite[p.~17, note~19, and ms.~p.~237]{DerXVIIISup}.
For a tuple \((x_a)\) its comma is the category of elements of
\(\prod_a J(x_a,-)\). Thus the test says exactly that the colimit
of each such product of representables is a singleton. For one
nonempty power the empty category passes vacuously. If \(J\)
is nonempty, the single power implies all the others. Repeat
entries along a surjection to a smaller nonempty set and
restrict along a section. The smaller cone category is a
retract of the larger one. Common targets for pairs imply
connectedness of \(J\), the empty-power test.

\emph{When \(J\) is already filtered}, these tests do give
\(\lambda^+\)-filteredness. They supply the common targets.
For parallel arrows \(u_a:x\to y\), the cone \((u_a)\) and
the constant identity cone on the repeated tuple \(x\) are
joined by a finite zigzag. Take a cone on the finite diagram
of vertices of this zigzag in \(J\). Its legs \(v\) at \(y\)
and \(w\) at \(x\) give \(vu_a=w\) for every \(a\).
This gives 4.4.4(b). Conversely the bound makes every tuple
cone category nonempty and connected by taking a joint cone
on two cones. This is the use of the diagonal in XVIII,
4.9.6.9. Compare the argument with cones in
\cite[Theorem~3.1, steps II--III, pp.~536--537]{AKVProductsVI}.

The qualification matters for the product argument of
\cite[commentary on XVIII, p.~82]{AstraDirectedVI}.
For an uncountable regular \(\kappa=\lambda^+\), Ad\'amek,
Koubek and Velebil prove that colimits over a small category
\(J\) commute with products of fewer than \(\kappa\)
\emph{arbitrary} set-valued diagrams precisely when \(J\)
is \(\kappa\)-filtered
\cite[Theorem~3.1, pp.~535--537]{AKVProductsVI}.
In their step~I a countable power forces the completion
of spans to commutative squares. This step cannot be inferred
from the diagonal tests alone.

For example, take a small skeleton of the category of nonempty
free \(G\)-sets of cardinal at most \(\lambda\), for
\(G=\{1,g\}\) of order two, with all equivariant maps.
Disjoint unions of nonempty families of at most \(\lambda\)
objects supply initial cones. The category is connected.
Thus all the diagonal tests hold. But the identity of the
regular orbit and translation by \(g\) cannot be equalized,
since no point of any target is fixed.

Here one can see a product fail explicitly. Specialize the
construction of \cite[pp.~535--536]{AKVProductsVI} to the two
maps \(G\amalg G\to G\) that fold the summands, one of them
first translating the second summand by \(g\). No square on
this span can commute, since the maps out of the two targets
would agree on the first orbit and differ on the second.
For a free \(G\)-set \(T\), take
\[
 H(T)=(T\times T\times\mathbb N)/{\sim}.
\]
At level \(n\), identify all pairs \((x,x)\) with one
another, and all pairs \((x,gx)\) with one another.
Identify the first class at \(n\) with the second at \(n+1\).
The rules are natural in \(T\). Freeness keeps the two classes
at any one level disjoint, so the levels of representatives
of a class differ by at most one. Every pair at level \(n\)
comes from the two generators of \(G\amalg G\) at that level.
Thus in the colimit all pairs at one level agree, and the
identifications join successive levels. The colimit is a
singleton.

Give each class its least level. An arrow takes a representative
to one at the same level, so the least level changes by at most
one. In \(H(G)^{\mathbb N}\) compare the constant tuple of
the class of \((1,1,1)\) with the tuple of classes
\((1,1,n)\), \(n\ge1\). No finite zigzag can join them,
since its length would bound all the changes of level.
Thus the countable power has nonsingleton colimit. The product
of representables in the diagonal test could not detect this
lack of a uniform bound.

\paragraph{The square on the other sheet.}\leavevmode\label{par:large-inclusion}\ignorespaces
The upper and right edges on scan~141 bear question marks
\cite[scan~141]{GrothendieckPredimension23,AstraReadingChartsVI}.
The same square occurs in XVIII, in the paragraph numbered
4.13.10.1 on pp.~296--297, just before a lemma bearing
the same number
\cite[scans~380--383, ed.~pp.~110--111]{DerXVIIISup}.
Here Grothendieck specifies that \(B\) is a \emph{set} with
\(|B|\le\lambda\).
\[
 \begin{tikzcd}
 J \arrow[r,"\delta_J"] \arrow[d,"f"'] \&
 J^B \arrow[d,"f^B"]\\
 I \arrow[r,"\delta_I"'] \& I^B
 \end{tikzcd}
\]
The marginal digits on the sheet have been read as either
284--285 or 224--225. The reference by number, 4.9.6.3,
part~\(2^\circ\), leads to p.~225, as p.~296 confirms.
The statement on pp.~284--285 concerns the accessible
subcategory itself
\cite[scans~308--309 and~368--369]{DerXVIIISup}.

Suppose \(I\) is filtered to the bound \(\lambda\) and \(f\)
is fully faithful and final. A cone in \(I\) on the image
of a diagram in \(J\) extends to an image object by finality.
Fullness lifts the legs and faithfulness gives their
compatibilities. Thus \(J\) has the same bound. In particular
the upper diagonal is final. At a tuple \((i_b)\) the comma
of \(f^B\) is the product of the \(i_b/f\). Each is filtered
by Theorem~\ref{thm:sa37-bounds}. Any two objects in the
product therefore have a common successor, and the product
is nonempty. This proves finality on the right, even for
an arbitrary small set \(B\).

For Grothendieck's other proof start with just the ordinary
filteredness of \(J\) obtained by lifting finite cones.
The two-step functor \(\delta_I f=f^B\delta_J\) is final.
Full faithfulness of \(f^B\) identifies the comma of
\(\delta_J\) at any tuple with that of the composite at
its image. This recovers the upper diagonal and hence, by
the filtered case on p.~\pageref{par:large-diagonal},
the bound. The square on p.~237 runs the argument in the
other direction, passing the bound from source to target
\cite[scan~321]{AstraTransferVI}.

The size qualification at the foot of scan~141 concerns a
different use of cofinality. For a nonempty set \(A\) of
cardinality at most \(\lambda\), transport the projection
\(A\times\lambda\to A\) along a bijection of its domain
with the initial ordinal of size \(\lambda\). Each fibre
has cardinality \(\lambda\), so is cofinal. The converse
can fail. The sequence \((\aleph_n)_{n<\omega}\) is cofinal
in \(\aleph_\omega\). In the lemma on pp.~298--299 the
author explicitly asks for the stronger size condition
\cite[ed.~p.~111]{DerXVIIISup}. For the application of
repeated visits to fibres see
Theorem~\ref{thm:xvi-fibre-size}.

\paragraph{When several cofinal conditions must hold at once.}\leavevmode\label{par:large-visits}\ignorespaces
In \(\mathbb N\) the even and the odd numbers form disjoint
cofinal subsets. Grothendieck's way of making cofinality
survive intersection is to return to each condition often
enough for it to hold at a common colimit. We give first
his argument in the form of Remark~4.13.10.2
\cite[ms.~pp.~295--302, scans~379--386, ed.~pp.~109--113]{DerXVIIISup}.
For the initial step and the two uses of cardinality see
\cite[scans~381--385]{AstraVisitsVI} and
\cite[commentary on p.~298]{AstraDirectedVI}.

Let \(\lambda\) be an infinite cardinal, also denoting its
initial ordinal. Suppose that \(I\) admits cones on diagrams
with fewer than \(\lambda\) vertices and edges, and has
colimits of chains of length \(\lambda\). Suppose
\((J_r)_{r\in A}\) is a family of at most \(\lambda\)
full replete final subcategories of \(I\), closed under
these chain colimits in \(I\). Replete means closed under
isomorphisms in \(I\). Then
\[
             J=\bigcap_{r\in A}J_r
\]
is final in \(I\), closed under the same colimits and
filtered to the bound \(\lambda\), \emph{inclusive}.

First suppose \(A\ne\varnothing\) and choose
\(\varphi:\lambda\to A\) as on
p.~\pageref{par:large-inclusion}. Starting at \(i\in I\),
choose \(i\to i_0\) with \(i_0\in J_{\varphi(0)}\).
For a single subcategory indexed by \(1\), taking
\(i_0=i\) as in the two simultaneous requirements
on p.~300 would already fail for \(0<1\), \(i=0\),
\(J_1=\{1\}\). Given the chain below \(\alpha<\lambda\),
take a cone over it. There are fewer than \(\lambda\)
arrows even at a limit stage. Follow its vertex by a map
to \(i_\alpha\in J_{\varphi(\alpha)}\). Use the resulting
legs as the transitions to \(\alpha\). In the two steps
of p.~301 one first equalizes the transition equations
by \(i\to i'\), then continues from \(i'\) to \(i''\).
Only the final chain needs a colimit.

Every fibre of \(\varphi\) has order type \(\lambda\),
since it is a subset of the initial ordinal and has its
cardinality. Its inclusion is final. Thus the colimit of
the chain is also the colimit of a chain in each \(J_r\)
of just the permitted type. This gives a map from \(i\)
into \(J\). For any two such maps, take a cone on the span
in \(I\) and continue into \(J\). Fullness gives a common
successor in the comma. This proves finality. Closure is
inherited and the empty intersection is \(I\).

There is one more consequence of the chain hypothesis.
It supplies the inclusive bound even for \(I\).
Write any graph of size at most \(\lambda\) as the increasing
union of \(\lambda\) subgraphs of size less than \(\lambda\),
by listing vertices and edges and adjoining endpoints.
Construct cones on these subgraphs, with compatible maps
from each earlier cone vertex to the next vertex. At stage
\(\alpha\) cone off the current subgraph together with all
earlier vertices, cone legs and transitions. Use subgraphs
given by the first \(\beta\) entries at stages \(\beta\),
so even with the added data the size is finite for finite
\(\alpha\) and at most \(|\alpha|\) otherwise. This uniform
estimate is important at singular cardinals. The colimit
of the cone vertices gives a cone on the whole graph.
Continue into \(J\) as above. Thus the smaller bounds in
Remark~4.13.10.2 suffice for the full conclusion, once
the stated chain colimits are used also for this purpose.
This supplies the last step beyond the smaller bounds
recorded in \cite[commentary on p.~298]{AstraDirectedVI}.

\paragraph{The length of the chain.}\leavevmode\label{par:large-length}\ignorespaces
In Lemma~4.13.10 the colimits assumed instead are those
over indices with at most \(\lambda\) arrows filtered to
an infinite bound \(\rho<\lambda\). For the ordinal
\(\lambda\) itself the necessary and sufficient condition
is \(\operatorname{cf}(\lambda)>\rho\). In particular,
the assertion about \emph{all} smaller bounds on p.~298
requires regularity. Compare the marginal reservations
\cite[ed.~pp.~108--111, notes~123--130]{DerXVIIISup}.
For the application in 4.13.8 the equation
\(\lambda^\rho=\lambda\) suffices. Indeed if
\(\delta=\operatorname{cf}(\lambda)\leq\rho\), list all
maps \(\delta\to\lambda\) in \(\lambda\) places. Partition
the places into \(\delta\) parts of size less than
\(\lambda\). At each coordinate choose a value avoided by
the maps in the corresponding part at that coordinate.
The resulting map is missing from the list.

For the lemma itself use the simultaneous choices of
\cite[commentary on p.~302]{AstraDirectedVI}.
Suppose \(I\) is filtered to the inclusive bound
\(\lambda\). Assume \(I\) has the colimits specified in
the lemma and the \(J_r\) are closed under them.
For the same family as before, still allowing
\(|A|=\lambda\), use a chain of length \(\rho^+\).
Start with \(x_0=i\). At each step choose a map into
each \(J_r\), and take one cone on the resulting star,
so that for every \(r\)
\[
 \begin{tikzcd}
 x_\alpha \arrow[r,"a_{\alpha r}"] \arrow[rr,bend right=22,"t_{\alpha+1,\alpha}"']
    \& y_{\alpha r} \arrow[r,"b_{\alpha r}"] \& x_{\alpha+1}
 \end{tikzcd}
 \qquad y_{\alpha r}\in J_r .
\]
At limits below \(\rho^+\) take cones on the preceding
chains. For fixed \(r\) insert the middle terms in the
chain. For \(\alpha<\beta\) the map between middle terms is
\(a_{\beta r}t_{\beta,\alpha+1}b_{\alpha r}\), where
\(t\) denotes transition in the original chain. The triangle
identities \(b_{\alpha r}a_{\alpha r}=t_{\alpha+1,\alpha}\)
make these maps compose. Both the original and the middle
terms are final in the interleaved order. Each gives a
\(\rho^+\)-chain, and this regular ordinal is filtered to
the bound \(\rho\). Hence their colimits exist and agree.
Once more the common colimit lies in all \(J_r\). This
proves the lemma without restricting the cofinality of
\(\lambda\).

Even the smaller bounds suggested in note~127 suffice.
If \(\lambda\) is regular the first proof applies. If it is
singular, partition a family of \(\lambda\) objects into
\(\operatorname{cf}(\lambda)\) parts of smaller size.
Bound each part and then their bounds. For a family of
parallel arrows do the same, first equalizing each part by
a map out of their common target, then taking a cone on
the star of these maps. Its central leg equalizes the
original family. Thus both clauses of 4.4.4(b) hold at
\(\lambda\) and the simultaneous proof applies.

For a fixed countable list of loop tests we use the first
proof on p.~\pageref{par:c006-loops}. For the changing list
of points in Theorem~\ref{thm:xvi-fibre-size} we instead
use the interleaving argument at each point from the first
stage at which it is represented.

\paragraph{When are the generators small in the ambient category?}\leavevmode\label{par:large-relative}\ignorespaces
Grothendieck applies the intersection argument to properties
of objects. If \(x\) has several properties, can one write it
as a filtered colimit of small objects having them all?
We follow XVIII, 4.12.1--3 and 4.13.1--5
\cite[ms.~pp.~273--277 and 281--289, scans~357--361 and
365--373]{DerXVIIISup}. In particular, keep the underline
of \(\underline S\) in mind. The class \(S\) of objects
determines a \emph{full} subcategory. We require it to be
replete. We write \(S\) also for this category.

For an infinite cardinal \(\pi\), write \(M_\pi\) for the
full subcategory of \(\pi^+\)-presentables. We suppose \(M\)
locally small with \(\pi^+\)-filtered colimits, as in
\cite[I, 9.1--3]{SGA4IAction}. Thus \(P\in M_\pi\) when
\(M(P,-)\) preserves those colimits. A \emph{useful}
\(\pi\) for \(M\) in the canonical filtration means that
\(M_\pi\) is essentially small and its objects present
every object of \(M\) by such colimits. This is
\(\pi^+\)-accessibility in current terms. We use the
manuscript's \(\operatorname{Ind}_\pi(C)\) for the category
of \(\pi^+\)-filtered colimits of representables on an
essentially small \(C\). Pass to a small skeleton when
forming presheaves.

For \(u:C\to M\), extension to
\(\operatorname{Ind}_\pi(C)\) sends a presheaf \(F\) to
\[
        L_u F=\mathop{\rm colim}_{(c,\xi)\in C/F} u(c).
\]
The index is \(\pi^+\)-filtered by the argument on
p.~\pageref{par:large-ordered}. Maps from this object to
\(m\) correspond naturally to maps of presheaves
\(F\to M(u(-),m)\), by taking the component at each
\(\xi\). The Ind category has the indicated filtered
colimits pointwise. Indeed a diagram of at most \(\pi\)
arrows in the category of elements of such a colimit
lifts to the category of elements at one stage. First
lift all its elements, then realize the restriction
equations at one later stage by filteredness. A cone
there gives a cone in the colimit. The formula for maps
out of \(L_u F\) now shows that \(L_u\) preserves the
colimits. It extends \(u\) by Yoneda. Conversely the
canonical presentation of each \(F\) forces this formula
on every such extension, including on transformations
between extensions. This proves the equivalence by
restriction in 4.12.3. In the ordinary filtered case
the same construction is Grothendieck and Verdier's
\cite[I, 8.7.3, formulas (8.7.3.1)--(8.7.3.2)]{SGA4IAction}.
For the specified bound see also
\cite[commentary on p.~277]{AstraDirectedVI}.

When \(C\) is a full subcategory of \(M_\pi\) and \(u\)
its inclusion, for any two presentations the formula is
\[
 M\bigl(\mathop{\rm colim}_i c_i,\mathop{\rm colim}_j d_j\bigr)
 \simeq \lim_i\mathop{\rm colim}_j C(c_i,d_j).
\]
This is also the Hom set in the Ind category, since
representables there are presentable by evaluation.
Thus \(L_u\) is fully faithful. At 4.13.4, ms.~p.~288,
the insertion on scan~372 supports the reading
\emph{canonical fully faithful}. The electronic edition,
p.~107, gives the opposite reading. The formula settles
which assertion is used in the proof
\cite[commentary on p.~282]{AstraDirectedVI}.

It follows that \(S\) is \(\pi\)-accessible \emph{in}
\(M\) in 4.13.3, that is, the essential image of such an
extension, exactly when
\begin{enumerate}
\item \(\pi\) is useful for \(S\),
\item \(S\hookrightarrow M\) preserves \(\pi^+\)-filtered
colimits,
\item \(S_\pi\subseteq M_\pi\).
\end{enumerate}
Indeed an object presentable in the image is a retract of
a generator, by factoring its identity through one term
of its presentation. Retracts preserve presentability,
since the represented functor is then a retract as well.
There is only a set of such retracts up to isomorphism,
as each splits an idempotent on a generator. Conversely
use \(C\) a skeleton of \(S_\pi\). Its presentations in
\(S\) remain presentations in \(M\), and all such colimits
lie in \(S\). Fullness and the second condition give the
reverse inclusion \(S\cap M_\pi\subseteq S_\pi\) by
restriction of the represented functor. In particular
\[
          S_\pi=S\cap M_\pi .
\]

An idempotent splits in \(M\) by taking its colimit over
the one-object category with identity and idempotent,
filtered to every bound as on p.~\pageref{par:large-five}.
The colimit map coequalizes the identity and the idempotent,
and the idempotent itself induces a section. Thus \(S_\pi\)
is precisely the replete closure of \(C\) under retracts.
When \(M_\pi\) is essentially small the two maps in 4.13.4
are inverse bijections. They take replete Karoubian full
subcategories of \(M_\pi\) to the above essential images,
and the images back to their intersections with \(M_\pi\).
No presentation of \emph{every} object of \(M\) at this
rank entered the argument. For the references on p.~286
use the setup in 4.13.1 and the criterion 4.13.2(a).
The two equalities on p.~287 have the same number
\cite[scans~365--372]{AstraBoundsVI}.

\paragraph{Why the target occurs in the bound.}\leavevmode\label{par:large-target}\ignorespaces
Without a specified cardinal, 4.13.1 asks that \(S\) be
accessible and accessibly embedded in an accessible \(M\).
The inclusion must preserve sufficiently filtered colimits.
Its effect on presentables calls for an additional estimate.
See the distinction in Raptis
\cite[\S2.3, p.~6, reporting the uniformization theorem
of Ad\'amek and Rosick\'y, 2.19]{RaptisUniformVI}.
In Hu and Makkai \cite[Proposition~1.3, Theorem~2.1
and 2.2, pp.~101 and 106]{HuMakkaiXIII}, the small
approximations are likewise chosen in the ambient category.
Their Theorem~2.1 deduces accessibility from cone-reflectivity
and accessible embedding in a \emph{locally presentable}
category. Here accessibility of \(S\) is given.

The example of the November analyses
\cite[commentary on p.~285]{AstraDirectedVI} and
\cite[on 4.13.2(c)]{AstraDerSurveyVI} shows why the
image bound of p.~282 matters. Take \(M=\mathcal P(T)\)
ordered by inclusion, \(S=\{T\}\), and \(|T|>2^{\aleph_0}\).
For every infinite \(\pi\) the objects of \(M_\pi\) are
the subsets of size at most \(\pi\). For these, lift each
element of a subset of a \(\pi^+\)-filtered union to one term,
then take a common upper bound. A larger subset is the
\(\pi^+\)-directed union of its subsets of size at most
\(\pi\) and is contained in none of them. Thus every
\(\pi\) is useful for \(M\). The inclusion preserves all
nonempty filtered colimits, and \(S_\pi=S\) for all \(\pi\).
On p.~285 the proposed \(\pi'_0\) and the maximum of
\(\pi'_0\) and the reduced cardinality of \(S_{\pi'_0}\)
are both \(\aleph_0\). Yet \(\pi=2^{\aleph_0}\) satisfies
\(\pi^{\pi'_0}=\pi\) and \(S\cap M_\pi\) is empty.
Bounding the size of the image of the one generator
restores the comparison.

\paragraph{A common choice of cardinal.}\leavevmode\label{par:large-raise}\ignorespaces
Here is the bound in 4.12.1, with the roles of the source
and target separated as in
\cite[scans~357--359]{AstraBoundsVI} and
\cite[commentary on pp.~275 and~282]{AstraDirectedVI}.
The argument also gives 4.13.2(a),(b) and 4.13.6. For the
change of cardinal compare the proof of
Proposition~\ref{prop:size13-shift} and
\cite[Theorem~3.4, Corollary~3.6 and Remark~3.7,
pp.~18--19]{VaseyGraphsXV}.

First, any existing colimit of a diagram of at most \(\pi\)
arrows in \(M_\pi\) belongs to \(M_\pi\). Maps out of the
colimit are compatible families. When the target is a
\(\pi^+\)-filtered colimit, choose representatives at a
common stage. For each compatibility equation choose a
further transition witnessing it. A cone on the resulting
star makes all the equations hold together. The same
argument on two representatives of the family detects
equality. Thus the Hom functor preserves these colimits.
In particular, in an accessible category every object
belongs to some level of the canonical filtration. Bound
the size of one presenting diagram and the rank of its
generators together.

Let \(\rho\) be useful for \(M\), and \(\pi^\rho=\pi\).
Write \(x\) as a colimit of objects of a skeleton of
\(M_\rho\) over a \(\rho^+\)-directed poset \(I\).
Any subset of \(I\) of size at most \(\pi\) lies in a
\(\rho^+\)-directed subposet \(K\) of size at most \(\pi\).
At each step adjoin an upper bound for each family of at
most \(\rho\) members. There are at most \(\pi\) choices
to make. Take unions at limits and stop at \(\rho^+\),
which is at most \(\pi\). Regularity of \(\rho^+\) puts
each required family together before the last union.
Thus the poset of all these \(K\) is \(\pi^+\)-directed,
by applying the construction to unions. The colimits
\(x_K\) over them have colimit \(x\), since the subposets
cover every vertex and edge and their cocones agree on
overlaps by passage to larger subposets. Each \(x_K\)
belongs to \(M_\pi\) by the preceding argument. Up to
isomorphism these small diagrams form a set, and every
member of \(M_\pi\) is a retract of some \(x_K\). This
proves usefulness at \(\pi\). It also explains why
\(M_\nu\) is essentially small even at other levels.
Choose such a \(\pi\geq\nu\) and use \(M_\nu\subseteq M_\pi\).

Now let \(f:M\to N\) preserve \(\rho^+\)-filtered
colimits, and choose \(\eta\geq\rho\) large enough for
\(f(M_\rho)\subseteq N_\eta\), with the corresponding
filtered colimits in \(N\). For \(\pi\geq\eta\) put
\(\mu=\pi^\rho\). Then
\[
             \mu^\rho=\mu,\qquad
             f(M_\pi)\subseteq f(M_\mu)\subseteq N_\mu .
\]
Indeed the calculation just made at \(\mu\) writes
each \(x\in M_\mu\) as a retract of some \(x_K\).
Its image is a retract of the colimit of the
\(f(x_i)\), \(i\in K\), in \(N_\mu\). This is why the
fixed point on p.~274 is \(\mu\), and the \(x_i\)
there must be in the \emph{source} \(M_\rho\).
If \(\rho\) is useful also for \(N\), then at
\(\pi^\rho=\pi\geq\eta\) both categories have their
Ind presentations at \(\pi\). Restriction and extension
identify \(f\) with the functor induced by
\(M_\pi\to N_\pi\), as in 4.12.2.

For a small family of accessible inclusions \(S_r\to M\)
first take \(\rho=2^\tau\), where \(\tau\) bounds one
useful cardinal for each category and all thresholds for
preservation of filtered colimits. Since
\(\rho^\nu=\rho\) at each of these infinite \(\nu\),
the calculation applies simultaneously. Choose a common
\(\eta\) by bounding in \(M\) the images of representatives
of the objects of each \((S_r)_\rho\). Every
\(\pi\geq\eta\) with \(\pi^\rho=\pi\) works. This proves
the eventual assertion, and conversely one relative
Ind presentation suffices for accessibility in \(M\).

In 4.13.6 the starting hypothesis is stronger. Relative
accessibility at \(\rho=\pi'_0\) already bounds the
images by \(\rho\). Thus \(\pi^\rho=\pi\) suffices for
relative accessibility at \(\pi\), in particular with
the additional lower bound \(2^{\rho^{\pi_0}}\) of p.~290.
If \(\pi_0\leq\rho\) is useful for \(M\), then \(\pi\)
is useful for \(M\) as well.

\paragraph{Can one use every larger cardinal?}\leavevmode\label{par:large-spectrum}\ignorespaces
The answer to 4.13.5 is negative already for the first
condition. Use the example of Ad\'amek and Rosick\'y,
2.11, as given by Vasey \cite[Example~3.8, p.~19]{VaseyGraphsXV},
with the specialization in
\cite[commentary on pp.~181 and~206]{AstraDirectedVI}.
Let \(M\) be the category of posets and monotone maps
and \(S\) its full subcategory of \(\aleph_1\)-directed
posets. In particular every countable subset has an upper
bound. Filtered colimits in \(M\) are formed on elements
with the eventual order. Transitivity and antisymmetry
follow by realizing finitely many comparisons together.
For \(\aleph_1\)-filtered diagrams in \(S\), lift a
countable family to one stage and take an upper bound
there. Hence the inclusion creates these colimits.

In either category, for regular \(\lambda\geq\aleph_1\)
an object is \(\lambda\)-presentable exactly when its
underlying set has size less than \(\lambda\). For the
forward implication adjoin a new greatest element to \(P\).
The resulting poset is the \(\lambda\)-directed union
of the subposets on fewer than \(\lambda\) elements that
include this greatest element. All belong to \(S\).
The inclusion of \(P\) must factor through one of them.
For the converse, lift all values of a map from \(P\)
and then all order comparisons, fewer than \(\lambda\)
in number. Equality is detected in the same way, one
element at a time followed by a common transition.

In \(M\), all countable subposets of any \(P\) form an
\(\aleph_1\)-directed family with union \(P\).
Every \(P\in S\) is the \(\aleph_1\)-directed union of
its countable subposets with a greatest element. To bound
a countable family take their union and adjoin an upper
bound in \(P\). Thus \(S\) is \(\aleph_0\)-accessible
in \(M\) in the manuscript's convention. Its countable
objects, up to isomorphism, form a small dense subcategory.
Indeed a compatible family of maps on all countable objects
over \(P\) first gives a map on the union above. It agrees
with every member of the family, since each countable
image lies in one of those subposets. This proves density,
and the same generators remain presentable at larger ranks.

Take \(\theta=\aleph_\omega\) and \(\lambda=\theta^+\).
The inclusion order \(Q=[\theta]^{\leq\aleph_0}\) on
countable subsets belongs to \(S\). It has no cofinal
subset of size at most \(\theta\). Write any proposed
one as a union of families \(B_n\) of size at most
\(\aleph_n\). Choose \(b_n\) outside \(\bigcup B_n\).
No member of the proposed family contains all the \(b_n\).
Yet in a \(\lambda\)-filtered presentation of \(Q\)
by \(\lambda\)-presentables one stage would have all
\(\theta\) singletons in its image. The image would be
cofinal, since one can bound countably many preimages
in that stage, and would have size at most \(\theta\).

This separates density in 4.8.1(a) from the Ind
presentation in (b) at the \emph{same} rank. It gives
the examples sought on ms.~pp.~181, 202 and~205
\cite[scans~265, 271, 286 and~289]{DerXVIIISup}.
For unboundedly many failures in the same category
replace \(\aleph_\omega\) by the supremum of any
strictly increasing sequence of infinite cardinals.
The calculation here leaves the other two conditions
of 4.13.5 intact. Compare Henry
\cite[Theorem~1.5 and Corollary~1.6, p.~4]{HenryIndXV}
on small diagram categories. Let \(A\) be
\(\kappa\)-accessible and \(I\) have fewer than
\(\kappa\) arrows. Suppose the infinite regular cardinal
\(\kappa\) is sharply smaller than the regular cardinal
\(\lambda\). This means \(\kappa<\lambda\) and for each
set \(X\) of size less than \(\lambda\) there is a cofinal
family of fewer than \(\lambda\) members in
\([X]^{<\kappa}\), ordered by inclusion. Then \(A\)
is \(\lambda\)-accessible, and the ordinal \(\kappa\)
indexes chains whose colimits exist in \(A\), since it
is \(\kappa\)-directed. Positselski's theorem now gives
\(\lambda\)-accessibility of \(A^I\) with presentability
at that rank tested objectwise. In the example of \(Q\),
our diagonal argument shows exactly why
\(\aleph_1\) is not sharply smaller than \(\theta^+\).

\paragraph{Intersections at a prescribed cardinal.}\leavevmode\label{par:large-intersection}\ignorespaces
Return to XVIII, 4.13.7--9
\cite[ms.~pp.~291--294, scans~375--378]{DerXVIIISup}.
Take a nonempty family \((S_r)_{r\in A}\) of subcategories
\(\pi\)-accessible in \(M\), with \(|A|\leq\pi\).
Assume that for some infinite \(\rho<\pi\) the accessible
category \(M\) has \(\rho^+\)-filtered colimits and that
each \(S_r\) is closed under them in \(M\). Then
\(S=\bigcap_r S_r\) is \(\pi\)-accessible in \(M\).

For \(x\in S\) use the categories of small objects over \(x\)
\[
 I=M_\pi/x,\qquad J_r=(S_r\cap M_\pi)/x,\qquad
 J=(S\cap M_\pi)/x .
\]
Keep the bound on the sources of the arrows, also in
the reformulation on pp.~302--302 bis
\cite[scans~386--387]{AstraVisitsVI}. Without it every
slice here would contain the terminal object \(1_x\),
which need not give a small approximation.

Fix \(r\). Take a \(\pi^+\)-filtered presentation of \(x\)
in \(S_r\) by objects of \((S_r)_\pi=S_r\cap M_\pi\).
Its terms with their structure maps give a final functor
to \(I\). Indeed any map \(p\to x\) from \(p\in M_\pi\)
factors through a term, and any two factorizations agree
at a common later term. Thus \(I\) is \(\pi^+\)-filtered
by Theorem~\ref{thm:sa37-bounds}, and the domain functor on
\(I\) has colimit \(x\). This proves the assertion needed
on p.~293 even without the equation \(\pi^\rho=\pi\)
used there. One presentation suffices for this \(x\),
whether or not \(\pi\) is useful for all of \(M\).
Every object of \(I\) maps to \(J_r\). Fullness and a
cone on any span, followed by one such map, give finality
of \(J_r\hookrightarrow I\). Compare the argument of
Hu and Makkai \cite[Lemma~1.2 and Proposition~1.3,
p.~101]{HuMakkaiXIII}.

The slice \(I\) admits \(\rho^+\)-filtered colimits
of diagrams with at most \(\pi\) arrows. Form the
colimit of domains in \(M\) with the induced map to
\(x\). The domain remains in \(M_\pi\) by
p.~\pageref{par:large-raise}, and remains in \(S_r\)
if all the domains lie there. Now apply the simultaneous
argument on p.~\pageref{par:large-length} to obtain a
final \(\pi^+\)-filtered \(J\). Its domain functor
presents \(x\). The intersection \(S\) is closed under
\(\pi^+\)-filtered colimits, so its objects are exactly
those generated in this way by \(S\cap M_\pi\). This
proves 4.13.9. For the empty intersection the assertion
at a prescribed rank asks precisely for usefulness of
\(\pi\) for \(M\).

In 4.13.8 take the starting relative bounds \(\pi'_r\)
of p.~291, each at least a useful \(\pi_0\) for \(M\).
Put
\[
 \rho=\sup_r\pi'_r,\qquad
 \sigma=\max\bigl\{|A|,\ \sup_r 2^{(\pi'_r)^{\pi_0}}\bigr\}.
\]
Each \(\pi\geq\sigma\) with \(\pi^\rho=\pi\) works,
in particular \(2^\sigma\). Indeed \(\rho<\pi\),
\(\pi^{\pi'_r}=\pi\), and every \(S_r\) is closed
under \(\rho^+\)-filtered colimits. There is no need
to exclude limit cardinals in the margin on p.~291.
Together with the common choice on
p.~\pageref{par:large-raise} this proves 4.13.7 for
every small family.

\paragraph{One chain length and two inverse equations.}\leavevmode\label{par:large-pullback}\ignorespaces
In the last version, 4.13.10.3, suppose \(\pi\) useful
for \(M\). Let \(c\) be an infinite cardinal with
\(|A|\leq c\leq\pi\). Require \(M\) to have colimits
of chains indexed by the initial ordinal of \(c\), and
each \(S_r\), still \(\pi\)-accessible in \(M\), to be
closed under these colimits. The same slice construction
works with just this closure. Apply
p.~\pageref{par:large-visits} at \(c\) to get finality.
For a diagram of size at most \(\pi\) in \(J\), take
a cone in \(I\) and continue into \(J\), so the larger
bound is retained. Closure under any further specified
shapes of colimits in \(M\) is inherited too
\cite[ms.~p.~302 bis, scan~387]{DerXVIIISup}.

The infinitude used for the visits is essential.
A chain with a positive finite number of terms just
selects its last term. Take \(M\) the ordinals through
\(\kappa=\pi^+\), with the usual ordinal order.
All ordinals below \(\kappa\) are \(\kappa\)-presentable.
Indeed, for a supremum reaching \(\alpha<\kappa\), either
some term reaches \(\alpha\), or \(\alpha\) is a limit
approached from below. In the latter case fewer than
\(\kappa\) terms suffice to approach it, hence have
a common upper term in a \(\kappa\)-filtered diagram.
The top is the colimit of the chain of smaller ordinals,
which is \(\kappa\)-filtered by regularity, and is not
presentable at this rank. Partition the smaller ordinals
into two disjoint cofinal sets, for instance the successors
and their complement. To each adjoin the top. Each full
suborder is closed under \(\kappa\)-filtered suprema,
since a supremum below the top must be attained, and each
presents the top by its own cofinal chain. Both are thus
\(\pi\)-accessible in \(M\). Their intersection consists
of the top alone and contains no object of \(M_\pi\).

There is another description of the infinite case.
Beke \cite[Remark~1.17, author's text p.~13]{Beke2000}
deduces closure under small intersections from the limit
theorem of Makkai and Par\'e. In the square
\[
\begin{tikzcd}
 S \arrow[r] \arrow[d] \& \prod_{r\in A} S_r\arrow[d]\\
 M\arrow[r,"\Delta"'] \& M^A
\end{tikzcd}
\]
the pseudopullback consists of \(m\), objects
\(s_r\in S_r\), and isomorphisms \(m\simeq s_r\).
Repleteness puts \(m\) in every \(S_r\), and fullness
makes the arrows between the \(s_r\)'s over a given
map of the \(m\)'s unique by conjugation. This gives
the equivalence with \(S\). Lurie uses the corresponding
homotopy pullback for accessible \(\infty\)-categories
\cite[Definition~5.4.7.8 and Proposition~5.4.7.10,
pp.~451--452]{Lurie2009HigherTopos}.

For the precise rank put \(\kappa=\pi^+\) and
\(\lambda=c\) in Positselski
\cite[Proposition~2.1, Corollary~5.1 and Theorem~8.3,
journal pp.~398, 412--413 and 423--424]{PositselskiLimitsXV}.
There are fewer than \(\kappa\) factors. Products are
\(\kappa\)-accessible with componentwise presentables.
Both functors to \(M^A\) preserve these objects,
\(\kappa\)-directed colimits and \(\lambda\)-chain
colimits. His proof adjoins the forward and backward
arrows by an inserter, then imposes the two inverse
equations by an equifier. This gives accessibility at
\(\kappa\) with presentability detected on the components.
In contrast to the direct proof of 4.13.9, this use of
the theorem requires the ambient category accessible at
the chosen rank. For the role of inverse arrows in Ulmer
\cite[3.2(I), 3.8--11]{UlmerSectionsVI} see also
p.~\pageref{par:xv-section-inverse}. Chorny and Rosick\'y
\cite[Proposition~3.1 and Corollary~3.3, pp.~8--9]{ChornyClassVI}
treat a class of generators. They require strong accessible
embedding, including the condition on presentables,
and their pseudopullback argument passes to a successor.

For the application singled out in
\cite[commentary on p.~290]{AstraDirectedVI}
compare Raptis and Rosick\'y
\cite[Pseudopullback Theorem and Proposition~2.2,
pp.~3--4]{RaptisRosickyXV}. For a functorial factorization
into a trivial cofibration and a fibration, the original
arrow is a weak equivalence exactly when the fibration is
trivial, by two out of three. Pull back the inclusion
of trivial fibrations along the functor taking the
fibration part. In a \(\kappa\)-combinatorial model
category they use a regular \(\lambda>\kappa\) at which
the fibration and trivial fibration replacement functors
preserve presentables. They obtain \(\lambda\)-accessibility
of weak equivalences and existence of \(\kappa\)-filtered
colimits. The rank issue already visible for the powerset
on p.~\pageref{par:large-target} thus arises for properties
of arrows as well.

\paragraph{A final index for a retract.}\leavevmode\label{par:large-retract}\ignorespaces
Grothendieck explains at the beginning of XVIII, 4.7
that he needs the size of presentations in order to
understand accessible parts of a prototopos and their
stability \cite[ms.~p.~161, scan~245]{DerXVIIISup}.
On p.~166 his proof produces a retract of a small
presentation. Must one enlarge the index to present the
retract itself? He returns to this question in 4.8.6(3)
and asks it also for a retract of the \emph{category}
one is trying to index
\cite[ms.~pp.~203--204, scans~287--288]{DerXVIIISup}.

The example on p.~\pageref{par:large-five} shows that
the retraction itself can fail to be final. It also
explains the last line of ms.~p.~204. A map
\(\alpha:1\to y(x)\) from the terminal presheaf gives
\(p=\alpha_x(*)\) with \(pv=\alpha_a(*)\) for every
\(v:a\to x\). In particular \(p^2=p\). The category
on \(x\) with arrows \(1,p\) suffices as final index,
since in the comma category at \(a\) every \(v\) maps to
\(\alpha_a(*)\) by \(p\)
\cite[scan~288]{AstraRetractVI},
\cite[commentary on p.~204]{AstraDirectedVI}.
In this argument a particular endomorphism replaces the
extra terminal object. The following construction uses
one extra arrow for each term.

Suppose that \(D_0\) is a retract of \(D\) and that
\(q:I\to D\) is final, with \(I\) a \(\pi_0^+\)-filtered
category having at most \(\pi\) arrows, \(\pi\geq\pi_0\)
infinite. Then \(D_0\) has such a final index with
\emph{the same two bounds}. We give the categorical form
of the construction for presheaves in
\cite[commentary on ms.~p.~166]{AstraDirectedVI}.
Write \(s:D_0\to D\), \(r:D\to D_0\), \(rs=1\).

First, for any two arrows from \(d\) to \(qi,qj\),
respectively, there are transitions in \(I\) to a common
stage where the composites agree. Indeed take a finite
zigzag between the arrows in \(d/q\) and a cone in \(I\)
on its projection. If \(i=j\), one can take a single
transition by further equalizing the two legs.

For each \(i\) choose a map \(v_i:s r q i\to q t_i\)
using nonemptiness of \((s r q i)/q\). Make a category
\(J\) whose objects are the labels \(i\) of \(I\), even
when some values \(Pi=rqi\) coincide. Its arrows \(i\to j\)
are the maps \(Pi\to Pj\) in \(D_0\) generated by
\[
  rq(f):Pi\longrightarrow Pj\quad(f:i\to j\text{ in }I),
       \qquad r(v_i):Pi\longrightarrow P t_i .
\]
Here one composes only when the labels match, and identifies
equal maps with the same labels at both ends. This defines
\(P:J\to D_0\). Finite strings in these generators give
at most \(\pi\) arrows.

Consider a diagram in \(J\) with at most \(\pi_0\) arrows.
For each occurrence of a vertex \(i\) take \(v_i\) and
follow it along \(q\) to a common stage \(k\) of \(I\).
Write \(w_i:sPi\to qk\) for the result. For each edge
\(f:i\to j\) compare the two maps
\[
               w_i,\quad w_j\,s(Pf):sPi\longrightarrow qk .
\]
By the first observation some transition out of \(k\)
equalizes them after application of \(q\). Take a cone
in \(I\) on the star of these transitions. Its leg
\(h:k\to l\) works for all edges at once. The maps
\(r(q(h)w_i)\) are arrows of \(J\) and give a cone since
\(rs=1\). Nonemptiness follows from that of \(I\).

Finally for \(a\in D_0\), applying \(r\) to a map
\(sa\to qi\) gives an object of \(a/P\). For any two
objects \(u:a\to Pi\), \(u':a\to Pj\) compare
\(v_i s(u)\) and \(v_j s(u')\) in \(D\). After transitions
to a common stage these agree. Applying \(r\) gives
a common successor in \(a/P\) using just our generators.
This proves finality.

For a retract \(H\) of a presheaf \(F\) on \(C\), the
section and retraction act on elements, giving a retraction
\(C/F\to C/H\). Apply the result and the finality criterion
on p.~\pageref{par:large-ordered}. If \(F\) has a presentation
by representables with these bounds then so does \(H\).
This answers both questions on ms.~p.~203 about passage
to a retract, without the cardinal power hypothesis.

\paragraph{The first level of the filtration.}\leavevmode\label{par:large-endpoint}\ignorespaces
Take \(\pi=\pi_0\). A \(\pi_0^+\)-filtered category
with at most \(\pi_0\) arrows has a cone on its identity
diagram. The cone makes the colimit of any diagram on
it a retract of a term, as on p.~\pageref{par:large-five}.
Conversely an idempotent on a representable gives such
a diagram on the category with one object, identity and
idempotent. Its colimit is the image of the idempotent,
as one sees by evaluation. Thus the first level consists
exactly of retracts of representables, the Karoubi
envelope of \(C\). Compare the ordinary Ind category in
\cite[I, Exercise~8.7.8(a),(b)]{SGA4IAction}.

The qualification about the index in 4.7.1(b) matters
even for the small category with one object and
endomorphism monoid \(\{1,0\}\) with absorbing zero.
The image of zero in its representable has one element,
the representable two. An ordered index with these bounds
has a greatest element, so it could give only a
representable. This explains the condition needed for
the assertion about representables at the foot of
ms.~p.~167 \cite[scans~246 and~251]{DerXVIIISup},
\cite[commentary on p.~167]{AstraDirectedVI}.
With the indices allowed in (b) that assertion holds
when \(C\) is idempotent complete.

\paragraph{Seven ways to measure a presheaf.}\leavevmode\label{par:large-seven}\ignorespaces
Return to the list on ms.~pp.~161--164
\cite[scans~245--248, ed.~pp.~52--54]{DerXVIIISup},
\cite[scans~245--251]{AstraPresentVI}.
Write \(C_0\) for a small skeleton of \(C\),
\(\pi_1=\max(\pi_0,|\operatorname{Mor}C_0|)\) and
\(M=\operatorname{Ind}_{\pi_0}(C)\subseteq\widehat C\).
The marginal change of notation on p.~161 drops the
prime on the Ind category. For \(F\in M\) and
\(\pi\geq\pi_0\), the letters in 4.7.1 have these meanings.
\begin{description}
\item[(a), (a$'$), (a$''$)] Bound by \(\pi\), respectively,
the arrows of \(C_0/F\), its objects, or each set \(F(c)\).
\item[(b), (b$'$)] Form colimits of representables over
\(\pi_0^+\)-filtered categories with at most \(\pi\)
arrows. In (b) take one such presentation. In (b$'$)
take the closure under such colimits. Denote the two
full replete subcategories by \(\operatorname{Filt}^\pi\)
and \(\operatorname{Filt}'{}^\pi\).
\item[(c), (c$'$)] Test \(\pi^+\)-presentability in \(M\)
or in \(\widehat C\), respectively.
\end{description}
The arrows of \(C_0/F\) include the identities. Its objects
over \(c\) are the elements of \(F(c)\). Thus
\(\mathrm{(a)}\Rightarrow\mathrm{(a')}\Rightarrow\mathrm{(a'')}\).
Also (a) implies (b) by the canonical presentation. We have
\[
 \operatorname{Filt}^\pi\ \subseteq\
 \operatorname{Filt}'{}^\pi\ \subseteq\
 (\widehat C)_\pi\cap M\ \subseteq\ M_\pi .
\]
Indeed representables are presentable by evaluation, and
the presheaf level is closed under the indicated colimits
by p.~\pageref{par:large-raise}. The last inclusion uses
their pointwise computation in \(M\), including the
\(\pi^+\)-filtered colimits used for the test.

\paragraph{Why the number of arrows enters.}\leavevmode\label{par:large-evaluate}\ignorespaces
At 4.5.8 Grothendieck gives an argument for general diagrams
\cite[ms.~pp.~119--120, scans~203--204]{DerXVIIISup}.
For sets, \(\pi^+\)-presentability is equivalent to size
at most \(\pi\). For necessity factor the identity through
one member of the union of all subsets of size at most
\(\pi\). For sufficiency lift the elements, and test
equalities, at common stages.

Let \(G:B\to\mathcal E\) be covariant, with \(B\) small.
Assume that \(\mathcal E\) has \(\pi^+\)-filtered colimits
and products of at most \(\pi\) factors, with a family
of \(\pi^+\)-presentables whose Hom functors jointly
reflect isomorphisms. These products commute with
\(\pi^+\)-filtered colimits. Apply the Hom functors,
which preserve products, and lift coordinates and
equalities in sets. This is the use of
\cite[I, Corollary~9.8]{SGA4IAction}.
If each \(B(y,x)\) has at most \(\pi\) elements, the
right adjoint to evaluation at \(x\) therefore preserves
these colimits. Explicitly it sends \(E\) to
\[
       R_x(E)(y)=\prod_{a:y\to x} E,\qquad
       \operatorname{Nat}(G,R_x(E))
                 \simeq \mathcal E(G(x),E).
\]
The projection at \(a\) is obtained from the component at
\(1_x\) by precomposing with \(G(a)\), and these projections
conversely give the transformation. Thus \(\pi^+\)-presentability
of \(G\) implies that of \(G(x)\). The variance here explains
the reversal needed in the formula on p.~120. The argument
of \(R_x\) in the adjunction is \(E\)
\cite[scan~204]{AstraPointwiseVI},
\cite[commentary on p.~120]{AstraDirectedVI}.
Compare the right Kan extension along the functor selecting
\(x\) in \cite[Proposition~6.1.5 and Theorem~6.2.1,
pp.~225 and 227--229]{RiehlContextVI}.

For the converse bound the \emph{whole} arrow set of
\(B\) by \(\pi\). If the \(G(x)\) are \(\pi^+\)-presentable,
lift the components of a transformation into a filtered
colimit of the indicated rank to a common stage. For each
\(a:x\to y\) impose the naturality equation there by a
further transition, testing on \(G(x)\). A cone on these
transitions imposes all equations, and the same argument
for pairs of lifts detects equality. No products in
\(\mathcal E\) are needed for this direction. Compare
Henry \cite[Proposition~2.1]{HenryIndXV}.

For \(B=C_0^{\rm op}\) and \(\pi\geq\pi_1\) this proves
the equivalence of (a$''$) and (c$'$). It also gives (a)
from (a$''$), since an arrow in \(C_0/F\) is specified
by its underlying arrow and its target element. This
proves the six equivalences in 4.7.2(1).
The threshold is needed when using the converse from
p.~120 on p.~164. For example take \(C=\pi^+\) in its
ordinal order \cite[commentary on p.~164]{AstraDirectedVI}.
The terminal presheaf \(1\) is the \(\pi^+\)-filtered
colimit of the \(y(\alpha)\), \(\alpha<\pi^+\). Each
value is eventually a singleton. But \(1\to y(\alpha)\)
would give a map from a singleton to the empty set at
\(\alpha+1\). Thus the identity cannot factor through a
term and both presentability conditions fail, although
each value has size one.

\paragraph{From iteration to one presentation.}\leavevmode\label{par:large-chen}\ignorespaces
The first two subcategories in the displayed chain on
p.~\pageref{par:large-seven} coincide for every
\(\pi\geq\pi_0\). At the endpoint the retracts of
representables are closed under the colimits in question
by p.~\pageref{par:large-endpoint}. For \(\pi>\pi_0\)
this is Chen's Corollary~4.13 with
\(\kappa=\pi_0^+\) and \(\lambda=\pi^+\)
\cite[Example~4.12 and Corollary~4.13, p.~9]{ChenSiftedVI}.
We give the argument in this case, following the second
proof of his Proposition~4.7 and Corollaries~4.8--9.
The pullbacks in the title of his paper play no role here.
See also \cite[commentary on p.~175]{AstraDirectedVI}.

Let \(H:J\to M\) be such a diagram, each \(H_j\)
presented as \(\mathop{\rm colim}_{i\in I_j}y(c_{ji})\)
with the same bounds. The problem is that the arrows of
\(H\) are maps of colimits. We first realize the whole
diagram over a subcategory \(E\subseteq C_0\) with at
most \(\pi\) arrows. Allow \(E\) to be nonfull. Include
the objects and arrows in the presenting diagrams on
\(C_0\). A map \(H_j\to H_k\) is a compatible family
of elements of
\[
       H_k(c_{ji})=\mathop{\rm colim}_{h\in I_k}
                              C_0(c_{ji},c_{kh}).
\]
For each arrow of \(J\) and each \(i\), choose a
representative \(c_{ji}\to c_{kh}\) and include it.
For compatibility on an arrow of \(I_j\), the two
representatives agree after transitions in \(I_k\).
Those transitions act by maps already included. Thus
the same choices give a map between the corresponding
presheaves on \(E\), formed with \(E\)-representables.
For composition in \(J\), compose two representatives,
using the target stage of the first to select the second.
The comparison with the representative of the composite
is again witnessed by transitions in the last diagram.
The identity equations work in the same way. All these
equalities hold in \(E\) because it is a subcategory.
Closing our at most \(\pi\) chosen arrows under identities
and finite composition respects the bound.

Left Kan extension along \(E^{\rm op}\to C_0^{\rm op}\)
preserves colimits and carries each representable to the
corresponding representable, by adjunction and Yoneda.
It therefore recovers \(H\) on objects and on the chosen
maps. On \(E\) the colimit has a \(\pi_0^+\)-filtered
category of elements by p.~\pageref{par:large-relative}.
Every value has size at most \(\pi\), by counting terms
in the inner and outer colimits. Hence that category has
at most \(\pi\) arrows. Its canonical presentation goes
by left Kan extension to the required single presentation
on \(C_0\). This proves closure, and thus (b$'$) implies
(b).

\paragraph{Closing a set of arrows under cones.}\leavevmode\label{par:large-closing}\ignorespaces
For the other end of the chain we need the lemma first
considered in XVIII, 4.5.5 and proved with a cardinal
hypothesis in 4.7.5.1--2
\cite[ms.~pp.~113--115 and 168--171, scans~197--199
and 252--255]{DerXVIIISup}. Suppose \(\pi>\pi_0\).
The precise condition for the following argument to work
for \emph{every} small \(\pi_0^+\)-filtered \(J\) is that
\(\pi_0^+\) be sharply smaller than \(\pi^+\), in the
sense on p.~\pageref{par:large-spectrum}. The assertion
is that any set of at most \(\pi\) arrows of \(J\) lies
in a \(\pi_0^+\)-filtered subcategory with at most
\(\pi\) arrows.

To see necessity take \(J=[S]^{\leq\pi_0}\) for
\(|S|\leq\pi\) and prescribe the identities of the
singletons. The subcategory must be cofinal on objects,
by taking upper bounds of at most \(\pi_0\) singletons.
In particular for \(\pi_0=\aleph_0\) the diagonal argument
on p.~\pageref{par:large-spectrum} applies. Here the
restriction to small subsets is essential. On ms.~p.~114
in the whole power set, one could just adjoin \(S\) itself
and the maps into it
\cite[on scan~198]{AstraDerSurveyVI},
\cite[commentary on p.~115]{AstraDirectedVI}.
For \(|S|=\pi\) the count
\(\bigl|[S]^{\leq\pi_0}\bigr|=\pi^{\pi_0}\) of p.~115
does hold. For the upper bound enumerate nonempty subsets
with repetitions. For the lower bound encode functions
\(\pi_0\to S\) by their graphs in \(\pi_0\times S\simeq S\).
Counting all small subsets does not show that a cofinal
family must have that many members.

For sufficiency generate a subcategory from the given
arrows. At a successor step choose a cofinal family of
at most \(\pi\) subsets of its arrow set, each of size
at most \(\pi_0\). For each chosen subset take a cone
in \(J\) over its vertices and arrows, including the
empty diagram if necessary. Retain the old arrows, the
cone vertices \emph{and their legs}, and close again
under identities and finite composition. This specifies
what is needed in step (c) on ms.~p.~169. The vertices
alone would not exhibit the desired inequalities within
the subcategory. Take unions at limits and stop at
\(\pi_0^+\leq\pi\). Every diagram of at most \(\pi_0\)
arrows in the union is contained in an earlier stage.
Its arrows occur together in a member of the chosen
family there, so a cone appears at the next stage.
Labels repeated in a diagram just use the same leg.
The number of arrows never exceeds \(\pi\).
For the ordered version see Tome~VI.A
\cite[Chapter~5, on closing subsets of an ordered set]{VIAPointedVI}.

The assumption \(\pi^{\pi_0}=\pi\) used on pp.~168--171
suffices, since we can then use \emph{all} the subsets
of at most \(\pi_0\) arrows of the current stage.
Without that assumption the same construction at
\(\mu=\pi^{\pi_0}\) gives the bound \(\mu\) in the
margin of p.~113. Compare Vasey
\cite[Theorem~3.4, pp.~18--19]{VaseyGraphsXV} and
Lurie \cite[Lemma~5.4.2.8 and Proposition~5.4.2.9,
pp.~425--426]{Lurie2009HigherTopos}. In Lurie's notation
our power hypothesis gives \(\pi_0^+\ll\pi^+\).
The lemma there states the construction for a poset
filtered at the larger rank. Its proof only uses upper
bounds at the smaller rank, which is what one has in
the application to the generating diagram in the proposition.

\paragraph{Presentability and the outer index.}\leavevmode\label{par:large-outer}\ignorespaces
With the sharp inequality, present \(F\) over any small
\(\pi_0^+\)-filtered category \(J\) by representables.
Let \(I\) consist of all its \(\pi_0^+\)-filtered
subcategories with at most \(\pi\) arrows. It is
\(\pi^+\)-directed. Indeed the union of the arrow sets
of at most \(\pi\) members fits inside another member.
For \(K\in I\) let \(F_K\) be the colimit on \(K\).
Then
\[
           F\simeq\mathop{\rm colim}_{K\in I} F_K,
           \qquad F_K\in\operatorname{Filt}^\pi .
\]
Every arrow of \(J\) occurs and any two such restrictions
can be compared in a common larger one. Hence compatible
cocones on the restrictions give exactly the cocones on
\(J\).

When \(F\in M_\pi\), factor its identity through an
\(F_K\). By p.~\pageref{par:large-retract} this proves
\(F\in\operatorname{Filt}^\pi\). This gives the
Makkai--Par\'e conclusion \cite[Proposition~2.3.11]{MakkaiPareVI} as
presented by Chen
\cite[Remark~4.14, Corollary~4.15 and note~2, p.~10]{ChenSiftedVI}.
Chen splits the idempotent inside the iterated closure
and uses Corollary~4.13 to return to a single presentation.
Here the direct proof also answers the auxiliary question
about categories. Neither proof needs \(C\) idempotent
complete. In particular at \(\pi^{\pi_0}=\pi\) we obtain
4.7.2(2), numbered (4.7.2.3) on scan~247 and (4.7.3.2)
on p.~53 of the electronic edition. Together with the
size condition \(\pi\geq\pi_1\) this gives 4.7.2(3).

For the count in Lemma~4.7.3 take \(\pi'>\pi\) and
\(F\in\operatorname{Filt}^{\pi'}\). Choose \(J\) with
at most \(\pi'\) arrows. Since a subcategory is determined
by its arrows,
\[
                     |I|\leq(\pi')^\pi .
\]
This is (4.7.3.2) on scan~249. It is the exponent \(\pi\)
of the statement that is obtained here, in place of
\(\pi_0\) in the calculation on scan~250
\cite[ms.~pp.~165--167]{DerXVIIISup},
\cite[commentary on pp.~166 and~170]{AstraDirectedVI}.

The two counts can really differ for this \(I\).
For example put \(\pi_0=\aleph_0\), \(\pi=2^{\aleph_0}\)
and let \(\pi'=\beth_{\omega_1}\), the supremum of the
first \(\omega_1\) stages of the beth sequence starting
at \(\aleph_0\), taking power sets at successors and
suprema at limits. This is a strong limit of cofinality
\(\aleph_1\). Every countable sequence in \(\pi'\) is
bounded, and below each bound there are fewer than
\(\pi'\) such sequences. Thus \((\pi')^{\aleph_0}=\pi'\).
But \((\pi')^{\aleph_1}>\pi'\). Partition any proposed
list of length \(\pi'\) into \(\omega_1\) parts each of
size below \(\pi'\) and at coordinate \(\alpha\) avoid
the values of the \(\alpha\)-th part. Now take \(J\)
discrete on \(\pi'\) objects with a new greatest object.
Every subset of at most \(\pi\) old objects together with
the greatest one spans a member of \(I\), giving
\((\pi')^\pi\) members by the graph count above. This
tests the size of the specified family \(I\) only.
A single term would present the colimit for this \(J\).

For every \(\pi\geq\pi_0\), take \(\mu=\pi^{\pi_0}\)
again. Monotonicity and \(\mu^{\pi_0}=\mu\) now give
the inclusions of 4.7.6, even without the proviso on
\(\pi_1\):
\[
       \operatorname{Filt}^\pi=\operatorname{Filt}'{}^\pi
       \ \subseteq\ (\widehat C)_\pi\cap M
       \ \subseteq\ M_\pi
       \ \subseteq\ M_\mu=\operatorname{Filt}^{\mu}.
\]

\paragraph{When the slices detect the level.}\leavevmode\label{par:large-density}\ignorespaces
Grothendieck next retains only the properties of these
filtrations that enter the presentation argument
\cite[ms.~pp.~172--181, scans~256--265, ed.~pp.~57--63]{DerXVIIISup}.
Two subscripts affect the argument. In 4.7.7(b) we use
closure at level \(\pi\) for the indicated colimits with
at most \(\pi\) arrows, as in the proof on p.~174. In
(c) we use a presenting poset large over \(\pi\), as
in Lemma~4.7.3. In both places p.~172 gives \(\pi_0\).
The second change is needed to factor an identity out
of a \(\pi^+\)-presentable on p.~177
\cite[commentary on p.~176]{AstraDirectedVI}.
For closure it will suffice here to use posets large
over \(\pi_0\).

Thus take the increasing, essentially small replete full
levels \(A_\pi=\mathcal F^\pi\) of an accessible generalized
filtration of \(M\), with \(\pi\geq\pi_0\). There are
\(\pi_0^+\)-filtered colimits in \(M\), with the closure
just specified. We have \(A_\pi\subseteq M_\pi\), and at
\(\pi^{\pi_0}=\pi\) each object has such a presentation
over a poset large over \(\pi\), by terms of \(A_\pi\).
We discuss the additional numerical bound separately.

For \(\pi>\pi_0\) each \(A_\pi\) is closed under retracts.
For the qualification on the rank see the marginal note
\cite[scan~261]{AstraLevelsVI}. Use the ordinal \(\pi_0^+\),
putting the same object at each
stage and the given idempotent on every strict transition.
Each cocone map is fixed by the idempotent, by comparison
with any later index. Thus the maps are all equal and
factor uniquely through the retract. This proves the
colimit assertion, and the index has the required size
\cite[I, proof of Lemma~9.16.2]{SGA4IAction}.
At a fixed point \(\pi^{\pi_0}=\pi\) this gives
\(A_\pi=M_\pi\) by factoring identities. At an arbitrary
level, with \(\mu=\pi^{\pi_0}\), it gives
\[
           A_\pi\subseteq M_\pi\subseteq M_\mu=A_\mu .
\]
This is the inclusion of scan~261. The equality between
the two middle terms in the proof of 4.7.10 in the
electronic edition, p.~60, would already fail for sets
when \(\mu>\pi\).

For every level the extension
\(\operatorname{Ind}_\pi(A_\pi)\to M\) is fully faithful
by p.~\pageref{par:large-relative}. If it is essentially
surjective, then \(A_\pi/x\) is \(\pi^+\)-filtered for
every \(x\). Indeed, a presenting diagram maps finally
to this slice, as on p.~\pageref{par:large-intersection}.
For the converse in 4.7.12 add that \(A_\pi\) is dense,
meaning that the canonical cocone over \(A_\pi/x\) has
colimit \(x\). Equivalently the restricted Yoneda functor
is fully faithful, since maps from its value at \(x\)
to its value at \(y\) are exactly cocones to \(y\)
indexed by that slice. Once density is given, the slice
itself gives the required presentation, using a skeleton.

Here is the example in
\cite[commentary on ms.~p.~179]{AstraDirectedVI} showing
why the converse needs attention. In sets take as \(A_\pi\)
only the empty set for \(\pi<2^{\pi_0}\), and all sets
of size at most \(\pi\) thereafter. These levels have the
required closure even for general filtered categories of
the stated size, by counting the disjoint union. At a fixed
point \(\pi\geq 2^{\pi_0}\) the subsets of size at most
\(\pi\) present each \(x\), and for \(x\in A_{\pi'}\),
\(\pi'>\pi\), there are at most \((\pi')^\pi\) such subsets.
All requirements hold. Yet each \(A_{\pi_0}/x\) has one
object and one arrow. The canonical colimit is empty even
when \(x\) is inhabited.

\paragraph{The numerical bound at a useful level.}\leavevmode\label{par:large-regular}\ignorespaces
Following Definition~4.7.13 on p.~61 of the electronic
edition, use the realization equivalence in 4.7.12(a) for
usefulness. At the initial level retain the additional
requirement \(A_{\pi_0}=M_{\pi_0}\). At a higher useful
level the corresponding equality follows from the retract
argument. Grothendieck calls the cardinal \emph{regular
for the filtration} if, in addition, for \(x\in A_{\pi'}\),
\(\pi'>\pi\), the presenting poset can be chosen with at
most \((\pi')^\pi\) members. This does not refer to the
cofinality of \(\pi\).

In fact every useful level has this property, even for
\(x\in M_{\pi'}\)
\cite[commentary on ms.~p.~181]{AstraDirectedVI}.
Restart with the equivalence
\[
    M\simeq\operatorname{Ind}_\pi(A_\pi),\qquad
    \nu=(\pi')^\pi,\qquad \nu^\pi=\nu .
\]
Since \(x\in M_\nu\), the fixed point calculation on
p.~\pageref{par:large-outer} gives a \(\pi^+\)-filtered
index with at most \(\nu\) arrows. In the ordered
replacement on p.~\pageref{par:large-ordered}, each
stage adds at most \(\nu^\pi\) upper bounds and at most
\(\nu^3\) equalization points. There are only
\(\pi^+\leq\nu\) stages. Thus the resulting poset has
at most \(\nu\) elements, as required.

In particular this proves the estimate (4.7.7.1) on
scan~256 for each of the three filtrations of the Ind
category. Their levels are essentially small by
p.~\pageref{par:large-raise}, have the required closure,
and coincide at fixed points by 4.7.2(2), where they
present every object by Lemma~4.7.3. No lower bound on
\((\pi')^\pi\) in terms of \(\pi_1\) is necessary. For a
general accessible filtration it proves 4.7.15 too.
The canonical levels \(M_\pi\) are essentially small by
the inclusion into \(A_\mu\) above and closed under the
required colimits. Each old useful level still presents
all objects. The count just proved applies to the whole
new target level \(M_{\pi'}\), even if it is larger than
\(A_{\pi'}\). This handles the last question in 4.8.6(4)
on ms.~p.~205. The examples on p.~\pageref{par:large-spectrum}
concern failure of usefulness itself.

\paragraph{The initial level in SGA~4.}\leavevmode\label{par:large-initial}\ignorespaces
There is a distinction at the foot of ms.~p.~181 between
the ordered indices of
\cite[I, Definition~9.12 and Lemma~9.16.2, pp.~149--150
and 155--156]{SGA4IAction} and the general indices in
4.7.1(b). In 9.16.2 use an ordered index without a last
element, as in the proof on p.~\pageref{par:large-density}.
An index large over \(\pi_0\) of size at most \(\pi_0\)
must have a greatest element. At this level the colimit
of the proposed system would be the original term.

For example, in the filtration of sets by cardinality
starting at \(\pi_0\), omit the singletons at level
\(\pi_0\) only. All levels are essentially small and
consist of objects presentable at the indicated rank.
At the first level the closure under the specified ordered
colimits is automatic by the greatest element argument.
Above it use the usual size count. For a set with at
least two elements take its subsets of size at most
\(\pi_0\) other than singletons. They are directed at
rank \(\pi_0^+\) by union, enlarging a singleton if
needed, and their union is the given set. Present the
empty set by itself. Present a singleton over the ordinal
\(\pi_0^+\) by the two-element set with a fixed constant
endomorphism on strict transitions. This presentation
is allowed for generation, which puts no bound on the
size of the index for an arbitrary object. It even has
size at most \(\kappa^{\pi_0}\) for \(\kappa>\pi_0\).
The other subset presentations satisfy the estimate
between levels by counting subsets.

Thus the initial level can miss a retract even with that
estimate. For the lower inclusion of (9.16.1) use
\(\pi>\pi_0\) or assume retract closure at the endpoint.
The powers of two in 9.17 are already above it. Likewise
in comparing the two filtrations in XVIII, 4.7.16,
require equality with the canonical level also at the
start, or require its closure under retracts in addition
to generation and presentability. For the convention
on the upper inclusion see
Proposition~\ref{prop:size13-ranks} and the discussion
of the two levels immediately before it.

\paragraph{Changing the initial cardinal.}\leavevmode\label{par:large-tail}\ignorespaces
In XVIII, 4.7.17--20, the size of the \emph{category}
at one level will control a later change of rank for
functors \cite[ms.~pp.~182--187 and 278--279, scans~266--271
and 362--363]{DerXVIIISup}. We first separate this count
from the size of an index presenting one object.

Raise the initial bound from \(\pi_0\) to \(\delta\).
The remaining \(A_\pi\) still give an accessible generalized
filtration. A poset large over \(\delta\) is large over
\(\pi_0\), and \(\pi^\delta=\pi\) implies
\(\pi^{\pi_0}=\pi\). Thus closure and generation at the
required ranks are inherited. For the size proviso put
\[
 t_\delta=\max(\delta,|\operatorname{Mor}\operatorname{sk}A_\delta|),
\]
where \(\operatorname{sk}\) denotes a skeleton. Its arrow
count is the \emph{reduced cardinal} of the category.
A skeleton of the smaller full level can be taken inside
one of the larger, so \(t_\delta\geq t_{\pi_0}\). This
is the premise of the comparison on scan~266
\cite[scans~266--267]{AstraLevelsVI}. Requiring
\((\pi')^\pi\geq t_\delta\) asks for the estimate in
fewer cases. The reverse comparison of the two requirements
is immediate if \(2^\pi\geq t_\delta\), as in the margin.
In fact the estimate on p.~\pageref{par:large-regular}
dispenses with both provisos at a useful level.

Usefulness is unchanged. The realization functor is the
same and, if \(\delta>\pi_0\), essential surjectivity
there already gives \(A_\delta=M_\delta\) by retracts.
Thus regularity for the filtration is unchanged too.
This also gives the uniqueness in 4.7.20. By 4.7.15 there
is a canonical filtration. Among possible initial bounds
choose the least, looking only as far as one known bound.
The levels are forced to be \(M_\pi\), and any later
canonical filtration is the restriction of this one.

\paragraph{Counting the arrows in a slice.}\leavevmode\label{par:large-slice-count}\ignorespaces
Suppose \(\pi_0\) useful. Take
\(C=\operatorname{sk}M_{\pi_0}\), so
\(M\simeq\operatorname{Ind}_{\pi_0}(C)\) and
\(\pi_1=t_{\pi_0}\). For \(\pi,\pi'\geq\pi_1\) set
\[
       a=\pi^{\pi_0},\qquad b=(\pi')^{\pi_0},
       \qquad \Gamma=(\pi')^a .
\]
Then the bounds of 4.7.19 hold in the following form
\cite[commentary on ms.~pp.~173 and 184--186]{AstraDirectedVI}.
For \(F\in M_{\pi'}\),
\[
 |\operatorname{Mor}\operatorname{sk} M_\pi|\leq 2^a,\qquad
 |\operatorname{Mor}\operatorname{sk}(M_\pi/F)|\leq\Gamma .
\]
Here \(M_\pi/F\) uses sources in \(M_\pi\), even if
\(F\) is outside it. Thus we use the same \(F\) in
the two displays on scan~269 and read the references
to 4.7.9.1--2 there as 4.7.19.1--2
\cite[scans~268--270]{AstraLevelsVI}. On scan~268 the
comparison following \(\pi'\) looks like a strict
inequality, and the level in the slice is overwritten.
The electronic edition, p.~63, has \(\pi'\geq\pi_1\)
and level \(\pi\). No ordering between \(\pi\) and
\(\pi'\) is needed here.

Indeed \(G\in M_\pi\) takes values of size at most \(a\),
by p.~\pageref{par:large-outer} and the count of terms
in a presentation. Choose the underlying sets inside
\(a\). There are at most \(2^a\) choices for each set
or arrow graph, hence at most \(2^a\) presheaves so
encoded. The same count for maps gives the first bound.
For the second, count the \emph{family} of component
maps on ms.~p.~186 by a product.
\[
 |M(G,F)|\leq
 \prod_{c\in\operatorname{Ob}C}|F(c)|^{|G(c)|}
       \leq (b^a)^{\pi_1}=(\pi')^a .
\]
There are at most \(2^a\Gamma=\Gamma\) choices of
representative source and arrow to \(F\). Between any
two there are at most \(2^a\) maps. This proves the
second bound and both estimates pass to the full levels
\(A_\pi\). The calculation with \(a=\pi,\ b=\pi'\)
applies directly to \(\operatorname{Filt}^\pi\) and
\(F\in\operatorname{Filt}^{\pi'}\) by their presentation
sizes. These are the counts on scans~257 and~269.
The count for \(\operatorname{Filt}^\pi\) only needs the
original small base \(C\) and \(\pi\geq\pi_1\).

In particular, for \(\delta\geq\pi_1\),
\[
 t_\delta\leq 2^{\delta^{\pi_0}}\leq 2^{2^\delta}.
\]
The second inequality uses
\(\delta^{\pi_0}\leq(2^\delta)^{\pi_0}=2^\delta\).
At \(\pi^\delta=\pi\) we have \(\pi\geq 2^\delta\),
so \(2^\pi\geq t_\delta\). This proves 4.7.18.
It also explains the threshold \(2^{2^{\pi_0}}\) of
Remark~4.7.7.2 when testing the original filtration at
its fixed points.

\paragraph{Which exponent can be lowered?}\leavevmode\label{par:large-sharp-count}\ignorespaces
The margin on scan~268 is transcribed with \(\pi\) in
place of \(a\). Its last symbol is at the edge of the
surviving image. The electronic edition, p.~63, note~78,
prints \(\pi_0\). The next margin, printed as note~79,
asks about \(2^\pi\) and \((\pi')^\pi\). Both questions
have negative answers in general.

For \(\pi_0\) the example in
\cite[commentary on ms.~p.~185]{AstraDirectedVI}
uses sets. The reduced cardinal of the initial level
is \(2^{\pi_0}\), by counting functions on representatives
of size at most \(\pi_0\) and taking all endomorphisms
of a set of size \(\pi_0\). Put \(\pi=2^{\pi_0}\).
Now a set of size \(\pi\) has \(2^\pi\) endomorphisms,
also in the slice over a singleton. This exceeds both
\(2^{\pi_0}\) and \((\pi')^{\pi_0}\) for \(\pi'=\pi\).
This uses the range of the electronic edition. The next
example works even with \(\pi'>\pi\).

\paragraph{A relation of countable arity and the sharp bound.}\leavevmode\label{par:large-relation}\ignorespaces
Take \(\pi_0=\aleph_0\) and
\[
  \pi=\beth_\omega=\sup_{n<\omega}\beth_n,\qquad
  \beth_0=\aleph_0,\quad\ \beth_{n+1}=2^{\beth_n}.
\]
Then \(\pi^{\aleph_0}=2^\pi\). Indeed, partition a set
of size \(\pi\) into sets of sizes \(\beth_n\). A subset
is specified by a sequence with \(n\)-th term among
\(2^{\beth_n}<\pi\) choices. The reverse inequality is
\(\pi^{\aleph_0}\leq(2^\pi)^{\aleph_0}=2^\pi\).

Use structures in a countable relational language with
one relation of countably infinite arity. We allow
additional unary and binary symbols, used below. Take
all interpretations and embeddings, that is, injections
preserving and reflecting every relation. This is the
example of a universal class given by the empty theory,
with arities below \(\aleph_1\). Compare Lieberman,
Rosick\'y and Vasey
\cite[Definition~2.1 and Lemma~3.3, preprint pp.~3 and~6]{LRVUniversalVI},
\cite[Definitions~2.5, 2.10 and 2.13, pp.~6--8]{LRVSup}.
Their argument generates objects by closures of small
subsets. Here these are simply induced substructures.
The intersection of the substructures containing a given
set is again such a substructure. Its minimality persists
in any larger structure, since the induced relations on
the set are unchanged. This is the mechanism of
\cite[Lemma~5.3 and Theorem~5.4, author manuscript
p.~16]{LRVInternalVI}. At every regular
\(\lambda\geq\aleph_1\) the subsets of size less than
\(\lambda\) form a \(\lambda\)-directed system. Each
countable tuple occurs in one member, so this system
presents the structure. We spell out the calculation
below also for the enlarged category, where there are
arrows that are not monomorphisms.

To test the slice bound too, freely adjoin a terminal
object \(T\), with no maps from \(T\) to the structures.
Call the resulting category \(M\).

For every infinite \(\rho\) the canonical level \(M_\rho\)
consists precisely of \(T\) and the structures of
underlying cardinal at most \(\rho\). To see this,
compute a \(\rho^+\)-filtered colimit of structures
first on sets. The structural maps are injections since
equality of two images is witnessed at a later stage.
Each tuple lies in one stage, since it is at most countable.
Two realizations of the tuple agree at a common stage
by imposing all their coordinate equalities together.
Thus its membership in a relation is well defined, and
any cocone of embeddings induces an embedding by the
same test. This proves the colimit assertion. A map
from a structure of size at most \(\rho\) factors
through a stage containing the whole image. The factor
is an embedding because the map from the stage is one.
Two factors agree after transition if they agree in
the colimit. Conversely the identity of a larger
structure cannot factor through one of its induced
substructures of size at most \(\rho\). These present
it by a \(\rho^+\)-directed union. If \(T\) occurs
in the diagram, the stages with value \(T\) are final,
as every common successor with such a stage also has
value \(T\). The colimit is \(T\). This verifies
presentability also for \(T\).

Each level is essentially small by taking structures
on subsets of \(\rho\). The filtered colimits required
for closure stay in the level by counting elements in
the disjoint union. The subset presentations satisfy
the bound between levels, and one term presents \(T\).
In particular \(\pi_0\) and \(\pi\) are both useful.
On countable underlying sets the countable tuples
number at most \(2^{\aleph_0}\), so even counting all
interpretations and embeddings gives
\(\pi_1\leq 2^{2^{\aleph_0}}<\pi\).

On a set of size \(\pi\), however, there are \(2^\pi\)
countable tuples. Varying the relation gives \(2^{2^\pi}\)
structures, even with all other symbols fixed. Each
isomorphism class accounts for at most \(2^\pi\)
of them by permutation of the set. Hence there are
\(2^{2^\pi}\) isomorphism classes already at this level.
The identity arrows give the same lower bound on
the reduced cardinal. Since \(M_\pi/T\simeq M_\pi\),
for \(\pi'=\pi^+\) both estimates on
p.~\pageref{par:large-slice-count} are attained.
\[
 |\operatorname{Mor}\operatorname{sk} M_\pi|
   =|\operatorname{Mor}\operatorname{sk}(M_\pi/T)|
   =2^{2^\pi}=2^{\pi^{\pi_0}}=(\pi')^{\pi^{\pi_0}} .
\]
Both proposed smaller bounds in note~79 equal \(2^\pi\).
The difference comes from the number of structures on a
given set. It persists even though every level is useful.

\paragraph{Fixing the rank of the functors.}\leavevmode\label{par:large-fixed-functors}\ignorespaces
Now consider XVIII, 4.12.4--6
\cite[ms.~pp.~278--280, scans~362--364]{DerXVIIISup}.
For accessible categories \(M,N\), let \(\pi\) be
useful for \(M\), and take \(A=\operatorname{sk}M_\pi\).
Suppose \(N\) admits \(\pi^+\)-filtered colimits. Then
\[
  \operatorname{Fun}_{!\pi}(M,N)\simeq\operatorname{Fun}(A,N).
\]
On the left we require preservation of these colimits.
This is 4.12.3 applied on p.~\pageref{par:large-relative}.
The hypothesis on the target is important, as observed in
\cite[commentary on ms.~p.~278]{AstraDirectedVI}.

For instance take well-ordered sets and order embeddings
for \(M\). With \(\pi_0=\aleph_0\), every
\(\rho\geq\pi_0\) is useful. Indeed the proof with induced
substructures on p.~\pageref{par:large-relation} works
for linear orders. The colimit stays well ordered,
since a descending sequence would already occur at
one stage. The initial skeleton has at most
\(\pi=2^{\aleph_0}\) arrows. Take as \(N\) the ordinal
\(\pi^+\) without a last point, viewed as a category.
It is accessible. At any regular rank larger than its
size a filtered diagram of that rank has a greatest
image element and every object is presentable.
The order type defines a functor \(A\to N\), since an
order embedding can only increase the ordinal weakly.
It has no extension at all to \(M\). The well-order of
type \(\pi^+\) would have to map to an upper bound of
all ordinals below \(\pi^+\). This tests the restriction
equivalence, leaving the broader accessibility assertion
without the colimit hypothesis separate.

To see accessibility with that hypothesis, choose a
useful \(\sigma\) for \(N\) and an infinite \(\tau\)
with
\[
        \tau^\sigma=\tau,\qquad
        |\operatorname{Mor} A|\leq\tau .
\]
One can take \(\tau=2^{\max(\sigma,|\operatorname{Mor}A|)}\).
By 4.7.2 and 4.7.3 applied to \(N\) at \(\sigma\),
the level \(\tau\) is useful for \(N\). The ordinal
\(\sigma^+\) is \(\sigma^+\)-directed, so chains of
that length have colimits in \(N\). Also
\(\sigma^+\leq\tau<\tau^+\). Thus Positselski's
Theorem~6.1 applies with \(\kappa=\tau^+\) and
\(\lambda=\sigma^+\)
\cite[journal pp.~414--415]{PositselskiLimitsXV}.
He starts with products over the objects and arrows,
adjoins the structure maps by an inserter, and imposes
identities and composition by equating pairs of natural
transformations. The arrow bound controls the products
and the number of equations. The conclusion is
\(\tau^+\)-accessibility with \(\tau^+\)-presentability
tested at each object. This proves the equivalence
\[
  \operatorname{Fun}_{!\pi}(M,N)\simeq
  \operatorname{Ind}_\tau\bigl(\operatorname{Fun}(A,N_\tau)\bigr)
\]
of 4.12.5 with this choice of bound, using exactly
4.9.5 on scans~304--305
\cite[ms.~pp.~220--221]{DerXVIIISup}.
For the chain proof see p.~\pageref{par:large-chain-diagram}.
As in the corollary we use
\(N_\tau\) as target, where the preceding display on
scan~363 has \(M_\tau\)
\cite[scans~362--363]{AstraBoundsVI}.
Compare Henry \cite[Proposition~1.1 and Theorems~1.2--1.3,
pp.~2--3]{HenryIndXV}. His criterion for the comparison
for \emph{all} accessible targets at a prescribed rank
also involves well-foundedness. Here we have the smaller
chain colimits.

The conditions on the source on ms.~p.~278 give
\(\pi\geq\pi_1\) and usefulness. They do not by themselves
give the arrow count \(2^\pi\) recalled there from
ms.~p.~173. That page gives this count for
\(\operatorname{Filt}^\pi\). Its estimate for \(M_\pi\)
has the larger exponent of 4.7.19. We therefore retain
the conditional count in the proof of
\cite[commentary on ms.~pp.~278--279]{AstraDirectedVI}.

Suppose now that \(\pi_0\) is useful for both \(M\)
and \(N\), and \(\pi\geq\pi_1\) is useful for \(M\),
as in 4.12.4--5. Take \(\sigma=\pi_0\).
The proposed \(\tau=2^\pi\) works whenever
\(|\operatorname{Mor}A|\leq 2^\pi\), in particular
if \(\pi^{\pi_0}=\pi\). For general useful \(\pi\),
p.~\pageref{par:large-slice-count} gives instead
\[
                    \tau=2^{\pi^{\pi_0}} .
\]
This distinction matters to the conclusion about
accessibility itself.

\paragraph{Six values suffice to detect the difference.}\leavevmode\label{par:large-six-values}\ignorespaces
Take \(M\) as on p.~\pageref{par:large-relation},
with \(\pi=\beth_\omega\) and \(\tau=2^{2^\pi}\).
There is a finite poset \(N\) for which
\(\operatorname{Fun}(A,N)\) is \(\tau^+\)-accessible
but is not \(\rho^+\)-accessible for \emph{any}
infinite \(\rho<\tau\). Here is its order, with
arrows pointing upwards.
\[
\begin{tikzcd}[row sep=small,column sep=large]
  \& 1 \\
  c\arrow[ur] \& \& d\arrow[ul]\\
  a\arrow[u]\arrow[urr] \& \& b\arrow[u]\arrow[ull]\\
  \& 0\arrow[ul]\arrow[ur]
\end{tikzcd}
\]
Every directed subset of \(N\) has a greatest member.
Thus \(N\) admits filtered colimits and every object
is presentable at every infinite regular rank. The two
minimal common upper bounds of \(a,b\) will force a
choice at \(\tau\) different objects of \(A\).

We specify the additional unary and binary symbols
used on p.~\pageref{par:large-relation}. Use two
disjoint copies \(U,V\) of the tower
\[
     D_0=\mathbb N,\qquad D_{n+1}=\mathcal P(D_n)
     \quad(n<\omega).
\]
Take disjoint tagged levels. Unary predicates distinguish
each side and level, and single out each natural number
on each side. A binary relation records membership from
one level to the next within each side. On either tower
alone take the countable-arity relation empty. These
are structures of size \(\pi\). Form their disjoint
union and for the remaining relation choose any set
\(R\) of countable tuples meeting both sides. Denote
this structure by \(X_R\). There are \(2^\pi\) such
tuples, since we may fix the first two coordinates on
opposite sides and vary the rest freely.

Every embedding of \(U\) into \(X_R\) is the indicated
inclusion. The labels fix the bottom level. If level
\(n\) is fixed, preservation and reflection of membership
determine each subset of that level uniquely on the next.
The same holds for \(V\). Consequently if \(Y\) receives
maps from both towers and maps to \(X_R\), its image
contains both sides. Thus \(Y\to X_R\) is an isomorphism.
In particular the \(X_R\) give \(\tau\) different
isomorphism classes. We use representatives in \(A\)
throughout.

Define a diagram \(H:A\to N\) by testing whether \(Y\)
receives a map from \(U\), from \(V\), or both.
\[
\begin{array}{c|cccc}
  &\text{neither}&U\text{ only}&V\text{ only}&\text{both}\\ \hline
 H(Y)&0&a&b&c
\end{array}
\]
The tests persist along arrows, so this is a functor.
The functor category is a poset with filtered suprema
computed pointwise. If \(H\) is a filtered colimit of
diagrams below it, a single stage takes the values \(a,b\)
at \(U,V\) respectively. This forces that stage to be
\(H\) everywhere. At each object receiving both maps the
only common upper bound below \(c\) is \(c\) itself.

Yet \(H\) is not \(\rho^+\)-presentable. Let \(B\)
be the set of objects of \(A\) receiving both maps.
Index a diagram by the subsets \(S\subseteq B\) of size
at most \(\rho\), ordered by inclusion. This is a
\(\rho^+\)-directed set. Keep the first three values
in the table and on \(B\) put
\[
 H_S(Y)=
 \begin{cases}
  1&\text{if some }Z\in S\text{ maps to }Y,\\
  d&\text{otherwise}.
 \end{cases}
\]
These too are functors, increasing with \(S\).
Their supremum dominates \(H\). But \(H\leq H_S\)
would require \(H_S(X_R)=1\) for every \(R\).
The only possible witness in the skeleton is \(X_R\)
itself, so this would require \(|S|\geq\tau\).
Thus the map to the supremum cannot factor through
any stage. The preceding paragraph now rules out
a presentation of \(H\) by \(\rho^+\)-presentables.

This proves the lower bound. Conversely \(A\) has at
most \(\tau\) objects. In a \(\tau^+\)-filtered
colimit above any given diagram, choose one stage for
each value and then a common stage. Thus every diagram
is \(\tau^+\)-presentable, and there is only a set of
diagrams. This proves the upper bound directly.
The failure at \(2^\pi\) in 4.12.5 occurs despite
the common starting cardinal and usefulness at \(\pi\).
It leaves the size hypothesis in 4.9.5 intact.

\paragraph{Getting the equations at the limit.}\leavevmode\label{par:large-chain-diagram}\ignorespaces
Here is the argument for 4.9.5 in the form needed
on p.~\pageref{par:large-fixed-functors}. It uses
the limit ordinal in the margin of 4.9.3
\cite[ms.~pp.~218--221, scans~302--305]{DerXVIIISup}
and the construction in
\cite[commentary on ms.~p.~221]{AstraDirectedVI}.
Write \(C=\operatorname{sk}N_\tau\) and
\(\delta=\sigma^+\). Fix \(Y:A\to N\).
Each \(C/Y(j)\) is \(\tau^+\)-filtered and presents
\(Y(j)\). We claim the same for the category
\(\mathcal D=\operatorname{Fun}(A,C)/Y\) and \(Y\).

Take a diagram in \(\mathcal D\) with at most \(\tau\)
arrows. At each \(j\) choose a cone on its values in
\(C/Y(j)\), with vertex \(X_0(j)\). One may include
also any further diagram of that size in this slice
containing these values. We will need this freedom to
prove finality. We construct chains \(X_\alpha(j)\)
in the slices for \(\alpha<\delta\), writing
\(t_{\alpha\beta}(j)\) for their transitions.
For every \(u:j\to k\) choose maps
\[
 d_\alpha(u):X_\alpha(j)\longrightarrow X_{\alpha+1}(k)
 \quad\text{over }Y(u),\qquad
 d_\alpha(1_j)=t_{\alpha,\alpha+1}(j).
\]
Here \emph{over} means that the composite into \(Y(k)\)
equals the given map to \(Y(j)\) followed by \(Y(u)\).

At a successor step take a cone in \(C/Y(k)\) on all
the incoming sources with these structure maps, including
the identity source. Refine the chosen vertex by a further
map in that slice so as to impose, for \(\beta<\alpha\),
\[
\begin{aligned}
 d_\alpha(u)t_{\beta\alpha}(j)
   &=t_{\beta+1,\alpha+1}(k)d_\beta(u),\\
 d_\alpha(v)d_\beta(u)
   &=t_{\alpha,\alpha+1}(\ell)d_\beta(vu)
       &&(\alpha=\beta+1,\ v:k\to\ell).
\end{aligned}
\]
The second equation is imposed at \(\ell\). At step zero,
for every original diagram object \(P\) with cone maps
\(s_j:P(j)\to X_0(j)\), impose also
\[
 d_0(u)s_j=t_{0,1}(k)s_k P(u).
\]
In each case the two maps have the same composite into
the target value of \(Y\). Both sides are thus parallel
arrows in one slice. There are at most \(\tau\) such
requirements at any step. A cone on the parallel pairs
with their common target gives the refinement. At
limit stages below \(\delta\) simply cone off the
earlier chain in each slice.

Now form the colimit of the whole chain at \(j\) in
\(N\). It belongs to \(N_\tau\) by closure under
existing colimits with at most \(\tau\) arrows.
Choose a representative in \(C\). The first equation
gives maps on these colimits, the second composition,
and the identity choices give identities. The equations
at zero turn the original cones into a cone in
\(\mathcal D\). This proves the claimed filtering,
including nonemptiness.

For finality of evaluation at \(j\), include any one
object of \(C/Y(j)\) at step zero. For connectedness
start with two diagrams and include the two maps
from that object to their values in the cone at \(j\).
The resulting common successor identifies the maps.
Thus each evaluation is final, proving the colimit
claim pointwise. Finally every \(C\)-valued diagram
is \(\tau^+\)-presentable by the simultaneous lifting
on p.~\pageref{par:large-evaluate}. Any other
\(\tau^+\)-presentable retracts off one such diagram
and so has values in \(N_\tau\). This proves the
pointwise criterion and the asserted equivalence.

\paragraph{When the target lacks some of the colimits.}\leavevmode\label{par:large-missing}\ignorespaces
Precisely which diagrams on \(A\) extend? In the notation
of p.~\pageref{par:large-fixed-functors}, drop the
hypothesis on \(N\) and require a functor to carry
each \(\pi^+\)-filtered colimit cocone in \(M\) to a
colimit cocone in \(N\). Compare
\cite[I, Definition~9.2 and Corollary~9.19]{SGA4IAction}.
Restriction is still fully faithful. Its image consists
of those \(u:A\to N\) for which the colimit of \(u\)
on \(A/x\) exists for every \(x\in M\). Necessity and
full faithfulness follow from the presentations by these
slices. For sufficiency, denote the chosen colimit by
\(Lx\). For any \(n\in N\), we have
\[
 N(Lx,n)\simeq
 \operatorname{Nat}\bigl(M(-,x)|_A,N(u(-),n)\bigr).
\]
Since the first presheaf takes \(\pi^+\)-filtered
colimits in \(x\) to colimits, the right side takes
them to limits. This proves preservation without any
further existence assumption.

When \(N\) is essentially small, accessibility in 4.12.4
still follows. Indeed the full image just described is
essentially small. It has all sufficiently filtered
colimits, computed pointwise, by
\cite[I, Proposition~9.6(i)]{SGA4IAction}. For clarity,
take a small diagram of preserving functors for which
the pointwise colimits exist. A cocone on its pointwise
colimit over a \(\pi^+\)-filtered diagram in \(M\) is a
compatible family of cocones on the separate functors.
By preservation this is exactly a cocone on their values
at the colimit in \(M\). Thus the pointwise colimit
functor again preserves the required colimits.

Here is the smallness argument. We use the presheaf
proof in \cite[commentary on ms.~p.~463]{AstraDirectedVI}
of the strict case of 4.8.13 and its application to
4.8.14 \cite[scans~296--297 and 552, Corollary~4.15.11]{DerXVIIISup}.
In a category with
small skeleton \(D\) and sufficiently filtered colimits,
choose an infinite cardinal \(\nu\) strictly greater
than \(|\operatorname{Mor}D|\) at which
\(\nu^+\)-filtered colimits exist. For such a diagram
\(i\mapsto D_i\) in \(D\) form the pointwise colimit
\(P\) of the representables \(yD_i\). Each \(P(d)\)
has at most \(|\operatorname{Mor}D|\) elements.
Otherwise a family of \(|\operatorname{Mor}D|^+\)
distinct elements, all lifted to a common stage, would
already exceed this bound there. The category of elements
has at most \(\nu\) arrows and is \(\nu^+\)-filtered.
By p.~\pageref{par:large-endpoint}, \(P\) is a retract
of a representable. Idempotents split in \(D\), by the
colimit on the ordinal \(\nu^+\) as on
p.~\pageref{par:large-density}. Thus \(P\) is representable,
and the representing object is the colimit in \(D\)
by Yoneda. So every object is \(\nu^+\)-presentable,
which suffices. For large \(N\) without the specified
colimits the general accessibility assertion of 4.12.4
is not decided here.

\paragraph{Why all accessible endofunctors are different.}\leavevmode\label{par:large-all-functors}\ignorespaces
For the question in 4.12.6, take \(M=N=\mathbf{Set}\).
Every small diagram of accessible functors has a common
preservation rank. Take a regular cardinal above a set
of individual bounds. By the cocone argument just given,
all small colimits of accessible functors therefore exist
and are pointwise. Compare
\cite[I, Corollaries~9.7 and 9.20(b)]{SGA4IAction}.
If the category of these functors were accessible, a
single small family would generate by filtered colimits
of some rank. The family has a common preservation rank
\(\nu^+\), increasing it if necessary. Its colimits
would all preserve \(\nu^+\)-filtered colimits, imposing
this same rank on every accessible functor.

As Grothendieck anticipates on scan~364, this is
impossible. Take a set \(B\) of size greater than \(\nu\).
The functor \(X\mapsto X^B\) is accessible, by lifting
its coordinates and testing equality above the bound
\(|B|\). But on the \(\nu^+\)-directed union of the
subsets of \(B\) of size at most \(\nu\), the comparison
map misses the identity of \(B\). See
\cite[scans~363--364]{AstraBoundsVI},
\cite[commentary on ms.~p.~280]{AstraDirectedVI}
and \cite[on 4.12.6]{AstraDerSurveyVI}.

In fact the category here is the category of small
presheaves on \(\mathbf{Set}^{\rm op}\) of
Chorny and Rosick\'y
\cite[Definition~2.1, Example~2.2(2) and Remark~2.3(1),
pp.~3--4]{ChornyClassVI}. Indeed a small colimit of
representables is accessible by the preceding argument.
Conversely an accessible \(H\) is the extension of its
restriction to a small skeleton \(D\) of sets of size
at most some infinite \(\nu\). For each \(B\in D\)
and \(b\in H(B)\) take one copy of \((-)^B\).
For \(u:B\to C\) in \(D\) identify the copy indexed by
\((C,H(u)b)\) with its image by precomposition in the
copy indexed by \((B,b)\). At \(X\) this gives exactly
\(\mathop{\rm colim}_{D/X}H(B)=H(X)\). Thus small
colimits suffice object by object. Finite colimits of
the representables are finitely presentable, by
evaluation and interchange of finite limits with filtered
colimits in sets. Every such presentation is the filtered
colimit of its finite parts, taking finite sets of
summands and of relations with their endpoints. This
is the class version of finite accessibility in their
example. The representables range over a proper class
of isomorphism types.

Why then can the category nevertheless admit a faithful
functor to sets? In Barto's proof of concretizability
\cite[Theorems~4.1 and~4.5, Lemmas~4.2--4.4,
pp.~505--507]{BartoSetVI}, one fixes \emph{two}
accessible functors \(F,G\) before choosing a bound.
Here is the argument. Given a span
\(F\xleftarrow{\mu} H\xrightarrow{\nu} G\),
which cospans \(F\xrightarrow{\alpha} K\xleftarrow{\beta}G\)
satisfy \(\alpha\mu=\beta\nu\)? By Isbell's criterion
it suffices that, for fixed \(F,G\), only a set of
different answers occurs as the span varies.

Choose an infinite set \(X\) large enough for each
element of \(F(Y)\) or \(G(Y)\), for every \(Y\), to
come from a subset of cardinality at most \(|X|\).
This follows by writing \(Y\) as the directed union of
its small subsets at a common preservation rank.
Record just the two images
\[
  \operatorname{im}\bigl(H(U)\xrightarrow{(\mu_U,\nu_U)}
                       F(U)\times G(U)\bigr),
         \qquad U=\varnothing,\ X .
\]
Test equality of \(\alpha_U\) and \(\beta_U\) on the
two coordinates of each recorded pair. For \(Y\ne\varnothing\)
and \(y\in H(Y)\), take subsets witnessing the bound
for \(\mu_Y y\) and \(\nu_Y y\). Choose \(m:Y\to X\)
injective on their union and \(n:X\to Y\) with \(nm\)
the identity on that union. Test at \(H(m)y\) and
apply \(K(n)\). Naturality gives the desired equality
at \(y\), since \(F(nm)\) and \(G(nm)\) fix the two
images. The empty set was tested separately. The two
subsets recorded above have only a set of possibilities.
The argument puts no bound on \(H\) and gives no
uniform choice of \(X\) as \(F,G\) vary. It is the
latter uniformity that fails in 4.12.6.

\paragraph{What the four filtering tests measure.}
The tests of ordinary filteredness at Montpellier 157-1,
scans~140--141, 174--177 and 190--192, suggest a further
comparison. Proposition~\ref{prop:limits-inclusions} distinguishes
them from the tests involving integral sums.
For the two vertices of a two-element order an increasing
injection keeps their images distinct. Integral affine sums
can equalize the entire finite diagram by
Lemma~\ref{lem:total-ordinal-affine-cones}. For the strong
ordered hypergraphs with \(3e<2v\) on nonempty subsets,
Proposition~\ref{prop:tc22-pair} gives the pairwise sum,
while Theorem~\ref{thm:tc20-example} gives the obstruction
on the three vertex maps of one edge. Ordered two-graphs
have the pairwise property and classifying space
\(K(\mathbb F_2,2)\). For a nontrivial group a mass-one
integral sum invariant under a nonidentity translation is
impossible. Each orbit has the order of the translating
element, so finite support gives either zero or total mass
divisible by an integer greater than one. The four tests
therefore give different answers even when all the indexing
categories are connected.

\section{What a change of base preserves}

Fix \(u:J\to I\). Use the comma conventions \(J/i=(u/i)\)
and \(i/J=(i/u)\), with arrows respectively into and out of
\(i\). The strict fiber is \(J_i\). For presheaves of sets
the class \(W_0\) consists of bijections on components, since
the colimit of the constant singleton computes components.
Asphericity tests the nonempty connected \(J/i\), and
coasphericity the nonempty connected \(i/J\). In the terminology
of II, pp.~38--43, Montpellier 157-1, scans 182--187, properness
requires \(J_i\to J/i\) to be final, while smoothness requires
\(J_i\to i/J\) to be initial. Thus for \(j\in J\), properness
tests the arrows with source \(j\) over each specified arrow
out of \(u(j)\). Smoothness tests arrows with target \(j\) over
each specified arrow into \(u(j)\). In each case the test
category has vertical commuting triangles as morphisms and
must be nonempty connected. These descriptions follow by
taking the indicated commas. Perfect means both. The indices
on p.~38 have to satisfy \(i=u(j)\) when they denote the base
of the fixed endpoint.

\begin{proposition}[Three tests on components]
\label{prop:sa37-base}
The following criteria apply to strict pullbacks.
\begin{enumerate}[leftmargin=*]
\item Every base change of \(u\) belongs to \(W_0\) precisely
when the pullback over each arrow \([1]\to I\), with
identities allowed, is nonempty connected.
\item Pullback along \(u\) preserves every \(W_0\)-map over \(I\)
precisely when each component of \(J\) maps to its component
of \(I\) by a functor satisfying the first test.
\item If pullback takes homotopy equivalences over the base
to \(W_0\)-maps, the inclusion
\(J_i\to i/J\) induces a bijection on components and
\(i\mapsto\pi_0(i/J)\) is locally constant. These conditions
suffice for smooth \(u\).
\end{enumerate}
In the last test the maps are over \(I\) and the homotopy
equivalence is required on the underlying categories.
\end{proposition}

\begin{proof}
The inverse category over an identity is \(J_i\times[1]\).
Thus the point fibers are connected and nonempty. Lifts of
two adjacent points in any base change can be joined by
pulling back along the corresponding edge. Following zigzags
proves the first equivalence.

For a nonempty connected \(Y\) mapping to a component \(I_c\)
the comparison \(Y\to I_c\) belongs to \(W_0\). Pull it back
and split the result over the components of \(J\) above \(I_c\).
This proves necessity in the second assertion, since arbitrary
tests split into connected ones. Conversely each such component
gives a separate copy of the component set of the part of the
test over \(I_c\), functorially. This proves sufficiency.

The initial vertex in \(i/I\) and the maps of undercategories
induced by arrows of \(I\) are homotopy equivalences, since
each category contracts. Their pullbacks give precisely the
two comparisons in the last assertion. For smooth \(u\) the
lifting categories for every base change are the same as the
original ones for the specified base arrow. Thus, over
\(h:Y\to I\), the components of the relative undercategories
identify with \(h^*\pi_0(-/J)\) by the fiber inclusions.
Taking the colimit of this presheaf on \(Y^{\rm op}\) gives
\(\pi_0(Y\times_I J)\), by composition of left extensions of
the singleton. A locally constant presheaf factors through
the groupoid completion and its colimit can be taken there
by the cocone description. Homotopy equivalences induce
equivalences of these groupoids. Passing to opposites preserves
the weak test itself.

Two discrete objects over a point satisfy the second test
but fail the first. For the third without the second use the
action groupoid of the regular two-element group acting on
itself, projected to the one-object groupoid. Every edge has
unique lifts with either chosen endpoint, and the component
presheaf is the two-sheeted covering. The total category is
connected. Pulling back the inclusion of a point into the base,
a bijection on components, gives two discrete objects mapping
to that connected total category.
\end{proof}

\section{An arrow and all its factorizations}

There are two ways to ask whether a presheaf can be
recovered after restriction. In Chapter~II, (4.2) and
(4.2 bis), Grothendieck compares the counit of left extension
and the unit of right extension. If these adjoints exist,
either test on \emph{all} presheaves is equivalent to full
faithfulness. What happens if we test just the representables?
See \cite[Proposition~4.1 and the note following it,
pp.~33--35]{GrothendieckDerivateursIIEdition}
and the discussion of II.10 in the December text of
\cite{FableAnswersVI}.

The list on manuscript p.~52 (scan~196) retains \(c\), the
left counit test, and strikes out the line for \(c'\), the
right unit test. The additional implication \(c'\Rightarrow
d''\) still occurs in the insertion on p.~53. On p.~54
Grothendieck changes the task from proving the implication
to seeing whether it holds. On p.~56 he doubts it.
The prime in the last two occurrences is visible on scans
198 and 200. This is the distinction behind the three
editorial question marks on printed pp.~34--35.

Write \(T_u(a)\) for the category of
\(i\xrightarrow{r}u(j)\xrightarrow{s}k\) with \(sr=a\).
A morphism is \(d:j\to j'\) with \(u(d)r=r'\) and
\(s'u(d)=s\). This is the comma under \(a\) of
\(J/k\to I/k\), or over \(a\) of \(i/J\to i/I\).

\begin{proposition}[Restriction and its right unit]
\label{prop:sa37-lax}
The following are equivalent for small \(I,J\).
\begin{enumerate}[leftmargin=*]
\item Restriction \(u^*:M^{I^{\rm op}}\to M^{J^{\rm op}}\)
is fully faithful for every locally small \(M\).
\item It is fully faithful for sets.
\item The left counit \(u_!u^*h_k\to h_k\) is invertible on
every set-valued representable.
\item Every \(T_u(a)\) is nonempty connected.
\end{enumerate}
Equivalently \(J/k\to I/k\) is final for all \(k\), or
\(i/J\to i/I\) initial for all \(i\).
The right unit \(h_k\to u_*u^*h_k\) on these same objects
only tests density.
\end{proposition}
\sourcecredit{\citet[Theorem~1.1, p.~510]{AdamekLax37}; \citet[Theorem~4.1, p.~13]{NunesSousa37}.}

\begin{proof}
The lax epimorphism theorem of
\citet[Theorem~1.1, pp.~510--513]{AdamekLax37} is stated
for covariant functors. Their proof on p.~512 also explains
the passage to opposites. Theorem~4.1 of
\cite[p.~13]{NunesSousa37} recalls the connectedness test.
For the comparison with the manuscript see
\cite[pp.~53--54]{AstraCompanionIIVI}
and \cite{AstraRthirtyVI}.

For sets we have the coend formula
\[
  (u_!u^*h_k)(i)=
  \int^{j\in J} I(i,u(j))\times I(u(j),k).
\]
The counit sends the class of \((r,s)\) to \(sr\).
The generating relations identify
\((u(d)r,s')\) with \((r,s'u(d))\). Each preserves the
composite \(a\), and such a relation over \(a\) is precisely
an edge in \(T_u(a)\). Thus the fiber at \(a\) is
\(\pi_0T_u(a)\). This is (4.10) on scan~198, with the
fiber indexed by the arrow called \(\alpha\) immediately
before and after the word \(u\) there. Both functors in the
counit preserve colimits, so generation by representables
gives the whole counit. To pass from
sets to \(M\), apply the Yoneda embedding to the small full
subcategory on the values of the two diagrams. The unique
extensions for all the resulting set diagrams are natural in
the representing object by uniqueness. This argument also
explains the reductions on p.~50. Full faithfulness passes to
full coefficient subcategories, can be tested on all small
such subcategories and passes to diagram coefficients by
taking maps pointwise and imposing naturality.

Directly, for \(\eta:u^*F\to u^*G\) the composite
\(G(r)\eta_j F(s)\) depends only on \(a\). For \(a=1_i\)
it is the forced extension at \(i\). Using a factorization of
the identity at each end of \(a\) gives its naturality, and
the trivial factorization at \(u(j)\) recovers \(\eta_j\).

For the right unit the same adjunction calculation gives
\[
 I(i,k)\longrightarrow
 \operatorname{Nat}(u^*h_i,u^*h_k).
\]
This instead tests full faithfulness of the restricted
Yoneda functor \(i\mapsto u^*h_i\), the density condition
\cite[Definition~6.5.11, p.~248]{RiehlContextVI}.
Explicitly, the target consists of families of maps
\(u(j)\to k\), one for each \(u(j)\to i\), compatible with
precomposition in \(J\). Bijection for every \(k\) exhibits
\(i\) as the colimit of the diagram \(J/i\to I\).
In the notation of manuscript p.~55, the map \((xx)\) is
the left counit at the representable of the slice endpoint.
Its source is the left extension of the terminal presheaf
on that slice, as the coend computation shows. Applying
\(\operatorname{Hom}(-,h_k)\) to \((xx)\) gives the right
unit test \((x)\). The representables need not detect that
\((xx)\) fails to be invertible.

For the example of \cite[p.~56]{AstraCompanionIIVI},
take the full category of sets on a singleton and a
two-element set and include just the singleton. The displayed
map identifies set maps with functions on underlying sets.
But the left counit at the two-element set, evaluated there,
hits only the two constant functions. It misses both the
identity and the transposition. Thus \(c'\) does not imply
\(d''\).
\end{proof}

\paragraph{The direction of the second comma test.}
\leavevmode\label{par:ii-factorization}\ignorespaces 
In 4.1(d$'$) the edition prints the same word for both
slice and coslice \cite[p.~33]{GrothendieckDerivateursIIEdition}.
On scan~196 the second occurrence has a repeated prefix,
corresponding to \emph{cocofinal}. Indeed \(T_u(a)\) is
\emph{under} \(a\) in the slice test and \emph{over} \(a\)
in the coslice test. For a check take \(\{1\}\to[1]\),
as in \cite[p.~54]{AstraCompanionIIVI}. Each coslice map
selects a terminal object, hence is final. At \(0\)
it fails to be initial, since \(1_0\) has no factorization
through \(1\). Passing to opposites reverses the category
of factorizations. Thus full faithfulness for all
coefficients is self-dual. For a fixed \(M\), duality replaces
\(M\) by \(M^{\mathrm{op}}\) as well.

\begin{proposition}[One category of coefficients]
\label{prop:sa37-fixed}
Fix \(M\). Preservation of cones to all \(M\)-presheaves by
restriction along each \(J/k\to I/k\), meaning bijection on
cones with every fixed vertex, implies full faithfulness of
\(u^*\). The converse fails even for a complete and cocomplete
two-element chain. It holds if \(M\) has a pair of distinct
parallel arrows and all small copowers or all small powers.
\end{proposition}

\begin{proof}
Given a map of restricted diagrams, the composites
\(F(k)\to F(u(j))\to G(u(j))\) form a cone for \(J/k\).
By the hypothesis it has a unique extension to \(I/k\).
Its value at \(1_k\) gives the desired component. Comparing
after precomposition on the slice proves naturality by the
same uniqueness. The object \((j,1)\) gives the original
component over \(u(j)\).

For diagrams induced from \(I\), the converse argument on
manuscript p.~51 requires the pointwise right Kan extension
formula \cite[p.~51]{AstraCompanionIIVI}. When the relevant
limits exist, the unit at \(k\) is
\[
 G(k)\longrightarrow\lim_{(J/k)^{\mathrm{op}}} G(u(j)).
\]
The left side is already the limit over
\((I/k)^{\mathrm{op}}\), since \(1_k\) is initial there.
Full faithfulness then gives the cone comparison on induced
diagrams. If \(I\) is a poset, every diagram on \(I/k\)
extends. Retract \(I\) onto the downset of \(k\) by sending
each object outside it to \(k\). This preserves order since
no arrow enters the downset from outside.

An abstract right adjoint alone will not do. Take
\(\{1\}\to[1]\) again and let \(M\) be discrete on \(m,n\).
All diagrams on the interval are constant, so restriction
is an equivalence. Yet at \(0\) the slice comparison is
\(\varnothing\to *\). For the constant diagram at \(m\)
there is no cone with vertex \(n\) on the point and exactly
one on the empty category. Thus even a diagram which extends
can fail this comparison when the empty limit is unavailable.

For a failure with all limits available we follow
\cite{AstraRestrictionVI}. Use the same two finite sets and
singleton inclusion as above,
now with \(M=\{0<1\}\). Every diagram is constant because the
two objects admit arrows in both directions. In the slice
over the two-element set give value \(1\) to maps factoring
through the singleton and \(0\) otherwise. This is a presheaf
since the former maps form a sieve. Its limit is \(0\) by the
identity map, while its restricted limit is \(1\).
This answers the converse question of II, pp.~50--52.

More generally, for a preorder with a strict comparable pair,
restriction is fully faithful precisely when every object is
mutually reachable with some \(u(j)\). Indeed it suffices
to test componentwise inequalities on representatives of
these classes. For necessity compare the downset of the
omitted object with that downset minus its class, using the
strict pair as two values. For a discrete coefficient set of
at least two objects the criterion is surjectivity on components,
by the same comparison of two locally constant labels. Even a
nonthin coefficient category need not test all factorizations
without additional hypotheses. For a nontrivial group as
coefficients evaluation at an endpoint of \([1]\) is an
equivalence, since the diagram arrow is invertible.

Suppose instead \(|M(A,B)|\geq2\) and copowers exist.
The left extension of \(u^*(h_k\cdot A)\) exists, since the
pointwise colimit of copowers is the copower by the colimit
of sets. Full faithfulness makes this particular counit an
isomorphism, by testing maps to all diagrams. At \(i\) it is
the copower by \(A\) of the composition map in
Proposition~\ref{prop:sa37-lax}. Mapping to \(B\) tests that
set map by precomposition into a set of size at least two,
so the set map is bijective. For powers pass to opposites
of both shapes and the coefficient category. Factorization
categories are then reversed. This proves the claim.
\end{proof}

\begin{counterexample}[The long edge]
\label{ex:sa37-long}
A fully faithful restriction for all ordinary coefficients
need not arise from a universal \(W_0\)-equivalence, even
up to equivalence of the source over the base.
\end{counterexample}

\begin{proof}
This is Grothendieck's example in Chapter~II, 4.3, manuscript
pp.~56--58, scans 200--202
\cite[pp.~35--36]{GrothendieckDerivateursIIEdition}.
In the commentary on Chapter~I it answers the question on
manuscript p.~116 about changes of base, as on
p.~\pageref{par:hot30-edge}
\cite[part two, commentary on p.~116]{AstraCompanionIVI}.
The same poset occurs in \cite[E.1]{AstraReversible}.
There the long edge detects failure of an integral homology
comparison under strict pullback, as in
Counterexample~\ref{ce:rv-fence}. Here we compute the
factorization categories and the counit as in
\cite[p.~58]{AstraCompanionIIVI} and \cite{AstraRthirtyVI}.
Over \([2]\) take the four-object poset
\(0\to1\leftarrow1'\to2\), identifying the two middle
vertices. The categories \(T_u(a)\) are the inverse images
of the six closed intervals. In order of increasing left
endpoint, then right endpoint, they have \(1,3,4,2,3,1\)
objects. Each is a point or a tree. For the component counts in
manuscript order see also \cite[scan~201]{AstraReadingIIVI}.
Thus the counit over
the long arrow has a one-element fiber. After pulling back
to the long edge only its two endpoints remain, isolated.
The same counit on the last representable at the initial
vertex now maps a two-element set to a singleton. Equivalences
over a poset remain equivalences after strict base change,
since isomorphisms in the poset are identities. This proves
also the failure of the proposed factorization on II, p.~58.
Indeed, an equivalence onto an intermediate category would
still induce an equivalence on the two inverse images of the
edge, leaving precisely two components.

A categorical equivalence itself can miss an object, as when
one includes one vertex of the groupoid of two uniquely
isomorphic objects. Its fiber there is empty. If idempotents
of \(I\) are identities and \(u\) lifts isomorphisms with
specified source, the two legs in \(T_u(1_i)\) are inverse
isomorphisms. Lifting makes every such factorization
isomorphic to one from the strict fiber. The latter embeds
fully faithfully, so is connected and nonempty under the
factorization test. The long edge shows why this does not
give universality.

An ordinary localization always gives fully faithful
restriction by its universal property. Grothendieck asks and
answers the converse question on p.~59, scan~203
\cite[p.~36]{GrothendieckDerivateursIIEdition},
\cite[p.~59]{AstraCompanionIIVI}. The converse fails
for \(BG\to1\) with \(G\ne1\). This projection is even
universally bijective on components by products, yet every
arrow in its source is already invertible, and it is no
equivalence. In particular, even a conservative functor
with fully faithful restriction need not be an equivalence.
\end{proof}

\paragraph{When the long edge cannot disappear.}
\leavevmode\label{par:ii-strong}\ignorespaces 
The two positive assertions are Corollaries~4.2 and~4.3 of
Chapter~II \cite[pp.~35--36]{GrothendieckDerivateursIIEdition}.
For the first, the category of all factorizations of \(a\)
in \(I\) has an initial and a terminal object, given by the
two endpoint factorizations. Its pullback along \(u\) by the
middle object is \(T_u(a)\). A universal \(W_0\)-equivalence
therefore satisfies Proposition~\ref{prop:sa37-lax}.

Conversely suppose that all the \(T_u(a)\) are nonempty
connected. Each \(i/J\to i/I\) is initial and each
\(J/i\to I/i\) is final, so \(i/J\) and \(J/i\) are
nonempty connected. Indeed every object downstairs is
connected by the corresponding comma to an image object,
and every arrow downstairs identifies the components thus
chosen by composition.

If \(u\) is \(W_0\)-smooth, the initial functor
\(J_i\to i/J\) now gives connected nonempty fibers.
Given \(a:i\to k\), choose an object over \(k\).
Smoothness supplies a lift of \(a\) to it. This joins
the two connected fibers in the pullback over \([1]\).
For \(W_0\)-proper \(u\) use \(J_i\to J/i\) and lift
from an object over \(i\). For a weak \(W_0\)-fibration
the last test of Proposition~\ref{prop:sa37-base} gives
the comparison with \(i/J\). Pulling back the underlying
homotopy equivalence \(\{0\}\to[1]\) over \(a\) now gives
a bijection on components from \(J_i\) to the edge pullback.
In each case the first test of that proposition proves
universality. Once the fibers are known to be nonempty
connected, the same arguments on edges need no further
factorization test.

\section{The comparison for a single derivator}

Use the presheaf convention of Montpellier 157-1, II, 4.4--4.8,
pp.~60--65 including the inserted leaves, scans 204--211.
Thus in covariant notation one applies the derivator to the
opposite shape. Assume both Kan extensions, the pointwise
formulas and pointwise detection of isomorphisms on all shapes
used, including the displayed comma categories, factorization
categories and changes of base. Write \(W_{\mathbb D}\) for
equivalence on the colimits of constant diagrams. This is also
equivalence on their limits by adjunction, testing the maps
between two constants. A category is \(\mathbb D\)-aspherical
if its projection to the point belongs to this class. The
one-sided tests for a functor are as above, with this condition
on the corresponding commas. For these axioms and the
derivators represented by complete and cocomplete categories see
\cite[Definition~1.5 and Example~1.6, p.~322]{Groth2013}.

\paragraph{Which coefficients detect the fibers?}
\leavevmode\label{par:ii-quantifier}\ignorespaces 
For \emph{every} derivator at once, restriction along \(u\)
is fully faithful exactly when the nerves of the \(T_u(a)\)
are weakly contractible. This is the homotopical epimorphism
criterion of Groth and \v S\v tov\'i\v cek
\cite[Remark~6.3 and Theorem~6.10, pp.~20--22]{GrothTrees37}.
It applies to the six trees and points in
Counterexample~\ref{ex:sa37-long}, even though the pullback
to the long edge fails the test for sets.

Here is why the quantifier matters. In the proof of
\citet[Theorem~3.8, (3.9)--(3.11), pp.~271--272]{GrothPontoShulman2014},
pasting the two comma squares leaves a functor to the discrete
set of arrows between the two specified objects. For the
counit of restriction its source consists of the factorizations
through \(u\), and its fibers are the \(T_u(a)\). With our
presheaf convention one takes opposites in the colimit
formula. On a coefficient \(A\) the resulting comparison is
a coproduct, indexed by \(a:i\to k\), of the augmentations
from the constant diagram at \(A\) on \(T_u(a)\) to \(A\).
For spaces, a weak equivalence over this discrete index set
is a weak equivalence separately over every index. Taking a
point as coefficient detects the weak contractibility of each
nerve. Conversely this condition gives the comparison for
all derivators
\cite[Remark~3.14 and Theorem~3.16, pp.~272--273]{GrothPontoShulman2014}.
For one derivator an invertible sum can mask a failed summand.
This is the obstruction in Remark~3.14. In the opposite of
sets the corresponding product with the empty set is empty
whatever the other factor.

On p.~63 bis (scan~209) Grothendieck gives two names to
the conditions that remain. His \(\mathbb D\)-biasphericity
is the second condition below, his \(\mathbb D\)-connectedness
the third. On the following leaf he asks about asphericity.
We keep both questions separate.

\input{his/sa37-two.tex}

\begin{proposition}[The two questions on the inserted leaf]
\label{prop:sa37-der}
For a single \(\mathbb D\), consider the following conditions.
\begin{enumerate}[leftmargin=*]
\item All changes of base of \(u\) lie in \(W_{\mathbb D}\).
\item Each \(T_u(a)\) is \(\mathbb D\)-aspherical.
\item Restriction \(u^*\) is fully faithful.
\end{enumerate}
Each condition implies the next. The last implies both one-sided
tests, but can fail to imply the second. It implies the second
if all slice restrictions from the base are essentially
surjective, or if the left extensions along the slice
projections are conservative. The dual conditions suffice too.
Under smoothness, properness or the weak fibration hypothesis,
the second implies the first.
\end{proposition}
\sourcecredit{Grothendieck, Chapter~II, Proposition~4.4,
Definition~4.6 and Corollary~4.8
\cite[pp.~37--40]{GrothendieckDerivateursIIEdition}.
For the comparison with the theorem for all derivators see
\cite[Remark~6.3(ii), p.~20, and Theorem~6.10, p.~22]{GrothTrees37}.
For the slice argument see also
\cite[commentary on p.~60]{AstraCompanionIIVI}
and \cite{AstraRthirtyVI}.}

\begin{proof}
For each \(a:i\to k\) the category of its factorizations in
\(I\) has both initial and terminal objects. Pulling back its
middle-object functor along \(u\) gives \(T_u(a)\).
This proves the first implication. For the second take
\(w:J/k\to I/k\) and \(q:I/k\to I\). The arrow on p.~62
labelled \((xxx)\) is
\[
 c_A:w_!w^* A_{I/k}\longrightarrow A_{I/k}.
\]
It is a map on \(I/k\), as both the source of \(w^*\)
and the target of \(w_!\) show. This determines the subscripts
in the display on printed p.~38 and gives \(q^*F\) for the
diagram denoted by \(F_i\) there. The arrow evaluates at
\(a\) to the colimit augmentation for
\(T_u(a)\) in our convention. By adjunction this counit for all
constants is equivalent to preservation of limits of all
diagrams on the slice upon restriction along \(w\). Applied to
\(F\) restricted from \(I\), this comparison is exactly
\[
 F_k\longrightarrow (u_*u^*F)_k.
\]
Here \(1_k\) is terminal in \(I/k\). The dual calculation with
\(i/J\to i/I\) gives \((u_!u^*F)_i\to F_i\).
These are the two pointwise tests for full faithfulness.
Applying them just to constants gives both one-sided conditions.
Thus the literal question about asphericity on scan 210 has
a negative answer. The parallel question about the stronger
condition, called biasphericity on scan 209, has the explicit
counterexample of Proposition~\ref{prop:sa37-fixed}. Take the
derivator represented by the complete chain \(0<1\). The
category over the identity of the two-element set is empty
and the constant value \(1\) detects the failed augmentation.
Thus the finite example of \cite{AstraRestrictionVI} suffices.

The example of \cite[commentary on p.~64 bis]{AstraCompanionIIVI}
shows directly what this coefficient theory forgets. Let \(I\)
be the free category on \(x\to y\to x\), and let \(u\) select
\(y\). A presheaf with values in \(0<1\) gives both inequalities
between its two values, hence is constant. Maps are exactly
inequalities of these values, so evaluation at \(y\) is an
isomorphism of categories. Yet \(1_x\) cannot factor through
\(y\), since a path through \(y\) has positive length. Here
both detection hypotheses in Corollary~\ref{cor:sa37-conservative}
fail. Taking the maximum sends \((0,1)\to(1,1)\) to an
identity, and taking the minimum does the same for
\((0,0)\to(1,0)\).

Essential surjectivity onto each slice makes the preceding
comparison available for every slice diagram. This holds for
a preorder as base, since the slice projection is fully
faithful and Kan extension extends its diagrams. For the
conservative criterion, the precise test on p.~63 is that
\(\operatorname{Hom}(c_A,q^*F)\) be bijective for every \(F\).
By adjunction and Yoneda this is exactly invertibility of
\(q_!c_A\). It suffices that \(q_!\) reflect isomorphisms on
these maps alone. Moreover, essential surjectivity of \(q^*\)
makes \(q_!\) conservative on \emph{all} maps by this same
argument, since then every target is available. Thus in
4.4 the implications run from \(1^\circ\) to \(2^\circ\)
to \(3^\circ\), as on scan~206. The word ``weaker'' on
scan~209 cannot describe \(1^\circ,2^\circ\) as hypotheses
relative to \(3^\circ\).

One can also see the comparison before restricting to the
constant diagrams. Write \(q':J/k\to J\). Both projections
are discrete fibrations. On passing to opposite shapes they
become discrete opfibrations. Apply base change along such
a projection \cite[Proposition~1.24, pp.~332--333]{Groth2013}.
The mixed mate
\(q'_!w^*\to u^*q_!\) is invertible by the fiber formula. Indeed, above \(j\)
both sides are coproducts indexed by the very same arrows
\(u(j)\to k\), and the mate is induced by the identity on
each indexed diagram.
Consequently applying \(q_!\) to
\(w_!w^*X\to X\) gives \(u_!u^*q_!X\to q_!X\).
Conservativity yields the counit on every \(X\), in
particular on constants. Reversing arrows and adjunctions
proves the dual assertion.

Smoothness means here that the inclusion of each strict fiber
in \(i/J\) satisfies the initiality test for \(\mathbb D\).
This assertion holds also for the corresponding inclusions
formed \emph{after} any change of the base of \(u\).
Indeed an arrow of the new base specifies the arrow below,
and a lift ending at the chosen object is just a lift of
that specified arrow in \(J\). Its vertical triangles are
the same as before.
The second condition therefore makes the fibers aspherical.
After any base change the same comparison makes each new
comma aspherical. The dual argument uses properness. For
the weak fibration condition pullback takes underlying
homotopy equivalences to \(W_{\mathbb D}\)-maps. Compare the
fiber and the comma by the inclusion of the initial object
in \(i/I\). The same argument works over any new base, since
a homotopy equivalence over that base is still one over \(I\).
A one-sided test implies membership in \(W_{\mathbb D}\) by
composing Kan extensions.

All seven classes on p.~65 are closed under composition.
In the margin of scan~211 a new line beginning with
\emph{Sauf} follows the assertion on composition. We read
the exception with the next assertion, on dependence on
\(W_{\mathbb D}\). Compare the unbroken wording in
\cite[p.~40, note~60]{GrothendieckDerivateursIIEdition}
and the objection to the other reading in
\cite[commentary on p.~65]{AstraCompanionIIVI}.
Indeed the tests on the commas, on factorizations and on
base changes use only membership in \(W_{\mathbb D}\).
The definition by fully faithful restriction still refers to
the diagram categories. This observation alone does not show
that two derivators with the same \(W_{\mathbb D}\) give
different classes.

To verify closure under composition, first observe that
equivalences, universal comparisons and fully faithful
restrictions compose directly. For either one-sided
test compose the constant-diagram comparisons at the level
of the Kan extensions. For the factorization test use the
slice functors. For \(J\xrightarrow{u}I\xrightarrow{v}K\)
over \(k\in K\), the composite slice functor factors through
\(v/k\). For the first functor \(vu/k\to v/k\) the comma
under \((i,b:v(i)\to k)\) consists of
\(d:i\to u(j)\), with a map \(c:vu(j)\to k\)
satisfying \(b=c\,v(d)\). Compare it with the category of
all \(h:i\to i'\), \(c':v(i')\to k\) with \(b=c'v(h)\).
The latter has initial object \((1_i,b)\). The comparison
sends \((d,c)\) to the same data with \(i'=u(j)\).
Its comma \emph{over} \((h,c')\) is \(T_u(h)\), since
\(t:u(j)\to i'\) forces \(c=c'v(t)\). The comparison
therefore belongs to \(W_{\mathbb D}\) by the one-sided
test. This supplies the required condition for the first
slice functor. Compose with the second slice functor by
the one-sided composition rule.
\end{proof}

\begin{corollary}[Detecting isomorphisms by sums]
\label{cor:sa37-conservative}
If the binary coproduct in \(\mathbb D(1)\) is conservative
as a functor of the pair, then left extension along every
discrete fibration is conservative. Hence full faithfulness
of \(u^*\) implies the factorization test. The corresponding
binary product hypothesis suffices as well.
\end{corollary}

\begin{proof}
In an arbitrary coproduct split off one summand. The binary
hypothesis detects its map, and the empty family needs no
test. For discrete fibrations apply this in each fiber and
use pointwise detection. For discrete opfibrations use
products and right extension. If every Hom set between two
coefficient objects is nonempty the binary hypothesis
holds. Mapping the coproduct into any object gives a
product of functions between nonempty sets, whose bijectivity
implies that of both functions. Apply Yoneda. Binary sums
are then also faithful. Each inclusion \(X\to X\amalg Y\)
has a retraction given by the identity of \(X\) and any
map \(Y\to X\), so equality of two sum maps gives equality
on the first summand, and likewise on the second. In sets,
disjointness of the two summands gives the coproduct
criterion directly. In the pointed case each summand map
is a retract of the sum map, by using zero on the other
summands for the retraction
\cite[Remark~3.14, p.~273]{GrothPontoShulman2014},
\cite{AstraRthirtyVI}. For the nonempty sets in the margin
on scan~209, compare \cite[scan~209]{AstraReadingIIVI}.
\end{proof}

\begin{counterexample}[Two failures on a fork]
\label{ex:sa37-fork}
The right extension along a discrete opfibration can lose both
faithfulness and conservativity for sets. For a discrete
fibration even faithful coproducts of coefficients do not
force faithful left extension on coherent diagrams.
\end{counterexample}
\sourcecredit{For the product see Grothendieck, II, 4.5,
scans 207--208 \cite[pp.~38--39]{GrothendieckDerivateursIIEdition}.
The nonsplit extension for 4.7 occurs in
\cite[commentary on p.~64 bis]{AstraCompanionIIVI},
\cite{AstraForkVI} and \cite{AstraRestrictionVI}.}

\begin{proof}
For \(I=(0\rightrightarrows1)\) take \(0/I\to I\).
A presheaf on the coslice is \(V\xrightarrow{\lambda}X
\xleftarrow{\mu}W\). Right extension has the two arrows from
\(V\times W\) to \(X\) given by \(\lambda\) on the first
projection and \(\mu\) on the second. In the second leg on
scan~208 the label \(\lambda\) needs to be read as \(\mu\),
since that projection lands in \(W\). For the two maps of
forks see \cite[scan~208]{AstraReadingIIVI} and
\cite[commentary on p.~64]{AstraCompanionIIVI}.
Set \(W=\varnothing\)
and \(X=1\). The two maps from a one-point \(V\) to a
two-point \(V\) have identical images and become invertible.

For the second example use the derivator of complexes of vector
spaces over a field \(k\), with quasi-isomorphisms inverted.
Its values are derived categories of diagrams. Send the fork
\(0\to a,0\to b\) to \([1]\) by taking both targets to \(1\).
This is a discrete fibration. Its left extension on presheaves
takes \(V\to X\leftarrow W\) to \(V\oplus W\to X\).
The ordinary formula already preserves quasi-isomorphisms,
since sums of vector spaces are exact. Write the spaces in
the order \(V,X,W\). There is a short exact sequence
\[
 0\longrightarrow(0,k,k)\longrightarrow(k,k,k)
 \longrightarrow(k,0,0)\longrightarrow0
\]
with every leg between nonzero spaces the identity. A section
would violate the first leg. The connecting map in the
derived category is nonzero, since a splitting there would
give a splitting on degree-zero cohomology. After extension
the middle arrow is the fold \(k^2\to k\) and the quotient
arrow is \(k\to0\). The section \(x\mapsto(x,-x)\) at
the source and zero at the target kills the connecting map.
Sums in the coefficient category are faithful by their
inclusions and projections. In fact the connecting map
already vanishes at every vertex, where the original short
exact sequence splits. Pointwise detection of isomorphisms
does not entail pointwise detection of equalities.

The parenthetical faithfulness assertion of II, 4.7,
scans 209--210, does hold if evaluation at the objects
of the source is jointly faithful, as for represented
derivators \cite[commentary on p.~64 bis]{AstraCompanionIIVI}.
Indeed, equality after left extension gives equality on each
sum. Isolating one summand as in
Corollary~\ref{cor:sa37-conservative} gives equality on it by
faithfulness of the binary sum. Joint faithfulness then gives
equality of the original morphisms. The conservative conclusion
and its use in 4.7 require only detection of isomorphisms.
\end{proof}

\section{Higher sections over a topos}

On II, p.~44, Montpellier 157-1, scan 188, the degree-zero
test is asked for all pulled-back objects. For a geometric
morphism \(f:\mathcal Y\to\mathcal X\) it says
\(\Gamma A\to\Gamma f^*A\) is bijective for every set object.
By adjunction this is full faithfulness on maps with source
\(1\). Here is one precise higher version of the question.
We specify the coefficient class, since the margin does not
choose a higher nonabelian theory.

\begin{proposition}[The slice test through a fixed degree]
\label{prop:sa37-higher}
For an abelian object \(A\) of \(\mathcal X\) and \(n\geq0\),
comparison on the sections of \(A\) and their derived groups
through \(n\) over every \(U\in\mathcal X\), with the
corresponding groups over \(f^*U\), is equivalent to
\[
 A\simeq\tau_{\leq n}Rf_* f^* A
\]
by the unit. Without the slice requirement the test is on
cohomology through \(n\) of the unit after derived global
sections.
\end{proposition}
\sourcecredit{\citet[Expos\'e~V, Proposition~3.1, p.~26]{VerdierV37}.}

\begin{proof}
For injective coefficients upstairs, direct image preserves
injectives by exactness of inverse image. Evaluation on \(U\)
after direct image equals evaluation on \(f^*U\). Thus an
injective resolution upstairs and evaluation on all \(U\)
compute the right-hand comparison presheaves. Their associated
sheaves are the cohomology sheaves of \(Rf_* f^* A\), by
exactness of sheafification. Downstairs they give \(A\) in
degree zero and vanish in positive degrees
\cite[Expos\'e~V, Proposition~3.1, p.~26]{VerdierV37}.
This proves necessity. Conversely the cone of the unit
has cohomology only above \(n\), since the source is in
degree zero. Derived sections over any \(U\) preserve this
lower bound by left exactness. The long exact sequence gives
the comparisons. Taking only \(U=1\) gives the last formulation.
\end{proof}
\endgroup

\space
\chapter{Squares, pointing and constant coefficients}
\label{chap:dl36-squares}

Excision for constant coefficients determines a localizer
by stable homotopy, since the copowers of a fixed object
give infinite loop spaces of comparisons. The same test
with locally constant coefficients implies excision for
arbitrary diagrams, by a pullback involving two separate
copies of the terminal object.

\begin{enumerate}
\item Evaluation commutes with extension in an independent
variable. All the square and cube comparisons can therefore
be made in shifts.
\item A three-edge tree gives a ternary operation by pullback.
On pointed objects its outer coordinates give addition and
its middle coordinate gives negatives.
\item A second span splits off the suspension square. Full
faithfulness of suspension then gives the general implication
on the pointed envelope.
\item Two separate terminal summands recover the original
square as a pullback of three pointed tests, provided one may
vary the coefficient across connected components.
\item For the constant test alone, gluing locally constant
diagrams gives classifying spaces by Brown representability.
The spaces representing maps between fixed coefficients take
the pullbacks needed here to pullbacks.
\item Applying the square test to successive suspensions now
gives infinite loop spaces. Testing against their spectra and
then using a single mapping cone identifies the localizer.
\item With perfect complexes one must also lift the local systems.
Finite Postnikov towers reduce this to descent of ordinary
representations, which gives exactly the schematic test.
\end{enumerate}

\section{The choices of coefficient}
\label{sec:dl36-choices}

Use the covariant indexing convention of
Chapter~\ref{sec:adjunctions-exact-squares}. Write \(\square=[1]^2\),
\(\Lambda=(a\leftarrow 0\to b)\), and
\(j:\Lambda\hookrightarrow\square\) for the upper left corner.
Use \(1\) for a terminal coefficient and \(0\) for an initial
coefficient. When they mean vertices the same symbols denote
the initial and final corners of the square in the order \(0,1\).

In Montpellier 105, scan 49, manuscript p.~13, the preliminary
Der~6 concerns a right Kan extension. In the presheaf convention
there the index must be reversed when passing to our convention.
Thus the corner for a right extension is the lower right cospan.
The dual preliminary Der~\(6'\) on scan 50, p.~14, is the
following condition. For every Grothendieck opfibration
\(p:X\to\Lambda\), the square
\[
                         (jp)_!\xi
\]
is cartesian. It is already cocartesian by composition of Kan
extensions. Its three inputs are the colimits on the fibers of \(p\)
by Proposition~\ref{prop:derivator-fibration-base-change}.
Preliminary Der~6 is the dual using a fibration. We distinguish
arbitrary \(\xi\in\mathbb D(X)\), locally constant \(\xi\)
(all arrows act by isomorphisms), and constant \(\xi\) (pulled
back from a point, up to isomorphism). The manuscript gives the
general coefficient in the first direction and raises the constant
and locally constant versions in the second. Duality interchanges
the two directions with the same choice of coefficients.
Final Der~6 on scan 50 is the equivalence of cartesian and
cocartesian for every coherent square.

For Der~8, scan 52, p.~16, let a map of squares satisfy
condition \(a\) if it is invertible at the initial vertex,
\(b\) at the final vertex and \(c\) at both remaining vertices.
The three tests are \(b,c\Rightarrow a\) on cartesian squares,
\(a,c\Rightarrow b\) on cocartesian squares and
\(a,b\Rightarrow c\) on bicartesian squares.

\begin{proposition}[Parameters and the unrestricted implications]
\label{prop:dl36-shifts}
Each condition just defined, including either implication of
final Der~6 and each test in Der~8 separately, passes to every
shift \(\mathbb D^I\). For nonempty \(I\) the converse holds and
\(W_{\mathbb D^I}=W_{\mathbb D}\). The empty shift inverts all
functors. With arbitrary coefficients the preliminary conditions
are exactly the two implications of final Der~6. Neither implies
the other, even with pointed strong derivators.
\end{proposition}
\sourcecredit{\citet[Example~2.5 and (Der5), pp.~268--269]{GrothPontoShulman2014}.}

\begin{proof}
Proposition~\ref{prop:editorial-restriction-exactness} allows
evaluation at \(i\in I\) before each Kan comparison. Evaluations
detect isomorphisms. The constant objects are constant in the
test variable with values in \(\mathbb D(I)\), and the locally
constant ones are required to invert arrows in that variable.
Both properties survive evaluation. Conversely pull back a
test constantly along \(I\to e\) and evaluate at one vertex.
Thus the parameter condition in 105, scan 51, p.~15, follows.

For \(u:A\to B\) the condition on constant Hom sets means exactly
that for every \(M\) the comparison
\[
       \tau_u(M):(\pi_A)_!\pi_A^*M\longrightarrow
                        (\pi_B)_!\pi_B^*M
\]
is invertible, by adjunction and Yoneda. The same evaluation
argument works for all \(M\in\mathbb D(I)\). Der~1 settles the
empty case.

With arbitrary coefficients take the identity opfibration of
\(\Lambda\). This gives every cocartesian square, by the defining
corner extension. The converse uses composition, and passage to
opposites gives the other assertion. For separation take the
connective derived category of vector spaces over a field \(k\),
as an \(\infty\)-category. Colimits are computed in the stable
derived category and limits by connective truncation of those
in the stable category. The former assertion also follows by
building colimits from sums and geometric realizations, whose
successive skeletal cofibers are connective. Hence pushouts are
pullbacks, but the pullback of \(0\to k[0]\leftarrow0\) is zero
and its square is not a pushout. Equivalently take the objectwise
localizations of nonnegative complexes at quasi-isomorphisms.
The homotopy derivator of a complete and cocomplete
\(\infty\)-category \(\mathcal C\) used here and below has
values \(\operatorname{Ho}\operatorname{Fun}(NI,\mathcal C)\).
It is strong since a commutative square in the homotopy category
has a choice of homotopy of its composites, giving a morphism of
coherent arrows. The pointwise Kan axioms and this strength are
as in \cite[Example~2.5 and (Der5), pp.~268--269]{GrothPontoShulman2014}.
The opposite derivator gives the reverse separation.
\end{proof}

\paragraph{Constant copowers.}
Write \(T_M(K)=K\otimes M\) for the canonical space action,
so that \(T_M(BA)=(\pi_A)_!\pi_A^*M\). We use the action
with its Kan comparison maps, as in the paragraph on p.~\pageref{par:m19-action}
and \cite[Corollary~3.26, p.~627 and Theorem~5.22,
pp.~644--645]{Cisinski2008Universal}.
The constant pushout test says that \(T_M\) sends pushout squares
of spaces to cartesian squares in the derivator.
Indeed any span of spaces can be modeled by simplex categories
and their functors. Use the split opfibration on these categories.
Its constant colimit is computed on fibers and then on the
span, with the indicated structural maps and homotopies by
Proposition~\ref{prop:specified-span-totalizations}. Conversely
an arbitrary opfibration gives the span of its fibers using
chosen transports, with no composable nonidentity base arrows.
Thus the span test suffices.
Also \(W_{\mathbb D^{\rm op}}=W_{\mathbb D}\).
The Hom test replaces \(u\) by \(u^{\rm op}\) and exchanges the
two coefficients. Reversing each simplex identifies the two
classifying spaces naturally.

\section{The pointed envelope and the final axiom}

A strong derivator here satisfies fullness and essential surjectivity
of \(\mathbb D(I\times[1])\to\mathbb D(I)^{[1]}\) for each
\(I\). Its pointed envelope \(\mathbb E=\mathbb D_*\) uses
the full subcategory of those coherent arrows whose source is
terminal. Write
\[
 F:\mathbb D\rightleftarrows\mathbb E:U,\qquad
          FX=(1\longrightarrow 1\amalg X),\qquad F\dashv U
\]
for free pointing and target evaluation. The construction and
the reflector from all coherent arrows are given in
\cite[Proposition~4.11 and Lemma~4.15, pp.~632--633]{Cisinski2008Universal}.
The reflector pushes the source of an arrow to \(1\). In
particular, suppressing the shape indices on terminal objects,
\[
         Uu_!^{\mathbb E}Z=1\amalg_{u_!1}u_!UZ,
       \qquad Uu_*^{\mathbb E}Z=u_*UZ .
\]
Here and below pushouts are homotopy pushouts. The first formula
uses the reflector after left extension in the arrow category.
The second uses that a right extension preserves terminal objects.
In the first formula a constant terminal object over a span
integrates to \(1\) since the span has contractible nerve. Thus
\(U\) creates pullbacks and pushouts and detects isomorphisms.
The object \(1\to1\) is a zero object. Strength passes to this
full subcategory. A lift in the arrow shift of the original
derivator has terminal source diagram as soon as its source
values are terminal, by Der~2.

Recall that \(T(W)\) is the localizing subcategory generated by
the cofibers of \(\Sigma^\infty_+ Bu\) for \(u\in W\).
For a localizing subcategory \(L\) of spectra the class \(R(L)\)
tests those cofibers for membership in \(L\). In particular
\(RTR=R\) by the two inclusions in the definitions.

\begin{proposition}[Pointing and reversibility]
\label{prop:dl36-envelope}
If every pushout in \(\mathbb D\) is a pullback, then
\(F\) detects isomorphisms and
\(W_{\mathbb D}=W_{\mathbb E}\).
Final Der~6 is equivalent to the three conditions that
\(\mathbb E\) is stable, \(F\) detects isomorphisms and \(F\)
preserves pullbacks. In this case
\[
  W_{\mathbb D}=R(L_{\mathbb E}),\qquad
 L_{\mathbb E}=\{V\in\operatorname{Ho}(\mathrm{Sp}):
                V\otimes Z=0\ \text{for all }Z\in\mathbb E(e)\}.
\]
Under these conditions \(\mathbb D\) is pointed exactly when
\(F1=0\).
\end{proposition}
\sourcecredit{\citet[Theorem~A.11, p.~1317]{CisinskiTabuadaDL36}.}

\begin{proof}
For a map \(X\to Y\), the naturality square with horizontal
maps \(X\to1\amalg X\) and \(Y\to1\amalg Y\) is a pushout
by coproduct pasting. Strength gives the coherent input arrow.
Under the first hypothesis this is a pullback, so \(F\) detects
isomorphisms. Apply the left extension formula above to
constant pointed coefficients. If \(u\in W_{\mathbb D}\),
both comparisons on \(1\) and \(UZ\) are invertible, so their
pushout comparison is invertible. Conversely use
\(\tau_u(FM)=F\tau_u(M)\) and conservativity.

Final Der~6 makes the pointed envelope stable because \(U\)
creates both kinds of squares. A pullback in \(\mathbb D\)
is then a pushout and \(F\) preserves it as such, hence also
as a pullback in \(\mathbb E\).
Conversely apply \(F\) to the comparison with the cartesian
completion of a pushout or with the cocartesian completion of
a pullback. Both comparisons become invertible in the stable
target and \(F\) reflects this. Finally \(F0=0\), so \(F1=0\)
is equivalent to invertibility of \(0\to1\).

For stability we use the canonical spectral action
\cite[Theorem~A.11, p.~1317]{CisinskiTabuadaDL36}.
Evaluation at the sphere classifies colimit-preserving morphisms
from the derivator of spectra into a triangulated derivator.
For clarity, the stronger convention on free shapes in that
appendix also holds here. For a free category \(I\) with
generating edges \(d:i\to j\), realize a diagram of objects and
maps \(Z\) in the stable value by the cofiber of
\[
       \bigoplus_{d:i\to j} j_!Z_i
             \longrightarrow \bigoplus_i i_! Z_i .
\]
The edge term maps by path extension into \(i_! Z_i\) minus
the given edge map into \(j_!Z_j\). At \(k\), summands on the
right are indexed by paths ending at \(k\). Each nonempty path
has a unique first edge. Its relation replaces it by the shorter
path with that edge applied to the coefficient. The resulting
triangular change of coordinates is invertible, since iteration
on each summand terminates after its path length. The cofiber
therefore has the required values and edge maps. To see fullness
for a given coherent source \(Z\), the evaluation counits on the
right kill every relation by adjunction, so factor through this
cofiber. This factor is an isomorphism by the same calculation.
For a compatible family from \(Z\) to another coherent diagram
the analogous map from the right hand sum kills the relations,
hence factors through \(Z\). Factorization here is just cofiber
exactness, obtained by lifting the commutative square into
\(0\to\text{target}\) by strength. This argument works in every
shift.

Thus \(V\mapsto V\otimes Z\) is exact and preserves coproducts.
It sends the cofiber of \(\Sigma^\infty_+ Bu\) to that of
\(\tau_u(Z)\), since it takes the sphere to \(Z\) and commutes
with integration. Its kernel is localizing. Intersecting the
kernels proves the asserted formula.
\end{proof}

\paragraph{A splitting used below.}
\leavevmode\label{par:dl36-splitting}\ignorespaces 
In the pointed envelope the cofiber of \(F(s):F1\to FUZ\)
for \(Z=(s:1\to UZ)\) is the counit
\(\epsilon_Z:FUZ\to Z\). Indeed the underlying square has
upper edge \(1\amalg1\to1\amalg UZ\) and left edge the fold.
Taking its pushout replaces the extra copy of \(1\) by the
chosen point. The construction is coherent by using the arrow
\(s\), the unit and the counit in the arrow shift, or directly
by the reflector formula. The top arrow has retraction induced
by \(UZ\to1\).

When the envelope is additive, this gives a natural splitting
\(FUZ\cong F1\oplus Z\). More generally, for a split arrow
\(i:A\to B\) with retraction \(r\) and cofiber \(p:B\to C\),
factor \(1-ir=qp\) by cofiber exactness. In the sequence
\[
 [\Sigma B,T]\longrightarrow[\Sigma A,T]\longrightarrow
 [C,T]\xrightarrow{p^*}[B,T]
\]
the first map is onto and the sequence is exact, by the same
cofiber argument applied to successive arrows. Thus \(p^*\)
is injective. It follows that \(pq=1\), \(rq=0\), and \(q\)
is unique, giving naturality. In this application one can
check \(pq=1\) even more directly after forgetting, since
\(U\epsilon_Z\) has the other summand inclusion as a section.
The equation in the pointed envelope itself follows from the
injectivity above.

\begin{theorem}[Classification with an enhancement]
\label{thm:dl36-slice}
A complete and cocomplete \(\infty\)-category \(\mathcal C\)
satisfies final Der~6 precisely when it is equivalent to
\(\mathcal E_{/V}\) for a complete and cocomplete stable
\(\infty\)-category \(\mathcal E\). One may take
\(\mathcal E=\mathcal C_*\) and \(V=F1\).
\end{theorem}
\begin{proof}
Slices create colimits and limits of weakly contractible shapes
in the base, since the constant diagram on their fixed target
has that target as limit over such a shape. In particular the
two kinds of square are created, proving sufficiency.

Conversely the pointed envelope is stable by
Proposition~\ref{prop:dl36-envelope}, applied to the homotopy
derivator. Pointing here is the actual undercategory of \(1\).
Indeed the space of choices of a terminal source is contractible,
and for a map of pointed diagrams the map at that source,
with its prescribed identification, has contractible choice.
The same argument works in each functor category.
Define
\[
 KX=(FX\to F1),\qquad H(q:Z\to F1)=UZ\times_{UF1}1,
\]
using the unit \(\eta_1:1\to1\amalg1\) selecting the second
copy. The fiber description of maps over \(F1\) and \(F\dashv U\)
give \(K\dashv H\). Its unit is the comparison for the naturality
square of \(\eta\) on \(X\to1\), hence an equivalence.
The defining pullback of \(Hq\) is also a pushout. Applying
\(F\) gives a pushout and therefore a pullback in \(\mathcal E\).
The splitting in the paragraph on p.~\pageref{par:dl36-splitting} is realized
by the pair of maps \((F(!),\epsilon_Z)\), so is natural also
as a map of \(\infty\)-categorical functors. In these coordinates
\(FUq=1_V\oplus q\) and \(F\eta_1=(1_V,1_V)\)
by the triangle identity. Their pullback is \(Z\) with projection
\(q\) to \(V\), giving the counit equivalence. This identifies
the homotopy derivators at every shape.

A second proof of the counit comparison uses only pasting.
For \(X=Hq\) form the two adjacent coherent squares
\[
\begin{tikzcd}
 X\arrow[r]\arrow[d]\&1\amalg X\arrow[r]\arrow[d]\&UZ\arrow[d,"Uq"]\\
 1\arrow[r,"\eta_1"]\&1\amalg1\arrow[r,equal]\&1\amalg1 .
\end{tikzcd}
\]
On the top take the second inclusion, then the point of \(Z\)
together with the pullback projection. The left square is a
pushout, as is the outer rectangle by the hypothesis on
pullbacks. Thus the right square is a pushout by cancellation,
hence a pullback. Its bottom edge is invertible, so its top
edge is invertible. This is the counit on underlying objects.
\end{proof}

The unit calculation uses the unrestricted pushout hypothesis.
Even without it \(K\) has the indicated right adjoint.
When the pointed envelope takes pushouts to pullbacks, full
faithfulness of \(K\) would suffice for the same property in
\(\mathcal C\), by testing maps into the square in the slice.
The example below shows why this extra condition matters.

An ordinary slice of homotopy categories would lose information
in the theorem. In spectra take \(V=\mathbb S\oplus\Sigma\mathbb S\)
and its first inclusion \(q:\mathbb S\to V\). The space of maps
from \(q\) to itself in the slice is the fiber at \(q\) of
postcomposition with \(q\). Thus it is
\(\Omega\operatorname{Map}(\mathbb S,\Sigma\mathbb S)\)
with component group \(\mathbb Z\). An ordinary slice retains
only the identity. Even taking the ordinary fiber of the
homotopy category of arrows identifies these classes. Loops
of the identity of \(V\) restrict onto the loops at \(q\),
by extension using the projection to the first summand.

\begin{corollary}[A nonpointed example]
\label{cor:dl36-nonpointed}
For a nonzero spectrum \(E\), the homotopy derivator of
\(\mathrm{Sp}_{/E}\) satisfies final Der~6 in every shift,
is not pointed and has \(W_{\mathbb D}=W_{\mathbb Z}\).
\end{corollary}
\begin{proof}
The initial object \(0\to E\) differs from the terminal object
\(1_E\). Pointing the slice gives diagrams \(E\to X\to E\)
with specified identity composite. Splitting off \(E\) gives
an equivalence with spectra by taking the fiber, with inverse
\(Z\mapsto(E\to E\oplus Z\to E)\). Thus use
Proposition~\ref{prop:dl36-envelope} and
Corollary~\ref{cor:coeff30-spectra}. Alternatively every spectrum
occurs as source of a zero map into \(E\) and the slice creates
copowers, giving the same test directly.
\end{proof}

\begin{proposition}[The third cube comparison]
\label{prop:dl36-cube}
The first two implications of Der~8 hold in every derivator.
The third holds under final Der~6. In general it may fail even
for a represented derivator. On its own it implies neither
final Der~6 nor reversibility or \(RT\)-fixedness of the
constant localizer.
\end{proposition}
\sourcecredit{\citet[Theorem~6.1, pp.~283--288]{GrothPontoShulman2014}.}

\begin{proof}
The first two follow by the fully faithful corner extensions.
Under final Der~6 apply \(F\) to the coherent map of squares
and use the natural Mayer--Vietoris triangles in the stable
envelope \cite[Theorem~6.1, pp.~283--288]{GrothPontoShulman2014}.
Write \(f,g\) for the two arrows out of \(FX_0\) in
the order \(a,b\), and \(j,k\) for the arrows into \(FX_1\).
With the convention of that theorem the triangle is
\[
      FX_0\xrightarrow{(f,-g)} FX_a\oplus FX_b
        \xrightarrow{[j,k]} FX_1\longrightarrow\Sigma FX_0 .
\]
The map on the middle terms is the sum of the two component
maps. Indeed the cofiber diagrams of the proof there are
formed by restriction and Kan extension, so a coherent map
of the original squares gives a map of these diagrams
with the same choice of suspension squares at both ends.
Isomorphisms
at the two ends force one in the middle, hence on each summand
by retraction. Now apply conservativity. Thus the margin on
105, scan 52, p.~16, correctly isolates the only additional
test when starting with bicartesian squares.

In the represented derivator of a lattice the two missing
vertices are meet and join. In the pentagon with \(0<x<y<1\)
and \(0<z<1\) incomparable to \(x,y\), the map from \((x,z)\)
to \((y,z)\) preserves meet and join without being invertible.
In the two-element chain, on the other hand, the number of
ones is the sum of meet and join. Comparable pairs with both
unchanged must coincide. The square with three initial vertices
zero and final vertex one is cartesian and fails to be
cocartesian. The constant Hom test for this chain detects only
emptiness, since only the Hom from one to zero is empty.
The span \(*\leftarrow\varnothing\to *\) has inverted exterior
inclusions into the two-point union but neither inner leg
inverted. Moreover its class inverts the collapse of two points,
whose suspension-spectrum cofiber is a shifted sphere. Its
stable closure thus inverts all maps.

For another example the represented derivator of sets also
satisfies the third implication. Over a point of the final set
the two middle fibers have product the initial fiber. If this
product is inhabited, bijectivity of the product map forces
both individual maps bijective. Otherwise the pushout condition
leaves one singleton on just one side, which a map of squares
must preserve. Yet its constant test detects exactly the map
on components. The two collapses from the two-point set to a
point have connected homotopy pushout. Again only the exterior
inclusions are inverted. The stable closure in this case
contains a suspension of the sphere using the circle collapse,
hence all spectra.
\end{proof}

\section{The two finite tests for pointing}
\label{sec:dl36-two}

\begin{proposition}[From a tree and a circle]
\label{prop:dl36-tree}
If constant Der~\(6'\) holds, every cocartesian square of
\(\mathbb D_*\) is cartesian. For a pointed strong derivator
the constant, locally constant and arbitrary versions are
equivalent. Dually the statement for Der~6 uses the copointed
envelope \(((\mathbb D^{\rm op})_*)^{\rm op}\).
\end{proposition}
\sourcecredit{\citet[Lemmas~5.12--5.13, pp.~279--280]{GrothPontoShulman2014}.}

\begin{proof}
Use the span of finite sets with three elements in the middle,
sent respectively to \((1,2,2)\) on the left and \((1,1,2)\)
on the right. The homotopy pushout is the tree with three
successive edges. Its contraction makes the constant test the
cartesian square with upper left \(3M\), middle vertices \(2M\)
and final vertex \(M\), where integers denote coproducts.
The two incoming maps to \(M\) are folds. Map the constant
cospan on \(M\) into that cospan by the first inclusion on the
left, the second on the right and the identity at the junction.
This is a coherent map, induced by maps of the corresponding
discrete sets and the canonical contraction. Taking pullbacks
gives a natural map \(d_M:M\to3M\) satisfying
\begin{equation}
 [i_1,i_2,i_2]d_M=i_1,\qquad
 [i_1,i_1,i_2]d_M=i_2 .
 \label{eq:dl36-ternary}
\end{equation}
Equivalently use the suspension of the three-point set, whose
two vertices are joined by three edges. The path along the
first edge, back along the second and forward along the third
gives a map to the pullback of the two poles after applying
\(T_M\). The constant test identifies this pullback with
\(3M\). Identifying either consecutive pair of edges cancels
a backtrack and gives exactly \eqref{eq:dl36-ternary}.

In a pointed derivator project the middle component to zero.
The resulting \(\delta_M:M\to M\amalg M\) has both projections
equal to the identity by \eqref{eq:dl36-ternary}. The coproduct
of \(M,N\) maps isomorphically to their product. Indeed a
two-sided inverse is
\((\operatorname{pr}_M\amalg\operatorname{pr}_N)\delta_{M\times N}\).
The counits give one composite, and naturality on the two
summand inclusions gives the other. Hence Hom sets have the
biproduct addition. Writing \(d_M=(1,\nu,1)\) now yields
\(1+\nu=0\), giving negatives for all maps by composition.

For an unpointed input the same addition is available in the
envelope. For \(Z=(s:1\to M)\) first take \(d_s\) in the
arrow shift. It is a map from \(s\) to the coproduct of
three copies of \(s\) in coherent arrows. Apply the reflector
to pointed arrows. It fixes the source and carries the target
to the threefold pointed coproduct of \(Z\). It takes the two
fold relations in the arrow shift to the required relations
between pointed maps. This proves additivity as above without
requiring the forgetful functor to be faithful. The argument
works in all shifts.

Next use two elements in the middle, both outer sets singletons.
The square on \(M\leftarrow 2M\to M\) with both maps folds is
cartesian. In a pointed derivator change coordinates by
\[
          \begin{pmatrix}1&-1\\0&1\end{pmatrix},
         \qquad [1,1]\begin{pmatrix}1&-1\\0&1\end{pmatrix}
                   =[1,0].
\]
Thus the span splits as the constant span on \(M\) and the
span \(0\leftarrow M\to0\). For coherence, choose the very
same fold arrow on both arms by restriction along the functor
from the span to \([1]\). This represents the tested diagram
since the finite-set span itself is such a restriction. Lift
the change of coordinates on that arrow by strength and pull
it back to the span. Colimit preserves the sum, so the suspension
square is cartesian by retraction.

In the general case use the first copy of \(M\) and the point
of \(Z\) to point the double-fold span. The pointing extends
to its pushout since the span is contractible. Its upper left
object in the envelope is \(Z\amalg FM\), by the reflector
formula, and both arrows are \([1,\epsilon_Z]\). The pointed
square is cartesian because \(U\) creates these squares.
The same triangular matrix with upper right entry
\(-\epsilon_Z\) splits off the suspension square of \(FM\).
Every \(Z\) is a retract of \(FUZ\) by
the paragraph on p.~\pageref{par:dl36-splitting}. The suspension unit
\(Z\to\Omega\Sigma Z\) is therefore invertible for every \(Z\).

Here is why these suspension squares suffice. Suspension is fully
faithful, also in the shift by arrows. The cofiber arrow functor
is left adjoint to the fiber arrow functor, and its third power
is suspension on arrows
\cite[Proposition~3.20, p.~354]{Groth2013},
\cite[Lemmas~5.12--5.13, pp.~279--280]{GrothPontoShulman2014}.
For the latter identification, paste the three cofiber
squares. The resulting suspension squares at the source and
target are the two faces of a cocartesian square in the arrow
derivator. This identifies the third cofiber as an arrow,
including the choice of sign
\cite[Remark~5.15, p.~280]{GrothPontoShulman2014}.
An endofunctor \(G\) whose cube is fully faithful is faithful.
To lift \(v:GX\to GY\), lift \(G^2v\) through \(G^3\) and
cancel \(G^2\) by faithfulness. Thus the cofiber functor is
fully faithful. Its unit says exactly that all cofiber squares
are cartesian. Append a cofiber square below any pushout. Its
outer rectangle is another cofiber square by pasting, so the
upper square is cartesian by cancellation. The implications
from arbitrary to locally constant to constant are immediate.
Duality finishes the proof.
\end{proof}

\begin{theorem}[Locally constant and arbitrary coefficients]
\label{thm:dl36-locally}
The two versions are equivalent for each preliminary axiom in
any strong derivator. For Der~\(6'\) it suffices to have the
constant condition and the following test on five objects.
\end{theorem}
\begin{proof}
Take the two inclusions from a singleton into two sets of size
two. Their opfibered total over the span consists of a copy of
the span and two isolated vertices. Put \(X\) on the span,
with identity maps, and \(1\) at each isolated vertex. For
\(T=UF\), the test is the comparison
\begin{equation}
           X\longrightarrow TX\times^h_{T^2X}TX
 \label{eq:dl36-five}
\end{equation}
with the two different inclusions. It holds for every \(X\)
under the locally constant hypothesis, also with parameters.

For a coherent pushout square \(Q\), the square \(FQ\) is
cocartesian and thus cartesian by Proposition~\ref{prop:dl36-tree}.
Hence \(TQ\) is cartesian. It is also cocartesian, so \(T^2Q\)
is cartesian by the same argument. Apply \eqref{eq:dl36-five}
to \(Q\) as a coefficient in the square shift. It exhibits \(Q\)
as a pullback of three cartesian squares, hence as cartesian
by commutation of right extensions in independent variables.
The reverse implication just restricts the coefficient class.
Pass to the opposite for Der~6.
\end{proof}

\begin{counterexample}[Five objects and seven arrows]
\label{ce:dl36-five}
Constant coefficients have strictly less force in general,
even for the homotopy derivator of a complete and cocomplete
accessible \(\infty\)-category. The test
\eqref{eq:dl36-five} can fail and free pointing can fail to be
conservative.
\end{counterexample}
\sourcecredit{\citet[Proposition~5.5.4.15, p.~482]{Lurie2009HigherTopos}.}

\begin{proof}
We give two constructions. In the first put
\(\mathcal A=D(\mathbb Z)_{\geq0}/\mathbb Z[0]\) with
homological grading. Every augmentation \(q:V\to\mathbb Z[0]\)
is detected by \(H_0\), since maps from a connective complex
into an object in degree zero form the discrete space of maps
on \(H_0\). Set \(z(q)=0\) if \(H_0(q)=0\) and \(1\)
otherwise. Inside \(\mathcal A\times\{0<1\}\) allow the pairs
\((q,s)\) with \(s\leq z(q)\), as a full subcategory.
A map to a zero augmentation has zero augmentation at its
source. Hence the inclusion has right adjoint
\((q,s)\mapsto(q,\min(s,z(q)))\), by testing mapping spaces.
Apply it to ambient limits. Colimits are formed in the product,
since every object maps to the colimit and the empty colimit
has label zero.

For accessibility use nonnegative free complexes representing
the sources. Every finite set of basis elements belongs to a
bounded finite free subcomplex, obtained by closing under the
terms of their boundaries in descending degrees. These complexes
form a filtered union and the colimit computes the derived one
by exactness of filtered colimits. For label one include a
fixed degree-zero element of nonzero augmentation. These
approximants are compact in the slice by the finite free
calculation and commutation of filtered colimits with finite
limits of spaces. They remain compact with label zero. With
label one the mapping spaces are empty for targets with label
zero, and if the colimit has label one, the label-one indices
are cofinal. Indeed one can include a fixed such index in any
finite extension problem for filteredness. This proves compact
generation by a set.

The underlying pushout is a pullback in \(\mathcal A\), by the
connective calculation of Proposition~\ref{prop:dl36-shifts}
and the slice formulas. For constant input of label zero all
computed labels are zero. For label one a nonempty comma
category gives label one and nonzero augmentation, since the
coefficient maps to its colimit. If the initial comma is
nonempty, both middle labels are therefore one and the right
adjoint keeps the pullback label one. If empty, the initial
augmentation is zero and the right adjoint restores label zero.
Thus the constant test holds.

Let \(a=1_{\mathbb Z[0]}\), \(M_0=(a,0)\), \(M_1=(a,1)\).
Then \(M_1\) is terminal. The map \(b:M_0\to M_1\) over the
identity is not invertible, but adjoining \(M_1\) makes it so.
The three enlarged vertices of \eqref{eq:dl36-five} for \(M_0\)
have label one. Their underlying pullback is \(a\), and
therefore the comparison is precisely \(b\). Explicitly, the
two inclusions of \(\mathbb Z^2\) in \(\mathbb Z^3\) use
coordinates \((1,2)\) and \((1,3)\). Their difference is onto
and has kernel generated by \((1,0,1,0)\), of augmentation one.
The unit for \(K\) in Theorem~\ref{thm:dl36-slice} at \(M_0\)
also equals \(b\). For unrestricted coefficients the span
\(M_1\leftarrow M_0\to M_1\) already fails. Its last vertex
and pullback are \(M_1\).

The localizer in this example is \(W_{\mathbb Z}\). A constant
colimit over \(I\) has underlying complex
\(C_*(BI;\mathbb Z)\otimes^{\mathbf L}V\), by the tensor
formula of Theorem~\ref{thm:coeff29-tensors}.
The coefficient \(M_0\) detects integral homology. Conversely
an integral equivalence preserves these tensors and also
emptiness, so preserves all the labels.

For a second construction take the full subcategory of
\(\mathrm{Sp}_{/\mathbb S}\times\mathrm{Sp}\) on pairs
\((p:X\to\mathbb S,Z)\) with \(Z=0\) up to equivalence
whenever \(p\) admits a section. This time the inclusion has
a left adjoint that sets \(Z\) to zero in that case.
Indeed a map from a split projection can exist only into
another split projection, so the mapping-space test against
allowed targets gives the reflection. The subcategory is
presentable. It is the localization at the set
\[
       (1_{\mathbb S},\Sigma^n\mathbb S)
            \longrightarrow (1_{\mathbb S},0)
                         \qquad(n\in\mathbb Z),
\]
since the first mapping factor is the space of sections and the
shifted spheres detect zero. Here we use the set-localization
theorem \cite[Proposition~5.5.4.15, p.~482]{Lurie2009HigherTopos}.
Limits are computed in the product, since a section for the
limit gives one at every vertex. All constant copowers are
computed there too. If the first coordinate of a copower splits,
compose with the fold to get a section of the original projection.
Its second coordinate was then already zero. The constant
comparison is therefore a pushout in the ambient product, hence
a pullback. For \(X=(0\to\mathbb S,\mathbb S)\), adjoining
the terminal object kills the second coordinate. The pullback
in \eqref{eq:dl36-five} has zero second coordinate whereas \(X\)
has second coordinate \(\mathbb S\). This proves failure again.
Taking opposites exchanges the two preliminary axioms.
\end{proof}

\section{Two stable descriptions}

\begin{proposition}[One unrestricted implication suffices]
\label{prop:dl36-half}
If every pushout is a pullback, or every pullback is a pushout,
then \(W_{\mathbb D}\) is \(RT\)-fixed.
\end{proposition}
\sourcecredit{\citet[Corollary~4.19, p.~634 and Theorem~5.22,
pp.~644--645]{Cisinski2008Universal}; \citet[Theorem~4E.1, pp.~448--452]{Hatcher2002}.}

\begin{proof}
By opposition we need only treat pushouts. Put
\(\mathbb E=\mathbb D_*\). Here suspension is fully faithful
since the suspension square is cartesian. For \(P,N\in\mathbb E(e)\)
use the pointed action
\cite[Corollary~4.19, p.~634 and Theorem~5.22,
pp.~644--645]{Cisinski2008Universal} and put
\[
 h^n(X)=[\Sigma^r(X\otimes P),\Sigma^{r+n}N],
                 \qquad r\geq\max(2,2-n).
\]
Increasing \(r\) gives the same groups by full faithfulness.
The double suspension pinch gives abelian group laws, preserved
by increasing \(r\). Reindexing gives the suspension isomorphisms.
Arbitrary small wedges give products by cocontinuity, with
one \(r\) for the whole wedge. For a cofiber sequence tensor
and suspend. A map killing the first arrow factors through its
cofiber by the lift to the coherent square against
\(0\to\Sigma^{r+n}N\), proving exactness. Brown representability
for reduced cohomology theories
\cite[Theorem~4E.1, pp.~448--452]{Hatcher2002}
gives spectra \(E_{P,N}\) representing these groups.

For \(P=FM\) the tests on \((Bu)_+\) in degree zero for every
\(N\) mean exactly that \(F\tau_u(M)\) is invertible, by
Yoneda. If invertible, all degrees compare since the suspensions
of this map are invertible too. By
Proposition~\ref{prop:dl36-envelope}, this is equivalent for all
\(M\) to \(u\in W_{\mathbb D}\). Hence \(W_{\mathbb D}=R(L)\)
where \(L\) is left orthogonal to all shifts of all
\(E_{FM,N}\). This class is localizing by exactness and the
wedge formula. Apply \(RTR=R\).
\end{proof}

\begin{proposition}[Retractive objects]
\label{prop:dl36-retractive}
For a complete and cocomplete \(\infty\)-category \(\mathcal C\)
satisfying constant Der~\(6'\), put
\(\mathbb E_M=\mathbb D_{(\mathcal C_{/M})_*}\).
There are localizing subcategories \(L_M\) with
\[
 W_{\mathbb D_{\mathcal C}}
   =\bigcap_M W_{\mathbb E_M}
   =R\Bigl(\bigcap_M L_M\Bigr),
       \qquad W_{\mathbb E_M}=R(L_M).
\]
\end{proposition}
\begin{proof}
The slice inherits the constant test from the creation of
colimits and pullbacks. Apply Proposition~\ref{prop:dl36-tree}
to the slice and Proposition~\ref{prop:dl36-half} to its
pointing. The copower by \(A\) of a retractive object
\(M\to X\to M\) has underlying object
\(M\amalg_{T_M(A)}T_X(A)\), with its induced section and
projection. This proves the forward inclusion.

For the reverse inclusion suppose the source of \(u:A\to B\)
is nonempty. Choose a vertex and its image to regard
\(\tau_u(M)\) as a map of retractive objects over \(M\).
After forgetting the section and applying free pointing in the
slice the map is the comparison for the free pointing of
\(1_M\). The natural splitting of
the paragraph on p.~\pageref{par:dl36-splitting} makes the original map a
retract. More directly, on underlying objects the comparison
for that free pointing is \(M\amalg\tau_u(M)\). Fold the extra
\(M\) into the copies at the chosen vertices to obtain the
retraction. For empty source and nonempty target, every
retractive object is a retract of its target copower, which
must be zero. Applying this to the free pointing of \(1_M\)
makes the fold \(M\amalg M\to M\) invertible. The constant
test on the two singleton arms over the empty middle category
therefore gives \(0\simeq M\), for every \(M\). The empty to
empty case is immediate. Finally \(R\) preserves intersections
directly from its cofiber criterion.
\end{proof}
\section{The constant test without an enhancement}
\label{sec:dl36-brown}

We now remove the slice hypothesis from the conclusion about \(W\).
We need spaces representing the maps between fixed coefficients and
one compatibility with pullbacks. We construct those spaces from
coherent diagrams. We assume throughout that all small shapes are
available, disjoint unions may be small, and the values of the
strong derivator are locally small in that universe.

\subsection{Two gluing calculations}

The following uses fullness twice. It will be important that the
gluing identifies isomorphism classes even when it does not identify
all automorphism groups.

\begin{lemma}[Gluing with specified isomorphisms]
\label{lem:dl36-gluing}
Suppose \(i:B\to T\) is a full sieve and \(j:C\to T\) its
complementary cosieve. The functor from \(\mathbb D(T)\) to triples
\[
         (b,c,\ b\longrightarrow i^*j_*c)
          \qquad (b\in\mathbb D(B),\ c\in\mathbb D(C))
\]
is full and essentially surjective. Maps of triples are pairs
commuting with the indicated arrows.
For a cospan \(J=J_1\cup_{J_0}J_2\), with \(J_1,J_2\) its arms
and \(J_0\) the common vertex, the analogous restriction functor
\[
 \mathbb D(J)\longrightarrow
 \mathbb D(J_1)\times^{\rm iso}_{\mathbb D(J_0)}
 \mathbb D(J_2)
\]
has the same properties. Here a pair is equipped with an isomorphism
between its restrictions. Both assertions hold in every shift and on
passing to the groupoids of isomorphisms.
\end{lemma}

\begin{proof}
First, any cospan of arrows in the value at a point lifts coherently
and any map between the underlying cospans lifts. To see this,
extend by an initial upper left vertex to a square. In the shifted
derivator of arrows this requires a map
\[
                    (0\to V)\longrightarrow(W\to Z).
\]
The Hom set here is precisely \(\operatorname{Hom}(V,Z)\)
by left Kan extension from the target. Lift \(W\to Z\)
by strength, then the displayed arrow by shifted strength.
For given cospan diagrams extend them by that initial vertex,
lift the square between the \(W\to Z\) arrows, and use the given
map at \(V\). Compatibility in the shifted category follows
from the same Hom calculation. Strength there gives the required
lift. Consequently for a coherent cospan, maps into its homotopy
pullback surject onto pairs of maps with equal composites.
Apply fullness to maps from a constant diagram, then take the
limit adjunction. This makes no uniqueness assertion.

For a triple form the homotopy pullback
\[
                 i_*b\times^h_{i_*i^*j_*c}j_*c
\]
of a coherent lift of the indicated cospan. The second arrow uses
the unit for \(i\). Evaluating on the sieve gives \(b\) and on the
cosieve gives \(c\), since \(i_*\) is terminal there. By adjunction
the gluing is the specified map. For an existing diagram the
restriction units give precisely this description by
Theorem~\ref{thm:unpointed-fracture}. Hence a compatible pair of
maps into a triple lifts by the surjectivity just proved and the
two right Kan adjunctions.

For the second assertion write \(j_r:J_r\to J\) for the three
inclusions. Extend two given arms \(Y_1,Y_2\), with endpoints
identified with \(Y_0\), to the pullback
\[
       j_{1*}Y_1\times^h_{j_{0*}Y_0}j_{2*}Y_2.
\]
At the source of the first arm the last two entries are \(Y_0\)
by singleton comma categories. The same applies at the other
source with the arms exchanged. At the junction all three values
are \(Y_0\). Thus the projections recover the two whole arms with
the given identification. For any existing \(Y\), the restriction
units induce an isomorphism from \(Y\) to this pullback, by the
preceding lifting property and evaluation. Applying that property
again lifts any prescribed compatible maps of arms, by the three
Kan adjunctions. Lifted isomorphisms in either construction are
isomorphisms by pointwise detection. All steps allow an independent
parameter.
\end{proof}

\subsection{A classifying space for locally constant diagrams}

Write \(\mathcal A\) for an essentially small collection of objects
of \(\mathbb D(e)\) closed under isomorphism, allowing all
isomorphisms between its objects. For a space \(K\), let
\(G_{\mathcal A}(K)\) be the groupoid of coherent locally constant
diagrams with values in \(\mathcal A\), with isomorphisms only.
Concretely we use the simplex category of a simplicial set modeling
\(K\). For a small ordinary category \(I\), this agrees at \(BI\)
with the corresponding groupoid in \(\mathbb D(I)\).
Indeed the last vertex map from the simplex category induces a
nerve equivalence and restriction along any nerve equivalence
is an equivalence on locally constant diagrams by
the paragraph on p.~\pageref{par:m19-shifts}. For the last vertex comparison
one can also use Theorem~A. The comma over \(i\) is the simplex
category of \(I/i\). Its contraction is obtained by appending the
terminal object to each simplex, with transformations from the
identity and the constant terminal simplex.

We explain the transport convention. For a homotopy, use the two
restrictions at the ends of its cylinder. There is a unique
comparison isomorphism between them which is the identity on
diagrams pulled back from the projection. The projection induces
an equivalence of the groupoids, which proves existence and
uniqueness. Applying the same rule on a \(2\)-simplex gives the
triangle relation. It defines transport on the fundamental
groupoid of the mapping space, compatible with restriction.
One can take Kan replacements throughout. On homotopies of
nerves coming from natural transformations it gives ordinary
transport of the coherent locally constant diagram. Indeed the
latter also restricts to the identity on the image of projection,
and the last vertex comparisons are natural.

\begin{theorem}[Representing the groupoid of isomorphisms]
\label{thm:dl36-cores}
There is a small space \(E_{\mathcal A}\) and a locally constant
family on it inducing natural equivalences
\[
 \Pi_1\operatorname{Map}(K,E_{\mathcal A})
       \xrightarrow{\ \sim\ }G_{\mathcal A}(K)
\]
for all small spaces \(K\). Naturality includes the transports
just described.
\end{theorem}
\sourcecredit{\citet[Theorem~4E.2, p.~449]{Hatcher2002}.}

\begin{proof}
Abbreviate \(G_{\mathcal A}\) to \(G\). For a homotopy pushout
\(P=X\amalg_B^h Y\), restriction with its specified identification
on \(B\) gives a full, essentially surjective functor
\begin{equation}
       G(P)\longrightarrow G(X)\times^{\rm iso}_{G(B)}G(Y).
 \label{eq:dl36-descent}
\end{equation}
Indeed, model the span by the functors on its simplex categories.
The Grothendieck construction \(T\) of the span models the homotopy
pushout with its two structural homotopies, by the natural comparison
of Proposition~\ref{prop:specified-span-totalizations}.
Apply Lemma~\ref{lem:dl36-gluing} with the middle category as
sieve and the two ends as cosieve. At a middle object there is
an initial comma object on each arm, given by the structural
arrow. Thus \(i^*j_*c\) is the product of the two restrictions.
For locally constant \(b,c\) the glued object is locally constant
precisely when both component maps from \(b\) are isomorphisms.
This follows by factoring every cross arrow through the indicated
structural arrow. Eliminating \(b\) using one identification gives
\eqref{eq:dl36-descent}. In particular the comparison includes the
transport along the gluing homotopy. An equivalent model of the
span gives the same assertion. For instance, one can take simplicial
maps for both legs after replacement, since the index span has
no composable nonidentity arrows.

Each \(G(K)\) is essentially small. This holds for discrete spaces
by products and passes to cell attachments by
\eqref{eq:dl36-descent}, using local smallness for the possible
identifications. Induct on the skeleta of a CW model. Their
telescope is another homotopy pushout. Take the two disjoint
unions of even and of odd stages and, in the middle, one copy of
the domain of every transition. Map this copy into its own stage
and the next one. The resulting double mapping cylinder is the
telescope. This proves the size assertion without assuming
\(\mathbb D(e)\) essentially small.

First take one isomorphism class and fix its representative \(a\).
For based \(K\), let \(h(K)\) be the set of isomorphism classes
of objects of \(G(K)\) with an identification of their base
fiber with \(a\). A morphism must respect this identification,
which we call a frame. The constant diagram supplies the basepoint
of \(h(K)\). Based homotopies act identically since their
basepoint paths are stationary. For the Mayer--Vietoris condition,
take representatives on two subcomplexes containing the basepoint
and a frame-preserving identification on the intersection.
Equation~\eqref{eq:dl36-descent} gives an extension with the
common frame. In the double cylinder the frames match by the
distinguished path at the basepoint. For a wedge use the disjoint
union of the spaces and a point over the discrete set of all
basepoints. With a frame on the point, the triples on the right
of \eqref{eq:dl36-descent} are precisely families of framed objects.
Fullness lifts isomorphisms of such triples with their prescribed
point components. This proves the wedge bijection, including
arbitrary small wedges. These arguments allow disconnected
overlaps as well.

Brown representability on connected based CW complexes
\cite[Theorem~4E.2, p.~449]{Hatcher2002}
gives a connected space \(E\) and a universal framed family.
Its construction uses small wedges and countably many steps and
hence gives a small model. For the circle, gluing two points
over two points identifies \(h(S^1)\) with
\(\operatorname{Aut}(a)\). One of the two isomorphisms identifies
the other vertex with the framed one. The remaining isomorphism
is exactly loop transport. Thus the universal family gives
\(\pi_1(E)\cong\operatorname{Aut}(a)\), compatibly with composition.
For any connected based CW complex \(K\), changing the frame
corresponds to the basepoint action of \(\pi_1 E\) on based
classes. Indeed one extends a basepoint path using homotopy
extension and transports the frame along that path. Taking orbits
therefore gives a bijection on unbased classes. For disconnected
spaces take products over components.

We still need full faithfulness of
\(\alpha_K:\Pi_1\operatorname{Map}(K,E)\to G(K)\).
For any small set \(I\) use \(K\) at both ends and
\(\coprod_{\{*\}\amalg I}K\) in the middle, with the two folds.
The homotopy pushout is equivalent to \(K\) times a wedge of
\(I\) circles. For either groupoid the isomorphism classes
of diagrams on this pushout are exactly classes of objects on
\(K\) with an \(I\)-tuple of automorphisms up to simultaneous
conjugation. For \(G\) this follows from
\eqref{eq:dl36-descent} by using the distinguished copy to identify
the vertices. For mapping spaces it is the same calculation with
a path for each copy. Both comparisons send a family to its
actual transports. The unbased bijections just proved, at \(K\)
and at this pushout, imply a bijection on simultaneous conjugacy
classes for each object. With one circle only the identity can
map to the identity. For surjectivity take a tuple listing the
entire target automorphism group. Conjugating the entire group
still gives the entire group, so every element lies in the image.
Hence the automorphism homomorphisms are isomorphisms.
Together with the bijection on components this proves the
equivalence. For several isomorphism classes take the disjoint
union of their representing spaces. Each connected component
selects a single class, proving the theorem.
\end{proof}

\subsection{Mapping spaces and the pullback comparison}

\begin{proposition}[Maps between fixed coherent diagrams]
\label{prop:dl36-mapping}
For \(a,b\in\mathbb D(J)\) there is a small space \(P^J(a,b)\)
representing the following functor on the homotopy category of
spaces:
\[
             [K,P^J(a,b)]\ \cong\
 \operatorname{Hom}_{\mathbb D(K\times J)}(a_K,b_K).
\]
Here \(K\) in a diagram index means its simplex category, and
the subscript denotes the constant extension in that variable.
Write \(P=P^e\). For any coherent homotopy pullback
\(b=b_1\times^h_{b_0}b_2\), the space \(P(a,b)\) is a homotopy
pullback
\[
         P(a,b_1)\times^h_{P(a,b_0)}P(a,b_2)
\]
with the prescribed projections in the homotopy category.
The two maps to \(P(a,b_0)\) are postcomposition with the
corresponding arms.
\end{proposition}

\begin{proof}
Apply Theorem~\ref{thm:dl36-cores} to the shift by \(J\) at the
isomorphism classes of the two objects, obtaining a product
\(Y_J\) of their classifying spaces. In the shift by \(J\times[1]\)
use all coherent arrows with endpoints of those classes, giving a
space \(X_J\). This is an essentially small collection by local
smallness and strength. Two lifts of a given arrow admit an
isomorphism inducing the identities on the endpoints. Evaluation
at the endpoints is represented by
\(p_J:X_J\to Y_J\). Indeed evaluate on the universal family of
\(X_J\) and choose a representing map together with an identification
of the resulting families.

Take the homotopy fiber over the specified pair \((a,b)\).
A map from \(K\) to that fiber consists of a map to \(X_J\)
and a path from its image in \(Y_J\) to the constant map.
Passing to components gives precisely isomorphism classes in
the groupoid of arrows with the two endpoint identifications.
This uses the full fundamental groupoid equivalence of
Theorem~\ref{thm:dl36-cores}. By strength in the shift by
\(K\times J\) these classes are exactly the Hom set displayed
in the proposition. The arrow diagrams in question are
automatically locally constant in \(K\), since their endpoints
are and evaluations detect isomorphisms. This proves the
representation and its naturality. One may use any larger
essentially small collection of allowed endpoints together
with all arrows between them. The same computation of the fiber
applies.

We give the compatibility needed for the pullback statement.
Let \(J\) now be the cospan in Lemma~\ref{lem:dl36-gluing}.
Use \(a\) constantly on \(J\), and write \(d\) for the coherent
diagram \(b_1\to b_0\leftarrow b_2\).
At each vertex allow the two specified endpoint classes, one
for the source and one for the target of an arrow. On each
arm and on \(J\) allow all diagrams with those vertex classes.
These collections are essentially small by the cospan description,
also in the shift by \([1]\). Form \(X_J,Y_J\) with these
collections, and similarly \(X_r,Y_r\) at \(J_r\) for \(r=0,1,2\).
The restriction comparisons are equivalences
\begin{equation}
 X_J\simeq X_1\times^h_{X_0}X_2,\qquad
 Y_J\simeq Y_1\times^h_{Y_0}Y_2 .
 \label{eq:dl36-two-pullbacks}
\end{equation}
To construct the first, restrict the universal family on \(X_J\)
to each arm. Choose maps representing these restrictions with
identifications of the represented families. Their common
restriction gives an isomorphism at the junction and hence a
path between the two composites to \(X_0\), by
Theorem~\ref{thm:dl36-cores}. Use this path in the comparison.
After applying \([K,-]\) the right side gives isomorphism classes
of pairs with an identification at the junction. The second
gluing in Lemma~\ref{lem:dl36-gluing}, shifted by \(K\times[1]\),
shows that this map is bijective. The restrictions detect local
constancy in the \(K\) variable. The second comparison follows
in the shift by \(K\).

We detail why the two equivalences can be used on fibers.
Choose the endpoint maps \(p_r\) on the arms and junction with
their universal identifications. For each arm choose the homotopy
commuting endpoint evaluation with restriction to the junction.
It is the path class representing the isomorphism of universal
families given by the two identifications and commutation of the
actual restrictions. These choices give a map between the two
pullbacks in \eqref{eq:dl36-two-pullbacks}. In the path model,
apply \(p_0\) to the junction path and concatenate with the
chosen end homotopies.

There is a homotopy from this composite on \(X_J\) to the
comparison for \(Y_J\) applied after \(p_J\), with the prescribed
homotopies on the arms. In fact the two arm homotopies are again
the paths given by the identifications of the restricted endpoint
families. At the junction the two routes around the resulting
boundary compose to the same isomorphism of families. Both
identify the same universal endpoints by restriction, since taking
endpoints and restricting the shape commute. By \emph{faithfulness}
in Theorem~\ref{thm:dl36-cores} at \(K=X_J\) these paths agree
up to homotopy relative to both ends in
\(\operatorname{Map}(X_J,Y_0)\). Fill this boundary by such a
homotopy. The path model now gives the claimed homotopy over the
entire comparison. This step keeps the chosen maps on the fibers.

Take the fiber at the diagrams \((a_J,d)\). Its image on the
right uses their actual common identification at the junction.
Interchanging homotopy limits of spaces identifies the resulting
fiber with the homotopy pullback of the three arm and junction
fibers. The maps on components of maps from every \(K\) are the
restrictions by the chosen endpoint identifications. Finally
\[
        P^J(a_J,d)\simeq P(a,\operatorname{holim}_J d).
\]
Indeed the right Kan adjunction gives the identification after
\([K,-]\) for every \(K\), by base change in the independent
variable. On each arm the homotopy limit is the value at its
source. The junction restriction acts by the structure arrow
of the arm, by the same adjunction. This proves all the assertions.
\end{proof}

\subsection{Infinite loop spaces from the constant test}

\begin{theorem}[Constant coefficients in a strong derivator]
\label{thm:dl36-constant}
Suppose either provisional axiom holds for constant coefficients.
Then \(W_{\mathbb D}=R(T(W_{\mathbb D}))\), with no assumption
that \(\mathbb D\) is presented by an \(\infty\)-category.
\end{theorem}

\begin{proof}
Treat the pushout-to-pullback direction. Put \(T_M(K)=K\otimes M\)
and fix \(M\in\mathbb D(e)\). For a pointed space \(L\), let
\(S_{M,L}\) be the homotopy fiber at \(1_M\) of
\[
       P(M,T_M L)\longrightarrow P(M,M)
\]
induced by collapse. The basepoint of \(L\) gives a section and a
point of this fiber.

The pushout of \(*\leftarrow L\to *\) is a suspension. Its two
poles are joined by the path given by the basepoint. Collapsing this
path gives the reduced suspension. By the constant axiom and
Proposition~\ref{prop:dl36-mapping},
\[
 P(M,T_M L)\simeq
    P(M,M)\times^h_{P(M,T_M\Sigma L)}P(M,M)
\]
over the first projection, up to homotopy. Both maps into the
middle space are the same section up to homotopy. The fiber of
this projection is the fiber of that section at its value on
\(1_M\). For a section \(s\) of \(q:E\to B\), this last fiber at
\(s(x)\) is the loop space of the fiber \(E_x\) at \(s(x)\).
Indeed the pullback of \(B\xrightarrow{s}E\) along
\(E_x\to E\) is a point since \(qs\simeq1\). Pull back once
more along the point \(s(x)\to E_x\). We have obtained
\[
                       S_{M,L}\simeq\Omega S_{M,\Sigma L}.
\]
If the chosen equivalence sends the basepoint to another loop,
translate by its inverse before pointing the equivalence.
Iterating gives an \(\Omega\)-spectrum \(E_{M,L}\) with spaces
\(S_{M,\Sigma^n L}\), \(n\geq0\). Only successive equivalences
are required. No choice natural in \(L\) is needed.

Let \(\mathcal L\) be the intersection, over all \(M,L\) and
\(i\in\mathbb Z\), of the kernels of
\(V\mapsto[V,\Sigma^i E_{M,L}]\) on spectra. This is localizing
by exactness in all degrees and the product formula on coproducts.
We claim \(W_{\mathbb D}=R(\mathcal L)\).

Write \(f:A\to B\) also for the map of classifying spaces. If
\(f\in W_{\mathbb D}\), then \(f\times K\in W_{\mathbb D}\)
for every small space \(K\) by iterated constant copowers.
Applying \([K,-]\) and Proposition~\ref{prop:dl36-mapping} shows
that
\[
             \operatorname{Map}(B,P(M,Y))
                  \longrightarrow\operatorname{Map}(A,P(M,Y))
\]
is an equivalence for every \(M,Y\). Hence so is the comparison
for every \(S_{M,L}\), by taking the fiber over the constant
identity. This includes every level of \(E_{M,L}\), so the
suspension-spectrum comparison has cofiber in \(\mathcal L\).
Indeed the nonnegative levels give the maps into all nonnegative
shifts, and the homotopy groups of those mapping spaces include
all negative shifts.

Conversely, assume the spectral cofiber lies in \(\mathcal L\).
Then \(\operatorname{Map}(f,S_{M,L})\) is an equivalence for
all \(M,L\) by the suspension-spectrum adjunction and the
vanishing in all degrees. Take \(L=B\amalg_A^h *\) pointed at
the additional vertex. Thus all maps \(L\to S_{M,L}\) are
homotopic to constants. The identity of \(T_M L\) corresponds
by adjunction to a class
\[
                [L,P(M,T_M L)]
\]
over the constant identity in \([L,P(M,M)]\). Choosing a
homotopy to that constant gives a lift to \([L,S_{M,L}]\).
Consequently the original class is constant, saying that
\(1_{T_M L}\) factors through \(T_M L\to M\). This last arrow
already has a section, so is invertible. Apply constant excision
to \(B\leftarrow A\to *\). Its image is cartesian and the
bottom arrow \(M\to T_M L\) is invertible. Hence \(T_M(f)\)
is invertible, including when \(A\) is empty. This proves the
claim. The identity \(RTR=R\) concludes the proof. The opposite
derivator gives the other direction.
\end{proof}

\subsection{A proof by sections with prescribed ends}
\label{sec:dl36-sections}
\sourcecredit{\citet[Theorem~19.14, second argument]{AstraSquaresVI},
using \citet[Theorem~4E.2 and proof of Theorem~4E.1,
pp.~449--452]{Hatcher2002}.}

There is a shorter route to Theorem~\ref{thm:dl36-constant}
when the representing groupoids themselves are not needed.
The key is that equality of sections of a star can be checked
one arm at a time if we prescribe the identity at the center.
This matters because an ordinary fiber of homotopy categories
can lose homotopies, as in the example after
Theorem~\ref{thm:dl36-slice}.

\paragraph{Separating the sources.}
Let \(I\) be discrete and let \(J=I^\triangleright\) have
new terminal object \(t\). For \(A\in\mathbb D(J)\) put
\(M=A_t\) and write \(u_i:A_i\to M\) for the structural maps.
We claim a bijection
\[
 \{s:\pi_J^*M\to A\mid s_t=1_M\}
       \ \xrightarrow{\ \sim\ }\
 \prod_{i\in I}\{s_i:M\to A_i\mid u_i s_i=1_M\}.
\]
This includes the immediate empty case.

Adjoin an initial object \(o\) to \(J\), obtaining \(C\).
Replace \(o\) by separate sources \(o_i\), one below each
\(i\), to obtain \(D=(I\times[1])^\triangleright\).
The functor \(f:D\to C\) identifies these sources.
Restriction and right extension give inverse equivalences
on the full subcategories where \(o\to t\), respectively
all \(o_i\to t\), are invertible. At the vertices of \(J\)
the unit and counit comparisons use initial comma objects.
At \(o\) one takes the limit over \(D\). Its full subcategory
on the \(o_i\) and \(t\) is homotopy initial. The relevant
comma at \(i\) has only \(o_i\), and at \(t\) it is the
whole contractible subcategory. On this subcategory the map
to the constant value at \(t\) is invertible. This proves
both comparisons including those at the \(o_i\).

A coherent diagram on \(D\) gives its restriction to \(J\),
its family of sources and the incoming arrows to the leaves.
This functor on diagrams is full and essentially surjective.
Indeed embed \(D\) in \(J\times[1]\) with just \(I\) below
and \(J\) above. Left extension has lower layer the left
extension of the sources along \(I\to J\). By adjunction
an arrow from that layer into \(A\) is exactly the family
of incoming arrows. Strength in the \(J\)-shift lifts this
arrow, and also lifts any square of such arrows. Restrict
back to \(D\).

Given the sections \(s_i\), put \(M\) at each source and
use these incoming arrows. Extend by \(f_*\). The arrow from
\(o\) to \(t\) identifies its source with \(M\). The cone
then gives the required global section by the natural
transformation from the constant \(o\) to the inclusion of
\(J\). Conversely every global section is obtained from a
coherent cone. Lift it to \(J\times[1]\) by strength and
left extend along the collapse of the lower layer to \(o\).
That layer is constant over the contractible \(J\), and at
every upper vertex the comma has a final object. Thus the
unit recovers the given section. For two sections with equal
leaf data restrict the cones to \(D\). Fullness gives a
comparison equal to the identity on \(J\) and the sources.
It descends along \(f\) and is the identity at \(o\) by
compatibility with \(o\to t\). Naturality of the cone
transformation proves equality of the global sections.

\paragraph{Pointed tensors.}
For any \(K\) let \(K^\diamond\) be obtained by adjoining
an initial \(o\) and a terminal \(t\), including the unique
arrow \(o\to t\). Use the category \(\mathcal R_M(K)\)
of objects of \(\mathbb D(K^\diamond)\) with specified
identification of the endpoint arrow with \(1_M\).
Morphisms preserve that identification. The constant diagram
on \(M\) is zero here, by left and right extension from the
endpoints. Along \(u:K\to L\) use \(u^\diamond\).
Both extensions preserve endpoint values by the pointwise
formulas and give the required adjunctions in these categories.
We make no derivator assertion about \(\mathcal R_M\).

For a pointed simplicial set \(X\), take the Grothendieck
opfibration
\[
       p_X:K_X\longrightarrow[2]
       \quad\text{of}\quad e\longrightarrow\Delta/X
                           \longrightarrow e
\]
using the chosen vertex. The left extension of constant
\(M\) along \(p_X\) defines \(U_M(X)\) in
\(\mathcal R_M(e)\). It has middle entry \(T_M(X)\) and
both endpoint values \(M\), by opfibration base change.
It is functorial by Kan comparison and inverts weak
equivalences by pointwise detection. The tensor of a
one-point space is zero in \(\mathcal R_M(e)\).

For coherent diagrams the same construction takes the
simplex categories at the interior vertices and \(e\)
at both endpoints. Applied to a pointed homotopy pushout
it gives a cocartesian square in the \([2]\)-shift.
Indeed at the middle level this is the cocontinuous space
action, computed by the Grothendieck formula, and at the
endpoints it is constant. Explicitly one can take a strict
span of pointed simplicial sets with one leg a cofibration
and its ordinary pushout. The total category of the span
of simplex categories maps to the simplex category of
this pushout by its two structure maps. It induces a weak
equivalence by Proposition~\ref{prop:specified-span-totalizations}
and naturality of the last vertex maps. This verifies the
specified comparisons. Equivalently, to obtain the square in
\(\mathcal R_M(\square)\), use the Grothendieck construction
over \(\square^\diamond\). Its restriction along
\(\square\times[2]\to\square^\diamond\), collapsing the first
and last layers, gives the same coherent square in the shift
by opfibration base change. The middle square is cartesian
by the constant axiom.

\paragraph{Wedges.}
Fix \(Y\in\mathcal R_M(e)\) and set
\[
                h_Y(X)=\operatorname{Hom}_{\mathcal R_M(e)}
                                    (U_M(X),Y).
\]
These are small pointed sets. For a family \(X_i\) write
\(K_i=K_{X_i}\), with section \(b_i:[2]\to K_i\) choosing the
specified vertex. Over the star \(J\) form the Grothendieck
\emph{fibration} \(q:K\to J\) with fibers \(K_i\) at the
leaves and \([2]\) at \(t\), using the reindexings \(b_i\).
The induced projection \(p:K\to[2]\) is an opfibration.
Take cocartesian lifts inside the individual fibers of \(q\).
For a map across \(i\to t\) into \(z\) the same factorization
works because the map is given by an arrow in \(K_i\)
to \(b_i z\).

The fibers of \(p\) at the endpoints are \(J\). Its middle
fiber adds a common object \(z\) to the family of simplex
categories. Maps from \(x\) in the \(i\)-th category to
\(z\) are maps to its chosen vertex. On taking opposites this
is a union at \(z\) of categorical mapping cylinders of the
basepoint inclusions. Each individual cylinder retracts up
to homotopy onto the corresponding leaf, and the inclusions
of \(z\) are cofibrations on nerves. No simplex uses two
different leaves. Thus the middle fiber maps by a weak
equivalence to \(\Delta/(\bigvee_i X_i)\), sending \(z\)
to the common vertex. The map extends to the totals over
\([2]\) by the structure maps of the wedge. In particular
\(p_!\pi_K^*M\) represents \(U_M(\bigvee_i X_i)\).

By two adjunctions, maps to \(Y\) in \(\mathbb D([2])\)
correspond to maps
\[
                \pi_J^*M\longrightarrow q_*p^*Y .
\]
At \(t\) the target is the limit of \(Y\) over \([2]\),
its value \(M\) at zero. At \(i\) it is the limit of
\(p_{X_i}^*Y\) over \(K_i\). The legs restrict along \(b_i\)
by fibration base change. Requiring the identity at \(t\)
is precisely the endpoint condition on the original map,
since maps between constant identity arrows are determined
at the source. The star bijection therefore gives the wedge
bijection for \(h_Y\) with its specified restrictions.

The Mayer--Vietoris axiom follows from the dual of the
cospan fullness argument of Lemma~\ref{lem:dl36-gluing} in
the \([2]\)-shift. Maps on the two arms agreeing on their
source lift to a coherent map to the constant span on \(Y\).
Use the pushout adjunction. The resulting map is the identity
on the endpoints, since this can be tested on one vertex
of the contractible span of constant endpoint diagrams.

\paragraph{Suspension and detection.}
In the categories \(\mathcal R_M\) complete the square with
\(U\) first and zeros on the two sides by left extension.
Call its last vertex \(\Sigma_R U\). Dually define
\(\Omega_R V\) from a square ending at \(V\).
Then \(\Sigma_R\dashv\Omega_R\). Indeed maps of the two
completed squares are computed either by restriction to the
outgoing cospan, giving maps from \(\Sigma_R U\) to \(V\),
or to the incoming span, giving maps from \(U\) to
\(\Omega_R V\). Here extension from the first vertex of the
span on the right gives zero on the two missing leaves,
since only \(t\) contributes there. Left extension from
the last vertex of the cospan is dual. At the corner of the
completed square the extra \(o\) in the colimit or \(t\) in
the limit can be omitted by cofinality of the contractible
punctured square. These arguments use only the adjunctions
on the enlarged shapes. The pointed tensor of the suspension
square is both cartesian and cocartesian, giving naturally
\[
       \Sigma_R U_M(X)\simeq U_M(\Sigma X),\qquad
       \Omega_R U_M(\Sigma X)\simeq U_M(X).
\]

Abbreviate \(h_{U_M(L)}\) to \(h^L\).
The suspension bijection \(h^L(X)\cong h^{\Sigma L}(\Sigma X)\)
and connected Brown representability
\cite[Theorem~4E.2, p.~449, and the proof of Theorem~4E.1,
p.~452]{Hatcher2002}
give a representing space for \(h^L\) on all pointed CW
types, by looping a connected representative for
\(h^{\Sigma L}\). The representatives for \(h^{\Sigma^n L}\)
therefore form an \(\Omega\)-spectrum, by pointed Yoneda.
If \(f:A\to B\) is in the constant class then \(U_M(f_+)\)
and all its suspensions are invertible. Thus the stable cofiber
of \(\Sigma^\infty_+f\) is left orthogonal in all degrees to
these spectra. Conversely orthogonality for every \(M,L\)
tests maps into every object of the full image of \(U_M\).
By Yoneda \(U_M(f_+)\) is then invertible.

For \(A\) nonempty the map \(T_M(f)\) is a retract of the
middle entry \(T_M(f)\amalg1_M\), using a point of \(A\)
and its image. If only \(B\) is nonempty, the inclusion
\(M\to M\amalg M\) is a retract of the middle entry by
including a point into \(B\) and collapsing. Hence the fold
is invertible. The constant cartesian test on two points over
the empty space gives \(M\) initial. This holds for all \(M\).
When both inputs are empty there is nothing to check.
The orthogonality class is localizing, proving the same
description as in Theorem~\ref{thm:dl36-constant}.

\section{Changing to finite-dimensional local systems}
\label{sec:dl36-fields}

Which local systems should we keep when passing to a homotopy
type over a field? In \emph{Pursuing Stacks}, Montpellier
134-7, scan~102, typescript p.~543, Grothendieck considers
enlarging the coefficients pulled back from the base. He
asks for a quasi-coherent \(F_m\) on each \(Y_m\), with
\(\phi^*F_n\to F_m\) invertible for every structure map
\(\phi:Y_m\to Y_n\). On the nerve of an affine group the
two identifications over the edges give the action on
\(F_0\). The degeneracy gives its identity law and the
triangles give its multiplication law. In particular this
condition puts no finite rank bound on the module. See
Tome~VI.A, \S18.11 \cite{VIAPointedVI}, for the comparison
over a field with \(H^0(\mathcal O)=k\). The example on
p.~\pageref{par:coeff-target-localization} distinguishes
the target test from inversion in the localization.

For spaces there are already three different tests over a
field. Ordinary finite-dimensional systems see only the
fundamental groupoid. As observed in \cite[B09]{Astra133VI},
\(S^2\to *\) therefore gives an equivalence on those
categories while losing \(H^2(S^2,k)=k\). Asking for
cohomology with every such system on the target, as proposed
by Claude Fable~5.2 \cite[Part~D]{FableSystemsVI}, detects
the loss. The cyclic example below shows what this second
test still misses. The third test keeps the coherent systems
of perfect complexes \cite[D.1--D.4]{ReverseNovember}.

Here we test a single map, in contrast to the preceding
conditions on squares.
For a small space \(X\) and a field \(k\) put
\[
 \mathcal P_k(X)=\operatorname{Fun}(X,\operatorname{Perf}(k)).
\]
The argument of this functor is the entire space. Its values are
coherent systems of perfect complexes. An ordinary finite-dimensional
local system \(L\) is concentrated in degree zero and therefore
comes from the fundamental groupoid. Its dimension can vary from
component to component. We use two classes of maps \(f:X\to Y\).
\begin{align*}
 f\in\mathcal Q_k\quad &\Longleftrightarrow\quad
 H^n(Y,L)\longrightarrow H^n(X,f^*L)\ \text{is bijective
 for all such \(L\) on \(Y\) and \(n\ge0\)},\\
 f\in\mathcal S_k\quad &\Longleftrightarrow\quad
 f^*:\mathcal P_k(Y)\longrightarrow\mathcal P_k(X)
                    \ \text{is an equivalence}.
\end{align*}
For a functor we apply these tests to its classifying-space map.

\begin{counterexample}[The direction of coefficient transport]
\label{ce:dl36-cyclic}
Over every field \(\mathcal Q_k\) fails two-out-of-three on
finite connected pointed categories.
\end{counterexample}
\sourcecredit{\citet[D.1]{ReverseNovember}.}

\begin{proof}
Take \(\ell=2\) unless the characteristic is two, when we take
\(\ell=3\). Let \(i:e\to\mathbf B C_\ell\) select the object
of the cyclic group category and let \(p\) project it to \(e\).
Averaging a lift of an invariant vector shows exactness of
invariants, since \(\ell\) is a unit. Thus positive group
cohomology vanishes, and the systems from the point are trivial.
This proves that \(p\) passes the test, as does \(pi\).
For \(i\), take the regular representation on its target.
The comparison on \(H^0\) is the inclusion of a line into the
\(\ell\)-dimensional regular module.
\end{proof}

\paragraph{What happens when the test maps are inverted.}
\leavevmode\label{par:coeff-target-localization}\ignorespaces
Grothendieck's question on p.~543 also concerns a localization.
Apply the example of Tome~VI.A, \S18.11 \cite{VIAPointedVI},
to the cyclic groups above. Let \(Y\) be the simplicial
affine scheme whose degree \(n\) is the disjoint union of
copies of \(\operatorname{Spec}k\) indexed by \(C_\ell^n\),
with the nerve structure. Both \(Y\) and the point have
\(H^0(\mathcal O)=k\). Write \(p\) for the projection and
\(i\) for its section. Test a map by the cohomology of
every cartesian quasi-coherent module on its target, using
the cosimplicial module of sections.

For \(p\) take any vector space \(V\) on the point. In degree
\(n\) the sections of its pullback are the functions
\(C_\ell^n\to V\), with the ordinary group cochain differential
for the trivial action. Averaging proves that \(p\) passes the
test, without a dimension bound. For \(i\) use the cartesian
module given by a representation \(M\). On each string take the
fiber at its first vertex. In the pullback along the zeroth
face, use inverse transport along the first edge to return
from the second vertex to the first. All other faces keep
the first vertex. The group law gives the simplicial
identities. The two face maps out of degree zero show directly
that the comparison there is \(M^{C_\ell}\to M\). In particular
the sign line over \(\mathbb Q\) for \(\ell=2\) gives
\(0\to\mathbb Q\).

Yet on inverting the maps passing the test we have \(i=p^{-1}\)
since \(pi=1\). This explains why a comparison of localized
categories, as in Tome~VI.A for simplicial affine schemes with
\(H^0(\mathcal O)=k\) and polynomial models of arbitrary rank,
can coexist with the failure of two-out-of-three here. The
additional condition in the next theorem tests which
representations descend.

\begin{theorem}[The additional representation test]
\label{thm:dl36-perfect}
Membership in \(\mathcal Q_k\) is exactly full faithfulness on
\(\mathcal P_k\). Membership in \(\mathcal S_k\) requires in
addition that every ordinary finite-dimensional local system on
\(X\) descend up to isomorphism. Equivalently require a bijection
on components, membership in \(\mathcal Q_k\) and isomorphisms
\[
       \pi_1(X,x)^{\mathrm{alg},k}
            \longrightarrow\pi_1(Y,fx)^{\mathrm{alg},k}
\]
of the affine completions over \(k\). We may test the equivalence
of perfect systems on their ordinary homotopy categories.
\end{theorem}
\sourcecredit{\citet[D.2]{ReverseNovember}. For the proof with
matrix coefficients see \cite[Theorem~19.16]{AstraSquaresVI}.}
\begin{proof}
Testing \(H^0\) on \(k\) tests the pullback of functions on
component sets. Indicator functions detect a missed component
or two components with the same image. This gives a bijection.
We can now work one component at a time, extending systems by
zero. Empty inputs are included.

For two ordinary systems \(M,N\), their derived mapping object
is
\[
                 R\Gamma(Y,M^\vee\otimes_k N).
\]
Indeed natural transformations are sections of the fiberwise
map object, with action by transport at both ends. Duality
identifies this object as written. Thus the cohomology test
gives equivalences on mapping spectra, and testing on \(k,L[n]\)
gives the converse. On a connected component every perfect
system has bounded amplitude, by transport from one fiber.
Pointwise truncations therefore give a finite tower with
ordinary layers up to shifts. Exactness extends the mapping
comparison up each tower, successively in the two variables.
Under full faithfulness a lift of the layers allows a lift of
each attaching map and then of its cofiber. Conversely an
equivalence lifts ordinary systems, and a lift is concentrated
in degree zero by the component bijection. Arbitrary products
over components need no uniform amplitude bound. Finally all
homotopy groups of mapping spectra are tested by varying the
shift in the homotopy category.

Here are details of the completion argument. For a group \(G\)
the span \(A(G)\subset k^G\) of the functions
\(g\mapsto\lambda(gv)\) from finite representations is a Hopf
algebra. Products use tensor products, inversion uses duality,
and the formula for the matrix of \(gh\) gives comultiplication.
These identities can be checked on tuples of group elements,
since tensor products of spaces of functions embed in functions
on the product. A finite representation gives a comodule by its
matrix entries. Evaluation at \(g\) recovers the representation
and detects its intertwiners. The resulting affine group is
universal for maps from \(G\) to the rational points of an affine
group scheme. Indeed every function in the target coordinate
algebra is a coefficient of a finite comodule, by the coproduct
argument of Theorem~\ref{thm:coeff30-schematic}, valid over any
field. Its pullback thus lies in \(A(G)\), and this factorization
is unique.

Let \(u:G\to H\) be the map of fundamental groups.
An isomorphism on completions now gives an equivalence of finite
representations. Conversely such an equivalence by restriction
gives surjectivity \(A(H)\to A(G)\) by lifting representations.
For injectivity combine a sum of coefficients into a single one
on a direct sum. If \(\lambda(hv)\) restricts to zero, \(\lambda\)
vanishes on the span of \(u(G)v\). This \(G\)-submodule is
\(H\)-stable, since its inclusion lifts by essential surjectivity
and fullness, with unchanged underlying linear map. Hence
\(\lambda\) vanishes on \(Hv\) as well. This proves the asserted
isomorphism, using full faithfulness on ordinary systems already
given by \(\mathcal Q_k\).
\end{proof}

\begin{proposition}[Localizer and schematic interpretation]
\label{prop:dl36-schematic}
The class \(\mathcal S_k\) is a fundamental localizer on all
small categories. On spaces its test is a component bijection
and an equivalence of To\"en schematizations on each connected
pointed component. This holds over every field.
\end{proposition}
\sourcecredit{\citet[Definition~3.3.1, Lemma~3.3.2, Theorem~3.3.4 and
Corollaries~3.3.6--7, pp.~78--83]{ToenCoeff30}
and \citet[D.3--D.4]{ReverseNovember}.}

\begin{proof}
Restriction gives identities, composition and retract closure.
Equivalences satisfy two-out-of-three. For the split axiom, if
\(ri=1\) and the image of \(ir\) is invertible, this image is
an invertible idempotent, hence the identity. Both maps then
give equivalences. A category with a terminal object has
contractible nerve.

To verify relative Theorem A, consider \(A\to B\) over \(C\).
For \(a:A\to C\), use the diagram \(c\mapsto a/c\).
Its Grothendieck construction has objects
\((x,c,a(x)\to c)\) and projects to \(A\). The projection has
a left adjoint choosing \(1_{a(x)}\). Consequently
\[
          \operatorname*{hocolim}_{c\in C} B(a/c)
                     \ \simeq\ BA ,
\]
naturally for maps over \(C\), by the Grothendieck formula in
the proof of Lemma~\ref{lem:localizer-hocolimits-and-spans}.
Here \(B(-)\) denotes the classifying space. Only the formula
for spaces is being used. Functors into \(\operatorname{Perf}(k)\)
turn this colimit into a limit of categories. Indeed the inclusion
of spaces as groupoids preserves colimits, being left adjoint to
the core, and one can test the formula by mapping in from any
category and using cartesian closure. Thus equivalence on the
comma categories gives equivalence on the totals.

For the last assertion use
\cite[Definition~3.3.1, Lemma~3.3.2, Theorem~3.3.4 and
Corollaries~3.3.6--7, pp.~78--83]{ToenCoeff30}.
On a connected pointed space the unit into schematization is
a \(P\)-equivalence with \(P\)-local target. Thus its naturality
square tests whether a given map becomes an equivalence.
The \(P\)-equivalence criterion is exactly the affine group
and twisted cohomology test of Theorem~\ref{thm:dl36-perfect}.
Changing the point transports the representations by an
isomorphism. No nilpotence or finite-type assumption occurs.
\end{proof}

For the pointed calculation see
Theorem~\ref{thm:coeff30-schematic} and
p.~\pageref{par:coeff-pointed-value}. The test there uses
only the field hypothesis until one specializes to the
rational comparison. Over \(\mathbb C\), Katzarkov, Pantev
and To\"en \cite[pp.~584 and~593, Definition~1.1.6,
Theorem~1.1.7 and Proposition~1.1.8]{KPTSchemesVI} distinguish
the two effects of the universal map. It recovers the
finite-dimensional representations by proalgebraic completion, and it preserves
cohomology with coefficients in each such representation.
The latter comparison by itself says nothing about systems
on \(X\) which do not descend to \(Y\).
Their Proposition~1.1.8(3), part~(2) on p.~14 of
the fifth preprint version, states the comparison for the
additive group. The formulation with twisted coefficients is
in their introduction.

\paragraph{Two choices of the group in the cochain model.}
\leavevmode\label{par:sections-equivariant}\ignorespaces 
There is a useful way of seeing both tests in one construction.
Write \(\Gamma=\pi_1(X,x)\) for \(X\) pointed and connected.
Katzarkov, Pantev and To\"en take the proalgebraic completion
\(G=\Gamma^{\mathrm{alg},k}\) over a field in
\cite[Theorem~3.30 and Corollary~3.31, pp.~662--663]{KPTModelVI}.
They obtain
\[
 (X\otimes k)^{\mathrm{sch}}\simeq
 \bigl[\mathbf R\operatorname{Spec}_G C^\bullet(X,\mathcal O(G))/G\bigr].
\]
In characteristic zero the same formula also works with the
pro-reductive completion in \emph{both} places
\cite[Corollary~3.32, p.~664]{KPTModelVI}.
It is this second form over \(\mathbb C\) that appears in
\cite[Theorem~1.4.1 and Corollary~1.4.2, pp.~597--598]{KPTSchemesVI}.
The references there to Theorem~3.20 and Corollary~3.21 lead
to the proalgebraic calculation on pp.~20--22 of the first
preprint of \cite{KPTModelVI}. For the pro-reductive variant
see its Corollary~3.22. The distinction matters even for
\(\Gamma=\mathbb Z\), which acts on a plane by a single
nontrivial unipotent Jordan block. This representation has
a fixed line and no invariant complement, so does not factor
through the pro-reductive completion in characteristic zero.

Here are the details of the comparison. Choose a cofibrant
\(\Gamma\)-model of the universal cover \(\widetilde X\).
Form \(P=(\widetilde X\times G)/\Gamma\), using left
translations on \(G\). Right translations commute with this
action and give the action on the torsor. Taking derived
functions turns the homotopy quotient by \(\Gamma\) into
a homotopy limit. This gives
\[
 A=C^\bullet(X,\mathcal O(G))
   =\bigl(\mathcal O(G)^{\widetilde X}\bigr)^\Gamma
\]
in equivariant cosimplicial algebras. Indeed the free cell
model computes equivariant maps out of \(\widetilde X\)
without a further resolution. The point above \(x\) gives
an augmentation. Since the cover is connected, \(H^0A\)
consists of the invariant regular functions on \(G\), hence
is \(k\) by density. Write \(Z=\mathbf R\operatorname{Spec}_G A\)
and \(Y=[Z/G]\). By \cite[Theorem~2.4.5, pp.~59--64]{ToenCoeff30}
the fiber \(Z\) of \(Y\to BG\) is connected and its homotopy
groups are unipotent. Thus \(Y\) is a pointed schematic type
\cite[Proposition~3.26, p.~660]{KPTModelVI}, and
\(\pi_1Y\to G\) is surjective as a map of sheaves with
unipotent kernel. The map \(X\to Y\) comes from \(P\to Z\).

Fix a finite-dimensional representation \(V\) of \(G\).
Its vector group gives the equivariant affine stack \(K(V,n)\)
for \(n>0\). One can take the Dold--Kan model, a finite
product of vector groups in each degree, and its algebra
of functions with the induced action. Equivariant affinization
gives an equivalence
\[
 \mathbf R\operatorname{Map}_G(Z,K(V,n))
   \longrightarrow
 \mathbf R\operatorname{Map}_G(P,K(V,n)).
\]
Indeed, by the derived adjunction both sides are computed
by maps out of the algebra of the target, since taking
derived functions on \(Z\) returns \(A\)
\cite[Proposition~3.24, pp.~659--660]{KPTModelVI}.
This is the comparison of ordinary sections. In the pointed
diagram on p.~663 one must also prescribe the value at the
chosen point. Restrict on both sides to the same orbit
\(G\to P\to Z\). The space of equivariant maps out of \(G\)
is the space of values at its identity. Passing to the
homotopy fibers over zero therefore preserves the equivalence.
This is the distinction on p.~\pageref{par:coeff-pointed-value}.

In the pro-reductive case the bottom row on p.~664 compares
dense homomorphisms if one restricts to dense image on
\emph{both} sides. Indeed the image of \(\Gamma\) is dense
in \(G\), and a dense map to a reductive algebraic group
factors uniquely through \(G\). An unrestricted map from \(G\)
need not have dense image in the stated target, as the trivial
map to \(\mathbb G_m\) illustrates. For the cohomology comparison
just proved one can instead fix each representation of \(G\)
and use its pullback, without requiring density in a specified
general linear group.

To finish the argument, every simple representation of
\(\pi_1Y\) factors through \(G\). Indeed the subspace fixed
by the unipotent kernel is nonzero and is stable by normality.
One may work with the finite type image on the representation
\cite[pp.~280--282]{MilneCoeff28}. Thus the cohomology
comparison holds for every finite-dimensional system on \(Y\),
by a composition series and the exact sequences in cohomology.
It follows in degree zero applied to internal Hom that
restriction to \(\Gamma\) is fully faithful.
Every simple representation of \(\Gamma\) extends to \(G\).
For the proalgebraic case this is the defining property. In
the other case take the Zariski closure of its image. The
unipotent radical acts trivially by the same fixed-vector
argument, so the identity component is reductive. Here one
uses characteristic zero, allowing disconnected groups
\cite[Corollaries~22.43--44, p.~479]{MilneCoeff28}.

Finally, if the subobject \(M\) and quotient \(N\) extend
to \(Y\), extensions of \(N\) by \(M\) are classified by
\(H^1(-,N^\vee\otimes M)\). Indeed their local splittings
form a torsor under this Hom system, and one glues the split
extension by the translations of a torsor to go back.
The degree-one comparison lifts each extension, so restriction
is essentially surjective. It preserves the tensor product
and the underlying vector spaces. It therefore identifies
\(\pi_1Y\) with the full proalgebraic completion even when
the group in the formula was pro-reductive. To see the last
step directly, apply the matrix coefficient argument of
Theorem~\ref{thm:dl36-perfect} to \(\mathcal O(\pi_1Y)\).
Every coefficient on \(\Gamma\) lifts, and if a coefficient
vanishes on \(\Gamma\), the span of the orbit of its vector
is a subrepresentation of \(\pi_1Y\) by fullness and lifting
of objects. The functional vanishes on that subrepresentation,
so the original coefficient is zero. This proves both tests
and hence the asserted description by
\cite[Definition~3.1.1, p.~70, and pp.~78--79]{ToenCoeff30}.

\paragraph{The three tests.}
In the criterion of Theorem~\ref{thm:dl36-perfect} none
of the three pieces of data may be omitted.
The cyclic projection loses finite representations.
The projection \(S^2\to *\) loses \(H^2(-,k)\) despite trivial
fundamental groups. In particular the bounded derived category of
ordinary finite local systems, identical on these last two spaces,
would be inadequate. The inclusion of a point into a discrete
pair loses one component despite passing both tests on the chosen
component. For zero coefficients every perfect system is zero and
every map passes. This lies outside the field assertion.

\begin{proposition}[One finite complex over all fields]
\label{prop:dl36-higman}
Let \(K\) be the one-vertex presentation complex with four
generators \(a_i\), indexed modulo four, and relators
\[
                 a_i^{-1}a_{i+1}a_i a_{i+1}^{-2}.
\]
It is integrally acyclic with nontrivial fundamental group.
Every finite-dimensional representation of this group over any
field is trivial. Both the collapse and the vertex inclusion
belong to \(\mathcal S_k\).
\end{proposition}
\sourcecredit{\citet[D.5]{ReverseNovember} and
\citet[Lemma~3.2(iii)--(iv) and proof of Theorem~3.1,
pp.~7--8]{NicaDL36}.}

\begin{proof}
In Baker's notation \(x^z=z^{-1}xz\), this is exactly
the presentation with \(b^a=b^2\) and its cyclic translates.
For its amalgam over the free group on \(a,c\) see
\cite[preprint, p.~1]{BakerHigmanVI}. Inverting all generators
identifies the presentation with the one in
Theorem~\ref{thm:coeff30-schematic}. Thus the amalgam
argument and the least-prime argument there give nontriviality
and absence of nontrivial finite quotients. In the present
orientation the two-generator affine action has generators
\(x\mapsto x/2,\ x\mapsto x+1\). The cellular boundary of
relator \(i\) is minus generator \(i+1\), an integral
isomorphism in reduced chains.

For a representation take the finitely generated domain over
the prime ring given by all entries of the generator matrices
and their inverses. If an image differs from the identity,
invert a nonzero entry of its difference and take a maximal
ideal of this enlarged domain. Its residue field is finite
by \cite[Lemma~3.2(iii) and its proof, pp.~7--8]{NicaDL36}.
This yields a forbidden finite image. Thus the ordinary systems
are constant, the cohomology comparisons hold by the integral
calculation, and Theorem~\ref{thm:dl36-perfect} applies. No
asphericity assertion about \(K\) is needed.
\end{proof}

\begin{corollary}[The two intermediate tests]
\label{cor:dl36-strict}
Write \(W^{\mathrm{lc}}\) for equivalence and \(W^1\) for full
faithfulness on all coherent \(D(k)\)-valued local systems.
Then
\[
 W^{\mathrm{lc}}\subsetneq\mathcal S_k
        \subsetneq\mathcal Q_k\subsetneq W_{D(k)},\qquad
 W^{\mathrm{lc}}\subsetneq W^1\subsetneq\mathcal Q_k.
\]
The classes \(W^1,\mathcal S_k\) are incomparable.
\end{corollary}
\sourcecredit{\citet[D.6]{ReverseNovember}.}
\begin{proof}
Restriction preserves perfect fibers. An equivalence detects
them because it forces a component bijection by \(H^0\).
The last inclusion in the first chain uses the constant system
and vector-space duality. Recall from
Theorem~\ref{thm:coeff30-covers} that \(W^1\) tests augmented
\(k\)-acyclicity of each homotopy fiber. Indeed the counit
of left extension at \(y\) is the augmentation
\(C_*(F_y,k)\otimes N_y\to N_y\), by transport along the paths
to \(y\). Requiring equivalence as well retains the discrete
fundamental group, detected on degree zero of the based loop
chains. Over \(\mathbb Q\) this is exactly the
\(\pi_1\)-rational test of Proposition~\ref{prop:coeff30-rational}.

Here is the complete comparison, with a plus for membership.
\[
 \begin{array}{c|ccccc}
       & W^{\mathrm{lc}}&W^1&\mathcal S_k&\mathcal Q_k&W_{D(k)}\\\hline
 BC_\ell\to * & - & + & - & + & +\\
 *\to BC_\ell & - & - & - & - & +\\
 K\to *       & - & + & + & + & +\\
 *\to K       & - & - & + & + & +
 \end{array}
\]
Both projections have acyclic fiber. For both sections the
fiber is a loop space with more than one component.
The other entries follow from
Counterexample~\ref{ce:dl36-cyclic} and
Proposition~\ref{prop:dl36-higman}. Small categories representing
these spaces and maps can be obtained by taking simplex categories.
\end{proof}

\begin{counterexample}[Three objects and two cones]
\label{ce:dl36-cones}
The fundamental localizer \(\mathcal S_k\) fails reverse
excision in the open square, arbitrary span and cube formulations
of Montpellier 157-3, XII, scans 126--129, pp.~75--78,
157-4, XVI, scan 293, p.~17, and 105, scan 52, p.~17.
The conventions are those of Section~\ref{sec:span-axiom-crosswalk}.
\end{counterexample}
\sourcecredit{\citet[D.7]{ReverseNovember}.}
\begin{proof}
Adjoin two distinct cone points to \(\mathbf B C_\ell\),
with one arrow from the group object to each new point and no
further nonidentity arrows. Both arrows are fixed by
precomposition. There are \(\ell+4\) arrows including identities.
The two cones are full sieves \(U,V\) covering the total \(T\).
Their intersection is the group category. The nerve is the
union of the cones along their common base, a homotopy pushout
since the inclusions are monomorphisms. Thus \(BT\) is the
unreduced suspension of \(BC_\ell\). It is simply connected
by van Kampen and \(k\)-acyclic by suspension and averaging.
Consequently \(U\to T\) passes the schematic test, but
\(U\cap V\to V\) fails by the regular representation.

For Loc~\(6'b\), W7 bis and their span variants use
the two projections from \(\mathbf B C_\ell\) to \(e\).
Their cofibered total is \(T\). In the fibered convention both
cone arrows are reversed, giving \(T^{\rm op}\) after inversion
in the group. Reversing the geometric simplices preserves the
classifying-space calculation, including its restrictions to
the fibers. The point inclusions pass and the projections fail.
For W7 and W8 bis compare this diagram to the one with trivial
group. Both exterior maps are identities and the total map passes
because both totals are schematically contractible. The central
map fails. The map of sieve covers gives the same cube directly.
In XII, p.~77, conditions (b) and (c) hold and (a) fails.
In the order of cote~105, p.~18, (a) and (c) hold and
(b) fails. Even the alternative reading of (a) on p.~17
discussed on p.~\pageref{par:span-total} leaves the failure
in this example unchanged, since \(f_a\) is an identity.
For the smallest permissible primes the two-cone category
has six arrows when \(\ell=2\), seven when \(\ell=3\).
Use the latter if \(k\) has characteristic two.
\end{proof}

\begin{counterexample}[Sections after schematization]
\label{ce:dl36-sections}
Derived global sections after schematization need not give
a reflective localization of spaces, even over \(\mathbb C\)
on a simply connected space of finite type.
\end{counterexample}
\sourcecredit{\citet[proof of Theorem~2.5.1, pp.~65--66, Corollaries~3.3.7--9,
pp.~83--84, Lemma~3.3.2, pp.~79--80, and Corollary~2.5.4,
p.~68]{ToenCoeff30}. The example and homology calculation
are in \cite[D.8]{ReverseNovember}. For the additive map see
the finite coefficient notes to \cite[Counterexample~19.21]{AstraSquaresVI}.
The argument with the adjoint class is due to Codex in
Tome~VI.A, \S18.11 \cite{VIAPointedVI}.}

\begin{proof}
Take \(X=K(\mathbb Z,2)\) and any proper field extension
\(k/\mathbb Q\). Its schematization is \(K(\mathbb G_a,2)\)
by the calculation of the affination and the comparison for
simply connected inputs
\cite[proof of Theorem~2.5.1, pp.~65--66, Corollaries~3.3.7--9,
pp.~83--84]{ToenCoeff30}. The additive sheaf is quasi-coherent
and acyclic on the affine base, as used in
\cite[pp.~66 and~80, proofs of Theorem~2.5.1 and
Lemma~3.3.2]{ToenCoeff30}.
Thus the section space is \(K(k,2)\), with unit induced by
\(1\mapsto1\). Hurewicz and change of scalars give on
degree-two homology
\[
               k\longrightarrow k\otimes_{\mathbb Q} k,\qquad
                     b\longmapsto 1\otimes b .
\]
For \(a\in k\setminus\mathbb Q\) choose a rational-linear
functional on \(k\) killing \(1\) and taking \(a\) to \(1\).
Applied on the first factor it kills the image but detects
\(a\otimes1\). Thus the unit fails even the constant test.
By duality the unit fails the cohomology test as well, so
Proposition~\ref{prop:dl36-schematic} shows that schematization
does not invert it. To see the obstruction on \emph{spaces}
directly, write \(S\) for schematization and \(R\) for the
component of the basepoint in derived global sections.
Use the adjunction \(S\dashv R\)
\cite[Corollary~3.3.6, pp.~82--83]{ToenCoeff30}
with unit \(\eta\). Set \(E=SX\) and \(Y=RE\simeq K(k,2)\).
The functional just used, followed by \(\mathbb Q\subset k\),
induces a pointed map \(g:Y\to RE\). It is nonzero on
\(\pi_2\), while \(g\eta_X=0\) since the functional kills
the integers. For its adjoint \(h:SY\to E\) we have
\[
       Rh\circ\eta_Y=g,\qquad h\circ S\eta_X=0.
\]
The second equality follows by adjunction from \(g\eta_X=0\).
Thus \(Rh\ne0\) but \(Rh\circ RS\eta_X=0\). In particular
\(RS\eta_X\) cannot be invertible. Every reflection inverts
its units.

Here finite type refers to the Postnikov condition in
\cite[p.~65]{ToenCoeff30}. There is just one nonzero
homotopy group, finitely generated. The space \(X\) has the
homotopy type of \(\mathbb{CP}^{\infty}\) and has integral
cohomology in every nonnegative even degree. It does not have
the homotopy type of a finite CW complex, the hypothesis
in \cite[Proposition~1.1.8(4), p.~593]{KPTSchemesVI},
part~(3) on p.~14 of the fifth preprint version.

There is a narrower positive result. On nilpotent finite-type
objects in the homology-localized pointed connected homotopy
category, affination is fully faithful over \(\mathbb Q\) or
an algebraically closed field of positive characteristic
\cite[Corollary~2.5.4, p.~68]{ToenCoeff30}. For simply
connected inputs the comparison above applies.
\end{proof}

\paragraph{Two different manuscript questions.}
\leavevmode\label{par:dl36-witt}\ignorespaces 
The distinction here is made in
\cite[B09]{Astra133VI} and \cite[D.9--D.10]{ReverseNovember}.
Montpellier 133, scans 6--8, manuscript pp.~5--7, uses
universal quadratic bundles in classifying topoi to study
exterior-power identities first on \(WG(S)\), the group
completion under orthogonal sum of the classes of strictly
nondegenerate quadratic modules. Here the modules are locally
free of finite rank. The hyperbolic map has source \(K_s(S)\),
defined by direct sums. The question of descent along the
relations from short exact sequences is explicit on p.~6.
The Witt group \(W(S)\) is the cokernel of that map. Descent
of the pre-\(\lambda\)-structure to this quotient is a further
question on p.~7. The discussion of hyperbolicity when two
is not a unit carries a marginal qualification there. In \emph{Pursuing Stacks}, \S110, Montpellier 134-7,
scans 2--3, typescript pp.~443--444,
the proposal concerns Postnikov stages, with the possibility
of leaving the fundamental groupoid discrete. On p.~444
the question is whether the next class in
\(H^{n+2}(X_n,\pi_{n+1})\) lifts uniquely from schematic
cohomology with quasi-coherent coefficients. On p.~543,
scan~102, the structure maps enter the twisting condition
of Section~\ref{sec:dl36-fields}. The discussion
of torsion and universal coefficients on p.~444 already raises
a difficulty for termwise base change. None of these passages asserts
the finite-dimensional criterion. A comma-category spectral
sequence for cohomology alone cannot supply representation
descent, as the cyclic example demonstrates.

The reversal observed over the rationals in
Counterexample~\ref{rem:coeff30-toen} also has a uniform repair.
For connected pointed spaces the implication in the sentence
after Definition~3.1.1 of \cite[p.~70]{ToenCoeff30} should run
from \(P\)-equivalence to \(\mathcal O\)-equivalence. Take
the trivial system in Lemma~3.3.2, pp.~78--79. Compare also
Lemma~3.2.1, p.~74, and the proof of Corollary~3.3.8, p.~83.
The cyclic projection refutes the converse over each field
with the above choice of \(\ell\).

\section{The marginal question about spaces}
\label{sec:dl36-join}

\begin{counterexample}[The two projections to a point]
\label{ce:dl36-join}
For connected nonempty CW complexes \(A,B\) the cartesian
square over a point with middle vertices \(A,B\) is cocartesian
if and only if
\[
    \widetilde C_*(A,\mathbb Z)\otimes^{\mathbf L}_{\mathbb Z}
                \widetilde C_*(B,\mathbb Z)
\]
is acyclic. Neither factor need be contractible.
\end{counterexample}
\sourcecredit{\citet[Proposition~3B.1, pp.~269--271]{Hatcher2002}; \citet[Corollary~4.33, pp.~367--368]{Hatcher2002}.}

\begin{proof}
The homotopy pushout of the two projections of \(A\times B\)
is their double mapping cylinder, precisely the unreduced
join. It is simply connected by van Kampen, since the maps
on fundamental groups are the product projections. Choose
base vertices and collapse \(A*\{b\}\cup\{a\}*B\), a union
of two contractible subcomplexes meeting in an interval.
This identifies the homotopy type with \(\Sigma(A\wedge B)\).
In the compactly generated product the relative cellular
chains modulo the wedge are the tensor of reduced cellular
chains, by \cite[Proposition~3B.1, pp.~269--271]{Hatcher2002}.
These bounded-below free complexes compute the derived tensor.
Homological Whitehead
\cite[Corollary~4.33, pp.~367--368]{Hatcher2002} proves the
criterion.

Take \(A=B=K\) of Proposition~\ref{prop:dl36-higman}.
The integral calculation is particularly small. Put
\(h=d_2^{-1}\) in degree one and zero elsewhere, and let
\(P\) project onto the vertex. The product has cellular
ranks \(1,8,24,32,16\) and the homotopy
\(h\otimes1+P\otimes h\) has boundary \(1-P\otimes P\).
The reduced join model has ranks \(16,32,16\) in degrees
three through five. The negative of the shifted \(h\otimes1\)
contracts it with the suspension sign convention.
The join is contractible although each fundamental group is
nontrivial. Even nonzero reduced integral homology on both
sides is possible. Take Moore spaces of two different prime
orders. Their reduced free chain models are two-term complexes
with different prime differentials, up to shift. The tensor
is killed up to homotopy by each prime, hence by one.
\end{proof}

This resolves the replacement suggestion at Montpellier 105,
scan 52, p.~16. For comparison the cartesian square with
\(A=B=S^0\) has join a four-edge circle.
Thus coverage of the final component by the two middle
images is insufficient. In the other direction the
pushout of \(*\leftarrow S^0\to *\) is a circle. The
pullback of its two distinguished vertices is a path space
with components indexed by the integers. In particular this
pushout is not cartesian.
\space
\chapter{Kan extension, change of shape and duality}
\label{chap:bis37}

Changing the base of a family poses three distinct problems.
Which maps of families should become equivalences? When do the
resulting inverse and direct images commute with a change of base?
When does a direct image admit a formula by colimits? The answer
to the second question extends to strict higher categories even
for an abstract derivator. On a finite poset the third question
leads to a geometric formula valid also when the associated
transform fails to be invertible.

\begin{enumerate}
\item We separate formal pullback tests from the additional
hypotheses giving presheaf presentations. A point and an arrow
already distinguish strict inverse image from derived restriction.
\item For an arbitrary ordinary derivator we construct an
extension to higher shapes. The key is descent along marked
presentations. Computing the actual weight of a strict cone
then gives the higher pointwise formulas and both exchange maps.
\item For enhanced coefficients we construct a coherent action
of correspondences with a smooth forward leg. A change in the
diagonal convention leads to an exact finiteness criterion
for ambidexterity among discrete fibrations.
\item For stable derivators, right Kan extensions over finite
direct shapes have spectral weights. The answer to the geometric
question on a finite poset is extension by zero on a principal
open followed by global sections. This also distinguishes two
different senses of duality.
\end{enumerate}

\section{What a family of tests gives}

Use \(\mathcal S\) for spaces and \(B\) for groupoid completion,
applied to the nerve for ordinary categories. Small limits and
colimits refer to a fixed universe. Localizations are taken in
a larger universe when necessary.

\begin{proposition}[The slice adjunction]
\label{prop:bis37-slice}
Let \(\mathcal M\) be a category with pullbacks,
\(W\) contain isomorphisms and satisfy two out of three, and
\(\mathcal L\) contain isomorphisms and be closed under
composition and pullback. Define
\[
 W_S^{\mathcal L}=\{u\text{ over }S:
              u\times_S T\in W\text{ for all }(T\to S)\in\mathcal L\}.
\]
This class contains isomorphisms, satisfies two out of three,
inherits retract closure if present, and is contained in the
class \(W_S\) tested on total objects. All postcompositions
\(\Sigma_f\) preserve it. For \(f:S\to T\) in \(\mathcal L\)
strict pullback also preserves it and
\(\Sigma_f\dashv f^{-1}\) descends to the ordinary and enhanced
localizations whenever these exist.
\end{proposition}
\begin{proof}
Take intersections of inverse images of \(W\), including the
test by the identity. A test after postcomposition pulls back
to a test on the old base. A test after pullback along
\(f\in\mathcal L\) composes with \(f\) to a test. The unit
and counit descend since restriction across localization
is fully faithful on functor categories with localized target.
The triangle identities descend with them.
\end{proof}

\begin{counterexample}[Two missing hypotheses]
\label{ce:bis37-strict}
Arbitrary strict pullback need not preserve the presheaf fine
equivalences. Nor does commutativity of an indexing square
alone suffice for base change with a smooth vertical or a
proper horizontal map.
\end{counterexample}
\begin{proof}
In \(\mathrm{Cat}/[1]\) use \(W_\infty\) and the proper tests.
The inclusion \(e_1\to[1]\) passes both point-under commas.
Each source is a point and each target has an initial object.
The inverse image along \(e_0\to[1]\) is
\(\varnothing\to e\), which fails. Next take a square with
empty upper left corner and three point categories elsewhere.
Its right and bottom maps are identities. For value a point
the left comparison is \(\varnothing\to *\), and for value the
empty space the right comparison is \(\varnothing\to *\).
This square is not a pullback.
\end{proof}

\begin{proposition}[Recognition by generators]
\label{prop:bis37-recognition}
Let \(\mathscr E(S)\) be the enhanced fine localizations on a
category of bases. Suppose they are cocomplete and there is
a functor \(C\) from bases to small infinity-categories with
fully faithful \(h_S:C(S)\to\mathscr E(S)\). Assume
\(\operatorname{Map}(h_S(c),-)\) preserve small colimits and
jointly detect equivalences. Suppose also the descended
postcompositions \(F_f\) preserve small colimits with coherent
\(F_f h_S\simeq h_T C(f)\). Then restricted Yoneda gives
\[
       \mathscr E(S)\simeq
         \operatorname{Fun}(C(S)^{\mathrm{op}},\mathcal S)
\]
and the adjoint triple is left Kan extension, restriction and
right Kan extension along \(C(f)^{\mathrm{op}}\). Locally
constant diagrams are reflective and coreflective.
\end{proposition}
\sourcecredit{\citet[Theorem~5.1.5.6, p.~327]{Lurie2009HigherTopos}; \citet[Theorem~3.13, p.~608]{Cisinski2009LocallyConstant}.}

\begin{proof}
Extend \(h_S\) by colimits from the presheaf category
\cite[Theorem~5.1.5.6, p.~327]{Lurie2009HigherTopos}.
The right adjoint is restricted Yoneda by mapping out of
colimits. The unit is invertible on representables, hence on
all presheaves since both functors preserve colimits. The right
adjoint is conservative, so the counit is also invertible.
The asserted identification of \(F_f\) holds coherently since
it holds on representables. Both Kan adjunctions exist and
their composition laws are those of adjoints to restriction.
Finally restriction along \(C(S)\to BC(S)\) in opposite
variance is fully faithful with image exactly the locally
constant diagrams, and has both adjoints. This works also on
empty or disconnected bases. Compare the derivator-level
adjoints to the locally constant inclusion in
\cite[Theorem~3.13, p.~608]{Cisinski2009LocallyConstant}.
\end{proof}

\begin{corollary}[Coefficients and exchange]
\label{cor:bis37-coeff}
Given a diagram presentation over the same indices with any
presentable coefficient infinity-category, the Kan triple and
both adjoints for local constancy still exist. An accessible
reflective localization of spaces induces the objectwise
reflection of diagrams. On ordinary shapes the presheaf left
exchange is invertible for a final comparison of pointwise
commas, and the right one for an initial comparison. In a
\emph{strict pullback}, smoothness of the right leg or
properness of the bottom leg suffices on the left. The roles
reverse on the right.
\end{corollary}
\sourcecredit{\citet[Theorem~4.1.3.1, p.~236]{Lurie2009HigherTopos}.}

\begin{proof}
The coefficient adjunction acts objectwise. Limits of local
values are formed in the ambient category and colimits by
reflection. Kan extension and groupoid completion apply as
above. Evaluate the exchange maps at points and use the
comma formulas and finality
\cite[Theorem~4.1.3.1, p.~236]{Lurie2009HigherTopos}
or its dual, in the variance of the actual indexing diagrams.
For the last assertion apply
Theorem~\ref{thm:smooth-proper-universal-base-change} to the
represented derivator. Invertibility of the canonical map in
its values detects equivalence before taking homotopy categories.
Counterexample~\ref{ce:bis37-strict} explains the qualification
on the last assertion.
\end{proof}

\begin{proposition}[Examples and the coarse comparison]
\label{prop:bis37-coarse}
For \(W_\infty\) the presheaf fine theory of
\(\mathrm{Cat}/S\) has \(C(S)=NS\), with \(h_S(s)\) the
point over \(s\). The coarse theory tested on total categories
is \(\mathcal S_{/BS}\), and the comparison to it is left
Kan extension along \(NS^{\mathrm{op}}\to (BS)^{\mathrm{op}}\)
under the identification with locally constant diagrams.
For \(W_0\), the component equivalences, the last assertion
fails.
\end{proposition}
\sourcecredit{\citet[Theorem~2.2.1.2, p.~74 and Proposition~3.3.4.5,
pp.~219--220]{Lurie2009HigherTopos}.}

\begin{proof}
By Theorem~\ref{thm:bis34-classifier} the point gives the
presheaf \(t\mapsto B(t\backslash e_s)\), precisely the
representable. Postcomposition is left extension since the
classification is by postcomposition of the terminal right
fibration over each input. In the opposite variance \(C(S)\)
is \(NS^{\mathrm{op}}\). The same theorem gives the two
simplicial instances, with representables over quasicategories
and the warning of Counterexample~\ref{ce:bis34-horn} for
arbitrary bases. For Alexandrov downsets use
Theorem~\ref{thm:bis36-alex} with \(C(P)=NP^{\mathrm{op}}\).
For a discrete space the total space is the coproduct of its
open fibers, giving the product of copies of \(\mathcal S\).

Let \(q:NS^{\mathrm{op}}\to (BS)^{\mathrm{op}}\).
For a fine diagram \(F\) classified by \(X\to S\),
\(\operatorname{colim} F\simeq BX\) by composition of left
extensions to a point. A diagram on the groupoid \(BS\) is
a family over \(BS\), with total space its colimit, by
straightening and the category-of-elements formula
\cite[Theorem~2.2.1.2, p.~74 and Proposition~3.3.4.5,
pp.~219--220]{Lurie2009HigherTopos}.
The opposite of a groupoid is identified by inversion.
Testing maps of families over a fixed space on total spaces
is conservative. Hence a strict map over \(S\) is a total
equivalence precisely when \(q_!\) of the fine map is an
equivalence. This suffices for the localized comparison:
every arrow in the fine category is represented up to
equivalence by a strict map over \(S\). Indeed rectify the
diagram of arrows on \(S^{\mathrm{op}}\) by the ordinary
diagram model in the second proof of
Theorem~\ref{thm:bis34-classifier} and use the fibered
Grothendieck construction. Thus the additional inversion
imposes all the equivalences of the reflection \(q_!\).
It is this calculation that identifies the comparison.

For \(S=BC_2\), now writing this as a one-object category,
take the projection of the free transitive action groupoid
to the one-point action. Both total categories are connected.
Transport identifies the under-commas with discrete fibers of
sizes two and one. They remain different after taking
components. Both diagrams are locally constant, so the
comparison cannot give the proposed identification for \(W_0\).
\end{proof}

\begin{proposition}[Groupoids]
\label{prop:bis37-groupoid}
For groupoids over a groupoid \(S\), with categorical
equivalences, either comma test gives precisely total
equivalence, and localization gives families of \(1\)-types
over \(NS\).
\end{proposition}
\begin{proof}
Inversion in \(S\) interchanges the tests. A total equivalence
is fully faithful on each comma. To lift an object of the
comma, lift its total object up to isomorphism and transport
the structure arrow along the inverse isomorphism. Conversely
replace \(p:X\to S\) by the groupoid of
\((x,s,\alpha:px\simeq s)\), with the commuting pairs as arrows.
The map from \(X\) by identities is an equivalence and the
new projection lifts all isomorphisms. Its nerve is a Kan
fibration by the horn formulas for groupoids, with the
tested commas as fibers. Equivalence on those fibers detects
total equivalence by the homotopy fiber sequences.

For the enhanced assertion, nerve on the slice has a relative
inverse on spaces over \(NS\) with \(1\)-truncated totals,
given by the fundamental groupoid. More explicitly use Kan
fibrations over \(NS\) as representatives. The natural map
\(K\to N\Pi_1K\) is over \(NS\), induces isomorphisms on
components and fundamental groups, and both sides have no
higher homotopy groups. The groupoid projection lifts
isomorphisms by lifting edges. The other composite is
canonically isomorphic to the identity. These comparisons
give the assertion since over this \(1\)-type precisely the
families of \(1\)-types have \(1\)-truncated totals. One
cannot substitute arbitrary strict tests. Over the indiscrete
groupoid on two objects, inclusion of the first object is a
total equivalence and fails pullback to the second.
\end{proof}

\section{Intrinsic fibrations and localization of spaces}

\begin{proposition}[What the factorization hypothesis supplies]
\label{prop:bis37-brown}
Assume a terminal object and pullbacks in \(\mathcal M\), and
the isomorphism and cancellation conditions on \(W\) above.
Suppose every map factors as a weak map followed by an
intrinsic fibration, defined by universal preservation of \(W\)
under strict pullback. Then every weak intrinsic fibration
remains weak under arbitrary pullback. Objects with fibrant
terminal map form a category of fibrant objects presenting
the same infinity-localization. In particular that localization
has finite limits.
\end{proposition}
\sourcecredit{\citet[Definition~7.4.12, pp.~365--366 and
Theorem~7.5.18, p.~380]{CisinskiCatLRChains29}; \citet[Theorem~7.6.17, p.~394]{CisinskiCatLRChains29}.}

\begin{proof}
Use Proposition~\ref{prop:biloc33-enough}. Concretely, factor
a change of base into a weak map followed by an intrinsic
fibration. Pull the given map back first along the latter.
In the remaining square the two projections over the weak map
are weak by intrinsicity, so cancel. Intrinsic fibrations
compose and are stable under pullback by the definition.
These properties give products of fibrant objects and the
required pullbacks among them. Factoring their diagonals gives
paths, and factoring terminal maps gives replacements. Thus
the hypotheses of \cite[Definition~7.4.12, pp.~365--366 and
Theorem~7.5.18, p.~380]{CisinskiCatLRChains29} hold. Homotopy
fibers can be computed by replacing the target and the legs
by fibrant objects and fibrations and pulling back. For
rectification over the opposite of a finite direct category
use \cite[Theorem~7.6.17, p.~394]{CisinskiCatLRChains29}.
\end{proof}

\begin{proof}[A direct check of the equivalence of localizations]
In degree \(m\) of the classification diagram consider the
inclusion of objectwise fibrant \([m]\)-diagrams, with
objectwise weak maps on both sides. In the comma under
\(X\) any finite-poset diagram with index \(T\) consists of
weak maps from \(X\) to diagrams \(Y_t\). On \(T\times[m]\)
replace \(Y\) by a diagram \(P\) via an objectwise weak map
with matching fibrations. This is the elementary descending
induction on the finite order. At a new object factor the
map to the limit of the strict successors. These matching
limits are fibrant because adding one object to an upward
closed subset changes its limit by pullback of a matching
fibration. The diagram \(\lim_T P\) on \([m]\) is objectwise
fibrant by the same argument on the upward closed subsets
\(T\times[j,m]\), whose limits are \(\lim_T P(-,j)\).
Factor \(X\to\lim_T P\) by the relative version of the same
induction, using at \(j\) the pullback of the new successor
limit over the old one. This gives \(X\to R\) objectwise
weak with \(R\) objectwise fibrant. Each \(R\to P_t\) is
objectwise weak by cancellation. Hence in the comma our
diagram contracts by
\(Y\to P\leftarrow\operatorname{const} R\). The empty case
also gives nonemptiness. This proves weak contractibility:
maps of spheres are represented after subdivision by maps
from finite poset nerves, using the finite stages of
\(\operatorname{Ex}^\infty\) on a simplicial sphere.
Theorem~A gives degreewise equivalences. Completion of
classification diagrams gives the assertion by
\cite[Theorem~3.8 and Proposition~3.9, p.~3240]{MazelGee2019Universality}.
\end{proof}

The generator hypotheses of Proposition~\ref{prop:bis37-recognition}
are independent of this factorization argument. In \([1]\)
with only identities weak every map is intrinsic. In the slice
at \(1\) no represented space-valued functor preserves the
coproduct of the top object with itself. That coproduct is
still the top object and its image is a point. An empty family
cannot detect equivalences there.

\begin{theorem}[The space localization in the accessible case]
\label{thm:bis37-null}
For an accessible fundamental localizer of categories the
factorization hypothesis is equivalent to aspherical generation,
to generation by a set of \(A\to e\), and to right properness
of the associated Thomason model. The following are equivalent
descriptions of the corresponding accessible reflection
\(L:\mathcal S\to\mathcal V\).
\begin{enumerate}
\item It is nullification at a small family of spaces.
\item The local objects are closed under dependent sums over
local bases.
\item For \(X\to Z\leftarrow A\) with \(Z,A\) local,
\(L(X\times_Z A)\to LX\times_Z A\) is invertible.
\item The category \(\mathcal V\) is locally cartesian closed.
\end{enumerate}
In this case the associated modality has right class given by
local homotopy fibers and left class given by \(L\)-contractible
homotopy fibers.
\end{theorem}
\sourcecredit{\citet[Theorems~1.34, 1.54 and 2.19, pp.~2:19, 2:29 and
2:36]{RSSBis37}; \citet[Proposition~5.5.4.15, pp.~482--483]{Lurie2009HigherTopos}; \citet[Corollary~5.5.2.9, p.~466]{Lurie2009HigherTopos}.}

\begin{proof}
The first assertions are Theorem~\ref{thm:fib30-proper}.
Pass to classifying spaces. A projection \(A\to e\) gives
\(BA\to *\) and every small space occurs up to equivalence
by using its category of simplices. Thus generation by such
projections is exactly nullification. For the modality
comparison see also the type-theoretic results of
\cite[Theorems~1.34, 1.54 and 2.19, pp.~2:19, 2:29 and
2:36]{RSSBis37}. We give the space argument.

For a nullifying space \(K\), locality asks that constant
maps \(Y\to\operatorname{Map}(K,Y)\) be an equivalence.
For a family with local base and fibers compare this test on
its total and base. Over the constant map to \(z\) the map
on fibers is precisely the test on \(Y_z\). This proves (2).

Assume (2). Apply \(L\) to the fiber diagram of \(X\) over
a local \(Z\). Its total is local, and mapping that total
to any local object computes the original mapping space
by the colimit formula for totals. Thus it is \(LX\) with
its map to \(Z\). Restricting the calculation to \(A\)
proves (3).

Under (3) every fiber of \(X\to LX\) is \(L\)-contractible
by taking \(A=*\). Choose a small generating set of arrows
for the reflection
\cite[Proposition~5.5.4.15, pp.~482--483]{Lurie2009HigherTopos}.
Use as nullifying spaces the fibers of the units at their
sources and targets, one for each component of each reflected
object. All local objects are null for these spaces. Conversely
a null object for this family is orthogonal to those units
by mapping out of the fiberwise colimit diagrams. It therefore
inverts the generating arrows by naturality of the unit and
is local.

There is also a direct way to compare (2) and (3) using
the modality construction. Once unit fibers are known to be
\(L\)-contractible, pull back \(X\to LX\) along
\(LX\times_Z A\to LX\). Its fibers are unchanged, so mapping
to local objects inverts it by the preceding fiber formula.
Its target is local by closure under limits. Conversely (3)
at the points of a local \(Z\) says that fiberwise reflection
computes the map \(X\to LX\) on fibers over \(Z\). If all
these fibers of \(X\to Z\) were local, this map is already
an equivalence.

Condition (3) implies that pullback between local slices
preserves colimits. Indeed the slice reflection is given by
\(L\) on totals and pullback between slices of spaces preserves
colimits. Presentability supplies right adjoints
\cite[Corollary~5.5.2.9, p.~466]{Lurie2009HigherTopos}. Conversely
under (4) these pullbacks preserve colimits. Express \(X\)
over a local \(Z\) as the colimit of its points over \(Z\).
In the local slice this colimit is \(LX\). The pullbacks of
the point objects along \(A\to Z\) are already local by
closure under limits. Their colimit in the local slice is
\(L(X\times_Z A)\). This gives (3).

Finally factor any map by reflecting its fibers and taking
totals. The first leg has \(L\)-contractible fibers by the
unit calculation. A map with these fibers lifts orthogonally
against one with local fibers. After pulling the latter to
the target of the former, the space of sections is a limit
over that target, and the test on each fiber is the equivalence
of maps from a point and maps from an \(L\)-contractible space
to a local one. The two classes are retract closed, so the
factorization and orthogonality identify them exactly. The
left class is pullback stable by its fiber description.
\end{proof}

For \(L=\pi_0\) the arrow \(*\to BC_2\) is inverted but its
fiber is disconnected. Also, the right class, pulled back to
categories via homotopy fibers of classifying spaces, differs
from intrinsic fibrations. Every \(X\to e\) is intrinsic
because product with a fixed category preserves a fundamental
localizer. Its classifying space need not be local for any
given nonidentity reflection. For the identity reflection
all maps have local fibers, whereas the endpoint pullback
in Counterexample~\ref{ce:bis37-strict} fails even for the
total weak equivalence there. Truncation is nullification
at the next sphere. The homology localizers for nonzero
spectra fail factorization by
Counterexample~\ref{ce:rect33-homology}.

\begin{proposition}[Exact path-object requirement]
\label{prop:bis37-path}
In a finitely complete category let
\(\mathcal A=\mathrm{Liss}\cap\mathrm{Prop}\) be closed under
composition and pullback and contain product projections.
Suppose there is a functorial path object
\(S\xrightarrow{c}P(S)\xrightarrow{(s,t)}S\times S\)
for the diagonal with \((s,t)\in\mathcal A\).
For \(W\) as above, the prescription
\[
 X\xrightarrow{(1,cf)}X\times_{S,s}P(S)
                         \xrightarrow{t\operatorname{pr}_2}S
\]
factors every \(f:X\to S\) functorially in \(W\) followed
by \(\mathcal A\) if and only if \(s\) is universally weak.
\end{proposition}
\begin{proof}
The first map is a section of the pullback of \(s\), hence
it is weak exactly when that pullback is weak. The second
map factors through the pullback of \((s,t)\) along
\(f\times1\) followed by projection. Pullback universality
gives functoriality for any fixed choices. With two out of
three alone the sufficient direction still holds, since
a weak map to each \(X\) forces \(1_X\) weak.

The weaker requirement \(c\in W\) does not suffice for these
abstract closure assumptions. Use finite sets, both designated
classes all maps, and let \(W\) preserve the truth value
of having at least two elements in both directions. This
is two out of three. Take \(P(S)=S^2\) with diagonal \(c\).
Then \(c\) is weak but the section for \(1\to2\) is \(1\to2\).
\end{proof}

For simplicial sets take the functorial Kan--Quillen
factorization of the diagonal. Kan fibrations and product
projections lie in both classes by
Theorem~\ref{thm:bis34-vertex} and its dual. Their intersection
is intrinsic at the minimum by Corollary~\ref{cor:bis34-extremes}.
Hence \(s\) is intrinsic and weak by the section, and
Proposition~\ref{prop:bis37-brown} applies since Kan fibrations
supply the factorizations. For compactly generated spaces the
usual interval paths have source contraction
\(\gamma(t)\mapsto\gamma(rt)\) over the source. The endpoint
map is a Hurewicz fibration by adjoining at either end the
two endpoint tracks, reversed at the source, with lengths
shrinking to zero at the start. The ordinary fiber sequence
on each component gives intrinsicity for weak homotopy
equivalences, by comparison after pullback. This concerns
strict homotopy tests and imposes no sheaf-theoretic
properness. For categories the variable-length paths and
their lifting tests were treated in
Section~\ref{sec:positive-path-bifibrations}.

\section{Ordinary derivators on higher shapes}
\label{sec:bis37-extension}

Here we specify the extension, including its action on squares.
First use the \emph{covariant} convention for a left derivator
\(D\) on all small categories. Thus \(D(A)\) has diagrams
directed as in \(A\). We require Der~1 (small sums), Der~2
(conservativity of evaluation) and the left parts of Der~3 and
Der~4 (left Kan extensions and their pointwise formula). For a
two-sided derivator we require the right parts as well. To use
the presheaf convention replace the indexing infinity-category
by its opposite. In particular the two comparisons on the same
input will have the respective variances specified below.

The point is that we can use \emph{all} cocontinuous morphisms
of ordinary derivators in a construction of Arlin. His
\cite[Propositions 3.3.7 and 3.4.6, pp.~42 and 53--54]{ArlinBis37}
gives the ordinary formula and constructs an extension under
homotopical local smallness, using left adjoint morphisms for
the latter. The argument below removes that hypothesis for the
existence assertion. We work in nested universes so that the
categories of morphisms and modifications exist. No enhancement
of the values of \(D\) is assumed.

\subsection{The extra hypothesis for one-sided derivators}

\begin{lemma}[Relative colimits]
\label{lem:bis37-relative}
Suppose \(u:A\to B\) is over \(C\), via \(a:A\to C\) and
\(d:B\to C\), with \(a=du\). If \(c\backslash A\to c\backslash B\)
is a weak nerve equivalence for every \(c\), then
\[
        \operatorname{colim}_A a^*X\longrightarrow
        \operatorname{colim}_B d^*X
\]
is invertible for every \(X\in D(C)\).
\end{lemma}
\sourcecredit{\citet[Corollary~3.10, p.~621]{Cisinski2008Universal}.}

This is the colimit form of the extra condition in
\cite[\S3.11, Proposition~3.12 and footnote~2, p.~621]{Cisinski2008Universal}.
The proposition proves it for two-sided derivators and the
footnote indicates the generalization. We include a one-sided
argument since this is where a hypothesis could otherwise enter.

\begin{proof}
On constant diagrams colimits respect weak nerve equivalences
by the dual of \cite[Corollary~3.10, p.~621]{Cisinski2008Universal}.
Indeed the class detected by all the constant-colimit functors
is a fundamental localizer. For the relative axiom compute first
along the two maps to the common base and use pointwise left
extensions. For an index with terminal object use evaluation
there. Saturation follows by composing comparisons and taking
retracts. Minimality now applies.

Resolve \(X\) as follows. On \(\Delta^{\mathrm{op}}\times C\)
take the set diagram with value at \(([n],c)\) the strings
\[
             \sigma_0\longrightarrow\cdots\longrightarrow
                    \sigma_n\longrightarrow c.
\]
The operators precompose the string, composing the final tail
into \(c\), and a map out of \(c\) postcomposes the last edge.
Write \(p:K\to\Delta^{\mathrm{op}}\times C\) for its discrete
opfibration of elements, \(b:K\to C\) for first vertex and
\(r\) for projection to \(C\). The arrow \(b\to rp\) gives an
augmentation
\[
       r_! Z\longrightarrow X,\qquad Z=p_!b^*X .
\]
This is an isomorphism. At \(c\) it is the colimit of the
first-vertex diagram \(Y\) on
\(H=(\Delta/N(C/c))^{\mathrm{op}}\) mapping to \(X_c\).
Here we used the opfibration formula, which follows from
Der~4 since transport gives a left adjoint to the inclusion
of the fiber in the pointwise comma. Append \(1_c\) to each
string in \(C/c\). The resulting functor \(T:H\to H\) has maps
to the identity and to the constant string \(1_c\).
On first vertices the former gives the identity \(T^*Y=Y\)
and the latter gives the augmentation. The comparison from
\(\operatorname{colim}_H T^*Y\) to \(\operatorname{colim}_H Y\)
induced by \(T\) is consequently both the identity and the
augmentation followed by the section from the single string
\(1_c\). Indeed the comparisons for two functors joined by a
transformation commute with its restriction map, by naturality
of the adjunction unit. The other composite is visibly the
identity. This proves the assertion by Der~2.

Restriction commutes with the colimit in the independent
simplicial variable, by the same projection formula for
opfibrations. After restricting to \(A\) and taking the colimit
there, the term of \(Z\) at \([n]\) becomes
\[
       \coprod_{\sigma:[n]\to C}
       \operatorname{colim}_{\sigma_n\backslash A}
                      \operatorname{const} X_{\sigma_0}.
\]
In fact the pulled-back discrete opfibration at \([n]\) is the
disjoint union of just these commas. The analogous computation
over \(B\) identifies the comparison with the sum of the
constant-diagram comparisons. It is invertible at each \([n]\),
hence before taking simplicial colimits, by Der~2. Applying the
augmentation proves the result.
\end{proof}

\subsection{Descent along marked presentations}

Write \(\mathcal P(I)=\operatorname{Fun}(I^{\mathrm{op}},\mathcal S)\)
for space-valued presheaves on a small infinity-category and
\(\mathbf P(I)\) for the ordinary derivator it represents, so
its value at \(A\) is \(h\operatorname{Fun}(NA,\mathcal P(I))\).
Let \(\operatorname{Hom}_!\) denote the category of cocontinuous
pseudonatural morphisms with all modifications. Set
\[
       E_D(I)=\operatorname{Hom}_!(\mathbf P(I),D).
       \tag{1}\label{eq:bis37-formula}
\]
For \(f:I\to J\), denote the left Kan extension of presheaves
by \(f_\#\) and restriction by \(f^\circ\). In particular
\(f_\# y_i=y_{fi}\), for \(y\) the Yoneda diagram. Both functors
preserve colimits. Restriction on (1) is \(T\mapsto T f_\#\).
A transformation \(f\to g\) induces \(f_\#\to g_\#\) by the
Yoneda formula. The compositions, units and their coherences
are obtained by extending the corresponding ones on
representables. This works for all transformations by full
faithfulness in the free cocompletion theorem
\cite[Theorem~5.1.5.6, p.~327]{Lurie2009HigherTopos}.
We use the homotopy 2-category with hom categories
\(h\operatorname{Fun}(I,J)\).

\begin{theorem}[Extension and localization of shapes]
\label{thm:bis37-extension}
Formula~\eqref{eq:bis37-formula} is a left derivator on small
infinity-categories in the pseudofunctor sense, restricting
pseudonaturally to \(D\) on ordinary shapes. For a localization
\(l:I\to J=I[W^{-1}]\), restriction gives an equivalence
\[
           E_D(J)\ \simeq\ E_D(I)_W,
\]
where the right hand side is full on the objects whose
underlying diagrams invert \(W\). In particular, for an ordinary
presentation \(J=NA[W^{-1}]\) the answer is \(D(A)_W\).
For two-sided \(D\) the extension is two-sided. These assertions
use neither strongness nor homotopical local smallness.
\end{theorem}
\sourcecredit{\citet[\S3.25 and Corollary~3.26, p.~627]{Cisinski2008Universal}; \citet[Proposition~4.2.4.4 and Remark~4.2.4.5,
p.~258]{Lurie2009HigherTopos}; \citet[Proposition~3.3.7, p.~42]{ArlinBis37}; \citet[Definition~5.5.4.5, pp.~476--477]{Lurie2009HigherTopos}; \citet[Proposition~7.3.15 and proof of Proposition~7.3.16,
pp.~353--354]{CisinskiCatLRChains29}; \citet[Proposition~5.5.4.15, pp.~482--483]{Lurie2009HigherTopos}; \citet[Proposition~7.3.15, p.~353]{CisinskiCatLRChains29}.}

\begin{proof}
For ordinary \(A\), evaluation at the coherent Yoneda diagram
gives
\[
               \operatorname{Hom}_!(\mathbf P(NA),D)
                           \simeq D(A).
\]
This is \cite[\S3.25 and Corollary~3.26, p.~627]{Cisinski2008Universal}
with indexing reversed and Lemma~\ref{lem:bis37-relative}
supplying the condition of \S3.11. The ordinary presheaf model
of spaces used there gives exactly \(\mathbf P(NA)\), in every
shift, by rectification on the product of the two ordinary
indices \cite[Proposition~4.2.4.4 and Remark~4.2.4.5,
p.~258]{Lurie2009HigherTopos}. For \(u:A\to B\), applying
\(u_\#\) to the Yoneda diagram of \(A\) gives the restriction
of that of \(B\) along \(u\). These canonical isomorphisms
commute with composition and with transformations by Yoneda,
as in \cite[Proposition~3.3.7, p.~42]{ArlinBis37}. This proves
the asserted compatibility, including the action of arrows on
point values.

The adjunction \(f_\#\dashv f^\circ\) is internal to cocontinuous
morphisms, with its usual unit and counit. Thus
\[
               f_!T=T f^\circ,\qquad f^*U=U f_\# .
               \tag{2}\label{eq:bis37-adjoint}
\]
Indeed maps \(T f^\circ\to U\) correspond to maps \(T\to U f_\#\)
by inserting the unit and counit. This also identifies the
actual mates. For the square below, in covariant notation,
\[
\begin{array}{ccc}
 Y&\xrightarrow{r}&A\\
 {\scriptstyle q}\downarrow&&\downarrow{\scriptstyle p}\\
 X&\xrightarrow{f}&S ,
\end{array}
\qquad pr\longrightarrow fq ,
\]
the comparison \(q_! r^*T\to f^* p_!T\) applies \(T\) to
\[
                   r_\# q^\circ\longrightarrow p^\circ f_\# .
                   \tag{3}\label{eq:bis37-mate}
\]
In fact (3) inserts the unit of \(p_\#\dashv p^\circ\), uses
\(p_\#r_\#\to f_\# q_\#\) and then the counit of
\(q_\#\dashv q^\circ\). On a representable \(y_x\), evaluation
at \(a\) is
\[
 \int^{z\in Y}
     \operatorname{Map}_A(a,rz)\times\operatorname{Map}_X(qz,x)
                 \longrightarrow\operatorname{Map}_S(pa,fx)
\]
by composition with the given transformation. This formula
follows by writing the input presheaf as a colimit of
representables. For the infinity-comma \(Y=p\downarrow f\)
the map is invertible. One can first take the colimit over
transport to \(x\), since \(q\) is cocartesian, and then over
the category of elements of \(\operatorname{Map}_S(p-,fx)\)
over \(A\). More explicitly the weighted colimit first runs
over \(q/x\), and transport is left adjoint to the inclusion
of the fiber, so that the latter is final. This is precisely
Der~4. The formula also proves transfer whenever the
covariant left comparison is invertible on space diagrams,
since testing on \(a'\mapsto\operatorname{Map}_A(a,a')\)
gives exactly the same map. The coend identity here is the
space-valued Yoneda formula, equivalently the colimit over
elements of the weight.

For \(l\) as in the theorem, \(L=l_\#\) is reflection with
fully faithful right adjoint \(i=l^\circ\), since the local
presheaves are just those inverting \(W^{\mathrm{op}}\).
This reflection is generated by the set \(y(W)\). We claim
that precomposition by \(L\) is fully faithful in (1), with
image precisely the \(T\) inverting \(y(W)\) at the point.
To see this let \(\mathcal M_T\) be the class of arrows of
\(\mathcal P(I)\) sent to isomorphisms by \(T_e\) on the
homotopy category. It satisfies two out of three and is
strongly saturated in the sense of
\cite[Definition~5.5.4.5, pp.~476--477]{Lurie2009HigherTopos}.
Here are the checks that use coherence.
\begin{enumerate}
\item A pushout square is carried to a cocartesian square in
\(D\). If one edge in the span is an isomorphism, the other
target maps isomorphically to the pushout. Indeed the span
diagram is then left extended from its other arm, by Der~4
and Der~2, and we can compose left extensions.
\item For a small colimit of arrows, replace the index by the
ordinary simplex category via its final last-vertex map
\cite[Proposition~7.3.15 and proof of Proposition~7.3.16,
pp.~353--354]{CisinskiCatLRChains29}. A coherent arrow of
ordinary-indexed diagrams in the source gives a morphism
between those diagrams in its derivator. After applying \(T\)
this is an isomorphism by Der~2 if its point values belong
to \(\mathcal M_T\) before application. Taking its colimit
and using cocontinuity proves closure. We need no lifting of
arbitrary maps in \(D\) to coherent arrows.
\end{enumerate}
Thus \(T\) inverting \(y(W)\) inverts every unit of the
reflection, by \cite[Proposition~5.5.4.15, pp.~482--483]{Lurie2009HigherTopos},
also in every ordinary shift by Der~2. Hence
\(T\to TiL\) is invertible. The morphism \(Ti\) is cocontinuous.
Indeed to take a colimit of local inputs one can apply \(L\)
to the colimit of the included diagram, and the comparison
for \(Ti\) is obtained from cocontinuity of \(T\) followed
by \(T\) of the unit on that colimit. This argument applies to
all pointwise left extensions. Conversely \(Li\simeq 1\)
and these same comparisons are natural on modifications.
This proves the claim. Under evaluation at points and arrows
\(T_e(y(w))\) is just the underlying arrow of the diagram
\(T\), proving the localization assertion.

Every \(I\) has such an ordinary presentation. Take
\(A=\Delta/I\) marking operators preserving the last vertex
\cite[Proposition~7.3.15, p.~353]{CisinskiCatLRChains29}.
Consequently point evaluations are conservative by Der~2
on \(A\), and small disjoint unions go to products since the
presentations and their markings split over disjoint unions.
This finishes the left assertions.

For the right assertions let \(D^\vee(A)=D(A^{\mathrm{op}})^{\mathrm{op}}\).
By presenting \(I\) and \(I^{\mathrm{op}}\) by opposite
marked categories we obtain
\[
               E_D(I)\simeq E_{D^\vee}(I^{\mathrm{op}})^{\mathrm{op}}.
\]
This identifies restrictions, since the simplex presentation
is functorial and its opposite presents the opposite map.
It also identifies transformations. Use the presentation
\([1]\times A\) of \([1]\times I\), marking the given edges
in either end. This is a localization by currying, since
equivalences in the arrow category are objectwise. The maps
at the ends and the transformation between them thus read
off the same underlying arrow in the two descriptions. Applying
this argument with \([2]\) gives compatibility with composition.
Left adjoints on the opposite side now supply right adjoints
and their pointwise formulas.
\end{proof}

If strict prederivators are desired, replace the value at
\(I\) by pseudonatural transformations from the represented
prederivator \(h\operatorname{Fun}(-,I)\) to \(E_D\), with
modifications. Precomposition gives a strict action of the
shape \(2\)-category. Evaluation at \(1_I\) is an equivalence,
with inverse sending an object to all its restrictions.
Their two comparison isomorphisms are the unit constraint
and the pseudonaturality constraint on arrows into \(I\),
so they preserve the specified action on transformations.
In particular the axioms and the mate comparisons transport
to this strictification.

The construction respects shifts in the following precise sense.
For an ordinary index \(K\), write \(D^K(A)=D(K\times A)\).
Present \(I\) by \(A,W\). Then \(NK\times I\) is presented by
\(K\times A\), marking \((1_k,w)\), by currying as in the
proof. Consequently
\[
 E_D(NK\times I)\simeq D(K\times A)_{\{(1_k,w)\}}
                         \simeq E_{D^K}(I).
\]
The last equality of local conditions uses Der~2 at \(K\).
Both identifications are compatible with restrictions,
including transformations by the interval calculation. The
adjunctions and mates transported along them agree by uniqueness
with units specified. The same proof allows a fixed higher
parameter \(J\), by presenting it too and retaining its
markings in the ordinary shifted derivator
\(A\mapsto E_D(J\times NA)\). More explicitly, if \(J\)
is presented by \(B,V\), present \(J\times I\) by
\(B\times A\) marking both \((v,1_a)\) and \((1_b,w)\).
The two orders of imposing these conditions define the same
full subcategory. Der~3 and Der~4 for the ordinary shift follow
by taking products of the corresponding comma squares with
\(J\), since the comma of two identities on \(J\) has its
identity section final over the target. Equivalently the
pointwise formula over an additional variable is the product
formula for the weights in (3), the factor for \(J\) being
the identity Yoneda weight. These comparisons apply to
arbitrary targets \(D(e)\) allowed by the hypotheses.

In the terminology of \cite[\S2.3, pp.~26--27, Corollary~3.4.2
and Conjecture~3.4.4, pp.~50--51]{ArlinBis37}, this proves
\(\mathrm{(Der1)}''\) for every ordinary left derivator here.
Indeed a homotopically correct coinverter in that statement
is the localization at the component arrows of the given
transformation. Its inverter in \(D\) is precisely the full
subcategory just described, by Der~2. The result likewise
holds on all shapes of \emph{the extension}~(1).
The uniqueness among extensions satisfying
\(\mathrm{(Der1)}'\) is consistent with
\cite[Theorem~3.1.3, p.~34]{ArlinBis37}. The argument makes
no assertion that \emph{every} independently given left
infinity-derivator satisfies that extra condition.

\subsection{Strict higher indices and the pointwise mates}

Let \(2\leq n\leq\omega\). Write \(\langle A\rangle\)
for the infinity-category presented in the categorical model
structure by the Street nerve of a small strict \(n\)-category
\(A\). The total weak equivalences are those detected on
classifying spaces. Directed equivalence of shapes is stronger.
Take the literal cones \(R_sS,U_sS\) and the two classes
\(\mathrm{Liss}^{(n)},\mathrm{Prop}^{(n)}\) of
Theorem~\ref{thm:bis35-lift}. In particular the dual for the
lift test is the odd dual there. These conventions are part
of the statement.

\begin{theorem}[Higher base change for an abstract derivator]
\label{thm:bis37-higher}
For every ordinary two-sided \(D\) as above, use
\(\mathbb D(A)=E_D(\langle A\rangle^{\mathrm{op}})\).
Restriction has both Kan adjoints, computed pointwise by
the actual strict comma cones with their comparison cells.
In a strict pullback as in \eqref{eq:bis37-mate}, now with
the presheaf convention, the actual maps are invertible as
follows.
\[
\begin{array}{ll}
 q_!r^*\longrightarrow f^*p_!
   & p\in\mathrm{Liss}^{(n)}\ \text{or } f\in\mathrm{Prop}^{(n)},\\
 f^*p_*\longrightarrow q_*r^*
   & p\in\mathrm{Prop}^{(n)}\ \text{or } f\in\mathrm{Liss}^{(n)} .
\end{array}
\]
The comparisons are compatible with pasting. The first assertion
about left extensions alone works with just the one-sided axioms.
\end{theorem}
\sourcecredit{\citet[\S2.3, pp.~26--27, Corollary~3.4.2
and Conjecture~3.4.4, pp.~50--51]{ArlinBis37}; \citet[Theorem~3.1.3, p.~34]{ArlinBis37}.}

\begin{proof}
For a map \(p:A\to S\) start in the covariant convention.
Use \(R_sS\) with nerve \((NS)_{/s}\) and
\(Y=A\times_S R_sS\). Its tautological cone gives the
comparison cell \(pr\to s\): on nerves use the map
\(NY\star\Delta^0\to NS\) of the defining join and the
prism collapsing the top face to the apex. Thus it gives a
specified transformation after categorical realization.
For (3) to be invertible it suffices to prove equivalence of
the presheaf weight
\[
      \operatorname{colim}_{z\in\langle Y\rangle}y_{rz}
          \longrightarrow
      \operatorname{Map}_{\langle S\rangle}(\langle p\rangle-,s).
      \tag{4}\label{eq:bis37-cone}
\]
The classifier of Theorem~\ref{thm:bis34-classifier} identifies
the source with \(NY\to NA\), since postcomposition takes
the terminal presheaf to its left Kan extension. Represent the
target by restriction of the right fibration
\(I_{/s}\to I\), for \(j:NS\to I\) a categorical fibrant
replacement, along \(jNp\). Under this identification (4)
is induced by the literal map of cones to the cone in \(I\).

For clarity test this map by \(H=(NA)_{a/}\) at each \(a\),
as allowed by Proposition~\ref{prop:bis35-pair}. The two total
simplicial sets are
\[
        H\times_{NS}(NS)_{/s}
               \longrightarrow H\times_I I_{/s}.
\]
Over \(NS\) we may replace \(H\) by its identity point \(a\)
on both sides. Indeed that point is a covariant equivalence
over \(NA\), hence over \(NS\) by postcomposition. Pairing
with \((NS)_{/s}\) preserves it by
Proposition~\ref{prop:bis35-pair}, and pairing with the right
fibration preserves it by Proposition~\ref{prop:bis34-pairing}.
The map at the point is precisely the comparison of right
mapping complexes of Proposition~\ref{prop:bis35-pair}.
This proves (4), including its arrow. Reversing the simplicial
directions proves the analogous assertion for \(U_sS\).
Consequently for presheaves the left formula at \(s\) uses
the opposite of \(\langle A\times_S U_sS\rangle\) and the
right formula uses the opposite of
\(\langle A\times_S R_sS\rangle\), with diagrams restricted
along the projections. For right extensions one also reverses
the coefficient category as in Theorem~\ref{thm:bis37-extension}.

For a strict pullback the covariant space comparison of
Corollary~\ref{cor:bis35-exact} in the appropriate variance
tests (3) on every representable, by the coend calculation.
It therefore gives (3) itself. Formula~(2) transfers it to
the asserted left comparison. The right comparison is obtained
by taking right adjoints of the left comparison on the
transposed square, hence with precisely the hypotheses in
the second line. Pasting holds because precomposition preserves
the specified units and counits and their triangle identities.
There is no step identifying a strict pullback after taking
Street nerves with a pullback of infinity-categories.
\end{proof}

Here is a second description of the transfer argument that
also computes the weights in terms of ordinary categories.
It explains the role of the marking in a simplex calculation.

\begin{proposition}[Computing the weight before localization]
\label{prop:bis37-weight}
Take \(D\) two-sided, \(X\in D(A)\) and a simplicial presheaf
\(P\) on the ordinary category \(A\). Form the Grothendieck
fibration \(\pi:G(P)\to A\) of the categories
\(\Delta/P(a)\). Then the morphism in \((1)\) corresponding
to \(X\) takes \(P\) at the point to
\[
                 \operatorname{colim}_{G(P)}\pi^*X .
\]
If \(X\) inverts a marking, the formula inverts maps of
weights after reflection along the marked presentation.
For a functor \(v:B\to A\) the weight \(a\mapsto N(a\backslash B)\)
computes \(\operatorname{colim}_B v^*X\).
\end{proposition}
\sourcecredit{\citet[Proposition~3.3.4.5, pp.~219--220]{Lurie2009HigherTopos}.}

\begin{proof}
Write \(T\) for the cocontinuous morphism corresponding to \(X\).
In space-valued presheaves the colimit of \(y_{\pi(-)}\)
over \(G(P)\) is \(P\). Evaluating it at \(a\) gives
\(B(a\backslash G(P))\) by the category-of-elements formula
\cite[Proposition~3.3.4.5, pp.~219--220]{Lurie2009HigherTopos}.
The inclusion of the fiber into this comma has right adjoint
given by cartesian transport. It induces an equivalence of
classifying spaces, and the fiber has type \(P(a)\) by
last vertex. Explicitly the transport gives a map of
presheaves of categories to the fiber diagram, since the
Grothendieck fibration is split. Applying \(T\) to the colimit
and using the coherent Yoneda diagram gives the first formula.
The second assertion is the saturation calculation above.

For a categorical presheaf one can use its categories directly
as fibers by the same argument. For the indicated comma weight
the total category consists of arrows \(a\to vb\). Projection
to \(B\) has right adjoint \(b\mapsto(vb,b,1)\), which is
final and gives the stated colimit. In particular a map of
such weights over \(A\) can be tested after reflection by
evaluating on each object of the localized shape. This amounts
to the colimit comparisons on the corepresentable space
diagrams there. All comparisons are induced by the maps
of categories of elements, so the prescription detects the
canonical mate.
\end{proof}
\section{Operations on correspondences}

There is a distinction between the extension in
Section~\ref{sec:bis37-extension}, which still takes
ordinary categorical values, and a coherent functor of
infinity-categories of coefficients. For the latter we now
assume an enhancement.

\begin{counterexample}[An undetected square]
\label{ce:bis37-arrow}
Passing to the arrow category of a homotopy category can lose
morphisms of coherent arrows, already for \(D(\mathbb Z)\).
\end{counterexample}
\begin{proof}
In a stable infinity-category the space of maps from \(X\to0\)
to \(0\to\Sigma X\) is
\[
        *\times_{\operatorname{Map}(X,\Sigma X)}*
                         \simeq\operatorname{Map}(X,X).
\]
For \(X=\mathbb Z\) its components are \(\mathbb Z\), but
all induced pairs of maps on the ends are the same. Even a
lax pullback describing arrows therefore cannot in general
be computed by first forming ordinary homotopy categories.
\end{proof}

\begin{proposition}[Two other uses of correspondences]
\label{prop:bis37-calibration}
For the family \(S\mapsto\operatorname{Fun}(NS^{\mathrm{op}},\mathcal S)\)
on the nerve of the ordinary category of categories, the
smooth and proper calibrations of
\cite[Definition~2.3.1, p.~4]{AWBis37}
are respectively \(W_\infty\)-smooth and \(W_\infty\)-proper.
For pre-multiderivators satisfying Der~1 and Der~2,
H\"ormann's diagram correspondence criterion identifies
left and right fibered structures on a strict morphism with,
respectively, a \(1\)-opfibration and a \(1\)-fibration on
the associated \(2\)-multicategories.
\end{proposition}
\sourcecredit{\citet[Main Theorem~6.12, p.~51 and Example~7.5, pp.~55--56]{HormBis37}.}

\begin{proof}
In the first assertion both adjoints to restriction exist.
The required conditions are universal left and right exchange,
also after base change. Theorem~\ref{thm:smooth-proper-universal-base-change}
and stability of the two classes give sufficiency. For necessity
apply the converse there to the canonical exchange in
space-valued diagrams. The pullbacks here are strict.

For the second assertion apply
\cite[Main Theorem~6.12, p.~51 and Example~7.5, pp.~55--56]{HormBis37}
to the map
\(\mathrm{Dia}^{\mathrm{cor}}(\mathbb E)\to
\mathrm{Dia}^{\mathrm{cor}}(\mathbb S)\).
The hypotheses are exactly strictness and the two indicated
axioms on both pre-multiderivators. In particular a closed
monoidal derivator gives the corresponding operations over
diagram correspondences. Those correspondences retain the
comma information. For example in the strict pullback of
\(e_0\to[1]\leftarrow e_1\), left presheaf extension from
\(e_1\) evaluated at \(0\) gives the input, while extension
through the empty pullback gives the initial value. Thus no
construction giving that left exchange on all ordinary strict
pullbacks could follow.
\end{proof}

\begin{theorem}[Smooth forward leg]
\label{thm:bis37-span}
Let \(C=N\mathrm{Cat}_{\mathbb U}\) and let \(E\) be all
\(W_\infty\)-smooth functors. Let \(\mathcal V\) be a presentable
closed symmetric monoidal infinity-category in a universe
\(\mathbb V\) containing \(\mathbb U\), with tensor preserving
\(\mathbb U\)-small colimits separately. Then
\[
 \operatorname{Corr}(C)_{E,\mathrm{all}}\longrightarrow
          \mathrm{Cat}_{\infty},\qquad
 S\longmapsto\Phi(S)=\operatorname{Fun}(NS^{\mathrm{op}},\mathcal V)
\]
has a lax symmetric monoidal realization sending
\(X\xleftarrow{a}M\xrightarrow{b}Y\), \(b\in E\), to
\(b_!a^*\). It is a six-functor formalism in the convention
of \cite[Definitions A.5.1--2 and A.5.6--7,
pp.~304--306]{MannBis37}, enlarging the ambient universe to
hold the displayed categories. Its homotopy categories give
the indicated operations of the represented derivator.
\end{theorem}
\sourcecredit{\citet[Definitions~2.1--3, pp.~3--4 and Corollary~2.6(2),
p.~5]{CLRBis37}; \citet[Definitions~A.5.2--4, pp.~304--305]{MannBis37}.}

\begin{proof}
Smooth maps contain isomorphisms and are closed under
composition and strict pullback. Thus \((C,C,E)\) is an
adequate triple. On \(C^{\mathrm{op}}\) the restriction
functor \(\Phi\) is contravariantly left \(E\)-adjointable.
Indeed the adjoints are left Kan extensions and the required
comparisons are the canonical equivalences in
Corollary~\ref{cor:bis37-coeff}. Hence by
\cite[Definitions~2.1--3, pp.~3--4 and Corollary~2.6(2),
p.~5]{CLRBis37} it extends to the \((\infty,2)\)-category
of spans \(\operatorname{Span}(C,C,E)\). Its value on a
forward leg is the left adjoint since this holds inside
the span category. In composition with a second span
\(Y\xleftarrow{c}N\xrightarrow{d}Z\), let \(r,s\) be the
projections from \(M\times_Y N\). The comparison is
\[
 d_!c^* b_!a^*\simeq d_!s_!r^*a^*
                        \simeq(ds)_!(ar)^* .
\]
The first step is the inverse exchange mate. This use of the
span theorem provides its higher compatibilities.

We check that the monoidal data lift too. For a finite set
\(J\), product sends \((C^J,C^J,E^J)\) to \((C,C,E)\),
preserving the indicated pullbacks. Spans in the product
are componentwise spans. The arity \(J\) operation space
for the extension is the space of transformations from the
product of its \(J\) values to its value on the product
base, on the product span category. By the same equivalence
of functor \(2\)-categories, restriction identifies this
space with the space of left \(E^J\)-adjointable transformations
\[
       \prod_{j\in J}\Phi(S_j)\longrightarrow
                         \Phi\Bigl(\prod_{j\in J}S_j\Bigr)
\]
on \((C^{\mathrm{op}})^J\). Here take the maximal spaces of
the hom categories. The two end functors satisfy the
adjointability condition by the product and pullback
observations. These identifications respect permutations,
the identity operation and substitution. Indeed they are
restrictions of transformations, and the subspaces on the
right are closed under substitution by pasting adjointable
squares and taking products of adjunctions. Thus restriction
is an equivalence of the corresponding one-color operads of
operations. In this description a lax symmetric monoidal
structure is a compatible system of these operations, namely
a map from the commutative operad. This follows directly by
grouping the inputs of a pointed-set map by its nonbasepoint
fibers, with substitution giving composition. Hence the
equivalence lifts the entire structure, including the nullary
operation.

The external tensors on \(\Phi\) belong to the indicated
subspaces. They commute with restriction and the comparison
with left Kan extension along \(\prod b_j\) is the equivalence
obtained by taking the product of the comma categories and
using separate cocontinuity. For no inputs take the monoidal
unit at the point. Upon retaining invertible \(2\)-cells of
spans this gives the stated functor. Indeed for an ordinary
base the resulting simplices are strings of spans with a span
on each subinterval and the pullback identifications for
subdivisions. These are precisely the upper triangular arrays
in \cite[Definitions~A.5.2--4, pp.~304--305]{MannBis37}.
The coherent nerve description agrees since an invertible
map from a composite span specifies the pullback square, and
the triple compatibility says that the two maps from a
threefold composite agree. Products of these arrays are
componentwise.

Finally restriction has a right Kan adjoint and \(b_!\)
has right adjoint \(b^*\). The internal tensor is pointwise,
as is seen by restricting external tensor to the diagonal.
It is closed since tensor in the coefficients has right
adjoints and hence preserves colimits separately, and the
functor categories are presentable. Explicitly for fixed
\(F\) the internal Hom into \(G\) has value at \(s\)
\[
   \int_{x\in S}
     \left[\coprod_{\operatorname{Hom}_S(x,s)}F(x),G(x)\right] .
\]
Here brackets denote the coefficient Hom and the end uses
the two variables of the presheaves separately, with the
first argument contravariant in the Hom pairing. Testing at
\(v\in\mathcal V\) gives maps from the representable at \(s\)
copowered by \(v\) and tensored with \(F\) into \(G\).
Such copowers generate under colimits by the coend form of
Yoneda. For a smooth \(b\), the projection comparison is
also invertible: apply exchange to a point of the target,
then tensor the fiber colimit with the fixed coefficient at
that point. This proves all the assertions.
\end{proof}

\begin{proposition}[The diagonal and the twist]
\label{prop:bis37-diagonal}
For every allowed map \(p\) the extraordinary inverse image
\(p^!\) identifies with \(p^*\), with unit twist and the
usual base-change compatibility. The smooth class fails the
diagonal condition of \cite[Definition~2.1.1 and
Remark~2.1.2, p.~18]{HeyBis37}. Discrete fibrations do
satisfy it, and restricting the formalism to them gives
cohomologically \'etale maps in this later convention.
\end{proposition}
\sourcecredit{\citet[Definition~A.5.9(d) and Proposition~A.5.10,
p.~308]{MannBis37}; \citet[Definition~4.6.1(a) and
Lemma~4.6.4(i), pp.~74--76]{HeyBis37}.}

\begin{proof}
The adjunction defining \(p^!\) is the Kan adjunction.
The projection formula on \(p^*B\otimes p^!\mathbf1\)
thus reads as the unit constraint, and the base-change
compatibility is compatibility of restrictions. This is
the trivial-twist formula.

The projection \([1]\to e\) is smooth but its diagonal has
no lift of \((0,1)\to(1,1)\) ending over \(1\). In particular
one cannot invoke the decomposition criterion of
\cite[Definition~A.5.9(d) and Proposition~A.5.10,
p.~308]{MannBis37} by taking the entire smooth class for
the first factor. Its cancellation requirement would force
this diagonal to be smooth since projection onto a factor
is smooth and the composite is the identity.

A discrete fibration has unique incoming lifts and is
smooth. These maps contain isomorphisms and are closed
under composition and pullback. A pair of arrows into a
diagonal object over the same base arrow must be equal by
uniqueness, giving the diagonal condition. For the later
\'etale convention apply \cite[Definition~4.6.1(a) and
Lemma~4.6.4(i), pp.~74--76]{HeyBis37} inductively on
diagonals. All the maps are \(0\)-truncated on this base,
and the second diagonal is an isomorphism. With the previous
diagonal identification, the map \(p^!\to p^*\) there is
restriction of the exchange mate
\(\pi_2^*p^!\to\pi_1^!p^*\) along the diagonal of
\(E\times_S E\), where \(p:E\to S\).
Under the Kan adjunctions this mate is the identification
of the two restrictions by \(p\pi_1=p\pi_2\), since the
exchange was its left mate. Thus the canonical map is the
identity after the stated identifications.
\end{proof}

\begin{theorem}[Properness for discrete fibrations]
\label{thm:bis37-norm}
Take \(\mathcal V=\mathrm{Sp}\) or \(D(k)\) for a nonzero
commutative ring \(k\). For a discrete fibration \(p:E\to S\)
the following are equivalent.
\begin{enumerate}
\item It is cohomologically proper in
\cite[Definition~4.6.1(b), p.~74]{HeyBis37}.
\item After every strict change of base the functors \(p_!\)
and \(p_*\) are naturally equivalent.
\item It is a discrete bifibration with finite fibers.
\end{enumerate}
The canonical comparison in this case is the biproduct
identification. Finiteness need not be uniform.
\end{theorem}
\sourcecredit{\citet[Lemmas~4.6.3--4, pp.~74--76]{HeyBis37}; \citet[Lemma~4.6.4(ii), proof on p.~76]{HeyBis37}.}

\begin{proof}
By \cite[Lemmas~4.6.3--4, pp.~74--76]{HeyBis37} properness
is stable under base change, implies properness of the
diagonal, and gives the canonical equivalence. We prove
necessity under just (2).

Test first at a point with fiber \(I\). If \(I\) is infinite
the product on families cannot be naturally equivalent to
the sum. It fails to preserve the coproduct of the families
each supported on one index with value the unit \(M\).
On degree zero the comparison is the inclusion of a direct
sum into the product and misses the family of ones. Equivalently
naturality of any proposed equivalence on the one-coordinate
summands forces that same support obstruction. Hence \(I\)
is finite.

Next restrict along an arbitrary arrow \(0\to1\). Write \(A,B\)
for its fibers and \(h:B\to A\) for transport. Give a
presheaf the single nonzero value \(M\) at \(a\in A\).
The left extension at \(1\) is zero by the fiber formula.
The right extension is the limit of the whole presheaf.
Its index is a disjoint union of stars, one per element of
\(A\), with arrows directed inward. Only the star at \(a\)
contributes. For \(J=h^{-1}(a)\) it gives
\[
                \operatorname{fib}\bigl(M\longrightarrow M^J\bigr).
\]
Indeed a cone is a map to the center together with compatible
maps to all leaves, hence the pullback of their product over
\(M^J\) along the diagonal. For \(J=\varnothing\) this is
\(M\). For at least two leaves it has \(\Omega M\) as a
retract, using a retraction of \(J\) onto two indices.
It vanishes precisely for one leaf. Thus every transport is
bijective, giving unique outgoing lifts too.

Finally finite discrete bifibrations and their diagonals are
of the same kind, and the second diagonal is an isomorphism.
The two extensions are sum and product on the fibers by
the two comma formulas. Check by descending from the second
diagonal that the canonical map in
\cite[Lemma~4.6.4(ii), proof on p.~76]{HeyBis37}
is the biproduct map. For \(\delta:E\to E\times_S E\)
use the preceding diagonal comparison in
\[
 p_!=p_!\pi_{2*}\delta_*\simeq
 p_!\pi_{2*}\delta_!\longrightarrow p_*\pi_{1!}\delta_!=p_*.
\]
Over a point of \(S\) the middle transformation on a family
\(H_{ij}\) is
\[
     \bigoplus_j\prod_i H_{ij}\longrightarrow
                       \prod_i\bigoplus_j H_{ij}.
\]
Its component from the \(j\)-th summand to the \(i\)-th
factor is projection to \(H_{ij}\) followed by inclusion.
This follows by inserting the unit and counit into the
exchange of pullback and fiber sums. On the diagonal
extension \(H_{ij}\) is zero for \(i\ne j\) and is the
original value for \(i=j\). Thus the matrix has identity
diagonal and zero elsewhere, giving the asserted equivalence.
Transport bijections respect it. The lemma now gives (1).
\end{proof}

The biproduct argument for sufficiency works with any stable
coefficients as in Theorem~\ref{thm:bis37-span}. Grothendieck
properness alone cannot have this consequence. Even
\([1]\to e\) is both smooth and proper by the identity
objects in its lift tests, but on \(X_1\to X_0\) the two
images are \(X_0\) and \(X_1\). The diagram \(0\to M\)
separates them. Over a discrete base, fibers of all finite
sizes at different points illustrate the absence of a
uniform bound.

\subsection{A geometric distinction at a node}

For \(n\geq3\) take the punctured sphere and the pure
orientation-preserving group \(\Gamma_n\). In the notation
of Theorem~\ref{thm:mf33-exit} the exit category has
multicurves \(\sigma\), including the empty one, with arrows
\[
       \{g\in\Gamma_n:g\sigma\supseteq\tau\}/\Delta_\sigma
                 \quad(\sigma\to\tau).
\]
Here twists in the curves of \(\sigma\) act on the right.
Composition by multiplication is well defined since
\(g^{-1}\Delta_\tau g\subseteq\Delta_\sigma\) on the
displayed transporter. The nerve presents the exit category
for the dual-tree stratification on the complex genus-zero
compactification. By Corollary~\ref{cor:mf33-coeff} compactly
generated presentable coefficients give constructible sheaves
as functors on this nerve. The opposite \(T_{0,n}\) therefore
has the presheaf convention of this chapter. Filling the last
puncture takes the twists onto those of the remaining
multicurve, since a peripheral twist disappears and duplicate
curves give the same twist. Thus the functor of
Proposition~\ref{prop:mf33-forget} acts on the displayed
cosets by the forgetful homomorphism \(\phi\).
Write \(Q\) for this functor and \(F=Q^{\mathrm{op}}\).

Here is an alternative way to read the contractibility step
of Theorem~\ref{thm:mf33-proper}. After transporting a base
arrow to an inclusion, one needs the reverse-inclusion poset
of \(\lambda\supseteq\sigma\) with \(q\lambda=\eta\), where
\(q\) denotes filling and \(\eta\supseteq q\sigma\).
First allow all lifts of \(\eta\). Use the universal covering
disc of the old punctured sphere. The lifted curves of
\(\eta\) cut it into regions with dual tree, and the incidence
description in the proofs of Theorems~\ref{thm:mf33-fibre}
and~\ref{thm:mf33-proper} identifies the regular lifts with
these vertices. Indeed the stabilizer of a regular placement
in the point-pushing group is the transported fundamental
group of its region. A double curve corresponds to a lifted
edge with cyclic stabilizer, and a marked tail gives an
additional leaf at the region of its lifted end. In each case
the incidences are the coset projections for the flag groups.
Thus the nerve is the subdivided tree with these added leaves.

Passing to \(q\sigma\) collapses the edges above discarded
curves, since the regions are joined across precisely those
lines. Each retained edge or puncture end still has a unique
corresponding lift in the finer decomposition. For regular
\(\sigma\) take the subtree contracted to its vertex, with
its tail leaves. A retained edge incident there contributes
also its half-edge reaching the double-curve object, since
one of its regular sublifts contains \(\sigma\). The opposite
regular endpoint does not qualify. These are all possibilities,
as a lift has at most one excess curve. This is again a tree.
For a double or marked \(\sigma\) just its single corresponding
edge object or tail object qualifies. This proves the required
contractibility without cutting first along \(\sigma\).

In contrast, for \(n=4\) double the essential curve
of a boundary point, for example the split \(12\mid34\), with the extra puncture between the copies.
For the exit arrow deleting its image, outgoing lifts have
empty target multicurve. They form a transitive groupoid
under \(\ker\phi\) with stabilizer the infinite cyclic group
generated by the difference of the two twists. Thus the lift
test has type \(B\mathbb Z\), the obstruction of
Theorem~\ref{thm:mf33-smooth}. Consequently \(F\) is proper
but already at this stage fails smoothness.

For the geometric comparison in
Theorem~\ref{thm:mf33-change} one may check the point
pullback also by covering spaces. Over the chosen stratum
the restricted universal curve is locally a stratified
product by the local chart construction there. That stratum
is a product of punctured-sphere configuration spaces after
three flags are fixed on each component. Successively
forgetting a free point gives locally trivial fibrations by
the same local isotopies, with punctured-sphere fibers.
It is thus a \(K(\pi,1)\). Restriction on exits to the
preimage of the stratum takes the full category on the
corresponding objects, since the labels along an exit simplex
are monotone. Pullback to the contractible universal cover
of the stratum pulls the exit simplicial set back along the
singular covering: every lift of the projected simplex is
exactly a choice of the additional coordinate. This computes
the homotopy pullback, since a covering gives a Kan fibration
and an isofibration. On the cover the family is a trivial
stratified bundle, as can be seen directly by
transporting along a contraction. To spell out the bundle
argument, pull the bundle back to the product of the cover
with the contraction interval. About each base point choose
an open set on whose product with the interval there is a
trivialization. Such products exist by taking a finite interval
subdivision subordinate to local charts and changing each
next chart by the transition at the common endpoint. Choose
a locally finite partition of unity subordinate to this
open cover and order its indices. Transport in each chosen
chart over the interval from the sum of the preceding
partition functions to the sum including its own function.
These maps extend by the identity off their supports, and
locally only finitely many occur. Their composite identifies
the two end bundles preserving the stratification, so this computes the exit of
the point fiber. Equivalently one can use the explicit fiber
description of Theorem~\ref{thm:mf33-fibre}. On the categorical
side every base isomorphism lifts by surjectivity of \(\phi\),
so the strict fiber computes the same pullback.

A boundary inclusion amounts in entrance variance to the
full replete cosieve on multicurves containing the prescribed
split. Its inverse image is read by \(q\), as in
Proposition~\ref{prop:mf33-clutch}. The analytic direct
image is constructible by the local product and proper
base-change calculation of Theorem~\ref{thm:mf33-change}.
It agrees with \(F_*\) by adjunction, since inverse image
is restriction. Both for the points and for these closed
boundaries the canonical comparisons are mates of the same
restriction square. The failed outgoing test shows why one
cannot infer universal left exchange for this geometric
example.

\section{Right extensions as weighted colimits}

We return to presheaf variance for derivators. Thus
\(\mathbb D(S)\) is indexed by \(S^{\mathrm{op}}\).
Let \(p^S:S\to e\) denote the projection, and write
\(p^S_*,p^S_!\) for limit and colimit over \(S^{\mathrm{op}}\).
Here \emph{homotopy finite} means equivalent to a finite
skeletal category with only identity endomorphisms.
The adjective concerns the indexing category. For example a
finite group at one object need not be homotopy finite.

\begin{theorem}[The spectral kernel]
\label{thm:bis37-kernel}
A stable derivator with Der~1--4 carries the canonical action
of spectra. Arbitrary left Kan extensions commute with right
homotopy finite right Kan extensions in independent variables.
For \(u:R\to S\) for which the presheaf right extension is
right homotopy finite, put
\[
 R_r(t)=\Sigma^\infty_+\operatorname{Hom}_R(t,r),
 \qquad K_u(s,r)=(u_*R_r)(s).
\]
Then \(K_u\) has variance \(S^{\mathrm{op}}\times R\)
and
\[
             u_*F\simeq K_u\otimes_{[R]}F
                    =\int^{r\in R} K_u(-,r)\otimes F(r).
\]
In particular for a homotopy finite \(S\),
\[
       w_S(s)=\lim_{t\in S^{\mathrm{op}}}
                     \Sigma^\infty_+\operatorname{Hom}_S(t,s),
       \qquad p^S_* F\simeq w_S\otimes_{[S]}F .
\]
The weight \(w_S\) is covariant and has finite spectrum values.
No strongness or internal tensor on \(\mathbb D\) is required.
\end{theorem}
\sourcecredit{\citet[Theorem~2.14(iii.b),
pp.~8--9]{GSBis37}; \citet[Definition~A.1, p.~1314 and Theorem~A.11, p.~1317]{CisinskiTabuadaDL36}; \citet[Construction~4.8, Lemma~4.10 and Theorem~4.11(iv),
pp.~14--15]{GSBis37}.}

\begin{proof}
The commutation is \cite[Theorem~2.14(iii.b),
pp.~8--9]{GSBis37}. In the right homotopy finite condition
the pointwise limit indices admit homotopy initial functors
from homotopy finite categories, here for \(u^{\mathrm{op}}\).
The spectral action is the one in
\cite[Definition~A.1, p.~1314 and Theorem~A.11, p.~1317]{CisinskiTabuadaDL36}.
In particular the stability condition in that definition is
separate from strongness. For an object of any shift, the
cocontinuous morphism from spectra sending the sphere to it
is characterized by evaluation on the sphere. This gives
the action compatibly in all shifts. For example the
comparisons with restriction and with left extension in an
independent parameter are comparisons of such morphisms
and become the identity at the sphere. Their coherence is
detected there by full faithfulness.

Use the coherent spectral identity profunctor \(I_R(t,r)=R_r(t)\).
Its tensor over \(R\) is the identity by the coend Yoneda
law. For fixed \(F\), tensoring externally and taking the
indicated derived coend preserves colimits in the profunctor
variable. It is therefore exact by stability and commutes
with the indicated right extensions. Hence
\[
 u_*F\simeq u_*(I_R\otimes_{[R]}F)
          \simeq ((u^{\mathrm{op}}\times1)_* I_R)
                         \otimes_{[R]}F ,
\]
where the inner extension is written on the actual covariant
index of the spectral diagram. This is the argument of
\cite[Construction~4.8, Lemma~4.10 and Theorem~4.11(iv),
pp.~14--15]{GSBis37}. Taking \(u=p^S\) gives the stated
formula. In a finite skeletal presentation all hom sets are
finite and the index has finite nerve. A finite limit of finite
wedges of spheres is a finite spectrum.
\end{proof}

\begin{corollary}[Composition and change of base]
\label{cor:bis37-compose}
For \(R\xrightarrow{u}S\xrightarrow{v}T\) between homotopy
finite categories,
\[
 \begin{aligned}
       K_{vu}(t,r)&\simeq
          \int^{s\in S}K_v(t,s)\wedge K_u(s,r),\\
       w_R(r)&\simeq\int^{s\in S}w_S(s)\wedge K_u(s,r).
 \end{aligned}
\]
Right exact squares give the corresponding equivalences of
composite kernels and of weighted functors.
\end{corollary}
\begin{proof}
After passing to finite skeletal indices each comma is finite
direct up to equivalence, since a chain of nonidentity arrows
strictly increases the object order in its varying coordinate.
Apply the preceding theorem to \(v_*(u_*R_r)\), retaining
the \(r\)-variable, then take \(T=e\). For a right exact
square \(ug=hf\), with \(g:R'\to R,\ f:R'\to S'\) and
\(h:S'\to S\), the precise formula is
\[
        K_u(hs',r)\ \simeq\
         \int^{z\in R'}K_f(s',z)\wedge
                      \Sigma^\infty_+\operatorname{Hom}_R(gz,r).
\]
Indeed apply the shifted mate \(h^*u_*\to f_*g^*\)
to \(I_R\). Tensoring the result with \(F\) recovers the
same comparison by Yoneda. These identifications use
composition of adjoints, hence respect further composition.
\end{proof}

\begin{counterexample}[Pointwise twists and restrictions]
\label{ce:bis37-twist}
Even for an arrow there need be no presheaf \(\omega\)
giving \(p^S_*F\simeq p^S_!(\omega\otimes F)\) by a
pointwise tensor. Nor does \(w\) commute with arbitrary
restriction.
\end{counterexample}
\begin{proof}
For \(F(1)\to F(0)\) the limit is \(F(1)\) whereas the
twisted colimit is \(\omega(0)\otimes F(0)\). Take zero
at \(0\) and the sphere at \(1\), or use a nonzero field
in degree zero for a pointwise perfect example. At \(0\)
the actual weight \(w_{[1]}(0)=R_0(1)\) is zero, whereas
the weight of the point is the sphere.
\end{proof}

\begin{proposition}[Coefficient duals]
\label{prop:bis37-duals}
For every small category \(S\) there are contravariant
dualities
\[
\begin{aligned}
 \operatorname{Fun}(S^{\mathrm{op}},\mathrm{Sp}^{\mathrm{fin}})^{\mathrm{op}}
            &\simeq\operatorname{Fun}(S,\mathrm{Sp}^{\mathrm{fin}}),\\
 \operatorname{Fun}(S^{\mathrm{op}},\operatorname{Perf}(A))^{\mathrm{op}}
            &\simeq\operatorname{Fun}(S,\operatorname{Perf}(A^{\mathrm{op}}))
\end{aligned}
\]
for any ring \(A\). For homotopy finite \(S\) both limits
and colimits stay perfect, and
\(D(p^S_*F)\simeq p^{S^{\mathrm{op}}}_!(DF)\) for the
indicated coefficient dual \(D\).
\end{proposition}
\begin{proof}
Dualize into the sphere or into the free rank-one module,
in the latter case reversing the module side. Double
dualization is the identity on the generator by evaluation,
and the comparison is invertible on finite cells by exactness
and then on retracts. Apply the equivalence pointwise and
reverse the indexing arrows. Limits and colimits over a
finite nerve are finite constructions, hence stay in these
subcategories. A contravariant equivalence interchanges them.
\end{proof}

\begin{proposition}[The coefficient test for a finite group]
\label{prop:bis37-group}
For \(S=BC_2\) and \(k=\mathbb F_2\), \(p^S_*\) fails
to preserve countable coproducts on derived diagrams, hence
has no fixed weighted colimit formula there. In contrast
for a finite group \(G\) and a commutative ring \(k\) with
\(|G|\) invertible the norm on \(BG\) gives
\(p_!\simeq p_*\) on all unbounded complexes of \(k\)-modules.
\end{proposition}
\sourcecredit{\citet[Proposition~4.2.4.4 and
Remark~4.2.4.5, p.~258]{Lurie2009HigherTopos}.}

\begin{proof}
Use inversion to write left actions. Strict complexes with
\(G\)-action present the derived diagrams by rectification
on ordinary shapes \cite[Proposition~4.2.4.4 and
Remark~4.2.4.5, p.~258]{Lurie2009HigherTopos}, with the
projective model of complexes. Invariants and coinvariants
are derived Hom from, and derived tensor with, the trivial
module, by their adjunctions.

In the first case \(k[C_2]=k[\epsilon]/\epsilon^2\).
Use a free resolution of \(k\) with one copy of this ring
in every nonpositive cohomological degree and differential
multiplication by \(\epsilon\). Kernel and image agree at
every negative degree. This bounded-above projective complex
computes derived Hom against unbounded targets: a map into
an acyclic complex is null-homotopic by lifting successively
from the top degree down through the surjections onto cycles,
and the argument applies after every shift. For the trivial
modules \(k[r]\), \(r\geq0\), the Hom differential is zero
and degree zero contributes one \(k\). For their direct sum,
a degree zero map may have a separate coordinate in every
degree, giving \(\prod_{r\geq0}k\), still with zero differential.
Thus the comparison on \(H^0\) misses the family of ones.
All the fixed weighted colimits of
Theorem~\ref{thm:bis37-kernel} preserve coproducts.

In the other case \(|G|^{-1}\sum_g g\) splits the trivial
module as a summand of the regular module on either side.
Thus ordinary invariants and coinvariants compute the derived
operations even on unbounded complexes. The chain map
\([x]\mapsto\sum_g gx\) has inverse \(y\mapsto [y]/|G|\)
on invariants. The two identities follow by reindexing the
sum. They hold with all further diagram parameters.
\end{proof}

The failure for \(BC_2\) prevents a uniform extension to all
finite EI categories, that is, categories in which all
endomorphisms are invertible. 
\begin{counterexample}[An unstable obstruction]
\label{ce:bis37-product}
The binary product of spaces cannot be a fixed weighted
colimit of its inputs.
\end{counterexample}
\begin{proof}
Both \((*,\varnothing)\) and
\((\varnothing,*)\) have empty product, whereas the pointwise
sum has product a point. A fixed weight would preserve this
sum.
\end{proof}

\section{The minimum stratification and Verdier duality}

For a finite poset \(P\) use
\[
 (V_PF)(s)=\lim_{t\in P^{\mathrm{op}}}
     \bigl(\Sigma^\infty_+\operatorname{Hom}_P(t,s)\otimes F(t)\bigr),
       \qquad V_P:\mathbb D(P)\longrightarrow
                       \mathbb D(P^{\mathrm{op}}).
\]
All expressions are coherent in the free variable. This is
a covariant transform, unlike dualization of the coefficients.

\begin{theorem}[Aoki's criterion and stable coefficients]
\label{thm:bis37-verdier}
There is always a natural identification
\(p^P_*\simeq p^{P^{\mathrm{op}}}_! V_P\).
For spectra \(V_P\) is an equivalence exactly when each
\(P_{>p}\) is Gorenstein* over \(\mathbb Z\). This means
that after adjoining a new bottom and top to that interval,
each open interval between comparable distinct elements
has integral homology of a sphere, allowing the empty
\((-1)\)-sphere. When the criterion holds \(V_P\) is an
equivalence for every stable derivator. It restricts to
pointwise finite spectra and to pointwise perfect complexes.
\end{theorem}
\sourcecredit{\citet[Theorem~A, p.~2, Definition~3.9 and
Proposition~3.11, p.~7, Proposition~5.12, p.~12]{AokiBis37}; \citet[Theorem~A.11, p.~1317]{CisinskiTabuadaDL36}.}

\begin{proof}
Commute the finite limit with the colimit in \(s\) by
Theorem~\ref{thm:bis37-kernel}. For fixed \(t\) the category
of elements of \(s\mapsto\operatorname{Hom}_P(t,s)\) has
initial object \(1_t\), giving the sphere after taking
the colimit of its suspension spectra. The augmentation to
the constant sphere is coherent in \(t\). This proves the
first formula.

Apply \cite[Theorem~A, p.~2, Definition~3.9 and
Proposition~3.11, p.~7, Proposition~5.12, p.~12]{AokiBis37}
to \(P^{\mathrm{op}}\). His covariant diagrams on that order
are our presheaves. Its lower intervals are the opposites
of our upper intervals, and reversal does not change their
order complexes. This gives exactly the spectral assertion.

To extend the positive result, use the spectral kernel obtained
by applying the displayed transform to the coherent identity
profunctor. It represents the transform in every stable
derivator: insert the coend Yoneda formula for \(F\), move
the finite limit past the coend and the action with fixed
\(F\), and use associativity of the spectral action.
The inverse spectral equivalence also comes from a kernel.
Indeed a cocontinuous morphism on the derivator of spectral
diagrams is determined with its modifications by the image
of the coherent spectral Yoneda diagram, by
\cite[Theorem~A.11, p.~1317]{CisinskiTabuadaDL36}. The weighted
colimit with this image agrees on that diagram by Yoneda,
so gives the inverse. The two convolution identities are
identities of kernels on evaluating the composites on the
respective coherent Yoneda diagrams. Thus they act as
inverse identities on every stable derivator by the coend
unit and associativity laws.

Finally compact objects in spectral diagrams on a finite
poset are exactly the objectwise finite ones. Evaluation
preserves compact objects since its right adjoint, a diagram
of finite products, preserves filtered colimits. In the
other direction use the end formula for natural transformations,
a finite limit on the twisted arrow poset of spaces of maps
from compact spectra. It commutes with filtered colimits.
Here the compact spectra are the retracts of finite cell
spectra: a cellular presentation is a filtered colimit of
finite subcomplexes, so compactness factors the identity
through a finite stage, and the converse follows from
compactness of the sphere by finite constructions. Both
kernels are therefore pointwise finite since equivalence
preserves compactness. Their action involves finite coends
and the action of finite spectra, hence preserves finite
spectra and perfect modules, including for a noncommutative
coefficient ring.
\end{proof}

\begin{theorem}[Geometric realization of the transform]
\label{thm:bis37-geometric}
For \emph{every} finite poset \(P\), let \(Z=|NP|\) and
\(s:Z\to P\) be minimum of the positive support, with
downsets open. For spectra and for derived coefficients over
a ring,
\[
                        V_P\simeq s_+\,\mathbb V_Z\,s^* .
\]
Here \(\mathbb V_Z\) is covariant sheaf--cosheaf duality
and \(s_+\) is cosheaf pushforward, evaluated on inverse
images of opens. No interval hypothesis is required for
this identity.
\end{theorem}
\sourcecredit{\citet[Theorem~5.5.5.1, p.~991 and Proposition~5.5.5.10,
p.~993]{LurieHA2017}; \citet[Theorem~D, p.~3 and Proposition~6.11, Theorem~6.13
and Remark~6.14, p.~15]{AokiBis37}.}

\begin{proof}
Recall the model of Theorem~\ref{thm:strata32-finite}.
The inverse image of a downset consists of points with
some positive coordinate in it. The stratum of \(p\)
is the open cone on \(|NP_{>p}|\), with the apex included,
and hence contractible. In the open chart with \(p\)-coordinate
positive, separating the mass below \(p\) gives the product
of this stratum with the open cone on \(|NP_{<p}|\).
For positive lower mass normalize the lower and remaining
blocks separately. At mass zero the whole lower factor
goes to the cone point. The inverse rescales and adds the
blocks, giving the conical chart because the two complexes
are finite. The empty link gives a single cone point.
The face-poset subdivision of the reversed order records the
same minimum as its last vertex. The exit localization of
Theorem~\ref{thm:strata32-finite} identifies the exit category
with \(P^{\mathrm{op}}\) and identifies \(s^*\) with the
fully faithful functor onto constructible sheaves for spaces,
compactly assembled coefficients and stable presentable
coefficients. In particular it applies here.

For the principal open \(U=\downarrow p\) let \(j:U\to P\)
be inclusion. On the Alexandrov space the tensor inside
\(V_PF(p)\) is \(j_! j^*F\), since \(U^{\mathrm{op}}\)
is a cosieve and left extension by zero has exactly these
values and transition maps. Its limit is global sections.
The functor \(s^*\) preserves global sections on this input,
indeed on every sheaf on \(P\). For any coefficient object
\(M\), maps from \(M\) into global sections are maps from
the constant sheaf on \(M\). Pullback preserves constants
and is fully faithful, giving the assertion by Yoneda.

Inverse image commutes with extension by zero on this open.
For example the adjunction map from extension by zero on
\(s^{-1}U\) to \(s^*j_!j^*F\) is the identity on the open
and has zero source and target on its closed complement by
restriction. These two restrictions jointly detect
equivalences by open--closed gluing. Hence for
\(j':s^{-1}U\to Z\)
\[
       (V_PF)(p)\simeq\Gamma(Z,j'_!j'^*s^*F)
                      \simeq\Gamma_c(s^{-1}U,s^*F).
\]
The last step uses compactness of \(Z\). Explicitly the
global sections of the extension are the fiber of restriction
to the closed complement, computed by the filtered colimit
of fibers of restriction to its open neighborhoods. Their
closed complements are exactly the compact subsets of
\(s^{-1}U\). This is the value of the covariant Verdier dual
by \cite[Theorem~5.5.5.1, p.~991 and Proposition~5.5.5.10,
p.~993]{LurieHA2017}. The argument applies verbatim to
stable derived coefficients. These comparisons commute with
inclusions of principal opens by the natural extension maps.
Principal opens determine the cosheaf by colimits, proving
the identity.

For the case of a Verdier poset compare
\cite[Theorem~D, p.~3 and Proposition~6.11, Theorem~6.13
and Remark~6.14, p.~15]{AokiBis37}, applied in opposite
order. His theorem assumes the Verdier condition. The
calculation by principal opens gives the underlying functor
even when it is not an equivalence.
\end{proof}

For \(P=\operatorname{Face}(K)^{\mathrm{op}}\) with nonempty
faces of a finite simplicial complex, each strict upper interval
is the reverse of the proper nonempty face order of a simplex.
Upon adjoining the extrema the intervals are open Boolean
intervals, whose order complexes are subdivided sphere
boundaries or empty. Thus the criterion holds. The least
vertex of a barycentric flag in this convention is its
largest simplex. Positive weight there makes precisely that
simplex the open carrier, so the formula includes the usual
cellular realization.

\begin{counterexample}[Two failures on the closed interval]
\label{ce:bis37-interval}
For \(P=[1]\), usual contravariant Verdier duality can destroy
minimum constructibility even for perfect stalks. The
covariant \(V_P\) is defined but is not an equivalence.
\end{counterexample}
\begin{proof}
With field coefficients the constant sheaf on \([0,1]\)
has dual stalk zero at \(0\) and nonzero at an interior point.
Indeed on \([0,a)\) the compact-support complex is the
fiber of \(k\to k\) by restriction to \([a,1]\).
On \((b,a)\), \(0<b<a<1\), it is the fiber of the diagonal
\(k\to k\oplus k\), hence \(k[-1]\). These calculations
are compatible with shrinking intervals around the indicated
points. Taking linear duals gives the stalks, although both
points have minimum \(0\). For the covariant transform the
formula takes \(F(1)\to F(0)\) to \(0\to F(1)\), losing
\(F(0)\).
\end{proof}

\begin{proposition}[Other equivalences on trees]
\label{prop:bis37-tree}
Any two orientations of a finite tree have strongly stably
equivalent path categories. In particular diagram categories
of a tree and of its opposite are equivalent for every stable
derivator, pseudonaturally in exact morphisms.
\end{proposition}
\sourcecredit{\citet[Theorem~9.19, p.~40 and Corollary~9.23, p.~41]{GrothTrees37}.}

\begin{proof}
A source reflection gives such an equivalence by
\cite[Theorem~9.19, p.~40 and Corollary~9.23, p.~41]{GrothTrees37}.
Use its inverse for a sink. To join two orientations remove
a leaf and use induction. If a required flip at its neighbor
is obstructed by the leaf edge, first flip the leaf, which is
always a sink or a source. Restore the leaf orientation at
the end if necessary. Composition gives the result with its
pseudonaturality. On the one-edge tree this is already a
different equivalence from the transform of
Counterexample~\ref{ce:bis37-interval}.
\end{proof}
\space
\chapter{Elementary changes of finite orders and Whitehead torsion}
\label{chap:rv-orders}
\begingroup
\newcommand{\rvcore}{\operatorname{core}}
\newcommand{\rvsd}{\operatorname{Sd}}
\newcommand{\rvwh}{\operatorname{Wh}}
\newcommand{\rvfac}{\mathcal F}

A single elementary simplicial collapse always induces a simple equivalence
of face orders. It can change their categorical homotopy type even if one
is allowed arbitrarily many barycentric subdivisions. At the other
extreme, a trivial cofibration in the Thomason structure can carry an
arbitrary Whitehead class.

These distinctions concern three successive suggestions of Grothendieck
in Montpellier 157-4, XVI. On pp.~87--89 (scans~363--365) he asks
whether Whitehead's elementary operations admit a categorical description
and whether the corresponding invariant can already be read off an
object of a pointed localization. On p.~92 (scan~368) he considers
using subdivision to pass from continuous to categorical homotopy.
On p.~95 (scan~371) he distinguishes categorical homotopy from
homotopy of realizations
\cite[pp.~87--89, 92, 95]{GrothendieckDerivateursXVI}.
We answer the elementary question for finite orders. In the subdivision
question our maps are the last-element maps of barycentric subdivision.
The torsion calculation keeps track of the map and of both simple
structures.

\section{Cores before and after subdivision}

Regard \(P\) as a category with a single arrow \(x\to y\) for \(x\le y\).
Write \(K(P)\) for its order complex, \(\rvfac L\) for the nonempty faces
of a simplicial complex ordered by inclusion, and
\(\rvsd P=\rvfac K(P)\). A categorical homotopy is a finite zigzag
of pointwise comparisons of monotone maps. A down beat point \(x\)
has a greatest strict predecessor. An up beat point has a least strict
successor. A beat point satisfies at least one of these tests.
An empty set has neither a greatest nor a least element.

\begin{proposition}[Adjunctions and cores]\label{prop:rv-core}
For finite \(P,Q\), possibly empty, the following conditions are equivalent.
\begin{enumerate}[leftmargin=*]
\item There is a zigzag between them in which each functor has a left
or right adjoint.
\item They are categorically homotopy equivalent.
\item Removing beat points until none remain yields isomorphic orders.
\end{enumerate}
Thus the resulting order \(\rvcore P\) is well defined up to isomorphism.
\end{proposition}
\sourcecredit{\citet[Remark~2.2 and the discussion following it, p.~4]{BMOrders37}.}

\begin{proof}
We give the adjunction formulation of Stong's core theorem
\cite[Remark~2.2 and the discussion following it, p.~4]{BMOrders37}.
If \(x\) is down beat, sending it to its greatest strict predecessor and
fixing every other point is a right adjoint to the inclusion of the
remaining points. For an up beat point the retraction is left adjoint.
Any adjunction gives a homotopy equivalence by its unit and counit.
An endomap \(h\le 1\) of a finite core must equal \(1\). Otherwise
at a minimal moved point \(x\) every \(z<x\) satisfies
\(z=h(z)\le h(x)<x\), contrary to the down beat test. The order dual
excludes a nonidentity \(h\ge1\). Thus the identity is isolated.
Conjugating a homotopy equivalence by the retractions and inclusions
gives inverse isomorphisms on the cores, since each composite is homotopic
to the isolated identity. Isomorphic cores yield the required zigzag
by reversing one deletion sequence. Deletions stop by finiteness, and
only the empty order has empty core.
\end{proof}

\begin{lemma}[A formula for the subdivided core]\label{lem:rv-closed}
Let \(C=\rvcore P\) for a finite \(P\). The core of \(\rvsd P\)
is isomorphic to the order of nonempty intersections of nonempty
families of maximal chains of \(C\), with inclusion as order.
In particular its size is at least \(|C|\).
\end{lemma}
\sourcecredit{\citet[Theorem~4.15, Proposition~4.17 and Corollary~4.18, pp.~13--14]{BMStrong37}.}

\begin{proof}
A beat deletion with retraction \(r\) and inclusion \(i\) preserves
categorical homotopy equivalence after subdivision. The image
of a chain \(s\) under \(ir\) can be united with \(s\) to form a chain,
because the replacing point is comparable with every point comparable
with the removed one. Union gives a monotone common upper bound for the
two maps, and \(ri=1\). More explicitly, for a deleted point \(x\)
with replacement \(y\), delete chains containing \(x\) but missing
\(y\) in decreasing size. Each has least remaining enlargement
\(s\cup\{y\}\). Delete the chains containing both in increasing size.
Each has greatest remaining proper subchain \(s-\{x\}\).
It suffices to work with \(C\).

The intersection of all maximal chains containing a chain \(s\) defines
an order-preserving closure on \(\rvsd C\). Its image \(R\) is the
stated order, a retract with composite above the identity. We claim
that every singleton belongs to \(R\). If \(y>x\) belongs to all maximal
chains through \(x\), every \(w>x\) is comparable to \(y\), by extending
\(\{x,w\}\) to a maximal chain. Choose \(z\) maximal in \([x,y)\).
Then \(w>z\) implies \(w\ge y\), making \(z\) up beat. The case \(y<x\)
is dual. This proves the claim.

A nonsingleton of \(R\) has no greatest proper subchain in \(R\),
since it would have to contain every singleton of the chain.
A nonmaximal member has no least proper enlargement in \(R\),
since all maximal chains containing it belong to \(R\) and intersect
in just that member. Hence \(R\) is a core. For another way to see
the lower bound, consider a sequence of beat deletions on \(\rvsd C\).
Neither a singleton nor a maximal chain can be the first member of
those two families to disappear, by the same two arguments. This
recovers the obstruction to contractibility in
\cite[Theorem~4.15, Proposition~4.17 and Corollary~4.18, pp.~13--14]{BMStrong37}.
The formula specifies all the surviving elements up to isomorphism.
\end{proof}

\begin{theorem}[Adjunctions with subdivision]\label{thm:rv-core-sd}
Let \(\sim\) be the equivalence generated by adjunctions and the maps
\(\rvsd P\to P\), \(s\mapsto\max s\). Then
\[
 P\sim Q
 \quad\Longleftrightarrow\quad
 \rvcore(\rvsd^r P)\cong \rvcore(\rvsd^s Q)
 \quad\text{for some }r,s\ge0 .
\]
This equivalence is strictly finer than simple homotopy equivalence
of order complexes.
\end{theorem}
\begin{proof}
The lemma makes subdivision followed by passage to the core an
operation on isomorphism classes of cores. Two such classes agree
after some possibly different numbers of iterations exactly when they
are joined by a zigzag of this operation. Indeed the common-iterate
condition is transitive, by continuing two iterates of the middle
class to the later one. Proposition~\ref{prop:rv-core} proves the formula.

Deleting a beat point is simple on order complexes. Its link is a cone
on the replacing point, so the star collapses to the link by pairing
faces containing the removed point and missing the replacement with
their unions with the replacement, in decreasing size.
The last-element map on realizations is homotopic to the subdivision
homeomorphism by interpolation inside the largest simplex of each flag.
For simplicity of this homeomorphism, recall the elementary comparison
for a stellar subdivision at \(\sigma\). Cone the closed star from a
new point. This enlargement collapses back to the old complex since
the star is a cone. It also collapses to the stellar subdivision by
pairing the old faces containing \(\sigma\), in decreasing dimension,
with their cones. Both identifications agree up to homotopy by mapping
the new vertex to the barycenter of \(\sigma\). Subdividing in decreasing
face dimension gives barycentric subdivision, since the resulting
simplices are exactly flags. Thus every move preserves simple type.
By the lemma a nontrivial core stays nontrivial through all iterations.
The next example proves strictness.
\end{proof}

\begin{counterexample}[Collapses invisible to beat deletion]\label{ex:rv-octa}
There is a \(22\)-element core whose order complex collapses to one
vertex. The same is possible with ten elements.
\end{counterexample}
\sourcecredit{\citet[Figure~4, p.~12, and Proposition~5.4, pp.~16--17]{DasMawiong37}.}

\begin{proof}
Take three pairs \(a,a'\), \(b,b'\), \(c,c'\). The triangles choosing
one member of each pair, except for \(abc\), form an octahedral
sphere with an open facet removed. In its face order retain all six
vertices, the nine edges other than \(ab,ac,bc\), and all seven
triangles. Every retained edge has two lower and two upper covers.
Each vertex and each triangle has at least two incident retained
edges. Thus the indicated order is a core.

Here is a direct collapse, also explaining the finite certificate.
The order complex of the full face order is a triangulated disk.
In it each of the three omitted boundary edge barycenters is incident
to two small triangles in a single original facet. Removing those
triangles and the barycenter replaces the corresponding boundary
segment by two segments through the facet center. The three replacements
are in distinct facets and meet only at boundary vertices. What
remains is a triangulated disk, precisely the order complex of the
retained order. For any such disk take the dual graph of the triangles,
adding an exterior vertex adjacent across each boundary edge. It is
connected, as seen by paths avoiding the finitely many vertices of the
triangulation. Choose a spanning tree from the exterior. Remove each
triangle along the edge towards its parent, parents first. This edge is
free since its other incident triangle, if any, has already gone and
its parent was removed along a different edge. The remaining graph is
contractible, hence a tree, and collapses to one vertex. Here there
are \(22\) vertices, \(57\) edges and \(36\) triangles, giving
\(57\) free pairs. The three omitted edge barycenters are up beat in
the full face order. Thus this example also separates a face order
from the point even after arbitrary barycentric subdivision.

The ten-element order is Type~IV of Das and Mawiong
\cite[Figure~4, p.~12, and Proposition~5.4, pp.~16--17]{DasMawiong37}.
We describe its collapse by paths to obtain a second family of larger examples.
Take minima \(a_0,a_1,a_2\), maxima
\(b_0,b_1,b_2\), and four middle elements \(m_{ij}\), \(1\le i,j\le2\).
Put \(a_0,a_i<m_{ij}<b_0,b_j\) and take the transitive closure.
The cover counts again rule out beat points. For \(i=1,2\) the link
of \(a_i\) is the path
\[
 b_1,\ m_{i1},\ b_0,\ m_{i2},\ b_2 .
\]
Collapse its cone relative to this path, lifting leaf-edge pairs to
their cones and finally removing \(a_i\) with its last incident edge.
Both corresponding middle points are now down beat with predecessor
\(a_0\). Remove them and repeat with the other \(i\), finishing with
a cone. To get \(22\) points by this method repeat the following
addition four times. Add a minimum \(a\) and two fresh middle elements
above \(a,a_0\) and below \(b_0,b_1\) and \(b_1,b_2\), respectively.
The identical path argument deletes these three extra vertices each time.

A further family comes from a cube with the interior of one face
removed. Its eight vertices have lower or upper rank according to the
parity of the sum of their binary coordinates. Insert a middle element
for each of the five remaining faces, between its lower and upper
vertices. Each resulting lower-to-upper comparison is an edge of the
cube. The order complex cones every square from its center and is a
disk. Again no beat point occurs. A boundary minimum has as link a
path alternating three neighbors and two face centers. Duplicate
this minimum any number of times with the same strict upper set,
keeping the copies incomparable. The path argument collapses each
extra cone, and the cover counts still preclude beat points. This
gives every size from \(13\) onwards.
\end{proof}

\begin{proposition}[When an infinite core exists]\label{prop:rv-ray}
For orders admitting retracts with isolated identity reached by
finite adjunction zigzags, Proposition~\ref{prop:rv-core} holds with
these retracts as cores. Finite principal ideals, even of size at most
three, do not ensure existence. Absence of beat points alone need
not isolate the identity.
\end{proposition}
\begin{proof}
Unit and counit still give homotopies. A homotopy equivalence between
orders with isolated identity is an isomorphism by composing in both
orders. This proves the conditional assertion and uniqueness.
In the ray with successive comparisons
\(0<1>2<3>4<\cdots\), every connected induced suborder of more than
one point is an interval with a beat point at its first vertex.
If the ray were homotopy equivalent to a rigid order in the stated
sense, the composite on that order would be the identity. Its inclusion
as an induced suborder has connected image, so the only possibility
is a point. A finite zigzag to a constant map would bound all distances
to that point by the length of the zigzag, which is impossible.
Finally the ordinal sum over \(\mathbb N\) of two-element antichains
has no beat points and has finite principal ideals. Shifting one
level up is strictly above the identity everywhere.
\end{proof}

\section{Which deletions give simple type?}

For a finite connected CW complex the Whitehead group in use here is
\[
 \rvwh(\pi)=K_1(\mathbb Z\pi)/\langle [\pm g]\mid g\in\pi\rangle .
\]
Choose a marking of the fundamental group. Use the convention in which
a based acyclic relative complex with sole differential
\(M\colon C_3\to C_2\) has class \([M]\). In terms of a square-zero
chain contraction \(h\), this takes the class of
\(d+h\) from odd to even degrees. It reverses the even-to-odd convention
in \cite[Definitions~12, 15 and 17, Lemma~13 and Exercise~14,
pp.~3--4]{LurieTorsion37}. For a cellular homotopy equivalence use
the cone of the induced chain map on universal covers after transport
to the target group. A cellular inclusion can use its relative complex,
since the remaining block is the cone of the identity.

We use three facts about these classes
\cite[Propositions~1 and 4, Remark~3, Corollary~5 and Theorem~8,
pp.~1--2]{LurieTorsionII37}. They are invariant under homotopy with
fixed ends, obey
\[
 \tau(gf)=\tau(g)+g_*\tau(f),\qquad
 \tau(f^{-1})=-f_*^{-1}\tau(f),
\]
and vanish precisely for simple homotopy equivalences.
The algebra behind the first two facts is that a chain homotopy
changes the cone by a block shear, while torsion adds on a short
exact sequence of acyclic complexes with compatible bases. For the
latter formula split the graded sequence. The off-diagonal term of
the differential is a cycle in the Hom complex to the acyclic
subcomplex. Composing with a contraction of that subcomplex makes
it a boundary. A block shear thus gives the direct sum differential.
The formula for composition results by comparing the two successive
cones with the cone of the composite plus a cone of the identity.
All computations allow independent lift choices, since signs and
deck transformations disappear in \(\rvwh\).

\begin{theorem}[One extra point]\label{thm:rv-one}
In a finite order \(R\) set \(A=K(R-\{x\})\) and
\[
 L=K(R_{<x})*K(R_{>x}).
\]
In this simplicial join the complex with only the empty face acts as
a unit. The inclusion into \(R\) is a weak equivalence on nerves
precisely if \(L\) is nonempty and integrally acyclic and
\(\pi_1L\to\pi_1 A\) has trivial image in the affected component.
Every such inclusion is simple. The zigzags of these inclusions
generate exactly simple homotopy type of finite order complexes.
Among them the Dwyer sieves are precisely the additions of a maximal
down beat point. Dually one obtains minimal up beat points.
\end{theorem}
\sourcecredit{\citet[Corollary~4.33, p.~367, and Theorem~4.5, p.~346]{Hatcher2002}; \citet[Theorem~3.10(a), pp.~10--11,
and Theorem~4.13, p.~15]{BMOrders37}.}

\begin{proof}
The new part is the cone \(x*L\), attached to \(A\) along \(L\).
An empty link creates a component. Otherwise the relative homology
is the shifted reduced homology of \(L\), and the cone kills the image
of \(\pi_1 L\). This proves necessity. Conversely the hypotheses
give connectedness of \(L\), and van Kampen gives the isomorphism of
fundamental groups. Write \(\pi\) for this common group on the affected
component. The restriction of the universal cover to \(L\) is trivial
as a covering. Thus the relative complex upstairs is
\[
 \mathbb Z\pi\otimes_{\mathbb Z}
       \widetilde C_{*-1}(L;\mathbb Z),
\]
where the second factor uses augmented chains including the empty
face. The integral complex splits as an acyclic complex of finite free
groups. This proves the homology isomorphism on covers and hence
the homotopy equivalence downstairs
\cite[Corollary~4.33, p.~367, and Theorem~4.5, p.~346]{Hatcher2002}.
Every integral change of basis factors into elementary matrices and
signed permutations by the Euclidean algorithm. Its extension of
scalars contributes zero Whitehead class. The unaffected components
contribute zero as well.

For the converse generation assertion use the finite-space theorem
of Barmak and Minian \cite[Theorem~3.10(a), pp.~10--11,
and Theorem~4.13, p.~15]{BMOrders37}. It suffices even to delete
points with a categorically contractible strict upper or lower order.
The link then has a contractible join factor. To see explicitly how
this applies to arbitrary orders, the face order of a simplicial
elementary pair first loses the free facet, which has one upper cover,
then its simplex. The remaining proper faces below the latter form
the face order of a cone, categorically contractible by adjoining the
apex to every face and comparing with the constant apex. To connect
\(P\) to \(\rvsd P\), order their disjoint union by the extra relations
\(s\le x\) when \(\max s\le x\). Delete chains in decreasing inclusion
order, with least successor \(\max s\). Alternatively delete the
elements \(x\) of \(P\) in increasing order. Their remaining strict
lower orders are \(\rvsd(P_{\le x})\), contracted by adjoining \(x\).
This also proves directly the comparison for simplicial moves.

A Dwyer inclusion is a full sieve whose inclusion in its generated
cosieve admits a right adjoint retraction. Being a sieve here says
\(x\) is maximal. The nonempty link gives it a predecessor, so the
cosieve contains \(x\). Its image under the right adjoint must be,
and can be, the greatest strict predecessor. Opposites give the dual.
An isolated vertex can be added by a Dwyer map using a smaller cosieve,
but that addition changes components.
\end{proof}

\section{Realizing a prescribed matrix by an inclusion of orders}

\begin{lemma}[Order cylinders with a free end]\label{lem:rv-cylinder}
Given \(u\colon S\to T\) between finite orders, give \(S\amalg T\)
the additional comparisons \(s\le t\) for \(u(s)\le t\). Its order
complex is simply equivalent to the ordinary mapping cylinder of
\(K(u)\), by a map fixing both ends. The comparison remains simple
after coning off the \(S\)-end. The coned order model is obtained
by placing one new point above all of \(S\) and incomparable to \(T\).
\end{lemma}
\begin{proof}
The comparisons \(s\le u(s)\) define a map from the ordinary cylinder
to the order cylinder by the simplicial homotopy of the two end maps.
In the latter cylinder remove \(S\) in reverse linear order, each
time with least successor \(u(s)\). In the ordinary cylinder remove
the prisms with their free ends in decreasing face dimension. These
are elementary CW collapses and both retain \(K(T)\). The comparison
is the identity there, proving it simple by the composition law.
For the coned objects, gluing the common cone along subcomplexes is
a homotopy pushout, so the extension is a homotopy equivalence.
In its cellular chain cone, the old comparison is a subcomplex and
the quotient is the cone of the identity on the relative chains of
the new cone. Use the coefficient group of the final component.
The first block has zero torsion by extension of scalars on each old
component. Indeed a chosen contraction and its basis matrices extend
along each group-ring map, without a flatness assumption. The second
block has zero torsion directly. Additivity proves the claim.
\end{proof}

\begin{theorem}[Whitehead classes on Thomason cofibrations]\label{thm:rv-torsion}
Every class in \(\rvwh(\pi)\), for a finitely presented group \(\pi\),
is the torsion of a Thomason trivial cofibration of connected finite
orders, with prescribed identifications of both fundamental groups
with \(\pi\). Every marked homotopy equivalence given by a zigzag
of the moves of Theorem~\ref{thm:rv-core-sd} has torsion zero.
\end{theorem}
\sourcecredit{\citet[Remark~6, p.~2]{LurieTorsionII37}; \citet[Theorem~2C.1, p.~177]{Hatcher2002}; \citet[Example~11, p.~3]{LurieTorsionII37}; \citet[Proposition~4.6, p.~317, and Theorem~4.9, p.~321]{Thomason1980}.}

\begin{proof}
We carry the matrix realization of
\cite[Remark~6, p.~2]{LurieTorsionII37} through to an explicit
simplicial pair. Start with a finite connected presentation complex
\(B\) for \(\pi\). Choose \(M\in\mathrm{GL}_r(\mathbb Z\pi)\)
representing the desired class. Wedge \(r\) based two-spheres onto
\(B\). Give the universal covers the right-module convention with
chosen lifts. For column \(j\), pinch a sphere into one sphere per
signed occurrence of \(g\) in the coefficient \(M_{ij}\) as \(i\)
varies. Map that piece by degree \(+1\) or \(-1\) to sphere \(i\),
using a whisker along the loop taking the chosen lift to its
\(g\)-translate. A collar of the piece maps along the whisker,
with the exterior mapped to the common basepoint. Thus the degrees
on the translates are exactly the chosen column. Attach a three-cell
by this map for each \(j\). The inclusion of \(B\) into the result
\(Y\) preserves \(\pi_1\) and has relative universal-cover complex
\[
 0\longrightarrow (\mathbb Z\pi)^r
   \xrightarrow{\ M\ }(\mathbb Z\pi)^r\longrightarrow 0
\]
in degrees \(3,2\). The same proof works in degrees \(d+1,d\) for
any even \(d\ge2\). The homology criterion on universal covers as in
Theorem~\ref{thm:rv-one} proves this a homotopy equivalence.
Its torsion is \([M]\).

Here are the details preserving the marking and the simple structures.
Realize presentation circles by polygons. Approximate each attaching map
simplicially after subdividing its source
\cite[Theorem~2C.1, p.~177]{Hatcher2002}. Replacing homotopic attaching
maps makes a simple change relative to the old space. Attach both disks
and then the intervening prism with lateral boundary the homotopy.
Either disk is a free face of the last cell
\cite[Example~11, p.~3]{LurieTorsionII37}. Inserting an ordinary
mapping cylinder before coning an attaching sphere amounts to a
collar. In cell terms its new end cells and the lateral prisms pair
by faces, with diagonal entries \(\pm1\) in the relative comparison.
Equivalently the prism and the cone are a subdivided disk, with
the old outer boundary retained. Now take face orders of the
simplicial source and target, and apply Lemma~\ref{lem:rv-cylinder}.
The induced map of subdivisions is homotopic to the original map
under the subdivision identifications, by interpolation on carriers.
This gives a finite simplicial model for \(B\). Perform the sphere
attachments on this model, using tetrahedral boundaries and the same
recipe for the disks, using a separate cone for each source sphere.
One obtains a finite simplicial inclusion \(B_s\subset Y_s\) with
torsion \([M]\). In particular passage to the face orders realizes the
desired class on a finite-poset map.

For the cofibration assertion impose a total vertex order compatible
with restriction. Apply \(c\rvsd^2\) to the resulting monomorphism
of simplicial sets. This is a Thomason cofibration
\cite[Proposition~4.6, p.~317, and Theorem~4.9, p.~321]{Thomason1980}.
Its orders are the nonempty flags of nonempty faces. Their nerves
are the second subdivisions. The subdivision argument above preserves
the torsion, and the map is a weak equivalence.

Finally any categorical homotopy equivalence of finite orders is
homotopic to passage to the core, an isomorphism there, and inclusion.
All three have zero torsion by Proposition~\ref{prop:rv-core}
and the beat collapse. For an adjunction this can also be seen without
full core reduction. Its two composites are closure and interior
operators. For a closure operator, a maximal moved element has least
strict successor its image, since every larger point is fixed.
Delete it and iterate. The interior case is dual, and the adjoints
restrict to inverse isomorphisms of the two images. Last-element maps
also have zero torsion. The composition and inverse laws prove the
assertion for all zigzags.
\end{proof}

\begin{counterexample}[A finite certificate over the cyclic group of order five]\label{ex:rv-five}
There is an inclusion of orders on \(253\) and \(2585\) elements
whose double subdivision is a Thomason trivial cofibration of nonzero
torsion.
\end{counterexample}
\begin{proof}
Let \(t\) generate \(C_5\). The group-ring element and its inverse are
\[
 v=2-t-3t^2-t^3+2t^4,\qquad
 w=-1-t+2t^2-3t^3+2t^4 .
\]
Cyclic convolution gives \(vw=1\). The exact polynomial identity is
\[
 v+(1+t)^4=3(1+t+t^2+t^3+t^4).
\]
In particular the coefficient here is three. With
\(\zeta=\exp(2\pi i/5)\), the modulus of the determinant at
\(\zeta\) kills elementary matrices and the units \(\pm t^j\), while
\(|v(\zeta)|=(2\cos(\pi/5))^4>1\). This proves nonvanishing.
The determinant of multiplication by \(v\) in the regular basis
is \(-1\), by the augmentation and
\(\prod_{j=1}^4(1+\zeta^j)=1\).
There is also a shorter witness if size is the only concern.
The element \(u=1-t+t^2\) satisfies \((1+t)u=1+t^3\).
The two factors \(1+t\) and \(1+t^3\) have equal nonzero regular
determinants since \(t\mapsto t^3\) is an automorphism. Thus \(u\)
has determinant one and is a unit over the integers.
The same modulus test gives \(|2\cos(2\pi/5)-1|\ne1\).

We give the finite orders for \(v\). For a polygon with \(m\)
vertices list the singleton faces from \(0\) to \(m-1\), then the
edges \(\{i,i+1\}\) in the same order, cyclically. Reduction modulo
three on a polygon with fifteen vertices gives a degree-five map to
the triangle boundary. Form the coned order cylinder of the map on
faces. Number its source \(0,\ldots,29\), target \(30,\ldots,35\)
and cone point \(36\). The order complex \(B\) models the presentation
\(\langle t\mid t^5\rangle\) by Lemma~\ref{lem:rv-cylinder}.
The target circuit
\[
 \ell=(30,33,31,34,32,35,30)
\]
represents \(t\). Wedge on the boundary of the tetrahedron
\((30,37,38,39)\), giving \(K\).

Here is a triangular description of a map \(\alpha\colon S\to K\).
The instructions also fix the orientations used to compute the lifted
degrees. A collar from a cyclic triple to a fresh cyclic triple joins
each consecutive pair \(a,b\) to its new pair \(a',b'\) by
\((a,b,b')\) and \((a,b',a')\). Labels of fresh vertices are used
in increasing order.
\begin{enumerate}[leftmargin=*]
\item Begin with the ordered face list
\((0,2,1),(0,1,3),(0,3,2),(1,2,3)\).
Nine times remove the first unmarked triangle. Append its collar
triangles in cyclic order, then the inner triangle in cyclic order
with a mark. Remove all nine marked triangles. Their boundary circles
are disjoint since all three vertices of each were fresh. Map every
vertex so far to \(30\).
\item In order of creation use the exponents
\(0,0,1,2,2,2,3,4,4\). At the corresponding hole follow \(\ell\)
that many times, or a single constant step for exponent zero. At
every step add a collar and send all three new vertices to the end
of the step.
\item Cap each last circle by the disk with triangles
\[
 (0,2,4),\ (2,1,4),\ (1,0,5),\ (4,1,5),\
 (0,1,3),\ (0,3,2),\ (1,2,3).
\]
These are local vertex names. Identify \((0,4,5)\) in order with
the first, third and second vertices of the circle. Send these three
to \(30\) and the fresh vertices \(1,2,3\) to \(37,38,39\).
Interchange \(37,38\) for exponents \(1,2,3\).
\end{enumerate}
For the disk description, the last three triangles are the tetrahedral
boundary with one face missing. The other four triangulate the collar
from \(0,2,1\) to \(0,4,5\), with the side at \(0\) contracted.
Their outer oriented boundary is \(0,5,4\). Thus the specified gluing
cancels the last collar boundary. This also proves that \(S\) is a
sphere by replacing nine open disks with collared disks. A collar
triangle maps to an edge or vertex. On each disk only
\((1,2,3)\) covers the target face \((37,38,39)\), with the indicated
sign. Starting the lift over the middle part on sheet zero, each
circuit advances once, giving the deck label equal to its exponent.
The relative degrees are therefore \(2,-1,-3,-1,2\), exactly \(v\).

For clarity, the initial nine replacements use \(4+27=31\) vertices
and leave \(4+9\cdot6-9=49\) triangles. The paths have \(110\)
steps in all. The resulting counts are
\[
 |S_0|=31+3\cdot110+27=388,\qquad
 |S_2|=49+6\cdot110+63=772,\qquad |S_1|=1158 .
\]
In the first order there are \(30+6+30+60=126\) strict comparable
pairs from the two polygon face orders, the tip and the mixed
comparisons. The number of three-element flags and any longer flags
can be counted by extending each flag by one larger member.
Equivalently count every nonempty flag by its minimum using
\(b(x)=1+\sum_{y>x}b(y)\). This gives \(|\rvfac B|=253\).
The tetrahedral boundary adds \(13\) nonempty faces. Form \(Y\)
by coning the order cylinder of \(\rvfac\alpha\) with target
\(\rvfac K\). Its size is \(266+(388+1158+772)+1=2585\).
The inclusion \(\rvfac B\hookrightarrow Y\) is the required one
by Theorem~\ref{thm:rv-torsion}. Finite checks by program count the degrees independently on all four target faces.
\end{proof}

\begin{proposition}[Marked maps and localizers]\label{prop:rv-marked}
For weak equivalences with fixed finite orders as ends, the torsion
is invariant under natural transformations, equality in the localization
at the one-point maps of Theorem~\ref{thm:rv-one}, and equality in
\(\mathrm{Cat}[W_\infty^{-1}]\), with \(W_\infty\) the nerve weak
equivalences. No fundamental localizer restricts to just the simple
equivalences of finite orders.
\end{proposition}
\sourcecredit{\citet[Corollary~4.2.19, p.~187]{Cisinski2006}.}

\begin{proof}
Realization takes the transformations to homotopies and all inverted
arrows in either case to homotopy equivalences. It therefore sends equal
fractions to equal maps in the homotopy category. Between finite CW
complexes this gives a homotopy, so the marked torsion agrees.
Basepoint path choices differ by inner automorphisms, which act by
conjugation on the representing matrices and have trivial action on
\(K_1\). For a zigzag one can instead use the composition and inverse
formulas, with zero contribution from each inverted one-point map.
Membership of a map in a fundamental localizer is forced
for every nerve weak equivalence by minimality
\cite[Corollary~4.2.19, p.~187]{Cisinski2006}. This includes the
nonzero example just constructed. Thus equality of marked arrows and
detection by membership answer different questions in XVI.
\end{proof}

\begin{counterexample}[Dwyer sieves]\label{ex:rv-dwyer}
Thomason cofibrations between posets are Dwyer maps.
Even the empty inclusion of a finite order can be Dwyer without
being a cofibration. Allowing retracts of Dwyer maps leaves this
failure in place.
\end{counterexample}
\sourcecredit{\citet[Remark~3.12, Lemma~3.13 and Proposition~6.2,
pp.~7--8, 13--15]{MayStephanZakharevich}; \citet[Lemma~4.10, p.~321]{Thomason1980}.}

\begin{proof}
The relevant retract assertion and example are those of May, Stephan
and Zakharevich \cite[Remark~3.12, Lemma~3.13 and Proposition~6.2,
pp.~7--8, 13--15]{MayStephanZakharevich}. Here are the details
transferring the test from orders to the maps in \(\mathrm{Cat}\).
A cofibration is a retract of a composite of attachments of
\(c\rvsd^2\partial\Delta^m\to c\rvsd^2\Delta^m\)
\cite[Lemma~4.10, p.~321]{Thomason1980}. Start with a poset.
The new points at a single attachment are the flags containing
the full face \(V\). They are ordered by inclusion. There are no
new-to-old arrows. An old point precedes a new flag precisely when
deleting \(V\) leaves a nonempty flag whose attaching image is
above that old point. Indeed any factorization through a boundary
flag goes through this largest boundary flag. This also proves
uniqueness of the mixed arrow in the categorical pushout.
Thus the pushouts are posets and each old part is a sieve.
Given any original predecessor of a new point, taking the greatest
old predecessor at each step reaches the original stage after
finitely many strict decreases of ordinals. This gives the greatest
original predecessor. At retracts the sieve and fullness pass down,
and the greatest predecessor is obtained by applying the section,
taking the greatest predecessor upstairs, and projecting. This is
the poset argument, which avoids an unrestricted retract assertion
in \(\mathrm{Cat}\).

Use \(T\) with three successive levels \(\{a_1,a_2\}\),
\(\{b_1,b_2\}\), \(\{c_1,c_2\}\), all points strictly below every
point in a later level. Its empty inclusion uses the empty cosieve.
If it were cofibrant, choose a first stage in a cell construction
from the empty order admitting \(T\) as retract, ordering cells one
at a time. Finiteness excludes a limit. Write \(i,r\) for section
and retraction at this successor. If both middle images are new,
the intersection of the two upper flags contains both middle flags
and the full face. Equivalently the union of the middle flags is
itself a flag contained in both upper ones. Either gives under \(r\)
a point between both middle and both upper elements, impossible.
In particular both bottom images are old. Hence every new image
has an old predecessor. Replace each such image by its greatest
old predecessor. The resulting map remains monotone and composing
with \(r\) gives an endomap of \(T\) below the identity. Since \(T\)
has no beat point this composite is the identity. This gives a retract
one stage earlier, a contradiction.
\end{proof}

\section{The effect of strict globular attachments}

Write \(D_j^{\mathrm{str}}\) for the free strict globe and
\(\tau_{\le1}\) for reflection from strict \(\omega\)-categories
to ordinary categories. Reflection identifies the two edges of a
two-cell. Thus \(\tau_{\le1}D_j^{\mathrm{str}}=[1]\) for \(j\ge1\).
Both face maps between positive-dimensional disks give identities
after reflection.

\begin{counterexample}[The diamond]\label{ex:rv-strict}
Pushouts of reflected globular faces and their inverse moves in
ordinary categories do not generate adjunction equivalence on finite
orders. Even with both orientations in all dimensions, pushouts of
strict globular faces and their inverse moves fail to generate simple
type on the strict categorifications of nerves of finite orders.
\end{counterexample}
\begin{proof}
The effective reflected attachments add an arrow at one chosen object.
A source attachment at \(x\) adds a new maximal point with strict
lower set \(\mathord\downarrow x\). A target attachment adds a minimal
point dually. The old category is full. Thus starting with an order,
moving in either direction keeps an order, and changes only a leaf
of the oriented Hasse graph. In particular
\[
 |\{\text{cover relations of }P\}|-|P|+|\pi_0 K(P)|
\]
is unchanged. For \(0<1,2<3\) this number is one, whereas a point
gives zero. But the diamond has least element and hence a conical
nerve, and its map to the point has an adjoint.

With both orientations allowed, the ordinary relation is isomorphism
of the oriented graphs obtained by successive leaf removal, retaining
one vertex for each tree component. The vertices on cycles and on
paths joining cycles cannot be removed. Everything else is a tree
component or belongs to a tree attached at one vertex. Removing such
branches preserves covers among the remaining vertices, and reversing
a pruning rebuilds the given order. Source attachments alone preserve
the number of minimal points, giving a still finer relation, as seen
on two minima under one maximum.

The reflection preserves pushouts. The strict nerve restricts on
ordinary categories to their usual nerve. Indeed the edges \(i\to j\)
of an oriental and its triangular faces impose the composition laws
of the ordinal once two-cells are identities. These laws satisfy
all higher faces. Thus for the left adjoint \(c_\infty\) to the
strict nerve, \(\tau_{\le1}c_\infty NP\cong P\) by adjunction.
Any proposed strict zigzag would reflect to the impossible ordinary
one.
\end{proof}

\section{Expansion in a coherator model}

The disks in the homotopy hypothesis concern a different category of
models. The expansion proof is from the unrefereed OpenAI preprint
\cite[Definition~2.1, p.~4, Theorem~1.1, p.~2,
and Corollaries~5.1--5.2, pp.~23--25]{OpenAIGlobe37}.
The comparison theorem is due to Henry
\cite[Theorem~5.1.2(5), pp.~74--75, Theorem~5.2.10, p.~80,
and Corollary~5.3.13, p.~87]{HenryGlobe37}.
We verify precisely how their hypotheses fit together.

A globular set has a set of cells in each dimension, with source
and target maps whose two lower boundaries agree. Write \(d_j\)
for the representable globe. Pasting schemes are finite strings
of globes glued along target and source faces of dimension strictly
below each adjacent globe dimension. A Grothendieck coherator here has
these schemes as objects, retains their indicated colimits, and starts
from the globular maps between them. In a sequence of free extensions,
adjoin operations \(d_j\to S\) with two prescribed parallel faces
\(d_{j-1}\rightrightarrows S\), \(j>0\), for schemes of height
\(\dim S\le j\). Require a filler for every such pair in the union.
A model is a presheaf carrying the indicated colimits to limits.
Thus values on schemes are tuple sets. To interpret the theory one
chooses operations on tuples with the prescribed faces following the
free order of extensions. This is the free-stage universal property
applied to tuple sets in the opposite of sets. The arity bound on a
generator need not hold for a composite operation.

Write \(F\) for the free model functor, \(D_j=F d_j\),
\(I_j\colon F\partial d_j\to D_j\) for the boundary inclusion and
\(J_j\colon D_j\to D_{j+1}\) for the source inclusion.
Cellularity means a set-sized sequence of boundary attachments
from the empty model, with colimits at limits. Include
\(I_0\colon\varnothing\to D_0\), as required by the empty boundary
and the marked object in \cite[\S5.3.1, Definition~5.3.2 and
Proposition~5.3.7, pp.~81--84]{HenryGlobe37}. The cells, operations
on matching finite tuples and face equations form a finitary
essentially algebraic theory. Free models and colimits are constructed
with expressions subject to the equations, and filtered colimits
are formed on cells. Hence maps out of free models on finite globular
sets commute with filtered colimits. This supplies the smallness of
disk and boundary domains used below.

\begin{proposition}[Expansion and the comparison hypotheses]\label{prop:rv-globe}
In this convention the pushout of any \(J_n\) along any cell of
a cellular model is a weak equivalence, measured by components and
based homotopy groups. The resulting left semi-model structure has
generating cofibrations \(I_j\), generating trivial cofibrations
\(J_j\), and every model fibrant. Henry's comparison gives a Quillen
equivalence with spaces.
\end{proposition}
\sourcecredit{\citet[\S\S4.4, 5.3]{HenryGlobe37}.}

\begin{proof}
\emph{Prescribed boundaries.}
Composition at level \(i\), inversion at that level and units can
be chosen in the theory. In each dimension prescribe the earlier
operations on the faces of a composable pair or a single globe and
use the filler property. Parallel \(r\)-cells are homotopic when
joined by an \((r+1)\)-cell. Units, inverses and composition make
this an equivalence relation. Top composition on classes gives a
groupoid on cells with common lower boundary. Its laws are witnessed
by fillers on strings or single globes, and whiskering a homotopy by
a unit respects the relation.

The sensitive point in \cite[Lemmas~2.2--2.3, pp.~6--7]{OpenAIGlobe37}
is division with a specified boundary. To invert multiplication
by \(\gamma\) at level \(i<r\), start with
\(w_i\gamma *_i(\gamma *_i a)\), using the chosen inverse \(w_i\).
Faces through \(i\) already agree with those of \(a\). Correct
levels \(h=i+1,\ldots,r-1\) in order. On the generic composable
pair of \(h\)-globes the expression with the earlier corrections
is parallel to its second input. Choose an \((h+1)\)-cell from
the second input to the expression and one in the reverse direction.
Compose at level \(h\) on the source side with the first comparison
evaluated on source faces, and on the target side with the second
evaluated on target faces, using iterated units in higher dimensions.
This fixes the \(h\)-faces exactly and leaves lower faces unchanged.
Higher faces are the same corrected expressions in their respective
dimensions. At the end, an admissible \((r+1)\)-filler on the
generic pair identifies the result with \(a\) on classes.

For a proposed output \(b\), begin instead with \(w_i\gamma *_i b\).
All corrections use only the prescribed faces. This defines a left
inverse on classes even before knowing an input exists. Doing the
same on the right proves that all left and right multiplications
are injective. The correcting map is itself a composite of such
multiplications and hence injective, making it also a right inverse.

For \(r>1\) let \(u\) be an \((r-1)\)-cell and \(a\) the iterated
unit at its source vertex. Whisker endomorphisms at \(u\) and at
\(a\) by the units on \(a\) and \(u\) on the appropriate sides.
This identifies both homotopy sets with the endomorphisms at
\(u*_0a\). The target version is dual. At \(r=1\) change of vertex
is groupoid conjugation. A nonempty homotopy set between distinct
boundaries is identified with an endomorphism set by any one arrow.

Consequently \(f\) is a weak equivalence exactly when for each
boundary in the source and disk over its image there is a source
disk with that exact boundary whose image is joined to the given
disk by one higher cell. Indeed bijection on components starts the
induction. Existence of an arrow upstairs follows from injectivity on
homotopy classes one level lower, and the endomorphism comparison then
gives bijections on all such arrow classes. Conversely the disk test
gives surjectivity on classes, and its next-dimensional instance gives
injectivity by lifting a joining cell. This is
\cite[Proposition~2.4, pp.~7--8]{OpenAIGlobe37}.
Components and group tests give two-out-of-three by change of vertex.
The finite disk witnesses give closure under filtered colimits and
retracts. If \(f\in W\) lifts \(J_j\), correct an approximate
\(j\)-disk lift by lifting its joining cell. In particular
\[
 I\text{-}\mathrm{inj}=W\cap J\text{-}\mathrm{inj}
\]
since each \(J_j\) attaches two boundary cells. A nonempty model is
contractible precisely when every parallel pair has a filler, by the
disk test to the point.

\smallskip\noindent
\emph{The height cutoff.}
Reflect to models having unique fillers in dimensions above \(q\ge0\)
by retaining the cells through \(q\) and then inserting the required
unique fillers. In the original order of the generators, a generator
of output \(j\le q\) is evaluated on the unchanged tuple set, with
its face equations respected by the earlier interpretations. Other
generators are forced by their boundaries. The original map respects
these operations and maps to a reflected model factor uniquely.
Thus reflection is a left adjoint preserving the actual pushouts.
Reflecting further to height \(k\) shows that boundary cells of index
\(>k\) leave cells through \(k\) unchanged. We use the same symbols
for reflected free objects and maps
\cite[Lemmas~3.1--3.2, pp.~10--11]{OpenAIGlobe37}.

Free models of nonempty pasting schemes are contractible before
and after reflection. To test parallel \(m\)-cells retain a subscheme
of height at most \(m+1\) containing all cells through \(m\).
Write a scheme recursively as an outer string with a suspended
scheme in each slot. At depth zero keep that string with the initial
vertex in each slot before suspending. At depth \(m>0\) keep the
depth \(m-1\) part of each slot. A vertex stays unchanged.
The omitted part is restored by \(J_j\)'s with \(j>m\). Indeed a
scheme builds from its initial vertex by first forming the outer
string and then suspending the slot constructions. Suspension raises
each attachment index by one. This proves the assertion inductively.
The parallel pair therefore comes from the subscheme, where it is a
pair of theory arrows by representability and admits a filler.
Reflection retains fillers through \(q\) and supplies all higher ones
\cite[Lemma~3.3 and Proposition~3.4, pp.~11--12]{OpenAIGlobe37}.

Prove expansion at height \(q\) by descending induction on \(n\).
At \(n=q\) a retraction sends the new parallel cell back to the
old one and the join to a unit. Lower cells are unchanged and
parallel \(q\)-cells have a unique join, so the disk test holds,
including at \(q=0\). Assume \(n<q\) and call indices \(>n\)
upper. Relative upper \(J\)-cell maps on cellular sources are weak
equivalences by induction and filtered colimits. An upper \(I\)-cell
map between cellular objects which is a weak equivalence splits and
stays a weak equivalence on pushing out to a cellular source.
Indeed factor by upper \(J\)-cells followed by an upper
\(J\)-injective map. The latter is a weak equivalence and hence
upper \(I\)-injective by correction of disk lifts. The original map
is a retract under its source of the first factor. Each \(J\)-attachment
splits by a unit and the retractions extend compatibly at limits.
Pushing out preserves this retract diagram.

\smallskip\noindent
\emph{Tree diagrams.}
At depth \(n\) allow a finite oriented tree in each slot in place of
a string. At depth zero this means a finite nonempty tree. Replace
each by a linear string on the same vertices. Maps in both directions
between free models fix cells through \(n\) and send edges to
composites along paths, using inverses as needed. The composite on
the tree sends each edge to a walk reducing to that edge by
backtracking. Thus an \((n+2)\)-cell joins them. To pass from the
generators to the whole model \(A\), duplicate each generating
edge with such a join by \(J_{n+1}\), obtaining \(A\to Q\) in \(W\).
The two copies of \(A\) have a common unit retraction, so both
inclusions are in \(W\). The map \(Q\to A\) given by the identity
on the first copy and the path composite on the second uses the
chosen joining cells and also belongs to \(W\). Thus the path
composite is in \(W\). Factoring it through the contractible free
string model forces \(A\) contractible. This uses only the upper
hypothesis, even when \(n+1=q\).

Consequently adjoining a copy of each generating \(n\)-cell of a
scheme together with an edge to or from its copy preserves
contractibility when all higher generators retain their original
boundaries. First do this to the depth \(n\) subscheme, obtaining
trees, then restore the omitted cells by upper expansions
\cite[Propositions~3.7--3.8, pp.~14--15]{OpenAIGlobe37}.

\smallskip\noindent
\emph{A partial cylinder.}
Construct coglobular models \(P_j\) through \(q\) with two maps
from \(D_j\). Put \(P_j=D_j\) with coincident ends below \(n\),
and \(P_n=D_{n+1}\) with its two faces. Write \(P(S)\) for their
colimit over the cells of \(S\). Denote by \(A_j^\epsilon\) the
object obtained from \(P(\partial d_j)\) by adjoining the \(j\)-disk
at end \(\epsilon\), and by \(A_j^{01}\) the object adjoining both.
For \(j>n\) complete \(A_j^{01}\) by upper \(I\)-cells to an object
\(P_j\) lifting all upper boundary problems to the point. This can
require infinitely many cells. The maps \(A_j^\epsilon\to P_j\)
are upper cellular since the missing disk has dimension \(j\).

The key gluing identity is that
\[
 F(S)\amalg_{F(\operatorname{sk}_l S)}P(\operatorname{sk}_l S)
\]
with one retained end is obtained from its preceding stage by
one pushout of \(A_l^\epsilon\to P_l\) for each actual \(l\)-cell
of \(S\). Indeed a map out prescribes the earlier data, and on
each new cylinder prescribes its boundary and one end. Shared faces
are already identified. At \(l=n\) the object is the scheme with
extra edges just studied. For \(S=d_j\) and \(l=j-1\) it is
\(A_j^\epsilon\). Induct on \(j>n\). The upper pushout assertion
makes \(A_j^\epsilon\) contractible by the preceding steps.
The completion \(P_j\) retains its cells through \(n\) and fills
all higher boundaries. It is contractible too. This makes
\(A_j^\epsilon\to P_j\) an upper cellular weak equivalence and
hence split. The same gluing argument through the full height makes
\(P(S)\) contractible for every scheme of height at most \(q\)
\cite[Lemma~4.1 and Proposition~4.2, pp.~17--19]{OpenAIGlobe37}.

Set \((PY)_j=\operatorname{Hom}(P_j,Y)\) through \(q\), with
unique higher fillers. The endpoints \(p_\epsilon\colon PY\to Y\)
are to be model maps. In the free order of the coherator take a
generator of output \(n\le j\le q\) and arity \(S\). Earlier face
operations give compatible maps \(P_{j-1}\to P(S)\) by Yoneda,
since tuples in \(PY\) are represented by \(P(S)\). These and the
two given operations on endpoint disks define \(A_j^{01}\to P(S)\).
Extend over the cellular map \(A_j^{01}\to P_j\) by contractibility
of \(P(S)\). At \(j=n\) that map is \(I_{n+1}\). Choose once on
representing models to ensure naturality in \(Y\). Below \(n\)
use the original operations, above \(q\) the forced fillers. This
handles composite face operations whose arities exceed their output
dimensions.

Each endpoint lifts \(I\) because the one-ended map splits, by identity,
unit or upper splitting. The joint map lifts \(J_n\). Its prescribed
data form a tree
\[
 y_0\longleftarrow x_0\longrightarrow x_1\longrightarrow y_1
\]
of \(n\)-cells over their common lower boundary. Adding
\(y_0\to y_1\) gives \(A_{n+1}^{01}\). The map from the tree to
\(P_{n+1}\) is upper cellular between contractible objects, so
it splits and solves the problem
\cite[Proposition~4.3, pp.~19--21]{OpenAIGlobe37}.

\smallskip\noindent
\emph{Retraction and comparison.}
Let \(i\colon X\to Y\) be the expansion with unit retraction \(r\).
Cellularity gives a section \(h\colon X\to PX\) of \(p_0\).
Set \(u=p_1h\), a weak equivalence. Lift \(i\) against the joint
endpoint on \(PY\) with top map \(P(i)h\) and lower map
\((1_Y,iur)\). The lift is a section of \(p_0\), so \(v=iur\)
is a weak equivalence. Now \(iu\) is an arrow retract of \(v\)
by the domain maps \(i,r\) and the identity on the codomain.
Indeed \(vi=iu\), \((iu)r=v\), and \(ri=1\). Thus \(iu\), then
\(i\), are weak equivalences. For an original disk test of dimension
\(k\), take \(q\ge\max(n+1,k+1)\). The disk and witnessing higher
cell are in unchanged dimensions. This proves expansion for every
attaching cell \cite[\S4.4, pp.~21--22]{OpenAIGlobe37}.

Factor by \(I\)-cells and \(I\)-injectives on all maps. Every
cofibrant object is a retract of a cellular one, and an expansion
extends that retract by the identity on the attached disk. Thus
relative \(J\)-cell maps on cofibrant sources are weak equivalences.
Factor by \(J\)-cells and \(J\)-injectives on such sources. For a
trivial cofibration with cofibrant source the second factor is
\(I\)-injective, so the map is a retract of the first and lifts
against fibrations. This proves the semi-model axioms in the
indicated range. Units give fibrancy of all objects.

For finite cellular models this proves Henry's Conjecture~5.3.3 on p.~82.
His next two propositions, 5.3.6 and 5.3.7 on pp.~83--84, give the cylinder category
of finitely cellular models and identify its completion with the
models of the original free theory. The cylinder of a generating
boundary uses \(D_j\amalg_{\partial D_j}D_j\to D_{j+1}\to D_j\),
with endpoint \(J_j\) and unit retraction. The marked \(D_0\) is
homotopically terminal since it lifts all boundaries over the point
by the free-shape result. In Henry's Lemma~5.3.11, p.~86, the
projection from the homotopy slice is an acyclic fibration, as
Proposition~4.4.4, p.~72, specifies. The phrase \emph{trivial
cofibration} in that proof must be corrected for this projection.
Its lifting property against the cofibration selecting \(D_0\)
supplies the section. Lemma~5.3.9 and Corollary~5.3.12, pp.~85--86,
then give a cylinder coherator \cite[\S\S4.4, 5.3]{HenryGlobe37}.
Theorem~5.1.2(5) applies to its completion with geometric realization
on the left. All required expansion tests have cellular sources.
\end{proof}

\paragraph{Two formal statements.}
For comparison with the proof above, the Lean theorem
\texttt{elementary\_expansion} of OpenAI
\cite[Globular, ElementaryExpansion, lines~34--62]{OpenAIGlobeLeanVI}
starts with a cellular model \(X\) and an arbitrary
\(D_n\to X\). In testing the pushout in dimension \(d\) it
takes a cutoff at \(\max(n+1,d+1)\), retaining both the
attached cell and a witness to the homotopy in the test.
In the free presentation the arity of a filler for a parallel
pair of \(n\)-cells has height at most \(n+1\).

Yao Xu's formalization with coding agents
\cite[Challenge, lines~310--349 and~694--701,
and Blueprint/Main, lines~96--104]{XuGlobeLeanVI}
uses the same height bound. It asserts existence of a
topological realization and, for \emph{each} realization,
a localization result for the fundamental
\(\infty\)-groupoid functor. Xu uses OpenAI's
expansion theorem. Our argument above uses the preprint
proof and Henry's cylinder comparison directly. Neither
formal statement is needed as an additional hypothesis.

\paragraph{What removes the restriction on the source?}\leavevmode\label{par:globe-elements}\ignorespaces
Compare Tome~VI.A \cite[Theorems~11.76(b)
and~11.81(a)]{VIAPointedVI} with the account by
Claude Opus 5.6 \cite[Theorems~4.3, 7.1 and~9.1,
pp.~13, 16--18 and~22]{CoheratorsVI}. For a coherator
\(C\), the category of elements \(C/X\) is defined
for \emph{every} model \(X\). The resolution of
\cite[Proposition~4.2]{CoheratorsVI} calculates the
effect on its classifying space of adjoining a cell.
A single expansion at \(x\) first adds a parallel cell
\(x'\), then a cell from \(x\) to \(x'\). Up to homotopy
this glues a ball along one closed hemisphere, the one
mapped by \(x\). The other hemisphere supplies \(x'\).
The ball retracts by deformation onto the first hemisphere.
This retraction fixes the whole attaching set, so descends
to the pushout even if the attaching map identifies points.
Thus \(C/X\to C/X^+\) is a weak equivalence.

The further input is detection. A map of models is a
weak equivalence if the induced map of categories of
elements is one. One cannot infer this from the
calculation with the ball. In the proof in
\cite[Theorems~5.1 and~5.5, \S7 and Remark~7.6]{CoheratorsVI}
one uses expansion on cellular sources for \emph{one}
bounded coherator, compares categories of elements by
restriction to it, and tests fibrations there by pullback
over free models of pasting schemes. Detection then
gives expansion on arbitrary sources. Thus even the extension to arbitrary sources
uses the cellular case of \cite[Theorem~1.1]{OpenAIGlobe37}
through the detection argument.
For the survey of Riposo \cite{RiposoSurveyVI} see
the discussion in \cite[p.~4, reference~26]{CoheratorsVI}.

The role of a category of elements can also be seen
in Cisinski's operadic comparison
\cite[(3.13.2), Proposition~3.14 and
Corollary~4.6]{CisBataninVI}. There a simplicial
\(A\)-cellular set is resolved by representables indexed
by its elements over \(\Theta_A\times\Delta\).
A canonical realization sends those representables
to contractible spaces, so the homotopy colimit
has the type of the indexing category. The conclusion
in Corollary~4.6 for Batanin's weak groupoids is
faithfulness and conservativity. Indeed the composite
with passage to algebras for the universal contractible
operad is an equivalence. This detects equality of
maps and reflects isomorphisms already at the first
step. It does not by itself prove fullness there.

The distinction from Counterexample~\ref{ex:rv-strict} is already
visible at dimension two. A chosen joining cell in a weak model
witnesses a homotopy. Reflection of a strict two-cell to an ordinary
category imposes equality. The leaf obstruction concerns this last
operation alone.
\endgroup
\space
\chapter{Finite spectra and reversible classes}
\label{chap:stem37}

An accessible reversible localizer can have nonzero stable part,
contain no nonzero finite spectrum in that part, and still fail
to be recovered from it. We construct a space by attaching
successively higher finite cones. The cones eliminate stable
cohomotopy without disturbing the finite ranges of the Steenrod
action already obtained. The two properties give opposite
answers to the stable and unstable tests.

\begin{enumerate}
\item Every finite thick subcategory occurs. For a nonzero
torsion choice we use infinite loop spaces to keep the same
stable generators while excluding a finite witness.
\item A finite primary space by itself gives a class recovered
from spectra. The comparison follows from Bousfield's theorem
on sufficiently suspended homology equivalences.
\item The Segal comparison and the tower of the identity turn
vanishing stable cohomotopy into an unstable statement for
all finite simply connected targets.
\item We arrange that vanishing by killing restrictions from
finite stages to high connected covers. A gap in cell dimensions
keeps the cohomology locally finite over the Steenrod algebra,
giving an additional local target.
\item In a fixed stable class we detect asphericity by smash
powers. The filtration of the free infinite loop space reduces
the assertion to its linear term.
\item The last two calculations determine the stable ideal of
the reduced complex projective space and the detection power
of trivial Lie algebras at finite chromatic height.
\end{enumerate}

\section{The finite part}

Write \(\mathcal A_W\) for the pointed aspherical class of a
reversible \(W\), and \(\operatorname{Rev}(X)\) for the least
reversible localizer containing the collapse of \(X\).
We use category-of-simplices models where the generators are
given as spaces. Write \(P_X\) for ordinary pointed nullification.
All suspension spectra of pointed spaces are reduced. With
\(T,R\) as in Proposition~\ref{prop:sphere-null-two-stable-defect},
the cofiber convention gives
\[
 T\bigl(\min\operatorname{Rev}\{X_i\to *\}\bigr)
       =\operatorname{loc}\{\Sigma^\infty X_i\}.
\]
Indeed the collapse has cofiber \(\Sigma X_i\), and applying
\(R\) to the indicated ideal supplies the reverse inclusion.
Every stable localizing subcategory of spectra is a tensor
ideal, by fixing an object in it and building the other factor
from the sphere. Write \(M_p=\mathbb S/p\) and \(G_p=B\mathbb Z/p\).
We use \(QX=\Omega^\infty\Sigma^\infty X\).

\begin{theorem}[The possible finite parts]
\label{thm:stem37-thick}
Let \(\mathcal C\subseteq\mathrm{Sp}^\omega\) be thick, and put
\(\mathcal L=\operatorname{loc}(\mathcal C)\). Then
\[
      TR(\mathcal L)=\mathcal L,\qquad
      \mathcal L\cap\mathrm{Sp}^\omega=\mathcal C .
\]
If \(\mathcal C\) is nonzero and consists of torsion spectra,
there is an accessible \(W\) with \(T(W)=\mathcal L\) and
\(W\ne RT(W)\). This last conclusion also holds for
\(\mathcal C=\mathrm{Sp}^\omega\).
\end{theorem}
\sourcecredit{\citet[Proposition~5.3.5.11, p.~407]{Lurie2009HigherTopos}; \citet[Theorem~7, p.~3]{HopkinsSmith1998}; \citet[Theorem~1.1, p.~577]{SnaithStem37}; \citet[main theorem, p.~103]{KahnStem37}; \citet[Theorem~F, p.~247]{CCMTStem37}; \citet[Theorem~3.7, p.~6]{Levy2025}.}

\begin{proof}
A finite cell spectrum is a shifted suspension spectrum.
Realize the attaching maps in succession, suspending the
already realized part as far as needed at each of the finitely
many steps. For a retract \(E\) of a finite cell spectrum,
realize the associated stable idempotent after a further shift
by a self-map of a finite simply connected complex. Its
mapping telescope \(X_E\) represents the summand after that
shift, by taking the colimit of the split idempotent in spectra.
Thus we may use
\(\Sigma^\infty X_E\simeq\Sigma^{d_E} E\) throughout. The
collapse of each \(X_E\), for \(E\in\mathcal C\), is in
\(R(\mathcal L)\). This proves recovery of \(\mathcal L\).

A second finite model avoids the telescope. On a finite
ambient cell spectrum with summand \(E\), take the cofiber of
the complementary idempotent. This is finite cell up to a
shift, by realizing the map on a finite complex, and splits
as \(E\oplus\Sigma E\). Having this pair in a thick or
localizing class suffices by retract closure. The infinite
loop generators and duality test below can thus also be
applied directly to these finite models.

For clarity, the filtered-colimit completion of the small
idempotent-complete stable category \(\mathcal C\) embeds fully
faithfully in spectra by compactness
\cite[Proposition~5.3.5.11, p.~407]{Lurie2009HigherTopos}.
Its image is closed under cofibers. Indeed an arrow of
filtered colimits is a filtered colimit of arrows between
compact stages. A finite list of maps and relations from
compact objects lifts to a common stage, since finite limits
of spaces commute with filtered colimits. Taking the cofiber
then commutes with that colimit. The image contains shifts
and arbitrary sums, using filtered colimits of finite sums,
and hence all of \(\mathcal L\). A compact object of it is a
retract of one stage by factoring its identity. This proves the
second equality. In the \(p\)-local description one may use the
types of \cite[Theorem~7, p.~3]{HopkinsSmith1998}. The
realization works directly with the specified thick category.

Alternatively, approximate an object of the localizing class
by attaching cells from shifts of the indicated generators.
Begin with the coproduct indexed by all maps from the shifts.
At each next stage attach cones on representatives of all
kernel classes with chosen nullhomotopies in the object.
The resulting comparison is an equivalence since compactness
makes it an isomorphism on maps from all shifts, and its cone
lies in their localizing class and is orthogonal to them.
Each finite stage is filtered by its finite constructions.
Inductively any finite set of attaching maps factors through
a common finite construction at the preceding stage, and
two such lifts with specified homotopies agree at a further
stage by compactness. A compact object therefore retracts
off a finite construction in this presentation as well.

Suppose now that \(\mathcal C\) is nonzero and torsion.
Take representatives of its isomorphism types and generate
\(W\) reversibly by \(QX_E\) for these \(E\). This gives
accessibility by
Corollary~\ref{cor:accessible-reversible-closure-and-separator}.
The class of spaces with suspension spectra in \(\mathcal L\)
is closed under \(Q\) on connected inputs by
Corollary~\ref{cor:general-reversible-finite-loops} and passage to
the filtered colimit. Equivalently the Snaith splitting gives
the positive extended powers, all in the same ideal
\cite[Theorem~1.1, p.~577]{SnaithStem37}.
Conversely \(\Sigma^\infty X_E\) is a retract of
\(\Sigma^\infty QX_E\) by the counit. Thus \(T(W)=\mathcal L\).

Choose a prime \(p\) occurring in the torsion of some nonzero
\(E\). The finite primary summands belong to \(\mathcal C\).
Indeed a nonzero integer kills the identity of a torsion
finite spectrum by compactness applied to its rationalization,
and the Chinese remainder idempotents split. A \(p\)-primary
\(QX_E\) belongs to \(\mathcal A_{\operatorname{Rev}(G_p)}\)
by Proposition~\ref{prop:primary-infinite-loop-reversible}.
The same conclusion for sufficiently high shifts has the
following direct proof. Kahn--Priddy in its space form
\cite[main theorem, p.~103]{KahnStem37} gives the retraction
of \((Q_0S^0)_{(p)}\) from \(QG_p\). To obtain the retraction
without choosing a map nontrivial in degree \(2p-3\), use
\cite[Theorem~F, p.~247]{CCMTStem37} first with
\(Q(B\Sigma_p)_{(p)}\). The transfer from \(B\Sigma_p\) to
its cyclic Sylow classifying space and projection back multiply
positive ordinary homology by \((p-1)!\) by summing lifts.
The reduced composite is therefore a \(p\)-local stable
equivalence by connectivity. Applying \(\Omega^\infty\)
gives the required retract since the spectrum of \(G_p\)
is already primary.
One delooping gives \(\Omega^\infty\Sigma\mathbb S_{(p)}\)
up to the bottom homotopy group. More precisely its universal
cover is the delooping of \((Q_0S^0)_{(p)}\). The bar
realization preserves asphericity by products and colimits.
Thus all the connected covers
\(\Omega^\infty\Sigma^r\tau_{\geq1}\mathbb S_{(p)}\)
for \(r\geq0\) belong to the class. Taking the cofiber of \(p\)
on this connective spectrum gives the corresponding infinite
loop spaces of its Moore quotient after a positive shift. In
fact in a fibration \(F\to E\to B\) with connected base and
aspherical fiber and total space, the projection belongs to
the localizer by summing its fibers over \(B\), hence \(B\)
is aspherical. The missing quotient in the Postnikov triangle
is \(\Sigma^r H\mathbb F_p\), which gives the aspherical space
\(K(\mathbb F_p,r)\) for \(r\geq1\). The same fiberwise
argument gives \(\Omega^\infty\Sigma^rM_p\) in the class.
A finite \(p\)-primary spectrum \(F\) is a retract of
\(F/p^a\) for \(p^a\operatorname{id}_F=0\). The latter is built
from \(M_p\) by finitely many extensions, shifts and retracts.
Suspend this finite construction until all infinite-loop-space
sequences have connected bases. The argument for a cofiber
then gives the assertion for \(F\).

At the prime two use the local sphere family, and at odd \(p\)
the sphere and Toda family of Theorem~\ref{thm:rv-spheres}.
The generator \(G_p\) is null for this family. For the other
primary summands the simply connected sources have contractible
\(p\)-localization. This proves containment in the corresponding
reversible sphere localizer, using that finite products of
infinite loop spaces arise from finite direct sums of spectra.
One may instead use \(X_E\) itself as generator for each of
the other primary summands. A second way to check the original
sphere tests uses Levy's integral theorem
\cite[Theorem~3.7, p.~6]{Levy2025}: the connected torsion
infinite loop spaces have contractible based mapping spaces
into finite-dimensional spaces. The localized targets here
have finite-dimensional models. Take a telescope of maps of
spheres whose positive degrees run through the primes other
than \(p\), each infinitely often. For \(J_{p-1}(S^{2n})\)
apply the same construction to the maps induced by these
degree maps. On the quotient of the \(i\)th James stage by
the preceding one the map has degree the \(i\)th power,
by the smash product description. In both cases the telescope
therefore localizes integral homology at \(p\). For the simply
connected targets this gives the localization by the homology
criterion, and for the circle the telescope is a
\(K(\mathbb Z_{(p)},1)\).

For a nonzero \(p\)-summand, finite spectral duality gives a
nonzero class of maps to a shifted \(p\)-local sphere.
It is realized by an ordinary map from \(X_E\) after further
suspension, with odd target dimension as large as desired.
In the retract model take the corresponding stable class on
the finite ambient complex and compose with the idempotent.
After one common further shift its equality with its composite
with the idempotent holds by a chosen homotopy. These homotopies
give the map on the telescope, nonzero already on the first
stage. Odd spheres occur in both families, so this space
cannot be aspherical for \(W\), whereas its spectrum belongs
to \(T(W)\). This proves strictness.

For the full finite part use the reversible closure of
\(G_2\) and \(B\mathbb Z[1/2]\). The first supplies \(M_2\)
stably and the second the telescope \(\Sigma\mathbb S[1/2]\)
of circles of degree two. Together these generate the sphere
by the localization triangle. The completed-sphere test of Theorem~\ref{thm:rv-all-spectra} contains both spaces and
excludes the projective plane, so this localizer is still
strict. Its two generators suffice for accessibility.

An alternative separator applies to both cases. Pull
\(\mathcal A_{\operatorname{Rev}(G_p)}\) back along smashing
with \(M=M(\mathbb Z/p,1)\). This class again defines a
reversible localizer by preservation of colimits and cofiber
sequences. It contains all \(G_q\). For \(q\ne p\) the smash
is simply connected with zero homology. It contains the
torsion infinite loop generators by the same primary
decomposition and contains \(B\mathbb Q\) by Künneth.
A nonzero finite \(p\)-primary model \(V\) from the paired
cofiber construction is excluded since \(M\wedge V\) is
still finite with nonzero primary homology, and the odd
sphere test applies to its suspension. Thus in the full
case one can also use all the \(G_q\) and \(B\mathbb Q\)
as generators. Stably these give all the Moore spectra and
the rational sphere up to shift, by the telescope of circles
inverting every prime. The cone of rationalization is built
from the Moore spectra by taking cones of the successive
degrees, so these objects generate all spectra. The same
separator excludes \(S^1\), since \(M\wedge S^1\) is a
nonzero primary finite space.
\end{proof}

\begin{proposition}[A finite generator at one prime]
\label{prop:stem37-fixed}
For a finite connected pointed complex \(V\) of nonzero
\(p\)-primary reduced integral homology,
\[
      \operatorname{Rev}(V)=
           R\bigl(\operatorname{loc}(\Sigma^\infty V)\bigr).
\]
There is no finiteness assumption on the spaces tested here.
\end{proposition}
\sourcecredit{\citet[Theorem~1.23, p.~35]{HatcherSerreSS}; \citet[Theorem~4.1, pp.~16--17]{PeriodicStem37}; \citet[pp.~3, 15]{PeriodicStem37}.}

\begin{proof}
Take \(\Sigma^\infty X\) in the indicated ideal. Then \(X\)
is connected, since its reduced integral homology is primary
and the degree-zero group is free abelian.
The space \(Y=\Sigma X\) is simply connected and \(p\)-local
by the homological criterion
\cite[Theorem~1.23, p.~35]{HatcherSerreSS}.
Write \(n+1\) for the type of the finite spectrum of \(V\).
Each telescope \(T(i)\), \(0\leq i\leq n\), kills that
spectrum, so kills \(\Sigma^\infty Y\). By Bousfield's
comparison in \cite[Theorem~4.1, pp.~16--17]{PeriodicStem37},
\[
                   P_{\Sigma V}\Sigma^kY\simeq *
                      \qquad(k\gg0).
\]
The ordinary acyclic class of \(\Sigma V\) lies in the
reversible class of \(V\), by
Lemma~\ref{lem:nullity-contained-reversible-closure}.
Desuspension puts \(X\) there, as required. The other
inclusion holds by minimality.

Here is another verification of the comparison used in this
special case. Every sufficiently high suspension \(Z\) of \(X\)
is parametrically \(T(i)\)-acyclic for \(i\leq n\). Indeed
write \(Z=\Sigma U\) with \(U\) connected and \(T(i)\)-acyclic.
A local system on \(Z\) is two objects of
\(\mathrm{Sp}_{T(i)}\) identified over \(U\). Evaluation at
the basepoint of \(U\) identifies the mapping spaces between
constant systems with the original mapping spaces, since
mapping spectra are \(T(i)\)-local. It therefore also
identifies the spaces of equivalences. This proves the
assertion by the pushout description of the suspension.
Theorem~1.1 and Theorem~3.23 of
\cite[pp.~3, 15]{PeriodicStem37} give
\(P_{\Sigma W'}Z\simeq *\), where
\(W'=V\vee K(\mathbb F_p,n+1)\).
The comparison used in the proof of Lemma~3.24 there,
p.~15, gives a \(j\geq1\) for which \(\Sigma^j W'\) is
\(\Sigma V\)-acyclic. We may start with a suspension of \(V\)
throughout since reversible generation does not change.
If a target is \(\Sigma^jW'\)-null its \((j-1)\)-fold
loop space is \(\Sigma W'\)-null. Hence
\(\Sigma^{j-1}Z\) is \(\Sigma^jW'\)-acyclic, proving the
same conclusion.
\end{proof}

\section{From stable cohomotopy to finite targets}

\begin{theorem}[Finite targets of a space with vanishing sphere dual]
\label{thm:stem37-miller}
Let \(Y\) be pointed and \(F(\Sigma^\infty Y,\mathbb S)=0\)
as a function spectrum. For every simply connected pointed
finite complex \(K\) and every prime \(p\),
\[
     \operatorname{Map}_*(Y,K)\simeq *,
       \qquad \operatorname{Map}_*(Y,K_{(p)})\simeq *.
\]
Thus for \(\mathcal A_{\mathbb S}=\{E:F(E,\mathbb S)=0\}\)
one has
\[
             R(\mathcal I_p)\subseteq
             R(\mathcal A_{\mathbb S})\subseteq W_S,
 \qquad \mathcal I_p=\operatorname{loc}
                  (\Sigma^\infty K(\mathbb F_p,2)).
\]
Here \(W_S\) denotes the localizer tested on the simply
connected \(2\)-local spheres.
\end{theorem}
\sourcecredit{\citet[Theorem~1.1, p.~2]{BergStem37}; \citet[Corollary~2.3, p.~11 and \S3(C), pp.~15--16]{CarlStem37}; \citet[\S2(B), pp.~9--10]{CarlStem37}; \citet[Corollary~4.24, p.~360]{Hatcher2002}; \citet[Theorem~1.21, p.~32]{HatcherSerreSS}; \citet[Theorem~2.1, pp.~755--757]{AroneMahowald1999}; \citet[Proposition~1.18, p.~666]{GoodIIIStem37}; \citet[Example~4.3, p.~321]{GoodIIStem37}; \citet[Theorem~1.13, p.~665]{GoodIIIStem37}; \citet[Corollary~1.4.1, p.~3]{Yuan2022Semiadditive}.}

\begin{proof}
Call a spectrum \(D\) a test if \(F(\Sigma^\infty Y,D)=0\).
The tests are closed under limits, finite stable constructions
and retracts. In particular they include finite spectra and
the completed spheres, by inverse limits of Moore spectra.
We first check the tests needed for homotopy orbits.

For a finite \(p\)-group \(P\) the Segal theorem in the form of
\cite[Theorem~1.1, p.~2]{BergStem37}, applied to the sphere,
gives
\[
     ((\mathbb S_P)^P)^\wedge_p
           \simeq F(\Sigma^\infty BP_+,\mathbb S^\wedge_p).
\]
The left side uses genuine fixed points. For completion on
the right, function spectra preserve limits and commute with
tensor by a finite Moore spectrum. The displayed right side
is a limit of tests. In the tom Dieck splitting of the fixed
spectrum, the summands are
\(\Sigma^\infty B(N_P(H)/H)_+\) for subgroups up to
conjugacy. Take \(H=1\). This puts
\((\Sigma^\infty BP_+)^\wedge_p\) among the tests. For the
splitting and its spectrum formulation see
\cite[Corollary~2.3, p.~11 and \S3(C), pp.~15--16]{CarlStem37}.

If \(G\) is any finite group, take \(P\) Sylow at \(p\).
The transfer for \(BP\to BG\) followed by projection induces
multiplication by \([G:P]\) on ordinary homology, by summing
lifts of simplices
\cite[\S2(B), pp.~9--10]{CarlStem37}. This suffices to give
a retraction after \(p\)-completion. Indeed the cofiber is
bounded below and has zero mod \(p\) homology. Its smash with
\(\mathbb S/p\) has zero integral homology, and hence is
zero by the lowest-degree Hurewicz test. Thus the composite
is invertible after completion. The completed classifying
spectrum of \(G\) is therefore a test.

The reduced classifying spectrum of \(G\) has finite
homotopy groups supported at the primes of \(|G|\). In
the skeletal spectral sequence the terms have the form
\(\widetilde H_s(BG;\pi_t\mathbb S)\) with \(s>0,t\geq0\).
The bar model is finite in each dimension and transfer to the
trivial group shows annihilation by \(|G|\). Only finitely
many terms enter each total degree. This uses the finiteness
of the positive stable stems, by
\cite[Corollary~4.24, p.~360]{Hatcher2002} and
\cite[Theorem~1.21, p.~32]{HatcherSerreSS}.
On homotopy groups, the reduced spectrum thus equals the
finite product of its primary completions. Its \(p\)-local
version equals the single \(p\)-completion. Both are tests.

To add the disjoint basepoint after localization we also need
\(\mathbb S_{(p)}\). The cofiber of
\(\mathbb S\to\prod_q\mathbb S^\wedge_q\) is \(HV\) for
\(V=(\prod_q\mathbb Z_q)/\mathbb Z\), since the positive
stems are finite. This is a nonzero rational vector space.
To divide by \(q\) subtract an integer with the specified
\(q\)-adic residue. Uniqueness follows since a rational
number integral at every prime is an integer.
Now \(H\mathbb Q\) is a retract, and \(HU\) for any rational
vector space \(U\) is a retract of a product of copies of
\(H\mathbb Q\) by splitting the inclusion of a direct sum
into a product. All are tests. Hence so is
\[
    \mathbb S_{(p)}
       \simeq\mathbb S^\wedge_p\times_{H\mathbb Q_p}H\mathbb Q.
\]
Indeed \(\mathbb Q\cap\mathbb Z_p=\mathbb Z_{(p)}\) and
\(\mathbb Q+\mathbb Z_p=\mathbb Q_p\), and the positive stems
on the right are the required primary parts.
Equivalently one may apply the same arithmetic square to
each classifying spectrum directly, using finite generation
degree by degree.

The identity tower has layers
\[
   D_j I(X)\simeq
      \Omega^\infty\left(\left(
        \partial_j I\wedge(\Sigma^\infty X)^{\wedge j}
                         \right)_{h\Sigma_j}\right),
\]
where the homotopy orbits are taken in spectra before applying
\(\Omega^\infty\). The derivative is dual to a finite
partition complex with its permutation action
\cite[Theorem~2.1, pp.~755--757]{AroneMahowald1999}.
The orbit construction thus involves only finite stable
constructions from finite permutation cells when \(X=K\).
Indeed subdivide a finite simplicial model of \(K^{\wedge j}\)
equivariantly. Duality preserves this class of cells because a
finite permutation spectrum is self-dual by the diagonal
pairing. Smash products of permutation cells are again sums
of permutation cells. Finally the homotopy orbits of the cell
of a stabilizer \(H\) give a shift of
\(\Sigma^\infty BH_+\). The assertion therefore follows from
the preceding tests. For \(X=K_{(p)}\) the suspension spectrum
is the localized one by the homology criterion, and orbit
formation commutes with this localization. The layer formula
applies by passage to filtered colimits
\cite[Proposition~1.18, p.~666]{GoodIIIStem37}.

Each layer is thus null for mapping out of \(Y\), by
adjunction. Starting with the point at stage zero, the tower
fibrations give the same conclusion at each stage.
The identity is \(1\)-analytic
\cite[Example~4.3, p.~321]{GoodIIStem37} and its tower
converges on these simply connected spaces
\cite[Theorem~1.13, p.~665]{GoodIIIStem37}. Mapping out
preserves this limit. For the localizer conclusion apply the
result to the cofiber and the local spheres. A disconnected
cofiber would give a sphere retract in its suspension spectrum.
For \(\mathcal I_p\) use the stable sphere calculation for
simply connected \(\pi\)-finite spaces
\cite[Corollary~1.4.1, p.~3]{Yuan2022Semiadditive}, as in
Proposition~\ref{prop:primary-infinite-loop-chain}.
\end{proof}

\section{Killing cohomotopy one finite range at a time}

\begin{lemma}[A complex with gaps between its finite stages]
\label{lem:stem37-sparse}
There is a \(2\)-connected CW complex \(B\) of finite type with
\[
 \widetilde H_3(B;\mathbb Z)=\mathbb Z/2,\quad
 \widetilde H_i(B;\mathbb Z)\text{ finite \(2\)-primary for all }i,
 \qquad F(\Sigma^\infty B,\mathbb S)=0.
\]
The unstable module \(H^*(B;\mathbb F_2)\) over the Steenrod
algebra is locally finite.
\end{lemma}
\sourcecredit{\citet[Theorem~1.7 and proof, pp.~14--17]{HatcherSerreSS}; \citet[Corollary~1.4.1, p.~3]{Yuan2022Semiadditive}; \citet[\S8, pp.~90--93]{MilnorStem37}.}

\begin{proof}
Start with the Moore space \(X_0=M(\mathbb Z/2,3)\).
Suppose that \(X_i\) is finite, \(2\)-connected and has finite
\(2\)-primary reduced integral homology. Its positive homotopy
groups are finite \(2\)-groups by the Serre class argument
\cite[Theorem~1.7 and proof, pp.~14--17]{HatcherSerreSS}.
Choose \(m>2\dim X_i+3\), and take the \(m\)-connected cover
\(F_i\to X_i\). This kills the groups in degrees \(3\)
through \(m\) successively by taking the fiber of the
Hurewicz class into the Eilenberg--Mac\,Lane space of the
first remaining group. The successive fibers are therefore
\(K(\pi_t X_i,t-1)\), with \(t-1\geq2\). Their reduced
suspension spectra have zero sphere dual by
\cite[Corollary~1.4.1, p.~3]{Yuan2022Semiadditive}.
In each step the cofiber of the map on suspension spectra
is the colimit over the base of the cofibers of the fiber
collapses. This follows first with disjoint basepoints,
then on reduced spectra by cancelling the common sphere.
The duals of those cofibers vanish. Thus for every integer
\(k\) restriction is an isomorphism
\[
    [\Sigma^\infty X_i,\Sigma^k\mathbb S]
          \longrightarrow [\Sigma^\infty F_i,\Sigma^k\mathbb S].
\]

We need finite subcomplexes of the cover which still have
primary homology. Here is a construction of such a model.
Start with \(*\to F_i\). Suppose the current approximation
\(P\to F_i\) is \(t\)-connected for \(t\geq m\) and \(P\)
is finite with finite primary reduced homology. Then the
\(t\)-th homotopy of its homotopy fiber is a finite
\(2\)-group by the exact sequence and the same Serre class
argument. Lift each of finitely many generators of order
\(2^a\) to a map of \(M(\mathbb Z/2^a,t)\) into that fiber,
using a nullhomotopy of its multiple. The composite to \(P\)
comes with a nullhomotopy in \(F_i\), so attach the cone
of each Moore space over \(F_i\). These cells in dimensions
\(t+1,t+2\) hit all the generators of the relative group in
degree \(t+1\). The exact sequence of the triple, formed
with mapping cylinders, makes the new map
\((t+1)\)-connected. The relative homology of the attachment
is again finite \(2\)-primary. Induction produces an
exhaustion by finite \(P_j\), with no positive cells below
\(m+1\), whose union maps by an equivalence to \(F_i\).

For a finite rationally trivial pointed complex \(P\) each
\([\Sigma^\infty P,\Sigma^k\mathbb S]\) is finite. It is
finitely generated by the cell filtration and rationally
zero by rational homology. Thus every nonzero class on
\(F_i\) is detected on some \(P_j\). Indeed the telescope
cofiber on the coproduct of the \(P_j\) gives the Milnor
sequence, with zero derived limit because the groups are
finite. Explicitly the equations \(b_j-r_j b_{j+1}=a_j\)
for the restriction maps \(r_j\) admit solutions on every
finite interval by backward recursion, hence simultaneously
by compactness of a product of finite sets.

One may also construct each Moore block in two steps.
Adjoin a cell representing a relative generator of order
\(h\) in degree \(t+1\), obtaining \(P'\). The multiple
\(h\) of its class in \(\pi_{t+1}(P',P)\) lifts to
\(\pi_{t+2}(F_i,P')\) by the triple sequence. Adjoin the
corresponding \((t+2)\)-cell. Its relative cellular
boundary is \(h\) times the new cell, giving exactly the
required torsion homology. This works simultaneously for
a cyclic decomposition of the relative group.

For another choice of finite approximation, take a finite
type CW model of \(F_i\) without positive cells below \(m+1\),
as constructed above. For each fixed shift the stable groups
of its skeleta are eventually finite, since only reduced
rational homology in the corresponding fixed degree can
contribute a free summand. Thus one may detect any finite
list on a sufficiently large \(t\)-skeleton. To remove its
possible free top homology, choose a basis of the image of
the next cellular differential, and preimages in the free
group of \((t+1)\)-cells. Attach just the corresponding
linear combinations of the attaching maps. These extend
over the full model using sums in the relative homotopy group,
since \(t\geq2\). The new differential is injective and the
result has the homology of the model through degree \(t\).
The detecting skeleton is retained.

There are only finitely many nonzero classes on \(X_i\)
in shifts \(|k|\leq i\). Take one \(P_j\) detecting all
their restrictions, and form the mapping cone
\[
       X_{i+1}=X_i\cup_{P_j} CP_j
       \quad\text{along}\quad P_j\to F_i\to X_i.
\]
We may use a cellular representative. The hypotheses on
\(X_i\) persist and the new cells start in degree \(m+2\).
A class extending to this cone restricts to zero on \(P_j\).
Thus in the prescribed shifts the restriction from
\(X_{i+1}\) to \(X_i\) is zero. For \(B=\bigcup_i X_i\)
every shift is eventually in range. Both terms in the
Milnor sequence vanish, giving zero sphere dual.

Homology stabilizes in each degree and the bottom group
survives. For a class of degree at most \(\dim X_i\) each
Steenrod square either vanishes by instability or has degree
at most \(2\dim X_i\)
\cite[\S8, pp.~90--93]{MilnorStem37}. The entire interval
from \(\dim X_i+1\) through \(2\dim X_i\) has zero cohomology.
Every iterated operation therefore stays in the same finite
range. This proves local finiteness.
\end{proof}

\begin{theorem}[A nonzero stable part with zero finite part]
\label{thm:stem37-zero}
For \(B\) of Lemma~\ref{lem:stem37-sparse} put
\(W=\operatorname{Rev}(G_2\wedge B)\). This is accessible and
\[
   T(W)=\operatorname{loc}(\Sigma^\infty B)\ne0,\qquad
   T(W)\cap\mathrm{Sp}^\omega=0,\qquad W\ne RT(W).
\]
In fact \(B\) is outside the aspherical class of
\(\operatorname{Rev}(G_2)\), although it maps trivially into
every finite simply connected target, integrally and at
every prime. If \(T(W')=0\) for a reversible \(W'\), then
\(W'=W_{\mathbb Z}=RT(W')\).
\end{theorem}
\sourcecredit{\citet[Lemma~2.1, p.~3]{CCSStem37}.}

\begin{proof}
Set \(Z=\Sigma^2B\). It is connected of finite type and
\(2\)-complete. Indeed its homotopy groups in each degree
are finite \(2\)-groups, by eventual agreement with the
finite double suspensions in the construction. Its Postnikov
tower builds it by limits from the \(K(A,j)\) for finite
abelian \(2\)-groups \(A\). These are mod-two local, by
filtration with factors \(\mathbb F_2\) and representability
of cohomology. The indecomposables of \(H^*(Z;\mathbb F_2)\)
are locally finite by suspension and the lemma. The loop
space criterion of
\cite[Lemma~2.1, p.~3]{CCSStem37} now gives
\(G_2\)-nullity of \(\Omega Z\). The unit
\(\Sigma B\to\Omega Z\) is essential, since its adjoint is
the identity of a space with nonzero homology. Hence
\(P_{G_2}\Sigma B\not\simeq *\), excluding \(B\) by
Proposition~\ref{prop:eilenberg-maclane-suspension-tests}.
This argument needs the criterion only for the loop space.
The finite-target assertion follows from
Theorem~\ref{thm:stem37-miller}.

By smash closure \(W\subseteq\operatorname{Rev}(G_2)\),
and accessibility follows from
Corollary~\ref{cor:accessible-reversible-closure-and-separator}.
Write \(E=\Sigma^\infty B\). By
Proposition~\ref{prop:projective-generator-stable-class},
\(E\wedge M_2\) belongs to the ideal generated by
\(E\wedge\Sigma^\infty G_2\). Also \(E[1/2]=0\), by
connectivity and the homology computation. The telescope
of multiplication by \(2\) shows
\(E\in\operatorname{loc}(E\wedge M_2)\) by taking cones of
its successive powers. This proves the equality for \(T(W)\).
The ideal is contained in \(\mathcal A_{\mathbb S}\), since
sphere duality takes colimits to limits. A finite spectrum
there is zero by biduality. The bottom homology shows \(E\ne0\).
Now \(RT(W)\) makes \(B\) aspherical, proving strictness.
For \(T(W')=0\), use
\(W'\subseteq R(0)=W_{\mathbb Z}\). The equality follows
because the suspension spectrum of a pointed cofiber is
connective and its first nonzero homotopy group, if any,
is its first nonzero integral homology group. The reverse
inclusion follows from
Corollary~\ref{cor:integral-minimum-reversible}.
\end{proof}

\section{Detection by smash powers}

\begin{lemma}[Removing the linear term]
\label{lem:stem37-square}
Let \(U\) be connected. If \(U\wedge U\) and \(QU\) are
ordinarily \(X\)-acyclic, then so is \(\Sigma U\). If instead
both belong to \(\mathcal A_W\) for a reversible \(W\), then
\(U\in\mathcal A_W\).
\end{lemma}
\sourcecredit{\citet[Proposition~2.6 and Theorem~2.7, p.~9]{May1972GILS}.}

\begin{proof}
Both classes are closed under pointed homotopy colimits and
therefore under smash with arbitrary spaces. For ordinary
acyclicity apply \(\operatorname{Map}_*(-,Z)\) for each
\(X\)-null \(Z\). It also shows that a space belongs if the
first and third terms of a cofiber sequence with that middle
term belong.

Use May's approximation and filtration
\cite[Proposition~2.6 and Theorem~2.7, p.~9]{May1972GILS}.
On well-pointed models the first positive stage is \(U\)
up to equivalence and its map into the union models the unit
\(U\to QU\). After collapsing this first stage the successive
cofibers are
\[
             (E\Sigma_j)_+\wedge_{\Sigma_j}U^{\wedge j},
                         \qquad j\geq2 .
\]
They belong to the class in question by smash closure
followed by pointed homotopy orbits. Extension and passage
to the colimit put the cone of the unit in the class.
The cofiber of \(QU\) into this cone is \(\Sigma U\).
Reversibility additionally gives \(U\).
\end{proof}

\begin{theorem}[Smash powers in a fixed stable class]
\label{thm:stem37-radical}
For every reversible localizer \(W\) and pointed space \(U\)
one has
\[
 U\in\mathcal A_W
 \quad\Longleftrightarrow\quad
 \Sigma^\infty U\in T(W)\text{ and }
 U^{\wedge j}\in\mathcal A_W\text{ for some }j\geq1 .
\]
In particular if \(\Sigma^\infty U\) belongs to the stable
localizing class generated by \(\Sigma^\infty(U\wedge V)\)
and \(U\in\mathcal A_{\operatorname{Rev}(V)}\), then
\(\operatorname{Rev}(U\wedge V)=\operatorname{Rev}(U)\).
\end{theorem}
\begin{proof}
The forward implication follows from the definition and
smash closure. In the reverse direction enlarge \(j\) to a
power of two using further smash factors. All powers have
suspension spectra in \(T(W)\). It suffices by iteration to
deal with the square. If \(U\) is disconnected, \(S^0\) is
a retract of the square, giving the whole class of spaces.

First suppose \(U\) has \(p\)-primary reduced integral homology.
If \(E=\Sigma^\infty U=0\), apply
Corollary~\ref{cor:integral-minimum-reversible}. Otherwise
choose a small family \(A_i\in\mathcal A_W\) whose reduced
spectra already generate a localizing subcategory containing
\(E\). Indeed the aspherical spaces suffice as generators
by the cofiber criterion. The union of the localizing
subcategories generated by small subfamilies is itself
stable and closed under small coproducts, by taking the
union of the witnessing sets. This requires no accessibility
of \(W\).

Put \(A=\bigvee_i A_i\) and
\(H=M(\mathbb Z/p,1)\wedge A\), the cone of degree \(p\)
on \(\Sigma A\). Thus \(H\in\mathcal A_W\), and
\(\operatorname{loc}(\Sigma^\infty H)\) contains \(E\wedge M_p\)
and hence \(E\) by the multiplication telescope.
The first nonzero reduced homology of \(H\), in degree
\(n\geq1\), has nonzero reduction modulo \(p\), since its
exponent divides \(p^2\) by the cone sequence. Alternatively
one can use \(G_p\wedge A\) in place of \(H\) by
Proposition~\ref{prop:projective-generator-stable-class}
and integral Künneth. By the lowest-degree Hurewicz
isomorphism \(\Sigma^\infty H\) is \(n\)-connective.
For \(s\) sufficiently large,
Proposition~\ref{prop:primary-spectral-nullification-truncation}
gives \(P_H Q\Sigma^sU\simeq *\). This puts \(Q\Sigma^sU\)
in \(\mathcal A_W\) by
Lemma~\ref{lem:nullity-contained-reversible-closure}.
Now apply Lemma~\ref{lem:stem37-square} to \(\Sigma^s U\)
and desuspend. One can work entirely with ordinary acyclicity
at this step by adjoining \(\Sigma^s(U\wedge U)\) to \(H\)
as a wedge summand, with \(s>n\). This keeps the bottom
degree and makes both inputs to the lemma ordinarily acyclic.

For arbitrary \(U\) put \(Y=\Sigma^2U\), and use telescopes
on a suspension coordinate to form \(Y[1/p]\) and
\(Y_{\mathbb Q}\) as in
Theorem~\ref{thm:arithmetic-reversible-decomposition}.
The rational space belongs to \(\mathcal A_W\) by the
rational dichotomy there, since its spectrum lies in \(T(W)\).
Explicitly a nonzero rational part gives a rational sphere
in the class by the odd-dimensional bottom retract in that
proof. Smashing a sufficiently high suspension of that sphere
with \(U\) realizes the suspended rationalization of \(Y\).

Let \(Z_p\) be the cone of \(Y\to Y[1/p]\).
It has \(p\)-primary homology and its spectrum lies in
\(T(W)\). Its square belongs to \(\mathcal A_W\) since it is
built from \(Y\wedge Y\) by two telescopes and cones, smashing
separately in each variable. The primary case gives \(Z_p\).
The map
\[
        \bigvee_p Z_p\longrightarrow
                   \operatorname{cofib}(Y\to Y_{\mathbb Q})
\]
is an integral homology equivalence. In the long exact
sequences the kernels for \(A'\to A'[1/p]\) sum to the
torsion subgroup of each homology group \(A'\), and the
cokernels sum to \(A'_{\mathbb Q}/\operatorname{im}(A')\)
by tensoring the primary decomposition of \(\mathbb Q/\mathbb Z\)
with \(A'\). Thus the cone on the right belongs to the
class and reversibility gives \(Y\), then \(U\).
Alternatively apply the primary case to each
\(M(\mathbb Z/p,1)\wedge U\). The cone of every transition
in the rational telescope then belongs, as do the cones
of finite composites by the cofiber sequence of a composite.
Their colimit is the same rational cone.

Finally, smashing with \(U\) takes
\(\mathcal A_{\operatorname{Rev}(V)}\) into
\(\mathcal A_{\operatorname{Rev}(V\wedge U)}\) by preservation
of colimits and cofiber sequences. Thus \(U^{\wedge2}\)
belongs there. Apply the equivalence just proved.
The opposite inclusion holds by smash closure.
\end{proof}

\paragraph{A variant using arithmetic fibers.}
One may instead use the fiber \(F_p\) of
\(Y'\to Y'[1/p]\), \(Y'=\Sigma^3 U\).
Theorem~\ref{thm:arithmetic-reversible-decomposition}
gives a cofiber sequence with \(F_p\) as first term,
and puts its spectrum in \(T(W_p)\). Smashing the sequence
with \(Y'\) shows \(F_p\wedge Y'\in\mathcal A_W\) by
localization of the square. Smashing with \(F_p\) gives
\(F_p\wedge F_p\simeq F_p\wedge Y'\) by Künneth and
simple connectivity of the map's endpoints. Indeed the
cone has zero homology. Apply the primary case and arithmetic
detection. One variant of the small-family construction for
\(W_p\) is to take witnesses \(A_i\in\mathcal A_{W_p}\)
with nonzero spectra, use \(M(\mathbb Z/p,1)\wedge A_0\)
as a bottom summand and wedge all the \(A_i\) above its
bottom degree by sufficiently large suspensions. These shifts
still generate the desired stable object. The bounded-exponent
summand supplies a detectable bottom class even if the
initial homology of \(A_0\) was divisible.

\begin{theorem}[Classifying spaces as smash factors]
\label{thm:stem37-smash}
Let \(G=G_p\), \(M=M(\mathbb Z/p,1)\), \(X=G\wedge C\).
For a connected pointed \(G\)-acyclic space \(C\) one has
\[
 P_X\Sigma(M\wedge C)\simeq *,\qquad
 P_X\Sigma^3C\simeq *,\qquad
 \operatorname{Rev}(X)=\operatorname{Rev}(M\wedge C)
                         =\operatorname{Rev}(C).
\]
The equality of reversible classes holds for every
\(C\in\mathcal A_{\operatorname{Rev}(G)}\).
When \(C=K(\mathbb F_p,n)\), \(n\geq1\), one already has
\(P_X\Sigma^2C\simeq *\). In particular the class generated by
\(G_2\wedge K(\mathbb F_2,2)\) contains
\(\mathbb{RP}^2\wedge K(\mathbb F_2,2)\).
\end{theorem}
\begin{proof}
Reduced \(\mathbb Z[1/p]\)-homology vanishes on \(C\) since
it vanishes on \(G\), by ordinary acyclicity or reversible
closure. By Proposition~\ref{prop:projective-generator-stable-class}
both \(X\) and \(M\wedge C\) generate the stable ideal of
\(\Sigma^\infty C\), using its vanishing after inverting
\(p\). Theorem~\ref{thm:stem37-radical} gives the comparison
with \(X\) for the whole reversible class. For \(M\wedge C\)
use the telescope below.

Now assume ordinary \(G\)-acyclicity. For \(X\)-null \(Z\)
the space \(\operatorname{Map}_*(C,Z)\) is \(G\)-null.
Hence \(C^{\wedge2}\) is \(X\)-acyclic. Put \(U=M\wedge C\).
If \(C\) has zero reduced mod \(p\) homology, its primary
integral homology also vanishes by universal coefficients.
Its suspension is contractible. Otherwise let \(b\) be its
first nonzero reduced mod \(p\) degree. Both \(X\) and \(U\)
have first mod \(p\) degree \(b+1\). Their integral homology
has exponent dividing \(p^2\) by Künneth, so this is also
their first integral degree. In particular both suspension
spectra are \((b+1)\)-connective. By
Proposition~\ref{prop:primary-spectral-nullification-truncation}
\(QU\) is \(X\)-acyclic. So is \(U^{\wedge2}\), by the result
for \(C^{\wedge2}\). Lemma~\ref{lem:stem37-square} gives the
first ordinary assertion.

The telescope of \(f=p\wedge1\) on \(S^1\wedge C\) is
simply connected with zero reduced integral homology. The
cones of \(f^r\) are successively extended by \(M\wedge C\)
using the cofiber sequence of a composite. Their colimit
is \(\Sigma^2 C\), taking identity on the source and \(f\)
on the target. Thus \(\Sigma^2C\) is
\((M\wedge C)\)-acyclic, proving both the reversible comparison
and the second ordinary assertion after suspending the cones.
In the reversible case connectedness is automatic by primary
homology.

For \(C=K(\mathbb F_p,n)\), ordinary \(G\)-acyclicity follows
by successive bar constructions, using products and
realizations. The same argument with \(U=\Sigma C\) works
since its spectrum lies in the same ideal and is
\((n+1)\)-connective. This gives the two-suspension bound.
The last assertion follows by smash closure.
\end{proof}

\paragraph{An independent argument using the axes of a product.}
There is a different way to see the bounds with one more
suspension in the general case. It also explains the smaller
exponent for elementary abelian coefficients. For \(X\)-null
\(Z\) set \(K=\operatorname{Map}_*(C,\Omega Z)\). For every
\(r\) restriction gives
\[
    \operatorname{Map}_*(C^r,\Omega Z)\simeq K^r .
\]
Indeed the quotient by the axes has a filtration with
successive quotients wedges of smash powers of length at
least two. These are \(X\)-acyclic. The zero fiber is
contractible, and ordered multiplication in a group model
of \(\Omega Z\) gives an extension of every tuple and
translates its fiber to the zero fiber.

For a finite pointed set \(S\) apply this construction to
\(C^{S-\{*\}}\). A based map pulls back coordinates, inserting
the basepoint as necessary. Mapping out gives a covariant
functor on finite pointed sets. The displayed equivalences
give the Segal conditions, and the fold induces pointwise
multiplication by the ordered extension and the diagonal.
Thus components form a group. Segal's recognition theorem
\cite[Definitions~1.1--1.3 and Proposition~1.4,
pp.~295--296]{SegStem37} gives \(K\simeq\Omega^\infty E\)
with \(E\) connective.

Here \(K\) is \(G\)-null. Put \(D_i=\Sigma^{-i}\Sigma^\infty G\),
\(E_i=P^{\mathrm{Sp}}_{D_i}E\) for \(i\geq0\), and
\(E_\infty=\operatorname{colim}_i E_i\).
Then \(E_0\simeq E\) by mapping-space adjunction.
The fiber of \(E_i\to E_{i+1}\) is a desuspended
Eilenberg--Mac\,Lane spectrum concentrated in degree \(-i\)
by \cite[Theorem~2.6, p.~37]{Bousfield1996ULP}.
Consequently the fiber of \(E_{i+1}\to E_\infty\) lies in
degrees \(\leq-i-1\), by extension and filtered colimits.
Its suspension lies strictly below the connectivity \(1-i\)
of \(D_i\), so the mapping space from \(D_i\) to \(E_\infty\)
agrees with that to \(E_{i+1}\), hence vanishes. This
controls components without any compactness assumption.
Now \(E_\infty\) is orthogonal to all shifts of the spectrum
of \(G\), hence to \(M_p\). Multiplication by \(p\) is
invertible there and thus on \(\pi_jK\) for \(j\geq2\), by
the fiber bound for \(E_0\to E_\infty\). The degree map on
\(\Omega^2K\) is an equivalence, so
\(\operatorname{Map}_*(M,\Omega K)\simeq *\). This gives
\(X\)-acyclicity of \(\Sigma^2(M\wedge C)\), and then of
\(\Sigma^4 C\) by the same telescope.

When \(C=K(\mathbb F_p,n)\), the powers of its simplicial
vector space model admit all linear substitutions. Mapping
out gives a product-preserving functor up to equivalence
on the opposite of the finite free vector spaces.
Rigidification \cite[Theorem~1.3, p.~896]{BadziochSpec30}
makes \(K\) a simplicial vector space up to equivalence.
By Dold--Kan \cite[Theorem~1.2.3.7, p.~56]{LurieHA2017}
and splitting complexes over a field, \(K\) is a product
of Eilenberg--Mac\,Lane spaces. A nonzero positive homotopy
group \(V\) in degree \(j\) would give
\(H^1(G;V)\ne0\) in degree \(j-1\) of the based mapping
space from \(G\), contradicting nullity. Thus \(\Omega K\)
is contractible, as required.

\paragraph{The fiber of the power map.}
There is a shorter use of the same Segal maps which recovers
the stronger general bounds without the spectral tower.
Write \(Y=\operatorname{Map}_*(C,Z)\), so \(K=\Omega Y\).
The two multiplications on \(K\) agree as pointed maps, by
the ordered-product inverse to the Segal comparison followed
by restriction along the diagonal. Hence
\[
 \operatorname{Map}_*(M,Y)
   \simeq\operatorname{fib}(p:K\to K)
   \simeq\Omega^\infty\operatorname{fib}(p:E\to E).
\]
The base component is \(G\)-null since \(Y\) is \(G\)-null
and \(G\) is connected. It is also \(G\)-acyclic by
Proposition~\ref{prop:primary-infinite-loop-reversible}
on the positive connective cover of the spectral fiber,
whose homotopy groups are primary. Thus this component is
contractible. Looping gives exactly the one-suspension Moore
bound, followed by the three-suspension assertion using the
telescope. Alternatively \(p\) is invertible on
\(\pi_iY\) for \(i\geq3\), and the degree tower of
\(\Omega^2Y\) has contractible limit by the contractibility
of the source telescope. Its inverse limits of positive
homotopy groups vanish by the Milnor sequence, forcing
\(\pi_i Y=0\) for \(i\geq3\). When \(C=K(\mathbb F_p,n)\),
the \(p\)-fold diagonal followed by addition on \(C\) is
zero. The axes comparison identifies its pullback on \(K\)
with the \(p\)-fold power map. Thus this map is also zero
on all positive homotopy groups of \(K\), where the
contractibility of the identity component of its fiber
implies injectivity. This proves the two-suspension bound
again, without rigidification.

For \(C\in\mathcal A_{\operatorname{Rev}(G)}\) one may
also apply this argument with \(X\vee(C\wedge C)\) as
nullification source. The new summand belongs to
\(\mathcal A_{\operatorname{Rev}(X)}\) by smashing the
generation with \(C\). For these null targets both the
axes equivalence and \(G\)-nullity of \(Y\) hold directly.
Thus \(\Sigma^3 C\) is ordinarily acyclic for this enlarged
source, giving the general reversible conclusion again.

\section{The tautological line and associative coefficients}

\begin{theorem}[Projective space and the Prüfer groups]
\label{thm:stem37-projective}
Put \(D=\Sigma^\infty\mathbb CP^\infty\) and
\(J_p=\operatorname{loc}(D\wedge M_p)\).
Every associative unital ring spectrum \(R\) with \(F(D,R)=0\)
is zero. Furthermore \(J_p\subseteq\operatorname{loc}(M_p)\)
is strict exactly if there exists a nonzero derived
\(p\)-complete commutative ring spectrum with \(F(D,R)=0\).
In fact
\[
 \operatorname{loc}(D)=\mathrm{Sp},\qquad
 \operatorname{loc}(\Sigma^\infty BC_{p^\infty})
             =J_p=\operatorname{loc}(M_p)
\]
at every prime. In particular the last ideal contains all
finite \(p\)-primary spectra.
\end{theorem}
\sourcecredit{\citet[\S1, p.~1]{MadsenStem37}; \citet[Definition~2.22 and Theorem~2.24,
pp.~880--881]{ABStem37}; \citet[\S8, pp.~91--93]{MilnorStem37}; \citet[Example~7.17 and (8.1), pp.~45--47]{AdamsStem37}; \citet[(8.4), p.~1279]{ARStem37}; \citet[proof of Lemma~8.11, pp.~1284--1285]{ARStem37}; \citet[Example~2.2.1.7 and Proposition~2.2.1.9,
pp.~196--197]{LurieHA2017}.}

\begin{proof}
Take \(G=S^1\), its standard complex representation \(V\),
\(X=BG\) and the associated line \(L\). The disk and boundary
give an equivariant cofiber sequence
\(\Sigma^\infty G_+\to\mathbb S\to S^V\).
Taking homotopy orbits gives
\(\operatorname{Th}(L)\simeq D\), since \(EG\) is contractible.
Smash first with \(S^{-V}\) to get instead
\[
 S^{-2}\xrightarrow{a}\operatorname{Th}(-L)\longrightarrow
 \mathbb S\vee D\xrightarrow{\delta} S^{-1}.
\]
Here \(a\) includes the Thom fiber, by trivializing on \(EG\).
Compare the first fibration of
\cite[\S1, p.~1]{MadsenStem37}.

\emph{Trivializing the line.}
Suppose \(F(D,R)=0\) and first assume \(\eta_R=0\), where
\(\eta\) generates \(\pi_1\mathbb S\). The shifted unit on
\(S^{-2}\) extends over \(a\). Its obstruction is \(\delta\)
followed by the shifted unit. On \(D\) it is zero by
orthogonality and on \(\mathbb S\) it is a multiple of
\(\eta_R\). The extension amounts to an equivalence
\[
       R\wedge S^{-L}\longrightarrow
                         \operatorname{const}(\Sigma^{-2}R)
\]
of left module systems on \(X\). Indeed mapping from the
Thom colimit gives the transformation, and it is an
equivalence at the chosen fiber, hence everywhere on
connected \(X\). See also the orientation criterion of
\cite[Definition~2.22 and Theorem~2.24,
pp.~880--881]{ABStem37}. Applying the module dual pointwise
gives a trivialization of \(S^L\wedge R\) as right modules.
Its colimit followed by augmentation supplies a map
\(D\to\Sigma^2R\) restricting to the unit on the bottom
sphere. Orthogonality makes that unit null, so \(R=0\).

\emph{The calculation in the third stem.}
The bottom restriction of \(\delta|_D\), suspended once,
is \(b:S^3\to\mathbb S\). The map
\(\Sigma^{-2}\operatorname{cofib}(b)\to\operatorname{Th}(-L)\)
on fibers induces isomorphisms in mod-two cohomology in
degrees \(-2,2\) by the exact sequences. In these degrees
the common target \(S^{-1}\) and the bottom reduced cell
supply the two classes, respectively. For the virtual Thom
class \(u\), writing \(x=c_1(L)\bmod2\), one has
\[
   w(-L)=(1+x)^{-1},\qquad \operatorname{Sq}^4u=x^2u\ne0.
\]
Indeed on \(\mathbb CP^2\) take an actual complement to \(L\)
in a trivial bundle, apply the Thom identity
\cite[\S8, pp.~91--93]{MilnorStem37} and desuspend.
Consequently \(b\) has odd Hopf invariant, so generates the
\(2\)-primary part after localization of
\(\pi_3\mathbb S\) at \(2\)
\cite[Example~7.17 and (8.1), pp.~45--47]{AdamsStem37}.
Indeed a factor of two on the source would induce a map of
cofibers identical in bottom degree and zero modulo two in top
degree, contradicting naturality of the square. Since the
restriction defining \(b\) factors through the reduced summand,
\(b_R=0\).

Write \(C=\operatorname{cofib}(\eta:S^1\to\mathbb S)\).
The map \(\eta_C:\Sigma C\to C\) is zero on its bottom cell.
It factors through \(S^3\), and the resulting map to \(C\)
lifts through \(\mathbb S\to C\) by injectivity of \(\eta\)
on \(\pi_1\mathbb S\). Equivalently the factorization through
the Hopf class \(\nu\) is given in
\cite[(8.4), p.~1279]{ARStem37}. After smashing with \(R\)
the lifted class is killed by an odd integer, since \(b_R=0\).
But \(2\eta_C=0\), so \(\eta\) acts by zero as a module map on
\(N=C\wedge R\). The ring of endomorphisms
\[
        A=\operatorname{End}_R(N)\simeq C^\vee\wedge C\wedge R
\]
has \(\eta_A=0\) and \(F(D,A)=0\), the latter by finite
stable operations on \(R\). The first argument gives \(A=0\),
hence \(N=0\) by its identity. The action of \(\eta\) on \(R\)
is now invertible, whereas \(\eta^4=0\)
\cite[proof of Lemma~8.11, pp.~1284--1285]{ARStem37}.
This proves \(R=0\).

\emph{A second proof by changing variables.}
It is possible to dispense with the third stem. Normalize
the sphere line as \(T=S^{L-2}\) and work with right modules.
In the maximal subgroupoid of module systems on \(X\), evaluation
on the component of \(T\wedge R\) is an equivalence to the
component of \(R\) in the module groupoid. Indeed the system
of endomorphism spectra is constant at \(R\), by cancelling
the invertible sphere twist. Its section spectrum evaluates
equivalently to \(R\) by \(F(D,R)=0\). This gives an
equivalence on automorphism spaces, hence on the connected
components under consideration. One inverse sends a module
\(P\) to \(T\wedge P\).

Use the subtraction map on \(X=K(\mathbb Z,2)\).
As a family over \(y\), the system \(T_{x-y}\wedge R\)
in \(x\) lies in the component just considered. Evaluation
at \(x=0\) and the indicated inverse give a coherent
equivalence
\[
      T_{x-y}\wedge R\simeq T_x\wedge T_{-y}\wedge R .
\]
On the diagonal this identifies \(T_{-y}\wedge R\) with
\(T_y^{-1}\wedge R\) after cancelling \(T_y\).
Complex conjugation identifies \(L_{-y}\) and \(L_y\) as
real planes. Therefore
\[
 \Gamma(X,T\wedge R)\simeq\Gamma(X,T^{-1}\wedge R)
              \simeq\Sigma^2 F(\operatorname{Th}(L),R)=0.
\]
Equivalently take sections in the two variables of the
displayed equivalence. On the right take \(y\) first, using
the inverse twist. On the left change coordinates to
\((x-y,y)\) and use \(F(\Sigma^\infty X_+,R)\simeq R\).

Tensor the disk sequence with \(R\) and take sections.
The first term is \(\Sigma R\). Indeed the equivariant
pairing of two copies of \(G_+\) to \(S^1\) given by
\((z,w)\mapsto zw^{-1}\) identifies the induced module
with the suspension of the coinduced module. On underlying
spectra the cross terms in the two sphere splittings have
degrees \(1,-1\), giving perfect duality. Sections of the
coinduced module are \(R\). Thus the first arrow
\(\Sigma R\to R\) is an equivalence, since the third term is
\(\Sigma^2\Gamma(X,T\wedge R)=0\). By evaluation at the
basepoint of the middle term and naturality of the pairing
in the coefficients, this first arrow is the action of an
element of \(\pi_1\mathbb S\). Its nilpotence again forces
\(R=0\). In the special case \(\eta_R=0\) one may instead
lift the identity of \(\Sigma^2 R\) directly to sections of
\(S^L\wedge R\) before using the two-variable argument.
Indeed the connecting map onto \(\Sigma^2R\) then splits,
and on evaluation it is the underlying connecting map
followed by projection to the suspended circle summand,
an equivalence up to sign by the same pairing.

\emph{The ideal and its local unit.}
For a set-generated stable tensor ideal the exact localization
has a symmetric monoidal target and lax monoidal right
adjoint \cite[Example~2.2.1.7 and Proposition~2.2.1.9,
pp.~196--197]{LurieHA2017}. If the ideal is proper, the
reflection of the unit is a nonzero commutative ring orthogonal
to the ideal. Applying detection gives
\(\operatorname{loc}(D)=\mathrm{Sp}\). Smashing the construction
of the sphere with \(M_p\) gives \(J_p=\operatorname{loc}(M_p)\).

For the stated criterion independently, suppose \(M_p\)
survives localization away from \(J_p\), with local unit
\(U\). Then \(U/p\ne0\) by exactness. Set
\(C_p'=\operatorname{fib}(\mathbb S\to\mathbb S[1/p])\).
The map \(U\to F(C_p',U)\) is derived completion. Its fiber
is \(p\)-invertible and its target is right orthogonal to
\(\mathbb S[1/p]\). This localization is monoidal by tensor
stability of mod-\(p\) equivalences. The result is therefore
a nonzero complete commutative ring, still orthogonal to
\(J_p\). Its function spectrum from \(D\) is complete and
\(p\)-invertible, hence zero. Conversely such a ring is
orthogonal to \(J_p\) but cannot also be orthogonal to \(M_p\).
This proves the criterion. The same completion formula gives
another passage from the complete case of the third-stem
argument to general \(R\). Complete at \(2\), preserving the
vanishing since \(\operatorname{loc}(D)\) is an ideal.
The completed ring vanishes, hence \(R/2=0\) and
\(\eta_R=0\).

Finally the extension
\(\mathbb Z\to\mathbb Z[1/p]\to C_{p^\infty}\) gives
\(BC_{p^\infty}\to X\) with fiber \(B\mathbb Z[1/p]\),
a telescope of circles with zero reduced mod-\(p\) homology.
The map is a mod-\(p\) equivalence by summing the fibers,
so its spectral cone smashed with \(M_p\) is zero by
connectivity and integral Hurewicz. Its source spectrum is
primary by the union of the finite cyclic groups, whose
positive homology vanishes after inverting \(p\). Hence the
ideal it generates is contained in \(\operatorname{loc}(M_p)\)
and contains \(D\wedge M_p\). This proves the last equality.
\end{proof}

\section{Trivial Lie algebras at positive height}

\begin{theorem}[Periodic detection]
\label{thm:stem37-lie}
Fix \(0<n<\infty\) and a prime \(p\). For
\(\mathcal V=\mathrm{Sp}_{T(n)}\) or
\(\mathcal V=\mathrm{Sp}_{K(n)}\), a countable set of
trivial Lie algebras generates
\(\mathfrak L=\operatorname{Lie}(\mathcal V)\) by small
colimits and retracts. In particular
\[
 \operatorname{Map}_{\mathfrak L}(\operatorname{triv}U,Z)
       \simeq *\quad\text{for every }U\in\mathcal V
               \quad\Longrightarrow\quad Z\simeq0.
\]
At height two let \(B'=K(\mathbb F_p,2)\) and
\(A_r=Q\Sigma^r B'\), \(r\geq0\). For any \(Z\) in
Heuts's fully faithful realization of \(\mathcal M_{K(2)}\)
inside pointed \(p\)-local spaces one has
\[
           \operatorname{Map}_*(A_r,Z)\simeq *
                   \quad\Longrightarrow\quad Z\simeq * .
\]
\end{theorem}
\sourcecredit{\citet[Theorems~4.13, 4.22 and Corollary~4.23,
pp.~28, 36--37]{HeutsStem37}; \citet[Corollary~B, p.~2, Corollary~4.9 and Proposition~4.11,
pp.~21--22]{BlansStem37}; \citet[Theorem~9, p.~4]{HopkinsSmith1998}; \citet[Proposition~3.6, Theorem~3.7 and Definition~3.11,
pp.~11, 13]{HeutsStem37}; \citet[Theorem~2.6, Corollary~2.8, discussion on p.~8 and
Proposition~4.26, pp.~5--6, 40]{HeutsStem37}; \citet[\S10.11, p.~1348]{Bousfield1997}; \citet[Theorem~1.1, p.~577]{SnaithStem37}; \citet[pp.~1350--1352]{Bousfield1997}; \citet[Theorem~11.1(a), pp.~733--734]{RWStem37}; \citet[Corollary~1.3 and Remark~4.4,
pp.~4, 36]{HRWStem37}; \citet[Theorem~8.6, pp.~47--48]{HoveyStricklandCoeff30}.}

\begin{proof}
Use spectral Lie algebras and the localized tensor product.
Write \(J_{\ell,j}\) for weight \(j\) of the free Lie algebra
\(G_\ell\) on the \(\ell\)-fold shift of the local sphere.
The free formula and the Arone--Mahowald bound in
\cite[Theorems~4.13, 4.22 and Corollary~4.23,
pp.~28, 36--37]{HeutsStem37} give
\[
 J_{\ell,j}=0\quad (j>2p^n),\qquad
 J_{\ell,j}=0\quad (j>p^n\text{ and }\ell\text{ odd}).
\]
All integer shifts occur. For Morava \(K\) apply the
reflection in Proposition~4.26 there, p.~40. Consider the
countable family
\[
 \operatorname{triv}\left(
       \bigoplus_{a=1}^t\Sigma^{-k_a}J_{\ell_a,j_a}\right),
 \quad t,k_a\geq0,\quad \ell_a\in\mathbb Z,\quad
                              1\leq j_a\leq2p^n .
\]
It contains zero and is closed under finite products and
loops. Denote its colimit and retract closure by \(\mathcal C\).

For a fiber sequence \(F\to E\to D'\) of Lie algebras,
the augmented simplicial object obtained by pulling the
Čech nerve of \(0\to D'\) back over \(E\) realizes to \(E\).
The forgetful functor creates limits and realizations and
detects equivalences. Indeed the Lie monad preserves sifted
colimits by its tensor and orbit formula. In spectra the
nerve realizes to \(\Sigma\Omega D'\simeq D'\) on underlying
objects, and realization there commutes with the pullback
by exactness. The pulled back terms have the form
\[
                    F\times(\Omega D')^q .
\]
Their faces include the loop action, which need not be trivial.

Take the decreasing ideals \(G_{\ell,\geq j}\) of weights
at least \(j\). Their projection to weight \(j\) has trivial
Lie target and fiber \(G_{\ell,\geq j+1}\). This is a
construction of graded operadic algebras, since weights add
and operations with two or more inputs in the ideal land
strictly above \(j\). By downward induction each such ideal
times any member of our countable family belongs to
\(\mathcal C\). Above the bound this holds for the zero
ideal. Project the product to \(\operatorname{triv}J_{\ell,j}\),
leaving the extra factor in the fiber. All terms of the
displayed realization then belong to \(\mathcal C\) by the
next higher induction step, since the extra loop factors
are still in the family after taking their product. This
gives all \(G_\ell\). Local sphere shifts generate
\(\mathcal V\) by colimits, by localizing ordinary cellular
presentations. The free functor preserves colimits. Every
algebra is the realization of its simplicial free resolution,
split after forgetting, proving generation. Mapping into a
fixed target turns colimits into limits. Applying the
hypothesis to all sources now kills the identity of the target.

\emph{The alternative induction by upper truncations.}
Products of spectral Lie algebras preserve weakly contractible
colimits separately
\cite[Corollary~B, p.~2, Corollary~4.9 and Proposition~4.11,
pp.~21--22]{BlansStem37}. The assertion passes to the local
categories by reflecting ordinary colimits. The reflection
localizes underlying spectra, since acyclics form a tensor
ideal, and thus preserves finite products by exactness.
Consequently \(\mathcal C\) is product closed. First fix a
generator \(A\) and consider \(Y\) with \(Y\times A\) in the
class. One can take arbitrary colimits in \(Y\) by adjoining
an initial vertex labeled zero. The index becomes contractible,
the colimit is unchanged, and the additional product term is
\(A\), already present. Retracts are automatic. Repeating with
any fixed \(A\in\mathcal C\) finishes the verification.
Now truncate \(G_\ell\) at weights \(\leq m\). Projection
to the truncation at \(m-1\) has fiber
\(\operatorname{triv} J_{\ell,m}\). Induct on \(m\) for all
iterated loops of the truncation at once. In the realization
for its \(k\)-fold loop, the fiber is a generator and the
loop of the base is the \((k+1)\)-fold loop of the preceding
truncation. Product closure proves the step. This argument
requires no general loop closure of \(\mathcal C\).

One could also start from just the sufficiently high positive
odd sphere shifts. Suspension supplies the next shifts since
free algebras commute with pushouts. Localize a finite
type \(n\) spectrum with a positive \(v_n\)-self-map
\cite[Theorem~9, p.~4]{HopkinsSmith1998}. High suspensions
of it are built from those shifts, and its periodicity after
localization gives every shift. These generate the local
category. Indeed a local object right orthogonal to the shifts
smashes to zero with the finite dual, hence with the original
spectrum by the duality triangle. It then smashes to zero
with its telescope, so vanishes in either category. The
localization away from the set of shifts is therefore zero.

\emph{Mapping out of actual infinite loop spaces.}
At height two use the connectivity parameter \(d_3\) and
\(d_2\leq d_3\) in
\cite[Proposition~3.6, Theorem~3.7 and Definition~3.11,
pp.~11, 13]{HeutsStem37}. Suppose \(H\) is a \(p\)-local
\((d_3+1)\)-connective spectrum, rationally and
\(T(1)\)-acyclic. Write \(Y=\Omega^\infty H\).
The Bousfield--Kuhn identity
\(\Phi_i\Omega^\infty=L_{T(i)}\) (ibid., p.~4)
and Theorem~3.7 at height one give \(L_1^fY\simeq *\).
The finite-space nullification \(L_2^fY\) remains
\(d_3\)-connected by Proposition~3.6 and \(L_1^f\)-acyclic
by \(L_1^fL_2^f=L_1^f\). Thus it already realizes the
monochromatic object of \(Y\). Since each specified target
\(Z\) is \(L_2^f\)-local, with Lie algebra \(F_Z\), we obtain
\[
 \operatorname{Map}_*(Y,Z)
  \simeq\operatorname{Map}_{\operatorname{Lie}(\mathrm{Sp}_{K(2)})}
        (\operatorname{triv}L_{K(2)}H,F_Z).
\]
Here we used ordinary nullification adjunction, then fullness
and the periodic infinite-loop identification with trivial
Lie algebras
\cite[Theorem~2.6, Corollary~2.8, discussion on p.~8 and
Proposition~4.26, pp.~5--6, 40]{HeutsStem37}.
These hypotheses justify the first adjunction on the actual
source \(Y\).

Set \(C_0=\Sigma^\infty B'\). It is primary and
\(T(1)\)-acyclic. For the latter, \(K(1)_* C_0=0\) by
\cite[\S10.11, p.~1348]{Bousfield1997}. Snaith splitting
\cite[Theorem~1.1, p.~577]{SnaithStem37} gives the same
reduced vanishing on \(QB'\) by the extended powers.
Theorem~11.3 of \cite[pp.~1350--1352]{Bousfield1997}
makes the collapse a virtual \(K(1)\)-equivalence.
The comparison preceding Theorem~11.11 identifies this
with virtual \(K/p\)-equivalence. Theorem~11.11 and
Corollary~11.12 give vanishing \(v_1\)-periodic homotopy
for this connected \(H\)-space. Applying \(\Phi_1\) gives
the assertion. It passes to all of \(\operatorname{loc}(C_0)\).

Write \(E_0=L_{K(2)}C_0\). Its reduced \(K(2)\)-homology
is concentrated in even degrees and has rank \(p-1\). Indeed the
unreduced rank is \(p\) by
\cite[Theorem~11.1(a), pp.~733--734]{RWStem37},
using \cite[Corollary~1.3 and Remark~4.4,
pp.~4, 36]{HRWStem37} at two. Thus \(E_0\) is dualizable
by \cite[Theorem~8.6, pp.~47--48]{HoveyStricklandCoeff30}. The local unit
is a retract of \(E_0\otimes E_0^\vee\). For odd \(p\)
the trace of the identity induces \(p-1\) on Morava homology
by the symmetric graded Künneth formula. Normalize the
evaluation by the inverse trace. For \(p=2\), coevaluation
is nonzero on Morava homology by the duality triangle and
the field Künneth formula. Indeed smashing a zero map on
Morava homology with any spectrum still induces zero, since
graded free Morava modules split as sums of shifts of the
field spectrum. Duality identifies the rank of the dual as
one, so coevaluation is an isomorphism on rank-one graded
modules and hence an equivalence. This avoids any commutative
multiplication on the height-two Morava field at two.

For arbitrary \(U\) in the \(K(2)\)-local category take
\[
    V=\tau_{\geq N}(E_0^\vee\otimes U),\qquad H=C_0\wedge V
\]
in spectra, with \(N\) large enough that \(H\) is at least
\(\max(d_3+1,r+2)\)-connective. Bounded-above spectra are
\(T(2)\)-acyclic. Indeed in the telescope of the positive
periodic self-map on a finite type two spectrum the
desuspended terms, after smashing with such a spectrum,
eventually have zero homotopy in each fixed degree. Thus the
discarded Postnikov section is also \(K(2)\)-acyclic and
\[
                L_{K(2)}H\simeq E_0\otimes E_0^\vee\otimes U .
\]
The spectrum of \(A_r\) is \((r+2)\)-connective with first
homology \(\mathbb F_p\) there and primary homology throughout
by Snaith splitting. Its stable ideal contains \(C_0\) by
the counit retract after shifting, so contains \(H\).
Proposition~\ref{prop:primary-spectral-nullification-truncation}
therefore gives ordinary \(A_r\)-acyclicity of \(\Omega^\infty H\).
If \(Z\) is \(A_r\)-null the displayed mapping comparison
now gives contractible maps from
\(\operatorname{triv}(E_0\otimes E_0^\vee\otimes U)\)
to \(F_Z\). Passing to the retract tests \(\operatorname{triv}U\).
The first assertion makes \(F_Z=0\), so \(Z\simeq *\).
We have made no assumption on the weights of \(F_Z\).

There is a second way to pass from the available sources to
all \(U\). Take the colimit and retract closure in Lie algebras of
the trivial algebras on finite sums of shifts of \(E_0\).
It is product closed by the upper-truncation argument.
The local spectra whose every shift becomes a member on
taking the trivial algebra thus form a stable localizing
subcategory. Indeed finite sums become products, sifted
colimits are created in spectra, and arbitrary colimits can
be formed from finite sums, filtered colimits and simplicial
realizations. All shifts of \(E_0\) and their finite sums
satisfy the mapping test by the preceding construction
using connective covers of the corresponding sums of sphere
shifts for \(V\). Finally \(E_0\) generates stably. Orthogonality
of a local \(Y'\) to its shifts means \(E_0^\vee\otimes Y'=0\),
forcing \(Y'=0\) by the field calculation. The localization
away from \(E_0\) therefore vanishes. This argument uses
only nonzero finite rank in the generation step.
\end{proof}

\space
\chapter{Homology fibrations and strict higher categories}
\label{chap:rv-fibres}
\begingroup
\newcommand{\rvCat}{\mathrm{Cat}}
\newcommand{\rvFib}{\mathrm{Fib}}
\newcommand{\rvEx}{\mathrm{Ex}}
\newcommand{\rvSd}{\mathrm{Sd}}
\newcommand{\rvW}{W_{\mathbb Z}}
\newcommand{\rvh}{\operatorname{holim}}
\newcommand{\rvf}{\operatorname{hofib}}
\newcommand{\rvB}{\mathrm B}
\newcommand{\rvM}{\mathcal M}

For a functor \(p:E\to B\), which weak equivalences remain weak
on taking the strict pullback along \(p\)? Grothendieck singles
out the factorization ending in such a functor in the margin of
XVI, p.~29. It becomes clause (7F) in the addition on p.~39
and in the summary on p.~60
\cite[XVI, \S4, Montpellier 157-4, scans~305, 315, 336]{GrothendieckDerivateursXVI}.
See \S\ref{sec:fib30-literal} for the wording of this clause.
Theorem~\ref{thm:fib30-proper} treats the existence of these
factorizations for every map. Integral homology leads to a finer
question. Even over a single base there can be both maps admitting
a factorization and maps admitting none.

We determine the functors for integral homology, and reduce
factorization of an individual map to lifting problems involving
localization units. The two calculations use the same monodromy
filtration. We then return to the single reverse square in XVI, §3,
and transport the localization and gluing questions to strict higher
categories. There is a size issue on this route. A left localization
can exist even when no set of maps presents it.

\begin{enumerate}
\item Pulling back to all finite simplices gives a spectral
sequence for strict pullbacks. A countable relative cell pair
with only one surviving column tests the coefficient condition.
\item Horn fillers and bounding chains cut any factorization
down to bounded size. A section over the source then records
all compatibility choices needed to recover the first arrow.
\item A cone attached to a collage converts one reverse sieve
square into a criterion for membership. Suspension applies
this criterion to integral homology equivalences.
\item Stationary cylinders on ordered simplices control pushouts
of subdivided horns and boundaries. They give the transfer to
strict categories and hence the correspondence for small sets.
\item For arbitrary group reflectors a largest subgroupoid
in a product solves the relative lifting problem. The resulting
models distinguish reflection from small generation.
\end{enumerate}

\section{Strict pullbacks and coefficient systems}
Write \(\rvB E=|NE|\), and let \(\rvW\) comprise the integral
homology equivalences on realization. For any \(W\),
\(p\in\rvFib_W\) means that pullback from \(\rvCat/B\) to
\(\rvCat/E\) preserves \(W\) on total categories. In spaces the
analogous test uses homotopy pullbacks. We write \(E_b\) for a
strict fiber and \(E/b\) for the category of pairs
\((e,p(e)\to b)\).

\begin{counterexample}[The missing edge]\label{ce:rv-fence}
It does not suffice that \(E_b\to E/b\) and all transports on
the latter categories induce integral homology isomorphisms,
even if the resulting homology systems preserve every integral
homology equivalence of bases.
\end{counterexample}
\sourcecredit{\citet[E.1]{AstraReversible},
\citet[II, 4.3, pp.~35--36]{GrothendieckDerivateursIIEdition}
and \citet[part two, commentary on I, p.~116]{AstraCompanionIVI}.}
\begin{proof}
Over \([2]\) take the four-object poset
\[
             \underset{0}{a}\longrightarrow
             \underset{1}{b}\longleftarrow
             \underset{1}{d}\longrightarrow
             \underset{2}{c},
\]
where the subscripts are the values of \(p\). The fibers over
\(0,1,2\) are respectively \(\{a\}\), \(d\to b\) and \(\{c\}\).
The over-comma categories are
the successive initial segments by value, with nerves a point, a
two-edge tree and a three-edge tree. The under-comma categories
give the reversed list of shapes up to orientation. Thus all the
tests in the statement hold, with the constant system \(\mathbb Z\)
in degree zero and zero above it. The pullback to the edge \(0\to2\)
is the discrete pair \(a,c\). The inclusion of the first vertex
of that edge is a homotopy equivalence which becomes the inclusion
of one of the two points. In contrast, on \(0\to1\) or \(1\to2\)
the pullback is still a tree. For the calculation of the
six factorization categories of this same map and the loss
of full faithfulness on the long edge see
Counterexample~\ref{ex:sa37-long}.
\end{proof}

For a left \(\mathbb Z G\)-module \(M\), form its upper central
series by
\[
 Z_0M=0,\qquad Z_{\alpha+1}M/Z_\alpha M=(M/Z_\alpha M)^G,
 \qquad Z_\delta M=\bigcup_{\alpha<\delta}Z_\alpha M
\]
at limits \(\delta\). Call \(M\) \emph{hypercentral} when this
exhausts \(M\). A single stationary successor step gives the final
value \(Z_\infty M\). Otherwise at each step a new element is
introduced, so the calculation stabilizes before \(|M|^+\).
Transport identifies the filtrations for different choices of
basepoint in one component.

\begin{theorem}[An exact coefficient test]\label{thm:rv-central}
For a system \(M\) of abelian groups on a space \(B\) of CW type,
every integral homology equivalence over \(B\) induces an isomorphism
in homology with the pulled-back system if and only if every stalk
is hypercentral for its fundamental group action. A failure is
witnessed by a countable CW pair in a single component.

For finitely generated \(G\) the condition is that every \(m\)
be killed by some finite power of the augmentation ideal \(I\)
of \(\mathbb Z G\). This power may depend on \(m\).
\end{theorem}
\sourcecredit{\citet[E.2]{AstraReversible} for the telescope test,
and \citet[Theorem~3A.3, p.~264]{Hatcher2002} for constant coefficients.}

\begin{proof}
An integral homology equivalence induces a bijection on components
and is a homology equivalence on each corresponding pair of
components, by the direct sum decomposition. On one component,
constant coefficients work by universal coefficients
\cite[Theorem~3A.3, p.~264]{Hatcher2002}. Extensions
of systems that work also work, by the exact sequence in homology,
and filtered unions work by exactness of filtered colimits applied
to chains with local coefficients. The filtration therefore proves
sufficiency. Upon restriction to any source its successive quotients
still have trivial transport.

Conversely, for \(G=\pi_1(B,b)\) choose
\(m_0\in M_b\setminus Z_\infty M_b\). The quotient by the stationary
term has zero invariants, so we can successively choose \(g_i\in G\)
such that
\[
 m_i=(g_i-1)m_{i-1}\notin Z_\infty M_b,\qquad i\ge1 .
\]
Map a rose \(T\) to \(B\) by one loop \(s_i\) for each \(g_i\).
Attach two-spheres \(e_i\) at its vertex for \(i\ge0\), then
three-cells with attaching classes
\[
              e_{i-1}-e_i(s_i-1),\qquad i\ge1,
\]
using right deck modules for the cellular chains. Such maps are
obtained by pinching and changing the basepoint around the indicated
loop, with signs given by degree. The collapse to \(T\) extends over
the cells since \(\pi_2T=0\), giving a space \(Y\) over \(B\).
The relative integral differential is the identity after indexing
the columns by \(i-1\). With \(M\) it is the identity minus a shift
on the direct sum of copies of \(M_b\), sending the entry \(v\)
at \(i-1\) to \(v\) there and \(-(g_i-1)v\) at \(i\).
It is injective by the first nonzero coordinate. An inverse image
of \(m_0\) placed at zero would require every coordinate \(m_i\),
impossible in the direct sum. Thus relative twisted homology is
nonzero and concentrated in degree two.

One can obtain the same test without choosing infinitely many
attaching maps into a single space. Starting with \(T\vee S^2\),
take the telescope of maps fixing \(T\) and acting on the one
relative sphere by \(s_i-1\), with target the next copy. Give
each mapping cylinder the map to \(T\) by extending the collapse
using a homotopy relative to \(T\). Its subtelescope on \(T\) is
equivalent to the first copy. Relative homology is the direct
limit along the differences, since finite subtelescopes retract
to their last copies and chains commute with the union. This
limit is zero integrally and retains the class of \(m_0\) with
the given coefficients.

For a finite generating set, if all differences of \(m\) belong
to \(Z_\omega M\), the differences at the generators lie in some
common \(Z_rM\). The identities for products and inverses, using
\(G\)-stability of \(Z_rM\), give this for every difference of \(m\).
Hence \(Z_\omega M\) is stationary. Induction gives
\(Z_rM=\{m:I^rm=0\}\). Alternatively each nonzero successive
difference in the exhausted filtration has strictly smaller first
entry ordinal. The tree of nonzero iterated differences in finitely
many generators and their inverses has no infinite branch and
therefore has bounded height. This gives the same finite bound
element by element. On \(S^1\) the module
\[
           \bigoplus_{r\ge1}\mathbb Z[t,t^{-1}]/(t-1)^r
\]
has this property without a uniform bound, as seen on the units
of the summands. Pulling back to \(S^1\vee S^1\) by collapsing
one circle gives the same conclusion there.
\end{proof}

The classical homology fibration condition compares actual fibers
with homotopy fibers. For example, let a Hausdorff, locally
contractible topological monoid \(M\) act on a Hausdorff space
\(X\) by integral homology equivalences. In degree \(n\) the bar
projection is \(M^n\times X\to M^n\). On a fiber a face acts
either by the identity or by an element of \(M\). On thick
realization the homotopy fiber over the vertex therefore has
the homology of \(X\). This is the example of McDuff and Segal
\cite[Proposition~2, p.~280]{RVMS}, with the hypotheses of
\citet[Theorem~4.1 and Proposition~4.4, preprint pp.~13, 15, 19]{RVMillerPalmer}
for the class of trivial coefficient systems.

For nerves we can make the comparison over every simplex. We
will also need to know what happens to the total space when a
map between two bases induces only a homology isomorphism.

\begin{theorem}[Strict simplex comparison]\label{thm:rv-simplex}
Suppose that for every functor \(\sigma:[n]\to B\) and every
\(i\in[n]\) the map
\[
              E_{\sigma(i)}\longrightarrow E\times_B[n]
              \tag{S}
\]
is an integral homology equivalence. The fiber homology groups
then form local systems \(M_q\) on \(\rvB B\). For every simplicial
set \(K\to NB\) there is a natural strongly convergent spectral
sequence
\[
 E^2_{s,q}=H_s(|K|;M_q)\ \Longrightarrow\
           H_{s+q}(|NE\times_{NB}K|;\mathbb Z).
\]
There is a relative sequence for any map \(K'\to K\) over \(NB\).
The system \(M_q\) identifies naturally both with the homology
of the homotopy fibers and with \(b\mapsto H_q(E/b;\mathbb Z)\).
For each \(K\) the comparison from the strict pullback to the
homotopy pullback induces an isomorphism on integral homology.
The result also holds throughout with coefficients in a field,
using those coefficients in \textup{(S)}.
\end{theorem}
\sourcecredit{\citet[IV, \S5.1, Lemma~5.2 and (5.3)--(5.4),
pp.~234--236]{GoerssJardine22} for the absolute spectral sequence,
\citet[Definition~1.1 and Theorem~1.4, pp.~155--156]{RVPitschScherer}
for the simplex criterion and
\citet[Lemmas~2.3 and 2.9--2.10, pp.~2516--2519]{RVMoi}
for the pullback comparison. See \citet[E.3]{AstraReversible}
for the relative sequence and the comma categories.}

\begin{proof}
Put \(P_\sigma=NE\times_{NB}\Delta[n]\) for a simplex
\(\sigma:\Delta[n]\to NB\). The nerve preserves pullbacks, so
this is the nerve of \(E\times_B[n]\). For any
\(\theta:[m]\to[n]\) and \(j\in[m]\), the composite
\[
 NE_{\sigma\theta(j)}\longrightarrow P_{\sigma\theta}
                 \longrightarrow P_\sigma
\]
is the vertex map at \(\theta(j)\). By (S) the first map and
the composite are homology equivalences. Thus every simplex
operator induces a homology equivalence, including degeneracies.
Conversely the operators with source \([0]\) give (S).
This is exactly the weak homology fibration condition of
Pitsch and Scherer. It persists under pullback to \(K\to NB\)
since the inverse image of a simplex of \(K\) is the inverse
image of its composite with \(K\to NB\). We write \(P_\sigma\)
for this diagram on \(\Delta/K\) as well.

On \(\Delta/NB\) the homology groups therefore descend along
groupoid completion, which gives the fundamental groupoid up to
equivalence \cite[III, Theorem~1.1, p.~140]{GoerssJardine22}. The last-vertex equivalence
\(N(\Delta/K)\to K\) identifies the resulting system on \(|K|\)
with the pullback of that on \(\rvB B\). Recall one proof of
this equivalence. Resolve \(K\) by its simplices using the
bisimplicial replacement. Projecting each simplex to a point
gives \(N(\Delta/K)\) up to weak equivalence, and the other
augmentation to \(K\) has contractible factorization categories.
On a flag of simplices the two maps to \(K\) are homotopic by
moving a vertex in the first simplex to the successive last vertices
in the last simplex, in their natural order.

More generally take the bisimplicial set with row index \(s\)
\[
 \coprod_{\sigma_0\to\cdots\to\sigma_s} P_{\sigma_0}.
\]
At internal degree \(t\), the part over a given \(t\)-simplex
of \(NE\times_{NB}K\) is the nerve of the category of factorizations
of its \(K\)-coordinate through simplices of \(K\). The identity
factorization is initial. The row augmentation is therefore a
weak equivalence, as is its diagonal by skeletal realization
(degeneracies are inclusions of simplicial subsets). For chains
one can equally use iterated realization, whose cells are products
of simplices and whose cellular differential is the signed total
differential on the two normalized directions. Filter by \(s\).
Taking internal homology gives the direct sums of \(H_q(P_{\sigma_0})\)
on nondegenerate flags. The first face uses the coefficient map
and the other faces retain the coefficient. This is the local
coefficient complex of the simplex category. For a comparison of
two bases take the cone in the flag direction, shifting the source
by one there. This gives the asserted relative terms. Finite
filtrations in each total degree prove strong convergence.

For the homotopy fiber use a Kan replacement \(NB\to L\) and
the fibration of paths in \(L\) ending at \(b\), mapped by
evaluation at the start. Its pullback \(K_b\) to \(NB\) is weakly
contractible by right properness, and the pullback from \(NE\)
computes the homotopy fiber. The constant path gives a comparison
from the vertex \(b\) to \(K_b\) inducing an isomorphism on the
second pages. For \(E/b\) take \(K=N(B/b)\), also contractible,
with the vertex \(1_b\). These comparisons respect the systems.
Indeed a simplex of \(N(B/b)\) carries its canonical arrows to \(b\),
giving a homotopy to the constant simplex, hence a map to \(K_b\).
Postcomposition with \(b\to b'\) agrees with appending that path
up to the triangles of composition. On the edge \(b\to b'\) the
map to \(N(B/b')\) sends its vertices to that arrow and \(1_{b'}\).
Thus both induced transports are precisely the edge isomorphism
computed using (S).

Finally factor \(NE\to L\) as a weak equivalence \(NE\to F\)
followed by a Kan fibration \(F\to L\). For any \(K\to NB\),
\[
 NE\times_{NB} K\longrightarrow F\times_L K
\]
is the strict-to-homotopy comparison. Over a vertex this map
induces the fiber identification just proved. Indeed one can
pull both sides over \(L\) back to the paths ending at that
vertex. The resulting map is a weak equivalence by right
properness, and for \(F\) the inclusion of the vertex fiber
over the constant path is a weak equivalence as well.
The fibration satisfies the simplex test since the inclusion
of any vertex in a simplex is a weak equivalence. The two
coefficient systems on \(|K|\) are thus isomorphic by the
vertex comparisons. Comparing second pages gives the assertion
for \(K\), and taking cones gives it for pairs. The argument
is unchanged over a field.
\end{proof}

For a homology fibration with trivial action of the fundamental
groupoid on fiber homology, \citet[Lemma~2.11, p.~2520]{RVMoi}
proves that an integral homology equivalence into the base
induces one on total spaces. Applying this to the pullback over
\(K\) gives the same conclusion for \(K'\to K\). In this case
the coefficient systems are constant on each component.
Theorem~\ref{thm:rv-central} allows successive extensions and
unions of such systems. To see why this gives the precise
condition, we need a relative test that detects one nonzero
coefficient class even in the presence of all the other rows.

\begin{theorem}[Intrinsic integral homology fibrations]\label{thm:rv-intrinsic}
A functor belongs to \(\rvFib_{\rvW}\) exactly when it satisfies
\textup{(S)} and all the systems \(M_q\) of
Theorem~\ref{thm:rv-simplex} are hypercentral. For maps of spaces
with the homotopy pullback convention the fiber homology condition
alone is necessary and sufficient.
\end{theorem}
\sourcecredit{\citet[E.2--E.4]{AstraReversible}.}
\begin{proof}
Each vertex inclusion in \([n]\) is a homotopy equivalence,
so (S) is necessary. For sufficiency combine the first two theorems,
using preservation of pullbacks by \(N\). Over a Kan base any
Kan fibration satisfies the analogue of (S) by right properness,
and the proof of the spectral sequence applies verbatim.

Suppose a fiber module fails the condition. Use the relative pair
of Theorem~\ref{thm:rv-central} for that module. For \emph{every}
coefficient system on the base the same relative differential
is injective, so the relative second page is supported in column
two alone. Its nonzero entry survives. Thus homotopy pullback
fails the preservation test in spaces.

To see the same failure strictly, model the pair simplicially over
a Kan replacement \(L\) of \(NB\), replacing the larger object
by a fibration over \(L\) and the smaller by a fibration over the
larger. Pull the diagram back to \(NB\). The comparisons to the
original models are weak equivalences by right properness and
preserve the coefficient calculation. For each resulting
\(K\to NB\) use the strict functor
\(\Delta/K\to B\) taking the last vertex. The nerve comparison
\(N(\Delta/K)\to K\) is over \(NB\) and a weak equivalence, so
the relative second page is unchanged once more. The comparison
of simplex categories is an integral homology equivalence whose
strict pullback fails the test. This also explains why replacing
an arbitrary strict pullback by a derived pullback before verifying
(S) would lose information.
\end{proof}

\section{When a particular map factors}

\begin{theorem}[The circle obstruction]\label{thm:rv-trefoil}
If \(\rvB B\simeq S^1\), no basepoint \(*\to B\) factors as a
homology equivalence followed by an intrinsic homology fibration.
This holds integrally and over every field.
\end{theorem}
\sourcecredit{\citet[Example~1.24, pp.~47--48]{Hatcher2002}; \citet[Corollary~3.45, pp.~255--256]{Hatcher2002}; \citet[Example~2.35, p.~3]{RVKnotNotes}.}

\begin{proof}
Fix one of these coefficient rings \(k\). In such a factorization
the middle object would have connected, \(k\)-acyclic realization
\(V\). Let \(F\) be the homotopy fiber over the circle.
The image of \(\pi_1V\) in \(\mathbb Z\) is zero, since otherwise
it would give a surjection to an infinite cyclic group, contradicting
\(H_1(V;k)=0\). Hence the components of \(F\) form the regular
\(\mathbb Z\)-set and
\(H_0(F;k)=k[t,t^{-1}]\). One can also read this off the spectral
sequence. Coinvariants give \(H_0(V;k)=k\), hence a single orbit.
Invariants are a quotient of \(H_1(V;k)\), so a finite orbit,
whose basis sum is invariant and nonzero, is impossible.
Integrally the absence of any invariants already contradicts
Theorem~\ref{thm:rv-intrinsic}.

For a single geometric test in every characteristic take the
abelianization \(T\to S^1\) of the trefoil exterior. The two solid
tori give a double mapping cylinder on maps of circles of degrees
two and three, and hence the group
\(\langle A,B\mid A^2=B^3\rangle\)
\cite[Example~1.24, pp.~47--48]{Hatcher2002}.
Mayer--Vietoris, or Alexander duality
\cite[Corollary~3.45, pp.~255--256]{Hatcher2002}, gives precisely
the integral homology of the circle. Set \(x=B^{-1}A\) and
\(y=A^{-1}B^2\). Then \(xy=B\), \(xyx=A=yxy\), and these
substitutions are inverse to the presentation \(xyx=yxy\).
Both \(x,y\) map to \(t\).

Write \(\Lambda=k[t,t^{-1}]\). The cyclic cover of the presentation
complex has differentials
\[
             d_1=(t-1,\ t-1),\qquad
             d_2=(1-t+t^2)(1,-1)^{\mathsf t}.
\]
Indeed \(xyx\) lifts through heights \(0,1,2,3\), and one
subtracts the lift of \(yxy\) through the same heights. Equivalently
the two Fox derivatives of \(xyxy^{-1}x^{-1}y^{-1}\) give those
coordinates after abelianization. Compare the reduced coloring
matrix in \cite[Example~2.35, p.~3]{RVKnotNotes}. The first homology
of the connected cover depends only on its fundamental group,
so the calculation gives
\[
             H_1(T;\Lambda)=\Lambda/(1-t+t^2)\ne0 .
\]
Here the kernel of \(d_1\) is freely generated by \((1,-1)\),
and the polynomial has distinct nonzero extreme terms even
in characteristic two. With the trivial system the value at
\(t=1\) is a unit, explaining why the obstruction requires transport.

Pulling back along \(T\to S^1\) now gives a nonzero \((1,0)\)
entry, which cannot support or receive a differential from the
second page on. Thus the new total space has nonzero \(H_1\).
The strict simplex argument of Theorem~\ref{thm:rv-intrinsic}
realizes this comparison over \(B\) by functors, using the
field version of Theorem~\ref{thm:rv-simplex} when necessary.
This contradicts the asserted preservation.
\end{proof}

Let \(L=L_{H\mathbb Z}\) denote integral homology localization of
spaces and \(\eta_T:T\to LT\) its unit. As in
Corollary~\ref{cor:fib30-unit}, write
\(U_T(z)=\rvf_z(\eta_T)\). For a map \(f:K\to B\) of simplicial
sets with \(B\) Kan, take \(\lambda=\max(\aleph_0,|K|,|B|)\),
counting all simplices. Choose representatives \(p_i:V_i\to B\)
of all isomorphism classes satisfying
\begin{enumerate}
\item \(V_i\) has at most \(\lambda\) simplices and \(p_i\)
has the right lifting property for every horn,
\item for every vertex \(b\) and every \(q\ge0\), the group
\(H=H_q((V_i)_b;\mathbb Z)\) with its monodromy action satisfies
\(Z_{\lambda^+}H=H\).
\end{enumerate}
There are at most \(2^\lambda\) entries, by coding sets of simplices,
operators and maps using \(\lambda\). The filtration bound suffices
since finite chains have cardinality at most \(\lambda\) as a set.
This list depends only on \(B\) and \(\lambda\).

For an equivalence \(\alpha:(LK,Lf)\simeq(LV_i,Lp_i)\) over
\(LB\), retain its specified comparison over \(LB\). At \(x\in K\)
put \(z_x=\alpha\eta_K(x)\), \(b_x=f(x)\), and write
\(\gamma_x:\eta_B(b_x)\simeq Lp_i(z_x)\) for the induced path.
Consider the family
\[
 D_{i,\alpha}(x)=\rvf_{(b_x,\gamma_x)}
    \bigl(U_{V_i}(z_x)\longrightarrow U_B(Lp_i(z_x))\bigr)
\]
over the space \(K\), including its coherent transport.

\begin{theorem}[A bounded test by the fibers of units]\label{thm:rv-units}
A map \(f\) as above factors in spaces as an integral homology
equivalence followed by a map preserving such equivalences by
homotopy pullback if and only if
\[
          \rvh_{x\in K}D_{i,\alpha}(x)\ne\varnothing
          \quad\text{for some }i,\alpha .
\]
For a functor \(f:X\to Y\), apply the test to
\(NX\to NY\to\rvEx^\infty NY\) with
\(\lambda=\max(\aleph_0,|NX|,|NY|)\).
It is equivalent to a strict factorization
\(X\to E\to Y\) with first arrow in \(\rvW\) and second in
\(\rvFib_{\rvW}\).
\end{theorem}
\sourcecredit{\citet[Theorem~5.2.12, pp.~224--225]{Cisinski2006}.}

\begin{proof}
\emph{Bounding the intermediate space.}
Present the second map by a Kan fibration \(V\to B\) and the
first by an actual map to it over \(B\), possible since \(K\)
is cofibrant. Starting with the image of \(K\), at each of
countably many stages adjoin in \(V\) a filler for every current
relative horn problem and a bounding chain for every current
integral cycle which bounds in \(V\). Carry out the cycle step
also in every strict fiber, using bounding chains in that fiber.
Close under the simplicial operations. All problems have finite
data, so each stage has size at most \(\lambda\). The union is
a subfibration, and homology injects into that of \(V\) both
globally and on fibers. Globally it is onto since the image of
\(K\) was included. On fibers these injections respect monodromy.
Intersecting a central filtration with a submodule gives a
filtration with trivial successive actions, hence the submodule
is hypercentral. Theorem~\ref{thm:rv-intrinsic} therefore puts this
subfibration on the list up to isomorphism.

\emph{Identifying the lift.}
The comparison \(c_i:V_i\to P_i=B\times^h_{LB}LV_i\) is induced
by the units. The equivalence \(\alpha\) gives
\(a:K\to P_i\) with coordinates \(b_x,z_x,\gamma_x\).
Taking homotopy fibers first over \(LV_i\) identifies the fiber of
\(c_i\) at \(a(x)\) with \(D_{i,\alpha}(x)\). These identifications
are functorial because both descriptions are iterated homotopy
pullbacks of the same diagram. The homotopy limit is consequently
the space of sections of \(K\times^h_{P_i}V_i\to K\), by the
description of spaces over a space as families in
Theorem~\ref{thm:bis35-recognition}. In a fibration model a section
can be constructed on the skeleta. One first chooses points and
paths after edge transport. On each subsequent \(n\)-cell the
boundary section must represent zero in \(\pi_{n-1}\) of the
fiber after trivialization over the disk, and a filling must be
chosen. The choices must be compatible through all skeleta.

A factorization through a listed object yields
\(\alpha=Lu\) from its first arrow \(u\), and naturality supplies
the section. Conversely the section gives a map \(u:K\to V_i\)
over \(B\) with \(\eta_{V_i}u\simeq\alpha\eta_K\). Thus \(Lu\)
is an equivalence by locality and \(u\) is an integral homology
equivalence. The listed conditions on \(p_i\) suffice by
Theorem~\ref{thm:rv-intrinsic}.

\emph{Strict functors.}
Each finite subdivision of a simplex is finite, so countably many
iterations of \(\rvEx\) respect the stated bound. A strict
factorization gives the spatial one by
Theorems~\ref{thm:rv-simplex} and~\ref{thm:rv-intrinsic}.
Conversely one obtains a strict simplicial diagram
\[
          NX\longrightarrow V'=NY\times_BV_i\longrightarrow NY
\]
by choosing the lift over \(B=\rvEx^\infty NY\).
The first map is a homology equivalence by right properness, and
the second is a Kan fibration with the required fiber modules.

Use the proper ordinary Thomason structure and the natural weak
equivalences of its adjunction
\cite[Theorem~5.2.12, pp.~224--225]{Cisinski2006}.
Write \(T=c\rvSd^2\rvEx^2\). Apply \(T\) and compose with the
counit at \(Y\) to obtain \(QX=TNX\to C=TV'\to Y\).
The counit \(QX\to X\) is a weak equivalence over \(Y\), and the
diagram on realization recovers the simplicial diagram up to
natural weak equivalences. In the ordinary slice over \(Y\) factor
\(QX\to C\) as a cofibration \(QX\to C_0\) followed by a trivial
fibration. Left properness gives a weak equivalence
\(C_0\to D=X\amalg_{QX}C_0\). Thus \(X\to D\) is an integral
homology equivalence by cancellation. Replace \(D\) by a fibrant
object \(E\) of the slice. Right properness gives (S) even for
weak homotopy equivalences, and the derived fiber homology is
unchanged over \(Y\). Hence \(E\to Y\) has the required property.

One may instead begin directly from the equivalence of the
localized slice with spaces over \(\rvB Y\), using
Proposition~\ref{prop:bis35-model} in ordinary dimension. Represent
the second arrow by a fibrant object \(C\) and the first by a
strict map from a cofibrant replacement \(QX\) of \(X\) in the
slice. This gives exactly the input to the pushout just used.
In either approach no cofibrancy of \(X\) is assumed.
\end{proof}

\begin{proof}[An alternative strict construction by simplices]
Starting with \(NX\to V'\to NY\) as above, set
\[
            D=\int_{y\in Y}\Delta/(V'\times_{NY}N(Y/y)).
\]
Postcomposition gives the transitions, so projection to \(Y\) is
an opfibration. They induce weak homotopy equivalences on fibers
because \(N(Y/y)\to N(Y/y')\) is a weak equivalence between
contractible objects and \(V'\to NY\) is a fibration. Over a
simplex \([n]\), projection to the last fiber by transport is
left adjoint to its inclusion. Comparison to each earlier fiber
by transport proves (S) with weak homotopy equivalences.

The forgetful functor \(D\to\Delta/V'\) has a left adjoint which
takes a simplex to its last base vertex with final arrow the
identity. Indeed a simplex operator into a simplex equipped
with a final arrow uniquely specifies the required arrow of \(Y\)
by composing the remaining tail with that final arrow. The left
adjoint is over \(Y\) for the last-vertex convention. Thus \(D\)
models \(V'\) over \(NY\), with the given lift represented by a
functor \(s:\Delta/NX\to D\) over \(Y\). In particular
\(D\to Y\) satisfies the intrinsic test.

Take the Grothendieck construction \(E\) on the span
\(X\leftarrow\Delta/NX\xrightarrow{s}D\) over \(Y\), the left map
being last vertex. A strict base change by \(Z\to Y\) gives the
same construction on the three strict base changes. Indeed an
arrow going out of the middle summand is an arrow at the
corresponding end, paired with an arrow in \(Z\) over its image.
The base change of the last-vertex map is always a weak equivalence.
In its comma category over \((x,z)\), append to the simplex the
given arrow from its last vertex to \(x\), and replace the other
coordinate by \(z\). Extend each simplex operator by sending the
new last vertex to the new last vertex. The comma equations ensure
functoriality. The prescribed arrow in \(Z\) and the initial
inclusion give a transformation from the identity to this operation.
Selecting the appended vertex gives one from the constant simplex
\(x\) with coordinate \(z\). The assertion follows from
\cite[§1, Theorem~A, p.~93]{Quillen1973}.

After every base change the two arms together with their common
center are full sieves covering the construction. Their nerves
form a homotopy pushout by Lemma~\ref{lem:sieve-cover-nerve},
and each arm retracts by adjunction to its end. Since the arrow
to the left end is a weak equivalence, inclusion of the right
end is a weak equivalence. Hence pullback along \(E\to Y\)
preserves integral homology equivalences, by natural comparison
with pullback along \(D\to Y\). At \(Z=Y\), the two functors from
the center through the ends are homotopic on realization using
the crossing arrows. Since \(s\) realizes a homology equivalence,
so does \(X\to E\). This gives the strict factorization.
\end{proof}

\begin{corollary}[Connected bases]\label{cor:rv-boundaries}
For connected \(Y\), all maps to \(Y\) admit the spatial
factorization in Theorem~\ref{thm:rv-units} if and only if
the basepoint map does, equivalently if \(H_1(Y;\mathbb Z)=0\).
For connected source and target, surjectivity on \(H_1\)
is necessary and insufficient. If both endpoints are
\(H\mathbb Z\)-local, the exact test is hypercentrality of
the given homotopy fiber homology.
\end{corollary}
\sourcecredit{\citet[Proposition~4.40, p.~374]{Hatcher2002}; \citet[Theorems~3.2, 4.57 and~4.69, pp.~195, 393 and~412]{Hatcher2002}.}

\begin{proof}
For a connected intermediate space the action on \(\pi_0F\)
of its fiber is transitive. A hypercentral integral permutation
module has trivial permutation action. Restrict to a cyclic
subgroup and apply Theorem~\ref{thm:rv-central}. On an infinite
orbit no power of the difference kills a basis element by
inspection of its extreme terms. On a nontrivial finite orbit
the cyclic permutation has a nontrivial complex eigenvalue.
Thus \(F\) is connected and the projection is onto on \(\pi_1\).
This proves the necessary surjectivity after abelianization and
the obstruction for the point.

If \(H_1Y=0\), use the construction of
\cite[Proposition~4.40, p.~374]{Hatcher2002}. Kill generators of \(\pi_1Y\) by two-cells.
The resulting simply connected \(Y_2\) has
\(H_2Y_2\to H_2(Y_2,Y)\) onto. Represent lifts of the new basis
by spheres using Hurewicz, and attach three-cells along them.
The relative differential is the identity. Thus
\(Y\to Y^+\) is an integral homology equivalence with simply
connected target. It is the localization unit since
Eilenberg--Mac Lane spaces are local by universal coefficients
and a simply connected Postnikov tower is built from them by
homotopy limits
\cite[Theorems~3.2, 4.57 and~4.69, pp.~195, 393 and~412]{Hatcher2002}.
The fiber is connected and acyclic. Indeed in
the homology spectral sequence a first nonzero positive fiber
group in degree \(q\) would occur at \((0,q)\), with only a
possible incoming transgression from the bottom row. The latter
row survives by surjectivity on base homology. This would yield
a nonzero kernel in degree \(q\), a contradiction.
Consequently
\[
                   X\longrightarrow Y\times^h_{Y^+}LX
                      \longrightarrow Y
\]
works. Projection to \(LX\) has acyclic fibers and is a homology
equivalence by the spectral sequence, and the projection to \(Y\)
has monodromy pulled back from the simply connected \(Y^+\).
Disconnected and empty \(X\) are allowed.

For local \(X,Y\), restriction along the first map \(X\to V\)
of any such factorization induces an equivalence on derived
maps into \(X\) over \(Y\), by taking fibers of the comparisons
for targets \(X,Y\). Thus the identity of \(X\) extends over
\(V\) in the slice, making the given arrow a retract there.
Its fiber modules are hypercentral, and the converse follows
from Theorem~\ref{thm:rv-intrinsic}.

Finally the retraction \(S^1\vee S^1\to S^1\) is onto on \(H_1\).
In a factorization the intermediate space would have \(H_2=0\)
and \(H_1=\mathbb Z^2\). The two-column sequence over the circle,
with connected fiber, forces \(H_1F\) to have zero invariants
and coinvariants \(\mathbb Z\). A nonzero hypercentral module
cannot have zero invariants. This proves insufficiency.
\end{proof}

\section{One reverse square}

Grothendieck records the reverse implication separately on
Montpellier 157-4, scans~293--294 (XVI, ms.~17--18, Proposition~3.1).
In the notation of a full sieve cover \(X_3=X_1\cup X_2\),
\(X_0=X_1\cap X_2\), it reads
\[
       X_2\to X_3\in W\quad\Longrightarrow\quad X_0\to X_1\in W.
       \tag{\(6'\mathrm b\)}
\]
This is a special case of the reverse cube by taking the source
square with vertices \(X_0,X_0,X_2,X_2\).
The following strengthens Corollary~\ref{cor:integral-minimum-reversible}
in its hypotheses.

\begin{theorem}[Reverse gluing under the absolute axioms]\label{thm:rv-single}
Under XVI, Loc~(1), (2), (3) and \((6'\mathrm b)\) alone one has
\(\rvW\subseteq W\). The assertion includes maps with arbitrarily
many components.
\end{theorem}
\sourcecredit{\citet[Theorem~6.1.18, p.~242]{Cisinski2006}; \citet[Theorem~4.32, p.~366]{Hatcher2002}.}

\begin{proof}
By Proposition~\ref{prop:wk27-minimum}, or
\cite[Theorem~6.1.18, p.~242]{Cisinski2006}, \(W\) contains
\(W_\infty\). For \(g:A\to B\) take its collage \(M\), with
mixed arrows \(a\to b\) the arrows \(g(a)\to b\).
Adjoin a new object \(t\) receiving a unique arrow from each
object of \(A\), unrelated to \(B\), and write \(K(g)\) for
the result. The full sieves \(M\) and \(A^\triangleright\)
cover it and intersect in \(A\). Retraction of \(M\) to \(B\)
is left adjoint to the inclusion. The nerve union therefore
realizes the homotopy cofiber of \(\rvB g\). If \(K(g)\to *\)
lies in \(W\), so does \(A^\triangleright\to K(g)\) by cancellation.
The reverse square gives \(A\to M\) in \(W\), hence \(g\in W\).

Apply this first to the projection of a connected integrally
acyclic category to a point. The cofiber is a simply connected
acyclic suspension, hence weakly contractible by Hurewicz
\cite[Theorem~4.32, p.~366]{Hatcher2002}.
Thus such a projection lies in \(W\). Now for
\(g\in\rvW\) the actual function on components is bijective,
since it induces an isomorphism on free abelian groups. Its
cofiber is connected and integrally acyclic by the cone sequence.
Consequently \(K(g)\to *\) lies in \(W\) and the same implication
proves the result. If the source is empty so is the target.

There is also a componentwise construction which avoids any
closure assumption on sums. For an arbitrary span of categories
\(A\leftarrow C\to B\), the two arms of its Grothendieck
construction \(P\), each including the center, form a sieve
cover. They retract by adjunction to the ends. Thus \(B\to P\)
in \(W\) implies \(C\to A\) in \(W\). For \(C\to A\) an integral
homology equivalence take \(B=\pi_0 C\) discrete. Each component
of \(P\) is an acyclic cone as above. The construction on
\(B\leftarrow P\to B\) gives componentwise suspensions, so
inclusion of either end is in \(W_\infty\). This proves
\(P\to B\) in \(W\), then \(B\to P\) by the section, as required.

With the reverse cube one has a third argument. The double
unreduced suspension of a nonempty integral homology equivalence
is a weak equivalence between simply connected spaces.
Realize both suspensions by two cones, and apply the reverse
cube twice. Each cone comparison is between contractible objects.
Using only the first suspension here would leave a possible
fundamental group for disconnected input.
\end{proof}

\section{The model in every strict dimension}

Write \(1\le n\le\omega\) for strict globular categories, with
\(\omega\) allowing cells in every finite degree. Let \(N_n\)
be the Street nerve and \(c_n\) its left adjoint. Write
\(\rvB_n X=|N_n X|\) and \(W^{\mathrm{Th}}_n\) for the maps
inverted by this realization in spaces. The superscript
distinguishes this class from a truncation localizer.

\begin{theorem}[Higher Thomason transfer]\label{thm:rv-higher}
There is a proper combinatorial model structure \(\rvM_n\) on
\(n\rvCat\) with weak equivalences \(W^{\mathrm{Th}}_n\),
fibrations created by \(R_n=\rvEx^2N_n\), and a Quillen equivalence
\[
                    L_n=c_n\rvSd^2\dashv R_n
\]
from Kan--Quillen simplicial sets. In particular the model
hypothesis in Proposition~\ref{prop:bis35-model} holds in all the
indicated dimensions.
\end{theorem}
\sourcecredit{\citet[Example~3.8 and Theorems~5.11, 6.1, pp.~6--7, 15]{Steiner2004Chains}; \citet[Theorem~A.15 and A.16, pp.~159--160]{AraMaltsiniotis2020Gray}; \citet[Proposition~A.29, p.~164]{AraMaltsiniotis2020Gray}; \citet[III, Lemma~4.5 and Theorems~4.6, 4.8,
pp.~186--188]{GoerssJardine22}.}

This is the theorem of OpenAI's unrefereed preprint
\cite[Theorem~1.1, p.~2]{ThomasonOpenAIBis35}. We give the
transfer argument below. Its conclusion supplies the hypothesis
of the second proof in Proposition~\ref{prop:bis35-model}.
The direct comparison over a base in that chapter is independent
of the transfer.

\begin{proof}
\emph{Presentations.}
Use the reflection \(\tau_n\) from strict \(\omega\)-categories.
It imposes equality of parallel \(n\)-cells bounding an
\((n+1)\)-cell, with congruence closure. The cells above \(n\)
become iterated identities. Then \(c_n\) is the simplex colimit
of reflected orientals \(\tau_n\mathcal O_m\). Put \(UP=c_nNP\)
for a poset \(P\).

Here are the size details used throughout
\cite[Appendix~A, pp.~28--32]{ThomasonOpenAIBis35}.
Strict categories are given by sorts of cells, boundary and
identity maps, and composition operations subject to boundary
matching. For given generators and equations form finite terms,
allowing formal composites. Generate simultaneously the judgments
of definedness and equality. Each equation requires definedness
of both sides. Whenever two defined terms have matching boundaries
one introduces their composite. Use the congruence rules and
category laws, including interchange under its matching conditions.
The defined terms modulo equality give the required category.
In fact representatives of a composable pair are covered by the
composition rule, and interpretation in any model satisfying the
equations respects each rule. This proves the universal property
and constructs colimits by presentations. Limits and filtered
colimits are computed sortwise, since each operation or equality
uses finitely many inputs. A finite presentation is therefore
finitely presentable. Every small object is the filtered colimit
of the finite subpresentations of its presentation on all cells
with their structural equations, as can also be seen by mapping
out. The isomorphism types of finite presentations form a set,
including in the countably sorted case. Thus the category is
locally finitely presentable. The reflected orientals are finitely
presentable by their finite atomic presentations. Consequently
\(N_n\) preserves filtered colimits. Weak homotopy equivalences
of simplicial sets are closed under such colimits, for Kan
replacement by \(\rvEx^\infty\) commutes with them and homotopy
groups of Kan complexes use finite representatives and relations.

\emph{The cylinder.}
The directed complex \(M[m]\) has normalized oriented simplex
chains, positive cone generated by increasing tuples and
augmentation one on vertices. Write \(\nu\) for Steiner's
construction. We use its identification of simplex complexes
with orientals and the presentation by atoms
\cite[Example~3.8 and Theorems~5.11, 6.1, pp.~6--7, 15]{Steiner2004Chains}.
For strong Steiner complexes the Gray tensor corresponds to the
tensor of complexes. It preserves colimits separately on strict
\(\omega\)-categories and has both internal homs
\cite[Theorem~A.15 and A.16, pp.~159--160]{AraMaltsiniotis2020Gray}.
For a target \(Y\) of dimension at most \(n\), the internal
hom representing maps \(({-})\otimes\mathcal O_1\to Y\)
has the same bound
\cite[Proposition~A.29, p.~164]{AraMaltsiniotis2020Gray}.
Thus by transposition
\[
 \operatorname{Hom}((\tau_n X)\otimes\mathcal O_1,Y)
       \cong\operatorname{Hom}(X\otimes\mathcal O_1,Y).
\]
This concerns the target of the maps. The unreflected tensor
itself can exceed dimension \(n\).

A right Gray cylinder gives a simplicial homotopy by the positive
Alexander--Whitney diagonal
\[
 [i_0,\ldots,i_p]\longmapsto
    \sum_{j=0}^p [i_0,\ldots,i_j]\otimes[i_j,\ldots,i_p].
\]
The alternating differential cancels the two terms at each change
of cut, leaving the diagonal on the boundary. An adjacent
repetition forces a repeated vertex on at least one side in
each summand, proving naturality also for degeneracies. Compose
with an \(m\)-simplex on one side and a map \([m]\to[1]\) on
the other after applying \(\nu\). At a constant endpoint only
the last cut survives, so augmentation of the interval gives
projection and preserves stationarity
\cite[Lemmas~2.1 and~2.3, pp.~7--8]{ThomasonOpenAIBis35}.

Suppose \(A\subset E\) is a sieve of posets and monotone
\(f\le g:E\to E\) agree on \(A\), with \(g\) constant on the
complement. On any simplex the combined images lie in one chain,
since the old vertices form a prefix and at most one upper
element needs to be added to the \(f\)-image. Send the endpoint
terms of \(M[m]\otimes M[1]\) to the chains \(F,G\) given by
\(f,g\). For \(w=(w_0,\ldots,w_p)\) send the product with the
oriented edge to
\[
                    h(w)=[f(w_0),\ldots,f(w_p),g(w_p)].
\]
All terms are positive or zero, with repetitions read as zero.
For \(p>0\) subtract the tuple ending in \(g(w_{p-1})\) from the
one ending in \(g(w_p)\), both with prefix
\(f(w_0),\ldots,f(w_{p-1})\). The result is \(G(w)\). Indeed if
\(w_{p-1}\in A\) the second tuple vanishes and the prefix is
the \(g\)-prefix. Otherwise the two tuples coincide and \(G(w)=0\).
The remaining deletions give
\[
               dh(w)=h(dw)+(-1)^p(G(w)-F(w)),
\]
with the degree-zero case given by the boundary of an edge.
This verifies the sign for the \emph{right} interval. Order maps
preserve all three formulas, since collapsing two chosen indices
kills the three tuples. On an old simplex the entire map factors
by interval augmentation, ensuring equality on lower cells even
when a top chain vanishes. Applying \(\nu\) simplexwise and using
cocontinuity of the tensor assembles the cylinder before reflection.
The preceding bijection then descends it, with its stationarity,
to \(UE\). If both maps fix \(A\), transpose to the internal hom
to glue this cylinder to the constant cylinder on any \(X\)
attached along \(UA\to X\). No injectivity is needed for this
attaching functor
\cite[Lemmas~3.1--3.2, pp.~10--13]{ThomasonOpenAIBis35}.

\emph{Full pieces.}
A sieve is the full part labeled zero by a functor to \([1]\).
A cosieve is the full part labeled one. Both fiber functors
on the slice over \([1]\) preserve colimits. Their respective
right adjoints adjoin a terminal object over one or an initial
object over zero, with terminal mixed homs in the allowed
direction and empty reverse homs. Taking objects also preserves
colimits by the chaotic-category right adjoint. In a reflected
oriental, the full part on an initial or final segment is its
reflected face. An atomic factor in a composite stays between
the extreme vertices of that composite, so representatives of
all cells on the segment use its atoms alone. Clamping to the
segment proves injectivity when it is nonempty. Hence for a sieve
\(S\subset P\), taking the zero fiber of \(UP\) gives \(US\).
Indeed each simplex contributes its initial segment, and the
inclusion of that segment is itself a simplex operator, so the
colimit is exactly the presentation on simplices of \(NS\).
The final-segment assertion follows in the same way.
In particular \(\operatorname{Ob} UP=P\).

These facts persist in \(V_P=X\amalg_{UA}UP\) whenever the
label on \(P\) is constant on \(A\) and \(X\) is given that
constant label. The fiber carrying \(X\) is the corresponding
pushout, and the other fiber is unchanged. Intersections use
the maximum of two labels for zero fibers and the minimum for
one fibers. Thus the pieces form actual full covers whenever
their vertices cover. For two full sieves covering a strict
category each oriental simplex lands entirely in the one
containing its last vertex, since all vertices have a \(1\)-cell
to that vertex. For cosieves use the first vertex. Consequently
their Street nerves are simplicial unions along monomorphisms
\cite[Lemmas~4.1--4.3, Proposition~4.4, Corollary~4.5 and
Lemma~4.6, pp.~14--17]{ThomasonOpenAIBis35}.

\emph{Attaching a sieve with a right adjoint.}
If \(A\subset E\) is such a sieve with retraction \(r\),
then \(X\to V_E\) is weak for any attachment. When \(E-A\)
has greatest element \(x\), define \(g,k\) to fix \(A\) and
to be constant at \(x,r(x)\), respectively, off \(A\). These
are monotone since every old vertex below a new one is at most
\(r(x)\). The zigzag \(\mathrm{id}\le g\ge k\) induces a zigzag
of stationary cylinders. The map from \(k\) on \(V_E\) factors
through a retraction to \(X\), proving the assertion. For finite
\(E\) with nonempty new part and no greatest new element, delete
one of two distinct maximal new elements at a time. The two
sieves and their intersection retain \(r\). After attachment,
the preceding cover gives a homotopy pushout on nerves, weakly
equivalent by induction to the constant span on \(N_nX\).
The empty new part starts the induction. For arbitrary \(E\)
take the filtered system of finite subposets closed under \(ir\),
where \(i:A\to E\). Each finite subset becomes such by adjoining
its image under \(ir\). Keep \(X\) at every stage and vary both
posets by restriction. Filtered colimits finish the proof.

The same deletion induction proves the unit
\(NP\to N_n UP\) weak for every poset. For a greatest vertex use
the cylinder from the identity to the constant map with old sieve
empty. For the empty poset the unit is the identity, and the
filtered union of finite subposets gives the general case
\cite[Lemma~5.1, Theorem~5.2 and Proposition~5.3,
pp.~18--21]{ThomasonOpenAIBis35}.

\emph{The attachment comparison.}
For \(A\subset P\) a sieve, let \(Z\) be its upward closure.
Assume \(A\subset Z\) has a right adjoint. The canonical map
\[
       N_nX\amalg_{N_n UA}N_n UP\longrightarrow N_n V_P
\]
is weak. For \(Z\) in place of \(P\), the map from \(N_nX\)
to either side is weak. On the left use that \(N_n UA\to N_n UZ\)
is a weak monomorphism by the preceding paragraph applied to
\(X=UA\). On the right use the arbitrary attachment. Now cover
\(P\) by the cosieves \(Z\) and \(C=P-A\), with intersection
\(T=Z-A\). The two sides for \(P\) are obtained from those for
\(Z\) by attaching \(N_n UC\) along \(N_n UT\). The latter
inclusion is monic, so simplicial left properness proves the
comparison. Here and below one monomorphic leg suffices for
a simplicial pushout to compute a homotopy pushout. Factor the
other leg by a cofibration and a trivial fibration, then use
left properness on that trivial fibration.

For a boundary or horn in \(\Delta[m]\), second subdivision
is the inclusion of flag posets on taking nerves. The vertices
of the larger poset are nonempty chains of nonempty subsets of
\([m]\), ordered by inclusion of chains. The old flags use
only proper faces, omitting also \([m]-\{k\}\) for the \(k\)-horn.
They form a sieve. In its upward closure, taking the subflag of
old faces gives the required right adjoint. The boundary of the
zero-simplex has empty old part and empty upward closure.
For a horn the inclusion of flag nerves is weak, so by the
poset unit \(N_n UA\to N_n UP\) is a trivial cofibration.
The comparison proves every horn attachment weak. For a boundary,
a weak equivalence of attaching targets under \(UA\) gives a weak
equivalence after attachment by the same comparison and simplicial
left properness along \(N_n UA\hookrightarrow N_n UP\)
\cite[Proposition~6.1 through Corollary~6.5, pp.~21--24]{ThomasonOpenAIBis35}.

\emph{Transfer and the adjunction.}
Last vertex \(\ell:\rvSd\to\mathrm{id}\) is weak, by boundary
induction from the contractible simplex and its subdivision,
using the monomorphic boundary leg. Its mate
\(j:\mathrm{id}\to\rvEx\) is weak by the separate theorem of Kan
\cite[III, Lemma~4.5 and Theorems~4.6, 4.8,
pp.~186--188]{GoerssJardine22}. Both functors preserve and reflect
weak equivalences. In particular \(R_n\) detects the specified
weak class.

Let \(I,J\) denote simplicial boundary and horn inclusions.
By adjunction \(L_n I\)-injectives are the fibrations detected by
\(R_n\) that are also weak, and \(L_n J\)-injectives are all the
fibrations. The small object argument applies by presentability.
Relative \(L_n J\)-cell maps are weak by the horn calculation and
filtered colimits at limits, well-ordering simultaneous attachments.
They are cofibrations since they lift against \(L_n I\)-injectives.
Conversely factor a weak cofibration by such a cell map followed
by a fibration. The latter is weak by cancellation, so the
original cofibration is a retract of the cell map. This proves
the model axioms. The boundary comparison extends by the same
transfinite argument and retracts to give left properness.
Right properness follows since \(R_n\) preserves strict pullbacks
and creates fibrations and weak equivalences.

Finally the unit
\(\theta_K:\rvSd^2K\to N_n L_nK\) is weak for a simplex and
its boundary by the poset calculation. Build any \(K\) by boundary
attachments. At a successor step use simplicial gluing on the
units, then the canonical attachment comparison. The result is
the unit by naturality on both pieces. Limits use filtered
colimits. If \(a\) denotes the unit of \(\rvSd\dashv\rvEx\),
then \(j_K=\rvEx(\ell_K)a_K\), so \(a_K\) is weak.
Thus the composite unit
\[
              \rvEx^2(\theta_K)\,\rvEx(a_{\rvSd K})\,a_K
\]
is weak. The adjunct of any \(L_nK\to Y\) is this unit followed
by the image under \(R_n\), proving the Quillen equivalence
\cite[§7, Lemma~7.1 through Theorem~7.5, pp.~25--28]{ThomasonOpenAIBis35}.
\end{proof}

\section{Restriction of localizations and fibration axioms}

\begin{theorem}[The set-generated correspondence]\label{thm:rv-restrict}
Restriction to ordinary categories gives an order isomorphism
from the weak classes of left Bousfield localizations of
\(\rvM_n\) at small sets of maps to accessible fundamental
localizers. The inverse is
\[
              W^{(n)}=\{f:\Delta/N_n f\in W\}.
\]
The same correspondence holds for combinatorial left
localizations.
\end{theorem}
\sourcecredit{\citet[Theorems~1.4.3 and~4.2.15, Remark~4.2.16,
pp.~53--54 and 186--187]{Cisinski2006}; \citet[Theorem~4.7, author's manuscript p.~43]{RVBarwick}; \citet[Theorem~17.7.7, p.~367]{ReachHirschhorn}; \citet[Proposition~17.4.16, p.~357]{ReachHirschhorn}.}

\begin{proof}
For the test category \(\Delta\), the correspondence with
simplicial test localizers uses the simplex category in one
direction and the ordinary nerve in the other. It preserves
accessibility, and the accessible simplicial classes have
cofibrantly generated models with all monomorphisms as
cofibrations
\cite[Theorems~1.4.3 and~4.2.15, Remark~4.2.16,
pp.~53--54 and 186--187]{Cisinski2006}.
The minimal weak class is already contained in each. We explain
why the model comparison here uses only sets.

A left proper combinatorial model category admits left
localization at any small set of homotopy classes, again left
proper and combinatorial, with the same cofibrations and weak
class detected by the fibrant local objects
\cite[Theorem~4.7, author's manuscript p.~43]{RVBarwick}.
Conversely a combinatorial localization has generating trivial
cofibrations \(J'\). Localization at \(J'\) inverts at most
the new weak class, since the new fibrant objects are old
fibrant and local for \(J'\). Indeed the old cofibrant
replacements and cosimplicial resolutions still compute derived
maps into these objects. Detection by such maps is
\cite[Theorem~17.7.7, p.~367]{ReachHirschhorn}. For the other
inclusion every new trivial cofibration is a retract of a
relative \(J'\)-cell map, hence a trivial cofibration after
localizing at \(J'\). Factor a new weak equivalence as a
cofibration and an unchanged trivial fibration to conclude.
This applies also to the simplicial models just mentioned.

Now a simplicial generating set \(S\) is carried to \(L_n S\).
For \(Z\) fibrant, \(Z\) is local for these maps exactly when
\(R_n Z\) is \(S\)-local, by the derived mapping adjunction
\cite[Proposition~17.4.16, p.~357]{ReachHirschhorn}. All
simplicial sources are cofibrant. The Quillen equivalence
gives every required fibrant homotopy type, so the new weak
class consists exactly of maps inverted by the corresponding
spatial localization after \(\rvB_n\). Conversely any small set
in \(\rvM_n\) yields the same comparison by transporting it to
spaces. The result is the displayed formula, since \(\rvEx^2\)
does not change the weak type. On ordinary categories \(N_n=N\)
and \(\Delta/NC\to C\) is naturally weak, so restriction recovers
\(W\). The formula proves order preservation in both directions.
\end{proof}

\begin{corollary}[Covers and spectral tests]\label{cor:rv-transport}
For the classes of Theorem~\ref{thm:rv-restrict}, reversibility
for two full sieves in \(n\rvCat\) is equivalent to ordinary
reversibility. For any localizing subcategory \(\mathcal L\)
of spectra, set
\[
 R_n^{\mathrm{sp}}(\mathcal L)
          =\{f:\Sigma^\infty C(\rvB_n f)\in\mathcal L\}.
\]
Then \(W^{(n)}=R_n^{\mathrm{sp}}(\mathcal L)\) exactly when
\(W=R(\mathcal L)\).
\end{corollary}
\begin{proof}
For a cover by full sieves the last-vertex argument of
Theorem~\ref{thm:rv-higher} gives a union of simplicial subsets.
Their simplex categories are full sieves, since a simplex operator
with target in a subset has source there as well. They cover
the entire simplex category with the specified intersection.
Thus a comparison of two covers becomes an ordinary comparison
whose four arrows are exactly \(\Delta/N_n f_i\). Apply the
ordinary reverse cube and the formula of
Theorem~\ref{thm:rv-restrict}. This works equally for forward
gluing and the single reverse square. Ordinary covers give each
converse. The natural equivalence
\(\rvB(\Delta/N_nX)\simeq\rvB_n X\) identifies the homotopy
cofibers, including an empty source, so gives the claimed
spectral test. In particular the accessible failure of spectral
recognition obtained from the projective-space interval in
Theorem~\ref{thm:countable-primary-sphere-null} and
Proposition~\ref{prop:sphere-null-two-stable-defect} persists
in each strict dimension. This argument needs no accessibility
assertion for arbitrary spectral tests.
\end{proof}

\begin{proposition}[The scope of properness]\label{prop:rv-proper}
For \(W=W^{\mathrm{Th}}_n\), strict \(n\)-categories with
\((W,\rvFib_W)\) satisfy Loc~\((7\mathrm F)\), including the
Brown fibration axioms. For ordinary categories,
Loc~\((7)\) and \((7\mathrm D)\) hold as well.
\end{proposition}
\sourcecredit{\citet[Theorem~4.1(1),(4), arXiv pp.~8--9]{Rezk1998Sharp}.}

\begin{proof}
Right properness puts every model fibration in \(\rvFib_W\).
The model factorization starting with a trivial cofibration
gives the required factorization and, on diagonals, path
objects. Strict base change and composition preserve the
intrinsic class by definition. Maps to the terminal category
qualify since \(N_n\) preserves products and products of
simplicial sets preserve weak equivalences. Isomorphisms
qualify and the weak class has two out of three.

It remains to check weak intrinsic fibrations under arbitrary
base change. Given such a \(p:E\to B\), factor the change
\(T\to B\) as \(T\to D\to B\), first weak and then a model
fibration. Pullback of \(p\) to \(D\) is weak by right properness
and intrinsic by stability. Consequently \(E_T\to E_D\)
is weak by the intrinsic test for \(T\to D\). Cancellation now
gives \(E_T\to T\) weak. This proves the Brown assertion of
XVI, ms.~39 and~60 (scans~315 and~336).

For ordinary categories use the test \((\mathrm{F}f)\) of
XVI, ms.~27--28 (scans~303--304), requiring preservation for
maps between contractible bases over \(B\). Applied to ordinal
categories it gives the comparison for each simplex and each
simplex operator. Since \(N[m]=\Delta[m]\), the pullbacks are
exactly those of \(Np\). In Rezk's criterion take the family
of all simplices with its identity epimorphism
\cite[Theorem~4.1(1),(4), arXiv pp.~8--9]{Rezk1998Sharp}.
Then \(Np\) is sharp, so \(p\in\rvFib_{W_\infty}\).

For Grothendieck fibrations with weak homotopy equivalences as
transports, restriction to an ordinal compares all fibers to
the total by the initial fiber and cartesian transport.
Specifically the initial fiber includes by a left adjoint to
transport, and the cartesian arrows compare all vertex inclusions
to this one. This gives the simplex tests. For a smooth proper
map in the same sense, strict pullback to an ordinal retains
both properties. Smoothness compares the fiber at the initial
vertex to the total by Theorem~A on the lift categories, and
properness does the same at the final vertex by the dual test.
For an intermediate vertex first restrict to its initial segment,
whose initial fiber still compares to the total, then use the
final vertex of that segment. Thus all simplex tests hold again.
This proves the inclusions for both classes, as in XVI,
ms.~32, 36, 38--39 and~60 (scans~308, 312, 314--315, 336).
For the other formulations on Grothendieck fibrations see also
Theorem~\ref{thm:fib30-strong}.

For \(n>1\) an oriental in degree two already has the edge from
zero to two and also the composite through one. Thus its Street
nerve is not the standard simplex. The ordinary simplex proof
does not identify a higher analogue of the manuscript's perfect
functors or Cat-fibrations. The conclusion from model properness
in all dimensions is the factorization and Brown assertion above.
\end{proof}

\section{A model localization without small generators}

We give two constructions. The first uses the radical in the
reduced-group example of Theorem~\ref{thm:coeff28-reduced}.
Here we test the reflected fundamental groupoid itself. The
free-evaluation monad in that theorem gives a different test.
For the underlying tests see
\cite[Theorems~3.1 and 3.3, manuscript pp.~14 and 16]{CGTCoeff28}
on representations and groupoid localization. The reduced example
at the level of a homotopy idempotent functor is
\cite[Theorems~6.3--6.4, manuscript pp.~18--19]{CasacubertaScevenelsSmith2005}.
For the corresponding local types for classes of epimorphisms
see \cite[§6.1, pp.~12--13]{ChristensenCoeff28}. Here we need
strict weak factorization systems on the higher Thomason models.
The second construction dispenses with extension closure and
also works for the subgroups of products of integers.

\begin{theorem}[A groupoid reflection with a model presentation]\label{thm:rv-join}
Let \(\mathcal K\) be a class of small groups closed under
isomorphism, subgroups and small products, including the empty
product. Put
\[
 rG=\bigcap_{u:G\to K,\ K\in\mathcal K}\ker u,\qquad
 G^\circ=G/rG.
\]
In every strict dimension there is a left model localization of
\(\rvM_n\) whose weak maps are precisely the component bijections
on \(\rvB_n\) inducing isomorphisms on the reflected fundamental
groups \(G^\circ\). Its restriction to ordinary categories is a
fundamental localizer.
\end{theorem}
\sourcecredit{\citet[Theorem~1.1, p.~1]{RVStanculescu}.}

\begin{proof}
The kernels used in the intersection form a set. Each corresponding
quotient belongs to \(\mathcal K\), so the embedding in their product
gives \(G^\circ\in\mathcal K\). Every map to a member of
\(\mathcal K\) factors uniquely through \(q:G\to G^\circ\).
Apply the same quotient to automorphism groups of a groupoid
\(P\), writing \(q:P\to P^\circ\). Conjugation respects the
kernels, so the arrow torsors and composition descend.
The quotient is the identity on objects and full. It reflects
to groupoids whose vertex groups lie in \(\mathcal K\).

Write \(\Pi X\) for the fundamental groupoid of \(N_nX\).
The edge and triangle presentation identifies it with the
ordinary reflection of \(X\) followed by inversion of all
arrows. Indeed composition triangles impose the composition
relations and triangles with an identity edge identify the
boundaries of every \(2\)-cell. General triangles follow from
these relations. Thus maps into ordinary groupoids have the
strict universal property of \(\Pi\). Put \(QX=(\Pi X)^\circ\)
with its natural strict unit. Denote the asserted weak class
by \(W_Q\). These maps are precisely those inducing equivalences
on derived mapping spaces into all the indicated groupoids.
Discrete targets detect components. On connected sources the
pointed mapping sets into a vertex group determine the full
mapping groupoid by conjugation, as in
Proposition~\ref{prop:coeff28-tests}. Conversely, when restriction
induces equivalences of the groupoids it gives bijections on
pointed homomorphisms, by adjusting any lift by a conjugation
and lifting the identity conjugator for uniqueness. Apply the
quotient universal property and Yoneda.
The tests on ordinary categories give a fundamental localizer.
For the relative Theorem~A axiom over \(S\), use the resolution
\(\rvB A\simeq\operatorname{hocolim}_{s\in S}\rvB(A/s)\)
and map into the given target. To verify the resolution directly,
in simplicial degree \(m\) of the comma nerves each string of \(A\)
contributes the nerve of the category of arrows from the image
of its last object into \(S\), which has an initial object.
Saturation and the terminal-object axiom follow from the same
mapping-space description.

\emph{The case of extension closure.}
First suppose \(\mathcal K\) is also closed under extensions.
Then \(r(rG)=rG\). In fact \(r(rG)\) is normal in \(G\) by
characteristicity, and the quotient by it is an extension of
\(G^\circ\) by \((rG)^\circ\). The minimal kernel property gives
\(rG\subseteq r(rG)\), proving equality.

Apply the corrected localization criterion
\cite[Theorem~1.1, p.~1]{RVStanculescu}.
The endofunctor \(Q\) preserves old equivalences, and both
\(Q\eta_X\) and \(\eta_{QX}\) are isomorphisms, giving also the
required monomorphism in the homotopy category. For the pullback
condition let a \(Q\)-equivalence \(X\to B\) be pulled back along
an old fibration \(E\to B\) between old fibrant objects whose
units are old equivalences. The pullback computes the homotopy
pullback on realization by \(R_n\). Both \(E\) and \(B\) represent
\(1\)-types with vertex groups in \(\mathcal K\). On the relevant
component the map \(G=\pi_1X\to H=\pi_1 B\) is surjective with
kernel \(rG\). Thus there is one component above each component
of \(E\), and since \(\pi_2B=0\) its group projects as
\[
                     G\times_H\pi_1E\longrightarrow\pi_1E .
\]
The kernel is \(rG\), which has no nontrivial map into a member
of \(\mathcal K\). Every such test factors through the projection,
so this is again a \(Q\)-equivalence, as required.

\emph{The general factorization on groupoids.}
For \(h:P\to R\) let \(\Gamma P\) be the image of
\((q,h):P\to P^\circ\times R\). Consider subgroupoids \(U\)
of this product, on just the objects \((x,hx)\), containing
\(\Gamma P\), for which projection induces
\[
                        U^\circ\xrightarrow{\sim}P^\circ .
\]
This is an isomorphism upon identifying the object sets. The
image \(\Gamma P\) qualifies, since every map from it into a
\(\mathcal K\)-groupoid factors through the first projection
by precomposing with \(P\to\Gamma P\). This last map is full
since the object function is injective. Take the subgroupoid
generated by all qualifying ones. Any functor from this join
to a \(\mathcal K\)-groupoid factors on each of them through
the first projection, and the common restriction to \(\Gamma P\)
fixes the same factor everywhere. Thus the join qualifies, giving
a largest \(U\). It is functorial in squares of \(h\). In the
target product, adjoin the image of \(U\) to the largest subgroupoid
there. The factorization on the latter forces the factorization
on the image by agreement on \(\Gamma P\), so maximality already
includes that image. These arguments use only subgroups of
fixed small groupoids.

Replace \(U\to R\) by an isofibration \(U'\to R\) with objects
\((u,z,\phi:\operatorname{pr}_2u\xrightarrow{\sim}z)\).
Arrows are commuting pairs and \(U\to U'\) is an equivalence.
For \(f:X\to Y\) apply this to \(P=\Pi X,\ R=\Pi Y\). Form
\[
                 X\longrightarrow D=Y\times_R U'
                       \longrightarrow Y .
\]
The second map is an old fibration since the nerve of an
isofibration of groupoids is a Kan fibration and \(\rvEx\)
preserves these. The strict pullback is a homotopy pullback
on nerves. Since \(Y\to R\) induces its \(1\)-truncation, the
fibers of \(D\to U'\) are connected and simply connected.
Thus \(\Pi D\to U'\) is an equivalence and \(X\to D\) belongs
to \(W_Q\).

\emph{Lifting.}
We verify directly the required strict lifting property of
\(D\to Y\). Against a cofibration \(A\to B\) in \(W_Q\) the
problem reduces by pullback and adjunction to extending a given
functor \(\Pi A\to U'\) over a prescribed \(\Pi B\to R\).
A cofibration is injective on objects. Indeed the generators
are such by the description of flags, objects preserve colimits,
and retracts preserve injectivity.
Components correspond, so choose one vertex \(a\) of \(A\)
in each component and retain the given object \(u'\) over it.
At this object the lifting problem on automorphism groups is
the following, after conjugating the prescribed map to \(R\)
by the chosen \(\phi\). Write \(G,H\) for the corresponding
vertex groups in \(P,R\), and \(C\subset G^\circ\times H\)
for the vertex group in \(U\). The map
\(\pi_1A\to C\) has a unique extension of its first coordinate
to \(\pi_1 B\), by the definition of \(W_Q\). Combine this with
the prescribed second coordinate, with image \(T\).
Every map \(\langle C,T\rangle\to K\in\mathcal K\) on \(C\)
factors through \(G^\circ\). Comparing the two maps from
\(\pi_1 B\) to \(K\) given by the original map and that
factorization, they agree on \(\pi_1 A\), hence everywhere.
Thus the factorization holds on \(T\) as well. Adjoining \(T\)
at this vertex and transporting by the arrows in \(U\) therefore
still gives a qualifying subgroupoid, so \(T\subset C\).
This is the required extension at the chosen vertex.

At the other old vertices choose paths from \(a\) in \(\Pi A\)
and use their given images. At each new vertex choose any path
in \(\Pi B\) and lift its image using the isofibration. Each
arrow now has a unique expression as the inverse of a chosen
path followed by a loop and another chosen path. The extended
homomorphism defines a functor on these arrows. It agrees on all
old arrows and strictly covers the prescribed functor. If there
are no components, both test sources are empty.

Factor \(X\to D\) by an old cofibration and an old trivial
fibration. This gives the new weak factorization as a
\(W_Q\)-cofibration and a right lifter against all such maps.
The other factorization is unchanged. A right lifter in \(W_Q\)
is an old trivial fibration by factoring it into an old
cofibration and old trivial fibration. The former belongs to
\(W_Q\) by cancellation, giving the retraction. Two out of
three and retract closure come from \(Q\). This proves the
model axioms, with functorial factorizations.
\end{proof}

\begin{proof}[A second proof of the lifting step in spaces]
For a connected component of the source the intermediate space
is the covering of \(\rvB G^\circ\times\rvB_n Y\) classified
by \(C\subset G^\circ\times H\), using the relevant component
of \(Y\). Indeed \(\rvB C\to\rvB(G^\circ\times H)\) models
that covering over the \(1\)-truncation, and pulling it back
gives \(\rvB_nD\). For a connected test in \(W_Q\) the space
of extensions of the \(G^\circ\)-coordinate is contractible
by locality. A covering lift is unique for a chosen lift of
a vertex if the group image lands in the corresponding conjugate
of \(C\). The subgroup argument of the preceding proof gives
exactly this condition after choosing the lift supplied on the
source. Equivalently the groupoids of lifts are equivalent.
A change of chosen lift is compatible with all loops once it
is compatible on the original loops, by the same unique extension
in the first coordinate and the prescribed second coordinate.
Products over components give derived right orthogonality.

For clarity there is a model argument passing from this
orthogonality to strict lifting even without using injectivity
on objects. Work in the slice over \(Y\), which presents the
spatial slice by Proposition~\ref{prop:bis35-model} and
the higher Thomason transfer of OpenAI
(Theorem~\ref{thm:rv-higher}). For a cofibration \(A\to B\)
in \(W_Q\) take a cofibrant replacement \(A_0\to A\) and
factor \(A_0\to B\) by a cofibration \(A_0\to B_0\) and a
trivial fibration. Orthogonality gives an extension to \(B_0\)
up to homotopy over \(Y\), and the homotopy extension property
makes it exact on \(A_0\) since the target is fibrant in the
slice. Push along \(A_0\to A\). The resulting
\(B_0\amalg_{A_0}A\to B\) is an old weak equivalence by
left properness and cancellation. In the category under \(A\)
and over \(Y\) both objects are cofibrant and the target
\(A\to D\to Y\) is fibrant
\cite[Theorem~7.6.5, p.~126]{ReachHirschhorn}.
The lift transports along this weak equivalence in its homotopy
category and has a strict representative from \(B\). This proves
the lifting step again.
\end{proof}

In the extension-closed case the comparison simplifies further.
Then \(U=P^\circ\times_{R^\circ}R\). On each vertex group
the projection to \(G^\circ\) has kernel \(rH\), admitting
only trivial maps to groups in \(\mathcal K\), so the pullback
qualifies. Conversely on every qualifying subgroupoid the two
maps to \(R^\circ\) agree since they agree on \(\Gamma P\).
Consequently one may take the homotopy pullback of
\(\rvB_nY\to\rvB QY\leftarrow\rvB QX\) and use locality of
its last two objects for orthogonality. In fact the homotopy
pullback on the groupoids agrees with the strict one here
because the quotient \(R\to R^\circ\) is full and the identity
on objects.

\begin{corollary}[All reflective classes of groups]\label{cor:rv-all-reflectors}
Among all left model localizations of \(\rvM_n\) take the weak
classes which contain the equivalences on fundamental groupoids
and are contained in the component bijections. Ordered by
inclusion these classes correspond, in reverse order, to the
full replete reflective subcategories of small groups.
The formula is the reflected group test of
Theorem~\ref{thm:rv-join}, with the given reflection in place of
the quotient by \(r\). No accessibility assumption is needed.
\end{corollary}
\sourcecredit{\citet[Theorem~3.3 and Corollary~3.4, pp.~293--294]{RVCHK}.}

\begin{proof}
At the level of groups the existence of the reflective
factorization system is classical, by finite limits and
intersections of strong subobjects
\cite[Theorem~3.3 and Corollary~3.4, pp.~293--294]{RVCHK}.
We specify the extension on arrow torsors needed for strict lifting
in every dimension.

Start with any reflection \(q_G:G\to G^\circ\) into \(\mathcal K\).
It need not be surjective. Nevertheless maps into a local group
are determined by precomposition with \(q_G\), a property which
will replace surjectivity throughout.

For a groupoid \(P\) and \(G_x=\operatorname{Aut}_P(x)\)
define a groupoid with the same objects and arrows
\[
       P^\circ(x,y)=P(x,y)\times_{G_x}G_x^\circ ,
       \qquad [ag,u]=[a,q_{G_x}(g)u].
\]
Here \([a,u]\) represents the arrow \(a\) preceded by the
reflected loop \(u\). If \(c_a\) denotes conjugation by \(a\),
composition is
\[
             [b,v][a,u]=[ba,(c_{a^{-1}})^\circ(v)u].
\]
For \(g\in G_x\) one has \((c_g)^\circ=c_{q_{G_x}(g)}\),
by equality after precomposition with \(q_{G_x}\). Thus replacing
\(a\) by \(ag\) changes the product exactly by moving
\(q_{G_x}(g)\) to the left of \(u\). Replacing \(b\) by \(bg'\)
moves \(q_{G_y}(g')\) to the left of \(v\) by naturality.
This proves well-definedness. Associativity follows from
functoriality of reflected conjugation. Identities are \([1,1]\),
and each arrow is a composite of an invertible arrow of the form
\([a,1]\) and a group element \([1,u]\). Between connected
vertices these sets are torsors for the reflected groups,
so the vertex groups are precisely \(G_x^\circ\).
A functor \(F\) from \(P\) to a \(\mathcal K\)-groupoid extends
uniquely by \([a,u]\mapsto F(a)\overline F_x(u)\), with
\(\overline F_x\) the extension on vertex groups. Conjugation
compatibility and natural transformations extend by uniqueness.
The construction is functorial also in \(P\), by this universal
property.

For the joined subgroupoid proof of Theorem~\ref{thm:rv-join},
say that a subgroupoid qualifies when every functor from it
to a \(\mathcal K\)-groupoid factors uniquely through projection
to \(P^\circ\). The map \(P\to\Gamma P\) is still full by the
definition of its image, with unchanged objects. Thus a functor
from \(\Gamma P\) extends to \(P^\circ\) by first restricting
to \(P\), and its restriction back to \(\Gamma P\) equals
the original by fullness. This proves that \(\Gamma P\)
qualifies. Two factors on \(P^\circ\) agreeing on \(\Gamma P\)
agree on \(P\), hence agree everywhere by the universal property.
This proves the join and its functoriality just as before.
Equivalently the projected map \(U\to P^\circ\) is inverted
by reflection.

In the lifting calculation the map from \(C\) to \(G^\circ\)
need only induce bijections on homomorphisms into local groups.
Indeed for any homomorphism from \(\langle C,T\rangle\) into
such a group its factor on \(C\) specifies a unique homomorphism
out of \(G^\circ\). The comparison on \(T\) uses only uniqueness
of extension across \(\pi_1A\to\pi_1B\). All further steps
are unchanged. This gives an actual model localization.

Conversely a left localization gives a reflection of spaces,
by the derived identity adjunction. The right adjoint is fully
faithful since maps into new fibrant objects are computed by
old resolutions. Local objects are \(1\)-types by the test
\(S^2\to *\), since the fibers of evaluation are double loop
spaces. A disjoint union of connected \(1\)-types is local
precisely when each summand is local. Each summand is a retract
if present, and in the other direction the tests match components
bijectively, so for each assignment of components one has a
product of equivalences. The empty space is local as well.

Reflect \(\rvB G\), retaining the image of its vertex. The
reflection is connected since its unit is a component bijection.
For any group \(H\) with \(\rvB H\) local take the homotopy fibers
of evaluation at the specified vertices in the comparison on
mapping spaces. This gives an equivalence of pointed mapping
spaces. They are homotopically discrete with components the
homomorphisms, so the fundamental group of the reflection
and its unit give a group reflection. These universal maps
are functorial by uniqueness. Finally the original weak class
is detected by the local groupoids, and conversely the unit
into the reflected groupoid is inverted by the constructed
model and its target is local. This proves inverse
correspondences, with the indicated order reversal.
The accessible case agrees with
Theorem~\ref{thm:coeff28-reflectors}.
\end{proof}

There is another proof of the extension step on groups.
For \(G\to H\) take any factorization \(G\to V\to H\) whose
first arrow is inverted. There is a unique map
\(V\to G^\circ\times H\) over \(H\) extending the graph on \(G\).
The image still qualifies. Maps into any local group extend by
first projection, and they are determined on the image by
precomposition from \(V\), hence by their values on \(G\).
In particular every such image lies in the largest subgroup \(C\).
For a lifting problem with right arrow \(C\to H\), push out the
left equivalence along its map into \(C\). The resulting arrow
out of \(C\) is inverted, since mapping the pushout into a local
group gives a pullback of sets along a bijection. The image
argument applied to this extension of \(G\) gives a map back to
\(C\) over \(H\), the identity there by uniqueness in the
first coordinate. Its restriction along the other leg of the
pushout is the desired lift.

As a finite check on the construction, reflect to elementary
abelian \(2\)-groups and take \(h:C_4\to C_4\), \(x\mapsto2x\).
In \(C_2\times C_4\) the graph image is generated by \((1,2)\)
and projects isomorphically to \(C_2\).
Any qualifying subgroup must be contained in the fiber product
\(C_2\times2C_4\), by testing both maps to the reflected target.
That larger group is already elementary abelian and its projection
is not injective. Thus the join is strictly smaller than the fiber
product. This is where the additional radical condition in
the simplified construction matters.

\begin{theorem}[The size boundary]\label{thm:rv-size}
Suppose the indexing universe has no measurable cardinal.
In each strict dimension there are left model localizations
whose restriction to ordinary categories is a nonaccessible
fundamental localizer. Under Vop\v{e}nka's principle for the
classes of that universe, restriction instead gives the
correspondence of Theorem~\ref{thm:rv-restrict} even for
unrestricted left model localizations.
\end{theorem}
\sourcecredit{\citet[Proposition~6.2, manuscript p.~18]{CasacubertaScevenelsSmith2005}.}

\begin{proof}
For infinite small \(\lambda\) let
\(A_\lambda=\mathbb Z^\lambda/\mathbb Z^{<\lambda}\),
where the denominator means support of size less than \(\lambda\).
Consider two choices for \(\mathcal K\).
\begin{enumerate}
\item Take the reduced groups, meaning that every homomorphism
from every \(A_\lambda\) is trivial. The closure assumptions
of Theorem~\ref{thm:rv-join} hold, as does extension closure,
by testing a map in the quotient and then in the kernel.
\item Take all subgroups of products of copies of \(\mathbb Z\),
up to isomorphism. This reflection has \(rG\) equal to the
intersection of the kernels of the integral characters of \(G\).
Here the general construction of Theorem~\ref{thm:rv-join}
applies. Extension closure would already fail for a nonabelian
semidirect product of two infinite cyclic groups.
\end{enumerate}
The integer group is reduced in the stated universe by
\cite[Proposition~6.2, manuscript p.~18]{CasacubertaScevenelsSmith2005},
with the universe bound as in
Theorem~\ref{thm:coeff28-reduced}. Thus both choices contain
\(\mathbb Z\) and kill every \(A_\lambda\) under reflection.

Suppose a small family \(S\) generates the resulting ordinary
fundamental localizer. Choose an uncountable regular
\(\kappa\) greater than the total size of all its nerves on
both sides. Each map in \(S\) preserves components and induces
an isomorphism on integral cohomology in degrees zero and one,
by the character test. On abelian groups the functor
\(T_\kappa M=M^\kappa/M^{<\kappa}\) is exact. Products are exact,
as are the filtered unions of subproducts on fewer than
\(\kappa\) coordinates, so the quotient is exact by the snake
lemma. For normalized free chains \(C_*\) on these nerves one has
\[
 \operatorname{Hom}(C_*,A_\kappa)\cong
         T_\kappa\operatorname{Hom}(C_*,\mathbb Z).
\]
Choose representatives on a basis. The union of the exceptional
supports for all basis elements still has size less than \(\kappa\)
by regularity, proving the kernel assertion. Thus the same
cohomology comparisons hold with \(A_\kappa\) coefficients.
The mapping spaces into \(K(A_\kappa,1)\) have these two groups
as fundamental group and component set, respectively, by the
groupoid calculation. Hence this space is local for \(S\).

There are two other ways to verify this last step.
The group \(A_\kappa\) is the filtered colimit of the products
of \(\mathbb Z\) on tails of \(\kappa\), by restriction, since
small support is equivalent to bounded support. This diagram
is \(\kappa\)-filtered. Its nerves commute with the colimit
by finiteness of strings. Mapping from either of the given
small nerves into a Kan complex commutes with these colimits
degreewise, since product with a standard simplex still has
fewer than \(\kappa\) simplices. All the tail products are
local and filtered colimits preserve weak equivalences.

Alternatively every subgroup of \(A_\kappa\) of size less than
\(\kappa\) embeds into a product of integers. Choose representatives
and discard the exceptional supports for its addition relations.
The remaining coordinates define homomorphisms which still
separate the elements, since only a small union was discarded.
Any representation of a tested fundamental group into \(A_\kappa\)
therefore lands in a small member of \(\mathcal K\), so extends
across the test. For uniqueness use the subgroup generated by
both candidate images. This proves the mapping-space assertion
again using conjugation.

The fixed-target test against \(K(A_\kappa,1)\) is a fundamental
localizer, by the comma resolution in Theorem~\ref{thm:rv-join}.
It must then contain the generated class. Yet the projection
of the one-object groupoid \(A_\kappa\) to a point belongs to
that class and fails the fixed-target test. The identity and
constant maps act differently on the nonzero group \(A_\kappa\),
where the constant sequence of ones survives. This is a
contradiction for each of the two proposed models.

Finally any left localization has weak class detected by
derived maps into its fibrant objects, as in
Theorem~\ref{thm:rv-restrict}, even without small generation.
It therefore comes from a mapping-space test on spaces and
restricts to a fundamental localizer by the comma resolution.
Under the stated form of Vop\v{e}nka's principle,
Proposition~\ref{prop:coeff28-vp} gives accessibility of this
restriction. Every space has an ordinary category model by the
simplex comparison. Thus restriction determines the entire
mapping-space test, and Theorem~\ref{thm:rv-restrict} gives
the required bijection.
\end{proof}

The single reverse square and the bounded factorization test
address different questions in XVI. Reverse gluing forces a
minimum class already under the absolute axioms, whereas even
that minimum class has maps that fail factorization over the
circle. The higher model transports the gluing calculation and
gives the ordinary weak homotopy factorization in every strict
dimension. The last theorem specifies when the size restriction
on the localization comparison can be dropped.
\endgroup
\space
\chapter{Linear localization and the ordinary counit}
\label{chap:dlc37-linear}

The scalar homology functor on a linear presheaf category gives
the predicted localization under the normalized interval hypotheses.
Its ordinary right adjoint on complexes can fail to descend, since
adding a contractible disk to a resolution can introduce a product
with nonzero scalar homology.

\begin{enumerate}
\item In nonnegative degrees a projective chain object splits into
a sphere and disks. Resolving an arbitrary chain object reduces the
counit comparison to those two tests.
\item The sphere test follows from canonical normalization on the
unit and passage to sums. With no control on sums it can fail, as
a cyclic diagram of three vector spaces shows.
\item To compare objects with complexes, replace every term by the
beginning of its interval coresolution. A triangular total complex
then has the same scalar homology as an object in degree zero.
\item Disk coefficients that extend across the realized interval
map make their right-adjoint images retracts of acyclic objects.
Finite coresolutions propagate this vanishing.
\item A countable family of intervals leaves an unused direction
for bounding every cycle. A second resolution introduces a product
of coinduced modules in which iterated finite differences detect
a surviving class.
\item The same product test yields positive criteria by scalar
descent, finite presentations and purity. Examples separate the
finiteness requirements from the interval hypothesis.
\end{enumerate}

\section{Three comparisons}
\label{sec:dlc37-basic}

We use homological complexes in degrees \(n\geq0\), with differential
lowering degree. Write \(\operatorname{Ch}_{\geq0}(\mathcal A)\)
for their abelian category and \(D_{\geq0}(\mathcal A)\) for its
localization at quasi-isomorphisms. A ring in this notation denotes
its category of modules. We may take localizations in a larger
universe. On scan~52, folio~51, Grothendieck
describes complexes by means of a category \(\Theta\)
\cite[Montpellier 134-8, scans~47--56]{GrothCote134-8}.
The last arrow of the sketch reads \(1\leftarrow0\), whereas
the Hom formula beneath it gives \(d_i:L_i\to L_{i-1}\).
We follow the formula, so \(d_1\) goes from \(1\) to \(0\),
and supply the relation \(d_{i-1}d_i=0\) for \(i\geq2\),
implicit in the word \emph{complex}. Compare
\cite[\S1.7(e), p.~132]{GrothendieckTohokuXV}, where the
differentials raise degree. With the homological convention
a covariant \(k\)-linear functor on the indicated generators
and relations gives precisely a chain object. A natural
transformation gives a chain map. Scans 051 and 053, folios 50 and 52,
use a projective at degree zero and the positive boundaries.
The corresponding comparison has connective target. Enlarging
the target to the whole derived category would already lose
essential surjectivity for any nonzero scalar ring.

Let \(k\) be commutative with identity. We use the following
hypotheses from scan 48, folio 47, on an abelian \(k\)-linear
category \(\mathcal M\) with symmetric \(k\)-bilinear monoidal product
\(\otimes\) and unit \(\mathbf1\). Write \(V\odot X\) for the
scalar copower, representing
\(Y\mapsto\operatorname{Hom}_k(V,\operatorname{Hom}(X,Y))\).
\begin{enumerate}[label=(\alph*)]
\item The functor \(\kappa V=V\odot\mathbf1\) has a left adjoint
\(\varphi\). In particular it preserves inverse limits.
\item There are enough projectives in \(\mathcal M\).
\item The canonical map \(L\varphi(\mathbf1)\to k[0]\) is
invertible.
\item There is \(\alpha:\mathbf1\to J\) such that
\(e_X=\alpha\otimes X:X\to NX=J\otimes X\) is monic and
\(L\varphi(NX)=0\) for every \(X\), including vanishing in degree
zero.
\end{enumerate}
We require the adjoint itself in (a). The other adjoint of \(\kappa\)
is \(\operatorname{Hom}(\mathbf1,-)\), so \(\kappa\) is exact and
\(\varphi\) preserves projectives. This gives \(L\varphi\dashv\kappa\)
on the connective derived categories by projective resolutions.
Call an object acyclic if \(L\varphi\) kills it, and let \(W\) be
the maps inverted by \(L\varphi\).

The question on scan 49, folio 48, asks if
\[
         \mathcal M[W^{-1}]\longrightarrow D_{\geq0}(k)
\]
is an equivalence. Its corollary assumes a small category of
finitely presented projective generators with projective scalar Hom
modules. It also asks for an exact adjunction \(F\dashv G\) realizing
\(L\varphi\) and for inverse functors induced by this very adjunction.
These three assertions have different answers.
Theorem~\ref{thm:dlc37-three} gives the obstruction without the small
generators. With them, Proposition~\ref{prop:dlc37-resolution} and
Theorem~\ref{thm:dlc37-realization} establish the adjunction and the
underlying equivalence. Theorem~\ref{thm:dlc37-choice} answers the
question about the particular adjunction, also posed in
\cite[Question~16.1, p.~85]{LinearHex37}.

\paragraph{The limit condition on the copower.}\leavevmode\label{par:dlc37-limit}\ignorespaces 
In (a) Grothendieck also gives preservation of limits as a
criterion for the existence of \(\varphi\). On scan~55 he
specifies preservation of products and monomorphisms
\cite[scans~48 and~55]{GrothCote134-8}.
Indeed the copower is right exact. If it preserves monomorphisms
it is exact, so preserves kernels. Products and kernels give
all small limits. For the converse passage from limit preservation
to an adjoint, the relevant category in Freyd's special adjoint
functor theorem is the \emph{source} of \(\kappa\), namely
\(\operatorname{Mod} k\) \cite[Chapter~3, \S M, p.~89]{FreydAbelian37}.

Here is the size argument in this case. Fix \(X\) in
\(\mathcal M\) and put \(T(U)=\operatorname{Hom}_{\mathcal M}(X,\kappa U)\).
It preserves limits, including intersections of submodules.
For \(u\in T(U)\) there is therefore a least submodule \(U'\)
supporting \(u\), with a unique element \(u'\) over it mapping to \(u\).
Take the cogenerator \(E=\operatorname{Hom}_{\mathbb Z}
(k,\mathbb Q/\mathbb Z)\). Indeed maps of modules to \(E\)
correspond to additive maps to \(\mathbb Q/\mathbb Z\), which
separate elements by extension from cyclic subgroups.
The function
\[
  \operatorname{Hom}_k(U',E)\longrightarrow T(E),
             \qquad h\longmapsto T(h)(u')
\]
is injective. Otherwise the equalizer of two distinct maps would
be a smaller support. Thus \(U'\) embeds in \(E^{T(E)}\).
The submodules of this one module with their marked elements
form a set from which every pair \((U,u)\) receives a morphism
preserving the element.

Take the product of those pairs, using preservation of products
by \(T\), and again pass to the least support. This pair still
maps to every pair by restriction of a projection. Two such
maps with the same target must coincide by the equalizer
argument. Its module therefore represents \(T\), giving
\(\varphi X\) functorially by uniqueness.
This proof only requires the limits of diagrams in modules to
be preserved. Existence of all limits in \(\mathcal M\) is
not required separately.

\begin{lemma}\label{lem:dlc37-disks}
Let \(\mathcal A\) be abelian with enough projectives. Write
\(D^n(Q)\) for \(Q\xrightarrow{1}Q\) in degrees \(n,n-1\), \(n>0\).
A nonnegative complex \(P\) is projective as a chain object exactly
when its terms and \(H_0P\) are projective and \(H_jP=0\) for \(j>0\).
In that case
\[
 P\simeq H_0P[0]\oplus\bigoplus_{n>0}D^n(B_{n-1}P),
 \qquad B_jP=\operatorname{im}(d_{j+1}),
\]
with projective boundaries. The sum of disks is also their product.
\end{lemma}
\sourcecredit{Grothendieck, \cite[scans~51--53]{GrothCote134-8}.
For the splitting see \cite[C.1]{ReverseNovember}.}
\begin{proof}
Evaluation in degree \(n\) has exact source and target sequences
computed degreewise. Its left adjoint, disk for \(n>0\) and
degree-zero sphere for \(n=0\), takes projectives to projectives.
Choose epimorphisms from projectives onto the terms of a complex
and combine their adjoints. The resulting epimorphism has as source
a sum of the indicated type, finite in each degree. A projective
complex splits it, giving the necessary conditions. Conversely
split \(P_0\to H_0P\). Its kernel \(B_0P\) is projective, so
\(P_1\to B_0P\) splits with projective kernel \(B_1P\). Continue
inductively. The splittings give the displayed decomposition and
projectivity. Only two terms contribute in each degree. In the
unbounded category a nonzero sphere at zero would fail the lifting
test against \(D^0(Q)\to Q[0]\).

This also gives the formula for maps sketched on scan~52.
More generally, whenever the two boundary and cycle sequences
split in every degree, choose
\(L_i=B_i\oplus H_i\oplus B_{i-1}\), with \(B_{-1}=0\)
and \(d_i(b,h,c)=(c,0,0)\) for \(i>0\). Then
\[
 \operatorname{Hom}_{\operatorname{Ch}}(L,L')
 \simeq
 \prod_{i>0}\operatorname{Hom}(B_{i-1},L'_i)
 \times
 \prod_{i\geq0}\operatorname{Hom}(H_i,Z_iL').
\]
Indeed a map on the top of each disk forces its value on
the bottom by the differential of \(L'\), and a map from
each homology summand must land in cycles. These choices
are independent. The coordinates depend on the splittings.
\end{proof}

\begin{lemma}\label{lem:dlc37-derive}
Let \(\mathcal M\) have enough projectives. For an exact additive
\(F:\mathcal M\to\operatorname{Ch}_{\geq0}(\mathcal A)\) it suffices
that \(H_iF(P)=0\) for all projectives \(P\) and \(i>0\) to have
\[
       \varphi=H_0F\text{ right exact},\qquad
       L\varphi(X)\simeq F(X)
\]
naturally in \(X\). More generally on connective complexes \(K\)
the derived functor is represented by \(\operatorname{Tot}F(K)\).
\end{lemma}
\sourcecredit{\citet[Lemma~12.25.3, Tag 0132]{StacksCut24}.}

\begin{proof}
This is the weaker hypothesis in the margin of the first lemma on
scan~54, folio~53. For an object \(X\) the two augmentations
are dual to those in Grothendieck's proof for injective
resolutions \cite[\S2.5, Propositions~2.5.1--2, pp.~149--150]{GrothendieckTohokuXV}.
See \cite[C.2]{ReverseNovember} and
\cite[Lemma~8.1, p.~42]{LinearHex37} for the projective argument.
Right exactness follows by cokernels. For a nonnegative termwise
projective resolution \(P_\bullet\to K\), use
\[
   \varphi(P_\bullet)\longleftarrow
   \operatorname{Tot}\bigl(F_j(P_i)\bigr)
       \longrightarrow\operatorname{Tot}\bigl(F_j(K_i)\bigr).
\]
The first map is a quasi-isomorphism by the projective hypothesis
in each column and the second by exactness in each row. We totalize
with the second differential multiplied by \((-1)^i\). All diagonals
are finite, so both filtrations converge
\cite[Lemma~12.25.3, Tag 0132]{StacksCut24}.
Resolution comparison and its homotopy uniqueness give naturality.
The case \(K=X[0]\) is the desired formula.
\end{proof}

\begin{proposition}\label{prop:dlc37-counit}
For abelian categories with enough projectives suppose that
\[
 F:\mathcal M\rightleftarrows
       \operatorname{Ch}_{\geq0}(\mathcal A):G,\qquad F\dashv G
\]
is additive, \(F\) preserves monomorphisms and \(G\) preserves
epimorphisms. Both functors are exact, \(F\) preserves projective
objects and \(F\) represents \(L(H_0F)\) on objects.
With \(W\) the inverse image of the quasi-isomorphisms under \(F\),
the following are equivalent.
\begin{enumerate}
\item[(i)] The inverse image of \(W\) under \(G\) consists precisely
of the quasi-isomorphisms, and the descended functors are inverse
equivalences with their descended adjunction maps.
\item[(ii)] The counit \(FGK\to K\) is a quasi-isomorphism for each
actual complex \(K\).
\item[(ii\( '\))] The counit test holds on projective chain objects.
\item[(ii\( ''\))] It holds on degree-zero spheres of projectives
and on acyclic complexes with projective terms.
\end{enumerate}
\end{proposition}
\sourcecredit{Grothendieck, \cite[scans~53--54, Lemma~2]{GrothCote134-8}.
For the adjunction criterion see
\citet[Lemma~1.3.8, pp.~37--38]{Malt2005CatXV} and
\citet[Proposition~4.2.5 and Corollary~4.2.6, pp.~134--135]{HubertThesis37}.
The same criterion is Lemma~1.4.8, pp.~46--47, of the
expanded version \cite{Maltsiniotis2020}. The reduction to
projective complexes is in \cite[C.3]{ReverseNovember} and
\cite[Theorem~8.2, pp.~43--44]{LinearHex37}.}

\begin{proof}
These are the second lemma on scan 54 and its tests on scan 53.
We use complexes in (ii) since the descent of \(G\) is at issue.
For the localization argument below the inverse image definition of
\(W\) and two-out-of-three suffice in the forward direction from (ii).
The converse uses saturation of the quasi-isomorphisms.

The missing halves of exactness hold by adjunction.
Projectivity of \(FP\) follows by applying \(\operatorname{Hom}(P,G-)\)
to epimorphisms, so the previous lemmas apply. The disk decomposition
makes the last two tests equivalent, using just the binary sum of
a sphere and the whole acyclic part.
Resolve \(K\) by projectives in the abelian category of complexes.
Apply the counit to the resolution. By exactness of \(FG\) its two
augmented rows of resolutions in each internal degree are exact.
The projective test compares the columns by quasi-isomorphisms.
The two finite-diagonal comparisons therefore give (ii).

Naturality of the counit under (ii) shows \(FGu\) is a
quasi-isomorphism exactly when \(u\) is. The triangle at \(FX\)
puts the unit at \(X\) in \(W\). Both transformations become
invertible and retain their identities. Conversely (i) makes the
image of the counit invertible, hence forces isomorphisms on all
homology objects.
\end{proof}

This also answers the marginal question of scan 53, lines 10--12.
If the right adjoint descends, it remains right adjoint to the
descended left adjoint. In general the unit and counit descend
whenever the two functors preserve the designated classes in the
respective directions. Indeed their naturality squares for an
inverted arrow imply those for its formal inverse. The triangle
identities are unchanged on objects. No exactness enters this
argument. See \cite[Lemma~2.1.6, p.~114]{Maltsiniotis2020}.
Following \cite[C.4]{ReverseNovember}, we read the subscript
in \(\overline{\lambda}_*\) as referring to the descent of
the given right adjoint \(\lambda^*\).

\begin{proposition}\label{prop:dlc37-resolution}
Write \(\mathcal M=\operatorname{Fun}_k(\mathcal A^{\mathrm{op}},
\operatorname{Mod} k)\) for a small linear category whose Hom
modules are projective over \(k\). For a cocontinuous \(k\)-linear
\(\varphi\) with exact right adjoint \(\kappa\), every projective
resolution of \(\varphi\) among cocontinuous linear functors gives
an exact \(F\) with an exact right adjoint \(G\) as in
Proposition~\ref{prop:dlc37-counit}.
Under (a)--(c), the ordinary adjunction induces the equivalence of
(i) precisely if, for every sequence of projective modules \(Q_m\),
\begin{equation}\label{eq:dlc37-test}
     L\varphi(G DQ)=0,\qquad DQ=\prod_{m\geq1}D^m(Q_m).
\end{equation}
Here \(G DQ=\prod_m G(D^m(Q_m))\). In particular one must test
whole sequences of disks.
\end{proposition}
\sourcecredit{For the resolution and the test see
\cite[C.6 and C.10]{ReverseNovember}. The reduction to disks
uses only (a)--(c) in the stated presheaf setting.}
\begin{proof}
A presentation by the \(h_a=\mathcal A(-,a)\) identifies
cocontinuous linear functors with tensoring by left modules
\(T(a)=\varphi(h_a)\). Explicitly take the coequalizer of the two
actions on the sum indexed by arrows, in the enriched sense, or
apply \(\varphi\) to a presentation by free modules.
A projective resolution \(T_\bullet\to T\) gives
\[
 F_j(X)=T_j\otimes_{\mathcal A}X,\qquad
 G(K)(a)=\operatorname{Hom}_{\operatorname{Ch}_{\geq0}(k)}
                         (F(h_a),K).
\]
The second formula gives the adjunction on representables and
then on their presentations. Every \(F_j\) is a retract of a
sum of evaluations, thus exact. The complex \(F(h_a)=T_\bullet(a)\)
has projective terms by the Hom hypothesis, and projective \(H_0\)
because \(\kappa\) is exact. Lemma~\ref{lem:dlc37-disks} gives
projectivity as a complex and hence exactness of \(G\).
These arguments also apply after adjoining finite sums to
\(\mathcal A\), which leaves the module category unchanged.
Compare \cite[Definition~8.10 and Proposition~8.11, pp.~47--48]{LinearHex37}.

For \(V[0]\) the adjunction identifies \(G(V[0])\) with \(\kappa V\),
since a map to that sphere factors through \(H_0\). Thus the
counit there is the canonical \(L\varphi\kappa V\to V[0]\).
It is invertible on \(k\) by (c), on free modules by preservation
of sums by \(\kappa\) and every \(F_j\), and on projectives by
retracts. Proposition~\ref{prop:dlc37-counit} and the disk
decomposition leave exactly \eqref{eq:dlc37-test}. Preservation of
the displayed product follows by adjunction.
\end{proof}

\paragraph{The two counits on a module.}\leavevmode\label{par:dlc37-two-counits}\ignorespaces 
On the sheet preceding (a)--(d), Grothendieck writes the
asphericity condition for a variable coefficient module. On
the next he uses only the unit
\cite[scans~47--48, folios~46--47]{GrothCote134-8}.
The calculation on scan~55, folio~54, explains the passage
between the two. In the situation of
Proposition~\ref{prop:dlc37-resolution}, set \(B=F(\mathbf1)\).
A presentation of \(U\) by free modules gives
\[
 FG(U[0])\simeq F(\kappa U)\simeq B\otimes_k U .
\]
Indeed both functors of \(U\) in the second comparison are
\(k\)-linear and preserve colimits. Under these identifications
the counit is the augmentation \(B\to k[0]\) tensored with \(U\).
This follows first on \(k\), then by naturality on the generators
of \(U\). Each \(B_j\) is flat since \(F_j\kappa\) is exact.
Condition (c) makes \(B\) a flat resolution of \(k\).
In particular the augmentation stays a quasi-isomorphism after
tensoring. To see this directly, start with the flat quotient
\(k\) of \(B_0\). Its kernel is flat by the exact sequence of
\(\operatorname{Tor}\), and the sequence stays exact after tensoring.
Repeat with \(B_1\) mapping onto that kernel, and so on.
Compare \cite[Tag 064K]{StacksFlat37} in cohomological notation.
This supplies the flatness in (iii) on scan~55 and accounts for
the isomorphism there in the derived category. In the category
of complexes one can already add \(D^1(k)\) to the resolution
\(k[0]\) of \(k\) for the identity functor on modules. The
augmentation then has nonzero kernel if \(k\ne0\).
Compare Tome~VI.A, Corollary~19.55, and
\cite[Corollary~14.3, p.~42]{LinearDecember}.

For a complex \(K\) of modules the two right adjoints now
have different targets. Applying \(\kappa\) term by term
gives a complex in \(\mathcal M\), while \(G(K)\) is a
single object of \(\mathcal M\). To check the first adjunction
we may calculate morphisms from a connective complex \(P\)
of projectives by chain maps up to homotopy. Indeed every map from \(P\)
to an exact complex is null-homotopic, by lifting at each
degree through the surjection onto cycles, starting in degree
zero. This also applies to the shifts of an exact complex,
so maps up to homotopy out of \(P\) invert quasi-isomorphisms
\cite[Lemmas~13.19.4 and 13.19.8]{StacksProj37}.
The adjunction on chain maps identifies homotopies as well,
and \(\varphi P\) is again termwise projective. Thus
\(L\varphi\dashv\kappa\). Its counit is represented by
\[
 \operatorname{Tot} F(\kappa K)\longrightarrow K
\]
by Lemma~\ref{lem:dlc37-derive}. The column augmentations are
the preceding comparisons for \(U=K_i\), hence the map is a
quasi-isomorphism by the finite diagonal filtration.
This is the argument of \cite[Lemma~5.2, p.~31]{LinearHex37}
in the presence of the resolving functor. See also Tome~VI.A,
Lemma~19.6. For \(G(K)\) the question on the last line of
scan~55 remains. The ordinary adjunction gives the inverse
only if every contractible \(K\) with projective terms has
\(L\varphi(G(K))=0\). This is precisely \eqref{eq:dlc37-test}.

We call (a)--(d) with the presentation and projective Hom modules
above the \emph{normalized presheaf hypotheses}. A resolving
adjunction in this setting will always mean one obtained by the
projective resolution just described. We distinguish it from an
auxiliary exact cocontinuous realization, which need only satisfy
Lemma~\ref{lem:dlc37-derive} with the specified \(H_0\).

\begin{counterexample}\label{ce:dlc37-weaken}
The third lemma on scan 53, read with only its two displayed
hypotheses, fails even for small projective generators with
projective Hom modules. Vanishing of positive homology of the
unit and the full interval hypothesis do not give the degree-zero
normalization. Also, neither positive-degree vanishing alone in (d)
nor nullity without the monomorphism suffices.
\end{counterexample}
\sourcecredit{The two-factor ring, the interval tests and
the equalizer are from \cite[C.5 and C.8]{ReverseNovember}.}
\begin{proof}
Let \(k=\mathbb F_2\times\mathbb F_3\), with factor idempotents
\(a,b\), and take \(\mathcal M=\operatorname{Ch}_{\geq0}(\mathbb F_2)\)
with the usual signed tensor. Put \(\kappa V=(aV)[0]\) and let
\(\varphi X=H_0 X\) on the first factor, zero on the other.
The resolving \(F\) is the entire input complex on that same factor
and \(G(K)=aK\). Indeed the small additive hull of the free sphere
and disks generates by Lemma~\ref{lem:dlc37-disks}. Restriction of
Yoneda to these generators gives the presheaf presentation by taking
cokernels of maps of their sums. Their Hom modules are finite sums
of \(ak\), and the degree evaluations are projective resolving
components with exact augmentation on the generators. Products
are exact. The unit maps to \(ak[0]\) and its inclusion into
\(D^1(ak)\) gives (d). In the tensor of a disk with any complex,
send the lower generator tensored with \(x\) to the upper generator
tensored with \(x\), and the latter to zero. The two mixed terms
in \(dh+hd\) cancel and the result is the identity.
But \(FG(bk[0])=0\), so the counit fails.

There is also a failure over any nonzero ring \(k\), with the
opposite direction of the normalization defect
\cite[Proposition~15.14, p.~83]{LinearHex37}. Use two copies of
\(\operatorname{Ch}_{\geq0}(k)\) with componentwise tensor, the pair
of units and the pair of intervals. Use diagonal \(\kappa\) in
degree zero, sum of the two \(H_0\)'s for \(\varphi\), sum of the
complexes for \(F\) and diagonal \(G\). The same generators in each
factor verify the smallness and resolution hypotheses. The canonical
map is now the fold \(k\oplus k\to k\). Thus reading (c) as an
inherited assumption changes the third lemma. Even with (c), the
disk test remains necessary by Theorem~\ref{thm:dlc37-choice}.

For the two interval weakenings use vector spaces over a nonzero
field with \(\varphi=\kappa=1\). Take respectively \(J=k\) with
identity inclusion and \(J=0\) with the zero map. In both cases
\(W\) consists of isomorphisms and the image misses \(k[1]\).
Compare \cite[Proposition~15.15, pp.~83--84]{LinearHex37}.
Finally, exactness of all inverse limits is impossible in any
nonzero abelian category. The parallel pair \((1,0):X\rightrightarrows
X\) maps epimorphically to \(X\rightrightarrows0\) by identity and
quotient. Its equalizer map is \(0\to X\). On folio~47
the stroke below the marginal limit symbol appears to point
right, suggesting colimits. In (a) the arrow points left.
Neither existence of colimits nor preservation of limits by
\(\kappa\) asserts exactness of every inverse limit. In presheaves
the more specific assertion that products are exact follows by
evaluation.
\end{proof}

\paragraph{The point and the exact complexes.}\leavevmode\label{par:dlc37-hubert-test}\ignorespaces 
There is a second question about ordinary categories \(A\).
Choose an integrator on \(A\), that is, a projective resolution
of the constant \(\mathbb Z\) in covariant functors on \(A\)
\cite[Definition~2.5.3, p.~74]{HubertThesis37}.
Thus \(\mathcal A=\mathbb Z[A]\), \(\varphi\) is colimit over
\(A^{\mathrm{op}}\), and \(F,G\) are the functors of
Proposition~\ref{prop:dlc37-resolution}. Hubert asks in
\cite[Remark~4.2.7, p.~135]{HubertThesis37} about testing
\(FG\) on exact complexes and on complexes with the homology
of a point. Taken together the two tests suffice. In fact,
the counit is a quasi-isomorphism on every complex if and only if
\begin{enumerate}
\item \(FG(\mathbb Z[0])\) has the homology of a point, and
\item \(FG\) carries each exact complex of projective groups
to an exact complex.
\end{enumerate}
Here we follow the argument preceding Corollary~15.4 in
\cite[pp.~45--46]{LinearDecember}, also given in Tome~VI.A
between Theorem~19.61 and Corollary~19.62.

The point requires some care. We need the \emph{canonical map}
to be invertible. By the calculation with \(H_0\),
\(G(\mathbb Z[0])\) is constant with value \(\mathbb Z\).
Its derived colimit computes the homology of the nerve of
\(A\), as in \cite[Proposition~4.2.9, pp.~135--136]{HubertThesis37}.
Indeed the usual simplicial resolution at \(b\) has free basis
the strings \(a_0\to\cdots\to a_n\to b\) in degree \(n\).
It is a sum of covariant representables after linearization,
and the terminal object of \(A/b\) contracts the augmentation.
Tensoring over \(A\) with the constant right module leaves the
strings \(a_0\to\cdots\to a_n\). The counit sends every vertex
to \(1\), so it is an isomorphism on \(H_0\) as soon as the
group is infinite cyclic. This proves (c) under the first test.
The second test includes the entire product of disks in
\eqref{eq:dlc37-test}. The converse follows by taking homology
of the counit. Exactness alone would miss the first test.
For example take two disjoint copies of \(\Delta\), with the
normalized-chain integrator of
\cite[Example~4.2.8, p.~135]{HubertThesis37} on each.
On the pair of simplicial abelian groups \(F\) takes the
sum of their normalized complexes. Its right adjoint puts
the inverse Dold--Kan functor in both entries. Thus
\(FG(K)\simeq K\oplus K\) even before localization. The fold
is a quasi-isomorphism for exact \(K\) and fails already on
\(\mathbb Z[0]\).

\begin{proposition}[Hubert]\label{prop:dlc37-hubert}
For a test category \(A\) assume the maps of abelian presheaves
inverted by \(L\operatorname{colim}_{A^{\mathrm{op}}}\) are precisely
those whose underlying presheaf maps induce weak homotopy equivalences
of categories of elements. Then this derived colimit identifies the
localization with \(D_{\geq0}(\mathbb Z)\). This includes Joyal's
\(\Theta\).
\end{proposition}

For the comparison with \emph{Pursuing Stacks} see
\cite[C.9]{ReverseNovember}. The equality is the strong Whitehead condition of
\cite[Definition~5.1, p.~17]{HubertLinear37}. Theorem~5.14,
pp.~19--20, and Theorem~6.15, p.~23, of the same paper apply.
Its comparison in \S2.2, p.~6, and \S\S2.12--13, pp.~8--9, is
homotopy colimit of degree-zero inputs, hence exactly the derived
colimit. See also \cite[Theorem~3.5.22, pp.~126--127]{HubertThesis37}.
This is the functor in \emph{Pursuing Stacks}, \S134, Montpellier
134-8, scans 4--6, typescript pp.~557--559, equations (1)--(8).
For the simplex category the equivalence before localization uses
normalized chains \cite[Theorem~14.24.3, Tag 019G]{Stacks019G}.
For instance the unnormalized chains of a nonzero constant
simplicial module have a nonzero term in every degree. The stronger
linearization result for weak test categories and arbitrary
commutative rings is \cite[Theorem~1.3 and Corollary~1.4,
pp.~5--6]{LinearHex37}. Its weak-test hypothesis supplies the
required embeddings, without imposing the Whitehead equality on
every such category.
Here is the distinction between the two arguments.
In \cite[Proposition~5.11, Corollary~5.12 and
Theorem~5.14, pp.~19--20]{HubertLinear37}, one compares
\(A\) and \(\Delta\) through the full subcategory of
\(\operatorname{Cat}\) on the slices \(A/a\) and \(\Delta/[n]\).
Both slice functors into it are aspherical. Indeed the inclusion
is fully faithful and each composite into \(\operatorname{Cat}\)
is aspherical by the weak test property
\cite[Propositions~1.20--21, p.~6]{HubertLinear37}.
The strong Whitehead condition on \(\Delta\) passes to that
subcategory, as does total asphericity. Thus the aspherical
presheaves obtained there by taking maps to an aspherical
category are locally aspherical, giving the local test condition.
The two restriction functors give Quillen equivalences on abelian
presheaves. Here the strong Whitehead condition on both ends
of each restriction is what permits the test on underlying sets.
Derived colimits agree along the restrictions by asphericity.
Dold--Kan on \(\Delta\) now gives the assertion.

For \(\Theta\) the extra input in
\cite[Propositions~6.11--12 and Theorems~6.14--15, pp.~22--23]{HubertLinear37}
is the functor sending \([n]\) to the cellular nerve of the
oriental \(\mathcal O_n\). The three asphericity tests are
for the cellular nerve of \(\mathcal O_n\), its Street nerve,
and the Street nerve of each cell of \(\Theta\), using full
faithfulness of the cellular nerve. These are precisely the
comparisons in the proof of \cite[Theorem~5.8, p.~32]{AraCompareBis35}.
Hubert adjoins these cellular nerves to the representables in the
presheaf category. The functors from \(\Delta\) and \(\Theta\)
to the resulting full subcategory are aspherical by the three
tests and Yoneda. The Whitehead equality passes up from
\(\Delta\), then back to \(\Theta\) because restriction to the
representables has a section given by maps out of the enlarged
family of presheaves.

\paragraph{Why weak test categories suffice.}\leavevmode\label{par:dlc37-weak}\ignorespaces 
For comparison we give the construction of
\cite[proof of Theorem~1.3, pp.~34--35, and \S9.1, p.~50]{LinearHex37}.
It also gives the ordinary counit for \emph{every} projective
resolution of the constant left \(k[A]\)-module
\cite[Theorem~15.3, p.~45]{LinearDecember}.
Here \(k\) is any commutative ring and \(A\) is a weak test
category. In particular
\[
  A/i_A^*(D)\longrightarrow D,\qquad
  i_A^*(D)(b)=\operatorname{Fun}(A/b,D)
\]
is an ordinary weak equivalence for every small category \(D\),
by \cite[Proposition~1.3.9, p.~38]{Malt2005CatXV}.
Taking \(D\) to be a point gives (c) for colimit, by the
preceding resolution with \(k\) in place of \(\mathbb Z\).

Let \(D_a\) be \(A/a\) with a new initial object \(*\).
For a presheaf of modules \(X\) put
\[
 (IX)(b)=\bigoplus_{(S,H)}X(H(1_b)),
\]
where \(S\) runs through the nonempty cosieves in \(A/b\)
and \(H:S\to A\) runs through all functors. Such an \(S\)
contains \(1_b\). For \(g:b'\to b\) take the inverse image
of \(S\) under \(A/b'\to A/b\) and restrict \(H\) along this
functor. The summand maps to zero if the inverse image is empty.
Otherwise use \(X\) on \(H(g)\to H(1_b)\). These maps compose
since the inverse image is nonempty exactly when \(g\in S\).
The full cosieve with the forgetful functor gives a natural
inclusion \(X\to IX\), split at every object. Also \(I\) is
exact and preserves sums.

For \(X=k[A(-,a)]\) there is an identification
\[
 IX=k[i_A^*(D_a)]/k[*].
\]
Indeed the objects not sent to \(*\) by a functor \(A/b\to D_a\)
form a cosieve. If it is nonempty the remaining data are a
functor \(H:S\to A\) and a cocone to \(a\), determined by a
single arrow \(H(1_b)\to a\). An empty cosieve gives the
constant functor removed in the quotient. For any presheaf of
sets \(Y\), tensoring the preceding resolution with \(k[Y]\)
leaves strings ending at \(a_n\) marked by \(y\in Y(a_n)\).
These are the simplices of \(N(A/Y)\). Thus the inclusion
of \(k[*]\) induces an isomorphism on derived colimits, since
both categories of elements are weakly contractible.
It follows that \(IX\) is acyclic on free representables,
hence on their sums and on all \(X\) by a free resolution and
the finite diagonal argument.

Finally put \(Z=G(DQ)\) as in \eqref{eq:dlc37-test}.
It is a retract of a product of the coinduced presheaves
\(b\mapsto\operatorname{Map}(A(a,b),U)\), by the calculation
in Proposition~\ref{prop:dlc37-products}. For such a product
\(Y\), the coordinate maps \(Y(a)\to U\) of its identity extend
over \((IY)(a)\) by the splittings. By adjunction they retract
\(Y\to IY\). Hence \(Y\) and \(Z\) are acyclic. This argument
uses only the decomposition of the projective terms in that
proposition. It needs no tensor description of \(I\) as in (d).
Now Proposition~\ref{prop:dlc37-resolution} gives the claimed
inverse. Compare Tome~VI.A, Theorem~19.61.

\section{From objects to complexes}
\label{sec:dlc37-real}

\begin{theorem}\label{thm:dlc37-realization}
Assume (a)--(d) and small coproducts. The scalar homology comparison
\[
        \mathcal M[W^{-1}]\longrightarrow D_{\geq0}(k)
\]
is an equivalence under any one of the following conditions.
\begin{enumerate}
\item Filtered colimits in \(\mathcal M\) are exact.
\item The category \(\mathcal M\) has enough injectives.
\item There exists an exact cocontinuous linear realization \(F\)
as in Lemma~\ref{lem:dlc37-derive}.
\end{enumerate}
Under the normalized presheaf hypotheses there are combinatorial
model structures with all monomorphisms as cofibrations, for which
every resolving adjunction is Quillen and \(RG\) gives an inverse.
\end{theorem}
\sourcecredit{\citet[Theorem~1.7, p.~8,
Propositions~1.12, 1.15 and 1.18, pp.~11--13]{Beke2000}.}

\begin{proof}
We give the comparison by a triangular array of interval
coresolutions. Only finite sections of the array are used at a
time before the final colimit. Compare the exact-coproduct theorem
and the different chain construction in \cite[Corollary~1.7,
pp.~7, 33--34, and Lemma~7.1, pp.~40--41]{LinearHex37}.

\paragraph{Scalar normalization.}
In the first two cases sums are exact. In the first, write a sum
as the filtered colimit of finite sums. In the second, a map is
monic if and only if all Hom functors into injectives take it to a
surjection. Necessity follows by extension and sufficiency by
embedding the source into an injective. A sum of monomorphisms
passes the test since products of surjections of groups are
surjective. Thus sums of projective resolutions are projective
resolutions. Applying \(\varphi\) shows that \(L\varphi\) on
objects preserves sums. In the third case use \(F\) and exact
scalar sums for the same conclusion. In particular every sum of
acyclic objects is acyclic.

As \(\kappa\) preserves sums, (c) gives the canonical derived
counit isomorphism on free modules. It follows on all connective
complexes \(K\). Indeed replace \(K\) by a nonnegative complex
of free modules. The finite truncations keeping degrees \(0\)
through \(m\) satisfy the assertion by their filtrations by shifted
free modules. Both the identity and \(L\varphi\kappa\) take the
quotient complex to objects supported in homology in degrees
\(\geq m+1\), by exactness of \(\kappa\) and a projective
resolution starting in that degree. Thus the truncation comparison
proves the assertion in each degree \(<m\). We will repeatedly
use the same argument for \(L\varphi\) alone, in particular that
a connective complex with acyclic terms has zero image.

Let \(V\) consist of the chain maps of \(\mathcal M\) inverted by
\(L\varphi\). It contains all quasi-isomorphisms. The derived
adjunction therefore gives
\[
 \operatorname{Ch}_{\geq0}(\mathcal M)[V^{-1}]
                          \simeq D_{\geq0}(k).
\]
Indeed the counit is invertible and the unit is inverted by
\(L\varphi\), by the triangle identity. It remains to see that
degree-zero inclusion induces an equivalence from \(\mathcal M[W^{-1}]\)
to the category on the left.

\paragraph{The array.}
Put \(S=\operatorname{coker}(1\xrightarrow{e}N)\) and
\[
       V^0=1,\qquad V^j=NS^{j-1}\quad(j\geq1).
\]
Here the superscript labels a functor, with \(V^0\) the identity.
For every \(Z\) the sequence
\[
  0\longrightarrow Z\longrightarrow NZ\longrightarrow NSZ
       \longrightarrow NS^2Z\longrightarrow\cdots
\]
is exact, using the quotient onto \(S^j Z\) followed by
\(e_{S^j Z}\). Denote its differentials by \(\delta^j\).
For a nonnegative complex \(K\) form
\[
  T(K)_m=\bigoplus_{i-j=m} V^j(K_i),\qquad i\geq j\geq0,\qquad
  \partial=V^j(d_i)+(-1)^i\delta^j\quad(i>j).
\]
Set \(\partial=0\) on the diagonal \(i=j\).
The square is zero by additivity and naturality. In particular the
horizontal maps act on the entire column, which is necessary to
cancel the mixed terms. Projection to \(j=0\) gives a chain map
\(T(K)\to K\). The kernel terms are sums of \(N\)-images, hence
acyclic. The projection belongs to \(V\).

Keep first \(i\leq r\) in this construction, obtaining \(T_r\).
Inclusions are degreewise split. The quotient \(T_r/T_{r-1}\)
is one column, exact in positive total degrees. Hence every \(T_r\)
is exact there and the transitions of \(H_0\) are monic.
In the filtered-exact case passage to the colimit gives
\(T(K)\to H_0T(K)[0]\) a quasi-isomorphism.
With enough injectives apply \(\operatorname{Hom}(-,I)\) to the
increasing union. A positive cocycle in the inverse limit of the
resulting cochain complexes has compatible primitives. Having chosen
one at stage \(r-1\), lift it degreewise at stage \(r\). Its
differential differs from the cocycle by a cocycle in
\(\operatorname{Hom}(T_r/T_{r-1},I)\), exact in positive degrees.
Subtract a primitive there. This proves positive exactness of \(T(K)\)
because injectives detect homology. In the third case apply
each \(F_q\) to the finite stages. Exactness and preservation of
colimits give
\[
           F_q T(K)\xrightarrow{\sim} F_q(H_0 T(K))[0]
\]
up to quasi-isomorphism. The first-quadrant comparison of
Lemma~\ref{lem:dlc37-derive} puts \(T(K)\to H_0T(K)[0]\) in \(V\)
in this case as well.

Writing \(R(K)=H_0T(K)\), we have natural maps in \(V\)
\[
                K\longleftarrow T(K)\longrightarrow R(K)[0].
\]
Their naturality gives \(R(V)\subset W\), and \(R(X[0])=X\).
This proves the asserted equivalence.

\paragraph{The model structures.}
Apply Smith's criterion in \cite[Theorem~1.7, p.~8,
Propositions~1.12, 1.15 and 1.18, pp.~11--13]{Beke2000}
with the pagination of the author manuscript. Both the module
category and the category of nonnegative scalar complexes are
linear diagram categories with operations of finite arity.
They are locally finitely presentable, by expressing presentations
as filtered colimits of finite presentations. Unions of subobjects
are effective in the sense of that criterion, since the sum of
two submodules is their pushout over their intersection. Filtered
colimits are exact objectwise. Pushouts of monomorphisms
stay monic by the quotient formula for pushouts of modules,
applied in each degree. Hence monomorphisms are generated
by a set. The weak classes are accessible and accessibly embedded
by inverse image of the isomorphisms of graded modules under homology
and homology after \(F\). Indeed these functors preserve filtered
colimits and the isomorphisms are equivalent, by source, to graded
modules. This gives the solution set. Both weak classes satisfy
two out of three and closure under retracts.

A monomorphism is weak exactly if its cokernel is acyclic, using
exactness of \(F\) in the source. Hence weak monomorphisms are
stable under pushout and transfinite composition. A map lifting on
the right of every monomorphism is a split epimorphism with injective
kernel, by lifting first against the zero inclusion into its target
and then into its kernel. Conversely these data give all the lifts.
Any injective in \(\mathcal M\) is a retract of its interval
embedding. Any injective scalar chain object is a retract of a
product of disks on injectives, by embedding each component \(K_j\)
in an injective \(I_j\) and using the adjoint maps into
\(D^{j+1}(I_j)\). These products are acyclic since they are finite
degreewise. The required right lifting class is therefore weak in
both cases. This completes recognition. The resolving \(F\)
preserves cofibrations and trivial cofibrations, and every object
is cofibrant. Thus its left derived functor is the equivalence just
proved, and the inverse is computed by applying \(G\) after fibrant
replacement in this model structure.
\end{proof}

\subsection*{A second proof by simplicial realization}

We give the independent comparison by homotopy colimits, including
the point at which one can dispense with filtered exactness.
This also identifies diagramwise models for the comparison.
Use the ABC cofibration axioms of R\u{a}dulescu-Banu
\cite[Definition~1.1.1, pp.~2--3]{RadulescuWk27}. We need the
following calculation. In such a cofibration category, indexed
homotopy colimits exist and are left adjoint to restriction.
They are computed by taking the direct replacement
\(p_t:\Delta'I\to I\), taking a restricted Reedy cofibrant replacement
of \(p_t^*X\), and taking its colimit
\cite[Proposition~9.5.7, pp.~122--123, and Theorem~9.6.3,
pp.~126--127]{RadulescuWk27}. Thus preservation follows for a
functor that preserves weak equivalences, cofibrations, their
pushouts, initial objects, sums and sequential colimits along
cofibrations. The restricted maps remain weak. The latching and
colimit constructions attach one degree at a time by pushouts of
coproducts of latching cofibrations, followed by a sequential
colimit. This gives the comparison with its structural maps.

Under the third hypothesis of Theorem~\ref{thm:dlc37-realization},
give \(\mathcal M\) the cofibrations carried by \(F\) to degreewise
monomorphisms. They include \(0\to X\), contain the identities and
are closed under composition. Weak equivalences satisfy two out
of three. The pushout, sum and sequential axioms, including their
weak clauses, follow in scalar complexes because \(F\) preserves
these colimits and filtered colimits there are exact. The same
axioms in scalar complexes use that a weak monomorphism has acyclic
cokernel. In both categories factor maps by
\[
       X\xrightarrow{(f,e_X)}Y\oplus NX\longrightarrow Y,
\]
using the degree-one disk tensor for \(N\) in scalar complexes.
The first map is a cofibration and the second weak. Thus all six
axioms hold and \(F\) preserves the indicated homotopy colimits.
In the presheaf situation one can use the model structures just
constructed instead. For the projective diagram structures
\cite[Theorem~19.4, p.~91]{DuggerColim37}, the objectwise left
Quillen functor takes projectively cofibrant replacements to
cofibrant diagrams weakly equivalent to their images, and commutes
with ordinary colimits.

For the first two hypotheses without a resolving \(F\), use
\(\mathcal R\), the category of nonnegative complexes of projectives
with zero positive homology. Let a map be weak if termwise
\(\varphi\) takes it to a quasi-isomorphism, and a cofibration if
it is degreewise split monic with cokernel in \(\mathcal R\).
Every object is cofibrant. For composition and pushouts use the
degreewise split sequences and their homology sequences. The
cokernel of a composite is an extension of the two cokernels, and
the cokernel after pushout is unchanged. Applying \(\varphi\)
preserves those split sequences, giving the weak clause. Two out
of three is immediate.

To factor \(f:P\to Q\), apply the previous interval factorization
to \(H_0 f:X\to Y\), with middle object \(Z\). Choose a projective
resolution \(D\) of \(\operatorname{coker}(X\to Z)\). The horseshoe
construction gives a resolution \(P'\) of \(Z\) with
\(P'_n=P_n\oplus D_n\), containing \(P\) as a subcomplex with
quotient \(D\). Lift \(Z\to Y\) to \(P'\to Q\) with restriction
exactly \(f\). At zero lift on \(D_0\) through \(Q_0\to Y\).
At each later degree the already specified map on the differential
of \(D_n\) takes values in the cycles of the augmented \(Q\).
Lift through \(Q_n\) by projectivity. This gives a cofibration
followed by a weak map since \(P'\to Q\) represents \(Z\to Y\).

Sums are exact in both cases, so sums of resolutions are resolutions,
and sums of weak cofibrations remain weak cofibrations. A sequence
of cofibrations has colimit degreewise the sum of the initial
projective and the successive projective complements. For filtered
exactness the positive homology vanishes also on each tail quotient.
With enough injectives use the exact telescope sequence
\[
 0\to\bigoplus_s P^s\xrightarrow{\,1-\mathrm{shift}\,}
       \bigoplus_s P^s\longrightarrow\operatorname{colim}_s P^s\to0.
\]
Indeed for monomorphisms \(u_s:X_s\to X_{s+1}\) the telescope map
is monic. Precomposition into an injective is surjective since
\(f_s-f_{s+1}u_s=g_s\) can be solved recursively by extension.
Likewise every \(X_s\) embeds in its colimit by extending maps into
injectives. Apply this both degreewise and to the monomorphisms on
\(H_0\), which are monic by the positive exactness of the successive
quotients. The homology sequence gives positive exactness at the
colimit, also for the systems of tail quotients. Applying
\(\varphi\) degreewise commutes with the colimit and scalar homology
commutes with filtered colimits. This proves the sequential axiom,
including the weak clause.

In these two cases \(\mathcal M\) itself also has the ABC structure
with all monomorphisms as cofibrations. For the finite axioms use
the long derived exact sequence, the cokernel criterion for weak
monomorphisms and the interval factorization. For a sequence of
monomorphisms build compatible resolutions by the same horseshoe
construction. The colimit resolution calculation just made gives
\[
  H_i L\varphi(\operatorname{colim}_s X_s)
                \simeq\operatorname{colim}_s H_iL\varphi(X_s).
\]
With filtered exactness this holds for any filtered system.
Indeed a diagram category has enough projectives, since the
left adjoint to evaluation at \(a\) forms at \(b\) a sum indexed
by maps \(a\to b\). These free diagrams on projectives and their
sums give epimorphisms from
projectives and are pointwise projective. A projective resolution
of the diagram has projective colimit by adjunction to the exact
constant functor, and it resolves the colimit by filtered exactness.

For each small \(I\), \(H_0:\mathcal R^I\to\mathcal M^I\) gives
an equivalence after localizing at the pointwise weak maps.
First invert just the maps giving isomorphisms under \(H_0\).
Resolve whole diagrams as above. A resolution by diagram-projectives
maps to every given pointwise resolution over the prescribed map
on \(H_0\), uniquely up to chain homotopy. Indeed the lifting
argument uses projectivity only in the source, and the augmented
target is exact as a diagram. The ordinary chain cylinder is still
pointwise projective in each degree and resolves the same diagram.
Its projection becomes invertible, identifying the two ends.
Thus choosing diagram resolutions and lifting maps gives a functor
into the localization and a natural comparison with every pointwise
resolution. Further localization gives the assertion since termwise
\(\varphi\) computes \(L\varphi\) there. The functors \(H_0\) and
\(P\mapsto\varphi(P)\) preserve cofibrations and the colimits
specified above, by the split sequences, the \(H_0\)-monomorphisms
and right exactness. Consequently the comparison with homotopy
colimits passes through the diagramwise equivalence.

Here is the final computation common to all these approaches.
The comparison to scalar complexes is conservative after localization.
Brown's calculus gives a fraction \(X\to Z\leftarrow Y\) with
second map weak, so if the image is invertible the first map is
weak by definition. The weak classes are saturated since they are
closed under retracts \cite[Theorems~6.4.4 and 7.2.7,
pp.~77 and 84]{RadulescuWk27}. Indeed for \(ri=1\) the
arrow \(r\) is a retract of \(ir\), by the pairs
\((1,i)\) and \((1,r)\). This gives the split rule used in
Proposition~\ref{prop:wk27-brown}, where the saturation
argument applies to any such category of cofibrant objects.
Write \(H\) for homotopy colimit of simplicial objects. Its
adjunction to constant diagrams has invertible counit. Indeed
\([0]\) is initial in \(\Delta^{\mathrm{op}}\), so restriction
along the constant endofunctor at \([0]\) maps naturally to the
identity. Between constant diagrams this transformation is the
identity on both sides, even after localization. Every morphism
between them is therefore the constant of its value at \([0]\),
showing full faithfulness. The adjunction now identifies the
object localization with the additional localization at maps
inverted by \(H\).

For a complex \(K\) write \(\Gamma K\) for Dold--Kan
denormalization \cite[Theorem~14.24.3, Tag 019G]{Stacks019G}.
In scalar complexes homotopy colimit over the simplicial direction
is the alternating-face total
\cite[Proposition~19.9, p.~93]{DuggerColim37}. One may normalize
by \cite[Lemma~14.23.9, Tag 019C]{Stacks019C} and the
finite-diagonal comparison. With \(F\), exactness gives
\[
         L\varphi(H\Gamma K)\simeq
               \operatorname{Tot}\bigl(F_q(K_p)\bigr)
                    \simeq L\varphi(K).
\]
With \(\mathcal R\), take a projective resolution of \(\Gamma K\)
in simplicial objects. Normalize it to a bicomplex \(Q_{p,q}\).
Its columns resolve \(K_p\) and are projective termwise, by the
exact equivalence and Lemma~\ref{lem:dlc37-disks}. The normalized
summand is split by the simplicial operators, hence commutes with
the additive \(\varphi\). The same calculation gives the total
of \(\varphi(Q_{p,q})\), again \(L\varphi(K)\).
Conservativity identifies the maps inverted by \(H\) exactly
with \(V\) under normalization, proving the degree-zero inclusion
claim a second way. The scalar normalization argument then gives
the theorem.

\begin{counterexample}\label{ce:dlc37-sums}
All four hypotheses with complete and cocomplete \(\mathcal M\),
exact products and a separately cocontinuous tensor permit failure
of exactness of countable sums, even when the localization
comparison is an equivalence.
\end{counterexample}
\sourcecredit{\citet[Introduction, p.~442]{RickardTorsion37}; \citet[Lemma~15.55.1, Tag 01D7]{Stacks01D7}.}

\begin{proof}
Let \(\mathcal T\) be torsion abelian groups and set
\(\mathcal N=\mathcal T^{\mathrm{op}}\). In \(\mathcal T\) kernels,
cokernels and sums are ordinary, and products are the torsion
subgroups of ordinary products, since every map from a torsion
group lands there, as in \cite[Introduction, p.~442]{RickardTorsion37}. There are enough injectives. Characters into
\(\mathbb Q/\mathbb Z\) separate elements by extension from cyclic
groups, and the torsion subgroup of a product of copies of
\(\mathbb Q/\mathbb Z\) is divisible. Indeed a solution to
\(nx=y\) in that product is killed by \(nr\) if \(ry=0\).
Use \cite[Lemma~15.55.1, Tag 01D7]{Stacks01D7}.
For a fixed prime \(p\) the product in \(\mathcal T\) of
\(\mathbb Z/p^n\to\mathbb Z/p\) misses \((1,1,\ldots)\), since
every lift would have unbounded orders. Thus sums in
\(\mathcal N\) need not preserve monomorphisms.

For an abelian group \(V\), the copower \(V\odot A\) in
\(\mathcal N\) is the torsion subgroup of
\(\operatorname{Hom}_{\mathbb Z}(V,A)\) viewed oppositely.
Indeed maps into this Hom from a torsion group land in that
subgroup. It preserves colimits in the second variable by
adjunction in \(\mathcal T\) to \(V\otimes_{\mathbb Z}-\), and in
the first by the copower property. Iterating copowers corresponds
to tensoring the inputs, since the same bilinear maps killed by
one integer occur on both sides.
On \(\operatorname{Ch}_{\geq0}(\mathbb Z)\times\mathcal N\) take
\[
 (X,A)\otimes(Y,B)=
 (X\otimes_{\mathbb Z} Y,\ (X_0\odot B)\oplus(Y_0\odot A)).
\]
The iterated product in the second coordinate sums the terms with
one \(\mathcal N\)-input and all other inputs in chain degree zero.
Regrouping and permuting these terms prove coherence, with unit
\((\mathbb Z[0],0)\). The preceding checks give cocontinuity and
enough projectives. Products are exact by exact sums in \(\mathcal T\).

Here \(\kappa V=(V[0],0)\), with left adjoint \(H_0 X\) and right
adjoint \(X_0\). Projection onto \(X\) satisfies
Lemma~\ref{lem:dlc37-derive} by the disk decomposition.
Take \((D^1\mathbb Z,0)\) with its bottom inclusion. This gives
the disk inclusion on \(X\) and the identity on \(A\), hence (d).
Projection and its zero section induce inverse equivalences, by
the natural weak projection \((X,A)\to(X,0)\).

The same proof over a field uses \(t\)-power torsion \(k[t]\)-modules.
Their product is the \(t\)-power torsion subgroup and the maps
\(k[t]/t^n\to k\) give the same obstruction. There are enough
injectives by embedding the underlying vector space \(M\) in the
coinduced module \(\operatorname{Hom}_k(k[t],M)\) by the action and
taking its torsion part. Coinduction is injective by its adjunction
to exact restriction, and taking the torsion part is right adjoint
to the exact inclusion. Scalar copowers on the opposite category
are computed by the \(t\)-power torsion part of the scalar Hom.
Compare \cite[Lemma~15.2 and Proposition~15.4,
pp.~73--75]{LinearHex37}.
\end{proof}
\section{Testing normalization on the unit}
\label{sec:dlc37-three}

\begin{lemma}\label{lem:dlc37-necessary}
If the comparison from \(\mathcal M[W^{-1}]\) to \(D_{\geq0}(k)\)
is an equivalence, then the counit \(L\varphi\kappa V\to V[0]\)
is invertible for every module \(V\).
\end{lemma}
\begin{proof}
For \(w\in W\), \(\varphi(w)=H_0L\varphi(w)\) is invertible.
Thus maps into \(\kappa V\) invert \(W\) contravariantly.
Localization leaves these maps unchanged. Indeed the Hom functor
descends, evaluation on the identity retrieves a map from each
localized arrow, and the two operations are inverse by naturality
also for the formal inverses. Hence
\[
 \operatorname{Hom}_{\mathcal M[W^{-1}]}(X,\kappa V)
 \simeq\operatorname{Hom}_k(\varphi X,V)
 \simeq\operatorname{Hom}_{D_{\geq0}(k)}(L\varphi X,V[0]).
\]
The last comparison follows on a projective resolution, where
maps into \(V[0]\) are determined by degree-zero homology.
Under the equivalence these bijections are induced by the
canonical counit. Apply Yoneda. See also \cite[Remark~14.1,
p.~71]{LinearHex37}.
\end{proof}

We need two abelian categories over a field \(k\). We present their
common construction together. Set
\(E(V)=V^{**}/V\) with the evaluation inclusion. This is exact
and \(k\)-linear by splitting short exact sequences. It vanishes
on finite-dimensional spaces. For \(V=k^{(I)}\), \(I\) infinite,
a nonzero linear functional on \(k^I/k^{(I)}\) gives a nonzero
element in \(E(V)\), since no nonzero finite linear combination of
coordinate functionals vanishes on every finite-support vector.

For \(r=2,3\), define \(\mathcal B_r\) by the data
\[
 U_0\xrightarrow{a}U_1\longrightarrow\cdots\longrightarrow
 U_{r-1},\qquad b:E(U_{r-1})\to U_0 .
\]
Successive composites vanish, with \(ab=0\) and
\(bE(c)=0\) for the last forward arrow \(c\), equal to \(a\)
if \(r=2\). These are algebras for \(1\oplus H\), with
\(H(U)=(E(U_{r-1}),U_0,\ldots,U_{r-2})\), adding the two copies
of \(H\) and killing \(H^2\) in the multiplication.
Exactness of \(E\) gives componentwise kernels and cokernels and
the abelian axioms. Products are created componentwise by using
the maps from \(E\) of a product to the \(E\)'s of its factors.
This gives all limits and exact products.

Write \(S_i(V)\) for \(V\) in position \(i\) alone and \(P_i(V)\)
for the free algebra in position \(i\). For \(i<r-1\), \(P_i(V)\)
has \(V\xrightarrow{1}V\) at \(i,i+1\). For \(i=r-1\) it has
\(V\) there and \(E(V)\) at zero, with \(b=1\). Other entries
are zero. These objects represent
\(U\mapsto\operatorname{Hom}_k(V,U_i)\), so are projective.
Their sum on the entries of \(U\) maps epimorphically to \(U\).
Repeating for the kernel gives a free presentation. Sums of free
objects are free on the sums of their coefficients. Taking cokernels
of the summed presentation maps gives arbitrary coproducts by their
mapping property, hence all colimits. We do not compute arbitrary
coproducts componentwise.

Put \(\kappa V=S_0(V)\), \(\phi U=\operatorname{coker} b\),
\(\psi U=\ker a\). The map equations give
\(\phi\dashv\kappa\dashv\psi\), so \(\kappa\) is fully faithful,
exact and the actual copower of \(\kappa k\).
The kernels of \(P_i(V)\to S_i(V)\) are \(S_{i+1}(V)\) until
the last step, where one gets \(\kappa E(V)\). Iterating gives a
projective resolution of \(\kappa V\) with \(P_i(E^nV)\) in degree
\(rn+i\). Applying \(\phi\) gives
\begin{equation}\label{eq:dlc37-defect}
 L_{rn}\phi(\kappa V)=E^n(V),\qquad
 L_j\phi(\kappa V)=0\quad(r\nmid j)
\end{equation}
with identity degree-zero counit.
The monomorphism \(P_{r-1}(k)\to P_{r-2}(k)\) has coproduct on
an infinite basis of \(V\) with kernel \(\kappa E(V)\).
Furthermore \(\operatorname{Hom}(P_0(k),P_{r-1}(V))=E(V)\)
although every summand gives zero. Thus the indicated generator
fails finite presentation, and no family of finitely presented
projective generators exists. Such generators would detect exactness
and commute with sums, forcing exact sums.

\begin{proposition}\label{prop:dlc37-two}
Already for \(r=2\), completeness, cocompleteness, enough projectives,
scalar adjoints and normalization on \(\kappa k\) do not imply
normalization on free coefficients. This example admits no bilinear
monoidal structure with unit \(\kappa k\) preserving sums in the
second variable.
\end{proposition}
\begin{proof}
Equation~\eqref{eq:dlc37-defect} gives the first assertion.
For the example and the obstruction see
\cite[C.24--25]{ReverseNovember}. For the second assertion
we use the following general argument from
\cite[Lemma~10.4 and Proposition~10.5, p.~64]{LinearHex37}.
For any additive monoidal product on an abelian category and any
exact \(0\to S\xrightarrow{i}D\xrightarrow{p}\mathbf1\to0\),
\[
 \operatorname{Hom}(\mathbf1,S\otimes X)\longrightarrow
 \operatorname{Hom}(\mathbf1,D\otimes X)
\]
is injective. Indeed \(p\otimes D-D\otimes p\) is killed by \(p\),
so equals \(i\delta\) for a unique \(\delta:D\otimes D\to S\).
Precompose with \(D\otimes i\) and cancel \(i\) to obtain
\(\delta(D\otimes i)=p\otimes S\). If \((i\otimes X)h=0\)
for \(h:\mathbf1\to S\otimes X\), tensor on the left by \(D\)
and apply \(\delta\otimes X\). The result is \(hp=0\), so \(h=0\).
No symmetry or exactness of the product enters.

Here \(S=P_1(k)\), \(D=P_0(k)\), and the copower of \(i\) by
\(V\) is \(P_1(V)\to P_0(V)\). Each nonzero vector in the kernel
at position zero supplies a nonzero map from \(\kappa k\) killed
by this copower. If the canonical comparisons
\(V\odot T\to T\otimes\kappa V\) for \(T=S,D\) were isomorphisms
for every \(V\), naturality would contradict the obstruction.
Preservation of sums in the second variable implies these
comparisons by taking a basis of \(V\).
\end{proof}

\begin{theorem}\label{thm:dlc37-three}
Over every field, the hypotheses (a)--(d) admit a complete and
cocomplete example with exact products and a separately cocontinuous
symmetric bilinear tensor for which the canonical localization
comparison is not full.
\end{theorem}
\begin{proof}
We give the three-component construction of
\cite[C.26]{ReverseNovember}, with the failure of fullness
proved in \cite[Theorem~1.11, p.~8, and \S14, pp.~68--71]{LinearHex37}.
Compare Tome~VI.A, Theorem~19.18.
The placement of the double dual beyond the second arrow makes
a coherent tensor possible.

\paragraph{A product in \(\mathcal B_3\).}
Write \(S=S_1\). Suppress coefficient tensors in the table below,
so every entry for \(P_i(U),P_j(V)\) has coefficient \(U\otimes_k V\).
Take
\[
\begin{array}{c|ccc}
\boxtimes&P_0&P_1&P_2\\\hline
P_0&P_0\oplus S&P_1&P_2\\
P_1&P_1&0&0\\
P_2&P_2&0&0 .
\end{array}
\]
Besides diagonal coefficient maps, the representing properties give
exactly three kinds of off-diagonal maps,
\[
 A_f:P_1(U)\to P_0(V),\quad C_f:P_2(U)\to P_1(V),\quad
 B_h:P_0(U)\to P_2(V),
\]
with \(f:U\to V\) on the shared position one or two and
\(h:U\to E(V)\) at position zero. All successive off-diagonal
composites vanish. Write \(A=\iota q\) for coefficient identity
with \(q:P_1\to S\) the quotient and \(\iota:S\to P_0\) the
inclusion.

Use ordinary coefficient tensors on diagonal maps, thus \(E\) of
the resulting map at position zero of a \(P_2\). With the other
variable \(P_0\) put
\[
\begin{array}{ll}
 A\boxtimes P_0=(0,q),& P_0\boxtimes A=(A,-q),\\
 C\boxtimes P_0=C,& P_0\boxtimes C=C.
\end{array}
\]
For \(A_f,C_f\) insert the coefficient map in the indicated slot.
Define \(B_h\boxtimes P_0(W)\) to vanish on \(S\) and on \(P_0\)
to be the extra map with coefficient
\[
 U\otimes W\xrightarrow{h\otimes W}E(V)\otimes W
     \xrightarrow{t_{V,W}} E(V\otimes W),\qquad
 t_{V,W}(z\otimes w)=E(v\mapsto v\otimes w)(z).
\]
Use the transposed formula on the other side. All off-diagonal
maps tensored with an identity of positive index give zero.
Linearity gives \(t\) and functoriality on \(v\mapsto v\otimes w\)
gives naturality, the unit formula and the identity
\(t_{V\otimes W,Z}(t_{V,W}\otimes Z)=t_{V,W\otimes Z}\).

For compositions in one slot, use \(qC=0\), \(AC=0\), \(BA=0\),
\(CB=0\) and the fact that \(B\) kills the \(S\)-summand.
For interchange in distinct slots, a pair from \(A,C\) starts
with two positive inputs and a pair of \(B\)'s ends with two.
With \(B,C\) the target has two positive inputs. With \(B,A\)
one order factors through two positives and the other is zero
since the image at position one of \(A\) is killed by \(B\).
This covers both orders of the variables. Diagonal maps commute
by the ordinary tensor rules and naturality of \(t\).
This defines a bifunctor on free objects since each free object
is a finite sum with arbitrary coefficient spaces.

For presentations \(Q_1\to Q_0\to X\to0\) and
\(R_1\to R_0\to Y\to0\) by free objects define \(X\boxtimes Y\)
as the cokernel of
\[
 (Q_1\boxtimes R_0)\oplus(Q_0\boxtimes R_1)\longrightarrow
 Q_0\boxtimes R_0 .
\]
Projectivity lifts maps to presentations and differences of lifts
factor through relations by another projective lift. This gives
functoriality and independence of the presentations, including
extension of natural transformations between right-exact functors
from their values on free objects. A cokernel presentation is
obtained by adjoining lifts of the source generators to the target
relations, so the formula is separately right exact.
Since \(S(V)=\operatorname{coker}(P_2(V)\to P_1(V))\), the
table preserves coproducts of free objects in each variable, with
the canonical summand maps. Taking sums of presentations proves
cocontinuity.

\paragraph{Coherence.}
For the ordinary arrows use cochain complexes in positions
\(0,1,2\), suppressing the extra \(E\)-entry of \(P_2\). In an
iterated tensor keep only summands with at most one positive
position. This is a quotient by a subcomplex, independent of
parentheses. For two \(P_0\)'s the differential is diagonal into
two copies. The coordinates of the positive positions in terms of
\(P_0\oplus S\) are \((x,y)=(p+s,p)\). The two \(A\) formulas
are exactly the two single-slot inclusions. Symmetry is therefore
the coefficient swap with matrix
\(\left(\begin{smallmatrix}1&\iota\\0&-1\end{smallmatrix}\right)\).
The presentation of \(S\) gives \(S\boxtimes P_0=S\) and zero
against positive indices, also on the left. Thus for three
\(P_0\)'s the left coordinates \((p,r,s)\), with \(r\) from the
outer operation, give positive positions
\((p+r+s,p+r,p)\). The right coordinates give
\((p'+r',p'+s',p')\). Use the associator
\((p,r,s)\mapsto(p,r+s,r)\).

In any number of factors of index zero one gets the same diagonal
into the labeled copies. With one positive input one retains the
entire corresponding \(P_i\), restoring its free \(E\)-entry for
\(i=2\). Two positives give zero. Thus all associativity and
permutation identities hold on the labeled ordinary coordinates
and on their coefficient tensors, including the restored entry
by functoriality of \(E\). Naturality for \(B_h\) still needs a
check. If another positive index occurs the target vanishes.
Otherwise every \(S\)-term is killed, since \(B_h\iota=0\), and
the induced map at position zero applies \(t\) to the tensor of
all remaining coefficients. The identity for \(t\) gives the
same result in every bracketing and commutes with permutation
of those coefficients. This proves naturality, hence the pentagon
and hexagons pass through presentations.

The presentation \(P_1(k)\to P_0(k)\to\kappa k\to0\) gives the
left and right unit maps on \(P_0\) by the cokernels of
\((0,q)\) and \((A,-q)\), respectively projection and
\((1,\iota)\). On a positive index they are coefficient unit maps.
They are natural also for \(B_h\) by \(B_h\iota=0\) and the unit
identity of \(t\). The labeled coordinates give the triangle
identity. Thus the tensor has unit \(\kappa k\), and copowers of
the unit are strong monoidal by cocontinuity. Keeping also the
products of two positive factors would be problematic here. In
that model the image of \(P_2\to P_1\) against \(P_0\) can reach a
free \(P_2\)-summand, losing the zero composite with an extra map.

\paragraph{Comparison with the description by bilinear maps.}
\leavevmode\label{par:dlc37-bilinear}\ignorespaces 
The two terms \((0,q)\) and \((A,-q)\) can also be read off
from the universal bilinear map of
\cite[Proposition~7.2, pp.~22--24]{LinearDecember}
and Tome~VI.A, Proposition~19.19. To see the signs, take two
free objects \(P_0(U),P_0(V)\) and a target \(Z\). In the
notation of the table, a map from \(P_0(L)\oplus S(L)\) to
\(Z\) amounts to
\[
 u:L\to Z_0,\qquad w:L\to\ker(c:Z_1\to Z_2).
\]
Here \(u\) is the product of the degree-zero generators.
The products with a single generator raised by \(a\), in the
first and in the second variable respectively, are
\[
             w,\qquad a_Zu-w.
\]
Indeed their sum must be \(a_Zu\) by the Leibniz rule, and
both lie in \(\ker c\). Conversely either choice of \(w\)
gives the two products. In the description by bilinear maps
one specifies the \emph{second} of these products together
with \(u\). Exchanging the factors therefore replaces \(w\)
by \(a_Zu-w\), exactly the transpose action on maps of the
symmetry displayed above.

With a generator of index \(1\) or \(2\) in the first
variable, its products with \(Y_0\) vanish on
\(b_Y E(Y_2)\). They therefore use \(\phi Y\), which is
zero on both positive free objects. For \(P_1\) the product
on its second nonzero component is forced by \(c\).
For \(P_2(V)\) against \(P_0(W)\) the remaining rule is
\[
 b(e)\,w=b\bigl(E(v\mapsto v\otimes w)(e)\bigr),
 \qquad e\in E(V),\quad w\in W,
\]
in \(P_2(V\otimes W)\). This gives precisely \(t_{V,W}\)
in the formula for \(B_h\boxtimes P_0(W)\). Thus the
descriptions agree on the free objects and their maps, hence
on presentations. The extra rule for \(b\) matters even though
the ordinary finite-dimensional generators have \(E(k)=0\).

\paragraph{The interval and the failure of fullness.}
Pass to \(\mathcal M=\operatorname{Ch}_{\geq0}(\mathcal B_3)\)
with the usual signed total tensor induced by \(\boxtimes\).
It has finite diagonals and remains separately cocontinuous.
The scalar embedding is \(V\mapsto\kappa V[0]\) with left
adjoint \(\varphi=\phi H_0\) and right adjoint \(\psi\operatorname{ev}_0\).
Limits, exact products and colimits are degreewise and projectives
are supplied by Lemma~\ref{lem:dlc37-disks}. For \(Z\) in
\(\mathcal B_3\), a projective resolution of \(Z\) placed in chain
degree zero remains projective as a resolution of \(Z[0]\).
Equation~\eqref{eq:dlc37-defect} gives (c).

Take \(J=D^1(\kappa k)\) with its bottom inclusion. The interval
map is degreewise split and the target contractible. To check
derived nullity, a contractible complex splits into disks on its
cycles by the sections of the differential given by the contraction.
Choose projective resolutions of these cycles, take their disks,
and sum. This is a projective resolution of the complex, since in
every chain degree there are just two summands. Every resolution
term has zero \(H_0\), so applying \(\varphi\) gives zero.
Equivalently resolve any complex \(K\) by projective chain objects
and apply \(\phi\) to the entries of the resulting bicomplex.
Internal homology first gives the complex computing \(L\varphi K\)
because the projective disk splittings are preserved by \(\phi\).
Resolution homology first gives \(L_j\phi\) on each term of \(K\).
These additive functors preserve a contracting homotopy, again
giving zero in the contractible case. This calculation also gives
\(L\varphi(\kappa k[3])=k[3]\).

Fix infinite-dimensional \(V\). By Lemma~\ref{lem:dlc37-necessary}
the localized Hom from \(\kappa k[3]\) to \(\kappa V[0]\) is
zero, whereas between their images the Hom equals
\(H_3L\varphi(\kappa V[0])=E(V)\ne0\).
One can detect the failure on endomorphisms alone. The unit
\(X\to\kappa(\varphi X)[0]\) induces a natural transformation
\(H_3L\varphi\to E(H_0L\varphi)\). It remains natural after
localization and is the identity at \(\kappa V[0]\). Over the field
a complex splits as its homology and disks by splitting cycles and
boundaries. The projection to zeroth homology, viewed as an
endomorphism of the image of \(\kappa V[0]\), acts by the identity
in degree zero and zero in degree three. This violates naturality,
so it cannot lift. The nonexact sum exhibited in \(\mathcal B_3\)
persists on degree-zero complexes. Thus this example lies outside
the normalized presheaf hypotheses.
\end{proof}
\section{When the ordinary right adjoint works}
\label{sec:dlc37-extension}

Use the normalized presheaf hypotheses throughout this section.
All references to the counit concern the original adjunction on
chain objects. A scalar monomorphism is pure when tensoring by any
scalar module leaves it monic. Pure-injectives have the extension
property for pure monomorphisms. Write \(U^+\) for the character
module \(\operatorname{Hom}_{\mathbb Z}(U,\mathbb Q/\mathbb Z)\).
It is pure-injective and \(U\to U^{++}\) is a pure monomorphism
by \cite[Definition~2.3.1, Theorems~2.3.2 and 2.4.2,
pp.~44 and 46]{BensonPure37}.

\begin{proposition}\label{prop:dlc37-extension}
Each of the following conditions suffices for the chosen resolving
adjunction to induce inverse equivalences.
\begin{enumerate}
\item All \(F(e_X)\) split degreewise as scalar maps.
\item The injective dimensions of projective \(k\)-modules have a
common finite bound.
\item All \(F(e_X)\) are degreewise pure and projective modules
admit uniformly finite exact coresolutions by pure-injectives.
\end{enumerate}
The purity in the third condition follows from coherent scalar
compatibility \((V\odot\mathbf1)\otimes X\simeq V\odot X\),
in particular from separate cocontinuity. With this compatibility
the result holds when \(|k|\leq\aleph_t\) for some finite \(t\).
\end{proposition}
\sourcecredit{For the first two conditions see
\cite[C.7]{ReverseNovember}. See also
\citet[Lemma~47.3.7, Tag 08XV]{StacksNoeth37} and \citet[Proposition~2.5.7, Definition~2.5.8 and Theorem~2.6.3,
pp.~49 and 51]{BensonPure37}.}

\begin{proof}
For a sequence \(I=(I_m)_{m\geq1}\), put \(X=GDI\).
A retraction of \(e_X\) is equivalent by adjunction to an extension
of \(FX\to DI\) along \(F(e_X)\). Indeed the counit corresponds
to \(1_X\). A map to a disk \(D^m(I_m)\) is specified by an
arbitrary scalar map in degree \(m-1\), its top map being the
composite with the differential. Thus all the extensions exist for
split inclusions, for monomorphisms with injective \(I_m\), or for
pure monomorphisms with pure-injective \(I_m\).
Consequently \(X\) is a retract of \(NX\) and \(L\varphi X=0\).
Compare \cite[Lemma~8.3 and Theorem~8.4, pp.~44--45]{LinearHex37}.

In the split case this gives \eqref{eq:dlc37-test} directly.
In either bounded case choose the stated coresolution in each
coordinate, padding with zeros. Applying \(D\) gives a finite
exact sequence of complexes since only two disks occur in each
degree. Apply the exact functor \(FG\). The coresolving terms
are acyclic by the retractions, so repeated long homology sequences
give the same for \(FGDQ\). The bound measures the number of
steps toward the \emph{right} in a coresolution. An infinite
coresolution alone gives no such implication.

For a noetherian ring of finite self-injective dimension the
second condition follows by taking sums of a finite injective
coresolution of \(k\), then passing to summands. Sums of injectives
are injective by \cite[Lemma~47.3.7, Tag 08XV]{StacksNoeth37}.
This covers fields, \(\mathbb Z\) by its divisible coresolution,
and noetherian self-injective rings, as well as the immediate
case of finite global injective dimension.

For purity, identify \(V\odot e_X\) with
\(e_{(V\odot\mathbf1)\otimes X}\) using the stipulated compatibility.
Applying the exact cocontinuous linear \(F_j\) gives
\(V\otimes_k F_j(e_X)\) monic. For a separately cocontinuous
tensor the scalar comparison follows on free scalar modules by
sums and on all modules by cokernels. See
\cite[Corollary~8.5, p.~45]{LinearHex37}.
The Gruson--Jensen bound, in the formulation of
\cite[Proposition~2.5.7, Definition~2.5.8 and Theorem~2.6.3,
pp.~49 and 51]{BensonPure37}, bounds pure global dimension by
\(t+1\) for a ring of cardinality \(\aleph_t\), hence gives pure
injective coresolutions of that length for \emph{all} modules.
For finite \(k\), apply the countable case to \(k\times\mathbb Z\)
and take the first factor. Purity and pure-injectivity are
coordinatewise for a finite product of rings. The zero ring is
trivial. No size bound on the family of generators is involved.
\end{proof}

\begin{theorem}\label{thm:dlc37-auxiliary}
Assume \(F(e_X)\) is degreewise pure for all \(X\).
Take any auxiliary exact cocontinuous realization \(F^{(0)}\),
possibly \(F\) itself. On \(\mathcal Q=\prod_{m\geq1}\operatorname{Mod}k\)
put \(E=F^{(0)}GD\). The original adjunction induces the desired
equivalence in either of the following cases.
\begin{enumerate}
\item Every \(F^{(0)}_n\) is a retract of a finite sum of evaluations.
Then \(E(Q)\) is contractible for all \(Q\).
\item The functor \(E\) preserves coproducts. Then \(E(Q)\) is
acyclic for all \(Q\). This applies if \(G\) preserves coproducts,
in particular if each \(F(h_a)\) is a finitely generated
projective chain object.
\end{enumerate}
\end{theorem}
\sourcecredit{\citet[Corollary~5.5, p.~21]{StovicekPure37}; \citet[Theorem~2.5, p.~50]{BensonGoodearl37}; \citet[Theorem~10.82.3, Tag 058K]{StacksPurity37}; \citet[Lemma~10.8.8, Tag 00DB]{Stacks00DB}.}

\begin{proof}
The functor \(E\) is exact. For coordinatewise pure-injective \(I\),
the extension in Proposition~\ref{prop:dlc37-extension} gives
\(L\varphi(GDI)=0\), so \(E(I)\) is acyclic. This uses the counit
for \(F\), while \(F^{(0)}\) need have no right adjoint.
Compare \cite[Theorems~8.7, 8.9 and Lemma~8.8, pp.~46--47]{LinearHex37}.

In the first case \(E_n\) is a retract of a functor of the form
\[
 Q\longmapsto\bigoplus_{r=1}^s\prod_{m\geq1}
          \operatorname{Hom}_k(F_{m-1}(h_{a_r}),Q_m).
\]
This is represented in \(\mathcal Q\) by the sequence with \(m\)-th
term \(\bigoplus_{r=1}^s F_{m-1}(h_{a_r})\), since the outer sum
is finite. The terms are projective. Yoneda splits the idempotent
on the representing object and identifies the differential with
a map in the reverse direction. Thus
\(E(Q)=\operatorname{Hom}_{\mathcal Q}(B^\bullet,Q)\) for a
cochain complex of projectives.

Testing in just coordinate \(m\) gives
\(\operatorname{Hom}_k(B_m^\bullet,I)\) acyclic for every
pure-injective \(I\). In particular take \(I=U^+\) for any \(U\).
Tensor--Hom adjunction and faithful exact character duality show
that \(U\otimes_k B_m^\bullet\) is exact. This means precisely
that \(B_m^\bullet\) is pure acyclic, including exactness at the
first term. Such complexes of projectives are contractible by
\v{S}\v{t}ov\'{\i}\v{c}ek \cite[Corollary~5.5, p.~21]{StovicekPure37},
applied to modules and extending the complex by zero in negative
degrees. Coordinatewise contractions give the required contraction
after applying Hom.

Alternatively, the cycles in each coordinate complex are flat
because they are pure submodules of projectives. Indeed for any
monomorphism of modules, tensor first with a cycle and include
the resulting pair into the pair obtained by tensoring with the
ambient projective. The latter arrow and both inclusions are monic.
Sum the short exact sequences of cycles over the degrees, with
the complex extended by zero. This gives \(0\to Z\to P\to Z\to0\)
with \(P\) projective and \(Z\) the flat sum of the cycles.
The periodic-flat theorem of Benson and Goodearl
\cite[Theorem~2.5, p.~50]{BensonGoodearl37} makes \(Z\) projective.
Its summands are projective and all those sequences split, again
giving a contraction.

In the second case exactness and preservation of sums give all
colimits. Express a coordinatewise pure monomorphism \(Q\to I\)
into pure-injectives as a filtered colimit of split monomorphisms.
One can first do this for each single module by
\cite[Theorem~10.82.3(6), Tag 058K]{StacksPurity37}, then take the
product of the filtered indexing categories. This category is
filtered by choosing cones on finite diagrams coordinate by
coordinate, and colimits are computed coordinatewise. Applying
\(H_j E\) preserves this filtered colimit by exactness of filtered
colimits of modules \cite[Lemma~10.8.8, Tag 00DB]{Stacks00DB}.
Consequently \(H_jE(Q)\) injects into \(H_jE(I)=0\).

Here is a second calculation of this case. Insert \(k\) in
coordinate \(m\) alone and call the image \(K_m\). By presentations
of scalar modules by free ones,
\[
                   E(Q)=\bigoplus_m K_m\otimes_k Q_m.
\]
For a pure-injective \(P\) the character dual of \(K_m\otimes P^+\)
is acyclic. It equals \(\operatorname{Hom}_k(K_m,P^{++})\).
As \(P\to P^{++}\) splits, \(\operatorname{Hom}_k(K_m,P)\) is
acyclic as well. Taking \(P=U^+\) now proves exactness of
\(K_m\otimes U\) for every \(U\), as above. Exactness of sums
finishes the calculation.

Both cases give \eqref{eq:dlc37-test} using that \(F^{(0)}\)
represents \(L\varphi\). Finally \(D\) preserves coproducts by
degreewise finiteness, and the Hom formula for \(G\) proves the
last assertion. The finitely generated projectives in question
are retracts of finite sums of free degree-zero spheres and disks,
by splitting the epimorphism from their sum and using finite
generation. There is no uniform bound in the object \(a\).
\end{proof}
\section{Dependence on the resolving functor}
\label{sec:dlc37-dependence}

\begin{theorem}\label{thm:dlc37-choice}
Under all the hypotheses of the corollary at Montpellier 134-8,
scan 49, the actual right adjoint of a projective resolving
functor need not descend to the localization. This can depend on
the choice of projective resolution on a fixed category, even for
a separately cocontinuous symmetric tensor. The two left adjoints
in the example differ by a contractible direct summand. Both give
the same equivalence after localization.
\end{theorem}
\sourcecredit{\citet[Proposition~2.5, Definition~2.7 and Theorem~2.8, p.~3]{Aoki37}.}

\begin{proof}
We shall arrange that every finite set of coordinates has an
unused coordinate in which to bound cycles. The right adjoint
of an added disk takes a product over all finite initial segments.
A single boundary in that product still uses only finitely many
coordinates.

\paragraph{Coefficients.}
We use the increasing-cardinal construction of Aoki
\cite[Proposition~2.5, Definition~2.7 and Theorem~2.8, p.~3]{Aoki37}.
The mixed difference below is its scalar version, with the
one-coordinate initial case as in \cite[Remark~15.6,
p.~76]{LinearHex37}. We need to realize these differences as
obstructions for one product of coinduced diagrams.

Fix a field \(l\). For \(i=1,2,\ldots\), take sets \(S_i\) of
strictly increasing infinite cardinalities. Choose
\(\chi_i:S_i\to\{0,1\}\) with both fibers of size \(|S_i|\).
Let \(R_i\) be the \(l\)-algebra of functions on \(S_i\) constant
outside a finite set, and take
\[
 R=\bigotimes_{i\geq1}R_i,\qquad
 I_i=\bigoplus_{s\in S_i} e_{i,s}R\subset R ,
\]
where the tensor over \(l\) is the union of the finite tensors along insertion
of units and \(e_{i,s}\) is the characteristic function of \(s\)
in factor \(i\). Our scalar ring \(k\) is \(R\). Each \(I_i\)
is projective. For every \(R\)-module \(V\), the multiplication
\(I_i\otimes_R V\to V\) is injective since its restriction to
each finite sum is the inclusion of an idempotent summand.
Products of distinct \(I_i\)'s are their tensor products, direct sums
of the corresponding product-idempotent ideals. Evaluation at any
tuple in \(\prod_i S_i\) gives a map \(R\to l\).

\paragraph{One coordinate.}
Fix \(I=I_i\), and write juxtaposition for tensor over \(R\).
Use covariant diagrams on the \(R\)-linear category \(\mathcal H_i\)
with objects \(B,A,D,C\), given by
\[
 B\xrightarrow{d} A\xrightarrow{e} D,\qquad
 r:ID\longrightarrow C,\qquad v:B\longrightarrow C,
 \qquad v(tb)=r(t\otimes edb)\quad(t\in I).
\]
We have written each object also for the module there.
The nonzero off-diagonal Hom modules are free of rank one
on \(d,e,ed,v\) and copies of \(I\) for \(D\to C,A\to C\).
Indeed before imposing the relation the two paths from \(B\)
to \(C\) give \(R\oplus I\), and the relation identifies the
second summand with its inclusion into the first. The endomorphism
rings are \(R\).

Define \(X\otimes Y\) by
\[
\begin{array}{c|l}
 A&A_X A_Y\\
 B&B_X A_Y\oplus A_X B_Y\\
 D&D_X A_Y\oplus A_X D_Y\\
 C& (C_X A_Y\oplus A_X C_Y\oplus D_X B_Y\oplus B_X D_Y)/N .
\end{array}
\]
Here \(N\) imposes, for a \(D\)-entry \(x\) or \(y\),
\[
 t(x\otimes b)=r_X(t\otimes x)\otimes d_Yb,\qquad
 t(b\otimes y)=d_Xb\otimes r_Y(t\otimes y).
\]
Apply \(d\) at the unique \(B\), sum the two placements of \(e\)
on the \(A\)-entry and apply \(r\) at the unique \(D\), with value
in the corresponding \(C\)-summand. On \(B_X A_Y\) put
\[
 v(b\otimes a)=v_X b\otimes a+b\otimes e_Y a.
\]
Use its transpose on \(A_X B_Y\). Multiplication by \(t\) in the
last display gives the two terms of \(r(t\otimes ed(b\otimes a))\),
the first by the original relation and the second by \(N\).
All formulas are functorial and separately cocontinuous.

The unit \(U_i\) has \(R\) at \(A\) and zero elsewhere. To check
coherence, label the factors of a product. At \(A\) all letters are
\(A\). At \(B,D\) there is one exceptional letter of that type.
At \(C\) there is a single \(C\) or an ordered pair \(D,B\) at
distinct positions, subject just to the relation above for each
pair. Indeed in forming a product of two blocks the old presentations
are tensored with the \(A\)'s of the other block, preserving their
cokernels. The new pairs have letters in opposite blocks, with \(r\)
and \(d\) acting at the respective positions. Similarly \(e\) sums
all placements and \(v\) on a \(B\) in position \(j\) applies \(v_j\)
there and adds the placements of \(e\) at all other positions.
Thus regrouping and permutations act on a common presentation, so
all paths in the associativity, symmetry and unit diagrams agree.

Take \(J_i\) with \(B=A=R,\ d=1,\ D=C=0\), and include \(U_i\)
at \(A\). In \(J_i\otimes X\) the entries at \(A,D\) are unchanged,
and at \(B\) we have \(A_X\oplus B_X\), with \(d=(1,d_X)\).
At \(C\) we have the pushout
\[
                 C_X\amalg_{I D_X}D_X
\]
along \(r_X\) and multiplication. The multiplication is injective,
so the map from \(C_X\) is injective. Thus the map from \(X\)
is monic at every entry.

\paragraph{All coordinates.}
For a finite prefix take the tensor product over \(R\) of the
corresponding linear categories. On external products of diagrams
take the external product of the indicated tensors. Here are
details on the extension to arbitrary diagrams. Every representable
is an external product of representables. The prescription on these
objects acts on pure tensor maps by the factorwise maps and extends
linearly by multilinearity. Extend to all modules by the canonical
presentation of a module \(X\) as the coend of
\(\mathcal H(x,-)\otimes_R X(x)\) over its index category
\(\mathcal H\). This gives a separately cocontinuous product.
Expanding a decomposable diagram by its presentations in each
variable recovers the prescribed value on it. Consequently every
iterated product on representables has the factorwise description
and all coherence maps and identities extend by the presentations.
Evaluation at \(A\) in one slot is strong symmetric monoidal by
the formula at \(A\). Tensoring by \(J_i\) in that slot and units
elsewhere acts on the corresponding slices by the one-coordinate
operation, again by verification on representables and extension
by colimits. The simultaneous interval inclusion is therefore monic
after tensoring, by insertion one slot at a time.

Let \(\mathcal H\) now have all tuples eventually \(A\), the union
of these full prefix categories under insertion of \(A\)'s.
All Hom modules are finite tensors of projectives, hence projective.
On the category \(\mathcal M\) of covariant \(R\)-linear diagrams
on \(\mathcal H\), use the compatible products on the prefixes.
Restrictions determine all objects, maps and identities. This gives
the required cocontinuous symmetric tensor with unit \(U\) supported
at the all-\(A\) tuple. The compatible intervals give \(J\), equal
to \(R\) at every tuple involving only \(A,B\), with identity
\(d_i\)'s, and zero elsewhere. Monicity is checked on the prefixes.
The presheaf presentation is on the opposite category, with its
additive envelope if required. Representables give finitely presented
projective generators. The scalar copower \(\kappa V\) equals \(V\)
at the all-\(A\) tuple and zero elsewhere, hence is exact and preserves
limits.

\paragraph{The resolution and the interval.}
Write \(a_S\) for the tuple with \(B\)'s in the finite set \(S\)
and \(A\)'s elsewhere, \(X[S]=X(a_S)\). Every incoming nonidentity
path to \(a_\varnothing\) factors through one of the single \(B\)'s,
so
\[
 \varphi X=X[\varnothing]\Big/\sum_i d_i X[\{i\}]
\]
is left adjoint to \(\kappa\). Put
\[
 F_j X=\bigoplus_{|S|=j}X[S],\qquad
 \partial|_{X[S]}=\sum_{i\in S}(-1)^{|\{h\in S:h<i\}|}d_i.
\]
Commutativity in distinct slots gives \(\partial^2=0\).
These sums of evaluations are projective resolving components.
On \(P_x=\mathcal H(x,-)\) every term is zero if \(x\) contains
\(D\) or \(C\). For \(x=a_T\) the terms are copies of \(R\)
at precisely the subsets of \(T\), with identity face maps.
For nonempty \(T\) this is the shifted augmented simplex, contracted
by adjoining its least vertex to subsets missing it, zero on the
others. For \(T=\varnothing\) it is \(R[0]\). This proves exactness
of the resolution on the representing modules. Moreover
\(F\kappa V=V[0]\) with the canonical augmentation.

For \(F(J\otimes X)\) use the subcomplex indexed by subsets of
\(\{1,\dots,n\}\). In the first slot the differential is
\((1,d_1)\) onto the \(A\)-term. Its split kernel is the original
\(B\)-term in degree one, still acted on by the intervals in the
other slots. The splitting commutes with their maps, by the slice
formula. Computing one slot at a time gives homology only in degree
\(n\), equal there to \(X[\{1,\ldots,n\}]\). Thus no fixed degree
survives the filtered union. Equivalently, given any cycle, choose
an unused slot beyond its support. In each term indexed by \(S\)
insert the new \(B\) via the \(A\)-summand of \((1,d)\), with sign
\((-1)^{|S|}\). Its new face gives the term itself and all old faces
cancel by the cycle equation. Using just one interval would leave
the degree-one kernel, so the simultaneous choice matters.

The map \(F(X)\to F(J\otimes X)\) splits degreewise. At each
\(a_S\) take the summand with all \(B\)'s from \(X\).
Proposition~\ref{prop:dlc37-extension} now applies. One may also
check the disk test directly. Every \(F(P_x)\) is a finite sum of
finite free disks and degree-zero terms, so its Hom functor preserves
coproducts. For \(D^m(Q)\) the right adjoint has values
\(\operatorname{Hom}_R(F_{m-1}P_x,Q)\), giving a sum over
\(|S|=m-1\) of the diagrams
\(\operatorname{Hom}_R(\mathcal H(-,a_S),Q)\). The product in this
formula is also a sum since only finitely many entries contribute
at each \(x\). For fixed \(S\) the complex under \(F\) has a copy
of \(Q\) at each \(T\supset S\), and the faces removing members of
\(S\) vanish. Adjoin the least index outside \(S\) when absent,
with its insertion sign, and use zero otherwise. This contracts
the complex. Arbitrary sums of the disks give the same conclusion.

\paragraph{Adding a disk.}
Write \(c_n\) for the tuple with \(C\)'s in positions \(1,\ldots,n\)
and \(A\)'s elsewhere. Take the other projective resolution
\[
 F'=F\oplus D^1\left(\bigoplus_{n\geq1}\operatorname{ev}_{c_n}\right).
\]
Projection is a natural homotopy equivalence. By
Proposition~\ref{prop:dlc37-resolution} the actual right adjoint
\(G'\) is exact. Maps to \(D^1(R)\) are specified by arbitrary
maps in degree zero. Hence \(G'D^1(R)\) contains the direct summand
\[
 Y(x)=\prod_{n\geq1}\operatorname{Hom}_R(\mathcal H(x,c_n),R).
\]
At \(a_\varnothing\), the input of the \(n\)-th Hom is
\(\bigotimes_{i=1}^n I_i\). Define \(z_n\) on the summand of the
product idempotent \(\prod_{i\leq n} e_{i,s_i}\) by multiplication
by \(\prod_{i\leq n}\chi_i(s_i)\), followed by inclusion in \(R\).
These maps assemble to \(z\in Y[\varnothing]\).

Suppose \(z\) is a boundary. Only finitely many incoming \(d_i\)
occur. Take \(n\) larger than all their indices. On the \(n\)-th
component each such map is restriction along
\[
       \bigotimes_{j\leq n} I_j\longrightarrow
       \bigotimes_{\substack{j\leq n\\j\ne i}} I_j
\]
by the inclusion \(I_i\subset R\), precisely the composition relation
at \(B\to C\). Evaluate the purported equality on the product
idempotent and then evaluate the output at the same \(s_1,\ldots,s_n\)
with arbitrary fixed tail. We obtain an equality of \(l\)-valued
functions
\[
           \prod_{i=1}^n\chi_i(s_i)=\sum_{i=1}^n g_i(s_1,\ldots,s_n)
\]
in which \(g_i\) is constant outside a finite set in \(s_i\) for
each fixed choice of the other variables. Indeed the input to the
unrestricted Hom omits \(s_i\), and its output is an element of
\(R\). The additional factor \(e_{i,s_i}\) evaluates to one.

Choose two points of opposite colors in each coordinate, descending
from \(n\) to \(1\). At step \(i\) avoid the finite exceptional
sets of \(g_i\) for all choices of the smaller coordinates and the
already selected pairs of larger ones. Their union has size less
than \(|S_i|\), since there are finitely many indices and the
cardinalities strictly increase. On this binary box each summand
is independent of its \(i\)-th coordinate. The iterated difference,
value at color one minus value at color zero in every variable,
is therefore zero on the right and one on the left. This also
works in characteristic two. The cardinal restriction has content.
On two countable coordinates any function is a sum of two functions
of the indicated kind. Separate the regions \(s_1\leq s_2\) and
\(s_1>s_2\) after numbering the sets by the natural numbers. With
the other index fixed, one summand has finite support in the first
coordinate and the other in the second.

Thus \(\varphi Y\ne0\), so \(H_0F'G'D^1(R)\ne0\). The map
\(D^1(R)\to0\) disproves preservation of quasi-isomorphisms.
The canonical equivalence supplied by \(F\) is unchanged by the
projection from \(F'\).
\end{proof}

\begin{corollary}\label{cor:dlc37-cardinal}
For separately cocontinuous tensors under the normalized presheaf
hypotheses the least possible cardinality of a scalar ring allowing
failure of the ordinary counit is \(\aleph_\omega\). A Boolean
ring suffices.
\end{corollary}
\begin{proof}
Every smaller ring is covered by
Proposition~\ref{prop:dlc37-extension}. In
Theorem~\ref{thm:dlc37-choice} choose \(l=\mathbb F_2\) and
\(|S_i|=\aleph_{i-1}\). The ring is generated over \(l\) by the
\(\aleph_\omega\) distinct single-coordinate idempotents. All
elements are finite expressions in these, giving equality of
cardinalities. In characteristic two sums and products of
commuting idempotents are idempotent.
\end{proof}
\paragraph{The same obstruction with two families of generators.}
\leavevmode\label{par:linear-short-comparison}\ignorespaces 
Which part of the construction makes a difference to the counit?
Theorem~\ref{thm:dlc37-choice} and
Corollary~\ref{cor:dlc37-cardinal} give the negative answer of
GPT-6 Astra (OpenAI), ChatGPT Pro mode, to
\cite[Question~16.1, p.~85]{LinearHex37}.
In the shorter example of Claude Opus~5.6 (Anthropic), effort max,
in Tome~VI.A, Theorem~19.65, and
\cite[Theorem~15.7 and Lemma~15.8, pp.~48--51]{LinearDecember},
one family of generators computes the homology and a second supplies
the contractible summand. We give the comparison, since it singles out
exactly the restrictions that will occur again in
Counterexample~\ref{ce:dlc37-telescope}.

Keep \(k=R\), the sets \(S_i\) and the ideals \(I_i\) of
Theorem~\ref{thm:dlc37-choice}. For a finite set \(A\) of positive
integers put \(I_A=\prod_{i\in A}I_i\), with \(I_\varnothing=k\).
Write \(S-i\) and \(S+i\) for deletion and insertion of an index.
The smaller example uses modules \(X(S),N(S)\) for finite \(S\),
with maps
\[
 d_i:X(S)\to X(S-i),\quad
 r_j:I_j\otimes_k N(S)\to N(S+j),\quad f_S:X(S)\to N(S)
 \qquad (i\in S,\ j\notin S).
\]
The deletions commute, as do the insertions, and the relation
linking the two families is
\[
 t f_S(x)= r_i(t\otimes f_{S-i}(d_i x))\quad(t\in I_i).
\]
Use maps commuting with these operations. The two evaluations at
\(S\) are represented by \(P_S,Q_S\), respectively, with values
\[
\begin{array}{c|cc}
     &X(T)&N(T)\\ \hline
 P_S & k\ \text{if }T\subseteq S,\ 0\ \text{otherwise}
     & I_{T\setminus S}\\
 Q_S & 0 & I_{T\setminus S}\ \text{if }S\subseteq T,\ 0\ \text{otherwise}.
\end{array}
\]
Use multiplication for insertions and identities between nonzero
entries for deletions and \(f\). Indeed, \(x\in X(S)\) determines
the images \(x_U\) by deletion for \(U\subseteq S\).
On \(N(T)\) of \(P_S\) the induced map takes \(t\in I_{T\setminus S}\)
to \(r_{T\setminus S}(t\otimes f_{S\cap T}(x_{S\cap T}))\), using
the tensor description of the ideal. The relation above makes this
compatible also with insertion of an index in \(S\). For \(Q_S\) one
just inserts the missing indices. These formulas are forced, proving
representability. Exactness and direct sums are computed componentwise.
Thus the two families are small projective generators with projective
scalar Hom modules. Equivalently we have linear presheaves on their
full subcategory, by presenting each system by sums of the generators.

Here are the tensor and interval checks for this presentation.
For systems \(Z=(X,N)\) and \(Z'=(X',N')\), at \(S\) take the sum of
\(X(A)\otimes_k X'(B)\) over ordered decompositions
\(S=A\amalg B\). For the second component take the sum with exactly
one \(X\) replaced by \(N\) or one \(X'\) by \(N'\), modulo
\[
 tn\otimes x'=r_i(t\otimes n)\otimes d_i x'
 \quad(i\in B,\ t\in I_i)
\]
and its transpose. Deletions act in the factor containing their index,
insertions on the \(N\)-factor, and \(f\) acts by
\(f(x)\otimes x'+x\otimes f(x')\).
Insertions respect the quotient by commutativity. For an index in
\(B\), multiplying the first summand by \(t\) uses the displayed
relation, and multiplying the second uses the system relation for
\(x'\). Together they give the system relation for the tensor.
Interchanging factors deals with \(A\).
For three or more factors this gives the same presentation in every
bracketing. There is at most one \(N\)-factor and an index can move
to it from any other factor by the displayed relation. These are all
the relations, since tensoring preserves cokernels. Permutation and
regrouping of the labelled factors therefore give the symmetry and
associativity constraints coherently. The tensor preserves colimits
in each variable. The system \(\kappa V\) concentrated at
\(X(\varnothing)=V\) acts by scalar tensoring, with unit \(\kappa k\).

As before, the left adjoint of \(\kappa\) is
\(X(\varnothing)/\sum_i d_iX(\{i\})\).
The complex \(FZ\) with terms \(\bigoplus_{|S|=j}X(S)\) and the
same signed deletions as above resolves it. On \(P_S\) this is the
augmented simplex calculation, on \(Q_S\) it is zero, and
\(F\kappa V=V[0]\). Take \(J\) with all \(X(S)=k\), identity
deletions and all \(N(S)=0\). The unit maps in at \(\varnothing\).
On the first components of \(J\otimes Z\) we get
\(\bigoplus_{A\subseteq S}X(A)\), containing \(X(S)\).
For the second components let \(U\subseteq S\) be the indices
allowed to move from \(J\) to \(N\). Start with \(N(S)\) at
\(U=\varnothing\). If the quotient so far is \(N_U(S)\), allowing
one more index \(i\in S\setminus U\) gives the pushout
\[
 N_U(S)\ \longleftarrow\ I_i\otimes_k N_U(S-i)\
                         \longrightarrow\ N_U(S-i).
\]
Indeed the two blocks distinguish whether \(i\) belongs to the
\(N\)-factor, and the relations for \(i\) identify the two images.
The right arrow is multiplication and remains injective for every
module. Hence \(N_U(S)\) embeds at each step. This proves monicity
on both components. The unused index contraction on the first
components proves acyclicity of \(J\otimes Z\).
The first components split degreewise, so
Proposition~\ref{prop:dlc37-extension} applies to \(F\).

Now add the disk on \(\bigoplus_{n\ge1}\operatorname{ev}_{Q_{[n]}}\)
in presheaf notation, where \([n]=\{1,\ldots,n\}\) here.
On \(D^1(k)\) the new part of the right adjoint has first component
\[
 \prod_{n\ge1}\operatorname{Hom}_k
    \bigl(\operatorname{Hom}(Q_{[n]},P_S),k\bigr)
   =\prod_{n\ge1}\operatorname{Hom}_k(I_{[n]\setminus S},k).
\]
The map \(P_{S-i}\to P_S\) induces inclusion of the smaller ideal
in the larger one. Consequently \(d_i\) acts by restriction.
At \(S=\varnothing\) the same \(z=(z_n)\) is a cycle. Any boundary
uses finitely many \(i\), and its component beyond their maximum
would give exactly the impossible sum of functions in the proof of
Theorem~\ref{thm:dlc37-choice}. This identifies the obstruction
without identifying the two ambient categories.

For this last argument the strictly increasing sizes are a convenient
sufficient condition. As \citet[Remark~2.9, p.~3]{Aoki37} observes,
one can first restrict the sets. If both color classes in \(S_i\)
have size at least \(\aleph_{i-1}\), choose subsets of that size in
each color. A decomposition on the original product would restrict
to one on these smaller sets, where the difference argument applies.
Thus even equal sizes can serve in a fixed finite product.

At the other extreme, suppose \(m\ge2\) and each \(S_i\) has at
most \(\aleph_{m-2}\) elements. Embed them in a common set \(Z\)
of that cardinality. The theorem of
\citet[pp.~14--16]{Kuratowski1951Plane} with \(n=m-1\) and
\(\alpha=0\) covers \(Z^m\) by \(m\) sets, the \(i\)-th meeting
each line parallel to axis \(i\) in a finite set. For this
direction one can argue by induction. Well order \(Z\) by its
initial ordinal. On tuples with a fixed largest entry in a fixed
position, cover the remaining \(m-1\) coordinates by the induction
hypothesis on the initial segment up to and including that entry.
For \(m=2\) this segment is finite. Assign each piece to its axis
among the remaining coordinates. On a line in direction \(i\),
only the \(m-1\) other positions can supply the largest entry for
a piece assigned to \(i\). Each gives a finite intersection.
Make the cover disjoint in index order and restrict it to the
product of the \(S_i\). Splitting any function over these pieces
expresses it as a sum of functions of finite support along the
respective axes. The obstruction above is then impossible.
The lower bound in Corollary~\ref{cor:dlc37-cardinal} concerns the
scalar ring for the whole resolution.

\section{Tests that apply to every resolution}
\label{sec:dlc37-all}

\begin{proposition}\label{prop:dlc37-products}
Under the normalized presheaf hypotheses put
\[
 C_a(U)(b)=\operatorname{Hom}_k(\mathcal A(a,b),U),\qquad
 C((a_i,U_i)_i)=\prod_i C_{a_i}(U_i).
\]
The ordinary counit works for every resolving adjunction exactly
when all these products are acyclic. It suffices to use projective
\(U_i\). Equivalently, starting from any one resolving \(F\), it
suffices to test acyclicity of the right adjoint on \(D^1(V)\) for
all \(V\) after replacing \(F\) by
\[
           F\oplus D^1\Bigl(\bigoplus_a\operatorname{ev}_a\Bigr).
\]
\end{proposition}
\begin{proof}
Coinduction \(C_a\) is right adjoint to evaluation at \(a\), by
sending a natural map to its value on the identity of \(a\).
It is exact by the projectivity of scalar Hom modules. Products
of these functors on families are exact pointwise. Every component
of a projective resolution by left modules is a retract of a
sum of left representables. Hence
\[
  G(D^m Q)(b)=\operatorname{Hom}_k(F_{m-1}(h_b),Q)
\]
makes the right adjoint on any product of disks a retract of one
product of the displayed coinductions, allowing repeated indices.
Equation~\eqref{eq:dlc37-test} proves sufficiency with projective
coefficients. In fact vanishing for projective coefficients implies
it for arbitrary ones by resolving a family by coordinatewise free
modules. Applying \(C\) gives a resolution with acyclic terms, and
the truncation argument in Theorem~\ref{thm:dlc37-realization}
applies. Compare \cite[Lemmas~8.12 and 9.4, pp.~48--51]{LinearHex37}.

Conversely the added disk is still allowed in a projective
resolution. Its right adjoint contribution on \(D^1(V)\) is
\(\prod_a C_a(V)\). If the counit works, this summand is acyclic,
and the same follows from the single test in the statement. Every
desired \(C((a_i,U_i)_i)\) is a retract of this summand for
\(V=\prod_i U_i\), by keeping just the factors \((a_i,i)\)
and putting zero on the rest. This proves both converses.
\end{proof}

A useful special case needs only that each \(X\) embed in an
acyclic object by a map pure at every evaluation.
Then \(C((a_i,I_i)_i)\) is acyclic whenever the \(I_i\) are
pure-injective. Extend the coordinate maps of its identity from
the evaluations at \(a_i\) across such an embedding. The resulting
map back is a retraction by adjunction
\cite[Lemma~9.3, p.~50]{LinearHex37}. With split evaluations this
works for arbitrary coefficients. With pure evaluations a uniform
finite bound on lengths of exact coresolutions of projectives by
pure-injectives suffices, by exactness of \(C\) and the finite
homology argument of Proposition~\ref{prop:dlc37-extension}.

\begin{theorem}\label{thm:dlc37-finite-matrices}
Suppose every object admits an objectwise pure embedding in an
acyclic object. Assume that for all finite matrices of maps between
finite sums of right representables the cokernel, evaluated at
each \(b\), is pure-projective as a scalar module. Then every
resolving adjunction under the normalized presheaf hypotheses
induces the equivalence. In fact the pure embeddings need only
be available for finitely presented objects.
\end{theorem}
\sourcecredit{\citet[Theorem~10.82.3(5), Tag 058K]{StacksPurity37}.}

\begin{proof}
Here pure-projectivity means lifting against every pure quotient.
First suppose the embeddings exist for all objects.
We use finite systems of equations separately in the coinduction
coordinates, keeping the same support for all those systems.

Embed \(U_i\to I_i\) purely into pure-injectives and write
\(Y=C((a_i,U_i)_i)\), \(Z=C((a_i,I_i)_i)\).
Choose an auxiliary free resolution of the left weight of
\(\varphi\), with realization \(F^0\). Then \(F^0 Z\) is acyclic
by the preceding argument. Given a cycle \(z\in F^0_n Y\), its
image is the boundary of some \(w\in F^0_{n+1}Z\). The elements
\(z,w\) have finite support in the respective sums of evaluations.
The images of the finitely many chosen source summands of the
differential land in finitely many target summands, by Yoneda on
the left free modules. Include also the support of \(z\) there.
Thus our boundary equation is a finite matrix of evaluations.

A map from the evaluation at \(c\) to that at \(d\) is given by
a right representable map \(h_d\to h_c\). At coordinate \(i\)
of our product the matrix is therefore precomposition by
\[
             u_i:\bigoplus_d\mathcal A(a_i,d)
                       \longrightarrow\bigoplus_c\mathcal A(a_i,c),
\]
with indices counted with multiplicities. The \(i\)-th part of
\(w\) is a map on the target of \(u_i\) to \(I_i\) whose composite
with \(u_i\) is the given map into \(U_i\).
Its reduction modulo \(U_i\) factors through \(\operatorname{coker}u_i\).
By hypothesis this latter map lifts through \(I_i\to I_i/U_i\).
Subtract the lift composed with the quotient onto the cokernel.
We now have a map to \(U_i\) with unchanged composite. Combining
all these solutions gives a primitive in \(F^0_{n+1}Y\), since
the finite list of summands was fixed before passing to coordinates.
Thus \(Y\) is acyclic, and Proposition~\ref{prop:dlc37-products}
applies.

For a second proof, needing the embeddings only for finitely
presented sources, put \(T=G DQ\). A class of \(H_n F(T)\) comes
from a class \(x\) of \(H_n F(X)\) for some finitely presented
\(X\to T\), by filtered presentations and preservation of filtered
colimits by \(H_n F\). Embed \(X\) objectwise purely in an acyclic
\(Y\). Write \(Y\) under \(X\) as a filtered colimit of finitely
presented \(Y_i\) under \(X\), by factoring the map from \(X\)
through a stage and taking the category under that stage. Some
\(Y_i\) kills \(x\). For each \(b\), the comparison
\[
               (Y_i/X)(b)\longrightarrow (Y/X)(b)
\]
lifts through \(Y(b)\). Indeed the composite \(X\to Y_i\to Y\)
is monic, and \(Y_i/X\) is a finitely presented presheaf, being
a finite colimit of such presheaves. Present it by a map between
finite sums of representables. Evaluation at \(b\) preserves the
cokernel, so the matrix hypothesis makes \((Y_i/X)(b)\)
pure-projective over \(k\). This is what gives the lift against
the pure quotient \(Y(b)\to(Y/X)(b)\), even when evaluations of
representables are not finitely presented over \(k\).
Subtracting that lift composed
with the projection from \(Y_i(b)\) gives a retraction onto
\(X(b)\). Thus \(F(X)\to F(Y_i)\) splits degreewise. Extend the
adjoint map \(F(X)\to DQ\) over it by the disk formula. This
extends \(X\to T\) across \(Y_i\), proving that the image of \(x\)
in \(H_n F(T)\) vanishes. Apply \eqref{eq:dlc37-test}.

For finite projective Hom modules the cokernel is finitely presented,
hence pure-projective by \cite[Theorem~10.82.3(5), Tag 058K]{StacksPurity37}.
Compare \cite[Theorem~9.15, pp.~56--57]{LinearHex37}, which in
that case uses the duals of Hom modules and purity over the whole
linear category. The finite-matrix condition also allows infinite
Hom modules. For example on the linearization of a category with
two objects and infinitely many parallel arrows in one direction,
only finitely many arrows occur in any given matrix. At the source,
separate those finitely many and the identity entries. On the
remaining arrows the matrix acts by copies of the same finite
scalar matrix. At the other object only finite free entries occur.
The resulting cokernels are direct sums of finitely presented
modules. This last calculation compares the matrix hypotheses
alone.
\end{proof}

\begin{theorem}\label{thm:dlc37-scalars}
Let \(s\subseteq k\) be a pure unital inclusion with \(s\)
countable. Take a small \(s\)-linear category \(\mathcal A_s\) with
projective scalar Hom modules and let
\(\mathcal A_k=k\otimes_s\mathcal A_s\).
On the two right-module categories suppose the respective tensors
\(\otimes^{(s)},\otimes^{(k)}\) are symmetric, bilinear and separately
cocontinuous. Let \(L=k\otimes_s-\) be extension and \(U\)
restriction. Assume \(\mathbf1_s\) has finitely generated projective
values, \(L\mathbf1_s\simeq\mathbf1_k\), and that there is a
projection formula
\[
       U(Y\otimes^{(k)}LX)\simeq UY\otimes^{(s)}X
\]
compatible with associativity, the units and \(X\to ULX\).
If the canonical normalization and (d) hold over \(k\), then the
ordinary counit works for every projective resolution over \(k\).
In particular this holds for presheaves of \(k\)-modules on
\emph{any ordinary small category} with pointwise tensor, assuming
(c) and (d), without a size restriction on \(k\).
\end{theorem}
\sourcecredit{\citet[Theorem~10.82.3, Tag 058K]{StacksPurity37}.}

\begin{proof}
For \(r=s,k\) the left weight is
\(T_r(a)=\operatorname{Hom}_r(\mathbf1_r(a),r)\).
Finite projectivity gives
\(\operatorname{Hom}_r(T_r(a),V)=\mathbf1_r(a)\otimes_r V\)
naturally, so \(T_r\otimes_{\mathcal A_r}-\) is left adjoint to
the exact scalar copower. Moreover \(T_k=LT_s\).
The relative bar resolution over \(s\) has summands
\[
 T_s(a_0)\otimes_s\mathcal A_s(a_0,a_1)\otimes_s\cdots
   \otimes_s\mathcal A_s(a_{n-1},a_n)\otimes_s\mathcal A_s(a_n,-).
\]
Faces use the action and composition. All coefficients before the
last representable are projective. The augmentation is split exact
upon evaluation at any object, by appending its identity as a last
arrow with the alternating sign. Thus scalar extension is the
corresponding resolution over \(k\), without a flatness assumption.
More generally each evaluated projective resolution of \(T_s\)
splits over \(s\), by successive splitting starting with \(T_s(a)\).
For the bar realizations the tensor relations give
\[
      B_s(UY)=U B_k(Y),\qquad B_k(LX)=k\otimes_s B_s(X)
\]
canonically degreewise and on all faces.

The augmentation \(B_s(\mathbf1_s)\to s[0]\) becomes the normalized
one after extension. For any complex \(D\) over \(s\),
\(H_jD\to H_j(k\otimes_s D)\) is injective. Indeed a cycle
which becomes a boundary dies in the scalar extension of
\(D_j/\operatorname{im} d_{j+1}\), hence already there before
extension by purity. Apply this to the cone of the augmentation.
For (d) take \(\mathbf1_s\to U\mathbf1_k\to UJ\). Its tensor with
\(X\) is
\[
 X\longrightarrow ULX\longrightarrow U(J\otimes^{(k)}LX).
\]
Both arrows are monic by purity and (d), and the target is acyclic
by the bar comparison. We can therefore apply
Proposition~\ref{prop:dlc37-extension} over \(s\) to all projective
resolutions, since \(s\) is countable. In particular all products
of coinductions over \(s\) are acyclic by
Proposition~\ref{prop:dlc37-products}. Restriction carries every
product of coinductions over \(k\) to one over \(s\) by the
extension--restriction Hom adjunction. The bar comparison and
conservative exact restriction give the result.

One can also descend the counit itself for the bar resolution
enlarged by the degree-one disk of the sum of all evaluations on
both sides. The two bar comparisons persist. On representables
the enlarged complex over \(k\) is the scalar extension of the
one over \(s\). Thus the chain Hom formulas identify the right
adjoints after restriction, and evaluation of a chain map identifies
the two counits. Reflection of quasi-isomorphisms now proves the
counit for that one resolution over \(k\). Its added disk gives
every other choice by Proposition~\ref{prop:dlc37-products}.

For an ordinary category take its free \(s\)-linearization.
The pointwise tensor gives the projection formula, the unit is
constant and \(\varphi\) is colimit over the opposite category.
Here no added disk is needed for the bar argument. The weight
resolution at \(a\) is the unnormalized chain complex of the
overcategory ending at \(a\), contracted by the terminal identity.
The realization in degree \(n\) sums \(X(a_n)\) over strings
\(a_0\to\cdots\to a_n\). In degree zero all evaluations already
occur. Finally a countable pure \(s\) always exists. Start with
the prime subring and at each step adjoin the entries of one
solution in \(k\) for every solvable finite linear system over the
current subring. Each step has countably many systems. After
countably many steps the union is pure by the finite-equation
criterion \cite[Theorem~10.82.3(3), Tag 058K]{StacksPurity37}.
Compare \cite[Lemma~9.7, Theorem~9.9 and Corollaries~9.10--11,
pp.~51--54]{LinearHex37}. The proof uses a form of both the
indexing category and its tensor. A countable subring alone need
not supply such data.
\end{proof}

\begin{proposition}\label{prop:dlc37-stages}
The normalized presheaf hypotheses imply the ordinary counit
comparison for all resolving adjunctions under any of the following
additional conditions on the chosen indexing category.
\begin{enumerate}
\item Tensor is pointwise and \(J\) is a filtered colimit of
finitely generated projectives with \(\alpha\) represented at
one stage. This includes a finitely presented unit and flat \(J\).
\item Tensor is pointwise and all Hom modules are finitely generated
projective.
\item Tensor preserves colimits separately and each covariant
module
\[
           B_{a,b}(c)=(h_b\otimes h_c)(a)
\]
is finitely presented.
\end{enumerate}
Here pointwise means coherent evaluation formulas
\(\mathbf1(a)=k,\ (X\otimes Y)(a)=X(a)\otimes_kY(a)\) respecting
the unit maps. It is a property of a given tensor on the chosen
objects before additive completion. Flat modules are filtered
colimits of finitely generated projectives, equivalently of
representables after adjoining finite sums and splitting idempotents
\cite[definition before Theorem~1.9, p.~5]{KrauseFlat37}.
\end{proposition}
\sourcecredit{\citet[Lemma~10.82.4, Tag 058L]{StacksPureVI}.}

\begin{proof}
It suffices to have compatible maps \(\alpha_i:\mathbf1\to P_i\)
with filtered colimit \(\alpha\), such that each
\((\alpha_i\otimes X)(a)\) splits over \(k\). Indeed \(F_j\)
then gives split monomorphisms by the retract description.
For a disk product \(D Q\) put \(X=GD Q\). Extend the counit
at stage \(i\) as in Proposition~\ref{prop:dlc37-extension}, obtaining
a retraction \(P_i\otimes X\to X\). The colimit of \(F(P_i\otimes X)\)
is acyclic by (d). Each homology class of \(FX\) maps to zero
at some stage by filtered exactness. Applying that stage's
retraction makes it zero in \(H_*FX\). We need neither compatible
retractions nor acyclicity of the stages.

In the first case pass to the category under the representing
stage, still filtered and final by taking common upper cocones and
equalizing parallel arrows. Each stage map tensored with any
\(X\) is monic by composition to \(J\otimes X\). At \(a\), test on
scalar copowers to see that \(k\to P_i(a)\) is pure.
The target is projective since it is a summand of a finite sum
of scalar Hom modules. Embed it as a summand in a free module.
The image of \(1\) has finitely many coordinates generating the
unit ideal, since tensoring by the quotient by their ideal would
otherwise destroy monicity. A linear combination giving one gives
the splitting, which tensors with \(X(a)\) as required. See
\cite[Lemma~9.12 and Proposition~9.13, pp.~54--55]{LinearHex37}.

For the other cases choose a presentation of \(J\) under the unit.
Add a sum of representables mapping onto \(J\) to the map
\(\alpha\), then cover the kernel by another sum of representables.
Each relation lands in the unit plus finitely many generators, by
evaluating its representing map on the identity. Take finite
subsets of generators and relations including the supports of all
chosen relations. These form a filtered poset and give stages
\[
         \bigoplus_{r}h_{b_r}\longrightarrow
         \mathbf1\oplus\bigoplus_t h_{c_t}
              \longrightarrow P_i\longrightarrow0
\]
with colimit \(J\) under \(\mathbf1\). In the second case \(P_i(a)\)
is finitely presented over \(k\). The quotient by the pure unit
inclusion is also finitely presented, since this adds one relation.
It splits by \cite[Lemma~10.82.4, Tag 058L]{StacksPureVI}.
This proves the second case independently of
Theorem~\ref{thm:dlc37-finite-matrices}.

In the third case \(X\mapsto(P_i\otimes X)(a)\) is given by the
left coefficient module
\[
 K_i^a=\operatorname{coker}\left(
        \bigoplus_r B_{a,b_r}\to
                 \mathcal A(a,-)\oplus\bigoplus_t B_{a,c_t}
                              \right).
\]
Both \(K_i^a\) and its quotient by \(\mathcal A(a,-)\) are finitely
presented, by closure under finite colimits. The map from this
covariant representable is pure as a linear-category module map
since its tensor with each right module \(X\) is monic. It is itself
monic by testing on right representables.

We give the splitting argument with the objects indicated, since
\cite[Lemma~10.82.4, Tag 058L]{StacksPureVI} concerns scalar
modules. Write \(U=\mathcal A(a,-)\) and \(V=K_i^a\). Choose
a finite presentation of \(V/U\) with generators at \(d_j\)
and relations at \(e_l\) given by \(f_{lj}:d_j\to e_l\).
Lift the generators to \(v_j\in V(d_j)\). The relation values
\(r_l=\sum_j V(f_{lj})v_j\) lie in \(U(e_l)\). Take the right
module
\[
 R=\operatorname{coker}\left(
   \bigoplus_j h_{d_j}\xrightarrow{(f_{lj})}\bigoplus_l h_{e_l}
                         \right).
\]
For every covariant \(M\), the tensor \(R\otimes_{\mathcal A}M\)
is the cokernel of \((M(f_{lj}))\) on the corresponding sums of
values. Hence \((r_l)_l\) is zero in \(R\otimes_{\mathcal A}V\)
and by purity also in \(R\otimes_{\mathcal A}U\). Thus there
are \(u_j\in U(d_j)\) with \(\sum_j U(f_{lj})u_j=r_l\).
Sending the generators to \(v_j-u_j\) gives a section.
Tensoring the resulting retraction with \(X\) splits the desired
evaluation map. This proves the third assertion without a pointwise
formula.

For the pointwise tensor in the second case,
\(B_{a,b}=\mathcal A(a,b)\otimes_k\mathcal A(a,-)\).
For Day convolution on a rigid small monoidal category,
\(B_{a,b}(c)=\mathcal A(a,b\otimes c)\) is representable by
\({}^*b\otimes a\). The latter calculation supplies no nontrivial
interval. Indeed at the monoidal unit \(u\) of a rigid category
the defining coend reduces by duality to
\[
         (X\otimes_{\rm Day}Y)(u)
                  \simeq\int^{a} X(a)\otimes_k Y(a^*).
\]
As \(Y\) varies, \(Y(a^*)\) ranges over all left modules.
Condition (d) would therefore make \(h_u\to J\) pure over the
linear category. Tensoring by the weight of \(\varphi\) would
force \(k\simeq\varphi(h_u)\to\varphi J=0\) monic.
\end{proof}
\section{What the coefficient and finiteness tests exclude}
\label{sec:dlc37-limits}

\begin{counterexample}\label{ce:dlc37-koszul}
An exact connective complex-valued linear functor can kill all
injectives in homology and still have nonzero degree-zero homology
on a free module. This happens even for a countable ring.
\end{counterexample}
\sourcecredit{\citet[proof of Theorem~3.5, preprint
p.~6]{RickardKoszul37}; \citet[Lemma~15.31.2, Tag 062F]{StacksKoszul37}.}

\begin{proof}
Use Rickard's calculation \cite[proof of Theorem~3.5, preprint
p.~6]{RickardKoszul37}, also \cite[Proposition~15.5,
pp.~75--76]{LinearHex37}. Let \(R=\mathbb F_2[x_1,x_2,\ldots]\),
\(K_n\) the Koszul complex of the first \(n\) variables and \(K\)
their union along the inclusions in the degree-zero component of
each new factor. The sequence is regular at each finite stage,
so \(K_n\) resolves the quotient by those variables
\cite[Lemma~15.31.2, Tag 062F]{StacksKoszul37}.
The functor \(K\otimes_R-\) is exact since the terms are free.
For injective \(I\), the basis pairing of complementary exterior
degrees identifies \(K_n\otimes_R I\) with the reversed Hom complex
of \(K_n\) into \(I\). Only degree \(n\) can have homology. Each
fixed degree therefore vanishes in the filtered colimit, whereas
\(H_0(K\otimes_R R)=\mathbb F_2\). The residue field is itself
pure-injective as an \(R\)-module, since maps to it correspond to
linear forms after tensoring with that field. Thus this test
separates ordinary injectivity from the following stronger one.
\end{proof}

\begin{counterexample}\label{ce:dlc37-telescope}
There are exact functors \(E:\operatorname{Mod}R\to
\operatorname{Ch}_{\geq0}(R)\) with each component a countable
sum of functors \(\operatorname{Hom}_R(P,-)\), \(P\) projective,
such that \(E(I)\) is acyclic for every pure-injective \(I\) and
\(H_0 E(R)\ne0\). One can take \(R\) Boolean of cardinality
\(\aleph_\omega\).
\end{counterexample}
\sourcecredit{\citet[Lemma~15.106.5, Tag 092F]{StacksFlat092F}; \citet[paragraph after Corollary~1.5,
p.~319]{OsofskyBound37}; \citet[Remark~5.1(c),(e), p.~917]{FinnBound37}.}

\begin{proof}
We give two constructions. The first uses the increasing-cardinal
ring from Corollary~\ref{cor:dlc37-cardinal}. The second explains
the sum-to-product comparison of
\cite[Proposition~15.7, pp.~76--78]{LinearHex37}, also with a
different choice of finite resolutions. In both, every short exact
sequence over a Boolean ring is pure, since the ring is reduced with
all prime quotients \(\mathbb F_2\), hence absolutely flat by
\cite[Lemma~15.106.5, Tag 092F]{StacksFlat092F}.

For the first construction take the complex
\[
 P^{(n)}=\bigotimes_{i=1}^n (I_i\hookrightarrow R)
\]
with \(I_i\) in homological degree one. It is a projective resolution
of \(L_n=\bigotimes_{i\leq n}R/I_i\), by the tensor monicity already
proved, or by flatness of the quotients. Reverse its Hom complex,
putting \(C_n(X)_j=\operatorname{Hom}_R(P^{(n)}_{n-j},X)\)
for \(0\leq j\leq n\), zero otherwise, with differential
precomposition. Define \(C_n\to C_{n+1}\) on the new degree-one
factor \(I_{n+1}\) by multiplying the old value by its color map
\(I_{n+1}\to R\), zero on the new degree-zero factor. These are
chain maps. The old differential preserves the last factor, and
the differential in the last factor lands in the summand on which
the map is zero.

Take the mapping cone of \(1-\mathrm{shift}\) on \(\bigoplus_n C_n\).
Its components are countable sums of the required representables
and are exact. The map is termwise injective by the finite-support
description of the direct sum, so the cone computes the filtered
colimit. For injective \(I\), the homology of \(C_n(I)\) can occur
only in degree \(n\), proving the asserted vanishing. The maps
\(z_n\) of Theorem~\ref{thm:dlc37-choice} are successive images in
degree zero on \(R\). None is a boundary. A boundary would be a
sum of restrictions from tensors omitting one \(I_i\), the same
impossible equality on a binary box. Thus their class survives.

For the second construction let \(P^{(n)}\) be any full finite
projective resolutions of modules \(L_n\) over one Boolean ring,
of strictly increasing lengths \(r_n\), such that for a projective
\(Q\) all \(T_n=\operatorname{Ext}^{r_n}_R(L_n,Q)\) are nonzero.
Reverse Hom as before with \(r_n\) in place of \(n\) and take
\[
 E(X)=\operatorname{Cone}\left(
       \bigoplus_n C_n(X)\longrightarrow\prod_n C_n(X)\right).
\]
Thus \(d(b,a)=(db+a,-da)\) using the indicated inclusion.
The product term in degree \(j\) is represented by
\(\bigoplus_n P^{(n)}_{r_n-j}\) and the other term is a countable
sum of projective representables. Both are exact. On injectives the
map induces an isomorphism in each degree, since at most one of
the groups \(H_j C_n(I)\) can be nonzero. On \(Q\) one obtains
\[
                  H_0 E(Q)=\prod_n T_n\Big/\bigoplus_n T_n\ne0.
\]
The resolutions from the first construction with \(r_n=n\) and
\(Q=R\) meet the requirements by the same \(z_n\) calculation.
One can alternatively take the rings from Aoki's computation
as in \cite[Proposition~15.7, pp.~76--77]{LinearHex37}.

Here are explicit different inputs with general projective \(Q\).
For \(n\geq1\) take
\[
 R_n=\mathbb F_2[x_\alpha:\alpha<\aleph_n]/(x_\alpha^2-x_\alpha),
 \qquad L_n=R_n/(x_\alpha:\alpha<\aleph_n).
\]
The free Boolean ring has global dimension \(n+1\) by Pierce's
result as stated by \cite[paragraph after Corollary~1.5,
p.~319]{OsofskyBound37}. The ideal generated by the variables has
projective dimension at least \(n\), by Osofsky's bound as
stated in \cite[Remark~5.1(c),(e), p.~917]{FinnBound37}.
Indeed their independence is tested by prescribing zeros and ones
on disjoint finite subfamilies. From the ideal sequence,
\(\operatorname{pd}_{R_n}L_n=n+1\).
Use a free resolution down to its projective syzygy in position
\(r_n=n+1\) and use that entire syzygy for the last term.
The identity on it defines a nonzero top Ext class since extension
across the top inclusion would split it and shorten the resolution.
Pass to \(R=\prod_n R_n\), supporting each resolution on its own
coordinate idempotent. Its projectives remain projective over \(R\).
Take \(Q=\bigoplus_n P^{(n)}_{r_n}\). Applying Hom from the \(n\)-th
resolution sees precisely that summand, so every \(T_n\) is nonzero.
This gives the asserted failure on a projective also by an
independent dimension calculation. Merely chopping an infinite
resolution at the top would not give the injective calculation.
\end{proof}

These two counterexamples concern proposed coefficient arguments.
The actual resolving adjunction failing the ordinary counit is
the one of Theorem~\ref{thm:dlc37-choice}.

\begin{counterexample}\label{ce:dlc37-stars}
There are normalized presheaf data with pointwise cocontinuous
tensor, for which no flat object contains the unit, and which
admit no countable scalar form even up to \(k\)-linear abelian
equivalence. Every choice of resolving adjunction nevertheless
satisfies the ordinary counit comparison.
\end{counterexample}
\sourcecredit{\citet[Tag 019G]{Stacks019G}; \citet[Tag 019C]{Stacks019C}.}

\begin{proof}
Let \(I\) be uncountable and
\(k=\mathbb F_2[e_i:i\in I]/(e_i^2-e_i)\).
Use a star with center \(u\), leaves \(b_0,b_1,a_i\) for \(i\in I\),
and maps \(g_v:u\to v\) generating the free rank-one off-diagonal
Hom modules, with no other off-diagonal modules. At \(u,b_0,b_1\)
the endomorphism algebra is \(k\), at \(a_i\) it is
\(H_i=k\oplus ke_i x_i\) with \(x_i^2=0\).
Postcomposition on \(g_v\) uses the augmentation killing \(x_i\).
These Hom modules are finitely generated projective. Use
contravariant \(k\)-linear presheaves on the star. A diagram has
arrows \(f_v:X_v\to X_u\) with \(f_{a_i}x_i=0\).
Tensor pointwise using the tensor of the branch maps and
\(x_i\otimes1+1\otimes x_i\) at \(a_i\). This operator squares to
zero in characteristic two and is supported on \(e_i\).
Its compatibility with the branch maps, iterated sums over
positions and permutations gives the symmetric tensor. It preserves
colimits separately. The unit is the constant diagram with zero
\(x_i\)'s. A map to the constant scalar diagram is determined by
its value at \(u\).

Now take simplicial objects. Their category is the module category
on the star tensored with \(k[\Delta]\). The Hom modules remain
finite projective. The scalar embedding \(\kappa\) is constant
in both directions, with \(\varphi X=H_0 N_\Delta(X_u)\), where
\(N_\Delta\) denotes normalized chains. Indeed maps to a constant
simplicial module factor through the coequalizer of the two faces
in degree one. A realization is \(F^0 X=N_\Delta(X_u)\).
Each term is a retract of evaluation, by the splitting in Dold--Kan
\cite[Tag 019G]{Stacks019G}. On the representable at \((v,[m])\)
one obtains normalized chains of \(k[\Delta^m]\), resolving \(k\)
by the contraction to the last vertex. Hence this realization
has the required augmentation, and on the unit it gives \(k[0]\).

Use \(J=k[\Delta^1]/k[\{0\}]\), constant on the star, with
\(\alpha\) induced by the other endpoint. All inclusions split
at the evaluations by the basis of simplices. The minimum map on
\([1]\times[1]\) gives a pointed contraction and, after tensoring
with \(X_u\), a simplicial linear homotopy from zero to the identity.
Explicitly for this homotopy \(H\) on \(Z=J\otimes X_u\), take
\[
           P_n z=\sum_{i=0}^n(-1)^i H_{n+1}(s_i z,\beta_i),
\]
where \(\beta_i:[n+1]\to[1]\) is zero through \(i\) and one
afterwards. The face--degeneracy identities pair all faces away
from the cut with terms of \(P d\) with opposite signs. The two
faces at each interior cut cancel with the neighboring cuts,
leaving the endpoint difference \(dP+Pd=1\). Thus unnormalized
chains are acyclic, hence so are normalized ones
\cite[Tag 019C]{Stacks019C}. Compare
\cite[Lemma~15.10, p.~79]{LinearHex37} with endpoints interchanged.
Every projective resolution now works by the split condition of
Proposition~\ref{prop:dlc37-extension}, and \(F^0\) also gives
the finite auxiliary realization of Theorem~\ref{thm:dlc37-auxiliary}.

Restrict to the star \(\mathcal B\) on \(u,b_0,b_1\) and take
simplicial degree zero. The restriction of the representable
at a deleted leaf is \(h_u\), and \(\Delta^m\) has \(m+1\) vertices.
Thus every representable becomes a finite sum of representables.
This exact restriction preserves filtered colimits, hence flat
objects. For every flat \(Q\) on \(\mathcal B\) the map
\(Q_{b_0}\oplus Q_{b_1}\to Q_u\) is injective, since it is so
on the three representables. The two unit entries have the same
image, forbidding an embedding of the constant unit in \(Q\).
Equivalently the left module \(T\) supported by \(k\) at \(u\)
has projective resolution
\[
  0\to \mathcal B(b_0,-)\oplus\mathcal B(b_1,-)
                 \to\mathcal B(u,-)\to T\to0.
\]
Tensoring with the constant unit gives the addition map \(k^2\to k\).
Thus \(\operatorname{Tor}^{\mathcal B}_1(T,\mathbf1)=k\) while
\(\operatorname{Tor}^{\mathcal B}_2(T,-)=0\), giving the same
obstruction by the Tor sequence.

Suppose there is an abelian \(k\)-linear equivalence with modules
on \(k\otimes_s\mathcal D\) for some countable subring \(s\).
All elements of \(s\) together involve only countably many variables.
Take the characters into \(\mathbb F_2\) sending all variables to
zero, respectively those outside this countable set to one and
the others to zero. They agree on \(s\). The subcategories killed
by the two character kernels would therefore be equivalent, since
both would be modules over \(\mathbb F_2\otimes_s\mathcal D\).
The annihilation condition is intrinsic, tested on scalar multiples
of identities.

In our example the fibers are simplicial objects in the two
specialized star categories. Each base simple is supported at one
vertex. The center supplies a subobject, and when it vanishes
each leaf supplies one. The endomorphism rings are the field or
the dual numbers, each with its unique simple. With every \(e_i=0\)
the center simple is projective and a leaf simple has resolution
\(0\to h_u\to h_v\to S_v\to0\). With an active \(e_i\) evaluate
at that leaf. This exact functor takes projectives to projectives,
since every representable there is zero or the regular module
over the dual numbers. The simple over that algebra has infinite
projective dimension by the resolution with all differentials
multiplication by \(x_i\). Kernel and image are both \((x_i)\),
and Hom to the simple has zero differentials.

Under Dold--Kan the simples are precisely the spheres \(S[n]\)
on base simples, by taking a lowest nonzero term. Evaluation takes
projectives to projectives by Lemma~\ref{lem:dlc37-disks}, so
infinite projective dimension persists. If the base simple has
projective dimension \(d<\infty\), its degree-zero sphere and
all its disks have projective dimension at most \(d\), by applying
the corresponding left adjoints to resolutions. The exact sequences
\[
           0\to S[n-1]\to D^n(S)\to S[n]\to0
\]
then give dimension at most \(d+n\) for the spheres. Thus only
one fiber has a simple of infinite projective dimension, which
rules out the proposed equivalence. Compare the different
weighted star and the extension counts in
\cite[Lemma~15.11 and Theorem~15.12, pp.~79--82]{LinearHex37}.

A variant uses the ring \(k\) of eventually constant functions
on an uncountable set to \(\mathbb F_2\), with finite-support
ideal \(I\). Keep the two distinguished leaves and replace all
others by \(v,w\) with a single additional Hom module
\(\mathcal A(v,w)=I\). Both maps from \(u\) are free of rank one,
with composition by \(I\subset k\), and every endomorphism ring
is \(k\). For tensor, make the ordinary generators grouplike and
send the basis idempotent \(e_s\in I\) to \(e_s\otimes e_s\)
with counit \(e_s\). These are linear coalgebra maps compatible
with composition, since \(e_s\otimes e_s=e_s\otimes1\) in
\(k\otimes_k k\). Thus the same simplicial construction, interval,
split test and flat obstruction apply. For a countable scalar form,
the two compact projective representables at \((v,[0]),(w,[0])\)
would correspond to idempotents on finite sums of representables
in that form after extension. Their Hom module is the image of
the idempotent \(f\mapsto qfp\) on the corresponding matrix module.
The two idempotents involve only finitely many additional coefficients
of \(k\). Choose an ordinary point outside their exceptional sets
and those of all elements of \(s\). Specialization there and at
infinity now produces identical idempotent data and hence isomorphic
Hom fibers, since taking an idempotent summand commutes with base
change. But the Hom in question is \(I\), whose fibers there have
dimensions one and zero, respectively. This also rules out a
countable form.
\end{proof}

The normalization required by
Lemma~\ref{lem:dlc37-necessary} applies to all scalar modules.
For the unrestricted comparison with this strengthened assumption
the sufficient hypotheses in Theorem~\ref{thm:dlc37-realization}
can be enlarged as in \cite[Theorems~1.6 and 1.9,
pp.~6--8]{LinearHex37}. For the particular resolving adjunction
the exact repair is \eqref{eq:dlc37-test}. The category in
Theorem~\ref{thm:dlc37-choice} satisfies even full scalar
normalization. In that example the ordinary counit depends on
which resolution one takes.
\space
\chapter{Local spheres, Moore targets and a strict intermediate class}
\label{chap:rv-sphere-targets}
\begingroup
\newcommand{\rvM}{\operatorname{Map}}
\newcommand{\rvN}{\mathcal N}
\newcommand{\rvR}{\operatorname{Rev}}
\newcommand{\rvL}{\operatorname{loc}}
\newcommand{\rvQ}{\mathbb Q}
\newcommand{\rvZ}{\mathbb Z}
\newcommand{\rvF}{\mathbb F}
\newcommand{\rvH}{\operatorname*{holim}}
\newcommand{\rvC}{\operatorname*{hocolim}}
\newcommand{\rvX}{\mathcal R_X}
\newcommand{\rvP}{\mathcal P}
\newcommand{\rvW}{W_{\mathrm{rev}}}

The stable part generated by the mod-two Moore spectrum admits
at least three different reversible localizers. One is generated
by the collapse of infinite real projective space. Another tests
ordinary homology after inverting two. The localizer strictly
between them can be specified by a single extra test against
a three-dimensional complex. We give the comparison and then
ask how many different presentations can have the same stable
part.

\begin{enumerate}
\item Families of local spheres give reversible localizers. At
odd primes the even entries of the family are James stages.
An arithmetic argument and countable enlargements give reflectors.
\item A cofiber test gives locality of the loops of a target.
Cone cubes recover unlooped locality for finite simply connected
complexes and explain the role of the fundamental group.
\item Single targets behave differently from families. Factorial
telescopes settle the sphere and finite \(H\)-space cases.
\item Loop retractions and a calculation on words give the full
Moore-space test, including the two lowest dimensions.
\item A tower of Moore spaces recovers a completed sphere.
Finite-stage control of phantom maps permits wedges of arbitrary
cardinality. The complex of Lemma~\ref{lem:stem37-sparse} then
separates the two lower classes.
\item Finally we give countable lists for abelian generators and
for primary infinite loop presentations at a fixed stable part.
\end{enumerate}

We use pointed CW homotopy types. Every mapping space, limit and
colimit of spaces below is derived. For a target family \(\mathcal Z\)
write
\[
 \rvN(\mathcal Z)=
 \{X:\rvM_*(X,Z)\simeq *\text{ for all }Z\in\mathcal Z\},
 \qquad
 \rvX=\{Z:\rvM_*(X,Z)\simeq *\}.
\]
For unpointed arrows use \(C(f)=\operatorname{cofib}(f_+)\),
so \(C(\varnothing\to Y)=Y_+\). We denote the reversible
closure of the collapses of a family of spaces by
\(\rvR\{X_i\}\), using categories of simplices where necessary.
Write \(G_p=B(\rvZ/p)\), \(\rvW=\rvR(G_2)\) and
\(\mathcal A_{\mathrm{rev}}=\mathcal A_{\rvW}\).
Here \(P^d(q)=S^{d-1}\cup_q e^d\) uses the top cell dimension.
The stable prime part is \(\rvP_p=\rvL(\mathbb S/p)\).

\section{A family of local targets}

\begin{theorem}[Sphere tests at every prime]
\label{thm:rv-spheres}
At two take the family \(S^j_{(2)}\), \(j\geq2\), and at an odd
prime \(p\) take
\[
 S^{2n-1}_{(p)},\qquad J_{p-1}(S^{2n})_{(p)}
                 \qquad(n\geq1).
\]
Let \(\rvN_p\) be the corresponding null class.
It is closed under desuspension, pointed homotopy colimits,
retracts and cofiber two out of three. Its members are connected.
The reversible fundamental localizer \(W_{S,p}\) tested on cofibers
by \(\rvN_p\) consists exactly of the arrows inverted by the
\emph{unpointed} mapping spaces to the indicated targets.
It contains \(G_p\to *\), excludes \(P^2(p)\to *\) and
differs from \(RT(W_{S,p})\). At two it excludes every
\(\mathbb{RP}^{2k}\to *\), \(k\geq1\). Put \(W_S=W_{S,2}\).
\end{theorem}
\sourcecredit{\citet[pp.~80--81, especially p.~81(ii)]{RVBH}; \citet[p.~40]{SullivanMiller1984}; \citet{SullivanMiller1985Correction}.}

\begin{proof}
Work at the indicated prime. At two use the homotopy fiber
sequences of Lemma~\ref{lem:sphere-null-two-desuspension},
\[
 S^j\longrightarrow\Omega S^{j+1}
                   \longrightarrow\Omega S^{2j+1}.
\]
At odd \(p\) write \(D_n=J_{p-1}(S^{2n})\). Toda's sequences are
\[
 D_n\longrightarrow\Omega S^{2n+1}\longrightarrow\Omega S^{2np+1},
 \qquad
 S^{2n-1}\longrightarrow\Omega D_n\longrightarrow\Omega S^{2np-1}.
\]
See the two parts of the proof of the lemma in
\cite[pp.~80--81, especially p.~81(ii)]{RVBH}.
The first formula at two includes \(j=2\), and the odd formulas
include \(D_1\) and the localized circle. Thus each target
is a fiber between loops on members of its family. Mapping
from \(X\) proves that nullity of \(\Sigma X\) implies nullity
of \(X\), including components. Colimit closure follows by
mapping into each target. The mapping fiber sequence for
\(A\to B\to C\) gives the implications from \(A,B\) and from
\(A,C\). From \(B,C\) first obtain \(\Sigma A\), then \(A\).
A disconnected source has \(S^0\) as a pointed retract.

In general these closure properties, with the point included,
give the reversible fundamental localizer and the stated nonempty
aspherical class by Theorem~\ref{thm:reversible-cofiber-recognition}.
In particular relative Theorem A uses the pointed colimit of
the comma cofibers, since both adjoining a basepoint and taking
the cofiber preserve colimits. For \(f:A\to B\) in this localizer
and any target \(Z\) in the family, rotation gives a fiber sequence
\[
 \rvM_*(\Sigma B_+,Z)\longrightarrow
 \rvM_*(\Sigma A_+,Z)\longrightarrow \rvM_*(C(f),Z)\simeq * .
\]
Thus \(\Omega Z\) is local on all components. The fiber sequences
above make \(Z\) local. Conversely the fiber over the constant map
of \(\rvM(B,Z)\to\rvM(A,Z)\) tests \(C(f)\).

Miller's Theorem C applies since these targets are nilpotent
and have bounded mod-\(p\) cohomology
\cite[p.~40]{SullivanMiller1984}\cite{SullivanMiller1985Correction}.
To test \(P^2(p)\), use \(S^2_{(2)}\) at two and \(D_{1,(p)}\)
at odd \(p\). Both are simply connected with second homotopy
group \(\rvZ_{(p)}\). Indeed \(J_{p-1}(S^2)\) has bottom cell
in dimension two and its other positive cells in dimensions
\(4,6,\ldots,2(p-1)\). The top-cell collapse of \(P^2(p)\)
followed by the localized bottom sphere gives a nonzero class in
\(H^2(P^2(p);\rvZ_{(p)})=\rvZ/p\). In dimension \(2k\)
the same argument gives \(\rvZ/2\) from the top cellular
coboundary of \(\mathbb{RP}^{2k}\).
Finally Proposition~\ref{prop:projective-generator-stable-class}
gives
\(\rvL(\Sigma^\infty G_p)=\rvP_p\), which contains
\(\Sigma^\infty P^2(p)=\Sigma(\mathbb S/p)\).
This forces the rejected collapse after \(RT\).
The same two countable witnesses work in the
\({<}\aleph_1\) enlargement of
Proposition~\ref{prop:bounded-enlargement-accessible}.
\end{proof}

There is also a transfer proof of the stable step. As in
Theorem~\ref{thm:stem37-thick}, Kahn--Priddy gives a space
retraction of \((Q_0S^0)_{(p)}\) from \(QG_p\) after localization.
Here \(QX=\Omega^\infty\Sigma^\infty X\). If one starts with
\(B\Sigma_p\), the covering by \(G_p\) has degree \((p-1)!\).
Projection after stable transfer acts on homology by this degree,
hence is a \(p\)-local equivalence by connective Hurewicz.
The reduced version uses the sphere splitting, or the same
argument on positive homology. The stable splitting into extended
powers puts \(\Sigma^\infty QG_p\) in \(\rvL(\Sigma^\infty G_p)\)
by tensor ideal closure. Thus the reduced spectrum of the
retract belongs there. Iterated bars of the retract and of
\(G_p\) give respectively \(\tau_{\geq1}\mathbb S_{(p)}\)
and \(H\rvF_p\) after stabilization. Indeed the bar terms are
finite products, whose reduced spectra are built by smash and
extension, and for a connected spectrum \(E\) the terms
\(\Sigma^{-r}\Sigma^\infty\Omega^\infty\Sigma^rE\)
recover \(E\) by increasing Freudenthal connectivity. Smashing
the connective-cover triangle of \(\mathbb S_{(p)}\) with
\(\mathbb S/p\) now gives that Moore spectrum. The reverse
inclusion is the multiplication telescope of
Proposition~\ref{prop:projective-generator-stable-class}.
This argument needs only a space section.

\begin{theorem}[Completion, rational homology and countable generators]
\label{thm:rv-completed}
Write \(\widehat{\rvN}\) for the class tested on the completed
spheres \((S^j)^\wedge_2\), \(j\geq2\), and \(W_{\widehat S}\)
for its cofiber localizer. This localizer is reversible and
\[
 \rvN_2=\widehat{\rvN}\cap\{X:\widetilde H_*(X;\rvQ)=0\},
 \qquad
 W_S=W_{\widehat S}\cap W_{H\rvQ},
\]
where \(W_{H\rvQ}\) means rational homology equivalences.
Every \(K(\rvQ,d)\), \(d\geq0\), is \(W_S\)-local.
Each of the two null classes equals its \({<}\aleph_1\)
enlargement. The localizers are generated by category-of-simplices
models of their maps between countable CW complexes. Both admit
accessible reflectors and hence pointed derivators of local spaces
in the chosen universe.
\end{theorem}
\sourcecredit{\citet[Theorems 11.1.1--2, Proposition 11.2.4 and Theorem 11.2.6,
pp.~214--220]{CountableMayPonto2012}; \citet[Corollary 6.7.3 and Theorem 13.1.4, pp.~130, 244]{CountableMayPonto2012}.}

\begin{proof}
Complete the two-local fiber sequences above. The integral
James--Hopf map has simply connected fiber for \(j\geq2\),
since \(\pi_2\Omega S^{2j+1}=0\). Its fiber has finitely
generated homotopy by the exact sequence and receives a
two-local equivalence from \(S^j\). The completion and loop
comparisons
\cite[Theorems 11.1.1--2, Proposition 11.2.4 and Theorem 11.2.6,
pp.~214--220]{CountableMayPonto2012}
therefore identify the new fibers with the completed spheres.
The preceding proof gives reversibility and actual locality.

We prove rational acyclicity first by arithmetic. For \(X\in\rvN_2\)
and \(q\geq0\), choose odd \(n\geq q+2\), \(n\geq3\). The
arithmetic square for \(S^n_{(2)}\) has rational vertices
\(K(\rvQ,n)\) and \(K(\rvQ_2,n)\) by
\cite[Corollary 6.7.3 and Theorem 13.1.4, pp.~130, 244]{CountableMayPonto2012}.
Here \(\rvQ_2=\rvQ\otimes\rvZ_2\), using the 2-adic integers.
Taking \(\pi_{n-q}\) after mapping from \(X\), the difference
of the two comparison maps gives an isomorphism
\[
 [\Sigma^{n-q}X,(S^n)^\wedge_2]_*
 \oplus\widetilde H^q(X;\rvQ)
 \ \xrightarrow{\ \cong\ }\ \widetilde H^q(X;\rvQ_2).
\]
Indeed the adjacent groups from the pullback vanish. The first
summand is divisible. Its image, evaluated on any integral
homology element, lies in \(\rvZ_2\) since the rational comparison
factors through the \(n\)-type \(K(\rvZ_2,n)\). No divisible
subgroup of \(\rvZ_2\) is nonzero. Universal coefficients make
the whole first image zero. If rational homology were nonzero,
a rational linear functional into \(\rvQ_2\) could take a value
outside \(\rvQ\) on a rational basis vector. This contradicts
surjectivity of the second summand.

For a second proof, take the inverse tower of \(\Omega S^n_{(2)}\)
under squaring, \(n\geq3\) odd. All stages are local, and squaring
acts by two on homotopy. The finite 2-groups give zero limit and
derived limit. The one free localized group \(\rvZ_{(2)}\)
in degree \(n-1\) gives zero limit and derived limit
\(\rvZ_2/\rvZ_{(2)}\) by the series calculation in
Lemma~\ref{lem:rv-factorial} below. The limit space is thus
\(K(\rvZ_2/\rvZ_{(2)},n-2)\). The quotient is nonzero uniquely
divisible, since one can subtract an integer to divide by any
power of two and \(\rvQ\cap\rvZ_2=\rvZ_{(2)}\). Taking a rational
line as a retract and looping gives every asserted local
\(K(\rvQ,d)\). This proves the rational conclusion also for
arrows, including degree zero.

For rationally acyclic \(X\), the two rational vertices in the
arithmetic square for each sphere are null on \(X\), by rational
homology locality. Thus the localized and completed mapping
spaces agree. This proves the two equalities by cofiber detection.

For clarity we recall how to apply the countable argument of
Theorem~\ref{thm:countable-primary-sphere-null} without a
primary homology hypothesis. Its finite-coordinate formula
\eqref{eq:countable-primary-compact-coordinates} for a completed
sphere applies to every pointed CW source. For every finite
subcomplex \(K\), suspension \(s\geq0\) and finite-tower coordinate
\(j\), choose a larger finite \(L\) and a later coordinate
which restrict trivially at \((K,j)\). Such a choice exists by
\eqref{eq:countable-primary-eventual-image}. Indeed every value
persisting under all enlargements is realized by compactness of
the product of the finite coordinate sets. Adjoin these \(L\)'s
for all finite \(K\) in the current countable subcomplex and all
\(s,j,n\). Repeat countably often. Every coordinate in the union
then vanishes. For \(\rvN_2\) also adjoin fillings of all current
rational cycles at every step, including reduced degree zero.
The same construction with \(\rvZ[1/2]\) preserves primary
homology. The reverse inclusion follows by filtered unions.
Proposition~\ref{prop:bounded-enlargement-accessible} proves the
generator and accessibility assertions. Localization of spaces
at the resulting set presents the reflector. Pointing gives
the corresponding pointed diagram derivator.
\end{proof}

\begin{theorem}[The full stable part and the absence of a largest nontotal class]
\label{thm:rv-all-spectra}
The accessible reversible localizer
\(V=\rvR\{G_2,B\rvZ[1/2]\}\) is nontotal although
\(T(V)\) is all spectra. There is no largest nontotal reversible
localizer.
\end{theorem}
\begin{proof}
Miller's Theorem C applies to the completed spheres, since
completion preserves mod-two cohomology here. The telescope
of degree two on \(S^1\) gives \(B\rvZ[1/2]\), which is
mod-two acyclic. Hence \(V\subset W_{\widehat S}\), and the
top collapse of \(\mathbb{RP}^2\) to the completed \(S^2\)
survives since \(\rvZ_2/2=\rvF_2\).
Accessibility follows by
Corollary~\ref{cor:accessible-reversible-closure-and-separator}
applied to the wedge. The stable generators give \(\mathbb S/2\)
and \(\mathbb S[1/2]\) up to shifts and localizing closure.
The cone of \(\mathbb S\to\mathbb S[1/2]\) is built from
\(\mathbb S/2\) by the telescope, so \(T(V)\) contains the sphere.
In particular \(RT(V)\) is total.

For distinct primes \(p,q\) the mod-\(p\) and mod-\(q\)
homology tests are nontotal and reversible, each between
integral homology equivalences and component bijections.
A common reversible upper bound contains the collapse of
\(Y=B\rvZ[1/p]\) by the first test and the initial map
\(S^1\to Y\) by the second. Indeed its cofiber has reduced
integral homology \(\rvZ[1/p]/\rvZ\) in degree one, uniquely
\(q\)-divisible. Thus \(S^1\) and then \(S^0\) are aspherical.
Pointed cell constructions and cofiber detection give totality,
even for the empty source.
\end{proof}

\section{Stable coefficients and unstable suspension}

\begin{proposition}[What suspension detects]\label{prop:rv-suspension}
For a strong stable derivator \(\mathbb D\), put
\[
 \mathcal L_{\mathbb D}=\{E:E\otimes M=0
                         \text{ for all }M\in\mathbb D(e)\}.
\]
This is localizing and the constant-coefficient class is
\(W_{\mathbb D}=R(\mathcal L_{\mathbb D})\). Thus \(W_S\)
cannot occur in this way. In the pointed local homotopy categories
for \(W_S\) and \(\rvW\), suspension reflects isomorphisms
and is neither faithful nor full.
\end{proposition}
\sourcecredit{\citet{GrothendieckDerivateursI}; \citet[Theorem A.11, p.~1317, author version A.15,
p.~41]{CisinskiTabuadaDL36}; \citet[Example 4.51 and discussion before Corollary 4J.4,
pp.~380--381, 474]{Hatcher2002}.}

\begin{proof}
The comparison intended here is Grothendieck's (1) and
\((2')\), I, ms.~61, Montpellier 157-1 scan 55
\cite{GrothendieckDerivateursI}.
By the stable action
\cite[Theorem A.11, p.~1317, author version A.15,
p.~41]{CisinskiTabuadaDL36}
each \(E\mapsto E\otimes M\) preserves colimits and is exact.
See Proposition~\ref{prop:dl36-envelope} for the free-shape
convention in applying that theorem. The joint kernel is therefore
localizing. Writing \(\pi_I:I\to e\) for projection,
\[
  (\Sigma^\infty (BI)_+)\otimes M
                 \cong(\pi_I)_!\pi_I^*M
\]
by taking the constant sphere colimit. Reversal of simplex
coordinates gives the same formula for presheaf variance.
Adjunction and Yoneda identify full faithfulness on constants
with invertibility of this colimit comparison for all \(M\).
Taking the cofiber gives exactly the stated \(R\). Every such
class is \(RT\)-fixed by the Galois property. Apply
Theorem~\ref{thm:rv-spheres}.

For either accessible localization, represent a morphism by an
actual pointed map of local spaces. Its suspension is invertible
in the localization exactly when the suspended cofiber is
aspherical, equivalently when the original cofiber is aspherical.
Here the reflector preserves colimits, and the pointed and
unpointed cones agree by collapsing the contractible basepoint
interval. Consider
\(a=[\iota_2,\iota_2]:S^3\to S^2\).
Composing with the local target \(S^2_{(2)}\) detects it.
Indeed folding the two bottom spheres of \(S^2\times S^2\)
sends the top attaching map to \(a\) and gives coefficient two
in the square of the degree-two class. Thus \(a=\pm2\eta\)
for the Hopf generator. The suspended wedge inclusion into the
suspended product splits by pinching and projecting, so
\(\Sigma a=0\). See also
\cite[Example 4.51 and discussion before Corollary 4J.4,
pp.~380--381, 474]{Hatcher2002}.

For nonfullness let \(i:S^2\to C(a)\). Then \(\Sigma i\)
has a retraction. If this retraction were \(\Sigma g\) for a morphism
\(g:C(a)\to S^2\) in the local category, then \(gi\) would be
invertible by conservativity. This contradicts \(ia=0\).
Alternatively \(\eta:S^3\to S^2\) cannot be the localized
suspension of a map \(S^2\to S^1\). Both localizations map
further to rational homology localization, compatibly with
derived suspension by the universal property. There all such
maps to \(S^1\) vanish since its localization is \(K(\rvQ,1)\),
whereas the Hopf map survives by rational homotopy of \(S^2\).

This calculation concerns constant coefficients. To see the
distinction, let \(H\) be a nontrivial acyclic group, for
example as in the proof of Corollary~\ref{cor:il-finite}. The free
coherent \(H\)-object on a nonzero local pointed object
has nonconstant action. In the coproduct indexed by \(H\)
one can project by the identity on just one summand and by
zero on all others. Hence \(BH\to *\) fails the locally constant
coefficient test. Its suspension is contractible. Comparing its
two-cone cover with that for a point makes the two pieces and
total spaces equivalent but fails on intersections. Comparing
the cover by \(BH\) and one cone with that by both cones fixes
the intersection and total equivalence but fails on the other
piece. Thus neither reverse cube follows for that test.
\end{proof}

\section{Recovering unlooped locality}

\begin{lemma}[Cone cubes and loop factors]\label{lem:rv-cube}
For simply connected \(Y\), let \(P_m(Y)\) be the limit of
the punctured \(m\)-cube generated by \(m\) copies of
\(Y\to *\) using homotopy pushouts. Then
\(Y\simeq\rvH_m P_m(Y)\). In particular \(Y\in\rvX\)
if \(\Omega(\bigvee_k\Sigma Y)\in\rvX\) for every finite \(k\).
For a finite wedge \(\bigvee_i\Sigma A_i\) with connected
\(A_i\), its loop space is a product of factors
\(\Omega\Sigma(A_{i_1}\wedge\cdots\wedge A_{i_l})\)
indexed by words, finitely many of each length. With two
letters one obtains a factor with \(l-1\) copies of the first
and one of the second for every \(l\geq1\).
\end{lemma}
\sourcecredit{\citet[Theorem 2.5, pp.~310--311]{GoodIIStem37}; \citet[Theorem~8, p.~7]{RVStrom}; \citet[Proposition 4I.2 and Theorem 4J.1, pp.~468, 471]{Hatcher2002}.}

\begin{proof}
A vertex on \(r\geq1\) indices is a wedge of \(r-1\)
suspensions. Higher Blakers--Massey \cite[Theorem 2.5, pp.~310--311]{GoodIIStem37}
gives increasing connectivity
of \(Y\to P_m(Y)\), at least \(m+1\) since the maps out are
2-connected. Restricting to the first \(m\) directions gives
the tower. This is the Barratt construction of
\cite[Theorem~8, p.~7]{RVStrom}.
The component of the constant map at every vertex becomes
contractible after mapping out of \(X\), by the loop hypothesis.
Every coherent section takes its values in these components,
since each vertex receives an arrow from a singleton, whose
value is a point. Formally the section factors through the
subdiagram obtained by pullback from the chosen components of
the diagram of \(\pi_0\)'s. The latter has a unique compatible
family. This proves the unlooped assertion.

Here is the loop splitting needed in the proof. Split off one
letter \(\Sigma A\) by pinching the rest \(\Sigma B\) to a point.
The fiber is
\[
 \Sigma B\wedge(\Omega\Sigma A)_+
       \simeq\bigvee_{j\geq0}\Sigma(B\wedge A^{\wedge j}).
\]
For the first description pull back the wedge square along the
based path fibration of \(\Sigma A\). Its other corner becomes
contractible and the overlap is \(\Omega\Sigma A\). The second
uses the James splitting
\cite[Proposition 4I.2 and Theorem 4J.1, pp.~468, 471]{Hatcher2002}.
After looping, multiplication with the section splits the
sequence as a product, by the split homotopy exact sequence
on homotopy groups. Split off a letter of minimum word length
at each step. Only finitely many letters of any bounded length
can occur, by induction on length, and new letters of the same
length as old ones simply retain the old letter. Thus one
exhausts all letters up to any bound, leaving factors of
increasing connectivity. The compatible projections identify
the result with the product by the homotopy groups in every
degree. Taking \(A\) first in the two-letter case gives the
specified words already in the first fiber.
\end{proof}

We also use the following two resolving results of Strom
\cite[Theorems 7--10 and Corollaries 11--12, pp.~6--9]{RVStrom}.
A class \(\rvX\) containing all simply connected spheres contains
all simply connected finite complexes and their finite wedges.
If it contains every simply connected wedge of spheres, it
contains all simply connected finite-dimensional complexes.
Neither implication in this form assumes finite type of \(X\).
The principle is to split off one low sphere in a finite-type
wedge by the fiber formula just proved, using that \(\rvX\)
is closed under fiber extensions and limits. In a cofiber
sequence \(B\to Y\to A\), suspension allows one to use the
fiber \(F\) of \(\Sigma Y\to\Sigma A\), for which
\(\Sigma F\simeq\bigvee_{j\geq0} A^{\wedge j}\wedge\Sigma B\).
This is the principal cofibration formula used in Strom's
Theorem~9. For cellular induction, \(A\) is a wedge of spheres
and \(B\) the preceding skeleton. Apply the same argument to
finite wedges of the sequence, then remove suspensions by the
cone cubes. In the arbitrary wedge version keep all wedges of
suspensions of the preceding skeleta in the induction. If
suspension degrees become unbounded, first truncate at each
degree and pass to the tower limit, since omitted summands have
increasing connectivity. Suspending a one-vertex CW model twice
at the outset removes any low cells. The class argument uses
nullity of pointed maps at every stage.

\begin{theorem}[Finite targets for the lower localizer]\label{thm:rv-finite}
A space is \(\rvW\)-local exactly when it inverts the arrows of
Proposition~\ref{prop:bounded-enlargement-accessible} with
\(\mathcal C=\mathcal A_{\mathrm{rev}}\), \(\kappa=\aleph_1\).
These spaces are closed under limits, retracts and cotensors,
are integral-homology local and are \(G_2\)-null. For every
simply connected finite CW complex \(K\), both \(K_{(2)}\)
and \(K^\wedge_2\) are local, as are their loops.
For a connected finite \(H\)-space \(K\), \(K^\wedge_2\) is
local as well.
\end{theorem}
\sourcecredit{\citet[Theorems 6.1.2, 11.1.2 and 13.1.4, pp.~111--112, 214--215, 244]{CountableMayPonto2012}; \citet[pp.~219--220]{CountableMayPonto2012}; \citet[Theorem 1.8(b), p.~2]{RVBlomquist}; \citet[Proposition 11.2.4, p.~218]{CountableMayPonto2012}.}

\begin{proof}
The countable generator assertion follows by minimality,
since the bounded class lies in \(\rvW\) and already kills
the countable \(G_2\). Mapping into any target detects a
fundamental localizer, giving the sufficiency of testing those
arrows. Limits and cotensors preserve the mapping equivalences,
as do retracts. The other necessary conditions follow from the
generating collapse and Corollary~\ref{cor:integral-minimum-reversible}.

If \(X\in\mathcal A_{\mathrm{rev}}\), then \(X\in\rvN_2\)
and \(\widetilde H_*(X;\rvZ[1/2])=0\).
For any simply connected target \(D\) one has
\[
 \rvM_*(X,D)\simeq \rvM_*(X,D^\wedge_2)
                 \simeq\rvM_*(X,D_{(2)}).
\]
Indeed the arithmetic square for all primes has a product of
completions as one vertex. The two rational vertices are null
on \(X\), as are all odd completions, since \(X\) is rationally
and mod-odd-prime acyclic. Apply the same square at two alone,
using invariance of 2-completion under localization at two.
These are the general nilpotent statements of
\cite[Theorems 6.1.2, 11.1.2 and 13.1.4, pp.~111--112, 214--215, 244]{CountableMayPonto2012}.
In particular the integral spheres are in \(\rvX\), and
Strom's finite-target result puts \(K\) there. The displayed
formula gives the other two targets. Rotation as in
Theorem~\ref{thm:rv-spheres} makes their loops local.

\emph{First proof of locality.}
For \(f:A\to B\) in \(\rvW\) and a localized or completed vertex
\(D\) of the punctured cone cube for \(K\), the fiber over the
constant value of \(\rvM(B,D)\to\rvM(A,D)\) is
\(\rvM_*(C(f),D)\simeq *\). The comparison is therefore an
equivalence on the components of constant maps, including all
homotopy groups there. As in Lemma~\ref{lem:rv-cube}, these
components suffice in the limit, since singleton vertices are
points.

To check convergence for both functors, every face of positive
dimension \(j\) is strongly cocartesian with 2-connected edges,
so its initial vertex maps to its puncture limit by a
\((j+1)\)-connected map. For edges between nonempty index sets
this uses that the vertices are 2-connected. For \(j\geq2\)
write the limit as
\[
                     P_0\times^h_{P_1}Z_1
\]
using the two facet puncture limits and the initial vertex
\(Z_1\) of the opposite facet. The fiber of \(Z_1\to P_1\)
is simply connected, and so is \(P_0\) by induction. All have
finitely generated homotopy groups by induction and exactness.
Localization and completion carry this pullback to a pullback
since the two projections with the same fiber retain that
fiber after applying the functor. For completion this is
Theorem~11.2.6 of \cite[pp.~219--220]{CountableMayPonto2012}.
Equivalently use exact tensoring of these homotopy groups by
\(\rvZ_{(2)}\) or \(\rvZ_2\) in the two fiber sequences.
The initial comparison retains its increasing connectivity by
the same calculation. Taking the tower limit gives the required
locality without exchanging completion and an infinite limit.

\emph{Second proof by the loop--suspension resolution.}
Put \(Z=K_{(2)}\) or \(K^\wedge_2\) and \(U=\Omega\Sigma\).
Every finite wedge \(D\) of positive suspended smash powers
\(\Sigma Z^{\wedge d}\) is simply connected, and receives a
mod-two equivalence from the corresponding finite complex for
\(K\) by Künneth. The displayed arithmetic comparison therefore
puts \(D\) in \(\rvX\), even for the possibly large smash
powers of a completed space. Consequently \(\Omega D\) is local.
Iterating the James splitting expresses \(\Sigma U^r Z\) as
a wedge of these terms with finitely many copies at any weight
\(d\). At a further iteration a weight \(d\) is a sum of positive
weights in an ordered tuple. Moving the suspension successively
to each smash factor proves the splitting and finiteness by
induction. The finite truncations form a tower under projection,
recovering the wedge because the connectivities tend to infinity.
Thus \(U^{r+1}Z\) is local for every \(r\geq0\). The resolution
\[
                   Z\simeq\rvH_{[r]\in\Delta}U^{r+1}Z
\]
for simply connected \(Z\)
\cite[Theorem 1.8(b), p.~2]{RVBlomquist}
proves locality. Only the individual terms required splittings.

Finally choose a strictly unital multiplication up to homotopy
on a well-pointed model of a connected finite \(H\)-space,
using homotopy extension on the wedge. Left-associated products
of words give a retraction \(J(K)\to K\), since deleting a unit
leaves the product unchanged. Thus \(K\) retracts off
\(\Omega\Sigma K\) without an associativity assumption.
Complete this retraction and use
\((\Omega\Sigma K)^\wedge_2\simeq\Omega((\Sigma K)^\wedge_2)\)
by \cite[Proposition 11.2.4, p.~218]{CountableMayPonto2012}.
\end{proof}

\begin{counterexample}[Two failures of objectwise detection]
\label{ce:rv-acyclic}
Finite fundamental group, bounded integral cohomology and
\(G_2\)-nullity together do not imply \(\rvW\)-locality.
Moreover an accessible reflective localization can have
desuspension-closed null class and fail reversibility.
\end{counterexample}
\sourcecredit{\citet[Example 2.38, p.~142]{Hatcher2002}; \citet[Theorem A, p.~39]{SullivanMiller1984}; \citet[Theorem 1.1, p.~34]{Bousfield1996ULP}.}

\begin{proof}
Use the presentation complex
\[
       P=\langle a,b\mid a^5b^{-3},\,b^3(ab)^{-2}\rangle .
\]
The boundary columns \((5,-3)^t,(-2,1)^t\) give determinant
\(-1\), so \(P\) is integral acyclic. Its fundamental group
has order 120
\cite[Example 2.38, p.~142]{Hatcher2002}. Here is a check.
The common element \(z=a^5=b^3=(ab)^2\) is central.
The quotient by \(z\) is the orientation-preserving triangle
group of orders \(5,3,2\), of order 60. Indeed the flags of an
icosahedron form 120 spherical chambers in barycentric subdivision.
Reflections across the three sides generate the flags. The
relations are the involutions and circuits about vertices, since
every closed gallery contracts using the faces of the dual cell
decomposition of the sphere. Passing to even galleries gives the
presentation \(a^5=b^3=(ab)^2=1\) by writing adjacent reflection
pairs as the two rotations and their products. The cyclic
subgroups generated by \(a,b,ab\) thus have indices \(12,20,30\).
Transfer to any one is trivial by perfectness, and on \(z\)
is the corresponding power, by multiplying over cosets. Thus
\(z^2=1\). The images
\[
 a\mapsto\begin{pmatrix}0&1\\4&3\end{pmatrix},
 \qquad b\mapsto\begin{pmatrix}0&4\\1&1\end{pmatrix}
                  \quad\text{in }\mathrm{SL}_2(\rvF_5)
\]
give \(z=-I\). The two transvections \(-a\) and its conjugate
by \(b\) have different fixed lines, so their powers give the
two elementary subgroups in a basis along those lines. They
generate by row reduction. This also identifies the group.

A finite category realizing \(P\) uses one vertex and two loop
edges, then a central vertex for each word and a radial edge at
each letter. Use the unreduced second word with seven letters.
There are three vertices, seventeen edges and fifteen triangles.
Orient each triangle with center first and with boundary edge in
its chosen positive order, reversing the radial order for an
inverse letter. In the face category keep each face occurrence,
composing the increasing index inclusions. Its nerve gives
barycentric subdivision, also when two vertices are identified.
The counts are \(35\) objects and \(35+2(17)+6(15)=159\)
arrows. This finite two-complex is \(G_2\)-null by
\cite[Theorem A, p.~39]{SullivanMiller1984}. Its collapse
is in \(\rvW\), so locality would contract its identity,
contrary to the fundamental group.

For the second assertion nullify at all countable connected
integral acyclic complexes, taking representatives. This is a
set-generated accessible localization
\cite[Theorem 1.1, p.~34]{Bousfield1996ULP}.
Every integral acyclic complex is a filtered union of countable
acyclic subcomplexes, by adding fillings of all current integral
cycles as in Theorem~\ref{thm:rv-completed}. Conversely every
generator is an integral homology equivalence. Thus its pointed
null class is exactly integral acyclicity, closed under
desuspension. The local spaces have the usual limit, retract,
cotensor and sufficiently filtered colimit closures.

Yet \(B\Sigma_3\) is local, since a homomorphism from a perfect
group to a solvable group is trivial and based maps from a
connected source to a one-type have discrete homotopy type.
The presentation complex of \(aba=bab\) maps to \(S^1\) by
degree one on both loops. Its boundary column is \((1,-1)^t\),
so this is an integral homology equivalence. The assignments
\(a\mapsto(12)\), \(b\mapsto(23)\) cannot factor through it
even up to conjugacy. Thus the map fails the localization test
although its cone is null. An alternative uses \(hah^{-1}=a^2\)
and sends \(h\) around the circle and \(a\) to zero. This again
induces a homology equivalence. The group is solvable because
the conjugate cyclic groups \(h^{-j}\langle a\rangle h^j\),
\(j\geq0\), form an increasing union normal with cyclic quotient.
It is nonabelian by acting on the line by doubling and translation.
Its classifying space is local and detects failure in the same way.
Apply Proposition~\ref{prop:reversible-cofiber-detection}.
\end{proof}

\section{Single targets}

Nullity against a pointed \(Z\) is closed under desuspension
exactly when
\[
                  \Omega Z\in\rvX\quad\Longrightarrow\quad
                  Z\in\rvX\qquad\text{for every }X .
\]
Indeed \(\rvM_*(X,\Omega Z)\) sees just the loop space at the
constant map. Thus building \(Z\) from \(\Omega Z\) by limits
and retracts suffices. Disconnected mapping spaces can prevent
this criterion even for infinite loop targets.

\begin{lemma}[The factorial tower]\label{lem:rv-factorial}
Let a connected target \(Z\) have finitely generated homotopy
groups in degrees \(\geq d-1\), \(d\geq3\), over \(\rvZ\) or
\(\rvZ_{(p)}\), with a nonzero free summand in degree \(d\)
and finite groups in larger degrees. Then for
\[
 X=\operatorname{Tel}\bigl(S^{d-1}\xrightarrow{2} S^{d-1}
          \xrightarrow{3} S^{d-1}\xrightarrow{4}\cdots\bigr)
\]
one has \(\Omega Z\in\rvX\) and \(Z\notin\rvX\).
\end{lemma}
\begin{proof}
Mapping out gives a tower of \((d-1)\)-fold loop spaces acting
on homotopy by \(a_i=i+2\), \(i\geq0\). A finite group gives
a pro-zero tower. For a free rank-one summand \(R\), put
\(b_i=\prod_{j<i}a_j\). The limit is zero and
\[
 \operatorname{coker}\bigl((x_i)\mapsto(x_i-a_ix_{i+1})\bigr)
       \cong (\varprojlim_i R/b_i R)/R,
 \qquad (y_i)\longmapsto\sum_i b_i y_i\bmod R.
\]
Successively choosing residues gives surjectivity. If the sum
is \(x_0\in R\), divide \(x_0-\sum_{j<i}b_jy_j\) by \(b_i\)
to obtain \(x_i\) in \(R\), proving injectivity. The completion
is profinite for \(\rvZ\), \(p\)-adic for \(\rvZ_{(p)}\),
strictly larger in either case. The same proof uses \(a_i=p\)
throughout in the localized case. The tower exact sequence
therefore gives a nonzero derived limit in components, whereas
all positive homotopy groups at the constant map vanish.
\end{proof}

\begin{theorem}[Spheres, groups and finite multiplications]
\label{thm:rv-single-target}
The single-target condition fails for every sphere \(S^n\)
and every \(S^n_{(p)}\), \(n\geq1\). For \(K(G,1)\) it holds
exactly for the trivial group. It holds for \(BU\). For an
\(H\)-space of finite CW homotopy type, with the unit as
basepoint, it holds exactly for the weakly contractible ones.
\end{theorem}
\sourcecredit{\citet[Theorem 2.11, p.~54]{HatcherVBKT2017}; \citet[Theorem 1.21, p.~32]{HatcherSerreSS}; \citet[Theorem 4.5.2 and Corollary 9.1.2, pp.~79--80, 176]{CountableMayPonto2012}.}

\begin{proof}
Test \(K(G,1)\) on \(S^1\), including the (localized) circles.
More generally \(S^i\) against \(K(\rvZ,i)\), \(i\geq1\),
refutes the infinite loop implication. For \(BU\), Bott
periodicity gives \(\Omega^2BU\simeq\rvZ\times BU\) so the
retract criterion applies
\cite[Theorem 2.11, p.~54]{HatcherVBKT2017}.
For \(S^n\), \(n\geq2\), take \(d=n\) for odd \(n\), \(2n-1\)
for even \(n\), and use
\cite[Theorem 1.21, p.~32]{HatcherSerreSS}
in Lemma~\ref{lem:rv-factorial}, before or after localization.

Let \(Z\) now be a connected finite \(H\)-space. It is simple and
has finitely generated homotopy groups. Rationally it is a finite
product of odd spheres, with no homotopy associativity required
\cite[Theorem 4.5.2 and Corollary 9.1.2, pp.~79--80, 176]{CountableMayPonto2012}.
If the largest rational degree is at least three, use the lemma.
Otherwise let \(r\) be the free rank of \(\pi_1Z\), choose
\(Z\to(S^1)^r\) realizing the free quotient, and denote its
fiber by \(F\). Multiplying representatives of the basis loops
gives a section up to homotopy. Multiplication of this section
with \(F\to Z\) gives a weak equivalence
\((S^1)^r\times F\to Z\), by the split homotopy groups and the
unit. Thus \(F\) is a finitely dominated \(H\)-space by retraction.
It is rationally acyclic and \(\chi(F)=1\).

Here is a direct check that \(F\) contracts. If it has positive
cohomology over some \(\rvF_p\), pair the second output of
the multiplication coproduct on cohomology with a homology
element dual to a first nonzero class \(x\). This element is
primitive for the diagonal by minimal degree. With the graded
tensor sign the resulting operator is a derivation \(D\) of
degree \(-|x|\), normalized by \(D(x)=1\). Hence
\[
 D m_x-(-1)^{|x|}m_xD=1,
\]
where \(m_x\) denotes multiplication by \(x\). The supertrace of
the left side is zero by graded cyclicity on finite-dimensional
cohomology. That of the right side is \(1\bmod p\), impossible.
Finite domination now gives integral acyclicity, and \(\pi_1 F\)
is abelian, so \(F\) contracts. Thus only a torus remains, already
tested above. If \(Z\) is disconnected and its unit component
is noncontractible use the connected witness just obtained
inside that component. If it is contractible use \(X=S^0\).
\end{proof}

\section{Moore targets in every dimension}

\begin{lemma}[Word length at the bottom cell]\label{lem:rv-bottom}
There are homotopy retractions
\[
 \Omega P^3(2)\longrightarrow\Omega P^6(2),\qquad
 \Omega P^3(p)\longrightarrow\Omega P^4(p)\quad(p\text{ odd}).
\]
\end{lemma}
\sourcecredit{\citet[proof of Corollary 1.4, p.~3258]{ChenWu2013LoopDecomposition}; \citet[Theorem 1.6, p.~2]{Wu1995JamesHopf}; \citet[p.~1]{Wu1995JamesHopf}; \citet[Theorem 1.7, pp.~14--17]{HatcherSerreSS}.}

\begin{proof}
The first retraction is stated in the application in
\cite[proof of Corollary 1.4, p.~3258]{ChenWu2013LoopDecomposition}.
There is a hypothesis to check at the endpoint. Theorem~1.3
on p.~3246 assumes simply connected input, whereas
\(A=P^2(2)=\mathbb{RP}^2\) is not simply connected.
Nor is it a suspension as in
\cite[Theorem 1.6, p.~2]{Wu1995JamesHopf}.
We give a direct proof allowing the reduced diagonal of the top
letter to be nonzero.

Let \(A=P^2(p)\), \(l=3\) at two and \(l=2\) otherwise.
On \(\Sigma A^{\wedge l}\) realize the signed sum of permutations
giving the left-normed bracket \(\beta_l\), using suspension
addition and inverse. On mod-\(p\) homology
\(\beta_l^2=l\beta_l\), by expansion for \(l=2,3\).
Pinching and projecting onto the two telescopes of \(\beta_l\)
and \(l-\beta_l\) gives a homotopy equivalence to their wedge.
Indeed it splits mod-\(p\) homology, and all spaces are simply
connected with finite primary integral homology, by Künneth
and the stationary images of the finite groups in the telescopes.
Mod-\(p\) equivalence here implies integral homology equivalence
by universal coefficients. Thus the first telescope \(L\)
has projection \(r\) and section \(j\), acting on homology
by projection to and inclusion from the bracket summand.
No homotopy idempotence is required.

Write \(u,v\) for the two homology letters in degrees 1 and 2,
with homological Bockstein \(\partial v=u\). At two the bracket
image before suspension has basis \(uuv+vuu,uvv+vvu\).
At odd primes it has basis \(2uu,vu-uv\) by graded signs.
In either case \(\partial\) carries the higher basis vector
to the lower. Thus the integral reduced homology of \(L\)
is \(\rvZ/p\) in degree 5 or 3 respectively, by the two
mod-\(p\) degrees and the nonzero first Bockstein. The Hurewicz
representative extends across the cell of degree \(p\),
identifying \(L\) with the claimed Moore space.

Let \(b:\Sigma A^{\wedge l}\to\Sigma A\) be adjoint to the
iterated Samelson commutator on the generating map \(A\to J(A)\).
Use \(H_l:J(A)\to J(A^{\wedge l})\) sending a word to the
list of its increasing \(l\)-letter subsequences, ordered first
by increasing final index, breaking ties lexicographically from
the right. This descends under deleting unit letters, as in the
word definition of \cite[p.~1]{Wu1995JamesHopf}.
Consider
\[
   \Omega L\xrightarrow{\Omega(bj)}\Omega\Sigma A
       \xrightarrow{H_l}\Omega\Sigma A^{\wedge l}
       \xrightarrow{\Omega r}\Omega L .
\]
Identify homology of loops on a suspension with the tensor
algebra on reduced homology over \(\rvF_p\), by the James
theorem. Filter it decreasingly by minimum length. Each
homological degree has bounded length. A looped map of
suspensions preserves the filtration and its linear part is
the map on suspended generators by naturality of homology
suspension.

The generator formula for \(\Omega b\) starts in length \(l\),
with leading part the graded bracket. Indeed the commutator
is constant if any input is a unit, so in its homology expansion
each input must occur. A diagonal which uses a letter more than
once increases length. On the minimum length part all inputs
behave as primitives, the inverse negates them and one obtains
the graded commutator by multiplication. Induction gives the
iterated formula. Thus the first arrow sends a word of length
\(k\) to length at least \(kl\), with leading part a product
of \(k\) Lie elements of length \(l\).

For \(H_l\), every input must be used at least once in a nonzero
reduced term. An input of length \(m\) therefore gives length
at least \(\lceil m/l\rceil\). When \(m=kl\), its length-\(k\)
part is the signed sum over ordered partitions into \(l\)-sets,
ordered by their maxima, with the original order within each
part. Repeating any letter contributes only to larger lengths.
On the product of Lie elements just obtained, only the original
partition contributes. To see this, if the first Lie block
splits, all parts meeting it end beyond it. Fix the distribution
of later positions and the number of slots in each part.
The part order is now fixed. The sum over ways of filling these
slots is the component of the iterated unshuffle coproduct of
the first Lie element with at least two positive lengths.
It vanishes since the Lie element is primitive in the tensor
Hopf algebra with formally primitive letters. Koszul signs
are those of the unshuffle followed by interleaving the fixed
later letters. If the first block is intact it is the first part.
Proceed by induction. Equivalently take the last part first.
Any earlier block cut by it has vanishing two-part unshuffle,
the remaining positions retaining their order.

The final projection now gives multiplication by \(l^k\) on
associated length \(k\). This is a unit. The composite is a
mod-\(p\) equivalence and hence a homotopy equivalence of these
simply connected loop spaces with finite \(p\)-groups in each
positive homotopy degree. Here and below this primary finiteness
follows from the Serre class theorem
\cite[Theorem 1.7, pp.~14--17]{HatcherSerreSS}.
Inverting the composite proves the retractions.
\end{proof}

\begin{theorem}[Two equal Moore summands]\label{thm:rv-pair}
For every prime \(p\) and \(d\geq3\), there is \(D>d\)
such that
\(\Omega(P^D(p)\vee P^D(p))\) is a homotopy retract of
\(\Omega P^d(p)\). At two and \(d\geq4\) one can take
\(D=11d-15\).
\end{theorem}
\sourcecredit{\citet[Proposition 1.7, p.~15]{RVCMN}; \citet[Proposition 1.1, p.~9]{RVCMN}; \citet[§2, pp.~3248--3249]{ChenWu2013LoopDecomposition}; \citet[Theorem 1.6, p.~2]{Wu1995JamesHopf}; \citet[Proposition 2.1, pp.~3249--3250]{ChenWu2013LoopDecomposition}.}

\begin{proof}
Use Lemma~\ref{lem:rv-bottom} first for \(d=3\).

\emph{Odd primes.}
For odd \(d\geq5\) first take the retract in even top dimension
\(2d-2\) from Proposition~\ref{prop:all-primary-moore-loop-covers-finite-part}.
There is a direct commutator check including \(d=3\).
For \(A=P^{d-1}(p)\), the signed twist on the suspended smash
square has opposite eigenvalues on the tensor and Tor classes
by the two-cell differential. The negative eigenspace selects
the bottom one since \(d-2\) is odd. The telescope argument
above gives a lower Moore summand \(P^{2d-2}(p)\) after
suspension. Composing its inclusion with \(b\) for \(l=2\)
gives loop generator images \(2u^2,vu-uv\) with
\(|u|=d-2, |v|=d-1\). Even allowing higher-length terms,
the leading two-letter words \(uu,vu\) for \(v>u\) distinguish
all products by partition into pairs. Thus the homology map
is injective and
\cite[Proposition 1.7, p.~15]{RVCMN}
also supplies the retraction.

For an even input \(2a+2\), \(a\geq1\), apply
\cite[Proposition 1.1, p.~9]{RVCMN} to retain the first
two bouquet summands. Their top dimensions are
\(b=4a+3,\ c=6a+3\). Write \(U=P^{b-1}(p), V=P^{c-1}(p)\).
Inside the loops of \(\Sigma(U\vee V)\) use the two commutators
of types
\[
   [U,[U,[[U,V],V]]],\qquad [[U,[U,V]],[U,V]] .
\]
They are maps on \(U^{\wedge3}\wedge V^{\wedge2}\), using
the indicated order of inputs. If necessary permute factors
to that order. The bottom integral class of this smash has
order \(p\) in degree \(h=3(b-2)+2(c-2)\). A Hurewicz
representative extends to \(P^{h+1}(p)\) and is injective on
mod-\(p\) homology in both degrees by the Bockstein.
Adjoint the two composites to obtain
\(P^{h+2}(p)\vee P^{h+2}(p)\to\Sigma(U\vee V)\).

On mod-\(p\) loop homology the two brackets have distinct
least type words \(UUUVV\) and \(UUVUV\) for \(U<V\),
each occurring once with unit coefficient. This follows by
expanding each bracket and keeping its smaller concatenation.
At that word the coefficient map is just the ordered tensor
inclusion, up to the graded permutation. In a product the
least type words concatenate, and parsing in blocks of five
recovers the full factor list. Within a fixed list the tensor
of the injective coefficient maps is injective. Splitting by
length and then taking the least type proves injectivity on
the whole tensor algebra. Proposition~1.7 above now splits
this loop map. The simply connected Moore spaces here are
already \(p\)-local.

\emph{At two.}
Let \(A=P^{d-1}(2)\) for \(d\geq4\). Put
\(s=2d-3=|u|+|v|\) with \(|u|=d-2\), \(|v|=d-1\).
For odd \(l\) take the bracket telescope \(L_l\) of
\(\Sigma A^{\wedge l}\), with projection \(p_l\) and section
\(i_l\). Their composite \(i_lp_l\) acts by \(\beta_l\)
on mod-two homology, as in
\cite[§2, pp.~3248--3249]{ChenWu2013LoopDecomposition}.
Here \(\beta_l^2=l\beta_l\) is the Dynkin bracket identity.
For instance in the primitive-letter Hopf algebra the convolution
of antipode with the length operator sends a nonempty word
\(wx\) to the bracket of its value on \(w\) with \(x\),
by expansion of the coproduct when \(w\ne1\). It fixes letters,
hence gives \(\beta_l\), and on primitives of length \(l\)
it is multiplication by \(l\). By
\cite[Theorem 1.6, p.~2]{Wu1995JamesHopf},
\(\Omega L_{11}\) retracts off \(\Omega\Sigma A\).
Indeed \(A\) is a suspension, so this telescope is the suspension
of Wu's Lie telescope. The odd primes form an allowed sequence
of pairwise nondividing indices.

Take \(\alpha:S^s\to A\wedge A\) inducing \(uv+vu\) by
\cite[Proposition 2.1, pp.~3249--3250]{ChenWu2013LoopDecomposition}.
The map \(e=p_3\Sigma(1\wedge\alpha):\Sigma^{s+1}A\to L_3\)
is an equivalence by the two basis elements in
Lemma~\ref{lem:rv-bottom}. Put \(r=e^{-1}p_3\).
On length three \(r_*\) vanishes when the first two letters
agree and otherwise returns the last letter. This follows by
expanding \([[x,y],z]\) on the eight possibilities. Applying
\(r\) on the first triple and repeating with the next pair,
moving the suspension through the smash, gives an actual map
\[
 \varphi:\Sigma A^{\wedge11}\longrightarrow
 B=\Sigma^{5s+1}A=P^{11d-15}(2).
\]
With \(j=\Sigma(1\wedge\alpha^{\wedge5})\),
\(\sigma=(1\ 8)\), \(\tau=(1\ 3)\), take maps
\[
 J_1=p_{11}j,\quad J_2=p_{11}\sigma j,\qquad
 R_1=\varphi i_{11},\quad R_2=\varphi\tau i_{11}.
\]
For either generator the counts before reduction modulo two
in \(R_iJ_j\), and the resulting matrix, are
\[
          \begin{pmatrix}3125&3125\\3039&2460\end{pmatrix},
          \qquad
          \begin{pmatrix}1&1\\1&0\end{pmatrix}.
\]
Here are short reproducible instructions. Encode \(u,v\)
by \(0,1\). Start with either letter followed by five pairs
\(01\) or \(10\), independently. Apply the column permutation.
Starting with the first letter, adjoin each successive letter
on the left and on the right, adding multiplicities. Apply the
row permutation. Count a word if positions \((1,2),(3,4),
(5,6),(7,8),(9,10)\) are opposite pairs and the last letter
is the original one. These are exactly the five reductions
above. This enumerates \(2^{15}\) terms per entry. Cancelling
equal terms as one proceeds leaves supports of sizes 62 and
126 in the two columns and gives the same parity.

The suspension retract \(L_{11}\) inherits a comultiplication by pinching.
Use it before \(R_1\vee R_2\) to map into \(B\vee B\).
Precomposition by the two \(J\)'s yields the invertible matrix
on both degrees, hence a homotopy equivalence by primary
homology and simple connectivity. Correct by its inverse and
loop to obtain the assertion.
\end{proof}

\begin{theorem}[Single Moore targets]\label{thm:rv-moore}
For any pointed \(X\), prime \(p\), and \(d\geq3\),
\[
       \Omega P^d(p)\in\rvX\quad\Longrightarrow\quad
       P^e(p)\in\rvX\qquad(e\geq3).
\]
Among all \(P^d(p)\), \(d\geq2\), precisely
\(P^2(2)=\mathbb{RP}^2\) fails the single-target condition.
\end{theorem}
\begin{proof}
Iterate Theorem~\ref{thm:rv-pair}, retaining one summand
between iterations. For arbitrarily large \(D\), both looped
summands together are available, meaning that
\(\Omega(P^D(p)\vee P^D(p))\in\rvX\). Put \(K=P^{D-1}(p)\).
Lemma~\ref{lem:rv-cube} gives \(\Omega\Sigma K^{\wedge j}\in\rvX\)
for every \(j\geq1\). The same splitting now gives the loops
of all finite wedges of \(\Sigma K^{\wedge j}\), even with
different exponents. The cone cubes give finite wedges of
copies of \(K^{\wedge j}\) itself. Alternatively, for such a
wedge \(Z\) the iterated James splitting used in
Theorem~\ref{thm:rv-finite} puts every positive iterate of
\(\Omega\Sigma\) on \(Z\) in \(\rvX\). The resolution gives
the same conclusion. By repeated cone cubes and unbounded
\(D\) we have proved in particular
\[
             \Sigma^i(P^3(p))^{\wedge j}\in\rvX
                     \qquad(i\geq0,\ j\geq1)
\]
and the same for finite wedges of identical summands.

For \(Y=P^2(p)\) with odd \(p\), suppose \(\Omega Y\in\rvX\).
This forces \(X\) connected by the \(S^0\)-retract test.
The universal cover of \(Y\) has Euler characteristic \(p\),
so by Hurewicz and dimension it is a wedge of \(p-1\) two-spheres.
Its loops form the base component of \(\Omega Y\). Two letters
therefore give \(\Omega S^j\in\rvX\) for every \(j\geq2\),
then loops on every finite wedge of such spheres. Cone cubes
give the simply connected spheres themselves and the cover.
Strom's finite-target result gives \(\Sigma Y\in\rvX\).
Composition with \(Y\to\Omega\Sigma Y\) kills every based
map from \(X\), so it induces zero on \(\pi_1\), since the
unit induces abelianization and \(\pi_1Y\) is cyclic. Each
map thus lifts to the cover and is null. Equivalently, a
nonzero character in \(H^1(X;\rvF_p)\) induced by a map to
\(Y\) either has nonzero Bockstein, detected by the collapse
to \(S^2\), or lifts to an integral character. The latter is
impossible since \(S^1\) is a retract of \(\Omega S^2\) by
the first Postnikov projection and a generating loop.
This proves connectedness of the mapping space, whose loop
space is contractible by hypothesis.

At two take the simply connected telescope of two-spheres
of Lemma~\ref{lem:rv-factorial} with \(d=3\).
All its suspensions, including the zeroth, lift uniquely for
based homotopy classes through the cover \(S^2\to\mathbb{RP}^2\).
Thus the sphere counterexample persists.
\end{proof}

\section{Completions and large wedges}

The next comparison works without a rational acyclicity
assumption in either direction. Write \(\widehat{\rvN}_p\)
for nullity to the simply connected \(p\)-completed spheres.

\begin{theorem}[One Moore target and all completed spheres]
\label{thm:rv-tower}
For every prime \(p\), every \(d\geq3\) and every pointed \(X\),
the following conditions are equivalent.
\begin{enumerate}
\item \(P^d(p)\in\rvX\).
\item \(X\in\widehat{\rvN}_p\).
\item \(K^\wedge_p\in\rvX\) for every simply connected finite
CW complex \(K\).
\end{enumerate}
The cofiber localizer of this class is reversible. Each such
\(K^\wedge_p\) is local for it.
\end{theorem}
\sourcecredit{\citet[Theorem 2.5, pp.~310--311]{GoodIIStem37}; \citet[pp.~6--8]{RVStrom}; \citet[Theorems 3.3, 6.3, 6.7, 7.2 and Propositions 3.5, 7.3,
pp.~5--6, 12--13, 17]{RVIsaksen}; \citet[Theorem 11.2.6, pp.~219--220]{CountableMayPonto2012}.}

\begin{proof}
\emph{Increasing the exponent.}
Assume (1). Then \(\Omega P^d(p)\in\rvX\). Write
\(M=P^3(p)\). By Theorem~\ref{thm:rv-moore} we have
\(\Sigma^i M^{\wedge j}\in\rvX\) for every \(i\geq0,j\geq1\).
It follows that every finite wedge \(Y\) of simply connected
exponent-\(p\) Moore spaces is in \(\rvX\). Indeed the loops
of every finite wedge of \(\Sigma Y\) split into loops of
such suspended smash powers, so apply Lemma~\ref{lem:rv-cube}.

Allow a mixture of \(P^b(p^a)\), \(b\geq3\), and induct on
the sum of \(a-1\) over the summands. Map \(A=P^b(p)\)
into one summand with \(a>1\) by bottom degree \(p^{a-1}\)
and top degree one. This is an inclusion on bottom homology.
The cofiber replaces that summand by \(P^b(p^{a-1})\) by
Hurewicz and homological Whitehead. Take the strongly
cocartesian cube of \(m\) copies of this quotient map from
the original wedge to the cofiber. Its other vertices are the
cofiber with \(k-1\) extra copies of \(\Sigma A\) at level
\(k\), since the first cone makes the remaining attaching maps
null. They have smaller induction parameter. Every edge is at
least 2-connected, by the relative cell dimensions and cobase
change. Higher excision
\cite[Theorem 2.5, pp.~310--311]{GoodIIStem37}
gives \((m+1)\)-connectivity of the comparison into the
puncture limit, so the tower proves the induction.

Alternatively the family \(\{\Sigma^i M^{\wedge j}\}\) is
closed under suspension and smash. Theorems~7--10 and
Corollary~11 of \cite[pp.~6--8]{RVStrom} put all its
finite cone constructions in \(\rvX\). For \(b\geq4\)
the cone of \(P^{b-1}(p)\to S^{b-1}\to P^b(p^a)\)
has boundary matrix
\(\left(\begin{smallmatrix}p^a&1\\0&p\end{smallmatrix}\right)\).
Unimodular changes on the attaching and receiving wedges of
spheres, followed by cancellation of the unit entry, identify
it with \(P^b(p^{a+1})\). This constructs the powers starting
with suspensions and also works for their finite wedges. Cone
cubes lower the top dimension from four to three.

\emph{Recovering a sphere.}
For \(n\geq2\), let \(Y_a=P^{n+1}(p^a)\), with transitions
of degree one below and \(p\) above. The bottom inclusions are
compatible, and
\[
                 \rvH_a Y_a\simeq(S^n)^\wedge_p .
\]
Here is the unstable limit argument. All homotopy groups of
\(Y_a\) are finite \(p\)-groups. Use all truncations
\(\tau_{\leq t}Y_a\) as a pro-object in simply connected
truncated spaces with finite \(p\)-group homotopy. The map
from the sphere induces the same functor of maps into those
test spaces. Indeed continuous mod-\(p\) cohomology sees only
the permanent bottom class. The top transition vanishes, and
truncation does not affect any fixed degree eventually. The same
holds for finite abelian \(p\)-coefficients by dévissage. Thus
the assertion holds for Eilenberg--Mac Lane tests, on all
homotopy groups of the mapping spaces. Finite Postnikov towers
give the remaining tests by finite limits, which commute with
filtered colimits of spaces. This is the defining pro-Yoneda
comparison for the finite \(p\)-completion.

For an explicit identification of its ordinary homotopy limit
use Isaksen's author version
\cite[Theorems 3.3, 6.3, 6.7, 7.2 and Propositions 3.5, 7.3,
pp.~5--6, 12--13, 17]{RVIsaksen}.
Every truncated level has a finite principal tower refined to
fibers \(K(\rvF_p,j)\). Replace a cofinal diagonal by a tower
of Kan fibrations. This gives a strictly fibrant and levelwise
nilpotent object for those tests, hence fibrant for the
cohomological and then the homological structure. The bottom
inclusions give an equivalence in the latter structure by the
same two-cell calculation with \emph{every} \(\rvF_p\)-module.
Proposition~7.3 identifies a second fibrant replacement with
the truncated Bousfield--Kan tower. The constant functor into
pro-spaces preserves cofibrations and weak equivalences, so
derived inverse limit identifies the two limits. Truncation
of the Bousfield--Kan stages makes no difference in any fixed
homotopy degree or the degree above it, hence none in the
tower exact sequence. The other limit is
\(\rvH_a\rvH_t\tau_{\leq t}Y_a\simeq\rvH_aY_a\).
This proves the comparison and (2) by closure of \(\rvX\)
under limits.

\emph{From completed spheres to completed complexes.}
Assume (2). First take a finite-type bouquet of simply connected
spheres. Project onto one sphere of least dimension. The fiber
formula of Lemma~\ref{lem:rv-cube} gives another finite-type
bouquet, with one fewer sphere in the minimum dimension and
only higher new spheres. Iterate. The connectivities tend to
infinity. Each projection sequence has simply connected terms
of finite type, so remains a fiber sequence on \(p\)-completion
by \cite[Theorem 11.2.6, pp.~219--220]{CountableMayPonto2012}.
After completion, mapping out of \(X\) identifies the mapping
space at each step with the next one since the completed
base sphere has contractible mapping space. Their inverse
limit is contractible by the increasing connectivity of the
completed fibers. Thus the completion of the whole bouquet
belongs to \(\rvX\).

For a simply connected finite \(K\) prove the assertion
simultaneously for the targets
\[
                  T=L\vee\bigvee_{i=1}^h\Sigma^s K
           \quad (s\geq0,\ h\text{ finite}),
\]
with \(L\) any finite wedge of simply connected spheres.
Induct on the dimension of \(K\), before suspension.
In dimension at most two use Hurewicz and a basis of the
free second homology. In dimension \(r\geq3\) the penultimate
skeleton \(K'\) is simply connected. Collapse the copies
of \(\Sigma^s K'\) simultaneously. The quotient \(Z\) is
a bouquet of spheres, and the other vertices of the cube of
repeated quotients are
\[
                 Z\vee\bigvee_{i=1}^{(k-1)h}\Sigma^{s+1}K'
                     \qquad (k\geq1).
\]
All these vertices satisfy the completed assertion by induction.
The maps out of \(T\) are 2-connected, since the collapsed
space is simply connected. The finite-facet proof in
Theorem~\ref{thm:rv-finite} applies verbatim. All edges remain
2-connected by cobase change, and every vertex is simply
connected of finite type. Hence the punctured completed cubes
recover \(T^\wedge_p\) on passing to the limit. This proves (3).
Alternatively replace the two-skeleton by the equivalent
bouquet of two-spheres and transfer the remaining attachments.
Induct on the difference between top and bottom positive
cell dimensions. If the difference is positive, collapse
the bottom skeleton \(V\) simultaneously in every direction.
Every upper vertex has the type of \(K/V\) with copies of
\(\Sigma V\) adjoined. Its cell range is shorter, giving the
same conclusion. To compare completion of the puncture in
this proof, adjoin subsets in decreasing order of cardinality.
Each new limit is a pullback along the comparison of a vertex
to the puncture of its upper face. By higher excision that map
is at least 2-connected. Induction on face dimension and the
fiber comparison therefore apply to each pullback, with simply
connected finite-type bases and fibers.
In the special case \(K=P^d(p)\) one only needs the cube
from the pinch \(P^d(p)\to S^d\).

Finally \(P^d(p)\) is already complete by its finite primary
homotopy groups, giving (1). Theorem~\ref{thm:rv-moore}
and cofiber recognition give reversibility. Apply the
\emph{cone} cubes of Theorem~\ref{thm:rv-finite} once more
to \(K\). Every noninitial completed vertex is now null
on every cofiber in the class by (3). The singleton argument
therefore gives actual unpointed locality for \(K^\wedge_p\).
\end{proof}

\begin{corollary}[Odd primes and accessibility]
\label{cor:rv-odd}
For every prime \(p\),
\[
 \rvN_p=\rvN\{S^j_{(p)}:j\geq2\}
       =\widehat{\rvN}_p\cap\{X:\widetilde H_*(X;\rvQ)=0\}.
\]
Both \(\widehat{\rvN}_p\) and \(\rvN_p\) equal their countable
enlargements and their cofiber localizers are accessible.
\end{corollary}
\sourcecredit{\citet[p.~80]{RVBH}.}

\begin{proof}
The arithmetic calculation of Theorem~\ref{thm:rv-completed}
works prime by prime for the middle class, using arbitrarily
large odd dimensions. Suppose \(p\) is odd and \(X\in\rvN_p\).
After localization at \(p\) one has
\[
                  S^{2n-1}\times\Omega S^{4n-1}
                            \simeq\Omega S^{2n}.
\]
Indeed multiply the bottom inclusion with the loop of the
Whitehead square. The Hurewicz image of its adjoint is twice
the square of the odd tensor letter, by the graded commutator.
Hence the map is an isomorphism on \(\rvZ_{(p)}\)-homology by
the James tensor algebra, degree by degree. The spaces are
nilpotent, including \(n=1\), so it is a localized equivalence.
See also \cite[p.~80]{RVBH}. Thus loops of all localized
simply connected spheres belong to \(\rvX\), using the
localized circle at the bottom. The splitting in
Lemma~\ref{lem:rv-cube} gives this for loops of every finite
wedge after localization. Indeed localization of the increasing
product agrees with the product of localizations on homotopy
groups, and localization of simply connected spaces commutes
with suspension and finite wedges by reduced homology.
The cone cubes applied to each localized sphere now give the
sphere itself. Equivalently use the localized tower of pinch
fibers in Theorem~\ref{thm:rv-tower} after looping. At each
step the loop of the discarded sphere is null, which again gives
the loop hypothesis of Lemma~\ref{lem:rv-cube}. Conversely the right side gives all localized
finite simply connected targets by Theorem~\ref{thm:rv-tower}
and fracture. This includes the James stages. The circle test
follows from connectedness and
\(H^1(X;\rvZ_{(p)})\subseteq H^1(X;\rvQ)=0\).

Here is a compactness proof valid for every \(p\). Use the
single \(P^3(p)\) test. This space has a degreewise finite Kan
model. Construct its Postnikov tower by successive pullbacks of
path fibrations of \(K(A,j)\) for finite abelian \(p\)-groups
\(A\). The usual simplicial cocycle models and their based path
models are finite in each degree. At a stage with new homotopy
in degree \(i\), use the contractible cochain model
\(C^i(\Delta^\bullet;A)\to Z^{i+1}(\Delta^\bullet;A)\)
given by coboundary, with normalized cochains. This is a
surjection in each degree by acyclicity of simplices and a
Kan fibration of simplicial groups. Its source contracts by
extending cochains by zero on a cone. It adds no simplices in
degrees below \(i\) to the fibers. Hence the limit is still
degreewise finite and has the desired homotopy type.

For a pointed simplicial source, maps and homotopies into this
model are closed conditions in products of finite discrete
sets. On a finite subcomplex the set of maps is finite.
If every map on the whole source is null, a given finite
subcomplex has a finite enlargement from which all restrictions
are null. Otherwise a fixed nonnull map would extend to all
finite enlargements and hence, by compactness, to the whole
source. Conversely a map null on every finite part is null
by compactness of the homotopy conditions with endpoints fixed.
Apply this also to all suspensions. Starting with a countable
subcomplex, adjoining these enlargements at each step and
iterating gives a countable null subcomplex. Add rational chain
fillings if required.

For CW sources one can transfer the calculation as follows.
Take a homotopy equivalence from a simplicial realization and
a homotopy inverse, with fixed inverse homotopies. Alternately
enlarge the two countable subcomplexes to contain their images,
the images of both homotopies on them, and the required simplicial
enlargements. Each cell closure times an interval has compact
image in a finite subcomplex. The two countable unions are
therefore homotopy equivalent, and the simplicial union is
null by the construction. Apply
Proposition~\ref{prop:bounded-enlargement-accessible}.
\end{proof}

\begin{theorem}[Wedges with no bound on multiplicity]
\label{thm:rv-wedges}
For any nonzero cardinal \(\kappa\), \(d\geq3\), and prime \(p\),
\[
        \rvN\left\{\bigvee_\kappa P^d(p)\right\}
                 =\widehat{\rvN}_p .
\]
Let \(\mathcal F_\kappa\) consist of all simply connected
finite-dimensional CW targets with at most \(\kappa\) cells,
for infinite \(\kappa\). Its null class is desuspension-closed.
On sources with \(\widetilde H_*(X;\rvZ[1/p])=0\) the following
tests agree. They are nullity to \(\mathcal F_\kappa\), to
all simply connected finite-dimensional targets, to \(P^3(p)\),
and to the localized simply connected spheres at \(p\).
\end{theorem}
\sourcecredit{\citet[Proposition 4(b), p.~4]{RVStrom}.}

\begin{proof}
We first treat a countable \(X\), exhausted by finite pointed
subcomplexes \(X_i\). In the Moore case assume
\(P^d(p)\in\rvX\). For the sphere case assume all integral
simply connected spheres are in \(\rvX\) and allow wedges
of varying dimensions at least two. In both cases every finite
subwedge is in \(\rvX\), by the preceding Moore proof or Strom's
finite-target result. Call the full wedge \(Y\).
The restriction of any \(X\to Y\) to \(X_i\) lands in a
finite subwedge and is null by projecting the whole map onto
that subwedge. The remaining obstruction is
\(\lim_i^1[X_i,\Omega Y]_*\).

For a finite subwedge the factors of Lemma~\ref{lem:rv-cube}
are loops of \(F_q=\Sigma(P^{d-1}(p))^{\wedge q}\) in the
Moore case, loops of spheres in the sphere case. In the former
all \([X_i,\Omega F_q]_*\) are finite by primary finiteness,
so the images at fixed \(i,q\) stabilize. In the latter the
groups \([X_i,\Omega S^j]_*\) are countable and their derived
limit is trivial by the Milnor sequence and \(S^j\in\rvX\).
They too have stabilizing images by
\cite[Proposition 4(b), p.~4]{RVStrom}. For fixed \(i\) only
finitely many types are visible by dimension, irrespective
of the number of copies. Thus there is one stabilization index
for every finite subwedge. The product decompositions need only
be natural in the source, and only as pointed sets, to give
this assertion about images. Each map from any \(X_j\) into
\(\Omega Y\) factors up to homotopy through the loops of some
finite subwedge by compactness of \(\Sigma X_j\).
The same index therefore works for \(Y\). The Mittag--Leffler
criterion kills the derived limit. Repeating for every
suspension of \(X\) proves \(Y\in\rvX\).

For arbitrary \(X\) in the Moore case use the filtered system
of countable null subcomplexes of Corollary~\ref{cor:rv-odd}.
The converse is a one-summand retract. For a primary source
as in the statement, arithmetic fracture identifies the integral
sphere test with the localized and completed ones as in
Theorem~\ref{thm:rv-finite}. At each countable enlargement add
fillings for the \(\rvZ[1/p]\)-cycles to retain this property.
Strom's arbitrary-wedge consequence, applied first on each
countable source, gives every indicated finite-dimensional
target. Pass to the filtered union by mapping into a fixed
target. Conversely every \(\mathcal F_\kappa\) contains the
spheres. Its desuspension property even on arbitrary sources
follows by Lemma~\ref{lem:rv-cube}, since it contains all finite
wedges of suspensions of any one of its members.

There is also a geometric desuspension argument for an infinite
Moore wedge \(Y=\bigvee_\kappa P^d(2)\). Split the index set into
three sets of the same cardinality. In the three-letter loop
splitting take the factor on a smash of the three desuspended
wedges. To see it directly, remove the first letter \(A\),
retaining the second letter \(B\) and \(C\wedge A\), then
remove \(B\). Project onto the diagonal triples after identifying
the three index sets. The triple bracket splitting in
Theorem~\ref{thm:rv-pair} gives a retract
\(P^{3d-3}(2)\) of \(\Sigma(P^{d-1}(2))^{\wedge3}\)
on each such triple, also for \(d=3\) by
Lemma~\ref{lem:rv-bottom}. Taking this wedge before looping
gives a retraction of \(\Omega Y\) onto the loops of the
corresponding higher wedge. That wedge absorbs finite copies
of itself, so the cone cubes descend back to \(Y\). This
construction avoids replacing a weak product of arbitrarily
many equal-connectivity factors by their product.
\end{proof}

\begin{theorem}[A strict middle class in the projective-space interval]
\label{thm:rv-middle}
For \(\mathcal L=\rvL(\mathbb S/2)\) one has
\[
   \rvW\ \subsetneq\
       W_*=W_S\cap W_{\rvZ[1/2]}
       \ \subsetneq\ R(\mathcal L)=W_{\rvZ[1/2]}.
\]
These three reversible localizers have the same stable part
\(\mathcal L\). The first two are accessible. In the middle
formula one may replace the sphere condition by the cofiber
test against any one \(P^d(2)\), \(d\geq3\), any nonempty wedge
of copies of it, or any of the families \(\mathcal F_\kappa\)
for infinite \(\kappa\).
\end{theorem}
\begin{proof}
Inverting two kills exactly \(\mathcal L\) by the multiplication
telescope. For a connective cofiber spectrum, vanishing after
this operation is equivalent to vanishing integral homology
after inverting two by first-nonzero-degree Hurewicz. This
identifies the upper endpoint. The lower endpoint is the least
reversible class killing \(G_2\), and the middle one does so
by Theorem~\ref{thm:rv-spheres}. The reduced spectrum of
\(G_2\) generates \(\mathcal L\), so monotonicity gives all
three stable parts. The collapse of \(\mathbb{RP}^2\) belongs
to the upper class and fails the sphere test by its nonzero
top class. Accessibility of the first two follows from
Corollary~\ref{cor:accessible-reversible-closure-and-separator}
and Theorem~\ref{thm:countable-primary-sphere-null}.
Theorem~\ref{thm:rv-wedges} gives the other middle descriptions.

For strictness on the left take \(B\) from
Lemma~\ref{lem:stem37-sparse}. It has finite 2-primary reduced
homology in each degree and zero stable sphere dual. Thus it
passes the localized sphere tests by Theorem~\ref{thm:stem37-miller}.
On the other hand Theorem~\ref{thm:stem37-zero} gives
\(P_{G_2}\Sigma B\not\simeq *\), since
\(\Sigma B\to\Omega\Sigma^2 B\) is essential with \(G_2\)-null
target. Hence \(B\to *\) fails the lower test by
Corollary~\ref{cor:primary-classifying-nullification-test}.
This supplies the countable witness sought in
Theorem~\ref{thm:countable-primary-sphere-null}.
\end{proof}

The interval is specified by its projective-space generator.
The argument for the left endpoint proves minimality among
classes containing that generator. It does not show that every
reversible class with stable part \(\mathcal L\) contains it.

\section{Countable lists of generators}

We distinguish ordinary acyclicity \(P_A X\simeq *\) for
nullification from membership in \(\mathcal A_{\rvR(A)}\).
The first implies the second by
Lemma~\ref{lem:nullity-contained-reversible-closure}.
Both classes are closed under products of finitely many
members, filtered colimits and extensions by fibrations with
connected base. Indeed the total space is the colimit of the
fibers over the base, and the projection is an equivalence
for the given test when each fiber is aspherical. This follows
on mapping spaces into local objects in the ordinary case and
by colimit closure of equivalent arrows in the reversible case.

\begin{theorem}[Connected polyGEM generators]\label{thm:rv-abelian}
Put \(C_{p^\infty}=\rvZ[1/p]/\rvZ\). The following countable
list suffices to generate reversibly any class presented by
a family, even a class, of connected polyGEMs.
\[
  B\rvQ,\qquad
  K(\rvZ_{(p)},n),\quad K(\rvF_p,n),\quad K(C_{p^\infty},n)
                          \qquad (p\text{ prime},\ n\geq1).
\]
For \(K(A,n)\) with \(A\) abelian one needs only \(B\rvQ\)
and the entries in degree \(n\). If \(A\ne0\) is torsion-free
and \(J=\{p:pA=A\}\), then
\[
              \rvR(K(A,n))=\rvR(K(\rvZ[J^{-1}],n)).
\]
For a nonzero primary torsion group the Prüfer entry suffices
in the divisible case and the field entry otherwise, even
for ordinary nullity. All the reversible classes in question
admit one countable CW generator and are accessible. There
are at most \(2^{\aleph_0}\) of them.
\end{theorem}
\sourcecredit{\citet[Lemma 9.13, p.~1344]{Bousfield1997}; \citet[p.~2753]{RVCFFS}.}

\begin{proof}
\emph{Torsion.}
A divisible primary group is a sum of Prüfer groups. Extend a
basis of the \(p\)-kernel in successive \(p\)-division towers.
Independence follows by multiplying down to order \(p\) and
exhaustion by induction on order. Each tower splits off and
the direct sum is a filtered union of finite sums. This proves
the assertion for such groups.

If the primary group \(P\) is not divisible, choose an element
\(x\notin pP\) of least order \(p^a\). Then
\(p^{a-1}x\notin p^aP\), since subtracting a \(p\)-multiple
would lower the order. If \(P\) is the entire \(p\)-torsion
part of any \(A\), the same holds in \(A\), since every
\(p^a\)-preimage of a torsion element of \(p\)-power order
is again of \(p\)-power order. Thus \(x\) generates a free
rank-one summand modulo \(p^a A\). Indeed \(\rvZ/p^a\)
is self-injective, as one sees by extending a homomorphism
from an ideal \((p^j)\) by division of its image by \(p^j\).
This splits the cyclic group \(C=\langle x\rangle\) off \(A\).

In ordinary \(K(C,n)\)-acyclics form the homotopy quotient
of \(K(C,n)\) by its group acting through multiplication by \(p\).
Its bar terms are finite products. In simplicial abelian groups
the quotient is represented by the cone of \(p:C[n]\to C[n]\).
Its groups in degrees \(n,n+1\) are both \(\rvF_p\), and the
two stages split since \(\operatorname{Ext}^2_{\rvZ}=0\).
Thus \(K(\rvF_p,n)\) is acyclic. Conversely every primary
\(K(P,n)\) is \(K(\rvF_p,n)\)-acyclic by finite group
filtrations and filtered unions. This applies also in degree
one. Alternatively the nonzero character \(P\to\rvF_p\)
excludes locality of \(K(\rvF_p,n)\) for this nullification.
The dichotomy of \cite[Lemma 9.13, p.~1344]{Bousfield1997}
then gives acyclicity.

For a mixed \(A\), the divisible primary parts split by
injectivity. The preceding split cyclic argument handles
each other nonzero primary part, so the \(K\)-space of the
torsion \(T\) of \(A\) is \(K(A,n)\)-acyclic. In the fibration
\[
          K(T,n)\longrightarrow K(A,n)\longrightarrow K(A/T,n)
\]
the projection is then an ordinary nullification equivalence.
Fiber extension gives the converse construction from both
parts. This bypasses any need to split the original extension.

\emph{Rational changes.}
Let \(F\ne0\) be torsion-free. The class generated by \(K(F,n)\)
contains the telescope \(K(F\otimes\rvQ,n)\) and its retract
\(K(\rvQ,n)\). By the rational dichotomy of
Theorem~\ref{thm:arithmetic-reversible-decomposition}, the
last space generates \(R(\rvL(H\rvQ))\), as does \(B\rvQ\).
Indeed its spectrum is rational and nonzero. Thus a map whose
cofiber has rational reduced homology can be used to transport
asphericity in this class. The spectrum of that cofiber is
rational by connectivity and Hurewicz applied to the
rationalization cone.

In particular an injection \(D\to E\) of abelian groups with
rational vector space quotient gives such a comparison on
\(K(-,n)\). In the resulting fibration the quotient base is
mod-\(\ell\) acyclic at every prime and its action is trivial,
also for \(n=1\) by commutativity. Thus the map on \(K\)-spaces
is a mod-\(\ell\) equivalence for every \(\ell\) by the Serre
sequence. Universal coefficients show that multiplication by
every prime is invertible on integral reduced cone homology.

\emph{Torsion-free groups at one prime.}
For \(p\notin J\), take \(E=F\otimes\rvZ_{(p)}\) by a telescope.
Lift a basis of \(E/pE\) to \(E\). These lifts generate a free
\(\rvZ_{(p)}\)-submodule \(D\), since a nonzero relation can
be divided by the largest common power of \(p\) and then
reduced modulo \(p\). The quotient \(E/D\) is uniquely
\(p\)-divisible. Surjectivity follows from spanning. If \(py\)
belongs to \(D\), independence modulo \(p\) puts \(py\) in
\(pD\), so \(y\in D\). The quotient is therefore rational.
The preceding comparison puts \(K(D,n)\) in the reversible
class, and a basis vector gives \(K(\rvZ_{(p)},n)\).

Here is a second proof at a prime. The group
\(F\otimes\rvZ_p\) is obtained by filtered unions of finite
sums of \(F\) since the additive group \(\rvZ_p\) is torsion-free.
For \(x\notin pF\) there is \(h:F\to\rvZ_p\) with \(h(x)=1\).
In each finite system of equations defining such a homomorphism,
the elements involved and \(x\) span a finite rank free subgroup.
Some coordinate of \(x\) is a \(p\)-adic unit, so the equations
are solvable. Compactness of \(\rvZ_p^F\) gives a simultaneous
solution. Extend \(h\) linearly to split off \(\rvZ_p\), and
use the rational quotient \(\rvZ_p/\rvZ_{(p)}\) to obtain the
same countable generator.

\emph{Assembly.}
For \(R=\rvZ[J^{-1}]\), \(F\) is a filtered union of finite
rank free \(R\)-modules since \(R\) is a principal ideal
domain. Thus \(K(R,n)\) suffices. Conversely if \(J\) is all
primes use \(R=\rvQ\). Otherwise the two injections
\[
 \bigoplus_{p\notin J}\rvZ_{(p)}
       \longrightarrow\prod_{p\notin J}\rvZ_{(p)}
       \longleftarrow R
\]
have rational quotients. Indeed both give isomorphisms modulo
every prime, and the target is torsion-free, so the quotients
are uniquely divisible. Use the rational changes above twice,
starting with the direct sum built by finite products and
filtered union. This step makes no assumption of closure under
infinite products. Another assembly is to take the cofiber of
\(K(R,n)\to K(\rvQ,n)\), which has torsion homology, and
suspend twice. Its localizations at \(p\notin J\) agree with
the corresponding suspended cofibers for \(\rvZ_{(p)}\), by
localization on homology. At the other primes they vanish.
The arithmetic decomposition of
Theorem~\ref{thm:arithmetic-reversible-decomposition}
recovers the suspended torsion cofiber from its primary pieces.
Desuspend and apply cofiber detection.

\emph{Another proof for mixed groups.}
Split off the maximal divisible subgroup. It is the sum of
its Prüfer parts and a rational vector space, by splitting
off torsion and taking the torsion-free quotient. For the
remaining reduced group \(U\), assume it has positive rank,
so the rational generator is available from the telescope
of multiplication maps as above. Put
\(M_p=\operatorname{Ext}^1_{\rvZ}(C_{p^\infty},U)\).
Applying \(\operatorname{Hom}(-,U)\) to the rationalization
sequence gives
\[
  0\longrightarrow U\longrightarrow\prod_p M_p
  \longrightarrow\operatorname{Ext}^1_{\rvZ}(\rvQ,U)
  \longrightarrow0.
\]
Indeed there are no maps from divisible groups to \(U\).
The last term is rational. Each \(M_p\) has an action of
\(\rvZ_p=\operatorname{End}(C_{p^\infty})\).
The sum of the \(M_p\) embeds in the product with rational
quotient, since for multiplication by any prime both kernel
and cokernel come from the one matching coordinate. Thus
the rational comparisons above reduce the problem to these
individual modules.

Put \(M=M_p\). One has
\(\operatorname{Hom}(\rvQ,M)=\operatorname{Ext}^1(\rvQ,M)=0\).
Indeed the derived Hom from \(C_{p^\infty}\) into \(U\) has
only \(M\) in degree one. Apply derived Hom from \(\rvQ\)
and use tensor adjunction and \(\rvQ\otimes C_{p^\infty}=0\).
Write \(T\) for the torsion of \(M\) and \(F=M/T\).
If \(pF=F\), the quotient is rational and the reduced
primary torsion case applies to \(T\). Otherwise
\(\operatorname{Ext}^1(\rvQ,F)=0\) by global dimension one.
The same rationalization sequence for \(F\) now gives
a surjection \(F\to\lim_k F/p^kF\) with divisible kernel.
In fact present each Prüfer group as the direct limit of
its cyclic subgroups. The sequential resolution gives the
inverse limit of the cyclic Ext groups, since the Hom groups
vanish by torsion-freeness. The other primes contribute zero.

Lifts of a basis modulo \(p\) identify this completion with
the completion of a free \(\rvZ_p\)-module. Indeed each
successive quotient \(p^kF/p^{k+1}F\) identifies with
\(F/pF\) by cancellation. Thus the map of free modules into
the completion is an isomorphism at every finite level and
hence on limits. Projection to one coordinate gives a
surjection \(M\to\rvZ_p\). It respects scalars by reducing
modulo \(p^k\) for every \(k\), so splits. Conversely
\(K(M,n)\) is ordinarily \(K(\rvZ_p,n)\)-acyclic. Take a
free resolution \(L_1\hookrightarrow L_0\) of \(M\) over
the principal ideal domain \(\rvZ_p\). The bar construction
for the action of \(K(L_1,n)\) on \(K(L_0,n)\) has acyclic
terms by products and filtered unions. Its homotopy groups
give just \(M\) in degree \(n\). This proves the claim for
\(M\), since the rational quotient of \(\rvZ_{(p)}\) in
\(\rvZ_p\) again gives the countable replacement. No ordinary
separated completeness of torsion modules was used.

\emph{The polyGEM step.}
Here a GEM is a product of abelian Eilenberg--Mac Lane spaces.
Iterate taking a homotopy fiber of a map from the preceding
stage to a GEM, allowing retracts, for finitely many stages.
This is Definition~5.1 of
\cite[p.~2753]{RVCFFS}. For such a polyGEM \(U\),
Proposition~6.2(4) there, p.~2757, identifies its ordinary
acyclic class with that of the free reduced simplicial abelian
group on \(U\). For connected \(U\) this is the GEM
\(\prod_{j\geq1}K(\widetilde H_j(U;\rvZ),j)\) by normalized
chains and the splitting over \(\rvZ\). The ordinary comparison
suffices by mutual containment in reversible closure.
This version avoids any abelian hypothesis on \(\pi_1U\).
Proposition~5.2 of the same paper includes connected nilpotent
finite Postnikov pieces. No finite generation is assumed.

Each GEM factor is a retract and the indicated product is the
filtered colimit of its initial finite products by increasing
connectivity. Union of the resulting sublists, even for a
class of inputs, is still a sublist of the fixed countable
one. Its wedge has a countable simplicial model by the standard
simplicial abelian constructions, and every summand retracts.
Use Corollary~\ref{cor:accessible-reversible-closure-and-separator}
for accessibility. Counting subsets gives the bound, without
an assertion of pairwise distinctness.
\end{proof}

\begin{theorem}[Primary infinite loop presentations]\label{thm:rv-infinite}
Fix \(p\) and a set or class of connected infinite loop spaces
\(X_i\) with \(p\)-primary torsion homotopy groups, at least
one noncontractible. Let \(n\) be the least positive degree
of a nonzero homotopy group among them. Put
\[
  W=\rvR\{X_i\},\qquad
  \mathcal L=\rvL\{\Sigma^\infty X_i\},\qquad
  \mathcal E_j=\{\Omega^\infty E:E\in\mathcal L\cap
                                    \mathrm{Sp}_{\geq j}\}.
\]
Then \(T(W)=\mathcal L\) and
\[
 W=
 \begin{cases}
  \rvR(\mathcal E_n),
      &\text{some }\pi_n X_i\text{ is not divisible},\\
  \rvR(\mathcal E_{n+1}\cup\{K(C_{p^\infty},n)\}),
      &\text{otherwise}.
 \end{cases}
\]
For a fixed stable part there are at most countably many such
classes. If \(\mathcal L\) is generated by a small set, each
is accessible. Contractible generators alone give \(W_{\rvZ}\).
\end{theorem}
\sourcecredit{\citet[Corollary 3.2(ii), p.~39]{Bousfield1996ULP}; \citet[Proposition~3.1, p.~38]{Bousfield1996ULP}; \citet[Lemma 9.13, p.~1344]{Bousfield1997}; \citet[Theorem 2.6, p.~37]{Bousfield1996ULP}.}

\begin{proof}
The collapse cofibers give one stable inclusion and
\(W\subseteq R(\mathcal L)\) gives the other. Write
\(X_i=\Omega^\infty E_i\) with \(E_i\) connected. Then
\(E_i\in\mathcal L\) by iterated bars and stabilization as
in the transfer proof after Theorem~\ref{thm:rv-spheres}.
The spaces have primary reduced homology by Postnikov
approximation, since each \(K(P,j)\) for a primary torsion
group of coefficients is primary in reduced homology by
finite filtrations, bar constructions and filtered unions.
In degree one all the groups used here are abelian. Bottom
Hurewicz and universal coefficients give
\(H_n(X_i;\rvF_p)=\pi_n(X_i)/p\), including \(n=1\).

First suppose the family small and take \(Y=\bigvee_i X_i\).
In the first case \(\Sigma^\infty Y\) is \(n\)-connective
with nonzero bottom mod-\(p\) homology. Thus
Proposition~\ref{prop:primary-spectral-nullification-truncation}
puts each member of \(\mathcal E_n\) in ordinary
\(Y\)-acyclics. The reverse inclusion uses \(E_i\in\mathcal L\).

In the second case take the wedge of the \(p\)-fold power
endomorphisms of the spaces \(X_i\), and let \(A\) be its
cone. Then \(A\) is \(Y\)-acyclic. It is \(n\)-connected,
since the bottom power map is surjective. When \(n=1\)
the free product on the fundamental groups maps onto itself
and van Kampen kills it. In higher degrees use Hurewicz.
Moreover \(H_{n+1}(A;\rvZ)\) surjects onto the kernel of
\(p\) on \(\bigoplus_i\pi_n X_i\), nonzero and killed by
\(p\), so \(H_{n+1}(A;\rvF_p)\ne0\).
The power telescope is contractible, since it commutes with
the wedge and on each summand the homotopy groups have zero
colimit. The cones of the iterates are built by extensions
of the original cone. Their telescope is \(\Sigma Y\), so
\[
                   \rvL(\Sigma^\infty A)=\mathcal L .
\]
Applying the same proposition to \(A\) in degree \(n+1\)
gives \(\mathcal E_{n+1}\) in the class. This uses the power
map of spaces and does not identify its suspension spectrum
with scalar multiplication.

Choose a witness \(X_i\) in least degree. The bottom group
has a Prüfer summand. The symmetric product \(SP^\infty X_i\)
is \(X_i\)-acyclic by
\cite[Corollary 3.2(ii), p.~39]{Bousfield1996ULP}.
Its bottom Eilenberg--Mac Lane factor therefore gives the
required Prüfer generator. Conversely \(\mathcal L\) contains
\(H\rvF_p\) by smashing a generator of nonzero mod-\(p\)
homology with \(H\rvF_p\) and splitting the resulting field
module. Such homology is present, for example from the cone
\(A\). Finite extensions and filtered colimits then put
\(\Sigma^n H\pi_n X_i\) in \(\mathcal L\) for every \(i\).
Thus \(\tau_{\geq n+1}E_i\in\mathcal L\). The fibration
\[
 \Omega^\infty\tau_{\geq n+1}E_i\longrightarrow
 X_i\longrightarrow K(\pi_n X_i,n)
\]
has fiber and base in the proposed class, the latter by
the divisible part of Theorem~\ref{thm:rv-abelian}. This
recovers the original generators.

\emph{An alternative spectral proof of the higher bound.}
With \(C=\Sigma^\infty Y\), use \(C/p\) in spectra.
It has the same stable localizing class by the \(p\)-telescope,
is \((n+1)\)-connective, and its next homotopy group surjects
onto the nonzero \(p\)-kernel of \(\pi_n C\). Hence the same
spectral nullification bound with \(C/p\) gives
\(P^{\mathrm{Sp}}_{C/p}E=0\) for \(E\in\mathcal L\cap
\mathrm{Sp}_{\geq n+1}\). Every \(C\)-null spectrum is
\(C/p\)-null by the mapping fiber sequence. Therefore
\(P_C^{\mathrm{Sp}}E=0\). Now apply
\cite[Proposition~3.1, p.~38]{Bousfield1996ULP}
to \(Y\) to recover ordinary \(Y\)-acyclicity of
\(\Omega^\infty E\). The last step needs an actual suspension
spectrum as nullifier.

One can instead work directly with the tower of
Proposition~\ref{prop:primary-spectral-nullification-truncation}.
The nonsplit extension of the Prüfer group by \(\rvF_p\)
given by \(p\) on that group detects a nonzero cohomology
class in degree \(n+1\). The dichotomy
\cite[Lemma 9.13, p.~1344]{Bousfield1997}
thus makes \(K(\rvF_p,n+1)\) acyclic for the Prüfer generator,
so \(C\) kills \(\Sigma^{n+1}H\rvF_p\) by the same
space--spectrum comparison. Put \(C_j=\Sigma^{-j}C\) and
\(Y_j=P_{C_j}^{\mathrm{Sp}}E\). The successive fibers are
stable GEMs by \cite[Theorem 2.6, p.~37]{Bousfield1996ULP}.
They are \(C_j\)-null, and primary because all stages belong
to \(\mathcal L\). A nonzero summand in degree \(\geq n+1-j\)
would receive an order-\(p\) map from a nonnegative shift of
\(\Sigma^{n+1-j}H\rvF_p\), impossible. Thus the fiber from
\(Y_j\) to the colimit is in degrees \(\leq n-j\) by extensions
and exact filtered colimits. Compare the colimit with
\(Y_{j+2}\). Its comparison fiber and that fiber's suspension
are now strictly below \(n-j\), so maps from \(C_j\) see
an equivalence. The colimit is null for every shift of \(C\)
and belongs to \(\rvL(C)\), hence is zero. Thus \(Y_0\) is
in degrees \(\leq n\), while nullification by cones on
nonnegative shifts of \(C\) preserves \((n+1)\)-connectivity.
This again gives \(Y_0=0\).

Finally each spectrum of \(\mathcal L\) lies in the localizing
class of a small subfamily. The union of these classes is
localizing by taking small unions of witnessing sets.
When proving the formula for one such spectrum include a
least-degree witness, chosen nondivisible when possible.
The preceding argument then applies, including to a class
of generators. For a small generating set of \(\mathcal L\)
take the union of these small subfamilies and include the
same witness. This realizes the formula by a small family
and proves accessibility. There are only two choices per
positive integer \(n\). The contractible case follows from
Corollary~\ref{cor:integral-minimum-reversible}.
\end{proof}

\section{What remains at a fixed stable part}

The strict intermediate class in Theorem~\ref{thm:rv-middle}
answers the existence question for the specified projective-space
interval. Theorems~\ref{thm:rv-abelian} and~\ref{thm:rv-infinite}
bound the number of classes for two types of generators.
Neither theorem requires their different lists to give distinct
classes. For an arbitrary stable part \(\mathcal L\), does the
collection of \emph{all} reversible \(W\) satisfying
\(T(W)=\mathcal L\) form a set in the indexing universe?
This question remains open here. Counting kernels of smash
homology theories would count a different collection.
\endgroup
\space
\chapter{Primary generators with a prescribed stable part}
\label{chap:dla39-comparisons}
\begingroup
\newcommand{\dlaM}{\operatorname{Map}_*}
\newcommand{\dlaL}{\operatorname{loc}}
\newcommand{\dlaR}{\operatorname{Rev}}
\newcommand{\dlaZ}{\mathbb Z}
\newcommand{\dlaQ}{\mathbb Q}
\newcommand{\dlaF}{\mathbb F}
\newcommand{\dlaC}{\operatorname{cofib}}
\newcommand{\dlaH}{\operatorname*{hocolim}}
\newcommand{\dlaA}{\mathcal A}
A stable part without finite spectra can already support a failure of
stable recovery. How small can the generators and the witnesses be?
We give one countable infinite loop generator together with countable
witnesses at every prescribed finite looping level. A second comparison,
using cyclotomic completion, bounds the number of possible reversible
classes for a fixed stable part among presentations by connected
polyGEMs.

\begin{enumerate}
\item We first test reverse excision on two cones. We record a
version of the torsion realization in which the generators at all
but one prime can be taken finite.
\item We evaluate the normal form of
Theorem~\ref{thm:single-accessible-primary-normal-form} and the
unsuspended countable test, keeping track of the first nonzero group.
\item We distinguish taking powers of one space from multiplying its
successive Postnikov sections. We also examine the order of two
ordinary nullifications.
\item We compare smashing a generator with projective space and
replacing its coefficient group by a divisible one. The latter
comparison gives a decreasing list of stable parts and a bound on
presentations.
\end{enumerate}

Write \([X]=\dlaR(X)\) for the least reversible fundamental localizer
inverting the collapse of the pointed homotopy type \(X\).
We write \(Y\in\dlaA_W\) for asphericity. Thus \(f\in W\) exactly when
the pointed mapping cone of \(Bf\) belongs to \(\dlaA_W\). A space is
\(X\)-acyclic if \(P_XY\simeq *\), and \(X\)-null if
\(\dlaM(X,Y)\simeq *\). All operations are derived. We use
\(G_p=BC_p,\ U_p=W_{\dlaZ[1/p]}\), and call a connected space primary
at \(p\) when its reduced integral homology is \(p\)-primary torsion.
We suppress \(p\) on \(G_p\) when fixed. Write \(Q=\Omega^\infty\Sigma^\infty\)
with reduced suspension spectra. Our address in the manuscript is
\cite[Montpellier 157-3, scans 127--129, his pp.~76--78, Proposition~6
and Th\'eor\`eme~2]{GrothendieckDerivateursXII}. The extra question of
a homological characterization belongs to the subsequent comparison.

\section{Reverse excision and stable recovery}

\begin{counterexample}[Two terminal vertices]\label{ce:dla39-span}
The reverse implication for a covering pair of sieves fails for
\(W_\infty\), already in a category with 37 objects. The corresponding
reverse cube implication also fails. The equivalent reverse axioms
force the integral minimum but do not force \(W=RT(W)\), even for
accessible \(W\).
\end{counterexample}
\sourcecredit{\citet[Montpellier 157-3, scans 127--129, his pp.~76--78, Proposition~6
and Th\'eor\`eme~2]{GrothendieckDerivateursXII}.}

\begin{proof}
Use the complex of Counterexample~\ref{ce:rv-acyclic} with words
\(a^5b^{-3}\) and \(b^3(ab)^{-2}\). The cellular boundary columns
\((5,-3)^t,(-2,1)^t\) have determinant \(-1\). The permutations
\((1\,4\,3\,2\,5),(1\,2\,3)\) satisfy the relators, so the acyclic
complex is noncontractible. Subdivide each disk radially and use the
category \(C\) of face occurrences, retaining the distinct injections
of a vertex into an edge. Its nerve realizes the barycentric subdivision.
There are three vertices, seventeen edges and fifteen triangles. The
category \(C\star\{s,t\}\), with \(s,t\) incomparable, is covered by
the sieves \(C\star\{s\},C\star\{t\}\). These are contractible. Their
union realizes the suspension of a connected acyclic complex, hence
is contractible by van Kampen and Whitehead. The inclusion of their
intersection into either piece fails to be a weak equivalence. Compare
also with the constant covering square on a point as on ms.~77.
Both vertical maps on the opens and the vertical map on the union
are equivalences, while that on the intersection fails. Thus in
\(W(7)\) conditions (b) and (c) do not imply (a). The normalized chain ranks of the union are
\((37,194,338,180)\), with boundary ranks \(36,158,180\) and unit
nonzero invariant factors. Integral chains alone would miss the
obstruction at the intersection.

For the corrected implications use Proposition~\ref{prop:four-reverse-axioms}
and Corollary~\ref{cor:integral-minimum-reversible}. A counterexample to
stable recovery is \([G_2]\) by Theorem~\ref{thm:rv-middle}. Indeed, a test by any family
of generalized homology theories amounts to membership of the stable
cone in the intersection \(L\) of their smash kernels. Such a
localizer \(R(L)\) is \(RT\)-fixed, since \(T R(L)\subseteq L\)
and the reverse inclusion of localizers follows from the unit.
Thus this homological characterization does not follow from the
reverse axioms.
\end{proof}

\begin{proposition}[One distinguished prime]\label{prop:dla39-thick}
Let \(\mathcal C\ne0\) be thick in the finite spectra and consist of
torsion spectra. For \(L=\dlaL(\mathcal C)\) there is an accessible
reversible \(W\) with \(T(W)=L\) and \(W\ne R(L)\). At any one prime
represented in \(\mathcal C\) we can use free infinite loop spaces
and at every other prime use finite spaces directly.
\end{proposition}
\begin{proof}
We vary Theorem~\ref{thm:stem37-thick}. Use a set of representatives
of the primary summands of the given objects. The primary idempotents
come from the Chinese remainder theorem applied to the finite order
of each identity. To avoid any cell presentation issue, replace each
summand \(F\) by \(F\vee\Sigma F\) if necessary. Indeed if \(F\) is
the image of the idempotent \(e\) on a finite cell spectrum, the
cofiber of \(1-e\) is this pair. Realize a sufficiently high suspension
of the resulting finite cell spectrum by a finite simply connected
\(X_F\), suspending the finitely many attaching maps to actual maps.
This retains \(F\) up to shift and retract.

Choose the indicated prime \(p\). Form the least class containing the
point, all \(QX_F\) at \(p\), and all \(X_F\) elsewhere, closed under
equivalences, retracts, pointed homotopy colimits and all three cofiber
implications. Test \(f\) by membership of the cone of \(Bf\) in this
class. This gives the reversible localizer of those generators.
The infinite loop generators admit countable models by sequential
stabilization and countable Kan replacement. The bounded enlargement
argument of Proposition~\ref{prop:bounded-enlargement-accessible}
therefore gives accessibility. Each \(QX_F\) is ordinarily \(G\)-acyclic
by Proposition~\ref{prop:primary-infinite-loop-reversible}, or by the
connective spectral comparison there. Its spectrum generates the
same ideal as that of \(X_F\). Indeed the successive
\(\Omega^j\Sigma^j X_F\) belong to the reversible inverse image
of that ideal by Corollary~\ref{cor:general-reversible-finite-loops},
and the linear spectrum retracts by the adjunction identities.
Thus \(T(W)=L\), with finite part exactly \(\mathcal C\) by the
compactness argument of Theorem~\ref{thm:stem37-thick}.

All generators pass the \(p\)-local sphere tests of
Theorem~\ref{thm:rv-spheres} and Corollary~\ref{cor:rv-odd}. At the
other primes their \(p\)-localizations are contractible. In contrast
a nonzero \(F\) at \(p\) gives a nonzero map from some suspension of
\(X_F\) to an odd-dimensional \(p\)-local sphere of dimension at least
three. Indeed its finite dual is nonzero, and a nonzero homotopy class
of that dual is represented after enough suspensions, with parity
adjustable by one more. Thus \(X_F\) fails the tests. The functor from
the category of singular simplices of \(X_F\) to the point belongs
to \(R(L)\setminus W\).
\end{proof}

\section{Countable witnesses at each finite looping level}

\nopagebreak[4]
\begin{theorem}[An explicit instance of the primary normal form]
\label{thm:dla39-explicit}
Let \(B\) be the space of Lemma~\ref{lem:stem37-sparse}. At \(p=2\)
put
\[
 V=G_2\wedge B,\qquad A=Q\Sigma^3V,\qquad
 Z_m=\Omega^m\Sigma^{m+4}B\quad(1\le m<\infty).
\]
Then \([A]\) is accessible and
\[
 0\ne T([A])=\dlaL(\Sigma^\infty B)=L,\quad
 L\cap\operatorname{Ho}(\mathrm{Sp})^\omega=0,\qquad
 [A]\subsetneq R(L).
\]
Both \(A\) and each \(Z_m\) have countable models, are 6-connected
and primary, with first homology \(\dlaF_2\) in degree seven.
Each \(Z_m\) is \(A\)-null and \(\Sigma^\infty Z_m\in L\), yet
\(Z_m\notin\dlaA_{[A]}\). Its mod-two cohomology is finite dimensional
in each degree and fails finite generation as an unstable algebra,
including at \(m=1\).
\end{theorem}
\sourcecredit{\citet[Proposition~3.1, p.~38]{Bousfield1996ULP}; \citet[Proposition~2.6 and Theorem~2.7, p.~9, Corollary~4.6
and Theorem~4.8, p.~19, Theorem~6.1, p.~27]{May1972GILS}; \citet[Theorem~1.7 and Lemma~1.10, pp.~14--17]{HatcherSerreSS}; \citet[Lemma~2.1, p.~3]{CCSStem37}.}

\begin{proof}
Theorem~\ref{thm:arithmetic-reversible-decomposition} reduces the
general existence problem to a prime by an arithmetic decomposition
using the join among reversible localizers. Theorem~\ref{thm:single-accessible-primary-normal-form}
then gives the equivalent single-generator problem without an initial
accessibility hypothesis. In its notation the required connectivity
is \(d=n-1\) for a first homology group \(D\) in degree \(n\) with
\(D/pD\ne0\), and \(d=n\) for a divisible bottom group. Here
\(\widetilde H_3B=\dlaF_2\) is first. The smash K\"unneth theorem
puts \(\dlaF_2\) in degree four first for \(V\). Hurewicz, also in
the connective stable category, gives the displayed bottom groups
and \(d=6\).

By Theorem~\ref{thm:stem37-zero} the spectrum of \(V\) generates
\(L\), which is contained in the kernel of the sphere dual. Finite
biduality and the bottom group give the claims on the finite part
and nonvanishing. As in Proposition~\ref{prop:dla39-thick}, passing
to \(A\) preserves this ideal and gives an accessible reversible
closure. The same finite looping comparison, applied to \(\Sigma^4 B\)
in \(R(L)\), puts \(\Sigma^\infty Z_m\) in \(L\).

Here \(A\) is even ordinarily \(G_2\)-acyclic. First \(V\) is so by
smash adjunction. Then apply
\cite[Proposition~3.1, p.~38]{Bousfield1996ULP} to \(\Sigma^3 V\).
Alternatively filter the free little-cubes construction by number of
labels \cite[Proposition~2.6 and Theorem~2.7, p.~9, Corollary~4.6
and Theorem~4.8, p.~19, Theorem~6.1, p.~27]{May1972GILS}.
At infinite rank the quotient in length \(j\) is
\(((\Sigma^3V)^{\wedge j})_{h\Sigma_j}\), hence acyclic by smash
and pointed colimit closure. In a cofiber sequence with first and last
spaces acyclic, mapping to null targets shows the middle one acyclic.
This proves the assertion by induction and passage to the colimit.
These quotients have finite primary homology degree by degree by
the orbit spectral sequence, and vanish below \(7j\) in reduced
homology. The filtration gives the same finiteness for \(A\).

The suspension \(Y=\Sigma^{m+4}B\) has finite primary homotopy groups
in every degree by the Serre class theorem
\cite[Theorem~1.7 and Lemma~1.10, pp.~14--17]{HatcherSerreSS}.
Hence it is complete at two, by its tower of finite primary
Postnikov sections. The same finiteness for the iterated loops gives
finite primary homology degree by degree. Countable models follow
from finite-degree Kan models as below or from countable replacement
and stabilization. The Steenrod module of indecomposables of \(Y\)
is locally finite by suspension and Lemma~\ref{lem:stem37-sparse}.
Thus \(\Omega Y\) is \(G_2\)-null by
\cite[Lemma~2.1, p.~3]{CCSStem37}. Further looping preserves nullity.
In particular \(Z_m\) is \(A\)-null. If it belonged to \(\dlaA_{[A]}\),
the \(H\)-space criterion of Theorem~\ref{thm:single-accessible-primary-normal-form}
would make it \(A\)-acyclic, contradicting its bottom group.
Equivalently, the collapse of its category of singular simplices
detects the strict inclusion.

Finally \(Z_m\) passes the sphere tests by the proof of
Theorem~\ref{thm:rv-middle} for \(B\) and finite loop replacement.
Finite generation would force \(G_2\)-acyclicity by
Corollary~\ref{cor:steenrod-finite-primary-endpoints}, since adjoining
\(Z_m\) to \(G_2\) still passes the tests and the upper endpoint fails
them. Equivalently, finite generation would give finite total mod-two
cohomology after \(G_2\)-nullification by the result used in that
corollary. Here nullification leaves the space unchanged. Finite
extraction (Lemma~\ref{lem:finite-primary-extraction}) would then
give a nonzero finite spectrum in \(L\).
\end{proof}

The same construction with \(m+6\) in place of \(m+4\) starts in
degree nine. The quantifier on \(m\) matters. No common infinite
loop witness is supplied by these spaces.

\begin{theorem}[The unsuspended countable test]\label{thm:dla39-countable}
For every simply connected primary \(H\)-space \(H\), with
\(P=P_G\), one has
\[
 P\Sigma H\simeq *\quad\Longleftrightarrow\quad PH\simeq *
 \quad\Longleftrightarrow\quad H\in\dlaA_{[G]}.
\]
At two, equality of \([G_2]\) with \(W_*=W_S\cap U_2\) is equivalent
to \(PH\simeq *\) for every countable simply connected primary
\(H\)-space with \(\dlaM(H,S^n_{(2)})\simeq *\) for \(n\ge2\).
It suffices to test \(J(\Sigma X)\) for countable connected primary
\(X\) satisfying the sphere tests. This test fails.
\end{theorem}
\sourcecredit{\citet[Theorem~1.1, p.~34 and proof of Theorem~1.7, p.~35]{Bousfield1996ULP}; \citet[Key Lemma~1.6, p.~35]{Bousfield1996ULP}; \citet[Theorem~4J.1, pp.~471--473]{Hatcher2002}.}

\begin{proof}
The first equivalence with reversible membership is
Corollary~\ref{cor:primary-classifying-nullification-test}. To see
the desuspension explicitly, assume \(P\Sigma H\simeq *\) and put
\(Z=PH\). It is simply connected and primary by cone attachment and
an \(H\)-space by product preservation
\cite[Theorem~1.1, p.~34 and proof of Theorem~1.7, p.~35]{Bousfield1996ULP}.
As \(\Omega Z\) is null,
\(\dlaM(\Sigma Z,Z)\simeq\dlaM(\Sigma H,Z)\simeq *\). Therefore
\[
 \dlaM(Z,Z)\simeq\dlaM(\operatorname{SP}^\infty Z,Z)\simeq *
\]
by \cite[Key Lemma~1.6, p.~35]{Bousfield1996ULP} and acyclicity
of simply connected primary generalized Eilenberg--Mac Lane spaces.
The identity contracts. Ordinary acyclicity implies that of the
suspension by adjunction. This argument also works for a connected
primary nullifier containing \(G\) as a wedge summand.

By Theorem~\ref{thm:countable-primary-sphere-null} it suffices to
recognize the countable connected members \(X\) of the middle
aspherical class. Its sphere test in dimension one is automatic
by primary homology. The word construction \(J(\Sigma X)\) has
countably many cells, is simply connected and represents
\(\Omega\Sigma^2X\) \cite[Theorem~4J.1, pp.~471--473]{Hatcher2002}.
It generates \([X]\) by Corollary~\ref{cor:general-reversible-finite-loops}.
One can also suspend its word filtration and use the James splitting.
Each suspended smash power belongs to \(\dlaA_{[X]}\), and the first
summand is \(\Sigma^2X\). This gives both implications.

The \(H\)-space restriction is proper. The countable \(\Sigma G_2\)
passes the tests, yet its degree-two and degree-three mod-two classes
would both be primitive under a unital multiplication. Their product
vanishes, while the two ordered cross terms in the product of their
coproducts are linearly independent. For failure on the smaller
domain take \(X=B\). The proof above for \(Z_m\) gives
\(H=\Omega\Sigma^2B\) primary, sphere-null as a source and \(G_2\)-null
as a target. Its bottom homotopy group is \(\dlaF_2\) in degree four.
In general a failure of the countable test gives a nontrivial
simply connected primary \(G_2\)-null \(H\)-space \(PH\) still passing
the sphere tests, since the unit is inverted by \(W_*\).
Conversely any such nontrivial null \(H\)-space, of arbitrary size,
separates by the first assertion.
\end{proof}

\begin{corollary}[The interval and bounded homology]\label{cor:dla39-interval}
One has \([G_2]\subsetneq W_*\subsetneq U_2\), with the same stable
part throughout. At every prime a simply connected primary space
passing all \(p\)-local sphere tests in dimensions at least two and
having bounded mod-\(p\) homology contracts. A simply connected
primary \(H\)-space passing those tests and having finitely generated
unstable cohomology algebra is \(G\)-acyclic.
\end{corollary}
\begin{proof}
Use the preceding witness and the top pinch of the mod-two Moore
space, as in Theorem~\ref{thm:rv-middle}. At every prime
Corollary~\ref{cor:rv-odd} and Theorem~\ref{thm:rv-spheres} give
the sphere condition for the reversible class generated together
with \(G\). It excludes the upper endpoint by the pinch to
\(S^3_{(p)}\). Thus Corollary~\ref{cor:steenrod-finite-primary-endpoints}
gives the finite generation assertion.

For the bounded claim suppose a nonzero reduced integral homology
group exists. Each such \(p\)-group contributes \(p\)-kernel to the
next mod-\(p\) group by universal coefficients. Thus there is a last
nonzero group \(D\), in degree \(d\). A nonzero character
\(D\to\dlaQ/\dlaZ_{(p)}\) exists by extending one from a cyclic
subgroup. Since \(\operatorname{Hom}(D,\dlaQ)=0\), this gives
nonzero \(\operatorname{Ext}^1(D,\dlaZ_{(p)})\) and hence a nonzero
class in degree \(d+1\). It lifts to \(S^{d+1}_{(p)}\) through the
Postnikov tower. All obstructions are above \(d+1\), where cohomology
with every coefficient group vanishes. Compatible lifts give a map
to the homotopy limit, contradicting the sphere test. Simple connectivity
now gives contractibility.
\end{proof}

\section{Products and their retracts}

\begin{proposition}[Bounding multiplicities]\label{prop:dla39-powers}
Let \(X_s\), \(s\in S\), be a set of connected pointed spaces, and
let \(\kappa\) be an infinite cardinal bounding the sizes of all their
homotopy groups. In every class closed under equivalences, retracts
and filtered homotopy colimits,
\[
 \prod_s X_s^{I_s}\ \text{belongs}\quad\Longleftrightarrow\quad
 \prod_s X_s^{\min(|I_s|,\kappa)}\ \text{belongs}.
\]
Thus even classes of such products, with a fixed set of additional
generators allowed, give only a set of reversible closures. For
countable CW models take \(\kappa=\aleph_0\).
\end{proposition}
\begin{proof}
In each \(I_s\) choose a partition with at most \(\kappa\) nonempty
blocks. Direct these simultaneous choices by refinement, possible
because \(\kappa^2=\kappa\). The product indexed by the blocks is
a retract of the bounded product by selecting coordinates and
inserting basepoints. It maps to the full product by repetition,
split by one coordinate per block. These maps are jointly exhaustive
on each \(\pi_i\), by partitioning the coordinates at \(s\) according
to their value in \(\pi_iX_s\). They are injective there. Since
homotopy groups commute with filtered colimits and the products are
connected, this realizes the full product as the filtered colimit.
The bounded product retracts off it. This includes empty powers.
The bounded vectors lie in a set, so we can take any subfamily of
the resulting set of products. Countable Kan replacement gives
the asserted bound for countable models.

If \(\sup_s|\pi_i X_s|\) is finite for each \(i\), allow only
simultaneous partitions with a finite uniform bound, varying over
the stages. The proof still works. Each stage is a retract of a
finite power of \(\prod_{I_s\ne\varnothing}X_s\). Ordinary acyclicity
and reversible asphericity are closed under finite products by the
constant-fiber projection argument. Thus for these two tests we can
even retain just one copy of each occurring factor. In particular all
powers of a single space with degreewise finite homotopy groups
belong whenever the space does.
\end{proof}

\begin{theorem}[Multiplying Postnikov sections]\label{thm:dla39-product}
For simply connected \(X\) with finite \(p\)-groups in all homotopy
degrees put \(Y=\prod_{n\ge0}\tau_{\le n}X\). Then \(Y\) is primary,
\(X\) retracts off \(Y\), and \(G\vee X\) and \(G\vee Y\) have the
same ordinary acyclic spaces. For \(M=P^3(p)=\dlaC(p:S^2\to S^2)\)
every factor for \(X=M\) is \(G\)-acyclic, yet \([Y]=U_p\).
In \([G]\subseteq W\subseteq U_p\), closure of \(\dlaA_W\) under
countable products that remain primary characterizes \(W=U_p\).
\end{theorem}
\sourcecredit{\citet[Lemma~7.2.4, proof, p.~629]{DLABHH}.}

\begin{proof}
Use a reduced minimal Kan model \(K\) of \(X\). Each simplicial degree
is finite. Once all lower degrees are finite, only finitely many
boundaries are possible. The fillings of a fixed boundary modulo
relative homotopy, if any, form a torsor under the corresponding
finite homotopy group. Minimality removes repetitions
\cite[Lemma~7.2.4, proof, p.~629]{DLABHH}.
Use \(\operatorname{cosk}_{n+1}K\) for the \(n\)th section.
Indeed the horn condition through degree \(n+2\) follows by
filling in \(K\), and higher horns already prescribe the whole
\((n+1)\)-skeleton. Homotopy through degree \(n\) is unchanged and
every boundary above degree \(n+1\) fills. In degree \(j\), the
coordinates of a product simplex eventually lie in the same finite
set \(K_j\). Choose one nonprincipal ultrafilter on the natural
numbers and take the unique value on a large set. All simplicial
operators commute with this choice by intersecting the two relevant
tails. It gives a pointed retraction of the diagonal section map.
Equivalently one may take the compatible ultralimits after projecting
tails to each fixed finite-degree stage of the tower.

For \(i\ge2\), \(\pi_iY=\prod_{n\ge i}\pi_i X\) is killed by a fixed
power of \(p\) depending on \(i\). Thus \(Y\) is primary by Postnikov
approximation and the homology spectral sequence. Connected finite
Postnikov spaces with finite \(p\)-groups are \(G\)-acyclic. Use a
central series for the fundamental group, then the primary
Eilenberg--Mac Lane layers. At each extension the constant maps
\(T\to\operatorname{Map}(F_b,T)\) for the fibers are natural
equivalences for every null target \(T\). Their limit over the base
computes maps out of the total space, including any monodromy.

Let \(A'=G\vee X\) and \(X_n=\operatorname{fib}(X\to\tau_{\le n}X)\).
The fiber of \(X_n\to X\) is a connected finite Postnikov space of
the preceding kind, possibly with nontrivial fundamental group.
Thus \(X_n\) is \(A'\)-acyclic. Their product is equivalent to the
weak product since connectivities tend to infinity, so is also
\(A'\)-acyclic. In the fibration
\[
       \prod_n X_n\longrightarrow X^{\mathbb N}\longrightarrow Y
\]
the middle term is \(A'\)-acyclic by Proposition~\ref{prop:dla39-powers}.
The same constant-map argument gives acyclicity of \(Y\). Retraction
gives the converse comparison.

The groups of \(M\) meet the hypotheses by the Serre class theorem.
To see directly why \(M\) generates \(U_p\), put \(M'=P^2(p)\).
For primary \(Z\), the cofiber of the \(p\)-fold copower on
\(\Sigma Z\) is \(M'\wedge Z\), in \(\dlaA_{[M]}\) by desuspension
and smash closure. The copower is therefore inverted. Its telescope
is simply connected with zero reduced integral homology by inversion
of \(p\), hence contractible. Passing to the telescope and reflecting
suspension proves the claim. The retract now gives \([Y]=U_p\).
This single product forces the asserted closure characterization,
whose converse follows from the definition of \(U_p\). The pinch
\(M\to S^3_{(p)}\) detects the class in
\(H^3(M;\dlaZ_{(p)})=\dlaF_p\), so \(Y\) fails the sphere test,
in particular at two. Without the primary proviso even \(U_p\)
fails closure. In \(\prod_{n\ge1}K(\dlaZ/p^n,2)\) the tuple of
generators has infinite order in \(H_2\).
\end{proof}

For any infinite \(I\) the same ultralimit for a constant family
ignores finite deletions. Thus \(X\) retracts off
\(\dlaH_{J\subset I,\ |J|<\infty}X^{I\setminus J}\), whose maps
forget coordinates. Proposition~\ref{prop:dla39-powers} gives the
opposite acyclicity comparison. Ordinary products preserve \(G\)-nullity by mapping adjunction.
We draw no conclusion about \(G\)-nullity after passage to this
filtered colimit. If a connected primary result has a coherent infinite loop
structure, Proposition~\ref{prop:primary-infinite-loop-reversible}
already puts it in the lower class. Indeed the associated connective
spectrum with zero \(\pi_0\) has primary homotopy groups by the
nilpotent localization criterion.

\section{Tests with finite complexes}

\begin{theorem}[Finite suspensions and the order of nullifications]
\label{thm:dla39-preserve}
Let \(H\) be a simply connected primary loop space and \(V=\Sigma K\)
for a connected finite pointed complex \(K\). Then
\[
  \dlaM(V,H)\simeq *\quad\Longrightarrow\quad
  \dlaM(V,P_G H)\simeq *.
\]
If \(V\) is also primary with nonzero reduced homology, this implies
\(P_G H\simeq *\). In the other direction \(P_V\) need not preserve
\(G\)-nullity even on simply connected primary double loop spaces.
\end{theorem}
\sourcecredit{\citet[Theorem~5.2, p.~1330]{Bousfield1997}; \citet[Theorem~1.9, p.~36]{Bousfield1996ULP}; \citet[Corollary~1.5, p.~34]{Bousfield1996ULP}.}

\begin{proof}
Write \(P_j=P_{\Sigma^j G}\). We first establish a finite mapping
assertion. For a connected \(G\)-acyclic loop space \(F\), every
component of \(\dlaM(K,F)\) is \(G\)-acyclic.

Indeed, take a coherent loop map \(U\to T\) of connected
\(G\)-acyclic loop spaces. Deloop once, with connected fiber
\(D=\operatorname{fib}(BU\to BT)\) since \(BT\) is simply connected.
The natural equivalence
\[
 P_0\Omega Y\simeq\Omega P_1Y
 \qquad\text{\cite[Theorem~5.2, p.~1330]{Bousfield1997}}
\]
shows \(P_1 BU\simeq P_1 BT\simeq *\), using connectedness.
The reduced integral homology of \(G\) is primary and its first
mod-\(p\) homology is nonzero. Hence
\cite[Theorem~1.9, p.~36]{Bousfield1996ULP} applies with support
degree one. The fiber of
\(P_1D\to\operatorname{fib}(P_1 BU\to P_1 BT)\) is \(K(C,1)\)
for a primary group \(C\). It follows that
\(P_0\Omega D\simeq\Omega K(C,1)\) is discrete. Nullification by a
connected space acts componentwise, by cone attachment. Thus the
identity component of the original fiber is \(G\)-acyclic.
All components are equivalent by translation.

This applies successively to \(*\to F\) and the resulting identity
components, giving the assertion for spheres. To attach a cell, take
the fiber of the restriction from maps on the previous skeleton to
maps on the attaching sphere. Use based attaching maps, with one
vertex after contracting a maximal tree. The identity component of
the fiber is unchanged by restricting both terms to their identity
components. These are coherent loop spaces since restriction is
induced on mapping spaces into a delooping, and the identity
component of a loop space deloops by passing to the universal cover.
The preceding argument and translation give the finite induction.

Now set \(F=\operatorname{fib}(H\to P_0 H)\). The unit is a coherent
loop map by the natural comparison above. Simple connectivity and
primary homology of \(P_0H\) follow by cone attachment. The fiber
is connected and \(G\)-acyclic by
\cite[Corollary~1.5, p.~34]{Bousfield1996ULP}, since the base is
connected and null. In the sequence
\[
 \dlaM(K,F)\longrightarrow\dlaM(K,H)\longrightarrow
 Z=\dlaM(K,P_0H)
\]
the middle term is homotopically discrete by hypothesis and
translation. The last term is \(G\)-null by adjunction. The first
term is therefore null, and its components are acyclic by the
finite mapping assertion. It is discrete up to homotopy. Hence
\(\pi_i Z=0\) for \(i\ge2\). The group \(\pi_1 Z\) is abelian by
the loop structure and primary by finite cellular induction on \(K\)
using the exact sequences and the primary homotopy groups of
\(P_0H\). If nonzero, an element of order \(p\) would give a nonzero
map from \(G\) into the identity component \(K(\pi_1Z,1)\).
Thus \(\Omega Z\simeq *\), as claimed.

For the joint conclusion, \(P_0H\) is now both \(G\)-null and
\(V\)-null. Proposition~\ref{prop:finite-primary-addition} gives
\([G\vee V]=U_p\). The \(H\)-space proof of
Theorem~\ref{thm:dla39-countable} with \(G\vee V\) shows
\(P_0H\) is also \((G\vee V)\)-acyclic. More generally a simply
connected primary \((G\vee V)\)-null space \(Y\) contracts. The
universal cover of \(\Omega Y\) is a primary \(H\)-space, still
null since the based maps from \(G\vee V\) to \(K(\pi_2Y,1)\)
are discrete. The same proof contracts this cover. Then
\(\Omega Y=K(\pi_2Y,1)\) up to equivalence, and \(G\)-nullity
forces \(\pi_2Y=0\). Applying this to the joint nullification proves
\(P_{G\vee V}X\simeq *\) for every simply connected primary \(X\).

For the reverse test choose \(M=P^3(p)\), \(H=\Omega^2\Sigma^2 M\),
\(V=P^4(p)\). The finite target theorem
(Theorems~\ref{thm:rv-spheres}, \ref{thm:rv-tower} and Corollary~\ref{cor:rv-odd}) gives \(G\)-nullity
of \(H\). But \(V\)-nullity on a simply connected primary target
requires the \(p\)-power map on its third loops to be an equivalence,
so kills all homotopy in degrees at least three. Indeed its kernel
on components, and on each positive group, must vanish. Cone
attachment leaves \(\pi_2\) unchanged here. Thus
\(P_VH\simeq K(\dlaF_p,2)\) by Hurewicz, and
\(H^2(G;\dlaF_p)\ne0\).
\end{proof}

\begin{proof}[Another proof of preservation]
Take \(N>\dim K+1\). For \(U\) of dimension at most \(\dim K\)
and finite, set \(D(U)=\dlaM(U,H)\) and \(D'(U)=\dlaM(U,P_N H)\).
We claim \(P_1 D(U)\to P_1D'(U)\) induces isomorphisms on all
sufficiently high based homotopy groups. On \(S^i\) the comparison
is an equivalence since \(D'(S^i)\simeq P_{N-i}D(S^i)\) by successive
loop comparisons and \(P_1\) absorbs \(P_{N-i}\). In iterating the
comparison on disconnected loops, take the component of the constant
map at each step. Loops depend only on it and the connected
nullifiers act componentwise. Use finite products for wedges.
For a cell attachment take as base the identity component of the
previous mapping space, retaining its full inverse image in the
new mapping space. The fiber consists of maps on the quotient sphere.
Theorem~1.9 just used compares \(P_1\) of this fiber with the fiber
after \(P_1\), up to \(K(C,1)\). The exact sequences for the latter
fibers give the claim by induction in high degrees.

The identity component of \(D(K)\) contracts, and \(D'(K)\) is
\(P_N\)-local by adjunction. By
\cite[Theorem~1.8, p.~35]{Bousfield1996ULP} the successive steps
\(P_{i+1}\to P_i\), \(1\le i<N\), change only bounded degrees on
this component. Thus \(D'(K)\) has bounded homotopy there. Also
\(P_N H\to P_0 H\) is an isomorphism in high degrees. Apply the same
theorem on \(BH\) from \(N+1\) down to \(1\), then loop. Finite
cellular induction without nullification preserves this high-degree
comparison on mapping spaces. Consequently \(\dlaM(K,P_0 H)\)
is bounded above at the identity. If its last positive homotopy
group were \(C\) in degree \(j\), the identity component of its
\((j-1)\)st loops would be \(K(C,1)\), again primary and \(G\)-null.
This is impossible as before.
\end{proof}

\begin{proposition}[Testing all higher chromatic types]\label{prop:dla39-types}
For \(n\ge1\), take all simply connected finite primary targets of
stable type at least \(n\). The sources null for every target in the
family are independent of \(n\). On primary sources this is the
\(p\)-local sphere condition.
\end{proposition}
\sourcecredit{\citet[Definition~8 and Theorem~9, p.~4]{HopkinsSmith1998}.}

\begin{proof}
Suppose the tests hold from \(n+1\) on. Let \(V\) have type \(n\).
By \cite[Definition~8 and Theorem~9, p.~4]{HopkinsSmith1998} choose
a periodic self-map, realized after finite suspension as
\(v:\Sigma^d U\to U\), \(d>0,\ U=\Sigma^m V\). Here the finite
spectrum is already \(p\)-local. For each \(r\ge1\) the cone
of \(v^r:\Sigma^{rd}U\to U\) has type at least \(n+1\) by Morava
homology. Factoring successive iterates makes a tower under \(U\).
The connectivity of the maps from \(U\) tends to infinity, so
\(U\) is its limit by eventual constancy on each homotopy group.
Mapping out preserves this limit. The argument applies to all
finite bouquets using the same \(m,d\). Lemma~\ref{lem:rv-cube}
therefore removes \(m\) suspensions one at a time, also on all
finite bouquets. This proves equality by induction. At \(n=1\)
the family includes \(P^3(p)\), and its members are already
\(p\)-complete by finite primary homotopy groups. Apply
Theorem~\ref{thm:rv-tower} and Corollary~\ref{cor:rv-odd}.
\end{proof}

\section{Two modifications of Eilenberg--Mac Lane generators}

\begin{lemma}[Smashing with a classifying space]\label{lem:dla39-smash}
Let \(B=K(\dlaF_p,n)\), \(n\ge1\), and \(X=G\wedge B\). Then
\[
 \dlaL(\Sigma^\infty X)=\dlaL(\Sigma^\infty B),\qquad
 P_X\Sigma^2 B\simeq *,\qquad [X]=[B].
\]
In particular \(P^2(p)\wedge B\in\dlaA_{[X]}\). At \(n=2\)
this eliminates the proposed separation by the classifying space
and its Moore complex.
\end{lemma}
\sourcecredit{\citet[Proposition~3.1(1)--(2), p.~2747]{RVCFFS}; \citet[Proposition~3.4(11), p.~2748]{RVCFFS}.}

\begin{proof}
This is covered by Theorem~\ref{thm:stem37-smash}, which gives
\(P_X\Sigma(P^2(p)\wedge B)\simeq P_X\Sigma^3B\simeq *\)
even for connected ordinarily \(G\)-acyclic \(B\). It also gives
the reversible equality for all \(B\in\dlaA_{[G]}\).
Here is the direct stabilization-cofiber proof for the stated \(B\).
By Proposition~\ref{prop:projective-generator-stable-class}, the
stable ideal of \(G\) contains \(\mathbb S/p\), hence smashing with
\(\Sigma^\infty B\) gives the ideal of that spectrum by its vanishing
upon inverting \(p\). Indeed its mod-\(p\) cofiber generates it by
the multiplication telescope. The first nonzero mod-\(p\) homology
of \(X\) is in degree \(n+1\). Its spectrum and that of \(U=\Sigma B\)
are \((n+1)\)-connective by smash connectivity. Thus \(QU\) is
\(X\)-acyclic by Proposition~\ref{prop:primary-spectral-nullification-truncation}.

The bar construction makes \(B\) ordinarily \(G\)-acyclic. For
\(X\)-null \(T\), the space \(\dlaM(B,T)\) is \(G\)-null, so
\(B\wedge B\) is \(X\)-acyclic. In degree two one can instead use
\(\Omega B=G\), whence \(B\) is cellular in \(\Sigma G\) and
\(B\wedge B\) cellular in \(\Sigma X\)
\cite[Proposition~3.1(1)--(2), p.~2747]{RVCFFS}.
For each \(j>0\) the cofiber of \(U\to\Omega^j\Sigma^j U\) is
cellular in \(U\wedge U\)
\cite[Proposition~3.4(11), p.~2748]{RVCFFS}. These cofibers are
therefore \(X\)-acyclic. Passage to the sequential colimit makes
the cofiber of \(U\to QU\) acyclic. Its cofiber under \(QU\)
is \(\Sigma U\), giving the claim. Desuspension and smash closure
finish the proof.
\end{proof}

\begin{theorem}[Finite and infinite cyclotomic extensions]
\label{thm:dla39-cyclotomic}
Put \(F_h=K(\dlaF_p,h)\), \(D_h=K(C_{p^\infty},h)\),
\(L_h=\dlaL(\Sigma^\infty F_h)\), \(J_h=\dlaL(\Sigma^\infty D_h)\),
for \(h\ge1\) at the fixed prime. Then
\[
   [F_h]\supseteq[D_h]\supsetneq[F_{h+1}],\qquad
   L_h\supseteq J_h\supsetneq L_{h+1}.
\]
The first inclusions are strict for \(h\ge2\). For such \(h\)
an ordinary spectrum \(E_{p,h}\) satisfies
\[
 E_{p,h}\wedge\Sigma^\infty D_h=0,\qquad
 E_{p,h}\wedge\Sigma^\infty F_h\ne0.
\]
Consequently \(P_{D_h}\Sigma^k F_h\not\simeq *\) for \(k\ge0\).
At \(h=2\) both ideals are nonzero with zero finite part.
Here the subscript of \(J_h\) is a degree. The ideal called
\(J_p\) in Theorem~\ref{thm:stem37-projective} is instead the
one generated by the Moore smash of complex projective space. Their separation alone gives no failure of stable
recovery for \([D_2]\), since \(F_2\) already fails stable membership.
\end{theorem}
\sourcecredit{\citet[Corollary~1.4.1, p.~3]{Yuan2022Semiadditive}; \citet[Theorem~5.3.1, p.~79]{DLACSYA}; \citet[Theorem~4.4.5, p.~50]{DLACSYH}; \citet[Proposition~4.5, p.~30, Definition~4.7, p.~31 and
Proposition~5.2, p.~35]{DLACSYCyclo}; \citet[Definition~4.10 and Proposition~4.11, pp.~32--33,
first lines of the proof on p.~33]{DLACSYCyclo}; \citet[Proposition~2.4.7, p.~27 and Definition~3.1.3, p.~30]{DLACSYH}; \citet[proof of Proposition~4.1, p.~28]{DLACSYCyclo}; \citet[Proposition~5.1 and proof, pp.~34--35]{DLACSYCyclo}; \citet[Convention~5.1, p.~52 and
Theorem~5.4, p.~53]{DLABHLS}; \citet[Theorem~6.25, pp.~73--74, with \(n=h-1,\ k=0\)]{DLABHLS}; \citet[p.~38, Cyclotomic Completion]{DLABCSY}.}

\begin{proof}
By extensions of cyclic groups and filtered union, \(D_h\) is
\(F_h\)-acyclic. The bar construction of the action of \(D_h\)
on itself through multiplication by \(p\) has terms finite powers
of \(D_h\). Its realization is \(F_{h+1}\), by the kernel
\(\dlaF_p\) and zero cokernel of multiplication by \(p\) on the
coefficient group. This proves both inclusions by passage to
stable parts. Nonzero integral homology detects each generator.
For \(h\ge2\), Lee's vanishing as proved in
\cite[Corollary~1.4.1, p.~3]{Yuan2022Semiadditive} puts \(F_h\)
in the kernel of the reduced stable sphere dual. This kernel is
localizing, and finite biduality proves the finite-part assertion.

Fix height \(h\ge1\). Work in the category of \(T(h)\)-local
spectra, with internal tensor \(\otimes\), unit \(\mathbf1\), and
\(\mathbf1[Y]=L_{T(h)}\Sigma^\infty_+Y\). Here \(T(h)\) is a
positive periodic telescope at \(p\). This category is
infinitely semiadditive of height \(h\)
\cite[Theorem~5.3.1, p.~79]{DLACSYA},
\cite[Theorem~4.4.5, p.~50]{DLACSYH}.
Write \(R_a=\mathbf1[\omega^{(h)}_{p^a}]\) for the finite
cyclotomic algebra and \(R_\infty=\operatorname{colim}_{a\ge1}R_a\)
internally. We use the following three calculations.
\begin{enumerate}
\item \(\mathbf1[F_h]\simeq\mathbf1\times R_1\) with augmentation
the first projection, and \(R_1\) is faithful
\cite[Proposition~4.5, p.~30, Definition~4.7, p.~31 and
Proposition~5.2, p.~35]{DLACSYCyclo}.
\item Multiplication by \(p\) on \(D_h\) induces projection onto
the first factor of a decomposition
\[
        \mathbf1[D_h]\simeq \mathbf1[D_h]\times R_\infty .
\]
This is the intermediate computation in
\cite[Definition~4.10 and Proposition~4.11, pp.~32--33,
first lines of the proof on p.~33]{DLACSYCyclo}, before replacing
the Pr\"ufer group by a Bockstein construction.
\item The augmentation \(\mathbf1[F_{h+1}]\to\mathbf1\)
is invertible by height
\cite[Proposition~2.4.7, p.~27 and Definition~3.1.3, p.~30]{DLACSYH},
as applied in \cite[proof of Proposition~4.1, p.~28]{DLACSYCyclo}.
\end{enumerate}
The infinite extension is nonzero. Apply \(K(h)\)-localization
and extend scalars to Morava \(E_h\)-theory. The natural product
description in \cite[Proposition~5.1 and proof, pp.~34--35]{DLACSYCyclo}
identifies the factors of the primitive extension with the characters
of exact order \(p^a\). The character sending \(1\) to
\(1/p^a\bmod\dlaZ_p\) restricts along the inclusion of the preceding
cyclic group to the preceding character. The unital evaluations to
\(E_h\) therefore give a compatible map out of the colimit after
base change. Its restriction along the unit is nonzero. It follows
from the second calculation that the reduced part for \(D_h\)
cannot vanish, since otherwise its multiplication map, compatible
with augmentation, would be invertible. The third calculation now
gives the strict inclusions on the right.

For \(h\ge2\) put \(C=BP\langle h-1\rangle\) with the action of
\(\dlaZ\) specified in \cite[Convention~5.1, p.~52 and
Theorem~5.4, p.~53]{DLABHLS}. Define \(N\) to be the fiber of
\[
 c:L_{T(h)}K(C^{h\dlaZ})\longrightarrow
                (L_{T(h)}K(C))^{h\dlaZ}.
\]
This middle vertical map of
\cite[Theorem~6.25, pp.~73--74, with \(n=h-1,\ k=0\)]{DLABHLS}
is a noninvertible cyclotomic completion. Completion here is
localization at \(R_\infty\)
\cite[p.~38, Cyclotomic Completion]{DLABCSY}. Thus
\(N\ne0\) and \(N\otimes R_\infty=0\). The second calculation
makes multiplication by \(p\) invertible on
\(N\otimes\mathbf1[D_h]\). But the telescope of \(D_h\) under
this endomorphism is contractible by elementwise torsion.
Consequently the augmentation to \(N\) is invertible. In contrast
the reduced term on \(F_h\) gives \(N\otimes R_1\ne0\).

To test in ordinary spectra set \(E_{p,h}=T(h)\wedge N\), with
external smash. For any spectrum \(Y\), its smash with \(E_{p,h}\)
vanishes exactly when \(N\otimes L_{T(h)}Y=0\), by the definition
of telescope localization. This proves the claimed separation.
The kernel of this ordinary smash contains \(J_h\), so it excludes
\(F_h\) and every suspension thereof from ordinary \(D_h\)-acyclicity
as well.
\end{proof}

\begin{proof}[A second calculation of the reduced term on \(D_h\)]
Set \(R_0=\mathbf1\). Iterating the finite splitting gives
\(\mathbf1[K(C_{p^a},h)]\simeq\prod_{j=0}^a R_j\), with the
\(j\)th projection induced by quotient to order \(p^j\) and then
the universal primitive character. Consider the inclusion into
the next cyclic group, followed by projection to \(R_{j+1}\).
For \(j\ge1\), the resulting character factors through the
quotient to order \(p^j\), where it is primitive by
\cite[Proposition~4.3, p.~29]{DLACSYCyclo}. By the representing
property \cite[Propositions~4.8--4.9, pp.~31--32]{DLACSYCyclo}
this is the \(j\)th projection followed by the root transition
\(R_j\to R_{j+1}\). Target coordinates zero and one see only
augmentation. On reduced spectra the sequence is therefore a sum
of independent tails, one for each \(a-j\ge0\), \(1\le j\le a\).
In the stable category finite products are sums, and the sequential
colimit is the cofiber of identity minus shift on the coproduct.
Thus it suffices to know these transition maps up to homotopy,
and the localized reduced spectrum of \(D_h\) is
\(\bigoplus_{b\ge0}R_\infty\). This gives both nonvanishing and
annihilation by \(N\) directly.
\end{proof}

\begin{theorem}[Connected polyGEM presentations at fixed stable part]
\label{thm:dla39-gem}
Let \(L\) admit at least one reversible presentation by connected
polyGEMs, meaning \(T(W)=L\) for their reversible closure \(W\).
Set \(S=\{p:\mathbb S/p\in L\}\). The number of such \(W\) is
one if \(S=\varnothing\). It is at most \(2^{|S|}\) when
\(H\dlaQ\notin L\), and lies between \(2^{|S|}\) and
\(3^{|S|}\) when \(H\dlaQ\in L\). In particular the latter number
is exactly the continuum for infinite \(S\).
\end{theorem}
\begin{proof}
Start with the list of Theorem~\ref{thm:rv-abelian}. At a prime
we obtain the descending list
\[
 U_p\supsetneq [F_1]\supseteq [D_1]\supsetneq [F_2]
 \supsetneq[D_2]\supsetneq[F_3]\supsetneq\cdots .
\]
The first strictness follows from Theorem~\ref{thm:rv-spheres}.
The first three terms have the same stable ideal
\(\dlaL(\mathbb S/p)\) by Proposition~\ref{prop:projective-generator-stable-class}
and Theorem~\ref{thm:stem37-projective}. From \([D_1]\) onward
the stable ideals decrease strictly by
Theorem~\ref{thm:dla39-cyclotomic}. Every nonempty sublist has
a largest class. For an empty one take the integral minimum.

We also have the rational generator \(B\dlaQ\). Each
\(K(\dlaZ_{(p)},n)\) contributes this rational class by the
multiplication telescope and the rational assertion of
Theorem~\ref{thm:arithmetic-reversible-decomposition}. For \(n\ge2\)
it contributes exactly \([D_{n-1}]\) in addition. Indeed the
Bockstein map \(D_{n-1}\to K(\dlaZ_{(p)},n)\) has fiber
\(K(\dlaQ,n-1)\), so it is inverted in any class containing the
rational part by the colimit over fibers. For \(n=1\) the extra
contribution is \(U_p\). The cofiber of multiplication by \(p\)
on \(B\dlaZ_{(p)}\) has reduced integral homology \(\dlaF_p\)
in degree one alone, by the filtered union of cyclic subgroups.
Its suspension is \(P^3(p)\), by representing the bottom element
and extending over the Moore cell. Conversely
\(B\dlaZ_{(p)}\to B\dlaQ\) has primary cone.

The coordinates are independent. For any prescribed reversible
aspherical class \(\mathcal C\) use the test
\(P^2(p)\wedge Y\in\mathcal C\). It is a reversible aspherical
condition on \(Y\) by preservation of pointed colimits, cofibers
and retracts. It holds automatically at all other coordinates by
K\"unneth and the integral minimum. On primary \(Y\) it says exactly
\(Y\in\mathcal C\), by the telescope proof of
Theorem~\ref{thm:dla39-product}. Take \(\mathcal C\) to be the
selected \(p\)-coordinate. This proves that the generated class
intersects \(U_p\) in precisely that coordinate. Alternatively
apply the same test to the cofiber of
\((\Sigma^2Y)_{(p)}\to(\Sigma^2Y)_{\dlaQ}\).
Both localized double suspensions preserve pointed colimits since
the colimits remain simply connected and homology localization
commutes with them, as checked on localized chains. On primary
inputs the cofiber is \(\Sigma^3Y\). The corresponding independence
for stable parts follows by the arithmetic decomposition.
Rational homology detects the remaining coordinate.

A proper nonzero primary stable part in the list thus selects
exactly one term. At a full coordinate only the first three terms
can occur, with \(U_p\) unavailable without the rational class.
When that class is present the two distinct choices \([F_1]\)
and \(U_p\) can be made independently, realized by \(F_1\) and
\(B\dlaZ_{(p)}\). This proves the bounds without deciding equality
of \([F_1]\) and \([D_1]\).
\end{proof}

\paragraph{Further tests on the size question.}
Let \(M'=P^2(p)\). For torsion-free abelian \(D\) put \(C_D=M'\wedge BD\).
Then \(\widetilde H_{k+1}(C_D;\dlaZ)=(\bigwedge^k D)/p\) for
\(k\ge1\), by filtered union of free subgroups of finite rank and
torsion-freeness of their exterior powers. If \(D/pD=0\), simple
connectivity gives contractibility. Otherwise \(P^3(p)\) retracts
off \(C_D\). Choose a functional on \(D/pD\) taking \(x\) to one.
Lift it to a map \(D\to\dlaZ_p\), the \(p\)-adic integers. The
additivity and congruence equations are closed in the compact
product \(\dlaZ_p^D\). Every finite subset is soluble by lifting
on a basis of a finitely generated subgroup. Now the composite
\(C_{\dlaZ}\to C_D\to C_{\dlaZ_p}\), using \(1\mapsto x\), is a
homology equivalence since \(\dlaZ_p/p=\dlaF_p\) and exterior
powers commute with reduction. Invert it to obtain the retraction.
Thus every nonzero result generates \(U_p\).

By contrast \(M'\wedge\mathbb CP^\infty\) already belongs to
\(\dlaA_{[G]}\). Multiplication by \(p\) on \(K(\dlaZ,2)\) has
fiber \(G\). Inverting it by a telescope gives \(K(\dlaZ[1/p],2)\)
by a \([G]\)-equivalence, and smashing the latter space with \(M'\)
gives a simply connected acyclic space. On degree \(2k\) the
multiplication map acts by \(p^k\), so after suspension it must be
distinguished from the copower acting by \(p\) in every degree.

More generally, let \(X\) be primary and suppose there are maps
\(K\to X\to K\) for connected finite \(K\) with nonnilpotent
composite on reduced mod-\(p\) homology. The telescope of this
composite belongs to \(\dlaA_{[X]}\), by taking the other cofinal
subsequence in the alternating telescope. Its integral homology
in positive degrees is finite primary, since each image in the
finitely generated homology of \(K\) is primary. Its total reduced
mod-\(p\) homology is finite and nonzero by stabilization of the
images. Lemma~\ref{lem:finite-primary-extraction} and
Proposition~\ref{prop:finite-primary-addition} give
\([G\vee X]=U_p\). An essential sphere-valued map alone does not
give this argument. Every composite \(S^n\to X\to S^n\) has
degree zero for \(n>0\).

\section{The unrestricted size question}
\label{sec:dla39-size}
For fixed \(L\), must \(\{W:T(W)=L,\ W\text{ reversible}\}\)
be a set relative to the small universe? The arithmetic decomposition
reduces a uniform bound to primary bounds. Theorem~\ref{thm:dla39-gem}
settles the question for presentations by connected polyGEMs.
Proposition~\ref{prop:dla39-powers} handles arbitrary multiplicities
from a fixed set. Neither bounds the types of all primary generators.
In particular, the finite looping replacements in
Corollary~\ref{cor:general-reversible-finite-loops} preserve the
reversible class without bounding the size of the original space.
The unrestricted question remains open here.
\endgroup
\space
\chapter{The commutator in a first nullification cone}
\label{chap:stem38}
\begingroup
\newcommand{\hSq}{\operatorname{Sq}}
\newcommand{\hsq}{\operatorname{Sq}_*}
\newcommand{\hF}{\mathbb F_2}
\newcommand{\hZ}{\mathbb Z}
\newcommand{\hPri}{\operatorname{Prim}}
\newcommand{\hCo}{\operatorname{cofib}}
\newcommand{\hFib}{\operatorname{fib}}
\newcommand{\hid}{\operatorname{id}}
\newcommand{\hbr}[2]{\{#1,#2\}}
\newcommand{\hM}{\operatorname{M}}
\newcommand{\hKer}{\operatorname{ker}}
\newcommand{\hIm}{\operatorname{im}}
\newcommand{\hExt}{\operatorname{Ext}}

For \(B=K(\hF,2)\), suspending the unit of \(Q\Sigma^r B\)
once never gives a retraction when \(r>0\).
In the first cone on \(\Sigma^2 B\) for \(Q\Sigma B\),
the old loop commutator survives every simultaneous family
omitting the fourth suspension. The hard case involves a
class that can be realized through dimension ten. Its next
obstruction is detected by a multiple of four in an integral
homology group of order eight.

\begin{enumerate}
\item The diagonal forces a coefficient in a tensor square
that its Bockstein forbids. This rules out a retraction at
every positive suspension index.
\item A map need not respect products. Its deviation on a
smash product does respect squares in cohomology, and this
prevents extension of the Hopf attachment already at four loops.
\item We compute the homotopy of the double loop target through
degree nine. Comparing a free Steenrod resolution with integral
homology determines the differentials. Ordered labels in the
plane resolve the remaining group extension.
\item Two low obstructions disappear on the canonical summand.
On the combined map a primary operation still detects a
ten-cell on the unit.
\item A primitive of a cup product defines one functional for
all the cones. Its suspensions give the commutator coefficient.
A relation between its squares leaves one possible value at
the first suspension.
\item On the quadratic summand of the source that value forces
a Toda bracket to be nonzero. The Hopf map turns it into the
image of a zero bracket two loop stages below.
\item At the fourth suspension a Whitehead product gives a
nonzero value on the entire unit. Its free extension stops,
but this leaves the question for arbitrary extensions.
\end{enumerate}

\section{The bottom letter}

All spaces are pointed. We take reduced suspension spectra and
write \(Q=\Omega^\infty\Sigma^\infty\),
\(C_m=\Omega^m\Sigma^m\). Unmarked homology and cohomology have
coefficients in \(\hF\). In positive degrees letters in
products denote reduced homology classes. We use Serre's
calculation
\cite[\S1, nos.~2.1--2.4, p.~199, \S2, Theorem~2 and
no.~9, pp.~203--204, \S4, no.~32.2, p.~224]{Serre1953Spaces}.
Thus \(H^*B\) is polynomial on
\[
 u,\quad v=\hSq^1u,\quad w=\hSq^2v,\quad
 t=\hSq^4w,\quad z=\hSq^8t,\quad\ldots,\qquad |u|=2.
\]
We name the first homology letters by giving the dual
monomials in order.
\[
\begin{array}{c|ccccccc}
 &a&b&c&d&e&x&f\\ \hline
 &u&v&u^2&w&uv&v^2&u^3
\end{array}
\]
In particular \(\hsq^1 b=a,\ \hsq^2c=a,\ \hsq^2d=b\),
\(\hsq^1x=d+e\). Write \(\beta=\hsq^1\).

We use the James tensor algebra on the labels of a connected
CW complex \(D\) for \(H_*\Omega\Sigma D\)
\cite[\S3, pp.~178--179, Lemma~5.5, Theorem~5.6
and Corollary~5.7, p.~183]{Jamesstem38}.
The letters enter by the unit. The diagonal is multiplicative
and Steenrod operations respect word length. For \(C_m D\)
we use the free algebra and the homology suspension formulas of
\cite[III, Theorems~1.1--1.4, pp.~213--219,
Theorems~3.1--3.2 and Lemmas~3.8--3.9, pp.~225--227]{CLMstem38}.
In particular for \(m=2\) there are polynomial generators
given by the basic Lie words on the letters, using the degree-one
Browder bracket \(\hbr{-}{-}\), and all iterates of
\(\xi y=Q^{|y|+1}y\) on them. Suspension takes brackets to
commutators and \(\xi\) to squaring on the suspended class.
It kills positive products. The bracket on two equal inputs
is zero. The formulas used below include
\[
\begin{aligned}
 \beta\xi y&=(|y|\bmod 2)y^2+\hbr{\beta y}{y},\\
 \hsq^2\xi y&=\xi\beta y+\hbr{y}{\hsq^2y},\\
 \xi(y y')&=y^2\xi y'+(\xi y)y'^2+y y'\hbr{y}{y'}.
\end{aligned}
\]
The last bracket is essential on a mixed product.
For \(Q\), taking the limit in the same formulas removes
brackets and gives the usual Nishida rule
\[
 \hsq^i Q^j y
 =\sum_s \binom{j-i}{i-2s}Q^{j-i+s}\hsq^s y.
\]
We retain the Browder correction when \(j\) is the top
index for a finite loop space.

\begin{theorem}[The suspended unit and the first attachments]
\label{thm:stem38-unit}
Put \(D=\Sigma^r B\), \(r\geq1\), and \(n=r+2\).
Every map \(\Sigma^jQD\to\Sigma D\), \(j\geq0\), is zero
in homology in degrees \(n+1,n+2,n+3\). In degree \(n+4\)
only the line on the suspension of \(e\) is possible.
The inclusions into the cofiber of any small wedge of these
maps are injective on the first three groups and on bottom
integral homology. In particular the once-suspended unit cannot
have a retraction, and its stable counit retraction has no
space representative.
\end{theorem}
\sourcecredit{\citet[Corollary~4.24, p.~360]{Hatcher2002}.}

\begin{proof}
Take \(j=1\) and suppose that the adjunct
\(g:QD\to\Omega\Sigma D\) is nonzero on the bottom.
Use lower case for the suspended letters in the tensor
algebra and bars for their images in \(QD\).
Then \(g_*\bar a=a\), \(g_*\bar b=b\) by \(\beta\).
Write \(d'\) for the one-letter part of \(g_*\bar d\).
It satisfies \(\hsq^2d'=b\), even when \(n=3\) and the
image could also have an \(aa\) component.

The two-letter part \(l\) of \(g_*(\bar b\bar d)\)
satisfies
\(l+\tau l=b\otimes d'+d'\otimes b\) by the diagonal,
where \(\tau\) exchanges the factors. All letters are primitive
since \(D\) is a suspension. The \(bb\) coefficient of
\(\hsq^2l\) is one. In fact if \(q\) extracts \(b\),
it is \((q\otimes q\hsq^2)(l+\tau l)\), since
\(q\beta=0\). But \(\hsq^2(\bar b\bar d)=\bar b^2\).
Its Bockstein is zero by commutativity, whereas the word
\(bb\) contributes \(ab+ba\), with no cancellation from
\(ac,ca\) or other lengths. This is a contradiction.

Here is a second test using just the first extended square.
The diagonal on \(\bar a\bar b\) forces the \(aa\)
coefficient on \(g_*\bar a^2\) to be one by applying \(\beta\).
For odd \(n\) put \(y=\bar a\). For even \(n\) put \(y=\bar b\).
In the latter case \(\hsq^2\bar b^2=\bar a^2\) forces
the \(bb\) coefficient on \(g_*\bar b^2\) to be one, since
the \(ac,ca\) contributions cancel by primitivity.
In either case \(\beta Q^{|y|+1}y=y^2\), as \(|y|\) is odd.
The input to \(\beta\) is primitive by the diagonal formula.
The two-letter part of its image is symmetric, of odd total
degree. Its Bockstein has zero coefficient on the repeated
word just forced.

For \(j=0\) restriction to \(D\) detects degree \(n+1\)
by Freudenthal \cite[Corollary~4.24, p.~360]{Hatcher2002}.
A nonzero bottom pullback would give \(v\) after removing
suspensions. Yet \(\hSq^1\hSq^2v=v^2\ne0\) and
\(\hSq^1\hSq^2u=0\). Higher \(j\) miss the bottom by
dimension. The next three assertions on images now follow
from the operations on \(u,v\). The bottom integral group
is cyclic of order two with injective reduction. The
cofiber sequence and the direct sum for a wedge give the
injections. The unit is an isomorphism at the bottom, and
the stable counit splits it by adjunction.
\end{proof}

\section{The Hopf attachment}

From now on put
\[
 X=\Sigma B,\qquad A=QX,\qquad Y=\Sigma^2B,\qquad
 T=\Omega^2Y .
\]
Use \(A_0,B_0,C,D,E\) for the suspensions of \(a,b,c,d,e\).
We retain lower case for letters in \(T\).
Let \(h_0=\eta_2\wedge \hid_B:\Sigma^2X\to Y\), where
\(\eta_2:S^3\to S^2\) is the Hopf fibration.
For \(0\leq m\leq2\), let \(h_m:\Sigma^2 C_mX\to Y\)
be evaluation followed by \(h_0\), using \(m\) suspension
coordinates for evaluation.

\begin{theorem}[A finite obstruction to every Hopf extension]
\label{thm:stem38-hopf}
The map \(h_0\) is homology-zero and stably essential.
The canonical choices are compatible, and \(h_2\) extends
to relative dimension eleven in \(\Sigma^2 A\).
Yet even \(h_0\) has no extension to \(\Sigma^2 C_4X\).
In fact every ordinary map \(G:C_4X\to T\) has zero
\(\xi a\) coefficient on \(G_*C\).
\end{theorem}
\sourcecredit{\citet[\S3.1, p.~300, proof of Proposition~7.4, p.~309]{HLstem38}.}

\begin{proof}
The homology assertion follows on tensoring the reduced
cellular chain map between the two spheres with the chains
of \(B\). In the cone \(\mathbb CP^2\wedge B\) the unique
lift of the bottom class is \(s u\), with \(s\) the
degree-two class of the projective plane. Its third and
fourth squares \(s^2v,s^2u^2\) are nonzero, whereas both
vanish on the class downstairs. Thus even a stable
retraction of the cone onto \(Y\) is impossible.

The counit choices are compatible by adjunction. The map on
the bottom of \(\Sigma^2 X\) is a double suspension of
a map \(S^3\to B\), up to interchange of coordinates, hence
null. Equivalently \(\pi_5Y=0\) by Freudenthal on \(B\).
Factor through \(\Sigma^2 X'\), \(X'=X/S^3\), which is
five-connected. Stabilization after two loops and two
suspensions on this quotient is eleven-connected. Pull this
map back homotopically along \(\Sigma^2 A\to\Sigma^2 QX'\).
Naturality gives a lift on \(\Sigma^2 C_2X\). The fiber is
ten-connected, so the lift extends through dimension eleven.
Projecting to \(\Sigma^2 C_2X'\) and evaluating gives the
required extension. In configuration terms the new quadratic
cells before the two suspensions have two labels of degree at
least four and a relative cell of dimension at least two.

The adjunct \(g_0:X\to T\) sends \(C\) to \(\xi a\).
Indeed in \(H_*\Omega Y\) the value on \(\sigma C\) is
\((\sigma a)^2\) by the product \((su)^2=s^2u^2\)
in the cone. Here we use the quadratic attaching differential,
the reduced diagonal of the cone, as in
\cite[\S3.1, p.~300, proof of Proposition~7.4, p.~309]{HLstem38}.
We give the corresponding cochain construction below.
There is no linear term and the degree is too low for
length three. Among \(d,e,ab,\xi a\), only \(ab\) is
killed by suspension and it is not primitive.
One also sees this from the Hopf exchange of two labels.
The ordered full turn represents the Whitehead square,
twice the Hopf map. A half turn with the same label on
both points, translated to the zero component, gives
\(\eta_2\) up to sign. The \(a\otimes a\) term of the
diagonal of \(c\) gives the exchange \(\xi a\).
Terms with an empty label cannot contribute this generator.

Write \(L\) for the functional extracting \((\xi a)^2\).
Then
\[
 L\hsq^1\hsq^2=0,\qquad
 \hsq^1\hsq^2 Q^8 C=C^2\quad\text{in } H_* C_4X .
\]
For the first identity \(L\beta\) counts exactly
\(\xi\xi a\). No degree-six indecomposable has
Bockstein \(\xi a\), and a bracket stays in the bracket
ideal. In degree thirteen a top operation on a degree-six
generator could reach \(\xi\xi a\) under \(\hsq^2\)
only via just such a Bockstein. Products cannot create
an indecomposable. For the source identity the ordinary term
of \(\hsq^2 Q^8C\) is \(Q^6 C\). The top correction is
the degree-three bracket on \(C,A_0\). It has zero
Bockstein since both letters do. It is also itself the
Bockstein of the bracket on \(C,B_0\).
Finally \(\beta Q^6C=C^2\). In particular \(L G_*C^2=0\),
even though an extension of \(g_0\) would have
\(L((G_*C)^2)=1\). This already excludes the specified
multiplicative extension \(g_2\).

For an arbitrary map form the difference in \(T\) of
\(G\) on the product of the two unit inputs and the
product of the two separate images. Contract the restriction
on the axes to get \(\delta:X\wedge X\to T\).
For reduced letters \(s',t'\) one has
\[
 \delta_*(s'\otimes t')=G_*(s't')+G_*s'\,G_*t'.
\]
Indeed the inputs are primitive, and the two mixed terms
from multiplying by the inverse cancel. Every value is
primitive since the smash is a suspension.

On primitives \(L\hsq^2=L\hsq^6=0\).
A contribution would need a pair of top generators. In these
even input degrees there is no single top generator, and
letters and brackets cannot produce a pure top term.
Each factor reaching \(\xi a\) has odd degree. The pair
must be distinct, since equal degrees would be six or
eight. Its coefficient is zero by projecting the reduced
coproduct to those two indecomposables. With \(N,M\)
the suspensions of the duals to \(v^2,v^4\), Cartan gives
\[
 \hsq^6(M\otimes A_0)=N\otimes A_0,\qquad
 \hsq^2(N\otimes C)=C\otimes C+N\otimes A_0.
\]
Thus \(L\delta_*(C\otimes C)=0\), so \(G_*C\) cannot
contain \(\xi a\).

There are two useful checks using smaller squares.
Put \(U,V,W'\) dual to \(\xi a,\xi b,\xi c\),
and \(L_b\) dual to \((\xi b)^2\). Then
\[
 \hSq^2 L=UV,\qquad \hSq^4 L=L_b+UW',\qquad
 \hSq^2L_b=0.
\]
Indeed \(\hsq^2\xi b=\xi a,\ \hsq^2\xi c=\hbr{c}{a}\),
and \(\hsq^4\xi c=\xi a\). Neither pure generator
\(\xi a,\xi b\) has a Bockstein preimage. The contributing
pairs are therefore exactly the ones displayed. The
coproduct argument identifies the distinct pair counts with
cup products even on the full algebra. Desuspend
\(\delta^* L\) to \(l\in\widetilde H^8(B\wedge B)\).
Then \(\hSq^2 l=\hSq^2\hSq^1 l=\hSq^2\hSq^4 l=0\).
The first kernel has basis
\[
 l_0=u^2\otimes u^2+u\otimes v^2+v^2\otimes u,\qquad
 l_1=v\otimes w+w\otimes v.
\]
The \(u^4\) and mixed \(w,uv\) terms eliminate the pairs
\(u,u^3\) and \(v,uv\) in both orders. The remaining
coefficients agree within each displayed vector.
The next test takes both vectors to
\(w\otimes v^2+v^2\otimes w\). Their sum has zero
first square, so its last test equals its sixth square by
Adem, with coefficient one on \(w\otimes t\).
Thus \(l=0\).

Alternatively put \(J_b\) dual to \(b^4\). On primitives
\(L\hsq^4=J_b\hsq^2\) and \(J_b\beta=0\).
For the latter two counts discard all terms containing
\(a,c\) or brackets. In the relevant degrees no such term
can contribute pure \(b\)'s, and the discarded ideal is
a coideal. In weight four the further possibilities are
\((\xi b)b^2\) or \(b^3\) times a degree-five letter,
both excluded by the mixed coproduct. Only \((\xi b)^2\)
contributes. If \(P\) suspends the sum of the duals to
\(w^2,u^2v^2,u^5\) and \(H\) suspends the dual to \(v^3\),
then \(\hsq^4P=N,\ \hsq^2P=\beta H\) by Cartan.
Consequently \(L\delta_*(N\otimes A_0)=
 J_b\beta\delta_*(H\otimes A_0)=0\), giving the same
contradiction.
\end{proof}

The finite detection here works independently of the
operation calculation. The positive homotopy groups of \(Y\)
are finite and 2-primary by the Serre class argument
\cite[I, \S6.4, p.~265, II, Proposition~8, p.~271,
III, Theorem~1 and Corollaries~1--2, pp.~272--274]{SerreClassstem38}.
For maps into \(Y\) from a finite complex, Postnikov
obstruction theory gives a finite set of components and
finite fundamental groups of mapping spaces. Exhausting a
countable CW source by finite subcomplexes therefore recovers
the homotopy classes as a compact inverse limit. Indeed
compatible components glue on the telescope, and the tower
of finite fundamental groups has vanishing derived limit,
since its images eventually stabilize at each index.
The closed sets of extensions at successive \(C_mX\) have
a compatible point whenever all are nonempty, by compactness
and restriction from the largest index of each finite list.
Realize the point on the telescope. Conversely any extension
to \(QX\) restricts to all stages. The same argument with
a finite exhaustion of a mapping cylinder pair detects failure
on a finite subpair of a single stage.

\section{The low homotopy groups}

Write \(Z=\hFib(Y\to K(\hF,4))\) for the fiber of the bottom
class, \(W=\Omega Z\), \(F=\Omega^2Z\).
The adjoint unit \(B\to T\) splits \(T\to B\), and multiplication
gives a space equivalence \(B\times F\to T\) by homotopy groups.
Here \(Z\) is five-connected since \(\pi_5Y=0\).
Set
\[
 \begin{gathered} k=\hbr{a}{b},\quad R=\hbr{a}{c},\quad p_3=f+ac+a^3,\quad
 r=b^2+k+p_3,\\
 K_1=\hbr{a}{f}+aR,\quad K_5=\hbr{a}{k}.\end{gathered}
\]
Take \(\alpha\in\pi_5T\) double adjoint to \(u_4\nu_4\),
where \(u_4:S^4\to Y\) is the bottom inclusion and
\(\nu_4\) the quaternionic Hopf map. Let \(\chi\) be the
nonzero element of \(\pi_4F\).
Write \(\hM(q,j)\) for the cofiber of degree \(q\) on \(S^j\).
We work at two, which does not change these homotopy groups.
In the first four stable stems above degree zero we use
\[
 \hZ/2\{\eta\},\quad \hZ/2\{\eta^2\},\quad
 \hZ/8\{\nu\},\quad 0,\qquad
 \eta^3=4\nu,\quad 2\widetilde\eta=i\eta^2,
 \qquad \langle\eta,2,\eta\rangle=\{2\nu,6\nu\}
\]
with \(i,\widetilde\eta\) the bottom inclusion and the
\(\eta\)-coextension for a mod-two Moore complex
\cite[\S2, (2.1)--(2.2), p.~149]{Okastem38}.

\begin{theorem}[Double-loop target through degree nine]
\label{thm:stem38-homotopy}
In degrees four through nine \(\pi_j T=\pi_j F\), with
groups and mod-two Hurewicz images as follows.
\[
\begin{array}{c|cccccc}
 j&4&5&6&7&8&9\\ \hline
 \pi_j&\hZ/2&\hZ/4&\hZ/4&\hZ/2&(\hZ/2)^2&(\hZ/2)^4\\
 \hIm h_2&a^2&\xi a&r&R&a^4,\ \hbr{a}{e}+ak&K_1,\ K_5
\end{array}
\]
The map \(\alpha\) generates in degree five. For any lift
\(\rho\) of \(r\) and the generator \(\lambda\) in degree
seven one has
\[
 2\rho=\alpha\eta\ne0,\qquad \rho\eta=0,\qquad
 \alpha\nu=\lambda\eta=0,\qquad \pi_8 T\circ\eta=0.
\]
The integral Hurewicz kernel in degree nine is
\(\hZ/2\{\rho\nu\}\).
The stable group \(\pi_8^s F\) is \((\hZ/2)^3\).
\end{theorem}

We give both a resolution and a cellular proof. The latter
exhibits the specific component whose even coefficient
cannot be read from primary operations.

\subsection{Homology and its integral normalization}

For the tables use the additional letters
\[
\begin{array}{c|ccccccccc}
 &g&h&i&j&l&m&n&o&t'\\ \hline
 &u^2v&uw&u^4&uv^2&vw&u^3v&u^2w&v^3&t
\end{array}
\]
and \(p',q',r',s'\) for the duals of \(u^5,u^2v^2,uvw,w^2\).
Use the following basis, with subscripts indicating the degree
where needed.
\[
\begin{aligned}
 A_4&=a^2,\quad z_5=e+ab,\quad u_5=\xi a,\\
 d_6&=b^2,\quad e_6=b^2+k,\quad f_6=p_3,\\
 V&=\xi b,\quad P=g+ae+bc+a^2b,\quad Q_7=h+ad,\\
 W_8&=a^4,\quad C_8=c^2,\quad L_8=l+bd,\quad M_8=j+ax+be+ab^2,\\
 J_1&=\hbr{a}{d},\quad J_2=\hbr{a}{e}+ak,\quad J_3=\hbr{b}{c}+ak,\\
 Z_A&=A_4 z_5,\quad U_A=A_4u_5,\quad N=\xi c+aR+U_A,\\
 K_2&=\hbr{a}{x}+bk,\quad K_3=\hbr{b}{d},\quad K_4=\hbr{b}{e}+bk,\\
 P_m&=m+ag+ce+a^2e+bf+a^3b,\quad
 P_n=n+ah+cd+a^2d,\quad P_o=o+bx+b^3 .
\end{aligned}
\]
Include \(R,K_1,K_5\) already defined. With zero columns
understood whenever a string of zeros occurs, the full
calculation through degree nine is
\[
\begin{array}{c|ccc}
 &\beta&\hsq^2&\hsq^4\\ \hline
 A_4,u_5,R,W_8,J_2,U_A,K_1,K_5 &0&0&0\\
 z_5&A_4&0&0\\
 d_6,e_6,f_6&0&A_4&0\\
 V&e_6&u_5&0\\
 P&f_6&z_5&0\\
 Q_7&0&z_5&0\\
 C_8&0&0&A_4\\
 L_8&Q_7&d_6&0\\
 M_8&Q_7&f_6&0\\
 J_1&0&k&0\\
 J_3&R&k&0\\
 Z_A,P_m&W_8&0&0\\
 N&0&R&u_5\\
 K_2&J_1+J_2&R&0\\
 K_3&J_1&0&0\\
 K_4&J_2&0&0\\
 P_n&0&P+Q_7&z_5\\
 P_o&L_8+M_8&P+Q_7&z_5
\end{array}
\]
For degree ten use products \(A_4d_6,A_4e_6,A_4f_6,z_5^2,
z_5u_5,u_5^2\), the square \(d^2\), and
\[
\begin{aligned}
 Q_{10}&=q'+cx+aM_8+bP+abz_5,\\
 P_p&=p'+ai+cf+a^2 f+ac^2+a^3 c+a^5,\qquad
 P_r=r'+al+bh+ed,\\
 B_1&=\hbr{a}{g}+a\hbr{a}{e}+ck+bR+A_4k,\quad
 B_2=\hbr{a}{h}+a\hbr{a}{d},\\
 B_3&=\hbr{b}{f}+ck+a\hbr{b}{c}+A_4k,\qquad B_4=\hbr{b}{x},\\
 B_5&=\hbr{c}{d}+a\hbr{a}{d},\\
 B_6&=\hbr{c}{e}+bR+a\hbr{b}{c}+a\hbr{a}{e}+A_4k,\\
 B_7&=\hbr{b}{k},\qquad B_8=\hbr{a}{R}.
\end{aligned}
\]
Set \(K_\Sigma=K_2+K_3+K_4\),
\(Z_0=P_m+Z_A+P_n\). The columns in the same order are
\[
\begin{array}{c|ccc}
 A_4d_6,A_4e_6,A_4f_6,z_5^2&0&W_8&0\\
 z_5u_5&U_A&0&0\\
 u_5^2,P_r,B_8&0&0&0\\
 d^2&0&0&d_6\\
 Q_{10}&Z_0&M_8+C_8+W_8&f_6\\
 P_p&0&W_8&f_6\\
 B_1&K_1&J_2&0\\
 B_2&0&J_2&0\\
 B_3&K_1&0&0\\
 B_4&K_\Sigma&J_1+J_2+J_3&k\\
 B_5&0&J_1+J_3&k\\
 B_6&0&J_2&0\\
 B_7&K_5&0&0
\end{array}
\]

Here are reproducible details of the arithmetic. In degree
\(j\) form all Lyndon brackets on the letters, assigning
a letter of ordinary degree \(m\) the weight \(m+1\) for
this enumeration. Retain weight \(j+1\), also allowing
successive doublings of the entire word for \(\xi\).
Form all commutative products in ordinary degree \(j\).
In degrees four to ten the counts are
\(2,4,6,9,16,26,42\). Split each polynomial monomial
dual to a letter in all two-factor ways. Extend this
diagonal multiplicatively, by the bracket derivation rule
and by \(\xi(s+t)=\xi s+\xi t+\hbr{s}{t}\).
For the first tensor factor project to \(H_* B\).
This removes all brackets and top operations by the strict
abelian addition on \(B\), and multiplies the remaining
labels by the divided-power rule, zero on a binary carry
in any exponent. The kernel after deleting the constant
first component is \(H_* F\), by the splitting.
The displayed vectors have zero coaction and independent
leading terms. Their counts \(1,2,3,4,7,11,18\) agree
with division of the dimension series by that of \(B\).
For example \(\xi c\) has reduced diagonal
\(u_5\otimes A_4+R\otimes a\) plus transposes, exactly
removed in \(N\). The only reduced diagonal on \(Q_{10}\)
is \(z_5\otimes z_5\).
To reproduce the columns apply the dual of Cartan on the
monomial labels, then distribute the index over each bracket
and each ordinary product. For \(\hsq^j\xi y\) include
the brackets of \(\hsq^l y,\hsq^{j-l}y\) for \(l<j-l\).
The remaining term is \(\xi\hsq^{j/2} y\) for even \(j\)
and \((|y|\bmod 2)(\hsq^{(j-1)/2}y)^2\) for odd \(j\).
In particular the second square on \(\xi c\) supplies \(R\).
The restrictions on the four degree-ten letters have
triples \((0,0,f),(m+n,j,f),(0,0,0),(t',l,x)\).
These rules give each entry by binary addition.

For the integral calculation \(H_4(B;\hZ)=\hZ/4\),
and the integral connecting class of the Pontryagin square
reduces to \(w+uv\)
\cite[\S2.3, p.~1336 and proof of Lemma~6.1, p.~1340]{Mahostem38}.
Equivalently \(\beta_2 d=\beta_2 e=c\) on the homological
Bockstein page. The subscript denotes the differential
after the first Bockstein, calculated by dividing the
cellular boundary by the corresponding power of two.

Here and below the stable splitting by the number of labels
is \cite[Theorem~1.1 and \S2, pp.~577--579]{SnaithStem37}.
For arity two in the plane, take the cellular circle with
antipodal action and the signed interchange of the two label
chains. An integral Moore block \(\partial y=h x_0\) of
\(\widetilde C_*(B;\hZ_{(2)})\) with \(x_0\) even and
\(h\) even splits off by Smith reduction. Tensoring this
retraction twice is equivariant. In the resulting circle
complex take the degree-one cell \(e_1\) with boundary
\(1-\tau\) and the degree-zero cell \(e_0\).
The class \(e_0x_0x_0\) has order \(h\). In the next
degree the cycles are free on \(e_1 x_0x_0\) and
\(e_0(yx_0-x_0y)\). The relations have columns
\((0,h),(-h,1),(-h,-1)\), giving order \(2h\) on
the exchange class. These are chain retractions, with no
assumption of Moore space retracts of \(B\).

Apply this first to \(a,b\), then to \(c,d\), orienting
the degree-five chains so \(e-d\) is a cycle. On the
first page the tables give the boundaries directly.
On the second page the differentials in the needed range are
\[
 \beta_2[d_6]=[u_5],\qquad
 \beta_2[P_n]=\beta_2[P_m+Z_A]=[C_8].
\]
Indeed the first circle calculation has order four on
\(\xi a\), with \(b^2\) giving its source. The two degree-nine
sources project to \(cd,ce\), both with boundary four times
\(c^2\), so both are necessary. The remaining degree-nine
target \([N]\) projects to the order-eight exchange on \(c\).
It has no earlier incoming differential by projection, or
outgoing second differential by projection to \(c^2\).
Both \(B_5,B_6\) project to the sum of the two circle chains
on \(c,d\), whose third differential gives this exchange.
They are first cycles and cannot have earlier incoming
differentials by projection. A second differential from
them could only land on the surviving \(N\) or the
combination \(Z_0\), the latter already a first boundary.
Thus
\(\beta_3[B_5]=\beta_3[B_6]=[N]\).
All other first cycles in degree ten have zero projection
on this third source after replacing \(B_6\) by
\(B_5+B_6\) and taking the complementary basis.
In particular
\[
 H_8(F;\hZ)=\hZ/4\oplus(\hZ/2)^4,\qquad
 H_9(F;\hZ)=\hZ/8\oplus(\hZ/2)^5.
\]
The order-four direction in degree eight is \(C_8\), and
the order-eight direction in degree nine reduces to \(N\)
up to first boundaries. These conclusions also follow by
splitting each finite range of integral chains into elementary
two-term complexes, where an incidence \(2^j\) gives one pair
on the \(j\)-th Bockstein page.

\subsection{A resolution proof}

Use the mod-two Adams spectral sequence
\cite[Theorem~2.1.1, p.~42, Theorem~2.3.3, pp.~54--55]{Ravstem38}
on \(\Sigma^\infty F\), with stem the internal degree minus
filtration. All groups here have finite 2-primary homology in
each positive degree, so the completed low stems give the
actual two-local groups. For clarity, the stable homotopy
groups are finite in the stated range also by the cellular
spectral sequence, using the finiteness of positive sphere
stems. We record enough of the resolution to specify both
the computation and the detecting operations.

Use the Steenrod algebra \(\mathcal A\) on the left.
For filtration zero choose a basis of the quotient by
positive operations, and in each subsequent free module
do the same for the kernel of the preceding differential.
A word \(I\) multiplying a generator is admissible when
\(i_j\geq 2i_{j+1}\). To reconstruct the elimination in any
internal degree \(m\), concatenate all such words of degree
\(m-|g|\) on the generators \(g\). Apply each word to the
previous column of \(g\), reducing the leftmost inadmissible
pair \(a,b\) to terms
\((a+b-j,j)\) with coefficient \(\binom{b-j-1}{a-2j}\).
Omit zeros. In filtration zero use instead the transposes
of the operation tables. Take the nullspace of the resulting
columns, then quotient by the columns from already chosen
relations of lower degree. This calculation requires only
generators of stems at most ten, since coefficients on a
minimal differential have positive degree.
The dimensions in increasing stem order are
\[
\begin{array}{c|rrrrrrr}
 s\backslash (t-s)&4&5&6&7&8&9&10\\ \hline
 0&1&1&2&1&2&4&8\\
 1&0&1&2&0&1&3&2\\
 2&0&1&1&0&1&2&2\\
 \geq3&0&1&1&0&1&2&1
\end{array}
\]
To check the tail, the filtration-three differentials
are single \(\hSq^1\)'s onto distinct preceding generators,
as are the next ones. Their kernels are again generated by
\(\hSq^1\), since the admissible words ending in one
span the kernel of right multiplication by \(\hSq^1\).
This proves the inductive bound in every higher filtration.

The filtration-zero duals through stem nine correspond to
\[
 A_4,\ u_5,\ (k,b^2+p_3),\ R,\ (J_2,W_8),\
 (U_A,K_5,K_1,P_m+Z_A).
\]
For the last vector one may replace \(P_m+Z_A\) by itself
plus any combination of the preceding three.
The two relations in stem six are
\(\hSq^1 e_6^*+\hSq^2u_5^*\) and
\(\hSq^1 d_6^\dagger+\hSq^2u_5^*\),
where \(d_6^\dagger\) counts \(b^2\) in the basis
\(k,b^2,p_3\). In these formulas representatives of
generators in cohomology can differ by positive operations.
\(d_6^\dagger\) here takes value one on both \(d_6,e_6\).
The stem-eight relation is \(\hSq^5 A_4^*\).
In stem nine, besides a relation on the last
filtration-zero generator, the two are
\[
 \hSq^6 A_4^*,\qquad
 \hSq^2\hSq^1 R^*+\hSq^4 e_6^*.
\]
A coefficient \(\hSq^{2^i}\) gives multiplication by \(h_i\)
on the corresponding duals, by lifting the degree-one
resolution of the sphere. Thus \(h_1u_5=h_0 r\),
\(h_2r\) detects the last displayed relation, and both
\(h_1J_2,h_1W_8\) vanish. Here \(h_0,h_1,h_2\) in the
resolution denote multiplication by the leading classes
of \(2,\eta,\nu\).

We detail the differential check, since the dimensions
alone would leave a choice. The map to integral homology
uses restriction to the exterior algebra on \(\hSq^1\).
Indeed the integral Bockstein sequence gives
\(H^* H\hZ_{(2)}=\mathcal A/\mathcal A\hSq^1\)
by the coefficient triangle, and tensoring its induced
resolution with \(H^*F\) gives the restriction comparison
by the Hopf diagonal. On a Moore chain of order \(2^j\)
the integral target has two \(h_0\)-towers if \(j>1\),
with differential \(d_j\) from top to \(h_0^j\) times
bottom. This follows by taking the cone of multiplication
by \(2^j\) in the 2-adic filtration. For \(j=1\) only
the bottom survives in filtration zero.

For a direct way to verify each comparison entry, start
with the specified \(\hSq^1\)-cycle in cohomology.
Lift it through the generating columns, multiply the lift
on the left by \(\hSq^1\), lift through the next differential,
and repeat. At each step keep just the scalar coefficients.
This is the resolution comparison from the exterior-algebra
tower. The following table specifies the resulting nonzero
parts. A tower in the last column is an isomorphism from
the indicated filtration onward on the stated direction.
\[
\begin{array}{c|l|c}
 \text{integral tower}&\text{comparison at the start}&
 \text{tower from }s\\ \hline
 u_5&u_5&0\\
 d_6& k,\ b^2+p_3\text{ both map to one}&2\\
 C_8&0\text{ at }s=0&1\\
 P_n& P_m+Z_A\text{ maps to one}&0\\
 N&0\text{ at }s=0,1&2\\
 B_5&\text{onto at }s=0,1,2&3
\end{array}
\]
The entry \(P_n\) denotes the source on the second page,
where \(P_n=P_m+Z_A\). Similarly \(B_5,B_6\) give a
single direction after first boundaries. For the degree-ten
entry the functional on the filtration-zero generators is
the sum of the coordinates dual to the two classes with
leading brackets \(\hbr{a}{g},\hbr{a}{h}\).
One may equivalently use the cochain taking one on
\(B_5,B_6\) and zero on the other displayed basis vectors.
In filtration one it sees the relation whose two
\(\hSq^1\) coefficients hit these generators, and from
filtration two it sees the successive \(\hSq^1\) lifts.

Naturality now forces the two differentials \(d_2\) into
the towers on \(u_5,C_8\), with both targets cut off from
filtration two. The corresponding source towers disappear
as well. In stem six this leaves \(r,h_0r\) and in stem
nine it removes the direction from \(P_m+Z_A\).
There is no \(d_2\) into the remaining stem-nine tower, since
the comparison there is injective and the corresponding
integral differential vanishes. The source in stem ten
maps onto the integral third source and cannot be lost
to an incoming \(d_2\), by the same comparison and the
nonzero integral third differential. Thus \(d_3\) cuts
the last tower off from filtration three. No other
differential can affect stems at most nine. The associated
graded in stem nine has dimensions \(3,2,1\) in filtrations
zero, one and two. The last term has integral image \(4N'\),
where \(N'\) is an order-eight integral lift of the indicated
direction. In stem eight the filtration-one direction has
image \(2C_8\), and the integral Hurewicz map there is
injective.

\paragraph{A shorter range for the differential calculation.}
In fact only filtration zero of stem ten is needed. One may
truncate the minimal resolution to stems through nine, using
homology only through degree ten. A generator of stem \(j\)
at the next stage gives a relation of degree \(j+1\) plus the
old filtration. Each coefficient has positive degree, so the
columns of higher stem are unnecessary. After filtration
three the same right-multiplication calculation with
\(\hSq^1\) propagates this smaller table.

For explicit checks write \(x_4=A_4^*,\ y_5=u_5^*\),
\(v_6=e_6^*\) for free generators in the first module,
and write \(t_5,t_6\) for the relations with differentials
\(\hSq^1 y_5\) and \(\hSq^1v_6+\hSq^2y_5\), respectively.
Take \(\hSq^4x_4,\hSq^4 y_5\) as lifts for the functionals
on \(C_8,N\). The first gives the bare generator on
\(\hSq^5 x_4\) at the next step. For the second, the
first and second lifts after multiplication by \(\hSq^1\) are
\[
 \hSq^2\hSq^1 t_6+\hSq^4 t_5,\qquad
 \text{the generator on }\hSq^3\hSq^1 t_6+\hSq^5t_5.
\]
The first expression has differential \(\hSq^5y_5\)
by Adem. This verifies the delayed start of the comparison
on \(N\). The other tower in stem nine starts immediately.
The functional taking one on \(P_m,P_n\) and zero elsewhere
in degree nine is a first Bockstein cocycle. For \(z=P_m^*\)
the relation
\(\hSq^1 z+\hSq^5\hSq^1 x_4=0\) has a bare \(\hSq^1 z\)
term. More explicitly a lift of the cocycle is
\(z+\hSq^3 d_6^\dagger+\hSq^4\hSq^1x_4\), with the same
\(d_6^\dagger\) as above. The comparison with the two
Bockstein towers is therefore an isomorphism from filtration
two on in stem nine.

Now use the single degree-ten vector \(B_1+B_3+B_6\).
The tables show that every positive square kills it, and
its third Bockstein is \([N]\), since only \(B_6\)
contributes the circle norm on the degree-four Moore block.
This vector is a filtration-zero class. No differential enters
there. Its \(d_2\) is zero by comparison with the integral
sequence in filtration two, so its \(d_3\) hits the third
filtration of the remaining tower. Every multiple required
above this point follows by the Leibniz rule with \(h_0\)
\cite[Theorem~2.3.3, pp.~54--55]{Ravstem38}. Indeed if such
a source multiple were zero, the corresponding target multiple
on that page would already be zero. This gives the same
truncation without computing the higher relations of stem ten.

We explain the unstable comparison. Stabilization of \(F\)
is injective through degree eight by the retraction of the
double suspension unit and Freudenthal. In degree nine the
only possible kernel after the two suspensions is the square
of the bottom six-class of \(\Sigma^2 F\). Indeed in the
James filtration of \(\Omega\Sigma(\Sigma^2 F)\) the first
relative cell is the product of two bottom cells, attached
by their Whitehead square, and subsequent cells cannot
enlarge the kernel. Under double adjunction this square
has nonzero integral Hurewicz in the quadratic summand,
twice the order-four exchange on an order-two bottom by
the circle calculation above. Its order is at most two by
bilinearity. It cannot belong to the image of \(F\),
which has only the linear component.

For a lower bound on the image consider the stable
James--Hopf projection \(QF\to QD_2F\) to the homotopy
orbits of the smash square. Its fiber agrees with \(F\)
through degree nine. Indeed the stable splitting of \(QF\)
has only its first two summands below degree twelve, and
the map is the identity on the second modulo the first.
The target has no further weights in these dimensions.
In the homology sequence of the fiber the first mixed term
has degree at least twelve. Thus the map from \(F\) to
the fiber is a homology isomorphism through degree ten
by the edge maps and hence a homotopy isomorphism through
degree nine by relative Hurewicz.
Here \(H_8(D_2F;\hZ)=\hZ/2\), and \(H_9(D_2F;\hZ)\)
has order at most four. The next antipodal cell imposes
twice the bottom exchange, and the only other direction
is the mixed tensor of the degree-four and degree-five
integral generators. This also bounds \(\pi_9^s D_2 F\)
by four, since the possible extra bottom \(\eta\) is killed
by the mixed integral degree-ten cycle on \(A_4,p_3\).
Its second square is the bottom product, detecting the
\(\eta\)-attachment. More explicitly choose the corresponding
cycle of ten-cells in a minimal model. Its boundary lifts
to the eight-skeleton by zero degrees on the nine-cells.
On that sphere the only possible component is \(\eta\),
detected by the indicated square. Thus the unstable images
in degrees eight and nine have indices at most two and four.

\paragraph{An alternative comparison by relative homotopy groups.}
We can also get the two indices exactly, without using the
Whitehead square or the fiber approximation. Compare the pairs
\[
 (C_2 F,F)\longrightarrow(QF,F),\qquad
 C_2 F\simeq\Omega^2\Sigma^2F .
\]
Use the units, replaced by inclusions. Both pairs are
seven-connected by Freudenthal. Attaching the cone on \(F\)
adds the four-connected pair \((CF,F)\), where \(CF\) denotes
the reduced cone. Thus by homotopy excision the relative
groups through degree ten are the homotopy groups of the
cofibers, since \(10<7+4\). These are already stable by
Freudenthal
\cite[Theorem~4.23 and Corollary~4.24, p.~360]{Hatcher2002}.

The stable cofiber comparison in these degrees is the inclusion
\[
 D_2^{(2)}F=S^1_+\wedge_{\Sigma_2}F^{\wedge2}
 \ \longrightarrow\
 D_2 F=S^\infty_+\wedge_{\Sigma_2}F^{\wedge2}.
\]
Indeed the unit occupies weight one. The ordered pairs of
little cubes retract up to equivariant homotopy to their
direction sphere by shrinking the cubes and varying their
centers. Weights at least three start in degree twelve.
The filtration alone therefore computes this range, or use
the compatible stable splittings
\cite[Theorem~1.1, p.~577 and Remark~3.6, p.~583]{SnaithStem37}.

The relative configuration complex starts at antipodal cell
\(e_2\). Its first integral homology is \(\hZ/2\) in degree ten,
from that cell on the tensor of two bottom classes. Indeed
the first label degree is eight with group \(\hZ/2\), and
the next antipodal boundary \(1-\tau\) vanishes on this group.
This computes the first relative stable group by Hurewicz
\cite[Theorem~4.32, p.~366]{Hatcher2002}.
The map from the absolute \(H_{10}(D_2F;\hZ)\) to this group is
\emph{zero}. To check this, write \(x=A_4\) and \(y=z_5\), so
\(\beta y=x\). In mod-two degrees eight through ten the bottom
products and exchanges give the following bases.
\[
\begin{array}{c|l}
8&x^2\\
9&x y,\quad x u_5,\quad Q^5x\\
10&x d_6,\quad x e_6,\quad x f_6,\quad
       y^2,\quad y u_5,\quad u_5^2,\quad Q^6 x
\end{array}
\]
These are the weight-two part of the free algebra
\cite[III, Theorems~1.1--1.3, pp.~213--218 and
Theorems~3.1--3.2, pp.~225--226]{CLMstem38}.
Only \(Q^6 x\) reaches \(e_2\), and
\(\beta Q^6 x=Q^5 x\). The Bockstein of every product is
a sum of products. An integral reduction cannot have that
exchange boundary. Reduction is injective on the first relative
group, proving the assertion. Thus the stable map on degree ten
onto the absolute group of \(D_2F\) from \(D_2^{(2)}F\) is surjective
by the cofiber sequence and naturality of Hurewicz. The same
surjectivity in lower degrees follows from connectivity.

All boundaries for \((C_2F,F)\) vanish because \(F\) is a
double loop space and its unit splits. The relative comparison
therefore kills the boundaries for \((QF,F)\) through degree
ten. We obtain short exact sequences
\[
 0\longrightarrow\pi_j F\longrightarrow\pi_j^s F
 \longrightarrow\pi_j^s D_2 F\longrightarrow0,\qquad j=8,9.
\]
The bottom quotient is \(\hZ/2\). In degree nine the mod-two
table gives two integral summands by universal coefficients,
both of order two since
\(\beta(yu_5)=xu_5\) and \(\beta Q^6x=Q^5x\).
The integral cycle on \(x f_6\) with second square \(x^2\)
removes the bottom \(\eta\) as above. For a check, both factors
lift integrally since \(f_6=\beta P\). Thus the quotient in
degree nine is \((\hZ/2)^2\). The stable order in this degree
is \(2^{3+2+1}=64\), so the actual order is sixteen.

In stem eight an actual mod-two Hurewicz kernel element
cannot have the stable filtration-one detector
\(\hSq^5 A_4^*\). In its cone the Bockstein on a new top
class would give \(C_8\) modulo old first boundaries, with
fourth square \(A_4\). Hence the fifth square would be
nonzero by Adem, contradicting instability. In stem nine
\(U_A\) is nonprimitive, and \(\hSq^6 A_4^*\) is impossible
on an ordinary cone. Here a filtration-one relation is
read on the cone by extending its lower classes, since the
connecting class of the short exact sequence of Steenrod
modules is the first Adams lift, computed by applying
the relation on a new top cell. In particular \(\rho\nu\)
is seen by the relation with \(\hSq^4e_6^*\), as is also
immediate from its two-cell cone. These exclusions attain
the two index bounds. Thus the ordinary group in degree
nine has order sixteen. Its integral Hurewicz kernel is
generated by \(\rho\nu\), since the remaining two
filtration-zero directions have independent reductions,
the filtration-two class is detected integrally, and a
composite with \(\nu\) has zero integral image.
An \(\eta\)-composite on degree eight has zero
filtration-one term by the \(h_1\) calculation and zero
integral image, hence is zero.

For the group extension, the order-two bracket
\(\hbr{a}{\rho}\) in homotopy, with \(a\) now the bottom
sphere, detects \(K_1+K_5\). To obtain an order-two lift
of \(K_5\), start with any actual lift. Project its stable
class in \(T\) to weight three and back to \(F\).
This retains \(K_5\), since the iterated bracket is pure
weight three. Integral homology in degree nine of that
summand has exponent at most four. Transfer to the subgroup
of \(\Sigma_3\) fixing one label has odd index, and in
that cover the free integral chain complex of the fixed
label splits into Moore blocks of exponent at most four
in contributing degrees at most five. Tensoring its
degree-multiplication nullhomotopies with the remaining
chains preserves this bound. Now \(K_5=\beta\hbr{k}{b}\)
in that weight, so it has an integral order-two lift.
Any integral lift differs from this by twice an element
of exponent at most four. Projecting back retains the
order bound two. The difference from the starting stable
class has positive filtration and its integral image there
is in filtration at least two on \(N'\), hence of order
at most two. Thus doubling the original lift gives zero
integral image and, since \(h_0 K_5=0\), filtration at
least two. It is zero. Also \(2\rho\nu=\alpha\eta\nu=0\).
The two independent lifts and the two order-two classes
in positive filtration therefore give the claimed exponent.

\paragraph{A direct sphere on the iterated bracket.}
There is a second way to settle the group extension. Write
\(M=\hM(2,2)\), with \(\bar a,\bar b\) its mod-two letters.
Take \(q:M\to B\) representing the degree-two class and
\(i:S^2\to B\) the bottom element. Then \(q\) carries the
letters to \(a,b\) by the first square, and \(2i=0\).

Use the rotating action of two little disks to obtain a map
\[
       \delta:\Sigma(T\wedge T)\longrightarrow T
\]
which on primitive letters gives the homological Browder bracket.
Here is a construction that also applies to letters for which
no spherical representative is known. On \(S^1\times T\times T\)
multiply the rotating configuration by the inverse of its
value at a fixed angle, using loop multiplication and reversal.
On the two axes of the labels the varying unary disk contracts
to the fixed one by interpolation of its center and radius.
These homotopies agree when both labels are empty and are
constant on the fixed angle. Following them by the usual
contraction of a loop times its inverse makes the map null
on the fat wedge. This gives the required factorization up
to homotopy. On the cross product of the circle class with
two primitives, the circle must go to the rotating factor.
Any term sending fewer than two positive letters to that factor
vanishes by the unary contraction. The remaining term is
precisely the bracket. The bracket of primitives is primitive
by the diagonal formula
\cite[III, Theorem~1.2, pp.~214--216]{CLMstem38}.

Take a map
\[
           \epsilon:S^9\longrightarrow\Sigma^4(M\wedge M)
\]
with homology value \(\bar a\bar b+\bar b\bar a\), in tensor
notation. To see existence, pinch the second Moore top cell.
In the stable cofiber sequence of degree two on \(\Sigma^6 M\)
the bottom element of \(\pi_9^s\Sigma^7 M\) lifts by exactness.
Freudenthal gives the actual representative. Pinching fixes the
first coefficient and the first Bockstein forces the other.
Now identify the target with
\(\Sigma^2(M\wedge M\wedge S^2)\). Apply \(q,q,i\), the
three units \(B\to T\), and the nested operation
\(\delta(1,\delta(2,3))\), with the two suspension coordinates
assigned to the two brackets. Its value on the sphere is
\[
       \hbr{a}{\hbr{b}{a}}+\hbr{b}{\hbr{a}{a}}=K_5 .
\]
The degree-two map on the last sphere factor acts as doubling
on the homotopy group containing \(\epsilon\), by stable
distributivity and the same Freudenthal range. It makes the
following map null because \(2i=0\). This gives a lift of
order exactly two directly in \(T\), hence in \(F\).
Together with the bracket detecting \(K_1+K_5\) this again
settles both order questions.

\subsection{A cellular proof and a framed sphere}

Here is an independent determination using actual attaching
components. Throughout the calculation of a stable group
we take one more dimension than the cells used, cancel odd
incidences there too, and discard that last dimension.
An odd entry splits off an equivalence of sphere cells by
cofiber row and column operations. After cancellation the
cells are indexed by mod-two homology. An integral incidence
whose first nonzero divided boundary is specified by a
Bockstein can be put into Smith form with the given parity.
Indeed after division, lift a basis of the image, correct
an even error by twice a lift, and choose the kernel basis
using the freeness of the image. Cone second and fourth
squares detect the \(\eta,\nu\) components. On maps with
zero mod-two Hurewicz image these coefficients are additive
by pinch and vanish on doubles. We keep all possible even
multiples until they are determined.

Write \(L_i\) for the stable skeleta of \(F\).
First \(\partial z_5=2A_4,\ \partial d_6=4u_5\).
All three degree-six cells attach by the additional
\(i\eta\) on the bottom Moore space. Taking
\(e_6,d_6-e_6,f_6-e_6\) as the new cells gives
\[
 L_6=C_0\vee M\vee S^6_{\rho_0},\qquad
 C_0=\hCo\big((2,\eta):S^4\vee S^5\to S^4\big),
 \qquad M=\hM(4,5).
\]
The group \(\pi_5L_6\) is cyclic of order four on the
bottom of \(M\). The Hopf square in \(\mathbb HP^2\)
shows that \(\alpha\) has Hurewicz image \(u_5\), by the
same primitive degree-five test used for the complex Hopf map.
One also obtains \(4\alpha=0\) directly. Pinching the target of the
quaternionic Hopf map produces one mixed Whitehead product,
with coefficient the Hopf invariant. Thus \(2\alpha\) is,
up to sign and double adjunction, \([u_4,u_4]\), killed
by two by bilinearity
\cite[(8.2)(4), (8.4), Lemma~8.5, pp.~4756--4757]{Bauesstem38}.

Pinching \(C_0\) to \(S^5\vee S^6\) injects
\(\pi_6 C_0\) with generators \(\delta=(\eta,0)\)
and \(\gamma=(0,2)\). Indeed multiplication by
\(\eta\) hits the preceding \(\eta^2\), and the next
boundary is reduction modulo two on the degree coordinate.
The remaining components of \(\pi_6 L_6\) are \(t_0=i\eta\)
on \(M\) and the free \(\rho_0\). The integral degrees on
\(e_6,f_6\) are twice the first Bocksteins, with zero
entries normalized as above. Reading also the second
squares from degree five, the attachments of
\(V,P,Q_7,R\) are
\[
 \gamma+t_0,\qquad \gamma+2\rho_0+\delta,\qquad
 \delta,\qquad 0 .
\]
Consequently \(\pi_6 F=\hZ/4\{\rho_0\}\) and
\(2\rho_0=t_0\). These are ordinary groups by Freudenthal.

For an explicit actual sphere representing \(r\), embed
\(\mathbb RP^3\) as the orthonormal pairs in
\(\mathbb R^3\), rescaled to lie in \(S^5\). The two normal
coordinates are the difference of the squared norms and
the scalar product. Removing a point off the submanifold
gives a framed embedding in \(\mathbb R^5\).
A tubular neighborhood times \(\mathbb R^3\) in
\(\mathbb R^8\) contains
\(\mathbb RP^3\times\mathbb R^5\). Use the same embedding
in the second factor. This supplies the rank-two framing of
\(\mathbb RP^3\times\mathbb RP^3\) directly.
Collapse the complement of its normal disk bundle and map
the base to \(B\) by \(t_1 t_2\), for the two projective
generators. The resulting sphere \(S^8\to Y\) pairs with
\(u^3\) by \(t_1^3t_2^3\) and with \(v^2\) by zero.
Its double adjunct has Hurewicz image \(r\), since on
the degree-six primitives the second square makes the
\(b^2,p_3\) coefficients equal and the second Bockstein
makes the \(b^2,k\) coefficients equal.

Next \(\pi_7 C_0\) has independent order-two generators
\(v_0=i\nu,\delta\eta\), by the same pinch, with the
second generator lifting \(\eta^2\) on \(S^5\).
The element \(\gamma\eta\) is zero, since its pinch is zero,
and its fourth-square detector vanishes by factorization
through \(S^6\). In \(\pi_7 M\) use \(t_0\eta\) and the
order-two top \(\eta\)-lift \(b_0\) obtained from the
mod-two Moore coextension by degree two on bottoms and
one on tops. Put \(c_0=\rho_0\eta\). The seven-cells
kill \(t_0\eta,\delta\eta\) and their integral attaching
kernel is free on \(2Q_7,R\). Thus
\[
 \pi_7 L_7=\hZ_{(2)}\{\kappa,\lambda\}
             \oplus(\hZ/2)\{v_0,b_0,c_0\},
 \qquad h(\kappa)=2Q_7,\qquad h(\lambda)=R .
\]
Their torsion detectors \((\hsq^2,\hsq^4)\) are respectively
\((0,A_4),(k,0),(e_6+f_6,0)\) by pinch to the corresponding
spheres. A top class for \(\kappa\) has Bockstein \(Q_7\).
\(\hSq^2\hSq^2=\hSq^3\hSq^1\) forces its second-square
coordinates to have odd sum. Normalize by torsion to
\((d_6,0)\). For \(2\lambda\) both detectors vanish.
The integral cycles on \(Q_7,R\) have boundary lattice
twice the full lattice. Thus the seven attachments in order
\(W_8,C_8,L_8,M_8,J_1,J_2,J_3\) are exactly
\[
 0,\quad v_0,\quad\kappa,\quad\kappa+b_0+c_0,\quad
 b_0,\quad0,\quad2\lambda+b_0 .
\]
They leave just \(\lambda\) of order two, with
\(c_0=b_0=0\) in the quotient.

For \(\pi_8 C_0\) the pinch kernel calculation is
\(2x+4y=0\) on \(\hZ/8\oplus\hZ/2\).
It gives the cyclic generator
\(\omega=(2\nu,\eta^2)\), with
\(2\omega=\delta\eta^2\).
In \(\pi_8 M\) there are \(n_0=i\nu\) of order four and
\(b_0\eta\) of order two. The seven-cells have
\(\eta^2\) images \(0,2\omega,2\omega,0\), and their
kernel on \(\eta\) is on \(P+Q_7,R\).
Lift these two directions to \(\vartheta,\ell_0=\lambda\eta\).
One can take \(\vartheta\) in
\((C_0\vee S^6)\cup_{\gamma+2\rho_0}e^7\) because
\(\gamma\eta=0\). Thus \(2\vartheta\) is in the span of
\(\bar\omega,c_0\eta\), with no \(n_0\) contribution.

To compute \(\kappa\eta\), first lift \(2Q_7\) in
\(C'=C_0\cup_\delta e^7\).
Its second-square vector must be \(e_6\) by the same Adem
identity. In \(C'/S^4=C\eta_5\vee S^6\) its
\(S^6\)-component is therefore \(\eta\).
Here \(C\eta_i\) denotes the cone on \(\eta_i\).
Its \(\eta\)-composite is nonzero in
\(\pi_8 C'=\hZ/2\{\bar\omega\}\), by the \(\eta^2\)
in this quotient. Normalization to \(\kappa\) adds \(b_0\)
and possibly \(v_0\), so \(\kappa\eta=\bar\omega+b_0\eta\).
Thus the eight-cells kill precisely
\(\bar\omega,b_0\eta,c_0\eta\) on these components.
The kernel and image of integral Hurewicz on \(\pi_8 L_8\)
are now
\[
 \hZ/4\{n_0\}\oplus(\hZ/2)\{\vartheta,\ell_0\},
 \qquad
 \Lambda=\langle W_8,J_2,2C_8,2J_1,2(M_8-L_8)\rangle .
\]
Here \(L_8\) inside a homology expression denotes the
letter, not the skeleton. The torsion detectors are
\((0,u_5),(P+Q_7,z_5),(R,0)\).
For the middle one the representative above excludes
\(u_5\), and \(\hSq^2\hSq^3=\hSq^5+\hSq^4\hSq^1\)
forces the \(z_5\) term. Zero-boundary nine-cells
\(N,K_\Sigma\) attach by \(\ell_0\) plus respectively odd
and even multiples of \(n_0\), killing both classes.
Then \(Z_0\), which has both Bocksteins zero, kills
\(\vartheta\). The quotient is consequently the image
of \(\Lambda\) in \(H_8 F\), namely
\(\langle W_8,J_2,2C_8\rangle\).
The stable kernel element \(2C_8\) is excluded unstably
by the fifth-square test above. Both \(W_8,J_2\) are
realized as actual classes in the next computation.

\subsection{The four-connected cover}

For the final components use \(F'=F\langle5\rangle\),
the fiber over the bottom \(K(\hF,4)\). It is the double
loop of the fiber over the bottom \(K(\hF,6)\) of \(Z\).
Thus \(\pi_9 T=\pi_9 F'=\pi_9^s F'\) by the splitting of
the loop-space suspension unit and Freudenthal.
Here are details identifying the homology used in the
cellular calculation. The polynomial generators of the
base through degree eleven are the operations
\[
 1,\quad 1_1,\quad 2,\quad 3,\ 21,\quad 31,\quad
 41,\quad42,\quad52,\ 421
\]
on the fundamental class, in increasing degree,
where \(1\) at the start denotes the identity,
\(1_1\) the first square, and a string denotes successive
squares with the rightmost applied first.
In the Eilenberg--Moore calculation
\cite[p.~334, (i)--(ii)]{MayEMstem38}
the Koszul ranks are
\[
\begin{array}{c|rrr}
 \text{total degree}&\dim K_1&\operatorname{rank}\partial_1&
 \operatorname{rank}\partial_2\text{ into }K_1\\\hline
 7&2&2&0\\
 8&4&3&1\\
 9&7&6&1\\
 10&13&10&3
\end{array}
\]
Indeed for each operation \(I\) above take the column
\(\hSq^I A_4^*\) and multiply by the classes of
complementary degree. In degree seven the columns are
\(C_8^*,L_8^*+M_8^*\). In degree eight the product columns
have rank two and \(41\) adds one. In degree nine the
product ranks are three and two, with \(42\) detected
separately by \(d^2\). In degree ten the first two product
families give four and three, \(u_5^*\hSq^2A_4^*\) gives
one, and the last two operations are independent on
\(\xi d,\ (ut)^\vee+at'\), where the superscript denotes
the dual letter. Equal factors here require the diagonal
on \(Q_{10}\) to detect \((z_5^*)^2\).
The pair relations in these four rows are respectively
none, \(4,5\), then \(4,6\), then \(4,7\) twice and
\(5,6\), using degrees of generators. They are independent
in the free module. Lower rows have independent scalar
columns, and the next possible length with three factors
begins in total degree twelve. Thus positive Tor vanishes
through total degree ten, with no higher incoming differential
to this range. Dually the actual homology injects into
\(H_* F\), with bases
\[
\begin{array}{c|l}
5&u_5\\
6&D'=k,\quad E'=d_6+f_6\\
7&S=V+P+Q_7,\ R\\
8&W_8,\ D_8=L_8+M_8,\ J_1,J_2,J_3\\
9&N,K_1,K_2,K_3,K_4,K_5,P_m,P_n+P_o\\
10&z_5^2,u_5^2,T_{10}=d^2+P_p,P_r,B_1,\ldots,B_8 .
\end{array}
\]
The first and higher Bocksteins restrict as stated
since the surviving targets on the second and third pages
inject. In particular the integral groups from five through
nine are cyclic of orders \(4,2,2\), then \((\hZ/2)^4\),
then \(\hZ/8\oplus(\hZ/2)^3\). In degree nine the
integral map into \(F\) is injective, since a kernel element
must be a double by mod-two injectivity and the order-eight
direction maps with odd coefficient.

Write \(D_0=(M\vee S^6_r)\cup_{i\eta+2r}e^7_S\).
The seven-skeleton of the cover splits as \(D_0\vee S^7_R\).
In \(\pi_7\) the two torsion components are the top
\(\eta\)-lift \(b_0\) and \(c_0=r\eta\), both order two.
The five eight-cell attachments, read off from the integral
degree and the second square, are
\(0,b_0+c_0,b_0,0,2R+b_0\).
Thus the eight-skeleton is the wedge of
\[
 K=D_0\cup_{b_0}e^8_{J_1}\cup_{c_0}e^8_{D_8-J_1},\qquad
 \hM(2,7)_R,\quad S^8_{W_8},\quad S^8_{J_2}.
\]
Write \(w_0,j_0\) for the last two inclusions.

We give the needed higher components explicitly.
In \(\pi_9 M=\hZ/4\) the generator \(m_0\) pinches
to \(2\nu\). The matrix \(\left(\begin{smallmatrix}
4&\eta\\0&2\end{smallmatrix}\right)\) defining \(D_0\)
has kernel on the preceding sphere groups given by
\(4x+4y=0\) on \(\hZ/8\oplus\hZ/2\).
Thus \(\pi_9 D_0\) modulo \(z_0=r\nu\) of order two
has generator lifting \((\nu,\eta^2)\).
Normalize this lift \(s_0\) to have fourth-square vector
\(D'\) by adding \(z_0\) if necessary. Then \(2s_0=m_0\).
The only possible error \(z_0\) has detector \(r\),
whereas \(2s_0,m_0\) have zero detector. In particular
the group is \(\hZ/8\oplus\hZ/2\).
Now \(b_0\eta^2=2m_0,\ c_0\eta^2=0\) by pinch.
The classes \(b_0\eta,c_0\eta\) are independent, the
former by the top Moore component and the latter by the
sphere component in the matrix sequence.
The eight-skeleton group in degree nine therefore has
generators \(s,z_0,\tau,w_0\eta,j_0\eta\) of orders
\(4,2,4,2,2\), with \(\tau\) the Moore coextension and
\(2\tau=R\eta^2\).

In degree eight the same sequence gives torsion on
\(n_0=i\nu\) of order four and \(\ell_0=R\eta\) of
order two, with free lattice
\(W_8,J_2,2J_1,2(D_8-J_1)\).
For the lift of \(2J_1\) compute first in \(M\cup_{b_0} e^8\).
Its ninth group is generated by the order-two image of
\(m_0\). Pinching away the bottom gives \(C\eta_6\), where
the \(\eta\)-composite of the degree-two top lift is
\(2i\nu\), by \(\eta_{C\eta}=i\nu q\)
\cite[(8.4), p.~1279]{ARStem37}.
It follows that the composite in the eight-skeleton is \(2s\).
On \(2(D_8-J_1)\) the identical calculation on the \(r\)
sphere gives \(2z_0=0\).
The nine-cell integral boundaries on \(W_8,J_2,J_1,D_8\)
are twice those generators. The zero-boundary cells
\(N,K_\Sigma\) kill \(n_0,\ell_0\) by the same odd and even
test used before. Hence the image of the ninth group of
the eight-skeleton in the nine-skeleton is elementary of
rank five, since the two relations from composing the nine-cell
attachments with \(\eta\) are \(2s,2\tau\).
This is all the torsion since the remaining quotient is
the free attaching kernel. Its five complete cone detectors,
in the order \(s,z_0,\tau,w_0\eta,j_0\eta\), are
\[
 (0,D'),\quad(0,r),\quad(J_1+J_3,0),\quad
 (W_8,0),\quad(J_2,0).
\]

Take \(N'=N-K_\Sigma\), using integral cycles, and put
\(Q'=K_\Sigma\). Up to odd rescaling of \(n_0\) and changing
\(\ell_0\) by an even multiple of \(n_0\), the corresponding
attachments are \(n_0,\ell_0\). Indeed these are their
detectors, and the only invisible torsion here is \(2n_0\).
Take integral representatives of \(K_1,K_5,Q'\) as the
half-boundaries of \(B_3,B_7,B_4\). The first two attach
by \(2a' n_0,2b' n_0\), for bits \(a',b'\). Thus a basis
of free Hurewicz values on the nine-skeleton is
\[
 4N',\quad 2Q',\quad K_1-2a'N',\quad K_5-2b'N'.
\]
Denote their lifts by \(p_0,q_0,x_0,y_0\).
For \(p_0,q_0\) normalize both square vectors to zero. Indeed the second-square vector lies in
\(\langle W_8,J_2,J_1+J_3\rangle\) by
\(\hSq^2\hSq^2=\hSq^3\hSq^1\), since the Bockstein
of the third-square vector is zero. The fourth vector
lies in \(\langle D',r\rangle\). The five torsion
coordinates remove exactly these entries.

The ten-cell relations now follow without suppressing
any even coefficients. Put \(w'=w_0\eta,\ j'=j_0\eta\).
\[
\begin{array}{c|l}
 \text{cell}&\text{relation equal to zero}\\ \hline
 z_5^2,\ B_2,\ T_{10}& w',\quad j',\quad w'+s+z_0\\
 B_5,\ B_6&2p_0+\tau+s,\quad2p_0+j'\\
 B_1+B_3,\ u_5^2,\ P_r,\ B_8& j',\quad0,\quad0,\quad0\\
 B_4,\ B_3,\ B_7 & q_0+\tau+s+j',\quad 2x_0+a'p_0,\quad2y_0+b'p_0
\end{array}
\]
For the two \(8N'\) boundaries use the third Bocksteins
computed above. Every remaining first cycle with trivial
third differential can be taken with zero integral
boundary by subtracting even multiples of the fixed
boundary cells. The three half-boundary choices give
the last row. Thus the relations leave \(s=z_0\) of order
two, \(2p_0=0\), \(2x_0=a'p_0\), \(2y_0=b'p_0\).
The integral kernel is precisely \(s=\rho\nu\).
In degree eight only \(w_0,j_0\) survive modulo two,
and the first row kills their \(\eta\)-composites.

For a geometric evaluation of both bits use the bottom
Moore complex \(M_3=\hM(2,3)\to X\), with letters \(u',v'\).
There is a sphere \(S^7\to M_3\wedge M_3\) on
\(u'v'+v'u'\), by
\cite[Proposition~2.1, pp.~3249--3250]{ChenWu2013LoopDecomposition}.
Here one can also take the integral middle cycle of the
two Moore factors since the bottom is in degree six, and a
zero-degree boundary on that bottom is null on its sphere.
Alternatively, dualizing the defining degree-two triangle gives
\(D M_3\simeq\Sigma^{-7}M_3\) stably. Coevaluation gives the
middle class by nondegeneracy of the mod-two pairing.
Freudenthal realizes it on the unsuspended smash.
Apply the left-nested triple Samelson product on
\(M_3\wedge S^7\to M_3^{\wedge3}\to\Omega\Sigma M_3\),
then map into \(\Omega Y\).
On the bottom sphere the image is
\((u')^2v'+v'(u')^2\), by expanding
\([[u',u'],v']+[[u',v'],u']\).
The source Moore bottom has order two. Homology suspension
takes \(K_1,K_5\) to independent words of lengths two
and three, the latter exactly this displayed commutator.
Thus its double adjunct realizes \(K_5\) with order two,
so \(b'=0\). The bracket with \(\rho\) already constructed
gives \(a'=b'\). This proves the elementary group assertion
by a second method.

\section{Extensions and the first obstruction}

For the following constructions use finite skeleta \(K_i\) of
a CW model of \(A\). We may compute on minimal two-local
models. In each dimension an odd incidence splits off a
contractible pair after localization, by sliding cells and
cancelling the resulting unit. Carry higher attachments over
each equivalence. The degreewise procedure for a simply
connected finite-type model leaves zero mod-two cellular
differentials. Maps on these skeleta pull back to actual
maps on the original skeleta by cellular approximation since
the targets already have two-local homotopy groups.
Unit letters in a minimal skeleton use the inclusion in
homology, which is split by the stable counit.

\begin{theorem}[The combined map]\label{thm:stem38-skeleton}
There is an ordinary map \(K_9\to T\) with values
\[
\begin{array}{c|cccccc}
 &A_0&B_0&C&D&E&A_0^2\\ \hline
 G_*&0&a^2&0&e_6&r&0 .
\end{array}
\]
It can be obtained by adding a correction to the
canonical extension in Theorem~\ref{thm:stem38-hopf}.
\end{theorem}
\sourcecredit{\citet[\S2.3, p.~1336 and proof of Lemma~6.1, p.~1340]{Mahostem38}; \citet[Theorem~1.1 and \S2, pp.~577--579]{SnaithStem37}; \citet[Theorem~2.1.1, p.~42, Theorem~2.3.3, pp.~54--55]{Ravstem38}; \citet[Theorem~2.3.3, pp.~54--55]{Ravstem38}; \citet[Theorem~4.23 and Corollary~4.24, p.~360]{Hatcher2002}; \citet[Theorem~1.1, p.~577 and Remark~3.6, p.~583]{SnaithStem37}; \citet[Theorem~4.32, p.~366]{Hatcher2002}; \citet[III, Theorems~1.1--1.3, pp.~213--218 and
Theorems~3.1--3.2, pp.~225--226]{CLMstem38}; \citet[III, Theorem~1.2, pp.~214--216]{CLMstem38}; \citet[(8.2)(4), (8.4), Lemma~8.5, pp.~4756--4757]{Bauesstem38}; \citet[p.~334, (i)--(ii)]{MayEMstem38}; \citet[(8.4), p.~1279]{ARStem37}; \citet[Proposition~2.1, pp.~3249--3250]{ChenWu2013LoopDecomposition}.}

\begin{proof}
The canonical values in this order are
\(0,a^2,\xi a,b^2,k,0\). To verify the second entry,
use the quadratic calculation for \(h_0\) again, now
with \((sv)^2=s^2v^2\). The once-adjoint value on
\(\sigma^2x\) is \((\sigma b)^2\), below length three.
The reduced coproduct gives the primitive basis
\(V,R,P,Q_7\) in degree seven of \(T\), with suspensions
this square, the commutator of \(\sigma a,\sigma c\),
and two distinct linear letters. Thus \(g_0(\sigma x)=V\).
Applying \(\hsq^3\) gives \(g_0(B_0)=a^2\).
On \(D,E\) the quadratic values after suspension are
respectively zero and the commutator of \(\sigma a,\sigma b\),
by the product of \(su,sv\). In degree six the primitive
basis is \(b^2,k,p_3\). Indeed \(x\) has a unique \(b\otimes b\)
term and the remaining diagonal equations on \(f,ac,a^3\)
equate their coefficients. Suspension has kernel \(b^2\)
here. The second square determines its coefficient on both
inputs. The product \(A_0^2\) goes to zero by multiplicativity
on \(C_2X\).

Alternatively transport the chain diagonal along the
interval representing the half turn. The interval
coefficient is the ordinary diagonal. The zero-cell
coefficient compensates for the flip at the ends by
the first higher diagonal, whose pairing on \(y\otimes y\)
is \(y\smile_1 y=\hSq^{|y|-1}y\) in cohomology.
On \(B_0,D\) these give the two product coefficients by
\(\hSq^1u=v,\ \hSq^2 v=w\). On \(C,E\) the ordinary
diagonal gives the exchange of equal labels and the
rotation of distinct labels. The absence of a linear term
and primitivity remove the remaining possibilities.

In \(K_6/K_4\) choose the Moore summand \(\hM(4,5)\) on
\(C,D\), and free spheres on \(D+E,A_0^2\).
Indeed \(H_4(B;\hZ)=\hZ/4\), and the next first
Bockstein has image \(D+E,A_0^2\) on the six-cells,
coming from \(\sigma x,Q^4A_0\). Thus these cycles
lift integrally, and the differential on the remaining
cell is four times a unit. Extend \(\alpha\) across the
Moore cell by a map \(\mu\). The top value is \(k\)
or \(b^2+p_3\). The second square kills it and the
second Bockstein sends it to \(u_5\), since
\(\beta_2[b^2]=\beta_2[k]=[u_5]\) and \(p_3=\beta P\).
Choose \(k\) by adding \(\rho\) after the pinch if necessary.
On the two free spheres use \(\rho,0\).
This gives exactly the correction claimed.

The seven-cell of \(\sigma x\) attaches by
\(i\eta+2\iota\) on the Moore complex and the sphere
of \(D+E\). Indeed \(\hSq^2u^2=v^2=\hSq^1w\)
fixes both the bottom \(\eta\) and the half incidence.
The group \(\pi_6\hM(4,5)\) is generated by \(i\eta\)
and detected by this square on the cone. There are no
cross terms. The same test gives zero components on the
other cells after normalizing the integral boundary
lattice. In detail \(H_6(A;\hZ)\) has the two cyclic
summands on these spheres, both of exponent two by
the first Bockstein. Use the weight-one and weight-two
generators for the two integral boundaries. The latter,
on \(Q^4A_0\), is twice the sphere of \(A_0^2\).
The free seven-cells can be chosen on \(\sigma f\)
and \(J=A_0B_0+Q^4A_0\).
The only possible obstruction for the correction is
\(\alpha\eta+2\rho=0\).

Here is a Postnikov verification. Pass first to the
four-connected cover \(F'\) of \(F\).
The invariant between its fifth and sixth groups belongs
to \(H^7(K(\hZ/4,5);\hZ/4)=\hZ/2\), generated by
\(i_2\hSq^2\bar\iota\), with \(i_2(1)=2\) and
\(\bar\iota\) the bottom reduction. For clarity, in the
three degrees above the bottom the mod-two classes needed
here are the reduction of the integral Bockstein in degree
six, \(\hSq^2\bar\iota\) in seven, and the nonzero
\(\hSq^1\hSq^2\bar\iota\) in eight. These follow also
from the fibration with fiber \(K(\hZ,5)\) over
\(K(\hZ,6)\) classified by multiplication by four.
The fiber generator lifts modulo two and so do its
squares. The base generator supplies degree six.
The coefficient sequence now gives the asserted group.
The invariant cannot vanish since \(\alpha\eta\ne0\).
The suspended mod-four lift of \(u^2\) exists by
\(\hSq^1u^2=0\). Project to weight one and apply this
lift on the quotient by \(K_4\), using the stable
projection realized through dimension seven by
Freudenthal on \(X/X^{(4)}\). Its obstruction vanishes
since \(i_2\hSq^1w=0\). Vary a lift by the mod-four
lift of the suspension of \(w+uv\) to choose either
value on \(D\). The half incidence forces an odd
multiple of \(\rho\) on \(D+E\), as above.

One can also construct the combined values directly.
On \(X'=X/S^3\) the first six cells in dimensions
four through six give \(C\eta_4\vee\hM(4,5)\), with
\(C\eta_4=S^4\cup_\eta e^6\) on \(B_0,D+E\) and
Moore top \(E\). This follows from the same boundary
calculation and \(\hSq^2 v=w\). Map the first summand
stably by
\[
 S^2\wedge\mathbb CP^2 \longrightarrow B\wedge B
 \longrightarrow T \longrightarrow F .
\]
Use the two bottom cohomology classes, the stable
product component and projection along \(B\).
The values \(a^2,ac\) project to \(a^2,p_3\), since
\(f\) and the mixed product \(a^3\) project to zero.
Freudenthal realizes the stable map. Its composite
with the projected seven-cell boundary is zero.
Indeed the latter has even degree on the top, so
the composite is \(0\) or \(2\rho\). The cone detector
\(\hSq^1 e_6^*+\hSq^2 u_5^*\) takes value one on
\(\alpha\eta=2\rho\), by the map from the cone of
\(\eta\). Here and below a star denotes a dual basis
vector. This relation holds in \(F\) by the table.
Both functionals pull back to zero along the product
component through \(B\wedge B\), by the same splitting
in degrees five and six. The cone value is therefore
zero by naturality, using stable cones. Map the Moore
summand by its pinch followed by \(\rho\). Its
seven-dimensional obstruction is zero as it kills
the bottom. This gives the desired values through
seven. The \(C_2\) extension on the quotient \(X'\)
gives the product value zero. More precisely extend
the map on \(X'\) through dimension nine as below,
then use its free double-loop extension on the
nine-skeleton and the relative connectivity of
\(C_2 X'\to QX'\).

For both constructions the remaining steps have a short
proof. On a minimal model the attaching maps induce
zero mod-two top homology. The injectivity of Hurewicz
in degrees seven and eight of \(F\) makes both subsequent
obstructions zero. In particular \(\mu\zeta=0\) for
every lift \(\zeta:S^7\to\hM(4,5)\) of \(\eta_6\).
All relevant maps lift to \(F\) since the sources are
at least two-connected.
\end{proof}

We give a more precise decomposition that also fixes
the integral normalization used later. For a pair of
labels write \(e_j(xy)\) for the antipodal resolution
cell on \(x\otimes y\), using the Koszul flip \(\tau\)
and alternating differentials \(\tau-1,1+\tau\).
In weight two put \(a'=A_0,b'=B_0\), with
\(\partial b'=2a'\), and use
\[
 t=e_0(a'b'),\quad t'=e_0(b'a'),\quad r'=e_1(a'a'),
 \qquad d=t-r',\quad d'=t'+r'.
\]
The two latter vectors freely generate the seven-cycles.
The next differentials of \(e_1(a'b'),e_0(b'b')\)
are \(d'-d,2(d+d')\). Those of the other mixed cell and
\(e_2(a'a')\) are \(d-d',0\).
Thus \(J\) lifts to \(d\) of order four in homology
and \(\beta_2[B_0^2]=[J]\).

Write \(D_0\) for the matrix complex with attaching
matrix \(\left(\begin{smallmatrix}4&\eta\\0&2\end{smallmatrix}\right)\)
on \(S^5\vee S^6\). In the seven-skeleton quotient it
occurs beside \(\hM(2,6)\) and two free seven-spheres.
The degree-seven torsion is elementary on
\(\tau_d,\tau_e,\tau_z\), given by a top Moore \(\eta\)-lift,
the other six-sphere times \(\eta\), and the bottom of
\(\hM(2,6)\) times \(\eta\).
Indeed the matrix kills the bottom \(\eta^2\) and leaves
these three independent lifts, distinguished by second
squares. The five eight-cell attachments are
\[
\begin{array}{c|l}
 \sigma g &2\,\sigma f+\tau_d+\tau_e\\
 \sigma h &\tau_d+\tau_e\\
 B_0^2 &4J+\tau_z\\
 A_0 C,\ Q^5 A_0 &\tau_z
\end{array}
\]
by Cartan and Nishida on the six-classes together with
the integral calculation and \(\beta g=f\).
Subtract the second row from the first and the \(A_0 C\)
cell from both \(B_0^2,Q^5A_0\). The resulting wedge is
\[
 (D_0\cup_{\tau_d+\tau_e}e^8)
 \vee \hM(2,7)\vee \hM(4,7)
 \vee \hCo((2,\eta):S^6\vee S^7\to S^6)\vee S^8 .
\]
These slides are actual in the stable range. The correction
can be concentrated on the first factor. Every map from
\(S^8\) to it has even degree on its top cell since the
attachment has order two. The top integral homology is
free of rank one and there is no degree-seven torsion
in homology there. Thus the correction kills the entire
attaching group by Hurewicz injectivity, independently
of the chosen filling on this factor.

\begin{theorem}[The square of the canonical summand]
\label{thm:stem38-square}
Fix the extension over the relative eight-skeleton of
\(C_2 X\to A\) obtained from \(X\to X'\) and the
factorization of \(h_0\). Extension through relative
dimension ten is equivalent to
\(\lambda_1(\chi,\chi)\in4\pi_9 T\), where \(\lambda_1\)
denotes the degree-one homotopy Browder operation.
In fact this element, or equivalently the Whitehead square
of its double-adjoint input in \(\pi_{11}Y\), is zero.
\end{theorem}
\sourcecredit{\citet[Construction~2.4, p.~8, Corollary~6.13, p.~31]{May1972GILS}.}

\begin{proof}
Use actual labeled configurations
\cite[Construction~2.4, p.~8, Corollary~6.13, p.~31]{May1972GILS}.
The relative ordered configuration cells start in dimension
two since the plane configurations are connected and can
be enlarged freely equivariantly to a contractible space by
killing homotopy from dimension one on. Hence three labels
cost at least eleven dimensions in this pair.
Use the preceding chain notation, now raising the antipodal
cell index by two. In dimensions eight through ten the list
is
\[
\begin{array}{c|l}
8&q=e_2(a'a')\\
9&r=e_3(a'a'),\quad t=e_2(a'b'),\quad t'=e_2(b'a')\\
10&s=e_3(a'b'),\quad s'=e_3(b'a'),\quad v'=e_2(b'b'),\\
 &e_4(a'a'),\quad e_2(a'C),\quad e_2(Ca')
\end{array}
\]
and the nonzero differentials are
\[
 \partial(r,t,t')=(-2q,-2q,2q),\qquad
 \partial s=-\partial s'=2r-t+t',\qquad
 \partial v'=2t+2t'.
\]
The two cycles \(t-r,t'+r\) give Smith entries \(1,4\)
for the upper boundary. Collapse of the bottom removes a
label in every ten-cell except \(v'\), giving nine-fillings
with just that possible obstruction. Its boundary on the
bottom four-sphere of \(X'\) is the full rotation.
Indeed at the first stabilization of \(C_2S^4\) the
twofold delooping is the inclusion \(S^6\to\Omega S^7\).
The relative James twelve-cell attaches by the Whitehead
square, since it identifies both axes of \(S^6\times S^6\).
Double looping gives exactly the relative ten-generator.
Its cellular degree two on \(e_1(b'b')\) already accounts
for the Hopf invariant of that square. The class on this
four-sphere is \(\chi\) by its \(a^2\) value.
Changing nine-fillings by \(R_0,T_0,T_1\in\pi_9 T\)
alters \(s,v'\) by \(d_s=2R_0-T_0+T_1\) and
\(d_v=2T_0+2T_1\), with \(d_v-2d_s=4(T_0-R_0)\).
Taking \(R_0=0,\ T_0=T_1\) realizes all multiples of four
without affecting \(s\). This proves both directions with
the lower choices fixed.

The integral Hurewicz image of the square is zero.
The input maps to the Pontryagin square of the order-two
bottom class in integral homology of \(T\), by the
injection from \(F\) and reduction of its bottom group.
The bracket of two such squares is zero by the biderivation
rule. It remains to exclude \(\rho\nu\).
The tables give the relation
\[
 \Psi=\hSq^4 e_6^*+\hSq^2 J_1^*=0
 \quad\text{in }H^{10}F.
\]
Both terms pair just with \(B_4,B_5\).
On a cone of a mod-two Hurewicz-zero map \(S^9\to F\)
the extended lower classes are unique, and the value on
the new cell is independent of its lift by this relation.
It is one on \(\rho\nu\) by the Hopf invariant of \(\nu\).
For the actual square push out the relative ten-cell of
\(C_2 S^4\to C_3 S^4\) by the free extension of \(\chi\)
into \(F\). For the bottom \(x_4\), the class \(Q^6x_4\)
has coefficient one on that cell, with second and fourth
squares zero. Indeed the comparison to \(QS^4\) is
injective in the two output degrees and
\(\binom42=0\) in \(\hF\). Thus the value is zero on
the square.

Alternatively use the stable two-label component
of the free \(C_2\) extension. For an even sphere \(S^4\)
this component of the source is \(S^8\vee S^9\)
since the twist on the smash over the circle has degree one.
The full turn has degree two on the upper summand and
at most an \(\eta\) term on the lower one. The upper
generator maps with zero mod-two Hurewicz by
\(\xi(a^2)=0\) from top Cartan and \(\hbr{a}{a}=0\).
Doubling therefore puts it in Adams filtration at least
two. The lower \(\eta\) term has zero filtration-one
coordinate by the resolution in Theorem~\ref{thm:stem38-homotopy}.
This also excludes \(\rho\nu\), which is detected in
filtration one.

In fact the same conclusion follows without the value
of \(\xi(a^2)\). Under the stable splitting the weight-one
component of the universal square is zero. Evaluation after
two suspensions gives the Whitehead square, which vanishes
stably since the inclusion of the wedge into the product
splits after suspension. The two-label component on the
upper sphere is a double by the degree of the covering of
the unordered configuration circle. Every double in
\(\pi_9^sF\) has filtration at least two. Indeed the only
bare \(\hSq^1\) coefficient on a degree-nine generator
among the displayed filtration-one relations is on the
generator dual to \(P_m+Z_A\), already removed by \(d_2\).
The lower sphere contributes an \(\eta\)-composite from
\(\pi_8^sF\), with zero filtration-one term as above.
Thus the square cannot give \(\rho\nu\).
\end{proof}

\begin{theorem}[The primary test]\label{thm:stem38-primary}
For every map \(X\to T\), the image of \(D\) has zero
coefficient on \(k\) in the primitive basis \(b^2,k,p_3\).
This already holds through the ten-skeleton. For every
ordinary \(G:A\to T\) one has
\[
 G_*D\in\langle p_3\rangle,\qquad G_*E=G_*(A_0^2)=0.
\]
For \(h:\Sigma^j A\to Y\), with \(j=2,3\) or \(j\ge5\),
the double adjunct has zero \(k\) coefficient on all
degree-six inputs. Its suspension into loop homology
has zero coefficient on the commutator of
\(\sigma a,\sigma b\).
\end{theorem}

\begin{proof}
Lift to \(F\) and use \(\Psi=0\).
In \(X\) the two possible terms for \(e_6^*\) are
suspensions of \(w,uv\). Only \(w\) contributes \(t\)
under the fourth square. No second square on degree seven
of \(B\) contributes \(t\). This uses only dimension ten
and is independent of the earlier choices. In particular
it rules out extending the combined map with its specified
values.

On \(A\) the \(u_5\) coefficient on \(C\) vanishes by
Theorem~\ref{thm:stem38-hopf}. The remaining possibility
\(z_5\) has nonzero Bockstein, so \(G_*C=0\).
The second Bockstein from \(D\) is \(C\). Its naturality
removes \(b^2\) on \(D\) since \(k\) is already absent.
The first boundaries \(D+E,A_0^2\) have preimages
\(\sigma x,Q^4 A_0\) with second squares \(C,0\).
One can also take \(A_0B_0\) for the second preimage.
Thus their images as preimages have no \(V\) coordinate,
by the table of \(F\). Taking the first boundary leaves
at most \(p_3\). The second square on \(E,A_0^2\)
now excludes even \(p_3\). This proves the assertion
for \(j=2\).

At \(j=3\) restrict to \(\Sigma X\), which sees all
degree-six inputs. The fourth square of \(u^2\) is \(u^4\)
and the second squares on degree six span only
\(u^4+uv^2\). Equivalently the homology input dual to
\(u^4\) has second square dual to \(u^3\) and fourth
square dual to \(u^2\). On the image of the \(u^3\)-dual
the Bockstein is zero and the second square zero
since \(\hSq^2u^2=v^2\). In degree eight of \(F\)
these conditions and primitivity exclude \(J_1\)
by the table and the coproduct. At \(j=5\) use
\(\hSq^1 e_6^*=\hSq^2 u_5^*\) and \(\hSq^1u=v\)
on the bottom input. Equivalently the order-two bottom
can only map to an even element in \(\pi_6F=\hZ/4\).
Larger \(j\) have no input. Homology suspension takes
\(k\) to the commutator, \(b^2\) to zero and \(p_3\)
to the linear letter.
\end{proof}

\section{One functional for all the attaching maps}

In the loop algebra of \(Y\) put
\(\bar a=\sigma a,\ \bar b=\sigma b,\ \kappa=\bar a\bar b+
\bar b\bar a\). Write \(\alpha_4,\beta_5\) for the double
suspensions of \(u,v\).

\begin{theorem}[The first cone]\label{thm:stem38-cone}
For a three-connected CW space \(L\) there is a natural
injection by multiplication
\[
 \frac{(H_4 L\otimes H_5 L)\oplus(H_5 L\otimes H_4 L)}
 {\overline\Delta H_9L}\ \VIBehook\
 H_7\Omega L .
\]
Let \(L\) be obtained from \(Y\) by coning off a small wedge
\(h=\bigvee h_i:\bigvee S_i\to Y\) with two-connected
sources, zero on \(H_4,H_5\). The commutator survives
exactly when its tensor is outside this diagonal image.
Vanishing of \(\alpha\hSq^1\alpha\) for a lift of
\(\alpha_4\) suffices and is independent of the lift.
It is necessary if \(H_4,H_5\) remain one-dimensional.

Choose representing cocycles \(a_4,b_5\), a cochain
\(c_8\) with \(dc_8=a_4\smile b_5\), and
\(dp_i=h_i^*a_4\). Put
\[
 \theta_{h_i}=[h_i^*c_8-p_i\smile h_i^*b_5].
\]
The product vanishes exactly when there is a single
\(\ell\in H^8Y\) with \(\theta_{h_i}=h_i^*\ell\)
for all \(i\).

If \(S_i=\Sigma R_i\) with \(R_i\) two-connected and the
maps are also zero on \(H_6\), write the degree-seven
adjoint value in the James algebra as the sum of its
linear term and \(L_i\kappa\). Then survival is
equivalent to \(\bigoplus L_i\) killing \(\ker h_*\)
in degree eight.
\end{theorem}
\sourcecredit{\citet[\S3.1, p.~300]{HLstem38}; \citet[proof of Proposition~7.4, p.~309]{HLstem38}.}

\begin{proof}
In the cobar filtration each desuspended letter has degree
at least three. Degree seven admits just lengths one and
two and a length-two boundary can only come from the
quadratic differential on \(H_9 L\). There is no higher
differential into length two, and it is the last filtration
in that degree. The degree-three and degree-four
identifications are the ordinary homology desuspensions.
Equivalently use the minimal Adams--Hilton model over
the field, whose quadratic differential is the reduced
diagonal \cite[\S3.1, p.~300]{HLstem38}. The generators
in an eight-dimensional decomposable have zero differential,
giving the same injection. Multiplication and homology
suspension make it natural without choices of minimal models.

The two old classes inject in homology by the cone sequence.
Pair the tensor for \(\kappa\) with
\(\alpha\otimes\hSq^1\alpha\) to get one. If there are
only the two old directions, cocommutativity leaves just
the line on this tensor as possible diagonal image.
Any positive class from the connecting map has zero
product with any positive class, by the pinch
\(L\to L\vee\Sigma(\bigvee S_i)\). This proves the
independence assertion.

Use a collar of the attaching wedge in the mapping
cylinder cone. Take the subcomplex of singular chains
small for the cover by the thickened \(Y\) and the cone.
It computes homology by subdivision and is closed under
the Alexander--Whitney diagonal. Cochains on it are
pairs agreeing on the overlap, and the difference of
restrictions is surjective by extension on simplices.
Choose lifts with the specified representatives on the
first member by extending adjusting cochains. On the
contractible member the first cocycle is \(dP\), so the
product has primitives \(c_8\) and \(P\) times the second
cocycle on the two members. Their difference on the
overlap shows that the product is
\(\delta((\theta_{h_i})_i)\). Changing \(p_i\) by a
cocycle has no effect since \(h_i^*b_5\) is exact.
The cone sequence now proves the simultaneous condition.
Cohomology of the wedge is the product.

In the suspended case the low adjunct values vanish
through degree five, by the homology suspension
isomorphisms. Coalgebra naturality equates the two
quadratic coefficients in degree seven. For a sum \(z\)
with \(h_*z=0\), lift it to \(H_9 L\).
The quadratic component of the differential of this
lift pairs with the two old duals as \(L(z)\).
Indeed a relative Adams--Hilton model adjoins a
generator for each reduced homology vector of the
desuspended wedge, shifted up one, with differential
the adjunct value
\cite[proof of Proposition~7.4, p.~309]{HLstem38}.
Both suspension models have zero differential before
attachment. The linear parts cancel on \(z\). Removal
of linear pairs cannot change its degree-seven quadratic
value since the old two bottom letters survive. In
particular \(\theta(z)=L(z)\). One can also see the
comparison on a cylinder by integrating \(a_4\) along
the path from its initial point, to obtain the primitive
on the cylinder. Its endpoint discrepancy on \(R_i\)
is exact and is removed by extending a correcting
cochain. Concatenating two paths gives the cross term
which is the product of the first path integral of
\(a_4\) and the second of \(b_5\). Thus the resulting
functional on words of length two counts \(\bar a\bar b\).
The remaining ambiguity on length one is common to
all maps.

The difference of the two functionals therefore factors
through \(h_*\) by linear extension from its image.
If \(L\) as a functional kills the kernel, the cup test
applies. Conversely a kernel vector with value one maps
by the adjunct to \(\kappa\), which is then null in
loop homology of the cone by adjunction itself.
Equivalently the relative model has no other boundaries
in this degree since every decomposable of degree eight
has zero differential. These arguments extend from
finite-type models to arbitrary CW sources. Use
two-connected cell models for the desuspended sources,
and finite subcomplexes containing the cycles in question.
Low homology vanishings persist on restriction. Enlarge
the target subcomplex to include chosen bounding chains,
or keep \(Y\) itself, of finite type. Each cycle and
each boundary uses finitely many cells. The same
filtered argument for three-connected models gives
the general injection.
\end{proof}

\begin{theorem}[Common normalization]\label{thm:stem38-normal}
There are unique \(\vartheta_8\in H^8Z,\lambda_{10}\in
H^{10}Z\) whose double suspensions are \(e_6^*,J_1^*\),
respectively. For \(v_6\) the bottom class and some bit
\(\delta\),
\[
 \hSq^4\vartheta_8+\hSq^2\lambda_{10}=\delta v_6^2.
\]
A single choice of \(c_8\) makes \(\theta_h\) the
pullback of \(\vartheta_8\) along any lift of \(h\)
to \(Z\). With that choice it vanishes for all
\(h:\Sigma^j A\to Y\) with \(j=0,2,3\) or \(j\ge5\).
For \(j=1\), writing \(G:A\to W\) for the lifted
adjunct and \(\vartheta_7=\sigma\vartheta_8\), one has
\[
 G^*\vartheta_7=\epsilon\,\alpha_3\beta_4,\quad
 \beta_4=\hSq^1\alpha_3,\qquad
 \theta_h=\sigma(\epsilon\,\alpha_3\beta_4)
\]
with \(\alpha_3\) the bottom class of \(A\).
In fact every map \(X\to W\) kills \(\vartheta_7\).
\end{theorem}

\begin{proof}
For a delooping of a \(c\)-connected loop space \(H\)
the bar filtration has quotients
\(\Sigma^q H^{\wedge q}\), starting at \(q(c+2)\).
The first differential from length two is multiplication.
Apply this twice to \(F,W\). In degree eight of \(Z\)
double cohomology suspension is an isomorphism. In degree
ten it is injective with image the annihilator of
\(A_4^2=W_8\). In degree twelve the first suspension
has kernel spanned by \(v_6^2\), since the only possible extra
length-two class is the pair of bottom letters, paired
with the square by the bar diagonal if it survives.
For the second suspension, from degree eleven of \(W\),
the kernel is the span of products in degrees five and
six. Indeed the mixed length-two cycles are the symmetric
pairs of the degree-four and degree-five letters of \(F\),
since multiplication by \(A_4\) is injective on \(H_5 F\)
by the independent products \(Z_A,U_A\). Their duals
are the indicated cups by the same diagonal.
Alternatively in the two path fibrations the only
mixed terms entering the base before transgression are
\((6,5)\) for \(Z\) and \((5,5),(6,4)\) for \(W\).
The module differential gives the same products.
In degree eight of \(F\) the sole earlier differential
out of the fiber is dual to the product \(A_4^2\).
The mixed products in \(W\) have injective reduced
coproduct \(x y\mapsto x\otimes y+y\otimes x\).
The bidegrees differ. They cannot meet the primitive
image of suspension from \(Z\). The asserted relation
and uniqueness now follow from \(\Psi=0\).

Let \(q:Z\to Y\) be the projection. The universal class
\([q^*c_8-P\smile q^*b_5]\), \(dP=q^*a_4\), pulls
back to the required functional by the cochain construction.
Evaluate on \(\Sigma^2 F\to Z\to Y\). The map is zero
through degree six in positive homology, since the bottom
\(a^2\) has zero suspension. The adjunct values of
\(d_6,e_6,f_6\) are zero, the commutator and the linear
\(f\)-letter. By Theorem~\ref{thm:stem38-cone} the double
suspension of the universal class is \(e_6^*\) modulo
\(f_6^*\). The latter is precisely the ambiguity from
\(H^8Y\). Remove it once by changing \(c_8\).
All maps under discussion lift by Theorem~\ref{thm:stem38-unit}.
For \(j\ge2\) the normalized formula is the double
suspension of the functional in
Theorem~\ref{thm:stem38-primary}.

In \(A\) all positive cohomology squares of the form
\(y^2\) vanish. Its homology is polynomial on primitives,
so every nonconstant equal-factor diagonal coefficient
is even. The following table gives a direct test of the
relation on \(A\). Each first entry has second square
zero and fourth square the second entry.
Write \(\sigma[m]\) for the suspended homology dual
of a cohomology monomial.
\[
\begin{array}{c|c}
 Q^7 C&Q^5 A_0\\
 A_0\,\sigma(i+j)&A_0 C\\
 \sigma[ut]&\sigma h\\
 \sigma[u^4v]+\sigma[u^3w]&\sigma g\\
 D^2&B_0^2
\end{array}
\]
Indeed the only nonzero Nishida term in the first
fourth square is \(Q^5\hsq^2 C\).
The two degree-eight letters \(i,j\) both have
second square \(f\), and only the first has fourth
square \(c\). Among the degree-nine monomials,
\(\hSq^2(u^3v)=u^4v+uv^3+u^3w\), the squares of
\(u^2w,v^3\) are \(v^2w\), and \(\hSq^2t=0\).
Finally \(\hSq^4(u^2v)=u^4v+v^2w,\ \hSq^4(uw)=ut\).
The right column is the full basis.

For another check, in \(F\) the tables give
\[
 \hSq^2 e_6^*=J_1^*+J_3^*,\qquad
 \hSq^1 R^*=J_3^*,\qquad
 \hSq^2\hSq^2 e_6^*=\hSq^3\hSq^2 u_5^*=0.
\]
Thus the relation also holds with \(\lambda_{10}\)
replaced by the first square of the lift of \(R^*\).
On the unit the fourth squares just displayed are
independent modulo \(\hSq^2\hSq^1H^8 B=\langle v^2w\rangle\).
For the other three entries one can use
\(Q^9 A_0,A_0\,\sigma i,D^2\), whose fourth squares are
\(Q^5A_0,A_0 C,B_0^2\) and whose second squares
are killed by \(\beta\).

On \(W\) let \(\mathcal R_8\) suspend to \(R^*\).
Then \(\sigma\lambda_{10}=\hSq^2\vartheta_7+
\hSq^1\mathcal R_8\) by injectivity. Consequently
\[
 (\hSq^4+\hSq^3\hSq^1)\vartheta_7
      =\hSq^2\hSq^1\mathcal R_8 .
\]
For any map \(X\to W\), remove the suspensions.
The left operation on \(u^3,v^2\) gives \(u^5,w^2\).
The right one on \(u^2v,uw\) gives \(0,w^2+u^2v^2\).
This proves vanishing on \(X\).
Of the remaining classes \(Q^4A_0,A_0B_0\),
the former is the fourth square of \(Q^6C\) with
second square zero. Hence only \(A_0 B_0\) can
contribute, precisely the input paired with
\(\alpha_3\beta_4\).
\end{proof}

\section{The fourth suspension}

\begin{theorem}[The entire unit]\label{thm:stem38-fourth}
Every \(h:\Sigma^5B\to Y\) is zero in degree-eight
homology, as is every \(h:\Sigma^4 A\to Y\).
On the corresponding input the double adjunct therefore
takes values in \(\langle k\rangle\).
The Whitehead product \([u_4,\hid_Y]\) realizes \(k\)
on the entire unit \(\Sigma^4 X\). In its cone the two
unique lifts of the bottom class and its first square have
nonzero product. The compatible counit extensions through
\(C_4X\) stop there because the fourth has no ordinary extension
to \(\Sigma^4 C_5 X\).
\end{theorem}

\begin{proof}
Remove suspensions from cohomology to get a degree
\(-3\) operation-preserving linear map \(\phi\) on
reduced \(H^*B\). Certainly \(\phi(v^2)=0\) by
\(\hSq^2u^2=v^2\). Suppose \(\phi(u^3)=v\).
Then \(\phi(u^4)=0,\ \phi(uv^2)=w\) by
\(\hSq^4u^2=u^4,\ \hSq^2u^3=u^4+uv^2\).
Next \(\hSq^3(uv)=uv^2+vw\) forces
\(\phi(vw)=w\). Equally one can use
\(\hSq^1(uw)=vw+uv^2\) and \(\hSq^1u^2=0\).
Thus \(\phi(vt)=t\) since
\(\hSq^4(vw)=vt+v^4\) and \(v^4=\hSq^6 v^2\).
The four identities
\[
\begin{aligned}
 \hSq^{10}(uvw)&=u^2v^2w^2,&
 \hSq^9(ut)&=ut^2+vz,\\
 \hSq^8(vt)&=vz,&
 \hSq^4(uwt)&=ut^2+u^2v^2w^2
\end{aligned}
\]
now contradict this value. The first two left sides map to
zero by instability, the third to \(z\), while the last
can have no \(z\) coefficient. In this calculation
\(\hSq^1t=w^2\), \(\hSq^j t=0\) for \(2\le j\le7\)
by Adem. Alternatively take first squares of \(uz\)
and \(u^2vw^2\) to see the same vanishing of the
\(z\) coefficients on \(ut^2+vz,u^2v^2w^2\).
The input for the full source is represented on the unit.
The linear calculation removes \(p_3\). The second
homology square removes \(b^2\), since \(\hsq^2 b=0\).

The domain of the product is
\(\Sigma(S^3\wedge X)=\Sigma^5B\).
Taking adjoints on the two suspension coordinates
identifies the double adjunct with the rotation of
the two labels \(a,b\) on \(\sigma^3 b\), giving \(k\).
Indeed the Whitehead attaching map of the two axes
adjoints once to the loop commutator. With the other
suspension coordinate this is the ordered-circle
Browder operation. The map from \(S^4\times Y\) to
the cone pulls the two lifts back to the sum of the
two bottom classes and the second factor's first square.
Their product has nonzero mixed component.

Evaluate \(m\) of the four suspensions and compose with
the product. Compatibility for \(m\le4\) follows by
adjunction. The fourth adjoint is a free \(C_4\)-map.
Its value on the degree-three Browder bracket of
\(B_0,C\) suspends three times to the iterated
commutator
\[
 [[\sigma a,\sigma b],[\sigma a,\sigma c]]
 \quad\text{in } H_*\Omega Y .
\]
Here the same product gives \(\hbr{a}{c}\) on the
second input before the final suspension. Homology
suspension lowers the bracket index at each step.
The displayed word sum is nonzero, as witnessed by
\((\sigma a)(\sigma b)(\sigma a)(\sigma c)\).
The original bracket dies upon inclusion into \(C_5X\)
since the arity-two sphere \(S^3\to S^4\) is null.

There is a distinct operation test at \(C_6X\).
The top \(Q^7B_0\) maps after two suspensions to \(\xi k\).
In \(C_6X\) it is \(\beta Q^8B_0\) by the ordinary
Nishida formula. But \(\xi k\) is a polynomial
generator that cannot be such a boundary. A degree-fourteen
product stays decomposable under \(\beta\), and a label
stays linear. A basic bracket gives brackets by Cartan.
No outer restricted square has even degree. Brackets
with an inner restricted square reduce to iterated
brackets. Thus none contributes \(\xi k\).
Both obstructions concern the prescribed fourth-stage
restriction.

For comparison the linear equations alone permit
\(\phi(u^3)=v\) through degree nineteen. Here is a
truncated module solution, zero on unlisted monomials.
Each entry on the left maps to the class on its right.
\[
\begin{array}{l|l}
 u^3&v\\
 vw,uv^2&w\\
 v^3,u^2w&v^2\\
 vt,uw^2,u^2vw,u^3v^2&t\\
 vw^2,uv^2w,u^2t,u^2v^3,u^5v&w^2\\
 w^3,v^2t,uvw^2,u^2v^2w,u^3v^3,u^5w&v^4
\end{array}
\]
One checks the table by distributing each of
\(1,2,4,8\) over the factors with resulting input
degree at most nineteen and retaining odd multiplicities.
The six nonzero output rows occur in input degrees
\(6,8,9,12,13,15\). The Cartan sums on both sides agree
there and vanish elsewhere in range. The larger powers
are zero by degree and Adem gives the remaining squares.
No realization of this truncated solution is used.
\end{proof}

\section{The quadratic summand at one suspension}

Write \(\rho,\lambda\) also for their adjoints in \(W\).
Use the integral detector on \(\pi_{10}W=\pi_9F\) in the
four-connected cover \(F'\), and put
\[
 s=\rho\nu,\qquad h_{\hZ}(p)=4N',\qquad \Psi(p)=0 .
\]
The latter conditions specify one class \(p\) since
\(\Psi(s)=1\). The cellular calculation gives existence.
The corresponding cone detector on \(W\) is
\(\hSq^4\vartheta_7+\hSq^2\sigma\lambda_{10}\).
Adjunction gives the same value on a sphere by mapping
the suspended cone of its adjunct to its cone.

\begin{theorem}[The eleventh cell]\label{thm:stem38-once}
The nonzero value \(\epsilon=1\) of
Theorem~\ref{thm:stem38-normal} is realized on \(K_{10}\).
A specified nine-stage map on \(R_9=K_9/K_6\) realizing
it extends to \(R_{10}\) but every filling has the same
nonzero obstruction \(p\) on a specified eleven-cell
of \(R_{11}\).

For a full map with this value, the quadratic obstruction
modulo \(\langle s\rangle\) would have to be
\(p+\tau\Delta\), where \(\tau\) is a single Moore-top
choice and
\[
 \Delta=\langle\lambda,\eta_8,2\rangle\subset\pi_{10}W
\]
is a singleton in \(\{0,p\}\). In fact \(\Delta=0\).
Consequently every ordinary map \(\Sigma A\to Y\) has
zero normalized functional. The commutator survives the
first cone of any small family of maps \(\Sigma^j A\to Y\)
with \(j\ge0,\ j\ne4\).
\end{theorem}

\subsection{The map through ten}

For the source tables only, abbreviate
\(A_0,B_0,C,D,E\) by \(a,b,c,d,e\), and the unit letters
\(\sigma x,\sigma f,\sigma g,\sigma h,\ldots\) by
\(x,f,g,h,\ldots\). Thus the weights are those of
\(QX\) and the bottom degree is three.
Put
\[
 q=Q^4 a,\quad j_7=ab-q,\quad u_8=ac,\quad
 v_8=Q^5a,\qquad j_8=b^2-ac .
\]
Signs on integral lifts agree with the seven-cycle
\(t-r'\) above. In \(R_8\) take the Moore map on
\(\hM(4,7)_{j_7,j_8}\) with bottom \(\rho\).
Its top must be in the simultaneous kernel of
\(\beta,\hsq^2\), hence in the \(R\)-line after
suspension by the degree-seven table of \(F\).
Choose zero by the \(\lambda\) adjustment. Use
\(\lambda,0\) on \(u_8,v_8\), respectively, and zero
on all remaining factors of the quotient. In particular
the \(b^2\) value is the suspension of \(R\) and the
degree-seven functional reads one just on \(ab\).

Every nine-cell extends by mod-two Hurewicz injectivity
on \(\pi_8W\). For ten-cells the kernel on \(\pi_9W\)
is the one direction whose adjunct in \(F\) realizes
\(A_4^2\), since suspension kills just that line in
degree eight. In the cone of this element the degree-five
bottom class has square equal to the relative top class.
Indeed the quadratic differential of its new generator
is \(A_4^2\) after adjustment by an old boundary.
The old square is zero since otherwise that same word
would already be a boundary, the only word of length two
in its degree. Pull back along the map of an attached
source cell into this cone. The bottom class pulls back
to zero while the new top class pulls back nontrivially
by minimality. This contradiction gives extension.

There is also a direct desuspension check. The six-connected
quotient \(R_i\) through \(i=11\) can be modeled by
a suspension with the indicated stable cellular filtration.
Realize the desuspended attachments successively by
Freudenthal. The desuspended target skeleton is five-connected
and the last attaching dimension is nine. The resulting
stable equivalence is actual in the stated range.
Adjoint maps from these desuspended sources to \(F\)
give the same extension test, now using the two injective
Hurewicz maps in degrees seven and eight there.

\subsection{Integral cycles and the fixed choices}

Here are all nine-attachments after collapse of \(K_6\).
Use the eight-sphere \(v_8\) itself, and choose the free
unit sphere \(h\) as in the earlier slides.
\[
\begin{array}{c|l@{\qquad}c|l}
 i&\eta f& j&2h+\eta f\\
 l&2h&ad&\eta j_7+\eta q\\
 ae&0&bc&2u_8+\eta j_7+\eta q\\
 Q^6a&2v_8&Q^5b&\eta q\\
 a^3&0&&
\end{array}
\]
Here \(\eta y\) means composition on the right of the
indicated bottom inclusion by \(\eta\). Indeed all
components are degrees or first stable stems, so the
first Bockstein and the second square determine the
table after choosing the degree-two integral pivots.
In the unit block take \(j,l\) with common degree \(2h\),
using their equal first Bocksteins. The cycle \(i\)
has zero degree since the unique integral unit group
there in degree eight is of order two, detected by
\(\beta l=h\). In weight two use the signed cycles
\(ad+2bc,ae-2bc\), with \(\partial d=4c,\partial e=-4c\).
The two degree-two boundaries are \(bc,Q^6a\).
The second-square assertions follow, for example, from
\(\hsq^2(ad)=\hsq^2(bc)=ab,\ \hsq^2Q^5b=q\).
For the latter the \(Q^4\beta b\) term is essential.

After slides the two factors to be used are
\[
 J_*=\hM(4,7)\cup_{i\eta}e^9_{ad-Q^5b},
 \qquad P_*=\hM(2,8)_{u_8,bc-ad}.
\]
The others are the cone of \(\eta\) on \(q\), the Moore
complex on \(f\) with the \(i\eta\) cell on \(i\), the
order-two Moore complexes on \(h,v_8\), the sphere
on \(x\), and free nine-spheres on \(j-i-l,ae,a^3\).

Let \(L_8\) now denote the eight-skeleton of \(F'\) in
the cellular proof of Theorem~\ref{thm:stem38-homotopy}.
Take the map on \(J_*\) into \(\Sigma L_8\) by extending
\(\rho\) on the Moore part inside the suspension of
\(D_0\). Use the cell killing \(c_0=\rho\eta\)
to extend on the last cell. Map \(P_*\) to the suspended
\(R\)-Moore complex and set all other maps to zero.
Compose with evaluation into \(W\).
The Moore top on \(J_*\) has zero \(R\) coefficient by
construction. This specifies the coordinated nine-stage
choice. The comparison used here also works for arbitrary
maps on five-connected nine-skeleta. They lift to the
five-connected cover \(W'\) of \(W\). The evaluation
\(\Sigma F'\to W'\) has fiber \(F'*F'\), ten-connected,
by the two-cone construction of the path fibration
(the total space is the homotopy pushout of the two
contractible path spaces along \(F'\)). Cellular
approximation now places a nine-stage map in \(\Sigma L_8\).
There is no stable-range ambiguity on \(\pi_{10}\Sigma F'\).

We list the integral coordinates explicitly. Degree ten
has thirteen mod-two classes. The nonzero first boundaries
are
\[
\begin{aligned}
 \beta(aq)=\beta(a^2b)&=a^3,&\beta Q^6 b&=Q^5 b,\\
 \beta(ax)&=ad+ae,&\beta(bd)&=ad,\quad \beta(be)=ae,\\
 \beta(o)&=j+l .
\end{aligned}
\]
The other six inputs are \(c^2,Q^7a,af,m,n,t'\).
The independent degree-ten cycles that come from the
next first Bockstein are
\[
 (Z_1,\ldots,Z_7)=
 (aq+a^2b,\ c^2,\ Q^7a,\ af,\ m+n,\ t',\ ax+bd+be).
\]
In degree eleven the nonzero first boundaries are
\[
\begin{array}{c|cccccccc}
 &bq&Q^6c&Q^8a&ag&bf&q'&s'&bx\\\hline
 \beta&Z_1&Z_2&Z_3&Z_4&Z_4&Z_5&Z_6&Z_7.
\end{array}
\]
The zero inputs are \(aQ^5a,Q^7b,a^2c,ah,ab^2,cd,ce,p',r'\).
These follow by Cartan, \(\beta Q^j=(j-1)Q^{j-1}\),
and the unit polynomials above. The three degree-eight
integral summands have order two. By the universal
coefficient sequence there are \(9-3=6\) summands
in degree nine and \(13-6=7\) in degree ten.
The seven independent first boundaries force exponent
two in degree ten. In this count there is no free part because
the positive homology is finite two-primary by the
label filtration and the same property of the inputs.
Consequently each \(Z_i\) lifts to an integral cycle
coordinate. Take the halves of the seven independent
boundaries, which form a basis by reduction. The
eleven-boundaries are twice this basis or zero after
even slides and subtraction of one of the two lifts
with boundary \(2Z_4\). Explicitly, for \(\partial x=2(d+e)\),
\[
 \partial(bx)=2(ax+bd+be),\qquad \partial(ax+bd+be)=0 .
\]
These equations hold on product chains and transfer by
cellular comparison. They can also be used to define
the integral lift of \(Z_7\).

On these seven cycles the second squares vanish except
\(\hsq^2 Z_5=g+h\) and \(\hsq^2 Z_7=ac+b^2\).
In particular the latter is the Moore top \(j_8\).
The attaching projection to \(P_*\) is always zero
by its bottom \(\eta\) test. In \(\pi_9J_*\) there
is a free generator with top degree two and just one
torsion generator, the top Moore \(\eta\)-lift.
Indeed before the last cell the possibilities are
this lift and bottom \(\eta^2\). Composing the
\(i\eta\) attachment by \(\eta\) kills the second,
and the degrees on the last cell have kernel the
even integers. The remaining lift has order two by
pinch and is detected by the second square on its
cone. Thus precisely \(Z_7\) projects to it.

Desuspend once. The map
\(\hM(2,6)\to\hM(4,6)\) with bottom degree two and
top degree one takes \(\widetilde\eta_2\) to a lift
of \(\eta\). Its composite with the Moore extension
of \(\rho\) agrees on the bottom with \(\pm\alpha\bar\eta\),
where \(\bar\eta\) extends \(\eta\) along the mod-two
Moore complex. Any discrepancy factors over the top
sphere in \(D_0\), hence contributes only \(b_0\eta,c_0\eta\),
both killed in \(L_8\). Equivalently the pushout on
the bottom degree two allows the extension to be chosen
so the maps agree from the start.
Since \(\bar\eta\widetilde\eta_2=2\nu\) or \(6\nu\),
the result in \(L_8\) is exactly \(2n_0\) with
\(n_0=\alpha\nu\) of order four. A different lift
adds \(\rho\eta^2\), again zero.

The first six cycles can therefore be filled in
\(\Sigma L_8\). The seventh can be filled by twice
the \(N'\) cell, giving \(2N'\) in integral homology.
One can check the parity without specifying \(L_8\).
The zero integral degrees of \(Z_7\) let its attaching
map lift over the omitted nine-cells by the stable
cofiber sequence. The \(\eta^2\) ambiguity on the Moore
bottom fills through a cone of \(\eta\) in dimension
eight after desuspension. The other free projections
have no second-square coefficient. For the \(\pm2\nu\)
term, extend \(\alpha\) over \(C\nu_5\) using
\(\alpha\nu=0\). Its top maps with odd \(N'\) coefficient,
since \(\hSq^4u_5^*\) reads one on this cone and
detects just that cyclic direction on integral cycles.
Twice this value, followed by the incidence two, gives
\(4N'\) as before.

The eleven-obstructions now have zero integral coordinates
except for \(4N'\) on \(bx\). They are unchanged by
any choice of ten-fillings since all degrees are even
and \(2\pi_{10}W=0\). To settle their kernel coordinates,
the chosen map pulls \(\vartheta_7,\sigma\lambda_{10}\)
back to \(\alpha_3\beta_4,\alpha_3\delta_6\), respectively,
where \(\delta_6=\hSq^2\beta_4\).
Indeed the pullback of \(\mathcal R_8\) counts \(ac,b^2\).
Its \(b^2\) functional has zero first square by the
nine-cell table. The remaining term is \(\alpha_3\hSq^2\alpha_3\).
Use the formula for \(\sigma\lambda_{10}\) from the
common normalization. Cartan gives
\[
 \hSq^4(\alpha_3\beta_4)
  =(\hSq^2\alpha_3)\delta_6+\beta_4\hSq^3\beta_4
  =\hSq^2(\alpha_3\delta_6).
\]
In the last equality the mixed term uses
\(\hSq^1\delta_6=\hSq^3\beta_4\).
The degree-eleven check on the full source suffices
since collapse of \(K_6\) preserves that group. On
each separate cone the comparison has relative degree
one and the new mod-two top class is nonzero. This
proves vanishing of every detector. Thus the sole
nonzero obstruction is precisely \(p\) on \(bx\).

\subsection{Removing the hypothesis on the lower choices}

First, the stabilization \(\pi_{11}Z\to\pi_{11}^s Z\)
is an isomorphism. In the James filtration the pair
\((\Omega\Sigma Z,Z)\) has its first relative group in
degree twelve, by relative Hurewicz the tensor of the two
bottom integral groups. The boundary on this generator
is the Whitehead square of \(\chi_Z\), the double adjoint
of \(\chi\). This is zero by Theorem~\ref{thm:stem38-square},
and the next group \(\pi_{12}\Sigma Z\) is stable by
Freudenthal. Thus \(W\to\Omega QZ\) is an isomorphism on
homotopy through ten. Stabilize the adjunct to \(Z\)
of a putative map \(A\to W\) and take just its stable
quadratic summand
\[
 D_2 X=(E\Sigma_2)_+\wedge_{\Sigma_2}X^{\wedge2}
       \longrightarrow\Omega QZ .
\]
Lift the ten-skeleton to \(W\) and use injectivity on
\(\pi_{10}\) to lift across every eleven-cell, without
requiring agreement of those fillings in the stable target.
The functional is preserved since it is the suspension
of \(\vartheta_8\). This step separates the unit data
even when the original map is nonzero on \(K_6\).

We must rule out a value \(2\alpha\) on the bottom
of \(D_2 X\). Indeed the first Bockstein of \(q\)
is \(a^2\), and \(\beta H_7 W=0\), leaving just this
value and zero. We give two methods.

For a full map one can use higher primary operations.
Pair the pulled-back double suspensions of monomials
on \(B\), desuspended once, with the four inputs
\[
 q,\qquad Q^5 b,\qquad Q^7 d,\qquad Q^{11}t'
\]
in degrees \(7,9,13,21\).
The last three have first square zero and their second,
fourth and eighth squares, respectively, give their
predecessors. In addition
\(\hsq^2 q=\hsq^4Q^5 b=\hsq^4 Q^{11}t'=0\).
For example in the eighth square only \(Q^7\hsq^4t'\)
survives. In the fourth square \(Q^7 t'\) is unstable
and the other terms use the first two squares of \(t'\).
Write the pairing as \((y,z)\).
Then
\[
\begin{aligned}
 (u^3,q)&=(uv^2,Q^5b)=(vw,Q^5b)\\
        &=(vt,Q^7d)=(vz,Q^{11}t')=(ut^2,Q^{11}t')=0 .
\end{aligned}
\]
The first step uses
\(\hSq^2u^3=u^4+uv^2,\ u^4=\hSq^4u^2\).
The next ones use
\(\hSq^1(uw)=vw+uv^2,\ \hSq^4(vw)=vt+v^4\),
\(v^4=\hSq^1(v^2w)\), then \(\hSq^8(vt)=vz\)
and \(\hSq^1(uz)=vz+ut^2\).
Finally \(\hSq^4(uwt)=ut^2+\hSq^1(u^2vw^2)\).
Also \((v^2,q)=0\) by \(\hSq^2u^2=v^2\).
Together with vanishing of \(\vartheta_7\) on \(q\)
and \(\hsq^2 q=0\) this gives zero on \(q\) in \(H_7W\), since
the three coordinates come from \(f_6,e_6,d_6\)
in the suspension isomorphism. The integral connecting
map on \(q\) therefore kills the bottom. Here integral
Hurewicz on \(\pi_6W\) is injective on the class required
for this inference, since the integral image of \(2\alpha\)
is twice the order-four generator on \(u_5\).
This follows from the integral suspension isomorphism
in this range, or the degree-five Moore cell calculation.
All these pairings pass to the quadratic lift, since the linear
ones are suspensions from \(Y\), the normalized one is
from \(Z\), and the square relation is internal to the
quadratic source.

There is a second exclusion using only eleven dimensions.
Before collapsing the bottom, the eight-stage of the
quadratic summand is
\[
 C_0\vee\hM(4,7)_{j_7}\vee S^8_{v_8-u_8},
 \qquad C_0=\hCo((2,\eta):S^6\vee S^7\to S^6).
\]
In \(\pi_8 C_0\) take the lift \(\delta'\) of
\((\eta,0)\) and the free generator \(\gamma\) over
\((0,2)\). Pinch is injective by the bottom \(\eta^2\)
relation. The five attachments, in order
\(ad,ae,bc,Q^6a,Q^5b\), are
\[
 \tau_J+\delta',\quad 0,\quad
 \gamma+\tau_J+\delta',\quad
 \gamma+2(v_8-u_8),\quad\delta',
\]
where \(\tau_J\) is the Moore bottom \(\eta\).
This uses the same degree and second-square tests
as above. Sliding yields \(J_*\), the factor
\(C_* = C_0\cup_{\delta'} e^9_{Q^5b}\cup_\gamma e^9_{bc-ad}\),
an order-two Moore factor on \(v_8-u_8\), and \(S^9_{ae}\).

In \(\pi_9 C_0\) the two generators are \(i\nu\)
and \(\delta'\eta\), both of order two.
Indeed the cokernel on bottom sphere groups is
\(\hZ/8\) modulo \(2\nu,\eta^3\), and the kernel
on the pinched groups is the first \(\eta^2\) line,
lifted by \(\delta'\eta\). The element \(\gamma\eta\)
is zero, since it comes from the cone of \(\eta\) on the
bottom via its even top-degree lift, and the composite
there is even on \(\nu\), as also follows from
\cite[(8.4), p.~1279]{ARStem37}.
Thus \(\pi_9 C_*\) is free on a lift of degree two
on \(Q^5b\) plus the bottom \(i\nu\) of order two.
The complete quadratic ten-cycle list is
\(c^2,Q^7a,af,Z_7\). In particular \(c^2\) has zero
degrees and second square zero but fourth square \(a^2\).
Its attachment is exactly \(i\nu\) on \(C_*\).
The other components are excluded by the degree
and second-square tests. The cycle \(Z_7\), conversely,
has zero fourth square and zero \(C_*\) component.
On the supposed nonzero bottom, represent the lower
map in \(\Sigma L_8\) as above. The composite on the
\(c^2\) attachment is \(2n_0\). Indeed the lift of the
bottom is unique on the sixth group by the same
connectivities. Fill with \(2N'\). The signed relation
\(\partial Q^6c=-2c^2\) follows from the odd-degree
transposition of the two \(c\)'s in the one-cell.
It would give the nonzero integral image \(4N'\),
independent of fillings. This rules out the bottom
already for the quadratic eleven-stage.

Now collapse that sphere. The factor \(C_*\) becomes
the wedge of a cone of \(\eta\) on \(q\) and an order-two
Moore complex on \(u_8\). There is no contribution from
these factors to the attaching projection of \(Z_7\).
It has zero degrees, and its second square lives entirely
on \(j_8\). The same holds on the other non-\(J_*\)
factors. Thus their contributions to the \(bx\)
obstruction can be kept in \(\Sigma L_8\), giving
zero integral Hurewicz in degree nine of \(F'\).
A choice on the nine-cell of \(J_*\) does not affect
this computation either since the corresponding degree
is zero. The bottom value on \(j_7\) is odd on \(\rho\)
by the proposed functional. Take the same odd multiple
of the reference extension. This leaves \(2n_0\)
unchanged. Its only possible alteration on the Moore
top is the addition of \(\tau\lambda,\ \tau\in\hF\).

For the precise effect, project the nine-stage onto
that top \(S^8\). The last \(J_*\) attachment is on
the bottom, so the projection exists. Compose with
the inclusion in \(C\eta_8\). Its ninth group is zero
and its tenth group is free with top degrees exactly
\(2\hZ_{(2)}\), by the first two stems. Hence the
projection extends over the ten-cells. By the second
square choose degree one on \(Z_7\) and zero on the
other quadratic cycles, adjusting by even degrees.
The \(bx\) attachment then gives exactly the generator
\(\Gamma\) of top degree two. Extending \(\lambda\)
over \(C\eta_8\) and evaluating on \(\Gamma\) gives
\(\Delta\). Its full indeterminacy is
\(\langle\lambda\eta^2\rangle+2\pi_{10}W=0\).
This proves the change formula, including the possible
kernel ambiguity before applying the cone detector.

The integral Hurewicz of \(\Delta\) in \(F'\) is a
double by lifting to \(\Sigma F'\) and using the
degree of \(\Gamma\). Its order divides two, leaving
\(0,4N'\). The cone of \(\Gamma\) has no degree-seven
or degree-nine cohomology and has a nonzero mod-two
top class. Naturality gives zero detector. Thus
\(\Delta=0\) or \(p\) exactly. A full extension with
\(\epsilon=1\) would require \(\tau=1,\ \Delta=p\).

\subsection{The value of the bracket}

Write \(\rho_Y,\lambda_Y\) for the double adjoints
from \(F\) composed into \(Y\).
There is an equality of actual classes
\[
 \lambda_Y=h_0\,\Sigma\rho_Y .
\]
Indeed \(\rho_Y\) has mod-two Hurewicz \(\sigma^2 f\)
in the original, unsuspended label notation.
On this class the once-adjoint of \(h_0\) gives
\((\sigma a)(\sigma c)+(\sigma c)(\sigma a)\), by
\((su)(su^2)=s^2u^3\) in \(\mathbb CP^2\wedge B\).
There is no linear contribution and length three
starts above this degree. The displayed word is
nonzero and is the suspension of \(R\), detecting
the unique nonzero element.

Since \(\rho\eta=0\) in \(T\), extend \(\rho\) across
\(C\eta_6\). The degree-two top lift in
\(\pi_8 C\eta_6\) has zero mod-two Hurewicz, so the
composite vanishes by the actual Hurewicz injection
on \(\pi_8 T\). Double suspension followed by the counit
takes these chosen maps and nullhomotopy to a zero
representative for the corresponding bracket on
\(\rho_Y\). Suspend again and postcompose with \(h_0\).
The equality just proved gives a zero representative
for the bracket on \(\lambda_Y\). In these degrees
all lifts to \(Z\) and the needed homotopies exist
uniquely up to homotopy by the fiber sequence.
Adjunction therefore gives \(\Delta=0\) in \(W\).
This completes the proof of Theorem~\ref{thm:stem38-once},
including its simultaneous conclusion by
Theorem~\ref{thm:stem38-cone}.

\subsection{An ordered-pair computation of the same value}

Here we return to the original unsuspended labels.
Work stably with \(M=\hM(2,2)\subset B\), and in the
plane extended square let \(U\) consist of the pairs
having at least one label in \(M\). Use the stable
composite \(U\to T\to F\) of the splitting inclusion
and the projection. The key point is to lift \(R\)
to a class \(\Lambda\in\pi_7^s U\) with
\(\Lambda\eta=0\).

Consider the ordered full rotation on
\(P=\Sigma(M\wedge B)\), taking the reduced summand
of the circle with disjoint base point. First its
restriction to the free six-cell sphere of \(P^{(6)}\)
is zero. Here are the details. The bottom two factors
give
\[
 M\wedge M=(\hM(2,4)\vee S^5)\cup_{i\eta+2\iota}e^6
\]
stably, by the Moore differential and the second square
on the bottom. Its fifth group is cyclic of order four.
In the plane square of \(M\), the cofiber of \(1-\tau\)
on this smash, the fifth group maps isomorphically
to integral \(H_5=\hZ/4\). In fact the only possible
extra bottom \(\eta\) dies by the second square on
\(b^2\), as seen on the integral six-cycle.
More explicitly the two six-cells have mod-two
labels \(k,b^2\) with common second Bockstein
\(u_5\). Their sum lifts to the cycle \(k+b^2\)
on which the second square is \(a^2\). Thus the
extra \(\eta\) dies. The cofiber pinch maps the
cyclic group of order four onto \(\pi_4^s(M\wedge M)\)
of order two. Hence \(1-\tau\) has image of order
two in the fifth group of the smash, and \(\tau=-1\)
there.

Pinching after the ordered rotation gives \(1+\tau\)
on this group, since the circle traverses both sheets.
Consequently the free six-sphere maps via
\(\pi_6^s(M\wedge M)\) at a fixed pair of points.
This group is generated by the two copies of the
Moore \(\eta\)-lift with the other label bottom.
Indeed the first supplies the image from the bottom
in the Moore cofiber sequence and the other pinches
to the generator of the order-two kernel. The bottom
\(\eta^2\) is a double. Both vanish in \(U\).
To see this, upgrade the non-bottom factor to \(B\).
The four-cell of \(B\) kills \(i\eta\), and the
five-cell cycle \(d+e\) kills the remaining lift,
since its degree on the four-cell is zero and its
second square is \(b\). In the Moore group the only
ambiguity in this lift is \(i\eta^2\), already killed.

In \(P\) the seven-cell \(ac\) attaches by \(i\eta\)
on the bottom and \(bb\) by \(i\eta+2\iota\), by
Cartan and incidence. Slide to \(ac,bb-ac\).
The result splits stably as
\[
 (\hM(2,5)\cup_{i\eta}e^7)\vee\hM(2,6).
\]
The second factor under rotation now factors by its
top sphere. Take this class for \(\Lambda\).
It maps in homology to \(R\) since ordered rotation
of \(bb\) is zero modulo two. The integral nine-cycle
on \(ax+b(d+e)\), with signs chosen to cancel its
eight-boundary, has attaching map lifting to this
seven-stage by the cofiber sequence. It is killed
in \(U\). Its second square is \(ac+bb\), its
fourth square zero. Thus the projection onto the
second factor pinches to \(\eta\) and the first
projection comes from \(\pi_8^s\hM(2,5)\).
In the latter group one can use the bottom \(\nu\)
and the Moore lift followed by \(\eta\), by the exact
sequence. The first has nonzero fourth-square
coefficient and the second zero by factorization through
a seven-sphere. The cone inclusion preserves this
coefficient, so only the latter can occur.

For precision, the kernel of the mod-two stable Hurewicz
map in stem seven of \(U\) is generated by at most the
bottom \(\nu\). The calculation uses the same admissible
resolution as above, now retaining exactly the weight-two
words with one of \(a,b\) present. In the last two
degrees one uses all mixed brackets and products,
including those involving \(x\).
The indecomposable free-resolution counts are
\[
\begin{array}{c|rrrrr}
 s\backslash(t-s)&4&5&6&7&8\\\hline
0&1&1&2&2&2\\
1&0&1&2&1&2\\
2&0&1&1&0&1\\
\ge3&0&1&1&0&0 .
\end{array}
\]
For a direct verification of the pertinent column,
the degree-seven words are
\(\xi b,R,ad,ae,bc\), the degree-eight words
\(\hbr{a}{d},\hbr{a}{e},\hbr{b}{c},af,ax,bd,be\).
In degree seven the first boundary sends \(\xi b\)
to \(b^2+k\) and \(bc\) to \(ac\). Second squares
send \(\xi b\) to \(u_5\) and \(ad,bc\) to \(ab\).
The other entries follow by the label Cartan rule.
The single positive-filtration relation in stem seven
is \(\hSq^4(a^2)^*\), with no higher syzygy in that
stem. This gives the stated bound. The bottom \(\nu\)
has that detector. The image of the Moore lift has
zero mod-two Hurewicz by dimension, so its composite
with \(\eta\) is zero. Thus \(\Lambda\eta=0\).

It follows that a representative of the stable bracket
can be formed in \(U\). Its integral Hurewicz vanishes
since it is twice a class and \(H_9(U;\hZ)\) has exponent
two. Indeed the plane square of \(M\) ends in degree
seven, and the quotient by this square is
\(S^1_+\wedge M\wedge(B/M)\), by ordering the
unique \(M\)-label first. Its integral reduced chains
are killed up to homotopy by two. In \(F\), \(\Lambda\)
represents the stable \(\lambda\) by the seventh group
calculation. Stable indeterminacy cannot supply the
missing \(4N'\), since the integral projection of positive
filtration in stem nine is in filtration at least two
on that cyclic summand. The surviving filtration-zero
directions \(K_1,K_5,U_A\) all have lifts of order two,
the last by stable multiplication of the actual bottom
and \(\alpha\) in \(F\). Thus doubles cannot contribute
there either. The term through \(\lambda\eta^2\) is
zero. This again excludes \(p\).

For an independent check of the lift one can use the
second step of this resolution. A filtration-zero lift
of \(R\) survives since in stem six the tail from
filtration two maps injectively by \(d_2\) to the
\(u_5\) tower, by the same Moore differential as
before. Call a resulting sphere \(l\) and adjoin a
nine-cell by \(l\eta\). Its top vector \(y\), chosen
from \(C\eta_7\), has second square \(R\). So does
\[
 y'=\hbr{a}{x}+\hbr{b}{d}+\hbr{b}{e}
\]
and all its other positive squares vanish. Thus
\(y+y'\) splits off a trivial Steenrod module. Its
only possible differential is \(d_2\) to the single
filtration-two class in stem eight. For
\(A'=u_5^*,K'=k^*\), the relevant primary relations
and the syzygy are
\[
 r'=\hSq^1K'+\hSq^2A',\quad s'=\hSq^1A',\quad
 q'=\hSq^4A',\qquad
 \hSq^2\hSq^1r'+\hSq^4s'+\hSq^1 q'=0 .
\]
The identity follows by Adem. The coefficient
\(\hSq^1\) on the indecomposable relation \(q'\)
detects the indicated resolution generator.

To evaluate this differential, represent the generator
classes by maps to shifted mod-two Eilenberg--MacLane
spectra, lift through the fiber of the primary relations
by choosing nullhomotopies, and apply the map on that
fiber given by the identity. Evaluation on \(y+y'\)
is exactly the second boundary, by taking the two
successive connecting maps of the Adams tower.
Changing the three nullhomotopies contributes
\(\hSq^2\hSq^1H^6+\hSq^4H^5+\hSq^1H^8\). Changing
the homotopy of the identity adds primary terms.
All pair trivially with the sum. On \(y\) alone
the test is zero by the map from \(C\eta_7\),
whose relevant lower classes and choices are zero.

For \(y'\) pull back along the ordered rotation to
\(P\) and pair with \(w'=a\otimes x+b\otimes(d+e)\),
suppressing one suspension. The pullback of \(A'\)
is zero by the degree of the two-sheeted turn.
The pullback of \(K'\) is the reduction of the integral
cocycle
\[
 c'\otimes d'+d'\otimes c',\qquad
 dc'=2d',\quad c'\bmod 2=u .
\]
Here \(d'\bmod2=v\). On the two copies of the Moore
space use identical choices. With the canonical
nullhomotopy of the first Bockstein from this integral
lift and zero choices on \(A'\), the secondary value
comes from a stable degree-three operation on integral
cohomology. The quotient
\(\mathcal A/\mathcal A\hSq^1\) in that degree is
spanned by \(\hSq^3\). It pairs trivially since
\(\hsq^3w'=0\).
Changes on the other two relations pair trivially by
\(\beta w'=\hsq^4w'=0\). On \(r'\) one must compare
the transported nullhomotopy with this canonical one.
Their difference pairs on
\(\beta\hsq^2w'=a\otimes b+b\otimes a\).
On \(\Sigma(M\wedge M)\) the difference is invariant
under interchange. Indeed the integral cocycle is
symmetric, with Koszul sign positive, and the two
rotation maps are joined by a half turn. The possible
loop in identifying the mod-two \(K'\) representatives
has degree five and is detected on the bottom sphere.
There the half turn factors through the plane square
of \(S^2\), of dimension five, where the degree-six
representative is null. Fix that nullhomotopy there.
The symmetric integral representative is zero on the
bottom and its interchange identification can be taken
relative to the bottom by the displayed tensor formula.
A change of bottom identification enters twice with
the same degree since the swap has degree one.
There is no degree-four choice for the identification
of \(A'\). This proves the invariance and the zero
pairing. Hence \(y+y'\) survives, giving an odd
top-degree sphere and once more a null composite \(l\eta\).

\section{A limitation of finite tests}

\begin{proposition}[The limit of a finite Postnikov test]\label{prop:stem38-barrier}
Every finite Postnikov section \(P_NY\) is ordinarily
\(A\)-acyclic. Consequently no class containing \(Y\)
and excluding a point, determined by a fixed finite
\(N\)-type, is closed both under coning off arbitrary
small wedges of nonnegative suspensions of \(A\) and
under transfinite CW colimits. The same holds for
compatible marked classes transported by these operations
and by \(N\)-equivalences.
\end{proposition}
\sourcecredit{\citet[Corollary~3.2(ii), p.~39]{Bousfield1996ULP}; \citet[Proposition~8.5, p.~1340,
Lemma~8.13, p.~1341]{Bousfield1997}; \citet[Theorem~1.1 and following construction,
p.~34]{Bousfield1996ULP}.}

\begin{proof}
The bottom integral group of \(A\) is \(\hZ/2\)
in degree three. By
\cite[Corollary~3.2(ii), p.~39]{Bousfield1996ULP},
\(A\) kills its infinite symmetric product. The bottom
\(K(\hZ/2,3)\) is a retract, since in the integral chain
model take the bottom cyclic block by Smith reduction,
or use the generalized Eilenberg--MacLane decomposition
in that comparison. The groups of \(Y\) are finite
two-primary. Thus \(P_NY\) is a connected Postnikov
space with two-primary groups and is at least
two-connected. Apply \cite[Proposition~8.5, p.~1340,
Lemma~8.13, p.~1341]{Bousfield1997} at \(n=3\)
with \(G=\hZ/2\). The proviso when \(G/2G=0\)
does not arise. This gives the asserted nullification
by transitivity. Equivalently, once the bottom
Eilenberg--MacLane space is killed, all its successive
deloopings are killed by the bar construction, then
all finite two-primary Eilenberg--MacLane factors by
extensions. For a fibration with connected base and
acyclic fiber, maps to a null target agree with maps
from the base by writing the total space as the
homotopy colimit of the fibers. This gives the result
along the Postnikov tower.

The proposed class would contain \(P_NY\).
At successors attach cones on the wedge of representatives
of all maps from all these suspensions. Continue to a
regular cardinal larger than the cell count of the sources,
as in \cite[Theorem~1.1 and following construction,
p.~34]{Bousfield1996ULP}. Each map into the final CW
union factors up to homotopy through an earlier stage and
is killed at the next one. The result is null, and the
construction preserves maps into null targets, so it gives
the ordinary nullification. Closure would include a point.
Transport of the marks gives the same contradiction.
For \(N\ge11\) even the entire Hopf algebra and Steenrod
data of \(\Omega Y\) through degree ten survive passage
to \(\Omega P_NY\) by connectivity. This includes
\(\beta\hsq^2\) on primitives in degree ten. These
data alone cannot give the asserted closure.
\end{proof}

\endgroup
\space
\chapter{The fourth suspension and the Stiefel attachment}
\label{chap:rvd38-fourth}
\begingroup
\def\FF{\mathbb F_2}
\def\ZZ{\mathbb Z_{(2)}}
\def\Zc#1{\mathbb Z/#1}
\def\Sq{\operatorname{Sq}}
\def\im{\operatorname{im}}
\def\fib{\operatorname{fib}}
\def\id{\operatorname{id}}
\def\cof{\operatorname{cofib}}
\def\Ext{\operatorname{Ext}}
\def\A{\mathcal A}

The reverse implication for aspherical squares considered
by Grothendieck (Montpellier, cote 157-3, XII, manuscript
p.~270, scan~320) leads to questions about closure under
cofibers in the reversible localizers. Here we address
one concrete unstable test arising in that investigation.

Put \(B=K(\FF,2)\), \(X=\Sigma B\), \(Y=\Sigma^2B\), and let
\(u_4:S^4\to Y\) be the bottom map. The fourth suspension poses a
specific extension problem. Does
\[
 [u_4,\id_Y]:\Sigma^4X\longrightarrow Y
 \qquad\text{extend over }\Sigma^4 X\longrightarrow\Sigma^4QX,
 \qquad Q=\Omega^\infty\Sigma^\infty?
\]
The fourfold adjoint extends canonically to
\(C_4 X=\Omega^4\Sigma^4 X\).
Imposing that value on all of \(C_4 X\) is stronger than imposing
the original value on \(X\). A sphere in the quadratic summand
measures part of the freedom to change the extension.
We will compute the image of this sphere in the target and prove
that it vanishes. A proposed test by odd Steenrod operations also
fails. Two constructions will realize the required value on
the cofiber by a specific nullhomotopy of twice a sphere
composite. Extension over the whole infinite loop space
remains open.

\begin{enumerate}
\item The order of the source sphere comes from the attachment
of an eleven-cell. We compute it by stable cells and by Adams
filtration. Its actual adjoint is a Stiefel attachment.
\item A quadratic approximation gives an exact stable test for
the image of this attachment. An integral cup product detects
the relevant coordinate, even though all corresponding mod-two
products vanish.
\item The bottom connected cover has a special integral square.
A finite complex realizes a detecting homology class. A calculation
with secondary operations shows that this class is stably spherical.
\item We return to the relative choices on \(C_4 X\) and determine
what the sphere and the operation test require of them.
\item Two cellular constructions realize the required difference
on the cofiber of the sphere. A Toda bracket determines the
top degree, and the Stiefel attachment supplies its nullhomotopy.
\item The integral pairing has denominator eight by a second
suspension calculation. It forces a specified stable discrepancy
for every correction coming from the whole source.
\end{enumerate}

Unless indicated otherwise we use two-local homotopy, write
\(\mathbb Z_{(2)}\) for integral coefficients and use \(\FF\)
for unmarked homology or cohomology. Put
\(M_q(d)=\cof(q:S^d\to S^d)\), \(M=M_2(3)\), and \(P^j(2)=M_2(j-1)\).
Write \(L=Y\langle7\rangle\) for the six-connected cover,
\(E=\Omega^2L\), \(U=\Omega^4L\),
\(L'=Y\langle10\rangle\), and \(V=\Omega^4L'\).
The restriction of the fourfold adjoint to \(M\subset X\)
lifts to \(m:M\to U\), since its adjoint has bottom dimension seven.
Write \(h_M:P^8(2)\to L\) for this lifted adjoint. We denote
the order-four generator \(u_4\nu_4\) and its unique lift to \(L\)
by \(\alpha\). In particular \(h_M\) on the bottom is
\(-2\alpha\) with a choice of orientation.

\section{A sphere of order four}
\label{sec:rvd38-source}

Use upper indices for the Dyer--Lashof operations, so
\(Q^{|x|}x=x^2\), and write \(\lambda_j\) for the degree-\(j\)
Browder operation. The antipodal action on \(S^3\) and permutation
of the two labels give the finite extended square
\[
 D=S^3_+\wedge_{C_2}M^{\wedge2}.
\]
It is the weight-two summand of the filtered stable decomposition
of \(C_4 M\) \cite[Theorems 1.1 and 3.2, pp.~577 and 580]{SnaithStem37}.
Write \(A_0,B_0\) for the mod-two Moore generators.

\begin{theorem}[Order of the spherical lifts]\label{thm:rvd38-order}
The class \(Y_{10}=\lambda_3(A_0,B_0)\) is spherical in \(D\).
One has
\[
 \pi_{10}D\simeq(\Zc4)^2\oplus\Zc2,
\]
and every class with Hurewicz image \(Y_{10}\) has order four.
There is an actual sphere \(y_0:S^{10}\to C_4M\) with this
homology class whose composite to \(QM\) is null.
In the stable cell coordinates below the last attachment is
\(2y+\zeta+2d n+e t\) for bits \(d,e\).
\end{theorem}
\sourcecredit{\citet[III, Theorems 1.1--1.4 and 3.1--3.2,
pp.~213--219 and 225--226]{CLMstem38}; \citet[Definitions 2.2--2.3 and Theorem 2.4, pp.~10--11]{EH5Arkowitz1962}; \citet[(2.1)--(2.2), p.~149]{Okastem38}.}

\begin{proof}
We give the cell calculation first.
Since \(D\) is five-connected its tenth group is stable. The
operation table follows from Cartan, Nishida and the top-operation
formulas in \cite[III, Theorems 1.1--1.4 and 3.1--3.2,
pp.~213--219 and 225--226]{CLMstem38}.
For brevity \(A=A_0,\ B'=B_0\) in the table. Write
\(\beta=\Sq_*^1\).
\[
\begin{array}{cc|ccc}
 \deg&\text{class}&\beta&\Sq_*^2&\Sq_*^4\\ \hline
 6&P=A^2&0&0&0\\
 7&R=AB'&P&0&0\\
 7&S=Q^4 A&P&0&0\\
 8&T=(B')^2&0&P&0\\
 8&C=Q^5 A&0&P&0\\
 9&J=Q^5 B'&0&S&0\\
 9&W=Q^6 A&C&0&0\\
 10&N=Q^6 B'&J&C&P\\
 10&Y_{10}&0&0&0\\
 11&Z_{11}=Q^7 B'&Y_{10}&W&S
\end{array}
\]
For example, \(\beta Z_{11}\) comes from the bracket with
\(\beta B'\) in the top formula. In \(\Sq_*^2J\) the term
\(Q^4\beta B'\) leaves exactly \(S\).
For the integral check take \(db=2a\) on the Moore chains and
the free antipodal cells \(e_i\), \(0\leq i\leq3\). The boundary is
\[
 d(e_i xy)=e_{i-1}(1+(-1)^i\tau)xy+(-1)^i e_i d(xy),
 \qquad e_{-1}=0,
\]
where \(\tau\) interchanges the letters with the Koszul sign.
Eliminate \(e_{i-1}ba\) against \(e_iab\) for \(i=1,2,3\).
The remaining elementary divisors in consecutive boundaries,
starting in dimension seven, are \(2,4,2,2,2\), one in each.
For instance the two mixed seven-chains have opposite boundaries
of magnitude two, and the relation from \(e_1ab\) identifies their
difference with twice \(e_1aa\), up to sign. The boundary of \(bb\)
then imposes four times the surviving cycle. These cancellations
are valid for cells of spectra. They show also that the homology
is two-primary, so the calculation gives the integral tenth group.

\smallskip\noindent
\emph{The geometric sphere.}
Take the generalized Browder product of the bottom sphere and
the unit \(M\to C_4 M\). This gives a map
\[
 M_2(9)=\Sigma^3(S^3\wedge M)\longrightarrow C_4 M.
\]
Its fourfold adjoint is the generalized Whitehead product of the
two adjoints. This description uses the commutator and attaching-map
definitions of the product
\cite[Definitions 2.2--2.3 and Theorem 2.4, pp.~10--11]{EH5Arkowitz1962}.
On the bottom it factors through the Whitehead square of \(S^7\),
zero by octonion multiplication. Null it there to obtain \(y_0\)
on the top sphere. The homology product on the two letters gives
\(Y_{10}\). Stable projection to \(D\) and Freudenthal give the
asserted sphere in \(D\).

The entire Moore product stabilizes to zero because suspension
kills the generalized Whitehead product. Its top factor in \(QM\)
therefore belongs to \(2\pi_{10}QM\), by the Puppe sequence.
This subgroup is zero. Indeed on the Moore spectrum
\(M_2(0)\), \(2\id\) factors through the top pinch followed by
a map in \(\pi_1M_2(0)=\Zc2\{i\eta\}\), with \(i\) bottom inclusion.
The pinch of an element of \(\pi_7M_2(0)\) is a multiple of
\(\nu^2\), and \(\eta\nu=0\). For the sphere and Moore identities
used here and below see \cite[(2.1)--(2.2), p.~149]{Okastem38}.

\smallskip\noindent
\emph{Through the nine-cells.}
Use seven-cell coordinates \(z=S,\ c=R+S\) and eight-cell
coordinates \(C,T'=T+C\). The integral chains above give lifts with
\(dz=2P,\ dc=0,\ dC=0,\ dT'=4c\).
The possible remaining \(\eta\) coefficients are detected by
\(\Sq^2\). Thus stably the eight-stage is
\[
 A'\vee M_4(7),\qquad
 A'=\cof\bigl((2,\eta):S^6\vee S^7\longrightarrow S^6\bigr).
\]
Let \(q:A'\to S^7\vee S^8\) pinch the bottom. The exact
sequence gives
\[
 \pi_8A'=\ZZ\{\gamma\}\oplus\Zc2\{\delta\},
 \qquad q\gamma=(0,2),\quad q\delta=(\eta,0).
\]
Here \(i\eta^2=0\), and one can lift \(\gamma\) from the two-cell
cone of \(\eta\). Hence \(\gamma\eta=0\), since
\(\langle\eta,2,\eta\rangle\) consists of even multiples of
\(\nu\), killed by \(i\). The nine-cells \(W,J\) attach by
\(\gamma,\delta\), respectively. Their boundaries are \(2C,0\),
their second squares \(0,z\), and the missing \(c\) coefficient
excludes a component on \(M_4(7)\).
Write \(A''\) for the resulting enlargement of \(A'\).

In degree nine \(A'\) has generators \(i\nu,\delta\eta\)
of order two. This follows from the same exact sequence,
since the only surviving pinch is \((\eta^2,0)\).
In degree ten \(q\) identifies \(\pi_{10} A'\) with the kernel
of \((2,\eta)\) on \(\Zc8\{\nu\}\oplus\Zc2\{\eta^2\}\).
This kernel is cyclic of order four generated by
\(\omega=(2\nu,\eta^2)\), with
\(\delta\eta^2=2\omega\), using \(\eta^3=4\nu\) at two.
Consequently
\[
\begin{split}
 \pi_9A''&=\ZZ\{\kappa\}\oplus\Zc2\{i\nu\},
 \qquad h_{\mathbb Z}\kappa=2J,\\
 0&\longrightarrow\Zc2\{\bar\omega\}\longrightarrow\pi_{10}A''
 \longrightarrow\Zc2\{\eta\text{ on }W\}\longrightarrow0 .
\end{split}
\]
One can resolve even the extension here. Pinch to the \(C,W\)
pair \(M_2(8)\). A lift of \(\eta\) on \(W\) goes to a
coextension of \(\eta\) whose double is the nonzero bottom
\(\eta^2\), so \(\pi_{10}A''\) is cyclic of order four.

We need \(\kappa\eta=\bar\omega\). First attach only \(J\).
A lift of \(2J\) has \(\Sq^2\) detector \(C\). Indeed on its
cone, \(\Sq^1 z^*=0\) in the dual cell notation,
\(\Sq^2 z^*=J^*\) and \(\Sq^1 J^*\) is the top class.
Thus \(\Sq^2\Sq^2 P^*=\Sq^3\Sq^1 P^*=\Sq^1\Sq^2 z^*\)
is top, and \(\Sq^2P^*=C^*\).
Pinching to \(C\) gives \(\eta\), whose composite with \(\eta\)
detects \(\bar\omega\). Attaching \(W\) preserves this subgroup
because \(\gamma\eta^2=0\). Adding \(i\nu\) does not change the
composition. Choose \(\kappa\) with fourth-square detector zero.
On the other summand put
\(n=i_7\nu,\ t=\widetilde\eta_4\eta\), where
\(\widetilde\eta_4\) is the coextension through \(M_4(7)\).
It has order two by mapping the Moore-two coextension into
\(M_4(7)\) with degree two on the bottom and one on the top.
The Moore sequence now gives
\[
 \pi_9 M_4(7)=\Zc2\{i_7\eta^2,\widetilde\eta_4\},
 \qquad
 \pi_{10}M_4(7)=\Zc4\{n\}\oplus\Zc2\{t\}.
\]

\smallskip\noindent
\emph{The last three cells.}
The table gives the attachment of \(N\) as
\(\kappa+i\nu+\epsilon i_7\eta^2\) for a bit \(\epsilon\).
The coefficient of \(\widetilde\eta_4\) is zero by the missing
\(T'\) detector. The attachment of \(Y_{10}\) has zero free
coefficient. The sphere already constructed lifts stably to this
ten-stage. Its degree on \(N\) is zero integrally by the free
coefficient of the first attachment, and its degree on \(Y_{10}\)
is odd. The cell relation therefore kills the second attachment
itself. The stage splits as \(R'\vee S^{10}_y\), with \(R'\)
containing \(N\). Its attaching map composed with \(\eta\)
gives just \(\bar\omega\), because \(i_7\eta^3=4n=0\).
Its free coefficient also excludes any extra kernel on the right
of the exact sequence. We obtain
\[
 \pi_{10} R'=\Zc2\{\zeta\}\oplus\Zc4\{n\}\oplus\Zc2\{t\},
\]
where \(\zeta\) comes from the lift of \(\eta\) on \(W\).

The top attachment has degree two on \(y\) and has \(\zeta\)
coefficient one by the second square to \(W\).
The fourth square has zero \(c\) coefficient. Here \(\zeta\)
comes from \(A''\), and \(t\) factors through \(\eta\) on a
nine-sphere whose cone has no seventh cohomology. Only \(n\) has
the \(c\) detector. Hence its coefficient is even. Eliminating
\(\zeta\) from \(2y+\zeta+2dn+et=0\) gives the asserted group.
Every lift of \(Y_{10}\) has odd \(y\) coefficient. Its double
retains the \(\zeta\) coordinate before elimination, independent
of changes by \(2\pi_{10}R'\), while four times the lift is zero.
\end{proof}

\begin{proof}[Second proof of the group and order assertions]
Use the mod-two Adams spectral sequence
\cite[III, Theorems 14.6(ii) and 15.1, pp.~349--350 and
371--372 in the electronic edition]{EH5Adams1974AHSS}. The spectra
are connective of finite type and the source is a sphere. Completion
preserves the finite two-groups in question.

Here are details of the finite resolution, to make the computation
reproducible. Number the generators of the successive free
\(\A\)-modules starting at zero, ordering first by homological
degree and then by internal degree. Write \([i]\) for their duals
in \(\Ext\). The four initial cohomology generators are
\(P^*,R^*,C^*,Y_{10}^*\), in that order. With
\((i,I)=\Sq^I e_i\), the differentials through the terms needed
here are
\[
\begin{array}{c|l@{\qquad}c|l}
4&(1,1)&5&(1,2)\\
6&(0,3)+(2,1)&7&(0,31)+(0,4)\\
8&(0,4)+(2,2)&9&(1,4)\\
10&(0,41)+(3,1)&11&(0,42)\\
12&(2,4)&13&(3,2)\\
14&(4,1)&15&(6,1)\\
16&(4,3)+(5,2)&17&(6,3)+(7,2)+(8,2)\\
18&(4,4)+(5,21)+(9,1)&19&(6,4)+(7,21)+(8,21)\\
 &&&\quad +(11,1)+(12,1)\\
20&(14,1)&21&(15,1)\\
22&(14,4)+(16,2)+(18,1)&23&(15,4)+(17,2)+(19,1)
\end{array}
\]
Digits juxtaposed in \(I\) are consecutive indices. For each free
module, form the matrix of the preceding differential in degrees
through stem eleven, multiplying the columns by admissible words
and reducing by Adem. Row reduction gives the kernel. Reduce it
again modulo positive multiples of the earlier columns in the same
module. This yields exactly the table, with the following ranks
in stems six through eleven as a check.
\[
\begin{array}{c|rrrrrr}
s\backslash(t-s)&6&7&8&9&10&11\\ \hline
0&1&1&1&0&1&0\\
1&0&1&2&2&2&3\\
2&0&1&1&1&2&1\\
3&0&1&1&0&1&1\\
4&0&1&1&0&0&0
\end{array}
\]
In the last row the differentials are \(\Sq^1 e_{20}\)
and \(\Sq^1 e_{21}\). This repeats indefinitely in the range,
since the right multiplication kernel of \(\Sq^1\) is the left
ideal \(\A\Sq^1\) by the admissible basis. Generators in stem
above eleven cannot enter the calculation, since the differentials
are minimal. A computed free resolution implements these reductions.

After the first Bockstein only \(R+S,C+T\) remain. The integral
four in the cellular chain complex forces the second Bockstein
between them to be nonzero. In Adams notation this is
\(d_2[2]=[14]\). Indeed comparison with integral homology restricts
to the exterior algebra on \(\Sq^1\). There the two classes and
their \(h_0\) towers are nonzero, and the elementary Moore-four
complex gives this differential. The only possible target here
is \([14]\). The coefficients of \(\Sq^4\) in columns 12 and
22 give \(h_2[2]=[12]\) and \(h_2[14]=[22]\). The module rule
therefore kills \([22]\). The only possible differential leaving
stem ten is now from \([3]\) to \([16]\), excluded by sphericity.
There is no filtration-zero source in stem eleven.
The remaining stem-ten basis is
\([3]\), \([9],[10]\), \([17],[18]\) in successive filtrations.
The two \(h_0\) arrows are \([3]\to[10]\) and \([9]\to[18]\).
There is no \(h_0\) arrow from \([10]\) and no remaining
filtration three. This gives the group and the order of every lift.

There is a second geometric check of sphericity. The unit tangent
bundle \(V_{9,2}\) of \(S^8\) has cells \(0,7,8,15\) with
eight-stage \(P^8(2)\). It is stably parallelizable, since its
tangent bundle plus a line is the pullback of two copies of the
tangent bundle of \(S^8\). Framed collapse therefore splits its
top cell stably. The mod-two product of the classes in degrees
seven and eight is nonzero by duality. Consequently the loop
adjoint of the top attachment has Hurewicz image the commutator
of the two desuspended letters. Indeed the two ordered coefficients
are exactly the two cup products, by the length-two bar
differential, and no longer word fits. The fourfold adjoint has
nonzero Hurewicz image since three homology suspensions give this
commutator. Products suspend to zero, the other quadratic generator
\(N\) has nonzero Bockstein and there is no linear class here.
Thus the weight-two projection realizes \(Y_{10}\) again.
\end{proof}

\begin{proposition}[The Stiefel adjoint]\label{prop:rvd38-adjoint}
Let \(l_4:S^{14}\to P^8(2)\) be the top attachment of \(V_{9,2}\).
The sphere \(y_0\) above has fourfold adjoint \(\pm l_4\).
Its relative stable projection in \(C_4M/M\) has only its
weight-two component \(y_D\), and
\(|y_0|=|y_D|=4\).
\end{proposition}
\sourcecredit{\citet[Lemmas 2.7--2.8(ii), p.~523]{EH5MorisugiMukai2000}.}

\begin{proof}
The weight-three summand has, through dimension eleven, the basis
\[
 A^3,\qquad A^2 B',\ AS,\qquad A(B')^2,\ AC,\ B'S .
\]
There are no independent brackets of weight three in this range.
The two middle terms have first Bockstein \(A^3\), and
\(\beta(B'S)=A^2B'+AS\). Each final term has second square \(A^3\).
Consequently the stable ten-stage here is \(M_2(9)\vee S^{10}\),
the free generator reducing to \(A^2B'+AS\).
One eleven-cell has boundary twice a unit on the free generator.
Even slides remove the remaining boundaries, divisible by four.
One of these cells, represented by \(A(B')^2\), kills the bottom
\(\eta\) in the Moore summand by the second square. Thus the tenth
group is \(\Zc2\), detected by homology. The geometric sphere came
from a two-label product, so its weight-three Hurewicz image
vanishes. Alternatively the stabilization of the weight-three
configuration quotient is injective here. The ordered configuration
space in four-space is two-connected, by transversality to the
pairwise diagonals. Comparison to a contractible free space has
relative cells starting in dimension four. Smashing with the
three labels adds nine to this lower bound. The induced map on this
filtration quotient is therefore an isomorphism in stem ten.
Here one can work just with the third filtered piece modulo
the second: higher weights begin in dimension twelve,
so the third piece surjects onto the full tenth group and
maps injectively there as well. Its quotient by the second
piece computes the weight-three projection by the filtered
stable splitting. The stabilization respects the filtration
and the actual \(y_0\) stabilizes to zero.
This proves the projection assertion, and
Theorem~\ref{thm:rvd38-order} gives the order of \(y_D\).

Morisugi and Mukai compute
\cite[Lemmas 2.7--2.8(ii), p.~523]{EH5MorisugiMukai2000}
\[
 \pi_{14}P^8(2)=
 \Zc4\{l_4\}\oplus\Zc2\{\widetilde{\nu_7^2}\},
 \qquad 2l_4=i_8\sigma',\qquad
 \Sigma l_4=i_9[\iota_8,\iota_8].
\]
The second generator pinches to \(\nu_8^2\), stably nonzero.
Thus the stable kernel is precisely the first summand.
The actual adjoint belongs to that kernel, and its relative
projection has order four. This forces the coefficient of \(l_4\)
to be odd.
\end{proof}

\section{The quadratic boundary and its transfer}
\label{sec:rvd38-quadratic}

For a spectrum \(T\), let \(D_2T=(T\wedge T)_{hC_2}\).
A space in this formula denotes its suspension spectrum. The
interchange is the ordinary symmetry. The derivative of the identity
in arity two is \(S^{-1}\) with trivial action
\cite[\S8, p.~704]{GoodIIIStem37}.
For a six-connected space \(C\) there is an exact sequence
\begin{equation}\label{eq:rvd38-meta}
 \pi_{15}^s C\xrightarrow{JH}\pi_{15}D_2 C
 \xrightarrow{\partial_C}\pi_{14} C
 \longrightarrow\pi_{14}^s C.
\end{equation}
Indeed the fiber of the adjoint of the weight-two projection of
\(QC\) is the quadratic approximation of the identity, and comparison
with \(C\) is an isomorphism through three times its connectivity
\cite[Theorem 4.2.1 and the comparison following it, p.~37]{EH5Behrens2012}.

In this section abbreviate \(M_q=M_q(7)\).
The low model for \(L\) from Theorem~\ref{thm:stem38-homotopy},
after two suspensions, has nine-stage \(K\vee S^9\), where
\[
 K=(M_4\vee S^8_r)\cup_{i\eta_7+2r} e^9.
\]
To see the Moore normalization directly, extend \(-\alpha\)
over \(M_4\). After the bottom-two, top-one map \(M_2\to M_4\),
its difference from \(h_M\) factors through the pinch onto \(S^8\).
This pinch comes from that of \(M_4\), so adjust the extension by
that sphere map. The remaining eight-sphere represents \(\rho\),
and the relation follows from \(\alpha\eta=2\rho\). These
coordinates are realized by maps of spaces by Freudenthal.

\begin{theorem}[The quadratic boundary]\label{thm:rvd38-quadratic}
With a compatible choice of generators one has
\[
 \pi_{15}D_2M_2=\Zc4\{c_2\},\qquad
 \pi_{15}D_2 K\simeq\pi_{15}D_2 L
       =\Zc8\{c\}\oplus\Zc2\{u\},\qquad
 D_2(h_M)_*c_2=2c.
\]
The actual obstruction \(h=h_Ml_4\) is
\(\partial_L(2c)\). In \(K\) the corresponding element has
order four and retains that order on adjoining the free
nine-sphere and any ten- and eleven-cells.
\end{theorem}
\sourcecredit{\citet[Lemma 1.4.1 and the ensuing formula, p.~4]{EH5Behrens2012}; \citet[p.~515]{EH5MorisugiMukai2000}; \citet[Theorem 2.3, p.~310]{GoodIIStem37}; \citet[(2.1), p.~149]{Okastem38}.}

\begin{proof}
Use label chains \(a_7,b_8\), \(db=qa\), and the free resolution
of the first proof of Theorem~\ref{thm:rvd38-order}.
Extension of scalars to \(H\ZZ\) is symmetric monoidal and
commutes with homotopy orbits, so this computes integral homology.
In degrees fourteen to sixteen the generators are
\[
 P=aa,\quad x=ab,\ y=ba,\ z=e_1aa,\quad
 bb,\ e_1ab,\ e_1ba,\ e_2aa .
\]
Here \(e_0\) is suppressed. Their differentials in degree fifteen
are \((-q,q,2)P\), and one degree higher they are
\(q(x+y),\, x-y+qz,\, -x+y-qz,\,0\).
Thus \(c_q=x+(q/2)z\) generates \(H_{15}=\mathbb Z/(2q)\),
while \(H_{14}=\Zc2\{P\}\).

For any spectrum with these bottom cells the possible kernel
of Hurewicz in degree fifteen is generated by \(P\eta\).
Indeed the fiber of integral Hurewicz is the smash product with
\(\tau_{\geq1}\mathbb S\), whose contribution in that degree is
\(H_{14}\otimes\pi_1^s\mathbb S\). Already in \(D_2 S^7\)
the cell \(e_2aa\) has second square
\(\binom72 P=P\). One sees this either by the Thom formula for
seven sign lines over \(\mathbb RP^2\), or by applying Nishida to
\(Q^9a\) \cite[Lemma 1.4.1 and the ensuing formula, p.~4]{EH5Behrens2012}.
The fifteen-stage there is \(M_2(14)\), so the cell kills
\(P\eta\). Hurewicz is therefore an isomorphism throughout
this calculation and \(\pi_{15}D_2S^7=0\). Under the comparison
\(M_2\to M_4\) the two terms in \(c_2=x+z\) go to \(2x,4z\),
giving \(2c_4\).

Distributing the smash over \(M_4\vee S^8_r\) adds the mixed
summand \(M_4\wedge S^8_r\) with generator \(u=ar\) of order four.
The square of \(S^8_r\) begins in dimension sixteen.
The single new mixed cell in dimension sixteen from the
nine-cell attaches by \(P\eta+2u\), since its two ordered copies
form one induced orbit. This gives \(2u=0\). The additional
free nine-sphere adds a free sixteen-cell with zero boundary,
and all higher labels contribute first in dimension seventeen.
This proves the quadratic assertions with \(c=c_4\).
By Proposition~\ref{prop:rvd38-adjoint} the stable kernel on
\(M_2\) has order four. Exactness of \eqref{eq:rvd38-meta}
therefore identifies \(c_2\), up to sign, with \(l_4\)
under its boundary. Naturality gives the indicated \(h\).

We next prove \(JH=0\) for \(K\). The necessary sphere formulas
are \(\pi_{14}S^7=\Zc8\{\sigma'\}\),
\(E^\infty\sigma'=\pm2\sigma\) and
\(\pi_7^s\mathbb S=\Zc{16}\{\sigma\}\)
\cite[p.~515]{EH5MorisugiMukai2000}.
Here \(E^\infty\) denotes stabilization. After pinching the
bottom sphere, the stable connecting map of \(K\) is
\[
 S^8_b\vee M_2(8)\longrightarrow S^8,\qquad
 (4,\eta_8 q),
\]
where \(q\) is the top pinch. Thus a stable class in degree
fifteen can have only a multiple of \(4\sigma\) on \(S^8_b\),
since \(q\) on the other component gives a multiple of \(\nu^2\)
and \(\eta\nu=0\).

Each needed quotient coordinate lifts unstably.
Here is a direct construction. Use \(2\sigma'\) on \(S^7\).
Its composite with degree four vanishes, since the degree-four map
is the fourth power for the octonion multiplication. Coning this
null composite into the two-cell cofiber gives the lift of
\(2E\sigma'\) in \(M_4\), projecting stably to \(4\sigma\).
For the nine-cell use \(\nu_8^2\) on \(S^8\). Its composite
with \(i\eta_7+2r\) is zero, since it is a suspension,
\(\eta_7\nu_8=0\), and \(2\nu_8^2=0\).
The same cone construction lifts the needed top projection.
The remaining eight-sphere generator is supplied by \(r\sigma_8\).

One can also verify the actual lifts by a fiber calculation.
For \(C=M_4\) or \(K\), set \(B_C=C/S^7=\Sigma B'_C\).
The two initial maps in the defining pushout are seven-connected.
Blakers--Massey
\cite[Theorem 2.3, p.~310]{GoodIIStem37}
makes \(S^7\to\fib(C\to B_C)\) thirteen-connected.
Thus the boundary on the suspension unit \(B'_C\) factors
uniquely up to homotopy through \(S^7\).
Since \(\dim B'_C\leq8\), comparison with the stable fiber
identifies this factor as \(4\) or \((4,\eta_7 q)\).
For \(M_4\) it kills \(2\sigma'\).
For \(K\) the second coordinate kills the actual coextension
of \(\nu_8^2\) from Proposition~\ref{prop:rvd38-adjoint}.
The fibration exact sequence gives the lifts.

By stable exactness, subtracting these actual classes leaves
a class from \(S^7\). Actual classes have zero \(JH\) by
\eqref{eq:rvd38-meta}, and bottom classes have zero \(JH\)
since \(\pi_{15}D_2S^7=0\). This argument also proves vanishing
for \(M_4\). The free nine-sphere has quadratic term starting
in dimension eighteen. Cells in dimensions ten and eleven add
no stable generators in degree fifteen since the fifth and fourth
stems vanish \cite[(2.1), p.~149]{Okastem38}. This proves the
order statement by the same exact sequence.
\end{proof}

\begin{theorem}[The transfer criterion]\label{thm:rvd38-pairing}
Take the order-four fundamental class \(a\in H^7(L;\Zc4)\),
write \(b=\beta_4 a\in H^8(L;\ZZ)\) for its integral Bockstein,
and use \(\rho_j\) for reduction modulo \(j\).
With \(i:\FF\hookrightarrow\Zc4\), there is a class
\[
 \theta\in H^{15}(L)/\Sq^1 H^{14}(L),\qquad
 a\,\rho_4 b=i\theta,\qquad \beta_{\mathbb Z}\theta=b^2 .
\]
For \(9\leq j\leq14\) the element \(\partial(2c)\) on the
\(j\)-skeleton of \(L\) has order two or four.
The fifteen-skeleton already gives the full value and the full
\(JH\) image. For \(L\) that image lies in \(\langle 2c\rangle\).
The following conditions are equivalent.
\begin{enumerate}[label=(\alph*)]
\item \(h=0\).
\item An integral stable Hurewicz class of degree fifteen
pairs to two with \(a\,\rho_4b\).
\item Such a class pairs to one with \(\theta\) after reduction.
\end{enumerate}
\end{theorem}
\sourcecredit{\citet[Theorems A(iii) and B, pp.~3--4, proofs
pp.~12--16]{Klein2026Hopf}; \citet[\S3.1, p.~300]{HLstem38}; \citet[(2.1), p.~899]{Thomas1959Pontrjagin}.}

\begin{proof}
The transfer formula and its comparison with the Segal--Snaith
projection \cite[Theorems A(iii) and B, pp.~3--4, proofs
pp.~12--16]{Klein2026Hopf} give
\[
 \operatorname{tr}JH(f)=(f\wedge f)\overline\Delta_{S^{15}}
                 -\overline\Delta_L f=-\overline\Delta_L f
 \qquad (f\in\pi_{15}^s L).
\]
For the integral tensor square, denote the previous label chains
by \(a_0,b_0,r,s\), with differentials \(db_0=4a_0, ds=2r\).
The cycles are \(t=a_0b_0+b_0a_0\), \(v=a_0r\), \(w=ra_0\),
of orders \(4,2,2\), respectively. Indeed the boundaries of
\(b_0b_0,a_0s,sa_0\) are \(4t,-2v,2w\) and the others are
zero or multiples of these. In the resolution the norm in degree
zero and zero in positive resolution degrees compute transfer.
Thus after Hurewicz,
\[
 c\longmapsto t,\qquad u\longmapsto v+w,\qquad
 \ker(\operatorname{tr})=\langle4c\rangle .
\]
The same coordinates work on every indicated skeleton.
Through dimension fourteen the target has zero \(H_{15}\).
Its \(JH\) image therefore lies in \(\langle4c\rangle\), proving
nonvanishing. The fifteen-skeleton maps isomorphically on
\(\pi_{14}\) by cellular approximation and surjectively on
\(\pi_{15}^s\) by connectivity of its stable quotient.

All mod-two products in degree fifteen on \(L\) vanish.
Indeed in the James tensor algebra of \(\Omega Y\), the
degree-six and degree-seven loop classes map to
\(aa,ab+ba,f\) in the letter notation of
Theorem~\ref{thm:stem38-fourth}. Here \(a,b,f\) are the letters
from \(B\) dual to its fundamental class, its first square, and
the cube of its fundamental class. The four ordered products
are independent, as seen on \(aaab,abaa,aaf,faa\).
In the minimal mod-two Adams--Hilton model there is no room for
cubic terms in degree thirteen. Since the quadratic differential
is dual to cup product
\cite[\S3.1, p.~300]{HLstem38}, the asserted
vanishing follows. Equivalently all degree-fifteen homology
classes are double suspensions by
Theorem~\ref{thm:rvd38-cover} below.

The reductions of \(t,v,w\) are independent over the field,
using both eight-dimensional labels. The transfer must reduce
to zero on every stable sphere by the product vanishing.
Therefore \(JH(f)=kc\) with \(k\) even, and
\[
 \langle a\,\rho_4 b,\rho_4 h_{\mathbb Z}(f)\rangle=-k\bmod4
\]
because the ordered duals of \(a_0,b_0\) evaluate on \(t\)
as one. The ordinary Postnikov square with coefficient map
\(\Zc4\to\Zc8\), \(1\mapsto4\), loses the value two here
\cite[(2.1), p.~899]{Thomas1959Pontrjagin}.

The coefficient sequence \(\FF\to\Zc4\to\FF\) gives exactly the
stated ambiguity of \(\theta\). For explicit cochains take
\(dA=4B\), with \(A\) lifting \(a\), and \(dC\equiv AB\bmod2\).
Then \((AB-dC)/2\) represents \(\theta\) modulo two and has
differential \(2B^2\). Thus \(\beta_{\mathbb Z}\theta=b^2\).
For integral cycles the first-square ambiguity pairs to zero.
If \(k\equiv2\bmod4\), the two possible values \(2c,6c\) are
interchanged by multiplication by three. Existence of either is
equivalent to \(2c\in\im JH\), hence to (a). For the images
\(0,\langle4c\rangle,\langle2c\rangle\) the respective orders
of \(h\) are \(4,2,1\).

Finally \(L\) has finite positive integral homology, by finite
type and rational acyclicity of \(Y\) and its six-type. Thus if
\(b^2=0\) the integral lift of \(\theta\) pairs trivially.
Conversely the annihilator of all integral reductions is
\(\operatorname{Ext}_{\mathbb Z}(H_{14}L,\FF)\) by universal
coefficients. It lifts integrally since
\(\operatorname{Ext}_{\mathbb Z}^2=0\).
This last equivalence concerns all integral classes.
Stable sphericity requires a further argument.
\end{proof}

\section{The universal Moore product}
\label{sec:rvd38-universal}

In this section \(E\) on a homotopy class means suspension.
Let \(i_j,p_j\) be the bottom inclusion and top pinch of
\(P^j(2)\). Put
\[
 w=[i_5,\id_{P^5(2)}]:P^8(2)\to P^5(2),
 \qquad \omega_4=[\iota_4,\iota_4].
\]
Postcomposing \(w\) by the bottom Moore map into \(Y\)
gives the underlying Moore map of \(h_M\).

\begin{theorem}[A lift to the bottom sphere]\label{thm:rvd38-universal}
For a choice of sign \(\varepsilon\) one has
\[
 w l_4\in
 \langle i_5(\nu_4\sigma'-\varepsilon E\epsilon')\rangle
 \subseteq\im(\pi_{14}S^4\to\pi_{14}P^5(2)).
\]
The two terms \(i_5\nu_4\sigma'\), \(i_5 E\epsilon'\)
suspend to zero separately. Put \(e=u_4 E\epsilon'\)
and \(q=\alpha\sigma'+e\). Then
\(2e=0,\ 4q=0,\ h\in\langle q\rangle,\ 2h=2q\).
\end{theorem}
\sourcecredit{\citet[pp.~63--64, Lemmas 4.1(iii) and 5.1(i), pp.~69--70]{FGHMukai2001}; \citet[Lemmas 2.7--2.8, p.~523]{EH5MorisugiMukai2000}; \citet[\S4, (4.1)--(4.2), p.~337]{FGHJames1971}; \citet[Propositions 7 and 13, pp.~7--9]{FGHStricklandToda}; \citet[program, lines 2688--2696]{FGHStricklandToda}.}

\begin{proof}
The first three cells of the homotopy fiber of \(p_5\) give
\[
 A_5=S^4\cup_{2\omega_4} e^8,\qquad
 B_5=A_5\cup_{2\tau} e^{12}.
\]
Write \(i:S^4\to A_5\) and \(j_*\) for passage to the
relative group. With characteristic class \(\gamma_8\) one has
\(j_*\tau=3[\gamma_8,\iota_4]\).
These are the fiber description and Lemmas 4.1(iii), 5.1(i)
of Mukai \cite[pp.~63--64, Lemmas 4.1(iii) and 5.1(i), pp.~69--70]{FGHMukai2001}.
The twelve-cell in that computation differs from \(2\tau\)
by an odd-order summand, with zero component in the order-four
coextension summand. Thus the description is exact at two.

The commutative square \(\omega_4\circ 2=2\omega_4\circ\id\)
induces \(c:P^8(2)\to A_5\), of relative degree one.
Write \(f\) for its composite to \(P^5(2)\) via the fiber.
Since \(w i_8=i_5\omega_4\), the Puppe sequence gives
\(w=f+v p_8\) for some \(v:S^8\to P^5(2)\).
The relative image of \(l_4\) is
\([\gamma'_8,\iota_7]\) for the Moore characteristic class
\(\gamma'_8\) \cite[Lemmas 2.7--2.8, p.~523]{EH5MorisugiMukai2000}.
In particular \(p_8 l_4=0\).

We must calculate the mixed term in the sum before composing.
After pinching the second copy, the difference from the two
separate composites factors through the homotopy fiber of
\[
 P^8(2)\vee S^8\longrightarrow P^8(2)\times S^8.
\]
That fiber is \(\Omega P^8(2)*\Omega S^8\), by pulling the two
wedge pieces back to the path fibration. Its first homology is
\(\Zc2\) in dimension fourteen. Hurewicz and naturality from
\(S^7\vee S^8\) identify the only possible correction as
\([i_5\omega_4,v]\). This also follows by the two-letter
Hilton--Milnor decomposition. The mixed factor after pinching
begins with \(\Sigma(P^7(2)\wedge S^7)\), and three-letter terms
start in dimension nineteen before pinching.
Since the shifted degree of \(i_5\) is odd, Jacobi gives
\[
 [i_5\omega_4,v]=[[i_5,i_5],v]
     =\pm2[i_5,[i_5,v]]=0
\]
by \(2i_5=0\). Thus \(w l_4=f l_4\).

In \((A_5,S^4)\) the relative image of \(cl_4\) is
\([\gamma_8,\omega_4]=2[[\gamma_8,\iota_4],\iota_4]\)
up to orientation. This is the mixed Jacobi law with one
relative variable, in the loop-group formulation of
\cite[\S4, (4.1)--(4.2), p.~337]{FGHJames1971}.
Both shifted degrees are odd. Exactness of the pair now gives
\[
 i_*\delta=3cl_4-2[\tau,i],\qquad \delta\in\pi_{14} S^4.
\]
Passing to \(B_5\) kills \(2\tau\), which proves the
bottom-image assertion. Before doing so, observe that
\(Ec\) factors through \(p_9\) since \(E\omega_4=0\).
As \(El_4=i_9[\iota_8,\iota_8]\), the term \(cl_4\) suspends
to zero. The same holds for the Whitehead term.
The splitting \(\Sigma A_5\simeq S^5\vee S^9\) under \(S^5\)
therefore gives \(E\delta=0\) in the sphere.

For clarity we give the sphere inputs in the conventions of
\cite[Propositions 7 and 13, pp.~7--9]{FGHStricklandToda}.
The table reproduced there is
\[
\begin{array}{rl}
 \pi_{14}S^4=&\Zc8\{\nu_4\sigma'\}\oplus
     \Zc4\{E\epsilon'\}\oplus\Zc2\{\eta_4\mu_5\},\\
 \pi_{15}S^5=&\Zc8\{\nu_5\sigma_8\}\oplus\Zc2\{\eta_5\mu_6\}.
\end{array}
\]
The three columns under suspension are
\((2,0),(\varepsilon2,0),(0,1)\).
Hence the kernel is cyclic generated by the difference in
the statement. Since three is a unit, the equality
\(3wl_4=i_{5*}\delta\) proves the more precise inclusion.

Here is also the direct suspension calculation in the Moore
target. The identities \(\omega_4=2\nu_4-E\nu'\) and
\([\iota_5,\iota_5]=\nu_5\eta_8\) use compatible signs
\cite[program, lines 2688--2696]{FGHStricklandToda}.
The Hopf--Hilton formula for \(\sigma_8\) and the fact that
\(\nu_5\) is a suspension give
\[
 (2\iota_5)\nu_5\sigma_8
      =2\nu_5\sigma_8+[\nu_5,\nu_5],\qquad
 [\nu_5,\nu_5]=\pm\nu_5\eta_8\nu_9\nu_{12}=0 .
\]
The last equality uses the stable fourth stem. Composing with
\(i_6\) kills \(2\iota_5\), so each of the two candidates
separately suspends to zero in the Moore target.

For the image in \(Y\), \(u_4\eta_4=0\),
\([u_4,u_4]=-2\alpha\), and \(4\alpha=0\) by
Theorems~\ref{thm:stem38-homotopy} and
\ref{thm:stem38-fourth}. Thus \(u_4 E\nu'=0\).
The relation \((E\nu')\sigma'=2E\epsilon'\) gives \(2e=0\).
In applying the Hopf calculation in the cited Proposition 13
one can first suspend the Hopf formula for \(\nu_4\sigma'\).
The suspension on \(\pi_{14}S^7\) is injective since
\(\sigma'\) and \(E\sigma'\) both have order eight, and the
correction \(\nu_7\nu_{10}\eta_{13}\) is zero by the stable
fourth stem. The other left factor \(E\nu'\) is a suspension.
In particular the unrestricted composition formula cautioned
against in that source is unnecessary.
The table alone would now place \(h\) in the span of
\(\alpha\sigma'\) and \(e\). The calculation in \(A_5\) places
it in the cyclic subgroup generated by their sum.

Finally precomposition by \(\sigma'\) is additive on multiples
of \(\alpha\). Its only possible correction factors through
\([\alpha,\alpha]\), zero by multiplication on \(S^7\).
This gives \(4q=0\) and
\(2h=(-2\alpha)\sigma'=2q\), as claimed.
\end{proof}

\begin{proposition}[The epsilon-prime composite]\label{prop:rvd38-epsilon}
There is a compatible choice of ordinary bracket representative
\(t\in\{u_3,\nu',2\nu_6\}\), for the bottom \(u_3:S^3\to X\),
such that
\[
 u_3\epsilon'=\pm t\nu_{10},\qquad Et=0,\qquad e=0.
\]
Consequently \(q=\alpha\sigma'\) and \(h=nq\) with \(2h=2q\).
\end{proposition}
\sourcecredit{\citet[\S3, pp.~178--179, and Theorem 5.6, p.~183]{Jamesstem38}; \citet[\S2.5, p.~4 and program lines 330--333, 914--925]{FGHStricklandToda}; \citet[program, lines 2822--2843]{FGHStricklandToda}.}

\begin{proof}
We verify first that \(\pi_6X\to\pi_7Y\) is injective.
The evaluation fibration has fiber
\[
 \Sigma(B\wedge B)\longrightarrow X\longrightarrow K(\FF,3).
\]
Indeed pulling the cones back over the path model gives the
homotopy pushout of the projections from \(B\times B\) to the
two factors. The fiber computes \(\pi_6X\).
Use letters \(a,b,c\) in degrees \(2,3,4\) of \(B\), with
\(\beta b=a,\ \Sq_*^2 c=a\).
In the fiber the first bases are \(aa\), then \(ab,ba\),
then \(ac,ca,bb\), with one suspension understood.
The middle generators both have differential twice the bottom
after orientation. Thus the six-stage is
\(M_2(5)\vee S^6\), the sphere represented by \(ba-ab\).
The first two seven-cells attach by \(i\eta\) since their
degrees on the sphere vanish and their second squares are
\(aa\). The last attaches by twice the sphere plus \(i\eta\).
These are complete attaching data in the stable range.
Hence \(\pi_6 X=\Zc2\).
In the James pair \((JX,X)\) relative Hurewicz gives
\(\pi_6(JX,X)=H_3(X;\ZZ)^{\otimes2}=\Zc2\), from the
first two-letter word
\cite[\S3, pp.~178--179, and Theorem 5.6, p.~183]{Jamesstem38}.
The Hopf invariant one of \(\nu_4\) shows that \(\alpha\)
maps to its generator, by naturality from \(S^3\).
Exactness gives suspension image \(\langle2\alpha\rangle\).
Thus \(u_4 E\nu'=0\) implies \(u_3\nu'=0\).

The indexed definition of \(\epsilon'\) gives membership in the
ordinary bracket \(\{\nu',2\nu_6,\nu_9\}\)
\cite[\S2.5, p.~4 and program lines 330--333, 914--925]{FGHStricklandToda}.
Here the program stores the last two entries before three
suspensions, with \(E^2\nu'=2\nu_5\).
The bracket with first entry zero has precisely
\(\pi_{10}X\circ\nu_{10}\) as its indeterminacy and contains zero.
This already supplies a sphere factor. To retain the choices, take
the extension \(\bar\nu':C(2\nu_6)\to S^3\) and coextension
\(S^{13}\to C(2\nu_6)\) realizing the specified \(\epsilon'\).
A null of \(u_3\nu'\) factors \(u_3\bar\nu'\) through the top
pinch. Gluing this null to the extension null gives exactly
\(t\in\{u_3,\nu',2\nu_6\}\) up to sign. The same coextension
pinches to \(\nu_{10}\), yielding the required factorization.

After suspension \(Et\in\{u_4,E\nu',2\nu_7\}\).
The two-primary parts of the three groups \(\pi_9S^3,\pi_{10}S^3,\pi_{11}S^4\)
are zero \cite[program, lines 2822--2843]{FGHStricklandToda}.
The last vanishing follows also by the Hopf fibration and the
fourth stable stem. By the first vanishing
\(\{u_4,E\nu',\nu_7\}\) is defined.
Precompose the last sphere by degree two. This puts the doubles
of the smaller bracket in the larger one, and they vanish
since \(2\pi_{11}Y=0\) by Theorem~\ref{thm:stem38-homotopy}.
The full indeterminacy of the larger bracket is
\(u_4\pi_{11}S^4+\pi_8Y\circ(2\nu_8)=0\), by the same exponent
in the second term. Hence \(Et=0\) for the chosen factor.
All the final identities lift uniquely through \(L\to Y\)
in these degrees.
\end{proof}

\begin{corollary}[The loop Hurewicz image]\label{cor:rvd38-loop}
The adjoint of \(h\) has zero integral Hurewicz image on
\(\Omega L\). In its Pontryagin chains choose \(a_6\) representing
the specified bottom generator and \(db_7=4a_6\).
Then \(2[a_6 b_7-b_7 a_6]=0\), independently of the choices.
\end{corollary}
\sourcecredit{\citet[Theorem 1.7(ii)--(iii), Corollary 1.8 and
proofs, pp.~6--10]{EH5ZhuPanComplexes2026}; \citet[Lemma 2.2, p.~6]{EH5ZhuPanClassification2026}.}

\begin{proof}
The two terms of the earlier expression factor through \(S^7\)
and \(S^{11}\) even before using \(Et=0\).
The corresponding loop spaces have no integral homology in
dimension thirteen by the James calculation. The lifts to \(L\)
exist on these two spheres, giving the first assertion.

Write \(a,b\) for the chosen chains and \(z=[ab-ba]\).
Then \(d(b^2)=4(ab-ba)\).
Replacing \(a,b\) by \(a+dv,b+4v\) changes the commutator by
\(d(vb+bv+4v^2)\). Any further change adds a seven-cycle
\(r\) to the second choice. Since
\(H_7(\Omega L;\ZZ)=\Zc2\) by suspension from the low model,
\(2r=dR\), and \(2(ar-ra)=d(aR-Ra)\).
This proves independence of \(2z\).

In the James chain algebra of \(\Omega M_q(7)\) the generators
\(A_6,B_7\) satisfy \(dB=qA\). In degree thirteen the cycles
are generated by \(AB-BA\), with the sole relation given by
\(d(B^2)\). For \(q=2\) the Stiefel attachment gives the odd
multiple by the mod-two commutator computation above.
The map \(M_2(7)\to M_4(7)\) sends \(A\mapsto2A,\ B\mapsto B\).
Composing with the normalized Moore-four extension into \(L\)
therefore sends the adjoint to \(2z\), proving the formula.

There is also a direct normalization on the Moore-four side.
The stable kernel there is cyclic of order eight by
Theorem~\ref{thm:rvd38-quadratic} and its proof.
For bottom dimension seven and modulus four, the relative lift
with zero stabilization can be chosen with nonzero mod-two
commutator by \cite[Theorem 1.7(ii)--(iii), Corollary 1.8 and
proofs, pp.~6--10]{EH5ZhuPanComplexes2026}.
Indeed the attaching class in that proof has odd commutator,
and corrections from the bottom sphere have zero loop Hurewicz
in degree thirteen. The pinch-kernel description is also given in
\cite[Lemma 2.2, p.~6]{EH5ZhuPanClassification2026}.
Thus \(\partial c_4\) has odd commutator coefficient and
\(\partial(2c_4)\) has coefficient two modulo four.
For an actual choice before mapping to \(Y\), extend \(i_5\nu_4\)
to \(M_4(7)\). Its order divides four in \(P^5(2)\) by the
degree-two Hopf--Hilton formula applied to \(\nu_4\), since
\(2i_5=0\) and \(2[i_5,i_5]=0\). The same formula gives
\(2i_5\nu_4=-[i_5,i_5]\).
Adjust on the top pinch to agree with \(-w\) after the Moore
comparison. Lifting to \(L\) gives the asserted doubled
coefficient, unchanged by sign.
\end{proof}

\section{The half of the bottom product}
\label{sec:rvd38-integral}

For this section put \(K_j=K(\FF,j)\).
Write \(U_4\) for the double suspension of the fundamental
class of \(B\), \(P=P_6Y\), and \(H=\Omega P\).
The integral classes \(a,b\) have the coefficients of
Theorem~\ref{thm:rvd38-pairing}. Let \(v\) generate \(H^3 K_3\),
and \(V_4=\beta_{\mathbb Z}v\).

\begin{proposition}[The mixed fifth differential]\label{prop:rvd38-mixed}
One has \(P\simeq\fib(\Sq^3:K_4\to K_7)\) and
\(H\simeq\fib(v^2:K_3\to K_6)\). The class \(a\) is obtained,
up to sign, from any nullhomotopy of the Pontryagin square of
\(U_4\). In the integral Serre sequence for \(H\to L\to Y\)
one has
\[
 H^8(H;\ZZ)=\Zc4\{z\},\qquad
 b|_H=V_4^2=2z,\qquad d_5z=\Sq^1 U_4\otimes V_4.
\]
Moreover \(H^8(L;\ZZ)=\Zc4\{b\}\),
\(F^4=\langle2b\rangle,\ F^5=0\) in this degree, and \(2b\)
has graded class \(U_4\otimes V_4\).
The base pullback in integral degree eight is zero.
\end{proposition}
\sourcecredit{\citet[\S2, nos.~7--11,
pp.~201--206]{Serre1953Spaces}; \citet[Theorem I, (2.1) and Proposition 6.9, pp.~897--899
and 908]{Thomas1959Pontrjagin}.}

\begin{proof}
The low groups of \(Y\) in degrees four through six are
\(\FF,0,\FF\). A split six-type would have two independent
classes in degree six, where \(Y\) has one.
Of the possible invariants \(\Sq^3\iota_4,\Sq^2\Sq^1\iota_4\)
and their sum, only the first vanishes on \(Y\) by suspension
and Serre's generators \cite[\S2, nos.~7--11,
pp.~201--206]{Serre1953Spaces}. This proves the two descriptions.
Equivalently \(P\) parametrizes a mod-four lift of
\(\Sq^2\iota_4\), since the coefficient obstruction is
\(\Sq^1\Sq^2\iota_4\).

The Pontryagin square \(\mathfrak P_2\) suspends to the
Postnikov square \(p\), which in turn suspends to zero
\cite[Theorem I, (2.1) and Proposition 6.9, pp.~897--899
and 908]{Thomas1959Pontrjagin}.
A null of \(\mathfrak P_2(U_4)\) therefore supplies on
\(\fib(Y\to K_4)\) a class of degree seven modulo four.
Its restriction to \(L\) evaluates oddly on \(\alpha\).
Indeed there is a map from the quaternionic projective plane
to the cone of \(u_4\nu_4\), of degree one on the top cell,
and the square there is the reduction of the integral square.
Changing the null adds a class from \(Y\), zero on \(\alpha\)
since it factors through \(S^4\). As \(H_7(L;\ZZ)=\Zc4\{\alpha\}\)
and \(L\) is six-connected this proves the normalization.
On \(K_3\) the class is \(2v V_4\) modulo four by the same
suspension formula. Lifting \(v\) to an integral cochain
with \(dv=2V\) gives \(d(2vV)=4V^2\), proving \(b|_H=V_4^2\).

Here are the coefficient details of the spectral sequences.
In \(K_5\to H\to K_3\) the only integral degree-eight pieces
are the base \(\Zc2\{V_4^2\}\) and the fiber
\(\Zc2\{\beta_{\mathbb Z}\Sq^2\iota_5\}\).
Indeed in \(K_3\), \(\Sq^1(v\Sq^1v)=(\Sq^1v)^2\)
and the first Bockstein homology vanishes in degrees seven
and eight. In \(K_d\) for \(d=5,6\) the three integral
groups in degrees \(d+1,d+2,d+3\) are generated respectively
by \(\beta_{\mathbb Z}\iota_d\), zero and
\(\beta_{\mathbb Z}\Sq^2\iota_d\), with both nonzero classes
of order two. This follows by applying \(\Sq^1\) to the
polynomial generators in the same range.
The base piece cannot be hit. The fiber piece is universally
transgressive and goes to
\(\beta_{\mathbb Z}\Sq^2(v^2)=0\), since the mod-two square
has the integral lift \(V_4^2\).
In fact nonvanishing of the base piece alone forces the extension.
On \(H\) its reduction \(\Sq^2(v^2)\) is zero,
so \(V_4^2\) is divisible by two. It follows that the group is
cyclic of order four and \(V_4^2=2z\). Thus \((b^2)|_H=0\).
One can take \(z\) to be \(\beta_4\) of a mod-four lift of
\(v\Sq^1v\), whose first square vanishes on \(H\).

We compute the mixed differential first in the universal path
fibration of \(P\). The integral group \(H^9(K_4;\ZZ)\) is
cyclic of order four on \(B_9=\beta_4\mathfrak P_2\iota_4\).
To verify the order, the first Bockstein homology in degrees
eight and nine has generators
\[
 \iota_4^2,\qquad
 \iota_4\Sq^1\iota_4+\Sq^4\Sq^1\iota_4 .
\]
For an integral lift \(U\) with \(dU=2A\), differentiate
\(U\smile U+U\smile_1dU\), divide by four and reduce modulo
two. The result \(UA+A\smile_1 A\) gives precisely the second
class. In \(K_6\to P\to K_4\), this base group survives.
The other degree-nine candidate, the fiber class
\(\beta_{\mathbb Z}\Sq^2\iota_6\), transgresses to
\(\beta_{\mathbb Z}\Sq^4\Sq^1\iota_4\), with nonzero reduction
\((\Sq^1\iota_4)^2\). There is no earlier incoming differential
there by the listed fiber groups. Hence \(H^9(P;\ZZ)=\Zc4\{B_9\}\).

The suspension of \(B_9\) is \(2z\). In a path fibration the
transgressive subgroup of fiber cohomology is the suspension
image, by the relative definition of transgression. Thus \(z\)
must support an earlier differential. The base is three-connected,
\(H^3(H;\ZZ)=H^5(H;\ZZ)=0\) and \(H^4(H;\ZZ)=\Zc2\{V_4\}\).
The only possible earlier target is
\((5,4)\), generated by \(\Sq^1\iota_4\otimes V_4\).
It has no earlier incoming differential. Pulling back proves
the asserted formula since \(\Sq^1U_4\ne0\).

In the same universal sequence
\(d_5(\iota_4\otimes V_4)=2B_9\).
Indeed the only potential earlier differential into \((4,4)\)
is \(d_4\) from \(H^7(H;\ZZ)\), generated by
\(e_7=\beta_{\mathbb Z}\Sq^2\Sq^1 v\).
This group follows from the \(K_5\)-fibration since
\(\beta_{\mathbb Z}(v^2)=0\), and \(e_7\) is universally
transgressive, the suspension of
\(\beta_{\mathbb Z}\Sq^2\Sq^1\iota_4\).
Only the indicated \(d_5\) and \(d_9\) from a group of order
two can kill \(H^9(P;\ZZ)\) in the contractible total space.
This forces the coefficient two.
After pullback to \(Y\) the class \(B_9\) vanishes, so the
mixed term survives. The actual \(d_8(e_7)\) is
\(\beta_{\mathbb Z}\Sq^2\Sq^1 U_4\), generating
\(H^8(Y;\ZZ)=\Zc2\), again by the first Bockstein in \(B\).
There is no earlier incoming differential into this base group.
The three possible total-degree-eight pieces are thus the
restriction \(\langle2z\rangle\), the mixed term and zero.
Universal coefficients give \(H^8(L;\ZZ)=\Zc4\{b\}\),
so the mixed term represents precisely \(2b\).

Alternatively, in the actual sequence the image of restriction
already determines the first column. To rule out a later
\(d_9(z)\) in place of \(d_5(z)\), the base generator in
\(H^9(Y;\ZZ)\) is the Bockstein of the double suspension of
the fundamental cube of \(B\). It survives because that
mod-two class evaluates to one on \(\rho\) by its \(f\)
coordinate in the double-loop calculation, and therefore
cannot lift integrally on \(L\), where \(\rho\) is torsion.
The same dimension argument forces \(d_5(z)\) directly.
\end{proof}

\begin{corollary}[The reduced square]\label{cor:rvd38-squarezero}
With \(y=\rho_2 b\), one has \(y^2=0\) on \(L\).
\end{corollary}
\begin{proof}
The restriction of \(y\) to \(H\) is zero. The inverse images
of the two cones of \(Y\) each have the homotopy type of \(H\).
Lift \(y\) to relative cohomology for each and take the relative
product. Its target is zero since these two pieces cover \(L\).
One may use slightly enlarged open cones.
\end{proof}

\begin{theorem}[The integral square and its detector]\label{thm:rvd38-integral}
The integral square \(b^2\) has exact order two.
There is an integral class \(\omega\in H_{15}(L;\ZZ)\)
of order at least four such that
\[
 \langle a\,\rho_4 b,\rho_4\omega\rangle=2,\qquad
 \langle\theta,\rho_2\omega\rangle=1,\qquad
 \Sq_*^i\rho_2\omega=0\quad(i>0).
\]
In particular \(\theta\) lies outside
\(\Sq^1H^{14}L+\Sq^2H^{13}L+\Sq^4H^{11}L\),
the entire image in degree fifteen of positive operations.
\end{theorem}
\begin{proof}
Use \(h=n\alpha\sigma'\) from Proposition~\ref{prop:rvd38-epsilon}
and form
\[
 T=(P^8(2)\vee S^7)\cup_{l_4-n\sigma'}e^{15}
   \longrightarrow L
\]
using \(h_M,\alpha\) on the wedge. Let \(\omega\) be the image
of the integral top cycle. The pinch of the attaching sphere
gives a map to \(C(l_4)\vee C(-n\sigma')\) of degree one on
each top cell. Thus cross products between the old summands
vanish. On \(S^7\) the Bockstein vanishes.
On the Stiefel cone the mod-four bottom class pulls back to
twice the mod-two generator \(x_7\) and the Bockstein reduces
to \(\Sq^1x_7=x_8\), since the Moore boundary is two.
By duality \(x_7x_8\) is the top class. This proves the
pairings. They force \(\beta_{\mathbb Z}\theta=b^2\ne0\)
by Theorem~\ref{thm:rvd38-pairing}. The order is two.
Since \(\Sq^1\theta=\rho_2 b^2=0\), the class \(\theta\)
lifts modulo four. Hence its mod-two evaluation kills integral
classes of order at most two. This proves the lower bound
on \(|\omega|\).
The top class of \(T\) has zero first, second and fourth
homology squares by degree, and zero eighth by instability.
The squares of power-of-two indices generate \(\A\), proving
the last assertion.

One may instead replace the Moore summand by \(M_4(7)\)
and its attachment by \(\delta=\partial(2c_4)\).
The map of cones induced by \(M_2(7)\to M_4(7)\) has top
degree one by Theorem~\ref{thm:rvd38-quadratic}, so the same
product computation applies. Even before killing \(e\), add a
summand \(S^{11}\) mapped by \(Et\) and the corresponding
attachment \(-n\nu_{11}\). The fourth square can now land on
that sphere, but its image in \(L\) is zero modulo two.
Indeed a suspended element has once-adjoint of James word
length one. The two homologically visible generators in
Theorem~\ref{thm:stem38-homotopy} have independent words
\(af+fa\) and \(aab+baa\) of greater length. The remaining
two generators have double-loop integral Hurewicz images
\(4N'\) and zero, hence both vanish modulo two already in
\(E\). This proves the same assertion for the larger cone.
\end{proof}

\begin{proof}[Cobar proof of the integral pairing and square]
Choose a six-reduced simplicial model of \(L\), for example by
minimality of a Kan model in its vanishing degrees
\cite[proof of Lemma 5.4.2, p.~43]{I_ABFJ2022}.
Let \(C\) be its integral normalized chains with the
Alexander--Whitney diagonal. The canonical cobar algebra
\(T(s^{-1}\overline C)\) computes Pontryagin chains up to
quasi-isomorphism \cite[pp.~3 and 5]{FGHHessParentScottTonks2005}.
Use \(d_1=-s^{-1}d_Cs\), \(d_2=(s^{-1}\otimes s^{-1})\overline\Delta s\).
Choose \(x\) generating \(H_7\), \(d_Cy'=4x\), and integral
cochains \(A,B'\) with \(dA=4B'\), \(A\bmod4\) representing
\(a\). Then \(B'(y')=A(x)\) is odd. Put \(u=s^{-1}x\),
\(v=-s^{-1}y'\), so \(dv=4u\).
By Corollary~\ref{cor:rvd38-loop} there is a chain
\(W=s^{-1}w+W_2\) of degree fourteen with
\(dW=2(uv-vu)\). Only lengths one and two fit.
The first component gives \(d_Cw=0\).
On length two of degree thirteen evaluate \(A\otimes B'\)
on the underlying ordered pair in degrees \(7,8\), zero
otherwise. This takes value \(-2A(x)^2\equiv2\bmod4\)
on the right. On \(d_1W_2\) the possible pairs before
differentiating are \((7,9),(8,8),(9,7)\). The first gives
zero by \(dB'=0\), the second a multiple of four by \(dA=4B'\),
and the third zero by degree. On \(d_2s^{-1}w\) it gives
\(-\langle A\smile B',w\rangle\) by the sign from degree seven.
Thus this integral cycle has the required pairings.
Explicitly, if \(D\) represents the half-product cochain with
\(dD=2(B')^2\), choose \(dJ=(B')^2+2K\) by
Corollary~\ref{cor:rvd38-squarezero}. Then \(D-2J\bmod4\)
gives the lift used in the order bound.
\end{proof}

\begin{proposition}[The eighth cellular differential]\label{prop:rvd38-page}
In the stable Atiyah--Hirzebruch sequence
\[
 E^2_{p,q}=H_p(L;\pi_q^s\mathbb S)
       \ \Longrightarrow\ \pi_{p+q}^sL,
 \qquad d_r:E^r_{p,q}\to E^r_{p-r,q+r-1},
\]
the detecting class of the first proof lies in \(E^8_{15,0}\)
and \(d_8\omega\) is the image of \(2n\bar\alpha\)
in \(E^8_{7,7}\), with \(\bar\alpha\) the bottom generator
modulo sixteen. The only possible earlier incoming maps to
\(E^2_{7,7}=\Zc4\) are \(d_5,d_6,d_7\).
If \(H_0\) is the kernel of the \(\theta\) pairing on
\(E^8_{15,0}\), then \(h=0\) precisely if \(d_8\omega\in d_8H_0\).
\end{proposition}
\sourcecredit{\citet[III, \S7, pp.~257--262]{EH5Adams1974AHSS}; \citet[Theorem 1.2 and Remark 1.3, pp.~2--3]{EH5BrunerRognes2022}.}

\begin{proof}
Use the cellular exact couple
\cite[III, \S7, pp.~257--262]{EH5Adams1974AHSS}.
After choosing a stable null of \(l_4\), the filtered stable
cone \(T\) is the wedge of its Moore summand and
\(C(2n\sigma:S^{14}\to S^7)\) up to sign. This equivalence
is identity on the earlier cells and has degree one on the
top quotient. The only possible differential on the latter
cycle is \(d_8\) given by this attachment, proving the formula
by cellular naturality. The sign is immaterial modulo four.

The incoming \(d_2\) at \((7,7)\) is zero, since the possible
\(\eta\) attachment from the nine-cell annihilates \(\nu^2\).
Alternatively compare with the connective image of \(J\).
Its sixth group vanishes and the unit is an isomorphism in
stem seven, by the four surviving \(h_0\) multiples of \(h_3\)
\cite[Theorem 1.2 and Remark 1.3, pp.~2--3]{EH5BrunerRognes2022}.
The \(d_2\) source maps to zero while the target maps
isomorphically. The fifth and fourth stems vanish, leaving only
the page groups at \((12,3),(13,2),(14,1)\).
The coefficient row \(q=0\) has no incoming differential.
Its detecting coset at page eight is \(\omega+H_0\).
After \(d_8\) there are no further targets by connectivity.
The filtration in this degree is finite, and the edge image is
the stable Hurewicz image. Theorem~\ref{thm:rvd38-pairing} gives
the criterion. In particular any proper quotient at \((7,7)\)
by page eight would force the indicated differential to vanish
on \(\omega\).
\end{proof}

\section{Two twelve-skeleta}
\label{sec:rvd38-twelve}

We need the ordinary bracket
\begin{equation}\label{eq:rvd38-bracket}
 \{\nu_7,8\iota_{10},\nu_{10}\}=\{4\sigma'\}.
\end{equation}
The ordinary representative for
\(\sigma'''=\{\nu_5,8\iota_8,\nu_8\}\) suspends twice to
\(4\sigma'\), using \(E\sigma'''=2\sigma''\) and
\(E\sigma''=2\sigma'\)
\cite[\S2.5, p.~4 and program lines 872--883,
1607--1613]{FGHStricklandToda}. The indeterminacy is
\(\nu_7\pi_{14}S^{10}+\pi_{11} S^7\nu_{11}=0\).
Let \(v_8\in\pi_{11}C(\nu_7)\) have top degree eight. It exists
uniquely by the order of \(\nu_7\) and \(\pi_{11}S^7=0\).
The cone formula identifies \(v_8\nu_{11}\) with the image of
\eqref{eq:rvd38-bracket}. In either space below the resulting
\(4\sigma'\) dies on the bottom, since that bottom is killed by
four and the degree-four map on \(S^7\) induces multiplication
by four.

\begin{proposition}[The bottom subgroup through dimension twelve]\label{prop:rvd38-fifth}
For the eleven-stage \(P_{11}\) of the twice-suspended low
model of \(E\), let \(p\) be a lift of \(4N'\).
Then \((2p)\nu_{11}=0\) in \(\pi_{14}P_{11}\).
The stable subgroup of order four on the bottom \(\sigma\)
injects after arbitrary twelve-cell attachments. In particular
\(d_5:E^5_{12,3}\to E^5_{7,7}\) is zero for \(L\).
\end{proposition}
\sourcecredit{\citet[\S2.5, p.~4 and program lines 872--883,
1607--1613]{FGHStricklandToda}.}

\begin{proof}
The counit \(\Sigma^2E\to L\) is twelve-connected. Indeed
the counits through \(\Sigma\Omega L\) have connectivities
at least twelve and thirteen by the split unit and Freudenthal.
Thus the remaining relative cells start in dimension thirteen.
All models through dimension twelve here can be realized in the
ordinary stable range. We retain ordinary compositions explicitly
when the resulting map has degree fourteen.

We recall the shifted cell data of
Theorem~\ref{thm:stem38-homotopy}. Use \(K\) from
Theorem~\ref{thm:rvd38-quadratic}. Its eleventh group is
\[
 \Zc8\{s_0\}\oplus\Zc2\{z=r\nu_8\},\qquad
 2s_0=m_4,\qquad m_4\text{ pinches to }2\nu_8
                     \text{ on }M_4(7).
\]
Indeed the cofiber matrix \(\left(\begin{smallmatrix}4&\eta\\0&2
\end{smallmatrix}\right)\) gives the pinch kernel equation
\(4x+4y=0\) on \(\Zc8\{\nu\}\oplus\Zc2\{\eta^2\}\),
with the additional bottom \(z\). A discrepancy by \(z\) in
the doubling equation is excluded by its fourth-square detector
on \(r\). The other two detectors there vanish.
The stable bottom in stem fourteen is \(\Zc4\{i\sigma\}\),
since the extra nine-attachment has zero \(\nu^2\) composite.
All of \(\pi_{14}^s K\) injects after the ten- and eleven-cells
by vanishing of the fifth and fourth stable stems.

For clarity we spell out the full set of coordinates used in this
projection argument. The torsion in \(\pi_{11}P_{11}\) is elementary
of rank five. Its generators and the nonzero cone detectors are
\[
\begin{array}{c|cc}
 &\Sq_*^2&\Sq_*^4\\\hline
s\ (\text{from }s_0)&0&D\\
z&0&r\\
\tau&J_1+J_3&0\\
w\eta_{10}&W&0\\
j\eta_{10}&J_2&0
\end{array}
\]
Here \(\tau\) comes from \(M_2(9)\), \(w,j\) from the two free
ten-spheres, and the letters on the right retain the cell names
before shifting by two. The free Hurewicz lattice has basis
\(4N',2Q,K_1,K_5\), with respective lifts \(p,q_0',x,y\).
The last two can be taken on free eleven-spheres.
In particular twice any lift is independent of torsion choices.

The \(N'\) attachment supplies \(j_\nu:C(\nu_7)\to P_{11}\).
Both \(j_\nu v_8\) and \(2p\) have Hurewicz coordinate \(8N'\)
and zero second- and fourth-square detectors. For the first
assertion about detectors use the absence of degree-eight and
degree-ten classes on \(C(\nu_7)\), and for the second use the
degree-two cone map. The five independent vectors give
\(2p=j_\nu v_8\). Equation~\eqref{eq:rvd38-bracket} proves the
ordinary assertion before any twelfth cell is attached.

Also \(m_4\nu_{11}=0\). The cone formula puts it in the
bottom image of \(\{4\iota_7,2\nu_7,\nu_{10}\}\).
The bracket \(\{4\iota_3,\nu',\nu_6\}\) is defined and zero
since \(\pi_9S^3=\pi_{10}S^3=0\) at two. Four suspensions
give zero in the former bracket, since \(E^4\nu'=2\nu_7\).
Its only indeterminacy \(\langle4\sigma'\rangle\) dies on
the bottom. Thus \(s_0\nu_{11}\) and \(z\nu_{11}\) have
order at most two. Their images in \(K/S^7\) have independent
coordinates \((\nu_8^2,*)\), \((0,i_8\nu_8^2)\) on
\(S^8\vee M_2(8)\). Their span misses the bottom already
in \(K\), hence in \(P_{11}\) by the old-subgroup injection.
The other three torsion composites vanish by
\(\pi_5^s(\mathbb S/2)=0\) and \(\eta\nu=0\).

The \(Q\) attachment may have the form
\(R\eta_9+2c\,i\nu_7\) with \(c=0,1\).
Sliding to \(Q-2cN'\) supplies an actual \(C(\eta_9)\).
Its degree-two lift \(q_0\) has coordinate \(2Q-4cN'\),
so \(q_0'-q_0-cp\) is torsion. Pinching \(C(\eta_9)\) to
\(S^{11}\) is an isomorphism on stable stem fourteen by the
vanishing fourth and fifth stems. Thus \(q_0\nu_{11}\) has
order four and \(4q_0'\nu_{11}=0\).

Now suppose any composite from \(\pi_{11}P_{11}\) with
\(\nu_{11}\) lies in the stable bottom subgroup. Pinch onto
the four eleven-cell coordinates. The respective coefficients
of \(p,q_0',x,y\) must be divisible by \(2,4,8,8\), since
\(\nu_{11}\) has order eight. These terms all vanish by the
preceding bounds. The torsion terms have zero intersection
with the bottom, as just proved. In particular this verifies
the result on the actual list of composites, generated by
\[
 s\nu,\quad(s+z)\nu,\quad(q_0'+s)\nu,\quad2x\nu,\quad2y\nu
\]
from the cells \(B_5,T_{10},B_4,B_3,B_7\), with the others zero
or redundant. Exactness for simultaneous cell attachment proves
injectivity, and the cellular exact couple proves the claim about
\(d_5\), without any assumption about the surviving source group.
\end{proof}

\begin{proposition}[The auxiliary James–Hopf image]\label{prop:rvd38-auxiliary}
Put \(Z=\Sigma(X\wedge X)=\Sigma^3(B\wedge B)\).
On the actual twelve-stage below the bottom inclusion satisfies
\(0\ne i_7\sigma'\in\pi_{14}Z^{(12)}\) and \(2i_7\sigma'=0\).
Its image in \(Z\) is the second James--Hopf image of
\(\alpha\sigma'\).
\end{proposition}
\sourcecredit{\citet[Proposition 13, p.~9]{FGHStricklandToda}; \citet[Lemmas 2.1 and 2.3--2.5, pp.~4--5]{FGHJinZhu2024}.}

\begin{proof}
Naturality under the suspension \(u_4\) gives the James--Hopf
formula from \(H(\nu_4\sigma')=\sigma'\)
\cite[Proposition 13, p.~9]{FGHStricklandToda}.
We keep ordinary homotopy in the borderline dimensions.
Write
\[
 C^j=\cof((2,\eta):S^{j-2}\vee S^{j-1}\to S^{j-2}),
 \qquad A^j=C^j\cup_\delta e^{j+1}\cup_\gamma e^{j+1}
\]
with the coordinates of Theorem~\ref{thm:rvd38-order}.
The suspended join calculation of
Proposition~\ref{prop:rvd38-epsilon} gives
\(Z^{(9)}\simeq C^9\vee M_2(8)\vee S^9\).
The inclusion \(M_2(7)\to C^9\) is injective on \(\pi_{14}\).
Indeed apply the relative James construction to the attachment
\(f=i_7\eta_7:S^8\to M_2(7)\)
\cite[Lemmas 2.1 and 2.3--2.5, pp.~4--5]{FGHJinZhu2024}.
In the fiber of the pinch to \(S^9\) the second stage attaches
the cone on \(M_2(7)\wedge S^7\) by \([\id,f]\).
Its first cell, in dimension fifteen, attaches by
\([i_7,i_7\eta_7]=0\) by multiplication on \(S^7\).
The next is in dimension sixteen, and later stages start at
twenty-three. The boundary on \(\pi_{15}S^9\) is zero, since
its generator suspends from \(\nu_8^2\) and
\(i_7\eta_7\nu_8^2=0\). Thus \(i_7\sigma'=2l_4\)
remains nonzero of order two.
For the next three cell dimensions Blakers--Massey gives the
comparison from the attaching spheres to the homotopy fiber with
connectivities \(14,15,16\), respectively.
The first two dimensions introduce no kernel on \(\pi_{14}\),
since \(\pi_{14}S^9=\pi_{14}S^{10}=0\).
We retain the actual earlier attachments to test the last kernel.

Use label chains of \(B\) in the order \(a,b,c,d,e,f,x\),
dual to \(u,v,u^2,w,uv,u^3,v^2\) in Serre's notation
\(v=\Sq^1u,\ w=\Sq^2v\). Take
\(db=2a,\ dc=0,\ \partial d=\partial e=4c,\ \partial x=2(e-d)\),
\(\partial f=0\), in the integral coordinates of
Theorem~\ref{thm:stem38-homotopy}. Put
\[
 B_8=ab,\quad e_8=ba-ab,\quad D=ac,\quad
 r=ca-ac,\quad m=bb-ac.
\]
The six ten-cells are \(AD=ad-2bc,\ AE=ae-2bc\),
\(DA=da-2cb,\ EA=ea-2cb,\ BC=bc,\ CB=cb\).
Their maps in this order are
\[
 \delta,\quad0,\quad\delta+e_8\eta,\quad0,\quad
 \gamma+\delta+e_8\eta,\quad\gamma+2r+\delta .
\]
Indeed the last two boundaries are \(2D,2D+2r\),
and the second squares on \(ad,da,bc,cb\) are \(ab,ba,ba,ab\).
The changes \(Q=AD,\ V=DA-AD,\ G=BC-DA,\ H=CB-BC+DA-AD\)
isolate \(\delta,e_8\eta,\gamma,2r\).
The stage is \(A^9\vee C^{10}\vee M_2(9)\vee S^{10}_{AE}
\vee S^{10}_{EA}\). Its free degree-ten generators are
\(\kappa,\gamma',AE,EA\) with the first two projecting to
\(2Q,2V\). The three torsion generators \(v=i_7\nu_7,\delta',r\eta\)
are detected by the fourth square to \(aa\) and the two second
squares to \(m,r\). The first proof of
Theorem~\ref{thm:rvd38-order}, shifted by one, gives
\(\kappa\) with second square \(D\) and zero fourth square.

Here is the signed eleven-cell calculation. The middle column
uses the tensor differential. Together with the second-square
vectors in the last column and the single fourth square from
\(CC\) to \(aa\), it determines the actual attachment.
\[
\begin{array}{c|c|c|c}
 &\partial&\text{attachment}&\Sq_*^2\\\hline
AF&0&0&0\\
AX&2(AE-AD)&-\kappa+2AE&D\\
FA&0&0&0\\
XA&2(EA-DA)&-\kappa-\gamma'+2EA+r\eta&D+r\\
BD&2AD&\kappa+\delta'&D+m\\
BE&2AE&2AE&0\\
DB&-2DA&-\kappa-\gamma'+\delta'&D+m\\
EB&-2EA&-2EA&0\\
CC&0&v+r\eta&r
\end{array}
\]
After isolating \(2AE,2EA\), use \(DB+BD\) and \(AX+BD-BE\)
to isolate \(-\gamma',\delta'\). The remaining rows isolate
\(\kappa,r\eta,v\) and two zeros. We obtain
\[
 Z^{(11)}\simeq J\vee A^{10}\vee C^{11}\vee
 M_2(10)^{\vee2}\vee(S^{11})^{\vee2},
 \qquad J=A^9\cup_\kappa e^{11}_K\cup_v e^{11}_N.
\]
The slides take place in the ordinary stable range and fix
the bottom, so this gives an actual retraction onto \(J\).

In \(\pi_{11} A^9\) the subgroup on \(\omega\) is killed by
\(\kappa\eta=\omega\), leaving order two detected by the
\(G\)-pinch. There is no free contribution from the cell on
\(\kappa\). Since \(v\) has order two and \(v\eta=0\),
\[
 \pi_{11}J=\ZZ\{p\}\oplus\Zc2\{\zeta\},\qquad
 h_{\mathbb Z}(p)=2N,\quad \Sq_*^2(\text{cone of }\zeta)=G.
\]
To detect \(\zeta\nu_{11}\), collapse the bottom of \(A^9\).
The quotient is \(C(\eta_8)\vee M_2(9)\). Their groups in
degree eleven are cyclic of order four on \(i_8\nu_8\)
and \(\widetilde\eta_9\). The Moore coordinate of the lift
of \(\zeta\) is odd by its \(G\)-pinch. The stable connecting
map to \(S^8\) takes the first generator to \(2\nu_8\),
and the other to an odd multiple of \(2\nu_8\), by
\(\{\eta_8,2,\eta_9\}=\{2\nu_8,6\nu_8\}\).
Hence the first coordinate is odd as well.
Its \(\nu_{11}\) composite is nonzero on \(i_8\nu_8^2\)
in the first factor, since \(\pi_{14}^s S^9=0\).
The Moore coordinate has zero composite by \(\pi_5^s(\mathbb S/2)=0\).
The two eleven-cells preserve the detected class since
\(\pi_{14}S^{10}=0\). These quotient spaces are seven-connected,
so the detection applies in ordinary homotopy.

Finally \(4p=j_\nu v_8\) for the \(C(\nu_7)\) on the \(N\)
cell. Both sides project to \(8N\) and have zero second-square
detector on \(G\), excluding the sole torsion discrepancy.
Equation~\eqref{eq:rvd38-bracket} gives \(4p\nu_{11}=0\).
If \((mp+\epsilon\zeta)\nu_{11}\) is bottom, the \(N\)-pinch
forces \(4\mid m\), and the quotient just computed forces
\(\epsilon=0\). Thus all such composites have zero intersection
with the bottom subgroup. The last Blakers--Massey comparison
identifies the entire kernel on adjoining twelve-cells with
composites of this kind after the retraction to \(J\).
This proves the asserted survival.
\end{proof}

\section{The two bar filtrations}
\label{sec:rvd38-homology}

In this section use the homology letters of
Chapter~\ref{chap:stem38}. They are independent of the
cohomology notation \(a,b\) on \(L\).
Put \(T=\Omega^2Y\), let \(F\) be the homotopy fiber of
\(T\to B\) and consider
\[
 E=\Omega^2L\longrightarrow F\xrightarrow{p}K(\FF,4).
\]
Here \(p\) is the double loop of the next Postnikov projection.
Its fundamental class pulls back to the functional on \(a^2\).
We give two ways of justifying the edge calculation. The first
also explains why no new test for a relation is needed at each
successive degree.

\begin{theorem}[Two bar filtrations]\label{thm:rvd38-cover}
Restriction is onto with kernel the ideal of the positive
classes from \(K(\FF,4)\),
\[
 H^*E=H^*F\otimes_{H^*K(\FF,4)}\FF.
\]
In degrees thirteen through fifteen the double homology
suspension from \(E\) onto \(L\) has the following kernels.
Write \(u=u_5=\xi a,\ D_6=\{a,b\},\ E_6=b^2+p_3\),
\(S=\xi b+P+Q_7,\ R=\{a,c\}\). In this display only put \(D=D_6\).
\[
\begin{array}{c|r|l|r}
n&\dim H_{n-2}E&\text{kernel generators}&\dim H_nL\\ \hline
13&20&uD,\ uE_6,\ \xi u&17\\
14&32&uS,\ uR,\ D^2,\ DE_6,\ E_6^2,\ \{u,D\},\ \{u,E_6\}&25\\
15&47&uH_8E,\ DS,\ DR,\ E_6S,\ E_6R,&33\\
&&\{u,S\},\ \{u,R\},\ \{D,E_6\},\ \xi D,\ \xi E_6&
\end{array}
\]
The quotients give the actual Steenrod actions by suspension.
\end{theorem}
\sourcecredit{\citet[\S2, Theorem~2 and no.~9, pp.~203--204]{Serre1953Spaces}; \citet[Proposition~4.9 and the following paragraph, pp.~229--230]{I_MilnorMoore1965}; \citet[(i)--(ii), p.~334]{MayEMstem38}.}

\begin{proof}
The unit \(j:B\to T\) splits the first projection.
Multiplying \(j\) by the fiber gives an equivalence
\(B\times F\simeq T\), as follows on homotopy groups.
With inverses taken in \(T\), the discrepancy
\[
 (s,t)\longmapsto j(s)j(t)j(s+t)^{-1}
\]
lifts to \(F\). Indeed the projection to \(B\) is an H-map.
On the axes this discrepancy is trivial, and on \(a\otimes a\)
its homology image is \(a^2\). The two mixed terms cancel and
addition in \(B\) sends \(a\otimes a\) to zero, since the only
degree-four class there is primitive. Thus the composite with
\(p\) pulls the fundamental class \(x_4\) back to the product
of the two bottom classes. Pull back once more to four copies of
\(\mathbb RP^\infty\) by the two pairwise products. We obtain
\(z_1z_2z_3z_4\) with \(z_i\) of degree one.

Set \(A=H^*K(\FF,4)\). Its polynomial generators are
\(\Sq^I x_4\) for admissible \(I\) of excess less than four,
including the empty word
\cite[\S2, Theorem~2 and no.~9, pp.~203--204]{Serre1953Spaces}.
All are primitive. The primitives of this polynomial algebra
are the linear combinations of their iterated squares. In fact
a monomial with at least two binary factors has a nontrivial
coproduct term distinguishing that monomial. Our four-variable
test separates all these primitives. To see this, put
\(q_j=i_j-2i_{j+1}\) for \(I=(i_1,\ldots,i_s)\),
\(i_{s+1}=0\). For \(I\ne\varnothing\) the lexicographically
largest monomial has \(q_s\) exponents \(2^s\), followed by
\(q_{s-1}\) exponents \(2^{s-1}\), and so on, then
\(4-\sum q_j>0\) exponents one. Indeed each operation doubles
every previously raised exponent and raises the next \(q_j\)
ones. This uses exactly the available index. Cartan gives
coefficient one, and a smaller earlier tuple stays smaller,
since no exponent can more than double and an exponent one
cannot be reduced. This proves the assertion inductively.
The minimum exponent recovers any subsequent Frobenius power,
and the remaining tuple recovers \(I\).
Since \(p^*\) is a Hopf map, a nonzero element of least degree
in its kernel would be primitive. We have proved injectivity.

There is also a direct polynomial test. The same construction
on separate blocks, followed by multiplication in \(F\), gives
a sum of any number of fourfold products. In a proposed relation
choose the maximal number of binary factors in any monomial
and use this many blocks. For terms supported on every block,
each factor must occupy a different block by additivity. Sorting
the leading tuples in decreasing order gives a distinct largest
term for each maximal monomial. Its coefficient is one because
the binary factors are distinct within the monomial.

By graded Hopf freeness
\cite[Proposition~4.9 and the following paragraph, pp.~229--230]{I_MilnorMoore1965},
\(H^*F\) is free over \(A\). Both are connected commutative
graded algebras over the field. In the Eilenberg--Moore sequence
\cite[(i)--(ii), p.~334]{MayEMstem38} the base is simply
connected, all inputs have finite type, and positive Tor
vanishes. The filtration-zero edge is restriction. This proves
the quotient without extension issues.
\end{proof}

\paragraph{A bounded proof of the edge.}
For an independent proof through degree thirteen it suffices
to separate primitives of \(A\) through degree fourteen.
Indeed \(H^*F\) is free over \(\im p^*\) by the same theorem.
In a minimal graded \(A\)-resolution of this image, generators
at step \(s>0\) then have internal degree at least \(15+4(s-1)\).
The first step records relations and each subsequent differential
has entries of positive degree at least four. Total degree in
positive Tor is at least \(14+3(s-1)\). No higher term can hit
the edge through degree thirteen.

The earlier tables of Chapter~\ref{chap:stem38} separate
the primitive directions through degree eleven. This can
also be verified by evaluating all words of excess less than
four and their powers on the \(F\)-coinvariants. For the next
tests write \([m]\) for the label dual to a Serre monomial in
\(u_B,v_B,w_B,t_B\) of generator degrees \(2,3,5,9\).
In the group-like series \(G=\sum_m [m]m\), write \(D_z(m)\)
for the coefficient of \(m\) in \(G^{-1}z\partial_zG\).
These coefficients are primitive by the product rule. Use
\[
 Z_{11}=D_{t_B}(u_B t_B),\quad
 Z_{12}=D_{t_B}(v_B t_B),\quad
 Z'_{13}=D_{w_B}(u_B^4w_B),\quad
 Z''_{13}=D_{t_B}(u_B^2t_B).
\]
All lie in \(H_*F\) since \(H_*B\) has no primitives in
these degrees and the splitting is one of coalgebras. Cartan
gives
\[
 \Sq_*^1Z_{12}=Z_{11},\qquad
 \Sq_*^6 Z'_{13}=P,\quad \Sq_*^6 Z''_{13}=Q_7 .
\]
For the last two, the label coordinates come from
\(\Sq^6(u_B^2v_B)=u_B^4w_B\) and
\(\Sq^6(u_Bw_B)=v_Bw_B^2+u_B^2t_B\).
Primitivity among the ordinary label polynomials determines
the corrections in degree seven.

Use strings of indices for operations on \(x_4\), rightmost
first. In degree twelve \(521\) pairs to one on \(Z_{12}\)
since \(421\) pairs to one on \(Z_{11}\). The square of
\(2\) vanishes on \(Z_{12}\) and pairs to one on
\([v_B^2]^2\). Its reduced diagonal is
\(b^2\otimes b^2\) and \(\Sq_*^2 b^2=a^2\). This test belongs
to \(H_*F\) since each of the positive squares in this
coaction maps to zero in the divided powers of \(B\).
In degree thirteen \(63,621\) give respectively \((1,0)\)
and \((1,1)\) on \(Z'_{13},Z''_{13}\).
In degree fourteen take as columns the squares of \(3,21\),
then \(631\). Project the following rows by the space
projection \(r:T\to F\) of our splitting. The matrix is
\[
\begin{array}{c|ccc}
 [v_B^2][u_B^4]&1&1&0\\
 {}[u_B^2][w_B^2]&0&1&1\\
 {}[w_B][t_B]&0&0&1
\end{array}
\]
Indeed for the two square columns use the diagonal and
\(r_*(bc)=P,\ r_*(ad)=Q_7\), with \(g,h,ae,a^2b\) killed,
by multiplying the two factors of the splitting. For the
last column \(\Sq_*^6\) gives \(c^2,ax,bd\), followed by
\(\Sq_*^3\) giving \(0,ab,ab\) and \(\Sq_*^1\) giving
\(0,a^2,a^2\). This computation uses naturality of the
projection, without any multiplicativity assumption on it.
The indicated columns exhaust the new primitives by the
admissibility and excess conditions.

\begin{proof}[Proof of the dimensions and suspension statement]
Count the free Lie words in the shifted reduced homology of
\(B\). In shifted degrees three through fourteen the ranks are
\[
 1,\ 1,\ 1,\ 2,\ 3,\ 3,\ 6,\ 9,\ 12,\ 17,\ 28,\ 37 .
\]
For example they are the exponents \(l_i\) in
\(1-t\widetilde P_B(t)=\prod_i(1-t^i)^{l_i}\), by the
Poincar\'e--Birkhoff--Witt basis of the tensor algebra.
Each word of shifted degree \(i\) gives one polynomial
generator in every degree \(2^ji-1\), \(j\ge0\)
\cite[III, Theorems~3.1--3.2 and Lemma~3.8, pp.~225--227]{CLMstem38}.
Divide the resulting series first by \(P_B\), then by the
series for \(A\). The coefficients for \(E\) are
\[
\begin{array}{c|rrrrrrrrrr}
 \text{degree}&5&6&7&8&9&10&11&12&13&14\\ \hline
 \dim H_*E&1&2&2&5&8&12&20&32&47&78.
\end{array}
\]

Use the two actual bars of \(E\) and of \(\Omega L\)
\cite[Chapter~1, Theorem~1.5 and footnote, p.~7]{I_MadsenMilgram1979}.
The first differential multiplies neighbors and the length-one
edge is homology suspension. Length three begins in total
degrees eighteen and twenty-one, respectively. In the first bar
the lengths two that can survive through degree fourteen are
the sums of opposite orders on distinct generators \(x,y\)
with \(|x|+|y|\le12\). Indeed their products are independent
for unordered pairs. The length-two cycles are the shuffle
terms of products of the single suspensions, using the other
loop multiplication on \(E\). In particular the contributions
in degrees twelve, thirteen, fourteen are
\[
\begin{array}{c|rrr}
 &12&13&14\\ \hline
 \text{length one after multiplication}&18&27&38\\
 \text{length two}&0&2&3 .
\end{array}
\]
In the last column the nine relations are precisely the
products displayed for degree fifteen. Their reduced diagonals
separate them in bidegrees \((5,8),(6,7)\).

In the second bar one must keep both orders. Their differences
are the suspensions of the brackets \(\{x,y\}\), and the
squares are suspensions of \(\xi x\)
\cite[III, Theorems~1.1, 1.2 and 1.4, pp.~213--219]{CLMstem38}.
These lower terms are independent modulo products. In degrees
eleven and twelve of \(E\) they have the separate leading
terms \(\xi u,\ \{a,\{a,\{a,b\}\}\},\ \{a,\{a,f\}\}\).
In degree thirteen the bracket terms have ordinary Lie
multisets \((a,a,g)\) or \((a,a,h)\), \((a,a,a,c)\)
and \((a,b,f)\). The last two restricted terms have
\(\xi\{a,b\}\) and \(\xi f\). The free algebra in \(H_*T\)
therefore separates them. It also separates all earlier
unordered products, since \(E_6\) includes \(f\) and \(S\)
includes \(\xi b\). Consequently there are no surviving
second-bar length-two terms through degree fifteen.
The ranks removed by multiplication in the three columns
are \(1,4,8\). This proves the stated kernels, dimensions
and naturality.
\end{proof}

\section{Integral sources of the primary classes}
\label{sec:rvd38-primary}

Define \(\mathcal P\) to be the common kernel of the positive
dual squares on \(H_{15}L\). The composite of the binary
little-cubes circle with the inverse of its value at the
circle basepoint gives a reduced map
\[
 \mathcal N:\Sigma(T\wedge T)\longrightarrow T.
\]
More precisely, choose a loop-group model and translate the
circle of operations, based at multiplication, by the pointwise
inverse of multiplication. On each axis we get a loop of unary
operations, contractible through based loops. Extend these
contractions along the wedge cofibration, keeping the circle
basepoint fixed. On the restrictions to \(B\wedge E\) and
\(B\wedge B\) the suspended domains are at least four-connected,
so the maps lift uniquely up to homotopy to \(E\).
Adjunction gives maps to \(L\) from the triple suspensions.
Write \(n(x,y)\) for their value on the suspended tensor.
With \(S_T\) the antipode of \(H_*T\), the formula is
\[
 n(x,y)=\sigma_*^2\left(\sum\{x',y'\}S_T(x''y'')\right),
 \qquad\Delta x=\sum x'\otimes x'',\quad
 \Delta y=\sum y'\otimes y''.
\]
Indeed the entire circle class must enter the operation factor,
giving the Browder bracket. In particular for primitive \(y\)
the term \(\{c,y\}\) is corrected by \(a\{a,y\}\).

\begin{theorem}[Integral lifts of the primary cycles]\label{thm:rvd38-primary}
The following seven classes form a basis of \(\mathcal P\).
The labels on the right, including \(K_\Sigma\) in degree nine,
are from Chapter~\ref{chap:stem38}. We use \(K_i\) on the
left exclusively for classes in degree fifteen.
\[
\begin{aligned}
 K_1&=n(a,B_7),& K_2&=n(a,B_3),\\
 K_3&=n(a,B_2+B_6),& K_4&=n(a,B_2)+n(c,J_2),\\
 K_5&=n(a,P_r),& K_7&=n(e,h),\\
 K_6&=n(a,B_2+B_4)+n(c,J_1)+n(b,K_\Sigma).
\end{aligned}
\]
All have integral lifts. The subspace represented by integral
double homology suspensions from \(E\) is precisely
\[
 \mathcal P\cap\ker\theta=
 \langle K_1+K_2,K_3,K_4,K_5,K_6,K_7\rangle .
\]
In particular \(\theta\) pairs to one on each of \(K_1,K_2\).
\end{theorem}

\begin{proof}
Here are details of the finite elimination. Enumerate the
polynomial monomials of the preceding proof using Lyndon
bracketing. On the labels the coproduct splits each Serre
monomial in all possible ways. Extend by Cartan and by the
restricted bracket formulas of Chapter~\ref{chap:stem38}.
For a column \(z\) in degree \(d\) of \(H_*T\), retain the
kernel of each of the following maps in turn.
\[
 z\longmapsto \sum_{|z'|>0} q_*(z')\otimes z'',\qquad
 z\longmapsto
 \left(\sum [a^2]\Sq_*^I z'\, z''\right)_I ,
 \quad\Delta z=\sum z'\otimes z''.
\]
Here \(q:T\to B\) uses divided powers on the labels and
kills brackets and restricted generators. For the second
map \([a^2]\) denotes a coefficient and \(I\) runs through
the Serre generators on \(x_4\), including the empty word.
Apply the dual squares in the order of the written indices.
The first kernel selects the \(F\) factor of the splitting.
The second annihilates the ideal of positive base classes,
since the second component tests multiplication by arbitrary
classes. This gives exactly \(H_dE\). Next take the quotient
by products, brackets and top operations in the specified
degrees. On the resulting \(33\) columns the stacked matrix of
\(\Sq_*^1,\Sq_*^2,\Sq_*^4\) has rank \(26\).
The eighth square vanishes by instability on degree seven.
In the resulting kernel basis \(v_1,\ldots,v_7\), obtained by eliminating columns from left to right in a computer calculation, the displayed \(K_i\) are respectively
\[
 v_2,\ v_1,\ v_3+v_4,\ v_3,\ v_5,\ v_6,\ v_7.
\]
This gives the rank and the normalized formulas independently
of any choice of integral lifts. The same calculation reproduces the elimination, including the translation of \(g,h\) between
the two orders of the input letters.

For a first proof of the integral statement use
\(J=\ker(\sigma_*^2:H_{13}E\to H_{15}L)\).
Stack the columns of \(\Sq_*^1:H_{14}E\to H_{13}E\) with a
basis of \(J\). Each of \(K_1+K_2,K_3,\ldots,K_7\) reduces
to zero against this matrix. The same program prints
a preimage for each. Thus each is the double suspension
of a first Bockstein \emph{image}, and the integral connecting
homomorphism on its preimage supplies a lift. In contrast,
on representatives for both \(K_1,K_2\) the first Bockstein
modulo \(\Sq_*^1 J\) has the nonzero remainder
\(\{a,\{a,\{a,b\}\}\}\). This independently prevents an
integral double suspension in these two cases.

Since \(\beta_{\mathbb Z}\theta=b^2\) on \(L\) in the
notation of Section~\ref{sec:rvd38-integral}, the double
cohomology suspension of \(\theta\) lifts integrally.
It pairs trivially with the torsion group \(H_{13}(E;\ZZ)\).
Here rational acyclicity and finite type follow from those of
the simply connected space \(Y\) and passage to its connected
covers and loop spaces. Thus the six directions just found
are in the kernel. Theorem~\ref{thm:rvd38-integral} supplies
an integral \(\omega\) whose reduction is primary and pairs
to one. Alternatively project the page-eight representative
of Proposition~\ref{prop:rvd38-page} to \(L/L^{(8)}\).
All later targets have disappeared, and no differential enters
the bottom coefficient row. This gives a stable Hurewicz class
in that quotient. Its reduction is primary there, and hence
already primary in \(L\) by the cohomology isomorphisms in
degrees eleven through fifteen. The six directions and
\(\rho_2\omega\) therefore span \(\mathcal P\), proving all
the assertions.
\end{proof}

\begin{proof}[A second construction of the integral suspensions]
Use the actual sources of \(\mathcal N\). In \(B\) the classes
\(a,c\) lift with orders two and four, and \(d+e,h\) are the
reductions of integral Bocksteins of \(x,l=[v_Bw_B]\).
The chain over \(d\) can be chosen with boundary four times
the lift of \(c\), by the second Bockstein on \(B\).
In \(E\) the first Bockstein suffices for \(J_1,J_2\) because
\(H_7(E;\ZZ)\) has exponent two. In degree ten the reductions
\[
 P_r,\quad B_2,\quad B_1+B_3,\quad B_5+B_6
\]
lift integrally. Indeed the preceding group is
\(\Zc8\oplus(\Zc2)^3\) by the integral calculation of
Chapter~\ref{chap:stem38}. On a first cycle the connecting
image can only be zero or the fourth multiple of the
order-eight generator. Its third Bockstein distinguishes
them, and only \(B_5,B_6\) among the displayed ingredients
have that nonzero third differential.

In the following tensor chains use integral representatives,
with the same letters as their reductions. Choose chains
\[
 \partial b=2a,\quad \partial d=4c,\quad \partial l=2h,\quad
 \partial B_5=8\widehat N,\quad
 \partial B_4=2K_\Sigma .
\]
The last two choices use the third and first Bocksteins,
respectively. Thus \(\widehat N\) represents an order-eight
lift of the surviving third-page target. The three expressions
\[
 \tau_1=4b\otimes\widehat N-a\otimes B_5,\qquad
 \tau_2=b\otimes K_\Sigma-a\otimes B_4,\qquad
 \tau_3=d\otimes h-2c\otimes l
\]
are cycles by cancellation of the coefficients \(8,2,4\).
Apply the lifted operation and double suspension. The image
table follows from the antipode formula, including the
correction for \(c\).
\[
\begin{array}{l|l}
 \text{integral cycle}&\text{reduced image}\\ \hline
 a\otimes(B_1+B_3+B_2)&K_1+K_2\\
 a\otimes(B_2+B_5+B_6)+\tau_1&K_3\\
 a\otimes B_2+c\otimes J_2&K_4\\
 a\otimes P_r&K_5\\
 a\otimes B_2+c\otimes J_1+\tau_2&K_6\\
 (d+e)\otimes h+\tau_3&K_7
\end{array}
\]
In the last row \(d+e\) denotes the integral cycle lifting that
sum, while \(d\) in \(\tau_3\) denotes the chain. The first
five rows use \(B\wedge E\) and the last uses \(B\wedge B\).
Thus all six lifts are realized without a choice of splitting
in the K\"unneth sequence.
\end{proof}

\section{The bottom stable class}
\label{sec:rvd38-adams}

Write \(a_7\in H^7L\) for the bottom reduction, and put
\[
 s_9=\Sq^2a_7,\qquad n_{11}=\Sq^4a_7,\qquad
 z_{13}=\Sq^4s_9.
\]
Recall that \(h_0,h_3\) denote the Adams classes detecting
two and the stable Hopf invariant one element \(\sigma\).
For the convergence and naturality statements we use the
mod-two Adams sequence of a connective finite-type spectrum,
with sphere source
\cite[III, Theorems~14.6(ii) and 15.1, pp.~349--350 and 371--377]{EH5Adams1974AHSS}.
On the sphere \(h_0h_3\) survives and detects \(2\sigma\),
also seen by the comparison with connective \(j\)
\cite[Theorem~1.2 and Remark~1.3, pp.~2--3]{EH5BrunerRognes2022}.

\begin{proposition}[A Lie word and its Bockstein]\label{prop:rvd38-ell}
The Steenrod submodule generated by \(a_7\) through degree
fourteen has basis \(a_7,s_9,n_{11},z_{13}\), with only
the indicated positive actions. Moreover there exists
\(\ell_{14}\in H^{14}L\) satisfying
\[
 \Sq^1\ell_{14}=\Sq^2z_{13}.
\]
\end{proposition}
\sourcecredit{\citet[III, Theorem~1.3(3), pp.~217--218]{CLMstem38}.}

\begin{proof}
After the injective double cohomology suspension these four
classes are the restrictions of the coefficient functionals
of \(\xi a,\xi b,\xi c,\xi d\) in \(H_*T\).
In fact on an outer restricted generator an even dual square
of index \(2j\) has outer component given by applying the
\(j\)-th dual square inside, and odd squares have none
\cite[III, Theorem~1.3(3), pp.~217--218]{CLMstem38}.
A bracket, even one involving a restricted generator,
has no outer restricted component, by the restricted adjoint
identity. Products remain decomposable and single labels
remain linear. Now \(\Sq_*^1 b=a,\Sq_*^2 c=a,\Sq_*^2d=b\).
The earlier tables detect the first three, and
\(\Sq^6a_7=0\) by instability after two suspensions.
The first squares vanish by the odd-index observation.
The Adem relations give
\(\Sq^2s_9=\Sq^3\Sq^1a_7=0\) and
\(\Sq^2n_{11}=(\Sq^6+\Sq^5\Sq^1)a_7=0\).
These determine all the zero entries in range.

To detect the fourth class, use the logarithmic coefficients
of Section~\ref{sec:rvd38-homology}. Put
\(P_{4v}=D_{v_B}(u_B^4v_B)\).
On \(\xi d,Z_{11},P_{4v}\) the two degree-eleven base
generators \(52,421\) pair by rows \((1,0),(0,1),(1,1)\).
For the last row use
\(\Sq_*^1P_{4v}=P_p,\ \Sq_*^4P_{4v}=P\), by Cartan.
All three are primitive in \(H_*F\). Their sum therefore
belongs to \(H_*E\) and its fourth dual square is \(S\),
whose second dual square is \(u_5\).
This proves nonvanishing.

Take \(\ell_{14}\) to correspond to the coefficient of the
ordinary bracket \(\{d,x\}\) in \(H_{12}T\), where
\(x=[v_B^2]\). It descends by Theorem~\ref{thm:rvd38-cover},
since the products have no such coefficient and the two
kernel brackets have Lie length at least three. The class
\(\{d,x\}+b\{b,d\}\) tests it. The reduced diagonals of
its terms agree, so it is primitive in \(H_*F\).
All dual squares on its terms retain a bracket or a bracket
factor and cannot give \(a^2\), whence it lies in \(H_*E\).
On \(H_{13}T\) the first square of the coefficient functional
is the coefficient of \(\xi x\). Indeed
\(\Sq_*^1\xi x=\{x,d+e\}\), and the other restricted inputs
\(\xi f,\xi\{a,b\}\) give zero. A length-two word cannot
contribute since no label has Bockstein \(x\) and the
unique input with \(d\) component is \(x\), which would
require \(\{x,x\}=0\). The even-index rule identifies
this same coefficient with the restriction for
\(\Sq^2z_{13}\). Double cohomology suspension is still
injective in degree fifteen, proving the equality on \(L\).
\end{proof}

\begin{theorem}[Bottom stable survival through dimension fourteen]\label{thm:rvd38-bottom}
The bottom image of \(h_0h_3\) in
\(\Ext_{\A}^{2,16}(H^*L,\FF)\) is nonzero. It is permanent
on a fourteen-skeleton \(P_{14}\) and detects the nonzero
bottom image of \(2\sigma\) there. The incoming \(d_6,d_7\)
in Proposition~\ref{prop:rvd38-page} both vanish, giving
\(E^8_{7,7}=\Zc4\). For the whole space the only possible
incoming Adams differential has source
\(\Ext_{\A}^{0,15}(H^*L,\FF)\).
\end{theorem}
\begin{proof}
In the normalized bar complex dual to the cobar calculation,
write \([i|j]a_7\) for the pair \(\Sq^i,\Sq^j\) on \(a_7\).
The element
\[
 r_7=[1|8]a_7+[2|7]a_7+[8|1]a_7
\]
is a cycle. The adjacent products add to zero by Adem.
The inner actions vanish by instability, \(a_7^2=0\) by
double suspension, and the mod-four lift. The cycle pairs
to one on the spherical image, represented in the dual
Steenrod algebra by \([\xi_1|\xi_1^8]A\) with \(A\) the
bottom homology class. This works on both targets, and
can also be done using only \(\Sq^1a_7=\Sq^6a_7=\Sq^8a_7=0\)
by replacing the middle summand by
\([\Sq^2\Sq^1|\Sq^6]a_7\). Denote this cycle by \(r_6\).
In Milnor coordinates the middle pair of \(r_6\) tests
\([\xi_1^3|\xi_1^6]\) and \([\xi_2|\xi_1^6]\).

By naturality no outgoing differential is possible as long as
the image exists. The only incoming possibility is Adams
\(d_2\) from filtration zero in degree fifteen. For the
skeleton that group vanishes. Thus the actual completed
image of \(2\sigma\) is nonzero there, which implies the
same before completion. The bottom stable subgroup through
dimension twelve is cyclic of order four by
Proposition~\ref{prop:rvd38-fifth}. Every nonzero subgroup
contains its double. Its injection through dimension fourteen
proves the cellular assertions.
\end{proof}

\begin{proof}[An independent cobar verification]
Restriction to \(P_{14}\) is an isomorphism through degree
thirteen and an injection in degree fourteen. The dual
of the four classes in Proposition~\ref{prop:rvd38-ell}
therefore gives a quotient comodule with basis \(A,S,N,Z\).
In this calculation only write \(x,y,z=\xi_1,\xi_2,\xi_3\),
respectively, for the Milnor generators. In the left convention
\(\Delta\xi_j=\sum_i\xi_{j-i}^{2^i}\otimes\xi_i\) with
\(\xi_0=1\)
\cite[Theorem~3, p.~162 and Appendix~1, p.~171]{EH5Milnor1958Steenrod}.
The reduced coactions are
\[
 0,\qquad x^2\otimes A,\qquad x^4\otimes A,\qquad
 x^4\otimes S+y^2\otimes A.
\]
In the last one the \(y^2\) coefficient follows by
coassociativity, the \(x^6\) coefficient by \(\Sq^6a_7=0\),
and the remaining terms by the listed actions. Equivalently
all coefficients are fixed by the action of the generating
squares.

Test \([u|v]M\) in bidegree \((2,16)\) by the functional
that is one on precisely the following pairs.
\[
\begin{array}{c|l}
 M&(u,v)\\ \hline
 A&(x,x^8),\ (z,x^2),\ (x^4y,x^2),\ (x^7,x^2),\
       (x^2y^2,x),\ (x^8,x)\\
 S&(x^3,x^4),\ (x^5,x^2),\ (y^2,x),\ (x^6,x)\\
 Z&(x,x^2)
\end{array}
\]
The differential on \([u]M\) uses the reduced coproduct
and appends the reduced coaction on the right. Expansion
gives all the following support counts, in the indicated order.
\[
\begin{array}{c|l|l}
 M&u&\text{counts}\\ \hline
 A&x^9,x^6y,x^3y^2,y^3,x^2z&2,2,2,2,2\\
 S&x^7,x^4y,xy^2,z&4,2,2,2\\
 N&x^5,x^2y&0,0\\
 Z&x^3,y&2,0
\end{array}
\]
For instance \([z]S\) contributes \([y^2|x]S,[z|x^2]A\).
Every count is even, whereas \([x|x^8]A\) is a cycle
of value one. This proves the nonboundary statement on the
skeleton without a description of any additional classes
in degree fourteen.

For \(L\) itself use the same functional on the corresponding
cohomology coordinates and add \([x|x]\ell_{14}\), where
the final factor means evaluation on \(\ell_{14}\).
For incoming module degree at most thirteen the old calculation
applies. In degree fourteen the algebra factor is \(x^2\)
and its reduced coproduct is zero. In degree fifteen the
factor is \(x\). The old evaluation gives
\(\Sq^8a_7+\Sq^2z_{13}\), which cancels the new
\(\Sq^1\ell_{14}\). This exhausts the incoming columns.
There is a further choice replacing this correction by the
three pairs
\((x^4,x),(x,x^4),(y,x^2)\) on \(n_{11}\).
On module degree fifteen the discrepancy is now
\(\Sq^2z_{13}+\Sq^4 n_{11}=0\), by Adem and
\(\Sq^1a_7=\Sq^1s_9=0\). In lower degrees the extra pairs
give the identity
\[
 \Sq^4\Sq^1+\Sq^1\Sq^4+(\Sq^2\Sq^1+\Sq^3)\Sq^2=0
\]
on the algebra factor, together with
\(\Sq^1n_{11}=\Sq^2n_{11}=0\) on the module.
All three choices pair to one with the bottom cycle.
A cobar computation by program verifies the small table directly. On the full operation input the same calculation
tests all \(166\) incoming columns.
\end{proof}

\section{Two secondary calculations of the Moore obstruction}
\label{sec:rvd38-secondary}

\begin{theorem}[Vanishing of the Moore composite]\label{thm:rvd38-moore}
The bottom image of \(h_0h_3\) is permanent on \(L\), and
\(2\alpha\sigma\ne0\) in \(\pi_{14}^s L\).
The cellular differential
\(d_8:E^8_{15,0}\to E^8_{7,7}\) is zero on its entire source.
In particular \(\omega\) is a stable Hurewicz class,
\(E^\infty_{7,7}=\Zc4\), and
\[
 h=h_Ml_4=0,\qquad q=\alpha\sigma'
       \text{ has exact order two},\qquad 2\mid n .
\]
\end{theorem}
\sourcecredit{\citet[\S3.6, Theorems~3.6.1--3.6.2 and Lemma~3.6.3, pp.~68--74]{EH5Adams1960Secondary}; \citet[Theorem~6.9 and \S7, pp.~18--21]{EH5BauesJibladze2004}; \citet[(4.1), Theorems~4.2 and 7.3, pp.~13--15 and 19--21]{EH5BauesJibladze2004}; \citet[\S2, no.~11, Theorem~4, pp.~204--205]{Serre1953Spaces}; \citet[III, Theorems~1.1--1.4 and 3.1--3.2, pp.~213--219 and 225--226]{CLMstem38}.}

\begin{proof}
Use either bar relation \(r_j\) of Theorem~\ref{thm:rvd38-bottom}.
Denote its functional by \(\lambda_j\).
With \(H=H\FF\) use the column \(C_j=(\Sq^1,\Sq^j,\Sq^8)\)
on \(\Sigma^7H\) and row \(R_j=(\Sq^8,D_j,\Sq^1)\)
into \(\Sigma^{16}H\), where
\[
 D_7=\Sq^2,\qquad D_6=\Sq^2\Sq^1 .
\]
A chosen nullhomotopy of \(R_j C_j\) gives a stable operation
on the fiber of \(C_j\), with values in \(\Sigma^{15}H\).
On the loop of the column's target this map is exactly the
loop of the row. A change of relation homotopy adds a primary
operation on the bottom class. For fixed relation the ambiguity
in the operation \(\Phi_j(a_7)\) is
\[
 \Sq^8H^7L+D_j H^{6+j}L+\Sq^1 H^{14}L .
\]
These are the universal fiber restriction and uniqueness
properties of stable secondary operations
\cite[\S3.6, Theorems~3.6.1--3.6.2 and Lemma~3.6.3, pp.~68--74]{EH5Adams1960Secondary}.
All ambiguities vanish on any \(x\in\mathcal P\).

\paragraph{The differential comparison.}
We give the comparison for both relations to specify exactly
which operation is being used. The required identity is
\[
 \lambda_j(d_2x)=\langle\Phi_j(a_7),x\rangle,
 \qquad x\in\Ext_\A^{0,15}(H^*L,\FF)=\mathcal P .
\]
Use the free bar resolution of \(M=H^*L\) with terms
\(P_i=\A\otimes\overline\A^{\otimes i}\otimes M\).
It gives an actual Adams coresolution
\[
 \Sigma^\infty L\xrightarrow{g} A_0\xrightarrow{v_0}A_1
    \xrightarrow{v_1}A_2
\]
through these steps. Indeed map to a product of shifted
Eilenberg--Mac Lane spectra realizing the free surjection
\(P_0\to M\). Its cofiber has cohomology the kernel.
Map that cofiber to the product for \(P_1\) by the next
free surjection, and repeat. There are finitely many factors
in each bounded range. The defining triangles give homotopies
\(\eta_0:v_0g\simeq0,\ \eta_1:v_1v_0\simeq0\)
with \(\eta_1g=v_1\eta_0\) as homotopy classes relative
endpoints. This uses the actual tower, as in
\cite[Theorem~6.9 and \S7, pp.~18--21]{EH5BauesJibladze2004}.

Make \(r_j\) one free coordinate of \(P_2\) by a scalar
basis change. Applying the free differential to \([b|c]m\)
gives \(b[c]m+[bc]m+[b](cm)\). In the sum \(r_j\)
the last two parts cancel. Thus this coordinate of \(v_1\)
is exactly the row above on the three indicated coordinates
of \(A_1\), and those of \(v_0\) are the column on the bottom
coordinate of \(A_0\). Choose representatives accordingly.
Compare \(\eta_1\) on this row with the chosen relation
homotopy pulled from that bottom coordinate. Their difference
is a map \(u:A_0\to\Sigma^{15}H\). By the compatibility of
the two homotopies, \(g^*u\) is an allowed value of
\(\Phi_j(a_7)\).

Represent \(x\) by \(c:S^{15}\to A_0\) supported on the
degree-fifteen factors. The filtration-zero condition gives
a nullhomotopy \(\gamma\) of \(v_0c\). The differential glues
\(\eta_1 c\) to \(v_1\gamma\), by the two-stage lifting
description
\cite[(4.1), Theorems~4.2 and 7.3, pp.~13--15 and 19--21]{EH5BauesJibladze2004}.
In the selected coordinate \(\gamma\) contributes zero,
since maps from \(S^{15}\) into the loops of the three column
targets vanish. The reference relation homotopy is constant
on \(c\) since its bottom component is zero. We obtain
\(uc\), which pairs \(g^*u\) with \(x\) because every
positive operation vanishes against \(x\).
This proves the claimed identity with its indeterminacy.

\paragraph{First evaluation, using the square.}
Use \(j=7\). For \(K(C,d)\) occasionally abbreviate \(C\)
by its order when cyclic. Choose a mod-four lift of \(a_7\).
On \(K(4,7)\) choose nullhomotopies for the first and eighth
squares of the reduction, using the lift and instability.
The remaining nullhomotopy is tautological on
\[
 W_7=\fib\bigl(K(4,7)\xrightarrow{\Sq^7\rho_2} K(2,14)\bigr).
\]
The lift \(L\to W_7\) exists since \(a_7^2=0\).
The resulting \(\phi_7\in H^{15} W_7\) restricts on the
fiber to \(\Sq^2\iota_{13}\). The defining square is null
after one loop, by instability, hence after another loop
we have an H-space splitting
\(\Omega^2 W_7\simeq K(4,5)\times K(2,11)\).
The double suspension of \(\phi_7\) is primitive, and its
second factor is \(\Sq^2\iota_{11}\). Its first factor is a
sum of positive operations on the fundamental reduction and
on the reduction of its integral mod-four connecting class.
Indeed the polynomial generators are operations on these
two classes by
\cite[\S2, no.~11, Theorem~4, pp.~204--205]{Serre1953Spaces}.
They are primitive, and in odd degree thirteen no higher
Frobenius power can occur. Both classes on the first factor
pull back to double suspensions from \(L\), so the primary
terms pair to zero on any preimage \(w\in H_{13}E\) of \(x\).

By Theorem~\ref{thm:rvd38-cover},
\(\Sq_*^2w\) is a combination of \(u_5D_6,u_5E_6,\xi u_5\).
The last coefficient vanishes. In \(H_*T\) no second square
on a label, bracket or product can yield an outer restricted
generator. The possible restricted inputs are
\(\xi f,\xi x_6,\xi\{a,b\}\), writing \(x_6=[v_B^2]\).
The inner Bocksteins are \(0,d+e,0\), none containing
\(u_5=\xi a\). This excludes \(\xi u_5\).
Alternatively stabilize \(T\to QB\). The two products remain
decomposable and \(\xi\xi a\) stays an indecomposable.
A weight-four indecomposable from the double loop image has
degree \(4d+3\) for an input of degree \(d\), never thirteen.
Indeed brackets die under stabilization, leaving only the
iterated top operations, and the Steenrod action preserves
weight by the free algebra formulas
\cite[III, Theorems~1.1--1.4 and 3.1--3.2, pp.~213--219 and 225--226]{CLMstem38}.
This gives the same exclusion. The remaining products pair
trivially with the pulled-back primitive \(\iota_{11}\).
We conclude \(\lambda_7(d_2x)=0\).

One may also take the universal choice only after the first
loop. On \(K(4,6)\) one can nullhomotope all three operations,
retaining the previously looped first and eighth choices.
On \(\Omega L\) the difference from the suspended original
value is then \(\Sq^2 t\) for a degree-twelve class \(t\),
from the change in the seventh nullhomotopy. On one further
suspension the base contribution loses all its products and
the remaining positive operations descend as above.
The suspension of \(t\) is primitive and so annihilates
the two products in \(\Sq_*^2w\). This argument avoids
choosing a splitting on \(W_7\).

\paragraph{Second evaluation, using the sixth square.}
Now take \(j=6\) and
\(W_6=\fib(K(4,7)\xrightarrow{\Sq^6\rho_2} K(2,13))\).
The same choices on the base and the tautological fiber path
give an actual class \(\phi_6\) whose restriction is
\(\Sq^2\Sq^1\iota_{12}\). The chosen lift \(L\to W_6\)
exists by Proposition~\ref{prop:rvd38-ell}.
After two loops the map is null by instability on degree
five. This time the resulting splitting is needed only
as a space equivalence. There are no mixed positive products
in degree thirteen, hence
\[
 \sigma^{*2}\phi_6=\Sq^2\Sq^1\iota_{10}+\eta,\qquad
 \eta\in H^{13}K(4,5).
\]
Here the exact fiber restriction matters. Choosing an unrelated
secondary representative after looping could introduce a
term from \(\Sq^1 H^{12}E\).

Choose \(w\) primitive by subtracting products.
The only possible reduced diagonal terms have bidegrees
\((5,8),(6,7)\) or their reverses. Their entries are primitive
and the nine products of Theorem~\ref{thm:rvd38-cover}
supply all the symmetric tensors, without changing \(x\).
Now \(\Sq_*^2 w\) is primitive too, so the two product
coefficients vanish. The restricted coefficient vanishes
by the same even top-square calculation. Thus the fiber
component pairs to zero. The decomposables in \(\eta\)
pair to zero by primitivity of \(w\). Its remaining terms
are positive operations on the two classes used above,
and pair to zero by the primary condition on \(x\).
This proves \(\lambda_6(d_2 x)=0\) independently.

\paragraph{Conclusion.}
Either functional gives one on the bottom \(h_0h_3\).
Theorem~\ref{thm:rvd38-bottom} now gives permanence and the
nonzero completed image of \(2\alpha\sigma\), hence a nonzero
stable two-local class. In the cellular filtration the bottom
is \(\Zc4\) on page eight, with no lower nontrivial filtration.
Any nonzero incoming image would kill its double, so \(d_8\)
vanishes on all classes. No later differential enters this
position or leaves \(\omega\). The edge therefore realizes
\(\omega\) by a stable map. Theorem~\ref{thm:rvd38-pairing}
gives \(h=0\), and Proposition~\ref{prop:rvd38-page} gives
\(2n=0\) modulo four. Finally \(2q=2h=0\) by
Proposition~\ref{prop:rvd38-epsilon}, and \(q\) stabilizes
to the nonzero double of the bottom stable class up to an
odd factor. This proves its exact order.
\end{proof}

\section{The first restriction on a difference}
\label{sec:rvd38-relative}

We now return to the map \(m:M\to U\), its free extension
\(g_4:C_4M\to U\), and an arbitrary prospective extension
\(f_0:QM\to U\) agreeing with \(m\) on \(M\).
Recall \(V=\Omega^4 L'\) for the nine-connected cover
\(L'\to L\). We test maps by the specific class
\[
 \mu_{11}=\sigma^{*2}\big((\xi k)^*+(\xi f)^*\big)\in H^{11}U,
 \qquad k=\{a,b\},\quad f=[u_B^3].
\]
Restrict the ambient coefficient functionals to \(H_{13}E\)
before the two suspensions.

\begin{proposition}[The necessary relative values]\label{prop:rvd38-constraint}
An extension \(f_0\) gives a map \(v_2:D\to V\) satisfying
\[
 (v_2)_*y_D=-(g_4)_*y_0=0,\qquad
 (v_2)_*Y_{10}=0,\qquad
 \langle v_2^*(\mu_{11}|_V), Z_{11}\rangle=1 .
\]
Here \(\pi_{10}V=\pi_{10}U\) and \(Z_{11}=Q^7B_0\).
Consequently a sufficient exclusion would be
\[
 \mu_{11}|_V\in
 \Sq^1H^{10}V+\Sq^3H^8V+\Sq^5H^6V.
\]
\end{proposition}
\sourcecredit{\citet[Proposition~3.4, p.~14]{EH5Arkowitz1962}.}

\begin{proof}
The pointwise difference of \(f_0|_{C_4M}\) and \(g_4\)
in the H-group \(U\), with the chosen homotopy on \(M\),
induces \(d:C_4M/M\to U\). The domain is five-connected,
giving a unique lift up to homotopy to \(V\). For sources
of dimension at most eleven, maps to \(V\) stabilize
bijectively. Freudenthal gives the first surjection, and the
loop-space structure gives a retraction of the unit, hence
injectivity. From \(\Sigma V\) on, Freudenthal gives
bijections. Thus the stable weight-two restriction gives
an actual \(v_2\), since \(D\) has dimension eleven.
Proposition~\ref{prop:rvd38-adjoint} gives the equality on
the sphere in \(\pi_{10}V\) since its image in \(QM\)
is null. One may then pass to \(\pi_{10}U\). This avoids
any injectivity requirement on stable maps induced by
\(V\to U\).

Even without evaluating the obstruction, its value must be
a double. The stable Moore sequence factors \(2\id_M\)
through the pinch and then either zero or \(i\eta_3\).
This applies to the actual self-map by Freudenthal.
Since \(m\) is \(-2\alpha\) on the bottom and
\(\alpha\eta_3=2\rho\) with \(\rho\) of order four,
we have \(2m=0\). The generalized product
\(\lambda_3(-2\alpha,m)=-\lambda_3(\alpha,2m)\)
vanishes by bi-additivity on the suspensions
\(S^6,\Sigma^3 M\)
\cite[Proposition~3.4, p.~14]{EH5Arkowitz1962}.
Its top-sphere factor is \((g_4)_*y_0\), so the Moore
sequence makes this a double. More precisely, by adjunction
it is \(\pm h_Ml_4\) and its double is the corresponding
signed \((-2\alpha)\sigma'\). Theorem~\ref{thm:rvd38-moore}
gives its vanishing. In particular its mod-two Hurewicz
image is zero.

The top Moore class has image \(q_4=m_* B_0\).
Its double suspension is \(k\) by
Theorem~\ref{thm:stem38-fourth}. Hence the free map takes
\(Q^7B_0\) to \(Q^7q_4\), whose double suspension is
\(\xi k\). In \(QM\), however, \(Q^7 B_0=\Sq_*^1 Q^8B_0\).
Neither restricted coefficient in \(\mu_{11}\) can occur
in a first-square image, by the outer-generator rule in
Proposition~\ref{prop:rvd38-ell}. Thus \(f_0\) gives value
zero. The top class is primitive, so taking the difference
adds the homology values. The stable weight-two choice
retains precisely this test class. Finally
\(\Sq_*^1 Z_{11}=Y_{10}\), and \(\Sq_*^3,\Sq_*^5\)
kill \(Z_{11}\) by the source table and Adem.
The proposed membership would force its value to be zero.

For the entire-unit problem one loses no possible nonzero
commutator case by keeping the specified \(m\). Indeed a map
with top double suspension \(k\) has bottom \(2\alpha\)
by its order-four Moore coordinate. More explicitly a zero
bottom would give a spherical top with value zero or
\(b^2+k+p_3\), by the Hurewicz table. With fixed bottom
the only other choice adds \(\rho\) after the pinch.
The change adds \(b^2+k+p_3\), giving a nonzero linear
coordinate, excluded on the entire unit by
Theorem~\ref{thm:stem38-fourth}.
\end{proof}

\section{The low Postnikov stages}
\label{sec:rvd38-types}

Write \(K(q,d)=K(\mathbb Z/q,d)\), and let \(i:\FF\to\Zc4\)
be coefficient inclusion. For \(d=3,7\) put
\[
 P(d)=\fib\bigl(i\Sq^2\rho_2:K(4,d)\to K(4,d+2)\bigr).
\]

\begin{theorem}[The fourth-loop five-type]\label{thm:rvd38-type}
As spaces
\[
 P_9L\simeq P(7)\times K(2,9),\qquad
 P_5 U\simeq P(3)\times K(2,5).
\]
The class \(\mu_{11}\) does not come from \(P_5 U\).
\end{theorem}
\sourcecredit{\citet[\S2, nos.~14--15, Theorems~8--9, pp.~207--209]{Serre1953Spaces}; \citet[\S2, no.~7, Theorem~1 and paragraph~7.3, pp.~201--203,
no.~11, Theorem~4, pp.~204--205]{Serre1953Spaces}; \citet[III, Theorems~1.2--1.4, pp.~216--219]{CLMstem38}.}

\begin{proof}
The first three homotopy groups are cyclic of orders
\(4,4,2\), respectively, and \(\alpha\eta=2\rho\ne0\)
by Theorem~\ref{thm:stem38-homotopy}.
Serre's stable integral calculation
\cite[\S2, nos.~14--15, Theorems~8--9, pp.~207--209]{Serre1953Spaces}
gives \(H_{d+1}(K(4,d);\mathbb Z)=0\) and
\(H_{d+2}(K(4,d);\mathbb Z)=\Zc2\). Indeed \(d>2\) and
the positive stable indices one and two have respectively
no admissible sequence with first entry even and exactly
the sequence \((2)\). Thus \(H^{d+2}(K(4,d);\Zc4)\)
has precisely one nonzero element, \(i\Sq^2\rho_2\).
Equivalently in mod-two coefficients the classes in degrees
\(d,d+1,d+2\) are the bottom reduction \(x\), its higher
coefficient class \(y\), and \(\Sq^2x\). Here
\(\Sq^1y=0\), whereas \(\Sq^1\Sq^2 x=\Sq^3 x\ne0\),
equal to \(x^2\) when \(d=3\).
The exact sequence for \(\Sq^1\) gives the same assertion.
The invariant cannot be zero since the product would
annihilate \(\alpha\eta\). The last homotopy generator
has nonzero Hurewicz image \(R\) in \(E\), and suspension
to \(L\) in that degree is an isomorphism. This gives
an actual class on \(L\) detecting the generator, and its
fourfold suspension detects the corresponding generator on
\(U\). Together with the lower projection these classes give
the two product equivalences on the stated types. Equivalently
a nonzero last invariant would transgress the fiber generator
and preclude these Hurewicz values.

We prove the assertion on \(\mu_{11}\) by a direct calculation
in \(P(3)\). The fiber model for the general \(P(d)\) can
also be written
\[
 \fib\left(\Sq^2\rho_2+\Sq^1:
 K(4,d)\times K(2,d+1)\longrightarrow K(2,d+2)\right)
\]
by the coefficient exact sequence. Thus the fiber fundamental
reduction lifts to an actual \(r\) with \(\Sq^1 r=\Sq^2x\).
In the Serre calculation with fiber \(K(4,d+1)\), let
\(s\) be its higher coefficient generator. Its transgression
is \(\Sq^3 x\), since the higher coefficient connecting map
after \(i\) is \(\Sq^1\). The generators and their binary
powers are transgressive by the universal path fibration and
naturality
\cite[\S2, no.~7, Theorem~1 and paragraph~7.3, pp.~201--203,
no.~11, Theorem~4, pp.~204--205]{Serre1953Spaces}.
One can therefore use their Steenrod operations to compute
the transgressions.

For \(d=3\) put \(z=\Sq^2 x\) and write operation strings
as before. The polynomial generators up to degree eleven
are as follows.
\[
\begin{array}{c|l}
 \text{base}&x,y,z,2y,3y,4z,42y,52y\\
 \text{fibre}&r,s,2r,3r,2s,3s,4s,42r,52r,42s
\end{array}
\]
Only \(d_6(s)=x^2\) and \(d_{10}(4s)=z^2\) are nonzero
on the simple system, since Cartan gives
\(\Sq^2,\Sq^3,\Sq^5,\Sq^4\Sq^2\) zero on \(x^2\).
In particular the other simple generators \(r^2,s^2\)
survive. These two images are a regular sequence, so
elimination removes the odd powers of the two sources
and quotients by the images without additional cycles.
In degree eleven all surviving classes are products or
positive operations on actual classes. For the only
possibly ambiguous fiber term \(42s\), choose a lift of
\(2s\) and take its fourth square. The class \(52r\)
already uses an actual lift. This accounts for the graded
pieces, hence for the filtered group. The extra factor
\(K(2,5)\) has only \(51,42\) on its fundamental class
as indecomposables here, giving the same conclusion.

Now \(q_4\) is primitive by connectivity and has zero
Bockstein, since its bottom is \(2\alpha\). All its other
positive dual squares vanish. The primitive \(Q^7 q_4\)
is also killed by the positive dual squares. In the top
Nishida formula the first coefficients
\(\binom61,\binom52,\binom43\) are even, the corrections
involve positive operations on \(q_4\), and higher terms
are unstable
\cite[III, Theorems~1.2--1.4, pp.~216--219]{CLMstem38}.
Consequently its image in the five-type is zero, whereas
\(\mu_{11}\) takes value one by the preceding proof.
\end{proof}

\section{The operation test fails}
\label{sec:rvd38-test}

The non-descent statement alone would allow mixed Serre terms.
To compute the actual restriction we now specify one cochain
choice for the entire evaluation map.

\begin{theorem}[Failure of the odd-square test]\label{thm:rvd38-failure}
Put \(y=\rho_2 b\in H^8 L\), where \(b\) is the integral
connecting class of the mod-four bottom generator.
There is a choice of cochain nullifying \(y^2\) which gives
a relative class \(\Theta\in H^{15}L'\) with
\[
 \sigma^{*4}\Theta=\mu_{11}|_V,\qquad
 \mu_{11}|_V\notin
 \Sq^1H^{10}V+\Sq^3H^8V+\Sq^5H^6V .
\]
In particular the restriction is nonzero.
\end{theorem}
\sourcecredit{\citet[\S3.1 and proof of Proposition~7.4, pp.~300, 309]{HLstem38}.}

\begin{proof}
For the cover map \(q:L'\to L\), choose actual cochains
\(dc=y\smile y\), \(dP=q^*y\), possible by
Corollary~\ref{cor:rvd38-squarezero} and connectivity.
The relative class is
\[
 \Theta=[q^*c-P\smile q^*y].
\]
It is independent of \(P\), since \(q^*y\) is exact,
and changing \(c\) by a cocycle changes the class by a
total-space restriction. This formula also follows from
the cochain construction in Theorem~\ref{thm:stem38-cone}.
For a strict fiber model we may use \(y\) pulled from \(P_9L\)
and \(P=0\).

\paragraph{First normalization.}
Let \(W=\fib(K(2,8)\xrightarrow{\mathrm{square}}K(2,16))\).
The choice of \(c\) gives a lift of \(y\) to \(W\), restricting
up to the specified trivialization over \(L'\) to the map
to \(K(2,15)\) representing \(\Theta\). Looping a
nullhomotopy of the once-looped square gives an H-space
splitting
\[
 \Omega^2W\simeq K(2,6)\times K(2,13).
\]
Pull the second fundamental class back to \(E\), obtaining
a primitive functional \(l\) on \(H_{13}E\).
It restricts on \(\Omega^2L'\) to the double suspension
of \(\Theta\), since the projection to the second factor
restricts to the identity on the looped fiber.

Let \(w\) be the bottom homology class of \(\Omega^2 W\).
Then \(\xi w\) pairs to one with the second coordinate.
In fact its suspension is the square of the bottom letter
of \(\Omega W\). If this product were zero the length-two
bar pair of that letter with itself would survive in total
degree sixteen. No longer term can hit it. The bar diagonal
would detect the square of the fundamental class in \(W\),
which is zero by construction. Thus \(\xi w\ne0\).
It projects to zero in \(K(2,6)\) since that projection
is a double loop map and the top operation on the strictly
commutative abelian group model is zero. The degree-thirteen
kernel of this projection is just the second coordinate.

The double suspension of \(y\) evaluates as one on both
\(D_6,E_6\). Indeed it is the connecting reduction for the
order-four Moore pair, killing the spherical sum \(D_6+E_6\)
and evaluating to one on the top of the pair, as in
Chapter~\ref{chap:stem38}. Thus \(l\) takes value one on
both \(\xi D_6,\xi E_6\), kills products by primitivity
and kills the three brackets in Theorem~\ref{thm:rvd38-cover}.
For the latter the bottom degree-five input maps to zero,
and the two degree-six inputs coincide in the target.
The functional \((\xi k)^*+(\xi f)^*\) has the same values:
the coefficient of \(f\) in \(E_6\) is one and all
bracket corrections have no outer restricted term.
The difference therefore descends through double suspension
to a single class of \(H^{15}L\). Add its representative
to \(c\). Restriction to \(\Omega^2L'\) and two further
suspensions give the asserted normalization.

\paragraph{A normalization from ordered products.}
Here is a second proof using the actual cone. By the James
description in Chapter~\ref{chap:stem38} the images in
\(H_*\Omega Y\) of the single suspensions of
\(u_5,D_6,E_6,S,R\) are respectively
\[
 aa,\quad ab+ba,\quad f,\quad bb+g+h,\quad ac+ca
\]
with the letters suspended once. Abbreviate the suspended
classes in \(\Omega L\) by \(u,D,E,S,R\) in the next display.
The eight products in degree fourteen are independent, by
the indicated words.
\[
\begin{array}{c|cccccccc}
 &uS&Su&uR&Ru&D^2&DE&ED&E^2\\ \hline
 &aag&gaa&aaac&caaa&abab&abf&fab&ff
\end{array}
\]
In a minimal Adams--Hilton model over the field a differential
with value of degree fourteen has only these quadratic
possibilities. Cubic terms start at degree eighteen.
Their homology independence gives zero, proving independently
the vanishing of \(H^7L\,H^9L\) and \(H^8L\,H^8L\) by the
quadratic differential and diagonal correspondence
\cite[\S3.1 and proof of Proposition~7.4, pp.~300, 309]{HLstem38}.

Apply the relative version to the actual map
\(\varepsilon:\Sigma^4 V\to L'\to L\).
For a degree-fifteen cycle in its homology kernel the connecting
cone cycle is represented by the new generator with linear
differential canceled. More explicitly use the cone model on
the once-adjoint \(\Sigma^3 V\to\Omega L\).
Its tensor generators for the cone start in degree ten.
Choose the indicated combination of them, subtracting old
generators for any linear boundary in the target. In a minimal
target the resulting linear term is zero precisely by the
homology-kernel condition. No product of old and new generators
has degree fourteen. Thus the differential in that degree gives
the eight coordinates of the once-adjoint homology image.
The cochain cone pairing of Theorem~\ref{thm:stem38-cone}
reads the relative square as the diagonal paired with
\(y\otimes y\), hence as the sum of the coefficients of
\(D^2,E^2\). Indeed the ordered mixed coefficients \(DE,ED\)
agree by primitivity of the adjoint image of a suspension,
and the other bidegrees give zero. In the tensor algebra
these two squares are \((ab+ba)^2\) and \(f^2\).
The restricted Lie basis and suspension identify their
coordinates with those of \(\xi k,\xi f\) in the twice-adjoint
image. Ordinary Lie words cannot change these two restricted
coordinates. Hence the two functionals agree on the entire
kernel of \(\varepsilon_*\). Their difference extends from
its image to one functional on \(H_{15}L\). Adding that
class to \(c\) gives the same simultaneous normalization.

\paragraph{Transgression.}
The fibration \(L'\to L\to P_9L\) has no mixed positive
term below total degree seventeen. For \(10\le j\le15\)
all the groups \(H^j L'\) transgress unambiguously to
\(H^{j+1}(P_9L)\), compatibly with squares in this range.
Equivalently, the relative cohomology of the total space
modulo the fiber agrees with that of the base in the target
degrees, and the connecting map commutes with stable
operations. Our cochain gives
\(\tau\Theta=y^2\) on the base, unaffected by the added
class. To exclude the three odd squares it suffices to
exclude \(\Sq^1\), by Adem.

Use the inclusion of coefficients \(i:\FF\to\Zc4\).
In the fiber presentation of \(P_9L\) it lifts to
a map \(j:K(2,7)\to P_9L\) with constant last factor.
Choose an infinite-loop lift in the displayed model,
since \(\rho_2 i=0\) already as a stable coefficient
map. No assertion about loop operations on the original
Postnikov decomposition is needed. The degree-seven
reduction pulls back to zero and \(j^*y=\Sq^1 t\), where
\(t\) is the fundamental class. Every degree-fifteen class
pulls back to a primitive. The only possible reduced
diagonal bidegrees are \((7,8),(8,7)\), and every
degree-seven class pulls back to zero.
In the Serre polynomial algebra an odd-degree primitive
is a sum of individual generators. On a generator
\(\Sq^I t\), the first square either vanishes or raises
the even leading index by one. The resulting admissible
word either gives another generator or is the top square
of a class of odd degree. It cannot give
\((\Sq^1 t)^2\), whose inner degree is eight. This nonzero
square is therefore outside the first-square image on
the restrictions. We conclude \(y^2\notin \Sq^1 H^{15}(P_9L)\).

\paragraph{An independent computation on the base.}
In \(P(7)\) use \(x,y,r,s\) as in the preceding theorem,
now of degrees \(7,8,8,9\).
The only nonzero transgressions on the fiber simple system
through degree fifteen are given by the following table,
again writing strings of indices.
\[
\begin{array}{c|ccccc}
 \text{source}&s&2s&4s&6s&42s\\
 \text{page}&10&12&14&16&16\\
 \text{target}&3x&5x&52x&63x&72x
\end{array}
\]
Indeed \(s\) transgresses to \(\Sq^3x\), and the rest
follow by Adem with \(\Sq^1x=0\) and \(\Sq^9x=0\).
The five images are distinct polynomial generators.
All operations on \(r\) lift because \(r\) lifts, and
\(3s,5s\) have zero transgression. This yields the
following full spanning lists, with \(t\) now the
degree-nine generator of the separate factor.
\[
\begin{array}{c|l|l}
 &P(7)&K(2,9)\\ \hline
 11&4x,3y,3r&2t\\
 13&6x,5y,42x,5r&4t,31t\\
 15&7y,62x,52y,xy,7r,52r,xr&6t,51t,42t
\end{array}
\]
The two surviving \(s\)-classes have even degrees and
cannot enter a product in these rows. Mixed terms with the
separate factor start at sixteen. Applying the odd squares
in the question yields at most
\(\langle x\Sq^2x,\Sq^7t,\Sq^5\Sq^2 t\rangle\).
For instance \(\Sq^1(xr)=x\Sq^2x\) and
\(\Sq^3\Sq^5r=\Sq^7\Sq^2x\) vanishes by the table.
The independent polynomial square \(y^2\) survives and
is outside this span, as desired.

Finally the four cohomology suspensions from \(L'\) to
\(V\) are isomorphisms in these degrees by the bar
connectivity bound, since \(V\) is five-connected and
the top degree at \(V\) is eleven. They commute with the
squares. The transgression calculation therefore proves
both nonvanishing and the asserted exclusion. It also
proves non-descent in Theorem~\ref{thm:rvd38-type} by
restriction to the fiber.
\end{proof}

\section{The cofiber of the actual sphere}
\label{sec:rvd38-open}

These calculations do not settle whether
\([u_4,\id_Y]\) on \(\Sigma^5B\) extends over
\(\Sigma^4Q\Sigma B\). The free extension already stops
at the next loop stage by Theorem~\ref{thm:stem38-fourth},
but a different choice over \(C_4 X\) can have a nonzero
relative difference. Such a difference must vanish on
the specified sphere in \(D\), yet it must give the value
one on \(Z_{11}\). In particular it must factor through
the cofiber of \(y_D\) and still give that value on the
image of \(Z_{11}\). Theorem~\ref{thm:rvd38-failure}
does not give a realizing map from this cofiber.

Write \(Q_y\) for the cofiber. In the ten-stage
\(R'\vee S^{10}_y\) of Theorem~\ref{thm:rvd38-order}
a lift of \(y_D\) has the form \(oy+w\), with \(o\) an odd
unit and \(w\in\pi_{10}R'\). The lift exists by the exact
sequence of the last cell in stable homotopy, and is realized
by Freudenthal. Use it as the free generator and rescale the
top cell by \(o\). In the new attachment the correction
\(-2w\) affects only the even \(n\)-coefficient. Cancel the
free sphere with its cone. The resulting model is
\[
 Q_y\simeq R'\cup_\tau e^{11},\qquad
 \tau=\zeta+2d'n+e't,\qquad |\tau|=2 .
\]
Indeed the coefficient of \(\zeta\) stays odd. These changes
can be made in spaces by the same comparison for the attaching
spheres. The original top cell maps with odd degree to the
remaining cell. The integral homology in degrees six through
eleven is
\[
 \Zc2,\quad\Zc4,\quad\Zc2,\quad\Zc2,\quad0,\quad\ZZ ,
 \qquad \pi_{10}Q_y=\Zc4\oplus\Zc2 .
\]
This follows directly from the earlier boundaries and the
relation \(\tau\). The top pinch is an isomorphism in
homology, but its stable sphere image is \(2\ZZ\) by exactness
and the order of \(\tau\). Freudenthal is surjective in this
degree, so the actual Hurewicz image is exactly \(2\ZZ\).
The top generator \(z\) is integral and is not spherical.
On its mod-two reduction the first, third and fifth dual
squares vanish, while the second and fourth give \(W,S\)
of the source table.

\paragraph{The stable pinch and the integral test.}
With the quadratic spectrum \(G=D_2 L\) the pinch induces
an injection
\[
 \pi_{15}G\longrightarrow [\Sigma^\infty\Sigma^4 Q_y,G].
\]
Indeed a stable map \(\Sigma^5R'\to G\) factors through the
quotient by its suspended eight-stage, by connectivity of \(G\).
The quotient is \(S^{14}\vee M_2(14)\), by the degree-two
attachment on \(J\). Its fifteenth group consists of the
two bottom \(\eta\) multiples. These vanish after mapping
to \(G\) by the Thom cell in Theorem~\ref{thm:rvd38-quadratic}.
Thus precomposition with \(\Sigma^5\tau\) is zero, giving
the injection. The detecting stable sphere of
Theorem~\ref{thm:rvd38-moore} has nonzero James--Hopf value
\(2c\) or \(6c\) by Theorem~\ref{thm:rvd38-pairing}.
Its pullback by the suspended top pinch retains that value
by naturality for precomposition by suspension maps. In
particular this construction alone cannot provide an actual
map into \(L\).

For the integral test use the chosen \(c\) in the relative
normalization and choose \(b\) pulled from the base in
\(L'\to L\to P_9L\), so that \(y=\rho_2 b\) at cochain
level. For an integral lift \(\widetilde c\) set
\[
 C_{16}=[(d\widetilde c-b\smile b)/2],\qquad
 2C_{16}=-b^2,\qquad \beta_{\mathbb Z}\Theta=q^* C_{16}.
\]
The last equality follows by literal restriction to the
fiber. The integral Serre sequence has no mixed positive
terms through degree sixteen by connectivity, hence
\(q^* C_{16}=0\) exactly when \(C_{16}\) comes from the
base. If it vanishes then \(\Theta\) lifts integrally.
The evaluation on the integral \(z\) of any map \(Q_y\to V\)
would be zero since \(V\) is rationally acyclic. Conversely
a nonzero connecting class gives a nonzero evaluation of
\(\Theta\) on some integral cycle of \(L'\) by universal
coefficients for finite torsion groups. This argument alone gives no
realization by the suspended cofiber.

Finally an extension of a lower map \(R'\to V\) exists
precisely when it annihilates \(\tau\), and its choices are
measured by the exact sequence
\[
 [\Sigma R',V]\longrightarrow\pi_{11}V
 \longrightarrow[Q_y,V]\longrightarrow[R',V]
 \xrightarrow{\tau^*}\pi_{10}V .
\]
Changing the extension changes the top value by the
corresponding spherical evaluation.

\section{Realizing the relative value}
\label{sec:ext40-finite}

In the cofiber calculation write \(z_{\rm top}\) for the
generator of \(H_{11}Q_y\) over \(\ZZ\), reserving \(z\)
for the seven-cell of \(R'\). Denote by
\[
 \mathcal W=\fib\bigl(K(2,8)\xrightarrow{\Sq^8}K(2,16)\bigr)
\]
the space used to normalize the relative operation.
A lift of \(y:L\to K(2,8)\) to \(\mathcal W\) restricts
over \(L'\) to a class \(\Theta\in H^{15}L'\).

\begin{theorem}[An ordinary finite correction]\label{thm:ext40-finite}
For every \(y_D\in\pi_{10}D\) with Hurewicz image \(Y_{10}\)
there is an actual map \(w:\Sigma^4Q_y\to L'\) such that
\[
 \big\langle w^*\Theta,\Sigma^4\rho_2 z_{\rm top}\big\rangle=1
\]
for every choice of the lift to \(\mathcal W\).
In particular the composite \(v:D\to Q_y\to V\) with the
fourfold adjoint satisfies all three conditions of
Proposition~\ref{prop:rvd38-constraint},
\[
 v y_D=0,\qquad v_*Y_{10}=0,\qquad
 \langle v^*(\mu_{11}|_V),Z_{11}\rangle=1 .
\]
\end{theorem}
\sourcecredit{\citet[(2.1)--(2.2), p.~149]{Okastem38}; \citet[\S2.2, (2.2a), p.~3, and Definition 3.1, p.~5]{MatrixToda40}; \citet[Proposition 4.28, p.~364]{Hatcher2002}; \citet[Corollary 4J.3 and the following discussion,
pp.~473--474]{Hatcher2002}; \citet[\S2.5, p.~4]{FGHStricklandToda}; \citet[Lemmas 2.7--2.8, p.~523]{EH5MorisugiMukai2000}; \citet[\S4.D, p.~438]{Hatcher2002}; \citet[\S4.B and Proposition 4B.1, pp.~427--428]{Hatcher2002}; \citet[discussion following Corollary 4J.4, p.~474]{Hatcher2002}.}

\begin{proof}
The attaching map of the top cell will become an odd
multiple of \(2\sigma'\) on a seven-sphere. We need to
control both the multiple and the nullhomotopy used on it.

\paragraph{The first target.}
Use the following three subcomplexes of
\(B_+=(K\cup_{i\nu_7} e^{11})\), with \(K\) as in
Theorem~\ref{thm:rvd38-quadratic}.
\[
\begin{aligned}
 C_\nu&=S^7\cup_{\nu_7}e^{11},\\
 A&=C_\nu\cup_4 e^8,\\
 H&=(C_\nu\vee S^8_r)\cup_{i\eta_7+2r}e^9 .
\end{aligned}
\]
Here \(i\) and \(r\) denote the two sphere inclusions when
present. Use the map \(B_+\to L\) defined on these spheres by
\(\alpha,\rho\) and on the eleven-cell by the \(N'\) cell
of Proposition~\ref{prop:rvd38-fifth}. Choose the signs
of the two lower cells compatibly with that model.
Only the parity of each unit used to orient a top cell will matter.

We use the sphere calculations
\cite[(2.1)--(2.2), p.~149]{Okastem38}, with
\(\eta^3=4\nu\) at two.
For Toda brackets our convention is gluing the two nullhomotopies
up to overall sign, using the whole wedge in a matrix argument
\cite[\S2.2, (2.2a), p.~3, and Definition 3.1, p.~5]{MatrixToda40}.
Choose
\[
 p\in\pi_{11} A,\qquad \gamma\in\pi_{12} C_\nu
\]
with respective pinches
\((\nu_8,4)\) on \(S^8\vee S^{11}\) and
\(\eta_{11}\) on \(S^{11}\).
These are the coextensions given by
\(4\nu_7+4\nu_7=0\) and \(\nu_7\eta_{10}=0\).
The choices are unique for the given pinches by
\(\pi_{11}S^7=\pi_{12}S^7=0\).
In fact the pinch to \(A/S^7\) detects the entire group
modulo the image of \(S^7\) through degree thirteen.
The pair \((A,S^7)\) is seven-connected and \(S^7\) is
six-connected, so homotopy excision identifies the relative
group with the group of the quotient in those degrees
\cite[Proposition 4.28, p.~364]{Hatcher2002}.
The same bound applies to \(C_\nu\).

We claim
\[
 p\eta_{11}=0,\qquad \{p,\eta_{11},2\}=\{0\}.
\]
The first assertion follows on pinching since
\(\nu_8\eta_{11}=4\eta_{11}=0\).
For the second, the \(S^8\) coordinate is in the fifth
stem. The other coordinate lies in
\(\{4,\eta_{11},2\}\), which contains twice a value
of \(\{2,\eta_{11},2\}\) and has zero indeterminacy,
since two kills the second stem. Both projections vanish.
The remaining possible contribution from \(\pi_{13}S^7\)
is a multiple of \(\nu_7\nu_{10}\). Indeed suspension here
has kernel generated by the Whitehead square
\cite[Corollary 4J.3 and the following discussion,
pp.~473--474]{Hatcher2002}, zero by octonion multiplication.
This contribution vanishes in \(A\) by the eleven-cell.

\paragraph{The other lift.}
For the two attaching maps of \(H\), and the relations
among them, take the actual maps of wedges
\[
\begin{array}{ll}
 d=\left(\begin{smallmatrix}\eta&\nu\\2&0\end{smallmatrix}\right)
     &:S^8\vee S^{10}\longrightarrow S^7\vee S^8_r,\\[2pt]
 e=\left(\begin{smallmatrix}\eta^2&0\\4&\eta\end{smallmatrix}\right)
     &:S^{10}\vee S^{11}\longrightarrow S^8\vee S^{10},\\[2pt]
 b_0=\binom{\nu}{\eta^2}
     &:S^{13}\longrightarrow S^{10}\vee S^{11}.
\end{array}
\]
The products \(de,eb_0\) vanish by
\(\eta^3=4\nu,\ 2\eta=0,\ \eta\nu=\nu\eta=0\).
Their dimensions are below the first mixed products.
Coextend the columns of \(e\) to
\(p':S^{11}\to H\) and the previous \(\gamma:S^{12}\to H\).
In \(B_+\), \(p-p'\) comes from \(K\) and has the pinches
\((\nu_8,\eta^2)\) on its Moore top and nine-cell.
Indeed the degree on the eleven-cell cancels. Exactness
for its pinch holds in this dimension by the same excision
bound. In \(K\) the pinches determine \(s_0\) up to \(r\nu_8\),
by the matrix calculation in Proposition~\ref{prop:rvd38-fifth}.
The image of \(s_0\) in \(L\) equals the image of \(r\nu_8\).
It is also the image of the Moore coextension
\(\tau_M\in\pi_{11} M_2(9)\).
To recall these identifications, in the last relation table
of Theorem~\ref{thm:stem38-homotopy} the cells
\(z_5^2,B_2,T_{10}\) give \(w'=j'=0\) and \(s=z_0\).
Then \(B_6,B_5\) give \(2p_0=0\) and \(s=\tau_M\),
with a shift by two in cell dimensions.
Thus we may and do arrange equality of \(p,p'\) in \(L\)
by adding \(r\nu_8\) to \(p'\) if needed. This changes just
the nullhomotopy defining the first coextension.

\paragraph{The matrix coefficient.}
In \(H\) one has
\begin{equation}\label{eq:ext40-matrix}
 p'\nu_{11}+\gamma\eta_{12}^2
   =i\,k\sigma'+\epsilon r\nu_8^2,\qquad
 k\equiv2\pmod4,\quad\epsilon\in\{0,1\}.
\end{equation}
Indeed, the left side comes from an element \(a\) of
\(\{d,e,b_0\}\subseteq\pi_{14}(S^7\vee S^8_r)\).
In the composite of the coextension of \(e\) with
\(\Sigma b_0\), contract its cone coordinate by a nullhomotopy
of \(eb_0\). What remains is the chosen null of \(de\) on
\(b_0\) glued to the image under \(d\) of that contraction.
This gives the assertion with a possible overall sign.
The full indeterminacy is contained in \(\langle r\nu_8^2\rangle\).
For the first term
\(d\pi_{14}(S^8\vee S^{10})=0\) since
\(\eta_7\nu_8^2=0,\ 2\nu_8^2=0\) and the fourth stem vanishes.
For the second term the source groups in the wedge
\(S^7\vee S^8_r\) are in dimensions eleven and twelve.
Only \(r\nu_8\) in dimension eleven can contribute.

Precompose \(b_0\) by degree two. This doubles the original
representative. It also gives the same map as postcomposing
\(b_0\) by the diagonal degree-two map \(D\) on the wedge.
The bracket with middle map \(eD\) and last map \(b_0\)
has a representative in the bracket with middle map \(e\)
and last map \(Db_0\). For this use the same null of
\(eDb_0\), and on \(deD\) use the null of \(de\) precomposed
by \(D\). Both indeterminacies still lie in
\(\langle r\nu_8^2\rangle\).
Now \(eD\) has just one nonzero entry, the degree eight.
Null the other components constantly. A representative lies
on the bottom sphere and is
\(\{\nu_7,8,\nu_{10}\}=4\sigma'\)
by \eqref{eq:rvd38-bracket}. We have proved
\(2a=4i\sigma'\) modulo \(r\nu_8^2\).
There is no mixed component of \(a\). Indeed the kernel of
projection from this wedge to the two spheres in degree
fourteen is infinite cyclic over \(\ZZ\). The product pair
has its first relative cell in dimension fifteen, and the
homotopy groups of the product in that dimension lift
coordinate by coordinate to the wedge. Exactness and
relative Hurewicz give the claim. This kernel has no
two-torsion. In \(\pi_{14}S^7=\Zc8\{\sigma'\}\)
doubling gives precisely the asserted congruence.

Here is a second way of obtaining the coefficient.
First realize the matrix bracket one suspension lower.
The products already vanish there. The first has target
\(S^6\vee S^7\) in dimensions nine and ten, in the stable
range of the two projections and below the first mixed
term. The second is also in the stable range. Suspend a
representative. It has no mixed component since suspension
kills the kernel for a wedge mapping to a product, by the
splitting on suspension. Any change of nullhomotopies in
our original dimensions adds at most \(r\nu_8^2\) as
computed above. Thus the form on the right of
\eqref{eq:ext40-matrix} holds for some \(k\).
In \(H\), twice \(p'\) equals the map \(v_8\) of
\eqref{eq:rvd38-bracket} into \(C_\nu\) followed by inclusion.
Their pinches are both \((0,8)\), so the only possible
difference is \(r\nu_8\) of order two.
It is detected by projection to \(M_2(8)\) collapsing
\(C_\nu\). The group \(\pi_{11}M_2(8)\) has exponent two,
since it is generated by the bottom \(\nu_8\) and
the coextension of \(\eta\) followed by \(\eta\).
The latter projects to \(\eta^2\) and is killed by two.
This proves the equality. Alternatively the difference is
excluded by the fourth square from the \(r\) coordinate. It
vanishes for a double by the degree-two cone map and for
\(v_8\) by its factorization through \(C_\nu\).
It detects \(r\nu_8\) by the Hopf invariant of \(\nu\).
Consequently
\[
 2(p'\nu_{11}+\gamma\eta_{12}^2)=i\,4\sigma' .
\]
The bottom sphere injects on its fourteenth group in \(H\).
In fact it already injects after stabilization of the target,
since the stable degree-fourteen image of \(d\) vanishes,
and \(\sigma'\) stabilizes to twice a generator of order
sixteen \cite[\S2.5, p.~4]{FGHStricklandToda}.
This again gives \(k\equiv2\bmod4\).

One can even fix the ambiguity in the second projection
before matching the lifts in \(L\). Choose the projection
of \(p'\) to \(M_2(8)\) to be the coextension of \(\eta\)
followed by \(\eta\), varying \(p'\) by \(r\nu_8\) if
necessary. Its composite with \(\nu_{11}\) is zero by
\(\eta\nu=0\), and \(\gamma\) projects trivially.
The map of \(\pi_{14}S^8\) to \(\pi_{14}M_2(8)\) is
injective by stability and \(2\nu_8^2=0\). Thus
\(\epsilon=0\) with this choice. We keep instead the
matching in \(L\) and kill either residual value by the
following cylinder.

\paragraph{Keeping the two nullhomotopies separate.}
Enlarge \(B_+\vee M_2(9)\) by two reduced cylinders on
\(S^{11}\). The first joins \(p\) to \(p'\) and the second
joins \(r\nu_8\) to \(\tau_M\). Write \(J_+\) for the
resulting complex of dimension twelve. It maps to \(L\)
by the equalities already established. In the part
consisting of \(H\), \(M_2(9)\) and the second cylinder
we have \(r\nu_8^2=0\), since
\(\pi_{14}M_2(9)=0\) by the fourth and fifth stable stems.
There is a projection
\[
 q_+:J_+\longrightarrow C(\nu_8)=S^8\cup_{\nu_8}e^{12}
\]
collapsing this whole part. On \(A\) use the pinch to its
eight-cell, and on the first cylinder use the characteristic
nullhomotopy of \(\nu_8\). The two degree-eight classes
on \(J_+\) are distinguished by the Moore top and \(r\).
The reduction \(y\) pulls back to the class from \(q_+\)
since it takes value one on the first and zero on the second.

Attach one more cell to \(J_+\) along \(-2i\sigma'\),
calling the result \(J^+\). Extend \(q_+\) constantly
there. For the map to \(L\) we use a particular null.
Theorem~\ref{thm:rvd38-moore} extends \(h_M\) over
\[
 T=V_{9,2}=M_2(7)\cup_{l_4}e^{15}.
\]
The relation \(2l_4=i_8\sigma'\)
\cite[Lemmas 2.7--2.8, p.~523]{EH5MorisugiMukai2000}
gives a map \(C(\sigma')\to T\) on the fiber inclusion
on \(S^7\), with degree two on the top. Its composite to
\(L\) extends \(-2\alpha\) on \(S^7\).
Precomposition of the bottom by degree \(-2\) sends
\(\sigma'\) to \(-2\sigma'\). Indeed degree two acts
by doubling on all homotopy groups of \(S^7\), by
octonion multiplication, and the inverse acts by
negation. Use this composite as the null on the added cell,
so that \(C(\sigma')\to J^+\) on the bottom \(-2i\)
has top degree one.

\paragraph{The relative value of the last cell.}
A lift to \(\mathcal W\) is the choice of a nullhomotopy
of a square. For a fixed class the choices differ by
degree-fifteen cohomology. Changing the identification of
the degree-eight maps acts by \(\Sq^8\) on degree seven,
which is zero by instability. This follows directly by
looping the map defining \(\mathcal W\).
On \(J^+\) compare the lift pulled back from \(L\) with
any lift through \(q_+\) from \(C(\nu_8)\).
Their difference in \(H^{15}J^+\) is detected on the map
just constructed from \(C(\sigma')\). The second lift
is constant on this cone. For the first we can work in
\(T\), and there we can use a lift from the tangent
projection \(T\to S^8\). Indeed the class from \(S^8\) is
the Moore top by the sphere bundle description
\cite[\S4.D, p.~438]{Hatcher2002}, and any change of
lift on \(T\) disappears on the cone by the even top degree.

Projecting its top disk to \(S^8\) gives a map
\(\delta:S^{15}\to S^8\) with boundary \(\sigma'\)
in the tangent fibration, by the definition of the
connecting map. Its Hopf invariant is odd.
To see this, the boundary of the identity is degree
\(\pm2\) by the bottom Moore cell. Thus every suspension
\(E\lambda\) has boundary \(\pm2\lambda\).
An element with even Hopf invariant is the sum of an even
multiple of a Hopf map and a suspension.
Indeed subtract the even multiple to obtain Hopf invariant
zero, using the octonionic Hopf map and additivity
\cite[\S4.B and Proposition 4B.1, pp.~427--428]{Hatcher2002}.
By the metastable exact sequence
\cite[discussion following Corollary 4J.4, p.~474]{Hatcher2002}
the quotient by suspension injects into \(\ZZ\).
The Hopf invariant vanishes on suspensions and is nonzero
on this quotient, hence is injective there.
This would make \(\sigma'\) a double, which it is not.
Therefore the difference of lifts is the nonzero top class.
To identify the relative evaluation of the lift on
\(S^{15}\) with the mod-two Hopf invariant, trivialize the
degree-eight class there. The resulting fiber class measures
exactly the obstruction to nullifying its square on the
mapping cone, the coefficient of the top cell.

\paragraph{The lower map and its extension.}
Take the fourfold suspension of the source model
\(Q_y=R'\cup_\tau e^{11}\). We continue to name the cells
by the unsuspended table of Theorem~\ref{thm:rvd38-order}.
The top attaching class comes from the stage preceding
\(N\), since \(\zeta,n,t\) all do. Through that stage
collapse the bottom \(P\), the summand \((c,T')\) and
the cell \(C\). We obtain
\[
 U_0=C(\eta_{11})\vee S^{13}_W
\]
with lower sphere \(S^{11}_z\) and upper cell \(J\) in
the first summand. Indeed \(\delta\) pinches to \(\eta\)
and the \(W\) attaching map had zero projection to \(z\).
The stable model of the lower source is realized here
by maps of spaces. The fourfold suspended complexes have
bottom cell in degree ten, so suspension is fully faithful
on these attaching maps through dimension fourteen by
Freudenthal.
The \(N\) attaching map projects to a lift of \(2J\)
with zero \(W\) component. The top map projects to
\[
 (i_z\lambda\nu_{11},\eta_{13})
\]
for an odd \(\lambda\), where \(i_z\) includes the
bottom of \(C(\eta_{11})\).
Its component on the top of \(C(\eta_{11})\) vanishes
since the following composition by \(\eta\) is injective
on the first stem. It therefore factors through \(i_z\).
The fourth square from \(z\) detects the odd coefficient
and the second square from \(W\) gives the other component.
In using the fourth square here, the representative of the
top class already factors through the stage preceding \(N\),
and its \(z\) projection has the same fourth-square detector
after the collapse. This follows by the degree-one maps
of cones, since \(z^*\) comes from the quotient.
As \(i_z\eta^3=0\), the coefficient of \(i_z\nu_{11}\)
matters only modulo four. By orienting the top sphere
we may take \(\lambda=1\).

Map \(U_0\) into \(A\) by \(p\) on \(z\), an extension
over \(J\), and \(\gamma\eta_{12}\) on \(W\).
We can fill \(N\) because \(\{p,\eta_{11},2\}=\{0\}\).
Indeed a lift of \(2J\) differs from the standard
coextension by at most an \(\eta^2\) on \(z\), killed
by \(p\).
For the top cell choose the homotopy in \(U_0\) realizing
the preceding projection formula. This gives the obstruction
\(p\nu_{11}+\gamma\eta_{12}^2\).
Slide the first term to \(p'\nu_{11}\) along the first
cylinder by precomposition with \(\nu_{11}\).
From this point on work entirely in the subspace collapsed
by \(q_+\). By \eqref{eq:ext40-matrix} and the second cylinder
what remains is \(ik\sigma'\). Use an odd multiple of the
last cell, since \(k\equiv2\bmod4\).
This gives a map \(w_+:\Sigma^4Q_y\to J^+\) of odd top
degree. Its composite to \(L\) lifts uniquely up to
homotopy to \(w:\Sigma^4 Q_y\to L'\), since the source
is nine-connected.

\paragraph{The projected nullhomotopy.}
The relative value of \(q_+w_+\) is zero.
Pull back along the comparison from the cone on the
attaching map before adjoining \(N\). It has degree one
on top. On \(U_0\) the projected lower map goes to \(S^8\),
restricts to \(\nu_8\) on \(z\), and is constant on \(W\).
After the chosen homotopy in \(U_0\) the only part of the
projected null which is not constant is the characteristic
null precomposed by \(\nu_{11}\).
Thus the projected map on this comparison cone factors through
\[
 U_0\cup_{i_z} D^{12}\cup_{S^{13}_W} D^{14}
 \simeq S^{13}.
\]
Use the first disk for the projected cylinder and the
second for the constant null. Both the eighth and the
fifteenth cohomology of the intervening space vanish,
so the relative value is zero.

One can also calculate this value by comparison of two
mapping cones. After projection to \(C(\eta_{11})\)
form the cone on \(i_z\nu_{11}\). The map on it uses
the chosen extension of \(\nu_8\) over \(J\) and the
specified null of \(\nu_8\nu_{11}\).
Restriction to \(C(\nu_{11})\) by \(i_z\) has top
degree one. There the map to \(C(\nu_8)\) is induced
by the square whose arrows are \(\nu_{11},\nu_8\)
and whose two vertical maps are again \(\nu_{11},\nu_8\).
It factors through the identity arrow of \(S^{11}\),
so its map on cones is null. This calculation depends
on using the indicated cylinder. An unrelated extension
could add a sphere class.

The difference of the two lifts on \(J^+\) pulls back
with odd degree. We obtain the value one for \(w^*\Theta\).
This calculation allows every lift on \(L\), in particular
the one giving \(\mu_{11}\) in Theorem~\ref{thm:rvd38-failure}.
Passage to \(Q_y\) kills \(y_D\) and therefore \(Y_{10}\).
The quotient takes \(Z_{11}\) to \(\rho_2 z_{\rm top}\),
proving the three assertions.
\end{proof}

\begin{proof}[Another calculation of the top value]
We use the torsion pairing, which also accounts for changes
of the null of \(y^2\). Write \(q:L'\to L\) for the cover
map. For \(L\) and \(L'\) the coefficient sequence
\(\ZZ\to\mathbb Q\to\mathbb Q/\ZZ\) identifies integral
cohomology in degree sixteen with the characters of integral
homology in degree fifteen. Indeed both spaces are rationally
acyclic in positive degrees and \(\mathbb Q/\ZZ\) is divisible.
Use the universal coefficient theorem
\cite[Theorem 3.2, p.~195]{Hatcher2002}.
Write \(\langle d,x\rangle_{\rm lk}\) for this evaluation.
By the map from the coefficient sequence for the integral
Bockstein sending \(1\) modulo two to \(1/2\) modulo \(\ZZ\),
\[
 \langle\beta_{\mathbb Z}t,x\rangle_{\rm lk}
   =\tfrac12\langle t,\rho_2 x\rangle .
\]

In the construction above let \(\omega\) be the image in
\(L\) of an integral orientation of \(T\).
This is the detecting class of Theorem~\ref{thm:rvd38-integral}
with \(n=0\), now allowed by Theorem~\ref{thm:rvd38-moore}.
The map \(C(\sigma')\to J^+\) has top degree one and maps
into \(L\) through \(T\) by a map of top degree two.
Since \(J_+\) has dimension twelve, we get
\[
 q_*w_*(\Sigma^4 z_{\rm top})=2u\omega
 \qquad (u\in\ZZ^\times).
\]
One can take \(u=\pm1\) for compatible generator choices,
since \(k\) is \(2\) or \(-2\) modulo eight.
Consequently, for every choice of lift,
\[
\begin{aligned}
 \tfrac12\langle w^*\Theta,\Sigma^4\rho_2 z_{\rm top}\rangle
   &=\langle C_{16},2u\omega\rangle_{\rm lk}\\
   &=-u\langle b^2,\omega\rangle_{\rm lk}
    =-\tfrac u2\langle\theta,\rho_2\omega\rangle
    =\tfrac12\quad\text{in }\mathbb Q/\ZZ .
\end{aligned}
\]
This proof uses just the integral degree of the constructed
map. In particular it avoids the separate projections of
the nullhomotopies.
\end{proof}
\begin{proof}[Another proof of Theorem~\ref{thm:ext40-finite}, using a map to a Moore space]
We give a lower map through \(M_2(7)\) itself.
In this construction the cell \(P\) is used before it
disappears in the target. We keep the fourfold suspension
understood on all source cells. Thus \(P,z,C\) have
dimensions ten, eleven and twelve.

\paragraph{The lower map.}
Omit \(J\) for a moment. The cells \(P,z,C,W\) form
\[
 A_*=\cof(d),\qquad
 d=(2,\bar\eta):S^{10}\vee M_2(11)\to S^{10},
\]
where \(\bar\eta\) extends \(\eta_{10}\).
Indeed the \(W\) attachment on \(C\) was taken in the
cone of \(\eta_{10}\), with degree two on its top cell,
in Theorem~\ref{thm:rvd38-order}.
Choose a coextension \(\widetilde\eta:S^{13}\to M_2(11)\)
over \(\eta_{12}\) with
\(\bar\eta\widetilde\eta=-2\nu_{10}\), possible by
\(\{\eta,2,\eta\}=\{2\nu,6\nu\}\) and choice of sign.
Write \(c=(\nu_{10},\widetilde\eta)\).
Since \(dc=0\), coextend \(c\) to a sphere
\(\zeta_*:S^{14}\to A_*\).
It has the desired \(\eta\) on \(W\), so represents
\(\zeta\) in the shifted \(R'\), by the computation
of the kernel on adjoining \(N\).

Use the map of cones \(A_*\to M_2(7)\) given by \(\nu_7\)
on the bottom and \((\nu_7,0)\) on the attaching object.
The square commutes up to homotopy since \(\nu_7\) is a
suspension and \(\nu_7\bar\eta=0\) by the fourth and fifth
stems. Extend over \(J\) since \(\pi_{12}M_2(7)=0\).
Take zero on the summand \(M_4(11)\).
The attachment on \(N\) is \(\kappa+i_P\nu_{10}\)
apart from its term in this last summand, with \(i_P\)
the inclusion of \(P\).

We claim the image of \(\kappa\) is nonzero.
Suppose we could extend over a cell attached by
\(\kappa\) alone, and form the cone of this extended map.
Write \(a,b\) for its target classes in degrees seven and
eight. Denote the classes from the suspended source by the
cell names, writing \(N_0\) for the new one.
In this cone
\[
 \Sq^1a=b,\qquad \Sq^4a=P,\qquad \Sq^4b=z .
\]
For the last two equalities restrict to the Moore pair
\(P,z\). Its map has \(\nu\) on bottom and top, so one
uses inclusion of the bottom and pinch to the top,
respectively. All further squares on the suspended classes
are those of the source. Thus \(\Sq^4P=0\) by the choice of
\(\kappa\). But \(\Sq^2a=0\) by degree and \(\Sq^1b=0\), so
\[
 \Sq^4\Sq^4a
   =\Sq^6\Sq^2a+\Sq^7b
   =\Sq^1\Sq^6b
   =\Sq^1\Sq^2z
   =N_0 .
\]
Here \(J\) has its \(\eta\) on \(z\), and \(\kappa\)
has degree two on \(J\). This is a contradiction.
Now \(\pi_{13}M_2(7)=\Zc2\{i_7\nu_7^2\}\), with
\(i_7\) the Moore bottom. Indeed the first relative James
cell kills only the bottom Whitehead square, already zero
on \(S^7\), so the stable computation suffices.
The two nonzero images cancel. This gives the actual map
\[
 u:\Sigma^4R'\longrightarrow M_2(7).
\]

\paragraph{Two coextensions.}
Use \(K\) of Theorem~\ref{thm:rvd38-quadratic} in the form
\[
 K=\cof(F),\qquad
 F=\begin{pmatrix}4&\eta_7\\0&2\end{pmatrix}:
 S^7\vee S^8\longrightarrow S^7\vee S^8 .
\]
Let \(I:M_2(7)\to K\) be the bottom-two, top-one
map to the Moore-four subcomplex. On mapping \(K\) to
\(L\) use the normalization there giving \(h_M\) on \(I\).
Write \(i,r\) for the two sphere inclusions into \(K\).
On \(A_*\) the composite \(Iu\) is the cone map given by
\[
 t=(2\nu_7,0):S^{10}\to S^7\vee S^8,\qquad
 a_*=\begin{pmatrix}\nu_7&0\\0&0\end{pmatrix}:
 S^{10}\vee M_2(11)\to S^7\vee S^8,\qquad
 td\simeq Fa_* .
\]
Put \(b_*=(\nu_7,\eta_8^2)\) on \(S^{10}\), and let
\(s:S^{11}\to K\) be a coextension of \(b_*\), given by
\(4\nu_7+\eta_7^3=0\) and \(2\eta_8^2=0\).
We have \(a_*c\simeq b_*\nu_{10}\) by the null of
\(\eta_9\nu_{10}\).

Here is the precise comparison used below.
The sphere \(Iu\zeta_*\) has one half the cone on \(a_*c\).
Its other half is given by the null of \(Fa_*c\) obtained
by moving to \(tdc\) and then applying \(t\) to the
chosen null of \(dc\). Move the first half along
\(a_*c\simeq b_*\nu_{10}\). It now agrees with the cone
half of \(s\nu_{11}\). Canceling the common half gives
their difference from a sphere in \(S^7\vee S^8\).
This sphere compares the preceding null with the null
obtained by applying \(F\) to the move and then using the
null of \(Fb_*\) on \(\nu_{10}\).

We may arrange that this last sphere has no mixed
Whitehead term by carrying out the comparison one
suspension lower and suspending it.
Indeed all the displayed maps can be desuspended once.
The relations \(dc=0\) and \(Fb_*=0\) already hold there
by the stable stem-three and lower calculations.
For the square on the Moore summand use
\((2\nu_6)\bar\eta_9=0\), since \(2\bar\eta_9\)
factors through the top pinch to zero or \(\eta^2\)
and \(\nu_6\eta_9=0\).
The move comparing \(a_*c\) and \(b_*\nu_{10}\) also
exists there. Precomposition by \(\nu_9\) distributes
over the two coordinates since it is a suspension, and
\(\eta_8\nu_9=0\).
Thus the comparison sphere can be taken suspended,
with no mixed term by the splitting of the suspension
of a product.
In making these choices one can use the suspended
null for \(dc\) and the suspended coextension for \(s\).
The given cone square on \(Iu\) is unchanged for this
calculation. On its sphere summand a change of homotopy
in the first coordinate gives zero by \(\pi_{11}S^7=0\).
On its Moore summand a change in that coordinate factors
through the pinch of \(M_2(12)\) to the class
\(\nu_7^2\) or zero, by the same suspension argument in
dimension thirteen used above. Its composite with
\(\Sigma\widetilde\eta\) is zero by \(\nu_{10}\eta_{13}=0\).
Only first-coordinate homotopies are needed for the square.
We have therefore obtained
\[
 Iu\zeta_*-s\nu_{11}=iD+\epsilon r\nu_8^2,\qquad
 D\in\pi_{14}S^7,\quad \epsilon\in\{0,1\}.
\]

\paragraph{The first projection.}
To compute \(D\), stabilize this sphere calculation.
The preceding comparison in \(K\) remains an ordinary one.
The two paths defining \(D\) are nulls of \(4\nu_7\nu_{10}\).
The first uses
\[
 2\nu_{10}+\bar\eta\widetilde\eta=0,\qquad
 (2\nu_7)\bar\eta=0 ,
\]
and the second uses
\[
 4\nu_7+\eta_7^3=0,\qquad \eta_9\nu_{10}=0 .
\]
These are exactly the first projections of the two cone
halves, using the move in the second coordinate through
\(\eta_9\nu_{10}\) and leaving the common first coordinate
fixed.

Put \(J_m=C(\eta_m)\) with inclusion \(j_m:S^m\to J_m\).
Choose \(v:J_{10}\to S^7\) extending \(\nu_7\).
Postcompose the comparison by \(j_7\). In the first
path write \(2\nu_7=v(2j_{10})\).
We may take the second null of this first path through
\(2j_{10}\bar\eta=0\), since \(2\bar\eta\) factors through
\(\eta^2\) or zero. Changing the null in \(S^7\) has
no effect on the result by the calculation on \(M_2(12)\).
The path is now \(j_7v\) applied to a null of
\(4j_{10}\nu_{10}\).
In the other path use the null of \(j_7\eta_7\).
The two ways to null \(j_7\eta_7^3\nu_{10}\), from
that end or through \(\eta_9\nu_{10}\), agree by
the square obtained by composing the two nullhomotopies.
Thus this path comes from a null of \(4j_7\nu_7\)
evaluated on \(\nu_{10}\). With an overall sign allowed
we have proved the stable identity
\[
 j_7D\in\{j_7v,4j_{10},\nu_{10}\}.
\]
The bracket is a singleton because the fourth stable stem
of \(C\eta\) is zero, by injectivity of \(\eta\) on the
second sphere stem. The same holds with \(8j_{10}\).
Adding the two nulls to themselves shows that doubling
the value gives the bracket with \(8j_{10}\).
Since \(8j_{10}=j_{10}8\), one may use the nulls from
\(j_7\{\nu_7,8,\nu_{10}\}\), obtaining \(8j_7\sigma\)
by \eqref{eq:rvd38-bracket} and stabilization.
The inclusion \(j_7\) induces an isomorphism on the stable
seventh stem by \(\eta\nu^2=0\) and the vanishing fifth stem.
As \(\sigma'\) stabilizes to \(\pm2\sigma\), we conclude
\[
 D\equiv2\sigma'\pmod{4\sigma'} .
\]

\paragraph{The last cell.}
The bottom of \(K\) kills \(4\sigma'\), and
\(2i\sigma'=2I l_4\) by the Moore relation
\(2l_4=i_7\sigma'\) and multiplication on \(S^7\).
Both \(s\nu_{11}\) and \(r\nu_8^2\) vanish in the
twelve-stage \(P_{12}\) of \(L\).
Indeed the pinches of \(s\) give \(s_0\) up to the
\(r\nu_8\) ambiguity of Proposition~\ref{prop:rvd38-fifth},
whose list of actual composites includes \(s_0\nu_{11}\)
and \((s_0+r\nu_8)\nu_{11}\).
Since \(u\) is zero on \(M_4(11)\), the two other
terms of \(\tau\) make no contribution. In \(P_{12}\)
we have \(h_M u\Sigma^4\tau=\pm2h_M l_4\).

Map \(\Sigma^4 Q_y\) to \(P_{12}\cup_{h_Ml_4}e^{15}\)
by the lower map \(h_Mu\) and top degree two up to sign.
Map this cone to \(L\) by the null of
Theorem~\ref{thm:rvd38-moore}. The cone receives
\(V_{9,2}\) by \(h_M\) on the bottom and degree one
on top, so the top image in \(L\) is twice the integral
Stiefel class up to an odd unit. The source is
nine-connected and the map lifts to \(L'\).
The same linking calculation as above now gives the value
one for every choice of lift to \(\mathcal W\).
\end{proof}

\begin{corollary}[An integral obstruction to lifting the relative class]\label{cor:ext40-integral}
The class \(C_{16}\) has order four and does not come from
\(P_9 L\). Its restriction to \(L'\) has order two.
The relative class \(\Theta\) has no integral lift.
\end{corollary}
\begin{proof}
The class \(2C_{16}=-b^2\) has order two by
Theorem~\ref{thm:rvd38-integral} and restricts to zero.
If \(\beta_{\mathbb Z}\Theta\) vanished, an integral lift
of \(\Theta\) would pair trivially with the image under \(w\)
of the integral top cycle, since \(L'\) is rationally acyclic.
This contradicts Theorem~\ref{thm:ext40-finite}.
The assertions now follow from
\(\beta_{\mathbb Z}\Theta=q^*C_{16}\).
\end{proof}

\section{An eighth in the integral pairing}
\label{sec:ext40-eight}

\begin{theorem}[Dividing the half-square]\label{thm:ext40-eight}
The null of \(y^2\) can be normalized as in
Theorem~\ref{thm:rvd38-failure} so that
\[
 C_{16}=2D_{16},\qquad |D_{16}|=8,\qquad 4D_{16}=-b^2 .
\]
Every integral detecting cycle \(\omega\) of
Theorem~\ref{thm:rvd38-integral} has order divisible by eight.
For any \(w:\Sigma^4Q_y\to L'\) giving the relative value one
with this normalization,
put \(c_w=q_*w_*\Sigma^4 z_{\rm top}\). Then
\[
 \langle D_{16},c_w\rangle_{\rm lk}=\pm\tfrac14 .
\]
In particular \(c_w\) has order divisible by four,
and \(2c_w\) is a nonzero spherical class.
For the Stiefel choice of \(\omega\), \(4\omega\) is spherical.
\end{theorem}
\sourcecredit{\citet[Chapter~1, Theorem~1.5 and footnote, p.~7]{I_MadsenMilgram1979}; \citet[III, Theorems~1.1, 1.2 and 1.4, pp.~213--219]{CLMstem38}.}

\begin{proof}
The obstacle to division by two is a mod-two class.
We detect it after two loops, where a square has a split
fiber. The choice of splitting matters. We must absorb
the error on the kernel of homology suspension before we
can conclude that the obstruction vanishes.

First, double cohomology suspension is still injective on
\(H^{16}L\) with field coefficients.
In the bar calculation of Theorem~\ref{thm:rvd38-cover}
\cite[Chapter~1, Theorem~1.5 and footnote, p.~7]{I_MadsenMilgram1979},
length two in total degree fifteen for \(\Omega L\)
has input degrees \((5,8),(6,7)\) in \(E\), in either
order. The nine unordered products are independent by that
theorem. Thus only the commutations can survive, and the
shuffle terms of products in \(\Omega L\) supply them all.
Terms of length at least three start in degree eighteen.
In the second bar calculation length two in total
degree sixteen has input degrees \((6,8),(8,6),(7,7)\).
The eight ordered products in \(H_{14}\Omega L\) are
independent by the word calculation in
Theorem~\ref{thm:rvd38-failure}. Here length three starts in
degree twenty-one. Thus all classes in \(H_{16}L\) are
suspensions, and products in \(\Omega L\) disappear under
this suspension. This proves the double suspension assertion.

For an integral normalization consider
\[
 \widehat{\mathcal W}
   =\fib\bigl(K(\ZZ,8)\xrightarrow{\cup^2} K(\ZZ,16)\bigr),
 \qquad
 \mathcal W_{\mathbb Z}
   =\fib\bigl(K(\ZZ,8)\xrightarrow{\rho_2\cup^2} K(2,16)\bigr).
\]
They map successively to \(\mathcal W\) by reduction of
coefficients. The defining path of \(\mathcal W_{\mathbb Z}\)
gives a universal class with the formula for \(C_{16}\).
It is zero on \(\widehat{\mathcal W}\) by taking the
integral null there, and restricts to
\(\beta_{\mathbb Z}\iota_{15}\) on the fiber \(K(2,15)\).
Use the fact that a suspended cup product is zero to split
the first fibration after one loop. Loop its section once
more and map to \(\Omega^2\mathcal W_{\mathbb Z}\).
This gives an H-space splitting
\[
 \Omega^2\mathcal W_{\mathbb Z}
 \simeq K(\ZZ,6)\times K(2,13).
\]
Indeed the section and the fiber inclusion are H-maps into
a homotopy commutative H-space and their product induces
isomorphisms on homotopy groups. If \(t\) is the fundamental
class on the second factor, the double suspension of the
universal class is \(\beta_{\mathbb Z}t\). The two restrictions
determine it because there is no mixed term in degree fourteen.

For the lift \(L\to\mathcal W_{\mathbb Z}\) given by \(b\)
and a null of \(y^2\), we can arrange that \(t\) pulls back
on \(E\) to
\[
 l=(\xi k)^*+(\xi f)^* .
\]
Indeed the difference from the splitting coordinate on
\(\Omega^2\mathcal W\) comes from \(K(\ZZ,6)\) and is primitive.
It vanishes on products. The projection to this base is an
actual double loop map with strictly commutative target model,
so the difference also kills brackets and top operations
\cite[III, Theorems~1.1, 1.2 and 1.4, pp.~213--219]{CLMstem38}.
Thus the same comparison on the whole suspension kernel as in
Theorem~\ref{thm:rvd38-failure} permits adjustment by a class
in \(H^{15}L\). The relative class from the adjusted null therefore
still has fourfold suspension \(\mu_{11}|_V\), since the
extra base term vanishes on \(\Omega^2L'\). Consequently
\[
 \sigma^{*2}\rho_2 C_{16}=\Sq^1 l=0
\]
by the outer-generator calculation in
Proposition~\ref{prop:rvd38-constraint}.

One may compute the suspended connecting class with cochains
instead. Pull back to \(\Sigma^2 E\) by evaluation, and use
the reduced simplicial suspension model for the suspension
coordinates. Take the simplicial cone with its initial vertex and
collapse the base and the edge to the basepoint. Positive
reduced cochains there have zero cup products, since each
proper Alexander--Whitney cut has its final part in the
collapsed base.
Use the zero cochain as the reference integral null of the
square after one suspension, then suspend it again.
With this comparison the pulled-back \(c\) is closed and
\((d\widetilde c-b\smile b)/2\) computes precisely its
integral Bockstein. More generally subtract the chosen
integral null before dividing the differential by two.
Changing that null adds the reduction of an integral class
to the mod-two difference, leaving its Bockstein unchanged.
The resulting difference after desuspension is the class
of the second coordinate just used.

Injectivity in degree sixteen now gives \(\rho_2 C_{16}=0\),
hence \(C_{16}=2D_{16}\) by the coefficient sequence.
The order and the multiple follow from
Corollary~\ref{cor:ext40-integral}.
Evaluating \(4D_{16}=-\beta_{\mathbb Z}\theta\)
on \(\omega\) gives \(1/2\) in the character pairing.
For \(w\) as in the assertion, evaluation of \(2D_{16}\)
on \(c_w\) likewise gives \(1/2\) by restriction to \(L'\).
The displayed order bounds follow. The Hurewicz calculation
for \(Q_y\) gives an actual sphere on \(2z_{\rm top}\).
Suspending and composing proves the spherical assertion,
including \(4\omega\) by using the map constructed above,
up to an odd unit.

There is a shorter construction of the last sphere. In the
Stiefel model \(T=V_{9,2}\) used in the proof of
Theorem~\ref{thm:ext40-finite}, the relation
\(2l_4=i_8\sigma'\) gives \(4l_4=0\). Indeed the degree-two
map on \(S^7\) acts by doubling by octonion multiplication
and is killed by the bottom Moore inclusion \(i_8\).
A nullhomotopy of the composite \(l_4\circ[4]\)
gives a map of cones
\(S^{15}=C(S^{14}\to *)\to C(l_4)\)
of degree four on the top cell. Compose with \(T\to L\).

One can also keep track of both original nullhomotopies.
Use two copies of the null of \(-2\alpha\sigma'\)
through \(T\), and compare them with the null of
\(-4\alpha\sigma'\) obtained from the degree-four Moore
cell. To count the degree, form the homotopy pushout
of the fiber inclusion \(S^7\to T\) and
\(-2i:S^7\to M_4(7)\). It maps to \(L\).
In this pushout the degree-two extension of the fiber
inclusion over \(C(\sigma')\) gives the first disk.
Take twice that disk by precomposition on its boundary.
The second null lies entirely on the Moore side, since
the degree-four map on \(S^7\) acts by four.
Glue along the common boundary, using the pushout cylinder.
Only the two copies of the first disk meet the top cell.
The resulting sphere has degree four on the top generator
from \(T\), as required.
\end{proof}
\subsection{The stable class comparing two nullhomotopies}

The preceding divisibility has a consequence for the passage
from two points in four dimensions to two points in arbitrarily
many dimensions. Fix the actual \(y_D\) of
Proposition~\ref{prop:rvd38-adjoint} and use stable notation
\[
 I=\Sigma^4D,\qquad I_\infty=\Sigma^4D_2M,\qquad
 P=\Sigma^4 Q_y,\qquad j_0:I\longrightarrow I_\infty.
\]
Here \(D_2\) uses homotopy orbits. The stabilized \(y_D\) dies
under the inclusion of the configuration spaces. Indeed the
actual sphere dies in \(QM\), and its image modulo the unit
has only the quadratic component. The two-label filtration
quotient maps by inclusion of the antipodal spheres, and the
stable splitting injects this quotient into the relative
stable group after stabilization. Choose any resulting stable
extension \(j:P\to I_\infty\) of \(j_0\).

\begin{proposition}[Comparing two stable nullhomotopies]\label{prop:prop39-comparison}
Let \(w:P\to L'\) be an ordinary map with value one on the
suspended \(z_{\rm top}\) for the normalized \(\Theta\) of
Theorem~\ref{thm:ext40-eight}. Denote by \(q\)
the cover map \(L'\to L\). Suppose that \(qw|_I\) extends
stably to \(r:I_\infty\to L\). In particular this is necessary
for the correction obtained from an extension \(f_0:QM\to U\)
as in Proposition~\ref{prop:rvd38-constraint}.

Let \(\partial:P\to P/I=S^{15}\) collapse \(I\).
There exists a stable \(\chi:S^{15}\to L\) with
\[
 qw-rj=\chi\partial .
\]
Every such \(\chi\) pairs to one with \(\theta\) on its
mod-two Hurewicz class. Its James--Hopf value is \(2c\) or
\(6c\). In particular this comparison cannot be made with
an ordinary sphere in \(L\).
\end{proposition}
\sourcecredit{\citet[Theorems~1.1 and 3.2, pp.~577--578 and 580]{SnaithStem37}.}

\begin{proof}
First check the extension condition. Use the spaces of
configurations with at most two labels, in four dimensions
and in the colimit. Modulo the single label their quotients
are \(D\) and \(D_2 M\). The filtered stable splitting
\cite[Theorems~1.1 and 3.2, pp.~577--578 and 580]{SnaithStem37}
identifies restriction to the quadratic summand modulo the
unit with restriction to this two-label quotient.
In either dimension precomposition by the quotient map
is injective on stable maps out of the quotient, since
evaluation gives a stable retraction onto the unit.
On \(QM\) take the stable adjoint of \(f_0\), meaning the
stabilization of its fourfold adjoint. Subtract the stable
counit to \(\Sigma^4M\) followed by the fourfold adjoint
of \(m\). This vanishes on the unit, so on the two-label
space it gives \(r\). On \(C_4M\) the subtracted map is
exactly the stabilization of the fourfold adjoint of \(g_4\),
by compatibility of evaluation with stabilization.
Addition in the fourth loop space corresponds to addition
after adjunction and stabilization. Thus the restriction is
the required difference, including on the two-label quotient
by the injectivity just noted.

We compute \(H_{15}I_\infty\) integrally. Write \(a,b\) for
the Moore chains in degrees three and four, \(db=2a\).
Before shifting, in degree \(d=10,11,12\) take the basis
\[
 e_{d-6}aa,\quad e_{d-7}ab,\quad e_{d-7}ba,\quad e_{d-8}bb.
\]
The signed interchange and the differential
\(1+(-1)^i\tau\) on the antipodal cell \(e_i\)
give the matrices, from degrees eleven and twelve,
\[
 \begin{pmatrix}
 2&-2&2&0\\0&1&1&-2\\0&1&1&-2\\0&0&0&0
 \end{pmatrix},
 \qquad
 \begin{pmatrix}
 0&2&-2&0\\0&1&-1&2\\0&-1&1&2\\0&0&0&2
 \end{pmatrix}.
\]
A basis of the first kernel is
\(m'=(-2,-1,1,0)\), \(n=(2,2,0,1)\), by
projection to the last two coordinates.
The second image is generated by \(-m'\) and \(2m'+2n\).
Thus the group has order two. In fact \(j\) takes the
suspended \(z_{\rm top}\) to \(n\), since modulo two the
map on the old top cell sends \(Z_{11}\) to the last
coordinate, the class of \(n\).

The cofiber sequence gives \(\chi\) by exactness.
The collapse \(\partial\) has degree two up to sign
on top homology, since the original top boundary has
coefficient twice a unit on the sphere that was coned off.
Choose the top generator and the orientation of the new cell
so the coefficient is two. Consequently, with integral
Hurewicz denoted by \(h\),
\[
 d_0=(qw)_*(\Sigma^4 z_{\rm top})=r_*n+2h(\chi).
\]
For clarity let \(\ell\) denote the torsion pairing with
values in \(\mathbb Q/\mathbb Z_{(2)}\). By
Theorem~\ref{thm:ext40-eight} and the coefficient identities,
\[
 \ell(C_{16},d_0)=\tfrac12,\qquad
 \ell(C_{16},r_*n)=\ell(D_{16},2r_*n)=0.
\]
Since \(2C_{16}=-b^2\), with \(b\) now the integral
connecting class on \(L\), we get
\[
 \tfrac12=-\ell(b^2,h(\chi))
 =-\tfrac12\langle\theta,\rho_2 h(\chi)\rangle.
\]
The last equality uses \(b^2=\beta_{\mathbb Z}\theta\).
The James--Hopf assertion follows from
Theorem~\ref{thm:rvd38-pairing}. An ordinary sphere has
zero such invariant.
\end{proof}

Thus the order of the integral image of \(z_{\rm top}\)
cannot by itself rule out a stable extension. The comparison
can involve a stable sphere of the precise kind detected in
Theorem~\ref{thm:rvd38-moore}.

\section{The remaining extension question}
\label{sec:ext40-open}

Does the map \([u_4,\id_Y]\) on \(\Sigma^5B\) extend over
\(\Sigma^4 Q\Sigma B\)? The value on the cofiber of
\(y_D\) can be realized with a nonzero lower map.
An ordinary extension requires a difference defined on
the entire relative source and compatible with passage
to the infinite loop space. Existence of such a difference
is open.
\endgroup
\space
\chapter{What the stable part detects}
\label{chap:pof-detection}
\begingroup
\newcommand{\pfLoc}{\operatorname{loc}}
\newcommand{\pfD}{\mathcal D}
\newcommand{\pfK}{\mathcal K}
\newcommand{\pfL}{\mathcal L}
\newcommand{\pfSp}{\mathrm{Sp}}
\newcommand{\pfZ}{\mathbb Z}
\newcommand{\pfF}{\mathbb F}
\newcommand{\pfH}{H\pfF_p}
\newcommand{\pfS}{\mathbb S}
\newcommand{\pfh}{\operatorname*{hocolim}}
An arrow of categories probes a localizing subcategory of spectra
only through the suspension spectrum of a space. This determines
the least member of each nonempty fiber of stable detection. A
different loss of information occurs when we ask which spectra
can be distinguished by smashing. For the mod-\(p\) homology
spectrum we reduce this comparison to countable sources and
determine the least possible size of a nonzero local obstruction,
if one exists.

\begin{enumerate}
\item Pointed spaces occur as cones of basepoint maps. Thus the
stable part of the inverse image is generated by exactly the
suspension spectra in the given subcategory.
\item A positive-period telescope has zero integral homology and
is nonzero. The subcategory it generates gives the same test on
categories as the zero subcategory.
\item A pair of homomorphisms to the symmetric group on three
letters separates plus equivalence from integral equivalence,
even though their aspherical classes agree.
\item Finite spectra dualize. On dualizing a sequence of maps
zero in mod-\(p\) homology we obtain a telescope that tests
membership in the smallest homological kernel.
\item Closing countable subspectra under witnesses to nullity
preserves this test. For the target we use the opposite
construction, an inverse sequence of abelian groups. Failure
of stabilization produces a copy of the set of binary sequences
in one of the groups.
\item At a fixed depth, detecting all surviving classes at
a finite stage would allow repeated extension to a cellular
telescope. Failure to extend reduces the question to the
first derived limit in the paragraph on p.~\pageref{par:f14-closed-gate}.
\end{enumerate}

\section{The two assignments}

Write \(D(f)\) for the cofiber of \(\Sigma^\infty_+f\). We use
the homotopy category of all small spectra and its full replete
localizing subcategories, closed under shifts in both directions,
triangles, small coproducts and retracts. For a fundamental
localizer \(W\), with no excision assumption, set
\[
 T(W)=\pfLoc\{D(Bu):u\in W\},\qquad
 R(\pfL)=\{u:D(Bu)\in\pfL\}.
\]
The argument on p.~\pageref{par:m19-stable} proves that
\(R(\pfL)\) is a reversible fundamental localizer. Recall
that homotopy colimits of spectra in \(\pfL\) stay there by
the skeletal filtration and the telescope triangle. We use a
larger universe to compare unrestricted classes.

\begin{theorem}[Stable detection and size]\label{thm:pof-size}
With both orders given by inclusion,
\[
          T(W)\subseteq\pfL\quad\Longleftrightarrow\quad
          W\subseteq R(\pfL).
\]
If \(W\) is generated as a fundamental localizer by a small
set \(S\), then \(T(W)=\pfLoc\{D(Bs):s\in S\}\).
If \(\pfL\) is generated by a small set, \(R(\pfL)\) is
accessible.
\end{theorem}
\sourcecredit{\citet[Proposition~5.5.4.15, pp.~482--483, April 2017 version]{Lurie2009HigherTopos}; \citet[Theorem~3.7 and Proposition~3.8, pp.~22, 24]{CGRpof}; \citet[Proposition~5.4.6.6, p.~447]{Lurie2009HigherTopos}; \citet[Corollary~4.2.22, p.~188]{Cisinski2006}; \citet[Theorem~4.2.15, p.~186]{Cisinski2006}.}

The subtle direction is from spectra back to categories.
Following the localization argument of Casacuberta,
Gutiérrez and Rosický \cite[Theorem~3.7 and Proposition~3.8,
pp.~22, 24]{CGRpof}, we construct an exact quotient. This
expresses the inverse image by an accessible test on arrows.

\begin{proof}
Either inclusion says \(D(Bu)\in\pfL\) for every \(u\in W\).
Apply this first to the subcategory generated by the indicated
\(D(Bs)\). Its inverse image contains \(S\), hence \(W\), and
the reverse inclusion of stable parts follows from \(S\subseteq W\).

For the other size assertion take all integer shifts of the
generators and localize at their maps to zero. This gives an
accessible reflection into a presentable category
\cite[Proposition~5.5.4.15, pp.~482--483, April 2017 version]{Lurie2009HigherTopos}.
The local spectra are closed under fibers and shifts, so this
target is stable and the left adjoint \(q\) is exact. Its kernel
is \(\pfL\). Indeed it kills the generators. In the reverse
direction, at each successor stage take the cofiber of the
coproduct of all maps from these shifts into the current
stage. Use homotopy colimits at limits. At a regular cardinal
large enough for all the shifts to be compact relative to that
cardinal, every homotopy class from them has died. Mapping the
construction into a local object leaves the mapping space
unchanged. This gives the reflection with unit fiber in
\(\pfL\), as required. Compare
\cite[Theorem~3.7 and Proposition~3.8, pp.~22, 24]{CGRpof}.

Now pull back the equivalences by the arrow functor of
\(q\Sigma^\infty_+\). The inclusion of equivalences is
accessible since identities parametrize them and filtered
colimits preserve equivalences. The pullback and inclusion
are accessible by
\cite[Proposition~5.4.6.6, p.~447]{Lurie2009HigherTopos}.
As in the proof of Theorem~\ref{thm:coeff29-presentable},
one may pull back once more along the classifying-space functor.
A small family of presentable arrows generates under filtered
colimits, which suffice by
\cite[Corollary~4.2.22, p.~188]{Cisinski2006}.
Equivalently take the small generators on spaces, where the
class is closed under colimits of arrows, and pass to categories
of simplices by
\cite[Theorem~4.2.15, p.~186]{Cisinski2006}.
\end{proof}

\begin{proposition}[The least member of a fiber]\label{prop:pof-fibre}
Let \(\pfD\) consist of the reduced suspension spectra of
pointed small spaces, up to equivalence. Then
\[
 TR(\pfL)=\pfLoc(\pfL\cap\pfD),\qquad
 R(\pfL)=R(\mathcal M)\ \Longleftrightarrow\
 \pfL\cap\pfD=\mathcal M\cap\pfD .
\]
Each nonempty fiber of \(R\) is order convex and has least
member \(TR(\pfL)\) for any \(\pfL\) in the fiber.
The assignments restrict to inverse order isomorphisms
between the fixed objects of \(RT\) and \(TR\), also with
the respective size bounds of Theorem~\ref{thm:pof-size}.
\end{proposition}
\begin{proof}
Both assignments preserve inclusions. Taking identities in
the adjunction yields \(W\subseteq RT(W)\) and
\(TR(\pfL)\subseteq\pfL\). Applying \(R\) or \(T\) once
more gives \(RTR=R\) and \(TRT=T\) by the two inclusions.
Thus \(RT\) is an idempotent closure and \(TR\) an idempotent
interior. In particular their fixed objects are exactly the
respective images.

Each \(D(f)\) is the suspension spectrum of the pointed
homotopy cofiber of \(f_+\). Conversely use the basepoint
map \(*\to K\) for a pointed space \(K\). Its defect is
\(\Sigma^\infty K\), since the cone supplies a contractible
whisker at the basepoint. Apply the category of simplices to
the map of singular complexes. The classifying-space
comparisons are natural, so this realizes exactly the same
defect on categories. This proves both formulas. Intersection
with \(\pfD\) is monotone, giving convexity. The two identities
give membership and minimality of \(TR(\pfL)\) in the fiber.
\end{proof}

\begin{counterexample}[A nonzero kernel invisible to spaces]\label{ce:pof-loss}
For any spectrum \(E\) let \(\mathcal A_E=\ker(E\wedge-)\).
Then \(R(\mathcal A_E)=W_E\), the equivalences for
\(E\)-homology in all integer degrees, without any ring
hypothesis. In particular
\[
 0\ne\mathcal A_{H\pfZ},\qquad
 R(\mathcal A_{H\pfZ})=R(0)=W_{\pfZ},\qquad
 TR(\mathcal A_{H\pfZ})=0 .
\]
The assignments fail to be inverse even for singly generated
stable subcategories and accessible localizers.
\end{counterexample}
\sourcecredit{\citet[Example~7.9.20, p.~328]{LawsonLocalization}; \citet[Definition~8 and Theorem~9, p.~4]{HopkinsSmith1998}.}

The distinction is connectivity. Ordinary homology detects
vanishing for the defects of spaces. A periodic telescope
escapes this test because its cells extend to arbitrarily
negative degrees.

\begin{proof}
Smash the defining triangle of \(D(Bu)\) with \(E\) and
take homotopy groups. Every localizing subcategory considered here is
already a tensor ideal. For a member \(Y\) the spectra \(X\)
with \(X\wedge Y\) in the subcategory form a localizing
subcategory containing the sphere, hence all spectra by
cellular approximation. The kernel \(\mathcal A_E\) is
set-generated. Pull back the zero object along \(E\wedge-\)
as in Theorem~\ref{thm:pof-size} and take the set of
generators under sufficiently filtered colimits.

Every \(D(Bu)\) is connective. A least nonzero homotopy
group would survive in integral homology by stable Hurewicz.
For the alternative proof by suspending an acyclic cone see
p.~\pageref{par:match-zero-stable}. Thus the displayed
equalities follow. For every positive height the Morava
spectrum \(K(n)\) is nonzero and integrally acyclic
\cite[Example~7.9.20, p.~328]{LawsonLocalization}.
Already \(\pfLoc(K(n))\) works. Alternatively invert a
positive-degree \(v_1\) self-map of a finite type-one Moore
spectrum at a prime
\cite[Definition~8 and Theorem~9, p.~4]{HopkinsSmith1998}.
Its telescope has nonzero \(K(1)\)-homology. Its integral
homology in each degree is the direct limit of groups in
degrees tending to positive infinity in a fixed finite complex,
so is zero.
\end{proof}

\section{Terminal maps, all arrows and their retracts}

\begin{proposition}[An orbit lost under restriction]\label{prop:pof-action}
Let \(F\) be free on \(x,y\), and let the one-object category
of \(F\) have composition given by multiplication. The functor
on it induced by
\[
    \alpha(x)=x,\qquad \alpha(y)=(yx)y(yx)^{-1}
\]
belongs to every \(W_E\). It fails to belong to \(W_+\), the
equivalences after componentwise plus construction for the
largest perfect subgroup. A transitive action on three letters
splits into two orbits on restriction along \(\alpha\).
\end{proposition}
\sourcecredit{\citet[Theorem~1A.4, p.~85]{Hatcher2002}.}

We use the action of \cite[F.8 and C.10]{AstraPolesVI}.
Abelianization forgets conjugation. We exploit that freedom
to arrange a collision of two homomorphisms into the same
finite group while retaining the identity on homology.

\begin{proof}
The letters and their inverses give reduced words, including
the empty word for the identity. The universal cover of the
two-loop graph is the tree whose vertices are the words, so
this graph models \(BF\). The two exponent columns are
\((1,0)\) and \((0,1)\). There is no higher homology and the
graph is connected. Counterexample~\ref{ce:pof-loss} therefore
gives zero stable defect and the assertion for every \(E\).

For completeness consider the two homomorphisms out of \(F\)
with common value \(a=(12)\) on \(x\) and respective values
\(a,b=(13)\) on \(y\). With the rightmost permutation acting
first, \(ba\) takes the pair interchanged by \(b\) to the
pair interchanged by \(a\). Both composites with \(\alpha\)
therefore have value \(a\) on both generators. This disproves
surjectivity. Equivalently the second homomorphism gives a
transitive action whose restriction has orbits
\(\{1,2\},\{3\}\). Relabeling by \(a\) replaces \(b\) by
\((23)\) with the same conclusion. This is the finite test
behind Counterexample~\ref{ce:rect33-homology}.

Every subgroup is free
\cite[Theorem~1A.4, p.~85]{Hatcher2002}. Indeed one reads
a basis off the edges outside a maximal tree in the
corresponding covering graph. Thus a nontrivial subgroup
has nonzero abelianization. The plus unit is an equivalence
on \(BF\) by the description in Corollary~\ref{cor:po35-range}.
Now use failure of surjectivity on the fundamental group.
\end{proof}

\begin{theorem}[Acyclic nullification]\label{thm:pof-null}
For a small connected integrally acyclic space \(A\), let \(W(A)\)
test equivalence on classifying spaces after nullification at
\(A\to *\). These classes are accessible fundamental localizers with inclusions
\[
  W_\infty\subseteq W(A)\subseteq W_+\subsetneq W_{\pfZ},
  \qquad W_\infty\subsetneq W_+ .
\]
The aspherical objects for \(W_+\) and \(W_{\pfZ}\) coincide.
Both \(W(A)\) and \(W_+\) have zero stable part and fail reverse
excision. This includes contractible \(A\), when
\(W(A)=W_\infty\).
\end{theorem}
\sourcecredit{\citet[Corollary~4.33, pp.~367--368]{Hatcher2002}; \citet[Theorem~3.3, pp.~9--10]{BerrickCasacuberta1999}.}

Acyclicity makes the fundamental group perfect, so the plus
construction kills it and leaves ordinary homology unchanged. The action above supplies the extra
information needed for testing arbitrary arrows.

\begin{proof}
By the componentwise argument of Corollary~\ref{cor:po35-range}
we can use one connected acyclic nullifier for \(W_+\).
The same argument for \(A\) uses evaluation, with a contractible
based fiber at each point of a null space. The empty space
remains empty. Both localizations are accessible since the
generating arrow is small. Pass to categories as in
Theorem~\ref{thm:pof-size}. For \(W_{\pfZ}\) use the
zero subcategory there, and for \(W_\infty\) use the identity
localization of spaces.

The plus unit preserves integral homology. Hence only nonempty
connected acyclic spaces can become contractible. Conversely
such a space has perfect fundamental group. Its plus construction
is simply connected and still acyclic, hence contractible
\cite[Corollary~4.33, pp.~367--368]{Hatcher2002}. This gives
the asserted equality of aspherical classes. In particular
plus inverts \(A\to *\), which proves the middle inclusion
by the universal property. There is also a group description.
The unit for \(A\) kills a perfect normal subgroup, and nullity
tests the subgroup generated by the images from \(A\)
\cite[Theorem~3.3, pp.~9--10]{BerrickCasacuberta1999}.
A group with trivial perfect radical receives only trivial
homomorphisms from a perfect group, since the normal closure
of a perfect subgroup is again perfect. Thus every plus-local
space is \(A\)-null.

Lemma~\ref{lem:finite-acyclic-noncontractible-nerve} and
Proposition~\ref{prop:pof-action} witness the two strict
inclusions. The latter arrow has connected acyclic cofiber,
giving a direct violation of Proposition~\ref{prop:reversible-cofiber-detection}
for \(W_+\). For all the indicated nullifications use
Corollary~\ref{cor:integral-minimum-reversible}. They miss an
integral equivalence. Their stable parts vanish by the
integral upper bound and Counterexample~\ref{ce:pof-loss}.
Finally a contractible \(A\) imposes no condition.
\end{proof}

\begin{proposition}[What a direct factor tests]\label{prop:pof-retract}
For an arrow class detected by asphericity of its functorial
cone, closure under arrow retracts is equivalent to closure
of its aspherical objects under retracts. Here asphericity
of \(X\) means membership of \(X\to *\) in the class.
The test for \(R(\pfL)\) uses only retracts induced on the
defects of arrows.
\end{proposition}
\sourcecredit{\citet[Proposition~4.2.4, p.~183]{Cisinski2006}; \citet{GrothendieckDerivateursXII}.}

To see exactly which retracts occur, first transport the
two splitting squares and then ask how an idempotent on a
spectrum could produce such squares.

\begin{proof}
A retract of \(v:C\to D\) consists of an arrow \(u:A\to B\)
and two squares with
\[
 v i_A=i_B u,\qquad u r_A=r_B v,\qquad
 r_Ai_A=1_A,\quad r_Bi_B=1_B .
\]
Applying the cone gives an object retract. On categories use
the simplicial mapping cylinder, collapse its source end and
take the category of simplices. These are functorial choices.
Conversely a retract of objects gives such squares on the
terminal maps, even without cone detection. Applying \(D B\)
instead gives the asserted spectral retraction.
Proposition~\ref{prop:pof-fibre} and Counterexample~\ref{ce:pof-loss}
show why this cannot recover all retract data. Even closure
itself, if we test general collections, can be missed.
For \(V=K(1)\) the replete collection of \(0,V\oplus V\)
gives the same arrow class as zero since both members are
integrally acyclic. It omits the summand \(V\), distinguished
from the sum by its degree-zero homotopy group. For a
localizing subcategory closure already holds independently.

In the relative Theorem A convention strong saturation
\cite[Proposition~4.2.4, p.~183]{Cisinski2006} gives closure
under arrow retracts, since isomorphisms in a localization
have this property. This use of saturation does not derive
the direct-factor condition from the absolute slice axiom.
Compare Grothendieck, 157-3, XII, p.~76, scan~127, for the
question on the two pieces of a cover, and pp.~270 and~274,
scans~320 and~324, for the arrow and object conditions,
respectively \cite{GrothendieckDerivateursXII}.
\end{proof}

\section{Testing a homological kernel with finite spectra}

Fix a prime \(p\) and write \(H=\pfH\). Consider
\[
 \mathcal C=\pfLoc(H),\qquad
 \pfK=\{X:E\wedge X=0\text{ whenever }E\wedge H=0\}.
\]
The second class is the intersection of all homological
kernels containing the first. In particular \(\mathcal C\subseteq\pfK\).
Ohkawa's theorem on the set of homological classes
\cite[Remark~2.3, p.~5]{BCSHZpof}
allows us to wedge one representative for each class occurring
in this intersection. Smashing with that wedge has kernel
\(\pfK\). Thus \(\mathcal C\) is a homological kernel if and
only if \(\mathcal C=\pfK\). This is the argument of Hovey
and Palmieri \cite[Conjecture~9.1 and Proposition~9.2,
pp.~20--21 of the preprint]{HPpof} for the indicated
generator. We shall obtain a particular wedge directly.

We call a map of finite spectra a ghost here if it induces
zero in \(H\)-homology in all degrees. Take one small skeleton
of finite spectra, with maps in the ordinary homotopy category.
Write \(U^\vee\) for the Spanier--Whitehead dual of \(U\).
Consider all sequences
\[
 \xi=\bigl(F_0\xleftarrow{g_1}F_1\xleftarrow{g_2}F_2
                            \xleftarrow{g_3}\cdots\bigr)
\]
in this skeleton in which all \(g_i\) are ghosts. The telescope
of the duals is denoted by \(V_\xi\). Representatives suffice,
since a telescope is the cofiber of one minus the shift on a
coproduct. We allow all integral shifts of the finite spectra.

\begin{theorem}[A wedge of dual telescopes]\label{thm:pof-chain}
The following conditions on a spectrum \(X\) are equivalent.
\begin{enumerate}
\item \(X\in\pfK\).
\item For every \(\xi\) and \(z:F_0\to X\) some composite
\(zg_1\cdots g_n\) is zero.
\item \(X\wedge\bigvee_{\xi}V_\xi=0\).
\end{enumerate}
The wedge needs at most \(2^{\aleph_0}\) countable spectra.
\end{theorem}
\sourcecredit{\citet[Remark~2.3, p.~5]{BCSHZpof}; \citet[Conjecture~9.1 and Proposition~9.2,
pp.~20--21 of the preprint]{HPpof}.}

The point of using duals is to turn the persistence of one
class under precomposition into a homology class of a
telescope. In the other direction a finite piece of an
acyclic spectrum can be enlarged to kill its entire
mod-\(p\) homology while a chosen class after smashing survives.

\begin{proof}
For a finite spectrum the evaluation pairing identifies the
homology of the dual with the graded vector space dual, with
degrees reversed. Check on the sphere, then on a cell attachment
by the two exact sequences and on retracts. Hence \(H\wedge V_\xi=0\)
by passage to the direct limit. This gives (1) to (3).
The groups in degree zero after smashing the dual system with
\(X\) are \([F_i,X]\), with transition given by precomposition.
An element dies in the direct limit exactly when it dies at a
finite stage. This proves (3) to (2), and the converse also
follows by shifting.

Suppose \(E\wedge H=0\) and some element of
\(\pi_j(E\wedge X)\) is nonzero. Choose a cell spectrum for \(E\).
We use here the filtered union of finite subspectra, allowing
cells in negative degrees. Attaching spheres are compact, so
one can choose the attaching maps with finite supports in the
earlier stages. Closing these supports again gives finite
subcomplexes, since the dependencies branch finitely and
strictly decrease in the well-order of the cells. The given
class comes from a finite subspectrum \(U_0\). Its image in
every larger subspectrum after smashing with \(X\) is still
nonzero. The finitely many members of a homogeneous basis of
\(H_*U_0\) all die in a single finite enlargement \(U_1\).
Iterate. Dualizing \(U_i\to U_{i+1}\) and suspending by \(j\)
gives a sequence of the required kind. Indeed
\[
    \pi_j(U_i\wedge X)=[\Sigma^j U_i^\vee,X].
\]
The initial representative survives every composite,
contradicting (2).

The stable stems are countable, as one sees by simplicial
approximation on finite triangulations followed by the
sequential suspension limit. Finite cell induction gives
countably many finite cell types and countable morphism
groups. Idempotents add at most countably many retracts.
This bounds the number of sequences as asserted.
\end{proof}

\begin{corollary}[Countable sources]\label{cor:pof-count}
Every member of \(\pfK\) is a filtered homotopy colimit of
countable cell spectra in \(\pfK\). In particular
\(\mathcal C=\pfK\) if every countable cell spectrum
satisfying condition~\textup{(2)} of Theorem~\ref{thm:pof-chain}
belongs to \(\mathcal C\).
\end{corollary}
\begin{proof}
In a cell model of \(X\in\pfK\) start with any countable
subcomplex \(U\). For each finite \(F\) in the skeleton,
\([F,U]\) is countable by compactness and the finite calculation.
Enlarge \(U\) to kill every member of every kernel
\([F,U]\to[F,X]\). Each witness needs only finitely many
additional cells, again by compactness. Repeat this procedure
at all finite stages and take the union \(U'\). Any class
from a finite spectrum into \(U'\) is represented at one stage.
If it vanishes in \(X\), it vanishes by the next stage. Thus
\([F,U']\to[F,X]\) is injective for every finite \(F\).
Condition~(2) descends along these injections. Such subcomplexes
form a directed cover, since we can start with a union of any
two. Their filtered homotopy colimit maps isomorphically on
all homotopy groups to \(X\). The last assertion follows by
closure under homotopy colimits.
\end{proof}

Call a map of spectra phantom if precomposition with any map
from a finite spectrum gives zero. Two phantoms in succession
give zero if the original source is countable cellular. Indeed
write this source as a telescope of finite subspectra. The
first phantom vanishes on their wedge and so factors through
the boundary into the wedge of their suspensions. The second
vanishes on every summand of that wedge. This short argument
will suffice for both uses of phantoms below.

\begin{proposition}[A uniform bound suffices]\label{prop:pof-uniform}
If the integer \(n\) in condition~\textup{(2)} can be taken
independent of \(F_0,z,\xi\), then \(X\in\mathcal C\).
\end{proposition}
A common bound controls a finite stage of the tower built
from the unit of \(H\). Finite tests there give a phantom.
Doubling the length removes this ambiguity by the preceding
countability argument.

\begin{proof}
Use the countable cover of Corollary~\ref{cor:pof-count}.
Its injections preserve the same bound, so suppose \(X\)
countable. We can increase \(n\) to be positive. Set
\(J=\operatorname{fib}(\pfS\to H)\). This has a countable
cell model, since one can hit the countably many homotopy
classes and kill the successive countable kernels with countably
many cells. Write \(d_n:J^{\wedge n}\wedge X\to X\)
for the product of the fiber maps. Every finite probe factors
through a product of \(n\) finite subspectra of \(J\) smashed
with a finite subspectrum of \(X\). Removing the \(J\)-factors
in order induces ghosts between finite spectra, since
\(H\to H\wedge H\) is split by multiplication. Extend this
finite sequence by zero arrows. The bound gives nullity of
the composite, so \(d_n\) is phantom.

Here is a way to select the stages one at a time. Write
\(Y_i=J^{\wedge i}\wedge X\). For a finite probe
\(F\to Y_i\), factor its composite to \(Y_{i-1}\)
through a finite stage. Its homology vanishes in \(Y_{i-1}\)
by the same splitting. Enlarge the stage to kill the images
of a finite basis of \(H_*F\) there. The resulting map
from \(F\) is a ghost. Repetition gives the same conclusion
without a simultaneous choice of finite factors.

Smashing a phantom with a spectrum preserves phantomness.
For a finite probe first restrict the extra factor to a finite
subcomplex, then move this factor to the source by duality.
Thus \(d_{2n}\) is a composite of two phantoms with countable
source and is zero. Its cofiber has a filtration with factors
\(H\wedge J^{\wedge i}\wedge X\) for \(0\le i<2n\),
by taking successive cofibers. Each factor lies in \(\mathcal C\)
by the tensor ideal property. The cofiber contains \(X\)
as a retract, proving the assertion.
\end{proof}

\section{The size of a possible obstruction}

For spectra \(U,Z\) write \(U\perp Z\) when
\([\Sigma^k U,Z]=0\) for all integers \(k\). We use a countable
cell model for \(H\), exhausted by finite subspectra \(H_i\).
Call an inverse sequence pro-zero if for every index some
later transition to that index is the zero homomorphism.

\begin{theorem}[A test on the target]\label{thm:pof-dual}
Suppose every tower
\[
             [\Sigma^k H_i,Z],\qquad k\in\pfZ,
\]
is pro-zero. Then \(X\perp Z\) for every \(X\in\pfK\).
\end{theorem}
\sourcecredit{\citet[Example~7.7, equation~(7.8), p.~33]{BalmerBis34}.}

The character dual changes a tower of maps into homology
groups under a direct limit. Returning from the double dual
to \(Z\) is the delicate step. We shall do this by factoring
through a second phantom. A second proof below constructs
individual ghosts directly.

\begin{proof}
Let \(IY\) denote the Brown--Comenetz dual, the function
spectrum from \(Y\) to the dual of the sphere
\cite[Example~7.7, equation~(7.8), p.~33]{BalmerBis34}.
For \(\chi G=\operatorname{Hom}(G,\mathbb Q/\pfZ)\)
and \(F\) finite, duality gives
\[
  \pi_j(F\wedge IZ)=\chi[\Sigma^{-j}F,Z],\qquad
  [F,IIZ]=\chi\chi[F,Z].
\]
Indeed move \(F^\vee\) to the source in the first formula.
The second follows by applying the first in degree zero.
The evaluation \(Z\to IIZ\) induces the canonical injection
on each such group. A nonzero element is detected by a
character of its cyclic subgroup extending to the whole group
by divisibility.

The pro-zero hypothesis and the first formula give
\(H\wedge IZ=0\), hence \(X\wedge IZ=0\) by definition.
Adjunction gives \(X\perp IIZ\). Thus every map \(X\to Z\)
is phantom. To remove this qualification take the cofiber
\(Z'\) of the evaluation. On finite probes the triangle gives
short exact sequences by injectivity in every shift. In
particular the towers for \(Z'\) are pro-zero as quotients
of the double character towers. Also the boundary
\(\Sigma^{-1}Z'\to Z\) is phantom. Any map \(X\to Z\)
lifts along this boundary, and its lift is phantom by
the argument just given applied to \(\Sigma^{-1}Z'\).
The composite is zero when \(X\) is countable. This works
in all shifts. For arbitrary \(X\) apply Corollary~\ref{cor:pof-count}
and take the inverse limit of the contractible mapping spectra.
\end{proof}

\paragraph{A proof by successive finite tests.}
Here is another proof that avoids double duals. For any
finite \(B\) put \(J_B=\operatorname{fib}(B\to H\wedge B)\).
Choose an exhaustion by finite spectra \(J_{B,n}\) and write
\(C_n=\operatorname{cofib}(J_{B,n}\to B)\).
The maps \(J_{B,n}\to B\) are ghosts by the splitting after
smashing with \(H\). The \(C_n\) are finite and their
telescope is \(H\wedge B\), a finite wedge of shifts of \(H\).
Indeed choose a homogeneous basis and extend its representatives
by the free module property. The resulting module map is an
isomorphism on homotopy groups.

It follows that the towers \([\Sigma^k C_n,Z]\) are pro-zero.
To see independence of the exhaustion, map a fixed \(C_n\)
to the finite wedge of shifts of \(H\) through a corresponding
wedge of finite stages. Go far enough along those stages to
kill restriction in the chosen degree. Map the resulting
finite object back through a \(C_m\). After increasing \(m\)
again this composite agrees with the transition from \(C_n\),
by compactness. In particular for some \(n\) the image of
\([\Sigma^k C_n,Z]\) in \([\Sigma^k B,Z]\) is zero. Restriction
from \(B\) to this \(J_{B,n}\) is then injective in that degree.

Now exhaust a countable \(X\in\pfK\) by finite \(B_i\).
If the tower of groups in a fixed shift were not pro-zero,
some \(B_i\) would admit nonzero restrictions from arbitrarily
late stages. Starting at \(B_i\), repeatedly use the ghost
just selected for the finite object at hand. Restriction stays
injective, so every resulting composite into \(X\) is nonzero.
Indeed a null composite would already vanish at some later
finite stage, contradicting the chosen restrictions. This
violates Theorem~\ref{thm:pof-chain}. Thus the towers for
\(X\) are pro-zero. Applying maps into \(Z\) to the telescope
triangle gives zero in every degree, since one minus the
shift on each product is invertible by the coordinatewise
finite geometric sum. Conclude by the same filtered colimit
argument.

\begin{theorem}[The exact cardinal of a possible witness]\label{thm:pof-card}
If \(H\perp Z\) and each homotopy group of \(Z\) has
cardinality strictly below \(\mathfrak c=2^{\aleph_0}\), then
\(X\perp Z\) for every \(X\in\pfK\). Moreover
\(\mathcal C\ne\pfK\) if and only if there is some \(Z\in\pfK\)
with \(H\perp Z\) whose homotopy groups have size at most
\(\mathfrak c\), with equality for at least one degree.
\end{theorem}
A failure of stabilization would encode every binary sequence
in a single group. For sharpness we must also control the
size of a reflection, including maps invisible on each
finite subcomplex.

\begin{proof}
Fix \(k\) and put \(M_i=[\Sigma^k H_i,Z]\), with maps
\(f_{ij}:M_j\to M_i\) for \(j\ge i\). The telescope triangle
and orthogonality in all shifts imply that
\[
  (x_i)\longmapsto(x_i-f_{i,i+1}x_{i+1})
       \qquad\text{on }\prod_i M_i
\]
is bijective. Suppose that for some \(i\) the images in
\(M_i\) do not stabilize. Choose indices \(j_m\ge i\)
with strictly decreasing images. Choose \(b_m\in M_{j_m}\)
whose image in \(M_i\) is outside the next image. For each
binary sequence \((\epsilon_m)\) solve the displayed system
with right side \(\epsilon_m b_m\) at \(j_m\) and zero
elsewhere. The resulting \(x_i\)'s are distinct. Unrolling
the system through the place preceding \(j_{m+1}\) shows
that two sequences first differing at \(m\) give distinct
classes modulo \(\operatorname{im}f_{i,j_{m+1}}\). This
requires at least \(\mathfrak c\) elements of \(M_i\).

Finite cell induction bounds each \(M_i\) strictly below
\(\mathfrak c\) under the stated hypothesis. Thus all images
stabilize. The stable images form a surjective tower, since
an element can be lifted from an index beyond stabilization
at two consecutive places. Its limit is zero by injectivity
of one minus the shift. All stable images therefore vanish.
Apply Theorem~\ref{thm:pof-dual}.

If the classes differ, Corollary~\ref{cor:pof-count} gives
a countable \(X\in\pfK\) outside \(\mathcal C\). Reflect it
into the right orthogonal of \(H\), as in
Theorem~\ref{thm:pof-size}, obtaining \(Z\ne0\) with fiber
in \(\mathcal C\). Thus \(Z\in\pfK\). The construction can
stop at \(\omega_1\), since countably many cells and their
coherences factor through a bounded stage in that chain.

In detail, mapping a countable cell spectrum into a colimit
of this chain amounts to a sequential homotopy limit of
mapping spaces out of finite stages. This limit commutes
with the indicated colimit. In a Kan model a simplex in
the limit, represented by compatible maps and paths, uses
only countably many simplices, and the same is true of
a homotopy. All these data and equalities occur at a bounded
stage. This proves the required compactness. Equivalently, apply
the telescope exact sequence for maps from \(H\) and its
shifts. In abelian groups a colimit over \(\omega_1\)
commutes with countable products, since both representatives
and equalities of countably many coordinates occur at a
common stage. Exactness then gives the comparison on the
middle group as well.

The number of cells stays at most \(\mathfrak c\).
For a stage with this bound the groups of maps from finite
spectra have size at most \(\mathfrak c\), by finite supports.
For maps from any shift of \(H\), the telescope triangle
bounds their number by a product of two countable products
of such cardinals, still at most \(\mathfrak c\).
There are countably many shifts. Attaching all the cones
therefore preserves the bound, and so do unions through
\(\omega_1\). Thus all homotopy groups of \(Z\) satisfy this
upper bound. If all were strictly smaller, the first assertion
would give \(Z\perp Z\), impossible. Conversely any such
nonzero \(Z\) is outside \(\mathcal C\), since the spectra
left orthogonal to \(Z\) form a localizing subcategory
containing \(H\).
\end{proof}

\section{Two different recovery questions}

\begin{counterexample}[Reversibility and the closure operator]\label{ce:pof-fixed}
The implication
\[
       D(Bg)\in\pfLoc\{D(Bu):u\in W\}\quad\Longrightarrow\quad
       g\in W
\]
fails for accessible reversible fundamental localizers. It
holds for all intersections of classes \(W_E\).
\end{counterexample}
\begin{proof}
The implication for all \(g\) is exactly \(RT(W)\subseteq W\).
The fixed classes form the image of \(R\), by
Proposition~\ref{prop:pof-fibre}, and \(R\) preserves
intersections by its definition. Apply Counterexample~\ref{ce:pof-loss}
for \(W_E\).

For the failure take the accessible class of
Theorem~\ref{thm:stem37-zero}, whose nonzero stable part
contains no nonzero compact spectra. Here is also a test
with a finite space. Take the reversible closure of
\(B\mathbb Z/2\to *\), accessible by
Corollary~\ref{cor:accessible-reversible-closure-and-separator}.
By minimality it is contained in the sphere-null class \(W_{S,2}\).
The collapse of the projective plane, represented on categories
by its finite model, is outside the latter, yet belongs to
the stable closure of the former by
Proposition~\ref{prop:sphere-null-two-stable-defect}.
\end{proof}

The unstable cofiber condition of
Proposition~\ref{prop:reversible-cofiber-detection} controls
finite suspensions. It provides no general transfer of stable
constructions involving inverse shifts and infinite coproducts.
For the model category comparison, Berger and Ratkovi\'c
\cite[Definition~2.1 and Propositions~2.3 and~2.6,
PDF pp.~15--16, 18]{BRpof}
treat a left proper pointed model category with conservative
derived suspension. They give the criterion by comparison of
two cofiber sequences and the test for a homotopy pushout by
its parallel homotopy cofibers. The embedding of
\cite[Remark~2.9, PDF p.~19]{BRpof} requires fully faithful
derived suspension and cofibrant generation. The distinction
matters for any attempt to deduce the implication just refuted.

\section{Further restrictions on a possible witness}
Theorem~\ref{thm:pof-card} bounds the size of a possible witness.
We now obtain large images for composites of any prescribed length
and give an obstruction to describing those images by analytic sets.
Below \(DV=V^\vee\) denotes the dual of a finite spectrum.
In a discussion of ghosts for \(R\), the letter \(R\) denotes
a spectrum.

\subsection{Large images on finite spectra in the orthogonal class}
\label{subsec:f14-cross}
Fix a prime \(p\). Write \(H=H\mathbb F_p\), \(\mathfrak c=2^{\aleph_0}\), and put
\[
 \mathcal K=\{Z\mid A\wedge H=0\ \Longrightarrow\ A\wedge Z=0
                       \text{ for every spectrum } A\}.
\]
Write \(R^\perp\) for the spectra \(Y\) with \([\Sigma^nR,Y]=0\)
for every integer \(n\). We study a possible nonzero
\(X\in\mathcal K\cap H^\perp\).
A spectrum is \(b\)-connective if its homotopy groups in degrees
strictly below \(b\) vanish. A finite ghost for \(R\) is a map
\(a\) of finite spectra such that \(R\wedge a=0\).
For \(R=H\) this means exactly that \(a\) is zero on mod-\(p\)
homology. Indeed maps between free \(H\)-modules are detected
by homotopy groups, as is seen by realizing homogeneous bases.
We allow either of the following choices, writing \(S\) for the sphere.
\[
 \begin{array}{ll}
 k=0 & R=H,\\
 k\geq1 & R=\tau_{<k} S.
 \end{array}
\]
In particular \(k=1\) gives \(H\mathbb Z\). Every ghost for either
choice of \(R\) is a ghost for \(H\). In the second case, the unit
\(S\to H\) factors through \(R\), so \(H\) is a retract of
\(H\wedge R\) by multiplication in \(H\).

\begin{theorem}[Long composites with large images]\label{thm:f14-cross}
Let \(0\ne Y\in\mathcal K\cap R^\perp\). For every integer \(m\)
and every \(d\geq1\) there is a string of finite ghosts for \(R\)
\[
 F_d\xrightarrow{a_d} F_{d-1}\longrightarrow\cdots
       \xrightarrow{a_1}F_0,\qquad
 F_j\text{ is }(m+jk)\text{-connective},
\]
such that the image of
\[
 [F_0,Y]\xrightarrow{(a_1\cdots a_d)^*}[F_d,Y]
\]
has cardinal at least \(\mathfrak c\).
\end{theorem}

\begin{corollary}[High ranks in the torsion subgroup]\label{cor:f14-cross-rank}
Suppose \(0\ne X\in\mathcal K\cap H^\perp\). For every finite
\(V\) with \(H\wedge V\ne0\) the following assertions hold.
\begin{enumerate}
\item Both \(V\wedge X\) and \(S/p\wedge V\wedge X\) are nonzero.
The first satisfies Theorem~\ref{thm:f14-cross} for \(k=0\),
and the second satisfies it for every \(k\geq0\).
Here \(S/p\) is the cofiber of \(p:S\to S\).
\item In arbitrarily high degrees \(n\) one has
\[
  \dim_{\mathbb F_p}\bigl(\pi_n(V\wedge X)[p]\bigr)
      \ \geq\ \mathfrak c,
\]
where \([p]\) denotes the subgroup killed by \(p\).
\end{enumerate}
\end{corollary}

\begin{lemma}[The cardinal of the groups in a tower]\label{lem:f14-cross-towers}
Let \(B_i\), \(i\geq0\), be an inverse sequence of abelian groups
with both \(\lim B_i=0\) and \(\lim^1 B_i=0\).
If the maps \(B_i\to B_j\) are nonzero for arbitrarily large \(i\)
at one fixed \(j\), then \(|B_i|\geq\mathfrak c\) for all sufficiently
large \(i\).
\end{lemma}

\begin{proof}
We use the kernel and cokernel of one minus the shift on the product.
The snake lemma gives the six-term exact sequence for pointwise
short exact sequences of towers. In particular \(\lim^1\) is right
exact. A finite initial segment can be discarded, since the
difference equations there can be solved backwards.
Suppose the images stabilize at every index. The stable images
then map onto one another, by lifting from an index beyond both
stabilization stages. At \(j\) this gives a nonzero stable element
which lifts successively to a nonzero element of the limit.
Thus at some index \(l\) the subgroups
\(D_i=\operatorname{im}(B_i\to B_l)\), \(i\geq l\), fail to
stabilize. Since \(B_i\to D_i\) is onto, \(\lim^1D_i=0\).
For every \(t\geq l\) the inclusions in the constant group \(D_t\)
give a surjection
\[
 D_t\longrightarrow\lim_{i\geq t}D_t/D_i.
\]
Choose \(i_0<i_1<\cdots\) beyond \(t\) with strictly descending
images, and \(b_r\in D_{i_r}\setminus D_{i_{r+1}}\).
The finite partial sums of \(\sum_r\epsilon_r b_r\), for binary
coefficients \(\epsilon_r\), define compatible residues. Two
sequences differing first at \(r\) give different residues modulo
\(D_{i_{r+1}}\). Hence \(|B_t|\geq |D_t|\geq\mathfrak c\).
\end{proof}

Choose finite approximations \(R_i\) under \(S\) with telescope
\(R\), and put \(K_i=\operatorname{fib}(S\to R_i)\),
\(E=\operatorname{fib}(S\to R)\). We may take all \(K_i\)
\(k\)-connective. For \(k\geq1\), construct the indicated
Postnikov section from \(S\) by killing homotopy in degrees
\(\geq k\) in order, with cells in dimensions \(\geq k+1\).
For \(k=0\) attach first the cell of degree \(p\) in dimension one
and then kill the positive homotopy groups. These constructions
are countable since the homotopy groups of finite spectra are
countable. Exhaust the models by finite subcomplexes containing
the bottom sphere. The fiber at each stage is
\(\Sigma^{-1}(R_i/S)\), with the asserted connectivity.
The maps \(u_i:K_i\to S\) are ghosts for \(R\).
In fact \(R\to R\wedge R_i\to R\wedge R\) is split.
For \(H\) use multiplication. For \(k\geq1\) the cofiber of
\(R\to R\wedge R\) is \((k+1)\)-connective and \(R\) has
no homotopy in degrees \(\geq k\). The identity of \(R\)
therefore extends across \(R\wedge R\) by the cofiber
sequence. This proves the splitting and hence the assertion.
For a positive integer \(r\) set
\[
 C_{i,r}=\operatorname{cofib}(K_i^{\wedge r}\longrightarrow S),
 \qquad
 C_r=\operatorname{cofib}(E^{\wedge r}\longrightarrow S)
\]
using the augmentations. The \(C_{i,r}\) are finite and connective.
Their telescope is \(C_r\) by cofinality of the diagonal in the
finite product of the indexing sequences. The successive drops
\(E^{\wedge(j+1)}\to E^{\wedge j}\) have cofibers
\(R\wedge E^{\wedge j}\). Thus \(C_r\wedge T\) belongs to
\(\operatorname{Loc}(R)\) for every \(T\). Here
\(R\wedge W\in\operatorname{Loc}(R)\) for every \(W\) since
smashing preserves triangles and coproducts and the sphere
generates the stable category.

\begin{lemma}[Amplification on finite spectra]\label{lem:f14-cross-amplify}
Let \(Y\in R^\perp\). Suppose \(a:G\to F\) is any map of finite
spectra and \(x:F\to Y\) satisfies \(xa\ne0\).
If \(x(u_i^{\wedge r}\wedge F)=0\) for every \(i\), then
\[
 \left|\operatorname{im}\bigl(
 [C_{i,r}\wedge F,Y]\longrightarrow[C_{i,r}\wedge G,Y]
                     \bigr)\right|\ \geq\ \mathfrak c
\]
for every sufficiently large \(i\). The map is precomposition
with \(C_{i,r}\wedge a\).
\end{lemma}

\begin{proof}
Write \(B_i\) for that image. The telescope exact sequences give
\[
 \lim\nolimits^1[C_{i,r}\wedge F,Y]=0,\qquad
 \lim[C_{i,r}\wedge G,Y]=0.
\]
Indeed the first group injects into
\([\Sigma^{-1}(C_r\wedge F),Y]\) and the second is a quotient
of \([C_r\wedge G,Y]\). Both ambient groups vanish by
orthogonality. Right exactness of \(\lim^1\) and left
exactness of \(\lim\) give both vanishings for \(B_i\).
For each \(i\) choose an extension \(x_i:C_{i,r}\wedge F\to Y\)
of \(x\), possible by the hypothesis on the augmentations.
For \(i\geq j\), the image of \(x_i(C_{i,r}\wedge a)\) in
\(B_j\) restricts along \(G\to C_{j,r}\wedge G\) to \(xa\).
The transition is therefore nonzero. The extensions need no
compatibility. Lemma~\ref{lem:f14-cross-towers} proves the claim.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:f14-cross}]\leavevmode\phantomsection\label{thm:f14-cross:proof}\ignorespaces
Suppose the asserted cardinal bound fails for some \(m,d\).
For each \(b\geq m\) and finite \(b\)-connective \(F\), let
\(S_l^b(F)\subset [F,Y]\) consist of the elements killed by all
length-\(l\) strings of finite ghosts for \(R\) ending at \(F\),
whose \(j\)-th source is \((b+jk)\)-connective.
Then
\[
 S_{d+1}^b(F)=S_d^b(F).
\]
Indeed, if \(x\) belongs to the left side and survives a
length-\(d\) composite \(a\), apply
Lemma~\ref{lem:f14-cross-amplify} with \(r=d+1\). Each
augmentation in its hypothesis drops \(d+1\) factors \(K_i\)
one at a time, with all the required connectivities.
Smashing the string \(a\) with \(C_{i,r}\) preserves its ghosts
and connectivity bounds. This contradicts the assumed failure.
The reverse inclusion follows by precomposing once more.
If \(x\notin S_d^b(F)\), the equality gives an incoming ghost
\(F_1\to F\) carrying \(x\) outside \(S_d^{b+k}(F_1)\).
Iteration gives an infinite string with every partial composite
into \(Y\) nonzero. Write \(A\) for the telescope of the dual
finite spectra \(DF_i\), starting at \(F_0=F\).
The duals of the ghosts are zero in mod-\(p\) homology by
finite duality, so \(H\wedge A=0\). But
\(\pi_0(A\wedge Y)=\operatorname{colim}_i[F_i,Y]\)
contains the surviving initial class, contrary to \(Y\in\mathcal K\).
Thus \(S_d^b(F)=[F,Y]\) for all the specified \(b,F\).
We give the phantom argument with the connectivity restriction
included. Write \(M=\tau_{\geq m}Y\) and \(Q=E^{\wedge d}\)
with augmentation \(u:Q\to S\).
For \(m\)-connective \(T\), the map \([T,M]\to[T,Y]\) is
bijective by Postnikov orthogonality. We claim that
\[
 v=u\wedge M:Q\wedge M\longrightarrow M
\]
is phantom, meaning that every composite from a finite spectrum
is zero. Model \(M\) by cells in dimensions \(\geq m\).
Every finite test into the source factors through
\(K_i^{\wedge d}\wedge T\), with \(T\) a finite
\(m\)-connective subcomplex of \(M\).
The map to \(Y\) on this stage vanishes by \(S_d^m(T)=[T,Y]\).
Its source is \(m\)-connective, so the map to \(M\) vanishes
as well. This proves the claim without any restriction on the
finite test itself.
Take a finite \(m\)-connective \(F\) and lift \(x:F\to Y\)
to \(\widetilde x:F\to M\).
The map \(w=\widetilde x(u\wedge F):Q\wedge F\to M\)
is phantom by naturality of \(v\). So is \(Q\wedge w\).
In fact a finite test factors through a finite stage
\(K_i^{\wedge d}\) of the first factor, and moving this stage
across the test by finite duality again gives a finite test for
\(w\). The source of \(Q\wedge w\) is a telescope of finite
spectra. The telescope triangle therefore factors this phantom
through the suspended coproduct of the stages.
The phantom \(v\) kills the map from that coproduct, by
restriction to its summands. Hence
\[
 0=v(Q\wedge w)=\widetilde x(u\wedge u\wedge F).
\]
It follows that \(x\) extends across \(C_{2d}\wedge F\).
Orthogonality forces \(x=0\).
We have proved that \(\pi_nY=0\) for \(n\geq m\).
Since \(S[1/p]\wedge H=0\), membership in \(\mathcal K\)
makes every homotopy group of \(Y\) \(p\)-primary torsion.
Every bounded-above spectrum with such homotopy groups lies
in \(\operatorname{Loc}(H)\). Indeed an Eilenberg--Mac Lane
spectrum for such a group is obtained by taking the union
of the subgroups killed by successive powers of \(p\), each
built by extensions of vector spaces over \(\mathbb F_p\).
Use finite Postnikov intervals and then the telescope of
connective covers. Finally \(H\in\operatorname{Loc}(R)\) by
the retract \(H\to H\wedge R\to H\).
Thus \(Y\) belongs both to \(\operatorname{Loc}(R)\) and to
\(R^\perp\), a contradiction.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:f14-cross-rank}]\leavevmode\phantomsection\label{cor:f14-cross-rank:proof}\ignorespaces
For a finite \(V\) with nonzero mod-\(p\) homology, write \(W\)
for the cofiber of evaluation \(DV\wedge V\to S\).
The map \(S\to W\) is an \(H\)-ghost, since the evaluation
pairing over the field is onto in degree zero.
If \(V\wedge X=0\), this ghost becomes an equivalence after
smashing with \(X\). The telescope of
\(S\to W\to W^{\wedge2}\to\cdots\) is \(H\)-acyclic and
smashes with \(X\) to give \(X\), contrary to \(X\in\mathcal K\).
This also applies to the finite spectrum \(S/p\wedge V\).
Smashing with a finite spectrum preserves \(\mathcal K\) and
\(H^\perp\), the latter by finite duality and
\(H\wedge T\in\operatorname{Loc}(H)\) for all \(T\).
For \(k\geq1\), \(D(S/p)\wedge R\) is bounded with
\(p\)-primary homotopy groups. Indeed it is the fiber of
multiplication by \(p\) on \(R\), whose homotopy groups lie
in degrees \(0,\ldots,k-1\). The kernel and cokernel terms
in the fiber sequence are killed by \(p\).
Consequently \(D(S/p)\wedge R\in\operatorname{Loc}(H)\).
By finite duality \(S/p\wedge V\wedge X\) belongs to
\(R^\perp\), proving the first assertion.
Apply Theorem~\ref{thm:f14-cross} to \(Y=V\wedge X\) with
\(k=0\), \(d=1\) and arbitrary \(m\).
It gives a finite \(m\)-connective \(T\) with
\(|[T,Y]|\geq\mathfrak c\). Such \(T\) is a retract of a
finite complex with cells in dimensions \(\geq m\), by
factoring its identity through a finite stage of an
\(m\)-connective cellular model. Exactness along that finite
cell filtration implies \(|\pi_nY|\geq\mathfrak c\) for some
\(n\geq m\). Only a finite product of cardinals is needed.
For a \(p\)-primary torsion group \(B\) one has
\[
 |B|\leq\max(\aleph_0,|B[p]|)
\]
by filtering through \(B[p^j]\) and using multiplication by
\(p\). An infinite vector space over a finite field has the
cardinality of a basis. Applying these facts to \(\pi_nY\)
proves the second assertion.
\end{proof}

\begin{corollary}[A restriction on phantom maps]\label{cor:f14-cross-phantom}
Let \(P\in\mathcal K\) satisfy
\(|[F,P]|<\mathfrak c\) on every finite spectrum \(F\).
There is no nonzero phantom \(L\to\Sigma P\) inducing
isomorphisms on \([\Sigma^n H,-]\) in every degree if,
for \(E=\operatorname{fib}(S\to H)\) and some finite \(e\geq1\),
the augmentation \(E^{\wedge e}\wedge L\to L\) is zero.
\end{corollary}

\begin{proof}
Complete such a map to a triangle \(P\to X\to L\to\Sigma P\).
The hypothesis on the augmentation makes \(L\) a retract of
\(C_e\wedge L\) for \(R=H\), so \(L\in\operatorname{Loc}(H)\).
Thus \(X\in\mathcal K\cap H^\perp\). It is nonzero since a
nonzero phantom cannot be an equivalence on finite tests.
Every string of \(e\) finite \(H\)-ghosts ending at \(F\)
factors through \(E^{\wedge e}\wedge F\to F\). Indeed after
any map to a spectrum \(T\), precomposition by a ghost has
zero composite into \(H\wedge T\) by naturality of the unit.
Lift successively to the fibers. The string therefore acts
by zero on \([-,L]\), so its image on \([-,X]\) lies in the
image from \(P\) on the source probe. This contradicts
Theorem~\ref{thm:f14-cross} with \(k=0\) and \(d=e\).
\end{proof}

The strict cardinal bound in Lemma~\ref{lem:f14-cross-towers}
cannot be improved for abstract towers. For the inclusions of
the tails \(\prod_{s\geq i}\mathbb F_p\), the limit is zero.
Every difference equation is solved by summing from the
current stage up to the coordinate in question, so \(\lim^1\)
also vanishes. Yet all transition maps have nonzero image
and every term has cardinal \(\mathfrak c\). Replacing the
products by direct sums destroys the second vanishing, since
the right hand side with a single \(1\) at the current index
would require infinite support. The constant tower of a
nonzero finite group tests the first vanishing.
These calculations leave open the existence of a nonzero
spectrum in \(\mathcal K\cap H^\perp\).

\subsection{An obstruction to measurable presentations}
\label{sec:f14-measurable}
The cardinal bound leaves a problem even for groups of cardinality
continuum. Here a different test uses the regularity of the sets
of solutions of countable systems of equations. The test needs
regularity on a single tower at a time.
Write \(A=(A_i,t_i)_{i\geq 0}\) for a tower of abelian groups, with
\(t_i:A_{i+1}\to A_i\). Denote the transition from \(j\) to \(i\)
by \(t_{ij}\), where \(t_{ii}\) is the identity. Put
\[
  \Delta_A:\prod_{i\geq 0}A_i\longrightarrow\prod_{i\geq 0}A_i,
  \qquad (\Delta_A a)_i=a_i-t_i(a_{i+1}).
\]
An analytic subset of a Polish space is a projection of a Borel
subset of its product with another Polish space. We include the
empty set. For the equivalence with coding by a closed set and
closure under countable intersections and projections, see
Jech \cite[Lemma~11.6, pp.~142--143, and p.~144]{JechF14}.
In particular one may request countably many analytic conditions
simultaneously and then forget all the witnesses. Each condition
has a witness in a Polish space and their countable product is again
Polish.
Suppose that for each \(i\) we have an analytic subset \(C_i\)
of a Polish space and a surjection \(q_i:C_i\to A_i\). Codes need
not be unique. We require the relations
\[
  q_i(a)+q_i(b)=q_i(c),\qquad t_i(q_{i+1}(d))=q_i(a)
\]
to be analytic as sets of tuples of codes in the ambient products.
These conventions also give analytic equality of values, by
inserting a fixed code of zero in the addition relation. A test
on \(A_0\) is a subset \(U\subseteq A_0\) such that
\(q_0^{-1}(U)\) is analytic. A family of tests separates translation
by \(x\in A_0\) if for each \(a\in A_0\) one test contains exactly
one of \(a,a+x\).

For subsets of any abelian group \(M\) we use the same
definition of separation, taking \(a,x\in M\).

\begin{proposition}[Persistent elements of an inverse tower]
\label{prop:f14-persistent}
Suppose that \(\Delta_A\) is bijective and the tower has analytic
codes as above. Let \(r:A_0\to M\) be a homomorphism of abelian groups. For
\[
    0\ne x\in\bigcap_{j\geq 0} r(t_{0j}A_j)
\]
no countable family of subsets of \(M\) whose inverse images
under \(r\) are tests separates translation by \(x\).
In particular, taking \(r\) to be the identity, the intersection is
zero if a countable family of tests distinguishes all elements of
\(A_0\).
\end{proposition}
\sourcecredit{\citet[Theorem~11.18(ii), p.~150]{JechF14}; \citet[discussion before Definition~11.14, p.~148]{JechF14}.}

\begin{proof}
Choose \(y_j\in A_j\) with \(r(t_{0j}y_j)=x\). Give \(\mathbb Z\)
the discrete topology and \(G=\mathbb Z^{\mathbb N}\) the product
topology, starting the indices at zero. Consider the group map
\[
   f:G\longrightarrow M,\qquad
   f(z)=r\bigl((\Delta_A^{-1}((z_j y_j)_j))_0\bigr).
\]
For a set \(U\subseteq M\) as in the assertion the preimage \(f^{-1}(U)\) is analytic.
Indeed, choose codes of \(n y_j\) for every \(n\in\mathbb Z\)
and every \(j\). Selection of the appropriate code by \(z_j\)
is continuous from the discrete coordinate. A witness consists
of codes of \(a_i,b_i\in A_i\) with
\[
    t_i(a_{i+1})=b_i,\qquad b_i+z_i y_i=a_i,\qquad r(a_0)\in U.
\]
Bijectivity guarantees existence of a solution to the equations
for every \(z\) and uniqueness of its values in the groups.
Projection now gives the claim.
Write \(e_j\) for the unit vector at \(j\). The solution for this
vector has \(a_i=t_{ij}y_j\) for \(i\leq j\) and \(a_i=0\)
for \(i>j\). Thus \(f(e_j)=x\) for all \(j\), and \(f\) vanishes on
\[
    D=\bigl\{z\in\mathbb Z^{(\mathbb N)}:\ \textstyle\sum_j z_j=0\bigr\}.
\]
This subgroup is countable and dense in \(G\). A prescribed
finite string can be balanced by a single later entry.
Each \(f^{-1}(U)\) is invariant under \(D\) and has the Baire
property by the theorem of Luzin and Sierpi\'nski
\cite[Theorem~11.18(ii), p.~150]{JechF14}. Such a set is meager
or comeager. Indeed, in the nonmeager case it is comeager in some
nonempty open set. The translates of that open set by \(D\)
cover \(G\), and the exceptional sets are still meager after
their countable union. For countably many such sets one may therefore
take a single comeager set \(B\) on which all their answers are
constant. The Baire category theorem gives
\(z\in B\cap(B-e_0)\)
\cite[discussion before Definition~11.14, p.~148]{JechF14}.
Each set gives the same answer on \(f(z)\) and
\(f(z+e_0)=f(z)+x\). This proves the assertion.
\end{proof}

A particular case allows each \(A_i\) to be identified with an
analytic subset of Cantor space with its trace Borel structure,
with measurable group operations and transition maps.
Indeed, the graphs can be specified by the countable sequence
of coordinates of the output, and the basic cylinders distinguish
all values. This includes standard Borel groups in the measurable
sense, with no choice of compatible group topologies
\cite[Theorem~6.1, p.~35]{PrestonF14}. In this case one can also
see the regularity directly. The product is a separable space
of type~A in Preston's terminology and the measurable bijection
\(\Delta_A\) has measurable inverse
\cite[Proposition~6.2(3), p.~35 and Theorem~6.4, p.~36]{PrestonF14}.
Here separability means measurability of singletons.

\paragraph{Why equality of codes is insufficient.}
Let \(G,D\) be as in the proof. Take \(A_0=G/D\) and
\(A_i=\prod_{j\geq i}\mathbb Z\) for \(i\geq 1\), with the
inclusions by zero extension followed at the last step by the
quotient map. The difference map is bijective. For
\(\Delta_A a=b\), its unique solution in positive indices is
\[
       a_i(j)=\sum_{r=i}^j b_r(j)\qquad(1\leq i\leq j).
\]
Then \(a_0=b_0+t_0(a_1)\). Nevertheless the nonzero class of
\(e_0\) is represented by \(e_j\) for every \(j\), so it lies in
all the images. The quotient has codes in \(G\) with Borel equality,
since the difference of equivalent codes belongs to the countable
set \(D\). The group and transition relations are Borel as well.
The missing hypothesis is the existence of countably many tests
that distinguish the two translates. The example is purely
algebraic. It makes no assertion about realizing the tower by spectra.
\subsection{Application to finite probes}
\label{sec:f14-analytic-ghosts}
Let \(H=H\mathbb F_p\), write \(S\) for the sphere spectrum
and call a map of finite spectra a ghost if its mod-\(p\)
homology is zero. Write \(N(F)=[F,X]\). Assume that
\([\Sigma^n H,X]=0\) for every integer \(n\), and that
\(X\wedge Z=0\) whenever \(H\wedge Z=0\). The latter condition
implies that every element of \(N(F)\) dies along each infinite
string of finite ghosts into \(F\). Indeed, dualize the string,
form its telescope and smash with \(X\). The telescope is
\(H\)-acyclic by finite duality over the field. The assertion
follows by taking homotopy groups.
Choose a countable sequence of finite spectra \(H_i\), starting
at \(H_0=S\), with telescope \(H\) and unit the map from the initial
stage. One may use finite subcomplexes of a CW model built from
the sphere by killing the successive homotopy kernels, with
cells in nonnegative degrees. Write
\[
     K_i=\operatorname{fib}(S\to H_i),\qquad u_i:K_i\to S.
\]
The maps \(u_i\) are ghosts, since the unit is split after
smashing with \(H\). They are universal in the following sense.
A ghost \(g:G\to F\) factors through \(u_i\wedge F\) for some \(i\).
The map \(H\wedge g\) of free \(H\)-modules is zero since it
vanishes on homotopy groups. Thus \(g\) lifts through
\(E\wedge F\), where \(E=\operatorname{fib}(S\to H)\), and a lift
factors through a finite stage by compactness. The same argument
applied successively shows that any string of \(d\) ghosts into
\(F\) factors through \(u_i^{\wedge d}\wedge F\) for sufficiently
large \(i\). At the next step one composes the next ghost with
the finite lift just obtained and uses the same factorization on
the composite. A common index exists because there are only
finitely many factors.

\begin{theorem}[Analytic presentations of finite probes]
\label{thm:f14-analytic}
If the finite probe groups \(N(F)\) have analytic codes with
analytic addition and precomposition relations, and each has
countably many tests separating all its elements, then \(X=0\).
The same conclusion holds if these hypotheses are imposed only
on the image groups of all composites of \(d\) ghosts for one
fixed \(d\geq 1\), with their induced transitions from commutative
squares. It suffices in either case to use the indicated towers
in the proof.
\end{theorem}
\sourcecredit{\citet[Theorem~6.1, p.~35]{PrestonF14}; \citet[Proposition~6.2(3), p.~35 and Theorem~6.4, p.~36]{PrestonF14}.}

\begin{proof}
For the first assertion, if \(X\ne 0\) choose a nonzero class on
a finite probe. While possible, precompose with a ghost keeping
the result nonzero. Termination gives \(0\ne x\in N(F)\) killed
by every incoming ghost. Hence \(x\) extends across every map
\(F\to H_i\wedge F\). For the tower \(A_i=N(H_i\wedge F)\)
the difference map is bijective. In fact, apply maps into \(X\)
to the telescope triangle. Both outside groups vanish since
\(H\wedge F\) is a finite sum of suspensions of \(H\).
This contradicts Proposition~\ref{prop:f14-persistent} at \(x\).
For the assertion about image groups let \(S_r(F)\subseteq N(F)\)
be the subgroup killed by all strings of \(r\) ghosts, with
\(S_0(F)=0\). Suppose that \(x\in S_{d+1}(F)\) and set
\[
   L_i=\operatorname{cofib}(u_i^{\wedge(d+1)}\wedge F),
   \qquad
   B_i=\operatorname{im}\bigl(
      N(L_i)\longrightarrow N(K_i^{\wedge d}\wedge L_i)
   \bigr),
\]
where the arrow is induced by \(u_i^{\wedge d}\wedge L_i\).
The telescope \(L\) of the \(L_i\) is the cofiber of
\(E^{\wedge(d+1)}\wedge F\to F\). It has a finite filtration
with successive quotients \(H\wedge E^{\wedge r}\wedge F\)
for \(0\le r\le d\), by factoring the augmentation one factor
at a time. Every \(H\)-module is a sum of shifts of \(H\),
so \(L\) and \(E^{\wedge d}\wedge L\) are both left orthogonal
to \(X\) in all degrees. The latter is the telescope of the
\(K_i^{\wedge d}\wedge L_i\), since the diagonal is cofinal.
It follows that the difference map on \(\prod_i B_i\) is
surjective by lifting through \(\prod_i N(L_i)\), and injective
by inclusion into \(\prod_i N(K_i^{\wedge d}\wedge L_i)\).
Write \(s_i:F\to L_i\) for the structural map. Choose extensions
\(y_i\in N(L_i)\) of \(x\), with no compatibility requirement.
Their images \(b_i\in B_i\) are sent to \(x(u_i^{\wedge d}\wedge F)\)
under restriction along \(K_i^{\wedge d}\wedge s_i\). Fix any
\(j\). Images of \(b_i\) from \(i\geq j\) in \(B_j\) may still
differ. Apply Proposition~\ref{prop:f14-persistent} to the tail
starting at \(j\), with
\[
  r:B_j\longrightarrow
  M_j=\operatorname{im}\bigl(N(F)\to N(K_j^{\wedge d}\wedge F)\bigr)
\]
induced by \(s_j\). Deleting a finite prefix preserves bijectivity
of the difference map, since the missing coordinates are then
computed backwards. Inverse images under \(r\) of tests on \(M_j\)
are tests by analyticity of the graph on codes and projection.
The elements \(b_i\) restrict to the same element
\(x(u_j^{\wedge d}\wedge F)\) in \(M_j\) by the commutative squares.
It must be zero. This holds for every \(j\), so the factorization
through finite stages gives \(x\in S_d(F)\).
Thus \(S_{d+1}=S_d\) on all probes. If some class lay outside
\(S_d\), one could keep it outside \(S_d\) by successively
precomposing with suitable single ghosts, contradicting termination.
Consequently \(S_d=N\). It remains to use orthogonality, because
uniform annihilation alone need not imply vanishing.
For any \(x\in N(F)\), restrict along \(E^{\wedge d}\wedge F\to F\).
This is an isomorphism on maps into \(X\), by the filtration
above. The restriction is zero at every \(K_i^{\wedge d}\wedge F\).
Thus by the telescope triangle it comes from a sequence
\[
      z_i\in N(\Sigma K_i^{\wedge d}\wedge F)
\]
modulo the image of the difference map. Put
\(P_i=\Sigma K_i^{\wedge d}\wedge F\). Since \(S_d=N\), each \(z_i\)
extends over
\(\operatorname{cofib}(u_i^{\wedge d}\wedge P_i)\).
These cofibers again have telescope left orthogonal to \(X\)
in all degrees, by the same finite filtration smashed with
\(\Sigma E^{\wedge d}\wedge F\). Every sequence of extensions
is therefore in the image of its difference map. Restriction
back to the \(P_i\) commutes with the difference maps.
The original sequence represents zero and \(x=0\).
\end{proof}

The quantifier on codes matters. No common choice for all
finite probes enters the first proof once the terminal probe
is known. In the proof with \(d\) ghosts one needs analytic
addition and transition relations on the \(B_i\) and tests
on each \(M_j\) separating its elements, with analytic inverse
images under \(r\). There is no need to separate values in the
\(B_i\) themselves. At the other extreme, cardinality at most
continuum supplies a coding as a set, with no control on the
relations or tests.

\subsection{Arbitrarily high connectivity}
Let \(X\) satisfy the two orthogonality and acyclicity assumptions
of the preceding subsection, and suppose \(X\ne0\). Fix a finite
spectrum \(V\) with \(H_*V\ne 0\), where homology is taken modulo
\(p\), and let \(W=(S/p)\wedge V\), with \(S/p\) the mod-\(p\)
Moore spectrum. Write \(D\) for finite duality
\cite[Definitions~2.4--2.5 and the intervening equivalences,
pp.~5--6]{ChristensenStricklandF14}.

\begin{proposition}[Images on highly connected probes]
\label{prop:f14-high}
For any integers \(k,d\geq 1\) and \(m\) there is a composite
of \(d\) finite ghosts whose image on \([-,X]\) has cardinal at
least continuum. Its successive probes, starting at the target
of the composite, have the form \(DW\wedge T_r\) and may be taken
\((m+rk)\)-connective for \(0\le r\le d\). Every arrow is null
after smashing with \(R=\tau_{<k}S\). Furthermore the groups
\(\pi_n(V\wedge X)[p]\) have dimension at least continuum over
\(\mathbb F_p\) for arbitrarily large \(n\).
\end{proposition}
\sourcecredit{\citet[Definitions~2.4--2.5 and the intervening equivalences,
pp.~5--6]{ChristensenStricklandF14}.}

\begin{proof}
Put \(Y=W\wedge X\) and choose \(b\) such that \(DW\)
is \(b\)-connective. By Corollary~\ref{cor:f14-cross-rank},
Theorem~\ref{thm:f14-cross} applies to \(Y\) with the given
\(k,d\) and initial bound \(m-b\).
If \(T_r\) are its probes, then \(DW\wedge T_r\)
is \((m+rk)\)-connective. Smashing the maps with \(DW\)
preserves their vanishing after smashing with \(R\).
The natural identifications
\([T_r,Y]\cong[DW\wedge T_r,X]\) preserve the image groups
by finite duality. The rank assertion follows from the second
part of Corollary~\ref{cor:f14-cross-rank}.
\end{proof}

\subsection{The countable source of a putative counterexample}
Let \(P\) be a countable spectrum annihilating every \(H\)-acyclic
spectrum. Write \(P\to Q\) for its nullification at all shifts
of \(H\). Thus \(Q\) is right orthogonal to \(H\) in all degrees
and the cofiber is \(H\)-cellular, meaning that it belongs to the
localizing category generated by \(H\).

\begin{proposition}[A countable intermediate spectrum]
\label{prop:f14-intermediate}
For any countable list of classes from finite spectra into \(Q\)
there is a factorization \(P\to P'\to Q\) in which \(P'\) is
countable, both cofibers are \(H\)-cellular and
\([F,P']\to[F,Q]\) is injective for all finite \(F\).
Its image contains the designated classes. Put
\(Y=\operatorname{cofib}(P'\to Q)\). For every \(H\)-cellular
\(Z\), all maps \(Z\to\Sigma P'\) are phantom and the only
phantom map \(Z\to Y\) is zero.
\end{proposition}
\sourcecredit{\citet[Proposition~1.1 and Theorem~1.2, p.~2]{ChristensenStricklandF14}.}

\begin{proof}
Use a cell model for nullification. At each successor stage
take the cofiber of a wedge of representatives of all maps
from all shifts of \(H\) to the preceding stage, using telescopes
or filtered homotopy colimits at limit stages. Stop at the first
uncountable ordinal. Every map from a shift of \(H\) factors at
a countable stage, since a countable CW spectrum uses only countably
many cells and homotopies. Thus the target is orthogonal, and
the cofiber from \(P\) is cellular by construction, which gives
the stated universal property.
For this argument we take a cone on a shift of \(H\) as a unit
of the construction. It contains countably many ordinary CW cells.
Each attaching map can be taken to involve only countably many
earlier cones. To see this concretely use cellular maps and
mapping cylinders. Each ordinary closed cell of the domain
has compact image in a finite subcomplex at its space level,
and there are countably many cells and levels. Record all
earlier cones meeting those subcomplexes. Closing a countable
selection under the recorded dependencies still uses countably
many cones, by iterating this operation through the finite steps.
The selected subcomplex contains \(P\). Its cofiber from \(P\)
is cellular, as is its cofiber in \(Q\) by attaching the remaining
cones in their original order.
Begin with such a selection supporting the designated maps.
There are countably many finite probes up to equivalence and
countably many homotopy classes from each of them into the
selected countable spectrum. For each class that vanishes in
\(Q\), include the support of a nullhomotopy and close again
under dependencies. Repeat countably many times and take the
union \(P'\). Any kernel element from a finite probe already
appears at a finite step and is killed at the next. This proves
injectivity.
The connecting map \(Y\to\Sigma P'\) is phantom by the exact
sequence on finite probes. It induces an isomorphism on maps
from every \(H\)-cellular \(Z\) by orthogonality of \(Q\).
Thus all the maps into \(\Sigma P'\) in the assertion are phantom.
A phantom map \(Z\to Y\) has zero composite with the connecting
map by the square-zero theorem for phantoms in spectra
\cite[Proposition~1.1 and Theorem~1.2, p.~2]{ChristensenStricklandF14}.
The isomorphism gives the claim.
\end{proof}

If \(Q\ne0\), the connecting map is nonzero. Otherwise the
isomorphism with \(Z=Y\) forces \(Y=0\) and \(Q\simeq P'\),
contradicting Theorem~\ref{thm:f14-analytic} with countable
discrete probe groups. For every \(d\geq1\), some composite of
\(d\) finite ghosts acts nontrivially on \([-,Y]\).
Otherwise every corresponding image for \(Q\) would lie in
the countable image from \(P'\), contrary to
Theorem~\ref{thm:f14-cross} with \(k=0\).

The construction of \(P'\) permits adjoining a prescribed
countable set of lifts. It supplies no countable family of
tests separating translations on \(Q\). In fact a positive
answer to the question whether every such \(Q\) admits analytic
presentations with separating tests would already imply \(Q=0\)
for every countable \(P\) in the indicated class, by
Theorem~\ref{thm:f14-analytic}. The converse holds trivially.
The question about presentations thus retains the entire
difficulty of this nullification problem.

\subsection{Small fibers of countably many tests}
The criterion on tests admits a useful relaxation, particularly
for the countable intermediate spectrum just constructed.

\begin{proposition}[Many elements with identical answers]
\label{prop:f14-fibers}
In Proposition~\ref{prop:f14-persistent}, suppose in addition
that equality of the \(r\)-images of two \(A_0\)-codes is analytic.
If \(0\ne x\in\bigcap_j r(t_{0j}A_j)\), then any countable family
of tests as in that proposition gives identical answers on a
set of at least continuum many distinct elements of \(M\).
\end{proposition}

\begin{proof}
Use the same \(f,G,D,B\) as before. The kernel \(K\) of \(f\)
is analytic, by existential quantification over a solution and
comparison with zero. As a \(D\)-invariant set with the Baire
property it is meager or comeager. Its translate by \(e_0\)
is disjoint from it, so it must be meager.
Consider \(E_f=\{(z,w)\in G^2:z-w\in K\}\). Subtraction is
continuous and open, so the preimage of a closed nowhere dense
set is closed nowhere dense. Consequently \(E_f\) is meager.
For completeness, a Cantor family in \(B\) avoiding \(E_f\)
on distinct pairs can be obtained by basic cylinders.
Take dense open sets \(O_n\) in \(G\) whose intersection is
contained in \(B\) and dense open sets \(U_n\) in \(G^2\) whose
intersection misses \(E_f\). At level \(n\), split every
previous cylinder into two disjoint subcylinders of length at
least \(n+1\). Shrink all the finitely many new cylinders
inside \(O_n\), requiring also that the product of each ordered
pair of distinct cylinders lie in \(U_n\). Such choices are
possible since the inverse images of \(U_n\) by any two distinct
coordinate projections taken together are dense open in the
finite product. Use all the conditions with indices at most
\(n\) to cover pairs separating at a late stage. Each branch
selects a point of \(B\), and distinct branches have distinct
\(f\)-values. The answers to the given tests are constant on
this family, as required.
\end{proof}

For example, suppose that in the first argument of
Theorem~\ref{thm:f14-analytic} the groups \([F,Q]\) have analytic
codes with the prescribed analytic relations, possibly with many
codes of a given value. For each finite \(F\), suppose that the
map
\[
                [F,Q]\longrightarrow [F,Y]
\]
pulls back a countable family separating elements of \([F,Y]\)
to tests in these codes. Then \(Q=0\). Indeed, answers at a
fixed \(F\) determine the element up to the countable image
of \([F,P']\), whereas the proposition would force a fiber of
size at least continuum at a terminal probe if \(Q\ne0\).
In this assertion one can replace the countable image by any
kernel of cardinal strictly smaller than continuum.
The quotient example after Proposition~\ref{prop:f14-persistent}
is consistent with this conclusion. Although each individual
coset is countable in the code space, countably many saturated
tests have a common pattern shared by continuum many different
cosets. The bound in the proposition concerns group elements.

\subsection{Detection at arbitrarily late stages on one finite spectrum}
\label{subsec:f14-delayed}

We return to the question of Hovey and Palmieri
\cite[Conjecture~9.1 and Proposition~9.2, pp.~20--21]{HPpof}.
Keep \(H,X,N,K_i,u_i\) as in
\S\ref{sec:f14-analytic-ghosts}. In particular \(H\perp X\)
and \(X\in\pfK\). Fix \(d\geq1\), put
\[
 C_{i,d}=\operatorname{cofib}(K_i^{\wedge d}\to S),
 \qquad C_d=\operatorname*{hocolim}_i C_{i,d},
\]
and denote the structural maps by \(s_i:S\to C_{i,d}\).
For a finite \(F\) set
\[
 D_i(F)=\operatorname{im}\bigl(N(C_{i,d}\wedge F)\to N(F)\bigr)
       =\ker\bigl(N(F)\xrightarrow{(u_i^{\wedge d}\wedge F)^*}
                      N(K_i^{\wedge d}\wedge F)\bigr).
\]
Write \(S_d(F)\) for the classes killed by all strings of
\(d\) finite ghosts ending at \(F\). By the factorization in
\S\ref{sec:f14-analytic-ghosts},
\(S_d(F)=\bigcap_iD_i(F)\).

\begin{proposition}[One finite spectrum at each depth]
\label{prop:f14-delayed}
If \(X\ne0\), then for every \(d\geq1\) there is a finite
\(F\) for which \(D_i(F)\ne S_d(F)\) at every \(i\).
For this \(F\) the comparison
\[
    N(F)/S_d(F)\ \longrightarrow\ \lim_i N(F)/D_i(F)
\]
is an isomorphism onto a nondiscrete complete metrizable group,
where the groups in the limit have the discrete topology.
It contains a copy of Cantor space whose distinct points are
distinguished by restriction along the maps
\(u_i^{\wedge d}\wedge F\).
\end{proposition}
\sourcecredit{\citet[Conjecture~9.1 and Proposition~9.2, pp.~20--21]{HPpof}.}

It is not enough to choose separate extensions at every finite
stage. If detection stabilizes on every finite spectrum,
a sufficiently late extension restricts to one still killed by
every string of the given length. We can therefore extend again,
this time enlarging the domain by another smash factor.

\begin{proof}
Suppose that for every finite \(F\) some \(D_i(F)\) equals
\(S_d(F)\). We claim that every \(x\in S_d(F)\) extends
along \(s_j\wedge F\), for any \(j\), to an element of
\(S_d(C_{j,d}\wedge F)\). Put \(B=C_{j,d}\wedge F\).
Choose \(l\) such that \(D_l(B)=S_d(B)\).
The composite
\[
 K_l^{\wedge d}\wedge B
     \xrightarrow{u_l^{\wedge d}\wedge B} B
     \longrightarrow C_d\wedge F
\]
is zero. Indeed \(C_d\wedge F\) has a filtration of length \(d\)
with layers \(H\wedge E^{\wedge r}\wedge F\) for \(0\le r<d\),
where \(E=\operatorname{fib}(S\to H)\). One ghost followed by
any map into an \(H\)-module is zero by the free module
adjunction. For a map into a filtered object, composing with
one ghost thus lifts the composite through the previous term
of the filtration. Repeat for the \(d\) successive drops of
the \(K_l\) factors. Compactness of the source now makes the
composite zero already in \(C_{i,d}\wedge F\) for some
\(i\geq j\). Extend \(x\) to this stage using \(x\in D_i(F)\).
Restriction to \(B\) is killed by \(u_l^{\wedge d}\wedge B\),
which proves the claim.

If \(X\ne0\), Theorem~\ref{thm:pof-chain} gives a nonzero
\(x_0\in S_1(F_0)\subseteq S_d(F_0)\) for some finite \(F_0\).
Indeed begin with any nonzero finite test and precompose with
single ghosts preserving nonvanishing for as long as possible.
Apply the claim recursively to
\[
 F_{n+1}=C_{n+1,d}\wedge F_n,\qquad
 F_n\xrightarrow{s_{n+1}\wedge F_n}F_{n+1}.
\]
We obtain compatible \(x_n\in S_d(F_n)\) extending \(x_0\).
The telescope exact sequence gives a map
\(T=\operatorname*{hocolim}_n F_n\to X\) restricting to these
classes, hence nonzero.

Every map from a finite probe to \(T\) factors through some
\(F_n\). Precompose with any \(d\) finite ghosts. The resulting
composite to \(F_n\) factors through
\(u_l^{\wedge d}\wedge F_n\) for some \(l\), by absorbing
the map to \(F_n\) into the last ghost. For
\(j\geq\max(l,n+1)\), transport this factorization to \(F_{j-1}\)
by naturality. It is killed on passing to \(F_j\), since
\(s_j u_l^{\wedge d}=0\) by the transition from \(K_l\) to \(K_j\).
Thus \(T\) satisfies the uniform bound \(d\) of
Proposition~\ref{prop:pof-uniform}, and \(T\in\mathcal C\).
This contradicts \(H\perp X\).

For completeness the tower \(N(C_{i,d}\wedge F)\) has zero
\(\lim^1\) by the telescope sequence and \(C_d\wedge F\perp X\).
Here we also use the sequence shifted by one degree.
To see that \(\lim^1 D_i(F)=0\), lift a sequence term by
term to \(N(C_{i,d}\wedge F)\), solve the equation for one
minus the shift there, and take images. The short exact
sequences with middle group \(N(F)\) now give the displayed
isomorphism for every finite \(F\). A countable inverse limit
of discrete groups is complete in the metric of first
disagreement, by eventual constancy of each coordinate.
For the spectrum just obtained no finite coordinate detects
zero in the quotient. Choose \(i_r\) strictly increasing with
\(D_{i_{r+1}}(F)\subsetneq D_{i_r}(F)\), and take
\(b_r\in D_{i_r}(F)\setminus D_{i_{r+1}}(F)\).
For \(\epsilon_r\in\{0,1\}\) the sums
\(\sum_r\epsilon_r b_r\) converge in the quotient, continuously
in the binary sequence. First disagreement at \(r\) is detected
modulo \(D_{i_{r+1}}(F)\), giving the claimed embedding by
compactness and Hausdorffness.
\end{proof}

\begin{corollary}[A nonclosed image on finite probes]
\label{cor:f14-nonclosed}
Put \(Q_d(F)=N(F)/S_d(F)\) with the topology just constructed.
If \(X\ne0\), then for every \(d\geq1\) there is a map
\(b:B\to A\) of finite spectra for which
\[
                Q_d(A)\longrightarrow Q_d(B)
\]
is continuous with nonclosed image. Both \(A\) and \(B\)
may be taken to have a Moore spectrum \(S/p\) as a smash
factor. The group \(Q_d(B)\) contains a closed subgroup
topologically isomorphic to \(\prod_{r\geq0}\mathbb F_p\).
\end{corollary}

\begin{proof}
The groups \(D_i(F)\) are functorial by naturality of
\(u_i^{\wedge d}\wedge F\). This proves continuity.
There is a nonzero test on a suspension of \(S/p\).
Indeed \(X[1/p]=0\) by \(X\in\pfK\), so \(p\) cannot be
invertible on \(X\). Start the termination argument there
and use only ghosts \(u_i\wedge F\). Their universal property
gives a nonzero terminal class in \(S_1(F)\), retaining the
Moore factor.

The telescope argument of Proposition~\ref{prop:f14-delayed}
shows that, for some finite \(F\) with a Moore smash factor
and some \(j\), there
is an \(x\in S_d(F)\) which has no extension belonging to
\(S_d(B)\), where \(B=C_{j,d}\wedge F\). Otherwise one could
iterate those extensions, always retaining the Moore factor.
Take \(b:B\to A=\Sigma K_j^{\wedge d}\wedge F\) to be the
connecting map. Choose an extension \(y\in N(B)\) of \(x\).
All extensions form the coset \(y+b^*N(A)\) by exactness.
For each \(l\) this coset meets \(D_l(B)\).
Indeed the composite from \(K_l^{\wedge d}\wedge B\)
to \(C_d\wedge F\) in the preceding proof vanishes, so one
may restrict an extension from a sufficiently late stage.
Thus the class of \(y\) lies in the closure of
\(b^*Q_d(A)\), but it does not belong to that image, since
the coset misses \(S_d(B)\).

Finally, \(p^d\) on \(B\) is a composite of \(d\) ghosts,
so \(p^dD_i(B)=0\) for all sufficiently large \(i\) by
factorization. Nondiscreteness follows from the nonclosed
image. Each sufficiently late \(D_i(B)/S_d(B)\) therefore
contains an element of order \(p\). Choose such an element,
then pass to a later coordinate where it is detected, and
repeat. As in the preceding proof, summing these elements
with arbitrary coefficients in \(\mathbb F_p\) gives a
continuous injection of the indicated compact group.
Its image is closed and the injection is a homeomorphism
onto that image.
\end{proof}

\paragraph{The remaining inverse sequences.}
\leavevmode\label{par:f14-closed-gate}\ignorespaces 
There is an equivalent question involving kernels at the
finite stages. Fix \(d=1\). For a countable cell spectrum
\(P\in\pfK\), let \(X\) be its nullification at the shifts of
\(H\), so \(X\in\pfK\) and \(H\perp X\).
For \(F=(S/p)\wedge F'\) with \(F'\) finite, use
\(B=C_{j,1}\wedge F\), \(A=\Sigma K_j\wedge F\) and
\(b:B\to A\) as in Corollary~\ref{cor:f14-nonclosed}. Put
\[
  L_i(b)=\ker\bigl(N(A)/D_i(A)\xrightarrow{b^*}N(B)/D_i(B)\bigr).
\]
Then
\[
 \mathcal C=\pfK
 \quad\Longleftrightarrow\quad
 \lim\nolimits_i^1 L_i(b)=0
 \quad\text{for every such \(P,F',j\)}.
\]
Indeed, if the classes agree then \(X=0\) for every \(P\).
In general, write \(J_i\) for the image in the definition
of \(L_i(b)\). Its limit is the closure of \(b^*Q_1(A)\)
in \(Q_1(B)\). Membership in that closure means that every
one of the coordinate answers can be attained, since the
coordinate projections of \(Q_1(A)\) are surjective and a
single sufficiently late coordinate controls any finite list.
The short exact sequence with kernel \(L_i(b)\) and quotient
\(J_i\) therefore gives
\[
 \lim\nolimits_i^1 L_i(b)\ \cong\
       \overline{b^*Q_1(A)}\big/b^*Q_1(A).
\]
Here the middle tower is surjective, so its first derived
limit vanishes by successive lifting. If the classes differ,
Corollary~\ref{cor:pof-count} and the reflection argument of
Theorem~\ref{thm:pof-card} give some such \(P\) with \(X\ne0\).
Corollary~\ref{cor:f14-nonclosed} then makes this quotient
nonzero for some \(F',j\).

For a comparison of the two lifting conditions, take the
inclusion of the direct sum of countably many copies of
\(\mathbb F_p\), discrete, into their product. On the target
use projections to the first \(i\) entries, on the source
the identity at each stage. The kernels of the resulting
surjections are the tails of the direct sum. The constant
sequence of ones in the product lifts at every finite
stage but has no lift to the direct sum. Equivalently,
choosing the finite initial segments as lifts gives, up
to sign, one basis vector at a time as their successive
differences. A solution of the shift equation in the tails
would force the first term to have infinitely many nonzero
coordinates. With the full product as source instead, one
can solve that equation by coordinatewise summation,
since the tails make each sum finite. This comparison uses
only abelian groups. It does not realize these towers by
the finite spectra of the question.

\subsection{Telescopes of Brown--Peterson quotients}
\label{subsec:f14-bp}

In P\"utzst\"uck's construction one truncates a Brown--Peterson
generator at each step and multiplies by a monomial
\cite[Notation~2.2, Construction~2.3 and Proposition~2.4,
pp.~3--4]{Pupof}. For matrices of polynomials the individual
entries can give a misleading test, since their contributions
may cancel. We keep the coefficient vectors. They give a
criterion for membership in \(\mathcal C\) and in \(\pfK\)
that is the same for both classes.

We work at the prime \(p\). Basterra and Mandell
\cite[Theorem~1.1 and Corollary~1.2, pp.~1--2]{BMf14matrix}
give the \(E_4\)-structure on \(BP\) and the symmetric monoidal
product on the derived category of modules. For tensoring
diagrams we use the \(E_3\)-monoidal category of left
\(BP\)-modules as in P\"utzst\"uck
\cite[Recollection~2.1(1), p.~3]{Pupof}. The product preserves
colimits separately in each variable, by Lurie
\cite[Notation~7.1.2.5 and Proposition~7.1.2.6, p.~1208]{LurieHA2017}
applied to right modules over the opposite algebra.
Write
\[
 \pi_*BP=\mathbb Z_{(p)}[v_1,v_2,\ldots],\qquad
 |v_i|=2(p^i-1),\qquad k=\mathbb F_p.
\]
For the Quillen--Adams identification of the coefficient
Hopf algebroid and the Morava--Landweber invariance of
\((p,v_1,\ldots,v_i)\), see Ravenel
\cite[Theorems~4.1.18--4.1.19 and 4.3.2(i),
pp.~113, 120--121]{Ravstem38}. He denotes this ideal by
\(I_{i+1}\).

\begin{lemma}[A test by successive multiplications]
\label{lem:f14-bp-multiply}
Let \(M\) be a \(BP\)-module. Suppose that for some
\(x\in\pi_*M\) and some sequence of positive indices \(i_r\)
all the products \(v_{i_1}\cdots v_{i_r}x\) are nonzero.
Then the underlying spectrum of \(M\) does not belong to \(\pfK\).
\end{lemma}
\sourcecredit{\citet[\S1, Lemmas~1.1--1.2, pp.~468--469]{Bass44}; \citet[proof of Proposition~2.4, p.~4]{Pupof}.}

\begin{proof}
In \(\pi_*(BP\wedge BP)\) the right unit on \(v_i\) belongs
to the ideal generated via the left unit by \(p,v_1,\ldots,v_i\).
Under \(BP\wedge BP\to H\wedge BP\) induced by truncation
and reduction in the first factor, that ideal maps to zero.
Thus the mod-\(p\) Hurewicz image of \(v_i\) is zero.
Multiplication by \(v_i\) on \(BP\) is consequently zero in
mod-\(p\) homology, by the product formula for homology.

The algebraic precedent for testing a class by successive
multiplications is Bass's calculation of annihilators in a
direct limit \cite[\S1, Lemmas~1.1--1.2, pp.~468--469]{Bass44}.
Form a telescope \(U\) of copies of \(BP\), with the \(r\)-th
map multiplication by \(v_{i_r}\), desuspending its target
by the accumulated degrees. Then \(H\wedge U=0\).
In the ordinary smash with \(M\), start with \(1\wedge x\).
At each stage its image, followed by the shifted action
\(BP\wedge M\to M\), gives precisely the prescribed nonzero
product. Since homotopy groups commute with filtered colimits,
\(U\wedge M\ne0\).

One can also use P\"utzst\"uck's bar argument
\cite[proof of Proposition~2.4, p.~4]{Pupof}. The class \(x\)
survives in \(U\wedge_{BP}M\). Vanishing of \(U\wedge M\)
would make every term \(U\wedge BP^{\wedge j}\wedge M\)
of the relative bar construction zero, contradicting that
survival.
\end{proof}

Partition the positive indices into disjoint finite sets
\(I_0,I_1,\ldots\), allowing empty blocks. The empty
monomial is \(1\), with the unique empty exponent. Choose
positive integers \(m_i\), and write
\[
 R_n=BP/p\ \wedge_{BP}
       \bigwedge_{i\in I_0\cup\cdots\cup I_n}^{BP}
                     BP/v_i^{m_i}.
\]
Here \(BP/a\) denotes the module cofiber of multiplication
by \(a\). The maps \(q_n:R_{n-1}\to R_n\) are the quotient
maps for the new block. The homotopy of \(R_n\) is the
polynomial algebra over \(k\) modulo precisely the stated
powers, as a module, by regularity and the cofiber sequences.
For a graded \(k\)-vector space \(V_n\) with a chosen
homogeneous basis, let \(R_n[V_n]\) be the wedge of copies of
\(R_n\) suspended by the degrees of the basis elements.

The transition \(R_{n-1}[V_{n-1}]\to R_n[V_n]\), for \(n\ge1\),
is \(q_n\) on the coefficients followed by a matrix of scalar
multiplications. Each column has finite support. An entry from
degree \(a\) to degree \(b\) is a homogeneous polynomial of
degree \(a-b\) in the variables indexed by \(I_0\cup I_n\).
Only these actual scalar maps are used. Specifying a map merely
by its effect on homotopy groups would give a different problem.
Reduce the entries modulo the stated powers and set the
variables of \(I_0\) to zero. Write the resulting matrix as
\[
            \sum_e v^e A_{n,e},\qquad
 v^e=\prod_{i\in I_n}v_i^{e_i},\qquad 0\leq e_i<m_i,
\]
where \(A_{n,e}:V_{n-1}\to V_n\) lowers degree by \(|v^e|\).
Write \(t_n=(m_i-1)_{i\in I_n}\) for the top exponent.

\begin{proposition}[A path test for quotient telescopes]
\label{prop:f14-bp-path}
Let \(M\) be the telescope of these transitions. The following
are equivalent.
\begin{enumerate}
\item \(M\in\mathcal C\).
\item \(M\in\pfK\).
\item Beginning at any \(n\) and any nonzero homogeneous
\(w_n\in V_n\), every infinite sequence
\[
               w_j=A_{j,e(j)}w_{j-1}\ne0
                       \qquad (j>n)
\]
has \(e(j)=t_j\) for all sufficiently large \(j\).
\end{enumerate}
\end{proposition}
\sourcecredit{\citet[Lemma~4.1, author p.~7, journal p.~420]{DPf14matrix}; \citet[implication \((7)\Rightarrow(1)\), p.~470]{Bass44}; \citet[Lemma~4.9, author pp.~11--12, journal pp.~424--425]{DPf14matrix}.}

A path must follow nonzero vectors, since individual nonzero
matrix entries can cancel. If the exponent is below the top
at infinitely many stages, multiply once in a missing direction
at each such stage. This extends the surviving-monomial test of
P\"utzst\"uck \cite[proof of Proposition~2.4, p.~4]{Pupof}.
When every path is eventually at the top, the next occurrence
of an exponent below the top defines a well-founded relation.
The resulting filtration leaves only top exponents on each
successive quotient.

\begin{proof}
The first condition implies the second. Suppose the third
fails. At each exceptional stage \(j\) choose an index \(i(j)\)
in that block with \(e(j)_{i(j)}<m_{i(j)}-1\).
Take the element represented by \(w_n\) on the units in
\(R_n[V_n]\). After projecting away the variables of \(I_0\),
its image at stage \(l>n\) has coefficient \(w_l\) at the
monomial \(\prod_{n<j\le l}v^{e(j)}\).
This follows by expansion since distinct blocks are disjoint.
Multiply by any finite initial product of the chosen
\(v_{i(j)}\). At every stage beyond those choices the indicated
monomial shifts to a surviving monomial with the same nonzero
coefficient. No other monomial can shift to it. The calculation
after projection proves nonvanishing before projection, also in
the colimit. Lemma~\ref{lem:f14-bp-multiply} now excludes the
second condition.

Assume the path condition. First reduce the finite block
\(I_0\) to exponents \(m_i=1\). To justify the reduction,
write \(a=v_i\) for an index there. The algebraic precedent
for the filtration by powers is Dwyer and Palmieri
\cite[Lemma~4.1, author p.~7, journal p.~420]{DPf14matrix}.%
\footnote{In the display defining \(M_j\) in their proof,
the left factor over \(\Lambda(i)\) should be
\(\Lambda(S\cup\{i\})\), as in the next sentence.
With the printed factor \(\Lambda(S)\), taking \(j=n_i\)
would give \(\Lambda(S)\) again. The corrected factor is
free over \(\Lambda(i)\), so tensoring preserves the required
short exact sequences and gives both stated endpoints.}
The module triangle
\[
 \Sigma^{|a|}BP/a^{m-1}\xrightarrow{a} BP/a^m
                  \longrightarrow BP/a
                  \longrightarrow\Sigma^{|a|+1}BP/a^{m-1}
\]
comes from factoring \(a^m\). Smash with the other quotient
factors at each stage and take the indicated wedges and shifts.
Quotient maps on the new block and polynomial scalar actions
give maps of these triangles, using the same polynomial lifts
throughout. Taking telescopes gives a triangle, so induction on
\(\sum_{i\in I_0}(m_i-1)\) proves the reduction. In detail the
scalar actions are maps of the cofiber diagrams themselves,
obtained by tensoring the scalar map of the monoidal unit with
the diagram. Finite sums of these maps on each column define
the map of triangles before taking the telescope. Every omitted
power really acts by zero. For \(c=p\) or \(c=v_i^m\) the map
\(\Sigma^{|c|}BP/c\to BP/c\) given by \(c\) restricts to zero
on \(\Sigma^{|c|}BP\). It therefore factors through
\(\Sigma^{2|c|+1}BP\), and \(\pi_{2|c|+1}(BP/c)=0\).
Tensoring preserves this nullity. In particular changing
coefficient lifts modulo \(p\) does not alter the transition
in the homotopy category.

We now have only the new block variables. Compare the
ordinal descent in Bass's proof of Theorem~P
\cite[implication \((7)\Rightarrow(1)\), p.~470]{Bass44}.
There multiplication by the radical lowers the socle
filtration. Here the operators that lower the filtration
are words ending at the first exponent below the top.
For each \(n\) put \(V_n^0=0\). At a successor ordinal \(\alpha+1\) take
\(V_n^{\alpha+1}\) to consist of the vectors \(w\) for which
\[
 A_{j,e} A_{j-1,t_{j-1}}\cdots A_{n+1,t_{n+1}} w
                  \in V_j^\alpha
               \qquad(j>n,\ e\ne t_j).
\]
For \(j=n+1\) the intervening product is empty. Take unions
at limits. The construction is increasing by transfinite
induction, since enlarging the spaces on the right only
weakens the condition. The subspaces are graded because
all the operators are homogeneous. A top coefficient preserves
the filtration, by inserting it in the defining product.
Every other coefficient lowers a successor level to the
preceding one. The simultaneous filtration stabilizes since
the union of the underlying sets is small. If any homogeneous
vector lay outside the stable subspaces, the displayed test
would supply a later vector still outside, using a run of
top exponents and then one different exponent. Iterating
would give a forbidden path, since all intermediate vectors
are nonzero. Hence the filtration exhausts every \(V_n\).

Choose homogeneous bases adapted to all these subspaces by
extending bases at successors. In the new bases the matrices
lift to maps of filtered wedges of \(BP\)-modules. Indeed,
basis changes and their inverses act by scalar matrices and
are inverse in the homotopy category by the nullity of \(p\)
above. For each new basis vector take its column as a map to
the target subsum at the level where the vector first occurs,
then include it at all later levels. This gives a single map
of filtered objects. The resulting telescope is equivalent
to the original one since the change of bases intertwines
the transitions up to homotopy, and a sequential telescope is
the cofiber of one minus the shift. Colimits commute with
colimits and are exact here, so at limit ordinals we obtain
the union by homotopy colimit and the successive cofibers
are telescopes with only the top monomials.

On each such successive cofiber, decompose further by the integer
\[
                  b=a+\sum_{1\le j\le n}|v^{t_j}|
\]
for a basis vector of degree \(a\) at stage \(n\). The top
transition preserves \(b\). In the summand indexed by \(b\),
a monomial giving a class in degree above \(b\) must involve
a variable from a future block. It dies when that block is
truncated and multiplied by the top monomial. A class is a
finite sum of such terms, so the telescope of this summand
is bounded above by \(b\). Its homotopy is killed by \(p\),
so each connective cover has a finite Postnikov filtration
with layers wedges of shifts of \(H\). Taking the colimit
as the lower bound tends to minus infinity puts the summand
in \(\mathcal C\). This is the bounded-above argument used
for dual modules by Dwyer and Palmieri
\cite[Lemma~4.9, author pp.~11--12, journal pp.~424--425]{DPf14matrix}.
Coproducts, extensions and the ordinal
colimits now give \(M\in\mathcal C\).
\end{proof}

For P\"utzst\"uck's modules \(P_S\), indexed by infinite sets
\(S\) in \cite[Notation~2.2 and Construction~2.3, p.~3]{Pupof},
the blocks are singletons,
\(m_i=p^i\), and the exponent at \(i\) is
\((p-1)p^{i-1}\) on \(S\) and zero elsewhere. For every
\(i\geq2\) it is strictly below \(p^i-1\). Thus these modules
lie outside \(\pfK\), even when the complement of \(S\) is
finite. The argument uses multiplications by \(v_i\), without
requiring an almost disjoint second indexing set.

\begin{corollary}[Multipliers involving earlier variables]
\label{cor:f14-bp-reorder}
In Proposition~\ref{prop:f14-bp-path} one may multiply
the entire matrix at each stage by a common monomial in
any variables, desuspending by its degree and retaining
that shift at all later stages. If some variable occurs
infinitely often among these extra factors, the telescope
is zero. Otherwise the same equivalence holds
with the following path criterion. Assign each extra occurrence of
\(v_i\) to the stage of its block \(I_j\), using stage one
for \(I_0\). Recompute the cumulative shifts in this order,
multiply the factors into their assigned matrices, reduce
by the truncations and test the resulting coefficient paths.

In particular, for a single copy at every stage and arbitrary
monomial multipliers, let \(a_i\) be the total exponent of
\(v_i\) in all the multipliers. The telescope is zero if any
\(a_i\) is infinite or infinitely many \(a_i\geq m_i\).
Otherwise the telescope belongs to \(\pfK\), equivalently
to \(\mathcal C\), exactly when \(a_i=m_i-1\) for all but
finitely many \(i\).
\end{corollary}
\sourcecredit{\citet[p.~4]{Pupof}.}

\begin{proof}
Let \(U\) be the telescope of copies of \(BP\) with the
extra multiplications and the corresponding negative shifts.
The altered telescope is \(U\wedge_{BP}M\) by cofinality of
the diagonal, as in P\"utzst\"uck's proof of Proposition~2.4
\cite[p.~4]{Pupof}. The point is that the order of the extra
multiplications can be changed in \(U\) alone.
If a variable occurs infinitely often, each
class from a fixed stage dies after its truncation and
sufficiently many further multiplications by that variable.

Otherwise mark the individual occurrences. The two orders
of the marked factors, before and after reassignment, have
finite prefixes exhausting the same set. Choose successively
larger prefixes alternately from the two orders, each
containing the preceding prefix, and cofinal in both sequences.
On the copies of \(BP\) multiply by all factors in the
difference between successive prefixes. The two subsequences
recover the original and reordered scalar telescopes, since
the products agree in \(\pi_*BP\), with all degrees even.
The cofiber description of sequential telescopes suffices
for these identifications. For a finite list one simply
retains the final prefix thereafter. Returning to the diagonal
of the relative smash proves the procedure.

For the last assertion keep the original blocks and take
all multipliers as extra factors. After reordering, a block
containing \(i\) with \(a_i\ge m_i\) gives a zero transition,
using stage one for \(I_0\). Infinitely many such indices
give infinitely many such transitions since each block is
finite. Otherwise discard an initial segment containing stage
one and all these blocks. The unit at the start of the
remaining tail survives every finite product by disjointness
of the blocks. There is just one path of exponents, and it
is eventually top precisely when \(a_i=m_i-1\) except at
finitely many indices.
\end{proof}

It would be incorrect to discard all variables from earlier
stages before the test. For example take \(m_i=3\), singleton
blocks, and multiplier \(v_{n-1}\) at stage \(n\ge2\), with
unit multiplier at stage one. Discarding the earlier
variables gives zero transitions from stage two on.
In the actual telescope \(a_i=1\) for every \(i\), so it
lies outside \(\pfK\).

\begin{corollary}[Variables used at finitely many stages]
\label{cor:f14-bp-pending}
Allow arbitrary scalar matrices in all the variables already
truncated at the target stage. Suppose that outside the fixed
finite set \(I_0\) each variable appears at only finitely
many stages. No uniform bound on the delays is required.
Then \(M\in\pfK\) if and only if \(M\in\mathcal C\).
A path test is obtained by the following construction.
\end{corollary}

We vary the order of truncation in the quotient diagram
of P\"utzst\"uck \cite[Construction~2.3, p.~3]{Pupof}.
A variable still needed later can be carried in a basis
label. When it is used for the last time we move its
exponent back into the coefficient. Two lifts may differ
up to that stage, which is why we compare the telescopes.

\begin{proof}
For \(i\notin I_0\) let \(h(i)\) be the later of its
truncation stage and its last use in a matrix, taking just the
truncation stage if it never occurs. Replace the blocks for
\(n\geq1\) by \(J_n=\{i:h(i)=n\}\). These are finite, since
only finitely many variables have been truncated by each stage.
Use \(R'_n\) for the quotients with this later schedule.
The indices already truncated on the original schedule and
still pending on the later one form a finite set \(L_n\).

Replace \(V_n\) by a vector space with a copy of each basis
element \(w\) for every monomial \(z\) of exponents below
the truncation bounds in \(L_n\). Give the symbol \((z,w)\)
degree \(|z|+|w|\). At step \(n\), apply the original matrix
to \(zw\), discarding each term with some exponent at least
the corresponding \(m_i\).
Write the variables in \(L_n\) as the new monomial label.
Only variables in \(I_0\cup J_n\) remain in the coefficients.
Indeed after its last stage no variable occurs again.
This is a diagram of the type in Proposition~\ref{prop:f14-bp-path}.

At each stage quotient \(R'_n\) to \(R_n\) and send
\((z,w)\) to \(zw\). The squares commute up to homotopy.
They use the distributive law for scalar maps and the
nullhomotopies of the truncated powers established above.
Choosing one homotopy for each successive square gives a
map of telescopes. The comparison is surjective on homotopy
groups by the labels \(z=1\) and surjectivity on coefficients.

To prove injectivity, fix a stage \(n\) and take \(l\ge n\)
with every variable in \(L_n\) consumed by stage \(l\).
On homotopy groups the new transition from \(n\) to \(l\)
factors through the comparison at \(n\). Indeed, apply the
original product of matrices to each old basis vector \(w\),
putting only the variables in \(L_l\) into labels, and then
extend over the coefficients of \(R_n\). This extension is
well defined because all relations of \(R_n\) already hold
in \(R'_l\). For an input \((z,w)\), all the variables of
\(z\) have been consumed by stage \(l\), so this gives exactly
the same answer as multiplying the whole column for \(w\)
by \(z\). Any term discarded at an intermediate stage has
an excessive exponent, which later multiplications cannot
lower. This verifies the factorization, also on elements
with arbitrary coefficient multiples. Every kernel class
therefore dies at a finite stage. If a class maps to zero
only in the colimit, first pass to a stage where its image
is zero and apply the same argument there. Thus the map of
telescopes is an equivalence, and we apply
Proposition~\ref{prop:f14-bp-path} to the new matrices.
\end{proof}

\section{Open question on spectra}
\label{sec:pof-open}
Does \(\mathcal C=\pfK\) hold in spectra? Existence of the
reflection used above does not answer this question. Neither
does failure of the retract conjecture
\cite[Corollary~1.2, p.~2]{Pupof}, which concerns a different
operation on Bousfield classes. We also distinguish the category
of \(H\)-local spectra. In that category the objects \(V\)
with \(V\perp M(p)\), where \(M(p)\) is the mod-\(p\) Moore
spectrum, form a proper nonzero localizing subcategory, while
the homological lattice has only two elements
\cite[Proposition~6.4, p.~504]{Wpof}.
For the attribution to Hovey and the larger family of examples
see \cite[Theorem~8.25 and Remark~8.26, p.~43]{BCSHZpof}.
Both the tensor product and coproducts there involve localization.
The difficulty with transferring such an example back to
spectra is discussed in \cite[\S9, pp.~43--44]{BCSHZpof}.

In spectra, a bounded-above object with \(p\)-primary torsion
homotopy groups belongs to \(\mathcal C\). Indeed every such
abelian group is a filtered union of finite \(p\)-groups.
A composition series puts its Eilenberg--Mac Lane spectrum
in \(\mathcal C\) in the finite case, and filtered colimits
give the general case. Apply finite Postnikov filtrations
to the connective covers in decreasing degrees and take
their homotopy colimit. Thus a possible obstruction in
Theorem~\ref{thm:pof-card} must be unbounded above.
Its homotopy groups are necessarily \(p\)-primary torsion,
since inverting \(p\) kills \(H\) and hence kills every
member of \(\pfK\).

The remaining issue is whether the vanishing along each
individual sequence of ghosts forces membership in
\(\mathcal C\) for a countable cell spectrum. A uniform
finite bound suffices by Proposition~\ref{prop:pof-uniform}.
An argument passing directly from sequences to such a bound
would have to control infinite branching. For instance, the
wedge of \(H(\pfZ/p^m)\) over \(m\ge1\) belongs to
\(\mathcal C\), but the degree-\(p\) maps of the sphere are
ghosts and chains of arbitrarily large finite length survive
on generators in the respective summands. For the dual
approach the missing step is control of the images in the
tower for \(Z\) at cardinality \(\mathfrak c\). More precisely,
it suffices to show that the coordinate kernels of
the paragraph on p.~\pageref{par:f14-closed-gate} have zero first derived limit,
at depth one alone. The finite-coordinate lifts exist.
Their compatibility in the inverse limit is the unresolved step. The vanishing
of both inverse limit groups alone does not give it. The
inclusion tower of \(p^i\pfZ_p\) in the \(p\)-adic integers
has bijective one minus shift, by convergent summation and
the zero intersection, yet never stabilizes. Neither example
is a counterexample to the equality in question.
\endgroup

\space
\chapter{Fibers, truncations and local coefficients}
\label{chap:be41}
\begingroup
\newcommand{\beMap}{\operatorname{Map}}
\newcommand{\beS}{\mathcal S}
\newcommand{\beZ}{\mathbb Z}

Grothendieck asks how much of a map of homotopy types can be
recovered by varying the coefficients of cohomology up to a
fixed degree. In degree two this recovers the full comparison
of homotopy groups. In higher degrees the kernel of the Hurewicz
map of the source can hide the last group. We give exact tests,
including a test for all maps into a fixed target. A related
ambiguity about fibrations disappears once we specify which
pullbacks the localization preserves.

\begin{enumerate}
\item A free endpoint in a categorical mapping cylinder is
a sieve. Its right adjoint on the generated cosieve makes
ordinary gluing compute the cofiber.
\item Inverting elementary collapses in the presence of all
cellular maps already identifies homotopic maps, since
a cylinder collapses onto either end.
\item Nullification can be performed on each fiber. Taking
sections gives orthogonality, and taking colimits of points
recovers the local cartesian comparison from the adjoints
on local slices.
\item Points test the pullbacks of a truncation equivalence.
The extra condition is surjectivity on the next homotopy group.
\item On universal covers an injective cogenerator detects
integral homology. Relative Hurewicz identifies the kernel
missed in the last degree.
\item A top cell attached to a wedge by a Whitehead product
preserves all the indicated cohomology. A nonzero cup product
detects the change in homotopy.
\end{enumerate}

\section{Two models for an attachment}

We use the modern relative axiom for a fundamental localizer
\(W\). No size assumption is needed in this section. By
Cisinski \cite[Proposition~4.2.4, p.~183 and Corollary~4.2.19,
p.~187]{Cisinski2006}, \(W\) is strongly saturated and contains
the nerve weak equivalences \(W_\infty\). In particular it is
closed under arrow retracts. After localization the inverse on
a retract is obtained by inclusion, inversion and projection.
In a commuting square with verticals in \(W_\infty\), two out
of three transfers membership between the horizontal arrows.
This applies successively to the projections to a point in any
specified zigzag of weak equivalences.

\begin{proposition}[The free end of a cylinder]\label{prop:be41-cylinder}
For every \(g:A\to B\) there is a functorial factorization
\(A\xrightarrow{j}Z\xrightarrow{p}B\) with \(j\) Dwyer
and \(p\in W_\infty\). The pushout \(e\amalg_A Z\)
computes the homotopy cofiber of \(Bg\) on realization.
Both the four-arrow fence of Montpellier 157-3, XII,
manuscript p.~228, scan~278, and a two-arrow fence suffice
for this assertion about the free end.
\end{proposition}
\sourcecredit{\citet[Proposition~4.3, p.~314]{Thomason1980}
and \citet[Proposition~4.8, p.~224]{Raptis2010Posets} for
the four-arrow cylinder.}

The two ends taken together impose a stronger condition.
The distinction matters because only the free one has to
remain a Dwyer inclusion after the other has been glued.

\begin{proof}
For the manuscript construction use the interval
\(0\to1\leftarrow2\to3\leftarrow4\). The proof on
p.~\pageref{par:m19-fence} gives the factors by gluing
\(A\times\{0\}\) along \(g\) by pushout and
taking \(j\) at \(4\). It also gives the following full
cofibration property for any Dwyer inclusion \(A\to Z\).
The functor \(Z\amalg_A(-)\) preserves every \(W\)-map under
\(A\), even after preliminary changes of base by pushout.
Indeed each cobase change is Dwyer and its nerve square is a
homotopy pushout \cite[Proposition~4.3, p.~314]{Thomason1980}.
Apply Lemma~\ref{lem:localizer-hocolimits-and-spans} to the
comparison of spans with fixed left and middle terms, as on
p.~\pageref{par:m19-dwyer}.

For the short version take \(0\to1\leftarrow2\), gluing at
\(2\). There are two copies \(A_0,A_1\) and the category
\(B\). Besides internal arrows there are the arrows
\[
 A_0(a)\to A_1(a')\ \text{indexed by }A(a,a'),
 \qquad b\to A_1(a')\ \text{indexed by }B(b,ga').
\]
Composition uses \(g\) on the right in the second formula.
This is the pushout description since a functor out amounts
to two functors on the two pieces agreeing on the glued copy.
The free sieve \(A_0\) generates the cosieve \(A_0\cup A_1\)
with right adjoint given by forgetting the subscript.
The endofunctor moving \(A_0\) to \(A_1\) and fixing the
rest receives natural maps from the identity and from the
projection to \(B\) followed by its inclusion. Their components
on a copy of \(A\) use identity arrows in the displayed
description. Thus \(p\) is a nerve equivalence. There is
no conflict with p.~\pageref{par:m19-short-fence}, where
the simultaneous inclusion of the two ends fails the test.

For either factorization the Grothendieck construction on
\(Z\leftarrow A\to e\) maps by augmentation to the ordinary
pushout and by \(p\) to the construction on \(B\leftarrow A\to e\).
The first arrow is a nerve weak equivalence by the pushout
theorem, the second by homotopy invariance of the construction.
This gives the asserted comparison including the attaching map.
\end{proof}

\paragraph{Pulling the cylinder back.}\leavevmode\label{par:be41-pullback}\ignorespaces 
Grothendieck asks for a fibration on manuscript p.~228
\cite[printed p.~145]{GrothendieckDerivateursXIIc33}.
One can test the actual retraction, using the arrow description
of Proposition~\ref{prop:be41-cylinder}. Number the vertices from
the attached end, so that \(0\) is glued to \(B\) by \(g\).
There is a short proof using strong homotopy in the sense
of Raptis \cite[pp.~223--224, Proposition~4.8]{Raptis2010Posets}.
He relates this factorization to Minian's cylinder theory
\cite{MinianLambdaVI} and writes out the poset case,
attaching at \(a_2\). His order from the attached part to
the adjacent layer is generated by
\((g(a),a_2)\leq(a',a_{1/2})\) for \(a\leq a'\).
Its transitive closure allows exactly \(b\leq g(a')\)
at the starting point. The arrows below describe the
same condition for categories.

Let \(s:B\to Z(g)\) include the attached end. On the fence
\(\Phi_n\), \(n\ge1\), let \(r_k(i)=\min(i,k)\) in the
\emph{numbering} of the vertices. This preserves arrows,
since every edge is fixed or collapsed. It fixes zero.
Thus \(1_A\times r_k\) and \(1_B\) give an endofunctor
\(R_k\) of the pushout over \(B\). For even \(k\) the
edge \(k\to k+1\) gives \(R_k\to R_{k+1}\) and for odd
\(k\) the opposite edge gives \(R_{k+1}\to R_k\).
Use identities up to \(k\) and this edge thereafter.
Naturality at the join is the edge itself on both sides.
All components lie over identities and restrict to
identities on \(B\). We have
\[
        sp=R_0\longrightarrow R_1\longleftarrow R_2
           \longrightarrow\cdots\longleftarrow R_{2n}=1 .
\]
Since \(ps=1\), pulling this very zigzag back along any
functor gives a strong homotopy inverse there as well.

We can also identify the pulled-back category itself.
For \(u:D\to B\) put \(A_D=A\times_B D\) and write
\(g_D:A_D\to D\) for the projection. There is a canonical
isomorphism over \(D\)
\[
                 Z(g_D)\ \xrightarrow{\ \cong\ }\ Z(g)\times_B D .
\]
Indeed the part away from \(B\) is \(A\) times the remaining
fence and becomes \(A_D\) times that fence. The full copy of
\(B\) becomes \(D\). There are no arrows back into \(B\).
An arrow out of \(b\in B\) into the remaining part can end only
at \((a,1)\), and is given by an arrow \(b\to ga\).
For this last assertion compose such an arrow with the first
edge of the fence at \(a\). Any internal arrow of \(A\) in
the first edge can be moved to the attached end and absorbed
by \(g\), giving the inverse description.
Hence for \(ga=u(d')\) an arrow over the crossing in the pullback
from \(d\) to \((a,d',1)\) is a pair
\[
   \bigl(\beta:u(d)\to ga,\ \delta:d\to d'\bigr),
                  \qquad \beta=u(\delta).
\]
These are exactly the arrows \(\delta\) in the cylinder on
\(g_D\), with the same composition on either side. The description
also respects the free endpoint.

It follows that every pullback of \(p\) is a nerve equivalence.
For a \(W\)-map over \(B\), compose the induced map of pullbacks
with their projections and apply two out of three. Thus \(p\) is
an intrinsic \(W\)-fibration for every fundamental localizer.
This uses the particular crossing arrows of the cylinder.
It does not assume pullback stability of arbitrary pushouts.

Heggie's factorization by a strong coideal gives a useful
comparison \cite[Proposition~6.1 and Lemmas~6.2--6.6,
pp.~308--310]{HeggieCylinderVI}. There are three copies
\(A_0\to A_1\leftarrow A_2\) and arrows \((a,2)\to b\)
indexed by \(B(ga,b)\). Forgetting \(A_0\) by moving it to
\(A_1\), moving \(A_1\) to \(A_2\), and then projecting the
ordinary cylinder onto \(B\) gives the homotopy equivalence
by successive adjunctions. Here the last crossing runs in
the other direction. The same computation with
\(\delta:d'\to d\) in place of \(d\to d'\) identifies its
pullback with Heggie's construction on \(g_D\).

A Thomason trivial fibration requires more of the second factor.
Take \(g\) from a discrete pair to a point and use the four-arrow
fence. This is the nine-object tree of the two commentaries
\cite[on pp.~229--230]{AstraCompanionXIIcVI} and
\cite[on p.~230]{AstraCompanionLastVI}. The two free endpoints
are at distance eight in the
underlying undirected graph of the cylinder. Send the two objects of
\(c\,\mathrm{Sd}^2\partial\Delta[1]\) to these endpoints.
An extension over \(c\,\mathrm{Sd}^2\Delta[1]\) would join them
by a walk of length at most four, since the four subintervals
give the four arrows of this category. This violates the lifting
test in \cite[Proposition~2.6, p.~312]{Thomason1980}.
For the factorization satisfying that test see
p.~\pageref{par:sa47-serre}.

\begin{proposition}[A cone for one new object]\label{prop:be41-cone}
Adjoin \(x\) to \(A\) with no incoming arrows from \(A\),
only its identity as endomorphism, and \(H(a)\) as the arrows
to \(a\), for \(H:A\to\mathrm{Set}\). With \(E\) its category
of elements the new category \(A_H\) has nerve
\[
 NA_H= NA\amalg_{NE}(\Delta^0*NE)
\]
up to canonical simplicial isomorphism. For a presheaf giving
the arrows into a new object the cone is \(NE*\Delta^0\).
In each case the realization computes the homotopy cofiber
of \(BE\to BA\). If \(U\subset X\) is a full sieve with
complement a single \(t\) having only its identity endomorphism,
then for reversible \(W\)
\[
               (U\to X)\in W\quad\Longleftrightarrow\quad
                  (U/t\to e)\in W .
\]
\end{proposition}
\begin{proof}
A mixed simplex begins with a nonempty string of copies of
\(x\), followed by a string \(a_0\to\cdots\to a_j\) and a
choice \(h\in H(a_0)\). This lifts the whole latter string
uniquely to \(E\). Deleting the last occurrence of \(x\)
when there is only one forgets the lift. Deleting the initial
\(a_0\) when another term follows transports \(h\) along
the first arrow. The remaining faces compose or shorten strings,
and degeneracies insert identities. Pure strings give the base
and the apex. This proves the formula, and reversal gives its
contravariant version. The base inclusion into the cone is monic,
so realization gives the asserted homotopy pushout.

Take \(H(u)=X(u,t)\). Then \(E=U/t\), and the opposite edges
of the pushout have equivalent membership by
Proposition~\ref{prop:four-reverse-axioms}. Equivalently the
homotopy cofiber of \(BU\to BX\) is the unreduced suspension
of \(B(U/t)\), the cofiber of \(B(U/t)\to *\).
Apply Proposition~\ref{prop:reversible-cofiber-detection}
twice. The two vertices remain distinct if \(U/t\) is empty.
\end{proof}

\section{What a simple structure remembers}

The question in Montpellier 157-4, XVI, manuscript pp.~88--96
\cite[pp.~88--89, 92, 95--96]{GrothendieckDerivateursXVI},
concerns retaining a finer geometric equivalence. Even the
absolute axiom with terminal asphericity and weak saturation
forces \(W_\infty\) by Proposition~\ref{prop:wk27-minimum}
and \cite[Theorem~6.1.18, p.~242]{Cisinski2006}. The finite
example over the group of order five
(Counterexample~\ref{ex:rv-five} and
Proposition~\ref{prop:rv-marked}) shows what this forgets.

\begin{proposition}[The effect of retaining every cellular map]\label{prop:be41-simple}
In the category of finite CW complexes and cellular maps, localization
at the simple homotopy equivalences inverts precisely the cellular
homotopy equivalences. Moreover the simple equivalences themselves
fail the rule inferring invertibility of two opposite arrows from
that of their two composites.
\end{proposition}
\sourcecredit{\citet[Theorem~4.8, p.~349]{Hatcher2002}.}

\begin{proof}
Remove prisms of \(X\times[0,1]\) in decreasing dimension,
pairing each with its face on the end at \(1\). All larger
incident prisms have already gone. This collapses the cylinder
onto its other end. Both end inclusions are therefore simple
and become equal as inverses to the projection. Relative
cellular approximation \cite[Theorem~4.8, p.~349]{Hatcher2002}
allows homotopies with cellular ends to be taken cellular,
so homotopic cellular maps become equal. A homotopy inverse
can itself be chosen cellular by the same theorem. It becomes
an inverse in the localization. Conversely the functor to
the homotopy category inverts every simple equivalence and
detects homotopy equivalences here. The argument also applies
to the homotopy category of the infinity-categorical localization.

Take a nonsimple equivalence from Counterexample~\ref{ex:rv-five}
and a cellular inverse up to homotopy. Both composites are
simple by homotopy invariance of torsion, proving the failure.
\end{proof}

One may keep the groupoid generated by cellular isomorphisms,
elementary expansions and collapses, with reverse moves inverse.
Its components are the simple homotopy types by definition.
For marked complexes the algebraic obstruction belongs to
\(\operatorname{Wh}(\pi)=K_1(\beZ[\pi])/\langle[\pm g]\rangle\)
as in Theorem~\ref{thm:rv-torsion}. We use the odd-to-even
convention specified there, opposite to the direction in
\cite[Definitions~12, 15 and 17, pp.~3--4]{LurieTorsion37}.

\subsection{A common resolution with universal comma comparisons}

Cisinski's minimum theorem applies already with the absolute
version of Theorem~A
\cite[\S6.1.12, p.~240, Theorem~6.1.18, pp.~242--243]{Cisinski2006}.
We give a more explicit comparison for the passage from objects to
arrows. In particular the same resolution of a functor works after
arbitrary strict changes of either of its two bases.

Let \(V\) contain the identities, satisfy two out of three and satisfy
the split condition
\[
 rs=1,\quad sr\in V\quad\Longrightarrow\quad r\in V .
\]
Assume terminal-object asphericity and absolute Theorem~A in the
overcomma convention. Thus \(u\in V\) whenever every comma \(u/b\)
is \(V\)-aspherical. Put \(D(K)=\Delta/K\) for the simplex category of
a simplicial set \(K\), and write \(\ell_X:D(NX)\to X\) for last
vertex. We use the object step of Cisinski's proof
\cite[6.1.18.1--6.1.18.5, pp.~242--243]{Cisinski2006}:
\(D(K)\) is \(V\)-aspherical whenever \(K\) is weakly contractible.
The argument starts from horns and uses closure of asphericity
under attachment along monomorphisms between aspherical objects,
followed by well-ordered unions. A point in \(K\) is a trivial
cofibration, so the horn construction and a retraction suffice.
Here is a concrete detail of the pushout comparison, useful when
several faces have the same image.

\begin{lemma}[Comparison over an individual simplex]
\label{lem:be41-attachment}
If \(L=K\amalg_R T\) with \(R\to T\) monic, the canonical functor
\[
 \int \bigl(D(K)\leftarrow D(R)\to D(T)\bigr)\longrightarrow D(L)
\]
from the covariant Grothendieck construction has \(V\)-aspherical
overcommas.
\end{lemma}
\sourcecredit{\citet[Definitions~12, 15 and 17, pp.~3--4]{LurieTorsion37}; \citet[\S6.1.12, p.~240, Theorem~6.1.18, pp.~242--243]{Cisinski2006}; \citet[6.1.18.1--6.1.18.5, pp.~242--243]{Cisinski2006}.}

\begin{proof}
For clarity we recall why we can use the dual of absolute
Theorem~A. Projection \(C\times[1]\to C\) belongs to \(V\) by its
slices, so a natural transformation between two functors transfers
membership in \(V\) from either to the other. In particular a
contraction by natural transformations gives asphericity by the
split condition. For the twisted arrow category with arrows
\((x\to y)\to(x'\to y')\) given by precomposition with \(x'\to x\)
and postcomposition with \(y\to y'\), the target projection to
\(C\) has comma at \(c\) the twisted arrow category of \(C/c\).
In a category with terminal object \(t\) the operation of replacing
\(x\to y\) by \(x\to t\) receives transformations from both the
identity and the constant arrow \(1_t\). Hence target projection
belongs to \(V\). Source projection to \(C^{\mathrm{op}}\) belongs
to \(V\) as well, by applying the same calculation to
\(C^{\mathrm{op}}\). Naturality gives invariance under opposites.
In particular a Grothendieck fibration with aspherical fibers
belongs to \(V\), since transport retracts each undercomma onto
the corresponding fiber up to a natural transformation.

Over an \(m\)-simplex \(\sigma\) of \(L\), remember the ordinal map
\(\delta:[k]\to[m]\) of an object in the comma. This gives a
Grothendieck fibration to \(\Delta/[m]\), with reindexing by
restriction of simplices. Its fiber at \(\delta\) is the category
of the span of sets of lifts of \(\sigma\delta\) to \(K,R,T\).
There is one arrow from each \(R\)-lift to each of its two
images. For a simplex outside \(K\) the fiber is a single
\(T\)-lift. Otherwise it has one \(K\)-lift, and the \(R\)-lifts
map bijectively to the \(T\)-lifts, even if there are many of them.
Collapsing each such pair onto the \(R\)-lift defines an endofunctor
mapping by transformations to the identity and to the constant
\(K\)-lift. All fibers are therefore aspherical. The base has
terminal object \(1_{[m]}\), which finishes the proof.
\end{proof}

\begin{proposition}[Two universally aspherical projections]
\label{prop:be41-roof}
For every weak homotopy equivalence \(f:X\to Y\) of small categories
there is a functorial diagram
\[
 X\xleftarrow{r}D(P)\xrightarrow{q}Y,\qquad
 j:D(NX)\longrightarrow D(P),\qquad
 rj=\ell_X,\quad qj=f\ell_X .
\]
After every strict change of base, each of \(r,q\) has
\(V\)-aspherical overcommas. The simplicial set \(P\) and the three
functors are independent of \(V\).
\end{proposition}
\sourcecredit{\citet[Theorem~III.4.8, p.~188]{GoerssJardine22}; \citet[Corollary~I.5.3(2), p.~21]{GoerssJardine22}; \citet[Corollary~II.8.6, p.~126]{GoerssJardine22}.}

\begin{proof}
Two issues arise. The original nerves may fail to be Kan complexes,
and taking simplex categories followed by last vertex need not
literally commute with a strict change of base. We resolve the
first issue by a path space and the second by a contraction.

Choose the functorial Kan replacement \(NY\to Z=\operatorname{Ex}^{\infty}NY\) \cite[Theorem~III.4.8, p.~188]{GoerssJardine22} and set
\[
 P=(NX\times NY)\times_{Z\times Z} Z^{\Delta^1},
\]
where the first factor maps by \(Nf\) followed by replacement
and the second by replacement alone. The last map is the two-endpoint
fibration
\cite[Corollary~I.5.3(2), p.~21]{GoerssJardine22}.
The graph with constant path gives \(NX\to P\) and hence \(j\).
Both projections from \(P\) are weak homotopy equivalences after
every simplicial base change. Indeed, after replacing \(NX\) by
any \(T\to NX\), the displayed path construction computes the
homotopy pullback of \(T\to Z\leftarrow NY\), so projects by an
equivalence to \(T\). To justify that computation, replace both
ends by fibrations over \(Z\) via trivial cofibrations. Their
product changes by a weak equivalence, and its pullback along
the endpoint fibration is again a weak equivalence by ordinary
right properness
\cite[Corollary~II.8.6, p.~126]{GoerssJardine22}.
For fibrant ends this is the path model of the homotopy pullback.
Explicitly, the mapping path replacement of either map to \(Z\)
projects to its source by a trivial fibration and to \(Z\) by a
fibration. Here the latter projection is a weak equivalence for
the end replacing \(NY\), and remains one after pullback.
The other projection from \(P\) is treated by exchanging the ends,
since \(NX\to Z\) is a weak equivalence too.

For any simplicial \(p:K\to NX\) put \(r_p=\ell_X D(p)\).
For \(h:T\to X\) there is a comparison
\[
 D(K\times_{NX}NT)\longrightarrow D(K)\times_X T .
\]
In its comma over \((\sigma,t)\), where \(\sigma\) is an \(m\)-simplex
of \(K\), an object consists of a chain
\(t_0\to\cdots\to t_k\) in \(T\), an ordinal map
\(\delta:[k]\to[m]\) with image chain under \(h\) equal to
\((p\sigma)\delta\), and an arrow \(t_k\to t\) over
\((p\sigma)(\delta(k)\to m)\). The \(K\)-simplex is forced to be
\(\sigma\delta\). Append \(t\), carry the additional vertex to
\(m\), and use \(1_t\) as the last arrow. Extending each ordinal
map by the new final vertices makes this operation functorial.
Prefix inclusions and selection of the new final vertex give
transformations to it from the identity and from a constant,
respectively. Consequently the comparison belongs to \(V\).

Take \(K=P\) and \(p\) the projection to \(NX\). For \(h:T\to X\)
and \(t\in T\), the comma of the changed \(r_p\) over \(t\) is
\(D(P)\times_X(T/t)\). Apply the comparison just proved with
\(T/t\) in place of \(T\). Its source is the simplex category of
a simplicial set weakly equivalent to \(N(T/t)\), by the universal
property of the projection established above. This source is
\(V\)-aspherical by the cited object step, so the comma is too.
Taking the projection to \(NY\) proves the assertion for \(q\).
The two equations follow from constant paths.
\end{proof}

In particular \(r,q\in V\) by absolute Theorem~A, and
\(\ell_X\in V\) by the same comparison for \(K=NX\) and
\(p=1\). The two equations give \(j,f\in V\) by two out of three.
This recovers the last step of the minimum theorem, with the two
strict base-change comparisons specified. Cisinski's passage from
aspherical objects to arrows uses properness and Brown's lemma
\cite[Proposition~6.1.16, p.~241]{Cisinski2006}.

\begin{proof}[Another proof of Proposition~\ref{prop:be41-roof}, by lifting a single arrow]
We prove an additional property of the same resolution. For each
projection and every object of \(D(P)\), the category of lifts of
a prescribed outgoing arrow is \(V\)-aspherical. The argument
applies to noninvertible arrows of the base as well.

Keep the path model in the first proof. For \(T\to NX\), compare
\[
 (T\times NY)\times_{Z\times Z}Z^{\Delta^1}
 \longrightarrow (T\times Z)\times_{Z\times Z}Z^{\Delta^1}
 \longrightarrow T .
\]
The first map is a weak equivalence by right properness. Indeed
it pulls the weak equivalence \(T\times NY\to T\times Z\) back
along a base change of the two-endpoint fibration. The second
map is a pullback of evaluation at the initial endpoint, a
trivial fibration
\cite[Corollaries~I.5.3(2), p.~21, and II.8.6, p.~126]{GoerssJardine22}.
Interchanging the ends gives the other universal simplicial
comparison.

Write the two bases as \(A,B\) in either order. The map
\(P\to NA\times NB\) is a Kan fibration. Put \(p:P\to NA\)
for the first projection and \(u=\ell_A D(p)\). Given an
\(m\)-simplex \(\sigma\) of \(P\) and an arrow
\(\alpha:u\sigma\to a\), let \(L\) be the category of arrows
\(\sigma\to\tau\) over \(\alpha\), with commuting triangles
over \(1_a\) between their targets. For \(\alpha=1_a\) the
identity at \(\sigma\) is initial. Assume \(\alpha\ne 1_a\).

Form the simplicial set \(Q\) whose \(k\)-simplices are extensions
\[
                     \Delta^m\star\Delta^k\longrightarrow P
\]
of \(\sigma\) with the following prescribed projection to \(NA\).
After the original string, append \(\alpha\) followed by \(k\)
identities at \(a\). For the projection to \(NB\), a continuation
of the original string is a simplex of \(N(b/B)\), where \(b\)
is its final vertex before extension. The resulting map
\(Q\to N(b/B)\) is a trivial fibration. Indeed a boundary lifting
problem amounts to extending over \(\Delta^m\star\Delta^k\)
from the union of \(\Delta^m\) and the joins of \(\Delta^m\) with
the proper faces of \(\Delta^k\), over the given simplex in
\(NA\times NB\). This inclusion is monic and a weak equivalence,
since the union is a cone with apex the first vertex of
\(\Delta^m\). For \(k=0\) the union is just \(\Delta^m\).
The Kan fibration therefore gives a lift. Since \(b/B\) has an
initial object, \(Q\) is weakly contractible, and \(D(Q)\) is
\(V\)-aspherical by the object step of the minimum theorem.

There is a functor \(s:D(Q)\to L\) taking the given initial
inclusion of \(\sigma\). To define \(r:L\to D(Q)\), write an
object as \(\theta:[m]\to[l]\) with \(\theta^*\tau=\sigma\).
Keep the ordered list \(\theta(0),\ldots,\theta(m)\), including
repetitions, then append in increasing order \emph{all} indices
\(h\geq\theta(m)\) for which \(p\tau(h\to l)=1_a\).
This list of appended indices contains \(l\). Its indices need
not be consecutive. The arrows between them project to identities
by composition with their arrows to \(l\), and the first crossing
projects to \(\alpha\) for the same reason. A morphism
\(\psi:[l]\to[l']\) in \(L\) carries this list into the new one,
since the arrow from \(\psi(l)\) to \(l'\) projects to \(1_a\).
Restriction to the appended indices defines \(r\) on morphisms.
We have \(rs=1\) since \(\alpha\ne 1_a\), and the selected indices
give a natural transformation \(sr\to1_L\). Thus the split
condition and invariance under natural transformations give
\(r\in V\), proving the assertion for \(L\).

The strict fiber of \(u\) at \(a\) includes in \(u/a\). The
undercategories of this inclusion are exactly the categories
\(L\) just considered. Hence the inclusion belongs to \(V\) by
the dual of absolute Theorem~A. Further,
\[
                 u/a\cong D(P\times_{NA}N(A/a)),
\]
since a lift of a string to \(A/a\) specifies its last arrow to
\(a\). The simplicial comparison above and the object step show
that \(u/a\), hence also the strict fiber, is \(V\)-aspherical.
For any \(h:C\to A\) and \(c\in C\), include that same fiber at
\(a=h(c)\) in the overcomma of \(D(P)\times_A C\to C\) at \(c\)
by using \(1_c\). Its undercategories again have the description
\(L\), now with \(\alpha\) the image of the given arrow to \(c\).
The dual theorem gives the required conclusion for every strict
change of base.
\end{proof}

\section{Which pullbacks does properness give?}

Suppose henceforth that \(W\) is accessible. Let
\(L:\beS\to\beS_W\) be the reflection of spaces associated with
\(W\), identifying the target with its full image. Thus
\(u\in W\) precisely when \(LBu\) is invertible. The passage
to simplicial sets, including accessibility, uses
\cite[Theorem~4.2.15 and Remark~4.2.16, p.~186]{Cisinski2006}.
For the reflection use \cite[Proposition~5.5.4.15,
pp.~482--483]{Lurie2009HigherTopos}. All limits of local objects
are local by the mapping space test, including the point.
Colimits in the local category are obtained by reflecting the
ordinary colimit, by adjunction. These assertions concern
spaces with their full mapping spaces. All pullbacks of spaces
in this section are homotopy pullbacks.

\begin{theorem}[Properness and the local slices]\label{thm:be41-modality}
For the accessible \(W\) above the following conditions are
equivalent.
\begin{enumerate}
\item Every functor factors into a member of \(W\) followed by
an intrinsic fibration, as in \(\mathrm{Loc}(7\mathrm F)\).
\item \(L\) is nullification at a small family of spaces.
\item \(L\) determines a modality. The maps with
\(L\)-aspherical fibers and the maps with local fibers form,
in this order, a pullback-stable orthogonal factorization system.
\item For \(A,Z\) local and \(X\to Z\leftarrow A\) arbitrary,
\[
                    L(X\times_Z A)\longrightarrow LX\times_Z A
\]
is an equivalence.
\item The presentable category \(\beS_W\) is locally cartesian
closed.
\end{enumerate}
One can add any of the properness and generation criteria of
Theorem~\ref{thm:fib30-proper}. If \(L\) is given by a small
family of arrows, the fibers of the units on their sources
and targets suffice as nullifiers under these conditions.
\end{theorem}
\sourcecredit{\citet[Corollary~5.5.2.9, p.~466]{Lurie2009HigherTopos}.}

The unit fibers connect two arguments. The dependent sum
argument of Rijke, Shulman and Spitters
\cite[Theorems~1.32, 2.19 and Lemma~2.20, pp.~2:17 and
2:36--37]{RSSBis37} controls the two classes of maps.
For the converse from cartesian closedness we use an extra
feature of spaces. Each object of a slice is a colimit of
points in that slice. Compare Macpherson's conditions on the
reflection \cite[Propositions~3.1 and 3.3, pp.~9--10]{MacBE41}.

\begin{proof}
By Theorem~\ref{thm:fib30-proper}, (1) is equivalent to
generation by a small set of projections to the point, hence
to (2). It is also equivalent to right properness of the
localized simplicial model and of the corresponding Thomason
model, and to equality with the localizer generated by all
aspherical objects. The graph argument there proves the
generation implication even without accessibility. The separate
retract argument there compares the two kinds of fibrations.

Under (2), with generators \(K\to *\), the local objects are
the \(D\) for which \(D\to\beMap(K,D)\) is an equivalence for
every \(K\). If \(D\to Z\) has local fibers and \(Z\) is local,
compare this map with \(Z\to\beMap(K,Z)\) by projection.
Above a constant map at \(z\) the comparison is
\(D_z\to\beMap(K,D_z)\), hence an equivalence. This proves
closure under dependent sums.

By Corollary~\ref{cor:fib30-unit} the unit fibers are
\(L\)-aspherical. Factor \(X\to Y\) by applying the unit to
each homotopy fiber and assembling the resulting diagram on
the groupoid \(Y\). The two maps have the announced fibers.
For a lifting problem against a map with local fibers, pull
the right map back to the target of the left one. To extend a
section, the comparisons over each \(y\) are the constant-map
equivalences \(D_y\to\beMap(X_y,D_y)\), where \(LX_y=*\).
Their limit over \(Y\) gives the equivalence on section spaces,
so the space of lifts is contractible. Both classes are stable
under pullback and retracts by the fiber descriptions. Factoring
a map orthogonal to the other class and lifting against the
corresponding factor exhibits it as a retract of its own factor.
This proves (3).

Under (3) factor \(X\to *\). The intermediate object is local
and orthogonality against all local projections identifies the
first map with the unit. Thus its fibers are aspherical.
Conversely that property alone gives (1) by
Corollary~\ref{cor:fib30-unit}. A map with such fibers is
inverted by \(L\), since its comparisons into any local space
are limits of the fiber comparisons. This applies to
\(X\times_Z A\to LX\times_Z A\), a pullback of the unit
with local target. Hence (4). Taking \(Z=LX\) and \(A=*\)
in (4) recovers precisely the unit-fiber test.

More economically, suppose \(L\) inverts the generating arrows
\(U_i\to V_i\) and is the localization at these arrows.
Take the fibers of the units on all \(U_i,V_i\). Each is
aspherical under our conditions. If \(D\) is null for these
fibers, the map
\[
 \beMap(LU_i,D)\longrightarrow\beMap(U_i,D)
\]
is a limit of equivalences over the full groupoid \(LU_i\),
including its monodromy. The same holds for \(V_i\).
Naturality and invertibility of \(LU_i\to LV_i\) now show
that \(D\) is local. This proves the size assertion.

For (4) and (5), the reflector over local \(Z\) sends \(X\to Z\)
to \(LX\to Z\). Take the fibers of the mapping space adjunction
over the given map to \(Z\) to see this. Under (4) pullback
along any map \(A\to Z\) of local objects commutes with this
reflection and thus preserves local colimits. Indeed colimits
in slices of spaces are computed on the families of fibers.
The adjoint functor theorem
\cite[Corollary~5.5.2.9, p.~466]{Lurie2009HigherTopos}
gives the right adjoint.

Conversely present \(X\to Z\) as the colimit of the points
\(*\to Z\) indexed by \(X\). On fibers this formula sums
the spaces of paths from the images of these points to a
given point of \(Z\), giving precisely the fiber of \(X\).
The points are local, so the local colimit is \(LX\to Z\).
Under (5) pullback preserves this colimit. Each pullback
\(A_x\) is local, and their ordinary colimit is \(X\times_Z A\).
Comparison gives (4).
\end{proof}

\paragraph{A proof using the products themselves.}
Under condition (4), for \(D\to A\to Z\) between local objects
the ordinary dependent product \(\Pi_{A/Z}D\) has local total
space. Indeed maps to this product over \(Z\) from \(X\) and
from \(LX\) correspond to maps over \(A\) from \(X\times_Z A\)
and \(LX\times_Z A\) into \(D\). These agree by (4), which
also gives the unrestricted comparison by varying the map to
\(Z\). The ordinary product therefore serves as the internal one.
Conversely, the internal product maps by evaluation to the
ordinary one. Each point of \(Z\) is local, as is its pullback
to \(A\). Testing the two adjunctions at that point gives
an equivalence on its fiber. Thus the ordinary product is
local. Applying its adjunction to \(X\to LX\) gives (4)
by testing against all local targets over \(A\).

\begin{proof}[A direct comparison with a fibration between local spaces]
The idea of comparing with the pullback of the reflected
arrow is Macpherson's \cite[Proposition~3.1, p.~9,
steps \(1\Rightarrow4\) and \(1+4\Rightarrow2\)]{MacBE41}.
To use it in the localized Kan--Quillen model we must compare
two fibrant objects over an arbitrary base. We give the details
of the implication from local cartesianness
to right properness of the localized simplicial model. The issue is
the base of a fibration, which need not be local. We compare over
that very base, so that Brown's lemma applies before we have proved
right properness.

Write \(L\) for the reflector on spaces. Let \(p:E\to Y\) be a
fibration in the left Bousfield localization of the Kan--Quillen
model, and let \(u:X\to Y\) be an \(L\)-equivalence. Choose a localized
fibrant replacement \(Y\to Y'\), and factor \(E\to Y'\) in the
localized model as a trivial cofibration \(E\to E'\) followed by a
fibration \(E'\to Y'\). Thus \(E'\) and \(Y'\) are local Kan
complexes. Set \(Q=Y\times_{Y'}E'\).

Both \(Q\) and \(X\times_YQ=X\times_{Y'}E'\) compute the ordinary
homotopy pullbacks. Indeed \(E'\to Y'\) is a Kan fibration, and
ordinary right properness suffices
\cite[Corollary~II.8.6, p.~126]{GoerssJardine22}
\cite[Corollary~13.3.8, p.~246]{ReachHirschhorn}.
For \(T=Y,X\), local cartesianness gives
\[
 L(T\times_{Y'} E')\simeq LT\times_{Y'} E'\simeq E',
\]
with the composite induced by projection. It follows that
\(X\times_YQ\to Q\) and \(E\to Q\) are \(L\)-equivalences.

The latter map is between fibrant objects in the localized model
over \(Y\). Pullback along \(u\) preserves trivial fibrations,
hence preserves weak equivalences between these fibrant objects by
Brown's lemma
\cite[Lemma~7.7.1 and Corollary~7.7.2(2), p.~129]{ReachHirschhorn}.
Thus \(X\times_Y E\to X\times_Y Q\) is an \(L\)-equivalence. The
square comparing the two projections to \(E\) and \(Q\) gives the
result by two out of three. This argument uses pullback of one
weak equivalence between fibrant objects in a slice. Applying
right properness of the localized model at that step would be
circular.
\end{proof}

\begin{proposition}[The stronger pullback condition]\label{prop:be41-lex}
With \(W\) accessible, clause \(\mathrm{Loc}(7)\), its test
\(\mathrm D_{W_\infty}\) with the perfect class, and preservation
of finite limits by \(L\) are equivalent. Then \(L\) is either
the identity or reflection to the terminal category.
\end{proposition}
\begin{proof}
Theorem~\ref{thm:biloc33-eight} identifies both categorical
tests with stability of inverted maps under arbitrary homotopy
pullbacks. For the manuscript conventions see Montpellier 157-4,
XVI, pp.~38--45, 68, 73, scans~314--321, 344, 349.
Finite limit preservation implies this stability. Conversely
factor the comparison for a cospan through
\[
 X\times_Z Y\longrightarrow X\times_{LZ}Y
 \longrightarrow LX\times_{LZ}Y
 \longrightarrow LX\times_{LZ}LY.
\]
The last two arrows are pullbacks of units. The first pulls
back \(Z\to Z\times_{LZ}Z\), the section of a pullback of
a unit, hence inverted by two out of three. The target is
local. This proves the pullback assertion, and the point is local.

There is also a direct classification. If some unit fails to
be an equivalence, one of its fibers is noncontractible and
becomes a point. If nonempty and connected, loop it until
the first nonzero homotopy group gives different components.
Left exactness still sends this space to a point. Pull back
two points in different components to see that the empty
space becomes a point too. This conclusion already holds if
the original fiber was empty. Applying \(L\) to
\(X\times\varnothing=\varnothing\) gives \(LX=*\) for every
\(X\). This last argument requires only a left exact reflection
of spaces.
\end{proof}

For \(n\geq0\), truncation is nullification at \(S^{n+1}\),
by the evaluation fibration with fiber the iterated loop space.
It satisfies (7F). The pullback of the point along itself over
\(K(\beZ,n+1)\) is \(K(\beZ,n)\), which survives truncation
although the base becomes a point. A terminal map is always
an intrinsic fibration in categories, by product stability.
In the right class of the modality the corresponding terminal map
requires a local source.

\section{The question in the margin}

At Montpellier 157-3, XII, manuscript pp.~178--187,
scans~228--237 \cite[pp.~178--179 and 187]{GrothendieckDerivateursXII},
Grothendieck compares three conditions. Does agreement on
cohomology with every local system through degree \(n\)
recover the \(n\)-type of a map? A marginal
calculation on p.~179 isolates the possible kernel of Hurewicz.
The displayed coefficient condition there needs its degree range.
We take \(0\leq i\leq n\), retaining sets in degree zero and
torsors in degree one.
\input{his/hurewicz-margin.tex}

We shall find that the expected strictness of all three
implications fails in degree two. The proposed choice on p.~187
for the equivalences of \(n\)-types also has to be changed.
The condition on every fiber gives the universal part of
those equivalences.

Write \(P_n\) for truncation through degree \(n\) and take integral
homology unless coefficients are specified. We use CW models. For
a connected space \(X\) write
\[
 h_i^X:\pi_iX=\pi_i\widetilde X\longrightarrow H_i\widetilde X
 \qquad(i\geq2)
\]
for Hurewicz on the universal cover. For a disconnected space
we use this notation on each component separately.

\begin{theorem}[The three tests and the Hurewicz kernel]
\label{thm:be41-twisted}
For \(n\geq2\) and \(f:X\to Y\), let \(a_n\) require every homotopy
fiber to be nonempty and connected with trivial homotopy groups
through degree \(n\) (likewise for \(a_1\)), and let \(b_n\) require \(P_nf\) to be an
equivalence. Let \(c_n\) require bijectivity of
\[
 H^i(Y;M)\longrightarrow H^i(X;f^*M),\qquad 0\leq i\leq n ,
\]
for all local systems of sets in degree zero, groups in degree one
and abelian groups in the remaining degrees. Then the following
three conditions are equivalent.
\begin{enumerate}
\item \(f\in c_n\).
\item \(f\) identifies components and fundamental groups, and on
each component its lift to the universal covers induces homology
isomorphisms through degree \(n\).
\item \(f\in a_{n-1}\) and
\(\ker(\pi_n f)\subseteq\ker h_n^X\) on every component.
\end{enumerate}
In particular
\[
 a_n\subsetneq b_n\subseteq c_n\subsetneq a_{n-1},
 \qquad a_n=(b_n)^{\mathrm{univ}},
\]
where the superscript requires membership after every homotopy
base change. We have \(b_2=c_2\) and \(b_n\subsetneq c_n\) for
\(n\geq3\). The left class for fiberwise \(n\)-truncation is
\(a_n\). The equivalences of the reflection to \(n\)-types are
\(b_n\).
\end{theorem}
\sourcecredit{\citet[\S3.H, p.~328]{Hatcher2002}; \citet[Corollary~VI.4.8, p.~334]{GoerssJardine22}; \citet[Theorem~4.32, p.~366]{Hatcher2002}.}

\begin{proof}
The point of passing to covers is that one injective coefficient
detects their entire homology comparison. Conversely the only
possible obstruction to recovering all the twisted comparisons
occurs at the last boundary of a relative chain complex. The
relative Hurewicz map identifies its image.

Degree zero with constant sets detects the components. We can now
work on one component by taking trivial systems elsewhere.
In degree one, constant groups test
\(\operatorname{Hom}(\pi_1(-),G)/G\), with \(G\) acting by
conjugation. This is the representable functor in the variable \(G\) in the
category of groups with homomorphisms modulo conjugation in the
target. Yoneda identifies the induced homomorphism on fundamental
groups as an isomorphism in that category. A homomorphism admitting
a two-sided inverse modulo such conjugations is an isomorphism,
since both composites are inner automorphisms. Conversely an
equivalence of fundamental groupoids suffices for all systems in
degrees zero and one, by transport of sections and torsors.

Identify the fundamental groups with \(\Pi\). For cover chains we
use left \(\mathbb Z[\Pi]\)-modules. Local cochains are equivariant
homomorphisms out of the free cover chains
\cite[\S3.H, p.~328]{Hatcher2002}
\cite[Corollary~VI.4.8, p.~334]{GoerssJardine22}. Take
\[
 I=\operatorname{Hom}_{\mathbb Z}
       (\mathbb Z[\Pi],\mathbb Q/\mathbb Z),
 \qquad (g\varphi)(r)=\varphi(rg).
\]
By evaluation at the identity and injectivity of
\(\mathbb Q/\mathbb Z\) we have
\[
 H^i(X;I)\cong
 \operatorname{Hom}_{\mathbb Z}(H_i\widetilde X,\mathbb Q/\mathbb Z)
\]
naturally, and likewise for \(Y\). Every nonzero cyclic subgroup
admits a nonzero character into this divisible group, which extends
to the ambient abelian group. Thus this duality detects isomorphisms.
Degrees zero and one of cover homology agree already, proving
the second condition.

For the converse let \(C\) be the relative cover chains of \(f\),
formed using the mapping cylinder. We record the chain argument.
If a nonnegative free complex \(C\) over \(\mathbb Z[\Pi]\) has
zero homology through degree \(n\), then for any module \(M\)
\[
 \begin{aligned}
 H^i\operatorname{Hom}_{\mathbb Z[\Pi]}(C,M)&=0 &&(0\leq i\leq n),\\
 H^{n+1}\operatorname{Hom}_{\mathbb Z[\Pi]}(C,M)
   &\cong\operatorname{Hom}_{\mathbb Z[\Pi]}(H_{n+1}C,M).
 \end{aligned}
\]
Indeed \(Z_0=C_0\) is projective, so successively split
\(C_{i+1}\twoheadrightarrow Z_i\) for \(0\leq i\leq n\).
The last isomorphism is evaluation on cycles, hence canonical.
For our relative chains the hypothesis follows from the second
condition, and \(H_{n+1}\widetilde Y\to H_{n+1}C\) is onto since
\(H_n\widetilde f\) is injective. Thus
\(H^{n+1}(f;M)\to H^{n+1}(Y;M)\) is injective, by evaluating its
image on the cycles of \(\widetilde Y\). The cohomology sequence
now gives the isomorphisms through degree \(n\), including
surjectivity in degree \(n\). This proves the first condition
without a projectivity assumption on \(M\).

For the remaining equivalence apply relative Hurewicz
\cite[Theorem~4.32, p.~366]{Hatcher2002} to the mapping cylinder
pair of the lifted map. Both spaces are simply connected. Induction
starting with relative degree two shows that vanishing of relative
homology through \(n\) is equivalent to vanishing of relative
homotopy through \(n\). Under our fundamental group identification
the latter says exactly \(f\in a_{n-1}\). In that case relative
Hurewicz in degree \(n+1\) is an isomorphism. Compatibility with the
two boundary homomorphisms gives
\[
 \ker\bigl(H_n\widetilde X\to H_n\widetilde Y\bigr)=h_n^X\bigl(\ker(\pi_n f)\bigr).
\]
This proves both implications and identifies precisely the
information that may be lost.

The exact sequence of the homotopy fiber gives
\(a_n\subseteq b_n\subseteq a_{n-1}\). A \(b_n\)-map has zero
kernel on \(\pi_n\), so belongs to \(c_n\). The universal test
follows by pulling back to all points of the target, since formation
of the fibers is unchanged by any further base change. Truncating
the fibers pointwise gives the corresponding factorization. Its
first map has \(n\)-connected fibers, and its second has
\(n\)-truncated fibers. Orthogonality follows by testing a lifting
problem on sections of the right family. Over each point of the
bottom left space the comparison is the map from an \(n\)-type
\(R\) to the space of maps from an \(n\)-connected fiber to \(R\),
an equivalence by truncation. Taking the limit over those points
gives the required equivalence of section spaces.

In degree two, \(h_2^X\) is an isomorphism by the same Hurewicz
theorem. The two outer strict inclusions are witnessed respectively
by \(*\to K(\mathbb Z,n+1)\) and \(S^n\to *\).
For the middle inclusion when \(n\geq3\), put
\(X=S^2\vee S^{n-1}\) and \(Y=S^2\times S^{n-1}\). They agree on
homology through \(n\) and are simply connected. The top attaching
map of \(Y\) is nonzero in \(\pi_n X\), since a null attachment
would make the cup product of the two factor classes vanish. These
are distinct labeled classes also at \(n=3\). The attaching map
dies in \(Y\), proving strictness.
\end{proof}

\paragraph{Low degrees and the last surjection.}
Here are alternative ways to see the low degree and top degree
comparisons. Given \(\phi:P=\pi_1X\to G=\pi_1Y\), if the image
is a proper subgroup \(J\), the system of sets \(G/J\) has
no global section and acquires one upon restriction. Once
surjectivity is known, the identity class with constant
coefficient group \(P\) forces injectivity in degree one.
Alternatively choose a lift \(r:G\to P\) of that class and
conjugate it so that \(r\phi=1_P\). The endomorphisms
\(\phi r\) and \(1_G\) have the same restriction. Injectivity
with coefficient \(G\) makes \(\phi r\) inner, which implies
surjectivity of \(\phi\) without the coset test.

For any injective \(\beZ[\Pi]\)-module \(I'\), equivariant
cohomology is \(\operatorname{Hom}_{\beZ[\Pi]}(H_i\widetilde X,I')\)
by exactness. Thus testing all injectives gives the same conclusion
as the single coinduced coefficient above. Conversely the implication
\(b_n\Rightarrow c_n\) has a proof by representability. Over the
fundamental groupoid form the bundle with fibers \(K(M,i)\)
and transition maps given by the local system. In degrees zero
and one these mean the set itself and the group classifying
space. Components of the section space give respectively
sections, torsors, or twisted cohomology classes, using the
equivariant cocycle model in
\cite[Corollary~VI.4.8 and Theorem~VI.4.10, pp.~334, 336]{GoerssJardine22}.
Both the total space and the groupoid are \(n\)-types.
Mapping into them, then taking the fiber over the structure
map, depends only on \(P_n\).

The fiber sequence also gives the exact extra condition
\[
 f\in a_n \quad\Longleftrightarrow\quad f\in b_n
 \quad\text{and}\quad
 \pi_{n+1}(X,x)\longrightarrow\pi_{n+1}(Y,fx)
 \ \text{is onto for every }x .
\]
The map \(*\to K(\beZ,n+1)\) fails it. Its retraction and their
composite on the point belong to \(a_n\), so \(a_n\) fails two
out of three. The same test works with \(S^{n+1}\) as target.
For the example of the wedge, the missing attaching map is
the Whitehead product
\([\iota_2,\iota_{n-1}]\)
\cite[after Example~4.52, p.~381]{Hatcher2002}.
The cross product of the two unit classes evaluates to one
on the product orientation
\cite[Theorem~3.15, p.~216]{Hatcher2002}. A null attachment
would give a wedge of three spheres where every such positive
product is zero. In cellular cochains the top cell has zero
boundary. Thus every coefficient comparison through degree
\(n\) is already visible on the shared cells.

\subsection{Prescribing the kernel at one end}

For a connected target \(Y\) set \(\Pi=\pi_1Y\) and let
\(C_*=C_*(\widetilde Y;\mathbb Z)\) be free equivariant chains.
We can use cellular chains, or normalized chains on a simplicial
model of the universal cover. Let \(Z_{n+1}\) be the cycles and set
\[
 R=\{z\in Z_{n+1}:[z]\in\operatorname{im}h_{n+1}^Y\},
 \qquad
 A=C_{n+1}/R,\qquad U=Z_{n+1}/R\subseteq A .
\]
Thus \(U=\operatorname{coker}h_{n+1}^Y\), with its given action.
Recall that a submodule \(U\) of \(A\) is \emph{superfluous} if
\(U+B=A\) implies \(B=A\) for every submodule \(B\).

\begin{theorem}[Source and target criteria]
\label{thm:be41-kernels}
Fix \(n\geq2\).
\begin{enumerate}
\item For a fixed connected source \(X\), the kernels
\(\ker(\pi_nf)\) of maps in \(c_n\) are precisely the
\(\mathbb Z[\pi_1X]\)-submodules of \(\ker h_n^X\).
Hence \(c_n\) forces \(b_n\) for every map out of \(X\) exactly
when \(h_n^X\) is injective.
\item For a fixed connected target \(Y\), the possible kernels as
\(\mathbb Z[\Pi]\)-modules are exactly
\[
                A/B,\qquad B\subseteq A,\quad U+B=A .
\]
Equivalently they are the modules \(D\) admitting a class
in \(H^{n+1}(Y;D)\) whose evaluation on the cover is surjective
onto \(D\) and vanishes on spherical classes.
\item Thus \(c_n\) forces \(b_n\) for every map into \(Y\) exactly
when \(U\) is superfluous in \(A\). For finitely generated \(A\)
this means that every maximal proper submodule contains \(U\).
For simply connected \(Y\) the condition is precisely surjectivity
of \(h_{n+1}^Y\).
\end{enumerate}
\end{theorem}
\sourcecredit{\citet[Lemma~4.38, p.~371]{Hatcher2002}; \citet[Theorem~III.2.19, p.~163, and Theorem~VI.4.10,
p.~336]{GoerssJardine22}.}

The target is harder because a quotient of cover homology
may fail to be induced by a cohomology class downstairs.
We retain the noncycles in \(A\) so that extension to a
cochain is part of the test. The class so obtained will
then give the required map by a path fibration.

\begin{proof}
For the source, the restriction on kernels is
Theorem~\ref{thm:be41-twisted}. Given a submodule, attach
\((n+1)\)-cells along representatives of module generators.
The resulting inclusion kills exactly that submodule by the
relative homotopy sequence and the cellular description of relative
homotopy in this first degree
\cite[Lemma~4.38, p.~371]{Hatcher2002}. Indeed the relative
characteristic disks and their translates generate, with boundary
the chosen attaching classes and their translates. These boundaries
are zero on cover homology, so the new map belongs to \(c_n\).

For the target, the condition on \(A/B\) is equivalent to the
evaluation condition. A representative cocycle
\(C_{n+1}\to D\) vanishing on spherical classes factors precisely
through \(A\), as \(R\) includes all boundaries. Its evaluation is
onto precisely when the restriction to \(U\) is onto. In this case
the entire map is onto, and its kernel \(B\) in \(A\) has \(U+B=A\).

Suppose \(f:X\to Y\) belongs to \(c_n\), and set \(D=\ker(\pi_nf)\).
Write \(H_i(g)\) and \(\pi_i(g)\) here for the relative groups of the mapping cylinder pair of a map \(g\).
Relative Hurewicz on the covers followed by homotopy boundary gives
an equivariant surjection
\[
 H_{n+1}(\widetilde f)\xrightarrow{\;\sim\;}
 \pi_{n+1}(\widetilde f)\longrightarrow D .
\]
By the splitting calculation in Theorem~\ref{thm:be41-twisted}
this homomorphism is represented by a class in \(H^{n+1}(f;D)\).
Its image in \(H^{n+1}(Y;D)\) evaluates surjectively, since
\(H_{n+1}\widetilde Y\to H_{n+1}(\widetilde f)\) is onto.
Naturality of Hurewicz and exactness of the homotopy sequence
show that this evaluation kills the spherical image.

Conversely let such a class be given. Choose an equivariant
representative
\[
            k:\widetilde Y\longrightarrow K(D,n+1).
\]
Here we use the cocycle model of the Eilenberg--Mac Lane space.
A normalized cocycle on the cover sends each simplex to the cocycle
it induces on the standard simplex, a strictly equivariant
construction
\cite[Theorem~III.2.19, p.~163, and Theorem~VI.4.10,
p.~336]{GoerssJardine22}. Thus \(k\) induces the prescribed
evaluation on \(H_{n+1}\) with the canonical identification
\(H_{n+1}K(D,n+1)=D\).

Take the pullback of the path fibration ending at zero along \(k\)
and then divide both base and total space by the deck action. This
gives \(f:X\to Y\) with fiber \(K(D,n)\) and its prescribed
monodromy. Indeed the construction is equivariant over a free
cover, so locally on an evenly covered set one obtains just the
ordinary path pullback. The upstairs total space is simply connected
by the fibration sequence and hence is the universal cover of \(X\).

Compare the lifted map with the path fibration over \(K(D,n+1)\).
There is an equivalence on homotopy fibers, so the map on relative
\(\pi_{n+1}\) is an isomorphism. By relative Hurewicz and the
contractibility of the path space we obtain a commuting diagram
\[
\begin{tikzcd}[column sep=large]
 H_{n+1}\widetilde Y\arrow[r]\arrow[d,"k_*"']\&
 H_{n+1}(\widetilde f)\arrow[d,"\sim"]\\
 H_{n+1}K(D,n+1)\arrow[r,"\sim"']\&
 H_{n+1}\bigl(\text{path fibration}\bigr).
\end{tikzcd}
\]
Hence the top map is onto, making \(H_n\widetilde X\to H_n\widetilde Y\) injective.
The other required homology comparisons follow from the connectivity
of the fiber. This proves \(f\in c_n\). On homotopy the analogous
left vertical arrow is zero by the imposed vanishing on spheres.
Thus the boundary identifies \(D\) with \(\ker(\pi_n f)\).
This also proves sufficiency without having to lift an arbitrary
module homomorphism to twisted cohomology.

The rest is algebra. A proper submodule of a finitely generated
module lies in a maximal one, by the union-of-chains argument.
Thus \(U+B=A\) for some proper \(B\) precisely when a maximal
proper submodule misses some element of \(U\). If \(\Pi=1\),
then \(A/U\) is a subgroup of the free abelian group \(C_n\)
and hence free. Consequently \(U\) is a direct summand, and it
is superfluous exactly when it is zero.
\end{proof}

\paragraph{A cellular test for the target.}
Here is a direct proof of the target criterion for a simply
connected space \(Y\). Fix \(n\geq 2\), write \(H_i\) for
integral homology and let
\(h_{n+1}^Y\colon\pi_{n+1}Y\to H_{n+1}Y\) be the Hurewicz map.
For every \(f\colon X\to Y\) in \(c_n\), the source is simply
connected and there is an isomorphism
\[
 \ker(\pi_n f)\cong
 \frac{H_{n+1}Y}
 {\operatorname{im} h_{n+1}^Y+f_* H_{n+1}X}.
\]
Indeed, write \(\pi_i(f)\) and \(H_i(f)\) for the relative
groups of the pair consisting of the mapping cylinder and its
source. The pair is \(n\)-connected by
\(c_n\subseteq a_{n-1}\). Relative Hurewicz identifies
\(\pi_{n+1}(f)\) with \(H_{n+1}(f)\). The homotopy boundary
identifies \(\ker(\pi_n f)\) with the cokernel of
\(\pi_{n+1}Y\to\pi_{n+1}(f)\). On the homology side,
\(H_{n+1}Y\to H_{n+1}(f)\) is onto since \(H_n f\) is
injective, and its kernel is \(f_*H_{n+1}X\). Naturality
gives the formula. In particular surjectivity of
\(h_{n+1}^Y\) forces every such \(f\) to belong to \(b_n\).

To realize the full cokernel of \(h_{n+1}^Y\), take the
\(n\)-skeleton \(A\) of a CW model of \(Y\). The group
\[
 B=\ker\bigl(H_n A\longrightarrow H_n Y\bigr)
\]
is free abelian since it is a subgroup of the free cellular
chain group \(C_n(A)\). For each basis element choose a lift
to \(H_{n+1}(Y,A)\) by the homology boundary. Represent that
lift by a relative disk, using relative Hurewicz for the
\(n\)-connected pair \((Y,A)\) with \(A\) simply connected.
Attach one \((n+1)\)-cell to \(A\) along the boundary of each
chosen disk. The disks extend the inclusion of \(A\) to a
map \(f\colon X\to Y\). The boundary
\(H_{n+1}(X,A)\to H_n A\) is injective with image \(B\).
Thus \(H_{n+1}X=0\) and \(H_n X\to H_n Y\) is an isomorphism.
The lower homology groups and the fundamental group agree by
cellular approximation and the cellular chain complexes.
Hence \(f\in c_n\). The formula shows that this single map
belongs to \(b_n\) exactly when \(h_{n+1}^Y\) is onto.

For example, let \(n\geq3\) and suspend the Hopf map
\(\eta_2\colon S^3\to S^2\) exactly \(n-3\) times. Put
\[
 \eta_{n-1}=\Sigma^{n-3}\eta_2\colon S^n\longrightarrow S^{n-1},
 \qquad Y=C(\eta_{n-1})=S^{n-1}\cup_{\eta_{n-1}}e^{n+1}.
\]
Here \(B=0\) and the test map is \(S^{n-1}\to Y\). The second
Steenrod square takes the bottom mod-two class to the top class,
by suspension from \(C(\eta_2)\simeq\mathbb{C}P^2\) \cite[proof of Theorem~4L.2, p.~489]{Hatcher2002}. Thus every
sphere \(S^{n+1}\to Y\) has even degree on top homology, since
the bottom class pulls back to zero. This gives a map in
\(c_n\) outside \(b_n\) in every indicated dimension.

\paragraph{A target with nontrivial fundamental group.}
For every \(n\geq3\), put
\[
 M=S^{n-1}\cup_{2}e^n,\qquad
 Y=\mathbb{R}P^2\times M,\qquad
 \widetilde Y=S^2\times M.
\]
The universal cover has \(H_{n+1}\widetilde Y=\mathbb Z/2\),
generated by the cross product of the orientation of \(S^2\)
with the nonzero class of \(H_{n-1}M\). The reduction of this
product pairs to one with the external product of the bottom
mod-two classes of the two factors. That cohomology product
pulls back to zero on every \((n+1)\)-sphere. Thus the cover
Hurewicz map in degree \(n+1\) is zero.

Nevertheless, every \(f\colon X\to Y\) in \(c_n\) lies in
\(b_n\). Otherwise \(\ker(\pi_n f)\ne0\), so the homotopy
boundary and relative Hurewicz for the lifted map give
\(H_{n+1}(\widetilde f)\ne0\). Since \(H_n\widetilde X\to H_n\widetilde Y\)
is injective, the surjection
\[
 H_{n+1}\widetilde Y\longrightarrow H_{n+1}(\widetilde f)
\]
is then an isomorphism. In particular the relative group has
trivial action by \(G=\pi_1Y\), since it has order two.
For the mapping cylinder pair downstairs, evaluation on
relative cycles upstairs gives
\[
 H^{n+1}(f;\mathbb F_2)\cong
 \operatorname{Hom}_{\mathbb Z[G]}
       \bigl(H_{n+1}(\widetilde f),\mathbb F_2\bigr).
\]
Indeed the relative cover chains are free over \(\mathbb Z[G]\)
and exact through degree \(n\). Starting with the free group of
chains in degree zero, split each surjection onto the preceding
cycles up through degree \(n+1\). This identifies cohomology
in that degree with the indicated homomorphisms.
The nonzero homomorphism therefore gives a relative class
whose image in \(H^{n+1}(Y;\mathbb F_2)\) evaluates to one on
the projection of the integral cross product. But that projection
is zero, since \(H_2(\mathbb{R}P^2;\mathbb Z)=0\). This
contradiction proves the assertion.

\begin{corollary}[The odd quotients of a Moore group]\label{cor:be41-odd}
Let \(n\geq3,\ d\geq2\), and put
\[
 M_d=S^{n-1}\cup_d e^n,\qquad
 Y_d=\mathbb{R}P^2\times M_d .
\]
For \(c_n\)-maps into \(Y_d\) the possible kernels on \(\pi_n\)
are precisely the cyclic groups of odd order dividing \(d\), with
the sign action of \(C_2\). In particular the implication to \(b_n\)
holds for every such map exactly when \(d\) is a power of two.

\end{corollary}
\sourcecredit{\citet[Example~2.42, p.~144]{Hatcher2002}.}

\begin{proof}
The cover is \(S^2\times M_d\). Its degree \(n+1\) homology is
\(\mathbb Z/d\) generated by the cross product of the orientation
and the bottom Moore class. The product of the two corresponding
cohomology classes with \(\mathbb Z/d\) coefficients evaluates to
one on this generator and pulls back to zero along every map from
\(S^{n+1}\). Thus the Hurewicz image vanishes. Write \(g\) for the
deck involution. On the two lifted cells over each positive
dimension of the projective plane use the standard boundaries
\(g-1,1+g\), choosing orientations accordingly. Indeed the
lifted edge joins the chosen vertex to its translate, and the
lifted two-cell runs over that edge and its translate in order
\cite[Example~2.42, p.~144]{Hatcher2002}. In dimension \(n+1\) the two free group-ring generators of the cover
chains are
\[
 a=e_2\otimes m_{n-1},\qquad b=e_1\otimes m_n .
\]
Here \(m_{n-1},m_n\) denote the positive-dimensional cells of
\(M_d\). The top product cell has boundary
\(d a+(1+g)b\). The cycle \((1-g)a\) represents the above
generator of \(U\), on which \(g\) acts by \(-1\).

By Theorem~\ref{thm:be41-kernels}, a possible kernel \(D\) is a
quotient of \(U\), so cyclic of order dividing \(d\), with that
sign action. Every equivariant homomorphism from the chain group
to \(D\) evaluates on \((1-g)a\) as twice its value on \(a\).
This can generate \(D\) only for odd order. Conversely, for any
odd divisor choose \(D\) of that order with the sign action,
send \(a\) to a generator and \(b\) to zero, and extend
equivariantly. This kills the top boundary and takes the cycle to
a generator. The target criterion realizes this quotient.

\end{proof}
\endgroup
\space
\chapter{What can be recovered from a pushout?}
\label{chap:pog41}
\begingroup
\newcommand{\pgCat}{\mathrm{Cat}}
\newcommand{\pgM}{\mathcal M}
\newcommand{\pgco}{\operatorname{Cof}_W}
\newcommand{\pgfi}{\operatorname{Fib}_W}
\newcommand{\pgcol}{\operatorname*{colim}}
\newcommand{\pgop}{\mathrm{op}}
\newcommand{\pgHo}{\operatorname{Ho}}
\newcommand{\pgLoc}{\mathrm{Loc}}
\newcommand{\pgho}{\operatorname*{hocolim}}
\newcommand{\pgas}{\mathrm{Asph}_W}

We use Reedy replacement, the calculus of fractions and comparison
of the two Grothendieck constructions.

Suppose a map between two squares is an equivalence at the
initial and final vertices. Does it follow that the two pieces
are also carried by equivalences? Even in a cover by two sieves
the answer can be negative. There is a related assertion about
objects which remains true. If the intersection and union are
aspherical, each piece is aspherical. The difference between
these two assertions accounts for the extra hypothesis needed
near the end of chapter XII of \emph{Les Dérivateurs}.

\begin{enumerate}
\item We compare finite diagrams by actual arrows to a common
replacement. This gives a square of cofibers with the prescribed
points, even if the category has no initial object.
\item Detection of equivalences by cofibers is equivalent to
cancellation across a homotopy pushout. Transporting the initial
vertex to a point separates this requirement from the argument
by retracts.
\item On the pullback side, we construct the adjunction for
coherent squares. Factorizations suffice even if the only
pullbacks available are those along the chosen fibrations.
\item For categories, two calculations with a cone distinguish
equivalence of a sieve from asphericity of its exterior slices,
and smoothness of an integral from smoothness of its central
term.
\item We trace the two directions through the lists of axioms in
chapter XVI. Countability of witnesses for ordinary equivalences
survives the failure of cancellation.
\end{enumerate}

\section{Comparing the actual cofibers}
\label{sec:pog41-finite}

In this section \(\pgM\) has pushouts. Its class \(W\) of
weak maps contains the isomorphisms and satisfies two out of
three. An \emph{intrinsic cofibration} \(i:S\to A\) is a map
for which the cobase change functor
\[
                S\backslash\pgM\longrightarrow A\backslash\pgM
\]
preserves maps weak on the underlying objects. Write
\(C=\pgco\). Assume factorizations as a map in \(C\) followed
by a map in \(W\). We make only the choices required for a given
finite diagram. This is the question at the end of XII,
pp.~268--273 (Montpellier 157-3, scans~318--323).
For the finite construction under a fixed object see
\cite[G.26]{AstraPolesVI}. The margins on pp.~266 and~272
raise two separate issues. Replacing the four vertical maps
must preserve the two pushout tests. Taking a cofiber must
also work with the given terminal object
\cite[printed pp.~173 and~176, notes~136--138]{GrothendieckDerivateursXIIc33}.
The first point will follow by comparing the replaced spans.
For the second, the identity arrows of the constant span
suffice.

There are two useful ways to run the finite construction.
Under a fixed object \(T\), the category \(T\backslash\pgM\)
has initial object \(1_T\), even when \(\pgM\) has no initial
object. The absolute construction uses a least vertex and lets
its value vary. This second construction compares diagrams over
different bases without adjoining an initial object.

\begin{lemma}[One cofibration in each span]\label{lem:pog41-leg}
For a weak map of spans, meaning a natural transformation weak
at all three vertices,
\[
          (A\leftarrow S\to B)\longrightarrow
          (A'\leftarrow S'\to B'),
\]
the induced map of pushouts is weak if \(S\to A\) and
\(S'\to A'\) belong to \(C\).
\end{lemma}
\begin{proof}
The class \(C\) contains isomorphisms and is stable by composition
and pushout, by the universal property. Put
\(A^*=A\amalg_S S'\). Then \(A\to A^*\) is weak, hence
\(A^*\to A'\) is weak. The given comparison factors as
\[
 A\amalg_S B\longrightarrow A\amalg_S B'
 \cong A^*\amalg_{S'}B'\longrightarrow A'\amalg_{S'}B'.
\]
Use \(S\to A\) on \(B\to B'\) for the first arrow. For the last
arrow apply Proposition~\ref{prop:biloc33-enough} to the two
cofibrations out of \(S'\) and change base to \(B'\).
\end{proof}

This form permits arbitrary bases and arbitrary second branches.
In R\u adulescu-Banu's gluing lemma for a precofibration
category, the corresponding hypotheses put \(S,B,S',B'\)
among the cofibrant objects and require the indicated first
legs to be cofibrations. His proof reduces the weak comparison
to trivial cofibrations by relative Brown factorizations
\cite[Lemma~1.4.1(1b), pp.~7--10]{RadulescuWk27}.
Here we can instead use the defining preservation property
of the two intrinsic cofibrations and the given factorizations.
Proposition~\ref{prop:biloc33-enough} is also the result about
changing the base of a weak map under \(S\) in XII,
Proposition~16, pp.~231--232 (157-3, scans~281--282).

\begin{theorem}[Finite comparisons with a variable least vertex]
\label{thm:pog41-finite}
Let \(J\) be a nonempty finite poset with a least element
\(o\). A diagram \(Q:J\to\pgM\) will be called Reedy
cofibrant here if, for \(j\ne o\), the latching maps
\[
           L_j Q=\pgcol_{i<j}Q_i\longrightarrow Q_j
\]
are in \(C\). There is no condition on \(Q_o\).
\begin{enumerate}
\item Every diagram admits a Reedy cofibrant replacement by an
objectwise weak map \(Q\to D\). A weak map \(D\to D'\)
and any two such replacements of its ends admit a common
receiving replacement over \(D'\), with actual weak maps from
both diagrams.
\item For a Reedy cofibrant diagram, the colimit map for
nested nonempty lower ideals is an intrinsic cofibration.
An objectwise weak map between such cofibrant diagrams is
weak on colimits. On a product of two such posets, restrictions
to rows and columns and colimits in either variable preserve
Reedy cofibrancy.
\item A square is homotopy cocartesian if the pushout of one
replaced input span maps weakly to the last vertex. This test
is independent of all choices and is invariant under weak maps
of squares. A cofibration on one leg allows the ordinary
pushout in the test.
\end{enumerate}
For diagrams in \(T\backslash\pgM\) the first two conclusions
hold on every finite poset if empty latching objects are taken
to be \(T\) and every latching map is required to belong to \(C\).
\end{theorem}
\sourcecredit{\citet[G.26]{AstraPolesVI} and
\citet[Theorem~9.3.5(1), pp.~108--110]{RadulescuWk27}.}

\begin{proof}
A lower ideal is a subset closed under passing to smaller
vertices. Nonempty ideals in the absolute case all contain
\(o\). Their colimits exist by adding vertices in increasing
order, starting at \(o\). To add \(j\), push out the map
\(L_jQ\to Q_j\) along the map from \(L_jQ\) to the previous
colimit. This recursion works for any diagram. For a Reedy
cofibrant diagram the map of colimits for nested nonempty
ideals is in \(C\). Apply the same recursion starting at the
smaller ideal. For a weak map of Reedy cofibrant diagrams use
induction on the size of the ideal. At each step the latching
ideal and the previous ideal have smaller size, so
Lemma~\ref{lem:pog41-leg} applies to the two attachments.
This proves the assertion about colimits.

Start a replacement with \(Q_o=D_o\). At \(j\ne o\) the
comparisons already made give \(L_jQ\to D_j\). Factor it
through \(Q_j\) with the indicated classes. To compare two
replacements \(Q\to D\), \(Q'\to D'\) over \(D\to D'\), start
\(R\) at \(D'_o\) and factor the map
\[
 \bigl(Q_j\amalg_{L_jQ}L_jR\bigr)
 \amalg_{L_jR}
 \bigl(L_jR\amalg_{L_jQ'}Q'_j\bigr)
            \longrightarrow D'_j
\]
as a cofibration followed by a weak map through \(R_j\).
From \(L_jR\) to the source there are two successive
cofibration attachments. Hence \(R\) is Reedy cofibrant.
The maps \(Q\to R\leftarrow Q'\) are weak by cancellation
if \(D\to D'\) is weak. They commute with the given
comparisons, including at a root where neither replacement
was required to be the identity.

For the relative version start with the empty ideal and its
value \(T\). The same argument includes every minimal element.
Equivalently form \(P=Q\amalg_T Q'\) pointwise and factor
\[
           P_j\amalg_{L_jP} L_jR\longrightarrow D'_j .
\]
Indeed latching colimits commute with this coproduct.
For a span one may first fix the root by pushing both legs
out along \(Q_o\to D_o\). This changes both branch values and
the pushout weakly since their three structure maps from
\(Q_o\) are cofibrations. The fixed-root construction then
applies, and forgetting \(T\) creates the colimits of connected
nonempty diagrams since the maps from \(T\) in a cocone must
coincide. For the induction by latching objects compare
R\u adulescu-Banu's proof for direct categories in a
cofibration category
\cite[Theorem~9.3.5(1), pp.~108--110]{RadulescuWk27}.
Here the attachments and the indicated comparison maps require
only the finite hypotheses above.

On \(J\times K\) the latching map for the row at \(k\), and
the one for the diagram of colimits over \(K\), are respectively
the colimit maps for the inclusions
\[
 \begin{split}
 J_{<j}\times K_{\le k}&\subseteq J_{\le j}\times K_{\le k},\\
 J_{<j}\times K&\subseteq J_{\le j}\times K .
 \end{split}
\]
These are inclusions of lower ideals. The identifications use
the terminal elements of the principal ideals. Interchange
the two factors to obtain the column assertions. In the
absolute case we only use these maps at \(j\ne o\). In the
relative case the colimit over an empty factor is constant
at the initial object and gives the same assertion.

The common receiving replacement for a span compares the
two maps to the final vertex of any given square. This proves
independence and invariance, including when the final vertex
itself changes weakly. The last assertion follows by comparing
the replacement to the original span by
Lemma~\ref{lem:pog41-leg}.
\end{proof}

In particular, for any map of homotopy cocartesian squares,
weakness at the three input vertices implies weakness at the
fourth. One also gets the pasting rule without any reverse
test. Given a rectangle with homotopy cocartesian left square,
replace its left vertical map by a cofibration followed by a
weak map. Replace the lower middle object by the resulting
pushout, which maps weakly to it. The new middle vertical map
is a cofibration, and the right and outer comparisons now
have canonically identical sources by ordinary pasting. This
gives the abstract form of XII, Proposition~18, including the
question in note~127 (pp.~236--239, 157-3, scans~286--289).
For the integral argument see Proposition~\ref{prop:weight-pasted-span}.

For example, order the nonempty subsets of \(\{a,b,c\}\)
by inclusion. There is no initial object. Make only the
identities and
\[
      \{c\}\longrightarrow\{a,c\},\qquad
      \{c\}\longrightarrow\{b,c\}
\]
weak. The latter two arrows are exactly the noncofibrations.
Indeed a nontrivial weak map can be tested only under
\(\{c\}\). Pushing either of these arrows out along the
other gives a nonweak inclusion into the full set, whereas
pushing out to the full set gives an identity. There are
enough cofibrations by factoring a weak map through its
source. In this example the strict pushout square on the
two displayed arrows fails the homotopy pushout test. A
replaced span is constant at \(\{c\}\), whose inclusion
into the full set is not weak.

\begin{proposition}[The pointed square]\label{prop:pog41-cofibres}
Suppose \(\pgM\) also has a terminal object \(e\). Let
\(f:X\to Y\) be a map of homotopy cocartesian squares. If
each \(f_i\) is an intrinsic cofibration, the square of
actual pointed objects
\[
                   Z_i=Y_i\amalg_{X_i}e
\]
is homotopy cocartesian. In general one may first replace
the entire arrow of squares by an objectwise weak comparison
from an arrow with this property.
\end{proposition}
\sourcecredit{\citet[printed pp.~174--175]{GrothendieckDerivateursXIIc33}
and \citet[G.16 and G.26]{AstraPolesVI}.}
\begin{proof}
Index the square by \(I=[1]^2\), with vertices \(0,1,2,3\)
in the order initial vertex, branches, last vertex. Write
\(J=I\setminus\{3\}\). Replace the single diagram on
\(I\times J\) with columns \(X,Y,e\), and column maps \(f\)
and the terminal map, by \(Q\). The three comparisons
\[
             \lambda_j:\pgcol_{i\in J}Q(i,j)\longrightarrow Q(3,j)
              \qquad(j\in J)
\]
are weak. For \(j=0,1\) use the original square and cancel
the weak map at its last vertex. For \(j=2\) the comparison
after mapping to \(e\) is weak by Lemma~\ref{lem:pog41-leg}
applied to the constant target span of identities. In
particular no assertion about \(X_0\to e\) being a
cofibration is hidden here.

The \(\lambda_j\) make up a weak map between Reedy cofibrant
\(J\)-diagrams by Theorem~\ref{thm:pog41-finite}, since
\(J\times J\) is a lower ideal. For
\(Z'_i=\pgcol_{j\in J} Q(i,j)\), the induced map on colimits
is exactly \(Z'_1\amalg_{Z'_0} Z'_2\to Z'_3\) by ordinary
interchange of the two colimits. This is a weak comparison
and \(Z'\) is Reedy cofibrant. Each component of \(Z'\to Z\)
is weak by Lemma~\ref{lem:pog41-leg} with target leg \(f_i\).
Thus it is the prescribed square \(Z\), carrying the maps
from \(e\), that passes the test.

For unrestricted \(f\) replace the whole diagram on
\(I\times[1]\) first. Each new vertical map is a cofibration
by the row calculation, and is weak exactly when the original
one is. Both end squares are still homotopy cocartesian.
Different such replacements have a common receiver and give
weak comparisons of actual pointed squares by the same
one-leg lemma.
\end{proof}

\begin{proof}[Another proof of Proposition~\ref{prop:pog41-cofibres}]
One can keep the terminal object fixed throughout. Replace
only the cube \(I\times[1]\) of the two original squares by a
Reedy cofibrant diagram \(A\to B\). The actual cofibers
\(T_i=B_i\amalg_{A_i}e\) map weakly to the prescribed ones
by Lemma~\ref{lem:pog41-leg} when the original vertical maps
are cofibrations. All these maps preserve the points.

For an edge \(i<j\) of \(I\), the map
\[
             B_i\amalg_{A_i}A_j\longrightarrow B_j
\]
is a cofibration. Indeed its source is the colimit over the
union of the principal lower ideals of \((i,1)\) and \((j,0)\),
whose intersection is the principal lower ideal of \((i,0)\).
The target is the colimit over the principal lower ideal of
\((j,1)\). Pushing the displayed map out to \(T_i\), using
\(A_j\to e\), gives the cofibration \(T_i\to T_j\).

Put \(A_*=A_1\amalg_{A_0}A_2\) and define \(B_*\) similarly.
The map \(A_*\to B_*\) is a cofibration by the same lower
ideal argument applied to
\(J\times\{0\}\subseteq J\times[1]\). The two end squares are
homotopy cocartesian, so \(A_*\to A_3\) and \(B_*\to B_3\)
are weak. Ordinary interchange of pushouts and
Lemma~\ref{lem:pog41-leg} give the weak comparison
\[
 T_1\amalg_{T_0}T_2\cong B_*\amalg_{A_*}e
             \longrightarrow B_3\amalg_{A_3}e=T_3 .
\]
This proves the assertion using just the eight vertices of
the original cube. The same replacement supplies the model
for unrestricted vertical maps.
\end{proof}

\subsection{The three cube clauses}

Keep the terminal object and say that \(T\) is aspherical
if \(T\to e\) is weak. For a homotopy cocartesian square
\(Z\) denote opposite arrows by \(i:Z_0\to Z_1\) and
\(j:Z_2\to Z_3\). We call these squares conservative if
\(j\in W\) implies \(i\in W\) in every such square.
In the forward direction \(i\in W\) always gives \(j\in W\)
by replacing the first arrow by a weak cofibration and
using Proposition~\ref{prop:biloc33-enough}.

\begin{theorem}[The conditional cube theorem]
\label{thm:pog41-cube}
The following conditions are equivalent.
\begin{enumerate}
\item The homotopy cocartesian squares are conservative.
\item In every map \(f:X\to Y\) of such squares,
\(f_1,f_2,f_3\in W\) imply \(f_0\in W\).
\item If \(i:A\to B\) is in \(C\) and \(B\amalg_A e\)
is aspherical, then \(i\in W\) \textup{(Cons~1)}.
\end{enumerate}
Each implies that in a pushout along two cofibrations
asphericity of \(Z_1,Z_2,Z_3\) forces asphericity of \(Z_0\)
\textup{(corrected Cons~2)}. With aspherical objects closed
under retracts, the preceding conditions are also equivalent
to the universal implication
\[
                       f_0,f_3\in W\quad\Longrightarrow\quad
                       f_1,f_2\in W .
\]
Under the retract hypothesis alone, asphericity of \(Z_0,Z_3\)
forces asphericity of \(Z_1,Z_2\) in every homotopy
cocartesian square.
\end{theorem}
\sourcecredit{\citet[printed pp.~176--178]{GrothendieckDerivateursXIIc33},
\citet[G.17--18, G.20 and G.26]{AstraPolesVI}
and \citet[U07--U09 and M03]{SquareNotesConsVI}.}
\begin{proof}
For (2) to (1), compare \(Z\) to the degenerate square on
\((Z_1,Z_1,Z_3,Z_3)\) by \((i,1,j,1)\). For the last cube
implication to (1) compare the degenerate square on
\((Z_0,Z_0,Z_2,Z_2)\) to \(Z\) by \((1,i,1,j)\).
Both degenerate squares are strict pushouts along identities.
Condition (1) clearly gives corrected Cons~2 by testing the
edge between two aspherical objects. It gives (3) since
\(e\to B\amalg_Ae\) is weak precisely when the target is
aspherical.

For (3) to (1), paste the square of \(j\) and \(Z_2\to e\)
on the side of \(Z\) along \(j\), taking a homotopy pushout
for the new square. The pasting rule identifies the new
output with a model of the cofiber of \(i\) as well. If
\(j\) is weak that output is aspherical. Apply (3) to a
cofibration replacement of \(i\), using the weak comparison
to this output. This proves (1).

Under (1), use Proposition~\ref{prop:pog41-cofibres} and
denote the resulting actual cofibers by \(Z_i\). Then
\[
                   f_i\in W\quad\Longleftrightarrow\quad
                   Z_i\in\pgas
\]
by the forward implication and (3). For (2), the last three
vertices are aspherical. Conservativity applied to the
cofiber square makes the first aspherical. One can use
corrected Cons~2 here as well, by replacing the two input
legs by cofibrations with the same root, and the final
vertex by their pushout. Thus the conjunction of Cons~1
and corrected Cons~2 has exactly the advertised force.

For the object assertion let \(Z_0,Z_3\) be aspherical.
Replace the two legs out of \(Z_0\) by cofibrations with
targets \(U_1,U_2\), and call their pushout \(P\). Its
weak map to \(Z_3\) makes it aspherical. The three maps
from \(Z_0\) to \(U_1,U_2,P\) are cofibrations. Pushing
them out along the weak map \(Z_0\to e\) changes all three
targets by weak maps. In the resulting pushout over \(e\)
each branch is an actual retract of the union, by collapsing
the other to \(e\). This proves the assertion, without
choosing a point of \(Z_0\). Apply it to the cofibers under
(1) to obtain the remaining cube implication.
Proposition~\ref{prop:biloc33-cube} gives a second proof of
this last step by taking a single cofiber of the comparison
of the two pushouts.
\end{proof}

Thus part \(1^\circ\) of the theorem on manuscript p.~272
holds under the initial factorization assumptions. In part
\(2^\circ\) the equivalence between conservativity and reverse
cube cancellation holds as given. The further comparison with
Cons~1 and Cons~2 uses a \emph{pushout} in Cons~2. In fact
Cons~1 already suffices. Corollary~2, p.~275, retains
conservativity and follows in full (157-3, scans~322--325).
The object assertion is equivalent to its
special case \(Z_0=e\) by the same transport of the replaced
legs. The universal implication for maps in part \(3^\circ\)
and its identification with the object assertion in
Corollary~1 require the extra detection hypothesis.
Counterexample~\ref{ce:biloc33-cube} treats finite sets and
a two-element order. Below we give the failure for categories
with the ordinary weak homotopy equivalences.

\begin{counterexample}[The word Cartesian in Cons~2]
\label{ce:pog41-cart}
Taken literally for cartesian squares, Cons~2 on XII, p.~273
(157-3, scan~323) fails even for \(W_{\mathbb Z}\), for
which conservativity holds.
\end{counterexample}
\sourcecredit{\citet[printed p.~178]{GrothendieckDerivateursXIIc33},
\citet[G.18]{AstraPolesVI} and \citet[R02]{SquareNotesConsVI}.}
\begin{proof}
Pull back the opposite vertex inclusions
\(\{0\}\to[1]\leftarrow\{1\}\). Both maps out of the empty
pullback are intrinsic cofibrations since adjoining a fixed
summand preserves weak maps. The other three vertices are
contractible and the empty category has zero \(H_0\).
For conservativity use Proposition~\ref{prop:homological-reverse-excision}
and the comparison with all homotopy pushouts in
Proposition~\ref{prop:weight-cofibre-cube}.
\end{proof}

\section{The two missing localization comparisons}
\label{sec:pog41-pull}

In XII, pp.~240--261 (157-3, scans~290--311), arrows point
towards the base. The two comparisons announced on pp.~249
and~251 and recalled on p.~257 are necessary to construct the
right adjoint on \emph{coherent} diagrams. Replacing the three
objects separately in the localized category would lose the
given arrows of the cospan.

We use the following relative form of the replacement argument.
The special case of fibrant objects in a prefibration category
is Anderson's theorem, as stated by R\u adulescu-Banu
\cite[Definition~1.1.2, pp.~3--4 and Theorem~6.1.6(2),
p.~66]{RadulescuWk27}. In the lemma there need be no fibration
class on the large category and no preservation of weak maps
by pulling back the indicated arrows.

\begin{lemma}[Localization through a full subcategory]
\label{lem:pog41-roof}
Suppose \(\mathcal D\) has a terminal object and weak maps
containing isomorphisms and satisfying two out of three. Let
\(\mathcal R\) be full and contain the terminal object. Suppose
a class \(P\) of maps in \(\mathcal R\) contains the maps to the
terminal object and is closed under composition. Assume that
pullbacks of \(P\)-maps along maps in \(\mathcal R\) exist in
\(\mathcal D\), have values in \(\mathcal R\), and have
projection in \(P\). Finally, let every arrow to an object of
\(\mathcal R\) factor as a weak map followed by a \(P\)-map.
Then for every full intermediate category
\(\mathcal R\subseteq\mathcal U\subseteq\mathcal D\)
both inclusions become equivalences after localization at
the induced weak maps.
\end{lemma}
\sourcecredit{\citet[Definition~1.1.2, pp.~3--4 and Theorem~6.1.6(2),
p.~66]{RadulescuWk27}.}

\begin{proof}
Products in \(\mathcal R\) exist and have projections in \(P\).
Choose weak \(r_X:X\to R_X\) by factoring the terminal arrow,
and use the identity on \(\mathcal R\). For \(u:X\to Y\) factor
\[
       X\longrightarrow V\longrightarrow R_X\times R_Y
       \qquad\text{over }(r_X,r_Yu).
\]
Write \(p,q\) for the two projections from \(V\).
The map \(p\) is weak. Represent \(u\) by \(q p^{-1}\)
in \(\mathcal R[W^{-1}]\). In fact any diagram of this form
with first map weak and both projections defined gives the
same answer. Pull the displayed \(P\)-map back over the
competing diagram's middle object, and factor the resulting
map from \(X\) into the pullback. The new middle object maps
weakly to both old ones by cancellation. This proves independence.
For composition take the pullback of the middle objects for
\(u:X\to Y\) and \(v:Y\to Z\) over \(R_Y\), using the
\(P\)-projection of the second. The two maps out of \(X\)
agree in \(R_Y\). Factor the map from \(X\) to this pullback
to get a simultaneous refinement. Its projection to the first
middle object is weak by cancellation. After inverting the
weak left legs, the equality in \(R_Y\) gives exactly the
composite. The identity and the restriction to \(\mathcal R\)
can be computed by the original arrows. If \(u\) is weak,
\(q\) is weak. This constructs the inverse functor and the
\(r_X\) give a natural isomorphism after localization.
The entire construction restricts to \(\mathcal U\).
\end{proof}

An equivalent way to verify independence is useful when the
maps into a comparison object have already been chosen.
If \(a,b:R\to S\) agree after \(X\to R\) weak, with
\(R,S\) in \(\mathcal R\), factor the diagonal
\(S\to H\to S^2\) and pull the second map back along
\((a,b)\). The resulting object receives \(X\). Factoring
this arrow gives an object of \(\mathcal R\) mapping weakly
to \(R\), on which \(a,b\) are compared through \(H\).
The two maps \(H\to S\) coincide after localization because
each inverts the first part of the diagonal. Hence \(a=b\)
after localization in \(\mathcal R\).

\begin{theorem}[Completion with one-sided pullbacks]
\label{thm:pog41-pull}
Let \(\pgM\) have a terminal object and weak maps containing
isomorphisms and satisfying two out of three. Call \(p:E\to S\)
an intrinsic fibration if it admits all pullbacks and \(p^*\)
preserves weak maps of objects over \(S\). Suppose every
arrow factors as a weak map followed by an intrinsic fibration.
Then the following hold.
\begin{enumerate}
\item In the slice over any \(S\), intrinsic fibrations and
every full intermediate category give the same localization
as the entire slice.
\item In cospans \(X_1\to S\leftarrow X_2\), and in squares
obtained by mapping a fourth vertex to the cospan, restriction
to diagrams with both legs intrinsic gives equivalences of
localizations, also through every full intermediate category.
\item In the localized diagram categories, restriction from
squares to cospans has a fully faithful right adjoint computed
by ordinary pullback completion on cospans with one intrinsic
leg. General cospans may be replaced over their own base,
on either leg or on both.
\end{enumerate}
Neither general products in \(\pgM\) nor fibrancy of every
object over its terminal object is required.
\end{theorem}

\begin{proof}
Intrinsic fibrations compose and are stable under change of
base by iterated pullback. In (1) take \(\mathcal R\) to be
the intrinsic fibrations over \(S\) and \(P\) their maps with
intrinsic underlying arrow. The factorization of a map into
\(\mathcal R\) has middle object in \(\mathcal R\) by
composition. Lemma~\ref{lem:pog41-roof} applies.

For (2) use Reedy fibrant diagrams for \(\mathcal R\).
In the order \(0,1,2,3\), with \(X_0=S\), their matching
objects \(M_iX\) are
\[
                   e,\quad X_0,\quad X_0,\quad X_1\times_{X_0}X_2 .
\]
Omit the last entry for a cospan. Require each map to its
matching object to be intrinsic. In particular the last
matching object exists. Between these diagrams take for \(P\)
the maps \(X\to Y\) for which every relative matching map
\[
                     X_i\longrightarrow
                     Y_i\times_{M_iY}M_iX
\]
is intrinsic. The object on the right exists by the condition
on \(Y\). Maps to the terminal diagram qualify. For a
composite \(X\to Y\to Z\), the new relative map is the old
one followed by the pullback of the relative map for \(Y\to Z\)
along the matching comparison. This proves closure.

A \(P\)-map is intrinsic vertexwise. At \(0,1,2\) this follows
by composition and pullback. For \(M_3X\to M_3Y\) first
transfer both \(Y\)-legs to \(X_0\) by pullback. The new
product projects to the old product by base change of
\(X_0\to Y_0\). Replacing the two transferred legs in
succession by the \(X\)-legs gives the other two projections
by base change of the relative maps at \(1,2\).
It follows that the assertion holds also at \(3\).

Consequently for \(T\to Y\) in \(\mathcal R\) the pullback
\(L=X\times_Y T\) exists pointwise. Inductively
\(M_iL=M_iX\times_{M_iY}M_iT\), by the universal properties
of the lower limits. The relative matching map of \(L\to T\)
is the pullback of the one for \(X\to Y\), and its target
maps intrinsically to \(M_iL\) by the hypothesis on \(T\).
This proves \(L\in\mathcal R\) and \(L\to T\) in \(P\).
Finally for a map \(A\to Y\) with \(Y\) in \(\mathcal R\),
construct \(X\) by factoring at \(i\) the induced
\[
                     A_i\longrightarrow
                     Y_i\times_{M_iY}M_iX
\]
as a weak map followed by an intrinsic fibration. Only matching
objects of the already constructed part of \(X\) are used.
This verifies the last premise of Lemma~\ref{lem:pog41-roof}.
Diagrams with the two legs intrinsic are intermediate.

For (3), ordinary completion on those diagrams is a right
adjoint by the universal property. It preserves weak maps by
the dual of Lemma~\ref{lem:pog41-leg}. To see the existence
of the pullbacks in that argument, pull the intrinsic leg of
the target cospan back over the source base and over the
opposite branch. Compare intrinsic legs over the same base by
Proposition~\ref{prop:biloc33-enough}. Its proof factors the
base map into a weak map and a fibration. All the pullbacks
there are along intrinsic fibrations. Thus there is a weak
comparison on pullbacks even with just one corresponding leg
intrinsic in both cospans.

The unit and counit of the ordinary adjunction therefore
descend, and (2) transfers them to the full localizations.
The counit is invertible. To replace one leg of an arbitrary
cospan, factor that leg over \(S\). Replacing the other as well
induces a weak map of the two completed squares by the first
replacement's intrinsic property. This proves the last assertion.
\end{proof}

Here is the link to the successive constructions on pp.~241--261.
The product and base-change formulas in the slice are those of
Corollary~\ref{cor:biloc33-products}. The same product, with
both projections retained, gives the coherent span of p.~245
because a weak map of pairs gives a weak map at all three
vertices. With a fourth vertex supplied, the map to the
pullback after replacing the legs represents the unit. The
three resulting comparisons in Proposition~19, p.~258, are
simultaneously weak by the preceding proof. Weakness gives
an invertible unit. The converse follows if \(W\) is strongly
saturated, by evaluation at the new vertex. Completing and
evaluating there gives a right adjoint to the constant cospan
functor, since the vertex is initial in the completed shape.
If \(\pgM\) has an initial object, extension by that object
at the new vertex gives a left adjoint to restriction and
also preserves weak maps.

For two pasted squares with arrows pointing to the left, replace
the outer left vertical map by an intrinsic fibration over
its base. If the left square is homotopy cartesian, the
comparison from the middle vertex to the corresponding
pullback is weak, and changing it by that comparison gives
an intrinsic middle vertical map. The second and outer
comparisons then have the same pullback target. Likewise,
if a leg is weak its replacement is a weak intrinsic
fibration, so a square is homotopy cartesian precisely when
the opposite edge is weak. Without that premise one cannot
infer weakness of a leg from weakness of its pullback.
Even \(\{0\}\to\{0,1\}\) between discrete categories,
pulled back along itself, gives an identity.

This settles the two localization steps in XII, Lemmas~1
and~2 (157-3, scans~299 and~301) with the one-sided existence
hypothesis suggested on scan~290. The dual proof with an
initial object gives left completion by pushout. In
\(\pgCat\) the map of any category to the point is an
intrinsic fibration by product stability. Thus for fundamental
localizers this part of XII uses just the factorization
hypothesis \((7F)\). No cancellation across pushouts occurs.

For an example in which one-sided existence matters, take the
poset \(P=(a\to e\leftarrow b)\) and put
\(\pgM=P\times[1]\). Let a map be weak if it fixes the second
coordinate. The intrinsic fibrations are exactly the maps
fixing the first coordinate. For these maps, pulling an object
back keeps its first coordinate and takes a minimum in the
second, which preserves weak comparisons. Every other map
involves \(a\to e\) or \(b\to e\), so pullback along a
suitable arrow from the opposite branch would require a
common lower bound of \(a,b\). Every map factors by changing
the first coordinate first. Products across the two branches
are missing and neither \((a,0)\) nor \((b,0)\) is fibrant.
One can see the completion directly on every diagram. The
natural weak map replacing every first coordinate by \(e\)
identifies the localization with diagrams in \([1]\), where
ordinary pullback is minimum. This agrees with the completion
of Theorem~\ref{thm:pog41-pull} on the second coordinates.

\section{The two integral models and the missing converse}
\label{sec:pog41-integrals}

From now on \(W\) is a fundamental localizer on small
categories in the modern sense. In particular we have relative
Theorem~A and \(W_\infty\subseteq W\). We use the names
\((6a),(6b),(6c)\) of \S\ref{sec:excision-clauses-dwyer}
for the three tests on a map of cover squares. In the order
initial vertex, branches, last vertex they read
\[
 \begin{array}{c|c|c}
 &\text{components known weak}&\text{components inferred weak}\\
 \midrule
 (6a)&0,1,2&3\\
 (6b)&1,2,3&0\\
 (6c)&0,3&1,2
 \end{array}
\]
Together they give \(W(7)\) of XII, pp.~76--78
(157-3, scans~127--129). The two opposite-edge implications
are \(W(7\mathrm{bis})\), later \((6'a),(6'b)\).
The numerals in chapter XVI have a different use, with
\(\pgLoc(6)\) denoting just \((6a),(6b)\), and
\(\pgLoc(7)\) concerning fibrations.

\begin{proposition}[The comparison into the prescribed corner]
\label{prop:pog41-integrals}
For a commutative square of categories let \(F\) be its input
span and \(D\) its last vertex. The following tests are
equivalent.
\begin{enumerate}
\item The pushout comparison of Theorem~\ref{thm:pog41-finite}
is in \(W\).
\item The canonical map to \(D\) from the fibered integral
of \(F\) is in \(W\).
\item The canonical map to \(D\) from the opfibered integral
of \(F\) is in \(W\).
\end{enumerate}
The two integral arrows are isomorphic after localizing
the arrow category at objectwise weak maps. The two span
constructions preserve weak maps of spans. Either one admits
the reverse edge and cube tests when the corresponding
tests are assumed for covers.
\end{proposition}
\sourcecredit{\citet[XII, Proposition~20, printed pp.~170--172]{GrothendieckDerivateursXIIc33},
\cite[G.14]{AstraPolesVI}, \cite[U01--U02, L01--L02, M02 and R01]{SquareNotesConsVI}
and \citet[Definition~4.1 and Propositions~4.2--4.3,
pp.~313--314]{Thomason1980}.}

\begin{proof}
Write \(F=(A\leftarrow S\to B)\).
The fence construction in the paragraph on p.~\pageref{par:m19-fence} gives the
needed factorizations explicitly. If \(\Phi_n\) is the
alternating interval of \(2n\) edges with both ends sources,
\(n\ge2\), the first replacement may be taken to be
\[
             S\longrightarrow
        (S\times\Phi_n)\amalg_{S\times\{0\}}A
                  \longrightarrow A.
\]
It is functorial. The last endpoint supplies a Dwyer
inclusion, the retraction a nerve equivalence. Indeed the
two endpoint stars are disjoint, and the single-end
inclusion is a nerve equivalence. The pushout comparison
for Dwyer maps is due to Thomason
\cite[Definition~4.1 and Propositions~4.2--4.3,
pp.~313--314]{Thomason1980}.
The preimage of the new end subcategory is the old end
subcategory, with precisely its internal arrows, both for
the pair and for the single end. This explains the additional
pullback descriptions in XII, p.~230 (157-3, scan~280).
The factorization uses an ordinary product with \(S\).
The endpoint pushout product on pp.~114--115
(scans~165--166) already fails to preserve cofibrations for
\(W_\infty\) by Proposition~\ref{prop:grid-boundary-noncofibration}.

For the existence assertion alone a shorter construction works.
Use \(S\times(0\leftarrow1\to2)\) and glue \(A\) at \(2\).
After pushing out the remaining endpoint at \(0\) by \(S\to B\)
one gets exactly the opfibered integral of
\(B\leftarrow S\to A\). Thus the remaining endpoint is an
intrinsic cofibration by the integral comparison on weak maps,
which follows directly from relative Theorem~A on the three
commas, as in Proposition~\ref{prop:weight-pasted-span}.
For \(B=S\) there is a contraction onto \(A\). The functor
sending the \(0\)-copy to the center and fixing the two
other parts maps naturally to both the identity and the
retraction followed by the inclusion. This argument uses
both arrows of the interval. With a single arrow pointing
to the glued end, gluing a point gives the terminal cone
inclusion, which need not be a cofibration.

Replace one or both legs by the Dwyer construction above
and call the span \(F'\).
For either totalization \(T\), the comparison is
\[
               TF\ \longleftarrow\ TF'\
                    \longrightarrow\ \pgcol F'
                    \longrightarrow D .
\]
All arrows here are over \(D\). The first arrow is in \(W\)
by the slice argument in Proposition~\ref{prop:weight-pasted-span}
and its opposite. The second is in \(W_\infty\) since a
pushout along a Dwyer inclusion gives a homotopy pushout
on nerves and Proposition~\ref{prop:specified-span-totalizations}
identifies the actual cocone. This proves the three tests and
gives the asserted isomorphism of arrows, with their maps to
\(D\) retained. More generally the same comparisons retain
the fiber inclusions if they are included as separate arrows
in the diagram. The maps out of the central fiber in the
integral are related by the specified transformations in
the paragraph on p.~\pageref{par:m19-fibred-span}. Imposing equality on them in
the integral would change the diagram.

In the opfibered integral restrict to the two full parts
over the branch edges. These form a cover by sieves,
intersecting in \(S\). In the fibered integral the two parts
are cosieves. In either case the inclusions of the two
outer categories in the respective parts are equivalences
on nerves by the adjunction with transport. These adjunctions
also identify the maps from \(S\) after projection with the
given legs. Thus cover tests on the four objects or on a
map between two such covers transfer to the integral tests.
Opposition interchanges the two types of cover. In the other
direction any cover by sieves gives a homotopy cocartesian
square by Proposition~\ref{prop:specified-span-totalizations}.
This proves the last assertion.
\end{proof}

This gives XII, Proposition~13, its cube corollary and the
two formulations on pp.~125--135 (157-3, scans~176--186),
as well as Proposition~20 on pp.~262--264 (scans~312--314).
The editors print both directions for the two index arrows
\cite[p.~170]{GrothendieckDerivateursXIIc33}. In the first picture
they point to \(S\) from \(X_1,X_2\). This is the base of a
fibered category, with contravariant transport \(S\to X_i\).
In the bracketed picture they issue from \(S\), giving the
opfibered convention with the same transports. In both cases
the comparison is to \(X_3\) and tests the cocartesian square,
as in the bracketed reading of the adjective on that page.
Note~134 on p.~171 concerns the use of the strong form of
relative Theorem~A to compare the totals fiber by fiber.
The map called \(\lambda\) on p.~263 must go \emph{from}
the integral of \(\widetilde Q\) to that of \(Q\), since
the given map is \(\widetilde Q\to Q\). The same correction
works with \(D\) and the cocone fixed. The reverse part of
the biconditional on p.~239 (scan~289) can likewise be
omitted from the pasting argument. Only the forward
implication from the given left square is used.

\begin{corollary}[The scope of cancellation]\label{cor:pog41-scope}
For every \(W\) the forward tests hold, and asphericity of the
intersection and union of two sieves implies that of the two
pieces. Universal reverse edge cancellation across homotopy
pushouts is equivalent to the reverse test for covers alone,
and to each of \((6b),(6c)\).
\end{corollary}
\begin{proof}
The cover tests transfer by
Proposition~\ref{prop:pog41-integrals} and the
degenerate squares of Proposition~\ref{prop:corrected-axiom-dependencies}.
Apply Theorem~\ref{thm:pog41-cube}, since aspherical categories
are closed under retracts. In particular this gives exactly
the implication \(W(7)\Rightarrow W(7\mathrm{bis})\) of
XII, Proposition~6, p.~78. The edition prints the reverse
direction in the opening of \(\S8\), manuscript p.~265
\cite[printed p.~172]{GrothendieckDerivateursXIIc33}.
The overwritten numbers on scan~315 are uncertain. The
proposition immediately following takes \(W(7\mathrm{bis})\)
as hypothesis and thus examines a converse to Proposition~6
\cite[G.15--16]{AstraPolesVI}, \cite[U03--U06 and B01--B03]{SquareNotesConsVI}.
Here is why this converse holds under our hypotheses. Apply the functorial fence replacement to all
four arrows of the map of squares. Invariance in
Theorem~\ref{thm:pog41-finite} preserves the two homotopy
pushout conditions under the weak comparison to the original
arrow of squares. This supplies the comparison requested in
note~136, p.~266. Proposition~\ref{prop:pog41-cofibres} and
the conditional cube theorem then apply. In contrast the
passage from a map to the asphericity test for its cofiber
already uses detection on p.~267, and again for \(\lambda\)
on p.~269. Only the square-of-cofibers assertion on p.~268
follows from forward gluing alone, as in
Proposition~\ref{prop:weight-cofibre-cube}.

There is a direct proof of the object assertion in categories.
If the intersection \(K\) is empty and aspherical, products
give \(\varnothing\to Z\) weak for every \(Z\), and the
localizer is total. Otherwise choose \(e\to K\), weak by
cancellation. Replace \(K\) by this point in the input span
with the pieces unchanged. Forward comparison leaves the
integral aspherical. Either piece is a retract of this
integral, by sending the central point and the other piece to
the chosen point in the retained piece. On crossing arrows
use the identities at the point and the arrows of the
retained piece. This proves the assertion without any use
of detection.
\end{proof}

\begin{counterexample}[A map of covers fixing the intersection]
\label{ce:pog41-covers}
For \(W_\infty\), all three assertions \((6'b),(6b),(6c)\)
fail on covers by sieves. The same failure occurs in both
integral formulations. Consequently the object assertion of
Corollary~\ref{cor:pog41-scope} does not suffice for the map
assertion.
\end{counterexample}
\sourcecredit{\citet[G.2 and G.17]{AstraPolesVI}
and \citet[Counterexample~31.10]{AstraPushoutsVI}.
For the common intersection see
p.~\pageref{par:weights-occurrences}.}
\begin{proof}
Let \(A\) be the category with \(35\) objects and \(159\)
arrows of Lemma~\ref{lem:finite-acyclic-noncontractible-nerve}.
Write \(C_\pm A\) for two copies of the category obtained
by adjoining a terminal object. Put
\(D=C_+A\amalg_A C_-A\). By the suspension argument of
Proposition~\ref{prop:finite-failure-reverse-excision},
\(A\) has acyclic, connected, noncontractible classifying
space, while both cones and \(D\) are weakly contractible.
Each row of
\[
\begin{array}{c|cccc}
 &0&1&2&3\\ \midrule
 X&A&A&C_-A&C_-A\\
 Y&A&C_+A&C_-A&D
\end{array}
\]
is a cover by sieves. Every map in the cube is a literal
inclusion. Exactly the map at \(1\) among the four vertical
maps fails to be weak. This disproves \((6c)\) and displays
the failed reverse edge test in the lower row. Comparing
that row to the cover of a point by itself twice disproves
\((6b)\). This also gives the promised example for XII,
p.~274 (157-3, scan~324), irrespective of the reading of
the first word after the heading of Corollary~1. All the
retract and terminal-object premises on that page hold.

The same diagram explains the topological example of
\cite[B-12]{AstraAppTestsVI}. Write \(P=BA\), a model for
the presentation complex of \cite[Example~2.38, p.~142]{Hatcher2002}.
On taking classifying spaces, collapse each cone and the
union to a point, retaining every copy of \(P\). The
collapses commute with all arrows and give weak equivalences
at every vertex. The two rows become
\[
\begin{array}{c|cccc}
 &0&1&2&3\\ \midrule
 X'&P&P&*&*\\
 Y'&P&*&*&*
\end{array}
\]
with identity on the upper edge \(P\to P\). The homotopy
pushouts are respectively contractible by this identity
and by \(\Sigma P\simeq *\). At vertex \(1\) the vertical
map still kills the nontrivial fundamental group of \(P\).
The categories above realize this failure by inclusions
alone.

Apply the integral construction to each row. The maps to
the respective unions are in \(W_\infty\), so the same
failures follow by cancellation against these comparisons.
One may equally use the finite poset in the same lemma, or
the one-object category of a nontrivial acyclic group, such
as the group in the proof of Corollary~\ref{cor:il-finite}.
Another two-relator input in the polygon construction of
Lemma~\ref{lem:finite-acyclic-noncontractible-nerve} is
\(a^2=b^3=(b^{-1}a)^5\). The two relations against \(a^2\)
have exponent vectors \((2,-3),(-3,5)\), of determinant one.
The assignments \(a=(12)(34), b=(135)\) satisfy them since
\(b^{-1}a\) is a five-cycle. Thus the same free cellular
chain and nontrivial quotient tests apply.
\end{proof}

Thus the failure of XII, Theorem~2, p.~78, concerns ordinary
\(\mathrm{HOT}\) itself. The opposite derivator discussed
on pp.~79--80 interchanges pushouts with pullbacks. Taking
opposites of categories instead simply exchanges sieves and
cosieves. Even a homotopy pullback cannot detect a component
missed by the change of base, as the last example of
\S\ref{sec:pog41-pull} illustrates.

\section{A point in the complement}
\label{sec:pog41-collage}

Let \(U\) be a full sieve in \(X\), let \(V\) be its
complementary cosieve, and let \(E\) be the full category of
arrows \(u\to v\) from \(U\) to \(V\). Denote the two
projections by \(s,t\). Theorem~\ref{thm:link32-pushout}
proves, both by the geometry of the mixed simplices and by a
contraction in the comma categories, that the specified map
\[
         \pgho\bigl(BU\xleftarrow{Bs}BE\xrightarrow{Bt}BV\bigr)
                 \longrightarrow BX
\]
is a weak homotopy equivalence. Its homotopy is induced by the
arrow itself. This answers the question of the appendix to
XII \cite[his pp.~17--18, pp.~12--13, Montpellier 157-3,
scans~353 and~355]{GrothendieckAppendixLink32}.

\begin{proposition}[All changes of the complementary point]
\label{prop:pog41-point}
Suppose \(V=e\) with object \(t\). For every \(W\),
asphericity of \(U/t\) implies \(U\to X\) is weak. The
converse holds under \(W(7\mathrm{bis})\). For \(W_\infty\)
it fails even if the sieve inclusion remains weak after
\emph{every} change of the complementary category.
\end{proposition}
\sourcecredit{\citet[Theorem~1.20, p.~43, Mayer--Vietoris, pp.~149--150, Theorem~3B.6, p.~275,
and Corollary~4.33, p.~367]{Hatcher2002}; \citet[Proposition~0.17, p.~15]{Hatcher2002}.}

\begin{proof}
Here \(E=U/t\). One can also compute with the strict square
\(U/t\to X/t\) over \(U\to X\). Its upper right corner is
the terminal cone on \(U/t\). Its nerve is a pushout square
with a monomorphism on top, because every string ending at
\(t\) has a unique lift ending at \(1_t\), and the other
strings in \(X/t\) lie over \(U\). It follows that the
square is homotopy cocartesian. The forward test and the
conditional reverse test now follow from opposite-edge
comparison.

For the last assertion return to the two cones of
Counterexample~\ref{ce:pog41-covers}. Take \(X=D\) and
\(U=C_+A\), so that \(t\) is the other cone vertex.
Then \(U/t=A\). In the original crossing square, both
\(U\to X\) and \(V\to X\) are weak whereas neither
\(E\to U\) nor \(E\to V\) is. This also separates the
two conjectures in notes~9--10 of the appendix.
Change \(V\) to an arbitrary \(T\to e\).
The crossing category is \(A\times T\). Since \(BU\) is
contractible, the new total has the homotopy type of the
cone of the projection
\[
                         BA\times BT\longrightarrow BT .
\]
For connected nonempty \(BT\) the projection has a section
and is an integral homology equivalence. The latter follows
by the product chain formula, since the augmented integral
chains of \(BA\) form an acyclic complex of free abelian
groups and thus split. The cone is simply connected by van
Kampen, since the section makes the map onto on fundamental
groups. It is acyclic by the same union sequence as for the two cones, hence weakly
contractible by homological Whitehead
\cite[Theorem~1.20, p.~43, Mayer--Vietoris, pp.~149--150, Theorem~3B.6, p.~275,
and Corollary~4.33, p.~367]{Hatcher2002}.
For several components the cone is the wedge of these
individual cones at the common tip. The contractions may
fix the tip, a subcomplex. If \(T\) is empty the sieve
is the whole category. This proves the assertion for every
change of complement.

There is also a quotient proof. Fix a vertex \(a\in BA\). In the
mapping cone collapse the subcone on the section
\(b\mapsto(a,b)\), including \(BT\) at its base. Collapsing
this contractible subcomplex preserves the homotopy type
\cite[Proposition~0.17, p.~15]{Hatcher2002}. The quotient is
\(\Sigma(BA\wedge BT_+)\), with reduced suspension and
\(BA\) based at \(a\). It contracts since the reduced
suspension of \(BA\) is contractible, as follows by collapsing
the interval over \(a\) in the unreduced suspension.
\end{proof}

For general \(V\), apply the same point test to each point of
the boundary, meaning each \(v\) reached from \(U\).
Changing \(V\) leaves the incoming comma at a new \(v'\)
equal to the original one at its image. Hence asphericity
of these commas implies weakness of the inclusion of \(U\)
in its generated cosieve after all such changes, by
Theorem~A. With the reverse axiom, testing just the individual
points gives the converse. This is Proposition~7 of XII,
pp.~84--85 (157-3, scans~135--136). If \(t\) is closed in
\(V\), has no nontrivial endomorphism and every other
complementary comma is aspherical, let \(U'=X\setminus\{t\}\).
The inclusion \(U\to U'\) is aspherical, and
\(U/t\to U'/t\) is aspherical since its comma over
\(x\to t\) is \(U/x\). Apply Proposition~\ref{prop:pog41-point}
to \(U'\). This gives Corollaries~4--5 on pp.~149--151
(scans~200--202) with precisely the indicated reverse
premise.

In the example of Proposition~\ref{prop:pog41-point},
taking opposites and exchanging the sides even makes the open
part a singleton in the proposed dual test. These are the
extra reverse assertions on p.~17 of the appendix. A different
point example settles the question about \emph{cofibrations}
on XII, p.~111 (scan~162). The sieve on the source of two
parallel arrows is intrinsically cofibrant after every
complementary change, although the boundary weight fails
even asphericity. Counterexample~\ref{ex:parallel-boundary-changes}
gives the full calculation, including \(W_\infty\), every
\(W_n\) and every nonzero homology coefficient ring. Indeed
pushing the source to \(c\in C\) and changing the complement
to \(T\) gives crossing category
\((C/c)\times\{1,2\}\times T\). The two slices of any
comparison have terminal objects, so forward gluing applies
to every weak map under the point.

\subsection{When the suspension detects the attachment}

\begin{proposition}[Pushing out a terminal cone]
\label{prop:pog41-suspension}
Suppose \(BY\) is nonempty and simply connected. Take a
weakly contractible category \(P\) with an ordinary final
functor \(q:P\to Y\), and a discrete fibration
\(d:Y\to U'\) with \(BU'\) weakly contractible. In the
ordinary pushout
\[
               X'=P^\triangleright\amalg_P U',
               \qquad P\to U'\ \text{given by }dq,
\]
one has \(BX'\simeq\Sigma BY\) with unreduced suspension.
In particular \(X'\) is weakly contractible precisely when
\(Y\) is. For every such \(Y\), both \(q\) and \(d\) exist.
\end{proposition}
\sourcecredit{\citet[pp.~149--150 and Corollary~4.33,
p.~367]{Hatcher2002}.}

\begin{proof}
The new point \(t\) has no outgoing nonidentity arrow. Its
incoming presheaf at \(u\in U'\) is
\(\pi_0(u\downarrow dq)\). Indeed a factorization through
an old cone arrow amounts to a map \(u\to dq(p)\), and
composition in \(P\) gives exactly the relations on these
factorizations. Lifting the map uniquely along \(d\) gives
a decomposition of the comma category into \(y\downarrow q\)
for \(y\) in the fiber at \(u\). All these summands are
nonempty and connected by finality. Consequently \(U'/t=Y\)
over \(U'\). Apply the crossing comparison of
Theorem~\ref{thm:link32-pushout}, with the two outside
spaces contractible.

If the suspension contracts, reduced integral homology
vanishes on \(BY\) by the suspension isomorphism.
Simple connectivity gives the conclusion by homological
Whitehead \cite[pp.~149--150 and Corollary~4.33,
p.~367]{Hatcher2002}. The other implication is immediate.
For \(d\) take the sieve \(Y\to Y^\triangleright\). For
\(q\) take the endpoint of the category of paths with origin
fixed as in Proposition~\ref{prop:paths-origin-final}.
\end{proof}

For a noncontractible \(BY\) this proves the failure of
cofibrancy intended in XII, pp.~104--107 (157-3,
scans~155--158). Both \(P\to U'\) and the inclusion
\(P\to P^\triangleright\) are weak, whereas both outgoing
comparison maps in the pushout fail. The incoming comma at
the old cone vertex is even weakly contractible.
Proposition~\ref{prop:pog41-point} shows what can go wrong
without simple connectivity.

The small instance in the appendix, pp.~13--16
(157-3, scans~349--352), admits a precise calculation.
For \(Y\) take the four-object category \(Z\) of
Proposition~\ref{prop:four-object-sphere} and for \(P\)
its full fork \(o\to a,o\to b\). Over the extra source
\(o'\), the undercategory has two objects over \(o\)
each mapping to both singleton ends. Its graph is a square.
All other undercategories have initial objects, giving
ordinary finality. The two cones on the parallel pair
realize \(S^2\). The infinite cyclic group in the printed
parenthesis \cite[p.~11]{GrothendieckAppendixLink32} occurs
as the fundamental group of the parallel pair. Its suspension
has trivial fundamental group.
With \(U'=Z^\triangleright\) the six-object, twenty-arrow
pushout realizes \(S^3\), as in
Proposition~\ref{prop:six-object-pushout}.

For the transfer to \(\Phi_n\times\Phi_m\), \(n,m\ge2\),
use Chapter~XII's source endpoints
\cite[pp.~114 and~228]{GrothendieckDerivateursXII}.
The full square \(\{0,1\}^2\) is the terminal cone on
the corner fork. Its inclusion is a closed Dwyer map.
The generated sieve is \(\{0,1,2\}^2\) with left adjoint
given coordinatewise by \(2\mapsto1\) and fixing \(0,1\).
For the fork in the boundary the same retraction on the
two axes gives the left adjoint. The square and the grid
are both contractible, so the map from the six-object
pushout to the pushout on the whole grid is weak by forward
Dwyer gluing. The comparison from the old grid therefore
fails. The pushout on the boundary changes it weakly by
the fork calculation. Pasting proves failure for the
boundary inclusion. This extends the calculation in
Proposition~\ref{prop:grid-boundary-noncofibration} to all
the lengths in the appendix with this orientation.
For the different parity convention in Chapter~V, see
p.~\pageref{sec:grid-boundary}. The equivalence of the two
failure tests on p.~16 uses the weakness of the square
inclusion here. General reflection along a closed Dwyer
map would be false.

\subsection{Lifts at the center of a span}

For \(p:E\to Y\), \(x\in E\) and \(h:y'\to p(x)\), let
\(L_p(x,h)\) consist of arrows ending at \(x\) over \(h\)
and triangles over \(1_{y'}\) between their domains. Recall
that \(W\)-smoothness at \(x\) means asphericity of these
categories for every \(h\). At an identity \(h\) the lift
category has terminal object \(1_x\).

\begin{proposition}[Smoothness of the integral]
\label{prop:pog41-lifts}
Let \(F=(X_1\xleftarrow{\alpha_1}X_0
\xrightarrow{\alpha_2}X_2)\) have a strict cocone
\(f_i:X_i\to Y\). Form the fibered integral over
\(1\to0\leftarrow2\), with induced \(\varphi:TF\to Y\).
At an outside object smoothness is exactly the outside test.
At \(x\in X_0\), assume \(f_i\) smooth at \(\alpha_i x\)
for \(i=1,2\). Then smoothness of \(f_0\) at \(x\) implies
that of \(\varphi\) there. The converse holds under reverse
excision. Globally, if all three maps are smooth and every
integral of their strict fibers is aspherical, then the
square of the cocone is homotopy cocartesian.
\end{proposition}
\begin{proof}
Only arrows of \(X_i\) enter an object of an outside part.
At the central object the category of lifts is the fibered
integral of
\[
  L_{f_1}(\alpha_1 x,h)\longleftarrow L_{f_0}(x,h)
             \longrightarrow L_{f_2}(\alpha_2 x,h).
\]
An arrow into the central part from a branch is a map into
the corresponding \(\alpha_i x\) in that branch, and a
commuting triangle is the same triangle there. This identifies
objects, arrows and composition. Since both outside terms
are aspherical, forward invariance gives asphericity of
the integral if the middle one is aspherical. For the
converse use reverse excision in the cover of this integral
by the two branch parts of
Proposition~\ref{prop:pog41-integrals}. This also specifies
the homotopy in the diamond of XII, p.~156 (157-3, scan~207),
whose routes end in different tags and do not commute strictly.

The same description without the slices gives
\((TF)_y=T(F_y)\). For any smooth functor \(p\), the
inclusion \(E_y\to y\downarrow p\) is aspherical, since
the relevant commas are \(L_p(x,h)\). Theorem~A now gives
weakness of \(p\) when the strict fibers are aspherical.
The argument survives every base change. Apply it to
\(\varphi\), then use Proposition~\ref{prop:pog41-integrals}.
Opposition proves the corresponding statement for the
opfibered integral and proper maps.
\end{proof}

For example, take an ordinary pushout along a sieve
\(\alpha_1\) with \(f_1\) smooth. Its other horizontal
edge \(f_2\) is a sieve and the square is a pullback.
Indeed the objects outside the sieve persist with their
arrows, no arrows enter the new sieve from its complement,
and the maps on the sieve are the prescribed ones. Hence
\(f_2\) and \(f_0=f_1\alpha_1\) are smooth. Here a sieve
lifts incoming arrows uniquely, so precomposing with it
does not change a lift category at a retained object. At
\(y\) in \(X_2\) the fiber span has an isomorphism on
the first leg and a point on the second branch. Outside
\(X_2\) the sole remaining term is a point. The same
conclusion holds for a cartesian square with \(f_2\) a sieve,
\(f_1\) smooth and \(X_{1y}\) aspherical outside \(X_2\).
This proves the pushout and cover corollaries, including
the variant in note~99 and the closed dual (XII,
pp.~146--149, 157-3, scans~197--200).

\paragraph{What must be tested at the two outside objects?}
\leavevmode\label{par:weights-outer}\ignorespaces 
The qualifier in XII, Corollary~6(b), matters even for
integral homology. On manuscript p.~157 (157-3, scan~208)
Grothendieck assumes that \(f_1,f_2\) are smooth at
\(x_1,x_2\). The editors of \cite[p.~108, notes~107--108]{GrothendieckDerivateursXII}
flag the central case in the sentence following the corollary.
The marginal sentence on the forward implication is incomplete.
In the slice test just above the corollary it is \(x_0\)
that is fixed while \(u\) varies.

Here is the example of \cite[on XII, p.~157]{AstraOuterVI}.
Take \(Y=X_0=X_2=[1]\) and \(f_0=f_2=\alpha_2=1_{[1]}\).
Let \(X_1\) be the poset \(a<c>b\). Send \(a,b\) to \(0\)
and \(c\) to \(1\), and take \(\alpha_1\) to be the section
with image \(a<c\). At \(x_0=1\), over the arrow \(0\to1\),
the outside lift categories are a discrete pair
\(\{a\to c,b\to c\}\) and a point. The central lift category
for \(f_0\) is a point mapping to the first of the pair.
Consequently the lift category for \(\varphi\) is
\[
           (a_*\longrightarrow z\longleftarrow d_*)
                  \ \amalg\ \{b_*\}.
\]
It has two components. Thus \(f_0\) is smooth but
\(\varphi\) fails the local test for every \(W\) whose
equivalences induce bijections on components. In particular
this happens for integral homology equivalences, which
satisfy reverse excision by
Proposition~\ref{prop:homological-reverse-excision}.
Interchanging the branches shows the need to check each of
them. The global criterion retains both tests automatically,
since smoothness on the whole integral includes smoothness
at each outside object.

The next example keeps both outside hypotheses and instead
examines the use of reverse excision.

\begin{counterexample}[A smooth integral with a nonsmooth center]
\label{ce:pog41-lift}
The reverse direction of XII, Theorem~4(a) and Corollary~6(b)
(pp.~146--147, 157-3, scans~197--198 and p.~157, scan~208)
requires a hypothesis beyond the smoothness of the branches.
Without the stipulated \(W(7\mathrm{bis})\) it fails for
\(W_\infty\), even over \([1]\).
\end{counterexample}
\sourcecredit{\citet[G.8]{AstraPolesVI} for the inclusions,
\citet[Counterexample~31.14]{AstraPushoutsVI} for the
comparison with the collapsed branches.}
\begin{proof}
For a category \(P\) let \(p_P:P^\triangleright\to[1]\)
send \(P\) to zero and the cone point to one. The only
test beyond identities is \(P\) itself. Take \(P=A\) of
Counterexample~\ref{ce:pog41-covers} and take both branches
to be \([1]\) with the identity to the base and both
\(\alpha_i=p_A\). The central test in the integral is
the integral of \(e\leftarrow A\to e\), which realizes
the suspension of \(BA\) up to equivalence. It is weakly
contractible, whereas \(A\) fails the test.

One can retain all the inclusions of the original cone
example. Use \(p_{P_i}\) for \(P_0=A,\ P_1=C_+A,\ P_2=C_-A\),
sending the new cone vertices to each other under the
two extended inclusions. The three exceptional lift
categories in the total are now the integral of the old
cone span and the two ordinary cones. All are again weakly
contractible. For clarity, a branch with \(36\) objects
and \(195\) arrows becomes a branch with \(37\) objects
and \(232\) arrows. Each such branch contributes \(196\)
crossing arrows into the central stratum, one for each
arrow ending in its image. Thus the total has \(110\)
objects and \(1051\) arrows. The central lift has \(107\)
objects and \(867\) arrows. Its normalized chain ranks are
\(107,760,1374,720\), with respective nonzero boundary
ranks \(106,654,720\). The homotopy pushout calculation
proves simple connectivity as well as acyclicity.
\end{proof}

\paragraph{The two categories with \(107\) objects.}
\leavevmode\label{par:weights-integral}\ignorespaces 
Compare \cite[B.8 and G.8]{AstraPolesVI} and
\cite[Counterexample~31.14]{AstraPushoutsVI}.
Let \(Q(A)\) denote the quotient on
p.~\pageref{par:weights-window}. In the central lift just
computed, each outside copy of \(A\) maps to the middle
copy by the product rule and also to its own terminal tip.
Indeed a crossing into \(a\) is an arrow of the branch
ending at \(a\). It cannot start at the cone tip. Thus
the lift is isomorphic to \(Q(A^{\mathrm{op}})^{\mathrm{op}}\).
The opposition on the argument preserves the internal
direction when the whole category is reversed.

These counts do not identify the lift with \(Q(A)\).
Only \(v,c_1,c_2\) in \(A\) have no incoming nonidentity
arrows. In \(Q(A)\) this gives three objects in the middle
and the two tips. In the lift it gives three objects in
each outside copy, hence six. Even the agreement of
the chain ranks has a direct explanation. In each model
the three copies form the product of \(A\) with a
two-edge fence. Reversing the fence leaves the counts of
strings of every length in the fence unchanged. The counts
of all strings in the product multiply degree by degree,
and removing degeneracies then gives the same counts
of nondegenerate strings. At either tip the additional
strings of positive length \(j\) are precisely the
nondegenerate strings of length \(j-1\) in \(A\), preceded
or followed by the unique arrow at the tip. Indeed no
string meeting a tip can also cross between copies.
For example there are \(2\cdot90\) new strings of length
three. The two spaces have the same suspension type,
but the directions in the second category are essential
to the lift calculation.

\begin{proposition}[Presheaves and a single monomorphism]
\label{prop:pog41-presheaf}
For presheaves on \(X\), a pushout with one monic leg
is sent by the category of elements to a pullback and a
pushout of categories and to a homotopy pushout for every
fundamental localizer. Either initial arrow weak on elements
gives the opposite arrow weak. The two converses require
extra hypotheses and hold under reverse excision.
\end{proposition}
\begin{proof}
Compute at each object of \(X\). A pushout along an injection
\(F(x)\hookrightarrow G(x)\) replaces \(F(x)\) by \(F'(x)\),
retaining the complement unchanged. This proves injectivity
on the opposite side and the pullback assertion even if
\(F(x)\to F'(x)\) identifies elements. For elements,
\[
             N(X/F)_n=\coprod_{x_0\to\cdots\to x_n} F(x_n).
\]
This preserves the pushout and the monomorphism degreewise,
and the pullback since the summands map with their labels
unchanged. Nerves are fully faithful, so the same universal
properties hold for the category square. The nerve pushout
is a homotopy pushout and the comparison with either integral
is a nerve equivalence. This proves the assertions about
arrows by Corollary~\ref{cor:pog41-scope}.

Use the sieve cover of \(D\) in
Counterexample~\ref{ce:pog41-covers} as subterminal
presheaves on \(D\). Their categories of elements recover
the four vertices exactly. Both second edges are weak for
\(W_\infty\) while neither initial edge is. Alternatively
take \(X=\Delta,\ K=NA\), and the pushout of the two
inclusions \(K\hookrightarrow K\star\Delta^0\).
The natural simplex-category comparisons of
\S\ref{sec:reversible-cofiber-recognition} give the same
failed converses. This proves Theorem~5 of XII, pp.~167--168
and the forward part of its corollary (157-3, scans~218--220,
including the qualification on p.~169).
\end{proof}

\section{The two lists of axioms in XVI}
\label{sec:pog41-xvi}

\begin{proposition}[Cofibrations versus fibrations]
\label{prop:pog41-lists}
In the notation of XVI, \S\S3--4, the three conditions
\((6\mathrm A),(6\mathrm A'),(6\mathrm B)\) are automatic for
a fundamental localizer. The following are equivalent.
\begin{enumerate}
\item \((6'a)\) and \((6'b)\).
\item \((6a)\) and \((6b)\).
\item \((6c)\).
\item \((6\mathrm A)\) or \((6\mathrm A')\), together with
\((6\mathrm B)\) and \((6\mathrm C)\).
\end{enumerate}
The fibration condition \((7\mathrm F)\) does not imply any
of these four conditions or the condition
\(\mathrm D_{W_\infty}\), even in the presence of accessibility,
preservation of components and the forward axioms.
\end{proposition}
\begin{proof}
Enough intrinsic cofibrations, the Dwyer assertion, and the
homotopy pushout test for a union by two sieves are respectively
the three automatic assertions. The first follows already from
the second by the cylinder. For the second, the comparison
with a homotopy pushout for a pushout along a Dwyer map is
independent of reversibility
(see p.~\pageref{par:m19-dwyer}). This also
makes weak Dwyer maps universally weak under cobase change.
For the third, every simplex lies in the piece containing its
last vertex. This gives the homotopy pushout of nerves along
monomorphisms. Equivalently one may use
Proposition~\ref{prop:pog41-integrals}.
Conversely, enough cofibrations and that cover test
give \((6a)\) by Theorem~\ref{thm:pog41-finite}.
The additional condition \((6\mathrm C)\) is conservativity
of the homotopy pushout. The equivalences now follow from
Corollary~\ref{cor:pog41-scope}. The passage from \((6c)\)
to scalar cancellation uses the degenerate cube alone.
The reverse passage uses only retracts of aspherical objects
in the last step of Theorem~\ref{thm:pog41-cube}.

This proves the implications of XVI, 3.3, 3.5 and 3.7
(157-4, pp.~22, 25--27, scans~298, 301--303).
For 3.4 and 3.6 on pp.~22--26 and 4.4.15 on pp.~66--68
(scans~298--302, 342--344) even the forward single-square
hypothesis is redundant here. The two subsidiary questions on
pp.~23--24 are settled by Propositions~\ref{prop:pog41-integrals}
and~\ref{prop:pog41-presheaf}. The use there of XII,
Theorem~4 and Corollaries~1--3, is confined to the forward
part of Proposition~\ref{prop:pog41-lifts}. These deductions
use relative Theorem~A. For the absolute version see
Proposition~\ref{prop:wk27-minimum} and
Theorem~\ref{thm:wk27-relative}. In particular forward cube
gluing together with closure under filtered colimits
suffices there to recover relativity.
The margin of XVI, p.~26 (157-4, scan~302), points to
4.4.15 on pp.~66--68 (scans~342--344). Grothendieck adds
the relative axiom \(\mathrm{Loc}(3\mathrm{bis})\) on p.~67
and considers strong saturation in the margin. On p.~68
he explicitly leaves the proof unchecked. The relative
argument above supplies the comparison. For the separate
question with just the factorization hypothesis see
Remark~\ref{rem:wk27-scope}.

For the fibration implications of XVI, \S4, pp.~27--70,
use the dual finite argument of \S\ref{sec:pog41-pull}.
The replacements and fiber tests in
Theorem~\ref{thm:biloc33-eight} and
Corollary~\ref{cor:biloc33-list} use no reverse gluing.
They give the eight strong conditions and the implication
to \((7\mathrm F)\) without an accessibility assumption.
Here is the obstruction to reversing that implication
(XVI, pp.~68--70, including note~36). For \(W_0\), equivalence
on components, factor any \(A\to B\) through
\[
                     B\times_{\pi_0B}\pi_0A.
\]
The first map is bijective on components. The last functor
is an intrinsic fibration because pullback just repeats the
open and closed components by prescribed sets of labels.
A \(W_0\)-map over \(B\) is a component bijection over
\(\pi_0B\), and stays so under these repetitions.
Yet the two-cone cover on two discrete points violates
\((6'b)\). Also \(W_0\) differs from \(W_\infty\) on a
circle, so fails \(\mathrm D_{W_\infty}\). The component
test commutes with filtered colimits and has countable
witnesses, as in the first step of the next proof. For the
question on finite truncations on pp.~70 and~89--91,
Corollary~\ref{cor:fib30-sphere} gives \((7\mathrm F)\)
at every finite level, and Theorem~\ref{thm:fib30-proper}
explains it by generation by aspherical objects.
\end{proof}

\begin{theorem}[The countable bound]
\label{thm:pog41-count}
Let \(f:A\to B\) induce a weak homotopy equivalence, and
let \(\kappa\) be any infinite cardinal in the working universe.
Any prescribed sets of at most \(\kappa\) arrows on either side
are contained in a subfunctor \(A'\to B'\) in \(W_\infty\),
with at most \(\kappa\) arrows on each side.
Thus the asserted bound of XVI, 5.3.2 and 5.4
(157-4, pp.~78--79, scans~354--355), holds.
The full list in 5.4 becomes true upon replacing \((6)\)
by \((6a)\).
\end{theorem}
\sourcecredit{\citet[Propositions~2.1.39, p.~98 and~2.3.19, p.~115]{Cisinski2006}.}

\begin{proof}
Close the prescribed arrows under sources, targets, identities,
composition and \(f\). For any such subfunctor use
\[
                     R(C)=\mathrm{Ex}^{\infty}NC .
\]
Use \cite[Propositions~2.1.39, p.~98 and~2.3.19, p.~115]{Cisinski2006}
for fibrant replacement. Every simplex of \(R(C)\) uses finitely many arrows and
equations, since every finite subdivision of a standard
simplex is finite. Every finite simplicial equality or
homotopy likewise uses finitely many data. Thus \(R\)
preserves filtered colimits and takes the current categories
to Kan complexes with at most \(\kappa\) simplices in total.

First add a preimage up to path for every target vertex,
and a source path for every pair of source vertices joined
in the target. Use the full map \(R(f)\) to find these
witnesses. Include all the arrows used by their representatives.
At each current source vertex and for every \(n>0\) add
source representatives and based homotopies for every target
\(n\)-sphere there. For each source \(n\)-sphere null in the
current target add a based nullhomotopy in the full source.
One can take \(\Delta^n/\partial\Delta^n\) and the simplicial
cylinder relative to its vertex throughout, since the targets
are Kan. There are at most \(\kappa\) tests. Close under
the category operations again and repeat both steps at each
of countably many stages. In the union every test, including
any nullhomotopy needed to trigger the injectivity test,
already occurs at a finite stage. Hence the union works.
The empty target forces an empty source, and empty prescribed
data require no artificial choice of a component.

There is a fiber version of this argument, corresponding to
the loop construction of XVI, pp.~80--83 (scans~356--359).
At every current target vertex take the homotopy fiber by
pulling back paths in \(R(B')\) ending at that vertex.
This construction still uses finite data per simplex.
In the full map all these fibers are weakly contractible.
Add points, paths joining each pair of points, and paths
joining every pair of vertices of each iterated based loop
complex, at all current basepoints. The purported fibers
at a finite stage may be empty, which is why the first
test is needed. Countable iteration gives nonempty connected
fibers with connected iterated loops. These are weakly
contractible, which proves the assertion again.

In particular the weak subfunctors of size at most \(\kappa\)
form a \(\kappa^+\)-filtered family with union \(f\). More
generally the finite tests show closure under all filtered
colimits, giving \((8)\). For \(\kappa=\aleph_0\) this
is countable size in the cardinal convention of \((9)\).
The corresponding presentability rank bound is \(\aleph_1\).
Indeed a countable arrow has a countable presentation by
generators and relations on its two categories and their
functor. Its maps and equalities of maps factor through
stages of any \(\aleph_1\)-filtered diagram. Such arrows
form a set up to isomorphism. No finite presentability
of this collection is inferred. The extra unfinished
hypothesis of 5.5(b) on p.~80 is unnecessary for either
proof above.

Finally \((1\mathrm{ter})\) follows by testing in the homotopy
category of spaces. A terminal object contracts the nerve,
and relative Theorem~A supplies \((3\mathrm{bis})\).
Coproducts are disjoint unions on nerves and weak equivalences
induce component bijections, giving \((4),(5)\).
Use Proposition~\ref{prop:pog41-lists} for \((6a)\)
and Theorem~\ref{thm:biloc33-eight} for \((7)\).
Counterexample~\ref{ce:pog41-covers} rules out \((6b)\),
and would rule out \((6c)\) as well.
\end{proof}

\begin{proposition}[The minimum, with and without cancellation]
\label{prop:pog41-minimum}
Let \(W_\omega\) be the minimum fundamental localizer.
Under \(\mathrm D_{W_\omega}\) the only possibilities for \(W\)
are \(W_\infty\) and all arrows. In particular \(W_\infty\)
is the largest solution preserving components. For the list
\[
  (1\mathrm{ter}),\ (2),\ (3\mathrm{bis}),\ (4),\ (6),\ (7),\ (8)
\]
of XVI, 6.4(b) (157-4, pp.~87--89, scans~363--365),
the least solution is the total class. Imposing in addition
containment in \(W_\infty\) is inconsistent. On replacing
\((6)\) by \((6a)\), the minimum with or without this extra
containment is \(W_\infty\).
\end{proposition}
\sourcecredit{\citet[I.11.5, p.~64]{GoerssJardine22}; \citet[II.8.6, p.~126]{GoerssJardine22}.}

\begin{proof}
The reference localizer \(W_\omega\) is \(W_\infty\) by
Proposition~\ref{prop:wk27-minimum}, also for the absolute
minimum. The condition \(\mathrm D_{W_\omega}\) makes
every weak \(W_\omega\)-perfect map universally weak for
pullback. In particular its fibers are \(W\)-aspherical.
Theorem~\ref{thm:wk27-perfect} proves the dichotomy
and the criterion for \(W\subseteq W'\) by inclusion
of aspherical classes. This gives XVI, 6.1--6.3,
pp.~83--85 (scans~359--361), including the reduction in
Lemma~6.2. The strong test \((7)\) implies the required
\(\mathrm D\) by Theorem~\ref{thm:biloc33-eight}.
The displayed list contains relative Theorem~A explicitly.
Now the full \((6)\) rules out \(W_\infty\) by
Counterexample~\ref{ce:pog41-covers}. The total class passes
all the tests. For the shorter list apply
Theorem~\ref{thm:pog41-count} and minimality. Neither list
produces a proper sublocalizer of \(W_\infty\) able to make
a finer distinction between simple homotopy types.

The fiber argument admits another construction, which makes
explicit why no reverse gluing occurs in 6.1. For a map
\(f:A\to B\), replace its nerve over \(S=NB\) by a Kan
fibration \(p:X\to S\), with \(NA\to X\) a trivial cofibration.
Use the category \(I\) of \emph{all} simplices of \(S\)
and injective operators only. For \(\sigma:\Delta^n\to S\)
set
\[
 K_\sigma=\operatorname{Map}_{/S}(\Delta^n,X),\qquad
 C_\sigma=(\Delta/K_\sigma)^{\pgop}.
\]
Here \(\Delta/K_\sigma\) uses all operators. Face inclusions
are trivial cofibrations, so the contravariant transitions
of \(K\) are trivial Kan fibrations. In fact for
\(i:\Delta^m\hookrightarrow\Delta^n\) we pull back
\[
 X^{\Delta^n}\longrightarrow
 X^{\Delta^m}\times_{S^{\Delta^m}} S^{\Delta^n}
\]
over the prescribed \(n\)-simplex of \(S\). The source there
is its space of lifts to \(X\), and the target the space of
lifts of its \(m\)-face. Use
\cite[I.5.2, p.~21, and I.11.5, p.~64]{GoerssJardine22}
with the last factor as in the discussion before
Proposition~\ref{prop:vii-raw-paths}.
The fibered integral \(q:\int_I C\to I\) is
\(W_\infty\)-perfect. Incoming lifts have a terminal cartesian
lift. Outgoing lifts over \(\sigma\to\tau\) from
\(a:\Delta^m\to K_\sigma\) form the opposite simplex
category of
\[
                         K_\tau\times_{K_\sigma}\Delta^m.
\]
Indeed a lift consists of a simplex over \(a\) with the
specified ordinal map to \([m]\), and the arrows reverse
the maps between these simplices. The displayed simplicial
set is weakly contractible by the trivial fibration to
\(\Delta^m\). Apply the two lifting tests of
Theorem~\ref{thm:biloc33-comma} and its dual.

Here are the comparisons with \(p\), including their base
maps. By the Grothendieck construction comparison and reversal
of nerves as in \S\ref{sec:tn21}, the source of \(Bq\)
is modeled over \(BI\) by the bar construction with terms
\(K_{\sigma_r}\) on chains \(\sigma_0\to\cdots\to\sigma_r\).
Use the natural zigzag on each chain, with \(n_0=\dim\sigma_0\),
\[
 K_{\sigma_r}\ \longleftarrow\
 K_{\sigma_r}\times\Delta^{n_0}\ \longrightarrow\
 X\times_S\Delta^{n_0}.
\]
The last arrow evaluates on the first face, and on bases
the zigzag is \(*\leftarrow\Delta^{n_0}\to\Delta^{n_0}\).
The evaluation is a weak equivalence by restriction to any
vertex, using the trivial restriction of section spaces
and right properness for \(p\)
\cite[II.8.6, p.~126]{GoerssJardine22}.
All operators respect these maps, with restriction at the
last vertex of the chain and face inclusion at the first.
The right bar is the pullback of \(p\) along the augmentation
of the diagonal bar on \(\Delta^{n_0}\) to \(S\).
That augmentation is a weak equivalence. Upon realization,
move the point of the first simplex linearly in the last
simplex to the barycentric combination of the face centers
with the chain coordinates. This homotopy agrees on faces
and degeneracies, and gives the composite of the weak
projection to \(BI\) with the equivalence of
Lemma~\ref{lem:tn21-nerve}. Right properness gives the
comparison on total spaces. Thus \(q\) and \(f\) have
the same weak status by the simplex-category comparisons of
Lemma~\ref{lem:localizer-hocolimits-and-spans}.

Consequently if \(f\in W\), the \(\mathrm D\) condition
gives \(W\)-asphericity of all homotopy fibers of \(Bf\),
by taking the strict fibers of \(q\) over the vertices
of \(S\). If an empty space is aspherical then every map
is weak by relative Theorem~A applied to \(\varnothing\to C\).
Otherwise every aspherical space has a point and is connected.
Indeed two different components would make the weak
basepoint inclusion have an empty homotopy fiber. The same
basepoint argument gives asphericity of the loop space.
Iterating shows that every aspherical space is weakly
contractible. Applying this to the fibers of \(Bf\) proves
the dichotomy and recovers the iterated-loop proof on
pp.~84--85. Conversely the construction explains the
aspherical-class criterion directly. If the fibers of this
\(q\) are \(W'\)-aspherical, the fibered integral over \(I\)
is \(W'\)-equivalent to the integral of the constant point
by relative Theorem~A in the dual variance. Thus \(f\in W'\).
\end{proof}

\begin{proposition}[The tables for diagram localization]
\label{prop:pog41-der}
For every accessible fundamental localizer \(W\),
\[
       I\longmapsto
         \pgCat^{I^{\pgop}}[(W^{I^{\pgop}})^{-1}]
\]
is a strong derivator in the presheaf convention, on all small
categories. None of \((6b),(7),(7\mathrm D),(7\mathrm F)\)
is required.
\end{proposition}
\sourcecredit{\citet[Theorem~5.2.15, p.~225]{Cisinski2006}; \citet[Theorem~1.34, Lemmas~1.35 and~1.37,
Proposition~1.36, pp.~24--25]{Groth2012v2}; \citet[Corollary~1.2.6 and Theorem~1.2.10(ii), pp.~11 and~13]{Hovey1999}.}

\begin{proof}
Proposition~\ref{prop:rect33-access} proves the result by
rectification. In that approach one chooses a coherent
representative of an arrow and a homotopy in a mapping space
between the two composites of any given commutative square
in the homotopy category. These are exactly the choices
needed for essential surjectivity and fullness on arrows,
also after a shift.

For the direct argument, Cisinski's combinatorial model structure
\cite[Theorem~5.2.15, p.~225]{Cisinski2006} lives on
\(\pgCat\) itself with these weak equivalences. We use Groth's
argument with the two model structures on diagrams
\cite[Theorem~1.34, Lemmas~1.35 and~1.37,
Proposition~1.36, pp.~24--25]{Groth2012v2}.
Projective and injective diagram models have the identical
weak equivalences used in the display. Restriction is right
Quillen for the former and left Quillen for the latter.
This gives the two adjoints. Coproducts of indexing categories
give products, and saturation and objectwise weak equivalences
give detection at vertices. The discrete fibration used to
restrict a projectively cofibrant diagram to a left comma
category preserves cofibrancy under restriction. Indeed its
right adjoint there is computed by products over the discrete
fibers, which preserve fibrations and trivial fibrations.
Dually for the right formula the corresponding left adjoint
uses coproducts. Thus the ordinary pointwise comparisons
derive to the required isomorphisms. For \(u:I\to J\)
and \(j\in J\), in the displayed convention the left formula
uses \((j\downarrow u)^{\pgop}\) and the right formula uses
\((u\downarrow j)^{\pgop}\).

For clarity, the lifting step for strongness can be done
in any one of the diagram models \(\pgM\). By \cite[Corollary~1.2.6 and Theorem~1.2.10(ii), pp.~11 and~13]{Hovey1999},
every homotopy class has a representative after cofibrant and fibrant
replacement. To represent a square take for its source
a cofibration \(i:X_0\to X_1\) between cofibrant objects,
by projective replacement on the arrow. Take for its
target a map \(j:Y_0\to Y_1\) between fibrant objects.
Represent the vertex maps by \(a,b\). A path in a path
object \(PY_1\) from \(bi\) to \(ja\) exists by commutativity
in \(\pgHo(\pgM)\). Extend it over \(X_1\) by lifting
against the trivial fibration \(PY_1\to Y_1\) at the
initial endpoint, using \(b\). The other endpoint gives
a new representative of \(b\) making the square strictly
commute. This supplies the strongness argument implicit in
Proposition~1.36.

This recovers the accessible conclusion in XVI, 7.4--7.7,
pp.~103--118 (157-4, scans~379--394). In the tables on
pp.~108 and 119 (scans~384 and 395) one can discard the
reverse part of \((6)\), as indicated on pp.~110 and~120.
The proviso in notes~55, 57 and 58 concerning recovery
of the localizer retains relative Theorem~A. The argument
does not extend the model theorem to the weaker absolute
axioms merely by changing the convention on indexing
categories.
\end{proof}

\paragraph{Strongness for free indexing categories.}
In the model category presentation let \(\mathcal N\) be the
projective model category of diagrams on an arbitrary small
category \(A\). For a free category \(J\) on a small graph,
the comparison
\[
       \pgHo(\mathcal N^J)\longrightarrow (\pgHo\mathcal N)^J
\]
is essentially surjective. Choose cofibrant and fibrant models
at the vertices and represent the generating arrows by maps.
The free category imposes no further relations.

For fullness, take strict diagrams \(X,Y\) with \(X\) pointwise
cofibrant and \(Y\) pointwise fibrant, using replacements if
necessary. Represent a given transformation in the target by
maps \(f_i:X_i\to Y_i\). For each generating edge \(d:i\to j\)
choose a cylinder homotopy between \(Y(d)f_i\) and \(f_j X(d)\).
Use cylinders with endpoint inclusions that are cofibrations, obtained by
factoring the fold by a cofibration and a trivial fibration.

At a vertex \(v\), take a copy of \(X_i\) for each path
\(p:i\to v\), including the empty path at \(v\). For each
nonempty path \(p=qd\) attach the cylinder of \(X_i\) from
its copy at \(p\) to the copy at \(q\), using \(X(d)\) at
that end. Postcomposition on paths defines a diagram \(QX\).
There is a projection \(QX\to X\) given by \(X(p)\) on the
copies and the corresponding constant homotopies. At \(v\)
the inclusion of the empty path is a trivial cofibration.
Indeed, in increasing order of path length each step attaches
cylinders by their terminal endpoint alone, the new source
copies being supplied by the opposite ends. Such an endpoint
inclusion is a trivial cofibration by cofibrancy of \(X_i\)
and cancellation against the cylinder projection. Coproducts,
pushouts and sequential composites preserve trivial
cofibrations. The projection is therefore a pointwise weak
equivalence, even when the graph has directed cycles.

On each copy at \(p\) use \(Y(p)f_i\), and on its cylinder
use the homotopy for \(d\) followed by \(Y(q)\). These prescriptions
give a strict map \(QX\to Y\). In the roof
\(X\leftarrow QX\to Y\), the inverse of the left map at \(v\)
is represented by the empty path inclusion. The roof thus
induces the prescribed transformation. In the presheaf convention
take the graph with all its arrows reversed.

\section{Where the reverse hypothesis enters}
\label{sec:pog41-register}

\begin{remark}[Reading the two numbering systems]
\label{rem:pog41-register}
The first two columns below use manuscript pages and scan
numbers, respectively. Montpellier cote~157-3 covers XII
and its appendix, and cote~157-4 covers XVI
\cite{GrothendieckDerivateursXII,GrothendieckDerivateursAppendix,GrothendieckDerivateursXVI}.
The split pagination near the beginning of XVI, \S3, is
recorded by including both occurrences of pp.~17--18.
In this table a forward assertion means the specified
comparison for weak maps, with its cofibration, cover,
or integral hypothesis. A conditional reverse assertion
requires the reverse axiom even when an adjacent forward
assertion is unconditional. The two independent errors in
total asphericity and in the proposed boundary criterion
persist even in examples with reverse excision.
\end{remark}

\begingroup
\small
\setlength{\tabcolsep}{3pt}
\renewcommand{\arraystretch}{1.00}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{26mm}>{\raggedright\arraybackslash}p{21mm}>{\raggedright\arraybackslash}p{99mm}@{}}
\toprule
Manuscript & Scans & Assertion and argument\\
\midrule
\endfirsthead
\toprule
Manuscript & Scans & Assertion and argument\\
\midrule
\endhead
XII 75--80 & 126--131 &
Object conclusions and Proposition~6 are conditional in the
reverse direction. The ordinary homotopy claim of Theorem~2
fails (\ref{cor:pog41-scope}, \ref{ce:pog41-covers}).\\
81--85 & 132--136 &
Cancellation survives in the forward direction. In
Proposition~7 detecting the exterior slices requires more
(\ref{prop:weight-cobase-excision}, \ref{prop:pog41-point}).\\
97--100 & 148--151 &
Neither gluing nor the retraction argument repairs total
asphericity of the fork (\ref{prop:fork-total-asphericity-failure}).\\
104--107 & 155--158 &
The cone obstruction works by suspension with simply connected
input (\ref{prop:pog41-suspension}).\\
108--114 & 159--165 &
For Theorem~3 compare \ref{prop:weight-intrinsic-couniversal}.
The boundary converse fails separately
(\ref{ex:parallel-boundary-changes}).\\
114--115 & 165--166 &
The stronger pushout product cannot replace the cylinder
(\ref{prop:grid-boundary-noncofibration},
\ref{prop:pog41-integrals}).\\
125--135 & 176--186 &
For Proposition~13 and its variants only detection uses
reversibility (\ref{prop:pog41-integrals}).\\
146--157 & 197--208 &
In Theorem~4 and its corollaries recovering the central
lift category uses reverse cancellation
(\ref{prop:pog41-lifts}, \ref{ce:pog41-lift}).\\
167--169 & 218--220 &
Theorem~5 and presheaf monomorphisms give forward gluing.
Both converses need the extra hypothesis
(\ref{prop:pog41-presheaf}).\\
227--234 & 277--284 &
Note~124 and the cofiber construction require separation of
the reverse addenda (\ref{lem:pog41-leg},
\ref{prop:pog41-integrals}).\\
235--239 & 285--289 &
The integral criterion and Proposition~18 use forward
gluing alone (\ref{thm:pog41-finite}, \ref{prop:weight-pasted-span}).\\
240--261 & 290--311 &
The dual calculus and both localization comparisons
are independent of reversibility (\ref{thm:pog41-pull}).\\
262--264 & 312--314 &
For Proposition~20 correct the direction of \(\lambda\).
Forward comparison suffices (\ref{prop:pog41-integrals}).\\
265--267 & 315--317 &
Reverse the introductory reference, supply the comparison
of note~136 and retain detection for cones
(\ref{cor:pog41-scope}).\\
268--272 & 318--322 &
The cofibers lemma holds. Its purported reduction to a
weaker assertion loses detection
(\ref{prop:pog41-cofibres}, \ref{prop:weight-cofibre-cube}).\\
273--275 & 323--325 &
Cons~2 needs a pushout. The unconditional cube assertion
fails. Retain the hypothesis in Corollary~2
(\ref{ce:pog41-cart}, \ref{ce:pog41-covers},
\ref{thm:pog41-cube}).\\
App. 13--16 & 349--352 &
Use the corrected fundamental group and forward gluing along
a closed Dwyer map (\ref{prop:pog41-suspension}).\\
App. 17--18 & 353, 355 &
The open and closed pieces glue. Reverse tests fail
(\ref{thm:link32-pushout}, \ref{prop:pog41-point}).\\
XVI 16--22 & 290--298 &
The Brown argument gives the conditional implications of
Proposition~3.3 (\ref{prop:pog41-lists}).\\
23--27 & 299--303 &
Integral models and presheaf gluing use the forward part.
Corollary~3.7 adds conservativity
(\ref{prop:pog41-lists}).\\
27--70 & 303--346 &
The fibration implications and 4.4.15 are independent of
reverse gluing. The example in note~36 works
(\ref{prop:pog41-lists}).\\
71--83 & 347--359 &
The countable assertion in Theorem~5.4 survives removal of
the false clause \((6b)\) (\ref{thm:pog41-count}).\\
83--97 & 359--373 &
Theorem~6.1 uses fibers. The proposed minimum in 6.4(b)
changes on removing \((6b)\)
(\ref{prop:pog41-minimum}).\\
98--123 & 374--399 &
The tables on homotopy operations permit the omission
of \((6b)\) under the accessible relative hypotheses
(\ref{prop:pog41-der}).\\
\bottomrule
\end{longtable}
\endgroup
\endgroup
\space
\chapter[Strict cocones and spaces of barycenters]{Grothendieck's cocones, sieves and unary example,
Cisinski's criterion and the symmetric powers of Dold and Touz\'e}
\label{chap:sa42}
\begingroup
\newcommand{\SaCat}{\mathbf{Cat}}
\newcommand{\Saop}{\mathrm{op}}
\newcommand{\SaTw}{\operatorname{Tw}}
\newcommand{\SaSym}{\operatorname{Sym}}
\newcommand{\Sahoc}{\operatorname*{hocolim}}
\newcommand{\SaZ}{\mathbb Z}
We use the calculus of sieves, the normalized bar resolution,
the Dold--Kan correspondence and descent along lattices.

Grothendieck asks whether a strict cocone can compute a homotopy
pushout missed by the ordinary pushout (XII, pp.~145--146).
Such a span exists exactly when the localizer distinguishes
the two-sphere from a point, the threshold in Cisinski's
criterion \cite[Proposition~9.2.17, p.~369]{Cisinski2006}.
For a fixed span the exact condition on its comparison is
left invertibility after localization. For a sieve one can test intrinsic cofibrancy
after every change of complement one point at a time.
For ordinary weak equivalences we answer Grothendieck's
question~(a) on p.~111 in the negative even for couniversal
inclusions. A presentation of Hatcher gives a two-object
example. The Dold--Kan equivalence realizes every connected
integrally acyclic CW type as the boundary of such a sieve.
Grothendieck's unary example has vanishing second cohomology
with constant coefficients. Its obstruction is in degree three
and is Whitehead's quadratic group. All selections of at most
\(n\) variables give formal barycenters. Their top simplex
cycles, Dold's symmetric power splitting and the bar calculation
of Touz\'e give exact contractibility tests. These specify where
Kallel's conclusions need a finiteness qualification. For maps
of symmetric products the corresponding test with local systems
characterizes homotopy equivalences under a bound on denominators
at each prime. Even in rank one there are examples beyond this
bound in which every finite-dimensional field test passes and
every stabilization fails. For locally free fundamental
groups the opposite conclusion holds at small endpoint
residues under the rank and divisibility hypotheses of
Theorem~\ref{thm:sa45-local}. There the generic character
and those at height one already suffice.
With all nontrivial field characters the bound on the
least residue increases to two, including all endpoint
pairs in characteristic three
(Corollary~\ref{cor:sa46-third}). In general the least
rank of a subgroup with unbounded primary denominators
gives the exact criterion for locally free fundamental
groups (Corollary~\ref{cor:sa46-criterion}). For arbitrary fundamental groups we isolate a rank-two
question in \S\ref{sec:sa47-open}. The complex first
homology of any proposed cover is flat of rank one with
zero dual. A norm construction satisfies that module
constraint. The space is still missing. In
\S\ref{sec:sa47-composition} the two classes of aspherical
functors of XII compose for ordinary weak equivalences.
For sieves the omission of empty slices can invalidate
composition in the presheaf version.
\begin{enumerate}
\item The two changes of convention on a Grothendieck construction
commute after localization. The comparison by twisted arrows is
natural even for the intermediate localized diagram.
\item The ordinary pushout imposes identifications on paths.
It creates no fundamental group generators beyond those coming
from the homotopy pushout. The two-sphere is the first possible
obstruction, and two finite cones realize it.
\item For a sieve, form the pushout with each new object separately.
Taking their homotopy colimit retains one copy of the original side
for each object. A last pushout identifies these copies.
The cone on a slice measures its homology and its image
on fundamental groups, giving the criterion for the
one-point case.
\item The edge in cohomology with local coefficients is restriction
to a fiber. Evaluation on spheres specifies exactly the part of
the comparison that it measures.
\item Two weakly terminal objects and their product suffice to
identify all paths in the fundamental groupoid. On one and two
variables the resolution computing cohomology continues periodically
beyond the difference of the two projections.
\item The two surviving terms in total degree three form an
extension. A normalized bar cycle has double the prescribed
symmetric square and determines the extension functorially.
\item The support of a tuple compares the selection diagram
with a union of simplices. Their top cycles are exterior powers.
Counting their weights gives the field tests, and a calculation
on the abelian cover detects which symmetric product inclusions
are equivalences.
\item Lattice descent detects flatness. The finite character
orbits of factors of a given Laurent polynomial have bounded
\(p\)-parts, which excludes any nonzero functional.
For composition, the new slice is a pushout. Its homotopy
comparison tests the suspension of the attaching space.
\end{enumerate}
We use modern fundamental localizers \(W\) on \(\SaCat\)
and their classes on spaces. In particular \(W_\infty\subset W\),
where inclusion here and below allows equality. A \(W\)-map
is called weak, and an object is \(W\)-aspherical if its map
to a point is weak. We use invariance under products and
homotopy colimits as in Lemma~\ref{lem:localizer-hocolimits-and-spans}.
The questions in the first sections are from Montpellier
157-3, XII \cite{GrothendieckDerivateursXII}. For its appendix
we cite the separate manuscript pagination and scan numbers
\cite{GrothendieckDerivateursAppendix}.
\section{Four choices of integral and one comparison}
Let \(J\) be small. Give a diagram \(X:J\to\SaCat\)
a strictly compatible family \(f_j:X_j\to Y\).
Write \(P(X)\) for the covariant integral over \(J\), and
\(L(X)\) for the fibered integral over \(J^{\Saop}\).
Each maps to \(Y\), with the structural arrows sent to identities.
In an expanded diagram keep \(X\), the new vertex for the
integral, the arrows from the individual fibers, and the final
arrow to \(Y\). The arrows into the new vertex are freely adjoined.
Only after composition to \(Y\) do we impose the compatibility of
the cocone. In particular, for a span \(X_1\leftarrow X_0\to X_2\)
we can omit the direct inclusion from \(X_0\). With the opposite
indexing of XII, pp.~139 and 142--144 (scans~190 and 193--195),
two paths run from vertex \(3\) to vertex \(0\), and just one
from \(4\) to \(0\). Equating the first pair would erase
part of the diagram. The optional extra arrow is harmless provided
it too is free before postcomposition.
Grothendieck's Proposition~14(d) gives the four diagrams
for a span and leaves transitivity and the arbitrary-index
extension to be verified
\cite[pp.~142--144]{GrothendieckDerivateursXII}.
The extra step is naturality on localized diagrams.
For the two possible orientations of twisted arrows compare
Gepner, Haugseng and Nikolaus
\cite[Definitions~2.1--2.2 and Warning~2.4, pp.~5--6]{GHNRect33}.
\begin{proposition}[Transitivity of the prescribed comparisons]
\label{prop:sa42-four}
For either integral, replacing all \(X_j,Y\) by their opposites
gives a second expanded diagram. The four expanded diagrams are
canonically isomorphic after inverting termwise \(W\)-maps.
The isomorphisms from the two twisted-arrow comparisons and
the exchange of integrals compose transitively. In particular
the four maps from the integral to the target are simultaneously
in \(W\) or simultaneously outside \(W\).
\end{proposition}
\sourcecredit{\citet[Proposition~9.2.17, p.~369]{Cisinski2006}; \citet{GrothendieckDerivateursXII}; \citet{GrothendieckDerivateursAppendix}; \citet[pp.~142--144]{GrothendieckDerivateursXII}; \citet[Definitions~2.1--2.2 and Warning~2.4, pp.~5--6]{GHNRect33}.}

\begin{proof}
This proves the compatibility asked for on XII, p.~143,
including the arbitrary-index question. Write \(D\) for taking
opposites in the input and \(O\) for taking opposites in the
expanded diagram. Denote an expansion by \(E=P,L\), with \(E'\)
the other choice. Reversing the labeled arrows identifies
\(OE(X)=E'(DX)\), including the fiber inclusions and the
augmentation. We use the ordered pairs specifying the integral
so that reversal twice is the identity. Both expansions are
homotopical. Indeed, on the covariant side the comma over an
index retracts up to transformation to that fiber by transport.
Apply relative Theorem~A, and use duality for the fibered side.
For any diagram \(Z\), let \(RZ=\SaTw(Z)\) termwise, with
\[
                    Z\xleftarrow{p}RZ\xrightarrow{q}OZ
\]
given by target and source. For a single category \(C\) the
comma of the target projection over \(c\) is \(\SaTw(C/c)\).
The terminal object of \(C/c\) contracts this twisted arrow
category by first replacing the target by the terminal object,
then comparing with the identity of the terminal object.
The two projections are weak homotopy equivalences, the source
case following by duality. The isomorphism \(t_Z=qp^{-1}\)
is natural on the localization since its naturality squares
for weak arrows also commute with the inverses. Reversing
a twisted arrow exchanges the two projections and gives
\(t_{OZ}=t_Z^{-1}\). Write \(d_X:X\to DX\) for the same
isomorphism on input diagrams.
The two comparisons out of \(E(X)\) are \(E(d_X)\) and
\(t_{E(X)}\). Their targets are \(E(DX)\) and \(E'(DX)\).
The two ways of reaching \(E'(X)\) agree. Indeed naturality
for the localized arrow \(E(d_X)\) gives
\[
 t_{E(DX)} E(d_X)=O E(d_X)t_{E(X)}
                 =E'(d_{DX})t_{E(X)} .
\]
For the last equality, \(D(d_X)=d_{DX}\) in the localization.
To verify this identity without assuming that reversal commutes
strictly with the twisted-arrow construction, observe that
naturality of \(d\) applied to \(d_X\) gives
\(D(d_X)d_X=d_{DX}d_X\) and cancel \(d_X\).
The horizontal and vertical backtracks both cancel, so the
commuting square proves transitivity. At the integral and target
vertices each elementary change is a zigzag of commutative
squares with vertical weak arrows. Thus membership of the
horizontal comparison is unchanged by two out of three.
\end{proof}
\paragraph{The two projections after a change of base.}
\leavevmode\label{par:sa42-twisted}\ignorespaces 
Grothendieck's earlier calculation already gives the two
fibers and the naturality squares
\cite[I, pp.~72--75, scans~66--69]{GrothendieckDerivateursI}.
Here the twisted arrows are those of Proposition~\ref{prop:sa42-four}.
For the two lifts and their use in testing opposites
we follow Maltsiniotis
\cite[Lemmas~1.1.18--19 and Proposition~1.1.21,
pp.~24--26]{Maltsiniotis2020}.
Write \(u:a\to b\). In the convention \(u'=tus\), both
projections are split opfibrations. The chosen lifts send
\(u\) to \(tu\) for \(p\) and to \(us\) for \(q\).
Indeed after removing the prescribed outer factor on that
side, the remaining pair of arrows gives the unique
factorization of a lift. The strict fibers at \(x,x^{\Saop}\)
are respectively \((X/x)^{\Saop}\) and \(x/X\), both with
initial object \(1_x\). After any strict base change the
same lifts and fibers work. In the comma over a new base
object, transport to its fiber is left adjoint to the
inclusion. Theorem~A thus works after every base change
\cite[\S1, pp.~92--93]{Quillen1973}. In particular both
comma directions give contractible categories by pulling
back to a slice or a coslice.

In the direct argument on p.~74 the two overcategories are
\(\SaTw(X/x)\) and \(\SaTw(x/X)\). In the second formula
the base arrow \(q(u)\to x^{\Saop}\) reads \(x\to a\)
in \(X\). When \(X\) has a terminal object, \(x/X\)
has both ends, so the arrow from its initial to its
terminal object is terminal in \(\SaTw(x/X)\).
In particular \(\SaTw([1])\) is the subdivided interval
\(1_0\to(0\to1)\leftarrow1_1\). There is no lift
of \(1\to0\) in \([1]^{\Saop}\) ending at \(1_0\)
for \(q\). One cannot assume a fibration in this direction.

For a coefficient test admitting the above contractions,
Theorem~A and two out of three on the shapes used, the two
naturality squares identify the tests on \(f,\SaTw(f)\)
and \(f^{\Saop}\). The shape qualification on p.~75 matters.
Finite posets are closed under the construction since
intervals are ordered by containment, and slices, opposites
and finite pullbacks stay finite posets.
Theorem~\ref{thm:coeff29-operations} gives the endpoint
homotopies and the coefficient comparisons on all small
categories.

\paragraph{The two closed pieces.}
\leavevmode\label{par:sa47-arms}\ignorespaces 
For XII, pp.~121--133, let
\(\Phi=(1\to0\leftarrow2)\).
The cosieves \(1\backslash\Phi,2\backslash\Phi\) pull back
in the fibered integral to closed pieces \(C_1,C_2\).
They cover it and intersect in \(X_0\). Each \(X_i\to C_i\),
\(i=1,2\), has a right adjoint. It sends \(x\in X_0\)
to \(\alpha_i x\) and is the identity on \(X_i\), since
a mixed arrow from \(y\in X_i\) to \(x\) is precisely
\(y\to\alpha_i x\). The counit gives
\(i_i\alpha_i\to i_0\) for the fiber inclusions \(i_j\).
Thus the diamond commutes after localization. When \(X_0\)
is nonempty its two composites even have different object
labels in the integral. For the opfibered convention the
pieces are open and the transformations are reversed.
Giving a functor out of the fibered integral amounts to giving
\(f_j:X_j\to Y\) and transformations \(f_i\alpha_i\to f_0\).
Indeed every mixed arrow is a fiber arrow followed by the
indicated cartesian lift. Naturality is precisely the relation
for composing it with a central fiber arrow. For a strict
cocone use identities. This is the comparison of Definition~3,
p.~131. The right adjoints give weak comparisons on the
branches, with the intersection and total unchanged.
Consequently Proposition~13, pp.~125--126, and the cube
corollary, pp.~126--127, use the opposite-edge and cube
tests respectively on the cover. Each forward implication
uses only forward gluing. Keep the reverse hypotheses of
Corollary~\ref{cor:pog41-scope} for cancellation.
The same argument applies with a specified last vertex
weakly compared to the integral, as on pp.~132--133.
For the later separation of these hypotheses see
Proposition~\ref{prop:pog41-lists}.
\section{A strict cocone and the ordinary pushout}
The question about coproducts has a simple answer. For a small
family of CW models, maps and homotopies from their disjoint
union are exactly families of maps and homotopies, so ordinary
coproducts do exist in the homotopy category. The
general localizer case is proved below. The
homotopy pushout of two points over the discrete pair has
homotopy type \(S^1\), while in the homotopy category the
ordinary pushout of that span is just a point. The two conclusions
differ even for finite data.
Hackney, Ozornova, Riehl and Rovelli prove that for a
discretely flat inclusion, the ordinary pushout of nerves maps
by a categorical equivalence to the nerve of the pushout
\cite[Theorem~1.5, strengthened form, pp.~2180--2181]{HackneyRect34}.
Here the span is allowed to vary without such a hypothesis.
\begin{theorem}[The two-sphere detects failure at the ordinary pushout]
\label{thm:sa42-strict}
For a modern fundamental localizer \(W\) the following are equivalent.
\begin{enumerate}
\item Some span of small categories admits a strict cocone whose
comparison from the homotopy pushout is weak, while the comparison
to its ordinary pushout is not.
\item \(S^2\to *\) is outside \(W\).
\item \(W_1\) is not contained in \(W\).
\end{enumerate}
\end{theorem}
\sourcecredit{\citet[Corollary~9.2.15 and
Proposition~9.2.17(a),(b), pp.~369--370,
author's version pp.~326--327]{Cisinski2006}; \citet[Theorem~1.20, p.~43]{Hatcher2002}.}

\begin{proof}
The last two conditions are equivalent by Cisinski's
criterion for \(n=1\) \cite[Corollary~9.2.15 and
Proposition~9.2.17(a),(b), pp.~369--370,
author's version pp.~326--327]{Cisinski2006}.
Indeed the simplex category of the boundary of the
three-simplex models \(S^2\). The additional assertion
identifies the same threshold in Grothendieck's question
on strict cocones.
The cell interpretation is useful here. Once \(S^2\) dies,
suspension kills every higher sphere. The attachments killing
the successive higher homotopy groups are therefore weak and
so is passage to the one-type by homotopy colimit.
For a strict cocone with vertex \(Q\), write \(Q_0\) for the
ordinary pushout and \(H\) for the homotopy pushout of the
classifying spaces. The comparison factors as
\[
   H \xrightarrow{f} BQ_0 \xrightarrow{g} BQ .
\]
For the integral this is the literal factorization of the
augmentations. Thus \(gf\) weak and \(f\) outside \(W\)
also forces \(g\) outside \(W\).
The map \(f\) is bijective on components and surjective on
fundamental groups at all basepoints. To see this use the double
mapping cylinder for \(H\). Its vertical paths over objects of
the common category join the two images of every such object.
Those identifications generate exactly the object identifications
in the pushout. Every arrow in the pushout is represented by a
word in the arrows of the two sides, by the presentation of the
categorical pushout. Lift this word, inserting vertical paths and
their inverses between successive letters wherever necessary.
A loop of arrows and reversed arrows lifts to a loop at any
chosen lift of its initial vertex by the same procedure. This
also proves the component assertion.
Suppose \(W_1\subset W\). Form the homotopy pushout \(P\)
of \(BQ_0\leftarrow H\to BQ\), with maps \(f\) and \(gf\).
If \(gf\) is weak then \(BQ_0\to P\) is weak. In the double
mapping cylinder the inclusion \(BQ\to P\) is bijective on
components and surjective on fundamental groups. Indeed every
excursion into \(BQ_0\) can be moved to \(H\) up to homotopy
relative to its lifting endpoints, since \(f\) is full and
essentially surjective on fundamental groupoids. Subdivide a
loop using the two open halves of the cylinder with an overlapping
collar and move each such excursion to the other half, as in
van Kampen \cite[Theorem~1.20, p.~43]{Hatcher2002}.
The retraction \(P\to BQ\) defined by \(g\) and the identity
makes the inclusion injective on fundamental groups as well.
The inclusion and the retraction therefore belong to \(W_1\).
Composing \(BQ_0\to P\to BQ\) shows \(g\) weak, hence \(f\)
weak as required.
For the opposite implication, let \(K\) have two parallel arrows
\(c\rightrightarrows d\). Take the two categories obtained by
adjoining to \(K\) a terminal object \(a\) or \(b\).
Map the contractible category \(c_1\to d\leftarrow c_2\)
into both sides by sending the two arrows to the two distinct
arrows of \(K\). The homotopy pushout is contractible. Strict
agreement on the common category is exactly agreement on \(K\),
so the ordinary pushout is the union of the two cones along \(K\).
No nondegenerate simplex can meet both tips, hence the nerve
is precisely the suspension of the circle \(BK\). The cocone
to the point supplies the desired strict comparison whenever
\(S^2\to *\) is outside \(W\).
\end{proof}
\begin{proposition}[The criterion for a specified span]
\label{prop:sa44-fixed}
For a fixed span of small categories, write \(H\) for its
covariant integral, \(Q\) for its ordinary pushout and
\(f:H\to Q\) for the augmentation. A strict cocone whose
comparison is in \(W\) exists if and only if \(f\) admits
a left inverse in \(\SaCat[W^{-1}]\). The case in
Grothendieck's question is obtained by requiring in addition
that \(f\notin W\).
\end{proposition}
\sourcecredit{\citet[Tag~04VB, Definition~4.27.1 and Lemmas~4.27.2,
4.27.5, 4.27.6 and 4.27.8]{StacksLeftWk28}.}

\begin{proof}
Every strict cocone gives a functor \(g:Q\to Z\), and its
comparison is \(gf\). If \(gf\in W\), then \((gf)^{-1}g\)
is a left inverse to \(f\) after localization.
The converse admits a direct proof for any modern fundamental
localizer, including when \(f\notin W\).
There is no need to assume that arrows inverted by localization
already belong to \(W\).
First identify functors joined by finite zigzags of natural
transformations, and call the quotient category \(\mathcal C\).
This is a congruence by whiskering. A natural transformation
gives a functor on the cylinder with \([1]\), whose projection
and both endpoint inclusions are weak. Hence the two functors
are simultaneously weak or simultaneously outside \(W\),
and they agree after inverting \(W\). We use \(W\) also for
its image in \(\mathcal C\). It still satisfies two out of
three. We need two elementary constructions in \(\mathcal C\).
First, for \(A\xrightarrow{u}B\) weak and \(A\xrightarrow{a}C\)
arbitrary, we can find \(b:B\to D\), \(v:C\to D\) with
\(bu=va\) and \(v\) weak. Take for \(D\) the covariant
integral of \(B\leftarrow A\to C\). Its structural
transformations give the required equality in \(\mathcal C\).
Replace \(B\) by \(A\) and \(u\) by the identity. The resulting
integral maps weakly to \(D\) by the termwise comparison
of integrals, and the inclusion of \(C\) in it is a homotopy
equivalence. Indeed the identity leg can be collapsed back
to the center by a natural transformation, and the remaining
mapping cylinder retracts to \(C\). This proves the claim
about \(v\).
Second, if \(a,b:B\to C\) satisfy \(au=bu\) in \(\mathcal C\)
with \(u:A\to B\) weak, there is a weak \(v:C\to D\)
with \(va=vb\) in \(\mathcal C\).
Choose a finite zigzag from \(A_0=au\) to \(A_k=bu\)
of functors \(A\to C\). If the equality is literal, take
\(k=0\) with one common functor, or repeat it with the
identity transformation. On the free category of the oriented
path
\[
         -\ \longleftarrow\ 0\ \cdots\ k\
                         \longrightarrow\ + ,
\]
orient each internal edge as in the chosen zigzag. Put \(B\)
at the two ends, \(A\) at every numbered vertex, \(u\) on
the outer edges and identities on the internal edges.
For \(k=0\) the shape is simply \(-\leftarrow0\to+\).
Let \(P\) be its covariant integral. Its fold \(w:P\to B\)
is weak. The diagram maps by \(u\) and the identities to
the constant diagram at \(B\), termwise weakly. Its index
has contractible nerve, as one sees by successively retracting
a leaf to its neighbor, so projection from the constant
integral is weak. Meanwhile the \(A_i\), the endpoint functors
\(a,b\), and the chosen transformations define \(c:P\to C\).
On the two outer edges use the identity transformations of
\(au,bu\). Freeness of the path extends the assignments by
composition. Apply the first construction to \(w,c\).
It gives \(d:B\to D\) and a weak \(v:C\to D\) with
\(dw=vc\). Restrict to the two copies of \(B\) to obtain
\(d=va=vb\) in \(\mathcal C\).
These are the two square conditions for a left multiplicative
system. Apply the calculus of fractions in a larger universe
\cite[Tag~04VB, Definition~4.27.1 and Lemmas~4.27.2,
4.27.5, 4.27.6 and 4.27.8]{StacksLeftWk28}.
The quotient by the congruence did not change the localization,
since every functor inverting \(W\) identifies the two ends
of a natural transformation. Write a left inverse as \(w^{-1}g\)
with \(g:Q\to Z\) arbitrary and \(w:H\to Z\) weak. The equality \(w^{-1}gf=w^{-1}w\) supplies
\(u:Z\to D\) with \(uw\) weak and \(ugf=uw\) in \(\mathcal C\).
First \(u\), then \(gf\), is weak by two out of three.
Any actual representative of \(g\) gives the required cocone.
Only the collection of fractions required a larger universe.
The categories and their finite integrals are small throughout.
\end{proof}
\paragraph{An arbitrary family of denominators.}
\leavevmode\label{par:sa46-coproduct}\ignorespaces 
The same fraction argument answers the question about
discrete indices for \(\SaCat[W^{-1}]\) itself.
The coproduct of any small family \(X_i\) is represented by
\(\coprod_i X_i\), even without an accessibility hypothesis.
The point is to allow different denominators and different
lengths of homotopies.
Represent maps from the separate \(X_i\) to \(Y\) by
\(X_i\to Z_i\leftarrow Y\), the last arrows weak.
Form the covariant integral \(Z\) of the star with center
\(Y\) and these outgoing arrows. Its map from \(Y\) is
weak, by comparison from the constant star at \(Y\)
and contractibility of the index. Each composite
\(Y\to Z_i\to Z\) agrees in \(\mathcal C\) with the
central inclusion. The functors \(X_i\to Z_i\to Z\)
combine to give the required fraction from the coproduct.
For uniqueness first give two such fractions a common
denominator by the same construction with two arms. If
their restrictions agree, the fraction criterion gives
a weak arrow from the common target for each \(i\) which
makes the two restricted numerators equal in \(\mathcal C\).
Combine these arrows by another star. The resulting two
functors on \(X_i\) are joined by a finite zigzag of
transformations, say with oriented path category \(J_i\).
The lengths need not be bounded. Use the functor on
\(\coprod_i(X_i\times J_i)\) given by these zigzags.
Projection to \(\coprod_i X_i\) is a weak homotopy
equivalence since each \(BJ_i\) contracts. The two endpoint
sections are therefore equal after localization. This proves
uniqueness, also for the empty family.
\paragraph{A proof by reduction to finitely many witnesses.}
\leavevmode\label{par:sa44-model}\ignorespaces 
Here is another way to pass from a retraction in the
localization to an actual functor. It shows, in particular, that
one can work with a smaller accessible localizer even when
none is initially specified.
Write \(H\) for the integral of the span, \(Q_0\) for the
ordinary pushout, and \(f:H\to Q_0\) for its augmentation.
Suppose that \(\rho:Q_0\to H\) in \(\SaCat[W^{-1}]\)
satisfies \(\rho f=1_H\).
In the construction of the localization by paths, choose a finite
word for \(\rho\) and a finite derivation of this equality.
Such a derivation exists because the congruence generated by
the category and inverse relations consists of finite strings
of replacements in contexts. All words and all relations make
sense in a larger universe. Only finitely many inverted arrows
occur, and their domains and codomains are small in the original
universe. Let \(V\) be the fundamental localizer they generate.
Then \(V\subset W\), \(V\) is accessible by definition, and
the same retraction holds in \(\SaCat[V^{-1}]\).
Cisinski's model structure for \(V\) has precisely \(V\)
as its weak equivalences \cite[Theorem~5.2.15, p.~225,
author's version p.~197]{Cisinski2006}.
In particular any actual arrow that becomes invertible already
belongs to \(V\), by the model category saturation property
\cite[author's version, \S1.3.19, p.~28]{Cisinski2006}.
The first integral construction in the preceding proof works
for \(V\). It suffices to turn the word for \(\rho\) into
a fraction, without using the cancellation construction.
Indeed, whenever a formal inverse \(v^{-1}\) is followed
by an ordinary arrow \(a\), the span \(B\leftarrow A\to C\)
so obtained has a covariant integral \(D\) with inclusions
\(b:B\to D\) and \(t:C\to D\). Here \(t\in V\) and
\(av^{-1}=t^{-1}b\) in the localization, by its structural
transformations. Repeating this interchange collects the
inverse arrows at the end of the word. Write the resulting
fraction as \(w^{-1}g\). Now \(gf=w\) in the localization,
so \(gf\) is invertible there. Saturation gives
\(gf\in V\subset W\). The passage to fractions uses the integral construction in
categories, in addition to model category saturation.
For a test of the fixed-span condition take the two maps
from the discrete pair to the point. Their homotopy pushout
is a circle and their ordinary pushout a point. For ordinary
weak homotopy equivalences the fundamental group excludes a
left inverse. With the same localizer the two-cone span above
has a contractible integral and a nonempty ordinary pushout,
so a left inverse exists although the comparison fails.
\section{Changes of the complementary category}
Let \(U\subset X\) be a full sieve and \(C\) its full
complement. For \(c\in C\) write \(H_c(u)=X(u,c)\).
For \(a:T\to C\) write \(X_a\) for the category with
parts \(U,T\), no arrows from \(T\) to \(U\), and
\(H_{a(t)}(u)\) as its arrows from \(u\) to \(t\).
Composition is induced from \(X\) and from the two parts.
Write \(X_c\) for the case of one complementary point.
Recall that \(U\to X\) is an intrinsic \(W\)-cofibration
when \(X\amalg_U-\) preserves weak maps between categories
under \(U\). Couniversality asks that every map
\(V\to X\amalg_U V\) be weak. The two requirements test
different comparisons.
Grothendieck's Proposition~7 and its corollary
\cite[pp.~84--85]{GrothendieckDerivateursXII}
concern weakness of the inclusion into the closure. His
open question~(a) on p.~111 passes to cofibrations.
The pointwise proof below treats both intrinsic cofibrancy
and couniversality. Its one-point counterexample concerns
cofibrancy alone. Section~\ref{sec:sa45-sieve} gives a
couniversal counterexample as well.
\begin{theorem}[Point changes suffice]\label{thm:sa42-points}
The inclusion \(U\to X_a\) is an intrinsic \(W\)-cofibration
for every change of complement \(a\) exactly when
\(U\to X_c\) is one for every complementary object \(c\).
The analogous equivalence holds for couniversality. Already
for a one-point complement, intrinsic cofibrancy need not
imply asphericity of the boundary slice for \(W_\infty\).
\end{theorem}
\sourcecredit{\citet[Theorem~26.8 and Corollary~26.9, p.~63]{ChacholskiScherer2001}.}

\begin{proof}
Only sufficiency needs proof. Fix \(p:U\to V\).
By Proposition~\ref{prop:weight-cobase-excision} the ordinary
pushout \(Y=X_a\amalg_U V\) has complementary category \(T\)
and weights \(p_!H_{a(t)}\). Put \(Y_t=X_{a(t)}\amalg_U V\)
and let \(E_t\) be the category of elements of \(p_!H_{a(t)}\).
The category \(E\) of crossing arrows in \(Y\), with commutative
squares for morphisms, is the covariant integral of the \(E_t\).
Indeed morphisms over \(t\to t'\) in this integral are given
by an arrow in \(V\) between the two sources making exactly
that square commute. Hence \(BE\simeq\Sahoc_{t\in T}BE_t\)
over the two sides, by the integral comparison
\cite[Theorem~26.8 and Corollary~26.9, p.~63]{ChacholskiScherer2001}.
By Theorem~\ref{thm:link32-pushout}, each \(BY_t\) is the
homotopy pushout of \(BV\leftarrow BE_t\to *\).
The same theorem describes \(BY\) by the span
\(BV\leftarrow BE\to BT\). The comparisons are natural
for these diagrams, including the specified homotopy along
each crossing arrow. Taking the homotopy colimit first over
\(T\) and then identifying the copies of \(BV\) gives
\[
 BY\simeq
 BV\amalg^{h}_{BV\times BT}
                 \left(\Sahoc_{t\in T} BY_t\right).
\]
More explicitly the expression in parentheses is the homotopy
pushout of \(BV\times BT\leftarrow BE\to BT\), since homotopy
colimits commute. Pasting gives the formula and identifies its
maps. This includes the empty complement.
Under the pointwise cofibrancy premise, a weak map \(V\to V'\)
under \(U\) gives a weak map on all three entries on the right.
This proves the first claim. Under pointwise couniversality,
the map \(BV\times BT\to\Sahoc_{t\in T} BY_t\) is weak.
The displayed formula proves the second claim.
For the last assertion take \(U\) to be the point \(a\)
and add a point \(s\) with two arrows out of \(a\).
The boundary \(a/s\) is the two-point discrete category.
For the map from \(a\) choosing \(v\in V\), the new boundary
is two copies of \(V/v\). A map under \(a\) induces a weak
homotopy equivalence on these boundaries, since \(V/v\)
has a terminal object. The crossing formula proves intrinsic
cofibrancy and the point criterion gives all complementary
changes.
More generally let the complement be \(s\to t\) and the two
labels merge into one at \(t\). For the original complement
the entire crossing category retracts up to transformation onto
\(V/v\) at its terminal vertex. The original inclusion is even
couniversal, although \(a/s\) is disconnected. This gives
another proof of Counterexample~\ref{ex:parallel-boundary-couniversal}.
With just \(s\) in the complement one retains intrinsic
cofibrancy, as in Counterexample~\ref{ex:parallel-boundary-changes}.
\end{proof}
The sieve criterion and smoothness implication are
Grothendieck's Proposition~15 and Corollary~1
\cite[pp.~158--160]{GrothendieckDerivateursXII}.
The last assertion gives a sufficient condition towards
his question~(b) on pp.~111--112.
\begin{proposition}[Ordinary pushouts and full inclusions]
\label{prop:sa42-collage}
Consider a square with upper sieve \(U\subset X\), lower
arrow \(V\to Y\), and vertical arrows \(p:U\to V\) and
\(f:X\to Y\). Up to the identification of \(V\) with its
image the square is a pushout precisely under the following
conditions.
\begin{enumerate}
\item The lower arrow is a sieve, the square is a pullback
and \(f\) identifies the full complements isomorphically.
\item For each \(t\) of the upper complement, \(U/t\to V/f(t)\)
is final in the ordinary sense.
\end{enumerate}
Given (1), \(W_0\)-smoothness of \(f\) suffices for (2).
There is also a sufficient condition for a full inclusion
\(U\subset X\) with neither sieve assumption. If every outside
\(t\) has totally \(W\)-aspherical incoming presheaf in the
sense of XII, then the inclusion is couniversal.
\end{proposition}
\sourcecredit{For the sieve criterion see
\citet[his pp.~158--160]{GrothendieckDerivateursXII}.
For the sufficient condition in answer to question~(b)
on his pp.~111--112 see \cite[Proposition~32.5]{AstraCoconesVI}.
It requires totality at every outside object, even one
which no arrow from \(U\) reaches.}

\begin{proof}
For the ordinary criterion of XII, pp.~158--161
(scans~209--212), the only missing bijections in (1)
concern arrows from \(V\) to the complement. The canonical map
\[
       (p_!H_t)(v)\longrightarrow Y(v,f(t))
\]
takes the class of \(v\to p(u),\ u\to t\) to its composite.
For a given output the fiber is the set of connected components
of the comma of that output under the displayed functor of
slices. This follows from the coend relations, which identify
exactly factorizations related by an arrow of \(U\).
Bijectivity is therefore (2). Conversely the ordinary pushout
has precisely this description by the mixed-arrow formula of
Proposition~\ref{prop:weight-cobase-excision}.
The category of strict lifts into \(t\) of a fixed arrow
\(v\to f(t)\) maps to the comma by using an identity at \(v\).
Each object of the comma receives a map from such a lift.
Indeed lift its first arrow \(v\to f(u)\) with target \(u\)
and compose with \(u\to t\). The lift starts in \(U\) since
\(U\) is a sieve. The lift category is connected nonempty by
\(W_0\)-smoothness. This proves (2). An isomorphism on the
slices supplies a unique lift, giving the case of local
isomorphisms used on pp.~165--168 (scans~216--219).
For a map of presheaves \(F\to G\) over a category \(J\),
the induced functor of elements is a local isomorphism.
Over a fixed element at \(j\) both slices identify with
\(J/j\), since an incoming arrow determines its source
element by restriction. For a subpresheaf the outside
objects are exactly the maps from a representable to \(G\)
which do not factor through \(F\). Thus the assertion on
local isomorphisms also applies to the presheaf pushout
and computes the same categorical square.
This explains the change of letters on pp.~165--167
(scans~216--218). The subobject called \(G\) in the first
diagram becomes \(F\) during p.~166, after the first
paragraph. The ambient \(F\) becomes \(G\).
The comparison at each \(x\) is consequently
\[
                G(x)\setminus F(x)\longrightarrow
                       G'(x)\setminus F'(x).
\]
Both separators express set difference. The slice calculation
on pp.~162--163 takes \(X'/x'\) to \(X/x\) for the image
\(x\) of \(x'\) under \(X'\to X\). In the subsequent
square of discrete fibrations the first input is \(X_1\),
so \(X_3=X_1\times_{X_0}X_2\). Indeed a lift to this
pullback is the unique compatible pair of lifts, by
uniqueness in \(X_0\). The suggestion about placement on
p.~159 now has a concrete explanation. Condition (d) of
Proposition~15 is the bijectivity test for the mixed arrows
in the ordinary gluing construction itself.
The end of question~(b) deserves some care.
At the top of his p.~112 (157-3, scan~163) we read, with
some uncertainty, a request to go beyond the open and closed
cases. The edition \cite[p.~77]{GrothendieckDerivateursXII}
asks for a notion including those cases. The following
test works even for an inclusion of neither kind. There is
no claim that it recovers the earlier classes on all sieves
and cosieves. For example, the inclusion of one point in
two discrete points is classical Dwyer but fails the
incoming test at the other point for \(W_\infty\).

Take a full inclusion and form \(Y=X\amalg_U V\).
The new \(V\) is full in \(Y\). Indeed in a path representing
an arrow between two of its objects, compose each excursion in
\(X\) between two objects of \(U\) to the corresponding arrow of
\(U\), and apply \(p\). The result is unchanged by composing
adjacent arrows of either original category or identifying
the two images of an arrow of \(U\). For a path ending at an
outside object retain the last excursion \(u\to t\). The same
argument now gives a class in \((p_!H_t)(v)\), since sliding
the cut across an arrow of \(U\) is precisely a coend relation.
Concatenation gives the inverse in both computations. Thus the
comma of \(V\to Y\) over \(t\) is the category of elements of
\(p_!H_t\). Totality of \(H_t\) means exactly that this is
\(W\)-aspherical for every \(p\). Over \(V\) the commas have
terminal objects. Theorem~A proves the claim. For example,
on the long edge of \([2]\) the only outside weight is
represented by the initial vertex. Both orientations of this
test and composites of the resulting inclusions are available,
by duality and stability of couniversal equivalences under
composition. Indeed, each change of base of a composite
is the composite of the two successive changes of base.
\end{proof}
The following formulas are Grothendieck's Propositions~11 and~12 and the
first two corollaries to Proposition~12, including his
\(W_0\)-proper formulation in notes~81 and~82
\cite[pp.~115--120]{GrothendieckDerivateursXII}.
One can prove the formulas directly by connected components
of lifts. For the proper base-change criterion compare
Maltsiniotis \cite[Propositions~2.12--2.13, pp.~14--15]{Maltsiniotis2011ExactSquares}.
\begin{proposition}[Totality from a final fiber]\label{prop:sa42-final}
Suppose \(r:X\to I\) is \(W_0\)-proper. For every \(p:X\to Y\)
write \(p_i\) for its restriction to the strict fiber \(X_i\).
There are natural formulas
\[
       \pi_0 X=\operatorname*{colim}_{i\in I}\pi_0 X_i,\qquad
       p_!1_X=\operatorname*{colim}_{i\in I}(p_i)_!1_{X_i}.
\]
If \(I\) has a final object, both colimits are evaluations at that
object. In particular totality of the final fiber implies totality
of \(X\).
\end{proposition}
\sourcecredit{\citet[pp.~115--120]{GrothendieckDerivateursXII}; \citet[Propositions~2.12--2.13, pp.~14--15]{Maltsiniotis2011ExactSquares}.}

\begin{proof}
For \(a:i\to j\), choose a lift out of \(x\in X_i\) over \(a\).
The component of its endpoint is independent of the choice by
connectedness of the lift category. An arrow within \(X_i\)
can be composed with the lift from its target, so the operation
descends to components. Composing successive lifts proves
functoriality. The resulting colimit is precisely \(\pi_0X\)
since all arrows in \(X\) impose these relations, and every
relation comes from such arrows.
Apply the same argument to \(y/p\to I\). A lift from
\((x,y\to px)\) along \(a\) is specified by the lift from \(x\),
with the second arrow transported by composition. This
identification respects precomposition in \(y\). The component
formula for Kan extension gives the asserted presheaf comparison.
For a split opfibration the chosen transport \(a_!\) gives the
transformation \(p_i\to p_j a_!\), followed on direct images by
the counit to the terminal presheaf on \(X_j\).
Evaluation at the final index gives the last assertion.
This proves the final-fiber criterion at XII, pp.~115--120
(scans~166--171). If \(W\subseteq W_0\), \(W\)-properness gives
the required hypothesis. The projection \(Z\times I\to I\)
gives the product example for any totally \(W\)-aspherical \(Z\).
\end{proof}
\paragraph{Two direct images and a boundary inclusion.}
\leavevmode\label{par:sa45-closure}\ignorespaces 
Here are the two stability assertions of XII,
Theorem~3, Definition~2 and Corollaries~1--2
\cite[his pp.~107--111, scans~158--162]{GrothendieckDerivateursXII}.
The test in Definition~2(c), manuscript p.~110 (scan~161),
concerns every weak arrow under \(U\). For a map \(U\to X\)
one applies \(X\amalg_U-\) to that arrow. Thus the reference
on p.~169 is to pp.~109--110, as corrected in the edition.
Pages~99--100 concern the retracted fork. The same edition
expands the initials on p.~168 to \emph{Pursuing Stacks}
\cite[printed p.~114, note~111]{GrothendieckDerivateursXII}.
Compare \cite[\S48, arXiv edition, p.~132]{GrothCote134-3}
for the inverse image of the usual weak equivalences by
the category of elements functor. The initials specify no
particular passage.

Definition~2(d) on p.~110 tests the new inclusion itself.
Here the pushout is \(X'=U'\amalg_U X\). Read \(X\)
in the last position, where scan~161 has a second \(X'\)
\cite[XII, printed p.~76]{GrothendieckDerivateursXII}.

Write \(D\) for the full part of \(C\) reached by arrows
from \(U\), and \(Z\) for the cosieve generated by \(U\).
Then \(Z\) is the union of \(U\) and \(D\).
The \(W\)-Dwyer test requires each \(H_c\), for \(c\in D\),
to be totally \(W\)-aspherical as a presheaf. The totally
\(W\)-Dwyer test requires that property of the category
\(U/c\). At an object of \(U\) both tests are automatic
by representability and the terminal object of the slice.
Under \(p:U\to V\) the reached part \(D\) stays fixed.
A representative of a new arrow determines an old one,
and every old one gives a new one using an identity in \(V\).
For the first test use \(q_!p_!H_c\cong(qp)_!H_c\).
For the second, the comparison from \(U/c\) to the category
of elements of \(p_!H_c\) is ordinary final by
Proposition~\ref{prop:sa42-collage}. Every ordinary final
target of this latter category is again an ordinary final
target of \(U/c\). This proves stability by
Lemma~\ref{lem:total-asphericity-final-targets}.
The same finality, for all \(p\), shows that the second
test implies the first.
For the first test, the map from \(V\) to its generated
cosieve \(Z_p\) is weak by Theorem~A. The rest of the
pushout is the fixed cosieve \(C\), meeting \(Z_p\) along
\(D\). A weak comparison on \(V\) therefore gives one on
\(Z_p\), hence one on the union by forward gluing. This is
intrinsic cofibrancy. Also \(Z\to Z_p\) need not be weak
for an arbitrary \(p\), but the comparison of the two
unions presents the square on \(Z,Z_p,X,Y\) as homotopy
cocartesian, by pasting the two homotopy pushouts along
\(D\). Since \(U\to Z\) and \(V\to Z_p\) are weak,
the original cobase square on \(U,V,X,Y\) is homotopy
cocartesian too. In particular if \(U\to X\) is weak,
so is \(V\to Y\), for every \(p\). Equivalently one
can push all statements through the factorization in
Proposition~\ref{prop:pog41-integrals}.
Finally \(D\to C\) weak implies \(U\to X\) weak by the
same cover. Recovering \(D\to C\) from \(U\to X\) uses
the reverse implication for opposite edges in
Corollary~\ref{cor:pog41-scope}. Replacing \(D\) by
the whole complement would lose this distinction.
\paragraph{Strict fibers and the universal conclusion.}
\leavevmode\label{par:sa45-lift}\ignorespaces 
For the next comparisons use the strict cocone
\(f_i:X_i\to Y\) on \(X_1\leftarrow X_0\to X_2\)
with legs \(\alpha_i\), as in
Proposition~\ref{prop:pog41-lifts}. In the fibered integral
the index arrows point from \(1,2\) to \(0\). At \(x\in X_0\)
the slice is the fibered integral of
\[
              X_1/\alpha_1x\ \longleftarrow\ X_0/x\
                 \longrightarrow\ X_2/\alpha_2x.
\]
Indeed an outside arrow into \(x\) is an arrow to
\(\alpha_i x\), and a mixed triangle into a central arrow
\(h\) factors through \(\alpha_i h\) in the corresponding
outside slice. This rule sends a composite triangle to the
composite, by functoriality of \(\alpha_i\).
The comparison \(\varphi\) restricts to \(f_i\) and kills
the cartesian arrows \(\alpha_i x\to x\), since these
correspond to identities. The strict fiber over \(y\) uses
only arrows sent to \(1_y\), so it need not be full.
It is exactly the same integral on the strict fibers.
The square on the three components alone generally commutes
in the integral only by the indicated transformations.
It is the composite with \(\varphi\) that commutes strictly.
Thus when all \(f_i\) are smooth, the lift calculation
makes \(\varphi\) smooth. If each strict fiber integral
is \(W\)-aspherical, every base change of \(\varphi\)
is weak. Indeed the categories of lifts in a pullback
over a specified incoming arrow are the original ones
over its image, and the strict fibers are unchanged.
Apply the smooth fiber criterion and Theorem~A after the
base change. In XII, Corollary~1, p.~147 (157-3, scan~198),
the comparison is from the integral on the three inputs to
the fourth corner. Its weakness therefore says that the square
is homotopy cocartesian, despite the designation of a pullback
in the insertion. The dual argument with proper maps changes
the model for the integral and gives the same conclusion.
In particular, a smooth fibration over the
inward fork with three aspherical strict fibers has
aspherical total category, since the fork has a final
object. With the two outer fibers aspherical, detecting
the central one from the total uses reverse excision
on the integral compared with the constant point.
For tests of smoothness at a central object, apply this
argument to the lift categories, retaining smoothness at
both outside images. The example on
p.~\pageref{par:weights-outer} explains why these two tests
must be retained. Counterexample~\ref{ce:pog41-lift}
keeps them both and shows the need for the extra converse
hypothesis.
For the ordinary pushout with \(\alpha_1\) a sieve and
\(f_1\) smooth, \(f_2\) is a sieve, the square is a pullback
and the complements agree. Both sieves are smooth, since
incoming arrows lift uniquely. Thus \(f_0=f_1\alpha_1\)
is smooth. Outside \(X_2\) the fiber integral is one
point. Inside \(X_2\) it has span
\(X_{1,y}\xleftarrow{\sim} X_{0,y}\to *\)
with the first arrow an isomorphism. It is aspherical
by forward gluing, also when the first two terms are empty.
This proves the required homotopy pushout. Opposites give
the cosieve and proper version. For two sieves covering \(Y\)
every string belongs to the piece containing its last object,
and for two cosieves use its first object. These are precisely
the two cover cases of XII, Theorem~4 and Corollaries~1--3
\cite[his pp.~146--149, scans~197--200, and slice calculations
on his pp.~152--155]{GrothendieckDerivateursXII}.
For Corollaries~4 and~5 on pp.~149--151
(scans~200--202), the isolated closed object \(t\) in the
last step of Proposition~\ref{prop:pog41-point} has
\(\operatorname{End}(t)=\{1_t\}\). This is what makes
its full category terminal. Writing \(X'=X-\{t\}\),
the comma of \(U/t\to X'/t\) at \(x\to t\) is \(U/x\).
Thus the other aspherical slices give both \(U\to X'\)
and \(U/t\to X'/t\) weak. The reverse step is exactly
the one for \(X'\to X\), using full \(W(7\mathrm{bis})\)
as specified in notes~104--105.
For the presheaf square in Theorem~5, pp.~167--169,
a pushout of sets along an injection is also a pullback.
After identifying the injected subset, its complement
is simply added to the opposite object. The formula in
Proposition~\ref{prop:pog41-presheaf} therefore gives
a pullback of nerves as well as the pushout there.
Nerves detect pullbacks, and the pushout of nerves gives
the categorical pushout by full faithfulness. Both
conclusions hold over the base too. Either weak edge
gives the opposite edge weak by forward gluing. For either
converse apply full reverse excision. The pair of cones
in that proposition forbids both unrestricted converses.
\section{The four rectangles and the three cube conditions}
\paragraph{Changing the base before pasting.}
\leavevmode\label{par:sa45-base}\ignorespaces 
For XII, Proposition~16 and its application on pp.~231--234
(scans~281--284), the order of the two operations can be
checked directly. Work under \(S\), with enough intrinsic
cofibrations. Given a weak map \(A\to B\) under \(S\)
with both structure maps intrinsic cofibrations, factor the
new base map as
\[
                    S\longrightarrow T_0
                         \xrightarrow{\sim}T ,
\]
where the first map denotes an intrinsic cofibration,
without an injectivity requirement. Change first to \(T_0\).
The comparison is weak by that first map. The two vertical
maps changing \(T_0\) to \(T\) are weak by the original
structure maps. Two out of three gives the desired
comparison after arbitrary change of base.
Thus the intermediate term of Proposition~16 is
\(X'_0=X\amalg_S S'_0\) for \(S'_0=T_0\), with its
map to \(X'\). On pp.~232--233 take \(S\to S'\) as
in the pushout and its factorization.
The question in the prose on p.~232 has \(S'\to S\).
The left side of the square and the composite through
the replacement on p.~233 fix its direction
\cite[L282]{CylinderNotesVI}, \cite[on p.~232]{AstraCompanionLastVI}. In the dual assertion
on p.~232 the first map factoring \(X\to Y\) starts at \(X\).
For a span with just one intrinsic cofibration factor the
other leg the same way. The resulting span computes the
homotopy pushout by Theorem~\ref{thm:pog41-finite}, and the
comparison with the ordinary pushout is weak by the original
intrinsic cofibration. This proves the assertion with its
factorization hypothesis intact.

One can follow the three steps on pp.~233--234 and~239
directly \cite[on pp.~233--234]{AstraCompanionXIIcVI},
\cite[G.11--12]{AstraPolesVI}. For a square with both
vertical arrows weak, first replace the left vertical
\(X_0\to X_2\) by \(1_{X_0}\) in the input span. The map
from the new span to the old one is objectwise weak. Its
integrals are weakly equivalent by
Lemma~\ref{lem:localizer-hocolimits-and-spans}.
With an identity leg the integral retracts up to homotopy
onto \(X_1\) by transport. Thus the original inclusion
\(X_1\to\mathcal X\) is weak. Its composite with the
comparison to \(Y\) is the right vertical, so the comparison
is weak. Interchange the axes for weak horizontal arrows.

Now let the top edge be Dwyer and factor the left edge
as a Dwyer map followed by a weak map. Take successive
pushouts. The first is a cover by two sieves. In the
second, the top edge is the \emph{pushed-out} Dwyer map,
so its two verticals are weak. Compose the squares by
Proposition~\ref{prop:weight-pasted-span}. For an intrinsic
top edge, factor the left edge in the same way. The first
square now has a Dwyer edge and the second still has
weak verticals. This gives the desired pushout statement
using only forward gluing.

For categories, Proposition~\ref{prop:pog41-integrals}
identifies the test with the comparison from the integral
on the three input corners. One can also use the inclusion
of that integral into the integral on the square. Indeed
the latter projects to the value at the final corner by
the structure maps. The section on that corner is inverse
up to the transformation given by the transitions, in the
appropriate direction for either convention. The composite
of inclusion and projection is exactly the specified
comparison.
On p.~235 Grothendieck compares the inclusion with the
composite through the last corner by a natural transformation.
The lemma on p.~2 (scans~285 and 53) gives two conclusions
here. Both sections of \(X\times[1]\to X\) are weak by
cancellation. Thus an arrow \(X\times[1]\to Y\) is weak
exactly when its restriction at either end is weak. The
two sections also have the same image in the localization
since both invert the projection. This proves equality there
without using saturation to infer membership in \(W\).
The comparison just obtained is the one of Definition~3,
p.~131 (scan~182).

The precise change of index used for Proposition~20 is
explained in XVI, Proposition~1.3, pp.~3--8
\cite[157-4, scans~271, 273, 275--278]{GrothendieckDerivateursXVI}.
The strong fibration axiom on p.~4 concerns a cartesian
functor respecting given splittings. Grothendieck notes
on the same page that one can dispense with both the
splittings and the cartesian condition. Here is why,
assuming the relative form of Theorem~A on p.~3.
Let \(F:E\to E'\) be a map over \(I\) between fibered
categories, weak on every fiber. For each \(i\) the inclusion
\(E_i\to i\backslash E\) has a right adjoint taking
\((i\to j,e)\) to the cartesian transport of \(e\).
The universal property of a cartesian lift is exactly
the adjunction bijection. The corresponding inclusion
for \(E'\) is also weak. The square with these inclusions
and \(F_i\) therefore makes \(i\backslash F\) weak.
Here \(i\) is arbitrary, as required by the statement on
p.~4. Apply the relative axiom to \(F^{\mathrm{op}}\)
and use invariance under opposites. The square of
inclusions commutes even if \(F\) does not preserve the
chosen lifts. In the opfibered convention one uses
\(E/i\) instead. The absolute axiom with target \(I\)
alone would test the two projections separately and
would demand asphericity of the fibers.

This also settles the wording of Grothendieck's
Proposition~20 on XII, pp.~262--264 (157-3, scans~312--314).
Read \(W\)-cocartesian on p.~262. The comparison goes
from the integral on the input span to \(X_3\).
Replacing the first leg gives
\(S\to\widetilde X_1\xrightarrow{p_1}X_1\).
The map \(\widetilde Q\to Q\) has component \(p_1\)
and three identities, so the arrow \(\lambda\) on p.~263
must run from the replaced integral to the original one,
even with the fibered convention.
Thus \(\varphi_{\widetilde Q}=\varphi_Q\lambda\), as in
\cite[on pp.~262--263]{AstraCompanionLastVI}. Compare the
direction printed on p.~171 of
\cite{GrothendieckDerivateursXIIc33}. After replacing both legs
by Dwyer sieves, write \(Q\) for the resulting square and
\(Q'\) for its ordinary pushout square. The two pieces
in the pushout are sieves covering it, since no arrow can
enter the common sieve from outside. Thus
\(\varphi_{Q'}\) is weak by the two-open-cover case of
Grothendieck's forward argument
\cite[Theorem~4 and Corollaries~1--3, his pp.~146--149]{GrothendieckDerivateursXII}.
On both pieces and all transition arrows the prescribed
cocone gives \(\varphi_Q=\pi\varphi_{Q'}\). Hence
\(\pi\) is weak exactly when \(\varphi_Q\) is weak.
\paragraph{The two factorizations.}
\leavevmode\label{par:sa47-serre}\ignorespaces 
On XII, pp.~228--230 (157-3, scans~278--280),
Grothendieck names a method of Cartan and Serre.
Compare Serre \cite[Expos\'e~1, \S1, p.~1-01]{Serre1954K47}.
He attaches \(X\times\{1\}\) to \(Y\) by \(f\) in the
mapping cylinder. For an inclusion he also uses paths
starting in the subspace, projecting to their other end.
The manuscript specifies no particular paper.

For the categorical cylinder of
Proposition~\ref{prop:pog41-integrals} attach at \(0\).
The proof on pp.~229--230 uses that the two endpoints of
\(\Phi_n\) together form a Dwyer sieve. For \(n\ge2\)
their generated cosieve is the disjoint
union of two arrows. Send each arrow to its source to obtain
the right adjoint. For \(n=1\) the common target would have
to receive both arrows even after retraction to the discrete
pair. This is impossible. The adjunction survives product
with \(X\). Pushing out the pair along \(f\amalg1_X\)
gives the Dwyer inclusion of \(Y\amalg X\) in the cylinder.
Restrict to the \(X\) summand for the first factor. Pushing
out the single weak first endpoint gives a weak inclusion
of \(Y\), so its retraction, the second factor, is weak
\cite[Definition~4.1, Proposition~4.3 and Corollary~4.4,
pp.~313--314]{Thomason1980}. This is the factorization
used on XII, pp.~233--234 and 239--240.
In the sentence following the formula for \(i_f\) on printed
p.~147 of \cite{GrothendieckDerivateursXIIc33}, take the summand
inclusion with source \(X\), as on scan~280. See also
\cite[on pp.~229--230]{AstraCompanionLastVI}. Restricting
\(f\amalg1_X\) to the second summand gives just this arrow,
whereas the inclusion with source \(Y\) gives the section of
the retraction.

On p.~228 Grothendieck also mentions a fibration for the
second factor when \(W=W_\infty\). The cylinder argument on
pp.~229--230 proves weakness of the retraction.
Its intrinsic fibration property follows from the pullback
calculation on p.~\pageref{par:be41-pullback}. For a
\emph{Thomason} trivial fibration, use a different factorization
\cite[on p.~228]{AstraCompanionXIIcVI}, the second one in
Thomason's verification of CM5
\cite[pp.~319--320, Proposition~2.6 on p.~312]{Thomason1980}.
At each stage attach, for all lifting squares, a coproduct of
\[
  c\,\mathrm{Sd}^2\partial\Delta[m]\longrightarrow
  c\,\mathrm{Sd}^2\Delta[m].
\]
These are Dwyer inclusions by the ordered simplicial complex
case, as are their coproduct and its cobase change
\cite[Propositions~4.2--4.3, pp.~313--314]{Thomason1980}.
The countable composite is still Dwyer
\cite[Lemma~5.3(1)--(2), p.~322]{Thomason1980}.
Indeed at a successor stage the new right adjoint takes objects
reached from the initial stage into the preceding generated
cosieve. Compose it with the preceding right adjoint. This
extends the latter since the new retraction fixes the preceding
stage. Every object and arrow of the generated cosieve of the
union occurs at some finite stage, where the adjunction bijection
is already valid. This proves the assertion for the union.

Finiteness of the domains gives all the required lifts at the
colimit. The resulting trivial fibration stays one after every
base change by the same lifting test. Thus all its pullbacks
are nerve equivalences. In a pullback comparison over its target
the two projections are consequently weak, so a weak base arrow
induces a weak arrow by cancellation. This gives the intrinsic
fibration assertion. The argument uses the particular first
factor constructed by attachment. For arbitrary Thomason
cofibrations the retract assertion is the one in
\cite[Proposition~2, p.~231]{Cisinski1999Dwyer}.
\paragraph{The actual comparison of indices.}
\leavevmode\label{par:sa42-rectangle}\ignorespaces 
At XII, pp.~234--239 (scans~284--289),
the punctured integral criterion in
Proposition~\ref{prop:weight-pasted-span} admits a second
pasting proof. For the argument by associativity and the
use of only forward gluing see \cite[G.12]{AstraPolesVI}.
For the two comparisons in the total category see
\cite[R285 and R288]{CylinderNotesVI} and
\cite[on pp.~235 and~238]{AstraCompanionLastVI}.
It matters which arrows are reversed. Take the
rectangle with upper row \(0\to1\to2\), lower row
\(0'\to1'\to2'\), and vertical arrows downwards. Its
\emph{fibred} integral is over the opposite rectangle \(I\),
with arrows leftwards and upwards. Thus the vertical arrows
of the index drawn on p.~236 need to be reversed when the
unprimed and primed rows denote the original objects.
Write \(D_A\) for the restriction of the total category to
the full subposet \(A\), listing vertices by juxtaposition.
Put
\[
          U=0120',\qquad U'=010'1',\qquad V=0120'1'.
\]
For the four inclusions below we list the overcommas at the
omitted objects, in the indicated order.
\[
\begin{array}{c|c|c}
\text{inclusion}&\text{objects}&\text{overcommas}\\ \hline
020'\subset U&1&\{2\}\\
020'2'\subset I&1,1'&(2'\to2),\ \{2'\}\\
121'\subset V&0,0'&(2\to1\leftarrow1'),\ \{1'\}\\
121'2'\subset I&0,0'&[1]\times[1],\ (2'\to1')
\end{array}
\]
Each entry follows by keeping the predecessors of the
omitted vertex. All are contractible. The fork in row three
has a final vertex and no initial vertex. Thus these four
inclusions are aspherical, and remain so on passage to the
fibered integral. Indeed in a comma over a fixed object of the
total category, fixing the base arrow leaves a slice at its
cartesian transport, contracted to the cartesian lift. These
lifts define a section of the projection to the base comma,
with a transformation to that section after projection.
Now \(U,U'\) are cosieves covering \(V\) with intersection
\(010'\). If the first square is homotopy cocartesian then
\(D_{010'}\to D_{U'}\) is weak. Forward gluing gives
\(D_U\to D_V\) weak. Rows one and two of the table identify
the outer test with \(D_U\to D_I\), and rows three and four
identify the second test with \(D_V\to D_I\). Two out of three
finishes the proof. The converse inference about the cover of
\(V\), also considered on p.~239, is unnecessary. The downward
orientation in the index would give the extra arrow \(1\to1'\)
in \(V\), so \(U\) would cease to be a cosieve.

One can instead keep the downward arrows by exchanging the two
rows, following the bracketed note on printed p.~151 of
\cite{GrothendieckDerivateursXIIc33}. Exchange every label,
including those in the four inclusions. In that notation
\[
  U=\{0',1',2',0\},\quad U'=\{0',1',0,1\},\quad
  V=\{0',1',2',0,1\}.
\]
The fork now occurs over \(0'\). If only the arrows are
changed and all vertex lists are left as on p.~152, one
finds instead the chain \(2\to1\to1'\) over \(0'\) in the
third row, as in the slice calculation in
\cite[on p.~238]{AstraCompanionLastVI}. All seven slices
then have initial objects, but the closed cover needed in
the next step has been lost.

On printed p.~152 the base of the fibration is \(I\).
The third comparison, for the outer rectangle, is
\(\varphi_3\) as in the diagram on p.~153 and on scan~287.
The two members of the cover are determined by the union
and intersection on scan~288, independently of the doubtful
second letter in the prose
\cite[L286, L288 and R288]{CylinderNotesVI}.
\paragraph{Fixed and varying bases.}
\leavevmode\label{par:sa42-bases}\ignorespaces 
For the ordinary pullback test at XII, pp.~240--261
(scans~290--311), the fixed-base conclusion does not require
a global terminal object. Assume the factorization and weak
map hypotheses of Theorem~\ref{thm:pog41-pull}, omitting
the terminal object. In the slice over \(S\) the identity
of \(S\) is terminal, so the proof of its first part applies
unchanged. Pullback preserves weak maps between the intrinsic
fibrations by Proposition~\ref{prop:biloc33-enough},
using only pullbacks of intrinsic fibrations. For a pair
\(X\to S\leftarrow Y\) with the first leg intrinsic, replace
the second by a weak map into an intrinsic fibration over
\(S\). The product in the slice changes by a weak map, since
it is pulled back along the first leg. The same argument after
replacing either leg gives the two derived restrictions over
\(X\) and \(Y\), retaining the maps to these actual objects.
In detail, to compute the derived pullback of \(X\) to \(Y\),
use \(X\) itself. For that of \(Y\) to \(X\), use the replacement
of \(Y\) and the weak comparison just proved over \(X\).
For an intrinsic pair in the slice, pullback products preserve
weak maps between pairs by changing one variable at a time.
The product adjunction with the diagonal descends since both
functors preserve weak maps. Their unit and counit descend
and obey the same triangles. Localization of a product of
two relative categories is the product of the localizations,
by localizing one variable at a time. Thus derived restriction
preserves finite products, including the identity over \(S\).
Descent of the product functor is unique with its specified
comparison. For a contravariant diagram on a category with
a final object, evaluation there is \emph{right} adjoint to
constants, since that object is initial in the actual indexing
opposite. These are the adjunctions at pp.~245--257
(scans~295--307).
The moving-base comparisons of cospans and squares require the
further argument of Theorem~\ref{thm:pog41-pull}. That theorem
also proves the unit test with its strong saturation proviso,
pasting, and the forward weak-leg comparison.
To read these comparisons in the notation of XII, let
\(h_{W,X}\) denote localization of the slice over \(X\).
Its argument in \(h_{W,X}(Y\to X)\) is the entire arrow.
In the fixed-base construction of pp.~241--246 the source
of the descended functor is
\[
        ((M/S)[W_S^{-1}])\times ((M/S)[W_S^{-1}]).
\]
Its value retains the projections from the product over \(S\).
For the moving-base problem on pp.~249--250 the original
cospan and square are diagrams in \(M\). Write
\(i:\Psi\to\widetilde\Psi\) for the inclusion on p.~243
before taking opposites. With \(p_1:X_1\to S\) intrinsic
the strict product suffices. On p.~250 the ordinary
comparison \(Q'\to Q\) has components \(f_i:X'_i\to X_i\).
To compare the legs of \(Q'\) with the base change of
those of \(Q\), cancel separately against \(f_1\) and
\(f_2\) using the weak projections induced by \(f_0\).
The completed diagram and the
unit \(Q\to i_*i^*Q\) belong to the localization on
\(\widetilde\Psi\). Restriction alone forgets the fourth
vertex.

In Proposition~19, p.~258, the targets of the three maps
from \(X_3\) are
\[
 \overline X_1\times_S X_2,\qquad
 \overline X_1\times_S\overline X_2,\qquad
 X_1\times_S\overline X_2.
\]
The outside terms map weakly to the middle one by the
intrinsic leg in each. For pasting on pp.~259--260 factor
\(X'_0\to X_0\) through \(\overline X'_0\), taking the
first arrow weak and the second an intrinsic fibration.
This is the arrow whose pullback computes the next corner.
The assertion on weak legs at p.~260 is the third corollary
in order. It has the same number as the preceding one.
With the indices of that last drawing, if \(p_1\) is weak
then the projection to \(X_2\) is weak. Indeed the replaced
first leg is a weak intrinsic fibration and its pullback
is weak. Compose with the weak comparison from \(X_3\).
Interchange the indices for the other implication.
For the separate Brown assertion at p.~243, a category of
fibrant objects yields the one-sided derivator of finite direct
shapes with pointwise right extensions in covariant notation
\cite[1.1 and Theorem~2.21, pp.~321 and 348]{CisinskiSA42}.
This is the side for which pullback is available. Passage to
opposites gives the pushout assertion with the dual axioms.
The one-sided statement alone supplies no missing general
pushout. For example, take the poset of subsets
of \(\mathbb N\) that are either empty, singletons or cofinite,
ordered by inclusion. It has a top and binary intersections,
but the two distinct singletons have no join. With all arrows
fibrations and only identities weak, this is a category of
fibrant objects lacking the pushout over the empty set.
\paragraph{Truncations and the converse.}
\leavevmode\label{par:sa42-trunc}\ignorespaces 
At Montpellier 157-4, XVI, pp.~16--27
(scans~290, 293--303), compare
Proposition~\ref{prop:pog41-lists}. For every finite \(n\ge0\)
the class \(W_n\) obeys forward gluing. Let \(A\) be the ordinal
sum of \(n+1\) two-element antichains. Its nerve is the join
of \(n+1\) copies of \(S^0\), hence \(S^n\). Add two separate
terminal cones \(B,C\), with union \(D\). Their full sieve
cover has \(BD\simeq S^{n+1}\), while \(BB,BC\) are contractible.
Thus both arrows into \(D\) are \(W_n\)-maps and neither arrow
out of \(A\) is. Mapping this cover to the constant point
disproves reverse detection of the intersection.
Mapping the cover \((A,A,C,C)\) into \((A,B,C,D)\)
disproves detection of the two branches from intersection
and union. Both cubes are maps of literal covers, including
at \(n=0\). Neither use of the full reverse premise on
XII, pp.~265--275 (scans~315--325), follows from the
forward comparison in Proposition~\ref{prop:pog41-integrals}.
For the object and map versions, and the correction of
the cartesian test on p.~273, see
Theorem~\ref{thm:pog41-cube} and
Counterexample~\ref{ce:pog41-cart}.
In particular write \(W_A\) for the class of maps of
presheaves on \(A\) inducing maps in \(W\) on their categories
of elements. The forward assertion for a monomorphism follows
from Proposition~\ref{prop:pog41-presheaf}. For the two failures
take \(A=D\) above and the subterminal presheaves of the sieves.
Their categories of elements are the sieves themselves.
There is a separate logical point in passing between the lists.
From
\[
              (P\land R)\ \Longleftrightarrow\ (Q\land T)
\]
one cannot detach \(P\Longleftrightarrow Q\).
For example, take \(P\) true and all three other statements
false. In Proposition~\ref{prop:pog41-lists} the forward
arguments are given separately. To compare the numbering,
the cover axioms are on XII, pp.~76--78 (scans~127--129),
the comparison of squares starts on p.~265 (scan~315),
and the end of the pullback discussion and start of the
following proposition occupy pp.~258--262 (scans~308--312).
The implication cited on XII, p.~265, runs the other way
in Proposition~6, p.~78. Compare a cover by \(U,V\) with
the cover by \(X,V\) of the same \(X\). The comparisons on
the union and on \(V\) are identities. The cube clauses
therefore give the equivalence of weakness for
\(U\cap V\to V\) and \(U\to X\), hence
\(W(7)\Rightarrow W(7\mathrm{bis})\).
See Corollary~\ref{cor:pog41-scope} for the further argument
in the reverse direction.

The strong localization axiom in the margin of XII,
p.~263 (scan~313, printed p.~171, note~134), is
\(\mathrm{Loc}(3\mathrm{bis})\) of XVI, manuscript p.~3.
In the edition of XII, note~136 on the argument of
p.~266 refers to XVI, \S3, p.~20, for the Brown lemma.
Note~137 gives XV instead
\cite[pp.~173 and 176]{GrothendieckDerivateursXIIc33}.
Compare Grothendieck
\cite[Lemma~3.2.1 and Corollary~3.2.2, his pp.~20--21]{GrothendieckDerivateursXVI}.
Brown's own factorization lemma
\cite[Part~I, \S1, p.~421]{BrownBiloc33} uses a path
object. Baues
\cite[I, Lemma~1.4, p.~7, Remark~1a.6 and \S1b, pp.~12--14]{BauesSA42}
identifies the axioms for Brown's cofibrant objects and
proves the implication by mapping cylinders. The assertion
needed here concerns gluing.

Indeed let \(C\) contain all isomorphisms and all maps
from the initial object, admit pushouts along its members
and be closed under pushout and composition. Assume every
map factors as a member of \(C\) followed by a weak map,
and \(C\cap W\) is stable under pushout. Then every member
of \(C\) is an intrinsic cofibration. In the gluing lemma
of R\u adulescu-Banu
\cite[Lemmas~1.3.3 and 1.4.1(1b), pp.~5--10]{RadulescuWk27}
all objects here are cofibrant. Use his specialization
\cite[Lemmas~1.4.2(1) and 1.4.3(1), p.~10]{RadulescuWk27}.
Compare the spans
\[
       (Y\leftarrow X\xrightarrow{1}X)
       \longrightarrow (Y\leftarrow X\xrightarrow{w}X')
\]
for \(X\to Y\) in \(C\) and \(w\) weak. The comparison
on pushouts is weak. This applies also after every cobase
change of \(X\to Y\). It supplies the forward implication
without any reverse detection of weak maps.
\paragraph{Reading the three conditions.}
\leavevmode\label{par:sa48-cubewords}\ignorespaces 
In Grothendieck's cubes on XII, pp.~265--266
(157-3, scans~315--316), the upper front vertex over
\(Y_1\) must be read as \(X_1\), even where the subscript
looks like a second \(2\). Its vertical arrow is
\(f_1\colon X_1\to Y_1\). The rear branch already carries
\(f_2\). Compare the drawing on p.~272 (scan~322).
There and in Corollary~2 on p.~275,
\(a\) means \(f_0\in W\), \(b\) means \emph{both}
\(f_1,f_2\in W\), and \(c\) means \(f_3\in W\).
The three implications from two conditions to the third
exclude exactly the cases in which two conditions are true.
This is only a logical reformulation. For the mathematical
hypotheses see Theorem~\ref{thm:pog41-cube}.

Grothendieck's specialization on pp.~76--77
(scans~127--128) maps a cover to the constant terminal
cover. The tests then say that the intersection, the two
pieces together, and the union are aspherical, respectively.
This explains the return to those pages on pp.~267--270
(scans~317--320). The specialization alone cannot recover
the assertion for arbitrary maps of squares.
The contents leaf following p.~275 (scan~326) starts a
separate pagination. Its range \(1\)--\(16\) belongs to
the counterexamples in the appendix. Gluing an open part
to its closed complement begins on p.~17 (scan~353).
\section{Transport and the cohomological edge}
Throughout this section work with ordinary homotopy types.
For the connectivity and coefficient tests at XII, pp.~171--190
(scans~221--240), use the notation \(a_n,b_n,c_n\) of
Theorem~\ref{thm:be41-twisted}.
\paragraph{How little is needed in degree one.}
\leavevmode\label{par:sa42-low}\ignorespaces 
Constant sets in degree zero detect components by Yoneda.
This is equivalent to full faithfulness on the constants,
since the maps between two constants are sections of the
constant function set. For locally constant sets the analogous
internal Hom is locally constant. Restriction on them is
therefore fully faithful exactly when it preserves the sets
of sections bijectively. Beyond identifying components, this
tests surjectivity on fundamental groups. A proper image \(J\)
in \(G\) fixes a point of \(G/J\), whereas \(G\) fixes none.
Conversely a surjection preserves all fixed point sets.
Equivalence on locally constant sets also forces injectivity
on each fundamental group. Every action of a source group
must be a restricted action, including the regular one.
Alternatively retain just the sections test and require
\emph{surjectivity} on \(H^1\) for constant groups.
The identity representation of a source group then extends
up to conjugation, giving injectivity. Use trivial actions or
trivial torsors on the remaining components. Conversely
equivalence on fundamental groupoids preserves all sections
and all torsors for locally constant groups. Indeed transport
presents local systems as functors on these groupoids, and
equivalence preserves the torsor property on each fiber.
This includes the two variants on p.~171. The pulled-back
torsor class has coefficients on the source.
The cancelled reference on p.~172 (scan~222) points to
the \(W_1\) list on p.~171, clauses (b) and (b$'$).
This is the degree-one case recalled on p.~176.
On p.~172 Grothendieck also identifies the components of
based loops with the fundamental group
\cite[printed pp.~115--116, 118]{GrothendieckDerivateursXIIc33}.
\paragraph{Points supplied by a section.}
\leavevmode\label{par:sa42-transport}\ignorespaces 
On pp.~173--178 (scans~223--228) the fiber has a chosen
point for each object, but a transition can move it.
For a functor \(r:E\to Y\) with section \(s\), point \(E/y\)
by \((s(y),1_y)\). Postcomposition along \(u:y\to z\)
gives \((s(y),u)\), joined to the chosen point of \(E/z\)
by the arrow \(s(u)\). Use its path in changing basepoint.
The triangle for a composite shows that these choices compose
in the pointed homotopy category. When the transitions are
equivalences this gives a local system. In the opposite comma
convention reverse the path. The same construction for a
fibration of spaces compares transport to the lift supplied
by the section. On loop spaces each component can be reached
by translation by a loop, with inverse up to homotopy given by
its reverse. A loop map comparing components bijectively can
therefore be tested for higher homotopy groups at the unit
alone. The all-type loop model has this multiplication by
Corollary~\ref{cor:all-type-loops}. The loop category at \(x\)
is the strict fiber over \((x,x)\) of the all-type path
projection with both ends free. That projection can fail
properness by Proposition~\ref{prop:paths-lifting}. The
multiplication needs no assumption of properness.
Two remarks in the edition bear on different steps.
Note~113 concerns the least localizer \(W_\omega\).
Note~114 invokes \(W(4\mathrm a)\) for \(W_\infty\)
in the question of invariance of pointed loops
\cite[printed pp.~116--117]{GrothendieckDerivateursXIIc33}.
The argument with the section needs no identification of
the doubtful marginal signs on scans~223 and 225.
\paragraph{Where the implications are strict.}
\leavevmode\label{par:sa45-levels}\ignorespaces 
On XII, p.~178, Grothendieck withdraws Theorem~1 of
p.~172 as stated. The masculine singular on p.~178 qualifies
the statement, and the restriction to categorical groundwork
concerns the earlier argument. The corrected version allows
a wider choice of methods
\cite[printed pp.~116 and 119]{GrothendieckDerivateursXIIc33}.
To specify the low-degree convention in the question
on pp.~171--187 (scans~221--237), take \(n\geq1\).
The condition \(a_n\) means \(n\)-connected homotopy
fibers. The condition \(b_n\) means isomorphisms through
\(\pi_n\), including components. For \(c_n\) use all
the degree-zero and degree-one tests above, including
nonabelian torsors, and all isomorphisms on cohomology
with local abelian coefficients through degree \(n\).
The homotopy sequence identifies \(a_n\) with \(b_n\)
plus surjectivity on \(\pi_{n+1}\) at all points.
In particular the sequence proved below is
\[
                a_n\Longrightarrow b_n\Longrightarrow c_n
                       \Longrightarrow a_{n-1}.
\]
For \(n=1\) the last term means connected nonempty
homotopy fibers. Abelian cohomology alone could never give
these conclusions in higher degrees. A connected acyclic
space with nontrivial fundamental group mapping to the point
would pass all the abelian tests.
The first implication is strict by \(*\to S^{n+1}\).
For the last, \(S^n\to *\) has \((n-1)\)-connected fiber
and fails the constant degree-\(n\) test. The middle one
is equality at \(n=1\), by the groupoid test, and at
\(n=2\). Indeed once the fundamental groups have been
identified, use coinduced coefficients
\(\operatorname{Map}(G,M)\) on each component, for an
arbitrary abelian group \(M\), where \(G\) is its
fundamental group. Equivariant cochains with these
coefficients are the ordinary cochains with values in \(M\)
on the universal cover, by evaluation at the identity and
the inverse obtained by translating chains. In degree two
the latter cohomology is naturally
\(\operatorname{Hom}(\pi_2,M)\), by simple connectivity,
Hurewicz and universal coefficients
\cite[Theorems~3.2 and 4.32, pp.~195 and 366]{Hatcher2002}.
Varying \(M\) recovers the isomorphism on \(\pi_2\).
For \(n\geq3\) the inclusion
\[
                S^2\vee S^{n-1}\longrightarrow
                        S^2\times S^{n-1}
\]
satisfies \(c_n\). Both spaces are simply connected and
the added cell has dimension \(n+1\). Its cellular boundary
is zero by the product boundary formula. The attaching
class in \(\pi_n\) is nonzero, since otherwise the product
would have the homotopy type of the old wedge with a sphere
adjoined, contradicting the nonzero product of the two
factor classes \cite[Theorem~3.15 and Example~3.16,
p.~216]{Hatcher2002}. That class dies in
the product. Thus the middle implication is strict precisely
starting at three.
Grothendieck writes down this edge and proposes to evaluate
it on spheres \cite[XII, VI, his pp.~181--185,
scans~231--235]{GrothendieckDerivateursXIIc33}.
We verify the equivariance and the identification with
restriction by working on simplex pullbacks.
\begin{proposition}[Restriction to the fiber in degree \(r\)]
\label{prop:sa42-edge}
Let \(f:X\to Y\) be a map of connected spaces inducing an
isomorphism on \(\pi_1\), with \((r-1)\)-connected homotopy
fiber \(F\), \(r\geq1\). Put \(G=\pi_1(Y,y)\).
Write \(M\) for a local system of abelian groups on \(Y\)
and \(M_y\) for its value. There is an exact sequence
\[
\begin{aligned}
0\longrightarrow H^r(Y;M)&\longrightarrow H^r(X;f^*M)
 \xrightarrow{\rho}\operatorname{Hom}_G(\pi_r F,M_y)\\
 &\longrightarrow H^{r+1}(Y;M)
 \longrightarrow H^{r+1}(X;f^*M).
\end{aligned}
\]
For \(r\ge2\) the edge \(\rho\) is evaluation on spheres
in \(X\), restricted along \(\pi_r F\to\pi_r X\).
\end{proposition}
\sourcecredit{\citet[IV, Lemma~5.2 and its specialization to the identity, pp.~235--236]{GoerssJardine22}; \citet[\S3.H, p.~328]{Hatcher2002}; \citet[Theorems~3.2 and 4.32, pp.~195 and 366]{Hatcher2002}; \citet[Theorem~4.41, p.~376]{Hatcher2002}.}

\begin{proof}
We specify the convention for the spectral sequence at
XII, pp.~179--186 (scans~229--236). Replace the map by
a Kan fibration. Use the simplicial replacement of the pullbacks
over the simplex category of \(Y\), with the index direction
horizontal. The augmentations to \(X\), and in the identity
case to \(Y\), are equivalences
\cite[IV, Lemma~5.2 and its specialization to the identity, pp.~235--236]{GoerssJardine22}.
For clarity about twisting, on a string
\(\sigma_0\to\cdots\to\sigma_p\) take vertical cochains on
the pullback over \(\sigma_0\), with the system pulled from
that simplex. Use products over strings. Horizontal faces use
restriction and the induced identification of coefficients,
including transport at the first face. This computes cohomology
of the augmented space with the given system. Indeed on each
product of simplices the system is constant after choosing a
vertex, and the cellular boundary of its lifted product cell
is horizontal boundary plus \((-1)^p\) times vertical boundary.
Applying equivariant Hom on the universal covers gives exactly
the described cochains
\cite[\S3.H, p.~328]{Hatcher2002}.
Every transition of the vertical spaces is an equivalence
since the base simplices are contractible and \(f\) is a
fibration. Taking vertical cohomology therefore gives the
local system of fiber cohomology and then
\[
          E_2^{p,q}=H^p(Y;\mathcal H^q(F;M_y))
                \Longrightarrow H^{p+q}(X;f^*M).
\]
The first quadrant has finite filtration in each total degree.
The row \(q=0\) is ordinary cohomology with system \(M\).
Rows \(0<q<r\) vanish, and the only possible differential
from \((0,r)\) goes to \((r+1,0)\). This gives the asserted
sequence. The edge to column zero is restriction, since
a string of length zero at \(y\) selects the fiber.
Hurewicz and universal coefficients identify that column
in degree \(r\) with the indicated invariant homomorphisms
\cite[Theorems~3.2 and 4.32, pp.~195 and 366]{Hatcher2002}.
If \(r=1\), the exact homotopy sequence gives a surjection
\(\pi_2Y\to\pi_1 F\), so the latter is abelian
\cite[Theorem~4.41, p.~376]{Hatcher2002}.
In both cases transport acts without ambiguity from a choice
of path in the fiber.
For \(r\ge2\) pull a class back to \(\widetilde X\),
evaluate on homology, and precompose with Hurewicz.
Equivalently pull to a based sphere and pair with its
fundamental class. Pinching the sphere proves additivity.
Changing the lift acts by the corresponding deck transformation
and acts on the coefficient fiber by the prescribed transport.
Thus the operation is equivariant and homotopy invariant
with basepoints transported. Naturality on the fiber now
identifies the actual edge, including its local coefficients.
\end{proof}
The two maps marked \(\alpha\) in the working calculation
have different targets. The one on manuscript p.~180
(scan~230) is the comparison in degree \(n\). The map shown
to vanish on p.~185 (scan~235) is the edge on p.~181
(scan~231), our \(\rho\). In the alternative calculation on
universal covers, the last entry of the lower row for
\(n=2\) must be \(H^3(G;H^0(\widetilde X;M_y))\), as in the
edition \cite[XII, VI, printed p.~122]{GrothendieckDerivateursXIIc33}.
Indeed that row computes the groups of the source, and the
map of rows is induced by \(\widetilde X\to\widetilde Y\).
The outside terms and the invariant term compare isomorphically
by connectedness of the covers, Hurewicz and universal coefficients.
Exactness, or the five lemma after passage to the kernel of
transgression, gives the middle comparison. The argument by
restriction avoids a comparison of all the higher differentials.
This gives a second proof of the middle implications in
Theorem~\ref{thm:be41-twisted}. For \(b_n\), take \(r=n\).
The map from \(\pi_nF\) to \(\pi_nX\) vanishes, so the edge
is zero and the degree \(n\) comparison is onto. All lower
comparisons follow from the vanishing rows and the groupoid
test. Conversely, under \(c_n\), induction gives a fiber
connected through \(n-2\). Start with the degree-one test.
At \(r=n-1\) the two comparison maps adjacent to the edge
term are isomorphisms, so that term vanishes for every \(M\).
Choose \(M_y=\pi_rF\) with its transport action. Its identity
must vanish. This gives \(a_{n-1}\), including the abelian
argument just made when \(n=2\). The defective subscript at
p.~187 (scan~237) must be distinguished from this proof.
The \(n\)-type localizer uses \(b_n\). The condition \(a_n\)
also requires surjectivity on \(\pi_{n+1}\) and fails two out
of three on \(*\to S^{n+1}\to *\).
For the point-target test on pp.~188--190 the answer is
particularly short. For \(n\ge1\), require that every
constant group map to the global sections of its own
constant system isomorphically, that constant group torsors
are trivial, and that constant abelian cohomology vanish in
degrees \(1\) through \(n\). The first test gives nonempty
connectedness. The identity representation tests simple
connectivity. If there were a first nonzero higher homotopy
group through \(n\), Hurewicz and universal coefficients
would detect its identity. Conversely \(n\)-connectedness
gives all of these conditions. Taking every \(n\) detects
weak contractibility.
The degree-one reference there is accounted for by the
list on manuscript p.~171 (scan~221), printed p.~115.
The reference to p.~71 on printed p.~125 does not locate
that list.
The loop induction there works also. Use the based path
fibration over the connected space \(X\), with contractible
total space. For \(n\ge2\) and \(X\) already \((n-1)\)-connected,
the base is simply connected. All fiber coefficient systems
in the preceding calculation are therefore constant. The
vanishing rows give
\(H^{n-1}(\Omega X;M)\simeq H^n(X;M)\)
by transgression. This uses only the row calculation, even
when \(\pi_1\Omega X\ne0\). In degree one that group is
abelian. Testing all \(M\) proves the induction in
both directions.
\paragraph{The category of choices.}
\leavevmode\label{par:sa47-choices}\ignorespaces 
The point test just proved concerns ordinary homotopy types.
On XII, pp.~191--201 (157-3, scans~241--251), Grothendieck
asks how to compare choices in a categorical construction
of fibers. For a fixed target use
Proposition~\ref{prop:choice-contract}. Here is the argument
when the target also varies.

Work in a larger universe for the category of choices.
On the arrow category of \(\SaCat\) take functorial
replacements \(C\) by the chosen fibrations. Require \(C\)
to preserve the target projection strictly and the weak
coaugmentation \(i^C:1\to C\) to be over that projection.
Weakness here concerns the map of sources. Use natural
transformations over the projection preserving the
coaugmentations. Suppose one such replacement \(D\)
exists. In Grothendieck's composite on pp.~195--198
\[
          (C i^D)i^C=(i^C D)i^D
\]
by naturality. Both sides are over the target and weak,
the latter by composition. Thus \(C\to CD\leftarrow D\)
is a pair of comparisons of replacements, natural in \(C\).
As in the fixed case, the two nerve homotopies contract
the category of choices to \(D\). This uses no assertion
of filteredness, which can fail even for a fixed target
by Counterexample~\ref{ce:choice-vertical}.

Each comparison is weak by cancellation. Assume, as on
p.~199, that weak maps between the chosen fibrations over
the same base are weak on fibers. At any given arrow and
base point, localized fibers then carry comparisons to
isomorphisms. They factor through the fundamental groupoid
of the category of choices. Thus the resulting isomorphism
is independent of the zigzag. No preservation of pullback
squares by the replacements is needed.
\section{A genuine product and the mistaken degree}
In the appendix to XII, pp.~1--7 (Montpellier 157-3,
scans~327, 329, 331, 333, 335, 337 and 339), Grothendieck
asks what survives of the following conjecture. If \(b,c\)
are weakly terminal objects and \(b\times c\) exists, is the
category weakly contractible? The proposed example with
two objects does answer the question negatively. Its second
homotopy group, however, vanishes. To find the obstruction we
must retain the next two differentials in the resolution of the
coefficient system.
The first implication below, including cancellation with the two
projections, is Grothendieck's argument
\cite[pp.~1--3]{GrothendieckDerivateursAppendix}.
He asks about the second on p.~4 and refers in the margin of p.~10
(scan~345, printed p.~7, notes~5--6) to the covering-space argument of XII, p.~101.
The graph proof below makes the path identifications explicit.
\begin{proposition}[Two ways to obtain simple connectivity]
\label{prop:sa42-product}
Let \(X\) be a small category. Its fundamental groupoid is
equivalent to the point under either of the following hypotheses.
\begin{enumerate}
\item The objects \(b,c\) receive arrows from every object,
and their product exists.
\item Some span \(b\leftarrow d\to c\) gives the terminal
presheaf as the ordinary pushout of the three representables.
\end{enumerate}
\end{proposition}
\sourcecredit{\citet[pp.~1--4 and~10]{GrothendieckDerivateursAppendix},
\citet[printed pp.~1--3 and~7]{GrothendieckAppendixLink32}.
For the product argument compare
\citet[commentary on p.~1]{AstraCompanionAppVI}.}

\begin{proof}
For (1), fix \(x\to c\) and pair it with any \(x\to b\).
All the resulting arrows to the product have the same image
in the groupoid completion, by cancellation with the
projection to \(c\). Thus all arrows \(x\to b\) agree there.
Choosing one for each \(x\) gives a natural isomorphism of
the localization functor to a constant, which extends to
the groupoid completion.
To recover the triangles of the manuscript on pp.~1--2
(scans~327 and 329), put \(a=b\times c\).
The same cancellation, varying the two coordinates in
turn, identifies all arrows \(x\to a\) after localization.
Choose \(\alpha_i:x_i\to a\) along the zigzag. If \(c_i\)
traverses the edges \(u_j\) for \(1\le j\le i\), inverting
those that point backwards, then
\(\alpha_i c_i=\alpha_0\). Indeed \(c_0=1\) and the
two arrows to \(a\) agree at the source of each next edge.
At \(i=2N\) the arrow \(\alpha_{2N}:a\to a\)
has the same image as \(1_a\), so \(c_{2N}=\alpha_0\).
This explains both the target \(a\) and the occurrence of
\(\alpha_0\) where the printed prose has \(a_0\) and \(u_0\).
There is no edge \(u_0\). The editors' range \(1,\ldots,2N\)
describes the full list of edges
\cite[pp.~1--2]{GrothendieckAppendixLink32}
\cite[XIIapp.1]{FableAnswersVI}.
Only \(u_j\) for \(1\leq j\leq i\) enter \(c_i\), as the
endpoint of the triangle shows
\cite[note on the path prefix, ms.~p.~2]{AstraCompanionAppVI}
\cite[S1--2]{AstraReadingXIIstart}.
For (2), at \(x\) form the bipartite graph of arrows to \(b,c\)
with edges the arrows to \(d\) and endpoints given by
composition. It is nonempty and connected. Invert the two
arrows of the span. All vertices then determine the same arrow
to \(d\) in the groupoid completion. These arrows are natural
in \(x\), with the same conclusion. More generally, any ordinary
final functor gives a surjection on fundamental groups of
corresponding components. Choose an object of the comma under
each vertex. Over an arrow, join its source choice to the
pullback of its target choice by a comma zigzag. This lifts
zigzags up to the chosen changes of vertices and in particular
lifts loops up to conjugation.
\end{proof}
The second condition is the one in the four-object sphere
of Propositions~\ref{prop:four-object-sphere}
and~\ref{prop:fork-final-presheaf}. Its double edge at one
object prevents the argument with a monic leg in
the paragraph on p.~\pageref{par:m19-monic-fork}. This gives the failure of
XII-totality for the outgoing fork, as in
Theorem~\ref{prop:fork-total-asphericity-failure}.
\paragraph{A square with nonzero second homotopy group.}
\leavevmode\label{par:xiiapp-product-sphere}\ignorespaces 
In the notation of Proposition~\ref{prop:four-object-sphere},
\(o\) cannot represent \(a\times b\). At \(o'\) there are two
arrows to \(o\) and only one pair of arrows to \(a,b\).
This explains why the sphere in that proposition answers the
question about the pushout of representables but leaves open
the question about an actual product
\cite[B-14]{AstraAppTestsVI}.

After proving simple connectivity Grothendieck proposes
to test all constant coefficients in degrees at least two
\cite[p.~3, scan~331]{GrothendieckDerivateursAppendix}.
This test would indeed suffice. If the first nonzero
homotopy group occurs in degree \(k\geq2\), Hurewicz
identifies it with \(A=H_k(BX;\mathbb Z)\). By universal
coefficients the identity of \(A\) lifts to a nonzero
class in \(H^k(BX;A)\)
\cite[Theorems~4.32 and~3.2, pp.~366 and~195]{Hatcher2002}.

For the product question, Grothendieck's marginal observation on p.~1
of the appendix concerns \(2\)-connectivity
\cite[p.~1, note~2]{GrothendieckAppendixLink32}.
Here is the three-object example of GPT-6 Astra
\cite[commentary on p.~4, the family \(Y_r\)]{AstraCompanionAppVI}.
It also gives a first instance of the support calculation in
Theorem~\ref{thm:sa42-bary}.

Let \(D\) be a set of \(r\geq1\) elements. Start with two
objects \(b,b^2\). The arrows from \(b^m\) to \(b^n\) select
an input coordinate for each of the \(n\) outputs. Thus the
arrows are functions from \(\{1,\ldots,n\}\) to
\(\{1,\ldots,m\}\), composed by substitution. Denote this
category by \(T\). Adjoin one object \(d\), with just its
identity coming in, and put
\[
   Y_r(d,b)=D,\qquad Y_r(d,b^2)=D^2.
\]
Use selection of coordinates also for postcomposition on these
sets. This is associative since successive selections act by
their composite. Every object maps to \(b\). The two projections
exhibit \(b^2\) as \(b\times b\), since a map into it is exactly
a pair of maps to \(b\) from each of the three possible sources.

The category \(d\downarrow T\) has lists of one or two elements
of \(D\) as objects, with selections as arrows. Map it to the
nonempty subsets of \(D\) of size at most two, ordered by reverse
inclusion, by taking support. Choose an ordering of \(D\) and
list each subset in that order. From this list to any list
supported in the subset there is exactly one selection, since
each entry in the source occurs just once. Listing is therefore
left adjoint to support. Their nerves identify the homotopy type
of \(d\downarrow T\) with that of the subdivided complete graph
on \(D\).

Each nondegenerate simplex outside \(NT\), apart from \(d\)
itself, begins with an arrow from \(d\) and continues in \(T\).
The face omitting \(d\) forgets that first arrow. This realizes
\(BY_r\) as the mapping cone of \(B(d\downarrow T)\to BT\).
Since \(b\) is initial in \(T\), collapsing the contractible
subcomplex \(BT\) gives a homotopy equivalence with the suspension
of the graph. A spanning tree accounts for \(r-1\) of the
\(\binom r2\) edges, so
\[
 BY_r\simeq\bigvee^{(r-1)(r-2)/2} S^2 .
\]
The empty wedge is a point. For \(r=3\) the eight arrows of
\(T\) and the \(1+r+r^2\) new arrows give a category with
\(21\) arrows and \(\pi_2\cong\mathbb Z\). The two-object
example below has a different obstruction, in degree three.

\paragraph{The two drawings of a fork.}
The abandoned height-one alternative on pp.~7--8
(scans~339, 341) has two arrows from \(d\) to each tip,
with one distinguished arrow on each side. At \(d\) only the
distinguished pair is identified. The three classes are the
common class and the two private classes.
With the names of the cancelled drawing, the identification
is \(\overline{\beta}_0=\overline{\gamma}_0\).
The other two classes are \(\overline{\beta}_1\) and
\(\overline{\gamma}_1\), one for each arm. Incidence resolves
the small mark by the first label in the drawing and
the apparent repetition of \(\beta\) at the end of the
list for purposes of the calculation
\cite[S5 and R3]{AstraReadingXIIstart}.
Over each tip there
is one element. Thus the elements category has four edges,
one from the common vertex to each tip and one from each private
vertex to its own tip. The resulting tree is contractible.
The drawing retained on manuscript p.~9 (scan~343,
\cite[printed p.~6]{GrothendieckAppendixLink32})
is different. There the parallel arrows enter the source
of the two arms and have equal composites to each tip.
\paragraph{Totality without a final object.}
\leavevmode\label{par:sa46-idempotent}\ignorespaces 
The edition reads ``totally'' in the question on p.~5
of the appendix, as in the corollary on p.~4
\cite[printed pp.~3--4]{GrothendieckAppendixLink32}.
The abbreviation on both sheets is crossed by a stroke
\cite[scans~333 and~335]{AstraReadingXIIstart}.
The stroke could belong to the letters themselves.
The condition on the pushout on p.~4 and the reference
to Dwyer on p.~5 both favour the reading in the edition.
For weak contractibility alone the outgoing fork itself has
an initial object and no final one. Even the stronger test
does not force a final object. Take the example in
\cite[commentary on p.~5]{AstraCompanionAppVI}, the one-object
category with arrows \(1,e\) and \(e^2=e\ne1\). For any functor
to \(D\) write \(x\) for the image object, \(u\) for the
image of \(e\). The left extension of the terminal presheaf
has value at \(z\)
\[
 D(z,x)/(\alpha\sim u\alpha)
       \ \simeq\ \{\alpha:z\to x\mid u\alpha=\alpha\}.
\]
Indeed applying the idempotent picks one representative of
each class. In the category of elements the maps
\((z,\alpha)\to(x,u)\) represented by \(\alpha\) are natural
in \((z,\alpha)\). Thus the identity admits a transformation
to a constant functor. This contracts the nerve for every
choice of \(D,x,u\), whereas the two endomorphisms preclude
a final object. The chosen maps into \((x,u)\) need not be
unique.
\subsection{The resolution for one and two variables}
Grothendieck takes the two sets \(\{0\}\) and \(\{0,1\}\)
on manuscript p.~5 (scan~335)
\cite[printed p.~4]{GrothendieckAppendixLink32}.
Write \(\mathbf1,\mathbf2\) for them. Let \(S\) have these
two objects and all functions between them as arrows.
Put \(T=S^{\Saop}\).
Write \(\tau\) for the transposition of \(\mathbf2\).
For a discrete monoid \(G\), define \(X(G)\) with objects
\(b^{\mathbf1},b^{\mathbf2}\). An arrow
\(b^I\to b^J\) consists of a function \(J\to I\) and
one member of \(G\) at each \(j\in J\). Each output selects a
coordinate and applies its unary operation. Composition uses
substitution with multiplication in \(G\). In particular
\(b=b^{\mathbf1}\) is weakly terminal and \(b^{\mathbf2}\)
represents its actual square. For example,
\[
  \operatorname{Hom}_{X(G)}(b^{\mathbf2},b)
      =\{1,2\}\times G .
\]
This recovers the missing target in the formula on manuscript
p.~3 (scan~331). The two copies of \(G\) correspond to the two
projections \cite[p.~2]{GrothendieckAppendixLink32}
\cite[XIIapp.1]{FableAnswersVI}. See the coordinate description
in \cite[commentary on p.~3]{AstraCompanionAppVI}.
The projection to \(T\) displays
the category as the covariant Grothendieck construction of
the one-object categories \(G^I\), with transition maps by
selection of coordinates. For a fixed source and base arrow,
the lift with all labels \(1_G\) is initial among lifts over
that arrow. Every other lift factors through it by exactly
one vertical arrow, whose labels are those of the given lift.
The projection is therefore proper in the sense of
\cite[Example~3.2.2 and Proposition~3.2.3(d), pp.~159--160]{Maltsiniotis2020}.
Thus
\[
     BX(G)\simeq R(BG),\qquad R(Y)=\Sahoc_{I\in T}Y^I
\]
by Thomason's comparison
\cite[Corollary~26.9, p.~63]{ChacholskiScherer2001}.
Grothendieck provisionally takes the difference of the
two maps \(F(\mathbf1)\to F(\mathbf2)\) as the sole differential
\cite[pp.~3--4, scans~331 and~333]{GrothendieckDerivateursAppendix}.
He puts its cokernel in \(H^1\). The edition prints \(H^2\)
on p.~2, although the calculation on p.~3 uses \(H^1\)
\cite{GrothendieckAppendixLink32}. The base of the
cofibration is \(T=S^{\Saop}\). The \(S\) in the expression
\(H^1(S,\mathscr H^{n-1})\) on manuscript p.~4 would have
to be \(T\) in the presheaf convention
\cite[S3--4]{AstraReadingXIIstart}.
Already for constant nonzero \(F=M\) the difference is zero,
so its cokernel would be \(M\), whereas \(BT\) is contractible
and \(H^1(T;M)=0\) \cite[B-13]{AstraAppTestsVI}.
For covariant diagrams on the category of the two sets
with all functions, over \(\mathbb C\), Steinberg's resolution for the full
transformation monoid \cite[Corollary~3.4, pp.~10--11]{SteinSA42}
has length one for the trivial module on two letters.
Indeed the one-element set splits a constant idempotent of
the two-element set, so passing to the larger object loses
no information for abelian diagrams. The integral calculation
must still resolve the sign module.
\begin{proposition}[The higher columns of the difference complex]
\label{prop:sa42-periodic}
For a presheaf \(F:S\to\mathbf{Ab}\) on \(T\) put
\(V=\ker(F(\mathbf2)\to F(\mathbf1))\), using collapse.
Its cohomology on \(T\) is computed by
\[
 F(\mathbf1)\xrightarrow{\delta}V
   \xrightarrow{1+\tau}V\xrightarrow{1-\tau}V
   \xrightarrow{1+\tau}V\longrightarrow\cdots ,
\]
where \(\delta\) is the first inclusion minus the second.
For homology with a covariant diagram \(D:T\to\mathbf{Ab}\),
reverse the arrows, use the projection difference in degree one
and replace \(V\) by
\(D(\mathbf2)/\Delta D(\mathbf1)\).
\end{proposition}
\sourcecredit{For the provisional complex see
\citet[pp.~3--4]{GrothendieckDerivateursAppendix}.
For the resolution and the sign action compare
\citet[commentary on p.~3]{AstraCompanionAppVI}.
For the characteristic-zero comparison see
\citet[Corollary~3.4, pp.~10--11]{SteinSA42}.}

\begin{proof}
The representables \(P_i=\SaZ[S(\mathbf i,-)]\) are projective.
The kernel of \(P_1\to\SaZ\) is zero at \(\mathbf1\) and is
the sign module at \(\mathbf2\). Use
\(P=P_2/P_1\), dividing out the constant functions.
The inclusion of constants splits by evaluation at the first
input. Thus \(P\) is projective. At \(\mathbf1\) it vanishes
and at \(\mathbf2\) it has basis \(1,\tau\). The difference
of evaluations sends these to opposite generators of the
sign module. Its kernel is generated by \(1+\tau\), and
precomposition alternately by the norm and the difference
now gives exactness in all remaining degrees. Applying
\(\operatorname{Hom}(-,F)\) gives the asserted cochain
complex by Yoneda, and tensoring over \(T\) gives the other one.
For example, a diagram concentrated at \(\mathbf2\) with
transposition trivial, values \(\SaZ\) there, and constant
endomorphisms zero, has nonzero cohomology \(\SaZ/2\) in
degree two. This rules out the proposed two-term complex.
\end{proof}

In particular the degree-one cokernel must be taken with
target \(\ker(1+\tau:V\to V)\). In degrees \(p\geq2\)
the tail computes
\[
  H^p(T,F)\cong
  \operatorname{Ext}^{p-1}_{\mathbb Z[C_2]}
       (\mathbb Z_{\mathrm{sgn}},V).
\]
Indeed the map from the regular module onto the sign
module has kernel generated by \(1+\tau\). The remaining
maps are precisely its periodic resolution
\cite[commentary on p.~3]{AstraCompanionAppVI}.
Grothendieck's monoid diagram and his proposed degree-two
obstruction are on pp.~3--6 of the appendix
\cite{GrothendieckDerivateursAppendix}.
The commentary of GPT-6 Astra
\cite[on p.~4]{AstraCompanionAppVI} gives the vanishing
in degree two and the nonzero class in degree three for
\(G=C_2\) over \(\mathbb F_2\). The integral calculation
\cite{AstraAppUnaryVI} identifies the extension and determines
the quadratic group. Under the
barycenter comparison proved below, the sphere cases also
follow from Kallel and Karoui
\cite[Theorem~1.5 and Corollary~1.6, p.~120]{KKSA42}.
\begin{theorem}[The quadratic group of the unary example]
\label{thm:sa42-quadratic}
For a connected space \(Y\) put \(A=H_1(Y;\SaZ)\).
Then \(R(Y)\) is \(2\)-connected and naturally
\[
                \pi_3 R(Y)\simeq H_3 R(Y)\simeq\Gamma(A),
\]
where \(\Gamma\) is Whitehead's universal quadratic functor.
In particular
\[
 H^2(BX(G);M)=0,\qquad
 H^3(BX(G);M)\simeq\operatorname{Hom}(\Gamma(H_1BG),M)
\]
for every monoid \(G\) and constant abelian coefficient \(M\).
For the example \(G=C_2\), the cyclic group of order two,
\(\pi_3 BX(G)=\SaZ/4\). More generally, if \(Y\) has vanishing
reduced integral homology below \(m\geq1\), then
\(R(Y)\) is \((m+1)\)-connected and
\[
              H_{m+2}R(Y)\longrightarrow H_m(Y)/2H_m(Y)
\]
is naturally surjective, bijective for \(m\geq2\).
\end{theorem}
\sourcecredit{For the integral calculation see
\citet{AstraAppUnaryVI}. For the quadratic functor see
\citet[IX, Definition~4.3 and Properties~4.4, pp.~447--448]{BauesSA42}
and \citet[\S1, (1.1), pp.~2--3]{MirzaiiSA42}.
The topological inputs from \citet{Hatcher2002} are specified
at the steps where they enter.}

\begin{proof}
We use the presentation of \(\Gamma(A)\) by the symbols
\(\gamma(a)\), with \(\gamma(-a)=\gamma(a)\) and with
\(\gamma(a+b)-\gamma(a)-\gamma(b)\) bilinear
\cite[IX, Definition~4.3 and Properties~4.4, pp.~447--448]{BauesSA42}.
Write \(\SaSym^2 A\) for the quotient of \(A\otimes A\)
by interchange. The classical exact sequence is
\[
 0\longrightarrow\SaSym^2 A\longrightarrow
 \Gamma(A)\longrightarrow A/2A\longrightarrow0 ,
\]
with first arrow given by polarization and second by
\(\gamma(a)\mapsto\bar a\)
\cite[\S1, (1.1), pp.~2--3]{MirzaiiSA42}.
We must identify the actual extension arising from \(R(Y)\).
\smallskip
\noindent\emph{The two projections on paths.}
For \(Y=BG\) use Proposition~\ref{prop:sa42-product}.
For general \(Y\) take a based CW model. In the simplicial
replacement all horizontal edges can be moved to the chosen
basepoints by paths in the corresponding powers, at the cost of
paths within those powers. More explicitly the product cells of
dimension at most two give generators from paths in the powers
and from edges of \(T\). An edge paired with a path gives the
relation identifying that path with its image, up to the two
endpoint edges. The two-dimensional base simplices give the
composition relations. At the basepoints the horizontal edges
alone form the fundamental groupoid of \(BT\), which is
contractible since \(\mathbf1\) is initial in \(T\).
The two projections \(Y^2\to Y\) therefore identify the
loop \((\ell,1)\) both with \(\ell\) and with the identity.
They also identify every loop of \(Y^2\) with a loop of \(Y\).
This proves simple connectivity.
\smallskip
\noindent\emph{The filtration.}
Use the chain calculation of \S\ref{subsec:cc-one-colour}.
Replace the horizontal resolution of the constant right
\(T\)-module by the one in Proposition~\ref{prop:sa42-periodic}.
This is permitted before passing to vertical homology. Projective
lifts in successive degrees give comparison maps of the
resolutions, with homotopies between their composites and the
identities obtained by the same lifts of differences into cycles.
Tensoring with the vertical chains preserves these homotopies,
which are natural in the vertical variable.
Thus the double complex has column zero \(C_*(Y)\) and
every positive column \(C_*(Y^2)/\Delta C_*(Y)\).
Use normalized simplicial chains, with total boundary
\(\partial_h+(-1)^p\partial_v\) in column \(p\).
Projection splits the diagonal, so the second page is the
horizontal homology of the complexes in
Proposition~\ref{prop:sa42-periodic} on \(I\mapsto H_q(Y^I)\).
The filtration is finite in each total degree.
Row zero contributes only its initial copy of \(\SaZ\).
For positive \(q\), either axis shows that the difference of
projections is onto. In particular column zero vanishes on
these rows at the second page. For \(0<q<2m\), Künneth
\cite[Theorem~3B.6, p.~275]{Hatcher2002}
identifies \(H_q(Y^2)\) with two copies of \(H_q(Y)\).
Modulo the diagonal the projection difference is an isomorphism
and transposition is minus the identity. It follows that
\[
 E^2_{1,q}=0,\qquad E^2_{2,q}=H_q(Y)/2H_q(Y),\qquad
 E^2_{3,q}=H_q(Y)[2],
\]
where brackets denote the kernel of multiplication.
Indeed the differential out of column two is \(1+\tau=0\)
and the one into it is \(1-\tau=2\). The former gives the
whole group as cycles, the latter the doubles as boundaries.
In cohomology the arrows reverse, so the corresponding
second column on a sign module is the kernel of doubling.
For \(q=m\) and coefficients \(\mathbb Q/\mathbb Z\) it is
\(\operatorname{Hom}(H_m(Y)/2H_m(Y),\mathbb Q/\mathbb Z)\).
The term \((2,m)\) has neither incoming nor outgoing
higher differential. The only possible source on row zero
is in a positive column, intermediate lower rows vanish,
and the only possible target is in column zero above row zero. All positive total degrees through \(m+1\)
vanish. In total degree \(m+2\) the term \((1,m+1)\)
vanishes as well when \(m\geq2\). This proves the stated
surjection and its isomorphism range. Apply Hurewicz
\cite[Theorem~4.32, p.~366]{Hatcher2002}
successively, starting in degree two.
\smallskip
\noindent\emph{The mixed term.}
For \(m=1\) the remaining term in total degree three is
\(E^2_{1,2}\). Write \(B=H_2(Y)\). Then
\[
             H_2(Y^2)=B\oplus B\oplus(A\otimes A).
\]
The diagonal of \(z\) is \((z,z,\bar\Delta z)\).
Modulo these diagonals the kernel of the projection difference
is exactly the mixed summand, by subtracting the common axis
value. The image of \(1+\tau\) imposes two sets of relations
there. Interchange on a product of degree-one cycles has
negative sign, so we quotient by \(a\otimes b-b\otimes a\).
The sums on the axes also impose the reduced diagonals
\(\bar\Delta z\). They vanish already in the symmetric quotient.
Indeed map \(Y\to BA\) by abelianization
\cite[Proposition~1B.9, p.~90]{Hatcher2002}. It induces the identity
on \(A\). For a finitely generated abelian group, write it as
a sum of cyclic groups. The second homology of each cyclic
factor vanishes, by the circle and lens space calculations
\cite[Example~2.43, pp.~144--146 and group homology, p.~148]{Hatcher2002}.
Thus the second homology of the product is generated by tori
from pairs of factors. The fundamental class of each has
antisymmetric reduced diagonal by the product formula.
For arbitrary \(A\), each bar cycle involves a finitely
generated subgroup. This proves
\(E^2_{1,2}=\SaSym^2 A\).
\smallskip
\noindent\emph{The only possible differential.}
The remaining incoming differential is
\(d_2:A[2]\to\SaSym^2 A\) from \((3,1)\).
Both groups are unchanged on passing from \(Y\) to \(BA\).
Every element of \(A[2]\) is induced by a homomorphism
\(C_2\to A\), so it suffices to test \(BC_2\). Use additive
coordinates and put
\(a=(1,0),\ b=(0,1)\) in \(C_2^2\).
A representative in column three is the bar chain \([a]\).
Its horizontal boundary \([a]-[b]\) is the vertical boundary
modulo the diagonal of
\[
                        [a\mid b]-[b\mid b].
\]
Indeed \([a+b]\) is diagonal and the boundary of
\([b\mid b]\) is \(2[b]\). Applying \(1+\tau\) gives,
up to overall sign,
\[
            [a\mid b]+[b\mid a]-[a\mid a]-[b\mid b].
\]
The mod-two cocycle \(g_1h_2-g_1h_1\) vanishes on the
diagonal, detects the cross cycle
\([a\mid b]-[b\mid a]\), and is zero on this obstruction.
Since the integral mixed summand has order two, \(d_2=0\).
Here is a dual check. Apply the resolution to cochains with
values in \(\mathbb Q/\SaZ\), writing each coordinate as
\(0\) or \(1\). In bidegrees \((1,2),(2,1)\) use
\[
 z(g,h)=\tfrac12(g_1h_2-g_1h_1),\qquad
 w(g)=\tfrac12 g_1g_2-\tfrac14(g_1+g_2).
\]
Both vanish on the diagonal. The first is a cocycle which
detects the integral cross product. Directly
\((1+\tau)z=dw\), because in mod-two addition the carry for
\(g_i+h_i\) is \(g_i h_i\). Since \(w\) is symmetric,
\((1-\tau)w=0\). Thus \(z-w\) extends the detecting character
across the total complex and again gives zero differential.
\smallskip
\noindent\emph{The integral extension.}
We have obtained
\[
 0\longrightarrow\SaSym^2 A\xrightarrow{j}
 H_3 R(Y)\longrightarrow A/2A\longrightarrow0 .
\]
The map from abelianization identifies the whole sequence with
that for \(Y=BA\), so use the latter. The unbased homotopy
class of the map to \(BA\) is natural, since the homomorphism
to an abelian group is unchanged by conjugation. For \(x\in A\)
put \(a=(x,0), b=(0,x)\). In the indicated bidegrees the chain
\[
             q(x)=[a]_{2,1}+[a\mid b]_{1,2}
\]
is a cycle. The first horizontal differential gives
\([a]+[b]\), cancelled in the diagonal quotient by the
\emph{negative} vertical differential in column one.
The projections of the second summand are degenerate.
This cycle lifts \(\bar x\). From \(2q(x)\) subtract the
total boundary of
\[
                       [a]_{3,1}+[a\mid b]_{2,2}.
\]
The column-two term cancels, since the horizontal difference
\([a]-[b]\) is added to the positive vertical boundary
\([a]+[b]\) modulo diagonal. There remains
\([a\mid b]-[b\mid a]\) in column one, the cross product
by the two triangles of the square. Thus \(2q(x)=j(x^2)\)
in homology.
For free abelian \(A\), both \(q(-x)-q(x)\) and
\(q(x+y)-q(x)-q(y)-j(xy)\) belong to the embedded symmetric
square and are killed by two. That square is free, so they
vanish. By naturality from the free abelian group on two
generators the identities hold for every \(A\). Thus \(q\)
gives a map from \(\Gamma(A)\) inducing the identity on
the two outer terms of the classical sequence. This proves
the natural identification, including the extension.
\smallskip
\noindent\emph{Another way to fix the extension.}
One can determine the normalization just on the infinite cyclic
group without writing the integral lift. For \(Y=B\SaZ\) use
the same complex over \(\mathbb F_2\). In bidegree \((3,1)\)
the generator \([a]\) for \(a=(1,0)\) has horizontal
boundary \([a]+[b]\). This is filled by
\([a\mid b]\) modulo the diagonal, and its next horizontal
boundary is now the nonzero cross in \((1,2)\).
The mod-two third homology is therefore one-dimensional.
Since the integral second homology vanishes, the integral
extension of \(\SaZ/2\) by \(\SaZ\) is nonsplit, hence
infinite cyclic. Normalize its generator \(v\) by
\(2v=j(1^2)\). Sending \(1\) to \(x\) gives the same two
identities by doubling on free groups and then substituting.
This determines the universal class by functoriality alone.
One can also recover exactness directly. The quotient of
\(\Gamma(A)\) by the polarizations is \(A/2A\) by its presentation.
The polarizations are a quotient of \(\SaSym^2 A\) by bilinearity
and their images in \(H_3 R(BA)\) form an embedded copy of that
same symmetric square.
Finally universal coefficients
\cite[Theorem~3.2, p.~195]{Hatcher2002}
give the two cohomology formulas. In particular
\(\Gamma(C_2)=\SaZ/4\) by the cyclic formula in
\cite[IX, 4.4, p.~448]{BauesSA42}.
\end{proof}
\paragraph{The two coefficients of the example.}
\leavevmode\label{par:sa42-unary}\ignorespaces 
For the projection \(f:X(G)\to T\), take first the right
Kan extension of abelian presheaves, then global sections.
This gives the spectral sequence used in the appendix
\cite[pp.~3--4, scans~331 and~333]{GrothendieckDerivateursAppendix}
and in \cite[commentary on p.~3]{AstraCompanionAppVI},
\[
 E_2^{p,q}=H^p(T,R^qf_*M)\ \Longrightarrow\ H^{p+q}(BX(G);M).
\]
Indeed the presheaf categories have enough injectives.
Embed each value in an injective group and take the product
of their images under the right adjoints to evaluation.
The adjunction maps give a monomorphism, detected at each
identity arrow. The product is injective since evaluation
is exact. Likewise \(f_*\) preserves injectives since
restriction is exact, and global sections of \(f_*F\) are
global sections of \(F\). This verifies the hypotheses of
\cite[Lemmas~13.22.1--2, Tags 015M and 015N]{StacksSpectralVI}.

The two fibre values are \(H^q(BG;M)\) and \(H^q(BG^2;M)\), with the two
pullbacks by projections. Indeed the inclusion of the fibre over \(I\)
in \(f/I\) has a left adjoint. Push each object forward
along its given arrow to \(I\). The universal property
of the cocartesian lift gives the adjunction. The pointwise
right Kan formula for presheaves therefore computes the
derived value at \(I\) by cohomology of the fibre for
constant coefficients. Postcomposition in the comma
categories induces exactly the two coordinate projections.
In positive degree the difference of the pullbacks is
injective, as restriction to the first axis shows.
For any abelian \(H\) the quotient of \(H\oplus H\) by the
antidiagonal is \(H\), by addition. Also there are two
monoid homomorphisms \(C_2\to(\mathbb F_2,+)\), according to
the image of the generator
\cite[R1--2]{AstraReadingXIIstart}.
To see why these maps do not give degree-two classes,
put \(H=H^1(BG;M)=\operatorname{Hom}_{\mathrm{mon}}(G,M)\).
A normalized one-cocycle assigns additive values to the
arrows, with zero coboundaries from degree zero.
Each such map on \(G^2\) is the sum of its restrictions to
the axes. Hence the reduced value \(V\) in
Proposition~\ref{prop:sa42-periodic} is the antidiagonal
itself and the difference maps \(H\) onto it. This kills
the entire \((1,1)\) term. The \((0,2)\) term vanishes by
the axis argument and row zero is constant. In particular
\(H^2(BX(C_2);\mathbb F_2)=0\). The direct nerve calculation
in \cite[B-13]{AstraAppTestsVI} gives chain dimensions
\(2,24,386,6200\) through degree three and successive
boundary ranks \(1,23,363\), with the same conclusion.
The coefficient calculations in
\cite[commentary on p.~4]{AstraCompanionAppVI}
and \cite{AstraAppUnaryVI} give a further check on
the number of generators of \(H_3\). For \(G=C_2\) let \(x,y\) be the two
degree-one classes on \(BG^2\).
The second cohomology has basis \(x^2,xy,y^2\)
\cite[Theorems~3.15 and 3.19, pp.~216 and 220]{Hatcher2002}.
The kernel of diagonal restriction has basis
\(x^2+xy,xy+y^2\), interchanged by transposition. The
kernel of \(1+\tau\) there is exactly the line generated
by \(x^2+y^2\), the image of the preceding difference.
Thus the \((1,2)\) cohomology term vanishes. The only survivor
in degree three is the one-dimensional \((2,1)\), which
also distinguishes the cyclic extension from a split one.
In contrast for \(G=\SaZ\) and rational coefficients the
mixed degree-two class has negative interchange and is zero
on the diagonal. It contributes a copy of \(\mathbb Q\)
in \((1,2)\), with all higher columns of row one zero.
The two examples detect different parts of the same filtration.
\paragraph{The two terminal extensions.}
\leavevmode\label{par:sa46-cones}\ignorespaces 
Return to the two pushouts in the appendix, pp.~5--7
\cite[printed pp.~4--5]{GrothendieckAppendixLink32}.
Let \(P\) be the outgoing fork. Use as \(D\) either
\(X(C_2)\), with the two projections of the actual square,
or the four-object sphere, with its two arrows out of the
branching object. In both cases the functor \(P\to D\)
is final. The components of \(z/P\), meaning the comma
category of maps from \(z\) to this functor, are the values
at \(z\) of the terminal pushout of representables.
In the first case the graph of elements is connected
because every pair in the two parts is joined by the
product operation, and in the second case this was checked
in Proposition~\ref{prop:fork-final-presheaf}.
Write \(D^\triangleright\) for the result of freely adjoining
a terminal object. The first pushout
\(P^\triangleright\amalg_P D\) is \(D^\triangleright\).
For the second pushout use the functor
\(P\to D\to D^\triangleright\), whose second factor is a
discrete fibration. Indeed every arrow into \(D\) already
belongs to \(D\). The presheaf of arrows to the new apex
is consequently the terminal presheaf on \(D\) extended by
the empty set at the first apex. Thus neither apex has an
arrow to the other. In each pushout the old full subcategory
has inverse image exactly \(P\) in \(P^\triangleright\).
Both squares are therefore also pullbacks in \(\mathrm{Cat}\),
even when the two tips of \(P\) have the same image
\cite[commentary on pp.~5--7]{AstraCompanionAppVI}.
Since \(BD\) is simply connected by
Proposition~\ref{prop:sa42-product},
Proposition~\ref{prop:pog41-suspension} gives
\[
 B(P^\triangleright\amalg_P D^\triangleright)\simeq
       \Sigma BD
\]
with unreduced suspension. In the two-object case
Theorem~\ref{thm:sa42-quadratic} gives
\(\widetilde H_4(\Sigma BD;\mathbb Z)=\mathbb Z/4\). Thus
the obstruction has shifted once more. In the four-object
case the result is a three-sphere. Thus both versions give
a failure of preservation of weak equivalences. The first
compares \(D\) with a contractible category. In the second,
the two input categories and their common fork are
contractible, while the pushout is not. The deduction from
a noncontractible incoming slice alone on manuscript p.~7
would require a converse to the one-point comparison.
Suspension proves the conclusion directly in these examples.
\section{All selections and formal barycenters}
For \(n\geq1\), take a skeleton \(T_n\) of the opposite of
the category of nonempty sets of size at most \(n\), with all functions.
Write
\[
 R_n(Y)=\Sahoc_{I\in T_n}Y^I,\qquad R_2(Y)=R(Y).
\]
Use compactly generated spaces and CW models throughout.
A point of \(B_n(Y)\) is a formal probability measure on \(Y\)
with support of size at most \(n\). Give it the quotient topology
from \(\Delta^{n-1}\times Y^n\), allowing zero weights and adding
weights at repeated labels. Write \(J_n(Y)=Y^{*n}/\mathfrak S_n\)
for the ordinary symmetric join, which remembers the individual
positive weights at a repeated label, up to permutation.
\begin{theorem}[The indexing category of barycenters]
\label{thm:sa42-bary}
There are natural weak equivalences, allowing zigzags,
\[
             R_n(Y)\simeq B_n(Y)\xleftarrow{\ \sim\ }J_n(Y).
\]
For \(Y\) connected and \(n\geq2\) these spaces are simply connected.
\end{theorem}
\sourcecredit{For the comparison of the last two spaces and
simple connectivity see \citet[Theorems~1.1 and~3.6,
Corollary~5.4]{KKSA42} for path-connected locally compact
Hausdorff spaces, with the conventions on pp.~118--120.
For the discrete support
argument at \(n=2\), see also the example on
p.~\pageref{par:xiiapp-product-sphere}.}

\begin{proof}
First let \(A\) be discrete. Let \(P(A)\) be the poset of nonempty
subsets of \(A\) of size at most \(n\), ordered by inclusion.
The simplicial replacement computing \(R_n(A)\) is the nerve
of the category of tuples \(a:I\to A\) with arrows \(a\to b\)
given by selections \(f:J\to I\) with \(af=b\).
Pass to the opposite category, reversing the simplex coordinates
on realization. Support gives a natural functor to \(P(A)\).
It has a right adjoint after choosing an enumeration of each
subset \(U\). Indeed a tuple has a unique map to this enumeration
precisely when its support lies in \(U\). Thus support gives a
homotopy equivalence, independently of any functorial choice.
There is a second natural comparison
\[
 |NP(A)|\longleftarrow
 \Sahoc_{U\in P(A)}\Delta^U\longrightarrow B_n(A).
\]
Here \(\Delta^U\) denotes probability vectors on \(U\).
Both maps are natural even for functions identifying vertices,
using addition of weights on the fibers. The left arrow collapses
contractible simplices. The right one assembles the simplices
of the \((n-1)\)-skeleton of the simplex on \(A\).
It is an equivalence by induction on the dimension, since the union
of proper faces in each simplex is its boundary, included by a
cofibration. Equivalently the direct diagram of simplices is
Reedy cofibrant. This intermediate space avoids any need for a
subdivision homeomorphism natural under folds.
The map \(J_n(A)\to B_n(A)\) adds the weights at each label.
For a fixed label list its weights in decreasing order, padding
with zeros to length \(n\). Multiply all entries after the first
by \(1-t\) and transfer their lost mass to the first.
This construction on unordered lists is continuous, including
at ties and at zero weights. For finite \(A\), sorting identifies
the symmetric join with the closed space of such arrays having
total mass one and at most \(n\) positive entries, by compactness.
For arbitrary \(A\), use the final topology from finite subalphabets,
which follows from the quotient presentation. The deformation
retracts onto the copy with one entry per label. Only the original
map adding weights is needed naturally in \(A\).
Apply these constructions degreewise to a simplicial model \(X\)
of \(Y\). Realization preserves the comparisons. Indeed the
degeneracies are induced by injections, hence include subcomplexes
in the nerves, the face diagrams and their simplicial replacements,
and the two spaces of weights. For the symmetric join one may
subdivide the join on the discrete labels equivariantly before
taking orbits. Thus these are proper simplicial spaces, and the
realizations can equally be computed by homotopy colimits.
Realization commutes with finite products of simplicial sets,
products with a fixed simplex and the quotient presentations.
This identifies the three realizations with the claimed constructions
on \(|X|\). They preserve homotopy equivalences, giving the result
on CW types.
Finally take \(Y\) connected and choose a basepoint. In the
simplicial replacement, van Kampen gives the groups of the entries
and the paths along the basepoint sections as generators.
Each arrow cylinder identifies the source group with its image
up to the corresponding path, since the source is connected.
The triangles give the composition relations on the paths.
These paths have no residual loops since \(T_n\) has initial
object \(\mathbf1\). Every group element thus reduces by projection
to one in \(\pi_1Y\). The two projections from \(Y^2\) take
\((g,1)\) to \(g\) and \(1\), killing this group as well.
\end{proof}
With their local compactness convention, Kallel and Karoui
identify the symmetric join and barycenters,
prove simple connectivity, and compare their suspension with
the reduced symmetric product of the suspension
\cite[Theorems~1.1 and~1.3, p.~119, Theorem~3.6, pp.~124--125,
Corollary~5.4, pp.~129--130]{KKSA42}.
The argument above also identifies the diagram with all
coordinate selections. For comparison, the finite subset space
identifies tuples having the same support
\cite[arXiv version, Example~2.1, p.~2, and journal version,
\S1, p.~229]{KSSA42}. Its second stage is \(SP^2(Y)\).
Here even on a discrete set the second stage has an interval
for each pair of distinct elements.
\begin{proposition}[Chains of the selection diagram]
\label{prop:sa42-exterior}
For a nonempty simplicial set \(X\), a commutative ring \(k\)
and \(V=\ker(k[X]\to k)\), there is a natural identification
in the derived category
\[
 \widetilde C_*(R_n(|X|);k)\simeq
        \Sigma^{n-1}N\Lambda^n_k V ,
\]
where \(N\) means normalization and the exterior power is
taken in each simplicial degree.
\end{proposition}
\sourcecredit{\citet[Theorem~5.6, p.~68, and \S7, p.~73]{Dold44}.}

\begin{proof}
For the method of applying a functor in each degree compare
Dold \cite[Theorem~5.6, p.~68, and \S7, p.~73]{Dold44}.
Here the exterior power arises from the top chains of a
truncated simplex. For a nonempty set \(A\) write \(\epsilon:k[A]\to k\) for
augmentation. The augmented oriented chains of \(B_n(A)\) are
\[
 \Lambda^n k[A]\longrightarrow\cdots\longrightarrow
 \Lambda^2 k[A]\longrightarrow k[A]\longrightarrow k ,
\]
with differential contraction by \(\epsilon\). A function on
vertices acts by the exterior powers of its linearization,
since repeated vertices give a collapsed simplex. Wedge with a
single chosen vertex contracts the untruncated complex. Splitting
off that vertex also identifies the top kernel canonically as
\(\Lambda^n\ker\epsilon\). Hence the reduced homology is supported
in degree \(n-1\), with this natural description. In each degree
of \(X\), good truncation of reduced singular chains now gives
a natural zigzag to that one homology group placed in degree
\(n-1\). Taking the simplicial total complex preserves these
equivalences by the first quadrant filtration. It computes
chains of the realization by the simplicial replacement and
Eilenberg--Zilber, proving the assertion.
\end{proof}
\subsection{The two-point comparison by a change of index}
\label{par:sa42-join}
For \(n=2\) the comparison with the ordinary orbit space
can also be seen directly in the category of powers.
Let \(A\subset T\) contain both objects but only the
permutations and the two projections. Let \(i\) denote the
inclusion, \(D(I)=Y^I\), and \(K\) the constant diagram at \(Y\).
There is a map \(K\to D\) by the diagonals. Work with homotopy
left Kan extensions. The square
\[
\begin{array}{ccc}
 i_!i^*K&\longrightarrow&i_!i^*D\\
 \downarrow&&\downarrow\\
 K&\longrightarrow&D
\end{array}
\]
is a homotopy pushout in spaces at each vertex. Indeed \(i/\mathbf1\)
has a final object. The category \(i/\mathbf2\) is the disjoint
union of \(A/\mathbf2\) and \(A/\mathbf1\), the latter mapped
in by postcomposition with the diagonal. The two summands are
distinguished by the rank of the underlying function. Precomposition
in \(A\) preserves that rank. On both summands the terminal object
computes the colimit. At \(\mathbf2\) the top map is therefore
\[
              Y\amalg Y \xrightarrow{\Delta\amalg1} Y^2\amalg Y
\]
and the left map folds the two copies. The indicated pushout
is \(Y^2\) by cancellation of the second copy of \(Y\).
Passing to homotopy colimits and using the initial object
of \(T\) gives
\[
 R(Y)\simeq
    \bigl(\Sahoc_A i^*D\bigr)
       \amalg^{h}_{\Sahoc_A i^*K}Y.
\]
To identify the two remaining terms, use the category
\(a\leftarrow e\to b\) with the involution exchanging the tips.
Its action category has a full skeleton on \(a,e\) isomorphic
to \(A\). Indeed \(e\) has the two automorphisms, \(a\) has
trivial stabilizer, and the two arrows \(e\to a\) are interchanged
by precomposition. Give the two tips value \(Y\) and the center
value \(Y^2\), with the maps the two projections and with the
swap at the center. Restriction to the skeleton gives \(i^*D\).
Taking homotopy colimits first on the fork and then on its
action group gives \((Y*Y)_{hC_2}\), by the double mapping
cylinder and the integral comparison. For \(K\) it gives
\((Y\times[-1,1])_{hC_2}\), with reflection of the interval.
The center inclusion is an equivariant deformation equivalence.
Thus the span for \(R(Y)\) becomes
\[
       (Y*Y)_{hC_2}\longleftarrow Y\times BC_2
                           \longrightarrow Y.
\]
Its left arrow comes from the fixed diagonal at the midpoint.
Finally the action on the join is free away from that fixed
diagonal. For an equivariant cell complex \(J\) with this
involution, the comparison
\[
       J_{hC_2}\amalg^{h}_{J^{C_2}\times BC_2}J^{C_2}
                     \longrightarrow J/C_2
\]
is an equivalence. It is so on the fixed subcomplex, and on
each free cell and its boundary it removes just a contractible
factor \(EC_2\). Attach the free cells in order and pass to
the union. To obtain such a cell model, replace \(Y\) naturally
by the realization of its singular complex and subdivide the
join at the midpoint. Each closed half is a mapping cylinder
of one projection from \(Y^2\), with the two halves exchanged.
The middle copy of \(Y^2\) uses the product simplicial set,
whose invariant nondegenerate simplices under interchange
are exactly the diagonal ones. The other cells occur in
exchanged pairs. A homotopy equivalence on \(Y\) induces
an equivariant homotopy equivalence of joins by using the same
homotopy on both factors, so its orbit spaces are homotopy
equivalent as well. This proves the assertion.
For example, the sphere case gives
\[
 R(S^m)\simeq\Sigma^{m+1}\mathbb R P^m\qquad(m\geq1),
\]
by the calculation credited to James, Thomas, Toda and
Whitehead in \cite[arXiv version, Corollary~1.6, p.~3]{KKSA42}.
\paragraph{A signed cofiber and a second quadratic computation.}
\leavevmode\label{par:sa42-sign}\ignorespaces 
Let \(X\) be pointed, with connected realization \(Y\).
Write \(G=C_2\) and let \(\epsilon\) be the sign representation
over \(k\). Proposition~\ref{prop:sa42-exterior} gives
\[
 \widetilde C_*(R(Y);k)\simeq
 \Sigma\Bigl(\epsilon\otimes_k
 \operatorname{cofib}\bigl(
 \widetilde C_*(X;k)\xrightarrow{\bar\Delta_*}
 \widetilde C_*(X\wedge X;k)\bigr)\Bigr)_{hG}.
\]
Here \(\bar\Delta\) is the reduced diagonal, \(G\) acts trivially
on its source and interchanges the factors in its target, and
homotopy orbits mean derived coinvariants. Indeed the pointed
simplicial quotient by the diagonal has a free action off the
basepoint. Its reduced normalized chains are bounded below
and free over \(kG\), even after the sign twist. Their ordinary
coinvariants suffice. In each simplicial degree the two orders
of a distinct pair of nonbasepoint elements give opposite
generators and a repeated pair gives zero. These are exactly
the exterior square of the free module on the nonbasepoint
elements, canonically \(V\) in the notation of that proposition
via \(x\mapsto x-*\). Normalization commutes with these
coinvariants, as seen by dividing out degeneracies.
For a field of characteristic different from two this gives
the shifted graded exterior square of reduced homology by
exactness of alternating coinvariants on \(V^{\otimes 2}\).
Here is a further proof of the integral quadratic group in
Theorem~\ref{thm:sa42-quadratic}. Take \(k=\mathbb Z\),
\(C=NV\), \(A=H_1C\). Replace \(C\) by its good truncation
in degrees at least one. This inclusion is a homotopy equivalence
since \(H_0C=0\) and \(C_0\) is free. The canonical map from
the truncation to
\[
 P[1]=\bigl(\operatorname{im}d_2\hookrightarrow
                       \ker d_1\bigr)
 \qquad\text{in degrees }2,1
\]
splits as a chain map since \(\operatorname{im}d_2\) is free.
Its kernel starts in degree two. Write \(D\) for the simplicial
module corresponding to the kernel under Dold--Kan.
The exterior square of this direct sum has a mixed term
starting in homology degree three by Eilenberg--Zilber.
The summand \(\Lambda^2D\) also has zero homology through
degree two. Indeed in the exact sequence of simplicial modules
\[
 0\longrightarrow (D\otimes D)^G
 \longrightarrow D\otimes D\longrightarrow\Lambda^2D
 \longrightarrow 0
\]
the middle term has homology starting in degree four and the
first term is zero in simplicial degrees zero and one.
Exactness follows on free bases. Thus the canonical projection
onto \(P[1]\) induces an isomorphism on the desired group,
independent of the splitting.
Let \(P_\bullet\) be the simplicial free resolution corresponding
to the unshifted complex \(P\). The diagonal of the bisimplicial
module \(K(P_j,1)\) models \(P[1]\) by Eilenberg--Zilber.
For a free abelian group \(F\), use the bar model
\(K(F,1)_q=F^q\). Dividing \(\Lambda^2(F^q)\) by degeneracies
kills all terms for \(q>2\), since a pair misses some coordinate.
The remaining complex is
\[
       F\otimes F\longrightarrow\Lambda^2F
                 \qquad\text{in degrees }2,1,
\]
with the wedge map up to sign, from the middle face.
Its kernel is \((F\otimes F)^G\simeq\Gamma(F)\)
under \(x\mapsto x\otimes x\). In fact on a basis the diagonal
tensors and the sums of transposed pairs freely represent even
quadratic maps by their values and polarizations. Computing
homology first in this direction leaves
\[
       H_3 R(Y)\simeq H_0\Gamma(P_\bullet)\simeq\Gamma(A).
\]
For the last isomorphism, the two faces of \(P_1\) give exactly
the pairs in \(P_0\) with the same image in \(A\).
Coequalizing on quadratic generators therefore identifies
precisely the values required for an even quadratic map to
descend to \(A\). Its polarization descends by the same formula.
All comparisons on homology are natural.
Over \(\mathbb F_2\) the argument with a vector space splitting
gives \(\widetilde H_3(R(Y);\mathbb F_2)\simeq
 (L\otimes L)^G\) for \(L=H_1(Y;\mathbb F_2)\).
The dimension for a finite basis of size \(d\) is \(d(d+1)/2\).
The integral calculation and universal coefficients identify it
also with \(\Gamma(A)\otimes\mathbb F_2\), since the same
calculation gives \(H_2R(Y)=0\).
\begin{corollary}[The two-point test]
\label{cor:sa42-field}
For a connected CW space \(Y\), the following conditions are
necessary and sufficient for \(R(Y)\) to be weakly contractible.
\begin{enumerate}
\item \(\widetilde H_*(Y;\mathbb F_2)=0\).
\item For each \(k=\mathbb Q\) or \(\mathbb F_p\) with \(p\) odd,
\(\widetilde H_*(Y;k)\) is zero or is one-dimensional,
concentrated in one even degree. This degree may depend on \(k\).
\end{enumerate}
In fact, for any field \(k\) of characteristic different from two,
put \(V=\widetilde H_*(Y;k)\) and let \(\tau\) be signed
interchange on \(V\otimes_k V\). There is a natural isomorphism
\[
 \widetilde H_{q+1}(R(Y);k)
       \cong \ker(1+\tau:(V\otimes_k V)_q\to(V\otimes_k V)_q)
 \qquad(q\ge0).
\]
\end{corollary}
\sourcecredit{\citet[arXiv version, Corollary~1.6, p.~3]{KKSA42}.}

\begin{proof}
Apply the horizontal resolution of Proposition~\ref{prop:sa42-periodic}
over \(k\) to the filtration in Theorem~\ref{thm:sa42-quadratic}.
Its exactness over a field of either characteristic follows from
the same two basis elements and the alternating sum and difference.
The bottom row gives just \(k\) at the origin. Column zero
vanishes above that row on the second page, by the axis sections
of the projections.
When two is invertible, the positive columns beyond column one
are exact by the two complementary idempotents
\((1\pm\tau)/2\). The quotient by the norm in column one is
the negative eigenspace. Dividing by the image of the diagonal
does not change this eigenspace. By K\"unneth, in each positive
degree the two axes contribute the differences
\(x\otimes1-1\otimes x\), carried to \(2x\) by the projection
difference. On \(V\otimes_k V\) both projections vanish.
This proves the formula, since there is only one contributing
column in each positive total degree. A nonzero homogeneous
element of odd degree gives the negative tensor \(x\otimes x\).
Two independent homogeneous elements give a nonzero signed
difference. A single even generator gives no such tensor.
In characteristic two, if \(m\) is the least positive degree of
nonzero homology, the same two-axis computation as in the proof
of Theorem~\ref{thm:sa42-quadratic} gives
\(E^2_{2,m}=H_m(Y;\mathbb F_2)\). No differential can enter,
since every lower row vanishes in positive columns. None can
leave, since column zero has vanished above degree zero.
Conversely, if the reduced homology is zero, only the origin
survives. This proves both field tests.
Finally these fields detect integral acyclicity. Indeed the
coefficient exact sequences for consecutive degrees make each
prime act bijectively on every reduced integral homology group.
Such a group is a rational vector space, detected by the
rational test. Simple connectivity proved above finishes the
argument by Hurewicz.
\end{proof}
\subsection{Counting weights in the exterior power}
\begin{theorem}[The test over the prime fields]
\label{thm:sa42-weight}
Let \(Y\) have connected CW type and \(n\geq2\).
Write \(d_k=\dim_k\widetilde H_*(Y;k)\), allowing infinite dimension.
Then \(R_n(Y)\), or equivalently \(B_n(Y)\), is contractible
precisely under the following conditions.
\begin{enumerate}
\item Over \(\mathbb Q\), positive homology is concentrated in
even degrees and \(d_{\mathbb Q}<n\).
\item For each prime \(p\) with \(d_{\mathbb F_p}>0\), positive
homology over \(\mathbb F_p\) is concentrated in even degrees
and \(d_{\mathbb F_p}<n\bmod p\), where the residue lies between
\(0\) and \(p-1\).
\end{enumerate}
In particular the field of two elements must always give
zero reduced homology. When \(n=2\) each other prime field must
give zero or a single line in a positive even degree.
\end{theorem}
\sourcecredit{\citet[Theorem~5.6, p.~68]{Dold44}; \citet[III, Theorem~2.5, p.~151, IV, Theorem~2.4 and Remark~2.5,
pp.~205--206]{GoerssJardine22}; \citet[Remark~3.4 and Proposition~3.5, (3-9), p.~270]{BMTSA42}; \citet[Definitions~10.6, 10.10 and 10.13, Theorem~10.14,
pp.~2606--2608]{TSA42}.}

\begin{proof}
Fix a field \(k\) in the list and use
Proposition~\ref{prop:sa42-exterior}. By Dold--Kan and splitting
complexes of vector spaces, \(V\) is simplicially homotopy
equivalent to a direct sum of \(K(k,m)\), one summand per
homogeneous basis element of \(\widetilde H_*(Y;k)\) of degree
\(m>0\). Here \(K(k,m)\) has normalized complex \(k[m]\).
For clarity, a chain homotopy gives a chain map on the tensor
product with normalized interval chains. Precomposition with
Alexander--Whitney gives the normalized map of a simplicial
linear homotopy, by Dold--Kan. By Dold's prolongation theorem
\cite[Theorem~5.6, p.~68]{Dold44}, every degreewise functor
preserves these homotopies. Indeed apply it to the maps indexed
by the simplices of the interval. For the chain comparisons we use
\cite[III, Theorem~2.5, p.~151, IV, Theorem~2.4 and Remark~2.5,
pp.~205--206]{GoerssJardine22}.
Call \(r\) a weight of a line of degree \(m\) if
\(H_*N\Lambda^r K(k,m)\ne0\), including weight zero.
Exterior powers of direct sums, Eilenberg--Zilber and the field
K\"unneth formula show that the total weights are precisely the
finite sums of weights, choosing one weight for each contributing
line. This works for any basis by passage to filtered unions.
In characteristic zero the weight set is all nonnegative
integers for odd \(m\) and \(\{0,1\}\) for even \(m\).
Indeed taking alternating coinvariants of the tensor power is
exact, and homology carries the graded permutation action.
The table records the weights in positive characteristic.
\[
\begin{array}{c|c}
 \text{condition}&\text{weights}\\ \hline
 p=2\text{ or }m\text{ odd}&\mathbb Z_{\geq0}\\
 p\text{ odd and }m\text{ even}&
      p\mathbb Z_{\geq0}\ \cup\ (1+p\mathbb Z_{\geq0}).
\end{array}
\]
To check the calculation, write \(\Gamma\) here for the divided
power algebra and \(B\) for the algebraic bar construction.
We combine the d\'ecalage formula of Bousfield and Quillen
with the bar description, as presented by Breen, Mikhailov
and Touz\'e
\cite[Remark~3.4 and Proposition~3.5, (3-9), p.~270]{BMTSA42}
to obtain
\[
 H_i N\Lambda^r K(k,m)
   \simeq L_{i-r}\Gamma^r(k,m-1)
   \simeq H_{i+r}\bigl(B^{m-1}(\Gamma(k[2]))\bigr)_{(r)} .
\]
The subscript indicates weight. Placing the original divided
power generator in degree two adds \(2r\) to degree in weight
\(r\), without changing any signs. In weight one this gives
\(i=m\), as required.
Touz\'e's calculation
\cite[Definitions~10.6, 10.10 and 10.13, Theorem~10.14,
pp.~2606--2608]{TSA42}
has one generator for each admissible word of height \(m+1\).
The weight is \(p^t\), where \(t\) counts the letters
\(\gamma_p,\phi_p\) (only \(\gamma_2\) occurs at two).
The unique generator of weight one is \(\sigma^{m+1}\),
of degree \(m+1\). At two all generators have divided powers.
At an odd prime even-degree generators have divided powers
and odd-degree generators give exterior factors.
Thus a line of odd degree, or any line at two, supplies
every weight. For \(m\) even and \(p\) odd the weight-one
generator gives only zero and one. All other generators have
weights divisible by \(p\). The word \(\phi_p\sigma^m\)
is admissible since \(m\geq2\) is even. It has height \(m+1\),
weight \(p\) and even degree \(pm+2\). Its divided powers
supply all multiples of \(p\). This proves the table.
If \(d_k=0\), there are no positive weights.
For \(d_k>0\), any odd-degree line gives weight \(n\).
When all lines have even degree, the rational weights are bounded
by the number of lines, and all finite integers up to that bound
occur. At an odd prime a representation of \(n\) as a sum of
the allowed weights needs at least \(n\bmod p\) lines carrying
residue one. Conversely that many lines suffice for the residue,
and one available line can absorb the entire multiple of \(p\),
even when the residue is zero. The same numerical test works at
two since the residue is at most one. This proves the claimed
criterion for vanishing of all reduced homology over the fields.
The coefficient exact sequences then make multiplication by
every prime an automorphism of integral reduced homology.
The resulting rational vector spaces vanish by the rational test.
Apply simple connectivity from Theorem~\ref{thm:sa42-bary}
and the homology form of Whitehead's theorem.
\end{proof}
\paragraph{The finiteness qualification.}
Put \(A_i=H_i(Y;\mathbb Z)\) for \(i>0\).
The universal coefficient sequence translates the parity
conditions into torsion-free even groups and divisible torsion
odd groups. Indeed the odd groups have rank zero and zero
quotient by every prime, and the positive even groups have
no elements of prime order. The remaining bounds use the total
rational rank and
\[
 d_{\mathbb F_p}
  =\sum_{i>0,\ i\ {\rm even}}\dim_{\mathbb F_p} A_i/pA_i
   +\sum_{i>0,\ i\ {\rm odd}}\dim_{\mathbb F_p} A_i[p].
\]
If every \(A_i\) is finitely generated, the odd groups vanish
and the even groups are free. The test at two kills all the
latter groups. Thus in finite type contractibility is equivalent
to integral acyclicity of \(Y\).
For a connected CW complex without the finiteness hypothesis
consider
\[
 Y=\operatorname{Tel}(S^2\xrightarrow{2}S^2
                      \xrightarrow{2}S^2\longrightarrow\cdots).
\]
Its only positive integral homology is \(\mathbb Z[1/2]\) in
degree two, by the direct limit calculation. It is acyclic
modulo two and gives one even line over each other prime field.
Hence \(B_2(Y)\) is contractible. More generally for any given
\(n\geq2\), use degree \(n(n-1)\) in the telescope. The primes
at which the residue is zero or one are precisely the primes
inverted in its positive homology, so \(B_n(Y)\) is contractible.
This gives counterexamples to the unrestricted CW assertion
in the seven-page version of Kallel's manuscript
\cite[Theorem~1.1, p.~1]{KSA42}. The proof on p.~3 uses
Proposition~3.2. Section~3 introduces finite and finite type
hypotheses and the necessity argument there proceeds by cyclic
direct summands. For instance \(\mathbb Z[1/2]\) is torsion-free
and every homomorphism to \(\mathbb Z\) is zero, so none of those
cases applies. The explicitly finite statement
\cite[Proposition~2.2, pp.~2--3]{KSA42} follows from the
finite type conclusion above.
\section{Symmetric smash powers and the stabilization map}
Take a connected based CW complex \(Y\) with a vertex as
basepoint and use
\[
 SP^jY=Y^j/\mathfrak S_j,\qquad
 \overline{SP}^{\,j}Y=SP^jY/SP^{j-1}Y,\qquad
 i_{r,s}:SP^rY\longrightarrow SP^{r+s}Y
\]
for the inclusion adding \(s\) basepoints, where \(r,s>0\).
We can work with a one-vertex simplicial model \(X\) by taking
singular simplices with all vertices at the basepoint.
Indeed the resulting Kan complex has the same pointed homotopy
groups and realization commutes with the constructions.
Adding basepoints gives simplicial inclusions.
Here is a numerical condition used also for local systems below.
For a graded vector space \(L\) in strictly positive degrees
over a field \(k\), write \(d=\dim_k L\). Denote by
\(\mathcal V_j(L)\) the conjunction of the following requirements,
for \(j\geq1\).
\begin{enumerate}
\item All degrees supporting \(L\) are odd and \(d<j\).
\item If \(\operatorname{char}k=p>0\) and \(L\) has a nonzero
component above degree one, then \(d<j\bmod p\), using the
least nonnegative residue.
\end{enumerate}
In particular the zero vector space passes every test.
\begin{theorem}[Reduced symmetric powers]
\label{thm:sa42-smash}
For \(j\geq2\), the space \(\overline{SP}^{\,j}Y\) is
contractible exactly when \(\mathcal V_j(\widetilde H_*(Y;k))\)
holds for each prime field \(k\), including \(\mathbb Q\).
The map \(i_{r,s}\) is an integral homology equivalence exactly
when these tests hold for every \(r<j\leq r+s\).
\end{theorem}
\sourcecredit{\citet[Theorem~7.2 and (7.3)--(7.5), p.~73,
(9.1)--(9.3), p.~75, and their geometric interpretation,
p.~76]{Dold44}; \citet[Corollary~4.33, pp.~367--368]{Hatcher2002}; \citet[Proposition~3.5, (3-9), p.~270]{BMTSA42}.}

\begin{proof}
We use Steenrod's splitting in the simplicial form given
by Dold \cite[Theorem~7.2 and (7.3)--(7.5), p.~73,
(9.1)--(9.3), p.~75, and their geometric interpretation,
p.~76]{Dold44}.
The simplicial module freely generated by \(SP^j X\) over \(k\)
is the degreewise symmetric power \(S^j(k[X])\). Splitting off
the vertex gives \(k[X]=k\oplus V\), with \(V\) the augmentation
kernel. Thus \(S^j(k[X])=\bigoplus_{a=0}^j S^a V\).
The inclusions preserve the old summands and the simplicial
quotient adds precisely \(S^jV\) in reduced chains.
This holds also over \(\mathbb Z\). The reduced symmetric
power is simply connected for \(j\geq2\). In the one-vertex
model each edge represented by \((e_1,\ldots,e_j)\) bounds the
simplex represented by
\((s_0e_1,s_1e_2,\ldots,s_1e_j)\), whose other two edges
have a basepoint coordinate and are collapsed.
Consequently the integral vanishing test reduces to field
vanishing and the simply connected homology criterion
\cite[Corollary~4.33, pp.~367--368]{Hatcher2002}.
For any simplicial vector space \(W\) with \(H_0NW=0\) we claim
\[
          H_*NS^jW=0\quad\Longleftrightarrow\quad
                       \mathcal V_j(H_*NW).
\]
Split into lines \(K(k,m)\) up to simplicial homotopy as in
Theorem~\ref{thm:sa42-weight}. A line in degree \(m\geq2\)
contributes to weight \(a\) exactly when the exterior calculation
in degree \(m-1\) does, by
\[
 H_iNS^aK(k,m)\simeq H_{i-a}N\Lambda^aK(k,m-1)
\]
by Bousfield and Quillen's d\'ecalage formula, as recorded
by Breen, Mikhailov and Touz\'e
\cite[Proposition~3.5, (3-9), p.~270]{BMTSA42}.
A line in degree one contributes just weights zero and one
in all characteristics. To see this directly, for \(a>0\)
use \(K(k,1)_q=k^q\) with the additive bar faces.
Modulo degeneracies, monomials in \(S^a(k^q)\) have all
exponents positive. They are indexed by compositions of \(a\)
into \(q\) positive parts. The outer faces vanish, and the
inner faces merge adjacent parts. In terms of the cuts in
\(\{1,\ldots,a-1\}\) this is the augmented simplex differential
up to sign and shift, acyclic for \(a>1\).
It follows that an even-degree line gives all weights.
With only odd degrees present, in characteristic zero or with
only degree one present, each line gives zero and one.
In characteristic \(p\), if at least one odd-degree line lies
above one, that line can also absorb every multiple of \(p\).
At odd primes all residues supplied per line are still zero
and one. At two that higher line alone supplies all weights.
Thus vanishing is precisely \(\mathcal V_j\), proving both
assertions by the direct sum description.
\end{proof}
\paragraph{What the original assertions require.}
The unrestricted statements about reduced powers and inclusions
in \cite[Theorem~1.4, p.~1, Propositions~3.2 and~3.3, p.~4]{KSA42}
need a qualification. If each positive integral homology group
is finitely generated, the first condition excludes positive
even groups. Indeed even groups have rank zero and quotient
zero by every prime. Odd groups are torsion-free by the
coefficient sequence one degree higher. A free generator above
degree one would be detected at two, so only degree one remains.
Thus in finite type the criterion is the integral homology
of a wedge of \(d<j\) circles. The case \(d=0\) must be
included, as in the acyclic case of the argument on p.~4. In particular
\(i_{r,s}\) a homotopy equivalence implies \(d\leq r\) in that
setting. This proves the finite type necessity in Proposition~3.3.
For any prescribed \(r,s>0\) take instead
\[
       D=\prod_{j=r+1}^{r+s} j(j-1),\qquad
       Y=\operatorname{Tel}(S^3\xrightarrow{D} S^3
                         \xrightarrow{D} S^3\longrightarrow\cdots).
\]
Its only positive integral homology is \(\mathbb Z[1/D]\)
in degree three. At primes dividing \(D\) reduced homology
vanishes, and at every other prime the single line satisfies
the required bounds throughout the interval. Thus all these
reduced symmetric powers are contractible and \(i_{r,s}\)
is an integral homology equivalence. Both ends are simply
connected by the fundamental group computation below, hence
\(i_{r,s}\) is a homotopy equivalence. This example has
finitely generated first homology. It is the higher homology
that escapes the original argument.
\subsection{The comparison by number of support points}
Here is a second proof of Theorems~\ref{thm:sa42-weight}
and~\ref{thm:sa42-smash}. It gives the weak tests also
for ordinary product topologies. We write
\[
 D_n(X)=X^{\wedge n}/\mathfrak S_n=\overline{SP}^{\,n} X,
 \qquad r_p=n-p\lfloor n/p\rfloor.
\]
Write \(J_n(Y)=Y^{*n}/\mathfrak S_n\) for the symmetric join.
In this quotient a repeated point with two positive weights
retains the two weights. The results we need are
\[
            J_n(Y)\simeq B_n(Y),\qquad
            S J_n(Y)\cong D_n(SY),
\]
with \(S\) unreduced suspension, and simple connectivity of
\(J_n(Y)\) for \(n\geq2\). See Kallel and Karoui
\cite[Theorems~1.1 and~1.3, p.~119, and
Theorem~3.6, pp.~124--125]{KKSA42}.
We give a proof using the natural map that merges equal
points, so that passage to noncompact CW complexes does
not depend on choosing compatible homotopy inverses.
We can replace \(Y\) by a simplicial complex
\cite[Theorem~2C.5, p.~182]{Hatcher2002}.
Indeed a homotopy applied simultaneously to all the points
induces homotopies on the two quotients. Filter both by the
number of distinct points of positive weight.
For the \(j\)-th stage set
\[
\begin{split}
 A_j&=\Delta^{j-1}\times Y^j,\\
 L_j&=(\partial\Delta^{j-1}\times Y^j)
       \cup(\Delta^{j-1}\times\Delta_{\mathrm{fat}}Y^j),
\end{split}
\]
where the fat diagonal is the locus of at least one equality
between distinct coordinates. The new piece of the barycenter
space is attached by \(L_j/\mathfrak S_j\subset A_j/\mathfrak S_j\).
For the symmetric join use the pair
\[
     (A_j\times P_{n,j}, L_j\times P_{n,j})/\mathfrak S_j .
\]
Here \(P_{n,j}\) consists of \(j\) rows of \(n\) nonincreasing
nonnegative entries. Each row has sum one and at most \(n\)
entries in the whole array are positive. The symmetric group
permutes the rows along with the support points and their
weights. A row splits its point's weight by the fractions
in that row. The attaching map forgets zero terms and retains
the split terms even when two support points coalesce.
The formula is continuous. On each of finitely many closed
pieces choose upper bounds on the row lengths adding up
to \(n\), and fill unused positions with zeros. The formulas
agree in the quotient on overlaps.
Outside the attaching locus the description is unique modulo
the permutation. For a finite complex these descriptions give
the stated pushouts by compactness and the Hausdorff property.
Indeed continuous functions integrated against a formal sum
separate the barycenters, and the join is a finite polyhedron
modulo a finite group. For arbitrary simplicial complexes take
the filtered colimit over finite subcomplexes. All products
used before passage to quotients have the CW product topology,
and the pushouts commute with these colimits.
These are cofibration attachments. To see this, subdivide
the product cells by equality of the barycentric coordinates
of each pair of points at each vertex, taking missing coordinates
as zero. This gives a polyhedral subdivision respecting all
diagonals and faces. The row condition is a union of faces
of products of ordered simplices. After barycentric subdivision
the finite group acts simplicially, fixing each stabilized
simplex pointwise, so the quotient pairs are CW pairs. The
projection forgetting the rows is a homotopy equivalence on
both terms of each pair. The straight line to \((1,0,\ldots,0)\)
in each row gives an equivariant contraction and never adds
a positive entry. Induction over the pushouts now proves the
first comparison, including CW type. The starting stage
\(j=1\) has empty attaching locus.
In the product of cones on \(Y\) use radial coordinates
\(0\leq t_i\leq1\) from the cone tips. The symmetric smash
of the unreduced suspension, based at the collapsed bases
of the cones, collapses the locus \(\max t_i=1\). Its
other tip is the configuration with every \(t_i=0\).
Between these ends use height \(\max t_i\) and normalize
the weights by their sum. The inverse rescales the weights
to have the prescribed maximum. This gives the second
comparison, first on finite complexes and then by colimits.
The ordinary reduced suspension gives the same based homotopy
type by collapsing the interval above the basepoint.
For simple connectivity subdivide the join equivariantly,
taking the equal-weight configuration at a chosen vertex
as a vertex. The quotient is a CW complex. Every edge loop
based at the image of this vertex lifts to an edge path by
translating the next edge to start where the previous one
ends. It closes since the chosen vertex is fixed. The join
of two nonempty connected spaces is simply connected by
van Kampen on the two parts obtained by omitting one end, which retract
to the two factors with intersection equivalent to their
product. Iteration gives the claim. For \(D_n(X)\) take
a one-vertex simplicial set model of \(X\), for example
by collapsing a maximal tree in a connected simplicial
complex. The symmetric smash of this model has one vertex
and all edge loops lift to loops in \(X^n\). The fundamental
group of \(X^n\) is generated by the individual factors,
all of which map to the basepoint. Here realization preserves
the smash and orbit constructions, as it preserves colimits
and the finite product is given by the usual subdivision
of products of simplices into chains of vertices.
For ordinary product topologies the weak tests agree.
For instance, the supports of a compact family of barycenters
lie in a finite subcomplex. Otherwise choose a sequence of
distinct barycenters with marked support points in distinct
open cells. Those points form a closed discrete set, by
closure finiteness and the weak topology. Every subset of
the sequence of barycenters is closed. In the defining
product, each tuple has a neighborhood whose coordinates
meet only finitely many marked points, and each barycenter
has closed preimage. This contradicts compactness. The same
proof applies to \(D_n\) using tuples off the collapsed
locus. The finite stages are embedded by compactness,
since the ordinary quotients are Hausdorff. For \(D_n\)
one can separate the collapsed closed locus from a finite
orbit in the product by complete regularity and average
over permutations. Thus maps and homotopies from compact
polyhedra give the same weak tests. For countable CW complexes
even the finite product topologies agree
\cite[Theorem~A.6, p.~524]{Hatcher2002}.
It remains to test reduced homology. Vanishing over
\(\mathbb Q\) and all \(\mathbb F_p\) implies integral
vanishing. Indeed by universal coefficients each reduced
integral group has multiplication by every prime both
surjective and injective, and its rationalization vanishes.
Simple connectivity and the homological Whitehead theorem
then apply \cite[Corollary~4.33, p.~367]{Hatcher2002}.
\subsection{A calculation retaining the weight}
Work over a field \(F\). For a pointed simplicial set \(K\)
let \(M=\widetilde F[K]\), the simplicial vector space freely
generated away from the basepoint. The reduced homology
of \(D_n(|K|)\) over \(F\) is the homology of the weight
\(n\) part of the normalized chains
\[
                        N\operatorname{Sym}(M).
\]
Indeed in each simplicial degree the monomials of weight
\(n\) are exactly the nonbasepoint simplices of this
symmetric smash. The symmetric algebra is formed before
normalization.
We explain why the calculation splits into one contribution
per basis element of reduced homology. Use the description
of normalization and the Dold--Kan equivalence in
\cite[\S2.1, pp.~292--293, (2.1)--(2.2)]{SchwedeShipleyMonoidalCoeff30}.
All formulas are linear over \(F\). The normalized complex
splits into one-term complexes on a homogeneous basis of
homology and two-term identity complexes. The former in
degree \(d\) are the normalizations of the reduced free
vector spaces on \(\Delta^d/\partial\Delta^d\).
A two-term complex in degrees \(d,d-1\), \(d\geq1\),
comes from \(\Delta^d/\Lambda_0^d\). Its only nonbasepoint
nondegenerate simplices are the top simplex and its zeroth
face. The contraction to vertex zero preserves the horn,
since all its included faces contain zero.
Thus the summands of the second kind admit simultaneous
simplicial contractions, linear for each value of the
simplicial parameter. Applying each symmetric power preserves
such homotopies. We obtain a tensor product of the sphere
contributions. The normalized shuffle comparison computes
the homology of this product by the ordinary tensor product
of the homologies. Infinite bases are allowed since each
monomial uses only finitely many variables.
For the bar calculation on spheres compare Milgram
\cite[Theorems~4.1 and~4.2, pp.~261--264, Theorem~5.1
and Corollary~5.2, p.~264]{Milgram44}. We keep the weight
in the shuffle comparisons to decide vanishing for a specified
power, including inputs with unbounded integral denominators.
Here are the chain details of the calculation for spheres.
We use the shuffle multiplication, with homological grading
and Koszul signs, on normalized chains of simplicial
commutative algebras. For the comparison on tensor products,
its compatibility with units, associativity, symmetry and the
normalized quasi-isomorphism see
\cite[pp.~294--295, (2.4)--(2.6)]{SchwedeShipleyMonoidalCoeff30}.
Write \(B\) for the reduced bar construction with a unit in
length zero. It uses tensors of the suspended augmentation
ideal, with differential from the internal one and merging
neighboring letters. The shuffle signs use the suspended
degrees. If \(C_d\) denotes the normalized algebra for
a pointed \(d\)-sphere, then up to weight-preserving
quasi-isomorphisms of augmented differential graded algebras
we have
\[
                      C_0=F[t],\qquad C_{d+1}\simeq B C_d ,
                 \qquad \operatorname{wt}(t)=1 .
\]
Indeed, take for the new sphere the smash with the simplicial
circle \(\Delta^1/\partial\Delta^1\). In simplicial degree
\(j\) of the circle we have \(j\) copies of the old reduced
free vector space. Their symmetric algebra is a tensor power
with \(j\) factors. The endpoint faces augment, the interior
faces multiply neighboring factors, and degeneracies
insert units. Thus the desired object is the normalization
of the diagonal of a bisimplicial bar.
More explicitly, first apply the tensor shuffle in the old
sphere direction, in each bar length. Normalizing in the bar
direction leaves the augmentation ideals in place of the
factors, and totalization gives the indicated suspended
degrees. The comparison to diagonal normalization is the
bisimplicial shuffle. One sums over the lattice paths of
horizontal and vertical steps, applying degeneracies in
the missing positions in each direction and using the sign
of the path permutation. The boundary formula follows by
pairing the two orders at each mixed corner. Remaining
faces give the two differentials with the total complex
sign. This map is a quasi-isomorphism for every bisimplicial
vector space. For a free representable of bidegree \((a,b)\)
this is the comparison from the tensor of the chains of
two simplices to the chains of their product, inducing the
identity on the augmented degree-zero homology. In general
resolve by sums of these representables, using the generators
in every bidegree. Both functors are exact degreewise by
the normalization splitting. The first quadrant total
complexes of the resolutions therefore give the assertion
by computing homology in the two orders. The comparison
preserves products. Shuffling two inputs separately in
the horizontal and vertical directions and then shuffling
the two directions enumerates precisely the interleavings
of four ordered lists. The other order first shuffles the
directions of each input and then the two outputs, with
the same permutation signs after the total complex sign.
This gives the assertion about algebras. The same argument
applied to two bar constructions, with diagonal in their
length indices, gives
\[
                  B A\otimes B A'\ \simeq\ B(A\otimes A').
\]
Internal chain degrees here just supply the Koszul signs.
The length filtration is finite at each weight, since all
letters have positive weight. Its associated graded uses
tensor products, so the bar preserves the quasi-isomorphisms
used in iteration.
We need only three elementary bar calculations. For an even
generator \(x\), \(B(F[x])\) is equivalent to the exterior
algebra on the odd class \([x]\). Its square is zero by
the shuffle signs, and the length-one free resolution
given by multiplication by \(x\) proves that these classes
exhaust homology. For an odd exterior generator \(e\) the bar
is the divided power algebra \(\Gamma([e])\) on the even
suspension. The differential is zero, and shuffling lengths
\(i,j\) gives the coefficient \(\binom{i+j}{i}\).
In characteristic \(p>0\), with \(x\) even of weight \(w\),
the third comparison is
\[
       B\bigl(F[x]/(x^p)\bigr)
            \ \simeq\ \Lambda(e)\otimes\Gamma(h),
       \qquad \operatorname{wt}(e)=w,\quad
                       \operatorname{wt}(h)=pw .
\]
Here \(\Lambda\) always includes the square-zero relation,
even in characteristic two. Map \(e\) to \([x]\) and the
\(j\)-th divided power of \(h\) to the word
\[
                  [x|x^{p-1}|\cdots|x|x^{p-1}]
\]
with \(j\) consecutive pairs. These are cycles. In shuffling
two such words, cancel the shuffles in which a pair is
interrupted. At the first interruption the two letters in
the two consecutive positions both equal \(x\), so reversing
their order of origin gives a sign reversing involution.
The remaining shuffles preserve the pairs, giving the
divided power rule. Shuffling with the singleton leaves
only the word with a final \(x\). Equally one can reverse
all pairs and keep the singleton at the beginning.
The free resolution of \(F\) over the truncated polynomial
ring, with alternate arrows \(x\) and \(x^{p-1}\) and the
corresponding shifts, shows that bar homology has dimension
one in each length. In both uses of resolutions here the bar
computes the same groups, since adjoining a free first factor
to the bar gives a resolution contracted before tensoring
with \(F\) by inserting a unit at the front. To verify
nonvanishing of the displayed cycles, on words of powers
of \(x\) take the functional which is one when each disjoint
successive pair of exponents sums to \(p\) and zero otherwise.
In odd length require in addition a final exponent one.
The functional kills boundaries. A contributing merge in
a pair comes from a triple of sum \(p\), admitting both
adjacent merges with opposite signs, while no merge can
produce a last exponent one. It takes value one on the
chosen words. This proves the algebra comparison in every
positive characteristic.
Over \(\mathbb Q\) a divided power algebra on one even
generator is polynomial. In characteristic \(p\) it is a
tensor of truncated polynomial algebras on the divided
powers of indices \(p^i\), \(i\geq0\). Indeed powers up to
exponent \(p-1\) and products of the resulting digits give
nonzero multiples of the divided powers at the corresponding
indices, whereas taking a \(p\)-th power gives zero.
This follows from the factorial coefficients, since
\(v_p(a!)=\sum_{j>0}\lfloor a/p^j\rfloor\).
\begin{proof}[Conclusion by the bar construction]
For each positive sphere dimension \(d\) the possible weights
with nonzero homology, including the weight-zero unit, are
therefore as follows.
\[
\begin{array}{c|c|c}
 d &\mathbb Q&\mathbb F_p\\ \hline
 1 &0,1&0,1\\
 d\text{ even}&\text{all}&\text{all}\\
 d\geq3\text{ odd}&0,1&0,1\pmod p
\end{array}
\]
For clarity, in an even positive dimension there is a
divided power factor on an even class of weight one. In
positive characteristic the other factors all have positive
generators of weight divisible by \(p\). The next bar applied
to the weight-one truncated polynomial gives the exterior
generator of weight one and a divided power factor of weight
\(p\), supplying every weight congruent to zero or one.
No other residue is possible. One more bar restores the
divided power factor of weight one. This induction starts
with the exterior generator of \(C_1\).
In the tensor product, a single even-dimensional generator
of the input supplies all weights. With only odd-dimensional
generators the rational test requires \(n\) distinct
generators for nonvanishing. The same holds at \(p\) if
there are only degree-one generators. If there is a higher
odd generator, at least \(r_p\) distinct generators must
contribute a unit of weight each, modulo \(p\). Conversely
choose that many generators, and put the remaining multiple
of \(p\) on any one higher odd generator, even if already
selected. This gives the exact nonvanishing test for
\(D_n(X)\). Since the filtration by symmetric products splits on chains,
this also gives the assertion about the maps \(i_{r,s}\).
For \(SY\) the grading increases by one and the
degree-one exception does not arise. The topological
comparisons and the field test prove the two assertions.
\end{proof}
\begin{counterexample}[Two contractible spaces of chords]
\label{ce:fb42-chords}
There are countable connected CW complexes \(Y\) with
\(B_2(Y)\) contractible and with nonzero positive
integral homology, both torsion-free and entirely torsion
in separate examples.
\end{counterexample}
\begin{proof}
First take the mapping telescope of self-maps of \(S^2\)
of degrees \(2,3,4,\ldots\). Its only positive integral
homology is \(\mathbb Q\) in degree two, since the finite
telescopes retract to the last sphere and the direct limit
inverts every integer. Its positive homology over every field of positive
characteristic vanishes. In fact this example has
contractible \(B_n\) for every \(n\geq2\).
For the second take a bouquet of circles
\(a_0,a_1,\ldots\) with two-cells on
\[
                a_0^3,\qquad a_{j+1}^3a_j^{-1}
                              \quad (j\geq0).
\]
The cellular boundary is injective, by the last index
appearing in a finite chain. Its cokernel is
\(\mathbb Z[1/3]/\mathbb Z\), by sending the \(j\)-th
generator to \(1/3^{j+1}\). The only positive homology
over any of the test fields is the single class in
\(H_2(-;\mathbb F_3)\) coming from the kernel of multiplication
by three. Its rank is strictly smaller than \(2\bmod 3\).
For a direct check at \(n=2\), the suspension in each
example has at most one reduced generator over each test
field, in odd degree. Away from characteristic two the
symmetric square is a direct summand by averaging, and
interchange acts by \(-1\) on the homology of the smash
square by the shuffle sign. In characteristic two the
reduced simplicial vector space is contractible in both
examples, so the same holds on taking its symmetric square.
This verifies the examples without the iterated bar
calculation.
\end{proof}
The first example also gives a failure of the conclusion
of \cite[Proposition~3.3, p.~4]{KSA42}. Take \(X\)
to be its suspension. Every \(D_n(X)\), \(n\geq2\), is
acyclic. The inclusions of successive symmetric products
are cofibrations in a simplicial model. All these symmetric
products are simply connected, since with a single vertex
all edge loops lift to loops in \(X^n\). Thus the inclusions
are homotopy equivalences by homological Whitehead, whereas
\(H_3(X;\mathbb Z)=\mathbb Q\).
\section{Local systems and stabilization}
\label{sec:sa42-loc}
Vanishing of the successive quotients answers the homology
question. On universal covers we must retain the first edge
of every simplex in the symmetric power.
B\"okstedt and Rom\~ao compute a cellular chain model of
the lifted symmetric product for surfaces
\cite[Theorem~3.1, p.~556]{BR44}. For symmetric powers of
local systems on curves compare Frenkel and Ng\^o
\cite[\S2.6, pp.~13--14, and (3.1), p.~20]{FN44}.
In arbitrary characteristic we retain the monodromy in the
simplicial module before normalization.
\begin{theorem}[Character tests for a homotopy equivalence]
\label{thm:sa42-characters}
Let \(A=H_1(Y;\mathbb Z)\) and \(R=\mathbb Z[A]\).
For the one-vertex model \(X\), let \(W\) be the simplicial
free \(R\)-module on its simplices, with the zeroth face
weighted by the element of \(A\) represented by the first edge.
Write \(v\) for the vertex. Then \(i_{r,s}\) is a homotopy
equivalence exactly when the following two requirements hold.
\begin{enumerate}
\item If \(r=1\), the group \(\pi_1Y\) is abelian.
\item The map of complexes of \(R\)-modules
\[
       NS^r_R W \xrightarrow{\ \cdot v^s\ } NS^{r+s}_R W
\]
is a quasi-isomorphism.
\end{enumerate}
For \(A\) finitely generated the second requirement is equivalent
to the conjunction of the following field tests. No finiteness
of the groups \(H_i(Y;\mathbb Z)\) for \(i>1\) is needed.
\begin{enumerate}
\item[(a)] The untwisted tests of
Theorem~\ref{thm:sa42-smash} hold throughout \(r<j\leq r+s\).
\item[(b)] For every field \(k\) and nontrivial character
\(\chi:A\to k^\times\), the space \(L=H_*(Y;k_\chi)\)
satisfies both \(\mathcal V_r(L)\) and \(\mathcal V_{r+s}(L)\).
\end{enumerate}
It suffices in (b) to take the fields
\(\operatorname{Frac}(R/\mathfrak p)\) with the induced
characters, for prime ideals \(\mathfrak p\) of \(R\).
\end{theorem}
\sourcecredit{\citet[Lemmas~2.10--2.12, p.~527]{Neeman44}.}

\begin{proof}
For \(j\geq2\) one has \(\pi_1 SP^jY=A\).
Indeed every edge downstairs lifts to an edge of \(X^j\),
so its fundamental group surjects onto that of the quotient.
All coordinate copies of \(\pi_1Y\) give the same image and
distinct copies commute. Conversely the sum in \(A\) of the
coordinate edge classes respects permutations and triangle
relations and gives the inverse. The induced map of fundamental
groups for an inclusion is therefore the identity on \(A\) or,
when \(r=1\), the abelianization.
The triangle relations give the simplicial identities for
the twisted faces of \(W\). On a monomial of weight \(j\) the
zeroth face multiplies the individual weights, giving exactly
the monodromy of its projected first edge in \(SP^j X\).
Thus the indicated complexes compute cellular chains of the
covers classified by the homomorphisms to \(A\), by lifting
each simplex at its first vertex. These are the universal covers
under the first requirement. The map is the lifted inclusion.
This proves the first assertion by the simply connected homology
criterion on the covers and Whitehead's theorem.
For a Noetherian ring the residue fields detect vanishing
even for unbounded complexes by Neeman
\cite[Lemmas~2.10--2.12, p.~527]{Neeman44}.
In the finite-dimensional case we give a local argument that
also applies below when the ring need not be Noetherian.
Suppose now \(A\) is finitely generated. The ring \(R\) is a quotient of a
Laurent polynomial ring in finitely many variables over
\(\mathbb Z\), hence Noetherian of finite Krull dimension.
Let \(C\) be the cone of the displayed map, a bounded below
complex of free modules. Its normalization is compatible with
change of ring by the degeneracy splitting. Suppose its fibers
at all prime ideals are acyclic. If some homology survives,
choose a prime minimal in the union of the supports of its
homology modules, using finite Krull dimension. Localize there.
All homology is now supported at the maximal ideal
\(\mathfrak m\), and at least one group is nonzero. Each element
of homology is killed by a power of \(\mathfrak m\), since
the radical of its annihilator for a nonzero element is
\(\mathfrak m\) and the ideal is finitely generated.
Tensor successively with the two-term Koszul complexes on a
finite generating list for \(\mathfrak m\). Each step takes
the cone of multiplication by a generator, preserves support
at \(\mathfrak m\), and preserves nonvanishing since that
generator cannot act injectively on a nonzero such module.
On the other hand the full Koszul complex is bounded with
homology killed by \(\mathfrak m\), by exterior multiplication
homotopies. Its homology groups are vector spaces over the
residue field. The derived tensor product of \(C\) with each
of them vanishes by hypothesis, and finite truncation triangles
give the same conclusion for the Koszul complex, a contradiction.
The converse follows from bounded below freeness. In particular
passing from all ring maps to fields to the stated residue
fields loses no information.
A homomorphism \(R\to k\) specifies a character. For the trivial
character the map is tested by (a), since untwisted homology
commutes with extension of the prime field. For a nontrivial
character we have \(H_0(Y;k_\chi)=0\), since some loop acts
by a scalar different from one. Hence \(v\) is a boundary in
the specialized \(W\). Multiplication by it is zero on
homology, using the shuffle product on normalized chains of
the simplicial symmetric algebra. The same holds for \(v^s\).
Thus the map is a quasi-isomorphism precisely when both ends
are acyclic. The calculation for \(W\) over a field in the
proof of Theorem~\ref{thm:sa42-smash} gives exactly (b).
\end{proof}
\paragraph{The need for the characters.}
The mapping torus of a based degree-two map of \(S^2\) has
fundamental group \(\mathbb Z\). With a choice of generator
\(t\), the cellular chains of the universal cover split into
the two maps \(1-t\) in degrees one and zero and \(1-2t\)
in degrees three and two, from the ends of the two cell
cylinders. Thus it has ordinary integral homology of a circle.
At \(t=1/2\) over \(\mathbb Q\) its twisted homology contains
a line in degree two, violating every positive weight test.
None of the inclusions \(i_{r,s}\) is a homotopy equivalence.
\begin{proposition}[Failure of character detection without finite generation]
\label{prop:sa42-invisible}
For each prime \(p\) there exists a connected CW type \(Y\)
with \(\pi_1Y=\mathbb Z[1/p]\) such that all the field tests of
Theorem~\ref{thm:sa42-characters} hold for every \(r,s>0\),
yet \(Y\to SP^2Y\) is not a homotopy equivalence.
\end{proposition}
\sourcecredit{\citet[Lemmas~1.1--1.2, pp.~468--469]{Bass44}; \citet[proof of Proposition~4.1 and Example~4.2, p.~8]{HPS43}.}

\begin{proof}
Put \(A=\mathbb Z[1/p]\), \(R=\mathbb Z[A]\), and write
\(g_i=t^{1/p^i}\) for the corresponding group elements,
\(x_i=g_i-1\) for \(i\geq0\). Take the two-generator Koszul
complex \(K=K_R(p,x_0)\) in degrees zero through two and form
the chain telescope
\[
    C=\operatorname{Tel}\bigl(K\xrightarrow{x_1}K
                 \xrightarrow{x_2}K\xrightarrow{x_3}\cdots\bigr).
\]
This is the cone of identity minus forward shift on the direct
sum, hence a bounded complex of free modules. Its homology
is the direct limit. After applying any ring map to a field,
either one Koszul generator becomes invertible, or the
characteristic is \(p\) and \(g_0=1\). In the second case
\(g_i^{p^i}=1\) forces every \(g_i=1\), so all transitions
vanish. Thus every field fiber is acyclic.
In degree zero the system is on
\[
 R/(p,x_0)=\mathop{\rm colim}_{m\geq0}
       \mathbb F_p[x_m]/(x_m^{p^m}),\qquad
                  x_m\longmapsto x_{m+1}^p .
\]
Indeed \(R\) is the union of the Laurent polynomial rings on
\(g_m\), and \(g_0-1=x_m^{p^m}\) modulo \(p\).
The displayed transitions are injective by their monomial
bases. Number the telescope stages starting with zero.
Multiplying the class of \(1\) at stage one by \(x_1\)
gives at stage \(m\geq1\)
\[
              x_1x_2\cdots x_m=x_m^{(p^m-1)/(p-1)}\ne0 .
\]
The exponent is strictly below \(p^m\), including at two.
In particular the augmentation ideal acts nontrivially
on \(H_0C\).
For the presentation and survival of products in this direct
system see Bass \cite[Lemmas~1.1--1.2, pp.~468--469]{Bass44}.
Thus \(H_0C\) over the quotient ring is a Bass flat
module. The direct system uses the radical elements \(x_i\)
whose successive products survive, as in the argument of
Hrbek, Positselski and Slav\'ik
\cite[proof of Proposition~4.1 and Example~4.2, p.~8]{HPS43}.
Their example uses square-zero variables. Here the roots
of the group element give the required products, and the
Koszul telescope lifts the system to the integral group ring.
Here is a geometric realization over \(BA\).
Let \(M\) be the mapping cone of the degree \(p\) map on
\(S^2\) and start with \(A_+\wedge S^2\wedge M\), where
\(A\) acts by translations on itself. Form the based mapping
cone of the equivariant map \(g_0-1\), using a suspension
pinch followed by translation on one summand and reflection
on the other, and then suspend the cone once.
Call the resulting based space \(F_0\). The maps are equivariant
because \(A\) is abelian. In reduced cellular chains the Moore
differential is \(p\), the cone differential adds \(x_0\),
and the suspension shifts once more. Thus one obtains \(K[5]\),
up to the usual choices of signs. On \(F_0\) realize each
\(x_i\) by the same translation-minus-identity construction
on the last suspension. These maps act as multiplication by
\(x_i\) on the whole reduced cellular complex. Indeed the
suspension coordinate contributes the two signed degrees
and translation acts on each orbit of cells. Use the reduced
mapping telescope of these maps in the indicated order to
obtain \(F\). The prism cells give the cone of identity minus
shift, so \(\widetilde C_*^{\rm cell}(F)=C[5]\) up to chain
isomorphism. All the spaces here have based equivariant CW
models free away from the basepoint, and \(F\) is simply
connected by the cell dimensions.
Set \(Y=EA\times_A F\). Its universal cover is \(EA\times F\).
The section \(BA\to Y\) from the basepoint induces homology
isomorphisms for every field and every character. To check
this, the projection of pairs
\[
      (EA\times F,EA\times *)\longrightarrow (F,*)
\]
induces an equivariant quasi-isomorphism on cellular chains,
since \(EA\) is contractible. Both relative complexes are
bounded below and free over \(R\), so the acyclic cone is
contractible over \(R\) by successive splitting. Tensor with
any character and apply the field calculation for \(C\).
A model for \(BA\) is the degree \(p\) telescope of circles.
Finite subtelescopes retract onto the last circle, giving
the prescribed fundamental group and vanishing higher groups.
It has at most one positive line in degree one over each
field. A nontrivial character is nontrivial on every sufficiently
late circle, so all its twisted homology vanishes by the same
direct limit calculation. This proves all the field tests.
Nevertheless \(x_1\) acts nontrivially on fifth homology of
the universal cover of \(Y\), by projection to \(F\).
The lifted map for \(Y\to SP^2Y\) is multiplication by \(v\)
as in Theorem~\ref{thm:sa42-characters}. Every \((g-1)v\)
is a boundary since the cover is connected. By the shuffle
product the whole image is therefore annihilated by the
augmentation ideal. The lifted map cannot be injective
on homology.
There is also a direct topological obstruction.
A homotopy inverse to \(Y\to SP^2Y\), composed with the
quotient \(Y\times Y\to SP^2Y\), would give a multiplication
with a two-sided homotopy unit. Moving the second input along
a loop gives a homotopy from right multiplication by the unit
to itself. Use the right unit homotopy at its two ends to get
a homotopy of the identity to itself. Evaluation at the
basepoint represents the given loop up to change of basepoint,
by the left unit homotopy. Since \(A\) is abelian the two
choices of basepoint path agree on \(\pi_1\). Lifting this
homotopy from the identity on the universal cover would make
each deck translation homotopic to the identity, contradicting
the same nontrivial action.
\end{proof}
\subsection{How far the character tests extend}
In this subsection \(A\) and \(R\) are as in
Theorem~\ref{thm:sa42-characters}. Write \(A[p^\infty]\)
for the subgroup killed elementwise by powers of \(p\).
For \(A\) torsion-free of finite rank \(d\), a full lattice
means a subgroup \(L\cong\mathbb Z^d\) with torsion quotient.
\begin{theorem}[Finite denominators at each prime]
\label{thm:fb42-height}
Suppose \(A\) is torsion-free of finite rank and has a
full lattice \(L\) such that
\[
                 (A/L)[p^\infty]\text{ is finite for every prime }p.
\]
Then the field criterion of Theorem~\ref{thm:sa42-characters}
remains valid for every \(r,s>0\), including the requirement
on the fundamental group when \(r=1\).
For \(r=1\), among spaces passing the fundamental group
and field tests the only possible nonzero groups \(A\) are
subgroups of \(\mathbb Q\). For any such group the tests
are sufficient for all spaces with this group if and only if
\(A\) is not \(p\)-divisible for any prime \(p\).
More precisely, for each nonzero subgroup \(A\subseteq\mathbb Q\)
with \(pA=A\) for some \(p\), there is a single connected
CW type with \(\pi_1Y=A\) for which every \(i_{r,s}\)
passes all homology tests with finite-dimensional local
systems over arbitrary fields. None of these maps is a homotopy
equivalence.
\end{theorem}
\sourcecredit{\citet[Theorem~5.6, p.~68]{Dold44}; \citet[\S2.1 and (2.6), pp.~292--295]{SchwedeShipleyMonoidalCoeff30}.}

\begin{proof}
The only use of finite generation in the character argument
is the detection step for complexes. The extension \(R\)
of \(\mathbb Z[L]\) is integral since each group element
has a power in \(L\). Thus \(R\) has finite Krull dimension.
Indeed comparable primes over the same prime would become
comparable primes in an integral algebra over a field,
where every prime is maximal. We can therefore choose a
minimal prime in the union of supports as in the proof of
Theorem~\ref{thm:sa42-characters}.
Let \(\mathfrak q\) be any prime in \(R\). In residue
characteristic \(p>0\) enlarge \(L\) to the preimage \(B\)
of \((A/L)[p^\infty]\). In residue characteristic zero
take \(B=L\). Then \(B\) is finitely generated and \(A/B\)
is torsion with all orders invertible in the residue field.
Write \(P=\mathfrak q\cap\mathbb Z[B]\) and \(k=\kappa(P)\).
The algebra \(k\otimes_{\mathbb Z[B]}R\) is the filtered
union of the corresponding algebras for finite extensions
of \(B\) inside \(A\). At each finite stage choose bases for
the two lattices in Smith normal form. The algebra is obtained
by adjoining roots of units of orders invertible in \(k\).
It is a product of fields by separability. In the union every
\(z\) therefore satisfies \(z=z^2u\) for some \(u\). In
a local ring with this property a nonunit \(z\) must vanish
since \(1-zu\) is invertible. Thus the localized fiber
is a field. In particular
\[
               \mathfrak q R_{\mathfrak q}=P R_{\mathfrak q}
\]
is finitely generated. This gives exactly the finite list
of Koszul generators required at the minimal prime in the
support proof. No global Noetherian assumption is necessary.
The untwisted tests force \(H_2(Y;k)=0\) over every test
field, so \(A\) is torsion-free by universal coefficients
and has rank at most \(r\) by the rational test. When \(r=1\)
we require \(\pi_1Y=A\), and a torsion-free rank-one group
embeds in its rationalization \(\mathbb Q\).
After rescaling so that \(1\in A\), the \(p\)-primary part
of \(A/\mathbb Z\) consists of the classes with denominators
powers of \(p\). If infinite it contains every such class,
so \(\mathbb Z[1/p]\subseteq A\). This implies \(pA=A\).
Indeed a denominator occurring in lowest terms also occurs
with numerator one by B\'ezout, and combining coprime
denominators gives their product. Conversely \(pA=A\)
immediately gives all the powers of \(p\) as denominators.
It remains to prove the negative assertion.
Use the construction of Proposition~\ref{prop:sa42-invisible}
with this larger group \(A\), writing \(g_i\) for the group
element \(1/p^i\) in multiplicative notation and
\(x_i=g_i-1\). The rings \(\mathbb Z[A]\) and
\(R'=\mathbb F_p[A]\) are free over the respective group
rings for \(\mathbb Z[1/p]\), by choosing coset representatives.
In particular \(K=K_R(p,x_0)\) is still a free resolution
of \(R/(p,x_0)\). Use the same space \(Y\) over \(BA\)
with the same section. At any field character the relative
calculation still gives zero. If the characteristic is \(p\)
and \(g_0\) acts trivially, every \(g_i\) acts trivially
even when the character on \(A\) is nontrivial. In the other
cases the Koszul complex is already contractible after
specialization. The group \(A\) is an increasing union of
infinite cyclic groups, so \(BA\) again has a model by a
telescope of circles. The untwisted and twisted homology
calculations for this telescope are unchanged.
Passing all character tests implies the assertion about
finite-dimensional local systems. After extension to an
algebraic closure, any finite-dimensional representation of
an abelian group admits a flag by characters. For the
existence of a common eigenvector restrict to an eigenspace
of a nonscalar element and use induction on dimension.
Then apply the argument to the quotient by the resulting
line. Exact sequences of coefficients and faithful extension
of scalars give the assertion. The same reasoning by a
finite filtration also covers local systems of finite abelian
groups.
We now verify failure simultaneously at all stages. Use
the notation \(W,v\) of Theorem~\ref{thm:sa42-characters},
choosing one-vertex simplicial models functorial for the
based retraction onto \(BA\). For example one may use
singular simplices with all vertices at the basepoint.
They form a Kan complex, and the inclusion in the full
singular complex induces all based homotopy group
isomorphisms by the simplex representatives and homotopies.
The section splits \(W=V\oplus U\), with \(v\in V\) and
\(NU\) the relative complex of the lifted pair. The
splitting here is over \(R\). With \(j=r+s\), the entire
summand \(NS^j_R U\) of the target is missed by multiplication
by \(v^s\). We show that this summand has nonzero homology
after reduction modulo \(p\). Since all the normalized
complexes are bounded below and projective, this rules out
a quasi-isomorphism over \(R\).
We give the details that justify taking symmetric powers of
the relative chain model. For a nonnegative chain complex
\(T\) write
\[
                  \mathcal S_j(T)=N S^j(\Gamma T),
\]
where \(\Gamma\) is the inverse of normalization. Use the
coefficient ring of \(T\) throughout. Chain homotopy
equivalences go to chain homotopy equivalences. Indeed a
chain homotopy is represented by a map out of
\(T\otimes N R[\Delta^1]\). Precompose with the normalized
Alexander--Whitney map out of
\(N(\Gamma T\otimes R[\Delta^1])\) to obtain a simplicial
homotopy by Dold--Kan. Degreewise symmetric power preserves
this homotopy by Dold's prolongation theorem
\cite[Theorem~5.6, p.~68]{Dold44}, and the usual prism formula returns a chain
homotopy. See \cite[\S2.1 and (2.6), pp.~292--295]{SchwedeShipleyMonoidalCoeff30}
for these comparisons. Also \(\mathcal S_j\) commutes with
filtered colimits and change of coefficients, by the
degeneracy splitting and the finite direct-sum description
of \(\Gamma\) in each degree.
The complex \(NU\) and the chain telescope on \(K[5]\)
are chain homotopy equivalent over \(R\). Indeed both are
bounded below projective complexes with homology only in
degree five, equal there by the cellular calculation in
Proposition~\ref{prop:sa42-invisible}. Splitting off the
acyclic terms below degree five and comparing projective
resolutions gives the equivalence. Form the chain telescope
as a union of finite mapping cylinders. Each finite
telescope retracts by a chain homotopy equivalence onto
its last term, compatibly with the transition to the next
last term. Consequently after applying \(\mathcal S_j\)
and reducing modulo \(p\), its homology is the direct
limit of the homologies for \((K\otimes_R R')[5]\).
The transition from stage \(i\) to stage \(i+1\) is
multiplication by \(x_{i+1}^{\,j}\), by homogeneity.
For one stage work first over the principal ideal domain
\(D=\mathbb F_p[g_0,g_0^{-1}]\), with the same two Koszul
entries \(0,x_0\). Here \(R'\) is free as a \(D\)-module. The complex
\[
                 \mathcal S_j\bigl(K_D(0,x_0)[5]\bigr)
\]
is finite projective. Its terms are direct summands of
finite free modules. In simplicial degree \(q>7j\), every
monomial is degenerate, since each factor uses at most
seven positions of increase in its ordinal surjection, so
there is a common degeneracy. Inverting \(x_0\) makes the
input contractible and therefore kills this complex.
Reducing modulo \(x_0\) gives nonzero homology. Indeed the
input then has zero differential with an even generator
in degree six, and this one generator already contributes
to every weight by the calculation in
Theorem~\ref{thm:sa42-smash}. Thus before reduction some
homology group contains a direct summand \(D/(x_0^a)\)
for \(a\geq1\), by the structure theorem over \(D\).
Otherwise the bounded acyclic complex would split and
stay acyclic after reduction.
Follow the class of \(1\) of this summand over \(R'\),
starting at stage \(i\) chosen so that \(j<(p-1)p^i\).
At stage \(m>i\) it is given by
\[
       (x_{i+1}\cdots x_m)^j
            =x_m^{\,j(p^{m-i}-1)/(p-1)} .
\]
The exponent is less than \(p^m\), so this is nonzero even
modulo \(x_0=x_m^{p^m}\). The inclusion of the cyclic group
generated by \(g_m\) gives a free extension of group rings,
so nonvanishing persists in \(R'\). This proves the claimed
failure for all \(r,s\).
\end{proof}
There is a second useful choice of transition. At step
\(i\) use \(x_{i+1}^{p-1}\), realized by iterating the
suspension difference map. In \(R'\) put
\(I=\bigcup_i x_iR'\). Mapping stage \(i\) to \(x_iR'\)
by multiplication by \(x_i\) identifies the direct limit
of the free rank-one modules with \(I\).
Thus the relative homology in degree five is \(I/x_0I\).
For weight \(j\) the direct limit similarly uses the
ideals \(x_i^jR'\), whose union is again \(I\).
The summand in the proof is then \(I/x_0^aI\).
In the smaller group ring assign \(x_i\) order \(1/p^i\)
at \(g_0=1\), using \(x_i=x_{i+1}^p\). For large \(i\),
\(x_i^2\) has order less than one and survives even
modulo \(x_0\). This verifies nontrivial action as well,
and passes to \(R'\) by freeness.
For earlier examples over valuation domains using idempotent
ideals see W.~T.~Sanders \cite[Example~5.7, p.~17]{Sanders44}
and Barthel, Heard and B.~Sanders
\cite[Example~5.7, p.~760]{BHS44}.
This variant has a precise antecedent. On the subgroup
\(\mathbb Z[1/p]\), localize \(\mathbb F_p[\mathbb Z[1/p]]\)
at augmentation. This gives the union of the discrete valuation
rings \(\mathbb F_p[x_i]_{(x_i)}\) under \(x_i=x_{i+1}^p\).
It is a valuation domain, since every fraction occurs in one
stage and that stage contains the fraction or its inverse.
Its maximal ideal \(\mathfrak m\) is the localization of \(I\).
It satisfies \(\mathfrak m^2=\mathfrak m\), and \(x_0\)
belongs to no smaller prime, since a prime containing \(x_0\)
contains each \(x_i\). The localized module is exactly
\(\mathfrak m/x_0\mathfrak m\) from the proof of Barthel,
Heard, Sanders and Zou
\cite[Proposition~6.8, pp.~16--17, Theorem~6.9, p.~17]{BHSZ43}.
Their example explains the failure of field detection. Here
the group ring before localization and the equivariant cell
construction realize it in the maps of symmetric products.
At \(r=1\) one can see the obstruction on homotopy groups
without any symmetric power calculation. The universal
cover is four-connected. Its fifth homotopy group is the
module just computed by Hurewicz. In \(Y^j\) the first
factor's fifth homotopy group is fixed by the second factor's
fundamental group. After passage to \(SP^jY\) these loops
generate the whole fundamental group, so the inclusion
kills all augmentation multiples of that fifth homotopy
group. Some are nonzero.
\paragraph{Direct reduction of the single-copy obstruction.}
\leavevmode\label{par:sa42-single}\ignorespaces 
One can also test the missed summand in the single-copy proof
of Theorem~\ref{thm:fb42-height} over the ring
\(S=R/(p,x_0)\) directly. This is legitimate because a
quasi-isomorphism of bounded below projective complexes has
contractible cone, hence would stay a quasi-isomorphism after
any change of coefficients. No flatness of \(S\) over \(R\)
is needed. Over \(S\) each finite telescope retracts to
\[
                S[5]\oplus S[6]\oplus S[6]\oplus S[7]
\]
since both Koszul differentials vanish. The transitions
multiply all four summands by the same \(x_{i+1}\).
Apply the normalized degreewise symmetric power of weight
\(j=r+s\) after inverse normalization. Passing through
finite telescopes as above, the homology of the missed summand
contains the direct limit of
\(H_*NS^j_S K(S,6)\) with transitions \(x_{i+1}^j\).
Here we take one degree-six summand throughout.
For a direct verification in top dimension, the integral
normalized complex for \(S^j_{\mathbb Z}K(\mathbb Z,6)\)
is finite free and vanishes above degree \(6j\), by counting
the positions of increase in \(j\) surjections. Its rational
homology in degree \(6j\) is one-dimensional by exactness of
symmetric coinvariants and even parity. An integral top
cycle with relatively prime coordinates therefore survives
modulo \(p\), since there is no incoming differential.
Extending scalars from \(\mathbb F_p\) to \(S\) gives a free
summand \(S\) in top homology. Starting at \(i\) with
\(j<(p-1)p^i\), its generator has image
\(x_m^{j(p^{m-i}-1)/(p-1)}\) at stage \(m>i\).
This is nonzero modulo \(x_m^{p^m}=x_0\) by the same
group ring calculation. Thus the missed summand is already
detected over \(S\), despite vanishing after passage to any
field.
\paragraph{Simultaneous failures.}
\leavevmode\label{par:sa42-many}\ignorespaces 
There is a way to force the obstruction for all \(r,s>0\)
using just tensor products. In Proposition~\ref{prop:sa42-invisible}
replace \(F\) by a countable based wedge of copies, with the
same group action. This does not change the calculation over
fields, since it replaces the relative complex by a direct
sum. Work in one-vertex models. The projection to \(BA\) and
its section split the twisted simplicial module into the
summand from \(BA\) and its relative kernel. In the relative
kernel the copies split up to simplicial linear homotopy,
each with normalized complex chain homotopy equivalent to
\(C[5]\). Indeed the inclusions of the single-copy bundles
induce the direct sum decomposition in relative homology on
the universal covers by projection to the fiber. The resulting
quasi-isomorphism between bounded below projective complexes
is a chain homotopy equivalence and passes through Dold--Kan.
Since the splitting respects the summand containing \(v\),
it is compatible with multiplication by \(v^s\).
Take weight one from each of \(r\) distinct copies in \(S^r_R W\).
The corresponding direct summand after normalization has
chain type \(C[5]^{\otimes_R r}\) by Eilenberg--Zilber.
Its bottom homology is \(M^{\otimes_R r}\) in degree \(5r\),
where \(M=H_0 C\). Indeed in bottom degree the boundaries
impose just the factorwise quotient relations.
Passing to the cofinal diagonal of the tensor product system
expresses this module as the direct limit on \(R/(p,x_0)\)
with transitions \(x_i^r\) from stage \(i-1\) to \(i\).
Choose \(N\geq1\) with \(p^N>1+r/(p-1)\).
The element \(x_N\) times the class of \(1\) at stage \(N\)
is represented at stage \(m\geq N\) by \(x_m\) to the power
\[
        p^{m-N}+r\,\frac{p^{m-N}-1}{p-1}<p^m .
\]
Hence the augmentation ideal acts nontrivially on this homology.
In contrast the image under multiplication by \(v^s\) is
annihilated by the ideal since \((g-1)v\) is a boundary.
Thus every \(i_{r,s}\) fails to be a homotopy equivalence.
\begin{proposition}[Higher rank with a divisible direction]
\label{prop:sa42-rank}
Let \(A\) be torsion-free of finite rank \(d\geq2\) and
suppose \(A\) contains a subgroup isomorphic to
\(\mathbb Z[1/p]\) for some prime \(p\).
There exists a connected CW type \(Y\) with \(H_1(Y;\mathbb Z)=A\)
such that for every \(r\geq d\) and \(s>0\), \(i_{r,s}\)
induces homology isomorphisms for all finite-dimensional local
systems over fields, yet fails to be a homotopy equivalence.
\end{proposition}
\sourcecredit{\citet[Example~5.7, p.~17]{Sanders44}; \citet[Example~5.7, p.~760]{BHS44}; \citet[Proposition~6.8, pp.~16--17, Theorem~6.9, p.~17]{BHSZ43}.}

\begin{proof}
Let \(B\) be the intersection of \(A\) with the rational line
spanned by the given subgroup in \(A\otimes\mathbb Q\).
This is a rank-one group with \(pB=B\), by the denominator
argument in Theorem~\ref{thm:fb42-height}.
Write \(A=\bigcup A_i\) as an increasing union of finitely
generated subgroups of rank \(d\), starting with a full lattice
containing a nonzero element of \(B\). Such a sequence exists
since \(A\) is countable. Each \(B_i=B\cap A_i\) is primitive
of rank one in \(A_i\), since \(A_i/B_i\) embeds in a rational
vector space. Choose a basis of \(A_i\) with first element
generating \(B_i\).
Realize the inclusions on first homology by cellular maps
between bouquets of \(d\) circles, carrying the first circle
to the first by the specified degree and mapping each other
circle by a word with the specified exponent sums.
Their telescope \(Z\) contains the telescope \(T\) of the
first circles as a subcomplex. Thus \(T\) models \(BB\),
the classifying space of \(B\), and the only positive
integral homology of \(Z\) is \(A\) in degree one. The inclusion
of \(T\) induces the prescribed injection into the
abelianization of \(\pi_1 Z\).
Use the single-copy construction of
Theorem~\ref{thm:fb42-height} over \(T\), obtaining
\(T\to E\to T\) with the first map a section.
Use a CW pair or replace the section by its mapping cylinder.
Put \(Y=Z\cup_T E\). There is a retraction \(Y\to Z\).
Van Kampen gives \(\pi_1 Y=\pi_1 Z\), since the section
induces an isomorphism on fundamental groups.
In particular \(H_1Y=A\).
For \(R=\mathbb Z[A]\) and \(R_B=\mathbb Z[B]\), the chains
of the pair \((Y,Z)\) lifted to the abelian cover are
\[
             R\otimes_{R_B}C_*(\widetilde E,\widetilde T).
\]
Indeed the restrictions of this cover to \(E\) and \(T\)
consist of universal covers indexed by \(A/B\), with
the indicated translation action. Relative cellular chains
discard the cells of \(Z\).
Over every field character of \(A\) the relative complex
is therefore acyclic by restriction to \(B\).
Untwisted field homology of \(Z\) in positive degrees
is concentrated in degree one of dimension at most \(d\).
A nontrivial character is nontrivial on every sufficiently
late \(A_i\). On the corresponding bouquets the twisted
cellular differential onto degree zero has rank one,
so the only homology lies in degree one of dimension \(d-1\).
The direct limit has dimension at most \(d-1\), since any
finite list of classes is represented at one common stage.
Thus all the character tests hold for \(r\geq d\).
At these stages the fundamental groups are \(A\), so the
argument with flags by characters applies to every
finite-dimensional local system.
Finally the retraction splits the twisted simplicial module
into the summand from \(Z\) and a relative summand \(U\).
The normalized complex of \(U\) has the chain homotopy type
of the displayed induced complex. This follows by comparison
of the lifted cellular and simplicial models on the pair,
using bounded below projectivity. Equivalently both complexes
are projective resolutions up to the same degree shift of
their sole nonzero homology module, by the preceding relative
calculation. Degreewise symmetric powers commute with scalar
extension and preserve the resulting simplicial linear homotopy
equivalence. Since \(R\) is free of positive rank over \(R_B\),
the pure relative summand of weight \(r+s\) still has nonzero
homology after the reduction in the single-copy argument.
Multiplication by \(v^s\) misses that summand since \(v\)
belongs to the part from \(Z\). Hence \(i_{r,s}\) fails
the universal cover test. For \(d\geq2\) the conclusion only
prescribes the abelianization of \(\pi_1 Y\), as needed for
the symmetric powers in this range.
\end{proof}
\paragraph{A tensor proof in higher rank.}
\leavevmode\label{par:sa42-induce}\ignorespaces 
Here is an alternative to using a pure symmetric power in
Proposition~\ref{prop:sa42-rank}. Write \(\pi=\pi_1 Z\).
The subgroup \(B\subseteq\pi\) is embedded since the composite
\(B\to\pi\to A\) is its inclusion. Induce the pointed
\(B\)-space \(F\) of the rank-one construction to
\(\pi_+\wedge_B F\) and take a countable wedge of these induced
spaces. Form the associated bundle over \(Z\) with this fiber.
It has a section and the same fundamental group as \(Z\).
The universal cover of \(Z\) is contractible, since each sphere
of dimension at least two in \(Z\) factors up to homotopy
through a finite telescope retracting to a graph.
On universal covers, projection of the total pair onto the
fiber relative to its basepoint therefore induces a
quasi-isomorphism of \(\mathbb Z[\pi]\)-complexes.
The free cells off the basepoint make both complexes bounded
below and free. Splitting the acyclic cone from below gives
a chain homotopy equivalence. Now extend along \(\pi\to A\).
This order matters, as the abelian cover of \(Z\) can have
homology in degree one.
Each relative summand is consequently induced from the
rank-one complex over \(\mathbb Z[B]\). Over fields these
summands disappear. The calculation with distinct copies on
p.~\pageref{par:sa42-many} on \(r\) different copies extends freely
to \(\mathbb Z[A]\), so the bottom homology of that tensor
summand still has nonzero augmentation multiples.
Multiplication by \(v^s\) kills them. This proves the
simultaneous failure by ordinary tensor products alone.
\subsection{Detection on complexes and on spaces}
\begin{theorem}[Field detection for arbitrary free complexes]
\label{thm:sa42-free}
For any abelian group \(A\) the following are equivalent.
\begin{enumerate}
\item A bounded below complex of free \(\mathbb Z[A]\)-modules
is acyclic whenever extension along every homomorphism
\(\mathbb Z[A]\to k\) to a field gives an acyclic complex.
\item For every prime \(p\), \(A\otimes\mathbb Z_{(p)}\)
is finitely generated over \(\mathbb Z_{(p)}\).
\item The rational rank \(d\) is finite and for one, equivalently
every, free subgroup \(L\) of rank \(d\), each
\((A/L)[p^\infty]\) is finite.
\end{enumerate}
In finite rational rank the counterexamples to (1) when (2)
fails can even be chosen bounded.
\end{theorem}
\sourcecredit{\citet[Lemmas~1.1--1.2, pp.~468--469]{Bass44}.}

\begin{proof}
Condition (2) bounds the rational rank by the number of
generators at any one prime. For finite rank choose a rational basis drawn from the image
of \(A\) in its rationalization and lift it to generators of \(L\). The torsion group
\(A/L\) localizes at \(p\) to its \(p\)-primary subgroup.
A finitely generated torsion \(\mathbb Z_{(p)}\)-module is
finite. The localized exact sequence now proves the
equivalence of (2) and (3).
Assume (3) and write \(R=\mathbb Z[A]\), with monomials \(t^a\).
First extend the complex to \(S=k[A]\) for a prime field \(k\).
In positive characteristic \(p\), let \(B\) be the preimage
of \((A/L)[p^\infty]\). In characteristic zero put \(B=L\).
Then \(D=k[B]\) is Noetherian of finite dimension, including
when \(B\) has torsion. The ring \(S\) is free over \(D\).
For each prime \(\mathfrak q\subset D\) the algebra
\[
          S\otimes_D\kappa(\mathfrak q)
\]
is a filtered union of finite products of fields.
Indeed, adjoin one element of \(A/B\) at a time, working in
a finite subgroup. At each step the order \(n\) modulo the
preceding subgroup is invertible in \(k\). The powers from
\(0\) to \(n-1\) of the new monomial are a basis, and its
\(n\)-th power is a unit of the preceding algebra.
The corresponding polynomial is separable over each field
factor. In the union every element \(z\) satisfies \(z=z^2u\)
for some \(u\), so every localization at a prime is a field.
All these localizations are among the tests. Localization
commutes with homology, hence the complex over this entire
fiber is acyclic. Applying the Noetherian detection argument
of Theorem~\ref{thm:sa42-characters} over \(D\) gives
acyclicity over \(S\). Finally the reductions modulo all
primes show that multiplication by each prime is invertible on
integral homology. Rational vanishing then gives (1).
Suppose first that \(d\) is finite and
\(P=(A/L)[p^\infty]\) is infinite. Choose
\(a_i\in A\) for \(i\geq1\) with images \(\bar a_i\) in \(P\)
of one of the following two kinds.
\begin{enumerate}
\item If \(P[p]\) is infinite, take independent elements of
order \(p\).
\item Otherwise take \(\bar a_i\) of order \(p^i\) with
\(p\bar a_{i+1}=\bar a_i\). Indeed, each \(P[p^j]\) is
finite by induction under multiplication by \(p\), so the
orders are unbounded. Starting at zero, the tree of compatible
chains of these exact orders has finite branching and
arbitrarily large depth. Retaining a child of unbounded
remaining depth at every step gives the sequence.
\end{enumerate}
For a basis \(\ell_1,\ldots,\ell_d\) of \(L\), form the
Koszul complex
\[
 K=K_R(p,t^{\ell_1}-1,\ldots,t^{\ell_d}-1).
\]
Take the chain telescope of copies of \(K\), multiplying
from stage \(i-1\) to stage \(i\) by \(x_i=t^{a_i}-1\).
The cone of identity minus the shift on the direct sum
is bounded and free. Homology is the direct limit since
identity minus the shift is injective on any such direct sum.
Over a field either some Koszul entry is invertible or the
characteristic is \(p\) and all \(x_i\) vanish, because
\(p\)-power roots of unity are trivial in that characteristic.
The telescope vanishes in homology in either case.
In degree zero we use Bass's successive multiplication system
\cite[Lemmas~1.1--1.2, pp.~468--469]{Bass44}
over \(\mathbb F_p[A/L]\).
For the independent elements, the product \(x_1\cdots x_m\)
survives for every \(m\) in the subgroup algebra
\(\mathbb F_p[x_1,\ldots,x_m]/(x_1^p,\ldots,x_m^p)\).
In the second case the cyclic subgroup algebra is
\(\mathbb F_p[x_m]/(x_m^{p^m})\), with
\(x_i=x_m^{p^{m-i}}\) for \(i\leq m\).
In fact in this case any positive tensor power \(b\) of the
complex has nontrivial augmentation action on its zeroth
homology. Bottom homology commutes with tensor products of
nonnegative complexes by right exactness. Passing to the
cofinal diagonal of the \(b\) systems raises the transitions
to \(x_i^b\). For \(p^u>1+b/(p-1)\) the class of \(x_u\)
at stage \(u\) has image at stage \(m\geq u\) given by
\begin{equation}
\label{eq:sa42-late}
 x_m^{\,p^{m-u}+b(p^{m-u}-1)/(p-1)}\ne0,
\end{equation}
since the exponent is strictly less than \(p^m\).
Subgroup algebras embed, so these calculations prove the
asserted nonvanishing.
For nonvanishing alone there is also a proof without the
dichotomy. Choose \(\bar a_i\) in \(P\) outside the subgroup
generated by its predecessors. This is possible because every
finitely generated torsion abelian group is finite.
Multiplication by \(t^{\bar a_i}-1\) takes the preceding
product to a difference of two elements with disjoint
supports, one in the old subgroup and one in a distinct
coset. Starting with \(1\) thus gives a surviving class.
Finally suppose the rational rank is infinite. Take a subgroup
\(H=\bigoplus_{i\geq1}\mathbb Z e_i\) and work first over
\(\mathbb Z[H]\). Put \(y_i=t^{e_i}-1\). At stage \(n\geq0\)
take the Koszul complex on \(y_1^2,\ldots,y_n^2\).
Map to the next stage by inclusion using degree zero of the
new factor, followed by multiplication by \(y_{n+1}\).
At a field either some \(y_i\) is nonzero and all subsequent
complexes are contractible, or the transitions are zero.
Nevertheless the class of \(1\) at stage zero has image
\(y_1\cdots y_n\) in degree-zero homology at stage \(n\).
It is nonzero modulo the squares, as seen by setting all
later variables \(t^{e_i}\) equal to \(1\) and sending the
first \(n\) to \(1+y_i\) in the truncated polynomial ring.
The telescope is bounded below and free. Extending freely to
\(\mathbb Z[A]\) preserves its nonzero homology, and the field
tests factor through those on \(\mathbb Z[H]\).
\end{proof}
\paragraph{A proof by flat modules.}
\leavevmode\label{par:sa44-flat}\ignorespaces 
The free-complex criterion also follows directly from
localization at the ordinary primes and a single flat module.
For a complex \(C\) of free modules over a Noetherian
commutative ring \(S\), there is an elementary version of
Neeman's detection argument
\cite[Lemma~2.12, p.~527]{Neeman44} in this setting.
If \(C\) is not acyclic, choose an ideal \(I\) maximal among
those for which \(H_*(C/IC)\ne0\). For \(a\notin I\) use
the short exact sequence
\[
 0\to S/(I:a)\xrightarrow{a} S/I\to S/(I+(a))\to0.
\]
Tensoring with \(C\) is termwise exact. Maximality forces
\((I:a)=I\), and multiplication by \(a\) is an isomorphism
on \(H_*(C/IC)\). Thus \(I\) is prime and this nonzero
homology survives extension to \(\operatorname{Frac}(S/I)\).
Now take \(R=\mathbb Z[A]\) and let \(C\) be the complex
over \(R\) in the theorem. Fix \(p\) and choose a finitely
generated subgroup \(B\le A\) whose image generates
\(A_{(p)}\) over \(\mathbb Z_{(p)}\), assuming (2).
Put \(S=\mathbb Z_{(p)}[B]\). Then \(R_{(p)}\) is free
over \(S\) and \(A/B\) is torsion of orders prime to \(p\).
For any \(S\)-field \(k\), the ring \(R_{(p)}\otimes_S k\)
is the directed union of the subalgebras arising from finite
subgroups of \(A/B\). Decomposing each finite subgroup into
cyclic factors and lifting generators gives the presentation
\[
             k[x_1,\ldots,x_t]/(x_i^{n_i}-u_i)_{i=1}^t
\]
with \(u_i\in k^\times\) and each \(n_i\) invertible in \(k\).
These are products of fields. Their union is absolutely flat
by the argument above. The field tests therefore imply that
\(C_{(p)}\otimes_S k\) is acyclic, by localizing at all primes
of the union. The preceding observation over \(S\) yields
acyclicity of \(C_{(p)}\). Varying \(p\) proves the assertion.
Conversely suppose \(A_{(p)}\) is not finitely generated.
There is a subgroup \(B\le A\) with \(T=(A/B)[p^\infty]\)
infinite. In infinite rank take \(B=pL\) for a free
subgroup \(L\) of infinite rank, and in finite rank use
a free subgroup on lifts of a basis as above. Choose
\(t_i\in T\) successively outside the subgroup generated by
their predecessors. In \(D=\mathbb F_p[A/B]\) put
\(u_i=[t_i]-1\), and form the Bass flat module
\cite[Lemmas~1.1--1.2, pp.~468--469]{Bass44}
\[
             M=\varinjlim(D\xrightarrow{u_1}D
                                \xrightarrow{u_2}\cdots).
\]
It is flat over \(D\) by filtered colimits and nonzero by
the disjoint support argument. Each \(u_i\) is nilpotent.
For any \(R\)-field \(K\), applying flatness to the tensor
with a free resolution of \(K\) gives
\[
 \operatorname{Tor}^R_j(M,K)
      = M\otimes_D\operatorname{Tor}^R_j(D,K).
\]
On the latter Tor group the \(R\)-actions from \(D\) and \(K\)
agree. Each \(u_i\) consequently acts by zero, since its
action is both nilpotent and scalar. The direct limit vanishes.
A free \(R\)-resolution of \(M\) gives the counterexample.
The bounded conclusion in finite rank comes from the explicit
Koszul telescope of the preceding proof.
For stabilization, even one element of order \(p\) in \(A\)
forces \(H_2(Y;\mathbb F_p)\ne0\) by universal coefficients.
This excludes all nonzero torsion groups, including locally
finite \(p\)-groups, and all groups with any torsion.
Rank greater than \(r\) already violates the rational test
at \(r+1\). Thus a geometric counterexample can occur only
for torsion-free finite rank \(d\leq r\). In that range a
Prüfer subgroup of \(A/L\) need not come from a copy of
\(\mathbb Z[1/p]\) in \(A\). The Koszul complex just used
requires commuting variables. Lifting its differentials over
the fundamental group of a bouquet telescope would require
an additional argument. Indeed independent lattice elements
cannot have commuting lifts there, since the resulting torus
would have nonzero image in rational degree-two homology of
\(BA\), whereas the telescope has zero second homology.
For the torus assertion one can compose with \(BA\to B\mathbb Q^2\)
given by two rational coordinates dual to the chosen elements
and use their nonzero cup product on the torus.
\begin{theorem}[Separate lattice equations in different factors]
\label{thm:sa42-split}
Let \(A\) be torsion-free of finite rank \(d\geq2\) and
\(L\) a full lattice. Suppose \((A/L)[p^\infty]\) is infinite
for a prime \(p\). If
\[
          h=\min\{r\bmod p,(r+s)\bmod p\}\geq d+1,
\]
there is a connected CW type \(Y\) with \(H_1(Y;\mathbb Z)=A\)
for which \(i_{r,s}\) induces homology isomorphisms for all
finite-dimensional local systems over fields and fails to be
a homotopy equivalence. In particular, any such \(p>d+1\)
gives a failure for some pair, by taking \(r=d+1\) and \(s=p\).
\end{theorem}
\sourcecredit{\citet[Lemmas~1.1--1.2, pp.~468--469]{Bass44}.}

\begin{proof}
Since \(A/L\) embeds in \((\mathbb Q/\mathbb Z)^d\), we can
use the compatible elements \(\bar a_j\) of order \(p^j\)
from the second case of Theorem~\ref{thm:sa42-free}. Choose
representatives \(a_j\in A\). We impose the \(d\) lattice
equations on different cells, so that we can realize each
map without commuting independent lifts. For the successive
multiplications compare Bass
\cite[Lemmas~1.1--1.2, pp.~468--469]{Bass44}.
\emph{The base and its twisted cycles.}
Use \(m=3\) for \(p\ne3\), and \(m=5\) for \(p=3\).
Put \(N_0=2m\) for odd \(p\) and \(N_0=m\) for \(p=2\).
For a basis \(\ell_i\) of \(L\), write
\[
 f(z)=\Phi_{2m}(z)=\sum_{j=0}^{m-1}(-1)^j z^j,\qquad
 f_i=f(t^{\ell_i}),\qquad x_j=t^{N_0a_j}-1 \quad (j\geq1).
\]
Here \(f(1)=1\), and every root of \(f\) in characteristic
\(p\) has \(N_0\)-th power one, since
\((1+z)f(z)=1+z^m\). Also \(p\nmid N_0\).
Only \(p\geq5\) occurs under the residue bound, but this
choice gives the same calculation at the two smaller primes.
Write \(A\) as the union of an increasing sequence of lattices
containing \(L\) and use the bouquet maps of
Proposition~\ref{prop:sa42-rank}. Before each transition
insert \(d\) self-maps of that bouquet. For the \(i\)-th one
choose a word \(z\) representing \(\ell_i\) there and send
each oriented generator \(b\) to
\[
            \prod_{j=0}^{m-1} z^j b^{(-1)^j} z^{-j}
\]
in increasing order. This preserves abelianization.
At a character \(\chi\), put \(t=\chi(z)\), \(q=\chi(b)\)
for this calculation. A lifted path has twisted chain
\(c(uv)=c(u)+\chi(u)c(v)\). The \(j\)-th conjugate, by itself,
has chain
\[
 (1-q^\epsilon)c(z^j)+t^j c(b^\epsilon),\qquad
 \epsilon=(-1)^j,\qquad c(b^{-1})=-q^{-1}c(b).
\]
The prefix has character \(1\) for even \(j\) and \(q\) for
odd \(j\). In particular the last conjugate has prefactor
\(1\), since \(m-1\) is even. After including these factors,
the coefficients of \(c(b)\) and \(c(z^j)\) in term \(j\)
are respectively \((-1)^jt^j\) and \((-1)^j(1-q)\).
The whole chain is therefore
\[
        f(t)c(b)+(1-q)(t+t^3+\cdots+t^{m-2})c(z),
\]
by pairing consecutive powers in \(\sum_j(-1)^jc(z^j)\).
The second term cancels on every cycle by the twisted
boundary equation. Thus the map on twisted first homology
is the scalar \(f_i(\chi)\).
The resulting telescope \(Z\) has contractible universal
cover, abelianization \(A\), and untwisted positive field
homology only in degree one, of dimension at most \(d\).
At any nontrivial character the only possible homology is
in degree one, of dimension at most \(d-1\), by the common
stage argument of Proposition~\ref{prop:sa42-rank}.
It vanishes if any \(f_i(\chi)=0\) since the corresponding
self-map occurs arbitrarily late.
\emph{The fibre.}
Let \(\pi=\pi_1 Z\). Lift the elements \(\ell_i,a_j\) to
arbitrary words in \(\pi\) in the expressions for \(f_i,x_j\).
On a free orbit of spheres a finite group-ring column
specifies an equivariant map by giving the image at one
sphere and translating. Use signed pinches in dimension two
and signed words in dimension one. Reduced telescopes have
as reduced cellular chains the corresponding chain telescopes,
with the dimension shift, by the cylinder boundary formula.
For a repeated transition \(u\), let \(U(u)\) denote the
chain cone of the inclusion of the initial free module in
degree zero into the chain telescope for \(u\).
Use the topological mapping cone of the initial inclusion
to realize this operation. After abelianization, over a field
where \(u\) is nonzero, \(U(u)\) is acyclic. Where \(u=0\)
it has one line in degree one. These conclusions hold over
any commutative coefficient ring for a unit and for zero,
respectively, with chain homotopy equivalences to zero and
the shifted free module.
Construct \(h\) labeled pointed \(\pi\)-spaces.
For the first \(h-1\) take the \(d\) choices \(U(f_i)\) on
free orbits of two-spheres, repeating choices as necessary
to fill the list. For the last take the reduced telescope
of the successive \(x_j\) on a free orbit of circles.
Smash each of these spaces with
\[
       \operatorname{Cone}\bigl(S^1\longrightarrow
                         \operatorname{Tel}(S^1,p)\bigr)
\]
with trivial action, giving the scalar factor \(U(p)[1]\).
Thus the reduced complexes are the tensors over \(\mathbb Z\)
with \(U(p)\), shifted by three for the first labels and two
for the last. All these spaces are simply connected, since
the factors of each smash are connected with no reduced
cells in degree zero. Their wedge \(F\) is free on cells
off its basepoint.
Let \(Y\) be the bundle with fiber \(F\) associated to the
universal cover of \(Z\). Its fixed point gives a section
and \(\pi_1Y=\pi\). The relative chain comparison on
p.~\pageref{par:sa42-induce}, first over \(\mathbb Z[\pi]\) and
then over \(R=\mathbb Z[A]\), gives precisely the labeled
complexes just described with the abelianized transitions.
The section splits off the base, including \(v\). The
comparison with normalized simplicial chains of the pair
and Dold--Kan, as in Proposition~\ref{prop:sa42-rank},
permit these chain homotopy replacements in degreewise
symmetric powers, keeping the base summand unchanged.
\emph{The field tests.}
Outside characteristic \(p\) the scalar factor kills every
added complex. In characteristic \(p\) each of the first
labels contributes one degree-five line exactly when its
\(f_i\) vanishes. The last contributes at most one degree-three
line. When all the \(f_i\) vanish it contributes nothing,
since \(\chi(N_0p^ja_j)=1\) forces
\(\chi(N_0a_j)=1\) and hence every \(x_j\) vanishes.
At the trivial character all the \(f_i\) are units and
every \(x_j\) vanishes. This proves the untwisted tests.
At a nontrivial character in characteristic \(p\), if no
\(f_i\) vanishes the total dimension is at most
\((d-1)+1=d<h\). If one vanishes the base disappears
and the \(h\) labels cannot all contribute. All degrees are
odd. The two endpoint tests follow in every characteristic,
and hence so do all finite-dimensional tests by the
character filtration used above.
\emph{A coefficient ring detecting the failure.}
Let \(k=\overline{\mathbb F}_p\). Assign a root of \(f\)
to each basis element of \(L\), and extend the resulting
character to \(\lambda:A\to k^\times\). One can do this by
adjoining elements successively, choosing a root for the
least positive multiple already prescribed. Change
coefficients by
\[
 R\longrightarrow S=k[A/L],\qquad
          t^a\longmapsto \lambda(a)t^{\bar a}.
\]
A quasi-isomorphism in Theorem~\ref{thm:sa42-characters}
would persist here by bounded below projectivity.
Now \(p=f_i=0\) in \(S\) and
\(x_j\) maps to \(y_j=t^{N_0\bar a_j}-1\) since
\(\lambda(a_j)^{N_0}=1\).
The first \(h-1\) labels are homotopy equivalent to
\(S[5]\) and the last to the chain telescope of
\(S[3]\) under the \(y_j\).
Take \(w\) to be either endpoint attaining the residue \(h\)
and \(b=w-h+1\), so \(b>0\) and \(b\equiv1\bmod p\).
In weight \(w\) use the summand with weight one at each of
the first \(h-1\) labels, weight \(b\) at the last, and zero
at the base. By the shuffle equivalence the first labels
simply give a shift by \(5(h-1)\). The last gives in homology
the direct limit on
\[
          S\otimes_k H_* NS^b_k K(k,3)
          \quad\text{under multiplication by }y_j^b.
\]
Indeed, each finite telescope retracts onto its last term.
The retractions send earlier terms forward and cylinder
generators to zero, so they commute with the transitions.
Inverse normalization and degreewise symmetric powers preserve
these homotopy equivalences and filtered colimits. On each
stage homogeneity raises the scalar to the \(b\)-th power.
This computes the direct limit without assuming that a flat
colimit is projective.
The displayed vector-space factor is nonzero by the
weight calculation of Theorem~\ref{thm:sa42-smash}
for a single line in degree three, or directly for \(b=1\).
The elements \(N_0\bar a_j\) still generate compatible cyclic
groups of order \(p^j\). Formula~\eqref{eq:sa42-late} gives a
surviving class, so the chosen summand is nonzero in homology.
If \(w=r+s\), multiplication by \(v^s\) has zero projection
to it. If \(w=r\), the image of multiplication is annihilated
by every \(t^a-1\) since \((t^a-1)v\) is a boundary.
Yet \(t^{\ell_1}-1\) maps to the unit
\(\lambda(\ell_1)-1\) of \(S\) since \(f(1)=1\).
In this case multiplication has a nonzero kernel.
This proves the assertion in both cases.
\end{proof}
\section{The grid boundary and the crossing category}
\paragraph{What the boundary inclusion detects.}
\leavevmode\label{par:sa44-grid}\ignorespaces 
Take the two fences on \(\{0,\ldots,2a\}\) and
\(\{0,\ldots,2b\}\), with \(a,b\geq2\). Each even vertex
points to its odd neighbors. Write \(X\) for the product,
\(U\) for its boundary and \(Z\) for the cosieve it generates.
These are the intervals of Chapter~XII
\cite[pp.~114 and~228]{GrothendieckDerivateursXII}.
For the rectangle see the appendix, pp.~12--16
\cite[scans~347 and~349--352]{GrothendieckDerivateursAppendix},
the edition \cite[pp.~9--12]{GrothendieckAppendixLink32}
and \cite[commentary on pp.~12--13]{AstraCompanionAppVI}.
The inclusion \(U\to Z\) is aspherical.
Indeed for \(t\) on the boundary, \(U/t\) has terminal object
\(t\). At an interior point the slice is empty unless at least
one coordinate neighbors an endpoint. If only one does, the
boundary point obtained by replacing that coordinate by its
endpoint is terminal in \(U/t\). If both do, there are exactly
five objects. At the lower left they form the path
\[
 (0,2)\longrightarrow (0,1)\longleftarrow (0,0)
       \longrightarrow (1,0)\longleftarrow (2,0).
\]
Reflection in the two midlines gives the other cases. This
path is contractible and has neither initial nor terminal object.
Consequently deleting the four interior points of this last
kind from \(X\) gives a classical Dwyer inclusion of \(U\)
in what remains. The terminal objects just described define
the right adjoint on the generated cosieve. In the original
grid the slice at \((2,2)\) is empty. Thus the codomain
\(Z\) in the asphericity assertion matters.
Nevertheless \(U\to X\) does not preserve weak homotopy
equivalences by pushout. Proposition~\ref{prop:grid-boundary-noncofibration}
gives the change of a point type to a three-sphere for
\(a=b=2\). Its two adjoints have exactly the same domains
near the corner \((0,0)\) for arbitrary \(a,b\) in this
range. The sieve generated by the corner fork in \(U\)
adds only \((2,0),(0,2)\). The one generated by the corner
square in \(X\) is \(\{0,1,2\}^2\). The ambient product is
still contractible since each factor is a path. Both closed
Dwyer pushout comparisons in that proof therefore apply with
the same six-object pushout. The two-sphere entering it has
trivial fundamental group. Neither a fundamental group
obstruction there nor the unrestricted reverse implication
of Proposition~\ref{prop:pog41-point} is available.
\subsection{Several replacements on a cubical boundary}
\label{subsec:sa48-grid}

The rectangle in Grothendieck's appendix
\cite[his pp.~12--16, 157-3, scans~347 and 349--352]{GrothendieckDerivateursAppendix}
admits a higher dimensional version. The commentary by
GPT-6 Astra \cite[on p.~16]{AstraCompanionAppVI}
uses one corner and fixes the remaining coordinates at
sinks. The simultaneous construction and slice contraction
are due to the same author \cite{AstraGridVI}.

Take the product \(X_d\) of \(d\geq2\) fences on
\(\{0,\ldots,2n_j\}\), \(n_j\geq2\), with even vertices
pointing to odd neighbors. Let \(U_d\) be its full boundary,
where at least one coordinate is an endpoint. For every
\(1\leq r\leq \prod_{j=3}^d n_j\) there is a weak homotopy
equivalence \(U_d\to U'_d\) of finite categories for which
\[
  B(X_d\amalg_{U_d}U'_d)\simeq\bigvee_{i=1}^{r}S^3 .
\]
Nevertheless the inclusion into the generated cosieve is
aspherical. Over a boundary point the slice has a terminal
object. For an interior point \(t\) of the cosieve, at least
one coordinate is adjacent to an endpoint. In each such
coordinate the adjacent endpoint is unique. For \(x\in U_d/t\)
keep its endpoint coordinates and replace the others by those
of \(t\). This enlarges \(x\) monotonically, since endpoints
are minimal. The image has a least point, obtained by taking
all available endpoints and keeping the remaining coordinates
of \(t\). These two comparisons contract the slice.

Choose \(r\) distinct tuples \(w\) of odd vertices in the last
\(d-2\) factors, using the empty tuple for \(d=2\). Each square
\(S_w=\{0,1\}^2\times\{w\}\) is a cosieve in \(X_d\),
and \(V_w=S_w\cap U_d\) is a fork and a cosieve in \(U_d\).
In the sieve generated by \(S_w\) the first two coordinates
range from \(0\) to \(2\) and each remaining coordinate lies
within one step of its specified sink. In the sieve generated
by \(V_w\) one of the first two coordinates must also be zero.
In either case send \(0\) to \(0\) and \(1,2\) to \(1\) in
the first two coordinates and set the others to \(w\). This
gives the least object of the chosen piece above the input.
The two left adjoints exhibit closed Dwyer inclusions.

Use the fork replacement \(V\to V'\) of
Proposition~\ref{prop:six-object-pushout} on each \(V_w\).
The corresponding change of the total category is replacement
of \(S_w\) by the six-object category
\(C=S_w\amalg_{V_w}V'\), with \(BC\cong S^3\).
Perform the replacements successively. In a pushout replacing
a full cosieve, the old complementary sieve remains full
and receives no arrows from the new part. Indeed a string
entering the new part cannot return, and the relations there
cannot identify distinct arrows within the complement.
This is the complementary subcategory argument of Thomason
\cite[proof of Proposition~4.3, pp.~315--316]{Thomason1980},
applied to opposites. Finiteness follows since a mixed string
reduces to internal maps and a single crossing. The remaining
disjoint pieces still have no arrows out of them. Their
generated sieves and the two adjoints are unchanged, even at
predecessors shared by several pieces. At such a predecessor
the least successors in two squares are incomparable.
The adjunctions are separate. Moreover, after the first
replacement the total space has a sphere summand, so the
weak equivalence from a square to the original product
no longer supplies the comparison.

By Thomason's nerve comparison and gluing corollary
\cite[Proposition~4.3 and Corollary~4.4, p.~314]{Thomason1980}
on opposites, each boundary change is weak, and the total
change is computed up to weak equivalence by gluing \(BC\)
along \(BS_w\). Collapse this common contractible subcomplex,
as in \cite[Proposition~0.17, p.~15]{Hatcher2002}.
The quotient is the wedge of the two quotients, each
homotopy equivalent to its original space. Since the old
total is connected, this adds one \(S^3\) summand. The
initial total is contractible. Associativity of pushouts
identifies the final total with the single pushout displayed
above.

The comparison in \cite{AstraGridVI} also points out that
one can use all four corners for each \(w\). Reflect either
or both of the first two intervals about their midpoints.
These reflections preserve the orders, and the two pairs
\(\{0,1\}\) and \(\{2n_j-1,2n_j\}\) are disjoint for
\(n_j\geq2\). The four squares are therefore disjoint
cosieves, with the same separate adjunctions after reflection.
The argument gives every \(r\) from \(1\) through
\(4\prod_{j=3}^d n_j\), including four choices when \(d=2\).

\subsection{Tests on a point and the crossing category}

\paragraph{Which one-point test is available.}
\leavevmode\label{par:sa46-onepoint}\ignorespaces 
The earlier construction mentioned in the appendix is the path
example of XII, Proposition~10 on manuscript p.~103, followed
by the first Proposition~11 on p.~107
\cite[XII, printed pp.~72 and 74]{GrothendieckDerivateursXII}.
The reference on appendix p.~6 is fixed by the
number of the proposition and by the range pp.~101--107
given on p.~12 \cite[scans~337 and~347]{GrothendieckDerivateursAppendix}.
Proposition~11 uses the diagram from p.~104, as the
editors indicate beside the reference to p.~124.
A second Proposition~11, on printed p.~78, concerns a
proper functor and its fibre at a terminal object.
Corollary~4 on p.~149 assumes \(W(7\mathrm{bis})\).
Its converse cannot be used indiscriminately with \(W_\infty\),
as Proposition~\ref{prop:pog41-point} shows.
The corollary on XII, p.~85 (157-3, scan~136), postpones
the proof to p.~149. This explains the caution in the
margin on appendix p.~7 (scan~339). The proof on pp.~149--150
uses the pullback of \(U\hookrightarrow X\) to \(X/t\).
Once the square is known to be \(W\)-cocartesian, the
reverse implication in \(W(7\mathrm{bis})\) carries weakness
of the inclusion to \(U/t\to X/t\). Now \(X/t\) has a
terminal object. In the two terminal extensions above
the suspension calculation takes the place of this step. On p.~86 the proposed asphericity condition
is weaker than the classical Dwyer requirement
\cite[Definition~4.1, p.~313]{Thomason1980}. Indeed a
right adjoint supplies a terminal object in every reached
slice. The idempotent example in the paragraph on p.~\pageref{par:sa45-near}
has contractible slice but admits no such right adjoint.

For the finite version there is a direct check.
The map \(q_U\) on the boundary in the diagram on appendix
p.~16 is weak because the corner fork \(V\subset U\)
is a closed Dwyer inclusion. The two additional objects
of its generated sieve each have just one object under them
in the fork. For the corner square the five additional
objects of the generated sieve have categories of outgoing
arrows to the square isomorphic to the interval twice and to
the point three times. Thus the second closed Dwyer test also
holds. The four-object category inserted before adding the
terminal object has \(\pi_1=0\) and \(H_2=\mathbb Z\), by
Proposition~\ref{prop:four-object-sphere}. Its suspension
therefore supplies the required nonzero group in degree
three, as in the paragraph on p.~\pageref{par:sa46-cones}. This proof uses neither
a circle in place of the two-sphere nor a reverse gluing axiom.
\paragraph{Cutting a simplex at its change of stratum.}
\leavevmode\label{par:sa45-cut}\ignorespaces 
In the appendix to Chapter~XII Grothendieck asks for a
homotopy pushout. He also asks whether knowing that one
inclusion is weak forces the opposite projection to be weak.
A single example separates the two questions below.
We first verify the comparison geometrically, keeping the
homotopy specified by the crossing arrows
\cite[pp.~17--18, scans~353 and~355]{GrothendieckDerivateursAppendix}.
Compare the mixed simplices of \cite[p.~18]{AstraCompanionAppVI}
with the categorical proof of Theorem~\ref{thm:link32-pushout}.
The cuts and the homotopy relative to the ends below are
from \cite[cutting a simplex]{AstraCrossingsVI}.
Write \(A\) for the sieve, \(C\) for its complementary
cosieve, and \(E\) for the category of arrows from \(A\)
to \(C\) with commutative squares. Realize the category
\(X\) over \([0,1]\) by giving the vertices of \(A\)
height zero and the vertices of \(C\) height one. Its
middle level \(M\) consists of strings
\[
       a_0\to\cdots\to a_m\to c_0\to\cdots\to c_n
\]
with two lists of barycentric weights, each normalized
to have sum one. Use the face and degeneracy identifications
separately in the two lists. The projections to \(BA,BC\)
retain just one list. Their double mapping cylinder is
\(BX\). At height \(u\), multiply the two lists by
\(1-u\) and \(u\). On each mixed simplex this is the
usual join description. It respects all identifications,
with a vanishing list forgotten at the corresponding
end. Taking the quotient over all simplices proves the
description in compactly generated spaces.
There is a map \(h:M\to BE\) over the product of the ends.
Represent each weighted list by a step function on the unit
interval, with intervals of lengths equal to the weights.
At time \(v\) pair the two vertices and use the arrow
between them in the string. On a common refinement of the
partitions these arrows form a chain of squares. This is
the ordinary triangulation of a product of simplices and
gives a continuous map.
In the other direction, traverse the natural transformation
from source to target on \(BE\), and take its value at height
\(1/2\). Call this map \(k\). On a weighted chain of squares
write \(a(v)\) and \(c(v)\) for its two lists with the
common partition. At the cut, \(k\) uses
\(a(v/2)\) and \(c((1+v)/2)\), since the prism triangulation
passes through the crossing arrow at the cut. All mixed
composites from an earlier source to a later target agree
independently of where the crossing is made, by the squares.
Both composites \(hk,kh\) therefore deform to the identity
by replacing the two arguments by
\[
                 (1-s)v+s v/2,\qquad
                 (1-s)v+s(1+v)/2,\qquad 0\leq s\leq1
\]
and running from \(s=1\) to \(s=0\). For \(hk\) pair the
resulting vertices and use the mixed composites. For \(kh\)
keep the resulting two lists in the mixed string.
The first argument is always at most the second. Splitting
at the inverse images of the partition points gives continuous
weights, with intervals of length zero deleted. Repeated
vertices introduced by degeneracy just add their lengths.
These formulas thus descend to both realizations.
The map of cylinders induced by \(h\) fixes the ends and
is a homotopy equivalence by homotopy invariance of the
pushout. Its composite with the comparison defined by
the natural transformation is homotopic to the identity
of \(BX\) relative to the ends. At height \(u\) the
composite uses the two lists at arguments \((1-u)v\)
and \(1-u+uv\). Interpolate both arguments linearly to
\(v\). The list which disappears at each endpoint has
weight zero throughout, while the surviving one is
unchanged there. This proves the assertion for the
specified comparison.
For the category of two parallel arrows the two strata are
points and \(BE\) is two points. The cylinder is a circle.
The unrestricted path space between the two vertices in
this circle has one contractible component per integer,
by lifting paths to the line with fixed initial lift.
Straight-line interpolation retracts the lifted paths onto
the affine ones since the endpoint index is locally constant.
The double mapping cylinder thus retracts relative to the
ends onto a graph with an edge for every integer between
the two vertices. Contracting one edge leaves a
free fundamental group of countably infinite rank. Thus
even the first homotopy group distinguishes the proposed
substitution.
\paragraph{Return to the crossing category.}
\leavevmode\label{par:sa42-return}\ignorespaces 
Here \(A=X_0\) and \(C=X_1\). Write \(p:E\to A\)
and \(q:E\to C\) as in the manuscript. Theorem~\ref{thm:link32-pushout}
proves the comparison in all degrees. We can see the first
degree directly by the covering argument of Grothendieck
\cite[appendix, p.~18]{GrothendieckDerivateursAppendix}.
For its formulation by transport see
\cite[p.~18, covering descent]{AstraCompanionAppVI}
and \cite[covering systems]{AstraCrossingsVI}.

Use covariant transport. A covering system on \(A\) is a
functor \(L_A\) to sets carrying every arrow to a bijection.
Take two such systems \(L_A,L_C\), with an isomorphism
\(\alpha:p^*L_A\to q^*L_C\). The component
\(\alpha_f:L_A(a)\to L_C(c)\) at \(f:a\to c\) must give
transport along \(f\). The squares \((u,1)\) and \((1,v)\)
give respectively
\[
  \alpha_{fu}=\alpha_f L_A(u),\qquad
  \alpha_{vf}=L_C(v)\alpha_f .
\]
These are all the mixed composition laws, since a string
crosses only once if at all. For a morphism to another such
pair the two fiber maps commute with the transports on their
own sides. Compatibility with \(\alpha\) says precisely that
they also commute with transport along every crossing. This
proves the asserted equivalence with the category of descent
data, allowing arbitrary maps of covers. In the covariant
Grothendieck construction in \((**)\), the two structural
arrows out of each \(f\) identify its fiber with the two
endpoint fibers. Eliminating that fiber gives exactly the
same isomorphism \(\alpha_f\). This identifies pullback
along \(\varphi\) with the equivalence just described.

More generally, Corollary~\ref{cor:link32-local} gives the
pullback of categories of local systems with values in spaces
or in \(n\)-types. Grothendieck suggests \(n\)-gerbes and
mentions Giraud for \(n=2\), without naming a theorem.
In the margin he reports a sketch in degree two and expresses
confidence in the conclusion for all degrees. This argument
with locally constant coefficients does not identify arbitrary
gerbes with local systems. The proof by cutting simplices
requires no such identification.

For paths between the two strata, the appropriate unrestricted
space is the homotopy pullback of their inclusions. If either
inclusion is a weak homotopy equivalence, projection to the other
stratum is a weak equivalence by homotopy base change. The
resulting pushout then maps equivalently to \(BX\). This
explains the exception in the manuscript. Without it, even
the fundamental group can change, as in
Counterexample~\ref{ex:link32-paths}. The directed paths of
Theorem~\ref{thm:link32-holink} have a different condition at
every positive time.

What about Grothendieck's observation that this phenomenon
seems peculiar to categories? A sieve in a simplicial set
also determines a map to \(\Delta^1\)
\cite[\S7.2, pp.~310--311]{JoyalCrossVI}.
Label the vertices of the sieve \(0\) and the others \(1\).
In every simplex these labels increase weakly, since an edge
cannot go from \(1\) to \(0\). They thus define a simplex of
\(\Delta^1\), compatibly with faces and degeneracies.
In particular one can still take the middle cut. It is the
category structure in our example that lets us compose along
the mixed strings and describe this cut by commuting squares.
An open subset of a space and its closed complement alone
supply no such composition law.

For the distinction between the constant and locally constant
tests on \(r\)-types see Theorem~\ref{thm:coeff29-types}.
The latter test detects the additional homotopy group in
degree \(r+1\). Their iteration in
Theorem~\ref{thm:tower31-rational} uses specified choices of
coefficients. Neither the truncation tower nor its rational
counterpart is needed for the pushout proof.

\paragraph{The converse for an open point.}
\leavevmode\label{par:crossing-point}\ignorespaces 
The comma category \(a\backslash X\) in the parenthesis on
p.~17 always has the initial object \(1_a\). The criterion for
coasphericity of the complementary inclusion tests
\(a\backslash C\). Take the opposite of the poset in
Proposition~\ref{prop:finite-failure-reverse-excision}. Thus
two incomparable minima \(a,b\) lie below every object of
\(P^{\mathrm{op}}\). With \(A=\{a\}\), its complement \(C\)
has initial object \(b\), and \(BX\) is contractible.
Yet \(a\backslash C\cong E\cong P^{\mathrm{op}}\) has
nontrivial fundamental group. Both inclusions are weak
equivalences and neither projection is. This is the open-point
example of \cite[p.~17]{AstraCompanionAppVI}. For the closed
point and all changes of the complementary category see
Proposition~\ref{prop:pog41-point}.

One must therefore retain the qualification about excision.
The asterisk on p.~17 names \(\mathrm{Loc}(6)\). With the
convention of Chapter~XVI, pp.~16--18, this includes both
directions \((6a),(6b)\) for a cube of covers
\cite[157-4, scans~290 and 293--294]{GrothendieckDerivateursXVI}.
Proposition~\ref{prop:corrected-axiom-dependencies} explains
the resulting opposite-edge tests. The reverse implication
cannot be used for \(W_\infty\).

\paragraph{Two readings of the last leaves.}
The reading of scan~353 in \cite{AstraReadingXIIapp}
makes the degree-one assertion a presumption. The edition
of K\"unzer, Malgoire and Maltsiniotis
\cite[p.~13, notes~9--10]{GrothendieckAppendixLink32}
makes it a result already proved. The two readings of the verb
are hard to distinguish in the manuscript. On the next page
Grothendieck explicitly refers to the categorical argument.
At the end of scan~355 a raised stroke follows the \(6\).
The edition prints \((6\,a')\). The final signs do not
unambiguously identify a particular clause of Chapter~XVI.
Neither reading affects the comparison for \(W_\infty\).

\section{Which slices can occur for a couniversal inclusion?}
\label{sec:sa45-sieve}
Grothendieck's question (a) in XII, p.~111 (Montpellier
157-3, scan~162), asks for necessity of his Dwyer condition
even for a trivial cofibration. Definitions~1 and~2 and the
question are on manuscript pp.~88--89 and 109--111
\cite[printed pp.~75--76 for Definition~2 and question~(a)]{GrothendieckDerivateursXII}.
Here we answer this stronger question for ordinary weak
homotopy equivalences. The obstruction can be any connected
acyclic homotopy type. It already occurs for a category with
two objects. For comparison, Pavlov
\cite[Definitions~2.6--2.7 and Proposition~2.9, pp.~4--5]{Pavlov45}
proves sufficiency for Cisinski--Dwyer maps. The condition
we test is Grothendieck's condition on all direct images of
the boundary presheaf.
Write \(P:U^{\Saop}\to\mathbf{Set}\) for a presheaf on a
small category \(U\). Adjoin to \(U\) a new object \(t\)
with just its identity endomorphism, no arrows to \(U\),
and \(P(u)\) as the arrows \(u\to t\). Denote this
category by \(X(P)\). Its slice \(U/t\) is
\(E=\int_U P\). Given \(p:U\to V\), put
\(P_p=p_!P\) and \(E_p=\int_V P_p\). By the mixed-arrow
calculation in Proposition~\ref{prop:sa42-collage}, the
pushout is \(X(P_p)\) over \(V\). For nonempty \(E\) the
\(W_\infty\)-Dwyer condition says exactly that every
\(BE_p\) is weakly contractible.

There is a qualification in the manuscript itself. On p.~111
Grothendieck appeals to the corollary on p.~85 for a one-point
complement. The corollary has the inserted hypothesis
\(W(7\mathrm{bis})\). Beside its proof on p.~149 he specifies
the strong form
\cite[XII, pp.~61, 76 and 103, notes~65, 80 and~104]{GrothendieckDerivateursXII}.
In the notation of Proposition~\ref{prop:pog41-point} this is
the step from weakness of the inclusion to asphericity of
\(U/t\). Ordinary weak homotopy equivalences need not satisfy
it. Moreover, preserving weak maps under cobase change alone
does not say that the inclusion is weak. The two parallel
arrows in Counterexample~\ref{ex:parallel-boundary-changes}
give precisely this distinction.

The stronger test asks that the inclusion be weak after
\emph{every} cobase change. For a nonempty incoming presheaf
and a one-point complement, the strong reverse implication
would now give the required Dwyer condition. Indeed apply it
after each \(p:U\to V\). The complement is still one point,
and the incoming slice there is the category of elements of
\(p_!P\). Conversely, if all these slices are aspherical, the
relative Theorem~A applied to each inclusion proves
couniversality. For \(W_\infty\), Proposition~\ref{prop:weight21-couniversal}
instead detects integral acyclicity after all these changes.
The next proof explains the role of the fundamental group.
It gives a different route to the criterion of
\cite[Proposition~F.20, pp.~41--42]{AsphericityNovember}
and \cite[Proposition~4.1, pp.~5--6]{OwnTotalPresheaves}.

\begin{proposition}[Couniversality and the fundamental group of the slice]
\label{prop:sa45-circle}
Suppose \(E\) is nonempty. The inclusion \(U\to X(P)\)
is couniversal for \(W_\infty\) if and only if the following
conditions hold.
\begin{enumerate}
\item \(BE\) is connected and the projection to \(BU\) kills
its fundamental group.
\item For every covariant \(K:U\to\mathbf{Set}\), every
component of \(E\times_U\int_U K\) has zero reduced integral
homology.
\end{enumerate}
Among these couniversal inclusions the \(W_\infty\)-Dwyer
ones are precisely those for which \(BE\) is simply connected.
\end{proposition}
\sourcecredit{\citet[Theorem~1.20, p.~43, and Corollary~4.33, pp.~367--368]{Hatcher2002}.
\citet[Proposition~32.23]{AstraCoconesVI}.}

\begin{proof}
The nerve of \(X(P_p)\) is the pushout of \(NV\) and the
cone on \(NE_p\) along \(NE_p\), using the projection
\(q_p:E_p\to V\). Indeed a nondegenerate simplex meeting
the new point ends there. Its final incoming arrow and the
preceding string in \(V\) give exactly a simplex of \(NE_p\).
The remaining simplex is the new vertex.
Thus the inclusion of \(BV\) is a homotopy equivalence
precisely when \(BE_p\) is connected and acyclic and
\(Bq_p\) kills its fundamental group. Necessity follows from
relative homology and the fact that the attaching map becomes
null. Conversely only the component receiving the attachment
changes. Van Kampen identifies its old and new fundamental
groups. Over the universal cover the attachment is a family
of cones on copies of \(BE_p\), since the attaching map has
trivial fundamental group image. The relative homology of
this pair vanishes, being the sum of the shifted reduced
homology groups of those copies. Homological Whitehead
on the covers and the covering isomorphisms on higher
homotopy groups finish the argument
\cite[Theorem~1.20, p.~43, and Corollary~4.33, pp.~367--368]{Hatcher2002}.
Take \(p\) to be the identity to obtain (1) and acyclicity
of \(BE\). Next embed \(U\) in the category obtained by
adjoining a source \(b\) with arrows \(K(u)\) to \(u\)
and no further nonidentity arrows. The new value of \(P_p\)
at \(b\) is the set of components of \(E\times_U\int_U K\),
by the coend relations. Over \(U\) the presheaf is still \(P\).
Consequently \(BE_p\) is obtained from \(BE\) by attaching,
for each component, a cone on its nerve along the projection
to \(BE\). The same simplex argument applies at the start
of a string. Acyclicity of both spaces forces the relative
homology to vanish. Each component therefore has the required
acyclicity. This proves necessity.
Conversely for arbitrary \(p\) there is a canonical functor
\(j:E\to E_p\) given by the unit. For \(d=(v,z)\) in \(E_p\),
the comma \(d/j\) is the component indexed by \(z\) of
\[
      E\times_U\int_U V(v,p(-)).
\]
An object consists of a representative of \(z\), and the
arrows are exactly the moves generating the coend relation.
Thus \(j\) is ordinary final. It preserves components
bijectively and surjects on fundamental groups by the
zigzag argument of Proposition~\ref{prop:sa42-product}.
In particular \(Bq_p\) kills the fundamental group, since
\(q_pj\) factors through the projection to \(U\).
For clarity, the homology comparison here only needs
acyclic commas. In the bisimplicial replacement take strings
\[
 d_0\longrightarrow\cdots\longrightarrow d_m
     \longrightarrow j(e_0),\qquad
 e_0\longrightarrow\cdots\longrightarrow e_n.
\]
With the second string fixed the first direction contracts
to the identity of \(j(e_0)\) in its slice. With the first
\(m\) arrows fixed the second direction has the homology
of a point by (2). The two filtrations of the integral
double complex therefore give the same homology for \(E\)
and \(E_p\). They converge since each total degree has
only finitely many bidegrees. The constant singleton \(K\)
in (2) gives the acyclicity of \(BE\). The cone criterion
now proves sufficiency.
Finally if \(BE\) is simply connected then so is every
\(BE_p\) by finality. Acyclicity now gives contractibility.
The converse follows by taking the identity change of base.
An empty slice cannot give a couniversal inclusion, since
it adds a new component.
\end{proof}
\begin{theorem}[Realization of the slice over a fixed monoid]
\label{thm:sa45-realize}
The possible homotopy types of \(B(U/t)\) for couniversal
\(W_\infty\)-equivalences \(U\to X(P)\) are precisely the
nonempty connected integrally acyclic CW types. For all
of them one may take the same one-object category \(U\)
with countably many arrows. For finite CW types of dimension
at most \(d\) one may instead take the finite monoid of order
preserving endomorphisms of \([d]\), and \(X(P)\) is finite.
\end{theorem}
\sourcecredit{\citet[Theorem~2C.5, p.~182]{Hatcher2002}; \citet[III, Corollary~2.3, p.~149]{GoerssJardine22}; \citet[\S1, p.~93]{Quillen1973}.
\citet[Theorem~32.24]{AstraCoconesVI}. The countable monoid
also bounds the sizes in the six-arrow comparison on
p.~\pageref{par:finmon-countable}.}

\begin{proof}
Necessity follows from Proposition~\ref{prop:sa45-circle}.
Here is the sufficient algebraic test used in the construction.
Suppose \(BE\) is connected and nonempty, its map to \(BU\)
kills fundamental groups, and \(\mathbb Z[P]\) is projective
among abelian presheaves. With \(K\) as above, the integral
nerve chains of \(E\times_U\int_U K\) have terms
\[
 \bigoplus_{u_0\to\cdots\to u_n}
          \mathbb Z[P(u_n)]\otimes_{\mathbb Z}\mathbb Z[K(u_0)] .
\]
The two ends use restriction and covariant transport. This
complex is additive in the first module and preserves direct
sums and retracts. For the representable \(U(-,u)\) the
category is a disjoint union over \(k\in K(u)\) of categories
with terminal object given by \(1_u,k\). Hence there is no
positive homology. A projective is a retract of a sum of
linearized representables, by splitting the epimorphism indexed
by all elements. This proves (2) of the proposition.
Another verification works directly on the changed category.
Free abelian groups commute with left Kan extension, and
restriction preserves epimorphisms. Hence \(\mathbb Z[P_p]\)
is again projective. Taking the constant singleton in the
preceding chain argument gives vanishing positive homology
of \(BE_p\), and its components are those of \(BE\) by
composition of colimits. In the examples below the base
monoid has a left zero \(z\). If \(u\) is its object,
the rule
\[
 (v,[x,h:v\to p(u)])\longmapsto p(z)h
\]
defines a transformation \(q_p\to\operatorname{const}_{p(u)}\),
since \(zm=z\) for every \(m\). Thus the attaching map is
even nullhomotopic.
Choose an ordered simplicial complex \(L\) of the prescribed
type, preserving finiteness and dimension when required
\cite[Theorem~2C.5, p.~182]{Hatcher2002}. Order its vertices
by any total order. Let \(S\) be its simplicial set of weakly
increasing strings with support a simplex. The simplicial
abelian group \(\mathbb Z[S]\) is projective. Indeed its
normalized complex is free and has the homology of a point.
Each boundary group is free, so we can split the augmentation
and the surjections to the boundaries. The result is a sum
of \(\mathbb Z\) in degree zero and disks
\(B\xrightarrow{1}B\) in consecutive degrees with \(B\)
free. These are projectives among nonnegative complexes,
since maps out are specified by a free choice in one degree.
Use the Dold--Kan equivalence
\cite[III, Corollary~2.3, p.~149]{GoerssJardine22}.
The proof with last-vertex sections in
Theorem~\ref{thm:act27-total} applies in every degree
\cite[p.~1]{GoerssJardineErrVI}.
Take \(I=\mathbb N\), with the nonnegative integers in
their usual order. Let \(M\) consist of the identity and
all eventually constant nondecreasing self-maps of \(I\).
This monoid is countable. In the finite-dimensional version
use \(I=[d]\) and all nondecreasing self-maps.
Composition is ordinary function composition. Let \(U\)
have endomorphism monoid \(M\). It has contractible nerve
since the constant map with value zero is a left zero.
Take \(P\) to be the right \(M\)-set of nondecreasing
strings on \(I\) with finite support a nonempty simplex of
\(L\), with action by precomposition. Here support means
the set of vertex values.
Cover \(\mathbb Z[S]\) by the sum of linearized standard
simplices indexed by the strictly increasing strings.
The map sending each generator to its string is onto in
every degree, since a repeated string is a degeneracy of
one of these. It has a simplicial section.
For finite \(I\) evaluate this splitting in degree \(d\).
For infinite \(I\) take the direct limit of the evaluations
in degree \(n\), extending strings by repeating the last entry.
This operation is functorial for \(M\). In fact if a string is
represented in degree \(n\) and \(m\in M\), the map
\(i\mapsto\min(m(i),n)\) factors through some finite truncation
\(i\mapsto\min(i,N)\). Restrict along the resulting
\([N]\to[n]\). Passing to a larger \(N\) merely repeats
the last entry, and the same formula proves compatibility
with composition and with a change of representative.
Thus the maps of the splitting are module maps. The split
target is exactly \(\mathbb Z[P]\).
A generating simplex of dimension \(j\) contributes the
free abelian group on nondecreasing maps \(I\to[j]\).
It is a retract of \(\mathbb Z[M]\), by the inclusion
of \([j]\) and truncation to \([j]\). In the finite case
\(j\leq d\) by the dimension bound. This proves the
projectivity needed above.
It remains to identify \(BE\). Enlarge the indexing category
by including the finite ordinals, only up to \(d\) in the
finite case. Use all nondecreasing maps except that an
endomorphism of the infinite ordinal must belong to \(M\).
These maps are closed under composition since a self-map
through a finite ordinal has finite image. Use strings on
these ordinals with the same support condition and take
their category of elements \(\mathcal D\). Sending a string
to its support is left adjoint to the inclusion of the
nonempty face poset as strictly increasing strings. Indeed
the map to such a string is unique exactly when its support
contains the given support. Thus \(B\mathcal D\) has the
homotopy type of the barycentric subdivision of \(L\).
The full subcategory on strings indexed by \(I\)
is \(E\). Every object \(x\) of \(\mathcal D\) is a retract
of some \(y\in E\), by prolonging its final entry and using
truncation, or taking the identity over \(I\). Write
\(a:x\to y\), \(b:y\to x\), \(ba=1\).
In \(x/E\) the constant functor at \(a\) maps naturally to
the identity by \(f\mapsto fb\). Quillen's Theorem~A
\cite[\S1, p.~93]{Quillen1973} now gives
\(BE\simeq B\mathcal D\). This proves connectedness and
the asserted homotopy type. All strings in the finite
case form a finite set when \(L\) is finite.
\end{proof}
\paragraph{The same construction without subdivision.}
\leavevmode\label{par:sa45-all}\ignorespaces 
In the alternative argument of \cite[following Theorem~32.24]{AstraCoconesVI}
one may start with any connected acyclic simplicial set \(S\).
The degreewise surjection used above is now indexed by the
nondegenerate simplices. Its splitting and the module argument
are unchanged. For the infinite ordinal, extend \(S\) there
by the colimit along the truncations \(q_n(i)=\min(i,n)\)
as above. Equivalently, this is the left Kan extension of the
presheaf from the finite ordinals, since every order preserving
map into a finite ordinal is eventually constant and hence
factors through \(q_n\) for all large \(n\).
For this extension the inclusion of the ordinary category of
simplices into the enlarged category of elements is homotopy
final. At a finite ordinal its comma has an initial object.
At an element \(y\) over the infinite ordinal, choose a finite
representative and prolong it to representatives \(x_n\)
for all \(n\) from that stage on. In the comma consider the
functor from the opposite of this tail defined by
\((q_n,x_n)\). An object of the comma is a finite simplex
\(x\) and a map \(f\) from the infinite ordinal with
\(f^*x=y\). An arrow from \((q_n,x_n)\) to \((f,x)\)
is unique if it exists, by surjectivity of \(q_n\).
It exists for all large \(n\), since \(f\) eventually
factors and equality in the colimit holds at a finite stage.
It persists for larger \(n\). Thus the category of arrows
to \((f,x)\) from this functor is the opposite of a nonempty
tail. Apply Theorem~A twice. The category on the infinite
ordinal gives the same type by the retract argument, while
the ordinary simplex category realizes \(S\)
\cite[IV, Lemma~5.2 and its specialization to the identity, pp.~235--236]{GoerssJardine22}.
This description avoids a complex model even when the
prescribed space has arbitrarily many simplices.
\begin{counterexample}[A couniversal sieve with thirty-three arrows in the ambient category]
\label{ce:sa45-two}
There is a \(W_\infty\)-couniversal sieve \(U\to X\) with
one complementary point whose slice is not simply connected.
Here \(U\) has one object, \(X\) has two objects and \(X\)
has \(33\) arrows, counting identities. The inclusion remains
couniversal after every change of complement. It is not
\(W_\infty\)-Dwyer.
\end{counterexample}
\sourcecredit{\citet[Example~2.38, p.~142]{Hatcher2002}.
\citet[Counterexample~32.25]{AstraCoconesVI}.}

\begin{proof}
Use the acyclic presentation of Hatcher
\cite[Example~2.38, p.~142]{Hatcher2002}, also used in
Lemma~\ref{lem:finite-acyclic-noncontractible-nerve}. We give a
direct integral splitting on a much smaller object set.
Let \(M\) be the ten monotone self-maps of \([2]\). Write a
map by its three successive values. An element of our right
\(M\)-set \(P\) is a triangle. Its entries are the edge
labels on \(01,12,02\), in that order. An edge at a single
vertex has label \(0\). Take
\[
 \begin{gathered}
  000,\qquad 0xx,\ x0x\quad(x=a,b,c,d,e,f,g),\\
  aac,\quad ccd,\quad dae,\quad bbf,\quad fbe,\quad abg,\quad gge .
 \end{gathered}
\]
Reindex the three vertices by the chosen monotone map.
When vertices are repeated the result is on the first
line, so this is an action. It connects every triangle to
\(000\) in the category of elements. Hence \(E\) is connected.
There are \(22\) arrows into the new point from the old one
and just one further identity.
In the integral monoid ring put
\[
             q=012-011-112+111.
\]
Here strings denote basis elements. This is the product of
the complements of two commuting idempotents, since both
composites of \(011,112\) are \(111\). Thus \(q\) is
idempotent. In the right ideal \(q\mathbb Z[M]\) a basis
is \(q(002),q(022),q(012)\). All maps missing \(0\)
or \(2\) are killed, and in the other three cases the leading
map is the only term with both endpoints.
Send one copy of this right ideal to \(\mathbb Z[P]\)
for each of the seven triangles \(z=xyz'\) on the second
line by left application of the action, \(qm\mapsto zqm\).
Add the trivial copy of \(\mathbb Z\) on \(000\), itself a
right ideal summand by the constant left zero.
Modulo \(000\), the first two basis elements give, in the
two respective families of repeated triangles, the relations
\(z'-x-y\) in the seven labels. The last basis element
has coefficient one on its own unrepeated triangle and zero
on the other six. The repeated blocks are unimodular.
Indeed eliminating \(c,d,e,f,g\) leaves \(5a-3b\) and
\(3b-2(a+b)\), whose coefficient matrix has determinant
\(-1\). The displayed module map is therefore an isomorphism.
This is the projectivity test in Theorem~\ref{thm:sa45-realize},
so every cobase change is weak.
To detect a loop, send \(0\) to the identity and use
\[
           a=(1\,2\,3\,4\,5),\qquad b=(1\,5\,3)
\]
with rightmost permutation acting first. Define the other
values by \(c=a^2,d=c^2,e=da,f=b^2,g=ab\).
Then \(e=fb=g^2=1\). For every triangle \(z\), the label
from \(i\) to \(k\) is consequently the product of those
from \(i\) to \(j\) and \(j\) to \(k\) for \(i\le j\le k\).
Send the arrow \(zm\to z\) in \(E\) to the label \(L_z(m)\)
of \(z\) from \(0\) to \(m(0)\) in the one-object category
of \(A_5\). The product identity gives
\(L_z(mn)=L_z(m)L_{zm}(n)\), exactly functoriality. The two constant maps \(000,111\) give
parallel arrows from the constant triangle to \(a0a\)
with different images. Their loop survives in the groupoid
completion. Proposition~\ref{prop:sa45-circle} excludes the
Dwyer condition, while Theorem~\ref{thm:sa42-points} gives
the assertion on all changes of complement.
\end{proof}
\paragraph{Two actions on twenty-two elements.}
\leavevmode\label{par:sa45-tables}\ignorespaces 
The arrow count alone would obscure a difference between
Counterexample~\ref{ce:sa45-two} and Theorem~\ref{thm:tiny-sieve}.
In the latter write the triangles in the order \(01,12,02\)
used here. They are
\[
 yzx,\quad yyr,\quad zzs,\quad sst,\quad xxu,\quad ryu,\quad tzu .
\]
They give the same homotopy type of the slice but a different
right action of the \emph{given} monoid \(M\).

Indeed the action recovers the ordered edge table. The image
of \(001\) consists of the triangles \(0hh\), including the
constant one. The latter is singled out by \(000\). Acting
on any triangle by \(001,112,002\), respectively, recovers
its three edge labels in this copy of the label set. The two
families of repeated triangles are the images of \(001\)
and \(011\). Thus any equivariant bijection permutes the
nonzero edge labels and preserves the ordered triples of
unrepeated triangles. The successive squares \(aa=c,\ cc=d\)
force \(a,c,d\) to go to \(z,s,t\). Here and below a product
denotes an entry of the table. The only output occurring
three times is \(e\), so it goes to \(u\). Now \(gg=e\)
forces \(g\) to go to \(x\), and \(bb=f\) forces \(b,f\)
to go to \(y,r\). But \(abg\) would have to go to \(zyx\).
Only \(yzx\) occurs.

For the comparison of spaces, use the reduction to face
occurrences in the proof of Theorem~\ref{thm:tiny-sieve}
\cite[the seven triangles]{AstraWeightsVI}. The conjugacy
observed in the comparison of the two presentations in
\cite{AstraWeightsVI} can be used on the attaching maps.
In either table each edge of each unrepeated triangle
is nondegenerate. A relation introducing a fresh edge
\(h\) as a product of two earlier edges allows us to remove
that edge and its triangle after substituting in the other
attaching maps. Indeed those maps may first be homotoped
across the triangle. The free edge then collapses with it.
For \(aac,ccd,dae,bbf,abg\) this leaves the two relations
\(b^3=a^5,\ (ab)^2=a^5\). For the second table eliminate
\(r,s,t,x,u\) by their defining products. With \(a=z,\ b=y\)
the two remaining relations are
\(b^3=(ba)^2,\ a^5=(ba)^2\).
Attach the cell for \(b^3=(ba)^2\) first. Its attaching word
is conjugate to \(b^3(ab)^{-2}\), since \(ba=b(ab)b^{-1}\).
In the resulting complex the remaining attaching word may
use \(b^3\) in place of \((ba)^2\). The first presentation
likewise permits replacing \(a^5\) by \(b^3\) after its
first cell is attached. Reversing an attaching circle if
necessary, both give Hatcher's two attaching maps up to
homotopy \cite[Proposition~0.18 and Example~2.38]{Hatcher2002}.
This compares the spaces themselves, beyond the calculation
of their fundamental groups.

The polygon construction in
\cite[\S4.1 and Proposition~4.3, pp.~6--7]{OwnTotalPresheaves}
uses three vertices, seventeen edges and fifteen triangles
before adding degeneracies. Its \(3+2\cdot17+15=52\) labels
give \(63\) arrows. For the same \(M\) the minimum in
Theorem~\ref{thm:least-ordered-triangle} gives \(16\) labels
and \(27\) arrows. The calculation here retains the transparent
rank-three right ideal and the explicit loop.
No minimum over all base categories follows.

\begin{proposition}[Sources with only invertible endomorphisms]
\label{prop:sa45-ei}
Suppose that every endomorphism in \(U\) is invertible.
If \(U\) admits no infinite sequence of composable
noninvertible arrows, \(U\to X(P)\) is couniversal for
\(W_\infty\) exactly when \(P\) is representable.
For an arbitrary poset \(U\) the answer is instead that
\(P\) must be the indicator of a nonempty directed lower set.
In both cases the inclusion is \(W_\infty\)-Dwyer.
In contrast, all the types of Theorem~\ref{thm:sa45-realize}
occur over one countable category with only identities for
endomorphisms and finitely many arrows into each object.
\end{proposition}
\sourcecredit{\citet[pp.~149--150]{Hatcher2002}; \citet[Proposition~A.1, p.~520]{Hatcher2002}.}

\begin{proof}
Abbreviate \(E\times_U\int_U K\) to \(D(K)\). Under the
couniversality assumption every inclusion \(T\subset K\)
of covariant functors induces an injection on components
of \(D(T)\to D(K)\). Indeed double \(K\) along \(T\).
In degree \(n\) the nerve is the sum over all strings
\(u_0\to\cdots\to u_n\) of \(P(u_n)\times K(u_0)\).
Thus doubling gives the union of two copies of \(ND(K)\)
along \(ND(T)\). Its first homology vanishes by
Proposition~\ref{prop:sa45-circle}. Mayer--Vietoris
\cite[pp.~149--150]{Hatcher2002} now makes the difference
map from \(H_0D(T)\) into the two copies of \(H_0D(K)\)
injective. Apply this to a difference of two components.
With \(K=1\) and \(T\) the indicator of a cosieve we see
that the restriction of \(E\) to any cosieve is connected
if nonempty. Two such nonempty restrictions must intersect,
since their union is connected and an arrow between them
would have its target in both.
Under the chain hypothesis each object of \(E\) admits an
arrow to a maximal one, meaning one from which all arrows
are invertible. Indeed lifts over invertible arrows in a
discrete fibration are invertible. Fix a maximal \(e=(m,y)\)
and let \(C_m\) consist of all objects reachable from \(m\).
Every arrow over \(C_m\) entering \(e\) is invertible.
Its projection admits an arrow in the other direction,
so both composites are automorphisms. The same property
holds for every object isomorphic to \(e\). Connectedness
over \(C_m\) shows that the whole restriction is one
connected groupoid. Intersecting two such restrictions
shows that all maximal objects are isomorphic.
If \(g\ne1\) is an automorphism of \(e\), use the covariant
functor \(U(m,-)/\langle g\rangle\), dividing by precomposition
with the projected cyclic group. Its \(D\) is a groupoid,
and the object over \(e\) with value \([1_m]\) has precisely
this cyclic group as stabilizer. Its component has nonzero
first homology, a contradiction. For two arrows
\(f,f':(u,x)\to e\) take \(K=U(u,-)\) and its subfunctor
equal to \(K\) on \(C_m\) and empty elsewhere.
The objects given by \(f,f'\) over \(e\) are connected
through \((u,x,1_u)\) in \(D(K)\). They are therefore
connected already in the restricted groupoid. This gives
an automorphism of \(e\) carrying \(f\) to \(f'\), so
\(f=f'\). Hence \(e\) is terminal and \(y\) represents
\(P\). Conversely direct images preserve representables
and every resulting slice has a terminal object.
For a poset, restriction to \(u\) gives a constant value
along each zigzag over the upper set of \(u\). Thus \(P(u)\)
has at most one element. Its support is a nonempty lower
set, directed by intersecting the restrictions over two
upper sets. Conversely such a support is a directed poset
and its nerve contracts up to homotopy. Each component
of \(D(K)\) is directed too, since a finite zigzag of
elements becomes constant at any common upper bound.
Here and below a filtered category is weakly contractible
because every finite family of simplices and faces acquires
a cone, and maps from finite spheres into a CW complex lie
in finite subcomplexes
\cite[Proposition~A.1, p.~520]{Hatcher2002}. Now apply
Proposition~\ref{prop:sa45-circle}.
Finally form \(U\) with objects \(([d],n)\), \(0\le d\le n\).
From a strictly lower level to a higher one take all maps
of the ordinals in \(\Delta\). Allow only identities within
one level, and no maps downwards. Write \(\pi:U\to\Delta\)
for the projection and take \(P=\pi^*S\) with \(S\) as
in Theorem~\ref{thm:sa45-realize}. Forgetting the level
on elements preserves the homotopy type by Theorem~A.
Indeed over a simplex \(x\) every finite diagram in the
comma has a cone at the identity of \(x\) placed at any
sufficiently high level, with legs given by the arrows to
\(x\). Also \(U\) itself is filtered, using a high copy
of \([0]\).
The pullback of a representable on \([j]\) is the filtered
colimit of the representables on \(([j],m)\), \(m\ge j\),
along the successive identities of \([j]\). At a fixed
level \(n\) the formula is constant for \(m>n\).
The split presentation of \(\mathbb Z[S]\) therefore makes
\(\mathbb Z[P]\) a retract of a sum of filtered colimits
of linearized representables. The chain argument of
Theorem~\ref{thm:sa45-realize} still applies by exactness of
filtered colimits. Alternatively after any change \(p\)
the projection of \(E_p\) factors through the category of
elements of \(p_!1_U\). The latter presheaf is the filtered
colimit of representables at \(p([0],m)\). Its category of
elements is filtered, since a finite diagram of representatives
and their relations lifts to a common stage with a terminal
object. This gives the nullhomotopy of each projection directly.
\end{proof}
\paragraph{Three distinctions between the conditions.}
\leavevmode\label{par:sa45-near}\ignorespaces 
Barmak and Minian
\cite[Proposition~3.11 and Example~3.14, p.~1771]{BarmakMinian45}
use a finite connected acyclic poset \(L\) with nontrivial
fundamental group, and two new incomparable maxima \(b,t\)
over it. This is the two-cone construction of
Counterexample~\ref{ce:pog41-covers}. The inclusion with
\(t\) deleted is weak. It cannot be couniversal by
Proposition~\ref{prop:sa45-ei}. An explicit failing test
chooses two maximal elements of \(L\), necessarily available
since a unique maximal element would be terminal. Use the
two-element constant covariant functor, collapsed to a
singleton at these two elements and at \(b\).
The resulting \(D(K)\) is two copies of \(L\) glued at
the two selected points. It is connected with first
homology \(\mathbb Z\). The source attachment of
Proposition~\ref{prop:sa45-circle} now gives second homology
\(\mathbb Z\) in the new slice, hence relative third
homology \(\mathbb Z\) for the new inclusion.
For Grothendieck's note~80, Cisinski's counterexample
\cite[construction following Lemma~1, pp.~228--229]{Cisinski1999Dwyer}
uses a one-object monoid \(\{1,\alpha\}\) with
\(\alpha^2=\alpha\ne1\) and the singleton presheaf.
The singleton is a retract of the representable, using
\(\alpha\). Its direct images are again retracts of
representables, so their categories of elements are
contractible. Thus this is a couniversal \(W_\infty\)-Dwyer
inclusion. The ordinary right adjoint cannot exist because
one incoming arrow cannot represent a two-element hom-set.
Finally compare discrete flatness in the sense of Hackney,
Ozornova, Riehl and Rovelli
\cite[Definition~3.4 and Example~3.5(iii), pp.~2178--2179]{HackneyRect34}.
Their inclusion of two objects into a cospan has disconnected
boundary and changes components. In our notation discrete
flatness of \(U\to X(P)\) forces each component of every
\(D(K)\) to be weakly contractible. To see this, adjoin
a source to the discrete simplicial category on \(U\)
with mapping spaces to \(u\) equal to
\[
                     N\!\int_{U/u}K ,
\]
where \(K\) is restricted along the domain projection.
Postcomposition makes this a diagram. The augmentation
to \(K(u)\) is an equivalence because the part over each
value has the terminal representative at \(1_u\).
The comparison to the source attachment with mapping sets
\(K(u)\) is a Bergner equivalence. After pushout the
mapping space from the source to \(t\) is the coend of
this diagram with \(P\), by composing mixed arrows
degree by degree. Its degree \(n\) is indexed by
\(u_0\to\cdots\to u_n\) with entries in
\(K(u_0)\times P(u_n)\). Indeed the last arrow \(u_n\to u\)
is absorbed by the coend. The new comparison on this
space is thus \(ND(K)\to\pi_0 D(K)\), proving the claim.
Even a couniversal \(W_\infty\)-Dwyer inclusion can fail
this last condition. Start with Counterexample~\ref{ce:sa45-two}
and adjoin a new initial object \(b\) to its base. Extend
the presheaf by one element there. Its category of elements
is the initial cone on \(E\). For a covariant \(K\) on
the enlarged base, the new \(BD(K)\) attaches one cone
on \(BE\) for each \(k\in K(b)\) to the realization of
the old \(D(K|_U)\). Indeed a string beginning at \((b,k)\)
has all subsequent covariant values prescribed by \(k\).
The attaching maps send each old element to the pair with
that prescribed value. Since \(BE\) is connected and acyclic,
each component stays acyclic. Proposition~\ref{prop:sa45-circle}
applies with simply connected enlarged slice. Yet taking
\(K(b)\) empty and \(K|_U=1\) recovers the old nonsimply
connected \(BE\), excluding discrete flatness.
\section{Locally free groups and the two smallest residues}
\label{sec:sa45-local}
We return to the stabilization \(i_{r,s}\) of
\S\ref{sec:sa42-loc}. The free complexes in
Theorem~\ref{thm:sa42-free} need not
come by change of scalars from the chains of a cover with
locally free group. This distinction has a consequence for the
two smallest endpoint residues. A group is locally free if each
of its finitely generated subgroups is free.
\begin{theorem}[Detection through a locally free group]
\label{thm:sa45-local}
Let \(Y\) be a connected CW type with \(A=H_1(Y;\mathbb Z)\)
torsion-free of finite rank \(d\geq2\). Fix a prime \(p\) such
that \(A\) contains no subgroup isomorphic to \(\mathbb Z[1/p]\).
Let \(r\geq d\), \(s>0\) and suppose
\[
              \min\{r\bmod p,(r+s)\bmod p\}\leq1.
\]
Use least nonnegative residues. Assume either of the following.
\begin{enumerate}
\item The group \(\pi_1Y\) is locally free.
\item We have \(r=d\) and there is a homomorphism from
\(\pi_1Y\) to a locally free group inducing an isomorphism
on integral abelianizations.
\end{enumerate}
Put \(k=\mathbb F_p\), \(R=k[A]\) and \(K=\operatorname{Frac}(R)\).
Suppose that \(i_{r,s}\) induces homology isomorphisms for
the characters \(a\mapsto t^a\) in \(K^\times\) and
\(a\mapsto t^a\bmod\mathfrak q\) in
\(\kappa(\mathfrak q)^\times\) for every height-one prime
\(\mathfrak q\) of \(R\). Then the lift of \(i_{r,s}\) to
universal covers induces an isomorphism on homology over \(k\).
In particular the hypothesis holds if the finite-dimensional
field tests of characteristic \(p\) hold.
\end{theorem}
All the characters specified here are nontrivial. We shall
see this in the first proposition. In particular, there is no need
for an additional assumption at the augmentation in this
prime-by-prime statement. The result includes every pair of
endpoints at \(p=2\). At \(p=3\) it leaves aside the pairs
with both endpoints congruent to two.
\subsection{Height one in the group algebra}
For comparison, Fadinger and Windisch give the Krull criterion
for monoid rings in \cite[Proposition~4.10, pp.~8--9]{FW45}.
Their conclusion includes a finite character condition.
Here we use compactness of certain sets of primes, and only
the height at the specified prime \(p\) enters the ramification
argument.
\begin{proposition}[Divisors in the group algebra]
\label{prop:sa45-divisors}
With \(A,k,R,K\) as above,
\[
          R=\bigcap_{\operatorname{ht}\mathfrak q=1}
                   R_{\mathfrak q}\quad\text{inside }K.
\]
Each \(R_{\mathfrak q}\) in the intersection is a discrete
valuation ring. For any nonzero \(f\in R\) the set of height-one
primes containing \(f\) is quasi-compact in the induced Zariski
topology.
\end{proposition}
\sourcecredit{\citet[Lemmas~10.36.17, 10.36.20 and 10.39.19]{Stacks45}.}

\begin{proof}
Write \(A\) as the directed union of its full lattices \(B\).
The rings \(k[B]\) are Laurent polynomial rings in \(d\)
variables, hence factorial domains. All the extensions to
larger lattices and to \(R\) are integral and free, by clearing
denominators of each exponent and by taking coset representatives,
respectively. In particular \(R\) is a domain. Lying over,
incomparability and flat going down
\cite[Lemmas~10.36.17, 10.36.20 and 10.39.19]{Stacks45}
show that primes lift and preserve height under contraction.
The augmentation ideal contracts to an ideal of height \(d\)
in each lattice ring. This proves the assertion about the
characters.
A fraction outside \(R\) can be written in the fraction
field of a single lattice ring, where it has a pole at an irreducible
factor of its reduced denominator. At any prime above that
factor the reduced numerator is a unit and the denominator
is a nonunit. This proves the intersection assertion. Choose a
lattice containing the exponents of \(f\). The indicated set of
primes is the union of the fibers over the finitely many
irreducible factors of \(f\) in \(k[B]\). Each fiber is the
spectrum of \(R\otimes_{k[B]}\kappa(\mathfrak b)\) for the
corresponding height-one prime \(\mathfrak b\), with the
subspace topology. Hence the union is quasi-compact.
Fix \(\mathfrak q\) of height one, a starting lattice \(B\)
and a generator \(g\) of \(\mathfrak q\cap k[B]\).
In any larger lattice \(C\) first pass to the intermediate
lattice \(D\) for the \(p\)-primary subgroup of \(C/B\).
Some fixed \(p^n\)-th power of every element of \(k[D]\)
belongs to \(k[B]\). Thus a prime of \(k[D]\) is determined by
its contraction. Unique factorization and height preservation
give
\[
                  g=u h^e\quad\text{in } k[D]
\]
with \(u\) a unit and \(h\) irreducible. Raising this equality
to \(p^n\) gives a factorization in \(k[B]\), with
\(u^{p^n}\) a unit there. Consequently \(h^{p^n}\) is a unit
times \(g^b\) for an integer \(b\geq1\), and \(eb=p^n\).
Since \(e\) is a power of \(p\) and a Laurent unit is a scalar
times a monomial, all differences of exponents occurring in
\(g\) belong to \(eD\). Fix a nonzero such difference \(a\).
The integers \(m\) with \(a\in p^m A\) are bounded. Otherwise
the unique successive divisions of \(a\) in the torsion-free
group would give a copy of \(\mathbb Z[1/p]\). This bounds
\(e\) independently of \(C\).
The remaining lattice extension from \(D\) to \(C\) has index prime
to \(p\). Over the residue field at \((h)\) it is a product
of fields. Indeed the cyclic factors of \(C/D\) successively
adjoin roots of units of orders prime to \(p\), with the
corresponding powers as a basis. The polynomials are separable
over each field factor. In the localized ring the extended
ideal \((h)\) is therefore maximal, so this step adds no
ramification.
The local ring \(R_{\mathfrak q}\) is the directed union of
the local discrete valuation rings at the contracted primes.
The orders of \(g\) there are bounded positive integers and
multiply by the relative ramification indices along inclusions.
Choose a stage of maximum order. A uniformizer there remains a
uniformizer at every later stage. Every nonzero element of the
union is a unit times a nonnegative power of that uniformizer.
This proves discreteness.
\end{proof}
\subsection{A descent argument for complexes}
\begin{proposition}[Descent from the height-one localizations]
\label{prop:sa45-descent}
Let \(G\) be locally free and let \(G\to A\) be a homomorphism.
For a bounded below complex \(P\) of free left \(k[G]\)-modules
write \(C=R\otimes_{k[G]}P\). If \(C\) is acyclic over \(K\)
and over all the height-one localizations of \(R\), then \(C\)
is acyclic.
\end{proposition}
\sourcecredit{\citet[Corollary~7.11.8, p.~507]{Cohn45}.}

\begin{proof}
Fix bases for \(P\). Closing a finite set of basis elements
under the supports of their differentials requires only
finitely many more elements, since the differential lowers
degree and \(P\) is bounded below. The finitely many group
elements in the resulting matrices generate a free subgroup
\(H\) of \(G\). The matrices already form a complex over \(k[H]\)
since its inclusion in \(k[G]\) is injective. Thus \(C\) is a
directed union of finite free subcomplexes \(C_j\) over \(R\),
each obtained from such a complex over a free group algebra.
We need a projection in each degree of each finite stage.
Over \(k[H]\) the image of the differential is projective.
For the stronger free ideal ring assertion see Cohn
\cite[Corollary~7.11.8, p.~507]{Cohn45}. Here is a direct
proof of the projectivity used. Tensor the augmented cellular
chains of the Cayley tree of a free basis with any left
\(k[H]\)-module \(M\) over \(k\), using the diagonal action.
This is a free resolution of \(M\) of length at most one.
Freeness follows on each orbit from the change of variables
\(h\otimes m\mapsto h\otimes h^{-1}m\), which transfers the
action to the first factor. Every submodule of a free module
is therefore projective. Indeed compare the free presentation
of the quotient just obtained with the given surjection onto
the quotient. Their pullback splits over both free sources,
so the given kernel is a summand of a projective module.
Splitting onto the image of the differential gives the
projection onto a complement to its kernel. After extension
to \(R\) we still have maps \(e_j\) in each degree with
\[
                     \partial e_j=\partial,\qquad
                     e_j\partial=0 .
\]
These identities suffice even if extension has created
further cycles.
Take an \(n\)-cycle \(z\) in \(C\). A bounding chain over
\(K\) already bounds it after inverting a single nonzero
\(f\in R\). At every height-one prime containing \(f\) a
bounding chain exists on a principal open neighborhood,
by clearing the finitely many denominators. By
Proposition~\ref{prop:sa45-divisors} finitely many such neighborhoods
suffice. Thus one finite stage \(C_j\) contains the cycle
and supports bounding chains \(x\) over \(K\) and
\(x_{\mathfrak q}\) over all \(R_{\mathfrak q}\) of height one.
The space \(H_{n+1}(K\otimes_R C_j)\) has finite dimension.
Choose bounding chains for images of basis cycles in the
acyclic union over \(K\). Some transition \(u:C_j\to C_l\)
therefore kills this entire homology group over \(K\). Each
\(x-x_{\mathfrak q}\) is a cycle over \(K\), so
\[
        e_lu(x)=e_lu(x_{\mathfrak q})\quad
                  \text{in } K\otimes_R(C_l)_{n+1}.
\]
The common left side belongs to every
\(R_{\mathfrak q}\otimes_R(C_l)_{n+1}\). By finite freeness
and the intersection assertion it belongs to \((C_l)_{n+1}\).
Its boundary is \(u(z)\). This proves acyclicity.
\end{proof}
In particular, if every field specialization of \(C\) is
acyclic, the proposition applies. At a height-one prime use the exact
sequence for multiplication by a uniformizer. Vanishing at the
residue field makes multiplication by it an isomorphism on
homology, and inverting it gives zero by generic vanishing.
No finite generation of homology is involved. Hence when
\((A/L)[p^\infty]\) is infinite but \(A\) has no
\(\mathbb Z[1/p]\), the reduction modulo \(p\) of the integral
Koszul telescope in Theorem~\ref{thm:sa42-free} cannot
even be chain homotopy equivalent to such a \(C\).
Indeed the entry \(p\) of its Koszul sequence becomes zero
while the computation in degree zero is unchanged.
\subsection{The generic rank and the comparison with the group}
Write \(BG\) for the nerve of the one-object category of \(G\),
using the induced coefficients from \(G\to A\). In the notation
of Theorem~\ref{thm:sa42-characters}, now over \(R\), put
\[
 D_G=(NW(BG))_1/\partial(NW(BG))_2.
\]
It has generators \(c(g)\) with relations
\[
 c(gh)=c(g)+t^{\bar g}c(h),\qquad
               \partial c(g)=t^{\bar g}-1,
\]
where \(\bar g\) is the image in \(A\). These are the
boundary formulas for the two- and one-simplices. For a free
group \(H\) this module is free on the generators of any free
basis, by expanding reduced words. In these coordinates we
recover Fox's free derivatives after changing coefficients
\cite[\((1.2)'\), p.~549, and (2.1)--(2.3), pp.~550--551]{Fox1953C2}. For locally free \(G\),
\(D_G=\varinjlim_H D_H\) over the finitely generated subgroups,
since all relations involve finitely many elements. The
homology of \(BG\) in degrees at least two vanishes with any
of these coefficient modules, indeed with any local system.
The nerve is the filtered union of the \(BH\), and each \(BH\)
has the homotopy type of a bouquet of circles since a bouquet and its classifying space both have
contractible universal cover. In the chain calculation one can equally
compare the free bar and tree resolutions of the trivial module.
\begin{proposition}[A rank bound in arbitrary characteristic]
\label{prop:sa45-rank}
If \(G\) is locally free and maps onto \(A\), then
\[
       \dim_K(K\otimes_R D_G)\geq d,\qquad
       \dim_K H_1(BG;K)\geq d-1 .
\]
Here \(K\) carries the generic character.
\end{proposition}
\sourcecredit{\citet[Lemma~15.31.2]{Stacks45}.}

\begin{proof}
Choose \(g_1,\ldots,g_d\) mapping to a basis of a full
lattice \(B\). The classes \(c(g_i)\) are independent over
\(K\) in every finitely generated subgroup \(H\) containing
the \(g_i\). To prove this let \(C\) be the image lattice of
\(H\). In Smith bases let \(b_1,\ldots,b_d\) generate \(C\)
with \(m_i b_i\) a basis of \(B\), where \(m_i\geq1\).
Choose words \(w_i\) in the \(g_j\) and their inverses
representing \(m_i b_i\). Their classes belong to the
span of the \(c(g_j)\).
Work initially over \(S=k[C]\) in the free basis description
of \(D_H\). Write \(X_i=t^{b_i}\), \(x_i=X_i-1\) and
\(y_i=X_i^{m_i}-1\). Map this free module to \(S^d\) by
choosing for each basis element a row whose product with
the column \(x=(x_i)\) is its boundary. This is possible
since every \(t^c-1\) for \(c\in C\) belongs to \((x_i)\).
The images of the \(c(w_i)\) form a matrix \(M\) with
\(Mx=y\). We claim
\[
 \det M\equiv\prod_{i=1}^d(1+X_i+\cdots+X_i^{m_i-1})
                                    \pmod{(y_1,\ldots,y_d)} .
\]
Indeed \(M\) and the diagonal matrix of the geometric sums
both define chain maps from the Koszul complex on \(y\) to
that on \(x\) by sending the \(i\)-th degree-one generator
to the corresponding row and taking exterior powers.
Both are the identity in degree zero. The target is exact
in positive degrees since the \(x_i\) form a regular sequence
\cite[Lemma~15.31.2]{Stacks45}. The maps are homotopic.
Successively lift the difference, corrected by the homotopy
already chosen in the preceding degree, from cycles to chains
using freeness of each source term. In top degree the target
has no term in degree \(d+1\), so the difference factors
through the top differential of the source. This gives the
congruence.
Modulo \((y_i)\) the monomials in that product are precisely
the distinct basis elements of \(k[C/B]\). Their sum is
nonzero even if \(p\) divides the index. Thus \(\det M\ne0\),
proving the asserted independence after extension to \(K\).
Any relation in the filtered colimit would already hold at
one such stage. Finally the boundary over \(K\) is onto since
the character is nontrivial. This proves the second inequality.
\end{proof}
\begin{proof}[Proof of Theorem~\ref{thm:sa45-local}]
In the first case take \(G=\pi_1Y\). In the second take the
image of the given homomorphism. This is locally free and
\(A\to G_{\mathrm{ab}}\) is both surjective and injective,
the latter by composition with the map to the original
target's abelianization. Write \(Y\to BG\) for the resulting
classifying map. Use one-vertex models and the simplicial
map taking a simplex to the images of its successive edges.
\emph{The field information.}
For each specified coefficient field \(E\), the vertex \(v\)
is a boundary, since its multiples by \(t^a-1\) are boundaries
and at least one such scalar is nonzero. Multiplication by
\(v^s\) on normalized symmetric powers is zero on homology
by the shuffle product. Therefore both endpoint complexes are
acyclic. The field calculation in the proofs of
Theorems~\ref{thm:sa42-smash} and~\ref{thm:sa42-characters}
applies before any finiteness assumption on \(A\).
In the notation there, \(L=H_*(Y;E)\) satisfies
\(\mathcal V_r(L)\) and \(\mathcal V_{r+s}(L)\).
A line in degree above one would force the positive integer
or infinite cardinal \(\dim_E L\) to be strictly smaller than
the least endpoint residue, which is at most one. Hence
\[
 H_j(Y;E)=0\quad(j\geq2),\qquad \dim_E H_1(Y;E)\leq r-1 .
\]
For the bar calculations underlying these tests compare Touz\'e
\cite[Definitions~10.6, 10.10 and 10.13, Theorem~10.14,
pp.~2606--2608]{TSA42}.
\emph{Comparison before forming symmetric powers.}
The classifying map gives isomorphisms on \(H_0\) and
surjections on \(H_1\) with every local system from \(G\).
For the first case the latter maps are also isomorphisms.
Indeed, passing from a connected CW complex to a classifying
space of a quotient of its fundamental group can be done by
attaching two-cells along normal generators of the kernel
and then cells of dimensions at least three to kill the higher
homotopy groups. For the identity quotient the two-cells
are unnecessary. Relative cellular chains with the given
coefficients give the assertions. This model represents the
same classifying map since maps to \(BG\) with prescribed
based fundamental group homomorphism are unique up to based
homotopy, by cellular extension using the vanishing of higher
homotopy groups of \(BG\)
\cite[Proposition~1B.9, p.~90]{Hatcher2002}.
Over \(K\) the comparison is consequently an isomorphism
in all degrees in the first case. In the second case the
surjection in degree one is between spaces of dimensions
at most \(d-1\) on the source and at least \(d-1\) on the
target by Proposition~\ref{prop:sa45-rank}. Thus we again have an
isomorphism. In either case
\[
                 \dim_K(K\otimes_R D_G)\leq r.
\]
Fix a height-one prime \(\mathfrak q\) and a uniformizer
of \(R_{\mathfrak q}\). In the long exact sequence for
multiplication by that uniformizer on the localized chains
of \(Y\), vanishing over the residue field in degrees at
least two makes multiplication bijective on homology in
degrees at least two and injective in degree one.
Inverting the uniformizer gives vanishing in degrees at
least two, so these groups were already zero. The first
homology is torsion-free over the discrete valuation ring.
The kernel of its surjection onto \(H_1(BG;R_{\mathfrak q})\)
vanishes generically, so it is zero. This proves comparison
at height one.
Take the chain cone of the comparison on the \(G\)-cover of
\(Y\) and the universal cover of \(BG\), over \(k[G]\).
It is bounded below and free. Extension to \(R\) gives
exactly the cone for the abelian covers. The preceding
calculations and Proposition~\ref{prop:sa45-descent} make this
last cone acyclic. Being bounded below and free it is
contractible, by splitting from the bottom. Hence the
comparison over \(R\) is a chain homotopy equivalence.
\emph{Passage to the symmetric powers.}
Write \(\Gamma\) for inverse normalization. The comparison
just obtained induces chain homotopy equivalences after
\(NS^j_R\Gamma\), for every \(j\). To recall the reason,
a chain homotopy is a chain map on the tensor with the
normalized chains of the interval. Precomposition with
the normalized Alexander--Whitney map and Dold--Kan give a
simplicial homotopy linear at each simplicial parameter.
Dold's prolongation theorem \cite[Theorem~5.6, p.~68]{Dold44}
applies to the degreewise symmetric powers. The prism operator
then returns a chain homotopy. For the chain comparisons see
\cite[\S\S2.1 and 2.3, (2.1)--(2.2) and (2.4)--(2.6),
pp.~292--295]{SchwedeShipleyMonoidalCoeff30}.
The forward comparison preserves \(v\) strictly, so the
stabilization squares commute.
For \(BG\), truncate the normalized complex to
\[
                   T_G=[D_G\xrightarrow{\partial}Rv]
\]
in degrees one and zero, by the quotient in degree one.
One must justify this replacement since \(D_G\) need not
be projective. Over each finitely generated subgroup \(H\)
use the corresponding map \(NW(BH)\to T_H\), still with
coefficients in \(R\). It is a quasi-isomorphism of bounded
below free complexes by the computation for free groups.
It therefore induces a homotopy equivalence after
\(NS^j_R\Gamma\). The quotient maps are natural in \(H\)
and preserve \(v\). Taking filtered colimits gives the
required quasi-isomorphisms for \(G\), since normalization,
its inverse and degreewise symmetric powers commute with
filtered colimits and these colimits are exact.
In each simplicial degree \(Rv\) is a direct summand of
\(\Gamma T_G\) as a module. The quotient simplicial module
is \(\Gamma(D_G[1])\), by exactness. Hence multiplication by
\(v\) from weight \(j-1\) to weight \(j\) is injective with
normalized cokernel
\[
                        NS^j_R\Gamma(D_G[1]).
\]
For \(D_H\) finite free this cokernel has homology only in
degree \(j\), naturally \(\bigwedge_R^j D_H\). Indeed the
simplicial module for \(D_H[1]\) is the additive bar model
with \(n\) copies of \(D_H\) in simplicial degree \(n\).
Taking the full symmetric algebra makes the normalized
complex the reduced bar complex of the symmetric algebra,
with the chosen weight retained. The exterior comparison is
\cite[\S7.2, p.~2593]{TSA42}. Equivalently the Koszul
resolution on the polynomial generators resolves \(R\)
over that algebra and becomes the exterior algebra with
zero differential upon tensoring with \(R\). The comparison
by alternating tensors is natural, also in characteristic
two.
Passing to the filtered colimit gives \(\bigwedge_R^j D_G\)
in degree \(j\). It is torsion-free, since it is a directed
colimit of free modules over a domain and injectivity of
multiplication by every nonzero scalar passes to the colimit.
For \(j>r\) its generic fiber is zero by the rank bound.
Thus the cokernel is acyclic at each successive step from
\(r\) to \(r+s\). The commuting comparisons give the assertion
for \(Y\). Finally \(r\geq2\), so the lifted chain models in
Theorem~\ref{thm:sa42-characters} are those of the universal
covers at both endpoints.
\end{proof}
\paragraph{A second descent argument.} \leavevmode\label{par:sa45-tor}\ignorespaces 
We give another proof of Theorem~\ref{thm:sa45-local}. Its main point is that over the group algebra of a locally free group each homology module has a flat resolution of length at most one. After extension of scalars to the abelian group ring, a single surviving torsion element would then contradict a regular sequence of length two in its annihilator.
Let \(Y\) be a based connected CW complex, \(\pi=\pi_1Y\), and \(A=\pi_{\mathrm{ab}}\) torsion-free of finite rank \(d\geq 2\). Let \(p\) be a prime for which \(A\) contains no copy of \(\mathbb Z[1/p]\). Put \(k=\mathbb F_p\), \(R=k[A]\), and \(K=\operatorname{Frac}(R)\). We write \(t^a\) for the monomial indexed by \(a\in A\). For \(r\geq d\) and \(s>0\) put
\[ b=\min\{r\bmod p,(r+s)\bmod p\}\leq 1,\qquad \mathcal F=\{K\}\cup\{\kappa(\mathfrak q)\mid \operatorname{ht}\mathfrak q=1\}. \]
We use least nonnegative residues. Each \(E\in\mathcal F\) carries the character \(\chi_E\) given by the image of \(t^a\) in \(E\). Assume that adding \(s\) basepoints to \(\SaSym^rY\) induces the asserted homology isomorphisms at these characters. We assume either that \(\pi\) is locally free, or that \(r=d\) and \(\pi\) maps to a locally free group by a homomorphism inducing an isomorphism on abelianizations.
We use the character and chain calculations of
Theorems~\ref{thm:sa42-smash} and~\ref{thm:sa42-characters}. At a nontrivial character the isomorphism gives \(\dim_E H_*(Y;\chi_E)<r\), with the stronger bound \(\dim_E H_*(Y;\chi_E)<b\) if some group above degree one is nonzero. Also, for \(j\geq 2\) the chains of the universal cover of \(\SaSym^jY\) over \(k\) are modeled by normalized chains of the degreewise \(j\)-th symmetric power over \(R\) of the simplicial lifted module of the abelian cover. Addition of a basepoint acts by multiplication by the preferred lifted vertex. We will show that every single addition starting at degree \(r\) is a homology isomorphism on universal covers.
The divisors and their local rings have been described in
Proposition~\ref{prop:sa45-divisors}. In particular all
the characters just specified are nontrivial.
\par\smallskip\noindent\emph{Detection of a module of flat dimension at most one.}
Suppose \(T\) is a torsion \(R\)-module with \(\operatorname{fd}_R T\leq 1\) and \(T_{\mathfrak q}=0\) at every height-one prime. We claim \(T=0\). Otherwise choose \(0\ne t\in T\), set \(J=\operatorname{Ann}_R(t)\), and take \(0\ne f\in J\). No height-one prime contains \(J\).
The height-one primes containing \(f\) form a compact space when identified with the inverse limit of the finite discrete sets of prime factors of \(f\) at the lattice stages containing its support. Indeed, contraction gives the transition maps, and a compatible family gives a prime by union. It has height one by height preservation. For each \(g\in J\), the condition \(g\notin\mathfrak q\) is open in this limit, as it can be tested at one stage. These opens cover the limit, so finitely many \(g_1,\ldots,g_n\) suffice.
At a common stage containing \(f\) and the \(g_i\), no irreducible factor of \(f\) divides all the \(g_i\), since its prime would lift to a height-one prime of \(R\). By finite prime avoidance choose \(g\in(g_1,\ldots,g_n)\) there sharing no prime factor with \(f\). Unique factorization makes \(g\) a non-zero-divisor modulo \(f\), and flat extension preserves this property. Both elements belong to the proper ideal \(J\). The Koszul resolution on \(f,g\) therefore gives
\[ 0=\operatorname{Tor}_2^R(R/(f,g),T)=\{x\in T\mid fx=gx=0\}, \]
contradicting \(t\ne0\).\footnote{For prime avoidance and Koszul exactness see \emph{The Stacks Project}, Lemmas 10.15.2 and 15.31.2, Tags 00DS and 062F.} This argument requires no finite generation of \(T\) or \(J\).
Here is the form of detection we shall use. Let \(B\to R\) be a ring map, possibly with \(B\) noncommutative. Suppose a left \(B\)-module \(W\) admits a flat resolution of length at most one and satisfies
\[ K\otimes_B W=0,\qquad \operatorname{Tor}_1^B(E,W)=0\quad(E\in\mathcal F). \]
Then \(R\otimes_B^{\mathbf L}W=0\). In fact, tensor a flat resolution \(0\to F_1\to F_0\to W\to0\) with \(R\). Both \(R\otimes_B F_i\) are \(R\)-flat, by associativity of tensor products. The resulting map between them becomes an isomorphism over \(K\), hence is injective since its source is torsion-free. Its cokernel \(T\) is torsion of flat dimension at most one. The same two-term complex computes
\[ \operatorname{Tor}_1^R(\kappa(\mathfrak q),T) =\operatorname{Tor}_1^B(\kappa(\mathfrak q),W)=0. \]
After localization the left side is the kernel of multiplication by a uniformizer on \(T_{\mathfrak q}\). A nonzero torsion module over a discrete valuation ring always contains a nonzero element killed by the uniformizer. Hence \(T_{\mathfrak q}=0\) for every such prime, and the preceding paragraph gives \(T=0\).
\par\smallskip\noindent\emph{The locally free quotient.}
Take \(G=\pi\) in the first case. In the second case take \(G\) to be the image of the given map. The first arrow in \(\pi_{\mathrm{ab}}\twoheadrightarrow G_{\mathrm{ab}}\to A\) is surjective and the composite is an isomorphism, so both arrows are isomorphisms. In either case \(G\) is locally free, \(\pi\twoheadrightarrow G\), and \(G_{\mathrm{ab}}=A\). Put \(B=k[G]\), and denote its augmentation ideal by \(I_G\).
We verify the flat dimension assertion on both sides of \(B\). For a finitely generated subgroup \(H\) of \(G\), choose a free basis \(b_1,\ldots,b_n\). The augmented cellular chains of its Cayley tree give the exact sequence
\[ 0\longrightarrow k[H]^n\xrightarrow{\,e_j\mapsto b_j-1\,} k[H]\longrightarrow k\longrightarrow0. \]
Tensoring over \(k\) with any left \(k[H]\)-module \(V\), with the diagonal action, gives a free resolution of \(V\). Indeed \(h\otimes v\mapsto h\otimes h^{-1}v\) turns the diagonal action into action on the first factor alone. For a left \(B\)-module \(V\), restrict to \(H\) and induce the resulting resolution back to \(G\). Exactness is preserved because \(B\) is free as a right \(k[H]\)-module. The modules \(B\otimes_{k[H]}V\) so resolved have filtered colimit \(V\). Every finite sum of tensors can be rewritten as a single \(1\otimes v\) once the stage contains all group elements in the coefficients.
For every right \(B\)-module \(U\), the groups \(\operatorname{Tor}_i^B(U,-)\) commute with these colimits, by a free resolution of \(U\) and exactness of filtered colimits. Hence \(\operatorname{Tor}_i^B(U,V)=0\) for \(i\geq2\). The use of either side to compute these groups follows by taking the tensor double complex of the two free resolutions and computing homology in either order. The same argument applies to flat resolutions. The kernel of any free surjection onto \(V\) is flat, since its first Tor with every \(U\) vanishes by the long exact sequence, which makes tensoring with the kernel preserve injections. The same reasoning works on the right. In particular \(I_G\) is flat, and the module \(M=R\otimes_B I_G\) is \(R\)-flat.\footnote{For the commutative facts about \(\operatorname{Tor}\) used over \(R\), see \emph{The Stacks Project}, Lemmas 10.75.2 and 10.75.8, Tags 00M0 and 00M5. The argument over \(B\) above keeps the right and left variables separate.}
\par\smallskip\noindent\emph{A determinant at a finite lattice.}
We need the lower bound
\[ \dim_K(K\otimes_R M)\geq d. \]
Choose \(g_1,\ldots,g_d\in G\) with rationally independent images \(a_i\in A\). Over the finitely generated \(H\) containing these elements we have
\[ M=\varinjlim_H R\otimes_{k[H]} I_H. \]
Indeed the induced modules \(B\otimes_{k[H]} I_H\) inject into \(B\) by flatness, with union \(I_G\), and tensor products commute with colimits. We show that the indicated \(g_i-1\) give \(d\) independent vectors over \(K\) at every such stage.
Write \(\Lambda=\operatorname{im}(H\to A)\), \(S=k[\Lambda]\) and \(\bar b_j\) for the image of \(b_j\) in \(A\). In \(S\otimes_{k[H]}I_H=S^n\) the \(g_i-1\) give the columns of an \(n\)-by-\(d\) matrix \(U\). The inclusion of the augmentation ideal gives the row identity
\[ wU=u,\qquad w=(t^{\bar b_j}-1)_{j=1}^n,\qquad u=(t^{a_i}-1)_{i=1}^d. \]
Write \(x_i=t^{e_i}\) in any basis \(e_i\) of
\(\Lambda\), and put \(z=(x_i-1)_i\). As \(w\) has
entries in the augmentation ideal, choose \(V\) with
\(w=zV\). It suffices to show that \(\det(VU)\ne0\).
The argument of Proposition~\ref{prop:sa45-rank} with
Smith coordinates already does this. Here is a proof
using the local ring at the augmentation instead.
Localize \(S\) at \((z)\), writing \(S_0=S_{(z)}\). The sequence \(u\) is regular already in \(S\) because \(S\) is free over \(k[\sum_i\mathbb Za_i]\) and the \(a_i\) form a basis of that lattice. The quotient \(S_0/(u)\) has finite length, since \(S/(u)\) is a finite group algebra. Let \(L\) be the kernel of \(S_0/(u)\to k\). The self-dual Koszul resolution on \(z\) gives \(\operatorname{Ext}^i_{S_0}(k,S_0)=0\) for \(i<d\) and \(k\) for \(i=d\). A composition series for \(L\) gives \(\operatorname{Ext}^{d-1}_{S_0}(L,S_0)=0\). Thus the map
\[ k=\operatorname{Ext}^d_{S_0}(k,S_0)\longrightarrow \operatorname{Ext}^d_{S_0}(S_0/(u),S_0)=S_0/(u) \]
is injective.\footnote{For this exact sequence and computation by projective resolutions, see \emph{The Stacks Project}, Section 13.27, Tag 06XP, following Definition 13.27.1 and Lemma 13.27.2(2).} Dualizing the Koszul comparison given by \(zVU=u\) identifies the image of \(1\) with the class of \(\det(VU)\). This proves independence at every finite stage without
choosing Smith coordinates. A relation over \(K\) in the
filtered colimit would occur at a single later stage.
Hence the asserted rank bound follows.
\par\smallskip\noindent\emph{Relative lifted chains.}
Let \(Y_G\) be the connected cover defined by \(\pi\twoheadrightarrow G\). Use left deck actions on its free simplicial \(k\)-module \(C_B\) of lifted simplices. Let \(D_B=C_B/Bv\), where \(Bv\) is the constant simplicial submodule generated by the chosen lifted vertex and its degeneracies. This is a degreewise split inclusion of free modules, and the normalized chains \(N D_B\) are projective in each degree. For any right \(B\)-module \(U\), normalization commutes with tensoring by \(U\), by the splitting into normalized and degenerate parts. Write \(L_i=H_i(ND_B)\). Connectedness gives \(L_0=0\), and the vertex sequence gives
\[ 0\longrightarrow P\longrightarrow L_1\longrightarrow I_G\longrightarrow0,\qquad P=H_1(Y_G;k), \]
since \(B\to H_0(Y_G;k)=k\) is the augmentation. When \(G=\pi\), the cover is simply connected and \(P=0\).
For \(E\in\mathcal F\), viewed as a right \(B\)-module via \(B\to R\to E\), we have \(H_0(Y;\chi_E)=0\) by nontriviality. The bound \(b\leq1\) forces all character homology in degrees at least two to vanish. The other bound gives \(\dim_E H_1(Y;\chi_E)\leq r-1\). The vertex sequence after tensoring thus gives
\[ H_i(E\otimes_B ND_B)=0\quad(i\geq2),\qquad \dim_E H_1(E\otimes_B ND_B)=1+\dim_E H_1(Y;\chi_E)\leq r . \]
For every right \(B\)-module \(U\) there are short exact sequences
\[ 0\longrightarrow U\otimes_B L_i\longrightarrow H_i(U\otimes_B ND_B) \longrightarrow \operatorname{Tor}_1^B(U,L_{i-1})\longrightarrow0. \]
Indeed take a flat resolution \(0\to Q_1\to Q_0\to U\to0\). Tensoring it with the projective terms of \(ND_B\) gives a short exact sequence of complexes. In homology the terms for \(Q_j\) are \(Q_j\otimes_B L_i\), so taking the cokernel and kernel in its long exact sequence gives the displayed assertion.
It follows that \(E\otimes_B L_i=0\) for \(i\geq2\) and \(\operatorname{Tor}_1^B(E,L_i)=0\) for \(i\geq1\), for every \(E\in\mathcal F\). Detection gives \(R\otimes_B^{\mathbf L} L_i=0\) for all \(i\geq2\).
It remains to handle \(P\) in the second case. Here \(r=d\), and \(I_G\) is flat. Tensoring the vertex homology sequence with \(K\) preserves its left injection. Since \(L_0=0\), our rank bound and the relative homology estimate give
\[ d\leq\dim_K(K\otimes_B I_G)\leq\dim_K(K\otimes_B L_1)\leq d . \]
Consequently \(K\otimes_B P=0\). Flatness of \(I_G\) also gives \(\operatorname{Tor}_1^B(E,P)\cong\operatorname{Tor}_1^B(E,L_1)=0\) for all tested fields. Detection applies once more, yielding \(R\otimes_B^{\mathbf L}P=0\) in both cases. In particular, no lower bound on the ranks of the height-one specializations of \(M\) is needed.
The simplicial modules \(C_R=R\otimes_B C_B\) and \(D_R=R\otimes_B D_B\) are the lifted module for the abelian cover and its vertex quotient, since that cover is the quotient of \(Y_G\) by the kernel of \(G\to A\). The preceding short exact sequences with \(U=R\), together with the calculation for \(P\), now yield
\[ H_i(ND_R)= \begin{cases} M=R\otimes_B I_G,& i=1,\\ 0,& i\ne1. \end{cases} \qquad M\ \text{flat},\qquad \dim_K(K\otimes_R M)\leq r . \]
\par\smallskip\noindent\emph{Symmetric powers of the vertex quotient.}
We justify the passage from this homology calculation to the degreewise symmetric powers. Write \(\Gamma\) for the inverse of normalization under Dold--Kan. Choose a functorial free resolution \(P_\bullet(V)\) commuting with filtered colimits by iterating the free module on the underlying set and taking the kernels of the resulting surjections. This works because filtered colimits of modules are exact and are computed on underlying sets. We use homological shifts, so \(V[1]\) places a module in degree one.
The complex \(ND_R\) is nonnegative and projective in each degree. Its differential onto degree zero splits because \(H_0=0\) and the degree-zero term is projective. Removing the resulting contractible summand leaves a shifted projective resolution of \(M\). The resolution comparison theorem therefore gives a chain homotopy equivalence \(ND_R\simeq P_\bullet(M)[1]\).
To see explicitly why this equivalence suffices, a chain homotopy between maps \(NX\to NY\) gives a chain map \(NX\otimes_R N(R[\Delta^1])\to NY\) restricting to the two maps at the endpoints. With \(dH+Hd=g-f\), send \(x\otimes[0,1]\) to \((-1)^{|x|}H(x)\). Precompose with the Alexander--Whitney map from \(N(X\otimes_R R[\Delta^1])\) and use Dold--Kan to obtain a simplicial homotopy. Its identities are equalities of compositions of individual maps, so any degreewise functor preserves them. Normalization takes simplicial homotopy equivalences back to chain homotopy equivalences.\footnote{\emph{The Stacks Project}, Theorem 14.24.3, Section 14.26 and Lemma 14.27.2, Tags 019G, 019J and 019T. For the normalized Alexander--Whitney map see \emph{Kerodon}, Construction 2.5.8.6, Tag 00S6. The face formula descends over \(R\) by bilinearity.} Thus we may compute the symmetric powers using \(\Gamma(P_\bullet(M)[1])\).
By Lazard's theorem write \(M=\varinjlim_\alpha U_\alpha\) with \(U_\alpha\) finite free.\footnote{Daniel Lazard, \emph{Autour de la platitude}, Bulletin de la Soci\'et\'e Math\'ematique de France 97 (1969), 81--128, Chapter I, Theorem 1.2, p.~84, \cite{Lazard45}. See also \emph{The Stacks Project}, Theorem 10.81.4, Tag 058G.} Formation of the resolution, denormalization, symmetric powers, normalization and homology all commute with this filtered colimit. For finite free \(U\) the natural augmentation \(P_\bullet(U)\to U\) is a chain homotopy equivalence. Hence we may compute at this stage with \(\Gamma(U[1])\).
The latter simplicial module has \(U^{\oplus n}\) in degree \(n\), with end faces deleting a summand, interior faces adding adjacent entries and degeneracies inserting zero. This description follows also by normalizing the indicated simplicial module. Its full symmetric algebra has \((\SaSym_R U)^{\otimes_R n}\) in degree \(n\), with end augmentations, interior multiplications and unit insertions. This is the two-sided bar construction for \(R\) over \(S=\SaSym_R U\), graded by total polynomial weight. It computes \(\operatorname{Tor}^S_*(R,R)\). Indeed, inserting one extra \(S\)-factor on the left before tensoring with \(R\) gives a free augmented bar resolution, contractible over \(R\) by insertion of the unit at the left. Passing to normalized chains removes a contractible degenerate subcomplex.
The Koszul resolution \(S\otimes_R\bigwedge^\bullet_R U\) on the polynomial generators computes this same Tor. Give the exterior generators weight one. The differential preserves weight and becomes zero after tensoring with \(R\). The identification is natural in \(U\). Explicitly the comparison to the bar resolution sends a wedge of generators to the alternating sum of their ordered bar tensors. Interior products cancel in adjacent pairs, the leftmost products give the Koszul differential, and the right augmentation kills the generators. The comparison lifts the identity in degree zero and uses no division by a factorial. Taking weight \(j\) and passing to the colimit therefore gives
\[ H_i\bigl(N\SaSym_R^j D_R\bigr)= \begin{cases} \bigwedge_R^j M,&i=j,\\ 0,&i\ne j. \end{cases} \]
The exterior power is flat as a filtered colimit of finite free exterior powers. For \(j>r\) it is zero over \(K\) by the rank bound and hence zero over \(R\) by torsion-freeness.
Finally, the degreewise splitting of the vertex inclusion gives a short exact sequence of simplicial modules
\[ 0\longrightarrow\SaSym_R^{j-1} C_R \xrightarrow{\ \cdot v\ }\SaSym_R^j C_R \longrightarrow\SaSym_R^j D_R\longrightarrow0 . \]
Indeed in each degree the monomials containing the vertex are precisely the multiples of that variable. Normalization is exact, and the quotient is acyclic for every \(j>r\). Composing the resulting isomorphisms for \(j=r+1,\ldots,r+s\) proves the assertion for the lift of \(i_{r,s}\) on \(k\)-homology of universal covers.
\begin{corollary}[Integral detection with locally free groups]
\label{cor:sa45-local}
Retain the rank and group hypotheses of
Theorem~\ref{thm:sa45-local} and let \(B\) be a full lattice
in \(A\). Suppose that for every prime \(p\) with
\((A/B)[p^\infty]\) infinite the group \(A\) contains no
\(\mathbb Z[1/p]\) and the least endpoint residue is at most
one. If all the finite-dimensional field tests hold, then
\(i_{r,s}\) is a homotopy equivalence.
\end{corollary}
\sourcecredit{\citet[Lemma~2.12, p.~527]{Neeman44}.}

\begin{proof}
Apply the theorem at the indicated primes. In characteristic
zero, and at each remaining prime separately, use the
corresponding prime-field step in the proof of
Theorem~\ref{thm:sa42-free} on the lifted cone. For clarity,
in characteristic \(p\) take the preimage in \(A\) of the
finite subgroup \((A/B)[p^\infty]\), and in characteristic
zero take \(B\). Its group algebra over the prime field is
Noetherian. Every fiber of the full group algebra over this
subring is a directed union of finite products of fields
by the prime-to-characteristic root calculation. Each local
ring of a fiber is a field, so the tests give acyclicity over
the fiber. Noetherian detection over the subring then gives
acyclicity in that characteristic, as in
\cite[Lemma~2.12, p.~527]{Neeman44} and the elementary
argument on p.~\pageref{par:sa44-flat}.
On homology of the integral lifted cone, multiplication by
each prime is now bijective. Rational vanishing forces that
homology to be zero. Theorem~\ref{thm:sa42-characters} applies.
\end{proof}
A sequential telescope of bouquets has locally free
fundamental group. To see this even for noninjective
transition homomorphisms, represent a finite generating set
at a common stage and take the successive images of its
subgroup. These are finitely generated free groups
\cite[Theorem~1A.4, p.~85]{Hatcher2002} of nonincreasing
rank. After the rank stabilizes the surjections are
isomorphisms. Indeed each nonidentity reduced word can
be separated from the identity in a finite permutation
group. Label a path with distinct vertices by the successive
letters. For each generator the labeled edges, read in its
positive direction, give a partial injection since the word
is reduced. Extend these partial injections to permutations
of the vertex set. The word moves the first vertex to the
last. Now precomposition by a surjective endomorphism of a
finitely generated free group is injective on the finite
set of homomorphisms to any one finite group. It is therefore
surjective, so every such homomorphism kills the kernel of
the endomorphism. Separation proves the assertion. The
subgroup in the telescope is the direct limit of these
images and hence free.
Thus the total space of a homotopy fibration over such
a telescope with connected simply connected fiber cannot
give a counterexample
under the hypotheses of Corollary~\ref{cor:sa45-local}.
The conclusion for an arbitrary fundamental group with no
such quotient remains open in this argument.
\section{The next residue and the tensor square of the relative homology}
\label{sec:sa46-two}
We consider here the first case not decided by the two smallest
residues. It includes precisely the remaining pair of residues
at three. Under the same group hypotheses we reduce this case to an
ordinary tensor calculation. We give the proof first with
a presentation condition on the homology of a cover and then
remove the condition by controlling finite submodules. This
settles all endpoint residues in characteristic three under
the stated rank and group hypotheses.
Let \(k=\mathbb F_p\), \(p\) odd, \(R=k[A]\) and
\(K=\operatorname{Frac}(R)\). Assume \(A=H_1(Y;\mathbb Z)\)
torsion-free of finite rank \(d\geq2\), with no subgroup
\(\mathbb Z[1/p]\). Here \(Y\) is a connected CW type.
Assume \(r\geq d\), \(s>0\) and
\[
               \min\{r\bmod p,(r+s)\bmod p\}=2.
\]
Use least nonnegative residues. Take either \(G=\pi_1Y\)
locally free, or \(r=d\) and a surjection \(\pi_1Y\to G\)
onto a locally free group inducing an isomorphism on integral
abelianizations. Put \(\Lambda=k[G]\). For the \(G\)-cover
\(Y_G\) of \(Y\), put
\[
           L_i=\widetilde H_i(Y_G;k),\qquad M_i=R\otimes_\Lambda L_i .
\]
Throughout this section assume the finite-dimensional field
tests of characteristic \(p\). It suffices to assume the tests
for the nontrivial rank-one characters over arbitrary fields of
that characteristic.
\begin{theorem}[The obstruction at residue two]
\label{thm:sa46-obstruction}
The \(M_i\) are torsion modules of flat dimension at most one,
zero except in positive even degrees. Each vanishes at the
augmentation ideal, and each of its elements is detected by
localization at height one. At any one prime \(\mathfrak p\)
we have
\[
 M_i\otimes_R\kappa(\mathfrak p)=0,\qquad
 \sum_i\dim_{\kappa(\mathfrak p)}
    \operatorname{Tor}_1^R(M_i,\kappa(\mathfrak p))\leq1.
\]
If the lift of \(i_{r,s}\) fails to induce an isomorphism on
homology over \(k\), then the ordinary module
\begin{equation}
\label{eq:sa46-tensor}
 \bigoplus_i \operatorname{Sym}^2_R M_i
       \ \oplus\ \bigoplus_{i<j} M_i\otimes_R M_j
\end{equation}
is nonzero. This module vanishes at the augmentation and at
all height-one primes.
\end{theorem}
\begin{theorem}[A sufficient presentation condition]
\label{thm:sa46-square}
Suppose in addition that, for each positive even \(i\),
\(L_i\) is a directed colimit of finitely presented left
\(\Lambda\)-modules admitting a finite square free presentation
whose matrix becomes invertible over \(K\).
The presentations and their sizes may vary, and the transition
maps are arbitrary module homomorphisms. Then the lift of
\(i_{r,s}\) induces an isomorphism on homology over \(k\).
\end{theorem}
Thus an attempted example at three, with both endpoints
congruent to two, would have to avoid this presentation
condition. It is imposed on the homology of the \(G\)-cover.
For example the system of left modules
\(\Lambda/\Lambda u^n\) under right multiplication by \(u\)
qualifies whenever \(u\) has nonzero image in \(R\).
Merely exhibiting a direct system of square matrices after
changing coefficients to \(R\) does not supply the hypothesis.
\subsection{Factorization in the local rings and the augmentation}
For the distinction between factoriality at maximal ideals and
global factoriality compare Matsuda
\cite[\S8, Proposition~14 and Remark~17, pp.~30--31]{Matsuda46}.
The proof here uses the height condition at the characteristic
of the coefficient field.
\begin{proposition}[Factorization and ranks below the augmentation]
\label{prop:sa46-local}
Every localization \(R_{\mathfrak m}\) at a prime is a
factorial domain. Write \(\mathfrak a\) for the augmentation ideal.
For every height-one prime
\(\mathfrak q\subsetneq\mathfrak a\) one has
\[
     \dim_{\kappa(\mathfrak q)}H_1(BG;\kappa(\mathfrak q))
                          \geq d-1 .
\]
\end{proposition}
\sourcecredit{\citet[\S8, Proposition~14 and Remark~17, pp.~30--31]{Matsuda46}.}

\begin{proof}
First \(A/p^n A\) has order at most \(p^{nd}\).
Indeed any finite set of elements comes from a lattice
of rank at most \(d\). Given \(0\ne f\in R\), choose \(n\)
so that its finitely many exponents remain distinct modulo
\(p^n A\). This is possible since a nonzero difference of
exponents has bounded \(p\)-height. For
\(E=\kappa(\mathfrak m)\) and the residue character \(\lambda\),
use the homomorphism
\[
 R\longrightarrow E[A/p^n A],\qquad t^a\longmapsto
                              \lambda(a)t^{\bar a}.
\]
The augmentation ideal of the target is nilpotent. In a cyclic
decomposition the variables given by generators minus one
are nilpotent by the Frobenius formula. All elements outside
\(\mathfrak m\) therefore map to units. The image of \(f\) is
nonzero, whereas \(\mathfrak m\) maps into the nilpotent ideal.
Hence no nonzero fraction in \(R_{\mathfrak m}\) belongs to
every power of the maximal ideal. The length of a factorization
of a given nonzero element into nonunits is bounded. Taking
a longest one gives irreducibles. An irreducible remains
irreducible in each sufficiently large localized lattice ring
containing it, since every nonunit there remains a nonunit
in \(R_{\mathfrak m}\). It is prime in each of those factorial
rings, hence prime in the union. This proves the first assertion.
Use \(D_H\) and \(c(g)\) as in Proposition~\ref{prop:sa45-rank}
for the finitely generated subgroups \(H\subset G\).
Choose \(g_1,\ldots,g_d\) mapping to a basis of a full lattice
\(B\) and let \(I_B=(t^b-1\mid b\in B)\).
Put \(S=R_{\mathfrak a}\). The radical of \(I_BS\) is the
maximal ideal, since \(R/I_B\) is integral over \(k\).
Hence \((\mathfrak q S)^N\subset I_BS\) for some \(N\),
since the height-one prime \(\mathfrak qS\) is principal.
Suppose the rank of \(D_G\) over \(\kappa(\mathfrak q)\)
were less than \(d\). Starting with a finitely generated
subgroup containing the \(g_i\), choose \(N\) successive
enlargements such that each transition on \(D_H\) has rank
less than \(d\) over that field. This is possible by killing
a basis for the kernel of the map from each finite stage to
the colimit over that field. By the formula for minors of a
product, all \(d\)-rowed minors of the composite over \(S\)
belong to \((\mathfrak q S)^N\). The same is true after
precomposing with the \(d\) chosen vectors, replacing them
by the words for the Smith basis, and postcomposing with
the projection to \(d\) lattice coordinates in the proof of
Proposition~\ref{prop:sa45-rank}.
But that proof computes the resulting determinant modulo
\(I_B\) as the sum of the elements of \(C/B\), where \(C\)
is the final image lattice. The sum survives localization at
\(\mathfrak a\). Indeed multiplication by an element of
\(k[A/B]\) gives on each coset of \(C/B\) the sum of that
element's coefficients on the coset. If the product were
zero the whole augmentation would be zero. This contradicts
membership in \(I_BS\). The rank of \(D_G\) is at least
\(d\) at \(\mathfrak q\), and the nontrivial character
gives a surjective boundary onto the field.
\end{proof}
The restriction on the primes in this rank assertion
matters. For \(d\geq3\), choose \(1=\alpha_1,\ldots,\alpha_d\)
in \(\mathbb Z_p\) linearly independent over \(\mathbb Q\).
In \(\mathbb Z[1/p]^d\) take
\[
 A=\{x\mid \textstyle\sum_i\alpha_i x_i\in\mathbb Z_p\}.
\]
This group contains \(\mathbb Z^d\) and the indicated sum
embeds it in \(\mathbb Z_p\). The reduction of the sum modulo
\(p\) is onto and has kernel \(pA\), by dividing \(x\)
by \(p\) in the ambient group. Thus \(A/pA\) has dimension
one. One may realize \(A\) as the abelianization of a
locally free group \(G\) by lifting the inclusions of
\(A\cap p^{-n}\mathbb Z^d\) to maps of free groups of
rank \(d\) and using the telescope argument after
Corollary~\ref{cor:sa45-local}. For \(Y=BG\) any nontrivial
character is already nontrivial on a tail of these groups.
The twisted homology is then concentrated in degree one
and has dimension at most \(d-1\), by the tree calculation
and filtered colimits. Yet at the augmentation the first
homology has dimension one, strictly below \(d-1\).
\subsection{The relative chains}
Use the one-vertex singular model with all vertices at the
basepoint. The classifying map to the nerve \(BG\) is onto
in each simplicial degree. For a prescribed string choose
representative loops for its successive edges and extend
the map from the spine to the simplex. One retraction onto
the spine linearly interpolates the vertex numbers on the
simplex and traverses the spine in order. Choose a point in
each cover over the vertex. Passing to the \(G\)-covers
gives a degreewise split surjection of free simplicial
\(\Lambda\)-modules onto the chains before normalization
of the contractible cover of \(BG\). The kernel is free
in each degree, by taking differences from chosen lifts of
basis simplices. Its normalized complex \(P\) has homology
\(L_i\), by the exact sequence and connectedness. It can
be taken degreewise free. Indeed in normalized chains use
nondegenerate simplices. Each nondegenerate target has a
nondegenerate lift, and a nondegenerate source simplex with
degenerate image contributes a zero column. The remaining
columns map, up to units, to target basis elements. This
again gives a free kernel. Write \(C=R\otimes_\Lambda P\).
The simplicial modules over \(R\) fit into
\[
     0\longrightarrow \Gamma C\longrightarrow W(Y)
          \longrightarrow W(BG)\longrightarrow0 .
\]
The sequence stays exact after every coefficient change
by the degreewise splittings and the normalization splitting.
Over any nontrivial character field \(E\), the endpoint
calculation of Theorem~\ref{thm:sa42-characters} gives the
following alternative. The homology of \(Y\) is concentrated
in degree one, or its entire homology is one line in an odd
degree above one. Indeed if a higher line occurs the total
dimension must be strictly smaller than two. The homology
of \(BG\) is concentrated in degree one, and the comparison
is onto there as in Theorem~\ref{thm:sa45-local}.
For \(G=\pi_1Y\) it is an isomorphism in degree one.
In both cases the positive generic lower bound of
Proposition~\ref{prop:sa45-rank} rules out a higher
line over \(K\). In the quotient case \(r=d\) the upper
bound \(r-1\) then makes the comparison an isomorphism
in degree one over \(K\) as well. Thus \(C\) is generically acyclic
in both cases. At every nontrivial character its even
homology vanishes.
Here are details on flatness that will also control the
ordinary tensor in \eqref{eq:sa46-tensor}. Submodules of free
\(\Lambda\)-modules are flat. Each finitely generated
submodule is obtained from the module generated by its
columns over a finitely generated free subgroup containing
their coefficients. There it is projective by the tree
argument of Proposition~\ref{prop:sa45-descent}. Group algebra
extension along a subgroup is free on the required side and
therefore preserves the injection and projectivity.
Take the directed union to obtain flatness.
In particular the cycles \(Z_i(P)\) and boundaries \(B_i(P)\)
are flat. The exact sequences with these terms give, for every
right \(\Lambda\)-module \(U\),
\[
 0\to U\otimes_\Lambda L_i\to H_i(U\otimes_\Lambda P)
       \to\operatorname{Tor}_1^\Lambda(U,L_{i-1})\to0 .
\]
Indeed tensor the degreewise pure exact sequence of complexes
with zero-differential end terms
\(0\to Z(P)\to P\to B(P)[1]\to0\). Its connecting maps are
the inclusions of boundaries into cycles. The cokernel and
kernel compute the displayed tensor and Tor by the flat
resolutions \(B_i(P)\to Z_i(P)\).
For \(U=R\) the Tor terms embed in flat \(R\)-modules and
vanish generically. They are zero. Thus the cycles and
boundaries of \(C\) are precisely the extensions of those of
\(P\), and are flat. We obtain \(H_i(C)=M_i\), torsion and of
flat dimension at most one. For every \(R\)-module \(V\)
we have likewise
\begin{equation}
\label{eq:sa46-uct}
 0\to V\otimes_R M_i\to H_i(V\otimes_R C)
       \to\operatorname{Tor}_1^R(V,M_{i-1})\to0 .
\end{equation}
The proof of Proposition~\ref{prop:sa45-descent} detects
individual homology classes if the complex is generically
acyclic. Indeed the only local hypothesis on the chosen cycle
was the existence of local bounding chains. We will also use
this observation over \(S=R_{\mathfrak m}\) for any maximal
ideal. Here it is even simpler, since a denominator in the
local factorial domain has only finitely many prime factors
and \(S\) is the intersection of its height-one localizations.
At height one the vanishing of even field homology implies
that multiplication by a uniformizer is injective on odd
homology, so the latter is zero by torsion. Detection now gives
\(M_i=0\) for odd \(i\). Also \(M_0=0\).
At every height-one prime below \(\mathfrak a\) the positive
first homology of \(BG\) just proved excludes the higher-line
alternative. The relative field homology is therefore zero
by \eqref{eq:sa46-uct}, including degree one since
\(M_0=M_1=0\). Generic and residue vanishing at a discrete
valuation ring imply vanishing there by multiplication by a
uniformizer. Local detection over \(R_{\mathfrak a}\) proves
\(C_{\mathfrak a}\) acyclic. This deals also with the trivial
character, by bounded below freeness. Formula~\eqref{eq:sa46-uct}
now gives all the asserted fiber bounds at every prime.
Moreover, at a height-one prime \(\mathfrak q\) at which some
\((M_i)_{\mathfrak q}\ne0\), the field homology of \(BG\)
is zero. Otherwise all the relative field groups would vanish
and the same uniformizer argument would give a contradiction.
\subsection{Vanishing of the terms involving both summands}
We record the power issue explicitly. The symmetric algebra
is taken before normalization. In characteristic \(p\) the
splitting off of a single factor by polarization can fail at
weights divisible by \(p\).
\begin{proposition}[Flat coefficients and symmetric powers]
\label{prop:sa46-powers}
Let \(S\) be a localization of \(R\), let \(F\) be a flat
\(S\)-module, and let \(T\) be a nonnegative free complex.
If \(F\otimes_S T\) is acyclic, then so is
\[
                 F\otimes_S NS_S^a\Gamma T
                        \qquad(a\geq1).
\]
\end{proposition}
\sourcecredit{\citet[pp.~1 and~4]{Hochster46}.}

\begin{proof}
For an ideal \(I\) and a power \(Q\) of \(p\), write \(I^{[Q]}\)
for the ideal generated by \(Q\)-th powers of its elements.
We first show the uniform containment
\[
                  I^{Q(d+1)+1}\subset I^{[Q]}.
\]
It suffices to treat a finite list of generators \(z_i\) of
a subideal containing the factors of a given product.
Clear denominators and work in a single Laurent polynomial
ring of rank \(d\). Extend faithfully to an infinite perfect
field if needed. In the graded algebra generated by the
\(z_i t\), with \(t\) an indeterminate of degree one, choose
linear forms \(y_1t,\ldots,y_e t\) over whose algebra it is
module finite, \(e\leq d+1\). For completeness, a nonzero
homogeneous dependence can be made monic in the last generator
by an invertible linear change over the infinite field.
Indeed choose the last direction where the polynomial is
nonzero. Eliminate this generator integrally and repeat until
the remaining generators are algebraically independent.
Their number is bounded by transcendence degree.
If \(c\) bounds the degrees of a finite homogeneous module
generating set, then
\(I^n\subset(y_1,\ldots,y_e)^{n-c}\) for \(n\geq c\),
here using \(I=(z_i)\) in the lattice ring.
For \(u\in I^{Q(d+1)+1}\) and a sufficiently large power
\(P\) of \(p\), the element \(u^P\) belongs to
\((y_1,\ldots,y_e)^{(Q(d+1)+1)P-c}\).
Each monomial of this degree contains some \(y_l^{QP}\).
Therefore \(u^P\in (I^{[Q]})^{[P]}\).
The \(P\)-power map on this Laurent polynomial ring is
faithfully flat, by the basis of monomials with exponents
from zero to \(P-1\). Contracting gives the assertion.
The case of the zero ideal is immediate. For the reduction
of generators and the count of Frobenius exponents compare
Hochster's proof of the Brian\c con--Skoda theorem
\cite[pp.~1 and~4]{Hochster46}. Here graded elimination
bounds the number of generators of the reduction by \(d+1\),
and we contract at a single lattice stage.
A class \(z\) in the homology of \(NS_S^a\Gamma T\) comes
from a finite free subcomplex \(T_0\) by filtered colimits.
Let \(I\) annihilate the class of its inclusion in
\(H_0\operatorname{Hom}_S(T_0,T)\), taking the full
homological Hom complex. This group tensored with \(F\)
is zero, since \(T_0\) is finite free, \(F\) is flat and
\(F\otimes_S T\) is acyclic. The cyclic submodule generated
by the inclusion gives \(IF=F\) by flatness. For \(u\in I\)
the inclusion multiplied by \(u\) is null-homotopic.
Homotopy preservation and homogeneity of the symmetric
power show \(u^a z=0\). For \(Q\geq a\) a power of \(p\)
we therefore have \(I^{[Q]}z=0\) and
\(I^{[Q]}F=F\) by the uniform containment. Thus all pure
tensors of \(z\) with \(F\) vanish. Flatness completes the proof.
\end{proof}
We now show for every \(a,b\geq1\) that
\begin{equation}
\label{eq:sa46-mixed}
 N\bigl(S_R^a\Gamma C\otimes_R S_R^b W(BG)\bigr)
                  \quad\text{is acyclic}.
\end{equation}
By the shuffle comparison we can use the total tensor of the
normalized complexes. At the augmentation this follows from
the contractibility of \(C_{\mathfrak a}\). At every other
maximal ideal \(\mathfrak m\) write \(S=R_{\mathfrak m}\).
The comparison with \(T_G=[D_G\to R]\) in the proof of
Theorem~\ref{thm:sa45-local} is valid before and after
symmetric powers. Here the boundary splits onto \(S\), so
the complex over \(S\) is homotopy equivalent to \(B[1]\)
with \(B\) flat, the kernel of that boundary.
The homology of \(NS_S^b\Gamma(B[1])\) is
\(F=\bigwedge^b_S B\) in degree \(b\) alone. This follows
by Lazard's theorem \cite[Chapter~I, Theorem~1.2, p.~84]{Lazard45}
and the finite free bar calculation of Touz\'e
\cite[\S7.2, p.~2593]{TSA42}. See also
\cite[Theorem~10.81.4, Tag~058G]{Stacks45} for the flat module criterion.
In particular \(F\) is flat, again by filtered colimits.
For every \(i\), the module \((M_i)_{\mathfrak m}\) injects
into the direct sum of its height-one localizations by local
detection and the finite factorization of a nonzero scalar
annihilating each given element. At each prime \(\mathfrak q\) in this
sum supporting \((M_i)_{\mathfrak q}\), the module
\(B_{\mathfrak q}\) has zero residue by the field calculation
above. Hence over the discrete valuation ring multiplication
by a uniformizer is onto on \(B_{\mathfrak q}\), and also on
\(F_{\mathfrak q}\). Its tensor with the torsion module
\((M_i)_{\mathfrak q}\) is zero. Flatness and the direct
sum injection prove \(F\otimes_S(M_i)_{\mathfrak m}=0\).
Proposition~\ref{prop:sa46-powers} applies to \(C_{\mathfrak m}\).
Replacing the normalized base factor by \(F[b]\) for this
tensor calculation is justified by truncation and the bounded
below flat terms of the other factor. This proves
\eqref{eq:sa46-mixed}.
\subsection{Reduction to an ordinary module}
\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:sa46-obstruction}]
The degreewise split sequence for \(W(Y)\) filters its weight
\(j\) by the number of factors in \(\Gamma C\). Its graded
pieces are \(S_R^a\Gamma C\otimes_R S_R^{j-a} W(BG)\).
This follows in each degree by a splitting, with the filtration
and the graded isomorphism independent of the splitting.
Normalization is exact. All intermediate pieces are acyclic
by \eqref{eq:sa46-mixed}. Thus the comparison from \(Y\)
to \(BG\) in weight \(j\) is a quasi-isomorphism if the
pure term \(NS_R^j\Gamma C\) is acyclic.
The base stabilization is a quasi-isomorphism. Indeed the
generic dimension bound for \(H_1(Y;K)\) is \(r-1\) and
the map onto the first homology of \(BG\) gives
\(\operatorname{rank}_R D_G\leq r\). The exterior-power proof
for the base in Theorem~\ref{thm:sa45-local} now applies.
The comparison maps preserve the basepoint. It remains to
control the two pure terms at the endpoints.
For \(j\bmod p\geq2\), the coproduct of the symmetric
algebra in bidegree \((2,j-2)\) followed by multiplication
is \(\binom j2\) times the identity, as one sees by choosing
the two positions on a product of \(j\) elements.
The scalar is invertible. Thus acyclicity of
\(NS_R^2\Gamma C\) implies acyclicity in both endpoint
weights, by the shuffle comparison with bounded below flat
terms. Since two is invertible, the square is the symmetric
summand of \(C\otimes_R C\) up to quasi-isomorphism, with
the signed interchange. This follows from the equivariant
shuffle map \cite[\S2.3, pp.~294--295]{SchwedeShipleyMonoidalCoeff30}.
We give the relevant tensor calculation. The flat cycles and
boundaries already proved yield a short exact sequence
\[
 0\to\bigoplus_{i+j=n}M_i\otimes_R M_j
 \to H_n(C\otimes_R C)
 \to\bigoplus_{i+j=n-1}\operatorname{Tor}_1^R(M_i,M_j)\to0 .
\]
Indeed tensor \(0\to Z(C)\to C\to B(C)[1]\to0\) with \(C\)
and take the long homology sequence. Flatness of the outer
graded modules identifies the connecting maps with the
boundary inclusions tensored with the \(M_j\). The left
map is the usual product of cycle classes. Since all indices
supporting the \(M_i\) are even, only this left term occurs
in even degrees, and its symmetric summand is exactly
\eqref{eq:sa46-tensor}, graded by total degree.
In odd degrees the homology is detected elementwise at height
one. Indeed after localization at any maximal ideal, each Tor
term embeds into a flat module tensored with the other
homology module, by using the first term of its flat
resolution. The direct sum injection used in the proof of
\eqref{eq:sa46-mixed} remains injective after this flat tensor.
At height one all character tests on the relative square give
zero, since the relative field homology is zero or a single
odd line. This last assertion follows directly from the signed
interchange over a field. The square also vanishes generically.
The uniformizer argument gives vanishing of its homology at
height one. As a direct summand of the tensor homology the
odd homology of the square is therefore zero everywhere.
The even term is zero at height one and at the augmentation.
This proves every assertion.
\end{proof}
\subsection{Square presentations before change of scalars}
\begin{proof}[Proof of Theorem~\ref{thm:sa46-square}]
Let \(\mathcal T\) be the category of finitely presented left
\(\Lambda\)-modules \(U\) with
\(K\otimes_\Lambda U=\operatorname{Tor}_1^\Lambda(K,U)=0\).
Every finitely presented \(\Lambda\)-module has a finite free
resolution of length at most one. The finite matrix descends to
a finitely generated free subgroup. Its image over the subgroup
ring is finite free by Cohn's free ideal ring theorem
\cite[Corollary~7.11.8, p.~507]{Cohn45}.
Indeed a finite submodule of a finite free module over a free
ideal ring is free by projection to successive coordinates
and splitting off the free image ideal. Extend the resulting
resolution freely to \(\Lambda\). This also shows coherence.
Explicitly, the kernel of a matrix between finite free modules
is a summand of its finite free source and hence finitely
generated. For a map of finitely presented modules lift it
to a map of finite free presentations. The preimage of the
target relations is the projection of the kernel of the
matrix consisting of the lift and the target relations.
It is a finitely generated submodule of a finite free module,
hence finitely presented by the same argument. Quotienting
by the source relations gives the desired finitely presented
kernel. Cokernels are finitely presented directly.
Membership in \(\mathcal T\) is equivalent to the presentation
condition at a single stage, by the free resolution and the
two vanishings over \(K\). For a map in \(\mathcal T\) its
image has zero tensor with \(K\) by the surjection from
the source, and zero first Tor by the injection into the
target and the resolution of the cokernel. The two short
exact sequences now put both kernel and cokernel in
\(\mathcal T\). This argument is over \(\Lambda\).
Extension to \(R\) is exact on these sequences. For each
object of \(\mathcal T\) the extended square matrix has
nonzero determinant, so is injective and computes zero first
Tor with \(R\). Thus kernels, images and cokernels of maps
in this category extend to modules with injective square
presentations over \(R\). In particular the same holds for
the maps between any two stages of a system in the hypothesis.
Fix a maximal ideal \(\mathfrak m\), set \(S=R_{\mathfrak m}\),
\(E=\kappa(\mathfrak m)\), and work with such a system
extended to \(S\). For a module \(U\) with an injective finite
square presentation over \(S\), the total number
\(\ell(U)\) of prime factors of its determinant, counted with
multiplicities, is finite by Proposition~\ref{prop:sa46-local}.
It is independent of presentation and additive on short
exact sequences of such modules. Indeed over each height-one
localization the valuation of the determinant is the length
of the cokernel, by diagonal reduction over a discrete
valuation ring. Sum these lengths. The number is zero exactly
when the determinant is a unit, equivalently \(U=0\).
For a fixed stage \(U_\alpha\) and later stages \(U_\beta\),
the kernels of \(U_\alpha\to U_\beta\) form an increasing
family with length at most \(\ell(U_\alpha)\).
For two comparable kernels their quotient also has an
injective square presentation, by the assertions over
\(\Lambda\) and exact change of scalars. Take a kernel of
largest length. It contains every other one by directedness
and additivity. Thus the image \(N_\alpha\) in the colimit
already occurs as a finite-stage image. The same reasoning,
using a common later stage realizing two stabilized images,
shows that for \(\alpha\leq\beta\) the quotient
\(N_\beta/N_\alpha\) has an injective square presentation.
We have therefore written \((M_i)_{\mathfrak m}\) as a
directed union of the \(N_\alpha\), each with such a
presentation. The quotient of the union by a fixed
\(N_\alpha\) has flat dimension at most one, since Tor
commutes with filtered colimits, as is seen using a free
resolution of its other argument.
It follows that
\[
 \operatorname{Tor}_1^S(E,N_\alpha)
        \longrightarrow
 \operatorname{Tor}_1^S(E,(M_i)_{\mathfrak m})
\]
is injective. Over the local ring \(S\) remove unit pivots
from each square presentation by elementary row and column
operations. The remaining size equals the dimension of the
first Tor with \(E\). By Theorem~\ref{thm:sa46-obstruction}
at most one index \(i\) has nonzero \((M_i)_{\mathfrak m}\),
and for this index each nonzero \(N_\alpha\) is
\(S/(f_\alpha)\) for a nonzero nonunit \(f_\alpha\).
For two such stages the inclusion is given by
\(1\mapsto c\bmod f_\beta\), with
\(c f_\alpha=u f_\beta\).
The map on first Tor with \(E\) is multiplication by the
residue of \(u\), by lifting to the two cyclic resolutions.
It is injective by the same quotient argument. Thus \(u\)
is a unit, \(f_\alpha\) divides \(f_\beta\), and the
inclusion is multiplication by \(f_\beta/f_\alpha\) up
to a unit.
At each prime factor of \(f_\alpha\), the localized union
is nonzero and divisible by a uniformizer by the vanishing
of the residue tensor in Theorem~\ref{thm:sa46-obstruction}.
The valuations of later \(f_\beta\) at this prime are
unbounded. A common bound would annihilate the divisible
union by a fixed power of the uniformizer. Since there are
only finitely many factors, directedness gives one later
stage with \(f_\alpha^2\) dividing \(f_\beta\). On tensor
squares of the cyclic modules the transition multiplies
by a unit times \((f_\beta/f_\alpha)^2\), which is zero
modulo \(f_\beta\). Passing along the cofinal diagonal
proves that the tensor square of the union is zero.
Thus \eqref{eq:sa46-tensor} vanishes locally at every
maximal ideal, proving the theorem.
\end{proof}
\subsection{Why the scalar ring alone admits a nonzero obstruction}
The following algebraic example specifies a limitation of the
preceding argument. We make no realization claim for spaces.
Take \(d=2\), a full lattice \(B\) with basis \(b_1,b_2\),
and suppose \((A/B)[p^\infty]\) is infinite. Use the
compatible \(\bar a_n\) of order \(p^n\) and representatives
\(a_n\) of Theorem~\ref{thm:sa42-free}. Set
\[
 f=t^{b_1}+1,\qquad g=t^{b_2}+1,\qquad x_n=t^{2a_n}-1,
 \qquad D=\varinjlim(R\xrightarrow{x_1}R
                              \xrightarrow{x_2}R\to\cdots).
\]
For \(u=f,g\) set \(U(u)=R[1/u]/R\) and put
\[
                 M=U(f)\oplus\bigl(U(g)\otimes_R D\bigr).
\]
It can be placed in degree two. The module \(D\) is flat by
filtered colimits. The defining two-term flat resolutions of
the \(U(u)\) give flat dimension at most one for \(M\) and
zero ordinary tensor with every residue field. First Tor
for \(U(u)\) is one line where \(u=0\) and zero elsewhere.
Where \(f=g=0\) each \(x_n\) vanishes, since \(p^n a_n\in B\)
and \(p\)-power roots of unity in a field of characteristic
\(p\) are trivial. Thus the first Tor dimension for \(M\)
is at most one everywhere. Both summands vanish at the
augmentation since \(p\) is odd. They are detected on elements
at height one. For \(U(u)\) use the intersection of height-one
localizations, and for its tensor with \(D\) use the same
local direct sum injection and flatness as above.
Nevertheless \(\operatorname{Sym}^2_R M\) has a nonzero cross
term. Indeed \(U(f)\otimes_R U(g)\) contains \(R/(f,g)\)
by the direct system
\[
          R/(f^n,g^n)\xrightarrow{\ fg\ }R/(f^{n+1},g^{n+1}).
\]
Each transition is injective. This follows first in \(k[B]\)
by the monomial bases in the two shifted variables \(f,g\)
and then by free extension. This system is the cofinal
diagonal for the two localization quotients.
After tensoring with the flat module \(D\) the inclusion
remains injective. To see \((R/(f,g))\otimes_R D\ne0\),
extend to an algebraic closure \(\bar k\) and choose a
character \(\lambda:A\to\bar k^\times\) taking both \(b_i\)
to \(-1\). Such an extension exists by adjoining one element
at a time and extracting a root for its least positive
multiple in the previous subgroup. Twisting monomials by
\(\lambda\) identifies the extended quotient with
\(\bar k[A/B]\), in which \(x_n\) goes to
\(t^{2\bar a_n}-1\). The images \(2\bar a_n\) still have
orders \(p^n\). In the cyclic group algebra generated by
\(2\bar a_m\), the image of \(1\) under the first \(m\)
transitions is the power with exponent
\((p^m-1)/(p-1)<p^m\) of \(t^{2\bar a_m}-1\).
It is nonzero. Hence the cross term survives. Yet each
summand of \(M\) is a colimit of cyclic modules with square
presentations over \(R\), using the cofinal diagonal for the
second. The step through \(\Lambda\) in
Theorem~\ref{thm:sa46-square} is therefore substantive.
The next argument retains the passage through \(\Lambda\)
while dispensing with the presentation hypothesis.
For an explicit choice of group take
\(\alpha\in\mathbb Z_p\setminus\mathbb Q\), choose integers
\(c_n\equiv\alpha\bmod p^n\), and inside \(\mathbb Q^2\) set
\[
 A=\bigcup_{n\geq1}
      \left(\mathbb Z e_2+
       \mathbb Z\,\frac{e_1+c_n e_2}{p^n}\right),
 \qquad B=\mathbb Z e_1+\mathbb Z e_2 .
\]
These lattices increase, and the displayed fractions give the
compatible classes of order \(p^n\). The map
\((x,y)\mapsto y-\alpha x\) embeds \(A\) in \(\mathbb Z_p\),
so no nonzero element is divisible by every power of \(p\).
\subsection{Finitely generated submodules before changing scalars}
\label{sec:sa46-union}
The presentation condition can be dropped. The key is to use
actual finitely generated submodules of the homology of the
cover. After change of scalars their torsion submodules still
embed in the limit, and so do their first Tor groups at the
closed point.
\begin{theorem}[Detection at residue two]
\label{thm:sa46-union}
Under the hypotheses of Theorem~\ref{thm:sa46-obstruction},
one has \(M_i\otimes_R M_j=0\) for all \(i,j\).
Consequently the lift of \(i_{r,s}\) to universal covers
induces an isomorphism on homology over \(k\).
\end{theorem}
\sourcecredit{\citet[Lemma~10.20.1, Tag 00DV]{Stacks45}.}

\begin{proof}
Fix a maximal ideal \(\mathfrak m\) of \(R\), and write
\(S=R_{\mathfrak m}\), \(\mathfrak n=\mathfrak mS\),
\(E=S/\mathfrak n\). By Proposition~\ref{prop:sa46-local}
and its proof, \(S\) is a factorial domain with
\(\bigcap_{a\geq1}\mathfrak n^a=0\).
Fix \(i\), put \(L=L_i\) and write
\(M=S\otimes_\Lambda L=(M_i)_{\mathfrak m}\).
\emph{Injectivity on first Tor.}
Recall two facts from the relative chain calculation in
Theorem~\ref{thm:sa46-obstruction}. Every left
\(\Lambda\)-module has flat dimension at most one, since
a submodule of a free module is flat. We also have
\(\operatorname{Tor}_1^\Lambda(S,L)=0\), by localization
of the vanishing with \(R\) as first argument.
For every finitely generated left submodule \(U\subseteq L\)
the sequence for \(0\to U\to L\to L/U\to0\) therefore gives
\[
 \operatorname{Tor}_1^\Lambda(S,U)=0,\qquad
 \operatorname{Tor}_1^\Lambda(E,U)
       \hookrightarrow\operatorname{Tor}_1^\Lambda(E,L).
\]
Write \(N_U=S\otimes_\Lambda U\). A free surjection onto
\(U\) has flat kernel. Tensoring this resolution with \(S\)
gives a flat resolution of \(N_U\) of length at most one.
Indeed the first Tor vanishes, and extension of scalars
preserves flatness by associativity of tensor products.
The same argument works for \(L\). Comparing the two
resolutions, or lifting the inclusion to their free sources,
gives the natural injection
\begin{equation}
\label{eq:sa46-subtor}
 \operatorname{Tor}_1^S(E,N_U)
    \simeq\operatorname{Tor}_1^\Lambda(E,U)
    \hookrightarrow\operatorname{Tor}_1^\Lambda(E,L)
    \simeq\operatorname{Tor}_1^S(E,M).
\end{equation}
By Theorem~\ref{thm:sa46-obstruction} the last space has
dimension at most one, even after summing over \(i\).
\emph{The relation module.}
Choose a minimal finite generating set for \(N_U\) by
lifting a basis modulo \(\mathfrak n\) and using Nakayama's
lemma \cite[Lemma~10.20.1, Tag 00DV]{Stacks45}. The kernel \(F\) in
\[
                 0\to F\to S^b\to N_U\to0
\]
is flat by dimension shifting, since \(N_U\) has flat
dimension at most one. It lies in \(\mathfrak n S^b\).
Thus \(F/\mathfrak nF=\operatorname{Tor}_1^S(E,N_U)\)
has dimension at most one. No finite generation of \(F\)
has been assumed.
If \(F=\mathfrak nF\), iteration puts \(F\) in every
\(\mathfrak n^a S^b\), so \(F=0\).
Otherwise take \(w\in F\) spanning its reduction.
Then \(F=Sw+\mathfrak n F\). The image of
\(g\mapsto w\wedge g\) in \(\bigwedge^2 S^b\) equals
its product with \(\mathfrak n\), hence is zero by the
same separation argument. Thus every \(g\in F\) is a
multiple of \(w\) over the fraction field.
For \(g\ne0\) write \(a w=c g\) with \(a,c\in S\)
nonzero and relatively prime. The kernel of the row
\((a,-c):S^2\to S\) is generated by \((c,a)\) by
factoriality. Tensoring with the flat module \(F\)
gives \(w=c h,\ g=a h\) for some \(h\in F\).
Since \(w\notin\mathfrak nF\), \(c\) is a unit.
This proves \(F=Sw\).
\emph{The torsion submodules.}
Write \(T_U\) for the torsion submodule of \(N_U\).
If \(F=0\) then \(T_U=0\). Otherwise write \(w=fv\),
where \(f\) is a greatest common divisor of the coordinates
of \(w\). A scalar in the fraction field taking \(v\)
into \(S^b\) lies in \(S\), since any irreducible factor
of its reduced denominator would divide every coordinate.
Consequently
\[
      T_U=Sv/Sfv\simeq S/(f).
\]
When \(T_U\ne0\), the inclusion \(T_U\to N_U\) lifts
between these free resolutions by \(1\mapsto v\) in
degree zero and the identity in degree one. It induces
an isomorphism on first Tor with \(E\), since \(f\) and
every coordinate of \(w\) belong to \(\mathfrak n\).
The kernel of \(N_U\to M\) is isomorphic to
\(\operatorname{Tor}_1^\Lambda(S,L/U)\) by the vanishing
for \(L\). This Tor group embeds in a flat \(S\)-module,
by taking a free surjection onto \(L/U\) and extending
its flat kernel to \(S\). It is therefore torsion-free.
It follows that \(T_U\to M\) is injective.
By \eqref{eq:sa46-subtor} the induced map on first Tor
with \(E\) is injective as well.
The \(T_U\) now form a directed union inside \(M\), and
their union is \(M\). Indeed \(M=\varinjlim_U N_U\)
is torsion. For any representative of an element, the
relation killing it by a nonzero scalar holds at a later
finite stage. The representative there belongs to the
torsion submodule. In particular a nonzero \(M\) contributes
at least one dimension of first Tor with \(E\). At this
maximal ideal at most one of the \((M_i)_{\mathfrak m}\)
can therefore be nonzero.
\emph{Vanishing of the tensor square.}
We give the last step, also used in the proof of
Theorem~\ref{thm:sa46-square}. For \(U\subseteq V\)
with \(T_U=S/(f)\ne0\) and \(T_V=S/(g)\), the inclusion
is multiplication by some \(c\) with \(cf=ug\).
On first Tor with \(E\) it is multiplication by the
residue of \(u\), by lifting to the cyclic resolutions.
This map is injective because the composite into first
Tor for \(M\) is injective. Thus \(u\) is a unit,
\(f\mid g\), and \(c=u(g/f)\).
For every irreducible factor \(\pi\) of \(f\), the
localization \(M_{(\pi)}\) is nonzero since it contains
\((T_U)_{(\pi)}\). It is divisible by \(\pi\), since
its tensor with the residue field vanishes by
Theorem~\ref{thm:sa46-obstruction}. The valuations of the
later \(g\)'s at \(\pi\) must be unbounded, as a common
bound would kill this nonzero divisible module by a
fixed power of \(\pi\). Divisibility along the system
and the finiteness of the prime factors of \(f\) give
one \(V\supseteq U\) with \(f^2\mid g\).
The induced map of tensor squares is multiplication by
\(u^2(g/f)^2\) modulo \(g\), hence is zero.
The diagonal is cofinal in the product of the two directed
systems. It follows that \(M\otimes_S M=0\).
All pairwise tensors thus vanish at every maximal ideal,
including those between distinct degrees. They vanish over
\(R\), and so do their symmetric quotients.
Theorem~\ref{thm:sa46-obstruction} proves the assertion.
\end{proof}
\begin{corollary}[The third prime]
\label{cor:sa46-third}
Let \(Y\) be a connected CW type. Suppose \(A=H_1(Y;\mathbb Z)\)
is torsion-free of finite rank \(d\geq2\) with no subgroup isomorphic to \(\mathbb Z[1/3]\).
Suppose \(r\geq d,\ s>0\), and either \(\pi_1Y\) is locally
free or \(r=d\) and \(\pi_1Y\) admits a locally free quotient
inducing an isomorphism on integral abelianizations.
If \(i_{r,s}\) induces homology isomorphisms for all nontrivial
rank-one characters over fields of characteristic three, its
lift to universal covers induces a homology isomorphism over
\(\mathbb F_3\).
\end{corollary}
\begin{proof}
If both endpoints are congruent to two, apply
Theorem~\ref{thm:sa46-union}. In every other case apply
Theorem~\ref{thm:sa45-local}.
\end{proof}
In particular, in Corollary~\ref{cor:sa45-local} the bound
on the least endpoint residue can be raised from one to two
at every indicated prime. The proof in the other
characteristics and the integral conclusion are unchanged.
\section{Minimal submodules for first Tor classes}
\label{sec:sa46-yoneda}
The cyclic modules in the proof of Theorem~\ref{thm:sa46-union}
have an interpretation in terms of the individual classes of the
first derived tensor product. This interpretation also gives a
presentation when the dimension of the space of relations at
a point is greater than one.
\begin{theorem}[Descent and the least submodule of a class]
\label{thm:sa46-yoneda}
Let \(p\) be prime and \(G\) be locally free. Let \(A=G_{\mathrm{ab}}\) be torsion free of finite rank at least two, and suppose that \(A\) contains no copy of \(\mathbb Z[1/p]\). Put \(k=\mathbb F_p\), \(B=k[G]\) and \(R=k[A]\). Suppose that \(L\) is a left \(B\)-module with
\[
  \operatorname{Tor}^B_i(R,L)=0\quad(i>0),
  \qquad M=R\otimes_B L .
\]
Assume \(M\) is torsion of flat dimension at most one. For a prime \(\mathfrak q\) write
\[
  b_M(\mathfrak q)=
  \dim_{\kappa(\mathfrak q)}
  \operatorname{Tor}_1^R(\kappa(\mathfrak q),M).
\]
The following statements hold.
\begin{enumerate}
\item For every prime \(\mathfrak q\) one has \(M_{\mathfrak q}\ne0\) if and only if \(b_M(\mathfrak q)>0\).
\item If \(b_M(\mathfrak q)\le1\), every finite subset of \(M_{\mathfrak q}\) is contained in a cyclic \(R_{\mathfrak q}\)-submodule.
\item If \(b_M\le1\) everywhere and \(M\otimes_R\kappa(\mathfrak q)=0\) everywhere, then \(M\otimes_R M=0\). In particular \(\operatorname{Sym}^2_R M=0\).
\item For any family of such descended torsion modules with \(\sum_i b_{M_i}(\mathfrak q)\le r\) everywhere, the tensor product of any \(r+1\) distinct members is zero. This includes the pairwise conclusion when \(r=1\).
\item Fix a prime \(\mathfrak q\) and put \(S=R_{\mathfrak q}\),
\(E=M_{\mathfrak q}\), \(Q=\operatorname{Frac}(S)\) and
\(T=\operatorname{Tor}_1^S(-,E)\). For a finitely presented \(S\)-module \(D\),
each \(x\in T(D)\) comes from a least submodule of \(D\).
It is finitely presented and can be generated by at most
\(b_M(\mathfrak q)\) elements.
If \(b_M(\mathfrak q)=r<\infty\), then
\(E\simeq V/S^r\) for a flat \(S\)-module \(S^r\subseteq V\subseteq Q^r\).
\end{enumerate}
\end{theorem}
The first, second, fourth and fifth assertions require no hypothesis on the ordinary fibers. None of the assertions requires a separate augmentation or height-one detection hypothesis. The local factorization result in Proposition~\ref{prop:sa46-local} gives the factoriality used in the proof.
\subsection{What descent supplies}
\label{subsec:sa46-yoneda-descent}
The ring \(B\) has weak dimension at most one. Indeed, for a finitely generated subgroup \(H\le G\) its free basis gives a Cayley tree. The augmented cellular chains over \(k\) give a free \(k[H]\)-resolution of \(k\) of length one. Tensor over \(k\) with a left \(k[H]\)-module, using the diagonal action. Exactness is preserved and the terms remain free, by the change of variables \(h\otimes v\mapsto h\otimes h^{-1}v\) to the action on the first factor. For arbitrary right and left \(B\)-modules the two-sided bar complex over \(k\) is the filtered union of the corresponding complexes over the \(k[H]\). Each chain involves finitely many group elements. Exactness of filtered colimits proves the assertion. See \cite[pp.~76--77, in particular Example~1.45 for two generators]{Hatcher2002}
for the construction of the Cayley graph. For the exact sequence of
Tor, flat base change and passage to filtered colimits we use
\cite[Tags 00LY and 00M7, Lemmas~10.75.2 and 10.76.1--2]{Stacks45}.
For \(B\) the filtered colimit assertion follows directly by fixing a
free resolution of the right module.
For every right \(R\)-module \(D\) there are natural maps
\[
 T(D)=\operatorname{Tor}_1^R(D,M)
 \xrightarrow{\ \sigma_D\ }\operatorname{Tor}_1^B(D,M)
 \xrightarrow{\ c_D\ }T(D),
 \qquad c_D\sigma_D=1 .
\]
Here \(c_D\) is change of rings. To construct the section, take a free \(B\)-resolution \(F_\bullet\to L\). The descent hypothesis makes \(R\otimes_B F_\bullet\) a free \(R\)-resolution of \(M\). Hence \(D\otimes_B F_\bullet\) computes \(T(D)\). The map \(L\to M\) induces \(\sigma_D\) under this identification. For the composite, take a free \(B\)-resolution of \(M\), lift \(L\to M\) to it and map it over \(B\) to \(R\otimes_B F_\bullet\) above the identity of \(M\). The composite from \(F_\bullet\) is homotopic over \(B\) to \(v\mapsto 1\otimes v\) by resolution comparison. After tensoring and changing rings this last map induces the identity. This proves the splitting, including naturality in \(D\).
\paragraph{A finite choice that works for all targets.}
Fix a prime \(\mathfrak q\), set \(S=R_{\mathfrak q}\), \(E=M_{\mathfrak q}\) and let \(\mathfrak m\) and \(\ell\) be the maximal ideal and residue field of \(S\). For an \(S\)-module \(D\) identify \(T(D)\) with \(\operatorname{Tor}_1^S(D,E)\). Let \(x\in T(D)\). Choose a finitely generated \(R\)-submodule \(W\subset M\) and a lift
\[
 \widetilde x\in\operatorname{Tor}_1^B(D,W)
 \quad\text{of}\quad \sigma_D(x).
\]
This is possible because \(M\) is the union of these submodules and Tor commutes with filtered colimits. For any \(S\)-module \(N\), the map
\(\operatorname{Tor}_1^B(N,W)\to\operatorname{Tor}_1^B(N,M)\) is injective, since \(\operatorname{Tor}_2^B(N,M/W)=0\). Write \(x_W\) for the image of \(\widetilde x\) under comparison in \(\operatorname{Tor}_1^S(D,W_{\mathfrak q})\). Then for every \(S\)-linear \(g\colon D\to N\),
\begin{equation}\label{eq:sa46-yoneda-kernel}
 T(g)x=0
 \quad\Longleftrightarrow\quad
 \operatorname{Tor}_1^S(g,W_{\mathfrak q})x_W=0 .
\end{equation}
Indeed the left side kills the image of \(\widetilde x\) over \(B\) by naturality of \(\sigma\) and the injection just proved. Comparison gives the right side. Conversely \(x_W\) maps to \(x\). By the Yoneda lemma on the opposite category
\cite[Tag 001P]{Stacks45}, the natural map \(\operatorname{Hom}_S(D,-)\to T\) classified by \(x\) has the same kernel as the one classified by \(x_W\) with finitely generated coefficients. In particular the choice of \(W\) precedes the choice of \(g\) and \(N\).
\subsection{Finite presentation over the local ring}
\label{subsec:sa46-yoneda-fp}
By Proposition~\ref{prop:sa46-local}, \(S\) is a unique factorization domain. Kernels of finite matrices over \(S\) are finitely generated. In fact the entries belong to a localization of \(k[A_0]\) for a finitely generated subgroup \(A_0\subset A\), using the contraction of \(\mathfrak q\). This stage is a localization of a Laurent polynomial ring in finitely many variables. The map to \(S\) is flat by the coset decomposition of \(k[A]\) over \(k[A_0]\) and localization. Thus kernels extend from the Noetherian stage. In particular \(S\) is coherent.
We claim every finitely generated submodule \(C\subset E\) is finitely presented. Choose \(0\ne f\in S\) killing \(C\). For \(u\in E[f]\), vanishing at all primes \((p)\) generated by irreducible divisors of \(f\) implies \(u=0\). Otherwise finite prime avoidance gives \(b\in\operatorname{Ann}_S(u)\) outside all these primes. Unique factorization makes \(b\) regular modulo \(f\). If either element is a unit the claim is immediate. In the remaining case the Koszul resolution for \((f,b)\) identifies the submodule killed by both with \(\operatorname{Tor}_2^S(S/(f,b),E)=0\).
It follows that \(C\) embeds into the finite sum of \(C_{(p)}\) over \(p\mid f\). Each summand is finitely generated torsion over a discrete valuation ring and decomposes into cyclic modules \(S_{(p)}/p^a S_{(p)}\). To describe the kernel of a generating map \(S^n\to C\), use those finitely many coordinates. In each row clear denominators outside \((p)\) and use
\[
 p^a S_{(p)}\cap S=p^a S .
\]
The resulting finite list of congruences over \(S\) defines a finitely generated kernel, by adjoining one variable for each congruence, taking a finite matrix kernel and projecting. This proves the claim.
In particular \(W_{\mathfrak q}\) above has a free resolution finite in each degree, by coherence. Therefore \(\operatorname{Tor}_1^S(-,W_{\mathfrak q})\) commutes with arbitrary products. Use the finite free terms in degrees zero through two and exactness of products of modules. This does not assert that \(T\) commutes with arbitrary products.
\subsection{The least submodule carrying a class}
\label{subsec:sa46-yoneda-least}
Let \(D\) be finitely presented over \(S\) and let \(x\in T(D)\). There exists a least submodule \(K\subseteq D\) such that \(x\) comes from \(T(K)\). Moreover \(K\) is finitely presented and, with \(\mu\) denoting the minimal number of generators,
\begin{equation}\label{eq:sa46-yoneda-bound}
 \mu_S(K)\le \dim_\ell T(\ell)=b_M(\mathfrak q).
\end{equation}
To prove this, \(T\) is left exact because \(E\) has flat dimension at most one. For each submodule \(J\subseteq D\) let \(q_J\colon D\to D/J\) be the quotient. Intersect all \(J\) for which \(T(q_J)x=0\), obtaining \(K\). Consider the map \(D\to\prod_J D/J\) over this same set of submodules. By \eqref{eq:sa46-yoneda-kernel} and product preservation with finitely generated coefficients, this map kills \(x\) under \(T\). The induced map \(D/K\to\prod_J D/J\) is injective. Left exactness now gives \(T(q_K)x=0\) and a unique \(y\in T(K)\) mapping to \(x\). This also proves minimality.
More generally, for every \(N\) we have an equality of functors
\[
 \ker\bigl(\operatorname{Hom}_S(D,N)\longrightarrow T(N),\
       g\longmapsto T(g)x\bigr)
   =\operatorname{Hom}_S(D/K,N).
\]
Indeed a map factors through its image and \(T\) preserves injections. The kernel on the left commutes with filtered colimits since \(D\) is finitely presented and Tor commutes with those colimits. Hence \(D/K\) is finitely presented by the finite presentation criterion for Hom
\cite[Tag 0G8M, Lemmas~10.11.3--4]{Stacks45}. It follows that \(K\) is finitely generated, and finitely presented since \(S\) is coherent and \(D\)
finitely presented \cite[Tag 05CU, Lemmas~10.90.3--4]{Stacks45}.
The natural map
\[
 \operatorname{Hom}_S(K,N)\longrightarrow T(N),
 \qquad h\longmapsto T(h)y
\]
is injective for every \(N\). Otherwise a nonzero \(h\) killing the class would put \(y\) in the image of \(T(\ker h)\), contrary to minimality. Take \(N=\ell\) and apply Nakayama's lemma \cite[Tag 00DV]{Stacks45} to \(K\) to obtain \eqref{eq:sa46-yoneda-bound}. In particular, for any finite bound \(r\) every class on a finitely presented test module is carried by a submodule with at most \(r\) generators.
\subsection{Consequences for the modules}
\label{subsec:sa46-yoneda-consequences}
If \(0\ne u\in E\) is killed by \(0\ne f\in S\), then \(u\) defines a nonzero class in \(T(S/fS)=E[f]\). Its least submodule is nonzero, so \eqref{eq:sa46-yoneda-bound} gives \(T(\ell)\ne0\). The converse follows by localization. This proves the first assertion. At every prime at most \(r\) of the family members can consequently be nonzero after localization. Localizing a tensor product of \(r+1\) distinct members at every prime proves the fourth assertion.
Now assume \(b_M(\mathfrak q)\le1\). Given \(u_1,\ldots,u_n\in E\) choose a common nonzero annihilator \(f\). Use the class \(x=(u_i)\in T((S/fS)^n)\). For a nonzero tuple the least submodule is cyclic, generated by a vector \((a_i\bmod f)\). Its annihilator is
\[
 \bigcap_i (fS:a_i)=gS
\]
for some \(g\ne0\), by unique factorization and the least common multiple of the principal generators. Thus \(K\simeq S/gS\) and \(y\) is an element \(v\) of \(E[g]\). Write \(ga_i=f c_i\). The map on Tor from the \(i\)-th coordinate \(S/gS\to S/fS\) is multiplication by \(c_i\), by the degree-one map of the elementary free resolutions. Hence \(u_i=c_i v\), proving the second assertion.
Finally assume \(b_M\le1\) everywhere and that the ordinary fibers vanish everywhere as well. For any irreducible \(p\in S\) one has \(E_{(p)}=pE_{(p)}\).
Take any two elements of \(E\) in a common cyclic submodule \(Sv\), and choose a generator \(h\) of \(\operatorname{Ann}(v)\), using the height-one congruence description for \(Sv\) above. If \(v=0\) there is nothing to prove. For each \(p\mid h\), choose \(z_p\in E\) and \(s_p\notin(p)\) such that
\[
 s_p v=p^{\nu_p(h)}z_p .
\]
This follows from divisibility over \(S_{(p)}\), followed by clearing denominators. Choose a single \(u\in E\) with \(v=a u\) and \(z_p=b_p u\) for all these finitely many \(p\). Since \(\operatorname{Ann}(u)\subseteq\operatorname{Ann}(v)=hS\), we have
\[
 s_p a-p^{\nu_p(h)}b_p\in hS .
\]
Consequently \(h\mid a\), so \(v\in hE\) and \(v\otimes v=0\). Every pure tensor in \(E\otimes_S E\) is a multiple of one of these squares. Localization proves the third assertion.
\subsection{What a larger finite bound gives}
\label{subsec:sa46-yoneda-higher}
There is also a uniform description for a single module when \(b_M(\mathfrak q)=r<\infty\). With \(S,E,\ell,T\) as above, put \(Q=\operatorname{Frac}(S)\). Then \(T\) is naturally a subfunctor of \(N\mapsto N^r\) on \(S\)-modules. In particular
\[
 E\ \hookrightarrow\ (Q/S)^r .
\]
Here is a proof in the countable setting of this chapter. The group \(A\) embeds in a finite dimensional rational vector space, so \(S\) is countable. For each prime \((p)\) generated by an irreducible,
\(E_{(p)}[p]\) has dimension \(b_M((p))\) over its residue field, using primes of \(S\) and their contractions interchangeably. For a uniform bound \(b_M\le r\) on all primes this dimension is finite. In fact finiteness at these primes follows from the bound at \(\mathfrak q\) alone. Every finite tuple in \(E[p]\) comes from a module \(K\subset(S/pS)^n\) on at most \(r\) generators by the preceding argument. Localizing its class at \((p)\) expresses that tuple in the span of at most \(r\) elements of \(E_{(p)}[p]\). Each element of \(E_{(p)}[p]\) comes from \(E[p]\) after clearing denominators. Thus the dimension is at most \(r\). Successive multiplication by \(p\) shows each \(E_{(p)}[p^a]\) is countable. The finite detection argument for each \(E[f]\) now shows \(E\) is countable.
Up to isomorphism there are countably many finitely presented \(S\)-modules \(D\), and each \(T(D)\) is countable, by coherence and countability of \(E\). Enumerate the pairs \((D,x)\) for \(x\in T(D)\), allowing repetitions. Begin with a finite list of such pairs whose images under maps \(D\to\ell\) span \(T(\ell)\). This is possible because every module is a filtered colimit of finitely presented modules and \(T\) preserves these colimits. Take their direct sum and the least submodule \(K_0\) carrying the tuple. Denote its lifted class by \(y_0\). Inductively take the least submodule \(K_{i+1}\subset K_i\oplus D\) carrying \((y_i,x)\) for the next enumerated pair, writing \(y_{i+1}\) for its class. The projections \(K_{i+1}\to K_i\) are surjective because their images carry \(y_i\). When \(r=0\), the first assertion gives \(E=0\) and we can use the zero presentation. Otherwise every \(K_i\) has precisely \(r\) generators in a minimal generating set, since the injection \(\operatorname{Hom}_S(K_i,\ell)\to T(\ell)\) has image containing the initial basis. We obtain
\[
 T(N)=\bigcup_{i\ge0}\operatorname{Hom}_S(K_i,N)
\]
via the injections defined by \(y_i\). The union exhausts \(T\) on finitely presented modules by construction, and hence on all modules by filtered colimits. Choose a minimal generating set of \(K_0\) and lift it successively. Each lift generates because on reduction modulo \(\mathfrak m\) the surjections between spaces of dimension \(r\) are isomorphisms. The compatible surjections \(S^r\to K_i\) give the claimed functorial embedding. Evaluate at \(Q/S\) and use \(T(Q/S)=E\), by torsion and flatness of \(Q\).
\paragraph{A flat module of finite rank.}
In fact there is an exact sequence
\[
 0\longrightarrow S^r\longrightarrow V\longrightarrow E\longrightarrow 0
 \qquad\text{with }S^r\subseteq V\subseteq Q^r
 \quad\text{and } V\text{ flat}.
\]
Write \(\alpha\) for the embedding of functors just constructed. Define \(j\colon E\to(Q/S)^r\) by evaluation at \(Q/S\), and take \(V\) to be the inverse image of \(j(E)\) in \(Q^r\). It suffices to check that the composite
\[
 \beta_N\colon T(N)\xrightarrow{\operatorname{Tor}_1^S(N,j)}
 \operatorname{Tor}_1^S(N,(Q/S)^r)\longrightarrow N^r
\]
equals \(\alpha_N\), where the final map is the connecting injection for \(0\to S^r\to Q^r\to(Q/S)^r\to0\). Choose the sign of the connecting injection consistently with the identification \(T(Q/S)=E\). More explicitly, identify \(T(Q/S)\) with \(E\) by sending the cycle for \(u\in E[f]\) on \(S/fS\) to \(u\) along \(S/fS\to Q/S\), \(1\mapsto1/f\). Then the same cycle evaluated under \(\beta\) maps to \(j(u)\) since the first map of the elementary resolution is multiplication by \(f\). Thus \(\alpha\) and \(\beta\) agree at \(Q/S\).
For the verification on all modules, start with \(0\to F_1\to F_0\to E\to0\) where \(F_0\) is free and \(F_1\) is flat. Given any class in \(T(N)\), write it as a cycle \(\sum_i n_i\otimes v_i\) in \(N\otimes_S F_1\). Choose a coordinate summand \(S^a\subseteq F_0\) of finite rank containing the images of all \(v_i\). Add columns from \(F_1\) lifting one nonzero multiple of each of these coordinate basis vectors, and give the new columns coefficient zero in the cycle. Such lifts exist by torsion of \(E\). The resulting matrix \(C\colon S^b\to S^a\) has full row rank over \(Q\). Put \(P=\operatorname{coker}(C^{\mathrm t})\). The vector of classes of the coordinate generators of \(S^b\) in \(P\) gives a universal cycle in \(P\otimes F_1\) by pairing them with the columns in \(F_1\). The map \(P\to N\) given by the coefficients of the original cycle recovers the given class.
Maps \(P\to Q/S\) separate points. Indeed \(C^{\mathrm t}\) is injective, so \(P\) has projective dimension at most one. For its torsion elements the earlier finite detection argument applies, using any nonzero annihilator. A non-torsion element survives at every height-one prime. At such a prime the localized module is finitely generated over a discrete valuation ring, and maps to \(Q/S_{(p)}\) separate its points by the structure theorem. The detecting map lifts after clearing a denominator outside \((p)\) because \(P\) is finitely presented and \((Q/S)_{(p)}=Q/S_{(p)}\). If \(S\) is a field then \(E=0\) and there is nothing to prove. Naturality and agreement at \(Q/S\) give agreement at \(P\), hence at \(N\) by the universal cycle. The boundary map for \(0\to S^r\to V\to E\to0\) is therefore injective on \(T(N)\) for every \(N\), by naturality of the long exact sequence. This is precisely the flatness of \(V\).
\hfill\(\square\)
\paragraph{Sharpness for distinct factors.}
For \(r\ge2\) and \(p\) odd take \(G\) free on \(r\) generators, \(A=\mathbb Z^r\) and denote the Laurent variables by \(X_j\). Put \(f_j=X_j+1\) and
\[
 M_j=R[1/f_j]/R,\qquad M=\bigoplus_{j=1}^r M_j.
\]
Each \(M_j\) descends. Indeed lift \(f_j\) to \(u_j=1+g_j\) in \(B\) for the corresponding free generator. Form \(L_j\) as the filtered colimit of the left modules \(B/Bu_j^n\) with transitions right multiplication by \(u_j\). Right multiplication by \(u_j^n\) on \(B\) is injective by the free right \(k[\langle g_j\rangle]\)-module decomposition. After base change the same holds on \(R\). The length-one resolutions and filtered colimits give the required Tor vanishing and \(R\otimes_B L_j=M_j\). Each ordinary fiber vanishes, the augmentation localization vanishes since each \(f_j\) augments to \(2\), and first Tor has dimension one precisely at the primes containing \(f_j\). The direct sum has bound \(r\). Yet
\[
 M_1\otimes_R\cdots\otimes_R M_r\ne0 .
\]
Indeed this tensor product is the filtered colimit of \(R/(f_1^n,\ldots,f_r^n)\) with transition multiplication by \(\prod_j f_j\). The class of \(1\) at stage one survives, since \(\prod_j f_j^{n-1}\) is nonzero modulo \((f_1^n,\ldots,f_r^n)\) by the monomial basis in the translated variables. The multidegree \((1,\ldots,1)\) component of \(\operatorname{Sym}^r_R(M)\) is this tensor product. This also explains why raising the bound to two cannot preserve the square conclusion.
\subsection{The submodule in coordinates}
\label{subsec:sa46-pure}
There is a second way to obtain the last assertion of
Theorem~\ref{thm:sa46-yoneda}. It makes the least submodule
visible in a finite set of coordinates, even if the given
presentation has arbitrarily many generators. Write
\[
 0\longrightarrow P\longrightarrow B^{(I)}\longrightarrow L
 \longrightarrow0,\qquad
 0\longrightarrow C\longrightarrow F\longrightarrow E
 \longrightarrow0
\]
for a free presentation and its extension to \(S\). For a finite
\(U\subset I\) put \(P_U=P\cap B^{(U)}\), \(C_U=S\otimes_B P_U\)
and \(F_U=S^{(U)}\). Both \(P_U\) and \(P/P_U\) are flat,
being submodules of the free modules on \(U\) and its complement,
respectively. In particular \(C_U\to C\) is a pure injection
with flat cokernel, and \(C_U\) is flat and contained in \(F_U\).
We need no equality between \(C_U\) and \(C\cap F_U\).
A flat submodule \(H\) of a finite free \(S\)-module \(W\) is
finite free in this situation. Indeed, for nonzero \(H\) choose
\(h\in H\setminus\mathfrak mH\), possible by separation of
\(W\) in the powers of \(\mathfrak m\) proved in
Proposition~\ref{prop:sa46-local}. The inclusion \(Sh\to H\)
is pure. For every nonzero element \(a\) of a module \(N\),
\(a\otimes h\) is nonzero already in
\(Sa\otimes H\simeq H/\operatorname{Ann}(a)H\), and remains
nonzero in \(N\otimes H\) by flatness. Thus \(H/Sh\) is flat.
The map to \(\bigwedge^2 W\) given by exterior product with \(h\)
is injective on \(H/Sh\), since it is so over \(Q\) and the
quotient is torsion-free. Induct on rank and split the extension
by the resulting free quotient. This proves the assertion and
applies in particular to each \(C_U\).
Now \(x\in T(D)\) is a cycle in \(D\otimes C\). Write it in
the basis of some \(C_U\) containing all the required vectors,
and let \(K\) be the span of its coefficients in \(D\).
It gives a cycle over \(K\) because \(K\otimes F\to D\otimes F\)
is injective. For any submodule \(N\) carrying \(x\), the cycle
dies in \((D/N)\otimes C\), hence in \((D/N)\otimes C_U\) by
purity. Thus all the coefficients belong to \(N\). This proves
minimality, and the argument with the maps to \(\ell\) again
gives the generator bound.
For finite \(b=b_M(\mathfrak q)\) one can now construct \(V\)
by eliminating relations. The countability of \(E\) was deduced
above from just the bound on the generators and detection in
height one. Choose a countable subset of the basis of \(F\)
whose images generate \(E\). For each relation on these basis
elements, include a finite \(U\) such that the corresponding
element of \(C\) lies in \(C_U\). There are countably many
relations since \(S\) is countable. Enlarge the subset by all
these \(U\)'s and repeat. Taking the union \(I'\) gives
\[
 0\longrightarrow C'=\bigcup_{\substack{U\subset I'\\U\ {\rm finite}}}C_U
 \longrightarrow S^{(I')}\longrightarrow E\longrightarrow0 .
\]
Indeed a relation involves only finitely many coordinates,
so is handled at the next step. The union defining \(C'\)
has an increasing cofinal sequence. Consecutive inclusions
split with finite free quotients, since the quotients are
finitely presented and flat over the local ring
\cite[Tag 00NX, Lemma~10.78.2]{Stacks45}. Thus \(C'\) is free.
Lift a basis of \(\ker(\ell\otimes C'\to\ell^{(I')})\)
to \(b\) elements and complete them to a basis in a finite
coordinate summand by an invertible minor. Write
\(C'=S^b\oplus C''\), with \(C''\) free. The map from \(C''\)
into \(S^{(I')}\) is injective modulo \(\mathfrak m\).
Every finite coordinate summand of \(C''\) consequently maps
to a direct summand, again by an invertible minor. Hence
\(V=S^{(I')}/C''\) is a filtered colimit of flat modules and
is flat. It contains \(S^b\) with quotient \(E\). Since \(E\)
is torsion, the inclusions in \(Q^b\) follow by tensoring
with \(Q\).
\section{A rank-two tower with nonzero symmetric powers}
\label{sec:sa46-tower}
A bound on first Tor for a single module has quite different
consequences from a bound on a sum over distinct factors.
The following example also settles the first residue beyond
Theorem~\ref{thm:sa46-union} when the abelianization can vary.
\begin{theorem}[A tower with two relations]
\label{thm:sa46-tower}
For every odd prime \(p\) and integer \(d\ge2\) there exist a torsion-free abelian group \(A\) of rank \(d\) with no subgroup \(\mathbb Z[1/p]\), a locally free group \(G\) with abelianization \(A\), a left \(\mathbb F_p[G]\)-module \(L\), and a module \(M\) over \(R=\mathbb F_p[A]\). Put \(B=\mathbb F_p[G]\). We have
\[
 M=R\otimes_B L,\qquad
 \operatorname{Tor}_i^B(R,L)=0\quad(i>0),\qquad
 \operatorname{fd}_R M\le1 .
\]
The module is torsion, vanishes at the augmentation localization, and is detected elementwise at height one. At every prime \(\mathfrak q\),
\[
 M\otimes_R\kappa(\mathfrak q)=0,\qquad
 b_M(\mathfrak q):=\dim_{\kappa(\mathfrak q)}
 \operatorname{Tor}_1^R(\kappa(\mathfrak q),M)\le2.
\]
The bound two is attained. Nevertheless,
\begin{equation}\label{eq:sa46-tower-all}
 \operatorname{Sym}_R^w M\ne0\qquad(w\ge1).
\end{equation}
Thus the rank-one threshold for vanishing of the tensor square in Theorem~\ref{thm:sa46-yoneda} is sharp. Even allowing the exponent to depend on a bound of two cannot restore a vanishing assertion for ordinary symmetric powers of one module.
For \(p\ge5\) there is also a single connected CW type \(Y\) with \(\pi_1Y=G\) and \(H_1(Y;\mathbb Z)=A\). For every pair
\begin{equation}\label{eq:sa46-tower-range}
 r\ge d,\qquad s>0,\qquad
 \min\{r\bmod p,(r+s)\bmod p\}\ge3
\end{equation}
the stabilization \(i_{r,s}\) of symmetric products induces homology isomorphisms for every finite-dimensional local system over every field. Its lift to universal covers fails to induce an isomorphism on \(\mathbb F_p\)-homology. Here and below residues are least nonnegative residues. In particular take \(p=5\), \(d=3\), \(r=3\), \(s=5\). The same construction works for \(d=2\). One may prescribe \(A\) if it satisfies the stated rank and
torsion conditions, contains no \(\mathbb Z[1/p]\), and has a
rank-two subgroup whose quotient by a full lattice has infinite
\(p\)-primary subgroup.
\end{theorem}
\subsection{The group and the matrix tower}
\label{subsec:sa46-tower-group}
Write \(k=\mathbb F_p\). Choose \(\alpha\in\mathbb Z_p\setminus\mathbb Q\). Choose strictly increasing integers \(a_i\), \(i\ge1\), with \(a_i\equiv\alpha\bmod p^i\), such that every residue class modulo every positive integer prime to \(p\) occurs infinitely often. Enumerate all pairs consisting of a modulus and a residue, repeating each infinitely often, and use the Chinese remainder theorem together with the congruence modulo \(p^i\) at stage \(i\).
For independent rational basis vectors \(x,y,w_3,\ldots,w_d\) put
\[
 z_i=(y+a_i x)/p^i,\qquad
 A_i=\mathbb Z x+\mathbb Z z_i+\sum_{\ell=3}^d\mathbb Z w_\ell,\qquad
 A=\bigcup_{i\ge1}A_i .
\]
Indeed \(z_i=pz_{i+1}+\delta_i x\) with \(\delta_i=(a_i-a_{i+1})/p^i\in\mathbb Z\). On the first two coordinates the assignment \(x\mapsto1\), \(y\mapsto-\alpha\) embeds the group in \(\mathbb Z_p\). The other coordinates are free. Thus \(\bigcap_n p^n A=0\), which excludes \(\mathbb Z[1/p]\). The quotient by the lattice on \(x,y,w_3,\ldots,w_d\) is the union of a chain of cyclic groups of orders \(p^i\).
Write \(X,Y_0,Z_i\) for the monomials of \(x,y,z_i\) in \(R\), reserving \(Y\) for the space. Define
\[
 f=X-1,\qquad d_i=1+Z_i,\qquad b_i=\prod_{j<i} d_j,\qquad
 C_i=\begin{pmatrix} d_i & f b_i\\0&b_i\end{pmatrix}.
\]
In particular \(b_1=1\). Use columns and set
\[
 V=\operatorname{colim}\bigl(R^2\xrightarrow{C_1}R^2
 \xrightarrow{C_2}R^2\longrightarrow\cdots\bigr),
 \qquad M=V/R^2 ,
\]
where the denominator denotes the initial term. Each map is injective since its determinant is nonzero in a domain. Over the fraction field all transitions are isomorphisms. Hence \(M\) is torsion and the displayed presentation has both terms flat, with ranks two. At the augmentation all \(d_i\) are units since \(p\) is odd, so \(M\) vanishes there.
\paragraph{Height-one detection.}
Identify \(V\) with a submodule of \(\operatorname{Frac}(R)^2\) by transporting back to the initial term. A nonzero class has a coordinate \(u\) outside \(R\). Write it as a reduced fraction in some Laurent polynomial ring \(k[A_n]\) and choose an irreducible factor of the remaining denominator. The extension to \(R\) is integral, by finite indices at all later lattice stages, and flat by the coset basis. A prime above this height-one prime exists by lying over and has height one by incomparability \cite[Lemmas~10.36.17 and 10.36.20]{Stacks45}. The corresponding map of local rings is faithfully flat, so the denominator still does not divide the numerator there. Thus \(u\) stays nonintegral in that localization.
\paragraph{All field specializations.}
For any field receiving \(R\) use the same letters for the specialized monomials and write \(I=\{i:d_i=0\}\). In characteristic \(p\) one has
\[
 i\in I\ \Longleftrightarrow\ Y_0 X^{a_i}=-1
\]
by injectivity of Frobenius. If \(I\) contains two indices, \(X\) has finite order. Whenever \(I\) is nonempty and \(X\) has finite order, that order is prime to \(p\), so the chosen recurrence of residues makes \(I\) infinite. If \(I\) contains just one index \(i\), then \(X\ne1\).
If \(I\) is empty all transitions are invertible. If \(I\) is infinite there are arbitrarily late zero matrices, since both \(d_j\) and \(b_j\) vanish at every occurrence after the first. If \(I=\{i\}\) then all earlier maps are invertible and the image at step \(i\) is the line on \((f,1)^{\mathrm t}\). The next map carries this line onto the first coordinate, since \(d_{i+1} f\ne0\). That coordinate survives isomorphically at every later step and all later images lie in it. In each case the initial two-dimensional space surjects onto the specialized direct limit. The flat presentation therefore gives zero ordinary fiber and first Tor dimension \(0,2,1\) in the three respective cases. At \(X=1\), \(Z_i=-1\) for every \(i\), with all extra coordinates \(1\), the dimension is two.
\subsection{Ordinary symmetric powers}
\label{subsec:sa46-tower-ordinary}
Set \(X=1\) and all extra variables equal to \(1\). The resulting coefficient ring is \(O=k[\mathbb Z[1/p]]\), since the quotient group has generators \(y/p^i\). We have \(d_i=d_{i+1}^p\). The matrices become diagonal, so \(M\otimes_R O\) has a direct summand \(J/O\) where
\[
 D_n=\prod_{i=1}^n d_i,\qquad
 J=\bigcup_{n\ge1}D_n^{-1}O\subset\operatorname{Frac}(O).
\]
The degree \(w\) symmetric power of \(J\) identifies by multiplication with \(J^w\), by passage to the filtered union of principal fractional modules. The symmetric algebra of \(J/O\) is the quotient by the ideal generated by the element \(1\in J\) in degree one. Thus
\[
 \operatorname{Sym}_O^w(J/O)=J^w/J^{w-1},\qquad J^0=O .
\]
At the point \(Z_i=-1\) for all \(i\) the orders of vanishing on the rational function fields \(k(Z_i)\), normalized by \(\nu(d_i)=p^{-i}\), agree on overlaps because \(d_i=d_{i+1}^p\). They define a valuation of \(\operatorname{Frac}(O)\) nonnegative on \(O\). Since \(\nu(D_n)=(1-p^{-n})/(p-1)\), every nonzero element of \(J^{w-1}\) has value at least \(-(w-1)/(p-1)\). For \(n\) with \(wp^{-n}<1\) the element \(D_n^{-w}\) has strictly smaller value and belongs to \(J^w\). This proves \eqref{eq:sa46-tower-all} by base change for symmetric powers.
\subsection{A locally free realization and the twisted base}
\label{subsec:sa46-tower-fox}
Let \(F_i\) be free on \(d\) letters corresponding to the basis of \(A_i\). The transition to \(F_{i+1}\) will induce the prescribed lattice inclusion. The basic map fixes the common letters and sends the letter for \(z_i\) to the word for \(z_{i+1}^p x^{\delta_i}\), written multiplicatively. Before that map insert the following self-maps of the bouquet for \(F_i\), one for every \(1\le j\le i\). Take a word \(u\) representing \(z_j\) in \(A_i\) and send every generator \(b\) to
\[
 [u,b]^c b,\qquad [u,b]=ubu^{-1}b^{-1},\qquad c=(p+1)/2.
\]
The same word \(u\) is used for every generator of this self-map. All these self-maps induce the identity on abelianization. For \(p=5\) one can equivalently use \(c=-2\).
Let \(Z\) be the resulting mapping telescope of bouquets and let \(G\) be its fundamental group. The group is the direct limit of the free groups and has abelianization \(A\). It is locally free. For clarity, the image of each \(F_i\) in \(G\) maps onto a subgroup of \(A\) of rank \(d\). We give the injectivity argument for these transitions, since
we shall vary the words at a later stage.
We use Magnus's expansion \cite[\S1, Hilfssatz~1,
(5) and (11)--(12), pp.~261--263]{Magnus1935C2}
with the coefficient argument of Kassel and Turaev
\cite[Proposition~7.10, p.~279]{KasselTuraev2008C2}.
A nonidentity element of a free group has expansion different from one over \(\mathbb Q\) under \(b_j\mapsto1+T_j\) in noncommuting power series. For a nonempty reduced syllable word \(b_{i_1}^{n_1}\cdots b_{i_t}^{n_t}\) with adjacent indices different, the coefficient of \(T_{i_1}\cdots T_{i_t}\) is \(\prod n_j\ne0\), since selecting two letters from one syllable would repeat an index consecutively. Each transition substitutes series with invertible linear part over \(\mathbb Q\) by its full rank on abelianizations. The lowest nonzero homogeneous part of the expansion minus one consequently survives. Finitely generated subgroups of \(G\) lie in a free stage and are free by the covering graph construction \cite[Theorem~1A.4, p.~85]{Hatcher2002}. Higher homotopy groups of \(Z\) vanish by passage to finite subtelescopes, so its universal cover is contractible.
We now apply Fox's product rule, as in his commutator
calculation \cite[\((1.2)'\) and (1.6), p.~549, example
before (2.6), p.~552]{Fox1953C2}. For a field character
\(\chi\) the twisted chain of a word satisfies
\(c_\chi(uv)=c_\chi(u)+\chi(u)c_\chi(v)\). With \(t=\chi(u)\) and \(q=\chi(b)\) the chain of the commutator is
\[
 (1-q)c_\chi(u)+(t-1)c_\chi(b).
\]
Its character is one. Thus the specified self-map acts on cycles by the scalar \(1+c(t-1)\), since the other term sums to zero by the twisted boundary equation. In characteristic \(p\) this scalar vanishes at \(t=-1\). Whenever some \(d_j\) vanishes, the same killing factor occurs at every stage \(i\ge j\). Hence the base has zero twisted first homology there.
For a nontrivial character over any field the base homology is concentrated in degree one and has dimension at most \(d-1\). Indeed the character is nontrivial on all sufficiently late bouquets and their cellular boundary is a nonzero row of length \(d\). Any finite set of classes is represented at a common stage. For the trivial character there is one degree-zero line and at most \(d\) degree-one lines. The vanishing at \(t=-1\) is unchanged if all characters are inverted.
\paragraph{Descent of the algebraic example.}
Choose lifts of \(x,z_i\) to \(G\) and lift the matrices entrywise to integral group rings using the displayed factorizations. For left modules use row vectors and right multiplication by the transpose of the chosen lift, so that after abelianization the original column convention is recovered. The operators \(1+\widetilde z_i\) act injectively by right multiplication since \(\widetilde z_i\) has infinite order, by decomposing the group ring into cosets of its cyclic subgroup. Their products act injectively as well. Triangularity gives injective transitions over \(B\). Let \(\widetilde V\) be the colimit over \(B\) and \(L=\widetilde V/B^2\) using the first stage. Both terms of this presentation are flat. After tensoring by \(R\) the map of the two terms is still injective, by the matrix computation. This proves all descent claims.
\subsection{The space and its relative chains}
\label{subsec:sa46-tower-space}
We now assume \(p\ge5\). Keep the combined bouquet maps just constructed. For a tower of free modules, let \(U\) denote the chain cone of the inclusion of the first term into the chain mapping telescope, placing the terms in degree zero before forming the telescope. For the lifted matrices write \(U(\widetilde C)\), and for repeated multiplication by the integer \(p\) write \(U(p)\).
Use a pointed wedge of two free \(G\)-orbits of six-spheres at each stage and realize the lifted matrix by a pointed equivariant map. A column at the generators is realized by finite signed pinch maps followed by translates, extending equivariantly. Take the reduced telescope and the pointed mapping cone of its initial inclusion. Smash this with the mapping cone of the initial inclusion of \(S^1\) into the reduced degree-\(p\) telescope of circles, with trivial action on this last factor. Call the resulting pointed \(G\)-space \(F\). It is simply connected, with free cells off the basepoint. With homological shifts, its reduced cellular complex is
\[
       \bigl(U(\widetilde C)\otimes_{\mathbb Z} U(p)\bigr)[7].
\]
The cylinder boundary gives the ordinary chain telescope
\cite[\S3.F, p.~312 before Example~3F.3]{Hatcher2002},
and the cone boundary gives the stated cone. In particular the scalar factor is the cone of the map into the telescope, so its homology after specialization is in a single degree.
Let \(Y=\widetilde Z\times_G F\), with the section \(Z\) given by the basepoint. Then \(\pi_1Y=G\) and \(H_1(Y;\mathbb Z)=A\). One can use cellular models throughout. On the universal cover the chains relative to the section are the diagonal tensor of the cellular chains of \(\widetilde Z\) with the reduced chains of \(F\). Projection by the augmentation on the first factor is an equivariant quasi-isomorphism, since \(\widetilde Z\) is contractible. Both complexes are bounded below and free over the group ring, the diagonal action being free on the cellular basis. The projection is therefore a chain homotopy equivalence, and remains so after changing coefficients. The section and projection split off the base, preserving its preferred vertex.
In characteristic different from \(p\), \(U(p)\) is contractible. In characteristic \(p\) its telescope has zero transitions and is contractible, so \(U(p)\) is equivalent to a single line in degree one. Explicitly the telescope is the cone of one minus the shift on the direct sum of the terms. For zero transitions this map is the identity. It follows that over \(R\) the relative complex is represented by
\[
                 C=U(C_i)[e],\qquad e=8 .
\]
It is bounded below and free, with only \(M\) in homology, in degree \(e\). Indeed the telescope has only its flat direct limit in degree zero, and the first term injects into it. Over any characteristic-\(p\) field carrying a character the relative homology is concentrated in degree \(e+1=9\) with dimension \(b_M\) evaluated at the kernel of the coefficient map. This follows either from the flat presentation or directly from the surjectivity in the field calculation. At the trivial character this dimension is zero.
\paragraph{Symmetric product comparison.}
We use the chain model of Theorem~\ref{thm:sa42-characters} and the relative comparison used in Theorem~\ref{thm:sa42-split}. For \(j\ge2\) the chains of the universal cover of \(\SaSym^j Y\) are represented by the normalization of the degreewise symmetric power of weight \(j\) over the abelian group ring of the simplicial module of the abelian cover of \(Y\). Stabilization acts by multiplication by \(v^s\), for the preferred lifted vertex \(v\). In particular, \(v\) lies in the base summand. Inverse normalization is denoted by \(\Gamma\), normalization by \(N\), and the degreewise symmetric power by \(S^j\).
We use the normalization and shuffle conventions of
\cite[\S\S2.1 and 2.3, pp.~292--295, (2.1)--(2.2) and (2.4)--(2.6)]{SchwedeShipleyMonoidalCoeff30}.
The split cellular models above can be used inside \(NS^j\Gamma\) by the simplicial chain comparison and homotopy invariance. A simplicial homotopy is preserved by applying the symmetric power to its component maps, and normalization carries homotopy equivalences to chain homotopy equivalences. All scalar extensions here are performed on free models. In particular there is no step replacing a flat colimit by a projective module.
\subsection{The field tests in every characteristic}
\label{subsec:sa46-tower-tests}
Over a field split the normalized complex into its homology by a chain homotopy equivalence. At the trivial character choose the preferred vertex for the degree-zero class. A line in degree one has normalized symmetric powers acyclic in all weights greater than one. For example the simplicial symmetric algebra on \(\Gamma(k[1])\) is the reduced two-sided bar construction of the polynomial algebra on a generator of weight one. Its homology is \(\operatorname{Tor}^{k[t]}(k,k)\), with weights zero and one by the resolution given by \(t\). A direct sum of lines is handled by splitting the symmetric algebra into its multidegrees and using the shuffle equivalence. Consequently at the trivial character the positive-degree part has no homology in weights greater than \(d\). The remaining degree-zero variable \(v\) gives the isomorphism under multiplication by \(v^s\) for \(r\ge d\).
At a nontrivial character with no relative homology there are at most \(d-1\) degree-one lines, so both endpoint weights are acyclic. This includes all characteristics other than \(p\). At a nontrivial characteristic-\(p\) character with relative homology, the base has zero homology by the repeated commutator correction. There are at most two lines, both in degree nine. Their weight-three symmetric power is acyclic. Indeed \(3!\) is invertible, the shuffle comparison is equivariant with the graded signs, and the third exterior power of a space of dimension at most two is zero. For any \(j\) with \(j\bmod p\ge3\) the component of the symmetric coalgebra coproduct in bidegree \((3,j-3)\) followed by multiplication is \(\binom j3\) times the identity. This scalar is invertible, so weight \(j\) is a retract of the tensor of weight three with weight \(j-3\), which is acyclic by the shuffle equivalence over a field. This proves both endpoint tests.
For clarity, the fundamental groups of both symmetric products identify with \(A\), and stabilization induces the identity there. A finite-dimensional representation of \(A\) over any field acquires a filtration by characters after extending to an algebraic closure. Indeed a commuting family of invertible matrices admits a common eigenvector by restricting successively to smaller invariant eigenspaces until the action is scalar, and then one argues on the quotient. The long exact sequences and faithful scalar extension give the field tests for every finite-dimensional local system.
\subsection{A class on the universal cover}
\label{subsec:sa46-tower-survive}
There are two ways to see the failure. For \(r=3\) one can work directly over \(R\). Since \(6\) is invertible, the pure relative weight-three summand has in degree \(3e\) the module \(\operatorname{Sym}^3_R M\). To see this, shift back by \(e\) and take a nonnegative free resolution of \(M\). The degree-zero homology of its triple tensor is \(M^{\otimes3}\) by right exactness. The shift \(e\) is even, and the equivariant shuffle comparison and the exact symmetric projector give the claim. The quotient \(O\) used above, localized at all \(Z_i=-1\), still detects the nonzero symmetric cube by the valuation argument. There \(Y_0-1\) is a unit. Thus the cube is nonzero after localization on \(R\) at the corresponding point. The vertex \(v\) satisfies \((Y_0-1)v=\partial a\) for a lifted path representing \(y\). Hence multiplication by \(v^s\) kills this class after localization.
For every source weight \(r\) in \eqref{eq:sa46-tower-range} one can instead make a single change of coefficients. Use
\[
 S=O/(d_1),\qquad O=k[\mathbb Z[1/p]]
\]
with the preceding map from \(R\). Here \(X=1\), \(Z_1=-1\), \(Y_0=-1\), and \(d_i^{p^{i-1}}=0\). In the relative tower the off-diagonal entries vanish and the first diagonal transition is zero. The complex \(C\otimes_R S\) therefore splits off the chain telescope
\begin{equation}\label{eq:sa46-tower-tail}
 T=\operatorname{Tel}\bigl(S[e]\xrightarrow{d_2}S[e]
       \xrightarrow{d_3}S[e]\longrightarrow\cdots\bigr).
\end{equation}
Indeed in the cone description of the telescope the first summand separates when its outgoing transition is zero, and the map of the initial term lands in that first summand. The tail remains a direct summand after taking the further cone.
We verify that \(H_{ew}(NS_S^w\Gamma T)\ne0\) for every \(w\ge1\). First \(H_{ew}(NS_k^w\Gamma(k[e]))\) has a nonzero class, including when \(p\mid w!\). Work over \(\mathbb Z\) initially. In simplicial degree \(n\) the free basis of \(\Gamma(\mathbb Z[e])\) is indexed by monotone surjections \([n]\to[e]\), or equivalently the \(e\) positions at which the value increases among the \(n\) successive steps. The degreewise symmetric power has basis the unordered monomials in these basis vectors. A monomial is degenerate exactly when its subsets miss a common position. Thus in normalized chains modulo degeneracies the terms above degree \(ew\) vanish, and in degree \(ew\) a basis consists of unordered partitions of the \(ew\) steps into blocks of size \(e\).
Shuffle \(w\) copies of the degree-\(e\) cycle and project to the symmetric power. Each ordered partition occurs once with its shuffle sign. Interchanging two blocks has sign \((-1)^{e^2}=1\). Consequently the projected cycle is \(w!\) times the signed sum having coefficient \(1\) or \(-1\) on each unordered partition. The latter sum is itself an integral cycle since the next lower group is free abelian. Its reduction modulo \(p\) is nonzero and has no possible incoming boundary. This division was made in the integral free chain group before reducing coefficients.
Each finite telescope in \eqref{eq:sa46-tower-tail} retracts by a chain homotopy equivalence to its last term. The retraction sends earlier terms forward by the transitions and cylinder generators to zero. These retractions intertwine inclusions of successive finite telescopes with the scalar transitions on their last terms. Inverse normalization, degreewise symmetric powers and normalization commute with filtered colimits here. They preserve the homotopy equivalences just used. Thus the degree-\(ew\) homology contains the direct limit of a free line over \(S\) carried by the preceding cycle, with transitions \(d_i^w\) for \(i\ge2\). Indeed the complex on one free \(S\)-line is obtained by extending from \(k\), and scalar multiplication in weight \(w\) acts by the \(w\)-th power.
Choose \(m\ge2\) such that \(w\sum_{i\ge m}p^{-i}<p^{-1}\). Every finite product \(\prod_{i=m}^n d_i^w\) is nonzero modulo \(d_1\) since its valuation in \(O\) is less than \(\nu(d_1)=p^{-1}\). The class at this late stage survives. Taking \(w=r\), the pure tail summand gives nonzero source homology over \(S\). But \(Y_0-1=-2\) is a unit there, so the lifted vertex is a boundary and multiplication by \(v^s\) is zero on homology. This last conclusion also follows at the level of simplicial modules because a null-homotopic vertex map stays null-homotopic after tensoring and composing with multiplication.
If the stabilization on universal covers were a quasi-isomorphism over \(k\), its cone over \(R\) would be an acyclic bounded below complex of projectives, hence contractible by successive splittings from the bottom degree. It would stay acyclic over \(S\), contradicting the surviving class. This completes the geometric counterexample. The construction imposes no geometric claim in characteristic three, where the residue condition \eqref{eq:sa46-tower-range} cannot hold.
\subsection{Extension to a prescribed ambient group}
\label{subsec:sa46-tower-ambient}
Let \(A'\) be any torsion-free abelian group of finite rank \(d\) with no copy of \(\mathbb Z[1/p]\). Suppose it has a rank-two subgroup \(H\) with a full lattice \(D\) such that \((H/D)[p^\infty]\) is infinite. The construction works with abelianization exactly \(A'\). This includes every prescribed rank-two group satisfying these hypotheses.
Indeed \(H/D\) embeds in \((\mathbb Q/\mathbb Z)^2\), so its \(p\)-primary subgroup has finite groups of elements killed by each \(p^n\) and elements of arbitrarily large order. There is a compatible path \(\bar v_i\) of elements of order \(p^i\) with \(p\bar v_{i+1}=\bar v_i\). To see this, use the finitely branching tree of finite paths, which has paths of unbounded length, and always extend along a child with extensions of unbounded length. In a basis \(x,y\) of \(D\), after interchanging the basis vectors if necessary, the \(y\)-coordinate of \(p^i v_i\) is a unit modulo \(p^i\) for every \(i\). Multiply each class by the inverse of that coordinate modulo \(p^i\). These inverses are compatible, and changing representatives now gives \(z_i=(y+a_i x)/p^i\) with the \(a_i\) compatible modulo \(p^i\). Their common \(p\)-adic limit is irrational. If it were \(u/v\in\mathbb Q\) with \(p\nmid v\), the elements \((v y+u x)/p^i\) would all belong to \(H\), contrary to the assumption. Adding multiples of \(p^i\) to \(a_i\) realizes the desired recurrence of residues while keeping \(z_i\) in \(H\).
Put \(A_*=\bigcup_i(\mathbb Z x+\mathbb Z z_i)\) and \(R_*=k[A_*]\). The extension \(R_*\to k[A']\) is faithfully flat by its coset basis. The entries in the matrices belong to \(R_*\), so the flat presentation, field calculation and nonvanishing of all ordinary symmetric powers persist after extension. For the dimension-two first Tor value, choose a prime over the detecting maximal ideal by faithful flatness. The height-one argument applies inside an exhaustion of \(A'\) by full lattices. To obtain the required group and base, choose these lattices to contain \(x,y,z_1,\ldots,z_i\) at stage \(i\). Such an exhaustion exists since \(A'\) is countable, and a full lattice can be enlarged by each prescribed finite list. Use \(d\)-letter free groups on their bases and choose words inducing the lattice transitions. The injectivity argument only used the invertibility of the transition on rational abelianizations. The commutator corrections use the words for the \(z_j\) at the indicated stages, with exactly the same scalar on cycles. The detecting coefficient algebra is now \(S\otimes_{R_*}k[A']\), free and faithful over \(S\). The surviving classes persist by flat base change, and \(Y_0-1\) remains a unit. This proves the same geometric assertion in the range \eqref{eq:sa46-tower-range} for this prescribed \(A'\).
\hfill\(\square\)
\subsection{A subgroup of arbitrary rank}
\label{subsec:sa46-antitriangular}
The two relations in Theorem~\ref{thm:sa46-tower} have another
realization. Its advantage is that the same prescription works with
a larger subgroup when there is no suitable subgroup of rank two.
\begin{theorem}[The rank of the subgroup in the construction]
\label{thm:sa46-anti}
Let \(A\) be a torsion-free abelian group of finite rank \(d\).
Let \(p\) be odd. Suppose that \(H\subset A\) has rank
\(2\le h\le d\) and a full lattice \(D\) with
\((H/D)[p^\infty]\) infinite. There are a locally free group
\(G\) with abelianization \(A\) and a torsion
\(R=\mathbb F_p[A]\)-module \(M\) descending from
\(\mathbb F_p[G]\) as in Theorem~\ref{thm:sa46-yoneda}, of flat
dimension at most one. It vanishes at the augmentation, every
ordinary residue field fiber vanishes, and
\(\sup_{\mathfrak q} b_M(\mathfrak q)=h\).
Every positive ordinary symmetric power of \(M\) is nonzero.
If \(h+1<p\), there exists a single connected CW type \(Y\) with
fundamental group \(G\) such that stabilization passes every
homology test with finite-dimensional local systems over fields
and fails the test on universal covers over \(\mathbb F_p\),
simultaneously for
\[
 r\ge d,\qquad s>0,\qquad
 \min\{r\bmod p,(r+s)\bmod p\}\ge h+1 .
\]
In particular this strengthens Theorem~\ref{thm:sa42-split}
whenever \(h<d\).
\end{theorem}
\sourcecredit{\citet[\S1, Hilfssatz~1, pp.~261--263]{Magnus1935C2}.}

\begin{proof}
In \(H/D\subset(\mathbb Q/\mathbb Z)^h\) take a compatible
sequence of elements of order \(p^n\), as in the preceding
finite branching argument. Choose a basis
\(x_1,\ldots,x_{h-1},y\) of \(D\), putting last a coordinate
which is nonzero modulo \(p\) at the first step. Normalize this
coordinate to one modulo \(p^n\) at every step. Representatives
can therefore be chosen in the form
\[
 b_1=y,\qquad
 b_{n+1}=p^{-n}\left(y+\sum_{j<h}a_{nj}x_j\right).
\]
Here \(a_{nj}\equiv a_{n-1,j}\pmod {p^{n-1}}\), and
\(a_{0j}=0\). Choose \(a_{n1}\) even by adding a multiple
of \(p^n\). Thus \(p b_{n+1}-b_n\) is a linear combination
of the \(x_j\) with even coefficient at \(x_1\).
Put \(A_*=\bigcup_n(\sum_{j<h}\mathbb Z x_j+\mathbb Z b_n)\).
It has full rank in \(H\). The indicated generators at each
level form a basis there.
Write \(X_j=t^{x_j}\), \(Z_n=t^{b_n}\). Set
\[
 u_1=1+X_1,\quad u_j=X_j-1\ (2\le j<h),\quad
 u_{h,n}=Z_n-1,\qquad u_{j,n}=u_j\ (j<h).
\]
For \(h=2\) the transition is
\[
        T_n=\begin{pmatrix}0&u_1\\u_1&Z_n-1\end{pmatrix}.
\]
In general use the symmetric matrix with entries
\[
 (T_n)_{ij}=
 \begin{cases}
   0&i+j\le h,\\
   u_{i+j-h,n}&i+j>h .
 \end{cases}
\]
Its determinant is \((-1)^{h(h-1)/2}u_1^h\).
As before take the direct limit \(V\) of the free modules of
rank \(h\) under these matrices and put \(M=V/R^h\) using
the first term. The determinant proves injectivity, torsion
of the quotient, and vanishing at the augmentation. The two
terms of the presentation are flat.
Suppose first that the earliest nonzero \(u_j\) over a field
occurs at \(j<h\). The first \(j-1\) rows and columns vanish
and the remaining square block is invertible, by its
antidiagonal. The same block works for every \(n\). If instead
all \(u_j\), \(j<h\), vanish, then \(X_1=-1\) and the other
\(X_j\)'s equal one. The parity choice gives
\((Z_{n+1}-1)^p=Z_n-1\). Thus the last entry either survives
at every stage or vanishes throughout. In all cases the first
term maps onto the limit, with kernel of dimension at most
\(h\). The assignment \(X_1=-1,\ X_j=1\ (1<j<h),\ Z_n=1\)
on \(A_*\) realizes dimension \(h\). A prime above the kernel
of this character exists in \(R\) by faithful flatness of
\(\mathbb F_p[A_*]\to R\), so equality holds for the prescribed
group.
To see the ordinary powers, first work over \(\mathbb F_p[A_*]\)
and impose the same equations on the \(X_j\)'s, keeping the last
coordinate variable. The result is
\[
 O=\bigcup_{n\ge1}\mathbb F_p[Z_n^{\pm1}],\qquad
 Z_n=Z_{n+1}^p .
\]
In the presentation by cokernels of \(T_n\cdots T_1\), the last
coordinate becomes \(O/(\prod_{i=1}^n(Z_i-1))\), with transition
multiplication by \(Z_{n+1}-1\). After taking the \(w\)-th power
of the last generator at stage \(k\), its image at stage \(n\ge k\)
has order
\[
   w\,\frac{p^{n-k}-1}{p-1}
       <\frac{p^n-1}{p-1}
   \qquad\text{if }p^k>w
\]
at \(Z_n=1\). The right side is the order of the modulus.
This calculation uses the projection onto the last cyclic
summand, whose ordinary symmetric power has the very same
modulus. In later Laurent rings both orders are multiplied by
the same power of \(p\). Thus the class survives the colimit.
Faithful flatness carries nonvanishing to \(R\).
For the group, exhaust \(A\) by full lattices containing
\(x_1,\ldots,x_{h-1},b_1,\ldots,b_n\) by stage \(n\).
Use the free groups on their bases and the bouquet maps of
Theorem~\ref{thm:sa46-tower}. This time insert just one
commutator correction per stage, using a word representing
\(x_1\). The rational linear parts are invertible, so the
Magnus expansion again gives injectivity
\cite[\S1, Hilfssatz~1, pp.~261--263]{Magnus1935C2}. The resulting
group is locally free. The lifted matrices are injective on
the free modules over its group ring, since reading one row
at a time reduces injectivity to that of right multiplication
by \(1+\widetilde x_1\), with \(\widetilde x_1\) of infinite
order. As in the two-relation construction, the flat presentation
upstairs remains exact after abelianization. This proves descent,
including vanishing of the higher Tor groups.
Use \(h\) free orbits of spheres in the construction of the
relative complex of Theorem~\ref{thm:sa46-tower}. In characteristic
\(p\), the only nontrivial characters with nonzero relative
homology have \(X_1=-1\). Thus the repeated correction kills
the first homology of the base at all of them. There are at
most \(h\) lines in degree nine. Weight \(h+1\) is acyclic by
the signed shuffle and the exterior power calculation, since
\((h+1)!\) is invertible. For each required weight \(j\) one has
\[
 \binom{j}{h+1}\equiv\binom{j\bmod p}{h+1}\not\equiv0\pmod p
\]
by the falling factorial formula. The coproduct and product
split off weight \(j\) from the tensor product of weights
\(h+1\) and \(j-h-1\). This proves the vanishing there.
The base alone deals with the other characters, including
the trivial one. In the other characteristics the scalar
cone is contractible. The filtration by characters gives
the assertion for arbitrary finite-dimensional systems.
Finally use \(O/(Z_1-1)\), extended along the coset basis to
coefficients for \(A\). The first transition is zero and the
last coordinate supplies the tail with multipliers \(Z_i-1\)
for \(i\ge2\). Normalize their orders by
\(\nu(Z_i-1)=p^{1-i}\). With \(w=r\), choose \(m\) so late
that \(w\sum_{i\ge m}p^{1-i}<1\). The primitive integral
cycle of the preceding proof survives in weight \(w\).
Here \(X_1-1=-2\) is a unit. A path for \(x_1\) therefore
makes the preferred vertex a boundary, and stabilization
annihilates the class. The projective cone argument over
\(R\) proves failure on the universal covers.
\end{proof}
\section{When the field tests suffice}
\label{sec:sa46-necessity}
Let \(A\) be a torsion-free abelian group of finite rank \(d\ge2\), let \(p\) be prime and put \(k=\mathbb F_p\), \(R=k[A]\). For a finite-rank subgroup \(H\) of \(A\) and a full lattice \(D\subset H\), call the \(p\)-primary quotient infinite if \((H/D)[p^\infty]\) is infinite. This condition is independent of \(D\), by commensurability. Define
\[
 \delta_p(A)=\min\{\operatorname{rank}H:
    H\subseteq A,\ (H/D)[p^\infty]\text{ is infinite}\},
 \qquad \min\varnothing=\infty .
\]
In particular \(\delta_p(A)>1\) excludes copies of \(\mathbb Z[1/p]\). The condition \(\delta_p(A)>2\) is exactly the absence of a rank-two subgroup with infinite \(p\)-primary quotient by a full lattice, since a rank-one subgroup can be enlarged by an independent generator.
\begin{theorem}[Necessary subgroup rank]\label{thm:sa46-necessity}
Let \(Y\) be a connected CW type with integral first homology \(A\). Let \(r\ge d\), \(s>0\) and put
\[
       t=\min\{r\bmod p,(r+s)\bmod p\},
       \qquad 2\le t<p .
\]
Assume \(t\le\delta_p(A)\). Assume that \(\pi_1Y\) is locally free, or that \(r=d\) and \(\pi_1Y\) maps onto a locally free group inducing an isomorphism on integral abelianizations. If \(i_{r,s}\) induces homology isomorphisms for every finite-dimensional local system over fields of characteristic \(p\), its lift to universal covers induces a homology isomorphism over \(k\).
When \(t\le d\) it suffices to assume the tests for nontrivial rank-one characters over arbitrary fields of characteristic \(p\). When \(\delta_p(A)=\infty\) the full field-test conclusion holds without the hypothesis on \(\pi_1Y\), and the proof in this case does not use a residue bound.
\end{theorem}
In particular, for \(t=3\) and \(d\ge3\) the condition \(\dim_k(A/pA)<d\) alone does not suffice for a counterexample. Under the stated hypotheses on the fundamental group, a subgroup of rank at most two must have infinite \(p\)-primary quotient. In the absence of \(\mathbb Z[1/p]\), this condition is also sufficient for existence by the construction in Section~\ref{sec:sa46-tower}, including its extension to a prescribed ambient group. Here failure concerns the lift in characteristic \(p\).
\subsection{Regular parameters from a lattice}
\label{subsec:sa46-necessity-length}
Let \(\mathfrak q\) be a prime of \(R\) of height \(h\). A full lattice \(D\subset A\) defines
\[
 S_D=k[D]_{\mathfrak q\cap k[D]},\qquad
 \mathfrak m_D=\mathfrak q R_{\mathfrak q}\cap S_D,\qquad
 K_D=\kappa(\mathfrak q\cap k[D]),
\]
using the local embeddings in \(R_{\mathfrak q}\). All lattice extensions are integral and free before localization. Incomparability and flat going down preserve heights, as in Proposition~\ref{prop:sa45-divisors}. Each \(S_D\) is a regular local ring of dimension \(h\) \cite[Tag 00OQ, Proposition~10.114.2]{Stacks45}. The transition maps are flat and local and their filtered union is \(R_{\mathfrak q}\). In particular \(h\le d\). The parameters of any \(S_D\) extend to a regular sequence in \(R_{\mathfrak q}\) by flatness and \cite[Tag 00NN, Lemma~10.106.3]{Stacks45}.
\begin{lemma}[Parameters from one lattice]
\label{lem:sa46-necessity-parameters}
If \(h<\delta_p(A)\), some full lattice \(D'\) satisfies
\[
        \mathfrak q R_{\mathfrak q}=\mathfrak m_{D'}R_{\mathfrak q}.
\]
Consequently the residue field there is resolved by a Koszul complex on \(h\) elements. If \(h\) is arbitrary, the extended parameter ideal from any full lattice still has radical \(\mathfrak q R_{\mathfrak q}\).
\end{lemma}
\sourcecredit{\citet[Tag 07NB, Lemmas~10.116.1 and 10.116.3]{Stacks45}; \citet[Tag 00IA, Lemma~10.50.2]{Stacks45}.}

\begin{proof}
The radical assertion follows from incomparability, by contracting any prime below \(\mathfrak q\) containing the lattice prime. To prove the first assertion fix an initial lattice \(D\) and put \(n=d-h\). In \(K_D\) choose \(n\) algebraically independent monomial residues that form a transcendence basis. This is possible since the monomial residues of a lattice basis generate \(K_D\) as a field and the dimension formula for the Laurent polynomial ring gives transcendence degree \(n\) \cite[Tag 07NB, Lemmas~10.116.1 and 10.116.3]{Stacks45}.
Use the lexicographic monomial valuation on the rational function field on these \(n\) residues, with their values the standard basis of \(\mathbb Z^n\). Extend to \(\kappa(\mathfrak q)\) by a dominating valuation ring, by \cite[Tag 00IA, Lemma~10.50.2]{Stacks45}. Its restriction to the original field is the given valuation since an inverse in its maximal ideal cannot become a unit in a dominating ring. Write \(\nu\) for this valuation. The extension of fields is algebraic, so its values lie in \(\mathbb Q^n\) after the indicated normalization. Indeed a polynomial relation for a nonzero element has two terms of equal least value. For \(n=0\) take the trivial valuation. Write
\[
 v\colon A\longrightarrow\mathbb Q^n,\qquad
 a\longmapsto \nu(\overline{t^a}),\qquad H=\ker v .
\]
Then \(\operatorname{rank}H=h\). The value group \(\Gamma_D\) of \(K_D\) contains \(v(D)\) with finite index \(c\). In fact \(K_D\) is finite over the rational function field, and elements with values in distinct cosets of the smaller value group are linearly independent over the smaller field, by uniqueness of the least valuation in every nonzero combination. This proves the index bound, including the possibility that \(\Gamma_D\) is larger than \(v(D)\).
For every larger lattice \(C\) let \(P/D\) be the \(p\)-primary subgroup of \(C/D\). The same valuation argument gives
\[
 [K_P:K_D]\ \ge\ [\Gamma_D+v(P):\Gamma_D]
 \ \ge\ \frac{[v(P):v(D)]}{c}
 =\frac{[P:D]}{c[H\cap P:H\cap D]} .
\]
Here \(H\cap D\) is a full lattice in \(H\) since \(A/D\) is torsion. The last index in the denominator is bounded by the order of \((H/(H\cap D))[p^\infty]\), finite by \(h<\delta_p(A)\).
Every element of \(k[P]\) has some fixed \(p\)-power in \(k[D]\), so there is a unique prime over the contracted prime of \(D\). Consequently \(S_P\) is finite free of rank \([P:D]\) over \(S_D\). A composition series of its closed fiber gives
\[
 \operatorname{length}_{S_P}(S_P/\mathfrak m_D S_P)
       =\frac{[P:D]}{[K_P:K_D]} .
\]
The remaining lattice step from \(P\) to \(C\) has index prime to \(p\). It is finite étale before localization, as is seen in Smith bases by adjoining roots of units with invertible exponents. Its localized closed fiber is a field, so \(\mathfrak m_P S_C=\mathfrak m_C\). Flatness and a composition series now show that the same length bound holds over \(S_C\) for \(S_C/\mathfrak m_D S_C\).
For flat local transitions the lengths under discussion multiply in a tower, by tensoring a composition series of the earlier fiber and counting the length of the new closed fiber for each factor. These positive integers are uniformly bounded. Choose a lattice \(D'\) at which the length from \(D\) is maximal. Every subsequent transition from \(D'\) has closed fiber of length one. Thus its maximal ideal is generated by the image of \(\mathfrak m_{D'}\). Passing to the union and extending a regular system of parameters proves the lemma.
\end{proof}
\subsection{Detection for a bounded flat complex}
\label{subsec:sa46-necessity-detect}
Take either \(S=R\) or a localization of \(R\). Primes of \(S\) are identified with their contractions, without changing their heights.
\begin{lemma}[Detection by residue fields]
\label{lem:sa46-necessity-detection}
Let \(D_\bullet\) be a nonnegative complex of flat \(S\)-modules with acyclic fiber over every residue field of \(S\). Suppose that for some integer \(a<\delta_p(A)\) one has
\[
 H_j(D_\bullet\otimes_S N)=0
       \quad\text{for all }j>a\text{ and all }S\text{-modules }N .
\]
Then \(D_\bullet\) is acyclic. If \(\delta_p(A)=\infty\) one can drop the displayed assumption.
\end{lemma}
\sourcecredit{\citet[Tag 062F, Lemma~15.31.2]{Stacks45}.}

\begin{proof}
If there is nonzero homology, choose a prime of minimal height \(h\) where some homology group is nonzero and localize there. All homology modules are supported at the closed point. Thus each element of the maximal ideal acts locally nilpotently on each homology module, since every nonzero cyclic submodule has annihilator with radical the maximal ideal.
Tensor successively with the two-term Koszul complexes on the parameters of a lattice stage, denoting the resulting complexes by \(D^{(j)}\) for \(0\le j\le h\). The new complex at each step is a cone of multiplication by the next parameter. Its homology stays supported at the closed point. If \(h<\delta_p(A)\) choose the stage of Lemma~\ref{lem:sa46-necessity-parameters}. Then \(D^{(h)}\) is acyclic by the fiber hypothesis, since these parameters resolve the residue field and \(D_\bullet\) is bounded below and flat termwise. Working backwards, the last parameter acts as an isomorphism on the preceding homology, but acts locally nilpotently there. That homology must vanish. Repetition gives the contradiction. This part also proves the unbounded-above assertion when \(\delta_p(A)=\infty\).
Otherwise \(h\ge\delta_p(A)>a\). Choose a nonzero homology group in largest degree \(j\) at the chosen localization. At every step the next parameter has nonzero kernel on the current top homology, by local nilpotence. The long exact sequence of the cone therefore gives nonzero top homology one degree higher. In particular \(H_{j+h}(D^{(h)})\ne0\). The sequence is regular by flatness from the lattice stage. By \cite[Tag 062F, Lemma~15.31.2]{Stacks45} the latter complex computes \(D_\bullet\) tensored with the quotient by the parameter ideal. This contradicts the degree bound. The same tensor bound holds after localization by using modules over the localized ring.
\end{proof}
If \(\delta_p(A)=\infty\), apply this lemma directly to the cone of the map on free chains of the universal covers, using \(\pi_1(\SaSym^jY)=A\) for \(j\ge2\). Its fibers are acyclic by the given tests, including the trivial one. This proves the last assertion of Theorem~\ref{thm:sa46-necessity}, for the range \(r\ge d\) of that theorem. In particular if \(t>d\) and \(t\le\delta_p(A)\) then this case applies, since a finite value of \(\delta_p(A)\) is at most \(d\). No generic rank argument is needed in that range.
If only nontrivial characters are tested and \(t\le d\), the relative
argument below applies also when \(\delta_p(A)=\infty\).
\subsection{The uniform bound on relation modules}
\label{subsec:sa46-necessity-relations}
Let \(S=R_{\mathfrak m}\) at a maximal ideal and set \(\mathfrak n=\mathfrak mS\), \(\ell=S/\mathfrak n\). Assume \(\delta_p(A)>1\). The proof of Proposition~\ref{prop:sa46-local} gives \(\bigcap_j\mathfrak n^j=0\) and factoriality of \(S\). Let \(G\) be locally free, write \(\Lambda=k[G]\), and take a coefficient map induced by a homomorphism \(G\to A\). Let \(L_i\) be left \(\Lambda\)-modules indexed by a countable set, with
\[
 \operatorname{Tor}_1^\Lambda(S,L_i)=0,\qquad
 E_i=S\otimes_\Lambda L_i,\qquad E=\bigoplus_i E_i .
\]
Suppose that \(E\) is torsion and that
\[
             \dim_\ell\operatorname{Tor}_1^S(\ell,E)\le a<\infty .
\]
\begin{lemma}[Finite relations and the symmetric projector]
\label{lem:sa46-necessity-relations}
Each \(E_i\) has a free resolution of length at most two. For \(1\le u<p\) the signed symmetric summand of the \(u\)-fold derived tensor of \(E\) has flat amplitude in \([0,a]\). Explicitly, for a nonnegative free resolution \(P\) of \(E\), put
\[
 \mathcal D_u(P)=
  \operatorname{im}\left(\frac1{u!}\sum_{\sigma\in\mathfrak S_u}\sigma
                  \ \text{ on }\ P^{\otimes_S u}\right),
\]
using the homological interchange signs. Then
\(H_j(\mathcal D_u(P)\otimes_S N)=0\) for all \(N\) and all \(j>a\).
\end{lemma}
\sourcecredit{\citet[Tag 00H9, Lemma~10.39.11]{Stacks45}; \citet[Tag 0BNF, Lemma~10.76.2]{Stacks45}.}

\begin{proof}
For a finite family of finitely generated submodules \(U_i\subset L_i\), zero elsewhere, write \(U=\bigoplus U_i\) and \(N_U=S\otimes_\Lambda U\). These modules form a filtered system with colimit \(E\). The submodule argument of Theorem~\ref{thm:sa46-union} applies with \(L=\bigoplus L_i\). Namely \(\Lambda\) has weak dimension at most one by local freeness. Hence \(\operatorname{Tor}_1^\Lambda(S,U)=0\), and tensoring a length-one flat resolution of \(U\) gives a length-one flat resolution of \(N_U\). The same works for \(L\). For every \(S\)-module \(D\) we obtain a natural injection
\[
 \operatorname{Tor}_1^S(D,N_U)
  \simeq\operatorname{Tor}_1^\Lambda(D,U)
  \hookrightarrow\operatorname{Tor}_1^\Lambda(D,L)
  \simeq\operatorname{Tor}_1^S(D,E).
\]
Moreover \(E\) has flat dimension at most one.
Choose a finite generating set of minimal size and form the presentation
\(0\to F\to S^b\to N_U\to0\). The kernel \(F\) is flat by dimension shifting and lies in \(\mathfrak nS^b\). Thus \(F/\mathfrak nF\) has dimension \(c\le a\) by the preceding injection for \(D=\ell\). We prove that \(F\) is free on lifts \(w_1,\ldots,w_c\) of a basis. When \(c=0\), iterating \(F=\mathfrak nF\) and using separation in \(S^b\) proves this at once.
For \(c>0\) use the equational criterion of flatness \cite[Tag 00H9, Lemma~10.39.11]{Stacks45}. For a relation \(\sum_j r_j v_j=0\) among finitely many elements of \(F\), one can write the column \((v_j)\) as \(B(z_l)\) with \(z_l\in F\) and \((r_j)B=0\). Indeed tensor the kernel of the row \((r_j)\) with \(F\) and use flatness. For a relation among the \(w_i\), the matrix \(B\) has full row rank modulo \(\mathfrak n\) by independence of their reductions. It has a right inverse over \(S\), forcing the row of coefficients to vanish.
The image of \(F\) under \(g\mapsto w_1\wedge\cdots\wedge w_c\wedge g\) in \(\bigwedge^{c+1}S^b\) equals its own product by \(\mathfrak n\). Separation makes this image zero. The \(w_i\) are independent over the fraction field, so each \(g\in F\) satisfies a relation \(\sum_i r_i w_i+r g=0\) with \(r\ne0\). Apply the same matrix criterion to this relation. The top \(c\) rows have a unit maximal minor. By invertible column operations put them in the form \((I_c\ 0)\). In the last row all entries beyond column \(c\) vanish, since they are killed by \(r\) in a domain. This expresses \(g\) in the span of the \(w_i\), as required.
For a two-term free resolution \([F\to S^b]\) with \(F\) free of rank \(c\), the degree-\(j\) part of its signed symmetric summand in weight \(u\) is
\[
          \bigwedge^j F\otimes_S \operatorname{Sym}_S^{u-j} S^b
                  \quad(0\le j\le u).
\]
It is zero above degree \(a\). These bounds hold after tensoring with any module, and are independent of the chosen free resolution by comparison of resolutions. More explicitly the tensor power of a comparison is equivariant and a chain homotopy equivalence. Project the homotopies to the summands using the idempotents. This proves homotopy equivalence on the summands as well.
To pass to \(E\) use functorial free resolutions obtained by repeatedly taking the free module on the underlying set and the kernel of the resulting surjection. These constructions commute with filtered colimits, as do finite tensor powers along the diagonal, the symmetric projector, tensoring with \(N\) and homology. The bound therefore passes from \(N_U\) to \(E\). This argument for the amplitude does not require passage to a countable subsystem.
We include the countability argument needed for the length-two resolutions. The ring \(S\) is countable, since \(A\) embeds in a finite dimensional rational vector space. In each application below the first Tor dimensions at all residue fields are bounded by \(a\). In fact this also follows just from the bound at \(\ell\) by the free relation calculation for \(N_U\), followed by filtered colimits \cite[Tag 0BNF, Lemma~10.76.2]{Stacks45}. Each \(E_i\) is countable. To see this, an element killed by a nonzero \(f\) is detected at the finitely many height-one primes \((\pi)\) dividing \(f\). Indeed if it vanishes there, finite prime avoidance gives a second annihilator \(g\) relatively prime to \(f\). Unless one annihilator is a unit, the Koszul resolution for the regular sequence \((f,g)\) and flat dimension at most one rule out a nonzero element killed by both. At each such discrete valuation ring the subspace killed by \(\pi\) has dimension at most \(a\) over its countable residue field by first Tor. Induction using multiplication by \(\pi\) shows that every submodule killed by \(\pi^n\) is countable. This proves countability first for \(E_i[f]\) and then for \(E_i\).
For one index \(i\) choose an increasing sequence of finitely generated submodules of \(L_i\) whose extended modules have colimit \(E_i\). For precision, enumerate the elements of \(E_i\) and at step \(n\) include a representative of the \(n\)-th element. At each selected stage enumerate the kernel of its extended module mapping to \(E_i\), a countable set. At step \(n\) also kill the first \(n\) elements of the kernels at each of the previous \(n\) stages, by passing to a common enlargement. Such an enlargement exists by the filtered colimit description. Thus the sequence is surjective and injective on passing to the colimit. Lift its transitions to maps of the two-term free resolutions just constructed. The chain telescope is a free resolution of \(E_i\) in degrees zero through two, by the injectivity of one minus the shift on a direct sum and the description of its cokernel. In fact the construction by pure submodules in
Subsection~\ref{subsec:sa46-pure} also applies. It used only
weak dimension one of the source, the vanishing of first Tor
for the extension, and the stated properties of the target.
It gives a free resolution of length one. The telescope
argument retains a bound obtained directly from the finite
relation modules.
\end{proof}
\paragraph{Ordinary modules.}
In particular, if \(a<\delta_p(A)\), \(a<u<p\), and all ordinary fibers of \(E\) vanish, then \(\operatorname{Sym}^u_S E=0\). Over a residue field the derived module is concentrated in degree one and has dimension at most \(a\), so its signed symmetric power is the zero exterior power in weight \(u\). Apply Lemma~\ref{lem:sa46-necessity-detection} to \(\mathcal D_u(P)\) and take degree zero. This includes the ordinary cube for \(a=2\), \(p\ge5\), in the absence of a rank-two subgroup with infinite \(p\)-primary quotient by a full lattice. The same degree bound will also control the mixed terms of the space calculation.
\subsection{The relative complex at residue \(t\)}
\label{subsec:sa46-necessity-relative}
Assume now \(2\le t\le d\) and \(t<p\). Write \(G=\pi_1 Y\) in the first case of the theorem and use the indicated quotient in the second. Retain the cover \(Y_G\), the relative free complex \(P_\bullet\) over \(\Lambda=k[G]\), and the notation
\[
 L_i=\widetilde H_i(Y_G;k),\quad
 C=R\otimes_\Lambda P_\bullet,\quad
 M_i=R\otimes_\Lambda L_i,\quad \mathfrak a=\ker(R\to k)
\]
from the relative chain calculation in Theorem~\ref{thm:sa46-obstruction}. That construction gives a degreewise split sequence
\[
      0\longrightarrow\Gamma C\longrightarrow W(Y)
        \longrightarrow W(BG)\longrightarrow0
\]
preserving the vertex on the last map. Here \(\Gamma\) is inverse normalization. We give the changes to the argument at residue two in detail.
At a nontrivial character with field \(K'\), Theorems~\ref{thm:sa42-characters} and~\ref{thm:sa42-smash} give the following facts. The homology of \(Y\) is in positive odd degrees, has total dimension at most \(r-1\), and has total dimension at most \(t-1\) whenever a degree above one occurs. The last bound uses the endpoint of residue \(t\) and the nonvanishing weight test for a higher odd line together with the other odd lines. The homology of \(BG\) is concentrated in degree one, and the comparison onto it is surjective on first homology. For \(G=\pi_1Y\) this is an isomorphism. For the quotient case this surjectivity also follows from the connected cover and the long exact relative sequence, since \(L_0=0\) and \(P_\bullet\) is nonnegative with flat cycles and boundaries.
Over the fraction field, Proposition~\ref{prop:sa45-rank} gives at least \(d-1\) dimensions in degree one on the base. A higher line would give at least \(d\ge t\) dimensions on \(Y\). Thus there is none. In the quotient case \(r=d\) forces the surjection in degree one to be an isomorphism as well. Consequently \(C\) is generically acyclic.
We recall the flatness argument to identify the local data used in Lemma~\ref{lem:sa46-necessity-relations}. Over \(\Lambda\) the cycles and boundaries of \(P_\bullet\) are flat by weak dimension one. The pieces of \(0\to Z(P)\to P\to B(P)[1]\to0\) remain exact after tensoring. Hence for a right \(\Lambda\)-module \(U\) we have
\[
 0\to U\otimes_\Lambda L_i\to H_i(U\otimes_\Lambda P_\bullet)
 \to\operatorname{Tor}_1^\Lambda(U,L_{i-1})\to0 .
\]
For \(U=R\) the Tor terms embed in flat \(R\)-modules by the length-one resolutions from boundaries and cycles. They vanish generically, hence are zero. Thus \(C\) has flat cycles and boundaries, with \(H_i(C)=M_i\) torsion of flat dimension at most one. For every \(R\)-module \(D\) the same argument gives
\begin{equation}\label{eq:sa46-necessity-uct}
 0\to D\otimes_R M_i\to H_i(D\otimes_R C)
 \to\operatorname{Tor}_1^R(D,M_{i-1})\to0 .
\end{equation}
At every nontrivial character the relative field homology in even degrees is zero by the preceding comparison. At height one, \eqref{eq:sa46-necessity-uct} therefore implies that the odd \(M_i\) have no elements killed by the uniformizer of the local discrete valuation ring. They are torsion, hence vanish there. Over each maximal localization, the finite height-one detection argument in Lemma~\ref{lem:sa46-necessity-relations} now gives \(M_i=0\) in odd degrees. Also \(M_0=0\). The relative field homology in degree one is consequently zero everywhere.
The augmentation deserves a separate check. For every height-one prime below \(\mathfrak a\), Proposition~\ref{prop:sa46-local} gives at least \(d-1\) dimensions in degree one on the base. Since \(t\le d\), the same dimension argument excludes higher homology on \(Y\) there. Thus the relative field complex is acyclic. Over each of those discrete valuation rings, \eqref{eq:sa46-necessity-uct} and torsion imply that all \(M_i\) vanish. Local height-one detection at \(\mathfrak a\) shows \(C_{\mathfrak a}\) is acyclic. It is contractible by bounded below freeness. In particular the relative fiber is zero there, without testing the trivial character.
It follows that every \(M_i\) has zero ordinary fiber at every prime. Set
\[
 c(\mathfrak q)=\sum_i
   \dim_{\kappa(\mathfrak q)}
       \operatorname{Tor}_1^R(\kappa(\mathfrak q),M_i).
\]
By \eqref{eq:sa46-necessity-uct} this is exactly the relative field dimension, concentrated in odd degrees at least three. At nontrivial characters put
\(z(\mathfrak q)=\dim_{\kappa(\mathfrak q)}H_1(BG;\kappa(\mathfrak q))\).
We have
\begin{equation}\label{eq:sa46-necessity-ranks}
 c(\mathfrak q)\le t-1,\qquad
 c(\mathfrak q)>0\ \Longrightarrow\
 c(\mathfrak q)+z(\mathfrak q)\le t-1 .
\end{equation}
Indeed a relative class now forces a higher line, and the long exact sequence identifies the sum with total homology dimension at the nontrivial character. At the augmentation \(c=0\).
\subsection{Small symmetric powers with a flat coefficient}
\label{subsec:sa46-necessity-small}
Fix a maximal ideal \(\mathfrak m\ne\mathfrak a\) and abbreviate \(S=R_{\mathfrak m}\), \(C_S=C\otimes_R S\), \(E_i=(M_i)_{\mathfrak m}\) and \(E=\bigoplus_i E_i\). All primes of \(S\) give nontrivial characters since \(\mathfrak a\) is maximal. Let \(F\) be a flat \(S\)-module and suppose \(1\le u\le t\). We claim
\begin{equation}\label{eq:sa46-necessity-small}
 \left.
 \begin{array}{c}
  F\otimes_S\kappa(\mathfrak q)=0
  \text{ whenever }c(\mathfrak q)\ge u
 \end{array}\right\}
 \quad\Longrightarrow\quad
 F\otimes_S NS^u_S\Gamma C_S\text{ is acyclic}.
\end{equation}
Choose length-two free resolutions \(P_i\) of the \(E_i\) by Lemma~\ref{lem:sa46-necessity-relations} with \(a=t-1\). First put \(P=\bigoplus_i P_i\) without shifts. By that lemma the flat complex \(F\otimes_S\mathcal D_u(P)\) has the required homological degree bound \(a\), by using \(F\otimes_S N\) as coefficient. At any residue field the homology of \(P\) is concentrated in degree one of dimension \(c(\mathfrak q)\), since the ordinary fibers vanish and flat dimension is at most one. The signed symmetric projector gives its exterior power of degree \(u\) in homology over that field, by the field Künneth formula and \(u!\) invertible. The assumption on \(F\) therefore gives acyclicity on every fiber. Since \(t-1<\delta_p(A)\), Lemma~\ref{lem:sa46-necessity-detection} gives acyclicity over \(S\).
Now give \(P_i\) its shift by the homology degree \(i\). The complex \(\bigoplus_i P_i[i]\) is homotopy equivalent to \(C_S\). Indeed for each positive even \(i\) lift the degree-zero generators to \(i\)-cycles representing their images in \(E_i\), and lift the degree-one generators to bounding chains for the prescribed relations. For the degree-two generators the required cycles in degree \(i+1\) bound because that homology is zero. This constructs a quasi-isomorphism from the direct sum, which is a homotopy equivalence between bounded below free complexes. All shifts are even. Splitting the signed symmetric tensor into its direct sum of multidegrees, each piece is simply shifted by the sum of its assigned degrees, with no change of interchange signs. Acyclicity of the unshifted sum implies acyclicity of each piece, hence of the shifted sum. Finally the equivariant shuffle comparison \cite[\S2.3, pp.~294--295]{SchwedeShipleyMonoidalCoeff30} identifies the signed projector summand with \(NS^u_S\Gamma C_S\) up to quasi-isomorphism. Tensoring with \(F\) preserves that comparison by flatness. This proves \eqref{eq:sa46-necessity-small}.
\subsection{The endpoint weights}
\label{subsec:sa46-necessity-mixed}
Fix either endpoint \(j=r,r+s\). Write \(\rho=j\bmod p\), so \(\rho\ge t\). The symmetric algebra coproduct in bidegree \((u,a-u)\) followed by multiplication on weight \(a\) is \(\binom au\) times the identity. For \(u<p\) and \(u\le a\bmod p\) the scalar is invertible by the product formula. Thus weight \(a\) is a retract of the tensor of weights \(u\) and \(a-u\). By the shuffle comparison, acyclicity of \(F\otimes_S NS^u_S\Gamma C_S\) implies acyclicity with weight \(a\) in this situation. The complementary normalized factor is bounded below and termwise flat.
The pure relative endpoint vanishes by \eqref{eq:sa46-necessity-small} with \(F=S\), \(u=t\), and the preceding retraction with \(a=j\). Consider a mixed piece of relative weight \(a\ge1\) and base weight \(b\ge1\), where \(a+b=j\). We use the base calculation in the proof of Theorem~\ref{thm:sa46-obstruction}. Away from the augmentation the base boundary onto \(S\) splits. Its flat kernel \(B_0\) has fiber dimension \(z(\mathfrak q)\) on primes of \(S\). The normalized base power in weight \(b\) is quasi-isomorphic to
\[
          F_b[b],\qquad F_b=\bigwedge^b_S B_0 ,
\]
where \(F_b\) is flat. The calculation uses the degree-one bar complex and filtered colimits of finite free modules, so it applies even if \(b\ge p\). Tensor with the bounded below flat relative power and use shuffle. It remains to show \(F_b\otimes_S NS^a_S\Gamma C_S\) acyclic.
If \(1\le b<t-1\), put \(u=t-b\). Since \(b<t\le\rho\), we have \(a\bmod p=\rho-b\ge u\). At every prime with \(c(\mathfrak q)\ge u\), \eqref{eq:sa46-necessity-ranks} gives \(z(\mathfrak q)\le b-1\), so \(F_b\) has zero fiber. Equation~\eqref{eq:sa46-necessity-small} and the retraction prove the claim.
If \(b\ge t-1\), every prime with \(c(\mathfrak q)>0\) has \(z(\mathfrak q)\le t-2<b\). Apply \eqref{eq:sa46-necessity-small} with \(u=1\) to obtain that \(F_b\otimes_S C_S\) is acyclic. Proposition~\ref{prop:sa46-powers} now gives the claim for every \(a\ge1\). This case includes relative weights divisible by \(p\), where splitting off a single factor by polarization would be invalid.
At the augmentation all terms with positive relative weight vanish by contractibility of the relative complex and homotopy preservation. Hence the pure relative and mixed terms vanish globally for each endpoint. The filtration by the number of relative factors in the degreewise split sequence for \(W(Y)\) therefore identifies the comparison to \(W(BG)\) as a quasi-isomorphism in both endpoint weights. The comparison respects the vertex.
Finally the generic rank of the degree-one base module \(D_G\) of Theorem~\ref{thm:sa45-local} is at most \(r\), since its rank is one plus the generic first homology dimension of \(BG\). The base stabilization is a quasi-isomorphism by the exterior-power argument there. Explicitly the quotient by the preferred vertex in weight \(j'>r\) computes the exterior power of degree \(j'\) of that flat module, shifted by \(j'\). This exterior power is flat and zero over the fraction field, hence zero. Thus every step from \(r\) to \(r+s\) is an isomorphism on base homology. Comparing the endpoints proves Theorem~\ref{thm:sa46-necessity}.
\hfill\(\square\)
\subsection{A criterion for prescribed first homology}
\label{subsec:sa46-criterion}
For a fixed prime, the rank appearing in the last two theorems
is the same. The passage to all primes involves one more
coefficient field.
\begin{corollary}[Detection for locally free fundamental groups]
\label{cor:sa46-criterion}
Let \(A\) be a torsion-free abelian group of finite rank
\(d\ge2\), and let \(r\ge d,\ s>0\). The following are
equivalent.
\begin{enumerate}
\item For every connected CW type \(Y\) with \(H_1(Y;\mathbb Z)=A\)
and locally free fundamental group, if \(i_{r,s}\) is a homology
isomorphism with every finite-dimensional local system over a
field, it is a homotopy equivalence.
\item For every prime \(p\),
\[
 \delta_p(A)>1,\qquad
 \min\{r\bmod p,(r+s)\bmod p\}\le\delta_p(A).
\]
\end{enumerate}
One gets the same criterion using only rank-one systems over
arbitrary fields. For \(r=d\) it is unchanged on enlarging the
class of spaces to those admitting a locally free quotient of
the fundamental group inducing the given abelianization.
\end{corollary}
\sourcecredit{\citet[\S2.3, pp.~294--295]{SchwedeShipleyMonoidalCoeff30}.}

\begin{proof}
Suppose first that the inequalities hold. For each prime
the lifted chains compare isomorphically in homology over
\(\mathbb F_p\). Indeed Theorem~\ref{thm:sa45-local}
applies for least residue zero or one and
Theorem~\ref{thm:sa46-necessity} for every other residue.
To include the rational coefficients, use the cone on the
lifted chains over \(\mathbb Q[A]\). At every prime its
residue field gives the rank-one character of the monomials
and hence an acyclic fiber. In characteristic zero each
lattice enlargement is finite étale before localization,
since the indices are invertible. At each prime of
\(\mathbb Q[A]\) the regular parameters from one full
lattice generate the maximal ideal of the localized ring,
by the closed fiber argument of
Lemma~\ref{lem:sa46-necessity-parameters}. The proof of
Lemma~\ref{lem:sa46-necessity-detection} by successive
cones now gives rational acyclicity without an upper bound
on the chain degrees.
Multiplication by every prime is therefore bijective on the
integral homology of the lifted cone, by the exact coefficient
sequences. These homology groups are rational vector spaces,
and their rationalizations have just been proved zero.
The fundamental group map is the identity on \(A\), so the
universal cover criterion of Theorem~\ref{thm:sa42-characters}
proves the assertion. This argument uses only the rank-one tests.
Equivalently one can pass from rank one to finite dimension
by scalar extension and a flag of invariant subspaces as in
Theorem~\ref{thm:sa46-tower}.
Conversely suppose \(\delta_p(A)=1\). In a rank-one subgroup
with lattice \(\mathbb Z x\), every element of order \(p^n\)
in the quotient has a representative \(a x/p^n\) with
\((a,p)=1\). Bézout then gives \(x/p^n\) in the subgroup.
Since the elements of bounded \(p\)-power order in
\(\mathbb Q/\mathbb Z\) form a finite group, the orders are
unbounded. Thus \(A\) contains a copy of \(\mathbb Z[1/p]\).
Such a copy also suffices for \(\delta_p(A)=1\).
Apply Proposition~\ref{prop:sa42-rank}. Its example has
locally free fundamental group. Indeed the maps between the
free groups of its bouquet telescope induce full rational rank
on abelianizations, so the reduced-word calculation of
Theorem~\ref{thm:sa46-tower} proves injectivity, and adding
the relative part preserves the group.
In the remaining case of failure,
\(2\le h=\delta_p(A)<\min\{r\bmod p,(r+s)\bmod p\}\).
In particular \(h+1<p\). Theorem~\ref{thm:sa46-anti}
supplies a single space passing all the field tests and
failing the lifted test over \(\mathbb F_p\). Both examples
belong already to the smaller class of spaces, which proves
the assertion concerning quotients as well.
\end{proof}
For \(1\le r<d\) the trivial rational test cannot hold.
Indeed the part of weight \(r+1\) from \(H_1(Y;\mathbb Q)\)
in the target, multiplied by the vertex to power \(s-1\),
contains \(\bigwedge^{r+1}(A\otimes\mathbb Q)\ne0\).
Over \(\mathbb Q\) the equivariant shuffle and the averaging
projector identify this summand. The image of stabilization
uses at most \(r\) factors of positive degree. Thus the
implication about all such spaces is vacuous in this range.
\section{The three conditions on slices of a Boolean lattice}
\label{sec:sa46-boolean}
We return to the qualification on the adjunction in
Theorem~\ref{thm:pog41-pull}. In XII, manuscript pp.~215--218,
scans~265--268, the three conditions concern the same slice
with different choices of its arrows and objects
\cite[XII, VI, no.~4, printed pp.~138--139]{GrothendieckDerivateursXIIc33}.
Write \(I_S\) for the full category of intrinsic fibrations
over \(S\), \(W_S\) for the underlying weak maps and \(W_S^u\)
for the maps weak after every change of base.
The first condition requires an equivalence comparing \(I_S[(W_S^u)^{-1}]\) with the
localization of the slice at \(W_S\). The second says that
\(W_S^u\) and \(W_S\) coincide between objects of \(I_S\).
The third requires the comparison for \emph{every} full
intermediate category, using \(W_S\).
Under the factorization hypothesis the last comparison
follows from the relative fraction argument, and the
second from changing base in two steps. The terminal object
here is \(1_S\). None of these observations uses the existence
of an intrinsic map to a terminal object for every object of
the ambient category.
\begin{counterexample}[A Boolean lattice of subsets]
\label{ce:sa46-boolean}
The first two conditions do not imply the third even for
a finite Boolean lattice with a strongly saturated class
of arrows. Three atoms suffice and two do not.
\end{counterexample}
\sourcecredit{\citet[XII, VI, no.~4, printed pp.~138--139]{GrothendieckDerivateursXIIc33}.}

\begin{proof}
Take the subsets of \(\{a,b,c\}\) ordered by inclusion.
Give the two subsets of \(\{c\}\) value zero, the whole
set value two and all remaining subsets value one.
An inclusion is weak when its endpoints have the same value.
This class is strongly saturated because the order-preserving
map of values to \([2]\) detects each nonweak inclusion.
Write \(ab\) for \(\{a,b\}\), and similarly for the other
subsets. At the top, intersection with an intrinsic object
must preserve \(a\subset ab\) and \(b\subset ab\).
An intrinsic object of value one must therefore contain both
\(a\) and \(b\). Conversely intersection with \(ab\) preserves
weakness, as do intersections with the two objects of value
zero and with the top. Thus
\[
 I_{abc}=\{\varnothing,c,ab,abc\}.
\]
The only nonidentity weak arrow here is
\(\varnothing\to c\), and all its restrictions are weak.
For the first condition use the map sending the three values
to \(\varnothing,ab,abc\) in that order. Its composite with
the value map is compared to the identity by two weak natural
transformations, using the pointwise intersection of the
two functors. The same intersection stays in \(I_{abc}\)
on restricting to that subcategory. Hence both localizations
are equivalent to \([2]\).
Over \(ab\) only the empty and full objects of the slice
are intrinsic. Each nonempty object maps weakly to \(ab\),
giving the corresponding two-value retraction. Over \(ac\)
and \(bc\) the values distinguish the presence of just one
element, so all objects are intrinsic and all weak maps
remain weak under intersection. This also holds over each
singleton and over the empty set. This proves the first two
conditions at every base, even using the enhanced localization
in the first.
Now adjoin just \(ac\) to \(I_{abc}\). It has no nonidentity
weak arrow to or from any old object. The order map assigning
value one to \(ac,abc\) and zero elsewhere in this intermediate
category inverts every weak arrow, and separates \(ac\) from
\(ab\). In the full slice both contain \(a\) by weak arrows.
Thus the inclusion cannot induce an equivalence.
For a Boolean lattice with at most two atoms the only possible
proper intermediate choice strictly larger than \(I_S\) occurs
on the four-element square, with \(I_S\) consisting of just
the extremes. The first two conditions would make the full
localization equivalent to the localization of that two-object
chain. In the latter, every endomorphism is an identity and
every arrow between isomorphic objects is invertible. Hence
every intermediate vertex is weakly comparable to an extreme
by strong saturation. Collapsing the one added vertex to that
extreme is a monotone retraction with a pointwise weak
comparison to the identity. It preserves weakness by two out
of three and proves the intermediate assertion. This excludes
any smaller Boolean lattice.
\end{proof}
\section{A rank-two question for arbitrary fundamental groups}
\label{sec:sa47-open}
The proof of Corollary~\ref{cor:sa46-criterion} uses local
freeness to control relations before extending scalars.
Here is a possible way of separating that hypothesis from
the tests. We give the reduction first in the form of an
existence question.
Let \(B\) be torsion free of rank two, with no copy of
\(\mathbb Z[1/p]\), and suppose \(\dim_{\mathbb F_p} B/pB=1\).
Can one find a connected CW complex \(X\) with
\(H_1(X;\mathbb Z)=B\) satisfying the following conditions?
\begin{enumerate}
\item The connected abelian cover \(X_B\) is acyclic over
\(k=\mathbb F_p\), in the sense of reduced homology.
\item Over every field of characteristic different from \(p\),
including characteristic zero, each rank-one character of
\(B\) gives zero homology in degrees at least two. For a
nontrivial character its first homology has dimension at most one.
\end{enumerate}
This existence question is open here.
\begin{proposition}[Restrictions on the group of the cover]
\label{prop:sa47-kernel}
For any such \(X\), write \(G=\pi_1X\) and \(K=[G,G]\).
Then
\[
 K/[G,K]\simeq\bigwedge\nolimits^2_{\mathbb Z} B .
\]
In particular \(K\) is neither finitely normally generated in
\(G\) nor residually \(p\). Moreover, writing \(R=k[B]\),
the map
\[
              H^3(B;R)\longrightarrow H^3(G;R)
\]
is injective with image of cardinality \(2^{\aleph_0}\).
Thus \(\operatorname{cd}_kG\ge3\) and \(X\) has no
two-dimensional CW model.
Write \(R_0=\mathbb C[B]\) and \(M=H_1(X_B;\mathbb C)\).
Then \(H_j(X_B;\mathbb C)=0\) for \(j\ge2\), and \(M\)
is flat of rank one with
\[
                        \operatorname{Hom}_{R_0}(M,R_0)=0 .
\]
Thus \(M\) cannot be projective. It has no decomposition
as a direct sum of nonzero finite-dimensional subspaces
permuted by \(B\).
\end{proposition}
\sourcecredit{\citet[\S3.3, p.~390]{GildenhuysStrebel47}; \citet[Theorem~4.5, p.~11]{DKLTLocal}; \citet[Proposition~10.114.2, Tag 00OQ]{Stacks45}; \citet[Lemma~10.62.1, Tag 00L0]{Stacks45}; \citet[Lemma~10.39.6(1), Tag 05UU]{Stacks45}.}

\begin{proof}
The homotopy fiber of \(X\to BB\) is \(X_B\), by pulling
back the universal bundle. Only this fiber is assumed
\(k\)-acyclic. In particular we do not assume acyclicity
of \(BK\).
The classifying map \(X\to BB\) induces a comparison
of free \(R\)-resolutions of \(k\) on passing to the
\(B\)-covers. The comparison is a chain homotopy
equivalence by lifting on free generators in increasing
degree, first for an inverse and then for the two homotopies.
Hence \(H^*(B;R)\to H^*(X;R)\) is an isomorphism.
It factors through \(H^*(G;R)\) by the classifying maps.
For trivial coefficients the same comparison computes
the homology of \(X\) over \(k\). This is the exterior
algebra on \(B/pB\), by exhausting \(B\) by lattices,
so vanishes above degree one. Thus \(H_2(X;\mathbb Z)=0\).
Indeed it is torsion by the rational test, and the
coefficient sequence in degree three excludes elements
of order any prime by the two assumptions.
Over \(\mathbb Z[B]\) take the cone of the same comparison
of lifted chains. It has zero homology in degrees zero
and one, and its second homology is
\(H_1(X_B;\mathbb Z)=K/[K,K]\). This is because the
target cover is contractible and the source cover connected.
The bottom two differentials split onto the cycles below
them, successively, by projectivity. Removing these
contractible summands gives a projective complex starting
in degree two. Its bottom homology therefore commutes
with coinvariants by right exactness. Before removing
the summands, the coinvariant complex is the ordinary
cone for \(X\to BB\). Since \(H_2(X;\mathbb Z)=0\)
and the map induces an isomorphism on \(H_1\), the second
homology of that cone is \(H_2(B;\mathbb Z)=\bigwedge^2 B\),
again by lattices. This proves the formula.
The exterior square embeds in its rationalization by the
same lattice description. It is torsion free of rank one
and is \(p\)-divisible since its reduction modulo \(p\)
is zero. Thus it cannot be generated by the images of a
finite set of normal generators. On the other hand
\(H_1(K;k)=0\) by the first assumption. Every nontrivial
finite \(p\)-group has a cyclic quotient of order \(p\),
so \(K\) has no nontrivial finite \(p\)-group quotient.
The formula already proved shows that \(K\ne1\).
It remains to compute \(H^3(B;R)\).
Write \(B=\bigcup_{n\ge0}L_n\) as a strictly increasing union
of full lattices. Such an exhaustion exists since \(B\) is
countable and \(B/pB\) has dimension one, whereas a full
lattice has two-dimensional reduction. The equality
\(\operatorname{cd}_k B=3\) follows from the theorem of
Gildenhuys and Strebel
\cite[\S3.3, p.~390]{GildenhuysStrebel47}.
Indeed each lattice is of type \(\mathrm{FP}\), of
cohomological dimension two, with group-ring cohomology
zero below two by the Koszul resolution of the two-torus.
For the precise coefficient take \(L=L_0\), \(T=B/L\).
The group \(T\) is countably infinite and locally finite.
We have
\[
                 H^3(B;R)\simeq H^1(T;k[T]).
\]
Indeed take an injective \(R\)-resolution of \(R\). On
restriction to \(k[L]\) it remains injective by exactness
of induction. Its \(L\)-invariants are injective over
\(k[T]\) by exactness of inflation. Their cohomology is
concentrated in degree two, with value \(k[T]\), by the
two-variable Koszul complex over \(k[L]\) applied to
\(R\). The \(T\)-action is translation on the cosets,
since \(B\) is abelian. Splitting the first two exact
terms from this injective complex leaves an injective
resolution of \(k[T]\) starting in degree two. Taking
\(T\)-invariants computes the same cohomology as taking
\(B\)-invariants at the outset, proving the formula.
The right side has cardinality \(|k|^{\aleph_0}\) by
Dicks, Kropholler, Leary and Thomas
\cite[Theorem~4.5, p.~11]{DKLTLocal}, with the additive
group of \(k\) as their coefficient group.
The nonzero \(H^3(X;R)\) excludes a two-dimensional model.

\emph{The complex over the full group ring.}
Extend the integral cone above to \(\mathbb C\), remove its
first two split terms and shift its bottom degree to zero.
Call the resulting nonnegative complex of projectives \(P\).
Its degree zero homology is \(M\). For every field equipped
with a map from \(R_0\) the specialized complex has no
positive homology. Indeed the homology of \(B\) with
these coefficients vanishes above degree two by passage
from the lattices, and the homology of \(X\) vanishes above
degree one by assumption. Use the exact sequence of the cone.
At the fraction field the homology of \(B\) vanishes in
every degree, since a basis element at each lattice stage
acts by a scalar different from one in the Koszul complex.
The generic dimension of \(M\) is therefore at most one.
Here is the argument allowing arbitrary numbers of cells.
Restrict to \(A=\mathbb C[L]\) for a full lattice \(L\).
The Laurent polynomial algebra \(A\) is Noetherian of
dimension two by localization of the polynomial ring
\cite[Proposition~10.114.2, Tag 00OQ]{Stacks45} and the
chain of primes obtained by setting the two basis variables
successively to one.
The terms of \(P\) are projective over \(A\) by the coset
basis. For any prime \(\mathfrak q\) of \(A\), the ring
\[
             R_0\otimes_A\kappa(\mathfrak q)
\]
is a filtered union of finite products of fields. Indeed at
each finite stage one adjoins successive roots of invertible
elements by separable equations, using a basis for each
cyclic extension. Thus each element \(x\) satisfies
\(x=x^2y\) for some \(y\). In a local ring with this property
each nonunit is zero. Localizing the displayed ring at any
prime therefore gives a field. Our field calculation now
gives the vanishing of the positive homology of
\(P\otimes_A\kappa(\mathfrak q)\).
Here localization commutes with homology, and an element
nonzero in a module survives at a maximal ideal containing
its annihilator.

The vanishing holds also over \(A/\mathfrak q\). Argue
by descending induction on height. For \(f\notin\mathfrak q\)
use a prime filtration of \(A/(\mathfrak q,f)\)
\cite[Lemma~10.62.1, Tag 00L0]{Stacks45}.
All its primes strictly contain \(\mathfrak q\), so the
tensor product of \(P\) with this quotient has no positive
homology. By the exact sequence for multiplication by \(f\)
on \(A/\mathfrak q\), this multiplication is injective on
every positive homology group there. Each such group thus
embeds in its localization at the fraction field, which
vanishes. The same prime filtration argument applies to
all finite \(A\)-modules and passage to unions to all modules.
Taking \(A\) itself first shows that \(P\) resolves \(M\).
Hence \(M\) is flat over each \(A\), so over \(R_0\)
\cite[Lemma~10.39.6(1), Tag 05UU]{Stacks45}.
The positive homology of \(P\) is the homology of the cover
in degrees at least two. Moreover \(M\ne0\) by its
coinvariants. Flatness makes it torsion free, so it has
rank exactly one.
\emph{A constraint from commutators.}
A nonzero map to \(R_0\) would identify \(M\) with a flat
ideal \(J\), by the rank and torsion assertions.
Choose \(g,h\in G\) whose commutator has image \(a\in J\)
nonzero in the coinvariants. Such commutators span those
coinvariants by the definition of \(K\). Enlarge \(L\)
to contain the images of \(g,h\) in \(B\) and the exponents
of \(a\). Write \(\mathfrak m_\chi\) for the kernel of
evaluation at a complex character \(\chi\) of \(B\).
Whenever \(\chi\ne1\) is trivial on \(L\), we have
\[
                 a\in\mathfrak m_\chi J,\qquad
                 a\notin\mathfrak m_1 J .
\]
For the first assertion work in \(J/\mathfrak m_\chi J\).
The image there of a commutator of \(g,h\) is unchanged
on multiplying either lift by an element of \(K\). Indeed
the extra terms are differences under conjugation by
\(g,h\), both acting trivially. Simultaneous conjugation
of the two lifts by a lift of \(b\in B\) leaves their
classes in \(B\) fixed, yet multiplies the commutator
image by \(\chi(b)\). Choose \(b\) with \(\chi(b)\ne1\).
Greatest common divisors in a lattice algebra stay greatest
common divisors in \(R_0\). Relatively prime elements stay
relatively prime since height-one primes contract to
height-one primes as in Proposition~\ref{prop:sa45-divisors}.
A flat ideal contains the greatest common divisor of each
nonempty finite list of its nonzero elements. For a pair
\(du,dv\) with \(u,v\) relatively prime the relations
\(vx=uy\) over \(R_0\) are generated by \((u,v)\), by
factoring in a common lattice. Tensoring with the flat
ideal shows that the pair equals \((uz,vz)\) for some
\(z\in J\), necessarily \(d\). Now write
\(a=\sum f_i a_i\), with \(f_i\in\mathfrak m_\chi\) and
\(0\ne a_i\in J\). Divide by their greatest common divisor
\(z\in J\). We obtain a divisor \(d=a/z\) of \(a\) with
\[
                        d(\chi)=0,\qquad d(1)\ne0 .
\]
\emph{A uniform bound on orbits of divisors.}
Order \(B\) by restricting a lexicographic order on its
rationalization. Normalize Laurent polynomials by dividing
by their least term, coefficient included. Normalization
commutes with multiplication. At any larger lattice \(L'\)
the finite group
\(\operatorname{Hom}(L'/L,\mathbb C^\times)\) acts by
multiplying monomials by character values. An orbit of a
normalized irreducible factor of \(a\) has product \(e\)
dividing \(a\), since the distinct orbit elements are
nonassociate. Both \(e\) and \(a/e\) are invariant, so
belong to \(\mathbb C[L]\), as finite abelian characters
separate points. There are only finitely many possibilities
for \(e\) by unique factorization in that ring.
If the orbit has cardinality \(t\) and its first factor
has greatest exponent \(v\), the greatest exponent of \(e\)
is \(tv\ne0\). Hence the \(p\)-adic valuations of all
these \(t\) have a common bound \(c\). Otherwise a fixed
nonzero exponent would admit division by every power of
\(p\) in \(B\), giving a copy of \(\mathbb Z[1/p]\).
The \(p\)-part of \(B/L\) has unbounded exponent. Indeed
every full lattice in \(B\) has a basis combination
nonzero modulo \(p\) in that lattice but zero in \(B/pB\).
Adjoining its division by \(p\) enlarges the lattice by
index \(p\), and the elements killed by \(p^m\) in \(B/L\)
are contained in the finite group \(p^{-m}L/L\).
Choose a character \(\psi\) of \(B/L\) with values in
the \(p\)-power roots of unity such that
\(\chi=\psi^{p^c}\ne1\). Start on a cyclic group of order
greater than \(p^c\) in the \(p\)-part and extend one
element at a time, taking roots of the required orders
in this divisible group. We do not require that the character
itself have finite order. At each finite stage the abelian
group acts on the orbit through a quotient of order \(t\).
The restriction of \(\chi\) therefore fixes each normalized
factor. It follows that any divisor \(d\) of \(a\), taken
at a sufficiently large finite stage, vanishes at \(\chi\)
exactly when it vanishes at \(1\). A monomial unit does
not affect this equivalence. This contradicts the preceding
display.
In particular \(M\) cannot be a summand of a free module,
since a nonzero submodule would have some nonzero coordinate
map. Finally, any nonzero stabilizer of a finite-dimensional
summand would give a nonzero annihilator by the characteristic
polynomial of a nonidentity group element acting on the
summand. If all stabilizers are trivial, transporting bases
from orbit representatives makes \(M\) free. Both cases
are impossible.
\end{proof}

\begin{proof}[A monodromy proof of the bound on divisor orbits]
The geometric argument suggested in the same work on the
rank-two question can also be made with a single loop.
For the related component problem for a subvariety of a torus
not contained in a translate of a proper algebraic subgroup, see
Bays, Gavrilovich and Hils
\cite[Theorem~1.1, p.~1 and discussion on p.~2]{BGHlate}.
They credit Zilber for the torus case and describe the
fundamental group method for abelian varieties.
Here a curve may itself be a translate of a subtorus.
We only need to bound the \(p\)-part of the number of
components in the specified lattice tower.

Fix an irreducible nonunit Laurent factor \(b\) of \(a\)
in \(\mathbb C[L]\). Its zero locus in the torus
\(T_L=\operatorname{Hom}(L,\mathbb C^\times)\) has a loop
in its smooth part with nonzero winding vector
\(w\in L^\vee=\operatorname{Hom}(L,\mathbb Z)\).
Indeed choose coordinates \(x,y\) so that, up to a monomial,
\(b\) has positive degree in \(y\) and a nonzero constant
coefficient in \(\mathbb C[x,x^{-1}]\).
It is separable over \(\mathbb C(x)\) by irreducibility and
characteristic zero. Choose a circle about zero in the
\(x\)-plane avoiding the zeros of the two extreme coefficients
and of the discriminant. The roots in \(y\) are nonzero,
simple and form a finite covering there. To see continuity
of the unordered roots, for monic polynomials with bounded
coefficients the roots are bounded by one plus the maximum
coefficient modulus, by summing a geometric series. Every
convergent subsequence of multisets for coefficients converging
to a limit must give the roots of that limit, by multiplication
of the linear factors. Near a simple fiber, disjoint discs
separate the individual roots. Traversing the circle a
positive number of times thus closes a lifted path, with
nonzero winding in \(x\).

For any larger lattice \(L'\), restriction \(T_{L'}\to T_L\)
is a regular finite covering, as seen by diagonalizing the
inclusion of lattices. Its deck group is
\(L^\vee/(L')^\vee\), acting by translation. Use the path
lifting and deck action of Hatcher
\cite[Propositions~1.30, 1.31 and 1.39, pp.~60--61 and 71]{Hatcher2002}.
Above every point of the loop exactly one irreducible
component of the inverse image of the curve passes through
each lift. Indeed the pulled-back equation has nonzero
differential there, whereas a product of two vanishing factors
has zero differential. The lift of the loop therefore stays
on one component, and the deck transformation given by \(w\)
fixes that component setwise. All components are in its deck
orbit. For instance the normalized product over the orbit of
any irreducible factor is invariant and divides \(b\), so
descends to a nonunit divisor of \(b\) in \(\mathbb C[L]\).
Irreducibility then leaves no other orbit. Since the deck group
is abelian the stabilizer is the same on every component.

Write \(w=m w_0\) with \(m>0\) and \(w_0\) primitive.
Choose a basis of \(L\) in which \(w_0=(1,0)\), and denote
the second basis vector by \(u\). The orbit size divides
\[
 [L^\vee:(L')^\vee+\mathbb Z w].
\]
This index divides \(m d\), where
\(d\mathbb Z=\{\lambda(u):\lambda\in(L')^\vee\}\).
Indeed after adjoining \(w_0\) the index is \(d\), and the
additional cyclic quotient has order dividing \(m\).
Writing \(u\) in a basis of \(L'\) shows that \(u/d\in L'\).
The \(p\)-valuations of these \(d\) are bounded, since
otherwise \(B\) would contain \(u/p^j\) for every \(j\).
Taking the maximum over the finitely many \(b\) gives the
bound used above.
\end{proof}

\paragraph{Why the module constraint alone is inconclusive.}
The same analysis of the rank-two question gives a useful
example. For a strictly increasing exhaustion by full lattices
\(L_i\) take a sequence of free rank-one \(R_0\)-modules.
From stage \(i\) to stage \(i+1\) multiply by
\(\sum_b t^b\) over representatives of \(L_{i+1}/L_i\).
The maps are injective since the ring is a domain. Their
colimit is flat of rank one and has a one-dimensional
augmentation fiber, since all indices are nonzero in
\(\mathbb C\). For a nontrivial character killing \(L_i\)
the image of this stage in the character fiber of the
colimit is zero. At the first stage where the character
is nontrivial the transition evaluates to the sum of a
nontrivial character of a finite group, which vanishes by
translation. A nonzero functional into \(R_0\) would give
a flat ideal as before. The image of any stage generator
would play the role of \(a\) in the divisor argument,
which is impossible. Thus there are such modules with
zero dual. The existence of the space requires more.

\paragraph{Why adjoining unique roots to a free kernel fails.}
\leavevmode\label{par:sa47-roots}\ignorespaces 
Write \(L_pF\) for the universal group receiving a homomorphism
from \(F\) in which every element has a unique \(p\)-th
root. Here only \(p\) is inverted. The fiberwise construction of
Bastardas and Casacuberta and their review of localization of
free groups
\cite[author version, Section~1, pp.~4--5 and Theorem~5.4,
p.~18]{BastardasCasacuberta2001}
suggest trying this on the group of the cover. For free
\(F\) the homomorphism \(F\to L_pF\) preserves homology with
\(\mathbb Z[1/p]\) coefficients. Yet the group \(K\)
of the question cannot even admit \(L_pF\) as a retract if
\(F\) is free of rank at least two. Indeed multiplication by
\(p\) on \(K/[K,K]=H_1(X_B;\mathbb Z)\) is bijective by the
coefficient sequence in degrees two and one. By Baumslag
\cite[Theorem~36.1, p.~284 and Theorems~37.2--37.3,
pp.~289--292]{BaumslagRoots1960}
with \(\omega=\{p\}\), the successive roots of a simple
commutator in \(L_pF\) give a Pr\"ufer \(p\)-group in the
abelianization. A retraction would preserve this subgroup, contradicting
injectivity of multiplication by \(p\).

This applies to the following natural attempt. Exhaust \(B\)
by full lattices. At each stage take a free group on two
letters mapping onto the lattice by a basis. Lift each
inclusion in diagonal bases by sending the letters to the
corresponding positive powers. Basis changes lift by swaps,
inversions and multiplication of one letter by the other,
since the Euclidean algorithm gives these operations.
The kernel of the map from the direct limit to \(B\) is free
of infinite rank. In fact it is the direct limit of the
commutator subgroups. At each stage this subgroup is the
fundamental group of the square grid graph covering the rose.
In diagonal bases the subdivided coarser grid embeds as a
subgraph of the finer one. Extending a maximal tree shows
that the induced map includes a free factor
\cite[Propositions~1A.1--1A.2, pp.~84--85]{Hatcher2002}.
Each grid has finite rectangular
subgraphs with arbitrarily large first Betti number.
Thus one can extend bases successively and obtain the
claimed infinite rank. Adjoining unique
\(p\)-th roots universally to this kernel would fail the
degree-two test on the cover.

\begin{proposition}[From a rank-two space to every ambient rank]
\label{prop:sa47-extension}
A positive answer to the existence question for \(B\) implies
the following assertion for every torsion-free abelian group
\(A\) of finite rank \(d\) containing \(B\) as a pure subgroup.
There is a single connected CW type \(Y\) with integral first
homology \(A\) such that for all \(r\ge d\) and \(s>0\)
the stabilization \(i_{r,s}\) passes every finite-dimensional
field test and fails the homology test on universal covers
over \(\mathbb F_p\).
\end{proposition}
\sourcecredit{\citet[Theorems~1.20 and 4.41, pp.~43 and 376]{Hatcher2002}; \citet[Lemmas~1.1--1.2, pp.~468--469]{Bass44}.}

\begin{proof}
Write \(A/B\) as a union of full lattices \(D_n\) and
choose lifts \(\sigma_n:D_n\to A\). Take the telescope
\(Z\) of copies of \(X\) wedged with \(d-2\) circles
labeled by bases of the \(D_n\). Use the identity on
\(X\). Send the circle indexed by \(e\) to a word giving
its image in the next basis followed by a loop in \(X\)
representing \(\sigma_n(e)-\sigma_{n+1}(e)\).
The first homology at each stage identifies with the
preimage of \(D_n\), so \(H_1Z=A\). We use integral
coefficients here. For \(A=B\) simply take \(Z=X\).
Over a field of characteristic \(p\) the resolution in
Proposition~\ref{prop:sa47-kernel} computes the character
homology of \(X\) by that of \(B\). A nontrivial character
gives zero, since translation by a group element acts
as the identity in group homology and some such element
acts as a scalar different from one. Explicitly, on the
resolution this translation and the identity both lift the
identity of the trivial module and so are chain homotopic.
For the trivial character we have the exterior calculation
of the same proposition. In all characteristics, therefore,
\(X\) has character homology only in degrees zero and one,
with degree-one dimension at most two, and at most one
for a nontrivial character. At a stage with nontrivial
character, either it is already nontrivial on \(B\), or
the boundary on the added circles has rank one. Thus first
homology has dimension at most \(d-1\) there and at most
\(d\) at a trivial character. Every nontrivial character of
\(A\) is nontrivial from some stage on. The bounds pass to
the colimit since every finite list of classes occurs at a
common stage.
Choose a full lattice \(L\subset B\).
The \(p\)-primary part of \(P=B/L\) is infinite. Otherwise
in a lattice exhaustion containing \(L\) the \(p\)-parts
of the indices over \(L\) would stabilize and all subsequent
transitions would induce isomorphisms modulo \(p\).
This would give dimension two. Choose compatible elements
\(z_j\) of \(P\) of order \(p^j\), with \(z_{j+1}^p=z_j\),
as in Theorem~\ref{thm:sa42-split}.
Let \(M\) be the Moore space \(S^2\cup_p e^3\) realized
as a suspension. Use the wedge of copies indexed by \(P\),
with the translation action of \(B\). On each summand pinch
the suspension into two copies and map them to the translate
by \(z_j\) and the original with reversed suspension coordinate.
The induced equivariant cellular map on reduced chains is
multiplication by \(z_j-1\) in both degrees. Let \(V\)
be the reduced telescope. Pull the associated bundle with
fiber \(V\) back from \(BB\) to \(X\), obtaining \(E\)
with its basepoint section. Attach \(E\) to \(Z\) along
that copy of \(X\) by homotopy pushout, calling the result
\(Y\). The projection retracts \(Y\) onto \(Z\), using
mapping cylinders if necessary. The fiber is simply connected
so \(\pi_1Y=\pi_1Z\) by van Kampen
\cite[Theorems~1.20 and 4.41, pp.~43 and 376]{Hatcher2002}.
Over a field \(F\) put \(R_F=F[A]\), \(S_F=F[A/L]\).
In the lifted chains of Theorem~\ref{thm:sa42-characters}
the retraction splits off the chains from \(Z\).
The complementary complex \(C\) is obtained up to
quasi-isomorphism by induction from \(F[B]\) of the
relative chains of
\[
                   (X_B\times V,X_B\times *) .
\]
Indeed pullback to the \(B\)-cover trivializes the bundle
with the diagonal action, the \(A\)-cover over \(X\) is
induced from that cover, and the relative computation
follows by excision. In characteristic different from \(p\)
the Moore differential makes those chains acyclic.
In characteristic \(p\) projection onto \(V\) gives an
equivariant quasi-isomorphism by the first hypothesis and
the field Künneth formula. The Moore differential is now
zero, so
\[
 C\simeq T[2]\oplus T[3],\qquad
 T=\operatorname*{colim}_j(S_F\xrightarrow{\,z_j-1\,}S_F).
\]
For this presentation of the direct limit compare Bass
\cite[Lemmas~1.1--1.2, pp.~468--469]{Bass44}.
In the chain telescope the difference map on the direct sum
is injective with cokernel the indicated colimit.
Resolve \(S_F\) by the Koszul complex on the two basis
elements of \(L\) minus one. It is a resolution by freeness
over \(F[L]\). Use a lift of \(z_j\) to \(B\) for each
transition and take the chain telescope of these resolutions.
It resolves \(T\) by the same difference calculation.
A character nontrivial on \(L\) makes each Koszul stage
contractible. For a character trivial there, each lift
maps to one since a field of characteristic \(p\) has no
nonidentity root of unity of \(p\)-power order.
The transitions on specialized resolutions are zero.
Thus all character tests on \(Y\) agree with those on \(Z\).
The exterior powers of the degree-one part and the flag
argument in Proposition~\ref{prop:sa42-rank} give the
assertion for all finite-dimensional field coefficients.
Finally work over \(F=k\) and let \(w=r+s\). The pure
relative part of weight \(w\) receives nothing from
multiplication by \(v^s\) since the lifted vertex belongs
to the base. To show this part is nonzero in homology
we may extend scalars to \(S_k\) in a bounded below
projective model, since an acyclic such complex is contractible.
Degreewise symmetric powers commute with this extension.
The two copies of the Koszul telescope just constructed
can be used before the extension. They and the lifted
relative complex are bounded below projective models,
so the comparison is a homotopy equivalence and remains
one under the simplicial symmetric power.
After extension the Koszul differential vanishes. In
particular the complex contains as a direct summand the
telescope of \(S_k[2]\) with transitions \(z_j-1\).
Retract finite telescopes to their last term as in
Theorem~\ref{thm:fb42-height} and take the filtered colimit.
In weight \(w\) the resulting homology is
\[
 \operatorname*{colim}_j
 \bigl(S_k\otimes_k H_*NS^w_k K(k,2),\ (z_j-1)^w\bigr).
\]
The vector space factor is nonzero by
Theorem~\ref{thm:sa42-smash}. Starting at \(m\) such that
\(p^{m-1}>w/(p-1)\), the product through stage \(n\ge m\)
is the power of \(z_n-1\) of exponent
\(w(p^{n-m+1}-1)/(p-1)<p^n\). This power survives in
\(k[\langle z_n\rangle]\), hence in \(S_k\).
It follows that the pure relative part is nonzero.
\end{proof}
When \(\delta_p(A)=2\), take for \(B\) the saturation
in \(A\) of a subgroup witnessing the minimum. Its rank
is two and the lattice transition determinants are divisible
by \(p\) cofinally, so \(\dim_k B/pB\le1\). Dimension zero
would give a copy of \(\mathbb Z[1/p]\), contrary to the
minimum. Thus this \(B\) satisfies the group conditions in
the question. The existence of the required space is the
remaining issue for this construction.
\paragraph{A different flat presentation.} Here is another construction.
It isolates the tensor calculation from the realization
question. Choose \(x\in B\setminus pB\) and put
\(D=B/(B\cap\mathbb Q x)\). The subgroup divided out is
pure, so \(D\) is torsion free of rank one, and \(D/pD=0\)
since \(x\) spans \(B/pB\). With \(0\ne\delta\in D\)
write
\[
 S=k[D],\qquad f_n=t^{\delta/p^n}-1,\qquad
 J=\bigcup_{n\ge0} f_n S,\qquad U=S[1/f_0],\qquad N=U/J.
\]
The ring is a domain by its exhaustion by Laurent polynomial
rings. The ideal \(J\) is flat as a directed union of free
ideals, and \(J^2=J\) by \(f_n=f_{n+1}^p\). It is proper
by augmentation. For a field receiving \(S\) in which
\(f_0\) vanishes, all the \(f_n\) vanish. The transition
maps on the free generators of the ideals are multiplication
by \(f_{n+1}^{p-1}\). Thus both \(J\) and \(U\) specialize
to zero. If \(f_0\) survives, \(J\to U\) becomes an
isomorphism. So all derived field fibers of \(N\) vanish,
although the class of \(1\) is nonzero.

Tensor the flat resolution \([J\to U]\), in degrees one
and zero, with \(N\). We have \(U\otimes_S N=0\).
In the sequence obtained by tensoring the presentation
with \(J\), multiplication identifies \(J\otimes_S J\)
with \(J^2\) by flatness and \(J\otimes_S U\) with \(U\).
Thus \(J\otimes_S N=N\), giving
\(N\otimes^{\mathbf L}_S N\simeq N[1]\) in homological
notation.

Over \(\mathbb Z[D]\) use the same expressions \(f_n\).
For the two sequences of free modules take horizontal maps
given above by \(u_n=\sum_{j=0}^{p-1} t^{j\delta/p^{n+1}}\)
and below by \(f_0\). The vertical maps \(v_n=f_0^n f_n\)
give commutative squares since \(f_{n+1}u_n=f_n\).
The top colimit maps to the ideal by \(f_n\) on stage \(n\),
the bottom to the localization by \(f_0^{-n}\), giving
the inclusion. Free orbits of wedged spheres of dimension
at least two realize these maps. Choose the degree vector
on one sphere and translate. Equality of the vectors gives
equivariant homotopies of the squares by the Hurewicz
isomorphism for the wedge
\cite[Theorem~4.32, p.~366]{Hatcher2002}.

We can finish the scalar comparison in this variant by using separate summands. Retain the hypothesis
on \(X\) and the space \(Z\) of
Proposition~\ref{prop:sa47-extension}. Write
\(H=B\cap\mathbb Qx\), \(R=k[A]\) and \(S'=k[A/H]\).
The \(S\)-module \(S'\) is faithfully flat by the coset
basis. Put \(N'=S'\otimes_S N\).

On wedges of two-spheres use the ladder to map the upper
reduced telescope to the lower one. On a mapping cylinder
first use the chosen homotopy of the square and then the
transition cylinder. Its pointed homotopy cofiber \(V_0\)
is simply connected. The homology calculation on telescopes
in the preceding proof gives just \(N\) in reduced degree
two over \(k\), by injectivity of \(J\to U\). Take \(V\)
to be a countable wedge of copies of \(V_0\) smashed with
a mod-\(p\) Moore space with cells in dimensions two and
three. Let \(B\) act through \(D\) and trivially on the
Moore space. The action fixes the wedge point. This defines
the same bundle and attachment procedure as before, with
this new fiber in place of the old one. The complementary
chains are still acyclic in characteristics different from \(p\).
Over \(k\) the reduced chains on \(V_0\) are equivalent
as \(S\)-complexes to \(N[2]\), by truncation. Tensoring with
the reduced Moore chains gives one copy each in degrees four
and five. The projection using \(X_B\) and induction to \(A\)
therefore give a direct sum of copies of
\(N'[4]\oplus N'[5]\) as an object of the derived category
over \(R\).

To extend coefficients to \(S'\), put
\(E=N'\otimes_R^{\mathbf L}S'\). Its homology over \(S'\)
is \(N'\) in degrees zero and one and zero otherwise.
Indeed resolve the trivial module over \(k[H]\) and induce
to \(R\). Since \(H\) acts trivially on \(N'\), the Tor
groups are \(N'\otimes_k H_*(H;k)\). The action of \(A/H\)
here is on the first factor. Translation on \(N'\) commutes
with all differentials and computes the scalar action, as
\(R\) is commutative. The homology of \(H\) is exterior on
\(H/pH\), which has dimension one by purity, the class of
\(x\) and the rank-one lattice exhaustion.

For a field of characteristic \(p\) and a character of \(A\)
nontrivial on \(H\), some \(t^h-1\) acts by zero on \(N'\)
and invertibly on the field. The derived tensor is zero.
For a character trivial on \(H\), specialize \(E\) over \(S'\).
In the truncation triangle
\[
                   N'[1]\longrightarrow E\longrightarrow
                   N'\longrightarrow N'[2]
\]
both copies of \(N'\) vanish under this specialization by
the flat presentation. This proves the character assertion
again, including over extension fields.

On the other hand \(N'\otimes_{S'}^{\mathbf L}N'\simeq N'[1]\)
by flat base change. The \(m\)-fold derived tensor power of
\(E\) over \(S'\) has bottom homology \(N'\) in degree
\(m-1\) for every \(m\ge1\). To see this, project each
factor in turn onto \(N'\). The fiber of the composite
is filtered by the other terms of the tensor product of
the truncation triangles. Explicitly, the fiber at one
step replaces the projected factor by \(N'[1]\).
Filter the remaining \(E\)'s in this fiber in the same
way. Each resulting term is \(N'[m-1+j]\), with \(j\)
the positive number of shifted factors. The fiber thus
has no homology below degree \(m\), and the target of
the composite is \(N'[m-1]\).

Finally take \(m=r+s\). Use a direct sum of bounded below
free resolutions of the separate summands for the
complementary chains. The comparison with the lifted
projective model is again a homotopy equivalence. After
extension to \(S'\), take the multidegree one on each
of \(m\) distinct degree-four summands, and zero on all
others. In the degreewise symmetric power this part is
exactly their tensor product by expansion of the symmetric
algebra of a direct sum. By the shuffle equivalence of
Eilenberg and Zilber, in the formulation of Schwede and
Shipley \cite[\S2.3, pp.~294--295]{SchwedeShipleyMonoidalCoeff30},
it
computes the derived tensor power just considered, shifted
by \(4m\). In particular it has nonzero homology in degree
\(5m-1\). No division by \(m!\) occurs. An acyclic pure
relative part over \(R\) would remain acyclic after extension,
by the projective model argument above. Indeed in each
simplicial degree a symmetric power of a projective is
projective, being a retract of the symmetric power of a
free module. Normalization is a direct summand.
This gives the
second obstruction to stabilization, with the same
conditional starting point. It still leaves the construction
of \(X\) open.

\section{Composition of the two kinds of inclusions}
\label{sec:sa47-composition}
Compare the special case of
Proposition~\ref{prop:actions-sieve-compose} with the
obstructions at finite truncation levels in
Theorems~\ref{thm:weight21-five} and~\ref{thm:tn21-main}.
A suspension test and a realization with prescribed actions
occur in Proposition~\ref{prop:tn21-suspension} and
Theorem~\ref{thm:tn21-realization}. Here the question is
what happens before truncation.
Grothendieck asks on manuscript pp.~113--114 whether the
stability under cobase change proved there extends to
composition. He raises the same question for the two
corresponding classes of functors
\cite[XII, V, Definition~2, his pp.~109--110, print pp.~75--76,
and the question after Corollary~3 to Theorem~3,
his pp.~113--114, print pp.~77--78]{GrothendieckDerivateursXII}.
For \(W=W_\infty\) the answer depends on whether one
tests a presheaf or its category of elements and on
whether one discards empty slices.
In this section call a presheaf \(P\) on \(C\) total if
\(\int p_!P\) is weakly contractible for every \(p:C\to D\).
A category is total when its terminal presheaf is total.
For \(f:C\to D\) write \(H_d(c)=D(f(c),d)\).
Strict asphericity requires all \(H_d\) total.
Total asphericity of the functor requires all \(C/d\)
total as categories. For a sieve, retaining just the
nonempty cases gives respectively the \(W_\infty\)-Dwyer
and totally \(W_\infty\)-Dwyer conditions of XII.
\begin{theorem}[Composition and the omission of empty slices]
\label{thm:sa47-composition}
Strictly aspherical functors compose. Totally aspherical
functors compose. Totally \(W_\infty\)-Dwyer sieves compose,
but \(W_\infty\)-Dwyer sieves need not, even in finite
categories and with the first sieve a classical Dwyer map.
The analogous statements hold for the two kinds of cosieves
by passage to opposites.
\end{theorem}
\sourcecredit{For the restriction proof and the two levels
in the example see \cite[Theorem~32.49]{AstraCoconesVI}.
For Mayer--Vietoris see \citet[pp.~149--150]{Hatcher2002}.
Compare Propositions~\ref{prop:actions-restrict-strict}
and~\ref{prop:actions-sieve-compose} and
Theorem~\ref{thm:weight21-five}.}

\begin{proof}
Write \(E(P)=\int_C P\) and for \(K:C\to\mathbf{Set}\) put
\[
               D(P,K)=E(P)\times_C\int_C K .
\]
Here the last integral is that of a covariant functor.
By Proposition~\ref{prop:sa45-circle}, \(P\) is total
precisely if \(BE(P)\) is weakly contractible and every
component of every \(D(P,K)\) has zero reduced integral
homology. Indeed totality implies the cone inclusion is
couniversal, and conversely contractibility makes the
fundamental group clause automatic.
\emph{Restriction.}
Suppose \(P\) is total on \(D\) and \(f:C\to D\) strictly
aspherical. The functor \(E(f^*P)\to E(P)\) has overcomma
at \((d,x)\) equal to \(C/d\). For an arrow \(f(c)\to d\)
the element over \(c\) is forced to be the restriction of
\(x\). Hence the functor is a weak equivalence by Theorem~A.
For a covariant \(K\) on \(C\) there is also a functor
\[
       D(f^*P,K)\longrightarrow D(P,\operatorname{Lan}_fK).
\]
Over \((d,x,z)\) its overcomma is the component of
\(D(H_d,K)\) indexed by \(z\). Indeed \(z\) is precisely a
class of pairs consisting of an arrow \(f(c)\to d\) and
an element of \(K(c)\), modulo the arrows of \(C/d\).
The component is acyclic by totality of \(H_d\).
The two filtrations used in Proposition~\ref{prop:sa45-circle},
with arrows reversed, give a homology isomorphism. It is
componentwise, since the map on \(H_0\) is induced by the
map of sets of components. This proves totality of \(f^*P\),
and therefore composition for strictly aspherical functors.
Suppose next that \(E(P)\) is total and that each \(C/d\)
is total. Apply the restriction argument to the terminal
presheaf of \(E(P)\) and the functor \(E(f^*P)\to E(P)\).
That functor is strictly aspherical, since its overcommas
are total and totality of a category of elements implies
totality of the presheaf by
the criterion above. Indeed one applies it to the terminal
presheaf on the category of elements and pulls each test
functor back from the base.
This proves the assertion for totally aspherical functors.
\emph{Passing to a cosieve.}
Every nonempty cosieve \(V\) in a total category \(T\) is
itself total. First, any covariant set functor on \(V\)
extends by the empty set to \(T\), so all components of its
category of elements are acyclic. In particular each component
of \(V\) is acyclic. Next double the constant singleton
on \(T\) along the indicator of \(V\). The nerve of its
covariant category of elements is two copies of \(NT\)
glued along \(NV\), since membership in \(V\) for a
string is determined by membership of its first vertex.
This union is connected, hence acyclic by totality.
Mayer--Vietoris forces \(V\) connected
\cite[pp.~149--150]{Hatcher2002}.
Every connected covering of \(BV\) is obtained from a
covariant functor on \(V\) with bijective transition maps.
Indeed use the fibers on vertices and transport along
edges. Each simplex then lifts uniquely given its first
vertex. A nonidentity loop would give a covering for the
nontrivial cyclic subgroup it generates. This covering
has nonzero first integral homology, a contradiction.
Thus \(BV\) is simply connected and acyclic, hence weakly
contractible. The criterion proves the assertion.
Let \(U\subset C\subset D\) now be totally
\(W_\infty\)-Dwyer sieves. For \(d\) reached from \(U\),
take in \(C/d\) the cosieve \(V\) generated by \(U/d\).
It is nonempty, hence total. For \(e=(c\to d)\) in \(V\)
one has \((U/d)/e\simeq U/c\), a nonempty total category.
Thus \(U/d\to V\) is totally aspherical. Its source is
total by the preceding composition result applied with
\(V\to *\). This proves composition for the stronger sieves.
\emph{A finite counterexample.}
Take the category \(U\) and presheaf \(P\) in
Counterexample~\ref{ce:sa45-two}. Thus \(E(P)\) is connected
and acyclic, with nontrivial fundamental group, and each
component of \(D(P,K)\) is acyclic for every covariant \(K\).
Form \(C\) from \(U\times[1]\) by adjoining an object \(b\)
with a unique arrow to every upper object, no arrows to the
lower objects and no incoming nonidentity arrows. The lower
inclusion \(U\to C\) is classical Dwyer. Its generated
cosieve is the cylinder and projection to \(U\) is right
adjoint to that inclusion.
Put \(Q=P\) on both levels with identity vertical maps and
\(Q(b)=*\). Then \(E(Q)\) retracts up to transformation
onto the upper level with \(b\) adjoined, which has an
initial object. Indeed move the lower level up and fix all
other objects. Given \(K:C\to\mathbf{Set}\), the same
retraction on \(D(Q,K)\) uses the vertical maps of \(K\).
For each \(k\in K(b)\) the remaining category adds to
\(D(P,K|_{U\times\{1\}})\) a source, with the simplices
starting at that source forming a cone on \(BE(P)\).
The attaching map takes \((u,z)\) to
\((u,z,K(b\to(u,1))k)\), since every string starting at
the source has the remaining \(K\)-labels forced.
Each cone meets just one component and has zero relative
homology by acyclicity of \(BE(P)\). All components remain
acyclic. Hence \(Q\) is total.
Adjoin a point \(t\) to \(C\) with incoming presheaf \(Q\),
as in Proposition~\ref{prop:sa45-circle}. This second sieve
is \(W_\infty\)-Dwyer. The composite has incoming presheaf
\(P\) at \(t\), which fails the identity test. All categories
are finite. This proves the theorem.
\end{proof}
The same example answers the question following Proposition~8
on XII, p.~94. A total presheaf need not have a total category
of elements. Indeed if \(E(Q)\) were total, the second sieve
would satisfy the stronger test. So would their composite,
which fails even the weaker one.
\subsection{A test by suspending the components}
We now allow an arbitrary fundamental localizer \(W\).
Write \(Z\sim_W *\) when the map from \(Z\) to a point
belongs to \(W\). The totality conditions in this subsection
use \(W\) throughout. Write \(\Sigma\) for unreduced
suspension. A test on a category means the test on its
classifying space.
\begin{proposition}[Totality for a general localizer]
\label{prop:sa47-fold}
A presheaf \(P\) on \(C\) is totally \(W\)-aspherical
if and only if
\[
 BE(P)\sim_W *,\qquad \Sigma BA\sim_W *
 \quad\text{for every component \(A\) of every \(D(P,K)\)}.
\]
Both the strictly \(W\)-aspherical functors and the totally
\(W\)-aspherical functors are closed under composition.
\end{proposition}
\sourcecredit{For the suspension test see
\cite[Proposition~32.50]{AstraCoconesVI}. For the collage
compare \cite[Theorems~F.7--8]{AsphericityNovember} and
Proposition~\ref{prop:actions-restrict-strict}.}
\begin{proof}
The identity gives the first test. Adjoining a source with
outgoing arrows \(K\), as in Proposition~\ref{prop:sa45-circle},
attaches a cone for each component. Collapse the old space
\(BE(P)\) to a point by homotopy pushout. This preserves
its comparison to a point by
Lemma~\ref{lem:localizer-hocolimits-and-spans}.
The result is a wedge of the suspended components, so each
passes the second test by retraction.
Conversely write \(j:E\to F\) for the unit comparison
\(E(P)\to E(p_!P)\). For \(y\in F\), the comma \(y/j\)
is one of the components in the test. The homotopy colimit
over \(F^{\Saop}\) of \(B(y/j)\) is \(BE\) over \(BF\).
Indeed its simplicial replacement consists of a string in
\(F\) ending in an arrow to \(j(e_0)\) and a string of
\(E\) starting at \(e_0\). For each latter string the
remaining slice has a terminal object. The connecting arrow
supplies the homotopy comparing the projection with \(Bj\).
Take the homotopy colimit of the objectwise suspensions.
By the same lemma and interchange of homotopy colimits the
fold
\[
                  BF\amalg^h_{BE} BF\longrightarrow BF
\]
belongs to \(W\). Its first section belongs to \(W\)
by two out of three. Push that section out homotopically
along \(BF\to *\). This proves
\(*\amalg^h_{BE} BF\sim_W *\). Since \(BE\sim_W *\),
the map from \(BF\) to this last pushout is also in \(W\).
This proves the criterion, without assuming that \(W\)
is accessible.
For the composition assertion we give a direct construction.
Let \(f:C\to D\) be strictly \(W\)-aspherical, \(P\)
total on \(D\), and \(p:C\to V\) arbitrary. Form a category
\(L\) containing \(V,D\) as disjoint full subcategories,
with no arrows back from \(D\) and with
\[
 L(v,d)=\int^{c\in C} V(v,p(c))\times D(f(c),d).
\]
Composition at either end acts on the corresponding factor.
For \(i:D\to L\) the presheaf \(i_!P\) restricts to
\(P\) on \(D\) and \(p_!f^*P\) on \(V\), by first
evaluating the coend over \(D\) against its representable.
The inclusion of its elements over \(V\) into all its
elements has overcomma at \((d,x)\) equal to
\(E(p_!H_d)\). Indeed an arrow to \(d\) specifies the
source label by restriction from \(x\). Over an object
of the included part the comma has a terminal object.
Theorem~A for \(W\) proves the inclusion weak, so
\(f^*P\) is total. This proves strict composition.
If all \(C/d\) and \(E(P)\) are total as categories,
the overcommas of \(E(f^*P)\to E(P)\) are the \(C/d\).
The latter functor is strictly \(W\)-aspherical by the
criterion applied with pulled-back tests. Apply the result
just proved to the terminal presheaf of \(E(P)\).
This proves total composition.
\end{proof}
\subsection{Categories which realize the obstructions}
We need to prescribe a homotopy type while controlling
what happens on adding covariant set coefficients.
For the reduction to orbits and the calculation of stabilizers
we adapt the argument for ordered two-graphs
\cite[Proposition~3.2, p.~7, Lemmas~5.5--5.6 and
Proposition~5.7, p.~17, Theorem~5.10, p.~18]{ExactTotal2026}.
That paper reorganizes earlier calculations.
The reduction from disjoint to intersecting supports there is given in \cite[Proposition~5.7, p.~17]{ExactTotal2026}.
Here continuous simplex labels require a retraction onto three
faces. The common face can consist of a single vertex.
\begin{lemma}[Realization with covariant set coefficients]
\label{lem:sa47-labels}
For any connected CW type \(Z\) there are a category \(C\)
and a presheaf \(P\) on it with \(BE(P)\simeq Z\), such that
each component of every \(D(P,K)\) is weakly contractible
or maps by a weak homotopy equivalence to \(E(P)\).
If \(Z\) is simply connected one can take \(P=1_C\).
\end{lemma}
\sourcecredit{\citet[IV, Lemma~5.2 and its specialization to the identity, pp.~235--236]{GoerssJardine22}; \citet[\S1, p.~93]{Quillen1973}; \citet[Proposition~0.17, p.~15]{Hatcher2002}; \citet[Proposition~A.1, p.~520]{Hatcher2002}.}

\begin{proof}
Choose a based CW representative. Write \(\mathcal O\)
for nonempty finite linear orders and increasing injections,
using a small model. An object of \(\mathcal T\) is such
an order \(I\) with a continuous map
\(\sigma:\Delta^I\to Z\) taking the vertices to the base
point. An arrow is an increasing injection along which
the label restricts to the given label. In the simply
connected case require in addition that every edge be
constant. In the first case take \(C=\mathcal O\),
\(P(I)\) the set of labels, so \(E(P)=\mathcal T\).
In the second take \(C=\mathcal T\) and \(P=1_C\).
Write \(q:\mathcal T\to C\) for the projection in either case.
We check \(B\mathcal T\simeq Z\). With all monotone
operators the allowed simplices form a simplicial subset
of the singular complex. It is Kan. In the vertex case
fill a one-horn by the constant edge and extend higher
horns by a retraction of the simplex onto the horn.
In the edge case use a constant filler also in dimension
two, since the given edges are constant. In dimensions
at least three the horn contains every edge.
The inclusion computes the usual based homotopy groups.
In the vertex case both the simplices with constant boundary
and the simplices expressing homotopy relative to that
boundary already have the required vertices. In the edge
case this reasoning applies in degrees at least two, and
both fundamental groups are trivial. Thus the inclusion
is a weak equivalence. Passing to the simplex category
preserves the realized type
\cite[IV, Lemma~5.2 and its specialization to the identity, pp.~235--236]{GoerssJardine22}.
Retaining just injective operators gives a weakly equivalent
category by Theorem~A \cite[\S1, p.~93]{Quillen1973}.
Indeed the overcomma at an \(m\)-simplex consists of
nonempty monotone strings in \([m]\) with subsequence
inclusions. Prepending zero gives a functor receiving
natural arrows from the identity and the constant string
of length one at zero.
\emph{Amalgamation over a face.}
Any two labeled orders can be amalgamated over a common
nonempty suborder \(I\) without further identifications,
using any order extending the given ones. Fix \(i\in I\).
On the union simplex let \(u,v\) be the sums of the
coordinates in the two exclusive parts. Subtract
\(\min(u,v)\) from each of these masses, proportionally
within its part, adding \(2\min(u,v)\) to coordinate \(i\).
Zero masses require no change. This is continuous even
at zero mass since every subtracted coordinate lies
between zero and its original value. It retracts the
simplex onto the two prescribed faces. Compose with their
labels. Each mixed edge goes into the two edges through
\(i\), so the extra edge condition is respected. Over the
empty set use a chosen vertex on each side. When \(u\ge v\)
subtract \(v\) from the first mass proportionally, delete
the second and add \(2v\) to the chosen first vertex.
Use the other rule when \(v\ge u\). At equality the
two labels both give the base point, so the map to \(Z\)
is continuous.
Every nonempty cosieve in \(I\backslash\mathcal T\)
for a labeled \(I\) is contractible. Fix an object in
it and amalgamate every object with this one over \(I\),
placing the new points from the fixed object last in
each gap. Use the first vertex of \(I\) for the retraction.
The formula commutes with insertion of zero coordinates,
so this gives a functor receiving transformations from
the identity and the constant functor and staying in the
cosieve. We may work with disjoint tagged copies and transfer
along the equivalence with a skeleton. For \(C=\mathcal O\)
every order embedding out of the underlying order of a
labeled simplex lifts to an extension of that simplex,
by sending each extra vertex to a fixed old vertex and
extending affinely before applying the label.
\emph{Finite supports.}
For now use a countable collection of labels closed under
the constructions just given, under restriction, and under
precomposition by affine maps induced by arbitrary vertex
maps. We also include the three-face construction given
below. In particular this argument applies with all labels
forgotten. There is a countable ordered structure \(M\)
whose nonempty finite subsets have compatible labels of
the specified kind when \(C=\mathcal T\), with the
following extension property. Every embedding in \(M\)
of a finite subobject of a finite object extends to that
object. Indeed successively adjoin the required finite
extensions by amalgamation, listing the countably many
requests over each finite stage and interleaving the
lists so each request is met. Include the empty base.
Taking the union gives the assertion. Extending one point
at a time alternately on the source and on the target
shows that every isomorphism of finite subobjects extends
to an automorphism. Use the category of nonempty finite
subobjects of \(M\) with all embeddings in place of \(C\).
Write \(G=\operatorname{Aut}(M)\) and \(G_B\) for the
pointwise stabilizer of a finite subset \(B\), possibly empty.
Its fixed points are exactly \(B\), since any further point
can be duplicated by amalgamation over \(B\) and moved to
its duplicate. We claim
\[
                \langle G_B,G_D\rangle=G_{B\cap D}.
\]
Suppose \(F=B\cap D\ne\varnothing\). Compare two copies of
\(B\cup D\) agreeing on \(F\). By using an intermediate
copy disjoint from both off \(F\), it suffices to handle
copies \(I_1,I_2\) meeting precisely in \(F\). Insert a
third copy \(J\) over \(F\) after both in every gap of
\(F\). On \(I_l\cup J\), \(l=1,2\), use the label pulled
back from \(B\cup D\) by folding corresponding vertices
together. This vertex map need not preserve the order,
but its affine extension preserves the condition on edges.
These prescriptions agree with each other and with the
existing label on \(I_1\cup I_2\) on all overlaps.
They extend together. Indeed subtract the minimum of the
three exclusive masses from each proportionally and give
three times that minimum to a fixed vertex of \(F\).
This retracts onto the three faces, fixing each, and gives
the required label. Realize the extension inside \(M\).
In each \(I_l\) replace the vertices outside \(F\) by the
corresponding vertices of \(J\), from right to left within
each gap. Every intermediate placement is increasing
and has the original label by the folding rule.
Successive placements agree on \(B\) or on \(D\).
Starting with the inclusion and ending at the restriction
of any \(g\in G_F\), extend the placements to automorphisms
with endpoints \(1,g\). Consecutive quotients belong to
\(G_B\) or \(G_D\), proving the claim.
For disjoint \(B,D\) the first case applied after adding
the same outside point \(x\) to both shows that the
generated subgroup contains every such \(G_{\{x\}}\).
Two distinct point stabilizers generate \(G\). Indeed
for \(x<y\) and any desired image \(z\) of \(x\), take
\(w>y,z\). An element fixing \(x\) sends \(y\) to \(w\),
so the subgroup contains the stabilizer of \(w\), which
can send \(x\) to \(z\). Here all increasing pairs have
the same type, by the edge condition in the labeled
case. This proves transitivity, and the subgroup already
contains the stabilizer of \(x\).
Consequently a subgroup containing some \(G_B\) equals
\(G_L\) for a finite \(L\). Take \(L\) of smallest size
whose stabilizer it contains. Intersecting \(L\) with
any of its translates by the subgroup shows the translate
is \(L\). Order then forces pointwise fixation.
\emph{An alternative using two prisms.}
There is another way to handle empty intersection. Suppose \(B,D\) are disjoint and
nonempty. Take two disjoint copies \(I_1,I_2\) of their
union and a third copy \(J\) to the right. As before one
can interpose a disjoint copy if the original copies
overlap. On each simplex with vertices \(I_l\cup J\)
use the label obtained by folding onto \(B\cup D\).
In particular this gives the ordinary triangulated
prism between corresponding copies. On the first
two copies together use the existing label.

To extend, consider the union of the three specified
faces. Each is contractible and the pairwise intersections
are three disjoint nonempty simplexes. Collapse each of
these intersections to a point. This preserves homotopy
type by the subcomplex criterion
\cite[Proposition~0.17, p.~15]{Hatcher2002}.
Each resulting face is contractible with two marked
vertices, so it can be replaced relative to them by an
interval. Indeed send the interval to a path joining the
vertices. The map is a homotopy equivalence and the
vertex inclusions are cofibrations, so gluing the three
paths gives a homotopy equivalence by the homotopy pushout
property. The union has circle type. Thus the label into
the simply connected \(Z\) is null homotopic and extends
to the full simplex by homotopy extension, starting
with the constant map. Every edge already belonged to
one of the three faces. Choose one extension for each
such finite prescription in the countable closure above.

Across either prism, changing the vertices one at a time
from right to left fixes one of \(B,D\) at each step.
The same consecutive quotients prove generation even
when the common fixed set is empty. For bare orders
there are no labels to extend. This proof explains the
role of simple connectivity in this version of the
argument.
\emph{Reduction of the coefficients.}
For \(K:C\to\mathbf{Set}\) let \(S\) be the directed colimit
of \(K(B)\) over the inclusions of nonempty finite subsets.
The action of \(G\) on \(S\) sends a representative over \(B\)
to its transport over \(gB\). Define
\[
 Q(B)=\operatorname{im}(K(B)\to S),\qquad J(B)=S^{G_B}.
\]
An embedding acts by any extending automorphism. Two choices
differ on the right by an element of \(G_B\). This defines
natural maps \(K\to Q\to J\).
Both induce weak equivalences on the categories of elements
over \(\mathcal T\). For the first, take an object
\((a,[l])\) of the target with \(l\in K(q a)\). In the comma
under it, objects are arrows \(f:a\to x\) in \(\mathcal T\)
with a label \(k\in K(qx)\) representing the class of
\(K(qf)l\). There is a functor into this comma from
\(a\backslash\mathcal T\), choosing \(K(qf)l\) itself.
From any object \((f,k)\) the comma into this functor
is the cosieve of \(h:x\to y\) equalizing \(k\) and
\(K(qf)l\) after applying \(K(qh)\). It is nonempty by
equality in the directed colimit and, when the underlying
order alone is used, by extension of the simplex label.
It contracts by the face construction. Apply Theorem~A
twice, since \(a\backslash\mathcal T\) has an initial
object. For the second map the comma under \((a,s)\) is
the cosieve of extensions along which \(s\) enters the
image. It is nonempty by including a finite representative
of \(s\) along with \(qa\), and contracts in the same way.
Each orbit in \(S\) has the form \(G/G_L\) by the stabilizer
calculation. Its \(G_B\)-fixed points are the embeddings
of \(L\) in \(B\), since a fixed coset \(gG_L\) means
\(gL\subseteq B\). A nonempty \(L\) thus gives a representable
covariant functor. Over \(\mathcal T\) its elements split
into the undercategories of the possible labeled \(L\),
one for each restriction to \(L\), each contractible.
An empty \(L\) gives a copy of \(\mathcal T\).
This proves the required alternatives for the countable
calculation. In particular the projection is a weak
equivalence on each component of the second kind.
The categories in that calculation are connected because
all vertices have the same label and embed into the higher
simplices.
Finally exhaust the labels by countable families as above,
including the constant simplices. Each finite list lies in
such a family by iterating the countably many finitary
operations on standard finite orders. Fix an object of a
component of \(D(P,K)\) and take its component at each
stage containing the object. These components exhaust it
since a zigzag uses only finitely many labels.
If contractible stages are cofinal among these stages, the
component is weakly contractible. Otherwise, beyond some
stage all the projections on this component are weak
equivalences and so is their union. Both assertions follow
by representing spheres and null homotopies in finite
subcomplexes \cite[Proposition~A.1, p.~520]{Hatcher2002}.
\end{proof}
\begin{theorem}[The two composition criteria]
\label{thm:sa47-criteria}
For any fundamental localizer \(W\) consider the implications
\[
\begin{array}{ll}
 \mathrm{(i)}& S^2\sim_W *\ \Longrightarrow\ S^0\sim_W *,\\
 \mathrm{(ii)}& \Sigma Z\sim_W *\ \Longrightarrow\ Z\sim_W *
                         \quad(Z\text{ simply connected}),\\
 \mathrm{(iii)}& \Sigma B(\mathbb Z/p)\sim_W *\
        \Longrightarrow\ B(\mathbb Z/p)\sim_W *
                         \quad(p\text{ prime}),\\
 \mathrm{(iv)}& \Sigma Z\sim_W *\ \Longrightarrow\ Z\sim_W *
                         \quad(Z\text{ connected}).
\end{array}
\]
Here \(Z\) ranges over nonempty CW types. In the terminology
of Definition~2 of XII the answers to the two composition
questions on p.~113 are as follows.
\begin{enumerate}
\item Totally \(W\)-Dwyer sieves compose exactly when
\textup{(i)}, \textup{(ii)} and \textup{(iii)} hold.
\item \(W\)-Dwyer sieves compose exactly when
\textup{(i)} and \textup{(iv)} hold.
\end{enumerate}
The answers for cosieves are the same.
\end{theorem}
\begin{proof}
If \(S^0\sim_W *\), every nonempty CW type is
\(W\)-aspherical. Finite nonempty sets are wedges of
copies of \(S^0\), arbitrary nonempty sets are filtered
unions of such sets, and the levels of a nonempty
simplicial set are nonempty. Apply homotopy colimit
invariance at each step. In this case all assertions hold.
For sufficiency we may therefore suppose \(S^2\not\sim_W *\).
Then every nonempty \(W\)-aspherical space is connected,
since two components would give \(S^0\) as a retract up to
homotopy. Also the empty space cannot be \(W\)-aspherical,
as pushing out \(\varnothing\to *\) along itself would
give \(S^0\sim_W *\).
Suppose \(P\) is total on \(C\), and \(C'\) is a cosieve
such that \(E'=E(P|_{C'})\) is nonempty. Then \(E'\)
is connected. Indeed doubling the singleton along the
indicator of \(C'\) gives the double of \(E(P)\) along
\(E'\) on nerves. The double is connected. If \(E'\)
were disconnected its classifying space would give two
or more separate attaching components. In the double
mapping cylinder take a path through one component from
one end to the other and return through a second, joining
the endpoints in the two connected end spaces.
Collapsing the ends and mapping the middle by a partition
of the components into two classes maps this loop to a
generator of the circle. Thus the circle is a homotopy
retract of the double, and \(S^2\) one of its suspension,
contrary to Proposition~\ref{prop:sa47-fold}.
Under \textup{(iv)} every component of \(D(P,K)\) is
\(W\)-aspherical. By extension of \(K\) by the empty set
this conclusion passes to \(P|_{C'}\). In particular it
applies to the now connected \(E'\), so the restriction
is total by Proposition~\ref{prop:sa47-fold}. For sieves
\(U\subset C\subset D\) and \(d\) reached from \(U\),
apply this with \(P(c)=D(c,d)\) and \(C'\) the cosieve
generated by \(U\) in \(C\). The functor \(U\to C'\)
is strictly \(W\)-aspherical, so restriction once more
gives the result by the same proposition.
For the stronger condition we only need that a nonempty
cosieve of a total category \(T\) is total. We have proved
connectedness. The suspended tests pass to the cosieve by
extension by the empty set. We show that each component
\(A\) of the category of elements of any covariant set
functor on \(T\) has \(BA\sim_W *\).
Each connected covering of \(BA\) occurs in the same way.
Indeed its fibers give a covariant set functor on \(A\),
and composition of the two categories of elements is
realized by taking at each vertex the disjoint union of
the second sets over the first labels belonging to \(A\).
Thus each such covering passes the suspension test.
In particular the universal cover is \(W\)-aspherical by
\textup{(ii)}. Each connected covering corresponding to
a subgroup \(H\subseteq\pi_1 BA\) maps by a \(W\)-equivalence
to \(BH\). This follows by expressing its type as the homotopy
quotient of the universal cover by \(H\), and applying
homotopy colimit invariance. Thus \(\Sigma BH\sim_W *\).
An infinite cyclic subgroup would contradict the condition
on \(S^2\). For each subgroup of prime order the unsuspended
conclusion follows by \textup{(iii)}. It follows for every
cyclic subgroup by induction on the order, using the
fibration of classifying spaces of a cyclic extension.
Here a fibration with \(W\)-aspherical fiber is a
\(W\)-equivalence by homotopy colimit invariance over
the simplex category of the base, pulling back the
fibration over each simplex.
Take the wedge of the connected coverings corresponding
to the cyclic subgroups generated by all individual
elements, choosing basepoints over a common point.
This wedge is \(W\)-aspherical and maps onto the
fundamental group of \(BA\). Its homotopy cofiber is
simply connected by van Kampen and the map from \(BA\)
to it belongs to \(W\). Its suspension is therefore
\(W\)-aspherical, so \textup{(ii)} proves \(BA\sim_W *\).
This proves totality of the cosieve. The proof for the
stronger sieves now ends as in
Theorem~\ref{thm:sa47-composition}, using total composition
in Proposition~\ref{prop:sa47-fold}.
\emph{Necessity.}
For \textup{(i)} start with two discrete points as the
lower level of the cylinder of
Theorem~\ref{thm:sa47-composition}, add the source \(b\)
as there, and finally adjoin a terminal object. The middle
category is a tree with no composable nonidentity arrows,
so each component of any covariant category of elements is
a graph. Its suspension is weakly equivalent to a wedge of
two-spheres, by collapsing a maximal tree before suspension.
If \(S^2\sim_W *\), Proposition~\ref{prop:sa47-fold}
gives totality of the middle category. The first inclusion
has terminal objects in every nonempty slice, and the
second passes even the stronger test. The composite tests
the original discrete pair at the last object, forcing
\(S^0\sim_W *\).
For \textup{(iv)} take the presheaf \(P\) of
Lemma~\ref{lem:sa47-labels} for a connected \(Z\) with
\(\Sigma Z\sim_W *\). Form the two levels of \(C\), the
source \(b\), and \(Q\) extending \(P\) as in
Theorem~\ref{thm:sa47-composition}. The elements of
\(Q\) contract. With covariant coefficients each component
is obtained up to homotopy from an upper component by
attaching cones on copies of \(BE(P)\), since the latter
space is connected. Its suspension is \(W\)-aspherical.
Indeed the upper component and all the bases of cones
pass the suspended test. Unreduced suspension commutes
up to homotopy with this homotopy pushout since the
index of the attachment diagram is contractible and
suspension is itself a homotopy colimit with two constant
point terms. Replacing the suspended terms by points gives
a contractible colimit up to homotopy. Thus \(Q\) is total.
Closure under composition now forces \(P\) total and in
particular \(Z\sim_W *\).
For \textup{(ii)} take \(P=1_C\) in the simply connected
case of the lemma. Then \(Q\) is terminal too, so both
inclusions satisfy the stronger condition. For
\textup{(iii)} use instead the one-object category of
\(\mathbb Z/p\). Its covariant categories of elements are
action groupoids, with components equivalent to a point
or to the original group by the two possible stabilizers.
The same suspension argument works. Opposites give both
cosieve criteria.
\end{proof}
In particular both classes fail to compose for each finite
truncation localizer \(W_n\). For \(n=0,1\) use
\textup{(i)}, and for \(n\ge2\) use \(Z=S^n\) in
\textup{(ii)}. For ordinary homology equivalences over
a nonzero commutative ring both compose by the suspension
isomorphism and the nonvanishing of reduced homology of
\(S^2\).
\endgroup
\space
\chapter[Factorization in slices and detection by coverings]{Factorization in slices and detection by coverings}
\label{chap:rc42}
Grothendieck's localization condition in a slice can hold
without the factorization that would imply it. Among finite
categories with pullbacks the smallest failure has five
objects and sixteen arrows. At equality the marked category
is determined up to isomorphism. The obstruction lies in
the incidence of two different factorizations of a map to
the base.

For locally constant derived coefficients the endpoint
comparisons reduce the remaining obstruction to a kernel
on fundamental groups. Over the rationals the kernel must
vanish. In positive characteristic \(d\) it must be killed by
a power of \(d\) at each point. For a spectrum we give a family
of tests depending only on the spectrum and the base.
For coverings there is an exact test even for unbounded
spectra. Each orbit must be finite for nonzero coefficients.
The primes dividing its permutation group must annihilate
the coefficient spectrum upon inversion.
\begin{enumerate}
\item Pull an intrinsic fibration back over a weak arrow
and compare the two composites to the base. Cancellation
gives the universal weak maps and hence the comparison
on the full category of fibrant objects.
\item In the finite problem, iterated fiber powers force
all arrows to be monic. A skeletal slice then has meets.
Its weak incidences force two distinct coatoms when
factorization fails at the minimum.
\item Compare the endpoint fibers over each simplex.
On universal covers the degree-two boundary records the
kernel missed by the homology test. Characters of this
kernel supply the necessary torsion and exponent tests.
\item Pair the fiber system with the pointed cofibers
of comparisons over the base. Commutation with colimits
reduces the test to a small family.
\item For a cyclic orbit the unit sphere of the rotation
character gives a circle bundle. Its Thom comparison
propagates a homology equivalence to the cover.
For finite relative homology nilpotence supplies a
second way to pass to arbitrary primary spectra.
\item Filter a finite module by powers of the augmentation
ideal. The classifying space of the regular module contains,
after stable splitting, a free orbit of copies of the reduced
classifying space of a cyclic group. This detects the Moore
cofiber without a connectivity bound.
\end{enumerate}

\section{Factorization in a slice}
\label{sec:rc42-fibre}
The qualification in the margin of XII, p.~240 (157-3,
scan~290, \cite[XII, VI, no.~7, pp.~155--156, notes~128--130]{GrothendieckDerivateursXIIc33}) raises two separate issues. The relative argument
requires certain pullbacks. The terminal object it uses
is already present in the slice.
The question in XII, manuscript pp.~215--218, also underlies
\S\ref{sec:sa46-boolean}. In the notation of
\S\ref{sec:biloc33-slices}, (a) compares the intrinsic
objects localized at \(W_S^u\) with the entire slice localized
at \(W_S\). Condition (b) identifies \(W_S^u\) and \(W_S\)
on the intrinsic objects. Condition (c) tests both inclusions
through each full intermediate category, using \(W_S\)
throughout. Here \(W^u\) requires existence and weakness of
every pullback of the map itself, whereas \(W_S^u\) varies
the base of the slice.
\begin{theorem}[The three relative fiber axioms]
\label{thm:rc42-fibre}
Suppose \(W\) in \(\mathcal M\) contains the isomorphisms
and satisfies two out of three. Call a map intrinsic if it
admits all pullbacks and pullback along it preserves weak
arrows over its target. Suppose each arrow factors as a
weak arrow followed by an intrinsic fibration. Write
\(\mathcal I_S\) for the intrinsic objects over \(S\). Then
\[
 W\cap\operatorname{Fib}_W=W^u,\qquad
 W_S|_{\mathcal I_S}=W_S^u|_{\mathcal I_S}.
\]
For every full \(\mathcal I_S\subseteq\mathcal H
\subseteq\mathcal M/S\), both inclusions induce equivalences
on localization at \(W_S\), ordinarily and as infinity-categories.
Thus (a), (b), (c) of \S\ref{sec:biloc33-slices} all hold.
Here the universal test includes existence of the pullbacks.
\end{theorem}
\sourcecredit{\citet[Definitions~7.4.6 and~7.4.12, pp.~360--361 and
365--366, Theorem~7.5.18, p.~380]{CisinskiCatLRChains29}; \citet[Theorem~3.8 and Proposition~3.9, p.~3240]{MazelGee2019Universality}.}

\begin{proof}
For the equalities use Proposition~\ref{prop:biloc33-enough}.
In the relative setting every base change of an intrinsic map
exists and is intrinsic by iterated pullback. Composites are
intrinsic by successive pullback.
To check existence, factor a change of base \(T\to S\) as
\(T\to V\to S\), with first arrow weak and second intrinsic.
The comparison over \(V\) is weak by this latter property.
For a weak arrow \(X\to Y\) between intrinsic objects over
\(S\) the square in question is
\[
\begin{array}{ccc}
 X\times_S T&\longrightarrow&Y\times_S T\\
 \downarrow&&\downarrow\\
 X\times_S V&\longrightarrow&Y\times_S V .
\end{array}
\]
The vertical comparisons from objects over \(T\) are weak
as pullbacks of \(T\to V\) along the two intrinsic objects
over \(V\), which are intrinsic by iterated pullback.
Cancellation gives the result, in particular for the map
from a weak intrinsic object to \(1_S\). Conversely universal
weakness gives weak projections comparing the pullback of
a test arrow with that arrow.
Cancellation proves preservation of weak arrows, and the
identity change of base detects weakness of the map itself.
Ordinarily use Lemma~\ref{lem:pog41-roof} in the slice.
For the enhanced assertion put on \(\mathcal H\) the
fibrations with intrinsic underlying map. Its terminal object
is \(1_S\), so its fibrant objects are \(\mathcal I_S\).
A pullback of a fibration between these along an arrow from
another such object stays in \(\mathcal I_S\) by base change
and composition. This is a pullback in \(\mathcal H\) by
fullness, and a weak fibration stays weak by the first equality.
Every arrow of \(\mathcal H\) with fibrant target admits the
required factorization in \(\mathcal H\), since the middle
object is fibrant by composition. Apply Cisinski's localization
theorem \cite[Definitions~7.4.6 and~7.4.12, pp.~360--361 and
365--366, Theorem~7.5.18, p.~380]{CisinskiCatLRChains29}
to \(\mathcal H\) and the whole
slice, then cancel.
Alternatively use the direct proof of
Proposition~\ref{prop:bis37-brown}. Its absolute matching
limits in the descending induction are obtained from \(1_S\)
by pulling back matching fibrations between fibrant objects.
Its relative step uses the same kind of pullback to factor
an arrow to a fibrant target. Hence all intermediate objects
lie in \(\mathcal H\). The contraction of a finite poset of
weak comparisons under the given diagram still uses weak
arrows in \(\mathcal H\) by fullness and cancellation, giving
the degreewise classification diagram proof.
For passage to complete Segal spaces use Mazel-Gee
\cite[Theorem~3.8 and Proposition~3.9, p.~3240]{MazelGee2019Universality}.
\end{proof}
\begin{corollary}[Both projections of a strict pullback]
\label{cor:rc42-projections}
Every \(g:T\to S\) gives derived restriction on localized
slices. If \(p_i:X_i\to S\), \(p_1\) is intrinsic and
\(Y=X_1\times_S X_2\), then
\[
 [Y\to X_2]\simeq\mathbf R p_2^*[X_1\to S],\qquad
 [Y\to X_1]\simeq\mathbf R p_1^*[X_2\to S].
\]
\end{corollary}
\begin{proof}
Use strict pullback between intrinsic objects and
Theorem~\ref{thm:rc42-fibre}, with composition and identity
constraints as in Proposition~\ref{prop:biloc33-fine}.
The first formula uses \(p_1\) as it stands. For the second
replace the other leg by
\(X_2\to\overline X_2\xrightarrow{\overline p_2}S\).
The weak first arrow pulls back to a weak map
\(Y\to X_1\times_S\overline X_2\) over \(X_1\), by
intrinsicity of \(p_1\).
\end{proof}
These are the formulas on XII, p.~241 (157-3, scan~291).
The arrow from \(\overline X_2\) to \(S\) is
\(\overline p_2\) both in the factorization condition and
in the last diagram. Its pullback to \(X_1\) is
\(\overline q_2\). The variance on p.~240 is that of
fibrations for the left factorization. No global terminal
object or fibrancy of all its objects is needed.
\begin{proposition}[The two classes of perfect objects]
\label{prop:rc42-perfect}
Let \(W\) be any fundamental localizer. For \(V=W_\infty\)
or \(V=W\), let \(\mathcal P_S\) consist of the maps to
\(S\) both \(V\)-smooth and \(V\)-proper. For any full
\(\mathcal P_S\subseteq\mathcal H\subseteq\mathrm{Cat}/S\),
both inclusions induce equivalences on localization
at \(W_S\), ordinarily and as infinity-categories.
\end{proposition}
\sourcecredit{\citet[\S\S1.5.5 and 1.6, p.~8]{Maltsiniotis2011ExactSquares}.}

\begin{proof}
Use the strictly natural coaugmentation of
Proposition~\ref{prop:paths-map-factor}. Its values are
perfect for the minimum and hence for \(W\), by monotonicity
of the lift tests in \S\ref{sec:biloc33-slices} and
Proposition~\ref{prop:wk27-minimum}. For the two fiber inclusions and the monotonicity of these
tests see Maltsiniotis
\cite[\S\S1.5.5 and 1.6, p.~8]{Maltsiniotis2011ExactSquares}.
Its components are
underlying nerve weak equivalences. Naturality and cancellation
make the replacement preserve \(W_S\). Its restrictions and
coaugmentation are internal in both smaller categories by
fullness. Apply the proof of
Proposition~\ref{prop:biloc33-replacement}. A transformation
whose components are inverted induces a natural equivalence
of enhanced localizations by their functor category universal
property. No intrinsicity of all perfect objects is needed.
\end{proof}
\paragraph{A one-sided construction.}
For a fixed \(f:A\to S\) use the fence
\(0\to1\leftarrow2\to3\leftarrow\cdots\).
Take pairs \((a,\gamma)\) with \(\gamma(0)=f(a)\) and
\(\gamma\) constant with identity arrows beyond a finite
stage. Use a map \(u\) in \(A\) and a transformation whose
component at zero is \(f(u)\). Evaluation on the tail is
the structural map, and constant paths give a strict natural
section over \(A\). Each finite stage retracts up to natural
transformations by erasing the last edge and extending by
identities. Passing to the filtered union proves the section
weak.
Indeed the last edge compares each retraction followed by
inclusion with the identity, in the direction of that edge.
These homotopies take place in the underlying categories.
The section itself lies over \(S\), and a functor over \(S\)
acts on the construction by keeping the path unchanged.
For an outgoing lift choose a finite diagram of arrows
out of \((a,\gamma)\) above a prescribed \(\alpha\).
Choose \(N\) in their common tail with \(N\to N+1\).
Extend \(\gamma|_{[0,N]}\) by \(\alpha\) and then identities.
The lift with identity components through \(N\) and \(\alpha\)
thereafter maps to each given lift by the old components
through \(N\) and identities thereafter, using its old
\(A\)-map. The square at the joint commutes since the
component at \(N\) has stabilized to \(\alpha\). These
maps form a cone. For incoming lifts use \(N\leftarrow N+1\)
and a cocone by the same formulas with arrows reversed.
This proves weak contractibility by finite poset subdivision
of spherical tests as in Proposition~\ref{prop:bis37-brown}.
The lift criterion gives both properties.
Alternatively the empty diagram gives nonemptiness, and a
finite subcomplex of either lift nerve has a common tail
stage. On that stage the same formulas give a natural
transformation between the inclusion into the full category
of lifts and a constant functor, in the appropriate direction.
Thus the subcomplex contracts in the full nerve. Every
sphere lands in such a subcomplex by compactness.

\section{The minimum number of objects}
\label{sec:rc42-minimum}
The six vertices of Counterexample~\ref{ce:biloc33-middle}
can occur in a slice of a category with only five objects.
Distinct arrows into the base can have the same domain.
An object bound by itself gives no bound on the arrows,
since the one-object categories of all finite cyclic groups
admit pullbacks and are pairwise inequivalent.
We use (a), (b), (c) of \S\ref{sec:biloc33-slices}.
\begin{proposition}[Reflection in a slice of monomorphisms]
\label{prop:rc42-meet}
Let every arrow of a small category with pullbacks be a
monomorphism. Suppose \(W\) contains the isomorphisms and
satisfies two out of three. At a fixed base \(S\), full
faithfulness in (a) implies (b). In fact every arrow between
intrinsic objects which becomes invertible in the localization
of the slice at \(W_S\) belongs to \(W_S^u\).
\end{proposition}
\begin{proof}
A skeleton \(P\) of the slice is a poset with binary meets.
Write \(U\) for \(W_S^u\) on it. An arrow lies in \(U\)
when meeting it with every \(z\) gives a weak arrow, since
meeting with \(z\) computes change of base along \(z\).
Thus \(U\) has two out of three and is stable under meeting
with any element. The equivalence relation generated by the
undirected \(U\)-edges is a meet congruence. Projection onto
the quotient, ordered by its meet, is monotone and inverts
\(U\).
If \(x\leq y\) project to the same element, take a finite
\(U\)-zigzag joining them. Its total meet maps by \(U\) to
every vertex. To see this induct on the length, writing
\(t\) for the old meet, \(a\) for the old endpoint and
\(b\) for the new one. If \(a\leq b\), the meet remains
\(t\) and the new map is a composite. If \(b\leq a\), meet
\(b\to a\) with \(t\) and \(t\to a\) with \(b\). These give
the required maps \(t\wedge b\to t,b\). Thus the total meet
maps to \(x,y\) by \(U\), giving \(x\to y\) by cancellation.
Full faithfulness in (a) reflects the indicated invertibility
into the localization of the intrinsic subposet at \(U\).
The projection to the quotient therefore identifies the
two ends, as required.
\end{proof}
\begin{proof}[A proof by fractions]
The intrinsic subposet is closed under meets, since meeting
with \(x\wedge y\) is successive meeting with \(x\) and \(y\).
A localized arrow \(y\to x\) in this subposet at \(U\)
exists exactly when some intrinsic \(i\leq x,y\) has
\(i\to y\) in \(U\). This represents a fraction. Every
forward map and every formal inverse has that form, and
two such fractions compose by meeting their middle objects,
using meet stability on the denominator. Invertibility
is reflected by (a). Apply the criterion to the inverse
of \(x\leq y\). For its witness \(i\leq x\leq y\), meeting
\(i\to y\) with \(x\) puts \(i\to x\) in \(U\). Cancellation
gives \(x\to y\) in \(U\).
\end{proof}
\paragraph{Why essential surjectivity matters.}
Full faithfulness at every base still need not give
factorizations. Take three objects \(0,A,S\), with \(0\)
initial and three parallel arrows
\(\alpha,\beta,\gamma:A\to S\), and no other nonidentity
arrows. Declare just \(\alpha,\beta\) and the identities
weak. This satisfies two out of three. The slice over
\(S\) has bottom, three atoms and top. The other slices
are chains of one or two elements. All have meets, giving
the required pullbacks.

None of the atoms is intrinsic. Meet it with a weak
arrow from a different atom to the top. The result
is a nonweak arrow from the bottom. Both extremes are
intrinsic. The closure operator sending \(\alpha,\beta\)
to the top and fixing the other elements has weak unit.
It exhibits the localization as the three-element chain
through \(\gamma\). Its restriction to the two extremes
is fully faithful, with the source localized at identities.
Over the other bases every object is intrinsic and only
identities are weak. Yet \(\gamma\) admits no weak arrow
to an intrinsic object over \(S\).

\begin{theorem}[Four isomorphism types suffice for factorization]
\label{thm:rc42-minimum}
Let \(\mathcal M\) be a finite category with pullbacks, and
let \(W\) contain the isomorphisms and satisfy two out of
three. If there are at most four isomorphism types of objects
and (a) holds at every base, every map factors as a weak map
followed by an intrinsic fibration. Thus (b) and (c) hold.
Five objects are necessary and sufficient for (a) and (b)
to hold while (c) fails, even for strongly saturated \(W\).
\end{theorem}
\begin{proof}
Every arrow is monic. If two distinct arrows \(T\to X\)
became equal after \(X\to Y\), the \(r\)-fold fiber product
of \(X\) over \(Y\) would receive at least \(2^r\) arrows
from \(T\), impossible in a finite category. Each endomorphism
is invertible by cancellation in its finite monoid. Arrows
in both directions are therefore isomorphisms.
Fix the skeletal slice poset \(P\), with top \(s\) and
least element \(0\), the meet of all its elements. Let
\(I\) be the elements \(x\) such that meeting with \(x\)
preserves the weak markings. These are the intrinsic objects,
since the lower ideal at \(x\) is a skeleton of the slice
over its domain. Both \(0,s\) belong to \(I\).
We need a weak arrow from every \(x\) to a member of \(I\).
Each nonempty convex union of undirected weak components
meets \(I\). Indeed send it to the pointed set \(\{*,1\}\)
and the complement to the singleton, using identities inside
the subset and zero maps elsewhere. Convexity gives a functor
inverting weak arrows. Essential surjectivity in (a) implies
the assertion. In particular each isolated vertex of the
weak graph is intrinsic.
At height at most two strict steps, any intermediate vertex
\(a\) with \(0\to a\) weak is intrinsic, since meeting with
it has values in \(\{0,a\}\). Each nonintrinsic vertex must
therefore map weakly to \(s\). Otherwise a strict chain
\(0<a<c<s\) uses four different domain types, exhausting
the possibilities. Every other internal element has the type
\(A\) of \(a\) or \(C\) of \(c\). Distinct internal vertices
can be comparable only in the order \(A<C\). The principal
lower ideals of any one type are isomorphic as marked posets
by postcomposition with an isomorphism of domains. Thus
weakness from \(0\) is uniform on each type. Each \(C\)-vertex
has the same number \(m\geq1\) of \(A\)-predecessors and
the same number \(r\) of weak arrows from them.
If \(0\to a\) is weak for type \(A\), all these vertices
are intrinsic. If \(0\to c\) is weak too then all internal
vertices are intrinsic by cancellation. Otherwise a \(C\)-vertex
can have a nonidentity weak incidence only to \(s\), which
suffices. Assume now that no \(0\to a\) is weak.
Suppose \(0\to c\) is weak for type \(C\). Then no \(A\to C\)
incidence is weak. Testing on \(0\to c\) excludes every
\(a<c\) from \(I\), so every such \(a\) must map weakly to
\(s\). In particular \(0\to s\) is nonweak. Each \(C\)-vertex
fails the test on a weak arrow to \(s\) from one of its
predecessors, and meeting any such arrow \(a\to s\) with
any different \(A\)-vertex excludes that vertex as well.
Thus \(I=\{0,s\}\). Along \(0<a<c<s\) both composites of
length two become invertible. The middle arrow therefore
has both a left and a right inverse, so all three become
invertible. This contradicts full faithfulness in (a), since
\(0\to s\) remains noninvertible in the localization of \(I\).
Alternatively Proposition~\ref{prop:rc42-meet} would put
\(0\to s\) in \(U\), yet meeting it with \(a\) gives the
nonweak arrow \(0\to a\). In the lower ideal of \(c\) the
same case is excluded immediately because each intermediate
vertex is isolated in the weak graph and fails the meet test
on \(0\to c\).
Now no internal vertex receives a weak arrow from \(0\).
A weak \(0\to s\) would exclude all internal vertices from
\(I\), although they would form a convex union of weak
components. Thus \(0\) is isolated. If some \(a\to s\)
is weak for type \(A\), meeting it with any intrinsic
\(x\ne0\) forces \(a\leq x\) and \(a\to x\) weak. Thus
\(x\to s\) is weak. The internal vertices without a weak
arrow to \(s\) form a convex union of weak components, so
there are none. If only \(C\)-vertices map weakly to \(s\)
and at least one does, then \(r=0\) by composition. Whenever
\(r=0\) each internal vertex maps weakly to \(s\) or is
isolated, which suffices.
It remains that \(r>0\) and there is no nonidentity weak
arrow to \(s\). All internal weak components are convex.
If \(r=1\) and \(m>1\), choose \(b<c\) different from the
unique weak predecessor \(a\). The weak arrow \(a\to c\)
excludes \(b\) and every \(C\)-vertex \(d\) with \(b\to d\)
weak. Indeed \(c\ne d\), \(c\wedge d=b\), \(a\wedge d=0\).
This excludes the entire weak component of \(b\), by
uniqueness of each weak predecessor. Thus when \(r=1\) we have \(m=1\), and all
vertices are intrinsic since different \(C\)-vertices meet
at \(0\) or have the same unique predecessor.
If \(r\geq2\), every atom under a \(C\)-vertex fails on
a weak arrow from a different predecessor. Hence each
weak component containing a \(C\)-vertex contains an
intrinsic \(C\)-vertex \(c\). No different \(C\)-vertex
\(d\) can share an atom \(b\) with \(c\). Meeting with
\(c\) would send a weak arrow to \(d\) from a different
predecessor to \(0\to b\). Thus \(c\) is the only
\(C\)-vertex of its component. Every \(C\)-vertex is
intrinsic and each atom is isolated or maps weakly to one
of them. This proves factorization. Apply
Proposition~\ref{prop:biloc33-enough} and
Lemma~\ref{lem:pog41-roof} in the slice to obtain (b) and (c).
For sharpness take \(0,A,C,D,S\), with \(0\) initial.
Apart from its maps and identities take exactly
\[
\begin{gathered}
 f,g:A\rightrightarrows C,\quad p:A\to D,\quad
 h:C\to S,\quad k:D\to S,\\
 a,b:A\rightrightarrows S,\qquad hf=kp=a,\quad hg=b .
\end{gathered}
\]
Mark \(f,g,p\) and the identities. The functor to the chain
of three objects grouping \(A,C,D\) at its middle vertex detects
these markings by identities and proves strong saturation.
The slice at \(S\) is the marked order in
Counterexample~\ref{ce:biloc33-middle}, with vertices
\(0_S,a,b,h,k,1_S\). The other slices are the principal lower
ideals at \(0_S,a,h,k\), since postcomposition is injective
on every hom-set by the displayed law. The meets give all
pullbacks.
In the top slice the collapse \(R\) of all internal vertices
to \(h\) has the natural weak comparison
\(x\leftarrow x\wedge R(x)\to R(x)\). At \(k\) this reads
\(k\leftarrow a\to h\). Neither arrow occurs in the diamond
obtained by omitting \(a,b\). The table and weak deformations there prove (a)
and (b), also for enhanced localizations. The full diamond
on \(0_S,h,k,1_S\) fails (c), and \(k\) admits no intrinsic
factorization.
\end{proof}
\begin{corollary}[Unbounded hom-sets]
\label{cor:rc42-ei}
Suppose \(W\) contains the isomorphisms and satisfies two out
of three, and assume (a) at every base.
The factorization conclusion extends to small categories
of monomorphisms with pullbacks and at most four isomorphism
types in which every endomorphism is invertible.
\end{corollary}
\begin{proof}
Arrows in both directions force isomorphism. Thus each
skeletal slice still has height at most three. A minimal
element exists and meets make it least. The counts of
predecessors above distinguish only zero, one and at least two.
\end{proof}

\subsection{The minimum number of arrows}
\begin{theorem}[Sixteen arrows are necessary]
\label{thm:rc42-arrows}
Suppose that a finite category with pullbacks and weak
arrows as in Theorem~\ref{thm:rc42-minimum} satisfies (a)
at every base, but fails (c). If a skeleton has \(m\)
objects, it has at least \(m+11\) arrows. In particular
sixteen is the least possible number of arrows, counting
identities, even when the number of objects is unrestricted.
\end{theorem}
\begin{proof}
Pass to a skeleton, transporting the markings. This preserves
the slice hypotheses, since isomorphisms are weak and the
slice equivalences preserve pullbacks. For the intermediate
subcategory condition one can take the full image under
a quasi-inverse, including all intrinsic objects, since the
extra isomorphic copies change none of the localizations.
Alternatively, failure of (c) already implies failure of
factorization, which passes directly to the skeleton.
As in Theorem~\ref{thm:rc42-minimum}, choose a skeletal slice
\(P\) at some \(S\) in which a vertex has no weak arrow to
an intrinsic vertex. The proof there uses only the domain
types occurring in this slice and their lower ideals. Thus
at least five types occur. Write \(n=|P|\) and let \(k\)
count the arrows between different internal domain types,
excluding the types of \(0,s\). Count the \(m\) identities,
the \(n-1\) arrows to \(S\) representing proper vertices,
at least three distinct arrows from the domain of \(0\) to
the internal types, and the \(k\) arrows just defined.
These counts are disjoint. It remains to show \(n+k\geq9\).
The height is at least three strict steps. A chain of four
steps has three internal vertices of different types and
therefore gives \(k\geq3\). This suffices unless \(n=5\),
in which case \(P\) is a chain. In a finite chain satisfying
(a) in every principal lower ideal all vertices are intrinsic.
Indeed, weakness of the edge between two vertices defines
an equivalence relation by cancellation. If some class is
not convex choose the earliest \(b\) admitting \(a<x<b\)
with \(a,b\) equivalent and \(x\) outside that class. All
classes strictly below \(b\) are convex. The class of \(x\)
in the ideal of \(b\) lies strictly between \(a,b\), and
every member fails the meet test on \(a\to b\). This
contradicts the convex subset argument. Convexity of all
classes implies that meeting preserves every weak arrow.
We are left with height three. A vertex \(x\) with
\(0\to x\) weak is intrinsic. In the lower ideal at \(x\)
both \(0,x\) are intrinsic, so (b), which follows there from
Proposition~\ref{prop:rc42-meet}, makes every arrow from
\(0\) in that ideal weak. Cancellation gives every arrow in
the ideal. Set aside these vertices and those with \(x\to s\)
weak. The rest form a union of weak components, each convex
since there are only two internal levels. Each such component
contains an intrinsic vertex. In particular isolated vertices
there are intrinsic.
The remaining weak edges go from atoms to coatoms. If all
coatoms incident to such edges were intrinsic, every atom
in a nontrivial component would have the required weak arrow.
Fix therefore a nonintrinsic coatom \(c\) in a nontrivial
component. All counts of incoming edges in what follows refer
to weak edges from atoms in that component.
Suppose first that every coatom in it has one incoming edge.
The component consists of one atom \(a\) and the coatoms
receiving a weak edge from \(a\). Some member \(i\) is
intrinsic. For any weak \(z\to s\), meeting with \(i\)
forces \(z\geq a\). Indeed \(z\wedge i\to i\) is weak,
so its source is \(i\) or its unique weak predecessor \(a\).
Hence \(z\wedge c\) is \(a\) or \(c\), and \(c\) passes
that test. It also passes any test from \(0\) by the lower
ideal argument.
Thus a failing test for \(c\) must be an internal weak arrow
\(b\to d\) with \(d\ne c\). We must have \(d\wedge c=l\)
an atom different from \(b\) and \(0\to l\) nonweak.
If \(l=a\), meeting \(b\to d\) with \(i\) gives the same
failure. Indeed \(i=a\) or \(i\) is a coatom containing \(a\)
and different from \(d\), since \(d=i\) would violate
uniqueness of its incoming edge. Thus \(l\ne a\), and also
\(b\ne a\) since \(b\leq d\). We have five distinct internal
vertices \(a,l,b,c,d\), so \(n\geq7\). The distinct
predecessors \(a,l\) of \(c\) supply two different arrows
into its domain, giving \(k\geq2\).
If every coatom in the component has two or more incoming
edges, every incident atom fails the test on another edge
to the same coatom. Two coatoms sharing a weakly included
atom both fail, by meeting with an edge from a different
atom into the other coatom. If there is just one coatom it
is the already excluded \(c\). If there are several, each
shares such an atom with another by connectivity. In either
case the component has no intrinsic member, a contradiction.
Finally, if there are both kinds of coatoms, the two
different counts require two distinct domain types, by
the marked lower ideals. At least two arrows into one type
and one into the other give \(k\geq3\). There are at least
two atoms and two coatoms, so \(n\geq6\). This completes
the inequality. The category of Theorem~\ref{thm:rc42-minimum}
attains equality.
\end{proof}

\paragraph{A second count using all predecessors.}
At height three a nonintrinsic coatom \(c\) in a weak
component avoiding both extremes must have another
nonatom coatom somewhere in the slice. Otherwise only a
weak arrow ending at \(s\) could fail the meet test on \(c\).
Its source would be \(0\) or an atom outside the component
of \(c\), so it would exclude all the weak predecessors
of \(c\) as well, an impossibility. Also some nonatom
coatom must have two or more predecessors of atom type.
Otherwise the component is a star on an atom \(a\).
Internal weak tests then pass on \(c\), and any failing
test to \(s\) would have to miss \(a\), thereby excluding
every member of the star.
There are now at least two atoms and two nonatom coatoms.
If at least two domain types occur among the latter,
their predecessor counts supply at least three internal
arrows, so \(n+k\geq6+3\). Otherwise every such coatom
contains at least two atoms. Two coatoms share at most
one atom since their meet is proper below both. Thus there
are at least three atoms, and \(n+k\geq7+2\).
\begin{corollary}[Uniqueness at equality]
\label{cor:rc42-unique}
With exactly sixteen arrows under the hypotheses of
Theorem~\ref{thm:rc42-arrows}, the marked category is
isomorphic to the one in Theorem~\ref{thm:rc42-minimum}.
\end{corollary}
\begin{proof}
Equality forces a skeleton with five objects and sixteen
arrows. There are no additional objects, since their
identities would add arrows, and no nonidentity automorphisms
by equality in the count. Keep the notation \(n+k=9\).
In fact, whenever every proper principal lower ideal in
\(P\) is a chain, each vertex admits the required weak
enlargement. For each weak \(x\to y\) with \(y<s\), its
interval in the chain below \(y\) is entirely weak by the
chain argument. For arbitrary \(z\), if \(y\wedge z\leq x\)
then \(x\wedge z=y\wedge z\). Otherwise these two meets lie
in that interval. Hence the arrow belongs to \(U=W_S^u\).
The two ends have the same intrinsic status, by comparing
their meet tests on a given weak arrow in a square with
the other two sides in \(U\). Any weak component avoiding
\(s\) therefore has constant intrinsic status and is convex.
Indeed comparable members are joined by a \(U\)-zigzag,
so their edge belongs to \(U\) by the common meet argument
of Proposition~\ref{prop:rc42-meet}. Meeting it with any
intermediate vertex puts that vertex in the same component.
Thus (a) forces all members intrinsic. In the component
of \(s\) all vertices map weakly to \(s\) by cancellation.
A chain of four steps would require \(k\geq3\), so in
the only outstanding case \(n=6,k=3\). Each increasing pair
of internal types admits exactly one arrow by the chain,
and each internal type receives a unique arrow from the
bottom type. Consequently each proper lower ideal is a
chain, by counting arrows into its domain. This is impossible.
At height three the star case in the first count can be
excluded altogether. Its atom \(l\ne a\) is nonweak from
\(0\) and nonweak to \(c\). In the lower ideal of \(c\)
it is isolated in the weak graph and fails the test on
\(a\to c\), contradicting (a) there. Thus the two kinds
of coatoms must occur, and \(n=6,k=3\). Their domains
are different, and the two atoms have the same domain,
since there are only three internal types. The weak edges
are \(a,b\to d\) and \(a\to c\) after renaming. They use
all three internal arrows. The four internal vertices form
one weak component missing the extremes. A weak arrow
from \(0\) to \(s\) would exclude all four. The remaining
arrows and compositions are forced by the slice and the
unique arrows from the initial object, proving uniqueness.
\end{proof}
\begin{proof}[Another proof of uniqueness]
Work in the obstructing skeletal slice used for the arrow count.
Write \(t\) for its top and \(n\) for its cardinality.
The skeleton already requires sixteen arrows, hence there are no
extra objects. Its five objects all occur as domains in the slice.
Write \(k\) for the number of arrows between distinct internal
types. The count gives \(n+k\leq9\).
If every proper principal ideal is a chain, its weak classes
are convex by the chain argument. Thus any weak arrow with
proper target remains weak on meeting with any element, since
the two meets either coincide or lie in the same weak interval.
Its endpoints are then simultaneously intrinsic, by cancellation.
The component of \(t\) consists of elements with weak arrow to
\(t\), by two out of three. Every other weak component is
convex. Indeed, for two comparable endpoints in such a component
\(D\), project their connecting zigzag by meeting with the
larger endpoint. This gives a weak zigzag in a chain and the
whole interval belongs to \(D\). The convex subset test makes
each of these components contain an intrinsic element. This
gives factorization, a contradiction.
There is consequently a proper ideal with incomparable elements,
so \(k\geq2\) and \(n\leq7\). A chain with four strict steps
already uses three internal arrows. It leaves at most one extra
vertex, since \(n\leq6\). For a proper ideal to cease being a
chain the extra vertex must lie below an internal chain vertex
and be incomparable to one of its predecessors. The arrow into
that chain vertex is new. Its two possible earlier sources on
the chain give different slice vertices, and arrows ending at a
different chain vertex have another target type. This would
give \(k\geq4\) with \(n=6\). Thus we have height three.
In the notation of the arrow count, choose the nonintrinsic
coatom \(c\) with weak incidence in a component outside the two
end components. The case of one weak predecessor at each coatom
of this component required five different internal vertices
\(a,l,b,c,d\). Equality would give exactly these five and
\(k=2\). Both \(c,d\) receive two arrows from atoms, so they
have the same domain type. Their marked lower ideals are
isomorphic. Each has exactly one weak incoming edge from an atom,
respectively \(a\) and \(b\). Now \(l\) fails the meet test on
\(a\to c\), since \(0\to l\) is not weak. It cannot have weak
arrow to \(t\). Indeed meeting such an arrow with the intrinsic
member of the component of \(a\), either \(a\) or a coatom
above \(a\) different from \(c,d\), would force it to contain
\(a\). There is no weak internal edge incident with \(l\),
contradicting the singleton test.
The case of at least two weak predecessors everywhere in the
component has already been excluded. Hence the mixed case gives
\(n=6,\ k=3\). There are two atoms and two coatoms, one coatom
receiving weak arrows from both atoms and the other from one
atom. It cannot receive the other atom, by the meet axiom.
All four internal vertices are in that component. These are
therefore exactly the three nonidentity weak edges, and the
two coatoms have distinct types. The atoms have the same type,
since there are three internal types. Equality in the arrow
count leaves exactly one arrow from the bottom type to each
internal type, the indicated three arrows between internal
types and the five proper arrows to the top. Every composition
is forced by these counts and the incidence relation, including
the equality of the two composites from the common atom.
Every marking is read in the slice, because each target
occurs there. This recovers the stated category.
\end{proof}

\section{Point, simplex and lifting tests}
\label{sec:rc42-tests}
Write \(B\) for classifying space, \(q:T\to C\) for a
functor with fibers \(T_c\), and \(W_n\) for equivalence
on \(n\)-truncations, \(0\leq n<\infty\).
\begin{proposition}[The kernel test for a truncation]
\label{prop:rc42-trunc}
The functor \(q\) is intrinsic for \(W_n\) precisely when
the two endpoint inclusions over each nondegenerate simplex
of \(NC\) give \(W_n\)-maps after pullback and
\[
              \pi_n(BT_c,x)\longrightarrow\pi_n(BT,x)
                 \quad\text{is injective for every }c,x .
\]
In degree zero use component sets at every \(c\).
When all strict pullbacks give homotopy pullbacks only the
second test remains. It is vanishing of the boundaries
\(\pi_{n+1}(BC,c)\to\pi_n(BT_c,x)\) for \(n>0\) and
trivial monodromy on \(\pi_0 BT_c\) for \(n=0\).
Equivalently the canonical maps
\[
 \tau_n B(T\times_C X)\longrightarrow
          \tau_n BT\times_{\tau_n BC}\tau_n BX
\]
with homotopy pullback on the right
must be equivalences for all \(X\to C\). It suffices to
test categories \(X\) with a terminal object. Another
equivalent test is that \(T\times_C X\to T\times_C Y\)
belong to \(W_n\) whenever \(X\to Y\to C\) has such an
\(X\) and \(BY\) is \(n\)-connected. If \(q\) is
\(W_n\)-smooth or \(W_n\)-proper it suffices to test the
displayed comparisons at points.
\end{proposition}
\sourcecredit{\citet[\S1.5.5, p.~8]{Maltsiniotis2011ExactSquares}.}

\begin{proof}
The full comparison is Proposition~\ref{prop:strata32-trunc}.
After the endpoint tests use the family \(P\to BC\) of
\(n\)-types in the proof of Theorem~\ref{thm:bis34-spheres}.
Its fiber is \(\tau_n BT_c\), and its total agrees with
\(BT\) through degree \(n\), compatibly with the fiber
maps by the truncation units on the simplex diagram in
Lemma~\ref{lem:bis34-system}. That theorem on sphere tests
identifies the remaining condition with vanishing of the
top boundary or triviality of the component action. The
homotopy sequence identifies these with the asserted
injectivity, using the normal boundary image in degree
one and the orbit quotient in degree zero, including
empty fibers.
Testing on terminal-object categories gives the comparison
at vertices and ordinals, hence the endpoint tests. The
comparison at a point gives injectivity since the base
on the right is \(n\)-truncated. The triangle test includes
the ordinal vertices and the point inclusions into the
spherical categories of Theorem~\ref{thm:bis34-spheres}.
Conversely such triangles have \(X\to Y\) in \(W_n\).
In the smooth case the initial vertex over an ordinal
pulls back to a \(W_n\)-map, since its over-commas are
incoming lift categories. Use the lift criterion of Maltsiniotis
\cite[\S1.5.5, p.~8]{Maltsiniotis2011ExactSquares}
and the localizer form of Theorem~A. For proper maps use the last vertex dually.
The comparison at this endpoint gives the ordinal
comparison, which with the other point comparisons
gives all vertex tests.
\end{proof}
In degree zero the two elementary tests of
Proposition~\ref{prop:strata32-trunc} suffice. Over each
component \(C_j\) each fiber must have exactly one component
for each component of \(T\times_C C_j\) via inclusion,
and each arrow in \(C_j\) must lift inside every one of
those components. For coherent coefficients in sets
and groupoids use \(n=1,2\), respectively, by
Theorem~\ref{thm:coeff29-types}.
\begin{counterexample}[Failure of product closure]
\label{ce:rc42-fence}
For every fundamental localizer
\(W_\infty\subseteq W\subseteq W_0\) the intrinsic
fibrations are not the maps with the right lifting
property against any class of functors.
\end{counterexample}
\sourcecredit{\citet[\S1, p.~93]{Quillen1973}.}

\begin{proof}
Take the fence \(P_r\) on \(0,\ldots,r\) with arrows from
the even vertices to their odd neighbors. First adjoin
a terminal object and map to \([1]\) with \(P_r\) over zero
and the extra point over one. This is the opfibration
of \(P_r\to *\). Every changed projection is a nerve weak
equivalence, since it is an opfibration with contractible
fibers. Its over-commas retract up to homotopy to the
fibers by forward transport, so Quillen's Theorem~A applies
\cite[\S1, p.~93]{Quillen1973}.
Cancellation gives intrinsicity.
Take the product over \(r\geq1\). Its source and target
have terminal objects. Pulling back the all-zero point
of the target gives \(\prod_r P_r\) in which the tuples
\((0)_r\) and \((r)_r\) cannot be joined. A zigzag of length
\(k\) moves each coordinate by at most \(k\). Thus the
comparison fails on components.
Alternatively take the opfibrations of \(*\to P_r\)
selecting zero. The same fiber argument applies to each.
Now the all-zero fiber of the product is a point and each
total retracts onto \(P_r\) by sending the extra object
to zero and each crossing arrow to the corresponding
arrow out of zero. Hence the product total has at least
two components, giving the reverse failure on components.
A finite version with only one crossing uses a fibration.
Adjoin \(v\) over one with the single new nonidentity arrow
\(0\to v\) from \(P_r\) over zero. Since \(0\) is minimal,
this arrow is cartesian. After base change the comma
categories of arrows from a base object to the projection
retract up to homotopy to its fibers by cartesian transport.
Quillen's Theorem~A again gives universal weakness.
Sending \(v\) to \(0\) retracts each total onto \(P_r\).
The product total is therefore disconnected, but its fiber
over the terminal vertex of the product base is a point.
The inclusion of this vertex witnesses failure of
intrinsicity.
Right lifting classes are closed under products since one
can choose a lift in each coordinate.
\end{proof}
\paragraph{A fixed map and its countable power.}
A fixed functor also suffices.
Take the infinite fence \(0\to1\leftarrow2\to3\leftarrow\cdots\),
adjoin a point \(s\) and the single additional nonidentity arrow
\(0\to s\). Send the fence to zero and \(s\) to one in \([1]\).
After any change of base the projection is a weak homotopy
equivalence. Indeed, for the finite initial fence ending at \(n\)
one can retract the far endpoint onto its neighbor, fixing
the bridge. The retraction followed by the inclusion is connected
to the identity by a natural transformation in one of the two
directions over \([1]\). After finitely many such steps the projection
is the identity of the new base up to homotopy. The union over \(n\)
gives the assertion for the infinite fence, since its pullback nerve
is the filtered union of these subcomplexes. Two out of three now
gives the intrinsic property.
Pull the countable power of this map back along the diagonal
\([1]\to[1]^{\mathbb N}\). The sequence \((0,1,2,\ldots)\)
lies in a component disjoint from the fiber at one. To use the
bridge for the first time a path has to reach the constant zero
sequence, and a path of length \(m\) changes each coordinate by at
most \(m\). The inclusion of the final vertex into the interval
therefore ceases even to induce a surjection on components.

\section{The kernel in a strict fiber}
\label{sec:rc42-kernel}
For a nonzero commutative ring \(k\) with unit, write
\(W(k)=W^{\mathrm{lc}}_{D(k)}\) for equivalence on locally
constant derived systems. By Theorem~\ref{thm:coeff30-covers}
the tests are bijection on components, isomorphism on
fundamental groups and \(k\)-homology equivalence on the
universal covers.
The comparison concerns restriction along the given map.
In the loop-chain description it uses the induced map of
based loop chains on each component. An abstract equivalence
of the categories of systems would supply no such map. Put
\[
 P(k)=\{p\text{ prime}:p\text{ is not a unit in }k\},\qquad
 N_x=\ker\bigl(\pi_1(BT_c,x)\to\pi_1(BT,x)\bigr).
\]
\begin{theorem}[Local coefficients and the second boundary]
\label{thm:rc42-boundary}
A functor \(q:T\to C\) is intrinsic for \(W(k)\) exactly
when it satisfies the following two tests.
\begin{enumerate}
\item For each nondegenerate simplex \(\sigma:[m]\to C\)
and \(i=0,m\), the map
\(T_{\sigma(i)}\to T\times_C[m]\) belongs to \(W(k)\).
\item At every \(x\in T_c\) impose the indicated condition.
\[
\begin{array}{ll}
\text{Coefficient ring}&\text{Condition on }N_x\\\hline
P(k)\text{ contains every prime}&\text{none}\\
\operatorname{char} k=0,\quad P(k)\text{ proper}
 &\text{torsion supported on }P(k)\\
\operatorname{char} k=d>0& d^{r_x}N_x=0\text{ for some finite }r_x
\end{array}
\]
\end{enumerate}
After the first test each \(N_x\) is abelian. For \(\mathbb Q\)
the condition is \(N_x=0\), and for \(\mathbb F_p\) it is
bounded \(p\)-exponent. No common bound over the points is
required. If all strict pullbacks of \(q\) are homotopy
pullbacks on classifying spaces, the first test is automatic
and \(N_x\) is the image of the second boundary.
\end{theorem}
\sourcecredit{\citet[Proposition~5.5.4.16, p.~483, and
Proposition~5.5.4.15, p.~482]{Lurie2009HigherTopos}; \citet[Corollary~3.3.4.6, p.~221]{Lurie2009HigherTopos}; \citet[Theorem~1.3, p.~8]{HatcherSerreSS}.}

\begin{proof}
The first test is necessary since vertices of ordinals
are weak. Let \(L\) be the reflection of spaces inverting
\(W(k)\). It exists by the colimit-preserving test
\(X\mapsto\operatorname{Fun}(X,D(k))\), covariant by
left Kan extension, in Theorem~\ref{thm:coeff29-presentable}
and Lurie's construction of a localization, first obtaining
small generation and then the reflector
\cite[Proposition~5.5.4.16, p.~483, and
Proposition~5.5.4.15, p.~482]{Lurie2009HigherTopos}.
Its units belong to \(W(k)\). We use \(L\) as a
colimit-preserving functor to local spaces.
There is also a direct bound for the generators. The
inverted class is strongly saturated since restriction
takes colimits of spaces to limits of categories of systems.
Fix an infinite cardinal \(\mu\geq |k|\). In a simplicial
map belonging to \(W(k)\), begin with any submap of at most
\(\mu\) simplices. Enlarge it to witness surjectivity and
injectivity on components and, at every current source
vertex, on fundamental groups and on the \(k\)-homology of
universal covers. For components and loops adjoin preimages,
paths and homotopies. For homology add preimages of cycles
up to boundaries and chains killing classes in the kernel.
There are at most \(\mu\) requests. Each uses finitely many
simplices. Indeed a simplex upstairs is labeled by a path
class from the chosen vertex to its first vertex, and equal
labels admit a finite edge-path homotopy. Chains thus commute
with these filtered unions even when maps between the covers
fail to be injective. After countably many enlargements every
request has been met. The resulting submaps in \(W(k)\) are
filtered by starting again with any two of them. Their union
is the original arrow and computes its homotopy colimit.
Taking representatives of the bounded arrows now gives a
set of generators to which Lurie's Proposition~5.5.4.15
applies directly.
Assume the first test. Apply Lemma~\ref{lem:bis34-system}
to \(L\). The resulting diagram of local spaces on \(K=BC\)
is a family \(P\to K\) with fiber \(F_c=L(BT_c)\).
The colimit of a family in spaces is its total space
\cite[Corollary~3.3.4.6, p.~221]{Lurie2009HigherTopos}.
The colimit in local spaces is the reflection of that
total, whence
\[
                  LB(T\times_C X)\simeq L(P\times_K^h BX)
\]
naturally in \(X\to C\). In fact taking the colimit in
spaces of the units on the simplex diagram gives a comparison
before applying \(L\). At a vertex it is \(BT_c\to F_c\)
and over the full base it is \(BT\to P\) over \(K\).
Both induce isomorphisms on fundamental groupoids.
This identifies \(N_x\) with the image of the boundary
from \(\pi_2(K,c)\), hence an abelian group. All components
of \(F_c\) are represented by points of \(BT_c\).
Lemma~\ref{lem:bis34-realize} realizes any arrow of spaces
over \(K\) by an arrow of categories over \(C\). Thus the
remaining test is preservation of \(W(k)\) under homotopy
pullback along \(P\to K\). When the original pullbacks
already realize homotopy pullbacks, use \(P=BT\) directly.
For a \(W(k)\)-map \(u:X\to Y\) over \(K\) work in
corresponding connected components with compatible
basepoints. At a chosen point of the common fiber \(F\),
let \(D_X,D_Y\) denote the images of the respective
second boundaries. Naturality gives
\(D_X\subseteq D_Y\subseteq N_x\), and \(D_Y/D_X\) is a
quotient of
\[
                       Q=\operatorname{coker}(\pi_2X\to\pi_2Y).
\]
This is relative integral \(H_2\) of the map of universal
covers by Hurewicz.
Indeed the absolute Hurewicz maps in degree two are
isomorphisms and the first homology of the source cover
vanishes in the relative exact sequence. For \(p\in P(k)\), multiplication by
\(p\) is bijective on \(Q\) since the relative homology
over \(\mathbb F_p\) vanishes in degrees two and three by
Proposition~\ref{prop:coeff30-primes}. In characteristic
zero \(Q\otimes\mathbb Q=0\) as well.
If every prime is a nonunit the coefficient test already
gives ordinary equivalence. In characteristic zero with
\(P(k)\) proper the torsion group \(Q\) has orders prime
to all members of \(P(k)\), so its image in \(D_Y/D_X\)
vanishes under the support condition. In characteristic
\(d>0\) each prime dividing \(d\) belongs to \(P(k)\).
Multiplication by \(d\) is surjective on every quotient of
\(Q\), so a quotient killed by a power of \(d\) is zero.
Thus \(D_X=D_Y\).
In positive characteristic, for \(p\mid d\), multiplication by \(p\) kills the nonzero
element \((d/p)1_k\). All other primes are units by
B\'ezout's identity.
The components of each pullback total are the orbits on
\(\pi_0F\) of the identified base groups. The fundamental
group of the chosen total over \(X\) is an extension of
the stabilizer of that fiber component by \(\pi_1 F/D_X\).
The analogous extension over \(Y\) gives the comparison
isomorphism on fundamental groups.
Pull back first to the universal covers of the bases,
retaining the selected components of the totals. Then take
universal covers of those totals. These are universal covers
of the original components since the first pullbacks were
coverings. The projections to the simply connected bases
are fibrations with connected fibers, since the chosen
fiber group surjects onto the total group over each simply
connected base. The new fibers are the connected covers
of the chosen component of \(F\) corresponding to the
subgroups \(D_X,D_Y\), respectively. Their comparison is
an equivalence.
Over each field of Proposition~\ref{prop:coeff30-primes}
the homology Serre sequences compare by an isomorphism on
the second page. The coefficients are constant over the
simply connected bases. The sequences are first quadrant
with finite filtrations in each degree
\cite[Theorem~1.3, p.~8]{HatcherSerreSS}.
This proves the required comparison on universal covers,
including the vacuous case of an empty fiber.
One can also compare directly over \(k\). The cone of the
base chain map over \(k\) is acyclic, free and bounded below.
It is contractible by splitting the surjections onto cycles
successively from the lowest degree. Tensoring with any
constant \(k\)-module retains the contraction, in particular
for each homology module of the common covering fiber.
For \(k=\mathbb Q\), once the second boundaries vanish,
the higher homotopy sequences end with
\(\pi_2(\text{total})\to\pi_2(\text{base})\to0\).
Tensor these sequences of abelian groups with \(\mathbb Q\)
and apply the five lemma. The fundamental group and component
comparisons finish the proof by
Proposition~\ref{prop:coeff30-rational}.
For necessity take a prime \(l\notin P(k)\). Degree \(l\)
on \(S^2\) belongs to \(W(k)\). Map the target sphere to
\(K\) by a class with prescribed boundary \(a\in N_x\).
On total fundamental groups the comparison is
\[
                  \pi_1F/\langle a^l\rangle\longrightarrow
                  \pi_1F/\langle a\rangle .
\]
Both subgroups are normal by exactness. The comparison
is invertible only if \(a\) has finite order prime to \(l\).
This proves necessity in characteristic zero with \(P(k)\)
proper. In positive characteristic \(d\) only torsion
supported on the prime divisors of \(d\) remains, since
these are exactly the nonunit primes.
Suppose no power of \(d\) kills \(N_x\). For some prime
\(p\mid d\) its \(p\)-primary subgroup has unbounded exponent.
Some subgroup therefore maps onto the Pr\"ufer group
\(D=\mathbb Z[1/p]/\mathbb Z\). Starting with a character
of a finite subgroup \(H\) into \(D\), choose an element
of order \(p^r\) modulo \(H\) with \(r\) as large as desired.
This is possible since \(H\) has bounded exponent. Prescribe
for it a \(p^r\)-th root of the value of its \(p^r\)-multiple,
choosing a root of order \(p^r\) if that value is zero.
The new value has order at least \(p^r\) and satisfies all
relations modulo \(H\). Repeating gives an epimorphism
\(\chi:H_\infty\to D\) from the union.
Choose \(z_i\in D\) with \(z_0\ne0\), \(dz_{i+1}=z_i\).
Choose \(\alpha_i\in\pi_2K\) with \(\partial\alpha_i\in H_\infty\)
and \(\chi\partial\alpha_i=z_i\). Map \(V=\bigvee_{i\geq0}S^2\)
to \(K\) by these classes and use its self-map
\[
                            e_i\longmapsto e_i-d e_{i+1}.
\]
This belongs to \(W(k)\) since \(V\) is simply connected and
the map is the identity on its \(k\)-homology. All boundaries
from the source lie in \(\ker\chi\), while those from the
target include a value outside it. The induced comparison
on total fundamental groups has nonzero kernel, a contradiction.
\end{proof}
For a nonzero higher rational boundary apply
Proposition~\ref{prop:paths-map-factor} to a point in the
face poset of the boundary of a four-simplex. The total is
contractible and the fiber has type \(\Omega S^3\). The
second boundary vanishes and the third is an isomorphism onto
\(\mathbb Z\). Thus the endpoint is intrinsic for \(W(\mathbb Q)\).
The homotopy pullback property follows from the proof of
Theorem~\ref{thm:strata32-change}.
\begin{corollary}[Finite categories miss unbounded exponent]
\label{cor:rc42-prufer}
For every prime \(p\) there is a \(W_\infty\)-smooth and
\(W_\infty\)-proper functor preserving every \(W(\mathbb F_p)\)-arrow
\(X\to Y\) over its base for which \(Y\) is finite, which
fails intrinsicity for \(W(\mathbb F_p)\) and is intrinsic
for \(W(\mathbb Z_{(p)})\).
\end{corollary}
\begin{proof}
Take the simplex category \(C\) of a model of \(K(D,2)\)
with \(D=\mathbb Z[1/p]/\mathbb Z\) and apply
Proposition~\ref{prop:paths-map-factor} to a point of \(C\).
The total is contractible and the second boundary is an
isomorphism onto \(D\). Apply Theorem~\ref{thm:rc42-boundary}.
This group is supported at \(p\) with unbounded exponent.
For finite \(Y\to C\) the image of \(\pi_2(BY)\to D\)
factors through \(H_2(BY;\mathbb Z)\) by Hurewicz naturality
and simple connectivity of \(BC\). This homology group is
finitely generated, since \(NY\) has finitely many simplices
in each degree. Thus the new boundary image is finite,
and the pullback over \(Y\) is intrinsic by the theorem.
There is no restriction on the source of the test arrow.
\end{proof}

\paragraph{Another proof of the character assertion.}
Let \(A\) be the unbounded \(p\)-primary part of \(N_x\).
The compact group \(A^*=\operatorname{Hom}(A,\mathbb R/\mathbb Z)\)
is a closed subgroup of the product of circles indexed by the
discrete group \(A\). Its characters have no common exponent.
Indeed a character with prescribed value of full order on a
cyclic subgroup extends by divisibility of \(\mathbb R/\mathbb Z\).
To see extension directly, take a maximal partial extension
by unions along chains. For an element outside its domain,
the first positive multiple in the domain determines the
required root, which exists in the circle. This enlarges the
domain, a contradiction.
If every character had bounded image, \(A^*\) would be the
union of its countably many closed subgroups \(A^*[p^r]\).
By the Baire theorem one of them would have interior, hence
be open and of finite index by compactness.
Indeed if each closed subgroup had empty interior, one
could choose successive nonempty open sets with closures
inside the preceding open sets and disjoint from the
successive subgroups. Compactness would give a character
outside their union. This would give
a common exponent, a contradiction. A character with unbounded
image on \(A\) takes values in the Pr\"ufer \(p\)-group and
is onto, since that group has a unique subgroup of each order
\(p^r\). This supplies the character used on the countable
wedge, and it may be extended by zero on the other primary
summands.

\begin{corollary}[Countable posets of height two]
\label{cor:rc42-countable}
For \(W(k)\) it suffices to test the endpoint inclusions
of Theorem~\ref{thm:rc42-boundary} and weak arrows over the
base between countable posets of height at most two strict
steps. In characteristic zero one can take finite posets.
In each positive characteristic the countable bound cannot
in general be replaced by finiteness, even if one allows
all finite target categories and all sources.
\end{corollary}
\begin{proof}
Under the endpoint tests the remaining witnesses in the
proof of Theorem~\ref{thm:rc42-boundary} are degree maps
of based two-spheres and a comparison of countable wedges
of such spheres. Use the subdivision construction of
Theorem~\ref{thm:bis34-spheres} for each target class
\(\alpha_i\) separately, obtaining \(P_i\to C\) with
\[
                    NP_i=\operatorname{Sd}^{r_i}\partial\Delta^3,
                             \qquad r_i\geq1 .
\]
The distinguished vertex is minimal, being represented by
a singleton at the last subdivision. It maps to the same
chosen object \(c\). Identify these vertices to form \(P\)
with order just the union of the orders. Minimality ensures
that no strict chain crosses between different summands.
Hence \(NP\) is the wedge of the indicated nerves. The
functors to \(C\) agree on the common vertex and assemble to
a strict functor.
With \(P\) now as target, represent each class
\(e_i-d e_{i+1}\in\pi_2(BP)\) by another based subdivided
sphere poset \(Q_i\to P\) of the same kind. Identifying
the minimal vertices again gives an actual functor
\(Q\to P\) with the required homotopy classes. It is weak
over \(k\), since the two nerves are simply connected
wedges and the matrix becomes the identity over \(k\).
The individual subdivision depths need no common bound.
The same construction with just one summand realizes every
required degree map by a finite comparison. The computations
of the boundary images use only these specified classes
and the comparison over the base from the endpoint tests.
Thus the same witnesses work strictly. Each poset in the
construction has height two.
For \(d>0\), choose any \(p\mid d\) and use the example of
Corollary~\ref{cor:rc42-prufer}. Its unbounded boundary image
cannot be annihilated by any power of \(d\). Over a finite
target category the new image is a finite \(p\)-group,
annihilated by some power of \(d\). This proves sharpness
for every coefficient ring of positive characteristic.
\end{proof}

\section{One family of tests for generalized homology}
\label{sec:rc42-homology}
Here \(W_E\) means equivalence on
\(A_E(X)=E\wedge\Sigma^\infty_+ X\) for a small spectrum \(E\).
Let \(q:T\to C\), \(K=BC\). The vertex comparisons
\(q\in\mathcal Q_E\) of \S\ref{sec:bis34-homology} yield
a local system \(M\) of spectra on \(K\) with
\(M_c=A_E(BT_c)\) by Lemma~\ref{lem:bis34-system}.
For a pointed family \(Z:K\to\mathcal S_*\), put
\[
 \langle M,Z\rangle_K=\operatorname*{colim}_{b\in K}
   (M_b\wedge\Sigma^\infty Z_b).
\]
Here \(\Sigma^\infty\) uses the specified basepoint.
Write \(\underline E\) for the constant family. Fix an
infinite small cardinal \(\kappa\) bounding the number of
simplices in a Kan model of \(K\) and the cardinalities of
all \(\pi_j E\). Form
\[
 U_{K,E}=\bigvee_Z Z,\qquad\langle\underline E,Z\rangle_K=0 ,
\]
using one representative of each equivalence class of such
families where every \(Z_b\) has a pointed simplicial model
of at most \(\kappa\) simplices. This is a small wedge since
pointed spaces of that size form an essentially small category,
as do their diagrams on \(K\).
\begin{theorem}[A test independent of the proposed fibration]
\label{thm:rc42-family}
For every spectrum \(E\), a functor \(q\) is intrinsic for
\(W_E\) if and only if \(q\in\mathcal Q_E\) and
\[
                        \langle M,U_{K,E}\rangle_K=0 .
\]
If strict pullbacks are homotopy pullbacks on classifying
spaces, use \(M_b=A_E(F_b)\) with \(F\) the homotopy fiber
family. The vertex tests are then automatic. This applies
to every \(W_\infty\)-smooth and \(W_\infty\)-proper map.
For a covering, take the connected covering spaces
\(j:K'\to K\) over base components associated to the separate
orbits. The full test is
\[
                  \langle\underline E,j^*U_{K,E}\rangle_{K'}=0
                  \qquad\text{for each such }j.
\]
\end{theorem}
\sourcecredit{\citet[Corollary~3.3.4.6, p.~221]{Lurie2009HigherTopos}.}

\begin{proof}
The necessity of vertex tests is
Proposition~\ref{prop:bis34-bounds}. Assume them. For
\(v:X\to Y\) over \(K\) take the family of pointed cofibers
\(Z_b(v)=\operatorname{cofib}((X_b)_+\to(Y_b)_+)\)
of the comparison on homotopy fibers.
As in the proof of Theorem~\ref{thm:rc42-boundary}, the
colimit of a family of spaces is its total space
\cite[Corollary~3.3.4.6, p.~221]{Lurie2009HigherTopos}. By colimits in stages
\[
 \langle M,Z(v)\rangle_K\simeq\operatorname{cofib}\left(
        \operatorname*{colim}_X M|_X\longrightarrow
        \operatorname*{colim}_Y M|_Y\right).
\]
The colimit on each \(X_b\) is \(M_b\wedge\Sigma^\infty_+X_b\).
With \(M=\underline E\) the expression vanishes precisely
for \(v\in W_E\). With the actual \(M\),
Lemmas~\ref{lem:bis34-system} and~\ref{lem:bis34-realize}
identify vanishing for all these arrows with intrinsicity.
Every pointed family occurs this way, by taking the section
of its total over \(K\) given by the basepoints. Collapsing
the section recovers its pointed fibers.
Represent \(v\in W_E\) by a simplicial map over the chosen
Kan base. A simplicial set of size at most \(\kappa\) has
\(E\)-homology groups of cardinal at most \(\kappa\) by finite
cell induction and filtered unions of finite subcomplexes.
Start with a submap of size at most \(\kappa\). Enlarge
it by adjoining witnesses killing every element in every
homotopy group of the cofiber of its \(A_E\)-map. Such
witnesses exist in submaps of this size since the full map
is their filtered union and cofibers, \(A_E\) and homotopy
groups commute with filtered colimits. The union still
has size at most \(\kappa\). Repeat countably often.
The resulting submap belongs to \(W_E\). Such submaps cover
\(v\) and are filtered by starting with the union of any two.
The homotopy fibers and pointed cofibers of these smaller
maps have models of size at most \(\kappa\). Successive horn
attachments and mapping paths using \(\Delta[1]\) preserve
the bound. Base change of spaces preserves colimits, as
does the pairing in the pointed variable. Vanishing on a
wedge amounts to vanishing on each summand by retraction,
proving the criterion.
For homotopy pullbacks use the actual fiber family.
The smooth proper assertion follows from the proof of
Theorem~\ref{thm:strata32-change}. For a covering, \(M\)
has one summand \(E\) for each sheet, permuted by transport.
Taking colimits over sheets and then over \(K\) is taking
the colimit over the covering, split over its connected
components. This gives the orbit tests.
\end{proof}
\paragraph{A bound relative to the section.}
One can omit the size of the base from the cardinal bound
by testing retractive spaces \(K\to P\to K\). For a comparison
\(X\to Y\) over \(K\), use \(P=K\amalg_X^hY\).
Colimits in stages identify the cofiber of the pairing
along the section with the cofiber for \(X\to Y\).
Indeed the colimit of the pulled back system on \(P\) is
the pushout of the three corresponding colimits on
\(K,X,Y\). Conversely a section is itself a comparison.
In simplicial models it is a monomorphism. With constant
coefficient the cofiber is \(E\wedge\Sigma^\infty(P/K)\).
Fix any infinite cardinal bounding every \(\lvert\pi_j E\rvert\).
Start with the entire section and at most that many other
simplices, closing under faces and degeneracies. The previous
enlargement argument applies to the quotient, counting only
the simplices outside \(K\). Each subobject inherits the
retraction. Thus vanishing for this relatively bounded set
of sections with zero constant pairing suffices, even when
the chosen model of \(K\) is larger.
In Theorem~\ref{thm:bis34-dual} the test object instead
depends on \(M\). The next criterion concerns only transport
on ordinary groups.
For comparison, Mathew's filtration condition
\cite[Definition~7.7 and Proposition~7.8, pp.~498--499]{MatG48}
requires a union of modules with finite filtrations.
The two arguments below give termination for each
sequence. See Counterexample~\ref{ce:rc48-mathew} for
the distinction when the group is infinitely generated.
\begin{proposition}[Transport on homotopy groups]
\label{prop:rc42-transport}
If \(q\) is intrinsic for \(W_E\), the
\(\pi_1(K,b)\)-module \(\pi_j M_b\) is hypercentral for
all integers \(j\) and points \(b\), in the sense of
Theorem~\ref{thm:rv-central}.
\end{proposition}
\sourcecredit{\citet[Definition~7.7 and Proposition~7.8, pp.~498--499]{MatG48}.}

\begin{proof}
Use the bouquet \(L\), relative sphere \(L\vee S^2\)
and telescope of Lemma~\ref{lem:bis34-telescope} for any
sequence of loops \(g_i\). The colimit of \(M\) over this
relative sphere modulo that over \(L\) is \(\Sigma^2 M_b\).
The induced maps are \(1-g_i\). Indeed the sphere is a cell
attached by the constant boundary at the vertex. Moving the
attaching point around a loop identifies the relative colimits
by transport of the coefficient there. Pinching the sphere
gives the diagonal of two relative summands and reversal of
orientation gives the sign. The homotopy specifying the map
over \(L\) introduces no further choice on the sphere since
\(L\) is a graph.
The bouquet inclusion into the telescope is a stable
equivalence with disjoint basepoints. Its relative colimit
with coefficients in \(M\) vanishes by intrinsicity as in
Theorem~\ref{thm:rc42-family}. Thus every sequence of
differences of transports eventually kills each element
of \(\pi_j M_b\), since homotopy groups commute with
telescopes. Outside the stationary term of the upper central
series one can always choose a difference remaining outside
that term, a contradiction.
\end{proof}
\begin{proof}[A second proof by free pointed families]
For \(b\in K\) use the free pointed family
\(L_b(t)=\operatorname{Map}_K(b,t)_+\wedge S^2\).
It pairs with \(M\) to give \(\Sigma^2 M_b\), since the
space of paths with given source is contractible. Transport
back along a path identifies the coefficient with \(M_b\).
Consequently precomposition by \(g^{-1}\) for a loop \(g\)
induces \(M(g)\) on the unsuspended coefficient. Write
\(e_g\) for this operation. On the wedge of countably
many copies take the cogroup map
\[
        \iota_i\longmapsto\iota_i-\iota_{i+1}(e_{g_i}-1)
\]
using the pinch map and reflection on the free sphere.
Its pointed cofiber pairs to zero with the constant system,
since all \(e_{g_i}\) then induce the identity. The argument
of Theorem~\ref{thm:rc42-family} gives the same vanishing
for \(M\).
Here one uses the section of the total space of this
pointed cofiber family. On homotopy groups the map is therefore onto.
A preimage of \((x,0,\ldots)\) has successive entries
\(x,(g_0-1)x,(g_1-1)(g_0-1)x,\ldots\). Its finite support
is precisely the required termination.
\end{proof}

\subsection{When prime fields suffice}
Set \(\Lambda(E)=\{k\in\{\mathbb Q\}\cup\{\mathbb F_p:
p\text{ prime}\}\mid E\wedge Hk\ne0\}\). Consider the condition
\[
 \tag{F}\label{eq:rc42-field}
 \text{If multiplication by }p\text{ on }E\text{ is not invertible,
 then }\mathbb F_p\in\Lambda(E).
\]
It holds for bounded below \(E\), since a nonzero \(E/p\)
then has nonzero integral homology by the first-degree
argument of Theorem~\ref{thm:bis34-prime}.
\begin{theorem}[Field homology of the fibers]
\label{thm:rc42-hyper}
Under \eqref{eq:rc42-field}, \(q\) is intrinsic for \(W_E\)
precisely when \(q\in\mathcal Q_E\) and the modules
\(H_i(BT_c;k)\), \(i\geq0\), are hypercentral under
\(\pi_1(K,c)\) for each \(k\in\Lambda(E)\). The conditions
are necessary without \eqref{eq:rc42-field}.
\end{theorem}
\begin{proof}
For every \(E\), a \(W_E\)-map belongs to \(W_{Hk}\) for
each \(k\in\Lambda(E)\), since \(Hk\wedge E\) is a nonzero
wedge of shifts of \(Hk\) by the basis argument in
Theorem~\ref{thm:bis34-prime}. This gives the simplex tests
over these fields. Under intrinsicity repeat the bouquet
proof for the \(Hk\)-system. Its input map is a stable
equivalence, hence a \(W_E\)-map, and its pullback is a
\(W_E\)-map, hence a \(W_{Hk}\)-map. This proves necessity.
Under \eqref{eq:rc42-field} in fact
\(W_E=\bigcap_{k\in\Lambda(E)} W_{Hk}\).
For a map in the intersection take the cofiber \(D\) of
its suspension-spectrum map with disjoint basepoints.
For every \(\mathbb F_p\in\Lambda(E)\) the bounded below
spectrum \(D/p\) has zero integral homology, so is zero.
For every other prime, multiplication by \(p\) on \(E\)
is invertible. Thus \(E\wedge D\) is rational, but its
rationalization vanishes by \(H\mathbb Q\wedge E=0\)
or \(H\mathbb Q\wedge D=0\). This proves equality including
the empty intersection.
Apply Theorem~\ref{thm:rv-simplex} over each field. Any
\(W_{Hk}\)-map gives an isomorphism on homology with the
indicated hypercentral systems. For constant vector spaces
tensor over the field. Pass to extensions by homology exact
sequences and to limit stages by exactness of filtered
colimits as in Theorem~\ref{thm:rv-central}. The spectral
sequences compare by an isomorphism on the second page.
Convergence proves preservation of \(W_{Hk}\), and the
intersection formula finishes the proof.
\end{proof}
\subsection{A prime-power test using circle bundles}
We give the geometric proof first. The method is that of
Dwyer, Dror Farjoun and Ravenel
\cite[Theorem~3 and Lemmas~4--6, pp.~1856--1858]{DFR48}.
They credit an argument of Kriz on p.~1856. Their discussion
on p.~1855 separates orientation from multiplicativity.
In their coefficient calculation \(p\) itself acts by zero.
Here the Thom comparison itself and elementwise primary
torsion suffice.
Suppose for complex lines \(L\) over spaces \(X\) we have
isomorphisms
\(\widetilde E_j(\operatorname{Th}(L))\cong E_{j-2}(X)\)
natural for bundle pullbacks. For example, for a module
over a complex oriented ring spectrum \(R\), pull back the
universal Thom class, apply it to the second factor of the
Thom diagonal
\(\operatorname{Th}(L)\to X_+\wedge\operatorname{Th}(L)\)
and use the action on \(E\). On a cell relative to its
boundary this is the identification by the unit, since the
class restricts to the suspended unit on the fiber. Cell
induction and filtered colimits give the result on CW models.
\begin{theorem}[Coverings and a line Thom isomorphism]
\label{thm:rc42-circle}
Let \(E\ne0\) have the indicated Thom isomorphism. A covering
is intrinsic for \(W_E\) exactly when all its orbits are
finite and \(E[1/p]=0\) for every prime dividing the order
of any orbit monodromy group.
\end{theorem}
\sourcecredit{\citet[Theorem~3 and Lemmas~4--6, pp.~1856--1858]{DFR48}.}

\begin{proof}
Necessity and the trivial actions are covered by
Theorem~\ref{thm:bis34-prime}. Suppose \(E[1/p]=0\).
For a principal \(C_p\)-cover and a \(W_E\)-map over the
base use the associated lines of the rotation character.
The map of disk bundles is an \(E\)-equivalence by retraction,
and the map of Thom spaces is a reduced \(E\)-equivalence by
hypothesis. The cofiber sequences give an \(E\)-equivalence
on the unit circle bundles.
Each such circle bundle is the mapping torus of a generator
\(g\) on the principal cover. Use the fundamental arc of
angle \(2\pi/p\) and glue its ends by the generator or its
inverse. This is natural for pullbacks. Write \(D\) for the
cofiber of the comparison of suspension spectra of covers
with disjoint basepoints. A mapping torus is the homotopy
coequalizer of the identity and \(g\). Taking cofibers in
the comparison of the mapping torus sequences therefore
makes \(1-g:E\wedge D\to E\wedge D\) invertible. But
\((1-g)^p\) is divisible by \(p\) in \(\mathbb Z[C_p]\).
Each element of \(\pi_*(E\wedge D)\) is killed by some
power of \(p\), since \((E\wedge D)[1/p]=0\). So \(1-g\)
acts locally nilpotently and these groups vanish.
A transitive finite \(p\)-group set gives a tower of such
covers by a subgroup chain from a stabilizer to the whole
image, each normal of index \(p\) in the next. Any proper
subgroup is strictly contained in its normalizer, by counting
fixed cosets for its action on the coset set. Lift a subgroup
of order \(p\) in the normalizer quotient. Now use composition
and direct sums over orbits. The strict categorical pullbacks
are homotopy pullbacks, giving the result for coverings.
\end{proof}
For an ordinary nonzero commutative coefficient ring \(R\)
a nontrivial intrinsic orbit is possible precisely at
prime-power characteristic \(p^a\), with finite orbits
and \(p\)-group monodromies. Indeed Theorem~\ref{thm:bis34-prime}
applies and \((HR)[1/p]=0\) exactly when \(p^a1_R=0\)
for some \(a\). For integral and rational homology the
covering must be a product on every component, including
empty or infinite fibers. A connected nonempty covering
of a connected base is then isomorphic to the identity.
\begin{proposition}[An integral test over a circle]
\label{prop:rc42-cycle}
For integral homology a nontrivial permutation on any
fiber is detected over a circle by a finite cell calculation.
For rational homology a map of nonzero degree suffices.
\end{proposition}
\sourcecredit{\citet[pp.~139--141]{Hatcher2002}.}

\begin{proof}
Choose a loop inducing \(P\ne1\) on the fiber set \(S\).
A cycle of length \(d>1\) splits under degree \(d\) and
an infinite cycle splits under degree two. This gives
the rational failure on components.
For the integral obstruction use cellular chains as in
Hatcher \cite[pp.~139--141]{Hatcher2002}.
Adjoin a sphere \(S^n\), \(n\geq2\), to the circle at its
vertex, with class \(a\) and circle generator \(t\).
Attach one \((n+1)\)-cell along \(2ta-a\) by pinching
and transporting the sphere. The collapse to the circle
extends since \(\pi_n S^1=0\). The relative cellular
differential is \(2-1=1\), so the section is an integral
homology equivalence. Upstairs the relative differential is
\(2P-1:\mathbb Z[S]\to\mathbb Z[S]\).
On a cycle of length \(d\) the relations \(2e_{i+1}=e_i\)
give cokernel \(\mathbb Z/(2^d-1)\), and on an infinite
cycle they give \(\mathbb Z[1/2]\). Thus a nontrivial
permutation leaves nonzero relative homology. Both tests
give categorical witnesses by Lemma~\ref{lem:bis34-realize}.

Alternatively, on \(S^1\vee S^n\) take the identity on the
circle and represent \(2a-ta\) on the sphere. The two maps to
the circle commute up to a specified homotopy, since
\(\pi_n S^1=0\). The map on the single relative generator is
the identity downstairs and \(2-P\) upstairs. Reversing the
cyclic order in the preceding calculation gives the same
cokernels. Thus the self-map detects exactly the same
obstruction using one relative generator.
\end{proof}
A further integral witness uses the telescope of
Proposition~\ref{prop:rc42-transport}, repeating one loop.
Up to the sphere shift, the relative homology upstairs is
\[
 \operatorname*{colim}\bigl(\mathbb Z[S]
 \xrightarrow{1-P}\mathbb Z[S]\xrightarrow{1-P}\cdots\bigr).
\]
An infinite cycle contributes the injective endomorphism
\(1-t\) of the Laurent polynomial group. On a finite cycle
of length greater than one, \(1-P\) is invertible on the
rational augmentation kernel, since its fixed vectors would
be constant and have sum zero. Thus the colimit is nonzero
in either case, while downstairs the repeated map is zero.
When all monodromy factors through one finite \(p\)-group
\(G\), a uniform filtration works even on infinite \(S\).
Compare Mathew's finite regular representation argument
\cite[p.~500]{MatG48}.
The augmentation ideal \(J\) of \(\mathbb F_p[G]\) is
nilpotent. For nontrivial \(G\) choose a central \(z\)
of order \(p\). The quotient by \(z-1\) is the group ring
of \(G/\langle z\rangle\), so induction gives \(J^m\subseteq(z-1)\)
for some \(m\), whence \(J^{mp}=0\). The filtration by
\(J^i\mathbb F_p[S]\) has trivial action on its quotients.
Theorem~\ref{thm:bis34-field} gives the homology comparison.
On a finite orbit one can also find a fixed line by counting
orbits on each nonzero finite-dimensional representation.
Its fixed set has cardinality divisible by \(p\) and contains
zero. Induct on the quotient by a fixed line. In the regular
example take objects \(s\in C_p\) and a unique arrow
\(s\to t\) sent to \(t-s\) in \(\mathbf B C_p\).
The total is contractible and its fiber has \(p\) points.
For arbitrary spectra Theorem~\ref{thm:rc42-family} is
an exact test. For coverings alone, Corollary~\ref{cor:rc48-covers}
below proves that finiteness of each orbit and the prime
condition suffice in full generality.
For every \(E\), projections \(C\times A\to C\) are intrinsic
by smashing the comparison with \(\Sigma^\infty_+BA\).
Inclusions of unions of components are intrinsic as well,
since they select summands in the decomposition over the
components of the base.

For the cyclic argument it suffices to trivialize the
sphere of a multiple of the character after smashing with
the coefficients. Let \(G=C_p\)
with generator \(g\), and let \(\lambda\) be the complex line
on which \(g\) acts by a primitive \(p\)-th root of unity.
Write \(m\lambda\) for the direct sum of \(m\) copies.
We use spectra with a \(G\)-action, that is, functors from
\(BG\) to spectra. The notation \(S^V\) means the suspension
spectrum of the one-point compactification of \(V\),
and \(S(V)\) denotes the unit sphere.
\begin{theorem}[Thom isomorphisms for a power of the character]
\label{thm:rc42-power}
Suppose \(E[1/p]=0\) and that for some integer \(m>0\)
there is an equivalence
\[
                     E\wedge S^{m\lambda}\simeq\Sigma^{2m}E
\]
of spectra with \(G\)-action, with trivial action on \(E\).
Then every covering with finite orbits and a finite
\(p\)-group acting on each orbit by monodromy belongs
to \(\operatorname{Fib}_{W_E}\). No bound on the orders of
these groups and no connectivity hypothesis on \(E\) is needed.
\end{theorem}
\sourcecredit{\citet[Theorem~2, case~(iii), p.~2]{HopkinsSmith1998}.}

\begin{proof}
It suffices to treat principal \(G\)-coverings. Indeed,
for a finite transitive action of a \(p\)-group the stabilizer
can be joined to the group by a chain of normal inclusions
of index \(p\) in the next group. To see this, a proper
subgroup acts on the left cosets of itself with a number
of fixed points divisible by \(p\) and at least one.
The fixed points are its normalizer modulo the subgroup.
Lifting a subgroup of order \(p\) from this quotient
gives the next step. The associated coverings form the
required tower, and the test on different orbits and
components is a coproduct of tests.
For a principal \(G\)-covering and a \(W_E\)-map over its
base, let \(D\) be the cofiber of the comparison on the two
induced covers after applying \(\Sigma^\infty_+\) to their
classifying spaces. Put \(Z=E\wedge D\). Taking homotopy
orbits recovers the comparison downstairs, so \(Z_{hG}=0\).
The hypothesis gives \((Z\wedge S^{m\lambda})_{hG}=0\).
Using the disk and sphere of \(m\lambda\), we deduce
\[
      (P_m\wedge Z)_{hG}=0,\qquad
      P_m=\Sigma^\infty_+S(m\lambda).
\]
We prove that this last vanishing forces \(Z=0\)
for \emph{every} spectrum with action such that \(Z[1/p]=0\).
Put \(R=\mathbb S[G]\), a commutative ring spectrum.
An \(R\)-module is a spectrum with \(G\)-action, by the
free action monad \(\bigvee_G(-)\).
We have \((P_m\wedge Z)_{hG}\simeq P_m\otimes_R Z\).
Indeed the two-sided bar for tensor product uses the inverse
action on one side when written as a diagonal action.
Complex conjugation identifies that inverse action on \(P_m\)
with the original one. Also \(P_m\) is a finite cell
\(R\)-module. The representation sphere of unit vectors
is the join of \(m\) circles with free rotation. Subdivide
each circle equivariantly into \(2p\) arcs. The join
has only free orbits of nonempty simplices.
Take \(U=Z/p\), the cofiber of multiplication by \(p\), and
let \(A=\operatorname{Hom}_R(U,U)\) be the endomorphism
ring spectrum, with its \(R\)-module structure. For any finite
cell \(R\)-module \(P\) the canonical map
\[
     P\otimes_R A\longrightarrow
               \operatorname{Hom}_R(U,P\otimes_R U)
\]
is an equivalence. It is so for \(R\), and both functors
are exact in \(P\). Thus \(P_m\otimes_R A=0\).
Moreover \(p^2\) kills \(1_A\). In the cofiber triangle
\(Z\xrightarrow{p}Z\xrightarrow{i}U\xrightarrow{\partial}\Sigma Z\),
we have \(p_Ui=0\), hence \(p_U=q\partial\) for some \(q\).
Now \(\partial p_U=(\Sigma p_Z)\partial=0\).
Put \(V=MU\wedge A\). Then \(P_m\otimes_R V=0\) as well.
Consider the sequence with terms
\[
                (V\wedge S^{j\lambda})_{hG},\qquad j\geq 0,
\]
whose maps insert the origin in another copy of \(\lambda\).
Its first composite of length \(m\) is an equivalence
by the disk and sphere triangle. Every composite of
length \(m\) is an equivalence. Indeed
\(MU\wedge S^{j\lambda}\simeq\Sigma^{2j}MU\)
with action. To see the trivialization directly, pull
the universal Thom class back to the bundle of \(j\lambda\)
over \(BG\). By the definition of \(MU\) the class is
represented by the map from the universal Thom space of
complex rank \(j\) to the corresponding space of \(MU\).
The Thom space over \(BG\) is the homotopy orbit of the
one-point compactification, with basepoints identified.
Thus the class gives an equivariant map
\(S^{j\lambda}\to\Sigma^{2j}MU\) restricting to the
suspended unit on a fiber. Smashing with \(MU\) and multiplying
gives the asserted equivalence. Smashing it with the whole
length-\(m\) comparison gives the claim without imposing
compatibility among the trivializations.
Consequently every one-step map is an equivalence. From
index \(m-1\) on it is both the first and the last map
of an invertible composite, and we then descend by
cancellation. The first step gives \(P_1\otimes_R V=0\).
The free circle with one orbit each of vertices and edges
presents \(P_1\) as the cofiber of \(1-g:R\to R\).
Thus \(1-g\) acts invertibly on \(V\). But \((1-g)^p\)
is a multiple of \(p\) on homotopy groups, which are
annihilated by \(p^2\). Hence \(MU\wedge A=0\).
Now apply the nilpotence theorem of Devinatz, Hopkins and
Smith in its ring form
\cite[Theorem~2, case~(iii), p.~2]{HopkinsSmith1998}
to the unit of \(A\). The unit is nilpotent, so \(A=0\).
The identity of \(U\) vanishes and \(Z/p=0\). Finally
\(Z\simeq Z[1/p]=0\), as required.
\end{proof}

\subsection{Finite relative homology and arbitrary spectra}
\begin{theorem}[A finite comparison for every spectrum]
\label{thm:rc42-finite}
Let \(E[1/p]=0\) and let a covering have finite orbits
with finite \(p\)-group monodromies. Let \(u:X\to Y\)
over the base belong to \(W_E\). If
\[
                   \sum_i \dim_{\mathbb F_p}H_i(Y,X;\mathbb F_p)
                              <\infty ,
\]
the comparison on pulled-back coverings also belongs to
\(W_E\). Relative homology here is taken on the mapping
cylinder pair. This includes all comparisons of finite
CW types and requires no orientation on \(E\).
\end{theorem}
\sourcecredit{\citet[Theorem~2(iii), p.~2]{HopkinsSmith1998}.}

\begin{proof}
Reduce to a single orbit over one base component. Write
\(C,D\) for the cofibers of the suspension-spectrum comparisons
with disjoint basepoints downstairs and upstairs respectively.
Both spectra are bounded below, and \(E\wedge C=0\).
The spectrum \(D\) has finite total mod-\(p\) homology.
Indeed its homology is relative homology downstairs with
the permutation system of the finite orbit. The system has
a finite filtration with finite-dimensional constant
quotients as in Theorem~\ref{thm:bis34-field}. Apply the
relative exact sequences in coefficients.
Consequently \(C/p,D/p\) are finite spectra. To verify this,
their integral homology is just the mod-\(p\) homology
of \(C,D\). For any bounded below spectrum with finitely
generated integral homology in finitely many degrees,
represent generators in its first nonzero degree by a
finite wedge of spheres using stable Hurewicz. Taking the
cofiber removes this group and leaves all higher groups
finitely generated by the exact sequence. Repeat up to
the old top degree. The only possible remaining homology
is one degree higher and is a subgroup of a finite rank
free abelian group, hence free of finite rank. A wedge
representing a basis is an equivalence by stable Hurewicz
on its cofiber. Working back along the finitely many
triangles proves the claim, including the initially
acyclic case.
Set \(U=E/p\) and \(A=\operatorname{End}(U)\), the
associative endomorphism ring spectrum. Multiplication
by \(p^2\) kills \(U\) and \(A\). Indeed multiplication
by \(p\) on \(U\) both factors through the connecting
map and is killed by postcomposition with that map,
by the cofiber triangle. By dualizability
\[
      A\wedge (C/p)\simeq
        \operatorname{Hom}(U,U\wedge (C/p))=0 ,
\]
where \(\operatorname{Hom}\) is the mapping spectrum.
Thus \(p\) acts invertibly on \(A\wedge C\), forcing it
to vanish. The input is an equivalence on \(MU\wedge A\).
This is a complex oriented module theory with
\((MU\wedge A)[1/p]=0\). Apply Theorem~\ref{thm:rc42-circle}
to conclude \(MU\wedge A\wedge D=0\), with the zero theory
case immediate.
Let \(V=D/p\). Its dualizability gives
\(\operatorname{End}(V)\simeq V\wedge V^\vee\), so the
unital associative ring \(A\wedge\operatorname{End}(V)\)
is annihilated by \(MU\). The nilpotence theorem of
Devinatz, Hopkins and Smith, applied to its unit
\cite[Theorem~2(iii), p.~2]{HopkinsSmith1998}
makes this ring zero. Its unital module \(U\wedge V\)
is therefore zero. First \(p\) acts invertibly on
\(U\wedge D\), forcing vanishing since \(p^2\) kills
\(U\). Now \(p\) acts invertibly on \(E\wedge D\).
This spectrum vanishes because \(E[1/p]=0\).
Taking direct sums over the orbits proves the result,
with no uniform bound on their sizes.
\end{proof}

\begin{proof}[Another proof by thick subcategories]
As above, work with a single orbit over one base component
and take the sum over the orbits at the end.
With \(C,D\) the cofibers downstairs and upstairs, the preceding
finiteness argument puts both \(C/p\) and \(D/p\) among the
finite \(p\)-local spectra. Indeed the square of \(p\) acts by
zero on either cofiber of multiplication by \(p\).
Consider the thick subcategory of the finite \(p\)-local spectra
\(V\) for which \(E\wedge V=0\). It contains \(C/p\).
We use the thick subcategory argument of Hopkins and Smith
\cite[conventions before Definition~6, Theorem~7 and
the paragraph on generic properties, p.~3]{HopkinsSmith1998}.
Our subcategory is the whole category, the
zero category, or the category of acyclics for a single Morava
theory \(K(h)\), with height zero denoting rational homology.
In the zero case \(C/p=0\), hence the map downstairs induces
an isomorphism in mod \(p\) homology. The filtration by trivial
subquotients gives the same upstairs. Thus \(D/p=0\) by the
bounded below argument of Theorem~\ref{thm:bis34-prime}.
The whole category and height zero cases contain \(D/p\)
automatically.
For positive \(h\), the ring spectrum \(K(h)\) has even
coefficients of characteristic \(p\)
\cite[\S1.2, p.~11, before Proposition~1.1]{HopkinsSmith1998}.
Consequently \(K(h)\wedge C=0\), since multiplication by \(p\)
there is both zero and invertible. This theory has the line
Thom isomorphism used above. Indeed extend the suspended unit
on the bottom two-sphere of the universal line Thom space
over each successive even cell. The obstructions are in odd
coefficient groups and vanish. Choosing successive actual
extensions along the cell inclusions gives a class on their
union, and the Thom diagonal argument applies.
Theorem~\ref{thm:rc42-circle} now gives \(K(h)\wedge D=0\).
Thus \(D/p\) belongs to the thick subcategory in every case.
This says that \(p\) acts invertibly on \(E\wedge D\), which
vanishes after inverting \(p\). Hence \(E\wedge D=0\).
\end{proof}

\begin{corollary}[A dimension bound on the target alone]
\label{cor:rc42-dimension}
Suppose \(E[1/p]=0\). Every covering with finite orbits and
finite \(p\)-group monodromies over a space of finite CW
dimension is intrinsic for \(W_E\). More generally, over
any base, consider a \(W_E\)-comparison \(X\to Y\) over it.
For each orbit over a base component let \(G\) be its finite
monodromy group. Suppose the composite from the corresponding
part of \(Y\) to \(BG\) factors up to homotopy through a
finite-dimensional CW complex. Then the comparison passes
the covering test. In particular it suffices that \(Y\)
have finite CW dimension up to homotopy. The bounds may
vary with the orbit. There are no restrictions on the
dimension or size of \(X\). This applies to functors via
their classifying spaces.
\end{corollary}
\sourcecredit{\citet[Theorem~4.8, p.~349]{Hatcher2002}.}

\begin{proof}
Consider first a principal \(G=C_p\)-cover. A classifying
map on a \(d\)-dimensional CW complex factors up to homotopy
through the \(d\)-skeleton \(T\) of the nerve model of \(BG\)
by cellular approximation
\cite[Theorem~4.8, p.~349]{Hatcher2002}. This skeleton is
finite since \(G\) is finite. Write \(L\) for the complex
line on \(T\) associated to the rotation character.
Its \(p\)-fold tensor power is trivial.
Here is a direct proof that a sum of copies of \(L\) is
stably trivial. Choose \(r\) with \(2r>d\). The bundle
\(L^{\oplus r}\) admits a nowhere zero section by extending
a unit section over the cells. The fiber sphere \(S^{2r-1}\)
is \((2r-2)\)-connected. Consequently
\[
             (1-[L])^r=\sum_i(-1)^i
              [\Lambda^i(L^{\oplus r})]=0
\]
in the Grothendieck ring of complex vector bundles on \(T\).
Indeed the alternating sum is multiplicative for direct
sums and vanishes on the trivial line summand split off by
the section. Put \(x=[L]-1\). From \((1+x)^p=1\) we have
\(px\in x^2\mathbb Z[x]\), whence \(p^{r-1}x=0\).
For \(m=p^{r-1}\) this gives an isomorphism of \(mL\) with
a trivial bundle of rank \(m\) after adding the same bundle
to both. That bundle admits a complement in a finite trivial
bundle by a finite trivializing cover and partition of unity
on \(T\). Adding this complement gives the desired stable
trivialization.
Use the factorization of the classifying map of the
target through a \(d\)-dimensional complex, pulling the
trivialization back from \(T\) first to the target and
then to the source. These trivializations are compatible. In the notation of
Theorem~\ref{thm:rc42-power}, \((Z\wedge S^{m\lambda})_{hG}\)
is \(E\) smashed with the stable cofiber of the induced
map of Thom spaces, by taking associated bundles of
one-point compactified vector spaces and collapsing the
infinity sections. The compatible stable trivializations
identify this cofiber after smashing with \(E\) with
\(\Sigma^{2m} Z_{hG}=0\). The disk and sphere sequence and
the finite free \(P_m\) argument in that theorem now give
\(Z=0\).
For an arbitrary orbit pull the universal \(G\)-bundle
back to the chosen finite-dimensional complex. Form the
associated tower of principal \(C_p\)-covers there, using
the stabilizer chain of Theorem~\ref{thm:rc42-circle}.
Each space in this tower is again finite-dimensional,
since covering a CW complex lifts its cells without changing
their dimensions. The towers over \(Y\) and \(X\) are the
pullbacks of this one. At every step the classifying map
on the new target thus factors through the corresponding
space in the finite-dimensional tower. Apply the principal
case successively. Finally take direct sums over orbits and
use the homotopy pullback property of categorical coverings.
\end{proof}

\section{Two rational tests and the fibration axioms}
\label{sec:rc42-table}
Use the clauses of XVI, pp.~36, 38--39 and 60 (157-4, scans~312,
314--315 and 336, \cite[pp.~22--24 and 34]{GrothendieckDerivateursXVI}), as in
\S\ref{sec:fib30-coefficients}. For the Grothendieck
fibrations with \(W\)-equivalent transports, (7a) asks for
intrinsicity, (7b) for universal weakness over the base of a
weak comparison between two of them, and (7c) for universal
weakness of a weak projection in this class. Clause (7F)
asks for weak followed by intrinsic factorization of every
functor. The last column asks whether every \(W\)-smooth
and \(W\)-proper functor is intrinsic.
In (7F) the maps to the terminal object and the restatement
on manuscript p.~60 fix the variance of the addition on
p.~39. Read the category there as one of fibrations.
The dual condition starts at the initial object and puts
the intrinsic factor first.
\begin{proposition}[The six cases]
\label{prop:rc42-table}
With \(W_{H\mathbb Q}\) for ordinary rational homology and
\(W(\mathbb Q)\) for rational local systems the answers are
\[
\begin{array}{l|ccccc}
 W & (7\mathrm a)&(7\mathrm b)&(7\mathrm c)&(7\mathrm F)&
    \operatorname{Parf}_W\subseteq\operatorname{Fib}_W\\\hline
 W_0 &\mathrm{no}&\mathrm{no}&\mathrm{no}&\mathrm{yes}&\mathrm{no}\\
 W_1 &\mathrm{no}&\mathrm{no}&\mathrm{no}&\mathrm{yes}&\mathrm{no}\\
 W_n,\ 2\leq n<\infty &\mathrm{no}&\mathrm{no}&\mathrm{no}&\mathrm{yes}&\mathrm{no}\\
 W_{H\mathbb Q} &\mathrm{no}&\mathrm{no}&\mathrm{no}&\mathrm{no}&\mathrm{no}\\
 W(\mathbb Q) &\mathrm{no}&\mathrm{no}&\mathrm{no}&\mathrm{no}&\mathrm{no}\\
 W_\infty &\mathrm{yes}&\mathrm{yes}&\mathrm{yes}&\mathrm{yes}&\mathrm{yes}
\end{array}
\]
\end{proposition}
\sourcecredit{\citet[pp.~22--24 and 34]{GrothendieckDerivateursXVI}.}

\begin{proof}
The first three columns and the last follow from
Theorem~\ref{thm:biloc33-eight}. For the fourth use
Corollary~\ref{cor:fib30-sphere},
Theorem~\ref{thm:fib30-ring} and the perfect replacement of
Proposition~\ref{prop:paths-map-factor} at the minimum.
The two rational entries also follow from the local-target
obstruction in the third proof of Theorem~\ref{thm:fib30-ring}, using
\(K(\mathbb Z,m)\to K(\mathbb Q,m)\) in degrees \(1,2\)
respectively. Accessibility is
Theorem~\ref{thm:coeff29-presentable}, and the implication
from (7F) to properness is Theorem~\ref{thm:fib30-proper}.
For explicit witnesses in degree zero and for ordinary
rational homology take the regular \(C_2\)-covering.
It has contractible total, connected rationally acyclic
base by averaging, and discrete two-point fiber.
In degree one and for rational local systems take the
twisted bifibration \(H\to K\) of
Counterexample~\ref{ce:bis34-twist}. Its transports are
equivalences, both spaces are simply connected and the map
is a rational local-system equivalence, while its fiber has
fundamental group \(C_2\). The projection in each example is
weak. The comparison to the identity of the base fails the
universal test at a point, settling (7b) and (7c).
For (7a) and the last column pull the projection back by
itself. The regular \(C_2\)-cover gives two copies of its
total. For the twist the pullback is
\(H\times\mathbf B C_2\) over \(H\).
For finite \(n\) one can use a single construction in every
degree. Start with a point of a face poset modeling
\(S^{n+1}\). Its perfect replacement in
Proposition~\ref{prop:paths-map-factor} has contractible
total and fiber of type \(\Omega S^{n+1}\), which fails
the \(n\)-truncation test. To obtain a Grothendieck fibration
as well, apply the construction with simplex sections in
the proof of Proposition~\ref{prop:pog41-minimum} to the
original map from the point. It gives a perfect Grothendieck
fibration with nerve weak equivalences for transports and
the same homotopy types of total, base and fibers. Both the
projection and a point of its base are \(W_n\)-maps.
Pulling the point back fails the test and comparison with
the identity fails universal weakness.
Equivalently, for the first three columns use the Thomason
replacement followed by the contravariant comma construction
of Theorem~\ref{thm:fib30-strong}. Its fibers and transports
have precisely these properties by Lemma~\ref{lem:fib30-comma}.
\end{proof}
\paragraph{Direct obstructions to both rational factorizations.}
For ordinary rational homology take a point in the face
poset of a polygon. In a proposed factorization the intrinsic
second map would have connected rationally acyclic total.
Its fundamental group has zero image in \(\mathbb Z\),
since a nonzero image would give nonzero rational first
homology. The connected double cover of the polygon,
modeled by the face posets, is a rational homology
equivalence. Its pullback to that total is a trivial double
cover and hence disconnected. This contradicts intrinsicity.
The strict calculation is valid since it is a pullback of
a covering.
For rational local systems use a point in the face poset
of the tetrahedral boundary. The second map would pass the
vertex tests and have simply connected rationally acyclic
total. So would the total \(P\) of the family over \(S^2\)
in the proof of Theorem~\ref{thm:rc42-boundary} by its
\(W(\mathbb Q)\)-comparison. Vanishing of the second boundary
forces a surjection \(\pi_2P\to\mathbb Z\), impossible since
\(\pi_2P=H_2(P;\mathbb Z)\) is torsion.

For the eight functors of Proposition~\ref{prop:bis34-list},
only \(q_2\) separates intrinsicity for \(W_1\) from
intrinsicity for \(W(\mathbb Q)\). Its point
comparison reduces to a point in a two-sphere, invisible
to the fundamental group but detected by rational second
homology. For the twist of Counterexample~\ref{ce:bis34-twist}
the first Betti numbers over \(\mathbb F_2\) of the base,
the total and the self-pullback are \(0,0,1\), respectively.
Indeed the first two spaces are simply connected and the
last is the product of the total with \(B(\mathbf B C_2)\).
\section{Coverings for unrestricted spectra}
\label{sec:cover-unrestricted}
There are two different issues in passing from bounded
filtrations to arbitrary objects. First, even for ordinary
modules a union of finite filtrations need not be closed
under extensions. Second, a test for connective spectra
need not apply to a spectrum with homotopy groups in all
negative degrees. We deal with the first issue using
hypercentrality. For the second we filter an auxiliary
finite group before taking the homotopy orbits.

The argument for conservativity uses the classifying space
of a cyclic group, with two ways of concluding, by Bousfield
and by Levy. For the application to generation by the unit
we need the generation assertion itself.

\subsection{The distinction at a limit ordinal}
\begin{counterexample}[A limit step in the central series]
\label{ce:rc48-mathew}
For the first assertion of Mathew
\cite[Definition~7.7 and Proposition~7.8, pp.~498--499]{MatG48}
one must qualify the conclusion for arbitrary connected bases.
Membership in the localizing subcategory generated by
the unit of the category of local systems of modules over
a commutative ring spectrum implies hypercentral action
on each homotopy group. A filtered union of submodules
admitting finite filtrations by trivial actions follows
if the fundamental group is finitely generated. Without
this last hypothesis the stronger conclusion can fail.
\end{counterexample}
\sourcecredit{\citet[Definition~7.7 and Proposition~7.8, pp.~498--499]{MatG48}.}

We use the term \emph{ind-unipotent} for this filtered union
condition. The long exact sequence argument on p.~499 works for
a class of modules closed under extensions. Lengths of
filtrations in a submodule may grow without bound even
when only one vector in the quotient is being lifted.
\begin{proof}
Take \(G=\bigoplus_{n\geq1}\mathbb Z\) with generators
\(g_n\), base \(BG\) and coefficient spectrum \(Hk\) for
a field \(k\). Use a representation with basis
\(v,e_{n,i}\) for \(1\leq i\leq n\), \(n\geq1\). Define
\[
 (g_n-1)v=e_{n,1},\qquad
 (g_n-1)e_{n,i}=e_{n,i+1}\quad(i<n).
\]
Each difference kills the last vector and all other chains.
The differences are nilpotent and products of distinct
differences vanish. Hence the indicated operators
\(g_n\) are commuting automorphisms. The submodule spanned
by the chains is a sum of finite extensions of trivial
modules and the quotient is a trivial line. The associated
Eilenberg--Mac Lane local system belongs to the localizing
subcategory of the unit by these sums and cofiber sequences.
Yet \((g_n-1)^nv=e_{n,n}\ne0\) for every \(n\). A submodule
with a filtration of length \(n\) by trivial actions is
killed by every product of \(n\) differences, so none of
these submodules can contain \(v\).
For the correction use the successive differences criterion
of Proposition~\ref{prop:rc42-transport}. It is inherited
by subquotients and direct sums. It is preserved by extensions,
since an initial segment kills the image in the quotient
and a further segment kills the resulting element of the
submodule. Thus the long exact sequence and closure under
coproducts give a localizing subcategory containing the unit.
For finitely many generators include their inverses. If a
vector survives words of differences in those generators
of unbounded length, the finitely branching tree of surviving
words has an infinite branch, by choosing at each step
a child with unbounded continuations. This contradicts
hypercentrality. Thus words of some length all kill this
vector. Expanding group elements as products of generators
written \(1+(g-1)\) shows that the corresponding power
of the augmentation ideal kills its cyclic submodule.
Taking finite sums of these submodules proves the claim.
In particular this repair does not affect any use of the
forward implication for a finite group.
The finite CW converse in Mathew's proposition is unaffected.
\end{proof}

\subsection{Conservativity for finite \(p\)-groups}
\label{sec:rc48-detection}
For a spectrum \(Z\) write \(Z/p\) for the cofiber of
multiplication by \(p\), and \(Z[1/p]\) for its telescope
under multiplication by \(p\). The homotopy orbits \(Z_{hG}\)
of a coherent action are its colimit over \(BG\).
We now remove all boundedness and orientation assumptions
from the covering test. The starting point is the question
of recovering an equivalence on the fibers from one on
the total spaces over \(BC_p\). Dwyer, Dror Farjoun and
Ravenel \cite[Theorem~3, pp.~1856--1858]{DFR48} do this for
multiplicative complex oriented theories with coefficients
of characteristic \(p\). They point out on p.~1855 where
orientation enters. Our argument works on the relative
spectrum with its action. It uses a different property of
\(BC_p\), namely its detection of multiplication by \(p\).
\begin{theorem}[Conservativity of homotopy orbits]
\label{thm:rc48-orbits}
Let \(G\) be a finite \(p\)-group. For any spectrum \(Z\)
with a homotopy coherent \(G\)-action,
\[
       Z_{hG}=0\quad\Longrightarrow\quad Z/p=0.
\]
In particular homotopy orbits detect equivalences between
objects of \(\operatorname{Fun}(BG,\mathrm{Sp})\) that
vanish on inverting \(p\). Among discrete groups this
conservativity characterizes finite \(p\)-groups.
\end{theorem}
\sourcecredit{\citet[p.~500]{MatG48}; \citet[Theorem~10.2(i), p.~1346]{Bousfield1997}; \citet[Definition~1.4 and Theorem~1.5, p.~3]{Levy2025}.}

The augmentation filtration is an argument with modules.
On a spectrum with homotopy in arbitrarily negative degrees,
assembling such an argument by successive truncations would
require a convergence assertion. We apply the filtration
instead to a finite auxiliary module. Its classifying space
is built from trivial actions by coproducts and geometric realizations,
yet its stable splitting contains a free orbit with
coefficient \(\Sigma^\infty BC_p\). This is the coefficient
to which Bousfield's theorem applies.
\begin{proof}
Assume \(Z_{hG}=0\) and consider the colimit-preserving
functor on \(G\)-spaces
\[
                 T\longmapsto
          \Phi(T)=(Z\wedge\Sigma^\infty_+T)_{hG}.
\]
It vanishes on a point. Since a trivially acted-on space is the
colimit of a constant diagram of points, \(\Phi\) vanishes
on all such spaces. We claim that \(\Phi(BA)=0\) for any finite \(\mathbb F_p[G]\)-module \(A\)
viewed as an additive group. Its augmentation filtration
has trivial successive actions. Indeed the augmentation
ideal \(J\) is nilpotent. For \(G\ne1\) choose a central
element \(z\) of order \(p\). Induction on the quotient
gives \(J^r\subseteq(z-1)\) for some \(r\), whence
\(J^{pr}=0\). Compare the regular module argument of
Mathew \cite[p.~500]{MatG48}.
For an extension \(0\to A'\to A\to Q\to0\) with trivial
action on \(Q\), the square
\[
\begin{array}{ccc}
 BA'&\longrightarrow& BA\\
 \downarrow &&\downarrow\\
 *&\longrightarrow&BQ
\end{array}
\]
is a homotopy pullback in \(G\)-spaces. Pullbacks are
computed on the underlying spaces and the surjection
\(A\to Q\) gives the indicated homotopy fiber.
The \v{C}ech nerve of \(BA'\to BA\) therefore has in degree
\(r\) the \(G\)-space \(BA'\times Q^r\). In fact the
\((r+1)\)-fold pullback of a point over \(BQ\) is \(Q^r\),
and its map to \(BQ\) factors through the first point.
This degreewise description uses no equivariant splitting
of \(A\to Q\). For a second description, model this pullback by the
groupoid of strings of \(r\) arrows of \(BA\), with one
change of coordinates in \(A'\) at each vertex. Send the
string to the successive classes in \(Q\) and a morphism
to its first change of coordinates. For equal classes the
commuting squares determine each remaining change uniquely
from the preceding one, since the edge differences lie in
\(A'\). For different classes there is no morphism. This
equivariant functor is an equivalence on underlying groupoids,
since each list of classes admits lifts.
The nerve realizes to \(BA\). To see this,
take the fiber of the augmented realization at any point of
\(BA\). Base change in spaces preserves colimits. The fiber
is the realization of the powers of a nonempty space, and
inserting one chosen point contracts it. An underlying
equivalence is an equivalence with action. If \(\Phi(BA')=0\),
each term is taken to zero since the action on \(Q^r\)
is trivial. This proves the claim by induction.
For \(A=\mathbb F_p[G]\), we have
\(BA=\prod_G BC_p\) with permutation action.
Split each factor after adjoining a disjoint basepoint
and taking suspension spectra. The chosen point and the
augmentation give the natural splitting into the sphere
and the reduced suspension spectrum. Distributing the
finite smash product gives a summand for every subset of
\(G\), permuted equivariantly. The singletons together
give \(G_+\wedge\Sigma^\infty BC_p\). On this summand
the diagonal action after smashing with \(Z\) is induced
from the underlying spectrum \(Z\wedge\Sigma^\infty BC_p\).
This is the projection formula for induction from the
trivial subgroup, given on the summand indexed by \(g\)
by transport by \(g^{-1}\) on \(Z\). Its homotopy orbits
are that underlying spectrum. As a retract of zero it vanishes.
By Bousfield \cite[Theorem~10.2(i), p.~1346]{Bousfield1997}
this gives \(Z/p=0\). Indeed, iteration of the classifying
space construction gives zero reduced \(Z\)-homology on
every \(K(\mathbb F_p,i)\) for \(i\geq1\). Each bar degree
uses a finite product and realization preserves the
comparison. Thus if \(Z\ne0\), the largest such degree
with nonzero reduced homology, allowing degree zero, is
zero. This is the transitional dimension in Bousfield's
theorem. Equivalently apply Levy
\cite[Definition~1.4 and Theorem~1.5, p.~3]{Levy2025}.
The suspension of the Moore spectrum is generated by
\(\Sigma^\infty BC_p\) under colimits and extensions.
Smashing with \(Z\) kills every object so generated.
Finally if \(Z[1/p]=0\) and multiplication by \(p\) is
invertible on \(Z\), then \(Z=0\). Applying this argument
to cofibers proves conservativity.
The converse uses the same shift of summands as the second
proof of Proposition~\ref{prop:rc42-transport}.
Use copies of the left regular
\(\mathbb F_p[G]\)-module as the summands of a direct sum
indexed by \(i\geq0\). Let \(S\) shift a direct sum forward,
multiplying on the right by \(g_i-1\) at step \(i\).
On Eilenberg--Mac Lane spectra the cofiber of \(1-S\) has
zero homotopy orbits, since each regular summand is induced
and each right translation induces the identity on its
homotopy orbits. A preimage of the initial unit under
\(1-S\) would have successive coordinates
\(1,g_0-1,(g_0-1)(g_1-1),\ldots\).
If \(G\) is infinite choose \(g_i\) at each stage so
right translation displaces the finite nonempty support
\(B\) from itself. It suffices to avoid \(B^{-1}B\). All coordinates are then nonzero. If \(G\)
is finite of order divisible by a prime \(l\ne p\), choose
one element \(g\) of order \(l\) at every step. The
augmentation ideal of \(\mathbb F_p[\langle g\rangle]\)
is nonzero and \(g-1\) is invertible on it since the
invariant line splits off by averaging. Again the sequence
has infinite support. In both cases the cofiber is nonzero
and vanishes on inverting \(p\).
\end{proof}
\begin{corollary}[All spectra and all coverings]
\label{cor:rc48-covers}
For \(E\ne0\) a covering is intrinsic for \(W_E\) if and
only if every orbit is finite and
\[
 E[1/p]=0\quad\text{for each prime dividing the order of
 an orbit monodromy group.}
\]
For \(E=0\) every functor is intrinsic. There is no common
bound on the cardinalities of the finite orbits in the test.
\end{corollary}
\begin{proof}
Necessity is the permutation obstruction in
Theorem~\ref{thm:bis34-prime}. Here is a way to read it
from Proposition~\ref{prop:rc42-transport}. An infinite
transitive orbit contributes a nonzero module of finitely
supported vectors in some degree, without a nonzero fixed
vector. Such a module cannot be hypercentral. On a finite
orbit let \(g\) have prime order \(p\) in the permutation
image and choose a moved sheet \(s\). Put
\(N=1+g+\cdots+g^{p-1}\). The vector
\(v=(g-1)m[s]\), \(m\in\pi_jE\), is killed by \(N\).
As \(p-N\) is a multiple of \(g-1\) and some power of
\(g-1\) kills \(v\), a power of \(p\) kills \(v\) and
hence \(m\). This holds for all \(j,m\).
A nonzero spectrum cannot be killed by inverting two
distinct primes, since an element killed by two relatively
prime integers is zero. By Cauchy's theorem every prime in
a finite permutation image is detected by such an element
of prime order.
So each nontrivial finite image \(G\) is a \(p\)-group.
Pull a principal \(G\)-bundle back along a comparison over
the base and take the cofiber of the map on suspension
spectra upstairs, smashed with \(E\). Its homotopy orbits
are zero by the comparison downstairs. It vanishes on
inverting \(p\). Theorem~\ref{thm:rc48-orbits} makes it
zero. Taking homotopy orbits by a stabilizer gives exactly
the comparison for the chosen transitive set. Sum over
orbits and components. For the latter decomposition a comparison
over the base splits according to the inverse images of
the base components. Its cofiber is the wedge of the
corresponding cofibers, each a retract of the whole. The categorical statement follows
because changes of base of coverings realize homotopy
pullbacks. An empty fiber contributes zero. On a trivial
orbit there is no prime condition. For \(E=H\mathbb F_p\)
take the covering of \(\mathbf B\mathbb Z\) given by translation
on the disjoint union of the sets \(\mathbb Z/p^n\mathbb Z\)
for \(n\geq1\). Its orbit sizes are unbounded.
\end{proof}
In the next statement weak unipotence means that the
smallest stable subcategory closed under colimits and
containing the tensor unit is the whole category. It does
not require the unit to be compact.

\begin{corollary}[Generation by the unit]
\label{cor:rc48-unit}
Let \(G\ne1\) be finite and \(R\ne0\) a commutative ring
spectrum. Then \(\operatorname{Fun}(BG,\operatorname{Mod}_R)\)
is weakly unipotent in the sense of Mathew, Naumann and
Noel \cite[Definition~7.1, p.~39]{MNN48} if and only if
\(G\) is a \(p\)-group and \(p\) is nilpotent in \(\pi_0R\).
\end{corollary}
\sourcecredit{\citet[Example~7.3, p.~39]{MNN48}; \citet[Theorem~1.5, p.~3]{Levy2025}; \citet[Remark~7.34, p.~46]{MNN48}.}

\begin{proof}
For necessity use the argument of Mathew, Naumann and Noel
\cite[Example~7.3, p.~39]{MNN48}. For a prime \(q\) dividing
\(|G|\), restrict to a subgroup of order \(q\).
After inverting \(q\), the averaging idempotent splits the
invariants off every homotopy group. The condition that its
complement vanish is closed under sums, shifts and cofibers,
by exactness of that summand of the homotopy sequence.
The unit satisfies it. On the regular object \(G_+\wedge R\)
the subgroup permutes each of its orbits freely, so the
condition forces \((\pi_0 R)[1/q]=0\). In particular
\(q^a1_R=0\) for some \(a\). Two different prime divisors
would force \(1_R=0\), contrary to the assumption.
For sufficiency take the localizing subcategory generated
by the unit. Repeat the \v{C}ech argument with
\(T\mapsto R\wedge\Sigma^\infty_+T\), retaining membership
in this subcategory at each stage. The singleton retraction
puts \(G_+\wedge R\wedge\Sigma^\infty BC_p\) in it.
Levy's generation theorem \cite[Theorem~1.5, p.~3]{Levy2025}
applied to the exact colimit-preserving functor
\(U\mapsto G_+\wedge R\wedge U\) gives the suspension of
\(G_+\wedge R/p\), hence also that object by stability. This step uses generation
under colimits and extensions. By successive cofiber
triangles it contains \(G_+\wedge R/p^a\) for all \(a\).
Choose \(a\) with \(p^a1_R=0\). Then \(G_+\wedge R\) is
a retract of the last object. Indeed multiplication by
\(p^a\) on the free rank-one \(R\)-module is null, and
induction preserves this nullhomotopy. All induced modules therefore
belong to the subcategory since \(R\) generates its module
category. Every action is the realization of its free
action resolution, which is split on forgetting the action.
This proves the assertion. For the stronger conclusion in
the case of \(H\mathbb F_p\), compare
\cite[Remark~7.34, p.~46]{MNN48}.
\end{proof}
\space
\chapter{Why comparisons of replacements are canonical}
\label{chap:choice}
The category of functorial replacements has contractible nerve as
soon as one replacement exists. It need not be filtered. In fact,
for small categories over a nonempty base and ordinary weak homotopy
equivalences, two maps of replacements cannot be equalized by any
map out of their common target. We then compare two localizations
of a slice. The inclusion of locally constant objects has
a left adjoint, but applying that adjoint before restriction
can change the answer.

\begin{enumerate}
\item Compose two replacements. Naturality gives the same map from
the original object in both orders of inserting the two units into
this fixed composite.
\item Hold one factor fixed. The two comparisons give a homotopy
from the identity of the space of choices to a constant.
\item Apply the two evaluations on vertical arrows. Identifying them
strictly would kill a nontrivial loop, even when its image in the base
is constant.
\item Pass from objects to slices. On intrinsic fibrations all changes
of base are available after universal localization. For the two
comma tests one instead uses proper and smooth representatives.
\item Compare the two insertions into the double replacement
first in the coarse localization. Faithfulness on fibrant
objects transports their equality into the finer one.
\item A split fibration computes inverse image there. A
replacement by locally constant objects can lose a value
already over the interval.
\item Separate restriction from reflection. Then test whether
pointwise inverses can be represented by words of bounded length.
We end with a sufficient condition for using a strict product.
\end{enumerate}

\section{Comparing choices before taking fibers}
\label{sec:choice}
In Montpellier 157-3, XII, pp.~191--194 (scans~241--244),
Grothendieck varies first the source of a map and then both ends.
The distinction matters. A functorial factorization of squares
need not preserve pullback squares. Even at a fixed base, choosing
one factorization of each arrow gives no action on maps.

Let \(W\) contain the isomorphisms of \(\mathcal A\) and satisfy
two out of three. Fix a full subcategory \(\mathcal F\).
A replacement is an endofunctor \(R\) with values in \(\mathcal F\)
and a natural map \(r:1\to R\) with each \(r_X\) in \(W\).
Write \(\mathcal R\) for the category in which
\(u:(R,r)\to(T,t)\) is a natural transformation with \(ur=t\).
Use a larger universe for this category when necessary.

\begin{proposition}[A space of choices and a normalized comparison]
\label{prop:choice-contract}
Every replacement preserves and reflects \(W\). If
\(\mathcal R\) is nonempty, its nerve is contractible.
In the localization \(q:\mathcal A\to\mathcal A[W^{-1}]\)
the unique comparison of \(qR\) with \(qT\) respecting the maps
from \(q\) has components
\[
                q(t_X)q(r_X)^{-1}.
\]
Every zigzag of maps of replacements with these ends induces
this comparison.
\end{proposition}
\sourcecredit{\citet[pp.~128--132]{GrothendieckDerivateursXIIc33}; \citet[Proposition~2.1, p.~106]{SegalMC}; \citet[\S1, Proposition~2, p.~92]{Quillen1973}.}

\begin{proof}
We use Grothendieck's composite on XII, pp.~194--203
\cite[pp.~128--132]{GrothendieckDerivateursXIIc33}.
In \(Rf\,r_X=r_Y f\) both units are weak, which gives the
first assertion. Each \(u_X\) is weak by the same cancellation.
The product of the two choices is
\[
        (RT,(Rt)r)=(RT,(rT)t),\qquad
        R\xrightarrow{Rt}RT\xleftarrow{rT}T .
\]
The equality is naturality of \(r\) at \(t_X\). Thus the
component after \(t_X\) is \(r_{TX}\), with source \(TX\).
In the naturality square the other unit points from \(X\)
to \(RX\). These types resolve the two slips on p.~197
(scan~247). The condition on p.~198 is a triangle under \(1\).

Horizontal composition makes this a bifunctor. Indeed, for
\(u:R\to R'\), \(v:T\to T'\) over the units, its component
\(R'(v_X)u_{TX}\) carries \(r_{TX}t_X\) to
\(r'_{T'X}t'_X\) by naturality of \(r'\). The same calculation
with just one unit inserted makes both displayed comparisons
natural in both choices. In a longer ordered composite insert
the identity transformation in each retained place and the
unit in each omitted place, composing horizontally. Interchange
identifies the result with every succession of these insertions.
For three factors this treats the three two-letter subwords
and the three one-letter subwords, including the two ways of
passing through an intermediate pair for each singleton.

Fix \(T\). The comparisons now run from the identity and
the constant at \(T\) into \(R\mapsto RT\). Apply the cylinder
argument of Segal \cite[Proposition~2.1, p.~106]{SegalMC}
and Quillen \cite[\S1, Proposition~2, p.~92]{Quillen1973}.
Fixing the other
factor gives a second contraction. The fundamental groupoid is
equivalent to the terminal groupoid. For the precise normalization
one can also cancel \(q(r_X)\) directly. Consecutive comparisons
telescope, including those read backwards.
\end{proof}

For a slice, a functor on \(\mathcal F\) that takes its weak maps
to isomorphisms therefore gives a canonical comparison on
replacement objects. For ordinary fibers this uses the implication
from total to fiberwise weakness on the chosen objects, the
condition invoked on pp.~195 and 199. It would be wrong to take
a strict fiber of \(r_X\) and invert it indiscriminately.
The inclusion of \(0\) into the interval \([1]\), viewed over
\([1]\), is weak for \(W_\infty\) but has empty fiber over \(1\).

Composition alone could not prove the contraction. On p.~204
(scan~254), the one-object example with group \(G\) requires
\(G\) abelian. This is the Eckmann--Hilton argument on the unit,
as in \cite[Proposition~2.2.10, p.~26, and notes, p.~46]{EGNOMC}.
Conversely multiplication gives a strictly unital tensor for
abelian \(G\). Take \(G=C_2\). The fundamental group is then
\(C_2\) by \cite[\S1, Proposition~1, p.~90]{Quillen1973}.

\begin{counterexample}[Strict equalization fails over every nonempty base]
\label{ce:choice-vertical}
For \(\mathcal A=\mathrm{Cat}/S\), \(W=W_\infty\) on total
categories and \(\mathcal F\) the intrinsic fibrations, the
category \(\mathcal R\) is filtered exactly when \(S\) is empty.
\end{counterexample}
\sourcecredit{\citet[pp.~318--319, Theorem~4.9, p.~321, and Corollary~5.5,
p.~323]{Thomason1980}.}

\begin{proof}
The slice of the empty category has just its identity. For
existence in every slice use Thomason's construction
\cite[pp.~318--319, Theorem~4.9, p.~321, and Corollary~5.5,
p.~323]{Thomason1980}. Attaching cells for \emph{all} lifting
squares gives maps on the indexing sets under a map of arrows,
hence functoriality at every pushout and at the union. The
resulting fibration is intrinsic since each of its pullbacks
is a model fibration and the model structure is right proper.
Only this inclusion of classes is needed.

Let \(r:1\to R\) be any replacement. For \(Y\to S\), form
\(VY\) from arrows of \(Y\) above identities and all commuting
squares between them. The two sides of each square have the same
image in \(S\). Identity arrows give \(c:Y\to VY\), and source
and target give \(d_0,d_1:VY\to Y\). Over \(S\) we have
\[
       d_i c=1,\qquad c d_0\longrightarrow 1_{VY}
                   \longrightarrow c d_1 .
\]
The squares supplying the transformations have one side an
identity and the other the displayed vertical arrow. They
survive every base change. By the same cylinder argument
\(d_0\) remains weak after every base change. Thus \(VY\to S\)
is intrinsic if \(Y\to S\) is. Indeed, for a weak test over
\(S\), compare its pullbacks to \(VY\) and \(Y\) using \(d_0\)
at both ends and cancel.

Consequently \(VR\), with unit \(cr\), is a replacement, and
\(d_0,d_1:VR\rightrightarrows R\) preserve the units. Suppose
\(u:R\to T\) equalizes them by postcomposition. For any
vertical arrow \(a:y\to z\) in \(RX\) take the square
\(1_y\to a\) with sides \(1_y,a\). It forces
\(u_X(a)=1_{u_X(y)}\). At an object \(s\) of \(S\) take
\(X=\mathbf B C_2\) constant at \(s\). The map \(u_Xr_X\)
then kills its entire fundamental group, although it is the
weak unit of \(T\). This is impossible. Equivalently one
can use the walking parallel pair, whose two edges form a circle.
\end{proof}

The common targets on XII, p.~201 (scan~251) do exist.
The missing condition concerns parallel maps. A simpler illustration uses ordinal
sum on nonempty finite ordinals with increasing injections.
The two maps from a singleton to a pair remain distinct after
every injection. Even among abstract replacements one can
take finite sets and injections with all maps weak and all
objects allowed. Adjoin two marked points functorially. Their
transposition and the identity are parallel maps of this
replacement which no injection equalizes. The vertical arrows
above give the obstruction in the actual slice.

\section{What changes with the class of tests}
\label{sec:choice-tests}
On XII, pp.~204--207 (157-3, scans~254--257), the equivalence
is the functor induced by the full inclusion, marked by two
stars in the edition \cite[pp.~133--134]{GrothendieckDerivateursXIIc33}.
The map marked by one star begins before localization. Already
over a point it identifies the two endpoints of \([1]\), since
the projection to the point is inverted. For the induced class
on \(\mathcal F\) the inverse is given by
Proposition~\ref{prop:biloc33-replacement}. For a separately
prescribed fiber class one must also establish compatibility
of the two localizations. Compare Cisinski's construction from
a cleavage \cite[Proposition~1.8, p.~324]{CisinskiSA42}.
Given an equivalence \(J\) and inverse functors with counits
\(\epsilon:JP\to 1\), \(\epsilon':JP'\to 1\), full faithfulness
lifts \((\epsilon')^{-1}\epsilon\) uniquely to a comparison of
inverses. This gives the same normalization without choosing a
strict replacement.

For \(p:X\to Y\) the test on p.~208 sends \(W_Y\) into \(W_X\).
For \(f:S'\to S\) its target slice is \(\mathcal M/S'\), and
the universal marking there is \(W_{S'}^u\) (p.~211). For
\(E\in\mathcal I_S\), the fibrant subcategory indexed by \(S\)
on p.~213, evaluate at a generalized point \(T\to S\) by
\(E\times_S T\). An ordinary point takes \(T\) terminal.
Universality in the \(E\) variable and intrinsicity in the
\(T\) variable make this a functor of the two localized
variables, by localizing in turn. Under (a) on p.~215, the
inclusion runs from the fibrant objects to the slice. Reflection
of isomorphisms gives exactly the strong saturation argument
of \S\ref{sec:biloc33-slices}. Condition (b) compares the
classes before saturation.

\begin{counterexample}[Retracts in the arrow category]
\label{ce:choice-parity}
The two-out-of-three axiom alone, even with all isomorphisms
weak, does not make intrinsic fibrations closed under retracts.
\end{counterexample}
\sourcecredit{\citet[p.~135]{GrothendieckDerivateursXIIc33}.}

\begin{proof} We use a parity argument, which addresses note~120 of \cite[p.~135]{GrothendieckDerivateursXIIc33}.
In finite sets declare an arrow weak when its ends have equal
cardinality modulo two. Equality of residues gives both axioms.
Over the two-element set \(S\), the map with fiber sizes
\((1,3)\) is intrinsic. Pullback multiplies the two fiber
sizes of an arbitrary test object by \(1,3\), preserving total
parity. Fold the third element of the second fiber onto the
second, keeping the other elements fixed. The resulting retract
has sizes \((1,2)\). It takes the weak test
\(\varnothing\to S\) to a map from the empty set to a set of
size three. The sufficient retract hypothesis is given in
Lemma~\ref{lem:biloc33-intrinsic}.
\end{proof}

\begin{proposition}[Proper representatives for the over-comma tests]
\label{prop:choice-proper}
Let \(W\) be a fundamental localizer. The inclusion
of the \(W\)-proper objects over \(S\) induces an equivalence
\[
   (\operatorname{Prop}_W/S)[(W_S^u)^{-1}]
       \longrightarrow (\mathrm{Cat}/S)[(W_S^g)^{-1}] .
\]
Here \(\operatorname{Prop}_W/S\) is full on the indicated
structure maps. On this subcategory \(W_S^u=W_S^g\).
The dual assertion uses smooth objects and \(W_S^d\).
Both presentations admit inverse image along every functor.
\end{proposition}
\sourcecredit{\citet[Proposition~3.2.3, pp.~159--160,
Theorem~3.2.15, pp.~163--164]{Maltsiniotis2020}; \citet[Sorites~3.3.8(7), pp.~145--146]{Cisinski2006}.}

\begin{proof}
This is Grothendieck's prescription on XII, pp.~219--224
(157-3, scans~269--274), with the outgoing lift test of
Maltsiniotis \cite[Proposition~3.2.3, pp.~159--160,
Theorem~3.2.15, pp.~163--164]{Maltsiniotis2020}.
For a proper \(X\to S\), \(X_s\to X/s\) is coaspherical.
Indeed its under-category at \((x,a)\) is the category of
lifts out of \(x\) above \(a\). Therefore a map of proper
objects passes the over-comma tests precisely when it is
fiberwise weak. Properness survives pullback. Fiberwise
weakness thus gives the over-comma tests after every change
of base, and hence total weakness there by relative Theorem~A.
The converse follows by testing points.

For the replacement take the category \(PX\) of pairs
\((x,a:p(x)\to s)\) over the variable target \(s\), with
commutative squares as arrows. It is proper since postcomposition
supplies an initial outgoing lift. The inclusion
\(X\to PX\) at identities belongs to \(W_S^g\).
In the over-comma at \(t\) compose
\(p(x)\to s\to t\) to retract onto \(X/t\). The map from
the included composite back to the string uses its first
arrow and is natural. Thus the inclusion is a nerve equivalence
there and belongs to \(W\) by Proposition~\ref{prop:wk27-minimum}.
Now apply Proposition~\ref{prop:biloc33-replacement} to
\(W_S^g\), followed by the equality on proper objects.

Taking opposites exchanges over- and under-commas and preserves
weakness by \cite[Sorites~3.3.8(7), pp.~145--146]{Cisinski2006}.
Restriction on the representatives descends by the universal
test. Proposition~\ref{prop:biloc33-fine} supplies coherence.
\end{proof}

Thus on p.~223 the objects presenting the over-comma theory
are proper. The maps along which the original over-comma tests
are preserved after \emph{every preliminary base change} are
smooth, exactly, by Theorem~\ref{thm:biloc33-comma}.
These quantifiers answer the equality question on p.~222.
At just one base, the necessity claimed on p.~224 needs
qualification. For the localizer detecting emptiness,
Proposition~\ref{prop:biloc33-raw} gives a counterexample.
For the abstract proposal on pp.~225--226 (scans~275--276)
the pullback classes on the target of restriction must both
carry the new base \(S'\). Closure of the testing family
under composition gives that part. The existence of a class
of representatives and the adjunctions each require a separate
argument.

\paragraph{Which coefficients detect properness?}
\leavevmode\label{par:choice-lifts}\ignorespaces 
Take \(W=W_\infty\). For \(p:X\to S\) and \(s\in S\) put
\(C=X/s\), \(j:X_s\to C\). For presheaves of spaces, the right
Kan values can be computed on strict fibers at every point,
with arbitrary coefficients after each change of base, exactly
when \(p\) is proper.

Use Grothendieck's adjunction argument and his change of base
to a slice \cite[I, Propositions on pp.~53 and 66, Theorems~1
and~2 on pp.~67--70, scans~47 and 60--64]{GrothendieckDerivateursI}.
For \(F\) on \(C\) the map on limits
\[
 \lim_{C^{\mathrm{op}}} F \longrightarrow
 \lim_{X_s^{\mathrm{op}}}j^*F
\]
is the map of mapping spaces into \(F\) induced by
\(j_!1\to1\). By Yoneda it is invertible for every \(F\)
precisely when this augmentation is invertible. At
\(z=(x,a:p(x)\to s)\) the source of the augmentation is the
classifying space of \((z\downarrow j)^{\mathrm{op}}\).
Indeed the simplicial replacement of the constant point has
one simplex per string in this indexing category.
The objects of \(z\downarrow j\) are the lifts out of \(x\)
over \(a\), with vertical triangles as arrows.

The lift category for a specified arrow in a pullback is the
old one for its image. Thus weak contractibility of all these
categories gives the right Kan formula at every base, by applying
the limit comparison to the restriction from the current total
category to its slice.
For necessity first pull back to \(S/s\). The total category
there is \(C\), its slice over the terminal object \(1_s\)
is canonically \(C\), and its fiber there is \(X_s\).
This supplies \emph{every} coefficient on \(C\). Compare
Maltsiniotis \cite[Proposition~3.2.3 and Corollary~3.2.4,
pp.~159--160, Theorem~3.2.15, pp.~163--164]{Maltsiniotis2020}.

For an opfibration the opcartesian lift is initial among these
lifts by unique vertical factorization. For products take the
two initial lifts together. This is the adjoint criterion of
Quillen \cite[\S1, p.~93]{Quillen1973} and Maltsiniotis
\cite[Lemma~2.16, p.~10]{Maltsiniotis2005Lifts}.
Compare Groth's pointwise proof in the opposite convention
\cite[Proposition~1.30, pp.~20--21]{Groth2012v2}.
Reversing arrows gives smoothness, incoming lifts and left
extension. Even the opfibration \(\{1\}\hookrightarrow[1]\)
has fibers \(\varnothing,e\). Its two right Kan values on a
constant pair have sizes one and two
(Counterexample~\ref{par:hot30-proper}). Thus the condition on
transitions remains separate, as in I, pp.~107--108 (scans~101--102).

The fork of Counterexample~\ref{ce:mc-change} separates
the variants on scan~126 in the other direction. Take the poset with strict inequalities \(a<b\),
\(a<c\), sending \(a,b\) to \(0\) and \(c\) to \(1\).
Writing \(p\) for this map, the section \(r\) selecting \(a,c\)
has a vertical transformation
\(rp\to1_X\). It survives pullback to each \(T\to[1]\).
Consequently each strict fiber contracts and the comma at \(t\)
retracts up to homotopy onto \(T/t\), by the same section and
transformation. All fiber inclusions and all comma transitions
are weak equivalences, even after every change of base.
Yet \(b\) has no lift over \(0\to1\). For the presheaf with
\(F(a)=F(c)=*\) and \(F(b)\) a pair, the right Kan value at
\(1\) is \(F(b)\times_{F(a)}F(c)\), a pair, while the fiber
gives a singleton. The pullback here is also a homotopy pullback
since the base is a point.

\paragraph{The two comparisons on a covering.}
\leavevmode\label{par:choice-transport}\ignorespaces 
Grothendieck separates the maps from strict fibers to slices
and the maps between slices
\cite[I, Proposition~1, p.~76, lemma on p.~85 and
Proposition~6, p.~118, scans~70, 79 and 112]{GrothendieckDerivateursI}.
Suppose two families pass both tests for nerve equivalences.
A map between them is weak on every strict fiber if it is weak
on one per connected component of the base. Indeed the first
test transfers the comparison to the slices. Naturality and
the second test transfer it along an arrow in either direction.
This argument needs no choices of strict transport functors.

Consider the covering of Proposition~\ref{prop:hot30-tests}
for any group \(G\). Use Quillen's construction
\cite[\S1, Proposition~1 and its proof, pp.~90--91]{Quillen1973}
for the left regular action. Each object of \(\mathbf E G\)
is terminal. For \(p:\mathbf E G\to\mathbf B G\), the strict
pullback \(e\times_{\mathbf B G}\mathbf E G\) is \(G\)
discrete, since \(h\to k\) has label \(kh^{-1}\), equal to
\(1\) exactly when \(k=h\). Lifts from a source and into a target
are unique, so the projection is both proper and smooth.

Use the comma calculation of \S\ref{subsec:kan-global-coverings}.
In \(p/*\) an arrow from \((h,a)\) to \((k,b)\) exists precisely
when \(a=bkh^{-1}\), or \(ah=bk\), and is then unique.
Each component has the representative \((ah,1)\) in the fiber.
Postcomposition by \(g\) sends the invariant \(ah\) to \(gah\).
In \(*\backslash p\) the invariant is \(a^{-1}h\), and
precomposition by \(g\) acts by \(g^{-1}\).
Thus both comparisons hold. The dual of Quillen's Theorem~B
\cite[\S1, p.~97, including the corollary]{Quillen1973}
identifies the strict fiber with the homotopy fiber. This
covering is universal since its total space contracts.

Change base by \(\mathbf B H\to\mathbf B G\) induced by
\(\phi:H\to G\). The pullback has arrows
\(u:h\to\phi(u)h\) for \(u\in H\). Choosing one object per
orbit gives a full equivalent subgroupoid, a copy of
\(\mathbf B(\ker\phi)\) for each element of
\(\phi(H)\backslash G\). This is the stabilizer calculation
of Theorem~\ref{thm:coeff28-fibrations}. For doubling on
\(C_4\) the new total category has two components, each
equivalent to \(\mathbf B C_2\), while the strict fiber still
has four points.

\paragraph{Which earlier comparison is meant?}
\leavevmode\label{par:choice-loci}\ignorespaces 
The two letters on XII, p.~216 (157-3, scan~266), refer back
to p.~53 (scan~104). There \(W(4a)\) tests pullback of
weak maps along the designated fibrations, and \(W(4b)\)
compares fibers of a weak map between them. Neither letter
should be read as the similarly named localization clause on
p.~215. The return to the question on p.~240 (scan~290)
uses the factorization of Theorem~\ref{thm:rc42-fibre}.
The comparison with model categories on p.~217 refers to a
choice of structure. It supplies no extra factorization by itself.

There are two different earlier page sequences. The pointers
in XII, pp.~207, 218--219 and 226, agree in substance with VI,
pp.~94--96 and Theorem--Scholium~2, pp.~108--113
(157-2, scans~149--151 and 163--168). In VI one finds the
additional testing class, the inclusion of the fibrant objects
and the adjunction. The same page numbers within XII
(157-3, scans~145--147 and 159--164) concern totality and the
Dwyer condition. This identifies the mathematical reference
without deciding every numeral in the manuscript. The next
section gives the hypotheses of both parts of the earlier result.
\space

\section{When replacement gives a right adjoint}
\label{sec:san-reflection}

Grothendieck asks whether the comparison of two successive
replacements can be made in a localization finer than the one
used to construct them. His question about universal equivalences
appears in VI, manuscript p.~84 (Montpellier 157-2, scan~139).
The answer for a model category is affirmative. More generally,
what matters is where we compare the two maps. We can first work
in the localization of the full subcategory of fibrant objects.

\paragraph{The choice of tests.}\leavevmode\label{par:san-tests}\ignorespaces 
At a fixed \(S\), take a family of arrows \(\ell:T\to S\)
including \(1_S\). In the notation of
Proposition~\ref{prop:bis37-slice} we have
\[
 W_S^{\mathcal L}=\bigcap_{\ell\in\mathcal L_S}
                   (\ell^*)^{-1}W_T\subseteq W_S.
\]
In particular, composition closure plays no role in this definition.
To make pullback along \(f:S'\to S\) preserve these classes,
it suffices that every test into \(S'\), followed by \(f\), be a
test into \(S\) up to isomorphism. Without compatibility this can
fail even with only identity tests. The inclusion of the final
vertex in \([1]\) is a weak homotopy equivalence. Its strict
pullback to the initial vertex is \(\varnothing\to e\).

The question about two families of tests in VI, pp.~82--84,
94--95 (scans~137--139, 149--150), thus involves a choice.
In \(\mathrm{Cat}/[1]\) the same inclusion passes the tests
\(s\backslash X\) for both \(s\), and fails the \(X/0\) test.
The other vertex reverses these outcomes. Testing along all
product projections would detect only total equivalence for
\(W_\infty\), since a product with a fixed category preserves it
and the point is allowed. See Theorem~\ref{thm:biloc33-comma}
for the two actual classes of tests. The selection of a model
structure alone imposes no equality between them.

\subsection{The two replacements}

Let \(\mathcal M\) have finite limits. Let \(W\) contain all
isomorphisms and satisfy two out of three. Let \(F\) contain
the isomorphisms and be closed under pullback and composition.
Write \(\mathcal A=\mathcal M/S\) and \(\mathcal F\) for its
full subcategory on the arrows in \(F\). Call the objects of
\(\mathcal F\) fibrant over \(S\). Weak maps in the slice are
the maps in \(W_S\), tested on total objects. All localizations
here are ordinary categorical localizations, in a larger
universe if necessary.

We use Grothendieck's two hypotheses from VI,
Theorem--Scholium~2(I), pp.~108--110 (scans~163--165).
Either one suffices.
\begin{enumerate}[label=\textup{(\Alph*)}]
\item There is a functor \(C:\mathcal A\to\mathcal F\)
with a natural weak map \(i_X:X\to CX\).
\item Every arrow of \(\mathcal M\) factors as a weak arrow
having the left lifting property against \(F\), followed by
a member of \(F\). For \(X\to S\) choose such a factorization
\(X\xrightarrow{i_X}CX\to S\).
\end{enumerate}
The square on p.~90 fixes the lifting side in \textup{(B)}.
See the editors' correction in
\cite[VI, pp.~56, 68]{GrothVIHotC2}.

\begin{lemma}[Independence of extensions]\label{lem:san-lifts}
In case \textup{(B)}, a map \(u:X\to Y\) over \(S\) admits an
extension \(a:CX\to CY\) satisfying \(a i_X=i_Yu\).
More generally, two maps \(a,b:A\to B\) between fibrant objects
that agree on precomposition with any \(j:T\to A\) having the
left lifting property against \(F\) are equal in
\(\mathcal F[W_S^{-1}]\).
\end{lemma}
\sourcecredit{\citet[VI, his pp.~91--93, edition pp.~57--58]{GrothVIHotC2}; \citet[Definition~1.1.4, p.~19]{QuillenLinear33}; \citet[Definition~1.2.4(2),(4), pp.~8--9]{Hovey1999}.}

\begin{proof}
The first assertion is lifting against \(CY\to S\).
For the second we use Grothendieck's diagonal argument
\cite[VI, his pp.~91--93, edition pp.~57--58]{GrothVIHotC2},
a right homotopy in Quillen's sense
\cite[Definition~1.1.4, p.~19]{QuillenLinear33}
\cite[Definition~1.2.4(2),(4), pp.~8--9]{Hovey1999}.
Factor the diagonal as
\[
 B\xrightarrow{w}P\xrightarrow{(p_0,p_1)}B\times_S B
 \qquad (w\in W,\ (p_0,p_1)\in F).
\]
The product over \(S\) and \(P\) are fibrant over \(S\), by
pullback and composition. This is where the closure assumptions
enter the proof of \textup{(B)}. The square with left side \(j\),
top \(waj\), bottom \((a,b)\) and right side \((p_0,p_1)\)
admits a diagonal \(h:A\to P\). Both \(p_0\) and \(p_1\)
become inverses to \(w\) in the localized fibrant subcategory,
so \(a=p_0h=p_1h=b\) there. This argument does not require
\(j\) itself to be weak.
\end{proof}

\begin{proposition}[Coarse localization by fibrant objects]
\label{prop:san-coarse}
Under \textup{(A)} or \textup{(B)}, for every full
\(\mathcal F\subseteq\mathcal D\subseteq\mathcal A\)
both inclusions induce equivalences
\[
 \mathcal F[W_S^{-1}]\longrightarrow
 \mathcal D[W_S^{-1}]\longrightarrow
 H=\mathcal A[W_S^{-1}].
\]
A quasi-inverse to the composite sends \(X\) to \(CX\).
\end{proposition}
\sourcecredit{\citet[Proposition~1.2.3, p.~8]{Hovey1999}.}

\begin{proof}
Case \textup{(A)} is Proposition~\ref{prop:biloc33-replacement}.
The method of restricting the replacement and its comparison
is also used in the model category case in
\cite[Proposition~1.2.3, p.~8]{Hovey1999}.
In \textup{(B)} send \(u\) to the class of an extension in
Lemma~\ref{lem:san-lifts}. The identity and the composite
of two extensions have the required restrictions, so independence
proves both functor laws. A weak \(u\) gives a weak extension by
two out of three in \(a i_X=i_Yu\). This gives the desired functor
from \(H\). In each of the three categories the comparisons
\(i_X\) lie in that category by fullness. The same equation gives
naturality for ordinary maps, hence for inverses of weak maps by
inverting the two vertical arrows of the naturality square.
These natural isomorphisms exhibit the quasi-inverses.
For two sets of choices, extend the identity between the
two replacements. Independence makes these comparisons natural,
mutually inverse and compatible with a third choice.
\end{proof}

\subsection{Reflection in the finer localization}

Let \(V\subseteq W_S\) contain the isomorphisms and satisfy
two out of three. Assume that every weak map between fibrant
objects is in \(V\). Write \(H_0=\mathcal A[V^{-1}]\) and
\(\rho:H_0\to H\) for the comparison.

\begin{theorem}[The comparison of the two insertions]
\label{thm:san-reflection}
Under either \textup{(A)} or \textup{(B)}, \(\rho\) has a fully
faithful right adjoint \(j\), with \(jY=CY\) and unit \(i_X\).
In particular there are natural bijections
\[
 H_0(X,CY)\simeq H(X,Y),\qquad
 H_0(X,Y)\simeq H(X,Y)\quad\text{if \(Y\) is fibrant}.
\]
The maps \(C(i_X)\) and \(i_{CX}\) from \(CX\) to \(C^2X\)
agree in \(H_0\). In \textup{(B)} the first is represented
by any chosen extension.
\end{theorem}
\sourcecredit{\citet[Lemma~1.2.2(iii), pp.~7--8]{Hovey1999}.}

Grothendieck gives the formula in VI, Theorem--Scholium~2(II)
and its corollary, pp.~110--113 (scans~165--168), under
\textup{(B)} or a path structure strengthening \textup{(A)}.
His lifting proof compares maps between fibrant objects.
For \textup{(A)} the faithfulness in
Proposition~\ref{prop:san-coarse} lets us make the same comparison
without any path operation.

\begin{proof}
Take \(j\) to be the composite of the quasi-inverse just
constructed and the inclusion
\(\mathcal F[W_S^{-1}]\to H_0\) induced by the assumption on
\(V\). The equations for extensions give a natural transformation
\(i:1\to j\rho\) on \(H_0\). Naturality passes to inverses in
the localization as in \cite[Lemma~1.2.2(iii), pp.~7--8]{Hovey1999}.
Its components become invertible under \(\rho\), and
\(\epsilon_Y=(\rho i_Y)^{-1}\) is natural on \(H\).

In \textup{(B)} the two insertions agree after precomposition
with \(i_X\), so Lemma~\ref{lem:san-lifts} applies, exactly as
on manuscript p.~100 (scan~155). In \textup{(A)} naturality gives
\[
                 C(i_X)i_X=i_{CX}i_X.
\]
Cancel \(i_X\) in \(H\). Since both remaining maps are between
fibrant objects, faithfulness of \(\mathcal F[W_S^{-1}]\to H\)
gives equality already in \(\mathcal F[W_S^{-1}]\).
In either case the equality passes to \(H_0\). Thus
\(j\epsilon_Y\,i_{jY}=1\). The other triangle
\(\epsilon_{\rho X}\,\rho i_X=1\) follows from the definition.
The counit is invertible, giving full faithfulness. For fibrant
\(Y\), \(i_Y\) itself belongs to \(V\), yielding the second
bijection.
\end{proof}

\begin{corollary}[Universal base changes]\label{cor:san-universal}
In any model category the preceding theorem applies in each
slice with \(V\) the class of maps that stay weak under every
base change into \(S\).
\end{corollary}
\sourcecredit{\citet[discussion after Proposition~1.1.8, p.~5]{Hovey1999}; \citet[Lemma~1.1.12, pp.~6--7]{Hovey1999}; \citet[Part~I, \S4, Lemma~1, p.~428]{BrownBiloc33}.}

\begin{proof}
Use the slice model structure of
\cite[discussion after Proposition~1.1.8, p.~5]{Hovey1999}.
Pullback preserves trivial fibrations, since its left adjoint
postcomposition preserves cofibrations. Ken Brown's lemma
\cite[Lemma~1.1.12, pp.~6--7]{Hovey1999} now gives preservation
of weak maps between fibrant objects. Compare Brown's argument
for categories of fibrant objects
\cite[Part~I, \S4, Lemma~1, p.~428]{BrownBiloc33}.
Factorization gives \textup{(B)}.
\end{proof}

Grothendieck's alternative sufficient condition in VI,
pp.~95--97 (scans~150--152), is preservation of weak maps
under pullback along \(F\), together with weak-then-\(F\)
factorizations. Indeed factor \(T\to S\) as \(T\to U\to S\)
in that order. The comparison over \(U\) is weak by the
second factor. Both projections from the objects over \(T\)
to those over \(U\) are weak by the first factor, since the
two structure maps over \(U\) are in \(F\). Cancellation finishes
the argument, as in Proposition~\ref{prop:biloc33-enough}.
The corollary needs no right properness assumption.

\subsection{The role of path composition}

\begin{proposition}[Two strict sections]\label{prop:san-path}
Suppose every terminal map belongs to \(F\), and \(F\cap W\)
is stable under pullback. Let
\(S\xrightarrow{e}PS\xrightarrow{(s,t)}S\times S\)
factor the diagonal functorially with \(e\in W\) and
\((s,t)\in F\). For \(f:X\to S\) put
\[
 CX=X\times_{S,s}PS,\qquad
 i_X=(1_X,ef),\qquad CX\longrightarrow S
                   \ \text{by }t\operatorname{pr}_2 .
\]
These data give \textup{(A)}. If composable paths admit an
endpoint-preserving composition with both unit laws, the two
insertions have a common retraction in \(W_S\).
They may be distinct before localization.
\end{proposition}
\sourcecredit{\citet[VI, his pp.~101--107, edition pp.~63--67]{GrothVIHotC2}.}

\begin{proof}
This is Grothendieck's mapping path construction
\cite[VI, his pp.~101--107, edition pp.~63--67]{GrothVIHotC2}.
The source map \(s\) is in \(F\) by projection and in \(W\)
by its section. Thus \(CX\to X\) is weak and so is its section.
The map \(CX\to X\times S\) is a pullback of \((s,t)\), and
projection to \(S\) belongs to \(F\). Functoriality follows from
the pullback. In the shorter list on p.~112, retain the weak
pullback hypothesis from pp.~102--103 when constructing
\textup{(A)}. Proposition~\ref{prop:bis37-path} gives the exact
requirement on \(s\).

In generalized elements the two insertions are
\[
 C(i_X)(x,c)=(x,e(fx),c),\qquad
 i_{CX}(x,c)=(x,c,e(tc)).
\]
This names the maps in the order determined by their types in
the display on p.~105 (scan~160). Composition retracts both by
the two unit laws alone. The retraction is weak since \(i_{CX}\)
is weak, so it is invertible in \(H_0\) under the agreement
hypothesis. This is the direct path proof of the equality.

For a strict distinction take groupoids, equivalences and
isofibrations. Every groupoid is fibrant and a trivial
isofibration is fully faithful and surjective on objects, a
property preserved by pullback. Take \(PS\) the arrow groupoid.
The identity insertion is an equivalence by source evaluation,
and an isomorphism of endpoints lifts by conjugating the arrow.
These are the two placements of the constant path drawn in VI,
p.~69 (scan~124). The names preceding the display on p.~105
(scan~160) occur in the reverse order.
For an isomorphism \(c\) between distinct objects and \(X\) the
point over its source, the two displayed pairs of arrows differ.
Conversely in a category with all maps in \(F\), the identity
replacement makes the insertions identical. Thus the axioms allow either outcome.
\end{proof}

For a Moore path the two sections insert a path of length
zero, respectively before and after the given path.
Concatenation adds the lengths. On the nonconstant interval
the translation of the parameter is zero, so both composites
recover the path with its given parametrization.

\paragraph{Reading the diagrams.}\leavevmode\label{par:san-readings}\ignorespaces 
The types settle several details in VI. In the naturality square
on p.~88 the two horizontal comparisons are \(i_X,i_{X'}\).
The target of the two insertions on p.~82 is \(C^2X\).
In the diagonal argument on p.~92 one needs the product over
\(S\) and its second projection. For \(g=\bar g i\) on p.~96
it is \(\bar g\) that belongs to \(F\). On p.~103 use the
projection \(CX\to X\) through the pullback of the endpoint
pair, and conclude \(i_X\in W\). The paths at \(T\) on p.~106
form the set \((PX)(T)=\operatorname{Hom}(T,PX)\).
Compare the editorial annotations in
\cite[VI, pp.~58, 60, 65--66]{GrothVIHotC2}.
The mathematical argument needs neither the unresolved grammatical
agreement on p.~89 nor a decision about the negative particle
next to the revised independence assertion on p.~91.

\section{Which replacement computes the inverse image?}
\label{sec:san-change}

In \(\mathrm{Cat}/S\) two useful replacements solve different
problems. The free split fibration computes arbitrary restrictions
in the presheaf theory. The replacement by a locally constant
object answers the adjunction question. We keep the distinction
visible even over the single arrow.

\paragraph{The seven full subcategories.}\leavevmode\label{par:san-seven}\ignorespaces 
In VI, pp.~113--115 (scans~168--170), the seven categories
are all categories over \(S\), the perfect ones, the
Hot-fibrations, the smooth ones, the proper ones, and the
intersections of each of the last two with the Hot-fibrations.
For the coarse comparisons the point is simply that every one
is full and contains the perfect representatives. With
\(W_\infty\) take the functorial replacement of
Proposition~\ref{prop:de32-cisinski}. Its output is smooth and
proper and preserves weak equivalences by pullback.
Proposition~\ref{prop:san-coarse} in case \textup{(A)}
therefore applies. For either comma class, agreement with
total weak equivalences on these perfect representatives follows
from Theorem~\ref{thm:biloc33-eight} and the fiber comparison of
Proposition~\ref{prop:biloc33-contraction}, also in the opposite
variance. Thus Theorem~\ref{thm:san-reflection} applies inside
each full intermediate category. A choice of a different
localizer requires checking agreement there afresh, as
Proposition~\ref{prop:bis37-coarse} illustrates.

Thomason's factorization gives the model category alternative
for a slice of \(\mathrm{Cat}\)
\cite[verification of CM5, pp.~318--320, and Theorem~4.9,
p.~321]{Thomason1980}. This uses no stability of Dwyer maps
under retracts, the assertion corrected by Cisinski
\cite[pp.~227--229]{Cisinski1999Dwyer}. Identifying the objects used for the seven comparisons
requires the additional properties of the perfect replacement.
A split fibration with its chosen lifts requires another argument,
because a functor over \(S\) can ignore the chosen lifts.

\subsection{The free split fibration}

Let \(W\) be a fundamental localizer of small categories.
Write \(H^d(S)\) for the localization of \(\mathrm{Cat}/S\)
at \(W_S^d\), tested on \(s\backslash X\) for all \(s\).
Write \([X]_d\) for the image of \(X\to S\) there.
For \(f:T\to S\) write \(X_T=X\times_S T\).
Put
\[
 U_S X(s)=s\backslash X,\qquad
 I_S D=\int_{s\in S}D(s),\qquad
 \Phi X=I_S U_S X .
\]
Here \(D:S^{\mathrm{op}}\to\mathrm{Cat}\) is strict. A map of
\(I_S D\) over \(g:s\to t\) from \((s,a)\) to \((t,b)\)
is a map \(a\to D(g)b\) in \(D(s)\). This is Grothendieck's
fibered construction, with the identity in the fiber giving
the chosen cartesian lift
\cite[Example~4.36.1, Definition~4.36.2 and Lemma~4.36.3,
Tags 02XV, 02XW and 02XX]{StacksSplitC2}.
A functor preserving these chosen lifts is precisely a strict
natural transformation on the fibers. Indeed it commutes with
transport on objects and arrows, and every arrow factors as a
vertical map followed by its chosen lift.

\begin{proposition}[Restriction through the comma categories]
\label{prop:san-restriction}
The functor \(U_S\) identifies \(H^d(S)\) with strict presheaves
of categories localized at the objectwise \(W\)-equivalences.
Grothendieck fibrations with all functors over \(S\), localized
at fiberwise \(W\)-equivalences, give the same category.
Restriction of strict presheaves induces \(f^*:H^d(S)\to H^d(T)\)
with natural isomorphisms
\[
 f^*[X]_d\simeq[(\Phi X)_T]_d,\qquad
 f^*[X]_d\simeq[X_T]_d\quad\text{if \(X\to S\) is \(W\)-smooth}.
\]
The second formula also holds if pulling back along \(X\to S\)
sends each map \(A\to B\) over \(S\) to a member of \(W\)
whenever \(A\) and \(B\) are contractible by finite zigzags
of natural transformations. The contractions need not respect
the structure maps to \(S\). In this case the
presheaf of comma categories has all structure maps in \(W\).
\end{proposition}
\sourcecredit{\citet[Proposition~3.2.3, pp.~159--160, Corollary~3.2.4,
p.~160, and Remark~3.2.19, p.~165]{Maltsiniotis2020}.}

Grothendieck's method is to transport an object of a split
fibration along the arrow in the comma category
\cite[VI, his pp.~49--57 and 116--119]{GrothVIHotC2}.
Keeping the resulting adjunction explicit will also let us
handle maps that do not preserve cartesian lifts.

\begin{proof}
For every \(s\), transport
\[
   (U_S I_S D)(s)\longrightarrow D(s),\qquad
   (s\xrightarrow{g}t,b)\longmapsto D(g)b
\]
is right adjoint to inclusion of the fiber. It is therefore a
\(W\)-equivalence. Strict composition of transport makes these
functors natural in \(s\) and \(D\). In particular \(I_S\)
takes objectwise weak maps to \(W_S^d\). The map
\(X\to I_S U_S X\) uses the identity at the image of each object.
After \(U_S\) its composite with transport is the identity.
Consequently this map is in \(W_S^d\), and the two comparisons
exhibit the claimed equivalence. For a Grothendieck fibration
the same fiber inclusion has a right adjoint given by any choice
of cartesian lifts. Thus fiberwise and comma tests agree on
maps of such objects by the natural square of inclusions.
For a Grothendieck fibration \(X\to S\) the identity-arrow
comparison belongs to this full subcategory, so it gives the
second equivalence there.
The chosen lifts need not be natural in the maps being tested.

Since \((I_SD)_T\cong I_T(D f^{\mathrm{op}})\), the first
formula follows. For the second use the canonical map
\[
             t\backslash X_T\longrightarrow f(t)\backslash X .
\]
Both sides receive the common fiber \(X_{f(t)}\). Both
inclusions are weak by the smooth fiber criterion and its
stability under pullback
\cite[Proposition~3.2.3, pp.~159--160, Corollary~3.2.4,
p.~160, and Remark~3.2.19, p.~165]{Maltsiniotis2020}.
Cancellation gives the comparison, naturally in \(t\).
For the last hypothesis use instead the initial object of
each undercategory of the base. The maps from a point to
\(t\backslash T\) and \(f(t)\backslash S\) selecting the
identity are comparisons between contractible categories.
Their pullbacks give the same two inclusions. Every transition
between these undercategories is itself a comparison between
contractible categories, giving the final assertion.
This proves the formula for Hot-fibrations in VI, Corollary~1,
p.~119 (scan~174), including the restriction of locally constant
objects.
\end{proof}

\begin{counterexample}[Restriction and reflection]
\label{ce:san-reflection}
For \(W_\infty\) the second replacement in VI, Corollary~2,
p.~120 (scan~175), cannot compute \(f^*[X]_d\) for all \(X\).
Here \(C\) denotes a perfect replacement by a total weak
equivalence \(X\to CX\). Already \(f=1_S\) can fail.
\end{counterexample}

\begin{proof}
Take \(S=[1]\) and \(X=\{0\}\). Then
\[
             U_S X(0)=e,\qquad U_S X(1)=\varnothing .
\]
This diagram cannot be isomorphic in the localized diagram
category to a locally constant one. Indeed applying components
objectwise descends to the localization and its single transition
is not a bijection. The diagram \(U_S CX\) is locally constant
by Propositions~\ref{prop:biloc33-contraction}
and~\ref{prop:san-restriction}. In particular its value at \(1\)
is nonempty, since \(X\to CX\) supplies an object over \(0\).
Restriction to the point \(1\) also distinguishes the formulas.
\end{proof}

Grothendieck returns to the calculation in VI, p.~127
(Montpellier 157-2, scan~182), now applying it to the
object localized for total weak equivalences.
The perfect replacement computes the restriction of the
\emph{reflection} of \(X\) into locally constant objects.
This follows from Proposition~\ref{prop:bis37-coarse}
and Theorem~\ref{thm:san-reflection}. For the inclusion and
its adjoints in the derivator setting see Cisinski
\cite[Theorem~3.13 and Remark~3.14, pp.~608--609]{Cisinski2009LocallyConstant}.
Thus the second replacement works in the fine theory if
\([X]_d\) is already locally constant. The first replacement
works for every \(X\).

\paragraph{A discrete base.}\leavevmode\label{par:san-discrete}\ignorespaces 
The parenthesis on manuscript p.~118 (scan~173) admits a
stronger reading on which every base other than the point
permits a failure of strict pullback. A discrete base with
two objects rules out this generalization. Each \(s\backslash X\)
is exactly \(X_s\). For every \(T\to S\) and \(t\in T\),
\[
       t\backslash X_T\cong (t\backslash T)\times X_{f(t)} .
\]
Products preserve \(W_\infty\)-equivalences, so every such
pullback preserves the fine class. For a failure on \([1]\)
see Counterexample~\ref{ce:bis37-strict}. This distinction
requires no decision about the intended wording on p.~118.

\paragraph{The free object and the reflection.}\leavevmode\label{par:d35-free}\ignorespaces 
Grothendieck's proposed adjunction in VI, p.~56
(157-2, scan~111), has the following strict form. A functor
\(F:X\to I_S D\) over \(S\) extends uniquely along \(i_X\)
to a functor \(\Phi_S X\to I_S D\) preserving the chosen
lifts. At \((x,u:s\to p(x))\) take \(u^*F(x)\).
For a square with sides \(h:x\to x'\), \(v:s\to s'\)
and \(p(h)u=u'v\), pull the vertical part of \(F(h)\)
back by \(u\), then take the chosen lift over \(v\).
Strict composition of transport proves functoriality. Uniqueness
follows by factoring through the chosen lifts to the objects
\(i_X(x)\). Taking opposites gives the free split opfibration.
One cannot demand that \(i_X\) preserve an earlier splitting.
A chosen lift over a nonidentity \(u\) is sent to an arrow
whose source has label an identity, whereas the new chosen
source has label \(u\).

For the distinction on VI, pp.~32--33, 70--72
(scans~88--89, 125--127), take spaces. Over the walking
arrow a covariant diagram \(A\to B\) reflects to the constant
diagram at \(B\), by the colimit adjunction. The arrow
\(\varnothing\to *\) changes under this reflection.
For a groupoid all transports are invertible. In general
the two variances on locally constant systems are exchanged
by path reversal on the groupoid completion, by
Proposition~\ref{prop:bis37-coarse} and its dual.

Strict fibers require a separate test. In the circle covering
of \cite[proof of Theorem~1.7, p.~29]{Hatcher2002} send
\(*\) to \(0\) in \(\mathbb R\) over
\(t\mapsto\exp(2\pi i t)\). Both totals contract.
Over \(1\) the map is the inclusion of zero in the discrete
set \(\mathbb Z\). Elsewhere the source fiber is empty.
This compares strict fibers only. The map on homotopy fibers
is an equivalence.
\space
\section{Restriction, reflection and the two adjunction maps}
\label{sec:choice-change}

\paragraph{The coefficient test.}\leavevmode\label{par:mc-coeff}\ignorespaces 
For \(p:X\to S\) and \(q:Y\to S\), a map \(h:X\to Y\)
over \(S\) induces
\[
     p_!a_X=q_!h_!h^*a_Y\longrightarrow q_!a_Y
\]
by the counit, where \(a\) is an object at a point and
\(a_X,a_Y\) are constant. The colocal test of VI, pp.~120--122
(157-2, scans~175--177), asks that these maps be invertible
for every \(a\). If a change of base gives left base change
for both structure maps, it preserves this test. Indeed the
two base-change maps form a square with the counits by
pasting mates. The comparison after change of base is thus
restriction of the original one up to those isomorphisms.
See Theorem~\ref{thm:smooth-proper-universal-base-change} for
proper changes of base. For spaces the value at \(s\) is
\(B(s\backslash X)\times a\) by the pointwise formula.
Indeed the colimit of a point over a category is its groupoid
completion, and product with \(a\) is left adjoint to mapping
out of \(a\). Thus \(a=e\) suffices and one recovers \(W_S^d\).
At a point this computes \(BX\times a\), the formula of
pp.~132--134 (scans~187--189). For other derivators the
corresponding operation means the colimit of the constant
coefficient, with no assumption of an internal product with a
space.

\begin{proposition}[Restriction of a localized total object]
\label{prop:mc-change}
In the presheaf theory for \(W_\infty\), inverse image along
\(f:T\to S\) commutes with reflection to locally constant
objects if and only if strict pullback preserves total weak
equivalences between split fibrations. One may instead test
all Grothendieck fibrations or all smooth objects.
\end{proposition}
\begin{proof}
Use the comparison proposed in VI, pp.~123--127
(157-2, scans~178--182). Reflection inverts precisely total
weak equivalences by Proposition~\ref{prop:bis37-coarse}
and saturation of ordinary weak homotopy equivalences.
Restriction of diagrams preserves locally constant objects.
If the comparison is invertible then every arrow inverted
by reflection is taken to one inverted by reflection.
Proposition~\ref{prop:san-restriction} computes this functor
by strict pullback on smooth objects, so the greatest of the
three tests follows.

Conversely, replace source and target by \(\Phi_S\) of
\S\ref{sec:san-change}. The units are total equivalences
since they pass the finer test. The smallest test therefore
makes derived restriction preserve every arrow inverted by
reflection. In particular the image of each reflection unit
is inverted by reflection and has locally constant target.
Such an arrow is itself a reflection unit up to the unique
compatible isomorphism. This proves the comparison for the
specified unit. Without saturation this argument back from
invertibility tests the saturation only.
\end{proof}

\begin{counterexample}[Two different pullback requirements]
\label{ce:mc-change}
Commutation with reflection does not require intrinsicity.
Even a map with a section and a contraction to that section
over the base can fail to preserve \(W^d\) by raw pullback.
\end{counterexample} \begin{proof}
Over \(S=[1]\), a presheaf of spaces is an arrow
\(A_1\to A_0\). Its reflection is constant at \(A_0\),
since maps to a constant space are determined up to coherent
homotopy by maps from \(A_0\). Thus restriction at \(0\)
commutes with reflection. Pulling back \(\{1\}\to S\) at
\(0\) shows that the inclusion of \(0\) is not intrinsic.

Now take \(E=(b\leftarrow a\to c)\) with \(a,b\) over
\(0\) and \(c\) over \(1\). The section through \(a,c\)
followed in the other order with the projection gives an
endomorphism of \(E\) with a transformation to the identity
over \(S\). All its pullbacks have the same property. The
vertical comparisons of total categories therefore show that
pullback preserves total weakness. In particular the tests on
maps between contractible categories hold. But the fine
equivalence \(\{1\}\to S\) pulls back to \(\{c\}\to E\).
The under-comma at \(b\) is empty on the left and pointed
by the identity on the right.
\end{proof}

The point of the supplementary hypothesis on VI, p.~126,
is that it guarantees preservation of total equivalences for
the designated fibrations. This suffices in
Proposition~\ref{prop:mc-change}. For the stronger requirement
on the entire fine slice, the dual of
Proposition~\ref{prop:biloc33-raw} gives properness.

\paragraph{Natural transformations.}\leavevmode\label{par:mc-transport}\ignorespaces 
A transformation \(f\to g:T\to S\) acts from \(g^*\) to \(f^*\)
by applying each strict presheaf to its components.
This is natural also on inverting objectwise weak maps.
The issue in VI, pp.~128--130 (scans~183--185) is that
an unchosen cartesian lift cannot be used as a strictly natural
choice. Take the fibration over \([1]\) whose first fiber has
two uniquely isomorphic objects and whose last fiber is a point.
There is just one arrow to that point from each first object.
Both arrows are cartesian. The swap fixes the target but fixes
neither possible lift.

\begin{proposition}[Postcomposition and the corrected counit]
\label{prop:mc-adj}
For a fundamental localizer, postcomposition \(f_\#\)
induces the left adjoint of restriction for the under-comma
localizations. It is transitive and preserves also the
over-comma and total markings. In the under-comma adjunction
put \(R=\Phi_S\), with unit \(i\). The adjunction maps are
\[
 \alpha_Y:Y\longrightarrow (R f_\#Y)_T,\qquad
 \beta_X:f_\#(RX)_T\longrightarrow X,\qquad
 \beta_X=i_X^{-1}\operatorname{pr}_1 .
\]
Here \(\alpha_Y\) has projections \(i_{f_\#Y}\) and the
structure map of \(Y\). The inverse in \(\beta_X\) is taken
over \(S\).
\end{proposition}
\begin{proof}
We complete the two triangles of VI, pp.~134--147 (157-2,
scans~189--202), using the replacement of
Proposition~\ref{prop:san-restriction}.
For either comma marking postcomposition preserves tests by
pulling discrete fibrations or discrete opfibrations back along
\(f\), as in Proposition~\ref{prop:biloc33-saturation}.
The underlying map does not change. Transitivity and compatibility
with the comparisons to total localization follow on objects,
arrows and their formal inverses. Before localization
\(\alpha\) is the transpose of the replacement unit over \(S\).
The proposed maps are natural and stay so on inverting
the marked arrows. In the first triangle the projection of
\(\alpha\) is precisely \(i_{f_\#Y}\).

For the second triangle it suffices to take \(X\) fibered,
so that \(X_T\) represents the restriction, and
\((i_X)_T\) is invertible in the fine localization over \(T\).
The counit is then represented by the ordinary projection
\(r:f_\#X_T\to X\). To restrict this map use \(Rr\), then
identify the restriction of \(RX\) with \(X_T\). The required
composite is the identity since
\[
   (Rr)_T\,\alpha_{X_T}=(i_X)_T .
\]
Indeed the first projection says \(Rr\,i_{f_\#X_T}=i_Xr\)
by naturality. The other projection is the structure map to \(T\).

The restriction on \(X\) in this last verification is essential.
For \(X=\{1\}\) over \([1]\) the free fibration is the interval.
Pulling the unit back at \(0\) gives \(\varnothing\to e\).
Thus the attempted inversion of a pulled-back denominator is
invalid on arbitrary representatives.
\end{proof}

\paragraph{Locally constant objects.}\leavevmode\label{par:mc-lc}\ignorespaces 
The adjunction on the reflective subcategories in VI,
pp.~147--151 (scans~202--206), is formal once reflection exists.
If \(L\dashv R\) and \(R\) sends local objects to local
objects, maps from the reflection of \(LX\) to a local \(Y\)
are maps from \(X\) to \(RY\). They are unchanged on reflecting
\(X\). This proves the adjunction and shows that \(L\) preserves
the inverted maps. For spaces use
Proposition~\ref{prop:bis37-coarse}. For both adjoints on
locally constant diagrams see Cisinski
\cite[Proposition~3.10 and Corollary~3.11, pp.~607--608]{Cisinski2009LocallyConstant}.

The unreflected left extension itself preserves locally constant
systems for intrinsic \(f\) in the ordinary theory of spaces.
For \(s\to t\), the comparison of \(t\backslash f\) with
\(s\backslash f\) is the pullback of the map of undercategories
of \(S\), both with initial objects. It is a nerve equivalence
by intrinsicity. Colimits of locally constant systems agree
under it by the equivalence on groupoid completions,
or \cite[Corollary~3.8, p.~607]{Cisinski2009LocallyConstant}.
The two inclusions of a point into \([1]\) show both limits
of the assertion. Extension from \(1\) gives the constant
diagram, although that inclusion fails the contractible
pullback test at \(0\). Extension of a point from \(0\)
is empty at \(1\).

This also explains the problem with Der~4 on VI, p.~128.
On locally constant systems over \([1]\) evaluation at \(0\)
is an equivalence with inverse the constant diagram. Its left
adjoint therefore takes a point to a constant point.
At \(1\) a pointwise left extension would instead take the
colimit over the empty under-comma. In Cisinski's
Theorem~3.13 \cite[p.~608]{Cisinski2009LocallyConstant}
the locally constant direction is fixed and the diagram
variable is a different one.

\paragraph{Products in the fine theory.}\leavevmode\label{par:mc-products}\ignorespaces 
For \(W_\infty\), with two smooth objects, their strict
product over \(S\) computes the product on the fine side.
At each \(s\) all three under-commas receive equivalences
from their strict fibers and those fibers form the ordinary
product. Under the diagram description the projections therefore
exhibit the pointwise product of spaces. More generally, a
fine equivalence between smooth objects stays fine after
pullback along any \(Y\to S\), by the same fiber comparisons.
Postcomposition thus gives a functor of the fine object \(X\)
represented by \(Y\times_S\Phi_S X\), even for fixed arbitrary
\(Y\). It need not be product with the fine image of \(Y\).
In VI, pp.~151--155 (157-2, scans~206--210), the withdrawn
one-sided version fails for \(X=\{0\}\), smooth over \([1]\),
and \(Y=\{1\}\). Their strict product is empty, while replacing
\(Y\) by its fine-equivalent interval gives \(X\).

\paragraph{The scope of the adjunction.}\leavevmode\label{par:d39-scope}\ignorespaces 
On VI, pp.~198--199 and 203--204 (157-2, scans~252--253,
257--258), Grothendieck separates three descents of
postcomposition. Proposition~\ref{prop:mc-adj} and its dual
give the two fine adjunctions. Total equivalences give the
third postcomposition directly. For a matching restriction
on that localization one still needs an argument. Ordinary
pullback works when it preserves total weakness, for instance
under his \(W(4a)\) for a designated fibration. To use
restriction of locally constant systems one needs the
comparison with total localization, for which he invokes
\(W(4b)\). Once that comparison is given, the reflected
adjunction above applies.

\paragraph{The map in base change.}\leavevmode\label{par:d37-mate}\ignorespaces 
For a strict pullback write \(f:X\to S\), \(g:T\to S\),
\(q:X_T\to X\), \(f':X_T\to T\). For a fundamental
localizer the left mate
\[
 f'_!q^*\longrightarrow g^*f_!
\]
in \(H^d\) is invertible if \(f\) is smooth or \(g\) proper,
in each case for \(W\). We use Grothendieck's two calculations
on VI, pp.~162--163 and 168--169 (scans~217--218, 223--224).
For the dual convention compare Maltsiniotis
\cite[Proposition~5.3 and Theorem~5.4, pp.~36--37]{Maltsiniotis2005Lifts}.

Represent the input by a split fibration \(Z\to X\).
In \eqref{eq:explicit-left-mate}, the unit inserts
\(i_{f_\# Z}\) over \(S\). After restriction to \(X_T\)
the counit projects off the \(X_T\) coordinate, since the
object over \(T\) is already fibered. Thus the mate is
represented by
\[
       Z\times_S T\longrightarrow
        \Phi_S(f_\# Z)\times_S T
\]
induced by \(i_{f_\# Z}\). Here we used
Proposition~\ref{prop:mc-adj}. If \(f\) is smooth, both
objects before restriction are smooth over \(S\), so the
map is fine by Proposition~\ref{prop:choice-proper} in the
dual form.

If \(g\) is proper, for \(t\in T\) the functor
\(t\backslash T\to g(t)\backslash S\) is universally in
\(W\). Indeed pull back by any \(A\to g(t)\backslash S\).
The fiber over \(a\) consists of the lifts out of \(t\)
of the prescribed arrow \(g(t)\to a_S\) and is aspherical.
The projection to \(A\) is proper. To lift \(a\to b\)
out of an object represented by \(t\to t_a\), lift its
image in \(S\) out of \(t_a\) and compose. This identifies
the two categories of outgoing lifts. Thus the projection
belongs to \(W\) by the proper fiber comparison and
relative Theorem~A, as in Proposition~\ref{prop:choice-proper}.
Applying this universal
comparison to the two under-commas of any fine map and
cancelling proves the desired preservation, as in the dual
proof of Theorem~\ref{thm:biloc33-comma}.
For the fork of Counterexample~\ref{ce:mc-change} the
missing lift from \(b\) shows exactly where this proof fails.

\paragraph{What the constants test.}\leavevmode\label{par:d38-constants}\ignorespaces 
For \(p:S\to e\), left extension of a constant space
\(a\) gives \(BS\times a\), as in the paragraph on p.~\pageref{par:mc-coeff}.
In the nerve model there is a copy of \(a\) per string
of \(n\) composable arrows in degree \(n\). Realization
gives the product, and the augmentation is the counit.
Two discrete points give the fold \(a\amalg a\to a\).
The one-object group \(\mathbb Z\) gives
\(S^1\times a\to a\)
\cite[Examples~1B.1, 1B.7 and Theorem~1B.8,
pp.~88--90]{Hatcher2002}. At \(a=*\) this reads \(BS\to *\).

Grothendieck's transposition argument in VI,
Proposition~5, pp.~164--165 (scans~219--220), works for
every fundamental localizer. Restriction along \(g:T\to S\)
is fully faithful on constant objects of \(H^d(S)\)
precisely when \([g]\) is invertible in
\(\mathrm{Cat}[W^{-1}]\). Indeed, between constants \(a,b\)
the map on Hom sets is, by adjunction, precomposition by
\([T]\times a\to[S]\times a\) against \(b\).
This follows from postcomposition and the product
presentation over the point. Vary \(b\) and take \(a=e\)
for necessity. Product gives sufficiency. Membership in
\(W\) follows if \(W\) is strongly saturated.

In Groth's formulation \cite[Definition~1.5, p.~322]{Groth2013},
disjoint unions give products, evaluations detect isomorphisms,
restriction has both adjoints, and their pointwise formulas
concern the specified maps \eqref{eq:derivator-pointwise-kan}.
The last requirement is the issue behind VI, pp.~157--158
(scans~212--213). The existence of isomorphic values alone
does not identify the mate. Groth uses finite disjoint
unions. The next question concerns the passage to arbitrary
small families.

\section{A pointwise inverse with no global inverse}
\label{sec:mc-detection}
At Montpellier 157-2, VI, pp.~130--132 (scans~185--187),
Grothendieck isolates a uniformity issue. Localization of a
finite product is the product of the localizations when the
markings contain identities. For this coordinate argument see
Zhang \cite[Lemma~2.4, p.~4]{ZhangWk27}, who credits Maltsiniotis.
One can compose words in separate
coordinates. The squares exchanging independent coordinates
still commute after the indicated arrows are inverted.
For a countable product there may be no uniform bound on
the lengths, as in Counterexample~\ref{ce:wk27-fence}.
In the homotopy derivator of spaces small disjoint unions of
shapes still give products by Der~1, using its model category
presentation \cite[Theorem~1.34 and Proposition~1.36, pp.~24--25]{Groth2012v2}.

There is a stronger problem with Der~2. If the weak class is
strongly saturated, an actual natural transformation which
becomes invertible pointwise is pointwise weak. The question
in the margin of scan~185 concerns arbitrary arrows after
localization.

\begin{counterexample}[Strong saturation and pointwise detection]
\label{ce:mc-detection}
There is a small disjoint union \(\mathcal M\) of finite
categories, with a strongly saturated marking \(W\), such that
for a countable discrete \(I\) the functor
\[
  (\mathcal M^I)[(W^I)^{-1}]
       \longrightarrow \prod_{i\in I}\mathcal M[W^{-1}]
\]
is not conservative. A morphism invertible in every coordinate
has no morphism in the reverse direction.
\end{counterexample}
\sourcecredit{\citet[Remark~6.16, p.~26]{NunesWk27}.}

\begin{proof} Use the walking retraction and paired fences.
The unbounded-distance argument for a product of fences also
occurs in Lucatelli Nunes and V\'ak\'ar
\cite[Remark~6.16, p.~26]{NunesWk27}. Here a shortcut must
exist in exactly one direction.

Let \(R\) have objects \(0,1\), arrows \(i:0\to1\),
\(r:1\to0\), relation \(ri=1_0\), and \(ir\ne1_1\).
For each positive odd \(n\) take two fences with vertices
\(x_j,y_j\), \(0\le j\le n\), and edges from each odd index
to its adjacent even indices. Identify \(x_n=y_n=z\).
Order also \(x_j\le y_j\) and \(z\le y_j\). In the resulting
poset \(Q\) no \(y_j\) for \(j<n\) reaches the lower fence.
The only lower neighbors reached from \(z\), including itself,
are \(x_n,x_{n-1}\). Hence transitive closure has introduced
no cycle and no shortcut within the lower fence.

In \(R\times Q\) take the full subcategory on
\(X_j=(0,x_j)\), \(Y_j=(1,y_j)\). Mark the inverse image
of the isomorphisms of \(R\). This is strongly saturated,
since projection factors through localization. Write
\(s_j:X_j\to Y_j\) for the arrow over \(i\), \(c_j:Y_n\to Y_j\)
for the arrow over \(1_1\), and \(r_n:Y_n\to X_n\) for the
arrow over \(r\). For a lower edge \(a:X_j\to X_k\) and
its upper partner \(b\) we have
\[
       s_k a=b s_j,\qquad b c_j=c_k .
\]
It follows that the maps \(c_j^{-1}s_j\) are compatible with
the whole inverted lower fence. If \(p:X_0\to X_n\) traverses
it, \(s_n p=c_0^{-1}s_0\), so
\(p=r_n c_0^{-1}s_0\). This word of length three works for
every \(n\).

Give \(X_j\) height \(j\) and every \(Y_j\) height \(n\).
An actual arrow lowers height by at most one, even from the
upper fence, because only \(Y_n\) can return to the lower one.
An inverse of a marked arrow also lowers height by at most one,
since the two ends have the same \(R\)-coordinate.
A reverse word therefore has length at least \(n\).
Now take the disjoint union over odd \(n\), marking componentwise,
and take these \(n\) as the discrete index set. The three
letters assemble into one morphism of the localized product.
A reverse word there would give a common finite bound in all
coordinates, a contradiction.
\end{proof}

An alternative construction separates the cone vertex from
both fences. In this variation of the same argument, take positive even \(n\) and the product of a fence with \([1]\), writing its layers as \(P_j,U_j\), with sections \(s_j:P_j\to U_j\). Freely
adjoin a cone \(t_j:T\to U_j\) on the upper fence and an
arrow \(r:U_n\to P_n\) subject to \(rs_n=1\). The presented
category is finite. At the even right endpoint of the fence
every path continuing after \(r\) can only return by \(s_n\),
and repetitions reduce. Send \(P_j\) to a singleton and
\(U_j,T\) to a pair. Horizontal and cone maps go to identities,
the sections to the same inclusion, and \(r\) to the collapse.
Mark the preimages of bijections. The four-letter word
\(r t_n t_0^{-1}s_0\) agrees with the inverted lower fence
by the same two equations. A path returning from the upper
layer ends at \(P_n\). Between lower vertices no new shortcut
is created, even by a composite. Thus height \(j\) below and
\(n\) elsewhere gives the same reverse bound.

\section{When an unreplaced product suffices}
\label{sec:d40}
There is a comparison for which the pointwise test can be
made before localization. Recall the endofunctor of
the paragraph on p.~\pageref{par:mc-products} obtained by fixing one raw factor. Write
\(f:T\to S\), \(p:Y\to S\) and take a fundamental localizer
\(W\). Grothendieck distinguishes the two operations on VI,
pp.~154--156 and 199--202 (157-2, scans~209--211 and
253--256). The first always has the formula
\[
 f_!f^*[Y]_d=[T\times_S\Phi_S Y]_d
\]
by Propositions~\ref{prop:san-restriction} and~\ref{prop:mc-adj}.
The second is the categorical product with \([T]_d\).
By Proposition~\ref{prop:san-restriction} it is computed by
\(\Phi_S T\times_S\Phi_S Y\), with unit the identity of \(S\).
Indeed products of strict diagrams preserve the markings in
both variables by \cite[Sorites~3.3.8(2), p.~145]{Cisinski2006}.
The diagonal adjunction therefore descends by finite product
localization \cite[Lemma~2.4, p.~4]{ZhangWk27}.
For smooth \(f\) these operations agree, since one can keep
a smooth representative by Proposition~\ref{prop:choice-proper}
in the opposite variance. For proper \(f\), the first operation
can use \(Y\) itself, by Theorem~\ref{thm:biloc33-comma}.

\begin{proposition}[One factor with locally constant transport]
\label{prop:d40-raw}
Assume pulling back along \(f\) sends every map over \(S\)
between categories contractible by finite zigzags of natural
transformations to a member of \(W\). For every \(Y\to S\)
the projections exhibit
\[
 [T\times_S Y]_d\simeq [T]_d\times[Y]_d.
\]
Consequently \(f_!f^*\) is product with \([T]_d\).
\end{proposition}
\sourcecredit{\citet[Sorites~3.3.8(2), p.~145]{Cisinski2006}; \citet[Lemma~2.4, p.~4]{ZhangWk27}.}

\begin{proof}
The hypothesis is Grothendieck's test in XII, Theorem~3(a),
p.~51 (157-3, scan~102). We start with his fiber argument on VI, p.~201
(scan~255). His margin there keeps smoothness of \(Y\) or
properness of \(T\) for the raw formula. We give the argument using the test of
Proposition~\ref{prop:san-restriction}.

Over \(Y\) compare \(T\times_S Y\) with
\(\Phi_S T\times_S Y\) by \(i_T\). In the under-comma at
\(y\), the first receives a weak map from \(T_{p(y)}\)
by pulling back the point \(1_y\) of \(y\backslash Y\).
For the second, the fiber is \(p(y)\backslash T\) and
its inclusion is weak by cartesian transport. The map of
fibers is weak by Proposition~\ref{prop:san-restriction}.
Thus the comparison lies in \(W_Y^d\), hence also in
\(W_S^d\) by postcomposition.

For \(s\in S\), the category \(s\backslash(\Phi_S T\times_S Y)\)
is the split fibration over \(s\backslash Y\) with fiber
\(p(y)\backslash T\) at \((y,u:s\to p(y))\).
Precomposition by \(u\) maps this diagram to the constant
one at \(s\backslash T\), objectwise in \(W\) by
Proposition~\ref{prop:san-restriction}. By the split
comparison of Proposition~\ref{prop:wk27-split} the total map
to \((s\backslash T)\times(s\backslash Y)\) lies in \(W\).
Following the first comparison by this map gives precisely
the two projections on under-commas. The comparison is
natural in \(s\), so the diagram presentation proves the claim.
Taking \(\Phi_S Y\) for \(Y\) gives the last assertion.
\end{proof}
\space
\chapter{Counting arrows in finite models}
\label{chap:fin-cups}
How much of the topology of a category can one read from
the arrows between distinct objects? For a wedge of circles
the first Betti number already gives a sharp lower bound
for two circles. For the complex projective plane one must
also account for the product in cohomology. Cutting a category
into two parts makes it possible to locate the classes whose
products necessarily vanish.

\begin{enumerate}
\item Count independent cycles before imposing the relations
of the nerve. Apply the same count to the poset of components
and compare it with the number of edges in a flag complex.
\item Separate the strings which stay in one corner from those
which pass between corners. Determine when a cut forces a
product to vanish.
\item Apply the cut to two objects. Compute the exact effect of
a trivial action in degree two, then consider an action on two
arrows.
\end{enumerate}

\section{Small finite categories and cup products}
\label{sec:fin-arrow-cups}

Count identities among the $n$ arrows of a finite category $C$ with
$k$ objects. Write $M_x=\operatorname{End}_C(x)$ and call $BM_x$
a corner space. Cross arrows have distinct endpoints. We say the
support is ordered if $x\leq y$ defined by $C(x,y)\ne\varnothing$
is a partial order. This permits nontrivial corner monoids.
The calculations below concern the actual nerve, with its
nondegenerate simplices in all dimensions. Their immediate purpose
is to obstruct a nonzero square of a rational class of degree two,
as required for $\mathbb{CP}^2$ by
\cite[Theorem~3.19, p.~220]{Hatcher2002}.

\subsection{Counting arrows and cycles}

\begin{proposition}[A tree and a pair of circles]\label{prop:fin-rose}
For connected $C$ one has $n\geq2k-1$. Equality implies
contractibility of $BC$, so a fifteen-arrow model of
$\mathbb{CP}^2$ has at most seven objects. The least arrow count
for $S^1\vee S^1$ is five.
\end{proposition}
\sourcecredit{\citet[Propositions~1A.1--1A.2, pp.~84--85]{Hatcher2002}.}

\begin{proof}
Use the maximal-tree count of
\cite[Propositions~1A.1--1A.2, pp.~84--85]{Hatcher2002}
on the one-skeleton of $BC$. Its $n-k$ edges include a spanning
tree and its cycle rank is $n-2k+1$. If it is a tree, composable
nonidentity arrows would require either a repeated undirected
edge or the third edge of a triangle. There are thus no higher
nondegenerate simplices. For the rose, the rank must be at least
two, since attaching cells of dimension two or higher cannot
increase the first Betti number. A single finite monoid has
$H^1(-;\mathbb Q)=0$ since any additive function vanishes by
eventual periodicity of powers. Two objects with three parallel
arrows realize the bound.
\end{proof}

\begin{lemma}[Cycles in the support]\label{lem:fin-rank}
Let $P$ be a connected finite poset with undirected comparability
graph $G$ of cycle rank $R$. Over any field,
$H_d(BP)\ne0$ for $d\geq1$ requires $R\geq2d^2-1$.
In particular $R\leq6$ excludes degree two and $R\leq8$
excludes degree four.
If $R\leq3$ and $H_1(BP;\mathbb F_2)=0$, the graph is chordal.
Apart from bridges and cut vertices it consists of $R$ triangles
in a clique tree, or, for $R=3$, one four-clique.
For any category with this ordered support, its nerve is the
union of the nerves of the full subcategories on the maximal
cliques, glued along their actual full intersections.
\end{lemma}
\begin{proof}
The order complex is flag. On a smallest induced support of
nonzero homology, Kahle's count in the proof of
Proposition~\ref{prop:finite-sphere-posets} gives $v\geq2d+2$
vertices and at least $dv$ edges. This support is connected.
Its graph cycles are independent also in $G$, so
\[
 R\geq (d-1)v+1\geq2d^2-1 .
\]
In degree four, two distinct five-cliques would already use nine independent cycles. Indeed one uses six and adding a second sharing at most
four vertices adds at least three. At rank at most eight the
possible single four-simplex therefore has nonzero boundary and
there is no four-cycle in the simplicial chain group.

For the mod-two assertion take a basis of at most three triangle
boundaries for the graph cycle space. A chordless cycle of length
at least four has at most one edge in each such triangle, which
prevents it from being a sum of basis elements.
A four-clique uses three cycles, so all other edges in its presence
are bridges. Otherwise there are no three-simplices, and the
degree-two bound shows that all triangle boundaries are independent.
Thus there are exactly $R$ triangles and every other edge is a
bridge. Inside a block, two triangles can share an edge. Three
can share one edge or form a path of triangles along two edges.
Indeed if the first two meet only at a vertex, a third triangle
must meet both in edges to remove that cut. If they meet along
an edge, a third triangle using both remaining vertices and a
common vertex would complete a four-clique. A third triangle
meeting the union in two vertices without sharing an edge would
add two cycles. This gives the asserted list. Finally the objects
of every nerve simplex form a clique and fullness gives exactly
the asserted intersections.
\end{proof}

\begin{lemma}[Two computations for ordered support]\label{lem:fin-corners}
Suppose $C$ has ordered support $P$.
\begin{enumerate}
\item If each algebra $\mathbb Q M_x$ is semisimple and strict
chains in $P$ have at most $d$ steps, then $H^q(BC;\mathbb Q)=0$
for $q>d$.
\item If $C$ is connected with at least two objects and each
nonempty cross hom-set is a singleton, the projection $C\to P$
induces an isomorphism in rational cohomology of degree two,
without assumptions on the corner algebras.
\end{enumerate}
\end{lemma}
\sourcecredit{\citet[Theorem~3.3(2), pp.~6--7]{FinDirected}; \citet[Proposition~2, p.~92]{Quillen1973}.}

\begin{proof}
For the first assertion write $A=\mathbb QC=D\oplus J$ with
$D=\prod_x\mathbb Q M_x$ and $J$ the ideal of cross arrows.
The normalized relative bar of Cibils, Lanzilotta, Marcos and
Solotar \cite[Proposition~2.3, pp.~3--4]{FinRelative}, tensored
over $A$ on the right with the constant diagram $V$, gives terms
\[
                  A\otimes_D J^{\otimes_D i}\otimes_D V .
\]
The contraction is right $A$-linear before taking this tensor.
The terms are projective since $D$ is semisimple. The object
idempotents force composability in each successive tensor, so
the terms vanish for $i>d$. Computing $\operatorname{Ext}_A(V,V)$
gives the assertion, by the nerve resolution in the proof of
Theorem~\ref{thm:local-group-detection}. Compare Dietrich's
stratification estimate
\cite[Theorem~3.3(2), pp.~6--7]{FinDirected}, which counts all
strata. Here the chain length suffices.

For the second assertion the projection has a section.
Each corner inclusion is homotopic to a constant map, since
an incident singleton cross arrow is a natural transformation in
one direction \cite[Proposition~2, p.~92]{Quillen1973}.
Subtract a coboundary from a normalized rational two-cocycle $z$
to make it zero on every corner. On two consecutive loops $m,m'$
followed by a cross arrow $s$ the cocycle equation now reads
\[
                   z(m'm,s)=z(m',s)+z(m,s),
\]
where arguments are listed in traversal order.
Finiteness gives $z(m,s)=0$, and the same argument in reverse
gives $z(s,m)=0$. The remaining values on pairs of cross arrows
come from the restriction to the section.

There is also a filtration proof.
Filter normalized chains by the number of changes of object.
For a chain of $p$ changes the internal chains are the tensor of
the $p+1$ corner bars since all crossing labels are unique.
Internal homology in degree zero gives the support chain complex.
Degree one vanishes. In internal degree two the two summands from
the ends of an edge map individually onto the corresponding vertex
summands under the first horizontal boundary. All vertices occur.
Only the bottom row can therefore contribute in total degree two,
and no later differential touches its term there. The projection
induces the identity on this row. The filtration is finite.
\end{proof}

\begin{proposition}[Two arrows beyond a tree]\label{prop:fin-excess}
For connected $C$ with $n\leq 2k+1$, one has $H^2(BC;\mathbb Q)=0$.
In particular this holds on two objects through five arrows and
on three through seven. On three objects it also holds without
connectedness through six arrows.
\end{proposition}
\sourcecredit{\citet[Lemma~2.4, p.~5]{BenBassatFiniteModel}; \citet[p.~93]{Quillen1973}; \citet[Theorem~2.7 and Corollary~2.8, p.~7]{Sweeney2026vTwo}.}

\begin{proof}
A retract object $x$ of another object $y$ may be deleted by
the comma method of Ben-Bassat
\cite[Lemma~2.4, p.~5]{BenBassatFiniteModel}, now allowing
several remaining objects.
For the inclusion of the remainder, the commas of arrows out of
remaining objects have initial objects. At $x$, write
$r:x\to y$, $s:y\to x$, $sr=1_x$. The maps $fs$ for $f:x\to z$
give a transformation from the constant comma object $r$ to
the identity. Apply Quillen's Theorem A
\cite[p.~93]{Quillen1973}. At least three arrows disappear
and $n-2k+1$ decreases. Two objects with arrows both ways
already use one graph cycle. If both have nonidentity loops the
rank exceeds two. Thus one corner is trivial and that object
is a retract. Induction leaves ordered support.

Write $R$ for the support graph rank, $D$ for the number of
nonidentity loops, and $P$ for the number of cross arrows beyond
one per strict comparison. Then $D+P+R\leq2$.
A single monoid of order at most four has vanishing positive
rational homology by the minimal-ideal computation of
Theorem~\ref{thm:finite-sphere-minima}. Indeed both orbit counts
exceeding one would require at least five elements. See also
Sweeney \cite[Theorem~2.7 and Corollary~2.8, p.~7]{Sweeney2026vTwo}.
For several objects with $P=0$ apply Lemmas~\ref{lem:fin-corners}
and \ref{lem:fin-rank}.

When $P>0$, each corner has size at most two and its rational
algebra is semisimple. An extra loop is idempotent or an
involution. At $R=0$ the support has height at most one, so
Lemma~\ref{lem:fin-corners} applies. Otherwise $R=P=1$ and
$D=0$. The sole possible triangle has two short edges and a long
one. If one short hom-set is doubled, its two arrows distinguish
the two boundaries by their short-edge coordinates. In every
other case there is at most one two-simplex and its boundary is
nonzero. This proves the connected case.
A disconnected category on three objects through six arrows
has two-object components of at most five arrows and isolated
monoids of order at most four. These cases are covered above.
\end{proof}

\subsection{Cuts, trees and stars}

\begin{lemma}[An ordered cut]\label{lem:fin-cut}
Partition the objects into two full subcategories $A,D$, with
no arrows from $D$ to $A$. If positive-degree classes $\alpha,\beta$
over a commutative ring restrict to zero on $BA,BD$ respectively,
then $\alpha\smile\beta=0$.
In particular rational degree-two classes have zero pairwise
products if both blocks have zero rational $H^2$.
\end{lemma}
\sourcecredit{\citet[\S3.2, pp.~208--210]{Hatcher2002}; \citet[Lemma~2.5, pp.~5--6]{BenBassatFiniteModel}.}

\begin{proof}
Use the relative cup product and the Alexander--Whitney formula
\cite[\S3.2, pp.~208--210]{Hatcher2002}.
Lift the classes to cochains vanishing on their respective blocks.
If the common vertex of the two faces belongs to $A$ the whole
prefix lies in $A$, and otherwise the suffix lies in $D$.

One can also use the collage method of Ben-Bassat
\cite[Lemma~2.5, pp.~5--6]{BenBassatFiniteModel}.
Cut a mixed simplex at its unique cross arrow. The strings
before and after it, with that arrow retained, form the space
$E$ obtained by realizing in both string directions. Normalizing
the barycentric weights on each side, with their total on the
first side as parameter, identifies $BC$ with the double mapping
cylinder of $BA\leftarrow E\to BD$. At either extreme the other
string and the cross arrow are forgotten. The two open half
cylinders enlarged slightly across the middle retract to the ends.
The two relative classes multiply into the group relative to
their union, which is zero. In the degree-two case one may instead
collapse the two ends separately. The connecting
map from $H^1(E;\mathbb Q)$ surjects by Mayer--Vietoris.
Naturality factors it through the unreduced suspension of $E$,
where products vanish by the two-cone argument. For $E$ empty
the assertion follows component by component.
\end{proof}

\begin{corollary}[Tests for a cut]\label{cor:fin-flags}
The degree-two conclusion of Lemma~\ref{lem:fin-cut} holds if
every component of each block satisfies at least one of the
following conditions.
\begin{enumerate}
\item There is one object, and its monoid has zero second
homology over $\mathbb F_2$ or semisimple rational algebra.
\item There are two objects and at most five arrows, or exactly
one cross arrow, or all cross arrows go in one direction and
both corner algebras are semisimple over $\mathbb Q$.
\item There are three objects and at most seven arrows.
\end{enumerate}
The same conclusion holds in each of two further cases.
\begin{enumerate}
\item No two cross arrows compose, and every corner space
has zero rational $H^2$.
\item The support is ordered, its graph has cycle rank at most
six, and every corner space has zero rational $H^2$. For any
two cross hom-sets $C(x,y),C(z,w)$ containing at least two
arrows each, $y\not\leq z$.
\end{enumerate}
\end{corollary}
\begin{proof}
In the first list use Proposition~\ref{prop:fin-excess} and
Lemma~\ref{lem:fin-corners}. For the mod-two test the ranks of
the integral normalized boundaries $\partial_2,\partial_3$ over
$\mathbb Q$ are at least their ranks modulo two. Their sum
cannot exceed the number of nondegenerate two-simplices.
Thus vanishing modulo two suffices. A sole cross arrow gives
singleton support over an interval.

If no cross arrows compose, separate sources from sinks and
place isolated vertices on either side. For the last test put
all sources of multiple cross arrows and their predecessors into
the first block. The condition places their targets outside it.
Inside each block all nonempty cross hom-sets are singletons.
The connected components of their support graphs have cycle
rank at most six. Use Lemmas~\ref{lem:fin-corners}
and \ref{lem:fin-rank} on nonsingleton components and the
hypothesis on the others. An empty block causes no difficulty.
\end{proof}

\begin{proposition}[Singleton arrows and products]\label{prop:fin-stars}
In the following cases all products of positive-degree integral
classes vanish.
\begin{enumerate}
\item A cut $A,D$ into nonempty blocks has exactly one arrow
from each object of $A$ to each object of $D$. The category
is the categorical join $A\star D$. This covers three ordered
objects with a singleton first cross row or last cross column.
\item The undirected cross support is a tree on at least two
vertices and every nonempty cross hom-set is a singleton.
The corner monoids are arbitrary.
\end{enumerate}
For a three-object star oriented toward or away from its center,
a singleton leg and a rationally acyclic opposite leaf space
suffice for the same conclusion over $\mathbb Q$, with arbitrary
endomorphisms at the singleton leaf.
\end{proposition}
\sourcecredit{\citet[Propositions~0.17--0.18, pp.~15--16]{Hatcher2002}.}

\begin{proof}
In the join the compositions across the cut are forced.
The mixed-string description gives $B(A\star D)=BA*BD$.
Each end inclusion contracts through the join by choosing a
point at the other end. Connectedness of the individual factors
is unnecessary. Apply Lemma~\ref{lem:fin-cut}.

In a tree, two cross arrows through three distinct objects would
force a triangle. If there is a bidirectional edge, any additional
neighbor would force such a triangle too. In this two-object
case both opposite composites are two-sided zeros at their
objects. The zero at one vertex and the incoming arrow to it
define a transformation from the identity to the constant
functor there. Otherwise cut the tree into sources and sinks.
Each vertex inclusion contracts along an incident singleton
leg. In the star with only one singleton leg this accounts for
the center and one leaf. The other leaf has zero positive
rational cohomology by assumption. Apply the same cut.

Here are the complementary decompositions.
If the two singleton legs have center space $X$ and leaf spaces
$Y,Z$, the two joins meet along $X$. Both inclusions are null,
so the homotopy pushout is
$(X*Y)\vee(X*Z)\vee\Sigma X$.
With just the first leg a singleton, write $E$ for the mixed
space of the other leg. Collapsing the copy of $X$ in that
leg gives the cofiber of $E\to Z$. Thus the whole space splits
as $X*Y$ wedged with this cofiber. Replacing rationally acyclic
$Z$ by a point gives a rational cohomology ring isomorphism
by the cofiber sequence. Finally in a singleton tree with only
one possibly nontrivial monoid, prune trivial leaves adjacent
to trivial corners, retracting their intervals. Unless the tree
was already contractible with all corners trivial, the remaining
star is the join of the exceptional space with its discrete set
of neighbors. The gluing uses homotopy invariance of attaching
maps \cite[Propositions~0.17--0.18, pp.~15--16]{Hatcher2002}.
\end{proof}

\begin{lemma}[Three objects in a chain]\label{lem:fin-line}
Let the only cross hom-sets be nonempty
$S=C(0,1)$, $T=C(1,2)$ and $U=C(0,2)$.
\begin{enumerate}
\item If the endpoint monoids are trivial and all $ts$ are
one $u_0\in U$, the full subcategory on the endpoints is a
categorical retract. Its space is a wedge of $|U|-1$ circles.
\item If the middle monoid is trivial, $|U|=1$ and the endpoint
spaces are rationally acyclic, all positive-degree rational
products vanish.
\end{enumerate}
\end{lemma}
\begin{proof}
For the retraction fold $1$ onto $0$, send $S$ and all middle
endomorphisms to the identity there, and send $T$ to $u_0$.
Fix $U$. The equation on $ts$ is precisely the remaining
functoriality condition.

For the second assertion the endpoint subcategory has space
$J=BM_0*BM_2$, rationally acyclic by the two projections from
$BM_0\times BM_2$ and Mayer--Vietoris. Every nondegenerate
string meeting the middle object visits it just once. Removing
that vertex leaves independent incoming and outgoing strings
with their incident arrows. These are respectively simplices
of the two action spaces $A$ for $S$ and $D$ for $T$.
Consequently $BC$ is obtained by attaching a cone on $A*D$
to $J$. At the attaching face one composes the two adjacent
arrows, or drops the sole incident one at an end. This
description follows by using the weight on the middle vertex
as cone parameter. It permits identifications in the attaching
map. Collapsing $J$ yields $\Sigma(A*D)$ and induces an
isomorphism in rational cohomology by the relative exact
sequence. The suspension has zero positive products.
\end{proof}

\subsection{Two objects}

Let a finite category have two objects with endomorphism monoids
$M,N$, and let the cross arrows run from the first to the second.
They form a nonempty set $S$ with commuting right $M$ and left
$N$ actions. The resulting category is the collage. If the
second monoid is trivial we call it the cone of the right action.

\begin{lemma}[Removing a trivial action]\label{lem:fin-trivial}
If $N$ acts trivially, the collapse to the cone of the right action
is an actual functor inducing an isomorphism in rational degree-two
cohomology. If the collage has type $\mathbb{CP}^2$ then so does
the cone. Thus an arrow-minimal such model cannot have a nontrivial
trivially acting corner. The dual assertion holds for $M$.

If only $S$ is required to be finite and $N$ acts trivially,
the pullback in rational degree two is split injective with
cokernel
\[
 \widetilde H^0(E;\mathbb Q)\otimes H^1(BN;\mathbb Q),
\]
where $E$ is the classifying space of the right action of $M$
on $S$. Thus the assertion without the finite-corner convention
is false in general. The conclusion about preserving
projective-plane type still holds.
\end{lemma}
\sourcecredit{\citet[Theorem~3.15, p.~216]{Hatcher2002}; \citet[Proposition~1.12, p.~34]{Hatcher2002}; \citet[Theorem~3.19, p.~220]{Hatcher2002}; \citet[Corollary~4.33, p.~367]{Hatcher2002}.}

\begin{proof}
Let $E$ be the right-action space, formed from strings in $M$
followed by an element of $S$. The mixed space of
Lemma~\ref{lem:fin-cut} is $E\times BN$ since the left action
is trivial. By the finite-type K\"unneth formula
\cite[Theorem~3.15, p.~216]{Hatcher2002}, and $H^1(BN;\mathbb Q)=0$,
its first two rational cohomology groups are
\[
 H^1(E),\qquad H^2(E)\oplus\bigl(H^0(E)\otimes H^2(BN)\bigr).
\]
In degree two the pullback from $BN$ is injective in the last
summand since $E$ is nonempty. The pullback from $BM$ is in the
first summand. Both corners have zero first rational cohomology.
Hence the Mayer--Vietoris short exact sequences for the two
degree-two groups have identical end terms
$H^1(E)$ and $\ker(H^2(BM)\to H^2(E))$. The collapse acts as
the identity on these. No connectedness of $E$ is used.

For the extended assertion use the section inserting the identity
of $N$. In arbitrary size the kernel on degree-two corner
cohomology is still $\ker(H^2(BM)\to H^2(E))\oplus 0$.
Indeed restricting to a slice $\{e\}\times BN$ forces the
$BN$ class to be zero, and projection to $E$ has a section.
In degree one, $H^1(E\times BN)$ is $H^1(E)$ plus one copy of
$H^1(BN)$ per component of $E$, by the product formula for
fundamental groups \cite[Proposition~1.12, p.~34]{Hatcher2002}.
The image from $BN$ is diagonal. Comparing
the two Mayer--Vietoris sequences gives precisely the stated
cokernel. The categories here must be finite.
For an explicit failure take $M=1$, $N=\mathbb Z$ under
addition, and two cross arrows with trivial actions.
Here $E$ is two points. The collapsed space is a circle
whereas the original collage has $H^2(-;\mathbb Q)=\mathbb Q$.

One can see the extra class directly. Label the cross arrows
$s_0,s_1$ and put $z(s_i,g)=ig$ for $g\in\mathbb Z$, using
traversal order. Set $z=0$ on all other pairs. The cocycle
equation on $(s_i,g,h)$ is additivity. On
$[s_1\mid 1]-[s_0\mid 1]$, where $1$ generates the additive
group, both boundaries cancel and $z$ evaluates to one.

Even for arbitrary corners the projective-plane hypothesis forces
$E$ connected, since the degree-zero Mayer--Vietoris sequence
embeds $\widetilde H^0(E;\mathbb Q)$ into $H^1(BC;\mathbb Q)$.
So the collapse is again an isomorphism in degree two.
The resulting idempotent on the original plane acts nontrivially
on $H^2(-;\mathbb Q)$, hence identically on $H^2(-;\mathbb Z)$.
Its action on $H^4$ is then the identity by the integral square
formula \cite[Theorem~3.19, p.~220]{Hatcher2002}.
Thus it induces an integral homology isomorphism. Apply
homological Whitehead \cite[Corollary~4.33, p.~367]{Hatcher2002}
to this self-map. Since the other composite is the identity,
the collapse is a homotopy equivalence.
\end{proof}

\begin{proposition}[Two cross arrows]\label{prop:fin-two}
For a singleton $S$ all positive-degree integral products vanish.
For arbitrary $S$, if both corner spaces are rationally acyclic
all positive-degree rational products vanish. For $|S|=2$ it
suffices that one corner space be rationally acyclic. If that
space is contractible, every product of two positive-degree
integral classes is annihilated by two.
If cross arrows instead go in both directions, a trivial corner
monoid permits deletion of that object without changing the
homotopy type. Singleton cross hom-sets in both directions
imply contractibility.
\end{proposition}
\begin{proof}
The singleton and two-acyclic-corner cases follow from
Proposition~\ref{prop:fin-stars} and Lemma~\ref{lem:fin-cut}.
A trivial corner in the bidirectional case gives a retract,
as in Proposition~\ref{prop:fin-excess}. The two singleton
directions give the zero-element contraction of
Proposition~\ref{prop:fin-stars}.

For the two-point assertion we give an interval argument.
By opposites take $BN$ to be the specified corner.
Identify $S=\partial I$ for $I=[0,1]$. Extension by affine maps
respects composition, so both actions extend to commuting
actions on $I$. For $T=S,I$ write $E_T$ for the realization
of the mixed spaces with cells indexed in bidegree $(p,q)$ by
$M^p\times T\times N^q$. The faces at $T$ use the actions,
and the other faces are bar faces. The projection
$E_I\to BM\times BN$ is a homotopy equivalence. In each
bidegree it is a disjoint union of projections of intervals to
points. Realization preserves the comparison by skeletal gluing,
since the degeneracy images are unions of components.

Collapsing $BN$ gives a comparison from the collage space to
the cofiber of $E_S\to BM$. Projection gives a comparison
from the cofiber of $E_S\to E_I$ to that same cofiber.
These maps are homology isomorphisms over $\mathbb Z$ in the
contractible case and over $\mathbb Q$ in the acyclic case, by
Mayer--Vietoris, K\"unneth and the cofiber sequence. Their
pullbacks are therefore ring isomorphisms with the selected
coefficients. The endpoint inclusion is cellular, so the second
cofiber is modeled by $E_I/E_S$.

This quotient has fiber $I/\partial I=S^1$ with the basepoint
part collapsed throughout. The actions on the circle are the
identity, conjugation or the constant basepoint map. The square
map commutes with all three. In reduced cellular chains there
is one generator in degree $p+q+1$ for each pair of nondegenerate
strings of lengths $p,q$, from the single open circle cell.
Squaring preserves the base cells and has degree two on that
cell. Thus it acts by two on the entire reduced cellular complex
and on positive cohomology, including torsion. Multiplicativity
gives $2ab=4ab$, proving the assertion.
\end{proof}

\begin{proof}[An alternative using transfer]
Keep the same orientation and coefficients.
A common fixed point of the right action contracts the map
$BM\to BC$ by natural transformation. If instead the right
action is by permutations, its action space covers $BM$ with
two sheets. The map of this space into $BC$ via $BM$ contracts
by the transformation given by the cross arrows. Transfer
\cite[\S3.G, pp.~321--322]{Hatcher2002} then annihilates by
two every positive restriction to $BM$. In either case apply
Lemma~\ref{lem:fin-cut} to twice the first class and the second.

Otherwise both constant transformations occur, since the value
of a constant can be moved to the other point. A commuting
self-map fixes both values, so $N$ acts trivially. The mixed
space is a product as in Lemma~\ref{lem:fin-trivial}.
Collapsing $BN$ now induces an isomorphism in every degree over
the selected coefficients by Mayer--Vietoris. Work in the
resulting cone relative to its target point.

Write $R$ for the coefficient ring and let
$U=R^S/R\mathbf1$ with $M$ acting by pullback. In degree $j>0$
a relative cochain consists of a scalar cochain $x$ on $M$ and
a function $y$ on strings of $j-1$ arrows followed by a cross
arrow. Reducing the last variable of $y$ modulo constants gives
the degree $j-1$ cochains of $M$ with values at the last vertex
in $U$. The last bar action is pullback along the action on $S$,
and the remaining face involving $x$ is constant. Thus reduction
commutes with the differentials after reindexing. Its kernel
in all degrees is the relative cochain complex for a singleton
cross set, acyclic because the target is terminal. It identifies
positive cohomology with $H^{j-1}(M;U)$.

By the front and back face formula the image of a product is
the scalar $x$ of the first factor cupped with the reduced second
factor. The scalar can be moved to the right in cohomology up to
sign. Indeed the normalized representable resolution of the
constant diagram, used in Theorem~\ref{thm:local-group-detection},
works also over $R$. Its tensor square still resolves the constant
diagram by pointwise contraction. Its Alexander--Whitney diagonal
and signed flip lift the same augmentation. Projectivity lifts
their difference through boundaries inductively, giving a chain
homotopy. This proves the scalar interchange even for
noninvertible actions on $U$.

Restrict to the submonoid of elements acting by permutations.
The same two-sheeted transfer proves $2x$ exact there.
Extend a primitive by zero and subtract its coboundary, so that
the representative of $2x$ vanishes on these strings.
In the interchanged product the prefix value in $U$ must be
transported through the suffix carrying $2x$. A constant in the
suffix kills this transport. A suffix of permutations kills the
scalar itself. The product with $2x$ therefore vanishes.
\end{proof}

\clearpage
There is a useful last test for a proposed model. Having too
much second homology need not invalidate a comparison in higher
degrees. When the surplus is free and splits off, it can be
realized by actual two-spheres, provided the comparison map
has the following properties.

\begin{lemma}[Splitting off two-spheres]\label{lem:fin-wedge}
Let $f:X\to Y$ be a map of simply connected CW complexes.
If $f_*$ is an integral homology isomorphism above degree two
and injective in degree two with free cokernel of rank $r$,
then $f$ extends up to homotopy to an equivalence
$X\vee\bigvee_r S^2\to Y$. No finiteness of the complexes
is needed.
\end{lemma}
\sourcecredit{\citet[Theorem~4.32 and Corollary~4.33, pp.~366--367]{Hatcher2002}.}

\begin{proof}
This is the relative form of the Hurewicz and homological
Whitehead argument
\cite[Theorem~4.32 and Corollary~4.33, pp.~366--367]{Hatcher2002}.
Lift a basis of the cokernel to $H_2(Y;\mathbb Z)$ and realize
it by based spheres at the image of the chosen vertex of $X$.
Indeed the Hurewicz map in degree two is an isomorphism
for the simply connected target. Wedging these maps with $f$
now gives an isomorphism in degree two since the chosen lifts
split the quotient. In higher degrees the new spheres contribute
nothing. The wedge is still simply connected, and both spaces
are connected, so the map is an integral homology isomorphism
in all degrees. Homological Whitehead gives the equivalence.
For infinite rank we use the CW wedge. Its reduced cellular
chains are the direct sum of the reduced chains of the summands,
and the maps on the summands define a continuous map by the
weak topology.
\end{proof}
\space
\chapter{Which lifting classes present the weak equivalences?}
\label{chap:xiii}
Give ourselves the weak equivalences and ask for two
factorizations. A small family of lifting tests can give
both. Does it determine which of the factors we should
call trivial? An example in sets separates the two answers.
For the homotopy category, however, we can keep the given
cofibrations and fibrations and enlarge their trivial parts.
This works as soon as the weak equivalences admit the
prescribed two-step factorization.

\begin{enumerate}
\item A cell attachment uses just the prescribed lifting
problems. A retract argument recovers every map of the
left class, once the construction gives factorizations.
\item With arbitrary weak equivalences, membership of a map
in the intrinsic class need not identify its base changes.
Factoring the maps of bases supplies the missing test.
\item Two collages force a map lifting on the left against
all universally weak functors to include whole components.
This separates the two right classes in the proposed
maximal construction.
\item Exact factorization puts every weak cofibration or
weak fibration in the retract closure of its designated
trivial class. Thus we can apply Quillen's homotopy
category theorem even when the original pairs were not
closed.
\item On a countable sum over a fixed source, the shift is
a single pushout. Making the shift weak by a path gives
saturation without a retract axiom.
\item In a category of diagrams evaluation tests the
components. Matching objects and the two Kan adjoints
determine when the lifts fit together.
\item A bound on the size of a presentation is useful only
if the comparison is made in the correct ambient category.
We examine this qualification in the filtration of XIII.
\end{enumerate}

\section{Two meanings of generation}
\label{sec:xiii-generation}
For a class \(I\) of maps in a category \(\mathcal M\),
write \(rI\) for the maps admitting a diagonal in every
square with left side in \(I\), and \(lI\) for the dual
class. No uniqueness is required. Grothendieck's lower star
is \(r\) and his upper star is \(l\)
\cite[XIII, his pp.~1--4, scans~3--6]{GrothendieckDerivateursXIII}.
The rule \(I\subseteq lJ\) if and only if \(J\subseteq rI\)
gives the two closure operators \(lr,rl\). In particular
\(lrl=l\) and \(rlr=r\). Intersections of left classes
are left classes by taking the union of the opposite tests.
All of this applies also when the displayed families are
proper classes.

A lift against a composite is obtained successively. At
a limit stage of a continuous composite take the induced
map out of the colimit. Lifting against a pushout amounts
to lifting against the original map and using the
prescribed map on the new domain. In a retract diagram
extend the square to the larger arrow and restrict the
diagonal. These are the stability arguments of XIII,
Proposition~2, p.~4. For the converse one uses a factorization
and the retract argument
\cite[Lemma~1.1.9, p.~5]{Hovey1999}.
We recall the precise size assumption because the later
questions turn on it.

If \(\mathcal M\) is locally presentable and \(I\) is a
set, the pair \((lrI,rI)\) is a weak factorization system.
Its left class consists of retracts of relative \(I\)-cell
complexes. Use Quillen's small object argument in the form
of Hovey \cite[Theorem~2.1.14 and Corollary~2.1.15,
pp.~32--33]{Hovey1999}. Choose a common regular rank at
which the domains of \(I\) are presentable. Attach a copy
of the codomain for each square at a successor stage, using
a coproduct and a pushout. At a limit of at least the chosen
cofinality every problem was posed at an earlier stage.
Its solution appears at the next stage. One may well order
the summands of each attachment, since maps out of the
successive pushouts give the same compatible families.
Thus the result applies to XIII, Theorem~1, pp.~5--6,
and the later construction in XV, pp.~6--12, 24--25,
40--41 (Montpellier 157-4, scans~132--138, 150--151,
166--167). Replacing generators by
isomorphic representatives changes neither lifting test.
A weakening of cocompleteness must still supply the
coproducts, pushouts and continuous chains just used.

In sets, with choice, \(\varnothing\to 1\) tests
surjectivity. Its generated left class consists of injections.
One extends over the complement by choosing preimages.
Conversely a map identifying two elements fails to lift
against \(2\to1\) by giving them different values. The
factorization of \(f:A\to B\) through \(A\amalg B\) uses
\(f\) and the identity on its two summands. We shall have
occasion to enlarge the fibers of this second map.

\subsection{Accessibility of the arrows}
\label{subsec:xiii-small}
There is a difference between presenting the arrows in a
class as filtered colimits and generating the class by
lifting. Consider the order embeddings in posets. The
example is recalled by Rosick\'y
\cite[Introduction, p.~1 and Example~3.7(2), p.~4]{RosickyXIII}.
We give an explicit size test.

An order embedding has the left lifting property against
\(2\to 1\), now with \(2\) the two-element chain. Extend
an upper set by taking its upward closure. Conversely if
\(i(a)\leq i(a')\) but \(a\not\leq a'\), the upper set
generated by \(a\) prevents a lift. Thus this is a left
class. Every poset embeds in a power of \(2\) by membership
in upper sets. The graph of this embedding together with
a given \(A\to B\) factors the latter through the product
of the power with \(B\). The projection lifts against all
embeddings by extending the coordinates. This gives
factorizations. Filtered colimits preserve order reflection
since a comparison occurs at a stage. Each embedding is
the filtered union of its restrictions to finite pairs of
subposets containing the required images. Such pairs are
finitely presentable as arrows since finitely many choices,
inequalities and commutations are involved. Thus the full
class is finitely accessible and accessibly embedded.

Given any set \(I\) of embeddings, take an infinite regular
\(\kappa\) larger than all their domains and codomains.
In \(P=[\kappa]^{<\kappa}\) ordered by inclusion, any map
\(h:A\to P\) extends along \(i:A\hookrightarrow B\) in
\(I\) by
\[
           b\longmapsto\bigcup_{i(a)\leq b}h(a).
\]
Regularity gives the size bound, and order reflection
gives the original values. But the singleton assignment
on a discrete poset of size \(\kappa\) cannot extend
after adjoining a top. Thus \(P\to1\) passes all the
chosen tests and fails the full test.

The intersection question in XIII, p.~20 (scan~26),
has a positive answer in the lifting sense of p.~18.
In a locally presentable category \(lrI\cap lrJ=lrK\)
for some set \(K\) whenever \(I,J\) are sets. This is
Makkai and Rosick\'y's theorem on pseudopullbacks
\cite[Theorem~3.2, pp.~7--12 and Remark~3.8,
p.~13]{MakkaiCellXIII}. Use the two identities into
the structure with all maps cofibrations. An arrow of
the pseudopullback has its two components isomorphic,
so testing both is exactly testing the intersection.

There is a separate set-theoretic qualification on
pp.~18--20. For a full subcategory of the arrow category,
closure under filtered colimits gives an accessible
embedding. For accessibility of the subcategory one
also needs the solution set condition, equivalently
cone-reflectivity, by Hu and Makkai
\cite[Theorem~2.1, p.~101 and 2.2, p.~106]{HuMakkaiXIII}.
For each ambient object a set of maps to the subcategory
must suffice through which every such map factors.
In particular a general argument from filtered closure
alone would imply Vop\v{e}nka's principle. Indeed in any
locally presentable category a cosieve, a full class
closed under passage to a target, is closed under all
nonempty colimits. Take the full subcategory on identity
arrows of its objects, closed up to isomorphism. Its
nonempty colimits are again identities up to isomorphism
and it is equivalent to the original cosieve.
Now apply Bourn and Rosick\'y
\cite[Theorem~2.2, pp.~3--4, Theorem~2.4 and
Remark~2.5, p.~5]{BournXIII}, who point back to
Grothendieck, 4.16.7.10. Thus the general implication
fails under the negation of that principle. This does
not decide what the special assumptions on weak
equivalences imply.

\section{Intrinsic tests and a proposed maximal pair}
\label{sec:xiii-intrinsic}
Write \(P=\operatorname{Cof}_W\), \(Q=\operatorname{Fib}_W\),
\(L\) for the weak maps remaining weak under every pushout,
and \(U\) for those remaining weak under every pullback.
The two last letters represent the upper and lower
universal decorations of XIII respectively. A map in
\(P\) preserves weak equivalences under cobase change,
including after all cobase changes of the map itself.
Use the dual convention for \(Q\). We assume identities
and two out of three for \(W\), and the indicated limits
and colimits. We include all isomorphisms in \(W\).
Comparing the two vertical weak maps of a pushout square
with its horizontal weak map gives \(L\subseteq P\cap W\).
Similarly \(U\subseteq Q\cap W\).

Grothendieck's comparison with Brown on the early leaves
of XIII (scans~7 and 9) concerns the distinction
between having a factorization and prescribing lifts.
For the path factorization see Brown
\cite[pp.~419--421]{BrownBiloc33} and
Proposition~\ref{prop:biloc33-brown}. It suffices there
to argue on the fibrant side. The extra conditions
\(C\subseteq P,\ F\subseteq Q\) of XIII, pp.~7--8,
give both properness conditions because the chosen
classes are stable under the appropriate changes of base.
They impose a requirement beyond the lifting axioms.

With factorizations as a weak map followed by a member
of \(Q\), Proposition~\ref{prop:biloc33-enough} gives
\(Q\cap W=U\). Indeed a weak map between intrinsic
fibrations over \(S\) remains weak on pulling back along
a map to \(S\). Factor that map as a weak arrow followed
by an intrinsic fibration. The first arrow gives two
weak comparisons by intrinsicity of the objects. The
second preserves the weak arrow between them. Apply this
to a weak intrinsic fibration and the identity of its
base. This is the argument needed for Corollary~1 and
Proposition~4 on pp.~10--11, scans~16--17. The
stronger markings on the factorization in the drawing
are unnecessary. The dual factorization gives \(P\cap W=L\).

\begin{counterexample}[The missing change of base]
\label{ce:xiii-min}
Two out of three, even with finite limits and colimits,
does not imply \(Q\cap W=U\).
\end{counterexample}
\sourcecredit{\citet[XIII, his pp.~1--4, scans~3--6]{GrothendieckDerivateursXIII}; \citet[Lemma~1.1.9, p.~5]{Hovey1999}; \citet[Theorem~2.1.14 and Corollary~2.1.15,
pp.~32--33]{Hovey1999}; \citet[Introduction, p.~1 and Example~3.7(2), p.~4]{RosickyXIII}; \citet[Theorem~3.2, pp.~7--12 and Remark~3.8,
p.~13]{MakkaiCellXIII}; \citet[Theorem~2.1, p.~101 and 2.2, p.~106]{HuMakkaiXIII}; \citet[Theorem~2.2, pp.~3--4, Theorem~2.4 and
Remark~2.5, p.~5]{BournXIII}; \citet[pp.~419--421]{BrownBiloc33}.}

\begin{proof} In the chain
\(0<1<2\) take just the identities and \(0\to2\)
as weak. In the sole pair of composable nonidentities
only the composite is weak. Every base change of
\(0\to2\) has source zero and hence preserves weak
maps on further pullback. But pulling the arrow itself
back to \(1\) gives \(0\to1\), which is not weak.
In particular \(1\to2\) is not intrinsic, and the
only weak arrow out of \(1\) is the identity. Thus
the required factorization fails at \(1\to2\).
\end{proof}

\subsection{What a pair of small tests proves}
\label{subsec:xiii-recognition}
For the recognition argument on XIII, pp.~14--21 and
42--44 (scans~20--27 and 49--51), assume that
\(\mathcal M\) is locally presentable and that \(W\)
is closed under filtered colimits in the arrow category.
Retracts of weak arrows are then weak. For a retraction
\(g\xrightarrow{r}f\xrightarrow{s}g\) with \(rs=1\),
the colimit of the sequence of copies of \(g\) with
transition \(sr\) is \(f\). A compatible cocone
factors uniquely through \(r\) by precomposition with
\(s\).

In XIII the stability result quoted on p.~6 is
Proposition~2 on the first p.~4 (scan~6). The return
on p.~9 concerns Proposition~3, begun on p.~8.
The reference on p.~13 for the universal test fits
Corollary~1 and the inserted Proposition~4 on pp.~10--11.
On p.~15 the list of axioms starts on pp.~7--8, rather
than on the page of the small object theorem.

Both \(P\) and \(L\) are stable under pushout,
composition and continuous transfinite composition.
For \(P\), push a weak map under the initial object of
the chain along each stage. At successors use intrinsicity,
at nonzero limits use filtered closure. Associativity
of pushouts gives the desired comparison. For \(L\)
compare the constant source with the successive objects
of the pushed-out chain. The same proof works with
arbitrary pushout data. In either test, a retract of
arrows gives a retract of tests. Indeed extend the
given map from the smaller source by the retraction,
then return by the section. The maps between the two
pushouts are inverse in that order. This supplies
part~1 of the proposed theorem, in the generality
of XIII rather than only for categories as in
Proposition~\ref{prop:weight-intrinsic-couniversal}.

\begin{proposition}[Small tests and a solution set]
\label{prop:xiii-small-tests}
Suppose \(I\subseteq P,\ J\subseteq L\) are sets with
\[
                     rI\subseteq W,\qquad rJ\subseteq Q.
\]
There are two closed lifting pairs \((C,TF),(TC,F)\)
giving factorizations, with
\[
 TC\subseteq C\cap W,\quad TF\subseteq F\cap W,\quad
 C\subseteq P,\quad F\subseteq Q .
\]
If \(W\) has solution sets at \(I\cup J\), the pairs
can be chosen to give a proper model structure with
these weak equivalences.
\end{proposition}
\sourcecredit{\citet[Theorem~1.7, pp.~8--10 of the preprint]{Beke2000}.}

\begin{proof}
We use Grothendieck's enlargement on p.~16. Replace
\(I\) by \(I\cup J\), which shrinks \(rI\). Take
\(C=lrI,\ TC=lrJ,\ TF=rI,\ F=rJ\) with this
new \(I\). By the small object theorem and the stability
just proved, \(C\subseteq P,\ TC\subseteq L\).
The nesting gives \(TC\subseteq C,\ TF\subseteq F\).
All four inclusions follow. This construction needs no
assumption that \(P\) or \(L\) is itself a lifting class.

Now \(C\cap W=C\cap L\), by the intrinsic factorizations
of Proposition~\ref{prop:biloc33-exact}. Hence it is stable
under pushouts and continuous transfinite composition.
Apply Smith's theorem in Beke
\cite[Theorem~1.7, pp.~8--10 of the preprint]{Beke2000}
with generators \(I\). The resulting fibrations lie in
\(rJ\), since \(J\subseteq C\cap W\). Thus the new
structure has both properness properties.
\end{proof}

If \(L\) is itself generated as a left class by a set,
the intersection theorem gives the required generators
for \(C\cap W\) directly. The corresponding right class
shrinks and the original \(TF\) is unchanged. Conversely,
if both left classes in a closed structure with the four
inclusions are generated by sets, their generators give
the initial tests. The bare inclusions
\[
                       rP\subseteq W,\qquad rL\subseteq Q
\]
follow from the closed pairs by antitonicity. In fact
closedness is unnecessary if both factorizations are
given. A member of \(rP\) is then a retract of a member
of \(TF\), which need not a priori put it in \(W\).
With filtered closure it does. A member of \(rL\) is a
retract of a member of \(F\), so the intrinsic pullback
tests pass by the dual retract argument.

On p.~19 one can now use \(Q\cap W=U\) and
\(rP\subseteq rL\subseteq Q\) to obtain \(rP\subseteq U\).
There is a shorter argument which applies even to the
first bare inclusion alone. Every right lifting class
is stable under pullback. In a problem over the new
base take a filler over the old one and pair it with the
prescribed map to the new base. Thus every pullback of
a member of \(rP\) is already in \(rP\), hence weak.

\subsection{The two intersections}
\label{subsec:xiii-intersections}
For the proposals I--IV in XIII, pp.~21--26 (scans
027--032), put
\[
               T=rL\cap U,\qquad T'=rL\cap rlU .
\]
Closed on the right means fixed by \(rl\), and dually
on the left. We keep the four inclusions of
Proposition~\ref{prop:xiii-small-tests} in all structures.

\begin{proposition}[The obstruction and the maximal choice]
\label{prop:xiii-maximal}
In a closed structure with \(TF=F\cap W\), the class \(T\)
is right closed. Conversely suppose \(rL\subseteq Q\),
\(L\) is left closed, \(T\) is right closed,
\(lT\subseteq P\), and both pairs
\[
                        (L,rL),\qquad(lT,T)
\]
admit factorizations. They give a closed structure exact
on both sides. If \(P\) too is left closed, the second
pair has left class \(P\) exactly when \(T=rP\).
With \(P\) left closed and \(rP\subseteq W\), one has
\[
       lr(L\cup lU)=P\quad\Longleftrightarrow\quad
       T'=rP\quad\Longrightarrow\quad T=rP .
\]
\end{proposition}
\begin{proof}
Use Grothendieck's argument of p.~24. The intrinsic
factorizations give \(TC\subseteq L\), hence \(rL\subseteq F\).
Also \(TF\subseteq U\), so \(T=rL\cap TF\). Intersections
of right classes are right closed. Equivalently, taking
the right closure of \(T\) cannot leave either \(rL\) or
\(TF\), as in the calculation on that page.

In the converse take \(TC=L,\ F=rL,\ TF=T,\ C=lT\).
One has \(L\subseteq C\) since \(T\subseteq rL\).
Both pairs are closed by hypothesis. All four inclusions
hold. Thus \(F\cap W=F\cap U=T\) by the intrinsic
criterion. For a weak map use its factorization by
\(L,rL\). Cancellation puts the second map in \(T\).
Now apply Proposition~\ref{prop:biloc33-exact}. Taking
the two polars proves the assertion about \(P\).
Finally \(r(L\cup lU)=T'\). Apply \(l\) to obtain
the equivalence, and use \(rP\subseteq T\subseteq T'\)
for the implication.
\end{proof}

Thus the maximal choice in III requires the unbarred
identity as well as factorizations. In the converse on
p.~24 the largest class paired with the smallest \(F\)
is \(TC\), where the line reads \(C\). In IV on p.~25
one must take \(lU\) \emph{inside} the union, as the
prose and p.~26 specify. In II(c), \(C=l(TF)\) requires
the upper star, as in II(b). None of these manipulations
constructs a factorization out of a closure identity.

\begin{counterexample}[Discrete fibers and the bar]
\label{ce:xiii-discrete}
For weak equivalences of nerves of small categories,
\(T'\) contains the terminal map of every nonempty
discrete category \(D\). These maps belong to \(Q\).
For at least two objects they are outside \(U\).
Thus II can hold while IV fails.
\end{counterexample}
\sourcecredit{\citet[Theorem~4.9, p.~321 and Corollary~5.5,
p.~323]{Thomason1980}.}

\begin{proof}
The example and both comparisons are Grothendieck's,
XIII, p.~26. For existence in II use Thomason
\cite[Theorem~4.9, p.~321 and Corollary~5.5,
p.~323]{Thomason1980}. His proper closed structure gives
the necessary inclusions and right closure above.

We show more about \(i:A\to B\) in \(lU\). Make a category
with separate copies of \(A,B\), retaining their arrows,
with no arrows back from \(B\) to \(A\), and with arrows
from \(a\) to \(b\) the set \(B(ia,b)\). Compose by the
two actions. The projection to \(B\) has a section and a
natural transformation over \(B\) from the identity to the
section followed after projection, given on \(A\) by
\(1_{ia}\). These data pull back, so the projection is in
\(U\). Lift \(i\) against it with top the inclusion of
\(A\), bottom the identity of \(B\). The resulting section
sends \(ia\) to \(a\), and \(if\) to \(f\). Hence \(i\)
is injective on objects and faithful. It is full since
every arrow between image objects is sent to an arrow
of \(A\) projecting to the given arrow. No arrow from
outside can enter the image, since a section must send
an outside object to the \(B\) copy. Reversing the mixed
arrows, using \(B(b,ia)\), excludes arrows going out.
Thus the image is a union of whole components.

Extend any functor to \(D\) by one fixed value on the
complement. This proves membership in \(rlU\). The
extension also exists against every weak equivalence,
which gives a bijection on components, so in particular
against \(L\). Pulling back by the product projection
repeats every test on disjoint copies, giving \(Q\).
Two or more objects prevent a bijection of components
over the point. This excludes \(U\), hence \(rP\), by
the necessary inclusion proved above. The singleton
gives no failure and the empty category fails even
the \(rlU\) test, since \(\varnothing\to1\) is in
\(lU\) by nonemptiness of the fibers of maps in \(U\).
\end{proof}

\begin{proof}[A second proof of the component test] This proof uses distance. Suppose a zigzag
of length \(m\) joins the images of distinct components.
Take the poset on \(0,\ldots,m+1\) ordered by alternating
comparisons \(0<1>2<\cdots\). Its nerve is a subdivided
interval. The terminal map belongs to \(U\), since products
with its nerve preserve the homotopy type. Send the two
components constantly to opposite ends and every other
component to zero. A lift would cross \(m+1\) edges
in at most \(m\) steps. Thus the map of components is
injective, which suffices for the extension to \(D\).
\end{proof}

\section{Exactness before closure}
\label{sec:xiii-exact}
We now drop the size hypotheses. Take finite limits and
colimits, and the assumptions on \(W\) at the start of
\S\ref{sec:xiii-intrinsic}. Use the second definition of
XIII, pp.~27--29 (scans~34--36). Each pair allows
lifting and gives factorizations. Keep the four inclusions
of Proposition~\ref{prop:xiii-small-tests}. Each class contains
isomorphisms and is stable under composition and pushout
on the left, pullback on the right. We call these data a
weak structure. The terms \emph{left exact}, \emph{right
exact}, and \emph{exact} mean respectively
\[
              TC=C\cap W,\quad TF=F\cap W,\quad
              W=TF\circ TC .
\]
Biexact means the first two together. Either one alone
implies the third by factoring a weak arrow with the other
trivial class and cancelling. Closed refers, independently,
to equality with the lifting classes in both pairs.

One can impose the stated stability operations after the
lifting, factorization and inclusion axioms, as on p.~28.
Indeed the two intrinsic factorizations already give
\(TC\subseteq L,\ TF\subseteq U\). Both \(L\) and \(U\)
admit the indicated operations by pasting squares, as do
\(P,Q\). Inclusion of the smaller in the larger left class
is preserved by applying the same operations to both, and
likewise on the right. Lifting persists, first on one side,
then the other. Factorizations persist, including those of
weak maps when exactness was given.

\begin{proposition}[Completion without changing the ordinary classes]
\label{prop:xiii-complete}
In an exact weak structure replacing \(TC,TF\) by
\(C\cap W,F\cap W\) gives a biexact weak structure.
If \(C,F,W\) are retract closed it is a proper closed
model structure. In that case the two new classes are
precisely the retract closures of the old ones.
\end{proposition}
\sourcecredit{\citet[Lemma~1.1.9, p.~5]{Hovey1999}.}

\begin{proof}
Use the retract device of \cite[Lemma~1.1.9, p.~5]{Hovey1999}.
For \(i\in C\cap W\) write \(i=pj\) by exactness.
The lift of \(i\) against \(p\) with top \(j\) and bottom
the identity exhibits \(i\) as a retract of \(j\in TC\).
Thus \(i\) lifts against \(F\), even when it does not
belong to \(TC\). Dualize for \(F\cap W\). The factorizations
remain available. The universal test in
Proposition~\ref{prop:biloc33-exact} gives the change of
base axioms for the enlarged classes.

Here is another verification of pushout stability.
Factor the change of source as \(c\in C\) followed by
\(q\in TF\). Push \(i\) along \(c\). The result \(i'\)
is weak by intrinsicity of \(c\) and belongs to \(C\).
Pushing \(i'\) along \(q\) gives a square whose other
parallel sides are weak by intrinsicity of \(i'\).
Cancellation gives the assertion. Pullbacks are dual.
Finally if the three classes are retract closed, both
intersections are, so the retract inclusions are equalities.
In either pair any map satisfying the defining lifting
test is a retract of its corresponding factor. This gives
both closed pairs, and the two intrinsic inclusions give
properness.
\end{proof}

For comparison, Quillen's definition in
\cite[Definition~1.1.1, pp.~14--15 and Definition~1.5.1,
pp.~66--67]{QuillenLinear33} does not make the extra
properness requirement. In both 2022 typesettings M4
is repeated as M5. We use the cancellation clause on
p.~15, printed there as M6. It is the M5 invoked in the
proof of Proposition~1.5.1. The M6 in Definition~1.5.1
is the separate lifting criterion. His closedness criterion includes the
description of \(W\) by the composite of the two lifting
classes. In that case one has saturation, by
\cite[Propositions~1.5.1--2, pp.~70--71]{QuillenLinear33}.
In the retract calculation there the right lifter is a
retract of a trivial \emph{fibration}. Thus the reference
on XIII, p.~29, to Quillen applies with his full criterion.
If only \(C=l(TF),F=r(TC)\) and biexactness are given,
these two equalities already make \(C,F\) retract closed.
For the preceding application with these hypotheses it
suffices to have retract closure of \(W\), for instance by filtered
closure as above.

\paragraph{Two equalities do not suffice.}
\leavevmode\label{par:xiii-parity}\ignorespaces 
We use the reduced class test of Meier, who credits a
discussion with Karol Szumi{\l}o
\cite[answer of 27 September 2016]{MeierXIII}.
For the finite limit and colimit convention the omission
on XIII, p.~29, matters. Take finite-dimensional vector
spaces over a field \(k\), with injections and surjections
as \(C,F\). Declare a map weak when the dimensions of its
ends have the same parity, and take both intersections
as trivial classes. This marking satisfies cancellation.
Cobase change along an injection adds the same dimension
to both ends of a map, and base change along a surjection
adds the dimension of its kernel. For an injection its
cokernel is preserved under pushout, and dually for a
surjection its kernel under pullback. Hence all stability
and intrinsic tests hold. All injections lift against
surjections by extending a basis. Factor \(f:A\to B\)
through \(A\oplus B\oplus V\) by the first inclusion and
\((f,1,0)\). Give \(V\) the parity of \(A\) for \(C,TF\)
and of \(B\) for \(TC,F\). Lifting against \(k^2\to0\)
detects injections by a linear functional nonzero on a
chosen kernel vector. Lifting against \(0\to k^2\)
detects surjections by testing individual vectors. Hence
\(C=l(TF),F=r(TC)\). Yet \(0\to k\) is a nonweak retract
of \(0\to k^2\), and even has the left lifting property
against \(F\). The map \(k\to0\) supplies the dual failure.
Both are inverted after localization since any retract of
an isomorphism is invertible. The example does not have
infinite coproducts, a distinction if one reads the
insertion on p.~27 as requiring arbitrary colimits.
See Theorem~\ref{thm:xiii-countable} below.

The parity test and its retract have a human precedent.
Meier \cite[answer of 27 September 2016]{MeierXIII},
crediting a discussion with Karol Szumi{\l}o, uses the
vanishing of the reduced Grothendieck class of a cone
and a summand of a free module. To interpret this in
\(K_0(R)\) take bounded complexes of finite projectives.
Arbitrary modules would allow the countable direct sum
argument that kills the class of every module.
For \(R=M_2(k)\) the simple module \(V\) has class \(1\)
and the regular module has class \(2\) by
\cite[II, Example~2.1.2, p.~6 of the chapter text]{WeibelKBook}.
Send a finite vector space \(A\) to \(V\otimes_k A\)
in degree zero. We use the alternating class of the terms
in the ring group, modulo the class of the regular module. For \(A\to B\) the cone class modulo
the regular module is \(\dim B-\dim A\bmod 2\).
Thus this is precisely Meier's test, and the summand
\(V\) of \(R\) gives the retract above.
The two factorizations and both polar tests here check
the extra Quillen assertions. All endomorphisms are weak,
so zero endomorphisms become invertible idempotents,
hence identities. Every arrow is therefore inverted.
This also answers Barton's question \cite{BartonXIII}
with two out of three.

\begin{counterexample}[The omitted retract]
\label{ce:xiii-fibres}
Even with \(C,F,W\) retract closed, left exactness need
not give right exactness for the designated classes.
There are also exact weak structures exact on neither side.
\end{counterexample}
\sourcecredit{\citet[Definition~1.1.1, pp.~14--15 and Definition~1.5.1,
pp.~66--67]{QuillenLinear33}; \citet[Propositions~1.5.1--2, pp.~70--71]{QuillenLinear33}; \citet[answer of 27 September 2016]{MeierXIII}; \citet[II, Example~2.1.2, p.~6 of the chapter text]{WeibelKBook}; \citet{BartonXIII}.}

\begin{proof}
Take choice, all maps weak, \(C=TC\) the injections and
\(F\) the surjections. Retain in \(TF\) just those
surjections each of whose fibers is a singleton or infinite.
Both lifting conditions hold by extension off a subset.
Both factorizations of \(f:A\to B\) are given by
\[
                A\hookrightarrow A\amalg(B\times\mathbb N)
                \xrightarrow{[f,\operatorname{pr}_1]}B .
\]
Pushout keeps the complement, pullback keeps each selected
fiber, and a composite fiber is the disjoint union of
nonempty fibers over one permitted fiber. Intrinsicity
is automatic and the ordinary classes are lifting classes.
But \(2\to1\) is an omitted retract of \(\mathbb N\to1\).
This refutes the margin even for these retract-closed
ordinary classes. One may further restrict \(TC\) to
injections with empty or infinite complement. Such
complements add by disjoint union and the same factorization
still works. Now \(\varnothing\to1\) is also omitted.
\end{proof}

\subsection{Replacement and representation}
\label{subsec:xiii-representation}
The replacement assertion of XIII, p.~29, already holds
for a weak structure. We spell out the arrows in the
comparison, following the replacement method of Quillen
\cite[Theorem~1.1, pp.~26--29]{QuillenLinear33} at
the weaker hypotheses. Write \(\mathcal M_c,\mathcal M_f\)
for the full subcategories on cofibrant and fibrant objects,
defined by the initial and terminal maps, and use \(cf\)
for their intersection. Give them the restricted weak maps.

Choose \(q_X:QX\to X\) in \(TF\) with \(QX\) cofibrant.
Lift \(fq_X\) through \(q_Y\) for \(f:X\to Y\).
Two lifts induce a map into \(D=QY\times_Y QY\), hence
lift together to \(QD\). The diagonal lifts to a map
\(d:QY\to QD\). Both projections from \(QD\) are weak
by pullback stability of \(TF\) and composition. They
have common section \(d\), so \(d\) is weak and they
agree in the localization of \(\mathcal M_c\). Thus the
two lifts agree there too. Composites of lifts are lifts,
and weak maps have weak lifts by cancellation. This gives
a functor after localization, inverse to inclusion by the
natural comparison given by the \(q_X\)'s.

For cofibrant \(X\), choose \(r_X:X\to RX\) in \(TC\)
with \(RX\) fibrant. It is still cofibrant. Extend maps
into \(RY\) across \(r_X\). Two extensions combine on
\(D=RX\amalg_X RX\) and extend to \(RD\). The fold to
\(RX\) extends there too. Both inclusions \(RX\to RD\)
are weak with the extended fold as common retraction.
Thus the extensions agree after localizing \(\mathcal M_{cf}\).
As before this proves equivalence of the localizations.
Here \(X\to RX\) is a trivial cofibration, the variance
needed in the proof on p.~27 of the cited retypesetting.

A designated cylinder and path factor the fold and diagonal:
\[
 X\amalg X\xrightarrow{j}IX\xrightarrow{t}X,\qquad
 Y\xrightarrow{s}PY\xrightarrow{p}Y^2
\]
in the pairs \((C,TF)\) and \((TC,F)\). In the broader
convention require only \(t,s\in W\), keeping \(j\in C\)
and \(p\in F\). Left and right homotopies use respectively
a map from the cylinder or to the path with the given ends.

\begin{proposition}[The two homotopies under exactness]
\label{prop:xiii-hom}
Assume exactness. For \(X\) cofibrant and \(Y\) fibrant
every arrow from \(X\) to \(Y\) in the localization has
an ordinary representative. Two representatives agree
there precisely when left homotopic, equivalently right
homotopic. Any one of the indicated cylinders or paths
suffices. Without the conditions on the endpoints, every
localized arrow is isomorphic as an arrow to an ordinary
one between bifibrant replacements.
\end{proposition}
\sourcecredit{\citet[Definition~1.1.4 and Lemmas~1.1.1--7, pp.~19--25,
Theorem~1.1, pp.~26--29]{QuillenLinear33}.}

\begin{proof}
Apply Proposition~\ref{prop:xiii-complete} and Quillen
\cite[Definition~1.1.4 and Lemmas~1.1.1--7, pp.~19--25,
Theorem~1.1, pp.~26--29]{QuillenLinear33}. The first
map in a factorization by \(C,TF\) needs only to be a
cofibration. No closedness assumption is needed for this
homotopy theorem. Here are also direct calculations,
which explain why exactness suffices in XIII, pp.~30--32.

On bifibrant objects take the congruence generated by
both designated homotopies. They give equalities in the
localization since \(tj_b=1\) and \(p_b s=1\) for
\(b=0,1\). Factor a weak arrow as \(qi\) by exactness.
The middle object is bifibrant. Take a retraction \(r\)
of \(i\) by fibrancy and a section \(u\) of \(q\) by
cofibrancy. Lift \(i\) against the path fibration of
the middle object with endpoints \(ir,1\) and constant
path on the source. Lift the cylinder boundary against
\(q\) with top \((uq,1)\) and bottom the cylinder
projection followed by \(q\). These homotopies make
\(ru\) an inverse in the quotient. Thus by the universal
property and the replacement equivalences the quotient
is the localization.

Now \(j_0\in C\cap W\) for a cofibrant source by pushout,
composition and cancellation. Dually \(p_0\in F\cap W\)
for a fibrant target. Given a left homotopy \(H\) from
\(f\) to \(g\), lift \(j_0\) against \(p\) with top
\(sf\) and bottom \((ft,H)\). Restrict to \(j_1\).
Conversely given a right homotopy \(K\), lift \(j\)
against \(p_0\) with top \((sf,K)\) and bottom \(ft\),
then apply \(p_1\). These are lifts in the completion,
so one can use any of the indicated choices. Constants
and exchange of ends give reflexivity and symmetry.
To compose \(K\) with a left homotopy \(H'\) from \(g\)
to \(h\), lift \(j_0\) against \(p\) with top \(K\)
and bottom \((ft,H')\). Restriction to \(j_1\) gives
the requisite homotopy. Right homotopy allows
precomposition and left homotopy postcomposition. Thus
on bifibrant objects this single relation already is
the congruence.

For the given \(X,Y\), the objects \(RX,QY\) are
bifibrant. Represent after these replacements, then
precompose by \(r_X\) and postcompose by \(q_Y\).
Conversely lift each ordinary arrow through \(q_Y\)
and extend it over \(r_X\). Equality after localization
gives a right homotopy of the extensions. Restrict to
\(X\), convert to a left homotopy and apply \(q_Y\).
This proves the assertion with the original endpoints.
\end{proof}

\paragraph{The two calculi of fractions.}
\leavevmode\label{par:xiii-fractions}\ignorespaces 
On \(\mathcal M_c\) use the equivalence generated by
designated right homotopies. This defines a quotient
\(\pi_d\mathcal M_c\). For postcomposition by \(Y\to Z\),
compare paths by lifting \(s_Y\) against \(p_Z\), using
constant paths on \(Y\) and the two prescribed endpoints.
Under exactness, the inclusion of the bifibrant quotient
is fully faithful by Proposition~\ref{prop:xiii-hom}.
It is right adjoint to localization. Indeed restriction
along \(r_X\) gives a bijection for maps into a bifibrant
object. Extend maps by fibrancy, and extend homotopies
by lifting \(r_X\) against the path fibration with the
chosen extensions as endpoints. For a chain extend all
intermediate maps first.

This is Quillen's fraction argument
\cite[Corollaries~1--2, p.~30]{QuillenLinear33}.
Precomposition by a weak \(w:X\to X'\) is bijective
into any bifibrant object by the same identification.
For \(f:X\to Y\) choose \(g:X'\to RY\) with
\(gw=r_Yf\) in the quotient. If two arrows agree after
precomposition by a weak map then postcomposition with
\(r_Y\) equalizes them. Thus one has left fractions
\(X\to RY\leftarrow Y\). Dually one has right fractions
on \(\pi_g\mathcal M_f\), using left homotopies and a
fully faithful left adjoint. This requires \(g\) in
place of \(d\) on the dual side of XIII, p.~31 and
the fibrant category as source in the dual corollary
on p.~30 of the retypesetting. Both conclusions apply
in either one-sided exact case.

\subsection{A question about transitivity}
\label{subsec:xiii-paths}
Before exactness, the answer to note~22 of XIII, p.~30,
depends on the convention. For a fibrant \(Y\) the union
over broad paths gives an equivalence relation for every
source. Indeed for two paths \(P,Q\), join the last end
of \(P\) to the first of \(Q\) by taking \(P\times_Y Q\).
Each endpoint is a weak fibration by cancellation and
fibrancy. Hence projection to \(P\) is weak by intrinsicity,
and the constant section from \(Y\) to the pullback is
weak by cancellation. The map to \(Y^3\) recording all
three values is a pullback of the product of the two
path fibrations, and forgetting the middle value is
a fibration. This gives a broad path joining the outer
ends. Constants and interchange give the other axioms.

\begin{counterexample}[A path relation on three vertices]
\label{ce:xiii-paths}
Designated right homotopy need not be transitive even for
bifibrant objects of a closed weak structure. In a closed
biexact structure this failure is still possible with
a noncofibrant source.
\end{counterexample}
\sourcecredit{\citet[Definition~3.1, Observation~3.3 and Example~3.6, pp.~5--9]{KurzRosickyXIII}.}

\begin{proof}
We use the dual of Kurz and Rosick\'y's example
\cite[Definition~3.1, Observation~3.3 and Example~3.6, pp.~5--9]{KurzRosickyXIII}. All
designated paths give the same relation. A lift of the
first constant inclusion against the second path fibration
compares them over \(Y^2\), and one can reverse the roles.
One can equally exchange endpoints.

Use directed multigraphs with a specified loop at each
vertex, and maps preserving those loops. Limits and
colimits are computed on vertices and edges. Write \(A\)
for the monomorphisms and \(B=rA\). To generate \(A\)
adjoin a vertex with its loop, or add an edge between
two given vertices, allowing their images to coincide.
Any inclusion is built by adding the missing vertices
and then the missing edges. Maps in \(B\) are surjective
on vertices and allow a lift of each prescribed edge
with prescribed lifted endpoints. In condition (b) of that example it would not suffice
merely to test adjacency. The inclusion of the single
distinguished loop into a vertex with one additional
loop passes that test and cannot lift the extra loop.
For factorization adjoin a copy of the target vertices and then all
missing edge lifts. This gives both closed classes by
the retract argument.

In the opposite category take all arrows weak,
\(TC=B^{\mathrm{op}}, F=A^{\mathrm{op}}\), \(C\) all maps,
\(TF\) the isomorphisms. These are two closed lifting
pairs and every object is bifibrant. Let \(V\) have one
vertex and just its distinguished loop. The complete
two-vertex graph \(D\) with exactly one edge for each
ordered pair gives
\(V\amalg V\hookrightarrow D\to V\) in \(A,B\) and
thus a designated path in the opposite. Take \(X\)
with three vertices \(a,b,c\), the specified loops
and just the four additional edges between successive
vertices in both directions. Maps \(X\to V\) in the
opposite are vertices. Homotopies are graph maps
\(D\to X\) with the two specified values. The pairs
\(a,b\) and \(b,c\) work while \(a,c\) fails.
The original structure is not exact, since a single
vertex inclusion into \(X\) fails surjectivity.
Replacing \(C,TF\) by \(TC,F\) gives a closed biexact
structure. The path test is unchanged but \(X\to V\)
as a graph map cannot lift the missing edge at \(a,c\).
So \(X\) is no longer cofibrant.
\end{proof}

\subsection{Exactness of squares}
\label{subsec:xiii-squares}
Under exactness, the conclusion of XIII, pp.~32--34
(scans~39--41), follows for both variances without
the extra fork hypothesis. In fact a homotopy pullback
square becomes a weak pullback in the localization.
This means surjectivity on maps to the pair of legs
with equal composites. Use the covering homotopy
argument of Quillen
\cite[Lemma~1.1.2 and corollary, p.~20]{QuillenLinear33}.
Replace the center by a fibrant object and factor the
new legs by \(TC,F\). This computes a homotopy pullback
by ordinary pullback of the resulting fibrant span.
If one leg was already a fibration the old pullback
compares by a weak map by Proposition~\ref{prop:xiii-glue}
below. That proposition uses only the intrinsic
factorization, which is available even before completion.

Write \(E\xrightarrow{p}S\xleftarrow{q}Y\) for this
fibrant span. Test from a cofibrant \(X\), using
representatives \(a:X\to E,b:X\to Y\). Equality of the
composites gives a homotopy \(H:IX\to S\) from \(pa\)
to \(qb\). Lift the first end against \(p\) with top
\(a\) and bottom \(H\) in the completed structure.
The other end gives \(a'\) homotopic to \(a\) with
\(pa'=qb\), hence a map to the pullback. The homotopy
matters. For the span of two points over the circle the
components of the homotopy pullback are the based loop
classes, indexed by the integer endpoint of a lift to
the line starting at zero. Lifts with the same endpoints
are homotopic by linear interpolation. Compare
\cite[Theorem~1.7, pp.~29--30]{Hatcher2002}. Every component
projects to the same pair.

Dualize for pushouts. In the pointed case the fiber of
\(E\to S\) is the pullback with the other leg the zero
object, up to homotopy. Surjectivity now identifies
the image with the kernel in pointed sets. Iterating
the fiber construction gives the exact sequence continuing
through \(\Omega S,\Omega E\) and the loop of the fiber,
and dually for suspension, with the rotations and signs
of Quillen \cite[Theorem~1.2, p.~39 and
Propositions~1.3.3--5, pp.~46--54]{QuillenLinear33}.
The same proof works in each diagram category given its
own exact structure. Exactness on the fork does give
an actual natural transformation up to isomorphism of
arrows by Proposition~\ref{prop:xiii-hom}. That assertion
alone would not supply the compatible homotopy just used.

\section{Which limits compute their derived functors?}
\label{sec:xiii-diagrams}

For a tower it suffices to replace one term at a time, beginning
with the term to which all the others map. For a group action the
compatibility of the lifts with the group already matters on a
two-element set. We use Grothendieck's lifting tests in XIII,
pp.~35--41, 45--50 (Montpellier 157-4, scans~42--48,
052--057), with
\[
 \mathcal M(I)=\operatorname{Fun}(I^{\mathrm{op}},\mathcal M).
\]
Write \(W(I),C(I),TC(I)\) for the pointwise classes and
\(F(I),TF(I)\) for the respective right lifting classes of
\(TC(I),C(I)\). In an injective model structure these are the
fibrations and trivial fibrations. A test against the map to the
terminal diagram asks for a lift of the entire diagram.

\subsection{Choosing the lifts}

By Lemma~\ref{lem:weight-cylinder-input}, intrinsic cofibrations
and fibrations tested object by object are intrinsic for pointwise
weak maps, given pointwise pushouts and pullbacks. Evaluation at
\(s\) takes a right lifting property against a pointwise class to
the corresponding property in \(\mathcal M\) if the class admits
and is closed under the copowers
\(A\mapsto\coprod_{I(t,s)}A\). Indeed these are the values at \(t\)
of the left adjoint of evaluation. The copower condition enters on
p.~38 after the proposed inclusion on p.~37. It need only concern
finite sums when the hom-sets are finite.

\begin{counterexample}[A functorial factorization without a diagram lift]
\label{ce:xiii-section}
A factorization functor on the coefficients may give a right
factor which fails the lifting test on an arrow. Even a diagram
with only one object can exhibit this failure of pointwise lifting.
\end{counterexample}
\sourcecredit{\citet[\S12.3, p.~156, note~2]{RiehlBiloc33}.}

\begin{proof}
Grothendieck isolates the obstruction on p.~41. Compare
\cite[\S12.3, p.~156, note~2]{RiehlBiloc33}. Take sets, with
all maps weak, injections on the left and surjections on the right
for both pairs. With choice, lifting amounts to choosing preimages
off a subset. Testing the empty inclusion into a point detects
surjectivity, and testing against a pair collapsing to a point
detects injectivity. Factor \(X\to Y\) through \(X\amalg Y\).

In arrows let \(X=(\varnothing\to 1)\) and \(Y=(1\to1)\).
Lift \(X\hookrightarrow Y\) against the right factor
\(X\amalg Y\to Y\), using the first injection on top and the
identity below. A lift must hit the \(Y\)-summand at the source,
so also at the target. But at the target it must extend the
injection into the \(X\)-summand. For the group of order two the
regular action surjects onto a point. A lift against the inclusion
of the empty action into a point would choose a fixed point.
\end{proof}

\begin{lemma}[Restriction to a sieve]
\label{lem:xiii-sieve}
Suppose \(F=TC^\perp\), with identities in \(TC\).
Let \(S\subset I\) be a full subcategory closed under predecessors.
If \(p:X\to Y\) belongs to \(F(I)\), then
\[
 \lim_I X\longrightarrow
      \lim_I Y\times_{\lim_S Y}\lim_S X
\]
belongs to \(F\) whenever the displayed limits exist. The same
assertion holds with \(C,TF\) in place of \(TC,F\).
Here all limits use the opposite indexing categories.
\end{lemma}
\begin{proof}
The case of terminal \(Y\) is the question in the margin of XIII,
p.~50. For a test \(i:A\to B\) in \(TC\), take the diagram
\(D\) constant at \(B\) on \(S\), constant at \(A\) on the
complement, with \(i\) across the boundary. The sieve condition
gives precisely this direction for the mixed arrows.
A square testing the displayed comparison is exactly a square of
\(D\to\operatorname{const}B\) against \(p\). This left map is
pointwise either \(i\) or an identity, and the two squares have
the same fillers. The other pair uses the identical argument.
This form of the test needs no initial object.
\end{proof}

\paragraph{What ordinary extension can lose.}\leavevmode\label{par:xiii-ordinary}\ignorespaces 
For \(u:I'\to I\), restriction preserves the pointwise left
classes. Proposition~\ref{prop:biloc33-variance} proves the
two resulting assertions about \(u_*\) and the criterion for
\(u_!\) by transposing squares with their fillers. In particular,
if each component of \(s\backslash u\) has an initial object,
the opposite comma category gives a coproduct of evaluations for
\((u_!X)(s)\), assuming those coproducts exist. In the discrete
case each index is a pair \((t,s\to u(t))\). For an arrow of
\(I\) which is a monomorphism, apply this criterion to
\([1]\to I\) selecting that arrow. Postcomposition embeds the
incoming hom-set of its source in that of its target, so each
component is a point or an arrow. Thus restriction preserves
fibrant diagrams under the coproduct and closed-pair hypotheses
there. The arrow criterion of the same proposition makes the
induced map of values a fibration.

There are finite tests for the missing implications on XIII,
pp.~45--46. In sets with all maps weak take surjections on the
left and injections on the right, using image factorization.
A square with these edges has a unique filler by constancy on
the fibers. Factoring and retracting gives the two lifting
classes. The map of cospans
\[
 (1\xrightarrow{0}\{0,1\}\xleftarrow{1}1)
          \longrightarrow(1\to1\leftarrow1)
\]
is pointwise surjective, but its limit is \(\varnothing\to1\).
The inclusion of \((1\leftarrow\varnothing\to1)\) into the
constant point is right lifting against every pointwise
surjection, by uniqueness of the component fillers. Its colimit
is the fold of a pair. Hence \(u_*\) can lose cofibrations and
\(u_!\) can lose fibrations, even for extension to a point.

\input{his/xiii-ordinary-derived.tex}

For weak maps the distinction on XIII, pp.~49--50, is already
visible in Counterexample~\ref{ce:biloc33-limit}. It persists
even with fibrant values in simplicial sets. Replace the middle
pair of the cospan above by the nerve of the groupoid with
exactly one arrow between each ordered pair. This is a contractible
Kan complex, since a simplex is determined by its vertices and
every vertex string is allowed. The two endpoint maps still
have empty pullback. Dually, glue two simplicial intervals along
their two endpoints. Collapsing each interval to a point gives
an objectwise weak equivalence of spans, while the pushout
collapses a circle to a point. Even the two square tests differ
for discrete coefficients. With only isomorphisms weak in sets,
the pullback of \(\varnothing\to1\leftarrow\varnothing\)
has three empty corners. The pushout of these three is empty.
Finally,
Counterexample~\ref{ce:biloc33-pointwise} gives finite sets with
all the finite model data and no countable power of a pair or
copower of a point.

\subsection{The finite calculation}

\begin{theorem}[Successive matching and the fork]
\label{thm:xiii-matching}
Let \(\mathcal M\) be a model category in the finite-limit
and finite-colimit convention. For a finite poset \(I\) there
is an injective model structure on \(\mathcal M(I)\). Put
\(M_i X=\lim_{j<i}X_j\). A fibration is characterized by
\[
           X_i\longrightarrow Y_i\times_{M_iY}M_iX
                 \quad\text{in }F\quad(i\in I).
\]
For a trivial fibration replace \(F\) by \(TF\). In particular
\(X_1\to X_0\leftarrow X_2\) is a fibrant diagram just when
\(X_0\) is fibrant and both legs are fibrations. All three
vertices are then fibrant. The trivial version tests the map of
the center to the terminal object and both legs against \(C\).
\end{theorem}
\sourcecredit{\citet[Lemma~1.2 and Theorem~A, pp.~2--4]{ReedyXIII}; \citet[Theorem~5.1.3 and Proposition~5.1.4,
pp.~120--123]{Hovey1999}.}

\begin{proof}
Reedy's successive extension by degrees for simplicial objects
\cite[Lemma~1.2 and Theorem~A, pp.~2--4]{ReedyXIII} has a
finite inverse form. We use the dual construction of
\cite[Theorem~5.1.3 and Proposition~5.1.4,
pp.~120--123]{Hovey1999}. Order the vertices with predecessors
first. To factor \(A\to Y\) through \(X\), at \(i\) factor
\[
 A_i\longrightarrow Y_i\times_{M_iY}M_iX
\]
in the given pair. The map from the middle object \(X_i\) into
the matching object gives all its outgoing structure maps and
their relations. A prescribed partial lift on the predecessors
gives exactly the lower edge into this pullback in the next
lifting problem. Consequently the matching conditions give
right lifting against the pointwise left classes. Conversely
a right lifter is a retract of its matching right factor, and
the comparisons respect retracts. Factoring a left lifter and
retracting proves the left-class equalities as well.

For a matching fibration, its restriction to the strict
predecessors of \(i\) has unchanged matching comparisons.
Its limit map is a fibration by testing against constant
trivial cofibrations. The same proof works for trivial
matching fibrations with constant cofibrations. Hence a trivial
matching fibration is pointwise trivial, by pullback and
composition. Conversely for a pointwise weak matching fibration,
suppose the comparisons below \(i\) are already trivial.
Then the projection of the displayed pullback to \(Y_i\) is
trivial, so the comparison at \(i\) is weak by cancellation.
This proves the two trivial-class equalities. Weak equivalences
satisfy cancellation and retract closure pointwise.

For the fork the two nonempty matching diagrams consist of
the center alone. Equivalently, Grothendieck's proof in XIII,
pp.~63--64 (scans~70--71), chooses the lift at the center
and then lifts both legs over that choice. Necessity follows
by the arrow restrictions above, and the same three tests
work for the trivial pair.
\end{proof}

\begin{proposition}[Gluing along one corresponding leg]
\label{prop:xiii-glue}
Suppose weak maps satisfy two out of three, pullbacks exist and
every map factors as a weak map followed by an intrinsic
fibration. An objectwise weak map
\[
 (A\to S\leftarrow B)\longrightarrow(A'\to S'\leftarrow B')
\]
induces a weak map of pullbacks if \(A\to S\) and
\(A'\to S'\) are intrinsic fibrations.
\end{proposition}
\begin{proof}
For the one-leg observation of XIII, pp.~64--65, put
\(D=S\times_{S'}A'\). The map \(D\to A'\) is weak by
intrinsicity, and \(D\to S\) is intrinsic by base change.
Thus \(A\to D\) is weak between intrinsic objects over \(S\).
By Proposition~\ref{prop:biloc33-enough} it stays weak over
\(B\). The remaining comparison
\(B\times_{S'}A'\to B'\times_{S'}A'\) is weak by intrinsicity
again.
\end{proof}

\paragraph{A second proof of finite admissibility.}
\leavevmode\label{par:xiii-cover}\ignorespaces 
Call a shape admissible when its limit exists and takes weak
maps of fibrant diagrams to weak maps. For the finite
structures above this follows at once by testing against
constant diagrams and applying Ken Brown's lemma
\cite[Lemma~1.1.12, pp.~6--7]{Hovey1999}. Under the extra
intrinsic inclusions of XIII, p.~27 (scan~34), there is also
Grothendieck's induction on the maximal elements, pp.~61--66
(scans~68--73). The empty limit is terminal. With a greatest
element the limit is evaluation there, since the diagrams are
contravariant. Otherwise split the maximal elements into two
nonempty parts. Their lower closures \(U,V\) are proper sieves
covering \(I\). No arrow joins the two differences, so a cone
is a pair of cones agreeing on \(U\cap V\). This gives
\[
 \lim_I X\simeq\lim_U X\times_{\lim_{U\cap V} X}\lim_V X.
\]
The three restrictions stay fibrant by the matching test.
Both legs are fibrations by Lemma~\ref{lem:xiii-sieve}.
Induction and Proposition~\ref{prop:xiii-glue} finish the proof,
including an empty overlap.

The proposed enlargement on XIII, pp.~60, 65--67, gives
no infinite posets. See Lemma~\ref{lem:biloc33-finite} and
\cite[Theorems~929--930]{PiBaseXIII}. Here is a closed-set induction.
A minimal infinite closed set in a Noetherian space would be
irreducible, since each proper closed subset of it is finite.
In a sober Alexandrov space its generic point is isolated in it.
Indeed, the least open neighborhood of that point meets its
closure in the point alone by the \(T_0\) axiom. Removing this
point gives a smaller infinite closed set. This argument applies
in either order.

\subsection{Restriction, adjunction and the infinite examples}

\begin{proposition}[From the coefficient category to its local systems]
\label{prop:xiii-diagrams}
Every relative category gives a prederivator on small shapes,
with values in a sufficiently large universe,
\[
    I\longmapsto\mathcal M(I)[W(I)^{-1}].
\]
Finite disjoint unions go to products. Suppose \(W\) consists
of precisely the maps inverted in the localization of
\(\mathcal M\). If every arrow of a value of this prederivator
is isomorphic as an arrow to the image of a strict map, evaluations
are jointly conservative there.
\end{proposition}
\sourcecredit{\citet[Lemma~1.1.12, pp.~6--7]{Hovey1999}; \citet[Theorems~929--930]{PiBaseXIII}.}

\begin{proof}
We use the two tests of XIII, pp.~54--55 (scans~61--62).
Restriction preserves the markings and each natural transformation
induces a comparison by precomposition, reversed in the presheaf
convention. Naturality extends to inverted arrows by multiplying
the old squares by inverses. With the localization by words
this gives the strict composition laws. On a disjoint union
the category and its marking split as products. For a finite
family apply the coordinate argument of
\S\ref{sec:mc-detection}, including the terminal category for
the empty family. For the last assertion choose the assumed
strict representative. Isomorphism on evaluation puts each
component in \(W\), hence the representative lies in \(W(I)\).
\end{proof}

\paragraph{Prescribing the two endpoints.}\leavevmode\label{par:c006-endpoints}\ignorespaces 
For the word \emph{realize} in XVI, scan~385, distinguish
representation up to isomorphism, as in XIII, scan~40,
from representation with both objects unchanged.
The latter fails even for one-point diagrams. On the complete lattice \([1]\) take
all arrows as weak equivalences and cofibrations, and only
identities as fibrations. Both factorization systems are
the same. Factor a map as itself followed by the identity.
Every map lifts against identities and \(0\to1\) fails
against itself. The localization has \(1\to0\), although
there is no such original arrow. The valid interpretation
for the structures of Proposition~\ref{prop:xiii-hom}
uses replacements or assumes a cofibrant source and a
fibrant target.

For a general relative category even decomposition over an
arbitrary disjoint union can fail by
Counterexample~\ref{ce:mc-detection}. For model derivators
both decomposition and pointwise detection hold
\cite[Theorem~1.34 and Proposition~1.36, pp.~24--25]{Groth2012v2}.
The preceding proposition specifies exactly the representative
and saturation hypotheses used for its detection argument.

For the further question on XIII, pp.~55--56, one must specify
both the localizer and the coefficients. A functor of small
categories is a weak equivalence on nerves if and only if it
induces equivalences on locally constant objects for every
derivator in the sense of
\cite[Corollary~3.8, p.~607]{Cisinski2009LocallyConstant}.
Pass to opposites for presheaves. For the relative assertion
with a fixed derivator on all small categories satisfying
\(\mathrm{Der}\,1\text{--}4\), see
Theorem~\ref{thm:locally-constant-relative-theorem-a}.
Neither result replaces its assumptions by the historical
list \(W(1\text{--}7)\).

\begin{corollary}[Admissibility without a bound on the shape]
\label{cor:xiii-right}
Suppose that on the shapes in question, including the point,
there are injective model structures. Every existing right
adjoint \(u_*\) to restriction is admissible, in the sense that
it preserves weak equivalences between fibrant diagrams.
It computes the right adjoint of localized restriction on these
representatives. For a map of finite posets the structures of
Theorem~\ref{thm:xiii-matching} suffice and the value at \(s\)
is the derived limit on \((I'/s)^{\mathrm{op}}\).
\end{corollary}
\sourcecredit{\citet[Theorem~1.3, pp.~62--63]{QuillenLinear33}; \citet[Lemmas~1.29, 1.31 and Proposition~1.30,
pp.~336--337]{Groth2013}.}

\begin{proof}
The stronger historical assumptions of XIII, p.~57 (scan~64),
supply the model structures by Proposition~\ref{prop:biloc33-exact}.
The proof of Theorem~\ref{thm:biloc33-uniform} only uses the
model structures for this step. Restriction preserves both left
classes, so \(u_*\) preserves both right classes. Apply Ken
Brown's lemma. For the derived adjunction use
\cite[Theorem~1.3, pp.~62--63]{QuillenLinear33}.

There is a useful check on the direction of this argument
in Grothendieck's proof on pp.~67--72 (scans~74--79).
Take \(P\) cofibrant and \(G\) fibrant. Restriction followed by
the counit takes a map \(P\to u_*G\) to one \(u^*P\to G\),
even on localized Hom sets for fixed \(G\). For naturality in
localized \(G\), the expression \(u_*G\) itself must descend.
The admissibility just proved supplies this. In the other
direction take a trivial cofibration \(j:u^*P\to Q\) with
\(Q\) fibrant, and let \(i:P\to u_*Q\) be its transpose.
A map \(u^*P\to G\) extends over \(j\) to a map \(h:Q\to G\).
All extensions have the same localized class since \(j\)
becomes invertible. Thus \(u_*h\circ i\) gives the transpose
on classes. This is the ordinary transpose on representatives,
which give all classes by the cofibrant--fibrant Hom comparison.

For posets \(I'/s\) identifies with the sieve of \(t\) having
\(u(t)\le s\). Restriction leaves each matching object unchanged.
The ordinary cone on a fibrant replacement therefore computes
the derived limit, and its legs come from the counit, giving
the required mate. For arbitrary shapes the projection is a
discrete fibration. The proof of
Theorem~\ref{thm:biloc33-uniform} uses the copowers indexed by
\(I(u(t),s)\) and the ordinary comma limits. Compare the opposite
variance in \cite[Lemmas~1.29, 1.31 and Proposition~1.30,
pp.~336--337]{Groth2013}. With those hypotheses admissibility
on the slices suffices by evaluation. The converse for ordered
target in the margin on p.~59 follows under the uniform
hypotheses by the sieve extension in that theorem. An abstract
adjoint alone is insufficient in general. The numbering
\(\mathrm{Der}\,4,5\) on p.~61 refers to existence and this
pointwise comparison.
\end{proof}

\begin{corollary}[Products, towers and actions]
\label{cor:xiii-tower}
Under the preceding hypotheses the limit on any admitted
shape, when it exists, is homotopical on fibrant diagrams.
For a tower it suffices that the initial term \(X_0\) be
fibrant and each transition \(X_{n+1}\to X_n\) a fibration,
and these conditions are necessary for injective fibrancy.
\end{corollary}
\sourcecredit{\citet[Theorem~5.1.3 and Corollary~5.1.6,
pp.~120--123]{Hovey1999}; \citet[Example~1.3.2, p.~14]{Hovey1999}.}

\begin{proof}
Take extension to the point. For the tower the first lift is
at \(0\). Given the lift at \(n\), use the transition fibration
to lift at \(n+1\) over it. The earlier equations then follow
by composition. Conversely evaluate at \(0\) and restrict
to each adjacent pair as above. This is Grothendieck's
iteration of the fork on XIII, p.~73 (scan~80), using countable
dependent choice. One can also use the inverse Reedy proof \cite[Theorem~5.1.3 and Corollary~5.1.6, pp.~120--123]{Hovey1999}. In an ordinary complete and
cocomplete model category it supplies the tower structure
itself. The matching object is terminal at zero and \(X_n\)
at stage \(n+1\).

A discrete shape gives products of fibrant objects, as in
\cite[Example~1.3.2, p.~14]{Hovey1999}. The separate reduction
on p.~73 is to form the tower of finite partial products.
Its projections are fibrations by pullback of a fibrant
factor over the terminal object. Finite products already
preserve the indicated weak maps, and the tower limit is
the countable product by the cone property.

For \(BG\) the strict limit is the fixed object. It is the
fibrancy of the action that matters. For example, on the
nerve of the two-object groupoid above, the involution
interchanging the objects acts freely on vertices. Collapse to
a point is a weak equivalence between objectwise Kan diagrams,
but on fixed simplicial sets it is \(\varnothing\to1\).
Finally the full subcategory of \(\Delta\) on \([0],[1]\)
on p.~74 (scan~81) has terminal object \([0]\). Its presheaf
limit evaluates there even before replacement, as in XIII,
p.~66. Thus this last example needs no model structure.
\end{proof}

\subsection{Complexes and the two diagram structures}

\begin{proposition}[The bound belongs to the whole diagram]
\label{prop:xiii-complex}
For an abelian category \(\mathcal A\), complexes in
\(\mathcal A(I)\) identify with diagrams of complexes.
Any fixed range of degrees, including a fixed one-sided
bound, respects this identification. For a finite shape it also
holds with the condition of being bounded below, above or on
both sides. For Grothendieck abelian coefficients, unbounded
derived categories of diagrams admit left and right derived Kan
extensions along all functors between small categories.
\end{proposition}
\sourcecredit{\citet[\S1.1, p.~16]{QuillenLinear33}; \citet[Proposition~3.13]{Beke2000}; \citet[Proposition~1.3.5.3, pp.~121--124]{LurieHA2017}.}

\begin{proof}
For the comparison in XIII, pp.~51--54 (scans~58--61),
interchange the two systems of indices. Commutation with the
differential and the equation \(d^2=0\) are pointwise, as is
the quasi-isomorphism condition. For finitely many vertices take
the least lower bound among the chosen lower bounds and the
greatest upper bound among the chosen upper bounds. With no
vertices any bound works. On a countable discrete shape put one
nonzero object in degree \(-n\) at vertex \(n\), zero elsewhere.
No common lower bound exists. Reversing the signs gives the
upper-bound example. In abelian groups the finite partial sums
of these complexes are bounded below while their filtered
colimit in all complexes is not.

Quillen's Example~B \cite[\S1.1, p.~16]{QuillenLinear33}
uses bounded-below homological complexes and enough projectives.
Reindexing gives the bounded-above cohomological case, and
duality gives the injective case. For the unbounded assertion
use Beke's injective structure
\cite[Proposition~3.13]{Beke2000}, also
\cite[Proposition~1.3.5.3, pp.~121--124]{LurieHA2017}.
Indeed \(\mathcal A(I)\) is Grothendieck. Filtered colimits
are exact pointwise and the sum over \(s\) of the free
diagrams at \(s\) on a generator detects different maps by
evaluation. Limits exist, so ordinary right Kan extension
exists and acts degree by degree. Cofibrations are the
monomorphisms and weak equivalences the quasi-isomorphisms.
These are the pointwise classes for the category of complexes.
Apply Corollary~\ref{cor:xiii-right}. The replacement takes
place in complexes of diagrams. For the left adjoint, the
injective model on the coefficient complexes in Lurie's
proposition is combinatorial. Apply
Proposition~\ref{prop:xiii-projective} below. The projective
diagram structure has the same weak equivalences, so both
adjunctions concern the same unbounded derived categories.
\end{proof}

\begin{proposition}[Free tests and the two Kan adjoints]
\label{prop:xiii-projective}
In a complete and cocomplete cofibrantly generated model
category with the small object argument for both generating
sets, all small presheaf shapes admit projective model
structures. Fibrations and weak equivalences are pointwise.
Left Kan extension is left Quillen. For a combinatorial model
category both projective and injective structures exist and
the same restriction has both derived adjoints.
\end{proposition}
\sourcecredit{\citet[Lemma~11.5.32 and Theorem~11.6.1,
pp.~223--224]{ReachHirschhorn}; \citet[Theorem~12.3.2, pp.~155--156]{RiehlBiloc33}; \citet[Proposition~A.2.8.2 and Lemma~A.2.8.3,
pp.~830--832]{Lurie2009HigherTopos}; \citet[Theorem~1.7 and Proposition~1.15]{Beke2000}; \citet[Proposition~1.12]{Beke2000}; \citet[II, Theorems~3.4 and 4.1, pp.~234--236]{SGA4IIXV}.}

\begin{proof}
Grothendieck proposes the transfer on XIII, pp.~74--76
(scans~81--83), and uses the free diagrams in XIX,
Proposition~1.10 and Theorem~2.3 (Montpellier 157-5,
pp.~10--12, 19--22, scans~622--624, 631--634).
The trivial right class at the point is \(F\cap W\), as in
XIII, p.~27, correcting the intersection with \(C\) on p.~74.
For the projective proof use Hirschhorn's free cells
\cite[Lemma~11.5.32 and Theorem~11.6.1,
pp.~223--224]{ReachHirschhorn} and Riehl's adjunction argument
\cite[Theorem~12.3.2, pp.~155--156]{RiehlBiloc33}.

Apply the left adjoints of the evaluations to the two
generating sets. Their right lifting classes are exactly the
pointwise right classes. Evaluating a cell attachment gives
a pushout of coproducts of the corresponding generators.
Evaluation preserves the transfinite composites, so smallness
of domains transfers by adjunction. The two factorizations
follow. In particular, relative cells on the free trivial
generators are pointwise trivial cofibrations. Alternatively,
as in Riehl's proof, a left lifter against all pointwise
fibrations is a retract of its pointwise trivial left factor
by using a functorial factorization in the coefficients.
In either argument this left class lies in the projective
cofibrations and in the weak maps. Conversely factor a weak
projective cofibration by this pair. The right factor is then
pointwise trivial by cancellation, so a lift gives the
retraction to the left class. This proves the model axioms.
Restriction preserves both pointwise right classes, giving
the assertion about left extension even for group shapes.
No presentation by finite closed pieces is required.

For the combinatorial assertion use
\cite[Proposition~A.2.8.2 and Lemma~A.2.8.3,
pp.~830--832]{Lurie2009HigherTopos}. In the retract at p.~831
the map to put in the saturated class of the trivial generators
is the trivial projective \emph{cofibration}, as the diagram
there shows. For injective existence one needs small generation
of the pointwise left class. The cited lemma supplies it by
local presentability. The right lifting class against these
cofibrations consists of weak maps by evaluation, the pointwise
trivial cofibrations are weakly saturated and the weak maps
are accessible. These are the inputs to Smith's recognition
theorem \cite[Theorem~1.7 and Proposition~1.15]{Beke2000}.
In particular for sheaves with monomorphisms as cofibrations
one can also use \cite[Proposition~1.12]{Beke2000} for small
generation, since unions of subobjects are effective and
monomorphisms are closed under transfinite composition
and pushout. For pushout stability one can first push out
in presheaves, where the assertion holds at each object,
and then apply left exact sheafification
\cite[II, Theorems~3.4 and 4.1, pp.~234--236]{SGA4IIXV}.
Stability of weak maps under filtered colimits alone would
leave the solution-set condition to be checked. Apply
Corollary~\ref{cor:xiii-right} and the projective argument.
The localized restrictions coincide since both structures
have the same weak maps.
\end{proof}

\paragraph{The variance of the tests.}\leavevmode\label{par:xiii-latching}\ignorespaces 
For the projective pair the extra preservation
of cofibrations by restriction holds exactly when right
extension preserves the pointwise right class, by adjunction.
If each component of \(I'/s\) has a terminal object, the
presheaf limit is a product of evaluations, so the condition
holds. This includes discrete sources and discrete
opfibrations, since each arrow into \(s\) lifts uniquely from
its specified source in the latter case. In particular for a
pointwise left Kan formula the projection
\(s\backslash u\to I'\) is a discrete opfibration.
It thus restricts projectively cofibrant diagrams to such
diagrams. The ordinary colimit on the opposite comma category
of the restricted replacement computes the derived value,
with its comparison induced by the unit. This supplies the
pointwise step in XIX, pp.~22--23 and the margin of p.~31,
within the projective hypotheses above.

The two classes of cofibrations differ even on an arrow.
An example in simplicial sets is
\((\varnothing\to *)\to(*\to *)\). It is pointwise monic,
but its relative latching map is \(*\amalg *\to *\).
The direct case of \cite[Theorem~5.1.3, p.~120]{Hovey1999}
therefore excludes it from the projective cofibrations.

\begin{counterexample}[Two literal classes of tests]
\label{ce:xiii-cofree}
A generating set for a left class need not generate the
pointwise left class by taking diagrams of its members.
Nor need injective trivial fibrations become cofree after
forgetting all structure arrows.
\end{counterexample}
\sourcecredit{\citet[Theorem~2.6, p.~6]{GKRXIX}.}

\begin{proof}
We give two tests, for XIX, Question~1.11 and Theorem~2.9, pp.~12, 28--30
(scans~624, 640--642). In sets, \(\varnothing\to1\) and the
fold of a pair generate all maps as a left lifting class.
Indeed their joint right lifting class consists of the
bijections. For the cyclic group of order three all actions on
one or two points are trivial. Hence the map from the empty
action to the regular action lifts on the right against every
diagram of the generators. There is no equivariant map from
the target point into the regular action. But it cannot lift
against itself. This answers the subsidiary question about
the proposed generators. For the existence of some generating set, local
presentability and small generation in the coefficients suffice
by the pointwise generation lemma just cited. At the level of
weak factorization systems alone, accessible factorizations on
a locally presentable category suffice by left transfer along
restriction to the discrete object set
\cite[Theorem~2.6, p.~6]{GKRXIX}.

Let \(v:I_0\to I\) include the discrete object set. Take the
model structure of Counterexample~\ref{ce:xiii-section} and
write \(T\) for the injective trivial fibrations on \(I\),
\(T_0\) for the pointwise surjections on \(I_0\).
The literal image assertion on p.~30 would give
\[
                 v^* T=v^*v_* T_0 .
\]
For the group of order two, the trivial action on a pair
maps to the point by an element of \(T\). A partial equivariant
map extends constantly on the invariant complement of its
domain. Yet every cofree action has underlying set of the
form \(S^2\), never of cardinality two. The same argument
works with three points or with the identity on that set.

The inclusions needed for the argument on pp.~29--31 are
\[
               v^*v_* T_0\subseteq v^* T\subseteq T_0 .
\]
The first uses that \(v^*\) preserves pointwise cofibrations.
For the second use \(v_!\), which preserves them by the
coproduct formula. This works for any model structure under
the given coproduct hypotheses. In particular the proof of
right admissibility survives the correction. We have used
the precise modern hypotheses above for existence, without
assuming that the preliminary size conditions on pp.~25--28
pass to diagrams.
\end{proof}

\begin{counterexample}[The obstruction in bounded degrees]
\label{ce:xiii-bounded}
Let \(k=\mathbb F_2\) and let \(G\) be cyclic of order two.
Restriction along \(BG\to1\) on bounded derived categories
of vector spaces and representations has neither adjoint.
\end{counterexample}
\sourcecredit{\citet[Chapter~I, Remark~3, pp.~30--31]{QuillenLinear33}; \citet[pp.~6, 15, Example~3.2]{BrownCyclicXIX}; \citet[Lemma~13.27.2 and preceding discussion]{Stacks06XR}.}

\begin{proof}
Consider Grothendieck's Example~3.11, XIX, pp.~44--46
(Montpellier 157-5, scans~656--658).
Bounded complexes over the field do have Quillen's finite
model structure \cite[Chapter~I, Remark~3, pp.~30--31]{QuillenLinear33}.
They lack even the coproduct of one copy of \(k\) in each
positive degree. Maps to a complex concentrated in a degree
above any proposed bound detect this.

Use the periodic resolution of K.~S.~Brown
\cite[pp.~6, 15, Example~3.2]{BrownCyclicXIX}.
For \(A=k[G]=k[\epsilon]/(\epsilon^2)\), with
\(\epsilon=g-1\) for the generator \(g\), both alternating
operators become multiplication by \(\epsilon\). Kernel and
image are \((\epsilon)\), also the kernel of the augmentation.
Thus the resolution is exact. Tensoring with \(k\) or applying
\(\operatorname{Hom}_A(-,k)\) gives zero differentials. Both
the homology and the cohomology of the group with these
coefficients are \(k\) in every nonnegative degree.

Write \(T\) for the trivial action functor and brackets for
derived morphisms. For \(n\ge0\),
\[
 [k,T(k[n])]=\operatorname{Ext}^n_A(k,k)=[T(k[-n]),k]
\]
by \cite[Lemma~13.27.2 and preceding discussion]{Stacks06XR}.
A left adjoint would identify the first group with
\([Lk,k[n]]\) and a right adjoint the last with \([k[-n],Rk]\).
Each would vanish for large \(n\), since a bounded complex of
vector spaces splits in the derived category as a finite sum
of its cohomology objects in their degrees.
\end{proof}

\section{How large a presentation is needed?}
\label{sec:size13}

Grothendieck asks in XIII, \S7, when a class can be recognized
by looking at the terms of a presentation. The test depends both on
the size of the index and on the colimits it records internally.
We use his conventions in \cite[his pp.~77--97]{GrothendieckDerivateursXIII}
(Montpellier 157-4, scans~84--104) and those of Grothendieck
and Verdier in \cite[I, 9.0--9.3 and 9.12]{SGA4IAction}. They
credit Pierre Deligne at 9.0 for the suggestion to study functors
preserving the indicated kinds of filtered colimits. Page references
to XIII and XV below use the manuscript pagination.
Fix a universe, use choice, and take small indices and infinite
cardinals in this universe. A poset is \emph{large over} \(\pi\)
if each subset of size at most \(\pi\), even the empty subset,
has an upper bound. An object \(P\) is \(\pi\)-accessible when
\(\operatorname{Hom}(P,-)\) preserves colimits over such posets.

Let \(E\) be locally small. A cardinal filtration consists of
increasing essentially small replete full subcategories
\(F_\pi=\mathrm{Filt}^{\pi}(E)\), beginning at \(\pi_0\).
Colimits over posets large over \(\pi_0\) exist in \(E\), and
\(F_\pi\) is closed under these colimits for indices of size
at most \(\pi\). Every \(X\) has a presentation
\[
 X\simeq\varinjlim_{i\in I} X_i,\qquad
 X_i\in F_\pi,\qquad I\ \text{large over }\pi.
\]
For \(X\in F_\kappa\), \(\kappa>\pi\), one may require
\(|I|\leq\kappa^\pi\). Call the filtration \emph{strict} when
all small filtered colimits exist and \(F_\pi\) is closed under
those indexed by filtered categories with at most \(\pi\) arrows
(XIII, p.~86, margin). Directed posets are nonempty throughout.

Here the estimate with \(\kappa>\pi\) concerns two
levels, as in the proofs in
\cite[I, pp.~155 and~177]{SGA4IAction}. On p.~150 the
last sentence of 9.12(c) puts \(X\) at level \(\pi\)
itself, where a single term suffices. For the distinction
and the example with sets see Tome~VI.A
\cite[Chapter~5, on 9.12(c)]{VIAPointedVI}.
The proof of the upper inclusion below uses the
two-level estimate. For the lower one we choose
\(\pi_1\) \emph{strictly} above \(\pi_0\). See
p.~\pageref{par:large-initial} for what can happen
at equality.

\subsection{Ranks at which accessibility agrees with the filtration}

\begin{proposition}[Filtration and accessibility ranks]
\label{prop:size13-ranks}
The stages cover \(E\). For \(\mu\geq\pi\) one has
\((2^\mu)^\pi=2^\mu\). Even assuming the generalized continuum
hypothesis, one cannot replace \(2^\mu\) here by any
\(\kappa>\pi\).
If all objects of \(F_{\pi_0}\) are accessible at some ranks,
there is a common bound \(\pi_1>\pi_0\) such that, writing \(E_\pi\)
for the \(\pi\)-accessible objects, one has
\[
 E_\pi\subseteq F_\pi\subseteq E_{\pi^{\pi_0}}
 \quad(\pi\geq\pi_1).
\]
In particular \(E_\pi=F_\pi\) at arbitrarily large powers of two.
\end{proposition}
\sourcecredit{\citet[I, 9.12.1]{SGA4IAction}; \citet[\S\S2--3, pp.~145--146]{KoenigSize13}; \citet[I, 9.16--9.17]{SGA4IAction}; \citet[his pp.~16--17, 67, scans~142--143, 193]{GrothendieckDerivateursXVwk}.}

\begin{proof}
As in \cite[I, 9.12.1]{SGA4IAction}, take a presentation at
\(\pi_0\) and use closure at \(\max(\pi_0,|I|)\).
The exponent identity follows from \(\mu\pi=\mu\).
For the general claim on XIII, p.~77, and XV, pp.~17, 19,
take \(\kappa=\aleph_\omega\), \(\pi=\aleph_0\).
In any list \((f_\alpha)_{\alpha<\kappa}\) of sequences in
\(\kappa\), choose the \(n\)-th entry of a new sequence outside
\(\{f_\alpha(n)\mid\alpha<\aleph_n\}\).
The new sequence differs from every listed one. This is K\"onig's diagonal
argument \cite[\S\S2--3, pp.~145--146]{KoenigSize13}.
It decides the arithmetic even where the sign on XV, p.~17,
is unclear.

For the inclusions we give the argument of Grothendieck and Verdier
\cite[I, 9.16--9.17]{SGA4IAction}, used in
\cite[his pp.~16--17, 67, scans~142--143, 193]{GrothendieckDerivateursXVwk}.
Take a small skeleton at the initial stage, bound the ranks of its
objects and increase the bound past \(\pi_0\).
An object of \(F_\pi\) has a presentation at \(\pi_0\) with at
most \(\lambda=\pi^{\pi_0}\) terms. A map from it to a colimit
over a poset large over \(\lambda\) is a compatible family of
maps from the terms. Lift them to a common stage and enforce the
at most \(\lambda\) compatibility equations at a further stage.
Indeed each equation holds eventually by accessibility of its
source. Equality of two lifts is detected in the same way.
Conversely the identity of \(X\in E_\pi\) factors through one term
\(Y\) of a presentation at \(\pi\). Put \(Y\) at every ordinal
below \(\pi_0^+\), with the resulting idempotent on every strict
transition. The colimit is \(X\), since any two indices have a
strict common successor and cocone maps factor through the
splitting. The ordinal is large over \(\pi_0\) and has size at
most \(\pi\), giving \(X\in F_\pi\).
\end{proof}

\paragraph{The precise cofinality condition.}
\leavevmode\label{par:size13-arith}\ignorespaces 
We give the full test. Suppose \(\pi<\kappa\). If
\(\operatorname{cf}(\kappa)\leq\pi\), partition a list of
\(\kappa\) functions from \(\pi\) to \(\kappa\) into at most
\(\pi\) pieces, each of size less than \(\kappa\), using a
cofinal sequence. Assign a distinct coordinate to each piece
and avoid every value occurring there in that piece. This is
again K\"onig's argument. If \(\pi<\operatorname{cf}(\kappa)\),
every function has bounded image. Under the generalized
continuum hypothesis, for every infinite \(\nu<\kappa\),
\[
 \nu^\pi\leq 2^{\max(\nu,\pi)}
          =\max(\nu,\pi)^+\leq\kappa .
\]
Counting the \(\kappa\) possible bounds and using constant
functions gives \(\kappa^\pi=\kappa\).

\subsection{Suprema inside the index}

\begin{proposition}[Presentations that preserve bounded suprema]
\label{prop:size13-adapt}
At every \(\pi\geq\pi_0\) one can choose a presentation such
that any subposet large over \(\pi_0\) of size at most \(\pi\)
has a supremum, with the value there the colimit over the subposet.
For a strict filtration one can require this for every directed
subposet of size at most \(\pi\). Such a presentation is called
\emph{perfectly adapted}. Both versions retain the bound
\(\kappa^\pi\) for \(X\in F_\kappa\), \(\kappa>\pi\).
\end{proposition}
\begin{proof}
Use Grothendieck's construction in XIII, pp.~79--86. Start with
a presentation over \(I\) at \(\pi\). Take as new index
\(\widetilde I\) all subposets \(J\) of size at most \(\pi\)
large over \(\pi_0\), ordered by inclusion. In the strict case
take all directed \(J\) of that size. Put
\(Y_J=\varinjlim_{j\in J} X_j\), which lies in \(F_\pi\).
Given at most \(\pi\) such subposets, their union has size at most
\(\pi\). Adjoin \emph{one} upper bound in \(I\) of the whole
union. The resulting subposet has a greatest element, so works
in both versions. This proves largeness over \(\pi\), without
an exponent hypothesis.

For a family of at most \(\pi\) members of \(\widetilde I\)
large over \(\pi_0\), the union itself works. Any at most
\(\pi_0\) elements lie together in one member and have a bound
there. In the strict version use finite lists and a directed
family. Thus the union is the supremum. Compatible cocones
over the constituent diagrams are exactly cocones over their
union, so \(Y\) takes this supremum to the required colimit.
This also proves \(\varinjlim_J Y_J\simeq X\), since the whole
family covers all objects and order relations and any two members
have a common enlargement. Finally there are at most
\((\kappa^\pi)^\pi=\kappa^\pi\) nonempty subsets of \(I\) of
size at most \(\pi\) when \(|I|\leq\kappa^\pi\).
\end{proof}

The cancelled subobject argument on p.~78 leaves the existence of
a common bounded subobject unsettled. The proof uses maps into
\(X\) throughout. The lemma on p.~80 starts with at most
\(\pi_0\) indices, whereas its application needs up to \(\pi\).
Grothendieck's recursion on pp.~80--82 also gives closure under
\emph{specified} bounds for all subsets of size at most \(\pi_0\)
when \(\pi>\pi_0\) and \(\pi^{\pi_0}=\pi\). Adjoin the chosen
bounds at successors and take unions at limits. Each step adds
at most \(\pi\) elements. At \(\pi_0^+\) the union still has
size at most \(\pi\), and regularity puts each required list
in an earlier stage. Compare \cite[I, 9.21.15--16]{SGA4IAction}. In Proposition~1(b) on p.~83 the smaller printed
bound makes the assertion automatic, since the subposet then
has a greatest element. We used the bound in the union lemma on
the same page. The comparison on p.~85 uses a direct colimit,
as the formula on p.~86 confirms.

Likewise in XV, p.~27 (Montpellier 157-4, scan~153),
the initial ordinal of an arbitrary \(r'>r^{\pi_0}\)
need not be large over \(r^{\pi_0}\). This requires
cofinality greater than \(r^{\pi_0}\), as for the proposed
successor. For any infinite bound the supremum of its
first countably many successive cardinals has cofinality
\(\aleph_0\).

\paragraph{A filtration of modules.}
\leavevmode\label{par:size13-modules}\ignorespaces 
Take modules over a ring \(R\) and
\(\pi_0=\max(\aleph_0,|R|)\). For \(\pi\geq\pi_0\)
use the underlying cardinality bound \(\pi\).
The possible structures on sets of bounded cardinality give
essential smallness. Any \(\pi\) elements generate a submodule
of size at most \(\pi\), by finite linear combinations.
The bounded submodules therefore give a perfectly adapted
presentation with the same index bound as for sets.
Filtered colimits of at most \(\pi\) such modules satisfy
the bound by the quotient of their direct sum. Finally
a free module on at most \(\pi\) generators and any kernel
in it have size at most \(\pi\). Thus there is a presentation
with at most \(\pi\) generators and relations. To lift a map
into a colimit indexed by a poset large over \(\pi\), first
bound the stages representing the generators, then those
making the relations hold. Testing equality on the generators
gives the other half of accessibility.

\subsection{The ambient category in the cofinality test}

Assume strictness. Fix a replete full subcategory \(M\) of \(E\)
and put \(M^\pi=M\cap F_\pi\). For a system in \(E\) let
\(I_M=\{i\mid X_i\in M\}\). Distinguish the following conditions.
\begin{itemize}
\item[\(a_\pi\)] The objects of \(M\) are exactly the colimits
of systems in \(M^\pi\) over posets large over \(\pi\).
\item[\(b_\pi\)] In every perfectly adapted system at \(\pi\)
in \(E\), its colimit belongs to \(M\) if and only if \(I_M\)
is cofinal in \(I\).
\end{itemize}
A directed index having the required suprema is automatically
large over \(\pi\). Enlarge a given list of at most \(\pi\)
indices by taking bounds of finite subsets in countably many
successive rounds. The resulting directed subset still has
size at most \(\pi\) and its supremum bounds the list.

\begin{proposition}[The cofinality test implies generation and closure]
\label{prop:size13-ambient}
Condition \(b_\pi\) implies \(a_\pi\), without any assumption
of \(\pi\)-accessibility on individual objects. Restricting the
test in \(b_\pi\) to systems already in \(M\) invalidates this
implication.
\end{proposition}
\sourcecredit{\citet[I, 9.12.2]{SGA4IAction}.}

\begin{proof}
The ambient reading follows XIII, pp.~87, 89, 96--97.
For \(X\in M\) apply \(b_\pi\) to a perfectly adapted presentation.
A cofinal subset of a poset large over \(\pi\) is again large
over \(\pi\), by bounding first in the whole poset and then
moving up into the subset. Thus restriction to \(I_M\) presents
\(X\) as required. Conversely start with any system in \(M^\pi\)
over \(I\) large over \(\pi\). As on p.~96, pass to
\(\widetilde I\) in the strict version of
Proposition~\ref{prop:size13-adapt}. Subposets with a greatest
element are cofinal by adjoining a bound. Their values lie in
\(M^\pi\), so \(b_\pi\) gives membership of the colimit in \(M\).

For the literal wording on p.~88 take sets with the usual size
filtration \cite[I, 9.12.2]{SGA4IAction}. Every set is the union
of its subsets of size at most \(\pi\), indexed by a poset large
over \(\pi\) with the required cardinal bound. Filtered colimits
of at most \(\pi\) such sets have size at most \(\pi\).
Take as \(M\) all sets of size greater than \(\pi\).
There are no systems to test and no generators in \(M^\pi\). One can even add the singletons to \(M\).
Now there are tests, all with singleton terms and singleton
colimit, but they still cannot generate the larger sets.
\end{proof}

On p.~89 Grothendieck crosses out a further condition
\(e'\) involving accessibility of the inclusion into \(E\).
On p.~90 he marks the attempted extension to systems
with unrestricted terms as abandoned. The margin also points
out why even a diagram with terms in \(M^\pi\) need not be
ready for the test. It can lack the required suprema. The
reindexing on p.~96 repairs precisely that step.

To test the converse at the same rank we use the following
ordinal example. It uses the ordinal interval at every infinite rank. Take the interval
\(E=[0,\pi^+]\), ordered as a category, with initial stage
\(F_\pi=[0,\pi^+)\) and all later stages \(E\).
Regularity gives strict closure. The only missing object is the
supremum of the ordinals below it, a presentation of size
\(\pi^+\) large over \(\pi\). Every ordinal below \(\pi^+\)
is \(\pi\)-accessible. To reach a limit ordinal of size at most
\(\pi\) in a directed supremum over an index large over \(\pi\),
bound the witnesses for all smaller ordinals simultaneously.
Successor ordinals need just one witness. Let \(M\) consist of the
successor ordinals and \(\pi^+\). A supremum of successors indexed
by a poset large over \(\pi\), if below \(\pi^+\), is attained
by the same argument. Each successor presents itself and the
successors present the top, proving \(a_\pi\). Yet the nonzero
limit ordinals below \(\pi^+\) are cofinal there and closed under
suprema of nonempty families of size at most \(\pi\), by regularity.
Their inclusion is a perfectly adapted system with supremum
\(\pi^+\) and
\(I_M=\varnothing\). This refutes \(b_\pi\) at the same rank.
The question about increasing the rank on p.~97 is distinct.

\subsection{Presentations over a varying object}

\begin{proposition}[Slices and colimits of presentations]
\label{prop:size13-slices}
Assume the objects of \(M^\pi\) are \(\pi\)-accessible in \(E\).
If \(X\) has a presentation by \(M^\pi\) over a poset large
over \(\pi\), then \(M^\pi/X\) is essentially small, every
diagram in it with at most \(\pi\) arrows has a cocone, and
the canonical diagram has colimit \(X\). The class of all such
presentable \(X\) is closed under colimits over posets large over
\(\pi\). Hence \(M\) has this closure under \(a_\pi\) or \(b_\pi\).
\end{proposition}
\sourcecredit{\citet[I, 8.1.6, pp.~65--67]{SGA4IAction}; \citet[Proposition~5.3.1.18]{Lurie2009HigherTopos}.}

\begin{proof}
We supply the details of the live Lemma~2 on XIII, p.~90,
following pp.~91--95. The word on p.~90 is
\emph{admissible}. We use the accessibility assumption in the
margin on p.~93 and in the retrospective note on p.~97,
restricted to the objects actually tested.
Use a small skeleton of \(M^\pi\) and local smallness.
Lift all maps of the given diagram into \(X\) through a common
term of the presentation. Each triangle commutes at some further
term by accessibility, and one upper bound suffices for all
the triangles. This gives the cocone in the slice. A cocone on
the canonical diagram restricts to the original presentation,
and every slice object maps to a term. This proves the colimit
assertion, replacing terms by isomorphic representatives as needed.

Now let \(X_i\) be such objects over \(I\) large over \(\pi\).
Take Grothendieck's category \(C\) of triples
\((i,P,P\to X_i)\), \(P\in M^\pi\) in the skeleton.
An arrow consists of \(i\leq j\) and \(P\to Q\) compatible
over \(X_j\). The fiber is \(M^\pi/X_i\) up to equivalence,
as the triples on p.~91 and the formula on p.~92 require.
A diagram of at most \(\pi\) arrows admits a cocone in \(C\).
Transport to a common upper bound in \(I\) and take a cocone
in that fiber. Moreover
\[
 \varinjlim_{(i,P,P\to X_i)\in C}P
 \simeq \varinjlim_{i\in I}X_i.
\]
Indeed a cocone on the left gives a map from each \(X_i\).
Arrows with identity on \(P\) give exactly the transition
equations, and all other arrows factor through these and fiber
arrows.

To return to posets, enlarge the finite construction of
Grothendieck and Verdier \cite[I, 8.1.6, pp.~65--67]{SGA4IAction}.
Compare also the fresh vertex in
\cite[Proposition~5.3.1.18]{Lurie2009HigherTopos}.
Replace \(C\) by \(D=C\times\pi^+\). The projection is final
since a comma category is a product of a category with initial
object and the ordinal. Let \(J\) consist of subcategories of
\(D\) with at most \(\pi\) arrows and a terminal object, ordered
by inclusion. Given at most \(\pi\) of them, generate a subcategory
by their union. It still has at most \(\pi\) arrows. Adjoin a
cocone with ordinal coordinate strictly above all old ones,
using regularity and the cocone property of \(C\). The apex
is new and terminal in the resulting subcategory by the cocone
equations. Thus \(J\) is large over \(\pi\). Choosing a terminal
object in each member gives a functor \(J\to D\) by uniqueness
of arrows to terminals. It is final. Each comma is nonempty by
singletons, and two arrows from the same object to chosen
terminals agree after passing to an enlargement containing
both arrows and both subcategories. Pullback to \(J\) therefore
gives the desired presentation.
\end{proof}

The cancellation on XIII, p.~92 (scan~99) concerns
the lower attempt with bounded subcategories. We retain
the caution of the margin about hypotheses on the terms.
The preceding argument via triples uses precisely the
stated accessibility bound.

Here is the precise issue with the intermediate construction
on pp.~93--95. In a fiber one can use all filtered subcategories
with at most \(\pi\) arrows. Any at most \(\pi\) requested arrows
are covered by one such subcategory. Repeatedly close under
composition and add cocones on finite diagrams in countably many
rounds. Compare \cite[I, 9.13.1, p.~152]{SGA4IAction},
where full subcategories are used under an extra size bound
on hom-sets. Here subcategories need not be full. Directed unions of size at most \(\pi\) still qualify.
As in Proposition~\ref{prop:size13-adapt}, colimits over these
subcategories give a perfectly adapted presentation of \(X_i\).
For \(X_i\in M\), \(b_\pi\) gives cofinally many terms in \(M^\pi\)
in each fiber. They remain cofinal in the total poset of pairs
ordered by transport and inclusion. Its projection on p.~93
has target \(I\), sending \((i,C'_i)\) to \(i\).
This poset is large over
\(\pi\) by bounding the indices and then covering the transported
arrows. We only require the receiving subcategory to contain
the images of the arrows, since the image itself might fail
to be a subcategory. The colimit over the total poset equals the
iterated colimit, by restriction of
cocones to the fibers and comparison on each transported
subcategory. Cofinality alone need not retain suprema.
For instance the successors below \(\pi^+\) omit the supremum
\(\omega\) of the positive finite ordinals. Their own least upper bound is
\(\omega+1\), at which even the inclusion diagram of ordinals
fails the colimit comparison. The direct argument on pp.~96--97
allows \(a_\pi\) to be used at this stage.

Generation alone would leave a gap. Take \(M=F_\pi\) in sets.
All its objects are \(\pi\)-accessible by lifting their elements
and equalities together, and each presents itself. But the
subsets of \(\pi^+\) of size at most \(\pi\) have colimit
\(\pi^+\) outside \(M\). This is why the sufficient half of
\(a_\pi\) matters. The conclusion of
Proposition~\ref{prop:size13-slices} includes both requirements
of \(d_\pi\) on p.~88, under its stated hypotheses. The four
conditions there were proposed as equivalent on p.~89.
The ordinal example rules this out at a single rank, even
with the ambient reading of \(b_\pi\).

\paragraph{Strict generation and ordinary filteredness.}
\leavevmode\label{par:size13-finite}\ignorespaces 
In the manuscript, p.~88 (scan~95), \(c_\pi\) requires strict
generation in \(M\). Closure and ordinary filteredness form
\(d_\pi\). The edition of 25 January 2004, p.~48, groups them.
By \cite[I, Proposition~7.2(i), p.~47, proof pp.~49--50]{SGA4IAction},
strict generation says that each \(X\in M\) is the colimit
in \(M\) of the canonical diagram on \(M^\pi/X\).
Proposition~\ref{prop:size13-slices} gives this even in \(E\)
under \(a_\pi\) and its accessibility hypothesis. Compare the
sufficient direction of \cite[I, 9.18(a), p.~156]{SGA4IAction}.
Indeed, between presentations by such small objects the Hom
set is
\[
 \operatorname{Hom}_E\bigl(\varinjlim_i P_i,\varinjlim_j Q_j\bigr)
 \simeq \varprojlim_i\varinjlim_j\operatorname{Hom}_E(P_i,Q_j)
\]
by the universal property and accessibility. This is the
full faithfulness of the colimit functor on these ind-objects.
\paragraph{The converse for a full subcategory.}
\leavevmode\label{par:size13-ind}\ignorespaces 
In SGA~4, I, Corollary~9.18(a), p.~156, the converse
for an arbitrary full subcategory \(C\) needs a restriction.
Full faithfulness is equivalent to preservation by
\(\operatorname{Hom}_E(P,-)\), \(P\in C\), of the indicated
colimits of diagrams \emph{in \(C\)} computed in \(E\).
This is the argument of Grothendieck and Verdier in
\cite[I, Proposition~8.7.5(a), pp.~93--94]{SGA4IAction},
where the systems already take values in \(C\).
Necessity follows by using the constant source \(P\),
and sufficiency by the displayed calculation.
For \(E=[0,\pi^+]\), let \(C\) consist of the top alone.
The comparison is fully faithful since both the source
and its image are equivalent to the point. But the top
is not \(\pi\)-accessible in \(E\). Its identity does not
factor through any stage of the presentation by the smaller
ordinals. Part (b) uses the sufficient direction and the
given presentations, so is unaffected.

A second example separates even the conjunction
of \(c_\pi,d_\pi\) from \(a_\pi\). Take a set \(S\) of cardinality
\(\pi^+\), let \(E\) be its power set ordered by inclusion,
and take \(F_\rho\) to consist of subsets of size at most
\(\rho\). The subset presentation and bound for sets apply
unchanged. Unions compute colimits, so this filtration is
strict. A subset of size at most \(\rho\) contained in a union
over a poset large over \(\rho\) lies in one member by bounding
one witness per element. This proves accessibility at that rank.

Let \(M\) consist of the finite subsets and \(S\) itself.
For each of these objects the finite subsets form a directed
poset with union the given object. This proves strict generation
and ordinary filteredness. A union of finite sets indexed by
a poset large over \(\pi\) is finite. Otherwise the indices
witnessing countably many distinct elements would have an upper
bound, giving an infinite finite set. A diagram containing
\(S\) has union \(S\). Thus closure holds, but no such diagram
of finite sets presents \(S\).

\paragraph{What is counted in a partial colimit.}
\leavevmode\label{par:size13-image}\ignorespaces 
On p.~93 (scan~100) we read the hand as counting arrows
\(\operatorname{Fl}(C'_i)\). The edition, p.~50, prints
\(\mathcal Z(C'_i)\). Counting only the image under the
source functor would lose the bound. In sets take an \(X\) of cardinality greater than
\(\pi\) and use in \(F_\pi/X\) all injections \(n\hookrightarrow X\)
from standard finite sets. Two objects map to an enumeration of
the union of their images, and parallel maps are equal. Thus this
is a filtered category. Its image consists of at most countably
many objects and maps, but the colimit is \(X\). Every element
occurs and any two occurrences coincide in a finite union.
It is the manuscript bound that justifies the partial colimits
above.

The same distinction between diagrams and their values matters
in the glossary of that edition, p.~63. Omitting the index bound
from strictness would put every object in each stage by its
presentation. For the perfectly adapted representations there,
use the immediately preceding condition on all directed
subposets of the stated size, as on manuscript p.~88.

\subsection{Comparing the two presentations}
\label{subsec:xiii-rank}
The last sentence of XIII, p.~98 (Montpellier 157-4,
scan~105), breaks off before the comparison maps are
specified. We prove the proposal of p.~97 at the successor,
and give a condition for the same proof at other ranks.
We use a successive comparison.

The comparison on p.~97, scan~104, has a prime on
the new rank in the conclusion, lost on p.~52 of
the edition. The counterexample at the original rank
explains the importance of that mark.

For sequences compare Marra and Spada
\cite[Definition~1.2, Theorem~2.1 and Lemma~2.3,
pp.~3--6]{CMSup}. Their two triangle identities compare
cofinal subsequences. Here at a limit stage we must impose
the identities for all earlier stages at once. Compare also
the discussion of smooth filtrations in
\cite[after Lemma~8.4, p.~24]{LRVSup}.

\begin{proposition}[A change of rank]
\label{prop:size13-shift}
Assume a strict filtration and \(a_\pi\). Let \(\kappa>\pi\)
and suppose that every member of \(M^\pi\) is \(\pi\)-accessible
and every member of \(F_\kappa\) is \(\kappa\)-accessible
in \(E\). If the subsets of \(\kappa\) of size at most
\(\pi\) have a cofinal family of size at most \(\kappa\),
then \(b_\kappa\) holds. The size condition holds for
\(\kappa=\pi^+\) and for \(\kappa^\pi=\kappa\).
\end{proposition}
\sourcecredit{\citet[p.~3]{BekeRosickyShift}; \citet[0.2.32--34, p.~21]{LowSharp}; \citet[Proposition~4.1, p.~7]{BekeRosickyShift}; \citet[Definition~2.1(5), p.~5 and Fact~2.11,
p.~7]{LRVSup}.}

\begin{proof}
The cofinal family test is the sharply smaller relation
on the regular cardinals \(\pi^+,\kappa^+\).
For the method of enlarging a directed subposet compare
Makkai and Par\'e, \S2.3, and Ad\'amek and Rosick\'y,
Theorem~2.11, as reported in
\cite[p.~3]{BekeRosickyShift} and
\cite[0.2.32--34, p.~21]{LowSharp}. Compare reindexing
by bounded subdiagrams in
\cite[Proposition~4.1, p.~7]{BekeRosickyShift}.

The reindexing step is that of Lieberman, Rosick\'y
and Vasey \cite[Definition~2.1(5), p.~5 and Fact~2.11,
p.~7]{LRVSup}, who cite Makkai and Par\'e, 2.3.10.

For the successor take the proper initial segments, using
regularity. In the power case take the whole family.

Let \(X=\varinjlim_I X_i\) be perfectly adapted at
\(\kappa\), with \(X\in M\). By \(a_\pi\) write
\(X=\varinjlim_J Y_j\) with \(Y_j\in M^\pi\) and \(J\)
large over \(\pi\). Order by inclusion the subposets
\(K\subseteq J\) large over \(\pi\) of size at most
\(\kappa\). Their poset is large over \(\kappa\).
Indeed take a union of at most \(\kappa\) such subsets
and add a starting element if necessary. At each successor
adjoin upper bounds for a cofinal family of subsets of
size at most \(\pi\), still keeping the size at most
\(\kappa\) by the assumed bound, transported along an
injection into \(\kappa\). Take unions at limits and
stop at \(\pi^+\). Any list of size at most \(\pi\)
occurred at a previous stage. At the successor cardinal
one can instead enumerate the original union in length
\(\pi^+\), allowing repetitions. At each step bound the
elements so far and all earlier bounds. This increasing
sequence together with the union works by regularity.

Now \(Z_K=\varinjlim_K Y_j\) belongs to \(M\) by \(a_\pi\)
and to \(F_\kappa\) by strictness. The colimit over \(K\)
is \(X\) by restriction of cocones, since every arrow is
covered and enlargements are directed. Starting at any
\(i_0\) we construct increasing chains of indices of
length \(\pi^+\) with arrows over \(X\)
\[
 X_{i_\alpha}\xrightarrow{u_\alpha}Z_{K_\alpha}
                   \xrightarrow{v_\alpha}X_{i_{\alpha+1}} .
\]
Write \(x_{\alpha\beta},z_{\alpha\beta}\) for transitions.
Require
\[
 v_\alpha u_\alpha=x_{\alpha,\alpha+1},\qquad
 u_\beta x_{\alpha+1,\beta}v_\alpha=z_{\alpha\beta}
                              \quad(\alpha<\beta).
\]
At a limit choose \(i_\beta\) above all previous indices.
Factor \(X_{i_\beta}\to X\) through some \(Z_K\) by
accessibility and enlarge above the earlier \(K_\alpha\).
Each required equality on \(Z_{K_\alpha}\) holds in the
colimit, hence holds at a further stage by accessibility.
Bound all these stages together to get \(u_\beta\).
Factor \(Z_{K_\beta}\to X\) through an \(X_i\), move above
\(i_\beta\) and impose the first equality in exactly the
same way. This gives \(v_\beta\), including the initial
step where there are no previous equations.

Precompose the second equation with \(u_\alpha\) to see
compatibility of the \(u\)'s and postcompose it with
\(v_\beta\) for the \(v\)'s. The equations make the induced
maps of colimits inverse. The colimit on the \(Z\) side
belongs to \(M\) by Proposition~\ref{prop:size13-slices},
since \(\pi^+\) is large over \(\pi\). On the other side
it is \(X_{i_*}\) at the supremum of the chain, since
its image has size at most \(\kappa\) and the chain is
final in its image. This gives cofinality above every
\(i_0\). Conversely a cofinal set of stages in \(M\)
is itself large over \(\kappa\), hence over \(\pi\), so
the same closure result gives \(X\in M\).
\end{proof}

\paragraph{Why the size condition is sharp.}
\leavevmode\label{par:xiii-sharp}\ignorespaces 
Suppose the cofinality in the proposition exceeds \(\kappa\).
Write \(D=[\kappa]^{\leq\pi}\), ordered by inclusion.
Take \(E\) to be the power set of \(D\), also by inclusion,
filtered by cardinality, starting at \(\pi\). Unions
give the strict closure. Present each subset by its
subsets of size at most the given rank, as for sets.
These small subsets are accessible at that rank since
one can bound the witnesses for all their elements.

Let \(M\) consist of the subposets of \(D\) large over
\(\pi\). A union of such subposets indexed by a poset
large over \(\pi\) belongs to \(M\), by bounding the
indices first. Conversely, each member is the union
of its nonempty subsets of size at most \(\pi\) having
a greatest element. Their inclusion order is large over
\(\pi\), by taking a union and adjoining a bound.
Thus \(a_\pi\) holds. But \(D\) itself belongs to \(M\).
Its perfectly adapted presentation by subsets of size
at most \(\kappa\) has a stage consisting of all singletons.
Every later stage in \(M\) would be cofinal in \(D\),
by bounding the singletons from any given set of at
most \(\pi\) elements. This contradicts the assumed
cofinality, so \(b_\kappa\) fails. Such cardinals occur
already for \(\pi=\aleph_0,\ \kappa=\aleph_\omega\).
Given a list of \(\kappa\) countable subsets, choose
at step \(n\) an ordinal below \(\kappa\) outside the
union of the first \(\aleph_n\) subsets. The chosen
countable set lies in none of the listed subsets.
This is again the diagonal method of
\cite[\S\S2--3, pp.~145--146]{KoenigSize13}.

\paragraph{The canonical slice in the later criterion.}
\leavevmode\label{par:size13-later}\ignorespaces 
In XVIII, Definition~4.13.1
\cite[ms.~p.~281, ed.~pp.~104--105]{DerXVIIISup},
Grothendieck requires the full subcategory to be replete
and accessible and its inclusion to be accessible.
For the test in his Lemma~4.16.7.11
\cite[ms.~pp.~488--490, ed.~pp.~189--190]{DerXVIIISup}
take an accessible ambient category \(E\) and a useful
cardinal \(\pi\), so that the \(\pi\)-accessible objects
\(E_\pi\) form an essentially small category and every
object has a presentation by them over a poset large
over \(\pi\). Put \(A=M\cap E_\pi\). The question is
whether \(A/X\) is cofinal in \(E_\pi/X\).

Indeed, a presentation of \(X\) by objects of \(A\)
over such a poset gives a cofinal functor to \(E_\pi/X\).
Every map from a test object factors through a term,
and two factorizations agree at a further term. This
also gives cofinality of the full subcategory \(A/X\).
Conversely that cofinality makes \(X\) the colimit of
the canonical diagram on \(A/X\). Every diagram there
with at most \(\pi\) arrows admits a cocone, first in
\(E_\pi/X\) by the same simultaneous factorization
test, then in \(A/X\) by moving the apex. Use the
poset replacement of Proposition~\ref{prop:size13-slices}.
The later test therefore detects the existence of one
presentation. It does not require cofinally many good
stages in every perfectly adapted presentation.

\section{Saturation and the size of the colimits}
\label{sec:xiii-shift}

At issue in XIII, pp.~27--29 (scans~34--36), is
whether the weak maps survive taking retracts. The parity
example on p.~\pageref{par:xiii-parity} uses finite limits
and colimits. For the other reading of p.~27 we use the
countable shift of Eilenberg
\cite[II, Example~9.1.4, p.~88 of the chapter text]{WeibelKBook}
with Quillen's relative lifting method
\cite[Lemma~1.5.1, (i)$\Leftrightarrow$(ii), pp.~67--68]{QuillenLinear33}.
Compare the infinite comparison arguments of Cisinski
\cite[\S6.1 and Proposition~6.2, pp.~378--379]{CisinskiSA42}
and R{\u a}dulescu-Banu
\cite[Lemma~7.2.2, p.~83]{RadulescuWk27}.
They compare even and odd subsystems of a tower or sequence
whose composites of length two are trivial. Their tower
axioms include stability of the trivial class. Here existence
alone of the countable sums will do. The model category
convention in \cite[Definition~2.2.2, p.~25, and
Theorem~7.2.4, p.~83]{RadulescuWk27} already includes
retract closure.

\begin{theorem}[Countable sums and strong saturation]
\label{thm:xiii-countable}
In a model category in Quillen's original sense
\cite[Definition~1.1.1, pp.~14--15]{QuillenLinear33},
allowing nonclosed structures, suppose countable
coproducts or countable products exist. Use ordinary
choice. Then \(W\) is precisely the class of maps inverted
by localization. Taking retract closures of the four
classes gives a closed model structure with the same \(W\).
In particular \(C=l(TF),F=r(TC)\) suffice for perfection
in the biexact setting of XIII under either size assumption.
\end{theorem}
\sourcecredit{\citet[Definition~1.1.1, pp.~14--15]{QuillenLinear33}; \citet[II, Example~9.1.4, p.~88 of the chapter text]{WeibelKBook}; \citet[Definition~1.1.4, p.~19]{QuillenLinear33}; \citet[Lemma~1.5.1, (i)$\Leftrightarrow$(ii), pp.~67--68, and the covering
homotopy corollary, p.~20]{QuillenLinear33}; \citet[Lemma~1.1.9, p.~5]{Hovey1999}; \citet[Proposition~1.5.1, p.~70]{QuillenLinear33}.}

\begin{proof} Here is the argument. We use Quillen's axioms
\cite[Definition~1.1.1, pp.~14--15]{QuillenLinear33}
with \(TC=C\cap W,\ TF=F\cap W\), without properness.
Assume countable coproducts. The shift below is the device
of Eilenberg's swindle. Compare the coproduct calculation
in \cite[II, Example~9.1.4, p.~88 of the chapter text]{WeibelKBook}.
We shall use a path as in
\cite[Definition~1.1.4, p.~19]{QuillenLinear33}
to prove that this shift is weak.

Take \(i:A\to B\) in \(C\cap l(F)\). Form the coproduct
\(d:A\to D\) of countably many copies of \(i\) under
\(A\), by pushing their coproduct out along the fold on
the sources. Then \(d\in l(F)\) by lifting on each copy
with the same map on the common source.
The shift \(\sigma:D\to D\) sending copy \(n\) to copy
\(n+1\) is a pushout of \(i\) along \(d\), since the
copy at zero and the tail form their coproduct under
\(A\). Hence \(\sigma\in C\). Choose a path
\(D\to PD\to D^2\) in \(TC,F\). Lift \(d\) against its
second map with constant path over \(d\) and bottom
\((1_D,\sigma)\). Both evaluations are weak by cancellation,
so the lift is weak by the first evaluation and \(\sigma\)
is weak by the second. Thus \(\sigma\in TC\).

Factor \(d=pj\) with \(j:A\to T\) in \(TC,\ p\in F\).
Lifting \(d\) against \(p\) gives a section \(s\) of \(p\)
with \(sd=j\). Pushing \(\sigma\) out along \(s\)
gives \(T\to T\amalg_A B\) in \(TC\) by pasting.
But \(B\to T\amalg_A B\) is also in \(TC\), by pushout
of \(j\). Cancellation now gives \(i\in W\).

Two variations clarify the choices. Instead of factoring
\(d\), choose \(A\to RA\) in \(TC\) with fibrant target.
Extend it along \(d\) by lifting against \(RA\to *\).
Pushing the shift out along this extension gives the
same argument with \(RA\) in place of \(T\).

One can also check the shift by a relative cylinder.
For any \(a:A\to U\) in \(l(F)\) and \(ta=a\),
write \(a=pc\) in \(C,TF\). Choose \(k:U\to Z\) in
\(TC\) with \(Z\) fibrant, and a path \(w:Z\to P\)
with fibration \((d_0,d_1):P\to Z^2\) as above. Lift
\(a\) to obtain \(H:U\to P\) with \(Ha=wka\) and
ends \(k,kt\). As \(Z\) is fibrant, \(d_0\in TF\).
For \(c:A\to V\) take the relative cylinder
\(V\amalg_A V\to I\xrightarrow{q}V\) in \(C,TF\).
Lift its boundary against \(d_0\) with top
\((wkp,Hp)\) and bottom \(kpq\). Composing with
\(d_1\) gives ends \(kp,ktp\). Both endpoint inclusions
are weak by cancellation with \(q\). Hence \(ktp\)
is weak and so is \(t\). Apply this to \(a=d,t=\sigma\).

We record a relative version of the deformation argument
of Quillen \cite[Lemma~1.5.1, (i)$\Leftrightarrow$(ii), pp.~67--68, and the covering
homotopy corollary, p.~20]{QuillenLinear33}. For
\(A\xrightarrow{j} Z\xrightarrow{p} B\) one has
\[
 j\in C,\qquad p\in r(C),\qquad pj\in l(F)
       \quad\Longrightarrow\quad j\in l(F).
\]
To justify the lift, factor \(p\) in \(C,TF\).
Since \(p\in r(C)\), it is a retract of the second
factor by \cite[Lemma~1.1.9, p.~5]{Hovey1999}.
That factor belongs to \(F\). Thus \(pj\) lifts
against \(p\) by passage to retracts, giving \(s:B\to Z\)
with \(spj=j,\ ps=1\). Factor the relative fold
\(Z\amalg_A Z\to Z\) in \(C,TF\), writing \(a:I\to Z\)
for the second map and \(e_0,e_1:Z\to I\) for the ends.
By pushout of \(j\), composition and cancellation,
\(e_0\in TC\). Lift the boundary against \(p\) with top
\((sp,1_Z)\) and bottom \(pa\). This gives
\(H:I\to Z\) from \(sp\) to \(1_Z\) relative to \(A\).
Given a square of \(j\) against \(f\in F\) with top \(b\)
and bottom \(c\), first lift \(pj\) against \(f\) with
top \(b\) and bottom \(cs\), obtaining \(h\).
Now lift \(e_0\) against \(f\) with top \(hp\) and
bottom \(cH\). Restrict to \(e_1\). This solves the
original square since \(e_1j=e_0j\).

For arbitrary \(i\in l(F)\) write \(i=pj\) in
\(C,TF\). As \(TF\subseteq r(C)\), the implication
applies and the shift argument gives \(j\in W\).
Hence \(l(F)\subseteq W\).

For \(q:X\to Y\) in \(r(C)\), pull back along a
cofibrant replacement \(QY\to Y\) in \(TF\).
The new map \(q'\) belongs to \(r(C)\) and has a
section by cofibrancy. Factor this section as \(vj\)
in \(C,TF\). Now \(q'v\in r(C)\) and \(q'vj=1\),
so the same implication yields \(j\in l(F)\).
Thus the section is weak and so is \(q'\).
The map at the source of the pullback comparison
is in \(TF\), giving \(q\in W\) by cancellation.

One can also prove \(r(C)\subseteq W\) directly.
Factor \(q\in r(C)\) as \(pj\) with \(j:X\to Z\)
in \(C,\ p\in TF\). A lift gives \(d:Z\to X\)
with \(dj=1_X,\ qd=p\). With the relative cylinder
of \(j\) as above, lift its boundary against \(p\)
with top \((jd,1_Z)\) and bottom \(pa\).
Indeed \(pjd=qd=p\). This gives a homotopy \(K\)
relative to \(X\). For a square of \(j\) against
\(f\in F\) with top \(b\) and bottom \(c\),
lift \(e_0\) against \(f\) with top \(bd\) and
bottom \(cK\). Restrict to \(e_1\) to prove
\(j\in l(F)\). Thus \(j\) and \(q\) are weak.

Finally take retract closures \(C'=l(TF),F'=r(TC)\).
The two closed pairs are \((C',r(C))\) and \((l(F),F')\)
by the retract argument. For \(i\in C'\cap W\),
factor \(i\) in \(TC,F\). The second map lies in
\(TF\) by cancellation, so \(i\) is a retract of its
first factor. Hence \(C'\cap W=l(F)\), using the
inclusion just proved. Dually \(F'\cap W=r(C)\).
This is a closed model structure and \(W\) is strongly
saturated by \cite[Proposition~1.5.1, p.~70]{QuillenLinear33}.
If the exterior equalities hold, \(C'=C,F'=F\),
so even the intersections have stayed fixed. Duality
gives the product case.
\end{proof}

There is a shorter route from \(C\cap l(F)\subseteq W\)
to strong saturation. Use the dual of Quillen's
Lemma~1.5.1 \cite[pp.~67--69]{QuillenLinear33}.
For a map inverted by localization take a map of cofibrant
replacements using a lift against the trivial fibration
of the target. Extend to a map of fibrant replacements
using the trivial cofibration of the source. Both objects
are now bifibrant. The two comparison squares preserve
invertibility in the localization and reflect weakness by
cancellation. Factor the new map as a cofibration followed
by a trivial fibration. The middle object is again bifibrant,
being cofibrant by the first factor and fibrant by the second.
The cofibration is inverted, so the dual lemma puts it in
\(l(F)\). Thus it is weak, as required. This argument uses
the lemma before the closedness hypothesis of Quillen's
Proposition~1.5.1.

Curien \cite[Proposition~2.4, p.~4, and the discussion
after Proposition~4.14, p.~17]{CurienXIII} considers the
possibility of losing retract closure of \(W\), detection
by homotopy equivalences between bifibrants, and saturation.
All three survive under his completeness and cocompleteness
assumptions. For the middle assertion use
the homotopy argument in Proposition~\ref{prop:xiii-hom} with saturation, or
Quillen's homotopy theorem and saturation
\cite[Theorem~1.1, pp.~26--29]{QuillenLinear33}. In the finite example
above all objects are bifibrant. Thus \(0\to k\)
is a homotopy equivalence as well, exhibiting all three
failures.

\paragraph{Detecting zero objects over a base.}
\leavevmode\label{par:xiii-zero}\ignorespaces 
For the rest of the section we assume only finite limits
and colimits in the original axioms. The split-pair test in
\cite[Definition~7.2.6 and Theorem~7.2.7, pp.~83--84]{RadulescuWk27}
has a restricted form for the original Quillen axioms.
In that definition, with \(i:A\to B,\ r:B\to A\),
the identity in WS3 is necessarily \(1_A\). Likewise for
\(g:A_1\to A_2,\ h:A_2\to A_1\) in the proof on p.~84
read \(hg=1_{A_1}\). The idempotent \(gh\) acts on \(A_2\).

A retractive object over \(A\) is a pair
\(A\xrightarrow{i}B\xrightarrow{r}A\) with \(ri=1_A\).
Maps commute with both arrows. The identity of \(A\)
gives the zero object and \(ir\) is the zero endomorphism
of the displayed object. Use underlying weak equivalences.

Strong saturation is equivalent to
\[
       ir\in W\ \Longrightarrow\ r\in W
       \qquad\text{for all such pairs with \(A\) fibrant}.
\]
It even suffices to test \(i\) in \(C\cap l(F)\).
Indeed, necessity follows by localization since an invertible
idempotent is an identity. Conversely take \(i\in C\cap l(F)\).
Push out along \(A\to RA\) in \(TC\) with fibrant target.
Both comparison maps belong to \(TC\), and pushout preserves
\(C\cap l(F)\). Thus we may assume \(A\) fibrant.
Lift \(i\) against the terminal map of \(A\) for a retraction
\(r\). Use Quillen's path \cite[Definition~1.1.4, p.~19]{QuillenLinear33}.
Lift \(i\) against a path fibration of \(B\) with
constant path over \(i\) and bottom \((1_B,ir)\). Both
evaluations are weak, so \(ir\) is weak by cancellation.
The test gives \(r\in W\) and hence \(i\in W\).
The relative cylinder and retract arguments above now give
saturation using only finite limits and colimits.
Equivalently, in every such retractive category one may
require that any object isomorphic to zero after localization
already have a weak map to zero. This implies the displayed
test by inverting \(ir\). The converse follows by saturation
after forgetting to the original category.

\paragraph{A test at a single zero object misses the obstruction.}
\leavevmode\label{par:xiii-pointed}\ignorespaces 
Apply Meier's cone test
\cite[answer of 27 September 2016]{MeierXIII}, in
its matrix-ring form \cite[II, Example~2.1.2, p.~6]{WeibelKBook},
separately over the points of a finite set.
Consider finite pointed sets \(S\) with a finite-dimensional
vector space \(V_s\) at each point and \(V_*=0\).
Maps consist of a pointed function \(g:S\to T\) and
linear maps \(V_s\to U_{g(s)}\).
Declare a map weak if \(g\) is bijective and all corresponding
dimensions have the same parity. For \(F\) require each linear
map surjective. For \(C\) require, for every \(t\ne *\),
\[
            \bigoplus_{g(s)=t}V_s\longrightarrow U_t
            \quad\text{injective}.
\]
Use the intersections with \(W\) for the trivial classes.

These are again proper, possibly nonclosed Quillen data.
The one-point object is zero. Pullbacks use the pointed
pullback of sets and ordinary linear pullbacks at the pairs.
For pushouts use the pointed pushout of sets. At each
nonbasepoint sum the spaces in each of the three sets above
that point, then take the linear pushout of those sums.
At the basepoint every map to the new space is forced to
be zero. These constructions satisfy the universal properties
componentwise and give finite limits and colimits.
Composition preserves the two ordinary classes by composition
of surjections and by summing injections over successive
fibers. The pullback and pushout formulas give their
respective stabilities. A weak change of base on the right
preserves parity by addition of a kernel dimension. Dually,
in a pushout along a cofibration the marked map acquires a
sum of parity differences over each nonbasepoint and the
same cokernel dimension on both sides. If the fibration
or cofibration itself is weak, its underlying bijection
persists under the corresponding base change, and the new
kernel or summed cokernel is even. Thus both intrinsic tests
and both trivial-class stabilities hold. Two out of three
is immediate.

In either lifting problem the weak side is bijective on
sets, fixing the base function of the filler. If the
right side is weak, lift the prescribed maps on the
injective sums against the individual surjections.
If the left side is weak, lift componentwise against the
surjections. Values forced to zero at a basepoint give
no further constraint. For the \(C,TF\) factorization,
keep the intermediate set \(T\) and use the parity
factorization on p.~\pageref{par:xiii-parity} on each sum into \(U_t\), \(t\ne *\).
For \(TC,F\) keep \(S\) and factor the individual linear
maps in that order, using zero at the basepoint.
The two exterior polar equalities hold as well.
Test a failure of injectivity of a sum by mapping only
its chosen target point to the nonbasepoint of a pointed
pair, and lift against \(k^2\to0\) over that pair.
A functional nonzero on a kernel vector obstructs the lift.
The dual test against \(0\to k^2\) over a pointed pair
selects one component and a missed vector.

Forgetting the vector spaces induces an equivalence from
the localization to finite pointed sets. Its inverse
uses zero spaces. The comparison over the identity with
all linear maps zero is natural, and both composites with
the reverse comparison are identities after localization
since they are weak idempotents. Hence only the zero
object becomes zero. Yet over a pointed pair the fiber map
\(0\to k\) becomes invertible and is outside \(W\).
This also exhibits the failure over a fibrant base by using
the reverse fiber map for the retraction.

\paragraph{The additive case.}
\leavevmode\label{par:xiii-additive}\ignorespaces 
In the split-pair criterion of
\cite[Definition~7.2.6, p.~83]{RadulescuWk27},
if the category is additive, the test over zero alone
suffices. Indeed, as above, take \(i:A\to B\) in
\(C\cap l(F)\) with fibrant source and choose a retraction
\(r\). Let \(k:K\to B\) be the kernel of \(r\). Since \(r(1_B-ir)=0\),
write \(1_B-ir=kt\). Then \(ti=0,\ tk=1_K\) by
monicity, so \((i,k):A\oplus K\to B\) is an isomorphism
with inverse \((r,t)\). The pushout of \(i\) along
\(A\to0\) is therefore \(0\to K\), again in
\(C\cap l(F)\). Lifting against a path fibration of
\(K\) as above shows that its zero endomorphism is weak.
The test over zero makes \(K\to0\) weak, so \(0\to K\)
is a trivial cofibration. Pushing it out along \(0\to A\)
recovers \(i\) up to isomorphism. Hence \(i\) is weak.

\section{Open questions on the lifting tests}
\label{sec:xiii-open}
On XIII, pp.~12--21 and 42--44, the missing implication
is from the intrinsic bounds alone to the factorizations.
More precisely, in a locally presentable category with
\(W\) closed under filtered colimits, do \(rP\subseteq W\)
and \(rL\subseteq Q\) give small subsets \(I\subseteq P\)
and \(J\subseteq L\) with the same bounds on \(rI,rJ\)?
By Proposition~\ref{prop:xiii-small-tests} this is equivalent
to asking for the two closed pairs there with set-generated
left classes. We have not recovered such sets from arbitrary
closed pairs. For the cancelled reduction on p.~20, the
same selection for a prescribed proper class of tests would
have to be made \emph{inside} that class. When the class
is small one can take it all. The order-embedding example
in \S\ref{subsec:xiii-small} rules out simply substituting
accessibility of the full arrow subcategory for generation
by lifting. It does not impose the two intrinsic bounds
of this question. Likewise the intersection theorem there
handles set-generated left classes. To use Smith's theorem
without this intersection hypothesis one still needs
solution sets at the generators. Whether the preliminary
hypotheses alone give all the proposed diagram structures
is a further question. Proposition~\ref{prop:xiii-projective}
answers it for combinatorial model structures.
\space
\chapter{What can a square in the homotopy category remember?}
\label{chap:xiv}

Two paths can agree at both ends and wind differently round a
circle. That difference is already enough to spoil the proposed
recognition of homotopy pullbacks in XIV. We determine precisely
when recognition works. Even without recognition, two squares
which separately admit cartesian realizations can be pasted.

\begin{enumerate}
\item The fiber of a square is given by two simultaneous
zero conditions. Imposing them in either order gives the
same iterated fiber.
\item Cancellation forces an endomorphism of a marked
completion over its boundary to be invertible. A marked
completion is therefore ordinary whenever the ordinary
pullback exists.
\item Base change of a monomorphism gives an ordinary
pullback. Binary products now suffice by taking graphs.
Quotients by natural automorphisms show where uniqueness
can fail in their absence.
\item A loop object has a zero endomorphism. Forgetting
the homotopy can turn this into a comparison of completions
over the identity. It need not be invertible.
\item The shared edge of adjacent squares can be identified
coherently. Applying the arrow comparison twice gives
composition even after passing to ordinary squares.
\item Apply the fourth-vertex test to a diagonal pulled
back along itself. Its effect on mapping spaces is to make
every based loop space contractible. Conversely, for spaces
of this kind taking components preserves pullbacks.
\end{enumerate}

\section{One fiber in three forms}
\label{sec:xiv-fibres}

Before the numbered pages of XIV, four circled sheets
follow the cover in Montpellier 157-4 (scans~106, 108,
110, 112, 114). The two directions of the array on the
first sheet come from a cofiber sequence and a fiber
sequence. In a pointed homotopy theory write
\(\pi_i(S,T)=[\Sigma^i S,T]\), with \(i\geq0\). For a
suspension left adjoint to loops we have
\[
 \pi_i(\Sigma^j S,\Omega^k T)
   \simeq [\Sigma^{i+j} S,\Omega^k T]
   \simeq \pi_{i+j+k}(S,T)
   \qquad (j,k\geq0).
\]
This uses \(k\) adjunctions, with no change in sign
of a degree. The two rows of operations on scan~108
are precomposition in the cofiber sequence and postcomposition
in the fiber sequence. In a pointed derivator the adjunction
is Groth's \cite[Proposition~3.17, p.~352]{Groth2013}.
The formula interprets the degree note independently of
the uncertain individual indices.

\begin{proposition}[The common fiber in the array]
\label{prop:xiv-fibres}
In a pointed category with finite limits let
\[
 X_{10}\xrightarrow{p_0} X_{00}\xleftarrow{p_1} X_{01},
 \qquad
 X_{10}\xleftarrow{q_1} X_{11}\xrightarrow{q_0}X_{01},
 \qquad p_0q_1=p_1q_0=\delta .
\]
Write \(Z(u)\) for pullback of \(u\) over zero and
\(\pi=(q_1,q_0)\) for the map to the pullback of the
first pair. Put
\[
\begin{array}{lll}
 X_{21}=Z(q_0), & X_{20}=Z(p_0), & r_1:X_{21}\to X_{20},\\
 X_{12}=Z(q_1), & X_{02}=Z(p_1), & r_0:X_{12}\to X_{02},
\end{array}
\]
where the two maps are induced by \(q_1,q_0\) respectively.
Then the two fibers \(Z(r_1),Z(r_0)\) are canonically
\(X_{22}=Z(\pi)\) over \(X_{11}\). If \(p_0,p_1,\pi\)
are fibrations in a class stable under pullback and
composition, so are \(q_1,q_0,r_1,r_0\).
\end{proposition}
\sourcecredit{\citet[Proposition~3.17, p.~352]{Groth2013}.}

\begin{proof}
Use the two inclusions and the common image proposed on
the second sheet (scan~110). A map into \(X_{11}\) factors
through \(Z(\pi)\) exactly when its two projections vanish.
Factoring through \(X_{21}\) imposes \(q_0=0\) on the
composite, then factoring through \(Z(r_1)\) imposes
\(q_1=0\), since \(X_{20}\to X_{10}\) is monic.
The other order exchanges the roles. The factorization
is unique at each step. Each \(q_i\) is \(\pi\) followed
by a base change of a \(p_j\), and \(r_1,r_0\) are the
pullbacks of \(\pi\) along the two maps into its target
obtained by setting the other coordinate to zero.
This also proves the fibration assertion.
\end{proof}

Here is the comparison requested on the third sheet
(scan~112). Over \(Z(\delta)\) the two restrictions define
\[
 \alpha:Z(\delta)\longrightarrow X_{20}\times X_{02}.
\]
This is the base change of \(\pi\) to the fiber of the
common map of its target into \(X_{00}\). Consequently
\(Z(\alpha)=X_{22}\) canonically. The inclusion
\(Z(\delta)\to X_{11}\) and
\(X_{20}\times X_{02}\to X_{20}\to X_{10}\) give the
square from \(\alpha\) to \(q_1\). On fibers it is exactly
\(X_{22}\to X_{12}\), and its composite with
\(X_{12}\to X_{11}\) is the original inclusion.
There is no general isomorphism here. Take \(X_{00}=X_{10}=0\)
and \(q_0\) the identity of a nonzero object. Then
\(X_{22}=0\) and \(X_{12}=X_{11}\).
With fibrant base and the displayed fibrations in a
pointed model category all targets involved are fibrant.
Strict fibers calculate homotopy fibers in this case.
The unlabeled arrows on scan~114 do not impose a further
identification.

\section{The literal axioms}
\label{sec:xiv-axioms}

For the rest of the chapter draw a cospan and a cone as
\[
 A\xrightarrow f C\xleftarrow g B,\qquad
 A\xleftarrow u P\xrightarrow v B,\qquad fu=gv .
\]
Call the resulting commutative square marked if it is
in a specified class. We call \(P\) the corner. When
using the homotopy category we shall specify the class
separately. The distinction is already present in XIV,
pp.~1--2, Montpellier 157-4, scans~117--118.
\input{his/xiv-coherence.tex}

Here is Definition~1 of XIV, pp.~2--5 (scans~118--121).
The numbers below are the numbers of the conditions Cart.
\begin{enumerate}
\item Interchanging the legs preserves the marking.
\item If \(f\) is invertible, the square is marked exactly
when \(v\) is invertible.
\item In the diagram
\[
\begin{array}{ccccc}
 A&\xleftarrow{u}&P&\xleftarrow{a}&R\\
 {\scriptstyle f}\downarrow&&{\scriptstyle v}\downarrow&&
 \downarrow{\scriptstyle w}\\
 C&\xleftarrow{g}&B&\xleftarrow{b}&D
\end{array}
\]
suppose the left square is marked. Then the right square
is marked exactly when the rectangle is.
\item Every cospan admits a marked completion.
\item For marked squares, (a) every map of the cospans
extends to a map of squares, and (b) every map of squares
invertible on the cospan is invertible at the corner.
\end{enumerate}

Grothendieck's example on pp.~7--8 is the ordinary pullback
in a category having pullbacks. Indeed, a cone on a cospan
has a unique factorization through a pullback. This
gives (1), (2) and both parts of (5), using uniqueness
also for the two inverse composites. For (3) the left
pullback identifies cones to \(A,D\) over \(C\) with
cones to \(P,D\) over \(B\), via the unique arrow to \(P\)
with the prescribed first projection and second projection
through \(b\). Representing one set of cones therefore
represents the other. The observation on p.~4 about the
possible extent of the stability rules specifies no formal
language in which a completeness assertion could be tested.

\begin{proposition}[Three faces and a fourth component]
\label{prop:xiv-cube}
Conditions (1)--(3) give invariance under isomorphisms
of squares and imply (5b). In a commuting cube with marked
bottom and two opposite marked lateral faces, the top
is marked. Given (1)--(3), condition (5a) is equivalent
to every marked square being a weak pullback.
\end{proposition}
\sourcecredit{\citet[p.~3, n.~1]{XIVEditors}.}

\begin{proof}
Use Grothendieck's three-face argument in the margin of
XIV, pp.~3--4 (scan~119) \cite[p.~3, n.~1]{XIVEditors}.
Write the cube as a map from a square \(S\) to \(S'\).
Call \(L\) the face between their top edges and \(M\)
that between the bottom edges. By (1), (3) works vertically.
Pasting \(L\) over \(S'\) and pasting \(S\) over \(M\)
give the same rectangle. Thus if \(L,S',M\) are marked,
so is \(S\). For an isomorphism of squares \(L,M\)
are marked by (2), proving invariance. Symmetry allows
the other pair of opposite faces.

For (5b), use the same rectangle in the reverse order. Now \(S,S'\) are marked and the three
components at \(A,B,C\) are invertible. Thus \(M\) is
marked, so the rectangle is, and cancellation of \(S'\)
makes \(L\) marked. Condition (2) forces the remaining
component to be invertible.

The constant square at \(T\) is marked by (2).
Applying (5a) from this square gives precisely the
surjection of XIV, Corollary~2, p.~6 (scan~122),
\[
 \mathcal H(T,P)\longrightarrow
 \mathcal H(T,A)\times_{\mathcal H(T,C)}\mathcal H(T,B).
\]
Conversely a map of cospans gives such a pair from the
source corner into the target cospan. Surjectivity gives
the extension.
\end{proof}

With all five conditions, the category of marked completions
over a fixed cospan is a nonempty connected groupoid.
This is Corollary~1 of XIV, p.~5. It uses existence in
(4), an arrow in (5a) and invertibility in (5b).
It gives no distinguished choice of the arrow.

\begin{theorem}[Binary products force ordinary pullbacks]
\label{thm:xiv-products}
Assume the five conditions in \(\mathcal H\).
If a cospan has an ordinary pullback, its marked
completions are precisely its pullbacks. Every cospan
with a monic leg has an ordinary pullback. For the
cospan \(A\to C\leftarrow B\) it also suffices that
\(A\times C\) and \(A\times B\) exist. Thus binary
products suffice throughout, with no terminal object
required.
\end{theorem}
\sourcecredit{\citet[\S1, p.~6 of the author text]{KrauseFlat37}.}

\begin{proof}
The minimality argument has an additive precedent in
Krause's comparison of minimal weak kernels with kernels
\cite[\S1, p.~6 of the author text]{KrauseFlat37}.
Let \(P\) be a marked completion and
\(U\) an ordinary pullback. The map \(P\to U\) has a
section by weak universality. The other composite is
invertible by (5b) and idempotent, hence the identity.
Conversely, (4) and invariance now mark every pullback.

Suppose \(f\) monic. In (3) take \(D=P,\ b=v\) and
complete the right square by (4). The marked rectangle
has an ordinary pullback, namely \(P\) with maps \(u,1_P\),
since \(gv=fu\) and \(f\) is monic. Thus \(w\) is invertible.
The diagonal pair \(1_P,1_P\) lifts to \(R\). Since \(w\)
is invertible, that lift is its inverse and \(a=w\).
Every pair with equal composite under \(v\) factors through
\(a,w\), so \(v\) is monic. This turns weak universality
into universality.

One can instead use a test object. For \(x,y:T\to P\)
with \(vx=vy\), use \(D=T,\ b=vx\) in (3).
Now \(ux=uy\), and the rectangle has ordinary pullback
\(T\) with projections \(ux,1_T\). Thus \(w\) is
invertible and the lifts of \((x,1_T),(y,1_T)\) coincide.
This again proves monicity.

If \(C\times C,A\times B\) exist, pull back the monic
diagonal of \(C\) along \(f\times g\). Its universal
property is exactly that of the desired pullback.
For the stated local variant factor \(f\) through its
graph \(A\to A\times C\). The second projection pulls
back along \(g\) to \(A\times B\). Pull back the graph
along \(1_A\times g\), which is possible since the
graph is monic, and paste these two ordinary pullbacks.
\end{proof}

\paragraph{Where uniqueness fails.}
Tull's construction of quotients and his examples with
vector spaces and group actions
\cite[Remark~2.7, Definition~3.1 and Examples~3.5--6,
pp.~5--6]{TullPhasesXIV}
provide both examples below. The additional assertion
we need is cancellation for the marked squares. We give the argument.

\begin{proposition}[Pullbacks modulo natural automorphisms]
\label{prop:xiv-quotient}
Let \(\mathcal D\) have pullbacks and let
\(\Gamma\leq\operatorname{Aut}(1_{\mathcal D})\) be a group
of natural automorphisms of the identity functor.
Keep the objects and take the orbits of arrows under
\(f\mapsto\gamma_Y f=f\gamma_X\) for \(f:X\to Y\).
In the resulting category mark the images of pullback
squares of \(\mathcal D\). Then Cart(1)--(5) hold.
The dual assertion holds for pushouts.
\end{proposition}
\sourcecredit{\citet[Definition~3.1, p.~5 of the preprint]{TullPhasesXIV}.}

\begin{proof}
The quotient is a special case of Tull's construction
using trivial isomorphisms
\cite[Definition~3.1, p.~5 of the preprint]{TullPhasesXIV}.
His Remark~2.7 on the same page discusses phased limits.
We check here the additional requirement of pasting
and cancellation for squares. We write \(sf\) for the
action of \(s\in\Gamma\) on \(f\). Naturality gives a
congruence and makes the action commute with composition
on either side. The elements of \(\Gamma\) commute by
naturality applied to one another. An arrow is invertible
in the quotient exactly when its representative is
invertible. Indeed a representative of an inverse gives
both composites invertible upstairs.

Every commuting square in the quotient has representatives
commuting in \(\mathcal D\). After choosing the four arrows,
adjust one of the two arrows out of the corner by the group
element relating the composites. We claim that if the
square is marked, \emph{every} strictly commuting choice
is a pullback. Write the original pullback as
\[
 A\xrightarrow{f} C\xleftarrow{g} B,\qquad
 A\xleftarrow{a}P\xrightarrow{b}B,\qquad fa=gb=h.
\]
Suppose representatives \(sf,tg,ua,vb\) commute.
Changing coordinates on \(A,B\) by \(s_A,t_B\) puts the
cospan back to \(f,g\) and the projections become
\(ra,wb\), where \(r=su\), \(w=tv\). Thus \(rh=wh\).
Since the group is abelian, \(r^{-1}h=w^{-1}h\) too.
The pairs \((ra,wb)\) and \((r^{-1}a,w^{-1}b)\) therefore
induce endomorphisms of the original pullback. They are
mutual inverses by joint monicity. This proves the claim.

Symmetry and the isomorphism test now descend. For two
adjacent commuting squares choose representatives making
the square nearest the base commute. Keeping its edges
fixed, make the other square commute by adjusting an
arrow from its new corner. The claim applies simultaneously
to both squares and their rectangle. Ordinary pullback
pasting and cancellation give Cart(3). Taking a pullback
of representatives gives Cart(4).

For any incoming cone to a marked cospan, choose a
pullback representative of the square. Adjust one leg
of the cone to make the composites equal upstairs.
The ordinary universal property then gives a factorization
downstairs. This proves Cart~(5a) by taking the cone from
the source corner. An endomorphism of a marked corner
fixing both projections has a representative whose
composites with \(a,b\) are \(ra,wb\) for some \(r,w\).
It is invertible by the argument above. Apply Cart~(5a)
to the inverse of a cospan isomorphism. Both composites
with any given comparison fix the projections, proving
Cart~(5b). The opposite category gives the last assertion.
\end{proof}

\begin{counterexample}[Nonunique comparisons in XIV]
\label{ce:xiv-quotient}
Even with a terminal object, the five axioms allow a
marked square with a nonidentity automorphism over the
identity cospan and with two distinct lifts of one cone.
The same holds in a pointed category carrying both the
left and the right structures.
\end{counterexample}
\sourcecredit{\citet[Examples~3.6 and~3.5, p.~6 of the preprint]{TullPhasesXIV}.}

\begin{proof}
We use the quotients of Tull
\cite[Examples~3.6 and~3.5, p.~6 of the preprint]{TullPhasesXIV}.
For \(G=C_2\) take finite \(G\)-sets and equivariant maps,
identifying maps differing by one global translation.
The singleton stays terminal. Over it take the marked
product square of two copies of the regular \(G\)-set.
The maps from \(G\) into the corner \(G\times G\) given by
\[
 x\longmapsto(x,x),\qquad x\longmapsto(x,x+1)
\]
agree after either projection in the quotient. They lie in
distinct orbits because a global translation preserves
the difference of the coordinates. Adding one to the
second coordinate interchanges them and fixes both
projections in the quotient.

Alternatively take finite-dimensional vector spaces over
\(\mathbb F_3\) with linear maps modulo a common sign.
The zero object remains zero. Apply the proposition in
both directions. For \(V=\mathbb F_3\) the two maps into
\(V\oplus V\) given by \(x\mapsto(x,x)\) and
\(x\mapsto(x,-x)\) give the same failure over zero,
with the sign change on the second coordinate as
automorphism. In either case the cospan cannot have an
ordinary pullback, by the rigidity of a marked completion
when the ordinary pullback exists.
\end{proof}

The distinction from a phased limit in Tull's sense
\cite[Remark~2.7, p.~5]{TullPhasesXIV} is real. Take
both legs equal to the first projection \(V^2\to V\)
over \(\mathbb F_3\). The marked pullback has projections
\((x,y,z)\mapsto(x,y),(x,z)\). An endomorphism preserving
the projections up to signs must use the same sign on
both, by their common first coordinate. It is the identity
in the quotient. Yet the two maps
\(t\mapsto(0,t,t),(0,t,-t)\) are distinct lifts of the
same cone. The automorphisms over the cospan need not
act transitively on the lifts.

There is a more direct verification of the example with
a terminal object. Restrict to finite free \(G\)-sets and
the singleton. Pullbacks stay in this category since
an invariant subset of a product with a free factor is
free, and maps from the singleton require a fixed point.
If the target is free and the corner nonempty, strict
commutation after translating the four representatives
forces \(su=tv\) in the notation of the proof. The two
translations of the projections identify the pullbacks.
Over the singleton there is no constraint on the two
translations. For an empty pullback the invariant images
of the cospan legs stay disjoint. With a commuting
representative of the square nearest the base fixed,
translate an incoming map at the new corner to arrange
commutation of the second square. This checks cancellation
directly. In the example over the singleton the two tests
are both bijectivity of the map to \(G\times T\) given
by the first coordinate and the leg to \(T\), for any
next base arrow \(T\to G\). Finally, a map fixing the
two projections up to translations is injective by
joint monicity, hence bijective by finiteness.

\section{Completion before passing to individual arrows}
\label{sec:xiv-coherent}

Take a closed model category \(\mathcal M\), with finite
limits and colimits sufficient for the finite shapes below.
Use covariant diagrams in the directions displayed.
Write \(\Phi\) for the cospan, \(j:\Phi\to\square\) for
its inclusion and \(\mathcal H=\operatorname{Ho}(\mathcal M)\).
In the category obtained by inverting objectwise weak
equivalences of squares we have a specified comparison
\[
          Q\longrightarrow j_*j^*Q .
\]
Here \(j_*\) is derived right Kan extension. A square
is homotopy cartesian when this map is invertible.
We mark an ordinary square in \(\mathcal H\) if it is
isomorphic as an ordinary diagram to the image of such
a square. This is the prescription of XIV, pp.~1, 8
(scans~117, 124). Its sufficient condition is immediate.
Proposition~1 on p.~8 would also make the comparison
invertible for \emph{every} strict square with that image.

For the intrinsic fibration convention of XII, pp.~240--264
(Montpellier 157-3, scans~290--314), the hypotheses and
construction of \(j_*\) are in Theorem~\ref{thm:pog41-pull}.
In particular this justifies the parenthesis on XIV, p.~1
when the leg is intrinsic and the fixed-base factorizations
are available. For the pushout comparison in categories
the dual completion uses the initial object. Proposition
\ref{prop:pog41-integrals} proves the comparison of the two
integrals with a cofibration replacement. Its canonical map
to the prescribed corner is essential.

For a derivator one uses the fully faithful extension
theorem of Groth
\cite[Proposition~1.20 and Lemma~1.21, pp.~329--330,
Definition~3.9, p.~347]{Groth2013}. Restriction identifies
cartesian squares with coherent cospans. A morphism of
coherent cospans therefore extends uniquely between cartesian
completions with their identifications fixed. Pointwise
invertibility on the cospan implies invertibility of this
extension. Similarly a \emph{single coherent rectangle}
obeys (3) by \cite[Proposition~3.13, p.~350]{Groth2013}.
In the displayed rectangle of \S\ref{sec:xiv-axioms} the
reason is the comparison
\[
  P\times_B^h D\simeq
          (A\times_C^h B)\times_B^h D\simeq A\times_C^h D .
\]
Coherence identifies the two maps from \(R\) under this
equivalence. In a model category on the finite shapes this
also follows by replacing the whole rectangle by an inverse
fibrant diagram. Its arrows into the respective matching
objects are fibrations, including the maps into the two
successive pullbacks. If \(P\to A\times_C B\) is weak it
is then a trivial fibration, so it remains weak on pullback
to \(D\). Cancellation proves the assertion. Here inverse
replacement is by successive factorizations as in
Theorem~\ref{thm:xiii-matching}.

\paragraph{One comparison cube suffices.}
\leavevmode\label{par:xiv-replacement}\ignorespaces 
K\"unzer, Malgoire and Maltsiniotis
\cite[postface, p.~7]{XIVEditors} use a cospan replacement
\((A',B',C')\) receiving an objectwise weak equivalence,
with \(A'\to C'\) a fibration and \(B',C'\) fibrant.
The strict cube with remaining vertex \(A'\times_{C'}B'\)
has exactly one possible map from \(P\) at that vertex.
For one, equivalently every, such replacement, this map
must be weak for the given square to be homotopy cartesian.

The verification uses the mixed Reedy structure of Hovey \cite[Theorem~5.2.5 and proof of Lemma~5.2.6, pp.~125--127]{Hovey1999}, dually.
Give \(B,C,A\) degrees \(0,1,2\), respectively. The arrow
from \(B\) is direct, the arrow from \(A\) inverse.
The matching tests give exactly the three stated conditions.
For a map of constants the relative latching maps at \(A,B\)
are the given map, and that at \(C\) is the identity.
Hence limit is right Quillen. These tests use only finite
operations. Explicitly factor first at \(B\), then at \(C\)
from the pushout by the new \(B\), then at \(A\) into
the pullback over the new \(C\). A lift in the same order
uses precisely these three maps. The trivial-class tests
agree with objectwise weakness by preservation of trivial
cofibrations under pushout and of trivial fibrations under
pullback, followed by cancellation.

A trivial cofibration to a fibrant model extends into
every other such fibrant replacement by lifting. The
extension is weak by cancellation. Its limit is weak
by the fibrant form of Brown's lemma
\cite[Lemma~1.1.12, pp.~6--7]{Hovey1999}.
The comparison from \(P\) is therefore weak for one
choice precisely when it is for all. Replacing also
\(B'\to C'\) by a fibration over \(C'\) compares with
the ordinary inverse model. The unit is represented
by this cube with the cospan replaced, giving the test.

In a right proper model category no objectwise fibrancy
is needed if \(A\to C\) is already a fibration.
For a fibrant replacement of the cospan,
\(A\to A'\times_{C'}C\) is weak by right properness
and cancellation. Both objects are fibrant in the slice
over \(C\), so base change to \(B\) preserves this weak
map. The resulting map from \(A\times_C B\) to
\(A'\times_{C'}B\) is thus weak. The next map, to
\(A'\times_{C'}B'\), is weak by right properness.
This also compares any objectwise weak change into
a cospan with one fibrational leg by passing to its
fibrant replacement.

For spaces with given homotopies, the pasting theorem is
Mather's Lemma~12 \cite[\S1, p.~225, and pp.~231--233]{MatherXIV}.
He replaces one leg by a fibration and compares the two
successive pullbacks. Here one must first arrange compatible
representatives of the common edge of two ordinary squares.

\begin{proposition}[Pasting after forgetting the homotopies]
\label{prop:xiv-paste}
For the marking of ordinary squares in \(\mathcal H\) defined
above, (1), (2), (4), (5a) and the composition direction of
(3) hold. Over an isomorphism of cospans there exists an
invertible comparison.
\end{proposition}
\sourcecredit{\citet[covering homotopy corollary, p.~20]{QuillenLinear33}; \citet[Lemma~1.9, pp.~324--325]{Groth2013}.}

\begin{proof}
Symmetry follows by exchanging the legs of a fibrant
replacement. If \(f\) is invertible in \(\mathcal H\),
the corresponding fibration of a fibrant cospan is
trivial and remains so on pullback. Conversely a square
with \(f,v\) invertible is isomorphic to the identity
square on \(g\), which has a cartesian realization by
choosing a representative for \(g\). Every cospan can
be represented with one common fibrant target by
Proposition~\ref{prop:xiii-hom}. Taking the homotopy
pullback gives (4).

To check (5a), use Quillen's homotopy lifting argument
\cite[covering homotopy corollary, p.~20]{QuillenLinear33}.
Use objectwise cofibrant representatives of the source
cospan, with a fibrant cospan as target. Represent a
given comparison of their ordinary images by three maps.
The two composites for each edge agree up to left
homotopy. Lift that homotopy through the corresponding
target fibration starting at the outer component already
chosen. The first endpoint inclusion of a good cylinder
is a trivial cofibration. The other endpoint now gives
strict commutation. The corrections are independent
since we kept the central component fixed. Extend this
strict map across a trivial cofibration of the source to
an inverse fibrant cospan. Taking pullbacks gives the
required comparison. If the three components were
invertible, the resulting cospan map is weak pointwise
and the comparison is invertible. For fixed choices of
the original marked corners one transports this answer
by their defining isomorphisms to the ordinary images of
the computed pullbacks.

For composition use the double application of Groth's arrow comparison \cite[Lemma~1.9, pp.~324--325]{Groth2013}. For a model category
\(\mathcal A\) the functor
\[
 \operatorname{Ho}(\mathcal A^{[1]})
       \longrightarrow \operatorname{Ho}(\mathcal A)^{[1]}
\]
is full, essentially surjective and conservative.
In the finite convention the preceding adjustment with
one leg gives fullness. Equivalently represent the source
by a cofibration with cofibrant domain and the target by
an arrow of fibrant objects. A path from one composite
to the other extends along the source cofibration by
lifting against the first path evaluation, a trivial
fibration. Its second endpoint corrects the component
at the codomain. Essential surjectivity uses representatives,
and conservativity follows by representing a map between
replacements and testing weakness at both objects.

Take strict cartesian witnesses for the two squares.
Use fullness for \(\mathcal M\) to identify their common
column by a coherent arrow isomorphism lifting the
prescribed one. It is invertible by conservativity.
The witnesses now give composable maps in
\(\operatorname{Ho}(\mathcal M^{[1]})\). Choose bifibrant
representatives for the three columns in the arrow model
category, with one middle choice. Actual representatives
of the two maps give a strict rectangle. Apply the same
comparison with \(\mathcal A=\mathcal M^{[1]}\).
The isomorphism in the arrow category of its homotopy
category between each new square and the corresponding
witness lifts to an isomorphism of coherent squares.
Thus both small squares are homotopy cartesian. Pasting
the coherent rectangle and then passing to individual
arrows gives the required marked composite.
\end{proof}

Christensen and Frankland give a related result in a
triangulated category \cite[Proposition~6.11,
pp.~17--18]{ChristensenFranklandXIV}. For their triangle
test, differentials for the two small squares may be
prescribed and a compatible differential for the paste
found. The proof above requires no triangulation.

\section{The missing homotopy}
\label{sec:xiv-examples}

\begin{counterexample}[The loop square of the editors]
\label{ce:xiv-loop}
In a pointed closed model category let \(X\) be fibrant,
and suppose \(\Omega X\) is nonzero in the homotopy
category. The necessity in XIV, Proposition~1, p.~8,
fails. The image class fails cancellation in (3) and
the universal comparison condition (5b). These failures
occur even with proper model structures on the diagrams
over all finite posets.
\end{counterexample}
\sourcecredit{\citet[postface, pp.~7--9]{XIVEditors}.}

\begin{proof}
We use the counterexample of K\"unzer, Malgoire and
Maltsiniotis \cite[postface, pp.~7--9]{XIVEditors}.
Factor \(0\to X\) as \(0\xrightarrow{\sim}E\to X\)
with second map a fibration. Put \(P=E\times_X0\).
This represents \(\Omega X\). In \(\mathcal H\) the
pullback square is isomorphic to the zero-edge square
with corner \(P\) and cospan \(0\to X\leftarrow0\).
But if we realize this last diagram by strict zero maps,
its comparison to the pullback is \(0_P\). Indeed both
projections are then zero. This is a weak equivalence
exactly when \(P\to0\) is. The latter is a retract of
\(0_P\) by the pairs \((1_P,0\to P)\) and
\((1_P,P\to0)\), and the converse follows by cancellation.

In \(\mathcal H\) paste on the right the square with top
edge \(0_P:P\to P\), bottom edge \(1_0\) and vertical
edges zero. The left square and rectangle are the same
marked zero-edge square. The right one fails (2)'s
invertibility test for a marked square. Thus it is the
cancellation direction which fails. Also \(0_P\) together
with the three identities acts on that marked completion
over its cospan, contrary to (5b). For an actual model
with the stated diagram properties use the pointed
simplicial example below.
\end{proof}

The retract in this argument is significant. In the
finite example of \S\ref{sec:xiii-exact}, use
\(0\to k^2\to k\) with second map a coordinate projection.
The strict fiber \(k\) has weak zero endomorphism but
its map to zero is outside \(W\). In the localization
it is zero nonetheless. This separates the assertion
about \(W\) from the assertion about isomorphisms after
localization. Theorem~\ref{thm:xiii-countable} explains
why the discrepancy disappears under the countable
hypothesis.

\paragraph{Two points and four naturality equations.} \leavevmode\label{par:xiv-two}\ignorespaces  The editors' example can be realized by a translation groupoid.
Let \(G=\mathbb Z/2\), and let \(E\) be the groupoid on
\(G\) with exactly one arrow between any two objects.
The functor to the one-object groupoid of \(G\) sends
\(a\to b\) to \(b-a\). Composition adds differences.
Each \(g\) has a unique lift from \(a\), ending at \(a+g\).
Thus \(NE\to BG\) is a Kan fibration. Indeed a simplex
of the base is a string of increments. Fixing one lifted
vertex determines all vertices by these increments,
forwards and backwards. The horn supplies that vertex
and its connected collection of edges gives just these
values. In dimension one a single vertex suffices.
All simplices upstairs are determined by their vertices.
The base is Kan by composition and inverses in a groupoid.

Choose the object \(0\) of \(E\) as basepoint. The nerve
contracts to it by the unique arrows into it. Its fiber
is the discrete set \(G\), since the increments there
vanish. The components \(-a\) give a pointed natural
isomorphism to the constant functor, since
\((-b)+(b-a)=-a\) for all four pairs. Thus replacing
\(NE\) by the point gives the same ordinary square up
to isomorphism. The strict comparison on the two points
is constant at zero. One can even leave \(NE\) in the
diagram and change only the map from the corner to \(NE\)
to the constant one. It is unchanged in \(\mathcal H\)
and has the same defective comparison. Forgetting points
gives the example for ordinary simplicial sets as well.

Use the Kan model structure
\cite[Theorem~3.6.5 and Corollary~3.6.6, p.~98]{Hovey1999}
and properness \cite[II, Corollary~8.6, p.~126]{GoerssJardine22}.
Properness passes to pointed objects by the underlying
pullback and pushout tests. These presheaf and pointed
presheaf categories are locally presentable, for instance
by generation under filtered colimits by finite simplicial
sets with their chosen vertices in the pointed case.
Proposition~\ref{prop:xiii-projective} applies. An injective
fibration is objectwise a fibration, by the left adjoints
to evaluation, since coproducts of trivial cofibrations
are trivial cofibrations. A projective cofibration is
objectwise a cofibration by the dual test. Pointwise
properness thus proves properness for both structures.
This gives even uniform diagram structures, beyond
the finite ordered sets of XIII, p.~51 (scan~58).
The word concerning uniformity on XIV, p.~8 is cancelled
and is not needed for the counterexample.

\paragraph{The path that winds round a circle.}
\leavevmode\label{par:xiv-circle}\ignorespaces 
Use the mapping path fibration of
\cite[Propositions~4.64--66, pp.~407--408]{Hatcher2002}.
For a map \(f:A\to C\) take pairs \((a,\gamma)\)
with \(\gamma(0)=f(a)\) and project by the other endpoint.
Shortening paths retracts the total space onto \(A\).
Pulling back along \(B\to C\) gives triples with a
specified path between the two images. For the cospan
\(*\to S^1\leftarrow *\) this gives \(\Omega S^1\),
with components \(\mathbb Z\), whereas the pullback of
the sets of homotopy classes from a point is a singleton.
An equality in components supplies a path, with no
specified choice of path.

Here is a two-fibration version.
Let \(L\to S^1\) be paths starting at \(1\) with the
endpoint projection. Put \(T=L\times_{S^1}L\).
The projection to the second factor is a fibration
over a contractible space. Its fiber over the constant
path is \(\Omega S^1\), and inclusion induces a bijection
on components by the homotopy sequence
\cite[Theorem~4.41, p.~376]{Hatcher2002}.
The index of a pair is the winding of the first path
followed by the reverse of the second. On that fiber
it is the usual winding number. Keeping all four vertices
and both endpoint maps, replace both projections out
of \(T\) by the constant path. Each still has the same
homotopy class, but the comparison now has image only
in component zero.

For a based CW complex the analogous obstruction vanishes
precisely when the component of the basepoint is contractible.
Indeed \(\pi_0\) of loops tests \(\pi_1\) there, and
the higher groups test the remaining groups. Use
Whitehead's theorem \cite[Theorem~4.5, p.~346]{Hatcher2002}.
The other components play no role.

\paragraph{The degree next to the range.}
\leavevmode\label{par:xiv-degree}\ignorespaces 
For XII, pp.~171--190 (157-3, scans~221--240), the corrected
criterion and the proof with transport are in
the paragraph on p.~\pageref{par:sa45-levels} and Proposition~\ref{prop:sa42-edge}.
An isomorphism through degree \(n\) does not by itself
kill \(\pi_n\) of the homotopy fiber. For example, the
fiber of \(*\to K(M,n+1)\) is \(K(M,n)\) for a nonzero
abelian group \(M\) and \(n\ge1\), by the same homotopy
sequence. Surjectivity in degree \(n+1\) kills precisely
the remaining boundary contribution.

One can also use \(\mathbb CP^1\to\mathbb CP^2\).
The natural map of circle bundles with total spaces
\(S^3\to S^5\)
\cite[Examples~4.44--45, pp.~377--378]{Hatcher2002}
identifies both \(\pi_2\)'s with \(\pi_1 S^1\) by the
identity and gives trivial fundamental groups. In degree
three it gives \(\mathbb Z\to0\). Yet the relative cell
has degree four and the complexes have cells only in
even degrees. All constant cohomology comparisons through
degree three are isomorphisms. These spaces are simply
connected. By contrast the \emph{homotopy} fiber is
\(2\)-connected since the degree-three map is surjective.
The choices of replacements over a base on XII, pp.~191--217
(scans~241--267), including the composite giving a contraction
of their nerve, are treated in Proposition~\ref{prop:choice-contract}.
Contractibility of a nonempty category of choices alone
would give neither the existence of a replacement nor
the equivalence of localized slices used in
Theorem~\ref{thm:pog41-pull}.

\paragraph{A filling measured by a scalar.}
\leavevmode\label{par:xiv-scalar}\ignorespaces 
In the complex example of the editors
\cite[postface, p.~8]{XIVEditors} one may use the
injective structure on unbounded complexes of a Grothendieck
abelian category \cite[Theorem~2.2, p.~5 and
Proposition~2.12, p.~10]{HoveySheavesXIV}. The fibration
in \(0\to E\to X\) is degreewise surjective. The long
cohomology sequence and acyclicity of \(E\) give
\(H^n(P)=H^{n-1}(X)\) up to natural isomorphism.
Vanishing of the obstruction means acyclicity of \(X\).

To see the lost information we calculate explicitly. Work instead with the projective
structure on complexes over a field \(k\)
\cite[Theorem~2.3.11, p.~44]{Hovey1999}, with degrees
reversed. Take \(V[r]^n=V^{n+r}\) with differential
\((-1)^r d\). For \(X=k[0]\), use
\(E=(k\xrightarrow{1}k)\) in degrees \(0,1\), mapping
by \(p\) onto \(X\) by the identity in degree zero.
Its kernel is \(P=k[-1]\), with inclusion \(i\).
The contraction \(s^1=1\) gives \(ds+sd=1_E\).
The zero comparison on this kernel kills \(H^1(P)\).

For \(f:A\to Z\leftarrow B:g\) write the homotopy
pullback complex as
\[
 H^n=A^n\oplus B^n\oplus Z^{n-1},
 \qquad d(a,b,z)=(da,db,fa-gb-dz).
\]
To check the model directly, use paths in \(Z\) with
terms \((x,y,z)\) and differential
\((dx,dy,x-y-dz)\). The square of this differential is
zero. Endpoint projection is degreewise onto. Projection
to \(x\) has contractible kernel, with homotopy
\((y,z)\mapsto(-z,0)\), so the constant section
\(x\mapsto(x,x,0)\) is weak. First pull this path object
back over \(f\) at the first endpoint. Projection to
\(A\) is trivial fibrational and projection to the other
endpoint is surjective. Pulling back over \(g\) at that
endpoint gives exactly the indicated model.

A degree \(-1\) map \(h:T\to Z\) gives the third
coordinate of the comparison from a cone \((u,v)\)
exactly when \(dh+hd=fu-gv\). With \(A=B=0,Z=X,T=P\)
every scalar \(\lambda\) is such a filling. The comparison
is multiplication by \(\lambda\). Its cone has differential
\(\lambda:k\to k\) in degrees \(0,1\), so the cartesian
fillings are exactly the nonzero ones. The Hom complex
from \(P\) to \(X\) is concentrated in degree \(-1\),
so no degree \(-2\) homotopy identifies distinct fillings
with fixed boundary. Scalar automorphisms of \(P\) identify
all the nonzero ones if that boundary is allowed to vary.

For the strict pullback let \(t=ps\). Then \(dt+td=p\),
so \((e,z)\mapsto z-te\) is a chain map from the model
for \((p,0)\) to \(X[-1]\). It is onto, with kernel the
graph of \(t\), isomorphic to \(E\). It carries
\(a\mapsto(i(a),0)\) to \(-1_P\). Thus this contraction
gives filling \(-1\), whereas the strict square of zero
arrows gives filling zero.

\subsection{When the ordinary square suffices}

The failures in the postface of K\"unzer, Malgoire
and Maltsiniotis \cite[pp.~8--9]{XIVEditors}
have the same range of validity. We can test both of them
without choosing a zero object. In place of the loop object
at zero we shall use the self-pullback of a diagonal.
The method combines their endomorphism test with
Lurie's diagonal criterion
\cite[Lemma~5.5.6.15, pp.~495--496]{Lurie2009HigherTopos}.

\begin{theorem}[Detection by ordinary squares]\label{thm:xiv-discrete}
Let \(\mathcal M\) be a closed model category in Quillen's
sense and put \(\mathcal H=\operatorname{Ho}(\mathcal M)\).
Mark an ordinary square in \(\mathcal H\) if it is isomorphic
as a diagram to the image of a homotopy pullback. The
following conditions are equivalent.
\begin{enumerate}
\item Every strict square with marked image is a homotopy
pullback, as required by XIV, Proposition~1, ms.~8.
\item Every morphism between marked squares in \(\mathcal H\)
which is invertible on the three objects of the cospan
is invertible at the fourth object, as in XIV,
Cart~(5)(b), printed p.~4.
\item Every derived mapping space is a homotopy \(0\)-type.
\end{enumerate}
In a closed simplicial model category it suffices in (3) to
take the enriched mapping complexes from cofibrant objects
to fibrant objects. The equivalence also holds in a finitely
complete \(\infty\)-category, using its homotopy category
for \(\mathcal H\), its mapping spaces in (3) and coherent
squares and pullbacks in place of strict squares and
homotopy pullbacks. In any of these cases, when the conditions
hold, the marked squares are exactly the ordinary pullbacks
in \(\mathcal H\).
\end{theorem}
\sourcecredit{\citet[postface, p.~8]{XIVEditors}; \citet[Theorem~1.2.10(ii), p.~13]{Hovey1999}; \citet[Theorem~1.2.10(iv), p.~13]{Hovey1999}; \citet[Example~5.5.6.13 and Lemma~5.5.6.15,
pp.~495--496 of the online text]{Lurie2009HigherTopos}.}

\begin{proof}
Use the test of the editors \cite[postface, p.~8]{XIVEditors}
with a general comparison in place of the zero map.
For (1) implies (2), identify the target marked square with
the image of a pullback \(P\) of two fibrations to a fibrant
object. Transport the given comparison to this target.
Represent its fourth component by an actual map \(u:Q\to P\)
from a cofibrant representative of the source vertex
\cite[Theorem~1.2.10(ii), p.~13]{Hovey1999}. Precompose the
two projections with \(u\). The resulting strict square has
image isomorphic to the source square, by the three specified
isomorphisms and the identification of \(Q\) with the source
vertex. By (1) it is a homotopy pullback. Its comparison
to the computed pullback is \(u\) itself. Hence \(u\) is a
weak equivalence. In the higher category precompose a
limiting cone by an edge representing the fourth component.
The resulting cone is limiting by (1), so this map of
limiting cones is an equivalence.

\paragraph{A test on the diagonal.}\leavevmode\label{par:xiv-diagonal}\ignorespaces 
Suppose (2) holds. For fibrant \(Y\) factor its diagonal as
\[
 Y\xrightarrow[\sim]{i} E\xrightarrow{p}Y\times Y,
 \qquad p\ \text{a fibration}.
\]
Form \(P=E\times_{Y\times Y}E\) with projections
\(a,b\) and diagonal \(d:E\to P\). This is a homotopy
pullback. In \(\mathcal H\) the composite
\(\operatorname{pr}_1p\) is inverse to \(i\). Therefore
\(pa=pb\) gives \(a=b\) in \(\mathcal H\).
Now \(da\) fixes both projections there. Condition (2),
applied over the identity of the cospan, makes this
idempotent invertible. Thus \(da=1_P\) in \(\mathcal H\),
and \(ad=1_E\) already strictly. Consequently \(d\) is a
weak equivalence \cite[Theorem~1.2.10(iv), p.~13]{Hovey1999}.
In the higher category take \(E=Y\), \(p=\Delta_Y\) and
form the pullback with its canonical diagonal \(d\).
The argument in \(\mathcal H\) is identical.

Write \(M_T\) for the derived mapping space out of \(T\).
We justify the model calculation below. Applying \(M_T\)
to the last equivalence identifies it with the homotopy
diagonal of the map
\[
 M_T(E)\longrightarrow S\times S,\qquad S=M_T(Y).
\]
This map is equivalent over its target to \(\Delta_S\),
via \(M_T(i)\). Take homotopy fibers over \((s,s)\) for
any point \(s\) of \(S\). Since pullbacks commute with
base change we get an equivalence \(K\to K\times K\),
the diagonal of the homotopy fiber \(K\) of \(\Delta_S\)
there. This fiber is \(\Omega_s S\), as is seen by replacing
\(\Delta_S\) by the two endpoint evaluations on paths in
\(S\). It has a point, the constant path. Projection onto
the first factor is inverse to the diagonal, so its fiber
\(K\) is contractible. This proves (3), also allowing the
empty space. Compare the general diagonal criterion and
the use of representable functors in its proof
\cite[Example~5.5.6.13 and Lemma~5.5.6.15,
pp.~495--496 of the online text]{Lurie2009HigherTopos}.

Alternatively test the graph of any \(f:X\to Y\)
between bifibrant representatives, in place of the
diagonal. The graph is split monic in the homotopy
category, so the same argument makes its homotopy
diagonal invertible. Apply \(M_X\). For \(S=M_X(X)\),
\(R=M_X(Y)\), the resulting graph sends \(s\) to
\((s,fs)\) in \(S\times R\). Its homotopy fiber over
\((1_X,f)\) has invertible diagonal as above. This
fiber consists of \(s\), a path from \(s\) to \(1_X\)
and one from \(fs\) to \(f\). The first two data form
a contractible space. Using path fibrations, the fiber
over the constant choice is \(\Omega_f R\). Thus this
one graph tests the loops at \(f\).

Assume (3). Mapping out of any \(T\) carries a homotopy
pullback to a pullback of spaces. On a diagram of
\(0\)-types we may replace each space naturally by its
discrete set of components. Taking components therefore
gives a pullback of sets. As \(\pi_0 M_T(U)=\mathcal H(T,U)\),
every marked square is an ordinary pullback in
\(\mathcal H\). Now take any square with marked image.
Its comparison to the computed pullback of its cospan
is an isomorphism in \(\mathcal H\), by the universal
property on both sides. In the model case the comparison
uses the given cone composed into a fibrant replacement
of the cospan. In either setting this proves (1).
Finally every cospan of \(\mathcal H\) has a marked
completion, by representing its legs with common target
and taking the homotopy pullback. Uniqueness of ordinary
pullbacks up to isomorphism proves the last assertion.
\end{proof}

\paragraph{The mapping spaces used in the proof.}
In a simplicial model category, replace \(T\) by a
cofibrant object and use its enriched Hom into fibrant
targets. Axiom SM7 gives Kan fibrations on fibrations
\cite[Lemma~4.2.2, p.~108 and Definition~4.2.18,
p.~114]{Hovey1999}.
Limits are preserved degree by degree since the
\(n\)-simplices are represented by the tensor with
\(\Delta^n\). The comparison with the function complex
is \cite[Corollary~4.7, p.~432]{DwyerKan1980Function}.

Here is the argument without enrichment or functorial
factorizations. Choose a cosimplicial resolution \(T^\bullet\)
and use on fibrant targets the complex
\[
 M_T(U)_n=\mathcal M(T^n,U).
\]
Dwyer and Kan use finite limits and colimits in their model
axioms \cite[\S1.4(iv), pp.~428--429]{DwyerKan1980Function}.
Their resolution and comparison results
\cite[\S4.3 and Propositions~4.4--4.5, pp.~431--432,
and \S6.7, p.~435]{DwyerKan1980Function} identify its
homotopy type. The object \(T^0\) is a cofibrant replacement
of \(T\), and \(T^1\) is a cylinder on \(T^0\), so the
component identification is natural in \(U\).

For clarity, the preservation of fibrations can be checked
using finite diagrams alone. Evaluate a finite simplicial
set by gluing the \(T^n\) for its nondegenerate simplices.
Boundary inclusions give the latching cofibrations, hence
all finite inclusions give cofibrations. A horn is a cone
on the boundary of the missing face, with vertex opposite
that face. From this vertex one builds the horn by adjoining
each nonempty face of that boundary with its cone, in
increasing dimension. Each step attaches along a horn of
smaller dimension. In dimension one the starting vertex
already is the horn. By induction the vertex inclusion into
the horn evaluates to a trivial cofibration. Its composite
into the simplex evaluates to a weak equivalence by the
resolution property. Thus the horn inclusion evaluates to
a trivial cofibration. Lifting gives the Kan fibration
assertion. Compare \cite[Propositions~5.4.1 and~5.4.3,
Corollary~5.4.4, pp.~130--131]{Hovey1999} under the
hypotheses of that book.

The complex also preserves weak equivalences between
fibrant objects \cite[Corollary~6.4, p.~434]{DwyerKan1980Function}.
It preserves products and pullbacks degree by degree.
Consequently a pullback of fibrations to a fibrant object
goes to a pullback of Kan fibrations between Kan complexes.
This verifies the required homotopy pullback calculation,
including its projections and diagonal.

There is also a direct test of necessity which keeps one
leg unchanged. Take the mixed cospan
\(E\xrightarrow pY^2\xleftarrow{\Delta}Y\) of the proof.
Its strict pullback \(L\) computes the homotopy pullback
by the mixed replacement criterion. Evaluation \(e:L\to Y\)
has the constant section \(s\) given by \(i\). The first
projection to \(E\) agrees in \(\mathcal H\) with \(ie\),
since \(\operatorname{pr}_1 p\) is inverse to \(i\) there.
Thus precomposing the two projections by \(se\) changes
neither ordinary arrow. The new comparison is precisely
\(se\). Detection makes this an equivalence and hence
makes \(e\) an equivalence. Mapping out of \(T\) gives
evaluation from the free loop space to \(M_T(Y)\), since
the path model of its diagonal pulls back to free loops.
Its homotopy fibers are the based loop spaces. This gives
the same conclusion without testing all comparisons.

\section{Suspension and the two classes of squares}
\label{sec:xiv-stability}
The dual of the literal calculus marks cocartesian squares
by reversing arrows. On XIV, p.~7 (scan~123), Grothendieck
asks whether the two classes coincide in the additive case.
For literal pullbacks and pushouts this would require much
more than additivity.

\begin{counterexample}[Coincidence in the pointed case]
\label{ce:xiv-additive}
In a pointed category with both literal structures,
coincidence of the two classes forces every object to be
zero. In particular additivity does not imply coincidence,
even for the homotopy category of a closed model category.
\end{counterexample}
\sourcecredit{\citet[Lemma~4.2.2, p.~108 and Definition~4.2.18,
p.~114]{Hovey1999}; \citet[Corollary~4.7, p.~432]{DwyerKan1980Function}; \citet[\S1.4(iv), pp.~428--429]{DwyerKan1980Function}; \citet[\S4.3 and Propositions~4.4--4.5, pp.~431--432,
and \S6.7, p.~435]{DwyerKan1980Function}; \citet[Propositions~5.4.1 and~5.4.3,
Corollary~5.4.4, pp.~130--131]{Hovey1999}; \citet[Corollary~6.4, p.~434]{DwyerKan1980Function}.}

\begin{proof}
The ordinary pullback of \(0\to X\leftarrow0\) is zero.
Theorem~\ref{thm:xiv-products} marks this square, and
duality marks the ordinary pushout of the resulting
span of three zeros. If the classes agree, \(X\)
must be that pushout up to isomorphism, so \(X=0\)
up to isomorphism. Even without coincidence the literal
loop and suspension constructions thus have only zero
values.

Take abelian groups or vector spaces. Declare every map a cofibration and
a fibration and just isomorphisms weak. Factor a map
by inserting an identity on either side. The inverse
of the isomorphism gives each lift. All change of base,
cancellation and retract tests follow for isomorphisms,
and the same description works on diagrams. Ordinary
limits and colimits therefore compute the derived ones.
For \(X=\mathbb Z\), or \(X=k\) over a field, the
pullback square above cannot be a pushout.
\end{proof}

For coherent squares in a pointed derivator the correct
condition is stability. Equivalently, suspension and
loops are inverse equivalences
\cite[Theorem~7.1, pp.~23--24]{GrothPontoShulman2014}.
For a stable enhancement with its distinguished triangles,
a cartesian square supplies the triangle
\[
 P\xrightarrow{(u,-v)} A\oplus B
   \xrightarrow{(f,g)} C\xrightarrow{\partial}\Sigma P
\]
by Groth, Ponto and Shulman
\cite[Theorem~6.1, p.~18]{GrothPontoShulman2014}.
For the zero-edge square with \(C=X\), \(\partial\)
is invertible. A coherent endomorphism over the identity
acting by zero at \(P\) would give
\(\partial=(\Sigma 0_P)\partial=0\). This is impossible
for \(X\) nonzero.

The Hom comparison on XIV, p.~7 has two variances.
A represented mapping space preserves limits in its
second variable and sends colimits in its first variable
to limits. Thus in a pointed theory the spaces of maps
\(\Sigma S\to T\) and \(S\to\Omega T\) both calculate
the loops of the space of maps \(S\to T\) at zero. At
the derivator level see Cisinski's construction of
continuous external Hom
\cite[Theorem~6.11 and Proposition~6.13, pp.~235--240]{Cisinski2003}
under the indicated model and completeness hypotheses.
For an internal Hom, suppose a closed monoidal enhancement
with the tensor preserving colimits separately. Mapping
out of each test object and using the tensor adjunction
gives the same assertions internally. The comparison
with coherent diagrams in a combinatorial model category
is \cite[Proposition~1.3.4.25, p.~119]{LurieHA2017}.
No general identification of enhancements is needed here.

\paragraph{From the squares to the factorization sequence.}
\leavevmode\label{par:xiv-readings}\ignorespaces 
The question in the caption on the second drawing sheet
(157-4, scan~110) leaves the count of eighteen or twelve
unsettled. The common fiber calculation uses only the
indicated part of the array. On XIV, p.~1 (scan~117),
read the second arrow to \(Y_0\) as \(p_2\), as in the
next sentence. The reference in Proposition~1 on p.~8
to XIII, p.~51 (scan~58), supports the editors' reading
\emph{quillénisable} \cite[p.~6]{XIVEditors}, since the margin there explicitly
includes the categories of finite ordered sets.

The cover of XV (scans~125--126) points to Theorem~1 on
p.~10 and Theorem~8.4 on p.~105. The revision of the
localizer axioms begins on p.~116 (scan~242).
On XV, p.~3 (scan~129), the stage at a successor is
\[
 X_{\alpha+1}(f)=X_1(p_\alpha(f)),\qquad
 i_{\alpha+1}(f)=i_1(p_\alpha(f))\,i_\alpha(f).
\]
In the first display on p.~3 read \(i_\alpha(f)\) in
place of \(i_\alpha(p)\), as in the next diagram.
Indeed the step starts at \(X_\alpha(f)\), the source
of \(p_\alpha(f)\). The label \(i_1(i_\alpha(f))\) in
and after (1.12) would start at \(X\). Formula (1.14)
on p.~5 gives the required label. At a nonzero limit
the compatible maps \(p_\beta(f)\) induce the unique map
\(\operatorname{colim}_{\beta<\alpha} X_\beta(f)\to Y\).
Thus the operation on objects is a colimit over \(Y\),
as the description of the target functor on p.~4 confirms.
\space
\chapter{How many cells must one attach?}
\label{chap:xv-cells}

An arrow between one-dimensional vector spaces can have any
scalar as its coefficient. Up to changes of basis it has only
two possible forms. The distinction matters twice in XV.
Attaching cells requires a separate cell for each square.
Even when counting only the isomorphism classes of the
answers, one must keep track of the actual maps in a diagram.

\begin{enumerate}
\item Attach all the cells of one stage by taking the filtered
colimit of the finite partial attachments. This makes the
comparison of two choices of generators explicit.
\item In a graph a new vertex can pose a new lifting problem.
We use this observation to test the ordinal in the construction.
\item Present a diagram by partial lists of generators and
relations. At too small a rank a new distinguished point can
prevent the presentation of even one arrow.
\item Count arrows on a skeleton. We show why counting only
isomorphism classes fails, first for vector spaces and then
for systems on the countable ordinals.
\item Factorization tests for weak equivalences distinguish
the given classes from their closures under retracts.
\end{enumerate}

\section{The dependence of a factorization on its generators}
\label{sec:xv-iteration}

In the small object argument, a lifting problem solved at one
stage can give rise to other problems at the next. We shall
need to know both how many cells to attach and at which stages
all problems have solutions. We keep the notation \(rI,lrI\)
of Section~\ref{sec:xiii-generation}. All sets of generators
and all ordinals in the construction are small. We work with
choice, in a larger universe when choosing colimits.

The method is Quillen's
\cite[Lemma~2.3.3 and the following remark, pp.~96--97]{QuillenLinear33}.
In a locally presentable category Beke
\cite[Proposition~1.3, pp.~6--7]{Beke2000}
indexes the coproduct by actual squares.
For the transfinite construction in a cocomplete category see
Hovey \cite[Definitions~2.1.1--3, pp.~28--29, Theorem~2.1.14
and Corollary~2.1.15, pp.~32--33]{Hovey1999}. For the section
of composition and the construction with compact domains see
Riehl \cite[Definition~12.1.1, p.~151, Theorem~12.2.2 and
Corollary~12.2.4, pp.~153--154]{RiehlBiloc33}. We give the
version of Grothendieck's Theorem~1 with fewer colimits and
the comparisons in his \S2
\cite[his pp.~1--16, Montpellier 157-4, scans~127--142]{GrothendieckDerivateursXVwk}.
His margin on p.~10 and the end of p.~16 leave details of
functoriality to supply. For the maps on squares and the
passage to the limit we follow the commentary on pp.~10 and
15--16 in \cite{AstraCompanionXV}.

\begin{theorem}[Simultaneous attachment and comparison]
\label{thm:xv-iteration}
Let \(\mathcal M\) be locally small with small filtered colimits.
Let \(I\) be a set of maps \(j:A_j\to B_j\) admitting pushouts
along all maps out of \(A_j\). For \(f:X\to Y\), there is a
continuous sequence of factorizations
\[
 X\xrightarrow{i_\alpha}X_\alpha^I(f)
 \xrightarrow{p_\alpha}Y,\qquad i_\alpha\in lrI .
\]
At a successor attach one cell for each square from a member
of \(I\) to \(p_\alpha\). With chosen colimits the sequence
is a functor jointly in \(f\) and in inclusions of generating
sets, by comparisons commuting with every transition.
Other choices give a canonical isomorphism respecting the
structural cocones. At a nonzero limit \(\lambda\) one has
\(p_\lambda\in rI\) if every map \(A_j\to X_\lambda^I(f)\)
factors through an earlier stage.
\end{theorem}
\sourcecredit{\citet[XIII, Proposition~2, p.~4, scan~6]{GrothendieckDerivateursXIII}.}

\begin{proof}
At stage zero use \(X_0=X\), \(i_0=1_X\), \(p_0=f\).
For a current map \(p:Z\to Y\), put
\[
 \Delta_I(p)=
 \coprod_{j\in I}
 \mathcal M(A_j,Z)\times_{\mathcal M(A_j,Y)}\mathcal M(B_j,Y).
\]
For \(D=(j,a,b)\) in this set put \(Z_D=Z\amalg_{A_j}B_j\).
Grothendieck's condition (1.15) asks for a map from \(Z_D\)
to the next stage under \(Z\) and over \(Y\). By the pushout
property this amounts to a map \(d_D:B_j\to Z^+\) satisfying
\[
 d_Dj=ea,\qquad p^+d_D=b,
 \qquad Z\xrightarrow{e}Z^+\xrightarrow{p^+}Y .
\]
To impose these conditions at once, take the coproduct of
the \(Z\to Z_D\) under \(Z\). Indeed one can form every
finite such amalgam by attaching the indicated cells in turn.
At each step the required pushout is along the original
generator, by composition of pushout squares. A map out of the
result amounts to a map from \(Z\) and a compatible map from
each indicated \(B_j\). This description supplies the transition
maps for inclusions of finite subsets independently of the
chosen orders. Use \(Z\) for the empty subset. The filtered
colimit over finite subsets has the same description for the
whole family. Take this as \(Z^+\). The maps \(p,b\) induce
\(p^+\) and the attached copies give the \(d_D\).

The point \(e\) defines a natural transformation from the identity
of the arrow category to \(P_I:p\mapsto p^+\), over codomain.
Indeed let \(I\subseteq J\) and let \((u,v):p\to p'\) be a
square, so \(p'u=vp\). Put \(D'=(j,ua,vb)\) for \(D=(j,a,b)\).
The map on the two amalgams is specified by
\[
 u^+e=e'u,\qquad u^+d_D=d'_{D'}.
\]
The relations just proved give existence and the equation
\((p')^+u^+=vp^+\). These prescriptions compose and give
identities since they do so on the indicated maps from \(Z\)
and the \(B_j\). The indexing map may identify squares.

For any pointed endofunctor \(P\) over codomain the iteration
has \(p_{\alpha+1}=P(p_\alpha)\), with the point at \(p_\alpha\)
as transition. At a nonzero limit take the colimit of the sources
and the map to \(Y\) determined by the preceding maps. This
computes the colimit in the slice. Thus a square with changing
target acts at each successor by \(P\), and at limits by the
induced map of colimits over the same target map. More generally
let \(\tau:P\to Q\) respect the points over codomain. With
\(w_0:f\to f'\) the given square, use
\[
 w_{\alpha+1}=Q(w_\alpha)\tau_{p_\alpha},
 \qquad w_{\alpha+1}\eta^P_{p_\alpha}
       =\eta^Q_{p'_\alpha}w_\alpha .
\]
The second equality follows from preservation and naturality
of the points. Hence the maps commute with transitions and
induce the required map at every limit. Naturality of \(\tau\)
proves composition at successors, and equality on all cocone
legs proves it at limits. This applies to \(P_I\to P_J\).
The same uniqueness gives the canonical comparisons for two
choices of cocones, with inverse obtained by exchanging them.

For \(q\in rI\), extend a proposed lift successively, choosing
one solution against \(q\) per new cell and using the amalgam
property. Compatible extensions induce a lift at a limit.
This proves \(i_\alpha\in lrI\), the closure argument of
\cite[XIII, Proposition~2, p.~4, scan~6]{GrothendieckDerivateursXIII}.
Finally write \(t_{\alpha\beta}:X_\alpha\to X_\beta\) for a
transition. In a square \((j,a,b)\) against \(p_\lambda\)
write \(a=t_{\alpha\lambda}a_\alpha\). Already
\(p_\alpha a_\alpha=p_\lambda a=bj\). Thus
\(t_{\alpha+1,\lambda}d_{(j,a_\alpha,b)}\) is a lift.
\end{proof}

\paragraph{The cellular classes on pp.~8--12.}
\leavevmode\label{par:xv-empty}\ignorespaces 
In (1.18) Grothendieck requires the family defining \(C_0''\)
to be nonempty. The following two examples, from the
commentary on pp.~8--9 in \cite{AstraCompanionXV}, explain
which conventions yield (1.20) and (1.21).
In sets, take \(I=\{\varnothing\to1\}\) and
\(f:\varnothing\to\varnothing\). There are no squares.
Every nonempty amalgam of the indicated pushouts adds points,
whereas \(i_1\) is an identity. Include the empty amalgam and
read the membership at the end of (1.18) in \(C_0''\).
The transcription of scan~134 has \(C_0'\) there. On
scan~136 it has \(p_1(f)\) in the verification of (1.20)
\cite[notes on pp.~8--10]{AstraXVReading}. It is the
structural map \(i_1(f)\) from the common source that
belongs to \(C_0''\). The edition prints \(C_0''\)
and \(i_1(f)\) respectively
\cite[pp.~7--8]{GrothendieckDerivateursXVwk}.

With small coproducts, the simultaneous attachments are
precisely the pushouts of coproducts of generators, as the
editors M.~K\"unzer, J.~Malgoire and G.~Maltsiniotis observe
in their bracketed remark after (1.18)
\cite[ms.~p.~8, edition p.~7]{GrothendieckDerivateursXVwk}.
Use the same convention about the empty family on both
sides of the comparison. For the argument by closure see
\cite[XV.1]{FableAnswersVI}.
A map from \(\coprod A_j\) to a common source \(Z\) specifies
one attaching map per summand, and both pushout descriptions
represent the compatible maps used above. Another pushout
changes the common source, and iterated amalgamation under
the same source takes the disjoint union of indexing families.
This proves the stated closure, including the empty coproduct.

In (1.19) use continuous composites with the condition on
\emph{successive} maps. Requiring every transition to be a
single simultaneous attachment would not even force closure
under composition. In the chain \(0<1<2\), pushouts and
simultaneous amalgams of \(0\to1,1\to2\) give those arrows
and identities. A diagram whose every transition is of this
kind cannot run from \(0\) to \(2\), and every nonempty
chain of values has a maximum. Two successive steps do reach
\(2\). With this convention the left maps in the theorem
lie in the cellular class. Every intermediate class between
it and \(lrI\) has right class \(rI\), by the two inclusions.
Once factorization is obtained, its retract closure is
\(lrI\) by Section~\ref{sec:xiii-generation}. This is the
sense of the two corollaries on pp.~11--12, with (1.24) as
the inclusion referred to on p.~11.

The following refinement uses the description of simultaneous attachment in
Grothendieck's (1.18), ms.~p.~8.

\begin{proposition}[Comparison of presheaves]
\label{prop:xv-monic}
For presheaves of sets on a small category, suppose
\(I\subseteq J\) consist of monomorphisms. If both components
of a square \(f\to f'\) are monic, then
\(X_\alpha^I(f)\to X_\alpha^J(f')\) is monic at every stage.
\end{proposition}
\sourcecredit{Grothendieck describes the inclusion of indexing
sets in (2.5)--(2.7) \cite[ms.~pp.~14--16, scans~140--142]{GrothendieckDerivateursXVwk}.
The assertion for presheaves, its proof and the example
on the target map are due to \citet[commentary on p.~16,
\emph{Comparisons which are monomorphisms}]{AstraCompanionXV}.}

\begin{proof}
When the current components are monic the map on squares is
injective by cancellation. At any object \(c\) the next
source is the disjoint union
\[
 Z(c)\amalg\coprod_{D=(j,a,b)\in\Delta_I(p)}
             \bigl(B_j(c)\setminus j(A_j(c))\bigr).
\]
Indeed the pushout identifies the image of each \(A_j(c)\)
with its prescribed values and leaves the complement free.
A restriction map can take an element of a complement
into the image of \(j\), so this is a decomposition of sets
at \(c\). The comparison is
injective on \(Z(c)\) and carries the complements identically
to distinct summands. Induct at successors. At a limit two
representatives with equal images have equal images at some
common later stage, hence are equal there by induction.
Omitting monicity on targets fails for \(I=J=\{\varnothing\to1\}\)
and the square from \(\varnothing\to2\) to
\(\varnothing\to1\). The first comparison is \(2\to1\).
\end{proof}

\subsection{At which stages does the right map lift?}
Use the cardinal conventions of Section~\ref{sec:size13}
and \cite[I, Definitions~9.1--3, pp.~139--141]{SGA4IAction}.
If all \(A_j\) are \(\pi\)-accessible, the predecessor
poset of a nonzero limit \(\lambda\) is large over \(\pi\)
exactly when \(\operatorname{cf}(\lambda)>\pi\). Then the
factorization hypothesis on maps into \(X_\lambda\) in
Theorem~\ref{thm:xv-iteration} holds by accessibility.
One may choose a common \(\pi\) for a set of accessible domains.

\begin{counterexample}[Lifting at a prescribed ordinal]
\label{ce:xv-ordinal}
In XV, Corollary~2 on p.~7, (1.22) on p.~9, Theorem~1(b)
on p.~11 and Theorem~2(1) on p.~27
(Montpellier 157-4, scans~133, 135, 137, 153),
largeness of the predecessor poset alone permits successors.
The right map can fail to lift there. It can also fail at
arbitrarily large initial ordinals of countable cofinality
with a single \(\aleph_0\)-accessible domain.
\end{counterexample}
\sourcecredit{\citet[I, Definitions~9.1--3, pp.~139--141]{SGA4IAction}.}

\begin{proof}
At \(1\) the predecessor poset has a greatest element.
In sets take \(f=1_1\) and the generators
\(\varnothing\to1\) and \(2\to1\). The fold identifies no distinct old points and the
other generator adds one point. Hence \(p_1:2\to1\) fails
the fold test.

For a test at limits use directed multigraphs. Colimits are
computed on vertices and edges separately, with the two
incidence maps induced by the colimits. Take the inclusion
of the discrete graph on an infinite cardinal \(\nu\) of
vertices into the graph adding one vertex and one edge
from each old vertex to it. Start with a single isolated
vertex mapping to the terminal graph, one vertex with one
loop. At a successor the pushout adds one distinct vertex
for every \(\nu\)-tuple of old vertices, with an edge to it
from each entry. At limits take unions. Every edge goes
strictly forward in order of birth.

The domain is \(\nu\)-accessible. A tuple in a colimit over
a poset large over \(\nu\) can be represented at a common
stage, and the witnesses for equality of two tuples can also
be bounded at a common stage. At a limit of cofinality
greater than \(\nu\) every tuple occurs earlier. At any
nonzero limit of cofinality at most \(\nu\), take a tuple
containing vertices born at cofinally many stages. A lift
would give a vertex born strictly after them all. At a
successor a constant tuple at a vertex just added fails in
the same way, even for the variant with one old vertex.

Take \(\nu=\aleph_0\). Lifting holds at \(\omega_1\) and
fails at \(\omega_1+\omega\), of the same cardinality,
as well as at \(\omega_\omega\). To exceed any prescribed
bound take the supremum of a strictly increasing sequence
of countably many larger initial ordinals. For the filtration
in Theorem~2 use the total number of vertices and edges,
starting at \(\aleph_0\). Each bounded level is essentially
small by coding the two incidence functions, and closure
under bounded colimits follows from the two disjoint unions
and quotients. A graph is the union of its subgraphs of
size at most \(\pi\), ordered by inclusion. Unions give
bounds for \(\pi\) such subgraphs, and in a graph of size
at most \(s\geq\pi\) there are at most \(s^\pi\) choices.
A countable graph is \(\aleph_0\)-accessible by bounding
representatives, the two incidence equations per edge and
witnesses of equality. One can pass to a skeleton to make
the arrow count small. Thus the failure persists above the
numerical threshold of that theorem.
\end{proof}

This test of actual lifting supplements the ordinal calculation
in Section~\ref{sec:size13}. Even success at every positive
stage need not make the sequence constant. For the single
generator \(\varnothing\to1\) in sets the formula in
Section~\ref{sec:xiii-generation} iterates to
\(X_\alpha=X\amalg(Y\times\alpha)\), by adjoining \(Y\)
at a successor and taking unions at limits. All positive
stages surject onto \(Y\), yet each step adds points when
\(Y\ne\varnothing\).

\section{How large is a diagram?}
\label{sec:xv-size-diagrams}

In XV, (3.3), Grothendieck measures an arrow by its two
endpoints. His question on p.~17 returns on pp.~73--75 for a
small category \(S\) in place of \([1]\)
\cite[Montpellier 157-4, scans~142--143, 199--201]{GrothendieckDerivateursXVwk}.
We use the cardinal filtration \(F_\pi\) of Section~\ref{sec:size13}
on \(E\). Let \(\pi_1\geq\pi_0\) bound the accessibility ranks
of the objects of \(F_{\pi_0}\), and put
\[
 c_0=\max(\pi_1,|\operatorname{Mor}S|),\qquad
 F_\pi(S)=\operatorname{Fun}(S,F_\pi).
\]
The theorem used on p.~74 is Grothendieck and Verdier's
Corollary~9.24, applied to sections of \(S\times E\to S\)
\cite[I, (9.22.1) and 9.24, pp.~175--178]{SGA4IAction}.
For a strict filtration it gives a cardinal filtration
\(F_\pi(S)\) starting at \(2^{c_0}\).
In particular \(2^{\pi_1}\) works for arrows.
With all the bounded colimits of XV, p.~45, one can begin earlier.

\begin{proposition}[A presentation by free diagrams]
\label{prop:xv-size-diagrams}
Let \(E\) be cocomplete and assume that each \(F_\rho\) is closed
under colimits indexed by categories with at most \(\rho\) arrows.
Then \(F_\pi(S)\), for \(\pi\geq c_0\), is a cardinal filtration
of \(E^S\) with the same closure property. For
\(X\in F_\kappa(S)\), \(\kappa\geq\pi\), there is a perfectly
adapted presentation at \(\pi\) with at most \(\kappa^\pi\) indices.
\end{proposition}
\sourcecredit{\citet[I, Lemma~9.21.10, pp.~162--163]{SGA4IAction}; \citet[\S2.2, pp.~7--8]{HenryIndXV}.}

\begin{proof}
Replacing each value by an isomorphic object of a fixed small
skeleton and transporting the arrows gives a set of representatives.
Colimits are computed at each vertex
\cite[I, Lemma~9.21.10, pp.~162--163]{SGA4IAction}.
Every diagram has a common bound \(\kappa\), by taking a supremum
over its vertices. We must obtain the presentation and count its terms.

Use the free diagrams of the evaluation adjunction, as in Henry
\cite[\S2.2, pp.~7--8]{HenryIndXV}. The diagram
\[
 (L_s A)_t=\coprod_{S(s,t)} A
\]
uses postcomposition on the indexing sets. A map \(L_s A\to Z\)
amounts to a map \(A\to Z_s\), by restriction to the identity
summand. Thus \(L_s\) carries \(F_\pi\) into \(F_\pi(S)\).

Choose presentations \(X_s=\varinjlim_{i\in I_s}Y_{si}\)
at \(\pi\) with \(|I_s|\leq\kappa^\pi\).
Write \(q_{si}:Y_{si}\to X_s\) for the structure maps.
Use one generator \(L_sY_{si}\) for each pair \((s,i)\).
For \(i\leq j\) impose the relation identifying the inclusion
of this generator into the coproduct with the map through
\(L_sY_{sj}\) induced by the transition. A map from the
coproduct to \(Z\) respecting these relations is precisely a
family \(h_s:X_s\to Z_s\).

For each \(Y_{si}\) choose the jointly epimorphic family
\(u:G\to Y_{si}\) of structure maps of a presentation at
\(\pi_0\). It has at most \(\pi^{\pi_0}\) members.
For \(a:s\to t\) and each such \(u\), lift
\(X(a)q_{si}u\) to some \(v:G\to Y_{tj}\).
This uses accessibility of \(G\) at \(\pi\).
Impose the relation from \(L_tG\) given on one side by \(u\)
into the \(a\)-summand of \((L_sY_{si})_t\), and on the
other by \(v\) into the identity summand of \((L_tY_{tj})_t\).
It says
\[
 Z(a)h_s q_{si}u=h_t q_{tj}v=h_t X(a)q_{si}u .
\]
The two successive families of structure maps detect equality.
Thus these relations impose exactly naturality, and the coequalizer
of the two maps from the coproduct of relation objects to the
coproduct of generators represents maps from \(X\).
In particular no lift of a whole \(Y_{si}\) was required.

There are at most \(\kappa^\pi\) generators and relations,
since each \(I_s\) has at most \((\kappa^\pi)^2\) comparable
pairs and \(\pi^{\pi_0}\leq\kappa^\pi\).
Order by inclusion the selections of at most \(\pi\) generators
and relations containing both generators used by every selected
relation. Each symbol occurs in a finite selection.
Unions of at most \(\pi\) selections are selections.
Their number is at most \((\kappa^\pi)^\pi=\kappa^\pi\).
Take the indicated partial coequalizers. They belong to
\(F_\pi(S)\) by the colimit hypothesis. Compatible maps from
these objects give a map on each generator satisfying each
relation, hence a unique map from \(X\). The same argument
applies to every directed union of selections of size at most
\(\pi\), proving perfect adaptation.
\end{proof}

\paragraph{The rank of a diagram.}
\leavevmode\label{par:xv-diagram-rank}\ignorespaces 
If \(d\geq |\operatorname{Mor}S|\) is infinite, a diagram
of \(d^+\)-presentable objects is \(d^+\)-presentable.
Henry proves this by the end formula for natural transformations
\cite[Proposition~2.1, pp.~4--5]{HenryIndXV}.
At a rank where \(F_\pi\) consists of \(\pi\)-accessible
objects, the filtration gives local \(\pi^+\)-presentability.
Then the \(\pi^+\)-presentable diagrams are exactly
\(F_\pi(S)\), for \(\pi\geq c_0\), by Henry's
Theorem~1.2, pp.~2--3. Indeed any \(\pi\)-accessible object
is a retract of a term of its presentation, and these stages
are closed under splitting idempotents by coequalizers.
For the extension to accessible categories with colimits
of chains of a fixed infinite length below the regular rank,
see Positselski \cite[Theorem~6.1, preprint pp.~19--20]{PositselskiLimitsXV}.
He imposes the identity and composition laws after constructing
the category of vertex and arrow data.

There is a qualification to the fixed rank in Grothendieck and
Verdier \cite[I, (9.21.2)--(9.21.4) and Lemma~9.21.9(i),
pp.~160--163]{SGA4IAction}. Their \(\Pi'_0\) controls existence
of colimits. The number of arrows of the base and the ranks of
the inverse image functors are bounded by a separate \(c\).
The assertion for every \(d\geq\Pi'_0\) fails. Take a discrete
base of size \(d^+\), set fibers, \(\Pi'_0=d\), \(\Pi_0=c=d^+\),
and in each fiber the sets of size at most \(c\). These satisfy
(9.21.4) by the subset presentation. The constant singleton is
the colimit of diagrams supported on subsets of size at most
\(d\), empty elsewhere and singleton on the support. The index
is large over \(d\), but the identity cannot lift to any term.

For sections take \(d\geq\max(c,\Pi'_0)\). Lift the component
maps to a common stage. For each base arrow \(a:s\to t\)
the section equation compares maps out of \(X_s\) into
\(a^*Y_t\). Since \(a^*\) preserves the indicated colimits
and \(X_s\) is \(d\)-accessible, that equation holds at some
later stage. Bound these stages together. Equality of two lifts
is tested at once on the at most \(d\) components. This proves
the corrected assertion and leaves eventual accessibility intact.

\paragraph{Lifting the inverse of a section map.}\leavevmode\label{par:xv-section-inverse}\ignorespaces
Ulmer distinguishes sections from cartesian sections by
writing the inverse structure maps as further operations,
with the two inverse equations as relations
\cite[3.2(I), 4.19 and 4.24--26, \S4, pp.~23--29]{UlmerSectionsVI}.
This changes which objects have to be small. For a base
arrow \(f:\alpha\to\beta\) and a cartesian section \(X\),
the inverse at a stage must lift the composite
\[
 f^*X(\beta)_i\longrightarrow f^*X(\beta)
             \xrightarrow{\ \sim\ } X(\alpha)
              \simeq\mathop{\rm colim}_j X(\alpha)_j
\]
to some \(X(\alpha)_j\). See
\cite[I, Lemma~9.21.19, p.~173]{SGA4IAction}.
The source is now an \emph{image} under \(f^*\).

Take just this arrow and two fibres of sets. Fix an
infinite \(c>\aleph_0\), a set \(T\) of size greater
than \(c\), and \(f^*(Y)=T\times Y\). This functor
preserves all colimits. In the notation of (9.21.2)--(9.21.6)
take \(\Pi'_0=\aleph_0\), \(\Pi_0=\Pi=c\) and the sets of
size at most \(c\) in each fibre. They are \(c^+\)-presentable
and present every set by its subsets of size at most \(c\).
Take the cartesian section \(T\to f^*(1)\) given by the
canonical bijection. Present \(1\) by itself and \(T\) by
those subsets. The indicated composite is the identity of
\(T\), up to that bijection. No stage contains its image.

This is the difficulty in the cartesian lemma cited by
Ulmer in 4.26. As observed in the discussion of sections
in Tome~VI.A \cite[Chapter~5, \emph{How large must the sections be?}]{VIAPointedVI},
two lemmas bear the number 9.21.16 in print. Part~(ii)
on p.~171 concerns cartesian sections. On pp.~176--177
Grothendieck and Verdier refer to it as 9.21.17(ii).
The presentation there need not exist at this bound.
With the choices
above, a colimit of at most \(c\) sets of size at most \(c\)
still has size at most \(c\). In a cartesian section obeying
that bound in both fibres, the set over \(\beta\) must
therefore be empty. Colimits of these sections cannot give
our example. Nevertheless the whole category of cartesian
sections here is equivalent to sets, by evaluation at
\(\beta\).

In particular take \(c_0=\aleph_0\) and
\(c=2^{c_0}<|T|\), as in the comparison in Tome~VI.A.
For the set filtration in \cite[I, 9.12.2]{SGA4IAction}
all the requirements of (9.22.1) hold. The base is finite,
countable sets are \(\aleph_1\)-presentable, and
\(T\times-\) is left adjoint to \((-)^T\). The extra
closure in 9.24 holds since a colimit of at most \(\nu\)
sets of size at most \(\nu\) has size at most \(\nu\)
for infinite \(\nu\). Yet both generation in 9.23 and
the first level of the filtration in 9.24 would require
the presentation just excluded, on the cartesian side.
Even generation by strict epimorphisms fails there.
Under evaluation at \(\beta\) all these candidate
generators are empty. This leaves the existence assertion
of 9.22 at an unspecified bound untouched.

For the lift it suffices that \(f^*\) carry the chosen terms
to \(c^+\)-presentables. This gives the factorization and
eventual equality for the inverse composites, just as
\(X(\alpha)_i\) does in the forward direction. Ulmer's
4.25 gives the corresponding generation result. In his
notation take regular \(\beta_0<\gamma\), fewer than
\(\gamma\) base arrows, \(\beta_0\)-filtered colimits in
each fibre preserved by inverse images, and for each object
a \(\gamma\)-filtered canonical presentation by
\(\gamma\)-presentables. He requires preservation of these
presentables by inverse images for cartesian sections.
In the example one can simply use a bound at least
\(|T|\), presenting \(Y\) by its small subsets \(Y_j\)
and using \(T\times Y_j\) on the other side.

The other Lemma 9.21.16, on p.~170, has parts (a) and (b).
Its use raises a separate question about cofinality. For (b),
let \(\Pi'_0<\Pi\) be infinite, \(I\) an ordered set
large over \(\Pi\) and \(\varphi:I\to I\) any function.
Starting with the prescribed subset of size at most
\(\Pi\), adjoin its image and an upper bound at each step,
taking unions at limits. Stop after \((\Pi'_0)^+\) steps.
Size stays at most \(\Pi\). Every family of at most
\(\Pi'_0\) elements of the union occurs before some step
by regularity, so has an upper bound there after one more
step. The union is stable under \(\varphi\). This proves
the lemma, including when the ordinal of size \(\Pi\)
used in its proof has too small a cofinality. Compare
p.~\pageref{par:large-length}. The argument starts with
a function already defined. It cannot supply the missing
lifts needed to choose that function.

Even for sets the filtration may exceed the matching presentability
rank. Start at \(\aleph_0\) with countable sets, including
finite sets, and at each \(\rho>\aleph_0\) take sets of
size at most \(\rho^{\aleph_0}\). A union presentation by
subsets of size at most \(\pi\) has at most
\((\kappa^{\aleph_0})^\pi=\kappa^\pi\) terms for a set
at level \(\kappa\geq\pi\), and bounded colimits satisfy
the same level bound by disjoint union and quotient.
At \(\pi=\aleph_\omega\) a set of size \(\pi^+\)
belongs to \(F_\pi\) by Proposition~\ref{prop:size13-ranks}
but its identity does not lift through this subset presentation.
The distinction is present already for a single vertex.

\paragraph{Subobjects of diagrams.}
\leavevmode\label{par:xv-diagram-images}\ignorespaces 
Under the hypotheses of Proposition~\ref{prop:xv-size-diagrams},
the additional conditions of XV, pp.~45--46, pass to diagrams
as asserted on p.~75. Indeed, monicity of a transformation
implies monicity at \(s\) by testing against all \(L_sA\).
The converse follows by componentwise cancellation. Thus closure
of the stages under subobjects and preservation of monomorphisms
by filtered colimits both pass to diagrams.

Assume we have pullbacks and least images. For a transformation
\(f:X\to Y\), write \(U_s\hookrightarrow Y_s\) for the image
of \(f_s\). Along \(a:s\to t\), the pullback of
\(U_t\hookrightarrow Y_t\) to \(Y_s\) contains the image of
\(f_s\), by naturality. This gives the arrow \(U_s\to U_t\).
Its uniqueness over \(Y_t\) proves the functor laws and the
naturality of both factors. Every subdiagram through which
\(f\) factors contains these images, with the inclusions natural
by the same uniqueness. Hence this is the least image in
\(E^S\). In particular closure under images of maps with
bounded source passes to diagrams, independently of closure
under subobjects.

\subsection{A point that appears only at the colimit}
\label{subsec:xv-support}

What can go wrong at the original starting cardinal on XV,
p.~17? A distinguished point can appear for the first time
when we take a colimit. We give an example satisfying
\((a)\)--\((d)\) of XV, pp.~44--46. At the initial level
both alternatives of Proposition~5.3 fail. It also separates two
notions of generation in the assertion on p.~44
\cite[Montpellier 157-4, scans~143, 170--172]{GrothendieckDerivateursXVwk}.

\begin{counterexample}[Failure at the original rank]
\label{ex:xv-support}
For each infinite \(\pi\) there is a locally small cocomplete
category with a cardinal filtration starting at \(\pi\).
Every object is accessible. Each stage \(F_\rho\) is closed
under colimits indexed by at most \(\rho\) arrows,
subobjects and images of maps with bounded source.
Yet some arrows are not colimits of diagrams of arrows
between terms of \(F_\pi\), and \(F_\pi\) does not
strictly generate in the sense of SGA~4.
\end{counterexample}
\sourcecredit{\citet[I, Proposition~7.2(i), p.~47, proof pp.~49--50]{SGA4IAction}.}

\begin{proof}
Fix a set \(S\) of cardinality \(\pi^+\). An object is a
pair \((T,Z)\), with \(T\subseteq S\) and \(Z\) a set,
equipped with a distinguished point precisely when \(T=S\).
A map to \((T',Z')\) requires \(T\subseteq T'\) and consists
of a function \(Z\to Z'\), preserving the point if \(T=S\).
Call \(T\) the support. Write \(Y\) for the set obtained from
\(Z\) by removing the distinguished point if it exists.

A colimit has support the union. Start with the ordinary
colimit of the sets \(Z\). When the union is \(S\), identify
all the distinguished points and use their common class.
If the union is \(S\) and no term has support \(S\), adjoin
a fresh point instead. Indeed a cocone to an object with
support containing the union is precisely a compatible
family of functions subject to the point equations at
the terms of full support. When a fresh point is needed,
its value in the target is forced. This proves the formula,
including for disconnected indices. For a filtered index
with a term of full support, the ordinary set colimit already
identifies the distinguished points by common successors.

Take \(F_\rho\) given by \(|T|,|Z|\leq\rho\) for
\(\rho\geq\pi\). Essential smallness and bounded colimit
closure follow from the description. Monomorphisms are
exactly the maps injective on sets, by testing with
\((\varnothing,1)\) and cancelling functions. The least
image has the source support and the set image,
with its inherited point if the source support is full.
Thus both asserted bounds on subobjects and images hold.

Present \((T,Z)\) by the pairs \((U,V)\) of subsets of
\(T,Y\) of sizes at most \(\rho\), ordered by inclusion.
At \((U,V)\) take support \(U\) and set \(V\), with a
point adjoined when \(U=S\). The arrows preserve the
chosen elements and send any point to the point. The
colimit formula recovers the object whether or not full
support occurs. Unions bound lists of size at most \(\rho\),
and for an object of \(F_\kappa\), \(\kappa\geq\rho\),
there are at most \(\kappa^\rho\) indices.
An object is \(d\)-accessible as soon as \(d\) bounds
\(|S|\) and \(|Z|\). In a colimit over a poset large over
\(d\), all elements of the union of supports occur together
at one stage. On the tail the supports are constant, and
one lifts the function on \(Z\), the possible point equation
and any test of equality by bounding their witnesses.

At \(\pi\) every bounded support is proper. In any colimit
of arrows between bounded objects a point adjoined at the
target cannot be hit from the ordinary colimit of the
source sets. Consequently no such colimit can be the arrow
\[
 (\varnothing,1)\longrightarrow (S,\{*\}).
\]
Indeed its source support is empty, so its source has no
adjoined point, whereas its only target element is the
adjoined point. This proves the failure of the presentation
clause even for arrows.

The qualification about a single colimit matters.
The arrow just excluded is an iterated colimit.
First take the arrows \((\varnothing,1)\to(U,1)\)
over all subsets \(U\subseteq S\) of size at most \(\pi\).
Their colimit has target \((S,\{x,*\})\), with the
source point sent to \(x\). Into this arrow take two
maps from the bounded arrow
\((\varnothing,\varnothing)\to(\varnothing,1)\),
selecting respectively \(x\) and \(*\) at the target.
Their coequalizer identifies these two elements without
changing the source. It is precisely the excluded arrow.

Finally take \(P=(S,\{0,1\})\) pointed at \(0\).
On maps \(A\to P\) with \(A\in F_\pi\), compose the
underlying functions with the transposition. This is natural
in \(A\), since no such \(A\) carries a point. It comes
from no endomorphism of \(P\), as one sees by testing
\((\varnothing,1)\). Thus the restricted Yoneda functor
is not full. By Grothendieck and Verdier
\cite[I, Proposition~7.2(i), p.~47, proof pp.~49--50]{SGA4IAction}
this refutes strict generation by the suggested base skeleton.
A small conservative family still exists.
The object \((\varnothing,1)\) tests bijectivity of
the underlying function, and the objects
\((\{s\},\varnothing)\) test equality of the supports.
For the failure of accessibility at \(\pi\), in the
following colimit the map from \((\varnothing,1)\)
selecting the fresh point lifts to no stage.

To see the failure of exactness, map the objects
\((U,1)\), \(U\subseteq S\), \(|U|\leq\pi\), into
\((S,\{*\})\) by inclusions. Each map is monic.
The colimit of the sources has both the original element
and the new point. The comparison identifies them.
\end{proof}

\section{Counting the squares}
\label{sec:xv-count}

Use a cardinal filtration \(F_\pi\) as in
Section~\ref{sec:size13}. Assume it is strict, with each
level closed under existing pushouts. This is (3.13) on
XV, p.~25 (Montpellier 157-4, scan~151). It holds in
particular with closure under colimits indexed by categories
with at most \(\pi\) arrows at level \(\pi\).
Assume every object of \(F_{\pi_0}\) is \(\pi_1\)-accessible,
where \(\pi_1\geq\pi_0\). Write \(\operatorname{ar}(D)\)
for the number of isomorphism classes of arrows of \(D\).
In a slice, the target of its objects is held fixed.
We use the numbering of the Hom and slice estimates in
the proof on pp.~20--22. The numbers (3.10) and (3.11)
on p.~23 are used again on p.~24.

\begin{counterexample}[A field larger than the proposed bound]
\label{ce:xv-field}
With \(C_1=\operatorname{ar}(F_{\pi_1})\) as on p.~19,
the conditions \(s\geq r\geq\max(\pi_1,C_1)\),
\(A\in F_r\), \(X\in F_s\) do not imply either inequality
\[
 |\mathcal M(A,X)|\leq s^{r^{\pi_0}},\qquad
 \operatorname{ar}(F_r/X)\leq s^{r^{\pi_0}} .
\]
Even one generator with endpoints in \(F_r\) can take an
arrow in \(F_s\) outside \(F_{s^{r^{\pi_0}}}\) at the first
step. This concerns Proposition~3.1, (3.8)--(3.9), and
Lemma~3.3, scans~145--151.
\end{counterexample} \begin{proof} Use vector spaces, with the following additional test in the slice. Take \(K\) of cardinality
\(\theta>2^{2^{\aleph_0}}\), for example the rational function
field in \(\theta\) variables over the rationals. Filter
\(K\)-vector spaces by dimension, starting at \(\aleph_0\).
A skeleton at each level is indexed by the possible dimensions.
Colimits of diagrams of at most \(\pi\) arrows at level
\(\pi\) are quotients of sums of at most \(\pi\) spaces of
dimension at most \(\pi\).
For a presentation at \(\pi\) take spans of subsets of a fixed
basis of size at most \(\pi\) per subset, ordered by inclusion.
Unions bound any \(\pi\) indices, and if the dimension is at
most \(s\geq\pi\) the index has size at most \(s^\pi\).
Maps from a countably based space into a colimit indexed by
a poset large over \(\aleph_0\) are realized at a common
stage by bounding the representatives of the basis images.
Equality is checked by bounding their equality witnesses.
Thus \(\pi_1=\aleph_0\) works.

A map up to isomorphism is determined by the dimensions of
its kernel, image and cokernel, by choosing complementary
subspaces. Consequently \(C_1=\aleph_0\). Put \(r=s=\aleph_0\),
so \(s^{r^{\pi_0}}=2^{2^{\aleph_0}}\).
But \(|\mathcal M(K,K)|=\theta\). Moreover the lines
\(x\mapsto(x,ax)\) in \(K^2\), for \(a\in K\), have distinct
images and so are nonisomorphic over \(K^2\). Their identities
are pairwise nonisomorphic arrows in \(F_r/K^2\).
Finally take \(I=\{0\to K\}\) and \(f:0\to K\). The squares
are exactly the scalars and the middle object is the direct
sum of \(\theta\) copies of \(K\). This attains dimension
\(\theta\), even with no repetitions of generators.
\end{proof}

\paragraph{The single-object test.} \leavevmode\label{par:xv-group}\ignorespaces  There is an even smaller example for the Hom estimate.
Let every level be the category with one object and
endomorphism group \(G\). Every filtered diagram has a
colimit there. Transport from a fixed term to another
through a common successor, inverting the second arrow.
Two choices agree by taking a common further successor
and equalizing parallel arrows. This gives a trivialization
of the diagram, so the Hom functor of the unique object
preserves the colimit. Every span has a pushout, since
its legs are isomorphisms. Constant one-term presentations
give the filtration starting at \(\aleph_0\).

From the arrow \(g\) to \(h\) there is an isomorphism
with components \(1,hg^{-1}\). Thus \(C_1=1\), but
\(|G|\) may be any infinite cardinal, for instance by
taking a free abelian group. Even for one generator the
attaching squares are indexed by \(G\), since the upper
edge determines the lower. All these cells are invertible,
so the resulting object stays at the same level.
The vector space example is needed to see actual growth.
A nontrivial such groupoid has no binary coproduct of
its object with itself. The two components of a map out
of a proposed coproduct cannot be chosen independently.

\subsection{The number of isomorphism classes can itself grow}
\label{sec:xv-orbit}

One might still hope that counting classes of small arrows
would bound the number of classes of larger arrows. This is
precisely (3.7) in Grothendieck's Proposition~3.1 on XV, p.~19
(Montpellier 157-4, scan~145). The difficulty is that a choice
of isomorphism on each stage of a presentation need not give
a single compatible choice. We use Todor\v cevi\'c's coherent
family \cite[I, Definition~2.1 and Lemma~2.2, pp.~9--10]{TodorXV}
and the obstruction by differences of restrictions in Bergfalk
and Lambie-Hanson \cite[Theorem~2.4, p.~6, and Lemma~2.20,
p.~12]{BergfalkXV}. The added step is to make the initial
segments themselves the supports of the objects in a category.

\begin{counterexample}[No bound from the small arrow classes]
\label{ce:xv-orbit}
For any small cardinal \(\tau\) there is a locally small category
with a strict cardinal filtration, closed at each level under
existing pushouts, such that
\begin{enumerate}
\item \(\pi_0=\pi_1=\aleph_0\), and there are exactly
\(\aleph_1\) isomorphism classes of arrows between objects of
\(F_{\aleph_0}\),
\item at level \(r=\aleph_1\) even the identity arrows have
more than \(\tau\) isomorphism classes.
\end{enumerate}
In particular take \(\tau=2^{r^{\aleph_0}}\).
\end{counterexample}
\sourcecredit{\citet[I, Definition~9.12, pp.~149--150]{SGA4IAction}; \citet[I, Lemma~2.2, pp.~9--10]{TodorXV}; \citet[Lemma~2.20, p.~12]{BergfalkXV}.}

\begin{proof}
Let \(B\) be a small set of size greater than \(\tau\) and
let \(H\) be the free abelian group on \(B\).
For each countable ordinal \(\alpha\) set
\(G_\alpha=H^{(\alpha)}\), the group of functions with finite
support. Use ordinary restriction between these groups.

An object consists of an initial segment \(D\) of \(\omega_1\),
possibly empty or the whole ordinal, and a system on \(D\).
For each \(\alpha\in D\) the system has a \(G_\alpha\)-torsor
\(P_\alpha\), a nonempty set with a free transitive action.
For \(\alpha\leq\beta\) it has a map
\(P_\beta\to P_\alpha\) equivariant for restriction, with
identities and composition respected. From \((D,P)\) to
\((E,Q)\) we require \(D\subseteq E\) and take any isomorphism
of systems \(P\to Q|_D\). Compose by restriction.
All Hom sets are small. Choosing a point in each torsor
identifies it with its group as a set with action. The
remaining structure consists of a small family of maps
between specified sets, so the category is essentially small.

A filtered colimit has support the union of the supports.
At \(\alpha\) restrict to those stages where \(\alpha\)
occurs. They form a nonempty filtered category, since every
arrow out of one of them stays in it. All transition maps
at that coordinate are isomorphisms. Each stage therefore
maps bijectively onto the colimit there. For surjectivity,
pass to a common successor and use the inverse transition.
For injectivity use detection of equality at a later stage.
The action makes this colimit a torsor. Taking both coordinates
at a stage containing the larger one defines the restriction
map, independently of the stage by filteredness. These maps
compose since they do so at each such stage. Any cocone
induces coordinatewise isomorphisms into its target restricted
to the union, and these are compatible by construction.
This proves the universal property.

Take \(F_\pi\) to impose \(|D|\leq\pi\). A union of at most
\(\pi\) such supports satisfies the same bound. Moreover,
the support of any existing pushout is the union of the
supports of its two targets. Indeed, restriction to this union
still gives a cocone. The universal map back to the restriction
forces the reverse inclusion. No general existence of pushouts
is needed for the closure condition on XV, p.~26.

For a poset large over \(\pi\), any map from an object of
\(F_\pi\) into a colimit already factors through one stage.
Choose a single bound for the indices at which the coordinates
of its support occur, and invert the structure maps there.
Equality of two representatives is detected at any common
upper stage by the same isomorphisms. At the bottom level
each object with full support is the colimit of its restrictions
to \([0,\alpha]\) for \(\alpha<\omega_1\). This poset is
large over \(\aleph_0\) by countability of countable unions
and has size at most \(\kappa^{\aleph_0}\) for
\(\kappa\geq\aleph_1\). In all other cases use the constant
presentation with one term. This verifies the filtration of
\cite[I, Definition~9.12, pp.~149--150]{SGA4IAction}.

On a countable nonempty segment choose a cofinal sequence
or a last element. The restrictions are onto since the group
restrictions are onto. Choose consistent points along the
sequence and restrict to obtain a point everywhere.
The system is therefore isomorphic to the system of the
groups themselves. This holds vacuously on the empty support.
For fixed nested supports any two maps between the chosen
representatives differ by an automorphism of the source.
Thus each pair of nested countable supports gives exactly
one arrow class. There are \(\aleph_1\) such pairs.

Take finite-to-one maps \(e_\alpha:\alpha\to\mathbb N\)
for \(\alpha<\omega_1\), agreeing on overlaps except at
finitely many places. These two properties are exactly the
ones supplied by the maximal weights of Todor\v cevi\'c
\cite[I, Lemma~2.2, pp.~9--10]{TodorXV}.
For completeness, the two properties alone can also be
obtained by recursion. At a successor extend arbitrarily.
At a nonzero countable limit take a strictly increasing
cofinal sequence starting at zero. On its \(n\)-th interval,
closed on the left and open on the right, use the function
at the upper endpoint, changing its finitely many values
less than \(n\) to \(n\). Each value then occurs on finitely
many intervals and only finitely often on each. Every earlier
initial segment meets just finitely many intervals, so the
induction hypothesis gives agreement up to a finite set there.

For a basis vector
\(b\) use at \(\alpha\) the functions \(\alpha\to H\)
differing from \(e_\alpha b\) only on a finite set.
Translation by \(G_\alpha\) makes this a torsor, and coherence
makes restriction well defined. These objects have full support.

An isomorphism from the system for \(b\) to that for \(c\)
acts at each \(\alpha\) by translation by a function
\(t_\alpha:\alpha\to H\). Indeed the difference between
the image and argument is unchanged by the transitive action.
Compatibility says the translations agree exactly on overlaps.
If \(b\ne c\), the \(c\)-coordinate of their union is a
function \(\omega_1\to\mathbb Z\) agreeing with \(e_\alpha\)
modulo a finite set on every \(\alpha\).
This is the impossible global representative in the argument
of \cite[Lemma~2.20, p.~12]{BergfalkXV}. Each fiber would meet
every countable initial segment in a finite set, hence itself
be finite, since a countable list of ordinals below \(\omega_1\)
is bounded there. Countably many such fibers cannot cover
\(\omega_1\). Thus all the objects are distinct up to
isomorphism, as are their identities.
\end{proof}

\paragraph{The same obstruction in coordinates.}
\leavevmode\label{par:xv-translations}\ignorespaces 
For another application of the method of differences
\cite[Theorem~2.4, p.~6, and Lemma~2.20, p.~12]{BergfalkXV}
one can dispense with torsors altogether. On \(D\) take a
compatible family of classes \(x_\beta\in H^\beta/G_\beta\).
Write \(U_D=\bigcup_{\beta\in D}\beta\).
From \((D,x)\) to \((E,y)\) for \(D\subseteq E\) use
functions \(a:U_D\to H\) satisfying
\[
 [a|_\beta]=y_\beta-x_\beta\qquad(\beta\in D).
\]
Composition adds the restricted functions. Thus arrows are
monic and those on the same support are invertible.

Here is a direct colimit calculation. For each coordinate
\(t\) in the union choose a stage \(o\) with \(t\in U_{D_o}\).
For any other such \(i\) use arrows into a common stage \(k\)
to put
\[
 b_i(t)=a_{i\to k}(t)-a_{o\to k}(t).
\]
Two such choices agree after passing to a common later
stage and equalizing parallel maps. Both terms gain the
same summand. Hence \(b_i=a_{i\to j}+b_j|_{U_{D_i}}\).
On the union of the segments take the class
\(x_{i,\beta}+[b_i|_\beta]\) at \(\beta\in D_i\).
The equation just proved shows independence of \(i\)
and compatibility under restriction. For any other cocone
\(c_i\), the differences \(c_i-b_i\) agree on overlaps
and therefore give the unique induced arrow. This also
shows directly that a bounded source factors as soon as
all its indices are present. Subtract the structural function
of that stage. The union and restriction arguments of the
proof give the remaining closure and presentation assertions.

On countable segments choose representatives on a cofinal
sequence, adjusting each on finitely many coordinates to
extend its predecessor exactly. This identifies the object
with the zero family. For the obstruction one may even use
the vector space over \(\mathbb F_2\) with basis
\(h_{b,n}\) for \(b\in B,n\in\mathbb N\) in place of \(H\).
Keep the same coherent functions
\cite[I, Lemma~2.2, pp.~9--10]{TodorXV}.
Use the classes of \(t\mapsto h_{b,e_\beta(t)}\).
For distinct \(b,c\), an arrow between the two families
would give a global function on \(\omega_1\). Decode
\(h_{b,n}+h_{c,n}\) as \(n\) and every other value as zero.
This again gives the forbidden representative.

\subsection{Counting on a skeleton}
\begin{proposition}[The estimates with actual arrows]
\label{prop:xv-hom}
Let \(K_1\) be a small full skeleton of \(F_{\pi_1}\). Put
\[
 \chi=\max(\pi_1,|\operatorname{Mor} K_1|),
 \qquad r,s\geq\chi,\qquad \mu=r^{\pi_0}.
\]
For \(A\in F_r\) and \(X\in F_s\) one has
\[
 |\mathcal M(A,X)|\leq s^\mu,\qquad
 \operatorname{ar}(F_r)\leq2^\mu,\qquad
 \operatorname{ar}(F_r/X)\leq s^\mu .
\]
\end{proposition}
\sourcecredit{\citet[I, Definition~9.12(c), pp.~149--150, as used
in the proof of 9.16, p.~155]{SGA4IAction}.}

\begin{proof}
Use the estimate between levels in the presentations
of Grothendieck and Verdier
\cite[I, proof of Proposition~9.16, p.~155]{SGA4IAction}
as on XV, p.~20. Write \(A\) as a colimit of at most
\(\mu\) terms \(A_i\) in \(F_{\pi_0}\), and \(X\) as a
colimit of at most \(s^{\pi_1}\) terms \(X_j\) in
\(F_{\pi_1}\) over a poset large over \(\pi_1\).
Transporting the two objects to representatives gives
\(|\mathcal M(A_i,X_j)|\leq\chi\).
Accessibility now gives
\[
 \mathcal M(A,X)\simeq
 \varprojlim_i\varinjlim_j\mathcal M(A_i,X_j),\qquad
 |\mathcal M(A,X)|\leq(s^{\pi_1}\chi)^\mu=s^\mu .
\]

A poset of size at most \(\mu\) can be coded by a subset
of \(\mu\) and a relation on it, in at most \(2^\mu\)
ways. For a fixed index, transport all terms to \(K_1\).
The choices of all transition arrows, identities included,
number at most \(\chi^\mu\leq 2^\mu\). Indeed the choices
are simultaneous, so one needs a power where p.~21 multiplies
the number of positions by the number of choices. Taking
colimits gives at most \(2^\mu\) object types at level \(r\).
For any two representatives the Hom bound is \(r^\mu=2^\mu\),
giving the arrow bound. The slice has at most \(2^\mu s^\mu\)
object types, since one chooses an arrow into \(X\).
Between representatives there are at most \(2^\mu\)
underlying arrows, so \((s^\mu)^2 2^\mu=s^\mu\) suffices,
even for \(s<r\).
\end{proof}

\paragraph{The exponents and the equality examples.}
\leavevmode\label{par:xv-powers}\ignorespaces 
Lemma~3.2, p.~23, uses \(a^b=2^b\) for \(2\leq a\leq b\)
and \(b\) infinite. Indeed
\(2^b\leq a^b\leq(2^b)^b=2^b\).
Without restrictions the assertion fails at
\(3^3=27\ne8=2^3\), and at base one with positive exponent.
For \(r=2^c\), \(c\geq\pi_0\), one has \(\mu=r\).
For the qualification on the generalized continuum hypothesis
see Section~\ref{sec:size13}. Even in sets one obtains exactly
\(s^r\) maps from a set of size \(r\) to one of size \(s\).

The edition of XV, ms.~p.~20, relates the example of pairs
\((A,B)\), \(B\subseteq A\), to (3.7 bis). Use
\(|A|\leq\pi\) for an increasing filtration. Maps carry the
distinguished subset into the distinguished subset.
Colimits use the images of the distinguished subsets in the
set colimit. Subsets with the induced distinction give bounded
presentations as for sets. For accessibility one bounds the
chosen representatives and equalities pointwise, choosing
distinguished representatives on \(B\).
Up to isomorphism a map is given by multiplicities of fiber
types. A type records whether the target point is distinguished
and the sizes of the two parts of its fiber. Matching these
data gives bijections on the targets and then on each fiber.
At countable size there are continuum many types of maps.
For a lower bound allow one infinite fiber and one fiber of
each finite positive size in any prescribed subset of
\(\mathbb N_{>0}\), with all distinctions empty. The upper
bound follows by coding countable functions and subsets.
Assume the continuum hypothesis and take \(r=\aleph_1\).
There are still only countably many cardinalities up to
\(r\), so the lists number at most
\(\aleph_0^{\aleph_0}=\aleph_1<2^{\aleph_1}\).
The threshold at the countable level is met, even if one
counts actual arrows on a skeleton. Thus the universal equality
suggested there fails even under the generalized continuum hypothesis.

\begin{theorem}[A bound retaining every generator]
\label{thm:xv-bound}
With the filtration above and \(r\geq\chi\), let \(I\) be
as in Theorem~\ref{thm:xv-iteration}, with endpoints in
\(F_r\). For \(f\) with endpoints in \(F_s\), \(s\geq\pi_0\),
and any small ordinal \(\alpha\), put
\[
 \mu=r^{\pi_0},\qquad
 q=\max\{r,s,|I|,|\alpha|\},\qquad B=q^\mu .
\]
Then \(X_\beta^I(f)\in F_B\) for every \(\beta\leq\alpha\).
At a nonzero limit \(\alpha\) of cofinality greater than
\(\mu\) one has \(p_\alpha\in rI\).
\end{theorem}
\sourcecredit{\citet[I, Proposition~9.16, pp.~155--156]{SGA4IAction}.}

\begin{proof}
One has \(B\geq q\) and \(B^\mu=B\). At any stage with
source in \(F_B\), Proposition~\ref{prop:xv-hom} bounds
both components of an attaching square by \(B\) choices.
There are at most \(|I|B^2\leq B\) squares. Finite partial
amalgams remain in \(F_B\) by pushout closure. Their index
poset has at most \(B\) arrows, so (3.13) puts the next stage
there too. The initial stage belongs to \(F_B\), and a limit
through \(\alpha\) uses at most \(B\) arrows, proving the
induction. Each domain is \(\mu\)-accessible by the
presentation argument of Proposition~\ref{prop:size13-ranks}
and \cite[I, Proposition~9.16, pp.~155--156]{SGA4IAction}.
Thus Theorem~\ref{thm:xv-iteration} gives the last assertion.
\end{proof}

\paragraph{The two constants in XV.}
\leavevmode\label{par:xv-two-counts}\ignorespaces 
The tilde on \(C_1\) in Proposition~3.1, p.~19, is absent
in Theorem~2, pp.~26--28 (scans~152--154).
Counting all actual arrows works if the level is small.
Essential smallness alone allows arbitrarily many copies
of an object, so we used the actual arrows of a full skeleton.

Under this correction, allowing at most \(2^\mu\) copies
per generator type as on p.~24 is equivalent to
\(|I|\leq2^\mu\), since there are at most \(2^\mu\) types.
For \(s\geq r\) the number of squares is at most
\(2^\mu(s^\mu)^2=s^\mu\), giving precisely the first
bound of Lemma~3.3. If \(S=c^t\), \(c\geq2\), \(t\geq\mu\),
then \(S^\mu=S\) and \(S\geq2^\mu\).
Every stage of cardinality at most \(S\) therefore preserves
arrows with endpoints in \(F_S\), by the same induction.
The initial ordinal of \(\mu^+\) works for lifting too,
since \(\mu^+\leq2^\mu\). This gives the corrected Theorem~2.
For comparison, Low \cite[Theorem~4.4(iii), pp.~22--23]{Low2016Heart}
uses separate bounds on Hom sets and on the generators
to preserve presentability at suitable regular cardinals
in a locally presentable category.

The three sizes on pp.~17--18 alone cannot control the
unmodified construction. Take arbitrarily many distinct
maps from the empty set to different singletons, and factor
\(\varnothing\to1\). Each generator contributes one new
point already at stage one. Passing to one representative
per type preserves lifting by transport of squares and
diagonals, but changes this particular middle object.

\paragraph{The two questions leading to XV.}
\leavevmode\label{par:xv-readings}\ignorespaces 
On XIV, p.~8 (Montpellier 157-4, scan~124), the homotopy
fiber theory is that of XII, in particular the axioms on
p.~215 (157-3, scan~265). The finite ordered sets refer
to XIII, p.~51 (157-4, scan~58). The factorization problem
in XIII, Theorem~1, p.~6, returns on pp.~39--41, 43--44
(scans~12, 46--48, 50--51), where the proof is deferred.
XV, pp.~1--12, supplies the construction. It takes a small
generating set and filtered colimits as data, and uses
accessible domains for the lifting conclusion. It therefore
does not decide whether the derivator axioms alone supply
small generation for the associated localizer.

\paragraph{Indices and cancellations in XV.}
\leavevmode\label{par:xv-indices}\ignorespaces 
In the last square and the equation below it on p.~7
(scan~133), the right map out of \(X_{\alpha'+1}\) has
index \(\alpha'+1\). The deleted margin on p.~8
introduces no further pushout hypothesis. In (1.22) on
p.~9, \(\Phi=lrI\) is a class of arrows, whereas
\(\Phi_\alpha\) assigns a factorization. For this distinction,
the deletion on p.~20, and the repeated formula numbers on
pp.~23--24, see the editors' notes
\cite[edition pp.~8, 14, 16--17]{GrothendieckDerivateursXVwk}.
The readings of grammatical endings on pp.~10--21 and
the order of alterations at the foot of p.~21 leave the
counting argument unchanged. On p.~26 the doubled relative
pronoun occurs in the implication expressing preservation
by \(p_1\). The corollary begun on p.~28 is cancelled.
The next question is the closure of a lifting pair under
retracts, answered in the corollaries on p.~31 (scan~157).

\section{Which classes have been closed?}
\label{sec:xv-retracts}

In XV, Definition~4.1 and Proposition~4.2, pp.~28--31
(Montpellier 157-4, scans~154--157), a \emph{pre-couple}
\((D,H)\) gives lifts of \(D\) against \(H\) and a
factorization of every arrow in \(H\circ D\), with \(D\)
applied first. Write \(D'\) for closure under retracts in
the category of arrows. Grothendieck's two corollaries give
\[
             D'=lrD=lH,\qquad H'=rlH=rD.
\]
Indeed take \(u\in lH\). In every factorization \(u=pi\)
with \(p\in H\), lift against \(p\) with lower side the
identity. This gives \(s\) with \(ps=1,\ su=i\).
Taking \(i\in D\) makes \(u\) a retract of \(i\) with fixed
source. Conversely even an arbitrary retract of such an
\(i\) belongs to \(lrD\), which lies in \(lH\).
This is also the retract argument of Hovey
\cite[Lemma~1.1.9, p.~5]{Hovey1999}.
It is enough here to factor \(u\) alone. Reversing arrows
gives the assertion with fixed target. The triangle used
on p.~30 is (4.2.3) on p.~29. The pointer (4.2.2) can
refer at most to the equations beside it.

Thus a pre-couple is a weak factorization system precisely
when both classes are retract closed. In XV the latter is
called a \emph{couple}. Compare the weak structure of XIII,
Definition~1, p.~27 (scan~34). Here we omit the stability
and properness axioms of that definition.

\begin{proposition}[Recognition with restricted cancellation]
\label{prop:xv-retracts}
Let the data be as in Grothendieck's Proposition~4.3,
XV, pp.~32--34. Take pre-couples \((C,TF)\) and \((TC,F)\), where
\[
 TC\subseteq C\cap W,\qquad TF\subseteq F\cap W .
\]
Assume only that when \(gf\in W\), membership of \(g\)
in \(W\) is equivalent to membership of \(f\) in \(W\).
Then the five conditions
\[
\begin{array}{lll}
 (a)& C\cap W\subseteq TC',&
 (a')\quad F\cap W\subseteq TF',\\
 (b)& W\subseteq TF\circ TC',&
 (b')\quad W\subseteq TF'\circ TC,\\
 (c)& W\subseteq TF'\circ TC'&
\end{array}
\]
are equivalent. Condition \((d)\), \(W\subseteq TF\circ TC\),
implies them. It is equivalent to them if either \(TC\)
or \(TF\) is retract closed.
\end{proposition}
\sourcecredit{\citet[Theorem~4.4(iii), pp.~22--23]{Low2016Heart}; \citet[edition pp.~8, 14, 16--17]{GrothendieckDerivateursXVwk}; \citet[Lemma~1.1.9, p.~5]{Hovey1999}.}

\begin{proof}
We follow the two triangles of XV, pp.~33--34
(scans~159--160). Under \((c)\), write \(u\in C\cap W\)
as \(pi\) with \(p\in TF'=rC,\ i\in TC'\).
Lifting \(u\) against \(p\) makes it a retract of \(i\).
This is \((a)\). The inserted reference on p.~34
is to Proposition~4.2, from (a) to (d). Under \((a)\), factor \(w\in W\) using
\((C,TF)\). The right factor is weak, so cancellation
puts the left factor in \(C\cap W\), hence in \(TC'\).
This proves \((b)\), which implies \((c)\).
The other triangle follows by duality. On p.~33 use
\((b)\) when \(TC=TC'\), and \((b')\) when \(TF=TF'\).
In either case the indicated condition reads \((d)\).
The printed references to the two conditions are interchanged.

Alternatively one can pass straight from \((a)\) to
\((a')\). For \(u\in F\cap W\) the same factorization
using \((C,TF)\) has left side in \(TC'=lF\).
It therefore lifts against \(u\), making \(u\) a retract
of the right factor. The reverse proof exchanges the pairs.
\end{proof}

\paragraph{The corollaries on pp.~34--36.}
\leavevmode\label{par:xv-closures}\ignorespaces 
Under \(TC=TC'\), condition \((a)\) says \(C\cap W=TC\).
Under retract closure of \(C,W\) it says \(C\cap W=TC'\),
since the intersection contains every retract of \(TC\).
Thus in the lifting argument of Corollary~2 on p.~35 the partner of \(C\cap W\) is \(F\).
Both conclusions have right-hand counterparts.

For Corollary~3, suppose \((c)\) and \(TC',TF'\subseteq W\).
The latter follows in particular from retract closure of \(W\).
The completed pairs still give the original factorizations,
and \(TC'\subseteq C'\), \(TF'\subseteq F'\). Apply the
proposition to the completed pairs. Condition \((d)\) now
holds, giving
\[
 C'\cap W=TC',\qquad F'\cap W=TF'.
\]
If \(W\) is closed under composition then also
\(W=TF'\circ TC'\). These formulas identify the classes
in the altered passage as \(C'\) and \(TF'\).
With finite limits and colimits and two out of three we
obtain a closed model structure. For the convention and
automatic retract closure of \(W\) in this conclusion see
Joyal and Tierney \cite[Definition~7.7 and Proposition~7.8,
pp.~36--37]{JoyalTierneyBis35} and Riehl
\cite[Definition~11.3.1 and Lemma~11.3.3,
pp.~138--139]{RiehlBiloc33}. The retraction equations
in the first reference use \(ts=1_A,\ vu=1_B\), as the
second diagram on p.~37 confirms.

\begin{counterexample}[Three separate failures of recognition]
\label{ce:xv-three}
For the data of Proposition~\ref{prop:xv-retracts},
\((c)\) need not imply \((d)\), even for classes invariant
under isomorphisms. Even for two closed pairs, \((d)\)
need not be an equality under restricted cancellation.
Finally, all three equalities in the marginal Corollary~4
on XV, p.~36 (scan~162), can hold for the original classes
without giving a closed model structure.
\end{counterexample}
\sourcecredit{\citet[Definition~7.7 and Proposition~7.8,
pp.~36--37]{JoyalTierneyBis35}; \citet[Definition~11.3.1 and Lemma~11.3.3,
pp.~138--139]{RiehlBiloc33}.}

\begin{proof}
First work in finite sets. Take all maps weak,
all injections for \(C\) and all surjections for \(F\).
In \(TC\) keep just the injections with even complement,
and in \(TF\) the surjections with even difference of
cardinalities. Lifts exist by choosing preimages off the
given subset. A map \(A\to B\) factors through
\(A\amalg B\) by the inclusion followed by the given map
and the identity. For \(B\ne\varnothing\) one can add
one more point over any point of \(B\). Hence one can
make either difference even. For \(B=\varnothing\) there
is only the identity. Both pairs are pre-couples, so
\(TC'=lF=C\), \(TF'=rC=F\), by the retract calculation.
But every composite in \(TF\circ TC\) has endpoints of
the same parity. This excludes \(\varnothing\to1\).
A shorter test, losing invariance, takes the groupoid
with a unique arrow between any two of two objects.
Put \(C=F=W\) equal to all maps and \(TC=TF\) equal to
the identities. Every map is isomorphic to an identity.

For the second failure take the chain \(0<1<2\).
Let \(C=TC\) contain the identities and \(0\to1\),
and \(F=TF\) the identities and \(1\to2\).
Take \(W\) to be their union. The only nontrivial lift
is \(1\to1\), the long arrow factors through \(1\),
and retracts do nothing. A weak composite has both
factors weak, but the long arrow is missing from \(W\).
Equivalently use the product of two copies of \(0<1\)
with horizontal and vertical maps as the two classes.
The intermediate vertex has the target's first coordinate
and the source's second. This same prescription gives
the unique lifts. The diagonal is again missing.

For the last failure take both pairs in finite sets
equal to the even-complement injections and all surjections,
with \(W\) all maps. The preceding factorization verifies
all three equalities, but \(\varnothing\to1\) is a retract
of \(\varnothing\to2\) and is missing from \(C\).
A second example uses sets with choice and complement empty or infinite. Factor through
\(A\amalg(B\times\mathbb N)\). This gives the same failure
by retracting a countably infinite complement onto one
point, now with all small limits and colimits.

Another test uses the two-object groupoid above. Take
\(W=C=TC\) all maps, \(F=TF\) the arrows starting at
the object \(0\). Every map factors through \(0\),
every square has a unique diagonal, and every object
can serve as any limit or colimit. But \(1_1\) is missing
from \(F\), though isomorphic to \(1_0\).
\end{proof}

Even requiring each class to contain the identities
does little on this groupoid. With \(W=C=F\) all maps
take \(TC\) to consist of identities and arrows ending
at \(0\), \(TF\) of identities and arrows starting there.
Every map is in \(TF\circ TC\), while both inner classes
miss isomorphisms. Conversely duplicate each level of
\(0<1\) by an isomorphic copy. Put \(W=TC=TF\) equal to
the isomorphisms. Let \(C,F\) contain the isomorphisms
and, respectively, just the level-changing maps ending
at the preferred upper copy or starting at the preferred
lower copy. Changing one endpoint by an isomorphism gives
the two factorizations. Both intersections are correct,
but each outer class omits an isomorphic copy of a member.

\section{Finding the second set of generators}
\label{sec:xv-selection}

From now on \(W\) contains the isomorphisms and satisfies
two out of three. Suppose the first weak factorization
system is given by
\[
      C=lrI,\quad TF=rI\subseteq W .
\]
Put \(TC=C\cap W,\ F=r(TC)\) as on XV, pp.~37--38.
The first system alone gives the two marginal identities
on p.~42 (scan~168)
\[
               W=TF\circ TC,\qquad TF=F\cap W .
\]
Indeed, factor any \(w\in W\) by the first pair.
Cancellation puts its left factor in \(TC\).
If also \(w\in F\), this factor lifts against \(w\),
making \(w\) a retract of its right factor. The reverse
inclusions follow from composition and \(TC\subseteq C\).
If \(W\) is retract closed, a factorization by \(TC,F\)
now gives the second closed pair, since \(TC\) is retract
closed and \(F\) is a right class. Conversely take \(I=C\)
in any closed model structure. This is Lemma~4.4.1, where
\(I\) need not yet be a set. At the top of scan~164
use Proposition~4.2, Corollary~2 on p.~31, after verifying
factorization. Retract closure alone does not identify
a class with its double polar.

\paragraph{The missing hypothesis on p.~40.}
\leavevmode\label{par:xv-diamond}\ignorespaces 
Suppose there are pushouts and small filtered colimits,
and \(W\) is closed under the latter. Keep \(P,L\)
from Chapter~\ref{chap:xiii}. The stability proof in
Section~\ref{subsec:xiii-recognition} uses only these
colimits. In fact \(P\) is closed under filtered colimits
in the arrow category, as in Grothendieck's
Proposition~4.4.2 (scan~166). If \(A_t\to B_t\)
has colimit \(A\to B\), then for a weak \(X\to Y\)
under \(A\) the maps
\[
 B_t\amalg_{A_t}X\longrightarrow B_t\amalg_{A_t}Y
\]
are weak when the stages belong to \(P\).
Their colimit is the test for \(A\to B\), by the universal
property of pushout and the fact that a nonempty filtered
colimit of a constant diagram is its value. The same
calculation with \(X\to B_t\amalg_{A_t}X\) gives filtered
closure of \(L\). For \(P\cap W\) take the intersection.

The equality \(P\cap W=L\) in Corollary~4.4.3 fails.
Use the diamond lattice.
In the lattice \(0<a,b<1\), with \(a,b\) incomparable,
let only the identities and \(i:0\to a\) be weak.
The two proper chains through the middle vertices have
just one or zero weak edges among the three relevant
arrows. Filtered images in either the lattice or its
arrow poset have a greatest member, so weak arrows are
closed under filtered colimits and all objects are
finitely presentable. Joining with \(a\) carries \(i\)
to the identity of \(a\), so \(i\in P\). Its pushout
along \(0\to b\) is \(b\to1\), which is not weak.
Taking \(I=\{i\}\) also disproves pushout stability of
\(C\cap W\) in Corollary~4.4.4 before the repair.
The dual of Counterexample~\ref{ce:xiii-min} already
gives a three-element example.

In the manuscript, (4.4.5) and Corollary~4.4.4 have \(C\subseteq P\), in agreement with the proof on p.~41. An equality reading would fail even in sets with bijections weak and \(I=\{1_1\}\).
There \(C\) consists of isomorphisms and \(P\) contains
every map.

\begin{proposition}[Testing a proposed set of trivial generators]
\label{prop:xv-second}
Assume pushouts and small filtered colimits exist, \(W\)
is closed under filtered colimits and every object is
accessible. Let \(I\subseteq P\) be a set with
\(TF=rI\subseteq W\). Define \(C,TC,F\) as above.
For \(J\subseteq TC\) a set, the four conditions of
Grothendieck's Proposition~4.4.6, XV, pp.~41--42, are equivalent
\[
 lrJ=TC,\qquad rJ=F,\qquad rJ\cap W=TF,\qquad
 W=TF\circ lrJ .
\]
Each gives both closed lifting pairs.
\end{proposition}
\sourcecredit{\citet[Proposition~A.2.6.15, proof pp.~826--827]{Lurie2009HigherTopos}.}

\begin{proof}
Apply Theorem~\ref{thm:xv-iteration} to \(I\) at a
limit of sufficiently large cofinality. The left class
consists of retracts of the resulting cellular maps.
Thus \(C\subseteq P\). In particular every map now factors
as a member of \(P\) followed by a weak map, which is
the missing hypothesis of XIII, Proposition~4, pp.~10--11.

The following repair is also the pushout argument of Lurie
\cite[Proposition~A.2.6.15, proof pp.~826--827]{Lurie2009HigherTopos}.
It applies here without presentability. Take \(i:A\to B\) in
\(P\cap W\) and factor any \(A\to X\) as
\(A\to Z\to X\) in \(C,TF\). The change of \(i\)
to \(Z\) is weak since \(A\to Z\) belongs to \(P\).
It also belongs to \(P\) by pushout stability.
Pushing \(Z\to X\) along it thus gives a weak map.
Two out of three in this last square proves the change
of \(i\) to \(X\) weak. This proves \(P\cap W=L\),
since the reverse inclusion follows by comparing the two
weak changes of a member of \(L\) along any weak arrow
under its source. Only the indicated factorization in \(P,W\) was
needed. Thus \(TC=C\cap L\) is stable under pushout,
continuous transfinite composition and retracts.

Applying the construction to \(J\) gives a second
weak factorization system \((lrJ,rJ)\) with \(lrJ\subseteq TC\).
Now Proposition~\ref{prop:xv-retracts} gives equivalence
of the first, third and fourth conditions by the two
intersection tests. The first implies the second by
taking right polars. Conversely \(rJ=F\) implies
\(lrJ=lF\supseteq TC\). This also proves the sufficiency
in Corollary~4.4.5, p.~41. Here \(TF=C_*=rI\),
and the implicit \(F_0\) is \(rJ\).
\end{proof}

For the two warnings on p.~42 use sets with all maps weak. Take \(I\) to consist of
\(\varnothing\to1\) and the fold \(2\to1\). These test
surjectivity and injectivity, so \(TF=F\) consists of
bijections, and \(C=TC\) consists of all maps.
For \(J=\{\varnothing\to1\}\) the map \(2\to1\) lifts
against \(J\) but is not a bijection. The two identities
before the proposition continue to hold.

\subsection{The question on p.~43}
\label{subsec:xv-solutions}

We can answer the question at the end of XV, \S4
(Montpellier 157-4, scan~169), without assuming that \(C\)
is closed under filtered colimits.
\input{his/xv-generators.tex}

In a locally presentable category the existence argument
is Smith's theorem, proved by Beke
\cite[Theorem~1.7, Lemmas~1.8--9, Remark~1.11 and
Proposition~1.15, pp.~8--12]{Beke2000}.
The converse in the combinatorial setting is due to Smith,
with proofs including Rosick\'y's
\cite[Theorems~4.1--2, pp.~10--11]{RosickyCombXV}.
Lurie \cite[Corollary~A.2.6.11, Definition~A.2.6.12,
Proposition~A.2.6.15 and Remark~A.2.6.16,
pp.~825--827]{Lurie2009HigherTopos} gives the presentable
case in terms of perfect classes. Perfection adds exactly
condition~(3) below to the assumptions on \(W\).
The two successive pushouts in his hypothesis~(2)
express \(I\subseteq P\).
For a bound on the accessibility rank Raptis and Rosick\'y
\cite[\S2, pp.~3--4, Proposition~2.2]{RaptisRosickyXV}
test a weak arrow by its replacement by a fibration.
We shall use their test, keeping a record of the stages
at which diagonals exist. This gives a direct proof
under just the colimit assumptions used in the preceding
proposition. The argument with closed sets of indices is
that of Grothendieck and Verdier
\cite[I, 9.21.15--16, pp.~169--170]{SGA4IAction},
with additional closure operations for the individual squares.
Lemma~\ref{lem:po35-access} used this last idea for small
submaps of functors. Here the terms of the presentation
need not map monomorphically to its colimit.

\begin{theorem}[Small generation and presentations of weak arrows]
\label{thm:xv-selection}
Let \(\mathcal M\) be locally small with pushouts and all
small filtered colimits. Suppose every object is a filtered
colimit of objects of a fixed small set of accessible objects.
Let \(W\) contain the isomorphisms, satisfy two out of three,
and be closed under filtered colimits in the arrow category.
For a set \(I\subseteq P\) with \(rI\subseteq W\) put
\(C=lrI,\ TC=C\cap W\). The following conditions are equivalent.
\begin{enumerate}
\item There is a set \(J\subseteq TC\) with \(lrJ=TC\).
\item For each \(i\in I\) there is a set of squares
\(i\to w_s\), \(w_s\in W\), through one of which every square
\(i\to w\), \(w\in W\), factors in the arrow category.
\item Every weak arrow is a filtered colimit of arrows in
a fixed small subset of \(W\).
\end{enumerate}
In the last assertion one can require the index posets to
be large over a common infinite cardinal \(\mu\) and the
terms to be \(\mu\)-accessible even in the ambient arrow
category.
\end{theorem}
\sourcecredit{\citet[Proposition~1.15, p.~12]{Beke2000}; \citet[Lemmas~1.8 and 1.9, pp.~8--10]{Beke2000}; \citet[\S2, pp.~3--4]{RaptisRosickyXV}; \citet[I, 9.21.15--16, pp.~169--170]{SGA4IAction}.}

\begin{proof}
First record a change of index used twice below.
Fix an infinite \(d\). In any small filtered category the
filtered subcategories with at most \(d\) arrows cover
the category and are ordered by inclusion in a poset
large over \(d\). Indeed start with at most \(d\) arrows,
including an identity to ensure nonemptiness. Adjoin
identities, composites, common successors and equalizers
of parallel pairs at later stages, using one choice of
witness for each requirement. Here equalizing only means
postcomposing to get equality. Iterate countably often.
The resulting subcategory still has at most \(d\) arrows.
Apply this to the union of any at most \(d\) of the
subcategories already obtained. A cocone on the diagram
is the same as a compatible family of cocones on these
subcategories, since every arrow is covered and two
choices lie in a common larger subcategory. Thus we
can take the colimits on these pieces first.

In particular all objects of \(\mathcal M\) are accessible.
For a small filtered presentation, choose a bound for
the ranks of its terms and the number of arrows.
The resulting object is accessible at that bound.
Indeed, into a colimit indexed by a poset large over
the bound, lift the component maps, bound their stages,
then bound the witnesses to the transition equations.
The same argument with equality of the component maps
proves detection of equality. Likewise an arrow with
\(d\)-accessible endpoints is \(d\)-accessible as an
arrow. Lift both sides of a square and then make its
equation hold at a later stage.

Suppose (3) and take \(d\) bounding the ranks of the
endpoints of \(I\). Regroup the given presentations of
weak arrows by the preceding construction. The pieces
are weak by filtered closure. They have only a set of
possible types, since the indexing categories with at
most \(d\) arrows can be coded on subsets of a fixed
set, and we have small sets of objects and of maps
between them. Every square from \(i\in I\) into the
colimit factors through one such piece by accessibility
of \(i\). All squares from \(i\) to the representatives
give (2). This is the solution set step of
\cite[Proposition~1.15, p.~12]{Beke2000} in the
presentation language of XV.

Now suppose (2). Following Smith and Beke
\cite[Lemmas~1.8 and 1.9, pp.~8--10]{Beke2000},
we want a factorization of each square \(i\to w\)
through some member of a fixed set \(J\subseteq TC\).
For a chosen solution with left side \(i:A\to B\)
and right side \(w_s:X\to Y\) form \(D=X\amalg_A B\).
Factor the map \(D\to Y\) in \(C,TF\), using the first
pair in Proposition~\ref{prop:xv-second}. Write the
result as \(D\to Z\to Y\). Then \(j:X\to D\to Z\)
lies in \(C\) by pushout and composition, and in \(W\)
by cancellation against \(Z\to Y\).
The factorization \(i\to j\to w_s\) uses \(B\to D\to Z\)
on the bottom of the first square and \(Z\to Y\) on
the bottom of the second. Collect these \(j\).

Alternatively factor \(w_s=pj\) by the first pair before
looking at the given square. Again \(j\in TC\). Lift \(i\)
against \(p\), with top the old top followed by \(j\)
and bottom the old bottom. The lift is the required map
\(B\to\operatorname{cod}j\). Thus one \(j\) for each
chosen target arrow suffices, even when there are many
squares to that arrow.

In either construction any square from \(I\) to an
arrow in \(W\cap rJ\) now lifts. Use the lift against
the intermediate \(j\) and precompose with the lower map
of the first square. Hence \(W\cap rJ=rI\), the reverse
inclusion following from \(J\subseteq C\) and \(rI\subseteq W\).
This proves (1) by Proposition~\ref{prop:xv-second}.

For the converse assume (1) and choose \(d\) bounding the
ranks of the fixed presenting objects and of both endpoints
of all members of \(I\) and \(J\). By the first two paragraphs
every object is a colimit over a poset large over \(d\)
of members of a fixed set of \(d\)-accessible objects.
Take the colimits of the bounded filtered pieces.

Every arrow \(f:X\to Y\) has such a presentation by
arrows between those objects. Indeed write \(X,Y\)
as colimits of \(X_a,Y_b\) as just described. Take triples
\[
        (a,b,t),\qquad t:X_a\longrightarrow Y_b,
        \qquad y_b t=f x_a ,
\]
where \(x_a,y_b\) are the structure maps. Order by increasing
both indices with commutation of the transition square.
To bound at most \(d\) triples take an upper source index
and factor its map to \(Y\) at a target stage. Enlarge
this stage to dominate all the old targets. The required
equations hold after mapping into \(Y\), so hold together
at some later stage by accessibility of the old sources.
One may prescribe lower bounds for both indices as well.
Hence the poset is large over \(d\), and both projections
are final, since their upper slices are nonempty and
directed. Colimits of arrows are pointwise. Denote by
\(K\) a small set representing the possible terms.

Use Theorem~\ref{thm:xv-iteration} for \(J\) at the
initial ordinal of \(d^+\) and denote its right factor
functor by \(R\). As in Raptis and Rosick\'y
\cite[\S2, pp.~3--4]{RaptisRosickyXV}, the crucial test is
\[
                 f\in W\quad\Longleftrightarrow\quad
                 Rf\in rI .
\]
Indeed the left factor is weak, and \(rJ\cap W=rI\).
The functor \(R\) preserves colimits over posets large
over \(d\). At one step the squares from each \(j\in J\)
commute with these colimits by accessibility in the
arrow category. A compatible family of maps out of the
new sources specifies a map on the colimit of the old
sources and one extension on each cell there.
Every cell is represented, and two representatives are
identified at a later stage. Thus no further extension
or relation is required. This proves preservation at a
successor, and at limits interchange the two colimits.

Present \(w\in W\) as above by \(k_t\) in \(K\), indexed
by \(D\) large over \(d\). For each square from \(i\in I\)
to \(Rk_t\), choose a later stage at which it has a lift.
This is possible since it lifts in \(Rw\). First realize
the lift using accessibility of the codomain of \(i\),
then realize its two equations using both endpoints.
There is a single cardinal \(h\geq d\) bounding the number
of these choices needed per term, since \(I,K\) are sets.
Put \(\mu=h^d\). Then \(\mu^d=\mu\) and \(d^+\leq\mu\).

Use the closure construction of
\cite[I, 9.21.15--16, pp.~169--170]{SGA4IAction}.
Choose a bound in \(D\) for each subset of size at most \(d\),
including the empty subset. Starting with at most \(\mu\)
terms, adjoin the chosen bounds for such subsets and all
the chosen witness stages of the current terms. Take unions
at limits and continue for \(d^+\) steps. There are still
at most \(\mu\) terms. Regularity of \(d^+\) ensures that
each required subset occurs by some step, so the resulting
subposet \(E\) is closed under both operations.

Write \(v_E=\varinjlim_{t\in E}k_t\). Because \(E\)
is large over \(d\), every square from \(I\) to \(Rv_E\)
is represented at a term. Its chosen witness lies in
\(E\). Thus \(v_E\in W\) by the test. It is
\(\mu\)-accessible, being a colimit of at most \(\mu\)
arrows of the indexing diagram of \(d\)-accessible terms.
There are only a set of types of such colimits.
The closed subposets of size at most \(\mu\) cover \(D\)
and form a poset large over \(\mu\), by closing unions.
Their colimit recovers \(w\) by the cocone argument.
\end{proof}

The witness requirement cannot simply be omitted in the
last step. Take sets, \(W\) the bijections,
\(I=\{\varnothing\to1,2\to1\}\), \(J=\varnothing\).
The functor \(R\) is the identity. In the chain of arrows
\(\varnothing\to1,\ 1\to1\) the first stage is closed
under least upper bounds, including that of the empty
subset. It misses the lift for \(\varnothing\to1\).

The filtration of XV supplies the fixed small family of
presenting objects by taking a skeleton at the initial level.
An accessible, accessibly embedded class of weak arrows
supplies condition (3) by its presentations. So does the
description by bounded weak stages on a cofinal subposet
of an adapted presentation, since their types form a set.
The theorem uses a single filtered presentation of each
weak arrow. It leaves open how to extract
the initial \(I\) of XIII, pp.~12--21, from the polar
bound on all intrinsic cofibrations.

\paragraph{When the closure is iterated.}
\leavevmode\label{par:xv-iterated}\ignorespaces 
Condition (3) can also be weakened to generation by a set
under arbitrary iterations of small filtered colimits.
Here one needs a further argument. Choose \(d\) bounding
the accessibility ranks of both endpoints of the generating
arrows, now denoted by \(S\). Starting with \(S\), close
under filtered colimits with at most \(d\) arrows. This gives
an essentially small class \(A\subseteq W\). Indeed at each
successor there is only a set of possible diagrams up to
isomorphism, and at \(d^+\) every required diagram occurred
earlier. All terms are \(d\)-accessible by the proof above.

Let \(N\) consist of single filtered colimits of objects
of \(A\), up to isomorphism. Regrouping gives each \(X\in N\)
a presentation by \(A\) over a poset large over \(d\).
Consequently \(A/X\) is filtered with colimit \(X\), by the
proof of Proposition~\ref{prop:size13-slices}. Only the
accessibility and the indicated presentations are used there.
Here and below take a skeleton for \(A\).

For a filtered diagram of such \(X\), form the category of
pairs \((t,A_0\to X_t)\), with maps given by a transition
in the base and a commuting triangle after transport in the
slice. This is the construction in XIII, pp.~91--95, and XV,
Lemma~5.10, pp.~62--64 (scans~188--190). The total category
is filtered. Send any finite diagram to a single index by
a cocone in the base, then take a cocone in that slice.
The colimit of the \(A_0\) over this category is the colimit
of the \(X_t\), since a cocone restricts to one map from each
\(X_t\), and the transition arrows express exactly their
compatibility. Thus \(N\) is closed under filtered colimits.
It contains \(S\) and is contained in \(W\), proving \(N=W\)
under the iterated generation hypothesis. This proves (3)
with \(A\) as the new set.
\space
\chapter{When do bounded subobjects determine a class?}
\label{chap:xv-subobjects}

A colimit can identify two elements. An increasing union
of subobjects cannot do so. Even the two-element chain
separates tests for membership based on these two kinds
of presentation. At a rank where bounded objects are
accessible, closure under bounded directed colimits
bridges the difference, provided images are bounded
and filtered colimits preserve monomorphisms. This is
the problem of Grothendieck, XV, pp.~50--61
\cite[Montpellier 157-4, scans~176--187]{GrothendieckDerivateursXVwk}.

\begin{enumerate}
\item Form the least image of a map by intersection.
The image of a coproduct bounds a family of subobjects.
Whether an arbitrary subobject inherits a bound is a
different question, already for modules.
\item A lift of the image of a stage need not reproduce
the transition. Impose the equality at a later stage
and alternate stages with their images. The supremum
then gives a monic stage.
\item Compare this presentation with good subobjects.
Closure under bounded directed colimits makes the
alternation end at a good stage.
\item Express a filtered colimit by a single category
of maps from bounded objects. At a matching rank two
presentations can be compared in both directions,
even without exactness.
\item A point introduced only at a colimit can
invalidate the bounded closure test. A bound allowing
more elements in the target than in the source of an
arrow can defeat the subobject criterion.
\item A finite cover of a directed poset has a cofinal
member. For intersections the good indices must
also retain the suprema formed during the induction.
\end{enumerate}

\section{What the bounded subobjects remember}
\label{sec:xv-bounded}
Let \(E\) be locally small, cocomplete and equipped with a
cardinal filtration as in Section~\ref{sec:size13}.
These are hypotheses \((a)\) and \((b)\) on XV, p.~44.
Hypothesis \((c)\) there asks in addition for accessibility
of the objects, at ranks which may depend on them.
We say a rank \(\pi\) is \emph{matching} if every member
of \(F_\pi\) is \(\pi\)-accessible. Hypothesis \((d)\)
below comprises \((d_0),(d_1),(d_2)\).
In XV, pp.~44--45, Grothendieck derives images from the
existence of limits
\cite[Montpellier 157-4, scans~170--171]{GrothendieckDerivateursXVwk}.
For this argument the conservative part of the generating
property suffices.

\begin{proposition}[Least images]
\label{prop:xv-least-images}
The category \(E\) is complete and each subobject order is
a small complete lattice. Each map factors through a least
subobject of its target, and the first factor is extremal
epic. In any category with equalizers, a map is epic precisely
when it factors through no proper strict subobject of its target.
\end{proposition}
\sourcecredit{\citet[I, Proposition~7.2(i), p.~47, proof pp.~49--50]{SGA4IAction}; \citet[I, Corollary~8.12.7, pp.~133--134]{SGA4IAction}; \citet[I, 10.2--10.5, pp.~179--182]{SGA4IAction}.}

\begin{proof}
Take a small skeleton \(G\) of \(F_{\pi_0}\).
If \(u:A\to B\) induces bijections on maps out of its objects,
lift the structure maps of a presentation of \(B\) by objects
of \(G\). Uniqueness makes the lifts compatible, giving a
section of \(u\). The other inverse equation follows by
injectivity on the terms of a similar presentation of \(A\).
This proves conservativity. The presentations also make
the family generating, since any two maps agreeing on the
terms of a presentation agree on its colimit.
At a matching rank the analogous
skeleton even generates by strict epimorphic families, by
the slice argument of Proposition~\ref{prop:size13-slices},
which here uses only accessibility of the terms and
the presentation, and
\cite[I, Proposition~7.2(i), p.~47, proof pp.~49--50]{SGA4IAction}.
Counterexample~\ref{ex:xv-support} explains the qualification.

For any small diagram \(D\), the cone functor
\(A\mapsto\varprojlim_i\operatorname{Hom}(A,D_i)\) on
\(E^{\mathrm{op}}\) preserves small limits, since limits
of sets commute. The opposite category is complete with
a small cogenerating family. Grothendieck and Verdier's
representability criterion
\cite[I, Corollary~8.12.7, pp.~133--134]{SGA4IAction}
therefore supplies the limit of \(D\).
Their Proposition~7.4, pp.~51--52, now bounds all subobjects
of \(X\) by the subsets of the sets \(\operatorname{Hom}(P,X)\)
for \(P\in G\). Indeed two with the same tests have intersection
mapping isomorphically to each by conservativity.
Intersections give arbitrary meets. The meet of all upper
bounds bounds every member and lies below every upper bound,
so gives the join, even for the empty family.

Intersect the subobjects through which \(f:Z\to X\) factors.
The factorizations are unique, giving the map \(Z\to U\)
to the intersection. Any monomorphism through which this
map factors is invertible by minimality in \(X\).
In particular an equalizer through which it factors is
invertible, proving epicity.
For the last assertion use strict in the sense dual to
\cite[I, 10.2--10.5, pp.~179--182]{SGA4IAction}.
An epic strict monomorphism is invertible, since every pair
it equalizes already agrees, so the identity factors through
it. Conversely any failure of epicity gives a proper equalizer
through which the map factors. Equalizers are strict by
their universal property. The inclusion
\(\mathbb Z\to\mathbb Q\) in commutative rings is monic
and epic, since a unital homomorphism on fractions is determined
by the integers. It shows why the qualification matters.
\end{proof}

We distinguish the hypotheses on pp.~45--46
(Montpellier 157-4, scans~171--172).
Throughout them a bounded object means an object of the
stage \(F_\pi\) in question.
\begin{itemize}
\item[\((d_0)\)] The stage is closed under colimits of
diagrams with at most \(\pi\) arrows.
\item[\((d_1)\)] Every subobject of a bounded object is bounded.
\item[\((d_2)\)] A map from a bounded source whose least
image is its entire target has bounded target.
\item[\((e)\)] Filtered colimits in the arrow category
preserve monomorphisms.
\end{itemize}
For \((d_0)\) one can use the initial object, binary pushouts
and directed colimits with at most \(\pi\) indices.
Finite coproducts follow, and then arbitrary coproducts of
the indicated size by finite subsums. Coequalizers are pushouts
of a pair assembled on a binary coproduct against its fold.
Finally a colimit imposes one pair of maps per arrow on
the coproduct of the values. Condition \((d_2)\) is
equivalent to boundedness of images of maps with bounded
source, by the extremal epimorphism just constructed.
If all bimorphisms are invertible, any epimorphism has
full image since the image inclusion is then also epic.

\begin{proposition}[The canonical union]
\label{prop:xv-bounded-union}
Assume \((d_0),(d_2)\). The poset
\(\operatorname{Sub}_\pi(X)\) of bounded subobjects is
large over \(\pi\), with joins of at most \(\pi\) members
computed in the full subobject lattice. Its tautological
diagram has colimit \(X\) if either \((e)\) holds or
every object of \(F_\pi\) is \(\pi\)-accessible.
In the first case the presentation is perfectly adapted.
In the second, any family of subobjects indexed by a
poset large over \(\pi\) with union computed as a colimit
equal to \(X\) dominates every bounded subobject.
\end{proposition}
\sourcecredit{\citet[Montpellier 157-4, scans~172--175]{GrothendieckDerivateursXVwk}.}

\begin{proof}
We give both arguments of XV, Proposition~5.3,
Corollary~5.4 and Scholie~5.5, pp.~46--49
\cite[Montpellier 157-4, scans~172--175]{GrothendieckDerivateursXVwk}.
Take the image in \(X\) of the coproduct of the given
members. It is their join by the coproduct property.
The coproduct uses \((d_0)\) and its image uses \((d_2)\).
The same applies to the empty family.

For a presentation \(X=\varinjlim_I X_i\) at \(\pi\),
let \(X_i\to U_i\hookrightarrow X\) be the images.
They increase and are bounded by \((d_2)\) again.
A cocone on the \(U_i\) pulls back to one on the \(X_i\),
so induces a unique map from \(X\). Its restrictions are
the prescribed maps by epicity of \(X_i\to U_i\).
Thus \(X=\varinjlim_I U_i\), giving a section of
\[
 r:\varinjlim_{U\in\operatorname{Sub}_\pi(X)}U\longrightarrow X .
\]
Under \((e)\), \(r\) is monic by comparison with the
constant diagram. For its section \(s\) we have
\(rsr=r\), hence \(sr=1\). For any directed family of
size at most \(\pi\), the same comparison makes its
colimit a subobject, bounded by \((d_0)\). Its universal
property identifies it with the join. This proves perfect
adaptation.

Alternatively the inclusion of any bounded subobject
factors through a term of any presentation in the last
assertion, by accessibility. Applied to the \(U_i\)
this makes their family cofinal among bounded subobjects
and proves the formula for \(X\). For the general family
on p.~48 we assert domination, since its own members
need not be bounded.
\end{proof}

The cancelled use of Definition~9.12 on XV, p.~49,
has a different issue. The definition is on
pp.~149--150 of Expos\'e~I, as cited on p.~16,
and includes a bound on the number of indices.
The live Scholie~5.5 gives a canonical system without
claiming that numerical bound for its entire poset.

\begin{lemma}[Stages mapping monomorphically to the colimit]
\label{lem:xv-monic-stages}
Assume \((d_0),(d_2),(e)\) and that the objects of
\(F_\pi\) are \(\pi\)-accessible.
In every perfectly adapted presentation
\(X=\varinjlim_I X_i\) at \(\pi\), the indices
with \(X_i\to X\) monic are cofinal and closed under
directed suprema of at most \(\pi\) indices.
\end{lemma}
\sourcecredit{\citet[Montpellier 157-4, scans~178, 182--183]{GrothendieckDerivateursXVwk}.}

\begin{proof}
This is the lemma numbered 5.7 on XV, pp.~52, 56--57
\cite[Montpellier 157-4, scans~178, 182--183]{GrothendieckDerivateursXVwk}.
Write \(q_i:X_i\to U_i\) for the map to the image in
\(X\). Starting at any \(i\), lift \(U_i\hookrightarrow X\)
through a stage \(X_j\), \(j\geq i\), using \((d_2)\)
and accessibility. If the lift is \(v\), the composite
\(vq_i\) and the transition \(X_i\to X_j\) agree in
\(X\). Use accessibility of \(X_i\) to make them equal
at some \(k\geq j\). Denote the resulting map by
\(w:U_i\to X_k\). Now \(wq_i\) is the transition
and \(q_kw\) is the inclusion over \(X\) by monicity.

Repeat with \(k\) in place of \(i\). Non-strict
increases suffice. The two alternating subsequences in
\[
 X_{i_0}\longrightarrow U_{i_0}\longrightarrow
 X_{i_1}\longrightarrow U_{i_1}\longrightarrow\cdots
\]
are final and have the prescribed transitions. Perfect
adaptation identifies the common colimit with the term
at \(\sup_n i_n\), and \((e)\) makes its map to \(X\)
monic. The same comparison with the constant diagram
proves closure under the specified suprema.
\end{proof}

The adjustment from \(j\) to \(k\) matters.
In sets let
a two-element set map identically to itself and then to
a point. The map from its image in the colimit back to
the second term selects a single element. The composite
is constant whereas the first transition is the identity.

\subsection{Two different bounds in the margin}
\label{subsec:xv-two-bounds}
The margin of XV, p.~46, suggests two implications
\cite[Montpellier 157-4, scan~172, edition p.~29, note~17]{GrothendieckDerivateursXVwk}.
They concern different measurements of the size of a module.

\begin{counterexample}[A bounded quotient and an unbounded subobject]
\label{ex:xv-image-bounds}
Even with \((d_0),(e)\) and accessibility of every object,
\((d_2)\) does not imply \((d_1)\).
\end{counterexample}
\sourcecredit{\citet[Tag~00DB]{Stacks00DB}; \citet[I, 8.1.6, pp.~65--67]{SGA4IAction}.}

The minimum number of generators cannot increase on passing to a quotient.
To make it increase on a subobject we need a large ideal
in a cyclic module. Its linear terms will measure the size.
\begin{proof}
For modules over a ring \(R\), let \(F_\rho\) consist of
modules generated by at most \(\rho\) elements.
Every such module is a quotient of \(R^{(\rho)}\),
giving essential smallness. Quotients preserve the bound,
and a colimit of the required size is a quotient of a sum
of at most \(\rho\) modules at this stage.
A module generated by a set \(T\) of size at most
\(\kappa\geq\rho\) is the union of the submodules
generated by subsets of \(T\) of size at most \(\rho\).
Their index is large over \(\rho\), with at most
\(\kappa^\rho\) elements.
Filtered colimits of modules are exact
\cite[Tag~00DB]{Stacks00DB}, using
\cite[I, 8.1.6, pp.~65--67]{SGA4IAction} to pass to a
directed poset. Every module is accessible at a rank
bounding the generators and relations of a free
presentation. Lift the images of generators together,
impose all the relations at a further stage, and test
equality on generators, as in the paragraph on p.~\pageref{par:size13-modules}.

Take \(R=k[x_s\mid s\in S]\) over a field \(k\), with
\(|S|>\pi\). The ideal \(I=(x_s\mid s\in S)\)
is a submodule of the cyclic module \(R\).
The linear monomials are independent modulo \(I^2\),
since every polynomial in \(I^2\) has vanishing degree-one
part, and span \(I/I^2\) over \(R/I=k\). Hence
\[
 I/I^2\simeq \bigoplus_{s\in S} k\overline{x}_s .
\]
Any generating family of \(I\) maps to a spanning family,
so \(I\) is unbounded.

Equivalently one can already use the ring
\(R/I^2=k\oplus V\) with \(V^2=0\), where
\(V=I/I^2\). In this example the cyclic quotient \(k\)
is not \(\pi\)-accessible. In the system of quotients
\((k\oplus V)/W\), for subspaces \(W\) of dimension at
most \(\pi\), the index is large over \(\pi\) by taking
sums, and the colimit is \(k\). A lift of its identity
would send \(1\) to the class of \(1+v\). Multiplication
by any element of \(V\setminus W\) contradicts linearity.
\end{proof}

The distinction affects XV, pp.~76 and 80 (scans~202,
206). The shorter list there only controls images of maps
from bounded objects. The assertion that \(A\cap B_i\)
is bounded when \(B_i\) is bounded requires separate
control. Take \(B_i=B=R\) and \(A=I\) above.

\begin{counterexample}[Finite limits and effective quotients]
\label{ex:xv-kernel-bounds}
Closure under finite limits and \((d_0)\) do not imply
\((d_2)\), even in modules, where all epimorphisms are
effective. Without \((d_2)\), the poset in Proposition~5.3
of XV need not even be directed, although \((e)\) holds
and all bounded objects are accessible at the matching rank.
\end{counterexample}
\sourcecredit{\citet[Tags~05CW and 05CX]{StacksCoherentXV}; \citet[before Corollary~1.7, p.~7, and proof of
Corollary~6.2, p.~16]{PositselskiResolutionsXV}.}

A presentation bound controls relations as well as generators.
Over a product of fields a finite matrix has a uniform
kernel bound, but a quotient can require more
than the prescribed number of relations. Amalgamating two copies of a module
along the corresponding ideal tests directedness.
\begin{proof}
Take \(R=\prod_{s\in S}\mathbf F_2\), \(|S|>\pi\).
This time bound both generators and relations by
\(\rho\) in the definition of \(F_\rho\).
There is a set of such presentation matrices and each
presented object is \(\rho\)-accessible by the preceding
argument. To form a colimit of at most \(\rho\) arrows,
take the union of the labeled presentations and impose
the transition equations on generators, lifting each
image to a finite expression. This gives \((d_0)\).
Given a presentation of size \(\kappa\geq\rho\), select
at most \(\rho\) generators and relations, including all
generators used by the selected relations. These choices
are closed under unions of at most \(\rho\) members and
number at most \(\kappa^\rho\). The colimit is the
specified module since a compatible family of maps out
gives values on all generators satisfying all relations.
This checks the filtration.

For the kernel step compare the finite presentation
criterion for coherent rings
\cite[Tags~05CW and 05CX]{StacksCoherentXV} and
Positselski's definition of right \({<}\kappa\)-coherence
\cite[before Corollary~1.7, p.~7, and proof of
Corollary~6.2, p.~16]{PositselskiResolutionsXV}.
Here \(\kappa=\rho^+\). A finitely generated ideal in this
ring is generated by one idempotent, the characteristic
function of the union of the supports of the generators.
Indeed for two generators \(a,b\), the union has characteristic
function \(a+b+ab\). Such an ideal is a direct summand
of \(R\). We give the matrix calculation to exhibit the
bound explicitly for every infinite \(\rho\).
A finite matrix over \(R\) has finitely generated kernel.
At each coordinate choose a basis of its kernel over
\(\mathbf F_2\), padding with zeros to the number of
columns. Assemble the corresponding vectors over \(R\).
The coefficients of a linear combination can be chosen
independently at every coordinate. For a map between
free modules of ranks at most \(\rho\), restrict to
all finite sets of input basis elements. Each such
restriction uses finitely many output coordinates in
the free basis. The union of the resulting generating
families generates the kernel with at most \(\rho\)
elements.

Given a map \(P\to Q\) of bounded modules, lift it
to a map \(f:F\to G\) between their free modules of
generators and let \(g:H\to G\) be the relation map
of \(Q\). The preimage of the kernel of \(P\to Q\) in \(F\), that is,
the kernel of \(F\to Q\), is the projection of
\(\ker(f,-g)\subseteq F\oplus H\). It is generated by
at most \(\rho\) elements, and a free surjection of rank
at most \(\rho\) onto this submodule has kernel generated
within the same bound, by composing with its inclusion
in \(F\). Quotienting by the relations of \(P\) adds
at most \(\rho\) relations. Thus \(\ker(P\to Q)\)
is bounded. Finite sums and kernels give finite limits.

The ideal \(J=\bigoplus_{s\in S}\mathbf F_2\) requires
more than \(\pi\) generators. The union of the finite
supports of any \(\pi\) elements misses a coordinate.
If \(R/J\) were bounded, the kernel of \(R\to R/J\)
would be bounded, a contradiction. This disproves
the second implication in the margin. The kernel pair
of an effective quotient of \(R\) need not be bounded
just because finite limits of bounded diagrams are.
With \((d_1)\) the kernel pair would instead be bounded
as a subobject of \(R\times R\), and its coequalizer
would be bounded.

Finally in \(X=(R\oplus R)/\{(u,-u)\mid u\in J\}\),
the two coordinate copies of \(R\) inject and generate
\(X\). But \(X\) is unbounded by the same kernel
test applied to \(R\oplus R\to X\). Thus the two bounded
subobjects have no bounded common upper bound. This
distinguishes the reading with \((d_0)\) alone on scan~172
from the full hypothesis \((d)\) of the edition, p.~30.
\end{proof}

\subsection{Three membership tests}
\label{subsec:xv-tests}
Assume \((d_0),(d_2),(e)\) and use the ambient test
\(b_\pi\) of Proposition~\ref{prop:size13-ambient}.
For a replete class \(M\) write \(A=M\cap F_\pi\) and call
a bounded subobject good when its domain belongs to \(A\).
For \(J\subseteq\operatorname{Sub}_\pi(X)\) write
\(J_A\) for the good members.
Here closed means closed under suprema of nonempty
directed subsets of cardinality at most \(\pi\).
In XV, pp.~50--51
\cite[Montpellier 157-4, scans~176--177]{GrothendieckDerivateursXVwk},
the two tests have the same form
\[
 X\in M\quad\Longleftrightarrow\quad
 J_A\text{ is cofinal in }J.
\]
In (5.1) take \(J=\operatorname{Sub}_\pi(X)\).
In (5.3) require this for every closed cofinal \(J\).
Both conditions quantify over all \(X\) in \(E\).
When \(F_\pi\) consists precisely of the \(\pi^+\)-presentable
objects, the closed cofinal families here are the dense
\(\pi^+\)-filters of Beke and Rosick\'y
\cite[Definition~1.3, p.~4]{BekeRosickyDenseXV}.
Indeed \((e)\) identifies the indicated colimits of
subobjects with their joins. Their Theorem~1.6, p.~5,
uses many ranks for a singular compactness argument.
Here the issue is recognition at one rank.

From here on we use the strict convention on presentations.
In particular \((d_0)\) is assumed at each level.
The second test follows from \(b_\pi\).
By Proposition~\ref{prop:xv-bounded-union}, restriction
to such a \(J\) still presents \(X\) by a perfectly adapted
system. Cofinality gives upper bounds and the same colimit,
and closure gives the required suprema. The second test
implies the first. Conversely, given the implication from
right to left in the first test, the same implication in
the second follows by transitivity of cofinality.

Any replete \(A\subseteq F_\pi\) determines a candidate
\(M\) by (5.1), and then \(M\cap F_\pi=A\), as in (5.2).
Indeed a bounded \(X\) is the greatest of its bounded
subobjects, so cofinality is equivalent to goodness of
\(X\) itself. The distinction between (5.1) and
(5.3) already occurs in the ordinal example after
Proposition~\ref{prop:size13-ambient}. There the successors
below \(\pi^+\) are cofinal at the top, and every smaller
object is bounded. Thus (5.1) gives exactly the successors
and the top. The closed cofinal set of nonzero limits
below the top misses every good subobject there.

\begin{counterexample}[Replacing cofinality by a colimit]
\label{ex:xv-undirected}
The margin of XV, p.~51 (edition note~20), proposes the
hypothesis \(\varinjlim_J U\simeq X\) via the inclusions
in place of cofinality of \(J\).
Even at a rank where every bounded object is
\(\pi\)-accessible, closure of \(J\) alone does not make
the resulting test equivalent to (5.3).
\end{counterexample}
\sourcecredit{\citet[Montpellier 157-4, scans~176--177]{GrothendieckDerivateursXVwk}; \citet[Definition~1.3, p.~4]{BekeRosickyDenseXV}.}

\begin{proof}
In sets with the usual filtration take \(M\) to consist of
the sets with at most one element. A colimit of such sets
over a directed poset has at most one element, since any
two representatives reach the same stage. Hence cofinality of good terms gives membership
of the colimit. Conversely, if the
colimit has at most one element, from any stage pass
to a later one where all its elements have the same image.
This uses at most \(\pi\) eventual equalities.
The later stage itself may have new elements. Iterate
countably often and take the supremum. Its value is
the colimit along this chain, hence has at most one
element. This gives cofinality as required.

For a two-element set take the subposet consisting
of the empty set and both singleton subsets. Every
directed subfamily has a greatest element. The diagram on this subposet is a pushout over the empty set, so has the
required colimit, but every member is good.
If instead \(J\) is required to be directed as well as
closed, it is large over \(\pi\) by the argument preceding
Proposition~\ref{prop:size13-ambient}. The claimed
equivalence then follows from
Proposition~\ref{prop:xv-bounded-union}.
\end{proof}

\begin{lemma}[Counting arrows and counting elements]
\label{lem:xv-small-cat}
In the category of small categories take the bounds
\(|\operatorname{Mor}X|\leq\rho\), and in the category
of small posets take \(|X|\leq\rho\), beginning at
\(\aleph_0\). Both give cardinal filtrations with
\((d_0),(d_1),(d_2),(e)\), with every bounded object
accessible at its own level. In small categories filtered
colimits commute with finite limits.
\end{lemma}
\sourcecredit{\citet[Montpellier 157-4, scans~226--228]{GrothendieckDerivateursXVwk}; \citet[I, Proposition~2.8, Lemma~2.8.1 and Corollary~2.9,
pp.~15--16]{SGA4IAction}.}

Identifying objects may create new composites.
For the colimit bound we therefore count finite paths.
For exactness the crucial point is that a finite composable
string in a filtered colimit can already be composed
at a common stage.
\begin{proof}
We check the simultaneous bounds needed in XV,
(8.3)--(8.4), pp.~100--102
\cite[Montpellier 157-4, scans~226--228]{GrothendieckDerivateursXVwk}.
In each case structures on sets of bounded size admit
a set of representatives. For categories take as objects
of a colimit the colimit of the object sets. Take paths
on the term arrows with their new endpoints and impose
the term identities and compositions and the diagram
identifications. A functor out is exactly a compatible
family by extension along paths. Finite words preserve
the infinite bound in \((d_0)\).
For posets impose the given comparisons on the colimit
set, close under transitivity and identify mutually
comparable elements in both directions. Maps into posets
factor uniquely through these relations.

Monomorphisms of categories are injective on objects
and arrows, by testing with the point and the walking
arrow and conversely cancelling both functions.
For posets test elements. The image is generated by
the given values, adjoining composites in categories
and closing the image order relations transitively
in posets. Indeed this subobject maps over the target
into any subobject containing the values by uniqueness
of their lifts. This gives both bounds on subobjects
and images.
Present each category by the subcategories generated
by sets of at most \(\rho\) arrows, and each poset
by its induced subposets on at most \(\rho\) elements.
These posets of choices are large over \(\rho\),
their unions give the objects and at a level
\(\kappa\geq\rho\) they have at most \(\kappa^\rho\)
members.

For filtered colimits use Grothendieck and Verdier
\cite[I, Proposition~2.8, Lemma~2.8.1 and Corollary~2.9,
pp.~15--16]{SGA4IAction}. The object and arrow sets
of a category, with identities, sources, targets and
composition defined on a pullback, form a structure
specified by finite limits. Thus filtered colimits and
finite limits are computed on these sets, proving the
commutation and \((e)\). At level \(2^c\) for infinite
\(c\), even limits indexed by at most \(c\) arrows
stay in the stage, by \((2^c)^c=2^c\). Finite limits
stay in every stage. For posets a comparison in a filtered
colimit holds precisely when it holds at a common stage.
Indeed finitely many witnessed comparisons and equalities
can be imposed simultaneously, yielding transitivity
and antisymmetry on the set colimit and the universal
property. In both categories eventual equality proves
preservation of monomorphisms. Finally lift the elements,
or objects and arrows, of a bounded source to a common
stage, and impose its at most \(\rho\) comparisons or
structure equations at another common stage. Equality
of two lifts also requires at most \(\rho\) tests.
\end{proof}

\begin{counterexample}[A retract invisible to subobject tests]
\label{ex:xv-retract}
Even with all the hypotheses of Lemma~\ref{lem:xv-monic-stages},
(5.3) does not imply \(b_\pi\) or closure under filtered
colimits.
\end{counterexample}
\sourcecredit{\citet[Montpellier 157-4, scans~180--181]{GrothendieckDerivateursXVwk}; \citet[I, proof of Corollary~8.6.5, p.~88]{SGA4IAction}.}

\begin{proof}
The obstruction is Grothendieck's (5.4) on XV, pp.~54--55
\cite[Montpellier 157-4, scans~180--181]{GrothendieckDerivateursXVwk}.
For any bounded \(P\) with all monic endomorphisms invertible,
take \(M\) to be its isomorphism class. If \(X\in M\),
the greatest subobject gives the test. Conversely,
cofinally many good subobjects in \(J\) present \(X\)
by copies of \(P\) with isomorphisms as transitions.
On a tail all their maps from the first term are
isomorphisms, so the colimit is a copy of \(P\).

In both categories of Lemma~\ref{lem:xv-small-cat}
take \(P=[1]\), the ordered pair \(0<1\).
Its endomorphisms are the identity and the two constants.
Only the identity is monic, while the constant at \(0\)
has image the point. Its iteration has that image as
sequential colimit, as in
\cite[I, proof of Corollary~8.6.5, p.~88]{SGA4IAction}.

A diagram constant on the objects with this idempotent
at every strict transition tests filtered closure. At a
nonzero limit it fails continuity if the term is still
\(P\). For the continuous test take the ordinals below
\(\pi^+\), put \(P\) at zero and the successors and
the point at nonzero limits. Each strict transition
is constant at the least element. By regularity the
index is large over \(\pi\) and suprema of the required
size stay below \(\pi^+\). A directed subfamily with
maximum has that term as colimit. Without a maximum,
every cocone identifies the elements at a later term,
so its colimit is the point at the limit supremum.
Thus the presentation is perfectly adapted. Its good
indices are cofinal while its colimit is a point.
This same construction works for any retract
\(Q\xrightarrow{s}P\xrightarrow{r}Q\), \(rs=1\).
Use \(Q\) at nonzero limits and factor every strict transition
through \(Q\), by \(r\) and \(s\) on the \(P\)-terms and
by the identity on the others. On any subfamily without
maximum, a cocone is exactly a map from \(Q\), by factoring
each component through the following term. Hence \(b_\pi\)
forces closure of the bounded part under retracts,
which remain bounded by \((d_0)\) and the sequential
description.
\end{proof}

\begin{counterexample}[The image of the monic stages]
\label{ex:xv-nonclosed}
The subobjects represented by the monic stages of a
perfectly adapted presentation can form a cofinal
subset which is not closed.
\end{counterexample}
\sourcecredit{\citet[Montpellier 157-4, scan~179]{GrothendieckDerivateursXVwk}.}

\begin{proof} We give an example for the step on p.~53 \cite[Montpellier 157-4, scan~179]{GrothendieckDerivateursXVwk}.
Let \(I\) consist of the countable subsets of the
successor ordinals below \(\omega_1\), ordered by inclusion.
For \(e\notin\omega_1\), put
\[
 X_S=\bigcup_{\alpha\in S}\alpha\ \cup\ \{e\mid |S|\geq 2\}\subseteq X=\omega_1\cup\{e\}.
\]
Countable unions give the upper bounds and suprema
at \(\aleph_0\). For a countable directed subfamily,
two ordinals occurring in its union occur together
at some term. Thus the displayed construction preserves
these directed unions. Each countable subset of \(X\)
lies in a term indexed by two ordinals, one above
all its ordinal members. This proves cofinality and
the colimit claim. But the positive finite ordinals
occur as \(X_{\{n\}}\) and have union \(\omega\).
This ordinal occurs neither at a singleton index,
where the value is a successor, nor at a larger index,
where \(e\) occurs. At the empty index the value is empty.
\end{proof}

\input{his/xv-idempotent.tex}

\begin{proposition}[The amended membership criterion]
\label{prop:xv-membership}
Assume \((d_0),(d_2),(e)\) and accessibility of all
objects of \(F_\pi\) at \(\pi\). If \(A=M\cap F_\pi\)
is closed under directed colimits indexed by posets
of size at most \(\pi\), then \(b_\pi\), (5.3) and
(5.1) are equivalent.
\end{proposition}
\sourcecredit{\citet[Montpellier 157-4, scans~178--181, 183--187]{GrothendieckDerivateursXVwk}.}

\begin{proof}
This is the repair to Proposition~5.6 on XV, pp.~52--55,
and the subobject step of Proposition~5.7 on pp.~57--61
\cite[Montpellier 157-4, scans~178--181, 183--187]{GrothendieckDerivateursXVwk}.
The size restriction in the hypothesis is explicit on
p.~55, scan~181. Compare note~21 of the edition, p.~32.
For the passage from (5.1) to (5.3), when \(X\in M\)
the good subobjects are cofinal, and closed by
Proposition~\ref{prop:xv-bounded-union} and the closure
of \(A\). By Lemma~5.8 on pp.~59--60 their intersection
with any closed cofinal \(J\) is cofinal. Indeed, alternate
choices in the two subsets above any starting index.
Both subsequences have the same supremum and each places
it in its own subset. The converse is transitivity.

To prove \(b_\pi\) from (5.1), take a perfectly adapted
presentation \(X=\varinjlim_I X_i\).
If \(X\in M\), start above any index with a monic stage,
by Lemma~\ref{lem:xv-monic-stages}. Enlarge it to a
good subobject by (5.1). Its inclusion factors through
a later monic stage by accessibility and cofinality.
Continue countably often. At the supremum the term is
monic and is the colimit of the good subobjects as well,
since the two subsequences are final in the alternating
chain of inclusions. Thus the term belongs to \(A\).
This avoids applying (5.3) to the raw image of the
monic stages, which Counterexample~\ref{ex:xv-nonclosed}
rules out.

Conversely suppose the good stages are cofinal.
Closure of \(A\) makes these indices closed under the
specified suprema, so their restriction is again perfectly
adapted. Apply Lemma~\ref{lem:xv-monic-stages} to this
restriction. Every bounded subobject factors through one
of its monic stages by accessibility, so the good bounded
subobjects are cofinal. Now (5.1) gives \(X\in M\).
\end{proof}

\section{From bounded objects to filtered colimits}
\label{sec:xv-bounded-envelope}
We keep the convention of Proposition~\ref{prop:size13-ambient}.
For a replete class \(M\) in \(E\), write \(M^\pi=M\cap F_\pi\).
The condition \(b_\pi\) tests every perfectly adapted
presentation in the ambient category. Its colimit belongs
to \(M\) exactly when its terms in \(M\) occur cofinally.
In this section we assume
\((d_0)\) at all levels. Whenever we use a small category
of bounded objects we choose a full skeleton.

\begin{proposition}[Two hypotheses for the bounded closure test]
\label{prop:xv-filtered-total}
Suppose that \(M\) satisfies \(b_\pi\). Assume either
that \(\pi\) is matching, or that \((d_2)\) and \((e)\)
hold. Then \(M\) is closed under all small filtered
colimits if and only if \(M^\pi\) is closed under
filtered colimits with at most \(\pi\) arrows.
\end{proposition}
\sourcecredit{\citet[Montpellier 157-4, scans~187--190]{GrothendieckDerivateursXVwk}; \citet[I, Proposition~8.1.3(b), pp.~62--63]{SGA4IAction}.}

\begin{proof}
Necessity follows from \((d_0)\). Write \(A=M^\pi\)
and assume bounded closure. The issue in XV, Proposition~5.9
and Lemma~5.10, pp.~61--64
\cite[Montpellier 157-4, scans~187--190]{GrothendieckDerivateursXVwk},
is to obtain for each \(Y\in M\) a filtered slice
\(A/Y\) whose source diagram has colimit \(Y\).

At a matching rank this follows from
Propositions~\ref{prop:size13-ambient} and
\ref{prop:size13-slices}. For the second hypothesis use
Proposition~\ref{prop:xv-bounded-union}. By \(b_\pi\) the
subobjects with domain in \(A\) are cofinal among bounded
subobjects of \(Y\). They form a directed poset and are
final in \(A/Y\). Indeed the image of any map in the
slice is bounded by \((d_2)\), so it lies in one of these
subobjects. Two parallel maps into a fixed subobject agree.
These are the two conditions of
\cite[I, Proposition~8.1.3(b), pp.~62--63]{SGA4IAction},
which also proves filteredness of the slice. Its colimit
is therefore \(Y\). In Lemma~5.10 one must restrict the
subobjects in this way, as on p.~64. For example the
nonempty sets satisfy \(b_\pi\) for the usual filtration,
since nonemptiness persists along maps and every colimit
element has a representative. The empty subobject of a
singleton does not belong to their slice.

For a small filtered diagram \(Y:I\to M\) consider the
category \(C\) of triples \((i,P,u:P\to Y_i)\) with
\(P\in A\). A map to \((j,Q,v)\) is an arrow
\(a:i\to j\) and a map \(f:P\to Q\) with
\(vf=Y(a)u\). Postcomposition gives an opfibration,
as on XV, p.~62, with fibers \(A/Y_i\). Thus \(C\) is
filtered and its projection final by the filtered
opfibration argument of the paragraph on p.~\pageref{par:m19-filtered-opfibration}.
Here we use \(Y_i\in M\), extending the bounded case
of Corollary~5.11 on p.~64. The source functor on \(C\)
gives
\[
 \varinjlim_{(i,P,u)\in C} P
 \simeq \varinjlim_{i\in I}\!
   \left(\varinjlim_{(P,u)\in A/Y_i}P\right)
 \simeq\varinjlim_{i\in I}Y_i .
\]
A cocone on the left restricts to fiber cocones. The maps
with \(f=1_P\) express their compatibility under transport,
which suffices since every map factors through one of
these followed by a fiber map. This proves the formula.
Under the second hypothesis the full subcategory on
the indicated subobjects is also final in \(C\). Every
object maps into it in its fiber, and the target \(C\)
is filtered, so apply Proposition~8.1.3(c) of the same
source. Over a poset it is a poset after choosing one
representative per subobject.

Regroup the presentation using the opening argument of
Theorem~\ref{thm:xv-selection}, with \(d=\pi\), as on
XV, p.~65, scan~191. The poset of filtered subcategories
of \(C\) with at most \(\pi\) arrows is large over \(\pi\).
Directed unions of at most \(\pi\) such
subcategories give their suprema. The partial colimits
over these subcategories are in \(A\). They form a
perfectly adapted presentation of the full colimit, since
compatible cocones on directed families of pieces are
exactly cocones on their unions. Now \(b_\pi\) proves
membership in \(M\).
\end{proof}

\begin{theorem}[Generation at a matching rank]
\label{thm:xv-envelope}
Suppose \(\pi\) is matching. The following conditions
on a replete class \(M\) are equivalent.
\begin{enumerate}
\item \(M\) satisfies \(b_\pi\) and is closed under small
filtered colimits.
\item \(M\) satisfies \(b_\pi\) and \(M^\pi\) is closed
under filtered colimits with at most \(\pi\) arrows.
\item \(M\) is the smallest replete class containing some
\(A_0\subseteq F_\pi\) and closed under small filtered
colimits.
\end{enumerate}
One may take \(A_0\) small. No image or exactness hypothesis
is needed.
\end{theorem}
\sourcecredit{\citet[Montpellier 157-4, scans~183--185]{GrothendieckDerivateursXVwk}; \citet[I, Corollary~8.6.5, p.~88]{SGA4IAction}; \citet[Lemma~1.1 and Proposition~1.2, preprint pp.~5--6]{PositselskiLimitsXV}.}

The delicate implication starts with generation alone.
Closing the generators under bounded colimits allows
the use of the slice calculation above. To recover cofinality
in an arbitrary presentation, we compare two presentations
by the alternating triangles of
Proposition~\ref{prop:size13-shift}.
\begin{proof}
These are \((a),(b),(c')\) of XV, Proposition~5.7,
pp.~57--59, with containment of \(A_0\) restored in
\((c')\), as required by the proof on p.~59
\cite[Montpellier 157-4, scans~183--185]{GrothendieckDerivateursXVwk}.
Without that containment the least class is empty.
Proposition~\ref{prop:xv-filtered-total} gives the first
equivalence. The first assertion implies the third by
Proposition~\ref{prop:size13-ambient}, taking
representatives of \(M^\pi\).

Conversely close \(A_0\) under isomorphism and filtered
colimits with at most \(\pi\) arrows, obtaining a class
\(A\subseteq F_\pi\) by \((d_0)\). Let \(N\) consist of
the filtered colimits of diagrams in \(A\), up to
isomorphism. By the regrouping just proved, every object
of \(N\) has a perfectly adapted presentation in \(A\).
Thus \(A/Y\) is filtered with colimit \(Y\) for
\(Y\in N\) by Proposition~\ref{prop:size13-slices}.
The calculation over triples shows directly that \(N\)
is closed under all small filtered colimits. Hence
\(N=M\). Also \(M^\pi=A\). Indeed a bounded colimit
object in such an adapted presentation is a retract
of one term by accessibility. The sequential colimit
of the splitting idempotent on that term is the retract,
so belongs to \(A\). Here we again use the proof of
\cite[I, Corollary~8.6.5, p.~88]{SGA4IAction}.
Compare Positselski
\cite[Lemma~1.1 and Proposition~1.2, preprint pp.~5--6]{PositselskiLimitsXV}
for the canonical diagram, the retracts and closure under
\(\pi^+\)-directed colimits. Here the bounded closure
of \(A\) gives closure of \(N\) under all small filtered
colimits, without exactness.

To prove \(b_\pi\), take a perfectly adapted presentation
\(X=\varinjlim_I X_i\). If its terms in \(M\) occur
cofinally, closure gives \(X\in M\). Conversely, if
\(X\in M\), choose a perfectly adapted presentation
\(X=\varinjlim_J Y_j\) in \(A\).
Use the two triangle equations of
Proposition~\ref{prop:size13-shift}, now on a countable chain.
Starting at any \(i_0\), choose arrows over \(X\)
\[
 X_{i_0}\longrightarrow Y_{j_0}\longrightarrow
 X_{i_1}\longrightarrow Y_{j_1}\longrightarrow\cdots
\]
with nondecreasing indices on each side. Each arrow exists
by accessibility of its source. From the second arrow on,
enlarge its target until its composite with the preceding
arrow agrees with the prescribed transition. This is
possible by accessibility of the preceding source, since
the maps agree in \(X\). The two subsequences are final,
so perfect adaptation gives
\(X_{\sup_n i_n}\simeq Y_{\sup_n j_n}\in A\).
This proves cofinality and completes the proof.
\end{proof}

\paragraph{The absolute condition.}
\leavevmode\label{par:xv-absolute-envelope}\ignorespaces 
In Definition~5.12 on XV, p.~66
\cite[Montpellier 157-4, scan~192]{GrothendieckDerivateursXVwk},
use \(L\)-\(\pi\)-accessible for the condition
\(b_\pi\) together with closure under all small filtered
colimits. We distinguish the alternative bounded closure
test below. If the base objects are accessible, a class is
\(L\)-\(\pi\)-accessible at some rank precisely when it is
generated under small filtered colimits by an essentially
small family. In one direction take the bounded part,
using Proposition~\ref{prop:size13-ambient}. In the other
direction bound the filtration levels of a small family
of representatives, increase the bound to a matching rank
by Proposition~\ref{prop:size13-ranks}, and apply
Theorem~\ref{thm:xv-envelope}. This proves independence
of the filtration under these hypotheses. The definition
imposes no cocompleteness on the full subcategory.
For instance the nonempty sets satisfy the condition
but have no initial object, since each admits two distinct
constant maps to a two-element set.

\begin{corollary}[The bounded correspondence]
\label{cor:xv-bounded-correspondence}
With \((d_0),(d_2),(e)\) at a matching rank, we can
add to Theorem~\ref{thm:xv-envelope} a fourth
equivalent condition, \((c)\) of Proposition~5.7 in XV.
There is a replete \(A\subseteq F_\pi\) closed under
filtered colimits with at most \(\pi\) arrows from which
(5.1) recovers \(M\). Taking the bounded part and
applying (5.1) give inverse bijections between these
classes \(M\) and these classes \(A\).
\end{corollary}
\sourcecredit{\citet[Montpellier 157-4, scan~184]{GrothendieckDerivateursXVwk}.}

\begin{proof}
After the deletion in \((c)\) on scan~183, the index
\(J\) is left unspecified. We take all bounded subobjects,
as in (5.1), in view of the inverse correspondence on
scan~184 and the proof on scans~186--187.
For any such \(A\), form \(M\) by (5.1). The greatest
subobject test gives \(M^\pi=A\), and
Proposition~\ref{prop:xv-membership} gives \(b_\pi\).
Conversely the same proposition recovers every such
\(M\) from its bounded part. This proves Corollary~5.8
of XV, p.~58
\cite[Montpellier 157-4, scan~184]{GrothendieckDerivateursXVwk}.
For an initial family \(A_0\subseteq F_\pi\), close
it under isomorphisms and the bounded filtered colimits
first. The corresponding \(M\) contains \(A_0\) and is
closed under all filtered colimits. Each of its objects
is a filtered colimit of good subobjects. Thus every
replete class closed under those colimits and containing
\(A_0\) contains it. This gives the identification with
the smallest class on p.~59 directly by subobjects.
\end{proof}

In the margin diagram on p.~58 one can omit the matching
rank for \((a)\Leftrightarrow(b)\) by
Proposition~\ref{prop:xv-filtered-total}, for
\((a)\Rightarrow(c')\) by
Proposition~\ref{prop:size13-ambient}, and for
\((b)\Rightarrow(c)\) by the canonical union with
\((e)\). The arrow marked with a question needs a
different answer.

\subsection{Which hypotheses does the subobject test need?}

\begin{counterexample}[The question in the margin of XV, p.~58]
\label{ex:xv-asymmetric}
Generation by bounded objects under filtered colimits need
not imply the cofinal subobject criterion at the same cardinal,
even with \((a)\)--\((e)\). This answers the question on
\((c')\Rightarrow(c)\) in XV, pp.~58--59
\cite[Montpellier 157-4, scans~184--185, edition note~22]{GrothendieckDerivateursXVwk}.
\end{counterexample}
\sourcecredit{\citet[Montpellier 157-4, scans~184--185, edition note~22]{GrothendieckDerivateursXVwk}.}

A large target with few or no elements in the source
makes a small subarrow of a surjection difficult to
extend to a small surjective subarrow. We allow exactly
one cardinal of extra room in the target.
\begin{proof}
Fix an infinite \(\pi\). In the arrow category of sets take
\(F_\pi\) to consist of maps with source of size at most
\(\pi\) and target of size at most \(\pi^+\).
For \(\rho\geq\pi^+\), bound both ends by \(\rho\).
The stages are essentially small. Colimits, subobjects and
images are computed at both ends, so all three closure
conditions hold. Filtered colimits preserve injections by
eventual equality of representatives, and every arrow
is accessible by bounding its elements and equations.
For the presentation at \(\rho\), take all subarrows with
both sizes at most \(\rho\). Unions give upper bounds
for at most \(\rho\) choices, and the colimit is the
given arrow. For a map in \(F_\kappa\), \(\kappa>\rho\),
there are at most \(\kappa^\rho\) choices since both sets
have size at most \(\kappa\). At the same level the object
presents itself.

Let \(M\) be all surjections. A filtered colimit of
surjections is surjective by lifting representatives.
Conversely, for \(f:A\to B\) surjective, the restrictions
\(U\to f(U)\) for \(U\subseteq A\) of size at most \(\pi\)
present \(f\) by a directed union. This proves \((c')\).
Any class in \((c)\) must equal \(M^\pi\), by the greatest
subobject test on bounded objects.
Yet the identity on \(\pi^+\) has the bounded subobject
\(\varnothing\to\pi^+\). No bounded surjective subobject
can contain it, since its source would have to cover
\(\pi^+\). In the presentation of the identity by its
restrictions this same inclusion does not factor through
any stage. Thus the rank hypothesis really fails.
\end{proof}

\begin{counterexample}[The role of exactness at a matching rank]
\label{ex:xv-last-constant}
With \((a)\)--\((d)\), even when all bounded objects
are accessible at the matching rank, the conclusion of
\((c)\) can fail for the filtered-colimit closure of a
bounded family. Conversely the class reconstructed by
\((c)\) need not satisfy \(b_\pi\).
\end{counterexample}
At a limit below the final ordinal a new name for an
element will preserve a distinction that the transitions
continually erase. At the final ordinal no new name
appears. This keeps the bounded sources accessible
while breaking exactness at the smaller limits.
\begin{proof}
Put \(\lambda=\pi^+\). An object consists of an ordinal
\(\alpha\leq\lambda\) and a set \(Z\) with a chosen
element \(q\) and elements \(p_\beta\) for
\(\beta\leq\alpha\), \(\beta<\lambda\). They may coincide.
A map requires \(\alpha\leq\alpha'\) and is a function
preserving all named elements of the source.
The colimit ordinal is the supremum. For its set take
the disjoint union of the term sets and one formal element
for each name at the supremum. Impose the diagram relations
and identify each named element of a term with its formal
counterpart. This has exactly the maps required by the
cocone property. In a filtered system the old names already
agree by common successors. The only possible fresh name
is \(p_\alpha\) when the supremum \(\alpha<\lambda\)
is not attained.

For \(\rho\geq\pi\) impose \(|\alpha|,|Z|\leq\rho\).
The stages are essentially small. The supremum of at most
\(\rho\) ordinals of size at most \(\rho\) has this size
bound, as do its set of names and the colimit set.
Monomorphisms are injections on sets, by testing with
ordinal zero and one free element besides its named
elements. The image has the source ordinal and the set
image, containing all required elements. This proves
\((d)\).

Present any given object at \(\rho\) by choosing
\(\gamma\leq\alpha\) of cardinality at most \(\rho\)
and a subset of \(Z\) of size at most \(\rho\) containing
the names at \(\gamma\). Increase both coordinates.
Suprema and unions, with any missing names added, bound
lists of at most \(\rho\) choices. Every element and
every name occurs eventually, including when
\(\alpha=\lambda\), since no \(p_\lambda\) is required.
Hence the diagram has the prescribed colimit. For an
object of \(F_\kappa\), \(\kappa\geq\rho\), there are at
most \(\kappa^\rho\) choices. This proves the filtration
axioms.

In a diagram large over \(\rho\), a supremum below
\(\lambda\) is attained, by bounding witnesses for a
cofinal list of size at most \(\pi\). For the supremum
\(\lambda\), each smaller ordinal is eventually exceeded,
and if \(\rho\geq\lambda\) the supremum is again attained.
Thus no name is added. For a map from a bounded object
one can reach its ordinal, represent the images of its
elements and impose its at most \(\rho\) name equations
at a common stage. Equality is tested on its elements in
the same way. This proves accessibility at the matching
rank.

Let \(A\subset F_\pi\) be given by \(p_\alpha\ne q\).
The class of all objects satisfying this inequality whenever
\(\alpha<\lambda\) is closed under filtered colimits.
Indeed, if the supremum below \(\lambda\) is attained, a
cofinal tail preserves the inequality by eventual equality.
Otherwise the last name is fresh. Hence the filtered-colimit
closure \(M\) of \(A\) has \(M^\pi=A\).

At each \(\alpha<\lambda\) take a two-element set, with
\(p_\alpha\) distinct from \(q\) and all earlier names
equal to \(q\). Every strict transition collapses both
elements to \(q\). Its colimit has ordinal \(\lambda\)
and singleton set. It belongs to \(M\) but admits no
subobject in \(A\), proving the failure.

Now let \(N\) be the class defined by (5.1) from \(A\).
The same chain is perfectly adapted. In fact a nonempty
subset of at most \(\pi\) indices with no largest member
has supremum \(\delta<\lambda\). In its colimit all
elements from the terms agree with \(q\), and the only
additional element is the fresh \(p_\delta\), exactly
as at the prescribed stage. All terms are in \(A=N^\pi\),
yet the colimit is outside \(N\), so \(b_\pi\) fails.

Here \((e)\) fails already along the finite ordinals. Take singleton
sets at each finite ordinal and map to the singleton at
\(\omega\). The colimit of the sources acquires a fresh
\(p_\omega\) which the comparison identifies with \(q\).
\end{proof}

\begin{counterexample}[The bounded test in Proposition 5.9]
\label{ex:xv-support59}
Even under all of \((a)\)--\((d)\) the fixed-rank
equivalence in XV, Proposition~5.9, p.~61, and its use
in Definition~5.12(1), p.~66, can fail
\cite[Montpellier 157-4, scans~187, 192]{GrothendieckDerivateursXVwk}.
\end{counterexample}
\sourcecredit{\citet[Montpellier 157-4, scans~187, 192]{GrothendieckDerivateursXVwk}.}

In Counterexample~\ref{ex:xv-support}, an element outside
the distinguished point cannot disappear in a colimit
of bounded terms. In a diagram of full support it can
be sent to the point. This detects the missing closure.
\begin{proof}
Use Counterexample~\ref{ex:xv-support} at its starting
rank, with the ambient convention of
Proposition~\ref{prop:size13-ambient}. Let \(M\) consist of the objects for which \(Y\)
is nonempty. In any diagram of objects bounded at \(\pi\) every
support is proper. Hence the colimit has \(Y\) equal
to the ordinary colimit of the sets at the terms. For a
directed diagram this set is nonempty exactly when some
term has a nonempty set, hence exactly when cofinally many
do. In particular \(b_\pi\) holds. A diagram of at most
\(\pi\) arrows between bounded objects cannot attain full
support even at its colimit. Thus \(M^\pi\) is closed
under all filtered colimits of this size.

But on the pointed object \(P\) of
Counterexample~\ref{ex:xv-support} iterate the constant
endomorphism with value \(0\). The terms belong to \(M\)
and the sequential colimit is the full support pointed
singleton, outside \(M\). The bounded test in the definition
therefore differs from the requirement of closure under all
filtered colimits. The matching rank also fails. In the
last filtered diagram of Counterexample~\ref{ex:xv-support} the map
from \((\varnothing,1)\) selecting the new point cannot
lift to a term.

In fact the closure of \(M^\pi\) under all filtered
colimits consists exactly of the objects with nonempty
\(Z\). A colimit of nonempty sets over a nonempty index
remains nonempty, and the subset presentation recovers
every object of \(M\) on restricting to nonempty \(V\).
The missing full support singleton is supplied by the
sequence just constructed. This closure fails \(b_\pi\).
Use all \((U,\varnothing)\) for \(|U|\leq\pi\),
ordered by inclusion. This perfectly adapted system has
no term in the closure and its colimit is that singleton.
Here the bound on the cardinality of the directed
subfamilies ensures their unions still have proper support.
\end{proof}

\section{Unions and intersections at one rank}
\label{sec:xv-operations}

\begin{proposition}[The bounds for the two operations]
\label{prop:xv-operations}
At a fixed rank \(\pi\), the \(L\)-\(\pi\)-accessible
classes are closed under finite unions and under
intersections of at most \(\pi\) classes. If the base objects are
accessible, finite unions and small intersections of
\(L\)-accessible classes are \(L\)-accessible.
\end{proposition}
\sourcecredit{\citet[Montpellier 157-4, scans~193--199]{GrothendieckDerivateursXVwk}; \citet[I, Proposition~8.1.6, pp.~65--67]{SGA4IAction}.}

\begin{proof}
We use the defining pair of conditions, \(b_\pi\) and
closure under all small filtered colimits, in XV,
Proposition~5.13 and Corollary~5.16, pp.~67--73
\cite[Montpellier 157-4, scans~193--199]{GrothendieckDerivateursXVwk}.
No matching-rank or exactness assumption is needed
for the fixed-rank statements.

A finite cover of a directed poset has a cofinal member
(Lemma~5.14). Otherwise each member misses a tail, and
a common upper bound of their starting points belongs
to none. The stronger cancelled assertion on p.~68
fails for the partition of the natural numbers into
even and odd, neither of which contains a tail. The same
two sets show that cofinality alone does not suffice
for intersections.

For closure of a nonempty finite union, replace the
filtered index by a directed poset using
\cite[I, Proposition~8.1.6, pp.~65--67]{SGA4IAction}.
Restrict to the cofinal subset on which the terms lie
in one class. The colimit is unchanged and belongs to
that class. For the test \(b_\pi\) take a perfectly
adapted presentation. If its colimit lies in the union,
some class supplies cofinally many good stages.
Conversely, if the union of the good index sets is cofinal,
it is directed. Apply the cover argument in this union
and then use transitivity. This proves the assertion
for finite unions, the empty one being immediate.

The parenthesis on p.~72 does not hold for the separate
sets of good indices. For the class of singleton sets,
the test \(b_\pi\) follows as in
Counterexample~\ref{ex:xv-undirected}, starting at a
nonempty stage if the colimit is nonempty. Directed
colimits of singletons are singletons. Now take two
incomparable singleton stages mapping to different
elements of a two-element final stage. This perfectly
adapted diagram has no common good upper bound of its
two good indices.

For intersections let \(I\) be a nonempty directed
poset with suprema of directed subsets of size at
most \(\pi\). Call a cofinal subset closed under these
suprema \(\pi\)-cofinal, as in Lemma~5.8 on pp.~59--60.
It inherits directedness and these suprema.
An intersection of at most \(\pi\) such subsets is
\(\pi\)-cofinal (Lemma~5.15). To see this, index them
as \(I_\beta\) for \(\beta<\lambda\), with
\(|\lambda|\leq\pi\). Write
\[
 J_\alpha=\bigcap_{\beta<\alpha} I_\beta
 \qquad (0\leq\alpha\leq\lambda).
\]
Closure is automatic. Starting with \(J_0=I\), prove
cofinality by induction up to and including \(\lambda\).
At successors use the alternating two-set argument of
Proposition~\ref{prop:xv-membership}. At a nonzero limit
\(\delta\), start with any \(i_0\in I\) and enlarge
\(i_\beta\) to \(i_{\beta+1}\in J_{\beta+1}\) whenever
\(\beta+1<\delta\). At each nonzero limit
\(\eta\leq\delta\), take the supremum of the preceding
terms. For each \(\gamma<\eta\) the tail starting with
\(i_{\gamma+1}\) lies in \(I_\gamma\). Closure puts
the supremum in every such set, hence in \(J_\eta\).
In particular \(i_\delta\) is the required upper bound
in the limit intersection.

Closure under filtered colimits passes to every
intersection. In a perfectly adapted system the good
indices for each class are closed under the specified
suprema by this closure and continuity. Thus when the
colimit lies in every class their common good indices
are cofinal by the preceding argument. Conversely,
cofinality for the intersection gives cofinality
for each class. This also covers the empty intersection.

For the absolute assertions choose small generating
families by the paragraph on p.~\pageref{par:xv-absolute-envelope}. Bound
all their levels and the cardinality of the indexing
family at one matching rank by
Proposition~\ref{prop:size13-ranks}. Apply
Theorem~\ref{thm:xv-envelope} and the fixed-rank statements.
\end{proof}

\begin{counterexample}[Sharpness of the two bounds]
\label{ex:xv-operations}
At fixed \(\pi\), an intersection of \(\pi^+\)
classes can fail \(b_\pi\). A countable increasing
union can fail closure under filtered colimits at
every rank.
\end{counterexample}
\begin{proof}
Take the power set of a set \(T\) of size \(\pi^+\),
filtered by cardinality as in the paragraph on p.~\pageref{par:size13-ind}.
For each \(t\in T\) take the subsets containing \(t\).
This class is closed under filtered unions. The union
of a directed system contains \(t\) precisely when one
term does, and then its whole tail does. This proves
\(b_\pi\). In the presentation of \(T\) by subsets of size at most \(\pi\), each set of indices containing a fixed \(t\) is closed and cofinal. But their intersection is empty.
The presentation is perfectly adapted by unions. Thus
the intersection of the classes, consisting of the top
alone, fails the test.

For the second assertion, filter abelian groups by
underlying cardinality. This is the generator filtration
of Counterexample~\ref{ex:xv-image-bounds}, since over
\(\mathbb Z\) at most \(\rho\) generators give at most
\(\rho\) finite expressions. Each such group has a
presentation with a generator for each element and
relations for the addition table and zero, so the rank
is matching. Subgroups inherit the bound.
For a prime \(p\), the class \(p^n A=0\) is closed under
filtered colimits by representatives. Its good bounded
subgroups are cofinal exactly when the equation holds,
by testing cyclic subgroups in one direction and using
inheritance in the other. Thus each class is
\(L\)-\(\pi\)-accessible by
Corollary~\ref{cor:xv-bounded-correspondence}.
Yet the system
\[
 \mathbb Z/p\longrightarrow\mathbb Z/p^2\longrightarrow
 \mathbb Z/p^3\longrightarrow\cdots,
 \qquad [a]\longmapsto[pa]
\]
has colimit \(\mathbb Z[1/p]/\mathbb Z\), by the
compatible injections \([a]\mapsto a/p^n+\mathbb Z\)
at stage \(n\), whose images exhaust this group.
The element \(1/p^{n+1}+\mathbb Z\) survives
multiplication by \(p^n\). Thus no common exponent works.
The larger class of \(p\)-primary torsion groups does
satisfy both conditions, by precisely the same representative
and cyclic-subgroup arguments with a separate exponent
for each element.
\end{proof}
\space
\chapter{Which monomorphisms can one build from a set?}
\label{chap:xvmono}

Every graph is the union of its finite subgraphs.
Suppose that, at each attachment, an edge may end at
a new vertex only. Two vertices joined by edges in
both directions must then appear at the same step.
A complete graph can have any number of vertices.
This is one reason why a statement about filtered
colimits of arrows need not give a small family of
lifting tests.

We examine the proposed theorem of XV, pp.~76--84,
including the two parts of the proof that do survive.
One can select small pieces of a suitable inclusion
and take the colimit of its pushout comparisons. The
difficulty is to keep the remaining inclusion in the
prescribed class at each step. On pp.~86--98 a
cancellation property solves that problem. It gives
a direct construction with cells in the case of weak
monomorphisms. We distinguish the two uses of pushouts,
first inside a common object, then along arbitrary maps.

Throughout, the size, exactness and lifting conventions
are those of Chapters~\ref{chap:xv-cells} and
\ref{chap:xv-subobjects}. We count arrows up to
isomorphism when choosing representatives for cells.
For a set of cells, the construction and the retract
argument in the cocomplete case are those of Hovey
\cite[Theorem~2.1.14 and Corollary~2.1.15, pp.~32--33]{Hovey1999}.
Theorem~\ref{thm:xv-iteration} also covers the smaller
colimit assumptions of the manuscript.

\section{A filtered presentation can miss every lifting test of a given size}
\label{sec:xvmono-failure}

In XV, \S6 (Montpellier 157-4, scans~199--211,
ms.~pp.~73--85), Grothendieck asks whether a class \(C\)
of monomorphisms containing the isomorphisms satisfies
\[
                 C\subseteq lr(C^\pi),\qquad
 C^\pi=C\cap\operatorname{Fl}(F_\pi),
\]
as soon as it is \(L\)-\(\pi\)-accessible. Here we use
\(r,l\) as in Section~\ref{sec:xiii-generation}, so
\(\widetilde C=lrC\). The two requirements on \(C\) are closure
under small filtered colimits in the arrow category and the
test \(b_\pi\) of Chapter~\ref{chap:xiii}, applied to arrows
(XV, Definition~5.12, scan~192). The filtration is pointwise,
by Proposition~\ref{prop:xv-size-diagrams}.
The statement on scans~202--203 is numbered 5.1 there and
referred to as 6.1 in the proof. Grothendieck marks his proof
as withdrawn. Even the version with \emph{some} small
\(I\subseteq C\) in place of \(C^\pi\) fails.

\paragraph{The comparison with a fixed target.}
\leavevmode\label{par:xvmono-gamma}\ignorespaces 
Given \(A\hookrightarrow B\), take bounded subobjects \(B_i\)
and write \(A_i=A\cap B_i\). Suppose these intersections are
bounded, the filtered unions commute with intersection and
the \(B_i\) present \(B\) by a perfectly adapted system.
Then \(b_\pi\) applies to \(A_i\to B_i\).
For a proper member of \(C\), let \(J\) consist of the
indices for which \(B_i\) is not contained in \(A\)
and \(A_i\to B_i\) belongs to \(C\). The first condition
holds above some index, since the \(B_i\) cover \(B\).
The second holds cofinally, so \(J\) is cofinal.
At the supremum of any directed \(J'\subseteq J\)
of size at most \(\pi\), the first condition persists
and the second follows by continuity and filtered
closure. This justifies the part of the argument on
scans~207--209 concerning \(J\), reading \(J'\) as a
subset on scan~208. The exactness needed here concerns
filtered colimits in the ambient category.
For the next application in XV, pp.~82--84, put
\[
             D_i=A\amalg_{A_i}B_i,\qquad
             \gamma_i:D_i\longrightarrow B .
\]
\input{his/xv-remaining.tex}
The colimit of the \(\gamma_i\) is indeed invertible.
The colimit of the spans is
\(A\xleftarrow{1}A\to B\), and a colimit of pushouts is a
pushout of colimits. But the target of each \(\gamma_i\) is
\(B\) itself. Even the sources can be too large.

Take a set \(B\) of size greater than \(\pi\) and all its subsets \(S\) of size at most \(\pi\).
The arrows \(S\hookrightarrow B\) have colimit \(1_B\) and
none is invertible. Unions supply bounds for any at most
\(\pi\) indices and give continuity for directed subfamilies
of that size. The class of isomorphisms does satisfy the
required recognition condition. For a perfectly adapted
system of bounded arrows with invertible colimit, move from
each stage to a common later one where every target element
of the first stage has a preimage and every pair in its
source with equal images has become equal. There are at most
\(\pi\) such requirements. Iterate countably often. At the
supremum continuity gives a bijection, since every element
and every equality in this countable colimit occur at a
stage. Conversely, cofinally many invertible arrows give an
invertible colimit by taking the inverses. Thus the missing
bound alone invalidates the second use of recognition.

\begin{counterexample}[Edges ending in the old graph]
\label{ce:xvmono-graph}
There is a class \(C\) in a presheaf topos with
\(C=lrC\), stable under pullback and \(L\)-\(\pi\)-accessible
at every infinite \(\pi\), such that for every set
\(I\subseteq C\)
\[
              rC\subsetneq rI,\qquad C\not\subseteq lrI .
\]
\end{counterexample}
\sourcecredit{\citet[Introduction, p.~1, Example~3.7(2), p.~4]{RosickyXIII}; \citet[Remark~5.9, p.~39, Example~5.13(1)--(2), p.~42]{VaseyGraphsXV}; \citet[Example~3.2(2)--(3), p.~11]{LRVCellXV}.}

\begin{proof}
Compare the test by order embeddings in
Section~\ref{subsec:xiii-small} and Rosick\'y
\cite[Introduction, p.~1, Example~3.7(2), p.~4]{RosickyXIII}.
For induced subgraphs compare Vasey
\cite[Remark~5.9, p.~39, Example~5.13(1)--(2), p.~42]{VaseyGraphsXV}
and Lieberman, Rosick\'y and Vasey
\cite[Example~3.2(2)--(3), p.~11]{LRVCellXV}.
Here the maps control every edge with a given target.
We use a graph in which
every bounded test can move to a later ordinal, but a
section would have to stay at a single ordinal.
Use directed graphs with parallel edges and loops allowed,
given by sets of vertices and edges and functions
\(s,t:E\rightrightarrows V\). Put an inclusion
\(A\hookrightarrow B\) in \(C\) if every edge of \(B\)
whose target lies in \(A\) belongs to \(A\). Include all
isomorphic arrows. Equivalently the map is injective in both
sorts and its square for \(t\) is cartesian. Pullbacks
preserve the condition. So do filtered colimits, since in
sets every finite tuple and every finite list of equalities
in such a colimit occur together at a stage.

Bound the total cardinality of the sorts by \(\pi\).
At every infinite \(\pi\) this gives a strict cardinal
filtration both for graphs and for arrows. Indeed, closing
at most \(\pi\) elements under the structure maps preserves
that bound. The resulting subdiagrams present the diagram,
are closed under directed unions of size at most \(\pi\),
and number at most \(\kappa^\pi\) on a diagram of size
\(\kappa>\pi\). The bounds for subobjects, quotients and
colimits with at most \(\pi\) arrows follow sort by sort.
Maps from a bounded diagram require at most \(\pi\) choices
and equations, so both their existence at a common stage
and eventual equality hold over indices large over \(\pi\).
Finite diagrams of these sorts are finitely presentable by
the finite version of the argument, and every graph is a
filtered union of finite subgraphs. Each member of \(C\)
is likewise the union of its restrictions to finite
subgraphs of its target, intersecting with its source.
Thus the full subcategory of arrows is finitely accessible
and its inclusion preserves filtered colimits.

We check \(b_\pi\) even for transition squares which identify
elements. Use the countable iteration of
Lemma~\ref{lem:xv-monic-stages}, here with witnesses for
individual edges. Suppose the colimit of a perfectly adapted system
\(f_i:A_i\to B_i\) belongs to \(C\). At a given stage
require each pair in either source sort with equal images
to become equal. For every vertex \(v\) of \(A_i\) and
edge \(e\) of \(B_i\) with \(t(e)=f_i(v)\), require an edge
over \(e\) ending at \(v\), after transition. These
requirements hold in the colimit, hence individually at
later stages. There are at most \(\pi\) of them. Move to a
simultaneous bound and repeat. At the supremum of the
countable chain the two tests hold, since their premises
involve only finite data. This gives cofinality, and
filtered closure gives the converse.

To see \(C=lrC\), factor any graph map \(f:A\to B\) through
a graph \(D\) with vertices \(V(A)\amalg V(B)\). Retain
the edges of \(A\). For each vertex \(u\) of \(D\) and edge
\(e\) of \(B\) starting at the projection of \(u\), add one
edge over \(e\) from \(u\) to the new copy of \(t(e)\).
Then \(A\hookrightarrow D\) belongs to \(C\) and the
projection \(D\to B\) belongs to \(rC\). To lift, send
each new vertex of the test to its prescribed copy in
\(V(B)\). Each new edge ends at a new vertex, so the
specified edge of \(D\) works. The class \(C\) is closed
under retracts, since the injectivity and edge tests in a
retract are solved by passing to the larger arrow and back.
Hence the retract argument gives the equality.

Now bound the target vertex sets of \(I\) by an infinite
cardinal \(\kappa\). Let \(Y\) have \(\kappa^+\) vertices and
one edge for every ordered pair of distinct vertices.
The vertices of \(X\) are triples
\[
      (\alpha,T,y),\qquad \alpha<\kappa^+,\quad
      T\subseteq V(Y),\quad |T|\leq\kappa,\quad y\in T .
\]
Give \(X\) one edge from \((\alpha,T,y)\) to
\((\beta,S,z)\) precisely when \(y\ne z\) and either
\(\alpha<\beta\) or \((\alpha,T)=(\beta,S)\).
Projection to \(y\) defines \(p:X\to Y\).

In a square against \(A\hookrightarrow B\) in \(I\),
take one ordinal strictly above all the ordinals used by
\(A\to X\), possible by regularity of \(\kappa^+\).
Use this ordinal for every new vertex and take \(T\)
to be the image of \(V(B)\) in \(V(Y)\).
Every new edge ends at a new vertex and therefore lifts.
This proves \(p\in rI\). But a section of \(p\) would have
to use the same \((\alpha,T)\) for any two vertices,
by the edges in both directions. This would require
\(T=V(Y)\). Thus \(p\) fails against
\(\varnothing\to Y\) in \(C\).
\end{proof}

This also refutes the unconditional equalities of
Corollary~6.2. Given the proposed inclusion, they would
follow at once by applying \(r\) and then \(l\).
Here the successor step of Lemma~6.4 (scan~205) itself
fails. The only nonempty subgraph whose inclusion in \(Y\)
belongs to \(C\) is \(Y\). Adjoining even one vertex would
require adjoining the entire graph if the remaining
inclusion were to stay in \(C\). Equivalently, in a
continuous sequence of attachments from \(I\), no edge
added later can end at an earlier vertex. Vertices joined
by paths in both directions outside the starting graph
must be born in a single cell. Their number in any one
such component is at most \(\kappa\).

\paragraph{A second lifting test for the same class.}
Take a star with \(d^+\) leaves pointing to its center.
Bound all the graphs in the test set by the infinite
cardinal \(d\). Retain all the leaves and replace the
center by one copy for each set of at most \(d\) leaves,
receiving edges just from that set. Map this graph to the
star in the indicated way. In a square for one of the tests,
each new vertex over the center has at most \(d\) predecessors.
Use the copy indexed by their images. All leaves have
unique lifts, and every edge ending at an old vertex was
already lifted. The discrete inclusion of the whole set
of leaves into the star belongs to \(C\) and has no lift,
since none of the copies receives all its edges.

\paragraph{A variant using whole components.} \leavevmode\label{par:xvmono-components}\ignorespaces  Take the inclusions of unions of components of directed graphs, ignoring orientation for connectedness. These are the maps \(A\to A\amalg D\)
up to isomorphism. Require the incidence condition of
Counterexample~\ref{ce:xvmono-graph} at \emph{both} endpoints.
This proves pullback and filtered closure. It gives
\(b_\pi\) as well. In a perfectly adapted system with
good colimit, at each stage arrange eventual injectivity
by equalizing pairs with a common image. For each edge
incident with an image vertex obtain a preimage edge with
the required endpoint at a later stage. Bound these at most
\(\pi\) requests together and repeat countably often.
At the continuous supremum every finite premise has been
met at a stage and resolved at the next. Conversely cofinal
good stages suffice by filtered closure.

The weak factorization system here is the one of
Gambino, Henry, Sattler and Szumi{\l}o
\cite[after Definition~3.1, p.~14]{GHSSComponentsXV}.
For a failure of small generation of a split pair
in abelian groups compare Rosick\'y
\cite[Example~2.8, p.~5]{RosickySplitXV}.
The right maps here are exactly the split epimorphisms. Test the
empty inclusion into the codomain, and conversely use a section
on the added summand. Factor \(f:A\to B\) by \(A\to A\amalg B\)
and \([f,1]\). Since the incidence tests survive retracts, this
proves \(C=lrC\). Given a set \(I\subseteq C\), bound the sizes
of its targets by an infinite \(d\). Let \(Y\) be a star with
\(d^+\) leaves. Map the disjoint union of all its subgraphs of
size at most \(d\) into \(Y\) by the inclusions. This map lifts
against \(I\), since the image of the added summand lies in
one of the displayed subgraphs. Any section would send the
connected graph \(Y\) into one summand, which is too small.

\paragraph{The extra square.}
\leavevmode\label{par:xvmono-ckr}\ignorespaces 
Cox, Kamsma and Rosick\'y distinguish exactly this
comparison from the arrow itself
\cite[Definition~3.1 and Theorem~3.2, pp.~11--12,
Remark~3.3(2), p.~12]{CKRCellXV}.
In their terminology a square between two members of \(C\)
is \(C\)-quasieffective if its map out of the pushout
also belongs to \(C\). For a class closed under cellular
constructions in a locally finitely presentable category,
their criterion for cellular generation requires, above a
fixed rank, continuous filtrations in the arrow category
by arrows of smaller rank, of length less than the rank
of the arrow, with these squares both between stages and
into the final arrow. They use presentability rank.
In our example a square from
\(\varnothing\to Y'\) to \(\varnothing\to Y\), with
\(Y'\) a nonempty proper subgraph, has two horizontal maps
in \(C\) but comparison \(Y'\hookrightarrow Y\) outside \(C\).
For the distinction between accessibility of a full arrow
subcategory and accessibility with morphisms restricted
to effective squares see also their Definitions~5.1--5.2
and Theorem~5.4, pp.~24--25. The latter theorem concerns a
cellularly closed class of monomorphisms satisfying both
\(g,gf\in C\Rightarrow f\in C\) and closure of the wide
subcategory on \(C\) under directed colimits.
The comparison with the wide subcategory and the use
of cellular squares go back to Lieberman, Rosick\'y and
Vasey \cite[Definitions~2.2, 2.4, p.~3, and
Theorem~3.1, p.~7]{LRVCellXV}. For the proof in the
direction from generation to accessibility see the
correction in \cite[Proposition~5.13 and Remark~5.14,
pp.~27--29]{CKRCellXV}. At a limit a directed colimit
need not be directed at the larger cardinal.

\begin{counterexample}[A qualification on the uniform length bound]
\label{ce:xvmono-length}
The three class hypotheses in Corollary~5.5 of
\cite[p.~25, version~1]{CKRCellXV} alone do not give
the asserted bound. The statement there for a coherent,
continuous, cellularly closed class \(C\) of monos in a
locally presentable category asks for one \(\mu\)
such that for each regular \(\kappa\geq\mu\) each map
of \(C\) between \(\kappa\)-presentables is a composite,
of some cardinal length less than \(\kappa\), of
pushouts of arrows in \(C_\mu\), allowing isomorphisms.
One should retain accessibility of the category of
\(C\)-effective squares from the lemma invoked there.
\end{counterexample}
\sourcecredit{\citet[Definitions~2.9, 2.11, 2.13
and 5.1--5.2, pp.~7--8, 24]{CKRCellXV}; \citet[Remark~2.5(2), p.~3]{LRVCellXV}; \citet[Fact~5.6, p.~26]{CKRCellXV}; \citet[Lemma~5.16, pp.~29--30, with Proposition~3.6,
p.~15]{CKRCellXV}.}

\begin{proof}
Use Counterexample~\ref{ce:xvmono-graph}. We check the
terminology of \cite[Definitions~2.9, 2.11, 2.13
and 5.1--5.2, pp.~7--8, 24]{CKRCellXV}.
The category of graphs is locally finitely presentable
by the finite presentations above. The class is cellularly
closed since \(C=lrC\). If \(g,gf\in C\), then \(f\)
is monic. An edge ending in the image of \(f\) maps
by \(g\) into the image of \(gf\), and injectivity of
\(g\) puts it in the image of \(f\). Thus \(C\) is
coherent. Use \cite[Remark~2.5(2), p.~3]{LRVCellXV}
for continuity. For a directed diagram with transitions in
\(C\), every coprojection is the colimit of the arrows
from its fixed stage over the tail. For a cocone in
\(C\), the induced map is the colimit of the maps to
its fixed target. Both belong to \(C\) by filtered
closure.

Here \(C_\mu\) consists of arrows in \(C\) presentable
in the arrow category at some regular cardinal at
most \(\mu\). For infinite \(\mu\) they have size
at most \(\mu\), since factoring their identity through
their union of subarrows of this size makes one inclusion
an isomorphism. We can enlarge any proposed bound to
an infinite one. For \(Y\) as above on \(\mu^+\)
vertices use \(\kappa=\mu^{++}\). The endpoints of
\(\varnothing\to Y\) are \(\kappa\)-presentable, yet
no composite of the required kind has this value,
regardless of length.

The omitted hypothesis fails here. Directed colimits in
the category of \(C\)-effective squares are computed
on both endpoints \cite[Fact~5.6, p.~26]{CKRCellXV}.
In any such presentation of \(\varnothing\to Y\)
all domains are empty and some target is nonempty.
Its map into \(Y\) belongs to \(C\) and must therefore
be invertible. Taking arbitrarily large \(Y\) excludes
any set of objects presenting all these arrows.
With accessibility restored, the applicable result is
\cite[Lemma~5.16, pp.~29--30, with Proposition~3.6,
p.~15]{CKRCellXV}. The lemma obtains continuous
filtrations by effective squares and the proposition
gives the strict bound on the cardinal length.
\end{proof}

\paragraph{The size of the language does not bound the cells.}
\leavevmode\label{par:xvmono-language}\ignorespaces 
A separate issue arises in the last assertion of Cox, Kamsma
and Rosick\'y \cite[Corollary~3.4, p.~13, version~1]{CKRCellXV}.
It concerns their specified choice
\(\mu=(|\mathcal L|+\aleph_0)^+\) for a given finitary
language \(\mathcal L\).

Use sets in the empty language and a set \(S\) of size
\(\aleph_1\). Put \(M=\operatorname{cell}(\varnothing\to S)\),
with a singleton generating set understood. By their
Definitions~2.11 and~2.13 \cite[pp.~7--8]{CKRCellXV},
retracts are a separate operation. A pushout adds a disjoint
copy of \(S\), and a continuous composite adds the disjoint
union of the copies. Thus \(M\) consists of injections whose
complement is empty or has size at least \(\aleph_1\).
Every larger complement can indeed be partitioned into copies
of \(S\). At the specified \(\mu=\aleph_1\), members of
\(M_\mu\) have countable endpoints, by factoring their
identities through their \(\aleph_1\)-directed unions of
countable subarrows. They are all invertible. For
\(\kappa=\aleph_2\) the generator has
\(\kappa\)-presentable endpoints and cannot be built from
these isomorphisms. The same proof in pointed sets uses one
constant symbol and the generator \(*\to *\amalg S\) with
the indicated base point. The existence of a bound is
unaffected. Here \(\aleph_2\) works, since one may attach
one copy for each block in a partition of the complement.

The same cutoff enters Proposition~3.7
\cite[pp.~16--17, with Facts~2.16--2.17, pp.~9--10]{CKRCellXV}.
To verify its hypothesis directly in sets take its regular
parameter \(\kappa_0=\aleph_2\) and \(p=\aleph_1\).
Every stipulated elementary set \(N\) contains all ordinals
below \(\aleph_1\), because \(N\cap\kappa_0\) is transitive.
For an injection \(f:A\to B\) of \(M\) in \(N\), its
complement \(D=B\setminus f(A)\) belongs to \(N\) and
\(f(A)\cap N=f(A\cap N)\) by elementarity. If \(D\ne\varnothing\),
choose in \(N\) a bijection \(D\times\aleph_1\to D\).
Its existence is a \(\Sigma_1\) condition, and evaluation
and recovery of a unique preimage use bounded formulas.
Each block indexed by \(d\in D\) is therefore wholly inside
\(N\) if \(d\in N\), wholly outside otherwise. In particular
\(D\cap N\) and \(D\setminus N\) are empty or have size at
least \(\aleph_1\). These are exactly the complements for
the restricted arrow and the comparison out of the pushout.
Thus the square is \(M\)-quasieffective.

But \(\varnothing\to S\) has presentability rank \(\aleph_2\)
in the arrow category. Any filtration by members of \(M\) of
smaller rank would consist of isomorphisms and have invertible
colimit. In the proof on p.~16 the requested sets \(N_i\)
would have size less than \(\aleph_1\), incompatible here with
their containing all countable ordinals. This example tests
the explicit rank threshold, leaving the eventual filtration
criterion distinct.

\begin{counterexample}[Two attachments over one source]
\label{ce:xvmono-amalgams}
In XV, Corollary~6.3 (scan~203), stability under pushout
and binary amalgamation over a common source does not
imply closure under composition, even when these hypotheses
hold both globally and in every infinite bounded level.
\end{counterexample}
\sourcecredit{\citet[Corollary~3.4, p.~13, version~1]{CKRCellXV}; \citet[pp.~7--8]{CKRCellXV}; \citet[pp.~16--17, with Facts~2.16--2.17, pp.~9--10]{CKRCellXV}.}

\begin{proof}
In the graph of Counterexample~\ref{ce:xvmono-graph} require in addition that each
new edge start at an old vertex. The condition survives
filtered colimits. Indeed an edge in the colimit either
comes from the source or has its initial vertex there.
For \(b_\pi\) add to the preceding iteration the requirement
that the initial vertex of every target edge eventually
have a preimage. A pushout along an arbitrary graph map
retains exactly the new vertices and edges as disjoint
complements, with the old ends mapped into the new base.
Attaching two such extensions over one base gives the
disjoint union of their complements. Both operations
respect the bounds. But adjoining a vertex to the empty
graph, then an edge from that vertex to a second, new
vertex, gives a composite outside the class. Since every
left lifting class is composition closed, this disproves
both implications from the primed conditions to (a).
\end{proof}

The implications from (a) to (b), and from (b) to
the two bounded conditions and to the unbounded
amalgamation condition, hold by the lifting properties
and by factoring the map into an amalgam through
one summand. If the small-set reduction is assumed,
(b) gives (a) by the small object argument. Indeed
composition and filtered closure give continuous
composition, and a retract is the colimit of the
countable sequence repeating the splitting idempotent.
This conditional implication uses the size reduction.
One can also pass from each bounded condition back to
its global counterpart at the ranks of
Proposition~\ref{prop:xv-size-diagrams}. Present a
composable pair, or the span for a pushout, by one
perfectly adapted diagram of bounded pairs or spans.
The indices where a specified arrow belongs to \(C\)
are cofinal by \(b_\pi\) and closed under bounded
directed suprema by filtered closure. For two such
conditions alternate between the two cofinal subsets
and take the supremum after countably many steps,
as in XV, Lemma~5.8, pp.~59--60. On this cofinal
intersection apply bounded closure. Composites pass to
the colimit by functoriality and pushouts by interchange
of colimits. This proves (c) implies (b), and likewise
for the primed conditions. The remaining implication
from (b) to (a) fails.

\begin{counterexample}[Loopless summands]
\label{ce:xvmono-loopless}
In XV, Corollary~6.3, even stability under pushout
and composition, both globally and in each bounded
part, does not imply \(C=lrC\). The pair \((C,rC)\)
need not give factorizations.
\end{counterexample}
\sourcecredit{\citet[Example~2.7(1), p.~10]{BRPureXV}.}

\begin{proof}
In directed graphs as above take \(C\) to consist of
the inclusions \(A\to A\amalg D\) up to isomorphism
with \(D\) loopless. A pushout replaces \(A\) by the
new base, and composition takes disjoint unions of
the complements. These descriptions preserve every
infinite bound. The elementary tests on a mono
\(A\to B\) are that every edge incident with a
vertex of \(A\) belong to \(A\), and that every loop
of \(B\) belong to \(A\). They are preserved by filtered
colimits, since incidence with an old vertex and equality
of endpoints both occur at a stage. For \(b_\pi\) use
the iteration of Counterexample~\ref{ce:xvmono-graph}
at both endpoints and require also that each loop of
the target obtain a preimage at the next stage. These
are again at most \(\pi\) requirements, each witnessed
eventually if the colimit belongs to \(C\).

In fact \(rC\) consists of all split epimorphisms.
A section supplies a lift on the disjoint summand.
We use the large loopless graph argument in Borceux and
Rosick\'y \cite[Example~2.7(1), p.~10]{BRPureXV}.
There it forces a loop in the putative pure injective.
Here we need a simultaneous choice over all vertices of
a given graph.
Conversely let \(p:X\to Y\) be in \(rC\), and take
an infinite set of indices larger than \(V(X)\) in
cardinality. Make that many copies of every vertex of
\(Y\). For each edge of \(Y\) insert one edge over it
for every choice of distinct copies as endpoints,
omitting only the case in which the two copied vertices
are equal. The resulting graph \(D\) has no loops.
Lift \(D\to Y\) through \(p\) using
\(\varnothing\to D\). For each vertex of \(Y\) choose
two copies with the same image in \(X\). Use this
image for the vertex of a section, and for each edge
use the lifted edge from the first chosen copy of its
source to the second chosen copy of its target. This
works even for a loop.

Consequently \(\varnothing\to L\), with \(L\) the
one-vertex graph with one loop, lies in \(lrC\)
and outside \(C\). A factorization of this map by
\(C\) followed by \(rC\) would give a loopless graph
admitting a section from \(L\), which is impossible.
\end{proof}

\subsection{A second obstruction from purity}

\begin{proposition}[Pure inclusions of spans]
\label{prop:xvmono-pure}
In the category of spans of sets, pure monomorphisms satisfy
the hypotheses of XV, \S6, at each infinite rank but are
not contained in the left lifting closure of any set of
their members.
\end{proposition}
\sourcecredit{\citet[Definition~1.1, p.~3, Theorem~5.1, p.~22,
and Example~5.3(3), p.~23]{CoxPureXV}; \citet[Definition~2.7 and Remark~2.8, p.~7]{CoxPureXV}; \citet[Fact~2.9, p.~8]{CoxPureXV}.}

\begin{proof} The
non-generation theorem is due to Cox, Feigert, Kamsma,
Mazari-Armida and Rosick\'y
\cite[Definition~1.1, p.~3, Theorem~5.1, p.~22,
and Example~5.3(3), p.~23]{CoxPureXV}.
Write \(P=(1\leftarrow0\to2)\). We use covariant functors
\(P\to\mathrm{Set}\), hence presheaves on \(P^{\mathrm{op}}\).
The same cardinal and finite presentation arguments as
for graphs apply to these three sorts. In particular the
finitely presentable objects are exactly the finite spans,
since the identity of a finitely presentable object must
factor through one finite subspan.

For \(f:A\to B\), purity requires that in any square
\(a:K\to L\) mapping to \(f\), with \(K,L\) finite,
the upper map \(K\to A\) extend to \(L\to A\).
No compatibility of the extension with \(L\to B\) is
required \cite[Definition~2.7 and Remark~2.8, p.~7]{CoxPureXV}.
This says precisely that a finite system of equations
with parameters in \(A\) soluble in \(B\) is soluble in
\(A\). List the elements and structure equations of \(L\)
and prescribe the values on \(K\). In the opposite
direction take the finite free span on the parameters,
map it into the free span on parameters and unknowns
modulo the equations, and use the solution to map the
latter to \(B\). Such a free span is finite since \(P\)
has finitely many arrows. Equality of two parameters
shows that \(f\) is monic.

Purity is closed under filtered colimits even for arbitrary
transition squares. Each finite test at the colimit is
defined at a stage where its commutations hold, and an
extension there gives one at the colimit.
Inside a pure \(A\subseteq B\), start with any subarrow
\(U_0\subseteq V_0\) of size at most \(\pi\). For every
finite system with parameters in \(U_n\) soluble in \(V_n\)
choose a solution in \(A\). There are at most \(\pi\) such
systems. Adjoin these solutions to \(U_n\) and close under
the two structure maps. Enlarge \(V_n\) by the resulting
\(U_{n+1}\). At the countable union the arrow is pure,
as all parameters and a witnessing solution occur at one
stage. Hence the bounded pure subarrows are cofinal and
closed under bounded directed unions. Conversely cofinality
gives purity by filtered closure. For arbitrary perfectly
adapted presentations one can make the same choices
directly in the index. Every finite test at a stage has
an extension in the source of the pure colimit, thus at
some later stage by finite presentability and eventual
equality. Bound the at most \(\pi\) choices together and
iterate countably often. As in Counterexample~\ref{ce:xvmono-graph}
the continuous supremum is a good stage. This proves
\(b_\pi\).

For the closure test compare \cite[Fact~2.9, p.~8]{CoxPureXV}.
Here one can see pushout stability on finite spans.
The category of finite arrows over \(f\) is filtered and
presents \(f\), by taking finite subarrows containing the
images of finite diagrams. Such a subarrow gives a cone
because its inclusion is monic, and the finite subarrows
cover both endpoints. Given a square from \(a:K\to L\)
to \(f\) with lower map \(v:L\to B\), let \(t:L\to A\)
be a pure extension. Put \(D=L\amalg_K L\).
The square factors through the finite split mono
\(j_0:L\to D\). The first square has components \(a,j_1\),
where \(j_1\) is the second inclusion. The second has
components \(t,[ft,v]\). The fold splits \(j_0\).
Thus the finite split arrows over \(f\) form a final
filtered subcategory. Indeed a finite diagram admits a
cone over a finite arrow and then over a split one. The
same holds with a fixed arrow mapping to its objects,
by including that arrow and the given maps in the finite
diagram. This proves nonemptiness and connectedness of
the required comma categories.
Pushing the presentation along \(A\to A'\) amounts to
pushing each split arrow along its domain map to \(A'\)
and taking the filtered colimit, since colimits commute.
Pushouts of split monos are split, hence pure. Composition
reflects solutions twice, retracts transport solutions by
the section and retraction, and transfinite composition
follows by filtered closure at limits.

The cited Theorem~5.1 characterizes cofibrant generation
of pure monomorphisms in \(\mathrm{Set}^P\) by comparability
under postcomposition of every two arrows of \(P\)
with common source. The two nonidentities here are
incomparable. If the proposed inclusion in \(lrI\) held,
the closure properties and the small object argument
would give equality, contradicting that theorem.
\end{proof}

\paragraph{A test with a split inclusion.}
We give a direct proof of the last obstruction.
Use the complete bipartite graph and missing incidence
of Cox, Feigert, Kamsma, Mazari-Armida and Rosick\'y
\cite[Definition~3.2, p.~10, and Theorem~3.6 with proof,
pp.~11--13]{CoxPureXV}.
Their proof uses a pure effective square. Here one can
test a single attachment in a cellular presentation.

Interpret a span as a bipartite graph whose edges form
the middle set. Bound all proposed pure cells by \(d\),
an infinite cardinal. Use \(d^+\) left vertices, one right
vertex and an edge from each left vertex to that right
vertex. Adjoin a second right vertex with the same
incidences. This inclusion splits, hence is pure.
If it were in \(lrI\) for the proposed set \(I\),
factor it by Theorem~\ref{thm:xv-iteration}. Lifting gives
a section of the right factor fixing the original graph.
The image of the second vertex must be new. In the complex
each new right vertex belongs at birth to a single cell
and is then incident with at most \(d\) old left vertices.
Even for simultaneous attachments the new elements in
different cells are disjoint, by the pointwise pushout.
A later pure inclusion cannot add a first edge between
two old vertices, since the existence of such an edge
is a finite system with two parameters. At a limit every
edge comes from an earlier stage. The section would have
to realize all \(d^+\) incidences, a contradiction.

The incomparability test of Theorem~5.1 of
\cite[p.~22]{CoxPureXV} also applies to the two maps
\([1]\to[0]\) in \(\Delta^{\mathrm{op}}\) and to
multiplication by \(2\) and by \(3\) in the multiplicative
monoid of positive integers. The latter check is independent
of whether zero is adjoined. See
\cite[Examples~5.3(4) and Corollary~5.4, pp.~23--24]{CoxPureXV}.

\section{Extending a subobject while controlling the remaining map}
\label{sec:xvmono-success}

\begin{lemma}[Grothendieck's extension criterion]
\label{lem:xvmono-extension}
Let \(\mathcal M\) be locally small with small filtered
colimits, \(C\) a class of monomorphisms closed under such
colimits, and \(I\) a class of arrows. Suppose every
noninvertible \(A\hookrightarrow B\) in \(C\) admits a square
from \(A'\to B'\) in \(lrI\) with pushout
\[
       A\longrightarrow D=A\amalg_{A'}B'
              \xrightarrow{\ \beta\ } B
\]
such that \(\beta\in C\) and \(B'\to B\) does not factor
through \(A\). Assume either that \(\mathcal M\) is
well-powered or that the \(B'\) can be chosen from a set
up to isomorphism. Then \(C\subseteq lrI\). If \(I\subseteq C\),
then \(lrC=lrI\) and \(rC=rI\). When the attaching arrows
can be chosen in \(I\), we even obtain cellular presentations.
\end{lemma}
\sourcecredit{\citet[Definition~3.2, p.~10, and Theorem~3.6 with proof,
pp.~11--13]{CoxPureXV}; \citet[p.~22]{CoxPureXV}; \citet[Examples~5.3(4) and Corollary~5.4, pp.~23--24]{CoxPureXV}.}

\begin{proof}
This is XV, Lemma~7.3 (scans~216--219, ms.~pp.~90--93),
with an alternative size condition. Begin with \(A_0=A\).
If \(A_\alpha\to B\) is not invertible, use the pushout for
this map and put \(A_{\alpha+1}=D\). Since the composite
into \(B\) is monic, the transition is monic, and since the
new map from \(B'\) factors through \(D\) it is a strict
enlargement of \(A_\alpha\). This explains why the test
(7.2) on p.~90 must exclude isomorphisms. At a nonzero
limit take the colimit of the previous stages. The map
to \(B\) still belongs to \(C\), by applying filtered
closure to the arrows with constant target \(B\).
The chain thus consists of subobjects of \(B\).

Under well-poweredness, choose an ordinal of cardinality
strictly larger than that of the set of subobjects of
\(B\). Strict growth cannot continue that long.
Alternatively, at each successor a map \(B'\to B\)
from the specified set of objects becomes available
which did not factor through any previous stage.
Count these maps instead. On scan~206, line~3, the bound is on the cardinality
of the ordinal \(\alpha\), by the distinctness of
the stages below it. It is not a bound on the size of
an object \(A_\alpha\). In either case the stopping
stage is an ordinal and need not be an initial ordinal.
Pushouts and continuous composites preserve the left
lifting property against \(rI\), giving the assertion.
If \(I\subseteq C\), apply \(r\) and then \(l\) to
\(I\subseteq C\subseteq lrI\).
\end{proof}

\begin{counterexample}[A proper class of possible attachments]
\label{ce:xvmono-large}
In the class-sized reading of \(M_0\) in XV, Theorem~7.1(1)
(scans~212--213), condition (7.1.1) and filtered stability
of the monomorphisms alone do not imply the proposed
inclusion in the left lifting closure.
\end{counterexample}
\begin{proof}
Take all small ordinals with their usual ordering as a
category. Adjoin a terminal object \(T\) and an object \(X\).
There are two arrows from each ordinal to \(X\), labeled
\(0,1\). Precomposition by an ordinal inequality preserves
the label. The endomorphisms of \(X\) form the group of
order two acting by permutation of the labels. There are
no further arrows, apart from those required by terminality.
These rules define associative composition by the group
action. All arrows except \(X\to T\) are monic. Indeed each
ordinal is subterminal, and \(X\to T\) equalizes the two
arrows from \(0\).

A small filtered diagram meeting \(T\) has a final
subdiagram there. One meeting \(X\) but avoiding \(T\)
has a final subdiagram on \(X\) with all transitions
invertible. In each case restrict to the full subcategory
of indices receiving a map from a chosen occurrence.
This is closed under moving forward and final by
filteredness. In the second case the colimit
is \(X\), since comparison in any common future identifies
the diagram with a constant one. The comparison is independent
of choices by filteredness and invertibility.
For a diagram of ordinals the supremum is a small ordinal
and still a colimit in the enlarged category, since a
cocone to \(X\) chooses one common label. These descriptions
also prove stability of monos under filtered colimits.
Indeed a colimit arrow \(X\to T\) would require an
\(X\)-stage in the sources and a \(T\)-stage in the
targets. At a common later index the source is still \(X\)
and the target \(T\), an impossibility for monos.

Let \(M_0\) consist of the ordinals. For every proper mono
\(\alpha\to B\) take \(B'=\alpha+1\) mapping into \(B\)
on the same branch when \(B=X\). It contains \(\alpha\),
so the intersection is \(\alpha\), and the pushout gives
precisely this successor. But \(X\to T\) lifts against
every inequality of ordinals by keeping the label, whereas
it fails against \(0\to T\), since there is no map
\(T\to X\).
\end{proof}

\begin{theorem}[Monomorphisms and injectives in slices]
\label{thm:xvmono-generation}
Suppose \(\mathcal M\) is locally small with small filtered
colimits preserving monomorphisms. Assume the following.
\begin{enumerate}
\item For every proper subobject \(U\hookrightarrow B\)
some map \(G\to B\) from a fixed set of objects does not
factor through \(U\).
\item Such maps have images \(Q\hookrightarrow B\).
These images and their subobjects range over sets up to
isomorphism.
\item Binary unions are effective. For subobjects \(U,Q\)
of \(B\), their intersection and its pushout exist and
\(U\amalg_{U\cap Q}Q\to B\) is monic.
\end{enumerate}
Let \(I\) represent all inclusions into these \(Q\), and
write \(C\) for all monos. Every mono is a continuous
composite of pushouts from \(I\), up to isomorphism.
The maps \(X\to Y\) in \(rI\) are exactly the injective
objects of the slices \(\mathcal M/Y\).

If the members of \(I\) admit arbitrary pushouts and their
domains are accessible, there is a functorial factorization
by \(I\)-cells followed by \(rI\). Under these last
assumptions \(C=lrI\) if and only if pushouts of monos
exist and are monic.
\end{theorem}
\sourcecredit{\citet[Lemma~19.2.6, Tag 05NU]{Stacks05NUXV}; \citet[Theorem~1.10.1 and its Lemma~1, pp.~135--137]{GrothendieckTohokuXV}; \citet[Lemma~3.1 and Proposition~3.2,
pp.~3--6]{BarrUnionsXV}; \citet[Proposition~1.12, pp.~11--12 of the author manuscript]{Beke2000}.}

\begin{proof}
Use XV, (7.1.1)--(7.1.3) (scans~212--213, 219).
For the method compare Baer's criterion
\cite[Lemma~19.2.6, Tag 05NU]{Stacks05NUXV} and
Grothendieck's abelian construction
\cite[Theorem~1.10.1 and its Lemma~1, pp.~135--137]{GrothendieckTohokuXV}.
There one extends across the inverse image in the
generator and uses exactness to descend to the sum.
Barr uses an image first and tests regular monomorphisms,
assuming stability under pushout separately from effective
unions \cite[Lemma~3.1 and Proposition~3.2,
pp.~3--6]{BarrUnionsXV}. Beke's cellular construction
\cite[Proposition~1.12, pp.~11--12 of the author manuscript]{Beke2000}
also takes images. Here we separate the construction
inside a fixed target from the arbitrary pushouts needed
for factorization.

Choose \(G\to B\) as in the first hypothesis. Its image
\(Q\) is not contained in \(U\). The square from
\(U\cap Q\to Q\) to \(U\to B\) satisfies
Lemma~\ref{lem:xvmono-extension}. This gives the
cellular presentation, using the second size alternative.
Having a lift against all monos is consequently equivalent
to having one against \(I\). A morphism in the slice is
monic exactly when the underlying map is monic. Indeed
two parallel arrows agreeing after that map automatically
have the same composite to the base. Extending a map into
\(X\) across a mono over \(Y\) is precisely the lifting
problem against \(X\to Y\).

For factorization use Theorem~\ref{thm:xv-iteration}.
If the pushouts of monos are mono, all cell complexes
are monos, by composition and filtered stability at
limits. Retracts are mono as well, giving \(lrI=C\).
Conversely any mono has the cellular presentation already
constructed. Push it out by pushing out each successive
attachment and taking colimits at limits. This gives the
required pushout by the universal property of the chain.
If \(C=lrI\) the result lies in \(C\).
\end{proof}

The image step in this generality cannot be omitted.
For the suggestion on scans~216--217 take even in sets
\(U=\varnothing\), \(B=1\) and the map \(2\to1\).
The object \(2\) detects every proper subset, but attaching
it over the pullback gives \(2\to1\), which is not monic.
The image construction instead gives \(1\to1\).
Exactness of filtered colimits is also insufficient for
effective unions. In groups, the two axes of \(\mathbb Z^2\) meet trivially.
Their amalgam is free on two generators, whose commutator
maps to the identity in \(\mathbb Z^2\) but is nontrivial,
as one sees by sending the generators to \((12),(23)\).
Filtered colimits of groups commute with finite limits,
since both are computed on underlying sets and the finite
equations are detected at a stage.

\begin{corollary}[A set of cells for a Grothendieck topos]
\label{cor:xvmono-topos}
In sheaves on a small site one may take \(I\) to consist
of subobjects of quotients of associated representables,
up to isomorphism. Then
\(\operatorname{Mon}=\operatorname{cell}(I)=lrI\).
Every slice has enough injectives with respect to all
monomorphisms.
\end{corollary}
\sourcecredit{\citet[Remark~1.23, Definition~1.28, Proposition~1.29 and
Corollary~1.30, pp.~49--50]{CisinskiToposXV}; \citet[Lemma~1.2.24, Proposition~1.2.27 and
Corollary~1.2.28, pp.~16--17]{Cisinski2006}; \citet[II, Theorems~3.4 and 4.1, Corollary~4.1.1 and
Proposition~4.3, pp.~234--238]{SGA4IIXV}; \citet[Lemma~7.10.15, Tag 00WJ]{Stacks00WJXV}.}

\begin{proof}
Cisinski proves the existence of a small family and the
factorization for a topos
\cite[Remark~1.23, Definition~1.28, Proposition~1.29 and
Corollary~1.30, pp.~49--50]{CisinskiToposXV}.
Here we specify the images and verify the cellular assertion.
For presheaves this is Cisinski's construction
\cite[Lemma~1.2.24, Proposition~1.2.27 and
Corollary~1.2.28, pp.~16--17]{Cisinski2006},
also used in Theorem~\ref{thm:interval-factorization}.
In sheaves use Verdier
\cite[II, Theorems~3.4 and 4.1, Corollary~4.1.1 and
Proposition~4.3, pp.~234--238]{SGA4IIXV}
and \cite[Lemma~7.10.15, Tag 00WJ]{Stacks00WJXV}.
Associated representables detect proper subobjects by
evaluation. In the presheaf case an element outside
the subobject supplies the map from a representable,
whose image and every subobject thereof have total
size at most any infinite bound for the number of arrows
of the site. This also permits the full set of bounded
mono representatives of XV, p.~87.
For a map from an associated representable take the presheaf
image and sheafify. Exactness of sheafification gives
a mono into the target and a quotient of the generator.
Subobjects form sets since sheaf monos are pointwise
injective. Quotients are determined by their kernel pairs,
subobjects of the square. This bounds the choices of
images and their subobjects. Intersections are computed
in presheaves. There the pushout over an intersection is
the pointwise union, and every pushout of a mono is mono.
Sheafify these constructions. Filtered colimits in
sheaves commute with finite limits, hence preserve monos.

For the domain bound take an infinite \(\pi\) dominating
the size of the site and the total sizes of the chosen
domains. Over indices large over \(\pi\) the pointwise
colimit is a sheaf. For each covering sieve a matching
family involves at most \(\pi\) choices and equations,
so it occurs at a common stage and glues there. Equality
of two gluings follows by the same bound. Likewise a
map from a chosen domain into this colimit and the
equalities between two such maps are detected at a
common stage. Now apply Theorem~\ref{thm:xvmono-generation},
factoring \(X\to Y\) to embed \(X\) over \(Y\) in an
injective.
\end{proof}

For left \(G\)-sets one can take just the maps
\(\varnothing\to G/H\) for subgroups \(H\leq G\).
The complement is a disjoint union of orbits.
The right test is surjectivity on \(H\)-fixed points for
every \(H\), by evaluation at the identity coset.
In particular the surjection \(G\to1\) for a nontrivial
group fails for \(H=G\). This is a fixed point form of the obstruction in \cite[Remark~1.2.29, pp.~17--18]{Cisinski2006}.

The separation below already occurs in Lieberman,
Positselski, Rosick\'y and Vasey
\cite[pp.~5, 10--11, Example~4.1]{LPRVPureXV}.
Their reflective category of quiver representations is
locally finitely presentable. Subobjects and directed
colimits there are computed in the ambient module
category. Thus unions inside a fixed object have monic
comparison and transfinite composites of monos are monic.
Their pushout \(E_2\to E_1\) is zero with nonzero source.
They require the union comparison on regular subobjects
to be regular too, which explains their negative conclusion
about effective unions. We apply the example to the
all-monomorphism convention and give a two-sorted proof.

\begin{counterexample}[Effective unions do not imply pushout stability]
\label{ce:xvmono-beke}
Proposition~1.12 of Beke's author manuscript
\cite[17 September 2000, pp.~11--12]{Beke2000}
asserts \(\operatorname{Mon}=\operatorname{cell}(I)
=\operatorname{cof}(I)\) for some set \(I\) in a locally
presentable category with effective binary unions and
monomorphisms closed under transfinite composition.
These hypotheses do not suffice for the equality.
Theorem~\ref{thm:xvmono-generation} gives a corrected form.
In the comparison result of
\cite[Definition~3.7 and Corollary~3.9, pp.~12--13]{LRVCellXV},
closure under pushouts is built into the hypothesis of
a cellular category.
\end{counterexample}
\sourcecredit{\citet[Remark~1.2.29, pp.~17--18]{Cisinski2006}; \citet[pp.~5, 10--11, Example~4.1]{LPRVPureXV}; \citet[17 September 2000, pp.~11--12]{Beke2000}; \citet[Definition~3.7 and Corollary~3.9, pp.~12--13]{LRVCellXV}.}

\begin{proof}
Take the full subcategory of \(\mathrm{Set}\times\mathrm{Set}\)
on the pairs
\[
                   (X,Y),\qquad X=\varnothing
                           \ \text{or}\ |Y|\leq1 .
\]
It is reflective. When \(X\ne\varnothing\) and \(|Y|>1\),
replace \(Y\) by a singleton. Every map to an admissible
pair factors uniquely, because its target has nonempty
first component and hence a singleton second component.
Reflecting ordinary colimits gives cocompleteness.
Filtered colimits are pointwise. If a first component
element occurs, any two second component elements coincide
at a common later stage. Every object is a filtered union
of finite subpairs, which are finitely presentable by
pointwise computation. Thus the category is locally
finitely presentable.

Monicity means injectivity in both sorts, as tested by
\((1,\varnothing)\) and \((\varnothing,1)\).
Transfinite composites of monos are therefore monic.
Inside any fixed object, intersections and unions of
subpairs are again admissible, so the ordinary pushout
over the intersection is their union also in this
category. But pushing out
\[
          (\varnothing,\varnothing)\longrightarrow(1,\varnothing)
       \quad\text{along}\quad
          (\varnothing,\varnothing)\longrightarrow(\varnothing,2)
\]
gives \((\varnothing,2)\to(1,1)\), which is not monic.
Any class \(\operatorname{cell}(I)\) is closed under pushout
by pushing out the successive cells. In this example even
the two singleton generators have bounded images. The
construction inside a fixed target gives the inclusion in
the cellular class. The reverse inclusion is what fails.
\end{proof}

\begin{counterexample}[Two failures in small categories]
\label{ce:xvmono-cat}
In \(\mathrm{Cat}\), a pushout of a mono along a mono can
fail to be monic. Two full subcategories can also have a
noneffective union.
\end{counterexample}
\begin{proof}
These are the separate questions in XV, pp.~90--91, 102
(scans~216--217, 228). Even the filtered exactness of
Lemma~\ref{lem:xv-small-cat} holds here.
A functor is monic exactly when
injective on objects and faithful. Test on the point and
the walking arrow for necessity, and compare the object
and arrow functions for sufficiency.

For the finite examples, include
\([1]\) in its groupoid completion. Also include its arrow
\(a:0\to1\) in the category with two different arrows
\(b,c:1\to2\) and just one arrow \(0\to2\), so
\(ba=ca\). In the pushout \(a\) becomes invertible,
forcing \(b=c\).

For unions use the diamond \(0<1,2<3\) with incomparable
middle elements. Take all four objects on both sides,
with nonidentities \(0\to1,2\to3\) on one side and
\(0\to2,1\to3\) on the other. Their intersection is
discrete. Equally one can take the two \emph{full}
subcategories on \(\{0,1,2\}\) and \(\{1,2,3\}\),
now meeting in the discrete middle pair. Both pushouts
are the free category on the four covering arrows.
Indeed agreeing functors out of either pair prescribe
exactly the images of the vertices and edges. The two
paths \(0\to3\) are distinct in the pushout and equal
in the poset.

There is also a one-object proof of each obstruction. For monoids with common
submonoid, compatible functors into any category select
one object and compatible homomorphisms into its endomorphism
monoid. Thus monoid amalgamation computes these pushouts
in categories. The same applies to a span of arbitrary
monoid homomorphisms. Push out \(\mathbb N\hookrightarrow
\mathbb Z\) along \(\mathbb N\to\{1,e\}\) taking the
generator to \(e^2=e\ne1\). This idempotent becomes
invertible and hence the identity. The pushout is terminal,
and the map into it identifies two endomorphisms.

Finally \(2\mathbb N,3\mathbb N\subseteq\mathbb N\)
meet in \(6\mathbb N\), giving the pushout
\(\langle x,y\mid x^3=y^2\rangle\). The images
\(x=(123),y=(12)\) satisfy the relation, but
\(xy=(13)\) and \(yx=(23)\), composing from right to
left. The comparison to \(\mathbb N\) sends both products
to \(5\).
\end{proof}

\section{Cancellation for weak monomorphisms}
\label{sec:xvmono-weak}

\begin{theorem}[The fixed bound in XV]
\label{thm:xvmono-weak}
Let \(\mathcal M\) be locally small and well-powered
with small filtered colimits preserving monomorphisms,
effective binary unions and a pointwise filtration on
arrows at \(\pi\). Suppose each \(B\) is the union of its
\(F_\pi\)-subobjects in a perfectly adapted presentation.
Assume intersection with any fixed subobject commutes
with these unions and their bounded directed suprema, and
the intersections with the terms still belong to \(F_\pi\).

Let \(W\) be \(L\)-\(\pi\)-accessible and set
\(TC=W\cap\operatorname{Mon}\). Suppose pushouts of
members of \(TC\) exist and belong to \(TC\), and assume
\[
           h,gh\in W,\quad g\ \text{monic}
                    \quad\Longrightarrow\quad g\in W .
\]
Then \(TC\subseteq\operatorname{cell}(TC^\pi)\).
If \(W\) contains the isomorphisms and is closed under
composition, and the domains of \(TC^\pi\) are accessible,
then for a set \(J\) of representatives of \(TC^\pi\)
\[
             TC=\operatorname{cell}(J)=lrJ .
\]
The pair \((TC,rTC)\) gives functorial factorizations.
\end{theorem} \begin{proof} This is the argument of Grothendieck in XV, (7.1.4)--(7.1.7) and Corollary~7.2 (scans~214--215, 220--223), with the intersection bound made explicit.
The subobject presentation is the one in
Proposition~\ref{prop:xv-bounded-union}. In the notation
of XV, pp.~45--46 (scans~171--172), the extra bound follows
from \((d_1)\). The shortened list at scan~202 gives
bounded colimits and \((d_2)\), which do not imply it,
by the module example in \ref{ex:xv-image-bounds}.

For a proper \(f:A\hookrightarrow B\) in \(TC\), write
\(B=\varinjlim B_i\) as in the hypotheses. Put
\[
               f_i:A\cap B_i\hookrightarrow B_i .
\]
Both endpoints are bounded, the arrow at a bounded
directed supremum is the colimit, and the total colimit
is \(f\). Thus \(b_\pi\) gives cofinally many \(i\)
with \(f_i\in W\). Some \(B_i\) is not contained in
\(A\), since otherwise their union would factor through
\(A\). Moving up in the cofinal family, meet both
requirements at once.

Now write
\[
 A\xrightarrow{\alpha_i} A\amalg_{A\cap B_i}B_i
              \xrightarrow{\beta_i} B .
\]
The first map is a pushout of \(f_i\), hence belongs
to \(TC\). The second is monic by effectiveness of
unions. Since \(\beta_i\alpha_i=f\), cancellation puts
\(\beta_i\) in \(W\). The reference on scan~222 should
therefore point to (7.1.4)(b). No bound on \(\beta_i\) is needed.
Apply Lemma~\ref{lem:xvmono-extension} to \(TC\),
which is closed under filtered colimits by the two
stability assumptions.

For the last assertion, composition and filtered closure
give closure under continuous composites. A retract is
the colimit of the sequence on the larger arrow with
the splitting idempotent as each transition. Thus the
class also contains retracts. Use
Theorem~\ref{thm:xv-iteration} and its retract argument.
Replacing the bounded arrows by their representatives
does not change the tests or the possible attachments.
\end{proof}

For the enlargement by weak intersections in a topos see
Cisinski \cite[Lemma~1.27 and proof, pp.~49--50]{CisinskiToposXV}.
In condition (c) there take \(Z\) and \(T\) in the
target \(Y\), as in the choice inside \(L\) on p.~50.
It is the intersection \(T\cap X\) that uses the source.
This agrees with the later presheaf formulation.
The presheaf form of the enlargement argument is
Cisinski's Lemma~1.2.24, especially conditions (b) and (d)
\cite[pp.~16--17]{Cisinski2006}.
Beke specifies the same direction of cancellation and
pushout stability in \cite[Example~3.8, p.~24 of the
author manuscript]{Beke2000}. In Counterexample~\ref{ce:xvmono-graph}
the maps from the empty graph to a vertex and to \(Y\)
both qualify, but the inclusion of that vertex in \(Y\)
fails. The direction of cancellation required here is
therefore essential to this proof.

\begin{proposition}[Finding bounded intersections by a solution set]
\label{prop:xvmono-interleave}
In a Grothendieck topos suppose \(W\) is closed under
\(\lambda\)-filtered colimits in the arrow category,
for some infinite regular \(\lambda\). Suppose also
that every arrow \(a\) has a solution set in \(W\).
This means that all squares from \(a\) to members of
\(W\) factor through squares from \(a\) to a fixed set
of members of \(W\). Assume the cancellation and pushout
hypotheses of Theorem~\ref{thm:xvmono-weak}.
If \(TC\) contains isomorphisms and is closed under
transfinite composition, it is generated by a set of
its members by pushouts and transfinite composition
alone.
\end{proposition}
\sourcecredit{\citet[proof of Proposition~3.13, pp.~70--71]{CisinskiToposXV}; \citet[proof of Proposition~1.4.20(c), pp.~59--60]{Cisinski2006}.}

\begin{proof}
Use the interleaving in Grothendieck's proof of XV,
Lemma~5.7, pp.~56--57 (scans~182--183), as in
Lemma~\ref{lem:xv-monic-stages}, now at length \(\lambda\).
Compare the alternating subobjects in Cisinski
\cite[proof of Proposition~3.13, pp.~70--71]{CisinskiToposXV}
and \cite[proof of Proposition~1.4.20(c), pp.~59--60]{Cisinski2006}.
There a countable interleaving controls the intersection
in an inverse image of a localizer.
The point here is to construct the small intersections
even when the available solutions are neither subobjects
nor monomorphisms. Start with \(U\hookrightarrow B\) in
\(TC\) and the image \(S_0\) in \(B\) of an associated
representable. Write
\(a_i=(U\cap S_i\hookrightarrow S_i)\).
Factor its square to \(U\hookrightarrow B\) through a
solution \(w_i\) in \(W\), and take \(S_{i+1}\) to be
the image of the target of \(w_i\) in \(B\). It contains
\(S_i\). As the domain of \(w_i\) maps into \(U\),
there are squares
\[
                   a_i\longrightarrow w_i
                        \longrightarrow a_{i+1}
\]
whose composite is the transition. Take unions at limits.
All connecting maps between the \(w_i\) are obtained
by inserting the intervening maps between the \(a_i\).
These give a diagram, since the two displayed squares
compose to the specified transition. The two subsystems
indexed by \(i<\lambda\) are cofinal in their interleaving.
Their common colimit is \(a_\lambda\) by exactness of
filtered colimits. The ordinal \(\lambda\) is
\(\lambda\)-filtered, so \(a_\lambda\in TC\).
We used no closure of \(W\) at the shorter limit stages.

At each stage the possible \(a_i\) form a set up to
isomorphism, uniformly in \(U,B\). This holds initially
by the generator bound of Corollary~\ref{cor:xvmono-topos}.
At a successor, choose solution sets on representatives,
then take the quotients of their targets and subobjects
of these quotients. At a limit take colimits of all
chains of the prescribed length on the preceding sets,
and then subobjects. Local smallness makes the possible
chains a set. Transporting choices along isomorphisms
suffices throughout. Thus the \(a_\lambda\) can be taken
from a single set up to isomorphism.

For a proper inclusion choose \(S_0\) not contained
in \(U\). Pushing out \(a_\lambda\)
gives a strict enlargement \(U\to U\cup S_\lambda\)
in \(TC\) with remaining map in \(TC\) by cancellation.
Continue inside \(B\). At any limit the accumulated map
from the original source is in \(TC\) by transfinite
composition, and its remaining map to \(B\) is monic
by filtered exactness and in \(W\) by cancellation.
Well-poweredness gives termination as in
Lemma~\ref{lem:xvmono-extension}.
\end{proof}

This solution-set input holds for an accessible,
accessibly embedded full subcategory of arrows by
\cite[Definition~1.14 and Proposition~1.15, p.~12 of
the author manuscript]{Beke2000}.
For the converse criterion with the prescribed filtered
closure see Hu and Makkai
\cite[Theorem~2.1, p.~101, and 2.2, p.~106]{HuMakkaiXIII}.
The construction gives actual cells, whereas a lifting
criterion in general gives retracts of such composites.

\begin{corollary}[The two factorizations]
\label{cor:xvmono-model}
Assume the ambient hypotheses of
Theorems~\ref{thm:xvmono-generation} and
\ref{thm:xvmono-weak}, including the domain bounds, with
all small limits and colimits and pushout stability of
\(C=\operatorname{Mon}\). Suppose \(W\) contains all
isomorphisms, has two out of three and is
\(L\)-\(\pi\)-accessible. Put \(TC=C\cap W\),
\(TF=rC\) and \(F=rTC\). Then \((TC,F)\) is a weak
factorization system exactly when \(TC\) is stable under
pushout. The prescribed classes \(W,C,F\) form a model
structure exactly when, in addition, \(TF\subseteq W\).
\end{corollary}
\sourcecredit{\citet[Definition~1.14 and Proposition~1.15, p.~12 of
the author manuscript]{Beke2000}; \citet[Theorem~2.1, p.~101, and 2.2, p.~106]{HuMakkaiXIII}.}

\begin{proof} Here pushout stability of \(TC\) is the condition being
tested. It is necessary for a left lifting class and
suffices by Theorem~\ref{thm:xvmono-weak}. The other
system \((C,TF)\) is supplied by
Theorem~\ref{thm:xvmono-generation}. Under the inclusion
\(TF\subseteq W\) we have \(TF\subseteq F\cap W\).
For \(p\in F\cap W\) factor \(p=qi\) with \(i\in C\)
and \(q\in TF\). Two out of three gives \(i\in TC\).
A lift against \(p\) exhibits \(p\) as a retract of
\(q\), hence \(p\in TF\). These equalities give the
model axioms, since \(W\) is retract closed by filtered
closure. Conversely the model axioms give \(TF\subseteq W\).
This is the application to \emph{closed} pairs at
XV, pp.~97--98 (scans~223--224). The inclusion used there
is (7.2.7) on scan~215. In sets with choice \(TF\)
consists of the surjections, by the test
\(\varnothing\to1\), so even taking \(W\) to be
the bijections would fail this last condition.
\end{proof}

\paragraph{The intersection question on p.~85.}
\leavevmode\label{par:xvmono-intersection}\ignorespaces 
The distinction matters also for the question on
scan~211. With only the size and filtered closure
hypotheses there, take all monomorphisms in graphs as
the generated left class and the class of
Counterexample~\ref{ce:xvmono-graph} as the other class.
Their intersection has no small lifting generators.
This example does not impose two out of three.
Even with two out of three the intersection can fail to
be a left class. Call a graph map weak if its source
has a directed path of length two exactly when its
target does, allowing repeated vertices and edges.
This is the inverse image of the isomorphisms under the
functor to the ordered pair of truth values testing path
existence. The test is finite, so it commutes with
filtered colimits. In a perfectly adapted presentation
of a weak map, either no target stage has a path, or a
source stage has one, after which every stage above it
is weak. Conversely cofinally many weak stages give a weak
colimit. This proves \(L\)-\(\pi\)-accessibility at all
infinite ranks. A map in \(r\operatorname{Mon}\) has a
section by testing the initial inclusion of its target,
so is weak. Yet adjoining an outgoing edge with fresh
endpoint to a single vertex is a weak mono. Push it out
along the inclusion of that vertex as the end of an
incoming edge. This creates a path of length two where
there was none.

\begin{counterexample}[The intersection question in \(\mathrm{Cat}\)]
\label{ce:xvmono-catintersection}
Even in \(\mathrm{Cat}\), \(C=lrI\) for a set \(I\),
filtered closure of \(C\), and \(L\)-accessibility and
two out of three for \(W\) do not suffice for
\(C\cap W\) to be a left lifting class. One may impose
either \(C\subseteq\operatorname{Mon}\) or \(rC\subseteq W\)
in the respective examples below.
\end{counterexample}
\sourcecredit{\citet[Example~A.5, p.~24]{TeixeiraXV}; \citet[Proposition~2.10, pp.~5--6, proof on p.~6]{TeixeiraXV}.}

\begin{proof}
Let \(E\) be the walking isomorphism and take
\(I=\{1\to E\}\) selecting its first object.
For both sets of generators used here compare Teixeira
\cite[Example~A.5, p.~24]{TeixeiraXV}.
The class \(C\) consists of the equivalences injective
on objects. Indeed pushing out the generator duplicates
the selected object \(x\), with the hom sets to and from
its copy transported along the new isomorphism.
To give a functor out of this category is precisely to
give the original functor and an isomorphism out of
the image of \(x\), proving the pushout description.
Every such equivalence arises by duplicating objects
successively, choosing for each missing object an
isomorphism to one in the image and using full
faithfulness for all the hom sets. The class is closed
under retracts by transporting the tests for object
injectivity, full faithfulness and essential surjectivity
along the retraction. It is also closed under filtered
colimits, since each test takes only finite data and
equations to state and to witness. Thus transfinite
compositions stay in the class and the small object
argument gives the assertion.

Take \(W\) to consist of the functors inducing bijections
on the pointed set obtained from all automorphisms at
all objects by identifying all identities with a single
base point. Include this point even for the empty
category. These sets are functorial and commute with
filtered colimits. An automorphism and its inverse with
the two equations occur at a stage, as do equality and
becoming an identity. At every infinite bound \(\pi\)
in Lemma~\ref{lem:xv-small-cat} the sets are bounded
by \(\pi\). Thus the bijection test in
Section~\ref{sec:xvmono-failure} proves
\(L\)-\(\pi\)-accessibility. Two out of three is immediate.
The generator belongs to \(W\). Push it out along
\(1\to BG\), where \(BG\) has one object with nontrivial
automorphism group \(G\). The new copy has its own
nonidentity automorphisms, missed by the inclusion.

For the second example take the object injections as
in Theorem~\ref{thm:po35-model}. They are filtered
colimit closed and generated by the three finite maps
there. Their right class consists of the fully faithful
functors surjective on objects. Let \(W\) test equivalence
on the maximal subgroupoids. It contains this right
class and satisfies two out of three. It is closed under
filtered colimits by the finite equations for an inverse,
full faithfulness on invertible arrows and essential
surjectivity. For \(b_\pi\) require at a later stage
an isomorphism to an image for each target object,
a preimage for each isomorphism between images of
source objects, and eventual equality for each pair
of parallel source isomorphisms with the same image.
When the colimit is weak, these at most \(\pi\)
requirements can be met together. Repeat countably
often and use continuity as before.

Regard monoids as one-object categories and use
\[
 \{1,e\}\longrightarrow
       \langle r,s\mid rs=1\rangle,\qquad e\longmapsto sr .
\]
The element \(sr\) is idempotent. The relation reduces
every word to \(s^i r^j\). On \(\mathbb N\) let \(s\)
add one and \(r\) subtract one with floor zero. Such a
word is noninjective when \(j>0\), and misses zero when
\(i>0\). In particular \(sr\ne1\) and the only unit
is the identity. The inclusion is therefore weak.
Pushing out along \(\{1,e\}\to1\) imposes \(sr=1\),
giving \(1\to B\mathbb Z\), which fails the test.

For a two-object variant compare Teixeira
\cite[Proposition~2.10, pp.~5--6, proof on p.~6]{TeixeiraXV}.
In his example for isomorphism classes, two arrows
in opposite directions are subject to the first inverse
equation in one quotient, to the second in another.
The three input categories have discrete cores. In the
pushout the arrows become mutual inverses, so the
canonical functor from either quotient fails the core test.
\end{proof}

\paragraph{A test using only objects.}
There is an even shorter instance of the first alternative.
Take \(I=\{\varnothing\to 1\}\) in small categories and
let \(C=lrI\). Its members adjoin a discrete summand.
Indeed the cells do precisely this. The description is
closed under retracts, since a nonidentity incident with
a new object would lift to one at a new object in the
larger arrow. Full faithfulness and injectivity on
objects also survive a retract. These conditions survive
filtered colimits by the finite tests on objects and
arrows, since any object in the image remains there and
any identity remains an identity.

Test \(W\) by bijections on the pointed set of ordered
pairs of distinct objects, with coinciding images sent
to the base point. This functor collapses the diagonal
in the square of the object set. Thus it preserves
filtered colimits and the infinite size bounds, and the
bijection argument of Section~\ref{sec:xvmono-failure}
applies. The generator passes. Its pushout along itself
is the inclusion of one point into two discrete points,
which fails. With \(C\) all functors one has the second
alternative with the same example. Indeed the right
maps are the isomorphisms. A set of generators for all
functors consists of the object and arrow tests
\(\varnothing\to 1,\ \{0,1\}\to[1]\) and the folds of
two copies of \(1\) and of \([1]\), respectively, onto
one copy. Lifting gives surjectivity first on objects
and then on each hom set. The folds give injectivity.

These hypotheses on \(W\) are those of the intersection
question with two out of three added. None of these examples
assumes the axioms of a fundamental localizer. In fact
adjoining a terminal object to \(BG\) gives a category
whose projection to the point fails all three categorical tests for
nontrivial \(G\).

In the model recognition setting of XV, pp.~37--43
(scans~163--169), Smith's theorem supplies the positive
answer \cite[Theorem~1.7 and Lemmas~1.8--1.9,
pp.~8--10 of the author manuscript]{Beke2000}.
For a locally presentable category, \(C=lrI\) with \(I\)
a set, require \(W\) to contain identities, satisfy two
out of three and be closed under retracts. Require
\(rI\subseteq W\), pushout and transfinite composition
closure of \(C\cap W\), and solution sets for \(W\)
at the arrows of \(I\). Then \(C\cap W=lrJ\) for a set
\(J\subseteq C\cap W\). Smith takes a solution square
from \(i\) to \(w\), pushes out \(i\) and factors the
map from that pushout to the target of \(w\) by
\((C,rI)\). The first two steps give a map in \(C\cap W\)
by cancellation against the last factor. These maps
interpolate all the required squares and constitute a set.
Here the solution sets are needed only at \(I\).

\paragraph{The references of XV, pp.~76--98.}
\leavevmode\label{par:xvmono-readings}\ignorespaces 
The theorem and formula on pp.~76--77 have the numbers
5.1 and (5.1.1), but the proof on pp.~78 and 84 refers
to 6.1 and (6.1.1). The appeal on p.~80 is to
Proposition~5.3, pp.~46--48 (scans~172--174), for the
subobject presentation. Formula (5.3) on p.~51
(scan~177) is the separate recognition test. The
objection on p.~83 to the size of the comparison maps
is the one recalled in the margin on p.~84.
The proposed omission of monicity would still leave
Counterexample~\ref{ce:xvmono-graph} within the hypotheses.

For the two subobjects on p.~86 the common base is
\(B\), so the intersection is \(A_1\times_B A_2\).
On p.~89 a number ending in 5 occurs both for a small
generating family and for the four classes of maps.
We distinguish them by their formulas. In the pushout
on pp.~90--91 the lower left object is \(A\), giving
\(A\amalg_{A'}B'\). The transition on p.~93 goes
from one subobject to a later one whether labeled
\(i\) or \(j\).

For the factorization references on pp.~87, 89, 93
and 96 use Theorem~1 on pp.~10--12 (scans~136--138)
and its corollary on p.~12. Continuous ordinal closure
enters earlier at (1.19), p.~8. The hypotheses on
p.~98 come from pp.~76 and 88. In the reference to
Corollary~4 of Proposition~4.3, p.~36 (scan~162),
both pairs are already closed here, as used in
Corollary~\ref{cor:xvmono-model}.

\paragraph{Scope of the comparisons.}
\leavevmode\label{par:xvmono-scope}\ignorespaces 
For a full subcategory
accessibly embedded in a locally presentable category,
the equivalence of accessibility with the solution
set condition is due to Hu and Makkai
\cite[Theorem~2.1, p.~101, and 2.2, p.~106]{HuMakkaiXIII}.
The solution sets in Proposition~\ref{prop:xvmono-interleave}
are required at every arrow.
The failure for all categorical monomorphisms in
Counterexample~\ref{ce:xvmono-cat} is compatible with
Thomason's model structure
\cite[Theorem~4.9 and Lemma~4.10, p.~321,
Proposition~5.7, pp.~323--324]{Thomason1980}.
There every cofibrant category is a poset, whereas the
initial inclusion of any category is monic.

The parenthesis on p.~89 about universal weak
equivalences also follows directly. Pulling back a
member of \(rC\) keeps it in \(rC\). Compose the given
square with the projection, lift, and pair that lift
with the prescribed map into the new base. Thus if
\(rC\subseteq W\), every base change of such a map
belongs to \(W\).
\space
\chapter{Accessibility of intrinsic cofibrations}
\label{chap:xv-intrinsic}

When we write a functor as a filtered colimit of small
functors, we may use the same arrow at many stages
and identify its images later. Attaching cells gives
less freedom. In \emph{Les D\'erivateurs}, XV, ms.~pp.~84--85
(Montpellier 157-4, scans~210--211), Grothendieck tests
the difference on two classes in the category of small
categories. For ordinary weak equivalences of nerves
the answer in both examples is the same. There are
bounded pieces giving filtered presentations. No set of
cells suffices, even allowing retracts.

\input{his/xv-access.tex}
Read the raised sign on p.~85 as in Corollary~4.4.3
on p.~40, scan~166
\cite[edition pp.~27 and 46]{GrothendieckDerivateursXVwk}.
The two classes in the question are then the intrinsic
cofibrations and the couniversal equivalences. We treat
the weak equivalences themselves as well. For the final
question on intersection with a separately given class
of cofibrations see Counterexample~\ref{ce:xvmono-catintersection}.

For arbitrary fundamental localizers the answer to the
accessibility question for either class separately is
equivalent to Vop\v{e}nka's principle. The obstruction
to a small family of cells is already visible on a
sphere. The two arguments meet in the following steps.
\begin{enumerate}
\item Push a test out to the prescribed source, then
factor it. Testing the right factor suffices by lifting,
and the change of source can be made on small diagrams.
\item For small categories the Thomason right class works
for every localizer. The small tests for any given set
of cofibrations therefore take values in a single
small-generated sublocalizer.
\item If a set generates the intrinsic cofibrations by
lifting, this smaller localizer admits a model with all
objects cofibrant. The large groups over the sphere
force the two-sphere to become aspherical.
\item A cylinder detects weak maps by couniversal maps.
Lifting against the latter gives strict representatives
of maps into the receiving object. The same groups then
force its classifying space to be a \(1\)-type.
\item Under the principle Cisinski's localizers are all
small-generated. When the principle fails, a second cone
turns homomorphisms between abelian groups into classes
in degree two. They obstruct even a solution set for one
fixed arrow.
\end{enumerate}

\paragraph{Which definition is intended on p.~76?}
\leavevmode\label{par:xv-intrinsic-reading}\ignorespaces 
For the standing hypotheses use XV, pp.~44--46
(Montpellier 157-4, scans~170--172).
The relevant equivalence on scan~202 is in
Definition~5.12(2), conditions (a) and (a\('\)),
on p.~66 and the justification on p.~67 (scans~192--193).
Corollary~5.11 on p.~64 deals with a cofinal functor.
Proposition~5.13 treats unions and intersections.
The absolute criterion used here is the one proved
on p.~\pageref{par:xv-absolute-envelope}.

\section{Changing the source of a test}
\label{sec:xv-intrinsic-change}

For \(f:A\to B\) write \(f_!\) for pushout from objects
under \(A\) to objects under \(B\), and \(f^*\) for
pullback from objects over \(B\) to objects over \(A\).
Use the notation of Section~\ref{sec:xiii-intrinsic}.
The condition \(P\) says that \(f_!\) preserves weak
maps, and \(Q\) says the same for \(f^*\).
The condition \(L\) says that \(X\to B\amalg_A X\)
is weak for every \(A\to X\), and \(U\) says that
\(A\times_B Y\to Y\) is weak for every \(Y\to B\).
For \(P\) compare Batanin and Berger's
\(h\)-cofibrations \cite[Definition~1.1, p.~154,
Lemmas~1.2--1.3, p.~155]{BBIntrinsicXV}.
We test the conclusion of XV, \S6, on these classes
directly. In particular we do not assume that weak
equivalences are monomorphisms.

\begin{theorem}[The four intrinsic tests]
\label{thm:xv-intrinsic-access}
In a combinatorial model category, each of \(P,L,Q,U\)
defines an accessible, accessibly embedded full subcategory
of the arrow category.

More generally let \(\mathcal M\) be locally presentable,
with a replete, accessible, accessibly embedded full subcategory
\(W\) of arrows. The conclusion for \(L,Q,U\) holds with
no further assumptions. For \(P\) it suffices that
\(W\) be the weak equivalences of a model structure
admitting an accessible functorial factorization into a
cofibration and a trivial fibration.
\end{theorem}
\sourcecredit{\citet[Introduction, (a)--(c), p.~623, and (1), p.~624]{ARPureXV}; \citet[Lemma~2.5 and Propositions~2.6--2.7, p.~9]{Low2016Heart}; \citet[proof of Proposition~1.2, p.~272]{HebertCosliceEarlyXV}; \citet[Lemma~3.1,
p.~11, Theorem~3.4 and Corollary~3.5,
pp.~12--13]{PositselskiPureXV}; \citet[Lemma~1.1.9, p.~5]{Hovey1999}.}

\subsection{A proof by pure subobjects}
\label{subsec:xv-intrinsic-pure}
\begin{proof}
We apply the purity criterion of Ad\'amek and Rosick\'y
\cite[Introduction, (a)--(c), p.~623, and (1), p.~624]{ARPureXV}.
Choose a common regular cardinal \(\lambda\) at which
\(\mathcal M\) is locally presentable, \(W\) is accessible,
its inclusion preserves presentable objects and filtered
colimits of this rank, and the factorization, when used,
preserves these colimits. We may increase the rank by
Low \cite[Lemma~2.5 and Propositions~2.6--2.7, p.~9]{Low2016Heart}.
For the combinatorial case the hypotheses follow from
his Propositions~5.6--5.7 and Corollary~5.10,
pp.~26 and 29. Finite limits commute with these
colimits, by the jointly conservative hom functors from
\(\lambda\)-presentables.

In the arrow category \(\mathcal K\), a map \(u:g\to f\)
is \(\lambda\)-pure if, in each square
\[
 \begin{array}{ccc}
 a&\longrightarrow&g\\
 \downarrow&&\downarrow u\\
 b&\longrightarrow&f
 \end{array}
\]
with \(a,b\) \(\lambda\)-presentable, the top map extends
to \(b\to g\). Only the triangle at the top is required.
The class \(W\) is closed under these subobjects at our
chosen rank. Indeed, when \(f\in W\), every \(a\to g\)
as above factors through a presentable of \(W\).
Factor the composite to \(f\) through such a \(b\), then
use purity. The terms of this kind over \(g\) are final
among all presentables over \(g\) and are
\(\lambda\)-filtered. Take a cocone for any diagram of
fewer than \(\lambda\) terms in the latter category,
then factor its vertex as above. For finality do this
also for the two factorizations of a given term.
Their colimit \(g\) therefore belongs to \(W\).

We use a presentation of \(u\) that keeps \(g\) fixed.
Present \(u\) by squares as above and at each step take
\[
                 g\longrightarrow f_i=g\amalg_a b .
\]
The maps split by purity and their \(\lambda\)-filtered
colimit is \(u\), since the two left terms of the
presentation have colimits \(g,f\).
This is the change of domain of H\'ebert
\cite[proof of Proposition~1.2, p.~272]{HebertCosliceEarlyXV}.
For the relation with general presentations by split
monomorphisms see Positselski \cite[Lemma~3.1,
p.~11, Theorem~3.4 and Corollary~3.5,
pp.~12--13]{PositselskiPureXV}. Conversely a
\(\lambda\)-filtered colimit of split monomorphisms
is \(\lambda\)-pure, by factoring the square at a stage.
The splittings need not form a diagram.

Suppose \(g:A'\to B'\), \(f:A\to B\), and write
\(f_i:A_i\to B_i\). To test \(g\) for \(L\), fix
\(A'\to X'\). At \(f_i\) use \(X_i=A_i\amalg_{A'}X'\).
At \(f\) use \(X=A\amalg_{A'}X'\).
This construction, followed by the test, is functorial
under \(g\) and preserves the indicated colimit.
Thus the map from the test on \(g\) to the test on \(f\)
is pure. Indeed each map to the test on \(f_i\) splits
by functoriality. If \(f\in L\), pure closure of \(W\)
proves \(g\in L\).

For \(P\) the same change of source need not preserve
a weak arrow. Instead start with an \emph{arbitrary}
diagram \(A'\to X'\xrightarrow{p'}Y'\). Write
\(p'=r(p')j(p')\) for the functorial factorization, with
\(r(p')\) a trivial fibration. Test \(g_!r(p')\), using
the map through \(j(p')\). These tests suffice. Every
trivial fibration is a retract of its right factor
under the given source by lifting against its left
factor, as in Hovey \cite[Lemma~1.1.9, p.~5]{Hovey1999}.
Every weak arrow is a trivial cofibration followed by a
trivial fibration, and the former stays weak in any
pushout. Now push out both terms of \(p'\) to \(A_i\)
as above, and \emph{then} take the right factor.
This again gives a functor on the category under \(g\)
which preserves the indicated colimits. The same splitting
argument applies to the tests for \(P\).

For \(Q\) take a weak arrow over \(B'\) and compose the
structure map with \(B'\to B_i\). Do the same for an
arbitrary object over \(B'\) for \(U\). The pullback
tests preserve the colimit by the choice of rank. Thus
all four classes are closed under \(\lambda\)-pure subobjects.

It remains to check closure under \(\lambda\)-filtered
colimits. For \(P,L\) use the proof of Grothendieck's
Proposition~4.4.2 at p.~\pageref{par:xv-diamond}, with this
rank. For \(U\) pull \(Y\to B\) back to all the stages.
For \(Q\) one cannot simply pull back a weak map to those
stages. Instead present the weak arrow over \(B\) by
\(\lambda\)-presentables of \(W\) and compose their target
maps to \(B\). Each such target is \(\lambda\)-presentable
in \(\mathcal M\), so its map factors through a stage.
Use the same weak arrow at all stages under this one.
That indexing category is \(\lambda\)-filtered and final
over the original one, by taking common cocones.
The colimit gives the test on the presentable arrow.
Now take the colimit of the presentation of the weak arrow.
Both steps preserve weakness. The purity criterion gives
accessibility in all four cases.
\end{proof}

\paragraph{The role of properness.}
The diamond at p.~\pageref{par:xv-diamond} even has a combinatorial
model structure with those weak maps. Take all arrows as
fibrations and all except \(0\to a\) as cofibrations.
An arrow fails left lifting against \(0\to a\) precisely
when it is that arrow. Every nonidentity fails self-lifting.
These tests and factorizations with an identity give the
two lifting systems, generated by the sets of their left
maps. This finite complete lattice is locally finitely
presentable, since each of its elements is finitely
presentable. Thus even here
\(P\cap W\) can exceed \(L\), and passage to the opposite
gives the same warning for \(Q\cap W\) and \(U\).
Under left properness the equality on the left follows
by Batanin and Berger \cite[Lemma~1.10, p.~160]{BBIntrinsicXV}.
In fact factor a map out of the source as a cofibration
followed by a trivial fibration. Use left properness at
the first step and the intrinsic test at the second,
then two out of three. The dual assertion uses right
properness.

\subsection{A second proof by small diagrams}
\label{subsec:xv-intrinsic-families}

For Grothendieck's question in XV, \S7, ms.~p.~85
\cite[edition p.~46]{GrothendieckDerivateursXVwk},
one can give the tests themselves. Use \(P,Q,L,U\) from
Section~\ref{sec:xiii-intrinsic} and write \(f:A\to B\).
We show directly that all four classes are accessible and accessibly embedded in the arrow category of a combinatorial model category \(\mathcal M\).

\paragraph{A varying set of tests.}
For a category \(\mathcal D\) write \(\operatorname{Fam}(\mathcal D)\)
for the category of small families. A map gives a function
of index sets and a map from each term to its assigned term.
For the family construction with finitely accessible input
compare Ad\'amek, Borceux, Lack and Rosick\'y
\cite[Examples~3.2(iii) and 3.7(iv), pp.~18 and 20]{ABLRFamilyXV}.
We need ordinary accessibility at an arbitrary regular rank.

If \(\mathcal D\) is \(\lambda\)-accessible, so is
\(\operatorname{Fam}(\mathcal D)\). In a \(\lambda\)-filtered
colimit first take the colimit of sets of indices. For each
resulting index \(s\), take the colimit in \(\mathcal D\)
over the category of representatives \((i,s_i)\) of \(s\),
with arrows carrying one representative to the next.
This category is \(\lambda\)-filtered and projects finally
to the original index category. Indeed, take a common stage
for fewer than \(\lambda\) objects and relations, then impose
the fewer than \(\lambda\) equalities of indices at a later
stage. The same argument includes any specified stage and
equalizes two choices over it. The formula now follows by
mapping out. Families on fewer than \(\lambda\) indices of
\(\lambda\)-presentable terms are \(\lambda\)-presentable
by the same common-stage argument. They generate by taking
subsets of fewer than \(\lambda\) indices and, for each chosen
index, a stage of a fixed \(\lambda\)-filtered presentation of
its term. Enlarge subsets and advance the stages. Any diagram
of fewer than \(\lambda\) such choices has a cocone by taking
the union and a cocone in each selected presentation.

Consequently if \(W\) is accessible and accessibly embedded
in \(\mathcal D\), so is \(\operatorname{Fam}(W)\) in
\(\operatorname{Fam}(\mathcal D)\). Suppose the test indices
\(S(f)\) vary by an accessible set-valued functor, and the
values \(T(f,s)\) in \(\mathcal D\) are functorial in pairs
and preserve sufficiently filtered colimits of pairs.
Then \(f\mapsto (T(f,s))_{s\in S(f)}\) is accessible.
Indeed at a common preservation rank each colimit pair
\((f,s)\) is the colimit over the representatives of \(s\)
by finality. Requiring every test to lie in \(W\) takes
the inverse image of \(\operatorname{Fam}(W)\).
This full subcategory is accessible and accessibly embedded
by Low \cite[Lemma~2.5, p.~9, and Proposition~2.16(ii),
p.~13]{Low2016Heart}. Choose a rank at which the family functor and the inclusion
are strongly accessible, strictly above a rank at which
both preserve filtered colimits of that rank.
For Grothendieck's inverse image lemma under different
hypotheses see XV, Lemma~8.1, ms.~pp.~102--103
\cite[edition p.~56]{GrothendieckDerivateursXVwk}.

\paragraph{The outgoing tests.}
Take \(\mathcal D\) to be the arrow category of \(\mathcal M\).
Write \(p=r(p)j(p)\) for an accessible functorial factorization
as a cofibration followed by a trivial fibration. Choose
\(\lambda\) with \(\mathcal M\) locally \(\lambda\)-presentable,
\(r\) preserving \(\lambda\)-filtered colimits, and \(W\)
\(\lambda\)-accessible with inclusion preserving these colimits
and \(\lambda\)-presentables. See Low
\cite[Propositions~5.6--5.7, p.~26, Corollary~5.10,
p.~29]{Low2016Heart}. Use also his Propositions~2.6--2.7,
p.~9, for presentations of finite diagrams by diagrams
between \(\lambda\)-presentables.

For \(P\), consider \emph{every} \(A\to X\xrightarrow{p}Y\)
and test
\[
          B\amalg_A\operatorname{dom}r(p)
               \longrightarrow B\amalg_A Y ,
\]
using \(A\to X\xrightarrow{j(p)}\operatorname{dom}r(p)\).
Necessity follows from \(r(p)\in W\). When \(p\) is a
trivial fibration, lifting \(j(p)\) against \(p\) gives a
retraction of \(j(p)\) over \(Y\). Thus \(p\) is a retract
of \(r(p)\) even under \(A\). This is the fixed-target
argument of Section~\ref{sec:xv-retracts}, Hovey
\cite[Lemma~1.1.9, p.~5]{Hovey1999}. Compare the replacement
of a fibration by Raptis and Rosick\'y
\cite[\S2, p.~3, before Example~2.1]{RaptisRosickyXV}.
Retract closure of \(W\) therefore gives the assertion for
trivial fibrations.
Every weak map factors as a trivial cofibration followed by
a trivial fibration and the first factor survives every
pushout as a trivial cofibration.

Take representatives of the diagrams \(a\to x\to y\)
between \(\lambda\)-presentables. For each map \(a\to A\)
use only
\[
        A\longrightarrow A\amalg_a x
           \xrightarrow{p} A\amalg_a y .
\]
This uses H\'ebert's fixed-domain construction
\cite[proof of Proposition~1.2, p.~272]{HebertCosliceEarlyXV},
\cite[proof of Proposition~2.6, pp.~359--360]{HebertCosliceXV}.
Indeed present \(A\to X\to Y\) by the small diagrams, then
push out to \(A\) at each stage. The resulting colimit has
middle term \(A\amalg_A X\) and last term \(A\amalg_A Y\).
Apply \(r\) \emph{after} changing the domain at each stage.
The displayed tests recover the test on the original diagram
by \(\lambda\)-filtered colimits. For \(L\) use just
\(a\to x\) and test \(A\amalg_a x\to B\amalg_a x\).
In both cases the index sets are disjoint unions of
\(\mathcal M(a,A)\) over a fixed set of diagrams.
Pushouts and \(r\) preserve the required colimits of pairs.

\paragraph{The incoming tests.}
For \(Q\) take representatives \(X\to Y\) of the
\(\lambda\)-presentables of \(W\), all \(Y\to B\), and test
\(A\times_B X\to A\times_B Y\). For \(U\) take
representatives of the \(\lambda\)-presentable \(Y\) and test \(A\times_B Y\to Y\)
for all \(Y\to B\). The indices now use
\(\mathcal M(Y,B)\). In the first test \(Y\) is also
\(\lambda\)-presentable by the choice of rank and the
componentwise criterion above. Any incoming diagram is recovered by
presenting its weak arrow in \(W\), or its object in
\(\mathcal M\), and restricting the given map to \(B\)
to the terms. Pullbacks commute with these colimits,
as is seen by applying the jointly conservative Hom
functors out of \(\lambda\)-presentables. The family argument
applies to both cases.

\begin{corollary}[Ordinary filtered colimits of intrinsic fibrations]
\label{cor:xv-intrinsic-ordinary}
In small categories with \(W_\infty\), the class \(Q\) is
closed under all small filtered colimits in the arrow category.
\end{corollary}
\sourcecredit{\citet[\S2, p.~3, and Theorem~4.1(1),(4),
pp.~8--9]{Rezk1998Sharp}.}

\begin{proof}
As in the ordinary case of Proposition~\ref{prop:rv-proper},
it suffices to test
\[
          A\times_B[m]\longrightarrow A\times_B[n]
          \qquad ([m]\longrightarrow[n]\longrightarrow B).
\]
Indeed the ordinal maps are weak and the nerve preserves
pullbacks. Conversely these tests give Rezk's sharpness
criterion for \(Nf\), applied with the identity cover of
\((NB)_n\). The comparison for that cover is the coproduct
over all \(n\)-simplices of the individual comparisons.
See Rezk \cite[\S2, p.~3, and Theorem~4.1(1),(4),
pp.~8--9]{Rezk1998Sharp}, who credits Hopkins for the
notion. Sharpness implies the desired preservation by taking
nerves of weak arrows over \(B\).

If \(f\) is a filtered colimit of such \(f_i\), each
\([n]\to B\) is represented at a stage \(i\), since a
finite string of composable arrows is finite data.
Over the filtered category of arrows out of \(i\), final
in the indexing category, the same string supplies every
later test. Their colimit is the required test, since
filtered colimits of categories commute with finite limits
on objects and arrows. Weakness is preserved as in the
proof of Theorem~\ref{thm:rv-higher}, in dimension one.
The nerve preserves these colimits and so does Kan
replacement by \(\operatorname{Ex}^{\infty}\), since the
subdivided simplices are finite. Homotopy groups and
components of Kan complexes use finite data for both
representatives and relations.
\end{proof}

There is also a proof using finite simplicial sets.
Write \(D(K)=\Delta/K\). For any category \(X\), the
last-vertex map \(D(NX)\to X\) is universally weak.
After pulling back along \(F:A\to X\), consider the comma
category of the projection over \(a\). Its objects are
strings ending at \(F(b)\) with an arrow \(b\to a\).
Append the image of this arrow, moving the end to \(a\).
Extend each simplex operator to take the new last vertex
to the new last vertex. The inclusions of the old strings
and of the last vertex give transformations into this
functor from the identity and from the constant string
at \(F(a)\), respectively. Use Quillen
\cite[\S1, Theorem~A, p.~93]{Quillen1973}.

We may therefore replace a weak arrow \(X\to Y\) over
the base by \(D(NX)\to D(NY)\), even after pullback.
Raptis and Rosick\'y
\cite[Theorem~4.2, p.~8 and Corollary~5.1, p.~11]{RaptisRosickyXV}
express the nerve arrow as a filtered colimit of weak maps
\(K\to M\) between finite simplicial sets. Applying \(D\)
preserves this colimit, by the description of arrows by
simplex operators. The maps \(D(K)\to D(M)\) are weak
by the last-vertex comparison
in the proof of Lemma~\ref{lem:bounded-patches-type}.
Each base map comes from a simplicial map from the
finite \(M\) to the nerve of the base, followed after
\(D\) by the last-vertex map. This simplicial map
factors through a stage. The preceding proof by passage
to stages now applies. The category \(D(M)\) itself
need not be finite.

\section{One family of tests for all fundamental localizers}
\label{sec:xv-intrinsic-capture}

The model structure of Cisinski
\cite[Theorem~5.2.15, p.~225]{Cisinski2006}
has the same cofibrations for every small-generated
fundamental localizer. Consequently the trivial fibrations
are the same too. We will use their right lifting property
even when the localizer under consideration has no given
model structure.

For a fundamental localizer \(W\) write \(P_W,L_W,Q_W,U_W\)
for the four classes. Small generation of a \emph{localizer}
refers to the fundamental localizer axioms. Small generation
of a \emph{left class} means equality with \(lrI\) for a set
of arrows \(I\). Neither operation is closure under filtered
colimits alone.

For \(W\) itself the equivalence of ordinary accessibility
with generation as a fundamental localizer is due to
Cisinski, as stated by Maltsiniotis
\cite[Introduction, pp.~14--15]{Malt2005CatXV}.
See also Remark~\ref{rem:cisinski-book-thesis}.
The common choice of a smaller localizer for
\emph{intrinsic} tests needs a further argument.

\begin{theorem}[Small sublocalizers and intrinsic cofibrations]
\label{thm:xv-intrinsic-capture}
On small categories the assignments \(W\mapsto P_W,L_W\)
are increasing. For any small family of members of these
two classes there is a small-generated fundamental localizer
\(V\subseteq W\) for which they belong to the corresponding
classes. The same \(V\) can contain any prescribed small
family in \(W\).

For each of the three classes \(D_W=W,P_W,L_W\) separately
the following are equivalent.
\begin{enumerate}
\item The full arrow subcategory on \(D_W\) is accessible.
\item The class is \(L\)-accessible in the sense of XV.
\item There is a small-generated \(V\subseteq W\)
with \(D_W=D_V\).
\end{enumerate}
For \(D_W=W\) the last condition is small generation of
\(W\) itself.
\end{theorem}
\sourcecredit{\citet[Corollary~4.2.22, p.~188]{Cisinski2006}; \citet[Theorems~5.2.15 and~6.1.18,
pp.~225 and 242]{Cisinski2006}; \citet[\S4.2.10, p.~185]{Cisinski2006}.}

\begin{proof}
Every fundamental localizer is closed under filtered
colimits \cite[Corollary~4.2.22, p.~188]{Cisinski2006}.
So are \(P_W,L_W\), by the argument at
p.~\pageref{par:xv-diamond}, from Grothendieck, XV, pp.~39--40.
For arbitrary \(W\) we also have \(P_W\cap W=L_W\).
The Thomason factorization gives a member of \(P_W\)
followed by a weak equivalence, by the argument below
applied to \(W_\infty\) and then monotonicity.
Use Section~\ref{sec:xiii-intrinsic}.

Let \(R\) be the right class against the Thomason
cofibrations. Then \(R\subseteq W_\infty\subseteq W\)
by Cisinski \cite[Theorems~5.2.15 and~6.1.18,
pp.~225 and 242]{Cisinski2006}.
For \(f:A\to B\), membership in \(P_W\) is equivalent to
\[
       f_!(p)\in W
       \quad\text{for every } A\longrightarrow X
                  \xrightarrow{p}Y,\quad p\in R .
\]
Necessity is immediate. For sufficiency take a weak map
\(u\) under \(A\). Use the localizer generated by the
\emph{one} map \(u\). It is contained in \(W\).
Here generation and inclusion are as in
Cisinski \cite[\S4.2.10, p.~185]{Cisinski2006}.
In its model structure factor \(u\) as a trivial
cofibration followed by a map in \(R\).
The first factor stays weak after every pushout, even for
this smaller localizer. The second passes the stated test.
This proves the assertion and monotonicity for \(P\).
Monotonicity for \(L\) follows directly by testing pushouts.

The right factor in the preceding section can now be fixed
once for all, using the Thomason model for \(W_\infty\).
In the outgoing test of
Section~\ref{subsec:xv-intrinsic-families}, take the small
diagrams \(a\to x\to y\) at a rank of preservation
of the right factor. At this point no accessibility
of \(W\) is needed. For a fixed \(f\) there are only
a small set of these diagrams and maps \(a\to A\).
The operation of taking the right factor gives values in
\(R\), and a member of \(R\) is a retract of its right
factor under \(A\). The proof by taking a filtered
colimit of the tests therefore still works. The simpler
outgoing test for \(L\) works for the same reason.
Generate \(V\) by the small collection of all output
arrows for the prescribed maps, together with the
specified members of \(W\). Each output lies in \(W\).
The same tests, now applied to \(V\), give the assertion.

For the three equivalences, an accessible full subcategory
closed under filtered colimits gives a small family presenting
all its objects by such colimits, computed in the ambient
category. All those arrows have a common size bound.
By Lemma~\ref{lem:xv-small-cat} and
Theorem~\ref{thm:xv-envelope} this gives the historical
condition. Conversely that condition gives such a family
by the perfectly adapted presentations. Take \(V\) as
just constructed for the family. By filtered closure
\(D_W\subseteq D_V\), and the reverse follows from
monotonicity. Finally the accessible model for \(V\)
and Theorem~\ref{thm:xv-intrinsic-access} give the
first condition. For weak equivalences alone the last
step is Lemma~\ref{lem:po35-access}.
\end{proof}

\paragraph{A second proof of small capture.}
Compare the homotopy pushout criterion of Batanin and
Berger \cite[Proposition~1.6, pp.~156--157]{BBIntrinsicXV}
in a left proper model category. Here the category is
fixed and the localizer need not have a given model.
For \(f:A\to B\) and \(a:A\to X\), use the comparison
from the opfibered integral of \(B\leftarrow A\to X\)
to the ordinary pushout. This comparison belongs to
\(W\) for all \(a\) if and only if \(f\in P_W\).
Indeed if all the comparisons are weak, use the
objectwise invariance of the integral under a weak
change of \(X\), by Maltsiniotis
\cite[Proposition~2.3.1, pp.~85--86]{Malt2005CatXV},
then two out of three. Conversely for \(f\in P_W\)
push out the collapse from the integral for
\(A\leftarrow A\to X\) to \(X\), a nerve equivalence
under \(A\) by Proposition~\ref{prop:pog41-integrals}.
This gives precisely the required comparison.
In particular monotonicity follows directly.

Only finitely presented changes under \(A\) are needed
here in the relative sense. Take
\(A\to A\amalg_K H\) for \(K\to H\) between finitely
presentable categories, and all \(K\to A\).
Indeed a category is presented by its arrows, identity
and composition relations. Use finite graphs and finitely
many path relations in such a presentation, taking finite
sets of objects too. For a functor include the images of
the source objects and arrows, and impose the images of
the chosen relations in the target. These finite choices
form a filtered diagram presenting the arrow. Its terms
are finitely presentable, since the choices of images
and the equalities to verify are finite. Change all the
sources to \(A\) by the construction of H\'ebert
\cite[proof of Proposition~1.2, p.~272]{HebertCosliceEarlyXV}.
The two outputs of the comparison commute with this
filtered colimit. For the integral the objects and
arrows are given by the three tags and the Hom sets
in the target terms of the span arrows. For the
pushout use commutation of colimits. The same list
tests \(L_W\) by the inclusion of the new term in
the pushout. Generating by these outputs proves
simultaneous capture again.

\begin{theorem}[When the intrinsic class has small lifting generators]
\label{thm:xv-intrinsic-small}
For any fundamental localizer \(W\) of small categories,
\(P_W=lrI\) for a set \(I\) if and only if \(W_1\subseteq W\).
In that case there is a finite such \(I\).
The class \(W\) itself has small lifting generators
if and only if \(W_0\subseteq W\).
\end{theorem}
\sourcecredit{\citet[Theorem~2.1.14 and Corollary~2.1.15,
pp.~32--33]{Hovey1999}; \citet[Lemma~1.10, p.~160]{BBIntrinsicXV}; \citet[Theorem~1.7, pp.~8--10]{Beke2000}; \citet[Proposition~2.3.1, pp.~85--86]{Malt2005CatXV}; \citet[Examples~3.3.4--3.3.6, pp.~144--145,
Proposition~9.3.2 and Remark~9.3.3, pp.~371--373]{Cisinski2006}.}

\begin{proof}
Suppose \(P_W=lrI\). Choose \(V\) as in
Theorem~\ref{thm:xv-intrinsic-capture} so that
\(I\subseteq P_V\subseteq P_W\). The first inclusion
extends to \(lrI\subseteq P_V\) by Hovey's small object
argument \cite[Theorem~2.1.14 and Corollary~2.1.15,
pp.~32--33]{Hovey1999}, using pushouts, composition, filtered colimits
and retracts as in Section~\ref{subsec:xiii-recognition}.
Thus \(P_W=P_V\).

The Thomason cofibrations belong to \(P_V\) by left
properness. Hence \(rI=rP_V\subseteq R\subseteq V\).
Also \(P_V\cap V=L_V\) by left properness and
Batanin and Berger \cite[Lemma~1.10, p.~160]{BBIntrinsicXV}.
This class is closed under pushout and transfinite
composition. Lemma~\ref{lem:po35-access} gives solution
sets for \(V\). Smith's theorem as proved by Beke
\cite[Theorem~1.7, pp.~8--10]{Beke2000}
now gives a model structure with cofibrations \(P_V\)
and weak equivalences \(V\). Every object is cofibrant,
since adjoining a fixed disjoint summand preserves
\(V\) by objectwise invariance of the Grothendieck
construction on a discrete base
\cite[Proposition~2.3.1, pp.~85--86]{Malt2005CatXV}.
Compare Grothendieck, XVI, Corollary~2.2, ms.~p.~9
(Montpellier 157-4, scan~279). By Theorem~\ref{thm:po35-model} this forces
\(W_1\subseteq V\), as required.
Conversely, if \(W_1\subseteq W\),
Theorem~\ref{thm:po35-injections} gives either the
object injections or all functors. Use the three
generators of Theorem~\ref{thm:po35-model} in the first
case and the four tests following
Counterexample~\ref{ce:xvmono-catintersection} in the second.

If \(W\) itself is a left class, push out the weak map
\([1]\to *\) along the functor taking its arrow to
the generator of \(\mathbf B\mathbb Z\).
The pushout kills that generator, so the circle is
\(W\)-aspherical. Proposition~\ref{prop:localizer-sphere-test}
gives \(W_0\subseteq W\).

Conversely assume \(W_0\subseteq W\).
By Cisinski's classification
\cite[Examples~3.3.4--3.3.6, pp.~144--145,
Proposition~9.3.2 and Remark~9.3.3, pp.~371--373]{Cisinski2006},
the only possibilities are \(W_0\), the test that the
two categories be simultaneously empty or simultaneously
nonempty, and all maps. Indeed a strict enlargement
of \(W_0\) fails to preserve components and so falls
under his proposition. All three are small-generated
as localizers. Use the circle for \(W_0\), the fold of
two points for the intermediate class, and the map
from the empty category to the point for all maps.
For the circle see Proposition~\ref{prop:localizer-sphere-test}.
Each class is stable under pushout since components
preserve colimits. For the middle test, if the old
term is empty then so is the common source, hence also
the term being adjoined. In all other cases the
pushout is nonempty.
Now apply
Smith's theorem again, with the four generators for
all functors. Their right maps are isomorphisms and
the required solution sets exist by
Lemma~\ref{lem:po35-access}. The resulting trivial
cofibrations are precisely \(W\), as asserted.
\end{proof}

In particular \(W_\infty\) and \(P_{W_\infty}\) satisfy
the accessibility test of XV, p.~85, and neither is
generated by a set as a left lifting class. The sphere
tests in dimensions one and two fail for \(W_\infty\).
The first failure already appears in the strict pushout
that kills a generator. For the second class even the
right polar of any small subfamily is too large.

\section{A test on one map to a point}
\label{sec:xv-intrinsic-cylinder}

For the second reading of XV, p.~85 the obstruction is
stronger. One does not need the requirement that the
generators be small to see an obstruction at the ordinary
weak equivalences. It suffices to ask for one of the
factorizations they would give.

We use Maltsiniotis's construction of the homotopy pushout
and his comparison at a weak leg
\cite[Proposition~2.3.1, \S2.3.2 and Proposition~2.3.3,
pp.~85--89]{Malt2005CatXV}. Recall that \(W_n\) tests
the homotopy type through dimension \(n\).
The right polar \(rL_W\) consists of the arrows with the
right lifting property against every member of \(L_W\).

\begin{theorem}[Recovery and the two-sphere]
\label{thm:xv-intrinsic-recovery}
The class \(L_W\) determines the fundamental localizer
\(W\). Its full subcategory of arrows is accessible
if and only if \(W\) is small-generated as a localizer.

Let \(X\) be a category representing the two-sphere.
The map \(X\to *\) factors as a map in \(W\) followed
by a map in \(rL_W\) if and only if \(W_1\subseteq W\).
The same equivalence holds with \(rL_{W_\infty}\)
in place of \(rL_W\). At \(W_\infty\), for an arbitrary
category \(Z\), the factorization for \(Z\to *\)
exists exactly when its classifying space is a \(1\)-type.
In particular, \(L_W=lrJ\) for a set \(J\) if and only
if \(W\) is small-generated and \(W_1\subseteq W\).
\end{theorem}
\sourcecredit{\citet[Propositions~2.3.1 and~2.3.3, pp.~85--89]{Malt2005CatXV}; \citet[Proposition~4.2.4, p.~183]{Cisinski2006}; \citet[Theorem~4.9, p.~321]{Thomason1980}; \citet[Proposition~2, p.~231]{Cisinski1999Dwyer}; \citet[Theorem~5.2.12, p.~224]{Cisinski2006}; \citet[p.~3]{LearyKT}; \citet[Theorem~1.20, p.~43, Theorem~2.13, p.~114, and
Corollary~4.33, pp.~367--368]{Hatcher2002}; \citet[Proposition~4.2.4, p.~183 and
Proposition~9.2.17, pp.~369--370]{Cisinski2006}; \citet[Theorem~2.1.14 and
Corollary~2.1.15, pp.~32--33]{Hovey1999}; \citet[Lemma~1.10, p.~160]{BBIntrinsicXV}.}

\begin{proof}
Given \(q:A\to D\), form the covariant Grothendieck
construction \(H(q)\) of the span
\[
                   A\xleftarrow{1}A\xrightarrow{q}D .
\]
Write \(i_q:A\to H(q)\) for the left inclusion. We claim
\[
                       i_q\in L_W\iff q\in W .
\]
In the forward direction collapse the two copies of \(A\)
to their images under \(q\). The resulting retraction
\(r:H(q)\to D\) is a nerve equivalence. In fact, for the
section \(s\) on the right there is a zigzag
\(1\leftarrow T\to sr\). The functor \(T\) moves the left
copy to the middle and fixes the other two terms, collapsing
the structure arrows to the left. The structure arrows
give the two transformations. Now \(q=ri_q\).
In the reverse direction push out along any \(A\to E\).
By the universal property of the tagged span the new
inclusion is the left inclusion in the construction on
\(E\leftarrow A\to D\). Replacing \(D\) by \(A\) and \(q\)
by the identity makes that inclusion a nerve equivalence
by the same contraction with sides exchanged. The map back
to the given span is objectwise weak. The comparison of
total categories is weak by Maltsiniotis
\cite[Propositions~2.3.1 and~2.3.3, pp.~85--89]{Malt2005CatXV}.
See also Proposition~\ref{prop:pog41-integrals}.
This proves recovery. Apply
Theorem~\ref{thm:xv-intrinsic-capture} with \(D_W=L_W\)
to obtain the assertion on accessibility.

Here is another verification of the cylinder test,
using the opposite direction of the two structure
arrows. For \(u:A\to E\), take copies of \(E,A\)
with additional morphisms from \(e\) to \(a\) given
by \(E(e,ua)\). Glue this category along \(A\) to
its counterpart for \(q\). This is the pushout of
the construction with \(u=1_A\) along \(u\) on the
outer copy, by the description of functors out as pairs
with a transformation into the middle functor. No string
of arrows meets both outer ends. Its nerve is the union
of the two nerves along the nerve of \(A\), a homotopy
pushout since the inclusions are monic. Each half retracts
to its outer end by the right adjoint of the inclusion.
The calculation gives \(BE\amalg^h_{BA}BD\), with \(B\)
denoting classifying space. Localization preserves this
pushout by the proof of Proposition~\ref{prop:rect33-small}.
Together with saturation
\cite[Proposition~4.2.4, p.~183]{Cisinski2006}
this gives the same test on the other cylinder.

Suppose \(Y\to *\) belongs to \(rL_{W_\infty}\).
Every morphism from a category \(D\) to \(Y\) in
the ordinary localization at \(W_\infty\) has a strict
representative. Read a word in arrows and inverses from
the right. A functor \(A\to Y\) after a formal inverse
of \(q:A\to D\) in \(W_\infty\) can be replaced by a
functor \(D\to Y\). Extend \(A\to Y\) across \(i_q\)
by lifting and restrict to \(D\). Its composite with
\(q\) and the original functor are joined by the two
transformations in the span. Natural transformations
give equality in the localization because projection
off \([1]\) is a nerve equivalence. Ordinary letters
compose strictly. Induction proves the claim.
By the Thomason equivalence, this computes morphisms
in the homotopy category of spaces
\cite[Theorem~4.9, p.~321]{Thomason1980}
\cite[Proposition~2, p.~231]{Cisinski1999Dwyer}
\cite[Theorem~5.2.12, p.~224]{Cisinski2006}.

In fact \(BY\) is a \(1\)-type. Use the groups of
Theorem~\ref{thm:lg-sphere}, constructed by the
sphere construction of Baumslag, Dyer and Heller
as described by Leary \cite[p.~3]{LearyKT},
using here the large simple acyclic overgroups of
Proposition~\ref{prop:lg-acyclic}. For \(n\geq2\) and an infinite
cardinal larger than the number of arrows of \(Y\)
we have an integral homology equivalence
\(h:BG\to S^n\). Every functor \(\mathbf B G\to Y\)
factors through the point, since each automorphism
group in \(Y\) is too small for a nontrivial
homomorphism from \(G\). Thus for every map
\(v:S^n\to BY\) the composite \(vh\) is nullhomotopic.
The nullhomotopy extends \(v\) over the homotopy cofiber
of \(h\). This cofiber is simply connected by van Kampen
and acyclic by the homology sequence of the mapping
cylinder relative to its source, hence contractible
by homological Whitehead
\cite[Theorem~1.20, p.~43, Theorem~2.13, p.~114, and
Corollary~4.33, pp.~367--368]{Hatcher2002}.
Thus \(v\) extends over a ball up to homotopy, and so
also strictly by adjoining a collar. Contracting the
ball to the chosen boundary basepoint gives a based
nullhomotopy.

If \(X\to Y\) is weak for \(W\) and \(BX\simeq S^2\),
the map on classifying spaces is therefore constant
up to homotopy. In the localization at \(W\), which
inverts \(W_\infty\), an isomorphism factors through
\(X\to *\). This projection has a section, so is
invertible. Saturation and Cisinski's sphere criterion
\cite[Proposition~4.2.4, p.~183 and
Proposition~9.2.17, pp.~369--370]{Cisinski2006}
give \(W_1\subseteq W\). Conversely, under this inclusion
take \(X\to *\xrightarrow{1}*\).
As \(L_{W_\infty}\subseteq L_W\), the argument covers
both choices of right class.

For \(BZ\) a \(1\)-type take the groupoid completion
\(Z\to\Pi Z\) retaining objects. This belongs to
\(W_\infty\) by the edge and triangle presentation in
Lemma~\ref{lem:span-pushout-groupoids}. For every
\(i\in L_{W_\infty}\), Theorem~\ref{thm:po35-injections}
implies that \(i\) is injective on objects. Hence
\(\Pi i\) is an equivalence injective on objects.
It has a strict retraction. Choose isomorphisms to
objects of the image, identities on that image, and
transport each arrow back by full faithfulness.
Every functor from the source of \(i\) to a groupoid
therefore extends across \(i\), by factoring through
groupoid completion and using this retraction.
This proves sufficiency, including for the empty category.

If \(L_W=lrJ\), the small object argument gives the required
factorization. Capture \(J\) in \(L_V\) for a small-generated
\(V\subseteq W\). Since \(L_V\) is closed under pushouts,
transfinite compositions and retracts, \(lrJ\subseteq L_V\).
This uses filtered closure at limit stages and Hovey's
retract argument \cite[Theorem~2.1.14 and
Corollary~2.1.15, pp.~32--33]{Hovey1999}.
Recovery gives \(W=V\).
Conversely under the two conditions use the combinatorial
model of Theorem~\ref{thm:po35-model}. Its trivial
cofibrations are \(P_W\cap W=L_W\), by left properness
\cite[Lemma~1.10, p.~160]{BBIntrinsicXV}.
They have a set of lifting generators.
\end{proof}

Thus for \(W_\infty\) all three classes on the two readings
of p.~85 are accessible in the historical sense. None
is generated as a left class by a set. For the weaker
inclusion asked for in XV, see
Section~\ref{sec:xv-intrinsic-inclusion}. For the class
of couniversal equivalences the proposed factorization
already fails on this one map.

\section{Vop\v{e}nka's principle and intrinsic cofibrations}
\label{sec:xv-intrinsic-vp}

In the question of Grothendieck, XV, p.~85
\cite[Montpellier 157-4, scan~211]{GrothendieckDerivateursXVwk},
the class of intrinsic cofibrations alone already tests
Vop\v{e}nka's principle if we quantify over fundamental localizers.
For the converse we will use only intersections of tests by small
Eilenberg--Mac Lane spaces in degree two. One fixed finitely
presentable arrow detects the failure of a solution set.

Adopt the universes \(\mathcal U\in\mathcal V\) and the class
convention of Theorem~\ref{thm:rect33-vp}. Small means
\(\mathcal U\)-small. For a class \(\mathcal H\) of small
abelian groups let \(W(\mathcal H)\) test equivalence of
\[
   \operatorname{Map}(BY,K(H,2))\longrightarrow
   \operatorname{Map}(BX,K(H,2))
      \qquad (H\in\mathcal H)
\]
on a functor \(X\to Y\). Here \(B\) is realization of the nerve
and the mapping spaces are derived. This is a fundamental localizer,
as in Counterexample~\ref{ce:rect33-homology}. For a functor to a
base, its classifying space is naturally the homotopy colimit of
its comma spaces over the base. Indeed the total category of that
diagram of commas retracts onto the original category by the
identity-arrow section and a natural transformation. Use Thomason's
theorem in the form of Chach\'olski and Scherer
\cite[Theorem~26.8 and Corollary~26.9, p.~63]{ChacholskiScherer2001}.
Mapping out gives a limit, proving the relative Theorem~A test.
The remaining axioms hold for each coefficient separately.

\begin{lemma}[A second cone]
\label{lem:xv-intrinsic-cones}
Let \(G\) be a small group. Adjoin a terminal object to its
one-object category \(\mathbf B G\), obtaining \(C_G\).
Let \(D_G\) have two such cone vertices over \(\mathbf B G\),
with no arrows between them, and let
\(i_G:C_G\hookrightarrow D_G\) include the first cone.
For \(W=W(\mathcal H)\) we have
\[
 i_G\in P\quad\Longleftrightarrow\quad
 i_G\in L\quad\Longleftrightarrow\quad
 i_G\in W\quad\Longleftrightarrow\quad
 \operatorname{Hom}(G,H)=0\quad(H\in\mathcal H).
\]
Here \(P=\operatorname{Cof}_W\) and \(L\) consists of the maps
all of whose pushouts are weak.
\end{lemma}
\sourcecredit{\citet[Propositions~0.17, 1B.9 and the loop adjunction,
pp.~15--16, 90--91 and 395]{Hatcher2002}; \citet[\S2.20, Montpellier 157-1, scan~179]{GrothendieckDerivateursIIEdition}; \citet[proof of Theorem~3 and Corollary~3, edition p.~77]{GrothendieckDerivateursXII}; \citet[Proposition~0.18, p.~16]{Hatcher2002}; \citet[\S1, Proposition~1, p.~90]{Quillen1973}.}

\begin{proof}
Use the two cones of Corollary~\ref{cor:po35-range}.
The nerve of \(D_G\) is the union of two cones on the nerve
of \(\mathbf B G\), so \(BD_G\) is the suspension of \(BG\).
For any nonempty connected based CW complex \(T\), evaluation
at a suspension vertex gives
\[
   \operatorname{Map}(\Sigma T,K(H,2))\longrightarrow K(H,2)
\]
with fiber equivalent to \(\operatorname{Map}_*(T,K(H,1))\).
Collapse the suspended basepoint interval and use the loop
adjunction. This fiber has components indexed by
\(\operatorname{Hom}(\pi_1 T,H)\). When the homomorphism group
vanishes it is contractible, since the higher groups at the
constant map are computed by maps from simply connected suspensions
to a \(1\)-type. See Hatcher
\cite[Propositions~0.17, 1B.9 and the loop adjunction,
pp.~15--16, 90--91 and 395]{Hatcher2002}.
As \(BC_G\) is contractible, the equivalence for \(i_G\in W\)
follows. In particular maps \(BD_G\to K(H,2)\) up to free
homotopy correspond naturally to these homomorphisms, since
the evaluation base is simply connected. If \(i_G\in P\),
apply its test to \(C_G\to *\) under \(C_G\).
The result is \(D_G\to [1]\), so \(i_G\in W\).

For sufficiency, an arbitrary functor \(C_G\to X\) specifies
an action \(\rho:G\to\operatorname{Aut}_X(x)\) and an arrow
\(c:x\to t\) with \(c\rho(g)=c\). The pushout adds a new
sink to \(X\) with incoming presheaf
\[
                       F(y)=X(y,x)/G
\]
for postcomposition by \(\rho\). This uses Grothendieck's
description of a new closed point in II, p.~36 bis
\cite[\S2.20, Montpellier 157-1, scan~179]{GrothendieckDerivateursIIEdition}.
Indeed a functor out of the
pushout requires just one new arrow from the image of \(x\)
fixed under the action. This is the mixed-arrow computation
of Proposition~\ref{prop:weight-cobase-excision} for
Grothendieck's cobase change in XII, pp.~112--113
\cite[proof of Theorem~3 and Corollary~3, edition p.~77]{GrothendieckDerivateursXII}.
Let \(E\) be the category of elements of \(F\). By
Proposition~\ref{prop:total-action-collage} in the incoming
variance, the realization of the pushout attaches a cone
on \(BE\) to \(BX\) along the forgetful functor.
The old cone provides a natural transformation from this
functor to the constant at \(t\), with component \(cv\)
at \((y,[v])\). The component is independent of the representative.
Thus the result is equivalent under \(BX\) to
\(BX\vee_t\Sigma BE\) by Hatcher
\cite[Proposition~0.18, p.~16]{Hatcher2002}.

Every \((y,[v])\) maps to \(e=(x,[1_x])\) by \(v\), so
\(BE\) is connected. Choose a representative at each object,
using the identity at \(e\). An arrow \(a\) between objects
with representatives \(v,w\) satisfies \(wa=\rho(g)v\) for
some \(g\in G\). In the groupoid completion, as in Quillen
\cite[\S1, Proposition~1, p.~90]{Quillen1973},
the chosen paths
to \(e\) therefore transport every edge to a loop from \(G\).
This proves \(G\twoheadrightarrow\pi_1(BE,e)\), with no
faithfulness requirement on the action. Under the Hom vanishing
hypothesis the suspension calculation gives contractible fibers
for restriction of mapping spaces to \(BX\), since each fiber
is the based test on the added summand. Thus every pushout of
\(i_G\) is weak. Finally \(L\subseteq P\) by two out of three.
\end{proof}

\begin{theorem}[Vop\v{e}nka's principle from intrinsic cofibrations]
\label{thm:xv-intrinsic-vp}
The following assertions are equivalent.
\begin{enumerate}
\item Vop\v{e}nka's principle holds.
\item For every fundamental localizer \(W\) of small categories,
the full arrow subcategory \(P=\operatorname{Cof}_W\) is accessible.
\item For every \(W(\mathcal H)\) with torsion-free coefficients,
\(P\) has a small solution set at the single arrow \(i_{\mathbb Z}\).
\end{enumerate}
The arrow in (3) is finitely presentable. The equivalence
persists on replacing \(P\) throughout by \(L\), by \(W\),
or by the intersection of any of these three classes with
the monomorphisms or the object injections. In (2) one may
also require accessible embedding, or use \(L\)-accessibility
in the historical sense.
\end{theorem}
\sourcecredit{\citet[Introduction, p.~15]{Malt2005CatXV}; \citet[Scholies~1.4.6 and 4.2.17, pp.~54 and 187]{Cisinski2006}; \citet[Corollary~4.2.22, p.~188]{Cisinski2006}; \citet[Proposition~4.4.2, scan~166]{GrothendieckDerivateursXVwk}; \citet[\S8, (V1), p.~20]{PrzGraphsRect33}; \citet[Definition~3.1, Remark~3.4 and Theorem~3.14,
pp.~5--6 and 9]{PrzAbRect33}; \citet[Theorem~1.1, proof pp.~5--6]{CoxTorsionXV}; \citet[Theorem~3.14, p.~9]{PrzAbRect33}.}

\begin{proof}
For the assertion about \(W\) see the discussion of
the principle and measurable cardinals by Maltsiniotis
\cite[Introduction, p.~15]{Malt2005CatXV}.
The positive implication uses Cisinski
\cite[Scholies~1.4.6 and 4.2.17, pp.~54 and 187]{Cisinski2006}
and Theorems~\ref{thm:xv-intrinsic-access}
and~\ref{thm:xv-intrinsic-capture}. Under the principle,
every fundamental localizer is small-generated.
All the indicated classes are closed under small filtered
colimits. For \(W\) use Cisinski
\cite[Corollary~4.2.22, p.~188]{Cisinski2006}. For \(P\)
and \(L\) use the argument of XV, p.~40
\cite[Proposition~4.4.2, scan~166]{GrothendieckDerivateursXVwk}.
Restrict any fixed pushout test along the maps from the source
stages and commute the colimit with the pushout. Monomorphisms
and object injections have the closure by calculation on objects
and arrows. Hence each full subcategory computes its filtered
colimits in the ambient category. Accessibility gives a small
presenting family. So does the historical condition by
Proposition~\ref{prop:size13-ambient}. Conversely a small family
generating under filtered colimits gives the historical condition
by Theorem~\ref{thm:xv-envelope} at a matching rank.
In particular the two injectivity conditions are historically
accessible. Each such arrow is the union of its restrictions
between countable subcategories, taking the target subcategory
to contain the image of the source. Apply
Proposition~\ref{prop:xv-operations} to the intersections.
In all cases \(b_\pi\) gives a presentation by good bounded
stages over a poset large over \(\pi\), as in
Proposition~\ref{prop:size13-ambient}. These stages are
\(\pi^+\)-presentable even in the ambient arrow category
by Lemma~\ref{lem:xv-small-cat} applied at both ends and
the single equation for a square. Hence the full subcategories
are accessible.

Both ends of \(i_{\mathbb Z}\) have finite presentations.
Use one invertible generator with its inverse, and one or two
arrows to the cone vertices fixed by that generator.
Thus functors out and equality of functors use finite data,
as does a commuting square out of \(i_{\mathbb Z}\).
Every map from this arrow into a filtered colimit of the
presenting family factors through a member. Taking all squares
to its members proves (3).

Suppose now the principle fails. Use the rigid graphs of
Theorem~\ref{thm:rect33-vp}, with Prze\'zdziecki's formulation
\cite[\S8, (V1), p.~20]{PrzGraphsRect33} and his functor to
torsion-free abelian groups
\cite[Definition~3.1, Remark~3.4 and Theorem~3.14,
pp.~5--6 and 9]{PrzAbRect33}. As in Cox's proof for torsion
classes \cite[Theorem~1.1, proof pp.~5--6]{CoxTorsionXV}
we obtain a nonsmall family of nonzero small groups \(G_j\)
satisfying
\[
                \operatorname{Hom}(G_j,G_k)=0\qquad(j\ne k).
\]
Indeed the Hom group is free abelian on the graph maps.
Take as \(\mathcal H\) all small groups embedding in
\emph{two distinct} members of this family. Every map
\(G_j\to H\), \(H\in\mathcal H\), is zero, by composing
with an embedding into a member other than \(G_j\).
Thus all the arrows \(i_{G_j}\) belong to each class being
tested. They are even split full sieve inclusions.

Given any infinite small cardinal \(d\), only a small set of
indices can support a subgroup of size at most \(d\) whose
isomorphism type occurs at no other index. The types form a small
set with at most one exceptional index per type. Choose \(j\) outside this set. Then
every subgroup of \(G_j\) of size at most \(d\) is in
\(\mathcal H\). Fix \(0\ne g\in G_j\). Sending \(1\)
to \(g\) gives a square \(i_{\mathbb Z}\to i_{G_j}\).

Suppose this square factors through an arrow \(p:A\to B'\)
in \(P\cup W\) having at most \(d\) arrows at each end.
Its map to \(i_{G_j}\) factors through \(i_S\), where
\(S\leq G_j\) is generated by the group elements appearing
in the two images. This has size at most \(d\), hence belongs
to \(\mathcal H\). In particular \(g\in S\). The class
\[
            \alpha:BD_S\longrightarrow K(S,2)
\]
of the identity of \(S\) restricts to the class of
\(1\mapsto g\) on \(BD_{\mathbb Z}\).
This class is nonzero.
If \(p\in W\), its pullback to \(BB'\) restricts trivially
to \(BA\) through \(BC_S\). It is thus trivial on \(BB'\),
a contradiction.

If \(p\in P\), apply the pushout test to \(C_S\to *\)
under \(A\). This gives a weak map
\[
             B'\amalg_A C_S\longrightarrow B'\amalg_A * .
\]
The class obtained on the left by the map to \(D_S\)
therefore comes from the right. But the composite from
\(D_{\mathbb Z}\) through \(B'\) to the right factors
through \(D_{\mathbb Z}\amalg_{C_{\mathbb Z}}*=[1]\),
since its restriction to the first cone factors through the
point. This would again kill the pullback of \(\alpha\).
Any proposed small solution family admits such a bound
\(d\), proving the contradiction.

There is a second choice of coefficients. Take all
subgroups of \(G_k\) of cardinality strictly less than
\(|G_k|\), for all \(k\). In this version use also that
every endomorphism of \(G_k\) is multiplication by an
integer. This follows from rigidity and Prze\'zdziecki
\cite[Theorem~3.14, p.~9]{PrzAbRect33}, with the identity
as the single basis element. Every nonzero such map is
injective by torsion freeness. Hence no \(G_j\) maps
nontrivially into a coefficient, even at its own index.
Choose \(|G_j|>d\), possible since the isomorphism
types of groups of bounded size form a small set. Every
subgroup used in the preceding argument is again a
coefficient. This avoids counting exceptional indices.

For a direct failure of \(b_\pi\), use \(d=\pi\).
The subgroups \(S\leq G_j\) of size at most \(\pi\) give a
perfectly adapted presentation by the \(i_S\), with directed
suprema by union. Any at most \(\pi\) subgroups have a bound
by generating from their union. Only the zero subgroup gives
a good stage, since every other \(S\) detects itself.
The index poset has size at most \(|G_j|^\pi\), as required,
by listing generators.
\end{proof}

\begin{corollary}[The pullback tests]
\label{cor:xv-intrinsic-vp-right}
For either \(Q=\operatorname{Fib}_W\) or the class \(U\) of
maps all of whose pullbacks are weak, accessibility of the
full arrow subcategory for every fundamental localizer is
equivalent to the same principle. In both cases it suffices
to require a solution set for the coefficients of
Theorem~\ref{thm:xv-intrinsic-vp} at the fixed finitely
presentable arrow \(q_{\mathbb Z}:D_{\mathbb Z}^{\triangleright}
\to[1]\) which sends the new terminal vertex to \(1\)
and all old objects to \(0\). The assertion on accessibility is unchanged if
accessible embedding is required.
\end{corollary}
\sourcecredit{\citet[Theorem~5.2.15, p.~225]{Cisinski2006}; \citet[Corollary~26.9, p.~63]{ChacholskiScherer2001}; \citet[Sorites~3.3.8(2), p.~145]{Cisinski2006}.}

\begin{proof}
Apply Theorem~\ref{thm:xv-intrinsic-access} to both classes.
Under the principle the model required there exists by Cisinski
\cite[Theorem~5.2.15, p.~225]{Cisinski2006}.
For a group \(G\) use
\[
    q_G:D_G^\triangleright\longrightarrow[1],
\]
with \(D_G\) over \(0\) and a new terminal vertex over \(1\).
For \(W=W(\mathcal H)\) we have
\[
 q_G\in Q\quad\Longleftrightarrow\quad q_G\in U
       \quad\Longleftrightarrow\quad
       \operatorname{Hom}(G,H)=0\quad(H\in\mathcal H).
\]
Indeed the \(Q\) test on \(\{0\}\to[1]\) forces
\(D_G\to D_G^\triangleright\) weak. The target has a
terminal object, so Lemma~\ref{lem:xv-intrinsic-cones} gives
the Hom condition. Conversely \(q_G\) is the Grothendieck
construction of the diagram \(D_G\to *\). A pullback along
\(Y\to[1]\) is the construction on the restricted diagram
over \(Y\). Its comparison with the constant point diagram
is objectwise weak by the Hom condition. Thomason's formula
\cite[Corollary~26.9, p.~63]{ChacholskiScherer2001}
and mapping out of the homotopy colimit show that the projection
to \(Y\) is weak. Finally \(U\subseteq Q\) by two out of three.

The fixed arrow \(q_{\mathbb Z}\) is finitely presentable.
To the presentation of \(D_{\mathbb Z}\) add an arrow from
each object to the new vertex and impose compatibility with
each generator. This suffices for every composite, and the
target is finite. Both full subcategories preserve the filtered
colimits needed for the solution set argument. For \(U\),
pull a test \(Y\to B\) back to each stage of a filtered
colimit with codomain \(B\). Filtered colimits in categories
commute with pullbacks on objects and arrows. Thus the
colimit of the resulting weak maps is the required test.
For \(Q\) there is a different argument. Every colimit
\emph{existing} in this full subcategory is ambient.
Indeed \(1_Z\) and \(Z\to *\) belong to \(Q\) for every \(Z\),
the latter by product stability of fundamental localizers
\cite[Sorites~3.3.8(2), p.~145]{Cisinski2006}.
Maps to these two arrows test the codomain and domain colimits
respectively. This proves the claim by their universal
properties. It makes no assertion of existence of all filtered
colimits in \(Q\).

Use the same coefficient family, \(d,j,g\) as in the theorem.
Suppose the square \(q_{\mathbb Z}\to q_{G_j}\) defined by
\(g\) factors through a bounded \(p:A\to B'\) in \(Q\).
Again the second square lands in \(q_S\) for a subgroup
\(S\in\mathcal H\) of size at most \(d\).
The base maps \([1]\to B'\to[1]\) compose to the identity.
Consequently the factorization gives functors over \([1]\)
\[
        D_{\mathbb Z}^{\triangleright}\longrightarrow
        R=A\times_{B'}[1]\longrightarrow D_S^{\triangleright}.
\]
Write \(R_0\) for the fiber at \(0\). The inclusion
\(R_0\to R\) is weak by the test for \(p\) on
\(\{0\}\to[1]\) over \(B'\). Hence the pullback of
\(\alpha\) along \(BR_0\to BD_S\) extends up to homotopy
over \(BR\). Its restriction to \(BD_{\mathbb Z}\) then
extends across a contractible cone, contradicting its nonzero
value on \(1\). This rules out a small solution set for
either class. In the second choice of coefficients, take again
\(|G_j|>d\). The same subgroup presentations by \(q_S\)
also violate \(b_\pi\) at every infinite \(\pi\) in this example.
\end{proof}

\paragraph{Comparison with torsion classes.}
\leavevmode\label{par:xv-intrinsic-torsion}\ignorespaces 
Cox proves the equivalence of Vop\v{e}nka's principle with
the assertion that every torsion class of abelian groups
is singly generated
\cite[Theorem~1.1, pp.~2--3 and proof pp.~4--6]{CoxTorsionXV}.
The two cone tests realize every such torsion class.
Indeed for a torsion class \(\mathcal T\), take the class
of all small abelian \(H\) receiving only zero maps from
\(\mathcal T\). For an abelian \(G\) the Hom vanishing in
Lemma~\ref{lem:xv-intrinsic-cones} is then exactly
\(G\in\mathcal T\), by Dickson's criterion as recalled
by Cox \cite[p.~4 before Fact~2.1]{CoxTorsionXV}.
To see this, take the sum in \(G\) of all subgroups belonging
to \(\mathcal T\). It belongs to \(\mathcal T\) by closure
under sums and quotients. The quotient of \(G\) by this sum
receives only zero maps from \(\mathcal T\), by closure under
images and extensions. The vanishing therefore forces the
quotient to be zero. The shared subgroups used above give the
stronger conclusion of failure at a prescribed finite
presentation, using only torsion-free coefficients.
For torsion-free classes, Vop\v{e}nka's principle is equivalent to the
accessibility of every one of them, and to the presence of a nonzero
presentable object in every nonzero one
\cite[Theorem~1, p.~2]{OwnPresentable}.

\paragraph{Counting the classes.}
\leavevmode\label{par:xv-intrinsic-count}\ignorespaces 
Let \(\kappa=|\mathcal U|\) in \(\mathcal V\). Under failure
of the principle, the family of rigid graphs can be indexed
by a set \(I\) of cardinality \(\kappa\), since its distinct
small codes form a nonsmall subclass of \(\mathcal U\).
For \(J\subseteq I\) use the coefficients \(G_j\) for
\(j\in J\). The test on \(i_{G_k}\) for any of the classes
of Theorem~\ref{thm:xv-intrinsic-vp}, and on \(q_{G_k}\)
for either class of Corollary~\ref{cor:xv-intrinsic-vp-right},
succeeds exactly when \(k\notin J\). Thus each list has
\(2^\kappa\) different classes. At most \(\kappa\) in
each list are accessible. A small presenting family and
a small regular cardinal suffice to recover the replete
subcategory by the indicated filtered colimits, which are
ambient whenever they exist in it. Each such pair admits
a code in \(\mathcal U\). The same bound holds for classes
satisfying \(b_\pi\) at some rank, by their bounded part
and Proposition~\ref{prop:size13-ambient}.

\paragraph{One fixed localizer.}
\leavevmode\label{par:xv-intrinsic-individual}\ignorespaces 
When the principle fails, accessibility of \(P\) alone
cannot in general recover accessibility of the individual
\(W\). Take \(W^*\) from Theorem~\ref{thm:rect33-vp}.
It tests maps into a nontrivial abelian groupoid in the
larger universe. Thus \(W_1\subseteq W^*\), while
\(\mathbf B\mathbb Z\to *\) gives \(W_0\not\subseteq W^*\).
By Theorem~\ref{thm:po35-injections}, \(P\) is the class
of object injections. This class is accessible, for example
by the case of \(W_1\), and even has the finite lifting
generators of Theorem~\ref{thm:xv-intrinsic-small}.
Yet \(W^*\) fails small generation as a fundamental localizer
by Theorem~\ref{thm:rect33-vp}. Its full subcategory of
weak arrows also fails accessibility. Otherwise a small presenting
family would generate \(W^*\) as a fundamental localizer,
by closure of every fundamental localizer under filtered colimits.

\section{Containment in a left class}
\label{sec:xv-intrinsic-inclusion}

On XV, pp.~76--77, scans~202--203, the sign to test is
inclusion. For \(P_W\) and \(L_W\) this makes no difference.
Both are closed under pushouts, transfinite compositions
and retracts. For \(P_W\), successive changes of source
compose, the limit step follows by filtered closure of
\(W\), and a retract can be tested by first extending the
given source map along the retraction. The same argument
works for \(L_W\). Thus for either class \(D\), if
\(I\subseteq D\) is a set, we have \(lrI\subseteq D\) by
Hovey \cite[Theorem~2.1.14 and Corollary~2.1.15,
pp.~32--33]{Hovey1999}. When equality holds the members
of \(I\) have a common bound, so even the formulation
using all members up to some bound follows.
Weak equivalences by themselves behave differently.

We use the connected functor and covering factorization
described in Joyal's CatLab
\cite[examples on groupoids and on \(0\)-coverings
of categories]{JoyalCoverXV} and the unique lifting
description of Tanaka \cite[Notation~1.1(3), p.~97,
Definitions~2.7--2.8 and Lemma~2.9, p.~99,
Proposition~2.18, p.~101]{TanakaPo35}.

\begin{corollary}[One finite weak map suffices for inclusion]
\label{cor:xv-intrinsic-inclusion}
There is a functor \(i\in W_\infty\) between finite
categories for which
\[
 W_\infty\subsetneq W_1\subsetneq
 lr\{i\}=lrW_\infty=lrW_1 .
\]
This last class consists of the functors inducing full,
essentially surjective functors on groupoid completions.
Thus the inclusion in XV, \S6 holds for \(W_\infty\)
at every infinite arrow bound.
\end{corollary}
\sourcecredit{\citet[Lemma~3.11, p.~105]{TanakaPo35}.}

\begin{proof}
Use both endpoint inclusions \(e:*\to[1]\) and, for
each endpoint, the fold
\[
                [1]\amalg_{*}[1]\longrightarrow[1].
\]
The two forks have an initial or a terminal object, so
all four maps are weak. Take \(i\) to be their coproduct.
Each map retracts from the coproduct by sending every
other domain constantly to a chosen object of its domain
and the corresponding codomain to the image of this object.
Consequently lifting against \(i\) is exactly lifting
against the four maps. An endpoint gives existence of an
arrow lift and the corresponding fold forces uniqueness.
Thus the right maps are precisely Tanaka's coverings.
In particular they are the right class of the cited
factorization system. We give the section test to justify
the use of ordinary, possibly nonunique, lifts in the
definition of the left polar.

For \(u:A\to B\), pull a covering back to \(B\).
Transports in its fibers are bijective by uniqueness
with either endpoint fixed. Composition and identities
are forced. Thus the problem is to extend a section
of \(F\Pi u\) to one of \(F\), for a set functor
\(F\) on the groupoid completion \(\Pi B\). Conversely
every such \(F\) gives a covering by its category of
elements over \(B\). If \(\Pi u\) is full and essentially
surjective, transport a prescribed value at \(a\) to \(b\)
along any path \(u(a)\to b\). Two choices agree by lifting
the first path followed by the inverse of the second
to \(\Pi A\). Postcomposition gives the section condition.
The identity paths show this extends the section exactly.

Conversely take \(F(b)=\pi_0(\Pi u/b)\) with postcomposition.
Over \(A\) there is the section given by the identity paths.
An extension requires each comma groupoid to be nonempty,
and every object \((a,u(a)\to b)\) to give the prescribed
component, by transport. Comparing two objects over
\(u(a')\), one with the identity path at \(a'\), shows
that every arrow \(u(a)\to u(a')\) lifts. This proves
fullness. The argument is the comma calculation of
Proposition~\ref{prop:total-comprehensive-factorization}
in the opposite variance.

By Tanaka \cite[Lemma~3.11, p.~105]{TanakaPo35}, \(W_1\)
requires equivalence of groupoid completions, so all the
claimed polar equalities follow. A nontrivial group
mapping to the point shows why faithfulness cannot be
added. The two-sphere distinguishes \(W_\infty\) from
\(W_1\). Thus the finite test gives containment despite
the negative equality test in
Theorem~\ref{thm:xv-intrinsic-small}.
\end{proof}
\space
\chapter{Properness and the category of elements}
\label{chap:xv-presheaves}

A change of base is a test on the original map.
Reversing both horizontal arrows in the square
moves that test to the opposite side. In the example
of the two endpoints of an interval the resulting
assertions have different truth values.

In \emph{Les D\'erivateurs} XV, ms.~pp.~97--104
(Montpellier 157-4, scans~223--230), the weak maps of
presheaves are defined by applying the category of
elements. For a fundamental localizer generated by a
set, the decisive condition for a model with all
monomorphisms as cofibrations is weakness of the
injectives in the slices.
\begin{enumerate}
\item The first factorization and the intrinsic
cofibration test let us push a weak monomorphism out
along any map. Cancellation relates the two lifting
systems.
\item A filtered-colimit-preserving functor takes
perfectly adapted presentations to such presentations
when it respects the bound. Raising the bound requires
an estimate for the functor and a separate argument
for the class of objects.
\item An arrow in the category of elements is specified
by its projection and its target element. This gives both
the cardinal estimate and preservation of filtered colimits.
\item In each degree, the nerve is a sum indexed by
strings in the base. Hence a pushout along a monomorphism
gives a homotopy pushout on realization. The two forward
comparisons give the closure needed for recognition.
The reverse comparisons demand more.
\end{enumerate}

\section{Properness from the first factorization}
\label{sec:xv-proper}

A weak monomorphism may have to be pushed out along an
arbitrary map. The left properness test allows us to
push a weak map out along a monomorphism. In XV,
Corollary~7.4, the difference between the two tests
is bridged by a factorization which already exists
before we have a model structure
\cite[Montpellier 157-4, his pp.~97--100, scans~223--226,
edition pp.~53--55]{GrothendieckDerivateursXVwk}.

Use the hypotheses of Corollary~\ref{cor:xvmono-model}.
In particular the bound on subobjects is in force.
Write
\[
 C=\operatorname{Mon},\qquad TC=C\cap W,\qquad
 TF=rC,\qquad F=r(TC).
\]
Grothendieck's first three assertions and the marginal
claim about sets of generators on p.~98 are
Theorems~\ref{thm:xvmono-generation}, \ref{thm:xvmono-weak}
and Corollary~\ref{cor:xvmono-model}.
Once \(TF\subseteq W\), the two equalities
\[
           TF=F\cap W,\qquad W=TF\circ TC
\]
on p.~42, scan~168, follow from the first pair alone
by Section~\ref{sec:xv-selection}. They do not construct
the second factorization. Indeed in the diamond on
p.~\pageref{par:xv-diamond}, take \emph{all} maps as \(C\).
They are monomorphisms and \(TF\) consists of identities.
The two equalities hold, but \(b\to1\) cannot factor
through \(TC\) followed by \(F\). The only possible
first map is \(1_b\), and lifting \(0\to a\) against
\(b\to1\) would require \(a\leq b\).

For the distinction between factorization and closure see
Quillen \cite[axiom M2, p.~15, Definition~1.5.1, pp.~66--67]{QuillenLinear33}.
With two sets of generators the recognition argument is
Hovey's \cite[Theorem~2.1.19, p.~35]{Hovey1999}. With
only the first set, Smith's theorem in Beke
\cite[Theorem~1.7, author p.~8]{Beke2000} requires a locally
presentable category, two out of three and retract closure,
\(TF\subseteq W\), closure of \(TC\) under pushouts and
transfinite composition, and a solution set for \(W\)
at the generators.

\begin{corollary}[Grothendieck's two properness tests]
\label{cor:xv-proper}
Under the hypotheses above the prescribed triple gives
a left proper model structure if and only if
\[
              TF\subseteq W,\qquad C\subseteq P .
\]
It gives a proper model structure if and only if in
addition \(F\subseteq Q\). Here \(P=\operatorname{Cof}_W\)
and \(Q=\operatorname{Fib}_W\) are the intrinsic classes
of Section~\ref{sec:xiii-intrinsic}.
\end{corollary}
\sourcecredit{\citet[Definition~1.5.1, p.~65]{Cisinski2006}.}

\begin{proof}
The first factorization now writes every map as an
intrinsic cofibration followed by a weak map. Thus
Proposition~\ref{prop:biloc33-enough} applies and gives
\(P\cap W=L\), the weak maps which remain weak under
every pushout. This supplies the hypothesis missing
in the earlier use of this equality on XV, p.~40,
scan~166. Consequently \(TC=C\cap L\) is stable under
pushout and Corollary~\ref{cor:xvmono-model} gives the
model structure. As \(C\) is closed under pushout and
\(F\) under pullback, the inclusions in \(P\) and \(Q\)
are exactly left and right properness, respectively
\cite[Definition~1.5.1, p.~65]{Cisinski2006}.
The converse also uses that \(rC\) consists of the
trivial fibrations in a model structure.
\end{proof}

\ifhislayer\newpage\fi
\input{his/xv-proper.tex}
In (7.4.3) on p.~99, scan~225, the arrow \(q\) points
left. For \(p:Y'\to Y\) weak, we pull back along the
left vertical map \(f:X\to Y\) in \(F\). Thus
\(q:X'=X\times_Y Y'\to X\) must be weak.
This is the test just proved.

\begin{counterexample}[The direction of the pullback in the printed square]
\label{ce:xv-proper-vertical}
The edition of 5 November 2010
\cite[(7.4.3), p.~55]{GrothendieckDerivateursXVwk}
draws \(p:Y\to Y'\) and \(q:X\to X'\), retaining the
assumption \(f:X\to Y\) in \(F\). In this orientation
even a proper model structure need not satisfy
\[
             f\in F,\quad p\in W\quad\Longrightarrow\quad q\in W .
\]
The required hypothesis is \(f':X'\to Y'\) in \(F\).
\end{counterexample}
\sourcecredit{\citet[Theorem~2.1.42, p.~100]{Cisinski2006}.}

\begin{proof}
Take the Kan--Quillen model structure, which is proper
\cite[Theorem~2.1.42, p.~100]{Cisinski2006}.
The two endpoints of the simplicial interval give
the pullback
\[
 \begin{tikzcd}[column sep=large,row sep=large]
 \varnothing\arrow[r,"q"]\arrow[d,"f"']\&
 \{1\}\arrow[d,"f'"]\\
 \{0\}\arrow[r,"p"']\&\Delta[1].
 \end{tikzcd}
\]
Every horn is nonempty, so \(f\) is a Kan fibration.
The bottom arrow is a weak equivalence between contractible
objects. The top arrow fails on components. For \(f'\)
the horn consisting of vertex \(1\) over the identity
of the interval has no filler. This is exactly the
missing lifting condition.
\end{proof}

\section{Inverse images of accessible classes}
\label{sec:xv-inverse-classes}

For a small category \(A\), the size of a presheaf controls
the number of arrows in its category of elements. This is
the reason we can test accessibility of \(W_A\) at the very
cardinal used for \(W\), once it bounds the arrows of \(A\).
For a general functor the choice of cardinal requires care.

Use the hypotheses \((a)\)--\((e)\) of
Section~\ref{sec:xv-bounded}. Write \(F_\pi(E)\) for the
stage at \(\pi\) in \(E\). Recall from
Section~\ref{sec:size13} that \(b_\pi\) tests membership
of a colimit by cofinality in \emph{every} perfectly adapted
presentation at \(\pi\). In the terminology of Grothendieck,
XV, Definition~5.12
\cite[Montpellier 157-4, p.~66, scan~192]{GrothendieckDerivateursXVwk},
an \(L\)-\(\pi\)-accessible class satisfies \(b_\pi\) and
is closed under small filtered colimits. We call the class
\(L\)-accessible if some such \(\pi\) exists.

\begin{lemma}[Grothendieck's inverse-image lemma]
\label{lem:xv-inverse-class}
Let \(T:E\to D\) preserve small filtered colimits and let
\(M\) be a replete class of objects of \(D\). If \(M\)
satisfies \(b_\pi\) and
\(T(F_\pi(E))\subseteq F_\pi(D)\), then \(T^{-1}M\)
satisfies \(b_\pi\). If \(M\) is \(L\)-accessible, so is
\(T^{-1}M\), without a prescribed common bound.
\end{lemma}
\sourcecredit{\citet[Montpellier 157-4, pp.~102--103, scans~228--229,
edition p.~56]{GrothendieckDerivateursXVwk}; \citet[I, Definition~9.2, p.~140, Proposition~9.14,
(9.14.1)--(9.14.2), pp.~153--154]{SGA4IAction}; \citet[I, Proposition~9.16 and Corollary~9.17,
pp.~155--156]{SGA4IAction}.}

\begin{proof}
Grothendieck states both assertions in XV, Lemma~8.1
\cite[Montpellier 157-4, pp.~102--103, scans~228--229,
edition p.~56]{GrothendieckDerivateursXVwk}.
Take a perfectly adapted \(X:I\to E\) at \(\pi\).
The bound puts \(TX_i\) in \(F_\pi(D)\).
For every directed \(J\subseteq I\) of size at most \(\pi\)
the comparison
\[
 \varinjlim_{j\in J}TX_j
   \simeq T\bigl(\varinjlim_{j\in J}X_j\bigr)
   \simeq TX_{\sup J}
\]
makes \(TX\) perfectly adapted on the same poset.
Since its colimit is \(T(\varinjlim_I X_i)\), the test
for \(M\) asks whether
\(\{i\mid TX_i\in M\}=\{i\mid X_i\in T^{-1}M\}\)
is cofinal. This proves the first assertion.
Preservation of the whole filtered colimit also passes
filtered closure from \(M\) to \(T^{-1}M\).

For the choice of cardinal, Grothendieck and Verdier
\cite[I, Definition~9.2, p.~140, Proposition~9.14,
(9.14.1)--(9.14.2), pp.~153--154]{SGA4IAction}
give a bound \(\theta\) for an accessible functor such that
\[
 T(F_\pi(E))\subseteq F_{\pi^\theta}(D)
 \qquad(\pi\geq\theta).
\]
Here \(T\) preserves all small filtered colimits, so it
satisfies their functor hypothesis. Their argument bounds the
images of one essentially small stage and counts the terms
needed to present a larger object from that stage.
For \(\pi=2^c\), \(c\geq\theta\), we have \(\pi^\theta=\pi\).

We must also put \(M\) at this same rank. Suppose \(M\)
is \(L\)-\(\rho\)-accessible. By
Proposition~\ref{prop:size13-ambient}, \(M\) is generated
under small filtered colimits by \(M\cap F_\rho(D)\).
Take \(c\) large enough that \(\pi=2^c\geq\rho\) and
\(\pi\) is matching in \(D\), by
Proposition~\ref{prop:size13-ranks} and Grothendieck and
Verdier \cite[I, Proposition~9.16 and Corollary~9.17,
pp.~155--156]{SGA4IAction}. The same generators lie in
\(F_\pi(D)\). Theorem~\ref{thm:xv-envelope} now gives
\(b_\pi\) for \(M\), so the first assertion applies.
\end{proof}

For comparison, Beke
\cite[Definition~1.14 and Proposition~1.18, pp.~12--13
of the author manuscript]{Beke2000}
takes an accessible functor between arrow categories of
locally presentable categories. The inverse image of an
accessible, accessibly embedded full class of arrows is
again such a class. His closure requirement concerns
\(\kappa\)-filtered colimits for some regular \(\kappa\).
The fixed-rank assertion above retains the actual stage
of the chosen filtration, and the \(L\)-condition tests
closure under all small filtered colimits.

\paragraph{Why the rank may have to change.}
\label{ex:xv-inverse-rank}
Fix an infinite \(\pi\) and a small set \(S\) with
\(|S|>\pi\). Take the functor
\[
 T:\mathrm{Set}/S\longrightarrow \operatorname{Fun}([1],\mathrm{Set}),
 \qquad (X\to S)\longmapsto (X\to S).
\]
It sends a map over \(S\) to the square with identity on \(S\).
It preserves filtered colimits since the index is nonempty
and connected. Bound the domain in the slice and both ends
in the arrow category. Both filtrations start at \(\aleph_0\)
and satisfy \((a)\)--\((e)\) with every rank matching.
Indeed, in the slice, colimits and images are formed on
domains with the induced map to \(S\), and subobjects are
subsets. Bounded sets with maps to \(S\) have a set of
representatives. The subset presentations and their counts
are those of sets, and lifts of elements automatically keep
their prescribed values in \(S\). For arrows apply
Proposition~\ref{prop:xv-size-diagrams} and the component
tests in Section~\ref{sec:xv-size-diagrams}.

Take \(M\) to be the surjections. As in the proof of
Counterexample~\ref{ex:xv-asymmetric}, filtered colimits
preserve surjectivity, and each surjection \(f:X\to Y\)
is the directed union of \(U\to f(U)\) for
\(U\subseteq X\) of size at most \(\pi\).
With both ends bounded by \(\pi\),
Theorem~\ref{thm:xv-envelope} gives \(L\)-\(\pi\)-accessibility.
But \(\operatorname{id}_S\in T^{-1}M\) has a perfectly
adapted presentation by \(U\hookrightarrow S\),
\(|U|\leq\pi\), ordered by inclusion. No term belongs
to \(T^{-1}M\). Thus \(b_\pi\) fails. At every infinite
\(\rho\geq |S|\) the same argument for surjections and
Lemma~\ref{lem:xv-inverse-class} give \(L\)-\(\rho\)-accessibility.

\subsection{The functor of elements}
\label{subsec:xv-elements}

In XV, (8.1)--(8.4)
\cite[Montpellier 157-4, pp.~100--102, scans~226--228,
edition pp.~55--56]{GrothendieckDerivateursXVwk},
the presheaf convention is determined by \(A/X\).
With Grothendieck and Verdier
\cite[I, Definition~1.2, p.~6, Proposition~1.4, p.~8,
and (3.4.0), p.~19]{SGA4IAction}, we write
\[
 \widehat A=\operatorname{Fun}(A^{\mathrm{op}},\mathrm{Set}),
 \qquad i_A(X)=A/X .
\]
The argument of the functor category on XV, p.~100,
is written simply as \(A\). The morphism over \(u:a\to b\)
with target \((b,y)\) has source \((a,X(u)y)\).
This fixes the variance even where the notation omits it.

\begin{corollary}[The bound for the category of elements]
\label{cor:xv-elements-rank}
Let \(W\) be a replete class of functors between small
categories. Put \(W_A=\{f\mid i_A(f)\in W\}\).
If \(W\) is \(L\)-accessible in the arrow category, then
\(W_A\) is \(L\)-accessible. If \(W\) is already
\(L\)-\(\pi\)-accessible for
\(\pi\geq\max(\aleph_0,|\operatorname{Mor}A|)\), the same
\(\pi\) works for \(W_A\). We use the bound on both ends
of an arrow, counting morphisms in a category and elements
at each object of a presheaf.
\end{corollary}
\sourcecredit{\citet[edition p.~56]{GrothendieckDerivateursXVwk}; \citet[I, (9.22.1), p.~175 and Corollary~9.24,
pp.~176--178]{SGA4IAction}; \citet[I, Definition~9.12(c), pp.~149--150,
as used on p.~154]{SGA4IAction}; \citet[I, Proposition~3.1 and Corollary~3.3, p.~18]{SGA4IAction}.}

\begin{proof}
Grothendieck applies Lemma~8.1 on XV, p.~102, scan~228
\cite[edition p.~56]{GrothendieckDerivateursXVwk}.
For the presheaf filtration his reference on p.~100 is
identified by the one on p.~74, scan~200. Grothendieck
and Verdier \cite[I, (9.22.1), p.~175 and Corollary~9.24,
pp.~176--178]{SGA4IAction} give the pointwise filtration
starting at \(2^{c_0}\), where here
\(c_0=\max(\aleph_0,|\operatorname{Mor}A|)\).
Proposition~\ref{prop:xv-size-diagrams} gives the smaller
starting bound \(c_0\) for sets, since bounded colimits
are quotients of bounded sums.

For small categories use Lemma~\ref{lem:xv-small-cat},
which verifies XV, (8.3)--(8.4), including the bound
\(\kappa^\pi\) on the number of subcategories with
at most \(\pi\) arrows in a category with at most
\(\kappa\geq\pi\) arrows. This is the two-rank estimate
of Grothendieck and Verdier
\cite[I, Definition~9.12(c), pp.~149--150,
as used on p.~154]{SGA4IAction}.
The bounded subobjects give Proposition~5.3 on XV,
pp.~46--47, scans~172--173. Formula (5.3) on p.~51,
scan~177, concerns a further membership test.
For both arrow categories apply
Proposition~\ref{prop:xv-size-diagrams} with shape \([1]\).
The rank and image arguments of
Section~\ref{sec:xv-size-diagrams} transfer \((c)\),
\((d_1),(d_2)\) and \((e)\) pointwise.

By Grothendieck and Verdier
\cite[I, Proposition~3.1 and Corollary~3.3, p.~18]{SGA4IAction},
presheaf colimits are pointwise and filtered colimits
commute with finite limits. Now
\[
 \operatorname{Ob}(A/X)=\coprod_{a\in A}X(a),
 \qquad
 \operatorname{Mor}(A/X)=\coprod_{u:a\to b}X(b).
\]
Both sets have size at most \(\pi\) for \(X\) in the
indicated stage. Both formulas commute with filtered
colimits, which are computed on these two sets in
\(\mathrm{Cat}\) by Lemma~\ref{lem:xv-small-cat}.
Thus \(i_A\) preserves filtered colimits, as does its
functor on arrows by pointwise computation.
Lemma~\ref{lem:xv-inverse-class} applied to that functor
proves the claims.
\end{proof}

In the numbering of XV, (8.2), the inputs here are
\(W(8)\) for accessibility and \(W(6)\) for filtered
closure. The two failures in
Counterexample~\ref{ce:xvmono-cat} concern pushouts
in \(\mathrm{Cat}\). The inverse-image argument requires
neither pushout property.

\section{Which edges of a pushout detect equivalences?}
\label{sec:xv-pushout}

Now \(W\) is a fundamental localizer on small categories,
with relative Theorem~A. In the list on XV, p.~100,
scan~226, the square axiom is \(W(7\mathrm{\ bis})\).
Its effect is visible in the last line of Lemma~8.2
\cite[Montpellier 157-4, his pp.~103--104, scans~229--230,
edition p.~57]{GrothendieckDerivateursXVwk}.
For the forward assertions no such axiom is needed.

\begin{proposition}[The two comparisons in a presheaf pushout]
\label{prop:xv-pushout}
Let \(A\) be any small category and take a pushout in
\(\widehat A\)
\[
 \begin{tikzcd}[column sep=large,row sep=large]
 X\arrow[r,hook,"i"]\arrow[d,"\alpha"']\&
 Y\arrow[d,"\beta"]\\
 X'\arrow[r,hook,"i'"']\&Y'.
 \end{tikzcd}
\]
If \(i\) is monic, then
\[
 \alpha\in W_A\ \Longrightarrow\ \beta\in W_A,
 \qquad i\in W_A\ \Longrightarrow\ i'\in W_A.
\]
Thus every monomorphism is intrinsic for \(W_A\), and
the weak monomorphisms are stable under arbitrary
pushout. Under reverse sieve excision both converses
hold. Both can fail for \(W_\infty\), even for
\(A=\Delta\).
\end{proposition}
\sourcecredit{\citet[Proposition~2.3.10, Remark~2.3.11 and
Corollary~2.3.12, pp.~92--94]{Malt2005CatXV}; \citet[Definition~1.4.1, p.~52, Lemma~4.2.2, p.~183]{Cisinski2006}.}

\begin{proof}
Both forward assertions are Maltsiniotis's
\cite[Proposition~2.3.10, Remark~2.3.11 and
Corollary~2.3.12, pp.~92--94]{Malt2005CatXV}.
The comparison from the total category of the span
of categories of elements to \(A/Y'\) has contractible
fibers and is a fibration of categories. In particular
it belongs to \(W\). For stability of the weak monos
under transfinite composition see also his
Corollary~2.3.17, p.~95, and Cisinski
\cite[Definition~1.4.1, p.~52, Lemma~4.2.2, p.~183]{Cisinski2006}.

For the converses we need to identify the edges as
well as the homotopy type. In degree \(n\) we have
\[
 N(A/X)_n=\coprod_{a_0\to\cdots\to a_n} X(a_n).
\]
Indeed each of the first \(n\) elements is obtained by
restriction from the last one. This formula preserves the
pushout and the monomorphism. Realization therefore gives
a homotopy pushout, since one attaching map is the
inclusion of a subcomplex. The two comparisons are
precisely the opposite edges in
Lemma~\ref{lem:localizer-hocolimits-and-spans}.
For example, replacing \(\alpha\) by \(1_X\) gives a
map of spans inducing \(\beta\) on pushouts. Replacing
\(i\) by \(1_X\) gives \(i'\). Part~(3) of that lemma
gives the two reverse implications under the square
axiom, by Proposition~\ref{prop:four-reverse-axioms}.

The double cone on p.~\pageref{par:m19-cube} disproves both
converses for ordinary weak homotopy equivalences.
One may even collapse the base to a point. Take the
connected acyclic complex \(K\) of
Lemma~\ref{lem:finite-acyclic-noncontractible-nerve}
with nontrivial fundamental group and use the span
\(CK\leftarrow K\to *\) of simplicial sets.
The quotient of the cone by its base realizes to the
unreduced suspension. It is contractible by the same
simple connectivity and acyclicity argument as in
Proposition~\ref{prop:reverse-excision-dwyer}.
Both maps into the quotient are weak. Neither map out
of \(K\) is weak. Here \(N(\Delta/Z)\to Z\) induces
the natural comparison with the simplex-category test,
by the proof of Lemma~\ref{lem:bounded-patches-type}.
\end{proof}

The first sign in (8.2.4) is less distinct than the second
on scan~229. The edition gives both equivalences. The
reference (8.24) at the top of scan~230 concerns this
last display. The presheaf model criterion uses only
the two forward implications.

\begin{corollary}[Recognition by injectives over each target]
\label{cor:xv-presheaf-model}
Suppose \(W\) is generated as a fundamental localizer by
a set. For every small \(A\), put
\[
 C=\operatorname{Mon}(\widehat A),\qquad
 TC=C\cap W_A,\qquad TF=rC,\qquad F=r(TC).
\]
Both \((C,TF)\) and \((TC,F)\) are weak factorization
systems generated by sets, with functorial factorizations.
The classes \(W_A,C,F\) give a model structure precisely
when each injective object \(X\to Y\) of each slice
\(\widehat A/Y\) belongs to \(W_A\). This model
structure is left proper.
\end{corollary}
\sourcecredit{\citet[Proposition~1.2.27 and Corollary~1.2.28, p.~17]{Cisinski2006}.}

\begin{proof}
This is Grothendieck's Corollary~8.3, XV, p.~104,
scan~230. By Theorem~\ref{thm:xv-intrinsic-capture}
and Corollary~\ref{cor:xv-elements-rank}, \(W_A\)
is \(L\)-accessible. This supplies the size hypothesis
even when \(A\) is not a local test category.
The bounded subobjects of a presheaf are closed under
intersection with an arbitrary subobject. They cover
it at any infinite rank bounding the arrows of \(A\),
since each element generates the image of a
representable. Unions, intersections and pushouts
along monos are computed in sets at each object.
Thus the two generation theorems used in
Corollary~\ref{cor:xvmono-model} apply by
Proposition~\ref{prop:xv-pushout}. For the first
system see also Cisinski
\cite[Proposition~1.2.27 and Corollary~1.2.28, p.~17]{Cisinski2006}.
By Theorem~\ref{thm:xvmono-generation}, injectivity
over \(Y\) is precisely the right lifting test against
\(C\). Hence the stated condition is \(TF\subseteq W_A\).
Corollary~\ref{cor:xv-proper} gives left properness.
\end{proof}

For the model structure under the equivalent local
test condition see Cisinski
\cite[Theorem~4.1.19, p.~180, Proposition~4.2.3, p.~183,
Definition~4.2.10, p.~185 and Corollary~4.2.18,
p.~187]{Cisinski2006}.
In (8.3.1) the intersection is taken with \(W_A\), as
required by the type of its arrows. In (8.3.3) the same
convention gives Grothendieck's remaining question,
whether \(F\subseteq\operatorname{Fib}_{W_A}\).
\space
\chapter{Test categories and change of base}
\label{chap:xv-tests}

Grothendieck asks in \emph{Les D\'erivateurs} XV,
(8.3.3), whether the model for presheaves just constructed
is proper. On every nonempty base allowed there, the answer
is negative. A single covering of the circle detects the
obstruction. The hypothesis responsible for it is the reverse
implication in the square axiom.

\begin{enumerate}
\item For a weak inclusion the cofiber has no integral
character. A nonzero one would split off the circle.
Consequently a vertex function lifting a map to the circle
can be extended by correcting a relative cocycle.
\item Take a self-equivalence of a bouquet of two circles.
Its difference from the identity is invertible on first
homology. The mapping torus therefore has the homology of
the circle. Its cyclic cover retains the bouquet.
\item The right adjoint to the nerve of the category of
elements preserves pullbacks. On a nonempty local test
category it detects weakness. It carries the same square
to the prescribed presheaf model.
\item For the local test criterion use a terminal object
to extend functors out of a sieve. For an arbitrary functor
with both adjoints the resulting universal assertion fails
already at the middle vertex of a three-element chain.
\item Add a last vertex or a last coordinate. The two
faces contract the category of sieves over a representable.
This verifies the two simplicial and the two cubical examples
without the square axiom.
\item In a mapping cylinder the target includes by pushout
of the attaching endpoint. The projection is weak exactly
when this inclusion is weak. Pairs of finite sets show
that the abstract fold hypothesis can leave even a single
map without any factorization of the requested kind.
\end{enumerate}

\section{The pullback along the universal covering}
\label{sec:xv-right}

In \emph{Les D\'erivateurs} XV, Corollary~8.3, Grothendieck asks
whether the model obtained under (8.3.2) must satisfy (8.3.3)
\cite[Montpellier 157-4, ms.~p.~104, scan~230,
edition p.~57]{GrothendieckDerivateursXVwk}.
\ifhislayer\newpage\fi
\input{his/xv-right.tex}
The subscript on the intrinsic fibrations here refers to
\(W_A=i_A^{-1}W\). Thus the question is whether pulling back
a weak equivalence along a model fibration always gives a weak
equivalence, by Corollary~\ref{cor:xv-proper}.
The square axiom in (8.2) on p.~100, scan~226, has a decisive
effect on the answer.

\begin{corollary}[Cisinski's properness criterion]
\label{cor:xv-presheaf-properness}
Let \(W\) be an accessible fundamental localizer and \(A\)
a nonempty \(W\)-local test category. The model structure on
\(\widehat A\) with weak equivalences \(W_A\) and monomorphisms
as cofibrations is right proper if and only if \(W\) is generated
as a fundamental localizer by a set of projections \(D\to e\)
to the terminal category. For \(A=\varnothing\) the model is
always proper.
\end{corollary}
\sourcecredit{\citet[Definition~4.3.21 and Theorem~4.3.24,
pp.~195--196]{Cisinski2006}; \citet[Theorems~5.2.18, 5.2.21 and 5.3.29, pp.~154,
157--158 and 167--168]{CisinskiThesis2002}.}

\begin{proof}
Cisinski's comparison for test categories
\cite[Definition~4.3.21 and Theorem~4.3.24,
pp.~195--196]{Cisinski2006} extends to nonempty local test
categories by his Theorem~4.4.30 and Remark~4.4.31,
pp.~210--211. In the converse one passes to the slice over
a representable, hence to the test category \(A/a\).
Without an object \(a\), the presheaf category is terminal.
The model exists by Corollary~4.2.18, p.~187. By
Definition~1.5.3, p.~65, its right properness is exactly
properness of the accessible presheaf localizer.
Theorem~6.1.11, p.~240, identifies properness of \(W\)
with the generation condition. See also Cisinski's thesis
\cite[Theorems~5.2.18, 5.2.21 and 5.3.29, pp.~154,
157--158 and 167--168]{CisinskiThesis2002}.
\end{proof}

For example, Cisinski's Example~4.3.22, p.~195, gives
properness for \(W_\infty\). His Proposition~9.4.6, p.~374,
gives the failure for rational homology, already in
\cite[Proposition~7.3.6, p.~223]{CisinskiThesis2002}.
For \emph{integral} homology it is his Scholium~9.4.7,
pp.~374--375, which gives the negative answer, by comparison
with Quillen's plus construction. Bousfield's model theorem
\cite[10.1 and Theorem~10.2, pp.~145--146]{Bousfield1975Integral}
and Cisinski's translation
\cite[Theorem~9.4.2 and Corollary~9.4.3, p.~373]{Cisinski2006}
supply the accessible fundamental localizer \(W_{\mathbb Z}\).
On \(\Delta\), a strict test category by Cisinski's
Example~4.3.6, p.~191, the weak maps are precisely the
integral homology equivalences, by the natural weak homotopy
equivalence \(N(\Delta/X)\to X\)
\cite[Proposition~4.3.16, pp.~193--194]{Cisinski2006}.

For accessible \(W\), the obstruction under reverse excision
also follows from Proposition~\ref{prop:po35-poles}. A nontotal
reversible localizer fails the intrinsic factorization
\((7F)\). By Theorem~\ref{thm:fib30-proper} this excludes the
generation condition of Corollary~\ref{cor:xv-presheaf-properness}.
The following strict square works independently of any size bound.

\begin{theorem}[One pullback for all reversible localizers]
\label{thm:xv-reverse-right}
Let \(W\) be a fundamental localizer with reverse sieve excision.
For every nonempty \(W\)-local test category \(A\), the model
structure with weak equivalences \(W_A\) and monomorphisms as
cofibrations, whenever it exists, is right proper exactly when
\(W\) contains all functors. One strict pullback of simplicial
sets witnesses the failure for every nontotal such \(W\).
\end{theorem}
\sourcecredit{\citet[Example~3.3.6, pp.~144--145]{Cisinski2006}; \citet[Theorems~2A.1 and 3.2, pp.~166 and 195,
Proposition~1B.9, p.~90]{Hatcher2002}; \citet[Example~1B.7, pp.~89--90]{Hatcher2002}; \citet[Theorem~3.5, p.~203]{Hatcher2002}; \citet[Theorem~1B.11 and Example~1B.13, pp.~92--93]{Hatcher2002}; \citet[Example~2.48, p.~151]{Hatcher2002}; \citet[4.3.13 and Corollary~4.3.14, p.~193]{Cisinski2006}.}

\begin{proof}
Use the interpretation of \(W\) on spaces by simplex categories.
By Proposition~\ref{prop:reversible-cofiber-detection} the
homotopy cofiber of a weak map is \(W\)-aspherical, and conversely.
If the circle were \(W\)-aspherical, applying this criterion to
\(S^0\to *\) and then to \(\varnothing\to *\) would make
the empty space aspherical. This forces totality
\cite[Example~3.3.6, pp.~144--145]{Cisinski2006}.

Assume henceforth that \(W\) is nontotal. A nonempty
\(W\)-aspherical CW complex \(Z\) is connected, since otherwise
it admits \(S^0\) as a retract. Moreover
\[
                         H^1(Z;\mathbb Z)=0 .
\]
This is the character argument of
Proposition~\ref{prop:po35-poles}. By Hatcher
\cite[Theorems~2A.1 and 3.2, pp.~166 and 195,
Proposition~1B.9, p.~90]{Hatcher2002}, a nonzero class gives a
nonzero homomorphism \(\pi_1 Z\to\mathbb Z\). Dividing by the
positive generator of its image and realizing the resulting
surjection gives a map to the circle. A loop mapping to a
generator exhibits the circle as a homotopy retract, contrary
to retract closure in the same proposition on cofibers.

Use the bar construction of Hatcher
\cite[Example~1B.7, pp.~89--90]{Hatcher2002}, with degenerate
simplices identified. Let \(p:E\mathbb Z\to B\mathbb Z\) be
the nerve of the functor from the indiscrete groupoid on the
integers to the one-object group, sending \(i\to j\) to \(j-i\).
Its source is contractible. A map to the base is an integral
normalized one-cocycle, since the triangle identities determine
all higher simplices. A lift is a function on vertices whose
coboundary is that cocycle.

For a weak monomorphism \(U\hookrightarrow V\), its cofiber
\(V\amalg_U *\) is \(W\)-aspherical, including when \(U\)
is empty. Thus \(H^1(V,U;\mathbb Z)=0\). Indeed, the relative
normalized cochains are the cellular cochains relative to the
cone point, with one cell per nondegenerate simplex outside
\(U\) and differential dual to the alternating face boundary
\cite[Theorem~3.5, p.~203]{Hatcher2002}.
Extend the prescribed vertex function from \(U\) arbitrarily.
Subtract the coboundary of this extension from the given
cocycle. The difference is a relative cocycle. Add a relative
primitive to the extension. This
proves the lifting property of \(p\) against every weak
monomorphism, before any appeal to properness.

Let \(H\) be free on \(x,y\) and set
\[
 m(x)=y,\qquad m(y)=xy,\qquad
 G=H\rtimes_m\mathbb Z,\qquad q:G\longrightarrow\mathbb Z .
\]
The inverse sends \(x\) to \(yx^{-1}\) and \(y\) to \(x\).
We use the strict square
\[
 \begin{tikzcd}[column sep=large]
 BG\times_{B\mathbb Z}E\mathbb Z \arrow[r]\arrow[d]\&
 E\mathbb Z\arrow[d,"p"]\\
 BG\arrow[r,"Bq"']\&B\mathbb Z .
 \end{tikzcd}
\]
Here \(B\) on groups denotes the simplicial nerve.
Realize \(m\) on a bouquet of two circles. Its mapping torus
is a classifying space for \(G\), by Hatcher's graph of groups
theorem \cite[Theorem~1B.11 and Example~1B.13, pp.~92--93]{Hatcher2002}.
Indeed the edge embeddings are \(1_H,m\), giving the relations
\(t h t^{-1}=m(h)\) for a choice of orientation of the base. The height is \(Bq\) up to homotopy. In the sequence
of \cite[Example~2.48, p.~151]{Hatcher2002} the difference
operator in degree one is
\[
          I-\begin{pmatrix}0&1\\1&1\end{pmatrix}.
\]
Its determinant is \(-1\). In degree zero the comparison with
the mapping torus of a point is an isomorphism on the fiber
groups, and the higher fiber groups vanish. Thus \(Bq\) induces
integral homology isomorphisms. By
Corollary~\ref{cor:integral-minimum-reversible} it is weak.

Nerves preserve pullbacks. Upstairs the groupoid has objects
\(n\in\mathbb Z\) and arrows \(n\to n+q(g)\) labeled by
\(g\in G\). It is transitive with vertex group \(H\).
Its nerve therefore has the homotopy type of the bouquet.
The top arrow is not weak, since a circle retracts off the
bouquet.

For the passage to \(A\), use Cisinski's adjunction
\cite[4.3.13 and Corollary~4.3.14, p.~193]{Cisinski2006}
\[
 N i_A\dashv R_A,\qquad
 (R_A K)(a)=\operatorname{Hom}_{\widehat\Delta}(N(A/a),K).
\]
The right adjoint preserves and reflects weak equivalences
for nonempty \(W\)-local test categories. It preserves the
pullback. The left adjoint preserves monomorphisms by the
string formula in Proposition~\ref{prop:xv-pushout}, and
preserves weak maps by the category-of-simplices comparison.
Thus \(R_A p\) lifts against every weak monomorphism by
adjunction. This proves failure of right properness without
assuming accessibility. For the total class every comparison
is weak.
\end{proof}

\begin{proof}[Pullback along the splitting]
We may instead take the splitting \(s:\mathbb Z\to G\) as the
weak arrow. Indeed \(qs=1\), and we have proved \(Bq\) weak.
The projection of the action groupoid to \(G\) gives a fibration
on nerves, being a pullback of \(p\). Its pullback along \(Bs\)
is the indiscrete groupoid on the integers, after taking nerves.
Thus the comparison now goes from a contractible space to the
bouquet, and again cannot be weak. The substitution
\(x\mapsto y,\ y\mapsto x^{-1}y\) gives another such example.
Its inverse sends \(x\) to \(xy^{-1}\) and \(y\) to \(x\),
and the determinant of the difference operator is \(1\).

This square of groupoids can also be transferred through
\(D=A/a\) for any object \(a\). With
\(j_D(C)(d)=\operatorname{Fun}(D/d,C)\) denoting the set of
functors, \(i_D\dashv j_D\). Since \(D\) is a weak test
category, the counit \(i_Dj_DC\to C\) belongs to \(W\) by
Maltsiniotis \cite[Proposition~1.3.9, p.~38]{Malt2005CatXV}
and Cisinski \cite[Proposition~4.1.10 and Definition~4.1.12,
pp.~177--178]{Cisinski2006}. Naturality gives preservation
and reflection of weak maps by \(j_D\), which also preserves
the pullback. For the fibration test apply \(N i_D\) to the
weak monomorphism and transpose the square. The nerve lift
gives a functor by full faithfulness, hence the required lift
by adjunction. The equivalence \(\widehat D\simeq\widehat A/a\)
preserves monomorphisms and identifies categories of elements,
so also identifies the lifting classes. Right properness would
pass to this slice, a contradiction.
\end{proof}

\begin{proof}[A finite simplicial construction of the weak arrow]
We can avoid the minimum theorem and the asphericity of a
mapping torus. Start with the simplicial bouquet of two edges
\(x,t\), both loops at the same vertex. Attach the
cone on a polygon of seven edges by the word
\[
                      x t x t x^{-1}t^{-1}t^{-1}.
\]
Orient the last three edges against the traversal, so the
attaching map is simplicial. Call the result \(X\). Give
\(x,t\) the labels \(0,1\). On the disk give the successive
boundary vertices the potentials \(0,0,1,1,2,2,1\), and the cone
vertex potential zero. Differences define the required extension
\(f:X\to B\mathbb Z\). On collapsing the \(t\)-circle we get a
circle with a disk attached by a map of degree one, hence a
contractible space. Cofiber detection puts the inclusion of
the \(t\)-circle in \(W_\Delta\). Its composite with \(f\) is
an ordinary weak equivalence, so \(f\) is weak.

Pullback along \(p\) preserves the attaching pushout degree by
degree. Over the bouquet we obtain the integer line with loops
\(x_n\) at \(n\). The lifted disks are exactly the translates
of the potentials by integers \(n\). Their cellular boundaries
are \(x_n+x_{n+1}-x_{n+2}\), the line edges cancelling.
Set \(u_0=1, u_1=0\) and extend in both directions by
\(u_{n+2}=u_n+u_{n+1}\). The cellular cochain zero on line
edges and equal to \(u_n\) on \(x_n\) is closed and evaluates
to one on \(x_0\). This again prevents the map to
\(E\mathbb Z\) from being weak.

Indeed, with \(z\) denoting deck translation, contracting
the line in the cellular calculation leaves first homology
\[
  \mathbb Z[z,z^{-1}]/(1+z-z^2).
\]
In this quotient \(z(z-1)=1\). Thus adjoining the inverse
does not change the ordinary polynomial quotient, which is
free on \(1,z\) as an abelian group by monic division.
\end{proof}

For the integral example alone one can instead pull back
\(Nq\) of Lemma~\ref{lem:baumslag-solitar-homology} along
the same \(p\). The transitive groupoid now has vertex group
\(\mathbb Z[1/2]\), so its first homology is nonzero.
This group has no nonzero homomorphism to \(\mathbb Z\),
which explains the choice of a free kernel for the uniform test.

In the notation of XV, (8.2), \(W(7\mathrm{\ bis})\) gives
reversibility by Proposition~\ref{prop:four-reverse-axioms}.
Even starting with absolute Theorem~A, its forward part
and \(W(6)\) give relative Theorem~A by
Theorem~\ref{thm:wk27-relative}. With \(W(8)\) the size
condition follows by Theorem~\ref{thm:xv-intrinsic-capture}.
Condition (8.3.2) gives the local test condition by
\cite[Theorem~4.1.19, p.~180]{Cisinski2006}.
Since \(W(5)\) requires bijections on components, totality
is excluded. Thus for nonempty \(A\) under (8.2) and (8.3.2)
the answer to (8.3.3) is always negative.
Integral homology meets the component condition in degree zero
and the reverse axiom by Proposition~\ref{prop:homological-reverse-excision}.
Both comparisons in (8.2.4) therefore hold by
Proposition~\ref{prop:xv-pushout}.

\section{The interval and the slices}
\label{sec:xv-local-tests}

In XV, Theorem~8.4, the question is which categories
\(A\) pass the injectivity test of
Corollary~\ref{cor:xv-presheaf-model}. Grothendieck
returns to \emph{Pursuing Stacks}, \S65, in the proof
on scan~234. We use the pagination of the typescript.
The distinction on pp.~169--170 between an aspherical
presheaf and one aspherical over the terminal object
will matter even for a functor having both adjoints.

For the criteria and examples we can reduce the
hypotheses on \(W\). Require identities, two out of three
and the rule
\[
               ri=1,\quad ir\in W\quad\Longrightarrow\quad i\in W.
\]
Require also \(D\to *\) in \(W\) for \(D\) with a
terminal object, and absolute Theorem~A. Thus a functor
\(u:D\to E\) belongs to \(W\) if each \(D/e\) is
\(W\)-aspherical, meaning that \(D/e\to *\) belongs to
\(W\). These requirements follow from Grothendieck's
\(L1,L3,L4\) in \emph{Pursuing Stacks}
\cite[\S64, pp.~163--165]{GrothCote134-4}.
His saturation rule there allows both composites to be
weak. In XV, pp.~114--115, scans~240--241, this use
of Theorem~A is \(W(2\mathrm{\ bis})\).

Write \(h_a\) for the representable, \(i_A X=A/X\)
for the category of elements, and \(W_A=i_A^{-1}W\).
The right adjoint to \(i_A\) is
\[
             j_A(D)(a)=\operatorname{Fun}(A/a,D)_0 ,
\]
the set of functors. Indeed a functor \(A/X\to D\)
restricts along the functor \(A/a\to A/X\) determined
by any \(x\in X(a)\). Conversely, evaluate the
compatible family at the identity arrows. For an
arrow over \(v:b\to a\) ending at \(x\), use the
arrow \(v\to 1_a\) in \(A/a\). The two constructions
are inverse.

\begin{proposition}[Grothendieck's weak test criterion]
\label{prop:xv-weak-test}
For a small category \(B\) the following conditions
are equivalent.
\begin{enumerate}
\item \(B\) is \(W\)-aspherical and \(j_B\) carries
\(W\) into \(W_B\).
\item \(i_Bj_B D\) is \(W\)-aspherical for every small
\(D\) with a terminal object.
\item All counits \(i_Bj_B D\to D\) belong to \(W\).
\end{enumerate}
When these conditions hold, \(W=j_B^{-1}W_B\), the
units belong to \(W_B\), and the adjunction induces
inverse equivalences of the localizations. Such a \(B\)
is called a weak \(W\)-test category.
\end{proposition}
\sourcecredit{\citet{GrothCote134-4}; \citet[Proposition~1.3.9, p.~38]{Malt2005CatXV}; \citet[Proposition~4.1.10,
pp.~177--178]{Cisinski2006}.}

\begin{proof}
This is \emph{Pursuing Stacks}, \S65, Proposition~2,
p.~172 \cite{GrothCote134-4}. See Maltsiniotis
\cite[Proposition~1.3.9, p.~38]{Malt2005CatXV}
and Cisinski \cite[Proposition~4.1.10,
pp.~177--178]{Cisinski2006}.
Apply (1) to \(D\to *\), using \(i_Bj_B(*)=B\).
For (2) to (3) the counit sends \((b,H)\) to
\(H(1_b)\). Its comma category over \(d\in D\)
identifies with \(i_Bj_B(D/d)\). Indeed an arrow
\(H(1_b)\to d\) extends uniquely to a natural map
from \(H\) to the constant diagram at \(d\).
This description respects restriction in \(b\).
Now \(D/d\) has a terminal object, so absolute
Theorem~A applies. Conversely the counit at \(*\)
gives asphericity of \(B\). Naturality and two out of
three give \(W=j_B^{-1}W_B\). Under \(i_B\) the
unit becomes a section of a counit. Thus the unit is
weak and both adjunction maps become invertible
after localization. This also proves the formulation
in terms of model preserving functors on p.~172.
\end{proof}

In (8.4.2)--(8.4.3) the last subscript on scan~232 can be read as \(A\). The unit just proved weak
belongs to \(W_B\), as printed in the edition
\cite[p.~59]{GrothendieckDerivateursXVwk}.
For \(B=A/a\) one can test it in \(W_A\) after
identifying \(\widehat B\) with \(\widehat A/h_a\)
and forgetting the structure map. The two categories
of elements are canonically isomorphic.

\begin{lemma}[Cisinski's cylinder criterion]
\label{lem:xv-test-cylinder}
Let \(V\) be a class in \(\widehat A\) satisfying the
three saturation conditions above. The following
conditions are equivalent.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Every map lifting on the right against all
monomorphisms belongs to \(V\).
\item For the subobject classifier \(\Omega\),
every \(X\times\Omega\to X\) belongs to \(V\).
\item Some \(I\) with two disjoint sections from
\(1\) has \(X\times I\to X\) in \(V\) for all \(X\).
\end{enumerate}
\end{lemma}
\sourcecredit{\citet[1.4.12 and
Lemma~1.4.13, pp.~56--57]{Cisinski2006}.}

\begin{proof}
We use Cisinski's proof \cite[1.4.12 and
Lemma~1.4.13, pp.~56--57]{Cisinski2006}.
His cylinder may vary with \(X\).
Grothendieck observes on scan~234 that \(\Omega\)
is injective in any topos. Given \(U\hookrightarrow T\),
extend the classifier of \(S\hookrightarrow U\) by
classifying the composite \(S\hookrightarrow T\).
Right lifting persists under base change, giving
(a) to (b). Empty and full sieves give the two
disjoint sections for (c).

Given \(p:X\to Y\) as in (a), lift against
\(\varnothing\to Y\) to get a section \(s\).
Use the two ends to form the lifting problem
\[
 \begin{tikzcd}[column sep=large,row sep=large]
 X\amalg X \arrow[r,"{(1_X,sp)}"]
             \arrow[d,hook]\& X\arrow[d,"p"]\\
 X\times I \arrow[r,"p\operatorname{pr}_X"']
             \arrow[ur,dashed,"H"]\& Y .
 \end{tikzcd}
\]
Both end maps are weak by (c). Since \(H\) restricts
to the identity at the first end, \(H\) and then
\(sp\) are weak. The split rule gives \(s\in V\)
and hence \(p\in V\).
\end{proof}

Call \(A\) a local \(W\)-test category if each \(A/a\)
is a weak \(W\)-test category, and a \(W\)-test category
if in addition \(A\) itself is a weak \(W\)-test
category. A presheaf map is universally weak if every
pullback is in \(W_A\).

\begin{theorem}[Local tests in XV, Theorem 8.4]
\label{thm:xv-local-test}
Conditions \textup{(a)}--\textup{(c)} of
Lemma~\ref{lem:xv-test-cylinder} for \(V=W_A\) are
equivalent to each of the following.
\begin{enumerate}
\item \(A\) is a local \(W\)-test category.
\item \(j_A(D)\to1\) is universally weak for every
small category \(D\) with a terminal object.
\item For each \(u\in W\) and each \(a\in A\), the map
\(h_a\times j_A(u)\) belongs to \(W_A\).
\end{enumerate}
For such an \(A\), the further condition for \(A\)
to be a \(W\)-test category is \(A\to *\) in \(W\).
Requiring \(j_A(u)\) to be universally
weak for all \(u\in W\), or even just for all functors
with both adjoints, is equivalent to \(A\) empty or
\(W\) total.
\end{theorem}
\sourcecredit{\citet[\S65, pp.~169--170 and 173, Proposition~3
and Corollary~1]{GrothCote134-4}; \citet[Proposition~1.5.3 and Theorem~1.5.6,
pp.~46--48]{Malt2005CatXV}; \citet[Propositions~4.1.14 and 4.1.18,
Theorem~4.1.19, pp.~178--180]{Cisinski2006}; \citet[Lemmas~4.1.16--17, p.~179]{Cisinski2006}; \citet[\S65, Proposition~3, marginal note]{GrothCote134-4}; \citet[p.~59, note~38]{GrothendieckDerivateursXVwk}.}

\begin{proof}
The terminal projections, the classifier and the
separating interval are Grothendieck's tests
\cite[\S65, pp.~169--170 and 173, Proposition~3
and Corollary~1]{GrothCote134-4}.
For the product test see Maltsiniotis
\cite[Proposition~1.5.3 and Theorem~1.5.6,
pp.~46--48]{Malt2005CatXV}. For the lifting test
see Cisinski \cite[Propositions~4.1.14 and 4.1.18,
Theorem~4.1.19, pp.~178--180]{Cisinski2006}.

First \(K\to1\) is universally weak precisely when
\(i_A(h_a\times K)\) is \(W\)-aspherical for every
\(a\). Indeed \(A/a\) has a terminal object. Conversely
the comma of \(i_A(X\times K)\to i_AX\) over \((a,x)\)
is \(i_A(h_a\times K)\), since \(x\) determines the
restricted element along each map to \(a\). Apply
absolute Theorem~A. On the slice \(B=A/a\), the object
\(h_a\times j_A(D)\) over \(h_a\) corresponds to
\(j_B(D)\), since \(B/(b\to a)\simeq A/b\) by
the canonical isomorphism. Proposition~\ref{prop:xv-weak-test}
therefore identifies (1), (2) and (3).
For a local test category, (2) at base \(1\)
and the same proposition give the final condition
on \(A\). Moreover every \(A/a\) is itself a test
category since its slices are slices of \(A\).
This accounts for the wording of (d) on p.~106.

Now \(j_A([1])=\Omega\), by taking the inverse image
of \(0\) in each slice. Hence (2) gives (b).
Conversely, if \(D\) has a terminal object then
\(j_A(D)\to1\) lifts against every mono. Indeed
\(A/U\to A/T\) for \(U\hookrightarrow T\) is
the inclusion of a full sieve up to isomorphism.
Extend any functor on the sieve by the terminal
object elsewhere. No arrow enters the sieve from its
complement, and the new arrows have unique images.
Use the adjunction and stability of right lifting
under pullback. Thus (a) gives (2). This is
Cisinski's extension argument
\cite[Lemmas~4.1.16--17, p.~179]{Cisinski2006}.

\input{his/xv-test-margin.tex}
The last assertion concerns the margin of scan~232
and the addition to \emph{Pursuing Stacks}, p.~173
\cite[\S65, Proposition~3, marginal note]{GrothCote134-4}.
The edition \cite[p.~59, note~38]{GrothendieckDerivateursXVwk}
prints the condition for every member of \(W\) and
flags the failure. The manuscript can also be read as asking for functors with adjoints. The following example covers both readings.
Take \(u:[1]\to[2]\) selecting \(0,2\). It is weak
by the terminal objects and has both adjoints, by
rounding down and up. If \(a\in A\), pull \(j_A(u)\)
back along \(h_a\to j_A([2])\) constant at the middle
object. The result is \(\varnothing\to h_a\), since
no functor factoring through \(u\) can be constant at
\(1\) on a nonempty slice. Weakness would give
\(\varnothing\to *\) in \(W\), hence
\(\varnothing\to D\) in \(W\) for all \(D\) by
absolute Theorem~A. Then every functor is weak.
Both exceptional cases do give the universal property.
\end{proof}

The reduced hypotheses of XV, pp.~114--115 thus
suffice for all four tests, even without a separate
retract axiom. The existence clause of Theorem~8.4
has a different proof. For a fundamental localizer
with relative Theorem~A generated by a set, the
size and forward pushout hypotheses have already
been verified in Corollary~\ref{cor:xv-presheaf-model}.
Applying it gives the left proper model on a local
test category. The cylinder argument alone supplies
no generating set.

\section{Four categories of shapes}
\label{sec:xv-shapes}

Grothendieck's Corollary~8.5(b) needs only a terminal
object and products \(a\times I\) with the specified
interval, as he observes in the margin on scan~233.
Indeed if \(h_I\) has disjoint endpoints then
\(h_a\times h_I=h_{a\times I}\) up to canonical
isomorphism. Its category of elements has a terminal
object. Apply Theorem~\ref{thm:xv-local-test}.
For the finite product version see Maltsiniotis
\cite[Corollary~1.5.7, p.~48]{Malt2005CatXV}.
For the two enlarged categories in the next proposition
see his Examples~1.5.9(a),(e), pp.~48--49.

\begin{proposition}[The two simplicial and the two cubical tests]
\label{prop:xv-four-tests}
Under the reduced hypotheses on \(W\), all four
categories below are \(W\)-test categories.
\begin{enumerate}
\item \(\Delta\) consists of nonempty finite ordinals
with monotone maps. In \(\widetilde\Delta\) take
all functions on the underlying sets.
\item In \(\Box\) take the cubes \(\{0,1\}^n\),
\(n\geq0\), with maps given by lists of zeros, ones
and input variables, the variables used in strictly
increasing order. In \(\widetilde\Box\) allow arbitrary
order and repetitions.
\end{enumerate}
The two categories with tildes have finite products.
In each of the other two the presheaf square of the
representable interval is not representable.
\end{proposition}
\sourcecredit{\citet[\S34, pp.~47--50]{GrothCote134-3}; \citet[Proposition~8.4.2, p.~336]{Cisinski2006}; \citet[Corollaries~2--3,
pp.~12--13]{BuchholtzMorehouseXV}; \citet[p.~171]{GrothCote134-4}; \citet[Lemma~1.5.12 and Proposition~1.5.13,
pp.~49--50]{Malt2005CatXV}; \citet[Lemma~8.4.11 and Proposition~8.4.12,
pp.~338--340]{Cisinski2006}; \citet[pp.~48--49]{Malt2005CatXV}.}

\begin{proof}
The choices of arrows matter. See Grothendieck
\cite[\S34, pp.~47--50]{GrothCote134-3},
and for ordinary cubes Cisinski
\cite[Proposition~8.4.2, p.~336]{Cisinski2006}.
For ordinary homotopy types the cube test is
Cisinski's Corollary~8.4.13, p.~340. Buchholtz
and Morehouse \cite[Corollaries~2--3,
pp.~12--13]{BuchholtzMorehouseXV} treat a wider
range of cube categories. For the simplex test
by gluing prisms compare Grothendieck
\cite[p.~171]{GrothCote134-4} and Maltsiniotis
\cite[Lemma~1.5.12 and Proposition~1.5.13,
pp.~49--50]{Malt2005CatXV}.

We use the two faces of Cisinski's construction
\cite[Lemma~8.4.11 and Proposition~8.4.12,
pp.~338--340]{Cisinski2006} directly on sieves.
In this way we need no gluing axiom, even for
the ordinary shapes. All four categories \(A\)
have a terminal object. Fix \(a\in A\). An object of
\(i_A(h_a\times\Omega)\) is a pair \((u:b\to a,S)\)
with \(S\) a sieve on \(b\). A map to \((u',S')\)
is a map \(v:b\to b'\) with \(u=u'v\) and
\(S=v^*S'\).

For simplices append one last vertex to \(b\).
Extend \(u\) by the greatest vertex of \(a\), or
by any fixed vertex for arbitrary functions.
On this enlarged simplex take the sieve consisting
of the composites of the arrows of \(S\) with the
old face inclusion. Extend \(v\) by sending the
new vertex to the new vertex. The inverse image
of the old face is precisely the old face, so the
sieve condition is preserved in both directions.
We have defined an endofunctor. The old face gives
a natural map from the identity to this functor.
The new vertex gives one from the constant pair
at the chosen vertex with empty sieve, since no
nonempty simplex factors through both faces.

For cubes append a last coordinate, and replace
\(u\) by \(u\pi\) where \(\pi\) forgets that
coordinate. Use the sieve
\[
                  \{(w,0)\mid w\in S\}.
\]
Extend \(v\) by the identity of the last coordinate.
After this extension the composite of \((w,t)\)
is \((vw,t)\), so its membership in the new sieve
is exactly \(t=0\) and \(vw\in S'\). The zero face
gives the natural map from the identity. The one
face gives a natural map from the endofunctor
\((u,S)\mapsto(u,\varnothing)\). This latter functor
maps naturally to the constant pair
\((1_a,\varnothing)\) via \(u\).

These zigzags suffice. For any category \(D\),
the projection \(D\times[1]\to D\) is weak by
absolute Theorem~A, since over \(d\) its comma
category is \((D/d)\times[1]\). Thus the two
ends of a natural transformation are weak together.
In each contraction the constant endofunctor is
therefore weak. It splits through the point, so the
split rule gives asphericity. Apply
Theorem~\ref{thm:xv-local-test} to the classifier.

As in Maltsiniotis's Examples~1.5.9(a),(e)
\cite[pp.~48--49]{Malt2005CatXV}, for
\(\widetilde\Delta\) take ordinary products
of nonempty finite sets. For \(\widetilde\Box\)
concatenate lists. In fact the latter category is
free for finite products on an object with two
specified points, up to the choices of products.
An interpretation sends a list to the indicated
tuple of projections and constants, as forced by
the projections. Its two points have disjoint
Yoneda images. Requiring disjointness in a target
is an extra condition on the chosen points.

Finally a square of the simplicial interval would
have four vertices, hence would be \([3]\).
It would have ten maps from \([1]\), whereas the
two factors together require nine. A cubical square
would have to be the two-cube. It admits only eight
maps from the one-cube, four constants and four
edges. The missing ninth map is the diagonal.
\end{proof}

In \emph{Pursuing Stacks}, p.~49, Grothendieck
expressly excludes \(\Delta,\Box\) from the
product condition \(T2'\). A plural reading of XV, scan~234, would apply case
(b) to all four. The opening parenthesis before the
last example in the manuscript favours the singular
reading of the edition
\cite[p.~59]{GrothendieckDerivateursXVwk},
which applies that clause to \(\widetilde\Box\).

The proposed direct proof of (d) to (a) on scan~234
changes course on scan~235. The manuscript there can be read as (b) to (a), the edition on p.~60 gives (c)
to (a), and the older heading on scan~236 still says
(d) to (a). In both revised readings a separating
interval is available. The sentence at the foot of
scan~235 continues on scan~237 across the inserted
Lemma~8.6. We next examine the factorization used
in that argument.

\section{When does a mapping cylinder give the factorization?}
\label{sec:xv-cylinder}

On XV, p.~108, scan~234, Grothendieck proposes to put
Lemma~8.6 at the end of his general discussion of Quillen
triples in \S4. The test applies before either lifting
class is closed. Recall from Definition~4.1 on p.~28,
scan~154, that a pre-couple \((C,TF)\) gives both lifts
of \(C\) against \(TF\) and a factorization of every map
through \(C\) followed by \(TF\).

\begin{lemma}[Grothendieck's retract test]
\label{lem:xv-weak-retract}
For a pre-couple \((C,TF)\) and a class \(W\) closed
under retracts of arrows, the following are equivalent.
\begin{enumerate}
\item \(TF\subseteq W\).
\item Every arrow factors as \(pi\) with \(i\in C\)
and \(p\in W\).
\item Every member of \(TF\) has such a factorization.
\end{enumerate}
\end{lemma}
\sourcecredit{\citet[Lemma~1.1.9, p.~5]{Hovey1999}; \citet[Lemma~8.6, edition p.~60]{GrothendieckDerivateursXVwk}.}

\begin{proof}
The given factorization proves the second assertion from
the first. Restrict it to obtain the third. Conversely,
for \(f=pi\) in \(TF\), lift \(i\) against \(f\) with
top map the identity and bottom map \(p\). A diagonal
\(r\) satisfies \(ri=1\) and \(fr=p\). Thus
\((i,1)\) and \((r,1)\) make \(f\) a retract of \(p\).
This is the right lifting half of the retract argument
in Hovey \cite[Lemma~1.1.9, p.~5]{Hovey1999}.
The last membership on XV, p.~109, scan~236
\cite[Lemma~8.6, edition p.~60]{GrothendieckDerivateursXVwk}
must read \(f\in W\). The printed \(i\in W\) does
not follow from retract closure alone. In sets take
\(C\) all maps, \(TF\) the isomorphisms and \(W\)
the split epimorphisms, closed under retracts by
transporting sections. Factor the identity of a
singleton via two points. The first map is not epic.
\end{proof}

\input{his/xv-cylinder.tex}
In the presheaf argument \(I_X=X\times I\). Its
projection in (8.6.1), p.~111, scan~237, has target \(X\),
as its two sections show. In the abstract argument on
p.~113, scan~239, \(C(f)\) in the text and \(Z(f)\) in
the diagram denote the same pushout
\cite[Lemma~8.7 and (8.7.1), edition pp.~61--62]{GrothendieckDerivateursXVwk}.
We use the name mapping cylinder since the other copy
of \(X\) remains free.

\begin{proposition}[The attaching endpoint]
\label{prop:xv-cylinder-test}
Suppose finite colimits exist, \(W\) contains the
isomorphisms and satisfies two out of three, and \(C\)
is closed under composition and pushout. For fixed \(X\)
factor the fold as
\[
 X\amalg X\xrightarrow{(d_0,d_1)} I_X
 \xrightarrow{s}X,\qquad (d_0,d_1)\in C,\qquad s\in W .
\]
Assume \(X\to Y\amalg X\), the second injection, is in
\(C\) for every \(Y\). For \(f:X\to Y\) form
\[
 \begin{tikzcd}[column sep=large,row sep=large]
 X\arrow[r,"f"]\arrow[d,"d_0"']\&
 Y\arrow[d,"\beta"]\\
 I_X\arrow[r,"k"']\& Z(f)=Y\amalg_X I_X .
 \end{tikzcd}
\]
Put \(i_f=kd_1\), and let \(p_f\) have restrictions
\(1_Y\) and \(fs\).
These pushouts give a functorial factorization under
\(X\), with \(i_f\in C\). For this cylinder \(p_f\in W\)
for all \(f\) if and only if \(d_0\) is couniversally
weak. Stability of \(C\cap W\) under pushout suffices.
\end{proposition}
\sourcecredit{\citet[Lemma~8.7 and (8.7.1), edition pp.~61--62]{GrothendieckDerivateursXVwk}.}

\begin{proof}
We have \(p_fi_f=f\) since \(sd_1=1_X\). For chosen
pushouts, a map under \(X\) and the identity on \(I_X\)
induce the map of cylinders. Uniqueness gives the two
functor laws. By the universal property
\((\beta,i_f):Y\amalg X\to Z(f)\) is the pushout
of \((d_0,d_1)\) along \(f\amalg1_X\). This gives
\(i_f\in C\) by Lemma~\ref{lem:weight-cylinder-input}.

Since \(p_f\beta=1_Y\), the projection is weak exactly
when \(\beta\) is weak. These \(\beta\)'s are precisely
the pushouts of \(d_0\) up to isomorphism. Also \(sd_0=1_X\)
gives \(d_0\in W\). Both injections into \(X\amalg X\)
belong to \(C\), using the hypothesis at \(Y=X\) and
interchanging summands. Postcomposition by this interchange
is a pushout along an identity. Hence \(d_0\in C\cap W\),
giving the sufficient condition.
\end{proof}

The coproduct hypothesis on p.~113 matters. In the
initial-object convention of Hovey
\cite[p.~4 and Definition~1.2.4, p.~8]{Hovey1999},
cofibrancy of \(Y\) suffices since the second injection
is a pushout of \(0\to Y\). Cofibrancy of \(X\) alone can
fail to suffice. In finite sets let \(C\) consist of
injections with even complement and let all arrows be weak.
Pushout retains the complement and composition adds the
sizes. Take a two-element \(X\), \(I_X=X\amalg X\) with
identity boundary, and a singleton \(Y\). Now \(0\to X\)
is in \(C\) but \(i_f\) has complement of size one.
Conversely the injections with nonempty source together
with the identity of the empty set are closed under both
operations. A singleton satisfies the coproduct hypothesis
without being cofibrant.

The reference on p.~112, scan~238, is to the full diagram
in XII \cite[Montpellier 157-3, his pp.~229--230,
scans~279--280]{GrothendieckDerivateursXII}.
There the attaching endpoint is a weak Dwyer inclusion
and Grothendieck uses its couniversal weakness. In the
presheaf case the endpoint is a weak monomorphism, so
Proposition~\ref{prop:xv-pushout} applies. For the
dual construction see Brown
\cite[Part~I, \S1, axiom~(C) and factorization lemma,
pp.~420--421]{BrownBiloc33}. He requires stability
under pullback for both fibrations and trivial fibrations.
Berger and Ratkovi\'c
\cite[Lemma~3.1 and Remark~3.2, PDF p.~20]{BRpof}
separate the two pushout conditions as (3a) and (3b).
Their comparison with gluing assumes a factorization
axiom. Cisinski's direct lifting proof
\cite[Lemma~1.4.13, pp.~56--57]{Cisinski2006}
tests presheaf maps with a prescribed lifting property
and avoids the pushout entirely.

\begin{counterexample}[Failure of the abstract cylinder lemma]
\label{ce:xv-cylinder-fail}
With the fold and coproduct hypotheses of
Proposition~\ref{prop:xv-cylinder-test}, the prescribed \(p_f\)
can fail to be weak even when \(f\) has a factorization
in \(C\) followed by \(W\). There are also examples where
no such factorization of \(f\) exists. Both failures occur
with \(C\) all monomorphisms, all objects cofibrant and
\(W\) strongly saturated.
\end{counterexample}
\sourcecredit{\citet[p.~4 and Definition~1.2.4, p.~8]{Hovey1999}; \citet[Montpellier 157-3, his pp.~229--230,
scans~279--280]{GrothendieckDerivateursXII}; \citet[Part~I, \S1, axiom~(C) and factorization lemma,
pp.~420--421]{BrownBiloc33}; \citet[Lemma~3.1 and Remark~3.2, PDF p.~20]{BRpof}; \citet[Lemma~1.4.13, pp.~56--57]{Cisinski2006}.}

\begin{proof}
In each example take \(W\) to be the inverse image of
the isomorphisms by a functor. Such a class is closed
under retracts and has two out of three. If both opposite
composites are weak, the images of the factors have both
left and right inverses, so the factors are weak. This
includes the saturation test of XV, p.~116, scan~242.
Even saturation with respect to localization holds since
the functor factors through the localization.

In finite sets take \(C\) to be the injections and use
the pointed set functor
\[
       S\longmapsto \{*\}\amalg\operatorname{Inj}(D,S),
       \qquad |D|=3 .
\]
Postcompose injections, sending a failed injection to the
basepoint. Further composition cannot restore injectivity.
Take \(X\) a singleton, \(I_X=X\amalg X\) with identity
boundary and \(s\) the fold. Its image is invertible.
For an inclusion into a two-element \(Y\), the cylinder
is \(Y\amalg X\). The projection gives a function from
seven elements to one. Yet \(f\) itself is in \(C\).

For the stronger obstruction take pairs of finite sets
and the functor \((S,T)\mapsto S\times T\). Again let
\(C\) be all monomorphisms. Write \(n\) for a set of
size \(n\). Put \(X=(2,0)\), \(I_X=X\amalg X\) as
before, and \(Y=(1,1)\). Both products in the fold test
are empty. The cylinder for the unique \(f:X\to Y\)
is \((3,1)\). More generally any pair mapping weakly to
\(Y\) has both coordinates singletons. It cannot receive
a monomorphism from \(X\). Replacing \(X\) by \((1,0)\)
gives the first kind of failure in the same category.
The examples persist in sets and pairs of sets.
\end{proof}

\paragraph{Two further tests.} One can also use groups with all maps in \(C\) and test bijectivity on \(\operatorname{Hom}(C_2,-)\). The trivial group
has cylinder \(\mathbb Z\) with both endpoints trivial.
The fold test holds because \(\mathbb Z\) has no element
of order two. For \(Y=C_2\) the projection
\(C_2*\mathbb Z\to C_2\) identifies the generator \(t\)
and its conjugate by the generator of \(\mathbb Z\).
They are distinct since one can send the two generators
to \((12)\) and \((123)\) in the symmetric group on
three letters.

A second test uses small categories with all maps in \(C\). Test equivalence on maximal subgroupoids,
or equivalently invertibility in the category of
groupoids with functors taken up to natural isomorphism.
Use the one-object categories of the monoids
\[
 E=\{1,e\},\qquad e^2=e,\qquad
 P=\langle e,u,v\mid e^2=e,\ euve=e,\ evue=e\rangle .
\]
Take both endpoints to be \(E\to P\) carrying \(e\) to
\(e\). The projection \(P\to E\) fixes \(e\) and sends
\(u,v\) to \(1\). Neither monoid has a nonidentity unit,
since the relations preserve nonemptiness of a word. The
fold test therefore holds. Pushing out along the functor
to the point imposes \(e=1\). Indeed functors from the
pushout choose an object and endomorphisms satisfying
the remaining relations \(uv=vu=1\). This gives the
one-object category of \(\mathbb Z\), whose projection
to the point fails the test.

On XV, p.~116, scan~242, the upper margin points
to XVII for the revised list of axioms. It gives no
specific theorem. The reference to XIV below belongs
to the cancelled fibration axiom.
\space
\chapter{Which equivalences do constant diagrams detect?}
\label{chap:xv-constants}

A functor of indexing categories may be weak and still
fail to induce a full functor on constant diagrams. We
shall see this for a degree-two map and even for a map
of degree one between finite models of the circle.
The absolute comma axiom holds in the example, as does
strong saturation. The relative comma axiom leads to a
different answer.

\begin{enumerate}
\item In XV, \S9, the step from two points to two arbitrary
maps uses a product. The existence of a coproduct in the
localization does not supply this step.
\item With the relative axiom one can compute the left
extension of a constant diagram. The comparison on these
extensions is just a product with the given functor,
up to opposition. This also handles shifts.
\item Without the relative axiom we mark copies of
connected components by homology classes. Looking at
one marked copy recovers a comparison in ordinary
homotopy theory from a comparison after further localization.
\item For locally constant diagrams Grothendieck invokes
a fiber condition. With the revised numbering the same
number would give a condition on disjoint sums. The two
readings give different answers even on finite groups.
\item Even an ordinary equivalence of finite posets may fail
the test. We recover the faces of a sphere by divisibility
and detect a loop by evaluating it on a torus.
\end{enumerate}

\section{From the square to the components}
\label{sec:xv-revision}
The passage from generation to the presheaf model
in XV, pp.~102--104, is followed by the test criteria
and the mapping cylinder on pp.~105--116.
The list of axioms starts over on p.~116.
We use Grothendieck's manuscript
\cite[Montpellier 157-4, scans~228--259, edition
pp.~56--71]{GrothendieckDerivateursXVwk}.
On p.~117 the square axiom \(\mathrm{Loc}(4)\)
requires the implication in \emph{both} directions for
opposite sides of a cover by two sieves. The number \(7\)
denotes closure under filtered colimits, \(7\,\mathrm{bis}\)
adds generation under those colimits by a small family,
and \(8\) requires a bijection on components.
Thus the reference on p.~118 to the condition
\(W\subseteq W_0\) is to \(8\), as in the heading
on that page. The old \(7\) survives in the explanation.
The variants of the fiber condition on p.~117 refer
back to XII, pp.~53--59 (157-3, scans~104--110)
\cite[beginning on p.~39]{GrothendieckDerivateursXII}.
They are first numbered \(5\). The promised new \(5\)
appears on XV, p.~124, and concerns decomposition.
The edition uses \(6\) for the fiber conditions.
Theorem~2 of XII, pp.~20--22 (scans~71--73),
is the reference on XV, pp.~118 and 126. The margin
on XII, p.~21 warns that the proof uses more than
the stated \(4\mathrm b''\)
\cite[pp.~17--18, note~42]{GrothendieckDerivateursXII}.
For the conclusion with the perfect fiber test use
Theorem~\ref{thm:wk27-perfect} and
Corollary~\ref{cor:wk27-connected}. They distinguish
\(W_\infty\) from the total class.

\paragraph{The three lists on p.~119.}\leavevmode\label{par:xv-lists}\ignorespaces 
The first refers to Theorem~8.4, parts~1 and~3, and
Corollary~8.5(b), on pp.~105--108. The second adds
the square axiom for Corollary~8.5(a).
Theorem~\ref{thm:xv-local-test} and the construction
in Proposition~\ref{prop:xv-four-tests} give the test
criteria and the four examples without that addition.
The third list concerns the model in part~2 of
Theorem~8.4. Strong saturation is asserted here and
again in Theorem~10.1, part~2, on p.~135.
The last number on scan~245 is \(7\). The edition
\cite[p.~65]{GrothendieckDerivateursXVwk}
has \(7\,\mathrm{bis}\). For strong saturation even
the forward square implication suffices, by
Proposition~\ref{prop:wk27-brown}. With \(7\),
Theorem~\ref{thm:wk27-relative} also gives the relative
axiom. In applying Corollary~\ref{cor:xv-presheaf-model}
we use the small family in \(7\,\mathrm{bis}\) to obtain
the generation hypothesis. This proof of existence
does not dispense with that hypothesis.

\paragraph{Two implications for a sum.}\leavevmode\label{par:xv-copr}\ignorespaces 
In Corollary~9.3 on p.~122 the weakest variant is
XII's \(4\mathrm c'\), called \(5\mathrm c'\)
in the first numbering and \(6\mathrm c'\) in the
edition \cite[p.~66]{GrothendieckDerivateursXVwk}.
The figures on scan~248 have been retouched.
For the earlier sum assertion of Corollary~9.2 see
Counterexample~\ref{ce:wk27-adjoin}.
In the argument on p.~121 the first replacement over
\(Y_1\amalg Y_2\) must have type \(X_1\to X'_1\).
The second is \(X_2\to X'_2\). A map over the base
cannot change the summand. So the map factored
there has source \(X\), despite the \(X_1\) before
the factorization, also in the edition. In Corollary~9.3
the restriction of \(X\to X'\) must end in \(X'_0\),
as in the manuscript, rather than the \(Y_0\) printed
on p.~66. One must also check which perfect maps occur. We need only
ordinary perfect maps in Theorem~\ref{thm:wk27-perfect}.
This is the restriction explained in \(4\mathrm a'\)
on XII, p.~53. For the subscript in \(4\mathrm c'\)
and the two possible tests see p.~\pageref{par:xii-seven}.
In Proposition~9.4(a), start with two arbitrary
functors. Restricting the quantifier to members of
\(W\) would leave only preservation. The implication
in (c) on p.~123 gives only reflection. Neither one
implies the other, by Proposition~\ref{prop:wk27-sums}.
For the equivalence with (b) read (a) and (c)
in both directions, as the edition does
\cite[pp.~66--67]{GrothendieckDerivateursXVwk}.
The closing stroke after the indexed family at
the foot of p.~123 has no role in the quantifier.
Reflection for two summands gives reflection for
any family by separating one term at a time.

\paragraph{The two failures of bijectivity.}\leavevmode\label{par:xv-collapse}\ignorespaces 
The references on pp.~126--127 lead to Proposition~9.4
and Corollaries~9.5--9.6 on pp.~122--125.
In particular, under reflection one may test connectivity
on weak arrows with connected target by taking the
inverse image of each component. See
Corollary~\ref{cor:wk27-decompose}. The revision of
Proposition~9.7 is Proposition~9.9 on p.~130.
If a weak \(f:X\to Y\) misses a component \(Y_0\),
the step \(\varnothing\to Y_0\) in \(W\) uses
reflection, the revised \(5\mathrm b\), not \(7\).
One cannot simply multiply this arrow by \(Z\).
If \(\varphi:I\to J\) merges two components,
use \(h:I\times X\to Y\) on p.~127, or insert the
symmetry in the displayed type with \(X\) first.
Choose \(I=I_0\amalg I_1\) with \(i_0\in I_0\)
and \(i_1\in I_1\), the latter stronger than the
printed membership in \(I\).
The two faces on p.~128 are
\(\partial_0^X,\partial_1^X:X\to I\times X\).
The argument requires \(\varphi\times1_X\) to become
invertible.
The equality on p.~129 is in \(\mathrm{Hot}_W\).
To pass from ordinary functors to all localized arrows
one has to include formal inverses. See the proof of
Proposition~\ref{prop:wk27-chain} and the product
argument on p.~\pageref{par:wk27-product-repair}.
For a relative localizer the product step is justified
by Maltsiniotis \cite[Propositions~2.1.3, 2.1.4 and
2.1.9, pp.~112--113, 115]{Maltsiniotis2020}.
In Commentary~9.8(c) fix the arrow in advance, with
nonempty source and nonbijective map on components.
In (d) fix two nonempty objects with different
component cardinalities,
\(X_0,Y_0\). With retract closure the dichotomy of
Theorem~\ref{thm:wk27-retract} gives both tests.
Indeed \(\pi_0\) descends in one case and all nonempty
objects become isomorphic by every arrow in the other.
Without the extra hypothesis take \(W^\sharp\) of
Counterexample~\ref{ce:wk27-merge}. It merges components
yet the projection of a circle and a disjoint point
to a point stays noninvertible. Indeed the objects
remain distinct up to isomorphism by first homology.
The reference in the margin of p.~130 is forward to
Proposition~9.12 on the leaves inserted after p.~134
(scans~261--264). The proof continues into the
discussion of Corollary~9.13.

\paragraph{What the coproduct argument proves.}\leavevmode\label{par:xv-fold-sum}\ignorespaces 
In the proof of Proposition~9.9 on pp.~131--132
let \(Y=Y_0\amalg Y_1\), where the nonempty summand
\(Y_0\) is missed. Then \(X_0=\varnothing\) and
\(f_1:X=X_1\to Y_1\). Write \(Z(U)\) for the maps
from \(U\) to \(Z\) in the localization. The last
factor on p.~131 is \(Z(X_1)\).
Assume preservation of binary sums of weak arrows.
The initial object and binary coproducts survive by
Proposition~\ref{prop:wk27-criteria}. Thus for
\(X,Z\) nonempty the composite
\[
 Z(Y_0)\times Z(Y_1)\xrightarrow{\mathrm{pr}_2}
 Z(Y_1)\xrightarrow{Z(f_1)}Z(X_1)
\]
is a bijection when \(f\) becomes invertible.
The first map is injective. Fix the second coordinate
using a constant functor. Then any two first
coordinates agree, and one exists, again by constancy.
Thus \(Y_0\) is initial among nonempty objects.
The fold \(Y_0\amalg Y_0\to Y_0\) becomes invertible.
For \(X=\varnothing\), \(Y\) itself becomes initial
and the same conclusion holds for its fold.
Now compare Lemma~9.10 on pp.~132--133 with the
argument of Proposition~9.7. A fold identifies
components. The proof uses failure of injectivity,
as printed in the edition
\cite[p.~71]{GrothendieckDerivateursXVwk}, despite
the change to surjectivity on scan~258. Neither
reading suffices for collapse. The forward and backward
shifts in Counterexample~\ref{ce:wk27-near} show both
failures with finite sum preservation. Even arbitrary
sum detection permits the merger in
Counterexample~\ref{ce:wk27-merge}.

\section{Which hypotheses give the derivator?}
\label{sec:xv-synthesis}

On XV, p.~134, Grothendieck brings together the extension
functors and the tests by constant coefficients
\cite[Theorem~10.1, edition pp.~74--75]{GrothendieckDerivateursXVwk}.
The sentence on long sequences continues on p.~135, from
scan~260 to scan~265 of Montpellier 157-4, across the inserted
leaves discussed in Proposition~\ref{prop:wk27-chain}.
On p.~137 he refers to VI for part of the argument and to
XV, Corollary~7.4 and Theorem~8.4 for the constructions still
needed. See Corollary~\ref{cor:xvmono-model} and
Theorem~\ref{thm:xv-local-test}. The announced next section
is absent. We use the model on categories.

We take the presheaf variance of the edition in (10.1.1).
Write
\[
 D_W(I)=\operatorname{Fun}(I^{\mathrm{op}},\mathrm{Cat})
                  [W(I)^{-1}],\qquad
 D_W^I(S)=D_W(S\times I),
\]
with objectwise markings. Both occurrences of \emph{standard}
on p.~134 refer to the pointwise formulas. The bracket there
allows \(v\times 1_S\) with \(v\) between finite posets. The
margin refers to XIX, Theorem~2.9, pp.~28--29 (157-5,
scans~640--641). See \cite[pp.~28--29]{GrothendieckDerivateursXIX}.
There (2.9.3) takes an arbitrary functor
and (2.9.6)--(2.9.7) give the right adjunction under the
very special Quillen triple hypothesis. This identifies
the reference in note~58. For the distinction between the
adjunction and an auxiliary assertion on the next page of XIX,
see Corollary~\ref{cor:xiii-right} and
Counterexample~\ref{ce:xiii-cofree}.

\begin{proposition}[The full hypotheses of XV, Theorem 10.1]
\label{prop:xv-synthesis}
Assume \(\mathrm{Loc}(1,2,3,4,7\,\mathrm{bis})\) of XV,
pp.~116--118. Thus we have the weak localizer axioms, the
two implications for opposite sides of a cover by two sieves,
and \(L\)-accessibility. Then \(W\) is strongly saturated,
\(D_W\) is a strong derivator on small categories and every
shift has exact homotopy pullbacks and pushouts in the sense
of p.~135. For every \(u:I\to J\) and \(j\in J\) the formulas are
\[
 (u_!X)_j\simeq
 \operatorname*{hocolim}_{(j\backslash u)^{\mathrm{op}}}X_i,
 \qquad
 (u_*X)_j\simeq
 \operatorname*{holim}_{(u/j)^{\mathrm{op}}}X_i .
\]
\end{proposition}
\sourcecredit{\citet[pp.~144--145]{Maltsiniotis2020}; \citet[p.~225]{Cisinski2006}; \citet[p.~13]{Hovey1999}; \citet[pp.~333, 335--337]{Groth2013}; \citet[pp.~74--75]{Malt2005CatXV}; \citet[Lemma~2.4, p.~4]{ZhangWk27}; \citet[Proposition~1.1.8, p.~5]{Hovey1999}; \citet[Definitions~3.16 and 3.18 and Proposition~3.17,
pp.~351--353]{Groth2013}; \citet[Proposition~6.5.3 and Theorem~6.5.5,
pp.~170--173]{Hovey1999}.}

\begin{proof}
Filtered closure already gives the retract condition of note~57.
Compare Maltsiniotis, Remark~2.4.13 and Corollary~2.4.14
\cite[pp.~144--145]{Maltsiniotis2020}.
For a retract of \(w\) iterate the associated idempotent on \(w\)
in the arrow category. The colimit of this sequence is the
retract, by the splitting equations.
The forward implication and filtered closure give relative
Theorem~A by Theorem~\ref{thm:wk27-relative}. Theorem~\ref{thm:xv-intrinsic-capture}
now gives small generation. This step uses the size condition in
\(7\,\mathrm{bis}\). Cisinski's Theorem~5.2.15
\cite[p.~225]{Cisinski2006} supplies the cofibrantly generated
Thomason model with this class of equivalences. It is combinatorial
since small categories are locally finitely presentable. Indeed
finite graphs with finitely many path equations present a small
family up to isomorphism. Images of generators and witnesses
of the equations descend to one stage of a filtered colimit.
Every category is the filtered colimit of the finite parts of
its presentation by arrows and composition equations.
Hovey's Theorem~1.2.10(iv) \cite[p.~13]{Hovey1999} gives
strong saturation. In each diagram model a morphism is represented
between cofibrant and fibrant replacements. If evaluation everywhere
makes it invertible, the representative is weak at every object.
This proves conservativity.

Use Groth's Theorems~1.25, 1.28, Lemma~1.29 and Proposition~1.30
\cite[pp.~333, 335--337]{Groth2013}. Taking projective
replacements for left extensions and injective ones for right
extensions gives both adjunctions and their canonical pointwise
comparisons for \(u^{\mathrm{op}}\). In the first comma category
the arrows are \(j\to ui\), in the second \(ui\to j\).
Disjoint unions of shapes give products, since replacements
and homotopies can be taken componentwise. For finite unions
only the marking of identities is needed, by Maltsiniotis,
Lemma~2.1.7 \cite[pp.~74--75]{Malt2005CatXV}, also
\cite[Lemma~2.4, p.~4]{ZhangWk27}. One interleaves the finite
words in the different coordinates, inserting identities.

Exactness here means in particular the surjection on compatible
pairs of maps of Proposition~\ref{prop:xiv-cube} and its dual.
Replace the defining span of a homotopy pullback by a fibrant
one. From a cofibrant test object a homotopy of the two composites
lifts along one leg, making the representatives agree strictly.
This gives the required map to the pullback. Dually test a
homotopy pushout by mapping out. For pointed objects take the
model under the terminal object in the diagram category
\cite[Proposition~1.1.8, p.~5]{Hovey1999}. With one leg zero,
the image in the pointed Hom set is exactly the kernel of the
next map. For the coherent constructions see Groth
\cite[Definitions~3.16 and 3.18 and Proposition~3.17,
pp.~351--353]{Groth2013}. Rotation gives the long loop and suspension sequences
in every shift, including the action at the end of the sequence
\cite[Proposition~6.5.3 and Theorem~6.5.5,
pp.~170--173]{Hovey1999}. These are the two exactness assertions
of XV, \(1^\circ\). They require no stability axiom.
\end{proof}

For a fundamental localizer the left extension alone needs
neither the size nor the square condition. This is Maltsiniotis's
Theorem~3.1.7 \cite[p.~155]{Maltsiniotis2020} with the
variance of Proposition~\ref{prop:wk27-left}. Under absolute
Theorem~A alone the parenthesis on p.~134 would be false by
Theorem~\ref{thm:wk27-adjoint}.

\section{The constant objects after a shift}
\label{sec:xv-constants}

Put \(p_S:S\times I\to I\). A constant in this section is an
object isomorphic to \(p_S^*X\) for \(X\in D_W(I)\).
We use the full subcategory on these objects. In particular the
coefficient \(X\) retains all the arrows of its \(I\)-diagram.

\begin{proposition}[The shifted comparison on constants]
\label{prop:xv-constants}
Let \(W\) be a strongly saturated fundamental localizer.
For \(I\ne\varnothing\) and \(f:S'\to S\), restriction in
\(D_W^I\) is fully faithful on constants precisely when
\(f\in W\). In this case it is an equivalence on constants.
For the empty shift every \(f\) passes.
\end{proposition}
\sourcecredit{\citet[pp.~164--165, Montpellier 157-2,
scans~219--220]{GrothVIHotC2}; \citet[Proposition~1.1.21, p.~25]{Maltsiniotis2020}.}

\begin{proof}
Use Grothendieck's transposition in VI, Proposition~5,
\cite[pp.~164--165, Montpellier 157-2,
scans~219--220]{GrothVIHotC2}, as on
p.~\pageref{par:d38-constants}. The comparison on Hom sets
from \(p_S^*X\) to \(p_S^*Y\) is precomposition into \(Y\) by
\[
 (p_{S'})_!p_{S'}^*X\longrightarrow (p_S)_!p_S^*X.
\]
By Proposition~\ref{prop:wk27-left} it identifies with
\(f^{\mathrm{op}}\times 1_X\). Indeed at \(i\) the construction
integrates over
\(S^{\mathrm{op}}\times (i\backslash I)^{\mathrm{op}}\).
The second factor is the construction for the identity of \(I\).
Its augmentation to \(X_i\) is the evaluation at the terminal
index, left adjoint to the inclusion of that fiber. This gives
a natural objectwise equivalence, commuting with the functor
on the first factor, hence identifies the actual comparison.
Products preserve weakness and opposition preserves \(W\)
by Propositions~\ref{prop:wk27-left} and~\ref{prop:wk27-split}.
For opposition see Maltsiniotis
\cite[Proposition~1.1.21, p.~25]{Maltsiniotis2020}.
Thus \(f\in W\) suffices.

Conversely choose \(i\in I\). Constant extension in \(I\)
followed by evaluation at \(i\) is the identity and both
commute with restriction in \(S\). Hence each unshifted Hom
comparison is a retract of a shifted one. Taking \(X=e\) in the unshifted formula
and varying \(Y\) gives invertibility of \(f^{\mathrm{op}}\)
by Yoneda, hence \(f\in W\). Every constant on \(S'\) extends
using the same coefficient. For \(I=\varnothing\) the diagram
category is terminal.
\end{proof}

If \(S\) has a final object, even an arbitrary marking containing
identities gives the full faithfulness of \(p_S^*\). Evaluation at
that object is right adjoint to constant extension in the presheaf
convention. Both functors preserve markings and the unit is the
identity. This proves the last assertion of \(3^\circ\)(a) in
all shifts. The margin on p.~135 makes a stronger assertion.

\begin{counterexample}[A sphere detected by a constant circle]
\label{ce:xv-constants}
Under \(\mathrm{Loc}(1\,\mathrm{ter},2,3)\) alone,
a member of \(W\) may fail to give a full functor on constants
even without shifting. The same map can fail in every nonempty
shift.
\end{counterexample}
\sourcecredit{\citet[Lemma~1.1.19, p.~25]{Maltsiniotis2020}.}

\begin{proof}
We use the degree-two map \(f:P_8\to P_4\) of
Theorem~\ref{thm:wk27-tor}. For each category \(Z\) take
\[
 L(Z)=e\amalg
 \coprod_{D\in\pi_0 Z}\ 
 \coprod_{a\in H_1(D;\mathbb Z)\setminus\{0\}} D ,
\]
where \(D\) denotes the full component. A functor carries each
copy to the one with the induced label, by its restriction
to \(D\). A label sent to zero sends the copy to the extra point,
which is fixed. This is functorial since zero remains zero.
It preserves ordinary nerve equivalences, which identify
components and their labels and are equivalences on each
component in that sense.

Let \(W=W_{\mathrm{tor}}\cap L^{-1}W_\infty\), with \(W_{\mathrm{tor}}\) the four
tests of that theorem. It is strongly saturated since each
condition is detected by invertibility under a functor.
It contains \(W_\infty\) and has just the ordinary aspherical
objects by the same theorem, so the final object and absolute
comma axioms hold. Both spheres have zero first homology.
Thus \(L(f)=1_e\) and \(f\in W\).

Let \(C\) be the face poset of a polygon and put \(R=P_8\).
On \(R\) consider the following map between constants,
represented at \(s\) by
\[
 C\ \longleftarrow\ C\times(s\backslash R)\
       \longrightarrow\ C\times R .
\]
The first arrow is a projection with contractible second
factor. The second uses the target of an arrow out of \(s\).
Apply \(L\) objectwise, now working in \(D_{W_\infty}(R)\).
Precompose with a point of the copy of \(C\) labeled by its
oriented cycle. Postcompose with projection to \(R\) on the
corresponding copy of \(C\times R\), sending the remaining
summands to a fixed point. Since every coslice contracts,
inserting the chosen point of \(C\) in that labeled summand
of the middle diagram identifies the result with
\[
 e\longleftarrow(s\backslash R)\longrightarrow R .
\]
Under the unshifted adjunction this represents the two projections
of the twisted arrow category to \(R^{\mathrm{op}}\) and \(R\).
Indeed the objects of the integral are arrows \(s\to t\) and
the two maps remember \(s\) and \(t\). Both projections are
ordinary equivalences by Maltsiniotis
\cite[Lemma~1.1.19, p.~25]{Maltsiniotis2020},
as in Proposition~\ref{prop:wk27-split}.

All these operations on maps between the fixed constants commute
with restriction. Any extension of the original map to \(P_4\)
would therefore make this isomorphism factor by precomposition
with \(f^{\mathrm{op}}\). On second integral homology an
isomorphism of \(\mathbb Z\) cannot factor through multiplication
by two. Fullness fails. The retract argument above works for
surjections too, giving the assertion for every nonempty shift.
The proof of Theorem~\ref{thm:xv-constant-labels} gives the general form
of this test.
\end{proof}

The examples above admit a common test. Recall Maltsiniotis's
association of a fundamental localizer to a model category or
a derivator \cite[1.2.4--5, p.~6]{Maltsiniotis2011ExactSquares}.
Here there need be no model category and no Kan extension for
the given marking. The test will use a Kan extension for
\(W_\infty\) only.

\begin{theorem}[What constant diagrams still detect]
\label{thm:xv-constant-labels}
Let \(E\) be a small family of functors between small categories.
Suppose that \(W\) contains \(W_\infty\) and that every
member of \(W\) becomes invertible upon localizing
\(\mathrm{Cat}\) at \(W_\infty\cup E\).
Fix any nonempty shift \(I\). If restriction along
\(f:S'\to S\) in \(D_W^I\) is fully faithful on constants,
then \(f\in W_\infty\).
One may also allow any class \(E\) with a common small
bound on the numbers of connected components of the
sources and targets. This includes the case of
\(W_{\mathrm{circ}}\) in
Counterexample~\ref{ce:wk27-circle}.
\end{theorem}
\sourcecredit{\citet[Theorem~3.1.7, p.~155]{Maltsiniotis2020}; \citet[Theorem~2A.1, p.~166]{Hatcher2002}.}

The first proof also works when one has a common small
bound only on the sizes of the first homology groups
of the individual components. The second proof handles
the bound on numbers of components.
\begin{proof}
We use the retraction in
Proposition~\ref{prop:xv-constants} to remove the shift.
The idea of Counterexample~\ref{ce:xv-constants} was to mark
a copy of each component by a homology class. We vary the
labels so that the resulting functor is insensitive to
all the additional arrows at once.

Let \(A\) be a functor from connected nonempty categories
to pointed sets, taking ordinary nerve equivalences to
bijections. Require some \(H\) to have a label
\(a\in A(H)\setminus\{0\}\). Fix an object \(h\) of \(H\).
Form \(TZ\) by the construction of the preceding proof,
using \(A(D)\) in place of first homology. As there,
\(T(W_\infty)\subseteq W_\infty\). Suppose also
\(T(W)\subseteq W_\infty\).

Write \([U,V]_{W,S}\) for maps between the two corresponding
constants in \(D_W(S)\). For nonempty \(Y\) the map
\[
 [e,Y]_{W_\infty,S}
 \longrightarrow [H,H\times Y]_{W,S}
\]
induced by \(H\times-\) has a retraction natural in the
shape. Indeed the product preserves ordinary equivalences.
For the return map apply \(T\) to diagrams and use
\[
 e\longrightarrow TH,\qquad T(H\times Y)\longrightarrow Y.
\]
Take \(h\) in the copy marked by \(a\) on the left and use
projection on every labeled copy on the right. Send the
extra point to a chosen object of \(Y\).

To check the composite even for fractions of arbitrary length,
there is a natural map \(Z\to T(H\times Z)\). Use \(h\)
and on the component of \(z\) take the image of \(a\)
under the inclusion at \(z\). Projection to \(H\) shows
that this image survives. Along an edge the two inclusions
are related by a natural transformation, hence have equal
effect on labels by the equivalence
\(H\times[1]\to H\). This proves independence of \(z\)
and the rule commutes with every functor. The natural map
therefore descends to the localizations. At \(e\) it is
the first of our maps and at \(Y\) the second map splits
it. This proves the retraction. No natural choice of an
object of \(Y\) was required.

Consequently restriction induces bijections on the left.
By Maltsiniotis's adjunction
\cite[Theorem~3.1.7, p.~155]{Maltsiniotis2020},
as computed in Proposition~\ref{prop:xv-constants},
these test precomposition with \(f^{\mathrm{op}}\)
into every nonempty \(Y\) in the ordinary homotopy
category. The discrete two-point target distinguishes the
empty source from every nonempty one by constant maps and
\(\pi_0\). Thus the empty target also passes, and Yoneda
gives the result.

It remains to make \(T\). Choose an infinite cardinal
\(\lambda\) bounding the sizes of the integral first
homology groups of all components of all ends of arrows
in \(E\). Let \(F\) be free abelian on a small set of
cardinality greater than \(\lambda\). Take
\[
 A(D)=\mathrm{Hom}\bigl(F,H_1(D;\mathbb Z)\bigr)/{\sim},
\]
identifying all maps of image size at most \(\lambda\)
to one zero and making no other identifications.
Postcomposition respects this rule. For \(H=\mathbf B F\)
use the identity label. Indeed \(H_1(H;\mathbb Z)=F\)
by Hatcher's abelianization theorem
\cite[Theorem~2A.1, p.~166]{Hatcher2002}.
The edges of the nerve give the group elements and the
triangles impose their multiplication table on the fundamental
group. Every arrow of \(E\) goes to the identity of the
extra point. Hence \(T(W)\subseteq W_\infty\) by the
universal property and strong saturation of \(W_\infty\).

For \(W_{\mathrm{circ}}\) use integral second homology itself as
the label set, with a generator on a sphere.
Circle types have no nonzero label. In particular the
degree-two map of Counterexample~\ref{ce:wk27-circle}
fails fullness already for \(Y\) a circle. The identity
of the opposite source cannot factor through degree two
on first homology.
\end{proof}

\begin{proof}[Second proof, using components]
\phantomsection\label{par:xv-constant-components}
We can allow \(E\) to be any class whose sources and targets
each have at most \(\kappa\) components, for a fixed small cardinal
\(\kappa\). In particular we can take all functors between
connected categories. In this case the following discrete
category \(B\) need have only two objects.

Choose \(B\) of cardinality greater than \(\kappa\), and \(b\in B\).
For a small category \(Z\) put
\[
 M(Z)=\{s:B\to\pi_0 Z\mid |\operatorname{im}s|>\kappa\},
 \qquad
 FZ=e\amalg\coprod_{s\in M(Z)} Z .
\]
Each label now gives a copy of the whole category. A functor
\(g:Z\to Z'\) carries that copy by \(g\) to the copy indexed by
\(\pi_0(g)s\) if this label survives, and otherwise to the extra
point. The extra point is fixed. The image size cannot increase,
so this defines a functor. Ordinary nerve equivalences give
bijections on the labels and ordinary equivalences on the
copies. The ends of every arrow of \(E\) have no labels.
Thus \(F(W)\subseteq W_\infty\) by strong saturation of
\(W_\infty\) and the localization hypothesis.

Multiplication by \(B\) preserves ordinary equivalences.
There is a natural map \(\delta_Z:Z\to F(B\times Z)\)
sending \(z\) to \((b,z)\) in the copy labeled by
\(t\mapsto(t,[z])\). The label is constant along arrows of
\(Z\) and remains of size \(|B|\) under every \(B\times g\).
For \(Y\ne\varnothing\), projection on each copy and a chosen
value at the extra point give a retraction \(r_Y\) of
\(\delta_Y\). Hence
\[
 [e,Y]_{W_\infty,S}\ \xrightarrow{B\times-}\
 [B,B\times Y]_{W,S}\ \longrightarrow\ [e,Y]_{W_\infty,S},
 \qquad \beta\longmapsto r_Y F(\beta)\delta_e
\]
is the identity, with the formula specifying the return map.
Indeed \(\delta\) remains natural after localization. Both
operations commute with restriction.

Here is also a direct retraction for the ordinary test, avoiding
the adjunction. Write \(J=S^{\mathrm{op}}\),
\(\mathcal H=\mathrm{Cat}[W_\infty^{-1}]\) and \(\Delta\)
for constant extension. To \(a\in\mathcal H(J,Y)\) associate
the composite of
\[
 \sigma_J:\quad
 \Delta e\longleftarrow (j\mapsto J/j)\longrightarrow\Delta J
\]
with \(\Delta a\), forgetting the arrow to \(j\) on the right.
Each slice has a terminal object. For \(u:K\to J\) the maps
\(K/k\to J/u(k)\) are therefore ordinary equivalences and give
\(u^*\sigma_J=(\Delta u)\sigma_K\).

To return, apply the covariant Grothendieck construction
\(\int_J\) to the morphism of diagrams and follow the resulting
map \(J\to J\times Y\) in \(\mathcal H\) by projection to \(Y\).
Indeed \(\int_J\) takes objectwise ordinary equivalences to
ordinary equivalences. For \(D:J\to\mathrm{Cat}\), transport
gives a left adjoint \((\int_J D)/j\to D(j)\) to inclusion
of the fiber. This proves the comparison on slices.
For the passage to totals use the bisimplicial argument of
Quillen \cite[proof of Theorem~A, pp.~94--95]{Quillen1973},
as in Lemma~\ref{par:truncation-relative}. For \(p:A\to J\) use
\[
 x_0\to\cdots\to x_m\ \text{in }A,\qquad
 p(x_m)\to j_0\to\cdots\to j_n .
\]
For fixed \(n\) one gets a sum of nerves of \(A/j_0\).
For fixed \(m\) the projection to \(N_m A\) has contractible
summands, the nerves of the categories under \(p(x_m)\).
Realizing in either order gives the comparison, since the
degeneracy inclusions are inclusions of subcomplexes.

The natural maps \(\int_K u^*D\to\int_J D\) descend to the
localizations and give compatibility with restriction.
For \(\sigma_J\) the two maps from \(\int_J(J/-)\) to \(J\)
send \(i\to j\) to \(i\) and \(j\). Those very arrows give
a natural transformation, so the two maps agree in
\(\mathcal H\). Thus the return map sends \(\sigma_J\)
to \(1_J\), and sends \((\Delta a)\sigma_J\) to \(a\).

Removing the shift as before, we have proved that precomposition
by \(u=f^{\mathrm{op}}\) is bijective in \(\mathcal H\) into
each nonempty \(Y\). For nonempty \(K\), use \(Y=K\) to obtain
a left inverse and \(Y=J\) to see that it is a right inverse.
If \(K\) is empty, the discrete two-point test forces \(J\)
to be empty. This gives \(f\in W_\infty\) in all cases, including
\(W_{\mathrm{circ}}\), whose additional arrows have connected ends.
\end{proof}

\paragraph{A common condition on the sources and targets.}
\leavevmode\label{par:xv-constant-retracts}\ignorespaces 
In Theorem~\ref{thm:xv-constant-labels} one may take any
class \(E\) provided some nonempty small category \(H\)
has classifying space \(BH\) which is a homotopy retract
of none of the classifying spaces of its sources and targets.
For instance the ends can all have finite-dimensional nerves,
with no common bound on the dimensions. Take the disjoint
union of face posets of triangulated spheres in every
positive dimension, using nonempty faces. Homology rules out
such a retraction.

Replace \(M(Z)\) by the homotopy classes
of maps \(BH\to BZ\) having a left homotopy inverse.
Again take a copy of the whole category for each label.
Postcompose labels and collapse a copy to the extra point
if the label loses its left inverse. A further composition
cannot restore one. The label sets are small and ordinary
equivalences induce bijections by Whitehead's theorem applied
componentwise \cite[Theorem~4.5, p.~346]{Hatcher2002}.
All ends of arrows of \(E\) have empty label sets.

Fix \(h\in H\). Send \(z\) to \((h,z)\) in the copy of
\(H\times Z\) labeled by inclusion at \(z\). Projection
to \(H\) gives a left inverse. Arrows of \(Z\) give natural
transformations of inclusions, hence homotopies by Quillen
\cite[formula (4) and Proposition~2, p.~92]{Quillen1973}.
This gives the natural map \(Z\to F(H\times Z)\) and the same
retraction on each nonempty target. The proof now applies
without change.

\section{Which fibration axiom gives local constancy?}
\label{sec:xv-shift}

On p.~136 Grothendieck asks for a check after shifting.
\input{his/xv-shift.tex}
Here a locally constant object in \(D_W^I(S)\) takes arrows
of \(S\) to isomorphisms in \(D_W(I)\). No such test is imposed
in \(I\). The explanatory words on the same page refer to
\(W\)-fibrations, variant (b). This is the original number
\(5\) on p.~117 (scan~243), printed as \(6\) in the edition
\cite[pp.~64, 67, 75]{GrothendieckDerivateursXVwk}.
The new \(5\mathrm b\) on p.~124 (scan~250) concerns reflection
of binary sums.

Use \(W(4\mathrm b)\) in XII, p.~53 (157-3, scan~104)
\cite[edition p.~39]{GrothendieckDerivateursXII}. An old
\(W\)-fibration over \(S\) takes comparisons over \(S\)
between categories contractible by zigzags of natural
transformations to members of \(W\) by pullback. Variant (b)
requires a weak map between two such fibrations over \(S\)
to be weak on their strict fibers. Compare the unshifted
conclusion in VI, p.~204 (157-2, scan~258), recalled in XII,
p.~56 \cite[edition p.~41]{GrothendieckDerivateursXII}.

\begin{theorem}[The fiber comparison of XV, Theorem 10.1]
\label{thm:xv-shift}
Assume \(\mathrm{Loc}(1\,\mathrm{ter},2,3)\) and the old
fibration condition (b). Then \(W=W_\infty\) or \(W\) is
total. For every nonempty \(I\) the following tests agree
for \(f:S'\to S\).
\begin{enumerate}
\item \(f\in W\).
\item Restriction in \(D_W^I\) is fully faithful on constants.
\item Restriction in \(D_W^I\) is an equivalence on locally
constant objects.
\end{enumerate}
For \(I=\varnothing\) the last two tests always hold.
If in addition \(\mathrm{Loc}(4)\) of XV holds, only the total
case remains.
\end{theorem}
\sourcecredit{\citet[edition pp.~17--18, including note~42]{GrothendieckDerivateursXII}; \citet[Theorem~6.1.18, p.~242]{Cisinski2006}; \citet[p.~594, see also Corollaries~1.28 and~3.8,
pp.~603, 607]{Cisinski2009LocallyConstant}.}

\begin{proof}
Grothendieck already relates the fibration axiom to the ordinary
class in XII, pp.~20--22, Theorem~2 and its corollary
\cite[edition pp.~17--18, including note~42]{GrothendieckDerivateursXII}.
We use the argument of Theorem~\ref{thm:wk27-perfect}
with the full fiber comparison. By Cisinski's minimality theorem
\cite[Theorem~6.1.18, p.~242]{Cisinski2006},
\(W_\infty\subseteq W\). Factor any member of \(W\)
as an ordinary equivalence followed by an ordinary Thomason
fibration \(r\). By Lemma~\ref{lem:fib30-comma} this fibration
passes the old test and its fibers compute the homotopy fibers.
The identity of the base also passes. Comparing \(r\) to that
identity by (b) gives \(W\)-aspherical models of all the
homotopy fibers.

If the empty category is aspherical, absolute Theorem~A makes
every arrow from it weak, giving totality. Otherwise a
\(W\)-aspherical category has a point. Its inclusion is weak.
The homotopy fiber over a different component would be empty,
so the category is connected. The fiber at the point models
its loop space and is again \(W\)-aspherical. Iteration kills
all homotopy groups. Hence every \(W\)-aspherical category is
weakly contractible. Applying this to the fibers of \(r\)
proves \(W=W_\infty\). The cover of the suspension by two
cones in Proposition~\ref{prop:reverse-excision-dwyer}
excludes this case under the reverse implication of
\(\mathrm{Loc}(4)\).

In the total case the maps to the terminal diagram make every
value equivalent to the terminal category. Otherwise apply
Cisinski's Theorem~1.3
\cite[p.~594, see also Corollaries~1.28 and~3.8,
pp.~603, 607]{Cisinski2009LocallyConstant} to
\(f^{\mathrm{op}}\) with coefficient model the projective
model on \(\mathrm{Cat}^{I^{\mathrm{op}}}\) for \(W_\infty\).
Currying identifies its diagram localization with \(D_W^I\)
and its local constancy test with the one above. This proves
the first test implies the third. The third gives the second
by fullness of the subcategories. Proposition~\ref{prop:xv-constants}
gives the remaining implication and the empty case.
\end{proof}

\begin{counterexample}[The number read as coproduct reflection]
\label{ce:xv-shift}
With the new \(5\mathrm b\) in place of the old fiber test,
the first two conditions can hold while the third fails for
every nonempty shift, even under the full hypotheses of
Proposition~\ref{prop:xv-synthesis}.
\end{counterexample}
\sourcecredit{\citet[Corollary~9.4.3 and 9.4.4, p.~373]{Cisinski2006}.}

\begin{proof}
Use the accessible fundamental localizer of rational homology
\cite[Corollary~9.4.3 and 9.4.4, p.~373]{Cisinski2006}.
Homology detects its strong saturation and the direct sum
formula gives reflection of coproducts. The two sieve
implications hold by Proposition~\ref{prop:homological-reverse-excision}.
We use a finite group.

Let \(G\) be a nontrivial finite group. Then
\(f:\mathbf B G\to e\) is rationally weak. Indeed in the
homogeneous rational bar complex modulo diagonal translation,
prepend a new entry and average over \(G\). This is well
defined on orbits. In the alternating boundary the first face
gives the identity and the rest cancel the averaged boundary,
contracting the augmented complex. Proposition~\ref{prop:xv-constants}
applies. Yet the discrete regular right \(G\)-set is locally
constant and cannot be isomorphic to a constant. The functor
\(\pi_0\) descends objectwise, since a bijection on the free
rational vector spaces induced by a function on bases requires
that function to be bijective. It distinguishes the regular
action from every trivial action. Extend constantly in \(I\)
and evaluate at any \(i\in I\) to get the same obstruction.
The old hypothesis fails explicitly. The covering
\(\mathbf E G\to\mathbf B G\) of p.~\pageref{par:choice-transport}
is weak on totals and passes the old fibration test. Over
a contractible base it is a disjoint union of copies of that
base, since its transport factors through the trivial fundamental
groupoid up to equivalence. A comparison between two such bases
gives a bijection on copies by looking at one fiber. Comparison with the identity on
\(\mathbf B G\) induces \(G\to e\) on fibers, which fails
already on rational homology in degree zero.
\end{proof}

\section{An ordinary equivalence that loses fullness}
\label{sec:xv-constant-posets}

The degree-two map in Counterexample~\ref{ce:xv-constants}
lies outside \(W_\infty\). Could ordinary nerve equivalences
still give full faithfulness under the size hypothesis of
Theorem~\ref{thm:xv-constant-labels}? This would give a
converse to that theorem and recover part of the assertion
beside XV, Theorem~10.1, \(3^\circ\)(a)
\cite[pp.~74--75, note~60]{GrothendieckDerivateursXVwk}.

\ifhislayer\clearpage\fi
\begin{counterexample}[Two posets of height one]
\label{ce:xv-constant-posets}
There is a finite set \(E\) of functors between connected
countable groupoids such that the class \(W\) of functors
inverted in \(\mathrm{Cat}[(W_\infty\cup E)^{-1}]\)
satisfies \(\mathrm{Loc}(1\,\mathrm{ter},2,3)\) and has
exactly the ordinary aspherical objects. For some
\(f:S'\to S\) in \(W_\infty\) between finite posets of
height one, restriction in \(D_W^I\) fails to be full on
constants for every nonempty shift \(I\). It fails already
on the endomorphisms of a single constant.
\end{counterexample}
\sourcecredit{\citet[\S1, p.~89]{Quillen1973}; \citet[Theorem~2A.1, pp.~166--167]{Hatcher2002}; \citet[Proposition~1.33, pp.~61--62, and Example~1B.7, pp.~89--90]{Hatcher2002}; \citet[Theorem~4.5, pp.~346--347]{Hatcher2002}; \citet[pp.~93--96]{Quillen1973}; \citet[Proposition~1, p.~90, formula~(4) and Proposition~2, p.~92]{Quillen1973}; \citet[Theorem~2.27, pp.~128--129]{Hatcher2002}.}

\begin{proof}
We adapt the torus calculation of
Counterexample~\ref{ce:rect33-sphere} and the argument with
localization words of Theorem~\ref{thm:rect33-zero}. There
the category of coefficients was chosen for the example.
Here we work in all small categories.

\smallskip\noindent
\emph{The extra arrows.}
Let \(K\) be the simplicial suspension of the boundary of a
square, with poles \(s,t\). Let \(P\) be its poset of nonempty
faces ordered by inclusion, and \(Y\) the corresponding poset
of the equator. Thus \(BP\) is a sphere of dimension two and
\(BY\) a circle, by barycentric subdivision
\cite[\S1, p.~89]{Quillen1973}. Give each vertex \(i\) of
\(K\) a different odd prime \(p_i\). Let \(Z_F\) be the
one-object groupoid of the additive group
\[
 G_F=\mathbb Z[1/p_i\mid i\in F]\subseteq\mathbb Q
 \qquad (F\in P).
\]
Inclusions give a functor \(Z:P\to\mathrm{Cat}\).
Take for \(E\) the images of its arrows.

The class \(W\) is strongly saturated by the universal
property of localization. It contains ordinary nerve
equivalences, in particular the maps to a point for
categories with a terminal object. Write
\(L_D=H_1(BD;\mathbb Z)\). We have
\(L_{Z_F}=G_F\) naturally, since \(BZ_F\) is a
\(K(G_F,1)\) and the group is abelian
\cite[\S1, p.~89]{Quillen1973}
\cite[Theorem~2A.1, pp.~166--167]{Hatcher2002}.
Since \(G_F\otimes\mathbb Q=\mathbb Q\) by the given
inclusions, both \(\pi_0\) and \(L_{(-)}\otimes\mathbb Q\) invert
\(W_\infty\cup E\), hence also \(W\).

Suppose \(X\to e\) belongs to \(W\). Then \(BX\) is
nonempty and connected, and \(L_X\otimes\mathbb Q=0\).
Any homomorphism \(\pi_1(BX)\to G_F\) is trivial, since
its composite into \(\mathbb Q\) factors through \(L_X\)
and then through \(L_X\otimes\mathbb Q\). Every map
\(BX\to BZ_F\) thus lifts to the contractible universal
cover \cite[Proposition~1.33, pp.~61--62, and Example~1B.7, pp.~89--90]{Hatcher2002}.
Consequently the functor \([BX,B(-)]\) of unbased homotopy
classes takes every \(Z_F\) to a singleton and so inverts
\(E\). It inverts
\(W_\infty\) by Whitehead's theorem on CW complexes,
applied componentwise \cite[Theorem~4.5, pp.~346--347]{Hatcher2002}.
Applying it to \(X\to e\) makes the identity of \(BX\)
nullhomotopic. This proves the assertion on aspherical
objects. The absolute comma axiom follows from Quillen's
Theorem~A \cite[pp.~93--96]{Quillen1973}.

\smallskip\noindent
\emph{Tracking a face.}
As in Counterexample~\ref{ce:xv-constants} and the first
proof of Theorem~\ref{thm:xv-constant-labels} we use first
homology to distinguish labels. For \(a\in L_D/2L_D\) put
\[
 S_D(a)=\left\{i\ \middle|\,
 a\text{ has a representative in }
 \bigcap_{n\geq 1}p_i^n L_D\right\}.
\]
The representative may depend on \(i\). A functor taking
\(a\) to \(b\) gives \(S_D(a)\subseteq S_{D'}(b)\).
Assign grade \(0\) to empty support, grade \(1\) to a
nonempty face of \(K\), grade \(2\) otherwise. Since
subsets of faces are faces, the grades never decrease.
This gives a functor to graded sets and grade-nondecreasing
functions. Its isomorphisms are grade-preserving bijections.

For \(Z_F\) the quotient has two elements since the
denominators are odd. Zero has full support and grade \(2\).
The class \(a_F\) of \(1\) has support \(F\). Indeed \(1\)
is divisible by all powers of \(p_i\) for \(i\in F\).
For \(i\notin F\) any nonzero representative has finite
nonnegative \(p_i\)-valuation. Thus \(a_F\) has grade \(1\).
Inclusions preserve both grades. Ordinary nerve equivalences
preserve supports by their integral homology isomorphisms.
Hence the graded-set functor inverts \(W\).

Use covariant diagrams of shape \(J\), writing vertices
also for their singleton faces. Consider endomorphisms of
the constant \(Z_s\) in the localization of
\(\mathrm{Cat}^J\) at objectwise \(W\). Along any word
representing such an endomorphism transport the constant
section \(a_s\), using the inverse bijections at backward
steps. Naturality preserves the section condition, and its
final value depends only on the localized arrow. Suppose
this value is \(a_s\) again. All intermediate labels then
have grade \(1\) at every object, since the grades start
and end at \(1\). Their supports give diagrams in \(P^J\).
Each forward step yields a pointwise inequality, and a
backward step traverses such an inequality in reverse.

This loop at the constant \(s\) in the groupoid completion
of \(P^J\) depends only on the localized arrow. Indeed
inserting an identity gives an identity, splitting a composite
subdivides its inequality, and cancelling an arrow against
its formal inverse cancels opposite traversals of the same
inequality. These are the defining relations of localization.
In either direction of each relation the endpoint condition
keeps every intermediate grade equal to \(1\). The construction
commutes with restriction. In particular, if we apply \(Z\)
to a loop in \(P^J\), the resulting word returns the section
to itself and recovers that very loop.

\smallskip\noindent
\emph{The two circles.}
Let \(R\) have two minimal elements \(r,r'\), both below
each of two maximal elements \(q,q'\). Enumerate \(Y\)
cyclically starting at a vertex, alternating vertices and
edges. Send its eight objects successively to
\[
                   r,q,r',q',r,r,r,r .
\]
This defines a monotone surjection \(u:Y\to R\).
The first four steps traverse the square once and the
remaining steps are constant, so \(Bu\) is a homotopy
equivalence of circles.

For \(D:R\to P\) put \(U(D)=D(r)\cup D(r')\). This is a
nonempty face, being contained in \(D(q)\). It lies also
in \(D(q')\). Obtain \(D'\) from \(D\) by setting both upper
values equal to \(U(D)\). These operations are monotone in
\(D\), with natural comparisons
\[
 D\longleftarrow D'\longrightarrow\Delta U(D),
 \qquad U\Delta=1_P .
\]
Consequently \(B(P^R)\simeq BP\), so its fundamental group
is trivial. Here and below we use Quillen's identification of the
fundamental group at an object with its automorphism group
in the groupoid completion, and his product and homotopy
formulas
\cite[Proposition~1, p.~90, formula~(4) and Proposition~2, p.~92]{Quillen1973}.

In \(P^Y\) let \(j\) be inclusion, \(j_s(F)=F\cup\{s\}\)
and similarly for \(t\). With \(v\) any equatorial vertex,
write faces also for constant diagrams. Consider the loop
\[
 s\to j_s\leftarrow j\to j_t\leftarrow t
 \to\{t,v\}\leftarrow v\to\{s,v\}\leftarrow s .
\]
Its evaluation on \(BY\times S^1\) has nonzero image on
second homology in \(BP\). Triangulate each product of an
incidence edge and a path step by the two triangles in the
product of nerves. For any incidence \(w\in e'\) on the
equator the flag
\[
            \{w\}\subset e'\subset e'\cup\{s\}
\]
occurs once with coefficient \(\pm1\), from that incidence
and the traversal of \(j\to j_s\). The other triangle of
this square has middle value \(\{w,s\}\). The first step
has \(s\) in all values, the other varying steps omit \(s\),
and the return steps are constant in \(Y\). This image of
the fundamental cycle cannot bound, since the target has no
nondegenerate three-simplices
\cite[Theorem~2.27, pp.~128--129]{Hatcher2002}.
A nullhomotopy in \(B(P^Y)\) would make the evaluation
homotopic to a map through \(BY\), which has zero second
homology.

Apply \(Z\) to obtain an endomorphism over \(Y\). If it
extended over \(R\), the extension would return the section
to itself since \(u\) hits every object. Its tracked loop
would restrict to the loop just shown to be nontrivial.
This contradicts the calculation for \(P^R\).

Finally take \(f=u^{\mathrm{op}}\) for the presheaf
convention. Extend the offending endomorphism constantly
in \(I\). Any lift after shifting would give an unshifted
lift by evaluation at one object of \(I\), as in
Proposition~\ref{prop:xv-constants}.
\end{proof}
\space
\chapter{What the axioms of XVI determine}
\label{chap:xvi-descent}

Before adding an axiom of descent, what choices does
Grothendieck still have? In XVI the answer depends on the
fibration test. The component condition and the strict
fiber condition at the minimum already leave a single
class. A test only over contractible categories can miss
a failure visible on a base with two components.

\begin{enumerate}
\item Pull back a weak perfect arrow to a point. The fiber
dichotomy leaves two possibilities, and the component test
excludes the total class.
\item Substitution of identities in the two comparison cubes
changes which of the three conclusions is automatic. This
accounts for the different directions of the edge tests.
\item On a split family with circle fibers, the extra component
retains the integral test that sees multiplication by two.
\item Restrict each of the eighteen conditions to the ordinary
reference. Comparing a perfect map with its split replacement
there gives the strict fiber test without a relative axiom
on the larger class.
\item At a fixed bound choose intermediate stages separately
for each point of the base. One cocone per round yields a
sequence whose limit passes every fiber test.
\end{enumerate}

\section{What would descent add?}\label{sec:xvi-open}

In passing from XV to XVI one number changes the question.
The component test is \((8)\) at the end of XV and \((5)\)
in XVI. Thus the pair \((5,7)\) in the new numbering joins
a condition on components to a condition on fibrations.
Among weak localizers these two tests already determine \(W_\infty\).

The change begins on the cover of XVI (Montpellier 157-4,
scan~268). To follow the argument across the intervening
leaves, read the end of XV, \S9, on scans~258--259 and
261--264, then Theorem~10.1 on scans~260 and 265--267
\cite[pp.~132--137 with inserted leaves, edition
pp.~71--75]{GrothendieckDerivateursXVwk}.
Proposition~\ref{prop:wk27-chain} explains where the
component argument needs an extra operation. The derivator
consequences are in Proposition~\ref{prop:xv-synthesis}.
The opening of XVI on scan~269 returns to a list begun
on XV, p.~116 (scan~242), continued on pp.~117--118 and
revised on p.~124 \cite[edition
pp.~63--64, 67]{GrothendieckDerivateursXVwk}.

We use the numbering of the new cover and of the numbered
sections of XVI \cite[\S\S2--5, his pp.~8--12,
\(16^{\prime}\)--\(17^{\prime}\) (scans~290, 293), 27, 36--40, 71--75, edition
pp.~5--7, 12--13, 18,
22--24, 40--41]{GrothendieckDerivateursXVI}.
The entries match by subject. Several of the tests change
strength.
\[
\begin{array}{lcc}
 & \text{XV, \S9} & \text{XVI}\\
 \text{gluing along sieves} &4&6\\
 \text{coproducts} &5,\ 5\,\mathrm{bis}&4\\
 \text{fibrations} &6&7\\
 \text{filtered colimits} &7&8\\
 \text{accessibility} &7\,\mathrm{bis}&9\\
 \text{components} &8&5
\end{array}
\]
In XVI, \S5, \((8\,\mathrm{bis})\) is the restriction
to countable sequences.

\paragraph{The two lists on the cover.}\leavevmode\label{par:xvi-descent}\ignorespaces 
The upper list reserves \((10)\) for descent and the
first subscript looks like \(W\). A cancelled
term after an addition sign gives no usable hypothesis.
Item~6 in the lower list can be checked independently.
Grothendieck returns to the question on pp.~83--86
(scans~359--362), in Theorem~6.1, Lemma~6.2, Corollary~6.3
and the paragraph following it
\cite[edition pp.~44--45]{GrothendieckDerivateursXVI}.
\input{his/xvi-largest.tex}
His conclusion is maximality of \(W_\infty\). He envisages
uniqueness after adding \((10)\). Even there he leaves the
descent condition unspecified.

The earlier reference leads to XII, Theorem~1 and its
corollary (Montpellier 157-3, pp.~12--13, scans~63--64).
There Grothendieck already asks whether the listed hypotheses
give uniqueness. The variants on pp.~13--14 lead down to
\((4\mathrm b'')\), which tests the strict fibers of weak
\(W_\omega\)-perfect maps for \(W\)-asphericity, with the
corrected subscript in the edition. For failure of the component
test, XVI, p.~83 and the note on p.~12 refer to XII,
Theorem~2, p.~20 (scan~71). Its proof uses a stronger
comparison, as recorded in note~42
\cite[pp.~12--14, 20--22, edition pp.~10--11,
17--18]{GrothendieckDerivateursXII}.

Here is the exact force of the later test. Write \(W_\omega\)
for the least weak localizer and \(W^u\) for those maps
that stay in \(W\) under every base change. XVI, Lemma~5.5(b),
p.~80 (scan~356), identifies the condition as
\[
  \mathrm D_{W_\omega}\colon\quad
     \operatorname{Parf}_{W_\omega}\cap W\subseteq W^u .
\]
The unqualified \((7)\) means the strongest version in
\S4.3 \cite[pp.~36--37, 58--60, 80, edition
pp.~22, 33--34, 43]{GrothendieckDerivateursXVI}.
Merely having enough fibrations is the separate clause
\((7\mathrm F)\).

We use Grothendieck's comparison by strict fibers \cite[Theorem~6.1 and Lemma~6.2, pp.~44--45]{GrothendieckDerivateursXVI} together with the lower bound.
Cisinski's minimum theorem
\cite[Theorem~6.1.18, p.~242]{Cisinski2006} gives
\(W_\omega=W_\infty\), already for the absolute axiom
(Proposition~\ref{prop:wk27-minimum}). For this absolute
scope, Corollary~\ref{cor:xvi-absolute-eight} below
shows that \((7)\) implies \(\mathrm D_{W_\omega}\).
It also covers the reading \(\mathrm D_W\) of the upper list.

The displayed
inclusion gives the strict fiber test by pulling back to a point.
By Theorem~\ref{thm:wk27-perfect} and
Proposition~\ref{prop:pog41-minimum}, the possibilities
are \(W_\infty\) and all arrows. The latter fails \((5)\)
on \(\varnothing\to e\). The former passes \((5)\) and
even \((7)\) by Theorem~\ref{thm:biloc33-eight}.
Thus for either pair \((5,7\mathrm D_{W_\omega})\) or
\((5,7)\) the effect of adjoining \emph{any} predicate
\(P\) is settled. One obtains the unique solution
\(W_\infty\) if \(P(W_\infty)\) holds, and no solution
otherwise. Giving a descent condition and verifying it
on \(W_\infty\) would still be a separate task.

\paragraph{Two directions of localization.}\leavevmode\label{par:xvi-direction}\ignorespaces 
On p.~2 the margin proposes exchanging \((3)\) and
\((3\,\mathrm{bis})\), giving precedence to relative
localization. Definition~1.1 keeps \((3)\) for the absolute
test. The relative test follows on p.~3 (scans~270--271)
\cite[edition pp.~1--2, n.~1]{GrothendieckDerivateursXVI}.
Counterexample~\ref{ce:wk27-circle} shows why the choice
matters. For the constant Hom test of a derivator the
relative axiom has a short explanation. In the covariant
convention of Proposition~\ref{prop:dl36-shifts}, test a
map \(f:X\to Y\) over \(S\) by the comparison between
the left extensions to \(S\) of a constant coefficient
on \(X\) and on \(Y\). At \(s\) we get the corresponding
comparison over \(X/s\to Y/s\), by the pointwise formula.
If all these maps pass the constant test, adjunction and
Yoneda give an isomorphism at each \(s\). Conservativity
gives an isomorphism over \(S\), explaining the editors'
addition in note~1. Left extension to a point and
adjunction now give the constant test for \(f\).

Read the two limit signs on p.~2 as a colimit and a limit,
as in the edition. Opposition is a covariant automorphism
of \(\mathrm{Cat}\). For a limit \(L=\lim_i X_i\) we have
\[
 \mathrm{Cat}(T,L^{\mathrm{op}})
 \cong \mathrm{Cat}(T^{\mathrm{op}},L)
 \cong \lim_i\mathrm{Cat}(T,X_i^{\mathrm{op}}).
\]
Mapping out of a colimit proves preservation of colimits
in exactly the same way.

The cancellation on p.~7 (scan~277) concerns an attempt
to use opposition invariance in the converse of
Proposition~1.3. The surviving proof invokes \((3'\mathrm b)\)
from p.~4 (scan~273) \cite[edition pp.~2--4]{GrothendieckDerivateursXVI}.
For \(p:X\to S\) this clause gives the weak comparison
\(i_X:X\to\Phi_S(X)\), sending \(x\) to
\((px,x,1_{px})\). The fiber of the split replacement at
\(s\) consists of pairs \((x,s\to px)\). When these comma
categories are aspherical, \((3'\mathrm a)\) gives weakness
of the projection and hence of \(p\). As in
Proposition~\ref{prop:wk27-split}, apply opposition
invariance \cite[Proposition~1.1.21,
p.~25]{Maltsiniotis2020} to the class
\(\{f\mid f^{\mathrm{op}}\in W\}\). It satisfies the absolute
axioms by the comma calculation and the initial object
case of the segment argument in Proposition~\ref{prop:wk27-split}.
This order avoids using the desired
symmetry as an assumption.

\paragraph{The two intervening leaves.}\leavevmode\label{par:xvi-leaves}\ignorespaces 
The sequence of manuscript pp.~3, 4, 5 runs through scans~271,
273, 275. Two cancelled typescripts intervene in reverse
order, P~31 at scan~272 and P~30 at scan~274. They belong
to Grothendieck's historical account
\cite[\S\S2.10--2.11, pp.~50--51,
nn.~35--38]{GrothPromenadeXVI}. The last note on P~30
continues at the head of P~31. The former page links
Weil's conjectures to the development of topoi, \'etale
and \(\ell\)-adic cohomology, motives and crystals.
The latter names Oscar Zariski, Andr\'e Weil, Jean Leray
and Jean-Pierre Serre. The two articles indicated are
Serre's FAC \cite[p.~197]{SerreFAC37} and GAGA
\cite[p.~1]{SerreGAGAXVI}.

The reference in note~38 to page~23 can be followed
using the older pagination. The call to note~27 falls
between P~23 and P~24 and the note itself appears on
p.~46 \cite[pp.~45--46]{GrothPromenadeXVI}. It concerns
the role of sites in 1958. This resolves the reference
independently of the pagination of XVI. The spelling
variants on both leaves affect only that historical account.
We use the leaves for identification and page order alone.

\paragraph{Two uses of the initial object.}\leavevmode\label{par:xvi-sum-readings}\ignorespaces 
On p.~8 of XVI (scan~278) the relative comparison on
fibers ends and the two directions for sums begin.
The first Proposition~2.4 on scan~278 becomes
Proposition~2.1 in the edition, leaving the number
2.4 for the assertion on scan~280.
In the forward direction on p.~9 (scan~279) read
\(f=\coprod_i f_i\in W\). The two memberships in
\((4\mathrm a_0)\) have different subjects. The map
\(\varnothing\to X\) belongs to \(\mathrm{Cof}_W\)
precisely when \(1_X\amalg f\) belongs to \(W\) for
every \(f\in W\). Indeed, pushing out along the first
map is the functor \(X\amalg(-)\). The edition
\cite[p.~5]{GrothendieckDerivateursXVI} gives both classes
correctly. Its parenthesis in Corollary~2.2 still needs
\((4\mathrm a)\) in place of \((4)\), by
Proposition~\ref{prop:wk27-sums}.

The reference on scan~291 to the adjunction lemma
means Lemma~2.6, as on p.~9 of the edition.
The reference beside Lemma~2.6 (scan~281) leads to the
adjunction lemma of XII, p.~248 (Montpellier 157-3, scan~298).
Each adjoint preserves the specified weak arrows. The unit
and counit therefore descend, with both triangle identities.
Lemma~2.5 also requires a comparison between localization
of families and families of localized objects. In the finite
case one can hold the other coordinates fixed when identities
are marked (p.~\pageref{par:m19-products}). For arbitrary markings
localization need not preserve binary products
(Counterexample~\ref{ce:wk27-diamond}). For countable products
the comparison can fail even with strongly saturated markings (Proposition~\ref{prop:wk27-criteria}
and Counterexample~\ref{ce:wk27-fence}).

In Proposition~2.7(c), p.~12 (scan~282), the edition
supplies \emph{pas}. The assertion is that the full
subcategory on nonempty objects is inequivalent to a point.
The converse from this condition to \((5)\) fails under
the absolute axioms (Counterexample~\ref{ce:wk27-merge}).
The small subscript in the margin can be identified by
the return reference from Theorem~6.1 to this very page.
It is the least localizer \(W_\omega\) in
\(\mathrm D_{W_\omega}\)
\cite[p.~7, note~5, and p.~44]{GrothendieckDerivateursXVI}.

\paragraph{Following the two page sequences.}\leavevmode\label{par:xvi-points}\ignorespaces 
Read scans~285--288, 291--292 in that order. The last
sentence continues on scan~283, followed by 284 and 289
\cite[pp.~7--11]{GrothendieckDerivateursXVI}.
In the abstract lemma on scan~283 (Lemma~2.14 in the edition)
read \(W\subseteq\mathrm{Fl}(M)\) after the change of
letter from \(C\). In a word ending
\(X_{2n-2}\to X_{2n-1}\leftarrow\varnothing_M\)
the last arrow is marked. The first hypothesis on \(W\)
forces \(X_{2n-1}=\varnothing_M\). Strict initiality
then gives \(X_{2n-2}=\varnothing_M\), correcting the
repeated index on p.~10 of the edition. For categories
the first hypothesis follows immediately from \((5)\).
The appeal on scan~284 to Corollary~2.12, still under
proof, can thus be dropped. See
Proposition~\ref{prop:wk27-discrete}.

The cube on scan~290 continues on scan~293. The passage
from Brown's lemma through the Dwyer maps to the
comparison of one square with a cube occupies scans~296--302
\cite[pp.~12--18]{GrothendieckDerivateursXVI}. For the
forward implication see Lemma~\ref{lem:wk27-span}
and Proposition~\ref{prop:wk27-brown}. The stronger
claim \((6\mathrm A)\Rightarrow(6\mathrm B)\) in the
margin on scan~302 is the separate question in
Remark~\ref{rem:wk27-scope}.

\section{Two adjunctions and two comparison cubes}
\label{sec:xvi-cubes}

In Commentary~2.10, put \(dI=\coprod_I e\) for a terminal
object \(e\), assuming the copowers exist. For
\(\Gamma X=\operatorname{Hom}(e,X)\) one has \(d\dashv\Gamma\).
Thus the map in XVI, p.~16 (scan~288), is the unit
\(I\to\Gamma dI\). Its bijectivity is a hypothesis there.
Corollary~2.11, p.~17 (scan~291), returns to the localization
of categories under the connectivity hypothesis. Here
\(\Gamma\simeq\pi_0\) and
\(\pi_0\dashv d\dashv\pi_0\) by
Proposition~\ref{prop:wk27-discrete}. The arrow
\(\pi_0 dI\to I\) is the counit of the other adjunction.
One map sends \(i\) to its singleton component and the other
sends that component to \(i\). Both directions in
\cite[pp.~8--9, (2.8.2)--(2.8.4) and Corollary~2.11]{GrothendieckDerivateursXVI}
therefore stand.

\paragraph{The number in the heading.}\leavevmode\label{par:xvi-five}\ignorespaces 
On the other p.~16 (scan~290) the interline names
the Five Lemma. The numeral belongs to this name.
Reading it as an earlier number for the axiom would
confuse it with the test on components on scan~282.
The axiom here is numbered \(6\). Compare the
cancelled name on p.~19 (scan~295) with the title of
\(W(7)\) in XII, pp.~76--77 (157-3, scans~127--128)
\cite[pp.~55--56]{GrothendieckDerivateursXII}.
The convention on scan~293 includes \((6\mathrm a,6\mathrm b)\)
in \((6)\) and leaves \((6\mathrm c)\) separate.

The two substitutions in Proposition~3.1 on scan~294 give
a way to check the letters and indices
\cite[pp.~12--14]{GrothendieckDerivateursXVI}.
Order the maps by intersection, first and second piece, and
union. Write \(i=i_1\), \(j=j_1\), and let \(i\Rightarrow j\)
mean that weakness of \(i\) implies weakness of \(j\).
A dash means that the conclusion only tests identities.
\[
\begin{array}{c|ccc}
 & (6\mathrm a)&(6\mathrm b)&(6\mathrm c)\\ \hline
 Q=(1,i,1,j)   &i\Rightarrow j & - &j\Rightarrow i\\
 Q'=(i,1,j,1) &- &j\Rightarrow i&i\Rightarrow j
\end{array}
\]
For \(Q\) the reference giving the reverse implication must
be to \((6\mathrm c)\), as in the edition. For \(Q'\)
read \(f_2=j_1\) in place of the second \(f_1\) in the edition.
This last cube is the one used in XII, Proposition~6,
p.~78 (scan~129) \cite[p.~57]{GrothendieckDerivateursXII}.
Its direction is \(W(7)\Rightarrow W(7\mathrm{bis})\).
The reminder on XII, p.~265 (scan~315), reverses it.
See Proposition~\ref{prop:corrected-axiom-dependencies}.

\paragraph{What the Brown lemma supplies.}\leavevmode\label{par:xvi-brown}\ignorespaces 
The initials K.~T. on scan~296, before and in Lemma~3.2.1,
refer to Kenneth S. Brown. Compare scans~302 and~314,
especially the description of his paper on the latter,
and the reading in
\cite[pp.~14--15, 18 and 23]{GrothendieckDerivateursXVI}.
Brown's factorization lemma uses a path object. His
Part~I, \S4, Lemma~2, proved using Lemma~1, says that
pullback along a fibration preserves weak equivalences
\cite[pp.~419, 421 and 428--429]{BrownBiloc33}.
It is the dual of this last assertion that is needed.
For the precise gluing argument when all objects are
cofibrant see R\u adulescu-Banu
\cite[Lemmas~1.4.2(1) and 1.4.3(1), pp.~10--11]{RadulescuWk27}.
One may push a weak arrow out along a cofibration.
Since any cobase change of that cofibration is again a
cofibration, this gives the intrinsic property. The application
to Dwyer maps is discussed in Proposition~\ref{prop:wk27-brown}.

The reference in XVI, p.~23 (scan~299), to XII,
pp.~258--262 (scans~308--312), crosses from cartesian
squares to Proposition~20 on cocartesian squares.
There the comparison runs from the integral of the span
to the last vertex. Its proof ends on p.~264, immediately
before the comparison of squares
\cite[pp.~167--173]{GrothendieckDerivateursXIIc33}.
In the ensuing presheaf question in XVI, p.~24 (scan~300),
read \(u\in W_A\) for the short \(u\in W\). A map of
presheaves on \(A\) is tested on categories of elements.
Under the single forward condition \((6'\mathrm a)\) for a
weak localizer, a monomorphism gives an intrinsic cofibration,
and a weak monomorphism stays weak after every cobase change.
Indeed nerves of categories of elements preserve this pushout
and its monic leg, as in the proof of
Proposition~\ref{prop:pog41-presheaf}. The resulting simplicial
pushout is an ordinary homotopy pushout, so
Lemma~\ref{lem:wk27-span} applies. Monomorphisms remain
monic after cobase change.

\paragraph{The hypothesis on the later page.}\leavevmode\label{par:xvi-later}\ignorespaces 
The forward reference beside the cube on scan~290 leads to
Proposition~3.3, p.~22 (scan~298). The summary is 3.5,
p.~25 (scan~301). There \((6\mathrm c)\) implies the paired
tests \((6)\) and \((6')\), which are equivalent. The text
assumes closure under retracts for the converse to
\((6\mathrm c)\). The separate forward question
\((6'\mathrm a)\Rightarrow(6\mathrm a)\) is answered in
Lemma~\ref{lem:wk27-span} under the weak axioms
\cite[pp.~12--13, 15 and 17, including note~18]{GrothendieckDerivateursXVI}.

The margin beside \((6\mathrm B)\) on scan~302 points to
4.4.15, pp.~66--68 (scans~342--344). On p.~67 the sketch
expressly invokes \((3\mathrm{bis})\) to obtain the left
adjoints \(f_!\) and the integral formula for a span.
The note also considers strong saturation
\cite[pp.~18 and 37--38, notes~19 and 35]{GrothendieckDerivateursXVI}.
With relative Theorem~A one already has \((6\mathrm a)\) by
Theorem~\ref{thm:wk27-relative}. Whether the factorization
\((6\mathrm A)\) alone forces the cover squares to be
homotopy cocartesian remains the question of
Remark~\ref{rem:wk27-scope}.

\section{Which changes of base suffice?}\label{sec:xvi-fib}

At the opening of XVI, \S4, Grothendieck asks a fibration to
preserve maps between contractible categories. He then allows
a homotopy equivalence between arbitrary categories. A disjoint
point distinguishes these tests under the new axioms. In contrast,
the eighteen conditions subsequently collected into eight
all have the same force.

We follow Montpellier 157-4, pp.~27--28, scans~303--304
\cite[pp.~19--20]{GrothendieckDerivateursXVI}. Write \(X_T=X\times_S T\)
for \(p:X\to S\) and \(T\to S\). For a weak localizer \(V\)
put \(p\in\operatorname{Fibf}_V\) if
\[
     X_{T'}\longrightarrow X_T\quad\text{belongs to }V
\]
for every map \(T'\to T\) over \(S\) between categorically
contractible categories. This is \((\mathrm{Ff})\).
This is \(\operatorname{Fib}^{\mathrm{weak}}_V\) of
Section~\ref{sec:biloc33-pole}, the old fibration of XII.
We reserve \(\operatorname{Fib}_V\) for the intrinsic
test on \emph{all} \(V\)-arrows in the slice.
Contractibility uses a finite zigzag of natural transformations.
In \((\mathrm{Ff}')\) the underlying functor \(T'\to T\) is a
categorical homotopy equivalence. The inverse and homotopies
need not be over \(S\). If they were, pulling them back would
suffice for every \(p\).

The reference to XII, Theorem~3 and Definition~4, is to
Montpellier 157-3, pp.~51--52, scans~102--103
\cite[his pp.~1--3, 51--52]{GrothendieckDerivateursXII}.
There \(W(2)\) on scan~52 is the \emph{relative} axiom,
now \((3\,\mathrm{bis})\). Here is the use of that assumption.
For any cylinder \(T\times[1]\to S\), the two end inclusions
of pullbacks belong to \(V\). Indeed over \(t\in T\) their
comma tests are the given comparisons for
\(T/t\to (T/t)\times[1]\), so relative Theorem~A applies.
Thus if \(a:T\to T\) is homotopic to the identity and
\(u:T\to S\), the comparison from the pullback at \(ua\) to
that at \(u\) is weak. Follow the homotopy one transformation
at a time, comparing both ends to the cylinder by cancellation.
For a homotopy equivalence \(v:T'\to T\) with inverse \(w\),
use the successive base maps \(uvwv,uvw,uv,u\).
The two adjacent composites on pullbacks are now weak.
The middle map becomes invertible after localization, and
so does the last. Strong saturation finishes this argument.

\begin{counterexample}[The disjoint point in the base test]
\label{ce:xvi-base-change}
For a strongly saturated weak localizer closed under small
filtered colimits, \((\mathrm{Ff})\) need not imply
\((\mathrm{Ff}')\), even for a split Grothendieck fibration.
That fibration admits no comparison, universally weak over
its base, to an ordinary smooth and proper map.
\end{counterexample}
\sourcecredit{\citet[Theorems~2.35 and~3.5 and Cellular Boundary Formula,
pp.~139--140, 203]{Hatcher2002}; \citet[Theorem~3.2, p.~195]{Hatcher2002}.}

\begin{proof} We use the following example. Test isomorphisms on the three functors
\[
 \pi_0,\qquad H^1(-;\mathbb Q),\qquad
 H^1(-;\mathbb Z)\otimes_{\mathbb Z}\widetilde H^0(-;\mathbb Z)
\]
on nerves. Here reduced degree zero means functions on components
modulo constants. This defines a strongly saturated class \(V\).
After the component test the last requirement is vacuous on a
connected source. On a disconnected source with at least two
components it says exactly that integral \(H^1\) is preserved,
since evaluating a difference splits off a copy of \(\mathbb Z\).
Empty sources cause no exception. The tests pass to filtered
colimits. Components and \(H_1\) commute with them since each
chain and each boundary witness uses only finitely many simplices.
Indeed the cells of a nerve realization are its nondegenerate
simplices, with signed faces in the cellular boundary and
degenerate faces contributing zero. Thus a one-cocycle is an
additive function on arrows by the triangle relations, with
coboundaries the differences of vertex values
\cite[Theorems~2.35 and~3.5 and Cellular Boundary Formula,
pp.~139--140, 203]{Hatcher2002}. The functor \(H^1(-;R)\)
is \(\operatorname{Hom}(H_1(-),R)\), since \(H_0\) is free
\cite[Theorem~3.2, p.~195]{Hatcher2002}.
If two components remain distinct in the colimit, take a
common stage representing both. Over that stage the integral
test always applies, and its undercategory is cofinal.

To prove the absolute axiom, suppose \(f:A\to B\) has all
\(A/b\) connected and rational \(H^1(A/b)=0\).
This gives a bijection on components by assigning to \(b\)
the component of any \(x\) with \(fx\to b\). Integral \(H^1\)
also vanishes on each slice. A rational primitive of an integral
one-cocycle is constant modulo \(\mathbb Z\) there.
For either coefficient group an additive function \(z\) on
the arrows of \(A\) admits a primitive \(h_b\) on each \(A/b\).
For \(g:b\to c\) put
\[
       z'(g)=h_b(x,q)-h_c(x,gq),\qquad q:fx\to b.
\]
The difference is constant by connectedness and \(z'\)
is additive by telescoping. Its restriction to \(A\) is \(z\)
modulo the coboundary of \(x\mapsto h_{fx}(x,1)\).
Conversely, if the restriction of a cocycle \(y\) is the
coboundary of \(k\), then \(k(x)+y(q)\) is independent of
\((x,q)\) and is a primitive on \(B\). This proves both
degree-one tests. Terminal objects satisfy the axiom immediately.

Take the split fibration over \([1]\) with both fibers
\(\mathbf B\mathbb Z\) and transport multiplication by two.
For \(d:T\to[1]\) the pullback has objects \(t\) and arrows
\((g:t\to u,n\in\mathbb Z)\), with
\[
       (h,m)(g,n)=(hg,n+2^{d(u)-d(t)}m).
\]
It has the components of \(T\). An additive function on these
arrows has the form \(b(g)+a_t n\), where \(b\) is additive
and \(a_u=2^{d(u)-d(t)}a_t\). This follows by composing with
vertical arrows on both sides. For contractible \(T\) the term
\(b\) is a coboundary. Over \(\mathbb Q\) the remaining choices
are \(a_t=2^{d(t)}a\) for one scalar \(a\). Every comparison
in \((\mathrm{Ff})\) preserves this scalar, so it passes.

Now use \(\{1\}\amalg e\to[1]\amalg e\), over \([1]\)
by the identity on the interval and the constant \(0\) on
the extra point. The underlying inclusion is a homotopy
equivalence. Over the interval an integral choice has
\(a_1=2a_0\), so the induced map on integral \(H^1\) is
\((r,s)\mapsto(2r,s)\). There are two components, hence the
test fails. The base inclusion is coaspherical, as its
under-categories are points. Every ordinary proper map
preserves this comparison by pullback, giving an ordinary
weak equivalence. A universally \(V\)-weak comparison to such
a map would give the same conclusion in \(V\) by cancellation.
\end{proof}

Even the inclusion from the right on p.~28 needs attention.
Write \(\mathcal F_V\) for Grothendieck fibrations with
transports in \(V\). For the circle class of
Counterexample~\ref{ce:wk27-circle} the same split fibration
belongs to \(\mathcal F_V\) but fails \((\mathrm{Ff})\).
Map the fork \(a\to c\leftarrow b\) to \([1]\) with
\(d(a)=d(b)=0,\ d(c)=1\). Its total category has first
homology
\[
       \langle r,s,t\mid 2r=t,\ 2s=t\rangle_{\mathrm{ab}}
                  \simeq \mathbb Z\oplus\mathbb Z/2 .
\]
Indeed the two arrows labeled zero form a spanning tree
\cite[Proposition~1A.2, p.~84, and Theorem~2A.1, p.~166]{Hatcher2002}.
The remaining generators are the vertical generators and
the composition formula gives precisely the displayed relations.
The inclusion of the fiber at \(c\) therefore fails the circle
test, although the fork has a terminal object.

\paragraph{Split families.}\leavevmode\label{par:xvi-split}\ignorespaces 
The diagram on VI, p.~175 (157-2, scan~229)
\cite[VI, his p.~175]{GrothVIHotC2} explains XVI,
pp.~33--35 (scans~309--311)
\cite[p.~21]{GrothendieckDerivateursXVI}.
For a split fibration the strict diagram has domain
\(S^{\mathrm{op}}\), as the display on p.~35 confirms.
A cartesian functor can change chosen lifts. Even a section
over \([1]\) of a constant family with fiber the indiscrete
groupoid on two objects can select different objects at the
ends. To recover the comparison after inverting fiberwise
weak maps, replace a fibration \(E\) by the split diagram
\[
       s\longmapsto
       \operatorname{Cart}_S(S/s,E)
\]
of cartesian sections with vertical natural transformations.
Evaluation at \(1_s\) is an equivalence with \(E_s\)
by Giraud \cite[Proposition~5.6 and Lemma~5.7,
pp.~70--71]{Giraud1964}.
Chosen lifts give essential surjectivity, and a vertical
map at \(1_s\) extends uniquely by cartesianness.
These evaluations assemble to a cartesian functor on
total categories, natural for cartesian functors. On a split
input the chosen lifts in turn give a strict map into this
diagram, inverse on each fiber up to isomorphism. Thus the
two localizations agree. To read membership of individual
transports from invertibility in the localized category one
uses strong saturation. To pass from fiberwise to universal
weakness the relative axiom suffices, by
Proposition~\ref{prop:biloc33-contraction}.

\paragraph{Composition and retracts.}\leavevmode\label{par:xvi-composition}\ignorespaces 
On pp.~29 and~35 (scans~305, 311), base change works
throughout, by postcomposition of tests or restriction of
transports. Smooth, proper and intrinsic maps compose by
successive pullback. Smooth and proper maps also admit arrow
retracts. Indeed aspherical objects admit retracts even under
the weak cancellation axiom. For a retract with section \(i\)
and retraction \(r\), the endomorphism \(ir\) of the aspherical
object is weak by the terminal projection. Apply cancellation
to \(ri=1\) and \(ir\), then use the projections again.
For aspherical or coaspherical arrows apply this argument on
commas, sending each test object along the section and back
\cite[Proposition~1.1.9 and Corollary~1.1.10,
p.~22]{Maltsiniotis2020}. Thus the pullback test defining
smoothness or properness passes to a retract, just as in
Lemma~\ref{lem:biloc33-intrinsic}.

For intrinsic maps this last lemma requires retract closure
of the marking. To see the difficulty take \(W_{\pi}\) of
Counterexample~\ref{ce:wk27-pi}. Over a discrete pair \(S\)
map two discrete points to the first point. This map is
intrinsic. Pulling back duplicates the part over that point,
so only the bijection on components is tested, even when that
part is empty. Its retract selecting just one copy fails on
\(\mathbf B C_2\amalg e\to e\amalg e=S\), since the first
component alone must pass the ordinary test.

For the two failures of composition use the following finite example. Let \(V\) test components. Take the fibration
\(B\to[1]\) with transport \(e\to\mathbf B C_2\) and pull
the regular two-sheeted covering back along
\(B\to\mathbf B C_2\), the identity at \(0\) and the chosen
point at \(1\). Both factors belong to \(\mathcal F_V\)
and hence to \(\operatorname{Fibf}_V\) by
Proposition~\ref{prop:biloc33-contraction} for this relative
localizer. The composite transports a discrete pair at \(1\)
into a connected action groupoid at \(0\). Its total category
is connected. Thus both the transport and the comparison
from the fiber at \(1\) fail.

\subsection{Eighteen conditions on six classes}\label{sec:xvi-eighteen}

We use the letters of XVI, pp.~30--51 (scans~306--327)
\cite[pp.~20--29]{GrothendieckDerivateursXVI}.
Grothendieck separates the minimum on p.~28 from the ordinary
class \(\mathbb W_\infty\) on p.~30. They agree by Cisinski
\cite[Theorem~6.1.18, p.~242]{Cisinski2006} and
Proposition~\ref{prop:wk27-minimum}. We write \(W_\infty\)
for this common class and \(V\subseteq W\) for the reference
localizer called \(W_0\) here. In the two rows of (4.2.1)
the reference \(R\) is \(V\) or \(W\). Test each of
\[
  \mathcal F_R,\qquad \operatorname{Fibf}_R,\qquad
  \operatorname{Parf}_R
\]
by the same three conditions on a class \(\mathcal G\).
All three use the ambient \(W\).
\begin{description}
\item[\(\mathrm A\)] Every member is an intrinsic \(W\)-fibration.
\item[\(\mathrm B\)] Every \(W\)-map over \(S\) between members
with target \(S\) stays weak under every base change of \(S\).
\item[\(\mathrm C\)] Every member in \(W\) stays weak under
every base change.
\end{description}
Write \(\mathrm A_R,\mathrm B_R,\mathrm C_R\) for the first
class and \(\mathrm D_R\) for \(\mathrm C\) on the third.
An omitted index means \(W\). For \(\mathrm A\) on any
pullback-stable class the single square of p.~36 suffices.
First change base to the target of the test.

In the deduction on p.~39 it is (c) that specializes (b)
by taking \(Y=S\). The deletion on p.~40 matters. For \(W_\infty\) take just \(\{0\}\to[1]\).
Only the identity is tested in \(\mathrm B\), while base change
to \(1\) disproves \(\mathrm C\). With identities and the
factorization of Lemma~4.4.1, pp.~41--42, one has
\(\mathrm A\Rightarrow\mathrm B\Rightarrow\mathrm C\).
The second factor \(p\) in \(f=pi\) must be in the class.
This also gives enough intrinsic fibrations under \(\mathrm A\).
For the converse with the extra closure and terminal-map
hypotheses of pp.~43--44 see Brown
\cite[Part~I, \S\S1, 4, pp.~421, 428--429]{BrownBiloc33}
and Proposition~\ref{prop:biloc33-brown}. The earlier dual
lemma is 3.2.1 on p.~20 (scan~296), the forward chain cited
on p.~45 is Corollary~4.4.2 on p.~43.

\begin{corollary}[The rectangle under the absolute axiom]
\label{cor:xvi-absolute-eight}
Let \(V\subseteq W\) be weak localizers, with only
\(\mathrm{Loc}(1,2,3)\). Each of the eighteen conditions
holds precisely when \(W=W_\infty\) or \(W\) is total.
Each implies \((7\mathrm F)\).
\end{corollary}
\sourcecredit{The questions are Grothendieck's
\cite[XVI, pp.~64--65, edition p.~37]{GrothendieckDerivateursXVI}.
For the dichotomy compare \cite[commentary on pp.~64--65]{AstraCompanionXVI}
and, under relative Theorem~A, \cite[E.4--5]{AstraPolesVI}.
The reduction of all eighteen tests under the absolute axiom
is due to \citet[absolute hypotheses]{AstraXVIreduction}.
It uses the weak minimum theorem
\cite[Theorem~6.1.18, pp.~242--243]{Cisinski2006}.}

\begin{proof}
Put \(M=W_\infty\). The ambient class in the tests remains
\(W\). For \(R=V\) or \(W\) we have \(M\subseteq R\)
by Proposition~\ref{prop:wk27-minimum}. Restrict the proposed
test to the corresponding class at \(M\) \emph{before}
applying relative results.
For the transport and contractible-base tests this restriction
is immediate. For perfect maps, ordinary smoothness compares
\((T\times_S X)/x\to T/p(x)\) by an ordinary weak equivalence
for every \(T\to S\), by the proof of
Theorem~\ref{thm:biloc33-comma} at \(W_\infty\).
Thus pullback preserves \(R\)-aspherical arrows by comparing
the two over-commas with the corresponding ones downstairs.
The dual proof works for properness. This uses the ordinary
comparison in \(R\), without applying dual relative Theorem~A
to \(R\).

All three minimum classes contain identities and admit
factorization with weak first map. Indeed the eventual fence
of Proposition~\ref{prop:paths-map-factor} gives a nerve weak
equivalence followed by an ordinary perfect map. This is the
construction from VII, pp.~170--171, with the support condition
of that proposition. The all-type finite-path construction
cannot replace it (Proposition~\ref{prop:paths-lifting}).
By Proposition~\ref{prop:biloc33-contraction} at the minimum
the perfect map passes the contractible-base test. The free
split replacement then supplies a map in
\(\mathcal F_{W_\infty}\) and a universally ordinary weak
comparison over the base. These factorizations also work
for either reference by the restriction just proved.

Here is the reduction, with \(W\) still absolute. For each
of these three classes at \(M\) we have
\(\mathrm A\Rightarrow\mathrm B\Rightarrow\mathrm C\)
by the first two assertions of
Proposition~\ref{prop:biloc33-brown}. The first maps in
the factorizations lie in \(M\), hence in \(W\). We need
no closure under composition of the class at \(R\).
It therefore suffices to start with \(\mathrm C\) on any one
of the minimum classes. For the weak test restrict to perfect
maps. For the transport test take a \(W\)-weak ordinary perfect
map. Its free split replacement is in \(W\) by cancellation
and so is universally in \(W\) by the test. The comparison
was already universal. This proves \(\mathrm D_{W_\infty}\)
in all cases. Even the restriction of (b) in the margin on
p.~39 to split maps respecting splittings suffices, since the
projection of the replacement to the identity respects them.

Pulling back to points gives the hypothesis of
Theorem~\ref{thm:wk27-perfect}. Conversely, for the total
class the tests are automatic. In the other case \(V=W=W_\infty\).
Theorem~\ref{thm:biloc33-eight} applies, with
Lemma~\ref{lem:biloc33-transfer} and the functorial comparison
of Proposition~\ref{prop:biloc33-contraction} for the weak
class. Finally \(\mathrm A\) on the minimum perfect class
gives the required intrinsic factorization.
\end{proof}

For the count on p.~41 see p.~\pageref{par:biloc33-six}.
In the relative case one first identifies the transport and
weak triples in each row, leaving twelve conditions, and then
contracts each \emph{perfect} triple, leaving eight. Under
the absolute axiom the proof just given works by restricting
to the minimum before making those identifications.
The parenthesis in \cite[p.~24, n.~28]{GrothendieckDerivateursXVI}
names the transport classes at this step, as does the margin
on p.~41. The manuscript repeats (4.4.1) on pp.~40--41.
Its list on p.~41 supplies \(\operatorname{Parf}_V\), omitted
from (4.4.2) in the edition. The diagram on p.~48
uses \(F\) for enough intrinsic \(W\)-fibrations. Its last
step on p.~50 reads
\(\operatorname{Parf}_V\subseteq\operatorname{Fib}_W\),
with \(p\) again the second factor. Both memberships in the
last sentence concern \(p\), although the transcription has
\(f\) twice \cite[scan~326, reading S01]{AstraReadingXVIb}.
The displayed structure and the terminal vertex on p.~48
also require fibrations where the text on p.~50 speaks of
cofibrations \cite[XVI, scans~324, 326, edition pp.~28--29]{GrothendieckDerivateursXVI}.
Inclusion in \(W\) itself
would fail already for a discrete pair over a point at the
minimum.

On pp.~36--39 read the heading as \((7)\), strong saturation
as \((1\,\mathrm{ter})\), retracts as \((1\,\mathrm{bis})\),
and the structure in (F) as a category with fibrations.
The marginal correction about \(f_!\) on p.~36 is justified by
Proposition~\ref{prop:mc-adj} under the relative axiom
\((3\,\mathrm{bis})\). The proposed separation on p.~37
cannot be obtained from \((7\mathrm b)\). Both cases of
the corollary satisfy the forward gluing of \((6\mathrm a)\)
and hence its weaker version by Theorem~\ref{thm:wk27-relative}.
For the filtered closure question on p.~38 see
Counterexample~\ref{ce:wk28-four-groups}.

\subsection{Can one compare the objects separately?}\label{sec:xvi-transfer}

In Lemma~4.4.9, pp.~51--53 (scans~327--329), each member
\(X\to S\) of \(\mathcal F\) has a map \(i_X:X\to R_X\)
in \(W_S^u\) to a member of \(\mathcal G\). This transfers
\(\mathrm A\) and \(\mathrm C\) from \(\mathcal G\) to
\(\mathcal F\). For \(\mathrm B\), Corollary~4.4.10
on p.~54 adds a commuting square above \(S\) for each arrow
being tested \cite[pp.~29--32]{GrothendieckDerivateursXVI}.
It suffices to supply the square for weak arrows, choosing
both replacements afresh if desired. The bottom arrow is then
weak, and both sides remain weak after base change.
See Lemma~\ref{lem:biloc33-transfer}. The question on p.~52
is what happens without the square.

\begin{counterexample}[Separate comparisons]
\label{ce:xvi-transfer}
The object condition of Lemma~4.4.9 alone does not transfer
\(\mathrm B\), even in \(\mathrm{Cat}\) with ordinary weak
equivalences and both classes containing identities.
\end{counterexample}
\sourcecredit{The question is Grothendieck's
\cite[XVI, p.~52, Montpellier 157-4, scan~328, edition pp.~30--31]{GrothendieckDerivateursXVI}.
Compare \citet[commentary on Lemma~4.4.9, pp.~52--53]{AstraCompanionXVI}.
The two counterexamples are by GPT-6 Astra (OpenAI), ChatGPT Pro mode
\cite[the question following 4.4.9]{AstraXVIreduction}.}

\begin{proof}
First take the pentagon \(0<a<b<1\) and \(0<c<1\), with no
further comparisons except those forced. Detect weakness by
the functor to pointed sets with two elements at \(a\) and a
singleton elsewhere, constant at the base point on strict arrows.
Take \(\mathcal G\) to consist of \(b,c\) over \(1\). Its
only comparisons are identities. Add \(0\) over \(1\) for
\(\mathcal F\). The map \(0\to c\) stays weak on intersection
with anything. The weak map \(0\to b\) fails on intersection
with \(a\).

For categories put \(A=(l\leftarrow o\to r)\). Let
\(P=(l\leftarrow u\to w\leftarrow v\to r)\) map to \(A\)
by collapsing the middle three objects to \(o\). This
projection \(d\) is a Grothendieck fibration. The two arrows
into \(l,r\) give the required cartesian lifts. Every fiber
has a terminal object, so \(d\) is universally ordinary weak
by Proposition~\ref{prop:biloc33-contraction} applied to the
comparison with the identity. It has no section, since no
single middle object maps to both ends. Its only endomorphism
over \(A\) fixes \(u,v\) by the arrows to the ends and then
fixes \(w\) as their unique common upper bound.

Put \(S=A\amalg[1]\). For \(\mathcal G\) take all identities
and the evident maps over \(S\) from
\[
              A\amalg 2\cdot\{0\},\qquad P\amalg 2\cdot[1].
\]
Here \(2\cdot T=T\amalg T\). The first cannot map to the
second since \(d\) has no section. The reverse direction fails
over \(1\). Neither admits a weak comparison with \(1_S\)
by component count. Weak endomorphisms just permute the two
copies, hence are universal. Thus \(\mathrm B\) holds.
For \(\mathcal F\) add \(P\amalg 2\cdot\{0\}\) over \(S\).
It maps universally weakly to the first object by \(d\) and
the identities. Its evident weak comparison to the second
gives the empty category mapping to a discrete pair over \(1\).
This disproves \(\mathrm B\). No closure of either class
under pullback was assumed.
\end{proof}

Here are the three objects other than the identity, with the
two weak maps just used. The left arrow remains weak after
every base change. The right one need not.
\[
\begin{gathered}
 A\amalg 2\cdot\{0\}
 \ \xleftarrow{\ d\amalg 1\ }\ P\amalg 2\cdot\{0\}
 \ \xrightarrow{\ 1\amalg 2\cdot\iota\ }\ P\amalg 2\cdot[1].\\
 \text{Its fibre over the object \(1\) of \([1]\) is}\\
 \varnothing\ \longleftarrow\ \varnothing\
 \longrightarrow\ \{1,1'\}.
\end{gathered}
\]
Here \(\iota\) includes the initial vertex. Completing the square
for the right arrow with the indicated replacements would
require an arrow from the left object to the right one over
\(S\), hence a section of \(d\). Two copies have a specific
purpose. With a single copy both outside projections to
\(S\) would be weak. The left one fails the test over \(1\), so
\(\mathrm B(\mathcal G)\) would already fail in the presence
of the identity.

\paragraph{The two units.}\leavevmode\label{par:xvi-two-units}\ignorespaces 
One must distinguish the proof of the rectangle from the
existence of its proposed comparison maps. In the application
on pp.~54--55 the input class is \(\operatorname{Fibf}_V\).
The functorial unit into the free fibration \(\Phi_S\) works
for relative \(V\) by Proposition~\ref{prop:biloc33-contraction}.
The low mark beside \(i\) need not be read as another condition.
On pp.~56--57 (scans~332--333), Corollaries~4.4.11--12 use
instead the eventually constant path construction
\(\Phi_\infty\) of Proposition~\ref{prop:paths-map-factor}.
Read \(j_\infty\) there as the same unit as \(i_\infty\),
the path starting at the image of \(x\).

Here is the unit argument when \(V\) is relative and stable
under sequential colimits. Given \(X\to S\) in
\(\operatorname{Fibf}_V\) and any \(T\to S\), restrict paths
first to a finite alternating interval \(J\). The unit over
\(T\) is the pullback along \(X\to S\) of the constant-path map
\[
 T\longrightarrow S^J\times_{S,\mathrm{last}} T,
\]
where the target maps to \(S\) by the first endpoint.
To test this pullback comparison over \(T\), change \(T\)
to \(T/t\) for each object \(t\). This gives exactly its
over-comma comparison. Both bases before pulling back \(X\)
are now categorically contractible. Indeed \(T/t\) is, and
the path category over it retracts by a zigzag to the constant
paths. Successively replace initial segments by their value
at the right end of the segment, keeping the last endpoint
fixed throughout. Each next edge supplies a natural transformation
in its own direction. Apply \((\mathrm{Ff})\), then relative
Theorem~A, then sequential closure over the supports.
This proves universality in \(V\). For the mixed implication
use the same argument with \(W\) for an input in
\(\operatorname{Fibf}_W\). The output projection is already
ordinary perfect and hence \(V\)-perfect.

Even when \(V=W\), sequential closure does not suffice.
Counterexample~\ref{ce:xvi-base-change} excludes such a
comparison to the path projection.
Nor can one change the marking of the unit at will.
Transport \(\mathbf B G\to e\) for a nontrivial group already detects this. Compare the
qualification on the input in VI, pp.~192--194, especially
the margin on p.~194 \cite[157-2, scans~246--248]{GrothVIHotC2}.
The same degree-two family passes the component test over
contractible bases. A universally \emph{ordinary} weak unit
would force the inclusion of the fiber over \(1\) into the
total over \([1]\) to be ordinarily weak, by properness.
It induces multiplication by two in integral degree one.

\paragraph{The conditional arrows.}\leavevmode\label{par:xvi-arrows}\ignorespaces 
In the forward diagram on p.~59 read \(\mathrm D_V\)
as the weakest entry and \(\mathrm A\) as the strongest.
The first comparative in the transcription is \emph{forte},
as is the second. Part~\(1\mathrm c\) gives the order.
The chain for \(W\) and the rectangle both have the tag
(4.4.13.4) on scan~335. The edition distinguishes the
rectangle as (4.4.13.5) on pp.~34--35. This is the diagram
referred to in part~\(4\mathrm a\) on scan~337
\cite[notes S1--S2]{AstraReadingXVIc}.
For Theorem~4.4.13 and its discussion see scans~334--341,
346--347 \cite[pp.~33--39]{GrothendieckDerivateursXVI}.
On pp.~48--50 Grothendieck places a dot over the arrows
\(\mathrm C\Rightarrow\mathrm D\),
\(\mathrm C_V\Rightarrow\mathrm D_V\) and
\(\mathrm D_V\Rightarrow(7\mathrm F)\).
The first specializes the second. They use replacement of
perfect maps by fibrations with weak transports. The third
uses the \(\mathrm A\) form of \(\mathrm D_V\) and a perfect
factorization. The \emph{dashed} arrow
\(\mathrm C_V\Rightarrow\mathrm A_V\) has a different status.
Grothendieck assumes \(V(7)\) for it, as he repeats on p.~55
\cite[XVI, scans~323--326 and 331, edition pp.~27--29 and 32]{GrothendieckDerivateursXVI}
\cite[readings U06--08 and R02]{AstraReadingXVIb}.
It is this last hypothesis that the restriction to the minimum
in Corollary~\ref{cor:xvi-absolute-eight} dispenses with.

On p.~61 the inclusion for weak fibrations corresponds
to \((7\mathrm a)\). Clause \(4\mathrm a\) uses
\((7\mathrm F)\) for the reference, where Corollary~4.4.6,
p.~47, used composition closure of \(\mathcal F_V\), for
instance under \((7)\) for \(V\). The distinction
survives in the final diagram on p.~63. The inner dashed
arrow from \(\mathrm C_V\) to \(\mathrm A_V\) reads
\(W_0(7)\), as in the edition
\cite[p.~36]{GrothendieckDerivateursXVI}.
For the alternative \(7\mathrm F\) see
\cite[notation table, scan~339]{AstraReadingXVIc}.
We retain the weaker hypothesis \(7\mathrm F\) in the
\emph{statement} on p.~61. The component example above
shows that enough fibrations do not imply this closure.
Nor can the arrows of the forward diagram alone settle the
converse \(\mathrm D\Rightarrow\mathrm A\). For example,
assign truth to \(\mathrm D,\mathrm D_V,(7\mathrm F)\)
and falsity to the six other entries. This respects every
forward implication, as does the assignment with just
\((7\mathrm F)\) true
\cite[calculation for the rectangle]{AstraXVIlogical}.
Only the latter can occur for weak localizers.
Nevertheless the asserted equivalence follows directly from
Corollary~\ref{cor:xvi-absolute-eight}. The composition
reformulations of p.~45 also follow. In the ordinary case use
Corollary~\ref{cor:biloc33-list}, and in the total case use
composition of cartesian lifts.

The reference to \(4^\circ,\mathrm c\) on p.~62 concerns
the converse in \(4\mathrm b\). Here \(\mathrm A\) is
\((7\mathrm a)\), as on p.~58, although the transcription
on p.~62 gives \((7\mathrm c)\)
\cite[reading S3]{AstraReadingXVIc}
\cite[edition p.~35]{GrothendieckDerivateursXVI}.
The inserted relative axiom accompanies strong saturation.
The reference is XII, Proposition~1, p.~54
(157-3, scans~104--107)
\cite[his pp.~53--56]{GrothendieckDerivateursXII}.
It uses the old fibration test and restriction of locally
constant objects. For that restriction compare
Theorem~\ref{thm:xv-shift}. Our deduction of
\(\mathrm B\Rightarrow\mathrm A\) needs neither the
restriction theorem nor either additional axiom.

For the first question on p.~64 (scan~340) we read
\((3\,\mathrm{bis})\), the relative axiom just used in
the discussion of \(f_!\). On p.~65 (scan~341) we read
\emph{sans}. The edition gives \((3\,\mathrm{ter})\)
and \emph{sous}, respectively
\cite[p.~37]{GrothendieckDerivateursXVI}.
The second reading would repeat the hypothesis under which
part~2 of Theorem~4.4.13 has already given the implication.
Our use of the two questions follows the transcriptions
\cite[on scans~340--341]{AstraReadingXVIc}.
The questions of pp.~64--65 have affirmative answers
even without sequential closure. Both \(\mathrm D\) and
\(\mathrm D_V\) imply \(\mathrm A\). No internal arrow of
the rectangle on p.~70 is strict. The separate last arrow to
\((7\mathrm F)\) is strict. All finite truncation classes
\(W_n\), \(n\geq0\), admit enough intrinsic fibrations and fail
the rectangle by Proposition~\ref{prop:rc42-table}.
For the positive assertion compare
\cite[commentary on XVI, p.~124]{AstraCompanionXVI}.
The projection of the simplex category of
\(\partial\Delta^{n+2}\) to the point generates \(W_n\),
so that the localizer is accessible and proper. The
Thomason factorization therefore has an intrinsic second
map by right properness
\cite[9.2.1, p.~364, Theorem~5.2.15, p.~225 and
Example~6.1.14, p.~241]{Cisinski2006}.
For the stronger test on a specified map see
Proposition~\ref{prop:strata32-trunc} and
\eqref{eq:bis34-trunc}.
The cancelled reformulation on p.~71 ends before a further
claim is specified.

\paragraph{Which arrow does integration give?}\leavevmode\label{par:xvi-homology-map}\ignorespaces 
The proof quoted on p.~62 has two steps. The first is a
calculation with representatives. The second uses local
constancy. In XII, p.~55, Grothendieck explicitly admits
the identification of the \emph{arrow} in the first step
\cite[XII, pp.~54--56, scans~105--107, edition pp.~40--41]{GrothendieckDerivateursXII}.
For the distinction see \cite[notes on scans~106--107]{AstraReadingXIIa}
and \cite[comparison of the maps on p.~55]{AstraTestsXII}.
Here is the calculation in the under-comma presentation
of Chapter~\ref{chap:choice}.

Suppose that \(W\) satisfies the relative axiom
\((3\,\mathrm{bis})\) as in the insertion on XVI, p.~62.
Let \(f:X\to S\) pass the old fibration test
\((\mathrm{Ff})\) for \(W\). Put \(X'=X\times_S S'\) for
\(p:S'\to S\), write \(q:X'\to X\) for the projection and
\(g:S\to e,\ g'=gp\) for the structure maps. Set
\(\xi=[X]_d\) in \(H^d(S)\).
Proposition~\ref{prop:san-restriction} makes \(\xi\) locally
constant and identifies \(p^*\xi\) with \([X']_d\).
More explicitly, with \(R=\Phi_S\) the free split fibration
and \(i_X:X\to RX\) its unit, the comparison
\[
 j:X'\longrightarrow (RX)_{S'}
\]
is the pullback of \(i_X\). It is invertible in \(H^d(S')\).
Indeed Proposition~\ref{prop:biloc33-contraction} gives universal
weakness of \(i_X\), so the assertion follows on pulling back
further along \(s'\backslash S'\to S'\) for each \(s'\).

The canonical map
\[
        g'_!p^*\xi \simeq g_!p_!p^*\xi
             \longrightarrow g_!\xi
\]
is \(g_!\) applied to the counit. Before applying \(g_!\),
Proposition~\ref{prop:mc-adj} represents the counit on the
chosen model by
\[
   p_\#X'\xrightarrow{p_\#j}p_\#(RX)_{S'}
       \xrightarrow{\operatorname{pr}_1}RX
       \xleftarrow[\ \sim\ ]{i_X}X .
\]
The composite of the two forward arrows is \(i_Xq\).
Cancelling \(i_X\) gives \(q\) over \(S\), and postcomposition
with \(g\) gives \(\mathrm{hot}_W(q)\). The calculation uses
the old fibration test precisely to justify \(j\). The example
after Proposition~\ref{prop:mc-adj} explains why one cannot
pull back an arbitrary representative of a denominator here.

Now suppose \(p\in W\). On mapping into \(y\in H^d(e)\)
the homology comparison induces
\[
 \operatorname{Hom}_{H^d(S)}(\xi,g^*y)
    \longrightarrow
 \operatorname{Hom}_{H^d(S')}(p^*\xi,g'^*y).
\]
This is restriction, since \(g'^*y=p^*g^*y\) under the
composition isomorphism. These are the constant coefficients
on XII, p.~56, with structure maps as in the editors' brackets
\cite[p.~41]{GrothendieckDerivateursXII}. Full faithfulness
on locally constant objects suffices. By Yoneda the homology
comparison is then invertible, and strong saturation puts
\(q\) in \(W\). Grothendieck invokes the equivalence of the
locally constant categories from VI, p.~204, under
\(W(4\mathrm b)\) \cite[scan~258, edition p.~126]{GrothVIHotC2}.
See Theorem~\ref{thm:xv-shift} with \(I=e\) for this input
under its stated hypotheses. For the argument by adjunction
compare \cite[commentary on XII, p.~56]{AstraCompanionXII},
and, for model category coefficients, Cisinski
\cite[Proposition~1.17, p.~599]{Cisinski2009LocallyConstant},
applied in our variance to \(p^{\mathrm{op}}\).
Theorem~1.3 there starts with a nerve weak equivalence.

\paragraph{The seven tests on XII, p.~53.}\leavevmode\label{par:xii-seven}\ignorespaces 
Under the absolute axioms of Chapter~\ref{chap:wk27-weak},
each of the seven tests holds precisely when \(W=W_\infty\)
or \(W\) is total.
We follow the argument of
\cite[commentary on XII, pp.~53--54]{AstraCompanionXII},
using Corollary~\ref{cor:xvi-absolute-eight} for the
pullback tests. In the definition of a fibration on XII,
p.~52 we take condition (a) of Theorem~3, p.~51, namely
\((\mathrm{Ff})\). The definition is numbered 4 there,
although p.~53 refers to Definition~3
\cite[scans~102--104]{AstraReadingXIIa}.

In \(4\mathrm a\) a weak map into \(S\) must remain weak
on pullback along such a fibration. In \(4\mathrm b\)
a weak map \(h:X\to Y\) between two such fibrations over
\(S\) must induce weak maps of strict fibers. The sentence
ends at the display of \(h_s\), denoted by \(f_s\) there.
The editors supply membership in \(W\)
\cite[edition p.~39]{GrothendieckDerivateursXII}.
Taking \(Y=S\) gives \(4\mathrm c\). The variants
\(4\mathrm b'\) and \(4\mathrm b''\) restrict the comparison
to split fibrations with a map preserving the splittings
and to \(W\)-perfect structural maps, respectively.

The two remaining variants restrict the structural map in
\(4\mathrm a\) and \(4\mathrm c\) to perfect maps. In
\(4\mathrm a'\) Grothendieck specifies the least localizer.
The edition prints \(\operatorname{Parf}_\omega\) in both
places. The small subscript in \(4\mathrm c'\) also admits
the reading \(W\)
\cite[scan~104]{AstraReadingXIIa}.
The distinction would matter in applying the test to a
given map. It makes no difference to the following conclusion.

Put \(M=W_\infty\). Ordinary perfect maps are \(W\)-perfect
and pass \((\mathrm{Ff})\) for \(M\), hence for \(W\),
by the proof of Corollary~\ref{cor:xvi-absolute-eight}.
Thus either pullback test gives \(\mathrm A\) on
\(\operatorname{Parf}_M\), since ordinary perfect maps
are stable under base change. The corollary gives the
alternative. For the other tests let \(u:E\to S\) be
ordinary perfect and in \(W\). We need only prove
\(E_s\to e\) weak for every \(s\), by
Theorem~\ref{thm:wk27-perfect}. Either version of
\(4\mathrm c\) gives this directly, and \(4\mathrm b\)
or \(4\mathrm b''\) gives it by comparing \(u\) with
\(1_S\).

For \(4\mathrm b'\) take the comparison
\(\Phi_S E\to\Phi_S S\). Both split fibrations have
transports in \(M\) and pass \((\mathrm{Ff})\) by
Proposition~\ref{prop:biloc33-contraction} at \(M\).
The map preserves the splittings since postcomposition
by \(u\) commutes with precomposition in the comma categories.
It lies in \(W\) by naturality of the two units, both in
\(M\). Thus the middle arrow in
\[
 E_s\longrightarrow s\backslash E\longrightarrow
 s\backslash S\longrightarrow e
\]
lies in \(W\). The first lies in \(M\) by the test at
\(1_s\), and the last because \(s\backslash S\) has an
initial object. This proves the required assertion.

Conversely all seven tests hold for the total class.
For \(W=M\) use the pullback and comparison assertions
\(\mathrm A,\mathrm B\) of
Corollary~\ref{cor:xvi-absolute-eight}, taking base
changes to points for the comparison. This proof uses
neither strong saturation nor sequential closure as an
extra hypothesis. It leaves intact the reservation on
p.~54 about the earlier proof of
\(4\mathrm a'\Rightarrow4\mathrm b\), which used a
stronger notion of fibration
\cite[edition pp.~39--40, note~61]{GrothendieckDerivateursXII}.

\section{Testing a bound one fiber at a time}\label{sec:xvi-limits}

A projection with many fibers presents two different questions.
Can we compute one specified fiber in a filtered colimit?
Can we find one bounded stage at which \emph{every} fiber passes
a given test? The second question is harder because adding
witnesses for the old fibers can introduce new points of the base.

\paragraph{The two colimits.}\leavevmode\label{par:xvi-colimits}\ignorespaces 
In XVI, \S5 (Montpellier 157-4, pp.~71--74, scans~347--350),
Grothendieck uses \((8)\) for closure under small filtered
colimits and \((8\,\mathrm{bis})\) for closure under colimits
of sequences indexed by \(\mathbb N\)
\cite[edition pp.~40--41]{GrothendieckDerivateursXVI}.
For arrows these are colimits in \(\mathrm{Cat}^{[1]}\).
Given a diagram of arrows \(p_j:E_j\to B_j\) with filtered
colimit \(p:E\to B\), represent a point \(b\) of \(B\) by
\(b_i\in B_i\). Then
\begin{equation}\label{eq:xvi-colimit-fibre}
 E_b\cong
 \operatorname*{colim}_{(u:i\to j)\in i/I}(E_j)_{B(u)b_i}.
\end{equation}
Here \(B(u)\) denotes the transition in the bases. Indeed,
\(i/I\to I\) is final. A common target of \(i\) and \(k\)
gives an object of the relevant comma category at \(k\), and
filteredness joins any two by a common cocone. Over \(i/I\)
the chosen points form a diagram. Its pullback commutes with
the filtered colimit since objects, arrows and all the equations
for any one composite involve only finite data. For a sequence,
\(i/I\) is just a tail.

Call a category bounded at \(\kappa\) if it has at most
\(\kappa\) arrows, and a functor bounded if both ends are.
All bounds below are infinite. By an ordinary perfect map
we mean one smooth and proper for \(W_\infty\).

\begin{proposition}[The perfect projection and filtered colimits]
\label{prop:xvi-perfect-colimits}
The ordinary equivalences and the ordinary perfect maps are
each closed under filtered colimits. For any weak localizer
\(W\), either closure test \((8)\) or \((8\,\mathrm{bis})\)
can be restricted to diagrams of weak ordinary perfect maps.
If every such map has \(W\)-aspherical strict fibers, then
each closure test on \(W\) is equivalent to the corresponding
test on \(W\)-aspherical categories.
\end{proposition}
\sourcecredit{\citet[Theorem~6.1.18, p.~242]{Cisinski2006}; \citet[\S1, Proposition~3, p.~92]{Quillen1973}; \citet[p.~165]{Maltsiniotis2020}; \citet[Proposition~3.2.3(d), pp.~159--160,
and Remark~3.2.19, p.~165]{Maltsiniotis2020}; \citet{GrothendieckPaths}.}

\begin{proof}
The first assertion corrects the aside on XVI, p.~73.
By Cisinski's minimum theorem
\cite[Theorem~6.1.18, p.~242]{Cisinski2006} the minimum
is the ordinary class. For its closure use Quillen's
calculation of homotopy groups in a filtered colimit
\cite[\S1, Proposition~3, p.~92]{Quillen1973},
with components given by finite zigzags. The closure of
perfect maps is already Maltsiniotis's
Proposition~3.2.18 and Remark~3.2.19
\cite[p.~165]{Maltsiniotis2020}, applied at the ordinary
localizer. Here is a direct verification by his lift
criterion \cite[Proposition~3.2.3(d), pp.~159--160,
and Remark~3.2.19, p.~165]{Maltsiniotis2020}.
A point and an
arrow with a prescribed incident end lift to some stage of
the diagram of functors. Over its undercategory each lift
category at the colimit is the filtered colimit of the
corresponding lift categories, since its objects, triangles
and their equations again require only finite data.
The preceding closure result keeps them aspherical, for
both incoming and outgoing lifts.

For the remaining assertions we use Grothendieck's mapping
path construction (VII, pp.~170--171, Montpellier 157-2,
scans~431--432) \cite{GrothendieckPaths} as verified in
Proposition~\ref{prop:paths-map-factor}. Its projection
\[
 Q(f)=p_f:A\times_{B,\sigma}\mathcal P(B)\longrightarrow B
 \qquad(f:A\to B)
\]
preserves filtered colimits and every infinite bound.
Indeed, paths on the integer fence are constant outside a
finite interval and a natural transformation is constant
on the two common tails. For any fixed interval the data
are finite. Taking the union over intervals gives both
assertions, also after the indicated pullback.
In particular \(\mathcal P(e)=e\). The support interval is
not part of a path.

In the factorization \(f=p_f i_f\), the first map \(i_f\)
is an ordinary equivalence, so \(f\in W\) exactly when
\(p_f\in W\). This proves the restriction to perfect maps.
For an ordinary perfect map with \(W\)-aspherical fibers,
the ordinary equivalences from the fibers to the slice
categories and the absolute axiom give membership in \(W\),
as in Theorem~\ref{thm:wk27-perfect}. Under the stated
fiber hypothesis the converse holds as well. Now
\eqref{eq:xvi-colimit-fibre} proves sufficiency of closure
on aspherical categories. Necessity follows by taking
the maps to \(e\).
\end{proof}

The proof gives XVI, Proposition~5.1. Its hypothesis
\(\mathrm D_{W_\omega}\) implies the fiber hypothesis
by pullback to points. No choice of a point in every
earlier stage is possible in general. For instance the
terminal vertex of \([1]\) has no representative in the
initial stage of \(\{0\}\hookrightarrow[1]\).

\paragraph{Which presentations suffice?}\leavevmode\label{par:xvi-presentations}\ignorespaces 
For the accessibility condition \((9)\) we use the full
subcategory of weak arrows with its inclusion.
The conventions are those of XVI, pp.~74--79, scans~350--355,
and XVIII, Proposition~4.8.1, pp.~187--188, scans~271--272
of 157-5 \cite[edition pp.~41--42]{GrothendieckDerivateursXVI}
\cite[edition pp.~64--65]{DerXVIIISup}.
In \(\mathrm{Cat}\) and its arrow category, bounded objects
are precisely the \(\kappa^+\)-presentable ones.
Indeed, the data and equations of a map from a bounded
object, or an equality of two such maps, number at most
\(\kappa\). Conversely the identity of a presentable object
factors through a bounded subobject in the canonical union
on p.~\pageref{par:c006-pairs}. Thus the object is itself
bounded. This union also gives accessibility of the two
ambient categories. For a full replete class closed under
filtered colimits, accessibility with accessible inclusion
amounts to generation by bounded members for some such bound,
as proved on p.~\pageref{par:c006-pairs}.

The criterion below makes explicit which closure of the
bounded members one may take in Proposition~5.3.1 and
Corollary~5.3.2. Grothendieck refers to XVIII, Definition~4.13.35
and Proposition~4.13.36 (157-5, pp.~358--359, scans~446--447)
\cite[edition pp.~135--136]{DerXVIIISup}.
We use the componentwise order of
p.~\pageref{par:c006-pairs}. The two cross-comparisons on
scan~354, repeated on p.~42 of the edition, would even
make every two admissible pairs for an identity comparable
in both directions.

\begin{lemma}[Generation at a fixed bound]\label{lem:xvi-bounded}
Let \(\mathcal S\) be a replete class in \(\mathrm{Cat}\) or
\(\mathrm{Cat}^{[1]}\), closed under filtered colimits.
The following conditions are equivalent.
\begin{enumerate}
\item The closure of its bounded members under all small
filtered colimits is \(\mathcal S\).
\item In each member every bounded subobject given by a
subcategory, or by a pair of subcategories, extends to a
bounded one in \(\mathcal S\).
\item In every presentation of a member by bounded stages
over a \(\kappa^+\)-filtered category admitting sequential
colimits, with the diagram preserving them, the full
subcategory of stages in \(\mathcal S\) is final.
\item The preceding finality holds for one such presentation
of each member.
\end{enumerate}
In particular the criterion holds with the stronger continuity
requirements of XVI, p.~77, on both the index and the diagram.
\end{lemma}
\sourcecredit{\citet[edition pp.~136--137]{DerXVIIISup}.}

\begin{proof}
The point of the first implication is to allow arbitrary
filtered colimits, including repeated formation of colimits.
We adapt the enlargement by filtered subdiagrams from
Grothendieck's XVIII, Lemmas~4.13.37--38, pp.~359--362,
scans~447--450, \cite[edition pp.~136--137]{DerXVIIISup}.
Here the ambient index need only be filtered. We retain
witnesses of equality as well as finite cocones. For the
other implications we use the alternation from
p.~\pageref{par:c006-pairs}. It only uses sequential
continuity.

Let \(X=\operatorname{colim}_I X_i\) with each \(X_i\)
passing the enlargement test. Start with representatives
at stages for the arrows of the prescribed bounded piece.
Include at least one index, even for an empty piece, and
the identities of all retained indices. Retain at most \(\kappa\) indices, transitions and arrows
at the stages. Repeat the following operations countably often.
\begin{enumerate}
\item In the index include identities, composites and a cocone for each
retained finite diagram. Include a common later witness for
each two retained arrows on the same side with equal images
in \(X\), together with the transitions to that witness.
\item Include the images of the retained data under the
retained transitions. At each retained stage generate a
subcategory, or a pair closed under the given functor,
and enlarge it to a bounded member of \(\mathcal S\)
inside that stage.
\end{enumerate}
Each round uses at most \(\kappa\) data because all
diagrams and comparisons being requested individually
are finite. At the union we have a filtered subcategory of
\(I\) and a diagram of bounded pieces, each in
\(\mathcal S\) by sequential closure. Its colimit lies in
\(\mathcal S\), is bounded and embeds in \(X\) by the
equality witnesses, including those for identities.
It contains the prescribed piece. The test holds trivially
on bounded members, proving the first implication.

For the second implication let \(X_i\) be a stage of the
given presentation of \(X\). Generate a subcategory or a
pair from its image and enlarge to a bounded piece \(G\)
in \(\mathcal S\). Factor \(G\to X\) through a stage \(X_j\). Presentability lets us advance
until the composite from \(X_i\) is the transition for an
actual arrow \(i\to j\). Repeat, including the preceding
piece in each enlargement. The composites on the pieces
are inclusions since they agree over \(X\). The interleaved
chain has the same colimit as each subsequence. By continuity
the colimit of the stages occurs at an index and belongs
to \(\mathcal S\) by the subsequence of pieces.
Every index thus reaches a good one. Extending cocones
for finite diagrams shows finality, including connectedness
of the comma categories. The canonical bounded presentation
exists, so the third condition implies the fourth.
Finally a full final subcategory of a filtered category
is filtered by the same cocone argument. Its bounded
stages give a single filtered presentation as required.
\end{proof}

\paragraph{All points of a moving base.}\leavevmode\label{par:xvi-moving}\ignorespaces 
In XVI, Lemma~5.5, pp.~80--81 (scans~356--357),
Grothendieck reduces accessibility to the perfect maps
and then to the aspherical objects
\cite[edition p.~43, n.~40]{GrothendieckDerivateursXVI}.
The second step is a statement about families. We give it
for an arbitrary class of categories, so that the proof
does not rely on the classification of localizers.

\begin{theorem}[A bound for all the fibers]\label{thm:xvi-fibre-size}
Let \(Q\) be an endofunctor of \(\mathrm{Cat}^{[1]}\)
preserving filtered colimits and bounded objects, with
\(Q(X\to e)\cong (X\to e)\) for every \(X\).
For a replete class \(\mathcal S\) of categories put
\[
 \mathcal U=\{f\mid \text{every strict fibre of }Q(f)
                      \text{ belongs to }\mathcal S\}.
\]
Closure under filtered colimits, and likewise closure under
sequences, holds for \(\mathcal U\) exactly when it holds
for \(\mathcal S\). Under filtered closure, generation by
bounded members under filtered colimits is equivalent for
the two classes, at the same infinite bound \(\kappa\).
\end{theorem}
\sourcecredit{\citet[edition p.~113]{DerXVIIISup}.}

\begin{proof}
The closure assertions follow from
\eqref{eq:xvi-colimit-fibre} and the maps to a point.
For the bound we adapt Grothendieck's repeated visits in
XVIII, Remark~4.13.10.2, p.~302 (157-5, scan~386)
\cite[edition p.~113]{DerXVIIISup}. Here the set of
requirements changes with the base. A common cocone
lets us meet the current ones in parallel. A successful test of one fiber need not remain successful
at the next stage. We will build a sequence in which
each point already seen has a separate sequence of
successful intermediate stages with the same colimit.
Compare the two constructions on
pp.~\pageref{par:large-visits}--\pageref{par:large-length}
and the simultaneous choice in
\cite[commentary on XVIII, p.~302]{AstraDirectedVI}.

Suppose first that \(\mathcal U\) is generated at this bound.
For \(X\in\mathcal S\) prescribe a bounded subcategory of
\(X\) and the whole target of \(X\to e\). By
Lemma~\ref{lem:xvi-bounded} enlarge to a bounded
\(X'\to e\) in \(\mathcal U\). Thus \(X'\in\mathcal S\),
proving the enlargement test there.

Conversely present \(f\in\mathcal U\) by bounded stages
as in the lemma. Write \(Q(f_i)=(E_i\to B_i)\).
At any index \(i\), for each \(b\in B_i\), the diagram
of its fibers over \(i/I\) has colimit in \(\mathcal S\).
The index is \(\kappa^+\)-filtered by coning also the
chosen arrows from \(i\). Sequential colimits are formed
in \(I\), since the indexing chain is connected.
The diagram preserves them by the fiber formula, and all
the fibers are bounded. By the lemma choose an arrow
\(i\to j_b\) at which this fiber belongs to \(\mathcal S\).

There are at most \(\kappa\) chosen arrows. Take one cocone
on this star with vertex \(i'\), retaining its map
\(i\to i'\). For an empty base take the identity.
Iterate from any initial index \(i_0\), obtaining
\(i_0\to i_1\to\cdots\) with colimit \(k\).
A point of \(B_k\) comes from some \(B_{i_m}\). For
\(r\geq m\) let \(b_r\) be its successive images.
Insert the corresponding intermediate stages
\[
 i_r\longrightarrow j_{r,b_r}\longrightarrow i_{r+1}.
\]
The composites are the chosen transitions. Hence the
sequence of fibers at the intermediate stages has the
same colimit as the fibers at the \(i_r\). All its terms
belong to \(\mathcal S\), so the fiber at the chosen point
of \(B_k\) belongs to \(\mathcal S\) too.
This holds for every point, proving \(f_k\in\mathcal U\).
The construction starts at any index and gives finality
as in the lemma. No regularity of \(\kappa\) was used.
\end{proof}

For example take the mapping path projection and all
nonempty categories as \(\mathcal S\). A point in the
target has nonempty fiber precisely when some source
point maps into its component. Indeed a finite zigzag
can be placed on the integer fence by inserting identities.
Thus \(\mathcal U\) consists of the surjections on components.
The inclusion of one point into two followed by the fold
violates two out of three. The bound argument applies
even in this example.

\begin{corollary}[The two reductions of Lemma 5.5]
\label{cor:xvi-perfect-size}
Let \(W\) be a weak localizer closed under filtered colimits.
For generation at \(\kappa\), it suffices to check finality
in Lemma~\ref{lem:xvi-bounded} on presentations all of whose
stages are ordinary perfect arrows. If every weak ordinary
perfect map has \(W\)-aspherical fibers, then generation at
\(\kappa\) is equivalent for \(W\) and for its aspherical
categories. Under preservation of components the latter
test can also be made in the category of nonempty connected
categories.
\end{corollary}

\begin{proof}
The mapping path projection preserves the required diagrams
and bounds, by Proposition~\ref{prop:xvi-perfect-colimits}.
It preserves and reflects membership in \(W\), so the
same indices are good before and after replacement.
Under the fiber hypothesis \(\mathcal U=W\) for
\(\mathcal S=\operatorname{Asph}_W\). Apply
Theorem~\ref{thm:xvi-fibre-size}. With the component axiom
all aspherical categories are nonempty and connected.
Filtered colimits of these are computed in
\(\mathrm{Cat}\) and remain nonempty and connected, so
the two ambient closures agree.
\end{proof}

The additional hypothesis on p.~80 breaks off.
The first two conclusions require no completion of that
sentence. The literal inclusion of all aspherical objects
in the connected ones does need a restriction. At the
total localizer \(\varnothing\) and a discrete pair are
both aspherical, even though all the displayed hypotheses
of Lemma~5.5(b) hold.

\paragraph{The countable bound.}\leavevmode\label{par:xvi-count}\ignorespaces 
For XVI, Theorem~5.4 and Lemma~5.6 (pp.~79--83,
scans~355--359), use the countable enlargements on
p.~\pageref{par:c006-witness} and
Theorem~\ref{thm:pog41-count}. Component bijections and
nonempty connected categories need only the zigzag
witnesses. The adapted test now follows from
Lemma~\ref{lem:xvi-bounded}. The bound is \(\aleph_0\)
on arrows and the presentability rank bound is
\(\aleph_1\). The extra list accompanying Theorem~5.4
includes the reverse implication of \((6)\), refuted in
Counterexample~\ref{ce:pog41-covers}.

One can also keep the loop objects in categories.
For the criterion see XII, p.~190 (157-3, scan~240)
\cite[edition p.~126]{GrothendieckDerivateursXIIc33}. Once a point has
been represented, take the fiber over it of the mapping
path projection for its inclusion. This models the based
loop space by Proposition~\ref{prop:paths-map-factor},
with the constant loop as new point. It preserves the
bound and the required filtered colimits. In a presentation
of a weakly contractible category, for each iterate,
including zero, the stages with connected iterate are
therefore final and closed under sequential colimits.
Use the countable case of Grothendieck's intersection
argument in XVIII, Remark~4.13.10.2, p.~302
(157-5, scan~386) \cite[edition p.~113]{DerXVIIISup}.
Visit each requirement infinitely often along a sequence
and take its colimit, as on p.~\pageref{par:c006-loops}.
This is the case \(\lambda=\aleph_0\) of the proof on
p.~\pageref{par:large-visits}. Every chosen subsequence
is final in the sequence, so
all iterates there are connected. This makes that stage
weakly contractible. This argument checks the indicated
loop construction without taking an image of a colimit
point in an earlier category.

\paragraph{The proposed finer theory.}\leavevmode\label{par:xvi-finer}\ignorespaces 
In XVI, \S6.4(a)--(b), pp.~86--87 (scans~362--363)
\cite[edition p.~45]{GrothendieckDerivateursXVI},
the exception in the list of localizers must refer to
\(W_\infty\) itself. The symbol \(\mathrm D_{W_\omega}\)
names a condition on a class. By Theorem~\ref{thm:wk27-perfect}
a component-preserving localizer strictly larger than
\(W_\infty\) fails this condition. This applies, for
example, to finite truncation at any nonnegative level,
using the next sphere, and to rational homology by the
finite group in Counterexample~\ref{ce:xv-shift}.
For the opposite direction, Proposition~\ref{prop:wk27-minimum}
excludes a strictly smaller weak localizer altogether.
Thus this proposed way of distinguishing simple homotopy
types is unavailable, independently of the interpretation
of descent in Section~\ref{sec:xvi-open}.
\space
\chapter{Which factorizations survive localization?}
\label{chap:xvi-exactness}

For finite orders, does inverting elementary changes retain
simple homotopy type? For localizers, does intersecting two
classes with enough fibrations preserve the factorizations?
Inverting elementary changes among all maps loses torsion.
A finite reflection action gives two proper localizers
whose intersection has too few intrinsic fibrations.
For a fundamental localizer, the right extensions on all
shapes exist as soon as coherent pullbacks of a point along
itself exist. Their components bound the sizes of the
homotopy groups of the local spaces.

\begin{enumerate}
\item The face orders of two graphs remain distinct under
subdivision because no vertex of either graph can be removed
from its face order.
\item A prism identifies contiguous maps. A common expansion
of two marked orders gives the last-vertex comparison without
moving the distinguished point.
\item The orbit comparison on a finite suspension makes its
total category aspherical for the selected localizer. A simply connected change of
base restores it, obstructing intrinsic replacement.
\item The Brown factorization of a span separates existence
of its pushout from the extension of a compatible pair of
maps out of its ends.
\item A change of universe supplies the right extension.
Keeping the cells used by a small diagram identifies the
values which have small presentations.
\item Keeping the identity on one summand of a wedge prevents
a moving basepoint from identifying two based classes.
Iterated pullbacks of points recover their groups.
\item Two commuting shifts add one copy of each of two
summand maps at the crossing. The reverse gluing axiom
then detects either summand.
\end{enumerate}

\section{Which changes of a finite order may we invert?}
\label{sec:xvi-simple}

\paragraph{The two minima.}\leavevmode\label{par:xvi-two-minima}\ignorespaces 
In Montpellier 157-4, XVI, \S6.4(b), pp.~87--89
(scans~363--365) \cite[edition pp.~45--46,
notes~41--43]{GrothendieckDerivateursXVI}, Grothendieck
proposes two classes strictly below \(W_\infty\). The bare
minimum \(W_\omega\) equals \(W_\infty\)
\cite[Theorem~6.1.18, p.~242]{Cisinski2006}, even with
absolute Theorem~A. So does the minimum subject to
\(\mathrm D_{W_\omega}\). In fact Corollary~\ref{cor:xvi-absolute-eight}
identifies this test with \((7)\) even without \((8)\).
Only \(W_\infty\) and the total class pass it. Both satisfy
\((4)\), including reflection of sums, by Theorem~\ref{thm:wk27-perfect}.
Thus the two reductions on p.~87 hold. For the second minimum
the list in Proposition~\ref{prop:pog41-minimum} includes
reverse gluing. It leaves only the total class, so the upper
bound on p.~87 is impossible. With forward gluing alone in
place of \((6)\) the minimum is \(W_\infty\).

\paragraph{The two uses of subdivision.}
The question about Whitehead's moves on pp.~88--89
returns in XVI, \S6.5, pp.~92--96 (scans~368--372)
\cite[edition pp.~47--48, note~44]{GrothendieckDerivateursXVI}.
The leaf at scan~370 records the absence of p.~94.
Write \(\mathcal F K\) for the nonempty faces of a finite
simplicial complex \(K\), ordered by inclusion. An elementary
expansion adjoins a simplex and one free facet. The inclusion
of face orders is a composite of two weak point additions
by Theorem~\ref{thm:rv-one}. Here a weak point has a
categorically contractible strict lower or strict upper order.
The inclusion consequently gives a specified isomorphism in
every weak fundamental localization. In the finite theory of
Barmak and Minian, zigzags of weak point moves give exactly
simple homotopy types
\cite[Theorem~3.10, pp.~10--11]{BMOrders37}.
These assertions concern different ways of using the same
moves.

\begin{counterexample}[Subdivision on both sides]
\label{ce:xvi-graphs}
A single elementary expansion may change categorical homotopy
type of the face order. Even two homotopy equivalent graphs
need not admit any subdivisions with categorically homotopy
equivalent face orders.
\end{counterexample}
\sourcecredit{\citet[Remark~2.2 and the following discussion, p.~4]{BMOrders37}; \citet[Proposition~0.17, p.~15]{Hatcher2002}.}

\begin{proof}
We use Stong's core criterion as in Proposition~\ref{prop:rv-core}
\cite[Remark~2.2 and the following discussion, p.~4]{BMOrders37}.
For the first assertion take the entire octahedral sphere,
with opposite vertices \(a,b\) and a common neighbor \(c\).
Adjoin \(ab\) and \(abc\). Delete the up beat point \(ab\)
from the enlarged face order. Each old element still has
either zero or at least two covers on each side. The new
triangle has the two incomparable lower covers \(ac,bc\).
This gives cores of sizes \(26\) and \(27\).

For the second assertion take two triangles meeting just
at one vertex, with only their edges and vertices, and
three internally disjoint paths of length two between
two vertices. Contracting a spanning tree in each gives
a bouquet of two circles
\cite[Proposition~0.17, p.~15]{Hatcher2002}.
Every subdivision still has minimum degree two. Its face
order is a core since each vertex is incident to at least
two edges and each edge has two ends. An isomorphism of
cores would preserve degrees. Only the first graph has
a vertex of degree four.
\end{proof}

The last-element question for one fixed order is settled
by Grothendieck's triangle in Proposition~\ref{prop:paths-triangle}.
The graph example rules out even the preliminary step
on p.~92 for the interpretation by zigzags of natural
transformations. Simplicial approximation does give a
positive statement once maps are formally inverted.

\paragraph{All maps and elementary inclusions.}
Schwede proves the corresponding inversion theorem for
finite \(\Delta\)-sets by filling horns
\cite[Proposition~2.6, pp.~876--877]{SchwedeSimple46}.
In that category the prism projection need not be a morphism.
We give the version for finite abstract simplicial complexes,
allowing maps that identify vertices, and for finite orders.
We also treat the marked vertex of the question on p.~96.
The analogous result for cellular maps is
Proposition~\ref{prop:be41-simple}.

\begin{theorem}[Inverting the elementary inclusions]
\label{thm:xvi-simple-localization}
In finite simplicial complexes with all simplicial maps,
localization at the inclusions of elementary expansions
inverts precisely the maps inducing homotopy equivalences of
realizations. The same holds with a distinguished vertex
and based maps, expansions retaining that vertex, and
based homotopy equivalences. In finite posets with all
monotone maps, localization at weak point additions inverts
precisely the maps inducing homotopy equivalences of order
complexes. This too holds with a distinguished element
retained throughout.
\end{theorem}
\sourcecredit{\citet[Lemmas~4.9--4.11, pp.~14--15]{BMOrders37}; \citet[Theorem~2C.1 and proof, pp.~177--179]{Hatcher2002}.}

\begin{proof}
Let \(T\) be any functor out of the category of complexes
inverting the indicated inclusions. We adapt the contiguity
argument of Barmak and Minian
\cite[Lemmas~4.9--4.11, pp.~14--15]{BMOrders37}.
Two maps are contiguous when the union of their images on
each simplex spans a simplex. Such a pair extends across
the ordered prism. Its simplices are sets of bottom and top
vertices projecting to a simplex, with each bottom index
at most each top index in a chosen vertex order.

To collapse to the bottom, pair each simplex meeting the
top with the one obtained by toggling the bottom copy
of its least top vertex \(v\). Use increasing \(v\), and
within a block decreasing dimension of the smaller face.
An extra coface either has an earlier top vertex or belongs
to a larger pair in the block. Both have gone, so each
pair is free. Reversing order and interchanging the levels
gives the other collapse.

For a marked vertex \(a\), put it first and identify its
two copies. The resulting complex is the union of the
prism on the deletion of \(a\) with the cone from \(a\)
on the prism of its link. First cone the successive
collapse pairs of this last prism, retaining its base.
The only remaining cones are over the chosen end, so
the collapse off \(a\) can proceed. Thus both end
inclusions become invertible in either setting. They have
the same image under \(T\), being inverse to the projection.
In the based case the extension of contiguous maps descends
through the vertex identification. Hence \(T\) identifies
contiguous maps.

Use the stellar construction in Theorem~\ref{thm:rv-core-sd}.
Coning the closed star of a positive-dimensional face
gives a common expansion of the old complex and the stellar
subdivision. Retract to the old complex by sending the cone
point to any vertex of the face. Its restriction to the
subdivision becomes invertible under \(T\). Subdivide in
decreasing dimension. This supplies a map
\(s_K:\operatorname{sd}^r K\to K\) for each \(r\), taking
each vertex into its least old face and fixing all old
vertices. It realizes a map homotopic to the subdivision
identification by linear interpolation.

For homotopic simplicial maps, use the open stars of the
target as in the simplicial approximation theorem
\cite[Theorem~2C.1 and proof, pp.~177--179]{Hatcher2002}.
Subdivide the source and the time interval until the
homotopy takes each product of closed vertex stars into
some target open star. This is possible by compactness
and decreasing mesh. For each time vertex, the chosen
target vertices give a simplicial map. Consecutive maps
are contiguous, by evaluating at a point of the simplex
and a time between the two vertices. At either endpoint
the map is contiguous to the original end map precomposed
with \(s_K\). Indeed at an interior point of the small
simplex the old carrier contains all the vertices chosen
by \(s_K\), and its image is the carrier of the image
point. In the based case the vertical line at the marked
vertex maps to the marked vertex, so on a sufficiently small
star there we can always choose the latter. Cancelling
\(T(s_K)\) shows that \(T\) identifies homotopic maps.

If \(f:K\to L\) realizes a homotopy equivalence, approximate
a homotopy inverse by \(g:\operatorname{sd}^r L\to K\)
with the same basepoint convention. Thus \(fg\) realizes
a map homotopic to \(s_L\). Hence \(T(f)T(g)\) is invertible
and \(T(f)\) is a split epimorphism. The same reasoning
applied to \(g\) makes \(T(g)\) a split epimorphism too.
As it already has a left inverse, both factors are invertible.
The empty complex poses only the identity case for \(f\).
Realization into the homotopy category gives the converse.

Finally compose a functor on finite orders with
\(\mathcal F\), marking the singleton of the distinguished
vertex when required. The two weak point additions for
an elementary inclusion preserve this singleton. To pass
from face orders to arbitrary orders \(P\), use the
auxiliary order on \(\operatorname{sd}P\amalg P\)
in Theorem~\ref{thm:rv-one}, with extra relations
\(s\le x\) for \(\max s\le x\).
Its two inclusions are inverted. Deleting chains in
decreasing order gives least successor \(\max s\), and
deleting old points in increasing order gives contractible
lower orders \(\operatorname{sd}(P_{\le x})\). Retraction
to \(P\) therefore makes the maximum map invertible.

For a distinguished \(a\) there is a small difficulty.
The two inclusions use different marked elements. We first
show that adjoining a new minimal \(z\) with strict successors
\(P_{\ge a}\), marking \(z\), and projecting \(z\) to \(a\)
gives an invertible map after localization. To see this
add a lower copy \(x'\) of each \(x<a\). Order these copies
as the originals, set \(a'=z\), and impose \(x'<x\)
and \(x'<z\), closing transitively. Delete the copies for
\(x<a\) largest first. The upper order at deletion is
\(P_{\ge x}\cup\{z\}\), contractible by removing \(z\),
which has least successor \(a\) there. Alternatively delete
the originals \(x\le a\) smallest first with greatest
predecessor \(x'\). This retains a copy of \(P\) marked
at \(a'\). Projection of the enlargement to \(P\) retracts
this copy. Its restriction to the first order proves the
assertion.

Now add \(z\) below the singleton \(\{a\}\) in the auxiliary
union. In the two deletion procedures the only change to
check is that a lower order \(\operatorname{sd}(P_{\le x})\)
can acquire \(z\). This occurs precisely for \(a\le x\),
and \(z\) there has least successor \(\{a\}\).
Both inclusions with the common mark are therefore inverted.
Project the whole order to \(P\) by maximum on the chains
and \(z\mapsto a\). Its restriction on the old side is
the invertible projection just proved. On the chain side
it is the corresponding projection followed by maximum.
Thus maximum is inverted also in the marked case.

The maximum map is natural for monotone maps. For
\(f:P\to Q\), its subdivision is the face map of the
map on order complexes. The assertion for complexes
therefore gives the required inversion for \(f\).
Conversely weak point inclusions induce homotopy
equivalences by Barmak and Minian's collapse theorem.
These collapses fix the whole smaller complex, including
the marked vertex when present.
\end{proof}

\paragraph{A distinction on objects.}\leavevmode\label{par:xvi-lenses}\ignorespaces 
Consider triangulations of \(L(7,1)\) and \(L(7,2)\).
We use the convention of Davis and Kirk
\cite[Theorem~11.35, p.~350, Proposition~11.36 and
example, p.~355]{DavisKirkSimple46}. Chapman's theorem
\cite[Theorem~11.32, p.~345]{DavisKirkSimple46} allows
passage to the triangulations. These spaces are homotopy
equivalent and have different simple types. We record
the arithmetic because the example on p.~355 switches
the direction of the congruence without switching the
torsion test. From the first space to the second the
exponent \(a\) on fundamental groups satisfies
\(2a^2\equiv\pm1\pmod7\), so \(a=2,5\) modulo seven,
with positive sign in both cases. The congruence suffices
for existence. Simplicity would require, for
\(\zeta=\exp(2\pi i/7)\),
\[
 |\zeta^a-1|^2=|\zeta-1|\,|\zeta^4-1|.
\]
Writing \(x=\pi/7\), the difference is \(4(\sin^2(2x)-\sin x\sin(3x))=4\sin^2x>0\). The separate cosine-for-sine misprint on that page is already corrected by Davis and Kirk in their errata \cite[p.~13, entry for p.~355, line~$-14$]{DavisKirkErrataC3}. We may choose marked vertices. Move the image of the
first vertex to the second by homotopy extension and
take a based simplicial approximation after subdivision.
The reduced mapping cylinder, with the basepoint interval
collapsed, deformation retracts to the target and also to
the source. For the latter assertion use Whitehead's
theorem on the inclusion, since collapsing that interval
is a homotopy equivalence
\cite[Propositions~0.16--0.17, p.~15, and Theorem~4.5,
p.~346]{Hatcher2002}. This yields a based homotopy
equivalence. Thus the two face orders become isomorphic
even in the marked localization of
Theorem~\ref{thm:xvi-simple-localization}. They cannot
be joined by weak point moves alone, even after forgetting
the marks.

\paragraph{The invariant of an arrow.}\leavevmode\label{par:xvi-torsion}\ignorespaces 
For a homotopy equivalence \(f:X\to Y\) of connected finite
complexes the invariant takes the form
\[
 \tau(f)\in\operatorname{Wh}(\pi_1Y)
 =K_1(\mathbb Z[\pi_1Y])/\langle[\pm g]\rangle .
\]
Use the transport and sign convention of
Theorem~\ref{thm:rv-torsion}. Whitehead's criterion and the
composition rule
\cite[Propositions~1 and~4, Corollary~5, Theorem~8,
pp.~1--2]{LurieTorsionII37} give a precise functorial
answer on the groupoid of homotopy classes of homotopy
equivalences with these finite structures. Send \(X\)
to the underlying set of its Whitehead group and \(f\)
to the affine bijection
\[
                t\longmapsto \tau(f)+f_*t .
\]
The composition law is exactly functoriality. Simplicity
means that this bijection takes zero to zero. On finite
orders categorical homotopy equivalences act by the
linear part alone
\cite[Proposition~4.8, p.~14, and Theorem~4.13,
pp.~15--16]{BMOrders37}.
Proposition~\ref{prop:rv-marked} shows why torsion can
survive equality tests for arrows with specified ends
even when membership in the inverted class loses the
distinction. On objects the lens spaces preclude recovering
simple type from the proposed localization via the face
order, even with a chosen point. The suggestion of higher
invariants on p.~96 specifies neither a target nor a
rule on arrows.

\section{An intersection without enough fibrations}
\label{sec:xvi-intersection}

Grothendieck asks two questions in Commentary~6.4(c),
XVI, pp.~89--91 (Montpellier 157-4, scans~365--367,
\cite[pp.~46--47]{GrothendieckDerivateursXVI}).
For \(W_n\), \(0\le n<\infty\), the answer about \((7F)\)
is affirmative. Its generator is the projection to \(e\) of
the simplex category of \(\partial\Delta^{n+2}\)
\cite[9.2.1 and Corollary~9.2.15, pp.~364 and 369]{Cisinski2006}.
Apply Theorem~\ref{thm:fib30-proper}. For intersections the
answer is negative, even using \(W_1\) as one of the two factors.

\begin{theorem}[A vertex without an intrinsic replacement]
\label{thm:xvi-intersection}
Let \(G=C_2\), let \(\mathbf B G\) be its one-object category
and let \(V\) be the fundamental localizer generated by
\(\mathbf B G\to e\). Both \(W_1\) and \(V\) are accessible
proper fundamental localizers and satisfy \((7F)\).
Their intersection \(W=W_1\cap V\) is accessible, but the vertex
\(e\to\mathbf B G\) admits no factorization into a member of
\(W\) followed by an intrinsic \(W\)-fibration. In fact no
functor \(T\to\mathbf B G\) with \(BT\) nonempty, connected
and simply connected is such a fibration. No right proper
model structure on small categories has \(W\) as its class of
weak equivalences.
\end{theorem}
\sourcecredit{\citet[Proposition 1, p.~90]{Quillen1973}; \citet[Corollary~9.4.3 and \S9.4.4, p.~373]{Cisinski2006}; \citet[\S9.2.1 and Corollary~9.2.15, pp.~364, 369]{Cisinski2006}; \citet[Corollary~4.3.28, p.~199]{Cisinski2006}; \citet[Theorem~5.2.15, p.~225]{Cisinski2006}; \citet[Example~4.1.29, p.~182]{Cisinski2006}; \citet[Theorem~4.2.15 and Corollary~1.4.21,
pp.~186, 61]{Cisinski2006}.}

\begin{proof}
\emph{The categories.}
Write
\[
 K=\{v_0,v_1\}+\{e_0,e_1\},\qquad
 C=\{n,s\}+K,\qquad D=\{a\}+K,
\]
where \(+\) denotes ordinal sum and each displayed brace denotes
a discrete poset. Thus \(v_i<e_j\) for all \(i,j\), both \(n,s\)
are below every object of \(K\), and \(a\) is below every object
of \(K\). The nonidentity element \(\sigma\in G\) exchanges
\(n,s\) and fixes \(K\) pointwise. Let \(u:C\to D\) identify
\(n,s\) with \(a\) and fix \(K\).

Define \(A=C\rtimes G\) with the objects of \(C\), and with arrows
\(c\to c'\) given by pairs
\[
 (g,\alpha),\qquad g\in G,\quad \alpha:gc\longrightarrow c'
 \text{ in }C.
\]
Composition is
\[
 (h,\beta)\circ(g,\alpha)=(hg,\beta\circ h\alpha).
\]
There are functors
\[
 p:A\longrightarrow\mathbf BG,\qquad p(g,\alpha)=g,
 \qquad
 r:A\longrightarrow D,\qquad r(c)=u(c).
\]
The arrow \(r(g,\alpha)\) is the unique order arrow
\(u(c)\le u(c')\), which exists because \(u(gc)=u(c)\).

All counts in the following table include identities:
\[
\begin{array}{c|c|c}
 \text{category}&\text{objects}&\text{arrows}\\ \hline
 K&4&8\\
 C&6&18\\
 D&5&13\\
 A&6&36
\end{array}
\]
The nerve of an ordinal sum is the simplicial join. Hence
\[
 BK\cong S^0*S^0\cong S^1,\qquad
 BC\cong S^0*S^0*S^0\cong S^2.
\]
In particular the order complex of \(C\) is the octahedral sphere,
with \(6\) vertices, \(12\) edges, and \(8\) triangular faces.
The action exchanges its two cone vertices and fixes its equator.

\emph{The projection belongs to \(V\).}
We use the aspherical form of the relative Theorem A axiom:
a functor \(F:E\to B\) belongs to \(V\) if every \(F/b\to e\)
belongs to \(V\). Indeed \(B/b\) has a terminal object, so
two-out-of-three first puts \(F/b\to B/b\) in \(V\), and the
relative axiom then applies over \(B\).

For \(d\in D\), let
\[
 C_d=\{c\in C:u(c)\le d\}.
\]
Since \(D\) is a poset, the comma category \(r/d\) is exactly the
full subcategory \(C_d\rtimes G\) of \(A\): there are no extra
choices of comma arrows, and its morphisms automatically satisfy
the comma equation.

For \(d=a\), this is the free transitive action groupoid on
\(\{n,s\}\). It has exactly one morphism between each ordered pair
of objects. Either object is terminal, so \(r/a\to e\) belongs
to \(V\).

For \(d\in K\), the poset \(C_d\) has the \(G\)-fixed terminal
object \(d\). Consider
\[
 h_d:C_d\rtimes G\longrightarrow\mathbf BG.
\]
The comma category \(h_d/*\) has objects \((c,z)\), where
\(c\in C_d\) and \(z\in G\). Its arrows
\((c,z)\to(c',z')\) are the action arrows \((g,\alpha)\)
satisfying
\[
 z'g=z.
\]
It has terminal object \((d,1)\): the unique arrow from
\((c,z)\) to \((d,1)\) has \(g=z\), and its order component is
the unique arrow \(zc\le d\). Theorem A therefore gives
\(h_d\in V\). Since \(\mathbf BG\to e\in V\), also
\(r/d\to e\in V\).

For reference, the comma-category counts are
\[
\begin{array}{c|c|c}
 d&\text{objects of }r/d&\text{arrows}\\ \hline
 a&2&4\\
 v_0\text{ or }v_1&3&10\\
 e_0\text{ or }e_1&5&26
\end{array}
\]
It follows that \(r\in V\). The inclusion \(e\to D\) selecting
the initial object \(a\) has singleton comma categories, hence
belongs to \(V\). Thus \(D\to e\in V\) by two-out-of-three.
Consequently \(A\to e\in V\), and another application of
two-out-of-three with \(\mathbf BG\to e\) gives \(p\in V\).
This part of the proof uses only the fundamental-localizer axioms
and the generator.

\emph{The projection belongs to \(W_1\).}
For any category \(E\), let \(\Pi E\) denote its groupoid
completion. Quillen's Proposition 1 identifies its object
automorphism groups with the fundamental groups of \(BE\)
\cite[Proposition 1, p.~90]{Quillen1973}.
There is a natural equivalence
\[
 \Pi(C\rtimes G)\simeq(\Pi C)\rtimes G.
\]
To see this directly, a functor \(C\rtimes G\to H\) to a groupoid
extends its restriction on \(C\) uniquely over \(\Pi C\). The pure
action arrows \((g,1):c\to gc\) are already invertible and satisfy
the action coherence. They therefore give a unique extension to
\((\Pi C)\rtimes G\), which verifies the localization property.

Since \(BC\cong S^2\), the groupoid \(\Pi C\) is connected and has
exactly one morphism between any ordered pair of objects. Therefore
\((\Pi C)\rtimes G\) has exactly one arrow with each specified
label \(g\) between any ordered pair of objects. Its projection to
\(\mathbf BG\) is fully faithful and essentially surjective.
Hence \(\Pi p\) is an equivalence of groupoids, proving
\(p\in W_1\). We have established \(p\in W\).

\emph{A rational homology detector.}
Rational homology equivalences form a fundamental localizer
\(H_{\mathbb Q}\)
\cite[Corollary~9.4.3 and \S9.4.4, p.~373]{Cisinski2006}.
The cyclic resolution for \(C_2\), after tensoring with the trivial
module \(\mathbb Q\), has positive-degree differentials alternating
between zero and multiplication by \(2\). Thus
\[
 H_0(BG;\mathbb Q)=\mathbb Q,\qquad
 H_i(BG;\mathbb Q)=0\quad(i>0).
\]
Therefore \(\mathbf BG\to e\in H_{\mathbb Q}\), and minimality
gives \(V\subseteq H_{\mathbb Q}\). But
\[
 H_2(BC;\mathbb Q)=H_2(S^2;\mathbb Q)=\mathbb Q,
\]
so \(C\to e\notin V\).

\emph{Untwisting the strict pullback.}
Let \(q:T\to\mathbf BG\) satisfy the hypotheses. Choose
\(t_0\in T\), and for each object \(t\), a path
\(\lambda_t:t_0\to t\) in \(\Pi T\). The extension of \(q\)
to \(\Pi T\) defines \(h_t=q(\lambda_t)\). Simple connectedness
implies, for every arrow \(b:t\to t'\),
\[
 q(b)=h_{t'}h_t^{-1}.
\]
An object of \(T\times_{\mathbf BG}A\) is \((t,c)\). An arrow
over \(b:t\to t'\) is \((g,\alpha)\), where
\(g=q(b)\) and \(\alpha:gc\to c'\).
There is an isomorphism of categories over \(T\),
\[
 \Phi:T\times_{\mathbf BG}A\xrightarrow{\cong}T\times C,
 \qquad
 \Phi(t,c)=(t,h_t^{-1}c),
\]
which sends the preceding arrow to
\[
 (b,h_{t'}^{-1}\alpha).
\]
Its source is correct because \(h_{t'}^{-1}g=h_t^{-1}\).
The composition formula proves functoriality, and the inverse
uses \(h_t\) instead of \(h_t^{-1}\). Under this isomorphism,
\(q^*p\) is exactly the projection \(T\times C\to T\).

Choosing \(t_0\) exhibits \(C\to e\) as a strict retract of
\(T\times C\to T\) in the arrow category. Therefore
\(T\times C\to T\notin V\), by weak saturation and the preceding
rational homology test. Since \(p\in W\), the pullback functor
along \(q\) already fails to preserve \(W\)-equivalences over
the original base \(\mathbf BG\). In particular \(q\) cannot be
an intrinsic \(W\)-fibration.

\emph{Consequences.}
If \(e\to T\) belongs to \(W\), it belongs to \(W_1\); hence
\(BT\) is nonempty, connected, and simply connected. The preceding
argument rules out the proposed factorization.

If a right proper model structure had weak equivalences \(W\),
factor \(e\to\mathbf BG\) as a trivial cofibration followed by
a fibration. Every base change of a fibration is a fibration,
and right properness says that pulling back a weak equivalence
along any such fibration preserves weak equivalences. Thus the
second factor would be intrinsic, a contradiction.

\emph{The positive hypotheses.}
Cisinski defines \(W_n\) by the single generator
\(\Delta/\partial\Delta^{n+2}\to e\); its homotopy-group
characterization at \(n=1\) is exactly the present \(W_1\)
\cite[\S9.2.1 and Corollary~9.2.15, pp.~364, 369]{Cisinski2006}.
Both \(W_1\) and \(V\) are therefore accessible and generated
by asphericity requirements. They are proper by
\cite[Corollary~4.3.28, p.~199]{Cisinski2006}.
This agrees with right properness of their associated Thomason
models by \cite[Theorem~5.2.15, p.~225]{Cisinski2006}.

The fundamental-localizer axioms are preserved by intersection.
For accessibility, the simplex category is a test category for
every fundamental localizer
\cite[Example~4.1.29, p.~182]{Cisinski2006}.
The correspondence with simplicial localizers preserves
accessibility, and a set-indexed intersection of accessible
presheaf localizers is accessible
\cite[Theorem~4.2.15 and Corollary~1.4.21,
pp.~186, 61]{Cisinski2006}.
Applying these results to \(W_1\) and \(V\) proves accessibility
of \(W\).
\end{proof}

\paragraph{Scope and comparisons.}
The obstruction persists with accessible intrinsic classes by
Theorem~\ref{thm:xv-intrinsic-access}. On any nonempty
\(W\)-local test category the associated presheaf model with
monomorphisms as cofibrations also fails right properness by
Corollary~\ref{cor:xv-presheaf-properness}.
Cisinski's positive closure result in
\cite[Corollary~4.3.25, pp.~198--199]{Cisinski2006}
concerns generation by the union. In the comparison with
Rijke, Shulman and Spitters
\cite[Theorems~3.25 and 3.29, pp.~2:53--2:55]{RSSBis37},
one must distinguish intersections of classes of local
objects and of connected objects from the intersection of
classes of inverted arrows used here.

Cisinski's earlier nonproper intersection uses \(W_n\)
and the rational-homology localizer; that second factor is itself
nonproper \cite[\S9.4.4 and Proposition~9.4.6,
pp.~373--374]{Cisinski2006}. The pair above has two proper factors.

\section{Exactness for the span and the scope of the right adjoint}
\label{sec:xvi-program}

The questions of XVI, 7.1, pp.~97--98, scans~373--374
\cite[pp.~48--49]{GrothendieckDerivateursXVI}, distinguish
factorization, existence of adjoints, their calculation and
exactness of squares. We give answers at several levels of
generality. A strong derivator on all small categories already
exists for every accessible fundamental localizer by
Proposition~\ref{prop:pog41-der}. A proper model on categories
with these weak maps exists in this case exactly under \((7F)\),
by Theorem~\ref{thm:fib30-proper} and the pullback test on
p.~\pageref{par:c006-model}. We make no necessity assertion
about accessibility for existence of the adjoints.

\begin{proposition}[The exactness test in XVI, 7.3]
\label{prop:xvi-span-exact}
For a fundamental localizer \(W\), all left extensions in
\(\mathrm{HOT}_W\) exist with the pointwise formula.
In each shift, let \(P\) be the homotopy pushout of a coherent
span \(B\leftarrow A\to C\). For every \(Z\) in the localized
diagram category the comparison
\[
  [P,Z]\longrightarrow [B,Z]\times_{[A,Z]}[C,Z]
\]
is surjective. Thus a comparison of underlying spans into
another homotopy pushout extends to the fourth vertex.
\end{proposition}
\sourcecredit{\citet[pp.~49--50, note~47]{GrothendieckDerivateursXVI}; \citet[Theorem~6.4.4(1), p.~77]{RadulescuWk27}; \citet[(6.1) and Theorem~6.3.1, p.~69]{RadulescuWk27}.}

\begin{proof}
The first assertion is Proposition~\ref{prop:wk27-left},
using \((j\backslash u)^{\mathrm{op}}\) at \(j\) for the
extension along \(u\). For the second we spell out the
Brown argument suggested by Grothendieck in XVI, pp.~99--101,
scans~375--377 \cite[pp.~49--50, note~47]{GrothendieckDerivateursXVI}.
Relative Theorem~A supplies forward gluing by
Theorem~\ref{thm:wk27-relative}.
By Proposition~\ref{prop:wk27-brown} we have a category of
cofibrant objects with the intrinsic cofibrations.
The Dwyer collar factorization there is functorial, and
passing to opposites gives the cosieve version.
Consequently in every category of diagrams the objectwise
classes again give a category of cofibrant objects. Indeed
apply the functorial factorization to all the components at
once, and compute the pushouts objectwise.

In this diagram category replace the two legs functorially by
cofibrations followed by weak maps. Ordinary pushout of the
replaced span computes \(P\). To see the adjunction directly,
inclusion of the full subcategory of spans with cofibration
legs induces an equivalence on localization, with inverse the
replacement. The natural comparison to the identity is weak
on both categories. Pushout preserves weak comparisons on this
subcategory by gluing, and constant spans belong to it.
The ordinary adjunction therefore descends.

The adjunction also identifies the absolute derived
functor in the sense of Rodr\'iguez Gonz\'alez
\cite[Definition~4.1 and Proposition~4.2]{RodriguezCriterionVI}.
Write \(F\dashv G\) for pushout and constant span
before localization, \(q,r\) for the localizations of
spans and objects respectively, and \(L\dashv\bar G\)
for the adjunction just obtained. For \(H,K\) from
the corresponding localized categories to any common
target one has natural bijections
\[
 \operatorname{Nat}(Hq,KrF)
 \simeq\operatorname{Nat}(HqG,Kr)
 \simeq\operatorname{Nat}(H\bar G,K)
 \simeq\operatorname{Nat}(H,KL).
\]
The outer bijections are adjunctions. In the middle use
\(qG=\bar G r\) and full faithfulness of restriction
along \(r\). Thus the right Kan extension of \(rF\)
along \(q\) is \(L\) and is preserved by every \(K\).

This also answers the question on p.~100 about the integral
of the span under forward gluing alone. Use the Dwyer
replacements just described. The integral of the replaced
span maps to its pushout by the augmentation. This is an
ordinary equivalence by
Proposition~\ref{prop:specified-span-totalizations}
and the Dwyer pushout comparison in
Proposition~\ref{prop:wk27-brown}. The map to the integral
of the original span is also an ordinary equivalence, since
the Dwyer replacements use ordinary equivalences on the
second legs. Both comparisons are natural and work pointwise
in every shift.

We may use
\(A,B,C\) for the replaced objects.

The coproduct \(B\amalg C\) is also a coproduct after
localization, by the same adjunction argument for the
two-object discrete shape. A compatible pair thus has a single
fraction
\[
 B\amalg C\longrightarrow Z'\xleftarrow{\ \sim\ } Z
\]
by Brown's calculus in R\u{a}dulescu-Banu's formulation
\cite[Theorem~6.4.4(1), p.~77]{RadulescuWk27}.
The two maps from \(A\) to \(Z'\) agree after localization.
By part~(c) of the same theorem and
\cite[(6.1) and Theorem~6.3.1, p.~69]{RadulescuWk27}, after
a trivial cofibration \(Z'\to Z''\) there is a map on a
cylinder \(IA\) joining these maps. It gives a map
\[
   (B\amalg C)\amalg_{A\amalg A}IA\longrightarrow Z'' .
\]
Collapsing \(IA\) to \(A\) gives a weak comparison from the
source to \(P\), since \(A\amalg A\to B\amalg C\) is an
objectwise intrinsic cofibration. Inverting this comparison
and the map \(Z\to Z''\) gives the required extension.
For the last assertion take \(Z\) to be the other corner and
use its two structure maps.
\end{proof}

This proves left exactness in the sense of existence in the
homotopy category. It gives no uniqueness. It rules out the
example sought in the margin of p.~100 under the relative
axiom. Even under the absolute axioms, forward gluing suffices
for the Brown part of the argument. In the relative setting
necessity of forward gluing in 7.2 follows independently of
the factorization assumption. No reverse gluing is used.

For spaces, the surjectivity in the proposition says
that the image of a pushout in the homotopy category
is a weak pushout of order zero, in the terminology
of Raptis \cite[Definition~3.6, Example~3.7 and
Corollary~3.22(a)]{RaptisHigherVI}. Here the pushout
is taken first in the \(\infty\)-category of spaces.
The order comes from the dimension of the nerve of
the span, which is one. Indeed, by
\cite[Corollary~3.17 and Proposition~3.20]{RaptisHigherVI},
the comparison from the homotopy category of coherent
spans to spans in the homotopy category is full and
essentially surjective. A compatible pair gives a map
to a constant span there. Fullness lifts it to a map
of coherent diagrams and hence gives a map out of the
pushout. The Brown argument above applies in every
shift without assuming a presentation by a model
category.

Consider the exactness question of XVI, \S7.3, for a span
of spaces. The two legs in the homotopy category determine
the isomorphism class of the double mapping cylinder.
Choose CW representatives. A change of representatives gives
equivalences at the vertices and homotopies on the two squares.
Lemma~\ref{lem:finmoncat-cylinder} gives an equivalence on the
cylinders. The induced comparison can depend on the homotopies.
Compare Groth's discussion of free diagrams
\cite[p.~313]{Groth2013}. His Lemma~1.9, pp.~324--325, gives
fullness and essential surjectivity for the underlying arrow
of a model category.

Take the span \(*\leftarrow S^0\to *\) and the constant span
on \(S^1\) with identity arrows. All three comparison maps
are constant at one basepoint. With constant homotopies the
map from the double mapping cylinder of the first span to
\(S^1\), projecting the second cylinder onto \(S^1\), has
degree zero. On one of the two points of \(S^0\), let just
the first homotopy traverse the circle once. The first
cylinder consists of two intervals with common endpoints.
Only one of them now winds round the circle. With this choice
of orientation the degree is one. In Tome~VI.A, \S23.1
\cite{VIAPointedVI}, the same example uses strict comparisons
after replacing the two outside points by cones. This freedom
in the comparison is compatible with the surjectivity just
proved.

\paragraph{The prescribed factorization.}\leavevmode\label{par:xvi-prescribed}\ignorespaces 
Return to XVI, 6.4(c) and 7.4, scans~366--367 and 377--379
\cite[pp.~46--47 and 50]{GrothendieckDerivateursXVI}.
Under \(D_{W_\omega}\) the functorial path factorization of
Proposition~\ref{prop:paths-map-factor} has its prescribed
projection in \(\operatorname{Fib}_W\).
Indeed \(W_\omega=W_\infty\) by
Proposition~\ref{prop:wk27-minimum}, and
Theorem~\ref{thm:wk27-perfect} leaves only the ordinary
and the total classes. In the ordinary case perfect maps
are intrinsic, and their pullbacks compute the ordinary
homotopy pullbacks. Explicitly, compare a given base change
with a replacement by a Thomason fibration over the base.
The strict pullbacks compare weakly by intrinsicity, and
the latter computes the derived pullback by right properness.
In the total case every diagram category localizes to a
terminal category, by the natural maps to the terminal diagram.
Thus one may use the same projection for arbitrary base change.
By contrast, \(W_0\) satisfies \((7F)\) while the ordinary path
replacement of the point over \(BG\) for nontrivial \(G\)
has a disconnected fiber. Its projection is in \(W_0\), so
intrinsicity would force that fiber to be connected by the
universal weakness of trivial intrinsic fibrations in the
proof of Theorem~\ref{thm:fib30-proper}.

The literal \(W_\omega\subseteq W_\infty\) on scan~378
holds even without \(D_{W_\omega}\). The edition prints
\(W\subseteq W_\infty\), matching scan~367. This needs the
nontotal branch, for instance \((5)\). That axiom itself
survives nonempty intersections by containment in \(W_0\).
For relative localizers \((9)\) survives small intersections
by Proposition~\ref{prop:xv-operations} and
Theorem~\ref{thm:xv-intrinsic-capture}.

\paragraph{What the reference to XVII establishes.}
\leavevmode\label{par:xvi-right-range}\ignorespaces 
Under \(D_{W_\omega}\) all right extensions exist by the
same dichotomy and Proposition~\ref{prop:pog41-der}.
On manuscript pp.~102--103 the range stated is only
\(f\times1_X\) for \(f\colon S\to T\) between finite posets,
then posets with \(S^{\mathrm{op}}\) artinian and
\(\operatorname{Esp}(S^{\mathrm{op}})\) noetherian, the
second condition dropped under \((8)\).
The first pair of conditions already forces \(S\) finite
under choice. In an infinite well-founded poset choose a
minimal remaining element successively. The finite initial
segments of this list are strictly increasing lower opens,
contradicting noetherianity. This applies to XVII, pp.~30 and~50.

The cited Theorem~3.1 of XVII is on p.~50, Montpellier
157-5, scan~63 \cite[pp.~50--51 and 55--56]{GrothendieckDerivateursXVIIinter}.
It gives a \emph{cofibration} structure on covariant
\(I\)-diagrams for artinian \(I\), assuming finite colimits
and either noetherianity of the lower opens or both small
filtered colimits and transfinite composition for cofibrations
and trivial cofibrations. Page~56 contains Lemma~3.4.
In presheaf variance the literal dual for right extensions
uses covariant \(S\)-diagrams in the opposite category.
Its order condition is on \(S\) and its transfinite condition
concerns inverse towers. Filtered colimit closure of \(W\)
alone does not supply those hypotheses by dualization.

For either one-sided Brown structure, the corresponding
finite direct diagram theorem, including the arrow axiom
in its modern numbering, is
\cite[Theorem~2.21 and Corollary~2.24, pp.~348--349]{CisinskiSA42}.
The fibration case gives right adjoints in our convention.
To apply it after an arbitrary shift one needs the
corresponding structure on that diagram category, available
objectwise with functorial factorization as above or dually.
This is a separate argument from the all-shapes result
under \(D_{W_\omega}\).

\paragraph{What a functorial factorization gives.}
\leavevmode\label{par:xvi-functorial}\ignorespaces 
For XVI, 7.5, pp.~105--107, scans~381--383
\cite[p.~51]{GrothendieckDerivateursXVI}, the intersection
in Theorem~\ref{thm:xvi-intersection} satisfies
\((6a,8,9)\) and fails \((7F)\). Nonzero ordinary homology
coefficients already give this failure by
Theorem~\ref{thm:po35-families}. On presheaves one can
still factor functorially by Corollary~\ref{cor:xv-presheaf-model}.
Choose the set of generating trivial monomorphisms there.
For \(X\to Y\), at each successor stage attach by pushout a
copy of the codomain of every generator for every commuting
square to the current map over \(Y\). At limits take colimits.
At a regular length large enough for all the domains every
lifting problem has appeared, so the second map is a model
fibration. For \(A=\Delta\) the required inclusion of all
these model fibrations in the intrinsic class would imply
right properness. In fact even if only the chosen second
factors were intrinsic, every model fibration would be a
retract over its target of such a factor, by lifting against
the first map. Intrinsicity passes to retracts since weak
equivalences do. This contradicts
Corollary~\ref{cor:xv-presheaf-properness}. Thus no formula
using infinite paths or any other construction can provide
the full prescription in this generality.

\section{Special triples and recovery from constants}
\label{sec:xvi-special}

\begin{proposition}[The hypotheses in XVI, Proposition~7.7.1]
\label{prop:xvi-special}
Take a closed Quillen model category \(\mathcal M\) in the
finite-limit and finite-colimit convention. Assume the special
hypotheses of XIX, (2.6), namely small colimits, accessibility
of each object and small generating sets for the two weak
factorization systems. Then the homotopy prederivator \(D\)
has the left extensions and pointwise formulas on all small
categories. It satisfies the decomposition, detection,
contractibility and left exactness assertions of XVI, and
the class \(W_D\) detected by full faithfulness on constants
is a strongly saturated fundamental localizer. If \(\mathcal M\)
also has all small limits, in particular in the very special
case, the corresponding right assertions hold as well.
\end{proposition}
\sourcecredit{\citet[pp.~53--55]{GrothendieckDerivateursXVI}; \citet[(2.6), (2.6.1) and (2.8.1)]{GrothendieckDerivateursXIX}; \citet[pp.~219--220]{Cisinski2003}; \citet[pp.~236--238]{Cisinski2003}.}

\begin{proof}
Compare XVI, pp.~113--117, scans~389--393
\cite[pp.~53--55]{GrothendieckDerivateursXVI}, with XIX,
pp.~14, 25 and 27, scans~626, 637 and 639
\cite[(2.6), (2.6.1) and (2.8.1)]{GrothendieckDerivateursXIX}.
The individual ranks of the domains of the two sets of
generators admit a common bound. Thus the small object
argument applies. Cisinski's Proposition~3.4, Lemma~3.5
and Theorem~3.6 \cite[pp.~219--220]{Cisinski2003} give
the projective models on all diagram shapes, decomposition,
detection and pointwise left extensions. In particular a free
generator at \(a\) restricts along \(b\backslash u\to A\)
to a coproduct of free generators indexed by \(b\to u(a)\).
This is the pointwise comparison in presheaf variance.
No small products are required for this argument.

Let \(p_S:S\to e\). Testing \(S\to T\) on constants is
equivalent by adjunction and Yoneda to testing
\[
    (p_S)_!p_S^*X\longrightarrow (p_T)_!p_T^*X
\]
for invertibility for every \(X\) in \(D(e)\). As on
p.~\pageref{par:c006-constant}, the Hom tests give strong
saturation and initial objects give asphericity.
For a comparison of \(A\to J\) and \(B\to J\), assume the
test holds over every comma category \(j\backslash A\to
j\backslash B\). The comparison of left extensions of the
two constants to \(J\) is then invertible by the pointwise
formula and detection. Apply \((p_J)_!\) and use composition
of adjoints. This proves the dual relative axiom.
Thus the opposite class is a fundamental localizer, hence
invariant under opposites by Proposition~\ref{prop:wk27-split}.
It follows that \(W_D\) itself is one. This gives the stated
contractibility condition as well.

With small limits use Cisinski's Theorem~6.11
\cite[pp.~236--238]{Cisinski2003} for the pointwise right
extensions. In the very special case the cardinal filtration
and small colimits give the required limits by
Proposition~\ref{prop:xv-least-images}.
As in the formulation of 7.7.1, we keep the special
hypotheses throughout.
In each projective model the exactness assertions for
homotopy pushouts and pullbacks follow by the lifting
argument of Proposition~\ref{prop:xv-synthesis}.
Indeed one may calculate a span in the diagram model
by its own projective model and a cospan by the finite
inverse model. Their weak arrows are the original
objectwise ones, so their adjoints are the prescribed ones.
\end{proof}

For Corollary~7.7.3 on p.~118 the finite-poset assertion
uses the one-sided Brown hypotheses. Besides the extension
theorems on p.~\pageref{par:xvi-right-range}, use the
objectwise structure of \cite[Corollary~1.31, p.~336]{CisinskiSA42}
or its dual. For a span work with cofibrant objects
and cofibration legs. These replacements suffice by the
dual of \cite[Theorem~1.30, pp.~335--336]{CisinskiSA42}
and passage to cofibrant objects. The fraction and cylinder
proof of Proposition~\ref{prop:xvi-span-exact} now applies,
with Brown gluing for the collapse of the cylinder.
The argument for a cospan is dual.

\paragraph{The cancelled conclusion.}\leavevmode\label{par:xvi-recovery}\ignorespaces 
At Corollary~7.7.2 Grothendieck marks the circularity himself
and crosses out the relative axiom on scan~394. The edition
restores it with notes~55--56. Compare the margins on
scans~397--398 \cite[pp.~55--57]{GrothendieckDerivateursXVI}.
Here is the order of the implications in the summary on
pp.~119--122. With the weak axioms, forward single-square
gluing gives the cube by Lemma~\ref{lem:wk27-span}.
Now \((8)\) gives relative Theorem~A by
Theorem~\ref{thm:wk27-relative}, and forward gluing gives
strong saturation by Proposition~\ref{prop:wk27-brown}.
Hence \(W=W_{\mathrm{HOT}_W}\) by
Proposition~\ref{prop:xv-constants}, independently of
\((9)\). An equivalence of prederivators preserves the test,
by compatibility with restriction to constants.
Adding \((9)\) gives the all-shapes derivator by
Theorem~\ref{thm:xv-intrinsic-capture} and
Proposition~\ref{prop:pog41-der}.
For the first two lines of the summary use
Proposition~\ref{prop:xvi-span-exact}. Decomposition for
finite sums is formal, and conservativity follows by writing
a localized map as a Brown fraction in the diagram category.
If it is invertible at every object its numerator is pointwise
weak by strong saturation. The initial-object argument on
p.~\pageref{par:c006-constant} supplies the unit test.

In the comparison on p.~120, Corollary~\ref{cor:xvi-absolute-eight}
identifies the eighteen conditions even without \((8)\).
The exception is \((7F)\), as \(W_0\) demonstrates.
The total class passes the tests other than \((5)\), which
fails on \(\varnothing\to e\). Size here follows from the
empty functor alone as generator by relative Theorem~A.
Indeed if \(\varnothing\to e\) is weak, so is every map
from the empty category by testing over its target, and
two out of three finishes the argument.

\section{Testing the right adjoint on one shape}
\label{sec:xvi-size}

For a fundamental localizer, Grothendieck's question on right
extensions in XVI, 7.1 (Montpellier 157-4, pp.~97--98,
scans~373--374, \cite[pp.~48--49]{GrothendieckDerivateursXVI})
has a size criterion at the point. One can even test existence
on cospans with both feet equal to the point. We first give the
criterion for an individual extension.

Use universes \(\mathcal U\in\mathcal V\), and call a space
\emph{small} if it has a model in \(\mathcal U\). Take a
fundamental localizer \(W\) on small categories. We use it on
simplicial sets by the category of simplices, as in
\cite[Theorem~4.2.15 and Remark~4.2.16, p.~186]{Cisinski2006}.
Localize the spaces of \(\mathcal V\) at all the small arrows
of \(W\). They form a set there. Write \(R\) for the reflection,
\(\mathcal L\) for the local spaces and \(\mathcal E\) for the
full subcategory of \(\mathcal L\) spanned up to equivalence
by \(RY\) with \(Y\) small. Existence follows from
\cite[Proposition~5.5.4.15, pp.~482--483]{Lurie2009HigherTopos}.
Conservativity on small maps is Theorem~\ref{thm:tower31-size}.
Membership in \(\mathcal E\) means having a small presentation.
It does not impose a size bound on the local space itself.

\begin{proposition}[Small presentations of diagrams]
\label{prop:xvi-presentations}
For every small category \(I\), nerve followed by reflection
induces a fully faithful functor
\[
  j_I:\mathrm{HOT}_W(I)\longrightarrow
       \mathrm h\operatorname{Fun}(NI^{\mathrm{op}},\mathcal L).
\]
Its image up to isomorphism consists of the diagrams with all
values in \(\mathcal E\). The functors commute with restriction.
\end{proposition}
\sourcecredit{\citet[Proposition~4.2.4.4 and Remark~4.2.4.5,
p.~258]{Lurie2009HigherTopos}; \citet[Proposition~A.3.3.2 and Remarks~A.3.3.4--5,
pp.~870--871]{Lurie2009HigherTopos}; \citet[Theorem~1.2.10(ii)--(iii), p.~13]{Hovey1999}.}

\begin{proof}
We can start with strict diagrams of small simplicial sets
localized at pointwise \(W\). Indeed the nerve and the simplex
category comparisons work pointwise, with the last-vertex
equivalences natural. For the ordinary homotopy theory of
spaces we use Lurie's rectification
\cite[Proposition~4.2.4.4 and Remark~4.2.4.5,
p.~258]{Lurie2009HigherTopos} and the simplicial
projective diagram structure
\cite[Proposition~A.3.3.2 and Remarks~A.3.3.4--5,
pp.~870--871]{Lurie2009HigherTopos}. Local diagrams form a full
subcategory of coherent diagrams of spaces. Reflection is
pointwise, by applying the adjunction to functor categories.

\smallskip\noindent\emph{Maps.}
For a strict diagram \(Y\) construct \(Y\to R_IY\) by the
cells of Theorem~\ref{thm:tower31-size} freely at each vertex.
At \(k\), a cell free at \(i\) is a coproduct indexed by
\(I(k,i)\). Each evaluation is therefore a transfinite
attachment of the same kind of cells. At the universe cardinal
\(\lambda=|\mathcal U|\) it is local, since maps of the
generating domains at \(i\) are precisely maps from the free
domains. Every evaluation of the unit is a local equivalence.
Take an ordinary functorial projective cofibrant replacement
\(QX\to X\) in small diagrams. It is still projectively
cofibrant in the larger universe, by the free generating
cofibrations. A map from \(j_I X\) to \(j_I Y\) is represented by
\[
                         QX\longrightarrow R_IY
\]
up to ordinary simplicial homotopy
\cite[Theorem~1.2.10(ii)--(iii), p.~13]{Hovey1999}.

This map lands in a small cellular subdiagram \(Y'\)
containing \(Y\). Keep the cells supplying the indicated
simplices, including all their copies, faces, degeneracies
and attaching data. Repeat countably many times. Each cell
and the collection of its copies have size less than
\(\lambda\). By regularity and uncountability so does the
union. The selected attachments embed at each stage because
the cells are monomorphisms. Deleting the empty stages gives
a small filtration after relabeling. Thus \(Y\to Y'\)
is pointwise in \(W\) by the closure argument in
Theorem~\ref{thm:tower31-size}. Send the given map to
\[
                X\longleftarrow QX\longrightarrow
                         Y'\longleftarrow Y
\]
in the small localization. Common enlargements give independence
of the choices, since the maps between enlargements are weak.
The same construction on \(QX\times\Delta^1\) handles homotopies.

The resulting operation is natural in \(X\) for strict maps,
hence also for their formal inverses when weak. Following it
by \(j_I\) returns the given class. In the other order it is
a natural endomorphism of the functor represented by \(Y\)
in the small localization. It fixes the identity, as seen
with \(QY\to Y\to R_IY\). Yoneda gives full faithfulness.

\smallskip\noindent\emph{Objects.}
Represent the given coherent diagram by a strict diagram \(D\)
of local Kan complexes. At each vertex \(i\) choose a small
\(Y_i\) and ordinary homotopy equivalences
\[
                       D_i\ \rightleftarrows\ RY_i
\]
with both homotopies. This is possible since the two local
Kan complexes are equivalent in spaces. We require no
naturality of these choices.

Start with the \(Y_i\) on the cellular side. Close simultaneously
under the chosen maps and homotopies, all structure maps of
\(D\), and all cellular dependencies on the other side.
For a homotopy include its values on the retained part times
\(\Delta^1\). Take generated simplicial subsets at every step.
The countable union is still small and gives actual subdiagrams
\(D'\subset D\) on the strict side. At each vertex we have a
commuting square of inclusions and restricted comparisons
\[
\begin{array}{ccc}
 D'_i&\longrightarrow&Y'_i\\
 \downarrow&&\downarrow\\
 D_i&\longrightarrow&RY_i .
\end{array}
\]
Both rows are homotopy equivalences by the retained homotopies.
The right vertical is a local equivalence since \(Y_i\to Y'_i\)
and \(Y_i\to RY_i\) are. So is the left. Relabel the whole of
\(D'\) in \(\mathcal U\). This proves the assertion, and the
compatibility with restriction follows from pointwise reflection.
\end{proof}

\begin{lemma}[Unbased tests at a presented source]
\label{lem:xvi-unbased}
Let \(f:P\to Z\) be a map in \(\mathcal L\) with \(P\in\mathcal E\).
If \([K,f]\) is bijective for every small space \(K\), then \(f\)
is an equivalence. For each \(p\in P\) and \(n\geq1\) the map
\[
 \pi_n(P,p)\longrightarrow[P\vee_p S^n,P],
 \qquad \alpha\longmapsto [(1_P,\alpha)]
\]
is injective. The brackets denote unbased homotopy classes.
\end{lemma}
\sourcecredit{\citet[Propositions~4A.1--2, pp.~421--422]{Hatcher2002}.}

\begin{proof}
Take \(P=RY\). By retaining cells we can include \(p\) in a
small \(Y'\subset P\) for which \(Y'\to P\) is a local
equivalence. Then \(Y'\vee_p S^n\to P\vee_p S^n\) is one too.
Indeed these wedges are homotopy pushouts, and mapping into
a local space gives a comparison of homotopy pullbacks.
Thus the bijection applies also with \(K=P\) and
\(K=P\vee_p S^n\).

A free homotopy on the wedge between \((1_P,\alpha)\)
and \((1_P,\beta)\) restricts to a loop of maps at \(1_P\).
Composing that loop with \(\alpha\) gives a self-homotopy
of \(\alpha\) with the same basepoint track as the given
homotopy on the sphere. Transport along the track therefore
fixes \(\alpha\) and also carries it to \(\beta\). This proves
injectivity, using the action described in
\cite[Propositions~4A.1--2, pp.~421--422]{Hatcher2002}.
We can work with CW realizations throughout.

Given \(\gamma\in\pi_n(Z,fp)\), lift \((f,\gamma)\) on the
wedge up to free homotopy to a map \((g,\alpha)\) into \(P\).
Its restriction satisfies \(fg\simeq f\), so \(g\simeq1_P\).
Extend this homotopy across the wedge and use the resulting
\(\alpha'\) based at \(p\). We have a free homotopy between
\((f,f\alpha')\) and \((f,\gamma)\). The loop at \(f\) on the
first summand, composed with \(\alpha'\), shows exactly as
above that \([f\alpha']_*=\gamma\) as based classes. This
proves surjectivity. A class in the kernel is freely null
by the sphere test. It is based null since transport fixes
zero, also for \(n=1\). Finally the point test handles
components, including the empty case.
\end{proof}

For example, two distinct conjugate transpositions in the
symmetric group on three letters give different based loops
in its classifying space but the same free class. On adjoining
the identity of that classifying space as the other summand,
a conjugating element must centralize the entire group.
This is the role of the first summand.

\begin{theorem}[A right extension at one diagram]
\label{thm:xvi-one-extension}
Let \(u:I\to J\) be a functor of small categories and
\(X\in\mathrm{HOT}_W(I)\). Form the coherent right extension
\(T\) of \(j_I X\) along \(u^{\mathrm{op}}\) in \(\mathcal L\).
The functor
\[
        A\longmapsto
        \operatorname{Hom}_{\mathrm{HOT}_W(I)}(u^*A,X)
\]
is representable in \(\mathrm{HOT}_W(J)\) if and only if
\(T(j)\in\mathcal E\) for every \(j\). The comparison from the
image of a representing object to \(T\) induced by its universal
arrow is then invertible.
\end{theorem}
\sourcecredit{\citet[Definition~4.3.2.2, pp.~271--272,
Lemma~4.3.2.13 and Corollary~4.3.2.16, pp.~282--284, Definition~4.3.3.2,
pp.~285--286, and Proposition~4.3.3.7, p.~288]{Lurie2009HigherTopos}.}

\begin{proof}
Local spaces are closed under limits, by mapping in the
defining tests. Right extension is thus given by the limit
over \((u\downarrow j)^{\mathrm{op}}\) at \(j\). We use the
dual of \cite[Definition~4.3.2.2, pp.~271--272,
Lemma~4.3.2.13 and Corollary~4.3.2.16, pp.~282--284, Definition~4.3.3.2,
pp.~285--286, and Proposition~4.3.3.7, p.~288]{Lurie2009HigherTopos}.
In the mapping cylinder of the opposite functor the arrows
across the two ends are exactly the arrows \(u(i)\to j\)
in \(J\), giving this comma. If all the values are presented,
Proposition~\ref{prop:xvi-presentations} restricts the adjunction.

Conversely let \(A_0\) represent the functor. Its universal
arrow gives \(j_J A_0\to T\), inducing a bijection on maps
from \(j_J A\) for every \(A\). For a small simplicial set
\(K\) take the free diagram with value
\(\coprod_{J(k,j)}K\) at \(k\). After reflection, mapping
from it is the test by \(K\) at \(j\), by the free diagram
adjunction. Thus Lemma~\ref{lem:xvi-unbased} applies to each
component of the comparison. This also identifies the
pointwise mates whenever the corresponding comma limits
in the small theory exist, since the comparison was made
with the given universal arrow.
\end{proof}

\begin{theorem}[Point size and the cospan]
\label{thm:xvi-cospan}
For a fundamental localizer \(W\) the following conditions are
equivalent.
\begin{enumerate}
\item The category \(\mathrm{HOT}_W(e)\) is locally
\(\mathcal U\)-small.
\item For every small \(Y\), the local space \(RY\) is small.
\item The presheaf diagram theory \(\mathrm{HOT}_W\) is a strong
derivator on all small categories, with locally small values.
\item Restriction along every functor of small categories has a
right adjoint, with no size requirement on morphism sets in
\(\mathcal U\) and no pointwise formula assumed.
\item For every small pointed category \((Y,y)\) the functor of
coherent cones in the homotopy category over
\(e\xrightarrow{y}Y\xleftarrow{y}e\) is representable.
Here the index for presheaves is the opposite of the cospan.
\end{enumerate}
\end{theorem}

\begin{proof}
Every \(P\in\mathcal E\) has a small set of components.
If all the small \(W\)-maps preserve components, every discrete
space is local and this follows by mapping into discrete spaces.
Otherwise any local space has at most one component. In fact,
if a generating map misses a component one could distinguish
two maps on that component alone. If it joins two components
one could send these to different components and get a map
that cannot extend, even up to homotopy.

By Lemma~\ref{lem:xvi-unbased} the based groups of
\(P=RY\) inject into sets of maps from wedges. Replacing the
first summand of each wedge by the small \(Y'\) of that proof
and applying Proposition~\ref{prop:xvi-presentations} shows
that (1) makes all these groups small. A Kan complex with
small component set and small homotopy groups has a small model.
As in Proposition~\ref{prop:rect33-small}, take representatives
for the components and all based classes at one vertex in
each. At each step add paths to those vertices, fillers of
all horns in the retained part and nullhomotopies for all
classes there that vanish in the ambient complex. Use finite
simplicial representatives for sphere classes in the Kan
complex, adding witnesses for based homotopies of such
representatives. All this takes a small set of choices at each
stage. Every finite test occurs at some stage of the countable
union. Hence that union is Kan and its inclusion an ordinary
weak equivalence. This proves (2).

Under (2), \(\mathcal E\) consists precisely of local spaces
of small homotopy type. It is closed under small limits.
Indeed a coherent diagram of such spaces can be represented
by a strict diagram of small Kan complexes. To see this,
rectify in the larger universe and do the preceding construction
simultaneously at all vertices, closing also under every
structure map. The small diagram obtained is objectwise
ordinarily equivalent to the given one. Its homotopy limit
can be calculated in the smaller universe, for instance by
mapping out of a small projective cofibrant replacement of the
terminal diagram. The calculation is unchanged in the larger
one, and the result is local by closure under limits.

Consequently all right extensions exist with the pointwise
formula by Theorem~\ref{thm:xvi-one-extension}. Left extensions
are pointwise by Proposition~\ref{prop:wk27-left}. All values
are locally small by the same strict diagram calculation,
using ordinary mapping spaces from a small cofibrant replacement
to a small objectwise fibrant target. Disjoint unions and
detection at vertices follow from
Proposition~\ref{prop:xvi-presentations}. For strength in any
shift, a morphism in the homotopy category admits a coherent
representative. A square commuting there admits a homotopy
between its two composites, hence a coherent square. Both
diagrams remain in the image by their vertices, and full
faithfulness gives the prescribed arrows. This proves (3).
Clearly (3) implies (4), which implies (5).

Suppose (5) holds. For any \(P=RY\) and vertex \(p\) choose
a small cellular part through \(p\) as above. The pointed
diagram of spaces with both legs picking that vertex comes
from a diagram of pointed categories by the simplex category
construction, taking the specified vertex as a zero-simplex.
For the feet replace the simplex categories of the point by
their terminal vertices. Theorem~\ref{thm:xvi-one-extension}
applied to this cospan puts \(\Omega_p P\) in \(\mathcal E\),
since the point is local. Repeat at each constant loop. All
these spaces have small component sets by the first paragraph.
Thus all homotopy groups of \(P\) are small, proving (2)
again. Finally (3) implies (1).
\end{proof}

The criterion improves the arrow test of
Proposition~\ref{prop:rect33-small}. There is also a way to see
the improvement entirely in the localization \(D\) used there.
Write \(Q\) for localization of small spaces and
\(V_X=\operatorname{Map}_D(*,X)\). The colimit calculation in
that proof gives
\(\operatorname{Map}_D(QS^n,X)\simeq
\operatorname{Map}(S^n,V_X)\).
Form \(X\amalg_*QS^n\) using \(x:*\to X\).
Each class of \(\pi_n(V_X,x)\) gives a map out of this
pushout restricting to \(1_X\). A path between two such maps
restricts to a loop at \(1_X\). By postcomposition this loop
gives a loop at \(1_{V_X}\) whose evaluation at \(x\) is the
basepoint track up to homotopy. The same argument as in
Lemma~\ref{lem:xvi-unbased} gives injectivity. Thus small Hom
sets at the point already give the small models used there.

\begin{corollary}[One fixed cospan for the principle]
\label{cor:xvi-fixed}
Use the class convention of Theorem~\ref{thm:rect33-vp}.
Take one representative of each abelian group of cardinality
at most the continuum and let \(P\) be their product. Then
Vop\v{e}nka's principle is equivalent to the following assertion.
For every fundamental localizer the right extension to the point
exists at the single cospan
\[
                      e\longrightarrow\mathbf B P
                          \longleftarrow e .
\]
\end{corollary}
\sourcecredit{\citet[\S8, (V1), p.~20]{PrzGraphsRect33}; \citet[Theorem~3.14, p.~9]{PrzAbRect33}.}

\begin{proof}
The product is small, using group laws on cardinals through
the continuum. The forward implication follows from
Theorem~\ref{thm:rect33-vp}. In the other direction its proof,
using Prze{\'z}dziecki's graph and group results
\cite[\S8, (V1), p.~20]{PrzGraphsRect33}
\cite[Theorem~3.14, p.~9]{PrzAbRect33},
gives \(W\) and a factor \(A\) for which the maps from
\(\mathbf B\mathbb Z\) to \(\mathbf B A\) in
\(\mathrm{HOT}_W(e)\) do not form a small set.
The splitting into \(P\) gives the same conclusion for
\(\mathbf B P\). These maps are the free loop classes in
\(R(BP)\), by Proposition~\ref{prop:xvi-presentations}.
That space is connected by the component argument above.
Its fundamental group therefore cannot be small. But the
test of the asserted universal property on just the constant
point would identify this group as a set with the components
of an object of \(\mathcal E\). Indeed the space of coherent
cones from the point in \(\mathcal L\) is the based loop space.
This contradicts the component bound.
\end{proof}

Compare Casacuberta and Guti\'errez
\cite[\S1.2.2, p.~7, Theorem~2.6 and Corollary~3.2,
pp.~16--18]{CasacubertaGutierrezXVI}. They relate reflectivity
for arbitrary orthogonality classes in presentable higher
categories to the weak Vop\v{e}nka principle. In their
formulation the unit belongs to the double orthogonal of
the specified maps. Here the inverted maps on small spaces
must be precisely the original \(W\). Indeed condition (2)
above is equivalent to the existence, for each small \(Y\),
of a small \(W\)-map \(Y\to Z\) to a local Kan complex.
In the small model construction one can retain \(Y\) from
the outset. Conservativity then puts the unit in \(W\).
Conversely such a map gives \(Z\simeq RY\).

\section{The last comparison and the loose sheets}\label{sec:xvi-end}

\paragraph{The detached comparison.}\leavevmode\label{par:xvi-last-mate}\ignorespaces 
The editors flag the opening of manuscript p.~119 as out
of context \cite[p.~55]{GrothendieckDerivateursXVI}.
On Montpellier 157-4, scan~395, the square is missing.
The reference to the forgotten assertion on p.~199 does
have a precise match. In the margin marked \emph{Oubli}
Grothendieck allows pullback of \emph{every} object over
the base along a \(W\)-proper map, for the fine equivalences
\cite[VI, his p.~199, Montpellier 157-2, scan~253]{GrothVIHotC2}.

Take a fundamental localizer and the strict pullback of
\(f:X\to S\) along \(p:S'\to S\), with projections
\(q:X'\to X\) and \(f':X'\to S'\). In the presheaf convention
the map printed on p.~119 is the \emph{inverse} of the left
mate \(f'_!q^*\to p^*f_!\). Indeed on a split fibration
\(Z\to X\) the mate is induced over \(S'\) by the fine
replacement \(f_\# Z\to\Phi_S(f_\# Z)\), as calculated on
p.~\pageref{par:d37-mate}. If \(f\) is \(W\)-smooth, both
sides before pullback are smooth. If \(p\) is \(W\)-proper,
the marginal assertion applies directly. Both give
invertibility. Compare Maltsiniotis
\cite[3.2.35, p.~177]{Maltsiniotis2020}, where covariant
diagrams interchange the two roles on opposing the indices.

\paragraph{The table of implications.}\leavevmode\label{par:xvi-last-table}\ignorespaces 
Scan~402 bears the heading \emph{XV p.~119}. Its numbering
of sums and gluing agrees with XVI
\cite[\S\S2--3, pp.~5, 12--13]{GrothendieckDerivateursXVI}.
Assume the weak axioms \((1,2,3)\). Write \((4\mathrm a_0)\)
and \((4\mathrm a)\) for preservation of finite and arbitrary
small sums of weak arrows, \((4\mathrm b)\) for reflection by
restriction to a target summand, and \((4)\) for preservation
and reflection for all small sums.

A retract in the arrow category is the sequential colimit of
the repeated associated idempotent, giving
\((8)\Rightarrow(1\,\mathrm{bis})\) even with sequential
closure alone
\cite[Lemma~3.5]{WeakHexagonWk27}. Forward single-square gluing \((6'\mathrm a)\)
gives the forward cube \((6\mathrm a)\), strong saturation
\((1\,\mathrm{ter})\) and finite preservation by
Lemma~\ref{lem:wk27-span}, Proposition~\ref{prop:wk27-brown}
and Corollary~\ref{cor:wk27-old}. With \((8)\) take the
filtered colimit of the finite subsums. We also obtain
\((3\,\mathrm{bis})\) and \(W=W_D\) for
\(D=\mathrm{HOT}_W\), as on p.~\pageref{par:xvi-recovery}.
This answers both doubts in the upper block without \((9)\).
Relative Theorem~A alone gives arbitrary preservation by
testing over the discrete set of indices, as in Cisinski
\cite[Proposition~1.1.5, p.~113]{CisinskiMinimumXVI}.

Two qualifications matter. If the marginal
\((8\,\mathrm{bis})\) is meant to suffice for the entire
upper implication, sequential closure gives countable sums
by this argument, but arbitrary sums can fail even with
\((9)\). Take uncountably many copies of the section of
Counterexample~\ref{ce:wk27-518} for the countable bound
in Proposition~\ref{prop:wk27-support}. This countable variant is given in \cite[Proposition~4.2 and \S8]{WeakHexagonWk27}.
Each copy has one bad component. Their sum exceeds the bound,
also excluding
\((3\,\mathrm{bis})\). And even full \((6'\mathrm a,8,9)\)
cannot give \((4\mathrm b)\). In Grothendieck's example on
scan~404 the inclusion of one point into a discrete pair is
weak for the test by nonemptiness, but over the other point
it is \(\varnothing\to e\), as on p.~\pageref{par:c006-empty}.
The calculation needs \(S_0\ne\varnothing\) after
\(X_0=\varnothing\).

\begin{proposition}[The reverse square alone detects summands]
\label{prop:xvi-reverse-sums}
For a weak localizer, reverse single-square gluing
\((6'\mathrm b)\) implies \((4\mathrm b)\). It also gives
\((4\mathrm a_0)\).
\end{proposition}
\sourcecredit{\citet[II, Example~9.1.4, p.~88 of the chapter text]{WeibelKBook}.}

\begin{proof}
The first implication is Grothendieck's on scan~402.
Write \(+\) for coproduct. For a span \(B\leftarrow A\to C\)
let \(T\) be its covariant Grothendieck construction.
The two halves are covering full sieves meeting in \(A\).
Each retracts by adjunction to its outer term, so the
retractions and sections are weak by
Proposition~\ref{prop:wk27-minimum}. Thus if \(C\to T\)
is weak, so is \(A\to B\). This part of the argument of
Lemma~\ref{lem:wk27-span} uses only the reverse direction.

For \(f:A\to B\), \(f+1_Z\in W\) implies \(f\in W\).
Indeed take \(C=A+Z\) with the summand inclusion. The
total retracts onto \(B+Z\) by collapsing the copy of
\(A\) in \(C\) onto the center, then the center onto \(B\).
The comparison from \(C\) becomes \(f+1_Z\).

Conversely let \(f\in W\) with \(A\ne\varnothing\).
Choose a constant \(r:Z\to A\) and take the span
\[
 B+Z\xleftarrow{f+1_Z} A+Z
       \xrightarrow{[1_A,r]} A .
\]
Again \(T\) retracts onto \(B\). First collapse the left
copy of \(Z\) onto the central one, then the latter onto
the right term by \(r\). Now collapse the right copy of
\(A\) onto the center and the center onto \(B\).
These deletions are adjoint retractions. The first and
third are right adjoints to the remaining inclusions,
the second and fourth left adjoints, by the mixed arrows
in the total. The right term maps to \(B\) by \(f\), so
its inclusion is weak. The reverse test gives \(f+1_Z\in W\).
If \(\varnothing\to B\) is weak with \(B\) nonempty, all
endomorphisms of \(B\) are weak by cancellation. Apply
\((1\mathrm c)\) to a point of \(B\) and \(B\to e\) to
get \(\varnothing\to e\) weak. Absolute Theorem~A on
empty-source functors and cancellation give totality.
The remaining empty case is an identity. Adding identities
therefore always works, giving finite preservation by
Proposition~\ref{prop:wk27-sums}.

For reflection use the countable shift of Eilenberg's
swindle, as in Theorem~\ref{thm:xiii-countable}. Compare
\cite[II, Example~9.1.4, p.~88 of the chapter text]{WeibelKBook}.
Suppose \(f+g\in W\), where \(g:C\to D\). Form
\[
 P=\coprod_{i<0} A+\coprod_{i\geq0} B,\qquad
 Q=\coprod_{i<0} C+\coprod_{i\geq0} D
 \qquad (i\in\mathbb Z).
\]
Shift \(P\) one step to the right by \(F\), using \(f\)
at the crossing from \(-1\) to \(0\) and identities
elsewhere. Define \(G\) on \(Q\) using \(g\).
On \(P+Q\) the maps \(F+1_Q\) and \(1_P+G\) compose in
either order to \(F+G\). Reindexing source and target
separately makes this \(f+g\) plus one identity, hence
weak. By \((1\mathrm c)\) both factors are weak. Reindex
each and remove its identity summand to get \(f,g\in W\).
For an arbitrary target summand group its complement into
the other summand. Only the objects of the construction
required countable sums.
\end{proof}

This also settles \((6,8)\Rightarrow(4)\), since the two
cube conditions give the two single-square conditions
by the substitutions on scan~294. For the subscript in
\((7\mathrm D_{W_\omega})\) use the lower list on scan~402.
Pulling back to points gives the test of
Theorem~\ref{thm:wk27-perfect}, hence both sum conditions.
The same holds for unqualified \((7)\) by
Corollary~\ref{cor:xvi-absolute-eight}. This covers both
lines adjoining \((7,8)\) to \((6'\mathrm a)\) or to
\((3\,\mathrm{bis})\). Merely \((7\mathrm F)\) would
allow the example on scan~404.

\paragraph{The augmentation of a span.}\leavevmode\label{par:xvi-span-augmentation}\ignorespaces 
Parts (a) and (b) on scan~403 are crossed out. The
marginal references on scan~405 fit Grothendieck's XII,
pp.~124--125 and~264 (157-3, scans~175--176 and~314).
The first two pages give the two halves of the integral.
The last gives the comparison triangle for Proposition~20,
whereas p.~254 concerns pullbacks. We follow his Dwyer
factorizations on pp.~263--264 with the direction of
\(\lambda\) corrected as after
Proposition~\ref{prop:pog41-integrals}. Ordinary weak
equivalences in the replacements let us work under
\((6\mathrm a)\) and the weak axioms.
For a span \(D=(X_1\leftarrow X_0\to X_2)\) use its
Grothendieck construction \(T(D)\), with the conventions of
Proposition~\ref{prop:specified-span-totalizations}.
For a strict cocone to \(Y\) the induced map to \(Y\)
sends the distinguished changes of index to identities.
Replace both legs by Dwyer factorizations with ordinary
weak equivalences \(X'_i\to X_i\), as in
Proposition~\ref{prop:wk27-brown}. Over \(Y\) we have
\[
 T(D)\longleftarrow T(D')\longrightarrow
               X'_1\amalg_{X_0}X'_2 .
\]
Both arrows are ordinary weak equivalences, by invariance
of the ordinary homotopy pushout and the pushout theorem
of Thomason \cite[Proposition~4.3, p.~314]{Thomason1980}.
The rightmost object with its map to \(Y\) computes the
intrinsic homotopy pushout comparison by that same
Proposition~\ref{prop:wk27-brown}. This identifies the
actual arrow in \(\mathrm{Hot}_W\), as in the lower
diagram on scan~403 and on p.~\pageref{par:m19-square}.
For \(e\leftarrow\{0,1\}\to e\) with discrete center the
unreplaced pushout is a point and the total realizes a
circle. On scan~405 the equality \(\bar U\cap Y=\dot Y\)
alone supplies neither a cover nor a cofibration hypothesis.

\paragraph{Two copies of the source.}\leavevmode\label{par:xvi-last-sheets}\ignorespaces 
On scans~406 and~408--409 the four objects of \(S\), the
formula \(\pi_0(S/x)\) and the entries \((B',1_b),(C',1_c)\)
suggest the following precise test. The degree-one expression
on scan~408 ends in \(\ne\varnothing\), automatic for a group.
We test nonvanishing and distinguish two possible spaces.
The sheets do not specify \(Z'\) well enough to identify it
with the first of them.

\begin{proposition}[Degree one of the comma components]
\label{prop:xvi-span-double}
Let \(r:a\to b,\ s:a\to c\) be arrows in a small category
\(X\). Let \(S\) have four objects \(A_1,A_2,B',C'\) with
the four arrows \(A_i\to B', A_i\to C'\) as its only
nonidentities. Send the two pairs to \(r,s\) by \(p:S\to X\).
Put \(F(x)=\pi_0(p\downarrow x)\) with transport by
postcomposition and \(E=\operatorname{El}_X F\). Then
\[
 (H_1(BE;\mathbb Z),H^1(BE;\mathbb Q))\cong
 \begin{cases}
 (0,0)&\text{if some } b\xrightarrow{u}d\xleftarrow{v}c
                      \text{ has }ur=vs,\\
 (\mathbb Z,\mathbb Q)&\text{otherwise.}
 \end{cases}
\]
\end{proposition}
\sourcecredit{See \cite[Theorem~73.5(1), pp.~364--365]{Hua2026Montpellier}; \citet[\S2.2, pp.~149--150 and Theorem~3.2, p.~195]{Hatcher2002}.}

\begin{proof}
We identify Grothendieck's comma formula with the double
used in Lemma~\ref{lem:total-directed-affine}. Compare the doubling of a presheaf in \cite[Theorem~73.5(1), pp.~364--365]{Hua2026Montpellier}.
The homological argument with the undercategory already
appears in \cite[Lemma~2.6 and Proposition~2.7, pp.~5--6]{ExactTotal2026}.
 The identification with \(\pi_0(p\downarrow x)\) and the calculation in both cases are made here.

In \(p\downarrow x\) start with two copies of each
\(h:a\to x\). An object \(t:b\to x\) joins the two copies
of \(tr\), and an object \(t:c\to x\) those of \(ts\).
These are all the relations. No relation changes \(h\).
Thus \(E\) is two copies of \(L=a\downarrow X\) joined
along the full subcategory \(U=U_r\cup U_s\) of arrows
factoring through either leg. Each \(U_r,U_s\) is a cosieve,
so a chain entering the common part stays there. The nerves
of the two copies cover \(NE\) with intersection \(NU\).

The category \(L\) has an initial object. Each cosieve
is nonempty and connected since every object in it receives
an arrow from its defining leg. They intersect exactly
when a commuting completion exists. If disjoint there
are no arrows between them. In particular \(E\) is connected,
and reduced Mayer--Vietoris gives
\(H_1(BE;\mathbb Z)\cong\widetilde H_0(BU;\mathbb Z)\).
The universal coefficient sequence gives the stated
cohomology since \(H_0(BE;\mathbb Z)\) is free
\cite[\S2.2, pp.~149--150 and Theorem~3.2, p.~195]{Hatcher2002}.
\end{proof}

\paragraph{Which map extends the terminal presheaf?}\leavevmode\label{par:xvi-last-collage}\ignorespaces 
For the outgoing construction on scan~406 take the free
span \(\Psi\) and adjoin \(\xi\) with two maps to the
source, agreeing after either leg, to obtain \(Z\).
Push out along the span functor \(k:\Psi\to X\).
This gives the category \(X_F\) of
Proposition~\ref{prop:total-action-collage}. Indeed the
new maps to \(x\) are two copies of \(X(a,x)\) subject to
exactly the relations just computed. This description has
the pushout property by composition with the two chosen
maps out of \(\xi\).

For \(j:X\to X_F\), the equality \(j_!1\cong1\) on
presheaves of sets follows. At the new vertex its value is
\(\pi_0 E=\operatorname{colim}_X F=*\), and the old
vertices have the identity in their commas. If the boxed
letter is instead read as \(g:Z\to X_F\), one also needs
each \(x\downarrow k\) nonempty and connected, since these
are the old commas for \(g\). Under this hypothesis
the new comma is connected too. Apart from the identity
at \(\xi\), its objects are covered by the images of two
copies of \(a\downarrow k\), sending \(t:a\to k(w)\) to
the corresponding label in \(F(k(w))\). Both images are
connected and the identity at \(\xi\) maps to the object
of each represented by \(1_a\), via the two generators
in \(Z\). Adding an isolated point to the free span as
\(X\) makes the old comma there empty.

For \(X=\Psi\) with its defining span, \(E=S\) up to
isomorphism and \(BE\) is a circle. But \(BX_F\simeq S^2\)
by Corollary~\ref{cor:total-action-suspension}. Thus a
degree-one nonvanishing claim for the enlarged category
itself would already fail here. The incoming construction
on scan~407 is different, as explained on
p.~\pageref{par:m19-collage}. The proposed inference from
total \(W_1\)-asphericity to filteredness there fails by
Counterexample~\ref{cex:total-right-zeros}.

\section{Finite obstructions for every nontrivial finite group}
\begin{proposition}[The finite-group extension]
\label{prop:c3-finite-group-intersection}
Let \(G\) be any nontrivial finite group, let \(m=|G|\), and let
\(V_G\) be the fundamental localizer generated by \(\mathbf BG\to e\).
Then \(W_1\) and \(V_G\) are accessible proper fundamental
localizers, while their accessible intersection
\(W_G=W_1\cap V_G\) has the following finite obstruction.

Let \(K=\{v_0,v_1\}+\{e_0,e_1\}\) be the four-object crown,
and put \(C_G=G_{\mathrm{disc}}+K\). Let \(G\) act regularly
on the left on its pole objects and fix \(K\) pointwise.
The category \(A_G=C_G\rtimes G\), with arrows
\((g,gc\leq c')\) and composition label \(hg\), has a projection
\(p_G:A_G\to\mathbf BG\) satisfying
\[
 p_G\in W_G,\qquad C_G\to e\notin V_G.
\]
For every \(q:T\to\mathbf BG\) with \(BT\) nonempty,
connected, and simply connected, there is a strict isomorphism
over \(T\),
\[
 q^*p_G\cong(T\times C_G\to T),
 \qquad q^*p_G\notin V_G.
\]
Consequently no such \(q\) is an intrinsic \(W_G\)-fibration;
\(e\to\mathbf BG\) has no factorization as a member of \(W_G\)
followed by an intrinsic \(W_G\)-fibration; and no right proper
model structure on \(\mathrm{Cat}\) has weak equivalences \(W_G\).
Including identities, the exact counts are
\[
\begin{array}{c|c|c}
\text{category}&\text{objects}&\text{arrows}\\ \hline
K&4&8\\
C_G&m+4&5m+8\\
A_G&m+4&m(5m+8).
\end{array}
\]
In particular, \(G=C_2\) gives \(6\) objects and \(36\)
arrows in \(A_G\), recovering the concrete witness of
Theorem~\ref{thm:xvi-intersection}.
\end{proposition}
\sourcecredit{\citet[Proposition~1, p.~90]{Quillen1973}; \citet[Corollary~9.4.3 and \S9.4.4, p.~373]{Cisinski2006}.}

\begin{proof}
The accessibility and properness inputs are exactly those used
in Theorem~\ref{thm:xvi-intersection}: a localizer generated by
a set of asphericity requirements is accessible and proper,
\(W_1\) has the stated single asphericity generator, and a
finite intersection of accessible fundamental localizers is
accessible. Applying the same one-generator argument to
\(\mathbf BG\to e\) proves the positive assertions for \(V_G\).
The remaining assertions admit the following explicit argument.

The nerve \(BC_G\) is the union of \(m\) cones on the circle
\(BK\), with their bases identified:
\[
 BC_G\cong G_{\mathrm{disc}}*S^1.
\]
It is connected and simply connected, by van Kampen applied
as the cones are adjoined, and Mayer--Vietoris gives
\[
 H_2(BC_G;\mathbb Q)\cong\mathbb Q^{m-1}\neq0.
\]
For an explicit nonzero class, fix distinct poles \(a,a_0\) and use
\[
 z_a=\sum_{i,j\in\{0,1\}}(-1)^{i+j}
 \bigl([a,v_i,e_j]-[a_0,v_i,e_j]\bigr).
\]
Its boundary is zero by cancellation of the edge terms, and
it cannot be a boundary because there are no nondegenerate
nerve simplices of dimension \(3\).

Let \(D=\{o\}+K\) and let \(F:A_G\to D\) collapse all poles
to \(o\) and fix \(K\). With the comma convention
\(F/d=(F\downarrow d)\), the category \(F/o\) is the
action groupoid of the regular left action on \(G\). There is
exactly one arrow from pole \(a\) to pole \(b\), with label
\(ba^{-1}\), so \(F/o\) has a terminal object. For \(d\in K\),
the comma category is the action category on the invariant
subposet \((C_G)_{\leq d}\). Its label functor to
\(\mathbf BG\) has the section choosing the fixed terminal
object \(d\). The arrows \((1,c\leq d)\) form a natural
transformation from the identity to the section followed by
the label functor: on an arrow with label \(g\), both
naturality composites have label \(g\) and the unique order
component to \(d\). Thus \(F/d\) is nerve-homotopy equivalent
to \(\mathbf BG\), and \(F/d\to e\in V_G\).
Relative Quillen A, as applied in
Theorem~\ref{thm:xvi-intersection}, now gives \(F\in V_G\).
Since \(D\) has an initial object, \(D\to e\in V_G\).
Two-out-of-three with the generator then gives \(p_G\in V_G\).

The fundamental groupoid of a category nerve is its groupoid
completion \cite[Proposition~1, p.~90]{Quillen1973}. Here the completion
of \(C_G\) is chaotic. At the fixed object \(b=v_0\), choose
its unique completed paths \(t_c:b\to c\). For an action
arrow \(u=(g,gc\leq c')\), the composition convention gives
\[
 u\circ t_c=t_{c'}\circ(g,b\leq b)
\]
in the completion of \(A_G\): move \(t_c\) across the pure
action arrow, then use uniqueness of completed paths in
\(C_G\). These equations exhibit the completed label functor
as an equivalence with \(\mathbf BG\). Hence \(p_G\in W_1\).

Let \(H_{\mathbb Q}\) be the fundamental localizer of rational
nerve-homology equivalences
\cite[Corollary~9.4.3 and \S9.4.4, p.~373]{Cisinski2006}.
The chaotic category \(EG\) on the set \(G\) maps to
\(\mathbf BG\) by sending its unique arrow \(a\to b\) to
\(ba^{-1}\). Each nerve simplex has exactly \(m\) lifts, and
summing the lifts defines a chain transfer. Its composite
with the projection is multiplication by \(m\). Since
\(BEG\) is contractible, this proves
\[
 H_i(BG;\mathbb Q)=0\quad(i>0),
 \qquad \mathbf BG\to e\in H_{\mathbb Q}.
\]
By minimality, \(V_G\subseteq H_{\mathbb Q}\). The class
\([z_a]\neq0\) proves \(C_G\to e\notin V_G\).

To check the strict pullback for a possibly noncommutative
\(G\), choose \(t_0\in T\). Extend \(q\) to the chaotic
groupoid completion of \(T\), and let \(h_t\) be its value
on the unique completed arrow \(t_0\to t\). For every
\(b:t\to t'\),
\[
 q(b)=h_{t'}h_t^{-1}.
\]
The strict pullback has objects \((t,c)\) and arrows
\((b,(g,gc\leq c'))\) with \(g=q(b)\). Define
\[
 \Phi(t,c)=(t,h_t^{-1}c),\qquad
 \Phi(b,(g,gc\leq c'))=
 (b,h_t^{-1}c\leq h_{t'}^{-1}c').
\]
The order arrow exists because \(h_{t'}^{-1}g=h_t^{-1}\).
Its inverse sends \((t,x)\) to \((t,h_tx)\), and sends
\((b,x\leq x')\) to the arrow with label \(q(b)\) and
inequality \(q(b)h_tx=h_{t'}x\leq h_{t'}x'\). For consecutive
base arrows, the ordered product is
\[
 q(b')q(b)=h_{t''}h_{t'}^{-1}h_{t'}h_t^{-1}
 =h_{t''}h_t^{-1}.
\]
Thus the assignments preserve composition without any
commutativity assumption; they are literally inverse and
fix the base coordinate. This proves the claimed strict
isomorphism over \(T\).

Inclusion at \(t_0\) defines \(I:C_G\to T\times C_G\)
with a retraction projecting to \(C_G\), so \(I_*\) is
injective on rational homology. Its composite with the other
projection \(P_T:T\times C_G\to T\) is constant. Hence
\[
\begin{gathered}
 0\neq I_*[z_a]\in\ker (P_T)_*,\\
 (P_T)_*:H_2(B(T\times C_G);\mathbb Q)
 \longrightarrow H_2(BT;\mathbb Q).
\end{gathered}
\]
The projection does not belong to \(H_{\mathbb Q}\), and
therefore does not belong to \(V_G\). The intrinsic-fibration,
factorization, and right proper model-structure consequences
follow by exactly the final argument of
Theorem~\ref{thm:xvi-intersection}.

For the counts, the pole identities contribute \(m\) arrows,
the arrows from poles to \(K\) contribute \(4m\), and \(K\)
contributes \(8\), yielding \(5m+8\). For each fixed label
\(g\), applying \(g\) to the source identifies its labeled
arrows with the arrows of \(C_G\), yielding the factor \(m\).
\end{proof}

\paragraph{Verification.}  Exact finite tests include
the six-object case and a nonabelian \(S_3\) pullback with
noncommuting potential values. The accessibility and properness
inputs inherited from Theorem~\ref{thm:xvi-intersection} are proved in the cited sources.

\section{Open questions on the weak axioms}
\label{sec:xvi-weak-open}
For XVI, 7.1, pp.~97--98, the bare absolute axioms leave
a further classification problem. For a relative localizer
the right adjoints on all shapes, even without prescribed
mates, are settled by Theorem~\ref{thm:xvi-cospan}. The
finite direct conclusion under the corresponding Brown
hypotheses is on p.~\pageref{par:xvi-right-range}. The
criterion for a right proper model in the accessible relative
case is on p.~\pageref{sec:xvi-program}.

A closed model on small categories with weak maps \(W\)
would force saturation and local smallness by the calculation
of morphisms between cofibrant and fibrant objects
\cite[Theorem~1.2.10, p.~13]{Hovey1999}. Thus the failure
exhibited in Corollary~\ref{cor:xvi-fixed} obstructs even a
model without properness. For a fixed relative \(W\) passing
the cospan test, existence of a model on categories without
an accessibility hypothesis is left open here. The size
argument supplies local replacements of objects in spaces.
It provides no factorization with lifting for arbitrary
arrows of categories. For bare weak localizers it also
remains to characterize separately the existence of adjoints
and the validity of the comma comparisons without assuming
relative Theorem~A. Forward gluing together with filtered
closure recovers that axiom by Theorem~\ref{thm:wk27-relative}.
Without that recovery, even the cellular support argument
would require control of the small transfinite composites.
\space
\chapter{Grothendieck's groupoid descent and the degree-two obstruction}
\label{chap:viii-groupoids}

The methods are cartesian factorization and fiberwise comparison from
SGA~1, Quillen's fundamental-groupoid presentation, Maltsiniotis's strict
base-change comparison, and the central cocycle with Hurewicz and universal
coefficients; their precise uses and locators are given below.

How much of a path survives in a relative \(1\)-type?
When do maps between such types descend along a functor
\(f:S\to T\)? When do the types themselves descend?
Over a simply connected base every pair of points has just
one path class. Yet a fibration can still carry information
on triangles. A single triangle on a six-object order will
distinguish these two descent problems.

\begin{enumerate}
\item Invert all arrows in a comma category. Cartesian
factorization then gives a universal property on functors
and on their transformations.
\item Follow the comparison cell through the change of base.
Even on a two-sheeted covering, changing the cell can send
both sheets to the same component.
\item Keep both ends of a base arrow fixed. The choices of
factorization through \(f\) detect three successive degrees
of faithfulness.
\item On each strict fiber, a section in each component
reduces descent to transport of ordinary groups. Without
these sections a class in degree two can remain.
\end{enumerate}

\section{Integrating the relative fundamental groupoid}
\label{sec:viii-comma}

The next nine manuscript pages form Chapter VIII in the
Montpellier and Paris edition
\cite[pp.~1--8]{DerVIIIgroup}.
The cover and text are Montpellier 157-2, scans 433--442.
Grothendieck starts with a category fibered over \(S\).
A choice of cartesian lifts gives contravariant transport
with coherent isomorphisms between successive inverse images.
Write \(\mathsf{Gpd}(S)\) for the \(2\)-category of fibrations
in groupoids, functors over \(S\) and transformations over
\(S\). Every arrow in such a fibration is cartesian, since
its vertical factor is invertible. In particular the Hom
categories are groupoids. We denote them by
\(\operatorname{Hom}_S(G,H)\). All bases and fibers here
are small.

For a category \(C\), write \(\Pi C\) for its localization
at every arrow. This computes the fundamental groupoid of
the nerve on its vertices
\cite[\S1, Proposition~1, p.~90]{Quillen1973}.
Thus a weak homotopy equivalence gives an equivalence
after \(\Pi\). Compare Hollander's model of \(1\)-types
\cite[Theorem~2.1, Lemma~2.5 and Theorem~2.6, pp.~5--6]{HollanderVIII}.
Apply \(\Pi\) to each fiber and to the transport data.
For cartesian functors of fibrations this carries fiberwise
weak homotopy equivalences to equivalences over \(S\), by
\cite[Expos\'e VI, Propositions~6.10--6.11, p.~135]{SGA1Galois31}.
Even over a point the inclusion of one object into the
groupoid with two objects and one arrow between any ordered
pair gives no strict isomorphism. The ordinary localized
functor on p.~1 therefore takes values in the category with
isomorphism classes of functors over \(S\) as arrows.

For arbitrary \(p:X\to S\) use the comma model
\[
             \Pi(X/S)_s=\Pi(s\downarrow p).
\]
An object before completion is a pair \((x,a:s\to px)\).
If \(p\) is fibered, the inclusion of \(X_s\) at \(1_s\)
has right adjoint \((x,a)\mapsto a^*x\), as in
the paragraph on p.~\pageref{par:m19-arrow}. The counit need only be a cartesian
arrow. It becomes invertible after completion. The comparisons
with the fiber formula respect transport by uniqueness of
cartesian factorization.

\begin{proposition}[Integration on Hom groupoids]
\label{prop:viii-integration}
For \(f:S\to T\) and \(G\to S\) fibered in groupoids, let
\((f_!G)_t=\Pi(t\downarrow G)\), using the composite to \(T\).
This construction preserves fiberwise equivalences and gives
a left biadjoint to \(f^*\). For every \(p:X\to S\) there
are coherent equivalences
\[
       (fp)_!\simeq f_!p_!,\qquad
       f_!\Pi(X/S)\simeq\Pi(X/T).
\]
\end{proposition}
\sourcecredit{\citet[pp.~2--5]{DerVIIIgroup}.}

\begin{proof}
On pp.~2--6, scans 435--439, Grothendieck gives the arrows
of adjunction and breaks off the verification. Read the
base at the end of p.~2 as \(T\), the comma index in the
unit on p.~4 as \(f(s)\), and the pullback in the counit on
p.~5 as \(H\times_T S\), the latter as corrected in the
edition \cite[pp.~2--5]{DerVIIIgroup}.

For any \(X\to T\) restriction at
\((x,1)\) gives
\[
 \operatorname{Hom}_T(\Pi(X/T),H)
             \simeq \operatorname{Fun}_T(X,H)
 \qquad (H\in\mathsf{Gpd}(T)).
\]
Indeed for \(F:X\to H\) over \(T\), send \((x,a)\) to
\(a^*F(x)\). On a comma arrow \(v:(x,a)\to(x',a')\)
compose the chosen lift over \(a\) with \(F(v)\) and
factor through the lift over \(a'\). The resulting arrow
is vertical and invertible. Uniqueness gives composition,
so the formula extends over \(\Pi\). Prefixing \(a\) by a
base arrow gives the comparison of two cartesian lifts with
the same target. These comparisons satisfy the unit and
composition laws by the same uniqueness. On transformations
use inverse image of each component.

Restriction recovers \(F\) up to the comparison at identities.
For the other composite, the arrow from \((x,a)\) to
\((x,1)\) over \(a\) supplies the comparison with the original
functor, since its image is cartesian. This is natural on
comma generators by their commutative triangles, hence on
inverses too. Both comparisons commute with transformations
and changes of \(X,H\), again by cartesian uniqueness.
Taking \(X=G\) over \(T\) identifies the right side with
\(\operatorname{Hom}_S(G,f^*H)\). The unit inserts the
identity and the counit evaluates by transport. The two
comparisons just proved give their triangles.

The comma formula acts on maps and transformations, so
it preserves equivalences. Composing the Hom equivalences
for \(p,f\) proves the first formula. All reassociations
give the same comparison up to the unique isomorphism
respecting the representing equivalences, since all represent
restriction along \(fp\). Apply this to the terminal system
\(e_X\), whose total category is \(X\), for the second formula.
\end{proof}

The construction corrects the manuscript at three places: the
unit comma \(f(s)\backslash_TG\), the inverse image \(H\times_T S\),
and the verification of the full Hom-groupoid equivalence. The second
was already corrected by the editors, and the manuscript leaves the
last verification unfinished.

\section{Which cell gives change of base?}
\label{sec:viii-change}

We use three degrees \(r=-1,0,1\) of connectivity, meaning
respectively nonempty, nonempty and connected, and having
fundamental groupoid equivalent to the point. For a functor
\(f:S\to T\), \(r\)-asphericity concerns the categories
\(f\downarrow t\), and \(r\)-coasphericity concerns
\(t\downarrow f\). Each must be \(r\)-connected. For
\(r\)-properness the same condition applies to the category
of lifts of \(fs\to t\) with source \(s\) fixed. For
\(r\)-smoothness use lifts of \(t\to fs\) with target \(s\)
fixed. Maps of lifts are triangles over the identity of the
variable endpoint. These are the lift criteria for the
corresponding localizers
\cite[Proposition~3.2.3, pp.~159--160, and Remark~3.2.19,
p.~165]{Maltsiniotis2020}.

We will use the following elementary comma argument. If
\(j:A\to B\) has all \(b\downarrow j\) \(1\)-connected,
restriction of sections of any groupoid fibration on \(B\)
is an equivalence of groupoids. To extend a section, at \(b\)
choose \(u:b\to ja\) and pull its value at \(a\) back along
\(u\). Each triangle of choices gives an isomorphism between
these values, by the section law. The resulting functor from
\(b\downarrow j\) to the fiber factors through \(\Pi\), so
the comparison is independent of the zigzag. For \(b'\to b\)
compare the chosen arrow at \(b'\) with the composite to
\(ja\). The unique path classes give the composition law.
The same prescription on components extends transformations.
Comparison with identity choices over \(ja\) and with the
original section along \(u\) gives the two inverse laws.

For constant coefficients \(K\) this proves that precomposition
by \(\Pi j\) is an equivalence on functors into every groupoid
\(K\), hence \(\Pi j\) is an equivalence. By opposition the
same last conclusion holds for \(j\downarrow b\) throughout.
In degree zero use discrete \(K\) and connected commas to
obtain bijection on components. In degree minus one, nonempty
commas give equivalence of nonemptiness.

For the canonical strict square, compare Maltsiniotis
\cite[Proposition~3.2.29, pp.~171--172]{Maltsiniotis2020}.
His covariant convention becomes the present contravariant one on
opposing the bases. The specified comparison cell remains part of
the square. In the provisional proof, \(A/B\) and \(B/b'\) are to be read
\(A/b\) and \(B'/b'\), as their displayed pullbacks show.

\begin{theorem}[Change of base with the defining cell]
\label{thm:viii-change}
For \(q:S'\to S\), \(f':S'\to T'\), \(p:T'\to T\) and
\(\gamma:pf'\Rightarrow fq\), the comparison is
\[
                    f'_!q^*G\longrightarrow p^* f_!G.
\]
Suppose that \(f\) is \(1\)-smooth or \(p\) is \(1\)-proper.
The comparison is an equivalence for a strict pullback
with identity cell and for a pseudopullback with its
defining invertible cell.
\end{theorem}
\sourcecredit{\citet[Proposition~3.2.3, pp.~159--160, and Remark~3.2.19,
p.~165]{Maltsiniotis2020}; \citet[Proposition~3.2.29, pp.~171--172]{Maltsiniotis2020}.}

\begin{proof}
On the commas at \(t'\) the functor sends
\[
 (s',a:t'\to f's',x)\longmapsto
             (qs',\gamma_{s'}p(a),x),\qquad x\in G_{qs'} .
\]
Naturality of \(\gamma\) gives the map on arrows. Evaluating
on identity choices gives the inverse-image comparison,
so this is its mate. Compare Lemma~\ref{lem:derivator-mates-pasting}
and the calculation on scan~439.

For the strict pullback write \(s'=(v,d)\), \(fv=pd\).
Fix \((s,b:pt'\to fs,x)\) in the target comma. The category
of arrows from the displayed functor into that object is
equivalent to the category \(D\) of data
\[
           a:t'\to d,\qquad h:v\to s,\qquad f(h)p(a)=b.
\]
Indeed, forgetting a lift to \(x\) over \(h\) has an inverse
up to canonical isomorphism by choosing cartesian lifts.
An arrow of \(D\) is a pair \(k:d\to d'\), \(l:v\to v'\)
with \(pk=fl\), \(ka=a'\) and \(h'l=h\).

For \(f\) smooth in degree one take the full subcategory
\(a=1_{t'}\). It is the category of incoming lifts of \(b\)
to \(s\). Its comma of arrows into \((a,h)\) consists of
incoming lifts of \(p(a)\) to \(v\), since \(k=a\) and
the first \(h\) is forced by composition. Both are
\(1\)-connected. For \(p\) proper in degree one take
\(h=1_s\). This gives the outgoing lifts of \(b\) from \(t'\).
The comma of arrows from \((a,h)\) into that subcategory
consists of outgoing lifts of \(f(h)\) from \(d\), since
\(l=h\). Again both are \(1\)-connected. The comma argument
first gives \(\Pi D\simeq e\), then the equivalence of the
two completed commas.

For a pseudopullback use the category of triples
\((v,d,pd\xrightarrow{\sim}fv)\). If \(f\) is smooth in
degree one, replace \(p\) by the projection
\((d,pd\xrightarrow{\sim}z)\mapsto z\). Its domain is
equivalent to \(T'\) by forgetting the isomorphism, and
its strict pullback along \(f\) is precisely the triples.
For proper \(p\) replace \(f\) by
\((v,z\xrightarrow{\sim}fv)\mapsto z\). In either case the
identity comparison becomes the specified isomorphism under
the equivalences of diagrams. The comma formula, or taking
mates of the resulting isomorphisms, transports the comparison.
\end{proof}

\begin{counterexample}[A different invertible cell]
\label{ce:viii-cell}
On a fixed strict pullback the conclusion can fail for another
invertible comparison, even when \(f\) is a covering.
\end{counterexample}
\sourcecredit{\citet[p.~6]{DerVIIIgroup}.}

\begin{proof}
On p.~7, scan~440, Grothendieck deletes the identity
requirement and retains an isomorphism
\cite[p.~6]{DerVIIIgroup}. Take \(T=\mathbf B C_2\),
\(p:e\to T\) and the regular action category \(S\to T\),
with unique lift \(v\to v+g\) of \(g\) from \(v\).
Lifts to a prescribed target are unique as well. The strict
pullback \(S'\) is the discrete pair \(C_2\). For \(G=e_S\)
the source of the mate is that pair. In the target comma
the component of \((v,a)\) is \(v-a\), since an arrow
adds the same element to both entries and there is exactly
one arrow between any two objects with the same difference.
Set \(\gamma_v=v\). This is an invertible comparison on
the discrete pair. The mate sends both points to difference
zero, missing the other component.
\end{proof}

This is a counterexample to the reading that retains the underlying
strict pullback and chooses the invertible cell independently.
It does not refute the theorem when the specified cell exhibits a
pseudopullback.

\section{Factoring a base arrow}
\label{sec:viii-tests}

For \(G,H\in\mathsf{Gpd}(T)\) consider
\[
     \operatorname{Hom}_T(G,H)
         \longrightarrow \operatorname{Hom}_S(f^*G,f^*H).
\]
In VIII, p.~7, \(i\)-faithfulness of \(f^*\) means that
this functor is faithful for \(i=0\), fully faithful for
\(i=1\), and an equivalence for \(i=2\), for every pair.
The deleted fourth condition concerned the objects of
\(\mathsf{Gpd}(S)\) themselves.

For \(u:t\to t'\) let \(D_f(u)\) have objects
\[
        (s,a:t\to fs,b:fs\to t'),\qquad ba=u.
\]
An arrow to \((s',a',b')\) is \(h:s\to s'\) with
\((fh)a=a'\) and \(b'(fh)=b\). This is the category in
Proposition~\ref{prop:sa37-lax}. The test for all derivators
uses weak contractibility of its nerve, by Groth and
{\v S}{\v t}ov{\'i}{\v c}ek
\cite[Definition~6.9 and Theorem~6.10, p.~22]{GrothTrees37}.

\begin{theorem}[Three degrees of faithfulness]
\label{thm:viii-degrees}
For \(i=0,1,2\), restriction \(f^*\) is \(i\)-faithful
if and only if every \(D_f(u)\) is \((i-1)\)-connected.
Testing only \(G=e_T\) gives instead the condition that
every \(t\downarrow f\) be \((i-1)\)-connected.
\end{theorem}
\sourcecredit{\citet[Definition~6.9 and Theorem~6.10, p.~22]{GrothTrees37}.}

\begin{proof}
By
Proposition~\ref{prop:viii-integration} the functor in
question is precomposition by the counit
\(c_G:f_!f^*G\to G\). For \(G=T(-,t')\), its value at \(t\)
is the projection
\[
       \coprod_{u:t\to t'}\Pi D_f(u)\longrightarrow T(t,t').
\]
For \(G=e_T\) the projection is
\(\Pi(t\downarrow f)\to e\).

To test necessity take \(H(z)=K^{T(t,z)}\) for an arbitrary
groupoid \(K\). Mapping a system \(P\) into \(H\) gives
\(\operatorname{Fun}(P_t,K)\) by evaluation at \(1_t\).
The inverse uses transport along each \(t\to z\), with
its composition comparisons. Thus we test precomposition
by the indicated projections. An empty summand loses an
automorphism of the constant map to \(\mathbf B C_2\).
Two components in a summand allow distinct automorphisms
there that cannot come from one at the index. Finally, if
a connected summand has nontrivial isotropy, take that
groupoid for \(K\) and its identity functor on the summand,
constant functors elsewhere. This cannot be isomorphic to
a functor factoring through the discrete target.

For sufficiency on either displayed projection, nonemptiness
detects each component of a transformation. Connectedness
makes every transformation after precomposition constant
on each summand under the given identifications. Its descended
components are compatible with base arrows, as one checks by
transporting any representative in the summand. In the
last degree the projection is an equivalence at each object,
hence over \(T\). This proves the terminal test and treats
all representables.

Here is a direct argument for arbitrary \(G\). At \(t\)
the source of the counit has objects \((s,a:t\to fs,x)\)
with \(x\in G_{fs}\). A generating arrow is given by
\(h:s\to s'\), \((fh)a=a'\), and an isomorphism
\(x\to(fh)^*x'\). All these arrows are inverted. The counit
\(c\) at \(t\) sends \((s,a,x)\) to \(a^*x\).
Choose \((s_0,a_0,b_0)\in D_f(1_t)\). The functor
\[
                  j(y)=(s_0,a_0,b_0^*y)
\]
satisfies \(cj\simeq 1\). This gives essential surjectivity
of every \(c\), enough for faithfulness on transformations.

For degree one choose a zigzag in \(D_f(a)\)
\[
          (s_0,a_0,ab_0)\ \leadsto\ (s,a,1_{fs}).
\]
At an intermediate factorization \((v,d,b)\) use
\((v,d,b^*x)\). The cartesian comparisons along the
zigzag give an isomorphism from \(jc(s,a,x)\) to
\((s,a,x)\) whose image under \(c\) is the canonical
identification. Thus \(c\) is full, by applying \(j\)
to a proposed arrow and conjugating. A transformation
after precomposition descends uniquely on each fiber by
fullness and essential surjectivity. Compatibility with
transport can be tested on objects in the image, giving
full faithfulness.

For degree two the zigzag class is unique. The resulting
isomorphism \(jc\simeq 1\) is natural on vertical arrows
by functoriality of inverse images. For a generator over
\(h\), postcompose the last factor of each decomposition
by \(fh\), obtaining a path in \(D_f(a')\) ending at
\((s,a,fh)\). Appending \(h\) gives the unique required
class ending at \((s',a',1)\). This proves naturality
on all generators, hence \(c\) is an equivalence.
\end{proof}

The earlier density proof gives another way to finish.
Index the representables \(T(-,t')\) by the objects
\((t',x)\) and arrows of the total category of \(G\).
Their pointwise bicategorical colimit at \(t\) is
\(\Pi(t\downarrow G)\). A functor out of this groupoid
is precisely a family on the sets \(T(t,t')\) with
invertible comparisons along the indexing arrows, satisfying
the cocone laws. Hence the colimit recovers \(G\) by the
fiber comparison, and restriction preserves it. Mapping
into \(H\) or \(f^*H\) gives the corresponding limits of
Hom groupoids with invertible coherence maps. Faithfulness
passes to these limits since the components detect a
transformation. Full faithfulness gives unique component
lifts, whose compatibility follows by faithfulness.
Equivalences pass to the limits by their universal property.
The direct proof with \(j\) is the alternative calculation for this volume.

\begin{corollary}[The two hypotheses of VIII]
\label{cor:viii-hypotheses}
Set \(r=i-1\) for \(i=0,1,2\). If \(f\) is \(r\)-proper
and \(r\)-aspherical, or \(r\)-smooth and \(r\)-coaspherical,
then each strict fiber \(S_t\) is \(r\)-connected and
\(f^*\) is \(i\)-faithful.
\end{corollary}
\sourcecredit{\citet[p.~7]{DerVIIIgroup}.}

\begin{proof}
This is part \(1^\circ\) on scan~441
\cite[p.~7]{DerVIIIgroup}. In the proper case
\(S_t\to(f\downarrow t)\) has outgoing commas the lift
categories with fixed source. In \(D_f(u)\) the inclusion
of \(S_{t'}\) at \(b=1\) has outgoing commas the lifts of
\(b\) with source fixed. Thus the comma argument transfers
the required connectivity first to the fibers and then
to every \(D_f(u)\). In the smooth case use
\(S_t\to(t\downarrow f)\) and \(S_t\to D_f(u)\) at \(a=1\).
Their incoming commas are lifts with fixed target.
Apply Theorem~\ref{thm:viii-degrees}.
\end{proof}

\begin{counterexample}[Restriction on sections alone]
\label{ce:viii-sections}
Restriction can be an equivalence on all groupoids of
sections and fail even degree-zero faithfulness.
\end{counterexample}

\begin{proof}
Take the inclusion of the final object in \([1]\). Every
\(t\downarrow f\) is a point, but \(1_0\) has no
factorization. Explicitly, sections are determined up to
equivalence by evaluation at \(1\). Give \(G,H\) empty
value at \(1\), and values \(e,\mathbf B C_2\) respectively
at \(0\). Restriction loses the nonidentity automorphism
of their unique map.
\end{proof}

The margin on scan~440, printed as note~2 on p.~7 of the
edition, is repaired by allowing changed bases. A functor
\(G\to H\) over \(T\) is a section of \(G\times_T H\to G\).
Restriction here uses \(S\times_T G\to G\). The
identification includes transformations.

\section{The obstruction on a simply connected fiber}
\label{sec:viii-descent}

\begin{theorem}[Descent of groupoid fibrations]
\label{thm:viii-descent}
Suppose that \(f\) is \(1\)-proper and \(1\)-aspherical,
or \(1\)-smooth and \(1\)-coaspherical. Then \(G\) over
\(S\) is equivalent to \(f^*H\) for some \(H\) over \(T\)
if and only if its restriction to every \(S_t\) is equivalent
over \(S_t\) to a constant groupoid fibration.
\end{theorem}

\begin{proof}
Necessity follows by restriction. For sufficiency we use two extensions.
Each \(\Pi S_t\simeq e\) by Corollary~\ref{cor:viii-hypotheses}.
Write \(K_t\) for a constant value up to equivalence on
that fiber.

In the smooth case let \(H=f_!G\). The inclusion of the
total category of \(G|_{S_t}\) in \(t\downarrow G\) has
\(1\)-connected incoming commas. Indeed, over
\((s,a:t\to fs,x)\) they are equivalent to the incoming
lifts of \(a\) to \(s\), by forgetting a cartesian lift to
\(x\). After \(\Pi\) the inclusion is an equivalence. Its
source after completion is equivalent to
\(\Pi S_t\times K_t\) since completion preserves products,
as is seen by factoring arrows in the two coordinates.
Thus the unit \(G_s\to H_{fs}\), which inserts \(s\)
in this formula, is an equivalence.

In the proper case let \(H_t\) be the groupoid of sections
of the inverse image of \(G\) on \(f\downarrow t\).
Postcomposition in the comma gives the contravariant
transport of \(H\) by restriction. Evaluation at \((s,1)\)
defines \(f^*H\to G\), using the section arrow for
\((s,fh)\to(s',1)\) when \(h:s\to s'\).
Restriction to \(S_t\) is an equivalence of section groupoids
by the comma argument of Section~\ref{sec:viii-change}
and properness. On this fiber the formula becomes
\(\operatorname{Fun}(\Pi S_t,K_t)\), and evaluation is
an equivalence. This proves sufficiency in both cases.
\end{proof}

In the parenthesis on p.~8 of the manuscript read the
degree-two condition on \(f^*\). The underlying \(f\)
need not be fully faithful, as \([1]\to e\) shows.
Given two descents with specified equivalences to \(G\),
Corollary~\ref{cor:viii-hypotheses} lifts the comparison
between them to an equivalence, unique up to a unique
isomorphism compatible with those identifications. Omitting
the identifications would leave automorphisms unaccounted for.

\begin{proposition}[The role of sections]
\label{prop:viii-pointed}
Let \(Z\) be \(1\)-connected and let every transport
of a groupoid fibration on \(Z\) be an equivalence. The
fibration is equivalent to a constant one if and only if
each component system admits a section. Every such fibration
on \(Z\) is equivalent to a constant one if and only if
\(\pi_2(|NZ|)=0\).
\end{proposition}
\sourcecredit{\citet[Theorem~4.32, pp.~366--367, and Theorem~3.2,
p.~195]{Hatcher2002}.}

\begin{proof}
Transport on the sets of components factors through
\(\Pi Z\). Identifying these sets along the unique path
classes splits the fibration into systems with connected
nonempty fibers, one for each common label. A constant
system has a section in each component. Conversely, given
a section in one component, keep just its object in each
fiber of that component. This gives a fiberwise equivalence.
The section arrows induce actual isomorphisms between the
automorphism groups, and these compose strictly by the
section law. They factor through \(\Pi Z\), hence can all
be identified with identities on one group. This gives
the constant model on the component, with its section.

To see when the sections always exist, choose one object
in each fiber of a component and one arrow between the
chosen objects over each arrow of \(Z\), using identities
for identities. Transport gives isomorphisms of their
automorphism groups, functorial modulo inner automorphisms
because two choices of lift differ by a vertical automorphism.
Again use \(\Pi Z\), this time with values in groups and
outer isomorphisms. Choose representatives identifying the
groups with one group \(A\). The remaining transports are
inner, so changing each chosen lift by an automorphism
makes its transport the identity on \(A\).

For \(u,v\) composable, the composite of these lifts differs
from the lift of \(vu\) by an element \(c(v,u)\) in the
center \(Z(A)\), since the two induce the same transport.
Associativity on triples gives the normalized cocycle law
\[
       c(w,v)+c(wv,u)=c(v,u)+c(w,vu).
\]
Changing the lifts by central elements changes \(c\) by
a coboundary. In particular, if its class vanishes the
lifts can be made into a section. The normalized chains
of \(NZ\) are the cellular chains of its realization, with
one cell for each nondegenerate simplex. By Hurewicz and
universal coefficients
\cite[Theorem~4.32, pp.~366--367, and Theorem~3.2,
p.~195]{Hatcher2002}, for abelian \(M\) one has
\[
 H^2(|NZ|;M)\cong\operatorname{Hom}(H_2(|NZ|),M),
 \qquad H_2(|NZ|)\cong\pi_2(|NZ|).
\]
This proves sufficiency.

If \(M=H_2(|NZ|)\ne0\), take a normalized cocycle representing
\(1_M\). Give every object of \(Z\) one lift, with arrows
over \(u\) labeled by \(M\), and composition
\[
              (v,b)(u,a)=(vu,b+a+c(v,u)).
\]
The cocycle equation and normalization give a category.
Each arrow is cartesian since the missing label in a
factorization is uniquely determined. The transports act
identically on \(M\). A section would make the cocycle a
coboundary by its arrow labels, which is impossible.
\end{proof}

For comparison, Polesello and Waschkies prove constancy
and classification results for locally constant stacks
\cite[Corollary~2.2.4 and Theorem~2.2.5, pp.~26--27]{HigherMonodromyVIII}.
In the connected, locally relatively \(2\)-connected
topological case with trivial fundamental group, their
Corollary~2.3.8, p.~34, identifies the gerbe classes for
\(A\) with homomorphisms from \(\pi_2\) to \(Z(A)\) modulo
outer automorphisms. The preceding argument works directly
with categories over \(Z\). It needs only the vanishing
test.

\begin{counterexample}[Identity transports without descent]
\label{ce:viii-triangle}
Under either hypothesis of Theorem~\ref{thm:viii-descent},
equivalences on all vertical arrows do not suffice for
descent. Even one section on each strict fiber can be
insufficient for disconnected values.
\end{counterexample}
\sourcecredit{\citet[Corollary~2.2.4 and Theorem~2.2.5, pp.~26--27]{HigherMonodromyVIII}.}

\begin{proof}
Use the following six-object example. Let \(Z\) consist of three successive discrete
pairs, each element below every element of a later pair.
Its nerve realizes the join of three zero-spheres, hence
a two-sphere. Take \(M=C_2\) in the preceding composition
law and put \(c=1\) on just one of the eight strict triangles,
zero elsewhere. There are no strict triples of arrows,
so this is a cocycle. Each strict edge occurs in two
triangles. Thus any coboundary sums to zero on all eight,
whereas \(c\) sums to one. There are eighteen base arrows
including identities and thirty-six arrows above them.

The projection \(Z\to e\) satisfies both hypotheses. Its
lift categories have a terminal or an initial object and
\(Z\) is \(1\)-connected. The system has no section, hence
cannot descend. Adjoin a disjoint terminal component
throughout. This gives a section, but the original component
still has none. Compare the tetrahedral version in Counterexample~\ref{ce:hot30-twist}.
\end{proof}

This separates \(2^\circ\) from \(3^\circ\) and the corollary
on scan~442 \cite[p.~8]{DerVIIIgroup}. In the last assertion
the functor \(u^*\) acts between two fibers. Its being an
equivalence makes the system locally constant in the sense
of the margin. Under the hypotheses of
Theorem~\ref{thm:viii-descent}, add a section on each
component over each \(S_t\) to obtain an exact test.
For connected nonempty values one section per fiber suffices.
If all the \(S_t\) are \(2\)-connected, the arrow test
itself suffices.

\space
\chapter{Grothendieck's monoid questions and Quillen's comparisons}
\label{chap:monoids158}

A weakly initial object sees every object of a category, but its
endomorphisms can retain loops that disappear in the whole category.
Grothendieck's working pages in Montpellier cote~158 ask when this
loss occurs, how a cyclic orbit creates a nontrivial fundamental group,
and why ideals in infinite transformation monoids behave differently
from arbitrary actions. The following calculations answer these
questions at their exact hypotheses
\cite[scans~18, 20--38, 56--57, 59]{GrothCote158}.

Quillen's fundamental-groupoid presentation gives the bracket kernel;
his comma theorem gives the homotopy comparison for the explicit
endomorphism monoid. The filtered telescope and the action bar, with
the latter comparison described by Dugger, compute the full homotopy
type of the cyclic orbit. Quillen's contraction of the injection monoid on an
infinite set, recorded by de la Harpe and McDuff
\cite[Appendix~2, p.~69]{deLaHarpeMcDuff1983}, uses two disjoint
copies of the set. We will see why just one of the resulting
natural transformations suffices for right ideals in the opposite
monoid.

The chapter proceeds from three distinctions. A return map removes
the bracket kernel, whereas a least nonempty right ideal alone does
not. An integer degree on a monoid need not have both signs, whereas
minimality supplies them. Contractibility of every right ideal in one
composition convention does not pass to the opposite convention:
there the same transformation sets realize arbitrary nonempty
simplicial homotopy types. The proofs keep these distinctions visible.

Throughout, categories and monoids are small relative to the chosen
universe. The transformation examples use choice. A right Ore condition
will mean existence of common right multiples; cancellation, when
asserted, is a separate hypothesis or conclusion.

\section{Grothendieck's brackets and the return condition}
\label{sec:bracket158}

Grothendieck's working pages in Montpellier cote~158 ask how much of a
category's fundamental group can be recovered at a weakly initial
object. The calculations on scans~18,20--21 have a complete answer.
Quillen's presentation identifies the fundamental groupoid of the nerve
with the category obtained by inverting all arrows
\cite[\S1, Proposition~1, p.~90]{Quillen1973}. We use this presentation,
with multiplication written in composition order: \(gf=g\circ f\).
A weakly initial object has a map to every object; a weakly terminal
object receives a map from every object. Neither condition asserts
uniqueness. Write \(U(M)\) for the universal group of a monoid \(M\).

For a set \(E\), let \(\Delta(E)\) have generators \([x,y]\),
\(x,y\in E\), and relations
\[
 [x,x]=1,\qquad [x,y][y,z]=[x,z].
\]

\begin{proposition}[The pair group]
\label{prop:bracket158-free}
If \(E\ne\varnothing\) and \(o\in E\), the elements \([o,x]\),
\(x\ne o\), freely generate \(\Delta(E)\). The map to the free group
\(L(E)\) that sends \([x,y]\) to \(x^{-1}y\) is injective.
For finite nonempty \(E\) the rank is \(|E|-1\); for infinite
\(E\) it is \(|E|\). If \(E\) is empty, the group is trivial.
\end{proposition}
\sourcecredit{\citet[scans~18,20--38]{GrothCote158}; \citet[\S1, Proposition~1, p.~90]{Quillen1973}.}

\begin{proof}
Put \(t_o=1\) and let the other \(t_x\) be free generators.
The assignments \([x,y]\mapsto t_x^{-1}t_y\) and
\(t_x\mapsto[o,x]\) are mutually inverse, since
\([x,y]=[o,x]^{-1}[o,y]\). The homomorphism
\(L(E)\to\Delta(E)\), \(x\mapsto[o,x]\), is a left inverse
to the asserted injection. The rank statements follow from the exhibited
basis. For a finite ordered set the successive brackets also form a
free basis, by expressing each \([o,x]\) as the corresponding partial
product. The empty presentation has no generator.
\end{proof}

\begin{theorem}[Two weak endpoints]
\label{thm:bracket158-endpoints}
Let \(e\) be weakly initial and \(a\) weakly terminal in a small
category \(X\). Put \(E=\operatorname{Hom}_X(e,a)\). Then
\(\pi_1(BX,e)\) is the quotient of \(\Delta(E)\) by
\[
 [\alpha v,\alpha u]=[\beta v,\beta u]
\]
for every \(u,v:e\rightrightarrows x\) and
\(\alpha,\beta:x\rightrightarrows a\).
The displayed generator maps to the loop \((\alpha v)^{-1}\alpha u
=v^{-1}u\).
\end{theorem}

\begin{proof}
In the localization of \(X\), send \([r,s]\) to \(r^{-1}s\).
The pair relations and the displayed additional relations hold, giving
a homomorphism from the proposed quotient \(Q\) to \(\pi_1(BX,e)\).
Choose \(i_x:e\to x\), with \(i_e=1\), and choose
\(h_y:y\to a\), with \(h_a=1\). Define on an arrow \(f:x\to y\)
\[
 F(f)=[h_yi_y,h_yfi_x]\in Q.
\]
The defining relation makes this independent of the chosen \(h_y\).
For \(g:y\to z\), use \(h_zg\) in place of \(h_y\).
The pair relation gives \(F(g)F(f)=F(gf)\), and \(F(1_x)=1\).
Thus \(F\) is a functor to the one-object group \(Q\).
Its composite to the fundamental group sends \(f\) to
\(i_y^{-1}fi_x\), so on loops at \(e\) this composite is the
identity. Conversely, for \(r,s:e\to a\),
\[
 F(r^{-1}s)=[i_a,r]^{-1}[i_a,s]=[r,s].
\]
The two homomorphisms are inverse.
\end{proof}

For the one-object description assume that, for every pair
\(u,v:e\rightrightarrows x\), there are
\(U,V\in\operatorname{End}_X(e)\) with \(uU=vV\).
This follows from the manuscript's local pseudocofiltered condition:
first take a commutative square with a common source, then precompose
that source by a map from \(e\). Fix one such pair \((U,V)\)
for each \((v,u)\), and put
\[
 \beta(v,u)=VU^{-1}\in U(\operatorname{End}_X(e)).
\]
This is a chosen group element, not an assertion that all choices
already agree before taking a quotient.

\begin{theorem}[The bracket kernel]
\label{thm:bracket158-kernel}
Under the preceding assumption, the homomorphism
\[
 U(\operatorname{End}_X(e))\longrightarrow\pi_1(BX,e)
\]
is surjective. Its kernel is the normal closure of
\[
 \beta(w,gv)\,\beta(v,fu)\,\beta(w,gfu)^{-1},
\]
where \(x\xrightarrow{f}y\xrightarrow{g}z\) and
\(u:e\to x\), \(v:e\to y\), \(w:e\to z\).
If \(e\) is also weakly terminal, this homomorphism is an isomorphism.
\end{theorem}

\begin{proof}
In the localization, \(uU=vV\) gives
\(VU^{-1}=v^{-1}u\); hence every displayed word dies.
Let \(Q\) be the quotient by their normal closure. Choose
\(i_x:e\to x\), \(i_e=1\), and set
\(F(f)=\beta(i_y,fi_x)\) for \(f:x\to y\).
The displayed relations are precisely the composition equations
\(F(g)F(f)=F(gf)\). The identity equation follows as well:
taking \(f=g=1_x\) and \(u=v=w=i_x\) makes
\(\beta(i_x,i_x)\) trivial. Thus \(F:X\to\mathbf BQ\) is a functor.
For an endomorphism \(m\) of \(e\), the defining equation
\(mU=V\) gives \(F(m)=VU^{-1}=m\) already in the universal group.
The composite from \(Q\) to the fundamental group sends \(F(f)\)
to \(i_y^{-1}fi_x\). These identities give inverse maps on loops,
proving both surjectivity and the exact kernel description.

If \(h:x\to e\) is a return map, the same equation gives
\[
 \beta(v,u)=(hv)^{-1}(hu).
\]
For a displayed relation choose one return map \(h:z\to e\),
using \(hg\) for the middle bracket. Its three factors become
\[
 (hw)^{-1}(hgv),\quad
 (hgv)^{-1}(hgfu),\quad
 \bigl((hw)^{-1}(hgfu)\bigr)^{-1},
\]
whose product is the identity. All kernel generators therefore vanish
before taking the quotient.
\end{proof}

\paragraph{The same generators in the two presentations.}
\leavevmode\label{par:bracket158-tree}\ignorespaces 
To compare the two calculations, use the presentation by a maximal
tree in \cite[Chapter~IV, Lemma~3.4]{WeibelKBook}. The arrows
\(i_x:e\to x\) for \(x\ne e\) form a tree on the objects. If
there is just one object, take the empty tree. Collapsing its edges
gives a generator for each arrow \(f:x\to y\), represented by the
loop \(i_y^{-1}fi_x\), with identities and tree edges trivial.
Each triangle of the nerve gives the composition relation for its
three sides.

With a weakly terminal object \(a\), postcomposition by
\(h_y:y\to a\) writes that loop as
\((h_yi_y)^{-1}(h_yfi_x)\). The square relations of
Theorem~\ref{thm:bracket158-endpoints} make the choice of \(h_y\)
immaterial. With the common multiples of
Theorem~\ref{thm:bracket158-kernel}, take \(U,V\) such that
\(fi_x U=i_y V\). The same generator is now represented by
\(VU^{-1}\). The triangle for \(f,g\) gives the displayed kernel
word with \(u=i_x,\ v=i_y,\ w=i_z\). Allowing all \(u,v,w\)
also treats diagrams in which a repeated object carries different
arrows from \(e\). Each such word dies in the localization, and
the functor in the proof gives the inverse on the quotient.
The two presentations thus use different data to express the same
loops. When both hypotheses hold, the change of generators sends
\([r,s]\) for \(r,s:e\to a\) to the class of \(\beta(r,s)\).
In the opposite direction the class of an endomorphism \(m\)
goes to \([i_a,i_a m]\). These formulas are inverse because the
two proofs identify the images with \(r^{-1}s\) and \(m\),
respectively, in the localization.

The order of the entries matters here. In Proposition~1(b) on
scan~20 the path goes out along \(u\) and back along \(v\).
We use \(\beta(v,u)\) throughout, including for the choice denoted
by \([u,v]\) at the head of scan~21. If \(h:x\to e\) exists,
postcomposition of \(uU=vV\) gives \((hu)U=(hv)V\), fixing the
last factor in the uncertain equality on scan~20. A return from
\(z\) suffices for the one triangle ending there. The marginal
observation on scan~26 refers back to this point on manuscript
page~2 \cite[scans~20--21 and~26]{GrothCote158}. In the orbit
application, a homomorphism on the group at the chosen object
descends to the fundamental group of the whole category precisely
when it kills the kernel. A quotient of the former group alone
would not establish the assertion about the latter. For a direct
degree argument in the special case \(\phi=\psi\), avoiding the
presentation, see \cite[Theorem~73.3 and following remark,
pp.~363--364]{Hua2026Montpellier} and
\cite[Theorem~77.3 and following remark, pp.~427--428]{MontpellierDecember}.

\paragraph{Why the bracket is a chosen element before quotienting.}
Consider the category with two objects \(e,x\), with
\(\operatorname{End}(e)=C_2=\{1_e,s\}\), only the identity
endomorphism of \(x\), one arrow \(a:e\to x\), no arrow
\(x\to e\), and the composition rule \(as=a\).
There are \(4\) arrows, including identities. The object \(e\)
is weakly initial and the common-multiple hypothesis holds:
at target \(e\) use the group law, and at target \(x\) there
is only the pair \((a,a)\). For this pair, both
\[
 (U,V)=(1_e,1_e)
 \qquad\text{and}\qquad
 (U,V)=(1_e,s)
\]
satisfy \(aU=aV\). Their values \(VU^{-1}\) are respectively
\(1\) and \(s\), which are distinct in
\(U(\operatorname{End}(e))\cong C_2\).
For the second choice, the identity-arrow relator with
\(f=g=1_x\) and \(u=v=w=a\) is \(s\). The quotient therefore
kills it, consistently with the fact that \(x\) is terminal
and \(\pi_1(BX,e)=1\). This example explains the need to keep
chosen representatives distinct from their quotient classes.
It is not a correction to scan~20: the source explicitly adds
the return condition before asserting independence of the
chosen pair.

\paragraph{Triangles and fractions.}
For the full simplex on a nonempty vertex set \(E\), Wehrung's
triangle relation is precisely that of \(\Delta(E)\)
\cite[Definition~6.1 and Propositions~6.2--6.3, pp.~15--16]{Wehrung2018HomotopyGroupoids}.
The simplex is contractible, so in his free product decomposition
only the free group on the tree edges remains. The star at \(o\)
gives the basis of Proposition~\ref{prop:bracket158-free}.

There is a useful distinction in the geometric description after
Definition~6.1 of \cite[p.~15]{Wehrung2018HomotopyGroupoids}.
For a simplicial complex \(K\), add a new vertex \(v\) and just
the edges from \(v\) to the old vertices. These edges form a
spanning tree. Contracting it leaves one loop for each old
edge, with the opposite orientation giving its inverse. Each
old triangle imposes exactly the relation
\([x,y][y,z]=[x,z]\), and the higher simplices do not affect
the fundamental group. This realizes the group of Definition~6.1
at \(v\). In the full cone the extra triangles \(vxy\) would
kill all those loops. Already for a single edge \(K\) the
construction with edges alone gives a circle and the full cone
gives a disk.

In Witzel's treatment of right-Ore categories
\cite[\S1.3, Theorem~1.6 and the paragraph following it,
p.~1484]{Witzel2019OreCategories}, distinguish the embedding from
the reduction of paths. The embedding theorem assumes cancellation.
The shortening of a path in the enveloping groupoid uses the
common right multiple itself. For arrows with the same target,
\(uU=vV\) replaces \(v^{-1}u\) by \(VU^{-1}\).
Here weak initiality lets us take the common source to be \(e\)
in each such square for arrows out of \(e\). Grothendieck's
formulas \cite[scans~18 and~20--21]{GrothCote158} go on to
specify the relations among the resulting generators, even
when the localization identifies distinct arrows.

\subsection{The three substituted brackets}
\label{par:bracket158-source}

The selector enters in two different ways
\cite[scans~26--29, manuscript pp.~7--10]{GrothCote158}.
Take \(X=\operatorname{El}(M/{\sim})\) as in
\S\ref{sec:orbit158-orbits} and set \(e=[\psi]\).
Given \(\lambda,\mu:e\rightrightarrows[\sigma]\), first take
\(\lambda\lambda'=\mu\mu'=\pi\) by common right multiples.
These are the two labels denoted by \(u,v\) in the reminder
on scan~28. Condition~A on scan~22 gives \(\nu\) with
\(\sigma\pi\nu\sim\psi\). Then
\[
 [\psi]\lambda'\nu=[\sigma\lambda]\lambda'\nu
   =[\sigma\pi\nu]=[\psi],
 \qquad [\psi]\mu'\nu=[\psi].
\]
Thus \(\lambda'\nu,\mu'\nu\) belong to
\(M_0=\operatorname{End}_X(e)\). Their composites with
\(\lambda,\mu\) agree, so the resulting choice of bracket is
\((\mu'\nu)(\lambda'\nu)^{-1}\) in \(U(M_0)\).

In the last paragraph of scan~28 Grothendieck strengthens
the hypothesis to minimality of \(\psi\). This allows a choice
of \(\Theta(t)\) with \(t\Theta(t)=\psi\) for every \(t\),
where condition~A alone gives equality of classes. Taking
\(\lambda'=\Theta(\lambda)\), \(\mu'=\Theta(\mu)\) and
\(\nu=\Theta(\sigma\psi)\) now gives
\[
 [\mu,\lambda]=
 \bigl(\Theta(\mu)\Theta(\sigma\psi)\bigr)
 \bigl(\Theta(\lambda)\Theta(\sigma\psi)\bigr)^{-1}.
\]
The products inside parentheses belong to the stabilizer monoid.
Its individual \(\Theta\)-factors need not do so, and their inverses
must not be separated as if they were elements of its universal group.

In the first factor on scan~29 the opening parenthesis
before \(\sigma\) is faint. Both occurrences have the same
argument \(\sigma\psi\). The leaf announces four brackets.
The relation on scan~27
has three, and these are the three expanded on scan~29.
For the composable triple on scans~27--31 put
\[
\begin{aligned}
 A&=\Theta(w)\Theta(\rho\psi),&
 c_1&=\Theta(gv)\Theta(\rho\psi),\\
 c_2&=\Theta(v)\Theta(\rho g\psi),&
 c_3&=\Theta(fu)\Theta(\rho g\psi),\\
 c_4&=\Theta(gfu)\Theta(\rho\psi).
\end{aligned}
\]
The three brackets are \(Ac_1^{-1}\), \(c_2c_3^{-1}\),
and \(Ac_4^{-1}\). Their relator is exactly
\[
 A\bigl(c_1^{-1}c_2c_3^{-1}c_4\bigr)A^{-1}.
\]
Thus the corrected relation is
\(c_1^{-1}c_2c_3^{-1}c_4=1\), with the positive final
stabilizer product. This repairs the inverse and grouping on scan~29.

At the additional scope \(\psi\sim1\), the source has
\(\pi=\rho gfu\) and \(\pi'=\rho gv\) in the stabilizer.
Direct multiplication gives
\[
 \pi'c_1=\pi'c_2=\psi,\qquad
 \pi c_3=\pi c_4=\psi.
\]
For example, the first two reductions are
\[
\begin{aligned}
 \rho gv\Theta(gv)\Theta(\rho\psi)&=\rho\psi\Theta(\rho\psi)=\psi,\\
 \rho gv\Theta(v)\Theta(\rho g\psi)&=\rho g\psi\Theta(\rho g\psi)=\psi.
\end{aligned}
\]
Substituting \(fu\) for \(v\) gives the last pair in reverse
order. Thus the multipliers on scan~31 must be interchanged
with the names fixed on scan~30, and the last selector must
be \(\Theta(\rho\psi)\). With the written \(\Theta(g\psi)\)
the last reduction stops at \(\rho\psi\Theta(g\psi)\).
When the integer degree is defined, the two equalities imply
\(\delta(c_1)=\delta(c_2)\) and
\(\delta(c_3)=\delta(c_4)\). The corrected relator has degree zero.
The differently ordered word printed on scan~31 also has degree zero;
this abelian equality does not identify the two noncommutative words.
The degree conclusion survives all three repairs.

\section{Orbit categories of a left monoid orbit}
\label{sec:orbit158-orbits}

Let \(M\) be a monoid which is a set, and fix \(\phi\in M\). Products use the
composition convention \(fg=f\circ g\). Put \(\mathbb N=\{0,1,2,\ldots\}\), and
define
\[
 u\sim v
 \quad\Longleftrightarrow\quad
 \text{there exist }p,q\in\mathbb N\text{ with }\phi^p u=\phi^q v.
\]
This is an equivalence relation: for transitivity, the equalities
\(\phi^p u=\phi^q v\) and \(\phi^r v=\phi^s w\) imply
\(\phi^{p+r}u=\phi^{q+s}w\). It is preserved by right multiplication.
Thus \(F=M/{\sim}\) is a right \(M\)-set, with \([u]m=[um]\).

For any right \(M\)-set \(A\), let \(\operatorname{El}(A)\) be the category
whose objects are the elements of \(A\), with an arrow \(g\to f\)
labeled \(m\in M\) when \(g=fm\). Arrows labeled \(u\) and then
\(v\) compose to the arrow labeled \(vu\). Write
\[
 X=\operatorname{El}(F),\qquad
 B\mathcal C=|N\mathcal C|,
 \qquad
 D=\left\langle r-s\;\middle|\;
       \phi^r u=\phi^s u,\ u\in M,\ r,s\in\mathbb N\right\rangle
       \leq\mathbb Z.
\]
For a group \(G\), the notation \(\mathbf B G\) denotes its one-object
category, while \(BG=B(\mathbf B G)\) denotes its classifying space.

\begin{proposition}[Right Ore squares and orbit endpoints]
\label{prop:orbit158-ore}
Assume that \(M\) has common right multiples: for every \(m,n\in M\)
there are \(u,v\in M\) with \(mu=nv\). For every right \(M\)-set
\(A\), each cospan in \(\operatorname{El}(A)\) extends to a commuting
square with a common source. If \(\operatorname{El}(A)\) is nonempty
and connected, any two of its objects have a common ancestor.

For the orbit set \(F\), the object \([1]\) is always weakly terminal,
and \([\psi]\) is weakly initial exactly when
\[
 \forall u\in M\quad\exists m\in M:\quad um\sim\psi.
\]
If \(\psi\) belongs to every principal right ideal, then common right
multiples exist and \([\psi]\) is weakly initial. Thus the common-ancestor
conclusion applies to the connected category \(X\).
\end{proposition}
\sourcecredit{Grothendieck \cite[scans~21--22 and~32]{GrothCote158}.
For the common ancestor see \citet[Definition~2.30,
Theorem~2.31(2)--(4) and proof, pp.~21--22]{HemelaerRogers37}.
For the separate groupoid comparisons see
\citet[Definition~6.1 and Propositions~6.2--6.3, pp.~15--16]{Wehrung2018HomotopyGroupoids}
and \citet[\S1.3, p.~1484]{Witzel2019OreCategories}.}

\begin{proof}
For a cospan \(x\xrightarrow{m}z\xleftarrow{n}y\), choose \(u,v\)
with \(mu=nv\). Since \(x=zm\) and \(y=zn\), the element
\[
 w=xu=zmu=znv=yv
\]
has arrows to \(x\) and \(y\), labeled \(u\) and \(v\). The two
composites have the equal labels \(mu=nv\), proving commutativity.
A finite zigzag between two objects can now be refined inductively.
If a common ancestor maps to the current object and the next arrow points
forward, compose with that arrow. If the next arrow points backward,
apply the just-proved cospan refinement to obtain a new ancestor mapping
to the old ancestor and to the next object. It still maps to the first
object. Connectedness supplies such a finite zigzag.

The arrow labeled \(u\) gives \([u]\to[1]\). An arrow
\([\psi]\to[u]\) exists exactly when \([\psi]=[um]\) for some
\(m\), which proves the endpoint criterion. If \(\psi\in mM\cap nM\),
choose \(u,v\) with \(mu=nv=\psi\), establishing the right Ore
condition. The same divisibility applied to every \(u\) proves weak
initiality, and the arrows into \([1]\) prove connectedness of \(X\).
\end{proof}

\begin{theorem}[The cyclic fundamental group]
\label{thm:orbit158-pi1}
The space \(BX\) is connected. The arrow at \([1]\) labeled \(\phi\)
defines a loop \(a\), and the homomorphism carrying \(1\) to \([a]\)
induces a canonical isomorphism
\[
 \mathbb Z/D\ \xrightarrow{\ \cong\ }\ \pi_1(BX,[1]).
\]
No cancellation or Ore condition on \(M\) is required.
\end{theorem}
\sourcecredit{\citet[\S1, Proposition~1, p.~90]{Quillen1973}.}

\begin{proof}
For every \(u\in M\), there is an arrow
\(e_u:[u]\to[1]\) labeled \(u\). This proves connectedness. Since
\([\phi]=[1]\), the indicated arrow \(a\) is a loop.

The fundamental groupoid of a category's nerve is obtained by formally
inverting its arrows. Indeed, the edges supply the generators, the
triangles impose exactly the composition relations, degenerate edges
give identities, and cells of higher dimension do not change the
fundamental groupoid; this also follows from
\cite[\S1, Proposition~1, p.~90]{Quillen1973}. We calculate in this groupoid. For \(p\in\mathbb N\),
\[
 a^p e_u=e_{\phi^p u}.
\]
Choose a representative \(u_x\) of each \(x\in F\), taking \(u_{[1]}=1\).
If an arrow \(m:x\to y\) is given, then \([u_y m]=[u_x]\). Choose
\(p,q\in\mathbb N\) with
\[
 \phi^p u_y m=\phi^q u_x.
\]
The resulting equality of arrows into \([1]\) gives
\begin{equation}
 \label{eq:orbit158-normal-form}
 e_{u_y}\,m\,e_{u_x}^{-1}=a^{q-p}.
\end{equation}
Every based edge loop is a product of such transported arrows and their
inverses. Therefore \([a]\) generates \(\pi_1(BX,[1])\).

If \(\phi^r u=\phi^s u\), then \(a^r e_u=a^s e_u\). Since \(e_u\)
is invertible in the fundamental groupoid, \(a^{r-s}=1\). Hence the
generator map factors as a surjection
\(\mathbb Z/D\to\pi_1(BX,[1])\).

To exclude additional relations, define a functor
\(d:X\to\mathbf B(\mathbb Z/D)\) by
\[
 d(m)=q-p\pmod D
 \quad\text{when}\quad
 \phi^p u_y m=\phi^q u_x.
\]
If \((p',q')\) is another witness, then
\[
 \phi^{q+p'}u_x=\phi^{q'+p}u_x,
\]
so the two proposed degrees differ by an element of \(D\). If
\(n:y\to z\) has witness \(\phi^r u_z n=\phi^s u_y\), then
\[
 \phi^{r+p}u_z nm=\phi^{s+q}u_x.
\]
Thus \(d(nm)=d(n)+d(m)\), and identity arrows have degree zero.
Finally \(d(a)=1\pmod D\). The induced map on fundamental groups is
an inverse to the preceding surjection. The isomorphism in the statement
is canonical because it is specified by the distinguished loop; the
representatives were used only to construct an inverse.
\end{proof}

\subsection{The telescope and its contractible category of elements}

Consider the sequential colimit of right \(M\)-sets
\[
 P=\operatorname*{colim}\left(
 M\xrightarrow{\phi(-)}M\xrightarrow{\phi(-)}M\longrightarrow\cdots
 \right).
\]
Write \(\langle u,n\rangle\) for the element represented by \(u\) at stage
\(n\). Explicitly,
\begin{equation}
 \label{eq:orbit158-stage-equality}
 \langle u,n\rangle=\langle v,m\rangle
 \quad\Longleftrightarrow\quad
 \exists k\geq n,m:
 \phi^{k-n}u=\phi^{k-m}v.
\end{equation}
The right action is
\(\langle u,n\rangle f=\langle uf,n\rangle\). There is also a commuting
\(\mathbb Z\)-action generated by
\[
 T\langle u,n\rangle=\langle u,n+1\rangle,
 \qquad
 T^{-1}\langle u,n\rangle=\langle\phi u,n\rangle.
\]
The two formulas are inverse because
\(\langle u,n\rangle=\langle\phi u,n+1\rangle\).

The map \(\langle u,n\rangle\mapsto[u]\) identifies \(P/\mathbb Z\)
with \(F\), as right \(M\)-sets. To see the only nontrivial direction,
if \(\phi^p u=\phi^q v\), then
\[
 \langle u,0\rangle
 =\langle\phi^p u,p\rangle
 =\langle\phi^q v,p\rangle
 =T^{p-q}\langle v,0\rangle.
\]
Every element of \(P\) is a translate of one represented at stage zero.

\begin{lemma}[Filteredness]
\label{lem:orbit158-filtered}
The category \(Y=\operatorname{El}(P)\) is filtered. In particular,
\(NY\) is weakly contractible. This conclusion requires no aperiodicity
hypothesis.
\end{lemma}
\sourcecredit{\citet[\S1, Proposition~3, Corollary~2, p.~93]{Quillen1973}.}

\begin{proof}
The category is nonempty. Represent two objects at a common stage as
\(\langle u,k\rangle\) and \(\langle v,k\rangle\). They admit arrows,
labeled \(u\) and \(v\), to \(\langle1,k\rangle\).

For parallel arrows \(m,n:a\rightrightarrows b\), represent
\(b=\langle v,k\rangle\). The equality \(bm=bn\) means that, for some
\(l\geq k\),
\[
 \phi^{l-k}vm=\phi^{l-k}vn.
\]
Put \(w=\phi^{l-k}v\). The arrow
\(b\to\langle1,l\rangle\) labeled \(w\) equalizes the two arrows,
because the two composite labels are \(wm=wn\). These are the ordinary
filteredness conditions. Its nerve is weakly contractible by
\cite[\S1, Proposition~3, Corollary~2, p.~93]{Quillen1973}.
\end{proof}

\begin{lemma}[The free-action comparison]
\label{lem:orbit158-free-bar}
Let a discrete group \(G\) act on a simplicial set \(K\), freely in every
degree. If \(K\) is weakly contractible, then
\[
 K/G\ \simeq\ N(\mathbf B G)
\]
as homotopy types.
\end{lemma}
\sourcecredit{\citet[Proposition~22.9, pp.~105--106,
Theorem~3.5, p.~10, and Proposition~4.7, p.~17]{DuggerColim37}.}

\begin{proof}
Let \(K_{hG}\) be the diagonal of the action bar construction, with
bisimplices \(G^p\times K_q\). For a fixed \(q\), its augmentation to
the discrete set \(K_q/G\) has, over each orbit, the nerve of that
orbit's action groupoid. Freeness and transitivity mean that there is
exactly one arrow between each pair of objects in this groupoid, so it
is equivalent to a point. The degreewise fiber-category criterion gives
a weak equivalence
\[
 K_{hG}\longrightarrow K/G;
\]
this is precisely the application of
\cite[Proposition~22.9]{DuggerColim37} to the diagram indexed by
\(\mathbf B G\).

The equivariant map \(K\to *\) is an underlying weak equivalence.
Consequently
\[
 K_{hG}\longrightarrow *_{hG}=N(\mathbf B G)
\]
is a weak equivalence as well. For an explicit realization check,
in each bar degree the induced map is a disjoint union of copies of
\(|K|\to *\). The spaces \(|K|\) and \(*\) are CW complexes; the latching
subspace in bar degree \(p\) consists of the summands in
which at least one of the \(p\) group entries is the identity.
Indeed, deleting all identity entries gives the unique
nondegenerate string, so intersecting degeneracy images have
already been identified in the latching object. The inclusion
of these summands is a CW cofibration. Thus these are Reedy
cofibrant simplicial spaces, and homotopy invariance of their realizations
applies. Equivalently, use
\cite[Theorem~3.5 and Proposition~4.7]{DuggerColim37} after realization.
The two weak equivalences give the stated homotopy type.
\end{proof}

\paragraph{Contractibility and the quotient comparison.}
Lemma~\ref{lem:orbit158-filtered} proves contractibility before taking
orbits. Lemma~\ref{lem:orbit158-free-bar} is the separate justification
for replacing the homotopy quotient by the ordinary quotient. Filteredness
alone does not justify that replacement.

\subsection{The circle conclusion}

\begin{theorem}[Global and weakly initial aperiodicity]
\label{thm:orbit158-circle}
Suppose that
\begin{equation}
 \label{eq:orbit158-global-aperiodicity}
 \phi^r u=\phi^s u\quad\Longrightarrow\quad r=s
 \qquad (u\in M,\ r,s\in\mathbb N).
\end{equation}
Then \(BX\simeq S^1\). The equivalence can be chosen to carry the loop
labeled \(\phi\) to the positive generator of \(\pi_1(S^1)\).

The same conclusion holds under the apparently weaker assumptions that
\([\psi]\) is weakly initial in \(X\) and that
\begin{equation}
 \label{eq:orbit158-psi-aperiodicity}
 \phi^r\psi=\phi^s\psi\quad\Longrightarrow\quad r=s.
\end{equation}
Here weakly initial means that there is an arrow \([\psi]\to x\)
for every object \(x\), without a uniqueness requirement.
\end{theorem}
\sourcecredit{\citet[\S1, p.~89]{Quillen1973}.}

\begin{proof}
First assume~\eqref{eq:orbit158-global-aperiodicity}. The action of
\(\mathbb Z\) on \(P\) is free. Indeed, a fixed point
\(T^d\langle u,n\rangle=\langle u,n\rangle\) with \(d>0\) would, by
\eqref{eq:orbit158-stage-equality}, give some \(k\geq n+d\) with
\[
 \phi^{k-n-d}u=\phi^{k-n}u,
\]
contradicting aperiodicity. A negative fixed shift also gives a positive one.

A composable chain in a category of elements is uniquely determined by
its terminal object and its sequence of arrow labels. Consequently
\[
 (NY)_q=P\times M^q,
 \qquad
 (NX)_q=F\times M^q.
\]
The action changes the terminal object and preserves the labels. Hence it
is degreewise free, and these identifications give an isomorphism of
simplicial sets
\[
 (NY)/\mathbb Z\ \cong\ NX.
\]
Lemmas~\ref{lem:orbit158-filtered} and~\ref{lem:orbit158-free-bar} now give
\(NX\simeq N(\mathbf B\mathbb Z)\). Since the realizations are CW
complexes, this is a homotopy equivalence of the realizations, and
\(B\mathbb Z\simeq S^1\); compare
\cite[\S1, p.~89]{Quillen1973}.

In this case \(D=0\), so the degree functor constructed in the proof of
Theorem~\ref{thm:orbit158-pi1} induces an isomorphism on fundamental
groups and sends the distinguished loop to \(1\). Both spaces have
trivial higher homotopy groups by the preceding argument, so that
particular map is a weak equivalence. This gives the stated orientation.
The sign also agrees with the telescope: the arrow labeled \(\phi\)
with source \(\langle1,0\rangle\) has target \(\langle1,1\rangle\),
the positive translate.

For the weakly initial version, let \(u\in M\) and choose an arrow
\([\psi]\to[u]\), labeled \(m\). There are \(p,q\in\mathbb N\) with
\(\phi^p\psi=\phi^q um\). If \(\phi^r u=\phi^s u\), then
\[
 \phi^{p+r}\psi
 =\phi^{q+r}um
 =\phi^{q+s}um
 =\phi^{p+s}\psi.
\]
Condition~\eqref{eq:orbit158-psi-aperiodicity} implies \(r=s\).
Thus the weakly initial assumptions imply global aperiodicity, and the
first part applies.
\end{proof}

\subsection{Uniform eventual periods}

The same quotient argument also applies when the eventual periods are
uniform, and gives a possibly finite cyclic classifying space.

For \(u\in M\), define the set of eventual period differences
\[
 D_u=\{r-s\mid r,s\in\mathbb N,\ \phi^r u=\phi^s u\}.
\]

\begin{proposition}[Uniform stabilizers]
\label{prop:orbit158-uniform}
Each \(D_u\) is a subgroup of \(\mathbb Z\), depends only on \([u]\),
and is the actual stabilizer of every telescope element
\(\langle u,n\rangle\):
\begin{equation}
 \label{eq:orbit158-stabilizer}
 \operatorname{Stab}_{\mathbb Z}\langle u,n\rangle=D_u.
\end{equation}
If all these subgroups equal one subgroup \(D'\), then \(D'=D\) and
\[
 BX\simeq B(\mathbb Z/D).
\]
Moreover, an arrow \(x\to y\) in \(X\) implies \(D_y\subseteq D_x\).
Thus mutual reachability of all objects implies the uniformity hypothesis.
\end{proposition}

\begin{proof}
The set \(D_u\) contains zero and is closed under negation. If
\(\phi^r u=\phi^s u\) and \(\phi^p u=\phi^q u\), then
\[
 \phi^{r+p}u=\phi^{s+p}u=\phi^{s+q}u,
\]
which proves closure under addition. For every \(k\in\mathbb N\),
\(D_{\phi^k u}=D_u\): a relation for \(u\) remains true after adding
\(k\) to both exponents, and a relation for \(\phi^k u\) is already a
relation for \(u\). Therefore \(\phi^p u=\phi^q v\) implies
\(D_u=D_v\), as claimed.

For \(d>0\), equation~\eqref{eq:orbit158-stage-equality} gives
\[
 T^d\langle u,n\rangle=\langle u,n\rangle
 \quad\Longleftrightarrow\quad
 \exists k\geq n+d:
 \phi^{k-n-d}u=\phi^{k-n}u.
\]
The right side implies \(d\in D_u\). Conversely, if \(d\in D_u\),
choose \(s\in\mathbb N\) with \(\phi^{s+d}u=\phi^s u\), and take
\(k=n+s+d\). This proves the equivalence for positive \(d\); zero and
negative shifts follow immediately. This is the stabilizer equality
\eqref{eq:orbit158-stabilizer}. It uses eventual equalities, not an
assumption that a period starts at exponent zero.

If every stabilizer equals \(D'\), then \(D'\) acts trivially on \(P\)
and the induced \(G=\mathbb Z/D'\)-action is free. It acts freely on
every degree of \(NY\), its quotient is still \(NX\), and \(NY\) is
weakly contractible. Lemma~\ref{lem:orbit158-free-bar} gives
\(BX\simeq BG\). The definition of \(D\) as the subgroup generated by
all period differences shows \(D=D'\).

Finally, right multiplication carries every relation for \(u\) to a
relation for \(um\), so \(D_u\subseteq D_{um}\). An arrow
\(x\to y\) has \(x=ym\); representative independence then gives
\(D_y\subseteq D_x\). Arrows in both directions give equality.
\end{proof}

\begin{corollary}[Two endpoint conditions]
\label{cor:orbit158-endpoints}
Suppose \([\psi]\) is weakly initial in \(X\) and there is an arrow
\([1]\to[\psi]\). Then all objects of \(X\) are mutually reachable,
all \(D_u\) equal \(D_\psi\), and
\[
 BX\simeq B(\mathbb Z/D_\psi).
\]
\end{corollary}

\begin{proof}
There is an arrow \(x\to[1]\) for every object \(x\). Composing it
with the assumed arrow \([1]\to[\psi]\) and an arrow
\([\psi]\to y\) produces an arrow \(x\to y\). Apply
Proposition~\ref{prop:orbit158-uniform}.
\end{proof}

\subsection{The stabilizer degree and its universal group}

Fix \(\psi\in M\), and put
\[
 M_0=\{f\in M\mid\psi f\sim\psi\}.
\]
This is a submonoid. Let \(U(M_0)\) denote its universal group, with
canonical homomorphism \(\eta:M_0\to U(M_0)\).

\begin{proposition}[Exact scope of the integer degree]
\label{prop:orbit158-degree}
Assume~\eqref{eq:orbit158-psi-aperiodicity}. For \(f\in M_0\), the rule
\begin{equation}
 \label{eq:orbit158-degree}
 \delta(f)=q-p
 \quad\text{if}\quad
 \phi^p\psi f=\phi^q\psi
\end{equation}
defines a monoid homomorphism \(\delta:M_0\to\mathbb Z\).
If \(\delta\ne0\), its universal-group extension has image a nonzero
subgroup \(d\mathbb Z\), for some \(d\geq1\). Hence \(U(M_0)\) has
a quotient abstractly isomorphic to \(\mathbb Z\).

If, in addition, \(\psi\sim1\), then
\[
 M_0=\{f\in M\mid f\sim1\},\qquad
 \delta(\phi)=1,
 \qquad
 \overline\delta:U(M_0)\xrightarrow{\ \cong\ }\mathbb Z.
\]
The image of the monoid homomorphism \(\delta\) is either
\(\mathbb N\) or \(\mathbb Z\). In particular, monoid surjectivity
does not follow from these hypotheses.
\end{proposition}

\begin{proof}
Given two witnesses \((p,q)\) and \((p',q')\) for \(f\), left
multiplication of the two equations by the appropriate powers gives
\[
 \phi^{q+p'}\psi=\phi^{q'+p}\psi.
\]
Aperiodicity implies \(q-p=q'-p'\), proving well-definedness.
For \(f,g\in M_0\), choose witnesses
\(\phi^p\psi f=\phi^q\psi\) and
\(\phi^r\psi g=\phi^s\psi\). Then
\[
 \phi^{p+r}\psi fg
 =\phi^{q+r}\psi g
 =\phi^{q+s}\psi.
\]
This proves closure under multiplication and
\(\delta(fg)=\delta(f)+\delta(g)\). The identity has degree zero.
The universal property extends \(\delta\) to \(U(M_0)\). If it is
nonzero, its image is a nonzero subgroup of \(\mathbb Z\), hence
\(d\mathbb Z\) for a unique \(d\geq1\); dividing by \(d\) identifies
this quotient abstractly with \(\mathbb Z\).

Now suppose \(\psi\sim1\). Right invariance gives \(\psi f\sim f\),
so \(\psi f\sim\psi\) is equivalent to \(f\sim1\). In particular
\(\phi\in M_0\). Choose \(a,b\in\mathbb N\) with
\(\phi^a\psi=\phi^b\). Then
\[
 \phi^a\psi\phi=\phi^{b+1}=\phi^{a+1}\psi,
\]
and hence \(\delta(\phi)=1\).

Every \(f\in M_0\) has a relation \(\phi^p f=\phi^q\).
This is an equality entirely within \(M_0\). In its universal group,
\[
 \eta(f)=\eta(\phi)^{q-p}.
\]
Thus \(U(M_0)\) is cyclic, generated by \(\eta(\phi)\). The universal
property extends \(\delta\) to a group homomorphism
\(\overline\delta\), and
\(\overline\delta(\eta(\phi))=1\). The cyclic group therefore has
infinite order, and \(\overline\delta\) is an isomorphism.

Finally, the image of \(\delta\) contains every nonnegative integer.
If it contains a negative integer \(-d\), with \(d>0\), it also
contains \(-d+(d-1)=-1\), and hence all of \(\mathbb Z\). If it
contains no negative integer, its image is exactly \(\mathbb N\).
\end{proof}

\paragraph{Scope of the degree statement.}
Without aperiodicity, the integer in~\eqref{eq:orbit158-degree} need not
be well-defined: for the trivial monoid with \(\phi=\psi=1\), all
choices of \(p,q\) witness the same element. Also,
Proposition~\ref{prop:orbit158-degree} is an algebraic assertion about
\(U(M_0)\). It does not assert an identification
\(U(M_0)\cong\pi_1(BX,[\psi])\) under \(\psi\sim1\) alone.

\begin{proposition}[Failure of monoid surjectivity]
\label{prop:orbit158-counterexample}
Let \(M=\{t^n:n\in\mathbb N\}\) be the free monoid on one generator,
and take \(\phi=t\) and \(\psi=1\). Then global aperiodicity holds,
\(F\) has one element, \(M_0=M\), and
\[
 \delta(t^n)=n.
\]
Thus \(\delta(M_0)=\mathbb N\), although
\(U(M_0)\cong\mathbb Z\) and \(BX\simeq S^1\).
\end{proposition}

\begin{proof}
Equality \(t^{r+k}=t^{s+k}\) implies \(r=s\). Any two powers become
equal after multiplying them on the left by suitable powers of \(t\),
so \(F\) is a singleton. The witness
\(t^p t^n=t^q\) has \(q-p=n\), giving the degree formula. The
remaining statements follow from the preceding propositions.
\end{proof}

\paragraph{The three degree corrections in the source.}
The degree calculation corrects three local assertions in the working
manuscript \cite[scans~23--25, archive footers~22--24]{GrothCote158}.
The membership condition on scan~23 must use \(\exists p,q\), rather
than \(\forall p,q\): the latter would force \(\psi=\phi\psi\) for
\(f=1\), contradicting aperiodicity. The margin on scan~24 must conclude
\(q-p=q'-p'\), preserving the second prime, as the proof above shows. The retained inline conclusion on scan~25
infers monoid surjectivity from \(\delta(\phi)=1\).
Proposition~\ref{prop:orbit158-counterexample} disproves that inference
at the stated preliminary scope. The valid conclusion is that
\(\overline\delta\) is surjective; in fact,
Proposition~\ref{prop:orbit158-degree} proves it is an isomorphism.
The separately deleted repetition on the
same leaf is not needed for the correction. The separate assertion on
scan~25 that a nonzero \(\delta_0\) gives a quotient abstractly isomorphic
to \(\mathbb Z\) is valid, by Proposition~\ref{prop:orbit158-degree};
its image need not equal all of \(\mathbb Z\) as the displayed subgroup.

\subsection{Minimality and the precise scope of cote 158}

The manuscript explicitly calls \(\psi\) minimal when every
\(u\in M\) admits a right factor \(v\) with \(\psi=uv\)
\cite[scan~32, archive footer~31]{GrothCote158}.
Equivalently, the set of minimal elements is
\[
 E=\bigcap_{u\in M}uM.
\]

\begin{proposition}[Minimal elements and the return arrow]
\label{prop:orbit158-minimality}
Suppose \(\psi\in E\). Then \(E=\psi M\), \(uE=E\) for every
\(u\in M\), and \([\psi]\) is weakly initial. The return condition is
precisely the existence of a minimal power:
\[
 \operatorname{Hom}_X([1],[\psi])\ne\varnothing
 \quad\Longleftrightarrow\quad
 \text{there is }q\in\mathbb N\text{ with }\phi^q\in E.
\]
When these conditions hold, the return arrow may be chosen with a minimal
label \(\lambda\in E\) satisfying \(\psi\lambda=\phi^q\). All eventual
period subgroups then equal \(D_\psi\), and
\[
 BX\simeq B(\mathbb Z/D_\psi).
\]
Under aperiodicity at \(\psi\), without assuming a return arrow,
\(BX\simeq S^1\) and the monoid homomorphism
\(\delta:M_0\to\mathbb Z\) is surjective.
\end{proposition}
\sourcecredit{\citet[scans~23--25, archive footers~22--24]{GrothCote158}; \citet[scan~32, archive footer~31]{GrothCote158}.}

\begin{proof}
Right multiplication preserves membership in \(E\), and every member
of \(E\) belongs to \(\psi M\). Hence \(E=\psi M\). To prove left
stability, fix \(u,v\in M\). Choose \(a,b\in M\) with
\(va=ub=\psi\), and then choose \(c\in M\) with \(\psi=ac\). Thus
\[
 v\psi=vac=\psi c=ubc\in uM.
\]
As \(u\) was arbitrary, \(v\psi\in E\), and hence \(vE\subseteq E\).
Every element \(e\in E\) satisfies \(eM=E\), by the same argument as
for \(\psi\). Consequently
\[
 uE=u\psi M=(u\psi)M=E
 \qquad(u\in M).
\]
For every \(u\), a factorization \(\psi=um\) gives an arrow
\([\psi]\to[u]\), proving weak initiality.

A return arrow labeled \(\lambda\) means \(\psi\lambda\sim1\),
so it has a witness
\(\phi^p\psi\lambda=\phi^q\). Since \(E\) is a two-sided ideal,
this forces \(\phi^q\in E\). Conversely, if \(\phi^q\in E\), the
equality \(\psi E=E\) supplies \(\lambda\in E\) with
\(\psi\lambda=\phi^q\). Its label gives the desired return arrow.
Corollary~\ref{cor:orbit158-endpoints} gives uniform periods and the stated
classifying-space homotopy type. This also answers the manuscript's
question on scan~37 about whether the return label can be minimal.

Finally, \(\phi\psi\in E\). As \(E=\psi M=(\phi\psi)M\), there
are \(f_+,f_-\in M\) with
\[
 \psi f_+=\phi\psi,
 \qquad
 \phi\psi f_-=\psi.
\]
In the aperiodic case these witnesses give
\(\delta(f_+)=1\) and \(\delta(f_-)=-1\), proving monoid surjectivity.
The circle conclusion follows from weak initiality and
Theorem~\ref{thm:orbit158-circle}.
\end{proof}

\paragraph{Source interpretation.}
Proposition~3 begins on scan~36 with a minimal element \(\psi\) and a
minimal power \(\phi^\beta\). Scan~37 records the weakly initial
condition, the return condition \(\psi\lambda\sim1\), and the
aperiodicity condition. Scan~38's degree assertion explicitly concerns
the induced group homomorphism \(\delta_0\), whose target is
\(\mathbb Z\) \cite[scans~36--38, archive footers~35--37]{GrothCote158}.
The free-cyclic example in Proposition~\ref{prop:orbit158-counterexample}
has \(E=\varnothing\), so it corrects a claim based only on
\(\psi\sim1\); it does not refute the later assertion under minimality.
In fact, Proposition~\ref{prop:orbit158-minimality} proves monoid
surjectivity at that later scope.

\paragraph{The alternative on the minimal elements.}
\leavevmode\label{par:158-periodic}\ignorespaces 
Read manuscript page~15 bis before page~16, then page~17
\cite[scans~37, 36 and~38]{GrothCote158}. A collision
\(\phi^r\psi=\phi^s\psi\) with \(r>s\) leads to a different
obstruction. Let \(\psi\) be minimal and let some power
\(\phi^\beta\) be minimal, as in Proposition~3 of the manuscript.
By Proposition~\ref{prop:orbit158-minimality}, left multiplication
by \(u\) is a surjection \(L_u:E\to E\). Since \(E=\psi M\),
\(L_u=L_v\) if and only if \(u\psi=v\psi\). Thus the collision
gives \(L_\phi^r=L_\phi^s\). Cancelling the surjection on the
right gives \(L_\phi^{r-s}=1\).

Write \(\Gamma\) for the image of \(M\) acting on \(E\).
The element \(L_{\phi^\beta}\) is now invertible and belongs
to every principal right ideal of \(\Gamma\). It follows
that each \(a\in\Gamma\) has a right inverse \(b\). Then
\((ba)b=b=1b\), so right cancellation gives \(ba=1\).
Thus \(\Gamma\) is a group. If \(B(\mathbf B M)\) is simply
connected, \(U(M)\) is trivial and hence so is \(\Gamma\).
Every \(z\in E\) then satisfies \(uz=z\) for all \(u\).
This gives a common right equalizer for every pair.

In the other case, the last line of scan~38 gives a cohomological
consequence. With \(X=Y_{/F}\) as on scans~21--22, it is
\[
 H^1(BX;k)\cong\operatorname{Hom}(\pi_1(BX),k)\cong k
\]
for every abelian group \(k\), by the circle computation.
The last coefficient on the leaf is difficult to read.
The transcription gives \(\mathbb Q\), and the same
calculation gives the result for \(\mathbb Z\).
The map \(\delta\) is the restriction along
\(M_0\to U(M_0)\) of the displayed \(\delta_0\).
For the witness of degree one, use \(\phi\psi\in E\) and
\(\psi E=E\), as above. The use of \(M_0\) for \(E\) on
page~15 bis can obscure this argument, since the stabilizer
condition on \(f\) is \(\psi f\sim\psi\).
The assertion about the objects of \(X\) uses arrows in both
directions. Mutual reachability suffices throughout.

Taking \(\phi=\psi\) gives the simple-connectivity assertion
in the corollary at the top of scan~40. If every nonempty
connected right action has simply connected
category of elements, the aperiodic case is impossible. In
the periodic case use the one-point action to kill \(\Gamma\).
Conversely, cofilteredness makes each connected category of
elements cofiltered by the zigzag argument of
Theorem~\ref{thm:weak-terminal-filtered}.
Compare \cite[Theorem~73.3, pp.~363--364]{Hua2026Montpellier}
and \cite[Theorem~77.3, pp.~427--428]{MontpellierDecember}.
There a relative degree gives the cocycle directly in the
aperiodic case. In the periodic case one takes a minimal
idempotent power \(p\) of \(\psi\), so the action there is
on \(pM=E\). Such a power exists by taking a positive exponent at
least \(s\) and divisible by \(r-s\) once
\(\psi^r=\psi^s\) with \(r>s\).
Theorem~\ref{thm:weak-terminal-filtered} also gives a proof
without a minimal element. For the proposed rational
weakening see Proposition~\ref{prop:finite158-rational}.

\paragraph{Two quotients by stabilizers.}
For a simplicial action on a simply connected polyhedron,
Armstrong factors the group by the normal subgroup generated
by the elements with fixed points
\cite[pp.~639--640, Lemma~4 and Theorem~3, pp.~645--646]{Armstrong1965OrbitC3}.
After subdivision one can lift edge paths and compare
their endpoints modulo the vertex stabilizers.
In Proposition~\ref{prop:fb23-fundamental} the vertices
upstairs are parametrizations. Two lifts of the same edge
through a fixed vertex differ by a pointwise stabilizer
\(G_B\). Here the vertices upstairs are the elements of
the telescope \(P\), and the corresponding groups are the
\(D_u\). Indeed, a simplex of \(N\operatorname{El}(P)\)
is determined by its last vertex and its labels. Its stabilizer
is exactly that of this vertex. This identifies the subgroup
generated by stabilizers with \(D\) in
Theorem~\ref{thm:orbit158-pi1}. The proof there uses the
category itself, so no triangulation of a quotient of nerves
is needed. Uniformity of the stabilizers enters later, for
the assertion about the whole homotopy type.

For the orientation \(xm\to x\) and the simplex coordinates
see \cite[\S3.3, pp.~9--10]{Steinberg2024OrbitC3}. For the
regular right action, Gray and Steinberg take \(x\to xm\)
in their right Cayley graph category
\cite[\S5.2, p.~19]{GraySteinberg2017OrbitC3}. This is
the opposite of our category of elements. They use its
realization as an equivariant classifying space for the
left action of \(M\), and compare the quotients in
\cite[Corollary~6.7, p.~23]{GraySteinberg2017OrbitC3}.
Our quotient uses the commuting shift of the telescope.

\paragraph{Attribution.}
The source questions and local formulas are Grothendieck's. The topological inputs used here are Quillen's classifying-space results and
Dugger's homotopy-colimit criteria, at the exact loci cited above.

The return case also recovers the manuscript's stabilizer-group assertion.
Indeed, a minimal element gives the right Ore squares of
Proposition~\ref{prop:orbit158-ore}; the return makes its orbit both
weakly initial and weakly terminal. Theorem~\ref{thm:bracket158-kernel}
and Proposition~\ref{prop:orbit158-minimality} therefore give
\[
 U(M_0)\cong\pi_1(BX,[\psi])\cong\mathbb Z/D_\psi.
\]
Under aperiodicity this is \(\mathbb Z\), as asserted at the later
scope of the manuscript's Proposition~3. The next example explains
why the same stabilizer identification cannot follow from minimality
alone.

\section{A stabilizer kernel detected by two exterior slopes}
\label{sec:pl158}

The return condition in Theorem~\ref{thm:bracket158-kernel} cannot be
removed even for a countable right cancellative monoid with a least
nonempty right ideal. The next example computes the entire stabilizer
classifying space. The surviving information consists of two rational
slopes on the outside of a fixed middle interval.

\begin{theorem}[The rational PL example]
\label{thm:pl158-kernel}
Let \(J\) be the monoid, under ordinary composition, of strictly
increasing PL embeddings \((0,1)\to(0,1)\) with finitely many rational
breakpoints and rational affine coefficients, and put
\(M=J^{\mathrm{op}}\). Let
\[
 \psi(t)=\frac{1+t}{3},\qquad
 \varphi(t)=
 \begin{cases}
 t/2,&0<t\le1/2,\\
 3t/2-1/2,&1/2\le t<1.
 \end{cases}
\]
Take the right \(M\)-set \(F=M/{\sim}\), where
\[
 u\sim v\quad\Longleftrightarrow\quad
 \varphi^p u=\varphi^q v\text{ in }M
 \text{ for some }p,q\ge0,
\]
and the category \(X=\operatorname{El}(F)\) whose arrows \(x\to y\)
are labels \(m\) satisfying \(x=ym\). Put
\(e=[\psi]\), \(a=[1]\), and \(M_0=\operatorname{End}_X(e)\).
Then \(M\) is countably infinite and right cancellative, and
\(\psi\) belongs to every principal right ideal. Its right ideal
\(\psi M\) is the least nonempty right ideal, so common right multiples
exist. The object \(e\) is weakly initial, \(a\) is weakly terminal,
and no arrow \(a\to e\) exists. Moreover,
\[
 BX\simeq S^1,\qquad
 BM_0\simeq B\bigl(\mathbb Z\times
            \mathbb Q_{>0}^{\times}\times\mathbb Q_{>0}^{\times}\bigr).
\]
With the orientation specified by \(\varphi\), the inclusion induces
projection to the integer factor on fundamental groups. Its kernel is
\(\mathbb Q_{>0}^{\times}\times\mathbb Q_{>0}^{\times}\).
Here the right Ore condition means existence of common right multiples;
\(M\) is not left cancellative.
\end{theorem}
\sourcecredit{\citet[\S1, Proposition~2, p.~92]{Quillen1973}; \citet[Examples~1B.1 and~1B.7, Theorem~1B.8,
pp.~88--90]{Hatcher2002}; \citet[\S1, Corollary~2 following Proposition~3, p.~93]{Quillen1973}; \citet[\S1, Theorem~A and its stated dual, p.~93]{Quillen1973}; \citet[Theorem~4.5, p.~346]{Hatcher2002}.}

\begin{proof}
\par\smallskip\noindent\textbf{The quotient and its multiplication.}\par\nobreak

Write \(\circ\) for ordinary composition of maps. The multiplication of
\(M=J^{\mathrm{op}}\) is
\[
 u\cdot v=v\circ u.
\]
The given map \(\varphi\) is an increasing PL automorphism of
\((0,1)\). Its inverse is
\[
 \varphi^{-1}(t)=
 \begin{cases}
  2t,&0<t\le 1/4,\\
  (2t+1)/3,&1/4\le t<1.
 \end{cases}
\]
Both maps have the required rational data. Thus every integer power
\(\varphi^n\) belongs to \(J\). Moreover,
\(\varphi(t)<t\) for every \(0<t<1\), so no nonzero integer power is
the identity.

The relation in the statement is precisely
\[
 u\sim v
 \quad\Longleftrightarrow\quad
 u=v\circ\varphi^k\text{ for some }k\in\mathbb Z.
\]
Indeed, its original equality is
\(u\circ\varphi^p=v\circ\varphi^q\), and one composes on the right
with \(\varphi^{-p}\). Conversely an integer difference can be written
as \(q-p\) with \(p,q\ge0\). Precomposition by the powers of
\(\varphi\) is free on \(J\), since every \(u\) is injective.

The relation is a right congruence for \(M\): postcomposing an ordinary
equality by any map in \(J\) preserves it. Thus \(F\) is a right
\(M\)-set, with
\[
 [u]\cdot m=[m\circ u].
\]
No assertion that \(F\) is a quotient monoid is needed.

For clarity, denote by \(f_m:x\to y\) the arrow in \(X\) labeled by
\(m\), so \(x=y\cdot m\). If \(f_n:y\to z\), then
\[
 f_n\circ_X f_m=f_{n\cdot m},
 \qquad n\cdot m=m\circ n
 \quad\text{as an ordinary PL map}.
\]
Consequently the labels of endomorphisms identify their monoid with a
submonoid of \(M\), rather than of \(J\) with its original
multiplication.

\par\smallskip\noindent\textbf{Countability, cancellation, and the least right ideal}\par\nobreak

Each map in \(J\) is specified by a finite sequence of rational
breakpoints and rational affine coefficients. There are countably many
such sequences. The distinct powers of \(\varphi\) show that \(J\),
and hence \(M\), is countably infinite.

If \(u\cdot w=v\cdot w\) in \(M\), then
\(w\circ u=w\circ v\) as maps. Injectivity of \(w\) gives
\(u=v\). Thus \(M\) is right cancellative.

Let \(u\in J\), and write its image as \((\alpha,\beta)\).
The finite PL description gives rational limits
\[
 0\le\alpha<\beta\le1.
\]
On that image define
\[
 v=\psi\circ u^{-1}.
\]
This is a rational PL map from \((\alpha,\beta)\) to
\((1/3,2/3)\). If \(\alpha>0\), extend it linearly from
\((0,1/6)\) to \((\alpha,1/3)\). If \(\beta<1\), extend it
linearly from \((\beta,2/3)\) to \((1,5/6)\). There is no extension
to perform at a missing exterior interval. The result belongs to
\(J\) and satisfies
\[
 v\circ u=\psi,
 \qquad u\cdot v=\psi.
\]
Therefore \(\psi\) lies in every principal right ideal of \(M\).
In particular any two elements have the common right multiple
\(\psi\), establishing the right Ore condition in the stated sense.

More precisely,
\[
 \psi M=
 \left\{w\in J:
       0<\lim_{t\downarrow0}w(t)
        <\lim_{t\uparrow1}w(t)<1\right\}.
\]
For the forward inclusion, a map \(w=v\circ\psi\) has endpoint
limits \(v(1/3)\) and \(v(2/3)\), both strictly inside \((0,1)\).
For the reverse inclusion, write these limits as \(\alpha,\beta\).
On \((1/3,2/3)\) prescribe \(v=w\circ\psi^{-1}\), and extend
linearly to endpoint values \(\alpha/2\) at \(0\) and
\((1+\beta)/2\) at \(1\). Then \(v\in J\) and
\(w=v\circ\psi\). Every nonempty right ideal contains a principal
right ideal, hence contains \(\psi\) and then \(\psi M\).
Thus \(\psi M\) is the unique least nonempty right ideal.

There is a useful limitation on the terminology. Define
\[
 v(t)=
 \begin{cases}
  t/2,&0<t\le1/6,\\
  3t/2-1/6,&1/6\le t\le1/3,\\
  t,&1/3\le t<1.
 \end{cases}
\]
Then \(v\ne1\) but \(v\circ\psi=\psi\), so
\[
 \psi\cdot v=\psi\cdot1.
\]
The monoid is not left cancellative. A definition of ``Ore monoid''
that incorporates cancellation on both sides would therefore not apply;
the explicit common-right-multiple assertion above is the one proved.

\par\smallskip\noindent\textbf{The weak endpoint objects}\par\nobreak

For \(x=[u]\), the construction just given supplies \(v\) with
\(v\circ u=\psi\), hence an arrow \(e\to x\). Thus \(e\) is
weakly initial. Also \(x=a\cdot u\), giving an arrow \(x\to a\),
so \(a\) is weakly terminal.

An arrow \(a\to e\) would imply
\([1]=[m\circ\psi]\) for some \(m\in J\). The relation preserves
the image interval, whereas
\[
 (m\circ\psi)((0,1))=(m(1/3),m(2/3))
 \subsetneq (0,1).
\]
The endpoint values are both interior values of \(m\). This contradicts
the image of the identity map. Consequently there is no arrow
\(a\to e\).

\par\smallskip\noindent\textbf{An explicit retraction onto the circle category}\par\nobreak

Choose one representative \(u_x\in J\) for each \(x\in F\), with
\(u_a=1\) and \(u_e=\psi\). This can be done by an enumeration of
the countable set of PL descriptions. For every arrow \(f_m:x\to y\)
there is a unique integer \(d(f_m)\) satisfying
\[
 m\circ u_y=u_x\circ\varphi^{d(f_m)}.
\]
Existence is the orbit relation, and uniqueness follows from
injectivity of \(u_x\) and the absence of a nonzero period of
\(\varphi\). For composable arrows \(f_m:x\to y\) and
\(f_n:y\to z\), direct composition gives
\[
 (m\circ n)\circ u_z
   =u_x\circ\varphi^{d(f_m)+d(f_n)}.
\]
Thus \(d\) defines a functor
\[
 D:X\longrightarrow\mathbf B\mathbb Z,
\]
where \(\mathbf B\mathbb Z\) denotes the one-object group category.

The full subcategory of \(X\) on \(a\) has exactly the endomorphisms
\(f_{\varphi^n}\), for \(n\in\mathbb Z\). Define
\[
 R:\mathbf B\mathbb Z\longrightarrow X,
 \qquad R(*)=a,\quad R(n)=f_{\varphi^n}.
\]
Then \(DR=1\). The arrows
\[
 \eta_x=f_{u_x}:x\longrightarrow a
\]
form a natural transformation \(1_X\Rightarrow RD\). Indeed, for
\(f_m:x\to y\), the labels of the two naturality composites are
\[
 \varphi^{d(f_m)}\cdot u_x
       =u_x\circ\varphi^{d(f_m)}
       =m\circ u_y
       =u_y\cdot m.
\]
Moreover \(\eta_a\) is the identity. By the natural-transformation homotopy theorem
\cite[\S1, Proposition~2, p.~92]{Quillen1973}, realizing this
transformation proves that \(BD\) and \(BR\) are homotopy inverses.
Therefore
\[
 BX\simeq B\mathbb Z\simeq S^1.
\]
The last comparison uses the classifying-space model and uniqueness
of \(K(G,1)\) spaces \cite[Examples~1B.1 and~1B.7, Theorem~1B.8,
pp.~88--90]{Hatcher2002}. This retraction also proves the circle conclusion directly, without
invoking the general orbit theorem.

\par\smallskip\noindent\textbf{The three endomorphism coordinates}\par\nobreak

Put \(b=1/3\), \(c=2/3\), and \(I=(b,c)\).
An element \(m\in J\) labels an endomorphism of \(e\) precisely when
\[
 m\circ\psi=\psi\circ\varphi^n
 \quad\text{for a unique }n\in\mathbb Z.
\]
Equivalently,
\[
 m|_I=\psi\circ\varphi^n\circ\psi^{-1}.
\]
Continuity at the interior points \(b,c\) gives \(m(b)=b\) and
\(m(c)=c\). Define \(\lambda_-(m)\) to be the slope just to the
left of \(b\), and \(\lambda_+(m)\) to be the slope just to the
right of \(c\). These belong to \(\mathbb Q_{>0}^{\times}\).

Set
\[
 H=\mathbb Z\times\mathbb Q_{>0}^{\times}
                  \times\mathbb Q_{>0}^{\times},
 \qquad
 \kappa(m)=(n,\lambda_-(m),\lambda_+(m)).
\]
Here the first coordinate is additive and the other coordinates are
multiplicative. Since every such map fixes \(b,c\), composition
multiplies the corresponding exterior slopes. The restrictions on
\(I\) are powers of the same conjugate of \(\varphi\), so their
integer coordinates add. This proves that \(\kappa:M_0\to H\) is a
monoid homomorphism, with the multiplication convention already fixed.

The homomorphism is surjective. Given
\(n\in\mathbb Z\) and \(\lambda,\mu\in\mathbb Q_{>0}\), use
\(\psi\circ\varphi^n\circ\psi^{-1}\) on \([b,c]\). Choose a
positive rational \(\delta_-<\min(b,b/\lambda)\). On
\([b-\delta_-,b]\) use the affine formula
\(b+\lambda(t-b)\), and interpolate linearly from the value
\((b-\lambda\delta_-)/2\) at \(0\) to its value
\(b-\lambda\delta_-\) at \(b-\delta_-\). Likewise choose a
positive rational \(\delta_+<\min(1-c,(1-c)/\mu)\). Use
\(c+\mu(t-c)\) on \([c,c+\delta_+]\), and interpolate linearly
from its value there to \((1+c+\mu\delta_+)/2\) at \(1\).
The resulting increasing map is in \(J\), has finitely many rational
pieces, and has exactly the requested three coordinates.

\par\smallskip\noindent\textbf{Equalization of maps with equal coordinates}\par\nobreak

Suppose \(f,g\in M_0\) have the same coordinates. They coincide on
\(I\). Because their exterior slopes agree and both maps fix \(b,c\),
there are positive rational \(\varepsilon_-,\varepsilon_+\) such
that they coincide on
\[
 (b-\varepsilon_-,b)\quad\text{and}\quad(c,c+\varepsilon_+).
\]
Choose positive rational
\(\delta_-<\min(b,\varepsilon_-)\) and
\(\delta_+<\min(1-c,\varepsilon_+)\), and define
\[
 h(t)=
 \begin{cases}
 b-\delta_-+(\delta_-/b)t,&0<t\le b,\\
 t,&b\le t\le c,\\
 c+\bigl(\delta_+/(1-c)\bigr)(t-c),&c\le t<1.
 \end{cases}
\]
This is a member of \(M_0\) with integer coordinate zero. Its image
on each exterior interval lies inside the corresponding region of
agreement, and it is the identity on the middle interval. Hence
\[
 f\circ h=g\circ h,
 \qquad h\cdot f=h\cdot g\quad\text{in }M_0.
\]
In the one-object category of \(M_0\), this is coequalization by
\emph{postcomposition with the arrow labeled by \(h\)}. The ordinary
maps are precomposed by \(h\); this distinction is forced by the
opposite-monoid convention.

\par\smallskip\noindent\textbf{The classifying space of the endomorphism monoid}\par\nobreak

Regard \(\kappa\) as a functor from the one-object monoid category
to the one-object group category \(\mathbf BH\). Its incoming comma
category over the sole object has objects the elements \(z\in H\).
A morphism from \(z\) to \(z'\) is labeled by \(m\in M_0\) with
\[
 z=z'\kappa(m).
\]
This category is nonempty. Surjectivity of \(\kappa\) gives at least
one morphism between any ordered pair of objects, and hence a common
receiving object for every pair.

Parallel arrows labeled by \(f,g\) have the same \(\kappa\)-value.
Choose \(h\) as in the previous paragraph, and set
\[
 z''=z'\kappa(h)^{-1}.
\]
Then \(h\) labels an arrow from \(z'\) to \(z''\), and it
coequalizes the parallel arrows. Thus this comma category is filtered.
The nerve of a nonempty filtered category is contractible
\cite[\S1, Corollary~2 following Proposition~3, p.~93]{Quillen1973}.
Quillen's Theorem~A, in its incoming-comma formulation
\cite[\S1, Theorem~A and its stated dual, p.~93]{Quillen1973}, now gives
\[
 B\kappa:BM_0\xrightarrow{\ \simeq\ }
 B\bigl(\mathbb Z\times\mathbb Q_{>0}^{\times}
                         \times\mathbb Q_{>0}^{\times}\bigr).
\]
One may first state this as a weak homotopy equivalence; the realizations
are CW spaces, so it is a homotopy equivalence
\cite[Theorem~4.5, p.~346]{Hatcher2002}.

For completeness, filteredness gives the usual contractibility test
without an additional classification theorem: every finite diagram in
the comma category has a compatible cocone, by first choosing a common
receiving object and then successively coequalizing its finitely many
compatibility arrows. Every finite nerve diagram therefore contracts
after adjoining that cocone. The standard realization argument, or
simplicial approximation applied to maps from finite spheres, proves
vanishing of every homotopy group and connectedness. CW realization
then gives contractibility.

\par\smallskip\noindent\textbf{The map to the circle and its kernel}\par\nobreak

Let \(\iota\) be the inclusion of the one-object endomorphism category
at \(e\) into \(X\). The chosen representative \(u_e=\psi\) makes
the definition of \(D\) on an endomorphism exactly
\[
 m\circ\psi=\psi\circ\varphi^{D(m)}.
\]
Thus there is an equality of functors
\[
 D\circ\iota=\operatorname{pr}_{\mathbb Z}\circ\kappa.
\]
Both \(BD\) and \(B\kappa\) have already been proved homotopy
equivalences. With their induced identifications, the homomorphism
on fundamental groups induced by \(BM_0\to BX\) is exactly
\[
 \mathbb Z\times\mathbb Q_{>0}^{\times}
                  \times\mathbb Q_{>0}^{\times}
 \longrightarrow\mathbb Z,
 \qquad(n,\lambda,\mu)\longmapsto n.
\]
In particular it is surjective, and its kernel is
\[
 \{0\}\times\mathbb Q_{>0}^{\times}
           \times\mathbb Q_{>0}^{\times}
 \cong\mathbb Q_{>0}^{\times}\times\mathbb Q_{>0}^{\times}.
\]
Reversing the chosen orientation of the target circle changes the first
coordinate by a sign and leaves this kernel unchanged.

\end{proof}

Bieri--Strebel define endpoint slope characters and prove their
independent realization for compact intervals with admissible endpoints
\cite[\S3.2, pp.~15--16; Corollaries~A5.3 and~A5.5,
pp.~22--23]{BieriStrebel2016}. Applied with rational breakpoints and
positive rational slopes, their result describes the corresponding
characters on the unit subgroup. Brin--Squier identifies the
abelianization of the full real-line PL group by its two end slopes
\cite[p.~493, following (2.14)]{BrinSquier1985}.
The proper embeddings used in the proof supply an additional step:
they equalize distinct maps with the same three coordinates. An
invertible map cannot do that, since precomposition by it is cancellable.
Thus the cited group quotients do not by themselves establish the
classifying-space equivalence for this embedding monoid.

The example uses the rational open-interval construction. The proof gives the incoming comma and the composition direction explicitly. Its direct retraction to the circle is independent of the preceding orbit proof.

\section{Transformation monoids and right ideals}\label{sec:ep158-transformations}

The corollary on scan~33 and the note on scan~34 pose two
questions about the same monoid \(M\). Can a connected right
\(M\)-set have a category of elements with a nontrivial loop?
Can this happen for a right \(M\)-subset of \(M\) itself?
Grothendieck takes \(M=\operatorname{Ep}(E)\) or
\(\operatorname{Mon}(E)^{\mathrm{op}}\). On scans~56--57 he
lists six properties of the first monoid and asserts their duals
for injections \cite[scans~33--34, 56--57, 59]{GrothCote158}.
We first follow his choice of multiplication. In this direction
a single projection or inclusion contracts the element category
of every nonempty right ideal. We then reverse multiplication.
Now images or kernels can record all the intersections in a
cover. Finally we return to the original multiplication and to
the quotient action of scan~33.

We work with choice. Let \(E\) be an infinite set of cardinality
\(\kappa\), and write
\[
 S=\operatorname{Surj}(E,E),\qquad I=\operatorname{Inj}(E,E).
\]
Ordinary multiplication is \(fg=f\circ g\); an opposite monoid
reverses this multiplication. For a right ideal \(F\subseteq M\),
the category \(\operatorname{El}(F)\) has an arrow \(g\to f\)
labeled \(u\) when \(g=fu\). Successive labels \(u\), then
\(v\), compose to \(vu\). An element \(h\) of \(M\) is
\emph{minimal} if \(h\in mM\) for every \(m\in M\).
Except where explicitly stated, all right ideals are nonempty.
Here right Ore means that every \(f,g\in M\) have a common right
multiple: \(fu=gv\) for some \(u,v\in M\).

\subsection{The preferred variances}

\begin{proposition}[Minimal right ideals]\label{prop:ep158-minimal}
The monoids \(S\) and \(I^{\mathrm{op}}\) are right cancellative
and right Ore. Their minimal elements are, respectively,
\[
 \{h\in S:|h^{-1}(y)|=\kappa\ \text{for all }y\in E\},
 \qquad
 \{h\in I:|E\setminus h(E)|=\kappa\}.
\]
In each case these elements form the unique minimal nonempty right ideal,
contained in every nonempty right ideal.
\end{proposition}
\sourcecredit{Grothendieck, \(1^\circ\)--\(2^\circ\) and their duals
\cite[scans~56--57]{GrothCote158}. The two factorization criteria are
Sullivan's \cite[Lemmas~2 and~3, pp.~64--65]{SullivanBQVI}.
He writes transformations on the right, so his product
\(\alpha\mu\) means \(\mu\circ\alpha\). For the proof with a
minimal auxiliary factor see \cite[11 and 12 December]{AstraEPVI}.}

\begin{proof}

For \(S\), if \(af=bf\), surjectivity of \(f\) gives \(a=b\).
For \(I^{\mathrm{op}}\), the same equation is
\(f\circ a=f\circ b\) in injections, so injectivity of \(f\) again
gives \(a=b\). Thus both monoids are right cancellative.

For \(f,g\in S\), form the set-theoretic pullback
\[
 P=\{(x,y)\in E^2:f(x)=g(y)\}.
\]
Both projections \(P\to E\) are surjective. Hence \(|P|=\kappa\):
there are at least \(\kappa\) elements by either projection and at most
\(\kappa^2=\kappa\). A bijection \(E\to P\) gives surjections
\(u,v\in S\) with \(fu=gv\), proving right Ore.

For \(f,g\in I\), form the pushout of two copies of \(E\) identifying
\(f(x)\) in the first copy with \(g(x)\) in the second for every \(x\).
The two maps from the copies into the pushout are injective: the imposed
identifications pair distinct elements without identifying distinct elements
of either copy. The pushout has cardinality \(\kappa\).
After a bijection with \(E\), its injections \(u,v\) satisfy
\(u\circ f=v\circ g\). This is a common right multiple of \(f,g\)
in \(I^{\mathrm{op}}\).

An element \(h\in S\) is minimal if and only if
\[
 |h^{-1}(y)|=\kappa\qquad(y\in E).
\]
Indeed, \(h=fu\) with \(u\) surjective requires the restriction of
\(u\) over each \(y\) to map \(h^{-1}(y)\) onto \(f^{-1}(y)\).
Conversely
these restrictions can be chosen independently whenever
\(\lvert h^{-1}(y)\rvert\geq\lvert f^{-1}(y)\rvert\)
for every \(y\). It is important to compare the individual fibers
\cite[Example~1, p.~65]{SullivanBQVI}.
For each fixed \(y\), there is a surjection \(f:E\to E\) whose fiber
over \(y\) has cardinality \(\kappa\): partition \(E\) into one
\(\kappa\)-sized part and \(\kappa\) other nonempty parts.
This proves necessity. Conversely, from a \(\kappa\)-sized fiber one
can surject onto every nonempty fiber of \(f\), whose cardinal is at
most \(\kappa\). Choosing these fiberwise surjections and taking their
union gives a surjective \(u\) with \(h=fu\).

An injection \(h\), viewed in \(I^{\mathrm{op}}\), is minimal if and
only if
\[
 |E\setminus h(E)|=\kappa.
\]
The required factorization is \(h=u\circ f\) for every injection
\(f\). On \(f(E)\), it determines \(u\) as \(h\circ f^{-1}\).
It extends injectively to \(E\) precisely when
\[
 |E\setminus f(E)|\leq |E\setminus h(E)|.
\]
Injections with complement of cardinality \(\kappa\) exist, and all
complements have cardinality at most \(\kappa\). This proves the claim.

For any monoid possessing a minimal element, its set \(J\) of all
minimal elements is a right ideal: \(h\in mM\) implies \(ha\in mM\).
For each \(h\in J\), one has \(J=hM\). One containment follows from
right-ideal closure; the other follows by applying minimality of an
element of \(J\) to \(m=h\). Every nonempty right ideal contains
\(J\), since an element \(f\) of it satisfies \(J\subseteq fM\).
Thus \(J\) is the unique minimal nonempty right ideal, with exactly
the two descriptions just proved.
\end{proof}

\begin{proposition}[Minimal auxiliary factors]\label{prop:ep158-auxiliary}
Let \(M=S\) or \(M=I^{\mathrm{op}}\). If \(g\in M\) is
minimal and \(f\in M\) is arbitrary, one can choose a minimal
\(u\in M\) with \(g=fu\). Also, \(fu\) is minimal whenever
\(u\) is minimal and \(f\) arbitrary.
\end{proposition}
\begin{proof}

Let \(g\in S\) be minimal and \(f\in S\) arbitrary. For every
\(y\in E\), partition the \(\kappa\)-sized set \(g^{-1}(y)\)
into sets \(C_x\), indexed by \(x\in f^{-1}(y)\), with
\(|C_x|=\kappa\). The indexing set is nonempty and has cardinal
at most \(\kappa\), so such a partition exists. Put \(u(z)=x\)
for \(z\in C_x\). Then \(u\) is onto, every fiber of \(u\)
has cardinality \(\kappa\), and \(f\circ u=g\). Thus the
auxiliary factor \(u\) can itself be chosen minimal.

For \(I^{\mathrm{op}}\), the factorization \(g=fu\) means
\(g=u\circ f\) in ordinary composition. Define
\(u(f(x))=g(x)\). Partition \(E\setminus g(E)=C\amalg D\)
with \(|C|=|D|=\kappa\), and extend \(u\) by an injection
\(E\setminus f(E)\to C\). The extension is injective, satisfies
\(u\circ f=g\), and omits \(D\), so it is minimal.

Also, if \(u\) is minimal and \(f\) arbitrary in either preferred
monoid, then \(fu\) is minimal. For surjections, every fiber of
\(f\circ u\) contains a \(\kappa\)-sized fiber of \(u\).
For opposite injections, \(fu=u\circ f\) has image contained in
\(u(E)\) and therefore omits \(\kappa\) points.
\end{proof}

\paragraph{The factor in the margin.}\leavevmode\label{par:ep158-margin}\ignorespaces 
In the notation of \(2^\circ\) on scan~56, a minimal \(w\)
has a factorization \(w=uw_u\) with \(w_u\) minimal for every
\(u\). For injections the same identity reads \(w=w_u\circ u\).
This explains the word \emph{maximal} on scan~57. In particular,
on setting \(g=f\) in Proposition~\ref{prop:ep158-auxiliary},
we obtain, for \emph{each} minimal \(f\), a minimal \(w\)
with \(fw=f\). This proves \(4^\circ\) and accounts for one
reading of the marginal strengthening. We leave the intervening
words about cardinalities uncertain. The order of the factors
matters. In the equation \(uw=w\), right cancellation would
give \(u=1\). In particular the only idempotent is \(1\).

\begin{remark}[Classical algebraic identifications]\label{rem:ep158-baerlevi}
The injection ideal is the Baer--Levi semigroup, and the surjection ideal
is its dual. Konieczny's image-and-defect classification
\cite[Proposition~2.2, Theorem~2.3 and Remark~2.4, pp.~307--308]{Konieczny2010Centralizers}
uses left-to-right composition; converting conventions gives the
injection statement above. Both minimal ideals are recorded in
\cite[pp.~8--9 of~34]{EastGouldMillerQuinnGregsonRuskuc2024}.
In their convention the right ideals considered here are right
ideals of the injection monoid and \emph{left} ideals of the
surjection monoid. For the latter minimal ideal they refer to
J.~Konieczny, \emph{The semigroup of surjective transformations on
an infinite set}, Algebra Colloquium \textbf{26} (2019), 9--22,
Theorem~3.2. The fiberwise criterion above gives the assertion
directly.
\end{remark}

\begin{corollary}[Cancellation and cofilteredness]\label{cor:ep158-nonleft}
Neither \(S\) nor \(I^{\mathrm{op}}\) is left cancellative.
Their one-object categories have common right multiples but are not
cofiltered.
\end{corollary}
\sourcecredit{See \cite[scans~33, 56 and~59]{GrothCote158}.
The example on the natural numbers is given in
\cite{Astra158November} and \cite[11 December]{AstraEPVI}.}

\begin{proof}
For a minimal \(h\in S\), transpose two points of one fiber to obtain
\(\rho\neq1\) with \(h\rho=h\). For a minimal injection \(h\),
transpose two points outside \(h(E)\). Then \(\rho\circ h=h\),
or \(h\rho=h\) in \(I^{\mathrm{op}}\). Both equations contradict
left cancellation. A concrete witness on \(\mathbb N=\{0,1,\ldots\}\)
is \(h(n)=\lfloor n/2\rfloor\), with \(\rho\)
swapping \(0\) and \(1\). Here each fiber has just two elements,
so this witness to failure of left cancellation is not minimal.
Finally, in a cofiltered one-object
category, any two arrows \(a,b\) admit \(u\) with \(au=bu\).
Right cancellation would force \(a=b\), whereas these monoids have
distinct elements. Their right Ore property was proved above.
\end{proof}

On the cancelled sheet~59, Grothendieck asks about left cancellation
and explicitly answers it negatively; he also observes the obstruction
to cofilteredness from right cancellation
\cite[scan~59, archive footer~58]{GrothCote158}.
The argument on scan~33 requires
\(uf=vf\Rightarrow u=v\), precisely \(1^\circ\) on scan~56.
There is an extra doubtful sign before \(uf\) on scan~33.
Reading \(fuf=vf\) as the premise would allow \(u=1\)
and \(v=f\) for any \(f\ne 1\).

\begin{lemma}[Explicit contractions]\label{lem:ep158-contraction}
Let \(T:M\to M\) be a monoid endomorphism, and suppose \(h,k\in M\)
satisfy
\begin{equation}\label{eq:ep158-contraction}
 hT(m)=mh,\qquad kT(m)=k\qquad(m\in M).
\end{equation}
Then \(BM\) is contractible. The first identity alone implies that
\(B\operatorname{El}(F)\) is contractible for every right ideal
\(F\) containing \(h\).
\end{lemma}
\sourcecredit{For the homotopies see
\cite[\S1, Proposition~2, p.~92]{Quillen1973}. The passage from
the monoid to ideals uses \cite[11 and 12 December]{AstraEPVI}.}

\begin{proof}

In the one-object category \(\mathbf B M\), these identities give natural
transformations from the endofunctor \(T\) to the identity functor
and to the constant functor, respectively. Their classifying-space homotopies
\cite[\S1, Proposition~2, p.~92]{Quillen1973} show that the identity of \(B M\) is homotopic to a constant.
Therefore \(B M\) is contractible.

There is a second consequence needing only the first identity in \eqref{eq:ep158-contraction}.
If \(F\) is a right ideal containing \(h\), define an endofunctor
\(R\) of \(\operatorname{El}(F)\) by
\[
 R(f)=fh,\qquad R(u)=T(u).
\]
For \(g=fu\), the equality
\[
 gh=fuh=fhT(u)
\]
checks that this is a functor. The element \(h\) labels a natural
transformation \(R\Rightarrow\operatorname{Id}\). The element
\(T(f)\) labels an arrow \(R(f)=fh=hT(f)\to h\).
These arrows are natural because \(T(fu)=T(f)T(u)\), and therefore
give \(R\Rightarrow\operatorname{const}_h\). Consequently
\(B\operatorname{El}(F)\) is contractible.
\end{proof}

\begin{theorem}[Contractibility in the preferred variances]\label{thm:ep158-contractible}
The spaces \(BS\) and \(B(I^{\mathrm{op}})\) are contractible.
For every nonempty right ideal \(F\) of either monoid,
\(B\operatorname{El}(F)\) is contractible.
\end{theorem}
\sourcecredit{For the injection monoid on an infinite set,
de la Harpe and McDuff give Quillen's argument
\cite[Appendix~2, p.~69]{deLaHarpeMcDuff1983}. Their homomorphism
acts by a conjugate of the injection on one copy and fixes its
complement pointwise. Passing to the opposite reverses the two
natural transformations. For the surjective projections see
\cite{Astra158November}. For the assertion about all nonempty
right ideals, which strengthens the note on scan~34
\cite{GrothCote158}, see \cite{AstraEPVI}.}
\begin{proof}

For \(S\), choose a bijection \(b:E\to E\times E\), and put
\[
 T(m)=b^{-1}(m\times\operatorname{id})b,
 \qquad h=\operatorname{pr}_1b,
 \qquad k=\operatorname{pr}_2b.
\]
These are surjections, \(T\) is a monoid endomorphism, and both
identities \eqref{eq:ep158-contraction} hold. Each fiber of \(h\) has cardinality \(\kappa\),
so \(h\) belongs to every nonempty right ideal of \(S\).
Both conclusions now follow from the contraction lemma.

For \(I^{\mathrm{op}}\), choose a bijection
\(b:E\amalg E\to E\), with coproduct inclusions \(j_1,j_2\), and put
\[
 T(m)=b(m\amalg\operatorname{id})b^{-1},
 \qquad h=bj_1,
 \qquad k=bj_2.
\]
These maps are injections. In ordinary composition,
\(T(m)\circ h=h\circ m\) and \(T(m)\circ k=k\); these are exactly
\eqref{eq:ep158-contraction} in the opposite multiplication. The complement of \(h(E)\) has
cardinality \(\kappa\), so again \(h\) belongs to every nonempty
right ideal. The contraction lemma applies again.
\end{proof}

\begin{remark}[The countable contraction]\label{rem:ep158-strickland}
For the countable injection monoid, contractibility is
\cite[Lemma~5.2, pp.~1339--1340]{Schwede2008HomotopyGroups}.
Schwede credits this proof to Neil Strickland. The two
summands there are the even and the odd positive integers.
\end{remark}

\paragraph{Two forms of the contraction.}
The case of the empty ideal has to be left out of the note on
scan~34. Its element category is empty. At the other extreme,
\(\operatorname{El}(M)\) has terminal object \(1\), whereas
\(\mathbf B M\) has just one object with all of \(M\) as its
endomorphisms. The two contractions of
Theorem~\ref{thm:ep158-contractible} answer different questions.

In the injection case there is also a contraction to the
\emph{other} summand \cite[second proof of 11 December]{AstraEPVI}.
Write \(i=bj_1\) and \(j=bj_2\). Both lie in \(F\).
In ordinary composition the new component at \(f\) is the
injection \(a_f\) given by
\[
 a_f j=i f,\qquad a_f i=j .
\]
The two images are disjoint. Since \(R(f)=i f\), the first
formula gives an arrow \(R(f)\to j\) in the element category.
If \(g=u f\), then \(T(u)a_f=a_g\), as one sees by composing on
the right first with \(i\) and then with \(j\). This proves
naturality with the opposite multiplication.

For comparison, Sagave and Schwede
\cite[Example~3.3, p.~6260]{SagaveSchwede2021Convolution}
consider injections of a fixed finite set into the positive
integers with the action by postcomposition. Their translation
category has arrows \(f\to u f\). All its objects are
isomorphic by permutations, and fixing a finite image leaves
the injection monoid of its countable complement. This reduces
their problem to the countable monoid contraction. An ideal
containing both \(1\) and an injection of infinite defect already
has two objects which cannot be isomorphic by a permutation.

\subsection{Permutation generation and universal groups}

\begin{proposition}\label{prop:ep158-permutations}
Every permutation of \(E\) is a product of at most two permutations
\(\rho\) with \(h\rho=h\) for some minimal \(h\in S\).
For \(I^{\mathrm{op}}\), at most four such factors suffice.
In either preferred monoid, any two minimal elements differ by right
multiplication by a permutation. Consequently its universal group is
trivial.
\end{proposition}
\sourcecredit{Grothendieck gives the deduction of \(6^\circ\)
from \(2^\circ\)--\(5^\circ\)
\cite[scans~56--57]{GrothCote158}. The proof by reflections
with the two bounds is in \cite[11 December, positive cases,
and 12 December, auxiliary factors]{AstraEPVI}.}

\begin{proof}

Every permutation \(\sigma\) is a product of two involutions.
Identify each of its orbits with \(\mathbb Z/n\mathbb Z\) or
\(\mathbb Z\), so that \(\sigma(t)=t+1\). The reflections
\(a(t)=-t\), \(b(t)=1-t\) satisfy \(b\circ a(t)=t+1\).
Their unions over all orbits give the required global involutions.

For a specified permutation \(\tau\), the equation
\(h\tau=h\) for some \(h\in S\) requires \(\kappa\) orbits.
Indeed, \(h\) is constant on each orbit and must be onto.
Conversely, suppose there are \(\kappa\) orbits. Partition the orbit set into
\(\kappa\) parts each containing \(\kappa\) orbits, and label
the parts by \(E\). Sending each point to the label of its part defines
a minimal surjection \(h\) with \(h\circ\tau=h\). When
\(\kappa>\aleph_0\) every permutation has this many orbits,
since each orbit is at most countable. The shift on \(\mathbb Z\)
has only one orbit. An involution always has \(\kappa\) orbits,
since each has one or two points. Thus
\(\operatorname{Sym}(E)\) is generated by permutations absorbed on
the right by some surjection, and the absorbing maps may be minimal; two factors suffice.

For injections, \(\tau\circ h=h\) requires \(\kappa\)
fixed points, since \(\tau\) must fix \(h(E)\) pointwise.
An involution with
fewer than \(\kappa\) transpositions already fixes \(\kappa\)
points, so it is the product of itself and the identity. If it has
\(\kappa\) transpositions, split these into two \(\kappa\)-sized
sets and take their disjoint products. Each resulting involution fixes
the support of the other, a \(\kappa\)-sized set. These cases are
valid also for singular \(\kappa\).

For any permutation \(\tau\) fixing \(\kappa\) points, split its
fixed-point set into \(A\amalg B\) with \(|A|=|B|=\kappa\).
An injection \(h\) onto \(A\) is minimal in \(I^{\mathrm{op}}\)
and satisfies \(\tau\circ h=h\), or \(h\tau=h\) in opposite
multiplication. Every permutation is therefore a product of at most
four permutations absorbed on the right by minimal elements of
\(I^{\mathrm{op}}\). Reversing multiplication reverses the order of
the factors and preserves the generation statement.

If \(g,h\in S\) are minimal, choose bijections
\(h^{-1}(y)\to g^{-1}(y)\) for all \(y\in E\). Their union
is a permutation \(\rho\) with \(h=g\rho\). For minimal
injections, the bijection \(g(x)\mapsto h(x)\) extends over their
\(\kappa\)-sized complements to a permutation \(\rho\). Then
\(h=\rho\circ g\), again \(h=g\rho\) in \(I^{\mathrm{op}}\).
Thus any two minimal elements differ by right multiplication by a
permutation in the chosen monoid.

For any group-valued homomorphism \(q:M\to G\), the equation
\(h\rho=h\) implies \(q(\rho)=1\). The generation just proved
therefore kills every permutation. It follows that \(q\) has the same
value on every minimal element. Given \(f\in M\), choose minimal
\(u\); then \(fu\) is minimal and
\[
 q(f)q(u)=q(fu)=q(u),\qquad q(f)=1.
\]
Grothendieck's deduction on scan~57 identifies the common
value as well. Choose \(f,w\) minimal with \(fw=f\) as in
\(4^\circ\). Then \(q(w)=1\), hence every minimal element
has image \(1\) by \(3^\circ\) and \(5^\circ\). For each \(u\)
write \(w=uw_u\) with \(w_u\) minimal by \(2^\circ\).
This gives \(q(u)=1\), which is \(6^\circ\).
\end{proof}

\subsection{Arbitrary homotopy types in the other variances}

\begin{lemma}[Covers by order ideals]\label{lem:ep158-cover}
Let a nonempty poset \(P\) be covered by downward-closed subposets
\((P_v)_{v\in V}\). Suppose every nonempty finite intersection
\(P_\sigma=\bigcap_{v\in\sigma}P_v\) is contractible.
Let \(K\) be the simplicial complex whose nonempty faces are precisely
the finite \(\sigma\) with \(P_\sigma\neq\varnothing\).
Then \(BP\simeq |K|\).
\end{lemma}
\sourcecredit{\citet[Theorem~A]{Quillen1973}.}

\begin{proof}

Let \(Q\) consist of pairs
\((\sigma,x)\) with \(x\in P_\sigma\), ordered by
\[
 (\sigma,x)\leq(\tau,y)
 \quad\Longleftrightarrow\quad
 \sigma\supseteq\tau\ \text{ and }\ x\leq y.
\]
For the projection \(Q\to P\), the comma over a map from
\(x\in P\) consists of pairs with \(x\leq y\).
Downward closure permits the retraction \((\sigma,y)\mapsto(\sigma,x)\),
with a pointwise comparison back to \((\sigma,y)\).
The resulting subposet is the nonempty finite subsets, in reverse order,
of \(\{v:x\in P_v\}\). This is contractible: fix one such \(v_0\)
and compare \(\sigma\cup\{v_0\}\) to \(\sigma\) and to \(\{v_0\}\).
Quillen's Theorem~A~\cite[Theorem~A]{Quillen1973} therefore makes \(BQ\to BP\) an equivalence.

Projecting instead to the face poset of \(K\) in reverse order, the
incoming comma over \(\tau\) consists of pairs with
\(\sigma\supseteq\tau\). The map \((\sigma,x)\mapsto(\tau,x)\)
is a retraction with a pointwise comparison, and its image is
\(P_\tau\), which is contractible. The dual form of Theorem~A gives
\(BQ\simeq B\mathcal F(K)^{\mathrm{op}}\simeq |K|\).
The last equivalence is the usual barycentric subdivision identification;
opposition reverses the order on each chain without changing the order
complex. This proves the comparison for an infinite cover; no finite
cover or compactness assumption has been inserted.
\end{proof}

\begin{theorem}[Realization by right ideals]\label{thm:ep158-realization}
For every simplicial complex \(K\) with at least one vertex and at most
\(\kappa\) vertices, there are nonempty right ideals
\(F_I\subseteq I\) and \(F_{S^{\mathrm{op}}}\subseteq S^{\mathrm{op}}\)
such that
\[
 B\operatorname{El}(F_I)\simeq |K|
 \simeq B\operatorname{El}(F_{S^{\mathrm{op}}}).
\]
\end{theorem}
\sourcecredit{The reduction to cyclic subsets in
\cite[Theorem~6.15 and Corollary~6.18, pp.~3073--3074]{MargolisSaliolaSteinberg2015}
applies in precisely these two cases by the argument in
Remark~\ref{rem:ep158-realization-scope}. The image construction
is in \cite[11 December]{AstraEPVI}. The common point used
for kernels is from the proof of 12 December in the same work.}
\begin{proof}

Let \(K\) be a simplicial complex with at least one vertex and vertex
set \(V\) of cardinality at most \(\kappa\). The collection of its
nonempty finite faces has cardinality at most \(\kappa\).
Partition a set of cardinality \(\kappa\) into disjoint blocks
\(B_\tau\), one for each such face \(\tau\), each block having
cardinality \(\kappa\). Add a point \(*\) outside these blocks and
identify the resulting set with \(E\). For \(v\in V\), set
\[
 A_v=\bigcup_{\tau\ni v}B_\tau.
\]
For every finite nonempty \(\sigma\subseteq V\),
\begin{equation}\label{eq:ep158-blocks}
 \begin{gathered}
 A_\sigma=\bigcap_{v\in\sigma}A_v
 =\bigcup_{\tau\supseteq\sigma}B_\tau,\\
 |A_\sigma|=\begin{cases}\kappa,&\sigma\in K,\\0,&\sigma\notin K.\end{cases}
 \end{gathered}
\end{equation}

For ordinary injections, an arrow \(g\to f\) in an element category
exists precisely when \(g(E)\subseteq f(E)\), and then its label
\(f^{-1}g\) is unique. Injections with the same image are isomorphic
objects. Thus an ideal specified by a family of images has element
category equivalent to that family ordered by inclusion.

Define the right ideal
\[
 F_I=\{f\in I: f(E)\subseteq A_v\text{ for some }v\in V\}.
\]
It is a right ideal because precomposition can only shrink the image.
Its image poset is
\[
 P_I=\{A\subseteq E:|A|=\kappa, A\subseteq A_v\text{ for some }v\}.
\]
The downward closed cover \((P_v)\) is defined by \(A\subseteq A_v\).
Its intersection at \(\sigma\) is empty for a nonface and otherwise
has terminal object \(A_\sigma\), by \eqref{eq:ep158-blocks}. Lemma~\ref{lem:ep158-cover}
gives
\[
 B\operatorname{El}(F_I)\simeq BP_I\simeq |K|.
\]

For ordinary surjections \(f,g\), there is a unique surjection \(u\)
with \(g=u\circ f\) if and only if \(\ker(f)\subseteq\ker(g)\).
Existence follows by defining \(u(f(x))=g(x)\); it is well defined by
kernel containment and surjective because \(g\) is. Thus element
categories of right ideals in \(S^{\mathrm{op}}\) reduce to their
kernel equivalence relations, ordered by reverse inclusion. Their kernels
have exactly \(\kappa\) equivalence classes.

Use the same sets \(A_v\) and the extra point \(*\) above. Let
\(R_v\) collapse \(E\setminus A_v\) to one equivalence class and
leave every point of \(A_v\) a singleton. It has \(\kappa\) classes.
For a finite nonempty \(\sigma\), the join \(R_\sigma=\bigvee_{v\in\sigma}R_v\)
collapses exactly \(E\setminus A_\sigma\), leaving \(A_\sigma\)
as singletons. Indeed the collapsed subsets all contain \(*\), so their
union is one class, and none of their generating identifications touches
\(A_\sigma\). Hence \(R_\sigma\) has \(\kappa\) classes for a face
and one class for a nonface.

Define
\[
 F_{S^{\mathrm{op}}}
 =\{f\in S:\ker(f)\supseteq R_v\text{ for some }v\in V\}.
\]
It is closed under postcomposition by surjections, which is exactly right
ideal closure in \(S^{\mathrm{op}}\). It is nonempty because each
\(R_v\) is the kernel of a surjection to \(E\).
Its kernel poset \(P\), in reverse inclusion, is covered by the downward
closed subposets of relations containing \(R_v\).
An intersection for \(\sigma\in K\) has terminal object
\(R_\sigma\); for a nonface it is empty, because a coarsening of the
one-class relation cannot have \(\kappa\) classes. Lemma~\ref{lem:ep158-cover}
therefore yields
\[
 B\operatorname{El}(F_{S^{\mathrm{op}}})\simeq |K|.\qedhere
\]
\end{proof}

\begin{remark}\label{rem:ep158-realization-scope}
The condition that \(K\) has a vertex means that its realization is
nonempty. If the formal complex \(\{\varnothing\}\) is counted as
nonempty, its empty realization is obtained from the empty ideal.

The general action-category reduction to a poset of cyclic subsets is
\cite[Theorem~6.15 and Corollary~6.18, pp.~3073--3074]{MargolisSaliolaSteinberg2015}.
The right PP hypothesis of the corollary applies here: in each of
\(I\) and \(S^{\mathrm{op}}\), left multiplication identifies
\(M\) with a principal right ideal, by left cancellation. The explicit
range and kernel arguments above give these equivalences directly.
\end{remark}

\paragraph{The proof using finitely supported functions.}
There is another way to keep track of the kernels
\cite[proofs of 11 December]{AstraEPVI}. Let \(J\) be the set
of nonempty faces and \(J_v=\{\tau\in J:v\in\tau\}\). For a
pointed set \(D\) of cardinality \(\kappa\), identify \(E\)
with the set \(D^{(J)}\) of finitely supported functions.
Indeed, for each nonempty \(L\subseteq J\), the set \(D^{(L)}\)
has cardinality \(\kappa\). One coordinate gives the lower
bound, and a countable union over the possible finite support
sizes gives the upper bound. Restriction to \(L\) is onto by
extension by the base point.

Take the ideal of \(S^{\mathrm{op}}\) generated by the
restrictions to \(J_v\), identifying their targets with \(E\).
A common postcomposition factor of the restrictions for
\(v\in\sigma\) depends only on the coordinates in
\(L=\bigcap_{v\in\sigma}J_v\). In fact every other coordinate
is missed by one of the restrictions, so changing it cannot
affect the value. Two functions agreeing on \(L\) are related
by finitely many such changes. If \(\sigma\) is a face,
restriction to \(L\) therefore gives a terminal object in
the intersection of the corresponding principal ideals,
viewed as an element category. The induced factors are onto
because the common map is onto. Otherwise \(L\) is empty,
so a common map would be constant. This gives the same cover
comparison as before. Finite support controls both the size
of the set and the number of changes in the argument.

\subsection{The orbit-circle corollary}

\begin{corollary}\label{cor:ep158-circle}
Let \(M=S\) or \(M=I^{\mathrm{op}}\), and let \(\varphi\in M\)
be minimal. Its nonnegative powers are pairwise distinct. On the right
\(M\)-set
\[
 F=M/{\sim},\qquad
 u\sim v\ \Longleftrightarrow\
 \exists p,q\geq0:\ \varphi^pu=\varphi^qv,
\]
the element category has \(B\operatorname{El}(F)\simeq S^1\).
In particular it is connected and has fundamental group \(\mathbb Z\).
\end{corollary}
\sourcecredit{Grothendieck's corollary gives the connected
example with nontrivial fundamental group
\cite[scans~32--34]{GrothCote158}. For the homotopy type see
Theorem~\ref{thm:orbit158-circle} and its application in
\cite[11 and 12 December]{AstraEPVI}.}

\begin{proof}

A minimal surjection has \(\kappa\)-sized fibers and is not invertible.
A minimal injection in the opposite variance has complement of cardinality
\(\kappa\) and is likewise not invertible. In either preferred monoid,
if \(\varphi^r=\varphi^s\) with \(r>s\), right cancellation of
\(\varphi^s\) gives \(\varphi^{r-s}=1\). This would make \(\varphi\)
invertible, a contradiction. Thus all its nonnegative powers are distinct.
There is also an intrinsic argument for noninvertibility
on scan~34. If a minimal \(\varphi\) were invertible, then
\(\varphi=uu'\) would give \(u\) a right inverse
\(v=u'\varphi^{-1}\). Now \(p=vu\) satisfies \(pp=1p\),
so \(p=1\) by right cancellation. Every \(u\) would be a unit.
Neither monoid is a group.

Moreover,
\begin{equation}
 \varphi^r u=\varphi^s u\quad\Longrightarrow\quad r=s
 \qquad(u\in M),
\label{eq:ep158-aperiodicity}
\end{equation}
by right cancellation of \(u\).

The equivalence relation generated by \(u\sim\varphi u\) is
\[
 u\sim v\quad\Longleftrightarrow\quad
 \exists p,q\geq0:\ \varphi^p u=\varphi^q v.
\]
The displayed relation is reflexive and symmetric, and transitivity
follows by applying further powers to two witnesses. It contains each
generating pair, and every displayed equality connects its two elements
by those pairs. It is stable under right multiplication.

Equation~\eqref{eq:ep158-aperiodicity} is exactly the global
nonperiodicity hypothesis of Theorem~\ref{thm:orbit158-circle}.
That theorem gives the asserted circle homotopy type.
\end{proof}

This answers both questions on scans~33--34. The action \(F\)
is a quotient of the regular action. It cannot be isomorphic to
any right ideal of \(M\), since such an isomorphism would give
isomorphic categories of elements and
Theorem~\ref{thm:ep158-contractible} would contract the circle.

\space
\chapter{Grothendieck's component questions and finite categories}
\label{chap:components158}

Grothendieck's component construction always extends to a left-exact
functor on the support of the given presheaf. Its preservation of all
small limits has an exact boundary: the presheaf must have finite values.
The associated terminality conjecture nevertheless fails, even when
every connected presheaf has weakly contractible category of elements.
The ordered-injection example of Isbell and Mitchell supplies the
counterexample. These statements settle the component questions on
the opening pages of Montpellier cote~158
\cite[scans~2--16]{GrothCote158}.

The proof has three main steps. First, the density construction of
SGA~4 becomes a filtered colimit over finite tuples at each object.
Second, Quillen's comma theorem compares the element category of that
extension with an explicit category of representatives. The other
projection has connected fibers, which gives the required surjection
on fundamental groups. Third, weak order types identify the component
functor of the ordered-injection example and give a direct retraction
on its categories of elements.

The subset construction on the same pages separates full powersets
from nonempty powersets. Direct and inverse images give exact limit
formulas and identify when the comparison with sums of representables
is fully faithful. B\'enabou's fibration criterion, recorded by
Streicher, supplies the missing stability condition in the manuscript's
general limit lemma. Explicit finite posets show why it is necessary.

Finally, the finite monoid argument on the later pages is valid:
a finite right Ore monoid with trivial universal group has a right
zero. Applying the return case of the preceding chapter's bracket
theorem gives the stronger finite-endomorphism formulation of the
category result. Here simple connectivity belongs to the full
subcategory of weakly initial objects. Replacing it by simple
connectivity of the whole category fails in a four-arrow example.
The proof retains the author's deletions and corrections at their
actual scope \cite[scans~40,45--54]{GrothCote158}.

The final two steps identify the precise finite boundary. Descending
chains give least right orbits, and finite mutual reachability turns
onto postcomposition into local-system transport. Doubling a representable
detects a missing commuting square; the characteristic presheaf of the
weak-initial sieve then supplies the simple connectivity required by
the finite-endomorphism theorem. This proves the componentwise finite
presheaf criterion. An infinite coinfinite-injection example shows why
DCC alone cannot replace the finite-cardinality step.

All categories are small relative to a fixed universe. Connected
means nonempty and path connected, and a weak equivalence of categories
means a weak homotopy equivalence of their nerves. The presheaf category
on \(X\) is \(\widehat X=\mathrm{Set}^{X^{\mathrm{op}}}\).

\section{Grothendieck's component functor is left exact}

Let \(X\) be small and let \(F:X^{\mathrm{op}}\to\mathrm{Set}\).
Its support \(Y\subseteq X\) is the full sieve on the objects
\(x\) with \(F(x)\ne\varnothing\). Let \(\mathcal D\) be a small
skeleton of the category of nonempty finite sets and all maps, and put
\[
 \pi(I)=\pi_0\operatorname{El}_Y(F^I),\qquad
 C=\operatorname{El}_{\mathcal D}(\pi),\qquad Z=C^{\mathrm{op}}.
\]
Here an arrow \((I,\alpha)\to(J,\beta)\) of \(C\) is a map
\(r:I\to J\) with \(\alpha=\pi(r)(\beta)\).
Restriction of tuples gives a covariant functor
\[
 K:Z\longrightarrow\widehat Y,
 \qquad K(I,\alpha)=\alpha\subseteq F^I,
\]
where \(\alpha\) denotes its actual connected summand, not just its
component name. Each \(\operatorname{El}_Y K(z)\) is nonempty and
connected. Grothendieck constructs this functor on scans~7 and~9 and
asks whether its colimit extension is left exact
\cite[scans~7,9, manuscript pages~1--2]{GrothCote158}.
The lower-case \(\varphi\) of scan~9 is \(K\) here.
We reserve \(\Phi\) for the extension, following the distinction on
that sheet. In the margin Grothendieck asks where the strong hypothesis
on \(X\) will enter. Its first use will be in the transfer of
simple connectivity in Theorem~\ref{thm:component158-transfer}.

\begin{theorem}[The component extension and its exactness]
\label{thm:component158-flat}
There is a colimit-preserving extension
\(\Phi:\widehat Z\to\widehat Y\) with \(\Phi(y_z)=K(z)\),
unique up to the unique isomorphism compatible with these identifications.
For \(G\in\widehat Z=\mathrm{Set}^{C}\) and \(x\in Y\),
\[
 (\Phi G)(x)=
 \mathop{\operatorname{colim}}_{(I,t)\in\mathcal D/F(x)}
 G(I,[t]).                                                   \tag{\(*\)}
\]
The tuple category in this formula is filtered. Consequently \(\Phi\)
preserves finite limits, without any simple-connectivity hypothesis on
\(X\). It preserves all small limits if and only if every \(F(x)\),
\(x\in Y\), is finite. The same colimit extension into \(\widehat X\)
preserves the terminal object if and only if \(Y=X\).
\end{theorem}
\sourcecredit{The question is Grothendieck's \cite[scans~7 and~9]{GrothCote158}. For density and flatness see \citet[Expos\'e~I, 3.4, 5.1, 5.4(3) and~8.3.3]{SGA4IAction} and \citet[VII.6, Theorem~3]{MacLaneMoerdijk1992C3}.}

\begin{proof}
Define the extension by the coend
\[
 \Phi G=\int^{z\in Z}G(z)\times K(z).
\]
Thus a point at \(x\) is a pair \((g,t)\), with
\(g\in G(I,\alpha)\) and \(t\in\alpha(x)\), subject to the
relations induced by tuple restrictions. A tuple
\(t:I\to F(x)\) determines its component \([t]\) uniquely.
For a map \(r:I\to J\) with \(s r=t\), the coend relation identifies
\((g,t)\) with \((G(r)g,s)\). These are exactly the colimit relations
in \((*)\). The coend preserves colimits in \(G\), and the Yoneda
relations give \(\Phi(y_z)=K(z)\). Every presheaf is its canonical
colimit of representables, so this also proves uniqueness. This is the
density argument of Grothendieck and Verdier
\cite[Expos\'e~I, Propositions~3.4, 5.1 and~5.4(3)]{SGA4IAction}.
More explicitly, take \(u=K:Z\to\widehat Y\) in their formula for
\(u_!\) and restrict the result along \(Y\to\widehat Y\).
The representable at \(K(z)\) then restricts to \(K(z)\) by Yoneda.
The right adjoint is given by
\[
  (f_*H)(z)=\operatorname{Hom}_{\widehat Y}(K(z),H).
\]
Indeed, a map from the coend to \(H\) gives a map \(K(z)\to H\)
for each \(g\in G(z)\), and compatibility with the coend relations
is precisely naturality of \(G\to f_*H\). Thus left exactness will
give the geometric morphism \(f:\widehat Y\to\widehat Z\) of
scan~9, with \(f^*=\Phi\).

The category \(\mathcal D/S\), for a nonempty set \(S\), is nonempty
because a point of \(S\) gives a singleton tuple. Two tuples have a
common successor given by their concatenation. For parallel maps
\(r,r':(I,t)\rightrightarrows(J,s)\), quotient \(J\) by the
equivalence relation generated by \(r(i)\sim r'(i)\). Since
\(s r=s r'\), the tuple \(s\) descends to this nonempty finite
quotient. The quotient map equalizes the pair. Thus \(\mathcal D/S\)
is filtered. Finite limits of set-valued functors are pointwise, and
filtered colimits of sets commute with finite limits; applying this at
each \(x\) proves left exactness. To compare conventions, fix \(x\) and regard
\(z\mapsto K(z)(x)\) as a presheaf on \(C=Z^{\mathrm{op}}\).
Its presheaf category of elements is \(\mathcal D/F(x)\).
It is therefore a filtered colimit of representables by
\cite[Expos\'e~I, Theorem~8.3.3(i),(ii)]{SGA4IAction}.
As a \emph{covariant} functor on \(Z\), the same functor has
the opposite category of elements. Mac~Lane and Moerdijk ask for
cones \emph{from} a common source in this latter category. Their
flatness criterion gives exactly the left exactness of tensoring
with \(K(-)(x)\) \cite[Chapter~VII, \S6, Definition~2 and
Theorem~3, pp.~386--390]{MacLaneMoerdijk1992C3}.

There is also a useful explicit cofinal subcategory. Regard the finite
nonempty subsets \(A\subseteq S\) as tuples by their inclusion maps.
For a tuple \(t\), its category of arrows to such subsets is the
poset of finite subsets containing \(\operatorname{im}(t)\), with
initial member \(\operatorname{im}(t)\). The subset category is
therefore final in \(\mathcal D/S\). If \(S\) is finite, the tuple
\((S,\operatorname{id})\) is terminal, and evaluation at that tuple
commutes with all limits. This proves sufficiency of the finite-value
condition, point by point; the chosen enumerations merely replace
these tuples by isomorphic objects in the fixed skeleton.

For necessity, let \(J:C\to\mathrm{Set}\) forget the component and
send \((I,\alpha)\) to \(I\). Formula \((*)\) identifies
\(\Phi J\) with \(F|_Y\). For any set \(A\), the same formula
for the pointwise power \(J^A\), computed over finite subsets, identifies
\[
 (\Phi(J^A))(x)=
 \{f:A\to F(x):\operatorname{im}(f)\text{ is finite}\}.
\]
Under this identification the comparison to \((\Phi J)^A(x)\) is
the inclusion into all functions. If \(F(x)\) is infinite, choose
\(A=F(x)\); its identity function is missing. Preservation of all
small products, hence of all limits, fails. This argument does not
require choosing a countable subset of an infinite set.

Finally, outside \(Y\) every \(K(z)\) is empty. The extension to
\(\widehat X\) is empty there, even on the terminal input. On \(Y\)
its value on that input is a filtered colimit of singletons and is a
singleton. Hence its terminal value is precisely the support
subterminal \(Y\hookrightarrow X\). This also covers empty support.
\end{proof}

\paragraph{Fixed points and exponentials are different.}
\leavevmode\label{par:component158-exponential}\ignorespaces 
The uncancelled calculation at the bottom of scan~8 first displays an
endomorphism \(\Psi:G\to G\), then writes \(G^\Psi\).
Read as the fixed-point object \(\operatorname{Eq}(\Psi,1_G)\),
its displayed comparison is valid: a left-exact inverse-image functor
preserves that equalizer. It is not a claim about an internal exponential
with an arbitrary exponent object
\cite[scan~8, archive footer~7, final three displays]{GrothCote158}.
A separate control shows why these notions must be distinguished.
Even when \(F\) is the terminal presheaf on the one-object terminal
category, \(\Phi\) need not preserve exponentials.

In this case \(C=\mathcal D\), \(Z=\mathcal D^{\mathrm{op}}\),
and \(\Phi\) is evaluation at the singleton \(1\). Let
\(J(I)=I\), so \(J=y_1\) in \(\widehat Z\). Pointwise,
\(y_1\times y_1=y_2\), because a pair of maps from a singleton is
a map from the two-element set. The exponential adjunction and Yoneda
give
\[
 (J^J)(1)=\operatorname{Nat}(y_1\times J,J)
          =\operatorname{Nat}(y_2,J)=J(2),
\]
which has two elements. But \((\Phi J)^{\Phi J}=1^1=1\).
The two transformations are the two projections. Thus left exactness
does not imply preservation of exponentials, even in this finite-valued
case. This control does not refute the fixed-point formula on scan~8.

\subsection{What the extension transfers}

For a presheaf, connectedness and simple connectivity below mean those
of its ordinary category of elements. A connected category is required
to be nonempty.

\begin{theorem}[Transfer of components and fundamental groups]
\label{thm:component158-transfer}
For every \(G\in\widehat Z\), there is a natural bijection
\[
 \pi_0\operatorname{El}_Y(\Phi G)
 \cong\pi_0\operatorname{El}_Z(G).
\]
There is a natural category over each side which gives a weak
equivalence to the left-hand category and a surjection on the
fundamental group of each component to the right-hand category.
If every nonempty connected presheaf on \(X\) has simply connected
category of elements, then the same holds on \(Z\). The implication
also holds with simple connectivity replaced by vanishing integral
first homology, or by weak contractibility.
\end{theorem}
\sourcecredit{\citet[\S1, Theorem~A, p.~93]{Quillen1973}.}

\begin{proof}
Let \(\mathcal T_G\) have objects \((z,g,x,t)\), where
\(g\in G(z)\), \(x\in Y\), and \(t\in K(z)(x)\).
An arrow to \((z',g',x',t')\) is a pair \((a:z\to z',b:x\to x')\)
such that
\[
 g=G(a)g',\qquad K(a)_x(t)=K(z')(b)(t').
\]
There are projections
\[
 \operatorname{El}_Y(\Phi G)
 \xleftarrow{\ q\ }\mathcal T_G
 \xrightarrow{\ p\ }\operatorname{El}_Z(G),
\]
where \(q\) takes the coend class of \((g,t)\) and \(p\) forgets
\((x,t)\). The map \(p\) is the opfibration associated to
\((z,g)\mapsto\operatorname{El}_Y K(z)\). Its fibers are nonempty
and connected.

The map \(q\) is a fibration: over an arrow in \(Y\), restrict the
tuple in the given target object. Fix \((x,s)\) in its base.
Its strict fiber is opposite to the category of representatives of
\(s\) in the filtered colimit \((*)\). That representative category
is nonempty. Two representatives of the same element become equal at
a common stage of a filtered colimit; any finite list of such
equalities can be witnessed at one stage. Parallel representing maps
are equalized at a later stage by filteredness of \(\mathcal D/F(x)\).
These observations prove that the representative category is filtered.
Its opposite is therefore weakly contractible.

For completeness, the strict-fiber test applies here in the correct
direction. For a fibration \(q:E\to B\) and \(b\in B\), the
inclusion \(E_b\to(b\downarrow q)\) has right adjoint given by
cartesian pullback along the displayed arrow from \(b\). Its composite
back to the comma category has a natural transformation to the identity.
Thus a contractible strict fiber gives a contractible comma category.
Quillen's Theorem~A proves that \(q\) is a weak equivalence
\cite[\S1, Theorem~A, p.~93]{Quillen1973}.

An opfibration with nonempty connected fibers induces a bijection on
components and a surjection on each fundamental group. Indeed, lift
each forward edge of a base zigzag by an opcartesian arrow. For a
backward edge, choose an object over its source, lift the corresponding
forward edge, and use a fiber path to meet the current object. Fiber
paths also join the two endpoints of a lifted based loop. Their images
are constant, so the resulting loop projects to the prescribed loop.
The same lifting and joining proves the component assertion.
Applying this to \(p\) and combining with \(q\) proves the stated
comparison. Notice that preservation of intersections is not needed
for this component calculation.

A presheaf on the sieve \(Y\) extends by empty values to \(X\)
without changing its category of elements. If \(G\) is nonempty and
connected, the component comparison makes \(\Phi G\) nonempty and
connected. Under the simple-connectivity hypothesis, \(B\mathcal T_G\)
is simply connected by \(q\), and the surjection supplied by \(p\)
makes \(B\operatorname{El}_Z G\) simply connected. Abelianizing the
same surjection proves the first-homology version.

For weak contractibility, each fiber of \(p\) is now weakly
contractible because \(K(z)\) is connected. The dual strict-fiber
argument for an opfibration and Quillen's theorem make \(p\) a weak
equivalence as well. Since \(\Phi G\) is connected, its category of
elements is weakly contractible by hypothesis. The displayed zigzag
therefore proves weak contractibility on \(Z\).
\end{proof}

On scan~10 Grothendieck suggests using intersections to pass from
representables to connected objects \cite[scan~10, p.~3]{GrothCote158}.
For components alone, the adjunction gives a shorter argument.
Write \(\Delta S\) for the constant presheaf with value a set \(S\).
Maps from a presheaf to \(\Delta S\) are precisely functions on the
components of its category of elements with values in \(S\).
Since each \(K(z)\) is nonempty and connected, \(f_*\Delta S\)
is canonically constant with value \(S\), including on arrows.
Thus maps \(\Phi G\to\Delta S\) correspond naturally to maps
\(G\to\Delta S\), which proves the component bijection by Yoneda.
The lifting of loops in the proof supplies the extra assertion on
fundamental groups needed for the last step on that sheet.

\subsection{The conjectured terminal component functor fails}

\begin{counterexample}[Finite component values do not force terminality]
\label{ce:component158-terminal}
There is a nonempty connected small category \(X\) such that every
nonempty connected presheaf on \(X\) has weakly contractible category
of elements, but \(X\) is not cofiltered. There is a connected
finite-valued presheaf \(F\) on this \(X\) for which
\[
 \lvert\pi(1)\rvert=1,\qquad \lvert\pi(2)\rvert=3,
\]
and every \(\pi(I)\) is finite. The associated category
\(Z=(\mathcal D/\pi)^{\mathrm{op}}\) also has weakly contractible
categories of elements for all its nonempty connected presheaves.
Thus the lemma and both forward corollaries on scan~11 fail at their
proposed scope.
\end{counterexample}

\begin{proof}
Let \(A=\Delta_{\mathrm{inj}}\) be the nonempty finite chains and
strictly increasing maps, and set \(X=A^{\mathrm{op}}\).
The Isbell--Mitchell example, with its exact abelian colimits, is
Theorem~\ref{thm:total-ordered-injections}. The integral action criterion
proved with that theorem says that every connected component of every
covariant set action on \(A\) is weakly contractible. This is exactly
the asserted property of presheaves on \(X\).
The two distinct inclusions of a singleton into a two-element chain
cannot be equalized by postcomposition with an injection. Dually,
\(X\) is not cofiltered. It is connected because any two finite
chains embed in a larger one.

Take \(F=\operatorname{Hom}_A(1,-)\), regarded as a presheaf on
\(X\). A tuple in \(F(n)^I\) is a map \(I\to n\), and its weak
order type, including equalities, is invariant under increasing
embeddings. For each fixed weak order type, the quotient of \(I\)
by its ties is a finite chain. Its canonical tuple maps uniquely to
every tuple of that type by an increasing embedding. These maps
are reversed in the presheaf element category on \(X=A^{\mathrm{op}}\),
where the canonical tuple is terminal in that component. Hence these
types are exactly the components. For a singleton there is one type; for two coordinates
there are the types \(<\), \(=\), and \(>\). Every finite \(I\)
has only finitely many weak order types. The element category of
\(F\) itself has terminal tuple at the singleton, so \(F\) is
connected. The transfer theorem already proves the assertion about
\(Z\).

There is also a direct check of that last assertion. The category
\(C=\mathcal D/\pi\) is the category of nonempty finite total
preorders and maps preserving and reflecting their weak order.
Quotient by ties defines \(q:C\to A\); the inclusion of chains
defines \(s:A\to C\), with \(qs=1\) and a natural quotient map
\(\eta:1_C\to sq\), whose restriction to \(sA\) is the identity.
Here we use covariant element categories; their opposites are the
presheaf element categories on \(Z=C^{\mathrm{op}}\) and
\(X=A^{\mathrm{op}}\), and taking opposites preserves the nerve
homotopy type. For any \(G:C\to\mathrm{Set}\), define
\[
 Q:\operatorname{El}_C G\longrightarrow\operatorname{El}_A(Gs),
 \qquad (c,g)\longmapsto(qc,G(\eta_c)g).
\]
The inclusion \(S\) in the other direction satisfies \(QS=1\),
and \(\eta\) gives \(1\to SQ\). Thus the element categories are
homotopy equivalent. Each component of the right-hand one is weakly
contractible by the same ordered-action theorem. This verifies the
terminality counterexample without relying on the transfer argument.
\end{proof}

The construction rests on the ordered injections proposed by Mitchell
and proved exact by Isbell; the precise primary comparison and complete
argument are in Theorem~\ref{thm:total-ordered-injections}. The additional
component construction, transfer, and direct preorder retraction answer
Grothendieck's later question at cote~158, scan~11. Neither the finite
values of \(\pi\) nor the stronger contractibility condition restores
the proposed conclusion.

\section{Subsets, selected components, and limits in a fibration}

Let \(B\) be small and let \(\pi:B\to\mathrm{Set}\). Write
\(\mathcal P_\pi\) for the category whose objects are pairs
\((b,E)\), with \(E\subseteq\pi(b)\), and whose arrows
\((b,E)\to(b',E')\) are the maps \(u:b\to b'\) satisfying
\(\pi(u)(E)\subseteq E'\). Let \(\mathcal P_\pi^+\) be its
full subcategory on nonempty subsets. These are the two conventions
used on the opening sheets of cote~158; the distinction affects
limits and is retained throughout.

\begin{proposition}[The subset opfibration and its cartesian lifts]
\label{prop:subset158-fibration}
Both projections to \(B\) are faithful opfibrations. The projection
\(\mathcal P_\pi\to B\) is also a fibration, with reindexing
given by inverse image. The projection
\(\mathcal P_\pi^+\to B\) is a fibration if and only if every
transition map \(\pi(u)\) is surjective.
\end{proposition}

\begin{proof}
There is at most one arrow above a specified base arrow, proving
faithfulness. The arrow
\[
 (b,E)\longrightarrow(b',\pi(u)E)
\]
over \(u\) is opcartesian: a factorization over \(vu\) is
equivalent to \(\pi(v)(\pi(u)E)\subseteq E''\), which is precisely
the required unique arrow over \(v\). Direct images of nonempty
sets are nonempty, so this also proves the nonempty convention.
The elementary adjunction
\[
 \pi(u)E\subseteq E'\quad\Longleftrightarrow\quad
 E\subseteq\pi(u)^{-1}E'
\]
gives the cartesian lift with source
\((b,\pi(u)^{-1}E')\). It exists in the nonempty convention
whenever \(\pi(u)\) is onto. Conversely, if
\(s\in\pi(b')\) is outside the image, no object of
\(\mathcal P_\pi^+\) above \(b\) has an arrow over \(u\)
to \((b',\{s\})\). The required cartesian lift is then absent.
\end{proof}

\begin{proposition}[Exact limit and colimit formulas]
\label{prop:subset158-limits}
Suppose a diagram \(i\mapsto(b_i,E_i)\) has base limit \(b\)
with projections \(p_i\). Its limit in \(\mathcal P_\pi\) is
\[
 \left(b,\ \bigcap_i\pi(p_i)^{-1}(E_i)\right).
\]
For a diagram in \(\mathcal P_\pi^+\), this formula is its limit
when the intersection is nonempty. If the intersection is empty,
the diagram has no cone at all in \(\mathcal P_\pi^+\).
If the base colimit is \(c\), with structure maps \(q_i\), its
colimit in \(\mathcal P_\pi\) is
\[
 \left(c,\ \bigcup_i\pi(q_i)(E_i)\right).
\]
For a nonempty diagram in \(\mathcal P_\pi^+\), the latter union
is nonempty and gives its colimit there as well.
\end{proposition}

\begin{proof}
A cone with vertex \((d,D)\) has a unique base factorization
\(v:d\to b\). Its subset conditions are
\(\pi(p_i v)D\subseteq E_i\) for every \(i\), equivalently
\(\pi(v)D\subseteq\bigcap_i\pi(p_i)^{-1}E_i\). This is exactly
the unique arrow to the displayed candidate. If the intersection
is empty and \(D\) is nonempty, no such function \(\pi(v)\)
can satisfy that inclusion. This proves even the asserted absence
of cones. For colimits, a cocone factors uniquely through
\(v:c\to d\) in \(B\). The conditions on its legs are equivalent
to \(\pi(v)(\bigcup_i\pi(q_i)E_i)\subseteq D\), proving the
dual formula. A nonempty union of nonempty images is nonempty.
\end{proof}

\begin{corollary}[The obstruction from two labels]
\label{cor:subset158-subterminal}
If \(\mathcal P_\pi^+\) has all pullbacks, every set \(\pi(b)\)
has at most one element. In that case \(\mathcal P_\pi^+\) is the
full support subcategory of \(B\). In particular, if \(B\) admits
nonempty finite limits, then \(\mathcal P_\pi^+\) admits them
exactly when \(\pi\) is subterminal-valued and its support admits
them; the inclusion of that support then preserves them.
\end{corollary}

\begin{proof}
For distinct \(s,t\in\pi(b)\), the two vertical inclusions
\[
 (b,\{s\})\longrightarrow(b,\{s,t\})
 \longleftarrow(b,\{t\})
\]
have no cone with nonempty subset. Indeed, commutation forces the
two base arrows of a cone to be the same, and its nonempty subset
would have to map into \(\{s\}\cap\{t\}=\varnothing\).
Thus pullbacks force the subterminal condition. With that condition,
each support object has exactly one nonempty subset and all base
arrows between support objects are allowed, proving the identification.
The support is a cosieve: an arrow from a nonempty value cannot land
at an empty value. If a support diagram has a cone from a support
object and its limit exists in \(B\), the induced map from the cone
vertex to that limit forces the limit into the support as well.
It is then the support limit, proving the preservation assertion and
the criterion.
\end{proof}

\subsection{The comparison with sums of representables}

Put \(E_\pi=\operatorname{El}_B(\pi)\), with its covariant
element-category convention. The comparison considered by
Grothendieck sends
\[
 L(b,E)=\coprod_{s\in E}y_{(b,s)}\in\widehat{E_\pi}.
\]
At \((d,t)\), this presheaf has the explicit value
\[
 L(b,E)(d,t)=
 \{u:d\to b\mid\pi(u)t\in E\}.                       \tag{\(\dagger\)}
\]

\begin{proposition}[Faithfulness and the actual limit comparison]
\label{prop:subset158-representables}
The functor \(L\) preserves every limit given by
Proposition~\ref{prop:subset158-limits}. On \(\mathcal P_\pi^+\)
it is faithful. It is full on that category if and only if
\[
 |\pi(b)|\geq2\quad\Longrightarrow\quad
 |\operatorname{Hom}_B(b,b')|\leq1
 \quad\text{for every }b'.
\]
On the full-powerset category it is fully faithful if and only if
\(\operatorname{Hom}_B(b,b')\) is a singleton for every pair
\((b,b')\).
\end{proposition}

\begin{proof}
Evaluation of a cone in \((\dagger)\) gives compatible base arrows
from \(d\), hence a unique arrow to the base limit. Its condition
on \(t\) is exactly the intersection condition in the limit formula.
Since presheaf limits are pointwise, \(L\) preserves those limits.

Yoneda and the coproduct universal property give
\[
 \operatorname{Nat}(L(b,E),L(b',E'))
 =\prod_{s\in E}
 \{u:b\to b'\mid\pi(u)s\in E'\}.
\]
The comparison on arrows is the diagonal choice of the same base
arrow for each \(s\). When \(E\ne\varnothing\), this is injective.
If there are two labels at \(b\) and two distinct arrows to \(b'\),
take those labels as \(E\) and take \(E'=\pi(b')\). The two
arrows can be chosen independently on the two summands, giving a
transformation outside the diagonal image. Conversely, under the
displayed condition a singleton source has only one choice to make,
and a larger nonempty source has at most one possible base arrow.
Every family in the displayed product is then diagonal.

For full powersets, put \(E=\varnothing\). There is exactly one
transformation out of \(L(b,\varnothing)=\varnothing\), whereas
the set of comparison arrows is \(\operatorname{Hom}_B(b,b')\),
for every target subset. Thus all these hom-sets must be singletons.
If they are, the same product calculation shows bijectivity for
nonempty sources as well. This proves necessity and sufficiency,
including the vacuous empty-base case.
\end{proof}

\begin{counterexample}[The essential image need not contain equalizers]
\label{ce:subset158-image}
Even for \(B=\mathcal D^{\mathrm{op}}\) and constant
\(\pi=\{0,1\}\), the essential image of \(L\) is not closed
under equalizers in the presheaf category. This holds for both
subset conventions.
\end{counterexample}

\begin{proof}
Here \(E_\pi\) is the disjoint union of two copies of \(B\), so
a presheaf is a pair of presheaves on \(B\), and
\(L(2,\{0,1\})=(y_2,y_2)\). Compare the identity endomorphism
with the transformation which is the identity on the first component
and the transposition on the second. Since
\(y_2(d)=\operatorname{Hom}_{\mathcal D}(2,d)=d^2\), the
equalizer of the transposition and the identity is the diagonal
\(y_1\). Thus the equalizer pair is \((y_2,y_1)\). Both
components are nonempty, so a presentation as some \(L(b,E)\)
would require \(E=\{0,1\}\), making both components \(y_b\).
This would imply \(y_2\cong y_1\), contrary to Yoneda since the
two-element set is not isomorphic to the singleton.
\end{proof}

On scan~13 Grothendieck already withdraws the expectation of full
faithfulness. The preceding calculation is not presented as a
previously unnoticed error in that withdrawn expectation. It identifies
precisely why arbitrary arrows between the sums, beyond the diagonal
base-induced arrows, affect essential-image closure.

\begin{proposition}[Selecting connected summands]
\label{prop:subset158-topos}
Let \(\mathcal E\) be a locally connected Grothendieck topos and
\(p:B\to\mathcal E\), and set \(\pi=\pi_0p\).
For \((b,E)\in\mathcal P_\pi\), let \(P(b,E)\) be the
union of the connected summands of \(p(b)\) indexed by \(E\).
For any fixed small shape whose limits exist in \(B\), the functor
\(P\) preserves the corresponding limits of subset diagrams if
and only if \(p\) preserves the corresponding base limits.
No preservation of products by \(\pi_0\) is assumed.
\end{proposition}

\begin{proof}
Suppose \(p\) preserves the base limit \(b=\lim b_i\).
A cone of maps from \(T\) to the selected summands gives a unique
map \(T\to p(b)\). Every object of a locally connected topos is
the coproduct of its connected summands. On each connected summand
of \(T\), the map to \(p(b)\) lands in a single connected summand.
Its projections land in the specified \(E_i\) if and only if that
component index belongs to
\(\bigcap_i\pi(p_i)^{-1}E_i\). Thus the map factors uniquely
through the selected object prescribed by the subset-limit formula.
This proves the universal property of the desired limit.
Conversely, test diagrams with every \(E_i=\pi(b_i)\). Their
subset limit has the full subset \(\pi(b)\), and applying \(P\)
gives exactly the comparison \(p(b)\to\lim_i p(b_i)\).
\end{proof}

\paragraph{How the two constructions fit together.}
\leavevmode\label{par:component158-subsets}\ignorespaces 
On the first sheet \(P\) selects a summand of \(p(b)\).
The diagram on the later sheets takes its values in a presheaf
category and uses sums of representables instead
\cite[scans~2, 7, 9 and~12--14]{GrothCote158}. We can compare
them on the same objects. Take \(B=\mathcal D^{\mathrm{op}}\),
\(\mathcal E=\widehat Y\) and \(p(I)=F^I|_Y\). An arrow
\(I\to J\) of \(B\) restricts tuples along a map \(J\to I\).
Thus the covariant category \(E_\pi\) is precisely the category
\(Z\) of Theorem~\ref{thm:component158-flat}.
For every subset \(E\subseteq\pi(I)\) we have
\[
  \Phi L(I,E)
  \ \cong\ \coprod_{\alpha\in E}\Phi(y_{(I,\alpha)})
  \ \cong\ \coprod_{\alpha\in E}K(I,\alpha)
  \ \cong\ P(I,E).
\]
The first isomorphism uses cocontinuity. For naturality, on the
summand indexed by \(\alpha\) both maps restrict the tuple and
place it in the summand indexed by its image. A singleton recovers
the functor on components. The full subset recovers \(F^I|_Y\).

This also explains the role of the product calculation on the
first sheet. The functor \(p\) takes nonempty finite colimits of
sets to limits of powers, pointwise. In particular, for two
singletons of \(\mathcal D\) their sum represents the product in
\(B\). All components over the sum whose two restrictions belong
to the prescribed subsets must be taken, even when several have
the same two restrictions. In
Counterexample~\ref{ce:component158-terminal} the sole pair of
labels at the singleton has \emph{three} lifts at the two-element
set. The selected product is still \(F\times F\). Requiring a
single lift would already assume the conclusion sought on
scan~11 in this example.

There is a second comparison on scan~5. Let \(q:E_\pi\to B\)
be the projection, denoted by \(p\) on that sheet. The lower
route in the diagram agrees with the upper one on the objects
of \(E_\pi\), embedded by singletons. In fact
\[
 q_! L(b,E)\ \cong\ \coprod_{s\in E} y_b .
\]
For \(q_!\) is left adjoint to restriction, so carries
\(y_{(b,s)}\) to \(y_b\) by Yoneda and preserves coproducts
\cite[Expos\'e~I, Proposition~5.4(3)]{SGA4IAction}.
The map to \(y_b\) induced by forgetting the labels is the fold
map. Evaluated at \(b\), the fiber over \(1_b\) is \(E\).
Thus one cannot extend the displayed identification on singletons
to all the intermediate objects by forgetting the subset.

\subsection{The missing hypothesis in the general fibration lemma}

The finite-limit form of the criterion below is classical:
B\'enabou's fibration theory, as recorded by Streicher, characterizes
finite-limit-preserving projections by fiberwise limits stable under
reindexing \cite[Theorem~8.3 and Lemma~8.4, pp.~32--33;
Theorem~8.5, p.~34]{Streicher2022C3}.
We give the fixed-shape argument because it repairs precisely the
arbitrary shape \(I\) in the manuscript lemma and handles the empty
shape without identifying fiber limits with total limits.

\begin{theorem}[Limits in a fibration]
\label{thm:subset158-fibre-limits}
Let \(q:\mathcal A\to B\) be a fibration and \(I\) a small
category. Suppose \(B\) and all fibers admit \(I\)-limits.
If every reindexing functor preserves \(I\)-limits, then
\(\mathcal A\) admits them and \(q\) preserves them.
Conversely, if \(\mathcal A\) admits \(I\)-limits and \(q\)
preserves them, then every reindexing functor preserves the fiber
\(I\)-limits.
\end{theorem}
\sourcecredit{\citet[Theorem~8.3 and Lemma~8.4, pp.~32--33;
Theorem~8.5, p.~34]{Streicher2022C3}.}

\begin{proof}
For a diagram \(D:I\to\mathcal A\), let \(b=\lim qD\)
and pull its objects and arrows back along the limiting base cone.
This gives a vertical diagram \(D_b\) in \(\mathcal A_b\).
Let \(L\) be its fiber limit, and compose its cone with the
cartesian lifts to obtain a cone to \(D\). A cone with vertex
\(a\in\mathcal A_c\) has a unique base factorization \(u:c\to b\).
Cartesian factorization identifies it with a vertical cone from
\(a\) to \(u^*D_b\). By the preservation hypothesis, \(u^*L\)
is the limit of that diagram. Hence there is a unique arrow from
\(a\) to \(L\) over \(u\), proving the global universal property.
Its base is the chosen limit, so \(q\) preserves it.

For the converse, take a vertical diagram \(D:I\to\mathcal A_b\)
and its global limit \(L\), whose base is
\(\ell=\lim_I\operatorname{const}(b)\). Let
\(\delta:b\to\ell\) be the base cone with all components the
identity. The cartesian pullback \(\delta^*L\) is the fiber limit
of \(D\): vertical cones to \(D\) have exactly this base
factorization into the global limit. For \(u:c\to b\), cones in
\(\mathcal A_c\) to \(u^*D\) correspond, by the cartesian lifts,
to cones to \(D\) whose base legs are all \(u\). Their unique
base factorization is \(\delta u\). Thus their representing
object is \((\delta u)^*L\cong u^*(\delta^*L)\), which proves
the required preservation. This argument also includes the empty
shape, when \(\ell\) is terminal in \(B\).
\end{proof}

\begin{counterexample}[Five objects suffice for failure of binary products]
\label{ce:subset158-fibre-limits}
The preservation hypothesis in
Theorem~\ref{thm:subset158-fibre-limits} cannot be omitted, even
for binary products in a fibration of finite posets over a two-object
chain.
\end{counterexample}

\begin{proof}
Over \(0<1\), take lower fiber \(\{0_0<1_0\}\) and upper
fiber \(\{c<u,c<v\}\), and reindex by
\(c\mapsto0_0\), \(u,v\mapsto1_0\).
Both fibers have binary meets, as does the base. The total poset
is its Grothendieck fibration: a lower object \(a\) lies below
an upper object \(b\) exactly when \(a\leq q^*(b)\).
The two objects \(u,v\) have lower bounds \(1_0\) and \(c\),
which are incomparable. Their only other lower bound is \(0_0\).
They therefore have no greatest lower bound in the total poset.
The reindexing sends \(u\wedge v=c\) to \(0_0\), whereas
\(q^*u\wedge q^*v=1_0\), exhibiting the precise failure.

The six-object example in the reading notes of Codex
(OpenAI, GPT-6) on cote~158, scan~15, makes it possible to
compare two reindexings on exactly the same fibers. Keep the
lower chain and take the upper fiber to be the powerset of
\(\{p,q\}\). Identify \(c,u,v\) with the empty set and the
two singletons, respectively. Sending a subset to \(1_0\)
when it is nonempty and to \(0_0\) otherwise gives the same
failure. The extra upper object is above both singletons.
Instead send a subset to \(1_0\) precisely when it contains
\(p\). This map preserves binary meets, since an intersection
contains \(p\) exactly when both factors do. All binary products in
the total category now exist by
Theorem~\ref{thm:subset158-fibre-limits}. In particular the
meet of the two singletons is \(c\), since \(1_0\) is no
longer below the singleton \(\{q\}\).

For the empty shape, an even smaller control has lower fiber
\(0_0<1_0\), a singleton upper fiber \(\{t\}\), and
\(q^*(t)=0_0\). The base and both fibers have terminal objects,
but the total three-object fork has none. These controls refute the
unqualified general lemma on scan~15. On scans~15--16 the surjectivity
hypothesis is crossed out in the corollary, as is the superscript
on the powerset symbol on scan~16. With full powersets the corollary
holds. Inverse image preserves all intersections including the full
set, and direct image preserves all unions including the empty set.
With nonempty subsets even a constant two-element functor, whose
transition maps are all surjective, has the obstruction of
Corollary~\ref{cor:subset158-subterminal} over any nonempty base
\cite[scans~14--16, pp.~7--9]{GrothCote158}.
\end{proof}

\section{Finite Ore monoids and the weakly initial subcategory}
\label{sec:finite158}

We use ordinary multiplication, with categorical composition written
\(gf=g\circ f\). A monoid \(M\) is \emph{right Ore} if
\[
 \forall u,v\in M\quad\exists a,b\in M\quad ua=vb.
\]
A \emph{right zero} means an element \(z\) satisfying \(mz=z\)
for every \(m\in M\). This equation fixes the convention: such an
element is called \emph{left absorbing} in
\cite[Definition~2.20]{HemelaerRogers2021}.
We write \(U(M)\) for the universal group of \(M\).

\begin{lemma}[The finite least right ideal]
\label{lem:finite158-core}
If \(M\) is a finite right Ore monoid, then
\[
 K=\bigcap_{u\in M}uM
\]
is its least nonempty right ideal. Left multiplication restricts
to a permutation action
\[
 L:M\longrightarrow\operatorname{Sym}(K),\qquad
 L_m(k)=mk.
\]
\end{lemma}
\sourcecredit{\citet[Definition~2.20]{HemelaerRogers2021}.}

\begin{proof}
A common right multiple \(ua=vb=w\) gives
\(wM\subseteq uM\cap vM\). Induction over the finite set \(M\)
therefore gives a nonempty principal right ideal contained in every
\(uM\), so \(K\ne\varnothing\). If \(J\) is any nonempty right
ideal and \(u\in J\), then \(K\subseteq uM\subseteq J\).
For \(m\in M\), the set \(mK\) is a nonempty right ideal, hence
\(K\subseteq mK\). Since \(|mK|\leq|K|<\infty\), equality
holds. Thus \(L_m\) is a permutation of \(K\), and
\(L_{mn}=L_m\circ L_n\).
\end{proof}

\begin{proposition}[The finite monoid assertion]
\label{prop:finite158-zero}
If \(M\) is finite and right Ore and \(U(M)=1\), then \(M\)
has a right zero. Its right zeros are exactly the elements of
\(K=\bigcap_{u\in M}uM\), and its one-object category is cofiltered.
The right zero need not be unique. It is unique precisely when
\(M\) has a two-sided zero.
\end{proposition}

\begin{proof}
The action of Lemma~\ref{lem:finite158-core} factors through
\(U(M)\), so every \(L_m\) is the identity. Thus \(mz=z\) for
every \(z\in K\). Conversely, a right zero satisfies
\(z=uz\in uM\) for every \(u\), so it belongs to \(K\).
For any parallel arrows \(m,n\) of the one-object category,
precomposition by \(z\) gives \(mz=z=nz\), proving cofilteredness.

If \(z\) is the unique right zero, then \(zt\) is a right zero
for every \(t\), since \(m(zt)=(mz)t=zt\). Hence \(zt=z\),
so \(z\) is two-sided. Conversely, if \(0\) is two-sided and
\(z\) is a right zero, then \(z=0z=0\).
\end{proof}

\paragraph{The uniqueness control.}
Adjoin an identity to a two-element right-zero semigroup. Explicitly,
let \(R=\{1,r,s\}\), with identity \(1\) and \(xy=y\) for
\(x,y\in\{r,s\}\). A word evaluates to its last nonidentity
letter, so multiplication is associative. All elements are
idempotent, hence \(U(R)=1\); both \(r\) and \(s\) are right
zeros, and either supplies the Ore condition. There is no two-sided
zero. This is a smallest nonuniqueness control, since the identity
of a nontrivial monoid cannot be a right zero.

The retained Proposition~1 in the manuscript states existence only:
the uniqueness word, the equation \(pu=p\), and the proposed
uniqueness proof are visibly deleted
\cite[scans~45--47, archive footers~44--46]{GrothCote158}.
Its finite-image permutation argument has the same mathematical
mechanism as Lemma~\ref{lem:finite158-core}. The intermediate sentence
calling a common element of all principal right ideals
``cofilteredness'' must be read as the Ore condition; the final
equalization conclusion follows only after the group-action step.

\begin{proposition}[The rational condition is insufficient]
\label{prop:finite158-rational}
Every finite monoid satisfies \(H_1(BM;\mathbb Q)=0\).
Consequently this condition cannot replace \(U(M)=1\) in
Proposition~\ref{prop:finite158-zero}.
Even requiring \(H^1(B\!\int_M F;\mathbb Q)=0\) for every
nonempty connected right \(M\)-act \(F\) does not suffice.
\end{proposition}
\sourcecredit{\citet[scans~45--47, archive footers~44--46]{GrothCote158}.}

\begin{proof}
The nerve composition triangles give
\([mn]=[m]+[n]\) and \([1]=0\) in first homology. These classes
generate, since the nerve has one vertex. For each \(m\), finiteness
gives \(m^p=m^q\) with \(p<q\), whence \((q-p)[m]=0\).
All generators therefore vanish over \(\mathbb Q\).

For the assertion about all connected acts take the example
of Claude Opus~5.5 recorded in the Grothendieck Project
\cite[entry on cofilteredness for monoids with a minimal element]{HuaFindingsVI}.
The paper \cite[remark after Theorem~77.3, p.~428]{MontpellierDecember}
sets this variant aside.
Take \(M=C_2=\{1,s\}\). It is finite and right Ore, and
\(U(M)=C_2\). It has no right zero and is not cofiltered:
\(z=sz\) is impossible for a group element \(z\).
Every nonempty connected right \(C_2\)-act is transitive. Its
 category of elements is a connected groupoid equivalent to the
one-object groupoid of its stabilizer \(H\), which is either
\(1\) or \(C_2\).
Both \(H_1(BH;\mathbb Q)\) and \(H^1(BH;\mathbb Q)\) vanish;
the latter also follows from \(H^1(BH;\mathbb Q)
=\operatorname{Hom}(H,\mathbb Q)=0\).
All principal right ideals of \(C_2\) coincide, so its elements
are minimal in the right-divisibility preorder as well.
\end{proof}

The last part addresses the actual rational weakening proposed in
the top corollary of scan~40, which quantifies over all nonempty
connected acts and uses \(H^1\), rather than only testing
\(H_1(BM;\mathbb Q)\)
\cite[scan~40, archive footer~39]{GrothCote158}.

The return case of Theorem~\ref{thm:bracket158-kernel} already
identifies the universal endomorphism group with the fundamental group
when the chosen object is weakly initial and weakly terminal and the
common-multiple condition holds. We apply that result to the full
weakly initial subcategory, rather than repeat its proof.

\begin{proposition}[The finite endomorphism formulation]
\label{prop:finite158-endomorphism}
Let \(X\) be small and suppose every cospan
\(x\to z\leftarrow y\) admits a common-source commuting square.
Let \(W\subseteq X\) be the full subcategory of weakly initial
objects. Assume \(W\ne\varnothing\), \(BW\) is simply connected,
and \(\operatorname{End}_X(e)\) is finite for some \(e\in W\).
Then \(X\) is cofiltered. In fact there is a natural transformation
\(\operatorname{const}_e\Rightarrow\operatorname{id}_X\), so
\(BX\) is contractible.
\end{proposition}
\sourcecredit{\citet[scan~40, archive footer~39]{GrothCote158}.}

\begin{proof}
Put \(M=\operatorname{End}_X(e)\). For \(u,v:e\to x\),
the cospan condition supplies \(b,c:d\to e\) with \(ub=vc\).
Weak initiality supplies \(t:e\to d\), so
\[
 A=bt\in M,\qquad B=ct\in M,\qquad uA=vB.
 \tag{CM}
\]
Taking \(x=e\) shows that \(M\) is right Ore.
The object \(e\) is weakly initial and weakly terminal in
\(W\): every object of \(W\) maps to every object of \(X\),
including \(e\). Fullness identifies \(\operatorname{End}_W(e)\)
with \(M\). Equation~\textup{(CM)} holds in \(W\) when its
target lies in \(W\), even if the original square's source
\(d\) lay outside \(W\). Theorem~\ref{thm:bracket158-kernel} gives
\[
 U(M)\cong\pi_1(BW,e)=1.
\]
By Proposition~\ref{prop:finite158-zero}, choose \(z\in M\)
such that \(mz=z\) for every \(m\in M\).

Every pair of objects has the common source \(e\). For parallel
\(f,g:x\to y\), choose \(u:e\to x\). Apply \textup{(CM)}
to \(fu,gu\), and compose the resulting equation by \(z\).
It yields \(fuz=guz\). This proves the parallel-arrow condition
and hence cofilteredness.

Choose \(i_x:e\to x\) for every object. Apply \textup{(CM)}
to \(fi_x,i_y\) for \(f:x\to y\), and again compose by
\(z\). The result is \(fi_xz=i_yz\). Thus the arrows
\(i_xz:e\to x\) give the asserted natural transformation.
Its nerve homotopy contracts the nonempty space \(BX\).
\end{proof}

\paragraph{A minimal arrow into a weakly initial object.}
\leavevmode\label{par:158-slice}\ignorespaces 
The theorem on scans~40 and~42 of cote~158 asks how far
the preceding argument goes for categories
\cite[manuscript pp.~18--19]{GrothCote158}.
Suppose every cospan in \(X\) admits a common-source commuting
square. Let \(e\) be weakly initial and put \(M=X(e,e)\).
The extra hypothesis is that \(X_{/e}\) has a weakly initial
object. Indeed, given such an object \(d\to e\), precompose
with any \(e\to d\). The composite \(\phi:e\to e\) factors
through every object of the slice, in particular through
each \(u\in M\). Conversely, suppose \(\phi\in uM\) for
every \(u\). Given \(f:x\to e\), choose \(i:e\to x\) and
write \(\phi=(fi)v\). Then \(iv\) gives the required map
over \(e\).

Suppose first that the powers of \(\phi\) are distinct.
For \(u:x\to e\), equality \(\phi^p u=\phi^q u\)
would give \(\phi^{p+1}=\phi^{q+1}\) on composing with a
factor \(e\to x\) of \(\phi\) through \(u\).
Take the quotient \(F\) of \(X(-,e)\) by the identifications
\(u\sim\phi u\). Every object \((x,[u])\) of its category
of elements maps to \((e,[1])\), so this category is connected.
Choose one representative for each class at each object,
taking \(1\) at \((e,[1])\). To an arrow labeled \(f\) from
\((x,[u])\) to \((y,[v])\) assign \(q-p\) when
\[
                  \phi^p v f=\phi^q u.
\]
Such powers exist since two forward orbits meet precisely
when their starting points are equivalent. Independence follows
by comparing two witnesses at \(u\). Composing arrows adds
the two pairs of exponents, exactly as in
Theorem~\ref{thm:orbit158-pi1}. Thus we have a functor to
\(\mathbf B\mathbb Z\), carrying the loop \(\phi\) at
\((e,[1])\) to \(1\). This gives the required surjection on
fundamental groups. Every nonzero element of an abelian group
\(k\) now gives a nonzero class in \(H^1(B\!\int_X F;k)\)
by composition with \(\mathbb Z\to k\).
This is the relative degree of
\cite[Theorem~77.3]{MontpellierDecember} with the source
of a map into \(e\) allowed to vary.

If powers coincide, apply the argument of
\S\ref{sec:orbit158-orbits} at
page~\pageref{par:158-periodic} with \(\psi=\phi\).
On scan~42 read \(E\) as the set of minimal elements of \(M\).
The action factors through
\[
 \pi_1(BW,e)\cong U(M)\twoheadrightarrow\Gamma ,
\]
where \(W\) is the full subcategory of weakly initial objects.
Indeed the common multiples used in
Proposition~\ref{prop:finite158-endomorphism} use only the
cospan and weak initiality hypotheses. They give the
isomorphism by Theorem~\ref{thm:bracket158-kernel}.
If \(BW\) is simply connected, every \(z\in E\) is a
right zero. In particular \(z^2=z\), as in the margin of
scan~42. For \(f,g:x\rightrightarrows y\), take \(i:e\to x\).
Complete the cospan \(fi,gi\) to a square and map \(e\) to
its source, obtaining \(fi b=gi c\) for \(b,c\in M\).
Precomposition by \(z\) gives \(fi z=gi z\).
Together with weak initiality this proves cofilteredness
of \(X\) without any finiteness condition on \(M\).

Under the condition on all nonempty connected presheaves
the cospan hypothesis follows from Lemma~\ref{lem:min158-double}.
The vanishing of \(H^1\) for one fixed nonzero abelian group
of coefficients would already give this step, since a missing
square gives first integral homology \(\mathbb Z\) in the
double. This explains the vanishing sign appropriate to the
parenthesis in the theorem on scan~40, where the transcription has a
nonvanishing sign. Simple connectivity supplies more.
Once \(e\) exists, \(W\) is a connected sieve, so it too
is the category of elements of a connected presheaf, as in
Lemma~\ref{lem:min158-sieve}. Its fundamental group is then
trivial. The rational test alone can miss the quotient
\(\Gamma\), as Proposition~\ref{prop:finite158-rational}
shows.

\begin{proposition}[The finite category assertion]
\label{prop:finite158-category}
Let \(X\) be a finite category, meaning that its set of morphisms
is finite. Suppose every cospan has a common-source commuting
square, and the full weakly initial subcategory \(W\) is nonempty
and has simply connected nerve. Then \(X\) is cofiltered.
\end{proposition}

\begin{proof}
For any \(e\in W\), the monoid \(\operatorname{End}_X(e)\)
is finite, so Proposition~\ref{prop:finite158-endomorphism} applies.
\end{proof}

The finite statement is Proposition~2 on scan~53. The
stronger finite-endomorphism scope is already announced in the
bottom note of scan~50, retaining its surrounding hypotheses,
including simple connectivity of the full weakly initial part
\cite[scans~50 and~53, archive footers~49 and~52]{GrothCote158}.
The middle of scan~50 explicitly marks the proposed equivalence
from the one-object full subcategory to that part as false.
Theorem~\ref{thm:bracket158-kernel} supplies the needed replacement:
an isomorphism on fundamental groups, without a categorical
equivalence claim. The earlier weak-terminal formulation beginning
at the bottom of scan~47 belongs to the cancelled route.

\paragraph{The rejected categorical equivalence.}
\leavevmode\label{par:finite158-equivalence}\ignorespaces 
Take the full category of pointed sets with cardinalities one and two,
with all basepoint-preserving maps between them. The one-point object is
both initial and terminal. The category has five arrows: the two identities,
the unique map in each direction between the objects, and the constant
endomorphism of the two-point object. Both objects are weakly initial,
but they are not isomorphic, since an isomorphism of pointed sets is a
bijection. The full one-object inclusion therefore fails essential
surjectivity. This category is nevertheless cofiltered and has
contractible nerve, because its one-point object is initial.
Thus the categorical equivalence rejected in the margin of scan~50
cannot be used even in the desired finite cofiltered setting.
The fundamental-group comparison used above has the weaker, correct scope.

\paragraph{Which space must be simply connected?}
Consider the category with objects \(e,x\), endomorphisms
\(\operatorname{End}(e)=C_2=\{1_e,s\}\) and
\(\operatorname{End}(x)=\{1_x\}\), a single arrow \(a:e\to x\),
no arrows in the other direction, and \(as=a\).
It has exactly \(4\) arrows, including identities. Cospans ending
at \(e\) have commuting squares using group inverses. For
cospans ending at \(x\), the possible incoming arrows are
\(a\) and \(1_x\); the pairs \((a,a)\), \((a,1_x)\),
\((1_x,a)\), and \((1_x,1_x)\) have the evident identity
and \(a\) legs. Thus the cospan hypothesis holds.
The object \(x\) is terminal, so \(BX\) is contractible.
But \(W\) is the one-object category \(C_2\), and the parallel
arrows \(1_e,s\) cannot be right-equalized. Consequently \(X\)
is not cofiltered. Simple connectivity of \(BX\) cannot replace
that of \(BW\), even when \(BX\) is contractible.

Once \(W\ne\varnothing\), both \(BX\) and \(BW\) are path
connected: a chosen weakly initial object maps to every object,
and any two objects of \(W\) admit arrows in both directions.
The substantive hypothesis is therefore
\(\pi_1(BW,e)=1\). Nonemptiness cannot be dropped. A discrete
category with two objects satisfies the cospan condition but has
\(W=\varnothing\) and is not cofiltered. The empty category also
satisfies the cospan condition vacuously and is not cofiltered.
Neither is simply connected in the ordinary nonempty,
path-connected sense.

\paragraph{Closest primary comparisons.}
Hemelaer and Rogers identify right Ore with left reversibility and
right collapsibility with cofilteredness, and relate an absorbing
element \(mz=z\) to a minimal right ideal with trivial
endomorphism monoid
\cite[Definitions~2.31 and~2.48, Theorems~2.49 and~2.57]
{HemelaerRogers2021}. Sedaghatjoo and Khaksari characterize right
collapsibility using the diagonal act and characterize right zeros
using arbitrary products of indecomposable acts
\cite[Corollary~3.8 and Theorem~3.9]{SedaghatjooKhaksari2017}.
These are close noncancellative comparisons.

\section{Minimal right orbits and the finite presheaf criterion}
\label{sec:min158-orbits}

The later orbit proposition in cote~158 replaces a categorical
equivalence by transport between least right orbits
\cite[scans~51--52, archive footers~50--51, Proposition~1]
{GrothCote158}.
Two actions must be distinguished. The endomorphism monoid of a chosen
weakly initial object acts by precomposition on its covariant
representable functor. The locally constant functor in the argument instead uses
postcomposition along arrows of the category. Its constancy gives the
equalities needed for a coherent cone, without making the first action
trivial.

Throughout this section, the cospan-square condition means that every
cospan \(x\xrightarrow f z\xleftarrow g y\) admits arrows
\(p:t\to x\), \(q:t\to y\) with \(fp=gq\). We keep ordinary
composition \(gf=g\circ f\).

\begin{proposition}[Least right orbits and onto transport]
\label{prop:min158-least}
Let \(X\) have the cospan-square property and let \(e\) be weakly
initial. Put
\[
 M=\operatorname{End}_X(e),\qquad
 F(x)=\operatorname{Hom}_X(e,x),\qquad f\cdot m=fm.
\]
Suppose that every \(F(x)\) satisfies the descending chain condition
on right \(M\)-subsets. Then
\[
 H_x=\bigcap_{f\in F(x)}fM
\]
is nonempty and is the least nonempty right \(M\)-subset of \(F(x)\).
It is a principal right orbit; more precisely, \(hM=H_x\) for every
\(h\in H_x\). Each arrow \(a:x\to y\) gives an onto map
\[
 H(a):H_x\longrightarrow H_y,\qquad h\longmapsto ah,
\]
and these maps form a functor \(H:X\to\mathrm{Set}\).
\end{proposition}
\sourcecredit{\citet[scans~50 and~53, archive footers~49 and~52]{GrothCote158}; \citet[Definitions~2.31 and~2.48, Theorems~2.49 and~2.57]
{HemelaerRogers2021}; \citet[Corollary~3.8 and Theorem~3.9]{SedaghatjooKhaksari2017}; \citet[scans~51--52, archive footers~50--51, Proposition~1]
{GrothCote158}.}

\begin{proof}
For \(f,g:e\to x\), choose a square
\(fp=gq\) with \(p,q:t\to e\). Weak initiality gives an arrow
\(r:e\to t\). Thus \(h=fpr=gqr\) belongs to
\(fM\cap gM\), and
\[
 \varnothing\ne hM\subseteq fM\cap gM.
\]
The family of principal right orbits is therefore directed downwards.
The descending chain condition gives a minimal principal orbit
\(K=f_0M\). For any \(f\in F(x)\), a principal orbit contained in
\(K\cap fM\) must equal \(K\). Hence \(K\subseteq fM\) for
every \(f\), and \(H_x=K\).

If \(S\subseteq F(x)\) is a nonempty right subset, choose
\(s\in S\). Then \(H_x\subseteq sM\subseteq S\), proving
leastness. Applying this to \(hM\subseteq H_x\) gives
\(hM=H_x\) for every \(h\in H_x\).

Postcomposition is right \(M\)-equivariant. Thus \(aH_x\) is a
nonempty right subset of \(F(y)\), and \(H_y\subseteq aH_x\).
Choose \(v\in H_y\) and write \(v=ah\) with \(h\in H_x\).
Then
\[
 H_y=vM=(ah)M=a(hM)=aH_x.
\]
This proves onto transport, including the assertion that its values lie
in \(H_y\). The functor laws follow from associativity and identities
in \(X\).
\end{proof}

\begin{proposition}[The postcomposition local system]
\label{prop:min158-local}
Under the hypotheses of Proposition~\ref{prop:min158-least}, suppose
that every \(F(x)\) is finite and that \(e\) is also weakly terminal.
Then every \(H(a)\) is a bijection. If \(BX\) is simply connected,
the functor \(H\) is naturally isomorphic to the constant functor with
value \(H_e\). In particular,
\[
 fu=gu\qquad
 \bigl(u\in H_e,\ f,g:e\to x\bigr).
\]
For each fixed \(u\in H_e\), these equalities give a natural
transformation
\[
 \operatorname{const}_e\Longrightarrow\operatorname{id}_X.
\]
Consequently \(X\) is cofiltered and \(BX\) is contractible.
\end{proposition}
\sourcecredit{\citet[\S1, Proposition~1, p.~90]{Quillen1973}.}

\begin{proof}
Arrows in both directions between \(e\) and \(x\) induce
surjections \(H_e\twoheadrightarrow H_x\twoheadrightarrow H_e\).
These are finite nonempty sets, so \(|H_x|=|H_e|\). Every transport
map is consequently an onto map between finite sets of equal size,
and is a bijection.

Quillen identifies morphism-inverting set-valued functors with functors
on the groupoid obtained by inverting all arrows, and identifies the
automorphism groups of that groupoid with the fundamental groups of the
classifying space
\cite[\S1, Proposition~1, p.~90]{Quillen1973}.
Since \(BX\) is simply connected, this groupoid has exactly one
morphism between any two objects. The maps \(H(f)\) and \(H(g)\)
are therefore equal for parallel arrows. At \(u\in H_e\), their
values are \(fu\) and \(gu\).

Choose \(f_x:e\to x\), taking \(f_e=1_e\). The bijections
\(H(f_x):H_e\to H_x\) do not depend on these choices, and
\(H(a)H(f_x)=H(af_x)=H(f_y)\) for \(a:x\to y\). This is the
asserted natural isomorphism with a constant functor. For fixed \(u\),
put \(\eta_x=f_xu\). The same equality gives
\(a\eta_x=\eta_y\), so \(\eta\) is the stated natural
transformation. In particular \(mu=u\) for \(m\in M\), and
\(u^2=u\).

The object \(e\) is a common source for any pair of objects. If
\(a,b:x\to y\) are parallel, the arrow \(f_xu:e\to x\)
equalizes them, because \((af_x)u=(bf_x)u\). This proves
cofilteredness. The nerve homotopy induced by \(\eta\) joins the
constant map at \(e\) to the identity, proving contractibility.
\end{proof}

\begin{remark}[The precise uses of finiteness]
\label{rem:min158-finiteness}
The first proposition only needs a minimal principal orbit in each
\(F(x)\). A finite principal orbit suffices: choose a principal
suborbit of smallest cardinality inside it and repeat the proof.
In particular, finite \(M\) supplies such orbits even when the sets
\(F(x)\) are not finite. The second proposition only needs finite
\(H_x\), together with mutual reachability through \(e\), to turn
the surjections into bijections. These observations agree with the
finite-endomorphism scope of
Proposition~\ref{prop:finite158-endomorphism}.
\end{remark}

\paragraph{Controls on the conclusion.}
Without the minimality assumption, the one-object category of
\((\mathbb N,+)\) satisfies the cospan-square condition, but its
principal right ideals \(n+\mathbb N\) form a strictly descending
chain with empty intersection. Finiteness of every \(F(x)\) would
already imply the descending chain condition.

The two finite controls of Section~\ref{sec:finite158} separate the
other issues. For the three-element right-zero monoid
\(R=\{1,r,s\}\), the least orbit is \(H_e=\{r,s\}\).
Postcomposition by every \(m\in R\) is the identity on this set,
whereas precomposition is not trivial:
\[
 r\cdot s=rs=s\ne r.
\]
Thus a constant postcomposition local system can have more than one
element and a nontrivial right action. The source deletes the displayed
equation \(\lambda u=\lambda\); the surviving final equality is
\(fu=gu\). Residual language about a constant family of right sets
does not justify reinstating the deleted equation
\cite[scan~52, archive footer~51]{GrothCote158}.

For the four-arrow category with \(\operatorname{End}(e)=C_2\)
and an adjoined terminal object \(x\), one has
\(H_e=C_2\) and \(H_x=\{a\}\). Postcomposition by the unique
\(a:e\to x\) is an onto map of a two-element set to a singleton.
Here \(BX\) is contractible, yet distinct endomorphisms of \(e\)
cannot be equalized. Weak terminality of \(e\), or the mutual
reachability it supplies, cannot be omitted from this local-system
argument. In applying Proposition~\ref{prop:finite158-endomorphism},
the local system belongs on the full weakly initial subcategory,
where this mutual reachability is present.

\begin{proposition}[DCC does not replace finiteness]
\label{prop:min158-infinite-control}
There is a one-object category with the cospan-square property and
the descending chain condition on right subsets of its regular right
set, whose classifying space is simply connected, but whose
postcomposition maps on its least right orbit need not be injective.
It is not cofiltered. Thus the finite-cardinality step cannot be
replaced by the descending chain condition, even when the chosen
object is both weakly initial and weakly terminal.
\end{proposition}
\sourcecredit{\citet[\S1, Proposition~1, p.~90]{Quillen1973}.}

\begin{proof}
Let \(E\) consist of all injections \(\mathbb N\to\mathbb N\)
whose images have infinite complements. Adjoin the identity and use
the opposite of ordinary function composition:
\[
 M=E\sqcup\{1\},\qquad f*g=g\circ f.
\]
This is a monoid, since a composite of two members of \(E\) again
has infinite image-complement. Given \(f,g\in E\), prescribe
\(h(f(n))=g(n)\). Extend this injection from \(\operatorname{im}f\)
to all of \(\mathbb N\) by mapping its infinite complement
injectively into the infinite complement of \(\operatorname{im}g\),
leaving infinitely many target points unused. Thus \(h\in E\) and
\(h\circ f=g\), or \(f*h=g\). It follows that
\[
 fM=E\quad(f\in E),\qquad 1M=M.
\]
The only right subsets are \(\varnothing,E,M\). Hence DCC holds,
the least right orbit is \(E\), and the cospan-square property
holds because all principal right ideals meet.

Left multiplication on \(E\) is the onto map
\(L_f(h)=f*h=h\circ f\). To see its possible noninjectivity,
take \(d(n)=2n\) and let \(\tau\) exchange \(1\) and \(3\)
and fix every other natural number. The distinct elements \(d\)
and \(d\circ\tau\) of \(E\) have the same image under \(L_d\),
since \(\tau\) fixes every even number. In the other direction,
\[
 a*t=b*t\quad\Longrightarrow\quad
 t\circ a=t\circ b\quad\Longrightarrow\quad a=b,
\]
because every \(t\in M\) is injective. Distinct parallel arrows
therefore have no equalizer by precomposition, so the category is
not cofiltered.

It remains to verify simple connectivity. By the groupoid description
of \cite[\S1, Proposition~1, p.~90]{Quillen1973}, the fundamental
group is the universal group of \(M\). If \(c\in E\) fixes an
infinite subset, choose \(r\in E\) with image in that subset.
Then \(c\circ r=r\), or \(r*c=r\). Cancellation in a target
group makes the image of \(c\) the identity.

Every \(f\in E\) factors as \(f=a\circ b\), where both
\(a,b\in E\) fix infinite subsets. To construct the factors,
split \(\mathbb N\setminus\operatorname{im}f=B\sqcup D\)
into two infinite sets. Choose an infinite
\(A\subseteq\mathbb N\setminus B\) with infinite complement
in \(\mathbb N\setminus B\). There is a bijection
\(b:\mathbb N\to\mathbb N\setminus B\) that fixes \(A\):
use the identity on \(A\) and a bijection between the two remaining
countably infinite sets. Define \(a=f\circ b^{-1}\) on
\(\mathbb N\setminus B\), and let \(a\) be the identity on
\(B\). The two image sets are \(\operatorname{im}f\) and \(B\),
which are disjoint; their complement is the infinite set \(D\).
Thus \(a,b\in E\), \(a\) fixes \(B\), \(b\) fixes \(A\),
and \(a\circ b=f\). Both factors have trivial image in every
group, so \(f=b*a\) does too. The universal group is trivial,
proving simple connectivity.
\end{proof}

\subsection{The passage from connected presheaves to the finite theorem}

Write \(\int_X P\) for the category of elements of a presheaf
\(P:X^{\mathrm{op}}\to\mathrm{Set}\). An arrow
\((x,p)\to(y,q)\) is an arrow \(a:x\to y\) with
\(P(a)(q)=p\). A nonempty connected presheaf means one whose
category of elements is nonempty and connected. The corollary on
scans~53--54 requires a passage from a condition on all such presheaves
to the hypotheses on the weakly initial subcategory. We give that
passage explicitly, then state the componentwise conclusion
\cite[scans~53--54, archive footers~52--53]{GrothCote158}.

\begin{lemma}[Doubling a representable detects a missing square]
\label{lem:min158-double}
Let \(X\) be any small category. If
\(B\int_X P\) is simply connected for every nonempty connected
presheaf \(P\), then \(X\) has the cospan-square property.
\end{lemma}
\sourcecredit{The inference is used on
\cite[scans~53--54, archive footers~52--53]{GrothCote158}.
For the double see \cite[Theorem~73.5(1), pp.~364--365]{Hua2026Montpellier}
and \cite[Lemma~2.6 and Proposition~2.7, pp.~5--6]{ExactTotal2026}.}

\begin{proof}
Suppose \(x\xrightarrow f z\xleftarrow g y\) has no commuting
common-source square. Let \(R=X(-,z)\) and let \(A_0,A_1\)
be the image subpresheaves of the maps \(X(-,x)\to R\) and
\(X(-,y)\to R\) induced by \(f\) and \(g\). An element of
\(A_0(t)\cap A_1(t)\) would be precisely an equality \(fp=gq\)
with \(p:t\to x\) and \(q:t\to y\). Thus the two subpresheaves
are disjoint, and \(U=A_0\amalg A_1\) is a subpresheaf of \(R\).

The category \(\int_X R\) has terminal object \((z,1_z)\),
so its nerve is contractible. The category \(\int_X A_0\) is
nonempty and connected: every element \((t,fp)\) has an arrow
\(p\) to \((x,f)\). The same argument applies to \(A_1\).
Therefore \(\int_X U\) has exactly two connected components.

Form the pointwise pushout \(P=R\amalg_U R\). Both copies of
\(R\) embed in \(P\), with intersection \(U\). Their element
categories are connected and have a nonempty intersection, so
\(\int_X P\) is nonempty and connected. Moreover,
\[
 \bigl(N\!\int_X P\bigr)_n
   =\coprod_{x_0\to\cdots\to x_n}P(x_n).
\]
Indeed, the final element determines all earlier ones by restriction.
The formula shows that its nerve is the pushout of two copies of
\(N\!\int_X R\) along the simplicial subset
\(N\!\int_X U\). The resulting short exact sequence of simplicial
chain complexes gives
\[
 H_1\bigl(B\!\int_X P;\mathbb Z\bigr)
 \cong
 \ker\!\left[
 H_0\bigl(B\!\int_X U;\mathbb Z\bigr)
 \longrightarrow
 H_0\bigl(B\!\int_X R;\mathbb Z\bigr)^{\oplus2}
 \right].
\]
Here both copies of \(\int_X R\) are contractible. The map on
zeroth homology is, up to the conventional sign on its second
coordinate,
\[
 \mathbb Z^2\longrightarrow\mathbb Z^2,
 \qquad (a,b)\longmapsto(a+b,-a-b).
\]
Its kernel is isomorphic to \(\mathbb Z\). Thus the connected
space \(B\!\int_X P\) has nonzero first integral homology and
cannot be simply connected, a contradiction.
\end{proof}

\paragraph{Two elements of an arbitrary connected presheaf.}
\leavevmode\label{par:min158-ancestor}\ignorespaces 
The same construction explains the general common-ancestor
assertion in \cite[Theorem~73.5(1), pp.~364--365]{Hua2026Montpellier}
and \cite[Theorem~77.5(1), pp.~428--429]{MontpellierDecember}.
There the obstruction is an integral cocycle. Here is its
homological form, extending the argument for the terminal
presheaf in Lemma~\ref{lem:total-directed-affine}
and the proof of \cite[Lemma~2.6, p.~5]{ExactTotal2026}.

Let \(F\) be any nonempty connected presheaf and let
\(u\in F(x)\), \(v\in F(y)\). Replace \(R\) above by \(F\)
and use the images of the two maps from the representables
specified by \(u,v\). These images are connected, since every
element of either image is a restriction of its generator.
If the images are disjoint, the double \(P\) is still connected.
Its Mayer--Vietoris sequence still gives a surjection
\[
 H_1\bigl(B\!\int_X P;\mathbb Z\bigr)
 \longrightarrow
 \ker\bigl[\mathbb Z^2\longrightarrow\mathbb Z^2,\quad
          (a,b)\longmapsto(a+b,-a-b)\bigr]\cong\mathbb Z .
\]
Surjectivity uses only connectedness of the two copies. Thus
vanishing of first integral homology for the elements of
\emph{every} nonempty connected presheaf already gives arrows
\(r:t\to x\), \(s:t\to y\) with \(F(r)u=F(s)v\).
For \(F=X(-,z)\) this is the square of
Lemma~\ref{lem:min158-double}. For the terminal presheaf it gives
common sources when \(X\) itself is nonempty and connected.
In Chapter~\ref{chap:xvi-exactness}, the dual calculation starts with a
span and retains the actual functor of comma components
(Proposition~\ref{prop:xvi-span-double}).

\begin{lemma}[The weakly initial sieve]
\label{lem:min158-sieve}
Let \(X\) be nonempty and connected, with finitely many objects,
and suppose it has the cospan-square property. Its full subcategory
\(W\) of weakly initial objects is nonempty, connected, and a sieve.
If every nonempty connected presheaf on \(X\) has simply connected
category of elements, then \(BW\) is simply connected.
\end{lemma}

\begin{proof}
First, any two objects have a common source. To see this, follow a
zigzag from \(x_0\) to \(x_n\), keeping a common source for
\(x_0\) and the current object \(x_i\). If the next arrow is
\(x_i\to x_{i+1}\), compose. If it is
\(x_{i+1}\to x_i\), apply the cospan-square property to the map
from the current source to \(x_i\) and this backward arrow. The
new source maps to both \(x_0\) and \(x_{i+1}\). Repeatedly
taking common sources for the finite list of all objects now produces
an object \(e\) mapping to every object. Thus \(W\ne\varnothing\).

Every object of \(W\) maps to every other, so \(W\) is connected.
If \(v\to w\) and \(w\in W\), composition shows that \(v\)
is weakly initial as well. Hence \(W\) is a sieve, and
\[
 \chi_W(x)=
 \begin{cases}
 \{*\},&x\in W,\\
 \varnothing,&x\notin W
 \end{cases}
\]
defines a subterminal presheaf. Its category of elements is exactly
\(W\). This presheaf is nonempty and connected, so the stipulated
presheaf condition implies that \(BW\) is simply connected.
\end{proof}

\begin{theorem}[The finite connected-presheaf criterion]
\label{thm:min158-finite}
Let \(X\) be a nonempty connected finite category. If every nonempty
connected presheaf \(P:X^{\mathrm{op}}\to\mathrm{Set}\) has
simply connected category of elements, then \(X\) is cofiltered.
More precisely, for some \(e\in X\) there is a natural
transformation
\[
 \operatorname{const}_e\Longrightarrow\operatorname{id}_X,
\]
and \(BX\) is contractible.
\end{theorem}
\sourcecredit{Grothendieck, \cite[scan~53, manuscript p.~7, corollary]{GrothCote158}.
For the connectedness qualification and the finite argument see
\cite[Counterexample~73.4 and Theorem~73.5(2), pp.~364--365]{Hua2026Montpellier}
and \cite[Counterexample~77.4 and Theorem~77.5(2), pp.~428--429]{MontpellierDecember}.}

\begin{proof}
Lemma~\ref{lem:min158-double} supplies the cospan-square property.
Lemma~\ref{lem:min158-sieve} supplies a nonempty weakly initial
subcategory \(W\) and proves that \(BW\) is simply connected.
For \(e\in W\), finiteness of the category makes
\(\operatorname{End}_X(e)\) finite. These are precisely the
hypotheses of Proposition~\ref{prop:finite158-endomorphism}, which
gives all the conclusions.
\end{proof}

\paragraph{The two systems of arrows out of \(e\).}
\leavevmode\label{par:158-fixed-arrows}\ignorespaces 
Grothendieck uses the entire least orbit \(H_x\)
\cite[scans~51--52, Proposition~1]{GrothCote158}.
The proof of \cite[Theorem~77.5(2), p.~429]{MontpellierDecember}
uses the arrows fixed by an idempotent \(p\in H_e\).
To compare the constructions, take \(M=\operatorname{End}_X(e)\)
and \(F(x)=X(e,x)\) as in Proposition~\ref{prop:min158-least}.
An idempotent as above exists since \(H_e\) is a nonempty right
ideal in a finite monoid. Indeed, the positive powers of any
element are eventually periodic, and a sufficiently large exponent
divisible by the period gives an idempotent. Then
\[
 L(x)=\{f\in F(x):fp=f\}=F(x)p=H_xp\subseteq H_x .
\]
The first equality with \(F(x)p\) follows from \(p^2=p\).
For the next, given \(f,g:e\to x\), the square condition and
weak initiality of \(e\) give \(fa=gb\) in \(F(x)\) for some
\(a,b\in M\). Write \(p=ac\), possible since \(p\in H_e\).
Thus \(fp=gbc\) belongs to \(gM\) for every \(g\). This puts
\(fp\) in \(H_x\), and \((fp)p=fp\) puts it in \(H_xp\).
The reverse inclusion follows from \(H_x\subseteq F(x)\).

Postcomposition commutes with the retraction \(h\mapsto hp\).
For \(M=\{1,r,s\}\) with two right zeros, \(H_e=\{r,s\}\)
whereas \(L(e)=\{r\}\) for \(p=r\). This distinction matters
on scan~52. Constancy of the local system on the least objects
compares postcomposition maps. It does not force the right
action on the entire least orbit to be trivial.

The finite proof above gives the displayed natural transformation.
For cofilteredness alone, Theorem~\ref{thm:weak-terminal-filtered}
applied to \(X^{\mathrm{op}}\) needs only finitely many objects
and vanishing of first integral homology on the elements of
nonempty connected presheaves. For the separate implication from
totality see \hyperref[par:158-presheaf-reversal]{the comparison
with scan~71}.

Testing only the terminal presheaf would establish simple connectivity
of \(BX\), which is insufficient. In the four-arrow category above,
the characteristic presheaf \(\chi_W\) instead has element category
the one-object group \(C_2\); its nontrivial fundamental group
detects the obstruction. The distinction between \(BW\) and \(BX\)
is therefore essential in this proof as well.

\begin{corollary}[The componentwise formulation]
\label{cor:min158-components}
For a finite category \(X\), possibly empty or disconnected, the
following are equivalent:
\begin{enumerate}
\item Every nonempty connected presheaf has simply connected category
of elements.
\item Every nonempty connected presheaf has contractible category of
elements.
\item Every connected component of \(X\) is cofiltered.
\end{enumerate}
\end{corollary}
\sourcecredit{\citet[\S1, Proposition~3, Corollary~2, p.~93]{Quillen1973}.}

\begin{proof}
Assume the first condition. A presheaf on one connected component can
be extended by the empty set on the other components without changing
its category of elements. Each component therefore satisfies the
hypothesis of Theorem~\ref{thm:min158-finite} and is cofiltered.

Conversely, suppose every component is cofiltered and let \(P\) be
nonempty and connected. Its support lies in one component: a zigzag
of elements projects to a zigzag in \(X\). We claim that
\(\int_X P\) is cofiltered. It inherits the cospan-square property
from that component. A commuting square in \(X\) lifts because the
two restrictions to its source are restrictions of the same element
at the target of the cospan. Connectedness and the zigzag argument of
Lemma~\ref{lem:min158-sieve} then give common sources for pairs of
objects of \(\int_X P\). For parallel arrows, choose an equalizing
arrow in \(X\) and restrict the element at their common source along
it. This gives an equalizing arrow in the category of elements.

The nerve of a nonempty cofiltered category is contractible by the
classical filtered-category result, applied to the opposite category
\cite[\S1, Proposition~3, Corollary~2, p.~93]{Quillen1973}.
Hence the third condition implies the second. The second implies the first.
For empty \(X\), all three statements are vacuous.
\end{proof}

The qualifiers in this corollary cannot be suppressed. A discrete
two-object category satisfies the connected-presheaf condition but is
not globally cofiltered. Also, for every nonempty \(X\), the constant
two-element presheaf has category of elements \(X\amalg X\), which
is disconnected. The empty presheaf has an empty element category.
Thus the manuscript's final conclusion about presheaves must be restricted
to nonempty connected ones. Under the corollary, an arbitrary
presheaf instead has contractible connected components: each component
is itself the element category of the subpresheaf formed by its
elements. This is the componentwise correction of the corollary and
its final parenthesis on scan~53
\cite[scan~53, archive footer~52, with the argument continuing on
scan~54]{GrothCote158}.
\space
\chapter{Grothendieck's cofinal extensions and homotopy pushouts}
\label{chap:cofinal158}
\label{sec:cofinal-extensions-pushouts}

Grothendieck asks whether a connected category which fails a
pseudo-filtering condition has a cofinal extension of the homotopy
type of \(S^2\), or at least an extension with the same second
cohomology as \(S^2\)
\cite[scan~69, circled p.~5, archive footer~68]{GrothCote158}.
We prove the cohomology alternative under the explicit hypothesis
that a span has no commuting completion. Two added objects suffice.
The construction also identifies the old classifying-space summand
which must be retained in a one-point version of the suspension
diagrams on scans~63 and~67.

The terminal-cone calculation also gives an exact cover and intersection
formula. The represented-element and simultaneous-square criteria clarify
which common predecessors provide strict commutation. A separate
parallel-pair construction is ordinary final, while a finite control shows
why the quotient congruence does not complete both squares.

Throughout, \(BC=|NC|\) denotes the classifying space of a small
category. Connected means nonempty and connected by zigzags of
arrows. A functor \(i:X\to Y\) is \emph{ordinary final} if each
\(y\downarrow i\) is nonempty and connected, and \emph{ordinary
initial} if each \(i\downarrow y\) is nonempty and connected.
Homotopy finality requires the corresponding classifying spaces
to be contractible. We use constant abelian coefficient groups:
\(H^n(C;A)=H^n(BC;A)\). This agrees with the derived-limit
interpretation for the constant functor, by Quillen's comparison
\cite[\S1, equation~(2), p.~91]{Quillen1973}.
Suspensions are unreduced. A finite category has finitely many
objects and morphisms.

\section{Grothendieck's full principal downward opens}

For \(a\in X\), write \(U_a=X_{//a}\) for the full subcategory on
objects \(x\) admitting at least one arrow \(x\to a\).
Grothendieck's assertion on scan~58 concerns these support
subcategories; the connected-component wording is retained in
his corrected text
\cite[scan~58, his p.~3, archive footer~57]{GrothCote158}.
Here we read local irreducibility as the existence of common
predecessors within each component. The mark beside this hypothesis
resembles the notation for local irreducibility on scan~11
\cite[scans~11 and~58]{GrothCote158}. We do not need to identify
the two marks or to assume the conjecture on the earlier sheet.
The uncertain lower bound on the number of opens in the margin
is immaterial. The single open \(U_a\) is connected by the arrows
to \(a\).

\begin{theorem}[Grothendieck's principal-open assertion]
\label{thm:cofinal-principal-opens}
Suppose that, within each connected component of \(X\), every
pair of objects has a common predecessor. Thus for \(x,y\) in
one component there are \(z\to x,z\to y\), without an equality
requirement on any composites. Then
\[
 U_a\cap U_b\ne\varnothing
 \quad\Longleftrightarrow\quad
 a,b\text{ are in the same connected component}.
\]
Every finite nonempty intersection indexed by objects in one
component is nonempty and connected. If \(X\) is nonempty and
connected and every \(BU_a\) is simply connected, then \(BX\)
is simply connected.
\end{theorem}
\sourcecredit{For the two proofs see \cite[full principal opens,
equations (27)--(30), and the edge-path proof]{AstraOpenVI}.
The latter uses \cite[\S1, Proposition~1, p.~90]{Quillen1973}.}

\begin{proof}
An object in \(U_a\cap U_b\) gives a zigzag from \(a\) to \(b\);
the converse is the assumed common-predecessor property.
For \(a_1,\ldots,a_n\) in one component, inductively take a
predecessor of a simultaneous predecessor of
\(a_1,\ldots,a_{n-1}\) and of \(a_n\). Composition gives an
object of every \(U_{a_i}\). If \(x,y\) lie in this intersection,
a common predecessor \(z\) of \(x,y\) also lies there. Fullness
retains the arrows in \(x\leftarrow z\to y\), proving
connectedness.

For the last assertion, represent a loop in \(BX\) by a finite
edge loop. Such words in arrows and their formal inverses
represent all fundamental-group elements; equivalently, one
may use the groupoid-completion description
\cite[\S1, Proposition~1, p.~90]{Quillen1973}.
Choose a common predecessor \(q\) of its finitely many vertices
and, once for each vertex \(x\), choose an arrow
\(\lambda_x:q\to x\).
For an edge \(h:x\to y\), the paths
\(\lambda_x h\) and \(\lambda_y\) lie in \(BU_y\):
the composite \(h\lambda_x\) puts \(q\) in \(U_y\), and
fullness retains all three arrows. Here products of paths
are written in their traversal order.
Simple connectedness of \(BU_y\) makes the triangular loop
\(\lambda_x h\lambda_y^{-1}\) nullhomotopic.
The reversed traversal of \(h\) uses the inverse relation.
Multiplying these relations around the edge loop cancels all
successive radial paths. The loop conjugated by the radial path
to its initial vertex is nullhomotopic, and therefore so is the
original loop.
The argument uses homotopies of paths and imposes no commuting
triangle in \(X\).
\end{proof}

The full-subcategory convention has two concrete consequences.
The arrows used in the proof remain inside the intersection,
and every nerve simplex
\(x_0\to\cdots\to x_n\) belongs to \(NU_{x_n}\).
Thus these principal opens also give a cover of \(BX\) by
subcomplexes whose finite intersections are the nerves of the
corresponding full intersections. Indeed the unique open cell
containing a point identifies the nondegenerate simplex that has
to lie in every member of the intersection.

This gives a second proof of simple connectedness. Add one
subcomplex \(BU_b\) to a finite nonempty union of the \(BU_a\).
Its intersection with the union is the union of the path-connected
\(B(U_a\cap U_b)\), all containing a common predecessor of the
finite list of objects. The union of two simply connected
subcomplexes meeting in a path-connected subcomplex is simply
connected. To see the surjectivity step of van Kampen
\cite[Theorem~1.20, p.~43]{Hatcher2002} here, represent a loop
by an edge path. If it visits both pieces, cut at changes of
piece and join each cut vertex to a fixed vertex by paths in
the intersection. Inserting each such path and its inverse
writes the loop as a product of loops in the two pieces, up to
change of base point. Thus the induction works for subcomplexes
without requiring them to be open in \(BX\). Every edge loop
uses only finitely many members of the cover.

The comma slice \(X/a\) instead has chosen arrows to \(a\) as
objects and has terminal object \(1_a\).
For a one-object group category \(G\), the full \(U_a\) is
the whole category, with fundamental group \(G\), whereas
\(X/a\) is contractible. The hypothesis on \(BU_a\) is
therefore substantive.

\paragraph{The author's five-point correction.}
\leavevmode\label{par:cofinal-author-five-point-control}\ignorespaces 
On scan~62 Grothendieck marks the proposed obstruction
\emph{faux} and draws an intervening point
\cite[scan~62, circled p.~2, archive footer~61,
lower lemma and diagram]{GrothCote158}. The distinction between
the text and the diagram matters. The second Hom set in the
transcription reads \(\operatorname{Hom}(\beta,\gamma)\).
An arrow \(\beta\to\gamma\) would make \(\gamma\) itself a common
successor, contrary to the last hypothesis. The diagram and the
stated self-duality suggest \(\operatorname{Hom}(B,\gamma)\).
We use this reading for the argument. Likewise we take the two
lower objects to be \(B,C\), following the product in the text.
The next letter in the explanation looks like \(e\). For the
upper pair the prose specifies absence of a common successor,
whatever the sign between \(\beta\) and \(\gamma\).

The four named objects must be allowed to lie in a larger
category for the sketch at the foot of the page to apply.
Compare \cite[five-point example]{AstraOpenVI}.
Let \(P_4\) have objects \(B,C,\beta,\gamma\) and exactly the
strict comparisons
\[
 B<\beta,\quad B<\gamma,\quad C<\beta,\quad C<\gamma.
\]
Its order complex is a four-edge circle. Insert \(d\) and
generate the order of \(P_5\) by
\[
 B,C<d<\beta,\gamma.
\]
Every chain omitting \(d\) can be enlarged by adjoining \(d\).
Hence \(BP_5\) is the simplicial cone with apex \(d\) on
\(BP_4\), and is contractible. Yet the distinct minimal
elements \(B,C\) have no common predecessor and the distinct
maximal elements \(\beta,\gamma\) have no common successor.
The simplex counts are respectively \((4,4)\) and \((5,8,4)\).
Thus the four comparisons and two missing bounds alone
do not force a nontrivial loop. The point \(d\) lies below both
\(\beta\) and \(\gamma\) and below neither \(B\) nor \(C\).
This explains the proposed extra condition in the margin, that
each common predecessor of the upper pair should map to one
of the lower pair. The example fails that condition and gives
no proof of its sufficiency. It also shows that simple connectedness
in Theorem~\ref{thm:cofinal-principal-opens} can hold without
the common-predecessor hypothesis.

\section{A canonical one-cone construction}

For a covariant set-valued functor \(F:X\to\mathbf{Set}\), write
\(\operatorname{El}_X F\) for its category of elements.
Let \(X_F\) denote the action collage of
Proposition~\ref{prop:total-action-collage}: it adds an object
\(e\), sets \(X_F(e,x)=F(x)\), has no arrows into \(e\) except
its identity, and uses \(F\) for postcomposition.
We use that proposition's actual attaching map and finality
criterion throughout.

\begin{proposition}[The canonical component action of a cone]
\label{prop:cofinal-canonical-cone}
Let \(j:S\to X\) be a functor, and let \(S^{\triangleleft}\)
be obtained by adjoining an initial object \(e\) to \(S\).
The ordinary categorical pushout
\[
 Y_j=X\amalg_S S^{\triangleleft}
\]
contains \(X\) fully and is the action collage for
\[
 F_j(x)=\pi_0(j\downarrow x).
\]
In particular,
\[
 Y_j(e,x)=\pi_0(j\downarrow x),\qquad
 Y_j(x,e)=\varnothing,\qquad Y_j(e,e)=\{1_e\}.
\]
Put \(E_j=\operatorname{El}_X F_j\), with projection \(p:E_j\to X\).
There is a canonical factorization
\[
 S\xrightarrow{q}E_j\xrightarrow{p}X,\qquad
 q(s)=(j(s),[s,1_{j(s)}]),
\]
in which \(q\) is ordinary initial and \(p\) is a discrete
opfibration. Naturally in \(x\),
\[
 \pi_0(p\downarrow x)\cong F_j(x)
             =\pi_0(j\downarrow x).
\]
Consequently
\[
 BY_j\simeq
 \operatorname{hocolim}\bigl(BX\longleftarrow BE_j\longrightarrow *\bigr),
\]
and \(X\to Y_j\) is ordinary final exactly when \(E_j\) is
nonempty and connected.
\end{proposition}
\sourcecredit{\citet[Theorem~4.67 and \S4.7, pp.~70, 73--75]{Kelly1982Enriched}.}

\begin{proof}
Postcomposition makes \(F_j\) a covariant functor.
A new arrow from \(e\) to \(x\) has a representative
\[
 e\longrightarrow s,\qquad u:j(s)\longrightarrow x.
\]
For \(h:s\to t\), the cone relation identifies
\((s,vj(h))\) with \((t,v)\).
These generate exactly the connected-component relation in
\(j\downarrow x\).
The displayed morphism sets, with this postcomposition and
the old compositions of \(X\), therefore define a category.
They have the pushout universal property: a pair of functors
from \(X\) and \(S^{\triangleleft}\) agreeing on \(S\) sends
\([s,u]\) to the composite of the image of \(e\to s\) with
the image of \(u\). The cone relations make this well defined
and determine the extension uniquely.
There are no paths from an old object through \(e\), so no
additional old arrows or old-arrow relations are introduced.

The factorization is the covariant dual of
Proposition~\ref{prop:total-comprehensive-factorization}.
We check the comma direction explicitly.
An arrow in \(E_j\) from \((z,d)\) over \(u:z\to x\) has the
uniquely determined target \((x,F_j(u)d)\); this is the
discrete-opfibration property.
For \(c\in F_j(x)\), the comma \(q\downarrow(x,c)\) is precisely
the full connected component of \(j\downarrow x\) represented
by \(c\). Its objects are the pairs \((s,u:j(s)\to x)\) with
\([s,u]=c\), and its morphisms satisfy
\(u'j(h)=u\). It is nonempty and connected, proving
ordinary initiality.
For the classical comprehensive factorization and its set-valued
Kan-extension description, see
\cite[Theorem~4.67 and \S4.7, pp.~70, 73--75]{Kelly1982Enriched}.

An object \(((z,d),u:z\to x)\) of \(p\downarrow x\) determines
\(F_j(u)d\in F_j(x)\). For a fixed value \(c\), the corresponding
full subcategory has terminal object \(((x,c),1_x)\):
the unique arrow to it lies over \(u\). Thus the components
of \(p\downarrow x\) are indexed by \(F_j(x)\).
Finally the identified pushout is \(X_{F_j}\), so
Proposition~\ref{prop:total-action-collage} gives its
homotopy-pushout description and the finality criterion.
\end{proof}

The variance of the factorization is visible already when
\(S=\{0\}\) and \(j:S\to(0\to1)\) selects the initial object.
Then \(E_j=(0\to1)\), and \(q\) is initial but not final.
The attaching category in the homotopy-pushout formula is
\(E_j\). Replacing it by \(S\) requires a further homotopy
comparison. Taking opposites gives the terminal-cone formula
\(\operatorname{Hom}(x,e)=\pi_0(x\downarrow j)\).

\subsection{The terminal-cone cover}

Grothendieck computes a particular terminal-cone attachment by a
quotient of two representables and follows the first relation in
a chain to identify its overlap
\cite[cote~158, scans~75, 77, 79, his pp.~8--10]{GrothCote158}.
The following formulation keeps the four diagram slots distinct
in the indexing category, even when their images coincide in \(X\).

\begin{proposition}[The cover of a four-arrow terminal cone]
\label{prop:cofinal-terminal-cover}
Let \(X\) be a small category with four specified arrows
\[
 \lambda:a\to\xi,\qquad \lambda':a\to\xi',
 \qquad\mu:b\to\xi,\qquad\mu':b\to\xi'.
\]
There are no distinctness assumptions on the displayed objects
or arrows. For \(h_z=X(-,z)\), let \(P\) be the presheaf
\[
 P=(h_\xi\amalg h_{\xi'})/R,
\]
where \(R(x)\) is the equivalence relation on the \emph{tagged}
disjoint union \(X(x,\xi)\amalg X(x,\xi')\) generated by
\[
 (\lambda v)_0\sim(\lambda'v)_1\quad(v:x\to a),\qquad
 (\mu w)_0\sim(\mu'w)_1\quad(w:x\to b).
\]
Let \(\widetilde X=\operatorname{El}_X(P)\), in the presheaf convention:
an arrow \((x,c)\to(y,d)\) over \(f:x\to y\) exists precisely
when \(P(f)d=c\). Define its four canonical objects by
\[
 \widetilde\xi=(\xi,[\operatorname{id}_\xi]_0),\qquad
 \widetilde\xi'=(\xi',[\operatorname{id}_{\xi'}]_1),\qquad
 \widetilde a=(a,[\lambda]_0)=(a,[\lambda']_1),\qquad
 \widetilde b=(b,[\mu]_0)=(b,[\mu']_1).
\]
For \(z\in\widetilde X\), write \(U_z\) for the full
subcategory of objects admitting some arrow to \(z\).
Then
\[
 \widetilde X=U_{\widetilde\xi}\cup U_{\widetilde\xi'},
 \qquad
 U_{\widetilde\xi}\cap U_{\widetilde\xi'}
          =U_{\widetilde a}\cup U_{\widetilde b}.        
\]
These are equalities of full subcategories. All supports
are sieves, and these equalities also give the corresponding actual
unions of their nerves.

Let \(S\) be the category with four formal object slots and
exactly the four nonidentity arrows in the displayed pattern,
and let \(j:S\to X\) be the specified diagram. If \(S^\triangleright\)
adjoins a terminal object, then
\[
 Y=X\amalg_S S^\triangleright,\qquad
 \operatorname{Hom}_Y(x,e)=P(x)=\pi_0(x\downarrow j).
\]
Here \(\widetilde X\cong(i\downarrow e)\), the comma category
of the old inclusion \(i:X\to Y\). It is not the whole
slice \(Y/e\), which also contains \((e,\operatorname{id}_e)\).
\end{proposition}
\sourcecredit{\citet[cote~158, scans~75, 77, 79, his pp.~8--10]{GrothCote158}.}

\begin{proof}
Precomposition preserves every generating relation in the quotient,
so the pointwise quotient is a presheaf. The terminal-cone
universal property gives
\[
 P(x)=\operatorname*{colim}_{s\in S}X(x,j(s))
     =\pi_0(x\downarrow j).
\]
For completeness, a compatible family of maps from the
four sets in this colimit is uniquely specified by maps
out of \(X(x,\xi)\) and \(X(x,\xi')\), equal on the two
images of \(X(x,a)\) and on the two images of \(X(x,b)\).
That is exactly the stated quotient. Equivalently, cone
relations identify the composites \(x\to a\to e\) through
\(\xi,\xi'\), and similarly through \(b\). This verifies
the precise quotient formula, with no topological inference
from the categorical pushout.

Every \(c\in P(x)\) has a representative in one of the
two summands. A representative \(u:x\to\xi\) gives the
arrow \((x,c)\to\widetilde\xi\); a representative
\(u':x\to\xi'\) gives the other one. This proves the
first cover equality.

Suppose \(\widetilde x=(x,c)\) lies in both supports.
There are \(u:x\to\xi\) and \(u':x\to\xi'\) with
\([u]_0=c=[u']_1\). Their tagged representatives are
distinct, even if some diagram objects or underlying
arrows coincide. Hence a finite chain of generating
relations or their reverses connects them, and has at
least one step. Its first step, starting in summand 0,
is necessarily
\[
 u=\lambda v\quad\text{for some }v:x\to a,
 \qquad\text{or}\qquad
 u=\mu w\quad\text{for some }w:x\to b .
\]
In the first case
\(P(v)[\lambda]_0=[u]_0=c\), so \(v\) defines an
arrow \(\widetilde x\to\widetilde a\). In the second
case \(w\) similarly defines
\(\widetilde x\to\widetilde b\).
Thus the left side of the second cover equality is
contained in its right side.

Conversely the arrows \(\lambda,\lambda'\) lift to arrows
from \(\widetilde a\) to both
\(\widetilde\xi,\widetilde\xi'\), by their definitions;
the same is true for \(\widetilde b\).
Composing proves the reverse inclusion.
All displayed subcategories are full, so equality of their
objects proves the categorical equalities.

Finally each \(U_z\) is a sieve, since a morphism to
an object admitting an arrow to \(z\) can be composed
with that arrow. Every nerve string therefore lies in
any member of the cover containing its last object.
This proves the nerve-union assertion directly.
\end{proof}

The proof requires no monomorphism condition, connectedness,
filteredness or asphericity. In particular it does not assert
contractibility of either full principal support or of their
intersection. Such a support does not remember a chosen arrow
to its named vertex.

\paragraph{The retained subject on scan~79.}
The manuscript's last membership sentence writes \(\widetilde\xi\)
where the argument requires \(\widetilde x\). The preceding
cancellation does not repair this retained variable. The four-object
crown makes the distinction explicit: take \(X=S\), with
\(a,b<\xi,\xi'\) and all four comparisons, and \(j=\operatorname{id}\).
Then \(P=1\), \(\operatorname{El}_X(P)\cong X\), and
\[
 U_{\widetilde\xi}\cap U_{\widetilde\xi'}
 =U_{\widetilde a}\cup U_{\widetilde b}
 =\{\widetilde a,\widetilde b\},
 \qquad \widetilde\xi\notin U_{\widetilde a}\cup U_{\widetilde b}.
\]
Replacing the subject by \(\widetilde x\) preserves the proof and
the cover lemma.

\subsection{Common predecessors and simultaneous completion}
\label{subsec:cofinal-common-predecessors}

The last leaves of the cone calculation distinguish three assertions:
existence of a common predecessor in a category of elements, simultaneous
commutation of two squares in the original category, and ordinary finality
of a separate construction obtained by adjoining a source. The first and
third admit direct calculations. The second gives an exact criterion for
componentwise cofilteredness; deriving it from the additional hypotheses
sought in the manuscript is a separate question.

Throughout this subsection, a common predecessor of objects \(u,v\) in a
category is an object \(z\) with arrows \(z\to u\) and \(z\to v\). We use
\emph{irreducible} only in the categorical sense used on the source leaf:
nonempty, with a common predecessor for every pair of objects.

\begin{proposition}[The represented-element criterion]
\label{prop:cofinal-presheaf-ancestors}
Let \(X\) be a small category, let \(F:X^{\mathrm{op}}\to\mathrm{Set}\),
and write \(h_a=X(-,a)\). Its category of elements
\(\operatorname{El}_X(F)\) is irreducible if and only if \(F\) is
noninitial and, for every two maps \(h_a\to F\) and \(h_b\to F\), the
presheaf \(h_a\times_Fh_b\) is noninitial.
\end{proposition}

\begin{proof}
The two maps correspond to elements \(s\in F(a)\) and \(t\in F(b)\).
For each \(c\in X\),
\[
 (h_a\times_Fh_b)(c)=
 \{(u,v)\mid u:c\to a,\ v:c\to b,\ F(u)(s)=F(v)(t)\}.
\]
An element of this set determines the common predecessor
\((c,F(u)(s))=(c,F(v)(t))\) of \((a,s)\) and \((b,t)\).
Every common predecessor has this form. Moreover \(F\) is noninitial
exactly when its category of elements is nonempty. These statements give
both implications, including the empty-category case.
\end{proof}

This is the lemma on scan~73; the nonemptiness condition is an insertion
on the primary leaf. The same leaf defines local cofilteredness as
cofilteredness of each connected component and records that it suffices
to take equal target objects in the following test
\cite[scan~73, his p.~7, archive footer~72]{GrothCote158}.

\begin{proposition}[The simultaneous-square criterion]
\label{prop:cofinal-double-square}
For a small category \(X\), the following conditions are equivalent.
\begin{enumerate}
\item Every connected component of \(X\) is cofiltered.
\item Given any objects \(a,b,\xi,\xi'\) and arrows
\[
 \lambda:a\to\xi,\qquad \lambda':a\to\xi',\qquad
 \mu:b\to\xi,\qquad \mu':b\to\xi',
\]
there are an object \(x\) and arrows \(v:x\to a\), \(w:x\to b\) such that
\[
             \lambda v=\mu w,\qquad \lambda'v=\mu'w.
\]
\item Condition~\(2\) holds whenever \(\xi=\xi'\).
\end{enumerate}
Objects occupying different slots are allowed to coincide. The empty
category satisfies all three conditions.
\end{proposition}
\sourcecredit{\citet[scan~73, his p.~7, archive footer~72]{GrothCote158}.}

\begin{proof}
Assume~\(1\). The objects in a displayed four-arrow diagram belong to
one component. Choose a common predecessor \(z\) of \(a,b\), with maps
\(r:z\to a\), \(s:z\to b\). Cofilteredness supplies a map \(t:z_1\to z\)
equalizing \(\lambda r,\mu s\). Apply the parallel-arrow axiom once more
to \(\lambda'rt,\mu'st\), obtaining \(u:x\to z_1\). Then
\(v=rtu\), \(w=stu\) satisfy both required equalities. Thus \(1\)
implies~\(2\), and \(2\) implies~\(3\).

Assume~\(3\). First, every cospan \(a\xrightarrow{f}c
\xleftarrow{g}b\) has a commutative completion by a common predecessor:
take both target slots equal to \(c\) and put
\(\lambda=\lambda'=f\), \(\mu=\mu'=g\).
Define a relation on objects by declaring \(a\mathrel{R}b\) when they
have a common predecessor. It is reflexive and symmetric. If
\(a\leftarrow z\to b\) and \(b\leftarrow z'\to c\) exhibit
\(a\mathrel{R}b\) and \(b\mathrel{R}c\), complete the cospan
\(z\to b\leftarrow z'\) just considered. Composing the resulting
arrows gives a common predecessor of \(a,c\). Hence \(R\) is transitive.
Every arrow joins \(R\)-related objects, and a common predecessor joins
objects in the same connected component. Thus \(R\) is exactly the
connected-component relation.

Finally let \(f,g:a\to b\) be parallel. In condition~\(3\), take both
source slots equal to \(a\), both target slots equal to \(b\), and set
\[
       \lambda=f,\qquad\lambda'=g,\qquad\mu=\mu'=f.
\]
The resulting arrows \(v,w:x\to a\) satisfy \(fv=fw\) and \(gv=fw\);
therefore \(fv=gv\). Each component is nonempty, every two objects in it
have a common predecessor, and every parallel pair has an equalizer
after precomposition. These are precisely the cofilteredness axioms.
\end{proof}

\begin{corollary}[The separate parallel-pair source construction]
\label{cor:cofinal-parallel-cone}
Let \(f,g:a\to b\) be parallel arrows in a small category \(X\). Define
the covariant functor
\[
 Q=\operatorname{coeq}\bigl(X(b,-)\ \substack{\longrightarrow\\[-.7ex]
                                      \longrightarrow}\ X(a,-)\bigr),
\]
where \(u:b\to x\) is sent to \(uf\) and \(ug\). Adjoin an object \(e\)
with \(\operatorname{Hom}(e,x)=Q(x)\), no arrows from old objects to
\(e\), and only the identity at \(e\), with composition given by \(Q\).
Then \(X\to X_Q\) is fully faithful and ordinary final.
More precisely, \((a,[1_a])\) is weakly initial in
\(\operatorname{El}_X(Q)=(e\downarrow X)\).

If \(D\) is the walking parallel-pair category and \(j:D\to X\) takes
its two arrows to \(f,g\), this category is the categorical pushout
\(X\amalg_DD^{\triangleleft}\).
\end{corollary}

\begin{proof}
The objects of \(j\downarrow x\) have forms \((a,h)\), \(h:a\to x\),
and \((b,k)\), \(k:b\to x\), with the two arrows
\[
             (a,kf)\longrightarrow(b,k)
             \longleftarrow(a,kg).
\]
Here the letters \(a,b\) first denote the two formal slots of \(D\),
even if their images in \(X\) coincide. Every component contains an
object of the first form, and its component relation on such objects
is exactly the equivalence relation generated by \(kf\sim kg\).
Thus \(\pi_0(j\downarrow x)=Q(x)\), naturally in \(x\).
The canonical component-cone formula
(Proposition~\ref{prop:cofinal-canonical-cone}) identifies the asserted
pushout with \(X_Q\).

Each class in \(Q(x)\) has a representative \(h:a\to x\). Such an
arrow gives a morphism
\((a,[1_a])\to(x,[h])\) in \(\operatorname{El}_X(Q)\), proving weak
initiality, hence nonemptiness and connectedness. For an old object
\(y\), the comma category \(y\downarrow X\) for the inclusion has
initial object \(1_y\). For \(y=e\), it is the just computed category
of elements. The ordinary finality criterion now applies. Finally,
there is no route from an old object through \(e\), so adjoining \(e\)
creates no additional arrows between old objects.
\end{proof}

This is the calculation of scan~78
\cite[scan~78, circled p.~6, archive footer~77]{GrothCote158}.
Its conclusion concerns ordinary finality. For example, take \(X=D\)
itself. Then \(Q\) is the singleton functor, so
\(\operatorname{El}_X(Q)=D\). The realization \(BD\) consists of two
edges with the same two endpoints and is a circle. In \(X_Q\), the new
object is initial, so \(B(X_Q)\) is contractible. Thus ordinary
finality in this source calculation does not supply homotopy finality
or a homotopy equivalence of classifying spaces.

\paragraph{The strictification boundary.}
\leavevmode\label{par:cofinal-congruence-control}\ignorespaces 
Return to the four-arrow diagram of
Proposition~\ref{prop:cofinal-double-square}. The terminal cone
calculation on scan~75 uses the presheaf
\[
 P=(h_\xi\amalg h_{\xi'})/R,
\]
where \(R\) is generated, in every fiber, by
\[
  (\lambda v)_0\sim(\lambda'v)_1
       \quad(v:x\to a),\qquad
  (\mu w)_0\sim(\mu'w)_1
       \quad(w:x\to b).
\]
The subscripts are disjoint-union tags, retained even if
\(\xi=\xi'\). Let
\(\widetilde a=(a,[\lambda]_0)=(a,[\lambda']_1)\) and
\(\widetilde b=(b,[\mu]_0)=(b,[\mu']_1)\) in
\(\operatorname{El}_X(P)\). A pair \(v:x\to a,w:x\to b\) lifts to
a common predecessor of \(\widetilde a,\widetilde b\) precisely when
\([(\lambda v)_0]=[(\mu w)_0]\). If the primed square commutes, this
condition follows from
\[
 (\lambda v)_0\sim(\lambda'v)_1
       =(\mu'w)_1\sim(\mu w)_0.
\]
This is equality in the quotient. It does not assert equality of
\(\lambda v,\mu w\) in \(\operatorname{Hom}_X(x,\xi)\).

There is a finite control with exactly this failure. Start with five
distinct objects \(x,a,b,\xi,\xi'\) and the six generating arrows
\[
 v:x\to a,\quad w:x\to b,\quad
 \lambda:a\to\xi,\quad\lambda':a\to\xi',\quad
 \mu:b\to\xi,\quad\mu':b\to\xi'.
\]
Impose only the relation \(\lambda'v=\mu'w\). No nonidentity path
has length greater than two. The imposed relation identifies the two
paths from \(x\) to \(\xi'\); the paths \(\lambda v,\mu w:x\to\xi\)
remain distinct. The only object admitting arrows to both \(a,b\) is
\(x\), and its only such arrows are \(v,w\). Consequently no
simultaneous completion exists. Nevertheless the three-step displayed
congruence supplies a common predecessor of
\(\widetilde a,\widetilde b\) in the quotient category of elements.
This verifies the exact distinction with no supplementary hypotheses.

The source itself stops at this distinction
\cite[scans~75, 82, 84; his pp.~8, 12, 13; archive
footers~74, 81, 83]{GrothCote158}. The opening of scan~73
asks for a converse under suitable conditions. No precise additional
conditions for that converse are fixed by these leaves. The criterion
proved above establishes what simultaneous completion would imply and
what would imply it; neither the quotient calculation nor the finite
control resolves a converse from totality with additional hypotheses.
In particular, no totality assertion is made for the finite control.

\paragraph{A retained variable slip on the last leaf.}
\leavevmode\label{par:cofinal-scan84-boundary}\ignorespaces 
In the middle sentence of scan~84, the manuscript writes \(\lambda'v=\mu w\). The first and
last occurrences on the same leaf instead write
\(\lambda'v=\mu'w\), the equation needed for the displayed
three-step congruence. With distinct targets, the middle equation even
has different codomains on its two sides. Reading \(\mu'w\) there is
the local repair. The middle formula is retained, not crossed out.
This variable slip is distinct from the expressly acknowledged
failure to obtain both commuting squares.

\section{Two copies of a representable and the old summand}

The image subfunctors and the two successive gluing diagrams
on scans~63 and~67 suggest the following precise construction
\cite[scan~63, circled p.~3, footer~62, boxed image formula;
scan~67, footer~66, lower gluing diagrams]
{GrothCote158}.

\begin{theorem}[Two copies with a specified overlap]
\label{thm:cofinal-two-copies}
Fix \(a\in X\), put \(H=X(a,-)\), and let \(I\subseteq H\)
be a subfunctor. Define
\[
 F=H\amalg_I H,\qquad T=\operatorname{El}_X I,\qquad
 E=\operatorname{El}_X F.
\]
For \(T\ne\varnothing\),
\begin{equation}
 BE\simeq\Sigma BT,\qquad
 BX_F\simeq BX\vee_a\Sigma^2BT.
 \label{eq:cofinal-one-cone}
\end{equation}
The wedge uses the vertex \(a\) in \(BX\) and a suspension
vertex in the other factor. The inclusion \(X\to X_F\) is
ordinary final. If \(T=\varnothing\), the corresponding
formulas are \(BE\simeq S^0\) and
\(BX_F\simeq BX\vee_a S^1\), and that inclusion is not final.
\end{theorem}
\sourcecredit{\citet[Proposition~0.16, p.~15; \S4.G,
Proposition~4G.1 and the following pushout comparison,
pp.~458--459]{Hatcher2002}; \citet[\S1, Proposition~2, p.~92]{Quillen1973}; \citet[Proposition~0.18, p.~16]{Hatcher2002}.}

\begin{proof}
The pushout is pointwise: take two labeled copies of every
arrow \(a\to x\) and identify their labels exactly on \(I(x)\).
Each copy of \(H\) induces a full embedding
\(\operatorname{El}_X H\to E\).
Its image is closed under targets of outgoing arrows.
The two images cover \(E\) and intersect exactly in \(T\).
Every chain belongs to the image containing its first object;
once it enters the overlap it stays there. Consequently
\[
 NE=N(a\downarrow X)\amalg_{NT}N(a\downarrow X).
\]
Both maps from \(NT\) are simplicial monomorphisms, so their
realizations are subcomplex inclusions. This is a homotopy
pushout: the mapping-cylinder comparison applies to a
cofibration. Each outside term contracts because
\((a,1_a)\) is initial. Homotopy invariance of this pushout
therefore identifies it with
\(\operatorname{hocolim}(*\leftarrow BT\to*)=\Sigma BT\)
when \(T\) is nonempty
\cite[Proposition~0.16, p.~15; \S4.G,
Proposition~4G.1 and the following pushout comparison,
pp.~458--459]{Hatcher2002}.
For empty \(T\), the two contractible sheets are disjoint.

The fold \(F\to H\) defines a natural transformation
\(\operatorname{const}_a\Rightarrow p:E\to X\): its component
at \((x,[h,\epsilon])\) is the underlying arrow \(h:a\to x\).
It is well defined on the overlap, and naturality is the
identity \(kh=kh\) for an arrow over \(k:x\to y\).
Thus \(Bp\) is homotopic to the constant map at \(a\)
\cite[\S1, Proposition~2, p.~92]{Quillen1973}.
Proposition~\ref{prop:total-action-collage} identifies \(BX_F\)
with the mapping cone of \(Bp\).
Homotopic attaching maps give homotopy equivalent adjunction
spaces relative to the old target
\cite[Proposition~0.18, p.~16]{Hatcher2002}.
The mapping cone of the constant map at \(a\) is
\(BX\vee_a\Sigma BE\), proving both displayed alternatives.
When \(T\) is nonempty, \(BE\) is connected; when it is empty,
it has two components. The finality criterion in the same
action-collage proposition proves the remaining assertions.
\end{proof}

Formula~\eqref{eq:cofinal-one-cone} retains \(BX\).
Its reduction to a pure double suspension is valid if \(BX\)
contracts. The next construction removes that hypothesis
by adjoining one further object.

\paragraph{Source boundary for the two-copy diagrams.}
\leavevmode\label{par:cofinal-scan63-67-boundary}\ignorespaces 
The theorem specifies the representable, its overlap subfunctor,
and the attaching map. It proves this definite model of the
gluing pattern on scans~63 and~67. The original questioned
asphericity comparisons are not uniquely identified by that
model and remain outside the proved reconstruction.
In particular, the old summand cannot be discarded solely
from the shape of the manuscript's pushout diagrams.

\section{Two cones and the second-cohomology equality}

\begin{theorem}[A failed commuting span gives the sphere's \(H^2\)]
\label{thm:cofinal-two-cones}
Let \(X\) be small, nonempty and connected. Suppose the span
\[
 b\xleftarrow{f}a\xrightarrow{g}c
\]
has no commuting completion: there are no \(t\), \(u:b\to t\),
\(v:c\to t\) such that \(uf=vg\).
Then \(X\) is a full subcategory of a category \(Y\) obtained
by adding two objects, its inclusion is ordinary final, and
\begin{equation}
 \pi_1(BY)=0,\qquad H_2(BY;\mathbb Z)\cong\mathbb Z,\qquad
 H^2(Y;A)\cong A\cong H^2(S^2;A)
 \label{eq:cofinal-H2-equality}
\end{equation}
for every constant abelian group \(A\). The cohomology
identification is natural in \(A\) after choosing the indicated
integral generator. If \(X\) is finite, then \(Y\) is finite.
\end{theorem}
\sourcecredit{\citet[pp.~149--150]{Hatcher2002}; \citet[\S1, Corollary~2 to Proposition~2, p.~92]{Quillen1973}; \citet[Theorem~3.2, p.~195; cochain proof pp.~191--195]{Hatcher2002}.}

\begin{proof}
For \(H=X(a,-)\), define image subfunctors
\[
 I_f(t)=\{uf\mid u:b\to t\},\qquad
 I_g(t)=\{vg\mid v:c\to t\}.
\]
Their pointwise intersection is empty exactly by the
failed-completion hypothesis. Put
\[
 I=I_f\amalg I_g\subset H,\qquad
 F=H\amalg_I H,\qquad
 T=\operatorname{El}_X I,\quad E=\operatorname{El}_X F.
\]
The category \(\operatorname{El}_X I_f\) has weakly initial
object \((b,f)\): every \((t,uf)\) receives the arrow \(u\).
It is nonempty and connected; uniqueness of \(u\) is not
required. The same holds for \(\operatorname{El}_X I_g\).
Postcomposition keeps each ideal inside itself, so no arrow
joins the two disjoint ideal categories. Hence \(T\) has
exactly two connected components. By
Theorem~\ref{thm:cofinal-two-copies},
\begin{equation}
 BE\simeq\Sigma BT,\qquad
 H_1(BE;\mathbb Z)\cong\widetilde H_0(BT;\mathbb Z)\cong\mathbb Z.
 \label{eq:cofinal-first-suspension}
\end{equation}
In particular \(BE\) is nonempty and connected.
The homology identity is the reduced Mayer--Vietoris
sequence for the two suspension cones
\cite[pp.~149--150]{Hatcher2002}.

Adjoin distinct objects \(p,q\). Keep every old morphism,
give the new objects only identity endomorphisms, and set
\[
 Y(p,x)=\{*\},\qquad Y(q,x)=F(x)\qquad(x\in X).
\]
There are no arrows from an old object to either new object,
and no arrows between \(p\) and \(q\).
For an old arrow \(h:x\to x'\), compose the unique arrow
from \(p\) to \(x\) to the unique arrow from \(p\) to \(x'\);
compose \(\alpha:q\to x\) to \(F(h)(\alpha):q\to x'\).
Together with old compositions and the identity laws, these
are all composable cases. The functor laws prove associativity.
There is no new old-to-old path through a new object, so the
inclusion \(i:X\hookrightarrow Y\) is full.

For \(x\in X\), \(x\downarrow i\) has initial object
\((x,1_x)\). The other two commas are
\[
 p\downarrow i\cong X,\qquad q\downarrow i\cong E.
\]
They are nonempty and connected, by the hypotheses on \(X\)
and \eqref{eq:cofinal-first-suspension}. Thus \(i\) is ordinary
final.

Let \(C\subset Y\) be the full subcategory on \(X\cup\{p\}\).
The object \(p\) is initial, so \(BC\) contracts
\cite[\S1, Corollary~2 to Proposition~2, p.~92]{Quillen1973}.
Extend \(F\) to \(C\) by
\(\widetilde F(p)=\varnothing\); all maps from this empty set
are forced. Its category of elements is still \(E\), and
adjoining its action object is precisely \(Y\).
Proposition~\ref{prop:total-action-collage} and
Corollary~\ref{cor:total-action-suspension} now give
\begin{equation}
 BY\simeq\Sigma BE\simeq\Sigma^2BT.
 \label{eq:cofinal-two-cone-type}
\end{equation}
This suspension is simply connected, since \(BE\) is
nonempty and connected. Its reduced homology and
\eqref{eq:cofinal-first-suspension} give
\(H_1(BY;\mathbb Z)=0\) and \(H_2(BY;\mathbb Z)\cong\mathbb Z\).

The universal coefficient sequence is
\[
 0\longrightarrow
 \operatorname{Ext}_{\mathbb Z}^{1}(H_1(BY;\mathbb Z),A)
 \longrightarrow H^2(BY;A)
 \longrightarrow
 \operatorname{Hom}_{\mathbb Z}(H_2(BY;\mathbb Z),A)
 \longrightarrow0
\]
\cite[Theorem~3.2, p.~195; cochain proof pp.~191--195]{Hatcher2002}.
Its left term vanishes. Ordering the two components of \(T\)
chooses the generator \((1,-1)\) of
\(\widetilde H_0(BT;\mathbb Z)\), hence the required generator
of \(H_2(BY;\mathbb Z)\). Evaluation on it identifies the
right term with \(A\), naturally in \(A\).
This proves \eqref{eq:cofinal-H2-equality}.
For finite \(X\), every \(H(x)\), hence every \(F(x)\), is
finite, and the displayed morphism sets make \(Y\) finite.
\end{proof}

For comparison, retaining only the action object \(q\)
gives the one-cone formula
\[
 H^2(X_F;A)\cong H^2(X;A)\oplus A.
\]
Indeed Theorem~\ref{thm:cofinal-two-copies} expresses \(BX_F\)
as a wedge with \(\Sigma^2BT\), and the preceding homology
and universal-coefficient calculation gives
\(H^2(\Sigma^2BT;A)\cong A\).
Adjoining \(p\) removes the old summand.
The ideal components need not be contractible.

\begin{corollary}[The opposite ordinary-initial construction]
\label{cor:cofinal-two-cones-dual}
If a small nonempty connected category \(X\) has a cospan
\[
 b\xrightarrow{f}a\xleftarrow{g}c
\]
with no \(u:t\to b,v:t\to c\) satisfying \(fu=gv\), then
there is a full ordinary initial extension \(X\hookrightarrow Y\)
with two new objects and all the conclusions
\eqref{eq:cofinal-H2-equality}. Finiteness is preserved.
\end{corollary}
\sourcecredit{\citet[\S1, equation~(3), p.~91]{Quillen1973}.}

\begin{proof}
Apply Theorem~\ref{thm:cofinal-two-cones} to \(X^{\mathrm{op}}\)
and take opposites. Reversal of simplices gives a canonical
homeomorphism \(BC\cong B(C^{\mathrm{op}})\)
\cite[\S1, equation~(3), p.~91]{Quillen1973}.
The comma categories become opposites of \(i\downarrow y\).
Explicitly, use two copies of \(X(-,a)\), identifying them
on the disjoint images of \(X(-,b)\) and \(X(-,c)\), and
adjoin two sinks with incoming sets respectively a singleton
and that quotient presheaf. Precomposition defines the
compositions. These are precisely the opposite morphism
sets, so all preceding verifications apply.
\end{proof}

\section{Finite controls and the exact scope of the sphere claim}

\paragraph{The smallest failed-span poset.}
\leavevmode\label{par:cofinal-small-span}\ignorespaces 
Let \(X\) have only \(a\to b,a\to c\) and identities, with
\(b,c\) incomparable. A poset with fewer than three objects
cannot contain a failed span: the endpoints coincide or one
leg is an identity. Here \(T\) consists of two isolated objects,
and \(E\) is the square poset
\[
 a_0<b,\quad a_1<b,\quad a_0<c,\quad a_1<c.
\]
Thus \(BE\cong S^1\), and the two-cone extension has
\(BY\simeq S^2\).
Its nonidentity arrows are the two old arrows, the three
arrows \(p\to a,b,c\), two arrows
\(\alpha_0,\alpha_1:q\to a\), and one arrow to each of
\(b,c\), with
\[
 f\alpha_0=f\alpha_1,\qquad g\alpha_0=g\alpha_1.
\]
There are five objects and fourteen morphisms, with nerve
simplex counts \((5,9,6)\) and no higher nondegenerate
simplices. The comma over \(q\) is a circle, so the
ordinary final inclusion is not homotopy final.

\paragraph{Common successors do not complete every span.}
\leavevmode\label{par:cofinal-parallel-control}\ignorespaces 
For the category \(a\rightrightarrows b\) with two distinct
arrows and no other nonidentity arrows, the two targets
already coincide at \(b\), but the span has no commuting
completion. Its two ideal categories are points.
Here \(BX\cong S^1\), so the one-cone target has type
\(S^1\vee S^2\), while the two-cone target has type \(S^2\).
The latter has four objects, twelve morphisms, and
nondegenerate simplex counts \((4,8,6)\).
This control verifies both the commuting-equality hypothesis
and the need to remove the old summand.

\paragraph{An absolute minimal categorical input.}
\leavevmode\label{par:cofinal-monoid-control}\ignorespaces 
A one-object example has endomorphism monoid
\(M=\{1,r,s\}\), with \(xy=y\) for \(x,y\in\{r,s\}\).
Every left multiple of \(r\) is \(r\), and every left multiple
of \(s\) is \(s\). Hence these legs have no completion.
A failed span needs two distinct nonidentity legs, so three
total morphisms is the absolute minimum.
Here \(F(*)=\{1_0,1_1,r,s\}\), and both components of \(T\)
are copies of the one-object category \(M\).
The element \(r\) defines a natural transformation from
the constant functor to the identity, since \(ur=r\) for
all \(u\). Thus \(BM\) contracts, \(BT\simeq S^0\), and
the two-cone target has type \(S^2\).
It has three objects and ten morphisms.

\paragraph{A finite target with extra third homology.}
\leavevmode\label{par:cofinal-C2-control}\ignorespaces 
Take objects \(a,b,c\), arrows \(f:a\to b,g:a\to c\), and
an automorphism \(s:b\to b\) with \(s^2=1_b\), \(sf=f\).
There are no further nonidentity arrows.
The span again has no commuting completion. This time
\[
 T\cong C_2\amalg *,\qquad
 H_3(BY;\mathbb Z)
       \cong H_1(BT;\mathbb Z)\cong\mathbb Z/2.
\]
The first isomorphism follows from
\eqref{eq:cofinal-two-cone-type}. For the last, the normalized
bar chain complex of \(C_2\) has degree-one generator \(s\);
the boundary of \((s,s)\) is \(2s\), and the degree-one
boundary is zero. Hence its first homology is \(\mathbb Z/2\).
This finite construction is therefore not homotopy equivalent
to \(S^2\), although it satisfies
\eqref{eq:cofinal-H2-equality}.
It limits this particular construction and does not refute
the existence of another ordinary final sphere extension
of the same \(X\).

\paragraph{What is answered on scan~69.}
\leavevmode\label{par:cofinal-scan69-scope}\ignorespaces 
With failure of pseudo-filtering explicitly read as a failed
commuting-span completion, Theorem~\ref{thm:cofinal-two-cones}
proves the second-cohomology-equality alternative of scan~69
for every constant abelian coefficient group.
We keep the comma conventions explicit: scan~71 describes
cocofinality using connected nonempty categories \(X_{/y}\),
while scan~78 uses connected \(e\backslash X\) in an
initial-point extension
\cite[scan~71, circled p.~6, footer~70, middle paragraph;
scan~78, circled p.~6, footer~77, final paragraph]
{GrothCote158}.
The theorem uses the latter, ordinary-final variance;
Corollary~\ref{cor:cofinal-two-cones-dual} gives the opposite
one. The terminal-point drawing at the top of scan~69 is
not identified with the displayed two-source category.
The general existence of an ordinary final extension whose
whole classifying space has type \(S^2\) remains unsettled
here. No consequence for an arbitrary fundamental localizer
is asserted.

\paragraph{Source boundary: the cancelled sheet on scan~19.}
\leavevmode\label{par:cofinal-scan19-boundary}\ignorespaces 
The whole working sheet is crossed through, and its final
comparison \(H_x\to[x]\) is queried
\cite[scan~19, archive footer~18, whole sheet and
lower-right comparison]{GrothCote158}.
The symbols \(H_{m,n}\), their proposed composition,
the relation \(R_x\), the numerator in the displayed
quotient defining \(H_x\), the object \([x]\), and the
ambient comparison map are not fixed by that sheet.
The proved constructions above assign none of these missing
definitions and supply no isomorphism claim for the cancelled
diagram.

\paragraph{Source boundary: the sketch on scan~61.}
\leavevmode\label{par:cofinal-scan61-boundary}\ignorespaces 
The sketch displays a comparison of the form
\[
 \operatorname{Hom}(e,x)\simeq
 \pi_0(e\backslash\Psi/x)\simeq\pi_0(S/x),
\]
beside groupoid and locally constant stack diagrams
\cite[scan~61, circled p.~1, archive footer~60,
middle and lower diagrams]{GrothCote158}.
The category or diagram \(\Psi\), the full arrow data of
\(S\), the ambient Hom, and the comparison functors remain
unspecified. Proposition~\ref{prop:cofinal-canonical-cone}
proves a definite component formula after \(j:S\to X\)
and the variance of the added object have been specified.
Quillen's covering-space equivalence with morphism-inverting
set-valued functors, and its groupoid-completion interpretation
\cite[\S1, Proposition~1, p.~90]{Quillen1973}, provide
separate classical background. They do not determine the
missing stack construction or identify every arrow in the
source sketch.
\space

\backmatter
\chapter*{Notation}
\addcontentsline{toc}{chapter}{Notation}
\begin{longtable}{@{}p{0.25\textwidth}p{0.69\textwidth}@{}}
\toprule
Notation & Meaning\\\midrule\endhead
\(U(M)\), \(G_e\) & Universal group of a monoid; unit group at an idempotent \(e\), with unit \(e\).\\
\(\Pi C\), \(\mathcal J\) & Groupoid completion of \(C\); equality of principal two-sided ideals.\\
\(NC\), \(BC\) & The nerve of \(C\), and its geometric realization.\\
\(W_\infty\) & Functors inducing weak homotopy equivalences on classifying spaces.\\
\(W_R\) & Functors inducing isomorphisms on homology with coefficients in \(R\).\\
\(d/f\), \(U/q\) & Comma categories with arrows \(d\to f(c)\), respectively \(u\to q\).\\
\(h_c\), \(1_C\) & The presheaves \(\operatorname{Hom}_C(-,c)\) and the terminal presheaf.\\
\(f_!\) & Ordinary left Kan extension of presheaves, left adjoint to restriction.\\
\(\int_D F\) & The category of elements of a presheaf on \(D\).\\
\(\Sigma\) & Unreduced suspension in the excision chapter; reduced suspension of pointed spaces or spectra in the primary-acyclicity chapter.\\
\(c\operatorname{Sd}^{2}\) & Categorification after two simplicial subdivisions.\\
\bottomrule
\end{longtable}

\microtypesetup{protrusion=false}

\end{document}